\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\input{t1lmr.fd}\DeclareFontShape{T1}{lmr}{bx}{sc}{<->ssub*cmr/bx/sc}{}\DeclareFontShape{T1}{lmr}{m}{scit}{<->ssub*lmr/m/sc}{}
\usepackage{textcomp}
\usepackage[german,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{array}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage{paracol}
\usepackage{tikz}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Robert Fricke, Textbook of Algebra I to III, 1924 to 1928. Original text with an AI translation into English},
pdfsubject={The three volumes of Robert Fricke's Lehrbuch der Algebra (1924, 1926, 1928), written with the use of Heinrich Weber's book of the same name: the theory of algebraic equations with Galois's theory, equations of low degree with the icosahedral, the Klein and the Valentiner group, and algebraic numbers with cyclotomic and quadratic fields and the class equations, in German with a translation into English. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Robert Fricke},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\makeatletter\immediate\pdfobj{[0 0 0]}\edef\LightLinks@border{\the\pdflastobj\space 0 R}
\def\Hy@StartlinkName#1#2{\pdfstartlink attr{/Border \LightLinks@border}user{/Subtype/Link/Dest(#2)}\relax}\makeatother
\hypersetup{pageanchor=false}\pdfdecimaldigits=2
\pdftrailerid{}
\makeatletter
\newcommand{\VP}{}\newcommand{\VolNo}{}\newcommand{\BL}{0}
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{\VP#1}{}}\zref@labelbyprops{\VP#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{\VP#1}{abspage}{--}}
\makeatother
\AtBeginDocument{\dimen\footins=690pt\relax}
\newcommand{\NoteDisplays}{\abovedisplayskip=5pt plus 2pt\belowdisplayskip=5pt plus 2pt\abovedisplayshortskip=2pt plus 2pt\belowdisplayshortskip=3pt plus 2pt\relax}
\makeatletter\AtBeginDocument{\patchcmd{\@footnotetext}{\footnotesize}{\footnotesize\NoteDisplays}{\typeout{NOTES: displays set}}{\patchcmd{\H@@footnotetext}{\footnotesize}{\footnotesize\NoteDisplays}{\typeout{NOTES: displays set (hyperref)}}{\typeout{NOTES: displays NOT set}}}}\makeatother
\makeatletter\AtBeginDocument{\patchcmd{\@footnotetext}{\floatingpenalty\@MM}{\floatingpenalty900 }{\typeout{NOTES: floating penalty changed}}{\patchcmd{\H@@footnotetext}{\floatingpenalty\@MM}{\floatingpenalty900 }{\typeout{NOTES: floating penalty changed (hyperref)}}{\typeout{NOTES: floating penalty NOT changed}}}}\makeatother
\newcommand{\Go}[2]{\hyperlink{\VP#1}{\textcolor{Sea}{#2}}}
\newcommand{\GoG}[2]{{\def\VP{}\Go{#1}{#2}}}
\newcommand{\GoV}[3]{{\def\VP{#1.}\Go{#2}{\mbox{#3}}}}
\newcommand{\Volume}[2]{\clearpage\gdef\VP{#1.}\gdef\VolNo{#1}\gdef\BL{#2}\csname Vol@each@#1\endcsname}\newcommand{\NoVolume}{\clearpage\gdef\VP{}\gdef\VolNo{}\gdef\BL{0}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=Fricke-\VP#1,level=\number\numexpr#2+\BL\relax]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\Needspace{5\baselineskip}\noindent{\large\bfseries\boldmath\color{Ink}#1}\par\nobreak\smallskip}
\newmarks\UnitMarks
\newcommand{\TopID}{\firstmarks\UnitMarks}
\newcommand{\Here}{or}
\newcommand{\Other}{en}
\newcommand{\HereName}{Original}
\newcommand{\OtherName}{English}
\newcommand{\Languages}{or,en}
\csdef{L@or@code}{ORIGINAL}\csdef{L@en@code}{ENGLISH}
\newcommand{\EnterLanguage}[4]{\renewcommand{\Here}{#1}\renewcommand{\Other}{#2}\renewcommand{\HereName}{#3}\renewcommand{\OtherName}{#4}\setcounter{footnote}{0}}
\makeatletter
\newcommand{\LangCodes}{\@for\LC:=\Languages\do{%
 \ifnum\pdfstrcmp{\LC}{\Here}=0 {\bfseries\csname L@\LC @code\endcsname}\else\Go{\LC-\Current}{\csname L@\LC @code\endcsname}\fi\hskip.5em\relax}\unskip}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\GoG{cover}{\bfseries Fricke, Algebra\ifx\VolNo\@empty\else\ \VolNo\fi}\quad\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\GoG{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\GoG{cover}{\bfseries Fricke, Algebra\ifx\VolNo\@empty\else\ \VolNo\fi}\quad Editorial appendix\hfil
 \GoG{list-1}{Contents}\quad\ifx\VolNo\@empty\else\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\fi\GoG{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}
\newcommand{\THead}{\noindent\hbox to\linewidth{\hfil\sffamily\footnotesize\bfseries\color{Ink}\makebox[\PageCol][r]{Original}\makebox[\PageCol][r]{English}}\par\vskip 5pt\Rule}
\newcommand{\ContentsLine}{{\sffamily\small\GoG{cover}{Title}\hfill\GoG{list-1}{Contents}\hfill\GoG{edition}{Edition}\hfill\thepage}}
\def\ps@contents{\let\@mkboth\@gobbletwo\let\@oddhead\@empty\let\@evenhead\@empty\def\@oddfoot{\ContentsLine}\let\@evenfoot\@oddfoot}
\newcommand{\ContentsFoot}{}

\newcommand{\PlacePrint}[6]{\csgappto{PrintSide@#4}{\put(192mm,\dimexpr#5sp-\paperheight\relax){%
 \makebox[14mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2-#3#6}{\ifcsname Vol@#2\endcsname{\scriptsize\csname Vol@#2\endcsname}\,\fi#3}}}}}
\AddToHook{shipout/foreground}{\csname PrintSide@\number\c@page\endcsname}
\newcommand{\NF@place}[3]{\AtKey{\Here-f-#1-#2#3}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{#2}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}{#3}}}\X}
\newcommand{\NFolio}[2]{\NF@place{#1}{#2}{}}
\newcommand{\NFolioR}[2]{\leavevmode\NF@place{#1}{#2}{r}}
\makeatother
\input{book}
\def\VP{I.}
\UnitName{or}{V}{Vorwort}
\UnitName{or}{E}{Einleitung}
\UnitName{or}{1.1}{1.1\enspace Rationale Funktionen}
\UnitName{or}{1.2}{1.2\enspace Matrizen und Determinanten}
\UnitName{or}{1.3}{1.3\enspace Analytische Entwicklungen über …}
\UnitName{or}{1.4}{1.4\enspace Symmetrische Funktionen und …}
\UnitName{or}{1.5}{1.5\enspace Lineare Transformationen}
\UnitName{or}{1.6}{1.6\enspace Transformationen höheren Grades}
\UnitName{or}{2.1}{2.1\enspace Realität und Eingrenzung der …}
\UnitName{or}{2.2}{2.2\enspace Satz von Sturm und verwandte …}
\UnitName{or}{2.3}{2.3\enspace Numerische Lösung reeller …}
\UnitName{or}{3.1}{3.1\enspace Endliche Gruppen}
\UnitName{or}{3.2}{3.2\enspace Abelsche Gruppen}
\UnitName{or}{3.3}{3.3\enspace Permutationsgruppen}
\UnitName{or}{3.4}{3.4\enspace Grundsätze der Galoisschen …}
\UnitName{or}{3.5}{3.5\enspace Algebraisch lösbare Gleichungen}
\UnitName{or}{X}{Register}
\UnitName{en}{V}{Preface}
\UnitName{en}{E}{Introduction}
\UnitName{en}{1.1}{1.1\enspace Rational Functions}
\UnitName{en}{1.2}{1.2\enspace Matrices and Determinants}
\UnitName{en}{1.3}{1.3\enspace Analytic Developments on …}
\UnitName{en}{1.4}{1.4\enspace Symmetric Functions and …}
\UnitName{en}{1.5}{1.5\enspace Linear Transformations}
\UnitName{en}{1.6}{1.6\enspace Transformations of Higher Degree}
\UnitName{en}{2.1}{2.1\enspace Reality of the Roots of Real …}
\UnitName{en}{2.2}{2.2\enspace Sturm’s Theorem and Related …}
\UnitName{en}{2.3}{2.3\enspace Numerical Solution of Real …}
\UnitName{en}{3.1}{3.1\enspace Finite Groups}
\UnitName{en}{3.2}{3.2\enspace Abelian Groups}
\UnitName{en}{3.3}{3.3\enspace Permutation Groups}
\UnitName{en}{3.4}{3.4\enspace Principles of Galois’s Theory of …}
\UnitName{en}{3.5}{3.5\enspace Algebraically Solvable Equations}
\UnitName{en}{X}{Index}
\def\VP{II.}
\UnitName{or}{V}{Vorwort}
\UnitName{or}{E}{Einleitung}
\UnitName{or}{1.1}{1.1\enspace Einleitende Sätze über Gruppen …}
\UnitName{or}{1.2}{1.2\enspace Polyedergruppen}
\UnitName{or}{1.3}{1.3\enspace Ikosaedergleichung und ihre …}
\UnitName{or}{1.4}{1.4\enspace Transzendente Lösung der …}
\UnitName{or}{1.5}{1.5\enspace Bringsche Gleichung fünften …}
\UnitName{or}{1.6}{1.6\enspace Allgemeine Gleichung fünften …}
\UnitName{or}{2.1}{2.1\enspace Kleinsche Gruppe und zugehörige …}
\UnitName{or}{2.2}{2.2\enspace Formenproblem der Kleinschen …}
\UnitName{or}{2.3}{2.3\enspace Valentinergruppe und zugehörige …}
\UnitName{or}{2.4}{2.4\enspace Formenproblem der …}
\UnitName{or}{3.1}{3.1\enspace Wendepunkte ebener Kurven dritten …}
\UnitName{or}{3.2}{3.2\enspace Doppeltangenten ebener Kurven …}
\UnitName{or}{X}{Register}
\UnitName{en}{V}{Preface}
\UnitName{en}{E}{Introduction}
\UnitName{en}{1.1}{1.1\enspace Preliminary Theorems on Groups of …}
\UnitName{en}{1.2}{1.2\enspace Polyhedral Groups}
\UnitName{en}{1.3}{1.3\enspace The Icosahedral Equation and Its …}
\UnitName{en}{1.4}{1.4\enspace Transcendental Solution of the …}
\UnitName{en}{1.5}{1.5\enspace Bring’s Equation of the Fifth …}
\UnitName{en}{1.6}{1.6\enspace The General Equation of the Fifth …}
\UnitName{en}{2.1}{2.1\enspace Klein’s Group and the Associated …}
\UnitName{en}{2.2}{2.2\enspace The Form Problem of Klein’s Group …}
\UnitName{en}{2.3}{2.3\enspace The Valentiner Group and Its …}
\UnitName{en}{2.4}{2.4\enspace The Form Problem of the …}
\UnitName{en}{3.1}{3.1\enspace Points of Inflection of Plane …}
\UnitName{en}{3.2}{3.2\enspace Bitangents of Plane Curves of the …}
\UnitName{en}{X}{Index}
\def\VP{III.}
\UnitName{or}{V}{Vorwort}
\UnitName{or}{E}{Einleitung}
\UnitName{or}{1.1}{1.1\enspace Algebraische Zahlen, Zahlkörper …}
\UnitName{or}{1.2}{1.2\enspace Funktionenkongruenzen und …}
\UnitName{or}{1.3}{1.3\enspace Differenten und Diskriminanten …}
\UnitName{or}{1.4}{1.4\enspace Theorie der Einheiten und …}
\UnitName{or}{1.5}{1.5\enspace Relativbetrachtungen und …}
\UnitName{or}{2.1}{2.1\enspace Kreiskörper}
\UnitName{or}{2.2}{2.2\enspace Quadratische Zahlkörper}
\UnitName{or}{2.3}{2.3\enspace Quadratische Formen}
\UnitName{or}{2.4}{2.4\enspace Klasseninvarianten und …}
\UnitName{or}{2.5}{2.5\enspace Numerische Berechnung der …}
\UnitName{or}{X}{Register}
\UnitName{en}{V}{Preface}
\UnitName{en}{E}{Introduction}
\UnitName{en}{1.1}{1.1\enspace Algebraic Numbers, Number Fields …}
\UnitName{en}{1.2}{1.2\enspace Polynomial Congruences and …}
\UnitName{en}{1.3}{1.3\enspace Differents and Discriminants of …}
\UnitName{en}{1.4}{1.4\enspace Theory of Units and Equivalence …}
\UnitName{en}{1.5}{1.5\enspace Relative Considerations and …}
\UnitName{en}{2.1}{2.1\enspace Cyclotomic Fields}
\UnitName{en}{2.2}{2.2\enspace Quadratic Number Fields}
\UnitName{en}{2.3}{2.3\enspace Quadratic Forms}
\UnitName{en}{2.4}{2.4\enspace Class Invariants and Class …}
\UnitName{en}{2.5}{2.5\enspace Numerical Calculation of the …}
\UnitName{en}{X}{Index}
\def\VP{}

\usepackage{onepass}
\begin{document}
\makeatletter\@ifpackagewith{babel}{german}{\shorthandoff{"}}{}\makeatother
\Drop{cover}{0}{Robert Fricke}
\noindent\Series{READING EDITION, ORIGINAL AND ENGLISH}\hfill{\sffamily\small\color{Sea}1924 to 1928}\par
\vspace*{8mm}
\noindent{\LARGE\color{Ink}Robert Fricke}\par
\vskip 6mm
\noindent{\fontsize{27}{33}\selectfont\color{Ink}\raggedright Textbook of Algebra\par}
\vskip 3.5mm
\noindent{\large\color{Ink}\emph{Lehrbuch der Algebra}, volumes I to III\par}
\vskip 5mm\Rule\vskip 4.5mm
\noindent{\large The theory of equations with Galois's theory, the equations of the fifth and sixth degrees, and those of the seventh with Klein's group, solved by modular and other automorphic functions, and algebraic numbers with the class equations of complex multiplication. Fricke wrote the book to take the place of Heinrich Weber's \emph{Algebra}, which was out of print.\par}
\vskip 8mm
\noindent\hbox to\linewidth{\Series{READ THE TEXT}\hfil\makebox[22mm][r]{\sffamily\small\color{Ink}Original}\makebox[22mm][r]{\sffamily\small\color{Ink}English}}\par\vskip 5pt\Rule\vskip 5pt
\noindent\hbox to\linewidth{\makebox[11mm][l]{\sffamily\bfseries\color{Ochre}\strut I}\parbox[t]{108mm}{\raggedright\large\Go{I.en-start}{\strut General Theory of Algebraic Equations (1924)\strut}}\hfil\makebox[22mm][r]{\sffamily\Go{I.or-start}{p.~\PageFor{I.or-start}}}\makebox[22mm][r]{\sffamily\Go{I.en-start}{p.~\PageFor{I.en-start}}}}\par\vskip 3.5pt\Rule\vskip 5pt
\noindent\hbox to\linewidth{\makebox[11mm][l]{\sffamily\bfseries\color{Ochre}\strut II}\parbox[t]{108mm}{\raggedright\large\Go{II.en-start}{\strut Equations of Low Degree (1926)\strut}}\hfil\makebox[22mm][r]{\sffamily\Go{II.or-start}{p.~\PageFor{II.or-start}}}\makebox[22mm][r]{\sffamily\Go{II.en-start}{p.~\PageFor{II.en-start}}}}\par\vskip 3.5pt\Rule\vskip 5pt
\noindent\hbox to\linewidth{\makebox[11mm][l]{\sffamily\bfseries\color{Ochre}\strut III}\parbox[t]{108mm}{\raggedright\large\Go{III.en-start}{\strut Algebraic Numbers (1928)\strut}}\hfil\makebox[22mm][r]{\sffamily\Go{III.or-start}{p.~\PageFor{III.or-start}}}\makebox[22mm][r]{\sffamily\Go{III.en-start}{p.~\PageFor{III.en-start}}}}\par\vskip 3.5pt\Rule\vskip 5pt
\vskip 6mm
\noindent\begin{minipage}[t]{.56\linewidth}
\Series{IN ENGLISH}\par\vskip 7pt
\large\raggedright
\Go{list-1}{Contents}\par\smallskip
\Go{I.en-2.2}{Sturm's theorem}\par\smallskip
\Go{I.en-3.4}{Galois's theory of equations}\par\smallskip
\Go{I.en-3.5}{Equations solvable by radicals}\par\smallskip
\Go{II.en-1.3}{The icosahedral equation}\par\smallskip
\Go{II.en-2.4}{The equation of the sixth degree}\par\smallskip
\Go{II.en-3.2}{The 28 bitangents}\par\smallskip
\Go{III.en-1.1}{Number fields and ideals}\par\smallskip
\Go{III.en-2.4}{Class equations}\par
\end{minipage}\hfill
\begin{minipage}[t]{.40\linewidth}
\Series{TO CONSULT}\par\vskip 7pt
\large\raggedright
Glossary\enspace \Go{I.glossary}{I} $\cdot$ \Go{II.glossary}{II} $\cdot$ \Go{III.glossary}{III}\par\smallskip
Notation\enspace \Go{I.symbols}{I} $\cdot$ \Go{II.symbols}{II} $\cdot$ \Go{III.symbols}{III}\par\smallskip
Misprints\enspace \Go{I.misprints}{I} $\cdot$ \Go{II.misprints}{II} $\cdot$ \Go{III.misprints}{III}\par\smallskip
Notes\enspace \Go{I.after}{I} $\cdot$ \Go{II.after}{II} $\cdot$ \Go{III.after}{III}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The words at the top of a page lead to the same place in the other language. The numbers in the margin are the page numbers of the print and lead to the same page in the other language.\par
\end{minipage}
\vskip 4mm\Rule\vskip 3mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\pagestyle{contents}\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The three volumes}
\THead
\par\addvspace{18pt}\Needspace{12\baselineskip}\noindent{\large\color{Ink}Volume I. General Theory of Algebraic Equations (1924)}\par\nobreak\vskip 5pt\Rule
\begingroup\def\VP{I.}%
\URow{V}{}{Vorwort}{Preface}{Braunschweig: Vieweg, 1924, pp.~III--IV}
\URow{E}{}{Einleitung}{Introduction}{Braunschweig: Vieweg, 1924, pp.~1--3}
\par\addvspace{14pt}\Needspace{9\baselineskip}{\raggedright\hyphenpenalty10000\noindent\Series{PART ONE. FUNDAMENTAL DEVELOPMENTS}\par}\nobreak\vskip 5pt\Rule
\URow{1.1}{1.1}{Erstes Kapitel. Rationale Funktionen}{Chapter One. Rational Functions}{Braunschweig: Vieweg, 1924, pp.~4--47}
\URow{1.2}{1.2}{Zweites Kapitel. Matrizen und Determinanten}{Chapter Two. Matrices and Determinants}{Braunschweig: Vieweg, 1924, pp.~48--82}
\URow{1.3}{1.3}{Drittes Kapitel. Analytische Entwicklungen über ganze Funktionen}{Chapter Three. Analytic Developments on Polynomials}{Braunschweig: Vieweg, 1924, pp.~83--98}
\URow{1.4}{1.4}{Viertes Kapitel. Symmetrische Funktionen und Elimination}{Chapter Four. Symmetric Functions and Elimination}{Braunschweig: Vieweg, 1924, pp.~99--123}
\URow{1.5}{1.5}{Fünftes Kapitel. Lineare Transformationen}{Chapter Five. Linear Transformations}{Braunschweig: Vieweg, 1924, pp.~124--162}
\URow{1.6}{1.6}{Sechstes Kapitel. Transformationen höheren Grades}{Chapter Six. Transformations of Higher Degree}{Braunschweig: Vieweg, 1924, pp.~163--185}
\par\addvspace{14pt}\Needspace{9\baselineskip}{\raggedright\hyphenpenalty10000\noindent\Series{PART TWO. PARTICULAR THEOREMS ON REAL EQUATIONS}\par}\nobreak\vskip 5pt\Rule
\URow{2.1}{2.1}{Erstes Kapitel. Realität und Eingrenzung der Wurzeln reeller Gleichungen}{Chapter One. Reality of the Roots of Real Equations and Bounds for Them}{Braunschweig: Vieweg, 1924, pp.~186--209}
\URow{2.2}{2.2}{Zweites Kapitel. Satz von Sturm und verwandte Entwicklungen}{Chapter Two. Sturm's Theorem and Related Developments}{Braunschweig: Vieweg, 1924, pp.~210--241}
\URow{2.3}{2.3}{Drittes Kapitel. Numerische Lösung reeller Gleichungen}{Chapter Three. Numerical Solution of Real Equations}{Braunschweig: Vieweg, 1924, pp.~242--264}
\par\addvspace{14pt}\Needspace{9\baselineskip}{\raggedright\hyphenpenalty10000\noindent\Series{PART THREE. THE GALOIS THEORY OF EQUATIONS}\par}\nobreak\vskip 5pt\Rule
\URow{3.1}{3.1}{Erstes Kapitel. Endliche Gruppen}{Chapter One. Finite Groups}{Braunschweig: Vieweg, 1924, pp.~265--309}
\URow{3.2}{3.2}{Zweites Kapitel. Abelsche Gruppen}{Chapter Two. Abelian Groups}{Braunschweig: Vieweg, 1924, pp.~310--328}
\URow{3.3}{3.3}{Drittes Kapitel. Permutationsgruppen}{Chapter Three. Permutation Groups}{Braunschweig: Vieweg, 1924, pp.~329--353}
\URow{3.4}{3.4}{Viertes Kapitel. Grundsätze der Galoisschen Gleichungstheorie}{Chapter Four. Principles of Galois's Theory of Equations}{Braunschweig: Vieweg, 1924, pp.~354--398}
\URow{3.5}{3.5}{Fünftes Kapitel. Algebraisch lösbare Gleichungen}{Chapter Five. Algebraically Solvable Equations}{Braunschweig: Vieweg, 1924, pp.~399--461}
\URow{X}{}{Register}{Index}{Braunschweig: Vieweg, 1924, pp.~463--468}
\endgroup
\par\addvspace{18pt}\Needspace{12\baselineskip}\noindent{\large\color{Ink}Volume II. Equations of Low Degree (1926)}\par\nobreak\vskip 5pt\Rule
\begingroup\def\VP{II.}%
\URow{V}{}{Vorwort}{Preface}{Braunschweig: Vieweg, 1926, pp.~III--IV}
\URow{E}{}{Einleitung}{Introduction}{Braunschweig: Vieweg, 1926, p.~1}
\par\addvspace{14pt}\Needspace{9\baselineskip}{\raggedright\hyphenpenalty10000\noindent\Series{PART ONE. FINITE GROUPS OF BINARY SUBSTITUTIONS AND EQUATIONS OF THE FIFTH DEGREE}\par}\nobreak\vskip 5pt\Rule
\URow{1.1}{1.1}{Erstes Kapitel. Einleitende Sätze über Gruppen linearer Substitutionen}{Chapter One. Preliminary Theorems on Groups of Linear Substitutions}{Braunschweig: Vieweg, 1926, pp.~2--23}
\URow{1.2}{1.2}{Zweites Kapitel. Polyedergruppen}{Chapter Two. Polyhedral Groups}{Braunschweig: Vieweg, 1926, pp.~24--51}
\URow{1.3}{1.3}{Drittes Kapitel. Ikosaedergleichung und ihre Resolventen}{Chapter Three. The Icosahedral Equation and Its Resolvents}{Braunschweig: Vieweg, 1926, pp.~52--75}
\URow{1.4}{1.4}{Viertes Kapitel. Transzendente Lösung der Ikosaedergleichung}{Chapter Four. Transcendental Solution of the Icosahedral Equation}{Braunschweig: Vieweg, 1926, pp.~76--99}
\URow{1.5}{1.5}{Fünftes Kapitel. Bringsche Gleichung fünften Grades}{Chapter Five. Bring's Equation of the Fifth Degree}{Braunschweig: Vieweg, 1926, pp.~100--137}
\URow{1.6}{1.6}{Sechstes Kapitel. Allgemeine Gleichung fünften Grades}{Chapter Six. The General Equation of the Fifth Degree}{Braunschweig: Vieweg, 1926, pp.~138--181}
\par\addvspace{14pt}\Needspace{9\baselineskip}{\raggedright\hyphenpenalty10000\noindent\Series{PART TWO. FINITE GROUPS OF TERNARY SUBSTITUTIONS AND THEIR EQUATIONS}\par}\nobreak\vskip 5pt\Rule
\URow{2.1}{2.1}{Erstes Kapitel. Kleinsche Gruppe und zugehörige invariante Formen}{Chapter One. Klein's Group and the Associated Invariant Forms}{Braunschweig: Vieweg, 1926, pp.~182--210}
\URow{2.2}{2.2}{Zweites Kapitel. Formenproblem der Kleinschen Gruppe und Gleichungen siebenten Grades}{Chapter Two. The Form Problem of Klein's Group and Equations of the Seventh Degree}{Braunschweig: Vieweg, 1926, pp.~211--240}
\URow{2.3}{2.3}{Drittes Kapitel. Valentinergruppe und zugehörige invariante Formen}{Chapter Three. The Valentiner Group and Its Invariant Forms}{Braunschweig: Vieweg, 1926, pp.~241--294}
\URow{2.4}{2.4}{Viertes Kapitel. Formenproblem der Valentinergruppe und allgemeine Gleichung sechsten Grades}{Chapter Four. The Form Problem of the Valentiner Group and the General Equation of the Sixth Degree}{Braunschweig: Vieweg, 1926, pp.~295--329}
\par\addvspace{14pt}\Needspace{9\baselineskip}{\raggedright\hyphenpenalty10000\noindent\Series{PART THREE. GEOMETRIC APPLICATIONS OF GROUP THEORY}\par}\nobreak\vskip 5pt\Rule
\URow{3.1}{3.1}{Erstes Kapitel. Wendepunkte ebener Kurven dritten Grades}{Chapter One. Points of Inflection of Plane Curves of the Third Degree}{Braunschweig: Vieweg, 1926, pp.~330--356}
\URow{3.2}{3.2}{Zweites Kapitel. Doppeltangenten ebener Kurven vierten Grades}{Chapter Two. Bitangents of Plane Curves of the Fourth Degree}{Braunschweig: Vieweg, 1926, pp.~357--414}
\URow{X}{}{Register}{Index}{Braunschweig: Vieweg, 1926, pp.~415--418}
\endgroup
\par\addvspace{18pt}\Needspace{12\baselineskip}\noindent{\large\color{Ink}Volume III. Algebraic Numbers (1928)}\par\nobreak\vskip 5pt\Rule
\begingroup\def\VP{III.}%
\URow{V}{}{Vorwort}{Preface}{Braunschweig: Vieweg, 1928, pp.~III--IV}
\URow{E}{}{Einleitung}{Introduction}{Braunschweig: Vieweg, 1928, p.~1}
\par\addvspace{14pt}\Needspace{9\baselineskip}{\raggedright\hyphenpenalty10000\noindent\Series{PART ONE. GENERAL THEORY OF NUMBER FIELDS}\par}\nobreak\vskip 5pt\Rule
\URow{1.1}{1.1}{Erstes Kapitel. Algebraische Zahlen, Zahlkörper und Ideale}{Chapter One. Algebraic Numbers, Number Fields, and Ideals}{Braunschweig: Vieweg, 1928, pp.~2--35}
\URow{1.2}{1.2}{Zweites Kapitel. Funktionenkongruenzen und Idealzerlegungen}{Chapter Two. Polynomial Congruences and Decompositions of Ideals}{Braunschweig: Vieweg, 1928, pp.~36--78}
\URow{1.3}{1.3}{Drittes Kapitel. Differenten und Diskriminanten der Zahlkörper}{Chapter Three. Differents and Discriminants of Number Fields}{Braunschweig: Vieweg, 1928, pp.~79--120}
\URow{1.4}{1.4}{Viertes Kapitel. Theorie der Einheiten und Äquivalenz der Ideale}{Chapter Four. Theory of Units and Equivalence of Ideals}{Braunschweig: Vieweg, 1928, pp.~121--155}
\URow{1.5}{1.5}{Fünftes Kapitel. Relativbetrachtungen und Galoissche Körper}{Chapter Five. Relative Considerations and Galois Number Fields}{Braunschweig: Vieweg, 1928, pp.~156--189}
\par\addvspace{14pt}\Needspace{9\baselineskip}{\raggedright\hyphenpenalty10000\noindent\Series{PART TWO. PARTICULAR NUMBER FIELDS}\par}\nobreak\vskip 5pt\Rule
\URow{2.1}{2.1}{Erstes Kapitel. Kreiskörper}{Chapter One. Cyclotomic Fields}{Braunschweig: Vieweg, 1928, pp.~190--231}
\URow{2.2}{2.2}{Zweites Kapitel. Quadratische Zahlkörper}{Chapter Two. Quadratic Number Fields}{Braunschweig: Vieweg, 1928, pp.~232--260}
\URow{2.3}{2.3}{Drittes Kapitel. Quadratische Formen}{Chapter Three. Quadratic Forms}{Braunschweig: Vieweg, 1928, pp.~261--291}
\URow{2.4}{2.4}{Viertes Kapitel. Klasseninvarianten und Klassengleichungen}{Chapter Four. Class Invariants and Class Equations}{Braunschweig: Vieweg, 1928, pp.~292--389}
\URow{2.5}{2.5}{Fünftes Kapitel. Numerische Berechnung der Klasseninvarianten}{Chapter Five. Numerical Calculation of the Class Invariants}{Braunschweig: Vieweg, 1928, pp.~390--502}
\URow{X}{}{Register}{Index}{Braunschweig: Vieweg, 1928, pp.~503--506}
\endgroup
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterLanguage{or}{en}{Original}{English}
\bookmark[dest=Fricke-I.or-start,level=0]{AI-transcribed original text}
\Volume{I}{1}
\selectlanguage{german}\frenchspacing
\clearpage\AtKey{\Here-1}\BookStart{Erster Band\\ Allgemeine Theorie der algebraischen Gleichungen}{I. Allgemeine Theorie der algebraischen Gleichungen (1924)}
\UnitStart{V}{PREFACE}{Vorwort}
\Source{Braunschweig: Vieweg, 1924, pp.~III--IV}
\PaperTitle{\NFolio{FR1}{III}Vorwort.}
Die kurze Skizze der \Sp{Galois}schen Gleichungstheorie, die ich in der Einleitung zum zweiten Bande meines Buches „Die elliptischen Funktionen und ihre Anwendungen“ vor etwa vier Jahren zu liefern versucht habe, ließ in mir den Wunsch entstehen, eine ausführliche Darstellung dieser bewunderungswerten Schöpfung der Mathematik des vorigen Jahrhunderts zu geben. Die Erwägungen nahmen eine festere Form an, als ich vor etwa 2 Jahren von der Verlagsbuchhandlung Friedr. Vieweg \& Sohn die Mitteilung erhielt, daß die Bestände des bekannten dreibändigen Werkes von \Sp{Heinrich Weber} „Lehrbuch der Algebra“ erschöpft seien. Ich habe dieses Buch, von dessen erster Auflage ich seiner Zeit die Korrekturbogen mit durchsah, unter den neueren Lehrbüchern der Algebra immer besonders geschätzt, wenn ich auch nicht leugnen kann, daß mir für den Standpunkt eines „Lehrbuches“ der Algebra ein reinerer und engerer Anschluß an die Grundauffassungen \Sp{Dedekinds} rätlicher erschienen wäre.

Nach längeren Überlegungen entstand der Plan zum vorliegenden, gleichfalls auf drei Bände berechneten Werke. Im ersten Bande wird man die Einwirkung von \Sp{Webers} Buch vielfach bemerken. Wenn dies auch bei den folgenden Bänden kaum im gleichen Maße der Fall sein wird, so habe ich doch im Andenken an die verehrungswürdige Persönlichkeit \Sp{Heinrich Webers} und in Dankbarkeit für die vielfältige Belehrung, die ich seinem Buche schulde, kein Bedenken getragen, \Sp{Webers} Namen in den Titel des vorliegenden Werkes aufzunehmen.

Der jetzt abgeschlossene erste Band bringt die Grundlagen der Theorie der algebraischen Gleichungen unter Einschluß der \Sp{Galois}schen Theorie. Er schließt mit einer Theorie der „algebraisch lösbaren“ Gleichungen, die wenigstens im Falle eines Primzahlgrades mit einer gewissen Vollständigkeit behandelt werden. Der zweite Band wendet sich zu den niedersten, nicht mehr „algebraisch“ lösbaren Gleichungen. Es handelt sich hier namentlich um jene \NFolio{FR1}{IV}Gleichungen, deren Gruppen durch binäre und ternäre Substitutionen darstellbar sind. Man gelangt zu dem Gebiete, das durch die algebraischen Untersuchungen \Sp{Kleins} eine so reiche und vielseitige Entwicklung gewonnen hat. Ich würde meiner Tradition widersprechen, wenn ich die Entwicklungen des zweiten Bandes nicht auf die geometrische Denkweise \Sp{Kleins} einstellen würde. Sie werden damit den Grundauffassungen \Sp{Dedekinds} nicht untreu. Denn es handelt sich bei den geometrischen Methoden nur um eine „Einkleidung“ algebraischer Untersuchungen, die einmal von großer heuristischer Bedeutung ist und andererseits weitgehende Erleichterungen für die Auffassung vieler Leser gewährt. Der dritte Band soll die Theorie der algebraischen Zahlen auf \Sp{Dedekind}scher Grundlage behandeln. Die Darstellung soll einem besonderen Ziele dienen, nämlich eine tunlichst abgeschlossene Behandlung des viel umstrittenen Gebietes der Klassengleichungen der komplexen Multiplikation der elliptischen Funktionen zu liefern.

Verbindlichen Dank statte ich Fräulein Prof. Dr. E. \Sp{Noether} in Göttingen für eine ausführliche briefliche Mitteilung vom November v. J. ab. Den interessanten Ausführungen dieses Briefes danke ich die \Go{or-f-FR1-354}{Seite 354} bei der Korrektur zugefügte Note über die neuere Entwicklung der Körpertheorie. Meine ganz besondere Anerkennung gebührt aber auch der Verlagsbuchhandlung und Buchdruckerei Friedr. Vieweg \& Sohn Akt.-Ges. für die mustergültige Ausstattung des Buches und für ihr so dankenswertes Entgegenkommen bei seiner Herstellung.

\Sp{Braunschweig}, den 3. Januar 1924.

\Right{\textbf{Robert Fricke.}}
\selectlanguage{german}\frenchspacing
\UnitStart{E}{INTRODUCTION}{Einleitung}
\Source{Braunschweig: Vieweg, 1924, pp.~1--3}
\PaperTitle{\NFolio{FR1}{1}Einleitung.}
Über die bei den folgenden algebraischen Entwicklungen zu benutzenden Zahlen nehmen wir die Kenntnis der Methoden und Sätze der Elementarmathematik als bekannt an. Wenn wir dabei auch von geometrischen Veranschaulichungen und Überlegungen ausgedehnten Gebrauch machen werden, so setzen wir doch gleichwohl alle grundlegenden Erklärungen als in arithmetischer Form gegeben voraus. Wir folgen hierbei der bekannten Schrift von R. \Sp{Dedekind}, „Stetigkeit und irrationale Zahlen“\Fn{Braunschweig, 1872.}. Ohne irgendwie erschöpfend zu sein, mögen doch einige wiederholende Andeutungen in der vorliegenden Einleitung zusammengestellt werden.

Die erste arithmetische Begriffsschöpfung ist die der „Anzahl“, sie führt zur Reihe der „\emph{natürlichen Zahlen}“ \(1\), \(2\), \(3\), \(4\), \(\cdots\), die nach rechts hin unbegrenzt ist. In dieser Reihe ist jede Zahl größer als jede links von ihr stehende und kleiner als jede rechts von ihr stehende. Im System der natürlichen Zahlen sind die Addition und Multiplikation unbegrenzt ausführbar, womit gemeint ist, daß das Ergebnis der Operation wieder eine natürliche Zahl ist. Die Subtraktion aber ist nur dann ausführbar, wenn der Minuend größer als der Subtrahend ist. Damit auch die Subtraktion unbegrenzt ausführbar ist, wird der Begriff der Zahl \(0\) und der Zahlen \(-1\), \(-2\), \(-3\), \(-4\), \(\cdots\) geschaffen. Die nach links und rechts unbegrenzte Reihe \(\cdots\), \(-4\), \(-3\), \(-2\), \(-1\), \(0\), \(1\), \(2\), \(3\), \(4\), \(\cdots\) liefert die „\emph{rationalen ganzen Zahlen}“. In diesem System sind die „natürlichen Zahlen“ die „\emph{positiven}“ ganzen rationalen Zahlen und ihnen gegenüber \(\cdots\), \(-4\), \(-3\), \(-2\), \(-1\) die „\emph{negativen}“. Bei Hinzunahme der Zahl \(0\) heißen \(0\), \(1\), \(2\), \(3\), \(4\), \(\cdots\) die „\emph{nicht-negativen}“ rationalen ganzen Zahlen, \(\cdots\), \(-4\), \(-3\), \(-2\), \(-1\), \(0\) aber die „\emph{nicht-positiven}“. Die Begriffe „größer“ und „kleiner“ werden im relativen Sinn, d. h. mit Rücksicht auf das Vorzeichen gebraucht. Es ist also jede Zahl der Reihe \(\cdots\), \(-4\), \(-3\), \(-2\), \(-1\), \(0\), \(1\), \(2\), \(3\), \(4\), \(\cdots\) größer als jede links von ihr stehende und kleiner als jede rechts von ihr stehende.

Bekannt ist die Deutung der betrachteten Zahlen durch Punkte einer geraden Linie, die wir parallel den Zeilen des vorliegenden Textes gelagert denken und „\emph{Zahlenlinie}“ nennen. Auf der Zahlenlinie sind in gleichen Zwischenräumen Punkte markiert. Vom „\emph{Nullpunkt}“, der der Zahl \(0\) \NFolio{FR1}{2}entspricht, folgen nach rechts hin die Bildpunkte der Zahlen \(1\), \(2\), \(3\), \(4\), \(\cdots\), nach links hin die der Zahlen \(-1\), \(-2\), \(-3\), \(-4\), \(\cdots\).

Die Division ist im System der rationalen ganzen Zahlen nur dann ausführbar, wenn der Dividend ein Vielfaches vom Divisor ist. Der Divisor heißt dann ein „\emph{Teiler}“ des Dividenden. Die elementaren Sätze über Primzahlen, Zerlegung der natürlichen Zahlen in ihre Primteiler oder Primfaktoren, über den größten gemeinschaftlichen Teiler mehrerer natürlichen Zahlen und ihr kleinstes gemeinschaftliches Vielfache gelten als bekannt.

Soll die Division unbeschränkt ausführbar sein, so ist eine neue Erweiterung des Zahlengebietes vorzunehmen. Durch Aufnahme der gesamten positiven und negativen „\emph{rationalen Brüche}“ gelangen wir zum System aller „\emph{rationalen Zahlen}“. Ist die rationale ganze Zahl \(a\) kein Vielfaches der natürlichen Zahl \(b\), so zerlegt man die vom Nullpunkt der Zahlenlinie bis zum Bildpunkt der Zahl \(a\) führende Strecke in \(b\) gleiche Teile und wählt den am Nullpunkt nächstliegenden Teilpunkt zum Bildpunkte der rationalen Zahl \(\frac{a}{b}\). Für die rationalen Zahlen besteht eine Anordnung nach der Größe, die sich genau wie bei den rationalen ganzen Zahlen in Übereinstimmung befindet mit der Lage ihrer Bildpunkte auf der Zahlenlinie und wie dort beschrieben werden kann. Im System der rationalen Zahlen sind die „\emph{rationalen Rechnungen}“ (Addition bis Division) unbeschränkt ausführbar mit alleiniger Ausnahme der Division durch die Zahl \(0\). Diese Rechnungen gestatten einfache geometrische Deutungen an den Bildpunkten auf der Zahlenlinie.

Die Bildpunkte der rationalen Zahlen bezeichnet man kurz als die „\emph{rationalen Punkte}“ der Zahlenlinie. Diese rationalen Punkte bedecken die Zahlenlinie „\emph{überall dicht}“, d. h. in der Weise, daß sich kein Intervall der Zahlenlinie mit nicht verschwindender Länge finden läßt, das von rationalen Punkten frei wäre. Es ist aber eine früh bemerkte Tatsache, daß sich durch einfache geometrische Konstruktionen Punkte der Zahlenlinie angeben lassen, die nicht rational sind und demnach als „\emph{irrational}“ bezeichnet werden. Die nähere Untersuchung zeigt sogar, daß in jedem Intervall von nicht verschwindender Länge auf der Zahlenlinie solche irrationale Punkte zu finden sind.

Eine durch ihre Bestimmtheit besonders ausgezeichnete Theorie der irrationalen Zahlen ist von \Sp{Dedekind} in der oben genannten Schrift entworfen. Unter einem „\emph{Schnitt}“ des Systems der rationalen Zahlen versteht \Sp{Dedekind} eine Verteilung aller rationalen Zahlen auf zwei Systeme \(\mathfrak{A}\) und \(\mathfrak{B}\) in der Art, daß jede Zahl \(\alpha\) des ersten Systems kleiner als jede Zahl \(\beta\) des zweiten Systems ist. Einen solchen Schnitt kann man zunächst in der Weise herstellen, daß man von einer rationalen Zahl \(c\) ausgeht und alle rationalen Zahlen, die \(> c\) sind, als Zahlen \(\beta\), alle, die \(< c\) sind, als Zahlen \(\alpha\) auffaßt, während \(c\) selbst entweder dem System \(\mathfrak{A}\) oder dem System \(\mathfrak{B}\) zuerteilt wird. Allgemein ist die Verteilung aller rationalen Zahlen zur Herstellung eines Schnittes einzig nach folgender Vorschrift \NFolio{FR1}{3}zu vollziehen: Eine rationale Zahl, die kleiner als eine schon verteilte Zahl \(\alpha\) ist, wird dem System \(\mathfrak{A}\) zuerteilt, und eine rationale Zahl, die größer als eine schon verteilte Zahl \(\beta\) ist, muß dem System \(\mathfrak{B}\) zuerteilt werden, während für jede rationale Zahl, für die weder das eine noch das andere gilt, die Wahl des Systems freibleibt. Hat dann beim einzelnen Schnitt entweder das System \(\mathfrak{A}\) eine diesem System angehörende obere Grenze \(c\) oder das System \(\mathfrak{B}\) eine solche untere Grenze, so kommen wir auf die Bestimmung eines Schnittes mittels einer rationalen Zahl \(c\) zurück. Einen Schnitt, bei dem dies nicht gilt, benutzt \Sp{Dedekind} als Erklärung einer bestimmten irrationalen Zahl. Indem man das System der reellen\Sic{1} Zahlen durch Hinzunahme aller so zu erklärenden irrationalen Zahlen erweitert, gelangt man zum „\emph{System der reellen Zahlen}“.

Auch für die gesamten reellen Zahlen besteht eine Anordnung nach der Größe. Indem man auch die rationalen Zahlen durch ihre Schnitte ersetzt, ist an Stelle des Rechnens mit Zahlen eine Methode des Rechnens mit Schnitten auszubilden. Es zeigt sich, daß in diesem System die rationalen Rechnungen (mit Ausnahme der Division durch \(0\)), sowie auch die Wurzelziehungen (mit Ausnahme derjenigen geraden Grades aus negativen Zahlen) stets ausführbar sind.

Das System der reellen Zahlen wird geometrisch gedeutet durch die gesamten Punkte der Zahlenlinie. Man denkt diese Linie als eine „\emph{stetige}“ Punktreihe. Eine rein begriffliche Erklärung der entsprechenden \emph{Stetigkeit des Systems der reellen Zahlen} ist eine Hauptleistung der oben genannten Schrift von \Sp{Dedekind}. Er überträgt die bisher nur auf die rationalen Zahlen bezogene Schnittbildung auf das System aller reellen Zahlen und zeigt, daß man auf diese Weise zu keiner neuen Erweiterung des Zahlensystems gelangt. Stetig heißt das System der reellen Zahlen nach \Sp{Dedekind} in dem Sinne, daß jeder in diesem Systeme mögliche Schnitt nur wieder eine schon im Systeme selbst enthaltene Zahl erklärt.

Eine letzte Erweiterung machen die Wurzelziehungen geraden Grades aus negativen reellen Zahlen nötig. Man gelangt in bekannter Art zu dem „\emph{System der komplexen Zahlen}“, die wir in der Gestalt \(a+ib\) darstellen, unter \(a\) und \(b\) reelle Zahlen und unter \(i=\sqrt{-1}\) die imaginäre Einheit verstanden. Die Begriffe des absoluten Betrages \(|a+ib|\), der Paare konjugiert komplexer Zahlen usw. gelten als bekannt. Im Systeme der komplexen Zahlen sind die „\emph{algebraischen Rechnungen}“ (rationale Rechnungen und Wurzelziehung) unbeschränkt ausführbar mit alleiniger Ausnahme der Division durch die Zahl \(0\). Zur geometrischen Deutung der komplexen Zahlen benutzt man in bekannter Weise die Punkte einer Ebene, die wir „\emph{Zahlenebene}“ nennen, und in der dann die einzelnen Rechenoperationen ihre anschauliche Deutung finden.

\selectlanguage{german}\frenchspacing
\clearpage\VolumeStart{1.1}{Erster Abschnitt. Grundlegende Entwicklungen}
\UnitStart{1.1}{PART ONE, CHAPTER 1}{1.1. Rationale Funktionen}
\Source{Braunschweig: Vieweg, 1924, pp.~4--47}
\PaperTitle{\NFolio{FR1}{4}Erstes Kapitel.\NL Rationale Funktionen.}
\Head{\SecKey{1.1-s1}\HeadMark{1.1-h16}{§ 1. Ganze rationale Funktionen}§ 1. Ganze rationale Funktionen.}
Eine ganze rationale Funktion einer Variablen setzen wir gewöhnlich in die geordnete Gestalt nach abfallenden Potenzen der Variablen und bedienen uns für diese Funktion der folgenden oder ähnlicher Schreibweisen:
\[\EqKey{or-eq-17-1}f(x)=a_0x^{n}+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_{n-1}x+a_n.\tag{1}\]
Die \(a_0\), \(a_1\), \(a_2\), \(\cdots\), \(a_n\), die Koeffizienten der ganzen Funktion \(f(x)\), sind Konstante, die dem System der komplexen Zahlen angehören. Je nach dem Gegenstande der Untersuchung können sie auch vielleicht auf das System der reellen Zahlen oder das System der rationalen oder das der ganzen Zahlen beschränkt sein. Wir nehmen zunächst an, daß es sich bei den \(a_0\), \(a_1\), \(a_2\), \(\cdots\), \(a_n\) um irgendwelche komplexe Konstante handele. Wir denken ferner \(x\) als unbeschränkte komplexe Variable, ohne für später Beschränkungen irgendwelcher Art für \(x\) auszuschließen.

Der Koeffizient \(a_0\) des höchsten Gliedes gilt als von \(0\) verschieden; \(n\) ist eine natürliche Zahl, die den „\emph{Grad}“ der Funktion abgibt. Es ist zweckmäßig, auch den Fall \(n=0\) zuzulassen und eine von \(0\) verschiedene Konstante \(a_0\) als eine ganze Funktion „\emph{nullten Grades}“ aufzufassen. Man kann im letzteren Falle auch noch die Möglichkeit \(a_0=0\) zulassen und würde damit zu der für sich stehenden „\emph{identisch verschwindenden}“ ganzen Funktion geführt.

Die Addition zweier oder mehrerer ganzer Funktionen liefert wieder eine ganze Funktion, ebenso die Subtraktion zweier und die Multiplikation zweier oder mehrerer solcher Funktionen. Multipliziert man die Funktion \(n^{\text{ten}}\) Grades \Go{or-eq-17-1}{(1)} mit der Funktion \(m^{\text{ten}}\) Grades \(g(x)=b_0x^{m}+b_1x^{m-1}+\cdots\), so ist das Produkt vom Grade \((m+n)\):
\[f(x)\cdot g(x)=c_0x^{m+n}+c_1x^{m+n-1}+c_2x^{m+n-2}+\cdots+c_{m+n},\]
wo für die Koeffizienten:
\[c_0=a_0b_0,\quad c_1=a_0b_1+a_1b_0,\quad c_2=a_0b_2+a_1b_1+a_2b_0,\quad \cdots\]
gilt. Allgemein kann man setzen:
\[\EqKey{or-eq-19-2}c_{\nu}=a_0b_{\nu}+a_1b_{\nu-1}+a_2b_{\nu-2}+\cdots+a_{\nu}b_0,\quad \nu=0,1,2,\cdots,m+n,\tag{2}\] \NFolio{FR1}{5}wo alle \(a\) mit Indizes, die \(> n\) sind, gleich \(0\) zu setzen sind sowie alle \(b\), deren Indizes \(> m\) sind. Aus \Go{or-eq-19-2}{(2)} folgt für Produkte zweier ganzer Funktionen die Gültigkeit des „kommutativen Gesetzes“ \(f(x)\cdot g(x)=g(x)\cdot f(x)\). Überhaupt zeigt man leicht für das Rechnen mit ganzen Funktionen \(f(x)\), \(g(x)\), \(h(x)\), \(\cdots\) die Gültigkeit der Elementarregeln der Algebra, wie z. B.:
\[f+g=g+f,\quad f\cdot g=g\cdot f,\quad (f\cdot g)\cdot h=f\cdot(g\cdot h),\quad (f+g)h=f\cdot h+g\cdot h.\]

Als besonderen Satz notieren wir noch: \emph{Haben die zu multiplizierenden Funktionen \(f(x)\), \(g(x)\), \(h(x)\), \(\cdots\) alle den höchsten Koeffizienten \(1\), so gilt dasselbe vom Produkte.} Man wolle beachten, daß in Gleichungen dieser Art zwischen Funktionen die „Gleichheit“ zweier Funktionen ihre „Identität“ bedeutet: Zwei ganze Funktionen gelten also nur dann als einander gleich, wenn sie gehörig geordnet bei gleichen Potenzen der Variablen gleiche Koeffizienten haben.

Die vorstehenden Betrachtungen übertragen sich leicht auf rationale ganze Funktionen mehrerer Variablen \(x\), \(y\), \(z\), \(\cdots\). Solche Funktionen haben die Gestalt:
\[\EqKey{or-eq-21-3}f(x,y,z,\cdots)=\sum_{\lambda,\mu,\nu,\cdots}a_{\lambda,\mu,\nu,\cdots}x^{\lambda}y^{\mu}z^{\nu}\cdots,\tag{3}\]
wo sich die Summe auf eine Anzahl von Kombinationen nicht-negativer ganzer Zahlen \(\lambda\), \(\mu\), \(\nu\), \(\cdots\) bezieht und die Bezeichnungen im übrigen eine leicht verständliche Bedeutung haben.

\Head{\SecKey{1.1-s2}\HeadMark{1.1-h22}{§ 2. Satz von Gauß nebst Verallgemeinerung}§ 2. Satz von Gauß nebst Verallgemeinerung\Fn{Vgl. „Disquisitiones arithmeticae“, Art. 42.}.}
Die beiden soeben miteinander multiplizierten Funktionen \(f(x)\) und \(g(x)\) mögen jetzt ganze rationale Zahlen \(a_0\), \(a_1\), \(\cdots\) und \(b_0\), \(b_1\), \(\cdots\) zu Koeffizienten haben. Eine solche Funktion heißt \emph{primitiv}, wenn die ganzzahligen Koeffizienten keinen gemeinsamen Teiler haben\Fn{Das heißt natürlich: keinen gemeinsamen Teiler, der \(>1\) ist.}; anderenfalls heißt sie \emph{imprimitiv}. Es besteht der Satz: \emph{Das Produkt zweier primitiver Funktionen ist stets wieder eine primitive Funktion.}

Daß das Produkt der beiden Funktionen \(f(x)\) und \(g(x)\) wieder ganzzahlige Koeffizienten \(c_0\), \(c_1\), \(c_2\), \(\cdots\) \(c_{m+n}\) hat, ist nach dem Gesetze \Go{or-eq-19-2}{(2)}, \Go{or-1.1-s1}{§ 1}, einleuchtend. Wäre nun das Produkt imprimitiv, so müßte es eine Primzahl \(p\) geben\Fn{Es ist zweckmäßig, die Zahl \(1\) nicht zu den Primzahlen zu rechnen.}, die Teiler aller Koeffizienten \(c_0\), \(c_1\), \(\cdots\), \(c_{m+n}\) ist. Da \(f(x)\) und \(g(x)\) primitiv sind, so findet sich unter den Koeffizienten \(a_0\), \(a_1\), \(a_2\), \(\cdots\), \(a_n\) ein erster, \(a_r\), der nicht durch \(p\) teilbar ist, und ebenso unter den \(b_0\), \(b_1\), \(b_2\), \(\cdots\), \(b_m\) ein erster, \(b_s\), von dem dasselbe gilt. Wir ordnen nun die Gleichung \Go{or-eq-19-2}{(2)}, \Go{or-1.1-s1}{§ 1}, für \(\nu=r+s\) so an:
\[\EqKey{or-eq-24-1}\begin{aligned}c_{r+s}=a_rb_s&+a_{r-1}b_{s+1}+a_{r-2}b_{s+2}+\cdots\\&+a_{r+1}b_{s-1}+a_{r+2}b_{s-2}+\cdots.\end{aligned}\tag{1}\]

\NFolio{FR1}{6}Dann ist \(a_rb_s\) nicht durch \(p\) teilbar, während alle übrigen Glieder der rechten Seite den Teiler \(p\) haben, da \(p\) in \(a_{r-1}\), \(a_{r-2}\), \(\cdots\) und in \(b_{s-1}\), \(b_{s-2}\), \(\cdots\) aufgeht. Demnach ist \(c_{r+s}\) nicht durch \(p\) teilbar im Widerspruch zur Annahme eines imprimitiven Produktes. Der aufgestellte Satz ist also richtig.

Der größte gemeinsame Teiler einer imprimitiven Funktion heißt der \emph{Teiler der Funktion}. Im Sinne dieser Sprechweise können wir die primitiven Funktionen als solche des Teilers \(1\) bezeichnen. Jede unserer Funktionen ist dann als Produkt ihres Teilers und einer primitiven Funktion darstellbar. Der aufgestellte Satz läßt sich aber in die etwas allgemeinere Gestalt kleiden: \emph{Der Teiler des Produktes zweier Funktionen \(f(x)\) und \(g(x)\) ist gleich dem Produkte der Teiler von \(f(x)\) und \(g(x)\).}

Bei \Sp{Gauß} lautet der Satz so: \emph{Sind}:
\[\left\{\begin{aligned}\varphi(x)&=x^{n}+\alpha_1x^{n-1}+\alpha_2x^{n-2}+\cdots+\alpha_n,\\ \psi(x)&=x^{m}+\beta_1x^{m-1}+\beta_2x^{m-2}+\cdots+\beta_m\end{aligned}\right.\tag{2}\]
\emph{zwei Funktionen mit rationalen Koeffizienten \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\beta_m\), so hat das Produkt}:
\[\varphi(x)\cdot\psi(x)=x^{m+n}+\gamma_1x^{m+n-1}+\gamma_2x^{m+n-2}+\cdots+\gamma_{m+n}\]
\emph{nur dann durchweg ganzzahlige Koeffizienten \(\gamma_1\), \(\gamma_2\), \(\cdots\), \(\gamma_{m+n}\), wenn auch die \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\beta_m\) durchweg ganze Zahlen sind.} Man denke nämlich die rationalen Brüche \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\beta_m\) auf ihre kleinste Benennung gebracht und bezeichne den Hauptnenner der \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) durch \(a\), den der \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_m\) durch \(b\). Dann sind \(f(x)=a\varphi(x)\) und \(g(x)=b\psi(x)\) primitive Funktionen, und also ist auch das Produkt \(f(x)\cdot g(x)=ab\varphi(x)\psi(x)\) primitiv. Sind nun die \(\gamma_1\), \(\gamma_2\), \(\cdots\), \(\gamma_{m+n}\) durchweg ganzzahlig, so geht \(a\cdot b\) im Teiler \(1\) dieses Produktes auf, so daß \(a=1\) und \(b=1\) gilt. Dies heißt aber, daß auch die \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\beta_m\) durchweg ganzzahlig sind.

Die vorstehenden Betrachtungen sind auf Funktionen von mehreren Variablen übertragbar. Wir denken eine Funktion \Go{or-eq-21-3}{(3)} \Go{or-f-FR1-5}{S. 5} dieser Art insoweit geordnet, daß die Glieder mit derselben Kombination \(\lambda\), \(\mu\), \(\nu\), \(\cdots\) stets zusammengefaßt sind. Sind die Koeffizienten \(a_{\lambda,\mu,\nu,\cdots}\) durchweg ganze Zahlen, so wird ihr größter gemeinsamer Teiler wieder als \emph{Teiler der Funktion} bezeichnet. Wir schließen den Fall des Teilers \(1\) nicht aus und nennen die Funktion in diesem Falle wieder \emph{primitiv}, anderenfalls \emph{imprimitiv}. Ist das Produkt zweier primitiver Funktionen selbst wieder primitiv, so folgert man wie oben daraus leicht den etwas allgemeineren Satz: \emph{Auch bei Multiplikation zweier ganzer Funktionen \(f(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\), \(g(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\) mehrerer Variablen ist der Teiler des Produktes gleich dem Produkte der Teiler der Faktoren.}

Der Beweis wird durch den Schluß der vollständigen Induktion geführt. Die Angaben mögen für Funktionen von \(k\) Variablen zutreffen; dann lassen sie sich auch für zwei Funktionen \(f\) und \(g\) von \((k+1)\) Variablen beweisen. Wir ordnen diese Funktionen nach abfallenden Potenzen von \(x\):
\[\begin{aligned}f(x,y,z,\cdots)&=a_0x^{n}+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n,\\ g(x,y,z,\cdots)&=b_0x^{m}+b_1x^{m-1}+b_2x^{m-2}+\cdots+b_m,\end{aligned}\] \NFolio{FR1}{7}wo also jetzt die \(a_0\), \(a_1\), \(\cdots\), \(b_m\) Funktionen von \(k\) Variablen \(y\), \(z\), \(\cdots\) sind, für die der Satz bereits gilt. Das Produkt \(f\cdot g\) ordnen wir entsprechend, so daß für dessen Koeffizienten die obige Regel \Go{or-eq-24-1}{(1)} zutrifft. Die weitere Schlußweise vollzieht sich genau wie vorhin; nur tritt an Stelle der Teilbarkeit bzw. Nichtteilbarkeit von Zahlen durch eine Primzahl \(p\) in leicht verständlicher Weise diejenige von Funktionen. Es werden in \Go{or-eq-24-1}{(1)} zwar alle Produkte \(a_{r-1}b_{s+1}\), \(a_{r-2}b_{s+2}\), \(\cdots\), \(a_{r+1}b_{s-1}\), \(\cdots\) durch \(p\) teilbar sein, aber der Teiler von \(a_rb_s\) enthält der Annahme gemäß den Primfaktor \(p\) nicht.

Die Möglichkeit der Erweiterung des letzten Satzes auf Produkte einer endlichen Anzahl von Funktionen \(f(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\), \(g(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\), \(h(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\), \(\cdots\) mit ganzzahligen Koeffizienten ist unmittelbar einleuchtend. Als besondere Folgerung sei noch genannt: \emph{Das Produkt einer Anzahl von ganzen Funktionen \(f(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\), \(g(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\), \(\cdots\) mit ganzzahligen Koeffizienten ist nur dann gleich \(0\), wenn einer der Faktoren gleich \(0\) ist}\Fn{Es sei daran erinnert, daß die „Gleichheit“ der Funktionen die Bedeutung ihrer „Identität“ hat.}. Ist nämlich das Produkt gleich \(0\), so ist es durch jede Primzahl \(p\) teilbar, was jedoch nach unserem Satze nicht möglich ist, wenn keiner der Faktoren gleich \(0\) ist.

\Head{\SecKey{1.1-s3}\HeadMark{1.1-h31}{§ 3. Division ganzer Funktionen durcheinander}§ 3. Division ganzer Funktionen durcheinander.}
Wir kehren zu ganzen Funktionen einer Variablen mit beliebigen komplexen Koeffizienten zurück und legen zwei Funktionen:
\[\EqKey{or-eq-32-1}\left\{\begin{aligned}f(x)&=a_0x^{m}+a_1x^{m-1}+a_2x^{m-2}+\cdots+a_m,\\ \varphi(x)&=b_0x^{n}+b_1x^{n-1}+b_2x^{n-2}+\cdots+b_n\end{aligned}\right.\tag{1}\]
vor, von denen die erste durch die zweite dividiert werden soll. Ist der Grad \(m\) des Dividenden \(f(x)\) nicht kleiner als der Grad \(n\) des Divisors \(\varphi(x)\), so lehrt die Elementarmathematik ein der Division dekadischer Zahlen nachgebildetes Verfahren. Es führt zu einem Quotienten \(g(x)\) und einem Divisionsreste \(h(x)\), wobei sich das Ergebnis in die Gestalt kleidet:
\[\EqKey{or-eq-32-2}\frac{f(x)}{\varphi(x)}=g(x)+\frac{h(x)}{\varphi(x)},\quad f(x)=g(x)\cdot\varphi(x)+h(x).\tag{2}\]
Der Quotient \(g(x)\) ist eine ganze Funktion \((m-n)^{\text{ten}}\) Grades:
\[\EqKey{or-eq-32-3}\left\{\begin{aligned}g(x)=\frac{a_0}{b_0}x^{m-n}&+\frac{a_1b_0-a_0b_1}{b_0^{2}}x^{m-n-1}\\&+\frac{a_2b_0^{2}-a_1b_0b_1+a_0(b_1^{2}-b_0b_2)}{b_0^{3}}x^{m-n-2}+\cdots,\end{aligned}\right.\tag{3}\]
und der Rest \(h(x)\) ist eine ganze Funktion, deren Grad \(< n\) ist.

Die Koeffizienten von \(g(x)\) und \(h(x)\) ergeben sich mittels rationaler Rechnungen aus den Koeffizienten der Funktionen \Go{or-eq-32-1}{(1)}. In den Nennern der betreffenden Ausdrücke treten nur Potenzen von \(b_0\) auf, und zwar im Höchstfalle bis zum Exponenten \((m-n+1)\). Jedoch erniedrigt sich \NFolio{FR1}{8}dieser höchste Exponent um soviel Einheiten, als Glieder in \Go{or-eq-32-3}{(3)} durch Verschwinden der Koeffizienten ausfallen. Ist \(b_0=1\), so berechnen sich die Koeffizienten von \(g(x)\) und \(h(x)\) allein durch Addition, Subtraktion und Multiplikation aus den Koeffizienten der Funktionen \Go{or-eq-32-1}{(1)}.

Dividiert man z. B. die ganze Funktion dritten Grades:
\[f(x)=a_0x^{3}+a_1x^{2}+a_2x+a_3\tag{4}\]
durch ihre Ableitung:
\[f'(x)=3a_0x^{2}+2a_1x+a_2,\tag{5}\]
so ergibt sich für den Quotienten und den Rest:
\[\EqKey{or-eq-34-6}g(x)=\frac{1}{3}x+\frac{a_1}{9a_0},\quad h(x)=\frac{6a_0a_2-2a_1^{2}}{9a_0}x+\frac{9a_0a_3-a_1a_2}{9a_0}.\tag{6}\]

\Head{\SecKey{1.1-s4}\HeadMark{1.1-h35}{§ 4. Division durch eine lineare Funktion}§ 4. Division durch eine lineare Funktion.}
Die in \Go{or-eq-17-1}{(1)}, \Go{or-f-FR1-4}{S. 4}, gegebene Funktion \(f(x)\) möge jetzt durch die Funktion ersten Grades oder \emph{lineare Funktion} \((x-\alpha)\) dividiert werden. Der Quotient \(g(x)\) ist vom \((n-1)^{\text{ten}}\) Grade und der Rest \(h(x)\) vom Grade \(0\), d. h. er ist eine von \(x\) unabhängige Größe \(c\). Wir haben also:
\[\EqKey{or-eq-36-1}f(x)=(x-\alpha)g(x)+c.\tag{1}\]
Benutzen wir für \(g(x)\) die Bezeichnung:
\[g(x)=b_0x^{n-1}+b_1x^{n-2}+b_2x^{n-3}+\cdots+b_{n-1},\tag{2}\]
so läßt sich die Gleichung \Go{or-eq-36-1}{(1)} unter Entwicklung der rechten Seite so schreiben:
\[\begin{aligned}f(x)=b_0x^{n}+(b_1-\alpha b_0)x^{n-1}&+(b_2-\alpha b_1)x^{n-2}+(b_3-\alpha b_2)x^{n-3}+\cdots\\&\cdots+(b_{n-1}-\alpha b_{n-2})x+(c-\alpha b_{n-1}).\end{aligned}\]
Der Vergleich mit dem Ausdruck \Go{or-eq-17-1}{(1)}, \Go{or-f-FR1-4}{S. 4}, von \(f(x)\) ergibt:
\[\EqKey{or-eq-36-3}\begin{gathered}b_0=a_0,\quad b_1-\alpha b_0=a_1,\quad b_2-\alpha b_1=a_2,\quad \cdots,\\ b_{n-1}-\alpha b_{n-2}=a_{n-1},\quad c-\alpha b_{n-1}=a_n,\end{gathered}\tag{3}\]
woraus sich für die Koeffizienten von \(g(x)\) und für den Rest \(c\) die Darstellungen ergeben:
\[\EqKey{or-eq-36-4}\left\{\begin{aligned}b_0&=a_0,\quad b_1=a_0\alpha+a_1,\quad b_2=a_0\alpha^{2}+a_1\alpha+a_2,\quad \cdots,\\ b_{n-1}&=a_0\alpha^{n-1}+a_1\alpha^{n-2}+a_2\alpha^{n-3}+\cdots+a_{n-1},\\ c&=a_0\alpha^{n}+a_1\alpha^{n-1}+a_2\alpha^{n-2}+\cdots+a_{n-1}\alpha+a_n=f(\alpha).\end{aligned}\right.\tag{4}\]
Insbesondere ist also \(c\) der Wert der Funktion \(f(x)\) für \(x=\alpha\), so daß wir aus \Go{or-eq-36-1}{(1)} die Folgerung ziehen:
\[\EqKey{or-eq-36-5}\frac{f(x)-f(\alpha)}{x-\alpha}=g(x).\tag{5}\]

\NFolio{FR1}{9}Es sei jetzt speziell \(a_0=1\). Wir erklären im Anschluß an die rechten Seiten der \(n\) ersten Gleichungen \Go{or-eq-36-4}{(4)} die \(n\) später zu benutzenden Funktionen:
\[\EqKey{or-eq-37-6}\left\{\begin{aligned}f_0(x)&=1,\quad f_1(x)=x+a_1,\quad f_2(x)=x^{2}+a_1x+a_2,\\ f_3(x)&=x^{3}+a_1x^{2}+a_2x+a_3,\quad \cdots,\\ f_{n-1}(x)&=x^{n-1}+a_1x^{n-2}+a_2x^{n-3}+\cdots+a_{n-1},\end{aligned}\right.\tag{6}\]
für die entsprechend den Gleichungen \Go{or-eq-36-3}{(3)} die Rekursionsformel gilt:
\[f_{\nu}(x)-xf_{\nu-1}(x)=a_{\nu},\quad \nu=1,2,\cdots,n-1.\tag{7}\]
Löst man die Gleichungen \Go{or-eq-37-6}{(6)} nach den rechts auftretenden Potenzen \(x^{0}=1\), \(x\), \(x^{2}\), \(\cdots\), \(x^{n-1}\) von \(x\), so ergeben sich für diese Potenzen die Ausdrücke:
\[\EqKey{or-eq-37-8}\left\{\begin{aligned}1&=f_0,\quad x=f_1-a_1f_0,\quad x^{2}=f_2-a_1f_1+(a_1^{2}-a_2)f_0,\\ x^{3}&=f_3-a_1f_2+(a_1^{2}-a_2)f_1+(2a_1a_2-a_1^{3}-a_3)f_0,\quad \cdots,\end{aligned}\right.\tag{8}\]
die in den \(f_0(x)\), \(f_1(x)\), \(\cdots\), \(f_{n-1}(x)\) linear und homogen gebaut sind mit Koeffizienten, die sich durch Addition, Subtraktion und Multiplikation aus den \(a_1\), \(a_2\), \(\cdots\), \(a_{n-1}\) berechnen. Der Kürze halber sind in \Go{or-eq-37-8}{(8)} die Argumente \(x\) der Funktionen \(f_{\nu}(x)\) fortgelassen. Zufolge \Go{or-eq-37-8}{(8)} kann man jede ganze Funktion höchstens \((n-1)^{\text{ten}}\) Grades \(h(x)\) in der Gestalt:
\[\EqKey{or-eq-37-9}h(x)=\beta_0f_0(x)+\beta_1f_1(x)+\cdots+\beta_{n-1}f_{n-1}(x)\tag{9}\]
darstellen, wo die \(\beta\) linear in den Koeffizienten von \(h(x)\) und durch Addition, Subtraktion und Multiplikation aus den \(a\) berechenbar sind.

Wir schließen noch ein paar Bemerkungen über \emph{gebrochene rationale Funktionen} oder \emph{rationale Funktionen} schlechthin an. Eine solche Funktion \(R(x)\) ist stets als Quotient zweier ganzer Funktionen \(F(x)\) und \(f(x)\) darstellbar. Für die im Nenner stehende Funktion \(f(x)\) halten wir an der Darstellung \Go{or-eq-17-1}{(1)}, \Go{or-f-FR1-4}{S. 4}, fest und dürfen ohne Beschränkung der Allgemeinheit \(a_0=1\) setzen. Ist der Grad \(m\) des Zählers \(F(x)\) der Funktion \(R(x)\) kleiner als der Grad \(n\) des Nenners \(f(x)\), so heißt \(R(x)\) \emph{echt gebrochen}, anderenfalls \emph{unecht gebrochen}. Auf eine unecht gebrochene Funktion \(R(x)\) können wir das Divisionsverfahren von \Go{or-1.1-s3}{§ 3} anwenden, das zu einer Darstellung:
\[R(x)=\frac{F(x)}{f(x)}=g(x)+\frac{h(x)}{f(x)}\tag{10}\]
führt, wo der Quotient \(g(x)\) eine ganze Funktion des Grades \((m-n)\) und der Divisionsrest \(h(x)\) eine ganze Funktion höchstens \((n-1)^{\text{ten}}\) Grades ist. \emph{Eine unecht gebrochene Funktion \(R(x)\) ist demnach stets als Summe einer ganzen Funktion und einer echt gebrochenen Funktion darstellbar.}

Wenden wir auf die Funktion \(h(x)\) die Darstellung \Go{or-eq-37-9}{(9)} an, so ergibt sich für \(F(x)\) die Gleichung:
\[F(x)=g(x)f(x)+\beta_0f_0(x)+\beta_1f_1(x)+\cdots+\beta_{n-1}f_{n-1}(x).\tag{11}\]
Man erkennt in dieser Gleichung die Verallgemeinerung der Gleichung \Go{or-eq-37-9}{(9)} auf Funktionen \(F(x)\) beliebigen Grades.

\NFolio{FR1}{10}\Head{\SecKey{1.1-s5}\HeadMark{1.1-h40}{§ 5. Teilbarkeit der ganzen Funktionen}§ 5. Teilbarkeit der ganzen Funktionen.}
Wir kehren zu den Funktionen \Go{or-eq-32-1}{(1)}, \Go{or-f-FR1-7}{S. 7}, und zur Gleichung \Go{or-eq-32-2}{(2)} daselbst zurück. Die Restfunktion \(h(x)\) ist höchstens vom Grade \((n-1)\), sie kann aber auch jeden niedrigeren Grad haben oder die identisch verschwindende Funktion sein (vgl. \Go{or-f-FR1-4}{S. 4}). Trifft der letzte Fall zu, so heißt \(f(x)\) \emph{durch \(\varphi(x)\) teilbar} und \(\varphi(x)\) heißt \emph{ein Teiler von \(f(x)\)}. So ist nach \Go{or-f-FR1-8}{S. 8} die Funktion \(f(x)\) durch \((x-\alpha)\) teilbar, falls \(f(\alpha)=0\) gilt. Es ist z. B. die Funktion \((x^{m}-1)\) durch \((x-1)\) teilbar; in der Tat gilt die Gleichung:
\[\frac{x^{m}-1}{x-1}=x^{m-1}+x^{m-2}+\cdots+x+1.\tag{1}\]

Für die Teilbarkeit der ganzen Funktionen gelten ähnliche Sätze wie für die Teilbarkeit der natürlichen Zahlen. Wir nennen insbesondere die leicht beweisbaren Sätze: \emph{Ist \(f(x)\) durch \(\varphi(x)\) teilbar, \(\varphi(x)\) aber durch \(\psi(x)\), so ist auch \(f(x)\) durch \(\psi(x)\) teilbar. Ist \(f(x)\) durch \(\varphi(x)\) teilbar, und ist \(F(x)\) irgend eine ganze Funktion, so ist auch \(F(x)\cdot f(x)\) durch \(\varphi(x)\) teilbar. Ist jede der Funktionen \(f_1(x)\), \(f_2(x)\) durch \(\varphi(x)\) teilbar, so gilt dasselbe von \(f_1(x)\pm f_2(x)\). Ist jede der Funktionen \(f_1(x)\), \(f_2(x)\), \(\cdots\) durch \(\varphi(x)\) teilbar, und sind \(F_1(x)\), \(F_2(x)\), \(\cdots\) irgendwelche Funktionen, so ist \(\varphi(x)\) auch Teiler von:}
\[F_1(x)\cdot f_1(x)+F_2(x)\cdot f_2(x)+\cdots.\tag{2}\]
Der vierte Satz folgt durch Induktion aus dem zweiten und dritten, die er zugleich als Spezialfälle umfaßt.

Ferner gilt der Satz: \emph{Jede Funktion \(f(x)\) ist durch sich selbst, sowie auch durch jede Funktion nullten Grades, d. h. durch jede von \(0\) verschiedene Konstante teilbar.}

Endlich merken wir noch den Satz an: \emph{Hat eine Funktion \(f(x)\) einen Teiler gleichen Grades \(\varphi(x)\), so sind \(f(x)\) und \(\varphi(x)\) bis auf einen von \(0\) verschiedenen konstanten Faktor identisch.} Der Quotient \(g(x)\) von \(f(x)\) und \(\varphi(x)\) ist nämlich in diesem Falle eine Funktion nullten Grades, d. h. eine von \(0\) verschiedene Konstante.

\Head{\SecKey{1.1-s6}\HeadMark{1.1-h45}{§ 6. Der größte gemeinsame Teiler zweier Funktionen f(x) und φ(x)}§ 6. Der größte gemeinsame Teiler zweier Funktionen \(f(x)\) und \(\varphi(x)\).}
Es seien wieder \(f(x)\) und \(\varphi(x)\) zwei ganze Funktionen, deren Grade \(m\) und \(n\) weiterhin \(>0\) und übrigens irgendwelche seien. Mittels beliebiger ganzer Funktionen \(F(x)\) und \(\Phi(x)\) bilden wir den Ausdruck:
\[\EqKey{or-eq-46-1}F(x)f(x)+\Phi(x)\varphi(x).\tag{1}\]
Alle auf diese Weise aus den vorgegebenen Funktionen \(f(x)\) und \(\varphi(x)\) herstellbaren ganzen Funktionen fassen wir zu einem Funktionssystem zusammen, das wir mit \(\mathfrak{F}\) bezeichnen. Dem System \(\mathfrak{F}\) kommen folgende Eigenschaften zu:

1. \emph{Irgend zwei Funktionen von \(\mathfrak{F}\) geben addiert oder subtrahiert wieder eine Funktion von \(\mathfrak{F}\).}

\NFolio{FR1}{11}2. \emph{Das Produkt einer beliebigen ganzen Funktion und irgend einer Funktion von \(\mathfrak{F}\) liefert stets wieder eine Funktion von \(\mathfrak{F}\).}

In \(\mathfrak{F}\) tritt die identisch verschwindende Funktion auf, nämlich z. B. für \(F(x)=\varphi(x)\), \(\Phi(x)=-f(x)\). Auch die Funktionen \(f(x)\) und \(\varphi(x)\) der Grade \(m\) und \(n\) treten auf. Bezeichnen wir mit \(\nu\) den „Minimalgrad“, der bei den nicht identisch verschwindenden Funktionen von \(\mathfrak{F}\) auftritt, so ist also jedenfalls \(\nu\leqq m\) und \(\nu\leqq n\). Eine Funktion des Minimalgrades \(\nu\) dürfen wir in der Gestalt:
\[\EqKey{or-eq-49-2}\chi(x)=x^{\nu}+c_1x^{\nu-1}+c_2x^{\nu-2}+\cdots+c_{\nu}\tag{2}\]
annehmen; denn wir können jede solche Funktion noch mit dem reziproken Werte ihres höchsten Koeffizienten multiplizieren, ohne daß sie aufhört, dem Systeme \(\mathfrak{F}\) anzugehören. Es gilt der Satz: \emph{Die Funktion \Go{or-eq-49-2}{(2)} des Minimalgrades \(\nu\) ist durch die beiden vorgegebenen Funktionen \(f(x)\) und \(\varphi(x)\) eindeutig bestimmt.} Ist nämlich, falls \(\nu>0\) gilt, \(x^{\nu}+c_1'x^{\nu-1}+\cdots+c_{\nu}'\) irgend eine in \(\mathfrak{F}\) enthaltene Funktion des Grades \(\nu\), so gehört zufolge der Eigenschaft 1 des Systems \(\mathfrak{F}\) auch die Differenz:
\[(c_1'-c_1)x^{\nu-1}+(c_2'-c_2)x^{\nu-2}+\cdots+(c_{\nu}'-c_{\nu})\]
dieser Funktion und der Funktion \Go{or-eq-49-2}{(2)} dem System \(\mathfrak{F}\) an. Da diese Differenz aber den Minimalgrad \(\nu\) nicht mehr erreicht, so ist sie die identisch verschwindende Funktion, d. h. es ist \(x^{\nu}+c_1'x^{\nu-1}+\cdots+c_{\nu}'\) gleich \(\chi(x)\). Für \(\nu=0\) aber ist der aufgestellte Satz selbstverständlich.

Weiter gilt der Satz: \emph{Die Funktion \(\chi(x)\) ist ein gemeinsamer Teiler der Funktionen \(f(x)\) und \(\varphi(x)\).} Für \(\nu=0\) ist dies wieder selbstverständlich. Ist aber \(\nu>0\), so dividiere man \(f(x)\) durch \(\chi(x)\), was wegen \(\nu\leqq m\) möglich ist und zu einer Gleichung:
\[f(x)=g(x)\chi(x)+h(x),\quad h(x)=f(x)-g(x)\chi(x)\]
führt. Der Divisionsrest \(h(x)\) ist infolge der letzten Gleichung im System \(\mathfrak{F}\) enthalten. Da \(h(x)\) aber den Minimalgrad \(\nu\) nicht mehr erreicht, so ist diese Funktion gleich \(0\), d. h. \(f(x)\) hat tatsächlich den Teiler \(\chi(x)\). Ebenso beweist man, daß \(\varphi(x)\) durch \(\chi(x)\) teilbar ist.

Jeder gemeinsame Teiler von \(f(x)\) und \(\varphi(x)\) ist nach einem in \Go{or-1.1-s5}{§ 5} aufgestellten Satze zugleich Teiler jeder Funktion von \(\mathfrak{F}\), also auch der Funktion \(\chi(x)\). Ein gemeinsamer Teiler von \(f(x)\) und \(\varphi(x)\) hat also entweder einen Grad \(<\nu\), oder er ist (nach dem letzten Satze in \Go{or-1.1-s5}{§ 5}) bis auf einen konstanten Faktor gleich \(\chi(x)\). Dieserhalb heißt die Funktion \(\chi(x)\) \emph{der größte gemeinsame Teiler} der beiden Funktionen \(f(x)\) und \(\varphi(x)\).

Wir lassen nun folgende Präzision der Sprechweise eintreten: \emph{Wir sprechen hinfort nur dann noch von einem größten gemeinsamen Teiler der Funktionen \(f(x)\) und \(\varphi(x)\), wenn der Fall \(\nu>0\) vorliegt, während im Falle \(\nu=0\) die Funktionen \(f(x)\) und \(\varphi(x)\) „teilerfremd“ oder „relativ prim“ heißen sollen.} Es ergeben sich dann die folgenden Sätze: \emph{Sind die Funktionen \(f(x)\) und \(\varphi(x)\) teilerfremd, so lassen sich zwei ganze Funktionen \(F(x)\) und \(\Phi(x)\) so wählen, daß die Gleichung besteht:}
\[\EqKey{or-eq-52-3}F(x)f(x)+\Phi(x)\varphi(x)=1.\tag{3}\] \NFolio{FR1}{12}\emph{Haben aber die Funktionen \(f(x)\) und \(\varphi(x)\) den größten gemeinsamen Teiler \(\chi(x)\), so kann man die ganzen Funktionen \(F(x)\) und \(\Phi(x)\) derart bestimmen, daß die Gleichung gilt:}
\[\EqKey{or-eq-52-4}F(x)f(x)+\Phi(x)\varphi(x)=\chi(x).\tag{4}\]

Aus dem ersten dieser beiden Sätze kann man eine wichtige Folgerung ziehen: \emph{Ist das Produkt \(G(x)\varphi(x)\) der ganzen Funktionen \(G(x)\) und \(\varphi(x)\) durch \(f(x)\) teilbar, und sind \(\varphi(x)\) und \(f(x)\) teilerfremd, so hat \(G(x)\) den Teiler \(f(x)\).} Bildet man nämlich für \(f(x)\) und \(\varphi(x)\) eine Gleichung \Go{or-eq-52-3}{(3)}, so folgt durch Multiplikation mit \(G(x)\):
\[\EqKey{or-eq-53-5}G(x)=G(x)F(x)\cdot f(x)+G(x)\varphi(x)\cdot\Phi(x).\tag{5}\]
Da nun \(f(x)\) und \(G(x)\varphi(x)\) den Teiler \(f(x)\) haben, so ist \(f(x)\) nach den Sätzen von \Go{or-1.1-s5}{§ 5} auch Teiler des in \Go{or-eq-53-5}{(5)} rechts stehenden Ausdrucks, d. h. Teiler von \(G(x)\).

Weiter gelten die Sätze: \emph{Das Bestehen einer Gleichung \Go{or-eq-52-3}{(3)} ist charakteristisch für zwei teilerfremde Funktionen \(f(x)\) und \(\varphi(x)\). Haben aber \(f(x)\) und \(\varphi(x)\) den größten gemeinsamen Teiler \(\chi(x)\), und setzen wir entsprechend \(f(x)=\chi(x)\cdot f_1(x)\), \(\varphi(x)=\chi(x)\cdot\varphi_1(x)\), so sind \(f_1(x)\) und \(\varphi_1(x)\) teilerfremd.} Der erste Satz ergibt sich aus \Go{or-1.1-s5}{§ 5}, insofern ein gemeinsamer Teiler von \(f(x)\) und \(\varphi(x)\) die „Funktion“ \(1\) teilen müßte. Der zweite Satz ergibt sich aus dem ersten, wenn wir in \Go{or-eq-52-4}{(4)} die eben mit \(f_1(x)\) und \(\varphi_1(x)\) bezeichneten Funktionen einführen.

Die beiden Funktionen \(F(x)\) und \(\Phi(x)\) in \Go{or-eq-52-3}{(3)} und ebenso in \Go{or-eq-52-4}{(4)} sind nicht eindeutig bestimmt. Ein erstes Paar \(F(x)\), \(\Phi(x)\) kann man offenbar durch das Paar:
\[\EqKey{or-eq-55-6}F_1(x)=F(x)+H(x)\varphi(x),\quad \Phi_1(x)=\Phi(x)-H(x)f(x)\tag{6}\]
ersetzen, unter \(H(x)\) eine beliebig wählbare ganze Funktion verstanden. Ist der Grad \(M\) von \(\Phi(x)\) nicht kleiner als der Grad \(m\) von \(f(x)\), so wählen wir, wenn die Anfangsglieder von \(\Phi(x)\) und \(f(x)\) bzw. \(A_0x^{M}\) und \(a_0x^{m}\) sind, insbesondere \(H(x)=\frac{A_0}{a_0}x^{M-m}\). Der Grad der Funktion \(\Phi_1(x)\) ist dann sicher wenigstens um eine Einheit kleiner als der von \(\Phi(x)\). Durch wiederholte Anwendung dieses Verfahrens kann man den Grad der zweiten Funktion unter \(m\) herabmindern. Es besteht nun folgender Satz: \emph{Sowohl im Falle der Gleichung \Go{or-eq-52-3}{(3)} als auch bei der Gleichung \Go{or-eq-52-4}{(4)} existiert ein Paar von Funktionen \(F(x)\), \(\Phi(x)\), deren Grade \(<n\) bzw. \(<m\) sind, und das im Falle der Gleichung \Go{or-eq-52-3}{(3)} eindeutig bestimmt ist.} Hat man durch das eingeleitete Verfahren eine Funktion \(\Phi(x)\) höchstens vom Grade \((m-1)\) erreicht, so folgt aus:
\[F(x)f(x)=1-\Phi(x)\varphi(x)\text{ bzw. }=\chi(x)-\Phi(x)\varphi(x),\]
daß der Grad von \(F(x)\) höchstens \((n-1)\) ist; denn der Grad von \(\Phi(x)\varphi(x)\) ist \(\leqq m+n-1\), und diese Ungleichung gilt auch für den Grad von \(1\) und den von \(\chi(x)\). Sollte aber im Falle der Gleichung \Go{or-eq-52-3}{(3)} noch ein zweites Paar von Funktionen \(F_1(x)\) und \(\Phi_1(x)\) existieren, deren Grade gleichfalls \NFolio{FR1}{13}\(<n\) bzw. \(<m\) sind, so findet man durch Subtraktion der entsprechenden Gleichungen \Go{or-eq-52-3}{(3)}:
\[[F_1(x)-F(x)]\cdot f(x)=[\Phi(x)-\Phi_1(x)]\cdot\varphi(x).\]
Das hier links stehende Produkt besitzt demnach den Teiler \(\varphi(x)\). Da aber \(f(x)\) teilerfremd zu \(\varphi(x)\) ist, so hat nach einem vorhin aufgestellten Satze \([F_1(x)-F(x)]\) den Teiler \(\varphi(x)\). Indessen ist der Grad \(n\) von \(\varphi(x)\) größer als der Grad von \([F_1(x)-F(x)]\); also ist \([F_1(x)-F(x)]\) die identisch verschwindende Funktion, d. h. es ist \(F_1(x)=F(x)\) und damit auch \(\Phi_1(x)=\Phi(x)\).

Im Falle zweier teilerfremden Funktionen \(f(x)\), \(\varphi(x)\) gehen wir nochmals zurück auf die Gleichung \Go{or-eq-53-5}{(5)} für eine beliebige ganze Funktion \(G(x)\). Schreiben wir hier für die Produkte \(G(x)F(x)\) und \(G(x)\Phi(x)\) abkürzend selbst wieder \(F(x)\) und \(\Phi(x)\), so folgt:
\[\EqKey{or-eq-56-7}G(x)=F(x)f(x)+\Phi(x)\varphi(x).\tag{7}\]
Die Funktionen \(F(x)\) und \(\Phi(x)\) können hier wieder durch irgend zwei durch \Go{or-eq-55-6}{(6)} gegebene Funktionen \(F_1(x)\) und \(\Phi_1(x)\) ersetzt werden. Man kann demnach auch wieder ein Paar von Funktionen \(F(x)\) und \(\Phi(x)\) erreichen, von denen die zweite \(\Phi(x)\) einen Grad \(<m\) hat. Auch gelingt es, ähnlich wie oben, zu zeigen, daß dieses Paar \(F(x)\), \(\Phi(x)\) eindeutig bestimmt ist: \emph{Sind \(f(x)\) und \(\varphi(x)\) teilerfremde Funktionen, so kann man jede ganze Funktion \(G(x)\) auf eine und nur eine Art in der Gestalt \Go{or-eq-56-7}{(7)} mittels zweier ganzer Funktionen \(F(x)\) und \(\Phi(x)\) darstellen, von denen die zweite den Grad \(m\) von \(f(x)\) nicht erreicht.}

\Head{\SecKey{1.1-s7}\HeadMark{1.1-h57}{§ 7. Berechnung des größten gemeinsamen Teilers zweier Funktionen}§ 7. Berechnung des größten gemeinsamen Teilers zweier Funktionen.}
Zur Berechnung des größten gemeinsamen Teilers \(\chi_{v}\Sic{2}(x)\) zweier gegebener Funktionen führt ein Verfahren fortgesetzter Divisionen, das man als den \emph{Algorithmus des größten gemeinsamen Teilers} bezeichnet. Das Verfahren besteht darin, daß der Divisor und der Rest der einzelnen Division den Dividenden bzw. den Divisor der folgenden liefert. Stehen die Grade \(m\) und \(n\) von \(f(x)\) und \(\varphi(x)\) in der Beziehung \(m\geqq n\), so teile man zuerst \(f(x)\) durch \(\varphi(x)\)\Fn{Andernfalls beginnt man mit der Division von \(\varphi(x)\) durch \(f(x)\).}. Man gelangt zu einer Kette von Formeln der folgenden Gestalt:
\[\EqKey{or-eq-58-1}\left\{\begin{aligned}f(x)&=g(x)\varphi(x)+\varphi_1(x),\\ \varphi(x)&=g_1(x)\varphi_1(x)+\varphi_2(x),\\ \varphi_1(x)&=g_2(x)\varphi_2(x)+\varphi_3(x),\\ \hdotsfor{2}\end{aligned}\right.\tag{1}\]
Der Grad von \(\varphi_1(x)\) ist mindestens um eine Einheit kleiner als der Grad \(n\) von \(\varphi(x)\), und dasselbe gilt von je zwei aufeinander folgenden unter den Funktionen \(\varphi_1(x)\), \(\varphi_2(x)\), \(\varphi_3(x)\), \(\cdots\). Das Verfahren kommt zum Abschluß, falls ein Rest vorliegt, der vom nullten Grade, d. h. eine von \(0\) verschiedene \NFolio{FR1}{14}Konstante, oder die identisch verschwindende Funktion ist, was spätestens nach \(n\) Divisionen erreicht wird.

Man stellt nun sofort fest, daß alle Funktionen \(\varphi_1(x)\), \(\varphi_2(x)\), \(\varphi_3(x)\), \(\cdots\) dem in \Go{or-1.1-s6}{§ 6} mit \(\mathfrak{F}\) bezeichneten Funktionssystem angehören. \emph{Ist demnach der letzte Divisionsrest eine von \(0\) verschiedene Konstante, so liegt der Fall teilerfremder Funktionen \(f(x)\), \(\varphi(x)\) vor.} Ist aber der letzte Divisionsrest mit \(0\) identisch, oder geht die letzte Division auf, so bringen wir den Prozeß \Go{or-eq-58-1}{(1)} durch die Gleichungen:
\[\EqKey{or-eq-59-2}\left\{\begin{aligned}\hdotsfor{2}\\ \varphi_{\mu-2}(x)&=g_{\mu-1}(x)\varphi_{\mu-1}(x)+\varphi_{\mu}(x),\\ \varphi_{\mu-1}(x)&=g_{\mu}(x)\varphi_{\mu}(x)\end{aligned}\right.\tag{2}\]
zum Abschluß. Hier ist dann der vorletzte Divisionsrest \(\varphi_{\mu}(x)\), der eine Funktion eines von \(0\) verschiedenen Grades darstellt, zufolge der Gleichungen \Go{or-eq-59-2}{(2)} gemeinsamer Teiler von \(\varphi_{\mu-2}(x)\) und \(\varphi_{\mu-1}(x)\). Ist aber eine Funktion ein gemeinsamer Teiler zweier aufeinander folgender Funktionen \(\varphi_k(x)\) und \(\varphi_{k+1}(x)\), so ist er zufolge der \((k+1)^{\text{ten}}\) Gleichung \Go{or-eq-58-1}{(1)} auch Teiler von \(\varphi_{k-1}(x)\). Somit ist \(\varphi_{\mu}(x)\) zufolge \Go{or-eq-58-1}{(1)} auch Teiler von \(f(x)\) und \(\varphi(x)\). Jetzt sind also \(f(x)\) und \(\varphi(x)\) nicht relativ prim, sondern haben einen größten gemeinsamen Teiler \(\chi(x)\) eines Grades \(\nu>0\). Da \(\varphi_{\mu}(x)\) ein Teiler von \(\chi(x)\) ist, so ist der Grad von \(\varphi_{\mu}(x)\) sicher \(\leqq\nu\). Da andererseits \(\varphi_{\mu}(x)\) in \(\mathfrak{F}\) enthalten ist, so ist der Grad von \(\varphi_{\mu}(x)\) sicher \(\geqq\nu\). Somit hat auch \(\varphi_{\mu}(x)\) den Grad \(\nu\) und ist nach dem letzten Satze von \Go{or-1.1-s5}{§ 5} (\Go{or-f-FR1-10}{S. 10}) von \(\chi(x)\) nur um einen konstanten Faktor verschieden: \emph{Ist der letzte Divisionsrest die identisch verschwindende Funktion, so liefert der vorletzte Divisionsrest, mit dem reziproken Werte seines höchsten Koeffizienten multipliziert, den in \Go{or-1.1-s6}{§ 6} mit \(\chi(x)\) bezeichneten größten gemeinsamen Teiler der beiden vorgelegten Funktionen \(f(x)\) und \(\varphi(x)\).}

Die Koeffizienten aller im Formelsystem \Go{or-eq-58-1}{(1)} auftretenden Funktionen ergeben sich mittels \emph{rationaler} Rechnungen aus den Koeffizienten von \(f(x)\) und \(\varphi(x)\). Die Darstellungen der Funktionen \(\varphi_1(x)\), \(\varphi_2(x)\), \(\varphi_3(x)\), \(\ldots\) in der Gestalt \Go{or-eq-46-1}{(1)}, \Go{or-1.1-s6}{§ 6} (\Go{or-f-FR1-10}{S. 10}), als Funktionen des Systems \(\mathfrak{F}\) finden sich aus \Go{or-eq-58-1}{(1)} in folgender Gestalt:
\[\EqKey{or-xq-14-3}\left\{\begin{aligned}\varphi_1&=f-g\cdot\varphi,\\ \varphi_2&=-g_1\cdot f+(1+gg_1)\cdot\varphi,\\ \varphi_3&=(1+g_1g_2)\cdot f-(g+g_2+gg_1g_2)\cdot\varphi,\\ \varphi_4&=-(g_1+g_3+g_1g_2g_3)\cdot f+(1+gg_1+gg_3+g_2g_3+gg_1g_2g_3)\cdot\varphi\\ \hdotsfor{2}\end{aligned}\right.\tag{3}\]
Auch bei der in \Go{or-1.1-s6}{§ 6} vollzogenen Reduktion der Grade der Funktionen \(F(x)\) und \(\Phi(x)\) kommen nur rationale Rechnungen zur Durchführung. Wir gelangen zu dem Satze: \emph{Die Koeffizienten des gemeinsamen Teilers \(\chi(x)\) von \(f(x)\) und \(\varphi(x)\) sind rational in denen von \(f(x)\) und \(\varphi(x)\) aufgebaut; ebenso sind die Koeffizienten der Funktionen \(F(x)\) und \(\Phi(x)\) mit Graden \(<n\) und \(<m\), die in Gleichung \Go{or-eq-52-3}{(3)}, \Go{or-1.1-s6}{§ 6} (\Go{or-f-FR1-11}{S. 11}), für zwei teilerfremde} \NFolio{FR1}{15}\emph{Funktionen \(f(x)\) und \(\varphi(x)\) auftreten, rational aus den Koeffizienten von \(f(x)\) und \(\varphi(x)\) berechenbar.}

Bei der Darstellung \Go{or-eq-56-7}{(7)}, \Go{or-1.1-s6}{§ 6} (\Go{or-f-FR1-13}{S. 13}) einer beliebigen ganzen Funktion \(G(x)\) durch zwei teilerfremde Funktionen \(f(x)\) und \(\varphi(x)\) kommen auch noch die Koeffizienten von \(G(x)\) in Betracht. Hier gilt der folgende Satz: \emph{Stellen wir mittels zweier teilerfremder Funktionen \(f(x)\), \(\varphi(x)\) eine beliebige ganze Funktion \(G(x)\) in der Gestalt \Go{or-eq-56-7}{(7)}, \Go{or-1.1-s6}{§ 6} (\Go{or-f-FR1-13}{S. 13}) in der Weise dar, daß der Grad von \(\Phi(x)\) kleiner als der Grad \(m\) von \(f(x)\) ist, so sind die Koeffizienten von \(F(x)\) und \(\Phi(x)\) rational in denen von \(f(x)\), \(\varphi(x)\) und \(G(x)\) aufgebaut.}

\Head{\SecKey{1.1-s8}\HeadMark{1.1-h62}{§ 8. Resultante zweier Funktionen zweiten Grades und Diskriminante einer Funktion dritten Grades}§ 8. Resultante zweier Funktionen zweiten Grades und Diskriminante einer Funktion dritten Grades.}
Als Beispiel betrachten wir erstlich zwei Funktionen zweiten Grades:
\[\EqKey{or-eq-63-1}f(x)=a_0x^{2}+a_1x+a_2,\quad \varphi(x)=b_0x^{2}+b_1x+b_2.\tag{1}\]
Der erste Divisionsrest, mit \(-b_0\) multipliziert, ergibt:
\[\EqKey{or-eq-63-2}(a_0b_1-a_1b_0)x+(a_0b_2-a_2b_0).\tag{2}\]
Ist \(a_0b_1-a_1b_0=0\), so ist der Algorithmus bereits beendet. Gilt dann weiter \(a_0b_2-a_2b_0\neq 0\), so sind die Funktionen \Go{or-eq-63-1}{(1)} teilerfremd. Ist aber auch noch \(a_0b_2-a_2b_0=0\), so gilt:
\[a_0:a_1:a_2=b_0:b_1:b_2,\]
und die beiden Funktionen \Go{or-eq-63-1}{(1)} sind bis auf einen von \(0\) verschiedenen konstanten Faktor gleich (d. i. identisch).

Für \(a_0b_1-a_1b_0\neq 0\) kommt der Algorithmus beim zweiten Schritt zum Abschluß. Wir wollen zunächst eine Bedingung dafür aufstellen, daß der zweite Divisionsrest verschwindet und also \(f(x)\) und \(\varphi(x)\) die lineare Funktion \Go{or-eq-63-2}{(2)} als größten gemeinsamen Teiler haben\Fn{wenn auch noch nicht mit dem höchsten Koeffizienten \(1\) versehen.}. In diesem Falle ergibt sich, wenn wir \(x'=\frac{1}{x}\) als neue Variable einführen, aus \Go{or-eq-63-2}{(2)} für die beiden Funktionen \(a_2x'^{2}+a_1x'+a_0\), \(b_2x'^{2}+b_1x'+b_0\) auf Grund einer leichten Überlegung der größte gemeinsame Teiler:
\[\EqKey{or-eq-64-3}(a_0b_2-a_2b_0)x'+(a_0b_1-a_1b_0).\tag{3}\]
Rechnet man aber für die beiden neuen Funktionen zweiten Grades nach dem Algorithmus den größten gemeinsamen Teiler aus, so findet man entsprechend der Gleichung \Go{or-eq-63-2}{(2)} nach Zeichenwechsel:
\[(a_1b_2-a_2b_1)x'+(a_0b_2-a_2b_0).\]
Diese Funktion ist also bis auf einen von \(0\) verschiedenen konstanten Faktor mit der Funktion \Go{or-eq-64-3}{(3)} gleich, d. h. es gilt:
\[(a_0b_2-a_2b_0)^{2}+(a_1b_0-a_0b_1)(a_1b_2-a_2b_1)=0\tag{4}\]
oder in entwickelter Gestalt:
\[a_0^{2}b_2^{2}+a_2^{2}b_0^{2}-2a_0a_2b_0b_2-a_0a_1b_1b_2-a_1a_2b_0b_1+a_0a_2b_1^{2}+a_1^{2}b_0b_2=0.\tag{5}\] \NFolio{FR1}{16}Der auf der linken Seite dieser Gleichungen stehende Ausdruck wird die \emph{Resultante} der beiden Funktionen \Go{or-eq-63-1}{(1)} genannt. Bezeichnen wir sie mit \(R\), so zeigt eine leichte Rechnung bei Fortsetzung des Algorithmus als zweiten Divisionsrest:
\[\varphi_2=\frac{b_0}{(a_0b_1-a_1b_0)^{2}}\cdot R.\tag{6}\]
Nehmen wir noch hinzu, daß in dem bereits vorhin erledigten Falle \(a_0b_1-a_1b_0=0\) die Resultante \(R=(a_0b_2-a_2b_0)^{2}\) ist, so folgt: \emph{Ist die Resultante \(R\) der beiden Funktionen \Go{or-eq-63-1}{(1)} von \(0\) verschieden, so sind diese Funktionen teilerfremd; ist \(R=0\), so haben sie einen größten gemeinsamen Teiler ersten oder zweiten Grades.}

Als zweites Beispiel möge die schon am Ende von \Go{or-1.1-s3}{§ 3} (\Go{or-f-FR1-8}{S. 8}) betrachtete Funktion dritten Grades und ihre Ableitung dienen:
\[\EqKey{or-eq-65-7}f(x)=a_0x^{3}+a_1x^{2}+a_2x+a_3,\quad \varphi(x)=3a_0x^{2}+2a_1x+a_2.\tag{7}\]
Nach der Gleichung \Go{or-eq-34-6}{(6)} daselbst ist hier der erste Divisionsrest:
\[\EqKey{or-eq-65-8}\varphi_1(x)=\frac{6a_0a_2-2a_1^{2}}{9a_0}x+\frac{9a_0a_3-a_1a_2}{9a_0}.\tag{8}\]
Gilt jetzt \(3a_0a_2-a_1^{2}=0\), so ist der Algorithmus schon beendet. Die beiden Funktionen \Go{or-eq-65-7}{(7)} sind dann teilerfremd, wenn \(9a_0a_3-a_1a_2\neq 0\) ist; im Falle \(9a_0a_3-a_1a_2=0\) haben sie aber \(\varphi(x)\) selbst zum größten gemeinsamen Teiler.

Ist \(3a_0a_2-a_1^{2}\neq 0\), so haben wir weiter \(\varphi(x)\) durch die lineare Funktion
\[\varphi_1(x)=\frac{2(3a_0a_2-a_1^{2})}{9a_0}(x-\alpha),\quad \alpha=\frac{a_1a_2-9a_0a_3}{2(3a_0a_2-a_1^{2})}\]
zu teilen und erreichen damit den Abschluß des Algorithmus. Der Divisionsrest ist nach \Go{or-1.1-s4}{§ 4} (\Go{or-f-FR1-8}{S. 8}), abgesehen von einem von \(0\) verschiedenen konstanten Faktor, gleich \(\varphi(\alpha)\). Gilt \(\varphi(\alpha)\neq 0\), so sind die Funktionen \Go{or-eq-65-7}{(7)} teilerfremd; dagegen haben sie die Funktion \Go{or-eq-65-8}{(8)} zum größten gemeinsamen Teiler, wenn \(\varphi(\alpha)=0\) ist. Diese Gleichung ergibt, mit \(4(3a_0a_2-a_1^{2})^{2}\) multipliziert:
\[\begin{aligned}3a_0(a_1a_2-9a_0a_3)^{2}&+4a_1(a_1a_2-9a_0a_3)(3a_0a_2-a_1^{2})\\&+4a_2(3a_0a_2-a_1^{2})^{2}=0.\end{aligned}\]
Wie man sieht, ist sie auch in dem schon erledigten Falle des Verschwindens von \((3a_0a_2-a_1^{2})\) charakteristisch für das Auftreten eines größten gemeinsamen Teilers der Funktionen \Go{or-eq-65-7}{(7)}. Die letzte Gleichung läßt sich nach Entwicklung der linken Seite durch den von \(0\) verschiedenen gemeinsamen Faktor \(-9a_0\) aller Glieder heben und liefert hiernach:
\[a_1^{2}a_2^{2}+18a_0a_1a_2a_3-4a_0a_2^{3}-4a_1^{3}a_3-27a_0^{2}a_3^{2}=0.\tag{9}\]
Der hier links stehende Ausdruck in den Koeffizienten \(a\) heißt die \emph{Diskriminante} der Funktion dritten Grades \(f(x)\). Wir haben den Satz: \emph{Ist die Diskriminante der Funktion \(f(x)\) von \(0\) verschieden, so ist \(f(x)\) gegen} \NFolio{FR1}{17}\emph{ihre Ableitung \(\varphi(x)\) teilerfremd; verschwindet die Diskriminante, so haben \(f(x)\) und \(\varphi(x)=f'(x)\) entweder die lineare Funktion:}
\[2(3a_0a_2-a_1^{2})x+(9a_0a_3-a_1a_2)\tag{10}\]
\emph{als größten gemeinsamen Faktor, nämlich wenn \(3a_0a_2-a_1^{2}\neq 0\) ist, oder aber die Funktion \(\varphi(x)\) selbst, nämlich wenn \(3a_0a_2-a_1^{2}=0\) gilt.}

\Head{\SecKey{1.1-s9}\HeadMark{1.1-h67}{§ 9. Produkt von n linearen Funktionen und binomischer Lehrsatz}§ 9. Produkt von \(n\) linearen Funktionen und binomischer Lehrsatz.}
Das Produkt der \(n\) linearen Funktionen \((x-\alpha_1)\), \((x-\alpha_2)\), \((x-\alpha_3)\), \(\cdots\), \((x-\alpha_n)\) ist eine Funktion \(n^{\text{ten}}\) Grades mit dem höchsten Koeffizienten \(1\):
\[\EqKey{or-eq-68-1}(x-\alpha_1)(x-\alpha_2)\cdots(x-\alpha_n)=x^{n}+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n.\tag{1}\]
Die Koeffizienten \(a_1\), \(a_2\), \(\cdots\), \(a_n\) berechnen sich aus den \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) in der Gestalt:
\[\left\{\begin{aligned}-a_1&=\alpha_1+\alpha_2+\alpha_3+\cdots+\alpha_n,\\ +a_2&=\alpha_1\alpha_2+\alpha_1\alpha_3+\cdots+\alpha_1\alpha_n+\alpha_2\alpha_3+\alpha_2\alpha_4+\cdots+\alpha_{n-1}\alpha_n,\\ \hdotsfor{2}\\ (-1)^{n}a_n&=\alpha_1\alpha_2\alpha_3\cdots\alpha_n\end{aligned}\right.\tag{2}\]
oder, mit dem Summenzeichen geschrieben:
\[\EqKey{or-eq-68-3}-a_1=\sum_{i=1}^{n}\alpha_i,\quad +a_2=\sum_{i,k}\alpha_i\alpha_k,\quad -a_3=\sum_{i,k,l}\alpha_i\alpha_k\alpha_l,\quad \cdots\tag{3}\]
Es ist also \(-a_1\) die Summe aller \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\), ferner ist \(+a_2\) die Summe aller verschiedenen Produkte der \(\alpha\) zu zwei verschiedenen Faktoren, \(-a_3\) ist die Summe aller verschiedenen Produkte der \(\alpha\) zu je drei verschiedenen Faktoren usw.

Die Anzahl aller verschiedenen aus den \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) herstellbaren Produkte zu je \(\nu\) Faktoren möge durch das Symbol \(\binom{n}{\nu}\) bezeichnet werden. Dann ist zunächst unmittelbar einleuchtend, daß \(\binom{n}{1}=n\) und \(\binom{n}{n}=1\) ist. Man beachte ferner, daß, wenn \(\nu\) irgend eine der Zahlen \(1\), \(2\), \(\cdots\), \(n-1\) ist, dem einzelnen Produkte zu \(\nu\) Faktoren \(\alpha\) ein Produkt zu \((n-\nu)\) Faktoren umkehrbar eindeutig entspricht, nämlich das Produkt der übrigen \((n-\nu)\) Zahlen \(\alpha\). Für die Anzahlen \(\binom{n}{\nu}\) gilt also die Regel:
\[\EqKey{or-eq-69-4}\binom{n}{\nu}=\binom{n}{n-\nu},\tag{4}\]
wo \(\nu\) eine beliebige Zahl der Reihe \(1\), \(2\), \(\cdots\), \(n-1\) ist. Damit die Regel \Go{or-eq-69-4}{(4)} auch für \(\nu=n\) gilt, erklären wir das bisher noch nicht benutzte Symbol \(\binom{n}{0}\), das den Wert \(1\) haben soll.

Haben wir \((n+1)\) Zahlen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_{n+1}\) und bilden die Produkte zu \(\nu\) Faktoren, so wollen wir diejenigen Produkte, die den letzten Faktor \(\alpha_{n+1}\) nicht enthalten vorwegnehmen; es sind dies die \(\binom{n}{\nu}\) Produkte zu je \(\nu\) Faktoren \NFolio{FR1}{18}aus der Reihe \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\). Der Rest der Produkte entsteht aus den \(\binom{n}{\nu-1}\) Produkten zu je \((\nu-1)\) Faktoren der Reihe \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) jeweils durch Zusatz des Faktors \(\alpha_{n+1}\). Hieraus geht für unser Anzahlsymbol die Regel hervor:
\[\EqKey{or-eq-70-5}\binom{n+1}{\nu}=\binom{n}{\nu}+\binom{n}{\nu-1}.\tag{5}\]

Die Regel \Go{or-eq-70-5}{(5)} gestattet aus den Anzahlen \(\binom{n}{\nu}\) die Anzahlen
\[\binom{n+1}{1},\quad \binom{n+1}{2},\quad \cdots,\quad \binom{n+1}{n}\]
zu berechnen, während \(\binom{n+1}{0}=1\) und \(\binom{n+1}{n+1}=1\) ja schon bekannt sind. Wir können auf diese Weise aus den Zahlen \(\binom{1}{0}=1\), \(\binom{1}{1}=1\) nach und nach unsere Symbole für \(n=2\), \(n=3\), \(n=4\), \(\cdots\) berechnen. In den Zeilen des nachfolgenden dreieckigen Schemas sind die Werte der \(\binom{n}{\nu}\) für die ersten sieben Anzahlen \(n\) zusammengestellt; in der ersten Zeile ist noch der Wert \(1\) eines neu zu erklärenden Symbols \(\binom{0}{0}\) hinzugefügt, das in den weiter folgenden Formeln auftritt:
\[\EqKey{or-eq-71-6}\begin{gathered}1\\ 1,\quad 1\\ 1,\quad 2,\quad 1\\ 1,\quad 3,\quad 3,\quad 1\\ 1,\quad 4,\quad 6,\quad 4,\quad 1\\ 1,\quad 5,\quad 10,\quad 10,\quad 5,\quad 1\\ 1,\quad 6,\quad 15,\quad 20,\quad 15,\quad 6,\quad 1\\ 1,\quad 7,\quad 21,\quad 35,\quad 35,\quad 21,\quad 7,\quad 1\\ \hdotsfor{1}\end{gathered}\tag{6}\]

Das Produkt \(1\cdot 2\cdot 3\cdots k\) der \(k\) ersten natürlichen Zahlen heißt die \emph{Fakultät von \(k\)} oder kurz „\emph{\(k\)-Fakultät}“ und wird durch \(k!\) bezeichnet. Wir erklären das Symbol \(k!\) auch für \(k=0\), indem wir \(0!=1\) setzen. Dann gilt der folgende Satz: \emph{Die Anzahl \(\binom{n}{\nu}\) ist in der scheinbar gebrochenen Gestalt darstellbar:}
\[\EqKey{or-eq-72-7}\binom{n}{\nu}=\frac{n!}{\nu!(n-\nu)!}=\frac{n(n-1)(n-2)\cdots(n-\nu+1)}{1\cdot 2\cdot 3\cdots\nu}.\tag{7}\]
Die zweite, nur für \(\nu>0\) gültige Gestalt ist eine unmittelbare Folge der ersten. Die Richtigkeit der ersten Gestalt \Go{or-eq-72-7}{(7)} von \(\binom{n}{\nu}\) ist für \(\nu=0\) und \(\nu=n\) einleuchtend. Außerdem bestätigt man die Regel \Go{or-eq-72-7}{(7)} leicht für die im Schema \Go{or-eq-71-6}{(6)} angegebenen \(\binom{n}{\nu}\). Die allgemeine Gültigkeit folgt auf \NFolio{FR1}{19}Grund von \Go{or-eq-70-5}{(5)} durch den Schluß der vollständigen Induktion. Die Regel \Go{or-eq-72-7}{(7)} gelte für irgend ein \(n\). Dann folgt aus \Go{or-eq-70-5}{(5)} für \(m=n+1\):
\[\begin{aligned}\binom{m}{\nu}&=\frac{n!}{\nu!(n-\nu)!}+\frac{n!}{(\nu-1)!(n-\nu+1)!}\\&=\frac{n!}{(\nu-1)!(n-\nu)!}\left(\frac{1}{\nu}+\frac{1}{n-\nu+1}\right)=\frac{(n+1)\cdot n!}{\nu!(n+1-\nu)!}\\&=\frac{m!}{\nu!(m-\nu)!}.\end{aligned}\]
Die Regel \Go{or-eq-72-7}{(7)} gilt also in der Tat auch noch im nächsten Falle \(m=n+1\) und damit allgemein.

Setzt man insbesondere \(\alpha_1=\alpha_2=\alpha_3=\cdots=\alpha_n=-y\), so folgt aus \Go{or-eq-68-3}{(3)}:
\[a_{\nu}=\binom{n}{\nu}y^{\nu},\]
und aus \Go{or-eq-68-1}{(1)} ergibt sich der \emph{binomische Lehrsatz}:
\[(x+y)^{n}=x^{n}+\binom{n}{1}x^{n-1}y+\binom{n}{2}x^{n-2}y^{2}+\cdots+y^{n}\tag{8}\]
oder entwickelt:
\[(x+y)^{n}=x^{n}+nx^{n-1}y+\frac{n(n-1)}{1\cdot 2}x^{n-2}y^{2}+\cdots+y^{n}.\tag{9}\]
Zufolge \Go{or-eq-72-7}{(7)} können wir auch schreiben:
\[\EqKey{or-eq-73-10}(x+y)^{n}=n!\sum_{\nu=0}^{n}\frac{x^{n-\nu}y^{\nu}}{(n-\nu)!\nu!}=n!\sum_{\mu,\nu}\frac{x^{\mu}y^{\nu}}{\mu!\nu!},\tag{10}\]
wo sich die letzte Summe auf alle Zerlegungen \(n=\mu+\nu\) von \(n\) in zwei nicht-negative ganze Zahlen \(\mu\), \(\nu\) bezieht. Der Koeffizient \(\binom{n}{\nu}\) wird hinfort \emph{der \(\nu^{\text{te}}\) Binomialkoeffizient der \(n^{\text{ten}}\) Potenz} genannt.

Wir notieren noch einige bemerkenswerte Beziehungen zwischen Binomialkoeffizienten. Aus \Go{or-eq-70-5}{(5)} ergibt sich die Formelkette:
\[\begin{gathered}\binom{n+1}{\nu+1}=\binom{n}{\nu}+\binom{n}{\nu+1},\quad \binom{n}{\nu+1}=\binom{n-1}{\nu}+\binom{n-1}{\nu+1},\quad \binom{n-1}{\nu+1}=\binom{n-2}{\nu}+\binom{n-2}{\nu+1},\\ \cdots,\quad \binom{\nu+2}{\nu+1}=\binom{\nu+1}{\nu}+\binom{\nu+1}{\nu+1},\quad \binom{\nu+1}{\nu+1}=\binom{\nu}{\nu}.\end{gathered}\]
Hieraus folgt: \emph{Für die Binomialkoeffizienten gilt die Regel:}
\[\EqKey{or-eq-74-11}\binom{n+1}{\nu+1}=\binom{n}{\nu}+\binom{n-1}{\nu}+\binom{n-2}{\nu}+\cdots+\binom{\nu+1}{\nu}+\binom{\nu}{\nu}.\tag{11}\]

Weiter setze man in:
\[(y-1)^{n}=\binom{n}{0}y^{n}-\binom{n}{1}y^{n-1}+\binom{n}{2}y^{n-2}-\cdots+(-1)^{n}\binom{n}{n}\]
für \(y\) das Binom \((x+1)\) und findet:
\[x^{n}=\binom{n}{0}(x+1)^{n}-\binom{n}{1}(x+1)^{n-1}+\binom{n}{2}(x+1)^{n-2}-\cdots+(-1)^{n}\binom{n}{n},\] \NFolio{FR1}{20}Ordnet man die rechte Seite unter erneuter Heranziehung des binomischen Lehrsatzes nach fallenden Potenzen von \(x\), so muß der Koeffizient von \(x^{\nu}\) für alle Exponenten \(\nu=0\), \(1\), \(2\), \(\cdots\), \(n-1\) verschwinden:
\[\binom{n}{0}\binom{n}{n-\nu}-\binom{n}{1}\binom{n-1}{n-1-\nu}+\binom{n}{2}\binom{n-2}{n-2-\nu}-\cdots+(-1)^{n-\nu}\binom{n}{n-\nu}\binom{\nu}{0}=0.\]
Wenden wir auf alle hier auftretenden Binomialkoeffizienten die Regel \Go{or-eq-69-4}{(4)} an, so folgt bei Umkehrung der Gliederanordnung und Multiplikation mit \((-1)^{n-\nu}\) der Satz: \emph{Für alle Zahlen \(\nu=0\), \(1\), \(2\), \(\cdots\), \(n-1\) gilt die Regel:}
\[\EqKey{or-eq-75-12}\binom{n}{\nu}\binom{\nu}{\nu}-\binom{n}{\nu+1}\binom{\nu+1}{\nu}+\binom{n}{\nu+2}\binom{\nu+2}{\nu}-\cdots+(-1)^{n-\nu}\binom{n}{n}\binom{n}{\nu}=0.\tag{12}\]
Man bestätige die Regeln \Go{or-eq-74-11}{(11)} und \Go{or-eq-75-12}{(12)} am Schema \Go{or-eq-71-6}{(6)}.

\Head{\SecKey{1.1-s10}\HeadMark{1.1-h76}{§ 10. Lösung einer Interpolationsaufgabe}§ 10. Lösung einer Interpolationsaufgabe.}
Die eben angegebene Gleichung \Go{or-eq-75-12}{(12)} findet Verwendung bei der Lösung einer Aufgabe der Interpolationsrechnung: \emph{Es soll eine ganze Funktion \(n^{\text{ten}}\) Grades \(f(x)=a_0x^{n}+a_1x^{n-1}+\cdots+a_n\) bestimmt werden, die für irgendwelche \((n+1)\) verschieden gewählte Werte \(\alpha_0\), \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) von \(x\) die vorgeschriebenen Werte \(f(\alpha_0)\), \(f(\alpha_1)\), \(f(\alpha_2)\), \(\cdots\), \(f(\alpha_n)\) annimmt.} Es wird sich zeigen, daß es eine und nur eine solche Funktion \(f(x)\) gibt. Durch Berechnung der Funktion \(f(x)\) werden die Funktionswerte \(f(x)\) für die übrigen \(x\) zwischen die vorgeschriebenen \(f(\alpha_0)\), \(f(\alpha_1)\), \(\cdots\) eingeschaltet oder, wie man sagt, „interpoliert“\Fn{Man beachte, daß sowohl die \(\alpha\) wie die \(f(\alpha)\) beliebige komplexe Zahlen sind.}.

Die Aufgabe soll zunächst nur für den Fall behandelt werden, daß \(\alpha_0=0\), \(\alpha_1=1\), \(\alpha_2=2\), \(\cdots\), \(\alpha_n=n\) gilt und also die Funktionswerte \(f(0)\), \(f(1)\), \(f(2)\), \(\cdots\), \(f(n)\) gegeben sind. Zur Lösung der Aufgabe nehmen wir eine Erweiterung des Symbols \(\binom{n}{\nu}\) vor, indem wir im Anschluß an \Go{or-eq-72-7}{(7)}, \Go{or-f-FR1-18}{S. 18}, bei variablem \(x\) für \(\nu=1\), \(2\), \(3\), \(\cdots\) das Symbol \(\binom{x}{\nu}\) durch:
\[\EqKey{or-eq-78-1}\binom{x}{\nu}=\frac{x(x-1)(x-2)\cdots(x-\nu+1)}{1\cdot 2\cdot 3\cdots\nu}\tag{1}\]
erklären, während \(\binom{x}{0}\) konstant \(=1\) sein soll. Hiernach ist \(\binom{x}{\nu}\) eine ganze Funktion \(\nu^{\text{ten}}\) Grades von \(x\), die für \(x=0\), \(1\), \(2\), \(\cdots\), \(\nu-1\) den Wert \(0\) hat und für jede natürliche Zahl \(n\geqq\nu\) den ganzzahligen Wert \(\binom{n}{\nu}\) annimmt.

Aus \Go{or-eq-78-1}{(1)} können wir einen Ausdruck von \(x^{\nu}\) als Summe von \(\nu!\binom{x}{\nu}\) und einer gewissen ganzen Funktion \((\nu-1)^{\text{ten}}\) Grades gewinnen. In diesem Ausdrucke können wir die nächst niedere Potenz \(x^{\nu-1}\) entsprechend durch \(\binom{x}{\nu-1}\) und niedere Potenzen von \(x\) darstellen. Indem wir so fortfahren und das schließlich verbleibende Absolutglied mit \(1=\binom{x}{0}\) multiplizieren, ergibt sich eine Darstellung von \(x^{\nu}\) in der Gestalt:
\[x^{\nu}=\nu!\binom{x}{\nu}+c_1\binom{x}{\nu-1}+c_2\binom{x}{\nu-2}+\cdots+c_{\nu}\binom{x}{0}\tag{2}\] \NFolio{FR1}{21}mit von \(x\) unabhängigen Koeffizienten \(c\). Es ist demnach auch möglich, jede ganze Funktion \(n^{\text{ten}}\) Grades \(f(x)\) durch die \((n+1)\) ersten Funktionen \(\binom{x}{\nu}\) in der Gestalt:
\[\EqKey{or-eq-79-3}f(x)=b_0\binom{x}{0}+b_1\binom{x}{1}+b_2\binom{x}{2}+\cdots+b_n\binom{x}{n}\tag{3}\]
mit konstanten Koeffizienten \(b\) darzustellen.

Diese Gestalt \Go{or-eq-79-3}{(3)} wollen wir nun für die in unserer Aufgabe gesuchte Funktion \(f(x)\) berechnen. Durch Eintragen von \(x=0\), \(1\), \(2\), \(\cdots\), \(n\) in \Go{or-eq-79-3}{(3)} folgt:
\[\EqKey{or-eq-80-4}\left\{\begin{aligned}f(0)&=b_0\binom{0}{0},\\ f(1)&=b_0\binom{1}{0}+b_1\binom{1}{1},\\ f(2)&=b_0\binom{2}{0}+b_1\binom{2}{1}+b_2\binom{2}{2},\\ \hdotsfor{2}\\ f(n)&=b_0\binom{n}{0}+b_1\binom{n}{1}+b_2\binom{n}{2}+\cdots+b_n\binom{n}{n},\end{aligned}\right.\tag{4}\]
wo links die \((n+1)\) gegebenen Funktionswerte stehen. Man wolle nun die \((\mu+1)\) ersten Gleichungen \Go{or-eq-80-4}{(4)} bzw. mit
\[\binom{\mu}{0},\quad -\binom{\mu}{1},\quad \binom{\mu}{2},\quad -\binom{\mu}{3},\quad \cdots,\quad (-1)^{\mu}\binom{\mu}{\mu}\]
multiplizieren, sodann addieren und rechts jeweils die Glieder mit dem gleichen \(b\) zusammenfassen. Man findet die \(b_0\), \(b_1\), \(b_2\), \(\cdots\), \(b_{\mu-1}\) mit Klammerausdrücken multipliziert, die zufolge der für \(\mu\) an Stelle von \(n\) gebildeten Gleichung \Go{or-eq-75-12}{(12)}, \Go{or-1.1-s9}{§ 9} (\Go{or-f-FR1-20}{S. 20}), durchweg gleich \(0\) sind:
\[\binom{\mu}{0}f(0)-\binom{\mu}{1}f(1)+\binom{\mu}{2}f(2)-\cdots+(-1)^{\mu}\binom{\mu}{\mu}f(\mu)=b_{\mu}(-1)^{\mu}\binom{\mu}{\mu}\binom{\mu}{\mu}.\]
Zur Umgestaltung der linken Seite bediene man sich noch der Relation \Go{or-eq-69-4}{(4)}, \Go{or-1.1-s9}{§ 9} (\Go{or-f-FR1-17}{S. 17}) und gelangt so zu folgender Lösung der gestellten Interpolationsaufgabe: \emph{Die gesuchte ganze Funktion \(n^{\text{ten}}\) Grades hat in der Gestalt \Go{or-eq-79-3}{(3)} die nachfolgenden Koeffizienten:}
\[\EqKey{or-eq-80-5}b_{\mu}=\binom{\mu}{0}f(\mu)-\binom{\mu}{1}f(\mu-1)+\binom{\mu}{2}f(\mu-2)-\cdots+(-1)^{\mu}\binom{\mu}{\mu}f(0).\tag{5}\]

Zu dem gleichen Ergebnis führt die Behandlung unserer Aufgabe mit ein paar einfachen Sätzen der „Differenzenrechnung“. Ist \(f(x)\) irgend eine ganze Funktion \(n^{\text{ten}}\) Grades, so ist \(f(x+1)-f(x)\) eine ganze Funktion \((n-1)^{\text{ten}}\) Grades, die wir als die „\emph{Differenz}“ der Funktion \(f(x)\) benennen und durch \(\Delta f(x)\) bezeichnen:
\[\EqKey{or-eq-81-6}\Delta f(x)=f(x+1)-f(x),\tag{6}\]
so daß \(\Delta\) das Symbol für die Bildung dieser Differenz ist\Fn{Allgemein bezeichnet man als „Differenz“ irgend einer Funktion \(f(x)\) den Ausdruck \(\Delta f(x)=f(x+h)-f(x)\), wo \(h\) beliebig gewählt ist.}. Für die Differenz einer Summe \(f(x)+g(x)+h(x)+\cdots\) von Funktionen und für \NFolio{FR1}{22}die eines Produktes einer Konstanten \(c\) und einer Funktion \(f(x)\) gelten die leicht beweisbaren Regeln:
\[\EqKey{or-eq-81-7}\Delta[f(x)+g(x)+h(x)+\cdots]=\Delta f(x)+\Delta g(x)+\Delta h(x)+\cdots,\tag{7}\]
\[\EqKey{or-eq-81-8}\Delta[cf(x)]=c\cdot\Delta f(x),\tag{8}\]
die bekannten Grundregeln der „Differentialrechnung“ entsprechen. Auch gilt hier der Satz: Die Differenz einer Funktion nullten Grades, d. h. einer Konstanten ist \(0\). Als Beispiele notieren wir:
\[\EqKey{or-eq-81-9}\Delta\left[\binom{x}{\nu}\right]=\binom{x}{\nu-1},\quad \Delta\left[\binom{x}{0}\right]=0,\quad (\nu>0).\tag{9}\]
Die erste Formel \Go{or-eq-81-9}{(9)}, die sich leicht aus \Go{or-eq-78-1}{(1)} ergibt, entspricht der Regel \Go{or-eq-70-5}{(5)}, \Go{or-1.1-s9}{§ 9} (\Go{or-f-FR1-18}{S. 18}).

Die Bildung der Differenz der Funktion \(\Delta f(x)\) führt zu einer Funktion \((n-2)^{\text{ten}}\) Grades \(\Delta[\Delta f(x)]\), die wir abkürzend durch \(\Delta^{2}f(x)\) bezeichnen und „\emph{Differenz zweiter Ordnung}“ oder „\emph{zweite Differenz}“ von \(f(x)\) nennen. Entsprechend erklären wir die Differenzen der weiteren Ordnungen \(\Delta^{3}f(x)\), \(\Delta^{4}f(x)\), \(\cdots\). Die an \Go{or-eq-81-6}{(6)} anzuschließende Rechnung liefert folgende Darstellungen dieser Differenzen höherer Ordnungen:
\[\begin{aligned}\Delta^{2}f(x)&=f(x+2)-2f(x+1)+f(x),\\ \Delta^{3}f(x)&=f(x+3)-3f(x+2)+3f(x+1)-f(x),\\ \hdotsfor{2}\end{aligned}\]
Allgemein zeigt man leicht unter Benutzung von \Go{or-eq-70-5}{(5)}, \Go{or-1.1-s9}{§ 9} (\Go{or-f-FR1-18}{S. 18}), durch den Schluß der vollständigen Induktion:
\[\EqKey{or-eq-82-10}\begin{aligned}\Delta^{\mu}f(x)=f(x+\mu)-\binom{\mu}{1}f(x+\mu-1)&+\binom{\mu}{2}f(x+\mu-2)\\&-\cdots+(-1)^{\mu}f(x).\end{aligned}\tag{10}\]

Wir gehen nun auf die Gleichung \Go{or-eq-79-3}{(3)} zurück und üben die Operation \(\Delta\) mit Benutzung der Regeln \Go{or-eq-81-7}{(7)}, \Go{or-eq-81-8}{(8)} und \Go{or-eq-81-9}{(9)} wiederholt aus:
\[\begin{aligned}f(x)&=b_0\binom{x}{0}+b_1\binom{x}{1}+b_2\binom{x}{2}+\cdots+b_n\binom{x}{n},\\ \Delta f(x)&=b_1\binom{x}{0}+b_2\binom{x}{1}+\cdots+b_n\binom{x}{n-1},\\ \Delta^{2}f(x)&=b_2\binom{x}{0}+\cdots+b_n\binom{x}{n-2},\\ \hdotsfor{2}\\ \Delta^{n-1}f(x)&=b_{n-1}\binom{x}{0}+b_n\binom{x}{1},\\ \Delta^{n}f(x)&=b_n\binom{x}{0}.\end{aligned}\]
Setzt man \(x=0\), so ist
\[\binom{0}{0}=1,\quad \binom{0}{1}=\binom{0}{2}=\cdots=\binom{0}{n}=0\]
einzutragen. Es folgt:
\[b_0=f(0),\quad b_1=\Delta f(0),\quad b_2=\Delta^{2}f(0),\quad \cdots,\quad b_n=\Delta^{n}f(0),\tag{11}\]
womit wir, wie aus der Gleichung \Go{or-eq-82-10}{(10)} hervorgeht, auf das Ergebnis \Go{or-eq-80-5}{(5)} zurückkommen.

\NFolio{FR1}{23}Übrigens folgt aus den vorstehenden Darlegungen, daß unsere Aufgabe nur in einer Weise lösbar ist. Jede die Aufgabe lösende Funktion \(n^{\text{ten}}\) Grades \(f(x)\) ist nämlich in der Gestalt \Go{or-eq-79-3}{(3)} darstellbar. Die Koeffizienten \(b_0\), \(b_1\), \(\cdots\), \(b_n\) sind dann, wie die erste oder zweite Methode zeigt, notwendig in der Gestalt \Go{or-eq-80-5}{(5)} durch die Werte \(f(0)\), \(f(1)\), \(\cdots\), \(f(n)\) eindeutig gegeben: \emph{Es gibt eine und nur eine ganze Funktion \(n^{\text{ten}}\) Grades \(f(x)\), die für \(n\Sic{3}=0\), \(1\), \(2\), \(\cdots\),\Sic{4} die \((n+1)\) willkürlich vorgeschriebenen Werte \(f(0)\), \(f(1)\), \(f(2)\), \(\cdots\), \(f(n)\) annimmt.}

\Head{\SecKey{1.1-s11}\HeadMark{1.1-h85}{§ 11. Arithmetische Reihen höherer Ordnung}§ 11. Arithmetische Reihen höherer Ordnung.}
Die letzten Darlegungen gestatten eine bemerkenswerte Anwendung auf die Lehre von den arithmetischen Reihen höherer Ordnung. In:
\[\EqKey{or-eq-86-1}u_0,\quad u_1,\quad u_2,\quad u_3,\quad \cdots\tag{1}\]
sei irgend eine Reihe unbegrenzt vieler Zahlen vorgelegt. Auf diese Reihe wenden wir die Differenzbildung in derselben Art an wie in \Go{or-1.1-s10}{§ 10} auf die Funktionenreihe \(f(x)\), \(f(x+1)\), \(f(x+2)\), \(\cdots\) Die zur Reihe \Go{or-eq-86-1}{(1)} gehörende Reihe der Differenzen \(\Delta\), genauer der Differenzen erster Ordnung \(\Delta^{(1)}\), ist:
\[\EqKey{or-eq-86-2}\Delta_0=u_1-u_0,\quad \Delta_1=u_2-u_1,\quad \Delta_2=u_3-u_2,\quad \cdots.\tag{2}\]
Wenden wir auf diese Reihe erneut die Differenzbildung an, so erhalten wir die zur Reihe \Go{or-eq-86-1}{(1)} gehörende Reihe der \emph{Differenzen zweiter Ordnung}:
\[\EqKey{or-eq-86-3}\Delta_0^{(2)}=\Delta_1-\Delta_0,\quad \Delta_1^{(2)}=\Delta_2-\Delta_1,\quad \Delta_2^{(2)}=\Delta_3-\Delta_2,\quad \cdots\tag{3}\]
und finden in entsprechender Weise fortfahrend eine zu \Go{or-eq-86-1}{(1)} gehörende Reihe von \emph{Differenzen \(n^{\text{ter}}\) Ordnung}\Fn{Die oberen Indizes, die die Ordnungen anzeigen, sind hier eingeklammert, um die Verwechslung mit Potenzexponenten zu vermeiden.}:
\[\left\{\begin{gathered}\Delta_0^{(n)}=\Delta_1^{(n-1)}-\Delta_0^{(n-1)},\quad \Delta_1^{(n)}=\Delta_2^{(n-1)}-\Delta_1^{(n-1)},\\ \Delta_2^{(n)}=\Delta_3^{(n-1)}-\Delta_2^{(n-1)},\quad \cdots.\end{gathered}\right.\tag{4}\]
Wie in \Go{or-1.1-s10}{§ 10} zeigt man leicht durch den Schluß der vollständigen Induktion als Darstellung der Differenz \(n^{\text{ter}}\) Ordnung \(\Delta_{\nu}^{(n)}\) in den Gliedern der Reihe \Go{or-eq-86-1}{(1)}:
\[\EqKey{or-eq-86-5}\Delta_{\nu}^{(n)}=u_{n+\nu}-\binom{n}{1}u_{n+\nu-1}+\binom{n}{2}u_{n+\nu-2}-\cdots+(-1)^{n}u_{\nu}.\tag{5}\]

Wir fanden soeben einer beliebigen Reihe \Go{or-eq-86-1}{(1)} eindeutig die Reihen \Go{or-eq-86-2}{(2)}, \Go{or-eq-86-3}{(3)} usw. der Differenzen erster und höherer Ordnung zugehörig. Umgekehrt folgt aus:
\[u_0+\Delta_0+\Delta_1+\Delta_2+\cdots+\Delta_{n-1}=u_n,\]
daß nach irgendwie gegebener Reihe \Go{or-eq-86-2}{(2)} der ersten Differenzen und frei gewähltem \(u_0\) eine Reihe \Go{or-eq-86-1}{(1)} eindeutig mitbestimmt ist. Da in derselben Art jede Reihe \(\Delta_0^{(k-1)}\), \(\Delta_1^{(k-1)}\), \(\Delta_2^{(k-1)}\), \(\cdots\) durch ihr Anfangsglied \(\Delta_0^{(k-1)}\) und die folgende Reihe \(\Delta_0^{(k)}\), \(\Delta_1^{(k)}\), \(\Delta_2^{(k)}\), \(\cdots\) bestimmt ist, so ergibt sich der Satz: \emph{Bei willkürlicher Auswahl der Reihe der Differenzen \(n^{\text{ter}}\) Ordnung} \NFolio{FR1}{24}\emph{\(\Delta_0^{(n)}\), \(\Delta_1^{(n)}\), \(\Delta_2^{(n)}\), \(\cdots\) und gleichfalls willkürlicher Wahl der \(\Delta_0^{(n-1)}\), \(\Delta_0^{(n-2)}\), \(\cdots\) \(\Delta_0^{(2)}\), \(\Delta_0\), \(u_0\) ist stets eine zugehörige Reihe \(u_0\), \(u_1\), \(u_2\), \(\cdots\) eindeutig mitbestimmt.} Diese Berechnung der Reihe \Go{or-eq-86-1}{(1)} kann man auch in der Weise leisten, daß man zunächst die Gleichungen:
\[\left\{\begin{aligned}\Delta_0^{(1)}&=u_1-u_0,\\ \Delta_0^{(2)}&=u_2-2u_1+u_0,\\ \Delta_0^{(3)}&=u_3-3u_2+3u_1-u_0,\\ \hdotsfor{2}\\ \Delta_0^{(n-1)}&=u_{n-1}-\binom{n-1}{1}u_{n-2}+\cdots+(-1)^{n-1}u_0\end{aligned}\right.\tag{6}\]
nach den \(u_1\), \(u_2\), \(\cdots\), \(u_{n-1}\) löst und dann die \(u_n\), \(u_{n+1}\), \(\cdots\) auf rekurrentem Wege aus den für \(\nu=0\), \(1\), \(2\), \(\cdots\) zu bildenden Gleichungen \Go{or-eq-86-5}{(5)} feststellt. Da sich die beiden Zahlensysteme \(u_0\), \(u_1\), \(u_2\), \(\cdots\), \(u_{n-1}\) und \(u_0\), \(\Delta_0^{(1)}\), \(\Delta_0^{(2)}\), \(\cdots\), \(\Delta_0^{(n-1)}\) gegenseitig eindeutig bestimmen, so kann man auch sagen: \emph{Bei willkürlicher Auswahl der Reihe der Differenzen \(n^{\text{ter}}\) Ordnung \(\Delta_0^{(n)}\), \(\Delta_1^{(n)}\), \(\Delta_2^{(n)}\), \(\cdots\) und gleichfalls willkürlich gewählten Anfangsgliedern \(u_0\), \(u_1\), \(\cdots\), \(u_{n-1}\) ist die ganze Reihe \Go{or-eq-86-1}{(1)} eindeutig bestimmt.}

Sind die Differenzen erster Ordnung \Go{or-eq-86-2}{(2)} alle einander gleich und gleich dem von \(0\) verschiedenen Werte \(\Delta\), so heißt die Reihe \Go{or-eq-86-1}{(1)} eine „\emph{arithmetische Reihe}“ des Anfangsgliedes \(u_0\) und der Differenz \(\Delta\). Statt durch \(u_0\) und \(\Delta\) kann die Reihe auch durch die beiden Anfangsglieder \(u_0\), \(u_1\) gegeben werden. Hieran schließt sich folgende allgemeine Erklärung: \emph{Die Reihe \Go{or-eq-86-1}{(1)} heißt eine arithmetische Reihe \(n^{\text{ter}}\) Ordnung, wenn die Differenzen \(n^{\text{ter}}\) Ordnung \(\Delta_0^{(n)}\), \(\Delta_1^{(n)}\), \(\Delta_2^{(n)}\), \(\cdots\) alle ein und denselben von \(0\) verschiedenen Wert \(\Delta^{(n)}\) haben.} Für eine arithmetische Reihe höchstens \(n^{\text{ter}}\) Ordnung gilt dann das Gesetz, daß alle Differenzen \((n+1)^{\text{ter}}\) Ordnung verschwinden.

Nach dem letzten Satze ist eine arithmetische Reihe \(n^{\text{ter}}\) Ordnung durch ihre \(n\) willkürlich gewählten Anfangsglieder \(u_0\), \(u_1\), \(\cdots\), \(u_{n-1}\) und die gleichfalls willkürlich gewählte, jedoch von \(0\) verschiedene Differenz \(\Delta^{(n)}\) eindeutig bestimmt. Da bei gegebenen \(u_0\), \(u_1\), \(\cdots\), \(u_{n-1}\) infolge der für \(\nu=0\) geschriebenen Gleichung \Go{or-eq-86-5}{(5)} die Angabe von \(u_n\) mit der von \(\Delta_0^{(n)}\) gleichwertig ist, so können wir auch sagen: \emph{Zu irgendwelchen \((n+1)\) allein der Forderung:}
\[\EqKey{or-eq-89-7}u_n-\binom{n}{1}u_{n-1}+\binom{n}{2}u_{n-2}-\cdots+(-1)^{n}u_0\neq 0\tag{7}\]
\emph{genügenden Anfangsgliedern \(u_0\), \(u_1\), \(\cdots\), \(u_n\) gibt es stets eine und nur eine arithmetische Reihe \(n^{\text{ter}}\) Ordnung}\Fn{Die Bedingung \Go{or-eq-89-7}{(7)} gewährleistet, daß die Reihe nicht bereits einer Ordnung \(<n\) angehört.}.

Die vorstehenden Entwicklungen hängen eng zusammen mit den Rechnungen in \Go{or-1.1-s10}{§ 10}. Wir erinnern zunächst daran, daß jede ganze Funktion \(n^{\text{ten}}\) Grades \(f(x)\) auf eine und nur eine Art in der Gestalt \Go{or-eq-79-3}{(3)}, \NFolio{FR1}{25}\Go{or-f-FR1-21}{S. 21}, mit nicht verschwindendem \(b_n\) darstellbar ist\Fn{Gäbe es noch eine zweite solche Darstellung mit Koeffizienten \(b_0'\), \(b_1'\), \(\cdots\), \(b_n'\), so würde, wenn wir \(b_0'-b_0=c_0\), \(b_1'-b_1=c_1\), \(\cdots\) setzen, in \[c_0\binom{x}{0}+c_1\binom{x}{1}+\cdots+c_n\binom{x}{n}\] eine Darstellung der identisch verschwindenden Funktion vorliegen. Wäre hier \(c_k\binom{x}{k}\) das höchste wirklich auftretende, d. h. nicht verschwindende Glied, so hätte die identisch verschwindende Funktion den höchsten Koeffizienten \(\frac{c_k}{k!}\), was nicht zutrifft.}. Wir erinnern ferner daran, daß die Differenz \(n^{\text{ter}}\) Ordnung \(\Delta^{n}f(x)\) einer ganzen Funktion \(n^{\text{ten}}\) Grades konstant und von \(0\) verschieden, nämlich gleich \(b_n\) ist. Es besteht nun der Satz: \emph{Jede ganze Funktion \(n^{\text{ten}}\) Grades \(f(x)\) liefert in ihren Werten für \(x=0\), \(1\), \(2\), \(\cdots\) eine arithmetische Reihe \(n^{\text{ter}}\) Ordnung:}
\[\EqKey{or-eq-90-8}u_0=f(0),\quad u_1=f(1),\quad u_2=f(2),\quad \cdots\tag{8}\]
Für diese Reihe \Go{or-eq-90-8}{(8)} gilt nämlich zufolge \Go{or-eq-86-5}{(5)} sowie der Gleichung \Go{or-eq-82-10}{(10)}, \Go{or-1.1-s10}{§ 10} (\Go{or-f-FR1-22}{S. 22}), allgemein:
\[\EqKey{or-eq-90-9}\Delta_{\nu}^{(\mu)}=\Delta^{\mu}f(\nu)\tag{9}\]
und also insbesondere \(\Delta_{\nu}^{(n)}=b_n\neq 0\). Der Satz ist umkehrbar: \emph{Zu jeder arithmetischen Reihe \(n^{\text{ter}}\) Ordnung gibt es eine ganze Funktion \(n^{\text{ten}}\) Grades \(f(x)\), die die Reihe nach Vorschrift von \Go{or-eq-90-8}{(8)} erzeugt und demnach die „erzeugende Funktion“ der Reihe genannt werden soll.} Eine beliebige arithmetische Reihe \(n^{\text{ter}}\) Ordnung ist nämlich durch ihre an die Bedingung \Go{or-eq-89-7}{(7)} gebundenen Anfangsglieder \(u_0\), \(u_1\), \(u_2\), \(\cdots\), \(u_n\) eindeutig bestimmt. Nach \Go{or-1.1-s10}{§ 10} gibt es eine und nur eine ganze Funktion \(n^{\text{ten}}\) Grades, für welche \(f(0)\), \(f(1)\), \(f(2)\), \(\cdots\), \(f(n)\) die hier vorliegenden Werte \(u_0\), \(u_1\), \(u_2\), \(\cdots\), \(u_n\) sind. Der Grad \(n\) liegt wegen \Go{or-eq-89-7}{(7)} und \Go{or-eq-80-5}{(5)}, \Go{or-1.1-s10}{§ 10} (\Go{or-f-FR1-21}{S. 21}), wirklich vor. Diese Funktion \(f(x)\) liefert nach Vorschrift von \Go{or-eq-90-8}{(8)} eine arithmetische Reihe \(n^{\text{ter}}\) Ordnung, welche keine andere als die hier vorgelegte Reihe sein kann, denn sie hat die richtigen Anfangsglieder \(u_0\), \(u_1\), \(u_2\), \(\cdots\), \(u_n\).

Der Wert der vorstehenden Darlegungen besteht darin, daß sie die \emph{Summierung der arithmetischen Reihen höherer Ordnung} ermöglichen. Es sei eine arithmetische Reihe \(n^{\text{ter}}\) Ordnung \(u_0\), \(u_1\), \(u_2\), \(\cdots\), mit der durch die Gleichung \Go{or-eq-79-3}{(3)}, \Go{or-1.1-s10}{§ 10} (\Go{or-f-FR1-21}{S. 21}), gegebenen erzeugenden Funktion \(f(x)\) vorgelegt. Wir setzen:
\[s_0=0,\quad s_m=u_0+u_1+u_2+\cdots+u_{m-1},\quad m>0\]
und haben in \(s_0\), \(s_1\), \(s_2\), \(\cdots\) eine Reihe, deren Differenzen erster Ordnung die vorgelegte Reihe \(u_0\), \(u_1\), \(u_2\), \(\cdots\) bilden. Demnach haben wir in \(s_0\), \(s_1\), \(s_2\), \(\cdots\) eine arithmetische Reihe \((n+1)^{\text{ter}}\) Ordnung, deren erzeugende Funktion \((n+1)^{\text{ten}}\) Grades \(F(x)\) wir, da \(F(0)=s_0=0\) ist, in der Gestalt:
\[F(x)=c_1\binom{x}{1}+c_2\binom{x}{2}+\cdots+c_{n+1}\binom{x}{n+1}\]
ansetzen. Die erste Differenz von \(F(x)\), die nach \Go{or-eq-81-9}{(9)}, \Go{or-1.1-s10}{§ 10} (\Go{or-f-FR1-22}{S. 22}), durch:
\[\Delta F(x)=c_1\binom{x}{0}+c_2\binom{x}{1}+\cdots+c_{n+1}\binom{x}{n}\] \NFolio{FR1}{26}gegeben ist, stellt diejenige Funktion \(n^{\text{ten}}\) Grades dar, die nach der Regel \Go{or-eq-90-9}{(9)} für \(x=0\), \(1\), \(2\), \(\cdots\), \(n\) die Differenzen erster Ordnung \(u_0\), \(u_1\), \(\cdots\), \(u_n\) der Reihe \(s_0\), \(s_1\), \(s_2\), \(\cdots\) liefert. Also ist \(\Delta F(x)\) unsere Funktion \(f(x)\) mit der Darstellung \Go{or-eq-79-3}{(3)}, \Go{or-1.1-s10}{§ 10} (\Go{or-f-FR1-21}{S. 21}), und da diese Darstellung nur in einer Art möglich ist, so gilt \(c_1=b_0\), \(c_2=b_1\), \(\cdots\): \emph{Die erzeugende Funktion \(F(x)\) der Reihe \(s_0\), \(s_1\), \(s_2\), \(\cdots\) ist:}
\[F(x)=b_0\binom{x}{1}+b_1\binom{x}{2}+b_2\binom{x}{3}+\cdots+b_n\binom{x}{n+1},\tag{10}\]
\emph{wobei die \(b_{\nu}\) nach \Go{or-eq-80-5}{(5)}, \Go{or-1.1-s10}{§ 10} (\Go{or-f-FR1-21}{S. 21}), und \Go{or-eq-90-8}{(8)} gegeben sind durch:}
\[b_{\nu}=u_{\nu}-\binom{\nu}{1}u_{\nu-1}+\binom{\nu}{2}u_{\nu-2}-\cdots+(-1)^{\nu}u_0;\tag{11}\]
\emph{die Summe der \(m\) ersten Glieder der Reihe \(u_0\), \(u_1\), \(u_2\), \(\cdots\) ist nun einfach gegeben durch:}
\[u_0+u_1+u_2+\cdots+u_{m-1}=F(m).\]
Man wähle als Beispiel \(f(x)=x^{3}\) und beweise die Gleichung:
\[1^{3}+2^{3}+3^{3}+\cdots+m^{3}=\left[\frac{(m+1)m}{2}\right]^{2},\]
nach der die Summe der \(m\) ersten Kubikzahlen gleich dem Quadrat der \(m^{\text{ten}}\) Trigonalzahl ist.

\Head{\SecKey{1.1-s12}\HeadMark{1.1-h92}{§ 12. Polynomischer Lehrsatz}§ 12. Polynomischer Lehrsatz.}
Der letzten Gestalt \Go{or-eq-73-10}{(10)}, \Go{or-f-FR1-19}{S. 19}, des binomischen Lehrsatzes entspricht die folgende Fassung des \emph{polynomischen Lehrsatzes:} Die \(n^{\text{te}}\) Potenz eines beliebig vielgliedrigen Polynoms \((x+y+z+\cdots)\) ist entwicklungsfähig in der Gestalt:
\[\EqKey{or-eq-93-1}(x+y+z+\cdots)^{n}=n!\sum_{\lambda,\mu,\nu,\cdots}\frac{x^{\lambda}y^{\mu}z^{\nu}}{\lambda!\cdot\mu!\cdot\nu!\cdots}\Sic{5},\tag{1}\]
wo sich die Summe auf alle Zerlegungen:
\[n=\lambda+\mu+\nu+\cdots\tag{2}\]
des Exponenten \(n\) in nicht-negative ganze Zahlen \(\lambda\), \(\mu\), \(\nu\), \(\cdots\) bezieht. Für zweigliedrige Summen kommen wir auf den binomischen Lehrsatz zurück.

Den Beweis der Gleichung \Go{or-eq-93-1}{(1)} führt man durch den Schluß der vollständigen Induktion. In \Go{or-eq-93-1}{(1)} liege ein \(m\)-gliedriges Polynom vor. Für alle Polynome von geringerer Gliederanzahl sei der Satz \Go{or-eq-93-1}{(1)} schon bewiesen, also auch für alle Potenzen von \((y+z+\cdots)\). Setzen wir dieses \((m-1)\)-gliedrige Polynom gleich \(u\), so gilt nach \Go{or-eq-73-10}{(10)}, \Go{or-f-FR1-19}{S. 19}:
\[\EqKey{or-eq-94-3}(x+y+z+\cdots)^{n}=(x+u)^{n}=n!\sum_{\lambda,\varkappa}\frac{x^{\lambda}u^{\varkappa}}{\lambda!\cdot\varkappa!},\quad n=\lambda+\varkappa,\tag{3}\]
wo sich die Summe auf alle Zerlegungen \(n=\lambda+\varkappa\) des Exponenten \(n\) in ganze nicht-negative Zahlen \(\lambda\), \(\varkappa\) bezieht. Nun ist der Annahme gemäß:
\[\frac{u^{\varkappa}}{\varkappa!}=\sum_{\mu,\nu,\cdots}\frac{y^{\mu}\cdot z^{\nu}\cdots}{\mu!\cdot\nu!\cdots},\quad \varkappa=\mu+\nu+\cdots,\] \NFolio{FR1}{27}wo sich die Summe wieder auf alle Zerlegungen von \(\varkappa\) in ganze, nicht-negative Summanden \(\mu\), \(\nu\), \(\cdots\) bezieht. Die Eintragung dieser Ausdrücke für \(\frac{u^{\varkappa}}{\varkappa!}\) und \(\varkappa\) in die Gleichungen \Go{or-eq-94-3}{(3)} ergibt die Gültigkeit des polynomischen Lehrsatzes auch für \(m\)-gliedrige Polynome und damit allgemein.

Die \emph{Polynomialkoeffizienten} bezeichnen wir symbolisch durch:
\[\EqKey{or-eq-95-4}\binom{n}{\lambda,\mu,\nu,\cdots}=\frac{n!}{\lambda!\cdot\mu!\cdot\nu!\cdots};\tag{4}\]
sie sind ihrer Natur nach ganze Zahlen, die Bruchform in \Go{or-eq-95-4}{(4)} rechts ist also nur scheinbar\Fn{Die Binomialkoeffizienten \(\binom{n}{\nu}\) würden wir der Gleichung \Go{or-eq-95-4}{(4)} entsprechend \(\binom{n}{\nu,n-\nu}\) schreiben; doch behalten wir die kürzeste Bezeichnung \(\binom{n}{\nu}\) bei.}. Bei dieser Schreibweise der Polynomialkoeffizienten nimmt die Gleichung \Go{or-eq-93-1}{(1)} die Gestalt an:
\[\EqKey{or-eq-95-5}(x+y+z+\cdots)^{n}=\sum_{\lambda,\mu,\nu,\cdots}\binom{n}{\lambda,\mu,\nu,\cdots}x^{\lambda}y^{\mu}z^{\nu}\cdots.\tag{5}\]
Die Regeln \Go{or-eq-69-4}{(4)} und \Go{or-eq-70-5}{(5)}, \Go{or-f-FR1-17}{S. 17} ff., der Binomialkoeffizienten übertragen sich leicht auf die Koeffizienten \Go{or-eq-95-4}{(4)}. Infolge der rechten Seite von \Go{or-eq-95-4}{(4)} sind je zwei Polynomialkoeffizienten, die die gleichen tiefstehenden Zahlen \(\lambda\), \(\mu\), \(\nu\), \(\cdots\) nur in verschiedener Reihenfolge haben, einander gleich. Setzt man aber den polynomischen Lehrsatz für die Potenz \((n-1)\) nach Vorschrift von \Go{or-eq-95-5}{(5)} an und multipliziert mit \((x+y+z+\cdots)\) noch einmal, so führt die Entwicklung der rechten Seite zu folgender Regel:
\[\EqKey{or-eq-95-6}\binom{n}{\lambda,\mu,\nu,\cdots}=\binom{n-1}{\lambda-1,\mu,\nu,\cdots}+\binom{n-1}{\lambda,\mu-1,\nu,\cdots}+\binom{n-1}{\lambda,\mu,\nu-1,\cdots}+\cdots,\tag{6}\]
wo rechter Hand alle und nur die Glieder gleich \(0\) sein sollen, bei denen die Zahl \(-1\) unter den tiefstehenden Zahlen auftritt. Die rechte Seite von \Go{or-eq-95-6}{(6)} ist also stets und nur dann eingliedrig, wenn \((n\Sic{6}-1)\) unter den Zahlen \(\lambda\), \(\mu\), \(\nu\), \(\cdots\) gleich \(0\) sind und also eine gleich \(n\) ist. In diesem Falle hat der in \Go{or-eq-95-6}{(6)} links stehende Polynomialkoeffizient den Wert \(1\): \emph{In \Go{or-eq-95-5}{(5)} rechts haben nur die Glieder mit den Potenzen \(x^{n}\), \(y^{n}\), \(z^{n}\), \(\cdots\) die Koeffizienten \(1\), alle übrigen Koeffizienten sind \(>1\).}

Insbesondere gilt der Satz: \emph{Ist der Exponent \(n\) eine Primzahl, so sind, abgesehen von den bei \(x^{n}\), \(y^{n}\), \(z^{n}\), \(\cdots\) auftretenden Koeffizienten \(1\), alle übrigen Polynomialkoeffizienten durch \(n\) teilbare ganze Zahlen.} Sind nämlich alle Zahlen \(\lambda\), \(\mu\), \(\nu\), \(\cdots\) kleiner als \(n\), so tritt der Primfaktor \(n\) zwar im Zähler der rechten Seite von \Go{or-eq-95-4}{(4)} auf, aber nicht im Nenner.

\Head{\SecKey{1.1-s13}\HeadMark{1.1-h97}{§ 13. Sätze über Ableitungen ganzer Funktionen}§ 13. Sätze über Ableitungen ganzer Funktionen.}
Wenn auch die Differentialrechnung als bekannt gilt, so sollen doch hier einige Sätze über die Ableitungen der ganzen Funktionen auf rein algebraischem Wege aufgestellt werden, wobei das Hauptinteresse an der \NFolio{FR1}{28}Methode haftet. Wir tragen in die ganze Funktion \(n^{\text{ten}}\) Grades statt \(x\) die Summe \((x+y)\) zweier Variablen ein:
\[f(x+y)=a_0(x+y)^{n}+a_1(x+y)^{n-1}+\cdots+a_{n-1}(x+y)+a_n\]
und entwickeln rechts jedes Glied nach dem binomischen Lehrsatze:
\[\EqKey{or-eq-98-1}f(x+y)=a_0\sum_{\nu=0}^{n}\binom{n}{\nu}x^{n-\nu}y^{\nu}+a_1\sum_{\nu=0}^{n-1}\binom{n-1}{\nu}x^{n-\nu-1}y^{\nu}+\cdots+a_n.\tag{1}\]
Ordnet man die rechte Seite nach ansteigenden Potenzen der zweiten Variablen \(y\), so erhält \(y^{\nu}\) die folgende Funktion \((n-\nu)^{\text{ten}}\) Grades von \(x\) als Koeffizienten:
\[\EqKey{or-eq-98-2}a_0\binom{n}{\nu}x^{n-\nu}+a_1\binom{n-1}{\nu}x^{n-\nu-1}+a_2\binom{n-2}{\nu}x^{n-\nu-2}+\cdots+a_{n-\nu}\binom{\nu}{\nu}.\tag{2}\]
Die hier auftretenden Binomialkoeffizienten haben überall die Zahl \(\nu\) an tiefer Stelle. Das Produkt des Ausdrucks \Go{or-eq-98-2}{(2)} und der Fakultät von \(\nu\) bezeichnen wir durch \(f^{(\nu)}(x)\):
\[\EqKey{or-eq-98-3}\left\{\begin{gathered}f^{(\nu)}(x)=a_0n(n-1)\cdots(n-\nu+1)x^{n-\nu}\\ +a_1(n-1)(n-2)\cdots(n-\nu)x^{n-\nu-1}+\cdots\\ +a_{n-\nu+1}\Sic{7}(\nu+1)\nu(\nu-1)\cdots 2x+a_{n-\nu}\nu(\nu-1)\cdots 2\cdot 1\end{gathered}\right.\tag{3}\]
und nennen diese Funktion \((n-\nu)^{\text{ten}}\) Grades die \emph{abgeleitete Funktion} oder \emph{Ableitung \(\nu^{\text{ter}}\) Ordnung} oder noch kürzer die \emph{\(\nu^{\text{te}}\) Ableitung} von \(f(x)\). Für die drei ersten Ordnungen bedient man sich der kürzeren Bezeichnung \(f'(x)\), \(f''(x)\), \(f'''(x)\). Die Ableitung \(n^{\text{ter}}\) Ordnung ist konstant und gleich \(a_0\cdot n!\). Das von \(y\) freie Glied der umgeordneten rechten Seite von \Go{or-eq-98-1}{(1)} ist zufolge \Go{or-eq-98-2}{(2)} gleich der Funktion \(f(x)\) selbst, die gewissermaßen ihre eigene nullte Ableitung ist. Die Gleichung \Go{or-eq-98-1}{(1)} lautet nun nach Neuanordnung ihrer rechten Seite:
\[\EqKey{or-eq-98-4}f(x+y)=f(x)+f'(x)\frac{y}{1!}+f''(x)\frac{y^{2}}{2!}+f'''(x)\frac{y^{3}}{3!}+\cdots+f^{(n)}(x)\frac{y^{n}}{n!}.\tag{4}\]

In der Differentialrechnung werden die Ableitungen von \(f(x)\) durch wiederholte „Differentiation“ berechnet und auch in der Gestalt:
\[f'(x)=\frac{df(x)}{dx},\quad f''(x)=\frac{d^{2}f(x)}{dx^{2}},\quad \cdots,\quad f^{(n)}(x)=\frac{d^{n}f(x)}{dx^{n}}\]
als „\emph{Differentialquotienten}“ bezeichnet. Wir fassen hier entsprechend der Gleichung \Go{or-eq-98-3}{(3)} den Übergang von \(f(x)\) zu \(f^{(\nu)}(x)\) rein algebraisch als Ersatz der einzelnen Potenz \(x^{m}\) durch das Produkt:
\[m(m-1)\cdots(m-\nu+1)x^{m-\nu},\]
wobei alle Potenzen mit \(m<\nu\) durch \(0\) ersetzt werden. Diese Auffassung gestattet, auch Ableitungen der Ordnungen \(\nu>n\) von \(f(x)\) zu bilden, die aber alle gleich der identisch verschwindenden ganzen Funktion sein würden. Den Übergang von einer ganzen Funktion zu ihrer \(\nu^{\text{ten}}\) Ableitung bezeichnen wir durch das auch in der Differentialrechnung gebräuchliche \NFolio{FR1}{29}Symbol \(D_{\nu}\), wobei \(D_1\) auch kurz durch \(D\) bezeichnet wird. Die Gleichung \Go{or-eq-98-4}{(4)}, der man dann auch die Gestalt:
\[f(x+y)=f(x)+D_1f(x)\frac{y}{1!}+D_2f(x)\frac{y^{2}}{2!}+\cdots+D_nf(x)\frac{y^{n}}{n!}\tag{5}\]
geben kann, ist die „\emph{Taylorsche Formel}“ der Differentialrechnung und möge auch hier als solche bezeichnet werden.

Für die Ableitungen der ganzen Funktionen gilt das Gesetz:
\[\EqKey{or-eq-100-6}D_{\mu}\bigl(D_{\nu}f(x)\bigr)=D_{\mu+\nu}f(x),\tag{6}\]
d. h. die \(\mu^{\text{te}}\) Ableitung von der \(\nu^{\text{ten}}\) \(f^{(\nu)}(x)\) ist gleich der \((\mu+\nu)^{\text{ten}}\) Ableitung der ursprünglichen Funktion \(f(x)\). Ersetzt man nämlich zunächst \(x^{m}\) durch \(m(m-1)\cdots(m-\nu+1)x^{m-\nu}\) und sodann \(x^{m-\nu}\) durch das Produkt \((m-\nu)(m-\nu-1)\cdots(m-\nu-\mu+1)x^{m-\nu-\mu}\), so läuft dies auf den Ersatz von \(x^{m}\) durch \(m(m-1)\cdots\bigl(m-(\mu+\nu)+1\bigr)x^{m-(\mu+\nu)}\) hinaus. Noch unmittelbarer ergeben sich aus der Bedeutung von \(D_{\nu}\) die beiden bekannten Regeln der Differentialrechnung:
\[D_{\nu}[c\cdot f(x)]=c\cdot D_{\nu}f(x),\quad D_{\nu}[f(x)+g(x)]=D_{\nu}f(x)+D_{\nu}g(x),\tag{7}\]
wo in der ersten Gleichung \(c\) ein konstanter Faktor ist.

Auch die Produktregeln der Differentialrechnung können wir für die ganzen Funktionen leicht auf rein algebraischem Wege gewinnen. Es sei \(F(x)=f(x)g(x)\) das Produkt zweier ganzer Funktionen \(n^{\text{ten}}\) und \(m^{\text{ten}}\) Grades. Durch Multiplikation der beiden Gleichungen:
\[\EqKey{or-eq-101-8}\left\{\begin{aligned}f(x+y)&=f(x)+\frac{f'(x)}{1!}y+\frac{f''(x)}{2!}y^{2}+\cdots+\frac{f^{(n)}(x)}{n!}y^{n},\\ g(x+y)&=g(x)+\frac{g'(x)}{1!}y+\frac{g''(x)}{2!}y^{2}+\cdots+\frac{g^{(m)}(x)}{m!}y^{m},\end{aligned}\right.\tag{8}\]
und Anordnung des Produktes nach ansteigenden Potenzen von \(y\) gelangt man zur Taylorschen Formel für \(F(x)=f(x)g(x)\). Der Koeffizient \(\frac{1}{\nu!}D_{\nu}F(x)=\frac{1}{\nu!}D_{\nu}[f(x)g(x)]\) der Potenz \(y^{\nu}\) ergibt sich dabei in der Gestalt [vgl. \Go{or-eq-19-2}{(2)}, \Go{or-1.1-s1}{§ 1}, \Go{or-f-FR1-4}{S. 4}]:
\[\begin{gathered}\frac{1}{\nu!}D_{\nu}[f(x)g(x)]=\frac{f^{(\nu)}(x)}{\nu!}g(x)+\frac{f^{(\nu-1)}(x)}{(\nu-1)!}\frac{g'(x)}{1!}\\ +\frac{f^{(\nu-2)}(x)}{(\nu-2)!}\frac{g''(x)}{2!}+\cdots+f(x)\frac{g^{(\nu)}(x)}{\nu!},\end{gathered}\]
wo der obigen Festsetzung entsprechend alle Ableitungen, deren Ordnung den Grad der in Betracht kommenden Funktion \(f(x)\) oder \(g(x)\) übersteigt, die identisch verschwindende Funktion darstellen. Multiplizieren wir die letzte Gleichung mit \(\nu!\) und lassen der Kürze halber die Argumente \(x\) fort, so folgt als Regel zur Berechnung der \(\nu^{\text{ten}}\) Ableitung eines Produktes \(f(x)g(x)\):
\[\EqKey{or-eq-101-9}D_{\nu}(f\cdot g)=f^{(\nu)}g+\binom{\nu}{1}f^{(\nu-1)}g'+\binom{\nu}{2}f^{(\nu-2)}g''+\cdots+fg^{(\nu)}.\tag{9}\]

\NFolio{FR1}{30}Hat man ferner ein Produkt \(F(x)=f(x)g(x)h(x)\cdots\varphi(x)\) von beliebig vielen Funktionen, so reihe man an die Gleichungen \Go{or-eq-101-8}{(8)} noch die entsprechenden für \(h(x+y)\), \(\cdots\), \(\varphi(x+y)\), multipliziere alle diese Gleichungen und ordne das Produkt nach ansteigenden Potenzen von \(y\), wobei man wenigstens den Koeffizienten der ersten Potenz \(y\) feststelle, der die erste Ableitung von \(F(x)\) ergibt. Lassen wir wieder die Argumente \(x\) der Funktionen fort, so ergibt sich: Für ein Produkt \(f(x)g(x)h(x)\cdots\varphi(x)\) beliebig vieler Funktionen berechnet sich die Ableitung \(D(fgh\cdots\varphi)\) in der Gestalt:
\[\EqKey{or-eq-102-10}D(fgh\cdots\varphi)=f'gh\cdots\varphi+fg'h\cdots\varphi+fgh'\cdots\varphi+\cdots+fgh\cdots\varphi',\tag{10}\]
wo die Gliederanzahl der rechten Seite gleich der Anzahl der Faktoren \(f\), \(g\), \(h\), \(\cdots\) ist und im einzelnen Gliede je nur ein Faktor des ursprünglichen Produktes durch eine Ableitung ersetzt ist. Die beiden Formeln \Go{or-eq-101-9}{(9)} und \Go{or-eq-102-10}{(10)} haben als niederste Spezialfälle die Regel \(D(fg)=f'g+fg'\) gemein. Der Regel \Go{or-eq-102-10}{(10)} kann man auch die Gestalt geben:
\[\frac{D(fgh\cdots\varphi)}{fgh\cdots\varphi}=\frac{f'}{f}+\frac{g'}{g}+\frac{h'}{h}+\cdots+\frac{\varphi'}{\varphi}.\tag{11}\]

Die Ableitung einer linearen Funktion \((x-\alpha)\) ist konstant \(=1\). Wenden wir demnach die Regel \Go{or-eq-102-10}{(10)} auf das Produkt von \(n\) linearen Funktionen \(x-\alpha_1\), \(x-\alpha_2\), \(\cdots\), \(x-\alpha_n\) an, das wir gleich selbst wieder durch \(f(x)\) bezeichnen:
\[\EqKey{or-eq-103-12}f(x)=(x-\alpha_1)(x-\alpha_2)\cdots(x-\alpha_n),\tag{12}\]
so ergibt sich:
\[\EqKey{or-eq-103-13}\left\{\begin{gathered}f'(x)=(x-\alpha_2)(x-\alpha_3)\cdots(x-\alpha_n)+(x-\alpha_1)(x-\alpha_3)\cdots(x-\alpha_n)+\\ \cdots+(x-\alpha_1)(x-\alpha_2)\cdots(x-\alpha_{n-1}),\end{gathered}\right.\tag{13}\]
wofür auch geschrieben werden kann:
\[\EqKey{or-eq-103-14}f'(x)=\frac{f(x)}{x-\alpha_1}+\frac{f(x)}{x-\alpha_2}+\cdots+\frac{f(x)}{x-\alpha_n}.\tag{14}\]
Setzt man in \Go{or-eq-103-13}{(13)} der Reihe nach \(x=\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\), so folgt:
\[\EqKey{or-eq-103-15}\left\{\begin{aligned}f'(\alpha_1)&=(\alpha_1-\alpha_2)(\alpha_1-\alpha_3)\cdots(\alpha_1-\alpha_n),\\ f'(\alpha_2)&=(\alpha_2-\alpha_1)(\alpha_2-\alpha_3)\cdots(\alpha_2-\alpha_n),\\ \hdotsfor{2}\\ f'(\alpha_n)&=(\alpha_n-\alpha_1)(\alpha_n-\alpha_2)\cdots(\alpha_n-\alpha_{n-1}).\end{aligned}\right.\tag{15}\]

Es folge noch eine Bemerkung über die Schreibweise der ganzen Funktionen. Es ist vielfach, wenn auch keineswegs immer nützlich, eine ganze Funktion \(n^{\text{ten}}\) Grades mit den Binomialkoeffizienten der \(n^{\text{ten}}\) Potenz auszustatten. Diese „Schreibweise mit Binomialkoeffizienten“ ist so zu verstehen, daß wir an Stelle der bisherigen Darstellung \Go{or-eq-17-1}{(1)}, \Go{or-f-FR1-4}{S. 4}, einer ganzen Funktion \(f(x)\) die folgende treten lassen:
\[\EqKey{or-eq-104-16}f(x)=a_0x^{n}+\binom{n}{1}a_1x^{n-1}+\binom{n}{2}a_2x^{n-2}+\cdots+\binom{n}{n-1}a_{n-1}x+a_n\tag{16}\]
oder entwickelt:
\[f(x)=a_0x^{n}+\frac{n}{1}a_1x^{n-1}+\frac{n(n-1)}{1.2}a_2x^{n-2}+\cdots+a_n.\tag{17}\] \NFolio{FR1}{31}Daß diese Schreibweise gelegentlich vorteilhafter sein kann, erkennt man z. B. bei der Berechnung der Ableitungen, für die wir die Gleichungen haben:
\[\left\{\begin{aligned}\frac{1}{n}f'(x)&=a_0x^{n-1}+\binom{n-1}{1}a_1x^{n-2}+\binom{n-1}{2}a_2x^{n-3}+\cdots+a_{n-1},\\ \frac{1}{n(n-1)}f''(x)&=a_0x^{n-2}+\binom{n-2}{1}a_1x^{n-3}+\binom{n-2}{2}a_2x^{n-4}+\cdots+a_{n-2},\\ \hdotsfor{2}\end{aligned}\right.\tag{18}\]
wo die rechten Seiten wieder das einfache Bildungsgesetz der rechten Seite der Gleichung \Go{or-eq-104-16}{(16)} für die Grade \(n-1\), \(n-2\), \(\cdots\) befolgen.

\Head{\SecKey{1.1-s14}\HeadMark{1.1-h105}{§ 14. Interpolationsformel und Partialbrüche}§ 14. Interpolationsformel und Partialbrüche.}
Die am Anfang von \Go{or-1.1-s10}{§ 10} (\Go{or-f-FR1-20}{S. 20}) formulierte Interpolationsaufgabe lautet bei ein paar unwesentlichen formalen Änderungen: \emph{Es soll eine ganze Funktion \((n-1)^{\text{ten}}\) Grades \(\varphi(x)=b_0x^{n-1}+b_1x^{n-2}+\cdots+b_{n-1}\) angegeben werden, die für \(n\) beliebig gewählte voneinander verschiedene Werte \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) von \(x\) die \(n\) irgendwie vorgeschriebenen Werte \(\varphi(\alpha_1)\), \(\varphi(\alpha_2)\), \(\cdots\), \(\varphi(\alpha_n)\) annimmt.}

Zur Lösung der Aufgabe verstehen wir unter \(f(x)\) die durch \Go{or-eq-103-12}{(12)}, \Go{or-f-FR1-30}{S. 30}, gegebene Funktion \(n^{\text{ten}}\) Grades \(f(x)\), gebildet mit den hier vorliegenden \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) und erklären \(n\) Funktionen \((n-1)^{\text{ten}}\) Grades \(f_1(x)\), \(f_2(x)\), \(\cdots\), \(f_n(x)\) durch:
\[\EqKey{or-eq-107-1}f_1(x)=\frac{f(x)}{x-\alpha_1},\quad f_2(x)=\frac{f(x)}{x-\alpha_2},\quad \cdots,\quad f_n(x)=\frac{f(x)}{x-\alpha_n},\tag{1}\]
oder entwickelt:
\[\left\{\begin{aligned}f_1(x)&=(x-\alpha_2)(x-\alpha_3)\cdots(x-\alpha_n),\\ f_2(x)&=(x-\alpha_1)(x-\alpha_3)\cdots(x-\alpha_n),\\ \hdotsfor{2}\\ f_n(x)&=(x-\alpha_1)(x-\alpha_2)\cdots(x-\alpha_{n-1}).\end{aligned}\right.\tag{2}\]
Die Ableitung \(f'(x)\) berechnet sich nach \Go{or-eq-102-10}{(10)}, \Go{or-f-FR1-30}{S. 30}, in der Gestalt:
\[f'(x)=f_1(x)+f_2(x)+\cdots+f_n(x),\tag{3}\]
und es gelten die Regeln:
\[\EqKey{or-eq-107-4}f'(\alpha_{\nu})=f_{\nu}(\alpha_{\nu}),\quad f_{\mu}(\alpha_{\nu})=0,\quad \mu\gtrless\nu.\tag{4}\]

Da die \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) voneinander verschieden sind, so ist keine der \(n\) Zahlen \(f'(\alpha_1)\), \(f'(\alpha_2)\), \(\cdots\), \(f'(\alpha_n)\) gleich \(0\). Eine Funktion gewünschter Art \(\varphi(x)\) ist zufolge \Go{or-eq-107-4}{(4)} in der Gestalt:
\[\EqKey{or-eq-108-5}\varphi(x)=\varphi(\alpha_1)\frac{f_1(x)}{f'(\alpha_1)}+\varphi(\alpha_2)\frac{f_2(x)}{f'(\alpha_2)}+\cdots+\varphi(\alpha_n)\frac{f_n(x)}{f'(\alpha_n)}\tag{5}\]
gewonnen. Diese Gleichung heißt die \emph{Interpolationsformel von \Sp{Lagrange}.}

Es gilt nun weiter der Satz: \emph{Es gibt nur eine einzige Funktion \(\varphi(x)\), die der gestellten Aufgabe genügt, nämlich die Funktion \Go{or-eq-108-5}{(5)}.} Jedenfalls \NFolio{FR1}{32}ist dieser Satz für \(n=2\) (und \(n=1\)) richtig; denn die beiden Gleichungen \(b_0\alpha_1+b_1=\varphi(\alpha_1)\), \(b_0\alpha_2+b_1=\varphi(\alpha_2)\) besitzen für die Koeffizienten \(b_0\) und \(b_1\) nur das eine Lösungssystem:
\[b_0=\frac{\varphi(\alpha_1)-\varphi(\alpha_2)}{\alpha_1-\alpha_2},\quad b_1=\frac{\alpha_1\varphi(\alpha_2)-\alpha_2\varphi(\alpha_1)}{\alpha_1-\alpha_2}.\]
Wir nehmen an, daß die Behauptung auch noch bis zum Falle \((n-1)\) gilt, und zeigen dann leicht durch vollständige Induktion, daß sie auch noch im Falle \(n\), also allgemein, gilt. Ist nämlich jetzt \(\varphi(x)\) irgend eine der am Anfang dieses Paragraphen gestellten Aufgabe genügende Funktion, so hat die Funktion \((n-1)^{\text{ten}}\) Grades \([\varphi(x)f_1(\alpha_1)-\varphi(\alpha_1)f_1(x)]\), da sie für \(x=\alpha_1\) verschwindet, nach \Go{or-eq-36-5}{(5)}, \Go{or-1.1-s4}{§ 4}, \Go{or-f-FR1-8}{S. 8}, den Teiler \((x-\alpha_1)\). Wir setzen:
\[\EqKey{or-eq-109-6}\varphi(x)-\varphi(\alpha_1)\frac{f_1(x)}{f_1(\alpha_1)}=(x-\alpha_1)\psi(x),\tag{6}\]
und haben in \(\psi(x)\) eine Funktion \((n-2)^{\text{ten}}\) Grades, die für \(x=\alpha_2\), \(\alpha_3\), \(\cdots\), \(\alpha_n\) die folgenden Werte annimmt:
\[\psi(\alpha_2)=\frac{\varphi(\alpha_2)}{\alpha_2-\alpha_1},\quad \psi(\alpha_3)=\frac{\varphi(\alpha_3)}{\alpha_3-\alpha_1},\cdots,\psi(\alpha_n)=\frac{\varphi(\alpha_n)}{\alpha_n-\alpha_1}.\]
Der Annahme nach ist die Funktion \(\psi(x)\) hierdurch eindeutig bestimmt. Also ist zufolge \Go{or-eq-109-6}{(6)} auch die Funktion \(\varphi(x)\) eindeutig bestimmt.

Die vorstehende Betrachtung bedarf einer ergänzenden Bemerkung. Bisher wurde von einer „Funktion \((n-1)^{\text{ten}}\) Grades“ stets angenommen, daß sie diesen Grad auch wirklich erreicht. Indessen ist keineswegs ausgeschlossen, daß in der durch \Go{or-eq-108-5}{(5)} gegebenen Funktion \(\varphi(x)\), wenn wir sie nach fallenden Potenzen von \(x\) ordnen, Glieder mit \(x^{n-1}\), \(x^{n-2}\), \(\cdots\) durch Verschwinden der Koeffizienten ausfallen. Man hat demnach die Interpolationsaufgabe genauer so zu fassen, \emph{daß nach einer Funktion \(\varphi(x)\) eines Grades \(<n\) gefragt wird.} Diese genauere Fassung soll weiterhin beibehalten werden.

Ist jetzt \(\varphi(x)\) irgend eine ganze Funktion eines Grades \(<n\), die für die \(n\) beliebig, aber voneinander verschieden gewählte\Sic{8} Werte \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) von \(x\) die Werte \(\varphi(\alpha_1)\), \(\varphi(\alpha_2)\), \(\cdots\), \(\varphi(\alpha_n)\) besitzt, so ist \(\varphi(x)\), wie wir eben sahen, durch diese \(n\) Werte \(\varphi(\alpha_1)\), \(\varphi(\alpha_2)\), \(\cdots\), \(\varphi(\alpha_n)\) bereits eindeutig bestimmt und in der Gestalt \Go{or-eq-108-5}{(5)} darstellbar. Ersetzen wir die Funktionen \(f_{\nu}(x)\) nach \Go{or-eq-107-1}{(1)} und teilen durch \(f(x)\), so ergibt sich der Satz: \emph{Jede echt gebrochene (\Go{or-f-FR1-9}{S. 9}) rationale Funktion, deren Nenner das Produkt \(f(x)\) von \(n\) verschiedenen linearen Funktionen \((x-\alpha_{\nu})\) ist, läßt sich in der Gestalt:}
\[\EqKey{or-eq-111-7}\frac{\varphi(x)}{f(x)}=\frac{\varphi(\alpha_1)}{(x-\alpha_1)f'(\alpha_1)}+\frac{\varphi(\alpha_2)}{(x-\alpha_2)f'(\alpha_2)}+\cdots+\frac{\varphi(\alpha_n)}{(x-\alpha_n)f'(\alpha_n)}\tag{7}\]
\emph{als Summe von \(n\) sogenannten „Partialbrüchen“ darstellen, deren einzelner konstanten Zähler und linearen Nenner hat.}

Diese Darstellung \Go{or-eq-111-7}{(7)} können wir auch leicht auf unecht gebrochene Funktion\Sic{9} übertragen. Hat die Zählerfunktion \(\varphi(x)\) einen Grad \(m\geqq n\), \NFolio{FR1}{33}während der Nenner die bisherige Funktion \(f(x)\) ist, so liefere die Division von \(\varphi(x)\) durch \(f(x)\) als Quotienten die ganze Funktion \(g(x)\) des Grades \((m-n)\) und als Rest die Funktion \(\varphi_1(x)\):
\[\EqKey{or-eq-112-8}\varphi(x)=g(x)f(x)+\varphi_1(x).\tag{8}\]
Die Darstellung \Go{or-eq-111-7}{(7)} beziehen wir dann auf \(\varphi_1(x)\), können aber eben zufolge \Go{or-eq-112-8}{(8)} die Werte \(\varphi_1(\alpha_\nu)\) durch die ihnen gleichen Werte \(\varphi(\alpha_\nu)\) ersetzen: \emph{Eine unecht gebrochene Funktion, deren Nenner das Produkt von \(n\) verschiedenen linearen Funktionen \((x-\alpha_\nu)\) ist, gestattet die Zerlegung in Partialbrüche:}
\[\EqKey{or-eq-112-9}\frac{\varphi(x)}{f(x)}=g(x)+\frac{\varphi(\alpha_1)}{(x-\alpha_1)f'(\alpha_1)}+\frac{\varphi(\alpha_2)}{(x-\alpha_2)f'(\alpha_2)}+\cdots+\frac{\varphi(\alpha_n)}{(x-\alpha_n)f'(\alpha_n)},\tag{9}\]
\emph{wo \(g(x)\) die bei der Division von \(\varphi(x)\) durch \(f(x)\) als Quotient auftretende ganze Funktion ist.}

Zur Aufstellung von ein paar bemerkenswerten Relationen setzen wir \(\varphi(x)=x^{m+1}\), unter \(m\) eine der Zahlen \(0\), \(1\), \(2\), \(\cdots\), \(n-2\) verstanden. Die linke Seite der zugehörigen Gleichung \Go{or-eq-111-7}{(7)} verschwindet für \(x=0\), wenn nicht der Fall \(m=0\) vorliegt und zugleich eine der Zahlen \(\alpha\), etwa \(\alpha_1\), gleich \(0\) ist. Für \(x=0\) aber gewinnt man aus \Go{or-eq-111-7}{(7)} die Relation:
\[\EqKey{or-eq-113-10}\frac{\alpha_1^{m}}{f'(\alpha_1)}+\frac{\alpha_2^{m}}{f'(\alpha_2)}+\cdots+\frac{\alpha_n^{m}}{f'(\alpha_n)}=0,\quad m=0,1,2,\cdots,n-2.\tag{10}\]
Aber auch in dem eben ausgeschlossenen Falle ist die Relation \Go{or-eq-113-10}{(10)} richtig. Für \(\varphi(x)=x\) und \(\alpha_1=0\) lautet nämlich die Gleichung \Go{or-eq-111-7}{(7)} so:
\[\frac{x}{f(x)}=\frac{1}{f_1(x)}=\frac{\alpha_2}{(x-\alpha_2)f'(\alpha_2)}+\frac{\alpha_3}{(x-\alpha_3)f'(\alpha_3)}+\cdots+\frac{\alpha_n}{(x-\alpha_n)f'(\alpha_n)}.\]
woraus wir für \(x=0\) ablesen:
\[\frac{1}{f_1(0)}=\frac{1}{f'(0)}=\frac{1}{f'(\alpha_1)}=-\frac{1}{f'(\alpha_2)}-\frac{1}{f'(\alpha_3)}-\cdots-\frac{1}{f'(\alpha_n)}.\]
Setzt man \(\varphi(x)=x^{n}\) in \Go{or-eq-112-8}{(8)} ein, so wird \(g(x)=1\), und die Gleichung \Go{or-eq-112-9}{(9)} liefert entsprechend:
\[\EqKey{or-xq-33-11}\frac{\alpha_1^{n-1}}{f'(\alpha_1)}+\frac{\alpha_2^{n-1}}{f'(\alpha_2)}+\cdots+\frac{\alpha_n^{n-1}}{f'(\alpha_n)}=1.\tag{11}\]

Der Vollständigkeit halber möge die Partialbruchzerlegung gleich auch noch in dem Falle durchgeführt werden, daß \(f(x)\) ein Produkt aus linearen Funktionen ist, die nicht mehr durchgehends verschieden sind. Die rationale Funktion setzen wir sogleich als echt gebrochen voraus, da sie anderenfalls nach dem Schlußsatze in \Go{or-1.1-s4}{§ 4}, \Go{or-f-FR1-9}{S. 9}, als Summe einer ganzen Funktion und einer echt gebrochenen Funktion des gleichen Nenners \(f(x)\) darstellbar ist. Wir setzen:
\[f(x)=(x-\alpha)^{\nu}f_1(x),\] \NFolio{FR1}{34}wo die Funktion \((n-\nu)^{\text{ten}}\) Grades \(f_1(x)\) den Teiler \((x-\alpha)\) nicht mehr enthält und \(\nu\) irgend eine natürliche Zahl ist. Dann gilt der Ansatz:
\[\varphi(x)-\frac{\varphi(\alpha)}{f_1(\alpha)}f_1(x)=(x-\alpha)\varphi_1(x),\]
da die links stehende Funktion, deren Grad höchstens \((n-1)\) ist, für \(x=\alpha\) verschwindet und also den Teiler \((x-\alpha)\) hat; der Quotient \(\varphi_1(x)\) ist eine ganze Funktion höchstens \((n-2)^{\text{ten}}\) Grades. Aus der letzten Gleichung folgt bei Division durch \((x-\alpha)^{\nu}f_1(x)\):
\[\EqKey{or-eq-114-12}\frac{\varphi(x)}{(x-\alpha)^{\nu}f_1(x)}=\frac{\varphi(\alpha)}{(x-\alpha)^{\nu}f_1(\alpha)}+\frac{\varphi_1(x)}{(x-\alpha)^{\nu-1}f_1(x)},\tag{12}\]
wo im ersten Gliede rechts ein erster \emph{„Partialbruch“ mit konstantem Zähler und einer Potenz der linearen Funktion \((x-\alpha)\) im Nenner} steht, im zweiten Gliede aber eine echt gebrochene Funktion folgt, die im Nenner einen Faktor \((x-\alpha)\) weniger hat als der links stehende Nenner. Wir können das zweite Glied nach derselben Methode behandeln und in gleicher Weise fortfahren. \emph{Als Ansatz der Partialbruchzerlegung, falls im Nenner höhere Potenzen linearer Funktionen auftreten, haben wir somit:}
\[\frac{\varphi(x)}{f(x)}=\frac{\varphi(\alpha)}{(x-\alpha)^{\nu}f_1(\alpha)}+\frac{\varphi_1(\alpha)}{(x-\alpha)^{\nu-1}f_1(\alpha)}+\cdots+\frac{\varphi_{\nu-1}(\alpha)}{(x-\alpha)f_1(\alpha)}+\frac{\varphi_{\nu}(x)}{f_1(x)}.\tag{13}\]
Die im letzten Gliede auftretende echt gebrochene Funktion ist dann in bezug auf die anderen linearen Faktoren entsprechend zu behandeln.

\Head{\SecKey{1.1-s15}\HeadMark{1.1-h115}{§ 15. Entwicklung gebrochener rationaler Funktionen}§ 15. Entwicklung gebrochener rationaler Funktionen.}
Die Division einer beliebigen Funktion \(m^{\text{ten}}\) Grades \(\varphi(x)\) durch eine solche vom \(n^{\text{ten}}\) Grade \(f(x)\) wurde bisher nur so weit getrieben, bis ein Rest mit einem Grade \(<n\) gewonnen ist. Setzt man das Verfahren weiter fort, so erscheinen Quotienten mit den Potenzen \(x^{-1}\), \(x^{-2}\), \(\cdots\), \(x^{-\nu}\), falls man noch \(\nu\) weitere Schritte des Divisionsverfahrens ausführt. Im Rest fällt bei jedem Schritt das höchste Glied fort, und es stellt sich ein weiteres Glied mit negativem Exponenten von \(x\) ein. Nach \(\nu\) Schritten liegt also ein Rest vor, der mit \(x^{\nu}\) multipliziert eine ganze Funktion \(\psi(x)\) höchstens \((n-1)^{\text{ten}}\) Grades liefert. Wir gelangen zu einer Entwicklung:
\[\EqKey{or-eq-116-1}\begin{aligned}\frac{\varphi(x)}{f(x)}=c_{-m+n}x^{m-n}+c_{-m+n+1}x^{m-n-1}+\cdots+c_{-1}x+c_0\\+\frac{c_1}{x}+\cdots+\frac{c_\nu}{x^{\nu}}+\frac{\psi(x)}{x^{\nu}f(x)}\end{aligned}\tag{1}\]
für die links stehende gebrochene rationale Funktion, wobei natürlich Glieder mit nicht-negativen Potenzexponenten nur dann auftreten, wenn links eine unecht gebrochene Funktion steht.

Es besteht der folgende Satz: \emph{Die Entwicklung} \Go{or-eq-116-1}{(1)} \emph{der links stehenden gebrochenen Funktion ist bereits eindeutig bestimmt durch die Angabe der natürlichen Zahl \(\nu\) und die Forderung, daß im letzten Gliede der Quotient} \NFolio{FR1}{35}\emph{einer echt gebrochenen rationalen Funktion und der Potenz \(x^{\nu}\) stehen soll.} Setzen wir nämlich:
\[\EqKey{or-eq-117-2}\frac{\varphi(x)}{f(x)}=c'_{-m+n}x^{m-n}+c'_{-m+n+1}x^{m-n-1}+\cdots+\frac{c'_\nu}{x^{\nu}}+\frac{1}{x^{\nu}}R(x),\tag{2}\]
unter \(R(x)\) eine echt gebrochene Funktion verstanden, so ergibt sich zunächst durch Multiplikation von \Go{or-eq-117-2}{(2)} mit \(x^{\nu}f(x)\), daß \(R(x)f(x)\) eine ganze Funktion \(\chi(x)\) ist. Der Grad von \(\chi(x)\) ist \(<n\), da \(R(x)\) eine echt gebrochene Funktion ist. Durch Subtraktion der Gleichungen \Go{or-eq-116-1}{(1)} und \Go{or-eq-117-2}{(2)} voneinander und Multiplikation mit \(x^{\nu}\) folgt nun:
\[(c'_{-m+n}-c_{-m+n})x^{m-n+\nu}+\cdots+(c'_{\nu-1}-c_{\nu-1})x+(c'_\nu-c_\nu)=\frac{\psi(x)-\chi(x)}{f(x)}.\]
Also hat die Funktion \([\psi(x)-\chi(x)]\) den Teiler \(f(x)\). Da sie aber den Grad \(n\) des Nenners \(f(x)\) nicht erreicht, so ist sie die identisch verschwindende Funktion; es gilt also:
\[\chi(x)=\psi(x),\quad c'_{-m+n}=c_{-m+n},\quad\cdots,\quad c'_\nu=c_\nu.\]
womit der Satz bewiesen ist.

Es seien nun:
\[\EqKey{or-eq-118-3}\left\{\begin{aligned}&c_{-k}x^{k}+c_{-k+1}x^{k-1}+\cdots+c_0+\frac{c_1}{x}+\cdots+\frac{c_\nu}{x^{\nu}}+\frac{1}{x^{\nu}}R(x),\\&d_{-l}x^{l}+d_{-l+1}x^{l-1}+\cdots+d_0+\frac{d_1}{x}+\cdots+\frac{d_\mu}{x^{\mu}}+\frac{1}{x^{\mu}}S(x)\end{aligned}\right.\tag{3}\]
mit echt gebrochenen \(R(x)\), \(S(x)\) Entwicklungen \Go{or-eq-116-1}{(1)} für irgend zwei gebrochene Funktionen. Gilt etwa \(\mu\geqq\nu\), so setze man:
\[\frac{1}{x^{\mu}}S(x)=\frac{1}{x^{\nu}}\cdot\frac{S(x)}{x^{\mu-\nu}},\quad\frac{d_{\nu+i}}{x^{\nu+i}}=\frac{1}{x^{\nu}}\cdot\frac{d_{\nu+i}}{x^{i}},\quad i=1,2,\cdots\]
und beachte, daß die Summe von zwei oder mehreren echt gebrochenen Funktionen stets wieder eine echt gebrochene Funktion ist. Die Summe der Ausdrücke \Go{or-eq-118-3}{(3)} können wir dann in die Gestalt setzen:
\[\cdots+\frac{c_1+d_1}{x}+\cdots+\frac{c_\nu+d_\nu}{x^{\nu}}+\frac{1}{x^{\nu}}T(x),\]
wo \(T(x)\) wieder echt gebrochen ist. Man überträgt die Betrachtung leicht auf Summen von mehr als zwei Ausdrücken \Go{or-eq-118-3}{(3)}. Mit Rücksicht auf den obigen Satz folgt: \emph{Sind für zwei oder mehr gebrochene Funktionen Entwicklungen} \Go{or-eq-116-1}{(1)} \emph{gegeben, die mit den Exponenten \(\nu\), \(\mu\), \(\lambda\), \(\cdots\) schließen, so gewinnt man durch Addition und Zusammenfassung gleicher Potenzen von \(x\) die Entwicklung} \Go{or-eq-116-1}{(1)} \emph{für die Summe der gegebenen Funktionen bis zum kleinsten unter den Exponenten \(\nu\), \(\mu\), \(\lambda\), \(\cdots\).}

Als Beispiel einer Entwicklung \Go{or-eq-116-1}{(1)} diene:
\[\EqKey{or-eq-119-4}\frac{1}{x-\alpha}=\frac{1}{x}+\frac{\alpha}{x^{2}}+\frac{\alpha^{2}}{x^{3}}+\cdots+\frac{\alpha^{\nu-1}}{x^{\nu}}+\frac{1}{x^{\nu}}\frac{\alpha^{\nu}}{x-\alpha}.\tag{4}\] \NFolio{FR1}{36}Für die in \Go{or-eq-112-9}{(9)}, \Go{or-1.1-s14}{§ 14} (\Go{or-f-FR1-33}{S. 33}), dargestellte Funktion würden wir demnach eine Entwicklung \Go{or-eq-116-1}{(1)} haben, in der die Koeffizienten \(c_1\), \(c_2\), \(\cdots\), \(c_\nu\) folgende Werte haben:
\[c_1=\sum_{i=1}^{n}\frac{\varphi(\alpha_i)}{f'(\alpha_i)},\quad c_2=\sum_{i=1}^{n}\frac{\alpha_i\varphi(\alpha_i)}{f'(\alpha_i)},\quad\cdots,\quad c_\nu=\sum_{i=1}^{n}\frac{\alpha_i^{\nu-1}\varphi(\alpha_i)}{f'(\alpha_i)}.\tag{5}\]
Ist insbesondere \(\varphi(x)\) die Ableitung \(f'(x)\) von \(f(x)\), so sind die \(c_1\), \(c_2\), \(\cdots\) die Summen der Potenzen der \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\):
\[c_1=n,\quad c_2=\sum_{i=1}^{n}\alpha_i,\quad c_3=\sum_{i=1}^{n}\alpha_i^{2},\quad\cdots,\quad c_\nu=\sum_{i=1}^{n}\alpha_i^{\nu-1}.\tag{6}\]

Man kann auch einen Satz über Multiplikation zweier Ausdrücke \Go{or-eq-118-3}{(3)} aufstellen, wobei man \(\mu\) und \(\nu\) den Bedingungen \(\mu>k\), \(\nu>l\) entsprechend gewählt denke. Es gelte etwa \(\mu-k\geqq\nu-l\). Beim Ausmultiplizieren der Ausdrücke \Go{or-eq-118-3}{(3)} und Anordnung nach abfallenden Potenzen von \(x\) notieren wir zunächst die Glieder mit den Potenzen \(x^{k+l}\), \(x^{k+l-1}\), \(\cdots\), \(x^{-(\nu-l)}\), deren Koeffizienten sich aus den \(c\), \(d\) entsprechend der Regel \Go{or-eq-19-2}{(2)}, \Go{or-1.1-s1}{§ 1} (\Go{or-f-FR1-4}{S. 4}), berechnen. Alle übrigen Glieder lassen sich dann als Produkte von \(x^{-(\nu-l)}\) mit echt gebrochenen Funktionen anschreiben. Hieraus ergibt sich der Satz: \emph{Sind in} \Go{or-eq-118-3}{(3)} \emph{Entwicklungen} \Go{or-eq-116-1}{(1)} \emph{mit \(\mu>k\), \(\nu>l\) für zwei rationale Funktionen vorgelegt, so gilt bei der Annahme \(\mu-k\geqq\nu-l\) für das Produkt dieser Funktionen die Entwicklung:}
\[e_{-k-l}x^{k+l}+e_{-k-l+1}x^{k+l-1}+\cdots+\frac{e_{\nu-l}}{x^{\nu-l}}+\frac{1}{x^{\nu-l}}U(x),\tag{7}\]
\emph{wo sich die Koeffizienten \(e\) aus den \(c\), \(d\) in den Gestalten:}
\[\begin{gathered}e_{-k-l+i}=c_{-k}d_{-l+i}+c_{-k+1}d_{-l+i-1}+\cdots+c_{-k+i}d_{-l},\\i=0,1,2,\cdots,\nu+k\end{gathered}\tag{8}\]
\emph{berechnen und \(U(x)\) eine echt gebrochene Funktion ist.}

\Head{\SecKey{1.1-s16}\HeadMark{1.1-h121}{§ 16. Bezeichnung ganzer Funktionen mehrerer Variablen}§ 16. Bezeichnung ganzer Funktionen mehrerer Variablen.}
Eine rationale ganze Funktion von \(m\) Variablen \(x\), \(y\), \(z\), \(\cdots\), hatten wir in \Go{or-eq-21-3}{(3)}, \Go{or-1.1-s1}{§ 1} (\Go{or-f-FR1-5}{S. 5}), durch:
\[\EqKey{or-eq-122-1}f(x,y,z,\cdots)=\sum_{\lambda,\mu,\cdots}a_{\lambda,\mu,\nu,\cdots}x^{\lambda}y^{\mu}z^{\nu}\cdots\tag{1}\]
bezeichnet; wir denken dabei alle Glieder mit derselben Exponentenreihe \(\lambda\), \(\mu\), \(\nu\), \(\cdots\) in eins zusammengefaßt. Die Summe \((\lambda+\mu+\nu+\cdots)\) heißt der \emph{Grad} des Gliedes. Ist der höchste in \Go{or-eq-122-1}{(1)} rechts auftretende Grad \(n\), so heißt \(f(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\) eine \emph{Funktion \(n^{\text{ten}}\) Grades}. Treten in \Go{or-eq-122-1}{(1)} rechts alle Systeme nicht-negativer ganzer Zahlen \(\lambda\), \(\mu\), \(\nu\), \(\cdots\), die der Bedingung:
\[\EqKey{or-eq-122-2}\lambda+\mu+\nu+\cdots\leqq n\tag{2}\]
genügen, mit unbestimmt bleibenden Koeffizienten \(a\) auf, so sprechen wir von der „allgemeinen Gestalt“ der ganzen Funktion \(n^{\text{ten}}\) Grades von \(m\) Variablen.

\NFolio{FR1}{37}Die Anzahl der Glieder einer solchen Funktion bezeichnen wir durch das Symbol \((m,n)\). Dann gilt erstlich \((1,n)=n+1\) und \((m,1)=m+1\); denn für \(m=1\) haben wir die bisher betrachteten ganzen Funktionen \(f(x)\) einer Variablen und für \(n=1\) eine Funktion ersten Grades oder lineare Funktion von \(m\) Variablen \(x\), \(y\), \(z\), \(\cdots\), die neben den Gliedern mit \(x\), \(y\), \(z\), \(\cdots\) noch ein Absolutglied hat. Für die Anzahlen \((m,n)\) gilt, falls \(m>1\), \(n>1\) ist, die Regel:
\[\EqKey{or-eq-123-3}(m,n)=(m,n-1)+(m-1,n).\tag{3}\]
Sondern wir nämlich in der allgemeinen Gestalt einer ganzen Funktion \(n^{\text{ten}}\) Grades von \(m\) Variablen aus allen Gliedern, die \(x\) mindestens in erster Potenz enthalten, diesen Faktor \(x\) ab, so tritt in die Klammer eine ganze Funktion \((n-1)^{\text{ten}}\) Grades von \(m\) Variablen mit \((m,n-1)\) Gliedern, während der Rest eine Funktion \(n^{\text{ten}}\) Grades der \((m-1)\) Variablen \(y\), \(z\), \(\cdots\) mit \((m-1,n)\) Gliedern darstellt. Allgemein ist \((m,n)\) dem folgenden Binomialkoeffizienten gleich:
\[\EqKey{or-eq-123-4}(m,n)=\frac{(m+n)!}{m!\,n!}=\binom{m+n}{m}=\binom{m+n}{n},\tag{4}\]
wie man durch wiederholte Anwendung des Schlusses der vollständigen Induktion zeigen kann. Erstlich bewährt sich die Angabe \Go{or-eq-123-4}{(4)}, falls eine der Zahlen \(m\), \(n\) gleich \(1\) ist. Zweitens gilt die Regel \Go{or-eq-123-3}{(3)} für die in \Go{or-eq-123-4}{(4)} gegebenen Zahlen \((m,n)\), da sie auf die bekannte Regel \Go{or-eq-70-5}{(5)}, \Go{or-1.1-s9}{§ 9} (\Go{or-f-FR1-18}{S. 18}), für Binomialkoeffizienten zurückkommt. Man denke sich nun die Zahlen \((1,n)\), \((2,n)\), \((3,n)\), \(\cdots\) in eine Zeile geschrieben und ordne die den Werten \(n=1\), \(2\), \(3\), \(\cdots\) entsprechenden Zeilen untereinander. Die Regel \Go{or-eq-123-4}{(4)} sei bereits bewiesen für die \((m-1)\) ersten Zahlen \((1,n)\), \((2,n)\), \(\cdots\) \((m-1,n)\) der \(n^{\text{ten}}\) Zeile\Fn{Für \(m=2\) trifft dies immer zu, da \((1,n)=n+1\) gilt.} und außerdem für alle voraufgehenden Zeilen. Dann folgt für \((m,n)\) aus \Go{or-eq-123-3}{(3)}:
\[(m,n)=\frac{(m+n-1)!}{m!(n-1)!}+\frac{(m+n-1)!}{(m-1)!n!}=\frac{(m+n)!}{m!n!},\]
so daß die Darstellung \Go{or-eq-123-4}{(4)} auch für \((m,n)\) gültig ist. Die allgemeine Gültigkeit der Angabe \Go{or-eq-123-4}{(4)} ist damit einleuchtend.

Kommen in \Go{or-eq-122-1}{(1)} rechts nur Glieder \(n^{\text{ten}}\) Grades vor, so heißt die Funktion \emph{homogen}, anderenfalls \emph{nicht-homogen}. Eine homogene Funktion wird auch als eine \emph{Form} bezeichnet. In den niedersten Fällen \(m=2\), \(3\), \(4\) spricht man von \emph{binären}, \emph{ternären} und \emph{quaternären Formen} und gebraucht für die niedersten Grade \(n=1\), \(2\), \(3\), \(4\) die Bezeichnungen der \emph{linearen}, \emph{quadratischen}, \emph{kubischen} und \emph{biquadratischen Formen}. Für eine Form \(n^{\text{ten}}\) Grades tritt an Stelle der Bedingung \Go{or-eq-122-2}{(2)} die Gleichung:
\[\EqKey{or-eq-124-5}\lambda+\mu+\nu+\cdots=n.\tag{5}\]
Treten in der Form \Go{or-eq-122-1}{(1)} alle Systeme nicht-negativer ganzer Zahlen \(\lambda\), \(\mu\), \(\nu\), \(\cdots\), die der Gleichung \Go{or-eq-124-5}{(5)} genügen, mit unbestimmten \(a\) auf, so sprechen wir von der „allgemeinen Gestalt“ der Form \(n^{\text{ten}}\) Grades von \(m\) Variablen.

\NFolio{FR1}{38}Trägt man in eine nicht-homogene Funktion \(n^{\text{ten}}\) Grades \Go{or-eq-122-1}{(1)} für die \(m\) Variablen \(x\), \(y\), \(z\), \(\cdots\), \(u\) die Quotienten:
\[\EqKey{or-eq-125-6}x=\frac{x_1}{x_0},\quad y=\frac{x_2}{x_0},\quad z=\frac{x_3}{x_0},\quad\cdots,\quad u=\frac{x_m}{x_0}\tag{6}\]
ein und setzt den Faktor \(x_0^{n}\) hinzu, so entsteht in:
\[x_0^{n}\cdot f\left(\frac{x_1}{x_0},\frac{x_2}{x_0},\cdots,\frac{x_m}{x_0}\right)=\varphi(x_0,x_1,x_2,\cdots,x_m)\tag{7}\]
eine Form \(n^{\text{ten}}\) Grades von \((m+1)\) Variablen. Umgekehrt liefert jede solche Form nach Heraushebung und Fortnahme des Faktors \(x_0^{n}\) eine ganze Funktion \(n^{\text{ten}}\) Grades der \(m\) Variablen \Go{or-eq-125-6}{(6)}. Es folgt: \emph{Eine Form \(n^{\text{ten}}\) Grades von \((m+1)\) Variablen hat in der allgemeinen Gestalt \((m,n)\) Glieder.}

Faßt man im Ausdruck \Go{or-eq-122-1}{(1)} einer Funktion \(n^{\text{ten}}\) Grades von \(m\) Variablen die Glieder gleichen Grades zusammen, so stellt sich die Funktion als eine Summe von Formen der Grade \(n\), \(n-1\), \(n-2\), \(\cdots\), \(1\) und einer Konstanten dar. Die letztere können wir als eine Form nullten Grades auffassen und setzen entsprechend \((m,0)=1\) in Übereinstimmung mit \Go{or-eq-123-4}{(4)}\Fn{Nach \Go{or-f-FR1-18}{S. 18} ist \(0!=1\).}. Hieraus ergibt sich:
\[(m,n)=(m-1,0)+(m-1,1)+(m-1,2)+\cdots+(m-1,n),\tag{8}\]
eine Regel, die auch für \(m=1\) richtig ist, wenn wir wieder in Übereinstimmung mit \Go{or-eq-123-4}{(4)} das Symbol \((0,n)=1\) setzen. In Binomialkoeffizienten umgeschrieben kommen wir auf die Regel \Go{or-eq-74-11}{(11)}, \Go{or-1.1-s9}{§ 9} (\Go{or-f-FR1-19}{S. 19}), zurück\Fn{Beiläufig sei darauf hingewiesen, daß die Zahlen \((m,0)\), \((m,1)\), \((m,2)\), \(\cdots\) im Sinne von \Go{or-1.1-s11}{§ 11} (\Go{or-f-FR1-23}{S. 23} ff.) eine arithmetische Reihe \(m^{\text{ter}}\) Ordnung bilden, deren erzeugende Funktion \(\binom{x+m}{m}\) ist, wo das letzte Klammersymbol durch \Go{or-eq-78-1}{(1)}, \Go{or-1.1-s10}{§ 10} (\Go{or-f-FR1-20}{S. 20}), erklärt ist.}.

Wie \Go{or-f-FR1-30}{S. 30} für den Fall \(m=1\) ausgeführt wurde, so kann es auch für beliebiges \(m\) gelegentlich vorteilhaft sein, den Ausdruck der Funktion \(f(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\) mit den Polynomialkoeffizienten der \(n^{\text{ten}}\) Potenz anzuschreiben. Man hat dann, je nachdem es sich um eine homogene oder nicht-homogene Funktion \(f(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\) handelt, in \Go{or-eq-122-1}{(1)} rechts hinter dem Summenzeichen den Faktor:
\[\binom{n}{\lambda,\mu,\nu,\cdots}\text{ bzw. }\binom{n}{n-\lambda-\mu-\nu-\cdots,\lambda,\mu,\nu,\cdots}\tag{9}\]
mit \(m\) bzw. \((m+1)\) tiefstehenden Zahlen aufzunehmen, wobei das Klammersymbol durch \Go{or-eq-95-4}{(4)}, \Go{or-1.1-s12}{§ 12} (\Go{or-f-FR1-27}{S. 27}), zu erklären ist.

\Head{\SecKey{1.1-s17}\HeadMark{1.1-h128}{§ 17. Ableitungen ganzer Funktionen mehrerer Variablen}§ 17. Ableitungen ganzer Funktionen mehrerer Variablen.}
Man setze in \Go{or-eq-122-1}{(1)}, \Go{or-1.1-s16}{§ 16} (\Go{or-f-FR1-36}{S. 36}), an Stelle der \(x\), \(y\), \(z\), \(\cdots\) die Binome \((x+\xi)\), \((y+\eta)\), \((z+\zeta)\), \(\cdots\), unter \(\xi\), \(\eta\), \(\zeta\), \(\cdots\) weitere \(m\) Variablen verstanden:
\[\EqKey{or-eq-129-1}f(x+\xi,y+\eta,z+\zeta,\cdots)=\sum_{\lambda,\mu,\cdots}a_{\lambda,\mu,\nu,\cdots}(x+\xi)^{\lambda}(y+\eta)^{\mu}(z+\zeta)^{\nu}\cdots.\tag{1}\] \NFolio{FR1}{39}Setzt man den hier vorliegenden Ausdruck, als Funktion \(n^{\text{ten}}\) Grades der \(m\) Variablen \(\xi\), \(\eta\), \(\zeta\), \(\cdots\) aufgefaßt, in die geordnete Gestalt:
\[\sum_{\alpha,\beta,\cdots}A_{\alpha,\beta,\gamma,\cdots}\xi^{\alpha}\eta^{\beta}\zeta^{\gamma}\cdots,\quad\alpha+\beta+\gamma+\cdots\leqq n,\]
so ist der einzelne Koeffizient \(A_{\alpha,\beta,\gamma,\cdots}\) durch die vorgelegte Funktion \(f(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\) und das Zahlsystem \(\alpha\), \(\beta\), \(\gamma\), \(\cdots\) eindeutig bestimmt. Das Produkt der natürlichen Zahl \(\alpha!\cdot\beta!\cdot\gamma!\cdots\) und des Koeffizienten \(A_{\alpha,\beta,\gamma,\cdots}\) wird eine \emph{abgeleitete Funktion} oder \emph{Ableitung} der Funktion \(f(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\) genannt und durch \(D_{\alpha,\beta,\gamma,\cdots}f(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\) bezeichnet:
\[\EqKey{or-eq-129-2}\alpha!\cdot\beta!\cdot\gamma!\cdots A_{\alpha,\beta,\gamma,\cdots}=D_{\alpha,\beta,\gamma,\cdots}f(x,y,z,\cdots);\tag{2}\]
die Summe \((\alpha+\beta+\gamma+\cdots)\) heißt die \emph{Ordnung} der Ableitung. Bei Benutzung dieser Bezeichnung haben wir für \(f(x+\xi,y+\eta,\cdots)\) die Darstellung:
\[\EqKey{or-eq-129-3}f(x+\xi,y+\eta,\cdots)=\sum_{\alpha,\beta,\cdots}D_{\alpha,\beta,\cdots}f(x,y,\cdots)\frac{\xi^{\alpha}\eta^{\beta}\cdots}{\alpha!\beta!\cdots},\quad\alpha+\beta+\cdots\leqq n,\tag{3}\]
wo sich die Summe auf alle Systeme nicht-negativer ganzer Zahlen \(\alpha\), \(\beta\), \(\cdots\) bezieht, die die zugefügte Bedingung erfüllen.

Um einen entwickelten Ausdruck der Ableitung \Go{or-eq-129-2}{(2)} zu gewinnen, beachte man, daß das in \Go{or-eq-129-1}{(1)} hinter dem Summenzeichen stehende Glied als Beitrag zum Koeffizienten \(A_{\alpha,\beta,\gamma,\cdots}\) des einzelnen Produktes \(\xi^{\alpha}\eta^{\beta}\zeta^{\gamma}\cdots\) den Ausdruck liefert:
\[\EqKey{or-eq-130-4}\left\{\begin{aligned}&a_{\lambda,\mu,\nu,\cdots}\binom{\lambda}{\alpha}\binom{\mu}{\beta}\binom{\nu}{\gamma}\cdots x^{\lambda-\alpha}y^{\mu-\beta}z^{\nu-\gamma}\cdots\\&\quad=\frac{1}{\alpha!\cdot\beta!\cdots}a_{\lambda,\mu,\cdots}\lambda(\lambda-1)\cdots(\lambda-\alpha+1)\\&\quad\cdot\mu(\mu-1)\cdots(\mu-\beta+1)\cdots x^{\lambda-\alpha}y^{\mu-\beta}\cdots,\end{aligned}\right.\tag{4}\]
der immer dann gleich \(0\) ist, wenn mindestens eine der Zahlen \(\alpha\), \(\beta\), \(\gamma\), \(\cdots\) die bezügliche Zahl \(\lambda\), \(\mu\), \(\nu\), \(\cdots\) übersteigt. Der entwickelte Ausdruck der Ableitung \Go{or-eq-129-2}{(2)} ist demnach:
\[\EqKey{or-eq-130-5}\begin{aligned}D_{\alpha,\beta,\cdots}f(x,y,\cdots)=\sum_{\lambda,\mu,\cdots}&a_{\lambda,\mu,\cdots}\lambda(\lambda-1)\cdots(\lambda-\alpha+1)\\&\cdot\mu(\mu-1)\cdots(\mu-\beta+1)\cdots x^{\lambda-\alpha}y^{\mu-\beta}\cdots.\end{aligned}\tag{5}\]
Die Ableitung entsteht also aus der ursprünglichen Funktion, indem gleichzeitig \(x^{\lambda}\), \(y^{\mu}\), \(\cdots\) im Ausdruck \Go{or-eq-122-1}{(1)} von \(f(x,y,\cdots)\) ersetzt werden durch:
\[\lambda(\lambda-1)\cdots(\lambda-\alpha+1)x^{\lambda-\alpha},\quad\mu(\mu-1)\cdots(\mu-\beta+1)y^{\mu-\beta},\cdots,\]
wobei indessen für jede verschwindende Zahl \(\alpha\), \(\beta\), \(\cdots\) die betreffende Potenz \(x^{\lambda}\), \(y^{\mu}\), \(\cdots\) unverändert zu bleiben hat, entsprechend der linken Seite von \Go{or-eq-130-4}{(4)}. Insbesondere ist die Ableitung nullter Ordnung \(D_{0,0,\cdots}f\) gleich der ursprünglichen Funktion.

Die Glieder \(k^{\text{ten}}\) Grades in \Go{or-eq-129-3}{(3)} rechts haben als Koeffizienten die Ableitungen der Ordnung \(k=\alpha+\beta+\cdots\). Aus den Abzählungen von \Go{or-1.1-s16}{§ 16} \NFolio{FR1}{40}(\Go{or-f-FR1-37}{S. 37}) ergibt sich somit: \emph{Bei einer Funktion \(n^{\text{ten}}\) Grades von \(m\) Variablen gibt es \((m-1,k)=\binom{m+k-1}{k}\) verschiedene Ableitungen \(k^{\text{ter}}\) Ordnung, die Funktionen \((n-k)^{\text{ten}}\) Grades sind.} Die \(m\) Ableitungen erster Ordnung schreibt man auch so:
\[D_{1,0,0,\cdots}f=f'_x,\quad D_{0,1,0,\cdots}f=f'_y,\cdots,\tag{6}\]
wo der Kürze halber die Argumente fortgelassen sind. Entsprechend schreibt man die \(\frac{1}{2}m(m+1)\) Ableitungen zweiter Ordnung:
\[D_{2,0,0,\cdots}f=f''_{xx},\cdots,\quad D_{1,1,0\cdots}f=f''_{xy},\cdots.\tag{7}\]
Die \((m-1,n)\) Ableitungen \(n^{\text{ter}}\) Ordnung sind konstant; sie werden in der Gestalt \(\alpha!\beta!\gamma!\cdots\cdot a_{\alpha,\beta,\gamma,\cdots}\) von den die Bedingung \(\alpha+\beta+\gamma+\cdots=n\) erfüllenden Koeffizienten in \Go{or-eq-122-1}{(1)} rechts geliefert. Man könnte unter Beibehaltung der Formel \Go{or-eq-130-5}{(5)} auch noch für die übrigen Systeme nicht-negativer ganzer Zahlen \(\alpha\), \(\beta\), \(\gamma\), \(\cdots\) Ableitungen mit Ordnungen \(k>n\) erklären; doch würden diese durchweg gleich \(0\) sein.

Die vorstehenden Darlegungen kommen für \(m=1\) auf die Entwicklungen in \Go{or-1.1-s13}{§ 13} (\Go{or-f-FR1-28}{S. 28} ff.) zurück. Auch die damaligen Regeln \Go{or-eq-100-6}{(6)} ff. gelten hier wieder. Erstlich bestehen für irgend eine unserer Ableitungen \(D_{\alpha,\beta,\cdots}\), die wir kurz durch \(D\) andeuten, die Regeln:
\[\left\{\begin{gathered}D[c\cdot f(x,y,\cdots)]=c\cdot Df(x,y,\cdots),\\D[f(x,y,\cdots)+g(x,y,\cdots)]=Df(x,y,\cdots)+Dg(x,y,\cdots).\end{gathered}\right.\tag{8}\]
Sodann findet man bei wiederholter Bildung von Ableitungen:
\[D_{\alpha',\beta',\gamma',\cdots}[D_{\alpha,\beta,\gamma,\cdots}f(x,y,z,\cdots)]=D_{\alpha+\alpha',\beta+\beta',\gamma+\gamma',\cdots}f(x,y,z,\cdots).\tag{9}\]

Die \(D_{\alpha,\beta,\cdots}f(x,\penalty300 y,\penalty300 \cdots)\) sind die „\emph{partiellen Ableitungen}“ oder „\emph{partiellen Differentialquotienten}“ der Differentialrechnung und werden als solche, unter \(k\) die Ordnung verstanden, in der Gestalt:
\[\EqKey{or-eq-133-10}D_{\alpha,\beta,\gamma,\cdots}f(x,y,z,\cdots)=\frac{\partial^{k}f(x,y,z,\cdots)}{\partial x^{\alpha}\partial y^{\beta}\partial z^{\gamma}\cdots}\tag{10}\]
geschrieben. Die Gleichung \Go{or-eq-129-3}{(3)} liefert die „\emph{Taylorsche Formel}“ der Differentialrechnung für unsere ganzen Funktionen \(f(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\).

\Head{\SecKey{1.1-s18}\HeadMark{1.1-h134}{§ 18. Sätze über homogene Funktionen}§ 18. Sätze über homogene Funktionen.}
Eine homogene Funktion oder Form \(n^{\text{ten}}\) Grades von \(m\) Variablen \(\varphi(x_1,\penalty300 x_2,\penalty300 \cdots,\penalty300 x_m)\) hat lauter Glieder \(n^{\text{ten}}\) Grades. Für eine solche Form gilt demnach die Regel:
\[\EqKey{or-eq-135-1}\varphi(tx_1,tx_2,\cdots,tx_m)=t^{n}\varphi(x_1,x_2,\cdots,x_m),\tag{1}\]
wenn \(t\) eine beliebige Zahl ist. Trägt man in den Ausdruck der Form statt \(x_1\), \(x_2\), \(\cdots\) die Binome \(x_1+y_1\), \(x_2+y_2\), \(\cdots\) ein und entwickelt nach Potenzen der \(y\), so gilt nach der Taylorschen Formel:
\[\EqKey{or-eq-135-2}\varphi(x_1+y_1,x_2+y_2,\cdots)=\sum_{\alpha_1,\alpha_2\cdots}\frac{y_1^{\alpha_1}y_2^{\alpha_2}\cdots}{\alpha_1!\alpha_2!\cdots}D_{\alpha_1,\alpha_2,\cdots}\varphi(x_1,x_2,\cdots),\tag{2}\] \NFolio{FR1}{41}wo sich die Summe auf alle Systeme nicht-negativer ganzer Zahlen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_m\) bezieht, die der Bedingung:
\[\alpha_1+\alpha_2+\cdots+\alpha_m\leqq n\]
genügen. Man trage insbesondere \(y_1=tx_1\), \(y_2=tx_2\), \(\cdots\) ein und findet bei Benutzung der Regel \Go{or-eq-135-1}{(1)}:
\[(1+t)^{n}\varphi(x_1,x_2,\cdots)=\sum_{\alpha_1,\alpha_2,\cdots}\frac{(tx_1)^{\alpha_1}(tx_2)^{\alpha_2}\cdots}{\alpha_1!\alpha_2!\cdots}D_{\alpha_1,\alpha_2,\cdots}\varphi(x_1,x_2,\cdots).\]
Ordnen wir rechts und links nach ansteigenden Potenzen von \(t\), so läßt sich sowohl links wie rechts der Koeffizient einer beliebigen Potenz \(t^{\nu}\) leicht angeben. Durch Gleichsetzung der beiderseitigen Ausdrücke dieses Koeffizienten ergibt sich der nach \Sp{Euler} benannte Satz: \emph{Für eine homogene Funktion \(n^{\text{ten}}\) Grades \(\varphi(x_1,\penalty300 x_2,\penalty300 \cdots,\penalty300 x_m)\) gilt die Gleichung:}
\[\EqKey{or-eq-135-3}\sum_{\alpha_1,\alpha_2,\cdots}\frac{x_1^{\alpha_1}x_2^{\alpha_2}\cdots}{\alpha_1!\alpha_2!\cdots}D_{\alpha_1,\alpha_2,\cdots}\varphi(x_1,x_2,\cdots)=\binom{n}{\nu}\varphi(x_1,x_2,\cdots),\tag{3}\]
\emph{wo \(\nu\) eine der Zahlen \(1\), \(2\), \(\cdots\), \(n\) ist und die Summe sich auf alle Systeme nicht-negativer ganzer Zahlen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_m\) bezieht, die der Gleichung:}
\[\EqKey{or-eq-135-4}\alpha_1+\alpha_2+\cdots+\alpha_m=\nu\tag{4}\]
\emph{genügen.} Für \(\nu=1\) folgt bei Fortlassung der Argumente als Ausdruck dieses „Eulerschen Satzes von den homogenen Funktionen“:
\[\EqKey{or-eq-135-5}x_1\varphi'_{x_1}+x_2\varphi'_{x_2}+\cdots+x_m\varphi'_{x_m}=n\varphi.\tag{5}\]
Man kann den Satz in dieser einfachsten Gestalt auf die Formen \((n-1)^{\text{ten}}\) Grades \(\varphi'_{x_i}\) anwenden und würde so von \Go{or-eq-135-5}{(5)} aus zum Satze für \(\nu=2\) gelangen. Auch könnte man so auf induktivem Wege weiter gehen zu \(\nu=3\), \(4\), \(\cdots\).

Die Summe derjenigen Glieder in \Go{or-eq-135-2}{(2)} rechts, bei denen die Gleichung \Go{or-eq-135-4}{(4)} zutrifft, heißt \emph{die \(\nu^{\text{te}}\) Polare der Form \(\varphi\) für das Wertsystem \(y_1\), \(y_2\), \(\cdots\), \(y_m\)} und soll durch \(\varphi_\nu(x_1,\penalty300 x_2,\penalty300 \cdots|y_1,\penalty300 y_2,\penalty300 \cdots)\) bezeichnet werden:
\[\EqKey{or-eq-136-6}\varphi_\nu(x_1,x_2,\cdots|y_1,y_2,\cdots)=\sum_{\alpha_1,\alpha_2,\cdots}\frac{y_1^{\alpha_1}y_2^{\alpha_2}\cdots}{\alpha_1!\alpha_2!\cdots}D_{\alpha_1,\alpha_2,\cdots}\varphi(x_1,x_2,\cdots),\tag{6}\]
wo sich die Summe auf alle Systeme nicht-negativer Zahlen \(\alpha_1\), \(\alpha_2\), \(\cdots\) bezieht, die der Gleichung \Go{or-eq-135-4}{(4)} genügen. Diese Polare ist eine Form \(\nu^{\text{ten}}\) Grades der \(y_1\), \(y_2\), \(\cdots\) und eine solche \((n-\nu)^{\text{ten}}\) Grades der \(x_1\), \(x_2\), \(\cdots\). Zufolge \Go{or-eq-135-3}{(3)} gilt die Regel:
\[\EqKey{or-eq-136-7}\varphi_\nu(x_1,x_2,\cdots|x_1,x_2,\cdots)=\binom{n}{\nu}\varphi(x_1,x_2,\cdots).\tag{7}\]
Zur Vermeidung umständlicher Schreibweise bezeichnen wir die Polare \Go{or-eq-136-6}{(6)} gelegentlich durch \(\varphi_\nu(x|y)\) und die Form \(\varphi(x_1,x_2,\cdots)\) durch \(\varphi(x)\). Dann läßt sich z. B. die Formel \Go{or-eq-135-2}{(2)} so schreiben:
\[\EqKey{or-eq-136-8}\varphi(x+y)=\varphi(x)+\varphi_1(x|y)+\varphi_2(x|y)+\cdots+\varphi_n(x|y).\tag{8}\] \NFolio{FR1}{42}Hier erscheinen im einzelnen Summengliede \(\varphi_\nu(x|y)\) alle die bei der Entwicklung von \(\varphi(x+y)\) sich einstellenden Glieder zusammengefaßt, die in den \(y_1\), \(y_2\), \(\cdots\) vom \(\nu^{\text{ten}}\) und in den \(x_1\), \(x_2\), \(\cdots\) vom \((n-\nu)^{\text{ten}}\) Grade sind. Es liegt also in \Go{or-eq-136-8}{(8)} rechts die Entwicklung von \(\varphi(x+y)\) nach ansteigenden Graden in den \(y\) vor. Vertauschen wir die beiden Variablensysteme, so bleibt die linke Seite unverändert. Also ist auch in:
\[\varphi(x+y)=\varphi_n(y|x)+\varphi_{n-1}(y|x)+\cdots+\varphi_1(y|x)+\varphi(y)\]
die Entwicklung von \(\varphi(x+y)\) nach ansteigenden Graden in den \(y\) gewonnen. Der Vergleich mit \Go{or-eq-136-8}{(8)} ergibt den Satz: \emph{Für die Polaren} \Go{or-eq-136-6}{(6)} \emph{gelten die Regeln:}
\[\EqKey{or-eq-136-9}\varphi_\nu(y_1,y_2,\cdots|x_1,x_2,\cdots)=\varphi_{n-\nu}(x_1,x_2,\cdots|y_1,y_2,\cdots),\tag{9}\]
\emph{wobei für \(\nu=n\) rechter Hand \(\varphi_0(x|y)\) mit \(\varphi(x)\) selbst gleich ist:}
\[\EqKey{or-xq-42-10}\varphi_n(y_1,y_2,\cdots|x_1,x_2,\cdots)=\varphi(x_1,x_2,\cdots).\tag{10}\]

Eine \emph{quadratische Form} schreiben wir nach \Go{or-f-FR1-38}{S. 38} mit Polynomialkoeffizienten:
\[\EqKey{or-eq-137-11}\varphi(x_1,x_2,\cdots)=a_{11}x_1^{2}+a_{22}x_2^{2}+\cdots+2a_{12}x_1x_2+2a_{13}x_1x_3+\cdots.\tag{11}\]
Wir wollen bei den Koeffizienten \(a_{ik}\) ohne Wertänderung Umstellung der Indizes\Fn{In \Go{or-eq-137-11}{(11)} kommen nur Koeffizienten mit \(i\leqq k\) vor. Übrigens beachte man, daß die Indizes der Koeffizienten in \Go{or-eq-137-11}{(11)} nach einem anderen Grundsatze bezeichnet sind, als in \Go{or-eq-122-1}{(1)}, \Go{or-1.1-s16}{§ 16} (\Go{or-f-FR1-36}{S. 36}).} gestatten, so daß \(a_{ki}=a_{ik}\) gilt. Dann lassen sich die Ableitungen erster Ordnung so schreiben:
\[\left\{\begin{aligned}\varphi'_{x_1}&=2(a_{11}x_1+a_{12}x_2+\cdots+a_{1m}x_m),\\\varphi'_{x_2}&=2(a_{21}x_1+a_{22}x_2+\cdots+a_{2m}x_m),\\\hdotsfor{2}\\\varphi'_{x_m}&=2(a_{m1}x_1+a_{m2}x_2+\cdots+a_{mm}x_m).\end{aligned}\right.\tag{12}\]
Für die erste Polare ergibt sich:
\[\varphi_1(x_1,x_2,\cdots|y_1,y_2,\cdots)=2\sum_{i,k}a_{ik}y_ix_k,\tag{13}\]
wo \(i\) und \(k\) unabhängig voneinander die Zahlen \(1\), \(2\), \(3\), \(\cdots\), \(m\) durchlaufen. Bei derselben Bedeutung des Summenzeichens können wir der Gleichung \Go{or-eq-136-7}{(7)} entsprechend:
\[\varphi_1(x_1,x_2,\cdots|x_1,x_2,\cdots)=2\varphi(x_1,x_2,\cdots)=2\sum_{i,k}a_{ik}x_ix_k\]
schreiben, was wegen \(a_{ki}=a_{ik}\) zur Darstellung \Go{or-eq-137-11}{(11)} der Form \(\varphi\) zurückführt. Auch die Gleichung \Go{or-eq-136-8}{(8)} wolle man für die quadratische Form \Go{or-eq-137-11}{(11)} ansetzen und direkt bestätigen.

Im Falle einer \emph{binären Form} \(n^{\text{ten}}\) Grades \(\varphi(x_1,x_2)\) ist die \(\nu^{\text{te}}\) Polare:
\[\EqKey{or-eq-138-14}\varphi_\nu(x_1,x_2|y_1,y_2)=\sum_{\alpha=0}^{\nu}\frac{y_1^{\alpha}y_2^{\nu-\alpha}}{\alpha!(\nu-\alpha)!}D_{\alpha,\nu-\alpha}\varphi(x_1,x_2),\tag{14}\] \NFolio{FR1}{43}und der Eulersche Satz kommt zum Ausdruck durch:
\[\sum_{\alpha=0}^{\nu}\frac{x_1^{\alpha}x_2^{\nu-\alpha}}{\alpha!(\nu-\alpha)!}D_{\alpha,\nu-\alpha}\varphi(x_1,x_2)=\binom{n}{\nu}\varphi(x_1,x_2).\tag{15}\]

\Head{\SecKey{1.1-s19}\HeadMark{1.1-h139}{§ 19. Reduzibilität und Irreduzibilität der Funktionen f(x,y,⋯)}§ 19. Reduzibilität und Irreduzibilität der Funktionen \(f(x,y,\cdots)\).}
Der am Schlusse von \Go{or-1.1-s2}{§ 2} (\Go{or-f-FR1-7}{S. 7}) für Funktionen mit ganzzahligen Koeffizienten aufgestellte Satz gilt allgemein. \emph{Ein Produkt von zwei oder mehreren ganzen rationalen Funktionen von \(\mu\) Variablen \(x\), \(y\), \(z\), \(\cdots\) ist stets und nur dann die identisch verschwindende Funktion, wenn dies von mindestens einem der Faktoren gilt.} Aus der Gültigkeit des Satzes für zwei Faktoren folgt induktiv die Richtigkeit für beliebig viele Faktoren. Es seien also \(f(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\) und \(g(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\) zwei nicht identisch verschwindende Funktionen von \(\mu\) Variablen \(x\), \(y\), \(z\), \(\cdots\). Dann darf auch ihr Produkt nicht identisch verschwinden. Dies ist bekannt im Falle \(\mu=1\). Es treffe zu bis zum Falle von \((\mu-1)\) Variablen einschließlich. Dann zeigt man auf folgendem Wege, daß der Satz auch noch im nächsten Falle von \(\mu\) Variablen richtig ist: Ordnen wir \(f\) und \(g\) nach abfallenden Potenzen der Variablen \(x\), so seien die höchsten Glieder:
\[f=x^{m}A(y,z,\cdots)+\cdots,\quad g=x^{n}B(y,z,\cdots)+\cdots,\]
wo die \(A\) und \(B\) nicht identisch verschwindende ganze rationale Funktionen der \((\mu-1)\) Variablen \(y\), \(z\), \(\cdots\) sind. Das Produkt \(f\cdot g\) gibt nach abfallenden Potenzen von \(x\) geordnet:
\[f\cdot g=x^{m+n}A(y,z,\cdots)\cdot B(y,z,\cdots)+\cdots,\]
wo der Koeffizient des höchsten Gliedes der Annahme gemäß nicht identisch verschwindet. Also ist \(f\cdot g\) nicht die identisch verschwindende Funktion.

Noch leichter ergibt sich der Satz: \emph{Der Grad des Produktes zweier (oder beliebig vieler) ganzer Funktionen ist gleich der Summe der Grade der Faktoren.} Auch hier genügt der Beweis für den Fall zweier Faktoren \(f\) und \(g\). Wir ordnen \(f\) und \(g\) jetzt nach homogenen Funktionen abfallender Grade. Die Glieder der höchsten Grade in \(f\) und \(g\) mögen homogene Funktionen der Grade \(m\) bzw. \(n\) bilden. Als nicht identisch verschwindende Funktionen liefern sie nach dem ersten Satze ein nicht identisch verschwindendes Produkt, das eine homogene Funktion \((m+n)^{\text{ten}}\) Grades darstellt. In dieser Funktion aber sind die Glieder höchsten Grades des Produktes \(f\cdot g\) zusammengefaßt.

Ist eine ganze rationale Funktion \(m^{\text{ten}}\) Grades \(f(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\) von \(\mu\) Variablen \(x\), \(y\), \(z\), \(\cdots\) als Produkt zweier ganzer Funktionen \(g(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\), \(h(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\) darstellbar, so heißt jede der Funktionen \(g\), \(h\) ein \emph{Teiler} von \(f\) und \(f\) heißt durch \(g\) und durch \(h\) teilbar. Die Funktion \(f\) ist durch jede Funktion nullten Grades, d. h. durch jede von \(0\) verschiedene Konstante \(c\) teilbar und ebenso durch jedes Produkt \(cf(x)\). Aus dem letzten Satze folgt leicht, daß jeder etwaige weitere Teiler von \(f\) einen Grad \(n\) zwischen \NFolio{FR1}{44}\(0\) und \(m\) haben muß, \(0<n<m\). Hat die Funktion \(f\) außer \(c\) und \(cf\) keine weiteren Teiler, so heißt sie \emph{irreduzibel} oder \emph{unzerlegbar}, anderenfalls aber \emph{reduzibel} oder \emph{zerlegbar}. Zwei Funktionen \(f(x,y,\cdots)\) und \(\varphi(x,y,\cdots)\), die keinen Teiler eines Grades \(>0\) gemeinsam haben, heißen \emph{teilerfremd} oder \emph{relativ prim}.

Im Falle \(\mu=1\) schloß sich an den Begriff des Teilers einer Funktion der des gemeinsamen Teilers zweier Funktionen, der zu einer großen Zahl weiterer Folgerungen Anlaß gab (\Go{or-f-FR1-10}{S. 10} ff.). Die Übertragung dieser Entwicklungen auf ganze Funktionen von \(\mu\) Variablen ist nicht ganz einfach zu erzielen. Als „Hauptsatz“ dieser Entwicklungen stellen wir den folgenden auf: \emph{Sind \(f(x,y,\cdots)\) und \(g(x,y,\cdots)\) zwei ganze Funktionen von \(\mu\) Variablen \(x\), \(y\), \(\cdots\), deren Produkt \(f\cdot g\) durch die Funktion \(\varphi(x,y,\cdots)\) teilbar ist, und sind die Funktionen \(f\) und \(\varphi\) teilerfremd, so ist \(g\) durch \(\varphi\) teilbar.} Diese einem bekannten Grundsatze der Arithmetik entsprechende Aussage ist im Falle \(\mu=1\) in \Go{or-1.1-s6}{§ 6} (\Go{or-f-FR1-12}{S. 12}) bei etwas anderer Wahl der Bezeichnungen aufgestellt und aus der Gleichung \Go{or-eq-53-5}{(5)} daselbst bewiesen. Der allgemeine Beweis des Hauptsatzes gelingt durch vollständige Induktion. Wir nehmen den Hauptsatz bis zum Falle von \(\mu\) Variablen als zutreffend an und ziehen dann im vorliegenden Paragraphen zunächst eine Reihe von Folgerungen, die dieser Annahme gemäß für Funktionen von \(\mu\) (oder weniger) Variablen richtig sind. In \Go{or-1.1-s20}{§ 20} soll sodann der Schluß der vollständigen Induktion zum allgemeinen Beweise des Hauptsatzes durchgeführt werden.

Da eine irreduzibele Funktion \(\varphi(x,y,\cdots)\) keinen von \(c\) und \(c\varphi\) verschiedenen Teiler hat, so ist eine beliebige Funktion \(f(x,y,\cdots)\) entweder gegen \(\varphi\) teilerfremd oder durch \(\varphi\) teilbar. Nach dem Hauptsatze ist also ein Produkt \(f\cdot g\) nur dann durch eine irreduzible Funktion \(\varphi\) teilbar, wenn mindestens ein Faktor den Teiler \(\varphi\) hat. Durch Induktion folgt weiter: \emph{Ein Produkt \(f\cdot g\cdot h\cdots\) einer Anzahl von Funktionen ist nur dann durch eine irreduzibele Funktion \(\varphi\) teilbar, wenn mindestens ein Faktor durch \(\varphi\) teilbar ist.}

Da ein von \(c\) und \(cf\) verschiedener Teiler einer reduzibelen Funktion \(m^{\text{ten}}\) Grades \(f(x,y,\cdots)\) einen von \(0\) verschiedenen Grad \(<m\) hat, so kann \(f\) nur in endlich viele irreduzibele Faktoren von \(0\) verschiedener Grade zerlegt werden. Irgend zwei Zerlegungen dieser Art seien:
\[\begin{gathered}f=\varphi_1\cdot\varphi_2\cdot\varphi_3\cdots,\\f=\psi_1\cdot\psi_2\cdot\psi_3\cdots.\end{gathered}\]

Da das Produkt \(\psi_1\cdot\psi_2\cdots\) durch die irreduzibele Funktion \(\varphi_1\) teilbar ist, so ist nach dem letzten Satze mindestens einer der Faktoren \(\psi\), etwa \(\psi_1\), durch \(\varphi_1\) teilbar. Es ist also, da auch \(\psi_1\) irreduzibel ist, \(\psi_1=c_1\varphi_1\), wo \(c_1\) konstant ist. Durch Wiederholung dieses Schlusses findet man \(\psi_2=c_2\varphi_2\), \(\psi_3=c_3\varphi_3\), \(\cdots\) und damit den Satz: \emph{Eine reduzibele Funktion \(f\) ist nur auf eine Art als Produkt irreduzibeler Funktionen darstellbar, abgesehen davon, daß jeder Faktor noch mit einer Konstanten multipliziert} \NFolio{FR1}{45}\emph{werden mag}\Fn{Die etwa zuzusetzenden multiplikativen Konstanten müssen natürlich ein Produkt \(1\) liefern.}. Für eine irreduzibele Funktion \(f\) ist dieser Satz selbstverständlich.

Es sei, wie soeben, \(f=\varphi_1\cdot\varphi_2\cdot\varphi_3\cdots\) die Zerlegung von \(f\) in irreduzibele Faktoren. Dann gilt der Satz: \emph{Jeder Teiler \(g\) von \(f\) ist, abgesehen von einem konstanten Faktor, ein Produkt von Funktionen \(\varphi\).} Ist nämlich \(f=g\cdot h\) und trägt man für \(g\) und \(h\) ihre Zerlegungen in irreduzible Faktoren ein, so muß die Zerlegung von \(f\) wieder erscheinen.

Man kann jetzt, wie im Falle \(\mu=1\), den Begriff des \emph{größten gemeinsamen Teilers} zweier ganzer Funktionen \(f_1(x,y,\cdots)\) und \(f_2(x,y,\cdots)\) bilden, der auch hier wieder bis auf einen konstanten Faktor eindeutig bestimmt ist: \emph{Zwei Funktionen \(f_1\) und \(f_2\), deren Zerlegungen in irreduzibele Faktoren keinen gemeinsamen Faktor aufweisen}\Fn{Natürlich gelten zwei Faktoren, die nur um einen konstanten Faktor voneinander abweichen, als nicht wesentlich verschieden.}, \emph{sind teilerfremd; haben sie indessen gemeinsame Faktoren \(\varphi_a\), \(\varphi_b\), \(\cdots\), so sind sie nicht teilerfremd und das Produkt \(\varphi_a\varphi_b\cdots\) der gemeinsamen Faktoren heißt ihr größter gemeinsamer Teiler.}

Endlich zeigt man leicht den Satz: \emph{Sind die Funktionen \(f_1\) und \(f_2\) teilerfremd, und sind die Produkte \(f_1\cdot g\) und \(f_2\cdot g\) zugleich durch eine Funktion \(h\) teilbar, so hat \(g\) notwendig den Teiler \(h\).} Ein erster irreduzibeler Faktor \(\varphi_1\) von \(h\) muß nämlich, da er nicht gleichzeitig in den beiden teilerfremden Funktionen \(f_1\) und \(f_2\) aufgehen kann, nach dem Hauptsatze Teiler von \(g\) sein. Dann sind die beiden Produkte \((\varphi_1^{-1}\cdot g)f_1\) und \((\varphi_1^{-1}\cdot g)f_2\) gleichzeitig durch \((\varphi_1^{-1}\cdot h)\) teilbar, so daß ein zweiter irreduzibeler Faktor \(\varphi_2\) von \(h\), der auch Teiler von \((\varphi_1^{-1}\cdot h)\) ist, in \((\varphi_1^{-1}\cdot g)\) aufgehen muß. Die Fortsetzung der Schlußweise führt zu dem aufgestellten Satze.

\Head{\SecKey{1.1-s20}\HeadMark{1.1-h150}{§ 20. Beweis des Hauptsatzes über Reduzibilität der Funktionen}§ 20. Beweis des Hauptsatzes über Reduzibilität der Funktionen.}
Den bisherigen \(\mu\) Variablen \(x\), \(y\), \(\cdots\) wird jetzt eine \((\mu+1)^{\text{te}}\) Variable \(t\) hinzugefügt. Eine ganze rationale Funktion der \((\mu+1)\) Variablen \(x\), \(y\), \(\cdots\), \(t\) ordnen wir nach abfallenden Potenzen von \(t\) und schreiben sie unter Auszeichnung der letzten Variablen:
\[\EqKey{or-eq-151-1}f(t)=a_0t^{m}+a_1t^{m-1}+\cdots+a_{m-1}t+a_m.\tag{1}\]
Die Koeffizienten \(a_0\), \(a_1\), \(\cdots\), \(a_m\) sind also ganze rationale Funktionen der \(\mu\) Variablen \(x\), \(y\), \(\cdots\), für die wir der Annahme gemäß die Sätze des \Go{or-1.1-s19}{§ 19} als gültig ansehen.

Grundlegend für die folgende Entwicklung ist die Möglichkeit, den in \Go{or-1.1-s2}{§ 2} (\Go{or-f-FR1-5}{S. 5} ff.) aufgestellten Satz von \Sp{Gauß} auf Funktionen der Art \Go{or-eq-151-1}{(1)} zu übertragen. Ein von \(t\) freier Teiler der Funktion \(f\) ist, wie man leicht sieht, ein gemeinsamer Teiler der \((m+1)\) Funktionen \(a_0\), \(a_1\), \(\cdots\), \(a_m\). Wie in \Go{or-1.1-s19}{§ 19} für zwei Funktionen können wir sofort auch für mehr als zwei Funktionen von \(\mu\) Variablen \(x\), \(y\), \(\cdots\) einen größten gemeinsamen \NFolio{FR1}{46}Teiler erklären, der bis auf einen konstanten Faktor eindeutig bestimmt ist. Dieser weiterhin vornehmlich zu benutzende Teiler werde kurz \emph{der von \(t\) freie Teiler} der Funktion \(f\) genannt. Hat er den Grad \(0\), so dürfen wir ihn gleich \(1\) setzen und nennen die Funktion \(f(t)\) dann \emph{primitiv}, anderenfalls \emph{imprimitiv}. Dann gilt der Satz: \emph{Das Produkt zweier primitiver Funktionen \(f(t)\) und \(g(t)\) ist stets wieder eine primitive Funktion, und allgemeiner ist der von \(t\) freie Teiler des Produktes irgend zweier Funktionen gleich dem Produkte der entsprechenden Teiler der Faktoren.} Der Beweis gestaltet sich wörtlich wie in \Go{or-1.1-s2}{§ 2} (\Go{or-f-FR1-5}{S. 5} ff.), nur treten an die Stelle der Primzahlen die irreduzibelen Funktionen der \(\mu\) Variablen \(x\), \(y\), \(\cdots\).

Weiter ist für die folgende Untersuchung grundlegend, daß wir auch Funktionen zulassen, die in \(t\) ganz, in den übrigen \(\mu\) Variablen \(x\), \(y\), \(\cdots\) aber gebrochen rational sind. Geben wir einer solchen Funktion wieder die Gestalt \Go{or-eq-151-1}{(1)}, so sind die gebrochenen rationalen Funktionen \(a_0\), \(a_1\), \(\cdots\), \(a_m\) der \(x\), \(y\), \(\cdots\) als Quotienten je zweier ganzer rationaler Funktionen der \(x\), \(y\), \(\cdots\) darstellbar. Wir denken die im einzelnen Koeffizienten \(a\) im Zähler und Nenner stehenden ganzen Funktionen der \(\mu\) Variablen \(x\), \(y\), \(\cdots\) in ihre irreduzibelen Faktoren zerlegt und von gemeinsamen Faktoren befreit. Es ist dann möglich, für alle Nenner der Quotienten \(a_0\), \(a_1\), \(\cdots\), \(a_m\) einen „Hauptnenner“ aufzustellen und die Funktion als Quotienten einer ganzen Funktion \Go{or-eq-151-1}{(1)} und dieses Hauptnenners darzustellen, wobei der von \(t\) freie Teiler der im Zähler stehenden Funktion relativ prim gegen den Hauptnenner ist.

Es sei nun eine Darstellung einer ganzen Funktion \(f(t)\) als Produkt zweier Funktionen \(g_1(t)\), \(g_2(t)\) bekannt, die zwar in \(t\) ganz, aber in den \(\mu\) übrigen Variablen gebrochen rational sind. Die Hauptnenner der \(g_1\), \(g_2\) seien \(h_1\), \(h_2\); dann sind die Zähler \(G_1(t)=h_1\cdot g_1\) und \(G_2(t)=h_2\cdot g_2\) ganze Funktionen. Aus der vorgelegten Darstellung \(f=g_1\cdot g_2\) ergibt sich:
\[h_1\cdot h_2\cdot f(t)=G_1(t)\cdot G_2(t).\]
Hiernach geht \(h_1\cdot h_2\) als Faktor des von \(t\) freien Teilers der links stehenden Funktion im Produkte der von \(t\) freien Teiler der Funktionen \(G_1(t)\) und \(G_2(t)\) auf, wie man aus dem letzten Satze schließt. Aber \(h_1\) ist relativ prim zu dem von \(t\) freien Teiler von \(G_1(t)\) und geht also in dem von \(G_2(t)\) auf, und ebenso geht \(h_2\) in dem von \(G_1(t)\) auf: \emph{Hat man eine Zerlegung einer ganzen Funktion \(f(t)=g_1(t)\cdot g_2(t)\) in zwei Faktoren, die zwar in \(t\) ganz, aber in den \(\mu\) übrigen Variablen nur gebrochen rational sind, so kann man diese Zerlegung durch Fortheben des Hauptnenners des einen Faktors gegen den Zähler des anderen stets umschreiben in die Zerlegung von \(f(t)\) in das Produkt zweier Faktoren, die in allen \((\mu+1)\) Variablen ganz sind.}

Wir übertragen jetzt die Ausführungen in \Go{or-1.1-s6}{§ 6} (\Go{or-f-FR1-10}{S. 10} ff.) auf die vorliegenden Verhältnisse. Es seien \(f(t)\) und \(\varphi(t)\) irgend zwei ganze rationale Funktionen der \((\mu+1)\) Variablen, die in der Gestalt \Go{or-eq-151-1}{(1)} angeordnet, in \(t\) die Grade \(m\) und \(n\) haben mögen. Mit irgendwelchen Funktionen \(F(t)\) und \(\Phi(t)\), die in \(t\) ganz und in den \(\mu\) übrigen Variablen \(x\), \(y\), \(\cdots\) auch gebrochen rational sein dürfen, bilden wir den Ausdruck:
\[\EqKey{or-eq-155-2}F(t)f(t)+\Phi(t)\varphi(t).\tag{2}\] \NFolio{FR1}{47}Alle diese für das vorgelegte Funktionenpaar \(f(t)\), \(\varphi(t)\) existierenden Ausdrücke \Go{or-eq-155-2}{(2)} fassen wir zu einem Systeme zusammen, das wir wieder durch \(\mathfrak{F}\) bezeichnen. Von diesem Funktionssysteme \(\mathfrak{F}\) gelten die \Go{or-f-FR1-10}{S. 10} ff. genannten Eigenschaften 1. und 2. mit der Bemerkung, daß bei der Eigenschaft 2. der zutretende Faktor eine beliebige Funktion sein darf, die in \(t\) ganz und in den \(x\), \(y\), \(\cdots\) gebrochen rational ist. Wie a. a. O. schließen wir auf die Existenz und eindeutige Bestimmtheit einer in \(\mathfrak{F}\) enthaltenen Funktion:
\[\EqKey{or-eq-155-3}\chi(t)=t^{\nu}+c_1t^{\nu-1}+\cdots+c_\nu\tag{3}\]
eines „Minimalgrades“ \(\nu\) in \(t\), der den Bedingungen \(\nu\geqq 0\), \(\nu\leqq m\), \(\nu\leqq n\) genügt. Die Koeffizienten \(c\) sind rational in den \(\mu\) Variablen \(x\), \(y\), \(\cdots\), und es ist insbesondere im Falle \(\nu=0\) die Funktion \(\chi=c_0=1\).

Es sei nun \(\nu>0\). Dann müssen nach der weiteren Überlegung von \Go{or-f-FR1-11}{S. 11} die Divisionen sowohl von \(f(t)\) als von \(\varphi(t)\) durch \(\chi(t)\) ohne Rest aufgehen. Wir gelangen zu zwei Gleichungen:
\[f(t)=\chi(t)g(t),\quad\varphi(t)=\chi(t)h(t),\]
wo die rechtsstehenden Funktionen in \(t\) ganz und in den \(\mu\) übrigen Variablen \(x\), \(y\), \(\cdots\) rational aufgebaut sind. Diese Gleichungen behandele man nach dem aus dem verallgemeinerten Gaußschen Satze entwickelten Satze. Multiplizieren wir \(\chi(t)\) mit dem Hauptnenner seiner Koeffizienten \(c\), so entsteht eine \emph{primitive} Funktion \(\chi_1(t)\) mit Koeffizienten, die auch in den \(x\), \(y\), \(\cdots\) ganz sind. Da also \(\chi_1(t)\) den von \(t\) freien Teiler \(1\) hat, so sind nach jenem Satze die \(g(t)\), \(h(t)\) auch in den \(x\), \(y\), \(\cdots\) ganz, und der Hauptnenner von \(\chi(t)\) geht in den von \(t\) freien Teilern der Funktionen \(g(t)\) und \(h(t)\) auf. Da hiernach \(f(t)\) und \(\varphi(t)\) im ursprünglichen Sinne den Teiler \(\chi_1(t)\) eines Grades \(\geqq\nu>0\) gemeinsam haben, so folgt der Satz: \emph{Gilt vom Grade der Funktion} \Go{or-eq-155-3}{(3)} \emph{in \(t\) die Ungleichung \(\nu>0\), so sind \(f\) und \(\varphi\) nicht teilerfremd.}

Für zwei teilerfremde Funktionen \(f\) und \(\varphi\) ist hiernach \(\nu=0\) und also \(\chi=1\). In diesem Falle lassen sich also zwei Funktionen \(F(t)\) und \(\Phi(t)\) angeben, für die:
\[F(t)f(t)+\Phi(t)\varphi(t)=1\]
wird. Multiplizieren wir diese Gleichung mit dem Hauptnenner \(\psi(x,y,\cdots)\) aller Koeffizienten von \(F(t)\) und \(\Phi(t)\) und nennen die Produkte von \(F(t)\) und \(\Phi(t)\) mit \(\psi\) gleich selbst wieder \(F\) und \(\Phi\), so folgt der wichtige Satz: \emph{Sind \(f(x,\penalty300 y,\penalty300 \cdots,\penalty300 t)\) und \(\varphi(x,\penalty300 y,\penalty300 \cdots,\penalty300 t)\) zwei teilerfremde ganze Funktionen der \((\mu+1)\) Variablen \(x\), \(y\), \(\cdots\), \(t\), so gibt es zwei weitere in diesen \((\mu+1)\) Variablen ganze Funktionen \(F(x,\penalty300 y,\penalty300 \cdots,\penalty300 t)\) und \(\Phi(x,\penalty300 y,\penalty300 \cdots,\penalty300 t)\), für die:}
\[\EqKey{or-eq-157-4}F\cdot f+\Phi\cdot\varphi=\psi(x,y,\cdots)\tag{4}\]
\emph{eine ganze Funktion der \(\mu\) Variablen \(x\), \(y\), \(\cdots\) und also von \(t\) frei wird.}

Die Annahme teilerfremder Funktionen \(f(x,\penalty300 y,\penalty300 \cdots,\penalty300 t)\) und \(\varphi(x,\penalty300 y,\penalty300 \cdots,\penalty300 t)\) bestehe weiter. Es sei ferner \(g(x,\penalty300 y,\penalty300 \cdots,\penalty300 t)\) irgend eine rationale ganze Funktion der \((\mu+1)\) Variablen, für die das Produkt \(f\cdot g\) durch \(\varphi\) teilbar ist. Dann folgt aus \Go{or-eq-157-4}{(4)}:
\[\psi\cdot g=F\cdot(fg)+(\Phi g)\cdot\varphi,\] \NFolio{FR1}{48}so daß nicht nur \(fg\), sondern auch \(\psi g\) durch \(\varphi\) teilbar ist. Es gelten also zwei Gleichungen:
\[\EqKey{or-eq-158-5}f\cdot g=h\cdot\varphi,\quad\psi\cdot g=\omega\cdot\varphi,\tag{5}\]
wo \(h\) und \(\omega\) ganze Funktionen der \((\mu+1)\) Variablen \(x\), \(y\), \(\cdots\), \(t\) sind. Durch Multiplikation der ersten Gleichung \Go{or-eq-158-5}{(5)} mit \(\psi\) und Benutzung der zweiten folgt weiter:
\[\EqKey{or-eq-158-6}f\cdot(\psi g)=(f\omega)\cdot\varphi=(h\psi)\cdot\varphi,\quad f\cdot\omega=h\cdot\psi.\tag{6}\]
Da \(f\) und \(\varphi\) teilerfremd sind, so sind auch ihre beiden von \(t\) freien Teiler \(f_0\) und \(\varphi_0\) teilerfremde Funktionen der \(\mu\) Variablen \(x\), \(y\), \(\cdots\). Ist \(\omega_0\) der von \(t\) freie Teiler von \(\omega\), so geht zufolge der beiden zweiten Gleichungen \Go{or-eq-158-5}{(5)} und \Go{or-eq-158-6}{(6)} die von \(t\) freie Funktion \(\psi\) sowohl in \(\omega_0f_0\) als in \(\omega_0\varphi_0\) auf. Da wir aber \(f_0\) und \(\varphi_0\) soeben als teilerfremd erkannten, so wird nach dem letzten Satze in \Go{or-1.1-s19}{§ 19} (\Go{or-f-FR1-45}{S. 45}) \(\psi\) ein Teiler von \(\omega_0\) und also von \(\omega\) sein. Setzen wir demnach \(\omega=\psi\cdot h_1\), so ist \(h_1\) eine ganze Funktion der \((\mu+1)\) Variablen \(x\), \(y\), \(\cdots\), \(t\). Trägt man in die zweite Gleichung \Go{or-eq-158-5}{(5)} für \(\omega\) das Produkt \(\psi\cdot h_1\) ein, so folgt nach Fortheben von \(\psi\) das Ergebnis \(g=h_1\cdot\varphi\), so daß \(g\) durch \(\varphi\) teilbar ist: \emph{Sind \(f\) und \(\varphi\) teilerfremde Funktionen der \((\mu+1)\) Variablen \(x\), \(y\), \(\cdots\), \(t\), und ist \(g\) eine weitere Funktion dieser Variablen, für die \(f\cdot g\) durch \(\varphi\) teilbar ist, so ist notwendig \(g\) durch \(\varphi\) teilbar.} Damit haben wir den Hauptsatz für Funktionen von \((\mu+1)\) Variablen wirklich erreicht. Der Schluß der vollständigen Induktion ist beendet; nicht nur der Hauptsatz, sondern alle weiteren Sätze von \Go{or-1.1-s19}{§ 19} und \Go{or-1.1-s20}{20} gelten für Funktionen von beliebig vielen Variablen.

\selectlanguage{german}\frenchspacing
\UnitStart{1.2}{PART ONE, CHAPTER 2}{1.2. Matrizen und Determinanten}
\Source{Braunschweig: Vieweg, 1924, pp.~48--82}
\PaperTitle{Zweites Kapitel.\NL Matrizen und Determinanten.}
\Head{\SecKey{1.2-s1}\HeadMark{1.2-h159}{§ 1. Anordnungen von n Dingen}§ 1. Anordnungen von \(n\) Dingen.}
Es seien \(n\) Dinge vorgelegt, die wir mittels der \(n\) ersten natürlichen Zahlen \(1\), \(2\), \(\cdots\), \(n\) numerieren und durch diese Zahlen bezeichnen oder repräsentieren. Wir denken die \(n\) Dinge in eine Reihe geordnet. Dies kann bekanntlich in \(n!\) verschiedenen Arten geschehen, wie man durch vollständige Induktion leicht beweist. Haben wir in \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) eine erste dieser \(n!\) Anordnungen vor uns (so daß also die \(\alpha_1\), \(\alpha_2\), \(\cdots\) die Zahlen \(1\), \(2\), \(\cdots\) eben in jener Anordnung bedeuten), und ist \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) gleichfalls irgend eine der \(n!\) Anordnungen, so heißt der Übergang von \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) zu \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) eine Umordnung oder \emph{Permutation} der \(n\) Dinge. Wir behalten diese Benennung auch dann bei, wenn die zweite Anordnung gleich der ersten ist, d. h. wenn \(\beta_1=\alpha_1\), \(\beta_2=\alpha_2\), \(\beta_3=\alpha_3\), \(\cdots\) gilt; in diesem Falle spricht man von der \emph{identischen Permutation}.

\NFolio{FR1}{49}Nächst der identischen Permutation sind diejenigen Permutationen die einfachsten, bei denen nur zwei Dinge ausgewechselt werden. Eine solche Permutation heißt eine \emph{Transposition}. Es besteht der Satz: \emph{Jede Permutation kann durch eine Anzahl nacheinander auszuübender Transpositionen ersetzt oder erzeugt werden.} So verfährt man bei der Umordnung von \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) in \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) zweckmäßig in folgender Art: Ist \(\alpha_1\neq\beta_1\), so findet sich die Zahl \(\beta_1\) unter den Zahlen \(\alpha_2\), \(\alpha_3\), \(\cdots\), \(\alpha_n\); wir wechseln sie in \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) mit \(\alpha_1\) aus, so daß \(\beta_1\) dann bereits die gewünschte Stelle hat. Findet sich jetzt \(\beta_2\) noch nicht an zweiter Stelle, so nimmt diese Zahl eine höhere Stelle ein. Wir wechseln dann \(\beta_2\) mit der an zweiter Stelle stehenden Zahl aus und fahren entsprechend fort. Die identische Permutation würde hierbei durch \(0\) Transpositionen erzeugt, so daß im letzten Satze die Zahl \(0\) als „Anzahl“ mitgezählt sein würde. Übrigens könnten wir auch auf die \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) zunächst eine Anzahl willkürlich gewählter Transpositionen ausüben und dann den Übergang zur Anordnung \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) in der eben beschriebenen systematischen Art vollziehen. \emph{Die einzelne Permutation ist hiernach auf unendlich viele Arten aus Transpositionen erzeugbar.}

Die Transposition zweier benachbarter Dinge heiße eine \emph{Inversion}. Es gilt der Satz: \emph{Jede Transposition kann durch eine ungerade Anzahl von Inversionen erzeugt werden.} Die Transposition wechsle \(\alpha_i\) und \(\alpha_k\) aus. Ist sie nicht selbst eine Inversion, so stehen zwischen \(\alpha_i\) und \(\alpha_k\) Dinge in einer Anzahl \(\nu>0\). Wir schieben \(\alpha_i\) durch \(\nu\) Inversionen mit diesen Dingen neben \(\alpha_k\), wechseln durch eine \((\nu+1)^{\text{te}}\) Inversion \(\alpha_i\) mit \(\alpha_k\) aus und schieben dann \(\alpha_k\) in umgekehrter Richtung durch weitere \(\nu\) Inversionen an die ursprüngliche Stelle von \(\alpha_i\). Damit wird die Transposition fertig; sie ist durch \((2\nu+1)\) Inversion\Sic{10} erzeugt.

Wir greifen aus der Anordnung \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) zwei Dinge \(\alpha_i\), \(\alpha_k\) heraus, von denen \(\alpha_i\) links von \(\alpha_k\) steht. Wir sagen, das Paar \(\alpha_i\), \(\alpha_k\) bilde in der Anordnung \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) eine \emph{Auffolge} oder eine \emph{Abfolge}, je nachdem dem Zahlenwerte nach \(\alpha_i<\alpha_k\) oder \(\alpha_i>\alpha_k\) ist. So liegen z. B. bei der Anordnung \(3\), \(5\), \(2\), \(1\), \(4\) von fünf Dingen vier Auffolgen und sechs Abfolgen vor. Die Summe der Anzahlen der Auffolgen und der Abfolgen ist natürlich gleich der Anzahl \(\frac{1}{2}n(n-1)\) der Paare \(\alpha_i\), \(\alpha_k\). \emph{Die Anzahl der Abfolgen, die bei einer Anordnung \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) vorliegen, wird bei einer Inversion um eine Einheit vergrößert oder verkleinert und also (nach dem letzten Satze) bei einer Transposition um eine ungerade Zahl geändert.} Bei Auswechselung von \(\alpha_i\) und \(\alpha_{i+1}\) wird nämlich eine Auffolge in eine Abfolge verwandelt oder umgekehrt, während alle übrigen Auf- und Abfolgen unberührt bleiben.

Eine Anordnung \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) wird als \emph{gerade} oder \emph{ungerade} bezeichnet, je nachdem die Anzahl ihrer Abfolgen gerade oder ungerade ist. Man denke alle geraden Anordnungen aufgeschrieben und führe in jeder dieser Anordnungen Inversion der beiden ersten Dinge aus. Es entstehen dann ebenso viele verschiedene ungerade Anordnungen. Die Anzahl der ungeraden Anordnungen ist also nicht kleiner als die der geraden. Da \NFolio{FR1}{50}man in derselben Art zeigt, daß die Anzahl der geraden Anordnungen nicht kleiner als die der ungeraden ist, so folgt: \emph{Die \(n!\) Anordnungen sind zur Hälfte gerade und zur Hälfte ungerade.}

Die Permutation, die die Anordnung \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) in \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) umformt, möge in einer ersten Weise aus Transpositionen erzeugt sein. Aus dem vorletzten Satze folgt dann, daß die beiden Anordnungen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) und \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) gleichartig oder ungleichartig sind, je nachdem die Anzahl dieser Transpositionen gerade oder ungerade ist\Fn{Die beiden Anordnungen heißen gleichartig, wenn sie beide gerade oder beide ungerade sind, ist die eine gerade und die andere ungerade, so heißen sie ungleichartig.}. Hieraus geht der Satz hervor: \emph{Wenn man eine Permutation auf zwei verschiedene Weisen aus Transpositionen aufbaut, so sind die beiden Anzahlen der zur Verwendung kommenden Transpositionen entweder beide gerade oder beide ungerade.}

Die einzelne Permutation soll nun selbst als \emph{gerade} oder \emph{ungerade} bezeichnet werden, je nachdem sie aus einer geraden oder ungeraden Anzahl von Transpositionen erzeugbar ist. Einleuchtend ist dann der Satz: \emph{Die \(n!\) Permutationen, die die erste Anordnung \(1\), \(2\), \(\cdots\), \(n\) in alle Anordnungen überführen, sind zur Hälfte gerade und zur Hälfte ungerade.}

\Head{\SecKey{1.2-s2}\HeadMark{1.2-h167}{§ 2. Begriffe der Matrizen und der Determinanten}§ 2. Begriffe der Matrizen und der Determinanten.}
Ein System von \(m\cdot n\) Zahlen \(a_{ik}\) in rechteckiger Anordnung:
\[\EqKey{or-eq-168-1}\begin{array}{llll}a_{11},&a_{12},&\cdots,&a_{1n}\\a_{21},&a_{22},&\cdots,&a_{2n}\\\hdotsfor{4}\\a_{m1},&a_{m2},&\cdots,&a_{mn}\end{array}\tag{1}\]
wird als eine \emph{Matrix} bezeichnet, wodurch zum Ausdruck kommen soll, daß diese Zusammenstellung der Ursprung einer größeren Reihe weiterhin zu betrachtender Ausdrücke ist. Die einzelnen Zahlen \(a_{ik}\) heißen die \emph{Elemente} der Matrix. Die Elemente \(a_{i1}\), \(a_{i2}\), \(\cdots\), \(a_{in}\) bilden \emph{die \(i^{\text{te}}\) Zeile} der Matrix, die Zahlen \(a_{1k}\), \(a_{2k}\), \(\cdots\), \(a_{mk}\) aber \emph{die \(k^{\text{te}}\) Spalte}. Der erste Index \(i\) des Elementes \(a_{ik}\) gibt also die Stelle der Zeile in der Matrix an, der zweite Index \(k\) aber die Stelle der Spalte\Fn{So oft es die Deutlichkeit erfordert, sollen die unteren Indizes durch Kommata getrennt werden.}. Die erste Zeile und die erste Spalte heißen \emph{gleichstellig}, ebenso die zweite Zeile und die zweite Spalte usw.

Ist \(m=n\), so heißt die Matrix \Go{or-eq-168-1}{(1)} \emph{quadratisch}. In diesem Falle bilden wir das Produkt von \(n\) Elementen der Matrix:
\[\EqKey{or-eq-169-2}a_{1,\alpha_1}\cdot a_{2,\alpha_2}\cdot a_{3,\alpha_3}\cdots a_{n,\alpha_n},\tag{2}\]
wo \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) eine der \(n!\) Anordnungen der Zahlen \(1\), \(2\), \(\cdots\), \(n\) ist. Das Produkt \Go{or-eq-169-2}{(2)} hat die Eigenschaft, aus der einzelnen Zeile und aus der einzelnen Spalte der quadratischen Matrix je ein Element als Faktor zu \NFolio{FR1}{51}enthalten. Auch können wir ein beliebiges Produkt dieser Art durch Anordnung der Faktoren nach „Zeilenindizes“, d. h. nach den ersten Indizes, immer in die Gestalt \Go{or-eq-169-2}{(2)} setzen. Dem Produkt \Go{or-eq-169-2}{(2)} geben wir das Vorzeichen \(+\) oder \(-\), je nachdem die Anordnung \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) gerade oder ungerade ist. Die Summe \(D\) aller \(n!\) so bezeichneten Produkte \Go{or-eq-169-2}{(2)}:
\[\EqKey{or-eq-169-3}D=\sum\pm a_{1,\alpha_1}a_{2,\alpha_2}a_{3,\alpha_3}\cdots a_{n,\alpha_n}\tag{3}\]
heißt die \emph{Determinante} der quadratischen Matrix oder der \(n^{2}\) Elemente \(a_{ik}\). Als symbolische Bezeichnung für diese Determinante benutzt man:
\[\EqKey{or-eq-169-4}D=\begin{vmatrix}a_{11},&a_{12},&\cdots,&a_{1n}\\a_{21},&a_{22},&\cdots,&a_{2n}\\\hdotsfor{4}\\a_{n1},&a_{n2},&\cdots,&a_{nn}\end{vmatrix}\tag{4}\]
oder kurz:
\[D=|a_{ik}|,\tag{5}\]
falls die Anzahl \(n\) selbstverständlich ist\Fn{Eine Verwechslung mit der üblichen Bezeichnung des absoluten Betrages \(|a|\) einer Zahl \(a\) wird mit Rücksicht auf die gerade vorliegende Überlegung immer leicht vermieden werden können.}. Die Zahl \(n\) heißt die \emph{Ordnung} der Determinante, man bezeichnet die Determinante \Go{or-eq-169-4}{(4)} auch als \emph{eine \(n\)-reihige}. Die eben für die Matrizen eingeführten Benennungen übertragen sich sofort; auch die Bezeichnungen \emph{Zeilenindex} und \emph{Spaltenindex} sind sofort verständlich.

Für die ersten drei Ordnungen finden wir:
\[\begin{aligned}&D=|a_{11}|=a_{11},\quad D=\begin{vmatrix}a_{11},&a_{12}\\a_{21},&a_{22}\end{vmatrix}=a_{11}a_{22}-a_{12}a_{21},\\&D=\begin{vmatrix}a_{11},&a_{12},&a_{13}\\a_{21},&a_{22},&a_{23}\\a_{31},&a_{32},&a_{33}\end{vmatrix}\begin{aligned}&=a_{11}a_{22}a_{33}+a_{12}a_{23}a_{31}+a_{13}a_{21}a_{32}-a_{13}a_{22}a_{31}\\&\quad-a_{11}a_{23}a_{32}-a_{12}a_{21}a_{33}.\end{aligned}\end{aligned}\]
Eine einfache Regel zur Berechnung dreireihiger Determinanten entnehme man dem Schema: in dem der Determinante die beiden ersten Spalten nochmals angefügt sind. Die durch ausgezogene Linien verbundenen Elemente geben die drei positiven Glieder von \(D\), die durch die punktierten Linien verbundenen aber die drei negativen Glieder. Das in der Determinante \Go{or-eq-169-4}{(4)} auftretende Glied \(a_{11}a_{22}a_{33}\cdots a_{nn}\) heißt ihr \emph{Hauptglied}.

\Figs{\OneFig{FR1_051.unnumbered}{}}
\NFolio{FR1}{52}Streicht man aus der quadratischen Matrix der Determinante \Go{or-eq-169-4}{(4)} \(\nu\) Zeilen, etwa die \(i_1^{\text{te}}\), \(i_2^{\text{te}}\), \(\cdots\) und \(i_\nu^{\text{te}}\), fort und ebenso \(\nu\) Spalten, nämlich die \(k_1^{\text{te}}\), \(k_2^{\text{te}}\), \(\cdots\) und \(k_\nu^{\text{te}}\), und rückt man den Rest zusammen, so liegt eine quadratische Matrix von \((n-\nu)\) Reihen vor, deren Determinante eine \((n-\nu)\)-reihige \emph{Unterdeterminante} oder kürzer ein \((n-\nu)\)-reihiger \emph{Minor} der Determinante \(D\) genannt wird. Als Bezeichnung des Minors benutzen wir \(D_{i_1,i_2,\cdots,i_\nu|k_1,k_2,\cdots,k_\nu}\). Im Falle \(\nu=1\) schreiben wir statt \(D_{i|k}\) auch \(D_{i,k}\) oder \(D_{ik}\). Läßt man die \(\nu\) eben fortgenommenen Zeilen bestehen, während man gerade die \((n-\nu)\) übrigen fortstreicht, und verfährt man mit den Spalten genau so, so entsteht ein \(\nu\)-reihiger Minor, der als zu \(D_{i_1,i_2,\cdots,i_\nu|k_1,k_2,\cdots,k_\nu}\) \emph{konjugiert} bezeichnet wird. Offenbar ist jeder der beiden Minoren dem anderen konjugiert. Die einreihigen Minoren sind die einzelnen Elemente \(a_{ik}\); konjugiert zu \(a_{ik}\) ist der \((n-1)\)-reihige Minor \(D_{ik}\). Sind die ausgestrichenen Zeilen und Spalten gleichstellig, d. h. gilt \(k_1=i_1\), \(k_2=i_2\), \(\cdots\), so heißt der Minor ein \emph{Hauptminor}. Konjugierte Minoren sind offenbar immer zugleich Hauptminoren.

Aus der Matrix \Go{or-eq-168-1}{(1)} können wir durch Fortnahme von Zeilen und Spalten und Zusammenrücken des Restes auf mannigfaltige Art quadratische Matrizen herstellen. Von der Determinante einer solchen Matrix sagen wir, sie sei \emph{in der Matrix} \Go{or-eq-168-1}{(1)} \emph{enthalten}. Den Extremfall, daß \(m=n\) ist und weder Zeilen noch Spalten gestrichen sind, denken wir dabei eingeschlossen. Gibt es in \Go{or-eq-168-1}{(1)} mindestens eine nicht-verschwindende \(r\)-reihige Determinante, während alle in \Go{or-eq-168-1}{(1)} enthaltenen Determinanten einer Ordnung \(>r\) gleich \(0\) sind, so wird die Zahl \(r\) der \emph{Rang} der Matrix \Go{or-eq-168-1}{(1)} genannt. Unter dem \emph{Range \(r\) einer Determinante} versteht man denjenigen ihrer quadratischen Matrix. Es gilt stets \(r>0\), es sei denn, daß alle Elemente verschwinden.

\Head{\SecKey{1.2-s3}\HeadMark{1.2-h174}{§ 3. Sätze über Determinanten}§ 3. Sätze über Determinanten.}
Die Faktoren des Gliedes \(\pm a_{1,\alpha_1}a_{2,\alpha_2}\cdots a_{n,\alpha_n}\) von \(D\) können wir auch nach Spaltenindizes anordnen und mögen so:
\[\EqKey{or-eq-175-1}\pm a_{1,\alpha_1}a_{2,\alpha_2}\cdots a_{n,\alpha_n}=\pm a_{\beta_1,1}a_{\beta_2,2}\cdots a_{\beta_n,n}\tag{1}\]
erhalten. Die hierzu erforderliche Permutation der Faktoren führt die Anordnung \(1\), \(2\), \(\cdots\), \(n\) der Zeilenindizes in \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) über und die Anordnung \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) der Spaltenindizes in \(1\), \(2\), \(\cdots\), \(n\). Da \(1\), \(2\), \(\cdots\), \(n\) eine gerade Anordnung ist, so folgt, daß die beiden Anordnungen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) und \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) zugleich gerade oder zugleich ungerade sind, je nachdem die ausgeübte Permutation gerade oder ungerade ist. Bei der Bedeutung des Vorzeichens in \Go{or-eq-175-1}{(1)} links folgt: In \Go{or-eq-175-1}{(1)} rechts ist \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) eine gerade oder ungerade Anordnung, je nachdem daselbst das obere oder untere Zeichen gilt. Da zwei verschiedene Anordnungen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) zwei gleichfalls verschiedene Anordnungen \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) liefern, so folgt: \emph{Man kann die Determinante \(D\) an Stelle von} \Go{or-eq-169-3}{(3)}, \Go{or-1.2-s2}{§ 2}, \emph{auch so schreiben:}
\[\EqKey{or-eq-175-2}D=\sum\pm a_{\beta_1,1}a_{\beta_2,2}\cdots a_{\beta_n,n},\tag{2}\] \NFolio{FR1}{53}\emph{wo sich die Summe auf alle \(n!\) Anordnungen \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) bezieht und das obere oder untere Vorzeichen gilt, je nachdem die Anordnung \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) gerade oder ungerade ist.}

Benutzen wir in \Go{or-eq-175-2}{(2)} rechts statt der Bezeichnung \(\beta\) wieder \(\alpha\), so haben wir, von der Gliederanordnung abgesehen, diejenige Summe gewonnen, die aus der Summe \Go{or-eq-169-3}{(3)}, \Go{or-f-FR1-51}{S. 51}, bei Austausch der beiden unteren Indizes im einzelnen Element \(a\), d. h. bei Ersatz der einzelnen Zahl \(a_{ik}\) durch die Zahl \(a_{ki}\) entsteht. Also hat die Determinante:
\[\begin{vmatrix}a_{11},&a_{21},&\cdots,&a_{n1}\\a_{12},&a_{22},&\cdots,&a_{n2}\\\hdotsfor{4}\\a_{1n},&a_{2n},&\cdots,&a_{nn}\end{vmatrix}\]
den gleichen Wert \(D\) wie die Determinante \Go{or-eq-169-4}{(4)}, \Go{or-1.2-s2}{§ 2} (\Go{or-f-FR1-51}{S. 51}): \emph{Eine Determinante bleibt ihrem Werte nach unverändert, wenn man ihre Zeilen und Spalten ohne Änderung ihrer Reihenfolge austauscht.}

Man wechsele in der Determinante \Go{or-eq-169-4}{(4)}, \Go{or-1.2-s2}{§ 2}, die \(i^{\text{te}}\) Zeile mit der \(k^{\text{ten}}\) aus. Auf der rechten Seite von \Go{or-eq-169-3}{(3)}, \Go{or-1.2-s2}{§ 2}, sind dann im einzelnen Gliede die Faktoren \(a_{i,\alpha_i}\) und \(a_{k,\alpha_k}\) durch \(a_{k,\alpha_i}\) bzw. \(a_{i,\alpha_k}\) oder, was für den Wert des Gliedes auf dasselbe hinausläuft, durch \(a_{i,\alpha_k}\) bzw. \(a_{k,\alpha_i}\) zu ersetzen. In der einzelnen Anordnung \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) ist also Transposition von \(\alpha_i\) und \(\alpha_k\) eingetreten. Auch nach dieser Transposition haben wir in der Summe alle \(n!\) verschiedenen Anordnungen der Spaltenindizes, aber die geraden Anordnungen sind mit den ungeraden ausgewechselt, so daß jetzt die geraden Anordnungen die negativen Summenglieder liefern, die ungeraden Anordnungen aber die positiven. Hieraus ergibt sich der Satz: \emph{Bei Transposition zweier Zeilen erfährt der Wert einer Determinante Zeichenwechsel.} Durch Induktion folgt weiter: \emph{Nimmt man eine Permutation der Zeilen einer Determinante vor, so bleibt der Wert \(D\) derselben unverändert oder er erleidet Zeichenwechsel, je nachdem die Permutation gerade oder ungerade ist.} Die entsprechende Überlegung kann man im Anschluß an die Darstellung \Go{or-eq-175-2}{(2)} von \(D\) auch für die Spalten durchführen: \emph{Die vorstehenden Sätze gelten auch für Permutationen der Spalten.}

Man sagt, zwei Zeilen einer Determinante, etwa die \(i^{\text{te}}\) und die \(k^{\text{te}}\), seien einander gleich, wenn \(a_{i1}=a_{k1}\), \(a_{i2}=a_{k2}\), \(\cdots\), \(a_{in}=a_{kn}\) ist, und erklärt entsprechend die Gleichheit zweier Spalten. Dann gilt der Satz: \emph{Sind in einer Determinante \(D\) zwei Zeilen oder zwei Spalten gleich, so hat die Determinante den Wert \(0\).} Bei Austausch der beiden gleichen Zeilen (Spalten) erfährt nämlich der Wert \(D\) Zeichenwechsel und bleibt doch andererseits unverändert.

\Head{\SecKey{1.2-s4}\HeadMark{1.2-h179}{§ 4. Erste Darstellung einer Determinante durch Minoren}§ 4. Erste Darstellung einer Determinante durch Minoren.}
Das Element \(a_{11}\) tritt in der Entwicklung \Go{or-eq-169-3}{(3)}, \Go{or-1.2-s2}{§ 2} (\Go{or-f-FR1-51}{S. 51}), der \(n\)-reihigen Determinante \(D\) in den \((n-1)!\) Gliedern auf, die zu den Anordnungen \(1\), \(\alpha_2\), \(\alpha_3\), \(\cdots\), \(\alpha_n\) der Spaltenindizes gehören. Die Anordnung \(\alpha_2\), \(\alpha_3\), \(\cdots\), \(\alpha_n\) der Zahlen \(2\), \(3\), \(\cdots\), \(n\) ist immer zugleich mit \(1\), \(\alpha_2\), \(\alpha_3\), \(\cdots\), \(\alpha_n\) gerade \NFolio{FR1}{54}bzw. ungerade. Sondern wir aus jenen \((n-1)!\) Gliedern den gemeinsamen Faktor \(a_{11}\) ab, so tritt in die Klammer:
\[\sum\pm a_{2,\alpha_2}a_{3,\alpha_3}\cdots a_{n,\alpha_n}=D_{11},\]
d. h. der zum Element oder „einreihigen Minor“ \(a_{11}\) konjugierte Minor.

Um entsprechend die Glieder in der Entwicklung \Go{or-eq-169-3}{(3)}, \Go{or-1.2-s2}{§ 2}, von \(D\) zu charakterisieren, die ein beliebiges Element \(a_{ik}\) als Faktor enthalten, verwerten wir die Sätze von \Go{or-1.2-s3}{§ 3}. Wir vertauschen die \(i^{\text{te}}\) Zeile der Reihe nach mit der \((i-1)^{\text{ten}}\), \((i-2)^{\text{ten}}\) usw., schließlich mit der ersten, wobei der Wert der Determinante \((i-1)\) Male Zeichenwechsel erfährt, also am Schlusse gleich \((-1)^{i-1}D\) ist. Sodann vertauschen wir die \(k^{\text{te}}\) Spalte der Reihe nach mit der \((k-1)^{\text{ten}}\), der \((k-2)^{\text{ten}}\) usw., schließlich mit der ersten, wodurch weitere \((k-1)\) Zeichenwechsel des Wertes der Determinante bewirkt werden und also am Schlusse \((-1)^{i+k}D\) gewonnen wird. In dieser Determinante \((-1)^{i+k}D\) ist zum nunmehr ersten Elemente \(a_{ik}\) der ursprünglich mit \(D_{ik}\) bezeichnete Minor konjugiert. Mit Rücksicht auf den schon ausgesprochenen Satz über die Glieder mit \(a_{11}\) folgt allgemein: \emph{Sondert man in der Entwicklung} \Go{or-eq-169-3}{(3)}, \Go{or-1.2-s2}{§ 2} (\Go{or-f-FR1-51}{S. 51}), \emph{der Determinante \(D\) aus allen Gliedern, die das Element \(a_{ik}\) enthalten, den Faktor \(a_{ik}\) ab, so tritt in die Klammer der mit dem Vorzeichen \((-1)^{i+k}\) versehene Minor \(D_{ik}\).}

Diesen Klammerausdruck \((-1)^{i+k}D_{ik}\) wollen wir das \emph{Komplement} des Elements \(a_{ik}\) oder des „einreihigen Minors“ \(a_{ik}\) nennen und durch:
\[\EqKey{or-eq-182-1}(-1)^{i+k}D_{ik}=A_{ik}\tag{1}\]
bezeichnen, so daß das Komplement gleich dem konjugierten Minor oder ihm entgegengesetzt ist, je nachdem \((i+k)\) gerade oder ungerade ist.

In jedem Gliede der Darstellung \Go{or-eq-169-3}{(3)}, \Go{or-1.2-s2}{§ 2}, von \(D\) tritt ein und nur ein Element der \(i^{\text{ten}}\) Zeile auf, so daß \(D\) als homogene lineare Funktion der Elemente \(a_{i1}\), \(a_{i2}\), \(\cdots\), \(a_{in}\) der \(i^{\text{ten}}\) Zeile dargestellt werden kann. Ebenso ist es möglich, \(D\) als lineare homogene Funktion der Elemente \(a_{1k}\), \(a_{2k}\), \(\cdots\), \(a_{nk}\) der \(k^{\text{ten}}\) Spalte darzustellen. Der eben aufgestellte Satz lehrt, welche Koeffizienten in diesen Entwicklungen auftreten: \emph{Die \(n\)-reihige Determinante \(D\) kann nach den Elementen einer Zeile in der Gestalt:}
\[\EqKey{or-eq-183-2}D=a_{i1}A_{i1}+a_{i2}A_{i2}+\cdots+a_{in}A_{in}\tag{2}\]
\emph{und nach den Elementen einer Spalte in der Gestalt:}
\[\EqKey{or-eq-183-3}D=a_{1k}A_{1k}+a_{2k}A_{2k}+\cdots+a_{nk}A_{nk}\tag{3}\]
\emph{entwickelt werden, wo allgemein \(A_{ik}\) das Komplement des Elements \(a_{ik}\) ist.} Diese Darstellung von \(D\) mittels einreihiger und \((n-1)\)-reihiger Minoren wird in \Go{or-1.2-s5}{§ 5} verallgemeinert.

Als unmittelbare Folge dieses Satzes ergibt sich: \emph{Haben alle Elemente einer Zeile (Spalte) einen gemeinsamen Faktor, so kann man diesen aus der Zeile (Spalte) herausheben und als Faktor vor das Symbol \(|a_{ik}|\) der Determinante setzen.} Auch der folgende Satz ist einleuchtend: \emph{Sind alle Elemente einer Zeile (Spalte) bis auf eines gleich \(0\), so ist der Wert der Determinante gleich dem Produkt dieses Elementes mit dem zugehörigen Komplemente.}

\NFolio{FR1}{55}Ersetzen wir in einer Determinante die Elemente der \(i^{\text{ten}}\) Zeile durch die entsprechenden Elemente einer anderen Zeile, etwa der \(l^{\text{ten}}\), so werden die Komplemente \(A_{i1}\), \(A_{i2}\), \(\cdots\), \(A_{in}\) hiervon nicht berührt. Die neue Determinante hat aber den Wert \(0\), da sie zwei gleiche Zeilen hat. So ergibt sich der Satz: \emph{Für irgend zwei verschiedene Indizes \(i\), \(l\) gilt die Gleichung:}
\[\EqKey{or-eq-185-4}a_{l1}A_{i1}+a_{l2}A_{i2}+\cdots+a_{ln}A_{in}=0,\quad l\neq i,\tag{4}\]
\emph{und ebenso ergibt sich:}
\[\EqKey{or-eq-185-5}a_{1m}A_{1k}+a_{2m}A_{2k}+\cdots+a_{nm}A_{nk}=0,\quad m\neq k.\tag{5}\]

Addiert man die mit einem beliebigen Faktor \(\sigma\) multiplizierte Gleichung \Go{or-eq-185-4}{(4)} zur Gleichung \Go{or-eq-183-2}{(2)}, so folgt:
\[D=(a_{i1}+\sigma a_{l1})A_{i1}+(a_{i2}+\sigma a_{l2})A_{i2}+\cdots+(a_{in}+\sigma a_{ln})A_{in},\]
und ebenso ergibt sich aus \Go{or-eq-185-5}{(5)} und \Go{or-eq-183-3}{(3)}:
\[D=(a_{1k}+\sigma a_{1m})A_{1k}+(a_{2k}+\sigma a_{2m})A_{2k}+\cdots+(a_{nk}+\sigma a_{nm})A_{nk}.\]
Diese Gleichungen liefern den Satz: \emph{Eine Determinante bleibt ihrem Werte nach unverändert, falls man zu den Elementen einer Zeile (Spalte) die mit irgend einem Faktor \(\sigma\) multiplizierten Elemente einer anderen Zeile (Spalte) addiert.}

Die vorstehenden Sätze erleichtern gelegentlich die Berechnung der Werte der Determinanten. Als Beispiel betrachten wir die Determinante:
\[\EqKey{or-eq-187-6}D=\begin{vmatrix}1,&a_1,&a_1^{2},&\cdots,&a_1^{n-1}\\1,&a_2,&a_2^{2},&\cdots,&a_2^{n-1}\\\hdotsfor{5}\\1,&a_n,&a_n^{2},&\cdots,&a_n^{n-1}\end{vmatrix},\tag{6}\]
deren Zeilen aus den Potenzen von \(n\) Größen \(a_1\), \(a_2\), \(\cdots\), \(a_n\) aufgebaut sind. Im Falle \(n=2\) gilt \(D=a_2-a_1\). Für \(n=3\) wolle man die entwickelten Sätze in folgender Art anwenden: Man addiere die mit \(-a_1\) multiplizierte zweite Spalte zur dritten (um diese kurze Ausdrucksweise zu benutzen) und hierauf die mit \(-a_1\) multiplizierte erste Spalte zur zweiten. Es folgt:
\[\begin{aligned}D&=\begin{vmatrix}1,&0,&0\\1,&a_2-a_1,&(a_2-a_1)a_2\\1,&a_3-a_1,&(a_3-a_1)a_3\end{vmatrix}=\begin{vmatrix}a_2-a_1,&(a_2-a_1)a_2\\a_3-a_1,&(a_3-a_1)a_3\end{vmatrix}\\&=(a_2-a_1)(a_3-a_1)\cdot\begin{vmatrix}1,&a_2\\1,&a_3\end{vmatrix}\end{aligned}\]
und also
\[\begin{vmatrix}1,&a_1,&a_1^{2}\\1,&a_2,&a_2^{2}\\1,&a_3,&a_3^{2}\end{vmatrix}=(a_2-a_1)(a_3-a_1)(a_3-a_2).\tag{7}\]
Der rechtsstehende Ausdruck heißt das \emph{Differenzenprodukt} der Größen \(a_1\), \(a_2\), \(a_3\); die Differenzen je zweier dieser Größen sind dabei so gebildet, daß \NFolio{FR1}{56}die Zahl mit dem größeren Index den Minuenden abgibt. Entsprechend gilt für jedes \(n\):
\[\EqKey{or-eq-187-8}\begin{vmatrix}1,&a_1,&a_1^{2},&\cdots,&a_1^{n-1}\\1,&a_2,&a_2^{2},&\cdots,&a_2^{n-1}\\\hdotsfor{5}\\1,&a_n,&a_n^{2},&\cdots,&a_n^{n-1}\end{vmatrix}\begin{array}{r}=(a_2-a_1)(a_3-a_1)\cdots(a_n-a_1)\\\cdot(a_3-a_2)\cdots(a_n-a_2)\\\hdotsfor{1}\\\cdot(a_n-a_{n-1}),\end{array}\tag{8}\]
\emph{wo rechts das Differenzenprodukt der \(n\) Zahlen \(a_1\), \(a_2\), \(\cdots\), \(a_n\) steht.} Die Gleichung \Go{or-eq-187-8}{(8)} zeigt man mittels der obigen Sätze durch vollständige Induktion. Indem man wie im Falle \(n=3\) verfährt, also die mit \(-a_1\) multiplizierte \((n-1)^{\text{te}}\) Spalte zur \(n^{\text{ten}}\) addiert, sodann die mit \(-a_1\) multiplizierte \((n-2)^{\text{te}}\) Spalte zur \((n-1)^{\text{ten}}\) usw., folgt für die Determinante \Go{or-eq-187-6}{(6)}:
\[\begin{aligned}D&=\begin{vmatrix}1,&0,&0,&\cdots,&0\\1,&a_2-a_1,&(a_2-a_1)a_2,&\cdots,&(a_2-a_1)a_2^{n-2}\\\hdotsfor{5}\\1,&a_n-a_1,&(a_n-a_1)a_n,&\cdots,&(a_n-a_1)a_n^{n-2}\end{vmatrix}\\&=(a_2-a_1)(a_3-a_1)\cdots(a_n-a_1)\begin{vmatrix}1,&a_2,&a_2^{2},&\cdots,&a_2^{n-2}\\1,&a_3,&a_3^{2},&\cdots,&a_3^{n-2}\\\hdotsfor{5}\\1,&a_n,&a_n^{2},&\cdots,&a_n^{n-2}\end{vmatrix}.\end{aligned}\]

Gilt also die Regel \Go{or-eq-187-8}{(8)} im Falle \((n-1)\), d. h. für die letzte rechtsstehende Determinante, so gilt sie auch im Falle \(n\). Hiermit ist der Schluß der vollständigen Induktion bündig.

Wir schließen noch ein paar Ausführungen an, bei denen wir die \(n^{2}\) Elemente \(a_{ik}\) der Determinante \(D\) als \emph{unabhängige Variable} betrachten. Die Determinante \(D\) ist dann eine \emph{homogene ganze rationale Funktion \(n^{\text{ten}}\) Grades} der \(n^{2}\) Variablen. Für die partiellen Ableitungen erster Ordnung von \(D\) gebrauchen wir die in \Go{or-eq-133-10}{(10)}, \Go{or-f-FR1-40}{S. 40}, eingeführte Bezeichnung der Differentialrechnung, da der Gebrauch der Bezeichnung \(D\) für die Ableitungen hier zu Mißdeutungen Anlaß geben könnte. Aus \Go{or-eq-183-2}{(2)} oder \Go{or-eq-183-3}{(3)} ergibt sich sofort: \emph{Die partielle Ableitung erster Ordnung der Determinante \(D\) in bezug auf das Element \(a_{ik}\) ist:}
\[\EqKey{or-eq-189-9}\frac{\partial D}{\partial a_{ik}}=A_{ik},\tag{9}\]
\emph{wo \(A_{ik}\) das Komplement von \(a_{ik}\) ist.} Die Gleichung \Go{or-eq-183-2}{(2)} kann man demnach auch so schreiben:
\[D=a_{i1}\frac{\partial D}{\partial a_{i1}}+a_{i2}\frac{\partial D}{\partial a_{i2}}+\cdots+a_{in}\frac{\partial D}{\partial a_{in}}.\tag{10}\]
Bildet man diese Gleichung für \(i=1\), \(2\), \(\cdots\), \(n\) und addiert alle \(n\) Gleichungen, so folgt in Übereinstimmung mit dem Eulerschen Satze \Go{or-eq-135-5}{(5)}, \Go{or-f-FR1-41}{S. 41}:
\[nD=\sum_{i,k}a_{ik}\frac{\partial D}{\partial a_{ik}},\]
wo sich die Summe auf alle \(n^{2}\) Elemente \(a_{ik}\) bezieht.

\NFolio{FR1}{57}Wir nennen schließlich noch folgenden Satz: \emph{Die Determinante \(D\) ist eine irreduzibele Funktion ihrer \(n^{2}\) Elemente \(a_{ik}\).} Gäbe es nämlich eine Zerlegung \(D=F\cdot G\) in das Produkt zweier ganzer Funktionen der \(a_{ik}\), so sei das Element \(a_{11}\) etwa im Faktor \(F\) enthalten. Dann kann, da \(D\) linear in den Elementen der ersten Zeile ist, überhaupt keines der Elemente \(a_{11}\), \(a_{12}\), \(\cdots\), \(a_{1n}\) in \(G\) vorkommen, sie müssen vielmehr alle in \(F\) enthalten sein. Da aber \(D\) auch linear in den Elementen der \(k^{\text{ten}}\) Spalte ist, so werden mit \(a_{1k}\) überhaupt alle Elemente \(a_{1k}\), \(a_{2k}\), \(\cdots\), \(a_{nk}\) nur in \(F\) vorkommen. \(G\) ist somit von den Variablen \(a_{ik}\) frei, also eine Konstante, womit die Behauptung bewiesen ist.

\Head{\SecKey{1.2-s5}\HeadMark{1.2-h191}{§ 5. Allgemeine Darstellung einer Determinante durch Minoren}§ 5. Allgemeine Darstellung einer Determinante durch Minoren.}
In \Go{or-1.2-s2}{§ 2} (\Go{or-f-FR1-52}{S. 52}) wurden die Paare zueinander konjugierter Minoren eingeführt. Der \((n-\nu)\)-reihige Minor \(D_{i_1,i_2,\cdots,i_\nu|k_1,k_2,\cdots,k_\nu}\) entstand durch Fortstreichung der \(i_1^{\text{ten}}\), \(i_2^{\text{ten}}\), \(\cdots\) und \(i_\nu^{\text{ten}}\) Zeile und der \(k_1^{\text{ten}}\), \(k_2^{\text{ten}}\), \(\cdots\) und \(k_\nu^{\text{ten}}\) Spalte und Zusammenrückung des Restes\Fn{Die Zahlen \(i_1\), \(i_2\), \(\cdots\), \(i_\nu\) und \(k_1\), \(k_2\), \(\cdots\), \(k_\nu\) denken wir nach ansteigender Größe geordnet.}. Die hierbei doppelt durchstrichenen Elemente liefern den konjugierten Minor, der \(\nu\)-reihig ist und durch \(M_{i_1,i_2,\cdots,i_\nu|k_1,k_2,\cdots,k_\nu}\) bezeichnet werden mag. Die beiden konjugierten Hauptminoren \(M_{1,2,\cdots,\nu|1,2,\cdots,\nu}\) und \(D_{1,2,\cdots,\nu|1,2,\cdots,\nu}\), die kurz \(M\) und \(D\) heißen mögen, sind gegeben durch:
\[\EqKey{or-eq-192-1}\left\{\begin{aligned}M&=\sum\pm a_{1,\alpha_1}a_{2,\alpha_2}\cdots\alpha_{\nu,\alpha_\nu}\Sic{11},\\D&=\sum\pm a_{\nu+1,\alpha_{\nu+1}},\Sic{12}a_{\nu+2,\alpha_{\nu+2}}\cdots a_{n,\alpha_n},\end{aligned}\right.\tag{1}\]
wo sich die Summen auf die \(\nu!\) Anordnungen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_\nu\) der Zahlen \(1\), \(2\), \(\cdots\), \(\nu\) und die \((n-\nu)!\) Anordnungen \(\alpha_{\nu+1}\), \(\alpha_{\nu+2}\), \(\ldots\), \(\alpha_n\) der Zahlen \(\nu+1\), \(\nu+2\), \(\cdots\), \(n\) beziehen. Da jede der Zahlen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_\nu\) kleiner ist als jede der Zahlen \(\alpha_{\nu+1}\), \(\ldots\), \(\alpha_n\), so treten bei der Zusammensetzung zweier Anordnungen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_\nu\) und \(\alpha_{\nu+1}\), \(\alpha_{\nu+2}\), \(\cdots\), \(\alpha_n\) zur Anordnung \(\alpha_1\), \(\cdots\), \(\alpha_\nu\), \(\alpha_{\nu+1}\), \(\ldots\), \(\alpha_n\) neue „Abfolgen“ (vgl. \Go{or-1.2-s1}{§ 1}, \Go{or-f-FR1-49}{S. 49}) über die in den zusammensetzenden Anordnungen enthaltenen nicht auf. Die zusammengesetzte Anordnung ist also gerade oder ungerade, je nachdem die beiden zusammensetzenden Anordnungen gleichartig oder ungleichartig sind. Durch Multiplikation der Gleichungen \Go{or-eq-192-1}{(1)} ergibt sich für \(M\cdot D\) ein Aggregat von \(\nu!\cdot(n-\nu)!\) Gliedern, die sämtlich auch in der Entwicklung \Go{or-eq-169-3}{(3)}, \Go{or-f-FR1-51}{S. 51}, der Determinante \(D\) auftreten.

Wir kehren zu den beiden konjugierten Minoren \(M_{i_1,\cdots,i_\nu|k_1,\cdots,k_\nu}\) und \(D_{i_1,\cdots,i_\nu|k_1,\cdots,k_\nu}\) zurück und wollen durch Zeilen- und Spaltenumordnung in der Matrix von \(D\) erreichen, daß die eben genannten Minoren an die Stellen der Minoren \Go{or-eq-192-1}{(1)} treten. Zu diesem Zwecke vertauschen wir die \(i_1^{\text{te}}\) Zeile der Reihe nach mit den \((i_1-1)\) voraufgehenden Zeilen, bringen \NFolio{FR1}{58}durch weitere \((i_2-2)\) Vertauschungen die \(i_2^{\text{te}}\) Zeile an die zweite Stelle usw. Der Wert der Determinante erfährt dabei:
\[(i_1-1)+(i_2-2)+\cdots+(i_\nu-\nu)=i_1+i_2+\cdots+i_\nu-\frac{1}{2}\nu(\nu+1)\]
Zeichenwechsel. Verfahren wir hierauf entsprechend mit den Spalten, so erreichen wir die gewünschte Matrix. Die Determinante derselben aber ist:
\[\EqKey{or-eq-193-2}(-1)^{i_1+i_2+\cdots+i_\nu+k_1+k_2+\cdots+k_\nu}D.\tag{2}\]

Wir gehen nun auf die obige Angabe über das Aggregat \(M\cdot D\) zurück und wenden sie auf die eben erhaltene Matrix an. Das in \Go{or-eq-193-2}{(2)} auftretende Vorzeichen wollen wir dem Minor \(D_{i_1,\cdots|k_1,\cdots}\) anhängen und bedienen uns wie in \Go{or-1.2-s4}{§ 4} für \(\nu=1\) der Bezeichnung:
\[\EqKey{or-eq-194-3}\begin{gathered}(-1)^{i_1+i_2+\cdots+i_\nu+k_1+k_2+\cdots+k_\nu}D_{i_1,i_2,\cdots,i_\nu|k_1,k_2,\cdots,k_\nu}\\=A_{i_1,i_2,\cdots,i_\nu|k_1,k_2,\cdots,k_\nu}.\end{gathered}\tag{3}\]
Den so mit einem Vorzeichen versehenen Minor aber wollen wir als das \emph{Komplement} des Minors \(M_{i_1,i_2,\cdots,i_\nu|k_1,k_2,\cdots,k_\nu}\) bezeichnen. Dann ergibt sich der Satz: \emph{Wenn wir die entsprechend den Gleichungen} \Go{or-eq-192-1}{(1)} \emph{für \(M_{i_1,\cdots|k_1,\cdots}\) und \(A_{i_1,\cdots|k_1,\cdots}\) gültigen Aggregate zu \(\nu!\) und \((n-\nu)!\) Gliedern miteinander multiplizieren, so erhalten wir ein Aggregat von \(\nu!\cdot(n-\nu)!\) verschiedenen Gliedern, die sämtlich auch in der Entwicklung} \Go{or-eq-169-3}{(3)}, \Go{or-f-FR1-51}{S. 51}, \emph{der Determinante \(D\) auftreten.}

Man wolle nun aus der Matrix der Determinante \(D\) die „\emph{\(\nu\)-zeilige}“ Matrix:
\[\EqKey{or-eq-195-4}\begin{array}{llll}a_{i_1,1},&a_{i_1,2},&\cdots,&a_{i_1,n}\\a_{i_2,1},&a_{i_2,2},&\cdots,&a_{i_2,n}\\\hdotsfor{4}\\a_{i_\nu,1},&a_{i_\nu,2},&\cdots,&a_{i_\nu,n}\end{array}\tag{4}\]
herausheben und denke die gesamten in dieser Matrix enthaltenen \(\nu\)-reihigen Determinanten hergestellt, die wir als Minoren von \(D\) durch \(M\), \(M'\), \(M''\), \(\cdots\) bezeichnen. Ihre Komplemente seien \(A\), \(A'\), \(A''\), \(\cdots\). Die Produkte \(M\cdot A\), \(M'\cdot A'\), \(M''\cdot A''\), \(\cdots\) denken wir wie oben in Aggregate zu je \(\nu!(n-\nu)!\) Gliedern entwickelt. Alle diese Glieder sind, wie wir sahen, mit dem richtigen Vorzeichen auch in \(D\) enthalten. Aber auch umgekehrt wird ein beliebiges Glied von \(D\) von einem und nur einem der Produkte \(M\cdot A\), \(M'\cdot A'\), \(\cdots\) geliefert. Irgend ein Glied von \(D\) können wir nämlich durch Umordnung der Faktoren in die Gestalt kleiden:
\[\pm(a_{i_1,l_1}a_{i_2,l_2}\cdots a_{i_\nu,l_\nu})\cdot(a_{i_{\nu+1},l_{\nu+1}}\cdots a_{i_n,l_n}).\]
Dieses Glied wird von demjenigen unter den Produkten \(M\cdot A\), \(M'\cdot A'\), \(\cdots\) und nur von dem geliefert, dessen \(M\) die Spaltenindizes \(l_1\), \(l_2\), \(\cdots\), \(l_n\Sic{13}\) besitzt. Die Produkte \(M\cdot A\), \(M'\cdot A'\), \(\cdots\) erschöpfen somit genau alle \(n!\) Glieder der Entwicklung \Go{or-eq-169-3}{(3)}, \Go{or-f-FR1-51}{S. 51}, so daß, da das einzelne Produkt \(\nu!(n-\nu)!\) Glieder liefert, die Anzahl der Produkte \(M\cdot A\), \(M'\cdot A'\), \(\cdots\) durch:
\[\frac{n!}{\nu!(n-\nu)!}=\binom{n}{\nu}\] \NFolio{FR1}{59}gegeben ist\Fn{Dies ist auch leicht direkt einzusehen. Es handelt sich um die Anzahl von Kombinationen zu je \(\nu\) verschiedenen Dingen, die man aus \(n\) verschiedenen Dingen herausgreifen kann. Diese Anzahl ist durch den Binominalkoeffizienten\Sic{14} \(\binom{n}{\nu}\) gegeben.}. Die vorstehende Überlegung hat uns zu folgendem nach \Sp{Laplace} benanntem Satze geführt: \emph{Der Wert der Determinante \(D\) ist in der Gestalt der \(\binom{n}{\nu}\)-gliedrigen Summe:}
\[\EqKey{or-eq-195-5}D=M\cdot A+M'\cdot A'+M''\cdot A''+\cdots\tag{5}\]
\emph{darstellbar, wo die \(M\), \(M'\), \(M''\), \(\cdots\) die in der Matrix} \Go{or-eq-195-4}{(4)} \emph{enthaltenen \(\nu\)-reihigen Minoren von \(D\) sind und die \(A\), \(A'\), \(A''\), \(\cdots\) ihre Komplemente bedeuten.}

Es ist einleuchtend, daß wir eine entsprechende Entwicklung von \(D\) nach Minoren einer „\emph{\(\nu\)-spaltigen}“ Matrix durchführen können. Für \(\nu=1\) erhalten wir die Gleichungen \Go{or-eq-183-2}{(2)} und \Go{or-eq-183-3}{(3)}, \Go{or-1.2-s4}{§ 4} (\Go{or-f-FR1-54}{S. 54}), wieder.

\Head{\SecKey{1.2-s6}\HeadMark{1.2-h197}{§ 6. Geränderte Determinanten}§ 6. Geränderte Determinanten.}
Die in \Go{or-1.2-s4}{§ 4} und \Go{or-1.2-s5}{5} entwickelten Sätze verwerten wir bei der Berechnung von Determinanten, die aus der bisher betrachteten \(n\)-reihigen Determinante \(|a_{ik}|\) durch „Ränderung“ entstehen. Als \emph{einfach geränderte} Determinante \(D=|a_{ik}|\) bezeichnen wir die \((n+1)\)-reihige Determinante:
\[D^{(1)}=\begin{vmatrix}a_{11},&a_{12},&\cdots,&a_{1n},&u_1\\a_{21},&a_{22},&\cdots,&a_{2n},&u_2\\\hdotsfor{5}\\a_{n1},&a_{n2},&\cdots,&a_{nn},&u_n\\v_1,&v_2,&\cdots,&v_n,&0\end{vmatrix},\tag{1}\]
in der der Determinante \(D\) eine \((n+1)^{\text{te}}\) Spalte der Elemente \(u_1\), \(u_2\), \(\cdots\), \(u_n\), \(0\) und eine \((n+1)^{\text{te}}\) Zeile der Elemente \(v_1\), \(v_2\), \(\cdots\), \(v_n\), \(0\) angefügt ist. Entsprechend führen wir als \emph{\(\nu\)-fach geränderte} Determinante ein:
\[\EqKey{or-eq-198-2}D^{(\nu)}=\begin{vmatrix}a_{11},&\cdots,&a_{1n},&u_{11},&u_{12},&\cdots,&u_{1\nu}\\a_{21},&\cdots,&a_{2n},&u_{21},&u_{22},&\cdots,&u_{2\nu}\\\hdotsfor{7}\\a_{n1},&\cdots,&a_{nn},&u_{n1},&u_{n2},&\cdots,&u_{n\nu}\\v_{11},&\cdots,&v_{1n},&0,&0,&\cdots,&0\\\hdotsfor{7}\\v_{\nu1},&\cdots,&v_{\nu n},&0,&0,&\cdots,&0\end{vmatrix}.\tag{2}\]

Nach \Go{or-eq-183-2}{(2)}, \Go{or-1.2-s4}{§ 4} (\Go{or-f-FR1-54}{S. 54}), ist \(D^{(1)}\) als lineare homogene Funktion der \(v_1\), \(v_2\), \(\cdots\), \(v_n\) darstellbar, wobei \(v_k\) als Faktor die mit \((-1)^{k+n+1}\) multiplizierte Determinante erhält, die aus der \(n\)-reihigen Determinante \(D\) durch Ausstreichen der \(k^{\text{ten}}\) Spalte und Zusatz der letzten, die Elemente \(u_1\), \(u_2\), \(\cdots\), \(u_n\) enthaltenden Spalte entsteht. Diese Determinante ist dann nach \Go{or-eq-183-3}{(3)}, \Go{or-1.2-s4}{§ 4} (\Go{or-f-FR1-54}{S. 54}), als lineare homogene Funktion der \(u_1\), \(u_2\), \(\cdots\), \(u_n\) darstellbar, wobei \NFolio{FR1}{60}\(u_i\) als Faktor den mit \((-1)^{n+i}\) multiplizierten Minor \(D_{ik}\) von \(D\) gewinnt. Da \((-1)^{i+k}D_{ik}=A_{ik}\) das Komplement von \(a_{ik}\) ist, so folgt als \emph{Darstellung der einfach geränderten Determinante:}
\[D^{(1)}=-\sum_{i=1}^{n}\sum_{k=1}^{n}A_{ik}u_iv_k.\tag{3}\]

Ist \(\nu\) eine beliebige, die Bedingung \(\nu<n\) befriedigende Zahl, so stützen wir uns bei der Berechnung von \(D^{(\nu)}\) auf den Laplaceschen Satz \Go{or-eq-195-5}{(5)}, \Go{or-f-FR1-59}{S. 59}, und ziehen zu diesem Zwecke zunächst die \(\nu\)-zeilige Matrix heran:
\[\EqKey{or-eq-200-4}\begin{array}{llllllll}v_{11},&v_{12},&\cdots,&v_{1n},&0,&0,&\cdots,&0\\v_{21},&v_{22},&\cdots,&v_{2n},&0,&0,&\cdots,&0\\\hdotsfor{8}\\v_{\nu1},&v_{\nu2},&\cdots,&v_{\nu n},&0,&0,&\cdots,&0.\end{array}\tag{4}\]

Eine quadratische Matrix, die in einer Spalte lauter Nullen hat, liefert eine verschwindende Determinante. Die im Laplaceschen Satze als Minoren von \(D^{(\nu)}\) heranzuziehenden \(\nu\)-reihigen Determinanten der Matrix \Go{or-eq-200-4}{(4)} werden von den ersten \(n\) Spalten dieser Matrix geliefert. Wir haben also \(\binom{n}{\nu}\) solche Minoren und wir wollen den, welcher von der \(k_1^{\text{ten}}\), \(k_2^{\text{ten}}\) \(\cdots\) und \(k_\nu^{\text{ten}}\) Spalte geliefert wird, mit \(V_{k_1,k_2,\cdots,k_\nu}\) bezeichnen. Der mit \(V_{k_1,k_2,\cdots,k_\nu}\) konjugierte Minor ist eine \(n\)-reihige Determinante, die aus der ursprünglichen Determinante \(D\) durch Fortnahme der \(k_1^{\text{ten}}\), \(k_2^{\text{ten}}\) \(\cdots\) und \(k_\nu^{\text{ten}}\) Spalte und durch Zufügen weiterer \(\nu\) aus den Zahlen \(u\) bestehenden Spalten entsteht. Fügen wir noch das Vorzeichen:
\[\EqKey{or-eq-201-5}(-1)^{k_1+k_2+\cdots+k_\nu+(n+1)+(n+2)+\cdots+(n+\nu)}\tag{5}\]
als Faktor hinzu, so erhalten wir das als Faktor von \(V_{k_1,k_2,\cdots,k_\nu}\) in der Entwicklung \Go{or-eq-195-5}{(5)}, \Go{or-f-FR1-59}{S. 59}, der geränderten Determinante \(D^{(\nu)}\) auftretende Komplement von \(V_{k_1,k_2,\cdots,k_\nu}\).

Den eben beschriebenen zu \(V_{k_1,k_2,\cdots,k_\nu}\) konjugierten Minor entwickele man jetzt gleichfalls nach dem Laplaceschen Satze, indem man die \(\nu\)-spaltige Matrix zugrunde legt:
\[\EqKey{or-eq-202-6}\begin{array}{llll}u_{11},&u_{12},&\cdots,&u_{1\nu}\\u_{21},&u_{22},&\cdots,&u_{2\nu}\\\hdotsfor{4}\\u_{n1},&u_{n2},&\cdots,&u_{n\nu}.\end{array}\tag{6}\]
Ihr entstammen \(\binom{n}{\nu}\) Minoren, deren einzelne wir, ihren Zeilen entsprechend, durch \(U_{i_1,i_2,\cdots,i_\nu}\) bezeichnen. Konjugiert zu \(U_{i_1,i_2,\cdots,i_\nu}\) aber ist der mit \(D_{i_1,i_2,\cdots,i_\nu|k_1,k_2,\cdots,k_\nu}\) bezeichnete Minor der ursprünglichen Determinante, und das Komplement entsteht aus diesem Minor durch Hinzufügung des Faktors:
\[(-1)^{i_1+i_2+\cdots+i_\nu+n+(n-1)+(n-2)+\cdots+(n-\nu+1)},\tag{7}\]
der mit dem Vorzeichen \Go{or-eq-201-5}{(5)} multipliziert:
\[(-1)^{\nu}\cdot(-1)^{i_1+i_2+\cdots+i_\nu+k_1+k_2+\cdots+k_\nu}\]
ergibt.

\NFolio{FR1}{61}Mit Benutzung von \Go{or-eq-194-3}{(3)}, \Go{or-1.2-s5}{§ 5} (\Go{or-f-FR1-58}{S. 58}), findet man jetzt unter Zusammenfassung der beiden durchgeführten Laplaceschen Entwicklungen den Satz: \emph{Ist \(\nu<n\), so ergibt sich für die \(\nu\)-fach geränderte Determinante \(D^{(\nu)}\) die Darstellung als Aggregat von \(\binom{n}{\nu}^{2}\) Gliedern:}
\[D^{(\nu)}=(-1)^{\nu}\sum_{i_1,i_2,\cdots}\sum_{k_1,k_2,\cdots}A_{i_1,i_2,\cdots,i_\nu|k_1,k_2,\cdots,k_\nu}U_{i_1,i_2,\cdots,i_\nu}\cdot V_{k_1,k_2,\cdots,k_\nu}\tag{8}\]
\emph{wo die \(U\) und \(V\) die \(\nu\)-reihigen Minoren der \(\nu\) letzten Spalten bzw. Zeilen von \(D^{(\nu)}\) und die Koeffizienten \(A\) die in} \Go{or-1.2-s5}{§ 5} \emph{so bezeichneten Determinanten sind.}

Für \(\nu=n\) liefert die Matrix \Go{or-eq-200-4}{(4)} nur die eine durch \(V\) zu bezeichnende Determinante der \(n^{2}\) Elemente \(v\), während alle übrigen ihr entstammenden \(n\)-reihigen Determinanten verschwinden. Konjugiert zu \(V\) in \(D^{(\nu)}\) ist die \(n\)-reihige Determinante \(U\) der Matrix \Go{or-eq-202-6}{(6)}, das Vorzeichen \Go{or-eq-201-5}{(5)} aber liefert einfach \((-1)^{n}\). \emph{Die \(n\)-fach geränderte Determinante \(D^{(n)}\) hat den von den \(a_{ik}\) unabhängigen Wert:}
\[\EqKey{or-eq-204-9}D^{(n)}=(-1)^{n}U\cdot V,\tag{9}\]
\emph{wo \(U\) und \(V\) die \(n\)-reihigen Determinanten \(|u_{ik}|\) und \(|v_{ik}|\) sind.}

Für \(\nu>n\) verschwinden alle \(\nu\)-reihigen Determinanten der Matrix \Go{or-eq-200-4}{(4)}. \emph{Die geränderte Determinante} \Go{or-eq-198-2}{(2)} \emph{verschwindet, sobald \(\nu>n\) gilt.}

\Head{\SecKey{1.2-s7}\HeadMark{1.2-h206}{§ 7. Multiplikation von Matrizen und von Determinanten}§ 7. Multiplikation von Matrizen und von Determinanten.}
Die Matrizen sind Systeme von Zahlen in gewisser Anordnung. Man kann diese Systeme als eine Art \emph{komplexer Größen} auffassen und für diese eine Algebra ausbilden. Ein paar Sätze einer solchen „Matrizenalgebra“ sollen hier entwickelt werden; weitere Sätze kommen in anderer Gestalt später bei der Lehre von den „linearen Substitutionen“ zur Behandlung. Zunächst soll die Multiplikation zweier quadratischer Matrizen:
\[\EqKey{or-eq-207-1}\begin{array}{llll}a_{11},&a_{12},&\cdots,&a_{1n}\\a_{21},&a_{22},&\cdots,&a_{2n}\\\hdotsfor{4}\\a_{n1},&a_{n2},&\cdots,&a_{nn}\end{array}\quad\begin{array}{llll}b_{11},&b_{12},&\cdots,&b_{1n}\\b_{21},&b_{22},&\cdots,&b_{2n}\\\hdotsfor{4}\\b_{n1},&b_{n2},&\cdots,&b_{nn}\end{array}\tag{1}\]
von je \(n^{2}\) Elementen behandelt werden. Wir wollen diese Matrizen kurz durch \(\mathfrak{a}\) und \(\mathfrak{b}\) bezeichnen\Fn{Systeme endlich vieler oder unendlich vieler Größen, Funktionen oder sonstiger Gebilde sollen durch Frakturschrift bezeichnet werden.}.

Um nun das Produkt \(\mathfrak{a}\cdot\mathfrak{b}\) zu erklären, multiplizieren wir die \(n\) Elemente der \(i^{\text{ten}}\) Zeile von \(\mathfrak{a}\) bzw. mit den gleichstelligen Elementen der \(k^{\text{ten}}\) Spalte von \(\mathfrak{b}\) und bilden die Summe der \(n\) Produkte, die wir \(c_{ik}\) nennen:
\[\EqKey{or-eq-208-2}a_{i1}b_{1k}+a_{i2}b_{2k}+\cdots+a_{in}b_{nk}=c_{ik}.\tag{2}\]
\emph{Unter dem Produkte \(\mathfrak{a}\cdot\mathfrak{b}\) der beiden Matrizen} \Go{or-eq-207-1}{(1)} \emph{verstehen wir dann die Matrix}
\[\EqKey{or-eq-208-3}\begin{array}{llll}c_{11},&c_{12},&\cdots,&c_{1n}\\c_{21},&c_{22},&\cdots,&c_{2n}\\\hdotsfor{4}\\c_{n1},&c_{n2},&\cdots,&c_{nn}.\end{array}\tag{3}\]

\NFolio{FR1}{62}Hiernach ist \(\mathfrak{b}\cdot\mathfrak{a}\) die Matrix der \(n^{2}\) durch:
\[c'_{ik}=b_{i1}a_{1k}+b_{i2}a_{2k}+\cdots+b_{in}a_{nk}\tag{4}\]
gegebenen Elemente \(c'_{ik}\). Dabei gilt \(c'_{ik}=c_{ik}\) allgemein nur dann, wenn \(a_{ik}=b_{ik}\) ist. Heißen also zwei Matrizen dann und nur dann gleich, wenn ihre gleichstelligen Elemente gleich sind, so sind die Produkte \(\mathfrak{a}\cdot\mathfrak{b}\) und \(\mathfrak{b}\cdot\mathfrak{a}\) zweier ungleichen Matrizen verschieden: \emph{Das kommutative Gesetz der elementaren Algebra gilt für die Produkte von Matrizen nicht.}

Es mögen nun die Determinanten der Matrizen \(\mathfrak{a}\) und \(\mathfrak{b}\) durch \(A\) und \(B\), diejenige der Matrix \Go{or-eq-208-3}{(3)} durch \(C\) bezeichnet werden. Dann gilt der Satz: \emph{Die Determinante \(C\) des Produktes \(\mathfrak{a}\cdot\mathfrak{b}\) der Matrizen \(\mathfrak{a}\) und \(\mathfrak{b}\) ist ihrem Werte nach gleich dem Produkte \(A\cdot B\) der Determinanten \(A\) und \(B\) der Matrizen \(\mathfrak{a}\) und \(\mathfrak{b}\).} Zum Beweise bilde man die \(n\)-reihige Determinante, in der die Elemente des Hauptgliedes (vgl. \Go{or-f-FR1-51}{S. 51}) durchweg gleich \(-1\), alle anderen Elemente aber gleich \(0\) sind, und rändere diese Determinante in folgender Art \(n\)-fach mittels der Elemente von \(\mathfrak{a}\) und \(\mathfrak{b}\):
\[D^{(n)}=\begin{vmatrix}-1,&\cdots,&0,&b_{11},&\cdots,&b_{1n}\\\hdotsfor{6}\\0,&\cdots,&-1,&b_{n1},&\cdots,&b_{nn}\\a_{11},&\cdots,&a_{1n},&0,&\cdots,&0,\\\hdotsfor{6}\\a_{n1},&\cdots,&a_{nn},&0,&\cdots,&0\end{vmatrix}.\tag{5}\]
Dann gilt nach \Go{or-eq-204-9}{(9)} \Go{or-1.2-s6}{§ 6} (\Go{or-f-FR1-61}{S. 61}):
\[\EqKey{or-eq-210-6}D^{(n)}=(-1)^{n}A\cdot B.\tag{6}\]
Nun können wir nach \Go{or-f-FR1-55}{S. 55} ohne Änderung des Wertes \(D^{(n)}\) eine Reihe von Umformungen der Matrix von \(D^{(n)}\) vornehmen. Wir multiplizieren die ersten \(n\) Zeilen der Reihe nach mit \(a_{i1}\), \(a_{i2}\), \(\cdots\), \(a_{in}\) und addieren sie zur \((n+i)^{\text{ten}}\) Zeile. In der abgeänderten Matrix besteht dann die \((n+i)^{\text{te}}\) Zeile aus den Elementen:
\[0,\cdots,0,c_{i1},c_{i2},\cdots,c_{in}.\]
Führen wir diese Maßregel der Reihe nach für \(i=1\), \(2\), \(\cdots\), \(n\) durch, so gelangen wir zur Darstellung:
\[D^{(n)}=\begin{vmatrix}-1,&0,&\cdots,&0,&b_{11},&\cdots,&b_{1n}\\0,&-1,&\cdots,&0,&b_{21},&\cdots,&b_{2n}\\\hdotsfor{7}\\0,&0,&\cdots,&-1,&b_{n1},&\cdots,&b_{nn}\\0,&0,&\cdots,&0,&c_{11},&\cdots,&c_{1n}\\\hdotsfor{7}\\0,&0,&\cdots,&0,&c_{n1},&\cdots,&c_{nn}\end{vmatrix}\tag{7}\]
von \(D^{(n)}\). Entwickeln wir diese Determinante auf Grund des Laplaceschen Satzes nach den Determinanten der von den letzten \(n\) Zeilen gelieferten Matrix, so reduziert sich die heranzuziehende Summe \Go{or-eq-195-5}{(5)}, \Go{or-1.2-s5}{§ 5} (\Go{or-f-FR1-59}{S. 59}), auf ein einziges Glied:
\[D^{(n)}=(-1)^{n}\cdot C.\]
Der Vergleich mit \Go{or-eq-210-6}{(6)} liefert den zu beweisenden Satz \(C=A\cdot B\).

\NFolio{FR1}{63}Die auf die Gleichung \Go{or-eq-208-2}{(2)} gegründete Multiplikationsregel der Matrizen ergibt hiernach zugleich eine Multiplikationsregel für zwei \(n\)-reihige Determinanten. Während aber diese Regel für die Matrizen eindeutig festgelegt ist, \emph{können wir sie für die Determinanten noch in drei anderen Gestalten erklären.} Nach \Go{or-f-FR1-53}{S. 53} bleibt nämlich eine Determinante ihrem Werte nach unverändert, wenn man ihre Zeilen und Spalten ohne deren Reihenfolge zu ändern austauscht. Hiervon können wir entweder für die Determinante \(B\) oder für \(A\) oder gleichzeitig für \(A\) und \(B\) Gebrauch machen. Es ergibt sich der Satz: \emph{Das Produkt \(A\cdot B\) der zu den Matrizen} \Go{or-eq-207-1}{(1)} \emph{gehörenden Determinanten \(A\), \(B\) kann man an Stelle von \(|c_{ik}|\) auch noch durch die drei \(n\)-reihigen Determinanten \(|c'_{ik}|\), \(|c''_{ik}|\) und \(|c'''_{ik}|\) darstellen, deren Elemente gegeben sind durch:}
\[\EqKey{or-eq-211-8}\left\{\begin{aligned}c'_{ik}&=a_{i1}b_{k1}+a_{i2}b_{k2}+\cdots+a_{in}b_{kn},\\c''_{ik}&=a_{1i}b_{1k}+a_{2i}b_{2k}+\cdots+a_{ni}b_{nk},\\c'''_{ik}&=a_{1i}b_{k1}+a_{2i}b_{k2}+\cdots+a_{ni}b_{kn}.\end{aligned}\right.\tag{8}\]

Das Produkt zweier Matrizen:
\[\EqKey{or-eq-212-9}\begin{array}{llll}a_{11},&a_{12},&\cdots,&a_{1m}\\a_{21},&a_{22},&\cdots,&a_{2m}\\\hdotsfor{4}\\a_{n1},&a_{n2},&\cdots,&a_{nm}\end{array}\quad\begin{array}{llll}b_{11},&b_{12},&\cdots,&b_{1m}\\b_{21},&b_{22},&\cdots,&b_{2m}\\\hdotsfor{4}\\b_{n1},&b_{n2},&\cdots,&b_{nm}\end{array}\tag{9}\]
mit gleicher Anzahl \(n\) der Zeilen und gleicher Spaltenanzahl \(m\) sei bei beliebigen Anzahlen \(m\) und \(n\) jetzt die quadratische \(m\)-reihige Matrix:
\[\EqKey{or-eq-212-10}\begin{array}{llll}c_{11},&c_{12},&\cdots,&c_{1m}\\c_{21},&c_{22},&\cdots,&c_{2m}\\\hdotsfor{4}\\c_{m1},&c_{m2},&\cdots,&c_{mm},\end{array}\tag{10}\]
wo \(c_{ik}\) entsprechend der zweiten Gleichung \Go{or-eq-211-8}{(8)} erklärt sein soll\Fn{Die Fassung der Regel \Go{or-eq-208-2}{(2)} für das Produkt zweier quadratischer Matrizen entspricht einer Rücksicht auf das in Bd. 2 zu betrachtende Gesetz der Zusammensetzung linearer Substitutionen. Würde man in der ersten Matrix \Go{or-eq-207-1}{(1)} Austausch der Zeilen und Spalten vornehmen, so würde die Regel \Go{or-eq-208-2}{(2)} sich unmittelbar der eben gegebenen, für beliebige Anzahlen \(m\), \(n\) gültigen Regel für die Multiplikation der Matrizen \Go{or-eq-212-9}{(9)} unterordnen.}. Zur Berechnung der durch \(C\) zu bezeichnenden Determinante der Matrix \Go{or-eq-212-10}{(10)} knüpfen wir an die \((m+n)\)-reihige Determinante:
\[\EqKey{or-eq-212-11}D=\begin{vmatrix}-1,&0,&\cdots,&0,&b_{11},&b_{12},&\cdots,&b_{1m}\\0,&-1,&\cdots,&0,&b_{21},&b_{22},&\cdots,&b_{2m}\\\hdotsfor{8}\\0,&0,&\cdots,&-1,&b_{n1},&b_{n2},&\cdots,&b_{nm}\\a_{11},&a_{21},&\cdots,&a_{n1},&0,&0,&\cdots,&0\\a_{12},&a_{22},&\cdots,&a_{n2},&0,&0,&\cdots,&0\\\hdotsfor{8}\\a_{1m},&a_{2m},&\cdots,&a_{nm},&0,&0,&\cdots,&0\end{vmatrix}.\tag{11}\] \NFolio{FR1}{64}Addiert man die bzw. mit \(a_{11}\), \(a_{21}\), \(\cdots\), \(a_{n1}\) multiplizierten \(n\) ersten Zeilen zur \((n+1)^{\text{ten}}\) Zeile, so gewinnt diese Zeile die Elemente \(0\), \(\cdots\), \(0\), \(c_{11}\), \(c_{12}\), \(\cdots\), \(c_{1m}\). Durch entsprechende Umgestaltung der weiter folgenden Zeilen ergibt sich:
\[D=\begin{vmatrix}-1,&0,&\cdots,&0,&b_{11},&b_{12},&\cdots,&b_{1m}\\0,&-1,&\cdots,&0,&b_{21},&b_{22},&\cdots,&b_{2m}\\\hdotsfor{8}\\0,&0,&\cdots,&-1,&b_{n1},&b_{n2},&\cdots,&b_{nm}\\0,&0,&\cdots,&0,&c_{11},&c_{12},&\cdots,&c_{1m}\\0,&0,&\cdots,&0,&c_{21},&c_{22},&\cdots,&c_{2m}\\\hdotsfor{8}\\0,&0,&\cdots,&0,&c_{m1},&c_{m2},&\cdots,&c_{mm}\end{vmatrix}=(-1)^{n}\begin{vmatrix}c_{11},&c_{12},&\cdots,&c_{1m}\\c_{21},&c_{22},&\cdots,&c_{2m}\\\hdotsfor{4}\\c_{m1},&c_{m2},&\cdots,&c_{mm}\end{vmatrix}\tag{12}\]
Die Determinante der Matrix \Go{or-eq-212-10}{(10)} ist also gleich \((-1)^{n}D\).

Die Determinante \Go{or-eq-212-11}{(11)} kann andererseits auf Grund des Laplaceschen Satzes \Go{or-eq-195-5}{(5)} \Go{or-f-FR1-59}{S. 59} nach den Determinanten der Matrix:
\[\begin{array}{llllllll}a_{11},&a_{21},&\cdots,&a_{n1},&0,&0,&\cdots,&0\\a_{12},&a_{22},&\cdots,&a_{n2},&0,&0,&\cdots,&0\\\hdotsfor{8}\\a_{1m},&a_{2m},&\cdots,&a_{nm},&0,&0,&\cdots,&0\end{array}\tag{13}\]
entwickelt werden. Ist \(m>n\), so verschwindet jede dieser Determinanten; denn sie hat mindestens eine Spalte, die aus lauter Elementen \(0\) besteht. \emph{Für \(m>n\) verschwindet die Determinante der Matrix} \Go{or-eq-212-10}{(10)}. Da man für \(m=n\) aus \Go{or-eq-212-11}{(11)} sofort \(C=A\cdot B\) wiedergewinnt, so bleibt nur der Fall \(m<n\), wo wir die Determinanten der Matrix:
\[\begin{array}{llll}a_{11},&a_{21},&\cdots,&a_{n1}\\a_{12},&a_{22},&\cdots,&a_{n2}\\\hdotsfor{4}\\a_{1m},&a_{2m},&\cdots,&a_{nm}\end{array}\tag{14}\]
heranzuziehen haben. Streicht man aus der Reihe der \(n\) Spalten die \(i_1^{\text{te}}\), \(i_2^{\text{te}}\), \(\cdots\), \(i_{n-m}^{\text{te}}\), so mögen die Spalten der Indizes \(k_1\), \(k_2\), \(\cdots\), \(k_m\) verbleiben, die nach Umstellung der Zeilen und Spalten die Determinante:
\[\EqKey{or-eq-213-15}\begin{vmatrix}a_{k_1,1},&a_{k_1,2},&\cdots,&a_{k_1,m}\\a_{k_2,1},&a_{k_2,2},&\cdots,&a_{k_2,m}\\\hdotsfor{4}\\a_{k_m,1},&a_{k_m,2},&\cdots,&a_{k_m,m}\end{vmatrix}\tag{15}\]
liefern. Als Minor von \Go{or-eq-212-11}{(11)} ist sie durch \(M_{n+1,n+2,\cdots,n+m|k_1,k_2,\cdots,k_m}\) zu bezeichnen. Das zugehörige Komplement ist nach \Go{or-eq-194-3}{(3)}, \Go{or-f-FR1-58}{S. 58}:
\[\EqKey{or-eq-213-16}(-1)^{mn+1/2\,m(m+1)+k_1+k_2+\cdots+k_m}D_{n+1,n+2,\cdots,n+m|k_1,k_2,\cdots,k_m};\tag{16}\] \NFolio{FR1}{65}dabei ist der letzte Faktor die \(n\)-reihige Determinante:
\[\EqKey{or-eq-213-17}\begin{vmatrix}\cdots,&b_{11},&b_{12},&\cdots,&b_{1m}\\\cdots,&b_{21},&b_{22},&\cdots,&b_{2m}\\\hdotsfor{5}\\\cdots,&b_{n1},&b_{n2},&\cdots,&b_{nm}\end{vmatrix},\tag{17}\]
wo in der ersten Spalte nur in der \(i_1^{\text{ten}}\) Zeile ein von \(0\) verschiedenes Element, nämlich \(-1\), steht, in der zweiten Spalte nur die \(i_2^{\text{te}}\) Zeile das von \(0\) verschiedene Element \(-1\) aufweist usw. bis zur \((n-m)^{\text{ten}}\) Spalte. Man entwickele auch \Go{or-eq-213-17}{(17)} wieder nach dem Laplaceschen Satze, und zwar unter Benutzung der aus den ersten \((n-m)\) Spalten bestehenden Matrix. Diese hat überhaupt nur eine von \(0\) verschiedene Determinante, die von den Zeilen der Indizes \(i_1\), \(i_2\), \(\cdots\), \(i_{n-m}\) geliefert wird und den Wert \((-1)^{n-m}\) hat. Ihr Komplement ist:
\[\EqKey{or-eq-213-18}(-1)^{1/2\,(n-m)(n-m+1)+i_1+i_2+\cdots+i_{n-m}}\begin{vmatrix}b_{k_1,1},&b_{k_1,2},&\cdots,&b_{k_1,m}\\b_{k_2,1},&b_{k_2,2},&\cdots,&b_{k_2,m}\\\hdotsfor{4}\\b_{k_m,1},&b_{k_m,2},&\cdots,&b_{k_m,m}\end{vmatrix},\tag{18}\]
wo wir zu der der Determinante \Go{or-eq-213-15}{(15)} entsprechenden Determinante der zweiten Matrix \Go{or-eq-212-9}{(9)} geführt sind. Der Zusatz von \((-1)^{n-m}\) und des in \Go{or-eq-213-16}{(16)} vor \(D\) stehenden Zeichens liefert wegen
\[k_1+k_2+\cdots+k_m+i_1+i_2+\cdots+i_{n-m}=\frac{1}{2}n(n+1)\]
als Komplement von \Go{or-eq-213-15}{(15)} die mit \((-1)^{n}\) multiplizierte unter \Go{or-eq-213-18}{(18)} angegebene \(m\)-reihige Determinante. Da nun die Determinante \(C\) der Matrix \Go{or-eq-212-10}{(10)} gleich \((-1)^{n}D\) war, so folgt aus dem Laplaceschen Satze \Go{or-eq-195-5}{(5)}, \Go{or-f-FR1-59}{S. 59}, das Ergebnis: \emph{Die Determinante \(C\) des Produktes der Matrizen} \Go{or-eq-212-9}{(9)} \emph{ist im Falle \(m<n\) als \(\binom{n}{m}\)-gliedrige Summe:}
\[\EqKey{or-eq-213-19}C=\sum A_{k_1,k_2,\cdots,k_m}B_{k_1,k_2,\cdots,k_m}\tag{19}\]
\emph{darstellbar, die sich auf alle Paare durch \(A_{k_1,k_2,\cdots,k_m}\) und \(B_{k_1,k_2,\cdots,k_m}\) zu bezeichnender, einander entsprechender Determinanten der beiden Matrizen bezieht.}

\Head{\SecKey{1.2-s8}\HeadMark{1.2-h214}{§ 8. Reziproke Determinanten}§ 8. Reziproke Determinanten.}
Ist \(D=|a_{ik}|\) eine \(n\)-reihige Determinante und \(A_{ik}\) das Komplement ihres Elementes \(a_{ik}\), so bezeichnet man die \(n\)-reihige Determinante:
\[\EqKey{or-eq-215-1}\Delta=\begin{vmatrix}A_{11},&A_{12},&\cdots,&A_{1n}\\A_{21},&A_{22},&\cdots,&A_{2n}\\\hdotsfor{4}\\A_{n1},&A_{n2},&\cdots,&A_{nn}\end{vmatrix}\tag{1}\] \NFolio{FR1}{66}als die zu \(D\) gehörende \emph{reziproke Determinante} oder kurz die \emph{Reziproke} von \(D\). Bildet man das Produkt \(D\cdot\Delta\) unter Benutzung der ersten Regel \Go{or-eq-211-8}{(8)}, \Go{or-1.2-s7}{§ 7}, so ergeben die Formeln \Go{or-eq-183-2}{(2)} und \Go{or-eq-185-4}{(4)}, \Go{or-1.2-s4}{§ 4} (\Go{or-f-FR1-54}{S. 54} ff.):
\[\EqKey{or-eq-215-2}D\cdot\Delta=\begin{vmatrix}D,&0,&\cdots,&0\\0,&D,&\cdots,&0\\\hdotsfor{4}\\0,&0,&\cdots,&D\end{vmatrix}=D^{n}.\tag{2}\]

Wenn man die \(a_{ik}\) als \(n^{2}\) unabhängige Variable betrachtet, so ist \(D\) eine irreduzibele ganze homogene Funktion \(n^{\text{ten}}\) Grades dieser Variablen, die nicht identisch verschwindet. Die beiden zufolge \Go{or-eq-215-2}{(2)} einander gleichen Funktionen \(D\cdot\Delta\) und \(D^{n}\) kann man daraufhin von ihrem gemeinsamen Faktor \(D\) befreien und gewinnt den Satz: \emph{Die Reziproke \(\Delta\) einer \(n\)-reihigen Determinante \(D\) ist ihrem Werte nach gleich \(D^{n-1}\):}
\[\EqKey{or-eq-216-3}\Delta=D^{n-1}.\tag{3}\]

Dieser Satz gestattet folgende Erweiterung. Wir betrachten den \(\nu\)-reihigen Hauptminor \(\boldsymbol{M}_{1,2,\cdots,\nu|1,2,\cdots,\nu}\) von \(\Delta\), dessen \(\nu^{2}\) Elemente in der Matrix von \(\Delta\) oben links stehen. Diesen kurz durch \(\boldsymbol{M}\) zu bezeichnenden Minor kann man als \(n\)-reihige Determinante auch so schreiben:
\[\boldsymbol{M}=\begin{vmatrix}A_{11},&\cdots,&A_{1\nu},&A_{1,\nu+1},&\cdots,&A_{1n}\\\hdotsfor{6}\\A_{\nu1},&\cdots,&A_{\nu\nu},&A_{\nu,\nu+1},&\cdots,&A_{\nu n}\\0,&\cdots,&0,&1,&\cdots,&0\\\hdotsfor{6}\\0,&\cdots,&0,&0,&\cdots,&1\end{vmatrix},\]
wo in den letzten \((n-\nu)\) Zeilen je nur das dem Hauptgliede der Determinante angehörende Element von \(0\) verschieden und gleich \(1\) ist. Bilden wir jetzt das Produkt \(D\cdot\boldsymbol{M}\) nach der ersten Regel \Go{or-eq-211-8}{(8)}, \Go{or-1.2-s7}{§ 7}, so folgt bei Benutzung der Formeln \Go{or-eq-183-2}{(2)} und \Go{or-eq-185-4}{(4)}, \Go{or-1.2-s4}{§ 4} (\Go{or-f-FR1-54}{S. 54} ff.):
\[D\cdot\boldsymbol{M}=\begin{vmatrix}D,&0,&\cdots,&0,&a_{1,\nu+1},&\cdots,&a_{1n}\\0,&D,&\cdots,&0,&a_{2,\nu+1},&\cdots,&a_{2n}\\\hdotsfor{7}\\0,&0,&\cdots,&D,&a_{\nu,\nu+1},&\cdots,&a_{\nu n}\\0,&0,&\cdots,&0,&a_{\nu+1,\nu+1},&\cdots,&a_{\nu+1,n}\\\hdotsfor{7}\\0,&0,&\cdots,&0,&a_{n,\nu+1},&\cdots,&a_{nn}\end{vmatrix}.\]

Also ist \(D\cdot\boldsymbol{M}\) gleich dem Produkte von \(D^{\nu}\) und dem Komplemente \(A_{1,2,\cdots,\nu|1,2,\cdots,\nu}\) des dem Hauptminor \(\boldsymbol{M}\) entsprechenden Hauptminors \(M_{1,2,\cdots,\nu|1,2,\cdots,\nu}\) von \(D\)\Fn{„Entsprechende“ Minoren zweier Determinanten gleicher Ordnung sollen natürlich von gleichstelligen Zeilen und Spalten geliefert werden.}. Wie oben, überzeugen wir uns wieder von \NFolio{FR1}{67}der Möglichkeit, den Faktor \(D\) fortzuheben. Es ergibt sich der Satz: \emph{Der links oben stehende \(\nu\)-reihige Hauptminor der Reziproken \(\Delta\) von \(D\) ist gleich dem Produkte der \((\nu-1)^{\text{ten}}\) Potenz von \(D\) und des Komplementes von dem jenem Minor entsprechenden Hauptminor von \(D\):}
\[\EqKey{or-eq-218-4}\boldsymbol{M}_{1,2,\cdots,\nu|1,2,\cdots,\nu}=D^{\nu-1}\cdot A_{1,2,\cdots,\nu|1,2,\cdots,\nu}.\tag{4}\]

Dieser Satz ist leicht auf beliebige Minoren von \(\Delta\) zu übertragen. Wir stellen zu diesem Zwecke zunächst die Wirkung des Austausches der \(i^{\text{ten}}\) und der \((i-1)^{\text{ten}}\) Zeile von \(D\) auf die Reziproke \(\Delta\) fest. Erstlich erfahren gegenüber dieser Operation alle Elemente \(A\) von \(\Delta\), die weder der \(i^{\text{ten}}\) noch der \((i-1)^{\text{ten}}\) Zeile angehören, Zeichenwechsel, da die \(A\) sich in den Elementen \(a\) von \(D\) durch \((n-1)\)-reihige Determinanten darstellen, in denen zwei benachbarte Zeilen vertauscht werden. Ferner werden jeweils die beiden Minoren \(D_{i-1,k}\) und \(D_{ik}\) ausgetauscht. Aus den \((n-1)\)-reihigen Minoren von \(D\) entstehen aber die Elemente \(A\) von \(\Delta\) nach der Regel \Go{or-eq-182-1}{(1)}, \Go{or-1.2-s4}{§ 4} (\Go{or-f-FR1-54}{S. 54}). Indem wir die Zeilen und Spalten von \(\Delta\) nummerieren, und zwar, wie üblich, von oben bzw. von links aus, wird das einzelne Element \(A\) gleich seinem Minor von \(D\) oder ihm entgegengesetzt, je nachdem die Summe der beiden Nummern von \(A\) in der Matrix von \(\Delta\) gerade oder ungerade ist. Diese Summe ändert sich nun bei der Umstellung der \(i^{\text{ten}}\) und \((i-1)^{\text{ten}}\) Zeile für die Elemente dieser Zeilen je um eine Einheit. Indem wir die Betrachtung auch auf die \(k^{\text{te}}\) und \((k-1)^{\text{te}}\) Spalte übertragen, ergibt sich der Satz: \emph{Der Austausch zweier benachbarter Zeilen oder Spalten von \(D\) hat für die Reziproke \(\Delta\) den entsprechenden Austausch unter gleichzeitigem Zeichenwechsel aller \(n^{2}\) Elemente \(A\) zur Folge.}

Nun sei \(\boldsymbol{M}_{i_1,\cdots,i_\nu|k_1,\cdots,k_\nu}\) ein beliebiger \(\nu\)-reihiger Minor von \(\Delta\), und es seien \(M_{i_1,\cdots|k_1\cdots}\) der entsprechende Minor von \(D\), \(D_{i_1,\cdots|k_1,\cdots}\) sein konjugierter Minor und \(A_{i_1,\cdots|k_1,\cdots}\) sein Komplement, das sich nach \Go{or-eq-194-3}{(3)}, \Go{or-1.2-s5}{§ 5} (\Go{or-f-FR1-58}{S. 58}) aus dem Minor \(D_{i_1,\cdots|k_1,\cdots}\) berechnet. Wie in \Go{or-1.2-s5}{§ 5}, \Go{or-f-FR1-57}{S. 57} ff., verschieben wir jetzt durch wiederholten Austausch je zweier benachbarter Zeilen oder Spalten von \(D\) den vorgelegten Minor \(M\) und damit zugleich \(\boldsymbol{M}\) in den Matrizen von \(D\) bzw. \(\Delta\) nach links und oben. Die Anzahl der hierzu nötigen Einzelvertauschungen ist in \Go{or-1.2-s5}{§ 5} festgestellt. Setzen wir zur Abkürzung \(i_1+\cdots+i_\nu+k_1+\cdots+k_\nu=s\), so geht nach dem letzten Satze \(\boldsymbol{M}\) in \((-1)^{\nu s}\boldsymbol{M}\) über. Weiter geht \(D\) nach \Go{or-eq-193-2}{(2)}, \Go{or-1.2-s5}{§ 5}, in \((-1)^{s}D\) über, während \(D_{i_1,\cdots|k_1,\cdots}\) in der abgeänderten Matrix rechts unten steht und wegen dieser neuen Stellung dem entsprechenden Komplemente gleich ist, d. h. \((-1)^{s}A_{i_1,\cdots|k_1,\cdots}\) als Komplement liefert. Für diese drei Größen \((-1)^{\nu s}\boldsymbol{M}\), \((-1)^{s}D\), \((-1)^{s}A\) ist nun die Gleichung \Go{or-eq-218-4}{(4)} bereits bewiesen:
\[(-1)^{\nu s}\boldsymbol{M}=[(-1)^{s}D]^{\nu-1}\cdot(-1)^{s}A.\]
Fügen wir die Indizes hinzu und lassen überflüssige Faktoren fort, so ergibt sich der Satz: \emph{Irgend ein \(\nu\)-reihiger Minor der Reziproken \(\Delta\) von \(D\) ist gleich dem Produkte der \((\nu-1)^{\text{ten}}\) Potenz von \(D\) und des Komplementes von dem jenem Minor entsprechenden Minor von \(D\):}
\[\EqKey{or-eq-220-5}\boldsymbol{M}_{i_1,\cdots,i_\nu|k_1,\cdots,k_\nu}=D^{\nu-1}\cdot A_{i_1,\cdots,i_\nu|k_1,\cdots,k_\nu}.\tag{5}\]

\NFolio{FR1}{68}Ein \((n-1)\)-reihiger Minor \(\boldsymbol{M}\) möge durch Ausstreichen der \(i^{\text{ten}}\) Zeile und der \(k^{\text{ten}}\) Spalte von \(\Delta\) entstehen. Durch Behaften mit dem Vorzeichen \((-1)^{i+k}\) liefert er das etwa durch \(\alpha_{ik}\) zu bezeichnende Komplement des Elementes \(A_{ik}\) von \(\Delta\). In diesem Falle ist das in \Go{or-eq-220-5}{(5)} rechts stehende \(A\) einfach \((-1)^{i+k}a_{ik}\). Als Spezialfall \(\nu=n-1\) des Satzes \Go{or-eq-220-5}{(5)} folgt: \emph{Das Komplement \(\alpha_{ik}\) des einzelnen Elementes \(A_{ik}\) von \(\Delta\) ist gleich dem Produkte der \((n-2)^{\text{ten}}\) Potenz von \(D\) und des entsprechenden Elementes \(a_{ik}\) von \(D\):}
\[\EqKey{or-eq-221-6}\alpha_{ik}=D^{n-2}a_{ik}.\tag{6}\]

Weiter folgt als Spezialfall \(\nu=2\):
\[\EqKey{or-eq-222-7}\begin{vmatrix}A_{ik},&A_{il}\\A_{mk},&A_{ml}\end{vmatrix}=(-1)^{i+k+l+m}D\cdot D_{i,m|k,l},\tag{7}\]
wo \(i\), \(m\) irgend zwei Zeilenindizes und \(k\), \(l\) irgend zwei Spaltenindizes sind, die die Bedingungen \(i<m\), \(k<l\) befriedigen mögen. Aus \Go{or-eq-221-6}{(6)} geht noch das Ergebnis hervor: \emph{Die Reziproke von \(\Delta\) hat wieder die ursprünglichen Elemente \(a_{ik}\), die jedoch sämtlich mit \(D^{n-2}\) multipliziert sind.}

\Head{\SecKey{1.2-s9}\HeadMark{1.2-h223}{§ 9. Satz von Sylvester}§ 9. Satz von Sylvester.}
Es gelte \(\nu<n\) und \(i>\nu\), \(k>\nu\). Der in der Matrix von \(D\) oben links stehende \(\nu\)-reihige Hauptminor, den wir kurz \(M^{(\nu)}\) nennen wollen:
\[M^{(\nu)}=\begin{vmatrix}a_{11},&a_{12},&\cdots,&a_{1\nu}\\\hdotsfor{4}\\a_{\nu1},&a_{\nu2},&\cdots,&a_{\nu\nu}\end{vmatrix},\tag{1}\]
liefert durch Ränderung\Fn{Die Ränderung weicht von der in \Go{or-1.2-s6}{§ 6} (\Go{or-f-FR1-59}{S. 59} ff.) insofern ab, als das letzte Element der geränderten Determinante nicht notwendig gleich \(0\) sein soll.} mit Elementen der \(i^{\text{ten}}\) Zeile und der \(k^{\text{ten}}\) Spalte die kurz mit \(b_{ik}\) zu bezeichnende \((\nu+1)\)-reihige Determinante:
\[\EqKey{or-eq-224-2}b_{ik}=\begin{vmatrix}a_{11},&\cdots,&a_{1\nu},&a_{1k}\\\hdotsfor{4}\\a_{\nu1},&\cdots,&a_{\nu\nu},&a_{\nu k}\\a_{i1},&\cdots,&a_{i\nu},&a_{ik}\end{vmatrix},\quad i>\nu,\quad k>\nu.\tag{2}\]
Ein nach \Sp{Sylvester} benannter Satz macht alsdann über die \(b_{ik}\) folgende Aussage: \emph{Die \((n-\nu)\)-reihige Determinante:}
\[B=\begin{vmatrix}b_{\nu+1,\nu+1},&\cdots,&b_{\nu+1,n}\\\hdotsfor{3}\\b_{n,\nu+1},&\cdots,&b_{nn}\end{vmatrix}\tag{3}\]
\emph{der \((n-\nu)^{2}\) Elemente \(b_{ik}\) ist ihrem Werte nach gleich dem Produkte von \(D\) und der \((n-\nu-1)^{\text{ten}}\) Potenz des Hauptminors \(M^{(\nu)}\):}
\[\EqKey{or-eq-224-4}B=D\cdot(M^{(\nu)})^{n-\nu-1}.\tag{4}\]

\NFolio{FR1}{69}Zum Beweise knüpfen wir an den in der Matrix von \(\Delta\) rechts unten stehenden \((n-\nu)\)-reihigen Hauptminor an:
\[\EqKey{or-eq-225-5}\boldsymbol{M}=\begin{vmatrix}A_{\nu+1,\nu+1},&\cdots,&A_{\nu+1,n}\\\hdotsfor{3}\\A_{n,\nu+1},&\cdots,&A_{nn}\end{vmatrix},\tag{5}\]
dessen Wert sich nach \Go{or-eq-220-5}{(5)}, \Go{or-1.2-s8}{§ 8}, zu:
\[\EqKey{or-eq-225-6}\boldsymbol{M}=D^{n-\nu-1}\cdot M^{(\nu)}\tag{6}\]
berechnet. Streicht man in \Go{or-eq-225-5}{(5)} die Zeile des Index \(i\) und die Spalte des Index \(k\), so verbleibt ein \((n-\nu-1)\)-reihiger Minor von \(\Delta\), der wieder nach dem Satz \Go{or-eq-220-5}{(5)}, \Go{or-1.2-s8}{§ 8}, den Wert:
\[(-1)^{i+k}D^{n-\nu-2}\cdot b_{ik}\tag{7}\]
hat, \(b_{ik}\) im Sinne der Erklärung \Go{or-eq-224-2}{(2)} gemeint. Andererseits ergibt dieser Minor, mit \((-1)^{i-\nu+k-\nu}=(-1)^{i+k}\) multipliziert, das Komplement von \(A_{ik}\) bei der Entwicklung der Determinante \Go{or-eq-225-5}{(5)}. Also ist dieses Komplement gleich \(D^{n-\nu-2}b_{ik}\), so daß die Reziproke von \Go{or-eq-225-5}{(5)} den Wert:
\[\EqKey{or-eq-225-8}D^{(n-\nu-2)(n-\nu)}\cdot B\tag{8}\]
hat. Nach \Go{or-eq-216-3}{(3)}, \Go{or-1.2-s8}{§ 8}, hat aber diese Reziproke den Wert \(\boldsymbol{M}^{n-\nu-1}\) und ist also zufolge \Go{or-eq-225-6}{(6)} gleich:
\[\EqKey{or-eq-225-9}D^{(n-\nu-1)^{2}}(M^{(\nu)})^{n-\nu-1},\tag{9}\]
so daß die beiden Werte \Go{or-eq-225-8}{(8)} und \Go{or-eq-225-9}{(9)} einander gleich sind:
\[D^{(n-\nu-2)(n-\nu)}\cdot B=D^{(n-\nu-2)(n-\nu)}\cdot D\cdot(M^{(\nu)})^{n-\nu-1}.\]
Nach der auf Gleichung \Go{or-eq-215-2}{(2)}, \Go{or-f-FR1-66}{S. 66}, folgenden Darlegung darf man die links und rechts gemeinsame Potenz von \(D\) fortheben, worauf die den Satz von \Sp{Sylvester} zum Ausdruck bringende Gleichung \Go{or-eq-224-4}{(4)} übrigbleibt.

\Head{\SecKey{1.2-s10}\HeadMark{1.2-h226}{§ 10. Sätze über lineare Abhängigkeit}§ 10. Sätze über lineare Abhängigkeit.}
Es sollen \(m\) Systeme zu je \(n\) Zahlen:
\[\EqKey{or-eq-227-1}a_{i1},a_{i2},\cdots,a_{in},\quad i=1,2,\cdots,m\tag{1}\]
\emph{voneinander linear-abhängig} oder kurz \emph{linear-abhängig} heißen, falls es \(m\) nicht durchweg verschwindende Zahlen \(c_1\), \(c_2\), \(\cdots\), \(c_m\) gibt, für welche die \(n\) Gleichungen:
\[\EqKey{or-eq-227-2}c_1a_{1k}+c_2a_{2k}+\cdots+c\,a_{mk}\Sic{15}=0,\quad k=1,2,\cdots,n\tag{2}\]
zutreffen. Gibt es ein solches Zahlensystem \(c_1\), \(c_2\), \(\cdots\), \(c_m\) nicht, so heißen die \(m\) Systeme \Go{or-eq-227-1}{(1)} \emph{linear-unabhängig}. Sind die Systeme \Go{or-eq-227-1}{(1)} linear-abhängig und ist etwa \(c_l\neq 0\), so folgt bei Gebrauch der Abkürzung:
\[-\frac{c_i}{c_l}=d_i\]
aus den Gleichungen \Go{or-eq-227-2}{(2)} für \(k=1\), \(2\), \(\cdots\), \(n\)
\[\EqKey{or-eq-227-3}a_{lk}=d_1a_{1k}+\cdots+d_{l-1}a_{l-1,k}+d_{l+1}a_{l+1,k}+\cdots+d_ma_{mk}.\tag{3}\] \NFolio{FR1}{70}Diese Gleichungen kleiden wir in die Worte: \emph{Sind die \(m\) Systeme} \Go{or-eq-227-1}{(1)} \emph{linear-abhängig, so läßt sich mindestens eins dieser Systeme durch die übrigen ausdrücken.} Dieses eine System heißt dann von den übrigen \emph{abhängig}.

Einleuchtend ist der Satz: \emph{Sind von den \(m\) Systemen} \Go{or-eq-227-1}{(1)} \emph{bereits weniger als \(m\) linear-abhängig, so sind auch alle \(m\) Systeme linear-abhängig.} Man darf für die überschießenden Systeme die Zahlen \(c\) in \Go{or-eq-227-2}{(2)} gleich \(0\) setzen. Ferner ist folgender Satz selbstverständlich: \emph{Die \(m\) Systeme} \Go{or-eq-227-1}{(1)} \emph{sind linear-abhängig, falls ein System, etwa das \(h^{\text{te}}\), aus lauter Nullen besteht.} Man kann dann in \Go{or-eq-227-2}{(2)} alle \(c\) bis auf \(c_h\) gleich \(0\) setzen.

Aus den Gleichungen \Go{or-eq-227-3}{(3)} folgt leicht der Satz: \emph{Sind im Falle \(m\leqq n\) die Systeme} \Go{or-eq-227-1}{(1)} \emph{linear-abhängig, so ist der Rang \(r\) der Matrix:}
\[\EqKey{or-eq-229-4}\begin{array}{llll}a_{11},&a_{12},&\cdots,&a_{1n}\\a_{21},&a_{22},&\cdots,&a_{2n}\\\hdotsfor{4}\\a_{m1},&a_{m2},&\cdots,&a_{mn}\end{array}\tag{4}\]
\emph{kleiner als \(m\).} Ist nämlich etwa \(c_l\neq 0\), so gelten für die Elemente der \(l^{\text{ten}}\) Zeile irgend einer \(m\)-reihigen, der Matrix \Go{or-eq-229-4}{(4)} entnommenen Determinante die Gleichungen \Go{or-eq-227-3}{(3)}. Die Addition der übrigen bzw. mit \(-d_1\), \(-d_2\), \(\cdots\) multiplizierten Zeilen zur \(l^{\text{ten}}\) Zeile liefert ohne Änderung des Determinantenwertes in der \(l^{\text{ten}}\) Zeile der neuen Matrix lauter Nullen.

Auch umgekehrt gilt der Satz: \emph{Im Fall \(m\leqq n\) sind unter der Bedingung \(r<m\) die \(m\) Systeme} \Go{or-eq-227-1}{(1)} \emph{linear-abhängig.} Ist \(r=0\), so sind alle \(a_{ik}=0\), und dann ist die Behauptung nach einem oben ausgesprochenen Satze selbstverständlich. Für \(r>0\) gibt es mindestens eine \(r\)-reihige Determinante in der Matrix \Go{or-eq-229-4}{(4)}, die \(\neq 0\) ist, während alle \((r+1)\)-reihigen Determinanten verschwinden. Wir nehmen an, daß:
\[\EqKey{or-eq-230-5}\begin{vmatrix}a_{11},&a_{12},&\cdots,&a_{1r}\\a_{21},&a_{22},&\cdots,&a_{2r}\\\hdotsfor{4}\\a_{r1},&a_{r2},&\cdots,&a_{rr}\end{vmatrix}\neq 0\tag{5}\]
gilt, was durch Umordnung der Systeme \Go{or-eq-227-1}{(1)} bzw. gleichzeitige Umordnungen der Zahlen in diesen Systemen erreichbar ist\Fn{Solche Umordnungen sind bei unserer Frage der linearen Abhängigkeit ohne Belang.}. Wegen \(r<m\leqq n\) können wir der Matrix \Go{or-eq-229-4}{(4)} die \((n-r)\) Determinanten \((r+1)^{\text{ter}}\) Ordnung:
\[\EqKey{or-eq-230-6}\begin{vmatrix}a_{11},&a_{12},&\cdots,&a_{1r},&a_{1k}\\a_{21},&a_{22},&\cdots,&a_{2r},&a_{2k}\\\hdotsfor{5}\\a_{r+1,1},&&\cdots,&a_{r+1,r},&a_{r+1,k}\end{vmatrix},\quad k=r+1,r+2,\cdots,n\tag{6}\]
entnehmen, die der Annahme gemäß alle verschwinden. Mit \(c_1\), \(c_2\), \(\cdots\), \(c_{r+1}\) bezeichnen wir die diesen Determinanten gemeinsamen Komplemente der in \NFolio{FR1}{71}der letzten Spalte stehenden Elemente, wobei zufolge \Go{or-eq-230-5}{(5)} sicher \(c_{r+1}\neq 0\) ist. Dann bestehen die \(n\) Gleichungen:
\[c_1a_{1k}+c_2a_{2k}+\cdots+c_{r+1}a_{r+1,k}=0,\quad k=1,2,\cdots,n,\]
und zwar für \(k=1\), \(2\), \(\cdots\), \(r\) nach \Go{or-eq-185-5}{(5)}, \Go{or-1.2-s4}{§ 4} (\Go{or-f-FR1-55}{S. 55}), für \(k=r+1\), \(\cdots\), \(n\) aber wegen des Verschwindens der Determinanten \Go{or-eq-230-6}{(6)}. Also sind bereits die \((r+1)\) ersten Systeme \Go{or-eq-227-1}{(1)} und damit alle \(m\) Systeme linear-abhängig.

Die beiden letzten Sätze können wir wie folgt zusammenfassen: \emph{Im Fall \(m\leqq n\) sind die \(m\) Systeme} \Go{or-eq-227-1}{(1)} \emph{stets und nur dann linear-abhängig, wenn der Rang \(r\) der zugehörigen Matrix} \Go{or-eq-229-4}{(4)} \emph{kleiner als \(m\) ist.} Man kann den Satz auch so aussprechen: \emph{Im Falle \(m\leqq n\) sind die \(m\) Systeme} \Go{or-eq-227-1}{(1)} \emph{stets und nur dann linear-unabhängig, wenn der Rang der Matrix} \Go{or-eq-229-4}{(4)} \emph{gleich \(m\) ist.} Die Höchstzahl der aus den Systemen \Go{or-eq-227-1}{(1)} herausgreifbaren linear-unabhängigen Systeme ist demnach nicht größer als der Rang \(r\) der Matrix \Go{or-eq-229-4}{(4)}, da sie keine Teilmatrix\Fn{Unter „Teilmatrix“ ist hier eine aus einer gewissen Anzahl von Zeilen \Go{or-eq-229-4}{(4)} bestehende Matrix zu verstehen.} eines Ranges \(>r\) enthalten kann. Andererseits kann man aber auch sicher \(r\) linear-unabhängige Systeme \Go{or-eq-227-1}{(1)} aufgreifen, da \Go{or-eq-229-4}{(4)} eine \(r\)-reihige Teilmatrix des Ranges \(r\) enthält.

Der Fall \(m>n\) kann auf den eben betrachteten zurückgeführt werden. Wir fügen jedem System \Go{or-eq-227-1}{(1)} noch \((m-n)\) Zahlen \(a_{i,n+1}\), \(\cdots\), \(a_{i,m}\) hinzu, die alle gleich \(0\) sind. Die Matrix:
\[\begin{array}{llll}a_{11},&a_{12},&\cdots,&a_{1m},\\\hdotsfor{4}\\a_{m1},&a_{m2},&\cdots,&a_{mm}\end{array}\]
hat dann, da sie mindestens eine nur aus Nullen bestehende Spalte aufweist, einen Rang \(r<m\), so daß nach dem letzten Satze die \(m\) Systeme:
\[a_{i1},a_{i2},\cdots,a_{im},\quad i=1,2,\cdots,m\]
und damit auch die \(m\) Systeme \Go{or-eq-227-1}{(1)} linear-abhängig sind. Es gilt also der Satz: \emph{\(m\) Systeme zu je \(n\) Zahlen sind für \(m>n\) stets linear-abhängig.}

Die vorstehenden Betrachtungen haben unmittelbare Geltung für die lineare Abhängigkeit bzw. Unabhängigkeit rationaler ganzer Funktionen. Es seien zunächst \(m\) lineare homogene Funktionen von \(n\) unabhängigen Variablen \(x_1\), \(x_2\), \(\cdots\), \(x_n\):
\[\EqKey{or-eq-233-7}f_i=a_{i1}x_1+a_{i2}x_2+\cdots+a_{in}x_n,\quad i=1,2,\cdots,m\tag{7}\]
vorgelegt, die man, indem man \(x_n=1\) setzt, auch zu \(m\) linearen nicht-homogenen Funktionen von \((n-1)\) unabhängigen Variablen \(x_1\), \(x_2\), \(\cdots\), \(x_{n-1}\) machen kann. Diese \(m\) Funktionen heißen \emph{linear-abhängig}, falls es \(m\) nicht durchweg verschwindende Konstante \(c_1\), \(c_2\), \(\cdots\), \(c_m\) gibt, für welche die Gleichung:
\[\EqKey{or-eq-233-8}c_1f_1+c_2f_2+\cdots+c_mf_m=0\tag{8}\]
identisch besteht, d. h. für die der in \Go{or-eq-233-8}{(8)} linksstehende Ausdruck die „identisch verschwindende Funktion“ ist. Gibt es ein solches System von Konstanten \(c_1\), \(c_2\), \(\cdots\), \(c_m\) nicht, so heißen die \(m\) Funktionen \Go{or-eq-233-7}{(7)} \emph{linear-unabhängig}.

\NFolio{FR1}{72}Es ist einleuchtend, daß wir hier einfach auf die lineare Abhängigkeit bzw. Unabhängigkeit der \(m\) Koeffizientensysteme \(a_{i1}\), \(a_{i2}\), \(\cdots\) zurückkommen. Also merken wir den Satz an: \emph{Für \(m>n\) sind die Funktionen} \Go{or-eq-233-7}{(7)} \emph{stets linear-abhängig, für \(m\leqq n\) aber stets\Sic{16} nur dann, wenn der Rang \(r\) der zugehörigen Matrix} \Go{or-eq-229-4}{(4)} \emph{kleiner als \(m\) ist.} Liegt lineare Abhängigkeit vor und ist etwa \(c_l\neq 0\), so können wir entsprechend den Gleichungen \Go{or-eq-227-3}{(3)} die Funktion \(f_l\) linear und homogen in den \((m-1)\) übrigen Funktionen darstellen:
\[f_l=d_1f_1+\cdots+d_{l-1}f_{l-1}+d_{l+1}f_{l+1}+\cdots+d_mf_m.\tag{9}\]
Die Funktion \(f_l\) heißt in diesem Falle von den übrigen Funktionen \emph{abhängig}.

Auch für \(m\) rationale ganze Funktionen beliebiger Grade und einer beliebigen Variablenanzahl läßt sich der Begriff der linearen Abhängigkeit bzw. Unabhängigkeit genau wie für die Funktionen \Go{or-eq-233-7}{(7)} erklären. Man wolle die Ausdrücke der Funktionen in den Variablen nach einem für alle Funktionen gültigen Grundsatz geordnet denken und kommt dann wieder auf die Abhängigkeit bzw. Unabhängigkeit der Koeffizientensysteme zurück.

Es läßt sich jetzt eine wichtige Ergänzung betreffs der \(m\) oben zuerst betrachteten Systeme \Go{or-eq-227-1}{(1)} anschließen. Es gelte also wieder \(m\leqq n\), und \(r\) sei der Rang der Matrix \Go{or-eq-229-4}{(4)}. Man kann die Anordnung so treffen, daß die \(r\) ersten Systeme linear-unabhängig sind. Weiter seien:
\[\EqKey{or-eq-236-10}a'_{i1},a'_{i2},\cdots,a'_{in},\quad i=1,2,\cdots,s\tag{10}\]
irgendwelche \(s\) linear-unabhängige Systeme \Go{or-eq-227-1}{(1)}, so daß sicher \(s\leqq r\) ist; es zeige sich jedoch, daß \emph{jeder} Zusatz eines weiteren Systems \Go{or-eq-227-1}{(1)} zu \((s+1)\) linear-abhängigen Systemen führt. In der betreffenden Gleichung \Go{or-eq-227-2}{(2)} muß dann der Koeffizient \(c_{s+1}\) von \(0\) verschieden sein, da sonst die Systeme \Go{or-eq-236-10}{(10)} linear-abhängig wären. Es ist also jedes weitere System \(a'_{l1}\), \(a'_{l2}\), \(\cdots\), \(a'_{ln}\) durch die Systeme \Go{or-eq-236-10}{(10)} in der Gestalt:
\[a'_{lk}=d_{l1}a'_{1k}+d_{l2}a'_{2k}+\cdots+d_{ls}a'_{sk},\quad l>s\tag{11}\]
darstellbar. In dieser Gestalt sind aber überhaupt alle Systeme \Go{or-eq-227-1}{(1)} darstellbar; man hat nämlich für \(l\leqq s\) einfach \(d_{ll}=1\) und die übrigen \(d\) gleich \(0\) zu setzen. Man schreibe insbesondere für die ersten \(r\) Systeme \Go{or-eq-227-1}{(1)}:
\[\left\{\begin{aligned}a_{1k}&=e_{11}a'_{1k}+e_{12}a'_{2k}+\cdots+e_{1s}a'_{sk},\\a_{2k}&=e_{21}a'_{1k}+e_{22}a'_{2k}+\cdots+e_{2s}a'_{sk},\\\hdotsfor{2}\\a_{rk}&=e_{r1}a'_{1k}+e_{r2}a'_{2k}+\cdots+e_{rs}a'_{sk},\end{aligned}\right.\quad k=1,2,\cdots,n.\tag{12}\]

Wäre nun \(s<r\), so würden hier, falls man \(a'_{1k}\), \(\cdots\), \(a'_{sk}\) als \(s\) Variable ansieht, \(r\) lineare Funktionen \(a_{1k}\), \(\cdots\), \(a_{rk}\) von \(s<r\) Variablen vorliegen, die stets linear-abhängig sind. Es bestände also eine identische Gleichung:
\[\EqKey{or-eq-237-13}c_1a_{1k}+c_2a_{2k}+\cdots+c_ra_{rk}=0\tag{13}\] \NFolio{FR1}{73}mit nicht durchweg verschwindenden konstanten Koeffizienten \(c\). Diese Gleichung wäre demnach auch gültig, wenn wir für die \(a_{1k}'\), \(\cdots\), \(a_{sk}'\) wieder ihre ursprünglichen Zahlwerte für irgend einen Index \(k\) eintragen, so daß die Relation \Go{or-eq-237-13}{(13)} für die \(r\) ersten Systeme \Go{or-eq-227-1}{(1)} besteht. Dies ist aber nicht möglich, da die \(r\) ersten Systeme \Go{or-eq-227-1}{(1)} linear-unabhängig sind. Die Annahme \(s<r\) ist somit abzuweisen: \emph{In welcher Art man auch die linear-unabhängigen Systeme \Go{or-eq-236-10}{(10)} wählen mag, es wird erst dann jedes der verbleibenden Systeme von den ausgewählten abhängig sein, wenn man \(r\) Systeme gewählt hat, unter \(r\) den Rang der Matrix \Go{or-eq-229-4}{(4)} verstanden.}

Hieraus ergibt sich noch ein wichtiger Satz, der sich an die auf die Determinanten \Go{or-eq-230-5}{(5)} und \Go{or-eq-230-6}{(6)} bezogene Überlegung anschließt. Wir gingen davon aus, daß die \(r\)-reihige Determinante \Go{or-eq-230-5}{(5)} von \(0\) verschieden sei, daß dagegen jede \((r+1)\)-reihige Determinante der Matrix \Go{or-eq-229-4}{(4)}, die die Determinante \Go{or-eq-230-5}{(5)} zum Minor hat, verschwinden sollte. Dann erwiesen sich von den \(r\) ersten (linear-unabhängigen) Systemen \Go{or-eq-227-1}{(1)} alle weiteren als abhängig\Fn{Was im Anschluß an die Determinante \Go{or-eq-230-6}{(6)} oben über das \((r+1)^{\text{te}}\) System \Go{or-eq-227-1}{(1)} ausgeführt wurde, gilt für alle weiter folgenden Systeme \Go{or-eq-227-1}{(1)}.}. Die hier vorliegende Zahl \(r\) ist also der Rang der Matrix \Go{or-eq-229-4}{(4)}, und es ergibt sich der Satz: \emph{Enthält die Matrix \Go{or-eq-229-4}{(4)} eine nicht-verschwindende \(r\)-reihige Determinante, verschwinden jedoch alle \((r+1)\)-reihigen Determinanten, die jene \(r\)-reihige Determinante als Minor enthalten, so hat die Matrix \Go{or-eq-229-4}{(4)} den Rang \(r\), so daß alle in dieser Matrix enthaltenen Determinanten mit \((r+1)\) oder mehr Reihen verschwinden.}

\Head{\SecKey{1.2-s11}\HeadMark{1.2-h239}{§ 11. Symmetrische Matrizen und Determinanten}§ 11. Symmetrische Matrizen und Determinanten.}
Die quadratische Matrix:
\[\EqKey{or-eq-240-1}\begin{matrix} a_{11}, & a_{12}, & \cdots, & a_{1n} \\ a_{21}, & a_{22}, & \cdots, & a_{2n} \\ \hdotsfor{4} \\ a_{n1}, & a_{n2}, & \cdots, & a_{nn} \end{matrix}\tag{1}\]
und die zugehörige Determinante \(D\) heißen „symmetrisch“, wenn \(a_{ki}=a_{ik}\) ist, d. h. wenn je zwei bezüglich der einen Diagonale des Quadrats \Go{or-eq-240-1}{(1)} symmetrisch stehende Elemente einander gleich sind. Auf Grund des Satzes, daß eine Determinante ihren Wert nicht ändert, wenn man die Zeilen und Spalten ohne Änderung ihrer Anordnung austauscht (\Go{or-f-FR1-53}{S. 53}), zeigt man leicht, daß die zu \(D\) gehörende Reziproke \Go{or-eq-215-1}{(1)}, \Go{or-f-FR1-65}{S. 65}, gleichfalls symmetrisch ist. Wendet man auf die Zeilen einer symmetrischen Matrix irgend eine Permutation an, so bleibt die Symmetrie jedenfalls gewahrt, falls man die Spalten der gleichen Permutation unterwirft.

Für den Rang einer symmetrischen Matrix bestehen einige besondere Sätze, die später zur Verwendung kommen werden. Zunächst gilt der Satz: \emph{Ist \(M^{(r)}\) ein von \(0\) verschiedener \(r\)-reihiger Hauptminor, verschwinden dagegen \NFolio{FR1}{74}alle etwa auftretenden\Fn{Ist \(r=n\), so ist \(M^{(r)}\) bereits \(D\) selbst; für \(r=n-1\) gibt es nur noch den einen \((r+1)\)-reihigen Hauptminor \(D\).} \((r+1)\)- und \((r+2)\)-reihigen Hauptminoren, die \(M^{(r)}\) enthalten, so ist der Rang von \(D\) gleich \(r\).} Da der Satz für \(r=n\) und \(r=n-1\) selbstverständlich ist, so setzen wir \(r\leqq n-2\) voraus. Durch Zeilen- und Spaltenumordnung, wobei der Rang sich nicht ändert, bringen wir \(M^{(r)}\) in \(D\) nach links und oben, so daß:
\[M^{(r)}=\begin{vmatrix} a_{11}, & a_{12}, & \cdots, & a_{1r} \\ a_{21}, & a_{22}, & \cdots, & a_{2r} \\ \hdotsfor{4} \\ a_{r1}, & a_{r2}, & \cdots, & a_{rr} \end{vmatrix}\neq 0\tag{2}\]
gilt. Durch Zusatz irgend zweier weiteren Zeilen und der gleichstelligen Spalten gelangen wir zu dem der Annahme gemäß verschwindenden Hauptminor:
\[\EqKey{or-eq-241-3}M^{(r+2)}=\begin{vmatrix} a_{11}, & \cdots, & a_{1r}, & a_{1i}, & a_{1k} \\ \hdotsfor{5} \\ a_{r1}, & \cdots, & a_{rr}, & a_{ri}, & a_{rk} \\ a_{i1}, & \cdots, & a_{ir}, & a_{ii}, & a_{ik} \\ a_{k1}, & \cdots, & a_{kr}, & a_{ki}, & a_{kk} \end{vmatrix}=0.\tag{3}\]
Für diese Determinante möge nun die Formel \Go{or-eq-222-7}{(7)}, \Go{or-f-FR1-68}{S. 68}, aufgestellt werden. Die Komplemente der vier Elemente \(a_{ii}\), \(a_{ik}\), \(a_{ki}\), \(a_{kk}\) mögen \(A_{ii}\), \(A_{ik}\), \(A_{ki}\), \(A_{kk}\) heißen. Dann gilt \(A_{ii}=0\), \(A_{kk}=0\) nach der Voraussetzung unseres zu beweisenden Satzes und \(A_{ik}=A_{ki}\) wegen der Symmetrie von \(D\). Die Formel \Go{or-eq-222-7}{(7)}, \Go{or-f-FR1-68}{S. 68}, liefert also mit Rücksicht auf \Go{or-eq-241-3}{(3)}
\[\begin{vmatrix} A_{ii}, & A_{ik} \\ A_{ki}, & A_{kk} \end{vmatrix}=-A_{ik}^{2}=M^{(r+2)}\cdot M^{(r)}=0,\]
so daß nicht nur \(A_{ii}\), sondern überhaupt alle Minoren \(A_{ik}\), die \(M^{(r)}\) enthalten, verschwinden. Nach dem letzten Satze von \Go{or-1.2-s10}{§ 10} hat also die Matrix \Go{or-eq-240-1}{(1)} und damit die Determinante \(D\) tatsächlich den Rang \(r\).

Hieran reiht sich der folgende zweite Satz: \emph{Verschwinden alle \((\nu+1)\)- und \((\nu+2)\)-reihigen Hauptminoren der symmetrischen Determinante \(D\), so ist der Rang \(r\) von \(D\) nicht größer als \(\nu\).} Der Beweis gelingt durch vollständige Induktion. Für \(\nu=0\) sind alle zweireihigen Hauptminoren gleich \(0\):
\[a_{ii}a_{kk}-a_{ik}^{2}=0,\]
und da auch alle einreihigen Hauptminoren \(a_{ii}\) verschwinden, so folgt \(a_{ik}=0\), so daß in der Tat der Rang \(0\) vorliegt. Es gelte nun der Satz auch noch für \(\nu=i\), wo \(i\) eine der Zahlen \(0\), \(1\), \(2\), \(\cdots\) ist, d. h. der Rang von \(D\) sei \(\leqq i\), falls alle \((i+1)\)- und alle \((i+2)\)-reihigen Hauptminoren verschwinden. Dann muß der Rang notwendig auch noch \(\leqq(i+1)\) sein, falls alle \((i+2)\)- und \((i+3)\)-reihigen Hauptminoren verschwinden. Sind nämlich auch noch alle \((i+1)\)-reihigen Hauptminoren gleich \(0\), so ist der \NFolio{FR1}{75}Rang sogar \(\leqq i\), da unser Satz für \(\nu=i\) richtig sein sollte. Gibt es aber mindestens einen nicht-verschwindenden \((i+1)\)-reihigen Hauptminor, so hat \(D\) nach dem ersten Satze einen Rang \(r\leqq i+1\). So führt die Induktion zur Richtigkeit unseres Satzes für \(\nu=0\), \(1\), \(2\), \(\cdots\), \(n-2\). Daß aber für \(D=0\) der Rang \(r\leqq n-1\), sowie das\Sic{17} allgemein \(r\leqq n\) ist, ist selbstverständlich\Fn{Für \(\nu=n-1\) hat man nur noch den einen \((\nu+1)\)-reihigen Hauptminor \(D\), für \(\nu=n\) treten keine \((\nu+1)\)- oder \((\nu+2)\)-reihige Hauptminoren auf.}. Also gilt der Satz allgemein.

Sehr leicht beweisbar ist der dritte Satz: \emph{Eine symmetrische Determinante \(D\) vom Range \(r\) hat mindestens einen nicht-verschwindenden Hauptminor \(M^{(r)}\) von \(r\) Reihen.} Alle Hauptminoren \(M^{(r+1)}\) sind dann nämlich gleich \(0\). Wären auch noch alle \(r\)-reihigen Hauptminoren gleich \(0\), so wäre nach dem voraufgehenden Satze der Rang der Annahme zuwider kleiner als \(r\).

Wir betrachten nun die in \(D\) oben links stehenden Hauptminoren \(M^{(1)}\), \(M^{(2)}\), \(M^{(3)}\), \(\cdots\) von einer, zwei, drei usw. Reihen und setzen vor diese Reihe noch ein Anfangsglied \(M^{(0)}\), das einfach den Wert \(1\) haben soll und zu den Hauptminoren gerechnet werden soll. Es ist dann möglich, die Determinante \(D\) des Ranges \(r\) nötigenfalls durch Zeilen- und Spaltenumordnung so umzugestalten, daß die auf die neue Anordnung bezogene Minorenreihe:
\[\EqKey{or-eq-244-4}M^{(0)}, M^{(1)}, M^{(2)}, \cdots, M^{(r)}\tag{4}\]
eine für später wichtige Eigenschaft gewinnt. Entweder sind alle Elemente \(a_{11}\), \(a_{22}\), \(a_{33}\), \(\cdots\), \(a_{nn}\) gleich \(0\), oder es gibt wenigstens ein von \(0\) verschiedenes Element \(a_{ii}\). In diesem Falle bringen wir die \(i^{\text{te}}\) Zeile nach oben und die \(i^{\text{te}}\) Spalte nach links an die erste Stelle und haben in der Neuanordnung einen nicht-verschwindenden Hauptminor \(M^{(1)}\). Sind nicht alle \(M^{(1)}\) enthaltenden zweireihigen Hauptminoren gleich \(0\), so sei insbesondere \(a_{11}a_{kk}-a_{1k}^{2}\neq 0\). Wir bringen dann die \(k^{\text{te}}\) Zeile an die zweite Stelle nach oben und die \(k^{\text{te}}\) Spalte an die zweite Stelle nach links und haben in der Neuanordnung ein \(M^{(2)}\neq 0\).

So fortfahrend bilde man eine Reihe von nicht-verschwindenden Hauptminoren:
\[\EqKey{or-eq-245-5}M^{(0)}, M^{(1)}, M^{(2)}, \cdots, M^{(\nu)},\tag{5}\]
bis alle \(M^{(\nu)}\) enthaltenden \((\nu+1)\)-reihigen Hauptminoren verschwinden. Für die Anzahl \(\nu\) gilt dabei \(0\leqq\nu\leqq r\); und zwar gilt \(\nu=0\), falls bereits alle \(a_{11}\), \(a_{22}\), \(\cdots\), \(a_{nn}\) verschwinden sollten. Ist andererseits \(\nu=r\), so haben wir in \Go{or-eq-245-5}{(5)} bereits die gewünschte Reihe \Go{or-eq-244-4}{(4)} gewonnen. Ist \(\nu<r\), so kann der Fall \(\nu=r-1\) nicht vorliegen, da dann die Reihe \Go{or-eq-245-5}{(5)} noch nicht abgeschlossen sein könnte. Da nämlich alle \((r+1)\)-reihigen Hauptminoren verschwinden, so würde, falls alle \(M^{(r-1)}\) enthaltenden \(r\)-reihigen Hauptminoren gleich \(0\) wären, zufolge des ersten Satzes der Rang von \(D\) entgegen der Annahme gleich \((r-1)\) sein. Ist aber endlich \(\nu\leqq r-2\), so muß sich ein \(M^{(\nu)}\) enthaltender, nicht-verschwindender \((\nu+2)\)-reihiger Hauptminor finden, da\Sic{18} sonst wieder nach dem ersten Satz der Rang von \(D\) gleich \(\nu\) und also \(<r\) ergeben würde. In diesem Falle fügen wir der \NFolio{FR1}{76}Reihe \Go{or-eq-245-5}{(5)} nach der etwa erforderlichen Zeilen- und Spaltenumordnung zwei weitere Glieder \(M^{(\nu+1)}=0\) und \(M^{(\nu+2)}\neq 0\) an.

Den eingeleiteten Prozeß setzen wir in gleicher Weise fort, indem wir, soweit dies möglich ist, nicht-verschwindende Glieder \(M^{(\nu+3)}\), \(\cdots\) oder, falls es nicht möglich erscheint, auch verschwindende Glieder einfügen, die dann aber von zwei nicht-verschwindenden eingeschlossen sind. Der Abschluß wird bei einem nicht-verschwindenden Gliede \(M^{(\nu')}\) erreicht sein, wenn alle \(M^{(\nu')}\) enthaltenden Hauptminoren mit \((\nu'+1)\) und \((\nu'+2)\) Reihen verschwinden. Dann aber ist nach dem ersten Satz \(\nu'=r\). Damit ist der folgende Satz bewiesen: \emph{Eine symmetrische Determinante \(D\) vom Range \(r\) kann durch Umstellung der Zeilen und entsprechende Spaltenumstellung so umgeformt werden, daß die aus den links oben stehenden Hauptminoren gebildete Reihe \Go{or-eq-244-4}{(4)} nicht-verschwindende Glieder \(M^{(0)}=1\) und \(M^{(r)}\) hat, und daß ein etwa verschwindendes Glied der Reihe stets von zwei nicht-verschwindenden Gliedern eingeschlossen ist.}

Ein letzter Satz bezieht sich auf symmetrische Determinanten mit lauter \emph{reellen} Elementen \(a_{ik}\). Wir wollen die Formel \Go{or-eq-222-7}{(7)} \Go{or-f-FR1-68}{S. 68} auf die \((\nu+1)\)-reihige Determinante \(M^{(\nu+1)}\) anwenden, die an die Stelle der Determinante \(D\) jener Formel treten soll, während der damalige Minor \(D_{i,m|k,l}\) durch \(M^{(\nu-1)}\) ersetzt werden soll. In der Determinante \(M^{(\nu+1)}\) ist dann das Komplement des Elements \(a_{\nu+1,\nu+1}\) der Hauptminor \(M^{(\nu)}\), die Komplemente von \(a_{\nu,\nu}\), \(a_{\nu,\nu+1}\) und \(a_{\nu+1,\nu}\) seien durch \(A_{\nu,\nu}\), \(A_{\nu,\nu+1}\) und \(A_{\nu+1,\nu}\) bezeichnet, und man hat wegen der Symmetrie \(A_{\nu,\nu+1}=A_{\nu+1,\nu}\). Die Gleichung \Go{or-eq-222-7}{(7)}, \Go{or-f-FR1-68}{S. 68}, liefert nun:
\[\begin{vmatrix} A_{\nu,\nu}, & A_{\nu,\nu+1} \\ A_{\nu+1,\nu}, & M^{(\nu)} \end{vmatrix}=A_{\nu,\nu}\cdot M^{(\nu)}-A_{\nu,\nu+1}^{2}=M^{(\nu-1)}\cdot M^{(\nu+1)}.\tag{6}\]
Alle hier auftretenden Größen sind der Annahme gemäß reell. Sollte demnach \(M^{(\nu)}\) verschwinden, so ist das rechtsstehende Produkt, das in diesem Falle nicht verschwindet, notwendig negativ. Also besteht der folgende Satz: \emph{Bei einer symmetrischen Determinante \(D\) mit reellen Elementen hat die Hauptminorenreihe \Go{or-eq-244-4}{(5)}\Sic{19} die Eigenschaft, daß ein etwa verschwindendes Glied der Reihe stets von zwei nicht-verschwindenden Gliedern mit „entgegengesetzten“ Vorzeichen eingeschlossen ist.}

\Head{\SecKey{1.2-s12}\HeadMark{1.2-h248}{§ 12. Auflösung linearer Gleichungen}§ 12. Auflösung linearer Gleichungen.}
Die Determinanten finden eine erste wichtige Anwendung bei der Auflösung linearer Gleichungen. Es seien erstlich \(n\) Gleichungen mit \(n\) Unbekannten \(x_1\), \(x_2\), \(\cdots\), \(x_n\):
\[\EqKey{or-eq-249-1}\left\{\begin{aligned} & a_{11}x_1+a_{12}x_2+\cdots+a_{1n}x_n=b_1, \\ & a_{21}x_1+a_{22}x_2+\cdots+a_{2n}x_n=b_2, \\ & \hdotsfor{1} \\ & a_{n1}x_1+a_{n2}x_2+\cdots+a_{nn}x_n=b_n \end{aligned}\right.\tag{1}\] \NFolio{FR1}{77}nach diesen Unbekannten zu lösen. Wir bezeichnen die \(n\)-reihige Determinante \(D=|a_{ik}|\) als die \emph{Determinante des Gleichungssystems} \Go{or-eq-249-1}{(1)} und nehmen an, daß \(D\neq 0\) sei. Multipliziert man die Gleichungen \Go{or-eq-249-1}{(1)} bzw. mit den Komplementen \(A_{1k}\), \(A_{2k}\), \(\cdots\), \(A_{nk}\) der in der \(k^{\text{ten}}\) Spalte stehenden Elemente und addiert sie hierauf, so folgt aus \Go{or-eq-183-3}{(3)} und \Go{or-eq-185-5}{(5)}, \Go{or-1.2-s4}{§ 4} (\Go{or-f-FR1-54}{S. 54} ff.):
\[D\cdot x_k=b_1A_{1k}+b_2A_{2k}+\cdots+b_nA_{nk}.\tag{2}\]
Rechts steht der Wert derjenigen \(n\)-reihigen Determinante, die aus \(D\) bei Ersatz der \(k^{\text{ten}}\) Spalte durch die in \Go{or-eq-249-1}{(1)} rechts stehenden Zahlen \(b_1\), \(b_2\), \(\cdots\), \(b_n\) entsteht. Bezeichnen wir diese Determinante mit \(B_k\), so ergibt sich der nach \Sp{Cramer} benannte Satz: \emph{Ist die Determinante \(D\) des Gleichungssystems \Go{or-eq-249-1}{(1)} von \(0\) verschieden, so besitzt dieses System ein und nur ein Lösungssystem:}
\[x_1=\frac{B_1}{D},\quad x_2=\frac{B_2}{D},\quad \cdots,\quad x_n=\frac{B_n}{D},\tag{3}\]
\emph{wo \(B_k\) diejenige \(n\)-reihige Determinante ist, die aus \(D\) bei Ersatz der Elemente der \(k^{\text{ten}}\) Spalte durch die \(b_1\), \(b_2\), \(\cdots\), \(b_n\) hervorgeht.}

Nach diesem einfachsten Falle behandeln wir unser Problem sogleich in voller Allgemeinheit. Es seien \(m\) lineare Gleichungen mit \(n\) Unbekannten:
\[\EqKey{or-eq-250-4}\left\{\begin{aligned} & a_{11}x_1+a_{12}x_2+\cdots+a_{1n}x_n=b_1, \\ & \hdotsfor{1} \\ & a_{m1}x_1+a_{m2}x_2+\cdots+a_{mn}x_n=b_m \end{aligned}\right.\tag{4}\]
nach diesen Unbekannten zu lösen, wo \(m\) und \(n\) beliebige natürliche Zahlen sind. Wir führen die Matrizen:
\[\begin{matrix} a_{11}, & a_{12}, & \cdots, & a_{1n} \\ a_{21}, & a_{22}, & \cdots, & a_{2n} \\ \hdotsfor{4} \\ a_{m1}, & a_{m2}, & \cdots, & a_{mn} \end{matrix}\quad \begin{matrix} a_{11}, & a_{12}, & \cdots, & a_{1n}, & b_1 \\ a_{21}, & a_{22}, & \cdots, & a_{2n}, & b_2 \\ \hdotsfor{5} \\ a_{m1}, & a_{m2}, & \cdots, & a_{mn}, & b_m \end{matrix}\tag{5}\]
ein, bezeichnen sie mit \(\mathfrak{a}\) und \(\mathfrak{b}\) und nennen \(\mathfrak{a}\) die \emph{Matrix} und \(\mathfrak{b}\) die \emph{erweiterte Matrix} des Gleichungssystems \Go{or-eq-250-4}{(4)}. Da jede Determinante von \(\mathfrak{a}\) auch in \(\mathfrak{b}\) enthalten ist, aber nicht umgekehrt jede Determinante von \(\mathfrak{b}\) auch der Matrix \(\mathfrak{a}\) angehört, so ist der Rang von \(\mathfrak{b}\) nicht kleiner als der von \(\mathfrak{a}\).

Es gelte nun zunächst die Annahme, \emph{daß der Rang \(r\) von \(\mathfrak{b}\) größer als der von \(\mathfrak{a}\) sei.} Dann ist in der Matrix \(\mathfrak{b}\) mindestens eine \(r\)-reihige Determinante enthalten, die nicht verschwindet. Wir denken die Gleichungen \Go{or-eq-250-4}{(4)} so geordnet, daß an dieser Determinante die \(r\) ersten Zeilen von \(\mathfrak{b}\) beteiligt sind. Insbesondere muß auch die letzte Spalte von \(\mathfrak{b}\) beteiligt sein, da der Rang von \(\mathfrak{a}\) kleiner als \(r\) ist. Nach den Sätzen von \Go{or-1.2-s10}{§ 10} (\Go{or-f-FR1-71}{S. 71}) sind jetzt die ersten \(r\) unter den \(m\) Funktionen:
\[f_i=a_{i1}x_1+a_{i2}x_2+\cdots+a_{in}x_n\tag{6}\]
linear-abhängig, während die ersten \(r\) unter den Funktionen:
\[\EqKey{or-eq-251-7}g_i=a_{i1}x_1+a_{i2}x_2+\cdots+a_{in}x_n-b_i\tag{7}\]
linear-unabhängig sind.

\NFolio{FR1}{78}Unter diesen Umständen kann es überhaupt kein Lösungssystem der Gleichungen \Go{or-eq-250-4}{(4)} geben. Da nämlich die Funktionen \(f_1\), \(f_2\), \(\cdots\), \(f_r\) linear-abhängig sind, so gibt es \(r\) nicht durchweg verschwindende Konstante \(c_1\), \(c_2\), \(\cdots\), \(c_r\), für welche die Gleichung:
\[c_1f_1+c_2f_2+\cdots+c_rf_r=0\]
identisch besteht. Aus \Go{or-eq-251-7}{(7)} folgt, wenn wir zur Abkürzung:
\[-c_1b_1-c_2b_2-\cdots-c_rb_r=C\]
schreiben, als gleichfalls identisch bestehend:
\[\EqKey{or-eq-252-8}c_1g_1+c_2g_2+\cdots+c_rg_r=C.\tag{8}\]
Die Konstante \(C\) kann nicht verschwinden, da sonst auch die Funktionen \(g_1\), \(g_2\), \(\cdots\), \(g_r\) linear-abhängig wären. Gäbe es nun ein Lösungssystem \(x_1\), \(x_2\), \(\cdots\), \(x_n\) der Gleichungen \Go{or-eq-250-4}{(4)}, so würden für diese Werte \(x_1\), \(x_2\), \(\cdots\), \(x_n\) alle Funktionen \(g_1\), \(g_2\), \(\cdots\), \(g_r\) verschwinden, was wegen \Go{or-eq-252-8}{(8)} die Folge \(C=0\) hätte im Gegensatz zu der schon festgestellten Ungleichung \(C\neq 0\). \emph{Ist der Rang der Matrix \(\mathfrak{a}\) des Gleichungssystems \Go{or-eq-250-4}{(4)} kleiner als der Rang der erweiterten Matrix \(\mathfrak{b}\), so gibt es kein Lösungssystem der \(m\) Gleichungen \Go{or-eq-250-4}{(4)}; die Gleichungen \Go{or-eq-250-4}{(4)} heißen in diesem Falle „unverträglich“.}

Es gelte jetzt die Annahme, \emph{daß \(\mathfrak{a}\) und \(\mathfrak{b}\) gleichen Rang \(r\) haben, der \(>0\) sei}\Fn{Für \(r=0\) liegt der uninteressante Fall vor, daß alle Koeffizienten \(a\) und \(b\) in \Go{or-eq-250-4}{(4)} verschwinden. Dann werden die Gleichungen \Go{or-eq-250-4}{(4)} durch jedes System von Zahlen \(x_1\), \(x_2\), \(\cdots\), \(x_n\) befriedigt.}. Wir nehmen an, daß:
\[\EqKey{or-eq-253-9}\begin{vmatrix} a_{11}, & a_{12}, & \cdots, & a_{1r} \\ \hdotsfor{4} \\ a_{r1}, & a_{r2}, & \cdots, & a_{rr} \end{vmatrix}\neq 0\tag{9}\]
gilt, was nötigenfalls durch Umordnung der Gleichungen \Go{or-eq-250-4}{(4)} und Umordnung der Spaltenindizes und der Indizes der \(x\) erreichbar ist. Ist \(r<m\), so sei \(i\) einer der Indizes \(r+1\), \(r+2\), \(\cdots\), \(m\). Da \(g_1\), \(g_2\), \(\cdots\), \(g_r\), \(g_i\) linear-abhängig, \(g_1\), \(g_2\), \(\cdots\), \(g_r\) aber linear-unabhängig sind, so besteht eine Gleichung:
\[c_1g_1+c_2g_2+\cdots+c_rg_r+c_ig_i=0\]
mit \(c_i\neq 0\) identisch. Wir dürfen offenbar \(c_i=-1\) setzen und finden:
\[g_i=c_1g_1+c_2g_2+\cdots+c_rg_r\]
als identische Gleichung. Jedes Lösungssystem der \(r\) ersten Gleichungen \Go{or-eq-250-4}{(4)} befriedigt auch alle übrigen, so daß wir nur noch die \(r\) ersten Gleichungen \Go{or-eq-250-4}{(4)} zu lösen haben.

Ist \(r=n\), so haben diese Gleichungen wegen \Go{or-eq-253-9}{(9)} nach dem Cramerschen Satze ein und nur ein Lösungssystem. Ist \(r<n\), so können wir die \((n-r)\) Unbekannten \(x_{r+1}\), \(\cdots\), \(x_n\) willkürlich wählen und finden dann \NFolio{FR1}{79}wegen \Go{or-eq-253-9}{(9)} nach dem Cramerschen Satze ein und nur ein zugehöriges Lösungssystem \(x_1\), \(x_2\), \(\cdots\), \(x_r\) aus:
\[\left\{\begin{aligned} & a_{11}x_1+\cdots+a_{1r}x_r=b_1-a_{1,r+1}x_{r+1}-\cdots-a_{1n}x_n, \\ & \hdotsfor{1} \\ & a_{r1}x_1+\cdots+a_{rr}x_r=b_r-a_{r,r+1}x_{r+1}-\cdots-a_{rn}x_n. \end{aligned}\right.\tag{10}\]
Beim Ausspruche des folgenden Satzes machen wir von den eben befolgten Anordnungen der Gleichungen usw. keinen Gebrauch: \emph{Haben die Matrix und die erweiterte Matrix des Gleichungssystems \Go{or-eq-250-4}{(4)} gleichen Rang \(r\), so gibt es für \(r=n\) ein und nur ein Lösungssystem; für \(r<n\) darf man \((n-r)\) geeignet herausgegriffene Unbekannte\Fn{Nach Fortnahme der betreffenden Spalten in \(\mathfrak{a}\) muß eine Matrix des Ranges \(r\) übrigbleiben.} willkürlich wählen und hat nach dieser Wahl stets ein zugehöriges Wertsystem der übrigen Unbekannten, für das alle Gleichungen \Go{or-eq-250-4}{(4)} bestehen.}

\Head{\SecKey{1.2-s13}\HeadMark{1.2-h255}{§ 13. Auflösung homogener linearer Gleichungen}§ 13. Auflösung homogener linearer Gleichungen.}
Im Falle eines Systems von \(m\) \emph{homogenen} linearen Gleichungen:
\[\EqKey{or-eq-256-1}\left\{\begin{aligned} & a_{11}x_1+a_{12}x_2+\cdots+a_{1n}x_n=0, \\ & \hdotsfor{1} \\ & a_{m1}x_1+a_{m2}x_2+\cdots+a_{mn}x_n=0 \end{aligned}\right.\tag{1}\]
sollen die Sätze von \Go{or-1.2-s12}{§ 12} noch etwas weiter geführt werden. Die erweiterte Matrix \(\mathfrak{b}\) hat jetzt in der letzten Spalte lauter verschwindende Elemente, so daß alle in \(\mathfrak{b}\), aber nicht in \(\mathfrak{a}\) enthaltenen Determinanten verschwinden. Die Matrizen \(\mathfrak{a}\) und \(\mathfrak{b}\) haben demnach gleichen Rang \(r\), der auch als der \emph{Rang des Gleichungssystems} bezeichnet wird.

Wir denken die Anordnungen so getroffen, daß:
\[\EqKey{or-eq-257-2}\begin{vmatrix} a_{11}, & a_{12}, & \cdots, & a_{1r} \\ a_{21}, & a_{22}, & \cdots, & a_{2r} \\ \hdotsfor{4} \\ a_{r1}, & a_{r2}, & \cdots, & a_{rr} \end{vmatrix}\neq 0\tag{2}\]
gilt und können uns dann auf die \(r\) ersten Gleichungen \Go{or-eq-256-1}{(1)} beschränken, da jedes Lösungssystem \(x_1\), \(x_2\), \(\cdots\), \(x_n\) dieser Gleichungen auch alle folgenden Gleichungen befriedigt. Übrigens erleichtert es die Sprechweise, wenn wir weiterhin nicht mehr von einem „Lösungssystem“ \(x_1\), \(x_2\), \(\cdots\), \(x_n\), sondern von \emph{einer Lösung} \((x_1,\penalty300  x_2,\penalty300  \cdots,\penalty300  x_n)\) der Gleichungen \Go{or-eq-256-1}{(1)} sprechen. Grundlegend für die Auflösung unserer Gleichungen:
\[\left\{\begin{aligned} & a_{11}x_1+a_{12}x_2+\cdots+a_{1n}x_n=0, \\ & \hdotsfor{1} \\ & a_{r1}x_1+a_{r2}x_2+\cdots+a_{rn}x_n=0 \end{aligned}\right.\tag{3}\] \NFolio{FR1}{80}ist nun der Schlußsatz von \Go{or-1.2-s12}{§ 12}. Wir merken als ersten Satz an: \emph{Ist \(r=n\), so haben die Gleichungen eine und nur eine Lösung, die offenbar durch \((0,\penalty300  0,\penalty300  \cdots,\penalty300  0)\) gegeben ist.} Dies folgt auch unmittelbar aus dem Cramerschen Satze.

Ist zweitens \(r=n-1\), so kann man \(x_n\) willkürlich wählen und findet dann die \(x_1\), \(x_2\), \(\cdots\), \(x_{n-1}\) als Produkte von \(x_n\) mit gewissen Determinantenquotienten, wobei in den Nennern überall die Determinante \Go{or-eq-257-2}{(2)} steht. Es sind also jetzt die Quotienten der \(x_1\), \(x_2\), \(\cdots\), \(x_n\) eindeutig bestimmt. In mehr symmetrischer Gestalt gelangt man zur Kenntnis der Lösungen bei Anknüpfung an die Matrix:
\[\EqKey{or-eq-258-4}\begin{matrix} a_{11}, & a_{12}, & \cdots, & a_{1n}, \\ a_{21}, & a_{22}, & \cdots, & a_{2n}, \\ \hdotsfor{4} \\ a_{n-1,1}, & a_{n-1,2}, & \cdots, & a_{n-1,n}. \end{matrix}\tag{4}\]
Indem wir hier irgend eine \(n^{\text{te}}\) Zeile zusetzen und in der entsprechenden Determinante mit \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) die Komplemente der in dieser \(n^{\text{ten}}\) Zeile stehenden Elemente bezeichnen, folgt nach \Go{or-eq-185-4}{(4)} \Go{or-1.2-s4}{§ 4} (\Go{or-f-FR1-55}{S. 55}):
\[a_{i1}\alpha_1+a_{i2}\alpha_2+\cdots+a_{in}\alpha_n=0,\quad i=1, 2, \cdots, n-1.\]
Es gilt also die Proportion:
\[x_1:x_2:\cdots:x_n=\alpha_1:\alpha_2:\cdots:\alpha_n.\]
Hierbei gilt zufolge \Go{or-eq-257-2}{(2)} die Ungleichung \(\alpha_n\neq 0\). Wir notieren also den Satz: \emph{Ist der Rang \(r\) unseres Gleichungssystems gleich \((n-1)\), so hat das System einfach unendlich viele Lösungen, die durch:}
\[x_1=\sigma\alpha_1,\quad x_2=\sigma\alpha_2,\quad \cdots,\quad x_n=\sigma\alpha_n\tag{5}\]
\emph{gegeben sind; hierbei ist \((-1)^{n+k}\alpha_k\) die aus der Matrix \Go{or-eq-258-4}{(4)} durch Ausstreichen der \(k^{\text{ten}}\) Spalte hervorgehende \((n-1)\)-reihige Determinante, und \(\sigma\) ist willkürlich wählbar.}

Der Rang \(r\) sei endlich irgend eine Zahl des Intervalles \(0<r<n\). Dann kann man \(x_{r+1}\), \(x_{r+2}\), \(\cdots\), \(x_n\) willkürlich wählen und findet für jede Wahl durch Lösung der \(r\) Gleichungen:
\[\EqKey{or-eq-259-6}\left\{\begin{aligned} & a_{11}x_1+\cdots+a_{1r}x_r=-a_{1,r+1}x_{r+1}-\cdots-a_{1n}x_n, \\ & \hdotsfor{1} \\ & a_{r1}x_1+\cdots+a_{rr}x_r=-a_{r,r+1}x_{r+1}-\cdots-a_{rn}x_n \end{aligned}\right.\tag{6}\]
eindeutig das zugehörige System \(x_1\), \(x_2\), \(\cdots\), \(x_r\). Die Differenz \((n-r)\) wird mehrfach als Index zu benutzen sein; zur Abkürzung setzen wir dieserhalb:
\[n-r=p.\]
Wir schreiben nun:
\[x_{r+1}=\sigma_1\alpha,\quad x_{r+2}=\sigma_2\alpha,\quad \cdots,\quad x_n=\sigma_p\alpha,\tag{7}\]
unter \(\alpha\) den Wert der Determinante \Go{or-eq-257-2}{(2)} und unter \(\sigma_1\), \(\sigma_2\), \(\cdots\), \(\sigma_p\) willkürliche Größen verstanden, und berechnen \(x_1\), \(x_2\), \(\cdots\), \(x_r\) aus \Go{or-eq-259-6}{(6)} nach der Cramerschen Regel. Für \(x_k\) findet sich der Quotient zweier \(r\)-gliedriger \NFolio{FR1}{81}Determinanten, wobei sich aus der \(k^{\text{ten}}\) Spalte der im Zähler stehenden Determinante der gemeinsame Faktor \(\alpha\) herausnehmen und gegen die im Nenner stehende Determinante fortheben läßt. Die verbleibende Determinante entwickeln wir nach den Elementen der \(k^{\text{ten}}\) Spalte und gelangen so zu folgendem Satze: \emph{Ist \(r\) eine beliebige Zahl des Intervalles \(0<r<n\), so sind alle Lösungen des Gleichungssystems \Go{or-eq-256-1}{(1)} durch:}
\[\EqKey{or-eq-259-8}\left\{\begin{aligned} & x_1=\sigma_1\alpha_{11}+\sigma_2\alpha_{12}+\cdots+\sigma_p\alpha_{1p}, \\ & x_2=\sigma_1\alpha_{21}+\sigma_2\alpha_{22}+\cdots+\sigma_p\alpha_{2p}, \\ & \hdotsfor{1} \\ & x_r=\sigma_1\alpha_{r1}+\sigma_2\alpha_{r2}+\cdots+\sigma_p\alpha_{rp}, \\ & x_{r+1}=\sigma_1\alpha,\quad x_{r+2}=\sigma_2\alpha,\quad \cdots,\quad x_n=\sigma_p\alpha \end{aligned}\right.\tag{8}\]
\emph{gegeben. Hier bedeutet \(\alpha\) die von \(0\) verschiedene Determinante \Go{or-eq-257-2}{(2)}, und die \(p\) Zahlen \(\sigma_1\), \(\sigma_2\), \(\cdots\), \(\sigma_p\) sind willkürlich wählbar; endlich ist \((-1)^{r+k+1}\cdot\alpha_{kl}\) diejenige \(r\)-reihige Determinante der Matrix:}
\[\begin{matrix} a_{11}, & a_{12}, & \cdots, & a_{1n}, \\ a_{21}, & a_{22}, & \cdots, & a_{2n}, \\ \hdotsfor{4} \\ a_{r1}, & a_{r2}, & \cdots, & a_{rn}, \end{matrix}\tag{9}\]
\emph{die die \(r\) ersten Spalten bis auf die \(k^{\text{te}}\) und von den \(p\) letzten Spalten nur die \((r+l)^{\text{te}}\) enthält.}

Wenn auch das Ergebnis endgültig ist, so ist es doch unsymmetrisch in bezug auf die \(x_1\), \(x_2\), \(\cdots\), \(x_n\). Dieser Mangel wird durch folgende Betrachtung gehoben. Wir treffen \(p\) besondere Auswahlen der Zahlen \(\sigma\), indem wir der Reihe nach nur eine Zahl \(\sigma\) gleich \(1\) und alle übrigen gleich \(0\) setzen. So erhalten wir \(p\) Lösungen \((x_1',\penalty300  x_2',\penalty300  \cdots,\penalty300  x_n')\), \((x_1'',\penalty300  x_2'',\penalty300  \cdots,\penalty300  x_n'')\), \(\cdots\), \((x_1^{(p)},\penalty300  x_2^{(p)},\penalty300  \cdots,\penalty300  x_n^{(p)})\) oder ausführlich geschrieben:
\[\EqKey{or-eq-260-10}\begin{matrix} \alpha_{11}, & \alpha_{21}, & \cdots, & \alpha_{r1}, & \alpha, & 0, & \cdots, & 0, \\ \alpha_{12}, & \alpha_{22}, & \cdots, & \alpha_{r2}, & 0, & \alpha, & \cdots, & 0, \\ \hdotsfor{8} \\ \alpha_{1p}, & \alpha_{2p}, & \cdots, & \alpha_{rp}, & 0, & 0, & \cdots, & \alpha. \end{matrix}\tag{10}\]
Diese Zusammenstellung hat als Matrix aufgefaßt den Rang \(p\). Die \(p\) Wertsysteme \Go{or-eq-260-10}{(10)} sind also linear-unabhängig, und wir bezeichnen dieserhalb auch die \(p\) Lösungen \((x_1^{(\nu)},\penalty300  x_2^{(\nu)},\penalty300  \cdots,\penalty300  x_n^{(\nu)})\) als linear-unabhängig. \emph{In diesem System von \(p\) linear-unabhängigen Lösungen \((x_1^{(\nu)},\penalty300  x_2^{(\nu)},\penalty300  \cdots,\penalty300  x_n^{(\nu)})\) ist zufolge \Go{or-eq-259-8}{(8)} jede Lösung \((x_1,\penalty300  x_2,\penalty300  \cdots,\penalty300  x_n)\) unserer Gleichungen in der Gestalt:}
\[\EqKey{or-eq-260-11}\left\{\begin{aligned} & x_1=\sigma_1x_1'+\sigma_2x_1''+\cdots+\sigma_px_1^{(p)}, \\ & x_2=\sigma_1x_2'+\sigma_2x_2''+\cdots+\sigma_px_2^{(p)}, \\ & \hdotsfor{1} \\ & x_n=\sigma_1x_n'+\sigma_2x_n''+\cdots+\sigma_px_n^{(p)} \end{aligned}\right.\tag{11}\]
\emph{darstellbar, und wir erhalten umgekehrt für jedes System willkürlich gewählter Zahlen \(\sigma_1\), \(\sigma_2\), \(\cdots\), \(\sigma_p\) in \Go{or-eq-260-11}{(11)} eine Lösung.}

\NFolio{FR1}{82}Von hieraus gelangt man leicht zum allgemeinen Begriff von \(p\) linear-unabhängigen Lösungen. Wir wählen \(p\) Zahlensysteme:
\[\sigma_1^{(\mu)}, \sigma_2^{(\mu)}, \cdots, \sigma_p^{(\mu)},\quad \mu=1, 2, \cdots, p\]
und stellen für jedes mittels der Gleichungen:
\[\EqKey{or-eq-261-12}\left\{\begin{aligned} & \xi_1^{(\mu)}=\sigma_1^{(\mu)}x_1'+\sigma_2^{(\mu)}x_1''+\cdots+\sigma_p^{(\mu)}x_1^{(p)}, \\ & \xi_2^{(\mu)}=\sigma_1^{(\mu)}x_2'+\sigma_2^{(\mu)}x_2''+\cdots+\sigma_p^{(\mu)}x_2^{(p)}, \\ & \hdotsfor{1} \\ & \xi_n^{(\mu)}=\sigma_1^{(\mu)}x_n'+\sigma_2^{(\mu)}x_n''+\cdots+\sigma_p^{(\mu)}x_n^{(p)} \end{aligned}\right.\tag{12}\]
eine zugehörige Lösung \((\xi_1^{(\mu)},\penalty300  \xi_2^{(\mu)},\penalty300  \cdots,\penalty300  \xi_n^{(\mu)})\) her. Für die Matrizen \Go{or-eq-260-10}{(10)} und
\[\EqKey{or-eq-261-13}\begin{matrix} \xi_1', & \xi_2', & \cdots, & \xi_n', \\ \xi_1'', & \xi_2'', & \cdots, & \xi_n'', \\ \hdotsfor{4} \\ \xi_1^{(p)}, & \xi_2^{(p)}, & \cdots, & \xi_n^{(p)} \end{matrix}\tag{13}\]
bezeichnen wir zwei \(p\)-reihige Determinanten als einander entsprechend, wenn sie aus gleichstelligen Spalten von \Go{or-eq-260-10}{(10)} und \Go{or-eq-261-13}{(13)} gebildet werden. Aus \Go{or-eq-261-12}{(12)} folgt auf Grund des Multiplikationsgesetzes der Determinanten [ursprüngliche Fassung \Go{or-eq-208-2}{(2)}, \Go{or-1.2-s7}{§ 7}, \Go{or-f-FR1-61}{S. 61}], daß eine \(p\)-reihige Determinante der Matrix \Go{or-eq-261-13}{(13)} ihrem Werte nach gleich dem Produkte der Determinante:
\[S=\begin{vmatrix} \sigma_1', & \sigma_2', & \cdots, & \sigma_p', \\ \sigma_1'', & \sigma_2'', & \cdots, & \sigma_p'', \\ \hdotsfor{4} \\ \sigma_1^{(p)}, & \sigma_2^{(p)}, & \cdots, & \sigma_p^{(p)} \end{vmatrix}\tag{14}\]
und der entsprechenden Determinante der Matrix \Go{or-eq-260-10}{(10)} ist. \emph{Die Matrix \Go{or-eq-261-13}{(13)} hat demnach stets und nur dann den Rang \(p\), wenn die Determinante \(S\neq 0\) ist; stets und nur in diesem Falle hat man in \((\xi_1',\penalty300  \xi_2',\penalty300  \cdots,\penalty300  \xi_n')\), \((\xi_1'',\penalty300  \xi_2'',\penalty300  \cdots,\penalty300  \xi_n'')\), \(\cdots\), \((\xi_1^{(p)},\penalty300  \xi_2^{(p)},\penalty300  \cdots,\penalty300  \xi_n^{(p)})\) wieder ein System linear-unabhängiger Lösungen unserer Gleichungen \Go{or-eq-256-1}{(1)}.}

Ist nun \(S\neq 0\), so können wir zufolge des Cramerschen Satzes die \(p\) Gleichungen:
\[\left\{\begin{aligned} & \xi_{\lambda}'=\sigma_1'x_{\lambda}'+\sigma_2'x_{\lambda}''+\cdots+\sigma_p'x_{\lambda}^{(p)}, \\ & \xi_{\lambda}''=\sigma_1''x_{\lambda}'+\sigma_2''x_{\lambda}''+\cdots+\sigma_p''x_{\lambda}^{(p)}, \\ & \hdotsfor{1} \\ & \xi_{\lambda}^{(p)}=\sigma_1^{(p)}x_{\lambda}'+\sigma_2^{(p)}x_{\lambda}''+\cdots+\sigma_p^{(p)}x_{\lambda}^{(p)} \end{aligned}\right.\tag{15}\]
nach den \(x\) lösen und finden für die \(x\) Ausdrücke:
\[\EqKey{or-eq-262-16}\left\{\begin{aligned} & x_{\lambda}'=\tau_1'\xi_{\lambda}'+\tau_2'\xi_{\lambda}''+\cdots+\tau_p'\xi_{\lambda}^{(p)}, \\ & x_{\lambda}''=\tau_1''\xi_{\lambda}'+\tau_2''\xi_{\lambda}''+\cdots+\tau_p''\xi_{\lambda}^{(p)}, \\ & \hdotsfor{1} \\ & x_{\lambda}^{(p)}=\tau_1^{(p)}\xi_{\lambda}'+\tau_2^{(p)}\xi_{\lambda}''+\cdots+\tau_p^{(p)}\xi_{\lambda}^{(p)}, \end{aligned}\right.\tag{16}\] \NFolio{FR1}{83}gültig für \(\lambda=1\), \(2\), \(\cdots\), \(n\), wo die \(\tau\) von \(\lambda\) unabhängig sind. Für die einzelne Lösung \((x_1^{(\nu)},\penalty300  x_2^{(\nu)},\penalty300  \cdots,\penalty300  x_n^{(\nu)})\) finden wir somit die Darstellung:
\[\left\{\begin{aligned} & x_1^{(\nu)}=\tau_1^{(\nu)}\xi_1'+\tau_2^{(\nu)}\xi_1''+\cdots+\tau_p^{(\nu)}\xi_1^{(p)}, \\ & x_2^{(\nu)}=\tau_1^{(\nu)}\xi_2'+\tau_2^{(\nu)}\xi_2''+\cdots+\tau_p^{(\nu)}\xi_2^{(p)}, \\ & \hdotsfor{1} \\ & x_n^{(\nu)}=\tau_1^{(\nu)}\xi_n'+\tau_2^{(\nu)}\xi_n''+\cdots+\tau_p^{(\nu)}\xi_n^{(p)}, \end{aligned}\right.\tag{17}\]
die ebenso gebaut ist, wie die Darstellung \Go{or-eq-261-12}{(12)} der Lösung \((\xi_1^{(\mu)},\penalty300  \xi_2^{(\mu)},\penalty300  \cdots,\penalty300  \xi_n^{(\mu)})\) in den \(p\) linear-unabhängigen Lösungen \((x_1',\penalty300  x_2',\penalty300  \cdots,\penalty300  x_n')\), \(\cdots\), \((x_1^{(p)},\penalty300  x_2^{(p)},\penalty300  \cdots,\penalty300  x_n^{(p)})\).

Tragen wir endlich die Ausdrücke \Go{or-eq-262-16}{(16)} der \(x_{\lambda}'\), \(x_{\lambda}''\), \(\cdots\), \(x_{\lambda}^{(p)}\) in die Darstellung \Go{or-eq-260-11}{(11)} irgend einer Lösung \((x_1,\penalty300  x_2,\penalty300  \cdots,\penalty300  x_n)\) ein, so folgt unter Benutzung der Abkürzungen:
\[\sigma_1\tau_{\varkappa}'+\sigma_2\tau_{\varkappa}''+\cdots+\sigma_p\tau_{\varkappa}^{(p)}=s_{\varkappa},\quad \varkappa=1, 2, \cdots, p\]
als Darstellung dieser Lösung:
\[\EqKey{or-eq-263-18}\left\{\begin{aligned} & x_1=s_1\xi_1'+s_2\xi_1''+\cdots+s_p\xi_1^{(p)}, \\ & x_2=s_1\xi_2'+s_2\xi_2''+\cdots+s_p\xi_2^{(p)}, \\ & \hdotsfor{1} \\ & x_n=s_1\xi_n'+s_2\xi_n''+\cdots+s_p\xi_n^{(p)}. \end{aligned}\right.\tag{18}\]
Wir haben damit folgenden Satz gewonnen: \emph{Es gibt unendlich viele Systeme von \(p\) linear-unabhängigen Lösungen \((\xi_1',\penalty300  \xi_2',\penalty300  \cdots,\penalty300  \xi_n')\), \((\xi_1'',\penalty300  \xi_2'',\penalty300  \cdots,\penalty300  \xi_n'')\), \(\cdots\), \((\xi_1^{(p)},\penalty300  \xi_2^{(p)},\penalty300  \cdots,\penalty300  \xi_n^{(p)})\) der Gleichungen \Go{or-eq-256-1}{(1)}, falls \(p=n-r\) ist und \(r\) den im Intervall \(0<r<n\) gelegenen Rang des Gleichungssystems \Go{or-eq-256-1}{(1)} bedeutet. Durch irgend eines dieser Systeme ist jede Lösung \((x_1,\penalty300  x_2,\penalty300  \cdots,\penalty300  x_n)\) in der Gestalt \Go{or-eq-263-18}{(18)} darstellbar, und umgekehrt haben wir in \Go{or-eq-263-18}{(18)} bei willkürlich gewählten \(s_1\), \(s_2\), \(\cdots\), \(s_p\) stets eine Lösung.} Der letzte Teil des Satzes, dementsprechend man auch sagt, \emph{es gäbe \(p\)-fach unendlich viele Lösungen der Gleichungen \Go{or-eq-256-1}{(1)}}, folgt leicht durch Eintragen der Ausdrücke \Go{or-eq-263-18}{(18)} in \Go{or-eq-256-1}{(1)} oder auch aus dem leicht beweisbaren Nichtverschwinden der \(p\)-reihigen Determinante \(|\tau_{\varkappa}^{(\nu)}|\).

\selectlanguage{german}\frenchspacing
\UnitStart{1.3}{PART ONE, CHAPTER 3}{1.3. Analytische Entwicklungen über ganze Funktionen}
\Source{Braunschweig: Vieweg, 1924, pp.~83--98}
\PaperTitle{Drittes Kapitel.\NL Analytische Entwicklungen über ganze Funktionen.}
\Head{\SecKey{1.3-s1}\HeadMark{1.3-h264}{§ 1. Angabe des Hauptsatzes der Algebra nebst Folgerungen}§ 1. Angabe des Hauptsatzes der Algebra nebst Folgerungen.}
Es sei eine ganze Funktion \(n^{\text{ten}}\) Grades:
\[\EqKey{or-eq-265-1}f(z)=a_0z^{n}+a_1z^{n-1}+a_2z^{n-2}+\cdots+a_{n-1}z+a_n\tag{1}\]
vorgelegt, deren Argument wir jetzt mit \(z\) bezeichnen, damit für die bald nötig werdende Spaltung von \(z\) in den reellen und den imaginären Bestandteil die übliche Bezeichnung \(z=x+iy\) gebraucht werden kann. Hat die Funktion \(f(z)\) für das Argument \(z=\alpha\) den Wert \(0\), so heißt \(\alpha\) eine \emph{Lösung} oder \emph{Wurzel} der „algebraischen Gleichung“ \(f(z)=0\) oder auch \NFolio{FR1}{84}eine \emph{Wurzel} der ganzen Funktion \(f(z)\). Dem „Hauptsatze der Algebra“ kann man die erste Fassung verleihen: \emph{Jede algebraische Gleichung \(n^{\text{ten}}\) Grades mit \(n\geqq 1\) hat mindestens eine Wurzel \(\alpha\).} Der Beweis des Hauptsatzes ergibt sich aus analytischen Eigenschaften der ganzen Funktionen \(f(z)\), deren Darstellung der Gegenstand des vorliegenden Kapitels ist. Vorerst mögen indessen einige algebraische Folgerungen aus dem Hauptsatze gezogen werden, der hierbei als zutreffend angenommen wird.

Ist \(\alpha_1\) irgend eine Zahl, so gibt die Division von \(f(z)\) durch die lineare Funktion \((z-\alpha_1)\) nach \Go{or-f-FR1-8}{S. 8} als Quotienten eine ganze Funktion \(f_1(z)\) vom \((n-1)^{\text{ten}}\) Grade mit dem höchsten Koeffizienten \(a_0\) und als Rest den Wert \(f(\alpha_1)\). Ist demnach \(\alpha_1\) eine Wurzel von \(f(z)\), so ist \(f(\alpha_1)=0\), so daß die Division von \(f(z)\) durch \((z-\alpha_1)\) ohne Rest aufgeht. Man kann demnach die erste Fassung des Hauptsatzes auch so einkleiden: \emph{Eine ganze Funktion \(f(z)\) eines Grades \(n\geqq 1\) ist stets in der Gestalt:}
\[f(z)=(z-\alpha_1)\cdot f_1(z)\tag{2}\]
\emph{darstellbar, wo \(f_1(z)\) eine ganze Funktion \((n-1)^{\text{ten}}\) Grades ist, die den gleichen Anfangskoeffizienten \(a_0\) wie \(f(z)\) hat.} Daß \(\alpha_1\) eine Wurzel von \(f(z)\) ist, falls eine solche Darstellung vorliegt, ist unmittelbar einleuchtend.

Ist auch noch \(n-1\geqq 1\), so können wir der Funktion \(f_1(z)\) nach dem Hauptsatze die Darstellung geben:
\[f_1(z)=(z-\alpha_2)\cdot f_2(z),\tag{3}\]
wo \(f_2(z)\) eine Funktion \((n-2)^{\text{ten}}\) Grades mit dem höchsten Koeffizienten \(a_0\) ist. Diese Schlußweise kann man im ganzen \(n\) Male ausführen und gelangt am Ende zu einer Gleichung:
\[f_{n-1}(z)=(z-\alpha_n)\cdot f_n(z),\]
wo \(f_n(z)\) eine ganze Funktion nullten Grades mit dem höchsten Koeffizienten \(a_0\) bedeutet, d. h. einfach mit \(a_0\) identisch ist. Man multipliziere diese \(n\) Gleichungen miteinander und hebe das Ergebnis durch den nicht identisch verschwindenden, rechts und links auftretenden Faktor:
\[f_1(z)\cdot f_2(z)\cdot f_3(z)\cdots f_{n-1}(z).\]
Man gelangt so zur Darstellung:
\[\EqKey{or-eq-267-4}f(z)=a_0(z-\alpha_1)(z-\alpha_2)\cdots(z-\alpha_n)\tag{4}\]
von \(f(z)\) und damit zu einer weiteren Fassung des Hauptsatzes: \emph{Jede ganze Funktion eines Grades \(n>1\) ist reduzibel und als Produkt von \(n\) linearen Faktoren, versehen mit dem höchsten Koeffizienten \(a_0\) als Faktor, darstellbar.} Der Fall \(n=1\) ist elementar.

Aus \Go{or-eq-267-4}{(4)} geht hervor, daß jede der Zahlen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) eine Wurzel der Gleichung \(f(z)=0\) ist. Ist aber \(\beta\) eine von den \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) verschiedene Zahl, so ist \(f(\beta)\neq 0\), da sich \(f(\beta)\) nach \Go{or-eq-267-4}{(4)} als Produkt von \((n+1)\) nicht verschwindenden Faktoren darstellt. Dies bringt man durch die Aussage zum Ausdruck, \emph{daß eine algebraische Gleichung \(n^{\text{ten}}\) Grades genau \(n\) Wurzeln habe.} Man kann einem Teile dieses Satzes auch die \NFolio{FR1}{85}folgende Fassung geben: \emph{Eine ganze Funktion \(f(z)\) höchstens \(n^{\text{ten}}\) Grades, die mindestens \((n+1)\) verschiedene Wurzeln \(\alpha_0\), \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) hat, ist die mit \(0\) identische Funktion.} Setzt man \(f(z)\) in der Gestalt \Go{or-eq-265-1}{(1)} an, ohne an der Forderung \(a_0\neq 0\) festzuhalten, so soll also:
\[\begin{aligned} & a_0\alpha_0^{n}+a_1\alpha_0^{n-1}+a_2\alpha_0^{n-2}+\cdots+a_n=0, \\ & a_0\alpha_1^{n}+a_1\alpha_1^{n-1}+a_2\alpha_1^{n-2}+\cdots+a_n=0, \\ & \hdotsfor{1} \\ & a_0\alpha_n^{n}+a_1\alpha_n^{n-1}+a_2\alpha_n^{n-2}+\cdots+a_n=0 \end{aligned}\]
gelten. Hier hat man \((n+1)\) homogene Gleichungen für die \((n+1)\) linear auftretenden Koeffizienten \(a_0\), \(a_1\), \(\cdots\), \(a_n\). Die Determinante dieses Gleichungssystems aber ist, da wir die \(\alpha_0\), \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) soeben als voneinander verschieden annahmen, nach \Go{or-f-FR1-56}{S. 56} von \(0\) verschieden. Es gibt also nach \Go{or-f-FR1-80}{S. 80} nur die eine Lösung \(a_0=0\), \(a_1=0\), \(\cdots\), \(a_n=0\), d. h. die Funktion \(f(z)\) verschwindet identisch.

Gegenüber der letzten Betrachtung ist beim Ausspruch des vorletzten Satzes keineswegs gemeint, daß die \(n\) Wurzeln \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) der Gleichung \(n^{\text{ten}}\) Grades \(f(z)=0\) mit \(a_0\neq 0\) sämtlich voneinander verschieden sind. Um die Möglichkeit gleicher Wurzeln äußerlich zum Ausdruck zu bringen, nennen wir die „verschiedenen“ Wurzeln unter den \(n\) Wurzeln \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_m\), so daß deren Anzahl \(m\leqq n\) ist. Die Wurzel \(\alpha_1\) trete im ganzen \(\nu_1\) Male auf, \(\alpha_2\) \(\nu_2\) Male usw., endlich \(\alpha_m\) \(\nu_m\) Male. \emph{Die Zerlegung der ganzen Funktion \(n^{\text{ten}}\) Grades \(f(z)\) in Linearfaktoren schreiben wir dann genauer:}
\[\EqKey{or-eq-269-5}f(z)=a_0(z-\alpha_1)^{\nu_1}(z-\alpha_2)^{\nu_2}\cdots(z-\alpha_m)^{\nu_m},\tag{5}\]
\emph{wobei die Exponenten \(\nu_k\) natürliche Zahlen des Intervalles \(1\leqq\nu_k\leqq n\) sind, deren Summe gleich \(n\) ist:}
\[\nu_1+\nu_2+\nu_3+\cdots+\nu_m=n.\tag{6}\]
Wir nennen \(\alpha_1\) eine \(\nu_1\)-fache Wurzel der Gleichung \(f(z)=0\), \(\alpha_2\) eine \(\nu_2\)-fache usw.

Nach der Taylorschen Formel \Go{or-eq-98-4}{(4)}, \Go{or-f-FR1-28}{S. 28}, gilt als Darstellung von \(f(z)\):
\[\EqKey{or-eq-270-7}f(z)=f(\alpha)+f'(\alpha)\frac{z-\alpha}{1!}+f''(\alpha)\frac{(z-\alpha)^{2}}{2!}+\cdots+f^{(n)}(\alpha)\frac{(z-\alpha)^{n}}{n!}.\tag{7}\]
Ist \(\alpha\) eine \(\nu\)-fache Wurzel von \(f(z)\), so gilt eine Darstellung:
\[f(z)=(z-\alpha)^{\nu}\cdot f_1(z),\tag{8}\]
wo \(f_1(z)\) eine ganze Funktion \((n-\nu)^{\text{ten}}\) Grades von \(z\) ist, die für \(z=\alpha\) nicht verschwindet. Entwickeln wir auch \(f_1(z)\) nach Potenzen von \((z-\alpha)\), so ist das Absolutglied \(a_0'\) von \(0\) verschieden. Durch Eintragen der Entwicklung in die letzte Gleichung folgt:
\[f(z)=a_0'(z-\alpha)^{\nu}+a_1'(z-\alpha)^{\nu+1}+\cdots+a_{n-\nu}'(z-\alpha)^{n}.\]
Durch Vergleich dieser Darstellung von \(f(z)\) mit der Darstellung \Go{or-eq-270-7}{(7)} folgt: \emph{Ist \(z=\alpha\) eine \(\nu\)-fache Wurzel von \(f(z)\), so verschwinden für \(z=\alpha\) auch} \NFolio{FR1}{86}\emph{noch die Ableitungen \(f'(z)\), \(f''(z)\), \(\cdots\), \(f^{(\nu-1)}(z)\), während \(f^{(\nu)}(\alpha)\neq 0\) ist; gilt umgekehrt:}
\[f(\alpha)=0,\quad f'(\alpha)=0,\quad \cdots,\quad f^{(\nu-1)}(\alpha)=0,\quad f^{(\nu)}(\alpha)\neq 0,\]
\emph{so ist \(z=\alpha\) eine \(\nu\)-fache Wurzel von \(f(z)\).} Die Umkehrung ergibt sich leicht aus der Formel \Go{or-eq-270-7}{(7)}. Eine einfache Wurzel der Funktion \(f(z)\) kann demnach nicht auch noch Wurzel der Ableitung \(f'(z)\) sein. Eine mehrfache, etwa \(\nu\)-fache Wurzel \(\alpha\) von \(f(z)\) aber ist \((\nu-1)\)-fache Wurzel der Ableitung \(f'(z)\).

In den Formeln \Go{or-eq-111-7}{(7)} ff., \Go{or-f-FR1-32}{S. 32} ff., sind für solche rationale Funktionen, deren Nenner Produkte von linearen Funktionen sind, „Partialbruchzerlegungen“ ausgeführt, und zwar in den Formeln \Go{or-eq-111-7}{(7)} und \Go{or-eq-112-9}{(9)} daselbst für den Fall, daß die Linearfaktoren des Nenners durchweg verschieden sind, und in der Formel \Go{or-eq-114-12}{(12)} für den Fall, daß unter den Linearfaktoren gleiche vorkommen. Da nach dem Hauptsatze jede ganze Funktion \(f(z)\) in der Gestalt \Go{or-eq-267-4}{(4)} bzw. \Go{or-eq-269-5}{(5)} als Produkt linearer Funktionen darstellbar ist, so gelten die damaligen Entwicklungen über Partialbruchzerlegung für jede rationale Funktion.

\Head{\SecKey{1.3-s2}\HeadMark{1.3-h272}{§ 2. Stetigkeit der ganzen Funktionen nebst Folgerungen}§ 2. Stetigkeit der ganzen Funktionen nebst Folgerungen.}
Die ganze Funktion \Go{or-eq-265-1}{(1)} \Go{or-1.3-s1}{§ 1} mit \(a_0\neq 0\) kann man für jeden von \(0\) verschiedenen Wert von \(z\) in die Gestalt setzen:
\[\EqKey{or-eq-273-1}f(z)=a_0z^{n}\left(1+\frac{a_1}{a_0z}+\frac{a_2}{a_0z^{2}}+\cdots+\frac{a_n}{a_0z^{n}}\right).\tag{1}\]
Es soll hieraus zunächst ein Satz über die Lage der Wurzeln von \(f(z)\) in der Zahlenebene entnommen werden, wobei von der Tatsache Gebrauch gemacht wird, daß der absolute Betrag der Summe zweier komplexer Zahlen nicht kleiner ist als der absolute Betrag der Differenz ihrer absoluten Beträge, sowie daß der absolute Betrag der Summe irgendwelcher komplexer Zahlen nicht größer als die Summe der absoluten Beträge dieser Zahlen ist. Wir schreiben:
\[\left|\frac{a_1}{a_0}\right|+\left|\frac{a_2}{a_0}\right|+\cdots+\left|\frac{a_n}{a_0}\right|=A\FnM{or1}\]\FnT{or1}{Eine Verwechselung des absoluten Betrages \(|a|\) einer Zahl \(a\) mit einer Determinante \(|a_{ik}|\) von \(n^{2}\) Elementen wird nicht zu befürchten sein.}
und nehmen \(|z|>1\) an. Dann ergibt sich:
\[\left|\frac{a_1}{a_0z}+\frac{a_2}{a_0z^{2}}+\cdots+\frac{a_n}{a_0z^{n}}\right|<\frac{A}{|z|}.\]
Wir wählen eine reelle positive Zahl \(R\) entsprechend den Bedingungen:
\[\EqKey{or-eq-273-2}R>2A,\quad R>1\tag{2}\]
und schreiben für \(z\) die Bedingung \(|z|\geqq R\) vor. Dann folgt:
\[\left|\frac{a_1}{a_0z}+\frac{a_2}{a_0z^{2}}+\cdots+\frac{a_n}{a_0z^{n}}\right|<\frac{A}{|z|}<\frac{R}{2|z|}\leqq\frac{1}{2}\] \NFolio{FR1}{87}und also weiter:
\[\EqKey{or-eq-273-3}\left|1+\frac{a_1}{a_0z}+\frac{a_2}{a_0z^{2}}+\cdots+\frac{a_n}{a_0z^{n}}\right|>\frac{1}{2}.\tag{3}\]
Zufolge \Go{or-eq-273-1}{(1)} kann also \(f(z)\) weder auf noch außerhalb der Peripherie des Kreises, der mit dem Radius \(R\) um den Nullpunkt der Zahlenebene beschrieben ist, verschwinden. Das Innere dieses Kreises und die Punkte der Peripherie setzen einen Bereich der Zahlenebene zusammen, den wir mit \(\mathbf{B}\) bezeichnen\Fn{Bereiche sollen weiterhin stets durch steile und fette Schrift hervorgehoben werden.}. Dann gilt der Satz: \emph{Alle etwaigen Wurzeln der Funktion \(f(z)\) finden ihre Bildpunkte im Bereiche \(\mathbf{B}\) der Zahlenebene.}

Für einen beliebigen Punkt \(z\) des Bereiches \(\mathbf{B}\) gilt:
\[\EqKey{or-eq-274-4}|f(z)|\leqq|a_0|R^{n}+|a_1|R^{n-1}+\cdots+|a_n|,\tag{4}\]
sowie für die Ableitungen:
\[\EqKey{or-eq-274-5}|f^{(\nu)}(z)|\leqq n(n-1)\cdots(n-\nu+1)|a_0|R^{n-\nu}+\cdots+\nu(\nu-1)\cdots 2\cdot 1|a_{n-\nu}|,\tag{5}\]
wo \(\nu=1\), \(2\), \(\cdots\), \(n\) sein soll. Man wähle eine positive Zahl \(M\), die größer ist als die \((n+1)\) in \Go{or-eq-274-4}{(4)} und \Go{or-eq-274-5}{(5)} rechts stehenden Summen; dann gilt:
\[\EqKey{or-eq-274-6}|f(z)|<M,\quad |f'(z)|<M,\quad |f''(z)|<M,\quad \cdots,\quad |f^{(n)}(z)|<M\tag{6}\]
für jeden Punkt \(z\) des Bereiches \(\mathbf{B}\).

Es seien \(z_0\) und \(z_1\) zwei Punkte von \(\mathbf{B}\), deren Abstand \(<1\) sei, für die also \(|z_1-z_0|<1\) gilt. Aus der Taylorschen Formel \Go{or-eq-98-4}{(4)}, \Go{or-f-FR1-28}{S. 28}, folgt:
\[\EqKey{or-eq-275-7}\left\{\begin{aligned} & f(z_1)-f(z_0)=(z_1-z_0)\left(f'(z_0)+f''(z_0)\frac{z_1-z_0}{2!}\right. \\ & \left.+f'''(z_0)\frac{(z_1-z_0)^{2}}{3!}+\cdots+f^{(n)}(z_0)\frac{(z_1-z_0)^{n-1}}{n!}\right). \end{aligned}\right.\tag{7}\]
Zufolge \Go{or-eq-274-6}{(6)} und \(|z_1-z_0|<1\) gilt aber:
\[\left|f'(z_0)+f''(z_0)\frac{z_1-z_0}{2!}+\cdots+f^{(n)}(z_0)\frac{(z_1-z_0)^{n-1}}{n!}\right|<nM,\]
so daß sich aus \Go{or-eq-275-7}{(7)} ergibt:
\[\EqKey{or-eq-275-8}|f(z_1)-f(z_0)|<nM\cdot|z_1-z_0|.\tag{8}\]
Hieraus folgt: \emph{Ist \(\delta\) eine beliebig klein gewählte, von \(0\) verschiedene reelle positive Zahl, so gibt es eine von \(0\) verschiedene positive Zahl \(\varepsilon\) von der Art, daß für irgend zwei Punkte \(z_0\), \(z_1\) des Bereiches \(\mathbf{B}\), für welche \(|z_1-z_0|<\varepsilon\) gilt, stets auch \(|f(z_1)-f(z_0)|<\delta\) zutrifft.} In der Tat hat man \(\varepsilon\) zufolge \Go{or-eq-275-8}{(8)} nur so zu wählen, daß \(\varepsilon<1\) und \(\varepsilon<\frac{\delta}{nM}\) zutrifft. Die in diesem Satze zum Ausdruck kommende Eigenschaft von \(f(z)\) heißt \emph{die „gleichmäßige Stetigkeit“ der Funktion \(f(z)\) im Bereiche \(\mathbf{B}\)}\Fn{Man kann zeigen, daß die hiermit erklärte Stetigkeit der Funktionen \(f(z)\) dem Wesen nach übereinkommt mit dem \Go{or-f-FR1-3}{S. 3} im Sinne \Sp{Dedekinds} erklärten Stetigkeitsbegriffe. Für die Entwicklungen des Textes genügt zunächst die gegebene Erklärung der Stetigkeit von \(f(z)\).}.

\NFolio{FR1}{88}Zufolge \Go{or-eq-273-2}{(2)} gilt:
\[R^{n}>R>2A\geqq 2\left|\frac{a_n}{a_0}\right|,\quad \frac{1}{2}|a_0|R^{n}>|a_n|.\]
Weiter gilt für \(|z|=R\) zufolge \Go{or-eq-273-1}{(1)} und \Go{or-eq-273-3}{(3)}:
\[\EqKey{or-eq-276-9}|f(z)|>\frac{1}{2}|a_0|R^{n}>|a_n|=|f(0)|,\tag{9}\]
\emph{so daß der absolute Wert von \(f(z)\) längs des Randes von \(\mathbf{B}\) überall größer ist als der absolute Wert von \(f(0)\).}

Es sei eine unbegrenzte Reihe von Werten \(z_1\), \(z_2\), \(z_3\), \(\cdots\) vorgelegt, deren Bildpunkte dem Bereiche \(\mathbf{B}\) angehören. Wenn, wie wir annehmen wollen, die Reihe \(z_1\), \(z_2\), \(z_3\), \(\cdots\) eine Grenze \(z=\lim\limits_{\nu=\infty}z_{\nu}\) besitzt, so kann der Bildpunkt dieses Wertes \(z\) nicht außerhalb \(\mathbf{B}\) liegen. Die Existenz der Grenze \(z\) können wir in folgende Aussage kleiden: Nach Auswahl einer nicht verschwindenden, aber beliebig kleinen reellen positiven Zahl \(\varepsilon\) gibt es stets einen endlichen Index \(m\), derart, daß \(|z-z_{\nu}|<\varepsilon\) zutrifft, sobald \(\nu>m\) gilt\Fn{Über die Erklärung der Grenzwerte und das Rechnen mit solchen sei der Leser nötigenfalls auf das Werk des Verfassers „Lehrbuch der Differential- und Integralrechnung und ihrer Anwendungen“, 2. und 3. Aufl. (Leipzig 1921), Bd. 1, S. 4 ff. verwiesen.}. Man bilde nun die Funktionswerte \(f(z_1)\), \(f(z_2)\), \(f(z_3)\), \(\cdots\) und berechne andererseits den Wert \(f(z)\) für \(z=\lim z_{\nu}\). Fordert man \(|f(z)-f(z_{\nu})|<\delta\), wo \(\delta\) eine nicht verschwindende, aber beliebig klein gewählte reelle positive Zahl ist, so gibt es wegen der gleichmäßigen Stetigkeit unserer Funktion in \(\mathbf{B}\) eine positive Zahl \(\varepsilon\) von der Art, daß jene Forderung erfüllt ist, sobald \(|z-z_{\nu}|<\varepsilon\) zutrifft. Diese Ungleichung \(|z-z_{\nu}|<\varepsilon\) aber ist erfüllt, sobald \(\nu\) größer als eine bestimmte endliche Zahl \(m\) ist. Damit ist der Satz gewonnen: \emph{Haben die dem Bereiche \(\mathbf{B}\) angehörenden Werte \(z_1\), \(z_2\), \(z_3\), \(\cdots\) eine Grenze \(z=\lim z_{\nu}\), so haben auch die Funktionswerte \(f(z_1)\), \(f(z_2)\), \(f(z_3)\), \(\cdots\) eine Grenze, die gleich dem Funktionswerte \(f(z)\) für \(z=\lim z_{\nu}\) ist.}

Es sei auch noch folgender Satz genannt: \emph{Sind \(z_1\), \(z_2\), \(z_3\), \(\cdots\) unbegrenzt viele verschiedene Werte des Bereiches \(\mathbf{B}\), und besitzen die zugehörigen Funktionswerte \(f(z_1)\), \(f(z_2)\), \(f(z_3)\), \(\cdots\) eine Grenze \(\lim\limits_{\nu=\infty}f(z_{\nu})=w\), so gibt es eine Stelle \(z\) in \(\mathbf{B}\), an der \(f(z)=w\) ist.} Betreffs der Lage der Punkte \(z_1\), \(z_2\), \(z_3\), \(\cdots\) gilt folgende Überlegung. Man setze \(z=x+iy\) und zeichne in der \(z\)-Ebene die reelle Achse \(y=0\) und die gesamten äquidistanten Geraden \(y=\pm 1\), \(y=\pm 2\), \(y=\pm 3\), \(\cdots\), soweit sie dem Bereiche \(\mathbf{B}\) angehören, ebenso die imaginäre Achse \(x=0\) und die Geraden \(x=\pm 1\), \(x=\pm 2\), \(x=\pm 3\), \(\cdots\). Hierdurch erscheint \(\mathbf{B}\) in ein Quadratnetz geteilt, wobei die am Rande liegenden Quadrate freilich zerstückt erscheinen. Dem einzelnen Quadrate rechnen wir den links unten gelegenen Eckpunkt, sowie die Innenpunkte der beiden von ihm ausziehenden Seiten zu, andere Randpunkte jedoch nicht. Dann gehört jeder Punkt von \(\mathbf{B}\) einem und nur einem Quadrate an. Da \(\mathbf{B}\) durch endlich \NFolio{FR1}{89}viele Quadrate erschöpft wird, so muß sich mindestens ein Quadrat finden lassen, dem unendlich viele unter den Punkten \(z_1\), \(z_2\), \(z_3\), \(\cdots\) angehören. Der diesem Quadrat zugehörige Eckpunkt habe die Koordinaten \(x=\xi_1\), \(y=\eta_1\). Wir zerlegen dies Quadrat durch Ziehen der zweimal neun Geraden
\[y=\eta_1+\frac{1}{10},\quad y=\eta_1+\frac{2}{10},\quad \cdots,\quad y=\eta_1+\frac{9}{10},\quad x=\xi_1+\frac{1}{10},\quad \cdots,\quad x=\xi_1+\frac{9}{10}\]
in hundert kleinere Quadrate und treffen wegen der Zugehörigkeit der Randpunkte die entsprechende Bestimmung wie oben. Mindestens eines dieser Quadrate enthält unendlich viele unter den Punkten \(z_1\), \(z_2\), \(\cdots\). Der linke untere Eckpunkt dieses Quadrates habe die Koordinaten \(\xi_2\), \(\eta_2\). Wir zerlegen dieses Quadrat wieder in hundert kleinere Quadrate und finden unter ihnen eines mit der Ecke \(\xi_3\), \(\eta_3\), das unendlich viele der Punkte \(z_1\), \(z_2\), \(\cdots\) enthält usw. Wir gelangen zu einer bestimmten unbegrenzten Reihe von Zahlenpaaren \((\xi_1, \eta_1)\), \((\xi_2, \eta_2)\), \((\xi_3, \eta_3)\), \(\cdots\), wobei für jeden Index \(\nu\) und jede natürliche Zahl \(k\):
\[|\xi_{\nu}-\xi_{\nu+k}|<\left(\frac{1}{10}\right)^{\nu-1},\quad |\eta_{\nu}-\eta_{\nu+k}|<\left(\frac{1}{10}\right)^{\nu-1}\]
gilt. Hiernach existieren zwei Grenzen \(\lim\xi_{\nu}=x\) und \(\lim\eta_{\nu}=y\) und damit ein Punkt \(z=x+iy\) von folgender Beschaffenheit: Nach Auswahl einer nicht verschwindenden, aber beliebig kleinen reellen positiven Zahl \(\varepsilon\) gibt es im Innern des Kreises vom Radius \(\varepsilon\) um den Punkt \(z\) noch unendlich viele unter den Punkten \(z_1\), \(z_2\), \(\cdots\), also auch nach Fortnahme einer endlichen Anzahl von Anfangswerten aus der Reihe \(z_1\), \(z_2\), \(\cdots\) noch unendlich viele. Man hat nur \(\nu\) so groß zu wählen, daß:
\[|z-(\xi_{\nu}+i\eta_{\nu})|<\frac{1}{2}\varepsilon,\quad \left(\frac{1}{10}\right)^{\nu-1}<\frac{\varepsilon}{2\sqrt{2}}\]
gilt; dann liegt das Quadrat der Ecke \((\xi_{\nu}+i\eta_{\nu})\) sicher ganz in jenem Kreise. Wir stellen nun durch Ausstreichen gewisser Werte aus der Reihe \(z_1\), \(z_2\), \(\cdots\) eine neue Reihe in folgender Art her. Wir wählen \(\varepsilon_1=\frac{1}{2}\). Der erste unter den Werten \(z_1\), \(z_2\), \(\cdots\), dessen Bildpunkt im Kreise dieses Radius um \(z\) liegt, sei \(z_{i_1}\) und werde fortan \(z_1'\) genannt. Setzt man weiter \(\varepsilon_2=\left(\frac{1}{2}\right)^{2}\), so sei in der Reihe \(z_{i_1+1}\), \(z_{i_1+2}\), \(\cdots\) der erste Wert, dessen Bildpunkt im Kreise des Radius \(\varepsilon_2\) um \(z\) liegt, \(z_{i_2}\) und werde \(z_2'\) genannt. Man setzt drittens \(\varepsilon_3=\left(\frac{1}{2}\right)^{3}\) und fährt in derselben Art fort. Die neue Reihe \(z_1'\), \(z_2'\), \(z_3'\), \(\cdots\) hat die Grenze \(z\). Nach dem vorigen Satze haben die Funktionswerte \(f(z_1')\), \(f(z_2')\), \(f(z_3')\), \(\cdots\) eine Grenze, die gleich dem Funktionswerte \(f(z)\) ist. Da aber die Reihe \(f(z_1')\), \(f(z_2')\), \(\cdots\) aus \(f(z_1)\), \(f(z_2)\), \(\cdots\) durch Ausstreichen gewisser Werte hervorgeht, so sind die Grenzen der beiden Reihen gleich, womit der Satz bewiesen ist.

\NFolio{FR1}{90}\Head{\SecKey{1.3-s3}\HeadMark{1.3-h279}{§ 3. Beweis des Hauptsatzes der Algebra}§ 3. Beweis des Hauptsatzes der Algebra\Fn{Um den Beweis des Hauptsatzes der Algebra haben sich bereits hervorragende Mathematiker des vorletzten Jahrhunderts bemüht. \Sp{Gauß} unterzog deren Überlegungen 1797 einer Kritik und fand den ersten strengeren Beweis, den er in seiner Dissertation „Demonstratio nova theorematis omnem functionem algebraicam rationalem integram unius variabilis in factores reales primi vel secundi gradus resolvi posse“ (Helmstedt 1799) behandelte. Mit dem Gaußschen Gedankengange hängt die unten zur Sprache kommende Charakteristikentheorie von \Sp{Kronecker} zusammen. \Sp{Gauß} hat dann späterhin noch drei andere Beweise des Hauptsatzes gefunden. Weitere Beweise sind im vorigen Jahrhundert noch in größerer Zahl geliefert. Der im Texte gegebene Beweis beruht auf den Stetigkeitseigenschaften der ganzen Funktionen.}.}
Für die absoluten Beträge \(|f(z)|\) der Funktion \(f(z)\) gilt im Bereiche \(\mathbf{B}\) die Ungleichung \(0\leqq|f(z)|<M\). Es besteht der Satz: \emph{Die Gesamtheit der in \(\mathbf{B}\) auftretenden Werte \(|f(z)|\) hat eine nicht negative untere Grenze \(g\).} Man führe nämlich in folgender Art einen Schnitt aller reellen Zahlen in zwei Systeme \(\mathfrak{A}\) und \(\mathfrak{B}\) ein. Eine reelle Zahl, die weder gleich noch größer als eine der Zahlen \(|f(z)|\) des Bereiches \(\mathbf{B}\) ist, teile man dem Systeme \(\mathfrak{A}\) zu. Eine reelle Zahl, die gleich einer Zahl \(|f(z)|\) oder größer als eine solche ist, soll zum Systeme \(\mathfrak{B}\) gehören. Da von jeder reellen Zahl das eine oder das andere gilt, so ist eine Verteilung aller reellen Zahlen vollzogen. Zugleich ist jede Zahl \(\alpha\) aus \(\mathfrak{A}\) kleiner als jede Zahl \(\beta\) aus \(\mathfrak{B}\). Die Zahl \(M\) gehört dem System \(\mathfrak{B}\) an, irgend eine negative Zahl aber dem System \(\mathfrak{A}\). Der Schnitt erklärt nach \Go{or-f-FR1-2}{S. 2} ff. eine Zahl \(g\) von folgender Art. Ist \(\delta\) eine nicht verschwindende, aber beliebig klein gewählte reelle positive Zahl, so gibt es keine Zahl \(\beta\) im Intervall \(g-\delta<\beta<g\), also kein \(|f(z)|\), das \(<g\) wäre; dagegen ist ein \(\beta\) im Intervall \(g<\beta<g+\delta\) angebbar, und also ein \(|f(z)|\) im Intervall \(g\leqq|f(z)|\leqq\beta<g+\delta\). Also ist \(g\) die untere Grenze der Werte \(|f(z)|\) in \(\mathbf{B}\). Wäre aber \(g<0\), so würde die negative Zahl \(\frac{1}{2}g\) eine Zahl \(\beta\) sein, was nicht der Fall ist.

Hieran schließt sich der folgende Satz: \emph{Es gibt im Bereiche \(\mathbf{B}\) mindestens eine Stelle \(z\), in der der Wert \(|f(z)|\) gleich der eben erklärten unteren Grenze \(g\) ist.} Zum Beweise setze man \(\delta_1=\frac{1}{2}\) und kann einen in \(\mathbf{B}\) auftretenden Wert \(|f(z_1)|\) angeben, der im Intervalle \(g\leqq|f(z_1)|<g+\delta_1\) liegt. Gilt das Gleichheitszeichen, so ist der Satz bewiesen. Gilt es nicht, so setze man:
\[\frac{1}{2}[|f(z_1)|-g]=\delta_2\]
und hat in \(\delta_2\) eine Zahl des Intervalles \(0<\delta_2<\frac{1}{2}\delta_1=\left(\frac{1}{2}\right)^{2}\). Es gibt dann in \(\mathbf{B}\) einen Wert \(|f(z_2)|\) des Intervalles \(g\leqq|f(z_2)|<g+\delta_2\). Gilt das Gleichheitszeichen, so ist der Beweis des Satzes beendet. Ist dagegen \(g<|f(z_2)|\), so setze man:
\[\frac{1}{2}[|f(z_2)|-g]=\delta_3.\] \NFolio{FR1}{91}Dann gilt \(0<\delta_3<\frac{1}{2}\delta_2<\left(\frac{1}{2}\right)^{3}\), und man kann das Schlußverfahren in der bisherigen Art fortsetzen. Entweder kommt der Beweis durch Zutreffen des Gleichheitszeichens in:
\[g\leqq|f(z_{\nu})|<g+\delta_{\nu}\]
zum Abschluß, oder wir erhalten eine unendliche Reihe \(|f(z_1)|\), \(|f(z_2)|\), \(|f(z_3)|\), \(\cdots\) von Werten im Bereiche \(\mathbf{B}\), die gegen die Grenze \(g\) monoton abnehmen. Es gilt nämlich bei der Bedeutung von \(\delta_{\nu}\):
\[|f(z_{\nu})|<g+\frac{1}{2}[|f(z_{\nu-1})|-g]=\frac{1}{2}[g+|f(z_{\nu-1})|]<|f(z_{\nu-1})|,\]
und übrigens ist \(\lim\delta_{\nu}=0\). Die dem Bereiche \(\mathbf{B}\) angehörenden Werte \(z_1\), \(z_2\), \(z_3\), \(\cdots\) sind hiernach durchweg verschieden. Nach den Überlegungen von \Go{or-1.3-s2}{§ 2} können wir aus der Reihe \(z_1\), \(z_2\), \(z_3\), \(\cdots\) durch Ausstreichen gewisser Glieder eine neue Reihe \(z_1'\), \(z_2'\), \(z_3'\), \(\cdots\) mit einer Grenze \(z=\lim z_{\nu}'\) herstellen, die dem Bereiche \(\mathbf{B}\) angehört. Dann gilt auch \(\lim|f(z_{\nu}')|=g\). Nach dem vorletzten Satze von \Go{or-1.3-s2}{§ 2} (\Go{or-f-FR1-88}{S. 88}) haben auch die Funktionswerte \(f(z_1')\), \(f(z_2')\), \(f(z_3')\), \(\cdots\) eine Grenze, die gleich dem Funktionswerte \(f(z)\) für \(z=\lim z_{\nu}'\) ist. Die absoluten Beträge \(|f(z_{\nu}')|\) nähern sich demnach der Grenze \(|f(z)|\); und da die Grenze andererseits gleich \(g\) ist, so ist \(|f(z)|=g\), womit der Satz bewiesen ist.

Hiernach ist die untere Grenze \(g\) der kleinste Wert, den der absolute Betrag \(|f(z)|\) im Bereiche \(\mathbf{B}\) annimmt. Der Betrag \(|f(z)|\) hat demnach im Bereiche \(\mathbf{B}\) ein Minimum \(g\), das mindestens an einer, vielleicht auch an mehreren Stellen \(z\) von \(\mathbf{B}\) auftritt. Da die am Rande von \(\mathbf{B}\) auftretenden Werte \(|f(z)|\) zufolge \Go{or-eq-276-9}{(9)}, \Go{or-1.3-s2}{§ 2} (\Go{or-f-FR1-88}{S. 88}), durchweg größer sind als \(|f(0)|\), so gilt der Satz: \emph{Eine Stelle \(z\), an der der Betrag \(|f(z)|\) sein Minimum erreicht, liegt notwendig im Innern von \(\mathbf{B}\).}

Es sei jetzt \(z_0\) irgend ein endlicher Wert, für den \(f(z_0)\neq 0\) ist. Wir lassen die Möglichkeit zu, daß von den Ableitungen \(f'(z)\), \(f''(z)\), \(\cdots\) einige für \(z_0\) verschwinden. Es sei \(f^{(\nu)}(z)\) die erste für \(z_0\) nicht verschwindende Ableitung; spätestens ist \(f^{(n)}(z_0)=n!\,a_0\neq 0\). Die Taylorsche Formel \Go{or-eq-98-4}{(4)}, \Go{or-f-FR1-28}{S. 28}, liefert:
\[\EqKey{or-eq-283-1}\left\{\begin{aligned} & f(z)=f(z_0)+f^{(\nu)}(z_0)\frac{(z-z_0)^{\nu}}{\nu!}\left(1+\frac{f^{(\nu+1)}(z_0)}{f^{(\nu)}(z_0)}\frac{z-z_0}{\nu+1}+\frac{f^{(\nu+2)}(z_0)}{f^{(\nu)}(z_0)}\right. \\ & \left.\cdot\frac{(z-z_0)^{2}}{(\nu+1)(\nu+2)}+\cdots+\frac{f^{(n)}(z_0)}{f^{(\nu)}(z_0)}\frac{(z-z_0)^{n-\nu}}{(\nu+1)(\nu+2)\cdots n}\right). \end{aligned}\right.\tag{1}\]
Es sei nun \(M'\) eine reelle, in Übereinstimmung mit:
\[\left|\frac{\nu!f^{(\nu+k)}(z_0)}{(\nu+k)!f^{(\nu)}(z_0)}\right|<M',\quad k=1, 2, 3, \cdots, (n-\nu)\]
gewählte Zahl, und für \(z\) seien die Bedingungen vorgeschrieben:
\[\EqKey{or-eq-283-2}|z-z_0|<1,\quad |z-z_0|<\frac{1}{2(n-\nu)M'}.\tag{2}\] \NFolio{FR1}{92}Dann ist der absolute Betrag des in \Go{or-eq-283-1}{(1)} rechts auftretenden Ausdrucks:
\[F=\frac{f^{(\nu+1)}(z_0)}{f^{(\nu)}(z_0)}\frac{z-z_0}{\nu+1}+\cdots+\frac{f^{(n)}(z_0)}{f^{(\nu)}(z_0)}\frac{(z-z_0)^{n-\nu}}{(\nu+1)(\nu+2)\cdots n}\]
kleiner als \(\frac{1}{2}\). Also gilt für den absoluten Betrag \(r_0\) und die Amplitude \(\vartheta_0\) des in \Go{or-eq-283-1}{(1)} rechts auftretenden Klammerausdrucks \((1+F)\):
\[\EqKey{or-eq-283-3}\frac{1}{2}<r_0<\frac{3}{2},\quad -\frac{\pi}{6}<\vartheta_0<+\frac{\pi}{6}.\tag{3}\]

Die Gleichung \Go{or-eq-283-1}{(1)} können wir jetzt in die Gestalt setzen:
\[\EqKey{or-eq-284-4}f(z)=f(z_0)+r_0e^{i\vartheta_0}\frac{f^{(\nu)}(z_0)}{\nu!}(z-z_0)^{\nu}\tag{4}\]
und ergänzen die Vorschriften \Go{or-eq-283-2}{(2)} für \(z\) noch durch die weitere Bestimmung:
\[|z-z_0|<\frac{2}{3}\nu!\frac{|f(z_0)|}{|f^{(\nu)}(z_0)|}.\tag{5}\]
Dann ist der absolute Wert des zweiten in \Go{or-eq-284-4}{(4)} rechts stehenden Summanden sicher kleiner als der absolute Wert \(|f(z_0)|\) des ersten Summanden. Sind ferner \(\vartheta\) und \(\eta\) die Amplituden von \(f(z_0)\) und \(f^{(\nu)}(z_0)\), so wählen wir die Amplitude von \((z-z_0)\) gleich \(\frac{\vartheta-\eta+\pi}{\nu}\). Die Amplitude des zweiten Summanden in \Go{or-eq-284-4}{(4)} rechts weicht dann von \((\vartheta+\pi)\) um weniger als \(\frac{1}{6}\pi\) ab; denn sie ist gleich \((\pi+\vartheta+\vartheta_0)\), und für \(\vartheta_0\) gilt die zweite Ungleichung \Go{or-eq-283-3}{(3)}. Man veranschauliche sich daraufhin die Addition der beiden komplexen Zahlen in \Go{or-eq-284-4}{(4)} rechts durch die Addition ihrer Vektoren und erkennt sofort, daß \(|f(z)|<|f(z_0)|\) zutrifft. Es gilt hiernach der Satz: \emph{Verschwindet in dem beliebig gewählten Punkte \(z_0\) die Funktion \(f(z)\) nicht, so ist in jedem um \(z_0\) gelegten Kreise mit nicht verschwindendem Radius eine Stelle \(z\) nachweisbar, in der \(|f(z)|<|f(z_0)|\) ist.} Man wolle nur noch beachten, daß eine von \(0\) verschiedene untere Schranke für \(|z-z_0|\) nicht vorgeschrieben wurde, und daß andererseits für \(|z-z_0|>0\) stets auch der absolute Betrag des zweiten Gliedes in \Go{or-eq-284-4}{(4)} rechts \(>0\) ist.

Der Beweis des Hauptsatzes der Algebra ist nun unmittelbar einleuchtend. Es gibt im Innern von \(\mathbf{B}\) mindestens eine Stelle \(z_0\), an der \(|f(z)|\) den Minimalwert \(|f(z_0)|=g\) erreicht. Wäre \(g>0\), so würde sich in jeder Nähe von \(z_0\), also auch in \(\mathbf{B}\), eine Stelle \(z\) nachweisen lassen, in der \(|f(z)|<|f(z_0)|\) also \(<g\) wäre, so daß \(g\) nicht das Minimum von \(|f(z)|\) in \(\mathbf{B}\) wäre. Also ist \(g=0\), womit der Hauptsatz bewiesen ist. Damit sind dann auch alle weiteren in \Go{or-1.3-s1}{§ 1} (\Go{or-f-FR1-84}{S. 84} ff.) an den Hauptsatz angeschlossenen Ausführungen sichergestellt.

\Head{\SecKey{1.3-s4}\HeadMark{1.3-h286}{§ 4. Stetigkeit der Wurzeln einer Gleichung}§ 4. Stetigkeit der Wurzeln einer Gleichung.}
Die Gleichung \(n^{\text{ten}}\) Grades werde bei der nächsten Betrachtung in der Gestalt:
\[\EqKey{or-eq-287-1}f(z)=z^{n}+a_1z^{n-1}+a_2z^{n-2}+\cdots+a_n=0,\tag{1}\]
d. h. mit dem höchsten Koeffizienten \(a_0=1\) angenommen. Ändern wir die Koeffizienten \(a_1\), \(a_2\), \(\cdots\), \(a_n\), so können die Wurzeln der Gleichung \NFolio{FR1}{93}nicht unverändert bleiben. Es soll gezeigt werden, daß sich die \(n\) Wurzeln der Gleichung \Go{or-eq-287-1}{(1)} bei „stetiger“ Änderung der Koeffizienten gleichfalls „stetig“ ändern. Diese Aussage ist zunächst zu präzisieren.

Zu diesem Zwecke führen wir die Linearfaktorenzerlegung von \(f(z)\) ein:
\[\EqKey{or-eq-288-2}f(z)=(z-\alpha_1)^{\nu_1}(z-\alpha_2)^{\nu_2}\cdots(z-\alpha_m)^{\nu_m},\tag{2}\]
wobei die \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_m\) verschieden sein sollen und natürlich:
\[\EqKey{or-eq-288-3}\nu_1+\nu_2+\cdots+\nu_m=n\tag{3}\]
gilt. In der \(z\)-Ebene markieren wir die \(m\) Punkte \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_m\). Unter den \(\frac{1}{2}m(m-1)\) Entfernungen dieser Punkte sei \(e\) die kleinste und \(E\) die größte. Um die \(m\) Punkte \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_m\) beschreibe man Kreise \(K_1\), \(K_2\), \(\cdots\), \(K_m\) mit Radien \(\varrho_1\), \(\varrho_2\), \(\cdots\), \(\varrho_m\), die jedenfalls \(<\frac{1}{2}e\) und \(<1\) sein sollen, im übrigen zwar von \(0\) verschieden, aber beliebig klein wählbar sein dürfen (s. \Go{or-fig-FR1_093.1}{Fig. 1}). Die Kreisflächen, unter Einschluß der Peripherien, bilden Bereiche der \(z\)-Ebene, die wir \(\mathbf{K}_1\), \(\mathbf{K}_2\), \(\cdots\), \(\mathbf{K}_m\) nennen. Diese Bereiche kollidieren wegen \(\varrho<\frac{1}{2}e\) nicht miteinander. Die Koeffizienten \(a_1\), \(a_2\), \(\cdots\), \(a_n\) mögen um die Zahlen \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_n\) geändert werden, so daß die abgeänderte Funktion:
\[g(z)=z^{n}+(a_1+\varepsilon_1)z^{n-1}+(a_2+\varepsilon_2)z^{n-2}+\cdots+(a_n+\varepsilon_n)\tag{4}\]
ist. Man bediene sich der Bezeichnung:
\[\EqKey{or-eq-288-5}g(z)=f(z)+\varphi(z),\quad \varphi(z)=\varepsilon_1z^{n-1}+\varepsilon_2z^{n-2}+\cdots+\varepsilon_n.\tag{5}\]

\Figs{\OneFig{FR1_093.1}{1}}
Für die Beträge \(|\varepsilon_1|\), \(|\varepsilon_2|\), \(\cdots\), \(|\varepsilon_n|\) schreiben wir von vornherein die obere Schranke \(1\) vor. Dann läßt sich nach der Überlegung von \Go{or-1.3-s2}{§ 2} (\Go{or-f-FR1-86}{S. 86} ff.) ein Kreis \(K\) mit ausreichend großem Radius \(R\) um den Nullpunkt der \(z\)-Ebene zeichnen, innerhalb dessen, wie auch im übrigen die \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_n\) gewählt sein mögen, sicher alle Wurzeln von \(g(z)=0\), also auch alle \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_m\) liegen. Wir wählen \(R\) jedenfalls \(>1\) und so groß, daß auch alle Bereiche \(\mathbf{K}_1\), \(\mathbf{K}_2\), \(\cdots\), \(\mathbf{K}_m\) innerhalb \(K\) liegen. Der von \(K\) umgrenzte Bereich, unter Einschluß der Peripherie, heiße \(\mathbf{B}\); schneiden wir aus \(\mathbf{B}\) die Innenflächen der Kreise \(K_1\), \(K_2\), \(\cdots\), \(K_m\) aus, so heiße der Restbereich \(\mathbf{B}'\).

Der Satz über die Stetigkeit der Wurzeln ist dann so auszusprechen: \emph{Wie klein auch die von \(0\) verschiedenen Radien \(\varrho_1\), \(\varrho_2\), \(\cdots\), \(\varrho_m\) gewählt sein mögen, man kann nach getroffener Auswahl der \(\varrho\) eine von \(0\) verschiedene reelle positive Zahl \(\varepsilon\) angeben, so daß, falls \(|\varepsilon_1|<\varepsilon\), \(|\varepsilon_2|<\varepsilon\), \(\cdots\), \(|\varepsilon_n|<\varepsilon\) gilt, sich innerhalb \(\mathbf{K}_1\) noch \(\nu_1\), innerhalb \(\mathbf{K}_2\) noch \(\nu_2\), \(\cdots\), innerhalb \(\mathbf{K}_m\) noch \(\nu_m\) Wurzeln der Gleichung \(g(z)=0\) finden.} Die \(\nu_i\) bei \(\alpha_i\) \NFolio{FR1}{94}zusammenfallenden Wurzeln von \(f(z)\) sind also bei ausreichend kleinen \(|\varepsilon_1|\), \(|\varepsilon_2|\), \(\cdots\), \(|\varepsilon_n|\) für \(g(z)\) zu \(\nu_i\) noch in \(\mathbf{K}_i\) befindlichen Wurzeln geworden.

Zum Beweise beachte man zunächst, daß für jeden Punkt \(z\) von \(\mathbf{B}'\) die Ungleichungen \(|z-\alpha_1|\geqq\varrho_1\), \(|z-\alpha_2|\geqq\varrho_2\), \(\cdots\), \(|z-\alpha_m|\geqq\varrho_m\) gelten und also zufolge \Go{or-eq-288-2}{(2)} die weitere Ungleichung:
\[\EqKey{or-eq-292-6}|f(z)|\geqq\varrho_1^{\nu_1}\varrho_2^{\nu_2}\cdots\varrho_m^{\nu_m}\tag{6}\]
zutrifft. Andererseits folgt aus der zweiten Gleichung \Go{or-eq-288-5}{(5)} wegen \(R>1\) für jeden Punkt \(z\) von \(\mathbf{B}\):
\[\EqKey{or-eq-292-7}|\varphi(z)|<\varepsilon nR^{n-1},\tag{7}\]
falls die Beträge \(|\varepsilon_1|\), \(|\varepsilon_2|\), \(\cdots\), \(|\varepsilon_n|\) sämtlich \(<\varepsilon\) sind, unter \(\varepsilon\) zunächst irgend eine reelle positive Zahl verstanden. Wählen wir also \(\varepsilon\) insbesondere aus dem Intervalle:
\[\EqKey{or-eq-292-8}0<\varepsilon<\frac{\varrho_1^{\nu_1}\cdot\varrho_2^{\nu_2}\cdots\varrho_m^{\nu_m}}{nR^{n-1}},\tag{8}\]
so gilt für jeden Punkt \(z\) von \(\mathbf{B}\) und also auch von \(\mathbf{B}'\):
\[\EqKey{or-eq-292-9}|\varphi(z)|<\varrho_1^{\nu_1}\cdot\varrho_2^{\nu_2}\cdots\varrho_m^{\nu_m}.\tag{9}\]
Es kann demnach keine Wurzel von \(g(z)\) im Bereiche \(\mathbf{B}'\) liegen, da für eine solche Wurzel \(f(z)=-\varphi(z)\), also \(|f(z)|=|\varphi(z)|\) wäre, was nach \Go{or-eq-292-6}{(6)} und \Go{or-eq-292-9}{(9)} nicht möglich ist. Da sich auch keine Wurzel von \(g(z)\) außerhalb \(\mathbf{B}\) findet, so liegen alle \(n\) Wurzeln der abgeänderten Gleichung \(g(z)=0\) innerhalb der Bereiche \(\mathbf{K}_1\), \(\mathbf{K}_2\), \(\cdots\), \(\mathbf{K}_m\).

Ist \(m=1\), so ist hiermit unser Satz bereits bewiesen. Für \(m>1\) ist noch zu zeigen, daß sich in \(\mathbf{K}_1\) genau \(\nu_1\) Wurzeln der Gleichung \(g(z)=0\) finden, in \(\mathbf{K}_2\) genau \(\nu_2\) usw. Es sei \(\alpha\) irgend eine der \(m\) Wurzeln \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_m\) und \(\nu\) ihre Vielfachheit. Wir schreiben dann:
\[\EqKey{or-eq-293-10}f(z)=(z-\alpha)^{\nu}\cdot f_1(z),\tag{10}\]
wo \(f_1(z)\) das Produkt der übrigen in \Go{or-eq-288-2}{(2)} rechts auftretenden Faktoren \((z-\alpha')^{\nu'}\) ist. Beschränken wir \(z\) jetzt auf das Innere und den Rand des um \(\alpha\) gelegten kreisförmigen Bereiches \(\mathbf{K}\) vom Radius \(\varrho\), so gilt für jede von \(\alpha\) verschiedene Wurzel \(\alpha'\) die Ungleichung \(|z-\alpha'|>\frac{1}{2}e\), woraus sich für \(f_1(z)\) weiter ergibt:
\[|f_1(z)|>\left(\frac{1}{2}e\right)^{n-\nu}.\tag{11}\]

Es mögen nun dem Bereiche \(\mathbf{K}\) die verschiedenen Wurzeln \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_l\) von \(g(z)=0\) angehören, deren Vielfachheiten \(\mu_1\), \(\mu_2\), \(\cdots\), \(\mu_l\) sind. Wir schreiben dann:
\[g(z)=(z-\beta_1)^{\mu_1}(z-\beta_2)^{\mu_2}\cdots(z-\beta_l)^{\mu_l}\cdot g_1(z),\tag{12}\]
wo \(g_1(z)\) eine ganze Funktion ist, deren Grad eine der Zahlen \(0\), \(1\), \(2\), \(\cdots\), \(n\) ist. Liegt der Grad \(0\) vor, so ist \(g_1(z)\) mit \(1\) identisch; andernfalls liegen \NFolio{FR1}{95}alle Wurzeln von \(g_1(z)\) in den von \(\mathbf{K}\) verschiedenen \((m-1)\) Kreisen \(\mathbf{K}'\). Für einen Punkt \(z\) von \(\mathbf{K}\) gilt nun, falls \(\beta\) irgend eine der Wurzeln \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_l\) ist, \(|z-\beta|<2\varrho\). Um für eine etwaige Wurzel \(\gamma\) von \(g_1(z)\) den Betrag \(|z-\gamma|\) abzuschätzen, ziehen wir die größte Entfernung \(E\) zweier der Punkte \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_m\) heran. Da die \(\varrho\) alle \(<\frac{1}{2}e\) sind, so ist für jeden Punkt \(z\) von \(\mathbf{K}\) sicher \(|z-\gamma|<1+e+E\). Also gilt, da \(g_1(z)\) höchstens vom \(n^{\text{ten}}\) Grade ist:
\[|g_1(z)|<(1+e+E)^{n},\tag{13}\]
eine Ungleichung, die auch dann richtig ist, wenn \(g_1(z)\) den Grad \(0\) hat.

Nun folgt aus \Go{or-eq-288-5}{(5)}:
\[f(z)=g(z)-\varphi(z),\quad |f(z)|\leqq|g(z)|+|\varphi(z)|.\]
Nehmen wir demnach insbesondere \(z\) auf dem Rande von \(\mathbf{K}\), so folgt aus den Angaben \Go{or-eq-293-10}{(10)} ff.:
\[\EqKey{or-eq-295-14}\varrho^{\nu}\left(\frac{1}{2}e\right)^{n-\nu}<(2\varrho)^{\mu_1+\mu_2+\cdots+\mu_l}\cdot(1+e+E)^{n}+|\varphi(z)|.\tag{14}\]
Wir entnehmen nun die reelle Zahl \(\varepsilon\) irgendwie dem Intervalle:
\[0<\varepsilon<\frac{\varrho^{\nu}}{2nR^{n-1}}\left(\frac{1}{2}e\right)^{n-\nu}.\]
Dann gilt zufolge \Go{or-eq-292-7}{(7)} in \(\mathbf{B}\):
\[|\varphi(z)|<\varepsilon nR^{n-1}<\frac{1}{2}\varrho^{\nu}\left(\frac{1}{2}e\right)^{n-\nu},\]
und also folgt aus \Go{or-eq-295-14}{(14)}:
\[\frac{1}{2}\varrho^{\nu}\left(\frac{1}{2}e\right)^{n-\nu}<2^{\mu_1+\mu_2+\cdots+\mu_l}\varrho^{\mu_1+\mu_2+\cdots+\mu_l}(1+e+E)^{n}\]
oder, da \(\mu_1+\mu_2+\cdots+\mu_l\leqq n\) ist:
\[\frac{1}{2}\varrho^{\nu}\left(\frac{1}{2}e\right)^{n-\nu}<2^{n}\cdot\varrho^{\mu_1+\mu_2+\cdots+\mu_l}(1+e+E)^{n}.\]
Diese Ungleichung kann man auch so schreiben:
\[\varrho^{-\nu+\mu_1+\mu_2+\cdots+\mu_l}>\frac{e^{n-\nu}}{2^{2n-\nu+1}(1+e+E)^{n}}.\]
Wäre nun \(-\nu+\mu_1+\mu_2+\cdots+\mu_l\geqq 1\), so würde, da \(\varrho<1\) ist, \(\varrho\geqq\varrho^{-\nu+\mu_1+\cdots+\mu_l}\) und damit:
\[\EqKey{or-eq-295-15}\varrho>\frac{e^{n-\nu}}{2^{2n-\nu+1}(1+e+E)^{n}}\tag{15}\]
gelten. Aber hier steht rechts eine mit \(f(z)\), d. h. mit den Koeffizienten \(a_1\), \(a_2\), \(\cdots\), \(a_n\) fest „bestimmte“ positive reelle Zahl, während wir \(\varrho\) „beliebig klein“ wählen können. Die Annahme \(-\nu+\mu_1+\mu_2+\cdots+\mu_l\geqq 1\) führt also, wenn wir \(\varrho\) von vornherein kleiner als die in \Go{or-eq-295-15}{(15)} rechts stehende Zahl wählen, zu einem Widerspruch. Hiernach steht die Ungleichung:
\[\mu_1+\mu_2+\cdots+\mu_l\leqq\nu\tag{16}\] \NFolio{FR1}{96}fest. Im Bereiche \(\mathbf{K}_1\) können demnach höchstens \(\nu_1\) Wurzeln von \(g(z)\) verblieben sein, in \(\mathbf{K}_2\) höchstens \(\nu_2\) usw. Da aber, wenn wir für \(\varepsilon\) nötigenfalls auch noch die Bedingung \Go{or-eq-292-8}{(8)} vorschreiben, weder in \(\mathbf{B}'\) noch außerhalb des Kreises \(K\) Wurzeln der Gleichung \(g(z)=0\) auftreten, so müssen sich alle \(n\) Wurzeln in den \(m\) Bereichen \(\mathbf{K}_1\), \(\mathbf{K}_2\), \(\cdots\), \(\mathbf{K}_m\) finden. Wegen \Go{or-eq-288-3}{(3)} können sich also auch in \(\mathbf{K}_1\) nicht weniger als \(\nu_1\) Wurzeln finden, in \(\mathbf{K}_2\) nicht weniger als \(\nu_2\) usw. Damit aber ist unser Satz über die Stetigkeit der Wurzeln bewiesen.

\Head{\SecKey{1.3-s5}\HeadMark{1.3-h296}{§ 5. Weiteres über Änderung der Wurzeln}§ 5. Weiteres über Änderung der Wurzeln.}
Um einige weitere Angaben über Abänderung der Wurzeln bei sich ändernden Koeffizienten der Gleichung zu machen, ist ein Hilfssatz vorauszuschicken, der auch später vielfach verwendet und gelegentlich auch noch erweitert wird. Es seien \(f_1(x,\penalty300  y,\penalty300  z,\penalty300  \cdots)\), \(f_2(x,\penalty300  y,\penalty300  z,\penalty300  \cdots)\), \(\cdots\), \(f_m(x,\penalty300  y,\penalty300  z,\penalty300  \cdots)\) irgendwelche \(m\) nicht identisch verschwindende rationale ganze Funktionen von \(k\) Variablen \(x\), \(y\), \(z\), \(\cdots\). Dann gilt der Satz: \emph{Man kann für die Variablen \(x\), \(y\), \(z\), \(\ldots\) solche Werte eintragen, daß keine der Funktionen \(f_1(x,\penalty300  y,\penalty300  z,\penalty300  \cdots)\), \(\cdots\) für sie verschwindet; auch ist es möglich, dabei noch die Zusatzbestimmung zu treffen, daß die \(x\), \(y\), \(z\), \(\cdots\) rationale ganze Zahlen sind, oder auch daß die absoluten Beträge \(|x|\), \(|y|\), \(|z|\), \(\cdots\) sämtlich kleiner sein sollen als eine beliebig klein gewählte reelle positive Zahl \(\delta\); auch können wir im letzten Falle die \(x\), \(y\), \(z\), \(\cdots\) noch als rationale Brüche wählen.}

Der Beweis dieses Satzes wird durch den Schluß der vollständigen Induktion geführt. Der Satz ist zunächst im Falle \(k=1\) einleuchtend. Für die \(m\) Funktionen \(f_1(x)\), \(f_2(x)\), \(\cdots\), \(f_m(x)\), von denen keine identisch verschwindet, gibt es überhaupt nur endlich viele Werte \(x\), für die mindestens eine der Funktionen verschwindet. Schließen wir diese Werte aus, so können wir \(x\) noch auf unendlich viele Arten wählen, und zwar auch als rationale ganze Zahl oder als rationale Zahl des Intervalles \(0<x<\delta\) oder als Zahl mit einem Betrage \(|x|\) dieses Intervalles. Wir nehmen nun an, der Satz gelte auch noch für Funktionen von \((k-1)\) Variablen und beliebige Anzahl \(m\) und wollen dann zeigen, daß er auch noch für \(k\) Variable gilt. Die \(k^{\text{te}}\) Variable heiße \(t\). Wir ordnen unsere \(m\) Funktionen nach abfallenden Potenzen von \(t\):
\[\EqKey{or-eq-298-1}f_i(x, y, z, \cdots)=A_0^{(i)}t^{n_i}+A_1^{(i)}t^{n_i-1}+\cdots+A_{n_i}^{(i)},\quad i=1, 2, \cdots, m.\tag{1}\]
Die Koeffizienten \(A\) sind dann rationale ganze Funktionen der \((k-1)\) Variablen \(x\), \(y\), \(\cdots\); und zwar verschwinden in keiner der Funktionen \Go{or-eq-298-1}{(1)} alle Koeffizienten \(A\) identisch, da sonst die betreffende Funktion \(f_i\) selbst identisch verschwinden würde. Der Annahme nach können wir nun für die \((k-1)\) Variablen \(x\), \(y\), \(\cdots\) solche Zahlen eintragen, daß alle nicht identisch verschwindenden \(A\) von \(0\) verschiedene Werte annehmen. Auch können wir dabei den Zusatzbestimmungen betreffs der Auswahl \(x\), \(y\), \(\cdots\) genügen. Dann haben wir in \Go{or-eq-298-1}{(1)} \(m\) nicht identisch verschwindende Funktionen „einer“ Variablen \(t\). Wir kommen also auf den schon erledigten Fall \(k=1\) zurück und können \(t\) dem Satze gemäß wählen.

\NFolio{FR1}{97}Der Satz soll zunächst nur im niedersten Falle \(m=1\) Verwendung finden. Unsere Gleichung \(n^{\text{ten}}\) Grades \(f(z)=0\) habe \(\alpha\) als mehrfache Wurzel. Dann ist \(\alpha\) auch noch Wurzel der Gleichung \((n-1)^{\text{ten}}\) Grades \(f'(z)=0\) (vgl. \Go{or-f-FR1-85}{S. 85}). Die Funktion \(f(z)\) und ihre Ableitung \(f'(z)\) haben also den gemeinsamen Faktor \((z-\alpha)\). Wir setzen \(f(z)\) in der Gestalt \Go{or-eq-287-1}{(1)} \Go{or-1.3-s4}{§ 4} (\Go{or-f-FR1-92}{S. 92}) gegeben voraus, so daß wir für \(f'(z)\) die Darstellung:
\[f'(z)=nz^{n-1}+(n-1)a_1z^{n-2}+(n-2)a_2z^{n-3}+\cdots+a_{n-1}\]
haben. Rechnen wir nach \Go{or-f-FR1-13}{S. 13} ff. den größten gemeinsamen Teiler von \(f(z)\) und \(f'(z)\) aus, so muß, da \(f(z)\) und \(f'(z)\) nicht teilerfremd sind, der letzte von \(z\) freie Divisionsrest verschwinden. Umgekehrt hat, wenn dieser Rest verschwindet, \(f'(z)\) mit \(f(z)\) mindestens einen Linearfaktor gemeinsam, so daß nach \Go{or-f-FR1-86}{S. 86} die Gleichung \(f(z)=0\) mindestens eine mehrfache Wurzel hat. Jener Divisionsrest stellt sich zunächst als eine rationale Funktion der \(a_1\), \(a_2\), \(\cdots\), \(a_n\) dar mit numerischen Koeffizienten, die allein durch den Grad \(n\) bedingte rationale Zahlen sind. Wir können diese rationale Funktion als Quotienten zweier ganzer rationaler Funktionen der \(a_1\), \(a_2\), \(\cdots\), \(a_n\) ohne gemeinsamen Teiler (vgl. \Go{or-f-FR1-44}{S. 44} ff.) schreiben und nötigenfalls durch Erweiterung des Bruches mit einer rationalen ganzen Zahl erreichen, daß die numerischen Koeffizienten im Zähler und Nenner ganze Zahlen sind. Der Zähler, der mit \(D(a_1,\penalty300  a_2,\penalty300  \cdots,\penalty300  a_n)\) bezeichnet werden möge und die bald ausführlich zu untersuchende \emph{Diskriminante} der Gleichung \(f(z)=0\) oder der Funktion \(f(z)\) liefert, ist eine rationale ganze Funktion der \(a_1\), \(a_2\), \(\cdots\), \(a_n\) mit rationalen ganzzahligen Koeffizienten. Für das Auftreten einer mehrfachen Wurzel von \(f(z)=0\) ist aber das Verschwinden der Diskriminante \(D\) hinreichend und notwendig. Da es übrigens sicher Gleichungen \(n^{\text{ten}}\) Grades mit verschiedenen Wurzeln gibt, so kann \(D\) nicht identisch verschwinden.

Setzen wir den Koeffizienten \(a_1\), \(a_2\), \(\cdots\), \(a_n\) die zunächst ganz beliebigen Beträge \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_n\) hinzu, während wir die \(a_1\), \(a_2\), \(\cdots\), \(a_n\) als fest denken, so wird aus dem eben angegebenen Grunde \(D(a_1+\varepsilon_1,\penalty300  a_2+\varepsilon_2,\penalty300  \cdots,\penalty300  a_n+\varepsilon_n)\) eine nicht identisch verschwindende Funktion von \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_n\). Infolge des Hilfssatzes können wir demnach ein Zahlensystem \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_n\) auch unter der Beschränkung durch die Forderung \(0<|\varepsilon_1|<\delta\), \(\cdots\), \(0<|\varepsilon_n|<\delta\) derart wählen, daß \(D(a_1+\varepsilon_1, \cdots, a_n+\varepsilon_n)\neq 0\) ist. Wir gehen nun auf die Annahme zurück, daß \(\alpha\) eine mehrfache etwa \(\nu\)-fache Wurzel der Gleichung \(f(z)=0\) sei. Dann können wir die Entwicklungen des vorigen Paragraphen, dessen Voraussetzungen und Bezeichnungen wir im vollen Umfange beibehalten, durch folgenden Satz ergänzen: \emph{Man kann die Änderungen \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_n\) der Koeffizienten insbesondere so treffen, daß jede \(\nu\)-fache Wurzel \(\alpha\) der ursprünglichen Gleichung sich in \(\nu\) einfache, im betreffenden Bereiche \(\mathbf{K}\) gelegene Wurzeln der abgeänderten Gleichung aufgelöst hat.}

Unter den \(n\) Wurzeln der Gleichung:
\[\EqKey{or-eq-301-2}a_0'z'^{n}+a_1'z'^{n-1}+\cdots+a_{n-\nu}'z'^{\nu}=0\tag{2}\] \NFolio{FR1}{98}mit \(a_0'\neq 0\), \(a_{n-\nu}'\neq 0\) und \(\nu>0\) kommt \(z'=0\) als \(\nu\)-fache Wurzel vor. Wir bilden die Gleichung:
\[\EqKey{or-eq-301-3}a_0'z'^{n}+a_1'z'^{n-1}+\cdots+a_{n-\nu}'z'^{\nu}+a_{n-\nu+1}'z'^{\nu-1}+\cdots+a_n'=0,\tag{3}\]
die mit der Gleichung \Go{or-eq-301-2}{(2)} in den \((n-\nu+1)\) ersten Koeffizienten übereinstimmt, in den letzten \(\nu\) Gliedern aber abgeänderte Koeffizienten \(a_{n-\nu+1}'\), \(\cdots\), \(a_n'\) hat, von denen jedenfalls der letzte \(a_n'\) nicht gleich \(0\) sein soll. Nach dem Stetigkeitssatze von \Go{or-1.3-s4}{§ 4} (\Go{or-f-FR1-93}{S. 93}) hat die letzte Gleichung \(\nu\) Lösungen \(z'\), deren Beträge \(|z'|\) wegen \(a_n'\neq 0\) zwar von \(0\) verschieden, aber \(<\varrho\) sind, unter \(\varrho\) eine von \(0\) verschiedene, aber beliebig klein gewählte reelle positive Zahl verstanden, falls die Beträge \(|a_{n-\nu+1}'|\), \(\cdots\), \(|a_n'|\) alle \(<\varepsilon\) sind, wo \(\varepsilon\) eine durch \(\varrho\) bedingte reelle positive Zahl ist. Ersetzen wir die \(a_{n-\nu+1}'\), \(a_{n-\nu+2}'\), \(\cdots\), \(a_n'\) wieder durch \(0\), so gehen die \(\nu\) fraglichen Lösungen der Gleichung \Go{or-eq-301-3}{(3)} nach den Auffassungen von \Go{or-1.3-s4}{§ 4}, \Go{or-f-FR1-93}{S. 93} ff. in die \(\nu\) gleichen Wurzeln \(0\) der Gleichung \Go{or-eq-301-2}{(2)} über, die wir ja dann wieder erhalten.

Wir wollen jetzt eine Gleichung bilden, die die reziproken Werte der Wurzeln der Gleichung \Go{or-eq-301-3}{(3)} zu Wurzeln hat. Zu diesem Zwecke tragen wir in \Go{or-eq-301-3}{(3)}:
\[z'=\frac{1}{z},\quad a_0'=a_n,\quad a_1'=a_{n-1},\quad \cdots,\quad a_n'=a_0\]
ein und multiplizieren das Ergebnis mit \(z^{n}\); die gewünschte Gleichung ist dann:
\[\EqKey{or-eq-302-4}a_0z^{n}+a_1z^{n-1}+\cdots+a_{\nu-1}z^{n-\nu+1}+a_{\nu}z^{n-\nu}+\cdots+a_n=0.\tag{4}\]
Diese Gleichung hat dann \(\nu\) Wurzeln \(z\), deren Beträge \(|z|\) größer als die beliebig groß gewählte positive reelle Zahl von\Sic{20} \(\omega=\varrho^{-1}\) sind, falls \(a_0\neq 0\) und \(|a_0|\), \(|a_1|\), \(\cdots\), \(|a_{\nu-1}|\) kleiner als \(\varepsilon\) sind, unter \(\varepsilon\) eine durch \(\omega\) bedingte reelle positive Zahl verstanden. Ersetzen wir jetzt \(a_0\), \(a_1\), \(\cdots\), \(a_{\nu-1}\) durch \(0\), so entspricht es der Auffassung des Stetigkeitssatzes von \Go{or-1.3-s4}{§ 4}, \Go{or-f-FR1-93}{S. 93} ff., wenn wir sagen, \emph{daß jene \(\nu\) Wurzeln \(z\) von \Go{or-eq-302-4}{(4)}, insofern ihre reziproken Werte zu \(0\) geworden sind, selbst unendlich groß geworden sind und damit als Wurzeln der reduzierten Gleichung:}
\[a_{\nu}z^{n-\nu}+a_{\nu+1}z^{n-\nu-1}+\cdots+a_n=0\]
\emph{nicht mehr in Betracht kommen.} Daß wir bei der Herleitung dieses Satzes \(a_n=a_0'\) von \(0\) verschieden voraussetzten, bedingt keine Beschränkung seiner Gültigkeit. Sollte etwa in \Go{or-eq-302-4}{(4)}:
\[a_n=0,\quad a_{n-1}=0,\quad \cdots,\quad a_{n-\mu+1}=0,\quad a_{n-\mu}\neq 0\]
zutreffen, so hebe man aus der Gleichung den Faktor \(z^{\mu}\) fort und beziehe die Überlegung auf die so entstehende Gleichung \((n-\mu)^{\text{ten}}\) Grades. Der Satz gilt unverändert in der angegebenen Gestalt, wenn man am Schlusse wieder den Faktor \(z^{\mu}\) der Gleichung hinzufügt.

\selectlanguage{german}\frenchspacing
\UnitStart{1.4}{PART ONE, CHAPTER 4}{1.4. Symmetrische Funktionen und Elimination}
\Source{Braunschweig: Vieweg, 1924, pp.~99--123}
\PaperTitle{\NFolio{FR1}{99}Viertes Kapitel.\NL Symmetrische Funktionen und Elimination.}
\Head{\SecKey{1.4-s1}\HeadMark{1.4-h303}{§ 1. Begriff und Einteilung der symmetrischen Funktionen}§ 1. Begriff und Einteilung der symmetrischen Funktionen.}
Eine Funktion von \(n\) unbestimmten oder veränderlichen Größen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) heißt eine „\emph{symmetrische Funktion}“ der \(\alpha\), falls sie bei jeder Permutation der \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) sich selbst gleich, d. h. mit sich selbst identisch bleibt\Fn{Vgl. \Go{or-f-FR1-5}{S. 5} über den Begriff der „Gleichheit“ ganzer Funktionen.}. Da nach \Go{or-f-FR1-49}{S. 49} jede Permutation der \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) durch eine Anzahl nacheinander auszuübender „Transpositionen“ erzeugt werden kann, so ist eine Funktion der \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) symmetrisch, falls sie sich selbst gleich bleibt bei jedem Austausch zweier unter den Größen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\).

Wir betrachten zunächst ganze rationale symmetrische Funktionen:
\[\EqKey{or-eq-305-1}f(\alpha_1, \alpha_2, \cdots, \alpha_n)=\sum_{\nu_1,\nu_2,\cdots}A_{\nu_1,\nu_2,\cdots\nu_n}\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n}.\tag{1}\]
Das im einzelnen Gliede dieser Summe auftretende Produkt \(\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n}\) geht durch die \(n!\) Permutationen in ebenso viele Produkte \(\alpha_{i_1}^{\nu_1}\alpha_{i_2}^{\nu_2}\cdots\alpha_{i_n}^{\nu_n}\) über. Man kann das einzelne dieser Produkte auch wieder nach wachsenden unteren Indizes der \(\alpha\) in:
\[\EqKey{or-eq-305-2}\alpha_1^{\nu_{k_1}}\alpha_2^{\nu_{k_2}}\cdots\alpha_n^{\nu_{k_n}}\tag{2}\]
umordnen. Man gewinnt alle \(n!\) Produkte \Go{or-eq-305-2}{(2)}, indem man in \(\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n}\) auf die Exponenten \(\nu_1\), \(\nu_2\), \(\cdots\), \(\nu_n\) alle \(n!\) Permutationen ausübt.

Sind die Exponenten \(\nu_1\), \(\nu_2\), \(\cdots\), \(\nu_n\) durchweg verschieden, so sind keine zwei der \(n!\) Zahlensysteme \(\nu_{k_1}\), \(\nu_{k_2}\), \(\cdots\), \(\nu_{k_n}\) bei Beachtung der Anordnung identisch, also auch keine zwei der \(n!\) Produkte \Go{or-eq-305-2}{(2)} gleich. Dagegen reduziert sich die Anzahl der verschiedenen Produkte \Go{or-eq-305-2}{(2)}, falls die \(\nu_1\), \(\nu_2\), \(\cdots\), \(\nu_n\) nicht durchweg verschieden sind. Falls \(\nu_1=\nu_2=\cdots=\nu_n\) sein sollte, werden sogar alle \(n!\) Produkte \Go{or-eq-305-2}{(2)} einander gleich.

Es mögen nun bei einem vorgelegten Exponentensystem \(\nu_1\), \(\nu_2\), \(\cdots\), \(\nu_n\) im ganzen \(m\) verschiedene Produkte \Go{or-eq-305-2}{(2)} auftreten, die wir, jedes nur einmal, aufgeschrieben denken. Üben wir jetzt irgend eine Permutation der \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) aus, so wird jedes der \(m\) Produkte, nach der nötigen Umordnung der Faktoren, wieder in eines unter ihnen übergehen. Dabei können keine zwei verschiedene Produkte in ein und dasselbe übergehen, da sonst die entgegengesetzte Permutation ein Produkt in zwei verschiedene überführen würde. Also erfahren die \(m\) Produkte gegenüber jeder Permutation der \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) selbst eine Permutation, und ihre Summe, die wir durch \(S(\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n})\) bezeichnen, ist eine symmetrische Funktion. Wir wollen diese symmetrische Funktion kurz als eine „\emph{\(S\)-Funktion}“ bezeichnen.

\NFolio{FR1}{100}Gehen wir auf die symmetrische Funktion \Go{or-eq-305-1}{(1)} zurück, so enthält sie mit dem einzelnen Gliede \(A_{\nu_1,\nu_2,\cdots,\nu_n}\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n}\) immer alle \(m\) Glieder, mit dem gleichen Koeffizienten \(A\) versehen, die nach der vorstehenden Überlegung durch die \(n!\) Permutationen aus ihm hervorgehen. Wir können das Aggregat dieser Glieder in der Gestalt \(A_{\nu_1,\nu_2,\cdots,\nu_n}S(\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n})\) zusammenfassen und gelangen zu folgendem Satze: \emph{Jede rationale ganze symmetrische Funktion \Go{or-eq-305-1}{(1)} ist ein Aggregat von \(S\)-Funktionen, jede noch mit einem konstanten Faktor \(A\) versehen:}
\[\EqKey{or-eq-308-3}f(\alpha_1, \alpha_2, \cdots, \alpha_n)=\sum_{\nu_1,\nu_2,\cdots}A_{\nu_1,\nu_2,\cdots,\nu_n}S(\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n}),\tag{3}\]
\emph{und umgekehrt ist jede solche Summe eine symmetrische Funktion.}

Bei der folgenden Überlegung halten wir an der einmal gewählten Anordnung der Variablen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) fest. Im Ausdruck jeder \(S\)-Funktion kommt ein und nur ein Glied vor, dessen Exponenten die Bedingung \(\nu_1\geqq\nu_2\geqq\nu_3\geqq\cdots\geqq\nu_n\) erfüllen. Dieses Glied möge zum „Anfangsgliede“ im Ausdruck der \(S\)-Funktion gewählt werden und soll für gewöhnlich im Symbol \(S(\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n})\) der Funktion in die Klammer aufgenommen werden\Fn{Zwei Funktionen \(S(\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n})\) und \(S(\alpha_1^{\nu_{k_1}}\alpha_2^{\nu_{k_2}}\cdots\alpha_n^{\nu_{k_n}})\), wo \(\nu_{k_1}\), \(\nu_{k_2}\), \(\cdots\), \(\nu_{k_n}\) durch Permutation aus \(\nu_1\), \(\nu_2\), \(\cdots\), \(\nu_n\) hervorgeht, sind natürlich gleich.}. Die \(S\)-Funktion ist durch ihr Anfangsglied eindeutig bestimmt. Eine sachgemäße Anordnung aller \(S\)-Funktionen verabreden wir in folgender Art: Sind \(S(\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n})\) und \(S(\alpha_1^{\mu_1}\alpha_2^{\mu_2}\cdots\alpha_n^{\mu_n})\) zwei verschiedene \(S\)-Funktionen, so sind die Differenzen \(\mu_1-\nu_1\), \(\mu_2-\nu_2\), \(\cdots\), \(\mu_n-\nu_n\) nicht alle gleich \(0\). Wir sagen, die zweite \(S\)-Funktion habe „\emph{höhere Ordnung}“ oder „\emph{niedrigere Ordnung}“ als die erste, je nachdem die erste nicht verschwindende Differenz \((\mu_k-\nu_k)\) positiv oder negativ ist. Als Symbol für die Ordnung der \(S\)-Funktion kann man einfach die Zusammenstellung der Exponenten \((\nu_1,\penalty300  \nu_2,\penalty300  \cdots,\penalty300  \nu_n)\) benutzen.

Die Ordnung \((0,\penalty300  0,\penalty300  \cdots,\penalty300  0)\) liefert die mit \(1\) identische \(S\)-Funktion, die man, wenn man will, als die \(S\)-Funktion nullter Ordnung mit zählen mag. Grundlegende Bedeutung haben dann aber die \(S\)-Funktionen der folgenden \(n\) ersten Ordnungen \((1,\penalty300  0,\penalty300  0,\penalty300  \cdots,\penalty300  0)\), \((1,\penalty300  1,\penalty300  0,\penalty300  \cdots,\penalty300  0)\), \(\cdots\), \((1,\penalty300  1,\penalty300  \cdots,\penalty300  1,\penalty300  0)\), \((1,\penalty300  1,\penalty300  \cdots,\penalty300  1)\), die durch die besonderen Bezeichnungen \(s_1\), \(s_2\), \(\cdots\), \(s_n\) ausgezeichnet seien und explizite gegeben sind durch:
\[\EqKey{or-eq-310-4}\left\{\begin{aligned} & s_1=S(\alpha_1)=\alpha_1+\alpha_2+\cdots+\alpha_n, \\ & s_2=S(\alpha_1\alpha_2)=\alpha_1\alpha_2+\alpha_1\alpha_3+\cdots+\alpha_1\alpha_n+\alpha_2\alpha_3+\alpha_2\alpha_4+\cdots+\alpha_{n-1}\alpha_n, \\ & \hdotsfor{1} \\ & s_n=S(\alpha_1\alpha_2\cdots\alpha_n)=\alpha_1\alpha_2\cdots\alpha_n. \end{aligned}\right.\tag{4}\]
Diese \(n\) Funktionen werden die „\emph{symmetrischen Grundfunktionen}“ genannt. Die \(k^{\text{te}}\) symmetrische Grundfunktion \(s_k\) ist also die Summe der \(\binom{n}{k}\) Produkte der \(\alpha\) zu je \(k\) verschiedenen Faktoren\Fn{Vgl. die Note \Go{or-f-FR1-59}{S. 59}.}. Die \((n+1)^{\text{te}}\) und die \NFolio{FR1}{101}weiter folgenden Ordnungen werden durch \((2,\penalty300  0,\penalty300  0,\penalty300  \cdots,\penalty300  0)\), \((2,\penalty300  1,\penalty300  0,\penalty300  \cdots,\penalty300  0)\), \(\cdots\) geliefert.

Eine Einteilung aller ganzen symmetrischen Funktionen in Ordnungen können wir in folgender Art durchführen: \emph{Irgend eine rationale ganze symmetrische Funktion \(f(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_n)\) gehöre der Ordnung \(l\) an, wenn in ihrem Ausdruck \Go{or-eq-308-3}{(3)} die \(S\)-Funktion \(l^{\text{ter}}\) Ordnung mit einem von \(0\) verschiedenen Koeffizienten auftritt, aber keine \(S\)-Funktion höherer Ordnung.} Es ist also \(f(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_n)\) einfach eine lineare Funktion der \(S\)-Funktion\Sic{21} bis zur \(l^{\text{ten}}\) Ordnung.

\Head{\SecKey{1.4-s2}\HeadMark{1.4-h312}{§ 2. Potenzsummen und Grundfunktionen}§ 2. Potenzsummen und Grundfunktionen.}
Die zu den Ordnungen \((1,\penalty300  0,\penalty300  0,\penalty300  \cdots,\penalty300  0)\), \((2,\penalty300  0,\penalty300  0,\penalty300  \cdots,\penalty300  0)\), \((3,\penalty300  0,\penalty300  0,\penalty300  \cdots,\penalty300  0)\), \(\cdots\) gehörenden \(S\)-Funktionen heißen die „\emph{Potenzsummen}“ der \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) und sollen durch \(p_1\), \(p_2\), \(p_3\), \(\cdots\) bezeichnet werden:
\[\EqKey{or-eq-313-1}p_k=\alpha_1^{k}+\alpha_2^{k}+\cdots+\alpha_n^{k},\quad k=1, 2, 3, \cdots.\tag{1}\]
Erklären wir im Anschluß hieran auch eine Potenzsumme \(p_0\), so ist \(p_0\) konstant \(=n\). Weiter unten dehnen wir die Erklärung \Go{or-eq-313-1}{(1)} auch auf die negativen Zahlen \(k=-1\), \(-2\), \(\cdots\) aus.

Die Potenzsummen hängen mit den \(n\) Grundfunktionen \(s_k\) eng zusammen. Zur Auffindung dieses Zusammenhangs bilden wir mittels einer Variablen \(x\) das Produkt der \(n\) linearen Faktoren \(x-\alpha_1\), \(x-\alpha_2\), \(\cdots\), \(x-\alpha_n\), das wir als ganze Funktion \(n^{\text{ten}}\) Grades von \(x\) durch \(f(x)\) bezeichnen:
\[f(x)=(x-\alpha_1)(x-\alpha_2)\cdots(x-\alpha_n).\tag{2}\]
Multipliziert man rechts aus, so mag sich ergeben:
\[\EqKey{or-eq-314-3}f(x)=x^{n}+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n.\tag{3}\]
Dabei ist \((-1)^{k}a_k\) die Summe aller Produkte der \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) zu \(k\) verschiedenen Faktoren, d. h. es gilt \((-1)^{k}a_k=s_k\) und damit der Satz: \emph{Die mit wechselnden Zeichen genommenen Koeffizienten \(-a_1\), \(a_2\), \(-a_3\), \(\cdots\) der Funktion \Go{or-eq-314-3}{(3)} sind in Abhängigkeit von den Wurzeln \(\alpha_1\), \(\alpha_2\), \(\cdots\) dieser Funktion die \(n\) symmetrischen Grundfunktionen:}
\[\EqKey{or-eq-314-4}a_1=-s_1,\quad a_2=s_2,\quad a_3=-s_3,\quad \cdots,\quad a_n=(-1)^{n}s_n.\tag{4}\]
Aus dem Hauptsatze der Algebra kann man hiernach die Folgerung ziehen: \emph{Wie jedem besonderen Wertsysteme \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) ein bestimmtes System von Zahlen \(s_1\), \(s_2\), \(\cdots\), \(s_n\) entspricht, so gehört auch umgekehrt zu jedem System von Zahlen \(s_1\), \(s_2\), \(\cdots\), \(s_n\) ein Zahlensystem \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\), das abgesehen von der Reihenfolge eindeutig bestimmt ist.}

Die Beziehungen zwischen den \(n\) Grundfunktionen und den Potenzsummen \(p_1\), \(p_2\), \(\cdots\) ergeben sich aus folgender Rechnung: Nach \Go{or-eq-36-1}{(1)} ff., \Go{or-f-FR1-8}{S. 8}, liefert die Division von \(f(x)\) durch \((x-\alpha_i)\):
\[\frac{f(x)}{x-\alpha_i}=x^{n-1}+b_{i1}x^{n-2}+b_{i2}x^{n-3}+\cdots+b_{i,n-1},\tag{5}\] \NFolio{FR1}{102}wo die \(b_{ik}\) folgende Bedeutung haben:
\[\left\{\begin{aligned} & b_{i1}=\alpha_i+a_1,\quad b_{i2}=\alpha_i^{2}+a_1\alpha_i+a_2, \\ & b_{i3}=\alpha_i^{3}+a_1\alpha_i^{2}+a_2\alpha_i+a_3, \\ & \hdotsfor{1} \\ & b_{i,n-1}=\alpha_i^{n-1}+a_1\alpha_i^{n-2}+a_2\alpha_i^{n-3}+\cdots+a_{n-2}\alpha_i+a_{n-1}. \end{aligned}\right.\tag{6}\]
Hieraus ergibt sich bei Einführung der Potenzsummen:
\[\EqKey{or-eq-315-7}\sum_{i=1}^{n}\frac{f(x)}{x-\alpha_i}=nx^{n-1}+c_1x^{n-2}+c_2x^{n-3}+\cdots+c_{n-1},\tag{7}\]
wo die Koeffizienten \(c\) die Bedeutung haben:
\[\left\{\begin{aligned} & c_1=p_1+na_1, \\ & c_2=p_2+a_1p_1+na_2, \\ & c_3=p_3+a_1p_2+a_2p_1+na_3, \\ & \hdotsfor{1} \\ & c_{n-1}=p_{n-1}+a_1p_{n-2}+a_2p_{n-3}+\cdots+a_{n-2}p_1+na_{n-1}. \end{aligned}\right.\tag{8}\]
Aber die in \Go{or-eq-315-7}{(7)} links stehende Summe ist nach \Go{or-eq-103-14}{(14)}, \Go{or-f-FR1-30}{S. 30}, gleich der abgeleiteten Funktion \(f'(x)=nx^{n-1}+(n-1)a_1x^{n-2}+\cdots+a_{n-1}\). Durch Gleichsetzung der hier auftretenden Koeffizienten mit den entsprechenden in \Go{or-eq-315-7}{(7)} rechts folgt:
\[\EqKey{or-eq-315-9}\left\{\begin{aligned} & p_1+a_1=0, \\ & p_2+a_1p_1+2a_2=0, \\ & p_3+a_1p_2+a_2p_1+3a_3=0, \\ & \hdotsfor{1} \\ & p_{n-1}+a_1p_{n-2}+a_2p_{n-3}+\cdots+a_{n-2}p_1+(n-1)a_{n-1}=0. \end{aligned}\right.\tag{9}\]
Diese Gleichungen tragen den Namen der „\emph{Newtonschen Formeln}“. Das System der Gleichungen \Go{or-eq-315-9}{(9)} ist fortsetzbar. Bildet man die Gleichung:
\[\alpha_i^{l}f(\alpha_i)=\alpha_i^{n+l}+a_1\alpha_i^{n+l-1}+a_2\alpha_i^{n+l-2}+\cdots+a_n\alpha_i^{l}=0,\quad l=0, 1, 2, \cdots\]
für \(i=1\), \(2\), \(\cdots\), \(n\), so ergibt die Addition aller \(n\) Gleichungen bei Einführung der Potenzsummen:
\[\EqKey{or-eq-315-10}\left\{\begin{aligned} & p_n+a_1p_{n-1}+a_2p_{n-2}+\cdots+a_{n-1}p_1+na_n=0, \\ & p_{n+l}+a_1p_{n+l-1}+a_2p_{n+l-2}+\cdots+a_np_l=0,\quad l=1, 2, 3, \cdots. \end{aligned}\right.\tag{10}\]

Führt man auf Grund von \Go{or-eq-314-4}{(4)} in \Go{or-eq-315-9}{(9)} und \Go{or-eq-315-10}{(10)} die \(s_k\) ein, so folgt:
\[\EqKey{or-eq-316-11}\left\{\begin{aligned} & p_1-s_1=0, \\ & p_2-s_1p_1+2s_2=0, \\ & p_3-s_1p_2+s_2p_1-3s_3=0, \\ & \hdotsfor{1} \\ & p_n-s_1p_{n-1}+s_2p_{n-2}-\cdots+(-1)^{n-1}s_{n-1}p_1+(-1)^{n}ns_n=0, \end{aligned}\right.\tag{11}\] \NFolio{FR1}{103}sowie weiter:
\[\EqKey{or-eq-316-12}\left\{\begin{aligned} & p_{n+l}-s_1p_{n+l-1}+s_2p_{n+l-2}-\cdots+(-1)^{n-1}s_{n-1}p_{l+1} \\ & \quad+(-1)^{n}s_np_l=0,\quad l=1, 2, 3, \cdots. \end{aligned}\right.\tag{12}\]
Die Auflösung der Gleichungen \Go{or-eq-316-11}{(11)} nach \(s_1\), \(2!s_2\), \(3!s_3\), \(\cdots\), \(n!s_n\) liefert:
\[\EqKey{or-xq-103-13}\left\{\begin{aligned} & s_1=p_1,\quad 2!s_2=p_1^{2}-p_2, \\ & 3!s_3=p_1^{3}-3p_1p_2+2p_3, \\ & 4!s_4=p_1^{4}-6p_1^{2}p_2+8p_1p_3+3p_2^{2}-6p_4, \\ & \hdotsfor{1} \end{aligned}\right.\tag{13}\]
Es läßt sich also \(k!s_k\) als eine rationale ganze Funktion der \(p_1\), \(p_2\), \(\cdots\), \(p_k\) mit ganzzahligen Koeffizienten darstellen\Fn{Eine solche Funktion nennen wir kurz eine „ganze ganzzahlige Funktion“.}. Da \(s_k\) homogen vom Grade \(k\) in den Variablen \(\alpha\) ist, so kommen im Ausdrucke von \(k!s_k\) in den \(p\) nur Glieder vor, die gleichfalls homogen vom Grade \(k\) in den \(\alpha\) sind. Da \(p_i\) homogen vom Grade \(i\) ist, so ist im einzelnen Gliede des Ausdruckes für \(k!s_k\) die Summe der unteren Indizes der Faktoren gleich \(k\). Diese Summe heißt das „\emph{Gewicht}“ des betreffenden Gliedes oder Produktes der \(p\). Haben alle Glieder einer ganzen Funktion der \(p\) gleiches Gewicht, so heißt die Funktion „\emph{isobar}“. Wir notieren demnach den Satz: \emph{Die mit \(k!\) multiplizierte \(k^{\text{te}}\) Grundfunktion stellt sich in den \(k\) ersten Potenzsummen \(p_1\), \(p_2\), \(\cdots\), \(p_k\) als ganze ganzzahlige isobare Funktion vom Gewichte \(k\) dar.}

Durch Auflösung der Gleichungen \Go{or-eq-316-11}{(11)} und \Go{or-eq-316-12}{(12)} nach den \(p\) ergeben sich Darstellungen der Potenzsummen in den Grundfunktionen \(s\):
\[\EqKey{or-eq-317-14}\left\{\begin{aligned} & p_1=s_1,\quad p_2=s_1^{2}-2s_2, \\ & p_3=s_1^{3}-3s_1s_2+3s_3, \\ & p_4=s_1^{4}-4s_1^{2}s_2+4s_1s_3+2s_2^{2}-4s_4, \\ & \hdotsfor{1} \end{aligned}\right.\tag{14}\]
Da in den Gleichungen \Go{or-eq-316-11}{(11)} und \Go{or-eq-316-12}{(12)} die höchste Potenzsumme immer mit dem Koeffizienten \(1\) behaftet auftritt, so gilt der Satz: \emph{Die Potenzsummen \(p_1\), \(p_2\), \(\cdots\) lassen sich als ganze ganzzahlige isobare Funktionen der \(n\) symmetrischen Grundfunktionen \(s_1\), \(s_2\), \(\cdots\), \(s_n\) darstellen.}

Die Gleichung:
\[x^{n}+\frac{a_{n-1}}{a_n}x^{n-1}+\frac{a_{n-2}}{a_n}x^{n-2}+\cdots+\frac{a_1}{a_n}x+\frac{1}{a_n}=0\]
hat die reziproken Werte der \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) zu Wurzeln. Wenden wir die Gleichungen \Go{or-eq-315-9}{(9)} und \Go{or-eq-315-10}{(10)} hierauf an, so ergeben sich für die oben erwähnten Potenzsummen \(p_{-1}\), \(p_{-2}\), \(p_{-3}\), \(\cdots\), die gebrochene symmetrische Funktionen der \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) sind, die Beziehungen:
\[\left\{\begin{aligned} & a_np_{-1}+a_{n-1}=0,\quad a_np_{-2}+a_{n-1}p_{-1}+2a_{n-2}=0, \\ & a_np_{-3}+a_{n-1}p_{-2}+a_{n-2}p_{-1}+3a_{n-3}=0,\quad \cdots. \end{aligned}\right.\tag{15}\] \NFolio{FR1}{104}Hieraus berechnet man auch für die Potenzsummen \(p_{-1}\), \(p_{-2}\), \(p_{-3}\), \(\cdots\) Darstellungen in den Grundfunktionen:
\[\left\{\begin{aligned} & p_{-1}=\frac{s_{n-1}}{s_n},\quad p_{-2}=\frac{s_{n-1}^{2}-2s_ns_{n-2}}{s_n^{2}}, \\ & p_{-3}=\frac{s_{n-1}^{3}-3s_ns_{n-1}s_{n-2}+3s_n^{2}s_{n-3}}{s_n^{3}},\quad \cdots. \end{aligned}\right.\tag{16}\]

\Head{\SecKey{1.4-s3}\HeadMark{1.4-h319}{§ 3. Hauptsatz über symmetrische Funktionen}§ 3. Hauptsatz über symmetrische Funktionen.}
Der Satz über die Darstellung der Potenzsummen durch die \(n\) Grundfunktionen ist ein spezieller Fall eines allgemeineren Satzes, der wegen seiner grundlegenden Bedeutung als „Hauptsatz“ der Theorie der symmetrischen Funktionen bezeichnet wird. Er sagt aus, \emph{daß überhaupt jede rationale ganze symmetrische Funktion \(f(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_n)\) in den \(n\) Grundfunktionen als rationale ganze Funktion noch näher zu beschreibender Bauart darstellbar ist.} Eine Funktion \(f\) der Ordnung \(l\) ist in der Gestalt \Go{or-eq-308-3}{(3)}, \Go{or-1.4-s1}{§ 1} (\Go{or-f-FR1-100}{S. 100}), durch die \(S\)-Funktionen der Ordnungen \(0\), \(1\), \(2\), \(\cdots\), \(l\) darstellbar. Da die \(S\)-Funktion nullter Ordnung gleich \(1\), die der Ordnungen \(1\), \(2\), \(\cdots\), \(n\) die Grundfunktionen und die der Ordnung \((n+1)\) die Potenzsumme \(p_2\) ist, so gilt der Hauptsatz jedenfalls für alle Funktionen \(f(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_n)\) bis zur Ordnung \(l=n+1\). Den allgemeinen Beweis führen wir durch vollständige Induktion\Fn{Die Grundgedanken des folgenden Beweisverfahrens sind bereits im vorletzten Jahrhundert von E. \Sp{Waring} in den „Meditationes algebraicae“ angegeben und werden auch von \Sp{Gauß} in seinem zweiten Beweise des Hauptsatzes der Algebra entwickelt; siehe Gauß' Werke Bd. 3, S. 31.}.

Zunächst soll ähnlich wie \Go{or-f-FR1-100}{S. 100} \emph{für die einzelnen Glieder der Darstellung} \Go{or-eq-305-1}{(1)}, \Go{or-f-FR1-99}{S. 99}, \emph{von \(f(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_n)\)} der Begriff einer „Ordnung“ erklärt werden. Von zwei verschiedenen Gliedern:
\[\EqKey{or-eq-321-1}A\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n},\quad A'\alpha_1^{\nu_1'}\alpha_2^{\nu_2'}\cdots\alpha_n^{\nu_n'}\tag{1}\]
sagen wir, das erste habe höhere oder niedrigere Ordnung als das zweite, je nachdem die erste, nicht verschwindende unter den Differenzen \(\nu_1-\nu_1'\), \(\nu_2-\nu_2'\), \(\cdots\), \(\nu_n-\nu_n'\) positiv oder negativ ist. Als Symbol auch der so erklärten Ordnung benutzen wir \((\nu_1,\penalty300  \nu_2,\penalty300  \cdots,\penalty300  \nu_n)\) und bringen durch die Ungleichung:
\[(\nu_1, \nu_2, \cdots, \nu_n)>(\nu_1', \nu_2', \cdots, \nu_n')\]
zum Ausdruck, daß das erste Glied \Go{or-eq-321-1}{(1)} höhere Ordnung als das zweite hat. Ist eine erste Ordnung höher als eine zweite, diese höher als eine dritte, so ist auch die erste höher als die dritte. Ist nämlich in jeder der beiden Reihen \(\nu_1-\nu_1'\), \(\nu_2-\nu_2'\), \(\cdots\), \(\nu_n-\nu_n'\) und \(\nu_1'-\nu_1''\), \(\nu_2'-\nu_2''\), \(\cdots\), \(\nu_n'-\nu_n''\) die erste nicht verschwindende Differenz positiv, so gilt dies auch von der Reihe \(\nu_1-\nu_1''\), \(\nu_2-\nu_2''\), \(\cdots\), \(\nu_n-\nu_n''\), deren Glieder durch Addition entsprechender Glieder jener beiden Reihen entstehen. Man kann daraufhin \NFolio{FR1}{105}die Glieder der Summe \Go{or-eq-305-1}{(1)}, \Go{or-f-FR1-99}{S. 99}, nach abfallenden Ordnungen anordnen und nennt das dabei eintretende Anfangsglied das „höchste Glied“ der Funktion. Bei einer \(S\)-Funktion liefert das Anfangsglied im Sinne von \Go{or-f-FR1-100}{S. 100} zugleich das höchste Glied. Bei einer beliebigen Funktion \Go{or-eq-308-3}{(3)}, \Go{or-f-FR1-100}{S. 100}, wird das höchste Glied vom Anfangsgliede der rechts auftretenden \(S\)-Funktion höchster Ordnung geliefert\Fn{In \Go{or-1.4-s1}{§ 1}, \Go{or-f-FR1-100}{S. 100}, kamen nur erst Ordnungen \((\nu_1,\penalty300  \nu_2,\penalty300  \cdots,\penalty300  \nu_n)\) mit \(\nu_1\geqq\nu_2\geqq\cdots\geqq\nu_n\) zur Erklärung, die wir ohne Bezugnahme auf eine Funktion in eine Reihe anordneten.}.

Hieran schließt sich als Hilfssatz: \emph{Das Produkt zweier symmetrischer Funktionen mit den höchsten Gliedern \(A\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n}\) und \(B\alpha_1^{\mu_1}\alpha_2^{\mu_2}\cdots\alpha_n^{\mu_n}\) ist eine symmetrische Funktion des höchsten Gliedes:}
\[AB\alpha_1^{\mu_1+\nu_1}\alpha_2^{\mu_2+\nu_2}\cdots\alpha_n^{\mu_n+\nu_n}.\tag{2}\]
Sind nämlich \(A'\alpha_1^{\nu_1'}\alpha_2^{\nu_2'}\cdots\alpha_n^{\nu_n'}\) und \(B'\alpha_1^{\mu_1'}\alpha_2^{\mu_2'}\cdots\alpha_n^{\mu_n'}\) irgend zwei Glieder jener Funktionen, die wenigstens nicht beide die höchsten Glieder sind, so ist in einer der beiden Reihen \(\nu_1-\nu_1'\), \(\nu_2-\nu_2'\), \(\cdots\), \(\nu_n-\nu_n'\) und \(\mu_1-\mu_1'\), \(\mu_2-\mu_2'\), \(\cdots\), \(\mu_n-\mu_n'\) oder in beiden die erste, nicht verschwindende Differenz positiv. Dasselbe gilt dann auch von der Reihe:
\[\begin{aligned} & \mu_1+\nu_1-(\mu_1'+\nu_1')=(\mu_1-\mu_1')+(\nu_1-\nu_1'), \\ & \mu_2+\nu_2-(\mu_2'+\nu_2')=(\mu_2-\mu_2')+(\nu_2-\nu_2'),\quad \cdots. \end{aligned}\]
Durch Induktion findet man, daß der Hilfssatz auch für Produkte von drei und mehr symmetrischen Funktionen gilt.

Wir kehren jetzt zur „\(l^{\text{ten}}\) Ordnung der symmetrischen Funktionen“ zurück, die durch \((\nu_1,\penalty300  \nu_2,\penalty300  \cdots,\penalty300  \nu_n)\) gegeben sei. Dann gilt:
\[\nu_1\geqq\nu_2\geqq\cdots\geqq\nu_n,\]
so daß die Differenzen:
\[\nu_1-\nu_2,\quad \nu_2-\nu_3,\quad \nu_3-\nu_4,\quad \cdots,\quad \nu_{n-1}-\nu_n\]
nicht negative ganze Zahlen sind. Das Produkt:
\[\EqKey{or-eq-323-3}s_1^{\nu_1-\nu_2}s_2^{\nu_2-\nu_3}s_3^{\nu_3-\nu_4}\cdots s_{n-1}^{\nu_{n-1}-\nu_n}s_n^{\nu_n}\tag{3}\]
ist also eine rationale ganze Funktion des Grades \(\nu_1\) und des Gewichtes \((\nu_1+\nu_2+\cdots+\nu_n)\) der Grundfunktionen. Als solche ist sie eine symmetrische Funktion der \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\), die als höchstes Glied \(\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n}\) besitzt und in allen übrigen Gliedern rationale ganze, positive Zahlen zu Koeffizienten hat. Die letzten Angaben gehen aus der Erklärung \Go{or-eq-310-4}{(4)}, \Go{or-f-FR1-100}{S. 100}, der Grundfunktionen hervor, derzufolge insbesondere \(\alpha_1\alpha_2\cdots\alpha_k\) das höchste Glied von \(s_k\) ist. Der eben genannte auf beliebig viele Faktoren erweiterte Hilfssatz ergibt dann \(\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n}\) als höchstes Glied der Funktion \Go{or-eq-323-3}{(3)}. Daß auch die übrigen Koeffizienten im Ausdrucke \Go{or-eq-305-1}{(1)}, \Go{or-f-FR1-99}{S. 99}, für die Funktion \Go{or-eq-323-3}{(3)} rationale ganze positive Zahlen sind, folgt aus der Ganzzahligkeit und den positiven Werten der Polynomialkoeffizienten. Schreiben wir für den Augenblick die \(S\)-Funktionen aller Ordnungen von \(0\) bis \(l\) hin \NFolio{FR1}{106}\(S_0=1\), \(S_1=s_1\), \(\cdots\), \(S_n=s_n\), \(S_{n+1}\), \(\cdots\), \(S_l\), so ist die Darstellung \Go{or-eq-308-3}{(3)}, \Go{or-f-FR1-100}{S. 100}, der obigen Funktion \Go{or-eq-323-3}{(3)}:
\[\EqKey{or-eq-323-4}\begin{aligned} s_1^{\nu_1-\nu_2}s_2^{\nu_2-\nu_3}\cdots s_{n-1}^{\nu_{n-1}-\nu_n}s_n^{\nu_n}= & S_l+\gamma_1S_{l-1}+\gamma_2S_{l-2}+\cdots \\ & +\gamma_{l-1}S_1+\gamma_lS_0, \end{aligned}\tag{4}\]
wo die \(\gamma\) nichtnegative rationale ganze Zahlen sind\Fn{Alle im Ausdruck \Go{or-eq-305-1}{(1)}, \Go{or-f-FR1-99}{S. 99}, unserer Funktion \Go{or-eq-323-3}{(3)} wirklich auftretenden Glieder haben positive ganze Zahlen zu Koeffizienten. Es ist aber nicht gesagt, daß alle Glieder, deren Ordnung kleiner als die Ordnung des höchsten Gliedes sind\Sic{22}, wirklich auftreten.}. Hier steht links eine homogene Funktion der \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) vom Grade \((\nu_1+\nu_2+\cdots+\nu_n)\). Es werden also rechts nur solche Glieder auftreten, bei denen der gleiche Grad in den \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) vorliegt. Insbesondere ist \(\gamma_l\) nur für \(l=0\) von \(0\) verschieden und gleich \(1\), und dasselbe gilt für \(\gamma_{l-1}\) nur für \(l=1\). Die Zahl \(\gamma_{l-2}\) ist gleich \(1\) für \(l=2\), kann aber auch für die durch \((2,\penalty300  0,\penalty300  0,\penalty300  \cdots,\penalty300  0)\) gegebene Ordnung \(l=n+1\) von \(0\) verschieden sein. In der Tat ist ja \(s_1^{2}=p_2+2s_2\).

Die aus \Go{or-eq-323-4}{(4)} folgende Gleichung:
\[\EqKey{or-eq-324-5}\begin{aligned} S_l=s_1^{\nu_1-\nu_2}s_2^{\nu_2-\nu_3}\cdots s_{n-1}^{\nu_{n-1}-\nu_n}s_n^{\nu_n} & -\gamma_1S_{l-1}-\gamma_2S_{l-2}-\cdots \\ & -\gamma_{l-1}S_1-\gamma_lS_0 \end{aligned}\tag{5}\]
begründet den Schluß der vollständigen Induktion zum Beweise des Hauptsatzes. Bis zur Ordnung \(l=n+1\) sind die \(S\)-Funktionen bereits als ganze ganzzahlige Funktionen der Grundfunktionen erkannt. Lassen sich alle \(S\)-Funktionen bis zur Ordnung \((l-1)\) so darstellen, so folgt aus \Go{or-eq-324-5}{(5)}, daß auch \(S_l\) eine ganze ganzzahlige Funktion der \(s_1\), \(s_2\), \(\cdots\), \(s_n\) ist. Bezeichnen wir den eben schon eingeführten Grad \((\nu_1+\nu_2+\cdots+\nu_n)\) in den \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) kurz durch \(m\) und nennen \(m\) auch den „Grad der Ordnung \((\nu_1,\penalty300  \nu_2,\penalty300  \cdots,\penalty300  \nu_n)\)“, so können, wie schon hervorgehoben wurde, in \Go{or-eq-324-5}{(5)} rechts nur diejenigen niederen Ordnungen \(l-1\), \(l-2\), \(\cdots\) wirklich auftreten, die den Grad \(m\) der Ordnung \((\nu_1,\penalty300  \nu_2,\penalty300  \cdots,\penalty300  \nu_n)\) haben. Auf die \(S\)-Funktionen dieser in \Go{or-eq-324-5}{(5)} rechts wirklich auftretenden Glieder können wir die in \Go{or-eq-324-5}{(5)} für \(S_l\) gegebene Formel gleichfalls wieder anwenden und gelangen durch wiederholte Anwendung dieses Verfahrens zur Darstellung von \(S_l\) durch die Grundfunktionen. Das Anfangsglied in \Go{or-eq-324-5}{(5)} rechts kann dabei durch keines der weiterfolgenden Glieder fortgehoben werden; denn die Exponentenfolge \(\nu_1-\nu_2\), \(\nu_2-\nu_3\), \(\cdots\), \(\nu_{n-1}-\nu_n\), \(\nu_n\) legt die Ordnung \((\nu_1,\penalty300  \nu_2,\penalty300  \cdots,\penalty300  \nu_n)\) von \(S_l\) eindeutig fest, und die Ordnung der in \Go{or-eq-324-5}{(5)} rechts weiterfolgenden \(S\)-Funktionen ist \(<l\). Bei diesen weiterfolgenden Ordnungen kommt kein Exponent \(\nu\) vor, der \(>\nu_1\) wäre. Kein Glied in der Darstellung von \(S_l\) durch die \(s_1\), \(s_2\), \(\cdots\), \(s_n\) ist in diesen Größen von höherem als \(\nu_1^{\text{ten}}\) Grade. Also gilt der Satz: \emph{Die Funktion \(S(\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n})\) ist in den \(n\) Grundfunktionen \(s_1\), \(s_2\), \(\cdots\), \(s_n\) als ganze ganzzahlige Funktion \(\nu_1^{\text{ten}}\) Grades darstellbar, die isobar vom Gewichte \(m=\nu_1+\nu_2+\cdots+\nu_n\) ist und insbesondere das Glied \(s_1^{\nu_1-\nu_2}s_2^{\nu_2-\nu_3}\cdots s_{n-1}^{\nu_{n-1}-\nu_n}s_n^{\nu_n}\) aufweist.} Beispiele hierzu liefern die Formeln \Go{or-eq-317-14}{(14)}, \Go{or-f-FR1-103}{S. 103}, für die Potenzsummen \(p_k=S(\alpha_1^{k})\).

\NFolio{FR1}{107}Es sei noch erwähnt, \emph{daß die Darstellung der einzelnen \(S\)-Funktion durch die Grundfunktionen nur in einer Weise möglich ist.} Gäbe es nämlich bei irgend einer \(S\)-Funktion zwei Darstellungen, so würde man auf die Existenz einer ganzen Funktion der \(s_1\), \(s_2\), \(\cdots\), \(s_n\) mit nichtverschwindenden Koeffizienten schließen, die stets gleich \(0\) wäre. Ordnet man diese Funktion nach abfallenden Potenzen eines wirklich auftretenden \(s_k\), so ergibt sich durch Nullsetzen der Funktion für dieses \(s_k\) eine algebraische Gleichung, deren Koeffizienten nicht durchweg identisch verschwindende ganze Funktionen der übrigen \((n-1)\) Größen \(s\) sind. Nach einem \Go{or-f-FR1-96}{S. 96} aufgestellten Satze kann man diesen letzteren \(s\) solche Werte geben, daß die fraglichen Koeffizienten von \(0\) verschiedene Werte erhalten. Dann wäre \(s_k\) endlichdeutig bestimmt. Das aber widerspricht dem \Go{or-f-FR1-101}{S. 101} aufgestellten Satze, daß man die \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) stets so wählen kann, daß \(s_1\), \(s_2\), \(\cdots\), \(s_n\) irgend \(n\) willkürlich gewählte Zahlen werden.

Es ist eine bemerkenswerte Eigenschaft der Gleichungen \Go{or-eq-317-14}{(14)}, \Go{or-f-FR1-103}{S. 103}, daß, solange der Index der Potenzsumme nicht größer ist als die Anzahl \(n\) der Variablen \(\alpha\), die in der betreffenden Gleichung rechts auftretenden ganzzahligen Koeffizienten von der Anzahl \(n\) unabhängig sind. Dem liegt folgendes allgemeine Sachverhältnis zugrunde. Irgend eine unserer Gleichungen:
\[\EqKey{or-eq-326-6}S(\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n})=\sum c_{\lambda_1,\lambda_2,\cdots,\lambda_n}s_1^{\lambda_1}s_2^{\lambda_2}\cdots s_n^{\lambda_n}\tag{6}\]
ist in den \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) eine identische. Ist \(\nu_n>0\), so verschwinden für \(\alpha_n=0\) die linke und die rechte Seite von \Go{or-eq-326-6}{(6)}, und zwar die letztere dadurch, daß in allen Gliedern der Faktor \(s_n\) auftritt. Ist \(\nu_n=0\), so liefert die linke Seite für \(\alpha_n=0\) die nicht identisch verschwindende Funktion \(S(\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_{n-1}^{\nu_{n-1}})\) der \((n-1)\) Variablen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_{n-1}\), während \(s_1\), \(s_2\), \(\cdots\), \(s_{n-1}\) die \((n-1)\) Grundfunktionen der \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_{n-1}\) liefern und \(s_n=0\) wird. \emph{Rechts bleiben alle \(s_n\) nicht enthaltenden Glieder mit den gleichen ganzzahligen Koeffizienten \(c\) erhalten.}

Es gilt endlich noch, den Hauptsatz für irgend eine ganze symmetrische Funktion \Go{or-eq-305-1}{(1)}, \Go{or-f-FR1-99}{S. 99}, auszusprechen, wobei wir auf die Gestalt \Go{or-eq-308-3}{(3)}, \Go{or-f-FR1-100}{S. 100}, dieser Funktion \(f(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_n)\) zurückgreifen und die inzwischen über die \(S\)-Funktionen entwickelten Sätze benutzen. Es folgt: \emph{Jede ganze symmetrische Funktion} \Go{or-eq-305-1}{(1)}, \Go{or-f-FR1-99}{S. 99}, \emph{ist als rationale ganze Funktion der \(n\) Grundfunktionen \(s_1\), \(s_2\), \(\cdots\), \(s_n\) darstellbar, wobei der Grad dieser Darstellung in den \(s\) der höchste in} \Go{or-eq-305-1}{(1)}, \Go{or-f-FR1-99}{S. 99}, \emph{rechts bei irgend einem \(\alpha\) auftretende Exponent \(\nu\) ist, das höchste bei irgend einem Gliede der Darstellung auftretende Gewicht durch den Grad von \(f(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_n)\) in den \(\alpha\) gegeben wird und die Koeffizienten ganzzahlige lineare homogene Verbindungen der ursprünglichen Koeffizienten \(A\) sind. Ist \(f\) in den \(\alpha\) insbesondere homogen vom Grade \(m\), so ist die Darstellung durch die \(s\) isobar vom Gewichte \(m\).} Sind speziell die \(A\) ganze Zahlen, so ist auch die Darstellung in den \(s\) ganzzahlig. Die vorhin an das Verschwinden von \(\alpha_n\) angeknüpften Betrachtungen über \(S\)-Funktionen lassen sich auch auf die übrigen symmetrischen Funktionen \(f(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_n)\) übertragen.

\NFolio{FR1}{108}\Head{\SecKey{1.4-s4}\HeadMark{1.4-h328}{§ 4. Diskriminante}§ 4. Diskriminante.}
Setzt man in \Go{or-eq-187-8}{(8)}, \Go{or-f-FR1-56}{S. 56}, für die \(a_1\), \(a_2\), \(\cdots\), \(a_n\) unsere \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) ein und wechselt rechts bei allen \(1/2\,n(n-1)\) Faktoren das Zeichen, so ergibt sich, falls man das „Differenzenprodukt“ der \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) kurz durch \(P\) bezeichnet\Fn{\Go{or-f-FR1-56}{S. 56} war \((-1)^{1/2\,n(n-1)}P\) als „Differenzenprodukt“ bezeichnet.}:
\[\EqKey{or-eq-329-1}\begin{aligned} P=(\alpha_1-\alpha_2)(\alpha_1-\alpha_3)(\alpha_1-\alpha_4)\cdots(\alpha_1-\alpha_n) \\ \cdot(\alpha_2-\alpha_3)(\alpha_2-\alpha_4)\cdots(\alpha_2-\alpha_n) \\ \cdot(\alpha_3-\alpha_4)\cdots(\alpha_3-\alpha_n) \\ \hdotsfor{1} \\ \cdot(\alpha_{n-1}-\alpha_n) \end{aligned}\tag{1}\]
die nachfolgende Gleichung:
\[\EqKey{or-eq-329-2}\begin{vmatrix} 1, & \alpha_1, & \alpha_1^{2}, & \cdots, & \alpha_1^{n-1} \\ 1, & \alpha_2, & \alpha_2^{2}, & \cdots, & \alpha_2^{n-1} \\ \hdotsfor{5} \\ 1, & \alpha_n, & \alpha_n^{2}, & \cdots, & \alpha_n^{n-1} \end{vmatrix}=(-1)^{1/2\,n(n-1)}P.\tag{2}\]
Nach den Sätzen von \Go{or-f-FR1-53}{S. 53} über das Verhalten einer Determinante bei Vertauschung der Zeilen bleibt \(P\) bei jeder geraden Permutation der \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) unverändert und erfährt bei jeder ungeraden Permutation Zeichenwechsel. Somit ist das Quadrat \(P^{2}\) des Differenzenproduktes eine ganze ganzzahlige symmetrische Funktion der \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\), die homogen vom Grade \(n(n-1)\) ist, und deren Ordnung man aus der Gleichung \Go{or-eq-329-1}{(1)} leicht zu \((2n-2,\penalty300  2n-4,\penalty300  \cdots,\penalty300  2,\penalty300  0)\) feststellt.

Der Schlußsatz von \Go{or-1.4-s3}{§ 3} liefert daraufhin folgenden Satz: \emph{Das Quadrat \(P^{2}\) des Differenzenproduktes ist in den \(n\) Grundfunktionen \(s_1\), \(s_2\), \(\cdots\), \(s_n\) als ganze ganzzahlige Funktion \((2n-2)^{\text{ten}}\) Grades darstellbar, und zwar ist sie isobar vom Gewichte \(n(n-1)\).} Als „höchstes Glied“ von \(P^{2}\) ergibt sich aus \Go{or-eq-329-1}{(1)} leicht \(\alpha_1^{2n-2}\alpha_2^{2n-4}\cdots\alpha_{n-1}^{2}\): im Ausdruck von \(P^{2}\) in den Grundfunktionen tritt also jedenfalls das Glied:
\[s_1^{2}s_2^{2}\cdots s_{n-1}^{2}\tag{3}\]
auf. \(P^{2}\) verschwindet stets und nur dann, wenn mindestens zwei unter den Größen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) einander gleich sind. Hieraus kann man den Schluß ziehen, \emph{daß der Ausdruck von \(P^{2}\) in den \(s\) eine irreduzibele ganze Funktion ist.} Zerlegen wir nämlich den Ausdruck von \(P^{2}\) in den \(s\) in seine irreduzibelen Bestandteile, so muß, wenn \(\alpha_1=\alpha_2\) ist, notwendig mindestens einer von ihnen gleich \(0\) sein. Dieser Faktor ist als ganze rationale Funktion der \(s\) eine „symmetrische“ ganze Funktion der \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) und werde als solche \(G(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_n)\) genannt. Dieser Faktor \(G(\alpha_1, \cdots)\) enthält notwendig \(\alpha_1\); denn er verschwindet nicht identisch, hat aber als Funktion von \(\alpha_1\) die „Wurzel“ \(\alpha_1=\alpha_2\) und ist demnach durch \((\alpha_1-\alpha_2)\) ohne Rest teilbar. Wir können also schreiben:
\[G(\alpha_1, \alpha_2, \cdots, \alpha_n)=(\alpha_1-\alpha_2)H(\alpha_1, \alpha_2, \cdots, \alpha_n),\] \NFolio{FR1}{109}wo auch \(H\) eine ganze Funktion der \(\alpha\) ist. Bei Vertauschung von \(\alpha_1\) und \(\alpha_2\) bleibt \(G\) erhalten, so daß \(H\) Zeichenwechsel erfährt und also gleichfalls durch \((\alpha_1-\alpha_2)\) teilbar sein muß. Der fragliche irreduzibele Faktor liefert also auf die \(\alpha\) umgerechnet einen Ausdruck \((\alpha_1-\alpha_2)^{2}F(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_n)\), wo \(F\) eine ganze Funktion der \(\alpha\) ist. Dieser Ausdruck ist, wie schon bemerkt, symmetrisch in den \(\alpha\). Er enthält also neben \((\alpha_1-\alpha_2)^{2}\) jeden Faktor \((\alpha_i-\alpha_k)^{2}\), der aus \((\alpha_1-\alpha_2)^{2}\) durch eine der Permutationen hervorgeht; er enthält also \(P^{2}\) als Faktor und muß demnach mit \(P^{2}\) identisch sein, woraus die behauptete Irreduzibilität von \(P^{2}\) als Funktion von \(s_1\), \(s_2\), \(\cdots\), \(s_n\) folgt.

Multipliziert man nach der zweiten Regel \Go{or-eq-211-8}{(8)}, \Go{or-f-FR1-63}{S. 63}, die Determinante \Go{or-eq-329-2}{(2)} mit sich selbst, so ergibt sich ein Ausdruck für \(P^{2}\) als \(n\)-reihige Determinante, deren Elemente die Potenzsummen sind:
\[\EqKey{or-eq-331-4}P^{2}=\begin{vmatrix} p_0, & p_1, & p_2, & \cdots, & p_{n-1}, \\ p_1, & p_2, & p_3, & \cdots, & p_n, \\ \hdotsfor{5} \\ p_{n-1}, & p_n, & p_{n+1}, & \cdots, & p_{2n-2}. \end{vmatrix}\tag{4}\]
Die Eintragung der Ausdrücke \Go{or-eq-317-14}{(14)}, \Go{or-f-FR1-103}{S. 103}, der Potenzsummen in den Grundfunktionen würde zur Darstellung:
\[\EqKey{or-eq-331-5}P^{2}=s_1^{2}s_2^{2}\cdots s_{n-1}^{2}+\sum c_{\lambda_1,\lambda_2,\cdots,\lambda_n}s_1^{\lambda_1}s_2^{\lambda_2}\cdots s_n^{\lambda_n},\tag{5}\]
\[\EqKey{or-eq-331-6}\lambda_1+\lambda_2+\cdots+\lambda_n\leqq 2n-2,\quad \lambda_1+2\lambda_2+3\lambda_3+\cdots+n\lambda_n=n(n-1)\tag{6}\]
als ganze ganzzahlige isobare Funktion des Grades \((2n-2)\) und des Gewichtes \(n(n-1)\) in den \(s\) hinführen.

In niederen Fällen gelingt es leicht, den Ausdruck \Go{or-eq-331-5}{(5)} für \(P^{2}\) in den \(s\) direkt anzugeben. Man hat zunächst alle Systeme nicht-negativer ganzer Zahlen \(\lambda_1\), \(\lambda_2\), \(\cdots\), \(\lambda_n\) anzugeben, welche die zweite Bedingung \Go{or-eq-331-6}{(6)} unter Obacht auf die erste Bedingung \Go{or-eq-331-6}{(6)} erfüllen; nur hat man dabei von den Zahlen \(\lambda_1=\lambda_2=\cdots=\lambda_{n-1}=2\), \(\lambda_n=0\), die das erste Glied in \Go{or-eq-331-5}{(5)} rechts liefern, abzusehen. Den zulässigen Systemen entsprechend bildet man dann den Ansatz \Go{or-eq-331-5}{(5)}. Für \(n=2\) erhält man \(P\Sic{23}=s_1^{2}+cs_2\). Setzt man insbesondere \(\alpha_1=\alpha_2=1\), so ist \(P=0\), \(s_1=2\), \(s_2=1\), so daß \(c=-4\) folgt. Für \(n=2\) gilt also:
\[P^{2}=s_1^{2}-4s_2.\tag{7}\]

Für \(n=3\) hat man den Ansatz:
\[\EqKey{or-eq-333-8}P^{2}=s_1^{2}s_2^{2}+c_0s_2^{3}+c_1s_1^{3}s_3+c_2s_1s_2s_3+c_3s_3^{2}.\tag{8}\]
Allgemein geht für \(\alpha_n=0\) die Determinante \Go{or-eq-329-2}{(2)} in die mit \(\alpha_1\alpha_2\cdots\alpha_{n-1}\) multiplizierte Determinante des nächst voraufgehenden Falles \((n-1)\) über, während \(s_n=0\) wird und die \(s_1\), \(s_2\), \(\cdots\), \(s_{n-1}\) die Grundfunktionen des voraufgehenden Falles \((n-1)\) liefern. Für \(s_3=0\) muß also die rechte Seite von \Go{or-eq-333-8}{(8)} die Gestalt \(s_2^{2}(s_1^{2}-4s_2)\) annehmen, so daß \(c_0=-4\) gilt:
\[P^{2}=s_1^{2}s_2^{2}-4s_2^{3}+c_1s_1^{3}s_3+c_2s_1s_2s_3+c_3s_3^{2}.\tag{9}\] \NFolio{FR1}{110}Setzt man \(\alpha_1=1\), \(\alpha_2=1\), \(\alpha_3=\alpha\), so gilt \(P=0\), \(s_1=\alpha+2\), \(s_2=2\alpha+1\), \(s_3=\alpha\). Die Gleichung:
\[\begin{aligned} & c_1\alpha(\alpha+2)^{3}+c_2\alpha(\alpha+2)(2\alpha+1)+c_3\alpha^{2} \\ & \quad=4(2\alpha+1)^{3}-(\alpha+2)^{2}(2\alpha+1)^{2} \end{aligned}\]
muß also in \(\alpha\) identisch bestehen. Entwickelt man rechts und links nach abfallenden Potenzen von \(\alpha\) und setzt entsprechende Koeffizienten gleich, so folgt:
\[c_1=-4,\quad 6c_1+2c_2=12,\quad 12c_1+5c_2+c_3=15,\quad 8c_1+2c_2=4.\]
Hieraus ergibt sich \(c_1=-4\), \(c_2=18\), \(c_3=-27\) und damit als Darstellung von \(P^{2}\) im Falle \(n=3\):
\[P^{2}=s_1^{2}s_2^{2}-4s_2^{3}-4s_1^{3}s_3+18s_1s_2s_3-27s_3^{2}.\tag{10}\]

Im Falle \(n=4\) sind die Rechnungen bereits etwas umständlich. Später findet sich ein kürzerer Weg zur Gewinnung des hier eintretenden Ausdruckes von \(P^{2}\).

Es seien jetzt die \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) die Lösungen der Gleichung \(n^{\text{ten}}\) Grades:
\[\EqKey{or-eq-335-11}f(x)=a_0x^{n}+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n=0.\tag{11}\]
Dann gilt nach \Go{or-1.4-s2}{§ 2} für die Grundfunktionen \(s_k=(-1)^{k}\frac{a_k}{a_0}\). Setzt man diese Werte für \(s_k\) in den Ausdruck von \(P^{2}\) in den \(s\) ein und multipliziert zur Fortschaffung der Nenner mit \(a_0^{2n-2}\), \emph{so entsteht eine ganze ganzzahlige homogene und isobare Funktion der \(a_0\), \(a_1\), \(\cdots\), \(a_n\) vom Grade \((2n-2)\) und vom Gewichte \(n(n-1)\), die man die „Diskriminante“ der Gleichung \Go{or-eq-335-11}{(11)} oder der Funktion \(f(x)\) nennt und durch \(D\) bezeichnet:}
\[\EqKey{or-eq-335-12}a_0^{2n-2}P^{2}=D.\tag{12}\]
Die Diskriminante einer quadratischen Gleichung ist somit:
\[\EqKey{or-eq-335-13}D=a_1^{2}-4a_0a_2,\tag{13}\]
diejenige einer kubischen Gleichung:
\[\EqKey{or-eq-335-14}D=a_1^{2}a_2^{2}-4a_0a_2^{3}-4a_1^{3}a_3+18a_0a_1a_2a_3-27a_0^{2}a_3^{2}.\tag{14}\]

Im Ausdrucke von \(D\) tritt für jedes \(n\) das Glied \(a_1^{2}a_2^{2}\cdots a_{n-1}^{2}\) auf, so daß sich keine Potenz von \(a_0\) mit von \(0\) verschiedenen Exponenten aus \(D\) aussondern läßt. Schreiben wir ausführlich \(D(a_0,\penalty300  a_1,\penalty300  \cdots,\penalty300  a_n)\), so liefert \(D\left(1, -s_1, s_2, \cdots, (-1)^{n}s_n\right)\) wieder den Ausdruck von \(P^{2}\) in den Grundfunktionen. Wäre demnach \(D\) reduzibel und also darstellbar als Produkt zweier ganzer Funktionen der \(a\), die selbst wieder homogen sein müßten, so würde der eine Faktor von den Größen \(a_1\), \(a_2\), \(\cdots\), \(a_n\) frei sein und also eine Potenz von \(a_0\) darstellen, was ausgeschlossen ist. Wir merken den Satz an: \emph{Die Diskriminante ist eine irreduzibele Funktion der \(a_0\), \(a_1\), \(\cdots\), \(a_n\), die stets und nur dann verschwindet, wenn die Gleichung \Go{or-eq-335-11}{(11)} mindestens eine mehr als einfache Wurzel hat.}

\NFolio{FR1}{111}Der letzte Teil des Satzes geht auch aus folgender Darstellung der Diskriminante hervor:
\[\EqKey{or-eq-337-15}D=(-1)^{1/2\,n(n-1)}a_0^{n-2}f'(\alpha_1)f'(\alpha_2)\cdots f'(\alpha_n),\tag{15}\]
die man leicht aus den Gleichungen \Go{or-eq-103-15}{(15)}, \Go{or-f-FR1-30}{S. 30}, ableitet, wobei diese Gleichungen jedoch, unserer jetzigen Funktion \Go{or-eq-335-11}{(11)} entsprechend, rechts alle noch mit dem Faktor \(a_0\) zu versehen sind. Man wolle sich nur des Satzes von \Go{or-f-FR1-85}{S. 85} ff. erinnern, daß die Ableitung \(f'(x)\) für eine Wurzel \(\alpha\) von \(f(x)\) stets und nur dann verschwindet, wenn diese eine mindestens zweifache Wurzel der Funktion \(f(x)\) ist.

Die Gleichung \(a_nx^{n}+a_{n-1}x^{n-1}+\cdots+a_0=0\) hat die reziproken Werte der \(\alpha\) zu Wurzeln. Schreibt man aber ausführlich \(P(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_n)\), so folgt aus \Go{or-eq-329-2}{(2)}, wenn man aus der \(i^{\text{ten}}\) Zeile den Faktor \(\alpha_i^{n-1}\) heraushebt:
\[s_n^{n-1}\cdot\begin{vmatrix} \frac{1}{\alpha_1^{n-1}}, & \cdots, & \frac{1}{\alpha_1}, & 1 \\[7pt] \hdotsfor{4} \\ \frac{1}{\alpha_n^{n-1}}, & \cdots, & \frac{1}{\alpha_n}, & 1 \end{vmatrix}=(-1)^{1/2\,n(n-1)}P(\alpha_1, \alpha_2, \cdots, \alpha_n).\]
Bei einer Permutation der Spalten aber wechselt eine Determinante das Zeichen, oder sie bleibt unverändert. Aus der letzten Gleichung folgt also:
\[a_n^{2n-2}P\left(\frac{1}{\alpha_1}, \frac{1}{\alpha_2}, \cdots, \frac{1}{\alpha_n}\right)^{2}=a_0^{2n-2}P(\alpha_1, \alpha_2, \cdots, \alpha_n)^{2},\]
eine Beziehung, die mit Rücksicht auf \Go{or-eq-335-12}{(12)} auch so geschrieben werden kann:
\[D(a_n, a_{n-1}, \cdots, a_0)=D(a_0, a_1, \cdots, a_n).\tag{16}\]
\emph{Der Ausdruck der Diskriminante in den \(a_0\), \(a_1\), \(\cdots\), \(a_n\) geht in sich selbst über, falls man die Reihenfolge der \(a_0\), \(a_1\), \(\cdots\), \(a_n\) umkehrt.} Die Gleichungen \Go{or-eq-335-13}{(13)} und \Go{or-eq-335-14}{(14)} bestätigen dies.

Der Satz, daß das Verschwinden der Diskriminante für das Auftreten mindestens einer mehrfachen Wurzel der Gleichung \Go{or-eq-335-11}{(11)} charakteristisch ist, läßt sich wesentlich verschärfen. Liegen im ganzen \(r\) verschiedene Wurzeln \(\alpha_{l_1}\), \(\alpha_{l_2}\), \(\cdots\), \(\alpha_{l_r}\) der Gleichung \Go{or-eq-335-11}{(11)} vor, so hat die Determinante \Go{or-eq-329-2}{(2)} den Rang \(r\), da die Determinante:
\[\EqKey{or-eq-339-17}\begin{vmatrix} 1, & \alpha_{l_1}, & \alpha_{l_1}^{2}, & \cdots, & \alpha_{l_1}^{r-1} \\ 1, & \alpha_{l_2}, & \alpha_{l_2}^{2}, & \cdots, & \alpha_{l_2}^{r-1} \\ \hdotsfor{5} \\ 1, & \alpha_{l_r}, & \alpha_{l_r}^{2}, & \cdots, & \alpha_{l_r}^{r-1} \end{vmatrix}\tag{17}\]
von \(0\) verschieden ist, während jeder Minor einer Ordnung \(>r\) von \Go{or-eq-329-2}{(11)}\Sic{24} mindestens zwei gleiche Zeilen hat und also verschwindet.

\NFolio{FR1}{112}Man kann indessen die Anzahl der verschiedenen Wurzeln der Gleichung \Go{or-eq-335-11}{(11)} auch aus den Koeffizienten dieser Gleichung bestimmen, nämlich auf Grund des folgenden Satzes: \emph{Der Rang \(r\) der Determinante \Go{or-eq-331-4}{(4)} ist gleich der Anzahl verschiedener Wurzeln der Gleichung \Go{or-eq-335-11}{(11)}.} Irgend ein \(\nu\)-reihiger Minor der Determinante \Go{or-eq-331-4}{(4)} ist:
\[\EqKey{or-eq-340-18}\begin{vmatrix} p_{i_1+k_1}, & p_{i_2+k_1}, & \cdots, & p_{i_{\nu}+k_1} \\ p_{i_1+k_2}, & p_{i_2+k_2}, & \cdots, & p_{i_{\nu}+k_2} \\ \hdotsfor{4} \\ p_{i_1+k_{\nu}}, & p_{i_2+k_{\nu}}, & \cdots, & p_{i_{\nu}+k_{\nu}} \end{vmatrix},\tag{18}\]
wo \(i_1\), \(i_2\), \(\cdots\), \(i_{\nu}\) ein der Reihe \(0\), \(1\), \(2\), \(\cdots\), \(n-1\) ohne Änderung der Reihenfolge entnommenes System von \(\nu\) Indizes ist und von \(k_1\), \(k_2\), \(\cdots\), \(k_{\nu}\) dasselbe gilt. Nun haben wir in \Go{or-eq-340-18}{(18)} zufolge \Go{or-f-FR1-63}{S. 63} die Determinante des Produktes der beiden Matrizen:
\[\EqKey{or-eq-340-19}\begin{matrix} \alpha_1^{i_1}, & \alpha_1^{i_2}, & \cdots, & \alpha_1^{i_{\nu}} \\ \alpha_2^{i_1}, & \alpha_2^{i_2}, & \cdots, & \alpha_2^{i_{\nu}} \\ \hdotsfor{4} \\ \alpha_n^{i_1}, & \alpha_n^{i_2}, & \cdots, & \alpha_n^{i_{\nu}} \end{matrix}\quad \begin{matrix} \alpha_1^{k_1}, & \alpha_1^{k_2}, & \cdots, & \alpha_1^{k_{\nu}} \\ \alpha_2^{k_1}, & \alpha_2^{k_2}, & \cdots, & \alpha_2^{k_{\nu}} \\ \hdotsfor{4} \\ \alpha_n^{k_1}, & \alpha_n^{k_2}, & \cdots, & \alpha_n^{k_{\nu}} \end{matrix}\tag{19}\]
vor uns. Nach der Regel \Go{or-eq-213-19}{(19)}, \Go{or-f-FR1-65}{S. 65}, ist diese Determinante als eine \(\binom{n}{\nu}\)-gliedrige Summe \(\sum A^{(i)}A^{(k)}\) darstellbar, die sich auf die Paare entsprechender Determinanten der beiden Matrizen \Go{or-eq-340-19}{(19)} bezieht. Die letzteren Determinanten sind aber Minoren der Determinante \Go{or-eq-329-2}{(2)}. Sie verschwinden also, falls \(\nu>r\) ist, sämtlich, so daß der Rang der Determinante \Go{or-eq-331-4}{(4)} nicht größer als die Anzahl \(r\) verschiedener Wurzeln der Gleichung \Go{or-eq-335-11}{(11)} sein kann. Andererseits ist die Determinante des Produktes der Matrix:
\[\EqKey{or-eq-340-20}\begin{matrix} 1, & \alpha_1, & \alpha_1^{2}, & \cdots, & \alpha_1^{r-1} \\ 1, & \alpha_2, & \alpha_2^{2}, & \cdots, & \alpha_2^{r-1} \\ \hdotsfor{5} \\ 1, & \alpha_n, & \alpha_n^{2}, & \cdots, & \alpha_n^{r-1} \end{matrix}\tag{20}\]
mit sich selbst der Minor \(r^{\text{ter}}\) Ordnung:
\[\EqKey{or-eq-340-21}\begin{vmatrix} p_0, & p_1, & p_2, & \cdots, & p_{r-1} \\ p_1, & p_2, & p_3, & \cdots, & p_r \\ \hdotsfor{5} \\ p_{r-1}, & p_r, & p_{r+1}, & \cdots, & p_{2r-2} \end{vmatrix}\tag{21}\]
der Determinante \Go{or-eq-331-4}{(4)} und stellt sich nach der Regel \Go{or-eq-213-19}{(19)}, \Go{or-f-FR1-65}{S. 65}, als Summe der Quadrate aller \(\binom{n}{r}\) Determinanten \(r^{\text{ter}}\) Ordnung der Matrix \Go{or-eq-340-20}{(20)} dar. Unter ihnen kommt auch die Determinante \Go{or-eq-339-17}{(17)} vor; also ist die Determinante \Go{or-eq-340-21}{(21)} von \(0\) verschieden und damit der Satz über den Rang der Determinante \Go{or-eq-331-4}{(4)} bewiesen.

\NFolio{FR1}{113}\Head{\SecKey{1.4-s5}\HeadMark{1.4-h341}{§ 5. Resultante und Elimination}§ 5. Resultante und Elimination.}
Es seien zwei Funktionen:
\[\EqKey{or-eq-342-1}\left\{\begin{aligned} f(x)&=a_0x^{n}+a_1x^{n-1}+\cdots+a_n,\\ g(x)&=b_0x^{m}+b_1x^{m-1}+\cdots+b_m \end{aligned}\right.\tag{1}\]
\(n^{\text{ten}}\) und \(m^{\text{ten}}\) Grades vorgelegt, deren Wurzeln \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) bzw. \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_m\) seien. Dabei gelte die Annahme \(n\geqq m\). Das mit dem Faktor \(a_0^{m}b_0^{n}\) versehene Produkt aller \(m\cdot n\) Differenzen \((\alpha_i-\beta_k)\) heißt die „\emph{Resultante}“ der beiden Funktionen \Go{or-eq-342-1}{(1)} oder der beiden Gleichungen \(f(x)=0\), \(g(x)=0\) und werde durch \(R\) bezeichnet:
\[\EqKey{or-eq-342-2}R=a_0^{m}b_0^{n}\prod_{i,k}(\alpha_i-\beta_k).\tag{2}\]
Sie kann mit Benutzung der Linearfaktorenzerlegungen der beiden Funktionen \Go{or-eq-342-1}{(1)} in jede der beiden Gestalten:
\[\EqKey{or-eq-342-3}R=a_0^{m}\prod_{i=1}^{n}g(\alpha_i)=(-1)^{mn}b_0^{n}\prod_{k=1}^{m}f(\beta_k)\tag{3}\]
gesetzt werden und erweist sich demnach in den \(\alpha_i\) als eine ganze symmetrische Funktion des höchsten Gliedes \(a_0^{m}b_0^{n}\alpha_1^{m}\alpha_2^{m}\cdots\alpha_n^{m}\) und zugleich in den \(\beta_k\) als eine ganze symmetrische Funktion des höchsten Gliedes \((-1)^{mn}b_0^{n}a_0^{m}\beta_1^{n}\beta_2^{n}\cdots\beta_m^{n}\). Die Entwicklungen von \Go{or-1.4-s3}{§ 3}, \Go{or-f-FR1-104}{S. 104} ff., ergeben demnach mit Rücksicht auf den in \Go{or-eq-342-2}{(2)} rechts zugesetzten Faktor \(a_0^{m}b_0^{n}\) den Satz: \emph{Die Resultante der beiden Funktionen \Go{or-eq-342-1}{(1)} ist als ganze ganzzahlige Funktion der Koeffizienten \(a\) und \(b\) darstellbar; sie ist dabei homogen vom Grade \(m\) in den \(a_0\), \(a_1\), \(\cdots\), \(a_n\) und zugleich vom Grade \(n\) in den \(b_0\), \(b_1\), \(\cdots\), \(b_m\), und sie enthält insbesondere die beiden Glieder:}
\[\EqKey{or-eq-342-4}R=a_n^{m}b_0^{n}+(-1)^{mn}a_0^{m}b_m^{n}+\cdots.\tag{4}\]
Ändert man die \((m+n)\) Wurzeln \(\alpha\), \(\beta\) um den gemeinsamen Faktor \(\sigma\), so nimmt das Produkt in \Go{or-eq-342-2}{(2)} den Faktor \(\sigma^{mn}\) an. Mit Rücksicht auf den Grad der Grundfunktionen in den Wurzeln folgt: \emph{Die Resultante \(R\) ist in den Koeffizienten \(a\) und \(b\) zusammengenommen isobar vom Gewicht \(m\cdot n\).} Beiläufig folgern wir durch Vergleich der ersten Darstellung \Go{or-eq-342-3}{(3)} von \(R\) mit der Gleichung \Go{or-eq-337-15}{(15)}, \Go{or-f-FR1-111}{S. 111}, für die Diskriminante \(D\) von \(f(x)\), \emph{daß zwischen der Resultante \(R\) von \(f(x)\) und der Ableitung \(f'(x)\) und der Diskriminante \(D\) der Funktion \(f(x)\) die Beziehung besteht:}
\[R=(-1)^{1/2\,n(n-1)}a_0\cdot D.\tag{5}\]

Aus \Go{or-eq-342-2}{(2)} ergibt sich der Satz: \emph{Die Resultante \(R\) verschwindet stets und nur dann, wenn die beiden Gleichungen \(f(x)=0\) und \(g(x)=0\) mindestens eine gemeinsame Wurzel haben; das Verschwinden der Resultante \(R\) ist also charakteristisch dafür, daß die beiden Funktionen \Go{or-eq-342-1}{(1)} nicht teilerfremd sind.} Die Resultante hat zufolge \Go{or-eq-342-4}{(4)} weder den Faktor \(a_0\) noch \(b_0\). Wäre nun \NFolio{FR1}{114}\(R\) reduzibel, so müßte mindestens einer der irreduzibelen Faktoren verschwinden, falls beispielsweise \(\alpha_1=\beta_1\) ist. Bei Wiedereinführung der \(\alpha\) und \(\beta\) müßte sich dieser Faktor als durch \((\alpha_1-\beta_1)\) teilbar erweisen und würde demnach als symmetrisch alle Faktoren \((\alpha_i-\beta_k)\) aufweisen. \emph{Die Resultante ist demnach eine irreduzibele Funktion der \((m+n+2)\) Argumente \(a\), \(b\).}

Multipliziert man die Gleichung \Go{or-eq-342-2}{(2)} mit der Gleichung:
\[1=\left(\frac{a_n}{a_0}\right)^{m}\left(\frac{b_m}{b_0}\right)^{n}\frac{1}{(\alpha_1\alpha_2\cdots\alpha_n)^{m}(\beta_1\beta_2\cdots\beta_m)^{n}}\]
und wechselt im Produkt \(\Pi\) bei jedem Faktor das Vorzeichen, so nimmt das Ergebnis die Gestalt an:
\[R=(-1)^{mn}a_n^{m}b_m^{n}\prod_{i,k}\left(\frac{1}{\alpha_i}-\frac{1}{\beta_k}\right).\]
Hieraus ergibt sich wie bei der Diskriminante (\Go{or-f-FR1-111}{S. 111}) der Satz: \emph{Der Ausdruck der Resultante durch die \(a\) und \(b\) geht, abgesehen vom Faktor \((-1)^{mn}\), in sich selbst über, falls man den Index \(i\) des einzelnen Arguments \(a\) durch \((n-i)\) ersetzt und den Index \(k\) des einzelnen \(b\) durch \((m-k)\).} Als Beispiel diene der Fall \(n=3\), \(m=2\), wo wir aus einem der Ansätze \Go{or-eq-342-3}{(3)} leicht:
\[\left\{\begin{aligned} R&=a_0^{2}b_2^{3}+a_3^{2}b_0^{3}-(a_0a_1b_2^{2}+a_3a_2b_0^{2})b_1+a_0a_3b_1(3b_0b_2-b_1^{2})\\ &\quad+(a_0a_2b_2+a_3a_1b_0)(b_1^{2}-2b_0b_2)+(a_1^{2}b_2+a_2^{2}b_0-a_1a_2b_1)b_0b_2 \end{aligned}\right.\tag{6}\]
finden, ein Ausdruck, der die voraufgehenden Angaben bestätigt.

Man wende das Divisionsverfahren von \Go{or-f-FR1-13}{S. 13} ff. auf die Funktionen \(f(x)\) und \(g(x)\) an, bis ein von \(x\) unabhängiger Divisionsrest eintritt. Dieser letzte Divisionsrest ist eine rationale Funktion \(F(a_i,b_k)\) der Koeffizienten \(a\) und \(b\) mit rationalen Zahlenkoeffizienten, die verschwindet, falls \(f(x)\) und \(g(x)\) nicht teilerfremd sind. Man zieht hieraus leicht den Schluß, \emph{daß der letzte Divisionsrest \(F(a_i,b_k)\) die Resultante \(R\) als irreduzibelen Faktor enthalten muß.} So findet sich z. B. im Falle \(m=2\), \(n=2\):
\[F(a_i,b_k)=\frac{b_0}{(a_0b_1-a_1b_0)^{2}}[(a_0b_2-a_2b_0)^{2}+(a_1b_0-a_0b_1)(a_1b_2-a_2b_1)],\]
wo in der eckigen Klammer in der Tat die schon \Go{or-f-FR1-15}{S. 15} berechnete Resultante der beiden Funktionen zweiten Grades steht.

Die „\emph{Elimination}“ von \(x\) aus den beiden Gleichungen \(f(x)=0\), \(g(x)=0\) wird man im ursprünglichen Sinne so vollzogen denken, daß man aus der ersten Gleichung \(x\) etwa als Wurzel \(\alpha_1\) berechnet und diesen Wert \(\alpha_1\) für \(x\) in die zweite Gleichung einsetzt. Um das Ergebnis \(g(\alpha_1)=0\) in den Koeffizienten \(a\) rational und ganz zu gestalten, multipliziert man mit
\[a_0^{m}g(\alpha_2)g(\alpha_3)\cdots g(\alpha_n),\]
so daß man zur Gleichung \(R=0\) gelangt. Man sagt deshalb, \emph{die durch Nullsetzen der Resultante entstehende Gleichung \(R=0\) sei das Ergebnis der Elimination von \(x\) aus den beiden Gleichungen \(f(x)=0\), \(g(x)=0\).}

\NFolio{FR1}{115}Eine bemerkenswerte Darstellung der Resultante durch eine \(n\)-reihige Determinante gewinnt man auf folgendem Wege. Unter \(f_0(x)\), \(f_1(x)\), \(\cdots\), \(f_n(x)\) verstehen wir die \((n+1)\) Funktionen:
\[\EqKey{or-eq-347-7}f_k(x)=a_0x^{k}+a_1x^{k-1}+\cdots+a_k,\quad k=0,1,\cdots,n\tag{7}\]
und ebenso unter \(g_0(x)\), \(g_1(x)\), \(\cdots\), \(g_m(x)\) die \((m+1)\) Funktionen:
\[g_k(x)=b_0x^{k}+b_1x^{k-1}+\cdots+b_k,\quad k=0,1,\cdots,m,\tag{8}\]
so daß \(f_n(x)\) und \(g_m(x)\) mit \(f(x)\) und \(g(x)\) identisch sind. Dann gilt:
\[\begin{aligned} f(x)&=x^{k}f_{n-k}(x)+a_{n-k+1}x^{k-1}+\cdots+a_{n-1}x+a_n,\\ g(x)&=x^{k}g_{m-k}(x)+b_{m-k+1}x^{k-1}+\cdots+b_{m-1}x+b_m. \end{aligned}\]
Wir haben demnach für \(k=1,\penalty300 2,\penalty300 \cdots,\penalty300 m\) in:
\[\EqKey{or-eq-347-9}\begin{aligned} h_k(x)&=g(x)f_{n-k}(x)-f(x)g_{m-k}(x)\\ &=c_{1k}x^{n-1}+c_{2k}x^{n-2}+\cdots+c_{nk} \end{aligned}\tag{9}\]
\(m\) ganze Funktionen \((n-1)^{\text{ten}}\) Grades, deren Koeffizienten \(c\) sich in den beiden Größenreihen \(a_0\), \(a_1\), \(\cdots\), \(a_n\) und \(b_0\), \(b_1\), \(\cdots\), \(b_m\) homogen und bilinear mit ganzzahligen Koeffizienten aufbauen\Fn{D. h. die \(c\) sind sowohl in der Reihe der \(a\) als in den \(b\) homogen und linear; dabei treten als von 0 verschiedene Koeffizienten in den Ausdrücken der \(c\) durch die \(a\) und \(b\) nur \(+1\) oder \(-1\) auf.}. Geben wir der Variablen \(x\) das Gewicht 1, so werden die Funktionen \(f_{n-k}(x)\) und \(g_{m-k}(x)\) isobar vom Gewicht \((n-k)\) bzw. \((m-k)\), wobei die \(f(x)\) und \(g(x)\) als \(f_n(x)\) und \(g_m(x)\) mit einbegriffen werden können. Die Funktion \(h_k(x)\) wird isobar vom Gewicht \((m+n-k)\), und also erweist sich der einzelne Koeffizient \(c_{ik}\) in den \(a\) und \(b\) als isobar vom Gewicht \((m+i-k)\).

Ist \(n>m\), so setzen wir \((n-m)\) weitere Funktionen:
\[h_k(x)=c_{1k}x^{n-1}+c_{2k}x^{n-2}+\cdots+c_{nk},\quad k=m+1,m+2,\cdots,n\tag{10}\]
hinzu, die wir erklären durch:
\[\EqKey{or-eq-348-11}h_{m+1}(x)=x^{n-m-1}g(x),\quad h_{m+2}(x)=x^{n-m-2}g(x),\cdots,h_n(x)=g(x).\tag{11}\]
Die Koeffizienten \(c\) dieser Funktionen sind also, soweit sie nicht verschwinden, einfach die Koeffizienten \(b\) von \(g(x)\). Da auch diese \(h_k(x)\) in \(a\), \(b\), \(x\) das Gewicht \((m+n-k)\) haben, so gilt der Satz, daß der Ausdruck von \(c_{ik}\) in den \(a\), \(b\) isobar vom Gewicht \((m+i-k)\) ist, allgemein für alle \(n\) Funktionen \(h_k(x)\).

Der größte gemeinsame Teiler von \(f(x)\) und \(g(x)\) ist zufolge \Go{or-eq-347-9}{(9)} und \Go{or-eq-348-11}{(11)} ein gemeinsamer Teiler aller \(n\) Funktionen \(h_k(x)\). Aus den für \(n>m\) gültigen Gleichungen:
\[h_m(x)=g(x)f_{n-m}(x)-b_0f(x),\quad h_n(x)=g(x)\]
folgt umgekehrt:
\[b_0f(x)=h_n(x)f_{n-m}(x)-h_m(x),\quad g(x)=h_n(x),\tag{12}\] \NFolio{FR1}{116}so daß der größte gemeinsame Teiler aller Funktionen \(h_k(x)\) auch gemeinsamer Teiler von \(f(x)\) und \(g(x)\) ist. Im Fall \(n=m\) aber stellt man leicht die Gleichungen fest:
\[\EqKey{or-eq-349-13}\left\{\begin{array}{lll} a_0g(x)&-\;b_0f(x)&=h_n(x),\\ a_1g(x)&-\;b_1f(x)&=h_{n-1}(x)-xh_n(x),\\ a_2g(x)&-\;b_2f(x)&=h_{n-2}(x)-xh_{n-1}(x),\\ \hdotsfor{3}\\ a_{n-1}g(x)&-\;b_{n-1}f(x)&=h_1(x)-xh_2(x),\\ a_ng(x)&-\;b_nf(x)&=-xh_1(x). \end{array}\right.\tag{13}\]
Sind die \(a\) den \(b\) proportional, so sind die Funktionen \(f(x)\) und \(g(x)\) bis auf einen von \(x\) unabhängigen Faktor identisch und alle Funktionen \(h\) verschwinden identisch. Dieser Fall möge vorerst ausgeschlossen werden; es verschwindet dann sicher auch z. B. die Funktion \(h_n(x)\) nicht identisch. Unter den Gleichungen \Go{or-eq-349-13}{(13)} gibt es jetzt mindestens zwei, die nach \(f(x)\) und \(g(x)\) lösbar sind. Aus diesen Darstellungen von \(f(x)\) und \(g(x)\) ergibt sich dann, daß der größte gemeinsame Teiler der \(n\) Funktionen \(h(x)\) auch jetzt \(f(x)\) und \(g(x)\) zugleich teilt. Also gilt der Satz: \emph{Schließt man den Fall zweier bis auf einen konstanten Faktor identischen Funktionen zunächst aus, so ist der größte gemeinsame Teiler von \(f(x)\) und \(g(x)\) immer auch der größte gemeinsame Teiler der \(n\) Funktionen \(h(x)\).}

Sind die Funktionen \(f(x)\) und \(g(x)\) nicht teilerfremd, so haben die \(n\) in den \(x^{n-1}\), \(x^{n-2}\), \(\cdots\), \(x\), \(x^{0}=1\) linearen homogenen Gleichungen:
\[c_{1k}x^{n-1}+c_{2k}x^{n-2}+c_{3k}x^{n-3}+\cdots+c_{nk}=0,\quad k=1,2,\cdots,n\tag{14}\]
ein gemeinsames Lösungssystem \(x^{n-1}\), \(x^{n-2}\), \(\cdots\), 1 nicht durchweg verschwindender Größen. Nach \Go{or-f-FR1-80}{S. 80} verschwindet dann die Determinante:
\[\EqKey{or-eq-350-15}C=\begin{vmatrix} c_{11},&c_{21},&\cdots,&c_{n1}\\ c_{12},&c_{22},&\cdots,&c_{n2}\\ \hdotsfor{4}\\ c_{1n},&c_{2n},&\cdots,&c_{nn} \end{vmatrix}=\sum\pm c_{i_1,1}c_{i_2,2}\cdots c_{i_n,n}.\tag{15}\]
Nun sind die \(c_{i1}\), \(c_{i2}\), \(\cdots\), \(c_{im}\) homogen und bilinear in den \(a\), \(b\), die \(c_{i,m+1}\), \(\cdots\), \(c_{in}\) aber linear und homogen nur in den \(b\); also ist \(C\) homogen vom Grade \(m\) in den \(a\) und homogen vom Grade \(n\) in den \(b\). Das Gewicht von \(c_{ik}\) in den \(a\), \(b\) war \((m+i-k)\). Also ist das Gewicht des einzelnen Gliedes der Summe \Go{or-eq-350-15}{(15)}:
\[\sum_{\nu=1}^{n}(m+i_{\nu}-\nu)=mn,\]
wobei sich der Summenwert \(mn\) aus dem Umstande ergibt, daß die \(i_1\), \(i_2\), \(\cdots\), \(i_n\) eine Permutation der Zahlen 1, 2, \(\cdots\), \(n\) darstellen. Demnach hat die Determinante \(C\) in den \(a\), \(b\) das Gewicht \(mn\). Die Determinante \(C\) kann als Funktion der \(a\), \(b\) nicht identisch verschwinden. In diesem Falle würde sie nämlich auch dann identisch verschwinden, wenn man z. B.
\[a_1=a_2=\cdots=a_{n-1}=0,\quad b_1=b_2=\cdots=b_{m-1}=0\] \NFolio{FR1}{117}setzt. Für die dabei eintretenden besonderen Funktionen \(f(x)\) und \(g(x)\) findet man aber, falls \(n>m\) ist:
\[\begin{array}{lllll} c_{kk}&=a_0b_m,&c_{n-m+k,k}&=-a_nb_0&\text{für }\;k\leqq m,\\ c_{k-m,k}&=b_0,&c_{kk}&=b_m&\text{für }\;k>m, \end{array}\]
während alle übrigen \(c\) verschwinden. Im Fall \(n=m\) sind nur die \(n\) Glieder \(c_{kk}\) von 0 verschieden\Fn{Der Fall, daß sich \(f(x)\) und \(g(x)\) nur um einen konstanten Faktor unterscheiden, gilt im Augenblick als ausgeschlossen.} und alle gleich \((a_0b_n-a_nb_0)\). Schreibt man sich diese Determinanten wirklich auf, so ergibt sich, daß in \(C\) folgende Glieder wirklich auftreten:
\[\EqKey{or-eq-350-16}C=a_0^{m}b_m^{n}+(-1)^{mn}a_n^{m}b_0^{n}+\cdots.\tag{16}\]
Die Determinante \(C\) stellt hiernach in den \(a\), \(b\) eine Funktion dar, die nicht identisch verschwindet und in Grad und Gewicht mit der Resultante \(R\) übereinstimmt. Da aber \(C\) verschwindet, falls \(f(x)\) und \(g(x)\) eine Wurzel gemein haben, so ergibt sich durch Einführung der \(\alpha_i\), \(\beta_k\) in bekannter Überlegung, daß \(C\) die Resultante als Faktor enthält. Sie ist also bis auf eine multiplikative Konstante mit \(R\) identisch. Diese Konstante aber ist, wie die Gleichungen \Go{or-eq-342-4}{(4)} und \Go{or-eq-350-16}{(16)} zeigen, gleich \((-1)^{mn}\): \emph{Die Resultante \(R\) ist in der Gestalt \((-1)^{mn}C\) als \(n\)-reihige Determinante darstellbar}\Fn{Wir hätten unmittelbar \(R=C\) erhalten, wenn wir in der Erklärung \Go{or-eq-342-2}{(2)} das Produkt \(\Pi(\beta_k-\alpha_i)\) benutzt hätten.}.

Bei den folgenden Überlegungen ist es statthaft, die Determinante \(C\) in allen Fällen unmittelbar als Resultante \(R\) zu benutzen.

Der Satz, daß \(R\) verschwindet, falls \(f(x)\) und \(g(x)\) nicht teilerfremd sind, kann wesentlich verschärft werden. Es besteht nämlich der Satz: \emph{Die \(n\)-reihige Determinante \(R\) hat den Rang \(r\), falls die Funktionen \(f(x)\) und \(g(x)\) einen größten gemeinsamen Teiler \(\chi(x)\) vom Grade \((n-r)\) haben.} Der Satz ist zunächst einleuchtend in den beiden Extremfällen \(r=n\) und \(r=0\). Im ersten Fall sind \(f(x)\) und \(g(x)\) teilerfremd, und dann gilt in der Tat \(R\neq 0\). Ist aber \(n-r=n\), so sind \(f(x)\) und \(g(x)\), abgesehen von einem konstanten Faktor, gleich, und dann verschwinden alle \(c_{ik}\), d. h. der Rang der Determinante \(R\) ist 0. Wir setzen demnach einen Teiler \(\chi(x)\) des Grades \((n-r)\) mit einem \(r\) der Reihe 1, 2, \(\cdots\), \(n-1\) als vorliegend voraus.

Nach \Go{or-f-FR1-79}{S. 79} ff. ist ein System linearer homogener Gleichungen mit \(\nu\) Unbekannten stets durch ein System nicht durchgängig verschwindender Werte dieser Unbekannten zu befriedigen, falls die Anzahl der Gleichungen \(<\nu\) ist. Ist aber diese Anzahl gleich \(\nu\), so trifft dies stets und nur dann zu, wenn die Determinante des Gleichungssystems verschwindet. Man kann demnach \((r+1)\) nicht durchgängig verschwindende Zahlen \(\lambda_1\), \(\lambda_2\), \(\cdots\), \(\lambda_{r+1}\) angeben, für welche die \(r\) Gleichungen zutreffen:
\[\EqKey{or-eq-353-17}\left\{\begin{array}{l} c_{11}\lambda_1+c_{12}\lambda_2+\cdots+c_{1,r+1}\lambda_{r+1}=0,\\ c_{21}\lambda_1+c_{22}\lambda_2+\cdots+c_{2,r+1}\lambda_{r+1}=0,\\ \hdotsfor{1}\\ c_{r1}\lambda_1+c_{r2}\lambda_2+\cdots+c_{r,r+1}\lambda_{r+1}=0. \end{array}\right.\tag{17}\] \NFolio{FR1}{118}Die mit diesen \(\lambda\) gebildete Funktion:
\[\lambda_1h_1(x)+\lambda_2h_2(x)+\cdots+\lambda_{r+1}h_{r+1}(x)\]
erreicht also den Grad \((n-r)\) nicht mehr und muß demnach, da sie die Funktion \((n-r)^{\text{ten}}\) Grades \(\chi(x)\) als Teiler hat, identisch verschwinden. Es gelten also auch noch die \((n-r)\) weiteren Gleichungen:
\[\EqKey{or-eq-353-18}\left\{\begin{array}{llll} c_{r+1,1}\lambda_1&+\;c_{r+1,2}\lambda_2&+\cdots+c_{r+1,r+1}\lambda_{r+1}&=0,\\ \hdotsfor{4}\\ c_{n1}\lambda_1&+\;c_{n2}\lambda_2&+\cdots+c_{n,r+1}\lambda_{r+1}&=0. \end{array}\right.\tag{18}\]
Je \((r+1)\) der Gleichungen \Go{or-eq-353-17}{(17)}, \Go{or-eq-353-18}{(18)} sind also durch die \((r+1)\) nicht durchweg verschwindenden \(\lambda\) lösbar, so daß die Determinante dieser \((r+1)\) Gleichungen verschwindet. Es verschwinden demnach alle \((r+1)\)-reihigen Determinanten der Matrix:
\[\begin{array}{llll} c_{11},&c_{21},&\cdots,&c_{n1}\\ c_{12},&c_{22},&\cdots,&c_{n2}\\ \hdotsfor{4}\\ c_{1,r+1},&c_{2,r+1},&\cdots,&c_{n,r+1} \end{array}\tag{19}\]
Die gleiche Überlegung gilt für jede aus irgendwelchen \((r+1)\) Zeilen der Determinante \Go{or-eq-350-15}{(15)} bestehende Matrix. Der Rang der Determinante \Go{or-eq-350-15}{(15)} ist also höchstens gleich \(r\).

Wir nehmen jetzt an, der Rang der Determinante \(C\) sei gleich \(r\). Man kann dann ähnlich wie soeben \((r+1)\) nicht durchgängig verschwindende Zahlen \(\mu_n\), \(\mu_{n-1}\), \(\cdots\), \(\mu_{n-r}\) angeben, für die:
\[\EqKey{or-eq-354-20}\mu_nh_n(x)+\mu_{n-1}h_{n-1}(x)+\cdots+\mu_{n-r}h_{n-r}(x)\tag{20}\]
identisch verschwindet. Man kann nämlich nach dem an \Go{or-eq-259-8}{(8)}, \Go{or-f-FR1-81}{S. 81}, angeschlossenen Satze die \(n\) Gleichungen:
\[\left\{\begin{array}{l} \mu_nc_{1n}+\mu_{n-1}c_{1,n-1}+\cdots+\mu_{n-r}c_{1,n-r}=0,\\ \mu_nc_{2n}+\mu_{n-1}c_{2,n-1}+\cdots+\mu_{n-r}c_{2,n-r}=0,\\ \hdotsfor{1}\\ \mu_nc_{nn}+\mu_{n-1}c_{n,n-1}+\cdots+\mu_{n-r}c_{n,n-r}=0 \end{array}\right.\tag{21}\]
mit \((r+1)\) nicht durchweg verschwindenden Zahlen \(\mu\) lösen, da der Rang dieses Gleichungssystems \(<r+1\) ist. Setzt man nun in die identisch verschwindende Funktion \Go{or-eq-354-20}{(20)} die Ausdrücke \Go{or-eq-348-11}{(11)} und \Go{or-eq-347-9}{(9)} der \(h(x)\) in \(f(x)\) und \(g(x)\) ein und zieht die Glieder, die den Faktor \(f(x)\) enthalten, zusammen und ebenso die Glieder, die \(g(x)\) enthalten, so gelangt man zu einer identischen Gleichung:
\[\EqKey{or-eq-354-22}g(x)\varphi(x)=f(x)\psi(x).\tag{22}\]
Es muß nun notwendig mindestens eine nicht-verschwindende Zahl \(\mu\) mit einem Index \(\leqq m\) auftreten, woraus \(n-r\leqq m\) folgt. Gäbe es nämlich keine solche Zahl, so wären nur die Gleichungen \Go{or-eq-348-11}{(11)} an der Bildung von \NFolio{FR1}{119}\Go{or-eq-354-22}{(22)} beteiligt, \(\psi(x)\) würde identisch verschwinden, und also müßte auch \(\varphi(x)\) identisch verschwinden, was aber nicht der Fall ist, da sich \(\varphi(x)\) aus dem Rest der Zahlen \(\mu\) in der Gestalt:
\[\varphi(x)=\mu_n+\mu_{n-1}x+\mu_{n-2}x^{2}+\cdots\]
aufbaute. Also kommen auch die Gleichungen \Go{or-eq-347-9}{(9)} zur Geltung, und es ist:
\[\psi(x)=\mu_mg_0(x)+\mu_{m-1}g_1(x)+\cdots+\mu_{n-r}g_{m-n+r}(x),\]
wo nicht alle \(\mu\) verschwinden. Würde \(\psi(x)\) identisch verschwinden, so wären die Funktionen \(g_{m-n+r}(x)\), \(\cdots\), \(g_0(x)\) im Sinne von \Go{or-f-FR1-72}{S. 72} linear abhängig, was nicht der Fall ist, da die Determinante ihrer Koeffizienten gleich \(b_0^{m-n+r+1}\), also von 0 verschieden ist. Somit ist \(\psi(x)\) eine nicht identisch verschwindende Funktion höchstens \((m-n+r)^{\text{ten}}\) Grades, und aus \Go{or-eq-354-22}{(22)} ergibt sich \(\varphi(x)\) als nicht identisch verschwindende Funktion höchstens \(r^{\text{ten}}\) Grades. Nun ist \(g(x)\varphi(x)\) durch \(f(x)\) teilbar. Also haben \(f(x)\) und \(g(x)\) einen gemeinsamen Teiler mindestens vom \((n-r)^{\text{ten}}\) Grade. Höheren Grad kann aber auch der größte gemeinsame Teiler von \(f(x)\) und \(g(x)\) nicht haben, da sonst nach dem schon bewiesenen Teile unseres Satzes der Rang von \(C\) kleiner als \(r\) wäre. Damit ist der Satz vollständig bewiesen.

Aus den vorstehenden Entwicklungen ergibt sich eine Darstellung des bis auf einen konstanten Faktor eindeutig bestimmten größten gemeinsamen Teilers \(\chi(x)\) von \(f(x)\) und \(g(x)\). Jedenfalls besitzt die Matrix der letzten \(r\) Zeilen von \Go{or-eq-350-15}{(15)} den Rang \(r\). Hätte sie nämlich nicht den Rang \(r\), so würden sich \(r\) nicht durchgängig verschwindende Zahlen \(\mu_n\), \(\mu_{n-1}\), \(\cdots\), \(\mu_{n-r+1}\) angeben lassen, für die die Funktion:
\[\mu_nh_n(x)+\mu_{n-1}h_{n-1}(x)+\cdots+\mu_{n-r+1}h_{n-r+1}(x)\]
identisch verschwindet. Dann hätten \(f(x)\) und \(g(x)\), wie wir genau in obiger Art beweisen können, einen gemeinsamen Teiler mindestens vom Grade \((n-r+1)\), während doch \(\chi(x)\) den Grad \((n-r)\) hat. Es ist ferner leicht zu zeigen, daß nicht alle \(r\)-reihigen Determinanten der fraglichen Matrix:
\[\EqKey{or-eq-355-23}\begin{array}{llll} c_{1,n-r+1},&c_{2,n-r+1},&\cdots,&c_{n,n-r+1},\\ \hdotsfor{4}\\ c_{1,n-1},&c_{2,n-1},&\cdots,&c_{n,n-1},\\ c_{1,n},&c_{2,n},&\cdots,&c_{n,n}, \end{array}\tag{23}\]
die aus den \((r-1)\) ersten Spalten und je einer der folgenden \((n-r+1)\) Spalten bestehen, verschwinden können. Man kann nämlich ein System von \(r\) nicht durchweg verschwindenden Zahlen \(\varkappa_1\), \(\varkappa_2\), \(\cdots\), \(\varkappa_r\) angeben, die die \((r-1)\) ersten Gleichungen des folgenden Systems:
\[\EqKey{or-eq-355-24}\varkappa_1c_{i,n-r+1}+\cdots+\varkappa_{r-1}c_{i,n-1}+\varkappa_rc_{i,n}=0,\quad i=1,2,\cdots,n\tag{24}\]
erfüllen. Würden nun alle jene \((n-r+1)\) Determinanten verschwinden, so würde auch der Rest der Gleichungen \Go{or-eq-355-24}{(24)} durch diese Zahlen \(\varkappa\) erfüllt sein; dann aber wäre der Rang der Matrix \Go{or-eq-355-23}{(23)} nach \Go{or-f-FR1-80}{S. 80} ff. notwendig \(<r\). \NFolio{FR1}{120}Es besteht nun der einfache Satz: \emph{Der größte gemeinsame Teiler \(\chi(x)\) von \(f(x)\) und \(g(x)\) ist durch die \(r\)-reihige Determinante:}
\[\EqKey{or-eq-355-25}\chi(x)=\begin{vmatrix} c_{1,n-r+1},&c_{2,n-r+1},&\cdots,&c_{r-1,n-r+1},&h_{n-r+1}(x)\\ \hdotsfor{5}\\ c_{1,n-1},&c_{2,n-1},&\cdots,&c_{r-1,n-1},&h_{n-1}(x)\\ c_{1,n},&c_{2,n},&\cdots,&c_{r-1,n},&h_n(x) \end{vmatrix}\tag{25}\]
\emph{gegeben.} Entwickelt man nämlich diese Determinante nach den Elementen der letzten Spalte und ordnet hierauf nach abfallenden Potenzen von \(x\), so fallen zunächst alle Glieder mit den Potenzen \(x^{n-1}\), \(x^{n-2}\), \(\cdots\), \(x^{n-r+1}\) aus, da sie als Koeffizienten Determinanten mit je zwei gleichen Spalten bekommen. Die weiter folgenden Glieder aber verschwinden nicht alle, denn sie haben als Koeffizienten die \((n-r+1)\) eben betrachteten Determinanten der Matrix \Go{or-eq-355-23}{(23)}. Hiernach stellt die Determinante \Go{or-eq-355-25}{(25)} eine nicht identisch verschwindende Funktion höchstens \((n-r)^{\text{ten}}\) Grades dar. Da aber \(h_{n-r+1}(x)\), \(\cdots\), \(h_{n-1}(x)\), \(h_n(x)\) und also auch die Determinante \Go{or-eq-355-25}{(25)} durch \(\chi(x)\) teilbar sind, so ist diese Determinante unmittelbar selbst gleich \(\chi(x)\).

Die ersten \((m-n+r)\) Zeilen der Determinante \Go{or-eq-355-25}{(25)} sind homogen und bilinear in den beiden Koeffizientenreihen \(a\), \(b\), während die letzten \((n-m)\) Zeilen die \(a\) nicht mehr enthalten und nur noch homogen und linear in den \(b\) sind. \emph{Die Koeffizienten von \(\chi(x)\) sind demnach homogen vom Grade \((m-n+r)\) in den \(a_0\), \(a_1\), \(\cdots\), \(a_n\) und homogen vom Grade \(r\) in den \(b_0\), \(b_1\), \(\cdots\), \(b_m\), wobei diese Ausdrücke übrigens ausschließlich ganzzahlige numerische Koeffizienten aufweisen.} Das Gewicht von \(c_{ik}\) in den \(a\), \(b\) ist \((m+i-k)\). Nicht nur die \(c_{ik}\) sind isobar, sondern auch die Funktionen \(h_k(x)\) werden, falls wir der Variablen \(x\) das Gewicht 1 geben, isobar vom Gewicht:
\[m+n-k=m+r-k+(n-r).\]
Das einzelne Glied der Determinante \Go{or-eq-355-25}{(25)}
\[\pm c_{1,n-r+k_1}c_{2,n-r+k_2}\cdots c_{r-1,n-r+k_{r-1}}h_{n-r+k_r}\]
hat demnach das Gewicht:
\[n-r+\sum_{i=1}^{r}[m+i-(n-r+k_i)].\]
Da die \(k_1\), \(k_2\), \(\cdots\), \(k_r\) die Zahlen 1, 2, \(\cdots\), \(r\) in irgend einer Anordnung sind, so berechnet sich dies Gewicht zu:
\[\EqKey{or-eq-356-26}n-r+rm-r(n-r).\tag{26}\]
\emph{Hiernach ist \(\chi(x)\) in den \(a\), \(b\), \(x\) isobar von dem in \Go{or-eq-356-26}{(26)} angegebenen Gewicht.} Nennen wir, wie oben (\Go{or-f-FR1-11}{S. 11} ff.), den Grad \((n-r)\) von \(\chi(x)\) kurz \(\nu\), so lassen sich die beiden letzten Sätze so zusammenfassen: \emph{Der in \Go{or-eq-355-25}{(25)} dargestellte größte gemeinsame Teiler der Funktionen \(f(x)\) und \(g(x)\) ist in \(x\) vom Grade \(\nu\), in den \(a\) homogen vom Grade \((m-\nu)\) und in den \(b\) homogen} \NFolio{FR1}{121}\emph{vom Grade \((n-\nu)\); in den \(a\), \(b\), \(x\) aber ist der Teiler \(\chi(x)\) isobar vom Gewichte \(\nu+(m-\nu)(n-\nu)\).} Im Extremfalle \(\nu=0\) liefert \(\chi(x)\) die Resultante \(C=(-1)^{mn}R\); im anderen Extremfalle \(\nu=m\) wird für den hier allein in Betracht kommenden Fall \(n>m\) einfach \(\chi(x)=b_0^{n-m-1}g(x)\).

Liegt insbesondere der Fall \(\nu=1\), also \(r=n-1\), vor, d. h. haben die Funktionen \(f(x)\) und \(g(x)\) einen größten gemeinsamen Teiler ersten Grades, so berechnet sich dieser in der Gestalt:
\[\chi(x)=C_{n,1}x+C_{n-1,1},\tag{27}\]
wo \(C_{n-1,1}\) und \(C_{n,1}\) die zu den Elementen \(c_{n-1,1}\) und \(c_{n,1}\) gehörenden Minoren von \(C\) sind. Die beiden Gleichungen \(f(x)=0\), \(g(x)=0\) haben dann:
\[x=-\frac{C_{n-1,1}}{C_{n,1}}\tag{28}\]
als einzige gemeinsame Lösung.

\Head{\SecKey{1.4-s6}\HeadMark{1.4-h358}{§ 6. Elimination bei zwei Variablen}§ 6. Elimination bei zwei Variablen.}
Es werde hier noch eine Anwendung der Entwicklungen von \Go{or-1.4-s5}{§ 5} angeschlossen, deren ausführliche und weitergehende Behandlung in die projektive Geometrie gehört. Es seien zwei rationale ganze Funktionen zweier Variablen:
\[\EqKey{or-eq-359-1}f(x,y)=\sum_{i,k}a_{ik}x^{i}y^{k},\quad g(x,y)=\sum_{i,k}b_{ik}x^{i}y^{k}\tag{1}\]
vorgelegt, deren Grade in \(x\), \(y\) durch \(n\) bzw. \(m\) bezeichnet werden. Es soll sich um die Anzahl gemeinsamer Lösungen \(x\), \(y\) der beiden Gleichungen \(f(x,y)=0\) und \(g(x,y)=0\) handeln und um die Aufsuchung dieser Lösungen. Haben die beiden Funktionen \(f(x,y)\) und \(g(x,y)\) einen gemeinsamen Teiler (vgl. \Go{or-f-FR1-45}{S. 45}), so ist jedes der unendlich vielen Systeme \(x\), \(y\), die den Teiler verschwinden lassen\Fn{Auch wenn der Teiler nur von einer der beiden Variablen abhängt, gibt es unendlich viele solche Systeme \(x\), \(y\), da in diesem Falle die andere Variable frei wählbar bleibt.}, ein Lösungssystem der beiden Gleichungen \(f(x,y)=0\) und \(g(x,y)=0\). Wir werden demnach den gemeinsamen Teiler fortlassen, d. h. wir setzen die Funktionen \Go{or-eq-359-1}{(1)} als teilerfremd voraus. Dann gibt es nach \Go{or-f-FR1-47}{S. 47} zwei ganze Funktionen \(F(x,y)\), \(G(x,y)\), die mit den gegebenen Funktionen \Go{or-eq-359-1}{(1)} eine Gleichung:
\[F(x,y)f(x,y)+G(x,y)g(x,y)=\varphi(y)\tag{2}\]
identisch erfüllen, in der \(\varphi(y)\) eine nicht identisch verschwindende ganze Funktion von \(y\) allein ist. Jede gemeinsame Lösung \(x\), \(y\) der beiden Gleichungen \(f(x,y)=0\), \(g(x,y)=0\) enthält demnach ein \(y\), das die Gleichung \(\varphi(y)=0\) befriedigt. Entsprechend existiert für die in Betracht kommenden \(x\) eine nicht identische Gleichung \(\psi(x)=0\), \emph{so daß unter der hier gültigen Annahme teilerfremder \(f(x,y)\), \(g(x,y)\) unsere beiden Gleichungen jedenfalls nur endlich viele Lösungssysteme gemeinsam haben können.}

\NFolio{FR1}{122}Führt man eine lineare Substitution:
\[\EqKey{or-eq-360-3}x=\alpha x'+\beta y',\quad y=\gamma x'+\delta y',\quad \alpha\delta-\beta\gamma\neq 0\tag{3}\]
mit nicht-verschwindender Determinante \((\alpha\delta-\beta\gamma)\) aus, so gehen die Funktionen \Go{or-eq-359-1}{(1)} in solche von \(x'\), \(y'\) über, die wieder teilerfremd sind. Aus den gemeinsamen Lösungen der beiden zugehörigen Gleichungen aber können wir diejenigen von \(f(x,y)=0\) und \(g(x,y)=0\) einfach aus \Go{or-eq-360-3}{(3)} berechnen. Die Koeffizienten von \(x'^{n}\) bzw. \(x'^{m}\) in den neuen Funktionen sind:
\[a'_{n,0}=\sum_{i,k}a_{ik}\alpha^{i}\gamma^{k},\quad b'_{m,0}=\sum_{i,k}b_{ik}\alpha^{i}\gamma^{k},\]
wo sich die Summen auf die Glieder höchsten, d. h. \(n^{\text{ten}}\) bzw. \(m^{\text{ten}}\) Grades, in den Ausdrücken \Go{or-eq-359-1}{(1)} beziehen. Da solche Glieder wirklich auftreten, so stehen in den beiden letzten Gleichungen rechts nicht identisch verschwindende ganze Funktionen von \(\alpha\) und \(\gamma\). Nach einem Satz von \Go{or-f-FR1-96}{S. 96} kann man \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) so wählen, daß weder \(a'_{n,0}\) und \(b'_{m,0}\) noch \(\alpha\delta-\beta\gamma\) verschwinden. Es wird bei dieser Sachlage keine Beschränkung der allgemeinen Gültigkeit unserer Überlegung bedeuten, wenn wir gleich anfangs voraussetzen, daß in den Ausdrücken der Funktionen \Go{or-eq-359-1}{(1)} zwei in \(x\) höchste Glieder \(a_0x^{n}\) und \(b_0x^{m}\) mit von 0 verschiedenen konstanten Koeffizienten auftreten.

Ordnen wir die Funktionen \Go{or-eq-359-1}{(1)} nach abfallenden Potenzen von \(x\), so mögen sie die Gestalten annehmen:
\[\EqKey{or-eq-361-4}\left\{\begin{aligned} f(x,y)&=a_0x^{n}+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n,\\ g(x,y)&=b_0x^{m}+b_1x^{m-1}+b_2x^{m-2}+\cdots+b_m, \end{aligned}\right.\tag{4}\]
wo \(a_0\), \(b_0\) von 0 verschiedene Konstante sind und die \(a_i\), \(b_k\) ganze Funktionen höchstens \(i^{\text{ten}}\) bzw. \(k^{\text{ten}}\) Grades von \(y\) sind. Die Resultante \(R\) der beiden Funktionen \Go{or-eq-361-4}{(4)}, als solcher von \(x\), ist vom Gewichte \(mn\) in den \(a_i\), \(b_k\) und stellt demnach im vorliegenden Falle eine ganze Funktion höchstens \(mn^{\text{ten}}\) Grades von \(y\) vor. Bestehen die beiden Gleichungen \(f(x,y)=0\), \(g(x,y)=0\) für ein einzelnes Wertepaar \(x\), \(y\) gleichzeitig, so liefert die Elimination von \(x\) aus ihnen für \(y\) die Gleichung \(R(y)=0\), deren Grad höchstens \(mn\) ist. Ist andererseits \(y\) ein die Gleichung \(R(y)=0\) befriedigender Wert, so liefert die Eintragung dieses Wertes \(y\) in \(f(x,y)=0\), \(g(x,y)=0\) zwei Gleichungen in \(x\), die mindestens eine gemeinsame Wurzel \(x\) haben.

Es kann nun zunächst \(R(y)\) nicht identisch verschwinden, da wir sonst unendlich viele Lösungssysteme \(x\), \(y\) unserer beiden Gleichungen hätten. Wir schreiben die Gleichung \(R(y)=0\), indem wir die Zeilen der in \Go{or-eq-350-15}{(15)}, \Go{or-f-FR1-116}{S. 116}, für \(R\) gegebenen Determinante umgekehrt anordnen, in der Gestalt:
\[R=\begin{vmatrix} c_{1n},&c_{2n},&\cdots,&c_{nn}\\ c_{1,n-1},&c_{2,n-1},&\cdots,&c_{n,n-1}\\ \hdotsfor{4}\\ c_{11},&c_{21},&\cdots,&c_{n1} \end{vmatrix}=0.\tag{5}\] \NFolio{FR1}{123}Das Kennzeichen dafür, daß für eine einzelne Lösung \(y_0\) dieser Gleichung die beiden Funktionen \(f(x,y_0)\) und \(g(x,y_0)\) einen größten gemeinsamen Teiler des Grades \(\nu=n-r\) haben, ist nach \Go{or-f-FR1-117}{S. 117}, daß die Determinante \(R\) den Rang \(r\) hat, und daß insbesondere der \(r\)-reihige Hauptminor:
\[\EqKey{or-eq-362-6}M=\begin{vmatrix} c_{1n},&c_{2n},&\cdots,&c_{rn}\\ c_{1,n-1},&c_{2,n-1},&\cdots,&c_{r,n-1}\\ \hdotsfor{4}\\ c_{1,n-r+1},&&\cdots,&c_{r,n-r+1} \end{vmatrix}\neq 0\tag{6}\]
ist, falls \(y_0\) für \(y\) eingesetzt wird. Rändern wir also nach Vorschrift von \Go{or-eq-224-2}{(2)}, \Go{or-f-FR1-68}{S. 68}, den Minor \(M\) durch die \(r\) ersten Elemente der \((r+i)^{\text{ten}}\) Zeile von \(C\Sic{25}\) und die \(r\) ersten Elemente der \((r+k)^{\text{ten}}\) Spalte, sowie an letzter Stelle durch \(c_{r+k,n-r-i+1}\), so erhalten wir eine etwa durch \(d_{ik}\) zu bezeichnende \((r+1)\)-reihige Determinante, die für \(y_0\) verschwindet und also als Funktion von \(y\) den Teiler \((y-y_0)\) hat. Die \((n-r)^{2}=\nu^{2}\) Determiminanten\Sic{26} \(d_{ik}\) dieser Art setzen wir selbst wieder als Elemente einer \(\nu\)-reihigen Determinante:
\[D=\begin{vmatrix} d_{11},&d_{12},&\cdots,&d_{1\nu}\\ d_{21},&d_{22},&\cdots,&d_{2\nu}\\ \hdotsfor{4}\\ d_{\nu1},&d_{\nu2},&\cdots,&d_{\nu\nu} \end{vmatrix}\]
an und finden für diese nach \Go{or-eq-224-4}{(4)}, \Go{or-f-FR1-68}{S. 68}, die Darstellung:
\[D=R\cdot M^{\nu-1}\]
durch die Determinante \(R\) und den Minor \(M\). Da nun \(M\) als Funktion von \(y\) den Faktor \((y-y_0)\) zufolge \Go{or-eq-362-6}{(6)} nicht besitzt, \(D\) diesen Faktor aber mindestens in der \(\nu^{\text{ten}}\) Potenz besitzt, so gilt der Satz: \emph{Haben für die Wurzeln \(y_0\) der Gleichung \(R(y)=0\) die beiden Funktionen \(f(x,y_0)\), \(g(x,y_0)\) von \(x\) einen größten gemeinsamen Faktor \(\nu^{\text{ten}}\) Grades, so ist \(y_0\) eine mindestens \(\nu\)-fache Wurzel der Gleichung \(R(y)=0\).} Zählen wir demnach nur die verschiedenen Lösungssysteme der Gleichungen \(f(x,y)=0\), \(g(x,y)=0\), so haben wir höchstens \(\nu\) Lösungssysteme mit \(y_0\), nämlich die Maximalzahl \(\nu\), wenn jener gemeinsame Faktor \(\nu^{\text{ten}}\) Grades lauter verschiedene Wurzeln hat.

Es ist nun der Grad von \(R(y)\) in \(y\) höchstens \(mn\). Wir werden demnach entsprechend einem allgemeinen Satze von \Sp{Bézout} zu dem Ergebnis geführt, \emph{daß die Anzahl gemeinsamer Lösungen \(x\), \(y\) der beiden Gleichungen \(f(x,y)=0\), \(g(x,y)=0\) der Grade \(n\) bzw. \(m\) höchstens gleich \(mn\) ist.} Im übrigen ist eine erschöpfende Behandlung dieses Gegenstandes hier nicht beabsichtigt.

\selectlanguage{german}\frenchspacing
\UnitStart{1.5}{PART ONE, CHAPTER 5}{1.5. Lineare Transformationen}
\Source{Braunschweig: Vieweg, 1924, pp.~124--162}
\PaperTitle{\NFolio{FR1}{124}Fünftes Kapitel.\NL Lineare Transformationen.}
\Head{\SecKey{1.5-s1}\HeadMark{1.5-h364}{§ 1. Invarianten binärer Formen}§ 1. Invarianten binärer Formen.}
Bei der Aufgabe, eine algebraische Gleichung \(n^{\text{ten}}\) Grades \(f(x)=0\) mit einer Unbekannten zu lösen, ist es ein naheliegender Gedanke, eine Erleichterung dadurch zu erzielen, daß man an Stelle von \(x\) eine lineare Funktion:
\[\EqKey{or-eq-365-1}x=\frac{\alpha x'+\beta}{\gamma x'+\delta},\quad \alpha\delta-\beta\gamma\neq 0\tag{1}\]
einer neuen Unbekannten \(x'\) mit nicht-verschwindender Determinante \(s=\alpha\delta-\beta\gamma\) einführt. Dadurch geht das Produkt von \(f(x)\) mit \((\gamma x'+\delta)^{n}\) in eine ganze Funktion höchstens \(n^{\text{ten}}\) Grades von \(x'\) über:
\[(\gamma x'+\delta)^{n}f(x)=\varphi(x').\]
Ist \(\gamma\) von 0 verschieden, so findet man:
\[\varphi\left(-\frac{\delta}{\gamma}\right)=(-1)^{n}\frac{a_0s^{n}}{\gamma^{n}},\]
so daß \(x'=-\frac{\delta}{\gamma}\) jedenfalls nicht zu den Wurzeln von \(\varphi(x')\) gehört. Aus jeder Wurzel \(x_0'\) der Funktion \(\varphi(x')\), die vielleicht zugänglicher ist, findet man dann aus \Go{or-eq-365-1}{(1)} eine zugehörige Wurzel \(x_0\) von \(f(x)\). Die Transformation von \(f(x)\) durch eine solche auf \(x\) auszuübende \emph{lineare Substitution} \Go{or-eq-365-1}{(1)} oder kurz die „\emph{lineare Transformation}“ von \(f(x)\) ist demnach für das Problem der Lösung algebraischer Gleichungen bedeutungsvoll, und wir haben uns deshalb mit einigen Grundsätzen aus der „Algebra der linearen Transformationen“ bekannt zu machen.

Um nicht immerfort durch Zusatz von Faktoren etwa auftretende Nenner fortschaffen zu müssen, bedient man sich \emph{homogener Variablen}, indem man \(x\) durch den Quotienten zweier Variablen \(\frac{x}{y}\) ersetzt. Der Zusatz des Faktors \(y^{n}\) zu \(f\left(\frac{x}{y}\right)\) liefert dann eine \emph{binäre Form \(n^{\text{ten}}\) Grades:}
\[\EqKey{or-eq-366-2}f(x,y)=a_0x^{n}+a_1x^{n-1}y+a_2x^{n-2}y^{2}+\cdots+a_ny^{n},\tag{2}\]
und zur Transformation dieser Form hat man sich an Stelle von \Go{or-eq-365-1}{(1)} der \emph{homogenen linearen Substitution:}
\[\EqKey{or-eq-366-3}x=\alpha x'+\beta y',\quad y=\gamma x'+\delta y',\quad s=\alpha\delta-\beta\gamma\neq 0\tag{3}\]
mit nicht verschwindender Substitutionsdeterminante \(s\) zu bedienen.

\NFolio{FR1}{125}Die transformierte Form:
\[\EqKey{or-eq-367-4}f(x,y)=f(\alpha x'+\beta y',\quad\gamma x'+\delta y')=\varphi(x',y')\tag{4}\]
habe nach Ordnung der Glieder die Gestalt:
\[\varphi(x',y')=a_0'x'^{n}+a_1'x'^{n-1}y'+a_2'x'^{n-2}y'^{2}+\cdots+a_n'y'^{n}.\tag{5}\]
Offenbar gilt der Satz: \emph{Die Koeffizienten \(a_i'\) der transformierten Form \(\varphi(x',y')\) sind ganze ganzzahlige Funktionen der ursprünglichen Koeffizienten \(a_i\) und der \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), und zwar sind sie in den \(a_i\) homogen und linear und in den \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) homogen vom \(n^{\text{ten}}\) Grade.} Die fraglichen Darstellungen der \(a_i'\) lassen sich leicht mit Hilfe der partiellen Ableitungen von \(f(x,y)\) näher angeben. Aus \Go{or-eq-129-3}{(3)}, \Go{or-f-FR1-39}{S. 39}, findet man:
\[f(\alpha x'+\beta y',\gamma x'+\delta y')=\sum_{\mu,\nu}\frac{\beta^{\mu}\delta^{\nu}y'^{\mu+\nu}}{\mu!\,\nu!}D_{\mu,\nu}f(\alpha x',\gamma x'),\quad \mu+\nu\leqq n.\]
Man setze \(\mu+\nu=i\) und beachte, daß die \(i^{\text{te}}\) partielle Ableitung \(D_{\mu,\nu}f(x,y)\) homogen vom Grade \((n-i)\) ist; man kann demnach schreiben:
\[f(\alpha x'+\beta y',\gamma x'+\delta y')=\sum_{i=0}^{n}\left[x'^{n-i}y'^{i}\sum_{\nu=0}^{i}\frac{\beta^{i-\nu}\delta^{\nu}}{(i-\nu)!\,\nu!}D_{i-\nu,\nu}f(\alpha,\gamma)\right],\]
so daß sich für den Koeffizienten \(a_i'\) der transformierten Form ergibt:
\[a_i'=\sum_{\nu=0}^{i}\frac{\beta^{i-\nu}\delta^{\nu}}{(i-\nu)!\,\nu!}D_{i-\nu,\nu}f(\alpha,\gamma).\tag{6}\]
Insbesondere findet sich:
\[\EqKey{or-eq-367-7}a_0'=f(\alpha,\gamma),\quad a_1'=\beta D_{10}f(\alpha,\gamma)+\delta D_{01}f(\alpha,\gamma),\cdots.\tag{7}\]

Um die Linearfaktorenzerlegung:
\[f(x,y)=a_0(x-\alpha_1y)(x-\alpha_2y)\cdots(x-\alpha_ny)\]
der Form \Go{or-eq-366-2}{(2)} der homogenen Schreibweise anzupassen, setzt man auch die einzelne Wurzel in Gestalt eines Quotienten \(\alpha_i=\frac{x_i}{y_i}\) an und nennt die Zusammenstellung \((x_i,y_i)\) eine \emph{Wurzel} der Form \(f(x,y)\) oder der Gleichung \(f(x,y)=0\). Die beiden Größen \(x_i\), \(y_i\) der einzelnen Wurzel können hierbei durch proportionale Größen ersetzt werden. Die Zerlegung der Form nimmt die Gestalt an:
\[\EqKey{or-eq-368-8}f(x,y)=A(xy_1-yx_1)(xy_2-yx_2)\cdots(xy_n-yx_n),\tag{8}\]
wobei der Multiplikator \(A\) die Bedeutung hat:
\[A=\frac{a_0}{y_1y_2\cdots y_n}.\tag{9}\]

Für die Wurzeln \((x_i',y_i')\) hat man zufolge \Go{or-eq-366-3}{(3)}:
\[\EqKey{or-eq-369-10}x_i=\alpha x_i'+\beta y_i',\quad y_i=\gamma x_i'+\delta y_i'.\tag{10}\] \NFolio{FR1}{126}Variablenpaare, die der gleichen linearen Substitution unterworfen werden, heißen „\emph{kogredient}“; also sind die \(n\) Paare \(x_i\), \(y_i\) unter sich und mit dem Paare \(x\), \(y\) kogredient. Die Faktorenzerlegung der transformierten Form \(\varphi(x',y')\) lautet entsprechend der Gleichung \Go{or-eq-368-8}{(8)}:
\[\EqKey{or-eq-369-11}\varphi(x',y')=A'(x'y_1'-y'x_1')(x'y_2'-y'x_2')\cdots(x'y_n'-y'x_n'),\tag{11}\]
wobei der Multiplikator \(A'\) den Wert hat:
\[A'=\frac{a_0'}{y_1'y_2'\cdots y_n'}.\tag{12}\]

Zufolge \Go{or-eq-366-3}{(3)} und \Go{or-eq-369-10}{(10)} hängt der einzelne transformierte Linearfaktor mit dem ursprünglichen durch die Gleichung zusammen:
\[xy_i-yx_i=s(x'y_i'-y'x_i'),\tag{13}\]
d. h. der ursprüngliche Faktor ist gleich dem Produkte des transformierten und der Substitutionsdeterminante \(s\). Aus \Go{or-eq-368-8}{(8)} und \Go{or-eq-369-11}{(11)} ergibt sich demnach:
\[A'f(x,y)=s^{n}A\varphi(x',y'),\]
so daß wir zufolge \Go{or-eq-367-4}{(4)} die Beziehung \(A'=s^{n}A\) oder ausführlich:
\[\EqKey{or-eq-370-14}s^{n}a_0y_1'y_2'\cdots y_n'=a_0'y_1y_2\cdots y_n\tag{14}\]
gewinnen. Sie ist auch leicht aus der ersten Gleichung \Go{or-eq-367-7}{(7)} ableitbar.

Für die beiden kogredienten Größenpaare \(x_i\), \(y_i\) und \(x_k\), \(y_k\) gilt:
\[\EqKey{or-eq-371-15}x_iy_k-y_ix_k=s(x_i'y_k'-y_i'x_k').\tag{15}\]
Über den zweigliedrigen Ausdruck \((x_iy_k-y_ix_k)\) hat man also den Satz, \emph{daß der transformierte Ausdruck gleich dem Produkte des ursprünglichen und der \((-1)^{\text{ten}}\) Potenz der Substitutionsdeterminante \(s\) ist.} Hieraus ergibt sich eine grundlegende Eigenschaft der Diskriminante \(D\) der Form \(f(x,y)\). Zunächst gilt für das in \Go{or-eq-329-1}{(1)}, \Go{or-f-FR1-108}{S. 108}, erklärte Differenzenprodukt \(P\):
\[(y_1y_2\cdots y_n)^{n-1}P=\prod_{i<k}(x_iy_k-y_ix_k),\]
wo sich das Produkt auf alle \(\frac{1}{2}n(n-1)\) zweigliedrigen Ausdrücke mit \(i<k\) bezieht. Ist \(P'\) das Differenzenprodukt der transformierten Form nach der Erklärung \Go{or-eq-329-1}{(1)}, \Go{or-f-FR1-108}{S. 108}, so gilt entsprechend:
\[(y_1'y_2'\cdots y_n')^{n-1}P'=\prod_{i<k}(x_i'y_k'-y_i'x_k').\]
Die Division dieser Gleichung durch die voraufgehende liefert wegen \Go{or-eq-370-14}{(14)} und \Go{or-eq-371-15}{(15)}:
\[\left(\frac{a_0'}{a_0s^{n}}\right)^{n-1}\frac{P'}{P}=s^{-1/2\,n(n-1)}.\]
Führen wir nach \Go{or-eq-335-12}{(12)}, \Go{or-f-FR1-110}{S. 110}, die Diskriminanten der ursprünglichen und der transformierten Form ein:
\[D=D(a_0,a_1,\cdots,a_n),\quad D'=D(a_0',a_1',\cdots,a_n'),\]
so ergibt sich:
\[\EqKey{or-eq-371-16}D(a_0',a_1',\cdots,a_n')=s^{n(n-1)}D(a_0,a_1,\cdots,a_n)\tag{16}\] \NFolio{FR1}{127}und damit der Satz: \emph{Die Diskriminante der transformierten Form ist gleich derjenigen der ursprünglichen Form, multipliziert mit der \(n(n-1)^{\text{ten}}\) Potenz der Substitutionsdeterminante \(s\).}

Ist \(g(x,y)\) eine zweite Form der gleichen Variablen \(x\), \(y\):
\[g(x,y)=b_0x^{m}+b_1x^{m-1}y+b_2x^{m-2}y^{2}+\cdots+b_my^{m},\tag{17}\]
so gehe diese durch die Substitution \Go{or-eq-366-3}{(3)} in \(\psi(x',y')=b_0'x'^{m}+\cdots\) über. An Stelle der \Go{or-f-FR1-113}{S. 113} ff. mit \(\beta_k\) bezeichneten Wurzeln der Funktion \(g(x,1)\) haben wir hier \(m\) Wertepaare \((\xi_k,\eta_k)\) zu gebrauchen, indem wir \(\beta_k=\frac{\xi_k}{\eta_k}\) setzen. Entsprechend der Gleichung \Go{or-eq-370-14}{(14)} gilt dann:
\[\EqKey{or-eq-372-18}b_0s^{m}\eta_1'\eta_2'\cdots\eta_m'=b_0'\eta_1\eta_2\cdots\eta_m\tag{18}\]
für die \(\eta_k\) und die transformierten Werte \(\eta_k'\). Für irgend ein Indexpaar \(i\), \(k\) haben wir aber wieder die Beziehung:
\[x_i\eta_k-y_i\xi_k=s(x_i'\eta_k'-y_i'\xi_k'),\tag{19}\]
so daß, wenn \(i\) die Indizes 1, 2, \(\cdots\), \(n\) und \(k\) die Indizes 1, 2, \(\cdots\), \(m\) durchläuft, die Gleichung gilt:
\[\EqKey{or-eq-372-20}\prod_{i,k}(x_i\eta_k-y_i\xi_k)=s^{mn}\prod_{i,k}(x_i'\eta_k'-y_i'\xi_k').\tag{20}\]
Für die nach \Go{or-eq-342-2}{(2)}, \Go{or-f-FR1-113}{S. 113}, zu erklärenden Resultanten:
\[R=R(a_0,a_1,\cdots|b_0,b_1,\cdots),\quad R'=R(a_0',a_1',\cdots|b_0',b_1',\cdots)\]
der beiden ursprünglichen Formen \(f(x,y)\), \(g(x,y)\) bzw. der beiden transformierten Formen \(\varphi(x',y')\), \(\psi(x',y')\) haben wir dann die Gleichungen:
\[\begin{aligned} (y_1y_2\cdots y_n)^{m}(\eta_1\eta_2\cdots\eta_m)^{n}R&=a_0^{m}b_0^{n}\prod_{i,k}(x_i\eta_k-y_i\xi_k),\\ (y_1'y_2'\cdots y_n')^{m}(\eta_1'\eta_2'\cdots\eta_m')^{n}R'&=a_0'^{m}b_0'^{n}\prod_{i,k}(x_i'\eta_k'-y_i'\xi_k'), \end{aligned}\]
woraus wir durch Division unter Benutzung von \Go{or-eq-370-14}{(14)}, \Go{or-eq-372-18}{(18)} und \Go{or-eq-372-20}{(20)} finden:
\[\EqKey{or-eq-372-21}R(a_0',a_1',\cdots|b_0',b_1',\cdots)=s^{mn}R(a_0,a_1,\cdots|b_0,b_1,\cdots).\tag{21}\]
Es besteht also der Satz: \emph{Die Resultante der beiden transformierten Formen oder kurz die „transformierte Resultante“ ist gleich der ursprünglichen Resultante, multipliziert mit der \(mn^{\text{ten}}\) Potenz der Substitutionsdeterminante \(s\).}

Hieran schließt sich folgende Erklärung: \emph{Eine Funktion \(J(a_0,\penalty300 a_1,\penalty300 \cdots,\penalty300 a_n)\) der Koeffizienten der binären Form \(f(x,y)\) heißt eine „Invariante“ dieser Form, falls sie die Gleichung befriedigt:}
\[\EqKey{or-eq-373-22}J(a_0',a_1',\cdots,a_n')=s^{\lambda}J(a_0,a_1,\cdots,a_n),\tag{22}\]
\emph{d. h. falls die Funktion, gebildet für die Koeffizienten der transformierten Form, gleich ist}\Fn{Es sei daran erinnert, daß die Gleichheit zweier Funktionen deren Identität bedeutet.} \emph{mit der ursprünglichen Funktion, multipliziert mit einer} \NFolio{FR1}{128}\emph{Potenz der Substitutionsdeterminante \(s\); der Exponent \(\lambda\) von \(s\) heißt das Gewicht der Invariante.} Die Diskriminante \(D\) ist eine rationale ganze Invariante des Gewichtes \(n(n-1)\). Für \(n\geqq 4\) haben wir in:
\[\frac{x_iy_k-y_ix_k}{x_iy_l-y_ix_l}:\frac{x_my_k-y_mx_k}{x_my_l-y_mx_l}=\frac{\alpha_i-\alpha_k}{\alpha_i-\alpha_l}:\frac{\alpha_m-\alpha_k}{\alpha_m-\alpha_l}\tag{23}\]
mit irgend vier verschiedenen Indizes \(i\), \(k\), \(l\), \(m\), einem sogenannten „\emph{Doppelverhältnis}“, eine einfachste „\emph{irrationale Invariante}“ vom Gewichte 0. Allgemein heißen die Invarianten vom Gewichte 0 auch „\emph{absolute Invarianten}“.

Übt man insbesondere die Substitution \(x=\alpha x'\), \(y=\alpha y'\) aus, so folgt aus \Go{or-eq-373-22}{(22)}:
\[J(\alpha^{n}a_0,\alpha^{n}a_1,\cdots,\alpha^{n}a_n)=\alpha^{2\lambda}J(a_0,a_1,\cdots,a_n).\]
Hieraus ergibt sich: \emph{Eine rationale ganze Invariante ist in den \(a_0\), \(a_1\), \(\cdots\), \(a_n\) homogen vom Grade \(\mu\), wo:}
\[\EqKey{or-eq-374-24}\mu n=2\lambda\tag{24}\]
\emph{gilt und also \(2\lambda\) positiv ganzzahlig und durch \(n\) teilbar ist.} Übt man weiter \(x=x'\), \(y=\delta y'\) aus, so folgt aus \Go{or-eq-373-22}{(22)}:
\[J(a_0,\delta a_1,\delta^{2}a_2,\cdots,\delta^{n}a_n)=\delta^{\lambda}J(a_0,a_1,\cdots,a_n).\]
Also besteht ferner der Satz: \emph{Eine rationale ganze Invariante ist als Funktion der \(a_0\), \(a_1\), \(\cdots\), \(a_n\) isobar und hat auch als solche das Gewicht \(\lambda\), so daß \(\lambda\) eine positive ganze Zahl ist.} Aus \(x=y'\), \(y=x'\) folgt:
\[\EqKey{or-eq-374-25}J(a_n,a_{n-1},\cdots,a_0)=(-1)^{\lambda}J(a_0,a_1,\cdots,a_n).\tag{25}\]
\emph{Eine rationale ganze Invariante bleibt bei Austausch von \(a_i\) mit \(a_{n-i}\) unverändert oder erfährt Zeichenwechsel, je nachdem das Gewicht gerade oder ungerade ist.} Weitere in dieser Richtung liegende Sätze bleiben vorbehalten.

Hat man zwei oder noch mehrere binäre Formen \(f(x,y)\), \(g(x,y)\), \(\cdots\) der gleichen Variablen \(x\), \(y\)\Fn{Man kann auch Formen \(f(x,y)\), \(g(\xi,\eta)\), \(\cdots\) verschiedener Variablenpaare zugrunde legen, die dann aber kogredient sein müssen.}, so gilt folgende Erklärung: \emph{Eine Funktion \(J(a_0,\penalty300 a_1,\penalty300 \cdots|b_0,\penalty300 b_1,\penalty300 \cdots)\) der Koeffizienten der binären Formen \(f(x,y)\), \(g(x,y)\), \(\cdots\) heißt eine „simultane Invariante“ dieser Formen, wenn sie die Gleichung befriedigt:}
\[\EqKey{or-eq-375-26}J(a_0',a_1',\cdots|b_0',b_1',\cdots)=s^{\lambda}J(a_0,a_1,\cdots|b_0,b_1,\cdots),\tag{26}\]
\emph{d. h. falls die Funktion, gebildet für die Koeffizienten der transformierten Formen, gleich ist mit der ursprünglichen Funktion, multipliziert mit einer Potenz der Substitutionsdeterminante \(s\); der Exponent \(\lambda\) heißt das Gewicht von \(J\), und im Falle \(\lambda=0\) heißt \(J\) eine „simultane absolute Invariante“.} Die Resultante \(R\) der beiden Formen \(f(x,y)\), \(g(x,y)\) ist eine simultane Invariante des Gewichtes \(mn\).

Setzt man im Falle einer rationalen ganzen Invariante in \Go{or-eq-375-26}{(26)} rechts für die ursprünglichen Koeffizienten ihre linearen homogenen Ausdrücke \NFolio{FR1}{129}in den transformierten Koeffizienten ein, so geht jeder Bestandteil von \(s^{\lambda}J\), der in jedem einzelnen der Systeme \(a_0,\penalty300 a_1,\penalty300 \cdots|b_0,\penalty300 b_1,\penalty300 \cdots\) homogen ist, in einen entsprechenden Ausdruck der linken Seite von \Go{or-eq-375-26}{(26)} über. Jeder solche Bestandteil ist also für sich eine Invariante. Es ist demnach keine Beschränkung der Allgemeinheit, wenn wir bei rationalen ganzen simultanen Invarianten annehmen, \emph{daß sie in den Koeffizienten jeder der zugrunde liegenden Formen homogen sind.}

Die Grade der zugrunde liegenden Formen \(f(x,y)\), \(g(x,y)\), \(\cdots\) mögen für den Augenblick durch \(n_1\), \(n_2\), \(\cdots\) bezeichnet werden. Eine vorgelegte rationale ganze Invariante sei in den Koeffizienten der Formen homogen von den Graden \(\mu_1\), \(\mu_2\), \(\cdots\). Dann ergibt sich wie oben der Satz: \emph{Zwischen den Gradzahlen \(n_1\), \(n_2\), \(\cdots\) der Formen, den Gradzahlen \(\mu_1\), \(\mu_2\), \(\cdots\) der Invariante und deren Gewicht \(\lambda\) besteht die Beziehung:}
\[\mu_1n_1+\mu_2n_2+\cdots=2\lambda.\tag{27}\]
Ebenso leicht findet man: \emph{Eine rationale ganze simultane Invariante hat auch als Funktion aller Koeffizienten \(a_i\), \(b_k\), \(\cdots\), zusammengenommen, wieder das Gewicht \(\lambda\), so daß \(\lambda\) eine positive ganze Zahl ist.} Auch den der Gleichung \Go{or-eq-374-25}{(25)} entsprechenden Satz wird man leicht aufstellen.

\Head{\SecKey{1.5-s2}\HeadMark{1.5-h378}{§ 2. Kovarianten binärer Formen}§ 2. Kovarianten binärer Formen.}
Der Begriff der Invariante ist einer wichtigen Verallgemeinerung fähig. Es sei zunächst wieder eine einzige binäre Form \(f(x,y)\) des Grades \(n\) vorgelegt. Wir denken dann eine Funktion \(K\) gebildet, die homogen vom Grade \(\nu\) in \(x\), \(y\) ist oder auch homogen von den Graden \(\nu\), \(\nu'\), \(\cdots\) in mehreren kogredienten Variablenpaaren \(x\), \(y\); \(\xi\), \(\eta\); \(\cdots\) mit Koeffizienten, die ganz und homogen vom Grade \(\mu\) in den \(a_0\), \(a_1\), \(\cdots\), \(a_n\) aufgebaut sein sollen. \emph{Eine solche Funktion soll als eine „rationale ganze Kovariante“ oder kurz als eine „Kovariante“ der Form \(f(x,y)\) bezeichnet werden, wenn sie die Gleichung:}
\[\EqKey{or-eq-379-1}K(x',y'|\xi',\eta'|\cdots|a_0',a_1',\cdots,a_n')=s^{\lambda}K(x,y|\xi,\eta|\cdots|a_0,a_1,\cdots,a_n)\tag{1}\]
\emph{befriedigt, d. h. falls die Funktion, gebildet für die transformierten Variablenpaare und die Koeffizienten der transformierten Form \(\varphi(x'\,y')\), abgesehen vom Faktor \(s^{\lambda}\) gleich der Funktion, gebildet für die ursprünglichen Paare und die Koeffizienten von \(f(x,y)\) ist.} Man wird diese Erklärung sofort auf „\emph{simultane Kovarianten}“ mehrerer Formen \(f(x,y)\), \(g(x,y)\), \(\cdots\) ausdehnen, die dann in den Koeffizienten jeder dieser Formen ganz und homogen sein sollen und entsprechend \Go{or-eq-379-1}{(1)} der Bedingung genügen:
\[\begin{aligned} &K(x',y'|\xi',\eta'|\cdots|a_0',a_1',\cdots|b_0',b_1',\cdots|\cdots)\\ &=s^{\lambda}K(x,y|\xi,\eta|\cdots|a_0,a_1,\cdots|b_0,b_1,\cdots|\cdots). \end{aligned}\tag{2}\]
Der Exponent \(\lambda\) heißt wieder das \emph{Gewicht} der Kovariante.

Die Formen \(f(x,y)\), \(g(x,y)\), \(\cdots\) mögen die Grade \(n_1\), \(n_2\), \(\cdots\) haben, und \(K\) möge in den Koeffizienten dieser Formen die Grade \(\mu_1\), \(\mu_2\), \(\cdots\) sowie in den Variablenpaaren die Grade \(\nu\), \(\nu'\), \(\cdots\) aufweisen. Dann lehrt, wie \Go{or-f-FR1-128}{S. 128}, \NFolio{FR1}{130}die Substitution \(x=\alpha x'\), \(x\Sic{27}=\alpha y'\), \emph{daß zwischen den genannten Gradzahlen und dem Gewichte der simultanen Kovariante die Beziehung besteht:}
\[\EqKey{or-eq-380-3}\mu_1n_1+\mu_2n_2+\cdots=2\lambda+\nu+\nu'+\cdots.\tag{3}\]
Um eine entsprechende Folgerung aus der Ausübung der Substitution \(x=x'\), \(y=\delta y'\) zu ziehen, erteilen wir der ersten Variablen jeden Paares das Gewicht 0, der zweiten aber Gewicht \(-1\). Dann besteht der Satz: \emph{Das Gewicht \(\lambda\) der simultanen Kovariante ist zugleich ihr Gewicht als Funktion ihrer gesamten Argumente zusammengenommen.} Mittels der Substitution \(x=y'\), \(y=x'\) folgert man endlich:
\[\EqKey{or-eq-380-4}\begin{aligned} K(y,x|\eta,\xi|\cdots|a_{n_1},a_{n_1-1},\cdots|b_{n_2},b_{n_2-1},\cdots|\cdots)&\\ =(-1)^{\lambda}K(x,y|\xi,\eta|\cdots|a_0,a_1,\cdots|b_0,b_1,\cdots|\cdots).& \end{aligned}\tag{4}\]
Der Fall einer einzigen gegebenen Form ist hier immer mit eingeschlossen. Die gegebenen Formen sind selbst Kovarianten des Gewichtes 0. Die in \Go{or-1.5-s1}{§ 1} betrachteten Invarianten sind für \(\nu=0\), \(\nu'=0\), \(\cdots\) gleichfalls mit einbegriffen.

Wichtige Beispiele von Kovarianten werden durch die schon \Go{or-f-FR1-41}{S. 41} erwähnten \emph{Polaren} der Form \(f(x,y)\) geliefert. Sind wie eben \(x\), \(y\) und \(\xi\), \(\eta\) kogredient, so gehen, unter \(t\) eine neue Variable verstanden, \(x+t\xi\), \(y+t\eta\) durch die Substitution in \(x'+t\xi'\), \(y'+t\eta'\) über, so daß aus \Go{or-eq-367-4}{(4)}, \Go{or-f-FR1-125}{S. 125}, folgt:
\[f(x+t\xi,y+t\eta)=\varphi(x'+t\xi',y'+t\eta').\]
Entwickelt man hier beiderseits nach der Taylorschen Formel \Go{or-eq-129-3}{(3)}, \Go{or-f-FR1-39}{S. 39}, so folgt:
\[\sum_{\mu,\nu}t^{\mu+\nu}\frac{\xi^{\mu}\eta^{\nu}}{\mu!\,\nu!}D_{\mu,\nu}f(x,y)=\sum_{\mu,\nu}t^{\mu+\nu}\frac{\xi'^{\mu}\eta'^{\nu}}{\mu!\,\nu!}D_{\mu,\nu}\varphi(x',y'),\quad \mu+\nu\leqq n.\]
Ordnet man rechts und links nach abfallenden Potenzen von \(t\) und setzt die beiden Koeffizienten von \(t^{k}\) einander gleich, so ergibt sich:
\[\EqKey{or-eq-381-5}\sum_{\nu=0}^{k}\frac{\xi^{k-\nu}\eta^{\nu}}{(k-\nu)!\,\nu!}D_{k-\nu,\nu}f(x,y)=\sum_{\nu=0}^{k}\frac{\xi'^{k-\nu}\eta'^{\nu}}{(k-\nu)!\,\nu!}D_{k-\nu,\nu}\varphi(x'\,y').\tag{5}\]
Man bezeichnet den hier links stehenden Ausdruck als \emph{die \(k^{\text{te}}\) Polare der Form \(f(x,y)\)}, wobei jedoch der Zusatz eines numerischen Faktors vorbehalten bleibt\Fn{Vgl. \Go{or-f-FR1-41}{S. 41} und Gleichung \Go{or-eq-138-14}{(14)}, \Go{or-f-FR1-42}{S. 42}.}. Die Gleichung \Go{or-eq-381-5}{(5)} bringt dann folgenden Satz zum Ausdruck: \emph{Die \(k^{\text{te}}\) Polare der Form \(f(x,y)\) vom Grade \(n\) ist eine Kovariante:}
\[\EqKey{or-eq-381-6}K(x,y|\xi,\eta|a_0,a_1,\cdots,a_n)=\sum_{\nu=0}^{k}\frac{\xi^{k-\nu}\eta^{\nu}}{(k-\nu)!\,\nu!}D_{k-\nu,\nu}f(x,y)\tag{6}\]
\emph{vom Grade \((n-k)\) in den \(x\), \(y\), vom Grade \(k\) in den \(\xi\), \(\eta\), linear in den \(a_0\), \(a_1\), \(\cdots\), \(a_n\) und endlich vom Gewichte 0.} In den beiden Extremfällen \(k=0\) und \(k=n\) erhalten wir die Formen \(f(x,y)\) und \(f(\xi,\eta)\) wieder.

\NFolio{FR1}{131}Schreiben wir die partiellen Ableitungen zweiter Ordnung der Formen \(f(x,y)\) und \(\varphi(x',y')\) in bezug auf ihre Argumente kurz \(f''_{xx}\), \(f''_{xy}\), \(\cdots\), \(\varphi''_{y'y'}\), so ergibt sich aus \Go{or-eq-381-5}{(5)} für \(k=2\):
\[\EqKey{or-eq-382-7}f''_{xx}\xi^{2}+2f''_{xy}\xi\eta+f''_{yy}\eta^{2}=\varphi''_{x'x'}\xi'^{2}+2\varphi''_{x'y'}\xi'\eta'+\varphi''_{y'y'}\eta'^{2}.\tag{7}\]
Fassen wir die linke Seite dieser Gleichung als eine quadratische Form der \(\xi\), \(\eta\), so geht diese Form durch unsere lineare Substitution in die rechts stehende Form der transformierten Variablen \(\xi'\), \(\eta'\) über. Die nach \Go{or-eq-335-13}{(13)}, \Go{or-f-FR1-110}{S. 110}, zu berechnende Diskriminante \(D\) der in \Go{or-eq-382-7}{(7)} links stehenden quadratischen Form ist nach dem an die Gleichung \Go{or-eq-371-16}{(16)}, \Go{or-f-FR1-126}{S. 126}, angeschlossenen Satze eine Invariante des Gewichtes 2. Sie enthält noch die \(x\), \(y\) und liefert uns demnach eine Kovariante \(K(x,\penalty300 y|a_0,\penalty300 a_1,\penalty300 \cdots,\penalty300 a_n)\) der Form \(f(x,y)\) vom Gewichte 2. Heben wir den in allen beiden Gliedern von \(D\) auftretenden Faktor \(-4\) fort, so gelangen wir zu einer Form \(H(x,y)\), die als zweireihige Determinante:
\[\EqKey{or-eq-382-8}H(x,y)=\begin{vmatrix} \frac{\partial^{2}f}{\partial x^{2}},&\frac{\partial^{2}f}{\partial x\partial y}\\[7pt] \frac{\partial^{2}f}{\partial y\partial x},&\frac{\partial^{2}f}{\partial y^{2}} \end{vmatrix}\tag{8}\]
geschrieben werden kann und nach \Sp{Hesse} als „\emph{Hessesche Determinante}“ der Form \(f(x,y)\) bezeichnet wird. Wir notieren somit den Satz: \emph{Die Hessesche Determinante \(H(x,y)\) einer binären Form \(n^{\text{ten}}\) Grades ist eine Kovariante des Grades \((2n-4)\) in den \(x\), \(y\), des Grades 2 in den Koeffizienten \(a_0\), \(a_1\), \(\cdots\), \(a_n\) und des Gewichtes 2.}

Sind \(f'_x\), \(f'_y\), \(\varphi'_{x'}\), \(\varphi'_{y'}\) die partiellen Ableitungen erster Ordnung von \(f(x,y)\) und \(\varphi(x',y')\) nach ihren Argumenten, so folgt aus \Go{or-eq-381-5}{(5)} für \(k=1\):
\[f'_x\xi+f'_y\eta=\varphi'_{x'}\xi'+\varphi'_{y'}\eta'.\tag{9}\]
Entsprechend folgt für eine zweite Form \(g(x,y)\) und ihre transformierte Form \(\psi(x',y')\):
\[g'_x\xi+g'_y\eta=\psi'_{x'}\xi'+\psi'_{y'}\eta'.\tag{10}\]
Die linken Seiten dieser beiden Gleichungen fassen wir als lineare Formen der \(\xi\), \(\eta\), die durch die auf \(\xi\), \(\eta\) auszuübende Substitution \Go{or-eq-366-3}{(3)}, \Go{or-f-FR1-124}{S. 124}, in die rechts stehenden Formen übergehen. Die Resultante \((f'_xg'_y-f'_yg'_x)\) beider Formen ist nach \Go{or-eq-372-21}{(21)}, \Go{or-f-FR1-127}{S. 127}, eine Invariante vom Gewichte 1. Als Funktion der \(x\), \(y\) gewinnen wir demnach in:
\[\EqKey{or-eq-383-11}Q(x,y)=\begin{vmatrix} \frac{\partial f}{\partial x},&\frac{\partial f}{\partial y}\\[7pt] \frac{\partial g}{\partial x},&\frac{\partial g}{\partial y} \end{vmatrix}\tag{11}\]
eine als „\emph{Funktionaldeterminante}“ der Formen \(f(x,y)\), \(g(x,y)\) zu bezeichnende Kovariante von \(f(x,y)\), \(g(x,y)\). Sind die Grade dieser Formen wieder \(n_1\) und \(n_2\), so gelangt man zu dem Satze: \emph{Die Funktionaldeterminante \(Q(x,y)\) der beiden Formen \(f(x,y)\) und \(g(x,y)\) ist eine simultane Kovariante} \NFolio{FR1}{132}\emph{des Grades \((n_1+n_2-2)\) in \(x\), \(y\), des ersten Grades sowohl in den Koeffizienten \(a_i\) wie in den \(b_k\) sowie des Gewichtes \(\lambda=1\).}

Zur Aufstellung von Kovarianten ist hier ein Prinzip angewandt, das noch etwas allgemeiner ausgesprochen werden soll. Es sei zu einer Anzahl gegebener Formen \(f(x,y)\), \(g(x,y)\), \(\cdots\) ein System von Kovarianten \(K_1\), \(K_2\), \(\cdots\) mit den Gewichten \(\lambda_1\), \(\lambda_2\), \(\cdots\) bereits hergestellt. Dann gelten bei Transformation durch die Substitution \Go{or-eq-366-3}{(3)}, \Go{or-f-FR1-124}{S. 124}, die kurz durch:
\[K_1'=s^{\lambda_1}K\Sic{28},\quad K_2'=s^{\lambda_2}K_2,\cdots\tag{12}\]
zu bezeichnenden Gleichungen. Bildet man nun für die Formen \(K_1\), \(K_2\), \(\cdots\) erneut eine simultane Kovariante \(K\) vom Gewichte \(\lambda\), so hat man zu berücksichtigen, daß die Koeffizienten der einzelnen transformierten Kovariante \(K_i'\) nicht unmittelbar gleich den entsprechend gebauten Ausdrücken in den Koeffizienten von \(f(x,y)\), \(g(x,y)\), \(\cdots\) sind, sondern daß noch der gemeinsame Faktor \(s^{\lambda_i}\) auftritt. Ist demnach \(K\) in den Koeffizienten der \(K_1\), \(K_2\), \(\cdots\) homogen von den Graden \(\mu_1\), \(\mu_2\), \(\cdots\), \emph{so ist zwar \(K\) auch wieder eine Kovariante der ursprünglichen Formen \(f(x,y)\), \(g(x,y)\), \(\cdots\), aber als solche hat sie das Gewicht:}
\[\lambda+\mu_1\lambda_1+\mu_2\lambda_2+\cdots.\tag{13}\]

\Head{\SecKey{1.5-s3}\HeadMark{1.5-h385}{§ 3. Beispiel der binären kubischen Form}§ 3. Beispiel der binären kubischen Form.}
Das erste lehrreiche Beispiel zu den allgemeinen Ausführungen der beiden voraufgehenden Paragraphen liefert der Fall einer binären kubischen Form. Wir schreiben eine solche Form zur Vereinfachung der aufzustellenden Gleichungen mit Binomialkoeffizienten (vgl. \Go{or-f-FR1-30}{S. 30}):
\[\EqKey{or-eq-386-1}f(x,y)=a_0x^{3}+3a_1x^{2}y+3a_2xy^{2}+a_3y^{3}\tag{1}\]
und wollen, so oft in den Gliedern einer zu bildenden Invariante oder Kovariante eine ganze Zahl als gemeinsamer Faktor auftritt, diesen Faktor einfach fortlassen, da es im wesentlichen nur auf die Ausdrücke in den Variablen \(x\), \(y\) und den Koeffizienten \(a_0\), \(a_1\), \(a_2\), \(a_3\) ankommt.

So lassen wir z. B. bei Bildung der zu \Go{or-eq-386-1}{(1)} gehörenden \emph{Hesseschen Form \(H(x,y)\)} aus allen Elementen der zweireihigen Hesseschen Determinante \Go{or-eq-382-8}{(8)}, \Go{or-f-FR1-131}{S. 131}, den sich einstellenden Faktor 6 fort und finden:
\[\EqKey{or-eq-387-2}H(x,y)=\begin{vmatrix} a_0x+a_1y,&a_1x+a_2y\\ a_1x+a_2y,&a_2x+a_3y \end{vmatrix},\tag{2}\]
oder ausführlich geschrieben:
\[\EqKey{or-eq-387-3}H(x,y)=b_0x^{2}+b_1xy+b_2y^{2},\tag{3}\]
wo die Koeffizienten \(b\) die Bedeutung haben:
\[\EqKey{or-eq-387-4}b_0=a_0a_2-a_1^{2},\quad b_1=a_0a_3-a_1a_2,\quad b_2=a_1a_3-a_2^{2}.\tag{4}\]
Die \(b_0\), \(b_1\), \(b_2\) sind also die drei zweireihigen Determinanten der Matrix:
\[\begin{array}{lll} a_0,&a_1,&a_2\\ a_1,&a_2,&a_3 \end{array}\] \NFolio{FR1}{133}und befriedigen demnach (vgl. \Go{or-f-FR1-53}{S. 53}) die beiden Gleichungen:
\[\EqKey{or-eq-387-5}b_0a_2-b_1a_1+b_2a_0=0,\quad b_0a_3-b_1a_2+b_2a_1=0.\tag{5}\]

Die Diskriminante \(D=b_1^{2}-4b_0b_2\) der Form \Go{or-eq-387-3}{(3)} ist nach \Go{or-1.5-s2}{§ 2} eine Invariante:
\[\EqKey{or-eq-388-6}D=(a_0a_3-a_1a_2)^{2}-4(a_0a_2-a_1^{2})(a_1a_3-a_2^{2})\tag{6}\]
der kubischen Form \Go{or-eq-386-1}{(1)}. Nach Zusatz des Faktors \(-27\) liefert sie die auf Grund von \Go{or-eq-335-14}{(14)}, \Go{or-f-FR1-110}{S. 110}, anzusetzende Diskriminante der kubischen Form \Go{or-eq-386-1}{(1)}\Fn{Man übersehe bei der Prüfung nicht, daß die Form \Go{or-eq-386-1}{(1)} mit Binomialkoeffizienten geschrieben ist.}. Es ist demnach statthaft, auch sogleich die in \Go{or-eq-388-6}{(6)} gegebene Invariante \(D\) als \emph{Diskriminante der kubischen Form} \Go{or-eq-386-1}{(1)} zu benutzen. Die Gemeinschaft der Diskriminanten für die Formen \Go{or-eq-386-1}{(1)} und \Go{or-eq-387-2}{(2)} aber ergibt den Satz: \emph{Die Hessesche Form \(H(x,y)\) ist stets und nur dann das Quadrat einer linearen Form, wenn die kubische Form \Go{or-eq-386-1}{(1)} mindestens zwei gleiche Linearfaktoren hat.}

Eine weitere Kovariante ist nach \Go{or-1.5-s2}{§ 2} die \emph{Funktionaldeterminante} der beiden Formen \Go{or-eq-386-1}{(1)} und \Go{or-eq-387-3}{(3)}, die vom Faktor 3 befreit die Gestalt hat:
\[Q(x,y)=\begin{vmatrix} a_0x^{2}+2a_1xy+a_2y^{2},&2b_0x+b_1y\\ a_1x^{2}+2a_2xy+a_3y^{2},&b_1x+2b_2y \end{vmatrix}\tag{7}\]
oder ausführlich geschrieben:
\[\EqKey{or-eq-389-8}Q(x,y)=c_0x^{3}+3c_1x^{2}y+3c_2xy^{2}+c_3y^{3},\tag{8}\]
wo die Koeffizienten die Bedeutung haben:
\[\left\{\begin{aligned} c_0&=a_0^{2}a_3-3a_0a_1a_2+2a_1^{3},\\ c_1&=a_0a_1a_3-2a_0a_2^{2}+a_1^{2}a_2,\\ c_2&=-a_0a_2a_3+2a_1^{2}a_3-a_1a_2^{2},\\ c_3&=-a_0a_3^{2}+3a_1a_2a_3-2a_2^{3}. \end{aligned}\right.\tag{9}\]

Die Gewichte von \(H\), \(D\), \(Q\) stellt man nach den Regeln von \Go{or-1.5-s2}{§ 2} leicht fest. Geht die Form \(f(x,y)\) bei Transformation durch eine lineare Substitution \Go{or-eq-366-3}{(3)}, \Go{or-f-FR1-124}{S. 124}, der Determinante \(s\) in die Form \(f'(x',y')\) über, so gelten für die zu \(f'\) gehörenden \(H'\), \(D'\) und \(Q'\) die Gleichungen:
\[\EqKey{or-eq-390-10}f'=f,\quad H'=s^{2}H,\quad Q'=s^{3}Q,\quad D'=s^{6}D.\tag{10}\]

Verschwindet \(H(x,y)\) identisch, ohne daß dasselbe von \(f(x,y)\) gilt, so hat die kubische Gleichung \(f(x,1)=0\) drei gleiche Wurzeln oder \(f(x,y)\) ist der Kubus einer linearen Form, wie man leicht beweist. Verschwindet \(D\), ohne daß \(H(x,y)\) identisch verschwindet, so hat die Gleichung \(f(x,1)=0\) eine Doppelwurzel, die man durch einen rationalen Divisionsprozeß berechnen kann. Es sei demnach weiterhin \(D\neq 0\) vorausgesetzt. Gilt dann \(b_0=0\), \(b_2=0\), so ist sicher \(b_1\neq 0\), so daß aus \Go{or-eq-387-5}{(5)} sich \(a_1=0\), \(a_2=0\) ergibt: \emph{Hat die Hessesche Form die Gestalt \(H(x,y)=b_2\Sic{29}xy\), so} \NFolio{FR1}{134}\emph{hat die gegebene kubische Form die Gestalt \(f(x,y)=a_0x^{3}+a_3y^{3}\) und kann durch Einführung der neuen Variablen:}
\[x'=\sqrt[3]{a_0}x,\quad y'=\sqrt[3]{a_3}y\]
\emph{in die besonders einfache Gestalt:}
\[\EqKey{or-eq-391-11}f'(x',y')=x'^{3}+y'^{3}\tag{11}\]
\emph{übergeführt werden, die man als die „kanonische Gestalt“ der binären kubischen Form bezeichnet.}

Es gilt der Satz, \emph{daß, wenn \(D\neq 0\) ist, die kanonische Gestalt \Go{or-eq-391-11}{(11)} stets mittels einer linearen Substitution erreichbar ist.} Wir brauchen dies nur noch zu zeigen, wenn mindestens eine der Größen \(b_0\), \(b_2\) von 0 verschieden ist, und nehmen \(b_0\neq 0\) an, da andernfalls der Austausch von \(x\) mit \(y\) und von \(a_i\) mit \(a_{3-i}\) zu dieser Annahme hinführt. Wir führen nun die neuen Variablen \(x'\), \(y'\) so ein:
\[\EqKey{or-eq-392-12}x'=\alpha\left(b_0x+\frac{b_1-\sqrt{D}}{2}y\right),\quad y'=\delta\left(b_0x+\frac{b_1+\sqrt{D}}{2}y\right),\tag{12}\]
wobei die Quadratwurzel der Diskriminante \(\sqrt{D}\) unter den beiden Möglichkeiten beliebig, aber fest ausgesucht sein soll und die Faktoren \(\alpha\), \(\delta\) noch verfügbar sind. Zufolge \Go{or-eq-392-12}{(12)} gilt:
\[\EqKey{or-eq-392-13}x'y'=\alpha\delta b_0H(x,y),\tag{13}\]
so daß für die Hessesche Kovariante der transformierten Form \(b_0'=0\), \(b_2'=0\) und also für die transformierte Form \(f'(x',y')=a_0'x'^{3}+a_3'y'^{3}\) gilt. Durch richtige Auswahl der Faktoren \(\alpha\), \(\delta\) erzielt man dann aber unmittelbar die kanonische Gestalt \Go{or-eq-391-11}{(11)}.

Wir berechnen nun zunächst nach den Regeln \Go{or-eq-387-2}{(2)} ff. die Kovarianten der kanonischen Form \Go{or-eq-391-11}{(11)} und finden:
\[H'(x',y')=x'y',\quad D'=1,\quad Q'(x',y')=x'^{3}-y'^{3}.\tag{14}\]
Die Regeln \Go{or-eq-390-10}{(10)} führen uns also zur Kenntnis der Gleichungen:
\[\EqKey{or-eq-393-15}x'^{3}+y'^{3}=f,\quad x'^{3}-y'^{3}=s^{3}Q,\quad x'y'=s^{2}H,\quad 1=s^{6}D.\tag{15}\]
Rechnet man die Substitution \Go{or-eq-392-12}{(12)} durch Lösung nach \(x\) und \(y\) auf die Gestalt \Go{or-eq-366-3}{(3)}, \Go{or-f-FR1-124}{S. 124}, um, so findet sich für die Determinante \(s\) der Ausdruck:
\[\EqKey{or-eq-393-16}s=\frac{1}{\alpha\delta b_0\sqrt{D}}.\tag{16}\]
Durch Vergleich der Gleichung \Go{or-eq-392-13}{(13)} mit der dritten Gleichung \Go{or-eq-393-15}{(15)} folgt weiter:
\[\alpha\delta b_0=s^{2}=\frac{1}{\alpha^{2}\delta^{2}b_0^{2}D},\quad \alpha^{3}\delta^{3}b_0^{3}D=1,\]
so daß wir aus \Go{or-eq-393-16}{(16)} durch Erheben zur dritten Potenz finden:
\[s^{3}=\frac{1}{\alpha^{3}\delta^{3}b_0^{3}D\sqrt{D}}=\frac{1}{\sqrt{D}},\tag{17}\] \NFolio{FR1}{135}wo \(\sqrt{D}\) dieselbe Bedeutung wie in \Go{or-eq-393-16}{(16)} und \Go{or-eq-392-12}{(12)} hat. Aus \Go{or-eq-393-15}{(15)} folgt nun weiter:
\[2x'^{3}=f+\frac{Q}{\sqrt{D}},\quad 2y'^{3}=f-\frac{Q}{\sqrt{D}}.\tag{18}\]
Multipliziert man diese Gleichungen und drückt \(4x'^{3}y'^{3}\) mittels der beiden letzten Gleichungen \Go{or-eq-393-15}{(15)} durch \(H\) und \(D\) aus, so folgt: \emph{Zwischen der kubischen Form \(f(x,y)\), ihren beiden Kovarianten \(H(x,y)\), \(Q(x,y)\) und ihrer Diskriminante \(D\) besteht die identische Gleichung:}
\[\EqKey{or-eq-393-19}4H^{3}-Df^{2}+Q^{2}=0.\tag{19}\]

Aus \Go{or-eq-392-12}{(12)} ergibt sich:
\[x'^{3}\pm y'^{3}=(\alpha^{3}\pm\delta^{3})b_0^{3}x^{3}+\cdots,\]
und da sich hier rechts zufolge \Go{or-eq-393-15}{(15)} die Formen \(f(x,y)\) bzw. \(s^{3}Q\) einstellen müssen, so findet man:
\[\alpha^{3}+\delta^{3}=\frac{a_0}{b_0^{3}},\quad \alpha^{3}-\delta^{3}=\frac{c_0}{b_0^{3}\sqrt{D}}.\]
Für \(\alpha\) und \(\delta\) findet man demnach die Ausdrücke:
\[\EqKey{or-eq-394-20}\alpha=\frac{1}{b_0}\sqrt[3]{\frac{c_0+a_0\sqrt{D}}{2\sqrt{D}}},\quad \delta=\frac{1}{b_0}\sqrt[3]{\frac{-c_0+a_0\sqrt{D}}{2\sqrt{D}}},\tag{20}\]
wobei die Kubikwurzeln nach Belieben wählbar sind. In der Tat geht bei Änderung von \(x'\) und \(y'\) um multiplikative dritte Wurzeln der Einheit die kanonische Gestalt \Go{or-eq-391-11}{(11)} der binären kubischen Form nicht verloren.

Die Lösung der kubischen Gleichung oder, was auf dasselbe hinausläuft, die Zerlegung der kubischen Form in Linearfaktoren ist in den vorstehenden Entwicklungen bereits im wesentlichen enthalten. Ist \(\varepsilon\) die komplexe dritte Wurzel der Einheit \(\frac{-1+i\sqrt{3}}{2}\), so hat man als Zerlegung der kanonischen Form:
\[f'(x',y')=\prod_{k=0}^{2}(\varepsilon^{k}x'+\varepsilon^{-k}y').\tag{21}\]
Also ergibt sich aus \Go{or-eq-392-12}{(12)} als Zerlegung der ursprünglichen Form:
\[f(x,y)=\prod_{k=0}^{2}\left[\varepsilon^{k}\alpha\left(b_0x+\frac{b_1-\sqrt{D}}{2}y\right)+\varepsilon^{-k}\delta\left(b_0x+\frac{b_1+\sqrt{D}}{2}y\right)\right],\tag{22}\]
wo \(\alpha\) und \(\delta\) durch \Go{or-eq-394-20}{(20)} gegeben sind\Fn{Man spezialisiere die Formeln des Textes für die Form: \[f(x,y)=x^{3}+pxy^{2}+qy^{3},\] Man hat hier \(a_0=1\), \(b_0=\frac{1}{3}p\), \(b_1=q\), \(c_0=q\), \(D=q^{2}+\frac{4}{27}p^{3}\).}.

Durch Rückgang auf die kanonische Form \Go{or-eq-391-11}{(11)} können wir noch einen später gelegentlich zu verwendenden Satz über Darstellung aller Kovarianten von \(f(x,y)\) beweisen. Es sei \(K(x,\penalty300 y|a_0,\penalty300 a_1,\penalty300 \cdots)\) irgend eine Kovariante \NFolio{FR1}{136}des Grades \(\mu\) in den \(a_0\), \(a_1\), \(\cdots\), des Grades \(\nu\) in \(x\), \(y\) und des Gewichtes \(\lambda\). Dann gilt nach \Go{or-eq-380-3}{(3)}, \Go{or-f-FR1-130}{S. 130}:
\[\EqKey{or-eq-396-23}3\mu=2\lambda+\nu.\tag{23}\]
Für die entsprechend zur kanonischen Form \Go{or-eq-391-11}{(11)} gehörenden\Sic{30} Kovariante \(K'\) gilt dann:
\[\EqKey{or-eq-396-24}K'=K'(x',y')=s^{\lambda}K(x,y|a_0,a_1,\cdots).\tag{24}\]
Die Koeffizienten von \(K'\) sind, da die Form \Go{or-eq-391-11}{(11)} keine unbestimmte Koeffizienten \(a_0'\), \(a_1'\), \(\cdots\) mehr hat, konstant und gleich entsprechenden konstanten Koeffizienten des Ausdrucks von \(K\) in den \(a_0\), \(a_1\), \(\cdots\). Ist insbesondere \(K\) eine ganzzahlige Funktion ihrer Argumente \(x\), \(y\), \(a_0\), \(a_1\), \(\cdots\), so ist \(K'\) eine ganzzahlige Funktion von \(x'\), \(y'\).

\(K'\) bleibt unverändert bei Ausübung der Substitution \(x'=\varepsilon x''\), \(y'=\varepsilon^{2}y''\), die \(f'\) in sich überführt und \(s=1\) hat. Hieraus folgt leicht, daß \(K'\) nur Glieder mit \((x'y')^{l}x'^{3m}\) oder \((x'y')^{l}y'^{3m}\) aufweisen kann. Bei Austausch von \(x'\) und \(y'\) nimmt \(K'\) nach \Go{or-eq-380-4}{(4)}, \Go{or-f-FR1-130}{S. 130}, den Faktor \((-1)^{\lambda}\) an. Also hat \(K'\) nur Glieder mit:
\[(x'y')^{l}(x'^{3m}\pm y'^{3m}),\]
wo das obere oder untere Zeichen gilt, je nachdem \(\lambda\) gerade oder ungerade ist. Nun ist aber \((x'^{3m}+y'^{3m})\) eine ganze ganzzahlige symmetrische Funktion von \(x'^{3}\), \(y'^{3}\), während \((x'^{3m}-y'^{3m})\) das Produkt einer solchen Funktion mit \((x'^{3}-y'^{3})\) ist. Eine ganze ganzzahlige symmetrische Funktion von \(x'^{3}\), \(y'^{3}\) ist aber nach \Go{or-f-FR1-107}{S. 107} als ganze ganzzahlige Funktion von \((x'y')^{3}\) und \((x'^{3}+y'^{3})\) darstellbar. Also gilt für gerades \(\lambda\) der Ansatz:
\[K'=\sum_{l,m}A_{l,m}(x'y')^{l}(x'^{3}+y'^{3})^{m}\tag{25}\]
und für ungerades \(\lambda\):
\[K'=(x'^{3}-y'^{3})\sum_{l,m}A_{l,m}(x'y')^{l}(x'^{3}+y'^{3})^{m},\tag{26}\]
wo die \(A_{l,m}\) von den \(a_0\), \(a_1\), \(\cdots\) freie Konstante sind und insbesondere ganze Zahlen bedeuten, falls \(K\) eine ganzzahlige Funktion ist.

Wir gehen nun vermöge der Gleichungen \Go{or-eq-396-24}{(24)} und \Go{or-eq-393-15}{(15)} zu den ursprünglichen Formen \(K\), \(f\), \(\cdots\) zurück und drücken \(s\) durch \(D\) aus. Für gerades \(\lambda\) findet sich:
\[\EqKey{or-eq-398-27}K=\sum_{l,m}A_{l,m}D^{\frac{\lambda-2l}{6}}H^{l}f^{m},\quad 2l+3m=\nu,\tag{27}\]
während sich im Falle eines ungeraden \(\lambda\):
\[\EqKey{or-eq-398-28}K=Q\sum_{l,m}A_{l,m}D^{\frac{\lambda-2l-3}{6}}H^{l}f^{m},\quad 2l+3m=\nu-3\tag{28}\]
als Darstellung von \(K\) anschließt. Die hier auftretenden Exponenten von \(D\) sind notwendig ganze Zahlen. Bei geradem \(\lambda\) schreiben wir \(\lambda-2l=6k\) und haben, weil \(\lambda\) gerade ist, sicher in \(3k\) eine ganze Zahl. Indem wir \NFolio{FR1}{137}aber die mit dem Faktor 2 versehene zweite Gleichung \Go{or-eq-398-27}{(27)} zur Gleichung \Go{or-eq-396-23}{(23)} addieren, folgt:
\[3\mu+4l+6m=2\lambda+3\nu,\quad \mu-\nu+2m=\frac{2}{3}(\lambda-2l)=4k,\]
so daß auch \(4k\) und damit \(k\) eine ganze Zahl ist. Genau so verfährt man beim Exponenten \(k\) des Faktors \(D^{k}\) in der Summe \Go{or-eq-398-28}{(28)}.

Endlich ist leicht zu sehen, daß die Exponenten \(k\) von \(D\) keinesfalls negativ sein können. Käme nämlich z. B. in der Summe \Go{or-eq-398-28}{(28)} etwa \(k=-\varkappa\) als absolut größter negativer Exponent wirklich vor, so würde die Gleichung:
\[\EqKey{or-eq-399-29}K\cdot D^{\varkappa}=Q\sum_{l,m}A_{l,m}D^{k+\varkappa}H^{l}f^{m},\quad 2l+3m=\nu-3\tag{29}\]
identisch gelten. Sie müßte also z. B. auch bestehen, wenn wir \(a_0=0\), \(a_1=1\), \(a_2=0\), \(a_3=0\) setzen, was die Folge haben würde:
\[\EqKey{or-eq-399-30}D=0,\quad f=3x^{2}y,\quad H=-x^{2},\quad Q=2x^{3}.\tag{30}\]
Die Summe \Go{or-eq-399-29}{(29)} weist nun zwar keine negativen Potenzen von \(D\) mehr auf, dagegen finden sich eines oder mehrere von \(D\) freien\Sic{31} Glieder. Kommen mehrere Glieder ohne \(D\) vor, so können sich diese im Falle \Go{or-eq-399-30}{(30)} nicht aufheben, da sie verschiedene Exponenten von \(y\) und also von \(x\) haben. Die linke Seite von \Go{or-eq-399-29}{(29)} aber ist wegen \(D=0\) mit 0 identisch und also liegt ein Widerspruch vor. Wir haben damit den Satz gewonnen: \emph{Jede Kovariante \(\nu^{\text{ten}}\) Grades in den \(x\), \(y\) vom Gewichte \(\lambda\) ist als rationale ganze Funktion von \(D\), \(f\), \(H\) und \(Q\) darstellbar, und zwar im Falle eines geraden \(\lambda\) in der Gestalt:}
\[K=\sum_{l,m}A_{l,m}D^{k}H^{l}f^{m},\quad 2l+3m=\nu,\quad \lambda-2l=6k,\tag{31}\]
\emph{bei ungeradem \(\lambda\) aber in der Gestalt:}
\[K=Q\sum_{l,m}A_{l,m}D^{k}H^{l}f^{m},\quad 2l+3m=\nu-3,\quad \lambda-2l-3=6k,\tag{32}\]
\emph{wobei die \(A_{l,m}\) von den \(a_0\), \(a_1\), \(\cdots\) unabhängige Konstante sind und insbesondere ganzzahlig ausfallen, falls \(K\) selbst eine ganzzahlige Funktion ist.}

Die Invarianten sind für den Fall \(\nu=0\) einbegriffen. Für sie ergibt sich somit der besondere Satz: \emph{Jede rationale ganze Invariante der kubischen Form \(f(x,y)\) ist, abgesehen von einem konstanten Faktor, eine Potenz der Diskriminante \(D\).} So muß die Resultante von \(f(x,y)\) und \(H(x,y)\), die vom achten Grade in den \(a_0\), \(a_1\), \(\cdots\) ist, bis auf einen konstanten Faktor gleich dem Quadrate der Diskriminante sein.

Verschwindet \(D\), ohne daß \(H\) identisch verschwindet, so ist \(H\) das Quadrat einer linearen Form, \(Q\) ist bis auf einen konstanten Faktor deren Kubus und \(f\) hat \(H\) als Teiler. Als kanonische Gestalt der kubischen Form kann man in diesem Falle \(f'(x',y')=3x'^{2}y'\) gebrauchen [vgl. die Gleichungen \Go{or-eq-399-30}{(30)}]. Ist \(D=0\) und verschwindet \(H\) identisch, so verschwindet auch \(Q\) identisch, und \(f(x,y)\) ist der Kubus einer linearen Form.

\NFolio{FR1}{138}\Head{\SecKey{1.5-s4}\HeadMark{1.5-h402}{§ 4. Invarianten der binären biquadratischen Form}§ 4. Invarianten der binären biquadratischen Form.}
Zur Gewinnung der Invarianten einer binären biquadratischen Form, die wir wieder mit Binomialkoeffizienten schreiben:
\[\EqKey{or-eq-403-1}f(x,y)=a_0x^{4}+4a_1x^{3}y+6a_2x^{2}y^{2}+4a_3xy^{3}+a_4y^{4},\tag{1}\]
knüpfen wir an die sechs Ausdrücke \((x_iy_k-y_ix_k)\), die wir vom Zeichen abgesehen aus den vier Wurzeln der Form bilden können. Wir können diese sechs Ausdrücke in drei Paare derart anordnen, daß im einzelnen Paare alle vier Indizes 1, 2, 3, 4 vertreten sind. Die beiden Gleichungen \Go{or-eq-370-14}{(14)} und \Go{or-eq-371-15}{(15)}, \Go{or-f-FR1-126}{S. 126}, liefern uns daraufhin in:
\[\EqKey{or-eq-403-2}\left\{\begin{aligned} j_1&=a_0\frac{(x_1y_2-x_2y_1)(x_3y_4-x_4y_3)}{y_1y_2y_3y_4}=a_0(\alpha_1-\alpha_2)(\alpha_3-\alpha_4),\\ j_2&=a_0\frac{(x_1y_3-x_3y_1)(x_4y_2-x_2y_4)}{y_1y_2y_3y_4}=a_0(\alpha_1-\alpha_3)(\alpha_4-\alpha_2),\\ j_3&=a_0\frac{(x_1y_4-x_4y_1)(x_2y_3-x_3y_2)}{y_1y_2y_3y_4}=a_0(\alpha_1-\alpha_4)(\alpha_2-\alpha_3) \end{aligned}\right.\tag{2}\]
\emph{drei irrationale Invarianten des Gewichtes 2, deren Summe verschwindet:}
\[\EqKey{or-eq-403-3}j_1+j_2+j_3=0.\tag{3}\]

Gegenüber irgend einer Transposition (vgl. \Go{or-f-FR1-49}{S. 49}) der Wurzeln \(\alpha\) verhalten sich die drei Invarianten \Go{or-eq-403-2}{(2)} so, daß jedesmal eine Zeichenwechsel erfährt, während die beiden anderen sich austauschen und zugleich das Vorzeichen wechseln. Demnach werden sich bei allen 24 Permutationen der Wurzeln sowohl die drei Quadrate \(j_1^{2}\), \(j_2^{2}\), \(j_3^{2}\) wie auch die sechs Produkte:
\[\EqKey{or-eq-404-4}j_1^{2}j_2,\quad -j_1^{2}j_3,\quad j_2^{2}j_3,\quad -j_2^{2}j_1,\quad j_3^{2}j_1,\quad -j_3^{2}j_2\tag{4}\]
jeweils nur unter sich permutieren. Weder die Summe der drei Quadrate \(j_1^{2}\), \(j_2^{2}\), \(j_3^{2}\) noch die Summe der sechs Ausdrücke \Go{or-eq-404-4}{(4)} verschwindet identisch; denn man stellt leicht fest, daß diese Summen als ganze symmetrische Funktionen der Wurzeln bei Gebrauch der Bezeichnungen von \Go{or-f-FR1-99}{S. 99} ff. die Glieder höchster Ordnung:
\[\begin{gathered} j_1^{2}+j_2^{2}+j_3^{2}=a_0^{2}[2S(\alpha_1^{2}\alpha_2^{2})+\cdots],\\ j_1^{2}(j_2-j_3)+j_2^{2}(j_3-j_1)+j_3^{2}(j_1-j_2)=a_0^{3}[2S(\alpha_1^{3}\alpha_2^{3})+\cdots] \end{gathered}\]
aufweisen. Wir haben also hier zwei rationale ganze Invarianten der Grade 2 und 3 in den \(a_0\), \(a_1\), \(\cdots\) und der Gewichte 4 und 6 gewonnen, in denen wir auf Grund der Sätze von \Go{or-f-FR1-104}{S. 104} ff. insbesondere die Glieder \(72a_2^{2}\) und \(432a_2^{3}\) feststellen\Fn{Man übersehe nicht, daß die Form \Go{or-eq-403-1}{(1)} mit Binominalkoeffizienten\Sic{32} geschrieben ist.}. Um gemeinsame ganzzahlige Faktoren in den Ausdrücken dieser Invarianten fortzuheben, schreiben wir:
\[\EqKey{or-eq-404-5}\left\{\begin{gathered} j_1^{2}+j_2^{2}+j_3^{2}=24g_2,\\ (j_1-j_2)(j_2-j_3)(j_3-j_1)=432g_3 \end{gathered}\right.\tag{5}\] \NFolio{FR1}{139}als Erklärung für die weiterhin durch \(g_2\) und \(g_3\) zu bezeichnenden Invarianten, in deren Ausdrücken dann sicher die Glieder \(3a_2^{2}\) und \(-a_2^{3}\) festgestellt sind.

Um die fertigen Ausdrücke der Invarianten \(g_2\), \(g_3\) zu gewinnen, folgern wir aus der Homogeneität, dem Grade und dem Gewichte der \(g_2\), \(g_3\) unter Benutzung des durch die Gleichung \Go{or-eq-374-25}{(25)}, \Go{or-f-FR1-128}{S. 128}, dargestellten Gesetzes die Ansätze:
\[\EqKey{or-eq-405-6}\left\{\begin{aligned} g_2&=3a_2^{2}+\alpha a_0a_4+\beta a_1a_3,\\ g_3&=-a_2^{3}+\gamma a_0a_2a_4+\delta a_1a_2a_3+\varepsilon(a_0a_3^{2}+a_1^{2}a_4), \end{aligned}\right.\tag{6}\]
wo \(\alpha\), \(\beta\), \(\cdots\), \(\varepsilon\) noch zu bestimmende numerische Koeffizienten sind. Zu ihrer Bestimmung benutzen wir die Tatsache, daß jede unserer Invarianten absolut unveränderlich ist gegenüber der Substitution \(x=x'+y'\), \(y=y'\) der Determinante 1. Dabei sind die transformierten Koeffizienten durch:
\[\begin{gathered} a_0'=a_0,\quad a_1'=a_0+a_1,\quad a_2'=a_0+2a_1+a_2,\quad a_3'=a_0+3a_1+3a_2+a_3,\\ a_4'=a_0+4a_1+6a_2+4a_3+a_4 \end{gathered}\]
gegeben, so daß die beiden Gleichungen bestehen müssen:
\[g_k(a_0',a_1',\cdots,a_4')=g_k(a_0,a_1,\cdots,a_4).\]
Wir spezialisieren diese Gleichungen der Reihe nach für die drei Formen:
\[f(x,y)=x^{4},\quad 4x^{3}y+6x^{2}y^{2}+y^{4},\quad x^{4}+6x^{2}y^{2}+y^{4}\]
und finden die Gleichungen:
\[\begin{aligned} g_k(1,1,\cdots,1)&=g_k(1,0,0,\cdots,0),\\ g_k(0,1,3,6,11)&=g_k(0,1,1,0,1),\\ g_k(1,1,2,4,8)&=g_k(1,0,1,0,1) \end{aligned}\]
oder explizite bei Benutzung der Ansätze \Go{or-eq-405-6}{(6)}:
\[\begin{gathered} 3+\alpha+\beta=0,\quad 27+6\beta=3,\quad 12+8\alpha+4\beta=3+\alpha,\\ -1+\gamma+\delta+2\varepsilon=0,\quad -27+18\delta+11\varepsilon=-1+\varepsilon,\\ -8+16\gamma+8\delta+24\varepsilon=-1+\gamma. \end{gathered}\]
Die Lösung dieser Gleichungen liefert \(\alpha=+1\), \(\beta=-4\), \(\gamma=1\), \(\delta=2\), \(\varepsilon=-1\). \emph{Die binäre biquadratische Form \Go{or-eq-403-1}{(1)} hat die beiden rationalen Invarianten des Gewichtes 4 bzw. 6:}
\[\EqKey{or-eq-405-7}\left\{\begin{aligned} g_2&=a_0a_4-4a_1a_3+3a_2^{2},\\ g_3&=a_0a_2a_4+2a_1a_2a_3-a_2^{3}-a_0a_3^{2}-a_1^{2}a_4, \end{aligned}\right.\tag{7}\]
\emph{deren letzte auch als dreireihige Determinante geschrieben werden kann}\Fn{Die Invarianteneigenschaft der Größen \(g_2\), \(g_3\) ist 1845 von \Sp{Cayley} und \Sp{Boole} erkannt. Vgl. \Sp{Cayley}, „Collected mathematical papers“ (Cambridge 1888), Bd. 1, S. 80 ff.}:
\[g_3=\begin{vmatrix} a_0,&a_1,&a_2\\ a_1,&a_2,&a_3\\ a_2,&a_3,&a_4 \end{vmatrix}.\tag{8}\]

\NFolio{FR1}{140}Ist die Form \Go{or-eq-403-1}{(1)} nicht gerade das Quadrat einer Form zweiten Grades, so hat sie mindestens eine einfache Wurzel \((x_i,y_i)\). Gilt dabei \(y_i=0\), so ist der Koeffizient \(a_0=0\). Ist aber \(y_i\neq 0\), so gehen wir mittels der Substitution der Determinante 1:
\[x=x_ix'-y_i^{-1}y',\quad y=y_ix'\]
zu einer transformierten Form mit der Wurzel \((1,0)\) und also dem Koeffizienten \(a_0'=0\). Lassen wir die Indizes bei den Variablen gleich wieder fort, so ist die Form, die wir erhalten haben:
\[4a_1'x^{3}y+6a_2'x^{2}y^{2}+4a_3'xy^{3}+a_4'y^{4}.\]
Dabei gilt \(a_1'\neq 0\), da die Wurzel \((1,0)\) der transformierten Form einfach ist. Wir üben ferner die Substitution der Determinante 1:
\[x=\frac{1}{\sqrt{a_1'}}x',\quad y=\sqrt{a_1'}y'\]
aus und gelangen zu einer transformierten Form:
\[4x^{3}y+6a_2''x^{2}y^{2}+4a_3''xy^{3}+a_4''y^{4},\]
bei der wir gleichfalls wieder die Indizes der neuen Variablen fortgelassen haben. Wir üben drittens die Substitution der Determinante 1:
\[x=x'-\frac{1}{2}a_2''y',\quad y=y'\]
aus und erzielen eine transformierte Form, in der auch noch das Glied mit \(x^{2}y^{2}\) ausfällt:
\[\EqKey{or-eq-406-9}4x^{3}y+4a_3'''xy^{3}+a_4'''y^{4}.\tag{9}\]
Da wir nur Substitutionen der Determinante 1 ausgeübt haben, so haben die nach Vorschrift von \Go{or-eq-405-7}{(7)} zu berechnenden rationalen Invarianten der Form \Go{or-eq-406-9}{(9)} noch dieselben Werte \(g_2\), \(g_3\), wie für die ursprüngliche Form \Go{or-eq-403-1}{(1)}. Trägt man aber \(a_0'''=0\), \(a_1'''=1\), \(a_2'''=0\) in \Go{or-eq-405-7}{(7)} ein, so folgt \(g_2=-4a_3'''\), \(g_3=-a_4'''\). Wir haben damit den Satz gewonnen: \emph{Ist die binäre biquadratische Form \Go{or-eq-403-1}{(1)} nicht das Quadrat einer Form zweiten Grades, so läßt sie sich durch Substitutionen der Determinante 1 in die kanonische Gestalt:}
\[\EqKey{or-eq-406-10}f'(x,y)=4x^{3}y-g_2xy^{3}-g_3y^{4}\tag{10}\]
\emph{transformieren, in der \(g_2\) und \(g_3\) die beiden in \Go{or-eq-405-7}{(7)} dargestellten rationalen Invarianten sind.}

Da bei dieser Transformation nur Substitutionen der Determinante 1 zur Verwendung gekommen sind, so stellt sich eine in den \(a_0\), \(a_1\), \(\cdots\), \(a_4\) rationale ganze Invariante der Form \Go{or-eq-403-1}{(1)} genau in der gleichen Weise rational und ganz in den Koeffizienten 0, 1, 0, \(-\frac{1}{4}g_2\), \(-g_3\) der kanonischen Form \Go{or-eq-406-10}{(10)} dar. Also besteht der Satz: \emph{Eine rationale ganze Invariante \(J\) der biquadratischen Form \Go{or-eq-403-1}{(1)} ist als rationale ganze Funktion der Invarianten \(g_2\), \(g_3\) in der Gestalt:}
\[\EqKey{or-eq-407-11}J=\sum_{l,m}A_{l,m}g_2^{l}g_3^{m},\quad 4l+6m=\lambda\tag{11}\] \NFolio{FR1}{141}\emph{darstellbar.} Das Gewicht \(\lambda\) ist also stets gerade und \(\geqq 4\); nach \Go{or-eq-374-24}{(24)}, \Go{or-f-FR1-128}{S. 128}, ist \(\lambda=2\mu\), wo \(\mu\) der Grad der Invariante in den \(a_0\), \(a_1\), \(\cdots\) ist. Bei gegebenem \(\lambda\) haben \(l\), \(m\) alle Paare nicht negativer ganzer Zahlen zu durchlaufen, die die zweite Gleichung \Go{or-eq-407-11}{(11)} befriedigen. Für die Diskriminante \(D\) der Form \Go{or-eq-403-1}{(1)} hat man \(\lambda=12\) und also \(2l+3m=6\). Also gilt der Ansatz:
\[D=A_{30}g_2^{3}+A_{02}g_3^{2}.\]
Nun ist aber diese Diskriminante einfach gleich derjenigen der kubischen Form \(4x^{3}-g_2xy^{2}-g_3y^{3}\), die wir nach \Go{or-eq-335-14}{(14)}, \Go{or-f-FR1-110}{S. 110}, zu \(16(g_2^{3}-27g_3^{2})\) berechnen. Wir lassen den Faktor 16 fort und belegen den Rest mit der besonderen Bezeichnung \(\Delta\). \emph{Die Diskriminante \(\Delta\) der biquadratischen binären Form \Go{or-eq-403-1}{(1)} stellt sich durch die beiden Invarianten \(g_2\) und \(g_3\) in der Gestalt dar:}
\[\EqKey{or-eq-407-12}\Delta=g_2^{3}-27g_3^{2}.\tag{12}\]

Der Quotient zweier Invarianten von gleichem Gewichte \(\lambda\) ist eine „absolute Invariante“. Wir führen den Quotienten von \(g_2^{3}\) und \(\Delta\) als einfachste absolute rationale Invariante ein, die wir fortan speziell mit der Bezeichnung \(J\) belegen. Dann gilt zufolge \Go{or-eq-407-12}{(12)} der Satz: \emph{Die absolute rationale Invariante \(J\) der biquadratischen binären Form \Go{or-eq-403-1}{(1)} hängt mit den Invarianten \(g_2\), \(g_3\) und der Diskriminante \(\Delta\) durch die Gleichungen:}
\[\EqKey{or-eq-408-13}J=\frac{g_2^{3}}{\Delta},\quad J-1=\frac{27g_3^{2}}{\Delta}\tag{13}\]
\emph{zusammen, die wir auch in die Proportion zusammenfassen können:}
\[\EqKey{or-eq-408-14}J:(J-1):1=g_2^{3}:27g_3^{2}:\Delta.\tag{14}\]

Aus der zweiten Gleichung \Go{or-eq-407-11}{(11)} folgt, daß \((2m-\lambda)\) stets durch 4 und \((l-\lambda)\) stets durch 3 teilbar ist; es gilt demnach bei Benutzung des Kongruenzzeichens aus der elementaren Zahlentheorie:
\[m\equiv\frac{\lambda}{2}\pmod{2},\quad l\equiv\lambda\pmod{3}.\]
Sind also \(m_0\) und \(l_0\) die kleinsten, nicht-negativen Reste von \(\frac{\lambda}{2}\mon{2}\) bzw. von \(\lambda\mon{3}\), so sind für alle Glieder der Darstellung \Go{or-eq-407-11}{(11)} die Differenzen \((l-l_0)\) und \((m-m_0)\) durch 3 bzw. 2 teilbare ganze nicht-negative Zahlen. Indem wir aber entsprechend den Gleichungen \Go{or-eq-408-13}{(13)}:
\[g_2=\sqrt[3]{\Delta J},\quad g_3=\frac{1}{3\sqrt{3}}\sqrt{\Delta(J-1)}\]
in \Go{or-eq-407-11}{(11)} eintragen, nimmt die rechte Seite dieser Gleichung die Gestalt:
\[\EqKey{or-eq-409-15}\Delta^{\frac{\lambda}{12}}(\sqrt[3]{J})^{l_0}(\sqrt{J-1})^{m_0}\sum_{l,m}B_{l,m}J^{\frac{l-l_0}{3}}(J-1)^{\frac{m-m_0}{2}}\tag{15}\]
an, wo \(A_{l,m}=(3\sqrt{3})^{m}B_{l,m}\) gesetzt ist. Die Quotienten von Invarianten gleichen Gewichtes liefern die absoluten rationalen Invarianten. Aus dem \NFolio{FR1}{142}Ausdruck \Go{or-eq-409-15}{(15)} ergibt sich also mit Rücksicht auf die vorausgehende Betrachtung der Satz: \emph{Eine absolute rationale Invariante der biquadratischen binären Form \Go{or-eq-403-1}{(1)} ist als rationale Funktion der in \Go{or-eq-408-13}{(13)} gegebenen absoluten rationalen Invariante \(J\) darstellbar.}

Die sechs negativ genommenen Quotienten der drei in \Go{or-eq-403-2}{(2)} erklärten Größen \(j\):
\[\EqKey{or-eq-410-16}-\frac{j_1}{j_2},\quad -\frac{j_2}{j_1},\quad -\frac{j_3}{j_2},\quad -\frac{j_2}{j_3},\quad -\frac{j_3}{j_1},\quad -\frac{j_1}{j_3}\tag{16}\]
permutieren sich bei den Transpositionen der vier Wurzeln \(\alpha_k\) und also bei allen 24 Permutationen der \(\alpha_k\) untereinander. Wir haben hier die einfachsten \emph{absoluten irrationalen Invarianten} der biquadratischen Form \Go{or-eq-403-1}{(1)} vor uns, und zwar handelt es sich um die sechs Gestalten, in denen man das sogenannte „\emph{Doppelverhältnis}“ der vier Wurzeln \(\alpha_k\) ansetzen kann. So gilt z. B., wenn wir den ersten Quotienten \Go{or-eq-410-16}{(16)} als Doppelverhältnis mit \(v\) bezeichnen, zufolge \Go{or-eq-403-2}{(2)}:
\[v=\frac{\alpha_1-\alpha_2}{\alpha_1-\alpha_3}:\frac{\alpha_2-\alpha_4}{\alpha_3-\alpha_4}.\tag{17}\]
Mittels der Relation \Go{or-eq-403-3}{(3)} stellt man den Satz fest: \emph{Die sechs Gestalten \Go{or-eq-410-16}{(16)} des Doppelverhältnisses lassen sich durch die erste unter ihnen \(v\) in nachfolgender Art linear darstellen:}
\[\EqKey{or-eq-410-18}v,\quad \frac{1}{v},\quad 1-v,\quad \frac{1}{1-v},\quad \frac{v-1}{v},\quad \frac{v}{v-1}.\tag{18}\]

Durch Quadrieren der Gleichung \Go{or-eq-403-3}{(3)} findet man unter Benutzung der ersten Gleichung \Go{or-eq-404-5}{(5)}:
\[j_1j_2+j_2j_3+j_3j_1=-12g_2.\]
Unter Benutzung der Darstellungen \Go{or-eq-410-18}{(18)} für die Quotienten \Go{or-eq-410-16}{(16)} folgt hieraus:
\[\EqKey{or-eq-411-19}j_2^{2}(v^{2}-v+1)=12g_2.\tag{19}\]
Aus der zweiten Gleichung \Go{or-eq-404-5}{(5)} zieht man in ähnlicher Art die Folgerung:
\[\EqKey{or-eq-411-20}j_2^{3}(2v^{3}-3v^{2}-3v+2)=3\cdot 12^{2}g_3.\tag{20}\]
Unter Benutzung von \Go{or-eq-407-12}{(12)} aber stellt man aus \Go{or-eq-411-19}{(19)} und \Go{or-eq-411-20}{(20)} weiter die Gleichung her:
\[j_2^{6}27[v(1-v)]^{2}=4\cdot 12^{3}\Delta.\tag{21}\]
Aus den drei letzten Gleichungen ergibt sich, wenn wir auf Grund der Proportion \Go{or-eq-408-14}{(14)} die rationale Invariante \(J\) einführen, der Satz: \emph{Die absolute irrationale Invariante \(v\) hängt mit der absoluten rationalen Invariante \(J\) durch die Gleichung zusammen:}
\[4(v^{2}-v+1)^{3}:(2v^{3}-3v^{2}-3v+2)^{2}:27v^{2}(1-v)^{2}=J:(J-1):1.\tag{22}\]
Die Wurzeln dieser Gleichung sechsten Grades für \(v\) sind die sechs Werte \Go{or-eq-410-18}{(18)} des Doppelverhältnisses der Wurzeln \(\alpha_k\).

\NFolio{FR1}{143}Eine zweite kanonische Gestalt der biquadratischen Form kann man in folgender Weise bei Gebrauch der irrationalen Invarianten herstellen. Wir knüpfen an die Linearfaktorenzerlegung der Form an:
\[f(x,y)=a_0(x-\alpha_1y)(x-\alpha_2y)(x-\alpha_3y)(x-\alpha_4y)\tag{23}\]
und führen neue Veränderliche \(x'\), \(y'\) durch die Substitution der Determinante 1 ein:
\[\EqKey{or-eq-412-24}x\sqrt{\alpha_1-\alpha_4}=-\alpha_4x'+\alpha_1y',\quad y\sqrt{\alpha_1-\alpha_4}=-x'+y',\tag{24}\]
worauf man als transformierte Form gewinnt:
\[a_0x'y'[(\alpha_2-\alpha_4)x'+(\alpha_1-\alpha_2)y'][(\alpha_3-\alpha_4)x'+(\alpha_1-\alpha_3)y'].\]
Man führe weiter die Substitution der Determinante 1 aus:
\[x'=\sqrt{\frac{\alpha_1-\alpha_2}{\alpha_2-\alpha_4}}x'',\quad y'=\sqrt{\frac{\alpha_2-\alpha_4}{\alpha_1-\alpha_2}}y''\tag{25}\]
und gelangt alsdann zu der in Aussicht genommenen neuen kanonischen Gestalt der biquadratischen binären Form, die sich bei Einführung der irrationalen Invarianten \Go{or-eq-403-2}{(2)} und bei Fortlassung der oberen Indizes der neuen Variablen so schreibt:
\[f'(x,y)=xy(x+y)(j_1x-j_2y).\]
\emph{Entsprechend dem Gebrauche der „irrationalen“ Invarianten haben wir drei gleichberechtigte kanonische Gestalten dieser zweiten Art:}
\[\EqKey{or-eq-412-26}\left\{\begin{aligned} &xy(x+y)(j_1x-j_2y),\\ &xy(x+y)(j_2x-j_3y),\\ &xy(x+y)(j_3x-j_1y), \end{aligned}\right.\tag{26}\]
von denen man die zweite und dritte erhält, wenn man den Index 4 in der Substitution \Go{or-eq-412-24}{(24)} durch 2 bzw. 3 ersetzt.

Führen wir drei Größen \(e_1\), \(e_2\), \(e_3\) durch die Gleichungen ein:
\[\EqKey{or-eq-413-27}12e_1=j_2-j_3,\quad 12e_2=j_3-j_1,\quad 12e_3=j_1-j_2,\tag{27}\]
so ergibt sich umgekehrt bei Benutzung von \Go{or-eq-403-3}{(3)}:
\[j_1=4(e_3-e_2),\quad j_2=4(e_1-e_3),\quad j_3=4(e_2-e_1).\tag{28}\]
Aus den Gleichungen \Go{or-eq-413-27}{(27)}, \Go{or-eq-403-3}{(3)} und \Go{or-eq-404-5}{(5)} aber folgert man leicht:
\[\EqKey{or-eq-413-29}\left\{\begin{aligned} e_1+e_2+e_3&=0,\\ e_2e_3+e_3e_1+e_1e_2&=-\frac{1}{4}g_2,\\ e_1e_2e_3&=\frac{1}{4}g_3, \end{aligned}\right.\tag{29}\]
so \emph{daß die Größen \(e_1\), \(e_2\), \(e_3\) die Wurzeln der kubischen Gleichung:}
\[\EqKey{or-eq-413-30}4z^{3}-g_2z-g_3=0\tag{30}\]
\emph{sind.} Mit Hilfe der so eingeführten irrationalen Invarianten \(e_1\), \(e_2\), \(e_3\) lassen sich die kanonischen Gestalten \Go{or-eq-412-26}{(26)} auch so schreiben:
\[\left\{\begin{aligned} &4(e_1-e_3)x^{3}y+12e_1x^{2}y^{2}+4(e_1-e_2)xy^{3},\\ &4(e_2-e_1)x^{3}y+12e_2x^{2}y^{2}+4(e_2-e_3)xy^{3},\\ &4(e_3-e_2)x^{3}y+12e_3x^{2}y^{2}+4(e_3-e_1)xy^{3}. \end{aligned}\right.\tag{31}\]

\NFolio{FR1}{144}\Head{\SecKey{1.5-s5}\HeadMark{1.5-h414}{§ 5. Kovarianten der binären biquadratischen Form}§ 5. Kovarianten der binären biquadratischen Form.}
Die Hessesche Determinante der Form \Go{or-eq-403-1}{(1)}, \Go{or-f-FR1-138}{S. 138}, ist wieder vom vierten Grade:
\[H(x,y)=b_0x^{4}+b_1x^{3}y+b_2x^{2}y^{2}+b_3xy^{3}+b_4y^{4}.\tag{1}\]
Lassen wir den sich einstellenden gemeinsamen Faktor 144 aller Glieder fort, so gilt:
\[\EqKey{or-eq-415-2}\left\{\begin{aligned} &b_0=a_0a_2-a_1^{2},\quad b_1=2(a_0a_3-a_1a_2),\quad b_2=a_0a_4+2a_1a_3-3a_2^{2},\\ &b_3=2(a_1a_4-a_2a_3),\quad b_4=a_2a_4-a_3^{2}. \end{aligned}\right.\tag{2}\]
Die Funktionaldeterminante von \(f\) und \(H\) ist eine Form sechsten Grades:
\[Q(x,y)=c_0x^{6}+c_1x^{5}y+c_2x^{4}y^{2}+c_3x^{3}y^{3}+c_4x^{2}y^{4}+c_5xy^{5}+c_6y^{6}.\tag{3}\]
Läßt man den sich einstellenden Faktor 8 aller Koeffizienten fort, so haben die \(c\) die folgende Bedeutung:
\[\left\{\begin{aligned} c_0&=a_0^{2}a_3-3a_0a_1a_2+2a_1^{3},\\ c_1&=a_0^{2}a_4+2a_0a_1a_3-9a_0a_2^{2}+6a_1^{2}a_2,\\ c_2&=5(a_0a_1a_4-3a_0a_2a_3+2a_1^{2}a_3),\\ c_3&=10(a_1^{2}a_4-a_0a_3^{2}),\\ c_4&=5(-a_0a_3a_4+3a_1a_2a_4-2a_1a_3^{2}),\\ c_5&=-a_0a_4^{2}-2a_1a_3a_4+9a_2^{2}a_4-6a_2a_3^{2},\\ c_6&=-a_1a_4^{2}+3a_2a_3a_4-2a_3^{3}. \end{aligned}\right.\tag{4}\]
Die Form \(H\) hat das Gewicht 2, \(Q(x,y)\) aber das Gewicht 3.

Die Form \(f(x,y)\) läßt sich in jedem Falle in eine Form mit \(a_0'=0\) transformieren. Ist \(f(x,y)\) insbesondere die vierte Potenz einer linearen Form, so hat die eben gemeinte transformierte Form die Gestalt \(a_4'y'^{4}\), so daß die Kovarianten \(H'\) und \(Q'\) identisch verschwinden. Verschwindet andererseits für eine Form \(f'(x',y')\) der erste Koeffizient \(a_0'\) und ist \(H'\) mit 0 identisch, so folgt aus \Go{or-eq-415-2}{(2)} auch \(a_1'=0\), \(a_2'=0\), \(a_3'=0\), so daß \(f'=a_4'y'^{4}\) gilt: \emph{Ist die Form \(f(x,y)\) die vierte Potenz einer linearen Form, so verschwindet die Hessesche Form \(H(x,y)\), sowie auch \(Q(x,y)\) identisch, und umgekehrt ist \(f(x,y)\), falls \(H(x,y)\) identisch verschwindet, die vierte Potenz einer linearen Form.}

Ist \(f(x,y)\) das Quadrat einer Form zweiten Grades, so gibt es eine transformierte Form \(f'=6a_2'x'^{2}y'^{2}\). Die zugehörige Hessesche Form ist \(H'=-3a_2'^{2}x'^{2}y'^{2}\) und ist also bis auf einen von den Variablen unabhängigen Faktor gleich \(f'\). Ist umgekehrt \(H\) bis auf einen konstanten Faktor gleich \(f\), so gehe man zu einer transformierten Form \(f'\) mit \(a_0'=0\) und kann alsdann aus \Go{or-eq-415-2}{(2)} folgende Schlüsse ziehen. Aus der ersten Gleichung \Go{or-eq-415-2}{(2)} folgt wegen \(a_0'=0\), \(b_0'=0\) notwendig \(a_1'=0\) und also auch \(b_1'=0\). Die dritte Gleichung \Go{or-eq-415-2}{(2)} nimmt die Gestalt an \(b_2'=-3a_2'\cdot a_2'\) und lehrt, daß \(a_2'\neq 0\) ist. Wäre nämlich \(a_2'=0\), so würde aus den letzten Gleichungen \Go{or-eq-415-2}{(2)} leicht \(b_3'=0\), \(a_3'=0\), \(b_4'=0\), \(a_4'=0\) folgen, \NFolio{FR1}{145}d. h. \(f(x,y)\) wäre mit 0 identisch. Es gilt demnach \(H'=-3a_2'f'\) und insbesondere \(b_3'=-3a_2'\cdot a_3'\), \(b_4'=-3a_2'\cdot a_4'\). Aus der vorletzten Gleichung \Go{or-eq-415-2}{(2)} folgt aber \(b_3'=-2a_2'\cdot a_3'\), so daß \(a_3'=0\) und also zufolge der letzten Gleichung \Go{or-eq-415-2}{(2)} weiter \(b_4'=a_2'\cdot a_4'\) gilt. Also ist endlich auch \(a_4'=0\). Es gilt also der Satz: \emph{Ist \(f(x,y)\) das Quadrat einer quadratischen Form, so ist \(H\), abgesehen von einem konstanten Faktor, gleich \(f\), und wenn umgekehrt letzteres zutrifft, so ist auch stets \(f(x,y)\) das Quadrat einer Form zweiten Grades.}

Tritt in \(f\) ein linearer Faktor dreifach auf, so kann \(f\) in die Form \(f'=4a_1'x'^{3}y'\) transformiert werden, zu der als Hessesche Form \(H'=-a_1'^{2}x'^{4}\) gehört. Also ist \(H\), abgesehen von einem konstanten Faktor, die vierte Potenz des in \(f\) dreifach enthaltenen linearen Faktors. Ist umgekehrt \(H\) die vierte Potenz einer linearen Form, so kann man eine solche Transformation ausüben, daß \(H'=b_0'x'^{4}\) und \(a_0'=0\) wird. Aus \Go{or-eq-415-2}{(2)} kann man dann die Folgerungen \(a_1'\neq 0\), \(a_2'=a_3'=a_4'=0\) ziehen. \emph{Enthält \(f(x,y)\) die dritte, aber nicht die vierte Potenz einer linearen Form, so verschwinden die Invarianten \(g_2\), \(g_3\), und \(H\) ist bis auf einen konstanten Faktor die vierte Potenz jener linearen Form. Ist umgekehrt \(H\) die vierte Potenz einer linearen Form, so enthält \(f(x,y)\) diese Form in höchster dritter Potenz, und die Invarianten \(g_2\), \(g_3\) verschwinden zugleich.}

Hat \(f\) einen zweifachen und zwei einfache Linearfaktoren, so ist \(f\) in eine Form mit \(a_0'=0\), \(a_1'=0\), \(a_2'\neq 0\) transformierbar. Für die zugehörige Hessesche Form gilt dann \(b_0'=0\), \(b_1'=0\), \(b_2'\neq 0\), so daß auch \(H\) die zweite (und nicht höhere) Potenz des gleichen Linearfaktors enthält. Die Diskriminante \(\Delta\) verschwindet jetzt, ohne daß \(g_2\) und \(g_3\) einzeln gleich 0 sind. Es besteht also der Satz: \emph{Hat die Form \(f(x,y)\) eine Doppelwurzel und zwei einfache Wurzeln, so hat auch \(H(x,y)\) jene erste Wurzel doppelt, aber nicht mehrfach, die Diskriminante \(\Delta\) verschwindet und \(g_2\) und \(g_3\) sind von 0 verschieden.} Dieser Satz ist so umkehrbar: \emph{Hat \(H(x,y)\) eine zweifache und zwei einfache Wurzeln, so gilt dasselbe von \(f(x,y)\) und die Doppelwurzel ist für beide Formen dieselbe.} Die beiden ersten, soeben besprochenen Fälle sind jetzt ausgeschlossen (übrigens auch der dritte), so daß \(f(x,y)\) sicher mindestens einen einfachen Linearfaktor hat und also die kanonische Gestalt \Go{or-eq-406-10}{(10)}, \Go{or-f-FR1-140}{S. 140}, brauchbar wird. Die zugehörige Hessesche Form ist:
\[\EqKey{or-eq-419-5}H'(x,y)=-x^{4}-\frac{1}{2}g_2x^{2}y^{2}-2g_3xy^{3}-\frac{1}{16}g_2^{2}y^{4},\tag{5}\]
deren Invarianten \(g_2'\), \(g_3'\) und Diskriminante \(\Delta'\) sich zu:
\[g_2'=\frac{1}{12}g_2^{2},\quad g_3'=-\frac{1}{216}g_2^{3}+\frac{1}{4}g_3^{2},\quad \Delta'=\frac{1}{16}g_3^{2}(g_2^{3}-27g_3^{2})\tag{6}\]
berechnen. Der Annahme nach ist \(\Delta'=0\), aber \(g_3\neq 0\), da sich sonst \(H\) zufolge \Go{or-eq-419-5}{(5)} als Quadrat einer Form zweiten Grades erweist. Also gilt \(g_2^{3}-27g_3^{2}=0\), so daß \(f(x,y)\) mindestens eine Doppelwurzel hat. Dreifach kann die Wurzel aber nicht sein, da \(g_3\neq 0\) ist. Daß die Doppelwurzel von \(H\) auch die von \(f\) ist, geht aus dem direkten Satze hervor. Man beweist auch leicht folgende Umkehrung: \emph{Die Form \(f(x,y)\) hat immer} \NFolio{FR1}{146}\emph{dann eine Doppelwurzel und zwei einfache Wurzeln, wenn \(\Delta=0\), \(g_2\neq 0\) gilt, und wenn \(H\) nicht nur um einen konstanten Faktor von \(f\) abweicht.}

Zur Aufstellung einer zwischen den Kovarianten \(f\), \(H\), \(Q\) bestehenden Beziehung gehen wir von der Annahme \(\Delta\neq 0\) aus. Wir können dann \(f\) in eine Form mit \(a_0'=0\), \(a_4'=0\) transformieren, die also, wenn wir die Variablen gleich wieder \(x\), \(y\) nennen, die Gestalt hat:
\[\EqKey{or-eq-420-7}f'(x,y)=4a_1'x^{3}y+6a_2'x^{2}y^{2}+4a_3'xy^{3}.\tag{7}\]
Für die Invarianten folgt:
\[g_2=-4a_1'a_3'+3a_2'^{2},\quad g_3=2a_1'a_2'a_3'-a_2'^{3},\]
woraus sich leicht:
\[4\left(\frac{a_2'}{2}\right)^{3}-\left(\frac{a_2'}{2}\right)g_2-g_3=0\]
ergibt. Somit ist \(\frac{1}{2}a_2'\) eine der drei Wurzeln \(e\) der Gleichung \Go{or-eq-413-30}{(30)}, \Go{or-f-FR1-143}{S. 143}. Aus den Entwicklungen von \Go{or-f-FR1-143}{S. 143} über die zweite kanonische Gestalt der biquadratischen binären Form geht in der Tat hervor, daß wir auf drei wesentlich verschiedene Arten durch Substitutionen der Determinante 1 zu transformierten Formen der Gestalt \Go{or-eq-420-7}{(7)} gelangen können.

Die zu \Go{or-eq-420-7}{(7)} gehörende Hessesche Form hat die Gestalt:
\[H'(x,y)=-a_1'^{2}x^{4}-2a_1'a_2'x^{3}y+(2a_1'a_3'-3a_2'^{2})x^{2}y^{2}-2a_2'a_3'xy^{3}-a_3'^{2}y^{4}\]
und läßt sich demnach wegen der Bauart der rechten Seite so schreiben:
\[H'(x,y)=-(a_1'x^{2}-a_3'y^{2})^{2}-\frac{1}{2}a_2'f'(x,y).\]
Setzen wir also für \(a_2'\) der Reihe nach die drei möglichen Werte \(2e_1\), \(2e_2\), \(2e_3\) ein und kehren zu den ursprünglichen Formen zurück, wobei die \(e\) sich invariant verhalten, so gelangen wir zu drei Gleichungen:
\[\EqKey{or-eq-421-8}\left\{\begin{aligned} e_1f(x,y)+H(x,y)&=-\varphi(x,y)^{2},\\ e_2f(x,y)+H(x,y)&=-\psi(x,y)^{2},\\ e_3f(x,y)+H(x,y)&=-\chi(x,y)^{2}. \end{aligned}\right.\tag{8}\]
\emph{Die drei hier links stehenden Verbindungen der Form \(f\) und ihrer Hesseschen Form erweisen sich also als die Quadrate dreier Formen zweiten Grades, die wir als „irrationale“ Kovarianten von \(f(x,y)\) zu bezeichnen haben.}

Aus der Erklärung der Funktionaldeterminante:
\[8Q(x,y)=\begin{vmatrix} \frac{\partial f}{\partial x},&\frac{\partial f}{\partial y}\\[7pt] \frac{\partial H}{\partial x},&\frac{\partial H}{\partial y} \end{vmatrix}=\begin{vmatrix} \frac{\partial f}{\partial x},&\frac{\partial f}{\partial y}\\[7pt] \frac{\partial(ef+H)}{\partial x},&\frac{\partial(ef+H)}{\partial y} \end{vmatrix}\]
ergibt sich, daß \(Q(x,y)\) jede der drei Formen \(\varphi(x,y)\), \(\psi(x,y)\), \(\chi(x,y)\) als Teiler besitzt. Nun sind je zwei dieser Formen teilerfremd. Hätten nämlich z. B. \(\varphi(x,y)\) und \(\psi(x,y)\) einen gemeinsamen Teiler, so würde aus:
\[(e_2-e_1)f(x,y)=\varphi(x,y)^{2}-\psi(x,y)^{2},\] \NFolio{FR1}{147}da \(\Delta\neq 0\) und also \(e_2\neq e_1\) gilt, notwendig folgen, daß dieser Teiler doppelt in \(f(x,y)\) enthalten ist, was indessen gegen \(\Delta\neq 0\) widerstreitet. Demnach ist \(Q(x,y)\), abgesehen von einem konstanten Faktor, gleich dem Produkte der drei Formen \(\varphi\), \(\psi\), \(\chi\), und die Multiplikation der Gleichungen \Go{or-eq-421-8}{(8)} liefert bei Benutzung von \Go{or-eq-413-29}{(29)}, \Go{or-f-FR1-143}{S. 143}:
\[\EqKey{or-eq-422-9}4H^{3}-g_2Hf^{2}+g_3f^{3}=C\cdot Q^{2},\tag{9}\]
wo \(C\) eine noch zu bestimmende Konstante ist. Diese Konstante \(C\) ist zufolge \Go{or-eq-422-9}{(9)} eine rationale Invariante. Um den Ausdruck in \(g_2\), \(g_3\) zu finden, setzen wir für \(f\) die kanonische Gestalt \Go{or-eq-406-10}{(10)}, \Go{or-f-FR1-140}{S. 140}, ein und haben dann die höchsten Glieder:
\[f(x,y)=0+\cdots,\quad H(x,y)=-x^{4}+\cdots,\quad Q(x,y)=2x^{6}+\cdots:\]
also ist \(C=-1\). \emph{Zwischen der biquadratischen binären Form \(f\) und ihren Kovarianten \(H\) und \(Q\) besteht die Relation:}
\[4H^{3}-g_2Hf^{2}+g_3f^{3}=-Q^{2},\tag{10}\]
\emph{die als identische Gleichung auch in dem zunächst ausgeschlossenen Falle \(\Delta=0\) gültig bleibt.}

Man kann demnach die am Anfang des Paragraphen aufgestellten Sätze durch Angaben über die Funktionaldeterminante \(Q\) ergänzen. Enthält z. B. \(f\) einen linearen Faktor in höchster dritter Potenz, so sind \(g_2=0\), \(g_3=0\) und \(H\) enthält diesen Faktor in vierter Potenz; also enthält ihn \(Q\) in sechster Potenz.

Aus den vorstehenden Rechnungen folgt übrigens \(Q=2\varphi\psi\chi\). Nun ist die Funktionaldeterminante der beiden in den ersten zwei Gleichungen \Go{or-eq-421-8}{(8)} links stehenden Formen \((e_1-e_2)Q\), diejenige von \(-\varphi^{2}\), \(-\psi^{2}\) ist aber die mit \(4\varphi\psi\) multiplizierte Funktionaldeterminante von \(\varphi\) und \(\psi\). Man gelangt zu dem Satze: \emph{Die Funktionaldeterminante je zweier der Formen \(\varphi\), \(\psi\), \(\chi\) führt zur dritten Form:}
\[\begin{vmatrix} \frac{\partial\varphi}{\partial x},&\frac{\partial\varphi}{\partial y}\\[7pt] \frac{\partial\psi}{\partial x},&\frac{\partial\psi}{\partial y} \end{vmatrix}=\frac{e_1-e_2}{2}\chi,\quad \begin{vmatrix} \frac{\partial\psi}{\partial x},&\frac{\partial\psi}{\partial y}\\[7pt] \frac{\partial\chi}{\partial x},&\frac{\partial\chi}{\partial y} \end{vmatrix}=\frac{e_2-e_3}{2}\varphi,\quad \begin{vmatrix} \frac{\partial\chi}{\partial x},&\frac{\partial\chi}{\partial y}\\[7pt] \frac{\partial\varphi}{\partial x},&\frac{\partial\varphi}{\partial y} \end{vmatrix}=\frac{e_3-e_1}{2}\psi.\tag{11}\]

Die Quadrate der Formen \(\varphi\), \(\psi\), \(\chi\) genügen einer kubischen Gleichung, deren Koeffizienten rationale Kovarianten sind; man findet für diese Gleichung aus \Go{or-eq-421-8}{(8)} leicht die Gestalt:
\[4Z^{3}+12HZ^{2}+(12H^{2}-g_2f^{2})Z-Q^{2}=0.\tag{12}\]
Für die Diskriminante:
\[D=[(\varphi^{2}-\psi^{2})(\psi^{2}-\chi^{2})(\chi^{2}-\varphi^{2})]^{2}\]
dieser Gleichung findet man aus \Go{or-eq-421-8}{(8)} und mit Benutzung der Formeln von \Go{or-f-FR1-142}{S. 142} ff.:
\[D=\frac{1}{16}\Delta f^{6}.\tag{13}\]

\NFolio{FR1}{148}\Head{\SecKey{1.5-s6}\HeadMark{1.5-h426}{§ 6. Substitutionen und Formen mit mehreren Variablen}§ 6. Substitutionen und Formen mit mehreren Variablen.}
Die in \Go{or-eq-207-1}{(1)}, \Go{or-f-FR1-61}{S. 61}, gegebenen Matrizen \(\mathfrak{a}\) und \(\mathfrak{b}\) sind nach den daselbst gegebenen Ausführungen multiplizierbar und geben als Produkt \(\mathfrak{a}\cdot\mathfrak{b}\) wieder eine Matrix von \(n^{2}\) Elementen. Die Elemente von \(\mathfrak{a}\) und \(\mathfrak{b}\) sollen hier \(\alpha_{ik}\) und \(\beta_{ik}\) heißen; das Produkt \(\mathfrak{a}\cdot\mathfrak{b}\) werde \(\mathfrak{a}'\) genannt, seine Elemente aber \(\alpha_{ik}'\). Dann ist zufolge \Go{or-eq-208-2}{(2)}, \Go{or-f-FR1-61}{S. 61}:
\[\EqKey{or-eq-427-1}\alpha_{ik}'=\alpha_{i1}\beta_{1k}+\alpha_{i2}\beta_{2k}+\cdots+\alpha_{in}\beta_{nk}.\tag{1}\]

Wie bereits a. a. O. bewiesen wurde, gilt für die Produkte der Matrizen das kommutative Gesetz nicht, d. h. die Matrizen \(\mathfrak{a}\cdot\mathfrak{b}\) und \(\mathfrak{b}\cdot\mathfrak{a}\) sind im allgemeinen verschieden. Dagegen läßt sich leicht zeigen, \emph{daß für die Produkte quadratischer \(n\)-reihiger Matrizen das assoziative Gesetz gültig ist:}
\[\EqKey{or-eq-428-2}(\mathfrak{a}\cdot\mathfrak{b})\cdot\mathfrak{c}=\mathfrak{a}\cdot(\mathfrak{b}\cdot\mathfrak{c}).\tag{2}\]
Werden nämlich die Elemente der dritten Matrix \(\mathfrak{c}\) durch \(\gamma_{ik}\) bezeichnet und hält man an den Bezeichnungen \(\mathfrak{a}\cdot\mathfrak{b}=\mathfrak{a}'\) und \(\alpha_{ik}'\) fest, so gilt für die durch \(\delta_{il}\) zu bezeichnenden Elemente von \(\mathfrak{d}=\mathfrak{a}'\cdot\mathfrak{c}\) zufolge \Go{or-eq-427-1}{(1)}:
\[\delta_{il}=\sum_{k=1}^{n}\alpha_{ik}'\gamma_{kl},\]
woraus mit Benutzung von \Go{or-eq-427-1}{(1)} folgt:
\[\delta_{il}=\sum_{k=1}^{n}(\alpha_{i1}\beta_{1k}+\alpha_{i2}\beta_{2k}+\cdots+\alpha_{in}\beta_{nk})\gamma_{kl}\]
oder anders angeordnet:
\[\delta_{il}=\alpha_{i1}\sum_{k=1}^{n}\beta_{1k}\gamma_{kl}+\alpha_{i2}\sum_{k=1}^{n}\beta_{2k}\gamma_{kl}+\cdots+\alpha_{in}\sum_{k=1}^{n}\beta_{nk}\gamma_{kl}.\]
Die \(n\) hier auftretenden Summen nennen wir kurz \(\beta_{1l}'\), \(\beta_{2l}'\), \(\cdots\), \(\beta_{nl}'\); sie stellen zufolge \Go{or-eq-427-1}{(1)} die Elemente der \(l^{\text{ten}}\) Spalte des Produktes \(\mathfrak{b}'=\mathfrak{b}\cdot\mathfrak{c}\) dar. Mit Benutzung dieser Elemente schreibt sich die letzte Gleichung:
\[\delta_{il}=\alpha_{i1}\beta_{1l}'+\alpha_{i2}\beta_{2l}'+\cdots+\alpha_{in}\beta_{nl}',\]
so daß wir wieder zufolge \Go{or-eq-427-1}{(1)} die Matrix \(\mathfrak{d}\) auch als Produkt \(\mathfrak{a}\cdot\mathfrak{b}'\) von \(\mathfrak{a}\) und \(\mathfrak{b}\cdot\mathfrak{c}\) erhalten. Es ist also \(\mathfrak{a}'\cdot\mathfrak{c}=\mathfrak{a}\cdot\mathfrak{b}'\), womit das assoziative Gesetz \Go{or-eq-428-2}{(2)} bewiesen ist.

Diese Entwicklungen kommen bei den linearen Substitutionen von \(n\) Variablen \(x_1\), \(x_2\), \(\cdots\), \(x_n\) zur Benutzung. Eine erste Substitution sei:
\[\EqKey{or-eq-429-3}\left\{\begin{array}{l} x_1=\alpha_{11}x_1'+\alpha_{12}x_2'+\cdots+\alpha_{1n}x_n',\\ x_2=\alpha_{21}x_1'+\alpha_{22}x_2'+\cdots+\alpha_{2n}x_n',\\ \hdotsfor{1}\\ x_n=\alpha_{n1}x_1'+\alpha_{n2}x_2'+\cdots+\alpha_{nn}x_n'; \end{array}\right.\tag{3}\] \NFolio{FR1}{149}symbolisch sei sie durch \(S\) bezeichnet, ihre Matrix, d. h. die Matrix ihrer \(n^{2}\) Koeffizienten \(\alpha_{ik}\), nennen wir (unter Vorbehalt eines Bezeichnungswechsels) \(\mathfrak{a}\) und ihre Determinante \(A\). Abgekürzt schreiben wir die Substitution \(S\):
\[x_i=\sum_{k=1}^{n}\alpha_{ik}x_k'.\tag{4}\]
Übt man auf die \(x_k'\) eine zweite Substitution \(S'\):
\[x_k'=\sum_{l=1}^{n}\beta_{kl}x_l''\]
der Matrix \(\mathfrak{b}\) und der Determinante \(B\) aus, so hängen die ursprünglichen \(x_1\), \(x_2\), \(\cdots\), \(x_n\) mit den \(x_1''\), \(x_2''\), \(\cdots\), \(x_n''\) durch die Gleichungen:
\[\EqKey{or-eq-429-5}x_i=\sum_{k=1}^{n}\left(\alpha_{ik}\sum_{l=1}^{n}\beta_{kl}x_l''\right)=\sum_{l=1}^{n}\left(x_l''\sum_{k=1}^{n}\alpha_{ik}\beta_{kl}\right)=\sum_{l=1}^{n}\gamma_{il}x_l''\tag{5}\]
zusammen. Die auf diese Weise durch Kombination von \(S\) und \(S'\) entstehende lineare Substitution bezeichnen wir symbolisch als \emph{Produkt \(S\cdot S'\)} von \(S\) und \(S'\). Die Gleichung \Go{or-eq-429-5}{(5)} liefert dann den Satz: \emph{Die Matrix \(\mathfrak{c}\) des Produktes \(S\cdot S'\) ist gleich dem Produkte der Matrizen \(\mathfrak{a}\) und \(\mathfrak{b}\) der Faktoren, und also ist die Determinante \(C=|\gamma_{il}|\) von \(S\cdot S'\) gleich dem Produkte \(A\cdot B\) der Determinanten von \(S\) und \(S'\).} Da die einzelne Substitution durch ihre Matrix eindeutig bestimmt ist, so folgt aus den voraufgesandten Entwicklungen: \emph{Für Produkte von Substitutionen \(S\), \(S'\), \(\cdots\) gilt das kommutative Gesetz nicht, dagegen gilt das assoziative Gesetz:}
\[(S\cdot S')\cdot S''=S\cdot(S'\cdot S'').\tag{6}\]

Verschwindet die Determinante \(A\) der Substitution \Go{or-eq-429-3}{(3)}, so besteht nach \Go{or-f-FR1-71}{S. 71} auch bei willkürlich variablen \(x_1'\), \(x_2'\), \(\cdots\), \(x_n'\) zwischen den \(x_1\), \(x_2\), \(\cdots\), \(x_n\) mindestens eine lineare Beziehung mit nicht durchweg verschwindenden Koeffizienten, und die \(x_1\), \(x_2\), \(\cdots\), \(x_n\) heißen „linear-abhängig“. Da indessen die \(x_1\), \(x_2\), \(\cdots\), \(x_n\) weiterhin als „linear-unabhängig“ gelten sollen, so mögen bei den nächsten Entwicklungen nur Substitutionen \(S\) mit nicht-verschwindenden Determinanten zugelassen werden. Man bezeichnet eine Substitution \(S\) mit verschwindender Determinante als \emph{singulär}; wir arbeiten also weiterhin mit \emph{nicht-singulären} Substitutionen. Übrigens soll zum besseren Anschluß an die Entwicklungen über binäre Formen die Determinante von \(S\) wieder durch \(s\) bezeichnet werden, deren Matrix aber durch \(\mathfrak{s}\).

An Formen der unabhängigen Variablen \(x_1\), \(x_2\), \(\cdots\), \(x_n\) betrachten wir zunächst nur solche der niedersten Grade. Ein \emph{System von \(n\) linearen Formen} sei durch:
\[\EqKey{or-eq-431-7}\left\{\begin{array}{l} f_1(x_1,\cdots,x_n)=a_{11}x_1+a_{12}x_2+\cdots+a_{1n}x_n,\\ f_2(x_1,\cdots,x_n)=a_{21}x_1+a_{22}x_2+\cdots+a_{2n}x_n,\\ \hdotsfor{1}\\ f_n(x_1,\cdots,x_n)=a_{n1}x_1+a_{n2}x_2+\cdots+a_{nn}x_n \end{array}\right.\tag{7}\] \NFolio{FR1}{150}gegeben. Die Determinante \(D\) der \(n^{2}\) Koeffizienten und deren Matrix \(\mathfrak{d}\) nennt man \emph{die Determinante} und \emph{die Matrix des Formensystems} \Go{or-eq-431-7}{(7)}. Man transformiere jetzt die Formen \Go{or-eq-431-7}{(7)} durch die nicht-singuläre Substitution \Go{or-eq-429-3}{(3)}. Für die Koeffizienten der transformierten Formen:
\[\EqKey{or-eq-431-8}\varphi_i(x_1',\cdots,x_n')=a_{i1}'x_1'+a_{i2}'x_2'+\cdots+a_{in}'x_n',\quad i=1,2,\cdots,n\tag{8}\]
berechnet man:
\[\EqKey{or-eq-431-9}a_{ik}'=a_{i1}\alpha_{1k}+a_{i2}\alpha_{2k}+\cdots+a_{in}\alpha_{nk}.\tag{9}\]
Der Vergleich mit \Go{or-eq-427-1}{(1)} führt zu dem Satze: \emph{Die Matrix \(\mathfrak{d}'\) und die Determinante \(D'\) der transformierten Formen \Go{or-eq-431-8}{(8)} berechnen sich aus den ursprünglichen \(\mathfrak{d}\), \(D\) nach den Regeln:}
\[\EqKey{or-eq-431-10}\mathfrak{d}'=\mathfrak{d}\cdot\mathfrak{s},\quad D'=s\cdot D,\tag{10}\]
\emph{so daß \(D\) eine Invariante des Formensystems \Go{or-eq-431-7}{(7)} vom Gewichte 1 ist.} Da \(D'\) stets und nur dann verschwindet, wenn auch \(D=0\) ist, so folgt nach \Go{or-f-FR1-71}{S. 71}: \emph{Die transformierten Formen \Go{or-eq-431-8}{(8)} sind stets und nur dann linear-abhängig, wenn dies auch von den ursprünglichen Formen \Go{or-eq-431-7}{(7)} gilt.}

Unter einer \emph{bilinearen Form} mit zwei Reihen von \(n\) Variablen \(x_1\), \(x_2\), \(\cdots\), \(x_n\) und \(y_1\), \(y_2\), \(\cdots\), \(y_n\) versteht man einen Ausdruck:
\[\EqKey{or-eq-432-11}f(x_1,\cdots,x_n|y_1,\cdots,y_n)=\sum_{i,k}a_{ik}y_ix_k,\tag{11}\]
wo sich die Summe auf alle \(n^{2}\) Indexkombinationen \(i\), \(k\) bezieht. Dieser Ausdruck ist homogen und linear in jeder der beiden Variablenreihen. Man kann die bilineare Form \Go{or-eq-432-11}{(11)} herstellen, indem man die \(n\) Formen \Go{or-eq-431-7}{(7)} bzw. mit \(y_1\), \(y_2\), \(\cdots\), \(y_n\) multipliziert und addiert. Die bisherige Determinante \(D=|a_{ik}|\) und deren Matrix \(\mathfrak{d}\) nennen wir \emph{die Determinante} und \emph{die Matrix der bilinearen Form} \Go{or-eq-432-11}{(11)}. Die Ausübung der nicht-singulären Substitution \Go{or-eq-429-3}{(3)} zunächst allein auf die \(x_1\), \(x_2\), \(\cdots\), \(x_n\) führe die Form \Go{or-eq-432-11}{(11)} über in:
\[\EqKey{or-eq-432-12}\psi(x_1',\cdots,x_n'|y_1,\cdots,y_n)=\sum_{i,k}a_{ik}''y_ix_k',\tag{12}\]
wo die \(a_{ik}''\) die in \Go{or-eq-431-9}{(9)} berechneten \(a_{ik}'\) sind. Die Determinante \(D''\) und die Matrix \(\mathfrak{d}''\) der Form \Go{or-eq-432-12}{(12)} sind also die schon in \Go{or-eq-431-10}{(10)} berechneten Produkte \(s\cdot D\) und \(\mathfrak{d}\cdot\mathfrak{s}\). Sind die \(y_1\), \(y_2\), \(\cdots\), \(y_n\) kogredient mit den \(x_1\), \(x_2\), \(\cdots\), \(x_n\), übt man also jetzt auch auf die \(y\) die Substitution:
\[y_i=\alpha_{i1}y_1'+\alpha_{i2}y_2'+\cdots+\alpha_{in}y_n',\quad i=1,2,\cdots,n,\]
aus, so wird die Form \Go{or-eq-432-12}{(12)} transformiert in:
\[\EqKey{or-eq-432-13}\varphi(x_1',\cdots,x_n'|y_1',\cdots,y_n')=\sum_{i,k}a_{ik}'y_i'x_k',\tag{13}\]
wo die \(a_{ik}'\) durch:
\[a_{ik}'=\alpha_{1i}a_{1k}''+\alpha_{2i}a_{2k}''+\cdots+\alpha_{ni}a_{nk}''\tag{14}\]
gegeben sind. Die Matrix \(\mathfrak{d}'\) der Form \Go{or-eq-432-13}{(13)} ist somit das Produkt \(\mathfrak{s}'\cdot\mathfrak{d}''\) der aus \(\mathfrak{s}\) durch Austausch der Zeilen und Spalten hervorgehenden Matrix \(\mathfrak{s}'\) und der Matrix \(\mathfrak{d}''=\mathfrak{d}\cdot\mathfrak{s}\) der Form \Go{or-eq-432-12}{(12)}.

\NFolio{FR1}{151}Entsprechend dem assoziativen Gesetze, nach dem:
\[\mathfrak{d}'=\mathfrak{s}'\cdot(\mathfrak{d}\cdot\mathfrak{s})=(\mathfrak{s}'\cdot\mathfrak{d})\cdot\mathfrak{s}\tag{15}\]
gilt, gelangt man zur Form \Go{or-eq-432-13}{(13)} auch dadurch, daß man zunächst die \(y\) und dann die \(x\) der Substitution \Go{or-eq-429-3}{(3)} unterwirft, oder auch dadurch, daß man auf beide Variablenreihen gleichzeitig die Substitution \Go{or-eq-429-3}{(3)} ausübt. Berücksichtigen wir noch, daß die Matrizen \(\mathfrak{s}\) und \(\mathfrak{s}'\) gleiche Determinante \(s\) haben, so folgt der Satz: \emph{Erfahren in einer bilinearen Form \Go{or-eq-432-11}{(11)} die \(x\) und \(y\) als „kogrediente“ Variablenreihen gleichzeitig eine nicht-singuläre Substitution \Go{or-eq-429-3}{(3)}, so sind die \(\mathfrak{d}'\), \(D'\) der transformierten Form \Go{or-eq-432-13}{(13)} durch:}
\[\EqKey{or-eq-433-16}\mathfrak{d}'=\mathfrak{s}'\cdot\mathfrak{d}\cdot\mathfrak{s},\quad D'=s^{2}\cdot D\tag{16}\]
\emph{gegeben, so daß die Determinante \(D\) der bilinearen Form eine Invariante des Gewichtes 2 ist.}

Gilt insbesondere \(a_{ki}=a_{ik}\), so heißen die bilineare Form \Go{or-eq-432-11}{(11)} und ihre Determinante \(D\) sowie deren Matrix \emph{symmetrisch.} Ersetzt man in diesem Falle noch \(y_i\) durch \(x_i\), so gelangt man zur \emph{quadratischen Form von \(n\) Variablen:}
\[\EqKey{or-eq-434-17}f(x_1,x_2,\cdots,x_n)=\sum_{i,k}a_{ik}x_ix_k\tag{17}\]
oder explizite:
\[\begin{aligned} f(x_1,\cdots,x_n)=a_{11}x_1^{2}+a_{22}x_2^{2}+\cdots+a_{nn}x_n^{2}+2a_{12}x_1x_2+\cdots&\\ \cdots+2a_{n-1,n}x_{n-1}x_n.& \end{aligned}\tag{18}\]
Für \(\mathfrak{d}\) behalten wir die Bezeichnung \emph{Matrix der quadratischen Form} bei, während wir \(D\) fortan als \emph{die Diskriminante der quadratischen Form} \Go{or-eq-434-17}{(17)} bezeichnen. Aus dem letzten Satze ergibt sich unmittelbar der folgende: \emph{Eine nicht-singuläre Substitution \Go{or-eq-429-3}{(3)} transformiert die Form \Go{or-eq-434-17}{(17)} in:}
\[\varphi(x_1',x_2',\cdots,x_n')=\sum_{i,k}a_{ik}'x_i'x_k',\tag{19}\]
\emph{wo die \(\mathfrak{d}'\) und \(D'\) der transformierten Form durch \Go{or-eq-433-16}{(16)} gegeben sind und also \(D\) eine Invariante vom Gewichte 2 ist, und wo demnach \(D'\) stets und nur zugleich mit \(D\) verschwindet.}

Die \Go{or-f-FR1-131}{S. 131} entwickelten Begriffe der \emph{Funktionaldeterminante}, der \emph{Hesseschen Determinante} und der \emph{Polaren} überträgt man leicht auf Formen beliebiger Grade von \(n\) Variablen \(x_1\), \(x_2\), \(\cdots\), \(x_n\). Die Funktionaldeterminante \(Q\) von irgendwelchen \(n\) Formen \(f_1\), \(f_2\), \(\cdots\), \(f_n\) ist entsprechend der Gleichung \Go{or-eq-383-11}{(11)}, \Go{or-f-FR1-131}{S. 131}, durch:
\[Q(x_1,\cdots,x_n)=\begin{vmatrix} \frac{\partial f_1}{\partial x_1},&\frac{\partial f_1}{\partial x_2},&\cdots,&\frac{\partial f_1}{\partial x_n}\\[7pt] \frac{\partial f_2}{\partial x_1},&\frac{\partial f_2}{\partial x_2},&\cdots,&\frac{\partial f_2}{\partial x_n}\\[7pt] \hdotsfor{4}\\ \frac{\partial f_n}{\partial x_1},&\frac{\partial f_n}{\partial x_2},&\cdots,&\frac{\partial f_n}{\partial x_n} \end{vmatrix}\tag{20}\] \NFolio{FR1}{152}gegeben, während für die Hessesche Determinante \(H\) einer beliebigen Form \(f\):
\[H(x_1,\cdots,x_n)=\begin{vmatrix} \frac{\partial^{2}f}{\partial x_1^{2}},&\frac{\partial^{2}f}{\partial x_1\partial x_2},&\cdots,&\frac{\partial^{2}f}{\partial x_1\partial x_n}\\[7pt] \frac{\partial^{2}f}{\partial x_2\partial x_1},&\frac{\partial^{2}f}{\partial x_2^{2}},&\cdots,&\frac{\partial^{2}f}{\partial x_2\partial x_n}\\[7pt] \hdotsfor{4}\\ \frac{\partial^{2}f}{\partial x_n\partial x_1},&\frac{\partial^{2}f}{\partial x_n\partial x_2},&\cdots,&\frac{\partial^{2}f}{\partial x_n^{2}} \end{vmatrix}\tag{21}\]
gilt und die erste Polare zu erklären ist durch:
\[y_1\frac{\partial f}{\partial x_1}+y_2\frac{\partial f}{\partial x_2}+\cdots+y_n\frac{\partial f}{\partial x_n}.\tag{22}\]

Alle diese Ausdrücke haben auch für beliebiges \(n\) invarianten Charakter. In den hier in Betracht kommenden Fällen ist dies aus den voraufgehenden Überlegungen unmittelbar einleuchtend. Die Funktionaldeterminante der \(n\) linearen Formen \Go{or-eq-431-7}{(7)} ist nämlich einfach deren Determinante \(D\), und ebenso ist die Hessesche Determinante einer quadratischen Form gleich der mit \(2^{n}\) multiplizierten Diskriminante der Form. Endlich aber ist die erste Polare einer quadratischen Form die mit 2 multiplizierte zugehörige symmetrische Bilinearform.

\Head{\SecKey{1.5-s7}\HeadMark{1.5-h437}{§ 7. Rang einer quadratischen Form}§ 7. Rang einer quadratischen Form.}
Ist die durch die Gleichungen \Go{or-eq-429-3}{(3)}, \Go{or-f-FR1-148}{S. 148}, gegebene Substitution \(S\) nicht singulär, so lassen sich jene Gleichungen nach den \(x_1'\), \(x_2'\), \(\cdots\), \(x_n'\) auflösen (vgl. \Go{or-f-FR1-77}{S. 77}) und liefern:
\[\EqKey{or-eq-438-1}x_k'=s^{-1}(\alpha_{1k}'x_1+\alpha_{2k}'x_2+\cdots+\alpha_{nk}'x_n),\quad k=1,2,\cdots,n,\tag{1}\]
wo die \(\alpha_{ik}'\) die zu den Elementen \(\alpha_{ik}\) der Determinante \(s\) gehörenden Komplemente sind. Diese Substitution \Go{or-eq-438-1}{(1)} heißt zu \(S\) \emph{invers} und möge durch \(S'\) bezeichnet werden; sie hat nach \Go{or-f-FR1-66}{S. 66} die Determinante \(s^{-1}\) und ist also wieder nicht singulär.

Es sei nun eine bilineare Form \Go{or-eq-432-11}{(11)}, \Go{or-f-FR1-150}{S. 150}, mit irgendwie gewählten Koeffizienten \(a_{ik}\) vorgelegt. Die Matrix \(\mathfrak{d}\) dieser \(n^{2}\) Elemente \(a_{ik}\) heiße singulär oder nicht-singulär, je nachdem ihr Rang \(r<n\) oder \(=n\) ist. Die auf die \(x\) auszuübende nicht-singuläre Substitution \(S\) liefert die transformierte Form \Go{or-eq-432-12}{(12)}, \Go{or-f-FR1-150}{S. 150}, mit der Matrix \(\mathfrak{d}\cdot\mathfrak{s}\), deren Elemente nach der Regel \Go{or-eq-431-9}{(9)}, \Go{or-f-FR1-150}{S. 150}, zu berechnen sind. Schreibt man eine \((r+1)\)-reihige Determinante dieser Matrix \(\mathfrak{d}'=\mathfrak{d}\cdot\mathfrak{s}\) an, so ist aus dem Gesetze \Go{or-eq-431-9}{(9)}, \Go{or-f-FR1-150}{S. 150}, ersichtlich, daß diese Determinante linear und homogen darstellbar ist in den \((r+1)\)-reihigen Determinanten der aus den in Betracht kommenden \((r+1)\) Zeilen von \(\mathfrak{d}\) bestehenden Matrix. Diese letzteren Determinanten aber sind sämtlich gleich 0, da \(\mathfrak{d}\) den Rang \(r\) hat; also ist der Rang \(r'\) von \(\mathfrak{d}'=\mathfrak{d}\cdot\mathfrak{s}\) sicher \(\leqq r\). Nun wird die Form \Go{or-eq-432-12}{(12)}, \Go{or-f-FR1-150}{S. 150}, durch die in \Go{or-eq-438-1}{(1)} gewonnene nicht-singuläre Substitution \(S'\) in die ursprüngliche Form \Go{or-eq-432-11}{(11)}, \Go{or-f-FR1-150}{S. 150}, zurücktransformiert. Also ist der Rang \(r\) der \NFolio{FR1}{153}ursprünglichen Form zufolge der eben beendeten Überlegung \(\leqq r'\). Es besteht demnach notwendig die Gleichung \(r'=r\). Durch Ausübung der Substitution \(S\) auf die \(y\) findet man in entsprechender Weise, daß der Rang der Matrix \(\mathfrak{s}'\cdot\mathfrak{d}\) gleich dem von \(\mathfrak{d}\) ist \emph{Multipliziert man eine \(n\)-reihige Matrix des Ranges \(r\) in der einen oder der anderen Anordnung mit einer nicht-singulären \(n\)-reihigen Matrix, so hat das Produkt wieder den Rang \(r\).}

Unter dem Range \(r\) einer bilinearen oder einer quadratischen Form soll hinfort der Rang der zugehörigen Matrix \(\mathfrak{d}\) verstanden werden. Aus dem eben bewiesenen Satze und der ersten Gleichung \Go{or-eq-433-16}{(16)}, \Go{or-f-FR1-151}{S. 151}, folgt dann der Satz: \emph{Der Rang \(r\) einer bilinearen oder einer quadratischen Form erweist sich als unveränderlich gegenüber einer Transformation der Form durch eine nicht-singuläre lineare Substitution, d. h. die transformierte Form hat den gleichen Rang wie die ursprüngliche.}

Die Bedeutung des Ranges \(r\) einer quadratischen Form geht aus der folgenden Überlegung hervor: Wir setzen mittels der Koeffizienten der Form die \(n\) linearen homogenen Gleichungen:
\[\EqKey{or-eq-441-2}\left\{\begin{aligned} &a_{11}x_1+a_{12}x_2+\cdots+a_{1n}x_n=0,\\ &a_{21}x_1+a_{22}x_2+\cdots+a_{2n}x_n=0,\\ &\hdotsfor{1}\\ &a_{n1}x_1+a_{n2}x_2+\cdots+a_{nn}x_n=0 \end{aligned}\right.\tag{2}\]
mit einer Determinante des Ranges \(r\) an. Nach den \Go{or-f-FR1-80}{S. 80} ff. entwickelten Sätzen hat das System dieser \(n\) homogenen linearen Gleichungen \((n-r)\) linear-unabhängige Lösungssysteme, die wir durch:
\[\EqKey{or-eq-441-3}\begin{matrix} \alpha_{1,r+1}, & \alpha_{2,r+1}, & \cdots, & \alpha_{n,r+1},\\ \hdotsfor{4}\\ \alpha_{1,n}, & \alpha_{2,n}, & \cdots, & \alpha_{nn} \end{matrix}\tag{3}\]
bezeichnen wollen, und in denen (was hier jedoch nicht weiter in Betracht kommt) alle Lösungssysteme von \Go{or-eq-441-2}{(2)} in der a. a. O. angegebenen Art mittels \((n-r)\) frei wählbarer Faktoren \(\sigma\) darstellbar sind. Es bestehen also die \(n(n-r)\) Gleichungen:
\[\EqKey{or-eq-441-4}a_{i1}\alpha_{1k}+a_{i2}\alpha_{2k}+\cdots+a_{in}\alpha_{nk}=0,\quad i=1,\cdots,n;\ k=r+1,\cdots,n,\tag{4}\]
und die lineare Unabhängigkeit der Lösungen \Go{or-eq-441-3}{(3)} läuft darauf hinaus, daß die Matrix \Go{or-eq-441-3}{(3)} den Rang \((n-r)\) hat. Dann aber hat es keine Schwierigkeit, dieser Matrix \(r\) Anfangszeilen derart vorzuordnen, daß in:
\[\EqKey{or-eq-441-5}\begin{matrix} \alpha_{11}, & \alpha_{21}, & \cdots, & \alpha_{n1},\\ \alpha_{12}, & \alpha_{22}, & \cdots, & \alpha_{n2},\\ \hdotsfor{4}\\ \alpha_{1n}, & \alpha_{2n}, & \cdots, & \alpha_{nn} \end{matrix}\tag{5}\]
eine nicht-singuläre quadratische Matrix vorliegt\Fn{Man kann z. B. nötigenfalls durch Umordnung der Unbekannten in \Go{or-eq-441-2}{(2)} erreichen, daß der letzte \((n-r)\)-reihige Hauptminor der zur Matrix \Go{or-eq-441-5}{(5)} gehörenden Determinante von \(0\) verschieden ist. Setzt man dann \(\alpha_{11}=\alpha_{22}=\cdots=\alpha_{rr}=1\) und die übrigen Elemente der \(r\) ersten Zeilen \Go{or-eq-441-5}{(5)} gleich \(0\), so liegt eine nicht-singuläre Matrix vor.}.

\NFolio{FR1}{154}Unter Austausch der Zeilen und Spalten bilden wir nun die nicht-singuläre Substitution der Matrix \(\mathfrak{s}\):
\[\EqKey{or-eq-442-6}x_i=\alpha_{i1}x_1'+\alpha_{i2}x_2'+\cdots+\alpha_{in}x_n',\quad i=1,2,\cdots,n\tag{6}\]
und gehen zunächst zu der \Go{or-f-FR1-150}{S. 150} mit \(\mathfrak{d}''=\mathfrak{d}\cdot\mathfrak{s}\) bezeichneten Matrix der \(a_{ik}''\), die zufolge der Gleichungen \Go{or-eq-441-4}{(4)} in ihren letzten \((n-r)\) Spalten lauter Elemente \(0\) hat:
\[\EqKey{or-eq-442-7}\begin{matrix} a_{11}'', & \cdots, & a_{1r}'', & 0, & \cdots, & 0,\\ a_{21}'', & \cdots, & a_{2r}'', & 0, & \cdots, & 0,\\ \hdotsfor{6}\\ a_{n1}'', & \cdots, & a_{nr}'', & 0, & \cdots, & 0. \end{matrix}\tag{7}\]
Somit wird auch das Produkt der Matrizen \Go{or-eq-441-5}{(5)} und \Go{or-eq-442-7}{(7)}, das uns die Matrix \(\mathfrak{d}'=\mathfrak{s}'\cdot(\mathfrak{d}\cdot\mathfrak{s})\) der transformierten quadratischen Form liefert, in den \((n-r)\) letzten Spalten lauter Elemente \(0\) aufweisen. Aber die Matrix einer quadratischen Form ist symmetrisch, so daß die Matrix \(\mathfrak{d}'\) auch in ihren letzten \((n-r)\) Zeilen lauter Elemente \(0\) aufweist.

Die mittels der Substitution \Go{or-eq-442-6}{(6)} transformierte Form enthält demgemäß nur mehr die Variablen \(x_1'\), \(x_2'\), \(\cdots\), \(x_r'\). Auf weniger als \(r\) Variable kann man andererseits die quadratische Form des Ranges \(r\) keinenfalls transformieren; denn es würde sonst der Rang der transformierten Form \(<r\) sein, während doch die Unveränderlichkeit des Ranges bei linearer Transformation feststeht. Es gilt demnach der folgende, die Bedeutung des Ranges einer quadratischen Form aufklärende Satz: \emph{Eine quadratische Form \(f(x_1,\penalty300 x_2,\penalty300 \cdots,\penalty300 x_n)\) vom Range \(r\) läßt sich durch eine nicht-singuläre Substitution auf eine Form von \(r\), aber nicht auf eine Form von weniger als \(r\) Variablen transformieren.}

\Head{\SecKey{1.5-s8}\HeadMark{1.5-h444}{§ 8. Kanonische Gestalt einer quadratischen Form von n Variablen}§ 8. Kanonische Gestalt einer quadratischen Form von \(n\) Variablen.}
Es besteht der folgende Satz: \emph{Eine quadratische Form \(f(x_1,\penalty300 x_2,\penalty300 \cdots,\penalty300 x_n)\) des Ranges \(r\) ist mittels einer nicht-singulären Substitution transformierbar in eine Form, die nur aus \(r\) quadratischen Gliedern besteht:}
\[\EqKey{or-eq-445-1}f=b_1x_1'^2+b_2x_2'^2+\cdots+b_rx_r'^2.\tag{1}\]

Wir vollziehen diesen Übergang durch mehrere Transformationen. Bei deren Zusammenfassung zu einer einzigen Transformation kommen dann die Darlegungen vom Anfang des \Go{or-1.5-s6}{§ 6} (\Go{or-f-FR1-148}{S. 148}) zur Geltung. Insbesondere lassen sich mehrere nicht-singuläre Substitutionen, die wir hintereinander ausüben, zu einer einzigen nicht-singulären Substitution zusammenfassen. Die Determinante der zusammengesetzten Substitution ist nämlich gleich dem Produkte der Determinanten der zusammensetzenden Substitutionen.

Zunächst werden wir nach \Go{or-1.5-s7}{§ 7} zu einer transformierten Form mit nur \(r\) Variablen \(x_1'\), \(x_2'\), \(\cdots\), \(x_r'\) gehen, aus der also der Rest der Variablen \(x_{r+1}'\), \(\cdots\), \(x_n'\) herausgefallen ist. Eine dann weiter auszuübende Substitution, die sich nur auf die \(x_1'\), \(x_2'\), \(\cdots\), \(x_r'\) bezieht, kann man übrigens sofort auch \NFolio{FR1}{155}zu einer Substitution der \(x_1'\), \(x_2'\), \(\cdots\), \(x_n'\) ausgestalten, indem man die \((n-r)\) Gleichungen \(x_{r+1}'=x_{r+1}''\), \(\cdots\), \(x_n'=x_n''\) hinzusetzt.

Wir schreiben nun unsere Form unter Fortlassung der oberen Indizes an den neuen Variablen und Koeffizienten:
\[\EqKey{or-eq-448-2}f=a_{11}x_1^2+\cdots+a_{rr}x_r^2+2a_{12}x_1x_2+\cdots+2a_{r-1,r}x_{r-1}x_r\tag{2}\]
und beweisen den aufgestellten Satz durch das Schlußverfahren der vollständigen Induktion. Der Satz ist für \(r=1\) richtig, wo sich die Formen unmittelbar in der Gestalt \(a_{11}x_1^2\) darbieten. Er sei bereits bewiesen für Formen mit weniger als \(r\) Variablen. Dann ist zu zeigen, daß er auch für Formen von \(r\) Variablen gilt.

Verschwinden erstlich die Koeffizienten der quadratischen Glieder in \Go{or-eq-448-2}{(2)} nicht alle, so dürfen wir, was nötigenfalls durch Auswechselung der Indizes erreichbar ist, \(a_{11}\neq 0\) voraussetzen. Dann ist die Differenz:
\[f-\frac{1}{a_{11}}(a_{11}x_1+a_{12}x_2+\cdots+a_{1r}x_r)^2\tag{3}\]
eine nur noch die \(x_2\), \(x_3\), \(\cdots\), \(x_r\) enthaltende quadratische Form \(\varphi(x_2,\cdots,x_r)\). Wir transformieren nun durch die nicht-singuläre Substitution:
\[\begin{aligned} &x_1=a_{11}^{-1}(x_1'-a_{12}x_2'-a_{13}x_3'-\cdots-a_{1r}x_r'),\\ &x_2=x_2',\ x_3=x_3',\cdots,x_r=x_r', \end{aligned}\]
aus der sich:
\[a_{11}x_1+a_{12}x_2+\cdots+a_{1r}x_r=x_1'\]
berechnet, und finden als transformierte Form:
\[f=a_{11}^{-1}x_1'^2+\varphi(x_2',x_3',\cdots,x_r').\tag{4}\]
Da nun der Annahme nach die Form \(\varphi\) durch eine weitere nur die \(x_2'\), \(\cdots\), \(x_r'\) ändernde Substitution in ein Aggregat von \((r-1)\) quadratischen Gliedern transformierbar ist, so ist im vorliegenden Falle der Satz bewiesen.

Fallen alle quadratischen Glieder in \Go{or-eq-448-2}{(2)} fort, so wird doch nicht auch noch der Rest der Glieder fortfallen; es wäre nämlich sonst \(r=0\) und die Form würde identisch verschwinden, was als ausgeschlossen gelten darf. Wir dürfen jetzt \(a_{12}\neq 0\) annehmen, was nötigenfalls durch Auswechselung der Indizes erreichbar ist. Dann erkennen wir aber in:
\[f-\frac{2}{a_{12}}(a_{12}x_2+a_{13}x_3+\cdots+a_{1r}x_r)(a_{21}x_1+a_{23}x_3+a_{24}x_4+\cdots+a_{2r}x_r),\]
wo \(a_{21}=a_{12}\) sein soll, eine nur noch von \(x_3\), \(\cdots\), \(x_r\) abhängende quadratische Form \(\psi(x_3,\penalty300 x_4,\penalty300 \cdots,\penalty300 x_r)\). Wir wenden nun die nicht-singuläre Substitution:
\[\begin{aligned} &x_1=a_{21}^{-1}(x_2'-a_{23}x_3'-a_{24}x_4'-\cdots-a_{2r}x_r'),\\ &x_2=a_{12}^{-1}(x_1'-a_{13}x_3'-a_{14}x_4'-\cdots-a_{1r}x_r'),\\ &x_3=x_3',\ x_4=x_4',\ \cdots,x_r=x_r' \end{aligned}\]
an, aus der sich:
\[\begin{aligned} &a_{12}x_2+a_{13}x_3+\cdots+a_{1r}x_r=x_1',\\ &a_{21}x_1+a_{23}x_3+\cdots+a_{2r}x_r=x_2' \end{aligned}\] \NFolio{FR1}{156}ergibt. Die Form \(f\) nimmt die transformierte Gestalt an:
\[f=2a_{12}^{-1}x_1'x_2'+\psi(x_3',x_4',\cdots,x_r'),\]
so daß wir durch die weitere nicht-singuläre Substitution:
\[x_1'=x_1''+x_2'',\quad x_2'=x_1''-x_2'',\quad x_3'=x_3'',\cdots,x_r'=x_r''\]
zur transformierten Form gelangen:
\[f=2a_{12}^{-1}x_1''^2-2a_{12}^{-1}x_2''^2+\psi(x_3'',x_4'',\cdots,x_r'').\tag{5}\]
Der Annahme nach ist \(\psi\) durch eine nur die \(x_3''\), \(\cdots\), \(x_r''\) ändernde nicht-singuläre Substitution auf ein Aggregat von \((r-2)\) quadratischen Gliedern transformierbar. Also ist nunmehr unser Satz allgemein bewiesen.

Transformiert man die Form \Go{or-eq-445-1}{(1)} jetzt durch die nicht-singuläre Substitution:
\[\EqKey{or-eq-451-6}x_1'=\frac{1}{\sqrt{b_1}}x_1'',\quad x_2'=\frac{1}{\sqrt{b_2}}x_2'',\quad\cdots,\quad x_r'=\frac{1}{\sqrt{b_r}}x_r'',\tag{6}\]
so gelangt man zur \emph{kanonischen Gestalt einer quadratischen Form vom Range \(r\) in \(n\) Variablen:}
\[\EqKey{or-eq-451-7}f=x_1''^2+x_2''^2+\cdots+x_r''^2,\tag{7}\]
die also stets durch eine nicht-singuläre Substitution erreichbar ist.

Im Anschluß an diese Gestalt können wir die Frage der \emph{Reduzibilität einer quadratischen Form \(f(x_1,\penalty300 x_2,\penalty300 \cdots,\penalty300 x_n)\)} erörtern. Es ist einleuchtend, daß es sich hier um eine Eigenschaft der Form handelt, die bei linearer Transformation nicht aufgehoben wird. Es genügt also, die Reduzibilität an der kanonischen Form:
\[f=x_1^2+x_2^2+\cdots+x_r^2\tag{8}\]
zu prüfen. In den beiden niedersten Fällen \(r=1\) und \(r=2\) ist die Form sicher reduzibel, nämlich in die Faktoren \(x_1\cdot x_1\) bzw. \((x_1+ix_2)(x_1-ix_2)\) ersten Grades zerlegbar. Für \(r\geqq 3\) müßte im Falle der Reduzibilität eine Gleichung:
\[x_1^2+x_2^2+\cdots+x_r^2=(e_1x_1+e_2x_2+\cdots+e_rx_r)(e_1^{-1}x_1+e_2^{-1}x_2+\cdots+e_r^{-1}x_r)\]
mit von \(0\) verschiedenen Koeffizienten \(e\) bestehen. Da links keine Glieder mit \(x_1x_2\), \(x_1x_3\) und \(x_2x_3\) auftreten, müßten für \(e_1\), \(e_2\), \(e_3\) die Gleichungen:
\[e_1^2+e_2^2=0,\quad e_1^2+e_3^2=0,\quad e_2^2+e_3^2=0\]
bestehen, die jedoch keine von \(0\) verschiedenen Lösungen \(e_1\), \(e_2\), \(e_3\) zulassen. Es besteht also, falls wir die identisch verschwindenden Formen wieder ausschließen, der folgende Satz: \emph{Eine quadratische Form \(f(x_1,\penalty300 x_2,\penalty300 \cdots,\penalty300 x_n)\) von \(n\) Variablen ist stets und nur dann reduzibel, wenn ihr Rang \(r\) gleich \(1\) oder gleich \(2\) ist.}

Bisher waren die Variablen und die Koeffizienten von \(f\) beliebige komplexe Größen. Eine wichtige Weiterführung der Überlegung kommt zur Geltung, wenn wir jetzt die Variablen und Koeffizienten der Form als \emph{reell} voraussetzen und entsprechend nur noch durch \emph{reelle} nicht-singuläre \NFolio{FR1}{157}Substitutionen transformieren. Bei Herstellung der Gestalt \Go{or-eq-445-1}{(1)} der Form bedienten wir uns ausschließlich rationaler Rechnungen, bleiben also im reellen Gebiete. Dagegen ist die Substitution \Go{or-eq-451-6}{(6)}, die zur kanonischen Form \Go{or-eq-451-7}{(7)} führte, nur dann noch reell, wenn alle Koeffizienten \(b\) in \Go{or-eq-445-1}{(1)} positiv sind. Wir können demnach bei Gebrauch reeller Substitutionen nicht stets diese kanonische Form \Go{or-eq-451-7}{(7)} erreichen, sondern müssen unterscheiden, ob die Koeffizienten \(b_1\), \(b_2\), \(\cdots\), \(b_r\), die alle von \(0\) verschieden sind, positiv oder negativ sind. Es seien \(\mu\) von ihnen \(>0\) und also \(r-\mu\) negativ. Wir denken die \(\mu\) positiven Glieder an erster Stelle angeordnet\Fn{Eine Permutation der \(x\) ist eine nicht-singuläre Substitution.}. \emph{An Stelle von \Go{or-eq-451-7}{(7)} tritt dann die kanonische Form:}
\[\EqKey{or-eq-453-9}x_1^2+x_2^2+\cdots+x_{\mu}^2-x_{\mu+1}^2-\cdots-x_r^2\tag{9}\]
\emph{als durch eine „reelle“ nicht-singuläre Substitution erreichbar, so daß wir den Möglichkeiten \(\mu=0,\penalty300 1,\penalty300 2,\penalty300 \cdots,\penalty300 r\) entsprechend bei reellen quadratischen Formen \(f(x_1,\penalty300 x_2,\penalty300 \cdots,\penalty300 x_n)\) des Ranges \(r\) und bei alleinigem Gebrauch reeller Substitutionen \((r+1)\) verschiedene kanonische Formen zu unterscheiden haben.}

Bei der einzelnen Form \(f(x_1,\penalty300 x_2,\penalty300 \cdots,\penalty300 x_n)\) ist die Transformation auf eine kanonische Gestalt \Go{or-eq-453-9}{(9)} in vielen verschiedenen Arten vollziehbar. Dabei gilt der als \emph{„Trägheitsgesetz der quadratischen Formen“} bezeichnete Satz: \emph{Transformiert man eine quadratische Form \(f(x_1,\penalty300 x_2,\penalty300 \cdots,\penalty300 x_n)\) des Ranges \(r\) mit reellen Koeffizienten durch eine reelle nicht-singuläre Substitution auf die kanonische Gestalt \Go{or-eq-453-9}{(9)}, so ist, wie auch im übrigen diese Transformation vollzogen wird, die dabei eintretende Anzahl \(\mu\) der positiven Quadrate eine mit der Form \(f\) festbestimmte Zahl}\Fn{Das Trägheitsgesetz der quadratischen Formen ist im Jahre 1852 von \Sp{Sylvester} im Phylosophical\Sic{33} Magazine mitgeteilt worden.}. Die Form \(f\) möge durch die zur Substitution \(S'\):
\[x_i'=\alpha_{i1}x_1+\alpha_{i2}x_2+\cdots+\alpha_{in}x_n,\quad i=1,2,\cdots,n\]
inverse Substitution \(S\) transformiert werden in:
\[\EqKey{or-eq-454-10}x_1'^2+x_2'^2+\cdots+x_{\mu}'^2-x_{\mu+1}'^2-\cdots-x_r'^2,\tag{10}\]
sowie andererseits durch die zu:
\[x_i''=\beta_{i1}x_1+\beta_{i2}x_2+\cdots+\beta_{in}x_n,\quad i=1,2,\cdots,n\]
inverse Substitution in:
\[\EqKey{or-eq-454-11}x_1''^2+x_2''^2+\cdots+x_{\nu}''^2-x_{\nu+1}''^2-\cdots-x_r''^2.\tag{11}\]
Denken wir in \Go{or-eq-454-10}{(10)} und \Go{or-eq-454-11}{(11)} für die \(x'\), \(x''\) ihre Ausdrücke in den ursprünglichen \(x_1\), \(x_2\), \(\cdots\), \(x_n\) eingetragen, so ist die Gleichung:
\[\EqKey{or-eq-454-12}x_1'^2+\cdots+x_{\mu}'^2-x_{\mu+1}'^2-\cdots-x_r'^2=x_1''^2+\cdots+x_{\nu}''^2-x_{\nu+1}''^2-\cdots-x_r''^2\tag{12}\]
eine in den \(x_1\), \(x_2\), \(\cdots\), \(x_n\) bestehende Identität. Wir nehmen nun an, daß die Anzahlen \(\mu\) und \(\nu\) verschieden seien, und daß etwa \(\mu<\nu\) zutreffe. \NFolio{FR1}{158}Dann ist folgende Überlegung möglich: Die Anzahl \((\mu+n-\nu)\) der linearen homogenen Gleichungen:
\[\EqKey{or-eq-454-13}\left\{\begin{aligned} &\alpha_{11}x_1&&+\alpha_{12}x_2&&+\cdots+\alpha_{1n}x_n&&=0,\\ &\hdotsfor{7}\\ &\alpha_{\mu 1}x_1&&+\alpha_{\mu 2}x_2&&+\cdots+\alpha_{\mu n}x_n&&=0,\\ &\beta_{\nu+1,1}x_1&&+\beta_{\nu+1,2}x_2&&+\cdots+\beta_{\nu+1,n}x_n&&=0,\\ &\hdotsfor{7}\\ &\beta_{n1}x_1&&+\beta_{n2}x_2&&+\cdots+\beta_{nn}x_n&&=0 \end{aligned}\right.\tag{13}\]
ist kleiner als die Anzahl \(n\) der Unbekannten. Nach \Go{or-f-FR1-80}{S. 80} ff. ist demnach ein System reeller, nicht durchweg verschwindender Lösungen \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_n\) der Gleichungen \Go{or-eq-454-13}{(13)} angebbar. Setzen wir alsdann:
\[\begin{aligned} &\alpha_{i1}\varepsilon_1+\alpha_{i2}\varepsilon_2+\cdots+\alpha_{in}\varepsilon_n=\eta_i,\quad i=\mu+1,\cdots,r,\\ &\beta_{i1}\varepsilon_1+\beta_{i2}\varepsilon_2+\cdots+\beta_{in}\varepsilon_n=\zeta_i,\quad i=1,2,\cdots,\nu, \end{aligned}\]
so ergibt sich aus der Gleichung \Go{or-eq-454-12}{(12)}, wenn wir \(x_1=\varepsilon_1\), \(x_2=\varepsilon_2\), \(\cdots\), \(x_n=\varepsilon_n\) eintragen:
\[-\eta_{\mu+1}^2-\eta_{\mu+2}^2-\cdots-\eta_r^2=\zeta_1^2+\zeta_2^2+\cdots+\zeta_{\nu}^2.\]
Nun sind die \(\eta\) und \(\zeta\) sämtlich reell; also zeigt die letzte Gleichung, daß sie durchweg verschwinden. Die \(\varepsilon\) befriedigen demnach die \(n\) Gleichungen:
\[\beta_{i1}\varepsilon_1+\beta_{i2}\varepsilon_2+\cdots+\beta_{in}\varepsilon_n=0,\quad i=1,2,\cdots,n,\]
so daß, da die \(\varepsilon\) nicht alle gleich \(0\) sind, die Determinante \(|\beta_{ik}|\) verschwindet. Das aber widerspricht der Tatsache, daß die Form \Go{or-eq-454-11}{(11)} durch eine nicht-singuläre Substitution gewonnen wurde. Die Annahme \(\mu\neq\nu\) ist also abzuweisen.

Eine reelle quadratische Form hat demnach gegenüber den reellen linearen Transformationen \emph{zwei} invariable ganze Zahlen, den Rang \(r\) und die Anzahl \(\mu\) der positiven Quadrate zugehöriger kanonischer Formen. In den beiden Extremfällen \(\mu=r\) und \(\mu=0\) enthält eine zugehörige kanonische Form nur positive bzw. nur negative Quadrate. Die quadratische Form heißt dann \emph{definit}, und man unterscheidet \emph{positive} und \emph{negative definite Formen}, je nachdem \(\mu=r\) oder \(\mu=0\) ist. Eine definite Form hat für reelle Werte der Variablen stets nur Werte von einerlei Vorzeichen. Liegen diese Extremfälle nicht vor, hat also die kanonische Form sowohl positive als negative Quadrate, so heißt die Form \(f(x_1,\penalty300 x_2,\penalty300 \cdots,\penalty300 x_n)\) \emph{indefinit.}

\Head{\SecKey{1.5-s9}\HeadMark{1.5-h456}{§ 9. Weiteres über die kanonische Gestalt einer reellen quadratischen Form}§ 9. Weiteres über die kanonische Gestalt einer reellen quadratischen Form.}
Die letzten Entwicklungen hängen eng zusammen mit den Darlegungen von \Go{or-f-FR1-75}{S. 75} ff. über die Reihen von Hauptminoren einer symmetrischen Determinante. Die quadratische Form \(f(x_1,\penalty300 x_2,\penalty300 \cdots,\penalty300 x_n)\) habe wieder reelle Koeffizienten, und ihre Diskriminante, die eine symmetrische Determinante:
\[\EqKey{or-eq-457-1}D=\begin{vmatrix} a_{11}, & a_{12}, & \cdots, & a_{1n}\\ a_{21}, & a_{22}, & \cdots, & a_{2n}\\ \hdotsfor{4}\\ a_{n1}, & a_{n2}, & \cdots, & a_{nn} \end{vmatrix}\tag{1}\] \NFolio{FR1}{159}ist, habe den Rang \(r\). Wir denken nötigenfalls durch Umstellung der Glieder der Form und entsprechende Änderung der Indizes eine Anordnung hergestellt, bei der die in der Matrix \Go{or-eq-441-3}{(3)}, \Go{or-f-FR1-153}{S. 153}, an letzter Stelle rechts stehende \((n-r)\)-reihige Determinante nicht verschwindet. Wir üben dann entsprechend der Note \Go{or-f-FR1-153}{S. 153} die nicht-singuläre Substitution \Go{or-eq-442-6}{(6)}, \Go{or-f-FR1-154}{S. 154}, in der besonderen Gestalt:
\[\EqKey{or-eq-457-2}\left\{\begin{aligned} &x_1&&=x_1'+\alpha_{1,r+1}x_{r+1}'&&+\cdots+\alpha_{1n}x_n',\\ &x_2&&=x_2'+\alpha_{2,r+1}x_{r+1}'&&+\cdots+\alpha_{2n}x_n',\\ &\hdotsfor{5}\\ &x_r&&=x_r'+\alpha_{r,r+1}x_{r+1}'&&+\cdots+\alpha_{rn}x_n',\\ &x_{r+1}&&=\phantom{x_r'+{}}\alpha_{r+1,r+1}x_{r+1}'&&+\cdots+\alpha_{r+1,n}x_n',\\ &\hdotsfor{5}\\ &x_n&&=\phantom{x_r'+{}}\alpha_{n,r+1}x_{r+1}'&&+\cdots+\alpha_{nn}x_n' \end{aligned}\right.\tag{2}\]
aus und gelangen nach \Go{or-f-FR1-154}{S. 154} zu einer transformierten Form, die nur noch die Variablen \(x_1'\), \(x_2'\), \(\cdots\), \(x_r'\) enthält, in der also alle übrigen Glieder infolge Verschwindens der Koeffizienten ausfallen. Wegen der besonderen Bauart der Substitution \Go{or-eq-457-2}{(2)} aber \emph{treten in der transformierten Form bei allen nur die \(x_1'\), \(x_2'\), \(\cdots\), \(x_r'\) enthaltenden Gliedern wieder die ursprünglichen Koeffizienten auf:}
\[\EqKey{or-eq-457-3}\begin{gathered} f(x_1,x_2,\cdots,x_n)=f(x_1',x_2',\cdots,x_r',x_{r+1},\cdots,x_r\Sic{34})=\sum_{i,k}a_{ik}x_i'x_k',\\ i,k=1,2,\cdots,r. \end{gathered}\tag{3}\]
Wir nennen die Form, da sie die Variablen \(x_{r+1}\), \(\cdots\), \(x_r\)\Sic{35} nicht mehr enthält, kurz \(f(x_1',\penalty300 x_2',\penalty300 \cdots,\penalty300 x_r')\); ihre Diskriminante, die nach \Go{or-f-FR1-153}{S. 153} wieder den Rang \(r\) hat, ist der \(r\)-reihige Hauptminor:
\[\EqKey{or-eq-457-4}M^{(r)}=\begin{vmatrix} a_{11}, & a_{12}, & \cdots, & a_{1r}\\ a_{21}, & a_{22}, & \cdots, & a_{2r}\\ \hdotsfor{4}\\ a_{r1}, & a_{r2}, & \cdots, & a_{rr} \end{vmatrix}\tag{4}\]
der symmetrischen Determinante \Go{or-eq-457-1}{(1)}. Es gilt also \(M^{(r)}\neq 0\).

Man kann nun, indem man nötigenfalls die verbleibenden Variablen nochmals umordnet und eine entsprechende Umstellung der Zeilen und Spalten der Determinante \Go{or-eq-457-4}{(4)} vornimmt, für die Determinante \Go{or-eq-457-4}{(4)} eine Hauptminorenreihe:
\[\EqKey{or-eq-458-5}M^{(0)},\ M^{(1)},\ M^{(2)},\ \cdots,\ M^{(r)}\tag{5}\]
herstellen, die durch die \Go{or-f-FR1-76}{S. 76} genannten Eigenschaften ausgezeichnet ist. Es gilt also erstlich \(M^{(0)}=1\), \(M^{(r)}\neq 0\). Sollte aber ein mittleres Glied \(M^{(\nu)}\) der Reihe \Go{or-eq-458-5}{(5)} verschwinden, so sind \(M^{(\nu-1)}\) und \(M^{(\nu+1)}\) von \(0\) verschieden und von entgegengesetzten Vorzeichen, und es verschwinden übrigens alle \(M^{(\nu-1)}\) enthaltenden Hauptminoren mit \(\nu\) Reihen von \Go{or-eq-457-4}{(4)}.

Ist nun erstlich \(M^{(r-1)}\neq 0\), so stellen wir aus der transformierten Form \Go{or-eq-457-3}{(3)} die quadratische Form:
\[\EqKey{or-eq-459-6}f_1=f(x_1',x_2',\cdots,x_r')-\lambda x_r'^2\tag{6}\] \NFolio{FR1}{160}der Diskriminante:
\[\EqKey{or-eq-459-7}\begin{vmatrix} a_{11}, & a_{12}, & \cdots, & a_{1r}\\ a_{21}, & a_{22}, & \cdots, & a_{2r}\\ \hdotsfor{4}\\ a_{r1}, & a_{r2}, & \cdots, & a_{rr}-\lambda \end{vmatrix}=M^{(r)}-\lambda M^{(r-1)}\tag{7}\]
her. Bestimmen wir \(\lambda\) durch Nullsetzen dieser Determinante zu:
\[\lambda=\frac{M^{(r)}}{M^{(r-1)}},\tag{8}\]
so erhält die Form \(f_1\) den Rang \((r-1)\). Um sie auf eine Form von \((r-1)\) Variablen zu transformieren, haben wir nach \Go{or-f-FR1-153}{S. 153} ff. zu verfahren und ein dem System \Go{or-eq-441-3}{(3)}, \Go{or-f-FR1-153}{S. 153}, entsprechendes Lösungssystem herzustellen. Ein solches besitzen wir in den Komplementen:
\[A_{r,1},\ A_{r,2},\ \cdots,\ A_{rr}=M^{(r-1)}\neq 0\]
der Elemente der letzten Zeile in \Go{or-eq-459-7}{(7)} oder \Go{or-eq-457-4}{(4)}. Die \Go{or-eq-457-2}{(2)} nachgebildete, nicht-singuläre Substitution\Fn{Will man diese und die folgenden Substitutionen als solche von \(n\) Variablen denken, so sind alle nicht auftretenden Variablen unverändert zu lassen.}:
\[x_1'=x_1''+A_{r1}x_r'',\cdots,x_{r-1}'=x_{r-1}''+A_{r,r-1}x_r'',\ x_r'=A_{rr}x_r''\tag{9}\]
transformiert dann \(f_1\) in die quadratische Form der \((r-1)\) Variablen \(x_1''\), \(x_2''\), \(\cdots\), \(x_{r-1}''\):
\[\sum_{i,k}a_{i,k}x_i''x_k'',\quad i,k=1,2,\cdots,r-1\tag{10}\]
\emph{wieder mit den ursprünglichen Koeffizienten}, soweit sie noch in Betracht kommen. Für die gegebene Form \(f\) aber folgt aus \Go{or-eq-459-6}{(6)} die Darstellung:
\[\EqKey{or-eq-459-11}f=\sum_{i,k}a_{ik}x_i''x_k''+\lambda A_{rr}^2x_r''^2,\quad i,k=1,2,\cdots,r-1.\tag{11}\]

Es ist nun zweitens möglich, daß \(M^{(r-1)}=0\) ist. Dann aber gilt \(M^{(r-2)}\neq 0\), \(M^{(r)}\) und \(M^{(r-2)}\) haben verschiedene Vorzeichen, und es verschwindet außer \(M^{(r-1)}\) auch noch der andere \(M^{(r-2)}\) enthaltende \((r-1)\)-reihige Hauptminor \(A_{r-1,r-1}\) der Determinante \Go{or-eq-457-4}{(4)}. An Stelle von \Go{or-eq-459-6}{(6)} bilde man jetzt die Form:
\[\EqKey{or-eq-460-12}f_2=f(x_1',x_2',\cdots,x_r')-2\lambda x_{r-1}'x_r'\tag{12}\]
mit der Diskriminante:
\[\EqKey{or-eq-460-13}\begin{gathered} \begin{vmatrix} a_{11}, & \cdots, & a_{1,r-1}, & a_{1r}\\ \hdotsfor{4}\\ a_{r-1,1}, & \cdots, & a_{r-1,r-1}, & a_{r-1,r}-\lambda\\ a_{r1}, & \cdots, & a_{r,r-1}-\lambda, & a_{rr} \end{vmatrix}\\ =M^{(r)}-\lambda A_{r-1,r}-\lambda A_{r,r-1}-\lambda^2M^{(r-2)}, \end{gathered}\tag{13}\] \NFolio{FR1}{161}unter \(A_{ik}\) wie üblich das Komplement des Elementes \(a_{ik}\) in der Determinante \Go{or-eq-457-4}{(4)} verstanden. Da wegen der Symmetrie \(A_{r-1,r}=A_{r,r-1}\) ist, so wird der Rang der Form \Go{or-eq-460-12}{(12)} kleiner als \(r\) sein, falls wir für \(\lambda\) eine Lösung der quadratischen Gleichung:
\[\EqKey{or-eq-460-14}M^{(r)}-2\lambda A_{r-1,r}-\lambda^2M^{(r-2)}=0\tag{14}\]
eintragen. Nach dem auch schon \Go{or-f-FR1-74}{S. 74} ff. mehrfach benutzten Satze \Go{or-eq-222-7}{(7)}, \Go{or-f-FR1-68}{S. 68}, gilt aber für die Determinante \Go{or-eq-457-4}{(4)} die Gleichung:
\[A_{r-1,r-1}\cdot M^{(r-1)}-A_{r-1,r}^2=M^{(r-2)}M^{(r)},\]
also, da das erste Glied verschwindet:
\[\EqKey{or-eq-460-15}A_{r-1,r}^2+M^{(r-2)}M^{(r)}=0.\tag{15}\]
Die quadratische Gleichung \Go{or-eq-460-14}{(14)} hat also nur die eine Lösung:
\[\lambda=\frac{M^{(r)}}{A_{r-1,r}},\tag{16}\]
wo der Nenner zufolge \Go{or-eq-460-15}{(15)} von \(0\) verschieden ist.

Tragen wir jetzt diesen Wert \(\lambda\) in \Go{or-eq-460-13}{(13)} ein, so wird der Rang dieser Determinante \(<r\). Er ist aber \(\geqq r-2\), da \(M^{(r-2)}\neq 0\) ist. Nun sind die beiden \(M^{(r-2)}\) enthaltenden \((r-1)\)-reihigen Hauptminoren der Determinante \Go{or-eq-460-13}{(13)} identisch mit den entsprechenden Hauptminoren \(A_{r-1,r-1}\) und \(A_{rr}=M^{(r-1)}\) der Determinante \Go{or-eq-457-4}{(4)}. Diese aber verschwinden der Annahme gemäß. Da auch der einzige \(r\)-reihige Minor, nämlich die Determinante \Go{or-eq-460-13}{(13)} selbst verschwindet, so ist nach dem ersten Satze in \Go{or-1.2-s11}{§ 11}, \Go{or-f-FR1-73}{S. 73} ff., \emph{der Rang der Determinante \Go{or-eq-460-13}{(13)} und damit der der quadratischen Form \Go{or-eq-460-12}{(12)} gleich \((r-2)\).}

Zur Transformation der Form \Go{or-eq-460-12}{(12)} auf eine solche mit \((r-2)\) Variablen müssen wir uns entsprechend dem Ansatze \Go{or-eq-441-3}{(3)}, \Go{or-f-FR1-153}{S. 153}, zwei linear-unabhängige Lösungen für die \(r\) linearen homogenen Gleichungen der Determinante \Go{or-eq-460-13}{(13)} verschaffen. Wir lösen die \((r-2)\) ersten unter diesen Gleichungen:
\[\begin{aligned} &a_{11}x_1&&+a_{12}x_2&&+\cdots+a_{1r}x_r&&=0,\\ &\hdotsfor{7}\\ &a_{r-2,1}x_1&&+a_{r-2,2}x_2&&+\cdots+a_{r-2,r}x_r&&=0, \end{aligned}\]
indem wir erstens \(x_r=0\) setzen, durch die mit richtigen Vorzeichen versehenen \((r-2)\)-reihigen Determinanten der Matrix:
\[\begin{matrix} a_{11}, & a_{12}, & \cdots, & a_{1,r-1}\\ \hdotsfor{4}\\ a_{r-2,1}, & a_{r-2,2}, & \cdots, & a_{r-2,r-1}, \end{matrix}\]
von denen die letzte gleich \(M^{(r-2)}\) ist, und gewinnen auf diese Weise ein erstes Lösungssystem:
\[B_1,\ B_2,\ \cdots,\ B_{r-2},\ B_{r-1}=M^{(r-2)},\ 0.\] \NFolio{FR1}{162}Indem wir \(x_{r-1}=0\) nehmen, finden wir auf entsprechendem Wege ein zweites Lösungssystem:
\[C_1,\ C_2,\ \cdots,\ C_{r-2},\ 0,\ C_r=M^{(r-2)}.\]
Beide Systeme sind offenbar linear-unabhängig und liefern zur Transformation der Form die nicht-singuläre Substitution:
\[\begin{aligned} &x_1'&&=x_1''&&+B_1x_{r-1}''&&+C_1x_r'',\\ &\hdotsfor{7}\\ &x_{r-2}'&&=x_{r-2}''&&+B_{r-2}x_{r-1}''&&+C_{r-2}x_r'',\\ &x_{r-1}'&&=&&\phantom{{}+{}}M^{(r-2)}x_{r-1}'',&&\\ &x_r'&&=&&&&\phantom{{}+{}}M^{(r-2)}x_r''. \end{aligned}\]
Die transformierte Form hat die Gestalt:
\[\sum_{i,k}a_{ik}x_i''x_k'',\quad i,k=1,2,\cdots,r-2\]
\emph{wieder mit den ursprünglichen Koeffizienten}, soweit diese noch auftreten, und für die ursprüngliche Form gewinnen wir die Darstellung:
\[\EqKey{or-eq-462-17}f=\sum_{i,k}a_{ik}x_i''x_k''+2\lambda(M^{(r-2)})^2x_{r-1}''x_r''.\tag{17}\]

Man übe endlich noch die nicht-singuläre, nur die \(x_{r-1}''\), \(x_r''\) ändernde Substitution:
\[x_{r-1}''=x_{r-1}'''-x_r''',\quad x_r''=x_{r-1}'''+x_r'''\]
aus und gewinnt an Stelle von \Go{or-eq-462-17}{(17)}:
\[\EqKey{or-eq-463-18}f=\sum_{i,k}a_{ik}x_i''x_k''+2\lambda(M^{(r-2)})^2(x_{r-1}'''^2-x_r'''^2),\quad i,k=1,2,\cdots,r-2.\tag{18}\]

In \Go{or-eq-459-11}{(11)} und \Go{or-eq-463-18}{(18)} haben wir Rekursionsformeln für die Zerlegung der Form \(f\) in ein Aggregat quadratischer Glieder. Es verbleibt beide Male rechts im ersten Gliede eine Form in \((r-1)\) bzw. \((r-2)\) Variablen von nicht-verschwindender Diskriminante \(M^{(r-1)}\) bzw. \(M^{(r-2)}\). Die noch erhaltenen Koeffizienten sind die ursprünglichen, so daß der Rest der Minorenreihe \Go{or-eq-458-5}{(5)} erhalten bleibt. Nun hat das in \Go{or-eq-459-11}{(11)} gewonnene letzte quadratische Glied positives oder negatives Vorzeichen, je nachdem \(M^{(r-1)}\) und \(M^{(r)}\) gleiches oder entgegengesetztes Vorzeichen haben. Im letzteren Falle sagen wir, es liege bei den beiden letzten Gliedern in \Go{or-eq-458-5}{(5)} \emph{„Zeichenwechsel“} vor. Ist \(M^{(r-1)}=0\), so liegt bei \(M^{(r-2)}\), \(M^{(r-1)}\), \(M^{(r)}\) stets \emph{ein} Zeichenwechsel vor, mögen wir über \(M^{(r-1)}\) hinwegsehen oder dieses Glied den positiven oder den negativen zurechnen. Entsprechend haben wir in \Go{or-eq-463-18}{(18)} rechts \emph{ein} negatives Quadrat. Man überzeuge sich, daß dank der Hinzufügung des Anfangsgliedes \(M^{(0)}=1\) der Reihe \Go{or-eq-458-5}{(5)} das hier hervortretende Gesetz auch noch beim Abschluß des Zerlegungsprozesses gilt. Es besteht \NFolio{FR1}{163}also der wichtige Satz: \emph{Die Anzahl negativer quadratischer Glieder in der kanonischen Gestalt} \Go{or-eq-453-9}{(9)}, \Go{or-f-FR1-157}{S. 157}, \emph{einer reellen quadratischen Form des Ranges \(r\) ist gleich der Anzahl der Zeichenwechsel in der zugehörigen Reihe \Go{or-eq-458-5}{(5)} der Hauptminoren}\Fn{Sind \(f\) und \(g\) zwei bilineare Formen: \[f=\sum_{i,k}a_{ik}y_ix_k,\quad g=\sum_{i,k}b_{ik}y_ix_k,\] so kann man aus ihnen mittels zweier unbestimmter Größen \(\lambda\) und \(\mu\) eine Formenschar \((\lambda f+\mu g)\) herstellen. Solche Formenscharen und entsprechend auch die Scharen quadratischer Formen haben eine sehr entwickelte Theorie gefunden. Im Mittelpunkte dieser Theorie steht der Begriff der Elementarteiler der zugehörigen Determinante: \[D(\lambda,\mu)=|\lambda a_{ik}+\mu b_{ik}|,\] die eine binäre Form \(n^{\text{ten}}\) Grades in \(\lambda\) und \(\mu\) ist. Die gesamten \(m\)-reihigen Minoren von \(D\), die Formen \(m^{\text{ten}}\) Grades in \(\lambda\) und \(\mu\) sind, mögen als größten gemeinsamen Teiler \(D_m(\lambda,\mu)\) haben, der bis auf einen von \(\lambda\) und \(\mu\) unabhängigen Faktor bestimmt ist. Man sieht dann leicht, daß jede Form \(D_m(\lambda,\mu)\) die nächstfolgende \(D_{m-1}(\lambda,\mu)\) als Teiler besitzt. Setzt man dementsprechend: \[D=D_n=D_{n-1}\cdot E_1,\quad D_{n-1}=D_{n-2}\cdot E_2,\cdots,\quad D_2=D_1\cdot E_{n-1}=E_{n-1},\] indem man berücksichtigt, daß \(D_n=D\) selbst ist und \(D_1=1\) gesetzt werden kann (falls man zwei nur um einen konstanten Faktor verschiedene Formen \(f\), \(g\) ausschließt), so folgt durch Multiplikation dieser \((n-1)\) Gleichungen: \[D=E_1\cdot E_2\cdots E_{n-1}\] als eine Faktorenzerlegung von \(D\). Die hier rechts auftretenden Faktoren sind die Elementarteiler der Determinante \(D(\lambda,\mu)\); sie sind irrationale Invarianten gegenüber linearer Transformation der \(y_i\) und der \(x_k\), wobei man auf diese Variablenreihen verschiedene Substitutionen ausüben kann. Betreffs der sehr ausgedehnten Theorie dieser Elementarteiler sei auf das Spezialwerk von \Sp{Muth}, „Theorie und Anwendung der Elementarteiler“ (Leipzig 1899), sowie auf die einführende Darstellung von \Sp{Kowalewski}, „Einführung in die Determinantentheorie“ (Leipzig 1909), S. 253, verwiesen.}.

\selectlanguage{german}\frenchspacing
\UnitStart{1.6}{PART ONE, CHAPTER 6}{1.6. Transformationen höheren Grades}
\Source{Braunschweig: Vieweg, 1924, pp.~163--185}
\PaperTitle{Sechstes Kapitel.\NL Transformationen höheren Grades.}
\Head{\SecKey{1.6-s1}\HeadMark{1.6-h465}{§ 1. Ansatz der Tschirnhaustransformation}§ 1. Ansatz der Tschirnhaustransformation.}
An die Spitze des vorigen Kapitels ist die Frage gestellt, inwieweit sich bei der Behandlung einer algebraischen Gleichung \(n^{\text{ten}}\) Grades:
\[\EqKey{or-eq-466-1}f(x)=a_0x^n+a_1x^{n-1}+\cdots+a_{n-1}x+a_n=0\tag{1}\]
eine Vereinfachung dadurch erzielen läßt, daß man an Stelle der Unbekannten \(x\) eine lineare Funktion derselben als neue Unbekannte \(x'\) einführt. Dieses Problem erweitern wir jetzt dahin, daß wir nach den möglichen Vereinfachungen fragen, die wir durch Einführung einer beliebigen \NFolio{FR1}{164}rationalen Funktion von \(x\) als neuer Unbekannten zu erzielen vermögen. Wir nennen die neue Unbekannte \(y\) und schreiben ihren Ausdruck in \(x\):
\[\EqKey{or-eq-466-2}y=\frac{\chi(x)}{\psi(x)},\tag{2}\]
wo \(\chi(x)\) und \(\psi(x)\) teilerfremde ganze Funktionen von \(x\) sind. Den \(n\) Wurzeln \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) der Gleichung \Go{or-eq-466-1}{(1)} gehören die \(n\) Werte:
\[\EqKey{or-eq-466-3}\beta_i=\frac{\chi(\alpha_i)}{\psi(\alpha_i)},\quad i=1,2,\cdots,n\tag{3}\]
der neuen Unbekannten zu. Damit diese Werte durchweg endlich sind, ist vorauszusetzen, daß \(\psi(x)\) und \(f(x)\) teilerfremd sind. Die Gleichung \(n^{\text{ten}}\) Grades, deren Wurzeln die \(n\) Größen \Go{or-eq-466-3}{(3)} sind:
\[(y-\beta_1)(y-\beta_2)\cdots(y-\beta_n)=0\]
denken wir links ausmultipliziert und damit in die Gestalt gesetzt:
\[\EqKey{or-eq-466-4}g(y)=y^n+b_1y^{n-1}+\cdots+b_n=0,\tag{4}\]
worin wir die auf die Unbekannte \(y\) transformierte Gleichung \Go{or-eq-466-1}{(1)} gewonnen haben.

Man kann diesen Ansatz, ohne seine Allgemeinheit zu beschränken, formal wesentlich vereinfachen. Da \(f(x)\) und \(\psi(x)\) teilerfremd sind, so kann man die Funktion \(\chi(x)\) nach dem Schlußsatze in Kap. I, \Go{or-1.1-s6}{§ 6} (\Go{or-f-FR1-13}{S. 13}), mittels zweier weiteren ganzen Funktionen \(h(x)\) und \(\varphi(x)\), deren letztere den Grad \(n\) von \(f(x)\) nicht erreicht, in der Gestalt darstellen:
\[\chi(x)=h(x)f(x)+\varphi(x)\psi(x).\]
Die Gleichung \Go{or-eq-466-3}{(3)} liefert nun, wenn wir:
\[\varphi(x)=c_0+c_1x+c_2x^2+\cdots+c_{n-1}x^{n-1}\tag{5}\]
setzen, für die Wurzeln \(\beta_i\) der transformierten Gleichung \Go{or-eq-466-4}{(4)} wegen \(f(\alpha_i)=0\):
\[\EqKey{or-eq-467-6}\beta_i=\varphi(\alpha_i)=c_0+c_1\alpha_i+\cdots+c_{n-1}\alpha_i^{n-1}.\tag{6}\]
\emph{Es ist demnach keine Beschränkung der Allgemeinheit, wenn wir die neue Unbekannte \(y\), auf die wir die Gleichung \Go{or-eq-466-1}{(1)} transformieren wollen, statt durch \Go{or-eq-466-2}{(2)} sogleich als eine ganze Funktion \((n-1)^{\text{ten}}\) Grades von \(x\) erklären:}
\[\EqKey{or-eq-467-7}y=c_0+c_1x+\cdots+c_{n-1}x^{n-1}.\tag{7}\]

Mittels dieses Ansatzes versuchte \Sp{Tschirnhaus} eine beliebige Gleichung \(n^{\text{ten}}\) Grades auf eine „\emph{reine Gleichung}“ dieses Grades zu transformieren, d. h. auf eine Gleichung \(y^n+b_n=0\), in der die Koeffizienten \(b_1\), \(b_2\), \(\cdots\), \(b_{n-1}\) verschwinden\Fn{Vgl. die Acta eruditorum von 1683, S. 204.}.

Wenn auch dieser Versuch mißlingen mußte, so ist doch der Ansatz weiterhin so wichtig geworden, daß man den Übergang \Go{or-eq-467-7}{(7)} von \(x\) zu \(y\) als eine „\emph{Tschirnhaustransformation}“ und die zu erzielende Gleichung \Go{or-eq-466-4}{(4)} als eine „\emph{Tschirnhausresolvente}“ der Gleichung \Go{or-eq-466-1}{(1)} bezeichnet. Die Benennung „Resolvente“ hat dabei die Bedeutung, daß die Gleichung \Go{or-eq-466-4}{(4)}, wie unten näher ausgeführt wird, die Lösung der Gleichung \Go{or-eq-466-1}{(1)} vermittelt.

\NFolio{FR1}{165}Zur Aufstellung einiger Sätze über die Koeffizienten \(b\) der Resolvente \Go{or-eq-466-4}{(4)} können wir den Hauptsatz über symmetrische Funktionen benutzen oder noch einfacher den Umstand, daß die Gleichung \Go{or-eq-466-4}{(4)} das Ergebnis der Elimination von \(x\) aus \Go{or-eq-466-1}{(1)} und der Gleichung:
\[\EqKey{or-eq-470-8}c_{n-1}x^{n-1}+c_{n-2}x^{n-2}+\cdots+c_1x+(c_0-y)=0\tag{8}\]
ist und also, abgesehen vielleicht von einem konstanten Faktor, durch Nullsetzen der Resultante dieser beiden Gleichungen geliefert wird. Diese Resultante \(R\) hat nach \Go{or-eq-342-4}{(4)}, \Go{or-f-FR1-113}{S. 113}, die Gestalt:
\[R=a_n^{n-1}c_{n-1}^n+a_0^{n-1}(c_0-y)^n+\cdots,\]
wo die nicht angegebenen Glieder von geringerem als \(n^{\text{ten}}\) Grade in \((c_0-y)\) sind und übrigens die Angaben von \Go{or-f-FR1-113}{S. 113} über den Grad von \(R\) in den Koeffizienten von \Go{or-eq-466-1}{(1)} und \Go{or-eq-470-8}{(8)} zutreffen. Es gilt also:
\[R=(-1)^na_0^{n-1}(y^n+b_1y^{n-1}+\cdots+b_{n-1}y+b_n),\tag{9}\]
falls man nach abfallenden Potenzen von \(y\) ordnet. Über die Bauart der Tschirnhausresolvente aber ergibt sich der Satz: \emph{Das Produkt \(a_0^{n-1}\cdot b_i\) ist ein mit ganzzahligen numerischen Koeffizienten ausgestatteter rationaler ganzer Ausdruck in den \(a_0\), \(a_1\), \(\cdots\), \(a_n\) und den \(c_0\), \(c_1\), \(\cdots\), \(c_{n-1}\), und zwar ist dieser Ausdruck homogen vom Grade \((n-1)\) in den \(a\) und homogen vom Grade \(i\) in den \(c\).}

Jeder Wurzel \(\alpha_i\) von \Go{or-eq-466-1}{(1)} entspricht vermöge \Go{or-eq-467-6}{(6)} eindeutig eine Wurzel \(\beta_i\) der Resolvente \Go{or-eq-466-4}{(4)}. Umgekehrt entspricht der einzelnen Wurzel \(\beta_k\) von \Go{or-eq-466-4}{(4)}, insofern \(R\) für dieselbe verschwindet, mindestens eine gemeinsame Lösung \(\alpha\) von \Go{or-eq-466-1}{(1)} und \Go{or-eq-470-8}{(8)}. Ist aber die Anzahl \(\nu\) dieser gemeinsamen Lösungen \(\alpha\) größer als \(1\), so liefern diese vermöge \Go{or-eq-467-6}{(6)} den gleichen Wert \(\beta_k\), so daß dann die Resolvente \Go{or-eq-466-4}{(4)} in \(\beta_k\) eine \(\nu\)-fache Wurzel hat. Die zugehörigen \(\nu\) Wurzeln \(\alpha\) liefern dann ein und denselben Wert \(\beta_k\), während die übrigen Wurzeln \(\alpha\) andere Werte \(\beta\) ergeben. Hieraus geht der Satz hervor: \emph{Hat die Tschirnhausresolvente \Go{or-eq-466-4}{(4)} \(n\) verschiedene Wurzeln, so entspricht jeder einzelnen Wurzel \(\beta_i\) „eine“ gemeinsame Lösung von \Go{or-eq-466-1}{(1)} und \Go{or-eq-470-8}{(8)}, die man als solche nach Eintragung von \(y=\beta_i\) in \Go{or-eq-470-8}{(8)} durch einen rationalen Divisionsprozeß aus \(\beta_i\) und den Koeffizienten \(a\) und \(c\) berechnen kann. Ist jedoch \(\beta_i\) eine mehrfache, etwa \(\nu\)-fache Wurzel von \Go{or-eq-466-4}{(4)}, so hat die Gleichung \Go{or-eq-466-1}{(1)} mit der für \(y=\beta_i\) gebildeten Gleichung \Go{or-eq-470-8}{(8)} einen größten gemeinsamen Teiler vom \(\nu^{\text{ten}}\) Grade, den man wieder durch einen rationalen Divisionsprozeß finden kann.} Die Berechnung der zu \(\beta_i\) gehörenden Wurzeln \(\alpha\) würde indessen noch die Lösung einer Gleichung \(\nu^{\text{ten}}\) Grades erfordern.

\Head{\SecKey{1.6-s2}\HeadMark{1.6-h472}{§ 2. Hermitesche Gestalt der Tschirnhaustransformation}§ 2. Hermitesche Gestalt der Tschirnhaustransformation.}
Der Zweck der Tschirnhaustransformation ist zunächst, durch geeignete Auswahl der Koeffizienten \(c\) zu einer Resolvente zu gelangen, in der möglichst viele Glieder durch Verschwinden der Koeffizienten \(b_1\), \(b_2\), \(\cdots\) ausfallen. Während nun das Verschwinden von \(b_1\) sehr leicht zu erzielen ist, nämlich z. B. bereits durch Einführung der neuen Unbekannten:
\[\EqKey{or-eq-473-1}y=\frac{a_1}{na_0}+x,\tag{1}\] \NFolio{FR1}{166}gibt die Forderung \(b_1=0\), \(b_2=0\) schon zu umständlichen Betrachtungen Anlaß. Ehe wir hierauf eingehen, sind noch einige allgemeine Ausführungen über die Koeffizienten der Tschirnhausresolvente nachzutragen.

Der Koeffizient \(b_i\) war homogen und ganz vom Grade \(i\) in den \(c\), während er in den \(a\) rational mit dem Nenner \(a_0^{n-1}\) und mit einem homogenen Zähler \((n-1)^{\text{ten}}\) Grades war. \Sp{Hermite}\Fn{Vgl. dessen Abhandlung „Sur quelques théorèmes d'algèbre et la résolution de l'équation du quatrième degré“, Pariser Comptes rendus von 1858 (I), S. 961 oder Oeuvres de Ch. Hermite (Paris 1908), Bd. II, S. 30.} hat bemerkt, daß man eine wesentliche Vereinfachung im Aufbau von \(b_i\) erzielt, wenn man statt der \(n\) Größen \(c_0\), \(c_1\), \(\cdots\), \(c_{n-1}\) ebenso viele Größen \(t_{n-1}\), \(t_{n-2}\), \(\cdots\), \(t_0\) mittels der linearen Substitution:
\[\left\{\begin{aligned} c_{n-1}&=a_0t_0,\\ c_{n-2}&=a_1t_0+a_0t_1,\\ c_{n-3}&=a_2t_0+a_1t_1+a_0t_2,\\ \hdotsfor{2}\\ c_0&=a_{n-1}t_0+a_{n-2}t_1+\cdots+a_0t_{n-1} \end{aligned}\right.\tag{2}\]
der Determinante \(a_0^n\) einführt. Es wird sich zeigen, \emph{daß \(b_i\) dann sowohl in den \(t\) als in den \(a\) ganz und homogen vom Grade \(i\) wird; überdies wird \(b_i\), falls man die Transformation von vornherein so ausführt, daß \(b_1\) verschwindet, eine Invariante gegenüber gewissen noch zu nennenden linearen Transformationen sein.}

Die Tschirnhaustransformation \Go{or-eq-467-7}{(7)}, \Go{or-f-FR1-164}{S. 164}, nimmt bei Einführung der \(t\) die Gestalt an:
\[\EqKey{or-eq-475-3}y=t_{n-1}f_0(x)+t_{n-2}f_1(x)+\cdots+t_0f_{n-1}(x),\tag{3}\]
wo \(f_0(x)\), \(f_1(x)\), \(\cdots\), \(f_{n-1}(x)\) die folgenden ganzen Funktionen:
\[\EqKey{or-eq-475-4}\left\{\begin{aligned} &f_0(x)=a_0,\ f_1(x)=a_0x+a_1,\ f_2(x)=a_0x^2+a_1x+a_2,\ \cdots\\ &\cdots,\ f_{n-1}(x)=a_0x^{n-1}+a_1x^{n-2}+\cdots+a_{n-1} \end{aligned}\right.\tag{4}\]
von \(x\) sind\Fn{Diese Funktionen wurden \Go{or-f-FR1-115}{S. 115} bei Aufstellung der Resultante, sowie \Go{or-f-FR1-9}{S. 9} benutzt. An letzterer Stelle ist bereits gezeigt, daß sich jede ganze Funktion \((n-1)^{\text{ten}}\) Grades von \(x\) homogen und linear in den \(f_0(x)\), \(f_1(x)\), \(\cdots\), \(f_{n-1}(x)\) darstellen läßt.}. Man kann den Ansatz gleich noch so weiter entwickeln, daß man stets zu einer Resolvente gelangt, in der das Glied mit \(y^{n-1}\) ausfällt. Aus den Formeln \Go{or-eq-315-9}{(9)}, \Go{or-f-FR1-102}{S. 102}, entnehmen wir:
\[\begin{aligned} &\sum_{i=1}^{n}f_0(\alpha_i)=na_0,&&\sum_{i=1}^{n}f_1(\alpha_i)=(n-1)a_1,\\ &\sum_{i=1}^{n}f_2(\alpha_i)=(n-2)a_2,\ \cdots,&&\sum_{i=1}^{n}f_{n-1}(\alpha_i)=a_{n-1}, \end{aligned}\]
wo sich die Summen auf die \(n\) Wurzeln der Gleichung \(f(x)=0\) beziehen\Fn{Es wird kaum hinderlich sein, daß \Go{or-f-FR1-102}{S. 102} der höchste Koeffizient \(a_0=1\) gesetzt war.}. Für den Koeffizienten \(b_1\) folgert man hieraus:
\[\EqKey{or-eq-475-5}-b_1=\sum_{i=1}^{n}\beta_i=t_{n-1}na_0+t_{n-2}(n-1)a_1+\cdots+t_0a_{n-1},\tag{5}\] \NFolio{FR1}{167}was übrigens mit der obigen Behauptung über die Bauart der \(b\) in Übereinstimmung ist. Setzen wir aber in die Resolvente \Go{or-eq-466-4}{(4)}, \Go{or-f-FR1-164}{S. 164}, an Stelle von \(y\) als neue Unbekannte \(y'=y+\frac{1}{n}b_1\) ein, so erscheint die transformierte Resolvente vom Gliede mit \(y'^{n-1}\) befreit. Zieht man dementsprechend die mit \(\frac{1}{n}\) multiplizierte Gleichung \Go{or-eq-475-5}{(5)} von der Gleichung \Go{or-eq-475-3}{(3)} ab, so fällt das Glied mit \(t_{n-1}\) aus, und in den weiter folgenden Gliedern treten die Funktionen auf:
\[\EqKey{or-eq-475-6}\left\{\begin{aligned} &F_0(x)=f_1(x)-\frac{n-1}{n}a_1=a_0x+\frac{1}{n}a_1,\\ &F_1(x)=f_2(x)-\frac{n-2}{n}a_2=a_0x^2+a_1x+\frac{2}{n}a_2,\\ &\hdotsfor{1}\\ &F_{n-2}(x)=f_{n-1}(x)-\frac{1}{n}a_{n-1}\\ &\phantom{F_{n-2}(x)}=a_0x^{n-1}+a_1x^{n-2}+\cdots+a_{n-2}x+\frac{n-1}{n}a_{n-1}. \end{aligned}\right.\tag{6}\]
Lassen wir den oberen Index an der neuen Unbekannten \(y'\) gleich wieder fort, so ergibt sich der Satz: \emph{Die Tschirnhaustransformation:}
\[\EqKey{or-eq-475-7}y=t_{n-2}F_0(x)+t_{n-3}F_1(x)+\cdots+t_0F_{n-2}(x)\tag{7}\]
\emph{führt, welche Werte auch die Koeffizienten \(t\) haben mögen, stets zu einer Resolvente, in der das Glied mit \(y^{n-1}\) ausfällt.}

Zur Aufstellung weiterer Sätze über die Transformation \Go{or-eq-475-7}{(7)} ist eine symbolische Schreibweise derselben vorteilhaft. Ist \(t\) eine Variable und bedeutet \(x\) eine der Wurzeln \(\alpha\) der Gleichung \(f(t)=0\), so gilt nach Kap. I, \Go{or-1.1-s4}{§ 4} (\Go{or-f-FR1-8}{S. 8}):
\[\frac{f(t)}{t-x}=t^{n-1}f_0(x)+t^{n-2}f_1(x)+\cdots+tf_{n-2}(x)+f_{n-1}(x).\tag{8}\]
Ziehen wir die mit \(\frac{1}{n}\) multiplizierte Ableitung \(f'(t)\) ab, so folgt:
\[\EqKey{or-eq-476-9}\frac{f(t)}{t-x}-\frac{1}{n}f'(t)=t^{n-2}F_0(x)+t^{n-3}F_1(x)+\cdots+tF_{n-3}(x)+F_{n-2}(x).\tag{9}\]
Wir bezeichnen den hier links stehenden Ausdruck kurz durch \(F(t,x)\):
\[\frac{f(t)}{t-x}-\frac{1}{n}f'(t)=F(t,x)\tag{10}\]
und können dann den Satz notieren: \emph{Die Tschirnhaustransformation \Go{or-eq-475-7}{(7)} gestattet die symbolische Schreibweise:}
\[\EqKey{or-eq-476-11}y=F(t,x),\tag{11}\]
\emph{wo \(x\) eine beliebige der Wurzeln der Gleichung \(f(x)=0\) ist und rechts nach Entwicklung nach abfallenden Potenzen von \(t\) die Potenzen \(t^{n-2}\), \(t^{n-3}\), \(\cdots\), \(t^0\) durch die in \Go{or-eq-475-7}{(7)} auftretenden Koeffizienten \(t_{n-2}\), \(t_{n-3}\), \(\cdots\), \(t_0\) zu ersetzen sind.}

Es soll nun zunächst der invariante Charakter der Transformation \Go{or-eq-476-11}{(11)} bzw. \Go{or-eq-475-7}{(7)} untersucht werden. Auf das Argument \(t\) der Funktion \(f(t)\) und \NFolio{FR1}{168}damit zugleich auf die Wurzel \(x\) der Gleichung \(f(t)=0\) werde eine lineare Substitution nicht-verschwindender Determinante \(s\) ausgeübt:
\[\EqKey{or-eq-477-12}t=\frac{\alpha t'+\beta}{\gamma t'+\delta},\quad x=\frac{\alpha x'+\beta}{\gamma x'+\delta},\quad \alpha\delta-\beta\gamma=s.\tag{12}\]
An Stelle der Funktion \(f(t)\) ist dann das Produkt:
\[\EqKey{or-eq-477-13}(\gamma t'+\delta)^nf(t)=\varphi(t')=a_0't'^n+a_1't'^{n-1}+\cdots+a_n'\tag{13}\]
als transformierte Funktion zu setzen. Durch Differentiation dieser Gleichung nach \(t'\) ergibt sich:
\[\EqKey{or-eq-477-14}\gamma n(\gamma t'+\delta)^{n-1}f(t)+s(\gamma t'+\delta)^{n-2}f'(t)=\varphi'(t'),\tag{14}\]
während aus \Go{or-eq-477-12}{(12)} unmittelbar folgt:
\[\EqKey{or-eq-477-15}(\gamma t'+\delta)(\gamma x'+\delta)\cdot(t-x)=s(t'-x').\tag{15}\]
Aus \Go{or-eq-477-13}{(13)} und \Go{or-eq-477-15}{(15)} ergibt sich:
\[s(\gamma t'+\delta)^{n-2}\frac{f(t)}{t-x}=\frac{\gamma x'+\delta}{\gamma t'+\delta}\cdot\frac{\varphi(t')}{t'-x'},\]
während man die Gleichung \Go{or-eq-477-14}{(14)} mit Hilfe von \Go{or-eq-477-13}{(13)} leicht umschreibt in:
\[s(\gamma t'+\delta)^{n-2}\frac{1}{n}f'(t)=-\frac{\gamma(t'-x')}{\gamma t'+\delta}\frac{\varphi(t')}{t'-x'}+\frac{1}{n}\varphi'(t').\]
Durch Subtraktion dieser Gleichung von der voraufgehenden findet man:
\[s(\gamma t'+\delta)^{n-2}\left(\frac{f(t)}{t-x}-\frac{1}{n}f'(t)\right)=\frac{\varphi(t')}{t'-x'}-\frac{1}{n}\varphi'(t').\tag{16}\]

Der hier rechts stehende Ausdruck, der durch \(\Phi(t',x')\) bezeichnet werden möge, ist aus den transformierten \(t'\), \(x'\) und den Koeffizienten \(a_0'\), \(a_1'\), \(\cdots\), \(a_n'\) der transformierten Funktion \(\varphi(t')\) genau so aufgebaut, wie \(F(t,x)\) aus \(t\), \(x\) und den Koeffizienten \(a_0\), \(a_1\), \(\cdots\), \(a_n\) der ursprünglichen Funktion \(f(t)\). \emph{An die Gleichung \Go{or-eq-477-13}{(13)} schließt sich somit als Wirkung der Transformation \Go{or-eq-477-12}{(12)} auf den Ausdruck \(F(t,x)\) an:}
\[\EqKey{or-eq-478-17}s(\gamma t'+\delta)^{n-2}F(t,x)=\Phi(t',x').\tag{17}\]

Die Entwicklung von \(\Phi(t',x')\) nach abfallenden Potenzen von \(t\Sic{36}\) sei:
\[\Phi(t',x')=t'^{n-2}\Phi_0(x')+t'^{n-3}\Phi_1(x')+\cdots+t'\Phi_{n-3}(x')+\Phi_{n-2}(x');\tag{18}\]
die \((n-1)\) Funktionen \(\Phi_0(x')\), \(\Phi_1(x')\), \(\cdots\), \(\Phi_{n-2}(x')\) sind dann in \(x'\), \(a_0'\), \(a_1'\), \(\cdots\), \(a_n'\) genau so gebaut, wie die \(F_0(x)\), \(F_1(x)\), \(\cdots\), \(F_{n-2}(x)\) in den \(x\), \(a_0\), \(a_1\), \(\cdots\), \(a_n\). Die Gleichung \Go{or-eq-478-17}{(17)} aber schreibt sich in entwickelter Gestalt so:
\[\EqKey{or-eq-479-19}\begin{aligned} &s[(\alpha t'+\beta)^{n-2}F_0(x)+(\alpha t'+\beta)^{n-3}(\gamma t'+\delta)F_1(x)+\cdots\\ &\quad\cdots+(\gamma t'+\delta)^{n-2}F_{n-2}(x)]\\ &\quad=t'^{n-2}\Phi_0(x')+t'^{n-3}\Phi_1(x')+\cdots+\Phi_{n-2}(x'). \end{aligned}\tag{19}\]
Entwickeln wir hier links nach abfallenden Potenzen von \(t'\) und setzen die links und rechts auftretenden Koeffizienten gleicher Potenzen von \(t'\) einander \NFolio{FR1}{169}gleich, \emph{so ergibt sich für die einzelne Funktion \(\Phi_k(x')\), gebildet für eine Lösung \(x'\) der Gleichung \(\varphi(x')=0\), ein linearer homogener Ausdruck in den \(F_0(x)\), \(F_1(x)\), \(\cdots\), \(F_{n-2}(x)\), gebildet für die entsprechende Wurzel \(x\) der Gleichung \(f(x)=0\).}

Wir kehren zur Tschirnhaustransformation \Go{or-eq-475-7}{(7)} zurück und bezeichnen die rechte Seite dieser Gleichung kurz durch \(G(t_k,x)\):
\[G(t_k,x)=t_{n-2}F_0(x)+t_{n-3}F_1(x)+\cdots+t_0F_{n-2}(x),\tag{20}\]
so daß die Transformation gegeben ist durch:
\[\EqKey{or-eq-480-21}y=G(t_k,x).\tag{21}\]
Für die vermittels der linearen Substitution \Go{or-eq-477-12}{(12)} umgeformte Gleichung \(\varphi(x')=0\) schreiben wir die entsprechende Transformation:
\[\EqKey{or-eq-480-22}y'=\Psi(t_k',x'),\tag{22}\]
wo die rechte Seite entwickelt die Gestalt hat:
\[\Psi(t_k',x')=t_{n-2}'\Phi_0(x')+t_{n-3}'\Phi_1(x')+\cdots+t_0'\Phi_{n-2}(x').\tag{23}\]

Nun geht \(G(t_k,x)\) aus \(F(t,x)\) dadurch hervor, daß man im Ausdrucke von \(F(t,x)\) die Potenzen \(t^k\) durch die Größen \(t_k\) ersetzt, und ebenso entsteht \(\Psi(t_k',x')\) aus \(\Phi(t',x')\), falls man \(t_k'\) an Stelle von \(t'^k\) treten läßt. Die Gleichung \Go{or-eq-479-19}{(19)} bestand in \(t'\) identisch. Sie bleibt demnach richtig, wenn man nach Ausführung der links vorgeschriebenen Potenzierungen die Potenzen \(t'^k\) durch die Größen \(t_k'\) ersetzt. \emph{Demnach gelangen wir zu der Gleichung:}
\[\EqKey{or-eq-481-24}\Psi(t_k',x')=s^{n-1}G(t_k,x),\tag{24}\]
\emph{falls wir folgende Beziehung zwischen den \(t_k\) und den \(t_k'\) vorschreiben: Es soll:}
\[\EqKey{or-eq-481-25}\begin{gathered} s^{n-2}t_{n-2}=(\alpha t'+\beta)^{n-2},\quad s^{n-2}t_{n-3}=(\alpha t'+\beta)^{n-3}(\gamma t'+\delta),\\ \cdots,\ s^{n-2}t_0=(\gamma t'+\delta)^{n-2} \end{gathered}\tag{25}\]
\emph{gelten mit der Bestimmung, daß nach Entwicklung der rechten Seiten dieser Gleichungen nach abfallenden Potenzen von \(t'\) die Potenzen \(t'^k\) durch die Größen \(t_k'\) zu ersetzen sind.}

Da hierbei \(t'^0=1\) durch \(t_0'\) zu ersetzen ist, so sind die \(t_k\) linear homogen in den \(t_k'\) mit Koeffizienten, die aus den \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) aufgebaut sind. Es handelt sich also um eine lineare Substitution der \(t_{n-2}\), \(t_{n-3}\), \(\cdots\), \(t_0\), die durch die Substitution \Go{or-eq-477-12}{(12)} eindeutig mitgegeben ist. Wir sagen, \emph{die \((n-1)\) Größen \(t_k\) substituieren sich zu \(x\) „kogredient“, oder sie seien mit \(x\) „kogredient“}\Fn{Statt \(x\) führen wir unten „homogene Variable“ \(\xi_1\), \(\xi_2\) ein, zu denen dann die \(t_k\) kogredient sind. Die Aufnahme der Faktoren \(s^{n-2}\) in die Gleichungen \Go{or-eq-481-25}{(25)} links hat den Zweck, dem Schlußergebnis eine möglichst einfache Gestalt zu geben.}. Dann gilt der Satz: \emph{Wird auf \(x\) eine Substitution \Go{or-eq-477-12}{(12)} ausgeübt, und erfahren die \(t_k\) als zu \(x\) kogrediente Größen die symbolisch durch \Go{or-eq-481-25}{(25)} dargestellte Substitution, so geht entsprechend der Gleichung \Go{or-eq-481-24}{(24)} die mit \(s^{n-1}\) multiplizierte rechte Seite der Tschirnhaustransformation \Go{or-eq-480-21}{(21)} unmittelbar in die der Transformation \Go{or-eq-480-22}{(22)} über.}

\NFolio{FR1}{170}An die Gleichungen \Go{or-eq-481-25}{(25)} knüpft nun weiter folgende wichtige Überlegung an: Die rechts stehenden Ausdrücke fassen wir mit den Binomialkoeffizienten der \((n-2)^{\text{ten}}\) Potenz in folgender Art zusammen:
\[\begin{aligned} &(\gamma t'+\delta)^{n-2}x^{n-2}-\binom{n-2}{1}(\gamma t'+\delta)^{n-3}(\alpha t'+\beta)x^{n-3}\\ &\quad+\binom{n-2}{2}(\gamma t'+\delta)^{n-4}(\alpha t'+\beta)^2x^{n-4}-\cdots+(-1)^n(\alpha t'+\beta)^{n-2}\\ &\quad=\left((\gamma t'+\delta)x-(\alpha t'+\beta)\right)^{n-2}. \end{aligned}\]
Die rechte Seite dieser Gleichung gestattet folgende Umformung:
\[\begin{aligned} &\left((\gamma t'+\delta)x-(\alpha t'+\beta)\right)^{n-2}=\left((\gamma x-\alpha)t'+(\delta x-\beta)\right)^{n-2}\\ &\quad=(\alpha-\gamma x)^{n-2}(x'-t')^{n-2}=\frac{s^{n-2}}{(\gamma x'+\delta)^{n-2}}(x'-t')^{n-2}. \end{aligned}\]
Es besteht demnach die Gleichung:
\[\begin{aligned} &(\gamma x'+\delta)^{n-2}\Bigl((\gamma t'+\delta)^{n-2}x^{n-2}-\binom{n-2}{1}(\gamma t'+\delta)^{n-3}(\alpha t'+\beta)x^{n-3}+\\ &\quad\cdots+(-1)^n(\alpha t'+\beta)^{n-2}\Bigr)=s^{n-2}\Bigl(x'^{n-2}-\binom{n-2}{1}x'^{n-3}t'\\ &\quad+\binom{n-2}{2}x'^{n-4}t'^2-\cdots+(-1)^nt'^{n-2}\Bigr). \end{aligned}\]
In \(t'\) gilt diese Gleichung identisch. Denken wir demnach auch die linke Seite nach Potenzen von \(t'\) geordnet, so wird die Gleichung richtig bleiben, falls wir \(t'^k\) durch \(t_k'\) ersetzen. Nach dem Sinne der symbolischen Gleichungen \Go{or-eq-481-25}{(25)} können wir den hierbei links eintretenden Ausdruck am einfachsten mit Hilfe der ursprünglichen \(t_k\) ausdrücken. Nach Fortheben des links und rechts auftretenden Faktors \(s^{n-2}\) findet sich:
\[\EqKey{or-eq-483-26}\begin{aligned} &(\gamma x'+\delta)^{n-2}\left(t_0x^{n-2}-\binom{n-2}{1}t_1x^{n-3}+\binom{n-2}{2}t_2x^{n-4}-\cdots+(-1)^nt_{n-2}\right)\\ &\quad=t_0'x'^{n-2}-\binom{n-2}{1}t_1'x'^{n-3}+\binom{n-2}{2}t_2'x'^{n-4}-\cdots+(-1)^nt_{n-2}'. \end{aligned}\tag{26}\]
Bezeichnen wir die links in der Klammer stehende Funktion \((n-2)^{\text{ten}}\) Grades von \(x\) durch \(h(x)\):
\[h(x)=t_0x^{n-2}-\binom{n-2}{1}t_1x^{n-3}+\binom{n-2}{2}t_2x^{n-4}-\cdots+(-1)^nt_{n-2},\tag{27}\]
so steht auf der rechten Seite der Gleichung \Go{or-eq-483-26}{(26)} die ihr entsprechende Funktion \(\chi(x')\) für die transformierten \(x'\), \(t_k'\). \emph{Die Funktion \(h(x)\) zeigt also, falls \(x\) die Substitution \Go{or-eq-477-12}{(12)} erfährt und die \(t_{n-2}\), \(t_{n-3}\), \(\cdots\), \(t_0\) sich kogredient mit \(x\) substituieren, das folgende Verhalten:}
\[(\gamma x'+\delta)^{n-2}h(x)=\chi(x').\tag{28}\]

Diese Gleichung und die auf \(x\) und \(x'\) umgeschriebene Gleichung \Go{or-eq-477-13}{(13)} gestatten eine noch etwas einfachere Darstellung, wenn wir \(x=\frac{\xi_1}{\xi_2}\) setzen und \(\xi_1\), \(\xi_2\) als „\emph{homogene Variable}“ benutzen. Die Substitution \Go{or-eq-477-12}{(12)} schreiben wir in die homogene Gestalt um:
\[\EqKey{or-eq-484-29}\xi_1=\alpha\xi_1'+\beta\xi_2',\quad \xi_2=\gamma\xi_1'+\delta\xi_2',\tag{29}\] \NFolio{FR1}{171}während wir an Stelle der bisherigen Funktionen \(f(x)\) usw. die \emph{Formen:}
\[\left\{\begin{aligned} \xi_2^n\cdot f(x)&=f(\xi_1,\xi_2),&\xi_2'^n\varphi(x')&=\varphi(\xi_1',\xi_2'),\\ \xi_2^{n-2}\cdot h(x)&=h(\xi_1,\xi_2),&\xi_2'^{n-2}\cdot\chi(x')&=\chi(\xi_1',\xi_2') \end{aligned}\right.\tag{30}\]
der Grade \(n\) bzw. \((n-2)\) einführen. Die lineare Substitution der \(t_k\) liegt bereits in der homogenen Gestalt vor. \emph{Die Formen \(f\) und \(h\) zeigen dann gegenüber den linearen Substitutionen \Go{or-eq-484-29}{(29)} und \Go{or-eq-481-25}{(25)} das Verhalten:}
\[f(\xi_1,\xi_2)=\varphi(\xi_1',\xi_2'),\quad h(\xi_1,\xi_2)=\chi(\xi_1',\xi_2').\tag{31}\]

Die Wurzeln \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) und \(\beta_1'\), \(\beta_2'\), \(\cdots\), \(\beta_n'\) der beiden zu \(f(x)=0\) und \(\varphi(x')=0\) gehörenden Tschirnhausresolventen mit ausfallenden zweiten Gliedern sind nun:
\[\beta_i=G(t_k,\alpha_i),\quad \beta_i'=\Psi(t_k',\alpha_i')\quad i=1,2,\cdots,n.\]
\emph{Zufolge \Go{or-eq-481-24}{(24)} gilt für diese Wurzeln das einfache Gesetz:}
\[\beta_i'=s^{n-1}\beta_i.\tag{32}\]
Eine ganze homogene symmetrische Funktion der \(\beta\) vom Grade \(m\) hat also die Eigenschaft, daß sie, gebildet für die transformierten \(\beta_i'\), gleich ist der für die ursprünglichen \(\beta_i\) gebildeten Funktion, multipliziert mit der Potenz \(s^{m(n-1)}\) der Substitutionsdeterminante. Eine solche symmetrische Funktion ist rational in den Koeffizienten \(a_i\) der Form \(f\), sowie ganz und homogen vom Grade \(m\) in den Koeffizienten \(t_k\) von \(h(x)\). Sie ist also eine \emph{simultane Invariante \(J(a_i,t_k)\)} der beiden Formen \(f(\xi_1,\xi_2)\) und \(h(\xi_1,\xi_2)\) vom Gewichte \(m(n-1)\), indem sie die Gleichung erfüllt:
\[J(a_i',t_k')=s^{m(n-1)}J(a_i,t_k).\tag{33}\]
Insbesondere gilt der Satz: \emph{Die Koeffizienten \(b_i\) der Tschirnhausresolvente mit ausfallendem zweiten Gliede sind simultane Invarianten der Formen \(f(\xi_1,\xi_2)\) und \(h(\xi_1,\xi_2)\), und zwar hat \(b_i\) das Gewicht \(i(n-1)\).}

Eine ganze homogene symmetrische Funktion \(g(\beta_1,\penalty300 \beta_2,\penalty300 \cdots,\penalty300 \beta_n)\) vom Grade \(m\) war ganz und homogen vom Grade \(m\) in den \(t_k\) und ist, insofern die \(a_i\) die Koeffizienten der Funktionen \(F_0(x)\), \(F_1(x)\), \(\cdots\) liefern, in diesen \(a_i\) gleichfalls homogen vom Grade \(m\). Wegen der zweiten Argumente \(\alpha_i\) in den Ausdrücken \(\beta_i=G(t_k,\alpha_i)\) ist \(g(\beta_1,\cdots,\beta_n)\) weiter eine rationale ganze Funktion der \(n\) Quotienten \(\frac{a_1}{a_0}\), \(\frac{a_2}{a_0}\), \(\cdots\), \(\frac{a_n}{a_0}\). Wir nehmen an, daß nach Ordnung der rechten Seite:
\[g(\beta_1,\beta_2,\cdots,\beta_n)=J(a_i,t_k)\tag{34}\]
die Potenz \(a_0^{\nu}\) als nicht weghebbarer Generalnenner übrig bleibt. Dann wird das Produkt \(a_0^{\nu}\cdot g(\beta_1,\cdots,\beta_n)\), falls wir \(a_0=0\) setzen, die \(a_1\), \(a_2\), \(\cdots\), \(a_n\) und die \(t_k\) willkürlich lassen, ein nicht identisch verschwindender Ausdruck in diesen \(a_i\), \(t_k\) werden.

Für den gedachten Fall \(a_0=0\) wird nun nach \Go{or-f-FR1-98}{S. 98} eine der Wurzeln \(\alpha_i\) unendlich groß, während die übrigen endlich bleiben. Aber jener Wurzel \(\infty\) gehört gleichwohl eine \emph{endliche} Wurzel \(\beta\) zu. Die in \(t\) \NFolio{FR1}{172}identisch bestehende Gleichung \Go{or-eq-476-9}{(9)} zeigt nämlich, daß sich für \(x=\infty\) die Funktionen \(F_0(x)\), \(F_1(x)\), \(\cdots\), \(F_{n-2}(x)\) auf die endlichen Werte:
\[-\frac{n-1}{n}a_1,\quad -\frac{n-2}{n}a_2,\quad\cdots,\quad -\frac{1}{n}a_{n-1}\]
der Koeffizienten von \(-\frac{1}{n}f'(t)\) reduzieren, die zu den Potenzen \(t^{n-2}\), \(t^{n-3}\), \(\cdots\) gehören. Der Wurzel \(x=\infty\) entspricht also die endlich bleibende Wurzel:
\[\beta=-\frac{1}{n}\left((n-1)a_1t_{n-2}+(n-2)a_2t_{n-3}+\cdots+a_{n-1}t_0\right).\]
Da hiernach \(g(\beta_1,\cdots,\beta_n)\) endlich bleibt und \(a^{\nu}\Sic{37}\cdot g(\beta_1,\cdots,\beta_n)\) sich als von \(0\) verschieden erweist, so ist notwendig \(\nu=0\). Es besteht somit der folgende Satz: \emph{Jede ganze homogene symmetrische Funktion \(g(\beta_1,\penalty300 \beta_2,\penalty300 \cdots,\penalty300 \beta_n)\) ist eine rationale „ganze“ simultane Invariante der Formen \(f(\xi_1,\xi_2)\) und \(h(\xi_1,\xi_2)\); als solche ist sie homogen vom Grade \(m\) sowohl in den \(a_i\) als auch in den \(t_k\) sowie vom Gewichte \(m(n-1)\), falls \(m\) der Grad von \(g(\beta_1,\penalty300 \beta_2,\penalty300 \cdots,\penalty300 \beta_n)\) ist.}

Das Differenzenprodukt der \(n\) Wurzeln \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) bezeichnen wir wie in \Go{or-eq-329-1}{(1)}, \Go{or-f-FR1-108}{S. 108}, durch \(P\) und nennen den entsprechenden Ausdruck in den Wurzeln \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) der Tschirnhausresolvente mit verschwindendem zweiten Gliede \(Q\). Für die Differenz zweier Wurzeln \(\beta_k\), \(\beta_l\) findet man:
\[\beta_k-\beta_l=\sum_{i=0}^{n-2}t_i\left(F_{n-i-2}(\alpha_k)-F_{n-i-2}(\alpha_l)\right)=(\alpha_k-\alpha_l)\sum_{i=0}^{n-2}t_iH_i(\alpha_k,\alpha_l),\]
wo \(H_i(\alpha_k,\alpha_l)\) eine in \(\alpha_k\), \(\alpha_l\) symmetrische ganze Funktion \((n-i-2)^{\text{ten}}\) Grades ist, deren Koeffizienten linear und homogen in den \(a_0\), \(a_1\), \(\cdots\), \(a_{n-2}\) mit ganzzahligen numerischen Koeffizienten aufgebaut sind; dabei treten für \(i=0\) die Potenzen \(\alpha_k^{n-2}\) und \(\alpha_l^{n-2}\) wirklich auf. Für die Differenzenprodukte \(P\) und \(Q\) findet sich demgemäß:
\[\EqKey{or-eq-488-35}Q=P\cdot\prod_{k,l}\left(\sum_{i=0}^{n-2}t_iH_i(\alpha_k,\alpha_l)\right),\tag{35}\]
wo rechts das mit \(P\) multiplizierte Produkt aus \(\frac{1}{2}n(n-1)\) in den \(t_i\) linearen Faktoren besteht. Gegenüber einer Permutation der \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) erweist sich das Produkt als unveränderlich. Als symmetrische Funktion der \(\alpha\) ist das Produkt rational und ganz vom Grade \((n-2)\) in den Quotienten \(\frac{a_1}{a_0}\), \(\frac{a_2}{a_0}\), \(\cdots\), \(\frac{a_n}{a_0}\) mit Koeffizienten, die im Grade \(\frac{1}{2}n(n-1)\) in den \(t_i\), im gleichen Grade in den \(a_i\) und übrigens mit rationalen ganzen Zahlen aufgebaut sind.

Nun ist \(a_0^{2n-2}P^2\) die Diskriminante \(D\) der Gleichung \(f(x)=0\) und ebenso \(Q^2\) die Diskriminante \(\Delta\) der Tschirnhausresolvente. Setzen wir demnach:
\[\EqKey{or-eq-489-36}a_0^{-(n-1)}\prod_{k,l}\left(\sum_{i=0}^{n-2}t_iH_i(\alpha_k,\alpha_l)\right)=T,\tag{36}\]
so gilt die Gleichung:
\[\EqKey{or-eq-489-37}\Delta=D\cdot T^2.\tag{37}\] \NFolio{FR1}{173}\(\Delta\) ist eine Simultaninvariante der Formen \(f\) und \(h\), die sowohl in den \(t_i\) als den \(a_k\) ganz und homogen vom Grade \(n(n-1)\) ist und das Gewicht \(n(n-1)^2\) besitzt. \(D\) ist eine Invariante von \(f\), die in den \(a_k\) ganz und homogen vom Grade \((2n-2)\) und vom Gewichte \(n(n-1)\) ist. Nach \Go{or-f-FR1-110}{S. 110} ist \(D\) irreduzibel und kann demnach insbesondere nicht eine Potenz \(a_0^{\nu}\) mit \(\nu>0\) von \(a_0\) als Faktor enthalten. Aus \Go{or-eq-489-37}{(37)} folgt demnach, daß in dem geordneten Ausdrucke von \(T(a_k,t_i)\) keine Potenz von \(a_0\) mehr als Nenner auftreten kann. Es gilt der Satz: \emph{Der in \Go{or-eq-489-37}{(37)} auftretende Ausdruck \(T\) ist eine simultane Invariante der Formen \(f\) und \(h\), die ganz und homogen vom Grade \(\frac{1}{2}n(n-1)\) in den \(t_i\) und vom Grade \(\frac{1}{2}(n-1)(n-2)\) in den \(a_k\), sowie vom Gewichte \(\frac{1}{2}n(n-1)(n-2)\) ist; als Form der \(t_0\), \(t_1\), \(\cdots\), \(t_{n-2}\) ist \(T\) reduzibel, nämlich zufolge \Go{or-eq-489-36}{(36)} als Produkt von \(\frac{1}{2}n(n-1)\) linearen Formen darstellbar.}

Nach dem Schlußsatze von \Go{or-1.6-s1}{§ 1} (\Go{or-f-FR1-165}{S. 165}) kann man im Falle \(\Delta\neq 0\) die einzelne Lösung \(\alpha_i\) als rationale Funktion \(R(\beta_i)\) darstellen, deren Koeffizienten sich rational aus den \(a_0\), \(a_1\), \(\cdots\), \(a_n\) und den Koeffizienten \(c_0\), \(c_1\), \(\cdots\), \(c_{n-1}\) der Tschirnhaustransformation berechnen. Diese rationale Funktion läßt sich aber, wie man durch Wiederholung einer Überlegung von \Go{or-f-FR1-164}{S. 164} findet, insbesondere als ganze Funktion \((n-1)^{\text{ten}}\) Grades ansetzen; es gibt also eine ganze Funktion:
\[x=e_0+e_1y+e_2y^2+\cdots+e_{n-1}y^{n-1},\tag{38}\]
die für \(y=\beta_i\) die zugehörige Wurzel \(x=\alpha_i\) liefert. Die hier auftretenden Koeffizienten \(e_0\), \(e_1\), \(\cdots\), \(e_{n-1}\) kann man auch aus den \(n\) für sie linearen Gleichungen:
\[\left\{\begin{aligned} &e_0+e_1\beta_1+e_2\beta_1^2+\cdots+e_{n-1}\beta_1^{n-1}=\alpha_1,\\ &e_0+e_1\beta_2+e_2\beta_2^2+\cdots+e_{n-1}\beta_2^{n-1}=\alpha_2,\\ &\hdotsfor{1}\\ &e_0+e_1\beta_n+e_2\beta_n^2+\cdots+e_{n-1}\beta_n^{n-1}=\alpha_n \end{aligned}\right.\tag{39}\]
unmittelbar berechnen und auf diese Weise noch einige Aussagen über sie machen. Der einzelne Koeffizient \(e_{k-1}\) berechnet sich als Quotient zweier Determinanten, von denen die Nennerdeterminante gleich \(\pm T\sqrt{D}\) ist, während die Zählerdeterminante aus der des Nenners hervorgeht, wenn man die Elemente der \(k^{\text{ten}}\) Spalte durch die \(\alpha_i\) ersetzt (vgl. \Go{or-f-FR1-77}{S. 77}). Drückt man in der Zählerdeterminante die \(\beta_i\) in der Gestalt \(G(t_k,\alpha_i)\) durch die \(\alpha_i\) aus, so zeigt sich, daß diese Determinante verschwindet, so oft zwei Wurzeln \(\alpha\) gleich werden. Da sie überdies bei einer ungeraden Permutation der \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) Zeichenwechsel erfährt, so enthält sie \(\sqrt{D}\) als Faktor, und der andere Faktor ist eine symmetrische Funktion der \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\). Man gelangt so zu dem Satze: \emph{Die Produkte \(e_0T\), \(e_1T\), \(\cdots\), \(e_{n-1}T\) sind ganze Funktionen der \(t_0\), \(t_1\), \(\cdots\), \(t_{n-2}\) und rationale Funktionen der \(a_0\), \(a_1\), \(\cdots\), \(a_n\), wobei jedoch in den Nennern nur Potenzen von \(a_0\) auftreten können.} Daß solche Potenzen auch wirklich auftreten, geht aus der Tatsache hervor, daß für \(a_0=0\) mindestens ein \(\alpha\) unendlich wird, während die \(\beta\) endlich bleiben.

\NFolio{FR1}{174}\Head{\SecKey{1.6-s3}\HeadMark{1.6-h491}{§ 3. Beispiel der kubischen Gleichung}§ 3. Beispiel der kubischen Gleichung.}
Die allgemeinen Ausführungen des vorigen Paragraphen mögen am Beispiel der kubischen Gleichung:
\[\EqKey{or-eq-492-1}a_0x^3+a_1x^2+a_2x+a_3=0\tag{1}\]
erläutert werden. Die Transformation lautet hier:
\[\EqKey{or-eq-492-2}y=t_1\left(a_0x+\frac{1}{3}a_1\right)+t_0\left(a_0x^2+a_1x+\frac{2}{3}a_2\right),\tag{2}\]
und die Resolvente hat die Gestalt:
\[y^3+b_2y+b_3=0.\tag{3}\]
Der Koeffizient \(b_i\) ist eine ganze simultane Invariante der beiden Formen:
\[f(\xi_1,\xi_2)=a_0\xi_1^3+a_1\xi_1^2\xi_2+a_2\xi_1\xi_2^2+a_3\xi_2^3,\quad h(\xi_1,\xi_2)=t_0\xi_1-t_1\xi_2,\tag{4}\]
und zwar übereinstimmend vom Grade \(i\) in den \(a\) und den \(t\) und vom Gewichte \(2i\). Setzen wir also \(b_i=K_i(a_k,t_1,t_0)\), so gilt bei Ausübung der Substitution:
\[\xi_1=\alpha\xi_1'+\beta\xi_2',\quad \xi_2=\gamma\xi_1'+\delta\xi_2',\tag{5}\]
die für die kogredienten \(t_1\), \(t_0\) die Substitution:
\[\EqKey{or-eq-492-6}st_1=\alpha t_1'+\beta t_0',\quad st_0=\gamma t_1'+\delta t_0'\tag{6}\]
nach sich zieht, die Gleichung:
\[K_i(a_k',t_1',t_0')=s^{2i}K\Sic{38}(a_k,t_1,t_0)\]
oder, da \(K\) homogen vom Grade \(i\) in den \(t\) ist:
\[K_i(a_k',t_1',t_0')=s^iK\Sic{39}(a_k,st_1,st_0).\]

Nun transformieren sich zufolge \Go{or-eq-492-6}{(6)} die \(st_1\), \(st_0\) genau so in die \(t_1'\), \(t_0'\) wie \(\xi_1\), \(\xi_2\) in \(\xi_1'\), \(\xi_2'\). Schreiben wir in der letzten Gleichung \(\xi_1\), \(\xi_2\) für \(st_1\), \(st_0\), so sind die \(t_1'\), \(t_0'\) durch \(\xi_1'\), \(\xi_2'\) zu ersetzen. Es gilt also:
\[K_i(a_k',\xi_1',\xi_2')=s^iK_i(a_k,\xi_1,\xi_2),\]
so daß \(K_i(a_k,\xi_1,\xi_2)\) eine rationale ganze Kovariante der binären kubischen Form \(f(\xi_1,\xi_2)\) ist. \emph{Es gibt demnach zwei rationale ganze Kovarianten von \(f\) zweiten und dritten Grades sowohl in den \(a\) wie in den \(t\) vom Gewichte \(2\) bzw. \(3\), die unmittelbar die Koeffizienten \(b_2\) und \(b_3\) liefern, wenn man \(\xi_1\), \(\xi_2\) durch \(t_1\), \(t_0\) ersetzt.}

Nach dem Satze von \Go{or-f-FR1-137}{S. 137} existieren aber abgesehen von numerischen Faktoren überhaupt nur zwei Kovarianten dieser Art, nämlich die Hessesche Determinante \(H(\xi_1,\xi_2)\) und die Funktionaldeterminante \(Q(\xi_1,\xi_2)\). Wir finden somit:
\[b_2=cH(t_1,t_0),\quad b_3=c'Q(t_1,t_0),\tag{7}\]
wo \(c\) und \(c'\) von \(a\) und \(t\) unabhängig sind. Zur Bestimmung dieser Konstanten dürfen wir demnach für die \(a\) und \(t\) irgendwelche spezielle Werte eintragen. Setzt man z. B. \(a_0=1\), \(a_1=0\), \(t_1=1\), \(t_0=0\), so wird \NFolio{FR1}{175}\(y=x\) und also \(b_2=a_2\), \(b_3=a_3\). Man findet dann bei Benutzung der Formeln \Go{or-eq-387-3}{(3)} ff., \Go{or-f-FR1-132}{S. 132}\Fn{Man übersehe nicht, daß a. a. O. die Form \(f(\xi_1,\xi_2)\) mit Binomialkoeffizienten geschrieben war.}:
\[a_2=cH(1,0)=c\frac{a_2}{3},\quad a_3=c'Q(1,0)=c'a_3,\]
so daß \(c=3\), \(c'=1\) gilt. \emph{Die Tschirnhausresolvente der kubischen Gleichung \Go{or-eq-492-1}{(1)} ist somit:}
\[\EqKey{or-eq-494-8}y^3+3H(t_1,t_0)y+Q(t_1,t_0)=0,\tag{8}\]
\emph{wo die ausführlichen Ausdrücke von \(H\) und \(Q\) aus den Formeln} \Go{or-eq-387-3}{(3)} ff., \Go{or-f-FR1-132}{S. 132}, \emph{zu entnehmen sind.}

Die Diskriminante \(\Delta\) der Gleichung \Go{or-eq-494-8}{(8)} ist nach \Go{or-eq-335-14}{(14)}, \Go{or-f-FR1-110}{S. 110}\Fn{Diese Formel bezieht sich auf die Schreibweise von \(f\) ohne Binomialkoeffizienten.}:
\[\EqKey{or-eq-495-9}\Delta=-27(4H^3+Q^2).\tag{9}\]
Wie der Vergleich der Formel \Go{or-eq-335-14}{(14)}, \Go{or-f-FR1-110}{S. 110}, für \(D\) mit dem in \Go{or-eq-388-6}{(6)}, \Go{or-f-FR1-133}{S. 133}, benutzten Ausdruck von \(D\) zeigt, ist bei dieser letzteren Gestalt der Diskriminante der Faktor \(-27\) fortgelassen. Benutzen wir demnach die Formel \Go{or-eq-335-14}{(14)}, \Go{or-f-FR1-110}{S. 110}, für die Diskriminante \(D\) von \(f\), wie es durch die Entwicklungen des vorigen Paragraphen geboten ist, so ist die Relation \Go{or-eq-393-19}{(19)}, \Go{or-f-FR1-135}{S. 135}, zu ersetzen durch:
\[4H^3+\frac{1}{27}D\cdot f^2+Q^2=0.\]
Die Gleichung \Go{or-eq-495-9}{(9)} nimmt demnach die Gestalt an:
\[\Delta=D\cdot f^2,\tag{10}\]
was mit der allgemeinen Regel \Go{or-eq-489-37}{(37)}, \Go{or-f-FR1-172}{S. 172}, in Übereinstimmung ist und für die simultane Invariante \(T\) die einfache Darstellung:
\[T=f(t_1,t_0)\tag{11}\]
liefert.

Die Berechnung der Wurzeln \(\alpha\) der Gleichung \Go{or-eq-492-1}{(1)} aus den Wurzeln \(\beta\) der Tschirnhausresolvente \Go{or-eq-494-8}{(8)} geschieht auf Grund dreier Gleichungen:
\[\EqKey{or-eq-496-12}\left\{\begin{aligned} \alpha_1&=e_0+e_1\beta_1+e_2\beta_1^2,\\ \alpha_2&=e_0+e_1\beta_2+e_2\beta_2^2,\\ \alpha_3&=e_0+e_1\beta_3+e_2\beta_3^2, \end{aligned}\right.\tag{12}\]
über deren Koeffizienten \(e\) die allgemeinen Angaben am Schlusse des vorigen Paragraphen gelten. Die Determinante dieses Gleichungssystems für die \(e\) ist nach \Go{or-eq-329-2}{(2)}, \Go{or-f-FR1-108}{S. 108}, das negativ genommene Differenzenprodukt der \(\beta\), das \Go{or-f-FR1-172}{S. 172} durch \(Q\) bezeichnet wurde\Fn{Eine Verwechslung mit der Funktionaldeterminante \(Q\) ist nicht zu befürchten, da das Differenzenprodukt \(Q\) hier nur vorübergehend benutzt wird.}. Aus \Go{or-eq-496-12}{(12)} ergibt sich unmittelbar:
\[-Q\cdot e_2=\begin{vmatrix} 1, & \beta_1, & \alpha_1\\ 1, & \beta_2, & \alpha_2\\ 1, & \beta_3, & \alpha_3 \end{vmatrix}\] \NFolio{FR1}{176}oder, falls man entsprechend \Go{or-eq-492-2}{(2)}
\[\beta_i=\frac{1}{3}(a_1t_1+2a_2t_0)+(t_1a_0+t_0a_1)\alpha_i+t_0a_0\alpha_i^2\]
einträgt und einen elementaren Determinantensatz anwendet:
\[-Q\cdot e_2=\begin{vmatrix} 1, & t_0a_0\alpha_1^2, & \alpha_1\\ 1, & t_0a_0\alpha_2^2, & \alpha_2\\ 1, & t_0a_0\alpha_3^2, & \alpha_3 \end{vmatrix}=t_0a_0P,\]
unter \(P\) das Differenzenprodukt der \(\alpha\) verstanden. Nun gilt nach \Go{or-eq-488-35}{(35)} und \Go{or-eq-489-36}{(36)}, \Go{or-f-FR1-172}{S. 172}, für \(P\) und \(Q\) die Beziehung:
\[Q=a_0^2TP=a_0^2f(t_1,t_0)\cdot P.\]
Der Koeffizient \(e_2\) ist also gegeben durch:
\[e_2=-\frac{t_0}{a_0T}=-\frac{t_0}{a_0f(t_1,t_0)}.\tag{13}\]
Da die Summe der drei \(\beta\) verschwindet, ist nach \Go{or-eq-317-14}{(14)}, \Go{or-f-FR1-103}{S. 103}, die Summe der Quadrate der \(\beta\) gleich \(-2b_2=-6H(t_1,t_0)\). Durch Addition der drei Gleichungen \Go{or-eq-496-12}{(12)} findet man also:
\[-\frac{a_1}{a_0}=3e_0-6e_2H=3e_0+\frac{6t_0H}{a_0T}.\]
Man gewinnt demnach für \(e_0\) den Ausdruck:
\[e_0=\frac{-a_1T-6t_0H}{3a_0T}=\frac{-a_1f-6t_0H}{3a_0f(t_1,t_0)}.\tag{14}\]
Aus \Go{or-eq-492-2}{(2)} ergibt sich:
\[\beta_2-\beta_3=(t_1a_0+t_0a_1)(\alpha_2-\alpha_3)+t_0a_0(\alpha_2^2-\alpha_3^2),\]
woraus man nach einfacher Zwischenrechnung findet:
\[\beta_2-\beta_3=a_0(\alpha_2-\alpha_3)(t_1-t_0\alpha_1).\]
Aus \Go{or-eq-496-12}{(12)} folgt in ähnlicher Weise:
\[(\alpha_2-\alpha_3)=(\beta_2-\beta_3)(e_1-e_2\beta_1).\]
Durch Multiplikation der beiden letzten Gleichungen ergibt sich weiter:
\[1=a_0(t_1-t_0\alpha_1)(e_1-e_2\beta_1)\]
sowie, falls man mit \((t_1-t_0\alpha_2)(t_1-t_0\alpha_3)\) multipliziert:
\[t_1^2-t_0t_1(\alpha_2+\alpha_3)+t_0^2\alpha_2\alpha_3=f(t_1,t_0)(e_1-e_2\beta_1).\]
Auf entsprechendem Wege findet man:
\[\begin{aligned} &t_1^2-t_0t_1(\alpha_3+\alpha_1)+t_0^2\alpha_3\alpha_1=f(t_1,t_0)(e_1-e_2\beta_2),\\ &t_1^2-t_0t_1(\alpha_1+\alpha_2)+t_0^2\alpha_1\alpha_2=f(t_1,t_0)(e_1-e_2\beta_3). \end{aligned}\] \NFolio{FR1}{177}Addiert man die drei letzten Gleichungen und multipliziert mit \(a_0\), so folgt:
\[3a_0t_1^2+2a_1t_1t_0+a_2t_0^2=3a_0f(t_1,t_0)\cdot e_1,\]
woraus sich \(e_1\) berechnet. \emph{Die einzelne Wurzel \(x\) der ursprünglichen kubischen Gleichung \Go{or-eq-492-1}{(1)} stellt sich demnach in der zugehörigen Wurzel \(y\) der Tschirnhausresolvente in folgender Gestalt dar:}
\[\EqKey{or-eq-496-15}3a_0f(t_1,t_0)x=-(a_1f+6t_0H)+(3a_0t_1^2+2a_1t_1t_0+a_2t_0^2)y-3t_0y^2,\tag{15}\]
\emph{wo rechts \(t_1\), \(t_0\) die Argumente von \(f\) und \(H\) sind.} Setzt man \(t_1=t\), \(t_0=1\) und schreibt bei \(f\) und \(H\) nur noch das erste Argument \(t\), so läßt sich die Gleichung \Go{or-eq-496-15}{(15)} in die Gestalt zusammenziehen:
\[\EqKey{or-eq-496-16}(3a_0x+a_1)f(t)=-6t_0H(t)+f'(t)y-3y^2.\tag{16}\]

Die \Sp{Cardan}ische Formel für die Lösung der kubischen Gleichung:
\[x^3+px+q=0\tag{17}\]
ist hieraus leicht zu entwickeln. Man hat \(a_0=1\), \(a_1=0\), \(a_2=p\), \(a_3=q\) einzutragen und findet zunächst für die Diskriminante \(D\) nach \Go{or-eq-335-14}{(14)}, \Go{or-f-FR1-110}{S. 110}:
\[\EqKey{or-eq-497-18}D=-4p^3-27q^2,\quad \sqrt{-D}=3\sqrt{3}w,\quad w=\sqrt{q^2+\frac{4}{27}p^3},\tag{18}\]
wobei man die Quadratwurzel \(w\) in einer der beiden Weisen fest wähle. Man nehme nun für \(t\) die eine Wurzel:
\[\EqKey{or-eq-497-19}t=\frac{3}{2p}(-q+w)\tag{19}\]
der quadratischen Gleichung \(H(t)=0\). Zufolge \Go{or-eq-496-16}{(16)} und \Go{or-eq-494-8}{(8)} gilt dann:
\[\EqKey{or-eq-497-20}3xf(t)=f'(t)y-3y^2,\quad y^3+Q(t)=0.\tag{20}\]
Für \(f(t)\) und \(f'(t)\) folgt durch Eintragung des Wertes \Go{or-eq-497-19}{(19)} von \(t\):
\[f(t)=\frac{27}{2p^3}(-q+w)w^2,\quad f'(t)=\frac{27}{2p^2}(-q+w)w.\tag{21}\]
Für \(Q(t)\) gewinnt man aus der wegen \(H(t)=0\) geltenden Gleichung:
\[D\cdot f^2+27Q^2=0\]
zunächst \(Q=\pm wf\). Zur Bestimmung des Vorzeichens ziehe man den Ausdruck \Go{or-eq-389-8}{(8)}, \Go{or-f-FR1-133}{S. 133}, für \(Q\) heran und findet:
\[Q=-\left(\frac{3w}{p}\right)^3\frac{-q+w}{2}.\tag{22}\]
Hiernach sind die drei Wurzeln der Tschirnhausresolvente:
\[\EqKey{or-eq-497-23}y=\frac{3w}{p}\sqrt[3]{\frac{-q+w}{2}},\tag{23}\]
wo die Kubikwurzel dreideutig ist.

Indem wir nun weiter:
\[\EqKey{or-eq-498-24}\sqrt[3]{\frac{-q+w}{2}}\cdot\sqrt[3]{\frac{-q-w}{2}}=-\frac{p}{3}\tag{24}\] \NFolio{FR1}{178}setzen, ist die im zweiten Faktor stehende Kubikwurzel durch die erste Kubikwurzel eindeutig mitbestimmt. Aus \Go{or-eq-497-23}{(23)} ergibt sich dann:
\[-\frac{w}{y}=\sqrt[3]{\frac{-q-w}{2}},\]
woraus man durch Multiplikation mit \(y^3=-Q\) und Division mit \(w\) findet:
\[-y^2=\frac{27w^2}{p^3}\frac{-q+w}{2}\sqrt[3]{\frac{-q-w}{2}}.\]
Die Eintragung der für \(f(t)\), \(f'(t)\), \(y\) und \(y^2\) berechneten Ausdrücke in \Go{or-eq-497-20}{(20)} liefert nach Forthebung überflüssiger Faktoren \emph{die Cardanische Formel:}
\[\EqKey{or-eq-498-25}x=\sqrt[3]{\frac{1}{2}(-q+w)}+\sqrt[3]{\frac{1}{2}(-q-w)},\quad w=\sqrt{q^2+\frac{4}{27}p^3},\tag{25}\]
\emph{wo die beiden Kubikwurzeln durch die Vorschrift \Go{or-eq-498-24}{(24)} aneinander gebunden sind.}

\Head{\SecKey{1.6-s4}\HeadMark{1.6-h499}{§ 4. Determinante für die Tschirnhausresolvente}§ 4. Determinante für die Tschirnhausresolvente.}
Es ist möglich, die der Tschirnhaustransformation:
\[\EqKey{or-eq-500-1}y=t_{n-1}f_0(x)+t_{n-2}f_1(x)+\cdots+t_0f_{n-1}(x)\tag{1}\]
entsprechende Resolvente in Gestalt einer \(n\)-reihigen Determinante darzustellen. Wir knüpfen zu diesem Zwecke an die Gleichungen an:
\[\EqKey{or-eq-500-2}\left\{\begin{aligned} &xf_0(x)&&=f_1(x)&&-a_1,\\ &xf_1(x)&&=f_2(x)&&-a_2,\\ &\hdotsfor{5}\\ &xf_{n-2}(x)&&=f_{n-1}(x)&&-a_{n-1},\\ &xf_{n-1}(x)&&=&&-a_n, \end{aligned}\right.\tag{2}\]
unter \(x\) eine der Wurzeln \(\alpha\) der Gleichung \(f(x)=0\) verstanden. Weiter führen wir neben den \(n\) Größen \(t_0\), \(t_1\), \(\cdots\), \(t_{n-1}\) vorübergehend Größen \(t_n\), \(t_{n+1}\), \(t_{n+2}\), \(\cdots\) ein, für die wir die Erklärungen vorschreiben:
\[\EqKey{or-eq-500-3}\left\{\begin{aligned} &a_0t_n&&+a_1t_{n-1}&&+a_2t_{n-2}&&+\cdots+a_nt_0=0,\\ &a_0t_{n+1}&&+a_1t_n&&+a_2t_{n-1}&&+\cdots+a_nt_1=0,\\ &a_0t_{n+2}&&+a_1t_{n+1}&&+a_2t_n&&+\cdots+a_nt_2=0,\\ &\hdotsfor{7} \end{aligned}\right.\tag{3}\]

Man wolle jetzt, unter \(i\) irgend eine der Zahlen \(1\), \(2\), \(\cdots\), \(n-1\) verstanden, die Gleichungen \Go{or-eq-500-2}{(2)} mit \(t_{n+i-2}\), \(t_{n+i-3}\), \(\cdots\), \(t_{i-1}\) multiplizieren und dann addieren. Unter Benutzung einer der Gleichungen \Go{or-eq-500-3}{(3)} sowie der Gleichung \(a_0=f_0(x)\) ergibt sich:
\[\begin{aligned} &x\left(t_{n+i-2}f_0(x)+t_{n+i-3}f_1(x)+\cdots+t_{i-1}f_{n-1}(x)\right)\\ &\quad=t_{n+i-1}f_0(x)+t_{n+i-2}f_1(x)+\cdots+t_if_{n-1}(x). \end{aligned}\] \NFolio{FR1}{179}Dies ist eine Rekursionsformel für die Berechnung des rechts stehenden Ausdrucks. Man findet, wenn man der Reihe nach \(i=1,\penalty300 2,\penalty300 \cdots,\penalty300 n-1\) setzt, unter Hinzunahme der Gleichung \Go{or-eq-500-1}{(1)}:
\[\left\{\begin{aligned} &y&&=t_{n-1}&&f_0(x)+t_{n-2}&&f_1(x)+\cdots+t_0&&f_{n-1}(x),\\ &xy&&=t_n&&f_0(x)+t_{n-1}&&f_1(x)+\cdots+t_1&&f_{n-1}(x),\\ &x^2y&&=t_{n+1}&&f_0(x)+t_n&&f_1(x)+\cdots+t_2&&f_{n-1}(x),\\ &\hdotsfor{9}\\ &x^iy&&=t_{n+i-1}&&f_0(x)+t_{n+i-2}&&f_1(x)+\cdots+t_i&&f_{n-1}(x),\\ &\hdotsfor{9}\\ &x^{n-1}y&&=t_{2n-2}&&f_0(x)+t_{2n-3}&&f_1(x)+\cdots+t_{n-1}&&f_{n-1}(x). \end{aligned}\right.\tag{4}\]
Multipliziert man die \((i+1)\) ersten Gleichungen bzw. mit \(a_i\), \(a_{i-1}\), \(a_{i-2}\), \(\cdots\), \(a_0\) und addiert sie sodann, so ergibt sich wegen \Go{or-eq-347-7}{(7)}, \Go{or-f-FR1-115}{S. 115}, links \(yf_i(x)\). Rechts führen wir die Abkürzungen ein:
\[\EqKey{or-eq-501-5}\left\{\begin{aligned} &a_0t_{n+i-1}&&+a_1t_{n+i-2}&&+\cdots+a_{i-1}t_n&&+a_it_{n-1}&&=c_{i0},\\ &a_0t_{n+i-2}&&+a_1t_{n+i-3}&&+\cdots+a_{i-1}t_{n-1}&&+a_it_{n-2}&&=c_{i1},\\ &\hdotsfor{9}\\ &a_0t_i&&+a_1t_{i-1}&&+\cdots+a_{i-1}t_1&&+a_it_0&&=c_{i,n-1}. \end{aligned}\right.\tag{5}\]
Wir finden dann als eine für die einzelne Wurzel \(x\) der Gleichung \(f(x)=0\) und die zugehörige Wurzel \(y\) der Tschirnhausresolvente gültige Gleichung:
\[\EqKey{or-eq-501-6}yf_i(x)=c_{i0}f_0(x)+c_{i1}f_1(x)+\cdots+c_{i,n-1}f_{n-1}(x),\quad i=0,1,\cdots,n-1.\tag{6}\]

Ist \(i>0\), so kommen beim Aufbau der Koeffizienten \(c_{i0}\), \(c_{i1}\), \(\cdots\), \(c_{i,i-1}\) die Größen \(t_n\), \(t_{n+1}\), \(\cdots\), die nur vorübergehend eingeführt werden sollten, mit zur Benutzung. In der Tat lassen sie sich mittels der Relationen \Go{or-eq-500-3}{(3)} wieder herausschaffen, indem wir die \(i\) ersten Gleichungen \Go{or-eq-501-5}{(5)} ersetzen durch:
\[\EqKey{or-eq-502-7}\left\{\begin{aligned} &c_{i0}&&=-a_{i+1}t_{n-2}&&-a_{i+2}t_{n-3}&&-\cdots-a_nt_{i-1},\\ &c_{i1}&&=-a_{i+1}t_{n-3}&&-a_{i+2}t_{n-4}&&-\cdots-a_nt_{i-2},\\ &\hdotsfor{7}\\ &c_{i,i-1}&&=-a_{i+1}t_{n-i-1}&&-a_{i+2}t_{n-i-2}&&-\cdots-a_nt_0. \end{aligned}\right.\tag{7}\]
Zufolge \Go{or-eq-501-6}{(6)} bestehen die \(n\) für \(f_0(x)\), \(f_1(x)\), \(\cdots\), \(f_{n-1}(x)\) linearen homogenen Gleichungen:
\[\begin{aligned} &(c_{00}-y)f_0(x)+c_{01}f_1(x)&&+\cdots+c_{0,n-1}f_{n-1}(x)&&=0,\\ &c_{10}f_0(x)+(c_{11}-y)f_1(x)&&+\cdots+c_{1,n-1}f_{n-1}(x)&&=0,\\ &\hdotsfor{5}\\ &c_{n-1,0}f_0(x)+c_{n-1,1}f_1(x)&&+\cdots+(c_{n-1,n-1}-y)f_{n-1}(x)&&=0 \end{aligned}\]
für jede Lösung \(x=\alpha\) der Gleichung \(f(x)=0\), falls \(y\) die zugehörige Lösung \(\beta\) der Resolvente ist. Durch Elimination von \(f_0(x)\), \(f_1(x)\), \(\cdots\), \(f_{n-1}(x)\) ergibt sich demnach:
\[\begin{vmatrix} c_{00}-y, & c_{01}, & \cdots, & c_{0,n-1}\\ c_{10}, & c_{11}-y, & \cdots, & c_{1,n-1}\\ \hdotsfor{4}\\ c_{n-1,0}, & c_{n-1,1}, & \cdots, & c_{n-1,n-1}-y \end{vmatrix}=0\tag{8}\] \NFolio{FR1}{180}als eine in \(y\) auf den \(n^{\text{ten}}\) Grad ansteigende Gleichung, die durch die \(n\) Wurzeln \(\beta\) der Resolvente befriedigt wird. \emph{Hier liegt also die zur Transformation \Go{or-eq-500-1}{(1)} gehörende Tschirnhausresolvente in fertiger Gestalt vor.}

\Head{\SecKey{1.6-s5}\HeadMark{1.6-h503}{§ 5. Drittes Glied der Tschirnhausresolvente}§ 5. Drittes Glied der Tschirnhausresolvente.}
Die Transformation:
\[\EqKey{or-eq-504-1}y=t_{n-2}F_0(x)+t_{n-3}F_1(x)+\cdots+t_0F_{n-2}(x)\tag{1}\]
lieferte eine Resolvente mit ausfallendem zweiten Gliede:
\[\EqKey{or-eq-504-2}y^n+b_2y^{n-2}+b_3y^{n-3}+\cdots+b_n=0.\tag{2}\]
Der Koeffizient des dritten Gliedes \(b_2\) ist nach \Go{or-f-FR1-166}{S. 166} eine quadratische Form der \((n-1)\) Größen \(t_0\), \(t_1\), \(\cdots\), \(t_{n-2}\), deren Koeffizienten ganze homogene Ausdrücke zweiten Grades der \(a_0\), \(a_1\), \(\cdots\), \(a_n\) sind. Da \(-2b_2\) wegen \(b_1=0\) nach der zweiten Gleichung \Go{or-eq-317-14}{(14)}, \Go{or-f-FR1-103}{S. 103}, gleich der zweiten Potenzsumme der Wurzeln \(\beta\) der Resolvente \Go{or-eq-504-2}{(2)} ist, so gilt:
\[\EqKey{or-eq-504-3}-2b_2=\sum_{l=1}^{n}\left(t_0F_{n-2}(\alpha_l)+t_1F_{n-3}(\alpha_l)+\cdots+t_{n-2}F_0(\alpha_l)\right)^2.\tag{3}\]
Die hier rechts auftretende quadratische Form, also die mit \(-2\) multiplizierte eben gedachte Form \(b_2\), wird nach \Sp{Sylvester}\Fn{Vgl. dessen Abhandlung „On a theory of the syzygetic relations of two rational integral functions etc.“, Philosoph. transactions (London), Bd. 143.} zu Ehren von \Sp{Bézout} als „\emph{Bézoutiante}“ der Gleichung \(f(x)=0\) oder der binären Form \(f(\xi_1,\xi_2)\) benannt und werde durch:
\[\EqKey{or-eq-504-4}B(t_0,t_1,\cdots,t_{n-2})=\sum_{i,k}B_{ik}t_it_k,\quad i,k=0,1,2,\cdots,n-2\tag{4}\]
bezeichnet. Dann ist \(B_{ik}=B_{ki}\), und man hat zufolge \Go{or-eq-504-3}{(3)}:
\[\EqKey{or-eq-504-5}B_{ik}=\sum_{l=1}^{n}F_{n-i-2}(\alpha_l)F_{n-k-2}(\alpha_l).\tag{5}\]

Aus \Go{or-eq-504-5}{(5)} folgt zunächst ein einfacher Satz über die Diskriminante \(\Delta=|B_{ik}|\) der quadratischen Form \Go{or-eq-504-4}{(4)}. Multipliziert man nämlich die \(n\)-reihige Determinante:
\[\EqKey{or-eq-505-6}d=\begin{vmatrix} 1, & F_0(\alpha_1), & F_1(\alpha_1), & \cdots, & F_{n-2}(\alpha_1)\\ 1, & F_0(\alpha_2), & F_1(\alpha_2), & \cdots, & F_{n-2}(\alpha_2)\\ \hdotsfor{5}\\ 1, & F_0(\alpha_n), & F_1(\alpha_n), & \cdots, & F_{n-2}(\alpha_n) \end{vmatrix}\tag{6}\]
nach der zweiten Regel \Go{or-eq-211-8}{(8)}, \Go{or-f-FR1-63}{S. 63}, mit sich selbst und berücksichtigt die nach \Go{or-f-FR1-166}{S. 166} ff. gültigen Gleichungen:
\[\sum_{l=1}^{n}F_i(\alpha_l)=0,\quad i=0,1,\cdots,n-2,\] \NFolio{FR1}{181}so findet man:
\[d^2=\begin{vmatrix} n, & 0, & 0, & \cdots, & 0\\ 0, & B_{n-2,n-2}, & B_{n-2,n-1}\Sic{40}, & \cdots, & B_{n-2,0}\\ 0, & B_{n-1,n-2}\Sic{41}, & B_{n-1,n-1}\Sic{42}, & \cdots, & B_{n-1,0}\Sic{43}\\ \hdotsfor{5}\\ 0, & B_{0,n-2}, & B_{0,n-1}\Sic{44}, & \cdots, & B_{00} \end{vmatrix}=n\Delta.\]
Die Determinante \Go{or-eq-505-6}{(6)} aber nimmt, wenn wir für die Funktionen \(F\) ihre ausführlichen Ausdrücke \Go{or-eq-475-6}{(6)}, \Go{or-f-FR1-167}{S. 167}, eintragen und ein paar einfache Determinantensätze anwenden, die Gestalt an:
\[d=a_0^{n-1}\begin{vmatrix} 1, & \alpha_1, & \alpha_1^2, & \cdots, & \alpha_1^{n-1}\\ 1, & \alpha_2, & \alpha_2^2, & \cdots, & \alpha_2^{n-1}\\ \hdotsfor{5}\\ 1, & \alpha_n, & \alpha_n^2, & \cdots, & \alpha_n^{n-1} \end{vmatrix}.\]
Mithin ist \(d^2\) gleich der Diskriminante der Form \(f(\xi_1,\xi_2)\), so daß der folgende Satz besteht: \emph{Die mit \(n\) multiplizierte Diskriminante der Bézoutiante \(B(t_0,\penalty300 t_1,\penalty300 \cdots,\penalty300 t_{n-2})\) ist identisch mit der Diskriminante \(D\) der Form \(f(\xi_1,\xi_2,\Sic{45})\):}
\[\EqKey{or-xq-181-7}n\Delta=D.\tag{7}\]

Zur Berechnung der Ausdrücke der \(B_{ik}\) in den \(a_0\), \(a_1\), \(\cdots\), \(a_n\) hat man für die Funktionen \(F\) ihre Ausdrücke \Go{or-eq-475-6}{(6)}, \Go{or-f-FR1-167}{S. 167}, in \Go{or-eq-504-5}{(5)} einzutragen und die sich bei Entwicklung der rechten Seite von \Go{or-eq-504-5}{(5)} einfindenden Potenzsummen der \(\alpha\) durch die Koeffizienten \(a_0\), \(a_1\), \(\cdots\), \(a_n\) auszudrücken. Im Falle \(n=3\) findet man auf diese Weise:
\[B(t_0,t_1)=-2\left(\left(a_1a_3-\frac{1}{3}a_2^2\right)t_0^2+\left(3a_0a_3-\frac{1}{3}a_1a_2\right)t_0t_1+\left(a_0a_2-\frac{1}{3}a_1^2\right)t_1^2\right).\]
Wie der Vergleich mit \Go{or-eq-387-3}{(3)} und \Go{or-eq-387-4}{(4)}, \Go{or-f-FR1-132}{S. 132}, zeigt, steht hier in der Klammer die mit \(3\) multiplizierte Hessesche Form \(H(t_1,t_0)\) der \emph{ohne} Binomialkoeffizienten geschriebenen Form \(f(\xi_1,\xi_2)\), so daß \(b_2=3H(t_1,t_0)\) in Übereinstimmung mit \Go{or-eq-494-8}{(8)}, \Go{or-f-FR1-175}{S. 175}, gefunden wird.

Bei diesen Rechnungen treten zunächst Potenzen von \(a_0\) im Nenner auf, die sich freilich im Schlußergebnis wieder fortheben. Die Entwicklungen des vorigen Paragraphen bieten einen anderen Weg zur Berechnung der \(B_{ik}\), bei dem man diese Nenner vermeidet und sogar zu einem geschlossenen Ausdruck für die Bézoutiante gelangt. Man gehe auf die \Go{or-f-FR1-167}{S. 167} angegebenen Beziehungen zwischen den Funktionen \(f_0(x)\), \(f_1(x)\), \(\cdots\) und den Funktionen \(F_0(x)\), \(F_1(x)\), \(\cdots\) zurück und wird die in \Go{or-eq-504-1}{(1)} erklärte Wurzel \(y\) der Tschirnhausresolvente \Go{or-eq-504-2}{(2)} unter Aufnahme einer frei wählbaren und später wieder fortfallenden \(n^{\text{ten}}\) Größe \(t_{n-1}\) so schreiben können:
\[\EqKey{or-eq-507-8}y=t_{n-1}f_0(x)+t_{n-2}f_1(x)+\cdots+t_0f_{n-1}(x)-\frac{1}{n}\varphi(t),\tag{8}\]
wo \(\varphi(t)\) eine Abkürzung für folgenden Ausdruck ist:
\[\varphi(t)=na_0t_{n-1}+(n-1)a_1t_{n-2}+(n-2)a_2t_{n-3}+\cdots+a_{n-1}t_0.\tag{9}\] \NFolio{FR1}{182}Auf der rechten Seite von \Go{or-eq-507-8}{(8)} hat man, abgesehen vom letzten Gliede, genau den Ausdruck für die Wurzel \(y\) der im vorigen Paragraphen betrachteten Resolvente vor sich. Die damalige Formel \Go{or-eq-501-6}{(6)} lehrt also die Gleichung:
\[\left(y+\frac{1}{n}\varphi(t)\right)f_i(x)=c_{i0}f_0(x)+c_{i1}f_1(x)+\cdots+c_{i,n-1}f_{n-1}(x)\]
als für unser jetziges \(y\) bestehend. Man multipliziere diese Gleichung mit \(t_{n-i-1}\) und summiere für \(i=0,\penalty300 1,\penalty300 \cdots,\penalty300 n-1\). Dann folgt durch nochmalige Benutzung der Gleichung \Go{or-eq-507-8}{(8)}:
\[\begin{aligned} \left(y+\frac{1}{n}\varphi(t)\right)^2=f_0(x)\sum_{i=0}^{n-1}c_{i0}t_{n-i-1}+f_1(x)&\sum_{i=0}^{n-1}c_{i1}t_{n-i-1}+\cdots\\ {}+f_{n-1}(x)&\sum_{i=0}^{n-1}c_{i,n-1}t_{n-i-1}. \end{aligned}\]
Diese Gleichung bilde man jetzt der Reihe nach für alle \(n\) Wurzeln \(x=\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) und die zugehörigen \(y=\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) einzeln und addiere alle \(n\) Gleichungen. Dabei kommt in Betracht, daß nach \Go{or-f-FR1-166}{S. 166}:
\[\sum_{l=1}^{n}f_k(\alpha_l)=(n-k)a_k,\quad k=0,1,\cdots,n-1\]
zutrifft, und daß weiter die Summe der \(\beta\) verschwindet. Da die zweite Potenzsumme der \(\beta\) die darzustellende Bézoutiante \(B\) ist, so gilt:
\[\EqKey{or-eq-507-10}\begin{aligned} B+\frac{1}{n}\varphi(t)^2=\sum_{i=0}^{n-1}\bigl(na_0c_{i0}&+(n-1)a_1c_{i1}+\cdots\\ &+a_{n-1}c_{i,n-1}\bigr)t_{n-i-1}. \end{aligned}\tag{10}\]

Die Glieder, die \(t_{n-1}\) enthalten, heben sich in dieser Gleichung rechts und links fort. Man kann demnach auch sogleich \(t_{n-1}\) gleich \(0\) setzen, und zwar natürlich nicht nur in der Gleichung \Go{or-eq-507-10}{(10)}, sondern auch in den Gleichungen \Go{or-eq-501-5}{(5)} und \Go{or-eq-502-7}{(7)}, \Go{or-f-FR1-179}{S. 179}. Aber von diesen Gleichungen kommen die ersten \(i\) Gleichungen \Go{or-eq-501-5}{(5)} nicht in Betracht, da sie durch die Gleichungen \Go{or-eq-502-7}{(7)} ersetzt sind. Vom Reste aber enthält nur noch die Gleichung für \(c_{ii}\) die Größe \(t_{n-1}\). In dieser Gleichung ist also das erste Glied auszulassen. Der Vollständigkeit halber nennen wir die zur Benutzung kommenden Gleichungen \Go{or-eq-501-5}{(5)}, \Go{or-f-FR1-179}{S. 179}, nochmals:
\[\EqKey{or-eq-508-11}\left\{\begin{aligned} &c_{ii}&&=\phantom{a_0t_{n-2}+{}}a_1t_{n-2}&&+\cdots+a_it_{n-i-1},\\ &c_{i,i+1}&&=a_0t_{n-2}+a_1t_{n-3}&&+\cdots+a_it_{n-i-2},\\ &\hdotsfor{5}\\ &c_{i,n-1}&&=a_0t_i+a_1t_{i-1}&&+\cdots+a_it_0. \end{aligned}\right.\tag{11}\]

Es hat sich damit folgendes Ergebnis herausgestellt: \emph{Die Bézoutiante der binären Form \(n^{\text{ten}}\) Grades \(f(\xi_1,\xi_2)\) in fertiger Gestalt ist gegeben durch:}
\[\begin{aligned} B(t_0,\cdots,t_{n-2})=&\sum_{i=1}^{n-1}\left(na_0c_{i0}+(n-1)a_1c_{i1}+\cdots+a_{n-1}c_{i,n-1}\right)t_{n-i-1}\\ &-\frac{1}{n}[(n-1)a_1t_{n-2}+(n-2)a_2t_{n-3}+\cdots+a_{n-1}t_0]^2, \end{aligned}\tag{12}\] \NFolio{FR1}{183}\emph{wo die \(c_{ik}\) durch die Gleichungen \Go{or-eq-508-11}{(11)} und \Go{or-eq-502-7}{(7)}}, \Go{or-f-FR1-179}{S. 179}, \emph{gegeben sind.} Im Falle \(n=3\) bestätigt man leicht den oben angegebenen Ausdruck \(B(t_0,t_1)\). Im nächsten Falle \(n=4\) gewinnt man:
\[\EqKey{or-eq-509-13}\begin{aligned} &4B(t_0,t_1,t_2)=(3a_3^2-8a_2a_4)t_0^2+4(a_2^2-2a_1a_3-4a_0a_4)t_1^2\\ &+(3a_1^2-8a_0a_2)t_2^2+4(a_1a_2-6a_0a_3)t_1t_2+2(a_1a_3-16a_0a_4)t_2t_0\\ &+4(a_2a_3-6a_1a_4)t_0t_1. \end{aligned}\tag{13}\]

\Head{\SecKey{1.6-s6}\HeadMark{1.6-h510}{§ 6. Lösung der biquadratischen Gleichung und Schlußbemerkung}§ 6. Lösung der biquadratischen Gleichung und Schlußbemerkung.}
Es war die ursprüngliche Absicht von \Sp{Tschirnhaus}, durch die Transformation:
\[\EqKey{or-eq-511-1}y=c_0+c_1x+c_2x^2+\cdots+c_{n-1}x^{n-1}\tag{1}\]
zu einer \emph{reinen} Gleichung \(n^{\text{ten}}\) Grades, d. h. zu einer Resolvente der Gestalt \(y^n+b_n=0\) zu gelangen. Diese Resolvente sollte dann durch Ausziehen einer \(n^{\text{ten}}\) Wurzel gelöst werden, worauf die Lösung der ursprünglichen Gleichung \(n^{\text{ten}}\) Grades auf die der Gleichung \((n-1)^{\text{ten}}\) Grades \Go{or-eq-511-1}{(1)} für \(x\) zurückgeführt wäre. Im Falle \(n=4\) hat man zur Herstellung der reinen Gleichung vierten Grades folgende Rechnung auszuführen. Man hat für die drei „homogenen“ Unbekannten \(t_2\), \(t_1\), \(t_0\) die beiden Gleichungen:
\[\EqKey{or-eq-511-2}B(t_0,t_1,t_2)=0,\quad b_3(t_0,t_1,t_2)=0\tag{2}\]
vorzuschreiben, wo die erste Gleichung aus der Formel \Go{or-eq-509-13}{(13)} des vorigen Paragraphen abzuschreiben ist, die zweite aber nur durch eine längere Rechnung gewinnbar ist.

Abgesehen von dieser Umständlichkeit hat man aber zu beachten, daß die zweite Gleichung \Go{or-eq-511-2}{(2)} in den \(t\) homogen vom dritten Grade ist. Nach dem Schlußsatze des vierten Kapitels (\Go{or-f-FR1-123}{S. 123}) hat man also \emph{sechs} Lösungssysteme \(t_0\), \(t_1\), \(t_2\) zu erwarten, so daß die Durchführung der Absicht von Tschirnhaus die Lösung eines schwierigeren algebraischen Problems erfordert, als es die biquadratische Gleichung an sich aufgibt. Nur bei den kubischen Gleichungen gelangten wir auf entsprechendem Wege zu einem Problem zweiten Grades. Schon bei \(n=4\) erweist sich die Tschirnhaussche Absicht als ein Irrweg.

Der fruchtbare Gedanke zur Lösung der Gleichungen höheren Grades liegt in anderer Richtung und mag hier unter Vorbehalt aller weiteren Ausführungen im Anschluß an die aus der Elementarmathematik bekannten Lösungsmethoden der kubischen und biquadratischen Gleichungen kurz skizziert werden.

Durch die Substitution \Go{or-eq-473-1}{(1)}, \Go{or-f-FR1-165}{S. 165}, gewinnt man bekanntlich immer leicht eine Gleichung mit ausfallendem zweiten Gliede. Man darf demnach auch von vornherein \(a_0=1\), \(a_1=0\) setzen und schreibe die kubische Gleichung wie schon \Go{or-f-FR1-177}{S. 177} in der Gestalt an:
\[\EqKey{or-eq-514-3}x^3+px+q=0.\tag{3}\] \NFolio{FR1}{184}Man setzt nun \(x=u+v\), also gleich der Summe \emph{zweier} neuen Unbekannten \(u\), \(v\), für die man demnach \emph{eine} weitere Bedingung willkürlich vorschreiben darf. Die Gleichung \Go{or-eq-514-3}{(3)} nimmt die Gestalt an:
\[(u^3+v^3+q)+(3uv+p)x=0.\]
Als weitere Bedingung wählt man ist\Sic{46} die erste der beiden Gleichungen:
\[3uv+p=0,\quad u^3+v^3=-q,\]
die dann in bekannter Weise leicht zur Cardanischen Formel \Go{or-eq-498-25}{(25)}, \Go{or-f-FR1-178}{S. 178}, hinführen.

Ähnlich verfährt man bei der biquadratischen Gleichung:
\[\EqKey{or-eq-515-4}x^4+px^2+qx+r=0.\tag{4}\]
Hier setzt man:
\[2x=u+v+w\tag{5}\]
und darf den \emph{drei} neuen Unbekannten \(u\), \(v\), \(w\) noch \emph{zwei} weitere Bedingungen auferlegen. Zur Abkürzung werde:
\[u^2+v^2+w^2=s,\quad v^2w^2+w^2u^2+u^2v^2=t\tag{6}\]
gesetzt. Dann gelten die Gleichungen:
\[\begin{gathered} 4x^2=s+2(vw+wu+uv),\\ 16x^4=s^2+4s(vw+wu+uv)+4t+8uvw(u+v+w), \end{gathered}\]
so daß die zu lösende Gleichung \Go{or-eq-515-4}{(4)} nach Zusatz des Faktors \(16\) die folgende Gestalt annimmt:
\[\begin{aligned} s^2+4t+4ps+16r&+8(uvw+q)(u+v+w)\\ &+4(s+2p)(vw+wu+uv)=0. \end{aligned}\]

Die beiden noch wählbaren Bedingungen seien nun:
\[\EqKey{or-eq-516-7}s+2p=0,\quad uvw+q=0,\tag{7}\]
so daß zur Befriedigung von \Go{or-eq-515-4}{(4)} drittens:
\[\EqKey{or-eq-516-8}s^2+4t+4ps+16r=0\tag{8}\]
sein muß. Setzt man \(s=-2p\) in \Go{or-eq-516-8}{(8)} ein, so nimmt diese Gleichung die Gestalt:
\[t=p^2-4r\]
an. Die \(u^2\), \(v^2\), \(w^2\) haben demnach den drei Bedingungen:
\[u^2+v^2+w^2=-2p,\quad v^2w^2+w^2u^2+u^2v^2=p^2-4r,\quad u^2v^2w^2=q^2\]
zu genügen, wozu für die \(u\), \(v\), \(w\) selbst noch die zweite Gleichung \Go{or-eq-516-7}{(7)} tritt.

Zufolge der drei letzten Gleichungen sind die \(u^2\), \(v^2\), \(w^2\) die drei Wurzeln der Gleichung dritten Grades:
\[\EqKey{or-eq-517-9}y^3+2py^2+(p^2-4r)y-q^2=0.\tag{9}\]
\emph{Diese Gleichung, deren Koeffizienten sich rational aus denen der Gleichung \Go{or-eq-515-4}{(4)} berechnen, heißt eine kubische „Resolvente“ der biquadratischen Gleichung \Go{or-eq-515-4}{(4)}.} Durch Lösung der Gleichung \Go{or-eq-517-9}{(9)} lernt man die Werte \NFolio{FR1}{185}\(u^2\), \(v^2\), \(w^2\) kennen. Aus ihnen gewinnt man die \(u\), \(v\), \(w\) selbst durch Ausziehen dreier weiteren Quadratwurzeln. \emph{Doch dürfen wir hierbei nur über zwei von diesen Quadratwurzeln willkürlich verfügen; die dritte ist dann aus der zweiten Gleichung \Go{or-eq-516-7}{(7)} durch die beiden anderen eindeutig bestimmt.}

Zufolge des letzten Satzes findet man im ganzen vier brauchbare Wertsysteme \(u\), \(v\), \(w\), die wir aus einem ersten in folgender Weise herstellen:
\[u,v,w;\quad u,-v,-w;\quad -u,v,-w;\quad -u,-v,w.\]
\emph{Die Lösungen \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\alpha_4\) der Gleichung \Go{or-eq-515-4}{(4)} sind nun einfach aus:}
\[\EqKey{or-eq-518-10}\begin{aligned} 2\alpha_1&=u+v+w,&2\alpha_2&=u-v-w,\\ 2\alpha_3&=-u+v-w,&2\alpha_4&=-u-v+w \end{aligned}\tag{10}\]
\emph{zu berechnen.}

Vergleichen wir nun die Resolvente \Go{or-eq-517-9}{(9)} der biquadratischen Gleichung mit irgend einer Tschirnhausresolvente derselben Gleichung, so ist bei einer Tschirnhausresolvente die neue Unbekannte \(y\) eine rationale Funktion:
\[\EqKey{or-eq-519-11}y=c_0+c_1\alpha_1+c_2\alpha_1^2+c_3\alpha_1^3\tag{11}\]
einer \emph{einzelnen} Wurzel der gegebenen Gleichung, während bei der Resolvente \Go{or-eq-517-9}{(9)} die neue Unbekannte die Funktion:
\[\EqKey{or-eq-519-12}y=(\alpha_1+\alpha_2)^2\tag{12}\]
von \emph{zwei} Wurzeln der ursprünglichen Gleichung ist. Die Erweiterung unseres Ansatzes, \emph{daß wir eine rationale Funktion von mehreren Wurzeln einer gegebenen Gleichung als neue Unbekannte einführen und die zugehörige Resolvente bilden und zur Lösung der gegebenen Gleichung benutzen}, ist von grundlegender Bedeutung.

Um diese Bedeutung am vorliegenden Falle der biquadratischen Gleichungen etwas weiter zu erläutern, stelle man das Verhalten der beiden Ausdrücke \Go{or-eq-519-11}{(11)} und \Go{or-eq-519-12}{(12)} gegenüber den \(24\) Permutationen der vier Wurzeln \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\alpha_4\) fest. Der Ausdruck \Go{or-eq-519-11}{(11)} nimmt hierbei vier verschiedene Werte an, die die Wurzeln der Tschirnhausresolvente sind. Summen der vier Wurzeln zu zweien kann man zunächst sechs bilden, von denen sich aber, da die Summe aller vier Wurzeln gleich \(0\) ist, je zwei nur im Zeichen unterscheiden. Der Ausdruck \Go{or-eq-519-12}{(12)} nimmt also bei den \(24\) Permutationen der vier Wurzeln im ganzen nur \emph{drei} Werte an, die dann eben die Wurzeln der kubischen Resolvente \Go{or-eq-517-9}{(9)} sind. Wie diese kubische Resolvente die Lösung der biquadratischen Gleichung vermittelt, ist oben bereits dargelegt. Diese Überlegungen führen zur \emph{Galoisschen Gleichungstheorie} hin, auf die wir im übernächsten Abschnitte zurückkommen.

\selectlanguage{german}\frenchspacing
\clearpage\VolumeStart{2.1}{Zweiter Abschnitt. Einzelsätze über reelle Gleichungen}
\UnitStart{2.1}{PART TWO, CHAPTER 1}{2.1. Realität und Eingrenzung der Wurzeln reeller Gleichungen}
\Source{Braunschweig: Vieweg, 1924, pp.~186--209}
\PaperTitle{\NFolio{FR1}{186}Erstes Kapitel.\NL Realität und Eingrenzung der Wurzeln reeller Gleichungen.}
\Head{\SecKey{2.1-s1}\HeadMark{2.1-h521}{§ 1. Wurzelrealität bei Gleichungen 2., 3. und 4. Grades}§ 1. Wurzelrealität bei Gleichungen 2., 3. und 4. Grades.}
Im vorliegenden Abschnitt werden Gleichungen mit \emph{reellen} Koeffizienten:
\[\EqKey{or-eq-522-1}f(x)=a_0x^n+a_1x^{n-1}+\cdots+a_n=0\tag{1}\]
betrachtet. Hat eine solche Gleichung eine komplexe Zahl \(\alpha=\alpha'+i\alpha''\) als \(\nu\)-fache Wurzel, so besteht eine in \(x\) identische Gleichung:
\[f(x)=(x-\alpha'-i\alpha'')^{\nu}\cdot f_{\nu}(x),\]
wo \(f_{\nu}(x)\) eine ganze Funktion \((n-\nu)^{\text{ten}}\) Grades ist. Diese Gleichung bleibt richtig, wenn man alle in ihr auftretenden Größen durch ihre konjugierten Größen ersetzt, was sich, falls wir \(x\) reell annehmen, nur auf Ersatz von \(\alpha\) durch die konjugierte Zahl \(\overline{\alpha}=\alpha'-i\alpha''\) und von \(f_{\nu}(x)\) durch die konjugierte Funktion \(\overline{f}_{\nu}(x)\) bezieht:
\[f(x)=(x-\alpha'+i\alpha'')^{\nu}\cdot\overline{f}_{\nu}(x).\]
Die Funktion hat demnach mindestens die \(\nu^{\text{te}}\) Potenz des zu \((x-\alpha)\) konjugierten Ausdrucks \((x-\overline{\alpha})\) als Teiler. Die Umkehrung dieser Betrachtung zeigt, daß auch keine höhere Potenz von \((x-\overline{\alpha})\) in \(f(x)\) aufgehen kann. Es besteht also der Satz: \emph{Hat die „reelle“ Gleichung \Go{or-eq-522-1}{(1)} die \(\nu\)-fache komplexe Wurzel \(\alpha\), so hat sie auch die zugehörige konjugierte Zahl \(\overline{\alpha}\) als genau \(\nu\)-fache Wurzel.}

Nach \Go{or-f-FR1-86}{S. 86} ist jeder \(\nu\)-fache Linearfaktor von \(f(x)\) ein \((\nu-1)\)-facher Linearfaktor der abgeleiteten Funktion \(f'(x)\). Teilen wir also \(f(x)\) durch den größten gemeinsamen Faktor von \(f(x)\) und \(f'(x)\), den wir nach \Go{or-f-FR1-13}{S. 13} ff. durch rationale Rechnungen bestimmen können, so wird als Quotient eine ganze Funktion wieder mit reellen Koeffizienten gewonnen, die die unterschiedenen Lösungen von \(f(x)\) nur noch als einfache Wurzeln besitzt. Wir betrachten demnach fortan nur noch reelle Gleichungen mit einfachen Wurzeln oder (vgl. \Go{or-f-FR1-110}{S. 110}) \emph{reelle Gleichungen mit nicht-verschwindenden Diskriminanten \(D\).}

\NFolio{FR1}{187}Die Diskriminante \(D\) ist das Produkt des positiven Faktors \(a_0^{2n-2}\) mit dem Quadrate des Differenzenproduktes \(P\) der \(n\) Wurzeln \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\). Ein Faktor \((\alpha_i-\alpha_k)^2\) von \(P^2\) ist aber reell und positiv, falls beide Wurzeln \(\alpha_i\), \(\alpha_k\) reell sind. Ist \(\alpha_i\) reell und \(\alpha_k\) komplex, so vereinigt man den Faktor \((\alpha_i-\alpha_k)^2\) mit dem gleichfalls auftretenden konjugierten Faktor \((\alpha_i-\overline{\alpha}_k)^2\) zum Produkte \(\left((\alpha_i-\alpha_k)(\alpha_i-\overline{\alpha}_k)\right)^2\), das wieder reell und positiv ausfällt. Sind \(\alpha_i\) und \(\alpha_k\) beide komplex, aber nicht einander konjugiert, so gelangt man entsprechend zu reellen positiven Bestandteilen \(\left((\alpha_i-\alpha_k)(\overline{\alpha}_i-\overline{\alpha}_k)\right)^2\) von \(P^2\). Einzig der Fall, daß \(\alpha_i\) komplex und \(\alpha_k\) die dazu konjugierte Wurzel ist, führt zu einem reellen negativen Faktor \((\alpha_i-\alpha_k)^2\) von \(P^2\). Diese Betrachtung führt zu dem Satze: \emph{Eine reelle Gleichung mit nur einfachen Wurzeln hat eine gerade oder ungerade Anzahl von Paaren komplexer Lösungen, je nachdem die Diskriminante \(D\) positiv oder negativ ist.} Sind insbesondere alle Wurzeln reell, so ist \(D>0\).

Eine reelle quadratische Gleichung hat hiernach im Falle einer negativen Diskriminante zwei komplexe Lösungen und für \(D>0\) zwei reelle und verschiedene Lösungen. Im letzteren Falle soll über die Vorzeichen der Wurzeln \(\alpha_1\), \(\alpha_2\) eine Regel angegeben werden, die sich leicht aus der Beziehung zwischen den Wurzeln und den Koeffizienten ergibt. Man setze etwa \(a_0=1\) und hat dann:
\[\EqKey{or-eq-525-2}a_1=-\alpha_1-\alpha_2,\quad a_2=\alpha_1\alpha_2.\tag{2}\]
Wir verstehen, wie üblich, unter \(\operatorname{sgn}(a)\) das Vorzeichen oder „Signum“ der reellen nicht verschwindenden Zahl \(a\) und nennen die Zusammenstellung der Vorzeichen:
\[\EqKey{or-eq-525-3}\left(\operatorname{sgn}(a_0),\quad\operatorname{sgn}(a_1),\quad\cdots,\quad\operatorname{sgn}(a_n)\right)\tag{3}\]
der Koeffizienten \(a_0\), \(a_1\), \(\cdots\), \(a_n\) die „Signatur“ der reellen Gleichung \Go{or-eq-522-1}{(1)}. Indem wir \(a_0=1\) oder doch jedenfalls \(a_0>0\) nehmen, gilt stets \(\operatorname{sgn}(a_0)=+1\). Sobald einer der übrigen Koeffizienten verschwindet, lassen wir in der Zusammenstellung \Go{or-eq-525-3}{(3)} das betreffende Glied einfach fort. Aus \Go{or-eq-525-2}{(2)} folgt nun, wenn beide Wurzeln \(\alpha_1\), \(\alpha_2\) von gleichem Zeichen sind, als Signatur der Gleichung \((+,\pm,+)\), wo an zweiter Stelle das obere oder untere Zeichen gilt, je nachdem die Wurzeln beide \(<0\) oder beide \(>0\) sind. Sind aber die beiden Wurzeln von verschiedenen Vorzeichen, so liegt eine der Signaturen \((+,\pm,-)\) oder \((+,-)\) vor, und zwar die letzte, falls \(a_1=0\) sein sollte. Ist eine der Wurzeln gleich \(0\), so hat man die Signatur \((+,+)\), falls die andere Wurzel negativ ist, und \((+,-)\), falls sie positiv ist. Sind endlich beide Wurzeln gleich \(0\), so ist die Signatur \((+)\). Man spricht bei der Signatur \Go{or-eq-525-3}{(3)} von einem „\emph{Wechsel}“ oder einer „\emph{Folge}“, je nachdem zwei aufeinanderfolgende Vorzeichen der Reihe \Go{or-eq-525-3}{(3)} entgegengesetzt oder gleich sind. Die vorstehenden Darlegungen liefern dann den Satz: \emph{Bei einer reellen quadratischen Gleichung mit nur reellen Wurzeln ist die Anzahl der positiven Wurzeln gleich der Anzahl der Wechsel ihrer Signatur.}

Bei den Gleichungen dritten Grades gelangt man zunächst zu dem Satze: \emph{Eine reelle kubische Gleichung hat drei reelle Wurzeln oder eine reelle} \NFolio{FR1}{188}\emph{Wurzel und ein paar\Sic{47} komplexer Wurzeln, je nachdem die Diskriminante positiv oder negativ ist.} Im ersten Falle \(D>0\) ist die in \Go{or-eq-497-18}{(18)}, \Go{or-f-FR1-177}{S. 177}, gegebene in der Cardanischen Formel auftretende Quadratwurzel \(w\) imaginär. Obschon also alle drei Wurzeln reell sind, kann man sie mittels der Cardanischen Formel doch nur unter Gebrauch komplexer Zahlen berechnen. Es handelt sich um den sogenannten „casus irreducibilis“ der kubischen Gleichungen, auf den wir bei Gelegenheit zurückkommen.

Wie oben gilt hier weiter der Satz: \emph{Bei einer reellen kubischen Gleichung mit nur reellen Wurzeln ist die Anzahl der positiven Wurzeln gleich der Anzahl der Wechsel in der Signatur der Gleichung.} Führen wir nämlich auch für das System der Wurzeln eine Signatur:
\[\left(\operatorname{sgn}(\alpha_1),\quad\operatorname{sgn}(\alpha_2),\quad\operatorname{sgn}(\alpha_3)\right)\tag{4}\]
ein, so gehört zur Wurzelsignatur \((-,-,-)\) umkehrbar eindeutig die Signatur \((+,\penalty300 +,\penalty300 +,\penalty300 +)\) der Gleichung. In der Tat ist in diesem Falle \(f(x)\) für alle nicht-negativen \(x\) größer als \(0\), so daß alle drei Wurzeln, die ja sämtlich reell sein sollten, durchweg negativ sind. Ebenso gehören die Signaturen \((+,+,+)\) und \((+,\penalty300 -,\penalty300 +,\penalty300 -)\) einander eindeutig an. In beiden Fällen gilt unser Satz. Sind zwei Wurzeln negativ, während eine positiv ist, so liegt eine Signatur \((+,\penalty300 \pm,\penalty300 \pm,\penalty300 -)\), unter Ausschluß der schon erledigten \((+,\penalty300 -,\penalty300 +,\penalty300 -)\), vor, also eine der drei Signaturen:
\[(+,+,+,-),\quad(+,+,-,-),\quad(+,-,-,-).\]
Ebenso gelangt man, falls zwei positive und eine negative Wurzel vorliegen, zu den Signaturen:
\[(+,+,-,+),\quad(+,-,+,+),\quad(+,-,-,+).\]
In allen diesen Fällen bestätigt sich unser Satz. Ist endlich eine der Wurzeln gleich \(0\), so kommen wir auf den für die quadratischen Gleichungen ausgesprochenen Satz zurück.

Bei den Gleichungen vierten Grades können wir endgültig nur erst folgenden Satz aussprechen: \emph{Eine reelle biquadratische Gleichung von negativer Diskriminante hat zwei verschiedene reelle und ein Paar komplexer Wurzeln.} Ist aber \(D>0\), so bleiben die beiden Möglichkeiten von vier reellen Wurzeln oder von zwei Paaren komplexer Wurzeln. Um diese beiden Fälle zu unterscheiden, setzen wir die biquadratische Gleichung in der Gestalt:
\[\EqKey{or-eq-528-5}x^4+px^2+qx+r=0\tag{5}\]
voraus, die aus der allgemeinen Gestalt durch eine reelle Substitution erreichbar ist [vgl. \Go{or-eq-473-1}{(1)}, \Go{or-f-FR1-165}{S. 165}]. Nun folgt aus \Go{or-eq-317-14}{(14)}, \Go{or-f-FR1-103}{S. 103}, für die Potenzsummen \(p_2\) und \(p_4\) der Wurzeln von \Go{or-eq-528-5}{(5)}:
\[p_2=-2p,\quad 4p_4-p_2^2=4(p^2-4r).\] \NFolio{FR1}{189}Trägt man die Wurzeln \(\alpha\) in \(p_4\) und \(p_2\) ein, so stellt man leicht:
\[4p_4-p_2^2=(\alpha_1^2-\alpha_2^2)^2+(\alpha_1^2-\alpha_3^2)^2+\cdots+(\alpha_3^2-\alpha_4^2)^2\]
fest, so daß im Falle von vier reellen verschiedenen Wurzeln \(p_2\) und \((4p_4-p_2^2)\) positiv sind und also die Ungleichungen:
\[\EqKey{or-eq-528-6}D>0,\quad p<0,\quad p^2-4r>0\tag{6}\]
gelten. Dieser Satz ist umkehrbar. Das Differenzenprodukt \(P\) für die Wurzeln der Gleichung \Go{or-eq-528-5}{(5)} ist zufolge \Go{or-eq-518-10}{(10)}, \Go{or-f-FR1-185}{S. 185}, in der Gestalt:
\[P=(u^2-v^2)(u^2-w^2)(v^2-w^2)\]
darstellbar. Da aber \(u^2\), \(v^2\), \(w^2\) die Wurzeln der kubischen Resolvente \Go{or-eq-517-9}{(9)}, \Go{or-f-FR1-184}{S. 184}, der Gleichung \Go{or-eq-528-5}{(5)} sind, so hat diese Resolvente dieselbe Diskriminante \(D\) wie die biquadratische Gleichung \Go{or-eq-528-5}{(5)}. Im Falle der Ungleichungen \Go{or-eq-528-6}{(6)} haben wir also eine kubische Resolvente mit drei reellen Wurzeln und mit der Signatur \((+,\penalty300 -,\penalty300 +,\penalty300 -)\), also mit drei \emph{positiven} Wurzeln \(u^2\), \(v^2\), \(w^2\). Die \(u\), \(v\), \(w\) sind also reell und mithin die \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\alpha_4\) gleichfalls reell: \emph{Eine reelle biquadratische Gleichung \Go{or-eq-528-5}{(5)} mit positiver Diskriminante hat vier reelle Lösungen, falls \(p<0\), \(p^2>4r\) gilt, in allen übrigen Fällen hat sie zwei Paar komplexer Wurzeln.}

\Head{\SecKey{2.1-s2}\HeadMark{2.1-h529}{§ 2. Bézoutiante und Wurzelrealität}§ 2. Bézoutiante und Wurzelrealität.}
Die Sätze über Vielfachheit und Realität der Wurzeln der reellen Gleichung \Go{or-eq-522-1}{(1)}, \Go{or-f-FR1-186}{S. 186}, stehen in naher Beziehung zur Bézoutiante \(B(t_0,\penalty300 t_1,\penalty300 \cdots,\penalty300 t_{n-2})\) der Funktion \(f(x)\). Wir nehmen an, daß die Gleichung im ganzen \(m\) verschiedene Wurzeln \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_m\) hat, und zwar sei \(\alpha_1\) eine \(\nu_1\)-fache Wurzel, \(\alpha_2\) eine \(\nu_2\)-fache usw. Aus \Go{or-f-FR1-182}{S. 182} folgt dann für die Bézoutiante \(B\) die Gleichung:
\[\EqKey{or-eq-530-1}\begin{gathered} B(t_0,t_1,\cdots,t_{n-2})+\frac{1}{n}\varphi(t)^2\\ =\sum_{k=1}^{m}\nu_k\left(t_{n-1}f_0(\alpha_k)+t_{n-2}f_1(\alpha_k)+\cdots+t_0f_{n-1}(\alpha_k)\right)^2, \end{gathered}\tag{1}\]
wo \(\varphi(t)\) die reelle lineare Form:
\[\EqKey{or-eq-530-2}\varphi(t)=na_0t_{n-1}+(n-1)a_1t_{n-2}+\cdots+a_{n-1}t_0\tag{2}\]
ist und die \(f_0(x)\), \(f_1(x)\), \(\cdots\), \(f_{n-1}(x)\) durch \Go{or-eq-475-4}{(4)}, \Go{or-f-FR1-166}{S. 166}, gegeben sind. \(B(t_0,\penalty300 t_1,\penalty300 \cdots,\penalty300 t_{n-2})\) ist eine quadratische Form der \((n-1)\) Variablen \(t_{n-2}\), \(t_{n-3}\), \(\cdots\), \(t_0\) mit Koeffizienten, die sich als ganze rationale Funktionen zweiten Grades der \(a_0\), \(a_1\), \(\cdots\), \(a_n\) mit rationalen Zahlenkoeffizienten darstellen.

Nun haben wir in:
\[\EqKey{or-eq-531-3}\left\{\begin{gathered} t_{n-1}f_0(\alpha_i)+t_{n-2}f_1(\alpha_i)+\cdots+t_0f_{n-1}(\alpha_i)=t_{n-i}',\quad i=1,2,\cdots,m\\ t_{n-m-1}=t_{n-m-1}',\quad\cdots,\quad t_1=t_1',\quad t_0=t_0' \end{gathered}\right.\tag{3}\] \NFolio{FR1}{190}eine nicht-singuläre lineare Substitution der Variablen \(t\) vor uns. Die Determinante der Substitution \Go{or-eq-531-3}{(3)} ist nämlich:
\[\begin{vmatrix} f_0(\alpha_1), & \cdots, & f_{m-1}(\alpha_1), & f_m(\alpha_1), & \cdots, & f_{n-1}(\alpha_1)\\ \hdotsfor{6}\\ f_0(\alpha_m), & \cdots, & f_{m-1}(\alpha_m), & f_m(\alpha_m), & \cdots, & f_{n-1}(\alpha_m)\\ 0, & \cdots, & 0, & 1,\ 0, & \cdots, & 0\\ \hdotsfor{6}\\ 0, & \cdots, & 0, & 0, & \cdots, & 1 \end{vmatrix}=\begin{vmatrix} f_0(\alpha_1), & \cdots, & f_{m-1}(\alpha_1)\\ \hdotsfor{3}\\ f_0(\alpha_m), & \cdots, & f_{m-1}(\alpha_m) \end{vmatrix}.\]
Trägt man aber rechter Hand für die Funktionen \(f_0\), \(f_1\), \(\cdots\), \(f_{m-1}\) ihre Darstellungen \Go{or-eq-475-4}{(4)}, \Go{or-f-FR1-166}{S. 166}, ein, so wandelt sich die rechts stehende Determinante auf Grund einiger einfacher Determinantensätze um in:
\[a_0^m\begin{vmatrix} 1, & \alpha_1, & \alpha_1^2, & \cdots, & \alpha_1^{m-1}\\ \hdotsfor{5}\\ 1, & \alpha_m, & \alpha_m^2, & \cdots, & \alpha_m^{m-1} \end{vmatrix}=a_0^m(\alpha_2-\alpha_1)(\alpha_3-\alpha_1)\cdots(\alpha_m-\alpha_{m-1});\]
sie ist also, da die \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_m\) verschieden sind, von \(0\) verschieden. Auch die zu \Go{or-eq-531-3}{(3)} inverse Substitution ist demnach nicht singulär. Durch diese Substitution aber geht die in \Go{or-eq-530-1}{(1)} links stehende quadratische Form in die Summe von \(m\) rein quadratischen Gliedern über:
\[\EqKey{or-eq-531-4}\nu_1t_{n-1}'^2+\nu_2t_{n-2}'^2+\cdots+\nu_mt_{n-m}'^2.\tag{4}\]

Im Falle unserer reellen Gleichung sind auch \(B\) und \(\varphi\) reelle Formen. Indessen können unter den ersten \(m\) Gleichungen \Go{or-eq-531-3}{(3)} noch Paare von Gleichungen mit konjugiert komplexen Koeffizienten auftreten. Haben wir nämlich ein Paar von konjugiert komplexen Lösungen \(\alpha_i=\alpha'+i\alpha''\) und \(\alpha_k=\alpha'-i\alpha''\), so ist nach \Go{or-f-FR1-186}{S. 186} \(\nu_i=\nu_k\). Setzen wir kurz:
\[\alpha_i=\alpha'+i\alpha''=\alpha,\quad \alpha_k=\alpha'-i\alpha''=\overline{\alpha},\quad \nu_i=\nu_k=\nu,\]
so gilt für die beiden in Betracht kommenden Glieder der Summe \Go{or-eq-531-4}{(4)}:
\[\nu_it_{n-i}'^2+\nu_kt_{n-k}'^2=2\nu t_{n-i}''^2-2\nu t_{n-k}''^2,\tag{5}\]
wo \(t_{n-i}''\) und \(t_{n-k}''\) gegeben sind durch:
\[\EqKey{or-eq-532-6}\left\{\begin{aligned} t_{n-i}''&=t_{n-1}\frac{f_0(\alpha)+f_0(\overline{\alpha})}{2}+t_{n-2}\frac{f_1(\alpha)+f_1(\overline{\alpha})}{2}+\\ &\quad\cdots+t_0\frac{f_{n-1}(\alpha)+f_{n-1}(\overline{\alpha})}{2},\\ t_{n-k}''&=t_{n-1}\frac{f_0(\alpha)-f_0(\overline{\alpha})}{2i}+t_{n-2}\frac{f_1(\alpha)-f_1(\overline{\alpha})}{2i}+\\ &\quad\cdots+t_0\frac{f_{n-1}(\alpha)-f_{n-1}(\overline{\alpha})}{2i}. \end{aligned}\right.\tag{6}\]
Diese beiden Gleichungen besitzen wieder durchweg reelle Koeffizienten. Ersetzen wir die beiden Zeilen der Substitution \Go{or-eq-531-3}{(3)} durch die Gleichungen \Go{or-eq-532-6}{(6)}, so erhalten wir eine Substitution, deren Determinante von derjenigen der \NFolio{FR1}{191}Substitution \Go{or-eq-531-3}{(3)} nur um den Faktor \(\frac{1}{2}i\) verschieden ist. Also ist auch die neue Substitution nicht-singulär.

Mit jedem anderen Paare komplexer Wurzeln können wir genau so verfahren. Es mögen unter den \(m\) verschiedenen Wurzeln der vorgelegten reellen Gleichung \(\mu\) Paare konjugiert komplexer Wurzeln und \((m-2\mu)\) reelle Wurzeln vorkommen. Dann gibt es eine reelle nicht-singuläre Substitution, die die in \Go{or-eq-530-1}{(1)} links stehende quadratische Form in ein Aggregat von \(m\) rein quadratischen Gliedern transformiert, von denen \((m-\mu)\) positiv und \(\mu\) negativ sind.

Nach dem Trägheitsgesetze der quadratischen Formen (\Go{or-f-FR1-157}{S. 157}) sind die hier auftretenden ganzen Zahlen \((m+\mu\Sic{48})\) und \(\mu\) für die in \Go{or-eq-530-1}{(1)} links stehende quadratische Form feste charakteristische Zahlen. Die Bézoutiante für sich genommen ist zwar erst eine quadratische Form von \((n-1)\) Variablen \(t\). Aber jede reelle nicht-singuläre Substitution dieser \((n-1)\) Variablen kann durch Zusatz einer Gleichung:
\[\EqKey{or-eq-534-7}c_1t_{n-1}+c_2t_{n-2}+\cdots+c_nt_0=t_{n-1}'\tag{7}\]
mit \(c_1\neq 0\) zu einer reellen nicht-singulären Substitution aller \(n\) Variablen \(t\) ausgestaltet werden. Setzen wir mit Rücksicht auf \Go{or-eq-530-2}{(2)} die Gleichung \Go{or-eq-534-7}{(7)} insbesondere in der Gestalt
\[na_0t_{n-1}+(n-1)a_1t_{n-2}+\cdots+a_{n-1}t_0=t_{n-1}'\]
an, so haben wir in \(\frac{1}{n}t_{n-1}'^2\) bereits ein positives quadratisches Glied, und also verbleiben für die Bézoutiante als charakteristische Anzahlen der positiven bzw. negativen quadratischen Glieder \((m-\mu-1)\) und \(\mu\). Nach \Go{or-f-FR1-180}{S. 180} ff. ist der \emph{Rang \(r\)} der Bézoutiante gleich \((m-1)\). Mit \Sp{Frobenius}\Fn{Siehe dessen Abhandlung „Über das Trägheitsgesetz der quadratischen Formen“, Berliner Monatsberichte von 1894.} verstehen wir unter der „\emph{Signatur}“ \(s\) einer reellen quadratischen Form die Differenz zwischen der Anzahl positiver Quadrate in der kanonischen Gestalt \Go{or-eq-453-9}{(9)}, \Go{or-f-FR1-157}{S. 157}, der Form und der Anzahl negativer Quadrate. Die vorstehende Überlegung hat uns dann zu dem Ergebnis geführt: \emph{Hat die vorgelegte reelle Gleichung \(n^{\text{ten}}\) Grades im ganzen \(m\) verschiedene Wurzeln, von denen \((m-2\mu)\) reell und \(2\mu\) zu Paaren konjugiert komplex sind, so ist der Rang \(r\) der Bézoutiante \(B(t_0,\penalty300 t_1,\penalty300 \cdots,\penalty300 t_{n-2})\) gleich \((m-1)\) und die Signatur \(s\) gleich \((m-2\mu-1)\).} Da der Satz, wie man leicht sieht, umkehrbar ist, so bestimmt man die Anzahl \(m\) verschiedener Wurzeln unserer vorgelegten reellen Gleichung und die Anzahl \(\mu\) der Paare konjugiert komplexer Wurzeln unter ihnen aus dem Range \(r\) und der Signatur \(s\) der Bézoutiante auf Grund der Regeln:
\[m=r+1,\quad \mu=\frac{1}{2}(r-s).\tag{8}\]
Übrigens kann, wie die vorstehenden Darlegungen ergeben haben, bei einer Bézoutiante des Ranges \(r\) die Anzahl negativer Quadrate in der kanonischen Gestalt niemals größer als \(\frac{1}{2}(r+1)\) sein.

\NFolio{FR1}{192}Zur wirklichen Feststellung der fraglichen Anzahlen genügt nach den Darlegungen von \Go{or-f-FR1-75}{S. 75} ff. und \Go{or-f-FR1-159}{S. 159} ff. die Untersuchung der Hauptminoren in der aus den Koeffizienten \(B_{ik}\) der Bézoutiante aufgebauten symmetrischen Determinante:
\[\begin{vmatrix} B_{00}, & B_{01}, & \cdots, & B_{0,n-2}\\ B_{10}, & B_{11}, & \cdots, & B_{1,n-2}\\ \hdotsfor{4}\\ B_{n-2,0}, & B_{n-2,1}, & \cdots, & B_{n-2,n-2} \end{vmatrix}.\]

Das Kennzeichen für den Rang \(r\) ist, daß alle Hauptminoren mit mehr als \(r\) Reihen verschwinden, während mindestens ein \(r\)-reihiger nicht-verschwindender Hauptminor auftritt. Man stelle sich nach Vorschrift von \Go{or-f-FR1-75}{S. 75} eine Hauptminorenreihe:
\[\EqKey{or-eq-536-9}M^{(0)},\quad M^{(1)},\quad M^{(2)},\quad\cdots,\quad M^{(r)}\tag{9}\]
her, die durch die daselbst besprochenen Eigenschaften ausgezeichnet ist. Dann gilt nach dem Schlußsatze von \Go{or-1.5-s9}{§ 9}, \Go{or-f-FR1-163}{S. 163}, und den soeben durchgeführten Überlegungen der Satz: \emph{Die Anzahl \(m\) verschiedener Lösungen der vorgelegten reellen Gleichung ist gleich \((r+1)\), d. h. gleich der Gliederanzahl der Reihe \Go{or-eq-536-9}{(9)}, und die Anzahl \(\mu\) der unter ihnen enthaltenen Paare komplexer Lösungen ist gleich der Anzahl der Zeichenwechsel in der Reihe \Go{or-eq-536-9}{(9)}, wobei man etwa verschwindende Glieder der Reihe \Go{or-eq-536-9}{(9)} nach Belieben positiv oder negativ rechnen darf.}

Hauptminorenreihen \Go{or-eq-536-9}{(9)} kann man bei der einzelnen Bézoutiante in der Regel in mehr als einer Weise aussuchen\Fn{Ist z. B. der Rang \(r=n-1\), und verschwinden überhaupt keine Hauptminoren, so haben wir \((n-1)!\) Reihen, entsprechend dem Umstande, daß man \((n-1)\) Indizes auf \((n-1)!\) Arten anordnen kann.}. Es folgt aus den bisherigen Überlegungen, \emph{daß bei allen diesen Reihen die gleiche Anzahl der Zeichenwechsel vorliegen muß.} Durch elementare Umrechnung der Reihen ineinander ist dies aber nur im Falle der kubischen Gleichungen noch ohne Umstände einzusehen. Setzen wir die kubische Gleichung sogleich in der Gestalt \(x^3+px+q=0\) gegeben voraus, so hat die mit \(3\) multiplizierte Bézoutiante die Determinante:
\[\begin{vmatrix} 2p^2, & -9q\\ -9q, & -6p \end{vmatrix},\]
so daß wir die beiden Hauptminorenreihen:
\[1,\quad 2p^2,\quad D=-12p^3-81q^2\]
und
\[1,\quad -6p,\quad D=-12p^3-81q^2\]
haben. Drei reelle Wurzeln liegen für \(D>0\) vor; dann muß \(p<0\) sein, so daß auch bei der zweiten Reihe kein Zeichenwechsel vorliegt. Im Falle \(D<0\) liegt in beiden Reihen unabhängig von dem besonderen Werte \(p\) ein Zeichenwechsel vor.

\NFolio{FR1}{193}Für die biquadratische Gleichung \(x^4+px^2+qx+r=0\) hat die mit \(4\) multiplizierte Bézoutiante nach \Go{or-eq-509-13}{(13)}, \Go{or-f-FR1-183}{S. 183}, die Determinante:
\[\begin{vmatrix} 3q^2-8pr, & 2pq, & -16r\\ 2pq, & 4p^2-16r, & -12q,\\ -16r, & -12q, & -8p \end{vmatrix},\tag{10}\]
für deren Wert \(D\) nach früheren Entwicklungen die Gleichung:
\[27D=16\left(4(p^2+12r)^3-(2p^3-72pr+27q^2)^2\right)\]
gilt. Es werden nun z. B. vier verschiedene \emph{reelle} Wurzeln vorliegen, wenn die Bedingungen:
\[B_{22}>0,\quad B_{11}B_{22}-B_{12}^2>0,\quad D>0\]
oder, ausführlich geschrieben:
\[\EqKey{or-eq-538-11}\left\{\begin{gathered} p<0,\quad -2p^3+8pr-9q^2>0,\\ 4(p^2+12r)^3-(2p^3-72pr+27q^2)^2>0 \end{gathered}\right.\tag{11}\]
zutreffen. Früher (\Go{or-f-FR1-189}{S. 189}) hatten wir diesen Fall durch:
\[\EqKey{or-eq-538-12}p<0,\quad p^2-4r>0,\quad 4(p^2+12r)^3-(2p^3-72pr+27q^2)^2>0\tag{12}\]
charakterisiert. Da sich aus der zweiten Bedingung \Go{or-eq-538-11}{(11)}:
\[-2p(p^2-4r)>9q^2\geqq 0\]
ergibt, so ist die zweite Bedingung \Go{or-eq-538-12}{(12)} eine Folge der beiden ersten Bedingungen \Go{or-eq-538-11}{(11)}. Aber es muß sich auch umgekehrt das Zutreffen der zweiten Bedingung \Go{or-eq-538-11}{(11)} aus den Bedingungen \Go{or-eq-538-12}{(12)} entnehmen lassen. Dies ist aber nur durch folgende etwas umständlichere Betrachtung möglich. Wir setzen die dritte Bedingung \Go{or-eq-538-12}{(12)} in die Gestalt:
\[\EqKey{or-eq-538-13}\begin{aligned} 4\left(4p^2-3(p^2-4r)\right)^3&-\bigl[-4p\left(4p^2-3(p^2-4r)\right)\\ &-3(-2p^3+8pr-9q^2)\bigr]^2>0 \end{aligned}\tag{13}\]
und folgern hieraus zunächst:
\[4p^2-3(p^2-4r)>0.\]
Wir setzen demgemäß:
\[4p^2-3(p^2-4r)=s^2\]
und wählen \(s\) positiv; dann gilt:
\[\EqKey{or-eq-538-14}2|p|>s.\tag{14}\]
Gebrauchen wir noch die Abkürzung:
\[-2p^3+8pr-9q^2=t,\]
so schreibt sich die Ungleichung \Go{or-eq-538-13}{(13)}:
\[4s^6>(4|p|s^2-3t)^2.\]
Wäre nun \(t<0\), so würde hieraus:
\[2s^3>4|p|s^2-3t>4|p|s^2\]
und damit \(s>2|p|\) im Widerspruche zur Ungleichung \Go{or-eq-538-14}{(14)} folgen. Also ist \(t>0\), womit die zweite Ungleichung \Go{or-eq-538-11}{(11)} gewonnen ist.

\NFolio{FR1}{194}Unter Aufnahme der Sprechweise von \Go{or-f-FR1-158}{S. 158} (Ende von \Go{or-1.5-s8}{§ 8}) können wir noch sagen: \emph{Die vorgelegte reelle Gleichung \(n^{\text{ten}}\) Grades hat ausschließlich reelle Lösungen, falls ihre Bézoutiante eine „definite“ quadratische Form ist.} Daß sie dabei nur eine \emph{positive} Form sein kann, geht schon aus einer Angabe von \Go{or-f-FR1-191}{S. 191} über die Höchstzahl negativer Quadrate in der kanonischen Gestalt dieser Form hervor.

\Head{\SecKey{2.1-s3}\HeadMark{2.1-h540}{§ 3. Eingrenzung der Wurzeln einer Gleichung}§ 3. Eingrenzung der Wurzeln einer Gleichung.}
Die auf der linken Seite der Gleichung \(n^{\text{ten}}\) Grades:
\[\EqKey{or-eq-541-1}x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n=0\tag{1}\]
stehende Funktion \(f(x)\), deren Koeffizienten zunächst beliebige komplexe Zahlen sein dürfen, läßt sich in folgende Gestalt kleiden:
\[\EqKey{or-eq-541-2}f(x)=x^{n-1}\left(x+a_1+\frac{a_2}{x}+\frac{a_3}{x^2}+\cdots+\frac{a_n}{x^{n-1}}\right).\tag{2}\]
Bezeichnet man abkürzend die Summe der absoluten Beträge der Koeffizienten \(a\) durch \(A\), so gilt für \(|x|>1\):
\[\left|a_1+\frac{a_2}{x}+\frac{a_3}{x^2}+\cdots+\frac{a_n}{x^{n-1}}\right|<|a_1|+|a_2|+\cdots+|a_n|=A.\tag{3}\]
Demnach kann, sobald \(|x|>A\) gewählt wird, der Klammerausdruck in \Go{or-eq-541-2}{(2)} rechts nicht verschwinden. Es besteht also der Satz: \emph{Außerhalb des Kreises, den man in der Ebene der komplexen Variablen \(x\) um den Nullpunkt mit dem Radius \(A\) oder, falls \(A<1\) gilt, mit dem Radius \(1\) zeichnet, tritt keine Wurzel der Gleichung \Go{or-eq-541-1}{(1)} auf.}

Im Falle einer reellen Gleichung kann man dem Satze die noch etwas weitergehende Fassung geben: \emph{Sind die Koeffizienten \(a\) reell, so ist für ein reelles \(x\), das \(>A\) und \(>1\) ist, \(f(x)\neq 0\) und positiv; für ein reelles \(x\), das \(<-A\) und \(<-1\) ist, aber gilt \(f(x)\neq 0\) und \(f(x)\) hat das Vorzeichen \((-1)^n\).}

Im Falle einer \emph{reellen} Gleichung kann man nach \Sp{Newton} in folgender Art Schranken für die reellen Wurzeln angeben. Nach dem Taylorschen Satze (\Go{or-f-FR1-28}{S. 28}) gilt für irgend ein reelles \(\alpha\):
\[\EqKey{or-eq-543-4}f(x)=f(\alpha)+f'(\alpha)(x-\alpha)+f''(\alpha)\frac{(x-\alpha)^2}{2!}+\cdots+f^{(n)}(\alpha)\frac{(x-\alpha)^n}{n!}.\tag{4}\]
Hat man ein \emph{positives} \(\alpha\) gefunden, für das die Ungleichungen:
\[\EqKey{or-eq-543-5}f(\alpha)>0,\quad f'(\alpha)>0,\quad\cdots,\quad f^{(n)}(\alpha)>0\tag{5}\]
gelten, deren letzte übrigens stets erfüllt ist\Fn{Da auch in die\Sic{49} Ableitungen \(f'(x)\), \(f''(x)\), \(\cdots\) die höchsten Koeffizienten positiv sind, so gibt es Zahlen \(\alpha\) dieser Art.}, so folgt aus \Go{or-eq-543-4}{(4)}, \emph{daß für alle reellen \(x\), die \(>\alpha\) sind, \(f(x)>0\) gilt.} Hat man aber ein \emph{negatives} \(\alpha\) gewonnen, für das die Bedingungen:
\[\EqKey{or-eq-543-6}(-1)^nf(\alpha)>0,\quad(-1)^{n-1}f'(\alpha)>0,\quad\cdots,\quad f^{(n)}(\alpha)>0\tag{6}\] \NFolio{FR1}{195}zutreffen, \emph{so ist für alle reellen \(x\), die \(<\alpha\) sind, \(f(x)\neq 0\) und vom Vorzeichen \((-1)^n\).} Man hat also in den beiden Werten \(\alpha\) eine untere und eine obere Schranke für die reellen Wurzeln unserer Gleichung \Go{or-eq-541-1}{(1)} gewonnen.

Nach \Sp{Laguerre}\Fn{Vgl. dessen Abhandlungen in den „Nouvelles annales de math.“, Reihe 2, Bd. 19 (1880) oder im „Journal de math.“, Reihe 3, Bd. 9 (1883). Man vgl. auch die in Bd. 1 der „Oeuvres de Laguerre“ (Paris 1898) gesammelten Abhandlungen zur Theorie der numerischen Gleichungen.} kann man auch die oft benutzten Funktionen:
\[\begin{aligned} &f_0(x)=1,\quad f_1(x)=x+a_1,\quad f_2(x)=x^2+a_1x+a_2,\quad\cdots,\\ &f_{n-1}(x)=x^{n-1}+a_1x^{n-2}+a_2x^{n-3}+\cdots+a_{n-1} \end{aligned}\]
für diese Auffindung von Schranken verwenden. Die Gleichung \Go{or-eq-36-5}{(5)}, \Go{or-f-FR1-8}{S. 8}, liefert nämlich:
\[\EqKey{or-eq-544-7}f(x)=(x-\alpha)\left(x^{n-1}f_0(\alpha)+x^{n-2}f_1(\alpha)+\cdots+f_{n-1}(\alpha)\right)+f(\alpha).\tag{7}\]
Wie aus \Go{or-eq-543-4}{(4)} ergibt sich aus \Go{or-eq-544-7}{(7)} der folgende Satz: \emph{Eine obere Schranke für die reellen Wurzeln von \Go{or-eq-541-1}{(1)} ist jede positive Zahl \(\alpha\), für die:}
\[\EqKey{or-eq-544-8}f_0(\alpha)>0,\quad f_1(\alpha)>0,\quad f_2(\alpha)>0,\quad\cdots,\quad f_{n-1}(\alpha)>0,\quad f(\alpha)>0\tag{8}\]
\emph{gilt, eine untere Schranke ist jede negative Zahl \(\alpha\), für die die Bedingungen:}
\[\EqKey{or-eq-544-9}\left\{\begin{aligned} &f_0(\alpha)>0,\quad -f_1(\alpha)>0,\quad f_2(\alpha)>0,\quad\cdots,\\ &\quad(-1)^{n-1}f_{n-1}(\alpha)>0,\quad(-1)^nf(\alpha)>0 \end{aligned}\right.\tag{9}\]
\emph{zutreffen.}

Mit der Laguerreschen Regel läßt sich besser arbeiten, da die Funktionen \(f_{\nu}(x)\) einfachere Koeffizienten haben als die Ableitungen \(f^{(\nu)}(x)\). Demgegenüber verdient bemerkt zu werden, daß die Newtonsche Regel mindestens immer ebenso enge Schranken zu liefern imstande ist, wie die Laguerresche Regel. Wie man nämlich nach einer kurzen Rechnung feststellt, gilt die Gleichung:
\[\frac{1}{\nu!}f^{(\nu)}(\alpha)=\binom{n-1}{\nu-1}\alpha^{n-\nu}f_0(\alpha)+\binom{n-2}{\nu-1}\alpha^{n-\nu-1}f_1(\alpha)+\cdots+f_{n-\nu}(\alpha).\]
Es sind also die Newtonschen Bedingungen \Go{or-eq-543-5}{(5)} und \Go{or-eq-543-6}{(6)} Folgen der Laguerreschen Bedingungen \Go{or-eq-544-8}{(8)} bzw. \Go{or-eq-544-9}{(9)}. Das Umgekehrte aber können wir nicht behaupten, da sich für \(f_{\nu}(\alpha)\) ein Aggregat mit alternierenden Zeichen in den Ableitungen ergibt.

\Head{\SecKey{2.1-s4}\HeadMark{2.1-h546}{§ 4. Sätze von Budan und Cartesius}§ 4. Sätze von Budan und Cartesius.}
Schon seit langem sind mehrere Sätze bekannt, die die Anzahl der Wurzeln einer reellen Gleichung in einem vorgeschriebenen Intervall der reellen \(x\)-Achse betreffen. Zur Aufstellung eines ersten Satzes bilden wir für die linke Seite:
\[f(x)=a_0x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n\tag{1}\]
unserer reellen Gleichung \(n^{\text{ten}}\) Grades die Reihe der Ableitungen:
\[\EqKey{or-eq-547-2}f(x)=f^{(0)}(x),\quad f'(x),\quad f''(x),\quad\cdots,\quad f^{(n)}(x)=n!a_0\tag{2}\] \NFolio{FR1}{196}und nehmen übrigens \(a_0\) als positiv an. Es seien nun \(\alpha\) und \(\beta\) zwei reelle Werte, von denen \(\alpha\) der kleinere sei. Das durch die beiden Werte \(\alpha\) und \(\beta\) eingegrenzte Intervall der reellen \(x\)-Achse werde durch das Symbol \((\alpha,\beta)\) bezeichnet. Weder \(\alpha\) noch \(\beta\) sei selbst eine Wurzel der Gleichung \(f(x)=0\). Auch sei angenommen, daß keine der Ableitungen \Go{or-eq-547-2}{(2)} in \(\alpha\) oder \(\beta\) verschwindet\Fn{Sollte diese Forderung zunächst nicht zutreffen, so kann man ihr durch eine kleine Abänderung von \(\alpha\) bzw. \(\beta\) genügen. Die Abänderung ist indes so klein zu wählen, daß das abgeänderte Intervall gegenüber dem ursprünglichen keine Wurzel von \(f(x)\) gewinnt oder verliert.}.

Wir bilden nun für irgend einen Punkt \(\gamma\) des Intervalls die Werte:
\[\EqKey{or-eq-548-3}f(\gamma),\ f'(\gamma),\ f''(\gamma),\ \cdots,\ f^{(n-1)}(\gamma),\ f^{(n)}(\gamma)=n!a_0,\tag{3}\]
deren letzter positiv ist. Sind die beiden Glieder \(f^{(k)}(\gamma)\) und \(f^{(k+1)}(\gamma)\) dieser Reihe von \(0\) verschieden, so sagen wir, es liege zwischen ihnen \emph{Zeichenfolge} oder \emph{Zeichenwechsel} vor, je nachdem diese beiden Werte gleiches oder entgegengesetztes Vorzeichen haben. Die Anzahl der Zeichenfolgen in der Reihe \Go{or-eq-548-3}{(3)} werde durch \(F(\gamma)\) bezeichnet, die der Zeichenwechsel durch \(W(\gamma)\). Verschwindet keine der Zahlen \Go{or-eq-548-3}{(3)}, so ist natürlich:
\[F(\gamma)+W(\gamma)=n.\tag{4}\]

Durchläuft \(x\) das Intervall von \(\alpha\) bis \(\beta\), so kann eine Änderung in den eben besprochenen Verhältnissen nur dann eintreten, wenn ein oder mehrere Glieder der Reihe \Go{or-eq-547-2}{(2)} durch \(0\) hindurchgehen. Dies findet nur in endlich vielen Punkten des Intervalls statt. Ist \(\gamma\) eine dieser Stellen, so können wir eine positive Zahl \(\delta\) so klein wählen, daß dem Intervall \((\gamma-\delta,\gamma+\delta)\), die Grenzen mitgerechnet, kein zweiter Nullpunkt einer der Funktionen \Go{or-eq-547-2}{(2)} angehört.

Es möge nun insbesondere \(f^{(k)}(\gamma)=0\) zutreffen, während im Falle \(k>0\) noch \(f^{(k-1)}(\gamma)\neq 0\) sei. Hat \(f^{(k)}(x)\) die \(\lambda\)-fache Wurzel \(\gamma\), so gelten die Gleichungen:
\[\begin{gathered} f^{(k)}(x)=(x-\gamma)^{\lambda}g(x),\quad f^{(k+1)}(x)=(x-\gamma)^{\lambda-1}\left(\lambda g(x)+(x-\gamma)g'(x)\right),\cdots,\\ f^{(k+\nu)}(x)=(x-\gamma)^{\lambda-\nu}\left(\lambda(\lambda-1)\cdots(\lambda-\nu+1)g(x)+(x-\gamma)h_{\nu}(x)\right),\quad\cdots,\\ f^{(k+\lambda)}(x)=\lambda!g(x)+(x-\gamma)h_{\lambda}(x), \end{gathered}\]
wo der Wert \(g(\lambda\Sic{50})\) von \(0\) verschieden ist und das Vorzeichen \(\varepsilon\) habe. Für \(x=\gamma-\delta\) haben wir dann bei der Reihe \Go{or-eq-547-2}{(2)} folgende Vorzeichenreihe:
\[\cdots,\ \operatorname{sgn}f^{(k-1)}(\gamma),\ (-1)^{\lambda}\varepsilon,\ -(-1)^{\lambda}\varepsilon,\ (-1)^{\lambda}\varepsilon,\ \cdots,\ -\varepsilon,\ \operatorname{sgn}f^{(k+\lambda)}(\gamma)=\varepsilon,\ \cdots,\]
sowie für \(x=\gamma+\delta\):
\[\cdots,\ \operatorname{sgn}f^{(k-1)}(\gamma),\quad\varepsilon,\ \varepsilon,\ \varepsilon,\ \cdots,\ \varepsilon,\quad\operatorname{sgn}f^{(k+\lambda)}(\gamma)=\varepsilon,\ \cdots\]
mit dem Zusatze, daß im Falle \(k=0\) die Reihen erst mit den zweiten wirklich angegebenen Gliedern beginnen. Sehen wir zunächst von dem ersten Gliederpaare in diesen beiden Reihen ab, so liegen, soweit übrigens die Reihen ausführlich aufgeschrieben sind, in der ersten Reihe \(\lambda\) Zeichenwechsel \NFolio{FR1}{197}vor, in der zweiten Reihe kein Zeichenwechsel. Das erste Gliederpaar betreffend wird aber beim Übergang von der ersten Reihe zur zweiten nur im Falle eines ungeraden \(\lambda\) ein Zeichenwechsel gewonnen oder einer verloren, während bei geradem \(\lambda\) eine Änderung nicht eintritt. Hat \(f(x)\) den im Intervall gelegenen Wert \(\gamma\) als \(\lambda\)-fache Wurzel, so gehen dieserhalb, falls \(x\) als wachsende Variable die Stelle \(\gamma\) durchschreitet, \(\lambda\) Zeichenwechsel verloren. Ist \(f(\gamma)\neq 0\), verschwindet aber für \(x=\gamma\) mindestens ein inneres Glied der Reihe \Go{or-eq-547-2}{(2)}, so geht eine gerade Anzahl von Zeichenwechseln verloren, die Anzahl \(0\) mit einbegriffen.

Man stelle nun insbesondere die Anzahlen \(W(\alpha)\) und \(W(\beta)\) der Zeichenwechsel in der Reihe \Go{or-eq-547-2}{(2)} für \(x=\alpha\) und \(x=\beta\) fest und lasse \(x\) das ganze Intervall von \(\alpha\) bis \(\beta\) durchlaufen. Dann ergibt sich der folgende von \Sp{Budan} aufgestellte und von \Sp{Fourier}\Fn{Die Arbeit \Sp{Budans} „Nouvelle méthode pour la résolution des équations numériques“ ist 1803 der Pariser Akademie vorgelegt. Das 1831 erschienene Buch \Sp{Fouriers} „Analyse des équations déterminées“ ist in deutscher Übersetzung von \Sp{Loewy} in Ostwalds „Klassikern der exakten Wissenschaften“ herausgegeben.} erweiterte Satz: \emph{Die Anzahl der im Intervall \((\alpha,\beta)\) gelegenen Wurzeln der reellen Gleichung \(f(x)=0\), jede Wurzel in der richtigen Vielfachheit gezählt, ist höchstens gleich der Differenz \([W(\alpha)-W(\beta)]\) der Anzahlen \(W(\alpha)\) und \(W(\beta)\) oder um eine „gerade“ Zahl kleiner.}

Setzt man insbesondere \(\alpha=0\) und wählt \(\beta\) als positive Zahl so groß, daß \(W(\beta)=0\) wird, so gilt nach \Go{or-f-FR1-194}{S. 194} für alle \(x\), die \(\geqq\beta\) sind, \(f(x)\neq 0\). Abgesehen von positiven numerischen Faktoren, die für die Vorzeichen ohne Bedeutung sind, nehmen aber die Funktionen \Go{or-eq-547-2}{(2)} für \(x=0\) die Werte \(a_n\), \(a_{n-1}\), \(\cdots\), \(a_1\), \(a_0\) an. Es ergibt sich demnach als Spezialfall des vorigen Satzes der nach \Sp{Cartesius} oder auch nach \Sp{Harriot}\Fn{Der im Jahre 1631 eine Arbeit „Artis analyticae praxis ad aequationes algebraicas resolvendas“ erscheinen ließ.} benannte Satz: \emph{Die Anzahl der positiven Wurzeln einer reellen Gleichung \(n^{\text{ten}}\) Grades mit \(a_n\neq 0\) ist höchstens gleich der Anzahl der Zeichenwechsel in der Reihe der Koeffizienten:}
\[\EqKey{or-eq-552-5}a_0,\ a_1,\ a_2,\ \cdots,\ a_n\tag{5}\]
\emph{oder um eine gerade Anzahl kleiner.} Es ist hierbei nur noch hinzuzusetzen, \emph{daß man bei Abzählung der Zeichenwechsel über etwa verschwindende unter den Koeffizienten \(a_1\), \(a_2\), \(\cdots\), \(a_{n-1}\) einfach hinwegzusehen hat.} Man kann nämlich stets eine positive Zahl \(\delta\) so klein wählen, daß alle \((n+1)\) Funktionen \Go{or-eq-547-2}{(2)} für die \(x\) des Intervalls \(0<x\leqq\delta\) von \(0\) verschieden sind und das Vorzeichen des jeweils niedersten Gliedes haben. Dann liegen jedenfalls alle positiven Wurzeln unserer Gleichung oberhalb \(\delta\), so daß man an die Stelle der Reihe \Go{or-eq-552-5}{(5)} auch die folgende Reihe treten lassen kann:
\[\EqKey{or-eq-552-6}f^{(n)}(\delta),\ f^{(n-1)}(\delta),\ \cdots,\ f'(\delta),\ f(\delta).\tag{6}\]
Sollten aber in der Reihe \Go{or-eq-552-5}{(5)} die Zahlen \(a_i\), \(a_{i+1}\), \(\cdots\), \(a_{i+\nu-1}\) gleich \(0\) sein, während \(a_{i-1}\neq 0\), \(a_{i+\nu}\neq 0\) gilt, so lehrt die Wiederholung der zum Beweise des Budanschen Satzes vollzogenen Überlegung, daß in der Reihe \Go{or-eq-552-6}{(6)} \NFolio{FR1}{198}die den Gliedern \(a_{i-1}\), \(a_i\), \(a_{i+1}\), \(\cdots\), \(a_{i+\nu-1}\) entsprechenden Glieder alle dasselbe Vorzeichen, und zwar das von \(a_{i-1}\) haben. Da auch im übrigen die Vorzeichen entsprechender Glieder der Reihen \Go{or-eq-552-5}{(5)} und \Go{or-eq-552-6}{(6)} gleich sind, so ist die Behauptung richtig.

Da die Wurzeln der Gleichung:
\[a_0x^{n}-a_1x^{n-1}+a_2x^{n-2}-a_3x^{n-3}+\cdots+(-1)^{n}a_n=0\]
durch Zeichenwechsel aus den Wurzeln der Gleichung \(f(x)=0\) entstehen, so ergibt sich als einfache Folge des letzten Satzes noch der folgende weitere Satz: \emph{Die Anzahl negativer Wurzeln einer reellen Gleichung \(n^{\text{ten}}\) Grades \(f(x)=0\) mit den Koeffizienten \(a_0\), \(a_1\), \(a_2\), \(\cdots\), \(a_n\), deren letzter \(a_n\neq 0\) ist, ist höchstens gleich der Anzahl der Zeichenwechsel in der Reihe:}
\[\EqKey{or-eq-553-7}a_0,\ -a_1,\ a_2,\ -a_3,\ \cdots,\ (-1)^{n}a_n\tag{7}\]
\emph{oder um eine gerade Anzahl kleiner, wobei über etwa verschwindende Glieder der Reihe \Go{or-eq-553-7}{(7)} hinwegzusehen ist.}

\Head{\SecKey{2.1-s5}\HeadMark{2.1-h554}{§ 5. Satz von Newton und Sylvester}§ 5. Satz von Newton und Sylvester.}
An die letzten Entwicklungen schließt sich ein von \Sp{Newton} in der „Arithmetica universalis“ aufgestellter, aber erst von \Sp{Sylvester}\Fn{Vgl. dessen Mitteilung in Bd. 31 der Serie IV des „Philosophical magazine“, S. 214 (1866).} bewiesener und verallgemeinerter Satz, bei dem man mit zwei Funktionenreihen zu arbeiten hat, deren erste im wesentlichen diejenige des Budanschen Satzes ist. Wir ändern nur insofern ein wenig die Schreibweise, als wir an Stelle der Ableitungen \(f^{(k)}(x)\) der Funktion \(f(x)\) die Funktionen:
\[\EqKey{or-eq-555-1}\varphi_k(x)=\frac{(n-k)!}{n!}f^{(k)}(x),\quad k=0,\ 1,\ 2,\ \cdots,\ n\FnM{or2}\tag{1}\]\FnT{or2}{Das Symbol \(0!\) bedeutet die Einheit \(1\).}
treten lassen, die von jenen um positive Faktoren abweichen und also allemal in den Vorzeichen mit ihnen übereinstimmen. Aus \Go{or-eq-555-1}{(1)} ergibt sich:
\[\EqKey{or-eq-555-2}\varphi_k'(x)=(n-k)\varphi_{k+1}(x)\tag{2}\]
als eine übrigens auch im Falle \(k=n\) gültige Regel. Die zweite Reihe ganzer Funktionen erklären wir durch:
\[\EqKey{or-eq-555-3}\begin{gathered}\psi_0(x)=1,\ \psi_k(x)=\left(\varphi_k(x)\right)^{2}-\varphi_{k+1}(x)\varphi_{k-1}(x),\ \psi_n(x)=\left(\varphi_n(x)\right)^{2},\\ k=1,\ 2,\ \cdots,\ n-1,\end{gathered}\tag{3}\]
so daß insbesondere \(\psi_0(x)\) und \(\psi_n(x)\) konstant und positiv sind. Durch Differentiation und Benutzung der Gleichung \Go{or-eq-555-2}{(2)} und der zweiten Gleichung \Go{or-eq-555-3}{(3)} beweist man leicht:
\[\EqKey{or-eq-555-4}\begin{gathered}\varphi_k(x)\psi_k'(x)=(n-k-1)\left(\varphi_{k+1}(x)\psi_k(x)+\varphi_{k-1}(x)\psi_{k+1}(x)\right),\\ k=1,\ 2,\ \cdots,\ n-1.\end{gathered}\tag{4}\]

\NFolio{FR1}{199}Wir nehmen das Intervall \((\alpha,\beta)\) so gewählt an, daß weder für \(x=\alpha\) noch für \(x=\beta\) eine der Funktionen \(\varphi_k(x)\), \(\psi_k(x)\) verschwindet. Ferner sei die reelle Funktion \(f(x)\) nötigenfalls durch Befreiung von einem gemeinsamen Faktor, den sie mit \(f'(x)\) hat, so hergerichtet, daß sie keine mehrfache Wurzeln hat. Außerdem nehmen wir zur Erleichterung der Betrachtung an, daß keine der Gleichungen \(\varphi_k(x)=0\) im Intervall \((\alpha,\beta)\) eine mehrfache Wurzel habe. Da die Diskriminanten dieser Gleichungen nicht identisch verschwinden, so können wir dieser Annahme nach einem Satze von \Go{or-f-FR1-96}{S. 96} nötigenfalls durch Abänderungen der Koeffizienten \(a_0\), \(a_1\), \(\cdots\), \(a_n\) entsprechen. Wegen der Stetigkeit der Wurzeln (\Go{or-f-FR1-93}{S. 93}) können wir diese Änderungen der Koeffizienten so klein wählen, daß die im Intervall \((\alpha,\beta)\) gelegenen reellen Wurzeln von \(f(x)=0\), die ja alle einfach sind\Fn{Nur wenn \(f(x)=0\) im Intervall eine reelle Doppelwurzel hätte, wäre bei noch so kleinen Änderungen der Koeffizienten die Auflösung einer solchen reellen Doppelwurzel in zwei konjugiert komplexe Wurzeln denkbar.}, diesem Intervall erhalten bleiben, und daß keine weitere Wurzeln hinzukommen. Wir haben auf diese Weise den Vorteil erzielt, daß in keinem Punkte \(\gamma\) des Intervalls zwei aufeinanderfolgende Funktionen \(\varphi_k(x)\) und \(\varphi_{k+1}(x)\) zugleich verschwinden können, da ja sonst zufolge \Go{or-eq-555-2}{(2)} der Wert \(\gamma\) eine mindestens zweifache Wurzel von \(\varphi_k(x)=0\) wäre.

Dem aufzustellenden Satze liegt nun die Doppelreihe:
\[\EqKey{or-eq-557-5}\left\{\begin{array}{lllll}\varphi_0(x), & \varphi_1(x), & \varphi_2(x), & \cdots, & \varphi_n(x)\\ \psi_0(x), & \psi_1(x), & \psi_2(x), & \cdots, & \psi_n(x)\end{array}\right.\tag{5}\]
zugrunde. Verschwindet in einem Punkte \(x\) des Intervalls keine Funktion der beiden in \Go{or-eq-557-5}{(5)} übereinanderstehenden Paare:
\[\EqKey{or-eq-557-6}\left\{\begin{array}{ll}\varphi_k(x), & \varphi_{k+1}(x)\\ \psi_k(x), & \psi_{k+1}(x),\end{array}\right.\tag{6}\]
so unterscheiden wir betreffs der Vorzeichen dieser Funktionswerte vier Fälle. Gilt erstlich:
\[\operatorname{sgn}\left(\varphi_k(x)\right)=\operatorname{sgn}\left(\varphi_{k+1}(x)\right),\quad \operatorname{sgn}\left(\psi_k(x)\right)=\operatorname{sgn}\left(\psi_{k+1}(x)\right),\]
so sagen wir, es liege bei den beiden Gliederpaaren \Go{or-eq-557-6}{(6)} der Doppelreihe \Go{or-eq-557-5}{(5)} \emph{„Folge-Folge“} vor, insofern in beiden Zeilen \Go{or-eq-557-6}{(6)} Zeichenfolge stattfindet. Die drei anderen Fälle sind \emph{„Folge-Wechsel“}, \emph{„Wechsel-Folge“} und \emph{„Wechsel-Wechsel“}. Wir wollen diese vier Fälle kurz durch die Symbole \emph{F-F}, \emph{F-W}, \emph{W-F} und \emph{W-W} bezeichnen.

Durchläuft \(x\) als wachsende Variable das Intervall \((\alpha,\beta)\), so kann eine Änderung in den Vorzeichen der Funktionen \Go{or-eq-557-5}{(5)} nur an solchen Stellen \(\gamma\) eintreten, wo eine oder mehrere Funktionen \Go{or-eq-557-5}{(5)} durch \(0\) hindurchgehen. Wir wollen dabei unsere Aufmerksamkeit auf die \emph{W-F} und \emph{F-F} richten und die Änderungen der Anzahlen der \emph{W-F} und \emph{F-F} in der Reihe \Go{or-eq-557-5}{(5)} dadurch feststellen, daß wir die Funktionen für \(x\Sic{51}-\delta\) und \(x\Sic{52}+\delta\) bei ausreichend klein gewähltem positiven \(\delta\) in bezug auf ihr Vorzeichen untersuchen.

\NFolio{FR1}{200}Gilt nun zunächst \(\varphi_k(\gamma)=0\) mit \(n>k>0\), so haben wir \(\varphi_{k\pm 1}(\gamma)\neq 0\) und setzen:
\[\operatorname{sgn}\varphi_{k+1}(\gamma)=\varepsilon,\quad \operatorname{sgn}\varphi_{k-1}(\gamma)=\varepsilon'.\]
Aus \Go{or-eq-555-3}{(3)} folgt:
\[\operatorname{sgn}\psi_{k-1}(\gamma)=+,\quad \operatorname{sgn}\psi_k(\gamma)=-\varepsilon\varepsilon',\quad \operatorname{sgn}\psi_{k+1}(\gamma)=+.\]
Aus \Go{or-eq-555-2}{(2)} folgt \(\operatorname{sgn}\varphi_k'(\gamma)=\varepsilon\), so daß \(\varphi_k(x)\) als wachsende oder abnehmende Funktion durch \(0\) hindurchgeht, je nachdem \(\varepsilon=+\) oder \(=-\) ist. Wir stellen diese Angaben tabellarisch zusammen:
\[\begin{array}{r|ccc} & k-1, & k, & k+1\\ \hline \varphi(\gamma-\delta) & \varepsilon', & -\varepsilon, & \varepsilon\\ \varphi(\gamma+\delta) & \varepsilon', & +\varepsilon, & \varepsilon\\ \hline \psi(\gamma) & +, & -\varepsilon\varepsilon', & +\end{array}\]
Man hat zu unterscheiden, ob \(\varepsilon'=\varepsilon\) oder \(=-\varepsilon\) ist. In beiden Fällen findet man, \emph{daß beim Durchgang durch \(\gamma\) weder ein W-F gewonnen oder verloren wird noch ein F-F.} Für \(k=0\) aber haben wir folgende Vorzeichen:
\[\begin{array}{r|cc} & 0, & 1\\ \hline \varphi(\gamma-\delta) & -\varepsilon, & \varepsilon\\ \varphi(\gamma+\delta) & +\varepsilon, & \varepsilon\\ \hline \psi(\gamma) & +, & +\end{array}\]
Hier geht also ein \emph{W-F} in ein \emph{F-F} über: \emph{Durchschreitet \(x\) eine Wurzel \(\gamma\) der Gleichung \(f(x)=0\), so verliert die Doppelreihe \Go{or-eq-557-5}{(5)} ein W-F und gewinnt ein F-F.}

Es mögen zweitens in der zweiten Reihe \Go{or-eq-557-5}{(5)} für \(x=\gamma\) irgendwelche \(\lambda\) aufeinanderfolgende Funktionen \(\psi(x)\) verschwinden:
\[\EqKey{or-eq-560-7}\begin{gathered}\psi_{k-1}(\gamma)\neq 0,\quad \psi_k(\gamma)=0,\quad \psi_{k+1}(\gamma)=0,\quad \cdots,\\ \psi_{k+\lambda-1}(\gamma)=0,\quad \psi_{k+\lambda}(\gamma)\neq 0,\end{gathered}\tag{7}\]
wo \(k\geqq 1\) und \(k+\lambda\leqq n-1\) zutreffen muß [vgl. \Go{or-eq-555-3}{(3)}\Fn{Die Funktion \(\psi_{n-1}(x)\) ist konstant gleich \(\frac{1}{n^{2}(n-1)}((n-1)a_1^{2}-2na_0a_2)\) und gelte als von \(0\) verschieden.}]. Für \(x=\gamma\) kann keine der Funktionen \(\varphi_{k-1}\), \(\varphi_k\), \(\cdots\), \(\varphi_{k+\lambda}\) verschwinden. Es gilt nämlich zufolge \Go{or-eq-560-7}{(7)} z. B. \(\left(\varphi_k(\gamma)\right)^{2}=\varphi_{k-1}(\gamma)\varphi_{k+1}(\gamma)\); wäre also etwa \(\varphi_k(\gamma)=0\), so müßte auch noch eine der Größen \(\varphi_{k-1}(\gamma)\), \(\varphi_{k+1}(\gamma)\) verschwinden. Es verschwinden aber in keinem Punkte des Intervalls zwei aufeinanderfolgende Funktionen \(\varphi\). Aus den Gleichungen \Go{or-eq-560-7}{(7)} zieht man weiter die Folgerung, daß bis zum Index \(k+\lambda\) hin alle Werte \(\varphi_{k-1}(\gamma)\), \(\varphi_{k+1}(\gamma)\), \(\varphi_{k+3}(\gamma)\), \(\cdots\) das gleiche Vorzeichen haben und ebenso alle Werte \(\varphi_k(\gamma)\), \(\varphi_{k+2}(\gamma)\), \(\varphi_{k+4}(\gamma)\), \(\cdots\). Aus \Go{or-eq-555-4}{(4)} aber folgt:
\[\EqKey{or-eq-560-8}\begin{aligned}\varphi_{k+\nu}(x)\psi_{k+\nu}'(x)=(n-k-\nu-1)&\left(\varphi_{k+\nu+1}(x)\psi_{k+\nu}(x)\right.\\ &\left.+\varphi_{k+\nu-1}(x)\psi_{k+\nu+1}(x)\right).\end{aligned}\tag{8}\] \NFolio{FR1}{201}Enthält \(\psi_{k+\nu}(x)\) den Faktor \((x-\gamma)\) im ganzen \(\mu\)-fach, so enthält ihn \(\psi_{k+\nu}'(x)\) noch \((\mu-1)\)-fach, und also enthält \(\psi_{k+\nu+1}(x)\) wegen \(\varphi_{k+\nu}(\gamma)\neq 0\), \(\varphi_{k+\nu-1}(\gamma)\neq 0\) den Faktor \((x-\gamma)\) gleichfalls \((\mu-1)\)-fach. Zugleich ergibt sich aus \Go{or-eq-560-8}{(8)}, wenn wir:
\[\operatorname{sgn}\varphi_k(\gamma)=\varepsilon,\quad \operatorname{sgn}\varphi_{k-1}(\gamma)=\varepsilon'\tag{9}\]
setzen, daß in der nächsten Umgebung von \(\gamma\):
\[\EqKey{or-eq-560-10}\operatorname{sgn}\psi_{k+\nu+1}(x)=\varepsilon\varepsilon'\cdot\operatorname{sgn}\psi_{k+\nu}'(x)\tag{10}\]
gilt. Da übrigens \(\psi_{k+\lambda}(x)\) den Faktor \((x-\gamma)\) nicht mehr enthält, so hat \(\psi_{k+\lambda-1}(x)\) diesen Teiler einfach, \(\psi_{k+\lambda-2}(x)\) aber zweifach usw., endlich \(\psi_k(x)\) notwendig \(\lambda\)-fach. Zur Abkürzung setzen wir nun:
\[\operatorname{sgn}\psi_{k+\lambda}(\gamma)=\eta,\quad \operatorname{sgn}\psi_{k-1}(\gamma)=\eta'\tag{11}\]
und können dann zunächst \(\operatorname{sgn}\psi(\gamma+\delta)\) für die bei \(x=\gamma\) verschwindenden \(\psi\) leicht bestimmen. Zufolge \Go{or-eq-560-10}{(10)} ist nämlich das Vorzeichen der Ableitung \(\psi_{k+\nu}'(\gamma+\delta)\):
\[\varepsilon\varepsilon'\cdot\operatorname{sgn}\psi_{k+\nu+1}(\gamma+\delta).\]
Das Vorzeichen von \(\psi_{k+\nu}(\gamma+\delta)\) aber ist, da \(\psi_{k+\nu}(\gamma)=0\) ist, gleich dem der Ableitung \(\psi_{k+\nu}'(\gamma+\delta)\). Demnach gilt:
\[\operatorname{sgn}\psi_{k+\nu}(\gamma+\delta)=\varepsilon\varepsilon'\operatorname{sgn}\psi_{k+\nu+1}(\gamma+\delta).\]
Endlich aber stimmen die Vorzeichen von \(\psi(\gamma-\delta)\) und \(\psi(\gamma+\delta)\) überein oder sie sind entgegengesetzt, je nachdem \(\psi(x)\) den Teiler \((x-\gamma)\) in geradem oder ungeradem Grade enthält.

Wollen wir alle diese Angaben wieder in einer Tabelle zusammenfassen, so ist es zweckmäßig, zu unterscheiden, ob \(\lambda\) gerade oder ungerade ist. Für \emph{gerades \(\lambda\)} haben wir die Vorzeichentabelle:
\[\begin{array}{r|ccccccc} & k-1, & k, & k+1, & \cdots, & k+\lambda-2, & k+\lambda-1, & k+\lambda\\ \hline \varphi(\gamma) & \varepsilon', & \varepsilon, & \varepsilon', & \cdots, & \varepsilon, & \varepsilon', & \varepsilon\\ \hline \psi(\gamma-\delta) & \eta', & \eta, & -\varepsilon\varepsilon'\eta, & \cdots, & \eta, & -\varepsilon\varepsilon'\eta, & \eta\\ \psi(\gamma+\delta) & \eta', & \eta, & \varepsilon\varepsilon'\eta, & \cdots, & \eta, & \varepsilon\varepsilon'\eta, & \eta\end{array}\]
für \emph{ungerades \(\lambda\)} reiht sich die Tabelle an:
\[\begin{array}{r|ccccccc} & k-1, & k, & k+1, & \cdots, & k+\lambda-2, & k+\lambda-1, & k+\lambda\\ \hline \varphi(\gamma) & \varepsilon', & \varepsilon, & \varepsilon', & \cdots, & \varepsilon', & \varepsilon, & \varepsilon'\\ \hline \psi(\gamma-\delta) & \eta', & -\varepsilon\varepsilon'\eta, & \eta, & \cdots, & \eta, & -\varepsilon\varepsilon'\eta, & \eta\\ \psi(\gamma+\delta) & \eta', & \varepsilon\varepsilon'\eta, & \eta, & \cdots, & \eta, & \varepsilon\varepsilon'\eta, & \eta\end{array}\]
Ist nun erstlich \(\varepsilon'=\varepsilon\), so treten hier überhaupt keine \emph{W-F} auf. Man gewinnt aber, wenn \(x\) wachsend \(\gamma\) durchschreitet, bei geradem \(\lambda\) im ganzen \(\lambda\) \emph{F-F}, bei ungeradem \(\lambda\) aber \((\lambda+1)\) oder \((\lambda-1)\) \emph{F-F}, je nachdem \(\eta'=\eta\) oder \(\eta'=-\eta\) ist. Ist hingegen \(\varepsilon'=-\varepsilon\), so treten keine \NFolio{FR1}{202}\emph{F-F} auf. Man verliert aber, falls \(x\) wachsend \(\gamma\) durchschreitet, bei geradem \(\lambda\) im ganzen \(\lambda\) \emph{W-F}, bei ungeradem \(\lambda\) aber \((\lambda+1)\) oder \((\lambda-1)\) \emph{W-F}, je nachdem \(\eta'=\eta\) oder \(\eta'=-\eta\) ist. Das erste und letzte Glied der zweiten Zeile \Go{or-eq-557-5}{(5)} ist immer von \(0\) verschieden. Wir finden also das Ergebnis: \emph{Durchschreitet \(x\) wachsend eine Stelle des Intervalls, an der eine oder mehrere Funktionen \(\psi(x)\) verschwinden, so nimmt die Anzahl der F-F in der Reihe \Go{or-eq-557-5}{(5)} um eine gerade Anzahl zu und die Anzahl der W-F um eine gerade Anzahl ab, wobei die Zahl \(0\) in beiden Fällen zuzulassen ist.}

Unter Zusammenfassung der drei Einzelergebnisse gelangen wir zu dem aufzustellenden Satze. Wir wollen dabei an einer Stelle \(x\), an der keine der Funktionen \Go{or-eq-557-5}{(5)} verschwindet, die Anzahl der Wechselfolgen in der Reihe \Go{or-eq-557-5}{(5)} durch \(W\text{-}F(x)\) bezeichnen und die Anzahl der Folge-Folgen durch \(F\text{-}F(x)\). Das Ergebnis stellt sich dann in Gestalt des Doppelsatzes dar: \emph{Die Anzahl der Wurzeln der Gleichung \(f(x)=0\) im Intervall \((\alpha,\beta)\) ist höchstens gleich der Anzahl \(\left(W\text{-}F(\alpha)-W\text{-}F(\beta)\right)\) der beim Durchlaufen des Intervalls verlorenen Wechsel-Folgen, oder sie ist um eine gerade Anzahl kleiner. Die Anzahl der Wurzeln von \(f(x)=0\) im Intervall \((\alpha,\beta)\) ist höchstens gleich der Anzahl \(\left(F\text{-}F(\beta)-F\text{-}F(\alpha)\right)\) der beim Durchlaufen des Intervalls gewonnenen Folge-Folgen, oder sie ist um eine gerade Anzahl kleiner.}

Ein paar Folgerungen mögen noch für den Fall gezogen werden, daß ein Endpunkt des Intervalls \((\alpha,\beta)\) der Nullpunkt \(x=0\) ist. Dann gilt:
\[\begin{aligned}&\varphi_k(0)=\frac{(n-k)!}{n!}f^{(k)}(0)=\frac{k!\,(n-k)!}{n!}a_{n-k},\quad \psi_0(0)=1,\quad \psi_n(0)=a_0^{2},\\ &\psi_k(0)=\frac{(k-1)!\,k!\,(n-k-1)!\,(n-k)!}{n!\,n!}\left(k(n-k)a_{n-k}^{2}\right.\\ &\qquad\left.-(k+1)(n-k+1)a_{n-k-1}a_{n-k+1}\right),\end{aligned}\]
wo in der letzten Gleichung \(k=1,\penalty300 2,\penalty300 \cdots,\penalty300 n-1\) zu nehmen ist. Von positiven Faktoren können wir bei Zeichendiskussionen absehen. Wir ersetzen demnach die erste Zeile \Go{or-eq-557-5}{(5)} für \(x=0\) durch \(a_n\), \(a_{n-1}\), \(\cdots\), \(a_0\)\Fn{Der Voraussetzung entsprechend gelten alle \(a\) als von \(0\) verschieden.} und die zweite Zeile durch \(A_n\), \(A_{n-1}\), \(\cdots\), \(A_0\), wo diese Zahlen die folgende Bedeutung haben:
\[\begin{gathered}A_n=1,\quad A_0=1,\\ A_{n-k}=k(n-k)a_{n-k}^{2}-(k+1)(n-k+1)a_{n-k-1}a_{n-k+1}\end{gathered}\]
und kehren übrigens beide Zeilen um:
\[\EqKey{or-eq-563-12}\left\{\begin{array}{lllll}a_0, & a_1, & a_2, & \cdots, & a_n,\\ A_0, & A_1, & A_2, & \cdots, & A_n\FnM{or3}.\end{array}\right.\tag{12}\]\par\nobreak \FnT{or3}{Da keiner der Ausdrücke \(A\) in den \(a\) identisch verschwindet, so kann man nötigenfalls durch kleine Abänderungen der \(a\) der Voraussetzung genügen, daß alle \(A\) von \(0\) verschieden sind.}

Man nehme nun erstlich \(\alpha=0\) und wähle \(\beta\) so groß, daß in der ersten Zeile \Go{or-eq-557-5}{(5)} für \(x=\beta\) nur noch Zeichenfolgen vorliegen. Dann liegen alle etwaigen positiven Wurzeln von \(f(x)\) im Intervall \((\alpha,\beta)\). Der erste \NFolio{FR1}{203}Teil des Doppelsatzes aber liefert die Folgerung: \emph{Die Anzahl der positiven Wurzeln von \(f(x)\) ist höchstens gleich der Anzahl der Wechsel-Folgen in der Doppelreihe \Go{or-eq-563-12}{(12)}, oder sie ist um eine gerade Anzahl kleiner.} In der Tat sind ja diese Wechsel-Folgen an der oberen Grenze \(\beta\) des Intervalls alle verloren gegangen.

Wählt man andererseits \(\beta=0\) und nimmt \(\alpha\) als negative Zahl absolut so groß, daß in der ersten Reihe \Go{or-eq-557-5}{(5)} für \(x=\alpha\) nur Zeichenwechsel vorliegen, so liegen alle etwaigen negativen Wurzeln von \(f(x)\) im Intervall \((\alpha,\beta)\). Der zweite Teil des Doppelsatzes gestattet nun die Folgerung: \emph{Die Anzahl der negativen Wurzeln von \(f(x)\) ist höchstens gleich der Anzahl der Folge-Folgen in der Doppelreihe \Go{or-eq-563-12}{(12)}, oder sie ist um eine gerade Anzahl kleiner.} Jetzt werden nämlich alle \emph{F-F} bei Durchlaufung des Intervalls gewonnen.

Für die Doppelreihe \Go{or-eq-563-12}{(12)} ist die Summe der beiden Anzahlen \emph{W-F} und \emph{F-F} gleich der Anzahl der Zeichenfolgen in der zweiten Zeile \Go{or-eq-563-12}{(12)}. Also besteht der weitere Satz: \emph{Die Anzahl aller reellen Wurzeln von \(f(x)\) ist höchstens gleich der Anzahl der Zeichenfolgen in der zweiten Zeile \Go{or-eq-563-12}{(12)}, oder sie ist um eine gerade Anzahl kleiner.}

Da keine der Zahlen \(A\) verschwindet, so ist die Summe der Anzahlen der Zeichenwechsel und der Zeichenfolgen in der zweiten Zeile \Go{or-eq-563-12}{(12)} gleich \(n\). Dabei ist die Anzahl der Zeichenwechsel, da \(A_0>0\) und \(A_n>0\) gilt, stets eine gerade Zahl. Man kann demnach dem letzten Satze auch die Fassung geben: \emph{Die Anzahl komplexer Wurzeln der Gleichung \(f(x)=0\) ist mindestens gleich der Anzahl der Zeichenwechsel in der zweiten Zeile \Go{or-eq-563-12}{(12)}.} Im Falle der biquadratischen Gleichung hat man z. B.:
\[A_1=3a_1^{2}-8a_0a_2,\quad A_2=4a_2^{2}-9a_1a_3,\quad A_3=3a_3^{2}-8a_2a_4.\]
Endgültig kann man hier nur aussagen, daß alle vier Wurzeln komplex sind, wenn \(A_1<0\), \(A_2>0\), \(A_3<0\) gilt.

\Head{\SecKey{2.1-s6}\HeadMark{2.1-h568}{§ 6. Satz von Rolle}§ 6. Satz von Rolle.}
Von dem französischen Mathematiker \Sp{Rolle}\Fn{In seinem „Traité d'algèbre“ (Paris 1690).} ist ein Satz aufgestellt, der sich auf das Verschwinden der Ableitung \(f'(x)\) einer reellen Funktion \(f(x)\) bezieht. Die Funktion \(f(x)\) habe eine \(\lambda\)-fache reelle Wurzel \(\alpha\) und eine \(\mu\)-fache reelle Wurzel \(\beta\). Es sei \(\alpha<\beta\), und es mögen zwischen \(\alpha\) und \(\beta\) keine weitere Wurzeln der Funktion liegen. Setzen wir:
\[\EqKey{or-eq-569-1}f(x)=(x-\alpha)^{\lambda}(x-\beta)^{\mu}\cdot f_1(x),\tag{1}\]
so ist \(f_1(x)\) im Intervall \((\alpha,\beta)\), unter Einschluß der Grenzen, überall von \(0\) verschieden und also von einerlei Vorzeichen. Aus \Go{or-eq-569-1}{(1)} folgt leicht:
\[\frac{(x-\alpha)(x-\beta)f'(x)}{f(x)}=\lambda(x-\beta)+\mu(x-\alpha)+(x-\alpha)(x-\beta)\frac{f_1'(x)}{f_1(x)}.\tag{2}\] \NFolio{FR1}{204}Die rechts stehende rationale Funktion und also auch die links stehende hat für \(x=\alpha\) einen negativen Wert \(\lambda(\alpha-\beta)\) und für \(x=\beta\) einen positiven \(\mu(\beta-\alpha)\). Im Innern des Intervalls wird sie nicht \(\infty\) und muß also daselbst eine ungerade Anzahl von Nullpunkten haben. Da \((x-\alpha)\), \((x-\beta)\) und \(f(x)\) im Innern des Intervalls nirgends verschwinden und daselbst überall von einerlei Vorzeichen sind, so gewinnen wir den nach \Sp{Rolle} benannten Satz: \emph{Im Innern des von zwei aufeinanderfolgenden Wurzeln \(\alpha\) und \(\beta\) der Gleichung \(f(x)=0\) eingegrenzten Intervalls \((\alpha,\beta)\) findet sich eine ungerade Anzahl von Wurzeln der Gleichung \(f'(x)=0\), wo \(f'(x)\) die Ableitung von \(f(x)\) ist; es findet sich also daselbst stets mindestens eine Wurzel von \(f'(x)\).}

Es folgt hieraus umgekehrt, \emph{daß zwischen zwei aufeinanderfolgenden Wurzeln \(\alpha'\), \(\beta'\) von \(f'(x)\) höchstens eine einfache Wurzel von \(f(x)\) auftreten kann.} Würden sich im Intervall \((\alpha',\beta')\) nämlich zwei Wurzeln von \(f(x)\) finden, so läge zwischen ihnen und also im Intervall \((\alpha',\beta')\) mindestens noch eine Wurzel von \(f'(x)\), so daß \(\alpha'\) und \(\beta'\) nicht aufeinanderfolgende Wurzeln von \(f'(x)\) wären. Würde aber eine mindestens zweifache Wurzel von \(f(x)\) in \((\alpha',\beta')\) vorkommen, so wäre diese selbst nach \Go{or-f-FR1-85}{S. 85} ff. noch Wurzel von \(f'(x)\).

Die Gleichung \(f(x)=0\) habe nun im ganzen \(m\) verschiedene reelle Wurzeln \(\alpha\), \(\beta\), \(\cdots\), und zwar sei \(\alpha\) eine \(\lambda\)-fache Wurzel, \(\beta\) eine \(\mu\)-fache usw. Nach \Go{or-f-FR1-85}{S. 85} ff. ist dann \(\alpha\) eine \((\lambda-1)\)-fache Wurzel von \(f'(x)=0\), \(\beta\) eine \((\mu-1)\)-fache usw. An den Stellen \(\alpha\), \(\beta\), \(\cdots\) liegen also insgesamt \((\lambda+\mu+\cdots-m)\) Wurzeln von \(f'(x)\). In dem einzelnen der \((m-1)\) Intervalle, die durch je zwei aufeinanderfolgende Wurzeln \(\alpha\), \(\beta\), \(\cdots\) eingegrenzt werden, findet sich je eine ungerade Anzahl von Wurzeln der Gleichung \(f'(x)=0\), also insgesamt \((m-1+2l)\) Wurzeln, wo \(l\) eine nicht-negative ganze Zahl ist. Oberhalb der größten Wurzel von \(f(x)\) findet sich keine oder eine gerade Anzahl von Wurzeln der Ableitung \(f'(x)\). Ist nämlich \(a_0>0\), so ist \(f(x)\) für alle \(x\), die größer als die größte Wurzel von \(f(x)\) sind, positiv, so daß unmittelbar rechts von der größten Wurzel \(f(x)\) mit \(x\) wächst und also \(f'(x)>0\) ist. Andererseits ist \(f'(x)\) für hinreichend große \(x\) stets positiv, woraus dann die Behauptung hervorgeht. Da eine entsprechende Betrachtung für die links von der kleinsten Wurzel von \(f(x)\) liegenden Teile der \(x\)-Achse gilt, so liegen außerhalb des von der kleinsten und größten Wurzel von \(f(x)\) eingegrenzten Intervalls \(2l'\) Wurzeln von \(f'(x)\), wo auch \(l'\) eine nicht-negative ganze Zahl ist. Insgesamt hat demnach \(f'(x)\):
\[\begin{aligned}(\lambda+\mu+\cdots-m)&+(m-1+2l)+2l'\\ &=(\lambda+\mu+\cdots)-1+2(l+l')\end{aligned}\]
reelle Wurzeln. Da in der ersten Klammer rechts die Gesamtzahl reeller Wurzeln von \(f(x)\) steht, so gilt der Satz: \emph{Die Anzahl reeller Wurzeln von \(f'(x)\) ist um eine Einheit kleiner als die Anzahl reeller Wurzeln von \(f(x)\) oder um eine ungerade Zahl größer.}

Unter diesen beiden Möglichkeiten gilt die erste, falls alle \(n\) Wurzeln von \(f(x)\) reell sind, da \(f'(x)\) überhaupt nur \((n-1)\) Wurzeln hat: \emph{Hat \(f(x)\)} \NFolio{FR1}{205}\emph{nur reelle Wurzeln, so hat auch \(f'(x)\) nur reelle Wurzeln, und dasselbe gilt von \(f''(x)\), \(f'''(x)\), \(\cdots\).} Da in diesem Falle die beiden soeben mit \(l\) und \(l'\) bezeichneten Zahlen gleich \(0\) sind, so gilt unter Beibehaltung der vorhin benutzten Bezeichnung der Satz: \emph{Die Ableitung \(f'(x)\) hat außer den etwa mit \(f(x)\) gemeinsamen Wurzeln \(\alpha\), \(\beta\), \(\cdots\), die für \(f'(x)\) \((\lambda-1)\)-fach, \((\mu-1)\)-fach usw. sind, noch \((m-1)\) einfache Wurzeln, die sich auf die \((m-1)\) durch die \(\alpha\), \(\beta\), \(\cdots\) abgeteilten Intervalle verteilen.} Durch wiederholte Anwendung dieses Satzes gelangt man noch zu folgendem Satze: \emph{Hat immer im Falle von nur reellen Wurzeln der Gleichung \(f(x)=0\) die Funktion \(f^{(k)}(x)\) den Wert \(\gamma\) als \(\nu\)-fache Wurzel, so ist, falls \(\nu>1\) ist, \(\gamma\) eine \((\nu+k)\)-fache Wurzel von \(f(x)\).}

\Head{\SecKey{2.1-s7}\HeadMark{2.1-h573}{§ 7. Invariante Gestalt des Rolleschen Satzes}§ 7. Invariante Gestalt des Rolleschen Satzes.}
Die eben entwickelten Sätze kann man in eine invariante und damit allgemeinere Gestalt kleiden, die später wichtig wird\Fn{Man vgl. hierzu \Sp{Laguerre}, „Théorèmes généraux sur les équations algébriques“. Nouvelles annales de mathématiques, Reihe II, Bd. 19 (1880).}. Zur Einführung homogener Schreibweise ersetzen wir das Argument \(x\) unserer Funktion \(f(x)\) durch den Quotienten \(x:y\) zweier „homogener Variablen“ \(x\), \(y\), die endlich bleiben sollen und nicht zugleich verschwinden dürfen. Die mit \(y^{n}\) multiplizierte Funktion \(f(x)\) bezeichnen wir als Form \(n^{\text{ten}}\) Grades durch \(f(x,y)\).

In \Go{or-eq-381-6}{(6)}, \Go{or-f-FR1-130}{S. 130}, haben wir eine Kovariante \(K(x,\penalty300 y\,|\,\xi,\penalty300 \eta)\) der Form \(f(x,y)\) in zwei kogredienten Variablenpaaren \(x\), \(y\) und \(\xi\), \(\eta\) angesetzt, die wir unter Vorbehalt eines noch zuzusetzenden konstanten Faktors als \emph{die \(k^{\text{te}}\) Polare der Form \(f(x,y)\)} bezeichneten. Genauer setzen wir jetzt:
\[K(x,y\,|\,\xi,\eta)=\binom{n}{k}P_k(x,y\,|\,\xi,\eta)\tag{1}\]
und verstehen endgültig unter \(P_k\) die \(k^{\text{te}}\) Polare von \(f(x,y)\), die demnach die Gestalt hat:
\[P_k(x,y\,|\,\xi,\eta)=\frac{(n-k)!}{n!}\sum_{\nu=0}^{k}\binom{k}{\nu}\xi^{k-\nu}\eta^{\nu}\frac{\partial^{k}f(x,y)}{\partial x^{k-\nu}\partial y^{\nu}}.\tag{2}\]
Der Eulersche Satz \Go{or-eq-135-3}{(3)}, \Go{or-f-FR1-41}{S. 41}, von den homogenen Funktionen liefert dann:
\[P_k(x,y\,|\,x,y)=f(x,y).\tag{3}\]
Daneben notieren wir noch die aus \Go{or-eq-136-9}{(9)}, \Go{or-f-FR1-42}{S. 42}, folgende Beziehung:
\[\EqKey{or-eq-575-4}P_k(\xi,\eta\,|\,x,y)=P_{n-k}(x,y\,|\,\xi,\eta).\tag{4}\]
An die Stelle der Wurzeln \(x\) der Funktion \(f(x)\) treten jetzt Wurzeln \(x:y\) der Form \(f(x,y)\), die wir nach wie vor im Falle, daß sie reell sind, durch die Punkte einer Geraden (der \(x\)-Achse) deuten. Ebenso verfahren wir mit den Wurzeln \(x:y\), die die einzelne Polare, gebildet für irgend ein spezielles Wertsystem \(\xi\), \(\eta\), haben mag. Übrigens kann man die Rückkehr zur nicht-homogenen Schreibweise einfach dadurch vollziehen, daß man \(y=1\) in die Formeln einträgt.

\NFolio{FR1}{206}Die Polare \(P_k(x,\penalty300 y\,|\,\xi,\penalty300 \eta)\) ist nun nach \Go{or-eq-381-5}{(5)}, \Go{or-f-FR1-130}{S. 130}, eine \emph{Kovariante} der Form \(f(x,y)\). Da wir hier nur mit reellen Formen zu tun haben, so sollen nur Substitutionen mit \emph{reellen} Koeffizienten:
\[\EqKey{or-eq-576-5}x=\alpha x'+\beta y',\quad y=\gamma x'+\delta y'\quad s=\alpha\delta-\beta\gamma\neq 0\tag{5}\]
einer nicht verschwindenden Determinante \(s\) auf die \(x\), \(y\) und entsprechend auf die \(\xi\), \(\eta\) ausgeübt werden. Die nicht-homogene Variable \(x\) erfährt dabei die lineare gebrochene Substitution:
\[\EqKey{or-eq-576-6}x=\frac{\alpha x'+\beta}{\gamma x'+\delta}\text{ oder umgekehrt }x'=\frac{\delta x-\beta}{-\gamma x+\alpha},\tag{6}\]
durch die die reelle \(x\)-Achse eindeutig und stetig in sich transformiert wird. Man hat sich dabei die \(x\)-Achse als im Unendlichen geschlossen vorzustellen, so daß diese Achse nur einen einzigen Punkt \(\infty\) besitzt. Der Punkt \(x=\frac{\alpha}{\gamma}\) wird dann in den Punkt \(x'=\infty\) transformiert, während der Punkt \(x=\infty\) in \(x'=-\frac{\delta}{\gamma}\) übergeht. Beschreibt \(x\) als wachsende Variable alle reellen Werte, so beschreibt auch \(x'\) alle reellen Werte, und zwar als wachsende oder abnehmende Variable, je nachdem die Substitutionsdeterminante positiv oder negativ ist. Es ist nämlich:
\[\frac{dx'}{dx}=\frac{s}{(\gamma x-\alpha)^{2}}.\tag{7}\]

Die Nullpunkte der Form \(f(x,y)\) und der Polaren \(P_k\), betrachtet als Formen der \(x\), \(y\), gehen zufolge des kovarianten Verhaltens der \(P_k\) bei Ausübung einer Substitution \Go{or-eq-576-6}{(6)} in diejenigen der transformierten Formen über. Insbesondere gilt dies von den reellen Nullpunkten, deren gegenseitige Lagenbeziehungen überdies, wenn wir etwa nur mit Substitutionen positiver Determinanten \(s\) arbeiten, auf der im Unendlichen geschlossen gedachten \(x\)-Achse unverändert erhalten bleiben.

Hierauf gründet sich die Möglichkeit, die Sätze des vorigen Paragraphen durch Umkleidung in invariante Gestalt zugleich zu verallgemeinern. Wir nehmen zunächst an, daß der „Punkt“ \(\xi:\eta\) nicht gerade ein Nullpunkt der Form \(f(x,y)\) sei. Wir setzen dann \(\alpha=\xi\), \(\gamma=\eta\) und können, da \(\xi\) und \(\eta\) nicht zugleich verschwinden, zwei weitere Zahlen \(\beta\), \(\delta\) angeben, die \(s=\alpha\delta-\beta\gamma>0\) liefern. Durch diese Substitution geht \(f(x,y)\) in die Form:
\[f(\xi x'+\beta y',\ \eta x'+\delta y')=\varphi(x',y')=a_0'x'^{n}+\cdots\tag{8}\]
über, deren höchster Koeffizient:
\[a_0'=f(\xi,\eta)\]
von \(0\) verschieden ist. Wir berechnen ferner aus \Go{or-eq-576-5}{(5)} für \(\xi'\), \(\eta'\) die Werte \(\xi'=1\), \(\eta'=0\), so daß zufolge \Go{or-eq-381-5}{(5)}, \Go{or-f-FR1-130}{S. 130}, die transformierte \(k^{\text{te}}\) Polare die Gestalt annimmt:
\[P_k(\xi x'+\beta y',\ \eta x'+\delta y'\,|\,\xi,\eta)=\frac{(n-k)!}{n!}\frac{\partial^{k}\varphi(x',y')}{\partial x'^{k}}.\tag{9}\] \NFolio{FR1}{207}Setzt man zur Wiedereinführung nicht-homogener Schreibweise \(y'=1\), so tritt an die Stelle der Form \(\varphi(x',y')\) die Funktion \(n^{\text{ten}}\) Grades
\[\varphi(x')=a_0'x'^{n}+\cdots\]
und an die Stelle der Polare \(P_k\), abgesehen von einem konstanten Faktor, die \(k^{\text{te}}\) Ableitung \(\varphi^{(k)}(x')\) der Funktion \(\varphi(x')\).

Für die Wurzeln der reellen Funktion \(n^{\text{ten}}\) Grades und diejenigen ihrer Ableitungen ziehen wir nun die Sätze des vorigen Paragraphen heran. Mittels der zweiten Substitution \Go{or-eq-576-6}{(6)} gehen wir dann zur ursprünglichen Form \(f(x,y)\) und ihren an die Stelle der Ableitungen \(\varphi^{(k)}(x')\) tretenden Polaren \(P_k(x,\penalty300 y\,|\,\xi,\penalty300 \eta)\) zurück, wobei sich alle jene Sätze auf die Wurzeln \(x:y\) dieser Formen übertragen. Es gilt dabei, woran erinnert sein möge, einstweilen die Annahme, daß \(f(\xi,\eta)\neq 0\) sei, und wir haben an der Auffassung festzuhalten, daß die \(x\)-Achse im Punkte \(x=\infty\) geschlossen sei. Dieser Auffassung entsprechend haben wir jetzt die \(x\)-Achse durch die \(m\) verschiedenen Wurzeln der Form \(f(x,y)\) in \(m\) Intervalle zerlegt zu denken, von denen eines den Punkt \(\infty\) im Innern enthält. Bei der Übertragung der Sätze haben wir noch zu beachten, daß dem Wertsystem \(\xi'=1\), \(\eta'=0\) und also dem Punkte \(\infty\) der \(x'\)-Achse der Punkt \(\xi:\eta\) der ursprünglichen \(x\)-Achse entspricht.

Es soll nun insbesondere der Fall betrachtet werden, \emph{daß alle Wurzeln von \(f(x)\) reell sind.} Es möge sich um \(m\) verschiedene Wurzeln \(\alpha\), \(\beta\), \(\cdots\) der Vielfachheiten \(\lambda\), \(\mu\), \(\cdots\) handeln. Den Fall \(m=1\) schließen wir als elementar aus\Fn{Dann ist \(f\) die \(n^{\text{te}}\) Potenz einer linearen Form, und man kann nötigenfalls nach Ausführung einer Substitution \(f=a_0x^{n}\) setzen. Hier ergibt sich einfach \(P_k=a_0x^{n-k}\xi^{k}\), woraus übrigens, was man beachten wolle, im Falle \(f(\xi,\eta)=0\), d. h. für \(\xi=0\) das identische Verschwinden aller Polaren folgt.}. Dann gilt der Satz, \emph{daß unter der hier gültigen Annahme \(f(\xi,\eta)\neq 0\) auch alle \((n-k)\) Wurzeln von \(P_k(x,y)\) reell sind; dabei kommt eine \(\nu\)-fache Wurzel von \(f\), solange \(k<\nu\) ist, auch noch unter den Wurzeln von \(P_k\) vor, und zwar \((\nu-k)\)-fach.} Für \(k=1\) gilt der besondere Satz: \emph{Die verschiedenen Wurzeln \(\alpha\), \(\beta\), \(\cdots\) von \(f(x,y)\) kehren als \((\lambda-1)\)-fache, \((\mu-1)\)-fache usw. Wurzeln von \(P_1(x,y)\) wieder\Fn{Für \(\lambda=1\) ist also \(\alpha\) nicht mehr Wurzel von \(P_1(x,y)\).}; darüber hinaus hat \(P_1(x,y)\) in jedem der \(m\) durch \(\alpha\), \(\beta\), \(\cdots\) abgeteilten Intervalle der \(x\)-Achse, abgesehen von dem Intervalle, dem der Punkt \(\xi:\eta\) angehört, eine einfache Wurzel.} Ein entsprechender Satz besteht zwischen den \((n-k)\) Wurzeln von \(P_k(x,y)\) und den \((n-k-1)\) Wurzeln von \(P_{k+1}(x,y)\).

Es ist nun festzustellen, was eintritt, wenn \(\xi:\eta\) in einen etwa \(\nu\)-fachen Nullpunkt \(\gamma\) von \(f\) hineinrückt. Man hat dann einerseits zu beachten, daß jede noch so kleine Änderung von \(\xi:\eta\) zu den Angaben der voraufgehenden Sätze zurückführt. Andererseits aber ist der Fall \(\xi:\eta=\gamma\) leicht einer direkten Betrachtung zugänglich. Wegen des invarianten Charakters unserer Rechnungen dürfen wir \(\gamma=0\) nehmen und also \(f(x,y)\) in der Gestalt:
\[\EqKey{or-eq-581-10}f(x,y)=a_0x^{n}+a_1x^{n-1}y+\cdots+a_{n-\nu}x^{\nu}y^{n-\nu},\quad a_{n-\nu}\neq 0\tag{10}\] \NFolio{FR1}{208}gegeben voraussetzen. Setzen wir im vorliegenden Falle \(\xi=0\) zur Kürzung der Formeln \(\eta=1\), so ergibt sich für die \(k^{\text{te}}\) Polare:
\[P_k(x,y)=\frac{(n-k)!}{n!}\frac{\partial^{k}f(x,y)}{\partial y^{k}}.\tag{11}\]

Hieraus folgt mit Rücksicht auf die besondere Gestalt \Go{or-eq-581-10}{(10)} der Form \(f(x,y)\), \emph{daß alle Polaren \(P_k(x,y)\) mit \(k>n-\nu\) identisch verschwinden.} Für \(k\leqq n-\nu\) aber folgt:
\[\EqKey{or-eq-582-12}\begin{gathered}\binom{n}{k}P_k(x,y)=x^{\nu}(a_kx^{n-\nu-k}+\binom{k+1}{1}a_{k+1}x^{n-\nu-k-1}y+\\ \cdots+\binom{n-\nu}{n-\nu-k}a_{n-\nu}y^{n-\nu-k}),\end{gathered}\tag{12}\]
so daß \(x=0\) eine \(\nu\)-fache Wurzel von \(P_k\) ist. Die von \(0\) verschiedenen Wurzeln von \(f(x,y)\) machen wir in der Art zugänglich, daß wir \(x=1\) setzen und die reziproken Werte der gesuchten Wurzeln als Wurzeln \(y\) der Funktion \((n-\nu)^{\text{ten}}\) Grades \(f(1,y)\) bestimmen, deren \(k^{\text{te}}\) Ableitung von dem in \Go{or-eq-582-12}{(12)} rechts in der Klammer stehenden, für \(x=1\) genommenen Aggregate geliefert wird. Auf diese Funktion, die wieder nur reelle Wurzeln hat, können wir nun die Sätze des vorigen Paragraphen anwenden. Der Rückgang zu einer beliebigen Lage \(\gamma=\xi:\eta\) der Wurzel von \(f(x,y)\) führt zu folgendem Ergebnis: \emph{Rückt der Punkt \(\xi:\eta\) in eine \(\nu\)-fache Wurzel \(\gamma\) von \(f(x,y)\), so verschwinden alle Polaren \(P_k(x,y)\) mit \(k>n-\nu\) identisch. Für \(k\leqq n-\nu\) hat \(P_k(x,y)\) die Wurzel \(\gamma\) von \(f\) gleichfalls zur \(\nu\)-fachen Wurzel, während die übrigen für \(k<n-\nu\) noch eintretenden Wurzeln sämtlich reell und, soweit sie nicht zu den Wurzeln von \(f(x,y)\) gehören, einfach sind\Fn{Die Wurzel \(x=\infty\) (dem Werte \(y=0\) entsprechend) ist hierbei mit endlichen Wurzeln natürlich gleichberechtigt.}; gehört eine Wurzel der Polare \(P_k(x,y)\) aber auch \(\mu\)-fach zu den Wurzeln von \(f(x,y)\), so ist sie \((\mu-k)\)-fache Wurzel von \(P_k(x,y)\).}

Da \(\nu<n\) sein sollte, so verschwindet \(P_1(x,y)\) nicht identisch. Ist \(m\) wieder die Anzahl verschiedener Wurzeln von \(f(x,y)\), die die im Unendlichen geschossene\Sic{53} \(x\)-Achse in \(m\) Intervalle zerlegen, so gilt insbesondere für \(k=1\) der Satz: \emph{Denkt man den Punkt \(\xi:\eta\) auf der \(x\)-Achse veränderlich, und überschreitet dieser Punkt, aus seinem Intervall kommend, einen Nullpunkt von \(f(x,y)\), so überschreitet zu gleicher Zeit, aus dem Nachbarintervall kommend, die bisher diesem Intervall angehörende einfache Wurzel von \(P_1(x,y)\) den gleichen Nullpunkt von \(f(x,y)\) und wechselt also mit dem Punkte \(\xi:\eta\) das Intervall, während die übrigen einfachen Wurzeln von \(P_1(x,y)\) im Innern ihrer Intervalle verbleiben.}

Es soll noch ein Satz über die Hessesche Determinante \(H(x,y)\) der Form \(f(x,y)\) aufgestellt werden, der aus der \((n-2)^{\text{ten}}\) Polare ableitbar ist. Zufolge \Go{or-eq-575-4}{(4)} können wir dieser Polare die Gestalt:
\[P_{n-2}(x,y\,|\,\xi,\eta)=P_2(\xi,\eta\,|\,x,y)\] \NFolio{FR1}{209}geben, wir finden also bei Gebrauch der Abkürzungen:
\[\frac{\partial^{2}f(x,y)}{\partial x^{2}}=f_{11}(x,y),\quad \frac{\partial^{2}f(x,y)}{\partial x\partial y}=f_{12}(x,y),\quad \frac{\partial^{2}f(x,y)}{\partial y^{2}}=f_{22}(x,y)\]
für die fragliche Polare die Gleichung:
\[\EqKey{or-eq-584-13}n(n-1)P_{n-2}(x,y)=x^{2}f_{11}(\xi,\eta)+2xyf_{12}(\xi,\eta)+y^{2}f_{22}(\xi,\eta).\tag{13}\]

Gilt nun zunächst \(f(\xi,\eta)\neq 0\), so hat nach dem vorletzten Satze \(P_{n-2}(x,y)\) zwei reelle Wurzeln, die nicht zusammenfallen können, da sonst \(f(x,y)\) die \(n^{\text{te}}\) Potenz eines linearen Ausdrucks wäre. Also ist die Diskriminante:
\[f_{12}(\xi,\eta)^{2}-f_{11}(\xi,\eta)f_{22}(\xi,\eta)>0,\tag{14}\]
wenn \(f(\xi,\eta)\neq 0\) gilt. Fällt \(\xi:\eta\) mit einer \(\nu\)-fachen Wurzel von \(f(x,y)\) zusammen, so dürfen wir diese Wurzel wieder bei \(x=0\) gelegen annehmen und damit \(f(x,y)\) in der Gestalt \Go{or-eq-581-10}{(10)} gegeben voraussetzen. Für die Diskriminante der quadratischen Form \Go{or-eq-584-13}{(13)} findet sich dann:
\[\EqKey{or-eq-585-15}\begin{gathered}f_{12}^{2}-f_{11}f_{22}=(n-1)\left((n-1)a_1^{2}-2na_0a_2\right)\xi^{2n-4}+\\ \cdots+\nu(n-1)(n-\nu)a_{n-\nu}^{2}\xi^{2\nu-2}\eta^{2n-2\nu-2}.\end{gathered}\tag{15}\]
Da \(a_{n-\nu}\neq 0\) gilt, \(\nu<n\) sein sollte und der Fall \(n=1\) außer Betracht bleiben darf, so fällt das letzte Glied in \Go{or-eq-585-15}{(15)} rechter Hand nicht fort. Es ist also \(\xi=0\) eine \((2\nu-2)\)-fache Wurzel der Diskriminante der quadratischen Form \Go{or-eq-584-13}{(13)}. Kehren wir das Vorzeichen der Diskriminante um und schreiben \(x\), \(y\) an Stelle von \(\xi\), \(\eta\), so gelangen wir zur Hesseschen Form:
\[\EqKey{or-eq-585-16}H(x,y)=\frac{\partial^{2}f(x,y)}{\partial x^{2}}\frac{\partial^{2}f(x,y)}{\partial y^{2}}-\left(\frac{\partial^{2}f(x,y)}{\partial x\partial y}\right)^{2}\tag{16}\]
der gegebenen Form \(f(x,y)\). Es gilt hiernach der Satz: \emph{Hat \(f(x,y)\) nur reelle Wurzeln, nämlich die \(\lambda\)-fache Wurzel \(\alpha\), die \(\mu\)-fache Wurzel \(\beta\) usw., so hat die Hessesche Form \(H(x,y)\) die Wurzel \(\alpha\) als \((2\lambda-2)\)-fache, \(\beta\) als \((2\mu-2)\)-fache usw. und ist übrigens für alle reellen \(x:y\) negativ.}

Ist wie bisher \(m\) die Anzahl verschiedener Wurzeln von \(f(x,y)\), so ist die Gesamtzahl reeller Wurzeln von \(H(x,y)\):
\[2(\lambda+\mu+\cdots)-2m=2n-2m.\]
Da der Grad von \(H(x,y)\) gleich \((2n-4)\) ist, so hat die Hessesche Form \((m-2)\) Paare komplexer Lösungen. Insbesondere ergibt sich: \emph{Hat \(f(x,y)\) nur reelle und einfache Wurzeln, so hat die Hessesche Form \(H(x,y)\) nur komplexe Wurzeln und ist für reelle \(x:y\) beständig negativ.}

\selectlanguage{german}\frenchspacing
\UnitStart{2.2}{PART TWO, CHAPTER 2}{2.2. Satz von Sturm und verwandte Entwicklungen}
\Source{Braunschweig: Vieweg, 1924, pp.~210--241}
\PaperTitle{\NFolio{FR1}{210}Zweites Kapitel.\NL Satz von Sturm und verwandte Entwicklungen.}
\Head{\SecKey{2.2-s1}\HeadMark{2.2-h587}{§ 1. Satz von Sturm}§ 1. Satz von Sturm.}
Während durch die Sätze des vorigen Kapitels für die Anzahl der Wurzeln einer reellen Gleichung \(f(x)=0\) in einem Intervall \((x_0,x_1)\) nur erst eine Schranke aufgestellt wurde, fand \Sp{Sturm}\Fn{„Mémoire sur la résolution des équations numériques.“ Bulletin de Férussac, Bd. 11 (Paris 1829).} im Jahre 1829 einen Satz, durch den diese Anzahl endgültig angegeben wird. Es möge \(f(x)\) wenigstens im Intervall \((x_0,x_1)\) keine mehrfache Wurzel haben, auch möge \(f(x)\) weder an der unteren Grenze \(x_0\) noch an der oberen \(x_1\) verschwinden. Es sei dann auf irgend einem Wege eine Reihe von \(m\) weiteren im Intervall \((x_0,x_1)\) stetigen Funktionen gewonnen, von denen gleichfalls keine an den Grenzen des Intervalls verschwindet. Wir reihen diese Funktionen an \(f(x)\) an:
\[\EqKey{or-eq-588-1}f(x),\ f_1(x),\ f_2(x),\ \cdots,\ f_m(x)\tag{1}\]
und machen über diese Funktionenkette folgende Voraussetzung: \emph{Hat ein mittleres Glied \(f_k(x)\) der Kette \Go{or-eq-588-1}{(1)} im Intervall \((x_0,x_1)\) den Nullpunkt \(\gamma\), so sollen die beiden benachbarten Glieder \(f_{k-1}(x)\) und \(f_{k+1}(x)\) daselbst von \(0\) verschieden sein und entgegengesetzte Vorzeichen haben:}
\[\EqKey{or-eq-588-2}\operatorname{sgn}f_{k+1}(\gamma)=-\operatorname{sgn}f_{k-1}(\gamma);\tag{2}\]
\emph{in einem Nullpunkte \(\alpha\) von \(f(x)\) selbst, der der Annahme nach im Intervall nur einfach sein sollte, möge:}
\[\EqKey{or-eq-588-3}\operatorname{sgn}f_1(\alpha)=\operatorname{sgn}f'(\alpha)\tag{3}\]
\emph{gelten, d. h. \(f_1(\alpha)\) soll das gleiche Vorzeichen wie der von \(0\) verschiedene Wert \(f'(\alpha)\) haben; endlich soll im ganzen Intervall:}
\[\EqKey{or-eq-588-4}f_m(x)\neq 0\tag{4}\]
\emph{sein, so daß wegen der Stetigkeit \(f_m(x)\) im ganzen Intervall ein und dasselbe Vorzeichen hat.} Eine Funktionenreihe \Go{or-eq-588-1}{(1)}, die durch diese Eigenschaften ausgezeichnet ist, soll eine \emph{„Sturmsche Kette“} heißen.

Es sei jetzt für einen einzelnen Punkt \(x\) des Intervalls keine der Funktionen \Go{or-eq-588-1}{(1)} gleich \(0\). Die Anzahl der Zeichenwechsel in der zugehörigen Wertreihe \Go{or-eq-588-1}{(1)} werde dann wie oben (\Go{or-f-FR1-196}{S. 196}) durch \(W(x)\) bezeichnet. Durchläuft \(x\) als wachsende Variable das Intervall von \(x_0\) bis \(x_1\), so kann wegen der Stetigkeit der Funktionen \Go{or-eq-588-1}{(1)} eine Änderung der Anzahl \(W(x)\) nur an einer solchen Stelle \(x\) eintreten, an der eine oder mehrere Funktionen \Go{or-eq-588-1}{(1)} verschwinden. Geht aber eine mittlere Funktion \(f_k(x)\) an der Stelle \(\gamma\) durch \(0\) \NFolio{FR1}{211}hindurch, so tritt hierdurch keine Änderung von \(W(x)\) ein. Es sind nämlich die Werte \(f_{k-1}(x)\) und \(f_{k+1}(x)\) in der nächsten Umgebung von \(\gamma\) von entgegengesetzten Vorzeichen, so daß die Reihe \(f_{k-1}(x)\), \(f_k(x)\), \(f_{k+1}(x)\) unmittelbar links wie rechts von \(\gamma\) \emph{einen} Zeichenwechsel liefert. Durchläuft \(x\) aber wachsend eine Wurzel \(\alpha\) von \(f(x)\), so tritt die Gleichung \Go{or-eq-588-3}{(3)} in Kraft. Ist dann \(\operatorname{sgn}f'(\alpha)=+\), so geht \(f(x)\) von negativen zu positiven Werten, so daß ein Zeichenwechsel verloren geht; und zu dem gleichen Ergebnis gelangt man für \(\operatorname{sgn}f'(\alpha)=-\). Da endlich \(f_m(x)\) wegen \Go{or-eq-588-4}{(4)} im Intervall nicht verschwindet, so gelangen wir zu dem folgenden nach \Sp{Sturm} benannten Satze: \emph{Die Anzahl der Wurzeln von \(f(x)\) im Intervall \((x_0,x_1)\) ist gleich der Anzahl der beim Durchlaufen des Intervalls von der unteren zur oberen Grenze verlorenen Zeichenwechsel, d. h. die Anzahl ist gleich dem Überschuß \(\left(W(x_0)-W(x_1)\right)\) der Anzahl \(W(x_0)\) der Zeichenwechsel an der unteren Grenze \(x_0\) über die Anzahl \(W(x_1)\) an der oberen Grenze.}

Hat \(f(x)\) nicht nur im Intervall, sondern überhaupt keine mehrfache Wurzeln, verschwinden also \(f(x)\) und \(f'(x)\) nie zugleich, so kann man nach \Sp{Sturm} in folgender Art eine Funktionenreihe \Go{or-eq-588-1}{(1)} bilden. Das in \Go{or-eq-58-1}{(1)}, \Go{or-f-FR1-13}{S. 13}, angegebene Divisionsverfahren zur Aufsuchung des größten gemeinsamen Teilers von \(f(x)\) und \(f'(x)\) geht im vorliegenden Falle nicht auf, führt also zu einem letzten, von \(0\) verschiedenen konstanten Reste. Wir setzen nun \(f'(x)=f_1(x)\) und wollen von den Formeln \Go{or-eq-58-1}{(1)}, \Go{or-f-FR1-13}{S. 13}, nur insofern abweichen, daß wir die Divisionsreste stets mit negativen Zeichen ansetzen:
\[\EqKey{or-eq-590-5}\left\{\begin{aligned}f(x)&=g(x)f_1(x)-f_2(x),\\ f_1(x)&=g_1(x)f_2(x)-f_3(x),\\ \hdotsfor{2}\\ f_{m-2}(x)&=g_{m-2}(x)f_{m-1}(x)-f_m(x).\end{aligned}\right.\tag{5}\]
Übrigens braucht diese Rechnung nur so weit fortgesetzt zu werden, bis ein \(f_m(x)\) gewonnen ist, das im Intervall nicht mehr verschwindet, was spätestens erreicht wird, wenn \(f_m(x)\) konstant ist. \emph{Die so zu gewinnenden Funktionen \(f(x)\), \(f_1(x)\), \(f_2(x)\), \(\cdots\), \(f_m(x)\) bilden eine Sturmsche Kette.} Die Bedingungen \Go{or-eq-588-3}{(3)} und \Go{or-eq-588-4}{(4)} sind hier nämlich ohne weiteres erfüllt. Ist aber für einen Punkt \(\gamma\) des Intervalls \(f_k(\gamma)=0\), so gilt notwendig \(f_{k-1}(\gamma)\neq 0\), \(f_{k+1}(\gamma)\neq 0\), weil sonst zufolge \Go{or-eq-590-5}{(5)} alle Funktionen der Kette für \(x=\gamma\) verschwinden würden, während doch \(f_m(\gamma)\neq 0\) ist. Die \(k^{\text{te}}\) Gleichung \Go{or-eq-590-5}{(5)} liefert dann \(f_{k-1}(\gamma)=-f_{k+1}(\gamma)\), so daß auch der Bedingung \Go{or-eq-588-2}{(2)} genügt wird.

Bemerkenswerte Beispiele Sturmscher Ketten liefern die \emph{Legendreschen Polynome} oder \emph{Kugelfunktionen:}
\[\EqKey{or-eq-591-6}\left\{\begin{aligned}&P_0(x)=1,\ P_1(x)=x,\ P_2(x)=\frac{3}{2}(x^{2}-\frac{1}{3}),\ P_3(x)=\frac{5}{2}(x^{3}-\frac{3}{5}x),\ \cdots,\\ &P_n(x)=\frac{(2n)!}{2^{n}(n!)^{2}}\left(x^{n}-\frac{n(n-1)}{2(2n-1)}x^{n-2}+\frac{n(n-1)(n-2)(n-3)}{2\cdot 4(2n-1)(2n-3)}x^{n-4}\right.\\ &\qquad\left.-\frac{n(n-1)(n-2)(n-3)(n-4)(n-5)}{2\cdot 4.6(2n-1)(2n-3)(2n-5)}x^{n-6}+\cdots\right).\end{aligned}\right.\tag{6}\] \NFolio{FR1}{212}Es ist also \(P_n(x)\) eine ganze Funktion \(n^{\text{ten}}\) Grades, die nur gerade oder ungerade Potenzen von \(x\) enthält, je nachdem \(n\) selbst gerade oder ungerade ist. Übrigens kann man den Ausdruck von \(P_n(x)\) auch noch in folgender Gestalt zusammenziehen:
\[\EqKey{or-eq-591-7}\begin{gathered}P_n(x)=\sum_{\nu}\frac{(-1)^{\nu}}{2^{n}}\frac{(2n-2\nu)!}{\nu!(n-\nu)!(n-2\nu)!}x^{n-2\nu},\\ \nu=0,\ 1,\ 2,\ \cdots,\ \frac{n}{2}\text{ bzw. }\frac{n-1}{2}.\end{gathered}\tag{7}\]
Diese Summe ist also beginnend mit \(\nu=0\) so lange fortzusetzen, als nicht-negative Exponenten \((n-2\nu)\) eintreten.

Zwischen den Funktionen \Go{or-eq-591-6}{(6)} bestehen die Beziehungen:
\[\begin{gathered}P_1(x)-xP_0(x)=0,\\ 2P_2(x)-3xP_1(x)+P_0(x)=0,\\ 3P_3(x)-5xP_2(x)+2P_1(x)=0,\\ \hdotsfor{1}\end{gathered}\]
Es sind dies die niedersten Fälle einer zwischen irgend drei aufeinanderfolgenden Funktionen \(P\) bestehenden Relation:
\[\EqKey{or-eq-592-8}nP_n(x)-(2n-1)xP_{n-1}(x)+(n-1)P_{n-2}(x)=0.\tag{8}\]
Setzt man nämlich abkürzend:
\[P_n(x)=a_{n,0}x^{n}+a_{n,1}x^{n-2}+a_{n,2}x^{n-4}+\cdots,\tag{9}\]
so gilt zufolge \Go{or-eq-591-7}{(7)}:
\[a_{n,\nu}=\frac{(-1)^{\nu}}{2^{n}}\frac{(2n-2\nu)!}{\nu!(n-\nu)!(n-2\nu)!}.\tag{10}\]
Man bestätigt dann ohne Mühe die Beziehung:
\[na_{n,\nu}+(n-1)a_{n-2,\nu-1}=(2n-1)a_{n-1,\nu},\]
woraus die Relation \Go{or-eq-592-8}{(8)} folgt. Auf dieselbe Art beweist man leicht für zwei aufeinanderfolgende Funktionen \(P_n(x)\), \(P_{n-1}(x)\) und die Ableitung \(P_n'(x)\) die Beziehung:
\[\EqKey{or-eq-592-11}(1-x^{2})P_n'(x)+nxP_n(x)-nP_{n-1}(x)=0.\tag{11}\]
Setzt man hier \(x=1\), so folgt \(P_n(1)=P_{n-1}(1)\) und also, da \(P_0(1)=1\) ist, allgemein \(P_n(1)=1\). Da aber \(P_n(x)\) eine gerade oder eine ungerade Funktion ist, je nachdem \(n\) gerade oder ungerade ist, so folgt:
\[\EqKey{or-eq-592-12}P_n(1)=1,\quad P_n(-1)=(-1)^{n}.\tag{12}\]

Es ergibt sich nun aus den vorstehenden Formeln, \emph{daß die Funktionen:}
\[\EqKey{or-eq-593-13}P_m(x),\quad P_{m-1}(x),\quad P_{m-2}(x),\quad \cdots,\quad P_1(x),\quad P_0(x)\tag{13}\]
\emph{bei beliebig gewähltem \(m\) für das Intervall \((-1,+1)\) eine Sturmsche Kette bilden.} Es können nämlich für einen Punkt \(\gamma\) dieses Intervalls zwei aufeinanderfolgende \(P_n(x)\), \(P_{n-1}(x)\) nicht zugleich verschwinden, da sonst \NFolio{FR1}{213}zufolge \Go{or-eq-592-8}{(8)} auch \(P_{n-2}(\gamma)=0\) wäre, also schließlich \(P_0(\gamma)\) gleich \(0\) sein müßte, was nicht der Fall ist. Haben wir aber \(P_{n-1}(\gamma)=0\), so folgt aus \Go{or-eq-592-8}{(8)}:
\[\operatorname{sgn}P_n(\gamma)=-\operatorname{sgn}P_{n-2}(\gamma),\]
so daß die Bedingung \Go{or-eq-588-2}{(2)} allgemein erfüllt ist. Gilt aber für ein \(\alpha\) des Intervalls \((-1,+1)\) die Gleichung \(P_m(\alpha)=0\), so folgt aus \Go{or-eq-592-11}{(11)}:
\[\operatorname{sgn}P_{m-1}(\alpha)=\operatorname{sgn}P_m'(\alpha),\]
so daß die Bedingung \Go{or-eq-588-3}{(3)} erfüllt ist. Man beachte dabei, daß wegen \(P_{m-1}(\alpha)\neq 0\) sicher auch \(P_m'(\alpha)\neq 0\) ist, so daß \(P_m(x)\) im Intervall \((-1,+1)\) jedenfalls nur einfache Wurzeln hat. Die Bedingung \Go{or-eq-588-4}{(4)} ist unmittelbar erfüllt, da an die Stelle der damaligen Funktion \(f_m(x)\) jetzt \(P_0(x)\) tritt.

Nun hat zufolge \Go{or-eq-592-12}{(12)} die Reihe \Go{or-eq-593-13}{(13)} für \(x=-1\) offenbar \(m\) Zeichenwechsel, für \(x=+1\) aber keinen einzigen. Also folgt mit Rücksicht auf den Grad von \(P_m(x)\) aus dem Sturmschen Satze: \emph{Die Funktion \(P_m(x)\) hat nur reelle Wurzeln, die sämtlich einfach sind und sich im Innern des Intervalls \((-1,+1)\) finden.} Es seien \(\alpha\) und \(\beta\) zwei aufeinanderfolgende Wurzeln von \(P_m(x)\) und \(\alpha<\beta\). Ist dann \(P_m(x)\) im Intervall \((\alpha,\beta)\) positiv, so wird, wenn \(x\) wachsend den Wert \(\alpha\) durchschreitet, \(P_m(x)\) von negativen zu positiven Werten gehen, so daß \(\operatorname{sgn}P_m'(\alpha)=\operatorname{sgn}P_{m-1}(\alpha)=+\) ist. Da weiter \(P_m(x)\) bei \(\beta\) abnehmend durch \(0\) hindurchgeht, so gilt \(\operatorname{sgn}P_{m-1}(\beta)=-\). Auch wenn \(P_m(x)\) im Intervall \((\alpha,\beta)\) negativ ist, findet man auf entsprechende Art, daß die beiden Vorzeichen \(\operatorname{sgn}P_{m-1}(\alpha)\) und \(\operatorname{sgn}P_{m-1}(\beta)\) entgegengesetzt sind. Zwischen \(\alpha\) und \(\beta\) liegt also eine ungerade Anzahl von Wurzeln der Funktion \(P_{m-1}(x)\). Da dies für alle \((m-1)\) Intervalle zwischen den Wurzeln von \(P_m(x)\) gilt und \(P_{m-1}(x)\) doch nur \((m-1)\) Wurzeln hat, so folgt der Satz: \emph{Zwischen je zwei aufeinanderfolgenden Wurzeln von \(P_m(x)\) liegt eine und nur eine Wurzel von \(P_{m-1}(x)\), womit die \((m-1)\) Wurzeln dieser Funktion erschöpft sind.}

\Head{\SecKey{2.2-s2}\HeadMark{2.2-h595}{§ 2. Säkulargleichung}§ 2. Säkulargleichung.}
Man verstehe unter \(M_n(x)\) die symmetrische \(n\)-reihige Determinante:
\[\EqKey{or-eq-596-1}M_n(x)=\begin{vmatrix}a_{11}+x, & a_{12}, & \cdots, & a_{1n}\\ a_{21}, & a_{22}+x, & \cdots, & a_{2n}\\ \hdotsfor{4}\\ a_{n1}, & a_{n2}, & \cdots, & a_{nn}+x\end{vmatrix}\tag{1}\]
mit reellen, die Bedingung \(a_{ki}=a_{ik}\) befriedigenden Elementen, wo also die in der einen Diagonale stehenden Glieder sämtlich um den Summanden \(x\) vermehrt sind. Die reelle Gleichung \(n^{\text{ten}}\) Grades mit dem höchsten Koeffizienten \(1\), die durch Nullsetzen der Determinante \Go{or-eq-596-1}{(1)} entsteht, tritt bei verschiedenen Anwendungen, so z. B. in der Theorie der säkularen Störungen der Planeten auf und heißt dieserhalb die \emph{„Säkulargleichung“}.

\NFolio{FR1}{214}Wir bilden die entsprechenden Determinanten für \((n-1)\), \((n-2)\), \(\cdots\), \(2\), \(1\) und fügen noch die mit \(1\) identische Funktion \(M_0(x)\) hinzu. In:
\[\EqKey{or-eq-597-2}M_n(x),\ M_{n-1}(x),\ M_{n-2}(x),\ \cdots,\ M_1(x),\ M_0(x)=1\tag{2}\]
haben wir dann eine „Hauptminorenreihe“ der Determinante \Go{or-eq-596-1}{(1)}. Es soll untersucht werden, unter welchen Umständen wir hier eine Sturmsche Kette vor uns haben. Da die Bedingung \Go{or-eq-588-4}{(4)}, \Go{or-f-FR1-210}{S. 210}, ohne weiteres erfüllt ist, so wenden wir uns sogleich zur Untersuchung der Bedingung \Go{or-eq-588-3}{(3)}, \Go{or-f-FR1-210}{S. 210}. Zu diesem Zwecke knüpfen wir an die Formel \Go{or-eq-222-7}{(7)}, \Go{or-f-FR1-68}{S. 68}, an, bezogen auf die Determinante \(M_n(x)\), und schreiben für die Indizes \(i=k\) und \(l=m\) vor. Indem wir die Komplemente \(A\) nach \Go{or-eq-189-9}{(9)}, \Go{or-f-FR1-56}{S. 56}, als partielle Ableitungen von \(M_n(x)\) in bezug auf die zugehörigen Elemente \(a\) der Determinante schreiben, ergibt sich mit Rücksicht auf die Symmetrie der Determinante \Go{or-eq-596-1}{(1)}
\[\frac{\partial M_n(x)}{\partial a_{kk}}\frac{\partial M_n(x)}{\partial a_{ll}}-\left(\frac{\partial M_n(x)}{\partial a_{kl}}\right)^{2}=M_n(x)\cdot D_{k,l\,|\,k,l}(x).\tag{3}\]
Für eine reelle Wurzel \(\alpha\) von \(M_n(x)\) verschwindet die rechte Seite, so daß die beiden Faktoren im ersten Gliede links für \(x=\alpha\), sofern sie beide von \(0\) verschieden sind, gleiche Vorzeichen haben. Da dies für irgend zwei Indizes gilt, so haben alle \((n-1)\)-reihigen Hauptminoren:
\[\frac{\partial M_n(x)}{\partial a_{11}},\quad \frac{\partial M_n(x)}{\partial a_{22}},\quad \cdots,\quad \frac{\partial M_n(x)}{\partial a_{nn}}=M_{n-1}(x)\]
für \(x=\alpha\), soweit sie nicht verschwinden, gleiche Vorzeichen. Nun ist bei der Bauart der Diagonalglieder in \Go{or-eq-596-1}{(1)} nach einem bekannten Grundsatze der Differentialrechnung die Ableitung \(M_n'(x)\) durch:
\[\EqKey{or-eq-597-4}M_n'(x)=\frac{\partial M_n(x)}{\partial a_{11}}+\frac{\partial M_n(x)}{\partial a_{22}}+\cdots+\frac{\partial M_n(x)}{\partial a_{nn}}\tag{4}\]
gegeben. Wir notieren also den Satz: \emph{Entweder verschwinden für eine reelle Wurzel \(\alpha\) von \(M_n(x)\) zugleich alle \((n-1)\)-reihigen Hauptminoren der Determinante \Go{or-eq-596-1}{(1)} und also insbesondere \(M_{n-1}(x)\) sowie auch \(M_n'(x)\), wo alsdann \(\alpha\) eine mindestens zweifache Wurzel von \(M_n(x)\) ist, oder es gibt mindestens einen nichtverschwindenden \((n-1)\)-reihigen Hauptminor für \(x=\alpha\), als welchen wir nötigenfalls nach Zeilen- und Spaltenumordnung in \Go{or-eq-596-1}{(1)} den Hauptminor \(M_{n-1}(x)\) ansehen dürfen, und dann gilt:}
\[M_n'(\alpha)\neq 0,\quad \operatorname{sgn}M_{n-1}(\alpha)=\operatorname{sgn}M_n'(\alpha),\tag{5}\]
\emph{so daß jetzt \(\alpha\) eine einfache Wurzel von \(M_n(x)\) ist.} Setzen wir demnach voraus, daß \(M_n(x)\) und \(M_{n-1}(x)\) überhaupt für keinen reellen Wert \(x\) zugleich verschwinden, so ist die Bedingung \Go{or-eq-588-3}{(3)}, \Go{or-f-FR1-210}{S. 210}, erfüllt.

Um auch die Bedingung \Go{or-eq-588-2}{(2)}, \Go{or-f-FR1-210}{S. 210}, zu erfüllen, setzen wir voraus, daß überhaupt keine zwei aufeinanderfolgende Funktionen der Reihe \Go{or-eq-597-2}{(2)} eine reelle Wurzel gemein haben. Dann folgt aus der Regel \Go{or-eq-222-7}{(7)}, \Go{or-f-FR1-68}{S. 68}, für irgend drei aufeinanderfolgende Funktionen \Go{or-eq-597-2}{(2)} die Gleichung:
\[\EqKey{or-eq-598-6}A_{k,k}(x)M_k(x)-\left(A_{k,k+1}(x)\right)^{2}=M_{k-1}(x)M_{k+1}(x),\tag{6}\] \NFolio{FR1}{215}sofern wir jene Regel auf die \((k+1)\)-reihige Determinante \(M_{k+1}(x)\) anwenden und unter den \(A\) die Komplemente der Elemente \(a\) dieser Determinante verstehen. Verschwindet nun für einen Wert \(\gamma\) die Funktion \(M_k(x)\), so sind \(M_{k-1}(\gamma)\) und \(M_{k+1}(\gamma)\) von \(0\) verschiedene Zahlen, und es folgt aus \Go{or-eq-598-6}{(6)}:
\[\operatorname{sgn}M_{k+1}(\gamma)=-\operatorname{sgn}M_{k-1}(\gamma).\tag{7}\]

Wir haben damit folgenden Satz gewonnen: \emph{Falls für kein reelles \(x\) zwei aufeinanderfolgende Funktionen \Go{or-eq-597-2}{(2)} zugleich verschwinden, stellt die Reihe \Go{or-eq-597-2}{(2)} für jedes Intervall \((x_0,x_1)\) der reellen Achse eine Sturmsche Kette dar.} Der Sturmsche Satz gibt dann für jedes Intervall, in dessen Endpunkten keine Funktion \Go{or-eq-597-2}{(2)} verschwindet, die Wurzelanzahl der Säkulargleichung im Intervall an. Dabei zeigt der vorletzte Satz, daß diese Wurzeln sämtlich einfach sind. Für ein absolut hinreichend großes \(x\) gilt \(\operatorname{sgn}M_k(x)=\left(\operatorname{sng}\Sic{54}(x)\right)^{k}\). Für ein solches \(x\) haben wir in der Reihe \Go{or-eq-597-2}{(1)}\Sic{55} lauter Zeichenfolgen, wenn \(x\) positiv ist, und lauter Zeichenwechsel, wenn \(x\) negativ ist. Hieraus ergibt sich nach dem Sturmschen Satz: \emph{Wenn für kein reelles \(x\) zwei aufeinanderfolgende Funktionen \Go{or-eq-597-2}{(2)} zugleich verschwinden, so hat die Säkulargleichung nur reelle, und zwar einfache Wurzeln.}

Die Bedingung, an die die Gültigkeit der vorstehenden Sätze geknüpft ist, läßt sich durch folgende Betrachtung hinwegräumen. Für das Auftreten einer gemeinsamen Wurzel von \(M_{k+1}(x)\) und \(M_k(x)\) ist das Verschwinden der Resultante dieser Funktionen charakteristisch. Das Produkt der Resultanten je zweier aufeinanderfolgender Funktionen der Reihe \(M_n(x)\), \(\cdots\), \(M_1(x)\) ist eine rationale ganze Funktion \(R(a_{ik})\) der \(a_{ik}\), deren Nichtverschwinden die fragliche Bedingung gewährleistet. Diese Funktion kann in den \(a_{ik}\) nicht identisch verschwinden, da es für jedes \(n\) Säkulargleichungen gibt, die die in Rede stehende Bedingung unserer Sätze erfüllen. Ein Beispiel gewinnt man, wenn man \(a_{i,i+1}=a_{i+1,i}=1\) und alle übrigen \(a=0\) setzt. Hier gilt nämlich allgemein:
\[M_{k+1}(x)=xM_k(x)-M_{k-1}(x),\quad k=1,\ 2,\ 3,\ \cdots,\]
wie man durch Entwicklung von \(M_{k+1}(x)\) nach den Elementen der letzten Zeile findet. Hätten nun \(M_{k+1}(x)\) und \(M_k(x)\) eine gemeinsame Lösung \(\gamma\), so wäre \(\gamma\) auch Wurzel von \(M_{k-1}(x)\), \(M_{k-2}(x)\), \(\cdots\), \(M_0(x)\), was aber nicht der Fall ist.

Hat man nun eine Säkulargleichung mit \(R(a_{ik})=0\), so kann man nach dem Satze von \Go{or-f-FR1-96}{S. 96} reelle Größen \(\varepsilon_{ik}=\varepsilon_{ki}\), die eine beliebig klein gewählte positive Zahl \(\delta\) nicht übersteigen, so wählen, daß \(R(a_{ik}+\varepsilon_{ik})\neq 0\) wird. Für die abgeänderte Säkulargleichung \(\overline{M}_n(x)=0\) ist dann die Bedingung erfüllt. Dabei können wir \(\delta\) so klein wählen, daß kein Paar komplexer Wurzeln von \(M_n(x)=0\), das etwa auftreten mag, in reelle Wurzeln übergegangen ist\Fn{Vgl. die Sätze von \Go{or-f-FR1-93}{S. 93} ff. über Stetigkeit der Wurzeln einer Gleichung.}. Die Gleichung \(\overline{M}_n(x)=0\) hat also nicht mehr reelle Wurzeln, als \(M_n(x)=0\). Da aber die erste Gleichung nach \NFolio{FR1}{216}dem letzten Satze \(n\) reelle Lösungen hat, so gilt allgemein der Satz: \emph{Die Säkulargleichung hat in keinem Falle komplexe Lösungen.}

Ist nun weiter ein Intervall \((x_0,x_1)\) vorgelegt, in dessen Endpunkten keine der Funktionen \Go{or-eq-597-2}{(2)} verschwindet, so denken wir \(\delta\) so klein gewählt, daß beim Übergang zu \(\overline{M}_n(x)\), \(\overline{M}_{n-1}(x)\), \(\cdots\) alle dem Innern des Intervalls angehörenden Wurzeln der Funktionen \Go{or-eq-597-2}{(2)} und nur diese Wurzeln dem Innern des Intervalls erhalten bleiben. Dann überträgt sich der Sturmsche Satz von den \(\overline{M}_n(x)\), \(\overline{M}_{n-1}(x)\), \(\cdots\) ohne weiteres auf die ursprüngliche Reihe \Go{or-eq-597-2}{(2)}, wobei nur getrennt liegende Wurzeln von \(\overline{M}_n(x)\) bei \(M_n(x)\) zusammenrücken können: \emph{Verschwindet in den Endpunkten des Intervalls \((x_0,x_1)\) keine der Funktionen \Go{or-eq-597-2}{(2)}, und rechnet man mehrfache Wurzeln von \(M_n(x)\) entsprechend ihrer Vielfachheit, so ist die Anzahl der Wurzeln der Säkulargleichung in diesem Intervall gleich dem Überschuß der Anzahl der Zeichenwechsel in der Reihe \Go{or-eq-597-2}{(2)} für \(x_0\) über diese Anzahl für \(x_1\).}

Diese Entwicklungen stehen in naher Beziehung zu den Untersuchungen von \Go{or-f-FR1-159}{S. 159} über die kanonische Gestalt der quadratischen Form:
\[\EqKey{or-eq-603-8}f(x_1,x_2,\cdots,x_n)=\sum_{i,k}a_{ik}x_ix_k,\tag{8}\]
deren Diskriminante die für \(x=0\) genommene Determinante \Go{or-eq-596-1}{(1)} ist. Wir bezeichnen den Rang dieser Determinante mit \(r\) und denken die Zeilen und Spalten in \Go{or-eq-596-1}{(1)} so geordnet, daß wir in:
\[\EqKey{or-eq-603-9}M_n(0),\ M_{n-1}(0),\ \cdots,\ M_r(0)\neq 0,\quad M_{r-1}(0),\ \cdots,\ M_0(0)=1\tag{9}\]
eine gegen früher nur umgekehrt geschriebene Hauptminorenreihe haben, die von \(M_r(0)\) ab die Eigenschaften der damaligen Reihe \Go{or-eq-458-5}{(5)}, \Go{or-f-FR1-159}{S. 159}, hat. Insbesondere werden also, wenn von den letzten \(n\Sic{56}\) Gliedern der Reihe \Go{or-eq-603-9}{(9)} eines verschwindet, die beiden benachbarten Glieder nicht verschwinden und entgegengesetztes Vorzeichen haben. Die Anzahl \(\nu\) der negativen Quadrate in der kanonischen Gestalt der Form \Go{or-eq-603-8}{(8)} ist nach \Go{or-f-FR1-163}{S. 163} gleich der Anzahl der Zeichenwechsel in der Reihe \(M_r(0)\), \(M_{r-1}(0)\), \(\cdots\), \(M_0(0)=1\), wobei etwa verschwindende Glieder sowohl positiv als negativ gerechnet werden dürfen.

Indem man die Gleichung \Go{or-eq-597-4}{(4)} nochmals nach \(x\) differenziert und dabei jedes Glied der rechten Seite, das einen \((n-1)\)-reihigen Hauptminor von \Go{or-eq-596-1}{(1)} darstellt, wieder nach der Regel \Go{or-eq-597-4}{(4)} entwickelt, gewinnt man \(M_n''(x)\) als doppelt genommene Summe aller \((n-2)\)-reihigen Hauptminoren von \Go{or-eq-596-1}{(1)}:
\[M_n''(x)=2\sum_{i,k}\frac{\partial^{2}M_n(x)}{\partial a_{ii}\partial a_{kk}},\quad i\neq k.\]
Ebenso findet man \(M'''(x)\Sic{57}\) als sechsfache Summe aller \((n-3)\)-reihigen Hauptminoren usw. Ist \(r=n\), so ist bereits das erste Glied der Reihe \Go{or-eq-603-9}{(9)} von \(0\) verschieden. Für \(r<n\) werden nach der vorstehenden Darlegung \(M_n(x)\) und die Ableitungen \(M_n'(x)\), \(M_n''(x)\), \(\cdots\), \(M_n^{(n-r-1)}(x)\) für \(x=0\) verschwinden. Dann aber ist \(x=0\) eine mindestens \((n-r)\)-fache Wurzel der Säkulargleichung.

\NFolio{FR1}{217}Wir wählen nun eine positive Zahl \(\delta\) so klein, daß dem Intervall \(-\delta\leqq x\leqq+\delta\) außer den im Punkte \(x=0\) gelegenen Wurzeln der Funktionen \Go{or-eq-597-2}{(2)} keine weiteren Wurzeln dieser Funktionen angehören. Die Reihe:
\[\EqKey{or-eq-605-10}M_r(x),\quad M_{r-1}(x),\quad \cdots,\quad M_1(x),\quad M_0(x)\tag{10}\]
hat dann für \(x=+\delta\) und auch für \(x=-\delta\) genau soviel Zeichenwechsel, nämlich \(\nu\), wie für \(x=0\); denn es war für \(x=0\) gleichgültig, ob wir etwa verschwindende Glieder der Reihe \Go{or-eq-605-10}{(10)} positiv oder negativ rechneten. Bei der Reihe:
\[\EqKey{or-eq-605-11}M_n(x),\quad M_{n-1}(x),\quad \cdots,\quad M_r(x),\tag{11}\]
deren letztes Glied im ganzen Intervall \(-\delta\leqq x\leqq+\delta\) von einerlei Vorzeichen ist, können aber während der Durchlaufung des Intervalls von der unteren zur oberen Grenze höchstens \((n-r)\) Zeichenwechsel verloren gehen, und dasselbe findet demnach auch bei der Reihe \Go{or-eq-597-2}{(2)} statt. Da hiernach im Intervall \(-\delta\leqq x\leqq+\delta\) auch nicht mehr als \((n-r)\) Wurzeln von \(M_n(x)\) auftreten können, so gilt der Satz: \emph{Hat die quadratische Form \Go{or-eq-603-8}{(8)} den Rang \(r\), so hat die Säkulargleichung die \((n-r)\)-fache Wurzel \(0\), und die Reihe \Go{or-eq-605-11}{(11)} hat für \(x=-\delta\) nur Zeichenwechsel und für \(x=\delta\) nur Zeichenfolgen, nämlich beide Male \((n-r)\).}

Wir wählen endlich die positive Zahl \(\omega\) so groß, daß in der Reihe \Go{or-eq-597-2}{(2)} weder für \(x=+\omega\) noch für \(x=-\omega\) ein Glied verschwindet, und daß für \(x=+\omega\) in dieser Reihe nur Zeichenfolgen, für \(x=-\omega\) nur Zeichenwechsel vorliegen. Dann liegen alle Wurzeln von \(M_n(x)\) im Intervall \(-\omega<x<+\omega\). Der vorletzte Satz, bezogen auf die Intervalle \((\delta,\omega)\) und \((-\omega,-\delta)\), aber liefert das Ergebnis: \emph{Die Anzahl positiver Wurzeln der Säkulargleichung ist gleich der Anzahl \(\nu\) negativer Quadrate in der kanonischen Gestalt der quadratischen Form \Go{or-eq-603-8}{(8)}, die der negativen Wurzeln aber gleich der Anzahl \((r-\nu)\) positiver Quadrate jener kanonischen Gestalt.}

\Head{\SecKey{2.2-s3}\HeadMark{2.2-h607}{§ 3. Sätze von Hermite}§ 3. Sätze von Hermite.}
Allgemein hat \Sp{Hermite}\Fn{Vgl. die Abhandlung „Remarques sur le théorème de M. Sturm“, Compt. rend. 1853 oder \Sp{Hermite}, Oeuvres, Bd. 1, S. 284.} das Problem der Bestimmung der Wurzelanzahl in einem gegebenen Intervall \((x_0,x_1)\) mit der Lehre von den quadratischen Formen in Zusammenhang gebracht. Die reelle Gleichung:
\[\EqKey{or-eq-608-1}f(x)=a_0x^{n}+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n=0\tag{1}\]
möge die Wurzeln \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) haben, die entweder reell oder paarweise konjugiert komplex sind. Durch Fortnahme eines etwaigen gemeinsamen Faktors von \(f(x)\) und \(f'(x)\) sei Sorge getragen, daß die Wurzeln \(\alpha_1\), \(\alpha_2\), \(\cdots\) nur \emph{einfache} sind.

Wir gehen nun auf die Hermitesche Gestalt \Go{or-eq-475-3}{(3)}, \Go{or-f-FR1-166}{S. 166}, der Tschirnhaustransformation zurück und nehmen an, daß der Wurzel \(\alpha_k\) der Gleichung \Go{or-eq-608-1}{(1)} die Wurzel \(\beta_k\) der Tschirnhausresolvente entspricht:
\[\EqKey{or-eq-609-2}\beta_k=t_{n-1}f_0(\alpha_k)+t_{n-2}f_1(\alpha_k)+\cdots+t_0f_{n-1}(\alpha_k),\quad k=1,2,\cdots,n,\tag{2}\] \NFolio{FR1}{218}wo \(f_0(x)\), \(f_1(x)\), \(\cdots\), \(f_{n-1}(x)\) die bereits häufig gebrauchten Funktionen \Go{or-eq-475-4}{(4)}, \Go{or-f-FR1-166}{S. 166}, sind. Indem wir unter \(\xi\) irgend einen reellen Wert verstehen, der nur mit keiner reellen Wurzel der Gleichung \Go{or-eq-608-1}{(1)} gleich sein soll, bilden wir die quadratische Form der \(n\) Variablen \(t\):
\[\EqKey{or-eq-609-3}F_\xi(t_0,t_1,\cdots,t_{n-1})=(\alpha_1-\xi)\beta_1^{2}+(\alpha_2-\xi)\beta_2^{2}+\cdots+(\alpha_n-\xi)\beta_n^{2}.\tag{3}\]
Setzen wir für die \(\beta\) die Ausdrücke \Go{or-eq-609-2}{(2)} ein, so folgt:
\[\begin{gathered}F_\xi(t_0,t_1,\cdots,t_{n-1})\\ =\sum_{k=1}^{n}\left\{(\alpha_k-\xi)\left(t_{n-1}f_0(\alpha_k)+t_{n-2}f_1(\alpha_k)+\cdots+t_0f_{n-1}(\alpha_k)\right)^{2}\right\}\end{gathered}\tag{4}\]
oder in geordneter Gestalt:
\[\EqKey{or-eq-609-5}F_\xi(t_0,t_1,\cdots,t_{n-1})=\sum_{i,j}A_{ij}t_it_j,\quad i,j=0,1,\cdots,n-1,\tag{5}\]
wo die Koeffizienten \(A\) gegeben sind durch:
\[A_{ij}=\sum_{k=1}^{n}(\alpha_k-\xi)f_{n-i-1}(\alpha_k)f_{n-j-1}(\alpha_k).\tag{6}\]

Die Diskriminante der Form \(F\) als solcher der Argumente \(\beta\) ist:
\[(\alpha_1-\xi)(\alpha_2-\xi)\cdots(\alpha_n-\xi)=(-1)^{n}a_0^{-1}f(\xi).\]
Die lineare Substitution \Go{or-eq-609-2}{(2)} führt zur Gestalt \Go{or-eq-609-5}{(5)} der Form. Die Substitutionsdeterminante \(s\) stellt sich zufolge der Gestalt der Funktionen \(f_0\), \(f_1\), \(f_2\), \(\cdots\), \(f_{n-1}\) bei Anwendung der ersten Regel \Go{or-eq-211-8}{(8)}, \Go{or-f-FR1-63}{S. 63}, als Produkt der beiden folgenden Determinanten dar:
\[\begin{vmatrix}a_0, & 0, & 0, & \cdots, & 0\\ a_1, & a_0, & 0, & \cdots, & 0\\ \hdotsfor{5}\\ a_{n-1}, & a_{n-2}, & & \cdots, & a_0\end{vmatrix},\quad \begin{vmatrix}1, & \alpha_1, & \alpha_1^{2}, & \cdots, & \alpha_1^{n-1}\\ 1, & \alpha_2, & \alpha_2^{2}, & \cdots, & \alpha_2^{n-1}\\ \hdotsfor{5}\\ 1, & \alpha_n, & \alpha_n^{2}, & \cdots, & \alpha_n^{n-1}\end{vmatrix}.\]
Das Quadrat \(s^{2}\) der Substitutionsdeterminante ist also nach \Go{or-eq-329-2}{(2)} und \Go{or-eq-335-12}{(12)}, \Go{or-f-FR1-108}{S. 108} ff., gleich \(a_0^{2}D\), wenn \(D\) die Diskriminante der Gleichung \Go{or-eq-608-1}{(1)} ist. Auf Grund des zweiten Satzes von \Go{or-f-FR1-151}{S. 151} folgt also: \emph{Die Diskriminante der quadratischen Form \(F_\xi(t_0,\penalty300 t_1,\penalty300 \cdots,\penalty300 t_{n-1})\) ist gegeben durch:}
\[(-1)^{n}a_0D\cdot f(\xi);\tag{7}\]
\emph{die Form hat also den Rang \(n\), da \(D\neq 0\) ist und \(\xi\) mit keiner Wurzel der Gleichung \Go{or-eq-608-1}{(1)} gleich sein sollte.}

Die \(t_0\), \(t_1\), \(\cdots\), \(t_{n-1}\) gelten als reelle Variable. Auch die Koeffizienten \(A_{ij}\) sind durchweg reell, da komplexe Wurzeln \(\alpha\) paarweise konjugiert auftreten. Das einzelne Glied \((\alpha_k-\xi)\beta_k^{2}\) der transformierten Form \Go{or-eq-609-3}{(3)} ist stets und nur dann reell, wenn \(\alpha_k\) reell ist; \emph{dabei liefert es ein positives oder negatives Quadrat, je nachdem \(\alpha_k>\xi\) oder \(<\xi\) ist.} Ein paar konjugiert komplexer Glieder:
\[(\alpha_l-\xi)\beta_l^{2}+(\alpha_m-\xi)\beta_m^{2}\] \NFolio{FR1}{219}wandeln wir aber, wie auch schon \Go{or-f-FR1-190}{S. 190} geschah, durch Trennung der reellen und imaginären Bestandteile in ein Aggregat zweier reeller quadratischer Glieder um, von denen keines ausfallen kann, da die Form nach dem Trägheitsgesetze \(n\) quadratische Glieder haben muß: \emph{Jedes Paar konjugiert komplexer Glieder in \Go{or-eq-609-3}{(3)} rechts liefert also bei Umwandlung der Form in reelle Gestalt ein positives und ein negatives quadratisches Glied.} Diese Betrachtung hat uns zu dem Satze geführt: \emph{Die quadratische Form \(F_\xi(t_0,\penalty300 t_1,\penalty300 \cdots,\penalty300 t_{n-1})\) hat in der kanonischen Gestalt:}
\[N_\xi=\mu+\nu_\xi\tag{8}\]
\emph{negative Quadrate, wenn \(\mu\) die Anzahl der Paare komplexer Lösungen der Gleichung \Go{or-eq-608-1}{(1)} ist und \(\nu_\xi\) die Anzahl der reellen Lösungen bedeutet, die kleiner als \(\xi\) sind.}

Hieraus geht sofort weiter hervor: \emph{Die Anzahl der Wurzeln der Gleichung \Go{or-eq-608-1}{(1)} im Intervalle \((x_0,x_1)\) ist gleich dem Überschuß \((N_{x_1}-N_{x_0})\) der eben erklärten Anzahl negativer Quadrate an der oberen Grenze \(x_1\) des Intervalls über die Anzahl \(N_{x_0}\) an der unteren Grenze.} Die Bestimmung von \(N_\xi\) aber geschieht einfach auf Grund des Satzes von \Go{or-f-FR1-163}{S. 163} durch eine geeignete Hauptminorenreihe der Determinante \(|A_{ij}(\xi)|\).

Die wirkliche Herstellung der Form \Go{or-eq-609-5}{(5)} kann man unmittelbar an die Rechnungen von \Go{or-f-FR1-178}{S. 178} ff. anschließen. Die Gleichung \Go{or-eq-501-6}{(6)}, \Go{or-f-FR1-179}{S. 179}, besteht für irgend eine Wurzel \(\alpha_k\) der Gleichung \Go{or-eq-608-1}{(1)} und das entsprechende \(\beta_k\):
\[\EqKey{or-eq-613-9}\beta_kf_i(\alpha_k)=c_{i0}f_0(\alpha_k)+c_{i1}f_1(\alpha_k)+\cdots+c_{i,n-1}f_{n-1}(\alpha_k),\tag{9}\]
wo die \(c_{i0}\), \(c_{i1}\), \(\cdots\), \(c_{i,n-1}\) lineare Ausdrücke in den \(t\) sind, die durch \Go{or-eq-501-5}{(5)} bzw. \Go{or-eq-502-7}{(7)}, \Go{or-f-FR1-179}{S. 179}, erklärt sind. Man multipliziere die Gleichung \Go{or-eq-613-9}{(9)} mit \(\alpha_k\) und setze rechts für die Produkte \(\alpha_kf_0(\alpha_k)\), \(\alpha_kf_1(\alpha_k)\), \(\cdots\) die durch \Go{or-eq-500-2}{(2)}, \Go{or-f-FR1-178}{S. 178}, gegebenen Differenzen ein:
\[\begin{aligned}\alpha_k\beta_kf_i(\alpha_k)={}&c_{i0}f_1(\alpha_k)+c_{i1}f_2(\alpha_k)+\cdots+c_{i,n-2}f_{n-1}(\alpha_k)\\ &-a_1c_{i0}-a_2c_{i1}-\cdots-c_{i,n-2}a_{n-1}-c_{i,n-1}a_n.\end{aligned}\]
Wir erklären nun noch \(n\) weitere lineare Ausdrücke \(c_{i,-1}\) in den Variablen \(t\) durch die Gleichungen:
\[\EqKey{or-eq-613-10}\begin{gathered}a_0c_{i,-1}+a_1c_{i0}+a_2c_{i1}+\cdots+a_{n-1}c_{i,n-2}+a_nc_{i,n-1}=0,\\ i=0,\ 1,\ \cdots,\ n-1.\end{gathered}\tag{10}\]
Dann schreibt sich die letzte Gleichung kürzer so:
\[\EqKey{or-eq-613-11}\begin{aligned}\alpha_k\beta_kf_i(\alpha_k)={}&c_{i,-1}f_0(\alpha_k)+c_{i0}f_1(\alpha_k)\\ &+c_{i1}f_2(\alpha_k)+\cdots+c_{i,n-2}f_{n-1}(\alpha_k),\end{aligned}\tag{11}\]
da \(f_0(x)\) konstant gleich \(a_0\) ist. Trägt man übrigens in \Go{or-eq-613-10}{(10)} für \(c_{i0}\), \(c_{i1}\), \(\cdots\), \(c_{i,n-1}\) die Ausdrücke \Go{or-eq-501-5}{(5)}, \Go{or-f-FR1-179}{S. 179}, ein und wendet die Gleichungen \Go{or-eq-500-3}{(3)}, \Go{or-f-FR1-178}{S. 178}, an, so folgt nach Forthebung des gemeinsamen Faktors \(a_0\) aller Glieder:
\[c_{i,-1}=a_0t_{n+i}+a_1t_{n+i-1}+\cdots+a_{i-1}t_{n-1}\Sic{58}+a_it_n,\tag{12}\] \NFolio{FR1}{220}eine Gleichung, die sich in ihrer Bauart genau in das System \Go{or-eq-501-5}{(5)}, \Go{or-f-FR1-179}{S. 179}, einfügt. Unter Benutzung der \((i+1)^{\text{ten}}\) Relation \Go{or-eq-500-3}{(3)}, \Go{or-f-FR1-178}{S. 178}, kann man auch schreiben:
\[\EqKey{or-eq-613-13}c_{i,-1}=-a_{i+1}t_{n-1}-a_{i+2}t_{n-2}-\cdots-a_nt_i,\tag{13}\]
eine Darstellung für \(c_{i,-1}\), die sich genau dem System \Go{or-eq-502-7}{(7)}, \Go{or-f-FR1-179}{S. 179}, einfügt.

Wir ziehen nun von der Gleichung \Go{or-eq-613-11}{(11)} die mit \(\xi\) multiplizierte Gleichung \Go{or-eq-613-9}{(9)} ab und multiplizieren das Ergebnis mit \(t_{n-i-1}\):
\[\begin{aligned}(\alpha_k-\xi)&\beta_kt_{n-i-1}f_i(\alpha_k)=\left((c_{i,-1}-c_{i0}\xi)f_0(\alpha_k)\right.\\ &\left.+(c_{i0}-c_{i1}\xi)f_1(\alpha_k)+\cdots+(c_{i,n-2}-c_{i,n-1}\xi)f_{n-1}(\alpha_k)\right)t_{n-i-1}.\end{aligned}\]
Summieren wir hier über \(i\) von \(i=0\) bis \(i=n-1\), so ergibt sich links \((\alpha_k-\xi)\beta_k^{2}\). Wenn man hierauf für \(k\) von \(k=1\) bis \(k=n\) summiert, erhält man zufolge \Go{or-eq-609-3}{(3)} die Form \(F_\xi(t_0,\penalty300 t_1,\penalty300 \cdots,\penalty300 t_{n-1})\). Wir dürfen rechts die Summation nach \(k\) zuerst vornehmen und wenden dabei die aus \Go{or-eq-315-9}{(9)}, \Go{or-f-FR1-102}{S. 102}, leicht ableitbaren Formeln:
\[\sum_{k=1}^{n}f_0(\alpha_k)=na_0,\quad \sum_{k=1}^{n}f_1(\alpha_k)=(n-1)a_1,\cdots,\quad \sum_{k=1}^{n}f_{n-1}(\alpha_k)=a_{n-1}\]
an. \emph{Auf diese Weise ergibt sich als Darstellung unserer quadratischen Form:}
\[\begin{gathered}F_\xi(t_0,t_1,\cdots,t_{n-1})=\sum_{i=0}^{n-1}\left(na_0(c_{i,-1}-c_{i0}\xi)\right.\\ \left.+(n-1)a_1(c_{i0}-c_{i1}\xi)+\cdots+a_{n-1}(c_{i,n-2}-c_{i,n-1}\xi)\right)t_{n-i-1},\end{gathered}\tag{14}\]
\emph{wo die \(c\) die angegebenen linearen Ausdrücke in den \(t\) sind.}

Im Falle \(n=3\) lesen wir aus \Go{or-eq-613-13}{(13)} sowie aus den Gleichungen \Go{or-eq-501-5}{(5)} und \Go{or-eq-502-7}{(7)}, \Go{or-f-FR1-179}{S. 179}, folgende Bedeutung der \(c\) ab:
\[\begin{array}{lll}c_{0,-1}=-a_1t_2-a_2t_1-a_3t_0, & c_{1,-1}=-a_2t_2-a_3t_1, & c_{2,-1}=-a_3t_2,\\ c_{00}=a_0t_2, & c_{10}=-a_2t_1-a_3t_0, & c_{20}=-a_3t_1,\\ c_{01}=a_0t_1, & c_{11}=a_0t_2+a_1t_1, & c_{21}=-a_3t_0,\\ c_{02}=a_0t_0, & c_{12}=a_0t_1+a_1t_0, & c_{22}=a_0t_2+a_1t_1+a_2t_0.\end{array}\]
Die Koeffizienten \(A_{ij}\) berechnen sich aber so:
\[\left\{\begin{aligned}A_{00}&=-a_2a_3+(2a_1a_3-a_2^{2})\xi,\\ A_{11}&=-(3a_0a_3+a_1a_2)-2(a_1^{2}-a_0a_2)\xi,\\ A_{22}&=-a_0a_1-3a_0^{2}\xi,\\ A_{01}&=A_{10}=-2a_1a_3+(3a_0a_3-a_1a_2)\xi,\\ A_{02}&=A_{20}=-3a_0a_3-a_0a_2\xi,\\ A_{12}&=A_{21}=-2a_0a_2-2a_0a_1\xi.\end{aligned}\right.\tag{15}\]
Wir setzen \(a_0=1\) und wählen die Hauptminorenreihe:
\[1,\quad A_{22},\quad A_{11}A_{22}-A_{12}^{2},\quad -D\cdot f(\xi),\] \NFolio{FR1}{221}wobei sich für das dritte Glied:
\[\begin{gathered}A_{11}A_{22}-A_{12}^{2}\\ =(3a_1a_3+a_1^{2}a_2-4a_2^{2})+(2a_1^{3}-7a_1a_2+9a_3)\xi+(2a_1^{2}-6a_2)\xi^{2}\end{gathered}\]
findet. Um wenigstens die Anzahl der reellen Wurzeln zu bestimmen, nehmen wir \(\omega\) als positive Zahl so groß, daß alle etwaigen reellen Wurzeln dem Intervall \((-\omega,+\omega)\) angehören, und daß für \(\xi=\pm\omega\) die Glieder höchsten Grades in \(\xi\) das Vorzeichen bestimmen. Wir haben dann bei Fortlassung positiver Faktoren folgende beiden Reihen:
\[\begin{array}{lllll}\xi=+\omega; & +1, & -1, & a_1^{2}-3a_2, & -D,\\ \xi=-\omega; & +1, & +1, & a_1^{2}-3a_2, & +D.\end{array}\]
Nun gilt [vgl. \Go{or-eq-335-14}{(14)}, \Go{or-f-FR1-110}{S. 110}] für \(a_0=1\):
\[27D=4(a_1^{2}-3a_2)^{3}-(2a_1^{3}-9a_1a_2+27a_3)^{2},\]
so daß für \(D>0\) notwendig auch \(a_1^{2}-3a_2>0\) sein muß. Also stellt man für \(D>0\) sofort \(N_{+\omega}=3\), \(N_{-\omega}=0\) und für \(D<0\), mag \(a_1^{2}-3a_2>0\), \(<0\) oder \(=0\) sein, \(N_{+\omega}=2\), \(N_{-\omega}=1\) fest. Wir kommen damit auf einen \Go{or-f-FR1-187}{S. 187} ff. ausgesprochenen Satz zurück, nach dem allein das Vorzeichen von \(D\) über die Anzahl der reellen Wurzeln entscheidet.

\Head{\SecKey{2.2-s4}\HeadMark{2.2-h616}{§ 4. Sätze von Hurwitz}§ 4. Sätze von Hurwitz.}
Auf anderem Wege hat \Sp{Hurwitz}\Fn{Vgl. dessen Abhandlung „Über die Bedingungen, unter welchen eine Gleichung nur Wurzeln mit negativen reellen Teilen besitzt“. Math. Ann., Bd. 46 (1895).} die Aufgabe der Abzählung der reellen Wurzeln einer reellen Gleichung:
\[f(x)=a_0x^{n}+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n=0\tag{1}\]
mit dem Trägheitsgesetze der quadratischen Formen in Beziehung gesetzt.

Wir verstehen unter \(g(x)\) eine zweite reelle Funktion etwa \(l^{\text{ten}}\) Grades, deren nähere Auswahl wir uns vorbehalten, und wollen den Quotienten von \(g(x)\) und \(f(x)\) entsprechend der Formel \Go{or-eq-116-1}{(1)}, \Go{or-f-FR1-34}{S. 34}, nach abfallenden Potenzen von \(x\) entwickeln:
\[\EqKey{or-eq-618-2}\frac{g(x)}{f(x)}=c_{-l+n}x^{l-n}+\cdots+c_{-1}x+c_0+c_1x^{-1}+\cdots+c_\nu x^{-\nu}+\frac{h(x)}{x^{\nu}f(x)}.\tag{2}\]
Die Funktion \(h(x)\) ist höchstens vom Grade \((n-1)\), und die Koeffizienten \(c\) sind nach \Go{or-f-FR1-34}{S. 34} ff. schon dadurch eindeutig bestimmt, daß im letzten Gliede das Produkt von \(x^{-\nu}\) und einer echt gebrochenen Funktion steht. Die ganze Zahl \(\nu\) darf nach Wunsch gewählt werden.

Es sei jetzt weiter:
\[\varphi(x)=t_0+t_1x+t_2x^{2}+\cdots+t_{m-1}x^{m-1}\tag{3}\] \NFolio{FR1}{222}eine ganze Funktion \((m-1)^{\text{ten}}\) Grades, wo \(m\geqq n\) sei, und wo die Koeffizienten \(t\) reelle unbestimmte Größen sind, die hernach die Argumente gewisser quadratischer Formen werden sollen. Um diese Formen zu gewinnen, multiplizieren wir den in \Go{or-eq-618-2}{(2)} links stehenden Quotienten mit dem Quadrat der Funktion \(\varphi(x)\):
\[\EqKey{or-eq-619-4}\frac{g(x)\varphi(x)^{2}}{f(x)}=\frac{g(x)}{f(x)}\sum_{i,j}t_it_jx^{i+j},\quad i,j=0,\ 1,\ 2,\ \cdots,\ m-1\tag{4}\]
und haben, wenn wir die Entwicklung \Go{or-eq-618-2}{(2)} eintragen, für die rationale Funktion \Go{or-eq-619-4}{(4)} folgende Darstellung:
\[\EqKey{or-eq-619-5}\frac{g(x)\varphi(x)^{2}}{f(x)}=\left(\sum_{k=-l+n}^{\nu}c_kx^{-k}\right)\left(\sum_{i,j}t_it_jx^{i+j}\right)+\frac{h(x)\varphi(x)^{2}}{x^{\nu}f(x)}.\tag{5}\]
Die im letzten Gliede stehende rationale Funktion entwickeln wir wieder nach abfallenden Potenzen von \(x\):
\[\EqKey{or-eq-619-6}\frac{h(x)\varphi(x)^{2}}{x^{\nu}f(x)}=c_{-2m+\nu+3}'x^{2m-\nu-3}+\cdots+c_\mu\Sic{59} x^{-\mu}+\frac{h_1(x)}{x^{\mu}f(x)}.\tag{6}\]
Das Produkt der beiden Summen in \Go{or-eq-619-5}{(5)} aber ergibt:
\[\EqKey{or-eq-619-7}\begin{gathered}\sum_{k=-l+n}^{\nu}\left(\sum_{i,j}c_kt_it_jx^{i+j-k}\right)=\sum_{\lambda}F_\lambda x^{-\lambda},\\ \lambda=-l-2m+n+2,\ \cdots,\ \nu-1,\ \nu,\end{gathered}\tag{7}\]
wo rechts nach fallenden Potenzen von \(x\) geordnet ist und der Koeffizient \(F_\lambda\) die folgende quadratische Form bedeutet:
\[F_\lambda(t_0,t_1,\cdots,t_{m-1})=\sum_{i,j}c_{i+j+\lambda}t_it_j,\quad i,j=0,\ 1,\ 2,\ \cdots,\ m-1.\tag{8}\]

Die Entwicklung der rationalen Funktion \Go{or-eq-619-5}{(5)} setzt sich additiv aus den Entwicklungen \Go{or-eq-619-7}{(7)} und \Go{or-eq-619-6}{(6)} zusammen. Die positive Zahl \(\nu\) ist noch frei wählbar. Nehmen wir \(\nu>2m-3\), so fallen in \Go{or-eq-619-6}{(6)} rechts alle Potenzexponenten negativ aus. Wir können \(\nu\) sogar so groß wählen, \emph{daß alle weiterhin zur Benutzung kommenden Glieder mit negativen Exponenten in der Entwicklung:}
\[\EqKey{or-eq-620-9}\begin{aligned}\frac{g(x)\varphi(x)^{2}}{f(x)}=\cdots&+F_{-1}x+F_0+F_1x^{-1}\\ &+F_2x^{-2}+\cdots+c_\mu\Sic{60} x^{-\mu}+\frac{h_1(x)}{x^{\mu}f(x)}\end{aligned}\tag{9}\]
\emph{allein von der Entwicklung \Go{or-eq-619-7}{(7)} geliefert werden.} Diese Darstellung der links stehenden rationalen Funktion ist dann, da im letzten Gliede das Produkt von \(x^{-\mu}\) mit einer echt gebrochenen Funktion steht, eindeutig bestimmt. Übrigens werden wir hernach fast ausschließlich die Form \(F_1\) benutzen.

\NFolio{FR1}{223}Ehe wir näher auf die Formen \(F\) eingehen, ist noch eine Zwischenbetrachtung einzuschalten. Wir nehmen \(m>n\) an und dividieren \(\varphi(x)\) durch \(f(x)\), wobei sich als Divisionsrest:
\[\psi(x)=t_0'+t_1'x+t_2'x^{2}+\cdots+t_{n-1}'x^{n-1}\tag{10}\]
ergeben möge. Dann sind die Koeffizienten \(t_0'\), \(t_1'\), \(\cdots\), \(t_{n-1}'\) lineare homogene Ausdrücke:
\[\EqKey{or-eq-621-11}\left\{\begin{aligned}t_0'&=\alpha_{00}t_0+\alpha_{01}t_1+\alpha_{02}t_2+\cdots+\alpha_{0,m-1}t_{m-1},\\ \hdotsfor{2}\\ t_{n-1}'&=\alpha_{n-1,0}t_0+\alpha_{n-1,1}t_1+\cdots+\alpha_{n-1,m-1}t_{m-1}\end{aligned}\right.\tag{11}\]
in den \(t\), deren Koeffizienten sich aus den \(a_0\), \(a_1\), \(\cdots\), \(a_n\) aufbauen. Sie können nicht alle in den \(a\) identisch verschwinden, da sonst \(\varphi(x)\) bei beliebig gewählten \(t\) durch \(f(x)\) teilbar wäre. Der Rang \(r\) der Matrix der \(\alpha\) liegt also im Intervall \(0<r\leqq n\). Wir suchen \(r\) linear-unabhängige Gleichungen \Go{or-eq-621-11}{(11)} aus, denen wir die Gestalt:
\[\EqKey{or-eq-621-12}\left\{\begin{aligned}t_0''&=\beta_{00}t_0+\beta_{01}t_1+\beta_{02}t_2+\cdots+\beta_{0,m-1}t_{m-1},\\ \hdotsfor{2}\\ t_{r-1}''&=\beta_{r-1,0}t_0+\beta_{r-1,1}t_1+\cdots+\beta_{r-1,m-1}t_{m-1}\end{aligned}\right.\tag{12}\]
geben. Die \(t_0''\), \(\cdots\), \(t_{r-1}''\) sind dann also gewisse \(r\) unter den Größen \(t'\), während sich der Rest der Größen \(t'\) linear und homogen in jenen \(t_0''\), \(\cdots\), \(t_{r-1}''\) darstellt. Man füge dann gleich noch \((m-r)\) weitere Gleichungen:
\[\EqKey{or-eq-621-13}\left\{\begin{aligned}t_r''&=\beta_{r0}t_0+\beta_{r1}t_1+\beta_{r2}t_2+\cdots+\beta_{r,m-1}t_{m-1},\\ \hdotsfor{2}\\ t_{m-1}''&=\beta_{m-1,0}t_0+\beta_{m-1,1}t_1+\cdots+\beta_{m-1,m-1}t_{m-1}\end{aligned}\right.\tag{13}\]
hinzu, wo die neuen \(\beta\) so gewählt werden können, daß in \Go{or-eq-621-12}{(12)} und \Go{or-eq-621-13}{(13)} eine nicht-singuläre Substitution vorliegt.

Da nun \(\left(\varphi(x)-\psi(x)\right)\) den Teiler \(f(x)\) hat, so ist die Differenz der beiden rationalen Funktionen:
\[\frac{g(x)\varphi(x)^{2}}{f(x)},\quad \frac{g(x)\psi(x)^{2}}{f(x)}\tag{14}\]
eine ganze Funktion. Die der Formel \Go{or-eq-620-9}{(9)} entsprechende Entwicklung für die zweite Funktion wird also bei den Potenzen von \(x\) mit negativen Exponenten wieder die in \Go{or-eq-620-9}{(9)} vorliegenden Entwicklungskoeffizienten ergeben. Aber bei direkter Durchführung dieser Entwicklung stellen sich die fraglichen Koeffizienten als quadratische Formen:
\[\EqKey{or-eq-622-15}\overline{F}_\lambda(t_0'',t_1'',\cdots,t_{r-1}''),\quad \lambda=1,\ 2,\ \cdots\tag{15}\]
der \(t_0''\), \(t_1''\), \(\cdots\), \(t_{r-1}''\) dar. Die Formen \(F_\lambda(t_0,\penalty300 t_1,\penalty300 \cdots,\penalty300 t_{m-1})\) gehen also durch die zur nicht-singulären Substitution \Go{or-eq-621-12}{(12)}, \Go{or-eq-621-13}{(13)} inverse Substitution in die transformierten Formen \Go{or-eq-622-15}{(15)} über, die nur noch von \(r\) Variablen abhängen. Nach einem \Go{or-f-FR1-154}{S. 154} aufgestellten Satze folgt hieraus, \emph{daß im Falle \(m>n\)} \NFolio{FR1}{224}\emph{der Rang der quadratischen Formen \(F_\lambda(t_0,\penalty300 t_1,\penalty300 \cdots,\penalty300 t_{m-1})\) die Anzahl \(m\) der Variablen nicht erreicht, vielmehr \(\leqq n\) ist.}

Es soll nun insbesondere \(m=n\) gesetzt werden. Dann haben wir als eine einfache Folge des letzten Satzes anzumerken: \emph{Sind die beiden Funktionen \(f(x)\) und \(g(x)\) nicht teilerfremd, so sinkt der Rang der quadratischen Formen \(F_\lambda(t_0,\penalty300 t_1,\penalty300 \cdots,\penalty300 t_{n-1})\) unter die Anzahl \(n\) der Variablen \(t\) herab.} Heben wir nämlich den größten gemeinschaftlichen Teiler von \(f(x)\) und \(g(x)\) in \Go{or-eq-620-9}{(9)} links fort, so sinke\Sic{61} der Nenner auf den Grad \(n_0\), während der Grad \((n-1)\) von \(\varphi(x)\) erhalten bleibt. Die Behauptung geht dann einfach aus dem letzten Satze hervor. Sollen also die Formen \(F_\lambda(t_0,\penalty300 t_1,\penalty300 \cdots,\penalty300 t_{n-1})\) den Rang \(n\) haben, so dürfen nur gegen \(f(x)\) teilerfremde Funktionen \(g(x)\) zugelassen werden.

Es besteht weiter der folgende Satz: \emph{Die Formen \(F_1\), \(F_2\), \(\cdots\) können nur dann definit sein, wenn die Funktion \(f(x)\) nur einfache Wurzeln hat.} Wenn nämlich \(f(x)\) mindestens eine reelle Doppelwurzel oder ein paar komplexer Doppelwurzeln hat, so schreiben wir:
\[f(x)=f_0(x)^{2}\cdot f_1(x),\]
wo \(f_0(x)\) eine reelle Funktion ersten oder zweiten Grades ist. Man setze dann \(\varphi(x)=f_0(x)\cdot f_1(x)\) und hat damit ein besonderes System nicht durchgängig verschwindender Werte \(t_0\), \(t_1\), \(\cdots\), \(t_{n-1}\) bestimmt, für das \(\varphi(x)^{2}\) ohne Rest durch \(f(x)\) teilbar ist. In der Entwicklung \Go{or-eq-620-9}{(9)} treten dann überhaupt keine Potenzen von \(x\) mit negativen Exponenten auf, so daß für die fraglichen \(t\) alle Formen \(F_1\), \(F_2\), \(\cdots\) die Werte \(0\) haben. Sie sind also in der Tat indefinit.

Die Grundlage der folgenden Entwicklung ist nun der Umstand, daß wir die Entwicklung \Go{or-eq-620-9}{(9)} nach abfallenden Potenzen von \(x\) noch auf einem zweiten Wege herstellen können. Wir nehmen an, daß \(f(x)\) keine mehrfache Wurzeln habe, und bezeichnen diese Wurzeln mit \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\). Die Partialbruchformel \Go{or-eq-112-9}{(9)}, \Go{or-f-FR1-33}{S. 33}, liefert dann:
\[\EqKey{or-eq-625-16}\frac{g(x)\varphi(x)^{2}}{f(x)}=G(x)+\sum_{k=1}^{n}\frac{g(\alpha_k)\varphi(\alpha_k)^{2}}{(x-\alpha_k)f'(\alpha_k)},\tag{16}\]
wo \(G(x)\) eine ganze Funktion von \(x\) ist. Für \((x-\alpha_k)^{-1}\) hat man nach \Go{or-eq-119-4}{(4)}, \Go{or-f-FR1-35}{S. 35}, die Entwicklung:
\[\frac{1}{x-\alpha_k}=\frac{1}{x}+\frac{\alpha_k}{x^{2}}+\frac{\alpha_k^{2}}{x^{3}}+\cdots+\frac{\alpha_k^{\nu-1}}{x^{\nu}}+\frac{1}{x^{\nu}}\cdot\frac{\alpha_k^{\nu}}{x-\alpha_k},\]
deren Eintragung in \Go{or-eq-625-16}{(16)} die fragliche zweite Gestalt der Entwicklung \Go{or-eq-620-9}{(9)} liefert. Man findet folgende neue Darstellung der Formen \(F_1\), \(F_2\), \(\cdots\):
\[\begin{aligned}F_\lambda(t_0,t_1,\cdots,t_{n-1})=\sum_{k=1}^{n}\frac{\alpha_k^{\lambda-1}g(\alpha_k)}{f'(\alpha_k)}&(t_0+\alpha_kt_1+\alpha_k^{2}t_2+\cdots\\ &+\alpha_k^{n-1}t_{n-1})^{2}.\end{aligned}\tag{17}\]

Nehmen wir insbesondere \(\lambda=1\) und bezeichnen \(F_1\) kurz durch \(F\), so wird diese Form durch die zur nicht-singulären Substitution:
\[\tau_k=t_0+\alpha_kt_1+\alpha_k^{2}t_2+\cdots+\alpha_k^{n-1}t_{n-1},\quad k=1,\ 2,\ \cdots,\ n\tag{18}\] \NFolio{FR1}{225}inverse und also gleichfalls nicht-singuläre Substitution in ein Aggregat von \(n\) quadratischen Gliedern:
\[\EqKey{or-eq-626-19}F(t_0,t_1,\cdots,t_{n-1})=\frac{g(\alpha_1)}{f'(\alpha_1)}\tau_1^{2}+\frac{g(\alpha_2)}{f'(\alpha_2)}\tau_2^{2}+\cdots+\frac{g(\alpha_n)}{f'(\alpha_n)}\tau_n^{2}\tag{19}\]
transformiert. Das \(i^{\text{te}}\) Glied der rechten Seite fällt nur dann aus, wenn \(\alpha_i\) auch Wurzel von \(g(x)\) ist. Die Form \(F\) hat also den Rang \(r\), wenn \(f(x)\) und \(g(x)\) im ganzen \((n-r)\) Wurzeln gemein haben. Ist \(\alpha_k\) eine reelle, nicht zugleich \(g(x)=0\) befriedigende Wurzel, so ist das \(k^{\text{te}}\) Glied reell und vom Vorzeichen \(\operatorname{sgn}\left(f'(\alpha_k)g(\alpha_k)\right)\). Ist \(\alpha_l\), \(\alpha_m\) ein komplexes, nicht zugleich \(g(x)=0\) befriedigendes Wurzelpaar, so rechnet man (vgl. \Go{or-f-FR1-190}{S. 190}) die Summe des \(l^{\text{ten}}\) und \(m^{\text{ten}}\) Gliedes in \Go{or-eq-626-19}{(19)} in ein Aggregat zweier reeller quadratischer Glieder mit entgegengesetzten Zeichen um. Auch das positive quadratische Glied fällt hierbei nicht aus, da auch in der neuen Gestalt der Form die Gesamtzahl quadratischer Glieder gleich \(r\) bleibt. Damit ist folgender Satz bewiesen: \emph{Der Rang der Form \Go{or-eq-626-19}{(19)} ist gleich \(n\), wenn \(f(x)\) und \(g(x)\) teilerfremd sind, und allgemein gleich \(r\), wenn \(f(x)\) und \(g(x)\) im ganzen \((n-r)\) Wurzeln gemein haben. Die Anzahl \(\nu\) negativer Glieder in der kanonischen Gestalt ist gleich der Anzahl der Paare komplexer Wurzeln von \(f(x)\), die \(g(x)=0\) nicht befriedigen, vermehrt um die Anzahl reeller Wurzeln \(\alpha\) von \(f(x)\), für die \(g(\alpha)\neq 0\) und \(\operatorname{sgn}\left(f'(\alpha)g(\alpha)\right)=-\) ist. Die Anzahl \((r-\nu)\) positiver Glieder in der kanonischen Gestalt ist gleich der Anzahl der Paare komplexer Wurzeln von \(f(x,)\Sic{62}\), die \(g(x)=0\) nicht befriedigen, vermehrt um die Anzahl reeller Wurzeln \(\alpha\) von \(f(x)\) mit \(g(\alpha)\neq 0\) und \(\operatorname{sgn}\left(f'(\alpha)g(\alpha)\right)=+\).}

Es sei jetzt insbesondere \(g(x)\) vom Grade \((n-1)\) und teilerfremd gegen \(f(x)\). Dann hat die quadratische Form \Go{or-eq-626-19}{(19)} den Rang \(n\). Soll diese Form überdies definit sein, so dürfen komplexe Wurzeln von \(f(x)\) nicht auftreten, die \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\), die durchweg als verschieden gelten, müssen vielmehr sämtlich reell sein. Außerdem ist aber für eine definite Form \Go{or-eq-626-19}{(19)} noch erforderlich, daß die Vorzeichen \(\operatorname{sgn}\left(f'(\alpha)g(\alpha)\right)\) für alle \(n\) Wurzeln übereinstimmen. Da nun in zwei aufeinanderfolgenden Wurzeln \(\alpha_i\) und \(\alpha_k\)
\[\operatorname{sgn}\left(f'(\alpha_i)\right)=-\operatorname{sgn}\left(f'(\alpha_k)\right)\]
gilt (\Go{or-f-FR1-204}{S. 204}), so muß auch:
\[\operatorname{sgn}\left(g(\alpha_i)\right)=-\operatorname{sgn}\left(g(\alpha_k)\right)\]
zutreffen. Es liegt demgemäß zwischen \(\alpha_i\) und \(\alpha_k\) eine ungerade Anzahl von Wurzeln der Funktion \(g(x)\). Nun sollte aber \(g(x)\) vom Grade \((n-1)\) sein, so daß auch \(g(x)\) nur reelle einfache Wurzeln haben muß, von denen je eine zwischen zwei aufeinanderfolgenden Wurzeln \(\alpha_i\), \(\alpha_k\) liegt. Die genannten Bedingungen sind dann auch hinreichend für eine definite Form \Go{or-eq-626-19}{(19)}. Wir denken die Funktion \(g(x)\) nötigenfalls durch Zeichenwechsel so gebildet, daß in \(f(x)\) und \(g(x)\) die höchsten Koeffizienten gleiche Vorzeichen haben. Dann gilt für die größte Wurzel \(\alpha\) und also für alle \(\operatorname{sgn}\left(f'(\alpha)g(\alpha)\right)=+\). Die quadratische Form \Go{or-eq-626-19}{(19)} ist dann eine „positive“ (vgl. \Go{or-f-FR1-158}{S. 158}). In diesem Falle sind auch umgekehrt alle Wurzeln \(\alpha\) \NFolio{FR1}{226}reell und ebenso alle \((n-1)\) Wurzeln von \(g(x)\), die sich einzeln in die \((n-1)\) Intervalle zwischen den Wurzeln \(\alpha\) einlagern.

Über das Zutreffen dieser Angaben können wir nun direkt durch die Diskriminante:
\[D=\begin{vmatrix}c_1, & c_2, & \cdots, & c_n\\ c_2, & c_3, & \cdots, & c_{n+1}\\ \hdotsfor{4}\\ c_n, & c_{n+1}, & \cdots, & c_{2n-1}\end{vmatrix}\tag{20}\]
auf Grund der Sätze von \Go{or-f-FR1-160}{S. 160} ff. entscheiden. Wir bilden uns zu diesem Zwecke nach \Go{or-f-FR1-76}{S. 76} eine Hauptminorenreihe von \(D\):
\[\EqKey{or-eq-628-21}M^{(0)}=1,\ M^{(1)},\ M^{(2)},\ \cdots,\ M^{(n)}=D\tag{21}\]
und gelangen zu folgendem Ergebnis: \emph{Ist das Vorzeichen des höchsten Gliedes der Funktion \((n-1)^{\text{ten}}\) Grades \(g(x)\) gleich \(\operatorname{sgn}(a_0)\), so ist dafür, daß die Wurzeln von \(f(x)\) alle reell und verschieden sind und zwischen zwei aufeinanderfolgenden je eine einzelne Wurzel von \(g(x)\) lagert, hinreichend und notwendig, daß die Hauptminorenreihe \Go{or-eq-628-21}{(21)} lauter positive Glieder hat.} In der Tat liegt ja unter dieser Bedingung eine positive Form \(F(t_0,\cdots,t_{n-1})\) des Ranges \(n\) vor. Also hat \(f(x)\) keine mehrfachen und keine komplexen Wurzeln, \(g(x)\) ist teilerfremd gegen \(f(x)\) usw.

Setzen wir insbesondere \(g(x)=f'(x)\), so hat \(g(x)\) den Grad \((n-1)\), und der höchste Koeffizient von \(g(x)\) hat das Vorzeichen \(\operatorname{sgn}(a_0)\). Dann aber gilt:
\[\frac{g(x)}{f(x)}=\sum_{k=1}^{n}\frac{1}{x-\alpha_k}=\frac{p_0}{x}+\frac{p_1}{x^{2}}+\frac{p_2}{x^{3}}+\cdots+\frac{p_{\nu-1}}{x^{\nu}}+\frac{1}{x^{\nu}}\sum_{k=1}^{n}\frac{\alpha_k^{\nu}}{x-\alpha_k},\]
wo die \(p\) die Potenzsummen der Wurzeln von \(f(x)\) sind (vgl. \Go{or-f-FR1-35}{S. 35}). Die Diskriminante \(D\) der quadratischen Form \(F(t_0,\penalty300 t_1,\penalty300 \cdots,\penalty300 t_{n-1})\) ist jetzt:
\[\EqKey{or-eq-629-22}D=\begin{vmatrix}p_0, & p_1, & \cdots, & p_{n-1}\\ p_1, & p_2, & \cdots, & p_n\\ \hdotsfor{4}\\ p_{n-1}, & p_n, & \cdots, & p_{2n-2}\end{vmatrix}\tag{22}\]
und erweist sich übrigens nach \Go{or-eq-331-4}{(4)} und \Go{or-eq-335-12}{(12)}, \Go{or-f-FR1-109}{S. 109} ff., mit der Diskriminante von \(f(x)\) als gleich. Hier gilt der Satz: \emph{Damit \(f(x)\) lauter reelle und voneinander verschiedene Wurzeln hat, ist hinreichend und notwendig, daß eine Hauptminorenreihe \Go{or-eq-628-21}{(21)} der Determinante \Go{or-eq-629-22}{(22)} aus lauter positiven Gliedern besteht.} Die Wurzeln von \(f'(x)\) sind dann nach dem Rolleschen Satze gleichfalls einfach und liegen in den \((n-1)\) durch die Wurzeln von \(f(x)\) gebildeten Intervallen (vgl. \Go{or-f-FR1-204}{S. 204} ff.).

\Head{\SecKey{2.2-s5}\HeadMark{2.2-h630}{§ 5. Satz von Kronecker}§ 5. Satz von Kronecker.}
Die Aufgabe, die Anzahl der Wurzeln einer reellen Gleichung \(f(x)=0\) in einem gegebenen Intervall der reellen Achse abzuzählen, kann dahin verallgemeinert werden, bei einer beliebigen Gleichung \(f(z)=0\) mit reellen oder komplexen Koeffizienten die Anzahl der Wurzeln in einem gegebenen \NFolio{FR1}{227}Bereiche in der Ebene der komplexen Variablen \(z\) zu bestimmen. Diese Aufgabe wird gelöst durch eine Theorie von \Sp{Kronecker}, in deren Mittelpunkt der Begriff der \emph{„Charakteristik“} eines Systems von \((n+1)\) Funktionen mit \(n\) Variablen steht\Fn{Vgl. die beiden Abhandlungen von \Sp{Kronecker} „Über Systeme von Funktionen mehrerer Variablen“ in den Berliner Monatsberichten von 1869.}. Für den vorliegenden Zweck kommt nur der Fall \(n=2\) in Betracht.

Wir setzen \(z=x+iy\) und verstehen unter \(\varphi(x,y)\), \(\psi(x,y)\), \(\chi(x,y)\) drei reelle Funktionen der reellen Variablen \(x\), \(y\), die mit ihren partiellen Ableitungen erster Ordnung \(\varphi_x'\), \(\varphi_y'\), \(\psi_x'\), \(\cdots\), \(\chi_y'\) für alle endlichen \(x\), \(y\) eindeutig und stetig seien. Durch die Gleichungen:
\[\varphi(x,y)=0,\quad \psi(x,y)=0,\quad \chi(x,y)=0\tag{1}\]
sollen drei Kurven \(k_\varphi\), \(k_\psi\), \(k_\chi\) dargestellt sein, die ganz im Endlichen verlaufen\Fn{Diese Bedingung wird unten leicht beseitigt werden.}, und es sollen zu beiden Seiten der einzelnen Kurve die Werte der zugehörigen Funktion von entgegengesetzten Vorzeichen sein. Jede Kurve zerlegt die Ebene in zwei oder mehrere Stücke. Diejenigen Stücke, in denen \(\varphi\) positiv ist, fassen wir als Bereich \(\Phi_+\) zusammen, die übrigen als Bereich \(\Phi_-\), und wir gebrauchen die Bezeichnungen \(\Psi_+\), \(\Psi_-\) und \(X_+\), \(X_-\) im entsprechenden Sinne. Jeder Kurve verleihen wir einen bestimmten Richtungssinn in der Art, daß beim Durchlaufen der Kurve in dem ein für allemal vorgeschriebenen Sinne stets der Bereich mit dem negativen Index zur Linken liegt. Auch beim Auftreten von mehrfachen Punkten ist dann niemals zweifelhaft, in welcher Richtung irgend ein Stück einer Kurve zu durchlaufen ist. Keine Kurve soll durch einen mehrfachen Punkt einer anderen hindurchlaufen, und es soll keinen Punkt geben, durch den alle drei Kurven zugleich hindurchlaufen.

\Figs{\OneFig{FR1_227.2}{2}}
In \Go{or-fig-FR1_227.2}{Fig. 2} ist ein kleines Stückchen der Kurve \(k_\varphi\) dargestellt mit der Tangente \(t\) und der Normale \(n\) eines Punktes \(P\). Die Bogenlänge \(s\) der Kurve werde in der vorgeschriebenen Richtung der Kurve wachsend gerechnet. Die Tangente, in der gleichen Richtung genommen, bilde mit der positiven \(x\)-Achse den Winkel \(\alpha\). Dann bildet die nach \(\Phi_+\) gerichtete Normale gegen die positive \(x\)-Achse den Winkel \(\alpha-\frac{\pi}{2}\) Beschreiben wir von \(P\) in der Richtung der Kurve \(k_\varphi\) ein Bogendifferential \(ds\), so gilt für die Koordinatendifferentiale und das totale Differential \(d\varphi\) von \(\varphi(x,y)\):
\[\frac{dx}{ds}=\cos\alpha,\quad \frac{dy}{ds}=\sin\alpha,\quad d\varphi=\varphi_x'dx+\varphi_y'dy=0,\tag{2}\]
woraus sich:
\[\cos\alpha:\sin\alpha=-\varphi_y':\varphi_x'\tag{3}\] \NFolio{FR1}{228}und also mit positiv genommener Quadratwurzel:
\[\EqKey{or-eq-634-4}\frac{dx}{ds}=\cos\alpha=\mp\frac{\varphi_y'}{\sqrt{\varphi_x'^{2}+\varphi_y'^{2}}},\quad \frac{dy}{ds}=\sin\alpha=\pm\frac{\varphi_x'}{\sqrt{\varphi_x'^{2}+\varphi_y'^{2}}}\tag{4}\]
ergibt. Zur Bestimmung des Vorzeichens beschreiben wir vom Punkte \(P\) auf der Normalen \(n\) nach der Seite \(\Phi_+\), d. h. in der Richtung wachsender Werte \(\varphi(x,y)\) ein Differential \(dn\), dem die Differentiale \(dx'\), \(dy'\) der Koordinaten entsprechen mögen. Dann gilt:
\[\frac{dx'}{dn}=\sin\alpha,\quad \frac{dy'}{dn}=-\cos\alpha,\quad d\varphi=\varphi_x'dx'+\varphi_y'dy'>0\]
und also, da \(dn>0\) ist:
\[\varphi_x'\cdot\sin\alpha-\varphi_y'\cos\alpha>0.\]
Trägt man die Ausdrücke \Go{or-eq-634-4}{(4)} für \(\sin\alpha\) und \(\cos\alpha\) ein, so folgt mit Rücksicht auf den positiven Wert der Quadratwurzel:
\[\pm(\varphi_x'^{2}+\varphi_y'^{2})>0.\]
Es gelten also die oberen Zeichen:
\[\EqKey{or-eq-634-5}\frac{dx}{ds}=-\frac{\varphi_y'}{\sqrt{\varphi_x'^{2}+\varphi_y'^{2}}},\quad \frac{dy}{ds}=\frac{\varphi_x'}{\sqrt{\varphi_x'^{2}+\varphi_y'^{2}}}.\tag{5}\]

Wir nehmen an, daß die durch das Symbol \([\varphi,\psi]\) zu bezeichnende Funktionaldeterminante:
\[[\varphi,\psi]=\varphi_x'\psi_y'-\varphi_y'\psi_x'\tag{6}\]
der beiden Funktionen \(\varphi(x,y)\), \(\psi(x,y)\) in keinem Schnittpunkte der beiden Kurven \(k_\varphi\), \(k_\psi\) verschwinde\Fn{Da die eine Kurve nicht durch etwaige mehrfache Punkte der anderen Kurve hindurchlaufen sollte, so würde nur noch weiter zu fordern sein, daß beide Kurven sich nirgends berühren. Bei den unten wirklich zur Verwendung kommenden Kurven ist die Forderung des Textes erfüllt.}, und daß dasselbe von den Funktionaldeterminanten \([\psi,\chi]\) und \([\chi,\varphi]\) in bezug auf ihre Kurvenpaare gilt. Das Symbol \(\operatorname{sgn}\) gebrauchen wir genauer in dem Sinne, daß wir \(\operatorname{sgn}(a)=\pm 1\) setzen, je nachdem die von \(0\) verschiedene reelle Zahl \(a\) positiv oder negativ ist.

Durchläuft man nun \(k_\varphi\) in der vorgeschriebenen Richtung, so gilt an der einzelnen Schnittstelle mit \(k_\psi\) zufolge \Go{or-eq-634-5}{(5)}:
\[d\psi=\psi_x'dx+\psi_y'dy=[\varphi,\psi]\frac{ds}{\sqrt{\varphi_x'^{2}+\varphi_y'^{2}}}\]
und also:
\[\operatorname{sgn}(d\psi)=\operatorname{sgn}([\varphi,\psi]),\tag{7}\]
so daß man daselbst aus dem Bereiche \(\Psi_-\) nach \(\Psi_+\) oder aus \(\Psi_+\) nach \(\Psi_-\) gelangt, je nachdem \(\operatorname{sgn}([\varphi,\psi])\) gleich \(+1\) oder \(-1\) ist. Dabei folgt beim Durchlaufen von \(k_\varphi\) auf einen Schnittpunkt mit \(\operatorname{sgn}([\varphi,\psi])=+1\) \NFolio{FR1}{229}stets ein solcher mit \(\operatorname{sgn}([\varphi,\psi])=-1\) und umgekehrt. Bei jedem geschlossenen Umlaufe, den wir auf \(k_\varphi\) ausführen, muß nun offenbar:
\[\EqKey{or-eq-636-8}\sum\operatorname{sgn}([\varphi,\psi])=0\tag{8}\]
gelten, wo sich die Summe auf die durchlaufenen Schnittpunkte mit \(k_\psi\) bezieht; denn man mündet ja wieder in einem Punkte von \(\Psi_+\), wenn man etwa von einem Punkte dieses Bereiches ausgeht. Die gesamte einmalige Durchlaufung von \(k_\varphi\) setzt sich aus einer Anzahl solcher geschlossener Umläufe zusammen\Fn{\(k_\varphi\) zerlegt die Ebene in eine Anzahl von Bereichen. Die Umlaufung des einzelnen Bereiches setzt sich offenbar aus einer Anzahl geschlossener Umläufe zusammen. Umläuft man alle diese Bereiche, so hat man \(k_\varphi\) gerade zweimal vollständig durchlaufen.}. Also gilt die Gleichung \Go{or-eq-636-8}{(8)} auch für die gesamte Durchlaufung von \(k_\varphi\). Übrigens bezieht sich der Satz schließlich nur noch auf die Schnittpunkte von \(k_\varphi\) und \(k_\psi\) und hat mit der Durchlaufung der Kurve \(k_\varphi\) nichts mehr zu tun: \emph{Die Summe aller Signa \(\operatorname{sgn}([\varphi,\psi])\), bezogen auf die gesamten Schnittpunkte von \(k_\varphi\) und \(k_\psi\), verschwindet.} Der Satz möge durch die Gleichung zum Ausdruck gebracht werden:
\[\EqKey{or-eq-636-9}\sum_{\varphi,\psi}\operatorname{sgn}([\varphi,\psi])=0.\tag{9}\]

Die aus \(k_\psi\) und \(k_\chi\), zusammengenommen, bestehende Kurve der Gleichung \(\psi\cdot\chi=0\) werde kurz \(k_{\psi\chi}\) genannt. Die Funktionaldeterminante von \(\varphi\) und \(\psi\cdot\chi\) berechnet sich so:
\[[\varphi,\psi\chi]=[\varphi,\psi]\chi-[\chi,\varphi]\psi.\tag{10}\]
Sie verschwindet wieder in keinem Schnittpunkte der beiden Kurven \(k_\varphi\) und \(k_{\psi\chi}\). Handelt es sich nämlich etwa um einen Schnittpunkt von \(k_\varphi\) mit dem Bestandteile \(k_\psi\) von \(k_{\psi\chi}\), so gilt hier:
\[\psi=0,\quad \chi\neq 0,\quad [\varphi,\psi]\neq 0.\]
Auch unmittelbar ist einleuchtend, daß die oben über das Kurvenpaar \(k_\varphi\), \(k_\psi\) gemachten Voraussetzungen auch vom Paare \(k_\varphi\), \(k_{\psi\chi}\) erfüllt werden. Also gilt zufolge des Satzes \Go{or-eq-636-9}{(9)} auch für alle Schnittpunkte von \(k_\varphi\) mit \(k_{\psi\chi}\) die Gleichung:
\[\EqKey{or-eq-637-11}\sum_{\varphi,\psi\chi}\operatorname{sgn}([\varphi,\psi\chi])=\sum_{\varphi,\psi\chi}\operatorname{sgn}([\varphi,\psi]\chi-[\chi,\varphi]\psi)=0.\tag{11}\]

Diese Punkte bestehen aus dem System der Schnittpunkte von \(k_\varphi\) und \(k_\psi\), sowie dem System der Schnittpunkte von \(k_\varphi\) und \(k_\chi\). Da in den Punkten des ersten Systems \(\psi\) verschwindet, in denen des zweiten aber \(\chi\), so folgt aus \Go{or-eq-637-11}{(11)}:
\[\sum_{\varphi,\psi}\operatorname{sgn}([\varphi,\psi]\chi)=\sum_{\chi,\varphi}\operatorname{sgn}([\chi,\varphi]\psi),\tag{12}\] \NFolio{FR1}{230}wo sich die Summen wieder auf die Schnittpunkte der Kurven beziehen, deren zugehörige Funktionen unter dem Summenzeichen angeschrieben sind. Da man auf entsprechendem Wege zur Gleichung:
\[\sum_{\chi,\varphi}\operatorname{sgn}([\chi,\varphi]\psi)=\sum_{\psi,\chi}\operatorname{sgn}([\psi,\chi]\varphi)\]
gelangt, so besteht die Gleichung:
\[\EqKey{or-eq-638-13}\sum_{\varphi,\psi}\operatorname{sgn}([\varphi,\psi]\chi)=\sum_{\chi,\varphi}\operatorname{sgn}([\chi,\varphi]\psi)=\sum_{\psi,\chi}\operatorname{sgn}([\psi,\chi]\varphi).\tag{13}\]

Um dieses für unsere Betrachtung grundlegende Ergebnis leicht aussprechen zu können, zerlege man das System der Schnittpunkte von \(k_\varphi\) und \(k_\psi\), auf das sich die erste Summe bezieht, erneut in zwei Teilsysteme, je nachdem die Punkte dem Gebiete \(X_+\) oder \(X_-\) angehören. Dann läßt sich die erste Summe \Go{or-eq-638-13}{(13)} entsprechend so zerlegen:
\[\sum_{\varphi,\psi}\operatorname{sgn}([\varphi,\psi]\chi)=\sum_{\varphi,\psi}^{\chi>0}\operatorname{sgn}([\varphi,\psi])-\sum_{\varphi,\psi}^{\chi<0}\operatorname{sgn}([\varphi,\psi]),\tag{14}\]
wo sich dann eben die beiden Glieder rechts auf die Gebiete mit \(\chi>0\) bzw. \(\chi<0\) beziehen. Nun besteht aber zufolge \Go{or-eq-636-9}{(9)} die Gleichung:
\[\sum_{\varphi,\psi}^{\chi>0}\operatorname{sgn}([\varphi,\psi])+\sum_{\varphi,\psi}^{\chi<0}\operatorname{sgn}([\varphi,\psi])=0,\]
so daß wir:
\[\sum_{\varphi,\psi}\operatorname{sgn}([\varphi,\psi]\chi)=2\sum_{\varphi,\psi}^{\chi>0}\operatorname{sgn}([\varphi,\psi])=-2\sum_{\varphi,\psi}^{\chi<0}\operatorname{sgn}([\varphi,\psi])\tag{15}\]
als eine weitere grundlegende Gleichung gewinnen.

Aus ihr geht hervor, \emph{daß die unter \Go{or-eq-638-13}{(13)} auf drei Arten dargestellte Zahl stets gerade ist.} Die negativ genommene Hälfte dieser Zahl bezeichnet nun \Sp{Kronecker} als \emph{„Charakteristik“ des Funktionssystems \(\varphi\), \(\psi\), \(\chi\).} Wir wollen als Symbol für diese Zahl \(K(\varphi,\psi,\chi)\) oder kurz \(K\) benutzen. Als Satz von \Sp{Kronecker} wollen wir dann die Tatsache benennen, \emph{daß sich die Charakteristik \(K(\varphi,\psi,\chi)\) immer zu dem gleichen Zahlwerte berechnet, welche von den neun folgenden Regeln:}
\[-2K=\sum_{\varphi,\psi}\operatorname{sgn}([\varphi,\psi]\chi)=\sum_{\chi,\varphi}\operatorname{sgn}([\chi,\varphi]\psi)=\sum_{\psi,\chi}\operatorname{sgn}([\psi,\chi]\varphi),\tag{16}\]
\[\EqKey{or-eq-640-17}\left\{\begin{aligned}+K&=\sum_{\varphi,\psi}^{\chi<0}\operatorname{sgn}([\varphi,\psi])=\sum_{\psi,\chi}^{\varphi<0}\operatorname{sgn}([\psi,\chi])=\sum_{\chi,\varphi}^{\psi<0}\operatorname{sgn}([\chi,\varphi]),\\ -K&=\sum_{\varphi,\psi}^{\chi>0}\operatorname{sgn}([\varphi,\psi])=\sum_{\psi,\chi}^{\varphi>0}\operatorname{sgn}([\psi,\chi])=\sum_{\chi,\varphi}^{\psi>0}\operatorname{sgn}([\chi,\varphi])\end{aligned}\right.\tag{17}\]
\emph{man auch ihrer Berechnung zugrunde legen mag.}

Durch den Kroneckerschen Satz ist eine Gesetzmäßigkeit erkannt, die die gegenseitige Lage der drei Kurven zueinander beherrscht. Die Charakteristik läßt sich z. B. entsprechend dem ersten Gesetze \Go{or-eq-640-17}{(17)} so erklären: \(K\) ist gleich der Anzahl der im Bereiche \(X_-\) gelegenen „Eintrittsstellen“ \NFolio{FR1}{231}der Kurve \(K_\varphi\Sic{63}\) in das Gebiet \(\Psi_+\), vermindert um die Anzahl der „Austrittsstellen“ aus dem Gebiete \(\Psi_+\). Diese Differenz ist dann nach dem Kroneckerschen Satze z. B. gleich der Anzahl der im Gebiete \(\Psi_+\Sic{64}\) gelegenen Eintrittsstellen der Kurve \(k_\chi\) in den Bereich \(\Phi_+\), vermindert um die in \(\Psi_+\Sic{65}\) gelegenen Austrittsstellen von \(k_\chi\) aus \(\Phi_+\).

Daß wir hier mit dem analytischen Hilfsmittel der Funktionaldeterminanten arbeiten, hat eine rein äußerliche Bedeutung. Sie dienen uns nur dazu, vermöge ihres Vorzeichens darüber zu entscheiden, ob es sich bei unseren Kurven um Eintrittsstellen oder Austrittsstellen aus Bereichen handelt. Die besondere analytische Natur der Funktionen \(\varphi\), \(\psi\), \(\chi\) spielt beim Kroneckerschen Satze keine Rolle. Dieser Satz betrifft einzig die gegenseitigen „Lagenbeziehungen“ dreier nur aus geschlossenen Zügen bestehenden Kurven. Es ist demnach auch statthaft, die Kurven irgendwelchen stetigen Veränderungen zu unterziehen, wenn dabei nur keine Schnittpunkte der Kurven miteinander verloren oder gewonnen werden, und wenn der einzelne Schnittpunkt den Gebieten, denen er anfänglich angehört, erhalten bleibt.

Man kann sich schließlich auch noch von der beschränkenden Annahme frei machen, daß keine der drei Kurven ins Unendliche laufen sollte. In der Tat wollen wir mit Rücksicht auf die gleich zu vollziehenden Anwendungen zulassen, daß \(k_\varphi\) und \(k_\psi\) ins Unendliche laufen. Der Auffassung der Funktionentheorie folgend, sprechen wir von \emph{einem} Punkte \(\infty\) der \(z\)-Ebene, an den sich etwa \(\lambda\) Stücke des Bereiches \(\Phi_+\) und zwischen ihnen eingelagert ebenso viele Stücke von \(\Phi_-\) heranziehen. Die Kurve \(k_\varphi\) zieht dann mit \(2\lambda\) Ästen ins Unendliche, von denen je zwei aufeinanderfolgende ein Stück \(\Phi_+\) oder \(\Phi_-\) eingrenzen. Man denke jetzt einen Kreis um den Nullpunkt der \(z\)-Ebene gelegt, der so groß gewählt sein soll, daß die ganz im Endlichen verlaufende Kurve \(k_\chi\) und ebenso alle im Endlichen liegenden Schnittpunkte von \(k_\varphi\) und \(k_\psi\) in diesem Kreise liegen. Es werden dann nur die \(2\lambda\) Äste von \(k_\varphi\) in das Äußere des Kreises hineinziehen und etwa vorliegende \(2\mu\) Äste von \(k_\psi\)\Fn{Es sei auf das im nächsten Paragraphen zur Sprache kommende Beispiel hingewiesen.}. Wir wollen jetzt, zunächst die Kurve \(k_\varphi\) betreffend, die \(\lambda\) etwa den Stücken \(\Phi_-\) angehörenden Bogen jenes Kreises der Kurve \(k_\varphi\) hinzufügen, dafür aber alle außerhalb des Kreises verlaufenden Äste fortnehmen. Auf diese Weise haben wir eine ganz im Endlichen verlaufende Kurve \(k_\varphi\), die wieder geschlossen ist, erhalten. Läuft auch \(k_\psi\) in das Unendliche, so wolle man mit dieser Kurve genau so verfahren, wobei man zweckmäßig mit einem Kreise arbeitet, der den eben benutzten noch umfaßt. Auf das so abgeänderte Kurvensystem ist dann der Kroneckersche Satz anwendbar.

\Head{\SecKey{2.2-s6}\HeadMark{2.2-h644}{§ 6. Abzählung komplexer Wurzeln in einem Bereiche}§ 6. Abzählung komplexer Wurzeln in einem Bereiche.}
Das Problem der Abzählung der Wurzeln einer algebraischen Gleichung \(f(z)=0\) des Grades \(n\) kann nun auf Grund des Kroneckerschen Satzes behandelt werden. Die Koeffizienten von \(f(z)\) seien beliebige komplexe \NFolio{FR1}{232}Zahlen, der Koeffizient \(a_0\) des höchsten Gliedes sei gleich \(1\) gesetzt. Wir denken \(f(z)\) so hergerichtet, daß diese Funktion zu ihrer Ableitung \(f'(z)\) teilerfremd ist, so daß also die Gleichung \(f(z)=0\) nur einfache Wurzeln hat. Man schreibe \(z=x+iy\) und setze unter Trennung der reellen und imaginären Bestandteile:
\[\EqKey{or-eq-645-1}f(z)=\varphi(x,y)+i\psi(x,y),\tag{1}\]
wo alsdann \(\varphi(x,y)\) und \(\psi(x,y)\) reelle ganze rationale Funktionen \(n^{\text{ten}}\) Grades der reellen Variablen \(x\), \(y\) sind.

Differenziert man die Gleichung \Go{or-eq-645-1}{(1)} partiell nach \(x\) und \(y\), so folgt:
\[f'(z)=\varphi_x'+i\psi_x',\quad if(z)\Sic{66}=\varphi_y'+i\psi_y',\tag{2}\]
woraus man die Folgerungen zieht\Fn{Es handelt sich hier um die Cauchy-Riemannschen Differentialgleichungen der Funktionentheorie.}:
\[\varphi_x'=\psi_y',\quad \varphi_y'=-\psi_x'.\tag{3}\]
Die Funktionaldeterminante \([\varphi,\psi]\) stellt sich hier so dar:
\[[\varphi,\psi]=\varphi_x'\psi_y'-\varphi_y'\psi_x'=\varphi_x'^{2}+\varphi_y'^{2},\tag{4}\]
ist also für keinen endlichen Punkt \(x\), \(y\) negativ und nur dann gleich \(0\) wenn alle vier Ableitungen \(\varphi_x'\), \(\varphi_y'\), \(\psi_x'\), \(\psi_y'\) zugleich verschwinden. Dies findet an den Nullstellen von \(f'(z)\) statt, und da an der einzelnen solchen Stelle \(f(z)\neq 0\) gilt und also \(\varphi(x,y)\) und \(\psi(x,y)\) nicht zugleich verschwinden, so gilt der Satz: \emph{In den Schnittpunkten der beiden Kurven \(k_\varphi\) und \(k_\psi\) ist die Funktionaldeterminante \([\varphi,\psi]\) stets positiv.} Im Endlichen wird deshalb weder eine dieser beiden Kurven durch einen etwaigen mehrfachen Punkt der anderen hindurchlaufen noch kann eine Berührung beider Kurven eintreten.

Daß die beiden Kurven \(k_\varphi\) und \(k_\psi\) allen Vorbedingungen des Kroneckerschen Satzes entsprechen, geht aus den einfachsten Grundsätzen der Theorie der konformen Abbildungen hervor. Wir gehen hierauf nicht ausführlich ein, da die Entwicklung aus dem übrigens rein algebraischen Charakter unserer Darstellung herausfallen würde. Nur der Verlauf der beiden Kurven im Unendlichen muß genauer festgestellt werden, da diese Verhältnisse für die weitere Überlegung grundlegend werden.

Man führe neben rechtwinkligen Koordinaten noch Polarkoordinaten mit dem Nullpunkte als Pol und der positiven \(x\)-Achse als Polarachse ein und schreibe:
\[z=x+iy=re^{\vartheta i},\quad a_k=|a_k|e^{\alpha_ki}.\]
Dann gilt:
\[f(z)=r^{n}e^{n\vartheta i}+|a_1|r^{n-1}e^{((n-1)\vartheta+\alpha_1)i}+\cdots+|a_n|e^{\alpha_ni},\]
und man findet für \(\varphi\) und \(\psi\) die Darstellungen:
\[\EqKey{or-eq-648-5}\left\{\begin{aligned}\varphi&=r^{n}\cos n\vartheta+|a_1|r^{n-1}\cos\left((n-1)\vartheta+\alpha_1\right)+\cdots+|a_n|\cos\alpha_n,\\ \psi&=r^{n}\sin n\vartheta+|a_1|r^{n-1}\sin\left((n-1)\vartheta+\alpha_1\right)+\cdots+|a_n|\sin\alpha_n,\end{aligned}\right.\tag{5}\] \NFolio{FR1}{233}woraus sich für die Ableitungen nach \(\vartheta\) berechnet:
\[\EqKey{or-eq-648-6}\left\{\begin{aligned}\frac{\partial\varphi}{\partial\vartheta}&=-nr^{n}\sin n\vartheta-(n-1)|a_1|r^{n-1}\sin\left((n-1)\vartheta+\alpha_1\right)-\cdots,\\ \frac{\partial\psi}{\partial\vartheta}&=+nr^{n}\cos n\vartheta+(n-1)|a_1|r^{n-1}\cos\left((n-1)\vartheta+\alpha_1\right)+\cdots.\end{aligned}\right.\tag{6}\]
Wir wählen einen Wert \(R\) des Radiusvektor so groß, daß für alle \(\vartheta\), für die die im höchsten Gliede einer der Formeln \Go{or-eq-648-5}{(5)}, \Go{or-eq-648-6}{(6)} stehende Funktion \(\cos n\vartheta\) bzw. \(\sin n\vartheta\) absolut nicht kleiner als \(\frac{1}{\sqrt{2}}\) ist, das höchste Glied das Vorzeichen der links stehenden Funktion liefert, sobald \(r\geqq R\) ist. Wir untersuchen dann \(\varphi\) und \(\psi\) auf einem beliebigen Kreise mit einem Radius \(r>R\). Auf diesem Kreise markieren wir uns die \(4n\) Punkte der Amplituden:
\[\vartheta_0=\frac{\pi}{4n},\quad 3\vartheta_0,\quad 5\vartheta_0,\quad 7\vartheta_0,\quad \cdots,\quad (8n-1)\vartheta_0,\]
die die Peripherie in \(4n\) gleich lange Intervalle zerlegen. Nun gilt für das erste Intervall \((\vartheta_0,3\vartheta_0)\):
\[\begin{aligned}\operatorname{sgn}\left(\varphi(\vartheta_0)\right)&=+,\quad \operatorname{sgn}\left(\varphi(3\vartheta_0)\right)=-1,\\ \operatorname{sgn}\left(\psi(\vartheta)\right)&=+,\quad \operatorname{sgn}\left(\frac{\partial\varphi(\vartheta)}{\partial\vartheta}\right)=-,\quad \vartheta_0\leqq\vartheta\leqq 3\vartheta_0.\end{aligned}\]
Also hat \(\varphi(\vartheta)\) im Intervall \((\vartheta_0,3\vartheta_0)\) einen einfachen Nullpunkt und geht daselbst bei wachsendem \(\vartheta\) von positiven zu negativen Werten, während \(\psi(\vartheta)\) im ganzen Intervall positiv ist. Für das zweite Intervall \(3\vartheta_0\leqq\vartheta\leqq 5\vartheta_0\) bestätigt man leicht:
\[\begin{aligned}\operatorname{sgn}\left(\psi(3\vartheta_0)\right)&=+,\quad \operatorname{sgn}\left(\psi(5\vartheta_0)\right)=-,\\ \operatorname{sgn}\left(\varphi(\vartheta)\right)&=-,\quad \operatorname{sgn}\left(\frac{\partial\psi(\vartheta)}{\partial\vartheta}\right)=-,\end{aligned}\]
so daß jetzt \(\varphi(\vartheta)\) negativ bleibt, während \(\psi(\vartheta)\) abnehmend durch einen Nullpunkt hindurchläuft. Man wird diese Betrachtung leicht fortsetzen: Im dritten Intervall läuft \(\varphi\), nunmehr wieder wachsend, durch einen Nullpunkt hindurch, im vierten ebenso \(\psi\) usw. Wir finden also das Ergebnis: \emph{Über den Kreis des Radius \(R\) hinaus senden die beiden Kurven \(k_\varphi\) und \(k_\psi\) je \(2n\) Äste in das Unendliche, die sich außerhalb dieses Kreises im Endlichen weder schneiden noch berühren.}

Man wolle nun mit den Kurven außerhalb des fraglichen Kreises die am Schlusse des vorigen Paragraphen vorgezeichnete Abänderung vornehmen. Das Sachverhältnis ist sofort, und zwar für beliebiges \(n\) aus der für den Fall \(n=3\) gezeichneten \Go{or-fig-FR1_234.3}{Fig. 3} (\Go{or-f-FR1-234}{S. 234}) zu ersehen. Die abgeänderten Kurven sind stark ausgezogen, und ihr Richtungssinn ist durch Pfeile angedeutet. Die Bereiche \(\Phi_-\) und \(\Psi_-\) hat man der Vorschrift gemäß beim Durchlaufen der Kurven zur linken Hand.

\NFolio{FR1}{234}Nehmen wir jetzt als Kurve \(k_\chi\) den Kreis:
\[\EqKey{or-eq-650-7}\chi(x,y)=x^{2}+y^{2}-R^{2}=0,\tag{7}\]
so ist der Bereich \(X_-\) das Kreisinnere. Alle Wurzeln der Gleichung \(f(z)=0\) gehören diesem Bereiche an und werden einfach von den Schnittpunkten der Kurven \(k_\varphi\) und \(k_\psi\) geliefert. Da in jedem Schnittpunkte \(\operatorname{sgn}([\varphi,\psi])=+1\) ist, \emph{so ist nach der ersten Gleichung \Go{or-eq-640-17}{(17)}, \Go{or-f-FR1-230}{S. 230}, die Charakteristik \(K\) gleich der Anzahl der Wurzeln unserer Gleichung \(f(z)=0\).} Im Bereiche \(X_+\) liegen \(n\) Schnittpunkte der abgeänderten Kurven \(k_\varphi\) und \(k_\psi\) (vgl. \Go{or-fig-FR1_234.3}{Fig. 3}), und zwar handelt es sich für die Durchlaufung der Kurve \(k_\varphi\) um lauter „Austrittsstellen“ aus \(\Psi_+\), so daß hier jedesmal \(\operatorname{sgn}([\varphi,\psi])=-1\) ist. Durch Heranziehung der vierten Regel \Go{or-eq-640-17}{(17)} findet sich also \(K=n\). \emph{Der Fundamentalsatz der Algebra, daß die Gleichung \(n^{\text{ten}}\) Grades \(f(z)=0\) stets \(n\) Wurzeln hat, ist damit aufs neue bewiesen}\Fn{Es handelt sich hier um die Erwägungen, die \Sp{Gauß} in seiner Dissertation (Helmstedt 1799) seinem Beweise des Fundamentalsatzes zugrunde gelegt hat.}. Andere Regeln \Go{or-eq-640-17}{(17)} zur Bestimmung von \(K\) müssen natürlich das gleiche Ergebnis liefern. Wählen wir z. B. die dritte Regel \Go{or-eq-640-17}{(17)}, so handelt es sich um die Schnittpunkte des Kreises \(k_\chi\) mit der Kurve \(k_\varphi\), die im Bereiche \(\Psi_-\) liegen. Man liest aus \Go{or-fig-FR1_234.3}{Fig. 3} ab, daß es sich um \(n\) „Eintrittsstellen“ handelt, so daß sich \(K=n\) ergibt.

\Figs{\OneFig{FR1_234.3}{3}}
Verfolgt man irgend ein in \(X_-\) eintretendes Stück von \(k_\varphi\), so muß diese Kurve sich bereits nach einem einzigen Schnittpunkte mit \(k_\psi\) wieder dem Kreise \(k_\chi\) zuwenden, und dasselbe Sachverhältnis muß bei \(k_\psi\) vorliegen. Es folgt dies aus dem Umstande, daß längs der einzelnen Kurve auf einen Schnittpunkt mit positivem \([\varphi,\psi]\) stets ein solcher mit \(\operatorname{sgn}([\varphi,\psi)]\Sic{67}=-1\) folgen muß. Im Innern von \(k_\chi\) liegen aber \emph{nur} Punkte mit \([\varphi,\psi]>0\) und draußen nur solche mit \([\varphi,\psi]<0\). Unter Rückkehr zu den noch nicht abgeänderten Kurven \(k_\varphi\), \(k_\psi\) kann man auch sagen: \emph{Der einzelne Zweig einer dieser beiden Kurven hat nur einen einzigen im Endlichen gelegenen Schnittpunkt mit der anderen Kurve.}

Das Problem, die Anzahl der komplexen Wurzeln von \(f(z)\) in einem vorgelegten Bereiche abzuzählen, ist nun auf Grund des Kroneckerschen Satzes folgender Behandlung fähig: Da außerhalb des Kreises \Go{or-eq-650-7}{(7)} und auf diesem keine Wurzeln vorkommen, so denken wir den Bereich im Innern jenes Kreises. Er sei von einem einzigen in sich zurücklaufenden Kurvenzuge umrandet, der als Kurve \(k_\chi\) benutzt werde. Das Bereichinnere \NFolio{FR1}{235}sei das Gebiet \(X_-\). Wir denken für die Kurve \(k_\chi\) eine Parameterdarstellung:
\[x=\lambda(t),\quad y=\mu(t)\tag{8}\]
gegeben in der Art, daß wir \(k_\chi\) in der vorgeschriebenen Richtung gerade einmal vollständig beschreiben, wenn \(t\) von \(-\infty\) bis \(+\infty\) läuft\Fn{Ist z. B. die Kurve \(k_\chi\) ein Kreis des Radius \(r\) um den Punkt der Koordinaten \(x=\alpha\), \(y=\beta\), so setze man: \[x=\alpha+r\frac{1-t^{2}}{1+t^{2}},\quad y=\beta+r\frac{2t}{1+t^{2}},\] um eine solche Darstellung zu erzielen.}. \emph{Dann ist nach der ersten Regel \Go{or-eq-640-17}{(17)}, \Go{or-f-FR1-230}{S. 230}, die Charakteristik gleich der Anzahl der Schnittpunkte von \(k_\varphi\) und \(k_\psi\) in \(X_-\), d. h. gleich der Anzahl der Wurzeln von \(f(z)\) im vorgelegten Bereiche.}

Andererseits können wir die Charakteristik \(K\) auch so darstellen:
\[K=\sum_{\chi,\varphi}^{\psi<0}\operatorname{sgn}([\chi,\varphi])\]
und also durch eine allein längs der Kurve \(k_\chi\) auszuführende Untersuchung berechnen. Wir gelangen zu dem Satze: \emph{Die Anzahl der Wurzeln von \(f(z)\) im vorgelegten Bereiche ist gleich der Anzahl der im Gebiete \(\Psi_{-1}\Sic{68}\) gelegenen Eintrittsstellen von \(k_\chi\) in \(\Phi_+\), vermindert um die Anzahl der in \(\Psi_{-1}\Sic{69}\) gelegenen Austrittsstellen von \(k_\chi\) aus \(\Phi_+\).} Durch Einführung von \(t\) gelangt man an Stelle von \(k_\chi\) zur „reellen \(t\)-Achse“, die mit wachsendem \(t\) zu durchlaufen ist. Hier hat man dann zunächst durch Anwendung früherer Regeln die Lage der reellen Wurzeln der Funktion \(\varphi\left(\lambda(t),\mu(t)\right)\) und bei der einzelnen Wurzel die Vorzeichen der Funktion \(\psi\left(\lambda(t),\mu(t)\right)\) und der Ableitung von \(\varphi\left(\lambda(t),\mu(t)\right)\) nach \(t\) festzustellen.

\Head{\SecKey{2.2-s7}\HeadMark{2.2-h655}{§ 7. Weitere Sätze von Hurwitz}§ 7. Weitere Sätze von Hurwitz.}
\Sp{Hurwitz} hat, angeregt durch ein technisches Problem in der \Go{or-f-FR1-221}{S. 221} genannten Arbeit, die Frage beantwortet, wann eine reelle Gleichung \(n^{\text{ten}}\) Grades:
\[\EqKey{or-eq-656-1}f(z)=a_0z^{n}+a_1z^{n-1}+a_2z^{n-2}+\cdots+a_n=0,\tag{1}\]
in der wir etwa \(a_0>0\) voraussetzen, ausschließlich Wurzeln mit \emph{negativen} reellen Bestandteilen besitzt.

Wir ziehen den \Go{or-f-FR1-87}{S. 87} eingeführten Kreis des Radius \(R\) um den Nullpunkt der \(z\)-Ebene heran, innerhalb dessen alle Wurzeln von \(f(z)\) liegen. Im vorliegenden Falle sollen sie insbesondere innerhalb des durch die imaginäre Achse abgetrennten, links von dieser gelegenen Halbkreises liegen. Dieser Bereich möge als Bereich \(X_-\) gewählt werden und also sein Rand, der aus einem Halbkreise und einem Stücke der imaginären Achse besteht, die Kurve \(k_\chi\) sein. Die Funktion \(f(z)\) sei nötigenfalls durch Abtrennung ihres größten gemeinsamen Teilers mit \(f'(z)\) wieder so hergerichtet, daß sie keine mehrfache Wurzeln hat. Die Gleichung \Go{or-eq-656-1}{(1)} wird stets und nur \NFolio{FR1}{236}dann lauter Wurzeln mit negativen reellen Bestandteilen haben, wenn die zugehörige Charakteristik \(K(\varphi,\psi,\chi)\) den Wert \(n\) hat.

Man wolle nun die Charakteristik, je nachdem \(n\) gerade oder ungerade ist, in der Gestalt:
\[\EqKey{or-eq-658-2}K=-\frac{1}{2}\sum_{\chi,\varphi}\operatorname{sgn}([\chi,\varphi]\psi)\text{ oder }K=\frac{1}{2}\sum_{\chi,\psi}\operatorname{sgn}([\chi,\psi]\varphi)\tag{2}\]
darstellen. Numerieren wir die auf der Kreisperipherie oben (\Go{or-f-FR1-233}{S. 233}) abgeteilten Intervalle \((\vartheta_0,3\vartheta_0)\), \((3\vartheta_0,5\vartheta_0)\), \(\cdots\) als erstes, zweites usw. Intervall, so schneidet die imaginäre \(z\)-Achse durch das \(n^{\text{te}}\) und \(3n^{\text{te}}\) Intervall hindurch, so daß auf dem Halbkreise \(k_\chi\) neben anderen jedenfalls die \(n\) Intervalle der Nummern \(n+1\), \(n+3\), \(n+5\), \(\cdots\), \(3n-1\) ungeteilt gelegen sind. Ist \(n\) gerade, sind also die Nummern \(n+1\), \(n+3\), \(\cdots\) ungerade, so trägt jedes dieser Intervalle \emph{einen} Schnittpunkt mit \(k_\varphi\), womit dann aber auch alle Schnittpunkte des Halbkreises mit \(k_\varphi\) erschöpft sind. In jedem dieser Schnittpunkte gilt (man vgl. \Go{or-fig-FR1_234.3}{Fig. 3}, \Go{or-f-FR1-234}{S. 234}):
\[\operatorname{sgn}([\chi,\varphi]\psi)=-1,\]
so daß der Halbkreis \(k_\chi\) für die in der ersten Gleichung \Go{or-eq-658-2}{(2)} stehende Summe den Beitrag \(-n\) liefert. Ist \(n\) ungerade, sind also die Intervallnummern \(n+1\), \(n+3\), \(\cdots\) gerade, so tragen jene \(n\) Intervalle je einen Schnittpunkt mit \(k_\psi\), und man findet, wie soeben, daß der Halbkreis \(k_\chi\) jetzt den Beitrag \(n\) zur Summe in der zweiten Formel \Go{or-eq-658-2}{(2)} liefert.

Hiernach ist für die Forderung \(K=n\) hinreichend und notwendig, \emph{daß die „Gerade“ \(k_\chi\) im Falle eines geraden \(n\) für die erste Summe \Go{or-eq-658-2}{(2)} noch den Beitrag \(-n\) liefert, im Falle eines ungeraden \(n\) aber für die zweite Summe \Go{or-eq-658-2}{(2)} den Beitrag \(n\).} Nun ist aber für \(z=iy\):
\[f(iy)=a_0i^{n}y^{n}+a_1i^{n-1}y^{n-1}+\cdots+a_n,\]
so daß bei einem geraden \(n\):
\[\begin{aligned}\varphi(0,y)&=(-1)^{\frac{n}{2}}\left(a_0y^{n}-a_2y^{n-2}+a_4y^{n-4}-\cdots+(-1)^{\frac{n}{2}}a_n\right),\\ \psi(0,y)&=(-1)^{\frac{n-2}{2}}\left(a_1y^{n-1}-a_3y^{n-3}+a_5y^{n-5}-\cdots+(-1)^{\frac{n-2}{2}}a_{n-1}y\right)\end{aligned}\]
gilt, bei einem ungeraden \(n\) aber:
\[\begin{aligned}\varphi(0,y)&=(-1)^{\frac{n-1}{2}}\left(a_1y^{n-1}-a_3y^{n-3}+a_5y^{n-5}-\cdots+(-1)^{\frac{n-1}{2}}a_n\right),\\ \psi(0,y)&=(-1)^{\frac{n-1}{2}}\left(a_0y^{n}-a_2y^{n-2}+a_4y^{n-4}-\cdots+(-1)^{\frac{n-1}{2}}a_{n-1}y\right).\end{aligned}\]
Zur Abkürzung und Zusammenfassung beider Fälle schreiben wir:
\[\left\{\begin{aligned}g(y)&=a_0y^{n}-a_2y^{n-2}+a_4y^{n-4}-\cdots,\\ h(y)&=a_1y^{n-1}-a_3y^{n-3}+a_5y^{n-5}-\cdots.\end{aligned}\right.\tag{3}\]

Wir haben nun (vgl. \Go{or-f-FR1-86}{S. 86} ff.) den Kreisradius \(R\) so groß gewählt, daß für \(|y|\geqq R\) das Vorzeichen von \(g(y)\) durch das höchste Glied \(a_0y^{n}\) gegeben ist. Alle etwaigen reellen Wurzeln von \(g(y)\) liegen demgemäß im Intervall \NFolio{FR1}{237}\(-R<y<R\). Statt von den Schnittstellen der Geraden \(k_{\chi}\) mit \(k_{\varphi}\) im Falle eines geraden \(n\) bzw. mit \(k_{\psi}\) bei ungeradem \(n\) können wir demnach von den gesamten reellen Wurzeln der Gleichung \(g(y)=0\) sprechen. Man überlege jetzt zunächst, ob \(g(y)\) eine mehrfache reelle Wurzel haben kann. Eine solche tritt erstlich ein, wenn die imaginäre Achse durch einen mehrfachen Punkt von \(k_{\varphi}\) (bei geradem \(n\)) bzw. von \(k_{\psi}\) (bei ungeradem \(n\)) hindurchläuft. Der leichteren Ausdrucksweise halber nehmen wir \(n\) gerade\Fn{Bei ungeradem \(n\) hat man nur \(\varphi\) und \(\psi\) auszutauschen.} und bemerken, daß \(k_{\psi}\) durch den mehrfachen Punkt von \(k_{\varphi}\) nicht hindurchläuft, da sonst eine rein imaginäre Wurzel von \Go{or-eq-656-1}{(1)} an der fraglichen Stelle läge. Wir können demnach auch eine kleine Umgebung vom mehrfachen Punkte der Kurve \(k_{\varphi}\) eingrenzen, in die \(k_{\psi}\) nicht eintritt. Nun war oben (\Go{or-f-FR1-227}{S. 227}) vorgeschrieben, daß \(k_{\chi}\) überhaupt durch keinen mehrfachen Punkt von \(k_{\varphi}\) hindurchlaufen sollte. Also ersetzen wir die „Gerade“ \(k_{\chi}\) durch eine zur rechten Seite dicht neben der imaginären Achse laufende Parallele, die dann mindestens \emph{zwei} Schnittpunkte mit \(k_{\varphi}\) in jener Umgebung an Stelle des Doppelpunktes liefert. Diese beiden Punkte oder, falls noch mehr Schnittpunkte in jener Umgebung auftreten, zwei aufeinanderfolgende unter ihnen haben Werte \([\chi,\varphi]\) mit entgegengesetzten Vorzeichen und Werte \(\psi\) mit gleichen Vorzeichen. Wir folgern dann leicht, daß \(K<n\) bleibt. Also darf die imaginäre Achse durch keinen mehrfachen Punkt von \(k_{\varphi}\) (oder \(k_{\psi}\)) hindurchlaufen. Es könnte aber zweitens eine mehrfache reelle Wurzel von \(g(y)\) auch noch dadurch eintreten, daß \(k_{\varphi}\) von der imaginären Achse berührt wird\Fn{Wir nehmen \(n\) wieder gerade an.}. Man ziehe dann wieder die Umgebung und die Ersatzgerade \(k_{\chi}\) heran und wird, wie soeben, leicht erkennen, daß \(K\) den Wert \(n\) nicht mehr erreichen kann.

Soll demnach \(K=n\) werden, so muß die Gleichung \(n^{\text{ten}}\) Grades \(g(y)=0\) notwendig \(n\) reelle und durchweg verschiedene Wurzeln haben. Für jede Wurzel \(y\) ist dann \(h(y)\neq 0\), da sie sonst in \(z=iy\) eine rein imaginäre Wurzel von \(f(z)\) liefern würde. Damit aber diese \(n\) Wurzeln auch wirklich den Beitrag \(-n\) bzw. \(+n\) für die in Betracht kommende Summe liefern, muß in jedem Falle für die einzelne Wurzel:
\[\operatorname{sgn}\left(g'(y)h(y)\right)=+1\tag{4}\]
gelten. Da nun für zwei aufeinanderfolgende Wurzeln \(y\) die Ableitung \(g'(y)\) entgegengesetzte Vorzeichen hat, so muß dasselbe von \(h(y)\) gelten. Aber \(h(y)\) ist vom Grade \((n-1)\); also sind auch die Wurzeln von \(h(y)\) alle reell, und sie verteilen sich zu je einer auf die \((n-1)\) zwischen den Wurzeln von \(g(y)\) liegenden Intervalle. Nehmen wir noch hinzu, daß \(\operatorname{sgn}(a_1)=\operatorname{sgn}(a_0)\) ist, da \(-a_1:a_0\) die Summe der Wurzeln der Gleichung \Go{or-eq-656-1}{(1)} darstellt, so sind wir genau zu den Voraussetzungen der Sätze von \Go{or-f-FR1-225}{S. 225} ff. zurückgeführt.

Dieser Satz ermöglicht es uns demnach, die am Anfang des Paragraphen aufgeworfene Frage endgültig zu beantworten. Wir haben den Quotienten der Funktionen \(h(y)\) und \(g(y)\) nach fallenden Potenzen von \(y\) \NFolio{FR1}{238}zu entwickeln. Da unserer Annahme entsprechend \(h(y)\) eine ungerade und \(g(y)\) eine gerade Funktion ist, so lautet diese Entwicklung:
\[\EqKey{or-eq-662-5}\frac{h(y)}{g(y)}=\frac{c_1}{y}+\frac{c_3}{y^{3}}+\frac{c_5}{y^{5}}+\cdots.\tag{5}\]
Zur Bestimmung der Koeffizienten \(c\) benutzen wir den Umstand, daß das Produkt der rechten Seite von \Go{or-eq-662-5}{(5)} mit \(g(y)\) wieder die Funktion \(h(y)\) liefern muß. So gewinnt man die Gleichungen:
\[\EqKey{or-eq-662-6}\left\{\begin{aligned} a_1&=a_0c_1, \\ a_3&=-a_0c_3+a_2c_1, \\ a_5&=a_0c_5-a_2c_3+a_4c_1, \\ a_7&=-a_0c_7+a_2c_5-a_4c_3+a_6c_1, \\ &\ldots, \end{aligned}\right.\tag{6}\]
in denen die \(a\), deren Indizes \(>n\) sind, sämtlich die Zahl \(0\) bedeuten. Die \(c_1\), \(c_3\), \(c_5\), \(\cdots\) lassen sich hieraus der Reihe nach berechnen. Dafür, daß die Gleichung \Go{or-eq-656-1}{(1)} lauter Wurzeln mit negativen reellen Bestandteilen hat, ist nun nach den Darlegungen von \Go{or-f-FR1-225}{S. 225} hinreichend und notwendig, daß die quadratische Form:
\[\EqKey{or-eq-662-7}F(t_0,t_1,\cdots,t_{n-1})=\sum_{i,j}c_{1+i+j}t_it_j,\quad i,j=0,1,2,\cdots,n-1\tag{7}\]
definit und positiv ist. Da die \(c\) mit geraden Indizes verschwinden, so treten in \Go{or-eq-662-7}{(7)} nur Glieder auf, in denen die Indizes \(i\), \(j\) zugleich gerade oder zugleich ungerade sind. Die Form zerfällt also in die Summe zweier Formen, deren erste die Argumente \(t_0\), \(t_2\), \(t_4\), \(\cdots\) hat, die zweite aber die Argumente \(t_1\), \(t_3\), \(t_5\), \(\cdots\). Beide müssen definit und positiv sein. Die Diskriminanten dieser Formen sind im Falle eines geraden \(n\):
\[D'=\begin{vmatrix} c_1, & c_3, & c_5, & \cdots, & c_{n-1} \\ c_3, & c_5, & c_7, & \cdots, & c_{n+1} \\ \hdotsfor{5} \\ c_{n-1}, & c_{n+1}, & c_{n+3}, & \cdots, & c_{2n-3} \end{vmatrix},\quad D''=\begin{vmatrix} c_3, & c_5, & c_7, & \cdots, & c_{n+1} \\ c_5, & c_7, & c_9, & \cdots, & c_{n+3} \\ \hdotsfor{5} \\ c_{n+1}, & c_{n+3}, & c_{n+5}, & \cdots, & c_{2n-1} \end{vmatrix},\tag{8}\]
für ein ungerades \(n\) aber:
\[D'=\begin{vmatrix} c_1, & c_3, & c_5, & \cdots, & c_n \\ c_3, & c_5, & c_7, & \cdots, & c_{n+2} \\ \hdotsfor{5} \\ c_n, & c_{n+2}, & c_{n+4}, & \cdots, & c_{2n-1} \end{vmatrix},\quad D''=\begin{vmatrix} c_3, & c_5, & c_7, & \cdots, & c_n \\ c_5, & c_7, & c_9, & \cdots, & c_{n+2} \\ \hdotsfor{5} \\ c_n, & c_{n+2}, & c_{n+4}, & \cdots, & c_{2n-3} \end{vmatrix}.\tag{9}\]
Nach den Darlegungen von \Go{or-f-FR1-226}{S. 226} darf sich also weder für \(D'\) noch für \(D''\) eine Hauptminorenreihe mit Zeichenwechsel nachweisen lassen. Es ist aber auch bereits genug, wenn die Reihen, die wir aus den „links und oben“ stehenden Hauptminoren herstellen, frei von Zeichenwechseln sind. Sie dürfen auch kein verschwindendes Glied aufweisen, da ein solches nach \NFolio{FR1}{239}\Go{or-f-FR1-76}{S. 76} von zwei Gliedern mit entgegengesetzten Vorzeichen eingeschlossen sein würde.

Es ist nun \Sp{Hurwitz} gelungen, diese Bedingung in eine weit einfachere Gestalt zu kleiden, die die beiden Fälle eines geraden \(n\) und eines ungeraden \(n\) wieder zusammenfaßt und allein die ursprünglichen Koeffizienten \(a_0\), \(a_1\), \(\cdots\) betrifft. Wir bilden die \(\nu\)-reihige Determinante:
\[D_{\nu}=\begin{vmatrix} a_1, & a_0, & 0, & 0, & 0, & 0, & \cdots, & 0 \\ a_3, & a_2, & a_1, & a_0, & 0, & 0, & \cdots, & 0 \\ a_5, & a_4, & a_3, & a_2, & a_1, & a_0, & \cdots, & 0 \\ \hdotsfor{8} \\ a_{2\nu-1}, & a_{2\nu-2}, & a_{2\nu-3}, & a_{2\nu-4}, & a_{2\nu-5}, & & \cdots, & a_{\nu} \end{vmatrix}\tag{10}\]
wieder mit der Bestimmung, daß alle \(a\), deren Indizes \(>n\) sind, gleich \(0\) sein sollen. Der von \Sp{Hurwitz} gewonnene Satz ist dann der folgende: \emph{Die notwendige und hinreichende Bedingung dafür, daß die Gleichung} \Go{or-eq-656-1}{(1)} \emph{mit \(a_0>0\) nur Wurzeln mit negativen reellen Bestandteilen hat, ist die, daß die \(n\) Determinanten \(D_1=a_1\), \(D_2\), \(D_3\), \(\cdots\), \(D_n\) durchweg positiv sein müssen.}

In der Tat sind die Determinanten \(D_{\nu}\) gleich den mit Potenzen der positiven Zahl \(a_0\) multiplizierten Minoren von \(D'\), \(D''\). Für die ungeraden \(\nu\) erhalten wir die Minoren von \(D'\), für die geraden \(\nu\) aber die von \(D''\). Die Rechnung geht in beiden Fällen gleiche Wege. Wir führen sie hier im Falle eines geraden \(\nu\) durch und schreiben in diesem Falle genauer:
\[D_{\nu}=\begin{vmatrix} a_1, & a_0, & 0, & 0, & 0, & 0, & \cdots, & 0 \\ a_3, & a_2, & a_1, & a_0, & 0, & 0, & \cdots, & 0 \\ a_5, & a_4, & a_3, & a_2, & a_1, & a_0, & \cdots, & 0 \\ \hdotsfor{8} \\ a_{\nu-1}, & a_{\nu-2}, & a_{\nu-3}, & a_{\nu-4}, & a_{\nu-5}, & & \cdots, & a_0 \\ \hdotsfor{8} \\ a_{2\nu-1}, & a_{2\nu-2}, & a_{2\nu-3}, & a_{2\nu-4}, & a_{2\nu-5}, & & \cdots, & a_{\nu} \end{vmatrix}.\tag{11}\]
Man wolle hier die \(a\) mit ungeraden Indizes durch ihre Ausdrücke \Go{or-eq-662-6}{(6)} ersetzen und hat man mit der Determinante eine Reihe formaler Umwandlungen vorzunehmen, die ihren Wert nicht ändern. Es wird sofort verständlich sein, wenn wir vorschreiben, daß die mit \(c_1\) multiplizierte zweite Spalte von der ersten abgezogen werden soll. Hier fallen dann in den Ausdrücken der \(a_1\), \(a_3\), \(a_5\), \(\cdots\) die letzten, mit \(c_1\) behafteten Glieder alle fort. Dasselbe erzielen wir für alle Spalten ungerader Ordnungszahl, indem wir je die folgende mit \(c_1\) multiplizierte Spalte abziehen. Weiter soll die mit \(c_3\) multiplizierte vierte Spalte zur ersten addiert werden, worauf hier, d. h. in der ersten Spalte, auch alle Glieder mit \(c_3\) ausfallen. Ebenso verfahren wir mit der sechsten und dritten Spalte usw., so daß endlich nur die vorletzte Spalte die Glieder mit \(c_3\) behält. Wir ziehen dann die mit \(c_5\) multiplizierte sechste Spalte von der ersten ab und fahren in gleicher Weise fort. Das endliche Ergebnis läßt sich leicht angeben, wenn wir \NFolio{FR1}{240}unter \(a_{2k+1}'\) den auf das erste Glied gekürzten Ausdruck \Go{or-eq-662-6}{(6)} von \(a_{2k+1}\) verstehen, unter \(a_{2k+1}''\) den auf die beiden ersten Glieder gekürzten Ausdruck usw. Man findet dann:
\[\EqKey{or-eq-664-12}D_{\nu}=\begin{vmatrix} 0, & a_0, & 0, & 0, & 0, & 0, & \cdots, & 0 \\ 0, & a_2, & 0, & a_0, & 0, & 0, & \cdots, & 0 \\ \hdotsfor{8} \\ 0, & a_{\nu-2}, & 0, & a_{\nu-4}, & 0, & a_{\nu-6}, & \cdots, & a_0 \\ a_{\nu+1}', & a_{\nu}, & a_{\nu-1}', & a_{\nu-2}, & a_{\nu-3}', & a_{\nu-4}, & \cdots, & a_2 \\ a_{\nu+3}'', & a_{\nu+2}, & a_{\nu+1}'', & a_{\nu}, & a_{\nu-1}'', & a_{\nu-2}, & \cdots, & a_4 \\ \hdotsfor{8} \\ a_{2\nu-1}^{(\frac{1}{2}\nu)}, & a_{2\nu-2}, & a_{2\nu-3}^{(\frac{1}{2}\nu)}, & a_{2\nu-4}, & & & \cdots, & a_{\nu} \end{vmatrix},\tag{12}\]
so daß die Spalten ungerader Ordnung in den ersten \(\frac{\nu}{2}\) Zeilen durchweg die Elemente \(0\) haben; dann folgen eingliedrige Ausdrücke, darauf zweigliedrige usw.

Nun hat in \Go{or-eq-664-12}{(12)} die Matrix der ersten \(\frac{\nu}{2}\) Zeilen nur die eine von \(0\) verschiedene \(\frac{1}{2}\nu\)-reihige Determinante:
\[\begin{vmatrix} a_0, & 0, & 0, & 0, & \cdots, & 0 \\ a_2, & a_0, & 0, & 0, & \cdots, & 0 \\ a_4, & a_2, & a_0, & 0, & \cdots, & 0 \\ \hdotsfor{6} \\ a_{\nu-2}, & a_{\nu-4}, & a_{\nu-6}, & a_{\nu-8}, & \cdots, & a_0 \end{vmatrix},\]
die aus den Spalten gerader Ordnungszahl der Matrix besteht und den Wert \(a_0^{\frac{1}{2}\nu}\) hat. Nach \Go{or-eq-194-3}{(3)} und \Go{or-eq-195-5}{(5)}, \Go{or-f-FR1-58}{S. 58} ff., haben wir also:
\[\EqKey{or-eq-665-13}D_{\nu}=(-1)^{\frac{\nu(\nu+2)}{8}}a_0^{\frac{\nu}{2}}\begin{vmatrix} a_{\nu+1}', & a_{\nu-1}', & a_{\nu-3}', & \cdots, & a_3' \\ a_{\nu+3}'', & a_{\nu+1}'', & a_{\nu-1}'', & \cdots, & a_5'' \\ \hdotsfor{5} \\ a_{2\nu-1}^{(\frac{1}{2}\nu)}, & a_{2\nu-3}^{(\frac{1}{2}\nu)}, & a_{2\nu-5}^{(\frac{1}{2}\nu)}, & \cdots, & a_{\nu+1}^{(\frac{1}{2}\nu)} \end{vmatrix}.\tag{13}\]
Hier ziehe man nun die mit \(\frac{a_2}{a_0}\) multiplizierte erste Zeile von der zweiten ab, die mit \(\frac{a_4}{a_0}\) multiplizierte erste Zeile von der dritten, die mit \(\frac{a_6}{a_0}\) multiplizierte erste Zeile von der vierten usw. Der Erfolg ist, daß bei allen Elementen der Determinante \Go{or-eq-665-13}{(13)}, abgesehen von denen der ersten Zeile, der obere Index um eine Einheit zurückgeht. Man wiederhole dieselbe Maßregel, indem man die mit \(\frac{a_2}{a_0}\), \(\frac{a_4}{a_0}\), \(\cdots\) multiplizierte zweite Zeile der \NFolio{FR1}{241}jetzt erreichten Determinante bzw. von den folgenden Zeilen abzieht, und fahre in derselben Weise fort. Man gelangt zur Gleichung:
\[D_{\nu}=(-1)^{\frac{\nu(\nu+2)}{8}}a_0^{\frac{\nu}{2}}\begin{vmatrix} a_{\nu+1}', & a_{\nu-1}', & \cdots, & a_3' \\ a_{\nu+3}', & a_{\nu+1}\Sic{70}, & \cdots, & a_5' \\ \hdotsfor{4} \\ a_{2\nu-1}', & a_{2\nu-3}', & \cdots, & a_{\nu+1}' \end{vmatrix}.\]
Schreibt man die Spalten in umgekehrter Anordnung, so ist wegen der Anzahl der zu vollziehenden Transpositionen (\Go{or-f-FR1-53}{S. 53}) der Faktor \((-1)^{\frac{\nu(\nu-2)}{8}}\) aufzunehmen:
\[D_{\nu}=(-1)^{\frac{\nu}{2}}a_0^{\frac{\nu}{2}}\begin{vmatrix} a_3', & a_5', & a_7', & \cdots, & a_{\nu+1}' \\ a_5', & a_7', & a_9', & \cdots, & a_{\nu+3}' \\ \hdotsfor{5} \\ a_{\nu+1}', & a_{\nu+3}', & & \cdots, & a_{2\nu-1}' \end{vmatrix}.\]
Die hier vorliegenden Elemente sind die Anfangsglieder der Ausdrücke \Go{or-eq-662-6}{(6)}. Tragen wir sie ein, so läßt sich aus allen Zeilen der Faktor \(a_0\) absondern:
\[D_{\nu}=(-1)^{\frac{\nu}{2}}a_0^{\nu}\begin{vmatrix} -c_3, & c_5, & -c_7, & \cdots, & (-1)^{\frac{\nu}{2}}c_{\nu+1} \\[7pt] c_5, & -c_7, & c_9, & \cdots, & -(-1)^{\frac{\nu}{2}}c_{\nu+3} \\[7pt] \hdotsfor{5} \\ (-1)^{\frac{\nu}{2}}c_{\nu+1}, & & & \cdots, & -c_{2\nu-1} \end{vmatrix}.\]
Jetzt multipliziere man die Spalten ungerader Ordnungszahl alle mit \(-1\) und hierauf ebenso die Zeilen gerader Ordnungszahl. Hierbei sind, mag \(\frac{\nu}{2}\) gerade oder ungerade sein, im ganzen \(\frac{\nu}{2}\) Faktoren \(-1\) aufgenommen. Wir gewinnen so:
\[D_{\nu}=a_0^{\nu}\begin{vmatrix} c_3, & c_5, & c_7, & \cdots, & c_{\nu+1} \\ c_5, & c_7, & c_9, & \cdots, & c_{\nu+3} \\ \hdotsfor{5} \\ c_{\nu+1}, & c_{\nu+3}, & & \cdots, & c_{2\nu-1} \end{vmatrix}\]
und werden also in der Tat, abgesehen von den positiven Faktoren \(a_0^{\nu}\), hier gerade genau zu den sämtlichen für uns in Betracht kommenden Hauptminoren von \(D''\) geführt.

Genau so gewinnen wir bei ungeradem \(\nu\) die Hauptminoren von \(D'\), womit der Hurwitzsche Satz bewiesen ist.

\selectlanguage{german}\frenchspacing
\UnitStart{2.3}{PART TWO, CHAPTER 3}{2.3. Numerische Lösung reeller Gleichungen}
\Source{Braunschweig: Vieweg, 1924, pp.~242--264}
\PaperTitle{\NFolio{FR1}{242}Drittes Kapitel.\NL Numerische Lösung reeller Gleichungen.}
\Head{\SecKey{2.3-s1}\HeadMark{2.3-h667}{§ 1. Erweiterte Newtonsche Näherungsmethode}§ 1. Erweiterte Newtonsche Näherungsmethode.}
Methoden zur angenäherten Lösung reeller Gleichungen sind zahlreich entwickelt. Eine erschöpfende Behandlung dieser Methoden liegt nicht im Plane des vorliegenden Buches. Die erste hier zur Sprache kommende Methode der angenäherten Berechnung der Wurzeln einer reellen Gleichung hat algebraisch wenig Bedeutung, ist indessen rein praktisch wertvoll. Sie setzt sich zusammen aus einem von \Sp{Newton} herrührenden Ansatze, vereint mit einer Interpolation, und mag demnach als die erweiterte Newtonsche Methode benannt werden.

Ist \(f(x)\) gegen \(f'(x)\) nicht teilerfremd, so kann man den größten gemeinsamen Teiler durch rationale Rechnungen bestimmen und dessen Wurzeln für sich behandeln. Ebenso kann man mit etwaigen gemeinsamen Wurzeln von \(f(x)\) und \(f''(x)\) verfahren. Es soll demnach angenommen werden, daß für eine zu berechnende Wurzel \(\alpha\) von \(f(x)\) weder \(f'(\alpha)\) noch \(f''(\alpha)\) gleich \(0\) ist. Es sind nun in den voraufgehenden Kapiteln mehrere Sätze entwickelt, um Wurzeln von Gleichungen in Intervalle einzugrenzen. Es sei bereits ein Intervall \((\beta,\gamma)\) gefunden, dem \(\alpha\) als einzige Wurzel von \(f(x)\) angehört. Überdies sei das Intervall bereits so klein, daß in ihm weder \(f'(x)\) noch \(f''(x)\) verschwindet. Wir können dann einen sehr einfachen Prozeß angeben, dieses Intervall \((\beta,\gamma)\) durch fortgesetzt kleinere Intervalle \((\beta_1,\gamma_1)\), \((\beta_2,\gamma_2)\), \(\cdots\) zu ersetzen, die alle \(\alpha\) enthalten, und deren Längen gegen \(0\) abnehmen, so daß:
\[\EqKey{or-eq-669-1}\lim_{k=\infty}\beta_k=\alpha,\quad \lim_{k=\infty}\gamma_k=\alpha\tag{1}\]
gilt und also sowohl die \(\beta\) wie die \(\gamma\) als Näherungswerte für \(\alpha\) genommen werden dürfen.

Wir setzen \(y=f(x)\) und deuten die Funktion in rechtwinkligen Koordinaten \(x\), \(y\) als Kurve in der Ebene. Es gelte erstlich im Intervall \((\beta,\gamma)\) sowohl \(f'(x)>0\) als \(f''(x)>0\). Dann hat man die in \Go{or-fig-FR1_242.4}{Fig. 4} dargestellten Lagenverhältnisse: Die Funktion wächst mit wachsendem \(x\) im Intervall, und die Kurve ist daselbst nach oben konkav. Unter diesen Umständen sei \(\gamma\) die obere und \(\beta\) die untere Grenze des Intervalls. Die Tangente der Kurve im Punkte der Koordinaten \(\gamma\), \(f(\gamma)\) hat die Gleichung:
\[y-f(\gamma)=f'(\gamma)(x-\gamma),\]
ihr Schnittpunkt mit der \(x\)-Achse hat die Abszisse:
\[\EqKey{or-eq-670-2}\gamma_1=\gamma-\frac{f(\gamma)}{f'(\gamma)}.\tag{2}\] \NFolio{FR1}{243}Der Wert \(\gamma_1\) gehört dem Intervall \((\alpha,\gamma)\) an (vgl. \Go{or-fig-FR1_242.4}{Fig. 4}), und zwar dem Innern desselben, so daß \(\gamma_1\) als besserer Näherungswert für die Wurzel \(\alpha\) gelten kann als \(\gamma\). Es war \Sp{Newtons} Idee, die Kurve in dieser Weise durch ihre Tangente im Punkte der Koordinaten \(\gamma\), \(f(\gamma)\) zu ersetzen und damit für \(\alpha\) die Abszisse \(\gamma_1\) dieser Tangente mit der \(x\)-Achse als Näherungswert zu benutzen. Die Gleichung \Go{or-eq-670-2}{(2)} heißt demnach die Newtonsche Näherungsformel\Fn{Von \Sp{Newton} bereits in seinem Briefe an Leibniz vom 13. Juni 1676 ausgesprochen.}.

\Figs{\OneFig{FR1_242.4}{4}}
Die Sehne der Kurve, die ihre beiden Punkte der Koordinaten \(\beta\), \(f(\beta)\) und \(\gamma\), \(f(\gamma)\) verbindet, hat die Gleichung:
\[\EqKey{or-eq-672-3}x\left(f(\beta)-f(\gamma)\right)-y(\beta-\gamma)=\gamma f(\beta)-\beta f(\gamma).\tag{3}\]
Sie schneidet die \(x\)-Achse im Punkte der Abszisse:
\[\EqKey{or-eq-672-4}\beta_1=\frac{\gamma f(\beta)-\beta f(\gamma)}{f(\beta)-f(\gamma)},\tag{4}\]
die (vgl. \Go{or-fig-FR1_242.4}{Fig. 4}) dem Intervall \((\beta,\alpha)\) angehört und für \(\alpha\) einen besseren Näherungswert als \(\beta\) liefert. Hier ist von der Lösung der Interpolationsaufgabe von \Go{or-f-FR1-20}{S. 20} im niedersten Falle Gebrauch gemacht, indem \(f(x)\) durch die in \Go{or-eq-672-3}{(3)} gegebene lineare Funktion \(y\) von \(x\) ersetzt ist, die für die beiden Argumente \(x=\beta\) und \(\gamma\) dieselben Werte \(f(\beta)\) und \(f(\gamma)\) wie \(f(x)\) hat\Fn{Man kann diese Entwicklungen in der Weise fortsetzen, daß man nach \Go{or-f-FR1-20}{S. 20} auch Funktionen zweiten, dritten usw. Grades zur Interpolation heranzieht.}.

Die vorstehenden Überlegungen und Formeln gelten unverändert, auch wenn eine der drei anderen Vorzeichenkombinationen \(\operatorname{sgn}f'\), \(\operatorname{sgn}f''\) im Intervall \((\beta,\gamma)\) gilt. Man hat sich nur wegen der Bezeichnungen die Vorschrift zu merken, daß \(\beta\) die untere oder obere Grenze des Intervalls sein soll, je nachdem \(\operatorname{sgn}(f'\cdot f'')\) im Intervall \(+\) oder \(-\) ist.

Setzt man in \Go{or-eq-670-2}{(2)} und \Go{or-eq-672-4}{(4)} jetzt \(\gamma_1\) und \(\beta_1\) an Stelle von \(\gamma\) und \(\beta\), so liefern diese Formeln ein weiteres Paar \(\gamma_2\), \(\beta_2\) von Näherungswerten für die zu berechnende Wurzel \(\alpha\). Man kann in gleicher Weise fortfahren und eine nicht abbrechende Kette von Näherungspaaren \(\gamma_k\), \(\beta_k\) berechnen. Nehmen wir etwa wieder den in \Go{or-fig-FR1_242.4}{Fig. 4} vorliegenden Fall als Beispiel, so ist zunächst einleuchtend, daß die Ungleichungen gelten:
\[\beta<\beta_1<\beta_2<\beta_3<\cdots<\alpha,\quad \gamma>\gamma_1>\gamma_2>\gamma_3>\cdots>\alpha.\tag{5}\]
Sodann aber ist die Frage, ob sich die Gleichungen \Go{or-eq-669-1}{(1)} beweisen lassen. Da wegen der im Intervall \((\beta,\gamma)\) geltenden Gleichung \(\operatorname{sgn}(f'')=+\) die Ungleichung \(f'(\gamma)>f'(\gamma_k)\) für \(k=1,2,\cdots\) zutrifft, so ist wegen \(\operatorname{sgn}\left(f(\gamma_k)\right)=+\), \(\operatorname{sgn}\left(f'(\gamma_k)\right)=+\):
\[\gamma_k-\gamma_{k+1}=\frac{f(\gamma_k)}{f'(\gamma_k)}>\frac{f(\gamma_k)}{f'(\gamma)},\]
woraus sich leicht ergibt:
\[\EqKey{or-eq-674-6}\gamma>\gamma_{k+1}+\frac{1}{f'(\gamma)}\left(f(\gamma)+f(\gamma_1)+f(\gamma_2)+\cdots+f(\gamma_k)\right).\tag{6}\] \NFolio{FR1}{244}Wäre \(\lim\limits_{k=\infty}f(\gamma_k)\) eine von \(0\) verschiedene und also positive Zahl, so würde, da die \(f(\gamma)\), \(f(\gamma_1)\), \(f(\gamma_2)\), \(\cdots\) eine Reihe abnehmender positiver Zahlen bilden, die in \Go{or-eq-674-6}{(6)} rechts stehende Summe für \(\lim k=\infty\) selbst unendlich werden, während \(\gamma_{k+1}\) im Intervall \((\beta,\gamma)\) verbleibt. Also gilt \(\lim\limits_{k=\infty}f(\gamma_k)=0\) und damit \(\lim\limits_{k=\infty}\gamma_k=\alpha\), da \(\alpha\) die einzige dem Intervall angehörende Wurzel von \(f(x)\) ist. Die Gleichung \(\lim\limits_{k=\infty}\beta_k=\alpha\) folgt nun unmittelbar. Wäre nämlich:
\[\EqKey{or-eq-674-7}\lim_{k=\infty}\beta_k=\delta<\alpha,\tag{7}\]
so wäre \(\lim\limits_{k=\infty}f(\beta_k)=\varepsilon<0\), und aus:
\[\beta_{k+1}=\frac{\gamma_kf(\beta_k)-\beta_kf(\gamma_k)}{f(\beta_k)-f(\gamma_k)}\]
würde wegen der schon bewiesenen Gleichung \(\lim\limits_{k=\infty}f(\gamma_k)=0\) im Gegensatze zu \Go{or-eq-674-7}{(7)}:
\[\lim_{k=\infty}\beta_{k+1}=\lim_{k=\infty}\gamma_k=\alpha\]
folgen. Die Fälle der anderen drei Vorzeichenkombinationen erledigen sich entsprechend. Es gilt der Satz: \emph{Zur Berechnung der Wurzel \(\alpha\) von \(f(x)\) liefern uns die Regeln} \Go{or-eq-670-2}{(2)} \emph{und} \Go{or-eq-672-4}{(4)} \emph{zwei Reihen von Näherungswerten \(\beta\), \(\beta_1\), \(\beta_2\), \(\cdots\) und \(\gamma\), \(\gamma_1\), \(\gamma_2\), \(\cdots\), für welche die Gleichungen} \Go{or-eq-669-1}{(1)} \emph{zutreffen; für den einzelnen Näherungswert \(\beta_k\) oder \(\gamma_k\) haben wir eine Fehlergrenze im Betrage \(|\beta_k-\gamma_k|\).}

Die entwickelte Methode, die übrigens auch auf transzendente Gleichungen anwendbar ist, ist praktisch deshalb wertvoll, weil die beiden Reihen der Näherungswerte vielfach außerordentlich schnell konvergieren. Als Beispiel möge die Gleichung fünften Grades:
\[f(x)=x^{5}-7x+3=0\]
dienen, die drei reelle Wurzeln hat. Eine erste Wurzel liegt zwischen \(-1,8\) und \(-1,7\), eine zweite zwischen \(0,4\) und \(0,5\), die dritte zwischen \(1,4\) und \(1,5\). Im Intervall \(0,4\leqq x\leqq 0,5\) gilt \(\operatorname{sgn}\left(f'(x)\right)=-\), \(\operatorname{sgn}\left(f''(x)\right)=+\), so daß \(\gamma=0,4\) und \(\beta=0,5\) zu setzen ist. Man findet hier bereits bei zweimaliger Anwendung der Regeln \Go{or-eq-670-2}{(2)} und \Go{or-eq-672-4}{(4)}:
\[\begin{aligned} \gamma_1&=0,4306, & \beta_1&=0,4309, \\ \gamma_2&=0,430688412, & \beta_2&=0,4306884157, \end{aligned}\]
so daß die zweite reelle Wurzel der Gleichung auf acht Dezimalstellen genau gefunden ist\Fn{Über Verallgemeinerungen der Newtonschen Regel und das sich anschließende Rechnungsverfahren von \Sp{Horner} sei auf das Enzyklopädiereferat von C. \Sp{Runge}, „Separation und Approximation der Wurzeln“, in Bd. 1 der Enzyklopädie der mathematischen Wissenschaften, S. 433 ff., verwiesen.}.

\NFolio{FR1}{245}\Head{\SecKey{2.3-s2}\HeadMark{2.3-h676}{§ 2. Näherungsmethoden von D. Bernoulli und Graeffe}§ 2. Näherungsmethoden von D. Bernoulli und Graeffe.}
Unter den \(n\) Wurzeln \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) einer Gleichung \(n^{\text{ten}}\) Grades \(f(x)=0\) habe die erste \(\alpha_1\) einen größeren absoluten Betrag als jede der anderen. Der Quotient der \(k^{\text{ten}}\) und der \((k-1)^{\text{ten}}\) Potenzsumme \(p_k\) und \(p_{k-1}\) kann in der Gestalt:
\[\EqKey{or-eq-677-1}\frac{p_k}{p_{k-1}}=\alpha_1\frac{1+\left(\frac{\alpha_2}{\alpha_1}\right)^{k}+\left(\frac{\alpha_3}{\alpha_1}\right)^{k}+\cdots}{1+\left(\frac{\alpha_2}{\alpha_1}\right)^{k-1}+\left(\frac{\alpha_3}{\alpha_1}\right)^{k-1}+\cdots}\tag{1}\]
geschrieben werden. Da die hier oben und unten stehenden Wurzelquotienten den absoluten Beträgen nach kleiner als \(1\) sind, so gilt:
\[\lim_{k=\infty}\frac{p_k}{p_{k-1}}=\alpha_1.\tag{2}\]
Es besteht also der Satz: \emph{Gibt es unter den \(n\) Wurzeln einer Gleichung \(n^{\text{ten}}\) Grades eine, deren absoluter Betrag größer ist als die absoluten Beträge der übrigen Wurzeln, so nähert sich der Quotient der \(k^{\text{ten}}\) und der \((k-1)^{\text{ten}}\) Potenzsumme mit wachsendem \(k\) dem Werte jener Wurzel mit größtem Absolutbetrage.} Da man die Potenzsummen aus den Koeffizienten der Gleichung nach und nach berechnen kann, so ergibt sich die Möglichkeit der Gewinnung einer Reihe von Näherungswerten für die fragliche Wurzel \(\alpha_1\).

Die hiermit bezeichnete Methode zur angenäherten Berechnung von \(\alpha_1\) ist von D. \Sp{Bernoulli} im Jahre 1728 ausgesprochen\Fn{In Bd. 3 der Commentationes Petropolitanae.}. Gibt es eine Wurzel der Gleichung, deren absoluter Betrag kleiner ist als die absoluten Beträge der übrigen Wurzeln, so kann man für diese Wurzel in ähnlicher Weise eine Reihe von Näherungswerten durch Heranziehung der Potenzsummen \(p_{-1}\), \(p_{-2}\), \(p_{-3}\), \(\cdots\) gewinnen. Treten mehrere Wurzeln mit größtem absoluten Betrage auf, so versagt die Methode. Man kann dann zwar nach \Sp{Jacobi}\Fn{Vgl. dessen „Observatiunculae ad theoriam aequationum pertinentes“, Journ. f. Math., Bd. 13, S. 340 (1835).} mittels der Potenzsummen eine angenähert richtige Gleichung für diese Wurzeln größter Absolutbeträge herstellen. Die praktische Bedeutung des Verfahrens wird dann indessen sehr gering. Überhaupt aber ist die Konvergenz der Quotienten \Go{or-eq-677-1}{(1)} gegen \(\alpha_1\) immer dann schon eine sehr schwache, wenn die Beträge der Wurzelquotienten in \Go{or-eq-677-1}{(1)} rechts der Einheit naheliegen. Nimmt man hinzu, daß die Berechnung der Potenzsummen auch recht umständlich sein kann, so wird man der Bernoullischen Näherungsmethode keine besondere praktische Bedeutung zumessen.

Für die Praxis weit wertvoller ist eine von \Sp{Graeffe}\Fn{„Die Auflösung der höheren numerischen Gleichungen“. Zürich 1837.} ersonnene Näherungsmethode, die auf einem ähnlichen Grundsatze beruht wie die Methode von \Sp{Bernoulli}. Auch Graeffe macht von den Potenzsummen Gebrauch, aber sein Ansatz ist insofern einfacher, als er mit der einzelnen \NFolio{FR1}{246}Potenzsumme und nicht mit Paaren aufeinanderfolgender Potenzsummen arbeitet. Für die \(k^{\text{te}}\) Wurzel aus \(p_k\) gilt:
\[\EqKey{or-eq-679-3}\sqrt[k]{p_k}=\alpha_1\sqrt[k]{1+\left(\frac{\alpha_2}{\alpha_1}\right)^{k}+\left(\frac{\alpha_3}{\alpha_1}\right)^{k}+\cdots+\left(\frac{\alpha_n}{\alpha_1}\right)^{k}}.\tag{3}\]
Ist wieder \(|\alpha_1|\) größer als die Beträge \(|\alpha_2|\), \(|\alpha_3|\), \(\cdots\) der übrigen Wurzeln, so nähert sich der Radikand in \Go{or-eq-679-3}{(3)} rechts bei wachsendem \(k\) dem Grenzwerte \(1\) und also wird sich noch schneller die \(k^{\text{te}}\) Wurzel dem Werte \(1\) annähern. Es gilt hiernach:
\[\EqKey{or-eq-679-4}\alpha_1=\lim_{k=\infty}\sqrt[k]{p_k}.\tag{4}\]
Benutzt man \(\sqrt[k]{p_k}\) als Näherungswert für \(\alpha_1\), so ist natürlich noch festzustellen, welcher unter den \(k\) Werten dieser \(k^{\text{ten}}\) Wurzel der richtige ist.

Dieser Ansatz gestattet nun eine interessante Durchbildung, wobei wir annehmen wollen, daß keine zwei unter den absoluten Beträgen \(|\alpha_1|\), \(|\alpha_2|\), \(\cdots\) gleich sind, und daß sie nach der Größe geordnet sind\Fn{Über die Beseitigung dieser beschränkenden Bedingung vgl. man das \Go{or-f-FR1-244}{S. 244} genannte Referat von \Sp{Runge}, \Go{or-f-FR1-441}{S. 441} ff.}:
\[\EqKey{or-eq-680-5}|\alpha_1|>|\alpha_2|>|\alpha_3|>\cdots>|\alpha_n|.\tag{5}\]
Die beiden Hauptgesichtspunkte der folgenden Überlegung sind dann, daß wir erstens nicht mit allen Potenzsummen \(p_1\), \(p_2\), \(p_3\), \(\cdots\) arbeiten, sondern nur mit den \(p_k\), deren Indizes \(k\) die Potenzen der Zahl \(2\) sind, daß wir aber zweitens nicht nur für die Wurzel \(\alpha_1\) mit größtem Betrage, sondern für alle \(n\) Wurzeln \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) zugleich Näherungswerte erhalten.

Ist die zu lösende Gleichung:
\[\EqKey{or-eq-681-6}f(x)=a_0x^{n}+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n=0,\tag{6}\]
so erhalten wir in:
\[(-1)^{n}f\left(\sqrt{x}\right)f\left(-\sqrt{x}\right)=b_0x^{n}+b_1x^{n-1}+b_2x^{n-2}+\cdots+b_n=0\tag{7}\]
eine Gleichung \(n^{\text{ten}}\) Grades, deren Wurzeln die Quadrate \(\alpha_1^{2}\), \(\alpha_2^{2}\), \(\cdots\), \(\alpha_n^{2}\) der Wurzeln der Gleichung \Go{or-eq-681-6}{(6)} sind. Die Regeln zur Berechnung der Koeffizienten \(b\) sind:
\[\left\{\begin{aligned} &b_0=a_0^{2},\quad b_1=2a_0a_2-a_1^{2},\quad b_2=2a_0a_4-2a_1a_3+a_2^{2}, \\ &b_3=2a_0a_6-2a_1a_5+2a_2a_4-a_3^{2},\quad \cdots. \end{aligned}\right.\tag{8}\]
Durch Wiederholung derselben Maßregel gelangt man zu einer Gleichung \(n^{\text{ten}}\) Grades, deren Wurzeln die vierten Potenzen \(\alpha_1^{4}\), \(\alpha_2^{4}\), \(\cdots\), \(\alpha_n^{4}\) der \(\alpha\) sind, und kann in gleicher Weise fortfahren, um eine Gleichung \(n^{\text{ten}}\) Grades:
\[\EqKey{or-eq-681-9}c_0x^{n}+c_1x^{n-1}+c_2x^{n-2}+\cdots+c_n=0\tag{9}\]
zu gewinnen, deren Wurzeln \(\alpha_1^{k}\), \(\alpha_2^{k}\), \(\cdots\), \(\alpha_n^{k}\) sind, unter \(k=2^{\nu}\) eine beliebige Potenz der Zahl \(2\) verstanden.

\NFolio{FR1}{247}Um nun nicht nur für \(\alpha_1\), sondern auch für \(\alpha_2\), \(\alpha_3\), \(\cdots\) Näherungswerte zu erhalten, betrachten wir die nach \Go{or-eq-314-4}{(4)}, \Go{or-f-FR1-101}{S. 101}, anzusetzenden symmetrischen Grundfunktionen der Wurzeln der Gleichung \Go{or-eq-681-9}{(9)}:
\[\EqKey{or-eq-682-10}-\frac{c_1}{c_0}=S(\alpha_1^{k}),\quad \frac{c_2}{c_0}=S(\alpha_1^{k}\alpha_2^{k}),\quad -\frac{c_3}{c_0}=S(\alpha_1^{k}\alpha^{k}\alpha^{k}\Sic{71}),\quad \cdots.\tag{10}\]
Die erste dieser Gleichungen liefert die Potenzsumme \(p_k\). Wir können nun aber die oben an die Gleichungen \Go{or-eq-679-3}{(3)} und \Go{or-eq-679-4}{(4)} angeknüpfte Überlegung auch für die weiteren Gleichungen \Go{or-eq-682-10}{(10)} ausführen. Je größer \(k=2^{\nu}\) ist, um so mehr überwiegen wegen \Go{or-eq-680-5}{(5)} in den Summen \(S(\alpha_1^{k}\alpha_2^{k})\), \(S(\alpha_1^{k}\alpha_2^{k}\alpha_3^{k})\), \(\cdots\) die Anfangsglieder \(\alpha_1^{k}\alpha_2^{k}\), \(\alpha_1^{k}\alpha_2^{k}\alpha_3^{k}\), \(\cdots\). Die Quotienten:
\[-\frac{c_1}{c_0},\quad -\frac{c_2}{c_1},\quad -\frac{c_3}{c_2},\quad \cdots\]
erweisen sich demnach bzw. gleich den Potenzen \(\alpha_1^{k}\), \(\alpha_2^{k}\), \(\alpha_3^{k}\), \(\cdots\), multipliziert mit Faktoren, die sich bei wachsendem \(k\) der Einheit nähern. Man gelangt also zu dem Satze: \emph{Je größer \(k=2^{\nu}\) ist, um so genauer sind die Näherungsformeln:}
\[\EqKey{or-eq-682-11}\alpha_1=\sqrt[k]{-\frac{c_1}{c_0}},\quad \alpha_2=\sqrt[k]{-\frac{c_2}{c_1}},\quad \alpha_3=\sqrt[k]{-\frac{c_3}{c_2}},\quad \cdots,\tag{11}\]
\emph{wobei in jedem Falle unter den \(k\) Werten der Wurzel durch eine besondere Untersuchung der richtige bestimmt werden muß.}

Als Beispiel möge die kubische Gleichung:
\[x^{3}+x^{2}-4x-3=0\]
benutzt werden, die drei reelle, den Intervallen:
\[-3<\alpha_1<-2,\quad 1<\alpha_2<2,\quad -1<\alpha_3<0\]
angehörende Wurzeln hat. Die Gleichungen für die \(2^{\text{ten}}\), \(4^{\text{ten}}\), \(8^{\text{ten}}\) und \(16^{\text{ten}}\) Potenzen dieser Wurzeln sind:
\[\begin{gathered} x^{3}-9x^{2}+22x-9=0, \\ x^{3}-37x^{2}+322x-81=0, \\ x^{3}-725x^{2}+97690x-6561=0. \\ x^{3}-330245x^{2}+9533822650x-43046721=0. \end{gathered}\]
Verwertet man die letzte Gleichung im Sinne der Gleichung \Go{or-eq-681-9}{(9)}, so ergeben sich aus \Go{or-eq-682-11}{(11)} für \(k=16\) die Näherungswerte:
\[\alpha_1=-2,2127,\quad \alpha_2=1,9001,\quad \alpha_3=-0,7135.\]
Da man leicht die Ungleichungen:
\[-2,20<\alpha_1<-2,19,\quad 1,91<\alpha_2<1.92,\quad -0,7136<\alpha_3<-0,7135\]
feststellt, so ist der Näherungswert \(\alpha_3\) auf vier Dezimalstellen genau, während die beiden anderen sicher bereits um mehr als eine Einheit der zweiten Dezimalstelle ungenau sind.

\NFolio{FR1}{248}\Head{\SecKey{2.3-s3}\HeadMark{2.3-h684}{§ 3. Näherungsmethode von Lagrange}§ 3. Näherungsmethode von Lagrange.}
\Sp{Lagrange} hat eine Methode der angenäherten Berechnung reeller Wurzeln von Gleichungen mit reellen Koeffizienten auf einige Hauptformeln der Theorie der Kettenbrüche gegründet\Fn{Vgl. J. L. \Sp{Lagrange}, „De la résolution des équations numériques de tous les degrés“, Paris (1798), Chap. 3.}. Es sei zunächst an diese Formeln erinnert.

Ist \(\alpha\) eine beliebige reelle positive Zahl, so versteht man unter \(E(\alpha)\) die größte ganze Zahl, die nicht größer als \(\alpha\) ist. Abkürzend schreibe man \(E(\alpha)=e_0\) und hat dann:
\[\EqKey{or-eq-686-1}\alpha=e_0+\eta_0,\tag{1}\]
wo \(\eta_0\) eine reelle Zahl des Intervalls \(0\leqq\eta_0<1\) ist. Hat man \(\eta_0>0\), so sei:
\[E(\eta_0^{-1})=e_1,\quad \eta_0^{-1}=e_1+\eta_1,\]
wo dann auch \(0\leqq\eta_1<1\) gilt. Die Formel \Go{or-eq-686-1}{(1)} liefert:
\[\EqKey{or-eq-686-2}\alpha=e_0+\frac{1}{e_1+\eta_1}.\tag{2}\]
Ist auch \(\eta_1>0\), so setze man weiter:
\[E(\eta_1^{-1})=e_2,\quad \eta_1^{-1}=e_2+\eta_2,\quad 0\leqq\eta_2<1,\]
worauf die Gleichung \Go{or-eq-686-2}{(2)} als einen „dreigliedrigen Kettenbruch“ für \(\alpha\):
\[\EqKey{or-eq-686-3}\alpha=e_0+\frac{1}{e_1+\frac{1}{e_2+\eta_2}}\tag{3}\]
liefert. Diese Entwicklung ist fortsetzbar, solange der „Rest“ \(\eta\) nicht verschwindet. Wir mögen als „\emph{\(\nu\)-gliedrigen Kettenbruch}“ für \(\alpha\):
\[\EqKey{or-eq-686-4}\alpha=e_0+\frac{1}{e_1+\frac{1}{e_2+\ddots+\frac{1}{e_{\nu-1}+\eta_{\nu-1}}}}\tag{4}\]
gewinnen. Als abkürzende Bezeichnung für einen solchen Kettenbruch wollen wir das Symbol:
\[(e_0,e_1,e_2,\cdots,e_{\nu-1};\eta_{\nu-1})\tag{5}\]
benutzen. Dabei ist \(e_0\) eine nicht-negative ganze Zahl und die \(e_1\), \(e_2\), \(\cdots\), \(e_{\nu-1}\) sind bestimmte positive ganze Zahlen; sie heißen die „\emph{Teilnenner}“ des Kettenbruchs.

Ist \(\eta_{\nu-1}=0\), so bricht die Kettenbruchentwicklung beim Teilnenner \(e_{\nu-1}\) ab. Ein solches Abbrechen der Entwicklung tritt stets und nur dann ein, wenn \(\alpha\) ein rationaler Bruch \(\frac{p}{q}\) ist. Wir kommen in diesem Falle einfach auf das Divisionsverfahren zur Bestimmung des größten \NFolio{FR1}{249}gemeinsamen Teilers von \(p\) und \(q\) zurück, wobei die Teilnenner \(e\) des Kettenbruches die Divisionsquotienten sind (vgl. \Go{or-f-FR1-13}{S. 13} ff.). Ist \(\alpha\) irrational, so sind auch alle Zahlen \(\eta\) irrational, und das Kettenbruchverfahren kommt nicht zum Schluß.

Aus den Gleichungen \Go{or-eq-686-1}{(1)}, \Go{or-eq-686-2}{(2)} und \Go{or-eq-686-3}{(3)} ergeben sich für \(\alpha\) die Darstellungen:
\[\left\{\begin{aligned} &\alpha=e_0+\eta_0,\quad \alpha=\frac{(e_0e_1+1)+e_0\eta_1}{e_1+\eta_1}, \\ &\alpha=\frac{(e_0e_1e_2+e_0+e_2)+(e_0e_1+1)\eta_2}{(e_1e_2+1)+e_1\eta_2}. \end{aligned}\right.\tag{6}\]
Man kann diesen Formeln den gemeinsamen Ausdruck verleihen:
\[\EqKey{or-eq-688-7}\alpha=\frac{p_{\nu}+p_{\nu-1}\eta_{\nu-1}}{q_{\nu}+q_{\nu-1}\eta_{\nu-1}},\quad \nu=1,2,3,\tag{7}\]
wo die \(p\), \(q\) folgende Bedeutung haben:
\[\EqKey{or-eq-688-8}\left\{\begin{aligned} &p_0=1, & &p_1=e_0, & &p_2=e_0e_1+1, & &p_3=e_0e_1e_2+e_0+e_2,\quad \cdots, \\ &q_0=0, & &q_1=1, & &q_2=e_1, & &q_3=e_1e_2+1,\quad \cdots. \end{aligned}\right.\tag{8}\]
Die so erklärten ganzen Zahlen \(p\), \(q\) genügen den Rekursionsformeln:
\[\EqKey{or-eq-688-9}p_{\nu+1}=e_{\nu}p_{\nu}+p_{\nu-1},\quad q_{\nu+1}=e_{\nu}q_{\nu}+q_{\nu-1}.\tag{9}\]
Durch Induktion zeigt man leicht die Allgemeingültigkeit der Gleichungen \Go{or-eq-688-9}{(9)} und \Go{or-eq-688-7}{(7)}. Aus \Go{or-eq-686-4}{(4)} gewinnt man nämlich den \((\nu+1)\)-gliedrigen Kettenbruch für \(\alpha\), wenn man für \(\eta_{\nu-1}\) den Ausdruck:
\[\eta_{\nu-1}=\frac{1}{e_{\nu}+\eta_{\nu}}\]
einträgt. Diese Substitution formt aber die Gleichung \Go{or-eq-688-7}{(7)} in:
\[\alpha=\frac{(e_{\nu}p_{\nu}+p_{\nu-1})+p_{\nu}\eta_{\nu}}{(e_{\nu}q_{\nu}+q_{\nu-1})+q_{\nu}\eta_{\nu}}\]
um, so daß man bei Gültigkeit von \Go{or-eq-688-9}{(9)} in der Tat zu der für \((\nu+1)\) an Stelle von \(\nu\) gebildeten Gleichung \Go{or-eq-688-7}{(7)} gelangt. Es besteht also der Satz: \emph{Bei Verwandlung des Kettenbruches} \Go{or-eq-686-4}{(4)} \emph{in einen gewöhnlichen Bruch entsteht für \(\alpha\) die Darstellung} \Go{or-eq-688-7}{(7)}, \emph{wo die \(p\), \(q\) ganze Zahlen sind, die sich aus ihren Anfangswerten} \Go{or-eq-688-8}{(8)} \emph{durch die Rekursionsformeln berechnen:}
\[\EqKey{or-eq-688-10}p_{k+1}=e_kp_k+p_{k-1},\quad q_{k+1}=e_kq_k+q_{k-1}.\tag{10}\]
\emph{Abgesehen von \(q_0=0\) sind alle \(p\), \(q\) positive ganze Zahlen, und insbesondere genügen die \(q\) den Ungleichungen:}
\[\EqKey{or-eq-688-11}q_1\leqq q_2<q_3<q_4<\cdots,\tag{11}\]
\emph{wo an erster Stelle das Gleichheitszeichen nur für \(e_1=1\) eintritt.}

Die Gleichung:
\[(e_0,e_1,\cdots,e_{\nu-1};\eta_{\nu-1})=\frac{p_{\nu}+p_{\nu-1}\eta_{\nu-1}}{q_{\nu}+q_{\nu-1}\eta_{\nu-1}}\] \NFolio{FR1}{250}gilt in \(\eta_{\nu-1}\) identisch und bleibt also auch richtig, wenn \(\eta_{\nu-1}=0\) gesetzt wird. \emph{Hiernach ist \(\frac{p_{\nu}}{q_{\nu}}\) der Wert des mit dem Teilnenner \(e_{\nu-1}\) abgebrochenen Kettenbruches:}
\[\frac{p_{\nu}}{q_{\nu}}=e_0+\frac{1}{e_1+\frac{1}{e_2+\ddots+\frac{1}{e_{\nu-1}}}}.\tag{12}\]
Dieser Bruch heißt der „\emph{\(\nu^{\text{te}}\) Näherungsbruch}“ der Kettenbruchentwicklung von \(\alpha\), eine Benennung, die durch die folgende Betrachtung begründet wird.

Durch Elimination von \(e_k\) aus \Go{or-eq-688-10}{(10)} folgt:
\[(p_{k+1}q_k-q_{k+1}p_k)=-(p_kq_{k-1}-q_kp_{k-1}).\]
Da diese Gleichung für alle Indizes \(k=1,\penalty300 2,\penalty300 3,\penalty300 \cdots\) gültig ist und übrigens \(p_1q_0-q_1p_0=-1\) ist, \emph{so besteht zwischen den Zählern und Nennern zweier aufeinanderfolgender Näherungsbrüche die Beziehung:}
\[p_kq_{k-1}-q_kp_{k-1}=(-1)^{k},\quad k=1,2,3,\cdots.\tag{13}\]
Hieraus ergibt sich:
\[\EqKey{or-eq-690-14}\frac{p_k}{q_k}-\frac{p_{k-1}}{q_{k-1}}=\frac{(-1)^{k}}{q_kq_{k-1}},\quad k=2,3,4,\cdots.\tag{14}\]
Sieht man \(\eta_{\nu-1}\) für den Augenblick als eine reelle Variable an, so ist \(\alpha\) eine lineare Funktion von \(\eta_{\nu-1}\), und man folgert aus \Go{or-eq-688-7}{(7)}:
\[\frac{d\alpha}{d\eta_{\nu-1}}=\frac{(-1)^{\nu-1}}{(q_{\nu}+q_{\nu-1}\eta_{\nu-1})^{2}}.\]
Es wird demnach, falls \(\eta_{\nu-1}\) von \(0\) an wächst, \(\alpha\) selbst vom Anfangswerte \(\frac{p_{\nu}}{q_{\nu}}\) an wachsen oder abnehmen, je nachdem \(\nu\) ungerade oder gerade ist. Verschwindet \(\eta_{\nu-1}\) nicht, so liegt diese Zahl im Intervall \(0<\eta_{\nu-1}<1\). Es ergibt sich hiernach der Satz: \emph{Solange nicht die Kettenbruchentwicklung von \(\alpha\) durch Verschwinden von \(\eta_{\nu-1}\) zum Abschluß kommt (was nur bei einer rationalen Zahl \(\alpha\) eintritt), gelten die Ungleichungen:}
\[\frac{p_1}{q_1}<\alpha,\quad \frac{p_2}{q_2}>\alpha,\quad \frac{p_3}{q_3}<\alpha,\quad \frac{p_4}{q_4}>\alpha\cdots.\tag{15}\]
Es liegt also \(\alpha\) zwischen je zwei aufeinanderfolgenden Näherungsbrüchen. Die Differenzen zwischen je zwei aufeinanderfolgenden Näherungsbrüchen nehmen zufolge \Go{or-eq-688-11}{(11)} und \Go{or-eq-690-14}{(14)} mit wachsendem \(k\) ab, und zwar im Falle eines nicht abbrechenden Kettenbruchs für \(\lim k=\infty\) gegen die Grenze \(0\). \emph{Man gewinnt also insbesondere in diesem Falle aus den Näherungsbrüchen zwei Reihen von Näherungswerten, die die Zahl \(\alpha\) zur gemeinsamen Grenze haben.}

Die Aufsuchung nicht verschwindender reeller Wurzeln einer reellen Gleichung \(n^{\text{ten}}\) Grades \(f(x)=0\), die wir so hergerichtet denken, daß sie \NFolio{FR1}{251}nur einfache Wurzeln hat, geht nun nach der Methode von \Sp{Lagrange} so vor: Man geht auf die Gewinnung einer positiven Wurzel \(\alpha\) aus, indem man für etwaige negative Wurzeln der Betrachtung an die Gleichung \(f(-x)=0\) anknüpft. Man möge festgestellt haben, daß mindestens eine Wurzel \(\alpha\) zwischen den beiden ganzen Zahlen \(e_0\) und \((e_0+1)\) liegt. Dann setzt man:
\[\alpha=e_0+\frac{1}{x_1},\tag{16}\]
so daß \(x_1>1\) ist und für \(x_1\) die Gleichung gilt:
\[f\left(e_0+\frac{1}{x_1}\right)=f(e_0)+f'(e_0)\cdot\frac{1}{x_1}+\frac{f''(e_0)}{2!}\cdot\frac{1}{x_1^{2}}+\cdots+\frac{f^{(n)}(e_0)}{n!}\cdot\frac{1}{x_1^{n}}=0,\]
der wir die Gestalt verleihen:
\[\EqKey{or-eq-691-17}f_1(x_1)=f(e_0)x_1^{n}+f'(e_0)x_1^{n-1}+\frac{f''(e_0)}{2!}x_1^{n-2}+\cdots+\frac{f^{(n)}(e_0)}{n!}=0.\tag{17}\]
Diese Gleichung hat mindestens eine Wurzel \(x_1>1\). Es möge sich zeigen, daß sie in dem Intervall zwischen den beiden ganzen Zahlen \(e_1>0\) und \((e_1+1)\) mindestens eine Wurzel hat. Wir setzen:
\[x_1=e_1+\frac{1}{x_2},\]
bilden uns entsprechend \Go{or-eq-691-17}{(17)} eine Gleichung \(f_2(x_2)=0\) für \(x_2\) und fahren in gleicher Art fort. Solange man in den Intervallen \((e_k,e_k+1)\) immer noch mehrere Wurzeln \(x_k\), \(x_k'\), \(\cdots\) antrifft, hat man mit dem gemeinsamen Anfang der Kettenbruchentwicklungen für mehrere Wurzeln \(\alpha\), \(\alpha'\), \(\cdots\) von \(f(x)=0\) zu tun. Sobald aber in jenem Intervall nur noch ein \(x_k\) gelegen ist, handelt es sich nur noch um die Kettenbruchentwicklung:
\[\alpha=e_0+\frac{1}{e_1+\frac{1}{e_2+\ddots}}\]
einer einzelnen Wurzel \(\alpha\) von \(f(x)=0\). \emph{Die Näherungsbrüche des Kettenbruchs liefern uns dann die Näherungswerte für \(\alpha\).}

Die Methode möge angewandt werden auf die schon \Go{or-f-FR1-247}{S. 247} betrachtete Gleichung:
\[x^{3}+x^{2}-4x-3=0,\]
und zwar zur näheren Bestimmung der im Intervall \(1<\alpha<2\) gelegenen Wurzel \(\alpha\). Man stellt hier ohne besondere Mühe den Kettenbruch:
\[\alpha=(1,1,10,2,1,1,2,1,12,\cdots)\]
fest, dessen Näherungsbrüche:
\[\begin{gathered} \frac{p_1}{q_1}=1,\quad \frac{p_2}{q_2}=2,\quad \frac{p_3}{q_3}=\frac{21}{11},\quad \frac{p_4}{q_4}=\frac{44}{23},\quad \frac{p_5}{q_5}=\frac{65}{34},\quad \frac{p_6}{q_6}=\frac{109}{57}, \\ \frac{p_7}{q_7}=\frac{283}{148},\quad \frac{p_8}{q_8}=\frac{392}{205},\quad \frac{p_9}{q_9}=\frac{4987}{2608},\quad \cdots. \end{gathered}\] \NFolio{FR1}{252}Die beiden letzten Näherungsbrüche liefern auf sechs Dezimalstellen berechnet:
\[\frac{p_8}{q_8}=1,912195\cdots,\quad \frac{p_9}{q_9}=1,912193\cdots.\]
Der Wert \(\alpha=1,192193\Sic{72}\) ist also nur noch um weniger als drei Einheiten der sechsten Dezimalstelle zu klein.

\Head{\SecKey{2.3-s4}\HeadMark{2.3-h693}{§ 4. Näherungsmethode von Laguerre}§ 4. Näherungsmethode von Laguerre.}
Eine etwas tiefer liegende, mit invariantentheoretischen Rechnungen zu entwickelnde Methode zur angenäherten Berechnung der Wurzeln einer Gleichung hat \Sp{Laguerre}\Fn{„Sur une méthode pour obtenir par approximation les racines d'une équation algébrique, qui a toutes ses racines réelles“, Annales de Mathémat., 2. Reihe, Bd. 19 (1880) oder Oeuvres de Laguerre, Paris (1898), Bd. 1, S. 87.} angegeben. Er betrachtet allein den Fall einer Gleichung \(n^{\text{ten}}\) Grades mit ausschließlich reellen und verschiedenen Wurzeln \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\), die wir etwa nach wachsender Größe angeordnet denken. Auf diesen Fall bezog sich auch bereits der Schlußsatz von \Go{or-f-FR1-209}{S. 209}. Die hier auszuführenden Rechnungen schließen sich an die damaligen unmittelbar an; nur erfahren die Bezeichnungen mit Rücksicht auf die Einfachheit der Formeln ein paar unwesentliche Abänderungen.

Nach \Go{or-eq-103-14}{(14)}, \Go{or-f-FR1-30}{S. 30}, besteht die Gleichung:
\[\sum_{k=1}^{n}\frac{1}{x-\alpha_k}=\frac{f'(x)}{f(x)}.\]
Differenziert man nochmals nach \(x\), so folgt:
\[\EqKey{or-eq-695-1}\sum_{k=1}^{n}\left(\frac{1}{x-\alpha_k}\right)^{2}=\frac{f'(x)^{2}-f(x)f''(x)}{f(x)^{2}}.\tag{1}\]
Ist \(x\) ein von den \(\alpha_k\) verschiedener reeller Wert, so sind die links stehenden \(n\) Summanden alle endlich und positiv. Also gilt für diesen Wert \(x\) und für irgend eine Wurzel \(\alpha\):
\[\frac{1}{(x-\alpha)^{2}}<\frac{f'(x)^{2}-f(x)f''(x)}{f(x)^{2}},\]
woraus umgekehrt:
\[|x-\alpha|>\frac{|f(x)|}{+\sqrt{f'(x)^{2}-f(x)f''(x)}}\tag{2}\]
folgt. Schreibt man für den rechts stehenden Betrag zur Abkürzung \(b\), so folgt, daß im Intervall \((x-b,x+b)\) keine Wurzel \(\alpha\) liegen kann. Wenn \(x\) also etwa zwischen \(\alpha_k\) und \(\alpha_{k+1}\) gewählt war, so hat man in \(x_1=x-b\) und \(x_2=x+b\) erste Näherungswerte für \(\alpha_k\) und \(\alpha_{k+1}\), insofern diese beiden Werte \(x_1\) und \(x_2\) jedenfalls näher als \(x\) an \(\alpha_k\) bzw. \(\alpha_{k+1}\) gelegen sind.

\NFolio{FR1}{253}Dieser Grundgedanke der Laguerreschen Betrachtung wird nun noch wesentlich weiter durchgebildet. Die Formel \Go{or-eq-695-1}{(1)} soll zunächst homogen geschrieben werden. Wir setzen an Stelle von \(x\) den Quotienten \(\frac{x}{y}\) zweier homogener Variablen ein und schreiben entsprechend \(\frac{\alpha_k}{\beta_k}\) an Stelle der einzelnen Wurzel \(\alpha_k\). Dann ist:
\[\EqKey{or-eq-696-3}y^{n}f\left(\frac{x}{y}\right)=\varphi(x,y)\tag{3}\]
eine binäre Form \(n^{\text{ten}}\) Grades. Durch partielle Differentiation nach \(x\) und \(y\) folgt:
\[\EqKey{or-eq-696-4}y^{n-1}f'\left(\frac{x}{y}\right)=\frac{\partial\varphi}{\partial x},\quad ny^{n-1}f\left(\frac{x}{y}\right)-xy^{n-2}f'\left(\frac{x}{y}\right)=\frac{\partial\varphi}{\partial y},\tag{4}\]
sowie für die partiellen zweiten Ableitungen von \(\varphi(x,y)\)
\[\EqKey{or-eq-696-5}\left\{\begin{aligned} y^{n-2}f''\left(\frac{x}{y}\right)&=\frac{\partial^{2}\varphi}{\partial x^{2}}, \\ (n-1)y^{n-2}f'\left(\frac{x}{y}\right)-xy^{n-3}f''\left(\frac{x}{y}\right)&=\frac{\partial^{2}\varphi}{\partial x\partial y}, \\ n(n-1)y^{n-2}f\left(\frac{x}{y}\right)-2(n-1)xy^{n-3}f'\left(\frac{x}{y}\right)+x^{2}y^{n-4}f''\left(\frac{x}{y}\right)&=\frac{\partial^{2}\varphi}{\partial y^{2}}. \end{aligned}\right.\tag{5}\]
Die Hessesche Form \(H(x,y)\) der Form \(\varphi(x,y)\) sei nun unter unwesentlicher Abänderung der Gleichung \Go{or-eq-585-16}{(16)}, \Go{or-f-FR1-209}{S. 209}, durch:
\[(n-1)H(x,y)=\frac{\partial^{2}\varphi(x,y)}{\partial x^{2}}\frac{\partial^{2}\varphi(x,y)}{\partial y^{2}}-\left(\frac{\partial^{2}\varphi(x,y)}{\partial x\partial y}\right)^{2}\tag{6}\]
erklärt. Aus \Go{or-eq-696-5}{(5)} ergibt sich dann:
\[H(x,y)=-y^{2n-4}\left[(n-1)f'\left(\frac{x}{y}\right)^{2}-nf\left(\frac{x}{y}\right)f''\left(\frac{x}{y}\right)\right],\]
woraus man mit Benutzung der ersten Gleichung \Go{or-eq-696-4}{(4)} folgert:
\[\left(\frac{\partial\varphi(x,y)}{\partial x}\right)^{2}-y^{2}H(x,y)=ny^{2n-2}\left[f'\left(\frac{x}{y}\right)^{2}-f\left(\frac{x}{y}\right)f''\left(\frac{x}{y}\right)\right].\]
Schreiben wir die im ersten Gliede links stehende partielle Ableitung kurz \(\varphi_x'(x,y)\), so ergibt sich als \emph{homogene Gestalt der Gleichung} \Go{or-eq-695-1}{(1)}:
\[\EqKey{or-eq-696-7}\sum_{k=1}^{n}\left(\frac{\beta_k}{x\beta_k-y\alpha_k}\right)^{2}=\frac{\varphi_x'(x,y)^{2}-y^{2}H(x,y)}{n\varphi(x,y)^{2}}.\tag{7}\]

Wie schon \Go{or-f-FR1-206}{S. 206} erörtert ist, denken wir uns die reelle Achse im Unendlichen geschlossen. Die Sonderstellung des „Punktes“ \(\infty\) ist durch die homogene Schreibweise hinweggeräumt; er ist durch \(y=0\) gegeben. Um nun die Formel \Go{or-eq-696-7}{(7)} in invariante Gestalt umzuschreiben, verstehen wir unter \(\xi:\eta\) einen beliebigen Punkt der reellen Achse, der nur mit keinem Nullpunkt der Form \(\varphi(x,y)\) zusammenfallen soll. Es sind dann \(\xi\), \(\eta\) zwei \NFolio{FR1}{254}nicht zugleich verschwindende Zahlen, denen wir zwei weitere reelle Zahlen \(d\), \(b\) in der Art zuordnen, daß:
\[s=d\xi-b\eta>0\tag{8}\]
wird. Wir üben dann die Substitution der nicht-verschwindenden Determinante \(s\) aus:
\[\EqKey{or-eq-697-9}x=dx'-by',\quad y=-\eta x'+\xi y'\tag{9}\]
und wollen ihre Wirkung auf die Gleichung \Go{or-eq-696-7}{(7)} feststellen. Da die Bezeichnung \(f\) frei geworden ist, so setzen wir:
\[\EqKey{or-eq-697-10}\varphi(x,y)=\varphi(dx'-by',-\eta x'+\xi y')=f(x',y').\tag{10}\]
Für die Nullpunkte \(\alpha_k':\beta_k'\) dieser Form gilt:
\[\alpha_k=d\alpha_k'-b\beta_k',\quad \beta_k=-\eta\alpha_k'+\xi\beta_k',\tag{11}\]
woraus:
\[\beta_kx-\alpha_ky=s(\beta_k'x'-\alpha_k'y')\tag{12}\]
folgt. Aus \Go{or-eq-697-10}{(10)} und \Go{or-eq-697-9}{(9)} folgt weiter:
\[\varphi_x'(x,y)=\frac{1}{s}\left(\xi\frac{\partial f(x',y')}{\partial x'}+\eta\frac{\partial f(x'y')}{\partial y'}\right)=\frac{1}{s}P_1(x',y'|\xi,\eta),\tag{13}\]
wenn wir die erste Polare der Form \(f(x,y)\) durch:
\[P_1(x,y|\xi,\eta)=\xi\frac{\partial f(x,y)}{\partial x}+\eta\frac{\partial f(x,y)}{\partial y}\tag{14}\]
erklären. Endlich gilt für \(H(x,y)\) als Kovariante des Gewichtes \(2\):
\[H(x,y)=s^{-2}H'(x',y'),\tag{15}\]
wo rechts die Hessesche Form der binären Form \(n^{\text{ten}}\) Grades \(f(x',y')\) gemeint ist. Lassen wir die oberen Indizes bei den neuen Variablen \(x'\), \(y'\), bei den \(\alpha_k'\), \(\beta_k'\) sowie bei \(H'\) wieder fort, \emph{so ergibt sich als invariante Gestalt der Gleichung} \Go{or-eq-695-1}{(1)}:
\[\EqKey{or-eq-697-16}\sum_{k=1}^{n}\left(\frac{\beta_k\xi-\alpha_k\eta}{\beta_kx-\alpha_ky}\right)^{2}=\frac{P_1(x,y|\xi,\eta)^{2}-(\eta x-\xi y)^{2}H(x,y)}{nf(x,y)^{2}},\tag{16}\]
\emph{wo \(\xi:\eta\) ein beliebig wählbarer Punkt ist, der nur mit keinem Nullpunkte von \(f(x,y)\) zusammenfallen soll.} Zur Gleichung \Go{or-eq-696-7}{(7)} gelangen wir zurück, wenn wir \(\xi:\eta\) als Punkt \(\infty\) wählen.

Es sei jetzt \(f(x,y)\) sogleich wieder die Form, die aus der Funktion \(f(x)\) durch Multiplikation mit \(y^{n}\) hervorgeht. Die \(n\) Nullpunkte \(\alpha_k:\beta_k\) der Form \(f(x,y)\) sind dann, wie wir annahmen, alle reell und verschieden. Wir nennen sie der Kürze halber wie anfangs wieder \(\alpha_k\) und halten an der Annahme fest, daß \(\alpha_1<\alpha_2<\cdots<\alpha_n\) gilt. Der auf der rechten Seite von \Go{or-eq-697-16}{(16)} stehende Ausdruck werde kurz \(\Phi(x,y|\xi,\eta)\) genannt:
\[\Phi(x,y|\xi,\eta)=\frac{P_1(x,y|\xi,y)^{2}-(\eta x-\xi y)^{2}H(x,y)}{nf(x,y)^{2}}\Sic{73}.\tag{17}\] \NFolio{FR1}{255}Da er mit der in \Go{or-eq-697-16}{(16)} links stehenden Summe identisch ist, so muß er beständig positiv sein. Dies ist auch daraus einleuchtend, daß nach \Go{or-f-FR1-209}{S. 209} im Falle der hier vorliegenden Funktion \(f(x)\) die Hessesche Form \(H(x,y)\) beständig negativ ist.

Die Laguerresche Überlegung, die wir oben bereits kurz im Anschluß an die Gleichung \Go{or-eq-695-1}{(1)} andeuteten, ist nun die folgende: Der Punkt \(x:y\) sei fest gewählt und falle weder mit dem Punkte \(\xi:\eta\) noch mit einem Nullpunkte von \(f(x,y)\) zusammen. Wir berechnen den zugehörigen endlichen positiven Wert:
\[\Phi=\Phi(x,y|\xi,\eta).\tag{18}\]
Mittels zweier neuen homogenen Variablen \(X\), \(Y\) bilden wir die Funktion:
\[\EqKey{or-eq-699-19}F(X,Y)=\left(\frac{Y\xi-X\eta}{Yx-Xy}\right)^{2}.\tag{19}\]
Sie ist eine rationale Funktion zweiten Grades von \(X:Y\), die längs der reellen Achse nirgends negativ wird, einmal verschwindet, nämlich im Punkte \(\xi:\eta\), und einmal unendlich wird, nämlich im Punkte \(x:y\). Für irgend einen der \(n\) Nullpunkte \(\alpha_k:\beta_k\) von \(f(x,y)\) gilt:
\[\EqKey{or-eq-699-20}F(\alpha_k,\beta_k)<\Phi,\tag{20}\]
da zufolge \Go{or-eq-697-16}{(16)} erst die Summe aller \(n\) Werte \(F(\alpha_k,\beta_k)\), gebildet für \(k=1,\penalty300 2,\penalty300 \cdots,\penalty300 n\), gleich \(\Phi\) ist. Beschreiben wir demnach, nötigenfalls auf der im Unendlichen geschlossen gedachten reellen Achse, vom Punkte \(x:y\) aus beiderseits die Strecken bis zu den beiden nächstgelegenen Nullpunkten von \(f(x,y)\), so wird \(F(X,Y)\), vom Werte \(+\infty\) beginnend, bis zu zwei Werten abnehmen, die zufolge \Go{or-eq-699-20}{(19)}\Sic{74} kleiner als \(\Phi\) sind. Also wird \(F(X,Y)\) beiderseits mindestens je einmal den Wert \(\Phi\) passieren, bevor vom Punkte \(X:Y\) die Nullpunkte von \(f(x,y)\) erreicht werden. \(F(X,Y)\) kann aber auch nur je einmal den Wert \(\Phi\) durchlaufen, da die Gleichung \(F(X,Y)=\Phi\) oder ausführlich geschrieben:
\[\EqKey{or-eq-699-21}(X\eta-Y\xi)^{2}-(Xy-Yx)^{2}\Phi(x,y|\xi,\eta)=0\tag{21}\]
für \(X:Y\) quadratisch ist. Nennt man die beiden Lösungen dieser quadratischen Gleichung \(X:Y\) und \(X':Y'\), von denen die erste die kleinere sei, so ergibt sich der Satz: \emph{Die im Unendlichen geschlossen gedachte reelle Achse wird durch die Punkte \(X:Y\) und \(X':Y'\) in zwei Teile zerlegt, von denen folgende Aussage gilt: Im einen Teile liegt der Punkt \(x:y\), im anderen die sämtlichen Nullpunkte von \(f(x,y)\) sowie auch der Punkt \(\xi:\eta\).}

Wir wollen noch die beiden Fälle besonders aussprechen, daß der Punkt \(x:y\) zwischen \(\alpha_k:\beta_k\) und \(\alpha_{k+1}:\beta_{k+1}\) liegt, und daß er zweitens der Punkt \(\infty\) ist, wo alsdann \(x=1\), \(y=0\) gesetzt werden mag: \emph{Wählt man \(x:y\) zwischen zwei aufeinanderfolgenden Wurzeln \(\alpha_k\), \(\alpha_{k+1}\), so gelten die Ungleichungen:}
\[\EqKey{or-eq-700-22}\frac{\alpha_k}{\beta_k}<\frac{X}{Y}<\frac{x}{y}<\frac{X'}{Y'}<\frac{\alpha_{k+1}}{\beta_{k+1}},\tag{22}\] \NFolio{FR1}{256}\emph{so daß \(X:Y\) näher an \(\alpha_k\) und \(X':Y'\) näher an \(\alpha_{k+1}\) liegt als \(x:y\).} Im zweiten Falle findet man den Satz: \emph{Die beiden Lösungen der Gleichung:}
\[(X\eta-Y\xi)^{2}-Y^{2}\Phi(1,0|\xi,\eta)=0\tag{23}\]
\emph{liefern zwei Schranken, innerhalb deren alle Wurzeln von \(f(x,y)=0\) sowie auch der Punkt \(\xi:\eta\) gelegen sind:}
\[\EqKey{or-eq-700-24}\frac{X}{Y}<\frac{\alpha_1}{\beta_1}<\frac{\alpha_2}{\beta_2}<\cdots<\frac{\alpha_n}{\beta_n}<\frac{X'}{Y'}.\tag{24}\]

Der Punkt \(\xi:\eta\) ist frei wählbar und von dieser Auswahl hängen die beiden Wurzeln \(X:Y\) der quadratischen Gleichung \Go{or-eq-699-21}{(21)} ab. Es entsteht die Frage, wie man \(\xi:\eta\) zu wählen hat, damit die beiden Wurzeln der Gleichung \Go{or-eq-699-21}{(21)} in \Go{or-eq-700-22}{(22)} möglichst gute Annäherungen an die Werte \(\alpha_k:\beta_k\) und \(\alpha_{k+1}:\beta_{k+1}\) bzw. in \Go{or-eq-700-24}{(24)} möglichst enge Schranken für alle Wurzeln liefern. Es handelt sich also um die Berechnung der Extremwerte von \(X:Y\) bei variablem \(\xi:\eta\). Die Bedingung für einen Extremwert \(X:Y\) ist die, daß die erste Ableitung von \(X:Y\) in bezug auf \(\xi:\eta\) verschwindet. Nun liefert die Gleichung \Go{or-eq-699-21}{(21)} nach Teilung durch \(y^{2}\Sic{75}Y^{2}\) eine Relation, die sowohl in \(X:Y\) wie in \(\xi:\eta\) vom zweiten Grade ist. Die eben genannte Bedingung läuft dann darauf hinaus, daß die Ableitung der linken Seite dieser Relation in bezug auf \(\xi:\eta\) verschwindet. Die quadratische Gleichung für \(\xi:\eta\) soll also eine zweifache Lösung haben, die dann auch reell ist. \emph{Wir bevorzugen also denjenigen Punkt \(\xi:\eta\), für den die Diskriminante der in} \Go{or-eq-699-21}{(21)} \emph{links stehenden binären quadratischen Form der \(\xi\), \(\eta\) verschwindet.}

Nach Multiplikation mit \(nf^{2}\) möge diese Form:
\[A\xi^{2}+2B\xi\eta+C\eta^{2}\]
lauten. Die Koeffizienten \(A\), \(B\), \(C\) haben dann folgende Bedeutung:
\[\begin{aligned} A&=nf^{2}Y^{2}-(Xy-Yx)^{2}(f_x'^{2}-y^{2}H), \\ B&=-nf^{2}XY-(Xy-Yx)^{2}(f_x'f_y'+xyH), \\ C&=nf^{2}X^{2}-(Xy-Yx)^{2}(f_y'^{2}-x^{2}H), \end{aligned}\]
wo \(x\), \(y\) die Argumente von \(f\), \(H\), \(f_x'\), \(f_y'\) sind. Die Entwicklung der Gleichung \(B^{2}-AC=0\) erfordert eine kleine Zwischenrechnung, bei der man von der Eulerschen Relation \(xf_x'+yf_y'=nf\) Gebrauch zu machen hat. Nach Fortnahme unbrauchbarer Faktoren gelangt man zu der Gleichung:
\[\EqKey{or-eq-702-25}(Xf_x'+Yf_y')^{2}+(n-1)(Xy-Yx)^{2}H=0.\tag{25}\]

Die Rückkehr zur nichthomogenen Schreibweise wird durch die Formeln \Go{or-eq-696-3}{(3)} ff. vermittelt, in die man \(f(x,y)\) an Stelle der Form \(\varphi(x,y)\) einzutragen hat. Man setze weiter \(Y=1\) und, falls zunächst der Punkt \(x:y\) zwischen der \(k^{\text{ten}}\) und \((k+1)^{\text{ten}}\) Wurzel von \(f(x)\) liegt, auch \(y=1\). Man gelangt dann zu folgendem, die Laguerresche Näherungsmethode darstellenden Satze: \emph{Hat die reelle Gleichung \(n^{\text{ten}}\) Grades \(f(x)=0\) lauter} \NFolio{FR1}{257}\emph{reelle und verschiedene Wurzeln \(\alpha_1<\alpha_2<\cdots<\alpha_n\), und liegt \(x\) zwischen \(\alpha_k\) und \(\alpha_{k+1}\), so genügen die beiden Werte:}
\[\EqKey{or-eq-703-26}X,X'=x-\frac{nf(x)}{f'(x)\pm\sqrt{(n-1)^{2}f'(x)^{2}-n(n-1)f(x)f''(x)}}\tag{26}\]
\emph{den Ungleichungen:}
\[\EqKey{or-eq-703-27}\alpha_k<X<x<X'<\alpha_{k+1}\tag{27}\]
\emph{und mögen als erste Näherungswerte für \(\alpha_k\) und \(\alpha_{k+1}\) dienen.} Will man die Genauigkeit steigern, so benutze man \(X\) bzw. \(X'\) als Wert \(x\) und wende die Regel erneut an. Um zwei äußere Schranken für die gesamten Wurzeln \(\alpha_k\) zu gewinnen, tragen wir in \Go{or-eq-702-25}{(25)}:
\[f(x,y)=a_0x^{n}+a_1x^{n-1}y+a_2x^{n-2}y^{2}+\cdots\]
ein, berechnen \(f_x'\), \(f_y'\) und \(H\) für \(x=1\), \(y=0\), \(Y=1\) und lösen die entstehende Gleichung nach \(X\) auf. Es entsteht der Satz: \emph{Die sämtlichen Wurzeln \(\alpha_k\) unserer Gleichung \(f(x)=0\) liegen innerhalb der beiden Schranken:}
\[\EqKey{or-eq-703-28}X,X'=\frac{1}{na_0}\left(-a_1\pm\sqrt{(n-1)^{2}a_1^{2}-2n(n-1)a_0a_2}\right).\tag{28}\]
Benutzt man diese beiden Zahlen als Näherungswerte für die kleinste und die größte Wurzel \(\alpha_1\) und \(\alpha_n\), so kann man aus ihnen genauere Näherungswerte mittels der Regel \Go{or-eq-703-26}{(26)} berechnen.

Die Laguerresche Formel \Go{or-eq-703-26}{(26)} reiht sich ihrer Art nach der Newtonschen Näherungsregel \Go{or-eq-670-2}{(2)}, \Go{or-f-FR1-242}{S. 242}, an, stellt aber eine wesentliche Verfeinerung dieser Regel dar. Wir wollen ihre Brauchbarkeit an der wiederholt betrachteten kubischen Gleichung:
\[\EqKey{or-eq-704-29}f(x)=x^{3}+x^{2}-4x-3=0\tag{29}\]
prüfen, deren drei Wurzeln:
\[\alpha_1=-2,19\cdots,\quad \alpha_2=-0,7135\cdots,\quad \alpha_3=1,91219\cdots\]
bis zu den hier angegebenen Dezimalstellen oben bereits berechnet sind. Die Gleichung \Go{or-eq-703-28}{(28)} liefert:
\[\frac{1}{3}\left(-1-\sqrt{52}\right)<\alpha_1<\alpha_2<\alpha_3<\frac{1}{3}\left(-1+\sqrt{52}\right).\]
Die Schranken sind \(-2,737\cdots\) und \(2,07\cdots\), so daß wenigstens die obere Schranke um weniger als zwei Einheiten der ersten Dezimalstelle von \(\alpha_3\) abweicht. Wählen wir, um Näherungswerte für \(\alpha_2\) und \(\alpha_3\) zu gewinnen, \(x=0\), so lautet die Kette der Ungleichungen \Go{or-eq-703-27}{(27)}:
\[\alpha_2<-0,6428\cdots<0<1,5<\alpha_3.\]
Setzt man hierauf \(x=-0,6\) und andererseits \(x=1,5\), so erhält man bereits die guten Näherungen:
\[\alpha_2<-0,71315\cdots,\quad 1,9117\cdots<\alpha_3.\] \NFolio{FR1}{258}Für die Annäherung an \(\alpha_3\) von rechts her kann man auch \(x=2\) in \Go{or-eq-703-26}{(26)} eintragen und findet:
\[\alpha_3<\frac{122-\sqrt{123}}{58}=1,91223\cdots,\]
ein Wert, der nur noch um weniger als fünf Einheiten der fünften Stelle zu groß ist.

\Head{\SecKey{2.3-s5}\HeadMark{2.3-h705}{§ 5. Trigonometrische Lösung der kubischen Gleichungen}§ 5. Trigonometrische Lösung der kubischen Gleichungen.}
Für die angenäherte Lösung kubischer Gleichungen kann man sich der trigonometrischen Tafeln bedienen. Die Gleichung werde in der Gestalt:
\[\EqKey{or-eq-706-1}x^{3}\pm px-q=0\tag{1}\]
geschrieben, so daß die Cardanische Formel \Go{or-eq-498-25}{(25)}, \Go{or-f-FR1-178}{S. 178}, als Lösung ergibt:
\[x=\sqrt[3]{\frac{q+w}{2}}+\sqrt[3]{\frac{q-w}{2}},\quad w=\sqrt{q^{2}\pm\frac{4}{27}p^{3}}.\tag{2}\]
Die einfachen Fälle \(q=0\), \(p=0\) oder \(w=0\) lassen wir beiseite. Die Zahl \(q\) sei positiv, d. h. das Absolutglied der Gleichung sei negativ, was nötigenfalls durch Übergang zur Gleichung für \(-x\) erreicht wird. Auch \(p\) sei positiv; die beiden Möglichkeiten eines positiven oder negativen Koeffizienten des linearen Gliedes sind in \Go{or-eq-706-1}{(1)} durch das Doppelzeichen vorgesehen.

Es gelte erstens das obere Zeichen in \Go{or-eq-706-1}{(1)}. Dann ist die Diskriminante der Gleichung negativ, \(w\) ist reell, und man hat eine reelle und zwei komplexe Wurzeln. In diesem Falle gibt es einen bestimmten spitzen Winkel \(\vartheta\), der die Gleichung:
\[\EqKey{or-eq-707-3}q=\operatorname{cotg}\vartheta\sqrt{\frac{4p^{3}}{27}}\tag{3}\]
befriedigt. Hieraus ergibt sich leicht:
\[w=\frac{1}{\sin\vartheta}\sqrt{\frac{4p^{3}}{27}},\tag{4}\]
und man gewinnt den Satz: \emph{Gilt in} \Go{or-eq-706-1}{(1)} \emph{das obere Zeichen, so berechnen sich die Wurzeln der kubischen Gleichung mittels des aus} \Go{or-eq-707-3}{(3)} \emph{zu berechnenden spitzen Hilfswinkels \(\vartheta\) in der Gestalt:}
\[x=\sqrt{\frac{p}{3}}\left(\varrho^{\nu}\sqrt[3]{\operatorname{cotg}\frac{\vartheta}{2}}-\varrho^{-\nu}\sqrt[3]{\operatorname{tg}\frac{\vartheta}{2}}\right),\quad \nu=0,1,2,\tag{5}\]
\emph{wo \(\varrho\) die komplexe dritte Wurzel der Einheit \(\frac{-1+i\sqrt{3}}{2}\) ist.}

Gilt in \Go{or-eq-706-1}{(1)} das untere Zeichen, ist aber \(27q^{2}>4p^{3}\), so bleibt \(w\) reell, und man hat wieder eine reelle und zwei komplexe Wurzeln. Jetzt gibt es einen bestimmten spitzen Winkel \(\vartheta\), der die Gleichung befriedigt:
\[\EqKey{or-eq-708-6}q=\frac{1}{\sin\vartheta}\sqrt{\frac{4p^{3}}{27}},\tag{6}\] \NFolio{FR1}{259}in dem nun umgekehrt \(w\) die Darstellung gestattet:
\[w=\operatorname{cotg}\vartheta\sqrt{\frac{4p^{3}}{27}}.\tag{7}\]
Man gelangt leicht zu dem Satze: \emph{Gilt in} \Go{or-eq-706-1}{(1)} \emph{das untere Zeichen und ist \(27q^{2}>4p^{3}\), so stellen sich die drei Wurzeln der Gleichung mittels des durch} \Go{or-eq-708-6}{(6)} \emph{erklärten spitzen Hilfswinkels \(\vartheta\) in der Gestalt dar:}
\[x=\sqrt{\frac{p}{3}}\left(\varrho^{\nu}\sqrt[3]{\operatorname{cotg}\frac{\vartheta}{2}}+\varrho^{-\nu}\sqrt[3]{\operatorname{tg}\frac{\vartheta}{2}}\right),\quad \nu=0,1,2.\tag{8}\]

Es bleibt endlich der „casus irreducibilis“ übrig (vgl. \Go{or-f-FR1-188}{S. 188}). Es gilt das untere Zeichen in \Go{or-eq-706-1}{(1)}, und man hat \(27q^{2}<4p^{3}\), so daß, obschon jetzt alle Wurzeln reell sind, \(w\) imaginär wird und also die Berechnung der Wurzeln unmittelbar aus der Cardanischen Formel unter Vermeidung komplexer Zahlen ausgeschlossen erscheint. Hier ist man auf die Berechnung mittels trigonometrischer Funktionen angewiesen. Es gibt jetzt einen bestimmten spitzen Winkel, der die Gleichung:
\[\EqKey{or-eq-709-9}q=\cos\vartheta\sqrt{\frac{4p^{3}}{27}}\tag{9}\]
befriedigt. Für \(w\) berechnet sich hieraus der rein imaginäre Wert:
\[w=i\sin\vartheta\sqrt{\frac{4p^{3}}{27}},\tag{10}\]
woraus man für \(x\) den Ausdruck gewinnt:
\[x=\sqrt{\frac{p}{3}}\left(\sqrt[3]{\cos\vartheta+i\sin\vartheta}+\sqrt[3]{\cos\vartheta-i\sin\vartheta}\right).\]
Nun folgt aus dem Moivreschen Satze:
\[\sqrt[3]{\cos\vartheta\pm i\sin\vartheta}=\cos\frac{\vartheta+2\nu\pi}{3}\pm i\sin\frac{\vartheta+2\nu\pi}{3},\quad \nu=0,1,2.\]
Man gelangt hieraus leicht zu folgendem Ergebnis: \emph{Im „casus irreducibilis“, d. h. falls in} \Go{or-eq-706-1}{(1)} \emph{das untere Zeichen gilt und \(27q^{2}<4p^{3}\) ist, berechnen sich die drei nunmehr reellen Wurzeln der kubischen Gleichung mittels des aus} \Go{or-eq-709-9}{(9)} \emph{festzustellenden spitzen Hilfswinkels \(\vartheta\) in den folgenden Gestalten:}
\[x=2\sqrt{\frac{p}{3}}\cos\frac{\vartheta}{3},\quad -2\sqrt{\frac{p}{3}}\cos\frac{\pi-\vartheta}{3},\quad -2\sqrt{\frac{p}{3}}\cos\frac{\pi+\vartheta}{3}.\tag{11}\]

Die Gleichung \Go{or-eq-704-29}{(29)}, \Go{or-f-FR1-257}{S. 257}, rechnet sich in:
\[\left(x+\frac{1}{3}\right)^{3}-\frac{13}{3}\left(x+\frac{1}{3}\right)-\frac{43}{27}=0\]
um; bei ihr liegt der „casus irreducibilis“ vor. Man hat hier:
\[43=\cos\vartheta\cdot 26\cdot\sqrt{13}\] \NFolio{FR1}{260}und findet mittels der Tafeln:
\[\vartheta=62^{0}\,41'\,49,5'',\]
sowie weiter:
\[\cos\frac{\vartheta}{3}=0,934211,\quad \cos\frac{\pi-\vartheta}{3}=0,776036,\quad \cos\frac{\pi+\vartheta}{3}=0,158175.\]
Da \(2\sqrt{\frac{p}{3}}=2,4037012\) ist, so ergibt sich bei Anordnung nach wachsender Größe:
\[x+\frac{1}{3}=-1,86535866;\quad -0,3802054;\quad 2,2455641.\]
Man findet also als Wurzeln der kubischen Gleichung \Go{or-eq-704-29}{(29)}, \Go{or-f-FR1-257}{S. 257}:
\[\alpha_1=-2,19869199\cdots,\quad \alpha_2=-0,7135387\cdots,\quad \alpha_3=1,9122308\cdots.\]

\Head{\SecKey{2.3-s6}\HeadMark{2.3-h711}{§ 6. Lösung dreigliedriger Gleichungen}§ 6. Lösung dreigliedriger Gleichungen.}
\Sp{Gauß} hat eine Methode entwickelt, mittels der von ihm berechneten Tafel der Additions- und Subtraktionslogarithmen die reellen Wurzeln von Gleichungen, die nur aus drei Gliedern bestehen, zu berechnen\Fn{Man vgl. die 1849 mitgeteilten „Beiträge zur Theorie der algebraischen Gleichungen“ (zweite Abhandlung), Gauß' Werke, Bd. 3, S. 85.}. Eine solche dreigliedrige oder trinomische Gleichung hat die Gestalt:
\[x^{m+n}+ax^{m}+b=0,\]
so daß insbesondere alle quadratischen und kubischen Gleichungen hierher gehören. Da ein Zeichenwechsel von \(x\) statthaft ist, so kann man sich auf die Aufsuchung positiver Wurzeln beschränken. Die Koeffizienten \(a\), \(b\) können dann nicht beide positiv sein. Wir unterscheiden entsprechend die drei Möglichkeiten:
\[\begin{aligned} &\text{I.} & &x^{m+n}+px^{m}-q=0, \\ &\text{II.} & &x^{m+n}-px^{m}-q=0, \\ &\text{III.} & &x^{m+n}-px^{m}+q=0, \end{aligned}\]
indem wir \(p\) und \(q\) als positiv voraussetzen. Nach der Cartesischen Regel von \Go{or-f-FR1-197}{S. 197} haben die Gleichungen I und II je eine positive Wurzel, die Gleichung III aber zwei oder keine.

Zur Abkürzung setze man:
\[\EqKey{or-eq-713-1}\lambda=\frac{q^{n}}{p^{m+n}}\tag{1}\]
und schreibe die drei Gleichungen I ff. bzw. um in:
\[\frac{x^{m+n}}{q}+\frac{px^{m}}{q}=1,\quad \frac{p}{x^{n}}+\frac{q}{x^{m+n}}=1,\quad \frac{x^{n}}{p}+\frac{q}{px^{m}}=1.\] \NFolio{FR1}{261}Im Anschluß an diese Gestalten unserer Gleichungen suchen wir sie mittels je eines spitzen Winkels \(\vartheta\) zu lösen, indem wir setzen:
\[\begin{aligned} &\text{I.} & \frac{x^{m+n}}{q}&=(\sin\vartheta)^{2}, & \frac{px^{m}}{q}&=(\cos\vartheta)^{2}, & \lambda&=\frac{(\sin\vartheta)^{2m}}{(\cos\vartheta)^{2m+2n}}, \\ &\text{II.} & \frac{q}{x^{m+n}}&=(\sin\vartheta)^{2}, & \frac{p}{x^{n}}&=(\cos\vartheta)^{2}, & \lambda&=\frac{(\sin\vartheta)^{2n}}{(\cos\vartheta)^{2m+2n}}, \\ &\text{III.} & \frac{x^{n}}{p}&=(\sin\vartheta)^{2}, & \frac{q}{px^{m}}&=(\cos\vartheta)^{2}, & \lambda&=(\sin\vartheta)^{2m}(\cos\vartheta)^{2n}. \end{aligned}\]
Die Gleichung für \(\lambda\) folgt hier jedesmal aus den beiden voraufgehenden Gleichungen auf Grund der Erklärung \Go{or-eq-713-1}{(1)} von \(\lambda\). Bei variablem \(\vartheta\) tritt, wie man leicht feststellt, das Maximum von \((\sin\vartheta)^{2m}\cdot(\cos\vartheta)^{2n}\) ein, wenn \(\vartheta\) der Gleichung \(m(\cos\vartheta)^{2}=n(\sin\vartheta)^{2}\) genügt. \emph{Damit die Gleichung} III \emph{zwei reelle und positive Wurzeln hat, muß der aus} \Go{or-eq-713-1}{(1)} \emph{folgende Wert \(\lambda\) kleiner oder gleich diesem Maximum sein}\Fn{Der Fall der Gleichheit führt auf eine Doppelwurzel und ist ganz einfach, da die Wurzel durch Lösung der reinen Gleichung \((m+n)x^{n}=mp\) gewonnen wird.}:
\[\lambda\leqq\frac{m^{m}n^{n}}{(m+n)^{m+n}}\tag{2}\]
Dieser im dritten Falle noch zulässige Maximalwert von \(\lambda\) möge durch \(M\) bezeichnet werden.

Aus dem gegebenen Werte \(\lambda\) hat man nun zunächst auf Grund der zwischen \(\vartheta\) und \(\lambda\) bestehenden Relation in den Fällen I und II den einen zugehörigen spitzen Winkel \(\vartheta\) zu bestimmen, im Falle III aber, falls \(\lambda<M\) ist, die beiden spitzen Winkel. Hat man \(\vartheta\), so ist die Berechnung von \(x\) leicht. Die Hauptfrage ist also, wie man die Gleichung zwischen \(\lambda\) und \(\vartheta\) nach \(\vartheta\) löst. Es soll zunächst abgeschätzt werden, ob \(\vartheta\) im ersten oder zweiten Oktanten liegt. Für \(\vartheta=45^{0}\) hat man folgende Werte von \(\lambda\):
\[\text{I.}\quad \lambda=2^{n},\quad \text{II.}\quad \lambda=2^{m},\quad \text{III.}\quad \lambda=2^{-m-n}.\]
Im ersten und zweiten Falle wächst \(\lambda\) als Funktion von \(\vartheta\) beständig, und zwar von \(0\) bis \(\infty\), falls \(\vartheta\) wachsend den ersten Quadranten durchläuft. Hieraus ergibt sich der Satz: \emph{In den Fällen I und II liegt \(\vartheta\) im ersten oder zweiten Oktanten, je nachdem \(\lambda\) kleiner oder größer als \(2^{n}\) bzw. \(2^{m}\) ist.} Im Falle III wächst \(\lambda\) als Funktion von \(\vartheta\) von \(0\) bis zum Maximalwerte \(M\), der bei dem aus \((\operatorname{tg}\vartheta)^{2}=\frac{m}{n}\) folgenden Winkel eintritt, und nimmt dann wieder bis \(0\) ab, falls \(\vartheta\) wachsend den ersten Quadranten durchläuft. Eine einfache Überlegung führt zu dem Satze: \emph{Gilt im Falle III die Ungleichung \(\lambda>2^{-m-n}\), so liegen beide spitze Winkel im ersten oder zweiten Oktanten, je nachdem \(m<n\) oder \(m>n\) ist}\Fn{Der Fall \(m=n\) ist besonders einfach und kann beiseite gelassen werden.}. \emph{Gilt aber \(\lambda<2^{-m-n}\), so liegt einer der Winkel \(\vartheta\) im ersten, der andere aber im zweiten Oktanten}\Fn{Für \(\lambda=2^{-m-n}\) ist \(\vartheta=45^{0}\) der eine Winkel, während der andere dem ersten oder zweiten Oktanten angehört, je nachdem \(m<n\) oder \(m>n\) ist.}.

\NFolio{FR1}{262}Es werden nun drei positive Zahlen \(a\), \(b\), \(c\) von folgender Bedeutung eingeführt:
\[\begin{aligned} 0&<\vartheta<45^{0}, & a&=(\operatorname{cotg}\vartheta)^{2}, & \frac{1}{b}&=(\cos\vartheta)^{2}, & \frac{1}{c}&=(\sin\vartheta)^{2}, \\ 45^{0}&<\vartheta<90^{0}, & a&=(\operatorname{tg}\vartheta)^{2}, & \frac{1}{b}&=(\sin\vartheta)^{2}, & \frac{1}{c}&=(\cos\vartheta)^{2}. \end{aligned}\]
Für diese Zahlen gelten dann folgende Angaben:
\[a>1,\quad b=1+\frac{1}{a},\quad c=1+a,\quad ab=c.\tag{3}\]
Schreibt man demnach für die dekadischen Logarithmen von \(a\), \(b\) und \(c\) die Abkürzungen:
\[\log a=A,\quad \log b=\log\left(1+\frac{1}{a}\right)=B,\quad \log c=\log(1+a)=C,\tag{4}\]
so sind \(A\), \(B\) und \(C\) gerade die drei Größen, deren zusammengehörige Werte in der Gaußschen Tafel der Additions- und Subtraktionslogarithmen nebeneinander geordnet sind\Fn{Die ursprüngliche Tafel ist bereits den älteren Auflagen des logarithmisch-trigonometrischen Handbuches von Vega eingefügt. Eine siebenstellige Tafel ist später von \Sp{Zech} berechnet und in die Vega-Hülssesche Sammlung mathematischer Tafeln aufgenommen.}.

In den verschiedenen Fällen bestätige man jetzt zunächst die folgenden Angaben:
\[\begin{aligned} &\text{I.} & \lambda&<2^{n}, & \lambda&=\frac{b^{m+n}}{c^{m}}=\frac{b^{n}}{a^{m}}=\frac{c^{n}}{a^{m+n}}, \\ & & & & x&=\sqrt[m+n]{\frac{q}{c}}=\sqrt[m]{\frac{q}{pb}}=\sqrt[n]{\frac{p}{a}}, \\ & & \lambda&>2^{n}, & \lambda&=\frac{c^{m+n}}{b^{m}}=a^{m+n}b^{n}=a^{m}c^{n}, \\ & & & & x&=\sqrt[m+n]{\frac{q}{b}}=\sqrt[m]{\frac{q}{pc}}=\sqrt[n]{pa}. \\ &\text{II.} & \lambda&<2^{m}, & \lambda&=\frac{b^{m+n}}{c^{n}}=\frac{b^{m}}{a^{n}}=\frac{c^{m}}{a^{m+n}}, \\ & & & & x&=\sqrt[m+n]{qc}=\sqrt[m]{\frac{qa}{p}}=\sqrt[n]{pb}, \\ & & \lambda&>2^{m}, & \lambda&=\frac{c^{m+n}}{b^{n}}=a^{m+n}b^{m}=a^{n}c^{m}, \\ & & & & x&=\sqrt[m+n]{qb}=\sqrt[m]{\frac{q}{pa}}=\sqrt[n]{pc}. \end{aligned}\]
\NFolio{FR1}{263}\[\begin{aligned} &\text{III.} & 0&<\vartheta<45^{0}, & \frac{1}{\lambda}&=b^{n}c^{m}=a^{m}b^{m+n}=\frac{c^{m+n}}{a^{n}}, \\ & & & & x&=\sqrt[m+n]{\frac{q}{a}}=\sqrt[m]{\frac{qb}{p}}=\sqrt[n]{\frac{p}{c}}, \\ & & 45^{0}&<\vartheta<90^{0}, & \frac{1}{\lambda}&=b^{m}c^{n}=a^{n}b^{m+n}=\frac{c^{m+n}}{a^{m}}, \\ & & & & x&=\sqrt[m+n]{qa}=\sqrt[m]{\frac{qc}{p}}=\sqrt[n]{\frac{p}{b}}. \end{aligned}\]

Wie nun weiter zu verfahren ist, wird am besten sogleich an einem Beispiele dargelegt. Wir wählen die Gleichung fünften Grades:
\[x^{5}-7x+3=0,\]
deren eine positive Wurzel \Go{or-f-FR1-244}{S. 244} auf acht Dezimalstellen zu:
\[x=0,43068841\cdots\]
festgestellt wurde. Es liegt der Fall III vor, und zwar gilt:
\[m=1,\quad n=4,\quad p=7,\quad q=3,\quad \lambda=\frac{3^{4}}{7^{5}}<\frac{1}{2^{5}},\]
so daß ein Winkel \(\vartheta\) dem Intervall \(0<\vartheta<45^{0}\) angehört. Setzen wir \(\log a=A\), \(\log b=B\), so gilt nach den eben angegebenen Regeln:
\[\begin{gathered} -\log\lambda=5\log 7-4\log 3=\log(ab^{5}),\quad A+5B=2,3170048, \\ \log x=B+\log 3-\log 7. \end{gathered}\]
Aus der zweiten Gleichung hat man nun mittels der Zechschen Tafeln \(A\) und \(B\) zu bestimmen. Zu \(A=2,30\) gehört \(B=0,0021712\). Dieser Wert ist noch etwas zu klein, während \(A=2,31\) sich als bereits zu groß erweist. Die „partes proportionales“ der Tafel gestatten zu interpolieren und liefern:
\[B=0,0021400,\quad \log x=9,6341633-10,\quad x=0,43068849\cdots,\]
ein Wert, der erst in der achten Dezimalstelle unrichtig ist.

Eine weitere Kürzung der Rechnung ermöglicht ein von \Sp{Gundelfinger} herausgegebenes Tafelwerk\Fn{„Tafeln zur Berechnung der reellen Wurzeln sämtlicher trinomischer Gleichungen“. Leipzig 1897.}. Liegt z. B. der Fall II vor, so setze man:
\[\frac{x^{m+n}}{q}=\frac{px^{m}}{q}+1,\quad \frac{px^{m}}{q}=a,\quad \frac{x^{m+n}}{q}=c=1+a.\]
Es folgt dann für die Logarithmen \(A\) und \(C\) von \(a\) und \(c=1+a\):
\[\begin{aligned} A&=m\log x+\log p-\log q, \\ C&=(m+n)\log x-\log q, \end{aligned}\]
woraus sich durch Elimination von \(\log x\) ergibt:
\[\EqKey{or-eq-718-5}A-\frac{m}{m+n}C=\log p-\frac{n}{m+n}\log q.\tag{5}\] \NFolio{FR1}{264}In der Gundelfingerschen Tafel sind nun nicht nur die zusammengehörigen Werte von \(A\) und \(C\) gegeben, sondern auch noch die zugehörigen Werte von \((A-\mu C)\) für die echt gebrochenen Beträge \(\mu=0,05\), \(\mu=0,1\), \(\mu=0,15\), \(\cdots\), \(\mu=0,95\). Die Tafel gestattet also aus dem zunächst zu berechnenden Werte der rechten Seite von \Go{or-eq-718-5}{(5)} direkt die Ablesung von \(A\) und \(C\). Zur Berechnung von \(x\) knüpft man dann etwa an die Gleichung:
\[\log x=\frac{C+\log q}{m+n}.\]

Übrigens sei noch erwähnt, daß \Sp{Gauß} im letzten Teile der \Go{or-f-FR1-260}{S. 260} genannten Abhandlung auch eine Methode zur Berechnung der komplexen Wurzeln dreigliedriger Gleichungen entwickelt hat.

Wenn auch durch die voraufgehenden Entwicklungen wenigstens bei reellen Gleichungen Wege angegeben sind, um aus den Koeffizienten Näherungswerte der Wurzeln zu berechnen, so sind diese Entwicklungen doch weit davon entfernt, den inneren Zusammenhang zwischen den Koeffizienten und den Wurzeln aufzudecken. Die Erkenntnis dieses Zusammenhanges aber darf man als die wichtigste Errungenschaft in der Entwicklung der Algebra des vorigen Jahrhunderts ansehen. Wenn auch in dieser Entwicklung ein erster sehr wesentlicher Schritt in der Gaußschen Theorie der Kreisteilungsgleichungen geschehen war, so erwuchs die Theorie in ihrer Allgemeinheit doch erst auf der Grundlage der Galoisschen Ideen und heißt demnach die \emph{Galoissche Gleichungstheorie}\Fn{\Sp{Galois} ist 1832 kaum 20jährig gestorben. Seine anfangs schwer zugänglichen und wenig verstandenen Arbeiten sind 1846 von Liouville in Bd. 11 seines Journals gesammelt. Eine deutsche Ausgabe ist von Maser bearbeitet (Berlin, 1889).}. Die jetzt folgenden Grundlagen dieser Theorie bauen sich auf den drei Grundbegriffen der „\emph{Gruppe}“, des „\emph{Zahlkörpers}“ und der „\emph{Irreduzibilität}“ auf.

\selectlanguage{german}\frenchspacing
\clearpage\VolumeStart{3.1}{Dritter Abschnitt. Galoissche Gleichungstheorie}
\UnitStart{3.1}{PART THREE, CHAPTER 1}{3.1. Endliche Gruppen}
\Source{Braunschweig: Vieweg, 1924, pp.~265--309}
\PaperTitle{\NFolio{FR1}{265}Erstes Kapitel.\NL Endliche Gruppen.}
\Head{\SecKey{3.1-s1}\HeadMark{3.1-h721}{§ 1. Begriff einer Gruppe}§ 1. Begriff einer Gruppe.}
Der Begriff einer „\emph{Gruppe}“, der im Mittelpunkte der folgenden Entwicklungen stehen wird, mag an der Hand einiger einfacher Beispiele eingeführt werden. Ist \(n\) eine positive ganze Zahl, so heißen irgend zwei ganze Zahlen \(\alpha\) und \(\beta\) „\emph{nach dem Modul \(n\) oder modulo \(n\) kongruent}“, falls ihre Division durch \(n\) gleiche Reste liefert und also ihre Differenz \((\alpha-\beta)\) durch \(n\) teilbar ist. Man drückt dies in der Zahlentheorie durch die „\emph{Kongruenz}“:
\[\EqKey{or-eq-722-1}\alpha\equiv\beta \pmod{n}\tag{1}\]
aus. Ist \((\alpha-\beta)\) nicht durch \(n\) teilbar, so heißen \(\alpha\) und \(\beta\) modulo \(n\) oder kurz \(\mkern-8mu\mon{n}\) „\emph{inkongruent}“. Jede ganze Zahl ist \(\mkern-8mu\mon{n}\) mit einer und nur einer unter den \(n\) ersten nicht-negativen ganzen Zahlen \(0\), \(1\), \(2\), \(\cdots\), \(n-1\) kongruent. Wenn man also alle \(\mkern-8mu\mon{n}\) kongruenten Zahlen in eine „\emph{Zahlklasse}“ zusammenfaßt, so hat man \(\mkern-8mu\mon{n}\), im ganzen \(n\) verschiedene Zahlklassen, die man durch die in ihnen enthaltenen Zahlen \(0\), \(1\), \(2\), \(\cdots\), \(n-1\) repräsentieren kann. Trifft die Kongruenz \Go{or-eq-722-1}{(1)} zu, so ist \(\alpha=\beta+\varkappa n\), wo auch \(\varkappa\) eine ganze Zahl ist. Der größte gemeinschaftliche Teiler von \(\beta\) und \(n\) ist demnach stets auch der größte gemeinschaftliche Teiler von \(\alpha\) und \(n\). Alle Zahlen der einzelnen Zahlklasse haben demnach mit dem Modul \(n\) stets einen und denselben größten gemeinsamen Teiler, der als größter gemeinsamer Teiler der Zahlklasse und des Moduls \(n\) bezeichnet werden kann. Ist die Primfaktorenzerlegung von \(n\) durch:
\[n=p_1^{\nu_1}\cdot p_2^{\nu_2}\cdot p_3^{\nu_3}\cdots\tag{2}\]
gegeben, so sind bekanntlich unter den \(n\) die Zahlklassen repräsentierenden Zahlen \(0\), \(1\), \(2\), \(\cdots\), \(n-1\) im ganzen:
\[\EqKey{or-eq-722-3}\varphi(n)=n\left(1-\frac{1}{p_1}\right)\left(1-\frac{1}{p_2}\right)\left(1-\frac{1}{p_3}\right)\cdots\tag{3}\] \NFolio{FR1}{266}gegen \(n\) teilerfremde Zahlen enthalten\Fn{Man vgl. die von \Sp{Dedekind} herausgegebenen „Vorlesungen über Zahlentheorie“ von \Sp{Dirichlet}, 4. Aufl. (Braunschweig 1894), S. 19. Dies Buch soll in Zukunft mit „Dirichlet-Dedekind“ zitiert werden.}. Also hat man \(\mkern-8mu\mon{n}\), auch \(\varphi(n)\) gegen \(n\) teilerfremde Zahlklassen, die durch \(K_0\), \(K_1\), \(K_2\), \(\cdots\), \(K_{\varphi-1}\) bezeichnet werden mögen. Aus den beiden Kongruenzen:
\[\alpha\equiv\alpha',\quad \beta\equiv\beta' \pmod{n}\]
folgt leicht:
\[\alpha\beta\equiv\alpha'\beta' \pmod{n}.\]
Sind dabei \(\alpha\) und \(\beta\) teilerfremd gegen \(n\), so gilt dasselbe von \(\alpha\beta\). Wenn man also irgend zwei Zahlen der gegen \(n\) teilerfremden Klassen \(K_a\) und \(K_b\) miteinander multipliziert, so ist das Produkt immer in einer mit \(K_a\) und \(K_b\) eindeutig bestimmten, gegen \(n\) teilerfremden Klasse \(K_c\) enthalten. Man kann demnach von einem Produkte der beiden Klassen \(K_a\) und \(K_b\) sprechen, das eine bestimmte Klasse \(K_c\) ist:
\[K_b\cdot K_a=K_c.\tag{4}\]
Man sagt: \emph{Die \(\varphi\) Zahlklassen \(K_0\), \(K_1\), \(K_2\), \(\cdots\), \(K_{\varphi-1}\) bilden eine „Gruppe“ der „Ordnung“ \(\varphi\), und man faßt als eine erste Eigenschaft dieser Gruppe die, daß zwei Zahlklassen der Gruppe, miteinander multipliziert, stets wieder eine in der Gruppe enthaltene Klasse liefern.}

Wir betrachten zweitens ein reguläres Ikosaeder und bemerken, daß dieses durch eine gewisse Anzahl von Drehungen um seinen Mittelpunkt in sich selbst übergeführt wird. Um die einzelne Drehung dieser Art festzulegen, wählen wir eine Ecke \(e\) des Ikosaeders und eine von \(e\) auslaufende Kante \(k\) aus und schreiben dann vor, in welche Ecke \(e'\) die Ecke \(e\) übergehen soll und in welche der fünf von \(e'\) auslaufende Kante\Sic{76} \(k'\) die Kante \(k\) übergeführt werden soll. Da wir im ganzen \(12\) Ecken haben und von jeder Ecke fünf Kanten auslaufen, so haben wir im ganzen \(12\cdot 5=60\) Drehungen des Ikosaeders in sich, die „Drehung“, bei der das Ikosaeder in Ruhe bleibt, als solche mitgerechnet. Diese \(60\) „Ikosaederdrehungen“ mögen \(D_0\), \(D_1\), \(D_2\), \(\cdots\), \(D_{59}\) genannt werden. Übt man zwei Drehungen \(D_a\) und \(D_b\) hintereinander aus, so nimmt das Ikosaeder eine Lage an, die man auch direkt durch eine bestimmte einzelne Drehung \(D_c\) erreichen kann. Wird also das Ergebnis der hintereinander ausgeübten Drehungen \(D_a\) und \(D_b\) symbolisch als „Produkt“ \(D_b\cdot D_a\), bei dieser Anordnung der „Faktoren“, bezeichnet, so gilt:
\[\EqKey{or-eq-723-5}D_b\cdot D_a=D_c,\tag{5}\]
und wir notieren den Satz: \emph{Die \(60\) Drehungen des Ikosaeders in sich bilden eine „Gruppe“ zusammengehöriger Operationen, wobei zwei Operationen hintereinander ausgeübt stets wieder eine Operation der Gruppe ergeben.}

Es sei drittens \(z\) eine komplexe Variable, und es mögen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) irgend vier ganze Zahlen bedeuten, die die Gleichung \(\alpha\delta-\beta\gamma=1\) erfüllen. Mit ihnen bilden wir die „lineare ganzzahlige Substitution der Determinante \(1\)“:
\[z'=\frac{\alpha z+\beta}{\gamma z+\delta},\quad \alpha\delta-\beta\gamma=1.\tag{6}\] \NFolio{FR1}{267}Es gibt unendlich viele solche Substitutionen, die man in eine Reihe anordnen kann und in dieser Anordnung durch \(S_0\), \(S_1\), \(S_2\), \(\cdots\) oder ausführlicher durch \(z'=S_0(z)\), \(z'=S_1(z)\), \(z'=S_2(z)\), \(\cdots\) bezeichnen mag. Die sogenannte „identische Substitution“ \(z'=z\) ist dabei mitzurechnen und möge in der angegebenen Anordnung als \(S_0\) voranstehen. Übt man nun zunächst:
\[z'=S_a(z)=\frac{\alpha z+\beta}{\gamma z+\delta}\]
aus und wendet sodann auf \(z'\) die Substitution:
\[z''=S_b(z')=\frac{\alpha'z'+\beta'}{\gamma'z'+\delta'}\]
an, so findet man nach kurzer Zwischenrechnung:
\[\EqKey{or-eq-724-7}z''=S_b\left(S_a(z)\right)=\frac{(\alpha'\alpha+\beta'\gamma)z+(\alpha'\beta+\beta'\delta)}{(\gamma'\alpha+\delta'\gamma)z+(\gamma'\beta+\delta'\delta)}\tag{7}\]
und bestätigt leicht die Gleichung:
\[\begin{gathered} (\alpha'\alpha+\beta'\gamma)(\gamma'\beta+\delta'\delta)-(\alpha'\beta+\beta'\delta)(\gamma'\alpha+\delta'\gamma) \\ =(\alpha'\delta'-\beta'\gamma')(\alpha\delta-\beta\gamma)=1. \end{gathered}\]
Es ist demnach \(z''=S_c(z)\), wo \(S_c\) wieder eine unserer ganzzahligen Substitutionen der Determinante \(1\) ist. Man sagt: \emph{Die ganzzahligen linearen Substitutionen der Determinante \(1\) bilden in ihrer Gesamtheit eine „Gruppe“, insofern die aufeinanderfolgenden Anwendungen zweier von ihnen, \(S_a\) und \(S_b\), wieder zu einer solchen Substitution \(S_c\) hinführen.} Wir schreiben die entstehende Substitution \(S_c\) symbolisch wieder als Produkt von \(S_a\) und \(S_b\), wobei die „Faktoren“ des Produktes entsprechend der in \Go{or-eq-724-7}{(7)} vorliegenden Anordnung von rechts nach links gelesen die Reihenfolge der Anwendung der Substitutionen ergeben:
\[S_b\cdot S_a=S_c.\tag{8}\]
Der Übereinstimmung halber haben wir auch in \Go{or-eq-723-5}{(5)} diese Anordnung der „Faktoren“ befolgt. Man überzeuge sich, indem man die Substitution \(S_a\cdot S_b\) wie oben \(S_b\cdot S_a\) wirklich ausrechnet, daß \(S_a\cdot S_b\) im allgemeinen von der Substitution \(S_b\cdot S_a\) verschieden ist.

Die vorstehenden Beispiele sind weder erschöpfend behandelt, noch geben sie eine vollständige Erklärung des Gruppenbegriffes. Sie dienen nur dazu, ein wesentliches Kennzeichen dieses Begriffes zu veranschaulichen, und sollen die folgende abstrakte Begriffserklärung verständlicher machen. Es sei ein System von gleichartigen Operationen oder gleichartigen analytischen Ausdrücken oder sonst irgendwie erklärten mathematischen Gebilden vorgelegt, die wir, um von jeder besonderen Einkleidung abzusehen, „Elemente“ nennen und durch \(E_0\), \(E_1\), \(E_2\), \(\cdots\) bezeichnen. Die Anzahl verschiedener Elemente kann endlich oder unendlich groß sein; doch nehmen wir zunächst an, daß sie endlich und gleich \(m\) sei. Weiter soll ein Gesetz der Zusammensetzung irgend zweier Elemente \(E_a\) und \(E_b\) zu einem symbolisch als „Produkt“ zu schreibenden eindeutig bestimmten Ergebnis \NFolio{FR1}{268}\(E_b\cdot E_a\) existieren. Dann gilt folgende Erklärung: \emph{Die \(m\) verschiedenen Elemente \(E_0\), \(E_1\), \(E_2\), \(\cdots\), \(E_{m-1}\) bilden eine „Gruppe“ \(\mathfrak{G}_m\) der „Ordnung“ \(m\), wenn folgende drei Bedingungen erfüllt sind:}

I. \emph{Das Ergebnis der Zusammensetzung \(E_b\cdot E_a\) irgend zweier Elemente \(E_a\) und \(E_b\) ist wieder eines der Elemente;}

II. \emph{Für die nach} I \emph{herstellbaren symbolischen Produkte von drei Faktoren gilt das assoziative Gesetz:}
\[\EqKey{or-eq-727-9}E_c\cdot(E_b\cdot E_a)=(E_c\cdot E_b)\cdot E_a;\tag{9}\]

III. \emph{Ist \(E_b\neq E_c\), d. h. sind \(E_b\) und \(E_c\) irgend zwei verschiedene Elemente, und ist \(E_a\) irgend ein Element, so gilt auch:}
\[E_b\cdot E_a\neq E_c\cdot E_a\text{ \emph{und} }E_a\cdot E_b\neq E_a\cdot E_c.\tag{10}\]

Eine Gruppe endlicher Ordnung soll kurz eine „\emph{endliche Gruppe}“ genannt werden, eine solche unendlicher Ordnung aber eine „\emph{unendliche Gruppe}“. Für eine unendliche Gruppe sollen die drei Bedingungen I, II, III gleichfalls gelten. Es ist aber hier noch eine vierte Bedingung hinzuzusetzen, auf die wir bald zurückkommen. Bei den drei vorausgeschickten Beispielen, von denen die beiden ersten endliche Gruppen \(\mathfrak{G}_{\varphi}\) und \(\mathfrak{G}_{60}\) liefern, während das dritte Beispiel eine unendliche Gruppe ergibt, haben wir auf die Eigenschaft I immer besonders Gewicht gelegt. Aber auch die Eigenschaften II und III sind erfüllt, worauf indessen hier nicht näher eingegangen wird.

Durch Induktion zeigt man übrigens, daß das assoziative Gesetz für symbolische Produkte von Elementen allgemein gilt. So folgt z. B. durch zweimalige Anwendung der Regel \Go{or-eq-727-9}{(9)}:
\[E_d\cdot\left(E_c\cdot(E_b\cdot E_a)\right)=(E_d\cdot E_c)\cdot(E_b\cdot E_a)=\left((E_d\cdot E_c)\cdot E_b\right)\cdot E_a.\]
Demgegenüber gilt das „kommutative Gesetz“ für die symbolischen Produkte nicht oder doch nicht für jede Gruppe, wie wir am dritten obigen Beispiele zeigten. Auch bei der \(\mathfrak{G}_{60}\) der Ikosaederdrehungen gilt dies Gesetz nicht. Dagegen gilt beim ersten Beispiele der \(\mathfrak{G}_{\varphi}\) für je zwei Zahlklassen die Gleichung \(K_b\cdot K_a=K_a\cdot K_b\). Hier sind, wie man sagt, je zwei Elemente miteinander „\emph{vertauschbar}“. \emph{Eine Gruppe, bei der je zwei Elemente miteinander vertauschbar sind, heißt eine „kommutative“ oder „Abelsche Gruppe“.} Wir gehen auf diese Gruppen im nächsten Kapitel besonders ein.

\Head{\SecKey{3.1-s2}\HeadMark{3.1-h731}{§ 2. Einheitselemente und inverse Elemente}§ 2. Einheitselemente und inverse Elemente.}
Ist \(E_a\) irgend eines der \(m\) Elemente einer vorgelegten endlichen Gruppe \(\mathfrak{G}_m\), so sind die \(m\) Elemente \(E_0\cdot E_a\), \(E_1\cdot E_a\), \(E_2\cdot E_a\), \(\cdots\), \(E_{m-1}\cdot E_a\) durchweg verschieden (Bedingung III) und stellen also, da sie alle in \(\mathfrak{G}_m\) enthalten sind (Bedingung I), \emph{alle} \(m\) Elemente in irgend einer Reihenfolge dar. Dasselbe gilt von den \(m\) Produkten \(E_a\cdot E_0\), \(E_a\cdot E_1\), \(E_a\cdot E_2\), \(\cdots\), \(E_a\cdot E_{m-1}\). Wenn man demnach \(E_a\) und \(E_c\) willkürlich auswählt, so gibt es immer ein und nur ein Element \(E_b\), das mit \(E_a\) und \(E_c\) die Gleichung \NFolio{FR1}{269}\(E_b\cdot E_a=E_c\) befriedigt, und ebenso gibt es nur ein Element \(E_d\), das die Gleichung \(E_a\cdot E_d=E_c\) erfüllt.

Dieser Schluß kann bei unendlichen Gruppen nicht mehr gezogen werden. Freilich sind auch hier z. B. alle Produkte \(E_0\cdot E_a\), \(E_1\cdot E_a\), \(E_2\cdot E_a\), \(\cdots\) verschieden; aber man kann noch nicht schließen, daß diese Produkte die Gruppe völlig erschöpfen. Man nimmt demnach, was hier sogleich noch festgestellt werden mag, in die Erklärung einer \emph{unendlichen} Gruppe noch folgende vierte Bedingung auf:

IV. \emph{Sind \(E_a\) und \(E_c\) irgend zwei Elemente der unendlichen Gruppe, so gibt es in dieser ein und nur ein Element \(E_b\), das die Gleichung \(E_b\cdot E_a=E_c\) befriedigt, und ebenso ein und nur ein Element \(E_d\), das die Gleichung \(E_a\cdot E_d=E_c\) erfüllt.}

Wir setzen jetzt insbesondere \(E_c=E_a\) und können dann, mag die Ordnung endlich sein oder nicht, folgende Schlüsse ziehen. Für jedes Element \(E_a\) gibt es ein und nur ein, etwa durch \(E_{(a)}\) zu bezeichnendes Element, das die Gleichung \(E_{(a)}\cdot E_a=E_a\) befriedigt, und ebenso ein bestimmtes Element \(E_{(a)}'\), das die Gleichung \(E_a\cdot E_{(a)}'=E_a\) erfüllt. Aus diesen beiden Gleichungen folgt weiter:
\[E_{(a)}\cdot(E_a\cdot E_d)=E_a\cdot E_d,\quad (E_b\cdot E_a)\cdot E_{(a)}'=E_b\cdot E_a.\]
Nun kann man \(E_d\) und \(E_b\) so bestimmen, daß die Produkte \(E_a\cdot E_d\) und \(E_b\cdot E_a\) ein ganz beliebig gewähltes Element \(E_c\) liefern. Es gilt also:
\[E_{(a)}\cdot E_c=E_c,\quad E_c\cdot E_{(a)}'=E_c,\]
so daß alle Elemente \(E_{(0)}\), \(E_{(1)}\), \(E_{(2)}\), \(\cdots\) einander gleich sind und ebenso alle Elemente \(E_{(0)}'\), \(E_{(1)}'\), \(E_{(2)}'\), \(\cdots\). Schreiben wir demnach für die beiden hiernach allein verbleibenden Elemente \(E\) und \(E'\), so gilt für jedes \(E_a\):
\[E\cdot E_a=E_a,\quad E_a\cdot E'=E_a.\]
Man setze hier insbesondere \(E_a=E\) und findet:
\[E\cdot E=E,\quad E\cdot E'=E,\text{ also }E\cdot E=E\cdot E'.\]
Zufolge der Eigenschaft III sind also \(E\) und \(E'\) nicht voneinander verschieden. Das hiermit gefundene Element \(E\) wollen wir jetzt als Element \(E_0\) in der Reihe der Elemente an die Spitze stellen und „\emph{Einheitselement}“ nennen; es spielt in der Tat bei den symbolischen Produkten die Rolle der Einheit und wird dieserhalb auch kurz durch \(1\) bezeichnet: \emph{In jeder endlichen oder unendlichen Gruppe gibt es ein und nur ein „Einheitselement“ \(E_0=1\), das die Eigenschaft besitzt, mit irgend einem \(E_a\) der Gruppe die Ergebnisse \(E_0\cdot E_a=E_a\) und \(E_a\cdot E_0=E_a\) zu liefern.}

Weiter gibt es in der Gruppe zwei eindeutig bestimmte Elemente \(E_b\) und \(E_d\), die den Gleichungen \(E_b\cdot E_a=E_0\) und \(E_a\cdot E_d=E_0\) entsprechen. Aus ihnen folgt:
\[E_b\cdot(E_a\cdot E_d)=E_b\cdot E_0=E_0\cdot E_d,\quad E_b=E_d.\]
Die Elemente \(E_b\) und \(E_d\) sind also einander gleich und liefern das zu \(E_a\) „\emph{inverse Element}“, das man durch \(E_a^{-1}\) bezeichnet: \emph{Zu jedem Elemente \(E_a\) gibt es in der Gruppe ein eindeutig bestimmtes „inverses Element“} \NFolio{FR1}{270}\emph{\(E_a^{-1}\), das mit \(E_a\) in der einen oder anderen Anordnung zusammengesetzt beide Male das Einheitselement liefert:}
\[E_a\cdot E_a^{-1}=E_0=1,\quad E_a^{-1}\cdot E_a=E_0=1.\tag{1}\]
\emph{Zu \(E_a^{-1}\) ist natürlich wieder \(E_a\) invers.}

\Head{\SecKey{3.1-s3}\HeadMark{3.1-h737}{§ 3. Begriff des Teilers einer Gruppe}§ 3. Begriff des Teilers einer Gruppe.}
Die zunächst folgenden Entwicklungen beziehen sich allein auf endliche Gruppen \(\mathfrak{G}_m\). Für die Elemente, die in den folgenden Formeln beständig auftreten, müssen wir verschiedenartige Bezeichnungen zur Hand haben. Wir benutzen die im dritten Beispiele des \Go{or-3.1-s1}{§ 1} schon verwandte Bezeichnung \(S\), sowie die folgenden Buchstaben des Alphabets \(T\), \(U\), \(\cdots\). Es sei nun eine \(\mathfrak{G}_m\) mit den Elementen \(S_0=1\), \(S_1\), \(S_2\), \(\cdots\), \(S_{m-1}\) vorgelegt. Eine Gruppe \(\mathfrak{G}_{\mu}\) der Ordnung \(\mu\), deren Elemente in \(\mathfrak{G}_m\) enthalten sind, heißt alsdann ein „\emph{Teiler}“ oder eine „\emph{Untergruppe}“ von \(\mathfrak{G}_m\). Das Einheitselement \(S_0=1\) für sich genommen bildet einen Teiler \(\mathfrak{G}_1\). Ebenso ist die Gesamtgruppe \(\mathfrak{G}_m\) der Erklärung nach zu den Teiler\Sic{77} zu rechnen. Ein Teiler \(\mathfrak{G}_{\mu}\), der nicht alle Elemente von \(\mathfrak{G}_m\) enthält, für den also \(\mu<m\) ist, heißt ein „\emph{echter Teiler}“ von \(\mathfrak{G}_m\).

Es sei nun ein Teiler \(\mathfrak{G}_{\mu}\) mit den Elementen \(T_0=S_0=1\), \(T_1\), \(T_2\), \(\cdots\), \(T_{\mu-1}\) vorgelegt. Ist \(U\) irgend ein Element von \(\mathfrak{G}_m\), so bezeichnet man das System der \(\mu\) verschiedenen Elemente:
\[\EqKey{or-eq-739-1}T_0\cdot U=U,\quad T_1\cdot U,\quad T_2\cdot U,\quad \cdots,\quad T_{\mu-1}\cdot U\tag{1}\]
symbolisch durch \(\mathfrak{G}_{\mu}\cdot U\) und nennt es eine „\emph{Nebengruppe}“ von \(\mathfrak{G}_{\mu}\). Diese Nebengruppe bleibt, abgesehen von der Anordnung ihrer Elemente, unverändert, wenn man \(U\) durch irgend eines ihrer Elemente \(U'=T_a\cdot U\) ersetzt; denn die Elemente \(T_0\cdot T_a\), \(T_1\cdot T_a\), \(T_2\cdot T_a\), \(\cdots\), \(T_{\mu-1}\cdot T_a\) bilden ja wieder die \(\mathfrak{G}_{\mu}\). Zwei Nebengruppen \(\mathfrak{G}_{\mu}\cdot U_1\) und \(\mathfrak{G}_{\mu}\cdot U_2\) sind entweder einander gleich \(\mathfrak{G}_{\mu}\cdot U_1=\mathfrak{G}_{\mu}\cdot U_2\), d. h. sie bestehen, abgesehen von der Anordnung, aus den gleichen Elementen, oder sie haben kein Element gemeinsam. Haben sie nämlich mindestens ein Element \(T_a\cdot U_1=T_b\cdot U_2\) gemein, so gilt:
\[(T_b^{-1}\cdot T_a)U_1=T_c\cdot U_1=U_2,\]
d. h. \(U_2\) gehört der Nebengruppe \(\mathfrak{G}_{\mu}\cdot U_1\) an, so daß \(\mathfrak{G}_{\mu}\cdot U_2=\mathfrak{G}_{\mu}\cdot U_1\) zutrifft. Der Teiler \(\mathfrak{G}_{\mu}\) gehört selbst zu den Nebengruppen; denn er wird als solche erhalten, wenn man \(U=1\) setzt. Alle übrigen Nebengruppen sind keine Gruppen; denn keine von ihnen enthält das Einheitselement.

Es mögen nun, \(\mathfrak{G}_{\mu}\) selbst mitgerechnet, \(s\) verschiedene Nebengruppen \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\mu}\cdot U_1\), \(\mathfrak{G}_{\mu}\cdot U_2\), \(\cdots\), \(\mathfrak{G}_{\mu}\cdot U_{s-1}\) bereits gebildet sein. Ist durch die in ihnen enthaltenen \(\mu\cdot s\) verschiedenen Elemente \(\mathfrak{G}_m\) noch nicht erschöpft, so gibt es noch mindestens ein weiteres Element \(U_s\) in \(\mathfrak{G}_m\), damit aber zugleich \(\mu\) weitere Elemente, die eine neue Nebengruppe \(\mathfrak{G}_{\mu}\cdot U_s\) bilden. Da \(m\) endlich ist, so kommt der Prozeß der Bildung immer neuer Nebengruppen zum Abschluß, und zwar möge \(\mathfrak{G}_m\) durch die \(t\) Nebengruppen \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\mu}\cdot U_1\), \(\mathfrak{G}_{\mu}\cdot U_2\), \(\cdots\), \(\mathfrak{G}_{\mu}\cdot U_{t-1}\) erschöpft werden. Dann ist \(\mu\cdot t=m\), \NFolio{FR1}{271}und wir gelangen zu dem Satze: \emph{Die Ordnung \(\mu\) des Teilers \(\mathfrak{G}_{\mu}\) ist stets ein Teiler der Ordnung \(m\) der Gesamtgruppe \(\mathfrak{G}_m\); der Quotient \(t=\frac{m}{\mu}\) heißt der „Index“ des Teilers. Die Gesamtgruppe \(\mathfrak{G}_m\) läßt sich, dem Teiler \(\mathfrak{G}_{\mu}\) entsprechend, in \(t\) Nebengruppen zerlegen:}
\[\EqKey{or-eq-740-2}\mathfrak{G}_m=\mathfrak{G}_{\mu}+\mathfrak{G}_{\mu}\cdot U_1+\mathfrak{G}_{\mu}\cdot U_2+\cdots+\mathfrak{G}_{\mu}\cdot U_{t-1},\tag{2}\]
\emph{unter \(1\), \(U_1\), \(U_2\), \(\cdots\), \(U_{t-1}\) geeignet gewählte Elemente von \(\mathfrak{G}_m\) verstanden.} Durch die Gleichung \Go{or-eq-740-2}{(2)} soll zum Ausdruck kommen, daß \(\mathfrak{G}_m\) aus dem Gesamtsystem aller \(\mu\cdot t\) Elemente jener Nebengruppen besteht. Ist \(U_1'\) in der Nebengruppe \(\mathfrak{G}_{\mu}\cdot U_a\) enthalten, so ist, wie wir sahen, \(\mathfrak{G}_{\mu}\cdot U_1'=\mathfrak{G}_{\mu}\cdot U_a\). Hieraus ergibt sich leicht, \emph{daß die dem Teiler \(\mathfrak{G}_{\mu}\) entsprechende Zerlegung} \Go{or-eq-740-2}{(2)} \emph{von \(\mathfrak{G}_m\), abgesehen von der Anordnung der Nebengruppen, nur in einer Weise möglich ist.}

Die Bildung von Nebengruppen läßt sich auch so vollziehen, daß man an Stelle von \Go{or-eq-739-1}{(1)} die Elemente:
\[\EqKey{or-eq-741-3}V\cdot T_0=V,\quad V\cdot T_1,\quad V\cdot T_2,\quad \cdots,\quad V\cdot T_{\mu-1}\tag{3}\]
zu einer Nebengruppe \(V\cdot\mathfrak{G}_{\mu}\) vereinigt. Man kann an dies System genau dieselbe Schlußweise knüpfen, wie an das System \Go{or-eq-739-1}{(1)} und gelangt insbesondere wieder zu einer Zerlegung von \(\mathfrak{G}_m\) in \(t\) Nebengruppen:
\[\EqKey{or-eq-741-4}\mathfrak{G}_m=\mathfrak{G}_{\mu}+V_1\cdot\mathfrak{G}_{\mu}+V_2\cdot\mathfrak{G}_{\mu}+\cdots+V_{t-1}\mathfrak{G}_{\mu}.\tag{4}\]
Ist \(V_1^{-1}\) in \(\mathfrak{G}_{\mu}\cdot U_a\) enthalten, so ist \(\mathfrak{G}_{\mu}\cdot U_a=\mathfrak{G}_{\mu}\cdot V_1^{-1}\), und man kann, da in \(\mathfrak{G}_{\mu}\) mit jedem Elemente \(T_b\) auch \(T_b^{-1}\) enthalten ist, die Elemente von \(\mathfrak{G}_{\mu}\cdot U_a\) in der Gestalt:
\[T_0^{-1}\cdot V_1^{-1},\quad T_1^{-1}\cdot V_1^{-1},\quad T_2^{-1}\cdot V_1^{-1},\quad \cdots,\quad T_{\mu-1}^{-1}\cdot V_1^{-1}\]
ansetzen. Dies sind aber genau die zu den Elementen \Go{or-eq-741-3}{(3)} inversen Elemente, so daß wir die beiden Nebengruppen \(V_1\cdot\mathfrak{G}_{\mu}\) und \(\mathfrak{G}_{\mu}\cdot U_a\) selbst als „\emph{einander invers}“ bezeichnen werden: \emph{Die beiden Zerlegungen} \Go{or-eq-740-2}{(2)} \emph{und} \Go{or-eq-741-4}{(4)} \emph{stehen in der Beziehung zueinander, daß die einzelne Zerlegung, abgesehen von der Reihenfolge, aus den zu den Nebengruppen der anderen Zerlegung inversen Nebengruppen besteht.} An Stelle von \Go{or-eq-741-4}{(4)} kann also die Gleichung treten:
\[\mathfrak{G}_m=\mathfrak{G}_{\mu}+U_1^{-1}\cdot\mathfrak{G}_{\mu}+U_2^{-1}\cdot\mathfrak{G}_{\mu}+\cdots+U_{t-1}^{-1}\cdot\mathfrak{G}_{\mu},\tag{5}\]
wo \(U_1\), \(U_2\), \(\cdots\), \(U_{t-1}\) die in \Go{or-eq-740-2}{(2)} benutzten Elemente sind.

Das Problem, alle Teiler einer gegebenen Gruppe \(\mathfrak{G}_m\) aufzustellen, kann je nach Umständen ein sehr schwieriges sein. Es soll hier zunächst nur eine besonders einfache Art von Teilern genannt werden. Aus einem beliebigen Elemente \(S\) von \(\mathfrak{G}_m\) bilden wir die gleichfalls in \(\mathfrak{G}_m\) enthaltenen Elemente:
\[\EqKey{or-eq-742-6}S,\quad S\cdot S=S^{2},\quad S\cdot S\cdot S=S^{3},\quad \cdots,\tag{6}\]
die wir abgekürzt als „Potenzen“ von \(S\) schreiben. Da die Reihe \Go{or-eq-742-6}{(6)} höchstens \(m\) verschiedene Elemente liefern kann, so kommen in ihr sicher \NFolio{FR1}{272}solche Potenzen vor, die ein und dasselbe Element von \(\mathfrak{G}_m\) darstellen. Man möge finden, daß \(S^{n+\nu}=S^{n}\) gilt, wo \(\nu>0\) ist; doch seien die Elemente \(S^{n+1}\), \(S^{n+2}\), \(\cdots\), \(S^{n+\nu-1}\) noch alle von \(S^{n}\) verschieden:
\[S^{n}\cdot S^{\nu}=S^{n},\quad S^{n}\cdot S^{\mu}\neq S^{n},\quad 0<\mu<\nu.\]
Hieraus ergibt sich:
\[S^{\nu}=S_0=1,\quad S^{\mu}\neq 1,\quad 0<\mu<\nu.\tag{7}\]
Von den \(\nu\) Elementen:
\[\EqKey{or-eq-742-8}S,\quad S^{2},\quad S^{3},\quad \cdots,\quad S^{\nu-1},\quad S^{\nu}=S_0=1\tag{8}\]
können aber keine zwei einander gleich sein, da man sonst durch Wiederholung der Überlegung ein dem Einheitselement gleiches \(S^{\mu}\) mit \(0<\mu<\nu\) fände. Weiter folgt aus \(S^{\nu}=S^{\mu}\cdot S^{\nu-\mu}=1\), daß \(S^{\nu-1}\) mit \(S\) invers ist, \(S^{\nu-2}\) mit \(S^{2}\), \(S^{\nu-3}\) mit \(S^{3}\) usw. Verstehen wir unter \(S^{0}\) das Einheitselement sowie allgemein unter \(S^{-n}\) das zu \(S^{n}\) inverse Element, so werden in der unendlichen Reihe:
\[\EqKey{or-eq-742-9}\cdots,\quad S^{-3},\quad S^{-2},\quad S^{-1},\quad S^{0}=1,\quad S,\quad S^{2},\quad S^{3},\quad \cdots\tag{9}\]
zwei Potenzen stets und nur dann das gleiche Element von \(\mathfrak{G}_m\) darstellen, wenn ihre Exponenten \(\mkern-8mu\mon{\nu}\) kongruent sind. In dieser Reihe sind also überhaupt nur \(\nu\) verschiedene Elemente enthalten, und man kann als solche die \(\nu\) Elemente \Go{or-eq-742-8}{(8)} wählen. Bei Fortsetzung der Reihe \Go{or-eq-742-9}{(9)} nach rechts und links kehren dann immer die gleichen Elemente in derselbe\Sic{78} Reihenfolge wieder.

Die Zahl \(\nu\) wird als die „\emph{Periode}“ des Elementes \(S\) bezeichnet. Die Elemente \Go{or-eq-742-8}{(8)} bilden für sich eine Gruppe \(\mathfrak{G}_{\nu}\) der Ordnung \(\nu\), die man als eine „\emph{zyklische Gruppe}“ bezeichnet. Das Element \(S^{a}\cdot S^{b}=S^{a+b}\) ist nämlich in der Reihe \Go{or-eq-742-9}{(9)} und also wieder unter den \(\nu\) Elementen \Go{or-eq-742-8}{(8)} enthalten. Auch die Gruppeneigenschaften II und III weist man leicht an dem System der \(\nu\) Elemente \Go{or-eq-742-8}{(8)} nach. \(S\) heißt ein „\emph{erzeugendes Element}“ der zyklischen Gruppe \(\mathfrak{G}_{\nu}\), insofern alle Elemente von \(\mathfrak{G}_{\nu}\) durch fortgesetzte Zusammensetzung von \(S\) mit sich selbst erzeugt werden können. Da die Ordnung jedes Teilers von \(\mathfrak{G}_m\) in \(m\) aufgeht, so ist die Periode jedes in \(\mathfrak{G}_m\) enthaltenen Elementes ein Teiler von \(m\). Die Aufgabe, alle Teiler von \(\mathfrak{G}_m\) aufzustellen, wird man damit beginnen, zunächst alle zyklischen Teiler von \(\mathfrak{G}_m\) festzustellen. Beispiele folgen unten in großer Zahl.

\Head{\SecKey{3.1-s4}\HeadMark{3.1-h744}{§ 4. Konjugierte Teiler und Normalteiler einer Gruppe}§ 4. Konjugierte Teiler und Normalteiler einer Gruppe.}
Mit zwei Elementen \(T\) und \(U\) von \(\mathfrak{G}_m\) ist stets auch \(T'=U\cdot T\cdot U^{-1}\) in der Gruppe \(\mathfrak{G}_m\) enthalten. Man sagt, das Element \(T'\) entstehe aus \(T\) durch „\emph{Transformation}“ mit \(U\) oder \(T\) gehe in \(T'\) durch Transformation mit \(U\) über. Umgekehrt ist \(T=U^{-1}\cdot T'\cdot U\), so daß \(T'\) durch Transformation mit dem zu \(U\) inversen Elemente \(U^{-1}\) wieder in \(T\) übergeht. Zwei Elemente \(T\) und \(T'\) von \(\mathfrak{G}_m\) heißen „\emph{in \(\mathfrak{G}_m\) konjugiert}“ oder „\emph{gleichberechtigt}“, \NFolio{FR1}{273}falls in \(\mathfrak{G}_m\) ein \(U\) vorkommt, das \(T\) in \(T'\) transformiert\Fn{Bei der Aussage „in \(\mathfrak{G}_m\) konjugiert“ kann der Zusatz „in \(\mathfrak{G}_m\)“ fortgelassen werden, wenn kein Zweifel über die in Betracht kommende Gruppe besteht.}. Mittels des assoziativen Gesetzes beweist man leicht:
\[T'^{\mu}=(U\cdot T\cdot U^{-1})^{\mu}=U\cdot T^{\mu}\cdot U^{-1}.\]
Aus \(T^{\mu}=1\) folgt \(T'^{\mu}=1\) und umgekehrt: \emph{Konjugierte Elemente haben demnach stets die gleiche Periode.} Das Einheitselement ist nur mit sich selbst konjugiert; es ist das einzige Element der Periode \(1\). Sind \(T\) und \(T_1\) verschieden, so sind stets auch die beiden Elemente:
\[T'=U\cdot T\cdot U^{-1},\quad T_1'=U\cdot T_1\cdot U^{-1}\]
verschieden.

Irgend zwei Elemente \(T_a\) und \(T_b\) von \(\mathfrak{G}_m\), die auch einander gleich sein dürfen, mögen durch Transformation mit \(U\) in \(T_a'\) und \(T_b'\) übergehen. Dann gilt zufolge des assoziativen Gesetzes:
\[\EqKey{or-eq-746-1}T_b'\cdot T_a'=(U\cdot T_b\cdot U^{-1})\cdot(U\cdot T_a\cdot U^{-1})=U\cdot(T_b\cdot T_a)\cdot U^{-1},\tag{1}\]
so daß \(T_b\cdot T_a\) durch \(U\) in \(T_b'\cdot T_a'\) transformiert wird. Liefern die Elemente \(T_0=1\), \(T_1\), \(T_2\), \(\cdots\), \(T_{\mu-1}\) einen Teiler \(\mathfrak{G}_{\mu}\) von \(\mathfrak{G}_m\), so bezeichnen wir mit \(U\cdot\mathfrak{G}_{\mu}\cdot U^{-1}\) das System der \(\mu\) verschiedenen Elemente \(1\), \(U\cdot T_1\cdot U^{-1}\), \(U\cdot T_2\cdot U^{-1}\), \(\cdots\), \(U\cdot T_{\mu-1}\cdot U^{-1}\). Dieses System hat zufolge \Go{or-eq-746-1}{(1)} das Kennzeichen I einer Gruppe, und auch die beiden anderen Kennzeichen stellt man sofort fest. Man sagt, der Teiler \(\mathfrak{G}_{\mu}\) von \(\mathfrak{G}_m\) gehe durch Transformation mit \(U\) in den Teiler \(\mathfrak{G}_{\mu}'=U\cdot\mathfrak{G}_{\mu}\cdot U^{-1}\) über, und umgekehrt wird \(\mathfrak{G}_{\mu}'\) durch Transformation mit \(U^{-1}\) in \(\mathfrak{G}_{\mu}\) übergeführt. Zwei Teiler \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\mu}'\), die in dieser Art durch Transformation mit Elementen \(U\) bzw. \(U^{-1}\) von \(\mathfrak{G}_m\) ineinander übergehen, heißen „\emph{in \(\mathfrak{G}_m\) konjugiert}“ oder kurz „\emph{konjugiert}“ („\emph{gleichberechtigt}“).

Die Elemente zweier konjugierter Teiler \(\mathfrak{G}_{\mu}\) und \(\mathfrak{G}_{\mu}'\) von \(\mathfrak{G}_m\) sind einander umkehrbar eindeutig zugeordnet, indem man dem Elemente \(T_a\) von \(\mathfrak{G}_{\mu}\) das Element \(T_a'=U\cdot T_a\cdot U^{-1}\) entsprechen läßt. Dabei gilt, wenn \(T_b\cdot T_a=T_c\) ist, zufolge \Go{or-eq-746-1}{(1)} stets auch \(T_b'\cdot T_a'=T_c'\). Die Regel, nach der sich je zwei Elemente von \(\mathfrak{G}_{\mu}\) zu einem dritten Elemente dieser Gruppe zusammensetzen, überträgt sich also unverändert auf die zugeordneten Elemente des konjugierten Teilers. Zwei Gruppen gleicher Ordnung, deren Elemente in dieser Art umkehrbar eindeutig einander zugeordnet sind, heißen „\emph{isomorph}“. Es gilt also der Satz: \emph{Zwei in \(\mathfrak{G}_m\) konjugierte Teiler \(\mathfrak{G}_{\mu}\) und \(\mathfrak{G}_{\mu}'\) sind isomorph.} Wir besprechen hier einstweilen nur Eigenschaften der Gruppen, die unabhängig von der besonderen Bedeutung oder Darstellungsform der Elemente sind. In diesen Eigenschaften werden demnach isomorphe Gruppen stets übereinstimmen.

Stimmen die Elemente \(T_a'=U\cdot T_a\cdot U^{-1}\) des mit \(\mathfrak{G}_{\mu}\) konjugierten Teilers, abgesehen von der Reihenfolge, mit den \(T_a\) überein, so sind die Gruppen \(\mathfrak{G}_{\mu}'\) und \(\mathfrak{G}_{\mu}\) einander gleich. Dann ist also:
\[U\cdot\mathfrak{G}_{\mu}\cdot U^{-1}=\mathfrak{G}_{\mu},\quad U\cdot\mathfrak{G}_{\mu}=\mathfrak{G}_{\mu}\cdot U,\tag{2}\] \NFolio{FR1}{274}und man sagt, die Gruppe \(\mathfrak{G}_{\mu}\) sei mit dem Elemente \(U\) „\emph{vertauschbar}“. Der Teiler \(\mathfrak{G}_{\mu}\) ist mit jedem seiner eigenen Elemente vertauschbar. Allgemein besteht der Satz: \emph{Alle Elemente \(U\) von \(\mathfrak{G}_m\), mit denen der Teiler \(\mathfrak{G}_{\mu}\) vertauschbar ist, bilden eine Gruppe \(\mathfrak{G}_{\mu\cdot\tau}\), in der \(\mathfrak{G}_{\mu}\) als Teiler enthalten ist.} Aus:
\[\EqKey{or-eq-748-3}U_1\cdot\mathfrak{G}_{\mu}\cdot U_1^{-1}=\mathfrak{G}_{\mu},\quad U_2\cdot\mathfrak{G}_{\mu}\cdot U_2^{-1}=\mathfrak{G}_{\mu}\tag{3}\]
folgt nämlich auf Grund des assoziativen Gesetzes, das man auf die hier vorliegenden symbolischen Produkte leicht überträgt:
\[(U_2\cdot U_1)\cdot\mathfrak{G}_{\mu}\cdot(U_2\cdot U_1)^{-1}=U_2\cdot(U_1\cdot\mathfrak{G}_{\mu}\cdot U_1^{-1})\cdot U_2^{-1}=U_2\cdot\mathfrak{G}_{\mu}\cdot U_2^{-1}=\mathfrak{G}_{\mu},\]
so daß aus \Go{or-eq-748-3}{(3)} auch die Vertauschbarkeit von \(\mathfrak{G}_{\mu}\) mit \(U_2\cdot U_1\) folgt. Die Gruppenkennzeichen II und III sind hier immer von selbst erfüllt, da es sich überall um Elemente von \(\mathfrak{G}_m\) handelt. Die Gruppe der \(U\), mit denen \(\mathfrak{G}_{\mu}\) vertauschbar ist, enthält \(\mathfrak{G}_{\mu}\) als Teiler und hat demnach als Ordnung ein Vielfaches \(\mu\tau\) von \(\mu\).

Ist \(t\) wie in \Go{or-3.1-s3}{§ 3} der Index von \(\mathfrak{G}_{\mu}\), so hat \(\mathfrak{G}_{\mu\tau}\) als Teiler von \(\mathfrak{G}_m\) den Index \(\frac{t}{\tau}\). Die Gruppe \(\mathfrak{G}_m\) sei nun entsprechend dem Teiler \(\mathfrak{G}_{\mu\tau}\) in die Nebengruppen:
\[\EqKey{or-eq-749-4}\mathfrak{G}_m=\mathfrak{G}_{\mu\tau}+V_1\cdot\mathfrak{G}_{\mu\tau}+V_2\cdot\mathfrak{G}_{\mu\tau}+\cdots+V_{\frac{t}{\tau}-1}\mathfrak{G}_{\mu\tau}\tag{4}\]
zerlegt. Alle Elemente der einzelnen Nebengruppe \(V_a\cdot\mathfrak{G}_{\mu\tau}\) liefern dann, zur Transformation von \(\mathfrak{G}_{\mu}\) verwendet, einen und denselben mit \(\mathfrak{G}_{\mu}\) konjugierten Teiler:
\[\mathfrak{G}_{\mu}^{(a)}=V_a\cdot\mathfrak{G}_{\mu}\cdot V_a^{-1}.\]
Elemente aus zwei verschiedenen Nebengruppen \Go{or-eq-749-4}{(4)} ergeben dagegen verschiedene konjugierte Teiler. Würde nämlich:
\[V_b\cdot\mathfrak{G}_{\mu}\cdot V_b^{-1}=V_a\cdot\mathfrak{G}_{\mu}\cdot V_a^{-1}\]
zutreffen, so müßte \(\mathfrak{G}_{\mu}\) mit \(V_a^{-1}\cdot V_b\) vertauschbar sein, und also wäre \(V_a^{-1}\cdot V_b\) ein Element \(U\) von \(\mathfrak{G}_{\mu\tau}\). Dann aber wäre \(V_b=V_a\cdot U\), entgegen der Annahme, daß \(V_a\) und \(V_b\) verschiedenen Nebengruppen \Go{or-eq-749-4}{(4)} angehören. Also besteht der Satz: \emph{Der Teiler \(\mathfrak{G}_{\mu}\) ist durch die Elemente von \(\mathfrak{G}_m\) im ganzen in \(\frac{t}{\tau}\) verschiedene konjugierte Teiler transformierbar.} Wir dürfen demnach von einem „\emph{System von \(\frac{t}{\tau}\) in \(\mathfrak{G}_m\) konjugierten Teilern}“ sprechen.

Ist \(\tau=t\), so ist \(\mathfrak{G}_{\mu}\) mit allen Elementen von \(\mathfrak{G}_m\) vertauschbar und ist nur mit sich selbst konjugiert. In diesem Falle heißt \(\mathfrak{G}_{\mu}\) ein „\emph{Normalteiler}“ von \(\mathfrak{G}_m\) oder eine „\emph{ausgezeichnete Untergruppe}“ von \(\mathfrak{G}_m\). In der vorstehenden Betrachtung ist \(\mathfrak{G}_{\mu}\) ein Normalteiler von \(\mathfrak{G}_{\mu\tau}\), jedoch nicht von \(\mathfrak{G}_m\), falls nicht \(\tau=t\) gilt. Die aus \(S_0=1\) allein bestehende Gruppe \(\mathfrak{G}_1\) ist immer ein Normalteiler von \(\mathfrak{G}_m\), ebenso ist \(\mathfrak{G}_m\) selbst Normalteiler. Man bezeichnet die Gruppe \(\mathfrak{G}_m\) als „\emph{einfach}“, falls außer \(\mathfrak{G}_1\) keine echten Normalteiler in ihr auftreten. Finden sich solche, so heißt \(\mathfrak{G}_m\) „\emph{zusammengesetzt}“.

\NFolio{FR1}{275}Hat man irgend eine Anzahl von Teilern \(\mathfrak{G}_{\lambda}\), \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\nu}\), \(\cdots\) von \(\mathfrak{G}_m\), so wird das System aller in \(\mathfrak{G}_{\lambda}\), \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\nu}\), \(\cdots\) zugleich enthaltenen Elemente der „\emph{Durchschnitt}“ der Gruppen \(\mathfrak{G}_{\lambda}\), \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\nu}\), \(\cdots\) genannt und durch \(\mathfrak{D}(\mathfrak{G}_{\lambda},\penalty300 \mathfrak{G}_{\mu},\penalty300 \mathfrak{G}_{\nu},\penalty300 \cdots)\) bezeichnet. Es gilt dann der Satz: \emph{Der Durchschnitt \(\mathfrak{D}(\mathfrak{G}_{\lambda},\penalty300 \mathfrak{G}_{\mu},\penalty300 \mathfrak{G}_{\nu},\penalty300 \cdots)\) der Teiler \(\mathfrak{G}_{\lambda}\), \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\nu}\), \(\cdots\) von \(\mathfrak{G}_m\) ist eine Gruppe und als solche Teiler sowohl von \(\mathfrak{G}_m\) wie von jeder der Gruppen \(\mathfrak{G}_{\lambda}\), \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\nu}\), \(\cdots\).} Es ist ausreichend das Gruppenkennzeichen I nachzuweisen. Gehören die Elemente \(S_a\), \(S_b\) dem Durchschnitt \(\mathfrak{D}\) und also jeder Gruppe \(\mathfrak{G}_{\lambda}\), \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\nu}\), \(\cdots\) an, so ist auch \(S_b\cdot S_a\) in jeder dieser Gruppen und also im Durchschnitt \(\mathfrak{D}\) enthalten.

Werden die Gruppen \(\mathfrak{G}_{\lambda}\), \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\nu}\), \(\cdots\) durch ein Element \(U\) in \(\mathfrak{G}_{\lambda}'\), \(\mathfrak{G}_{\mu}'\), \(\mathfrak{G}_{\nu}'\), \(\cdots\) transformiert, so geht jedes Element des Durchschnitts \(\mathfrak{D}(\mathfrak{G}_{\lambda},\penalty300 \mathfrak{G}_{\mu},\penalty300 \mathfrak{G}_{\nu},\penalty300 \cdots)\) bei der Transformation durch \(U\) in ein Element von \(\mathfrak{D}'=\mathfrak{D}(\mathfrak{G}_{\lambda}',\penalty300 \mathfrak{G}_{\mu}',\penalty300 \mathfrak{G}_{\nu}',\penalty300 \cdots)\) über, so daß \(U\cdot\mathfrak{D}\cdot U^{-1}\) ein Teiler von \(\mathfrak{D}'\) ist. Es kann sich aber hier nicht um einen echten Teiler handeln, da sonst die Ordnung von \(U\cdot\mathfrak{D}\cdot U^{-1}\) und also von \(\mathfrak{D}\) kleiner als die Ordnung von \(\mathfrak{D}'\) wäre. Dies ist aber nicht möglich, da \(U^{-1}\cdot\mathfrak{D}'\cdot U\) ein Teiler von \(\mathfrak{D}\) ist. \emph{Bei Transformation durch ein Element \(U\) geht der Durchschnitt \(\mathfrak{D}\) der Gruppen \(\mathfrak{G}_{\lambda}\), \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\nu}\), \(\cdots\) in den Durchschnitt \(\mathfrak{D}(\mathfrak{G}_{\lambda}',\penalty300 \mathfrak{G}_{\mu}',\penalty300 \mathfrak{G}_{\nu}',\penalty300 \cdots)\) der transformierten Gruppen \(\mathfrak{G}_{\lambda}'\), \(\mathfrak{G}_{\mu}'\), \(\mathfrak{G}_{\nu}'\), \(\cdots\) über.}

Stellen die \(\mathfrak{G}_{\lambda}\), \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\nu}\), \(\cdots\) insbesondere ein System konjugierter Teiler \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\mu}'\), \(\mathfrak{G}_{\mu}''\), \(\cdots\) dar, so geht dieses System, abgesehen von der Reihenfolge der Teiler, bei jeder Transformation in sich selbst über. Der Durchschnitt \(\mathfrak{D}\) wird also in sich transformiert: \emph{Der Durchschnitt \(\mathfrak{D}(\mathfrak{G}_{\mu},\penalty300 \mathfrak{G}_{\mu}',\penalty300 \mathfrak{G}_{\mu}'',\penalty300 \cdots)\) eines Systems konjugierter Teiler \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\mu}'\), \(\mathfrak{G}_{\mu}''\), \(\cdots\) von \(\mathfrak{G}_m\) ist ein Normalteiler von \(\mathfrak{G}_m\).} Ist \(\mathfrak{G}_m\) einfach, so ist der Durchschnitt jedes Systems \emph{echter} konjugierter Teiler die Gruppe \(\mathfrak{G}_1\).

\Head{\SecKey{3.1-s5}\HeadMark{3.1-h754}{§ 5. Sätze über Normalteiler einer Gruppe}§ 5. Sätze über Normalteiler einer Gruppe.}
Die Elemente \(T_0=1\), \(T_1\), \(T_2\), \(\cdots\), \(T_{\mu-1}\) von \(\mathfrak{G}_m\) mögen einen Normalteiler \(\mathfrak{G}_{\mu}\) des Index \(t\) bilden. Da für einen Normalteiler \(\mathfrak{G}_{\mu}\) und irgend ein Element \(U_a\) von \(\mathfrak{G}_m\) die Gleichung \(\mathfrak{G}_{\mu}\cdot U_a=U_a\cdot\mathfrak{G}_{\mu}\) gilt, so sind die beiden Systeme von Nebengruppen, die den Zerlegungen \Go{or-eq-740-2}{(2)} und \Go{or-eq-741-4}{(4)}, \Go{or-f-FR1-271}{S. 271}, von \(\mathfrak{G}_m\) zugrunde liegen, abgesehen von der Reihenfolge der Nebengruppen gleich. Dieses System enthält dann mit der einzelnen Nebengruppe immer auch deren inverse Nebengruppe. Dies gilt aber auch nur dann, wenn \(\mathfrak{G}_{\mu}\) Normalteiler ist. Soll nämlich für irgend ein \(U_a\) die Nebengruppe \(U_a\cdot\mathfrak{G}_{\mu}\) auch eine Nebengruppe \(\mathfrak{G}_{\mu}\cdot U_b\) sein, so folgt:
\[U_a\cdot\mathfrak{G}_{\mu}=\mathfrak{G}_{\mu}\cdot U_b,\quad U_a\cdot\mathfrak{G}_{\mu}\cdot U_a^{-1}=\mathfrak{G}_{\mu}\cdot(U_b\cdot U_a^{-1}).\]
Also liefert \(\mathfrak{G}_{\mu}\cdot(U_b\cdot U_a^{-1})\) eine „Gruppe“ und ist demnach als Nebengruppe von \(\mathfrak{G}_{\mu}\) mit \(\mathfrak{G}_{\mu}\) identisch (vgl. \Go{or-f-FR1-270}{S. 270}), so daß \(\mathfrak{G}_{\mu}\) durch jedes Element \(U_a\) von \(\mathfrak{G}_m\) in sich transformiert wird.

Es seien jetzt \(\mathfrak{G}_{\mu}\cdot U_a\) und \(\mathfrak{G}_{\mu}\cdot U_b\) irgend zwei Nebengruppen von \(\mathfrak{G}_{\mu}\). Ist das Element \(U_b\cdot U_a\) in der Nebengruppe \(\mathfrak{G}_{\mu}\cdot U_c\) enthalten, so gilt \NFolio{FR1}{276}\(U_b\cdot U_a=T\cdot U_c\), wo \(T\) ein Element von \(\mathfrak{G}_{\mu}\) ist. \emph{Es setzen sich dann irgend zwei Elemente \(T_{\alpha}\cdot U_a\) und \(T_{\beta}\cdot U_b\) der beiden Nebengruppen \(\mathfrak{G}_{\mu}\cdot U_a\) und \(\mathfrak{G}_{\mu}\cdot U_b\) stets wieder zu einem Elemente eben dieser Nebengruppe \(\mathfrak{G}_{\mu}\cdot U_c\) zusammen.} Man hat nämlich, da es ein die Gleichung \(U_b\cdot T_{\alpha}=T_{\gamma}\cdot U_b\) befriedigendes Element \(T_{\gamma}\) in \(\mathfrak{G}_{\mu}\) gibt, die Gleichung:
\[\EqKey{or-eq-756-1}(T_{\beta}\cdot U_b)\cdot(T_{\alpha}\cdot U_a)=(T_{\beta}\cdot T_{\gamma})\cdot(U_b\cdot U_a)=(T_{\beta}\cdot T_{\gamma}\cdot T)\cdot U_c.\tag{1}\]
Den aufgestellten Satz kann man durch die Gleichung:
\[\EqKey{or-eq-756-2}(\mathfrak{G}_{\mu}\cdot U_b)\cdot(\mathfrak{G}_{\mu}\cdot U_a)=\mathfrak{G}_{\mu}\cdot U_c\tag{2}\]
zum Ausdruck bringen, in die man die den verschiedenen Kombinationen \(T_{\beta}\), \(T_{\alpha}\) entsprechenden Gleichungen \Go{or-eq-756-1}{(1)} zusammenfaßt.

Wir fassen nun die \(t\) unserem Normalteiler \(\mathfrak{G}_{\mu}\) entsprechenden Nebengruppen aufs neue als „Elemente“ auf und schreiben abkürzend:
\[\EqKey{or-eq-757-3}\mathfrak{G}_{\mu}=\overline{U}_0,\quad \mathfrak{G}_{\mu}\cdot U_1=\overline{U}_1,\quad \mathfrak{G}_{\mu}\cdot U_2=\overline{U}_2,\quad \cdots,\quad \mathfrak{G}_{\mu}\cdot U_{t-1}=\overline{U}_{t-1}.\tag{3}\]
Dann ist durch die Gleichung \Go{or-eq-756-2}{(2)} eine Regel der Zusammensetzung:
\[\overline{U}_b\cdot\overline{U}_a=\overline{U}_c\tag{4}\]
vorgezeichnet, nach der das Ergebnis der Zusammensetzung jedesmal wieder eines der Elemente \(\overline{U}\) ist. Da ein symbolisches Produkt der Elemente \(\overline{U}\) die Bedeutung einer zusammenfassenden Bezeichnung für eine Anzahl symbolischer Produkte von Elementen der \(\mathfrak{G}_m\) hat, so überträgt sich das assoziative Gesetz auf unsere neuen Produkte. Aber auch das Gruppenkennzeichen III trifft für die \(t\) Elemente \Go{or-eq-757-3}{(3)} zu. Ist nämlich \(\overline{U}_b\neq\overline{U}_c\), so gehören die Elemente \(U_b\) und \(U_c\) zu verschiedenen Nebengruppen, und dasselbe gilt dann von den Produkten \(U_a\cdot U_b\) und \(U_a\cdot U_c\) eines beliebigen Elementes \(U_a\) mit \(U_b\) und \(U_c\). Wären nämlich diese beiden Produkte in derselben Nebengruppe \(\mathfrak{G}_{\mu}\cdot U_d\) enthalten, so würden die Gleichungen:
\[U_a\cdot U_b=T\cdot U_d,\quad U_a\cdot U_c=T'\cdot U_d\]
mit zwei Elementen \(T\) und \(T'\) aus \(\mathfrak{G}_{\mu}\) gelten. Hieraus würde aber:
\[U_b=U_a^{-1}\cdot T\cdot U_d=T''\cdot(U_a^{-1}U_d),\quad U_c=T'''\cdot(U_a^{-1}\cdot U_d)\]
wieder mit zwei Elementen \(T''\), \(T'''\) von \(\mathfrak{G}_{\mu}\) folgen, so daß \(U_b\) und \(U_c\) entgegen der Annahme derselben Nebengruppe angehören würden. Also folgt aus \(\overline{U}_b\neq\overline{U}_c\) stets auch \(\overline{U}_a\cdot\overline{U}_b\neq\overline{U}_a\cdot\overline{U}_c\), und man beweist ebenso auch das Zutreffen der Ungleichung \(\overline{U}_b\cdot\overline{U}_a\neq\overline{U}_c\cdot\overline{U}_a\). Es gilt also der Satz: \emph{Die \(t\) zu einem Normalteiler \(\mathfrak{G}_{\mu}\) von \(\mathfrak{G}_m\) gehörenden Nebengruppen} \Go{or-eq-757-3}{(3)} \emph{liefern, aufs neue als Elemente aufgefaßt, eine Gruppe \(\overline{\mathfrak{G}}_t\) der Ordnung \(t=\frac{m}{\mu}\), die wir als die „komplementäre Gruppe“ oder kurz als das „Komplement“ des Normalteilers \(\mathfrak{G}_{\mu}\) bezeichnen. \(\overline{\mathfrak{G}}_t\) wird auch die „Quotientengruppe“ von \(\mathfrak{G}_m\) und \(\mathfrak{G}_{\mu}\) genannt und soll weiterhin durch \(\mathfrak{G}_m/\mathfrak{G}_{\mu}\) bezeichnet werden.}

Die Gesamtgruppe \(\mathfrak{G}_m\) und das Komplement \(\overline{\mathfrak{G}}_t\) des Normalteilers \(\mathfrak{G}_{\mu}\) kann man \(1\)-\(\mu\)-deutig aufeinander beziehen, indem man dem einzelnen \NFolio{FR1}{277}Elemente \(S=T\cdot U_{a}\) von \(\mathfrak{G}_{m}\) das Element \(\overline{U}_{a}\) von \(\overline{\mathfrak{G}}_{t}\) zuordnet, dem einzelnen Elemente \(\overline{U}_{a}\) von \(\overline{\mathfrak{G}}_{t}\) aber die \(\mu\) Elemente \(U_{a}\), \(T_{1}\cdot U_{a}\), \(T_{2}\cdot U_{a}\), \(\cdots\), \(T_{\mu-1}\cdot U_{a}\) von \(\mathfrak{G}_{m}\Sic{79}\cdot U_{a}\). Indem hierbei den Elementen \(T_{\alpha}\cdot U_{a}\), \(T_{\beta}\cdot U_{b}\) von \(\mathfrak{G}_{m}\) die Elemente \(\overline{U}_{a}\) und \(\overline{U}_{b}\) von \(\overline{\mathfrak{G}}_{t}\) entsprechen, folgt aus \Go{or-eq-756-1}{(1)}, daß dem aus \(T_{\alpha}\cdot U_{a}\) und \(T_{\beta}\cdot U_{b}\) zusammengesetzten Elemente \((T_{\beta}\cdot U_{b})\cdot(T_{\alpha}\cdot U_{a})\) wieder das aus \(\overline{U}_{a}\) und \(\overline{U}_{b}\) zusammengesetzte Element \(\overline{U}_{b}\cdot\overline{U}_{a}=\overline{U}_{c}\) entspricht. Die Beziehung zwischen \(\mathfrak{G}_{m}\) und \(\overline{\mathfrak{G}}_{t}\) kann also als Verallgemeinerung des \Go{or-f-FR1-273}{S. 273} zwischen Gruppen gleicher Ordnung erklärten „Isomorphismus“ (der hier für \(\mu=1\) vorliegen würde) angesehen werden. Man sagt, die Gruppen \(\mathfrak{G}_{m}\) und \(\overline{\mathfrak{G}}_{t}\) seien einander „1-\emph{\(\mu\)-deutig homomorph}“.

Aus dem Homomorphismus von \(\mathfrak{G}_{m}\) und \(\overline{\mathfrak{G}}_{t}\) sind jetzt Folgerungen für sonstige Teiler von \(\mathfrak{G}_{m}\) zu ziehen. Ein beliebiger Teiler \(\mathfrak{G}_{\lambda}\) von \(\mathfrak{G}_{m}\) bestehe aus den Elementen \(W_{0}=1\), \(W_{1}\), \(W_{2}\), \(\cdots\), \(W_{\lambda-1}\). Ihnen mögen im ganzen \(s\) verschiedene Elemente \(\overline{V}_{0}=1\), \(\overline{V}_{1}\), \(\overline{V}_{2}\), \(\cdots\), \(\overline{V}_{s-1}\) von \(\overline{\mathfrak{G}}_{t}\) zugeordnet sein. Entsprechen den beiden Elementen \(\overline{V}_{\alpha}\) und \(\overline{V}_{\beta}\) (vielleicht neben anderen) die Elemente \(W_{a}\) und \(W_{b}\) von \(\mathfrak{G}_{\lambda}\), so ist dem Elemente \(W_{b}\cdot W_{a}\) eindeutig das Element \(\overline{V}_{\beta}\cdot\overline{V}_{\alpha}\) von \(\overline{\mathfrak{G}}_{t}\) zugeordnet. Nun ist \(W_{b}\cdot W_{a}\) in \(\mathfrak{G}_{\lambda}\) enthalten, und also findet sich stets \(\overline{V}_{\beta}\cdot\overline{V}_{\alpha}\) unter den Elementen \(\overline{V}_{0}=1\), \(\overline{V}_{1}\), \(\overline{V}_{2}\), \(\cdots\), \(\overline{V}_{s-1}\), so daß diese Elemente für sich eine Gruppe \(\overline{\mathfrak{G}}_{s}\) bilden. Diese \(\overline{\mathfrak{G}}_{s}\) ist insbesondere ein Normalteiler von \(\overline{\mathfrak{G}}_{t}\), wenn auch \(\mathfrak{G}_{\lambda}\) ein Normalteiler von \(\mathfrak{G}_{m}\) ist. Man bilde nämlich mit irgend einem Elemente \(\overline{U}\) von \(\overline{\mathfrak{G}}_{t}\) und einem beliebigen Elemente \(\overline{V}_{\alpha}\) von \(\overline{\mathfrak{G}}_{s}\) das Element \(\overline{U}\cdot\overline{V}_{\alpha}\cdot\overline{U}^{-1}\). Ist dann \(S\) ein dem \(\overline{U}\) entsprechendes Element von \(\mathfrak{G}_{m}\), so ist \(S\cdot W_{\alpha}\Sic{80}\cdot S^{-1}\) ein dem Elemente \(\overline{U}\cdot\overline{V}_{\alpha}\cdot\overline{U}^{-1}\) zugeordnetes Element, wenn wie soeben \(W_{a}\) ein dem \(\overline{V}_{\alpha}\) zugeordnetes Element ist. Im Falle eines Normalteilers \(\mathfrak{G}_{\lambda}\) gehört aber \(S\cdot W_{a}\cdot S^{-1}\) wieder dem Teiler \(\mathfrak{G}_{\lambda}\) an, und also findet sich das entsprechende Element \(\overline{U}\cdot\overline{V}_{\alpha}\cdot\overline{U}^{-1}\) unter den \(\overline{V}_{0}\), \(\overline{V}_{1}\), \(\overline{V}_{2}\), \(\cdots\), \(\overline{V}_{s-1}\), d. h. \(\overline{\mathfrak{G}}_{s}\) wird durch \(\overline{U}\) in sich transformiert. Damit ist der folgende Satz bewiesen: \emph{Jedem Teiler \(\mathfrak{G}_{\lambda}\) von \(\mathfrak{G}_{m}\) entspricht eindeutig ein Teiler \(\overline{\mathfrak{G}}_{s}\) von \(\overline{\mathfrak{G}}_{t}\), und zwar ist \(\overline{\mathfrak{G}}_{s}\) ein Normalteiler von \(\overline{\mathfrak{G}}_{t}\), falls \(\mathfrak{G}_{\lambda}\) Normalteiler von \(\mathfrak{G}_{m}\) ist.}

Es ist leicht einzusehen, daß der beliebige Teiler \(\mathfrak{G}_{\lambda}\) an allen \(s\) Nebengruppen des Normalteilers \(\mathfrak{G}_{\mu}\), mit denen er überhaupt ein Element gemeinsam hat, mit gleich viel Elementen beteiligt ist. Zunächst bilden die \(\mathfrak{G}_{\lambda}\) und \(\mathfrak{G}_{\mu}\) gemeinsamen Elemente den Durchschnitt \(\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\), der ein Teiler von \(\mathfrak{G}_{\lambda}\) ist. Hat weiter \(\mathfrak{G}_{\lambda}\) mit der Nebengruppe \(\mathfrak{G}_{\mu}\cdot U_{a}\) ein Element \(V_{a}\) gemein, so sind alle Elemente, die man in dem symbolischen Produkte \(\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\cdot V_{a}\) zusammenfassen kann, in \(\mathfrak{G}_{\lambda}\) enthalten. Weitere Elemente haben aber \(\mathfrak{G}_{\lambda}\) und \(\mathfrak{G}_{\mu}\cdot U_{a}\) nicht gemein. Man kann nämlich die Nebengruppe \(\mathfrak{G}_{\mu}\cdot U_{a}\) nach \Go{or-f-FR1-270}{S. 270} auch als Produkt \(\mathfrak{G}_{\mu}\cdot V_{a}\) darstellen. Ist nun \(T\cdot V_{a}\) neben \(V_{a}\) in \(\mathfrak{G}_{\lambda}\) enthalten, so gehört dieser Gruppe auch \((T\cdot V_{a})\cdot V_{a}^{-1}=T\) an. Also ist \(T\) in \(\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\) und damit \(T\cdot V_{a}\) in \(\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\cdot V_{a}\) enthalten. Wir bezeichnen nun die \(s\) Nebengruppen, an denen \(\mathfrak{G}_{\lambda}\) beteiligt ist, durch \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\mu}\cdot V_{1}\), \(\mathfrak{G}_{\mu}\cdot V_{2}\), \(\cdots\), \(\mathfrak{G}_{\mu}\cdot V_{s-1}\). Die Anteile \NFolio{FR1}{278}von \(\mathfrak{G}_{\lambda}\) an diesen Nebengruppen sind dann \(\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\), \(\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\cdot V_{1}\), \(\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\cdot V_{2}\), \(\cdots\), \(\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\cdot V_{s-1}\), so daß wir \(\mathfrak{G}_{\lambda}\) als Summe:
\[\EqKey{or-eq-760-5}\mathfrak{G}_{\lambda}=\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})+\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\cdot V_{1}+\cdots+\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\cdot V_{s-1}\tag{5}\]
darstellen können: \emph{Die Ordnung \(s\) des einem beliebigen Teiler \(\mathfrak{G}_{\lambda}\) von \(\mathfrak{G}_{m}\) entsprechenden Teilers \(\overline{\mathfrak{G}}_{s}\) vom Komplement \(\overline{\mathfrak{G}}_{t}\) des Normalteilers \(\mathfrak{G}_{\mu}\) ist der Gleichung} \Go{or-eq-760-5}{(5)} \emph{entsprechend gleich dem Index, den \(\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\) als Teiler von \(\mathfrak{G}_{\lambda}\) hat.} Die Gruppe \(\overline{\mathfrak{G}}_{s}\) wird von den Elementen \(\overline{V}_{0}=1\), \(\overline{V}_{1}\), \(\overline{V}_{2}\), \(\cdots\), \(\overline{V}_{s-1}\) gebildet, die den \(V_{0}=1\), \(V_{1}\), \(V_{2}\), \(\cdots\), \(V_{s-1}\) durch den Homomorphismus von \(\overline{\mathfrak{G}}_{t}\) und \(\mathfrak{G}_{m}\) zugeordnet sind.

Es sei jetzt \(\overline{\mathfrak{G}}_{s}\) irgend ein Teiler des Komplementes \(\overline{\mathfrak{G}}_{t}\) von \(\mathfrak{G}_{\mu}\), und es bestehe \(\overline{\mathfrak{G}}_{s}\) aus den Elementen \(1\), \(\overline{V}_{1}\), \(\overline{V}_{2}\), \(\cdots\), \(\overline{V}_{s-1}\), deren zugeordnete Nebengruppe\Sic{81} von \(\mathfrak{G}_{\mu}\) wir wieder durch \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\mu}\cdot V_{1}\), \(\mathfrak{G}_{\mu}\cdot V_{2}\), \(\cdots\), \(\mathfrak{G}_{\mu}\cdot V_{s-1}\) bezeichnen. Die Gruppe \(\overline{\mathfrak{G}}_{s}\) kann mehr als einem Teiler \(\mathfrak{G}_{\lambda}\) von \(\mathfrak{G}_{m}\) durch den Homomorphismus von \(\mathfrak{G}_{m}\) und \(\overline{\mathfrak{G}}_{t}\) zugeordnet sein. Sicher aber entspricht \(\overline{\mathfrak{G}}_{s}\) dem durch:
\[\EqKey{or-eq-761-6}\mathfrak{G}_{\mu s}=\mathfrak{G}_{\mu}+\mathfrak{G}_{\mu}\cdot V_{1}+\mathfrak{G}_{\mu}\cdot V_{2}+\cdots+\mathfrak{G}_{\mu}\cdot V_{s-1}\tag{6}\]
gegebenen Teiler der Ordnung \(\mu s\), der alle sonstigen \(\overline{\mathfrak{G}}_{s}\) etwa zugeordneten Teiler \(\mathfrak{G}_{\lambda}\) selbst als Teiler enthält und deshalb als der „\emph{größte}“ \(\overline{\mathfrak{G}}_{s}\) entsprechende Teiler von \(\mathfrak{G}_{m}\) bezeichnet wird. Man hat sich nur zu überzeugen, daß die durch die Glieder in \Go{or-eq-761-6}{(6)} rechts gegebenen Elemente eine Gruppe bilden. Das folgt aber aus der Voraussetzung, nach der die Elemente \(1\), \(\overline{V}_{1}\), \(\overline{V}_{2}\), \(\cdots\), \(\overline{V}_{s-1}\) eine Gruppe bilden sollten. Ist \(\overline{\mathfrak{G}}_{s}\) ein Normalteiler von \(\overline{\mathfrak{G}}_{t}\), so erweist sich auch \(\mathfrak{G}_{\mu s}\) als ein Normalteiler von \(\mathfrak{G}_{m}\). Ist nämlich \(T_{\alpha}\cdot V_{a}\) irgend ein Element von \(\mathfrak{G}_{\mu s}\) und ist \(S\) ein beliebiges Element von \(\mathfrak{G}_{m}\), so gilt:
\[S\cdot(T_{\alpha}\cdot V_{a})\cdot S^{-1}=(S\cdot T_{\alpha}\cdot S^{-1})\cdot(S\cdot V_{a}\cdot S^{-1}).\]
Nun ist \(S\cdot T_{\alpha}\cdot S^{-1}=T_{\beta}\) ein Element von \(\mathfrak{G}_{\mu}\), da \(\mathfrak{G}_{\mu}\) Normalteiler ist. Entspricht ferner dem \(S\) das Element \(\overline{U}\) von \(\overline{\mathfrak{G}}_{t}\), so ist dem Produkte \(S\cdot V_{a}\cdot S^{-1}\) das Element \(\overline{U}\cdot\overline{V}_{a}\cdot\overline{U}^{-1}=\overline{V}_{b}\), das sich in dem „Normalteiler“ \(\overline{\mathfrak{G}}_{s}\) findet, zugeordnet. Also ist \(S\cdot V_{a}\cdot S^{-1}\) in der Nebengruppe \(\mathfrak{G}_{\mu}\cdot V_{b}\) enthalten, so daß wir \(S\cdot V_{a}\cdot S^{-1}=T_{\gamma}\cdot V_{b}\), sowie:
\[S\cdot(T_{\alpha}\cdot V_{a})\cdot S^{-1}=T_{\beta}\cdot(T_{\gamma}\cdot V_{b})=(T_{\beta}\cdot T_{\gamma})\cdot V_{b}\]
finden, wo das rechts stehende Element in der Tat wieder in \(\mathfrak{G}_{\mu s}\) enthalten ist. Es besteht demnach der Satz: \emph{Einem beliebigen Teiler \(\overline{\mathfrak{G}}_{s}\) des Komplementes \(\overline{\mathfrak{G}}_{t}\) vom Normalteiler \(\mathfrak{G}_{\mu}\) entspricht als „größter“ Teiler von \(\mathfrak{G}_{m}\) die durch} \Go{or-eq-761-6}{(6)} \emph{gegebene Gruppe \(\mathfrak{G}_{\mu s}\), die insbesondere ein Normalteiler von \(\mathfrak{G}_{m}\) ist, wenn \(\overline{\mathfrak{G}}_{s}\) ein Normalteiler von \(\overline{\mathfrak{G}}_{t}\) ist.}

\Head{\SecKey{3.1-s6}\HeadMark{3.1-h762}{§ 6. Kompositionsreihen einer Gruppe G\_m}§ 6. Kompositionsreihen einer Gruppe \(\mathfrak{G}_{m}\).}
Ein Normalteiler \(\mathfrak{G}_{\mu}\) von \(\mathfrak{G}_{m}\) mit \(\mu<m\) heißt ein „\emph{größter Normalteiler}“ von \(\mathfrak{G}_{m}\), wenn außer \(\mathfrak{G}_{m}\) und \(\mathfrak{G}_{\mu}\) kein Normalteiler existiert, der \(\mathfrak{G}_{\mu}\) enthält und in \(\mathfrak{G}_{m}\) enthalten ist. \emph{\(\mathfrak{G}_{\mu}\) ist stets und nur dann ein größter} \NFolio{FR1}{279}\emph{Normalteiler von \(\mathfrak{G}_{m}\), wenn das Komplement \(\mathfrak{G}_{m}/\mathfrak{G}_{\mu}=\overline{\mathfrak{G}}_{t}\) eine einfache Gruppe ist.} Einem Normalteiler \(\mathfrak{G}_{\mu s}\) mit \(1<s<t\), der \(\mathfrak{G}_{\mu}\) enthält, gehört nämlich nach \Go{or-f-FR1-277}{S. 277} ein Normalteiler \(\overline{\mathfrak{G}}_{s}\) von \(\overline{\mathfrak{G}}_{t}\) zu, wie auch umgekehrt jedem Normalteiler \(\overline{\mathfrak{G}}_{s}\) von \(\overline{\mathfrak{G}}_{t}\) mit \(1<s<t\) als größter zugehöriger Teiler von \(\mathfrak{G}_{m}\) ein \(\mathfrak{G}_{\mu}\) enthaltender Normalteiler \(\mathfrak{G}_{\mu s}\) entspricht.

Es sei nun \(\mathfrak{G}_{\mu}\) ein größter Normalteiler von \(\mathfrak{G}_{m}\) und \(\overline{\mathfrak{G}}_{t}=\mathfrak{G}_{m}/\mathfrak{G}_{\mu}\) das zugehörige Komplement. Einem von \(\mathfrak{G}_{\mu}\) verschiedenen Normalteiler \(\mathfrak{G}_{\lambda}\) entspricht in \(\overline{\mathfrak{G}}_{t}\) ein Normalteiler \(\overline{\mathfrak{G}}_{s}\), der, da \(\overline{\mathfrak{G}}_{t}\) einfach ist, entweder \(\overline{\mathfrak{G}}_{1}\) oder \(\overline{\mathfrak{G}}_{t}\) selbst ist. Im ersten Falle ist \(\mathfrak{G}_{\lambda}\) in \(\mathfrak{G}_{\mu}\) enthalten. Soll also \(\mathfrak{G}_{\lambda}\) selbst ein größter Normalteiler von \(\mathfrak{G}_{m}\) sein, so muß ihm \(\overline{\mathfrak{G}}_{t}\) selbst entsprechen, und die Gleichung \Go{or-eq-760-5}{(5)}, \Go{or-f-FR1-278}{S. 278}, wird \(t\)-gliedrig:
\[\EqKey{or-eq-764-1}\mathfrak{G}_{\lambda}=\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})+\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\cdot V_{1}+\cdots+\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})V_{t-1}.\tag{1}\]
Wir wählen die \(V\) hier so, daß \(V_{a}\) stets der Nebengruppe \(\mathfrak{G}_{\mu}\cdot U_{a}\) angehört.

Der Durchschnitt \(\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\) zweier verschiedener größter Normalteiler \(\mathfrak{G}_{\lambda}\) und \(\mathfrak{G}_{\mu}\) von \(\mathfrak{G}_{m}\) ist wieder ein Normalteiler von \(\mathfrak{G}_{m}\), da die Transformation irgend eines Elementes von \(\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\) durch ein beliebiges Element \(S\) von \(\mathfrak{G}_{m}\) wieder ein in \(\mathfrak{G}_{\lambda}\) und \(\mathfrak{G}_{\mu}\) und damit auch im Durchschnitt \(\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\) enthaltenes Element ergibt. Zur Bildung des Komplementes \(\overline{\mathfrak{G}}_{t}'=\mathfrak{G}_{\lambda}/\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\) von \(\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\) in \(\mathfrak{G}_{\lambda}\) haben wir die in \Go{or-eq-764-1}{(1)} rechts auftretenden Nebengruppen als „Elemente“:
\[\begin{gathered}\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})=\overline{V}_{0}=1,\quad \mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\cdot V_{1}=\overline{V}_{1},\quad \cdots,\\ \mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\cdot V_{t-1}=\overline{V}_{t-1}\end{gathered}\tag{2}\]
anzusetzen. Dabei werden, falls wir die Elemente \(\overline{U}_{a}\) und \(\overline{V}_{a}\) einander entsprechen lassen, die beiden Gruppen \(\overline{\mathfrak{G}}_{t}\) und \(\overline{\mathfrak{G}}_{t}'\) isomorph; denn die Nebengruppen in \Go{or-eq-764-1}{(1)} rechts sind Bestandteile der Nebengruppen \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\mu}\cdot U_{1}\), \(\cdots\), \(\mathfrak{G}_{\mu}\cdot U_{t-1}\), so daß aus \(\overline{U}_{b}\cdot\overline{U}_{a}=\overline{U}_{c}\) allemal \(\overline{V}_{b}\cdot\overline{V}_{a}=\overline{V}_{c}\) folgt. Hiernach ist auch \(\overline{\mathfrak{G}}_{t}'\) einfach, und \(\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\) ist ein „größter“ Normalteiler von \(\mathfrak{G}_{\lambda}\) des Index \(t\). Man kann diese ganze Betrachtung auch mit \(\mathfrak{G}_{\lambda}\) an Stelle von \(\mathfrak{G}_{\mu}\) beginnen und dann \(\mathfrak{G}_{\mu}\) folgen lassen. Es besteht der Satz: \emph{Sind \(\mathfrak{G}_{\lambda}\) und \(\mathfrak{G}_{\mu}\) zwei verschiedene größte Normalteiler von \(\mathfrak{G}_{m}\), so ist der Durchschnitt \(\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\) ein größter Normalteiler sowohl von \(\mathfrak{G}_{\lambda}\) wie von \(\mathfrak{G}_{\mu}\); die Komplemente \(\mathfrak{G}_{m}/\mathfrak{G}_{\mu}\) und \(\mathfrak{G}_{\lambda}/\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\) sind isomorph, und dasselbe gilt von den Komplementen \(\mathfrak{G}_{m}/\mathfrak{G}_{\lambda}\) und \(\mathfrak{G}_{\mu}/\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\).}

Man denke jetzt irgend eine Reihe von Teilern \(\mathfrak{G}_{m}\), \(\mathfrak{G}_{\mu_{1}}\), \(\mathfrak{G}_{\mu_{2}}\), \(\mathfrak{G}_{\mu_{3}}\), \(\cdots\) gebildet, von denen jeder ein größter Normalteiler des voraufgehenden ist. Da \(m>\mu_{1}>\mu_{2}>\mu_{3}>\cdots\) ist, so führt eine solche Reihe nach einer endlichen Anzahl \(n\) von Schritten zur \(\mathfrak{G}_{1}\), und man erhält eine abbrechende Reihe:
\[\EqKey{or-eq-766-3}\mathfrak{G}_{m},\mathfrak{G}_{\mu_{1}},\mathfrak{G}_{\mu_{2}},\mathfrak{G}_{\mu_{3}},\cdots,\mathfrak{G}_{\mu_{n}}=\mathfrak{G}_{1},\tag{3}\]
in der die vorletzte Gruppe einfach ist. Die zugehörigen Indizes:
\[\EqKey{or-eq-766-4}\frac{m}{\mu_{1}}=t_{1},\quad \frac{\mu_{1}}{\mu_{2}}=t_{2},\quad \frac{\mu_{2}}{\mu_{3}}=t_{3},\quad \cdots,\quad \frac{\mu_{n-1}}{\mu_{n}}=\mu_{n-1}=t_{n}\tag{4}\] \NFolio{FR1}{280}ergeben als Produkt die Ordnung \(m=t_{1}\cdot t_{2}\cdots t_{n}\) der Gesamtgruppe. Das Komplement der einzelnen Gruppe \(\mathfrak{G}_{\mu}\) in der voraufgehenden Gruppe der Reihe \Go{or-eq-766-3}{(3)} bezeichnen wir durch \(\overline{\mathfrak{G}}_{t}\):
\[\EqKey{or-eq-766-5}\mathfrak{G}_{m}/\mathfrak{G}_{\mu_{1}}=\overline{\mathfrak{G}}_{t_{1}},\quad \mathfrak{G}_{\mu_{1}}/\mathfrak{G}_{\mu_{2}}=\overline{\mathfrak{G}}_{t_{2}},\quad \mathfrak{G}_{\mu_{2}}/\mathfrak{G}_{\mu_{3}}=\overline{\mathfrak{G}}_{t_{3}},\cdots.\tag{5}\]
Die Reihe \Go{or-eq-766-3}{(3)} heißt eine „\emph{Reihe der Zusammensetzung}“ oder eine „\emph{Kompositionsreihe}“ der Gruppe \(\mathfrak{G}_{m}\), die Reihe \Go{or-eq-766-4}{(4)} heißt die zugehörige „\emph{Indexreihe}“. Die letztere hängen wir vielfach auch gleich der Kompositionsreihe in der Anordnung an:
\[\begin{array}{ccccccccccccc}\mathfrak{G}_{m}, & & \mathfrak{G}_{\mu_{1}}, & & \mathfrak{G}_{\mu_{2}}, & & \mathfrak{G}_{\mu_{3}}, & & \cdots, & & \mathfrak{G}_{\mu_{n-1}}, & & \mathfrak{G}_{1},\\ & t_{1}, & & t_{2}, & & t_{3}, & & t_{4}, & & \cdots, & & t_{n}. & \end{array}\]

Neben \Go{or-eq-766-3}{(3)} stelle nun auch:
\[\EqKey{or-eq-767-6}\mathfrak{G}_{m},\mathfrak{G}_{\lambda_{1}},\mathfrak{G}_{\lambda_{2}},\mathfrak{G}_{\lambda_{3}},\cdots,\mathfrak{G}_{1}\tag{6}\]
eine Kompositionsreihe von \(\mathfrak{G}_{m}\) dar mit der Indexreihe:
\[\EqKey{or-eq-767-7}\frac{m}{\lambda_{1}}=s_{1},\quad \frac{\lambda_{1}}{\lambda_{2}}=s_{2},\quad \frac{\lambda_{2}}{\lambda_{3}}=s_{3},\cdots\tag{7}\]
und den Komplementen:
\[\EqKey{or-eq-767-8}\mathfrak{G}_{m}/\mathfrak{G}_{\lambda_{1}}=\overline{\mathfrak{G}}_{s_{1}},\quad \mathfrak{G}_{\lambda_{1}}/\mathfrak{G}_{\lambda_{2}}=\overline{\mathfrak{G}}_{s_{2}},\quad \mathfrak{G}_{\lambda_{2}}/\mathfrak{G}_{\lambda_{3}}=\overline{\mathfrak{G}}_{s_{3}},\cdots.\tag{8}\]
Es besteht dann der folgende grundlegende Satz: \emph{Die Kompositionsreihen} \Go{or-eq-766-3}{(3)} \emph{und} \Go{or-eq-767-6}{(6)} \emph{der \(\mathfrak{G}_{m}\) haben stets gleiche Gliederanzahl \((n+1)\), die \(n\) Indizes} \Go{or-eq-766-4}{(4)} \emph{sind, von der Anordnung abgesehen, den \(n\) Indizes} \Go{or-eq-767-7}{(7)} \emph{gleich, und die Komplemente} \Go{or-eq-766-5}{(5)} \emph{und} \Go{or-eq-767-8}{(8)} \emph{lassen sich zu Paaren, \(\overline{\mathfrak{G}}_{t_{\alpha}}\) und \(\overline{\mathfrak{G}}_{s_{\beta}}\), so einander zuordnen, daß \(\overline{\mathfrak{G}}_{t_{\alpha}}\) und \(\overline{\mathfrak{G}}_{s_{\beta}}\) isomorph sind.}

Man zeigt den Satz durch den Schluß der vollständigen Induktion. Ist \(m\) eine Primzahl, so gibt es nur die eine Kompositionsreihe \(\mathfrak{G}_{m}\), \(\mathfrak{G}_{1}\), und dann ist der Satz selbstverständlich. Für beliebige Ordnung \(m\) zerlegen wir die Zahl \(m\) in ihre Primfaktoren und zählen deren Anzahl ab. Der Satz gelte bereits als erwiesen für alle Ordnungen \(m'\), deren Primfaktorenanzahl mindestens um eine Einheit geringer ist, als die von \(m\). Dann läßt sich zeigen, daß der Satz auch noch für \(m\) gilt.

Nach dem zuletzt bewiesenen Satze ist nämlich der Durchschnitt \(\mathfrak{D}(\mathfrak{G}_{\lambda_{1}},\mathfrak{G}_{\mu_{1}})=\mathfrak{G}_{\nu_{1}}\) ein größter Normalteiler sowohl in \(\mathfrak{G}_{\mu_{1}}\) als in \(\mathfrak{G}_{\lambda_{1}}\). Irgend eine Kompositionsreihe \(\mathfrak{G}_{\nu_{1}}\), \(\mathfrak{G}_{\nu_{2}}\), \(\cdots\), \(\mathfrak{G}_{1}\) von \(\mathfrak{G}_{\nu_{1}}\) ergibt somit in:
\[\mathfrak{G}_{m},\mathfrak{G}_{\mu_{1}},\mathfrak{G}_{\nu_{1}},\mathfrak{G}_{\nu_{2}},\cdots,\mathfrak{G}_{1}\text{ und }\mathfrak{G}_{m},\mathfrak{G}_{\lambda_{1}},\mathfrak{G}_{\nu_{1}},\mathfrak{G}_{\nu_{2}},\cdots,\mathfrak{G}_{1}\]
zwei Kompositionsreihen für \(\mathfrak{G}_{m}\), wobei (wieder nach jenem Satze) die Gruppen \(\mathfrak{G}_{m}/\mathfrak{G}_{\mu_{1}}\) und \(\mathfrak{G}_{\lambda_{1}}/\mathfrak{G}_{\nu_{1}}\) isomorph sind und ebenso die Gruppen \(\mathfrak{G}_{m}/\mathfrak{G}_{\lambda_{1}}\) und \(\mathfrak{G}_{\mu_{1}}/\mathfrak{G}_{\nu_{1}}\). Man hat nun in:
\[\mathfrak{G}_{\mu_{1}},\mathfrak{G}_{\mu_{2}},\cdots,1\text{ und }\mathfrak{G}_{\mu_{1}},\mathfrak{G}_{\nu_{1}},\mathfrak{G}_{\nu_{2}},\cdots,1\]
zwei Kompositionsreihen von \(\mathfrak{G}_{\mu_{1}}\). Da die Ordnung \(\mu_{1}\) mindestens einen Primfaktor weniger hat als \(m\), so haben diese beiden Reihen der Annahme gemäß gleiche Gliederanzahl, und die Gruppen der beiden Reihen \(\mathfrak{G}_{\mu_{1}}/\mathfrak{G}_{\mu_{2}}\), \NFolio{FR1}{281}\(\mathfrak{G}_{\mu_{2}}/\mathfrak{G}_{\mu_{3}}\), \(\cdots\) und \(\mathfrak{G}_{\mu_{1}}/\mathfrak{G}_{\nu_{1}}\), \(\mathfrak{G}_{\nu_{1}}/\mathfrak{G}_{\nu_{2}}\), \(\cdots\) lassen sich einander zu Paaren isomorpher Gruppen zuordnen. In der ersten Reihe findet sich also eine zu \(\mathfrak{G}_{\mu_{1}}/\mathfrak{G}_{\nu_{1}}\) und also zu \(\mathfrak{G}_{m}/\mathfrak{G}_{\lambda_{1}}\) isomorphe Gruppe, während die übrigen \((n-2)\) Gruppen der ersten Reihe in irgend einer Anordnung den Gruppen \(\mathfrak{G}_{\nu_{1}}/\mathfrak{G}_{\nu_{2}}\), \(\mathfrak{G}_{\nu_{2}}/\mathfrak{G}_{\nu_{3}}\), \(\cdots\) isomorph zugewiesen sind. Dieselben Schlüsse kann man an die beiden Kompositionsreihen:
\[\mathfrak{G}_{\lambda_{1}},\mathfrak{G}_{\lambda_{2}},\cdots,\mathfrak{G}_{1}\text{ und }\mathfrak{G}_{\lambda_{1}},\mathfrak{G}_{\nu_{1}},\mathfrak{G}_{\nu_{2}},\cdots,1\]
von \(\mathfrak{G}_{\lambda_{1}}\) anknüpfen, deren erste demnach gleichfalls \(n\)-gliedrig ist, und denen die beiden Reihen der Komplemente zugehören:
\[\mathfrak{G}_{\lambda_{1}}/\mathfrak{G}_{\lambda_{2}},\mathfrak{G}_{\lambda_{2}}/\mathfrak{G}_{\lambda_{3}},\cdots\text{ und }\mathfrak{G}_{\lambda_{1}}/\mathfrak{G}_{\nu_{1}},\mathfrak{G}_{\nu_{1}}/\mathfrak{G}_{\nu_{2}},\cdots.\]
In der ersten dieser Reihen findet sich also eine mit \(\mathfrak{G}_{\lambda_{1}}/\mathfrak{G}_{\nu_{1}}\) und also mit \(\mathfrak{G}_{m}/\mathfrak{G}_{\mu_{1}}\) isomorphe Gruppe, während jede der übrigen Gruppen der ersten Reihe in der Reihe \(\mathfrak{G}_{\nu_{1}}/\mathfrak{G}_{\nu_{2}}\), \(\mathfrak{G}_{\nu_{2}}/\mathfrak{G}_{\nu_{3}}\), \(\cdots\) und damit in der Reihe \(\mathfrak{G}_{\mu_{1}}/\mathfrak{G}_{\mu_{2}}\), \(\mathfrak{G}_{\mu_{2}}/\mathfrak{G}_{\mu_{3}}\), \(\cdots\), aus der jedoch die bereits \(\mathfrak{G}_{m}/\mathfrak{G}_{\lambda_{1}}\) zugeordnete Gruppe zuvor herauszunehmen ist, ihre isomorphe findet. Damit ist unser Satz bewiesen.

\Head{\SecKey{3.1-s7}\HeadMark{3.1-h770}{§ 7. Sätze über die Kompositionsreihen einer G\_m}§ 7. Sätze über die Kompositionsreihen einer \(\mathfrak{G}_{m}\).}
Bei einer zusammengesetzten Gruppe \(\mathfrak{G}_{m}\) kann es viele verschiedene Kompositionsreihen geben. Dabei besteht der Satz: \emph{Ist \(\mathfrak{G}_{\nu}\) irgend ein Normalteiler von \(\mathfrak{G}_{m}\), so kann man eine Kompositionsreihe von \(\mathfrak{G}_{m}\) herstellen, die \(\mathfrak{G}_{\nu}\) als Glied enthält.} Ist nämlich \(\mathfrak{G}_{\nu}\) ein größter Normalteiler von \(\mathfrak{G}_{m}\), so setze man \(\mathfrak{G}_{\mu_{1}}=\mathfrak{G}_{\nu}\) und hänge weiter die Glieder \(\mathfrak{G}_{\mu_{2}}\), \(\mathfrak{G}_{\mu_{3}}\), \(\cdots\) einer Kompositionsreihe von \(\mathfrak{G}_{\mu_{1}}\) an. Anderenfalls gibt es eine beschränkte Anzahl von echten Normalteilern von \(\mathfrak{G}_{m}\), die \(\mathfrak{G}_{\nu}\) als echten Teiler enthalten. Irgend einer dieser Normalteiler, dessen Ordnung nicht kleiner ist als die Ordnung eines anderen unter ihnen, stellt notwendig einen größten Normalteiler von \(\mathfrak{G}_{m}\) dar. Dieser werde als zweites Glied \(\mathfrak{G}_{\mu_{1}}\) der Kompositionsreihe gewählt. Ist \(\mathfrak{G}_{\nu}\) ein größter Normalteiler von \(\mathfrak{G}_{\mu_{1}}\), so setze man weiter \(\mathfrak{G}_{\nu}=\mathfrak{G}_{\mu_{2}}\). Anderenfalls hat man wieder die \(\mathfrak{G}_{\nu}\) enthaltenden Normalteiler von \(\mathfrak{G}_{\mu_{1}}\) aufzustellen und wie soeben unter ihnen \(\mathfrak{G}_{\mu_{2}}\) als größten Normalteiler von \(\mathfrak{G}_{\mu_{1}}\) auszuwählen. Da \(m>\mu_{1}>\mu_{2}>\cdots\) ist, so führt die Fortsetzung des Verfahrens zum Abschluß und damit zum Beweise des Satzes.

Während \(\mathfrak{G}_{\mu_{1}}\) Normalteiler von \(\mathfrak{G}_{m}\) ist, hat man in \(\mathfrak{G}_{\mu_{2}}\) zwar einen Normalteiler von \(\mathfrak{G}_{\mu_{1}}\), aber nicht notwendig einen solchen von \(\mathfrak{G}_{m}\). Es läßt sich nun von \(\mathfrak{G}_{\mu_{1}}\) an die Kompositionsreihe in einer besonders charakteristischen Weise fortsetzen, die jetzt besprochen werden soll. Um die Überlegung sogleich allgemein einzurichten, verstehen wir unter \(\mathfrak{G}_{\varkappa}\) ein beliebiges Glied der Kompositionsreihe, das ein Normalteiler der Gesamtgruppe \(\mathfrak{G}_{m}\) ist, während dies vom nächst folgenden Gliede \(\mathfrak{G}_{\lambda}\) nicht gelten möge. Dann gibt es ein Element \(V\) in \(\mathfrak{G}_{m}\), das zwar \(\mathfrak{G}_{\varkappa}\) in sich transformiert, \(\mathfrak{G}_{\lambda}\) aber in einen anderen zu \(\mathfrak{G}_{\lambda}\) konjugierten Teiler \(\mathfrak{G}_{\lambda}'\) überführt:
\[V\cdot\mathfrak{G}_{\varkappa}\cdot V^{-1}=\mathfrak{G}_{\varkappa},\quad V\cdot\mathfrak{G}_{\lambda}\cdot V^{-1}=\mathfrak{G}_{\lambda}'.\] \NFolio{FR1}{282}Durch diese Transformation wird \(\mathfrak{G}_{\varkappa}\) isomorph auf sich selbst bezogen. Mit \(\mathfrak{G}_{\lambda}\) ist demnach \(\mathfrak{G}_{\lambda}'\) ein größter Normalteiler von \(\mathfrak{G}_{\varkappa}\), die beiden Indizes von \(\mathfrak{G}_{\lambda}\) und \(\mathfrak{G}_{\lambda}'\) sind einander gleich und gleich \(t=\frac{\varkappa}{\lambda}\), und endlich sind die beiden Komplemente \(\mathfrak{G}_{\varkappa}/\mathfrak{G}_{\lambda}\) und \(\mathfrak{G}_{\varkappa}/\mathfrak{G}_{\lambda}'\) isomorph.

Das Gesamtsystem der verschiedenen mit \(\mathfrak{G}_{\lambda}\) in \(\mathfrak{G}_{m}\) konjugierten Teiler sei:
\[\EqKey{or-eq-773-1}\mathfrak{G}_{\lambda},\mathfrak{G}_{\lambda}',\mathfrak{G}_{\lambda}'',\mathfrak{G}_{\lambda}''',\cdots,\tag{1}\]
ihr Durchschnitt:
\[\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\lambda}',\mathfrak{G}_{\lambda}'',\cdots)=\mathfrak{G}_{\nu}\tag{2}\]
ist nach \Go{or-f-FR1-275}{S. 275} ein Normalteiler von \(\mathfrak{G}_{m}\). Man bilde nun zunächst den Durchschnitt \(\mathfrak{D}_{1}=\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\lambda}')\), der ein echter Teiler von \(\mathfrak{G}_{\lambda}\) ist, da \(\mathfrak{G}_{\lambda}'\) von \(\mathfrak{G}_{\lambda}\) verschieden ist. Nun ist \(\mathfrak{D}_{1}\) stets und nur dann bereits gleich \(\mathfrak{G}_{\nu}\), wenn \(\mathfrak{D}_{1}\) Teiler aller weiteren Gruppen \(\mathfrak{G}_{\lambda}''\), \(\mathfrak{G}_{\lambda}'''\), \(\cdots\) ist. Haben wir aber in \(\mathfrak{G}_{\nu}\) nur erst einen echten Teiler von \(\mathfrak{D}_{1}\), so gibt es noch mindestens eine weitere mit \(\mathfrak{G}_{\lambda}\) in \(\mathfrak{G}_{m}\) konjugierte Gruppe, in der \(\mathfrak{D}_{1}\) nicht enthalten ist. Wir nennen diese Gruppe \(\mathfrak{G}_{\lambda}''\) und haben dann also im Durchschnitt \(\mathfrak{D}_{2}=\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\lambda}',\mathfrak{G}_{\lambda}'')\) einen echten Teiler von \(\mathfrak{D}_{1}\). Ist auch \(\mathfrak{D}_{2}\) noch nicht gleich \(\mathfrak{G}_{\nu}\), so können wir eine vierte Gruppe \(\mathfrak{G}_{\lambda}'''\) anreihen und damit einen weiteren Durchschnitt \(\mathfrak{D}_{3}=\mathfrak{D}(\mathfrak{G}_{\lambda},\penalty300 \mathfrak{G}_{\lambda}',\penalty300 \mathfrak{G}_{\lambda}'',\penalty300 \mathfrak{G}_{\lambda}''')\), der als echter Teiler in \(\mathfrak{D}_{2}\) enthalten ist. Dieser Prozeß ist fortsetzbar, bis wir einen Durchschnitt \(\mathfrak{D}_{i}\) erreicht haben, der mit \(\mathfrak{G}_{\nu}\) gleich ist. Dies wird spätestens erreicht, wenn alle konjugierten Teiler \Go{or-eq-773-1}{(1)} herangezogen sind.

Wir haben nun, indem wir der Gleichförmigkeit halber \(\mathfrak{G}_{\lambda}=\mathfrak{D}_{0}\) schreiben, in:
\[\EqKey{or-eq-774-3}\mathfrak{G}_{\varkappa},\mathfrak{D}_{0},\mathfrak{D}_{1},\mathfrak{D}_{2},\cdots,\mathfrak{D}_{i-1},\mathfrak{G}_{\nu}\tag{3}\]
eine Reihe von Gruppen, deren jede in der voraufgehenden als Teiler enthalten ist, und deren beide Extremglieder \(\mathfrak{G}_{\varkappa}\) und \(\mathfrak{G}_{\nu}\) Normalteiler von \(\mathfrak{G}_{m}\) sind. Um die Bedeutung der Reihe \Go{or-eq-774-3}{(3)} darzulegen, bilden wir auch noch die Durchschnitte:
\[\EqKey{or-eq-774-4}\begin{gathered}\mathfrak{D}_{0}'=\mathfrak{G}_{\lambda}',\quad \mathfrak{D}_{1}'=\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\lambda}''),\quad \mathfrak{D}_{2}'=\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\lambda}',\mathfrak{G}_{\lambda}'''),\\ \mathfrak{D}_{3}'=\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\lambda}',\mathfrak{G}_{\lambda}'',\mathfrak{G}_{\lambda}^{(4)}),\cdots.\end{gathered}\tag{4}\]
Diese Durchschnitte \(\mathfrak{D}_{0}'\), \(\mathfrak{D}_{1}'\), \(\cdots\), \(\mathfrak{D}_{i-1}'\) entstehen aus den \(\mathfrak{D}_{0}\), \(\mathfrak{D}_{1}\), \(\cdots\), \(\mathfrak{D}_{i-1}\), indem man jeweils die letzte am einzelnen \(\mathfrak{D}\) beteiligte Gruppe \Go{or-eq-773-1}{(1)} durch die folgende Gruppe dieser Reihe \Go{or-eq-773-1}{(1)} ersetzt. Aus \Go{or-eq-774-4}{(4)} und den nochmals zusammenzustellenden Erklärungen der \(\mathfrak{D}_{0}\), \(\mathfrak{D}_{1}\), \(\cdots\):
\[\begin{gathered}\mathfrak{D}_{0}=\mathfrak{G}_{\lambda},\quad \mathfrak{D}_{1}=\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\lambda}'),\quad \mathfrak{D}_{2}=\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\lambda}',\mathfrak{G}_{\lambda}''),\\ \mathfrak{D}_{3}=\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\lambda}',\mathfrak{G}_{\lambda}'',\mathfrak{G}_{\lambda}'''),\cdots\end{gathered}\tag{5}\]
ergeben sich dann die Gleichungen:
\[\begin{gathered}\mathfrak{D}_{1}=\mathfrak{D}(\mathfrak{D}_{0},\mathfrak{D}_{0}'),\quad \mathfrak{D}_{2}=\mathfrak{D}(\mathfrak{D}_{1},\mathfrak{D}_{1}'),\quad \mathfrak{D}_{3}=\mathfrak{D}(\mathfrak{D}_{2},\mathfrak{D}_{2}'),\cdots,\\ \mathfrak{G}_{\nu}=\mathfrak{D}(\mathfrak{D}_{i-1},\mathfrak{D}_{i-1}').\end{gathered}\tag{6}\]

\NFolio{FR1}{283}Die folgende Überlegung beruht nun auf wiederholter Anwendung des zweiten in \Go{or-3.1-s6}{§ 6} (\Go{or-f-FR1-279}{S. 279}) bewiesenen Satzes. Zunächst sind \(\mathfrak{D}_{0}=\mathfrak{G}_{\lambda}\) und \(\mathfrak{D}_{0}'=\mathfrak{G}_{\lambda}'\) größte Normalteiler von \(\mathfrak{G}_{\varkappa}\) gleicher Indizes \(t\) und isomorpher Komplemente \(\mathfrak{G}_{\varkappa}/\mathfrak{G}_{\lambda}\), \(\mathfrak{G}_{\varkappa}/\mathfrak{G}_{\lambda}'\). Nach jenem Satze ist \(\mathfrak{D}_{1}=\mathfrak{D}(\mathfrak{D}_{0},\mathfrak{D}_{0}')\) ein größter Normalteiler von \(\mathfrak{D}_{0}\), das Komplement \(\mathfrak{D}_{0}/\mathfrak{D}_{1}\) ist mit \(\mathfrak{G}_{\varkappa}/\mathfrak{G}_{\lambda}'\) und also mit \(\mathfrak{G}_{\varkappa}/\mathfrak{G}_{\lambda}\) isomorph, und der Index von \(\mathfrak{D}_{1}\) als Teiler von \(\mathfrak{D}_{0}\) ist somit gleich \(t\). Da übrigens auch \(\mathfrak{G}_{\lambda}''\) von \(\mathfrak{G}_{\lambda}\) verschieden ist, so findet man, daß auch \(\mathfrak{D}_{1}'\) ein größter Normalteiler des Index \(t\) von \(\mathfrak{D}_{0}\) ist, und daß das Komplement \(\mathfrak{D}_{0}/\mathfrak{D}_{1}'\) mit \(\mathfrak{G}_{\varkappa}/\mathfrak{G}_{\lambda}\) isomorph ist.

Man wende den Satz von \Go{or-f-FR1-279}{S. 279} jetzt auf \(\mathfrak{D}_{0}\), die beiden größten Normalteiler \(\mathfrak{D}_{1}\), \(\mathfrak{D}_{1}'\) des Index \(t\) und ihren von \(\mathfrak{D}_{1}\) verschiedenen Durchschnitt \(\mathfrak{D}_{2}=\mathfrak{D}(\mathfrak{D}_{1},\mathfrak{D}_{1}')\) an. Wir finden sofort: \(\mathfrak{D}_{2}\) ist ein größter Normalteiler von \(\mathfrak{D}_{1}\), das Komplement \(\mathfrak{D}_{1}/\mathfrak{D}_{2}\) ist zu \(\mathfrak{D}_{0}/\mathfrak{D}_{1}'\) und also zu \(\mathfrak{G}_{\varkappa}/\mathfrak{G}_{\lambda}\) isomorph, und der Index von \(\mathfrak{D}_{2}\) als Teiler von \(\mathfrak{D}_{1}\) ist also wieder gleich \(t\). Ebenso hat \(\mathfrak{D}_{0}\) die beiden verschiedenen größten Normalteiler \(\mathfrak{D}_{1}\) und \(\mathfrak{D}_{1}''=\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\lambda}''')\) des Index \(t\)\Fn{Wäre \(\mathfrak{D}_{1}=\mathfrak{D}_{1}''\), so wäre \(\mathfrak{D}(\mathfrak{G}_{\lambda},\penalty300 \mathfrak{G}_{\lambda}')=\mathfrak{D}(\mathfrak{G}_{\lambda},\penalty300 \mathfrak{G}_{\lambda}''')=\mathfrak{D}(\mathfrak{G}_{\lambda},\penalty300 \mathfrak{G}_{\lambda}',\penalty300 \mathfrak{G}_{\lambda}''')\) und also auch \(\mathfrak{D}(\mathfrak{G}_{\lambda},\penalty300 \mathfrak{G}_{\lambda}',\penalty300 \mathfrak{G}_{\lambda}'')=\mathfrak{D}(\mathfrak{G}_{\lambda},\penalty300 \mathfrak{G}_{\lambda}',\penalty300 \mathfrak{G}_{\lambda}'',\penalty300 \mathfrak{G}_{\lambda}''')\), während doch \(\mathfrak{D}_{3}\) ein echter Teiler von \(\mathfrak{D}_{2}\) ist.}, deren Durchschnitt \(\mathfrak{D}_{2}'\) ist. Also ist auch \(\mathfrak{D}_{2}'\) größter Normalteiler des Index \(t\) von \(\mathfrak{D}_{1}\), und \(\mathfrak{D}_{1}/\mathfrak{D}_{2}'\) ist zu \(\mathfrak{G}_{\varkappa}/\mathfrak{G}_{\lambda}\) isomorph.

In gleicher Weise wird die Überlegung fortgesetzt. \(\mathfrak{D}_{1}\) enthält die beiden größten Normalteiler \(\mathfrak{D}_{2}\) und \(\mathfrak{D}_{2}'\) des Index \(t\), deren Durchschnitt \(\mathfrak{D}_{3}\) ist. Also ist \(\mathfrak{D}_{3}\) größter Normalteiler des Index \(t\) von \(\mathfrak{D}_{2}\), und \(\mathfrak{D}_{2}/\mathfrak{D}_{3}\) ist mit \(\mathfrak{D}_{1}/\mathfrak{D}_{2}'\) und also mit \(\mathfrak{G}_{\varkappa}/\mathfrak{G}_{\lambda}\) isomorph. Ebenso enthält \(\mathfrak{D}_{1}\) wieder \(\mathfrak{D}_{2}\) und \(\mathfrak{D}_{2}'''=\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\lambda}',\mathfrak{G}_{\lambda}^{(4)})\) als zwei verschiedene größte Normalteiler des Index \(t\). Es ist also auch \(\mathfrak{D}_{3}'=\mathfrak{D}(\mathfrak{D}_{2},\mathfrak{D}_{2}''')\) ein größter Normalteiler des Index \(t\) von \(\mathfrak{D}_{2}\), und \(\mathfrak{D}_{2}/\mathfrak{D}_{3}'\) ist zu \(\mathfrak{D}_{1}/\mathfrak{D}_{2}'''\) und damit zu \(\mathfrak{G}_{\varkappa}/\mathfrak{G}_{\lambda}\) isomorph.

Der Fortsetzung der Betrachtung steht nichts im Wege. Man wolle nur noch beachten, daß wie \(\mathfrak{D}_{0}=\mathfrak{G}_{\lambda}\) auch keine der Gruppen \(\mathfrak{D}_{1}\), \(\mathfrak{D}_{2}\), \(\cdots\), \(\mathfrak{D}_{i-1}\) Normalteiler von \(\mathfrak{G}_{m}\) sein kann. Das einzelne dieser \(\mathfrak{D}\) enthält nämlich \(\mathfrak{G}_{\nu}\) als echten Teiler. Ein Element \(T\) von \(\mathfrak{D}\), das nicht in \(\mathfrak{G}_{\nu}\) enthalten ist, tritt demnach nicht in allen Gruppen \Go{or-eq-773-1}{(1)} auf und möge etwa in \(\mathfrak{G}_{\lambda}^{(k)}\) fehlen. Transformieren wir jetzt so, daß die an \(\mathfrak{D}\) beteiligte Gruppe \(\mathfrak{G}_{\lambda}\) in \(\mathfrak{G}_{\lambda}^{(k)}\) übergeht, so geht \(\mathfrak{D}\) in eine konjugierte Gruppe über, in der \(T\) nicht auftritt, die also in der Tat von \(\mathfrak{D}\) verschieden ist.

Die Ordnungen der Gruppen \(\mathfrak{D}_{i-1}\), \(\mathfrak{D}_{i-2}\), \(\cdots\), \(\mathfrak{D}_{0}\) sind \(t\nu\), \(t^{2}\nu\), \(\cdots\), \(t^{i}\nu\), und für die Ordnung \(\varkappa\) von \(\mathfrak{G}_{\varkappa}\) gilt \(\varkappa=t^{i+1}\nu\). Den konstruierten Ausschnitt der Kompositionsreihe mit der zugehörigen Indexreihe schreiben wir also:
\[\EqKey{or-eq-779-7}\left\{\begin{array}{ccccccccccc}\mathfrak{G}_{\varkappa}=\mathfrak{G}_{t^{i+1}\nu}, & & \mathfrak{G}_{t^{i}\nu}, & & \mathfrak{G}_{t^{i-1}\nu}, & & \cdots, & & \mathfrak{G}_{t\nu}, & & \mathfrak{G}_{\nu}\\ & t, & & t, & & t, & & \cdots, & & t. & \end{array}\right.\tag{7}\]
Nur \(\mathfrak{G}_{\varkappa}\) und \(\mathfrak{G}_{\nu}\) sind Normalteiler von \(\mathfrak{G}_{m}\). Man kann die ganze Kompositionsreihe aus solchen Teilreihen aufbauen. Diejenigen Glieder der \NFolio{FR1}{284}Reihe, die dann noch Normalteiler von \(\mathfrak{G}_{m}\) sind, in denen also die verschiedenen Teilreihen \Go{or-eq-779-7}{(7)} zusammenhängen, mögen als „Hauptglieder“ bezeichnet werden, die übrigen aber als „Nebenglieder“. Wir sind auf diese Weise zu folgendem grundlegenden Satze gelangt: \emph{Man kann die Kompositionsreihe so aufbauen, daß sie eine Anzahl von Hauptgliedern aufweist, die Normalteiler von \(\mathfrak{G}_{m}\) sind, mit zwischengeschalteten Nebengliedern, die nicht Normalteiler von \(\mathfrak{G}_{m}\) sind; die beiden ersten Glieder \(\mathfrak{G}_{m}\) und \(\mathfrak{G}_{\mu_{1}}\) sind natürlich stets Hauptglieder. Zwischen je zwei aufeinanderfolgenden Hauptgliedern besteht die Indexreihe aus lauter gleichen Zahlen \(t\), und die hier eintretenden Komplemente \(\overline{\mathfrak{G}}_{t}\) sind alle isomorph; dabei ist \(\mathfrak{G}_{\nu}\) der Durchschnitt aller in \(\mathfrak{G}_{m}\) mit \(\mathfrak{G}_{t^{i}\nu}\) konjugierten Gruppen. Jedenfalls passiert man immer dann ein Hauptglied der Kompositionsreihe, wenn in der Indexreihe ein Wertwechsel eintritt.}

\Head{\SecKey{3.1-s8}\HeadMark{3.1-h780}{§ 8. Metazyklische Gruppen}§ 8. Metazyklische Gruppen.}
Eine Gruppe \(\mathfrak{G}_{m}\), deren Indexreihe aus lauter Primzahlen besteht, heißt eine „\emph{metazyklische Gruppe}“. Für Gruppen dieser Art besteht der folgende leicht durch vollständige Induktion beweisbare Satz: \emph{Eine metazyklische Gruppe \(\mathfrak{G}_{m}\) besitzt stets einen kommutativen Normalteiler \(\mathfrak{G}_{\lambda}\) einer Ordnung \(\lambda>1\).}

Besteht die Kompositionsreihe von \(\mathfrak{G}_{m}\) aus nur zwei Gliedern \(\mathfrak{G}_{m}\), \(\mathfrak{G}_{1}\), so ist \(m\) eine Primzahl und möge durch die Bezeichnung \(p\) ersetzt werden. Ist \(S\) irgend ein von \(S_{0}=1\) verschiedenes Element von \(\mathfrak{G}_{p}\), so ist die Periode von \(S\) nach \Go{or-f-FR1-272}{S. 272} ein Teiler von \(p\) und \(>1\), also selbst gleich \(p\). Die \(p\) durchgängig verschiedenen Elemente \(S\), \(S^{2}\), \(S^{3}\), \(\cdots\), \(S^{p}=S_{0}=1\) sind alle in \(\mathfrak{G}_{p}\) enthalten und erschöpfen also \(\mathfrak{G}_{p}\), \emph{so daß eine Gruppe von Primzahlordnung immer eine zyklische Gruppe ist.} Aus \(S^{a}\cdot S^{b}=S^{b}\cdot S^{a}\) folgt aber weiter, \emph{daß eine zyklische Gruppe stets kommutativ ist.} Im Falle einer zweigliedrigen Kompositionsreihe ist also unser Satz selbstverständlich.

Im Falle einer metazyklischen Gruppe mit dreigliedriger Kompositionsreihe \(\mathfrak{G}_{p\cdot q}\), \(\mathfrak{G}_{q}\), \(\mathfrak{G}_{1}\) ist der Satz gleichfalls einleuchtend. Hier ist nämlich \(\mathfrak{G}_{q}\) ein Normalteiler von \(\mathfrak{G}_{m}=\mathfrak{G}_{p\cdot q}\), und andererseits ist \(\mathfrak{G}_{q}\) als Gruppe von Primzahlordnung \(q\) zyklisch und also kommutativ.

Es sei jetzt eine beliebige metazyklische Gruppe \(\mathfrak{G}_{m}\) mit der Kompositionsreihe:
\[\mathfrak{G}_{m},\mathfrak{G}_{\mu_{1}},\mathfrak{G}_{\mu_{2}},\cdots,\mathfrak{G}_{1}\tag{1}\]
vorgelegt, deren Gliederanzahl \((n+1)\) sei. Der Satz sei bereits bewiesen für alle metazyklischen Gruppen, bei denen die Gliederanzahl der Kompositionsreihe \(\leqq n\) ist. Läßt sich dann zeigen, daß der Satz auch noch für \(\mathfrak{G}_{m}\) gilt, so steht nach den vorausgesandten Betrachtungen seine allgemeine Gültigkeit fest.

Nun ist \(\mathfrak{G}_{\mu_{1}}\) eine metazyklische Gruppe mit \(n\)-gliedriger Kompositionsreihe. Also enthält \(\mathfrak{G}_{\mu_{1}}\) einen kommutativen Normalteiler \(\mathfrak{G}_{\nu}\), dessen Ordnung \(\nu>1\) ist. Sollten mehrere derartige Teiler vorkommen, \emph{so sei} \NFolio{FR1}{285}\emph{\(\mathfrak{G}_{\nu}\) ein solcher von kleinster Ordnung.} Ist \(\mathfrak{G}_{\nu}\) auch noch Normalteiler von \(\mathfrak{G}_{m}\), so ist der Satz für \(\mathfrak{G}_{m}\) bewiesen. Anderenfalls findet man genau wie \Go{or-f-FR1-282}{S. 282} ein System in \(\mathfrak{G}_{m}\) konjugierter Teiler:
\[\EqKey{or-eq-785-2}\mathfrak{G}_{\nu},\mathfrak{G}_{\nu}',\mathfrak{G}_{\nu}'',\cdots,\tag{2}\]
die in \(\mathfrak{G}_{\mu_{1}}\) durchweg Normalteiler sind, und die als miteinander isomorph wie \(\mathfrak{G}_{\nu}\) alle kommutativ sind.

Wenn man nun die Elemente von \(\mathfrak{G}_{\nu}\) mit denen von \(\mathfrak{G}_{\nu}'\) auf alle möglichen Arten zusammensetzt, auch die so zu gewinnenden Elemente untereinander und mit denen von \(\mathfrak{G}_{\nu}\) und \(\mathfrak{G}_{\nu}'\) auf alle Arten zusammensetzt und in dieser Weise fortfährt, solange noch neue Elemente auf diesem Wege erzeugbar sind, so gewinnt man in dem Gesamtsystem der hergestellten Elemente eine Gruppe, die wir symbolisch durch \(\mathfrak{G}_{\nu}\cdot\mathfrak{G}_{\nu}'\) bezeichnen und das „Produkt“ der beiden Gruppen \(\mathfrak{G}_{\nu}\), \(\mathfrak{G}_{\nu}'\) nennen. Mit \(\mathfrak{G}_{\nu}\) und \(\mathfrak{G}_{\nu}'\) ist offenbar auch \(\mathfrak{G}_{\nu}\cdot\mathfrak{G}_{\nu}'\) ein Teiler von \(\mathfrak{G}_{\mu_{1}}\). Entsprechend erklärt man die Produkte \(\mathfrak{G}_{\nu}\cdot\mathfrak{G}_{\nu}'\cdot\mathfrak{G}_{\nu}''\), \(\mathfrak{G}_{\nu}\cdot\mathfrak{G}_{\nu}'\cdot\mathfrak{G}_{\nu}''\cdot\mathfrak{G}_{\nu}'''\), \(\cdots\) und verstehe insbesondere unter \(\mathfrak{G}_{\lambda}\) das Produkt:
\[\mathfrak{G}_{\lambda}=\mathfrak{G}_{\nu}\cdot\mathfrak{G}_{\nu}'\cdot\mathfrak{G}_{\nu}''\cdots\tag{3}\]
aller in \(\mathfrak{G}_{m}\) konjugierten Teiler \Go{or-eq-785-2}{(2)}\Fn{Diese Art der Gruppenbildung überträgt sich sofort auf beliebige Teiler von \(\mathfrak{G}_{m}\). Die hier in Frage kommenden Produkte von Gruppen gehorchen uneingeschränkt dem kommutativen und dem assoziativen Gesetze.}. Für die Ordnung \(\lambda\) dieser Gruppe gilt \(\lambda>\nu>1\). \(\mathfrak{G}_{\lambda}\) ist ein Normalteiler von \(\mathfrak{G}_{m}\). Transformiert man nämlich mittels des Elementes \(S\), so gehen die Gruppen \Go{or-eq-785-2}{(2)} in:
\[\EqKey{or-eq-786-4}S\cdot\mathfrak{G}_{\nu}\cdot S^{-1},\quad S\cdot\mathfrak{G}_{\nu}'\cdot S^{-1},\quad S\cdot\mathfrak{G}_{\nu}''\cdot S^{-1},\cdots\tag{4}\]
über und \(\mathfrak{G}_{\lambda}\) in das Produkt der Gruppen \Go{or-eq-786-4}{(4)}. Diese Gruppen sind aber, von der Reihenfolge abgesehen, wieder die Gruppen \Go{or-eq-785-2}{(2)}, und also ist ihr Produkt wieder \(\mathfrak{G}_{\lambda}\), so daß \(\mathfrak{G}_{\lambda}\) durch \(S\) in sich transformiert wird, d. h. einen Normalteiler von \(\mathfrak{G}_{m}\) darstellt.

Es läßt sich endlich zeigen, daß \(\mathfrak{G}_{\lambda}\) kommutativ ist. Zunächst steht fest, daß je zwei Elemente, die der gleichen Gruppe \Go{or-eq-785-2}{(2)} angehören, vertauschbar sind, da jede dieser Gruppen kommutativ ist. Es seien weiter \(S\) und \(S'\) zwei Elemente aus verschiedenen Gruppen \Go{or-eq-785-2}{(2)}, etwa aus \(\mathfrak{G}_{\nu}\) und \(\mathfrak{G}_{\nu}'\). Aus ihnen bilden wir das Element:
\[\EqKey{or-eq-787-5}T=S\cdot S'\cdot S^{-1}\cdot S'^{-1},\tag{5}\]
dem wir die beiden Gestalten verleihen können:
\[\EqKey{or-eq-787-6}T=(S\cdot S'\cdot S^{-1})\cdot S'^{-1},\quad T=S\cdot(S'\cdot S^{-1}\cdot S'^{-1}).\tag{6}\]
Nun ist \(\mathfrak{G}_{\nu}'\) Normalteiler von \(\mathfrak{G}_{\mu_{1}}\), und \(S\) ist in \(\mathfrak{G}_{\nu}\), also in \(\mathfrak{G}_{\mu_{1}}\) enthalten. Demnach ist \(S\cdot S'\cdot S^{-1}\) in \(\mathfrak{G}_{\nu}'\) enthalten. Da dasselbe von \(S'^{-1}\) gilt, so folgt aus der ersten Gleichung \Go{or-eq-787-6}{(6)}, daß auch \(T\) in \(\mathfrak{G}_{\nu}'\) enthalten ist. In gleicher Weise folgt aus der zweiten Gleichung \Go{or-eq-787-6}{(6)}, daß \(T\) in \(\mathfrak{G}_{\nu}\) enthalten ist. Es ist also \(T\) ein Element des Durchschnitts \(\mathfrak{D}(\mathfrak{G}_{\nu},\mathfrak{G}_{\nu}')\). Da nun sowohl \(\mathfrak{G}_{\nu}\) als \(\mathfrak{G}_{\nu}'\) Normalteiler von \(\mathfrak{G}_{\mu_{1}}\) sind, so ist auch \(\mathfrak{D}(\mathfrak{G}_{\nu},\mathfrak{G}_{\nu}')\) ein \NFolio{FR1}{286}solcher. Außerdem ist er wie \(\mathfrak{G}_{\nu}\) und \(\mathfrak{G}_{\nu}'\) wieder kommutativ und hat, da \(\mathfrak{G}_{\nu}\) und \(\mathfrak{G}_{\nu}'\) nicht gleich sind, eine Ordnung \(<\nu\). Da nun \(\mathfrak{G}_{\nu}\) ein kommutativer Normalteiler von \(\mathfrak{G}_{\mu_{1}}\) mit kleinster die Ordnung 1 übertreffender Ordnung sein sollte, so ist \(\mathfrak{D}(\mathfrak{G}_{\nu},\mathfrak{G}_{\nu}')\) notwendig die \(\mathfrak{G}_{1}\) und also \(T\) das Einheitselement. Dann folgt aber aus \Go{or-eq-787-5}{(5)}:
\[S\cdot S'=S'\cdot S,\]
so daß auch zwei Elemente aus verschiedenen Gruppen \Go{or-eq-785-2}{(2)} vertauschbar sind. Die Vertauschbarkeit je zweier Elemente von \(\mathfrak{G}_{\lambda}\) folgt nun einfach aus dem Umstand, daß jedes dieser Elemente als symbolisches Produkt von Elementen der Gruppen \Go{or-eq-785-2}{(2)} darstellbar ist. Damit ist der Satz bewiesen.

Wir schließen noch folgenden Satz an: \emph{Bei einer metazyklischen Gruppe \(\mathfrak{G}_{m}\) ist das zu zwei aufeinanderfolgenden Gliedern \(\mathfrak{G}_{\mu t}\) und \(\mathfrak{G}_{\mu}\) gehörende Komplement \(\overline{\mathfrak{G}}_{t}\) als Gruppe von Primzahlordnung \(t\) zyklisch und also kommutativ.} Man kann die Sachlage auch so darstellen: \emph{Ist \(V\) ein Element von \(\mathfrak{G}_{\mu t}\), das noch nicht in \(\mathfrak{G}_{\mu}\) enthalten ist, so ist \(V^{t}\) die niederste Potenz von \(V\), die \(\mathfrak{G}_{\mu}\) angehört.} Nennen wir nämlich zunächst \(V^{s}\) die niederste Potenz von \(V\), die in \(\mathfrak{G}_{\mu}\) auftritt, so sind:
\[\EqKey{or-eq-788-7}\mathfrak{G}_{\mu},\quad V\cdot\mathfrak{G}_{\mu},\quad V^{2}\cdot\mathfrak{G}_{\mu},\quad \cdots,\quad V^{s-1}\cdot\mathfrak{G}_{\mu}\tag{7}\]
lauter verschiedene Nebengruppen, da \(V^{a}\cdot\mathfrak{G}_{\mu}\) und \(V^{b}\cdot\mathfrak{G}_{\mu}\) mit \(b>a\) kein Element gemein haben können. In der Tat würde aus \(V^{a}\cdot T=V^{b}\cdot T'\) mit Elementen \(T\), \(T'\) von \(\mathfrak{G}_{\mu}\) sofort \(V^{b-a}=T\cdot T'^{-1}\) folgen, während doch \(V^{b-a}\) der Gruppe \(\mathfrak{G}_{\mu}\) nicht angehört. Setzen wir jetzt die \(s\) Nebengruppen \Go{or-eq-788-7}{(7)} aufs neue als Elemente \(\overline{V}_{0}\), \(\overline{V}_{1}\), \(\overline{V}_{2}\), \(\cdots\), \(\overline{V}_{s-1}\), so folgt aus \(\mathfrak{G}_{\mu}\cdot V=V\cdot\mathfrak{G}_{\mu}\) sofort \(\overline{V}_{a}=\overline{V}_{1}^{a}\), während \(\overline{V}_{1}^{s}=1\) ist. Die den Nebengruppen \Go{or-eq-788-7}{(7)} entsprechenden Elemente \(\overline{V}_{0}\), \(\overline{V}_{1}\), \(\overline{V}_{2}=\overline{V}_{1}^{2}\), \(\cdots\), \(\overline{V}_{s-1}=\overline{V}_{1}^{s-1}\) bilden also eine zyklische Gruppe \(\overline{\mathfrak{G}}_{s}\). Da aber \(\overline{\mathfrak{G}}_{s}\) in der \(\overline{\mathfrak{G}}_{t}\) enthalten sein muß und \(t\) eine Primzahl ist, so ist \(s=t\), womit der letzte Satz bewiesen ist.

Es sei jetzt insbesondere \(\mathfrak{G}_{m}\) eine kommutative oder Abelsche Gruppe. Für eine solche Gruppe besteht zunächst der Satz: \emph{Jeder Teiler einer Abelschen Gruppe \(\mathfrak{G}_{m}\) ist ein Normalteiler.} Dies geht unmittelbar aus der Vertauschbarkeit der Elemente von \(\mathfrak{G}_{m}\) miteinander hervor. Haben wir in der Kompositionsreihe der Abelschen Gruppe \(\mathfrak{G}_{m}\) zwei aufeinanderfolgende Glieder \(\mathfrak{G}_{\mu t}\) und \(\mathfrak{G}_{\mu}\), so ist das Komplement \(\overline{\mathfrak{G}}_{t}\) von \(\mathfrak{G}_{\mu}\) in \(\mathfrak{G}_{\mu t}\) wieder eine Abelsche Gruppe, wie aus der Erklärung von \(\overline{\mathfrak{G}}_{t}\) leicht hervorgeht. Enthält \(\overline{\mathfrak{G}}_{t}\) einen echten von der \(\mathfrak{G}_{1}\) verschiedenen Teiler, so ist dieser Normalteiler, und also entspricht ihm nach dem Schlußsatze von \Go{or-3.1-s5}{§ 5} (\Go{or-f-FR1-278}{S. 278}) ein echter Normalteiler von \(\mathfrak{G}_{\mu t}\), der seinerseits \(\mathfrak{G}_{\mu}\) als echten Teiler enthält. Dann wäre \(\mathfrak{G}_{\mu}\) nicht ein größter Normalteiler von \(\mathfrak{G}_{\mu t}\). Also hat \(\overline{\mathfrak{G}}_{t}\) keinen echten von der \(\mathfrak{G}_{1}\) verschiedenen Teiler. Die Periode jedes vom Einheitselement verschiedenen Elementes von \(\overline{\mathfrak{G}}_{t}\) ist also notwendig gleich \(t\), weil sonst \(\overline{\mathfrak{G}}_{t}\) einen echten zyklischen Teiler hätte. Ist \(S\) ein solches Element und \(t\) eine zusammengesetzte Zahl \(t=\sigma\cdot\tau\), so hätte \NFolio{FR1}{287}\(S^{\sigma}\) die Periode \(\tau<t\), was aber unzulässig sein würde. Also ist \(t\) eine Primzahl, und es besteht der Satz: \emph{Jede Abelsche Gruppe ist metazyklisch.}

Die Indexreihe einer Abelschen Gruppe enthält demnach lauter Primzahlen \(p_{1}\), \(p_{2}\), \(\cdots\), \(p_{n}\), wobei sich dann aus den Gleichungen \Go{or-eq-766-4}{(4)}, \Go{or-f-FR1-279}{S. 279}, für die Ordnung \(m\) der Abelschen Gruppe:
\[m=p_{1}\cdot p_{2}\cdots p_{n}\tag{8}\]
ergibt. Es sei \(p\) eine dieser Zahlen, und es seien \(\mathfrak{G}_{\mu p}\) und \(\mathfrak{G}_{\mu}\) die beiden zugehörigen Glieder der Kompositionsreihe. Die Nebengruppen von \(\mathfrak{G}_{\mu}\) als Teiler von \(\mathfrak{G}_{\mu p}\) schreiben wir dann wie unter \Go{or-eq-788-7}{(7)}:
\[\mathfrak{G}_{\mu},\quad V\cdot\mathfrak{G}_{\mu},\quad V^{2}\cdot\mathfrak{G}_{\mu},\quad \cdots,\quad V^{p-1}\cdot\mathfrak{G}_{\mu},\]
unter \(V\) ein in \(\mathfrak{G}_{\mu t}\Sic{82}\), aber nicht in \(\mathfrak{G}_{\mu}\) enthaltenes Element verstanden. Nun ist \(V^{a}\) in der Nebengruppe \(V^{a_{0}}\cdot\mathfrak{G}_{\mu}\) enthalten, wenn \(a_{0}\) die kleinste nicht negative Zahl ist, die \(\mkern-8mu\mon{p}\) mit \(a\) kongruent ist. Soll demnach \(V^{a}\) gleich 1 und also in \(\mathfrak{G}_{\mu}\) enthalten sein, so muß \(a\) ein Vielfaches von \(p\) sein. Die Periode von \(V\) setzen wir demnach gleich \(p\cdot\alpha\). Wir haben dann in \(V^{\alpha}\) ein Element der Periode \(p\), so daß der folgende Satz gilt: \emph{Enthält die Ordnung \(m\) einer Abelschen Gruppe \(\mathfrak{G}_{m}\) die Primzahl \(p\) als Faktor, so gibt es in \(\mathfrak{G}_{m}\) mindestens eine zyklische Untergruppe \(\mathfrak{G}_{p}\) der Ordnung \(p\).}

Dieser Satz ist verallgemeinerungsfähig. Nach \Go{or-f-FR1-281}{S. 281} können wir eine Kompositionsreihe der Abelschen Gruppe \(\mathfrak{G}_{m}\) so auswählen, daß eine beliebige in \(\mathfrak{G}_{m}\) enthaltene \(\mathfrak{G}_{p}\) (die wie alle Teiler von \(\mathfrak{G}_{m}\) Normalteiler ist) in der Reihe auftritt. \(\mathfrak{G}_{p}\) ist als einfache Gruppe das vorletzte, der \(\mathfrak{G}_{1}\) voraufgehende Glied der Reihe. Auch die Gruppe \(\overline{\mathfrak{G}}_{m\cdot p^{-1}}=\mathfrak{G}_{m}/\mathfrak{G}_{p}\) ist kommutativ und enthält demnach, falls auch noch \(m\cdot p^{-1}\) durch \(p\) teilbar ist, wieder eine \(\overline{\mathfrak{G}}_{p}\), der nach dem Schlußsatz von \Go{or-3.1-s5}{§ 5} ein Normalteiler \(\mathfrak{G}_{p^{2}}\) von \(\mathfrak{G}_{m}\) entspricht. Da die \(\overline{\mathfrak{G}}_{p}\) einfach ist, so können wir \(\mathfrak{G}_{p^{2}}\) als drittletztes Glied in die Kompositionsreihe aufnehmen. In gleicher Weise können wir fortfahren, solange die Ordnungen \(m\cdot p^{-2}\), \(m\cdot p^{-3}\), \(\cdots\) der Komplemente den Primfaktor \(p\) noch enthalten. Damit ist der Satz gewonnen: \emph{Ist die Ordnung \(m\) einer Abelschen Gruppe \(\mathfrak{G}_{m}\) durch die Primzahlpotenz \(p^{\nu}\) teilbar, so tritt in \(\mathfrak{G}_{m}\) ein Teiler \(\mathfrak{G}_{p^{\nu}}\) der Ordnung \(p^{\nu}\) auf.}

\Head{\SecKey{3.1-s9}\HeadMark{3.1-h792}{§ 9. Klassen von Elementen und Teilern einer Gruppe G\_m}§ 9. Klassen von Elementen und Teilern einer Gruppe \(\mathfrak{G}_{m}\).}
Ist das Element \(S_{1}\) einer vorgelegten Gruppe \(\mathfrak{G}_{m}\) mit jedem der beiden Elemente \(U_{1}\) und \(U_{2}\) vertauschbar, wird also \(S_{1}\) sowohl durch \(U_{1}\) als \(U_{2}\) in sich transformiert:
\[\EqKey{or-eq-793-1}U_{1}\cdot S_{1}\cdot U_{1}^{-1}=S_{1},\quad U_{2}\cdot S_{1}\cdot U_{2}^{-1}=S_{1},\tag{1}\]
so wird \(S_{1}\) auch durch \(U_{2}\cdot U_{1}\) in sich transformiert; denn aus \Go{or-eq-793-1}{(1)} folgt:
\[(U_{2}\cdot U_{1})\cdot S_{1}\cdot(U_{2}\cdot U_{1})^{-1}=U_{2}\cdot(U_{1}\cdot S_{1}\cdot U_{1}^{-1})\cdot U_{2}^{-1}=U_{2}\cdot S_{1}\cdot U_{2}^{-1}=S_{1}.\tag{2}\]
\emph{Die gesamten Elemente \(U_{0}=1\), \(U_{1}\), \(U_{2}\), \(\cdots\), \(U_{\mu-1}\) von \(\mathfrak{G}_{m}\), die mit \(S_{1}\) vertauschbar sind und also \(S_{1}\) in sich transformieren, bilden demnach einen Teiler \(\mathfrak{G}_{\mu}\) von \(\mathfrak{G}_{m}\).}

\NFolio{FR1}{288}Man setze \(m\cdot\mu^{-1}=\tau\) und bilde das System der zu \(\mathfrak{G}_{\mu}\) gehörenden Nebengruppen:
\[\EqKey{or-eq-794-3}\mathfrak{G}_{\mu}=V_{0}\cdot\mathfrak{G}_{\mu},\quad V_{1}\cdot\mathfrak{G}_{\mu},\quad V_{2}\cdot\mathfrak{G}_{\mu},\quad \cdots,\quad V_{\tau-1}\cdot\mathfrak{G}_{\mu}.\tag{3}\]
Die Elemente der Nebengruppe \(V_{a}\cdot\mathfrak{G}_{\mu}\) transformieren \(S_{1}\) in ein und dasselbe Element \(V_{a}\cdot S_{1}\cdot V_{a}^{-1}\). Ist \(V\) irgend ein Element von \(\mathfrak{G}_{m}\), und soll \(V_{a}\cdot S_{1}\cdot V_{a}^{-1}=V\cdot S_{1}\cdot V^{-1}\) sein, so folgt:
\[\begin{gathered}(V_{a}^{-1}\cdot V)\cdot S_{1}\cdot(V_{a}^{-1}\cdot V)^{-1}=V_{a}^{-1}\cdot(V\cdot S_{1}\cdot V^{-1})\cdot V_{a}\\ =V_{a}^{-1}\cdot(V_{a}\cdot S_{1}\cdot V_{a}^{-1})\cdot V_{a}=S_{1},\end{gathered}\]
so daß \(V_{a}^{-1}\cdot V\) in \(\mathfrak{G}_{\mu}\) und also \(V\) in \(V_{a}\cdot\mathfrak{G}_{\mu}\) enthalten ist. Hiernach ist \(S_{1}\) eines von \(\tau=m\cdot\mu^{-1}\) verschiedenen konjugierten Elementen \(S_{1}\), \(S_{2}\), \(\cdots\), \(S_{\tau}\), die wir zu einer „\emph{Klasse}“ von Elementen zusammenfassen; die Anzahl \(\tau\) heißt der „\emph{Grad}“ der Klasse. Wir notieren den Satz: \emph{Man faßt die Elemente von \(\mathfrak{G}_{m}\) in Klassen konjugierter Elemente zusammen, wobei der Grad der Klasse, d. h. die Anzahl \(\tau\) der Elemente der Klasse ein Teiler von \(m\) ist.}

Ist \(\tau=1\), d. h. ist \(S_{1}\) mit allen Elementen von \(\mathfrak{G}_{m}\) vertauschbar, so heißt \(S_{1}\) ein „\emph{isoliertes Element}“; es bildet dann eine Klasse des Grades 1 für sich allein. Die eben betrachtete Gruppe \(\mathfrak{G}_{\mu}\) ist der umfassendste Teiler von \(\mathfrak{G}_{m}\), in dem \(S_{1}\) isoliertes Element ist. Aus \(U_{1}\cdot S_{1}=S_{1}\cdot U_{1}\) folgt leicht:
\[(V_{a}\cdot U_{1}\cdot V_{a}^{-1})\cdot(V_{a}\cdot S_{1}\cdot V_{a}^{-1})=(V_{a}\cdot S_{1}\cdot V_{a}^{-1})\cdot(V_{a}\cdot U_{1}\cdot V_{a}^{-1}).\]
Die mit \(V_{a}\cdot S_{1}\cdot V_{a}^{-1}\) vertauschbaren Elemente bilden also die mit \(\mathfrak{G}_{\mu}\) konjugierte Gruppe \(V_{a}\cdot\mathfrak{G}_{\mu}\cdot V_{a}^{-1}\). \emph{Das einzelne Element \(S\) der Klasse \(S_{1}\), \(S_{2}\), \(\cdots\), \(S_{\tau}\) ist isoliertes Element in einem umfassendsten Teiler \(\mathfrak{G}_{\mu}\) von \(\mathfrak{G}_{m}\) der Ordnung \(\mu=m\cdot\tau^{-1}\); die zu den \(S_{1}\), \(S_{2}\), \(\cdots\), \(S_{\tau}\) gehörenden Gruppen \(\mathfrak{G}_{\mu}\), von denen jede das zugehörige \(S\) enthält, sind in \(\mathfrak{G}_{m}\) konjugiert, brauchen aber keineswegs alle verschieden zu sein.}

Eine Abelsche Gruppe besteht nur aus isolierten Elementen. Andererseits ist in jeder Gruppe \(\mathfrak{G}_{m}\) das Einheitselement ein isoliertes Element. Sind \(T_{1}\) und \(T_{2}\) isolierte Elemente von \(\mathfrak{G}_{m}\), so gilt für ein beliebiges Element \(V\) von \(\mathfrak{G}_{m}\):
\[V\cdot(T_{1}\cdot T_{2})\cdot V^{-1}=(V\cdot T_{1}\cdot V^{-1})\cdot(V\cdot T_{2}\cdot V^{-1})=T_{1}\cdot T_{2},\]
so daß auch \(T_{1}\cdot T_{2}\) ein isoliertes Element ist. Da \(T_{2}\cdot T_{1}=T_{1}\cdot T_{2}\) ist und jedes isolierte Element nur mit sich selbst konjugiert ist, so besteht der Satz: \emph{Die gesamten isolierten Elemente von \(\mathfrak{G}_{m}\) bilden einen kommutativen Normalteiler \(\mathfrak{G}_{\varkappa}\) von \(\mathfrak{G}_{m}\).}

Ein Teil der vorstehenden Betrachtung läßt sich in folgender Art verallgemeinern: Ist der Teiler \(\mathfrak{G}_{\lambda}\) von \(\mathfrak{G}_{m}\) mit den Elementen \(U_{1}\) und \(U_{2}\) vertauschbar, wird also \(\mathfrak{G}_{\lambda}\) durch \(U_{1}\) und \(U_{2}\) in sich transformiert:
\[U_{1}\cdot\mathfrak{G}_{\lambda}\cdot U_{1}^{-1}=\mathfrak{G}_{\lambda},\quad U_{2}\cdot\mathfrak{G}_{\lambda}\cdot U_{2}^{-1}=\mathfrak{G}_{\lambda},\tag{4}\]
so folgt:
\[(U_{2}\cdot U_{1})\cdot\mathfrak{G}_{\lambda}\cdot(U_{2}\cdot U_{1})^{-1}=U_{2}\cdot(U_{1}\cdot\mathfrak{G}_{\lambda}\cdot U_{1}^{-1})\cdot U_{2}^{-1}=U_{2}\cdot\mathfrak{G}_{\lambda}\cdot U_{2}^{-1}=\mathfrak{G}_{\lambda},\] \NFolio{FR1}{289}\emph{Alle mit \(\mathfrak{G}_{\lambda}\) vertauschbaren Elemente \(U\) bilden demnach wieder eine Gruppe \(\mathfrak{G}_{\mu}\), deren Ordnung \(\mu\) also ein Vielfaches \(\mu=\varkappa\cdot\lambda\) von \(\lambda\) ist, und die \(\mathfrak{G}_{\lambda}\) als Normalteiler enthält.} Der Teiler \(\mathfrak{G}_{\mu}\) wird dieserhalb auch als „\emph{Normalisator}“ des Teilers \(\mathfrak{G}_{\lambda}\) bezeichnet. Dabei ist \(\mathfrak{G}_{\mu}\) der umfassendste Teiler von \(\mathfrak{G}_{m}\), in dem \(\mathfrak{G}_{\lambda}\) Normalteiler ist.

Auch die weiter an die Nebengruppen \Go{or-eq-794-3}{(3)} angeschlossene Überlegung ist leicht übertragbar. Durch die gesamten Elemente von \(\mathfrak{G}_{m}\) wird \(\mathfrak{G}_{\lambda}\) im ganzen in \(\tau=m\cdot\mu^{-1}\) verschiedene konjugierte Teiler:
\[\EqKey{or-eq-798-5}\mathfrak{G}_{\lambda},V_{1}\cdot\mathfrak{G}_{\lambda}\cdot V_{1}^{-1},V_{2}\cdot\mathfrak{G}_{\lambda}\cdot V_{2}^{-1},\cdots,V_{\tau-1}\cdot\mathfrak{G}_{\lambda}\cdot V_{\tau-1}^{-1}\tag{5}\]
transformiert, die wir zu einer „\emph{Klasse}“ des „\emph{Grades}“ \(\tau\) von konjugierten Teilern der Ordnung \(\lambda\) zusammenfassen. \emph{Jede dieser Gruppen ist Normalteiler in einer umfassendsten Gruppe \(\mathfrak{G}_{\mu}\), wobei die den \(\tau\) Gruppen} \Go{or-eq-798-5}{(5)} \emph{entsprechenden \(\mathfrak{G}_{\mu}\) selbst konjugierte Teiler von \(\mathfrak{G}_{m}\) sind, übrigens keineswegs alle voneinander verschieden zu sein brauchen.}

Alle diese Sätze stellen wertvolle und vielfach angewandte Hilfsmittel zur Auffindung der Teiler einer gegebenen Gruppe \(\mathfrak{G}_{m}\) dar.

\Head{\SecKey{3.1-s10}\HeadMark{3.1-h800}{§ 10. Kommutatorgruppe einer Gruppe G\_m}§ 10. Kommutatorgruppe einer Gruppe \(\mathfrak{G}_{m}\).}
In einer Untersuchung von \Sp{Dedekind}\Fn{„Über Gruppen, deren sämtliche Teiler Normalteiler sind“, Mathem. Ann., Bd. 48 (1896). Zu diesen Gruppen gehören alle Abelschen Gruppen. Eine nicht-kommutative Gruppe, deren sämtliche Teiler Normalteiler sind, heißt nach Dedekind eine „Hamiltonsche Gruppe“.} wird folgende für arithmetische Zwecke wichtige Gruppenbildung vorgenommen: Sind \(S_{1}\) und \(S_{2}\) irgend zwei Elemente einer vorgelegten Gruppe \(\mathfrak{G}_{m}\), so heißt das Element:
\[\EqKey{or-eq-801-1}S_{1}^{-1}\cdot S_{2}^{-1}\cdot S_{1}\cdot S_{2}=T\tag{1}\]
der „\emph{Kommutator}“ der Elemente \(S_{1}\), \(S_{2}\), weil das Produkt \((S_{2}\cdot S_{1})\cdot T\) von \(S_{2}\cdot S_{1}\) und \(T\) das Produkt \(S_{1}\cdot S_{2}\) liefert. Da aus \Go{or-eq-801-1}{(1)}:
\[S_{2}^{-1}\cdot S_{1}^{-1}\cdot S_{2}\cdot S_{1}=T^{-1}\]
folgt, so ist mit \(T\) auch \(T^{-1}\) ein Kommutator, nämlich der von \(S_{2}\), \(S_{1}\). Für irgend zwei Elemente \(S\) und \(V\) von \(\mathfrak{G}_{m}\) gilt:
\[(V\cdot S\cdot V^{-1})^{-1}=V\cdot S^{-1}\cdot V^{-1}.\]
Aus \Go{or-eq-801-1}{(1)} folgert man demnach leicht:
\[(V\cdot S_{1}\cdot V^{-1})^{-1}\cdot(V\cdot S_{2}\cdot V^{-1})^{-1}\cdot(V\cdot S_{1}\cdot V^{-1})\cdot(V\cdot S_{2}\cdot V^{-1})=V\cdot T\cdot V^{-1}.\]
Ist also \(T\) ein Kommutator, so ist auch jedes mit \(T\) konjugierte Element ein solcher.

Eine Abelsche Gruppe enthält nur den einen Kommutator \(T_{0}=1\). Eine nicht-kommutative Gruppe \(\mathfrak{G}_{m}\) enthält indessen mehrere Kommutatoren, unter denen das Einheitselement stets auftritt. Das letztere erhält man z. B. für \(S_{1}=S_{2}\). Ist \(\mathfrak{G}_{m}\) nicht kommutativ, so seien \(T_{1}\), \(T_{2}\), \(\cdots\), \(T_{k}\) die vom Einheitselement verschiedenen in \(\mathfrak{G}_{m}\) enthaltenen Kommutatoren. Der \NFolio{FR1}{290}Teiler \(\mathfrak{G}_{\mu}\) kleinster Ordnung \(\mu\), der alle Kommutatoren enthält, wird die „\emph{Kommutatorgruppe}“ von \(\mathfrak{G}_{m}\) genannt. Man kann diese Gruppe \(\mathfrak{G}_{\mu}\) erzeugen, indem man \(T_{1}\), \(T_{2}\), \(\cdots\), \(T_{k}\) wiederholt und auf alle Arten miteinander zusammensetzt. Die \(T_{1}\), \(T_{2}\), \(\cdots\), \(T_{k}\) heißen in diesem Sinne die „\emph{Erzeugenden}“ von \(\mathfrak{G}_{\mu}\). Die Bildung symbolischer Produkte der \(T_{1}\), \(T_{2}\), \(\cdots\), \(T_{k}\) braucht man natürlich nur so weit zu treiben, als man noch neue Elemente für \(\mathfrak{G}_{\mu}\) erhält. Ist man bis zu den Produkten von \(\nu\) Faktoren gelangt und hat bei jeder Erhöhung der Faktorenanzahl um 1 noch mindestens ein neues Element gewonnen, so hat man bis dahin, unter Einrechnung des Einheitselementes und der \(k\) Elemente \(T_{1}\), \(T_{2}\), \(\cdots\), \(T_{k}\) mindestens \((k+\nu)\) verschiedene Elemente von \(\mathfrak{G}_{\mu}\) gewonnen, so daß \(k+\nu\leqq\mu\) ist. Liefern dann aber die Produkte zu \((\nu+1)\) Faktoren keine neuen Elemente von \(\mathfrak{G}_{\mu}\) mehr, d. h. sind diese Produkte auch schon alle als Produkte mit geringerer Faktorenanzahl darstellbar, so ist \(\mathfrak{G}_{\mu}\) erschöpft; denn auch alle Produkte mit \((\nu+2)\), \((\nu+3)\), \(\cdots\) Faktoren sind als Produkte mit geringerer Faktorenanzahl darstellbar. Wir können den Satz notieren, der offenbar allgemein gültig ist: \emph{Erzeugen \(k\) Elemente \(T_{1}\), \(T_{2}\), \(\cdots\), \(T_{k}\) eine endliche Gruppe \(\mathfrak{G}_{\mu}\) der Ordnung \(\mu\), so ist das einzelne Element von \(\mathfrak{G}_{\mu}\) als symbolisches Produkt mit höchstens \((\mu-k)\) Faktoren darstellbar.}

Über die Kommutatorgruppe gilt nun folgender Satz: \emph{Die Kommutatorgruppe \(\mathfrak{G}_{\mu}\) ist ein Normalteiler der Gesamtgruppe \(\mathfrak{G}_{m}\), und das Komplement \(\mathfrak{G}_{m}/\mathfrak{G}_{\mu}\) ist eine Abelsche Gruppe.} Ist nämlich das Element \(S\) von \(\mathfrak{G}_{\mu}\) als Produkt von Kommutatoren in der Gestalt:
\[S=T'\cdot T''\cdots T^{(\lambda)}\]
darstellbar, so gilt, wenn \(V\) irgend ein Element von \(\mathfrak{G}_{m}\) ist:
\[V\cdot S\cdot V^{-1}=(V\cdot T'\cdot V^{-1})\cdot(V\cdot T''\cdot V^{-1})\cdots(V\cdot T^{(\lambda)}\cdot V^{-1}).\]
Die rechts stehenden Klammern stellen wieder Kommutatoren dar, so daß auch \(V\cdot S\cdot V^{-1}\) in \(\mathfrak{G}_{\mu}\) enthalten ist und also \(\mathfrak{G}_{\mu}\) Normalteiler von \(\mathfrak{G}_{m}\) ist. Sind aber \(V_{a}\cdot\mathfrak{G}_{\mu}\) und \(V_{b}\cdot\mathfrak{G}_{\mu}\) zwei Nebengruppen von \(\mathfrak{G}_{\mu}\), so gilt, da \(\mathfrak{G}_{\mu}\) Normalteiler ist:
\[\mathfrak{G}_{\mu}\cdot V_{b}=V_{b}\cdot\mathfrak{G}_{\mu}\text{ und }\mathfrak{G}_{\mu}\cdot V_{a}=V_{a}\cdot\mathfrak{G}_{\mu}.\]
Für die Zusammensetzung der „Elemente“ \(V_{a}\cdot\mathfrak{G}_{\mu}\) und \(V_{b}\cdot\mathfrak{G}_{\mu}\) von \(\mathfrak{G}_{m}/\mathfrak{G}_{\mu}\) hat man also die Gleichungen:
\[\begin{gathered}(V_{b}\cdot\mathfrak{G}_{\mu})\cdot(V_{a}\cdot\mathfrak{G}_{\mu})=(V_{b}\cdot V_{a})\cdot\mathfrak{G}_{\mu},\\ (V_{a}\cdot\mathfrak{G}_{\mu})\cdot(V_{b}\cdot\mathfrak{G}_{\mu})=(V_{a}\cdot V_{b})\cdot\mathfrak{G}_{\mu}=V_{b}\cdot V_{a}\cdot T\cdot\mathfrak{G}_{\mu}=(V_{b}\cdot V_{a})\cdot\mathfrak{G}_{\mu},\end{gathered}\]
wo \(T\) der Kommutator von \(V_{a}\), \(V_{b}\) ist, der in \(\mathfrak{G}_{\mu}\) enthalten ist und also \(T\cdot\mathfrak{G}_{\mu}=\mathfrak{G}_{\mu}\) liefert. Hiernach gilt:
\[(V_{b}\cdot\mathfrak{G}_{\mu})\cdot(V_{a}\cdot\mathfrak{G}_{\mu})=(V_{a}\cdot\mathfrak{G}_{\mu})\cdot(V_{b}\cdot\mathfrak{G}_{\mu}),\]
so daß \(\mathfrak{G}_{m}/\mathfrak{G}_{\mu}\) kommutativ ist.

Weiter gilt der Satz: \emph{Ist \(\mathfrak{G}_{\varkappa}\) irgend ein Normalteiler von \(\mathfrak{G}_{m}\), so ist das Komplement \(\mathfrak{G}_{m}/\mathfrak{G}_{\varkappa}\) stets und nur dann kommutativ, wenn die Kommutatorgruppe Teiler von \(\mathfrak{G}_{\varkappa}\) ist.} Ist nämlich die Kommutatorgruppe \(\mathfrak{G}_{\mu}\) \NFolio{FR1}{291}Teiler von \(\mathfrak{G}_{\varkappa}\), so ist nach \Go{or-f-FR1-276}{S. 276} ff. das Komplement \(\mathfrak{G}_{m}/\mathfrak{G}_{\varkappa}\) Teiler der Abelschen Gruppe \(\mathfrak{G}_{m}/\mathfrak{G}_{\mu}\), also selbst eine Abelsche Gruppe. Sind andererseits \(V_{a}\cdot\mathfrak{G}_{\varkappa}\) und \(V_{b}\cdot\mathfrak{G}_{\varkappa}\) zwei Nebengruppen von \(\mathfrak{G}_{\varkappa}\), und ist \(\mathfrak{G}_{m}/\mathfrak{G}_{\varkappa}\) kommutativ, so gilt:
\[\begin{aligned}(V_{b}\cdot V_{a})\cdot\mathfrak{G}_{\varkappa}&=(V_{b}\cdot\mathfrak{G}_{\varkappa})\cdot(V_{a}\cdot\mathfrak{G}_{\varkappa})=(V_{a}\cdot\mathfrak{G}_{\varkappa})\cdot(V_{b}\cdot\mathfrak{G}_{\varkappa})\\ &=(V_{a}\cdot V_{b})\cdot\mathfrak{G}_{\varkappa}=(V_{b}\cdot V_{a})\cdot T\cdot\mathfrak{G}_{\varkappa},\end{aligned}\]
wo \(T\) der Kommutator der beiden beliebig wählbaren Elemente \(V_{a}\), \(V_{b}\) ist. Hiernach ist \(T\cdot\mathfrak{G}_{\varkappa}=\mathfrak{G}_{\varkappa}\), so daß in der Tat jeder Kommutator und damit \(\mathfrak{G}_{\mu}\) in \(\mathfrak{G}_{\varkappa}\) enthalten ist.

Im Falle einer Abelschen Gruppe \(\mathfrak{G}_{m}\), wo \(\mathfrak{G}_{\mu}=\mathfrak{G}_{1}\) ist, sind die aufgestellten Sätze selbstverständlich. Soll eine „einfache“ Gruppe \(\mathfrak{G}_{m}\) kommutativ sein, so ist sie eine zyklische Gruppe von Primzahlordnung (vgl. \Go{or-f-FR1-287}{S. 287}). Abgesehen von diesem Falle ist bei jeder einfachen Gruppe \(\mathfrak{G}_{m}\) die Kommutatorgruppe mit der Gesamtgruppe identisch; denn es gibt keine von \(\mathfrak{G}_{m}\) und \(\mathfrak{G}_{1}\) verschiedene Normalteiler.

\Head{\SecKey{3.1-s11}\HeadMark{3.1-h806}{§ 11. Sätze von Sylow}§ 11. Sätze von Sylow.}
Es ist jetzt möglich, den am Schlusse von \Go{or-3.1-s8}{§ 8} (\Go{or-f-FR1-287}{S. 287}) für Abelsche Gruppen aufgestellten Satz allgemein zu zeigen: \emph{Ist die Ordnung \(m\) einer Gruppe \(\mathfrak{G}_{m}\) durch die Primzahlpotenz \(p^{\nu}\) teilbar, so tritt in \(\mathfrak{G}_{m}\) ein Teiler \(\mathfrak{G}_{p^{\nu}}\) der Ordnung \(p^{\nu}\) auf}\Fn{Die Sätze des vorliegenden Paragraphen werden nach \Sp{Sylow} benannt. Man vgl. dessen Abhandlung „Théorèmes sur les groupes de substitutions“, Math. Ann., Bd. 5 (1872).}. Im Falle einer Primzahl \(m=p\) ist der Satz selbstverständlich. Ist \(m=p^{2}\) das Quadrat einer Primzahl \(p\), so hat ein von 1 verschiedenes Element \(S\) entweder die Periode \(p^{2}\), und dann erzeugt \(S^{p}\) einen Teiler \(\mathfrak{G}_{p}\) oder \(S\) erzeugt selbst eine zyklische \(\mathfrak{G}_{p}\), so daß auch in diesem Falle der Satz einleuchtend ist. Er gilt also jedenfalls für die Ordnungen \(m=2\), 3, 4, 5.

Der Beweis für eine beliebige Gruppe \(\mathfrak{G}_{m}\) wird durch vollständige Induktion geführt, wobei angenommen wird, daß der Satz für alle Gruppen einer Ordnung \(<m\) bereits bewiesen ist. Ist erstlich die Ordnung \(\varkappa\) der Gruppe \(\mathfrak{G}_{\varkappa}\) der isolierten Elemente (vgl. \Go{or-f-FR1-288}{S. 288}) durch \(p\) teilbar, so enthält die \(\mathfrak{G}_{\varkappa}\), da sie kommutativ ist, einen Teiler \(\mathfrak{G}_{p}\), der aus dem Element \(S\) erzeugbar sei. Da \(S\) isoliertes Element in \(\mathfrak{G}_{m}\) ist, so ist \(\mathfrak{G}_{p}\) Normalteiler von \(\mathfrak{G}_{m}\). Das Komplement \(\mathfrak{G}_{m}/\mathfrak{G}_{p}\) hat die Ordnung \(m\cdot p^{-1}\), die sicher noch durch \(p^{\nu-1}\) teilbar ist. Der Annahme gemäß tritt also in \(\mathfrak{G}_{m}/\mathfrak{G}_{p}\) ein Teiler der Ordnung \(p^{\nu-1}\) auf, dem nach dem letzten Satze in \Go{or-3.1-s5}{§ 5} (\Go{or-f-FR1-278}{S. 278}) ein „größter“ Teiler der Ordnung \(p^{\nu}\) in \(\mathfrak{G}_{m}\) entspricht. In diesem Falle ist also der Satz bewiesen.

Ist zweitens die Ordnung \(\varkappa\) der Gruppe der isolierten Elemente teilerfremd gegen \(p\), so reihe man an die \(\varkappa\) isolierten Elemente von \(\mathfrak{G}_{m}\) die verschiedenen Klassen der übrigen Elemente (vgl. \Go{or-f-FR1-288}{S. 288}), die einzeln \(\tau\), \(\tau'\), \(\tau''\), \(\cdots\) Elemente enthalten mögen. Dann ist:
\[m=\varkappa+\tau+\tau'+\tau''+\cdots.\] \NFolio{FR1}{292}Da jetzt \(\varkappa\) teilerfremd gegen \(p\) und \(m\) durch \(p\) teilbar ist, so ist auch noch mindestens eine der Zahlen \(\tau\), etwa die erste, teilerfremd gegen \(p\). Ist \(S\) eines der \(\tau\) Elemente der in Betracht kommenden Klasse, so ist \(S\) nach \Go{or-f-FR1-288}{S. 288} isoliertes Element in einem umfassendsten Teiler \(\mathfrak{G}_{\mu}\) der Ordnung \(\mu=m\cdot\tau^{-1}\), die durch \(p^{\nu}\) teilbar ist. Da \(\mu<m\) ist, so enthält \(\mathfrak{G}_{\mu}\) der Annahme gemäß einen Teiler \(\mathfrak{G}_{p^{\nu}}\), der dann eben auch in \(\mathfrak{G}_{m}\) enthalten ist. Also ist der aufgestellte Satz auch dann richtig, wenn \(\varkappa\) durch \(p\) nicht teilbar ist.

Es sei jetzt \(p^{\nu}\) die größte in \(m\) enthaltene Potenz der Primzahl \(p\). Dann existiert in \(\mathfrak{G}_{m}\) ein Teiler \(\mathfrak{G}_{p^{\nu}}\) der Ordnung \(p^{\nu}\). Diese Gruppe \(\mathfrak{G}_{p^{\nu}}\) ist nach \Go{or-f-FR1-289}{S. 289} Normalteiler in einer Gruppe \(\mathfrak{G}_{\mu}\) von der Ordnung \(\mu=t\cdot p^{\nu}\), die ihrerseits ein Teiler des Index \(\tau=m\cdot\mu^{-1}\) von \(\mathfrak{G}_{m}\) ist. Ist ein System von Nebengruppen für \(\mathfrak{G}_{\mu}\) in:
\[\EqKey{or-eq-810-1}\mathfrak{G}_{\mu},\mathfrak{G}_{\mu}\cdot U_{1},\mathfrak{G}_{\mu}\cdot U_{2},\cdots,\mathfrak{G}_{\mu}\cdot U_{\tau-1}\tag{1}\]
gebildet, so ist \(\mathfrak{G}_{p^{\nu}}\) eine\Sic{83} der \(\tau\) eine Klasse bildenden konjugierten Teiler der Ordnung \(p^{\nu}\):
\[\begin{gathered}\mathfrak{G}_{p^{\nu}},\quad U_{1}^{-1}\cdot\mathfrak{G}_{p^{\nu}}\cdot U_{1}=\mathfrak{G}_{p^{\nu}}',\quad U_{2}^{-1}\cdot\mathfrak{G}_{p^{\nu}}\cdot U_{2}=\mathfrak{G}_{p^{\nu}}'',\cdots,\\ U_{\tau-1}^{-1}\cdot\mathfrak{G}_{p^{\nu}}\cdot U_{\tau-1}=\mathfrak{G}_{p^{\nu}}^{(\tau-1)}.\end{gathered}\tag{2}\]
Zu ihnen gehören als umfassendste Gruppen, in denen sie Normalteiler sind, bzw.:
\[\EqKey{or-eq-810-3}\begin{gathered}\mathfrak{G}_{\mu},\quad U_{1}^{-1}\cdot\mathfrak{G}_{\mu}\cdot U_{1}=\mathfrak{G}_{\mu}',\quad U_{2}^{-1}\cdot\mathfrak{G}_{\mu}\cdot U_{2}=\mathfrak{G}_{\mu}'',\cdots,\\ U_{\tau-1}^{-1}\cdot\mathfrak{G}_{\mu}\cdot U_{\tau-1}=\mathfrak{G}_{\mu}^{(\tau-1)}.\end{gathered}\tag{3}\]

Es sei \(S\) ein Element von \(\mathfrak{G}_{\mu}\), das noch nicht in \(\mathfrak{G}_{p^{\nu}}\) enthalten ist, und \(S^{\lambda}\) die niederste Potenz von \(S\), die in \(\mathfrak{G}_{p^{\nu}}\) auftritt. Dann sind die durch die symbolischen Produkte \(\mathfrak{G}_{p^{\nu}}\), \(S\cdot\mathfrak{G}_{p^{\nu}}\), \(S^{2}\cdot\mathfrak{G}_{p^{\nu}}\), \(\cdots\), \(S^{\lambda-1}\cdot\mathfrak{G}_{p^{\nu}}\) zu bezeichnenden Systeme zu je \(p^{\nu}\) Elementen in \(\mathfrak{G}_{\mu}\) enthalten, und keine zwei haben ein Element gemeinsam. Zusammengenommen aber bilden diese \(\lambda\) Systeme eine Gruppe:
\[\EqKey{or-eq-811-4}\mathfrak{G}_{\lambda\cdot p^{\nu}}=\mathfrak{G}_{p^{\nu}}+S\cdot\mathfrak{G}_{p^{\nu}}+S^{2}\cdot\mathfrak{G}_{p^{\nu}}+\cdots+S^{\lambda-1}\cdot\mathfrak{G}_{p^{\nu}},\tag{4}\]
da \(S\) und also alle Potenzen von \(S\) mit \(\mathfrak{G}_{p^{\nu}}\) vertauschbar sind und \(S^{\lambda}\) in \(\mathfrak{G}_{p^{\nu}}\), \(S^{\lambda+1}\) in \(S\cdot\mathfrak{G}_{p^{\nu}}\), \(S^{\lambda+2}\) in \(S^{2}\cdot\mathfrak{G}_{p^{\nu}}\) usw. enthalten ist. Die niederste Potenz von \(S\), die gleich 1 und also in \(\mathfrak{G}_{p^{\nu}}\) enthalten ist, hat als Exponenten ein Vielfaches von \(\lambda\), so daß \(\lambda\) ein Teiler der Periode von \(S\) ist. Da die Ordnung \(\lambda\cdot p^{\nu}\) der Gruppe \Go{or-eq-811-4}{(4)} in der Gesamtordnung \(m\) aufgeht und \(p^{\nu}\) die höchste in \(m\) aufgehende Potenz von \(p\) ist, so ist \(\lambda\) teilerfremd gegen \(p\). \emph{Ein Element \(S\) von \(\mathfrak{G}_{\mu}\), das nicht bereits in \(\mathfrak{G}_{p^{\nu}}\) enthalten ist, kann demnach nicht eine Potenz von \(p\) zur Periode haben.} Dieser Satz gilt auch für je zwei einander entsprechende Gruppen \(\mathfrak{G}_{\mu}'\) und \(\mathfrak{G}_{p^{\nu}}'\), \(\mathfrak{G}_{\mu}''\) und \(\mathfrak{G}_{p^{\nu}}''\) usw. Da nun je zwei Gruppen \(\mathfrak{G}_{p^{\nu}}^{(a)}\) und \(\mathfrak{G}_{p^{\nu}}^{(b)}\) verschieden sind, also in der ersten ein der zweiten fremdes Element nachweisbar ist, dessen Periode eine Potenz von \(p\) ist, so ist dies Element zwar in \(\mathfrak{G}_{\mu}^{(a)}\), aber nicht in \(\mathfrak{G}_{\mu}^{(b)}\) enthalten. \emph{Auch von den \(\tau\) konjugierten Gruppen} \Go{or-eq-810-3}{(3)} \emph{sind keine} \NFolio{FR1}{293}\emph{zwei einander gleich, und \(\mathfrak{G}_{p^{\nu}}^{(a)}\) ist zwar Teiler von \(\mathfrak{G}_{\mu}^{(a)}\), aber nicht Teiler einer anderen Gruppe} \Go{or-eq-810-3}{(3)}. Hieraus können wir noch die folgende Tatsache entnehmen: \emph{Die Durchschnitte:}
\[\mathfrak{D}_{1}=\mathfrak{D}(\mathfrak{G}_{p^{\nu}},\mathfrak{G}_{\mu}'),\quad \mathfrak{D}_{2}=\mathfrak{D}(\mathfrak{G}_{p^{\nu}},\mathfrak{G}_{\mu}''),\cdots,\quad \mathfrak{D}_{\tau-1}=\mathfrak{D}(\mathfrak{G}_{p^{\nu}},\mathfrak{G}_{\mu}^{(\tau-1)})\tag{5}\]
\emph{sind lauter echte Teiler von \(\mathfrak{G}_{p^{\nu}}\), deren Indizes \(s_{1}\), \(s_{2}\), \(\cdots\), \(s_{\tau-1}\) also alle \(>1\) und Potenzen von \(p\) sind.}

Die Elemente von \(\mathfrak{G}_{p^{\nu}}\) mögen \(T_{0}=1\), \(T_{1}\), \(T_{2}\), \(\cdots\) genannt werden. \(\mathfrak{G}_{\mu}\cdot U_{a}\) sei irgend eine der Nebengruppen \Go{or-eq-810-1}{(1)}, wobei \(\mathfrak{G}_{\mu}\cdot U_{0}\) für \(\mathfrak{G}_{\mu}\) geschrieben ist. Wir bilden dann die \(p^{\nu}\) Nebengruppen:
\[\EqKey{or-eq-812-6}\mathfrak{G}_{\mu}\cdot U_{a},\quad \mathfrak{G}_{\mu}\cdot U_{a}\cdot T_{1},\quad \mathfrak{G}_{\mu}\cdot U_{a}\cdot T_{2},\cdots\tag{6}\]
und fragen, welche Nebengruppen \Go{or-eq-810-1}{(1)} in diesem Systeme enthalten sind. Für \(a=0\) sind alle Nebengruppen \Go{or-eq-812-6}{(6)} gleich und gleich \(\mathfrak{G}_{\mu}\), da alle \(T\) in \(\mathfrak{G}_{\mu}\) enthalten sind. Für \(a>0\) ist keine Nebengruppe \Go{or-eq-812-6}{(6)} gleich \(\mathfrak{G}_{\mu}\); denn aus \(\mathfrak{G}_{\mu}\cdot U_{a}\cdot T_{b}=\mathfrak{G}_{\mu}\) würde:
\[\mathfrak{G}_{\mu}\cdot U_{a}=\mathfrak{G}_{\mu}\cdot T_{b}^{-1}=\mathfrak{G}_{\mu}\]
folgen, während doch \(\mathfrak{G}_{\mu}\cdot U_{a}\) nicht gleich \(\mathfrak{G}_{\mu}\) ist. Weiter ist die Gleichung:
\[\mathfrak{G}_{\mu}\cdot U_{a}\cdot T_{b}=\mathfrak{G}_{\mu}\cdot U_{a}\cdot T_{c}\]
stets und nur dann richtig, wenn:
\[U_{a}^{-1}\cdot\mathfrak{G}_{\mu}\cdot U_{a}=(U_{a}^{-1}\cdot\mathfrak{G}_{\mu}\cdot U_{a})\cdot(T_{c}\cdot T_{b}^{-1})\]
zutrifft, d. h. wenn das Element \(T_{c}\cdot T_{b}^{-1}\) von \(\mathfrak{G}_{p^{\nu}}\) auch in \(\mathfrak{G}_{\mu}^{(a)}\) und damit im Durchschnitt \(\mathfrak{D}_{a}\) enthalten ist, oder (was auf dasselbe hinauskommt) wenn \(T_{b}\) und \(T_{c}\) der gleichen unter den \(s_{a}\) Nebengruppen von \(\mathfrak{D}_{a}\) als Teiler von \(\mathfrak{G}_{p^{\nu}}\) angehören. \emph{Für \(a>0\) sind die \(p^{\nu}\) Nebengruppen} \Go{or-eq-812-6}{(6)} \emph{zu je \(p^{\nu}\cdot s_{a}^{-1}\) einander gleich und liefern \(s_{a}\) untereinander und von \(\mathfrak{G}_{\mu}\) verschiedene Nebengruppen} \Go{or-eq-810-1}{(1)}.

Ist das System \Go{or-eq-810-1}{(1)} hiermit noch nicht erschöpft, so sei \(\mathfrak{G}_{\mu}\cdot U_{b}\) eine neue Nebengruppe \Go{or-eq-810-1}{(1)}. Dann sind notwendig alle Nebengruppen:
\[\EqKey{or-eq-813-7}\mathfrak{G}_{\mu}\cdot U_{b},\quad \mathfrak{G}_{\mu}\cdot U_{b}\cdot T_{1},\quad \mathfrak{G}_{\mu}\cdot U_{b}\cdot T_{2},\cdots\tag{7}\]
neu. Aus einer Gleichung:
\[\mathfrak{G}_{\mu}\cdot U_{b}\cdot T_{c}=\mathfrak{G}_{\mu}\cdot U_{a}\cdot T_{d}\]
würde nämlich sofort:
\[\mathfrak{G}_{\mu}\cdot U_{b}=\mathfrak{G}_{\mu}\cdot U_{a}\cdot(T_{d}\cdot T_{c}^{-1})=\mathfrak{G}_{\mu}\cdot U_{a}\cdot T_{e}\]
folgen, während doch \(\mathfrak{G}_{\mu}\cdot U_{b}\) nicht im System \Go{or-eq-812-6}{(6)} vorkommt. Daß aber keine Nebengruppe \Go{or-eq-813-7}{(7)} gleich \(\mathfrak{G}_{\mu}\) ist, folgt wie oben beim System \Go{or-eq-812-6}{(6)}. Genau so wie vorhin ziehen wir nun die Folgerung: \emph{Die Nebengruppen} \Go{or-eq-813-7}{(7)} \emph{sind zu je \(p^{\nu}\cdot s_{b}^{-1}\) einander gleich und stellen \(s_{b}\) neue Nebengruppen} \Go{or-eq-810-1}{(1)} \emph{dar.} Die Betrachtung ist in gleicher Weise fortsetzbar, bis alle Nebengruppen \Go{or-eq-810-1}{(1)} erschöpft sind. Ihre Anzahl \(\tau\) stellt sich also in der Gestalt dar:
\[\tau=1+s_{a}+s_{b}+s_{c}+\cdots,\tag{8}\] \NFolio{FR1}{294}wo die \(s\) lauter durch \(p\) teilbare Zahlen sind. Hieraus folgt der Satz: \emph{Ist \(p^{\nu}\) die höchste in der Ordnung \(m\) der Gruppe \(\mathfrak{G}_{m}\) aufgehende Potenz der Primzahl \(p\), so gibt es in dieser Gruppe \(\tau\) konjugierte Teiler \(\mathfrak{G}_{p^{\nu}}\) der Ordnung \(p^{\nu}\), wo die ganze Zahl \(\tau\) die Gestalt \(\tau=kp+1\) hat, also die Kongruenz \(\tau\equiv 1 \pmod{p}\) gilt.}

Nun sei endlich \(\mathfrak{G}_{p^{\lambda}}\) irgend ein Teiler von \(\mathfrak{G}_{m}\), dessen Ordnung eine Potenz \(p^{\lambda}\) von \(p\) ist, natürlich mit \(\lambda\leqq\nu\). Die Elemente von \(\mathfrak{G}_{p^{\lambda}}\) seien \(V_{0}=1\), \(V_{1}\), \(V_{2}\), \(\cdots\). Die Durchschnitte von \(\mathfrak{G}_{\lambda}\Sic{84}\) mit den \(\tau\) konjugierten Gruppen \Go{or-eq-810-3}{(3)} bezeichnen wir durch:
\[\begin{gathered}\mathfrak{D}_{0}'=\mathfrak{D}(\mathfrak{G}_{p^{\lambda}},\mathfrak{G}_{\mu}),\quad \mathfrak{D}_{1}'=\mathfrak{D}(\mathfrak{G}_{p^{\lambda}},\mathfrak{G}_{\mu}'),\quad \cdots,\\ \mathfrak{D}_{\tau-1}'=\mathfrak{D}(\mathfrak{G}_{p^{\lambda}},\mathfrak{G}_{\mu}^{(\tau-1)}).\end{gathered}\tag{9}\]
Diese Durchschnitte sind Teiler von \(\mathfrak{G}_{p^{\lambda}}\), deren Indizes wir durch \(s_{0}'\), \(s_{1}'\), \(s_{2}'\), \(\cdots\), \(s_{\tau-1}'\) bezeichnen. Auch diese Zahlen sind wieder Potenzen von \(p\). Aber es ist jetzt die Potenz \(p^{0}=1\) nicht ausgeschlossen. In der Tat ist \(s_{a}'\) stets und auch nur dann gleich 1, wenn \(\mathfrak{D}_{a}'=\mathfrak{G}_{p^{\lambda}}\) ist, d. h. wenn \(\mathfrak{G}_{p^{\lambda}}\) Teiler von \(\mathfrak{G}_{\mu}^{(a)}\) ist.

Genau wie oben bilden wir nun die \(p^{\lambda}\) Nebengruppen:
\[\EqKey{or-eq-815-10}\mathfrak{G}_{\mu}\cdot U_{a},\quad \mathfrak{G}_{\mu}\cdot U_{a}\cdot V_{1},\quad \mathfrak{G}_{\mu}\cdot U_{a}\cdot V_{2},\cdots\tag{10}\]
und können die Schlußweise von vorhin wiederholen, wobei sich auch der Index \(a=0\) gleichmäßig den übrigen einordnet. Es ergibt sich, daß die \(p^{\lambda}\) Nebengruppen \Go{or-eq-815-10}{(10)} zu je \(p^{\lambda}\cdot s_{a}'^{-1}\) gleich sind und \(s_{a}'\) verschiedene Nebengruppen \Go{or-eq-810-1}{(1)} erschöpfen. Ist dann \(\mathfrak{G}_{\mu}\cdot U_{b}\) noch eine neue Nebengruppe \Go{or-eq-810-1}{(1)}, so sind alle Nebengruppen:
\[\mathfrak{G}_{\mu}\cdot U_{b},\quad \mathfrak{G}_{\mu}\cdot U_{b}\cdot V_{1},\quad \mathfrak{G}_{\mu}\cdot U_{b}\cdot V_{2},\cdots\]
neu. Sie ergeben im ganzen \(s_{b}'\) weitere Nebengruppen \Go{or-eq-810-1}{(1)}. Man setzt die Betrachtung wieder fort, bis man alle Nebengruppen \Go{or-eq-810-1}{(1)} erschöpft hat. Ihre Anzahl \(\tau\) stellt sich dabei in Gestalt der Summe dar:
\[\tau=s_{a}'+s_{b}'+s_{c}'+\cdots.\]

Wäre keiner der rechts auftretenden Summanden \(s'\) gleich 1, so wäre \(\tau\) entgegen dem zuletzt gefundenen Satze gleich einem Vielfachen von \(p\). Also ist mindestens ein Summand, etwa \(s_{a}'\), gleich 1. Dann aber ist \(\mathfrak{G}_{p^{\lambda}}\) in \(\mathfrak{G}_{\mu}^{(a)}\) als Teiler enthalten. Die Elemente von \(\mathfrak{G}_{p^{\lambda}}\), abgesehen vom Elemente 1, haben Potenzen von \(p\) zu Perioden. Soweit solche Elemente in \(\mathfrak{G}_{\mu}^{(a)}\) vorkommen, sind sie auch schon in \(\mathfrak{G}_{p^{\nu}}^{(a)}\) enthalten. Also ist \(\mathfrak{G}_{p^{\lambda}}\) Teiler von \(\mathfrak{G}_{p^{\nu}}^{(a)}\) und damit gleich \(\mathfrak{G}_{p^{\nu}}^{(a)}\), falls \(\lambda=\nu\) ist. Es besteht demnach der Satz: \emph{Ist \(p^{\nu}\) die höchste in der Ordnung \(m\) der Gruppe \(\mathfrak{G}_{m}\) aufgehende Potenz der Primzahl \(p\), so gibt es in \(\mathfrak{G}_{m}\) nur ein einziges System von \(\tau\) konjugierten Teilern \(\mathfrak{G}_{p^{\nu}}\) der Ordnung \(p^{\nu}\) in \(\mathfrak{G}_{m}\), wo \(\tau\equiv 1 \pmod{p}\) gilt. Jeder weitere in \(\mathfrak{G}_{m}\) auftretende Teiler \(\mathfrak{G}_{p^{\lambda}}\) hat \(\lambda<\nu\) und ist in mindestens einer der Gruppen \(\mathfrak{G}_{p^{\nu}}\) als Teiler enthalten.}

\NFolio{FR1}{295}\Head{\SecKey{3.1-s12}\HeadMark{3.1-h817}{§ 12. Sätze von Frobenius}§ 12. Sätze von Frobenius.}
Wertvolle Beiträge zur Theorie der endlichen Gruppen verdankt man \Sp{Frobenius}\Fn{Man vgl. dessen Abhandlungen „Über auflösbare Gruppen I und II“ und „Über endliche Gruppen“ in den Sitz.-Ber. d. Berliner Akademie von 1893 u. 1895.}. Eine seiner Untersuchungen bezieht sich auf Gruppen \(\mathfrak{G}_{m}\) von quadratfreier Ordnung \(m\), in denen Frobenius durchweg „metazyklische“ Gruppen erkannte. Es gelte also jetzt die Voraussetzung, daß \(m\) durch kein Quadrat einer Primzahl teilbar sei. Dann besteht der merkwürdige Satz: \emph{Ist \(m=k\cdot l\) irgend eine Zerlegung von \(m\) in das Produkt zweier positiver ganzer Zahlen \(k\), \(l\), und ist jeder Primteiler von \(l\) größer als die Primteiler von \(k\), so gibt es in \(\mathfrak{G}_{m}\) genau \(l\) und nicht mehr Elemente, deren Perioden in \(l\) aufgehen.}

Der Beweis dieses Satzes kann durch vollständige Induktion geführt werden. Die Anzahl der Primteiler von \(k\) sei \(\nu\). Der Satz ist einleuchtend, wenn \(\nu=0\) ist, d. h. wenn \(k=1\), \(l=m\) gilt; denn \(\mathfrak{G}_{m}\) setzt sich aus \(m\) Elementen zusammen, deren Perioden in der Gruppenordnung \(m\) aufgehen. Wir nehmen den Satz als bereits bewiesen an für alle quadratfreien Ordnungen \(m'\) und alle Zerlegungen \(m'=k'\cdot l'\) bezeichneter Art, bei denen \(k'\) weniger als \(\nu\) Primfaktoren hat. Dann gründet sich der Schluß der vollständigen Induktion auf folgende Betrachtung.

Es sei \(p\) der größte Primteiler von \(k\) und \(\mathfrak{G}_{p}\) ein nach \Go{or-f-FR1-291}{S. 291} in \(\mathfrak{G}_{m}\) auftretender Teiler der Ordnung \(p\), der als Normalteiler in der umfassendsten Gruppe \(\mathfrak{G}_{\mu}\) der Ordnung \(\mu=t\cdot p\) enthalten sei. Der Index von \(\mathfrak{G}_{\mu}\) als Teiler von \(\mathfrak{G}_{m}\) heiße wie in \Go{or-3.1-s11}{§ 11} wieder \(\tau\). Die ganze Zahl \(t\) ist Teiler von \(m=k\cdot l\) und werde in das Produkt \(t=t_{1}\cdot t_{2}\) zerlegt, wo \(t_{1}\) der in \(k\) und \(t_{2}\) der in \(l\) aufgehende Faktor von \(t\) ist. Dann sind wieder alle Primteiler von \(t_{2}\) größer als die Primteiler von \(t_{1}\). Es gilt aber die Gleichung:
\[\EqKey{or-eq-820-1}m=k\cdot l=\tau t_{1}\cdot pt_{2}.\tag{1}\]

Da \(k\cdot p^{-1}\) nur noch \((\nu-1)\) Primteiler hat, so sind der Annahme gemäß in \(\mathfrak{G}_{m}\) genau \(pl\) Elemente enthalten, deren Perioden in \(pl\) aufgehen; das System dieser \(pl\) Elemente werde durch das Symbol \([pl]\) bezeichnet. Da \(\mu=t_{1}\cdot pt_{2}\) ist, und da \(t_{1}\) als Teiler von \(k\cdot p^{-1}\) weniger als \(\nu\) Primteiler hat, die alle kleiner sind als die Primteiler von \(pt_{2}\), so gibt es in \(\mathfrak{G}_{\mu}\) der Annahme gemäß genau \(pt_{2}\) Elemente, deren Perioden in \(pt_{2}\) aufgehen. Das System dieser \(pt_{2}\) Elemente von \(\mathfrak{G}_{\mu}\) werde durch \([pt_{2}]\) bezeichnet.

\(\mathfrak{G}_{p}\) ist als Gruppe von Primzahlordnung zyklisch. Ein von 1 verschiedenes Element von \(\mathfrak{G}_{p}\) heiße \(T\), und \(U\) sei irgend ein Element von \([pt_{2}]\), das also in \(\mathfrak{G}_{\mu}\) enthalten ist. Da \(\mathfrak{G}_{p}\) Normalteiler von \(\mathfrak{G}_{\mu}\) ist, so wird \(T\) durch \(U^{-1}\) wieder in ein von 1 verschiedenes Element von \(\mathfrak{G}_{p}\), mithin in eine der Potenzen \(T\), \(T^{2}\), \(\cdots\), \(T^{p-1}\) transformiert:
\[\EqKey{or-eq-822-2}U^{-1}\cdot T\cdot U=T^{s}.\tag{2}\]
Die \(s^{\text{te}}\) Potenz des Elementes \Go{or-eq-822-2}{(2)} liefert:
\[U^{-1}\cdot T^{s}\cdot U=T^{s^{2}},\quad U^{-2}\cdot T\cdot U^{2}=T^{s^{2}},\] \NFolio{FR1}{296}und man findet weiter leicht auf induktivem Wege:
\[\EqKey{or-eq-822-3}U^{-h}\cdot T\cdot U^{h}=T^{s^{h}}\tag{3}\]
für jeden positiven ganzzahligen Exponenten \(h\).

Fortan sei \(h\) die Periode von \(U\). Dann folgt aus \Go{or-eq-822-3}{(3)}:
\[\EqKey{or-eq-823-4}T^{s^{h}}=T\text{ und also }s^{h}\equiv 1 \pmod{p}.\tag{4}\]
Die Zahl \(h\) geht in \(pt_{2}\) und damit in \(pl\) auf, hat also lauter Primteiler, die \(\geqq p\) sind und ist demnach teilerfremd gegen \((p-1)\). Nach einem bekannten Satze der Zahlentheorie\Fn{Man vgl. hierüber sowie über den gleich zu nennenden Fermatschen Satz „Dirichlet-Dedekind“, S. 45 und 39.} kann man demgemäß eine ganze Zahl \(\eta\) angeben, die die Kongruenz:
\[h\eta\equiv 1 \pmod{(p-1)}\]
und also die Gleichung \(h\eta=a(p-1)+1\) mit ganzzahligem \(a\) befriedigt. Da nun nach dem Fermatschen Lehrsatze \(s^{p-1}\equiv 1 \pmod{p}\) gilt, so ist:
\[s^{h\eta}=s^{a(p-1)+1}=s\cdot(s^{p-1})^{a}\equiv s \pmod{p},\]
während aus der Kongruenz \Go{or-eq-823-4}{(4)} sich \(s^{h\eta}\equiv 1 \pmod{p}\) ergibt. Somit ist \(s=1\), und die Gleichung \Go{or-eq-822-2}{(2)} liefert:
\[\EqKey{or-eq-823-5}T\cdot U=U\cdot T.\tag{5}\]
Das Element \(U\) ist demnach nicht nur mit \(\mathfrak{G}_{p}\), sondern auch mit jedem einzelnen Elemente von \(\mathfrak{G}_{p}\) vertauschbar.

Aus \Go{or-eq-823-5}{(5)} folgt für jeden Exponenten \(e\) die Gleichung \((U\cdot T)^{e}=U^{e}\cdot T^{e}\). Nehmen wir für \(e\) die Periode \(h\) von \(U\), so gilt:
\[\EqKey{or-eq-824-6}(U\cdot T)^{h}=T^{h},\quad (U\cdot T)^{hp}=1,\tag{6}\]
da \(T^{p}=1\) ist. Die Zahl \(h\) geht in \(pt_{2}\) auf, da \(U\) im System \([pt_{2}]\) enthalten ist. Ist \(h\) teilbar durch \(p\), so ist zufolge der ersten Gleichung \Go{or-eq-824-6}{(6)}, deren rechte Seite dann gleich 1 ist, die Periode von \(U\cdot T\) ein Teiler von \(h\) und also von \(pt_{2}\). Als Element von \(\mathfrak{G}_{\mu}\) gehört demnach \(U\cdot T\) insbesondere dem System \([pt_{2}]\) an. Ist \(h\) teilerfremd gegen \(p\), so geht \(h\) in \(t_{2}\) und also \(hp\) in \(pt_{2}\) auf. Die Periode von \(U\cdot T\) ist aber zufolge der zweiten Gleichung \Go{or-eq-824-6}{(6)} ein Teiler von \(hp\) und also von \(pt_{2}\), so daß \(U\cdot T\) wieder dem Systeme \([pt_{2}]\) angehört. Da \(T\) irgend ein von 1 verschiedenes Element von \(\mathfrak{G}_{p}\) ist, so ist der folgende Satz gewonnen: \emph{Mit dem einzelnen Elemente \(U\) gehört dem Systeme \([pt_{2}]\) sogleich die ganze Nebengruppe \(U\cdot\mathfrak{G}_{p}\) an.}

Die \(p\) Elemente:
\[\EqKey{or-eq-825-7}U\cdot T^{\lambda},\quad \lambda=0,1,2,\cdots,p-1\tag{7}\]
sollen nun daraufhin geprüft werden, ob ihre Perioden durch \(p\) teilbar sind oder nicht. Da \(U\) auch mit \(T^{\lambda}\) vertauschbar ist, so gilt für die Periode \(h\) von \(U\):
\[(U\cdot T^{\lambda})^{h}=U^{h}\cdot T^{h\lambda}=T^{h\lambda}.\] \NFolio{FR1}{297}Wenn \(p\) nicht in \(h\) aufgeht, so steht rechts nur für \(\lambda=0\) das Einheitselement. Für die übrigen \((p-1)\) Werte \(\lambda\) gilt also:
\[(U\cdot T^{\lambda})^{h}\neq 1,\text{ aber }(U\cdot T^{\lambda})^{hp}=(U^{h})^{p}\cdot(T^{p})^{h\lambda}=1,\]
so daß die Periode von \(U\cdot T^{\lambda}\) zwar nicht in \(h\), aber in \(hp\) aufgeht, also \(p\) zum Teiler hat. Ist zweitens \(h\) durch \(p\) teilbar, also von der Gestalt \(h=g\cdot p\), so ist die ganze Zahl \(g\) nicht durch \(p\) teilbar, da \(h\) quadratfrei ist. Also ist \(U^{g}\) ein Element der Periode \(p\) von \(\mathfrak{G}_{\mu}\) und muß demnach, da \(p\), aber nicht \(p^{2}\) in \(m\) aufgeht, nach einem Satze von \Go{or-f-FR1-292}{S. 292} schon in \(\mathfrak{G}_{p}\) enthalten sein, also eine Potenz von \(T\) darstellen:
\[U^{g}=T^{n}.\]
Hieraus folgt:
\[\EqKey{or-eq-825-8}(U\cdot T^{\lambda})^{g}=U^{g}\cdot T^{\lambda g}=T^{g\lambda+n}.\tag{8}\]
Durchläuft nun \(\lambda\) die Zahlen 0, 1, 2, \(\cdots\), \(p-1\), so durchläuft, da \(g\) nicht durch \(p\) teilbar ist, auch \((g\lambda+n)\) ein System von \(p\) modulo \(p\) inkongruenten Zahlen. Nur für ein \(\lambda\) liegt hiernach in \Go{or-eq-825-8}{(8)} rechts das Einheitselement vor, nicht aber für die \((p-1)\) übrigen Werte \(\lambda\). Für jenes eine \(\lambda\) ist die Periode von \(U\cdot T^{\lambda}\) als Teiler von \(g\) ihrerseits nicht durch \(p\) teilbar. Für die \((p-1)\) übrigen \(\lambda\) aber geht die Periode von \(U\cdot T^{\lambda}\) zwar nicht in \(g\), aber wegen:
\[(U\cdot T^{\lambda})^{gp}=U^{h}\cdot(T^{p})^{g\lambda}=1\]
in \(g\cdot p\) auf, enthält also ihrerseits \(p\) als Primteiler. Damit steht die folgende Tatsache fest: \emph{Von den \(p\) Elementen} \Go{or-eq-825-7}{(7)} \emph{der Nebengruppe \(U\cdot\mathfrak{G}_{p}\) haben in jedem Falle \((p-1)\) Elemente eine durch \(p\) teilbare Periode, während die Periode eines Elementes den Teiler \(p\) nicht besitzt.}

Wir nennen jetzt das bisher mit \(U\) bezeichnete Element genauer \(U_{1}\) und verstehen, \(t_{2}>1\) vorausgesetzt, unter \(U_{2}\) ein noch nicht in \(U_{1}\cdot\mathfrak{G}_{p}\) auftretendes Element des Systems \([pt_{2}]\). Dann haben die beiden Nebengruppen \(U_{1}\cdot\mathfrak{G}_{p}\) und \(U_{2}\cdot\mathfrak{G}_{p}\) überhaupt kein Element gemeinsam. In gleicher Weise kann man fortfahren und das ganze System \([pt_{2}]\) aus \(t_{2}\) Nebengruppen \(U_{1}\cdot\mathfrak{G}_{p}\), \(U_{2}\cdot\mathfrak{G}_{p}\), \(\cdots\), \(U_{t_{2}}\cdot\mathfrak{G}_{p}\) aufbauen, von denen keine zwei ein Element gemeinsam haben. Für jede dieser Nebengruppen gilt die soeben für \(U\cdot\mathfrak{G}_{p}\) ausgeführte Betrachtung. Man gelangt damit zu folgendem Satze: \emph{Das System \([pt_{2}]\) besteht aus \((p-1)t_{2}\) Elementen mit durch \(p\) teilbaren Perioden und \(t_{2}\) Elementen, deren Perioden den Primteiler \(p\) nicht enthalten.}

Es sollen nun die Sylowschen Sätze von \Go{or-f-FR1-292}{S. 292} ff. herangezogen werden. Da \(m\) durch \(p\), aber nicht durch \(p^{2}\) teilbar ist, so gibt es in \(\mathfrak{G}_{m}\) im ganzen \(\tau\) verschiedene Teiler \(\mathfrak{G}_{p}\), \(\mathfrak{G}_{p}'\), \(\cdots\), \(\mathfrak{G}_{p}^{(\tau-1)}\), die einander konjugiert sind, und die als Gruppen der Primzahlordnung \(p\) alle zyklisch sind. Keine zwei dieser Gruppen können außer 1 ein Element gemein haben, da sie sonst überhaupt gleich wären. Zu den \(\mathfrak{G}_{p}\), \(\mathfrak{G}_{p}'\), \(\cdots\), \(\mathfrak{G}_{p}^{(\tau-1)}\) gehören \(\tau\) Gruppen \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\mu}'\), \(\cdots\), \(\mathfrak{G}_{\mu}^{(\tau-1)}\), die als umfassendste Gruppen die \(\mathfrak{G}_{p}\), \(\mathfrak{G}_{p}'\), \(\cdots\), \(\mathfrak{G}_{p}^{(\tau-1)}\) bzw. zu Normalteilern haben, und die gleichfalls konjugiert und voneinander verschieden sind. Die einzelne \(\mathfrak{G}_{\mu}^{(i)}\) enthält außer den Elementen der \(\mathfrak{G}_{p}^{(i)}\) kein Element der Periode \(p\).

\NFolio{FR1}{298}Ist \(S\) irgend ein Element von \(\mathfrak{G}_{m}\), dessen Periode durch \(p\) teilbar und also von der Gestalt \(\varkappa p\) ist, so ist \(\varkappa\) nicht durch \(p\) teilbar, da \(m\) nicht durch \(p^{2}\) teilbar ist. \(S^{\varkappa}\) ist ein von 1 verschiedenes Element der Periode \(p\) und gehört demnach einer und nur einer Gruppe \(\mathfrak{G}_{p}^{(i)}\) an. Wir schreiben \(S^{\varkappa}=T\) und folgern hieraus \(S\cdot T\cdot S^{-1}=T\), so daß \(S\) das Element \(T\) in sich transformiert und also in \(\mathfrak{G}_{\mu}^{(i)}\) auftritt. Dagegen kann \(S\) in keiner der übrigen \((\tau-1)\) Gruppen \(\mathfrak{G}_{\mu}\) auftreten, weil sonst \(S^{\varkappa}\) gleichfalls in dieser \(\mathfrak{G}_{\mu}\) und als Element der Periode \(p\) in der zugehörigen \(\mathfrak{G}_{p}\) enthalten wäre, während doch zwei verschiedene \(\mathfrak{G}_{p}\) außer 1 kein Element gemeinsam haben. Hiernach ist folgende Tatsache erkannt: \emph{Ein Element von \(\mathfrak{G}_{m}\), dessen Periode durch \(p\) teilbar ist, kommt in einer, aber auch nur in einer unter den \(\tau\) Gruppen \(\mathfrak{G}_{\mu}\) vor.}

Unter \([pl]\) verstanden wir das System aller \(pl\) Elemente von \(\mathfrak{G}_{m}\), deren Perioden in \(pl\) aufgehen. Ein Element von \([pl]\), dessen Periode durch \(p\) teilbar ist, gehört einer der \(\tau\) Gruppen \(\mathfrak{G}_{\mu}\) an. Die Periode des Elementes geht in \(\mu=tp=t_{1}\cdot pt_{2}\) auf und ist als Divisor von \(pl\) teilerfremd gegen \(k\cdot p^{-1}\), also auch gegen \(t_{1}\). Diese Periode geht also in \(pt_{2}\) auf, so daß das fragliche Element in\Sic{85} dem zur \(\mathfrak{G}_{\mu}\) gehörenden Systeme \([pt_{2}]\) angehört. Das Element gehört also zu den \((p-1)t_{2}\) Elementen der \(\mathfrak{G}_{\mu}\), deren Perioden durch \(p\) teilbar sind. Umgekehrt sind alle diese \((p-1)t_{2}\) Elemente, als \([pt_{2}]\) angehörend, auch in \([pl]\) enthalten. Jede der \(\tau\) Gruppen \(\mathfrak{G}_{\mu}\) liefert \((p-1)t_{2}\) solche Elemente, und nach dem letzten Satze wird keines dieser Elemente von zwei verschiedenen \(\mathfrak{G}_{\mu}\) geliefert. Man gelangt so zu dem Satze: \emph{Im Systeme \([pl]\) sind im ganzen \(\tau t_{2}(p-1)\) Elemente mit durch \(p\) teilbaren Perioden enthalten.}

Nicht alle Elemente von \([pl]\) haben durch \(p\) teilbare Perioden, wie z. B. das Einheitselement der Periode 1 erweist; es gilt also:
\[\tau t_{2}(p-1)<pl,\]
woraus wir:
\[\EqKey{or-eq-830-9}\frac{\tau t_{2}}{l}<\frac{p}{p-1}\leqq 2\tag{9}\]
folgern. Aus \Go{or-eq-820-1}{(1)} folgt aber \(kl=pt_{1}\cdot\tau t_{2}\), und da \(l\) teilerfremd gegen \(pt_{1}\) ist, so geht \(l\) in \(\tau t_{2}\) auf. Es steht also in \Go{or-eq-830-9}{(9)} links eine positive ganze Zahl, und da diese nach \Go{or-eq-830-9}{(9)} kleiner als 2 ist, so ist sie gleich 1. Man hat demnach \(\tau t_{2}=l\) und kann den letzten Satz auch in die Gestalt kleiden: \emph{Im Systeme \([pl]\) sind im ganzen \(l(p-1)\) Elemente mit durch \(p\) teilbaren Perioden enthalten.}

Da \(l\) nicht durch \(p\) teilbar ist, so hat keines dieser \(l(p-1)\) Elemente eine in \(l\) aufgehende Periode. Alle übrigen:
\[pl-(p-1)l=l\]
Elemente von \([pl]\) haben aber Perioden, die in \(pl\) und (als durch \(p\) nicht teilbar) auch in \(l\) aufgehen. Man erhält so auch jedes Element von \(\mathfrak{G}_{m}\) mit einer in \(l\) aufgehenden Periode; denn jedes solche Element ist in \([pl]\) enthalten und hat eine durch \(p\) nicht teilbare Periode. Wir sind so endlich \NFolio{FR1}{299}zu dem Satze gelangt, \emph{daß es in \(\mathfrak{G}_{m}\) genau \(l\) Elemente mit in \(l\) aufgehenden Perioden gibt.} Damit ist der Schluß der vollständigen Induktion bündig geworden und der am Anfang des Paragraphen aufgestellte Satz als richtig erkannt.

\Head{\SecKey{3.1-s13}\HeadMark{3.1-h832}{§ 13. Folgerungen aus den Sätzen von Sylow und Frobenius}§ 13. Folgerungen aus den Sätzen von Sylow und Frobenius.}
Nach dem ersten in \Go{or-3.1-s11}{§ 11} (\Go{or-f-FR1-291}{S. 291}) aufgestellten Satze enthält eine Gruppe \(\mathfrak{G}_{p^{\nu}}\), deren Ordnung die Primzahlpotenz \(p^{\nu}\) ist, einen Teiler \(\mathfrak{G}_{\mu}\) der Ordnung \(\mu=p^{\nu-1}\) und des Index \(p\). Wir nehmen die in \Go{or-3.1-s11}{§ 11} benutzten Bezeichnungen wieder auf, indem wir die zu \(\mathfrak{G}_{\mu}\) gehörenden Nebengruppen durch:
\[\EqKey{or-eq-833-1}\mathfrak{G}_{\mu},\mathfrak{G}_{\mu}\cdot U_{1},\mathfrak{G}_{\mu}\cdot U_{2},\cdots,\mathfrak{G}_{\mu}\cdot U_{p-1},\tag{1}\]
die mit \(\mathfrak{G}_{\mu}\) konjugierten Teiler durch:
\[\begin{gathered}\mathfrak{G}_{\mu},\quad U_{1}^{-1}\cdot\mathfrak{G}_{\mu}\cdot U_{1}=\mathfrak{G}_{\mu}',\quad U_{2}^{-1}\cdot\mathfrak{G}_{\mu}\cdot U_{2}=\mathfrak{G}_{\mu}'',\cdots,\\ U_{p-1}^{-1}\cdot\mathfrak{G}_{\mu}\cdot U_{p-1}=\mathfrak{G}_{\mu}^{(p-1)}\end{gathered}\tag{2}\]
und die Durchschnitte von \(\mathfrak{G}_{\mu}\) mit den konjugierten Teilern durch:
\[\begin{gathered}\mathfrak{D}(\mathfrak{G}_{\mu},\mathfrak{G}_{\mu}')=\mathfrak{D}_{1},\quad \mathfrak{D}(\mathfrak{G}_{\mu},\mathfrak{G}_{\mu}'')=\mathfrak{D}_{2},\cdots,\\ \mathfrak{D}(\mathfrak{G}_{\mu},\mathfrak{G}_{\mu}^{(p-1)})=\mathfrak{D}_{p-1}\end{gathered}\tag{3}\]
bezeichnen. Die Elemente von \(\mathfrak{G}_{\mu}\) mögen \(T_{0}=1\), \(T_{1}\), \(T_{2}\), \(\cdots\) heißen. Der Durchschnitt \(\mathfrak{D}_{a}\) ist ein Teiler von \(\mathfrak{G}_{\mu}\) und habe als solcher den Index \(s_{a}\). Ist \(s_{a}=1\), so sind die Gruppen \(\mathfrak{G}_{\mu}\) und \(\mathfrak{G}_{\mu}^{(a)}\) identisch; anderenfalls ist \(s_{a}\) eine Potenz von \(p\).

Es sei nun \(\mathfrak{G}_{\mu}\cdot U_{a}\) eine beliebige von \(\mathfrak{G}_{\mu}\) verschiedene Nebengruppe. Man bilde dann die \(p^{\nu-1}\) Produkte:
\[\EqKey{or-eq-834-4}\mathfrak{G}_{\mu}\cdot U_{a}=\mathfrak{G}_{\mu}\cdot U_{a}\cdot T_{0},\quad \mathfrak{G}_{\mu}\cdot U_{a}\cdot T_{1},\quad \mathfrak{G}_{\mu}\cdot U_{a}\cdot T_{2},\cdots\tag{4}\]
und überlege wieder, welche Nebengruppen \Go{or-eq-833-1}{(1)} von ihnen geliefert werden. Die Gruppe \(\mathfrak{G}_{\mu}\) selbst ist nicht darunter. Soll aber weiter:
\[\mathfrak{G}_{\mu}\cdot U_{a}\cdot T_{b}=\mathfrak{G}_{\mu}\cdot U_{a}\cdot T_{c}\]
sein, so folgt wie oben:
\[U_{a}^{-1}\cdot\mathfrak{G}_{\mu}\cdot U_{a}=U_{a}^{-1}\cdot\mathfrak{G}_{\mu}\cdot U_{a}\cdot T_{c}\cdot T_{b}^{-1}.\]
Dies trifft stets und nur dann zu, wenn \(T_{c}\cdot T_{b}^{-1}\) in \(\mathfrak{G}_{\mu}^{(a)}\) und also im Durchschnitt \(\mathfrak{D}_{a}\) enthalten ist. Alle Elemente \(T\) der einzelnen Nebengruppe \(\mathfrak{D}_{a}\cdot T_{b}\) liefern hiernach unter \Go{or-eq-834-4}{(4)} die gleichen Nebengruppen \Go{or-eq-833-1}{(1)}, während zwei Elemente \(T\) aus verschiedenen Nebengruppen \(\mathfrak{D}_{a}\cdot T_{b}\), \(\mathfrak{D}_{a}\cdot T_{d}\) verschiedene Nebengruppen \Go{or-eq-833-1}{(1)} liefern. Also erschöpfen die Produkte \Go{or-eq-834-4}{(4)} im ganzen \(s_{a}\) Nebengruppen \Go{or-eq-833-1}{(1)}. Da die \(\mathfrak{G}_{\mu}\) nicht zu ihnen gehört, so ist \(s_{a}<p\) und also \(s_{a}=1\). Es gilt demnach für jedes \(a\) die Gleichung \(\mathfrak{G}_{\mu}^{(a)}=\mathfrak{G}_{\mu}\), d. h. \(\mathfrak{G}_{\mu}\) ist ein Normalteiler. \emph{In jeder Gruppe \(\mathfrak{G}_{p^{\nu}}\), deren Ordnung eine Primzahlpotenz \(p^{\nu}\) ist, findet sich ein Normalteiler \(\mathfrak{G}_{p^{\nu-1}}\) der Ordnung \(p^{\nu-1}\) und also des Index \(p\).}

\NFolio{FR1}{300}Wenden wir diesen Satz auf \(\mathfrak{G}_{p^{\nu-1}}\) an, so schließen wir auf die Existenz eines Normalteilers \(\mathfrak{G}_{p^{\nu-2}}\) von \(\mathfrak{G}_{p^{\nu-1}}\), wobei wieder der Index \(p\) vorliegt. So fortfahrend, gelangt man zu einer Kompositionsreihe:
\[\begin{array}{ccccccccccc}\mathfrak{G}_{p^{\nu}}, & & \mathfrak{G}_{p^{\nu-1}}, & & \mathfrak{G}_{p^{\nu-1}}\Sic{86}, & & \cdots, & & \mathfrak{G}_{p}, & & \mathfrak{G}_{1}\\ & p, & & p, & & p, & & \cdots, & & p & \end{array}\]
und findet den Satz: \emph{Jede Gruppe \(\mathfrak{G}_{p^{\nu}}\), deren Ordnung eine Primzahlpotenz ist, ist metazyklisch.}

Als Gegenstück hierzu hat \Sp{Frobenius} den Satz gefunden: \emph{Jede Gruppe \(\mathfrak{G}_{m}\) von quadratfreier Ordnung ist metazyklisch.} Der Beweis folgt fast unmittelbar aus dem im Anfang von \Go{or-3.1-s12}{§ 12} (\Go{or-f-FR1-295}{S. 295}) aufgestellten Satze. Ist nämlich \(p\) die größte in \(m\) aufgehende Primzahl, und setzt man \(m=k\cdot p\), so sind alle Primteiler von \(k\) kleiner als \(p\). Also gibt es in \(\mathfrak{G}_{m}\) im ganzen \(p\) Elemente, deren Perioden in \(p\) aufgehen. Es sind diese das Einheitselement 1 und \((p-1)\) Elemente der Periode \(p\), die mit dem Elemente 1 eine zyklische \(\mathfrak{G}_{p}\) bilden. Als einzig in \(\mathfrak{G}_{m}\) ist diese \(\mathfrak{G}_{p}\) ein Normalteiler, den wir als vorletztes Glied einer zu bildenden Kompositionsreihe wählen.

Das zugehörige Komplement \(\mathfrak{G}_{m}/\mathfrak{G}_{p}\) hat quadratfreie Ordnung \(m\cdot p^{-1}\). Ist \(q\) die höchste in der Ordnung \(m\cdot p^{-1}\) enthaltene Primzahl, so ist im Komplemente ein Normalteiler \(\overline{\mathfrak{G}}_{q}\) (zufolge der eben vollzogenen Überlegung) enthalten, dem nach \Go{or-f-FR1-278}{S. 278} als größter Teiler von \(\mathfrak{G}_{m}\) ein Normalteiler \(\mathfrak{G}_{pq}\) entspricht. In ihm ist \(\mathfrak{G}_{p}\) als Normalteiler des Index \(q\) enthalten. Wir nehmen \(\mathfrak{G}_{pq}\) als drittletztes Glied der Kompositionsreihe und fahren in gleicher Weise fort bis zur Erschöpfung aller Primfaktoren von \(m\). Wir gelangen hier zu einer Kompositionsreihe, deren einzelnes Glied nicht nur im voraufgehenden, sondern in der Gesamtgruppe \(\mathfrak{G}_{m}\) Normalteiler ist. Die Indexreihe wird von den Primteilern der Ordnung \(m\), nach steigender Größe angeordnet, gebildet.

\Sp{Frobenius} ist auf die Frage des Auftretens metazyklischer oder, wie man auch sagt, „auflösbarer“ Gruppen\Fn{Wegen der unten zu besprechenden Beziehung zu den „algebraisch auflösbaren“ Gleichungen.} neben den \Go{or-f-FR1-295}{S. 295} genannten Arbeiten in einer großen Reihe weiterer Untersuchungen zurückgekommen\Fn{Man vgl. die Abhandlungen „Über auflösbare Gruppen“ III, IV und V in den Sitz.-Ber. der Berliner Akademie von 1901.}. Schon früh erkannte Frobenius den Satz: \emph{Jede Gruppe \(\mathfrak{G}_{p^{\nu}q}\), deren Ordnung sich aus einer Primzahlpotenz \(p^{\nu}\) und einem weiteren primzahligen Faktor \(q\) zusammensetzt, ist metazyklisch.} Der Beweis gelingt durch vollständige Induktion, falls der folgende Hilfssatz richtig ist: \emph{Eine Gruppe \(\mathfrak{G}_{p^{\nu}q}\) mit \(\nu>0\) kann nie einfach sein.} Indem wir den Beweis dieses Hilfssatzes sogleich nachholen, schließen wir zunächst wie folgt: Daß jede Gruppe \(\mathfrak{G}_{pq}\) metazyklisch ist, wurde soeben bewiesen. Es sei nun der metazyklische Charakter auch für \(\mathfrak{G}_{p^{2}q}\), \(\mathfrak{G}_{p^{3}q}\), \(\cdots\), \(\mathfrak{G}_{p^{\nu-1}q}\) bewiesen, dann trifft er auch für \(\mathfrak{G}_{p^{\nu}q}\) zu. Nach dem Hilfssatze gibt es nämlich einen echten Normalteiler \(\mathfrak{G}_{\mu}\) mit \(\mu>1\) von \(\mathfrak{G}_{p^{\nu}q}\), dem das Komplement \(\overline{\mathfrak{G}}_{t}\) zugehöre. Aus \NFolio{FR1}{301}Kompositionsreihen der Gruppen \(\mathfrak{G}_{\mu}\) und \(\overline{\mathfrak{G}}_{t}\) können wir dann eine Kompositionsreihe für \(\mathfrak{G}_{p^{\nu}q}\) aufbauen. Die Ordnungen \(\mu\) und \(t\) sind aber in der Gestalt \(p^{\alpha}\) oder \(p^{\beta}q\) mit \(\beta<\nu\) enthalten, so daß \(\mathfrak{G}_{\mu}\) und \(\overline{\mathfrak{G}}_{t}\) metazyklisch sind. Also ist auch \(\mathfrak{G}_{p^{\nu}q}\) metazyklisch.

Umständlicher ist der Beweis des Hilfssatzes, der indirekt geführt werden soll. Wir nehmen also an, \(\mathfrak{G}_{p^{\nu}q}\) sei einfach und haben aus dieser Annahme einen Widerspruch herzuleiten. Nach dem Sylowschen Satze von \Go{or-f-FR1-291}{S. 291} kommt in \(\mathfrak{G}_{p^{\nu}q}\) sicher eine Gruppe \(\mathfrak{G}_{q}\) vor. Wir verstehen unter \(p^{\varkappa}q\) die höchste Ordnung, für die ein echter Teiler \(\mathfrak{G}_{p^{\varkappa}q}\) in \(\mathfrak{G}_{p^{\nu}q}\) auftritt. Dann ist also \(0\leqq\varkappa<\nu\), und für die Ordnungen \(p^{\varkappa+1}q\), \(p^{\varkappa+2}q\), \(\cdots\), \(p^{\nu-1}q\) treten keine Teiler in \(\mathfrak{G}_{p^{\nu}q}\) auf. Abkürzend setzen wir \(p^{\varkappa}q=\mu\) für die Ordnung des Teilers und \(p^{\nu-\varkappa}=t\) für seinen Index. Ein System von Nebengruppen für \(\mathfrak{G}_{\mu}\) sei in:
\[\EqKey{or-eq-839-5}\mathfrak{G}_{\mu},\mathfrak{G}_{\mu}\cdot U_{1},\mathfrak{G}_{\mu}\cdot U_{2},\cdots,\mathfrak{G}_{\mu}\cdot U_{t-1}\tag{5}\]
gegeben. Alle mit \(\mathfrak{G}_{\mu}\) konjugierten Teiler sind dann durch:
\[\EqKey{or-eq-839-6}\begin{gathered}\mathfrak{G}_{\mu},\quad \mathfrak{G}_{\mu}'=U_{1}^{-1}\cdot\mathfrak{G}_{\mu}\cdot U_{1},\quad \mathfrak{G}_{\mu}''=U_{2}^{-1}\cdot\mathfrak{G}_{\mu}\cdot U_{2},\cdots,\\ \mathfrak{G}_{\mu}^{(t-1)}=U_{t-1}^{-1}\cdot\mathfrak{G}_{\mu}\cdot U_{t-1}\end{gathered}\tag{6}\]
gegeben; diese Gruppen brauchen natürlich nicht alle verschieden zu sein. In \(\mathfrak{G}_{\mu}\) ist eine zyklische \(\mathfrak{G}_{q}\) enthalten, die aber nicht in allen Gruppen \Go{or-eq-839-6}{(6)} auftreten kann. Diese \(\mathfrak{G}_{q}\) würde nämlich anderenfalls im Durchschnitt \(\mathfrak{D}\left(\mathfrak{G}_{\mu},\mathfrak{G}_{\mu}',\cdots,\mathfrak{G}_{\mu}^{(t-1)}\right)\) vorkommen. Dieser Durchschnitt hätte also eine Ordnung \(>1\) und würde der Annahme der Einfachheit der \(\mathfrak{G}_{p^{\nu}q}\) entgegen einen echten Normalteiler von \(\mathfrak{G}_{p^{\nu}q}\) liefern. Es sei etwa \(\mathfrak{G}_{q}\) nicht in \(\mathfrak{G}_{\mu}^{(a)}\) enthalten. Dann bilde man, unter \(T_{0}=1\), \(T\), \(T^{2}\), \(\cdots\), \(T^{q-1}\) die Elemente der zyklischen \(\mathfrak{G}_{q}\) verstanden, die \(q\) Nebengruppen:
\[\EqKey{or-eq-839-7}\mathfrak{G}_{\mu}\cdot U_{a},\mathfrak{G}_{\mu}\cdot U_{a}\cdot T,\mathfrak{G}_{\mu}\cdot U_{a}\cdot T^{2},\cdots,\mathfrak{G}_{\mu}\cdot U_{a}\cdot T^{q-1},\tag{7}\]
die alle auch schon unter den Nebengruppen \Go{or-eq-839-5}{(5)} auftreten müssen. Keine zwei Nebengruppen \Go{or-eq-839-7}{(7)} sind gleich, da keines der Elemente \(T\), \(T^{2}\), \(\cdots\), \(T^{q-1}\) in \(\mathfrak{G}_{\mu}^{(a)}\) enthalten ist. Weiter ist keine der Nebengruppe\Sic{87} \Go{or-eq-839-7}{(7)} gleich \(\mathfrak{G}_{\mu}\), da \(\mathfrak{G}_{\mu}\cdot U_{a}\) und \(\mathfrak{G}_{\mu}\) verschieden sind. \emph{Die Anzahl \(q\) der Nebengruppen} \Go{or-eq-839-7}{(7)} \emph{ist also kleiner als \(t\), d. h. es gilt die Ungleichung:}
\[\EqKey{or-eq-839-8}q<p^{\nu-\varkappa}.\tag{8}\]

Nach dem Sylowschen Satze gibt es weiter in \(\mathfrak{G}_{p^{\nu}q}\) einen Teiler \(\mathfrak{G}_{p^{\nu}}\), für den die in \Go{or-3.1-s11}{§ 11} gemachten Angaben zutreffen. Der „Normalisator“ von \(\mathfrak{G}_{p^{\nu}}\), d. h. der größte Teiler, in dem \(\mathfrak{G}_{p^{\nu}}\) als Normalteiler enthalten ist, ist \(\mathfrak{G}_{p^{\nu}}\) selbst. Der einzige umfassendere Teiler wäre nämlich die Gesamtgruppe \(\mathfrak{G}_{p^{\nu}q}\), die jedoch als einfache Gruppe \(\mathfrak{G}_{p^{\nu}}\) nicht als „Normalteiler“ enthalten kann. Wir haben also \(q\) verschiedene konjugierte Teiler:
\[\EqKey{or-eq-840-9}\mathfrak{G}_{p^{\nu}},\mathfrak{G}_{p^{\nu}}',\mathfrak{G}_{p^{\nu}}'',\cdots,\mathfrak{G}_{p^{\nu}}^{(q-1)}.\tag{9}\]
Hätten je zwei unter diesen Gruppen nur das Element 1 gemeinsam, so würden sie insgesamt \(1+q(p^{\nu}-1)\) verschiedene Elemente enthalten, deren Perioden alle in \(p^{\nu}\) aufgehen. Es blieben also in der Gesamtgruppe nur \NFolio{FR1}{302}noch \((q-1)\) Elemente übrig, die mit dem Elemente 1 notwendig die sicher in der \(\mathfrak{G}_{p^{\nu}q}\) auftretende \(\mathfrak{G}_{q}\) bilden würden. Diese \(\mathfrak{G}_{q}\) wäre also einzig, demnach Normalteiler und \(\mathfrak{G}_{p^{\nu}q}\) wäre nicht einfach. Also gibt es unter den Gruppen \Go{or-eq-840-9}{(9)} Paare, die mehr als ein Element gemeinsam haben. Wir suchen uns ein Paar aus, das eine möglichst große Anzahl von Elementen gemeinsam hat, und nennen dieses Paar, da über die Reihenfolge der Gruppen \Go{or-eq-840-9}{(9)} noch nichts festgesetzt ist, \(\mathfrak{G}_{p^{\nu}}\) und \(\mathfrak{G}_{p^{\nu}}'\). Die gemeinsamen Elemente bilden den Durchschnitt beider Gruppen, der als Teiler in beiden enthalten ist und die Ordnung \(p^{\lambda}\) haben möge:
\[\mathfrak{D}(\mathfrak{G}_{p^{\nu}},\mathfrak{G}_{p^{\nu}}')=\mathfrak{G}_{p^{\lambda}}.\tag{10}\]
Da \(\mathfrak{G}_{p^{\nu}}\) und \(\mathfrak{G}_{p^{\nu}}'\) verschieden sind und, wie bemerkt, mehr als das Element 1 gemeinsam haben, so gilt:
\[\EqKey{or-eq-840-11}0<\lambda<\nu.\tag{11}\]

Der Durchschnitt:
\[\mathfrak{D}_{a}=\mathfrak{D}\left(\mathfrak{G}_{p^{\nu}},\mathfrak{G}_{p^{\nu}}^{(a)}\right)\]
von \(\mathfrak{G}_{p^{\nu}}\) mit irgend einer weiteren Gruppe \Go{or-eq-840-9}{(9)} hat dann höchstens die Ordnung \(p^{\lambda}\) und stellt demnach einen Teiler von \(\mathfrak{G}_{p^{\nu}}\) dar, dessen Index \(s_{a}\) mindestens \(p^{\nu-\lambda}\) ist oder eine höhere Potenz von \(p\) darstellt. Man übe nun auf \(\mathfrak{G}_{p^{\nu}}\) die wiederholt, z. B. am Anfang des vorliegenden Paragraphen auf die damalige Gruppe \(\mathfrak{G}_{\mu}\) angewandte Schlußweise aus und findet für den Index \(q\) von \(\mathfrak{G}_{p^{\nu}}\) als Teiler von \(\mathfrak{G}_{p^{\nu}q}\) eine Darstellung:
\[q=1+s_{a}+s_{b}+\cdots,\]
wo die Zahlen \(s_{a}\), \(s_{b}\), \(\cdots\) die Indizes gewisser Durchschnitte \(\mathfrak{D}\left(\mathfrak{G}_{p^{\nu}},\mathfrak{G}_{p^{\nu}}^{(a)}\right)\), \(\mathfrak{D}\left(\mathfrak{G}_{p^{\nu}},\mathfrak{G}_{p^{\nu}}^{(b)}\right)\), \(\cdots\) als Teiler von \(\mathfrak{G}_{p^{\nu}}\) sind. Diese Indizes \(s_{a}\), \(s_{b}\), \(\cdots\) sind durch \(p^{\nu-\lambda}\) teilbar. Also ist \(q\) größer als \(p^{\nu-\lambda}\):
\[q>p^{\nu-\lambda},\tag{12}\]
und wir notieren mit Rücksicht auf \Go{or-eq-839-8}{(8)} und \Go{or-eq-840-11}{(11)}:
\[\EqKey{or-eq-841-13}0\leqq\varkappa<\lambda<\nu.\tag{13}\]

Wir wenden nun auch auf \(\mathfrak{G}_{p^{\lambda}}\) als Teiler des Index \(p^{\nu-\lambda}\) von \(\mathfrak{G}_{p^{\nu}}\) das wiederholt vollzogene Schlußverfahren an, indem wir die einzelne der Nebengruppen:
\[\mathfrak{G}_{p^{\lambda}},\mathfrak{G}_{p^{\lambda}}\cdot U_{1},\mathfrak{G}_{p^{\lambda}}\cdot U_{2},\cdots,\]
etwa \(\mathfrak{G}_{p^{\lambda}}\cdot U_{a}\) mit den Elementen von \(\mathfrak{G}_{p^{\lambda}}\) der Reihe nach multiplizieren und nachsehen, wie viele der eben genannten Nebengruppen so gewinnbar sind. Offenbar wird nur eine Nebengruppe gewonnen, wenn \(\mathfrak{G}_{p^{\lambda}}\) mit \(U_{a}\) vertauschbar ist, sonst eine durch \(p\) teilbare Anzahl. Wir stellen so den Index \(p^{\nu-\lambda}\) von \(\mathfrak{G}_{p^{\lambda}}\) als Teiler von \(\mathfrak{G}_{p^{\nu}}\) in der bekannten Gestalt:
\[p^{\nu-\lambda}=1+s_{a}+s_{b}+\cdots\]
dar, wo hier die \(s_{a}\), \(s_{b}\), \(\cdots\) gleich 1 oder durch \(p\) teilbar sind. Es ist einleuchtend, daß in der letzten Gleichung außer dem ersten Gliede noch mindestens \((p-1)\) mit 1 gleiche Glieder auftreten müssen. Also gibt es \NFolio{FR1}{303}in \(\mathfrak{G}_{p^{\nu}}\) mit \(\mathfrak{G}_{p^{\lambda}}\) vertauschbare Elemente, die der \(\mathfrak{G}_{p^{\lambda}}\) nicht angehören, mithin auch einen in \(\mathfrak{G}_{p^{\nu}}\) enthaltenen Teiler \(\mathfrak{G}_{p^{\sigma}}\), \emph{der seinerseits \(\mathfrak{G}_{p^{\lambda}}\) als echten Normalteiler enthält.} Die Gruppe \(\mathfrak{G}_{p^{\sigma}}\) kann in keiner anderen Gruppe \Go{or-eq-840-9}{(9)} enthalten sein, da keine zwei dieser Gruppen einen Teiler einer Ordnung \(>p^{\lambda}\) gemein haben können.

Auf dieselbe Weise stellt man die Existenz eines Teilers \(\mathfrak{G}_{p^{\tau}}\) von \(\mathfrak{G}_{p^{\nu}}'\) fest, der seinerseits \(\mathfrak{G}_{p^{\lambda}}\) als echten Normalteiler enthält, und der außer in \(\mathfrak{G}_{p^{\nu}}'\) in keiner weiteren Gruppe \Go{or-eq-840-9}{(9)} enthalten ist. Nach \Go{or-f-FR1-285}{S. 285} verstehen wir unter dem Produkte \(\mathfrak{G}_{p^{\sigma}}\cdot\mathfrak{G}_{p^{\tau}}\) die Gruppe, welche man erhält, wenn man die Elemente von \(\mathfrak{G}_{p^{\sigma}}\) und von \(\mathfrak{G}_{p^{\tau}}\) auf alle möglichen Arten miteinander zusammensetzt; man könnte \(\mathfrak{G}_{p^{\sigma}}\cdot\mathfrak{G}_{p^{\tau}}\) als das „\emph{kleinste gemeinschaftliche Vielfache}“ der beiden Gruppen \(\mathfrak{G}_{p^{\sigma}}\), \(\mathfrak{G}_{p^{\tau}}\) bezeichnen. \(\mathfrak{G}_{p^{\lambda}}\) ist offenbar auch mit allen Elementen von \(\mathfrak{G}_{p^{\sigma}}\cdot\mathfrak{G}_{p^{\tau}}\) vertauschbar, also in dieser Gruppe als Normalteiler enthalten.

Die Ordnung der Gruppe \(\mathfrak{G}_{p^{\sigma}}\cdot\mathfrak{G}_{p^{\tau}}\) kann nicht eine Potenz\Sic{88} \(p\) sein. Sonst müßte nämlich diese Gruppe nach dem Sylowschen Satze von \Go{or-f-FR1-294}{S. 294} in mindestens einer der Gruppen \Go{or-eq-840-9}{(9)} enthalten sein. Dies ist aber nicht möglich; denn, wie wir sahen, gibt es keine Gruppe \Go{or-eq-840-9}{(9)}, die \(\mathfrak{G}_{p^{\sigma}}\) und \(\mathfrak{G}_{p^{\tau}}\) zugleich enthält. Also ist die Ordnung der Gruppe \(\mathfrak{G}_{p^{\sigma}}\cdot\mathfrak{G}_{p^{\tau}}\) von der Gestalt \(p^{\mu}\cdot q\), wo \(\mu\geqq\sigma\) und \(\mu\geqq\tau\), also jedenfalls \(\mu>\lambda\) und damit wegen \Go{or-eq-841-13}{(13)} auch \(\mu>\varkappa\) gilt. Nun ist \(p^{\varkappa}q\) die höchste durch \(q\) teilbare Ordnung, die bei einem „echten“ Teiler von \(\mathfrak{G}_{p^{\nu}q}\) auftritt. \emph{Also ist \(\mu=\nu\), d. h. \(\mathfrak{G}_{p^{\sigma}}\cdot\mathfrak{G}_{p^{\tau}}\) ist die Gesamtgruppe und wir haben im Widerspruch zur Annahme} in \(\mathfrak{G}_{p^{\lambda}}\) \emph{einen „Normalteiler“ der Gesamtgruppe nachgewiesen.} Es kann demnach in der Tat keine Gruppe \(\mathfrak{G}_{p^{\nu}q}\) einfach sein, und damit sind diese Gruppen durchweg als metazyklisch erkannt.

\Head{\SecKey{3.1-s14}\HeadMark{3.1-h845}{§ 14. Einfache Gruppen niederer Ordnungen}§ 14. Einfache Gruppen niederer Ordnungen.}
Das Problem, bei einer gegebenen Ordnung \(m\) die verschiedenen möglichen Gruppen \(\mathfrak{G}_{m}\) aufzuzählen und ihre Bauart zu charakterisieren, ist von \Sp{Hölder} in verschiedenen größeren Untersuchungen behandelt\Fn{„Die einfachen Gruppen im ersten und zweiten Hundert der Ordnungszahlen“, Math. Ann., Bd. 40 (1891). „Die Gruppen der Ordnungen \(p^{3}\), \(pq^{2}\), \(pqr\), \(p^{4}\)“, Math. Ann., Bd. 43 (1893). „Bildung zusammengesetzter Gruppen“, Math. Ann., Bd. 46 (1894). „Die Gruppen mit quadratfreier Ordnungszahl“, Göttinger Nachr. von 1895.}. Zwei isomorphe Gruppen gelten dabei als nicht verschieden, da es hier zunächst nur auf das allgemeine Gesetz der Zusammensetzung der Elemente ankommt, aber noch nicht auf die besondere Bedeutung, welche die Elemente haben mögen.

Es ist nun eine eigentümliche und für unsere späteren Entwicklungen grundlegende Tatsache, \emph{daß im Gebiete niederer Ordnungen die metazyklischen Gruppen der Anzahl nach stark überwiegen (die zyklischen Gruppen \(\mathfrak{G}_{p}\) mit eingerechnet), während nicht-metazyklische Gruppen nur vereinzelt auftreten.} Jede neue nicht-metazyklische Gruppe wird aber algebraisch ein neues und \NFolio{FR1}{304}wichtiges Problem abgeben, während die metazyklischen Gruppen, wie schon bemerkt, zu „algebraisch auflösbaren“ Gleichungen führen. Es hat demnach ein großes Interesse, wenigstens im Gebiete niederer Ordnungen alle nicht-metazyklischen Gruppen kennen zu lernen. Die niedersten Gruppen dieser Art sind insbesondere \emph{einfache} Gruppen. Man hat also die Frage so gestellt, daß es sich um die Auffindung der einfachen Gruppen niederer Ordnungen handeln soll. Natürlich werden dabei die zyklischen Gruppen von Primzahlordnung wieder den metazyklischen Gruppen zuzurechnen, also hier auszuschließen sein. Einfache Gruppen zusammengesetzter Ordnung \(m\) sind stets nicht-metazyklisch. Andererseits muß jede nicht-metazyklische zusammengesetzte Gruppe unter den Komplementen je zweier aufeinanderfolgender Glieder ihrer Kompositionsreihe einfache Gruppen zusammengesetzter Ordnung aufweisen. Die Auffindung solcher Gruppen ist also auch für die nicht-metazyklischen zusammengesetzten Gruppen wichtig.

Wenn die Ordnung \(m\) eine Primzahl \(p\) oder eine Primzahlpotenz \(p^{\nu}\) oder quadratfrei oder endlich von der Form \(p^{\nu}\cdot q\) ist, hat man nach \Go{or-3.1-s13}{§ 13} nur metazyklische \(\mathfrak{G}_{m}\). Sondern wir diese Fälle aus, so bleiben unter den ersten hundert Ordnungszahlen nur die sechs Ordnungen:
\[36,\quad 60,\quad 72,\quad 84,\quad 90,\quad 100\]
übrig. Aber es wird sich sogar zeigen, \emph{daß nur eine einzige einfache Gruppe \(\mathfrak{G}_{60}\) der Ordnung 60 existiert, und daß die übrigen fünf Ordnungen doch wieder nur metazyklische Gruppen liefern.}

In einer Gruppe \(\mathfrak{G}_{36}\) treten nach dem Sylowschen Satze von \Go{or-f-FR1-294}{S. 294} im ganzen \(\tau=3k+1\) konjugierte \(\mathfrak{G}_{9}\) auf. Wäre \(\tau=1\), so wäre die \(\mathfrak{G}_{9}\) ein Normalteiler und also die \(\mathfrak{G}_{36}\) zusammengesetzt. Da \(\tau\) den Index des \Go{or-f-FR1-292}{S. 292} ff. mit \(\mathfrak{G}_{\mu}\) bezeichneten Teilers der Gesamtgruppe bedeutet, so ist im vorliegenden Falle der \(\mathfrak{G}_{36}\) \(\tau\) ein Teiler von 4. Also bleibt allein \(\tau=4\) übrig, so daß man vier konjugierte \(\mathfrak{G}_{9}\) in der \(\mathfrak{G}_{36}\) findet. Die Nebengruppen einer ersten unter ihnen schreiben wir:
\[\EqKey{or-eq-849-1}\mathfrak{G}_{9}=\mathfrak{G}_{9}\cdot U_{0},\quad \mathfrak{G}_{9}\cdot U_{1},\quad \mathfrak{G}_{9}\cdot U_{2},\quad \mathfrak{G}_{9}\cdot U_{3};\tag{1}\]
die vier konjugierten Gruppen sind dann:
\[\EqKey{or-eq-849-2}\mathfrak{G}_{9},\quad U_{1}^{-1}\cdot\mathfrak{G}_{9}\cdot U_{1},\quad U_{2}^{-1}\cdot\mathfrak{G}_{9}\cdot U_{2},\quad U_{3}^{-1}\cdot\mathfrak{G}_{9}\cdot U_{3}.\tag{2}\]
Man multipliziere die vier Nebengruppen \Go{or-eq-849-1}{(1)} der Reihe nach mit allen 36 Elementen \(S\) von \(\mathfrak{G}_{36}\). Das dem einzelnen \(S\) zugehörige System:
\[\mathfrak{G}_{9}\cdot U_{0}\cdot S,\quad \mathfrak{G}_{9}\cdot U_{1}\cdot S,\quad \mathfrak{G}_{9}\cdot U_{2}\cdot S,\quad \mathfrak{G}_{9}\cdot U_{3}\cdot S\]
stellt dann wieder die vier Nebengruppen \Go{or-eq-849-1}{(1)} in irgend einer Reihenfolge dar, so daß jedes Element \(S\) der \(\mathfrak{G}_{36}\) eine Permutation der vier Nebengruppen \Go{or-eq-849-1}{(1)} liefert. Da es nur 24 Permutationen von vier Dingen gibt, so kann man zwei verschiedene Elemente \(S_{i}\) und \(S_{k}\) nachweisen, die die gleiche Permutation liefern:
\[\mathfrak{G}_{9}\cdot U_{a}\cdot S_{i}=\mathfrak{G}_{9}\cdot U_{a}\cdot S_{k},\quad a=0,1,2,3.\] \NFolio{FR1}{305}Hieraus folgt für das von 1 verschiedene Element \(S_{i}\cdot S_{k}^{-1}=S_{l}\):
\[(U_{a}^{-1}\cdot\mathfrak{G}_{9}\cdot U_{a})\cdot S_{l}=U_{a}^{-1}\cdot\mathfrak{G}_{9}\cdot U_{a},\quad a=0,1,2,3,\]
so daß \(S_{l}\) in allen vier Gruppen \Go{or-eq-849-2}{(2)} enthalten ist. Diese Gruppen haben also einen Durchschnitt \(\mathfrak{G}_{\mu}\) mit \(\mu>1\), der nach \Go{or-f-FR1-275}{S. 275} einen Normalteiler der \(\mathfrak{G}_{36}\) liefert. Also ist die \(\mathfrak{G}_{36}\) nicht einfach. Da nun die beiden Gruppen \(\mathfrak{G}_{36}/\mathfrak{G}_{\mu}\) und \(\mathfrak{G}_{\mu}\) metazyklisch sind, so folgt: \emph{Jede Gruppe \(\mathfrak{G}_{36}\) der Ordnung 36 ist metazyklisch.}

Ist eine \(\mathfrak{G}_{60}\) zusammengesetzt, so ist sie, da alle Gruppen niederer Ordnung metazyklisch sind, sicher selbst metazyklisch. Wir fragen demnach jetzt zweitens, ob es einfache Gruppen \(\mathfrak{G}_{60}\) der Ordnung 60 geben kann. In einer solchen \(\mathfrak{G}_{60}\) existieren nach dem Sylowschen Satze (\Go{or-f-FR1-294}{S. 294}) im ganzen \(\tau=5k+1\) konjugierte Teiler \(\mathfrak{G}_{5}\). Da \(\tau=1\) einen „Normalteiler“ \(\mathfrak{G}_{5}\) liefern würde, andererseits aber \(\tau\) ein Teiler von 12 sein muß, so bleibt die einzige Möglichkeit \(\tau=6\). Also haben wir sechs konjugierte Teiler \(\mathfrak{G}_{5}\), die neben dem Einheitselemente noch 24 Elemente der Periode 5 liefern. Es treten ferner \(\tau=3k+1\) konjugierte \(\mathfrak{G}_{3}\) auf, wo \(\tau\) ein von 1 verschiedener Teiler von 20 ist. Es bleiben also nur die Möglichkeiten \(\tau=4\) und \(\tau=10\). Wäre aber \(\tau=4\), so wäre die einzelne \(\mathfrak{G}_{3}\) Normalteiler einer \(\mathfrak{G}_{15}\). Nach dem Satze von Frobenius müßte eine solche \(\mathfrak{G}_{15}\) einen Normalteiler \(\mathfrak{G}_{5}\) enthalten; aber die einzelne \(\mathfrak{G}_{5}\) ist, wie wir gleich sehen werden, als Normalteiler nur in einer \(\mathfrak{G}_{10}\) enthalten. Also gilt \(\tau=10\). In der \(\mathfrak{G}_{60}\) treten 10 konjugierte \(\mathfrak{G}_{3}\) auf, die neben dem Einheitselemente 20 Elemente der Periode 3 liefern. Verfügbar bleiben hiernach noch \(60-1-24-20=15\) Elemente.

Die einzelne \(\mathfrak{G}_{5}\) als eine unter 6 konjugierten Gruppen ist als Normalteiler in einer \(\mathfrak{G}_{10}\) enthalten, die nach dem Satze von Frobenius eine und nur eine \(\mathfrak{G}_{5}\) enthält. Man hat also sechs konjugierte \(\mathfrak{G}_{10}\) dieser Art. Wären die \(\mathfrak{G}_{10}\) zyklisch, so enthielte die einzelne \(\mathfrak{G}_{10}\) vier Elemente der Periode 10, und keine zwei \(\mathfrak{G}_{10}\) hätten eines dieser Elemente gemein. Das würde 24 Elemente der Periode 10 liefern, während doch nur noch 15 Elemente verfügbar sind. Also sind die \(\mathfrak{G}_{10}\) nicht zyklisch und können neben ihren Normalteilern \(\mathfrak{G}_{5}\) nur noch je fünf Elemente der Periode 2 enthalten. Ist in einer einzelnen \(\mathfrak{G}_{10}\) \(S\) erzeugendes Element der \(\mathfrak{G}_{5}\) und \(T\) eines der Elemente der Periode 2, so sind alle fünf Elemente der Periode 2 durch:
\[T,\quad T\cdot S,\quad T\cdot S^{2},\quad T\cdot S^{3},\quad T\cdot S^{4}\]
gegeben. Aus \(S^{4}=S^{-1}\), \(T^{2}=1\), \((T\cdot S)^{2}=1\) folgert man leicht:
\[T\cdot S\cdot T\cdot S=1,\quad S\cdot T\cdot S^{-1}=T\cdot S^{3},\]
so daß \(T\cdot S^{3}\) mit \(T\) konjugiert ist. Weiter findet man leicht:
\[S^{2}\cdot T\cdot S^{-2}=T\cdot S,\quad S^{3}\cdot T\cdot S^{-3}=T\cdot S^{4},\quad S^{4}\cdot T\cdot S^{-4}=T\cdot S^{2}.\]
Also sind alle fünf Elemente der Periode 2 in der einzelnen \(\mathfrak{G}_{10}\) konjugiert, und damit sind überhaupt alle von den \(\mathfrak{G}_{10}\) gelieferten Elemente der Periode 2 konjugiert.

\NFolio{FR1}{306}Träte das einzelne Element der Periode 2 nur in einer \(\mathfrak{G}_{10}\) auf, so hätten wir 30 konjugierte Elemente dieser Periode, entgegen dem Umstande, daß nur noch 15 Elemente verfügbar sind. Würde \(T\) in drei unter den sechs Gruppen \(\mathfrak{G}_{10}\) auftreten, so müßte auch jedes mit \(T\) konjugierte Element in drei Gruppen \(\mathfrak{G}_{10}\) vorkommen. Dies folgt aus der isomorphen Beziehung der \(\mathfrak{G}_{60}\) auf sich selbst bei Transformation durch eines ihrer Elemente. Wir nennen nun die sechs konjugierten \(\mathfrak{G}_{10}\) etwa \(\mathfrak{G}_{10}\), \(\mathfrak{G}_{10}'\), \(\mathfrak{G}_{10}''\), \(\cdots\), \(\mathfrak{G}_{10}^{(5)}\) und nehmen an, daß \(T\) etwa in \(\mathfrak{G}_{10}\), \(\mathfrak{G}_{10}'\), \(\mathfrak{G}_{10}''\) auftritt. \(T\cdot S\) kann dann in \(\mathfrak{G}_{10}'\) und \(\mathfrak{G}_{10}''\) nicht vorkommen, weil mit \(T\) und \(T\cdot S\) auch \(T\cdot(T\cdot S)=S\) vorkäme, während doch \(S\) nur in \(\mathfrak{G}_{10}\) sich findet. Also komme \(T\cdot S\) noch in \(\mathfrak{G}_{10}'''\), \(\mathfrak{G}_{10}^{(4)}\) vor. Nun muß aber \(T\cdot S^{2}\), wenn dies Element auch in \(\mathfrak{G}_{10}^{(5)}\) enthalten sein sollte, noch in einer der Gruppen \(\mathfrak{G}_{10}'\), \(\mathfrak{G}_{10}''\), \(\cdots\), \(\mathfrak{G}_{10}^{(4)}\) auftreten, also sich zusammen mit \(T\) oder \(T\cdot S\) finden. Dann tritt aber auch:
\[T\cdot(T\cdot S^{2})=S^{2}\text{ bzw. }(T\cdot S)\cdot(T\cdot S^{2})=(T\cdot S)^{2}\cdot S=S\]
auf, was jedoch ausgeschlossen ist, da \(S\), wie bemerkt, nur in der \(\mathfrak{G}_{10}\) vorkommt. Um so weniger kann übrigens das einzelne Element der Periode 2 in mehr als drei unter den sechs Gruppen \(\mathfrak{G}_{10}\) vorkommen. Es bleibt demnach allein übrig, daß das einzelne Element der Periode 2 in \emph{zwei} Gruppen \(\mathfrak{G}_{10}\) vorkommt: Damit haben wir in der \(\mathfrak{G}_{60}\) 15 konjugierte Elemente der Periode 2 und also 15 konjugierte \(\mathfrak{G}_{2}\) festgestellt. Alle 60 Elemente sind nun erschöpft: \emph{Eine einfache Gruppe \(\mathfrak{G}_{60}\) enthält an zyklischen Teilern 6 konjugierte \(\mathfrak{G}_{5}\), 10 konjugierte \(\mathfrak{G}_{3}\) und 15 konjugierte \(\mathfrak{G}_{2}\).}

Umgekehrt ist leicht folgender Satz zu zeigen: \emph{Eine Gruppe \(\mathfrak{G}_{60}\), die die eben genannten drei Gattungen konjugierter zyklischer Teiler hat, ist notwendig einfach.} Ein Normalteiler \(\mathfrak{G}_{\mu}\) der \(\mathfrak{G}_{60}\) enthält nämlich entweder alle sechs konjugierten \(\mathfrak{G}_{5}\) oder keine, also entweder alle 24 Elemente der Periode 5 oder keines. Ebenso enthält \(\mathfrak{G}_{\mu}\) entweder alle 20 Elemente der Periode 3 oder keines und endlich entweder alle 15 Elemente der Periode 2 oder keines. Die Ordnung \(\mu\) stellt sich demnach in der Gestalt:
\[\mu=1+24\cdot\varepsilon_{1}+20\cdot\varepsilon_{2}+15\cdot\varepsilon_{3}\]
dar, wo die \(\varepsilon\) entweder 0 oder 1 bedeuten. Ein Teiler \(\mu\) von 60 kommt aber hierbei nur heraus, wenn entweder \(\varepsilon_{1}=\varepsilon_{2}=\varepsilon_{3}=0\) oder \(\varepsilon_{1}=\varepsilon_{2}=\varepsilon_{3}=1\) ist. Die \(\mathfrak{G}_{60}\) hat also nur die Normalteiler \(\mathfrak{G}_{1}\) und \(\mathfrak{G}_{60}\), d. h. sie ist einfach.

Es ist nun die Frage, ob überhaupt eine oder ob vielleicht sogar mehrere \(\mathfrak{G}_{60}\) existieren, die die genannten Eigenschaften besitzen. Eine Gruppe dieser Art haben wir bereits \Go{or-f-FR1-266}{S. 266} in der \emph{Gruppe \(\mathfrak{G}_{60}\) der Drehungen eines regulären Ikosaeders in sich} kennen gelernt. Die einzelne Ikosaederecke ist von fünf Flächen umlagert. Die Drehungen des Ikosaeders in sich um eine zwei gegenüberliegende Ecken verbindende Achse liefern einen zyklischen Teiler \(\mathfrak{G}_{5}\). Aber wir haben im ganzen sechs solche Achsen und also sechs konjugierte \(\mathfrak{G}_{5}\). Die 20 Flächen sind gleichseitige Dreiecke. Die Drehungen um eine zwei Flächenmitten verbindende Achse ergibt\Sic{89} also \NFolio{FR1}{307}eine \(\mathfrak{G}_{3}\), und die 10 Achsen dieser Art liefern 10 konjugierte \(\mathfrak{G}_{3}\). Endlich führt die einzelne zwei Kantenmitten verbindende Achse zu einer \(\mathfrak{G}_{2}\), und die 15 am Ikosaeder auftretenden Achsen dieser Art ergeben 15 konjugierte \(\mathfrak{G}_{2}\). Nennen wir die Gruppe aller Drehungen des Ikosaeders in sich die „\emph{Ikosaedergruppe}“, so gilt der Satz: \emph{Die Ikosaedergruppe ist eine einfache Gruppe \(\mathfrak{G}_{60}\) der Ordnung 60.}

Die Beantwortung der Frage, ob es noch weitere einfache Gruppen \(\mathfrak{G}_{60}\) geben kann, wird durch folgende Betrachtung vorbereitet. Das einzelne Element \(S\) der Periode 2 erzeugt eine \(\mathfrak{G}_{2}\), die als eine unter 15 konjugierten Gruppen Normalteiler in einer \(\mathfrak{G}_{4}\) ist. Diese \(\mathfrak{G}_{4}\) enthält außer jener \(\mathfrak{G}_{2}\) noch zwei Elemente der Periode 2. Ist eines dieser Elemente \(T\), so ist das andere \(S\cdot T=U\). Da \(S\) und \(T\) vertauschbar sind und ebenso \(S\) und \(U\), so ist auch, wie man leicht zeigt, \(T\) mit \(U\) vertauschbar. Man gelangt also zu derselben \(\mathfrak{G}_{4}\), wenn man an \(T\) oder an \(U\) statt an \(S\) anknüpft: \emph{Die 15 Elemente der Periode 2 liefern zu je dreien vereint fünf konjugierte Abelsche Gruppen \(\mathfrak{G}_{4}\).}

Die einzelne \(\mathfrak{G}_{4}\) als eine unter fünf konjugierten Gruppen ist als Normalteiler in einer \(\mathfrak{G}_{12}\) enthalten. Wir wählen die aus 1, \(S\), \(T\), \(U\) bestehende \(\mathfrak{G}_{4}\) und nennen \(V\) ein weiteres Element der zugehörigen \(\mathfrak{G}_{12}\). Mit \(V\) ist zwar keines der Elemente \(S\), \(T\), \(U\) vertauschbar. Da aber \(V\cdot\mathfrak{G}_{4}\cdot V^{-1}=\mathfrak{G}_{4}\) ist, so werden die Elemente \(S\), \(T\), \(U\) durch Transformation mit \(V\) permutiert. Ist etwa \(V\cdot S\cdot V^{-1}=T\), so kann \(V\cdot T\cdot V^{-1}\) nicht gleich \(S\) sein, da sonst \(V\cdot U\cdot V^{-1}=U\) sein müßte. Man hat also:
\[V\cdot S\cdot V^{-1}=T,\quad V\cdot T\cdot V^{-1}=U,\quad V\cdot U\cdot V^{-1}=S,\]
woraus man leicht \(V^{3}\cdot S\cdot V^{-3}=S\) folgert. \(S^{3}\Sic{90}\) gehört also der \(\mathfrak{G}_{4}\) an und ist notwendig das Einheitselement, da in einer einfachen \(\mathfrak{G}_{60}\) kein Element der Periode 6 auftritt. Alle nicht in der \(\mathfrak{G}_{4}\) enthaltenen Elemente der \(\mathfrak{G}_{12}\) haben demnach die Periode 3: \emph{In jeder einfachen \(\mathfrak{G}_{60}\) gibt es ein System von fünf konjugierten Teilern \(\mathfrak{G}_{12}\), deren einzelner einen kommutativen Normalteiler \(\mathfrak{G}_{4}\) und übrigens vier zyklische \(\mathfrak{G}_{3}\) enthält.} Die einzelne Gruppe \(\mathfrak{G}_{3}\) kommt also immer in zwei Gruppen \(\mathfrak{G}_{12}\) vor.

Ist \(\mathfrak{G}_{12}\) eine erste der fünf Gruppen, und bedeutet weiterhin \(S\) wieder irgend ein Element der Periode 5, so ist \(\mathfrak{G}_{12}\) mit \(S\) nicht vertauschbar, da \(\mathfrak{G}_{12}\) nur mit den eigenen Elementen vertauschbar ist. Man folgert hieraus, daß die fünf Gruppen:
\[\EqKey{or-eq-857-3}\mathfrak{G}_{12},\quad S\cdot\mathfrak{G}_{12}\cdot S^{-1}=\mathfrak{G}_{12}',\quad S^{2}\cdot\mathfrak{G}_{12}\cdot S^{-2}=\mathfrak{G}_{12}'',\cdots,\quad S^{4}\cdot\mathfrak{G}_{12}\cdot S^{-4}=\mathfrak{G}_{12}^{(4)}\tag{3}\]
durchweg verschieden sind und also unser System der fünf konjugierten \(\mathfrak{G}_{12}\) darstellen. Wir transformieren jetzt die fünf Gruppen \(\mathfrak{G}_{12}\), \(\mathfrak{G}_{12}'\), \(\cdots\), \(\mathfrak{G}_{12}^{(4)}\) der Reihe nach durch die 60 Elemente \(S_{0}=1\), \(S_{1}\), \(S_{2}\), \(\cdots\), \(S_{59}\) der \(\mathfrak{G}_{60}\) und finden jedem Elemente entsprechend eine Permutation der fünf Gruppen. Keine zwei verschiedene Elemente \(S_{i}\) und \(S_{k}\) können die gleiche Permutation liefern. Es müßte sonst das von 1 verschiedene Element \(S_{i}^{-1}\cdot S_{k}\) die „identische“ Permutation liefern, also in allen \(\mathfrak{G}_{12}\) enthalten sein, während doch der Durchschnitt der fünf \(\mathfrak{G}_{12}\) allein aus der \(\mathfrak{G}_{1}\) besteht. Also werden wir zu 60 verschiedenen Permutationen der fünf Gruppen \Go{or-eq-857-3}{(3)} geführt.

\NFolio{FR1}{308}Transformiert man durch das Element \(S\) der Periode 5, so werden die Gruppen \Go{or-eq-857-3}{(3)} „zyklisch“ permutiert. Eine solche Permutation bei fünf Dingen ist nach \Go{or-f-FR1-49}{S. 49} eine „gerade“ Permutation. Transformieren wir durch ein Element \(T\) der Periode 2 aus \(\mathfrak{G}_{12}\) (das also in den anderen vier Gruppen nicht vorkommt), so wird \(\mathfrak{G}_{12}\) in sich übergeführt, während sich die vier übrigen \(\mathfrak{G}_{12}\) zu Paaren austauschen. Es handelt sich dabei wieder um eine „gerade“ Permutation. Transformieren wir durch ein Element \(U\) der Periode 3 aus \(\mathfrak{G}_{12}\), so kommt dies noch in einer zweiten, nicht aber in den drei letzten \(\mathfrak{G}_{12}\) vor. Also werden jene beiden \(\mathfrak{G}_{12}\) in sich selbst transformiert, während die drei letzten zyklisch permutiert werden. Wieder liegt eine gerade Permutation vor. Durch Wiederholung und Zusammensetzung der Elemente \(S\), \(T\), \(U\) kann man zur gesamten \(\mathfrak{G}_{60}\) gelangen, da es keinen Teiler der Ordnung \(2\cdot 3\cdot 5=30\) geben kann\Fn{Ein Teiler \(\mathfrak{G}_{30}\) wäre sein eigener Normalisator (vgl. \Go{or-f-FR1-289}{S. 289}) und also einer von zwei konjugierten Teilern. Nach dem Satze von Frobenius (\Go{or-f-FR1-295}{S. 295}) gibt es in der Gruppe \(\mathfrak{G}_{30}\) aber nur einen zyklischen Teiler \(\mathfrak{G}_{5}\), in den beiden \(\mathfrak{G}_{30}\) also nur zwei, während es doch sechs konjugierte \(\mathfrak{G}_{5}\) gibt.}. Im übernächsten Kapitel kommen wir ausführlich auf die Permutationsgruppen zurück. Vorgreifend notieren wir schon hier das Ergebnis: \emph{Die einfache \(\mathfrak{G}_{60}\) ist als Gruppe der 60 geraden Permutationen von fünf Dingen darstellbar.}

Aber wir betrachten hier einstweilen die Gruppen unabhängig von ihrer besonderen Darstellungsart und sehen also isomorphe Gruppen als nicht verschieden an. Für diesen Standpunkt gilt dann der Satz: \emph{Es gibt eine und nur eine einfache Gruppe \(\mathfrak{G}_{60}\) der Ordnung 60, die als „Ikosaedergruppe“ oder auch als Gruppe der geraden Permutationen von fünf Dingen darstellbar ist.}

Die beiden folgenden Fälle \(m=72\) und \(m=84\) sind leicht erledigt. Eine einfache \(\mathfrak{G}_{72}\) müßte nach dem Sylowschen Satze \((3k+1)\) konjugierte \(\mathfrak{G}_{9}\) enthalten, wo \((3k+1)\) ein von 1 verschiedener Teiler von 8 wäre. Also ist \(3k+1=4\), und man hätte vier konjugierte \(\mathfrak{G}_{9}\). Die einzelne Gruppe \(\mathfrak{G}_{9}\) wäre also Normalteiler in einer \(\mathfrak{G}_{18}\). Indem man die vier Nebengruppen \(\mathfrak{G}_{18}\), \(\mathfrak{G}_{18}\cdot U_{1}\), \(\mathfrak{G}_{18}\cdot U_{2}\), \(\mathfrak{G}_{18}\cdot U_{3}\) mit allen 72 Elementen der \(\mathfrak{G}_{72}\) multipliziert, tritt bereits ein Widerspruch auf. Die 72 entstehenden Permutationen müßten wegen der Einfachheit der Gruppe durchweg verschieden sein; aber wir haben bei vier Dingen nur 24 Permutationen. Ebenso leicht erkennt man die Unmöglichkeit einer einfachen \(\mathfrak{G}_{84}\). Hier müßten \((7k+1)\) konjugierte \(\mathfrak{G}_{7}\) auftreten, wo \((7k+1)\) ein von 1 verschiedener Teiler von 12 ist. Ein solcher Teiler existiert nicht.

Der Fall \(m=90\) macht etwas mehr Mühe. Nach dem Sylowschen Satze von \Go{or-f-FR1-294}{S. 294} müßte eine einfache \(\mathfrak{G}_{90}\) sechs konjugierte zyklische Teiler \(\mathfrak{G}_{5}\) enthalten, deren einzelner als Normalisator eine \(\mathfrak{G}_{15}\) hätte. Da die \(\mathfrak{G}_{15}\) nach dem Satze von Frobenius nur einen Teiler \(\mathfrak{G}_{5}\) enthält, so hat man gleichfalls sechs konjugierte \(\mathfrak{G}_{15}\). Ist \(S\) das erzeugende Element der \(\mathfrak{G}_{5}\) in einer ersten \(\mathfrak{G}_{15}\) und \(T\) ein nach dem Sylowschen Satze von \Go{or-f-FR1-291}{S. 291} in \(\mathfrak{G}_{15}\) auftretendes Element der Periode 3, so muß, da \(T\cdot\mathfrak{G}_{5}\cdot T^{-1}=\mathfrak{G}_{5}\) ist, eine Gleichung:
\[T\cdot S\cdot T^{-1}=S^{a}\] \NFolio{FR1}{309}gelten, wo \(a\) eine der Zahlen 1, 2, 3, 4 ist. Hieraus folgt leicht:
\[T^{3}\cdot S\cdot T^{-3}=S^{a^{3}},\]
und da \(T^{3}=1\) ist, so gilt \(a^{3}\equiv 1 \pmod{5}\). Nach dem Fermatschen Lehrsatze ist aber \(a^{4}\equiv 1 \pmod{5}\), so daß \(a=1\) gilt und also \(S\) und \(T\) vertauschbar sind. Es ist nun \(S\cdot T\) ein von 1 verschiedenes Element der \(\mathfrak{G}_{15}\), das die Bedingungen befriedigt:
\[\begin{aligned}(S\cdot T)^{3}&=S^{3}\cdot T^{3}=S^{3}\neq 1,\\ (S\cdot T)^{5}&=S^{5}\cdot T^{5}=T^{2}\neq 1.\end{aligned}\]
\(S\cdot T\) hat weder die Periode 3 noch die Periode 5; die Periode von \(S\cdot T\) ist also 15, so daß in der \(\mathfrak{G}_{90}\) sechs konjugierte zyklische \(\mathfrak{G}_{15}\) enthalten sein müßten. Jede \(\mathfrak{G}_{15}\) enthält acht Elemente der Periode 15 (den 8 gegen 15 teilerfremden Zahlklassen \(\mkern-8mu\mon{15}\) entsprechend), und keine zwei \(\mathfrak{G}_{15}\) können eines dieser Elemente gemein haben, so daß wir 48 Elemente der Periode 15 antreffen. Dazu kommen, von den \(\mathfrak{G}_{5}\) herrührend, 24 Elemente der Periode 5. Weiter enthält jede \(\mathfrak{G}_{15}\) eine \(\mathfrak{G}_{3}\). Wäre die einzelne \(\mathfrak{G}_{3}\) in zwei \(\mathfrak{G}_{15}\) enthalten, so hätten wir nur drei konjugierte \(\mathfrak{G}_{3}\), und die einzelne wäre Normalteiler in einer \(\mathfrak{G}_{30}\). Die übliche, an die Nebengruppen \(\mathfrak{G}_{30}\), \(\mathfrak{G}_{30}\cdot U_{1}\), \(\mathfrak{G}_{30}\cdot U_{2}\) anknüpfende Betrachtung zeigt, daß dies unmöglich ist. Noch weniger kann die einzelne \(\mathfrak{G}_{3}\) in drei \(\mathfrak{G}_{15}\) oder gar in allen enthalten sein. Also haben wir sechs konjugierte \(\mathfrak{G}_{3}\), die 12 Elemente der Periode 3 liefern. Zusammen mit dem Einheitselemente liefern die \(\mathfrak{G}_{15}\) im ganzen \(1+12+24+48=85\) Elemente, so daß nur noch fünf verfügbar sind.

Diese letzten fünf Elemente müßten die Periode 2 haben. In der \(\mathfrak{G}_{90}\) muß nämlich eine ungerade Anzahl solcher Elemente auftreten. Diese Anzahl kann aber nicht gleich 1 oder 3 sein. Im ersten Falle wäre ein Normalteiler \(\mathfrak{G}_{2}\) vorhanden; im zweiten Falle würde man auf die Existenz einer \(\mathfrak{G}_{30}\) schließen, die aber, wie wir eben sahen, nicht vorkommen kann.

Aus dem Sylowschen Satze von \Go{or-f-FR1-294}{S. 294} würde endlich die Existenz von zehn konjugierten \(\mathfrak{G}_{9}\) folgen, deren einzelne vier von den sechs \(\mathfrak{G}_{3}\) enthalten würde, da Elemente der Periode 9 nicht auftreten. Hier kommt ein Widerspruch zutage. Kommt nämlich die einzelne \(\mathfrak{G}_{3}\) in \(\nu\) Gruppen \(\mathfrak{G}_{9}\) vor, so haben wir \(10\cdot 4:\nu\) konjugierte \(\mathfrak{G}_{3}\), und diese Zahl kann nicht gleich 6 sein. Also ist die Annahme einer einfachen \(\mathfrak{G}_{90}\) unhaltbar, und damit ist jede \(\mathfrak{G}_{90}\) als metazyklisch erkannt.

Ganz einfach ist wieder der Fall \(m=100\). Nach dem Sylowschen Satze hat nämlich jede \(\mathfrak{G}_{100}\) einen Normalteiler \(\mathfrak{G}_{25}\) und ist deshalb zusammengesetzt und metazyklisch.

Die \Go{or-f-FR1-303}{S. 303} genannte erste Höldersche Arbeit bezieht sich auch noch auf das zweite Hundert der Ordnungszahlen. Hier hat sich gleichfalls nur eine einzige einfache Gruppe gefunden, nämlich eine \(\mathfrak{G}_{168}\) der Ordnung 168. Daneben freilich tritt eine zusammengesetzte, aber nicht metazyklische \(\mathfrak{G}_{120}\) auf, die als Gruppe der 120 Permutationen von fünf Dingen darstellbar ist und die einfache \(\mathfrak{G}_{60}\) als Normalteiler enthält.

\NFolio{FR1}{310}Die Hölderschen Untersuchungen sind durch \Sp{Cole} auf die drei nächsten Hunderte und dann weiter bis zur Ordnung 660 ausgedehnt\Fn{Vgl. dessen Abhandlungen „Simple groups from order 201 to order 500“ sowie „Simple groups as far as order 660“ im Amer. Journ. of Math., Bd. 14 u. 15 (1892 u. 1893).}. Bis zur Ordnung 500 hat sich nur eine einzige einfache Gruppe gefunden, nämlich eine \(\mathfrak{G}_{360}\), die als Gruppe der geraden Permutationen von sechs Dingen darstellbar ist. Die nächsten bekannt gewordenen einfachen Gruppen sind dann eine \(\mathfrak{G}_{504}\) und eine \(\mathfrak{G}_{660}\). Alle diese Gruppen:
\[\mathfrak{G}_{60},\quad \mathfrak{G}_{168},\quad \mathfrak{G}_{360},\quad \mathfrak{G}_{504},\quad \mathfrak{G}_{660},\quad \cdots\]
haben für den Fortgang unserer algebraischen Betrachtungen das größte Interesse; sie werden im Mittelpunkte der Untersuchungen des zweiten Bandes stehen.

\selectlanguage{german}\frenchspacing
\UnitStart{3.2}{PART THREE, CHAPTER 2}{3.2. Abelsche Gruppen}
\Source{Braunschweig: Vieweg, 1924, pp.~310--328}
\PaperTitle{Zweites Kapitel.\NL Abelsche Gruppen.}
\Head{\SecKey{3.2-s1}\HeadMark{3.2-h867}{§ 1. Metazyklischer Charakter der Abelschen Gruppen}§ 1. Metazyklischer Charakter der Abelschen Gruppen.}
Eine Gruppe \(\mathfrak{G}_{m}\) sollte eine Abelsche oder kommutative Gruppe heißen, wenn je zwei ihrer Elemente miteinander vertauschbar sind. Eine Abelsche Gruppe besteht nur aus isolierten Elementen (vgl. \Go{or-f-FR1-288}{S. 288}), und jeder ihrer Teiler ist ein Normalteiler. Sind \(S_{1}\), \(S_{2}\), \(\cdots\), \(S_{k}\) irgendwelche Elemente aus \(\mathfrak{G}_{m}\) der Perioden \(\nu_{1}\), \(\nu_{2}\), \(\cdots\), \(\nu_{k}\), so ist die Periode von \(S_{1}\cdot S_{2}\cdots S_{k}\) ein Teiler des kleinsten gemeinschaftlichen Vielfachen \(v\) der \(\nu_{1}\), \(\nu_{2}\), \(\cdots\), \(\nu_{k}\). Man hat nämlich offenbar die Gleichung:
\[(S_{1}\cdot S_{2}\cdots S_{k})^{v}=S_{1}^{v}\cdot S_{2}^{v}\cdots S_{k}^{v}=1.\]

Es seien \(\mathfrak{G}_{\mu_{1}}\), \(\mathfrak{G}_{\mu_{2}}\), \(\cdots\), \(\mathfrak{G}_{\mu_{i}}\) jetzt irgendwelche Teiler von \(\mathfrak{G}_{m}\), und es seien je zwei unter den \(i\) Zahlen \(\mu_{1}\), \(\mu_{2}\), \(\cdots\), \(\mu_{i}\) gegeneinander teilerfremd. Unter dem Produkte \(\mathfrak{G}_{\mu_{1}}\cdot\mathfrak{G}_{\mu_{2}}\cdots\mathfrak{G}_{\mu_{i}}\) verstehen wir nach \Go{or-f-FR1-285}{S. 285} die Gruppe aller Elemente, die als symbolische Produkte irgendwelcher Elemente der \(\mathfrak{G}_{\mu_{1}}\), \(\mathfrak{G}_{\mu_{2}}\), \(\cdots\), \(\mathfrak{G}_{\mu_{i}}\) gewinnbar sind. Da für jedes solche Produkt das kommutative Gesetz gilt, so können wir die \(\mathfrak{G}_{\mu_{1}}\) angehörenden Faktoren zuerst anordnen, dann die von \(\mathfrak{G}_{\mu_{2}}\) folgen lassen usw. Man kann demnach auch jedes Element des Produktes \(\mathfrak{G}_{\mu_{1}}\cdot\mathfrak{G}_{\mu_{2}}\cdots\mathfrak{G}_{\mu_{i}}\) in der Gestalt \(S_{1}\cdot S_{2}\cdots S_{i}\) ansetzen, wo die Faktoren \(S_{1}\), \(S_{2}\), \(\cdots\), \(S_{i}\) bzw. den Gruppen \(\mathfrak{G}_{\mu_{1}}\), \(\mathfrak{G}_{\mu_{2}}\), \(\cdots\), \(\mathfrak{G}_{\mu_{i}}\) angehören. Das Produkt \(\mathfrak{G}_{\mu_{1}}\cdot\mathfrak{G}_{\mu_{2}}\cdots\mathfrak{G}_{\mu_{i}}\) kann demnach höchstens \(\mu_{1}\cdot\mu_{2}\cdots\mu_{i}\) verschiedene Elemente aufweisen. Aber die Ordnung der Gruppe \(\mathfrak{G}_{\mu_{1}}\cdot\mathfrak{G}_{\mu_{2}}\cdots\mathfrak{G}_{\mu_{i}}\), die doch jede der Gruppen \(\mathfrak{G}_{\mu_{1}}\), \(\mathfrak{G}_{\mu_{2}}\), \(\cdots\), \(\mathfrak{G}_{\mu_{i}}\) als Teiler enthält, muß durch jede der Zahlen \(\mu_{1}\), \(\mu_{2}\), \(\cdots\), \(\mu_{i}\) teilbar sein, also auch durch ihr Produkt \(\mu_{1}\cdot\mu_{2}\cdots\mu_{i}\), da je zwei der Zahlen \(\mu\) \NFolio{FR1}{311}teilerfremd sind. Es gilt also der Satz: \emph{Sind \(\mathfrak{G}_{\mu_{1}}\), \(\mathfrak{G}_{\mu_{2}}\), \(\cdots\), \(\mathfrak{G}_{\mu_{i}}\) Teiler der Abelschen Gruppe \(\mathfrak{G}_{m}\), und sind je zwei unter den \(i\) Zahlen \(\mu\) teilerfremd, so ist das Produkt \(\mathfrak{G}_{\mu_{1}}\cdot\mathfrak{G}_{\mu_{2}}\cdots\mathfrak{G}_{\mu_{i}}\) eine Gruppe der Ordnung \(\mu_{1}\cdot\mu_{2}\cdots\mu_{i}\).}

Es sei nun die Primfaktorenzerlegung der Ordnung \(m\) durch:
\[m=p_{1}^{n_{1}}\cdot p_{2}^{n_{2}}\cdots p_{\nu}^{n_{\nu}}\tag{1}\]
gegeben. Dann gibt es nach dem Sylowschen Satze (\Go{or-f-FR1-291}{S. 291}) in der \(\mathfrak{G}_{m}\) \(\nu\) Gruppen
\[\EqKey{or-eq-870-2}\mathfrak{G}_{p_{1}^{n_{1}}},\quad \mathfrak{G}_{p_{2}^{n_{2}}},\quad \cdots,\quad \mathfrak{G}_{p_{\nu}^{n_{\nu}}}.\tag{2}\]
Aus dem eben aufgestellten Satze ergibt sich dann der folgende: Die gesamte Abelsche Gruppe \(\mathfrak{G}_{m}\) ist als Produkt der \(\nu\) Gruppe\Sic{91} \Go{or-eq-870-2}{(2)} in der Gestalt darstellbar:
\[\mathfrak{G}_{m}=\mathfrak{G}_{p_{1}^{n_{1}}}\cdot\mathfrak{G}_{p_{2}^{n_{2}}}\cdots\mathfrak{G}_{p_{\nu}^{n_{\nu}}}.\tag{3}\]

Es sei \(\mathfrak{G}_{p^{n}}\) irgend eine unter den Gruppen \Go{or-eq-870-2}{(2)}. In ihr ist nach dem Sylowschen Satze (\Go{or-f-FR1-291}{S. 291}) ein Teiler \(\mathfrak{G}_{p^{n-1}}\) enthalten. Dieser liefert, mit den übrigen \((\nu-1)\) Gruppen \Go{or-eq-870-2}{(2)} multipliziert, einen Teiler \(\mathfrak{G}_{\frac{m}{p}}\) von \(\mathfrak{G}_{m}\), der, wie alle Teiler, ein Normalteiler ist. \emph{Ist \(p\) ein Primteiler der Ordnung \(m\) der Abelschen Gruppe \(\mathfrak{G}_{m}\), so gibt es in \(\mathfrak{G}_{m}\) einen Normalteiler \(\mathfrak{G}_{\frac{m}{p}}\) des primzahligen Index \(p\).}

Da jeder Teiler einer Abelschen Gruppe wieder eine solche Gruppe darstellt, so gelangt man durch wiederholte Anwendung dieses Satzes zu einer Kompositionsreihe, deren Indexreihe aus lauter Primzahlen besteht. Wir gelangen also zu dem bereits \Go{or-f-FR1-287}{S. 287} aufgestellten Satze zurück: \emph{Jede Abelsche Gruppe \(\mathfrak{G}_{m}\) ist metazyklisch und hat als Indexreihe die gesamten in \(m\) aufgehenden Primfaktoren, jeden in der richtigen Vielfachheit gezählt.}

\Head{\SecKey{3.2-s2}\HeadMark{3.2-h873}{§ 2. Basis einer Abelschen Gruppe}§ 2. Basis einer Abelschen Gruppe.}
Die Abelsche Gruppe \(\mathfrak{G}_{m}\) war soeben als Produkt ihrer \(\nu\) Teiler \(\mathfrak{G}_{p_{1}^{n_{1}}}\), \(\mathfrak{G}_{p_{2}^{n_{2}}}\), \(\cdots\) dargestellt. Sind \(S_{1}'\), \(S_{1}''\), \(S_{1}'''\), \(\cdots\) die Elemente von \(\mathfrak{G}_{p_{1}^{n_{1}}}\), ebenso \(S_{2}'\), \(S_{2}''\), \(S_{2}'''\), \(\cdots\) die von \(\mathfrak{G}_{p_{2}^{n_{2}}}\) usw., so ist jedes Element \(S\) von \(\mathfrak{G}_{m}\) auf eine und nur eine Art als Produkt:
\[\EqKey{or-eq-874-1}S=S_{1}^{(i_{1})}\cdot S_{2}^{(i_{2})}\cdot S_{3}^{(i_{3})}\cdots\tag{1}\]
darstellbar. Dieser Ansatz ist einer wichtigen Weiterentwicklung fähig. \emph{Man kann nämlich die Abelsche Gruppe \(\mathfrak{G}_{m}\) als Produkt einer gewissen Anzahl „zyklischer“ Gruppen \(\mathfrak{G}_{l_{1}}\), \(\mathfrak{G}_{l_{2}}\), \(\cdots\), \(\mathfrak{G}_{l_{k}}\) darstellen:}
\[\mathfrak{G}_{m}=\mathfrak{G}_{l_{1}}\cdot\mathfrak{G}_{l_{2}}\cdots\mathfrak{G}_{l_{k}},\tag{2}\]
\emph{wobei die Gesamtordnung \(m\) das Produkt \(l_{1}\cdot l_{2}\cdots l_{k}\) der Ordnungen der zyklischen Gruppen ist.} Es seien \(S_{1}\), \(S_{2}\), \(\cdots\), \(S_{k}\) erzeugende Elemente dieser zyklischen Gruppen. Dann können wir den eben aufgestellten Satz auch so aussprechen: \emph{Die \(l_{1}\cdot l_{2}\cdots l_{k}\) Produkte:}
\[S_{1}^{\lambda_{1}}\cdot S_{2}^{\lambda_{2}}\cdots S_{k}^{\lambda_{k}},\tag{3}\] \NFolio{FR1}{312}\emph{zu bilden für alle Kombinationen der die Zahlenreihen:}
\[\lambda_{1}=0,1,2,\cdots,l_{1}-1;\quad \lambda_{2}=0,1,2,\cdots,l_{2}-1;\quad \cdots;\quad \lambda_{k}=0,1,2,\cdots,l_{k}-1\]
\emph{durchlaufenden Exponenten, liefern alle Elemente von \(\mathfrak{G}_{m}\) und jedes nur einmal.} Gibt es ein solches System von Elementen \(S_{1}\), \(S_{2}\), \(\cdots\), \(S_{k}\), so sagt man, es bilde eine „\emph{Basis}“ der Gruppe \(\mathfrak{G}_{m}\); symbolisch möge diese Basis durch \((S_{1},\penalty300 S_{2},\penalty300 \cdots,\penalty300 S_{k})\) bezeichnet werden.

Wenn es gelingt, den Beweis der Existenz einer Basis für eine Abelsche Gruppe \(\mathfrak{G}_{p^{n}}\), deren Ordnung eine Primzahlpotenz ist, zu führen, so gelten die aufgestellten Sätze für jede \(\mathfrak{G}_{m}\). Indem man nämlich in \Go{or-eq-874-1}{(1)} die \(p_{1}^{n_{1}}\) Elemente \(S_{1}^{(i_{1})}\) durch eine Basis der \(\mathfrak{G}_{p_{1}^{n_{1}}}\) darstellt, mit den \(S_{2}^{(i_{2})}\) ebenso verfährt usw., gelangt man offenbar durch Zusammenstellung der Basen aller Einzelgruppen \(\mathfrak{G}_{p_{1}^{n_{1}}}\), \(\mathfrak{G}_{p_{2}^{n_{2}}}\), \(\cdots\) zu einer Basis von \(\mathfrak{G}_{m}\).

Um nun für eine Abelsche Gruppe \(\mathfrak{G}_{p^{n}}\) eine Basis zu bilden, wählen wir aus der Gruppe ein Element \(S_{1}\) von möglichst großer Periode \(\mu_{1}\) aus, die natürlich eine Potenz von \(p\) ist. \(S_{1}\) erzeugt eine zyklische Gruppe \(\mathfrak{G}_{\mu_{1}}\). Ist \(\mathfrak{G}_{p^{n}}\) durch die \(\mathfrak{G}_{\mu_{1}}\) bereits erschöpft, so haben wir in \((S_{1})\) eine Basis für die \(\mathfrak{G}_{p^{n}}\) gewonnen und nennen diese Basis „\emph{eingliedrig}“. Anderenfalls bleiben nach Fortnahme von \(\mathfrak{G}_{\mu_{1}}\) noch Elemente der \(\mathfrak{G}_{p^{n}}\) verfügbar; wir wollen solche noch verfügbaren Elemente hier und weiterhin immer mit \(T\) bezeichnen.

Die Periode jedes noch verfügbaren Elementes \(T\) ist ein Teiler von \(\mu_{1}\), da sie eine Potenz von \(p\) ist und die Periode \(\mu_{1}\) von \(S_{1}\) nicht übertrifft:
\[\EqKey{or-eq-877-4}T^{\mu_{1}}=1.\tag{4}\]
Unter den Potenzen \(T\), \(T^{2}\), \(\cdots\) sei \(T^{\mu_{2}}\) die niederste, die in \(\mathfrak{G}_{\mu_{1}}\) enthalten ist; dann ist jedenfalls \(\mu_{2}\leqq\mu_{1}\). Die \(\mu_{2}\) Nebengruppen:
\[\mathfrak{G}_{\mu_{1}},\quad \mathfrak{G}_{\mu_{1}}\cdot T,\quad \mathfrak{G}_{\mu_{1}}\cdot T^{2},\quad \cdots,\quad \mathfrak{G}_{\mu_{1}}\cdot T^{\mu_{2}-1}\]
sind dann alle verschieden und liefern zusammengenommen (wegen des kommutativen Charakters aller vorliegenden Elemente) eine Gruppe:
\[\EqKey{or-eq-877-5}\mathfrak{G}_{\mu_{1}\cdot\mu_{2}}=\mathfrak{G}_{\mu_{1}}+\mathfrak{G}_{\mu_{1}}\cdot T+\mathfrak{G}_{\mu_{1}}\cdot T^{2}+\cdots+\mathfrak{G}_{\mu_{1}}\cdot T^{\mu_{2}-1}\tag{5}\]
der Ordnung \(\mu_{1}\cdot\mu_{2}\), so daß auch \(\mu_{2}\) eine Potenz von \(p\) ist. Wir wählen nun \(T\) so aus, daß \(\mu_{2}\) möglichst groß ausfällt. Dann ist der Exponent \(\mu_{2}\) jedes noch verfügbaren Elementes \(T\) als Potenz von \(p\) ein Teiler dieses maximalen Exponenten \(\mu_{2}\), so daß auch mit diesem letzteren Exponenten jedes noch verfügbare \(T\) eine in \(\mathfrak{G}_{\mu_{1}}\) enthaltene Potenz \(T^{\mu_{2}}\) liefert.

Es sei nun insbesondere für das ausgewählte \(T\) mit dem maximalen \(\mu_{2}\):
\[T^{\mu_{2}}=S_{1}^{a_{1}}.\tag{6}\]
Dann folgt, da \(\mu_{2}\) ein Teiler von \(\mu_{1}\) ist, durch Erheben zur \(\left(\frac{\mu_{1}}{\mu_{2}}\right)^{\text{ten}}\) Potenz mit Rücksicht auf \Go{or-eq-877-4}{(4)}:
\[1=T^{\mu_{1}}=S_{1}^{\frac{a_{1}\mu_{1}}{\mu_{2}}}.\] \NFolio{FR1}{313}Also ist der Exponent von \(S_{1}\) ein Vielfaches der Periode \(\mu_{1}\) von \(S_{1}\), so daß \(\mu_{2}\) in \(a_{1}\) aufgeht. Hiernach ist:
\[S_{1}^{-\frac{a_{1}}{\mu_{2}}}\cdot T=S_{2}\tag{7}\]
ein Element der Periode \(\mu_{2}\), das wir an Stelle von \(T\) zur Bildung der Gruppe \Go{or-eq-877-5}{(5)} benutzen können:
\[\mathfrak{G}_{\mu_{1}\cdot\mu_{2}}=\mathfrak{G}_{\mu_{1}}+\mathfrak{G}_{\mu_{1}}\cdot S_{2}+\mathfrak{G}_{\mu_{1}}\cdot S_{2}^{2}+\cdots+\mathfrak{G}_{\mu_{1}}\cdot S^{\mu_{2}-1}\Sic{92}.\tag{8}\]
Diese Gruppe besitzt die „zweigliedrige“ Basis \((S_{1},S_{2})\).

Gilt auch jetzt noch \(p^{n}>\mu_{1}\cdot\mu_{2}\), so bleiben noch Elemente \(T\) verfügbar, deren einzelnes in \(T^{\mu_{2}}\) ein Element von \(\mathfrak{G}_{\mu_{1}}\) liefert. Unter den Potenzen \(T\), \(T^{2}\), \(\cdots\) sei jetzt \(T^{\mu_{3}}\) die niederste, die in \(\mathfrak{G}_{\mu_{1}\cdot\mu_{2}}\) enthalten ist; dann ist sicher \(\mu_{3}\leqq\mu_{2}\). Wir bilden die Gruppe:
\[\EqKey{or-eq-879-9}\mathfrak{G}_{\mu_{1}\cdot\mu_{2}\cdot\mu_{3}}=\mathfrak{G}_{\mu_{1}\cdot\mu_{2}}+\mathfrak{G}_{\mu_{1}\cdot\mu_{2}}\cdot T+\mathfrak{G}_{\mu_{1}\cdot\mu_{2}}\cdot T^{2}+\cdots+\mathfrak{G}_{\mu_{1}\cdot\mu_{2}}\cdot T^{\mu_{3}-1},\tag{9}\]
deren Ordnung in \(p^{n}\) aufgeht, so daß auch \(\mu_{3}\) eine Potenz von \(p\) ist. Wir wählen \(T\) so aus, daß \(\mu_{3}\) möglichst groß ausfällt. Der Exponent \(\mu_{3}\) jedes noch verfügbaren \(T\) ist dann ein Teiler dieses maximalen \(\mu_{3}\), so daß für dieses \(\mu_{3}\) jedes \(T\) eine in \(\mathfrak{G}_{\mu_{1}\cdot\mu_{2}}\) enthaltene Potenz \(T^{\mu_{3}}\) liefert.

Es sei nun insbesondere für das ausgewählte \(T\) mit dem maximalen \(\mu_{3}\):
\[T^{\mu_{3}}=S_{1}^{a_{1}}\cdot S_{2}^{a_{2}}.\tag{10}\]
Durch Erheben zur ganzzahligen Potenz \(\frac{\mu_{2}}{\mu_{3}}\) folgt:
\[T^{\mu_{2}}=S_{1}^{\frac{a_{1}\mu_{2}}{\mu_{3}}}\cdot S_{2}^{\frac{a_{2}\mu_{2}}{\mu_{3}}}.\]
Hier muß, da \(T^{\mu_{2}}\) in \(\mathfrak{G}_{\mu_{1}}\) enthalten ist, der Exponent des letzten Faktors rechts durch \(\mu_{2}\) und also \(a_{2}\) durch \(\mu_{3}\) teilbar sein. Weiter ist:
\[T^{\mu_{2}}=S_{1}^{\frac{a_{1}\mu_{2}}{\mu_{3}}},\quad 1=T^{\mu_{1}}=S_{1}^{\frac{a_{1}\mu_{1}}{\mu_{3}}},\]
woraus wir folgern, daß auch \(a_{1}\) durch \(\mu_{3}\) teilbar ist. Hiernach ist:
\[S_{1}^{-\frac{a_{1}}{\mu_{3}}}\cdot S_{2}^{-\frac{a_{2}}{\mu_{3}}}\cdot T=S_{3}\tag{11}\]
ein Element der Periode \(\mu_{3}\), das wir an Stelle von \(T\) zur Bildung der Gruppe \Go{or-eq-879-9}{(9)} benutzen können:
\[\mathfrak{G}_{\mu_{1}\cdot\mu_{2}\cdot\mu_{3}}=\mathfrak{G}_{\mu_{1}\cdot\mu_{2}}+\mathfrak{G}_{\mu_{1}\cdot\mu_{2}}\cdot S_{3}+\mathfrak{G}_{\mu_{1}\cdot\mu_{2}}\cdot S_{3}^{2}+\cdots+\mathfrak{G}_{\mu_{1}\cdot\mu_{2}}\cdot S_{3}^{\mu_{3}-1}.\tag{12}\]
Diese Gruppe besitzt die dreigliedrige Basis \((S_{1},S_{2},S_{3})\).

Ist die \(\mathfrak{G}_{p^{n}}\) auch jetzt noch nicht erschöpft, so steht der Fortführung der Betrachtung nichts im Wege. Man sucht unter den noch verfügbaren Elementen ein \(T\), von dem eine möglichst hohe Potenz \(T^{\mu_{4}}\) in \(\mathfrak{G}_{\mu_{1}\cdot\mu_{2}\cdot\mu_{3}}\) enthalten ist:
\[\EqKey{or-eq-881-13}T^{\mu_{4}}=S_{1}^{a_{1}}\cdot S_{2}^{a_{2}}\cdot S_{3}^{a_{3}}.\tag{13}\]
Dann ist \(\mu_{4}\leqq\mu_{3}\) und Potenz von \(p\), und es ist die \(\mu_{4}^{\text{te}}\) Potenz jedes noch verfügbaren \(T\) in \(\mathfrak{G}_{\mu_{1}\cdot\mu_{2}\cdot\mu_{3}}\) enthalten.

\NFolio{FR1}{314}Aus \Go{or-eq-881-13}{(13)} folgt:
\[T^{\mu_{3}}=S_{1}^{\frac{a_{1}\mu_{3}}{\mu_{4}}}\cdot S_{2}^{\frac{a_{2}\mu_{3}}{\mu_{4}}}\cdot S_{3}^{\frac{a_{3}\mu_{3}}{\mu_{4}}},\]
so daß, da \(T^{\mu_{3}}\) in \(\mathfrak{G}_{\mu_{1}\cdot\mu_{2}}\) enthalten ist, \(a_{3}\) durch \(\mu_{4}\) teilbar ist. Wie oben findet man auch in \(a_{2}\) und \(a_{1}\) Multipla von \(\mu_{4}\), und man hat demnach in:
\[S_{1}^{-\frac{a_{1}}{\mu_{4}}}\cdot S_{2}^{-\frac{a_{2}}{\mu_{4}}}\cdot S_{3}^{-\frac{a_{3}}{\mu_{4}}}\cdot T=S_{4}\tag{14}\]
ein Element der Periode \(\mu_{4}\), das in \((S_{1},\penalty300 S_{2},\penalty300 S_{3},\penalty300 S_{4})\) eine Basis für eine wie oben zu bildende Gruppe liefert.

Diese Betrachtung ist bis zur Erschöpfung der Gruppe \(\mathfrak{G}_{p^{n}}\) fortzusetzen. Die Richtigkeit der aufgestellten Sätze ist damit ersichtlich. Insbesondere notieren wir noch den Satz: \emph{Man kann für jede Abelsche Gruppe \(\mathfrak{G}_{m}\) eine Basis \((S_{1},\penalty300 S_{2},\penalty300 \cdots,\penalty300 S_{k})\) in der Art auswählen, daß die Perioden der Elemente \(S_{1}\), \(S_{2}\), \(\cdots\), \(S_{k}\) durchweg Primzahlpotenzen sind.}

\Head{\SecKey{3.2-s3}\HeadMark{3.2-h884}{§ 3. Invarianten einer Abelschen Gruppe}§ 3. Invarianten einer Abelschen Gruppe.}
Die Abelsche Gruppe \(\mathfrak{G}_{m}\) habe die Basis \((S_{1},\penalty300 S_{2},\penalty300 \cdots,\penalty300 S_{k})\), und es seien \(l_{1}\), \(l_{2}\), \(\cdots\), \(l_{k}\) die Perioden der Elemente dieser Basis. Man erhält dann alle Elemente \(U\) von \(\mathfrak{G}_{m}\) in der Gestalt:
\[\EqKey{or-eq-885-1}U=S_{1}^{\lambda_{1}}\cdot S_{2}^{\lambda_{2}}\cdots S_{k}^{\lambda_{k}},\tag{1}\]
wo \(\lambda_{1}\) die Zahlen 0, 1, 2, \(\cdots\), \(l_{1}-1\) zu durchlaufen hat, \(\lambda_{2}\) die Zahlen 0, 1, 2, \(\cdots\), \(l_{2}-1\) usw. Man sagt, der einzelne Exponent \(\lambda_{i}\) durchlaufe „ein volles Restsystem modulo \(l_{i}\)“\Fn{Die Zahlen 0, 1, 2, \(\cdots\), \(l_{i-1}\Sic{93}\) sind die kleinsten „Reste“ bei Division der positiven ganzen Zahlen durch \(l_{i}\).}. Irgend zwei Produkte:
\[S_{1}^{\mu_{1}}\cdot S_{2}^{\mu_{2}}\cdots S_{k}^{\mu_{k}},\quad S_{1}^{\nu_{1}}\cdot S_{2}^{\nu_{2}}\cdots S_{k}^{\nu_{k}}\]
stellen stets und nur dann das gleiche Element dar, wenn \(\mu_{1}\equiv\nu_{1} \pmod{l_{1}}\), \(\mu_{2}\equiv\nu_{2} \pmod{l_{2}}\) usw. zutrifft. Das Element:
\[T=S_{1}\cdot S_{2}\cdots S_{k}\tag{2}\]
hat hiernach als Periode das kleinste gemeinschaftliche Vielfache \(v\) der Zahlen \(l_{1}\), \(l_{2}\), \(\cdots\), \(l_{k}\). Sind je zwei dieser Zahlen \(l\) teilerfremd, so ist \(v\) gleich ihrem Produkte \(m\). Dann ist \(\mathfrak{G}_{m}\) zyklisch und auch durch die eingliedrige Basis \((T)\) darstellbar.

Für die einzelne Abelsche Gruppe kann es hiernach verschiedenartige Basen geben, und es entsteht die Frage, ob sich gemeinsame und also für die Gruppe \(\mathfrak{G}_{m}\) selbst charakteristische Eigenschaften ihrer verschiedenen Basen angeben lassen. Um solche Eigenschaften aufzufinden, nehmen wir an, daß \(\mathfrak{G}_{m}\) neben \((S_{1},\penalty300 S_{2},\penalty300 \cdots,\penalty300 S_{k})\) eine zweite Basis \((T_{1},\penalty300 T_{2},\penalty300 \cdots,\penalty300 T_{h})\) habe, wo die Perioden dieser Elemente \(T\) durch \(i_{1}\), \(i_{2}\), \(\cdots\), \(i_{h}\) bezeichnet sein mögen. Die Elemente \(U\) der \(\mathfrak{G}_{m}\) sind dann auch in der Gestalt:
\[U=T_{1}^{\iota_{1}}\cdot T_{2}^{\iota_{2}}\cdots T_{h}^{\iota_{h}}\tag{3}\]
darstellbar, wo \(\iota_{1}\) ein volles Restsystem \(\mkern-8mu\mon{i_{1}}\) durchläuft, \(\iota_{2}\) ein solches \(\mkern-8mu\mon{i_{2}}\) usw.

\NFolio{FR1}{315}Es sei nun \(r\) irgend ein Teiler der Gruppenordnung \(m\). Zwei Elemente der \(\mathfrak{G}_{m}\), die sich als \(r^{\text{te}}\) Potenzen \(U_{1}^{r}\), \(U_{2}^{r}\) von Elementen der Gruppe darstellen lassen, geben zusammengesetzt in \(U_{1}^{r}\cdot U_{2}^{r}=(U_{1}\cdot U_{2})^{r}\) wieder ein solches Element. Alle Elemente, die sich als \(r^{\text{te}}\) Potenzen von Elementen der \(\mathfrak{G}_{m}\) darstellen lassen, bilden demnach einen Teiler \(\mathfrak{G}_{\mu}\) der \(\mathfrak{G}_{m}\). Zur Bestimmung der Ordnung \(\mu\) dieses Teilers ziehen wir zunächst die Basis \((S_{1},\penalty300 S_{2},\penalty300 \cdots,\penalty300 S_{k})\) heran. Aus \Go{or-eq-885-1}{(1)} folgt:
\[\EqKey{or-eq-887-4}U^{r}=S_{1}^{\lambda_{1}r}\cdot S_{2}^{\lambda_{2}r}\cdots S_{k}^{\lambda_{k}r};\tag{4}\]
es handelt sich also darum, die Anzahl \(\mu\) der verschiedenen in dieser Gestalt darstellbaren Elemente festzustellen. Man verstehe unter \(t_{1}\) den größten gemeinsamen Teiler von \(l_{1}\) und \(r\) und setze \(r=t_{1}\cdot\varrho_{1}\), so daß \(\varrho_{1}\) teilerfremd gegen \(l_{1}\) ist. Entsprechend setze man \(r=t_{2}\cdot\varrho_{2}\), \(r=t_{3}\cdot\varrho_{3}\), \(\cdots\), wo \(t_{2}\), \(t_{3}\), \(\cdots\) die größten gemeinsamen Teiler von \(l_{2}\) und \(r\), \(l_{3}\) und \(r\) usw. sind. Die Gleichung \Go{or-eq-887-4}{(4)} schreibt sich dann:
\[U^{r}=S_{1}^{\lambda_{1}t_{1}\cdot\varrho_{1}}\cdot S_{2}^{\lambda_{2}t_{2}\cdot\varrho_{2}}\cdots S_{k}^{\lambda_{k}t_{k}\cdot\varrho_{k}}.\tag{5}\]
Die \(\frac{l_{1}}{t_{1}}\) Werte \(\lambda_{1}=0\), 1, 2, \(\cdots\), \(\frac{l_{1}}{t_{1}}-1\) geben lauter \(\mkern-8mu\mon{l_{1}}\) inkongruente Exponenten von \(S_{1}\). Hiermit sind aber für diesen Exponenten alle \(\mkern-8mu\mon{l_{1}}\) inkongruenten Klassen durch \(t_{1}\) teilbarer Zahlen erschöpft. Entsprechend hat man \(\lambda_{2}\), um alle verschiedenen Potenzen \(S_{2}^{\lambda_{2}t_{2}\cdot\varrho_{2}}\) und jede nur einmal zu gewinnen, die Zahlen 0, 1, 2, \(\cdots\), \(\frac{l_{2}}{t_{2}}-1\) durchlaufen zu lassen usw. Es besteht also der Satz: \emph{Ist \(r\) ein Teiler von \(m\), der mit den \(l_{1}\), \(l_{2}\), \(\cdots\), \(l_{k}\) die größten gemeinsamen Teiler \(t_{1}\), \(t_{2}\), \(\cdots\), \(t_{k}\) hat, so hat die Gruppe \(\mathfrak{G}_{\mu}\) aller Elemente, die \(r^{\text{te}}\) Potenzen von Elementen der \(\mathfrak{G}_{m}\) sind, die Ordnung:}
\[\mu=\frac{l_{1}}{t_{1}}\cdot\frac{l_{2}}{t_{2}}\cdots\frac{l_{k}}{t_{k}}.\tag{6}\]

Man kann nun zur Bestimmung der Ordnung \(\mu\) auch die Basis \((T_{1},\penalty300 T_{2},\penalty300 \cdots,\penalty300 T_{h})\) benutzen und gelangt, indem man die beiden für \(\mu\) sich ergebenden Darstellungen einander gleich setzt, zu folgendem Satze: \emph{Sind \(l_{1}\), \(l_{2}\), \(\cdots\), \(l_{k}\) und \(i_{1}\), \(i_{2}\), \(\cdots\), \(i_{h}\) die Perioden der Elemente zweier Basen \((S_{1},\penalty300 S_{2},\penalty300 \cdots,\penalty300 S_{k})\) und \((T_{1},\penalty300 T_{2},\penalty300 \cdots,\penalty300 T_{h})\) der Abelschen Gruppe \(\mathfrak{G}_{m}\), so gilt für die größten gemeinschaftlichen Teiler \(t_{1}\), \(t_{2}\), \(\cdots\), \(t_{k}\) und \(s_{1}\), \(s_{2}\), \(\cdots\), \(s_{h}\), die irgend ein Teiler \(r\) der Gruppenordnung \(m\) mit den \(l_{1}\), \(l_{2}\), \(\cdots\), \(l_{k}\) bzw. den \(i_{1}\), \(i_{2}\), \(\cdots\), \(i_{h}\) besitzt, die Gleichung:}
\[\EqKey{or-eq-888-7}\frac{l_{1}}{t_{1}}\cdot\frac{l_{2}}{t_{2}}\cdots\frac{l_{k}}{t_{k}}=\frac{i_{1}}{s_{1}}\cdot\frac{i_{2}}{s_{2}}\cdots\frac{i_{h}}{s_{h}}.\tag{7}\]

Es sei nun \(p\) irgend eine in \(m\) aufgehende Primzahl. Wir setzen:
\[\left\{\begin{aligned}l_{1}&=p^{\mu_{1}}\cdot\alpha_{1},\quad l_{2}=p^{\mu_{2}}\cdot\alpha_{2},\cdots,\quad l_{k}=p^{\mu_{k}}\cdot\alpha_{k},\\ i_{1}&=p^{\nu_{1}}\cdot\beta_{1},\quad i_{2}=p^{\nu_{2}}\cdot\beta_{2},\cdots,\quad i_{h}=p^{\nu_{h}}\cdot\beta_{h},\end{aligned}\right.\tag{8}\] \NFolio{FR1}{316}wo jedesmal die höchsten in den \(l\) und \(i\) aufgehenden Potenzen von \(p\) abgesondert seien und also die \(\alpha\) und \(\beta\) durch \(p\) nicht teilbar sind. Die Elemente der beiden Basen seien so angeordnet, daß:
\[\mu_{1}\geqq\mu_{2}\geqq\mu_{3}\geqq\cdots\geqq\mu_{k},\quad \nu_{1}\geqq\nu_{2}\geqq\nu_{3}\geqq\cdots\geqq\nu_{h}\tag{9}\]
gilt. Das kleinste gemeinschaftliche Vielfache \(v\) der Zahlen \(\alpha_{1}\), \(\alpha_{2}\), \(\cdots\), \(\alpha_{k}\) ist dann gleichfalls nicht durch \(p\) teilbar, und dasselbe gilt vom kleinsten gemeinschaftlichen Vielfachen \(w\) der Zahlen \(\beta_{1}\), \(\beta_{2}\), \(\cdots\), \(\beta_{h}\).

Man nehme nun zunächst \(r=p^{\mu_{1}}\cdot v\) als Teiler \(r\) der Gruppenordnung \(m\). Dann gilt \(t_{1}=l_{1}\), \(t_{2}=l_{2}\), \(\cdots\), \(t_{k}=l_{k}\), so daß aus \Go{or-eq-888-7}{(7)}:
\[\frac{i_{1}}{s_{1}}\cdot\frac{i_{2}}{s_{2}}\cdots\frac{i_{h}}{s_{h}}=1\]
folgt. Die \(h\) hier in Bruchform erscheinenden ganzen Zahlen haben das Produkt 1 und sind also selbst alle gleich 1. Demnach gehen alle Zahlen \(i\) in \(p^{\mu_{1}}\cdot v\) auf, so daß \(\nu_{1}\leqq\mu_{1}\) gilt, und das kleinste gemeinschaftliche Vielfache \(w\) der Zahlen \(\beta\) geht in \(v\) auf, da dies von allen Zahlen \(\beta\) einzeln gilt. Setzt man \(r=p^{\nu_{1}}\cdot w\), so findet man entsprechend, daß \(\mu_{1}\leqq\nu_{1}\) ist und \(v\) in \(w\) aufgeht: \emph{Die beiden höchsten Exponenten \(\mu_{1}\) und \(\nu_{1}\) sind einander gleich, und das kleinste gemeinschaftliche Vielfache \(v\) der Zahlen \(\alpha\) ist auch das kleinste gemeinschaftliche Vielfache der Zahlen \(\beta\).}

Man kann nun durch den Schluß der vollständigen Induktion zeigen, daß auch \(\mu_{2}=\nu_{2}\), \(\mu_{3}=\nu_{3}\), \(\cdots\) gilt. Wir nehmen an, daß diese Gleichungen bis \(\mu_{e-1}=\nu_{e-1}\) bereits bewiesen seien. Die beiden folgenden Zahlen \(\mu_{e}\) und \(\nu_{e}\) sind dann entweder gleich oder eine, etwa \(\nu_{e}\), ist größer als die andere; es gilt also \(\nu_{e}\geqq\mu_{e}\). Wir wählen nun \(r=p^{\mu_{e}}\cdot v\) als Teiler der Gruppenordnung \(m\). Dann sind die Faktoren in \Go{or-eq-888-7}{(7)} links:
\[\EqKey{or-eq-891-10}\begin{gathered}\frac{l_{1}}{t_{1}}=p^{\mu_{1}-\mu_{e}},\quad \frac{l_{2}}{t_{2}}=p^{\mu_{2}-\mu_{e}},\cdots,\quad \frac{l_{e-1}}{t_{e-1}}=p^{\mu_{e-1}-\mu_{e}},\\ \frac{l_{e}}{t_{e}}=\frac{l_{e+1}}{t_{e+1}}=\cdots=\frac{l_{k}}{t_{k}}=1,\end{gathered}\tag{10}\]
und die ersten \((e-1)\) Faktoren in \Go{or-eq-888-7}{(7)} rechts sind, da \(\nu_{1}=\mu_{1}\), \(\nu_{2}=\mu_{2}\), \(\cdots\), \(\nu_{e-1}=\mu_{e-1}\) bereits als bewiesen gilt, durch dieselben Werte:
\[\frac{i_{1}}{s_{1}}=p^{\mu_{1}-\mu_{e}},\quad \frac{i_{2}}{s_{2}}=p^{\mu_{2}-\mu_{e}},\cdots,\quad \frac{i_{e-1}}{s_{e-1}}=p^{\mu_{e-1}-\mu_{e}}\]
gegeben. Da nun das Produkt aller \(h\) Faktoren in \Go{or-eq-888-7}{(7)} rechts gleich dem Produkte der \(k\) Faktoren \Go{or-eq-891-10}{(10)} ist, so ist das Produkt der ganzen Zahlen \(\frac{i_{e}}{s_{e}}\), \(\cdots\), \(\frac{i_{h}}{s_{h}}\) gleich 1, so daß diese Zahlen selbst gleich 1 sind. Insbesondere ist \(s_{e}=i_{e}\), d. h. \(p^{\nu_{e}}\cdot\beta_{e}\) geht in \(p^{\mu_{e}}\cdot v\) auf, und also ist \(\nu_{e}\leqq\mu_{e}\). Es bleibt demnach nur übrig, daß \(\mu_{e}=\nu_{e}\) ist, womit der Schluß der vollständigen Induktion vollzogen ist.

Geben wir die hier bevorzugte Anordnung der Elemente in den beiden Basen wieder auf, so ergibt sich folgender Satz: \emph{Hat man irgend zwei Basen} \NFolio{FR1}{317}\emph{\((S_1,\penalty300  S_2,\penalty300  \cdots,\penalty300  S_k)\) und \((T_1,\penalty300  T_2,\penalty300  \cdots,\penalty300  T_h)\) der Abelschen Gruppe \(\mathfrak{G}_{m}\), so gilt von den Perioden \(l_1\), \(l_2\), \(\cdots\), \(l_k\) und \(i_1\), \(i_2\), \(\cdots\), \(i_h\) der Elemente \(S\) und \(T\) folgendes: Ist \(p\) irgend eine in der Gruppenordnung \(m\) aufgehende Primzahl, so treten in den Zahlen \(i\), abgesehen von der Reihenfolge, genau dieselben Potenzen von \(p\) als Faktoren auf wie in den Zahlen \(l\).} Die Anzahl der durch \(p\) teilbaren \(l\) ist dabei natürlich gleich der Anzahl der durch \(p\) teilbaren \(i\).

Die in den Perioden der Elemente einer Basis auftretenden Primzahlpotenzen heißen \emph{die „Invarianten“ der Abelschen Gruppe \(\mathfrak{G}_{m}\)}, insofern sie, wie wir eben fanden, von der Auswahl der Basis unabhängig sind. Bei der in \Go{or-3.2-s2}{§ 2} konstruierten Basis für \(\mathfrak{G}_{m}\) treten die Invarianten unmittelbar als Perioden der Elemente der Basis auf. Das Produkt aller Invarianten der \(\mathfrak{G}_{m}\) ist gleich der Gruppenordnung \(m\). Die Bedeutung der Invarianten ist aber durch den Satz begründet: \emph{Isomorphe Abelsche Gruppen haben gleiche Invarianten und Abelsche Gruppen mit gleichen Invarianten sind isomorph.} Ist nämlich die Abelsche Gruppe \(\mathfrak{G}_{m}'\) mit der betrachteten Gruppe \(\mathfrak{G}_{m}\) isomorph und entsprechen den Elementen \(S_1\), \(S_2\), \(\cdots\), \(S_k\) der für \(\mathfrak{G}_{m}\) benutzten Basis in den\Sic{94} \(\mathfrak{G}_{m}'\) die Elemente \(S_1'\), \(S_2'\), \(\cdots\), \(S_k'\), so bilden diese \(k\) Elemente eine Basis von \(\mathfrak{G}_{m}'\). Die Perioden der \(S_1'\), \(S_2'\), \(\cdots\), \(S_k'\) sind unmittelbar wieder die \(l_1\), \(l_2\), \(\cdots\), \(l_k\), so daß \(\mathfrak{G}_{m}'\) die gleichen Invarianten wie \(\mathfrak{G}_{m}\) hat. Haben andererseits zwei Abelsche Gruppen \(\mathfrak{G}_{m}\) und \(\mathfrak{G}_{m}'\) gleiche Invarianten, so bilde man für sie nach Vorschrift von \Go{or-f-FR1-312}{S. 312} ff. zwei Basen und lasse die hierbei eintretenden Elemente \(S_1\) und \(S_1'\), \(S_2\) und \(S_2'\) usw. einander entsprechen. Die Elemente der beiden Basen sind dann einander zugeordnet, und je zwei zugeordnete unter ihnen haben wegen der Gleichheit der Invarianten die gleiche Periode. Indem man dann je zwei Elemente:
\[S_1^{\lambda_1}\cdot S_2^{\lambda_2}\cdots S_k^{\lambda_k},\quad S_1'^{\lambda_1}\cdot S_2'^{\lambda_2}\cdots S_k'^{\lambda_k}\]
mit übereinstimmenden Exponenten \(\lambda\) einander entsprechend setzt, ist der Isomorphismus der beiden Gruppen hergestellt.

\Head{\SecKey{3.2-s4}\HeadMark{3.2-h894}{§ 4. Gruppencharaktere und Existenz der Abelschen Gruppen}§ 4. Gruppencharaktere und Existenz der Abelschen Gruppen.}
Bei der Aufgabe, alle Teiler einer Abelschen Gruppe anzugeben, ist der Begriff eines „\emph{Charakters}“ der Abelschen Gruppe \(\mathfrak{G}_{m}\) ein wichtiges Hilfsmittel. Ähnlich wie bei der Erklärung einer Funktion \(f(x)\) einer Variablen \(x\), wollen wir jedem der \(m\) Elemente \(S\) der \(\mathfrak{G}_{m}\) einen bestimmten von \(0\) verschiedenen Zahlwert zuordnen und fassen das System dieser Zahlwerte als eine „Funktion“ \(\chi(S)\) des Argumentes \(S\) auf, so daß \(\chi(S_i)\) der dem Elemente \(S_i\) zugeordnete Zahlwert ist. \emph{Eine solche Funktion \(\chi(S)\) soll ein „Charakter“ der Abelschen Gruppe \(\mathfrak{G}_{m}\) heißen, wenn für je zwei Elemente \(S_a\) und \(S_b\) der \(\mathfrak{G}_{m}\) die Bedingung erfüllt ist:}
\[\EqKey{or-eq-895-1}\chi(S_a)\cdot\chi(S_b)=\chi(S_a\cdot S_b),\tag{1}\]
\emph{d. h. wenn das Produkt der Werte \(\chi(S_a)\), \(\chi(S_b)\) für irgend zwei Elemente \(S_a\), \(S_b\) von \(\mathfrak{G}_{m}\) gleich dem Werte \(\chi(S_a\cdot S_b)\) ist, der dem durch Zusammensetzung von \(S_a\) und \(S_b\) entstehenden Elemente \(S_a\cdot S_b\) entspricht.}

\NFolio{FR1}{318}Die Bedingung \Go{or-eq-895-1}{(1)} ist erfüllt, wenn man für jedes Element \(S_a\) der Gruppe \(\chi(S_a)=1\) setzt. Der so erklärte Charakter heißt der „\emph{Einheitscharakter}“ der Gruppe. Ist \(S_0=1\) das Einheitselement, so ist \(S_0\cdot S=S\), so daß aus \Go{or-eq-895-1}{(1)}:
\[\chi(S_0)\cdot\chi(S)=\chi(S),\]
und da \(\chi(S)\neq 0\) ist:
\[\EqKey{or-eq-896-2}\chi(S_0)=\chi(1)=1\tag{2}\]
folgt. \emph{Jeder Gruppencharakter \(\chi(S)\) liefert für das Einheitselement \(S_0=1\) den Wert \(\chi(1)=1\).}

Die Gleichung \Go{or-eq-895-1}{(1)} dehnt man leicht auf beliebig viele Faktoren aus:
\[\chi(S_{\alpha_1})\cdot\chi(S_{\alpha_2})\cdots\chi(S_{\alpha_\nu})=\chi(S_{\alpha_1}\cdot S_{\alpha_2}\cdots S_{\alpha_\nu}).\]
Setzt man alle \(\nu\) Elemente gleich, so folgt:
\[\left(\chi(S)\right)^{\nu}=\chi(S^{\nu}).\]
Hat \(S\) die Periode \(l\), so ist \(S^{l}=1\), und also folgt aus \Go{or-eq-896-2}{(2)}:
\[\left(\chi(S)\right)^{l}=1,\tag{3}\]
\emph{so daß der Charakter \(\chi(S)\) für ein Element \(S\) der Periode \(l\) stets eine \(l^{\text{te}}\) Wurzel der Einheit als Wert hat.}

Man hat im ganzen \(l\) Wurzeln \(l^{\text{ten}}\) Grades der Einheit:
\[e^{\frac{2i\pi}{l}},\quad e^{2\frac{2i\pi}{l}},\quad e^{3\frac{2i\pi}{l}},\cdots,\quad e^{l\cdot\frac{2i\pi}{l}}=1.\tag{4}\]
Bezeichnet man die erste unter ihnen durch \(\varepsilon\), so sind sie alle durch die Potenzen \(\varepsilon\), \(\varepsilon^{2}\), \(\varepsilon^{3}\), \(\cdots\), \(\varepsilon^{l-1}\), \(\varepsilon^{l}=1\) gegeben. Unter den Exponenten \(1\), \(2\), \(3\), \(\cdots\), \(l\) sind nach \Go{or-f-FR1-265}{S. 265} im ganzen \(\varphi(l)\) gegen \(l\) teilerfremde enthalten, wo die Anzahl \(\varphi(l)\) durch die Gleichung \Go{or-eq-722-3}{(3)}, \Go{or-f-FR1-265}{S. 265}, gegeben ist. Ihnen entsprechen die \(l\)\Sic{95} „primitiven“ \(l^{\text{ten}}\) Wurzeln der Einheit. Man kann irgend eine unter ihnen aufgreifen und gewinnt dann wieder in den \(l\) ersten Potenzen dieser primitiven Einheitswurzel die gesamten \(l\) Wurzeln \(l^{\text{ten}}\) Grades der Einheit.

Zwei Charaktere \(\chi_1(S)\) und \(\chi_2(S)\) der \(\mathfrak{G}_{m}\) gelten als verschieden, wenn mindestens für ein Element \(S\) der Gruppe \(\chi_1(S)\neq\chi_2(S)\) ist. Dann besteht der Satz: \emph{Es gibt für die Abelsche Gruppe \(\mathfrak{G}_{m}\) der Ordnung \(m\) im ganzen \(m\) verschiedene Charaktere.} Man ziehe nämlich die in \Go{or-3.2-s3}{§ 3} benutzte Basis \((S_1,\penalty300  S_2,\penalty300  \cdots,\penalty300  S_k)\) wieder heran und verstehe unter \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_k\) primitive Einheitswurzeln der Grade \(l_1\), \(l_2\), \(\cdots\), \(l_k\). Wir setzen dann:
\[\chi(S_1)=\varepsilon_1^{\alpha_1},\quad \chi(S_2)=\varepsilon_2^{\alpha_2},\cdots,\quad \chi(S_k)=\varepsilon_k^{\alpha_k}\tag{5}\]
und wählen \(\alpha_1\) unter den \(l_1\) Zahlen \(0\), \(1\), \(2\), \(\cdots\), \(l_1-1\) eines vollen Restsystems \(\mkern-8mu\mon{l_1}\) willkürlich aus, ebenso \(\alpha_2\) unter den Zahlen \(0\), \(1\), \(2\), \(\cdots\), \(l_2-1\) usw. Für zwei beliebige Elemente:
\[S_a=S_1^{\lambda_1}\cdot S_2^{\lambda_2}\cdots S_k^{\lambda_k},\quad S_b=S_1^{\mu_1}\cdot S_2^{\mu_2}\cdots S_k^{\mu_k}\]
der Gruppe gilt dann:
\[\chi(S_a)=\varepsilon_1^{\lambda_1\alpha_1}\cdot\varepsilon_2^{\lambda_2\alpha_2}\cdots\varepsilon_k^{\lambda_k\alpha_k},\quad \chi(S_b)=\varepsilon_1^{\mu_1\alpha_1}\cdot\varepsilon_2^{\mu_2\alpha_2}\cdots\varepsilon_k^{\mu_k\alpha_k}.\] \NFolio{FR1}{319}Aus:
\[S_a\cdot S_b=S_1^{\lambda_1+\mu_1}\cdot S_2^{\lambda_2+\mu_2}\cdots S_k^{\lambda_k+\mu_k}\]
folgt aber sofort \(\chi(S_a\cdot S_b)=\chi(S_a)\cdot\chi(S_b)\), so daß die Bedingung \Go{or-eq-895-1}{(1)} erfüllt ist. Jedem der \(m\) Systeme von Zahlen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_k\) gehört also tatsächlich ein Charakter \(\chi\) zu. Diese \(m\) Charaktere sind aber auch alle voneinander verschieden. Für zwei verschiedene Auswahlen der Zahlen \(\alpha\) sind nämlich schon die beiden Systeme von Werten \(\chi(S_1)\), \(\chi(S_2)\), \(\cdots\), \(\chi(S_k)\) für die Elemente der Basis verschieden.

Das einzelne der \(m\) Systeme von Zahlen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_k\) kann nun selbst wieder als Element einer Gruppe angesehen werden und mag als solches durch \([\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_k]\) oder kurz durch \([\alpha]\) bezeichnet werden. Zwei Elemente \([\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_k]\) und \([\beta_1,\penalty300  \beta_2,\penalty300  \cdots,\penalty300  \beta_k]\) können durch Addition zusammengesetzt werden und geben als Resultat:
\[\EqKey{or-eq-900-6}[\alpha_1, \alpha_2, \cdots, \alpha_k]\cdot[\beta_1, \beta_2, \cdots, \beta_k]=[\alpha_1+\beta_1, \alpha_2+\beta_2, \cdots, \alpha_k+\beta_k],\tag{6}\]
wo die Summen \(\alpha_\nu+\beta_\nu\) nötigenfalls \(\mkern-8mu\mon{l_\nu}\) auf ihre kleinsten nicht-negativen Reste reduziert werden mögen. \emph{Die \(m\) Systeme \([\alpha]\) bilden dann selbst wieder eine Abelsche Gruppe \(\mathfrak{G}_{m}\), und zwar ist diese Gruppe auf unsere obige \(\mathfrak{G}_{m}\) isomorph beziehbar, indem man dem System \([\alpha]\) das Element:}
\[\EqKey{or-eq-900-7}S_{\alpha}\Sic{96}=S_1^{\alpha_1}\cdot S_2^{\alpha_2}\cdots S_k^{\alpha_k}\tag{7}\]
\emph{entsprechend setzt.} Indem nämlich dem Systeme \([\beta]\) das Element \(S_b\) zugeordnet ist, wird dem in \Go{or-eq-900-6}{(6)} rechts stehenden Systeme, wie es sein muß, das Element \(S_a\cdot S_b\) entsprechen. Das Einheitselement ist hierbei dem Systeme \([0,\penalty300  0,\penalty300  \cdots,\penalty300  0]\) zugeordnet.

Man kann der \(\mathfrak{G}_{m}\) noch eine dritte Gestalt verleihen, indem man dem System \([\alpha]\) den durch:
\[\EqKey{or-eq-901-8}\chi(S_1^{\lambda_1}\cdot S_2^{\lambda_2}\cdots S^{\lambda_k}\Sic{97})=\varepsilon_1^{\lambda_1\alpha_1}\cdot\varepsilon_2^{\lambda_2\alpha_2}\cdots\varepsilon_k^{\lambda_k\alpha_k}\tag{8}\]
eindeutig erklärten Charakter, den wir genauer durch \(\chi_\alpha(S)\) bezeichnen, entsprechen läßt. Man kann dann je zwei Charaktere \(\chi_\alpha(S)\) und \(\chi_\beta(S)\) miteinander multiplizieren und findet:
\[\begin{aligned}&\chi_\alpha(S_1^{\lambda_1}\cdot S_2^{\lambda_2}\cdots S_k^{\lambda_k})\cdot\chi_\beta(S_1^{\lambda_1}\cdot S_2^{\lambda_2}\cdots S_k^{\lambda_k})\\&\quad=\varepsilon_1^{\lambda_1(\alpha_1+\beta_1)}\cdot\varepsilon_2^{\lambda_2(\alpha_2+\beta_2)}\cdots\varepsilon_k^{\lambda_k(\alpha_k+\beta_k)},\end{aligned}\]
so daß das Produkt der beiden Charaktere \(\chi_\alpha\) und \(\chi_\beta\) der dem in \Go{or-eq-900-6}{(6)} rechts stehenden Systeme entsprechende Charakter ist. \emph{Auch die \(m\) Charaktere bilden bei Multiplikation eine mit der \(\mathfrak{G}_{m}\) isomorphe Abelsche Gruppe, wobei dem Charakter \(\chi_\alpha\) das in \Go{or-eq-900-7}{(7)} gegebene Element \(S_a\) entspricht.} Das Einheitselement dieser Gruppe wird dabei von dem Einheitscharakter geliefert.

Aus der Erklärung \Go{or-eq-901-8}{(8)} des Charakters \(\chi_\alpha\) ergibt sich die Regel:
\[\EqKey{or-eq-902-9}\chi_\alpha(S_1^{\beta_1}\cdot S_2^{\beta_2}\cdots S_k^{\beta_k})=\chi_\beta(S_1^{\alpha_1}\cdot S_2^{\alpha_2}\cdots S_k^{\alpha_k}).\tag{9}\]
Andererseits besteht der Satz: \emph{Durchläuft \(S_i\) alle Elemente der Gruppe \(\mathfrak{G}_{m}\), so gilt für den einzelnen Charakter \(\chi_\alpha\) die Gleichung:}
\[\EqKey{or-eq-902-10}\sum_{i=0}^{m-1}\chi_\alpha(S_i)=m\text{ oder }\sum_{i=0}^{m-1}\chi_\alpha(S_i)=0,\tag{10}\] \NFolio{FR1}{320}\emph{je nachdem \(\chi_\alpha\) der Einheitscharakter ist oder nicht.} Die erste Regel \Go{or-eq-902-10}{(10)} ist einleuchtend, da im Falle des Einheitscharakters \(\chi_\alpha\) jedes Glied der Summe gleich \(1\) ist. Ist aber \(\chi_\alpha\) nicht der Einheitscharakter, so gibt es ein Element \(S\), für das \(\chi_\alpha(S)=\varepsilon\) von \(1\) verschieden ist. Setzt man nun:
\[\EqKey{or-eq-902-11}\sum_{i=1}^{m-1}\Sic{98}\chi_\alpha(S_i)=A,\tag{11}\]
so folgt durch Multiplikation mit \(\chi_\alpha(S)=\varepsilon\) bei Benutzung der Gleichung \Go{or-eq-895-1}{(1)}:
\[\sum_{i=0}^{m-1}\left(\chi_\alpha(S_i)\chi_\alpha(S)\right)=\sum_{i=0}^{m-1}\chi_\alpha(S_i\cdot S)=A\varepsilon.\]
Die \(m\) Elemente \(S_i\cdot S\) aber sind wieder nur die Elemente der \(\mathfrak{G}_{m}\), so daß:
\[\sum_{i=1}^{m-1}\Sic{99}\chi_\alpha(S_i)=A\varepsilon\]
gilt. Der Vergleich mit \Go{or-eq-902-11}{(11)} ergibt \(A\varepsilon=A\), und da \(\varepsilon\neq 1\) ist, so folgt \(A=0\) und damit die zweite Gleichung \Go{or-eq-902-10}{(10)}.

Die Summe \Go{or-eq-902-10}{(10)} kann man auch so schreiben:
\[\sum_{\beta}\chi_\alpha(S_1^{\beta_1}\cdot S_2^{\beta_2}\cdots S_k^{\beta_k}),\]
so daß sie sich wegen der Regel \Go{or-eq-902-9}{(9)} auch in die Gestalt kleiden läßt:
\[\sum_{\beta}\chi_\beta(S_1^{\alpha_1}\cdot S_2^{\alpha_2}\cdots S_k^{\alpha_k}).\]
Hier bleibt dann das Element \(S_1^{\alpha_1}\cdot S_2^{\alpha_2}\cdots S_k^{\alpha_k}\) fest, und die Summe bezieht sich auf alle \(m\) Charaktere \(\chi_\beta\). Also folgt aus \Go{or-eq-902-10}{(10)} weiter der Satz: \emph{Für das einzelne Element \(S\) der Gruppe \(\mathfrak{G}_{m}\) gilt die Regel:}
\[\sum_{\beta}\chi_\beta(S)=m\text{ \emph{oder} }\sum_{\beta}\chi_\beta(S)=0,\tag{12}\]
\emph{je nachdem \(S\) das Einheitselement ist oder nicht.}

Die vorstehenden Überlegungen eröffnen die Möglichkeit, unter Heranziehung der Sätze des vorigen Paragraphen über die Existenz aller Abelschen Gruppen endgültige Angaben zu machen. Für jede Gruppe \(\mathfrak{G}_{m}\) kann man eine Basis aus Elementen aufbauen, deren Perioden die Gruppeninvarianten sind. Durch diese Invarianten ist die Gruppe \(\mathfrak{G}_{m}\), sofern man isomorphe Gruppen als nicht wesentlich verschieden ansieht, eindeutig bestimmt. Es sei nun irgend eine Zerlegung der Zahl \(m\) in ein Produkt von Primzahlpotenzen:
\[\EqKey{or-eq-904-13}m=p_1^{\mu_1}\cdot p_1^{\mu_1'}\cdot p_1^{\mu_1''}\cdots p_2^{\mu_2}\cdot p_2^{\mu_2'}\cdot p_2^{\mu_2''}\cdots p_3^{\mu_3}\cdot p_3^{\mu_3'}\cdot p_3^{\mu_3''}\cdots.\tag{13}\]
Der Bestimmtheit halber denken wir etwa die Primzahlen \(p_1\), \(p_2\), \(\cdots\) nach abfallender Größe geordnet und setzen für die bei der einzelnen Primzahl auftretenden Exponenten \(\mu\geqq\mu'\geqq\mu''\geqq\cdots\) fest. Wir setzen dann zum Anschluß an die voraufgehenden Entwicklungen die Anzahl der Faktoren in \Go{or-eq-904-13}{(13)} rechts gleich \(k\) sowie weiter:
\[p_1^{\mu_1}=l_1,\quad p_1^{\mu_1'}=l_2,\quad p_1^{\mu_1''}=l_3,\cdots.\] \NFolio{FR1}{321}\emph{Die zugehörigen Zahlensysteme \([\alpha]\) bilden dann eine Abelsche Gruppe \(\mathfrak{G}_{m}\) der Invarianten \(p_1^{\mu_1}\), \(p_1^{\mu_1'}\), \(\cdots\), die durch diese Invarianten eindeutig bestimmt ist.} Es besteht also der Satz: \emph{Bei der einzelnen Ordnung \(m\) gibt es genau so viele wesentlich verschiedene Abelsche Gruppen \(\mathfrak{G}_{m}\), als es Zerlegungen \Go{or-eq-904-13}{(13)} der Zahl \(m\) in Primzahlpotenzen gibt.}

\Head{\SecKey{3.2-s5}\HeadMark{3.2-h905}{§ 5. Teiler einer Abelschen Gruppe}§ 5. Teiler einer Abelschen Gruppe.}
Jeder Teiler \(\mathfrak{G}_{\mu}\) einer Abelschen Gruppe ist ein Normalteiler. \(\mathfrak{G}_{\mu}\) bestehe aus den Elementen \(T_0=1\), \(T_1\), \(T_2\), \(\cdots\), \(T_{\mu-1}\), und die zu \(\mathfrak{G}_{\mu}\) gehörenden Nebengruppen seien:
\[\EqKey{or-eq-906-1}\mathfrak{G}_{\mu}\cdot U_0=\mathfrak{G}_{\mu},\quad \mathfrak{G}_{\mu}\cdot U_1,\quad \mathfrak{G}_{\mu}\cdot U_2,\cdots,\quad \mathfrak{G}_{\mu}\cdot U_{t-1},\tag{1}\]
wo \(m=\mu\cdot t\) ist und \(t\) den Index des Teilers \(\mathfrak{G}_{\mu}\) von \(\mathfrak{G}_{m}\) bedeutet. Setzen wir diese Nebengruppen wieder als Elemente \(\overline{U}_0=1\), \(\overline{U}_1\), \(\cdots\), \(\overline{U}_{t-1}\) an, so bilden sie die komplementäre Gruppe oder das „Komplement“ \(\overline{\mathfrak{G}}_{t}\) des Teilers \(\mathfrak{G}_{\mu}\) von \(\mathfrak{G}_{m}\) (vgl. \Go{or-f-FR1-276}{S. 276}). Da:
\[(\mathfrak{G}_{\mu}\cdot U_a)\cdot(\mathfrak{G}_{\mu}\cdot U_b)=\mathfrak{G}_{\mu}\cdot(U_a\cdot U_b)=\mathfrak{G}_{\mu}\cdot(U_b\cdot U_a)=(\mathfrak{G}_{\mu}\cdot U_b)\cdot(\mathfrak{G}_{\mu}\cdot U_a)\]
zutrifft, \emph{so ist auch das Komplement \(\overline{\mathfrak{G}}_{t}\) eine Abelsche Gruppe}, wie bereits \Go{or-f-FR1-286}{S. 286} festgestellt wurde.

Die Abelsche Gruppe \(\overline{\mathfrak{G}}_{t}\) hat \(t\) Charaktere \(\overline{\chi}_0\), \(\overline{\chi}_1\), \(\cdots\), \(\overline{\chi}_{t-1}\), die bei Multiplikation eine durch \(\overline{\mathfrak{G}}_{t}^{(\chi)}\) zu bezeichnende, mit der \(\overline{\mathfrak{G}}_{t}\) isomorphe Gruppe bilden. Dem einzelnen Charakter \(\overline{\chi}\) kann man einen bestimmten Charakter \(\chi\) der \(\mathfrak{G}_{m}\) zuordnen, indem man die \(m\) Werte \(\chi(U_a)\), \(\chi(T_1\cdot U_a)\), \(\chi(T_2\cdot U_a)\), \(\cdots\), \(\chi(T_{\mu-1}\cdot U_a)\) für die Elemente jeder einzelnen Nebengruppe \Go{or-eq-906-1}{(1)} einander gleich und gleich \(\overline{\chi}(\overline{U}_a)\) setzt. Da nämlich \((T_i\cdot U_a)\cdot(T_k\cdot U_b)\) ein Element \(T_l\cdot(U_a\cdot U_b)\) der Nebengruppe \(\mathfrak{G}_{\mu}\cdot(U_a\cdot U_b)\) ist, so gilt:
\[\chi(T_i\cdot U_a)\cdot\chi(T_k\cdot U_b)=\overline{\chi}(\overline{U}_a)\cdot\overline{\chi}(\overline{U}_b)=\overline{\chi}(\overline{U}_a\cdot\overline{U}_b)=\chi\left(T_l\cdot(U_a\cdot U_b)\right),\]
so daß die für alle Elemente \(S\) von \(\mathfrak{G}_{m}\) erklärten Werte \(\chi(S)\) die zu fordernde Bedingung \Go{or-eq-895-1}{(1)}, \Go{or-f-FR1-317}{S. 317}, wirklich erfüllen. Der gewonnene Charakter \(\chi\) hat insbesondere für die Elemente \(T\) des Teilers \(\mathfrak{G}_{\mu}\) den Wert \(1\):
\[\EqKey{or-eq-907-2}\chi(T_0)=1,\quad \chi(T_1)=1,\quad \chi(T_2)=1,\quad \cdots,\quad \chi(T_{\mu-1})=1.\tag{2}\]

Ist andererseits \(\chi\) irgend ein Charakter der \(\mathfrak{G}_{m}\), der die \(\mu\) Gleichungen \Go{or-eq-907-2}{(2)} befriedigt, so liefert \(\chi\) zufolge \Go{or-eq-895-1}{(1)}, \Go{or-f-FR1-317}{S. 317}, auch für die \(\mu\) Elemente der einzelnen Nebengruppe \Go{or-eq-906-1}{(1)} stets einen und denselben Wert \(\chi(U_a)\). Ist nun \(\overline{U}_a\cdot\overline{U}_b=\overline{U}_c\), so gilt \(U_a\cdot U_b=T_i\cdot U_c\). Wenn man demnach \(t\) Werte \(\overline{\chi}(\overline{U}_0)\), \(\overline{\chi}(\overline{U}_1)\), \(\cdots\), \(\overline{\chi}(\overline{U}_{t-1})\) durch die Festsetzung \(\overline{\chi}(\overline{U}_a)=\chi(U_a)\) erklärt, so ist wieder zufolge \Go{or-eq-895-1}{(1)}, \Go{or-f-FR1-317}{S. 317}:
\[\overline{\chi}(\overline{U}_a)\cdot\overline{\chi}\cdot(\overline{U}_b\Sic{100})=\chi(U_a)\cdot\chi(U_b)=\chi(T_i\cdot U_c)=\chi(U_c)=\overline{\chi}(\overline{U}_c),\]
so daß auch \(\overline{\chi}\) die Bedingung \Go{or-eq-895-1}{(1)}, \Go{or-f-FR1-317}{S. 317}, erfüllt und ein Charakter der Gruppe \(\overline{\mathfrak{G}}_{t}\) ist. \emph{Es gibt somit unter den \(m\) Charakteren der Gruppe \(\mathfrak{G}_{m}\) insgesamt \(t\), die für die \(\mu\) Elemente \(T\) des Teilers \(\mathfrak{G}_{\mu}\) übereinstimmend den} \NFolio{FR1}{322}\emph{Wert \(1\) liefern; diese \(t\) Charaktere \(\chi\) sind umkehrbar eindeutig den Charakteren \(\overline{\chi}\) des Komplementes \(\overline{\mathfrak{G}}_{t}\) zugeordnet.}

Wir bezeichnen die \(t\) in Rede stehenden Charaktere durch \(\chi_0\), \(\chi_1\), \(\cdots\), \(\chi_{t-1}\), wo \(\chi_0\) der Einheitscharakter sei, und lassen sie in dieser Reihenfolge den \(\overline{\chi}_0\), \(\overline{\chi}_1\), \(\cdots\), \(\overline{\chi}_{t-1}\) entsprechen. Es gilt dann also für je zwei Indizes \(a\), \(b\) aus der Reihe \(0\), \(1\), \(2\), \(\cdots\), \(t-1\) die Gleichung:
\[\EqKey{or-eq-909-3}\overline{\chi}_a(\overline{U}_b)=\chi_a(T_i\cdot U_b),\quad i=0, 1, 2, \cdots, \mu-1.\tag{3}\]
Innerhalb der Gesamtgruppe aller \(m\) Charaktere der \(\mathfrak{G}_{m}\), die wir genauer durch \(\mathfrak{G}_{m}^{(\chi)}\) bezeichnen, bilden die \(t\) Charaktere, die die Gleichungen \Go{or-eq-907-2}{(2)} befriedigen, einen Teiler \(\mathfrak{G}_{t}^{(\chi)}\); denn es ist für jedes \(T_i\):
\[\chi_a\cdot\chi_b(T_i)=\chi_a(T_i)\cdot\chi_b(T_i)=1,\quad i=1, 2, \cdots, \mu-1,\]
wenn die beiden Faktoren \(\chi_a(T_i)\) und \(\chi_b(T_i)\) gleich \(1\) sind. Es gelte nun für irgend zwei Elemente \(\chi_a\) und \(\chi_b\) der \(\mathfrak{G}_{t}^{(\chi)}\) nach der Regel der Zusammensetzung \(\chi_a\cdot\chi_b=\chi_c\), so daß für jedes Element \(T_i\cdot U_d\) von \(\mathfrak{G}_{m}\):
\[\chi_a(T_i\cdot U_d)\cdot\chi_b(T_i\cdot U_d)=\chi_c(T_i\cdot U_d)\]
zutrifft. Auf Grund von \Go{or-eq-909-3}{(3)} schreibt man dafür:
\[\overline{\chi}_a(\overline{U}_d)\cdot\overline{\chi}_b(\overline{U}_d)=\overline{\chi}_c(\overline{U}_d),\]
gültig für jedes Element \(\overline{U}_d\) von \(\overline{\mathfrak{G}}_{t}\). Es ist also \(\overline{\chi}_a\cdot\overline{\chi}_b=\overline{\chi}_c\), so daß der folgende Satz besteht: \emph{Die \(t\) Charaktere \(\chi\) der \(\mathfrak{G}_{m}\), die für die Elemente \(T\) des Teilers \(\mathfrak{G}_{\mu}\) übereinstimmend den Wert \(1\) haben, bilden einen Teiler \(\mathfrak{G}_{t}^{(\chi)}\) in der Gruppe \(\mathfrak{G}_{m}^{(\chi)}\), die\Sic{101} mit der Gruppe \(\overline{\mathfrak{G}}_{t}^{(\chi)}\) und also mit dem Komplemente \(\overline{\mathfrak{G}}_{t}\) des Teilers \(\mathfrak{G}_{\mu}\) isomorph ist.}

Zwischen der Gruppe \(\mathfrak{G}_{m}^{(\chi)}\) und der \(\mathfrak{G}_{m}\) war nun \Go{or-f-FR1-319}{S. 319} eine isomorphe Beziehung begründet, indem dem einzelnen Elemente:
\[S_1^{\alpha_1}\cdot S_2^{\alpha_2}\cdots S_k^{\alpha_k}\tag{4}\]
der \(\mathfrak{G}_{m}\) der Charakter:
\[\chi_\alpha(S_1^{\lambda_1}\cdot S_2^{\lambda_2}\cdots S_k^{\lambda_k})=\varepsilon_1^{\lambda_1\alpha_1}\cdot\varepsilon_2^{\lambda_2\alpha_2}\cdots\varepsilon_k^{\lambda_k\alpha_k}\tag{5}\]
zugeordnet wurde. Diese Zuordnung wird durch die besondere Basis \(S_1\), \(S_2\), \(\cdots\), \(S_k\) sowie durch das System der primitiven Einheitswurzeln \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_k\) vermittelt. Sie ist demnach von der Auswahl der Basis und der Einheitswurzeln abhängig; wir denken diese Auswahl festgetroffen. Dem Teiler \(\mathfrak{G}_{t}^{(\chi)}\) der \(\mathfrak{G}_{m}^{(\chi)}\) ist dann in der \(\mathfrak{G}_{m}\) ein Teiler \(\mathfrak{G}_{t}\) zugeordnet, der als die zur Gruppe \(\mathfrak{G}_{\mu}\) innerhalb der \(\mathfrak{G}_{m}\) „\emph{reziproke Gruppe}“ bezeichnet wird.

Im Anschluß an die \Go{or-f-FR1-320}{S. 320} ff. besprochene Darstellung der Gruppe \(\mathfrak{G}_{m}\) durch die Zahlensysteme \([\alpha]\) kann man die reziproke Gruppe unmittelbar durch folgenden Satz erklären: \emph{Hat man \(\mu\) Zahlensysteme \([\lambda]\), \([\lambda']\), \(\cdots\), \([\lambda^{(\mu-1)}]\), die einen Teiler \(\mathfrak{G}_{\mu}\) der \(\mathfrak{G}_{m}\) bilden, so gibt es im ganzen genau \(t=\frac{m}{\mu}\) Zahlensysteme \([\alpha]\), deren einzelnes die \(\mu\) Gleichungen:}
\[\EqKey{or-eq-911-6}\varepsilon_1^{\lambda_1^{(i)}\alpha_1}\cdot\varepsilon_2^{\lambda_2^{(i)}\alpha_2}\cdots\varepsilon_k^{\lambda_k^{(i)}\alpha_k}=1,\quad i=0, 1, 2, \cdots, \mu-1\tag{6}\] \NFolio{FR1}{323}\emph{befriedigt; auch diese \(t\) Systeme \([\alpha]\) bilden einen Teiler \(\mathfrak{G}_{t}\) der \(\mathfrak{G}_{m}\), der die zu \(\mathfrak{G}_{\mu}\) reziproke Gruppe liefert.} Geht man von der \(\mathfrak{G}_{t}\) und damit von den \(t\) Zahlensystemen \([\alpha]\), \([\alpha']\), \(\cdots\), \([\alpha^{(t-1)}]\) aus, so führt die Forderung des Bestehens der \(t\) Gleichungen:
\[\varepsilon_1^{\lambda_1\alpha_1^{(i)}}\cdot\varepsilon_2^{\lambda_2\alpha_2^{(i)}}\cdots\varepsilon_k^{\lambda_k\alpha_k^{(i)}}=1,\quad i=0, 1, 2, \cdots, t-1\tag{7}\]
zu den \(\mu\) Systemen \([\lambda]\) zurück. \emph{Zur Gruppe \(\mathfrak{G}_{t}\) ist also wieder die Gruppe \(\mathfrak{G}_{\mu}\) reziprok.} Leicht zu beweisen ist auch noch der folgende Satz: \emph{Ist \(\mathfrak{G}_{\mu'}\) ein Teiler von \(\mathfrak{G}_{\mu}\), so enthält die zu \(\mathfrak{G}_{\mu'}\) reziproke Gruppe \(\mathfrak{G}_{t'}\) ihrerseits die Gruppe \(\mathfrak{G}_{t}\) als Teiler.}

Als Beispiel betrachten wir eine Abelsche Gruppe \(\mathfrak{G}_{p^{2}}\), deren Ordnung das Quadrat einer Primzahl ist. Die \(\mathfrak{G}_{p^{2}}\) hat entweder die eine Invariante \(p^{2}\) und ist dann zyklisch, oder sie hat zwei Invarianten, die gleich \(p\) sind. Im letzteren Falle enthält die \(\mathfrak{G}_{p^{2}}\) neben dem Einheitselemente \((p^{2}-1)\) Elemente der Periode \(p\), die sich zu \((p+1)\) zyklischen Gruppen \(\mathfrak{G}_{p}\) zusammenordnen. Man wähle eine Basis \((S_1, S_2)\) und ein paar primitive \(p^{\text{te}}\) Einheitswurzeln \(\varepsilon_1\), \(\varepsilon_2\), wobei \(\varepsilon_2=\varepsilon_1^{\nu}\) sein mag. Eine einzelne \(\mathfrak{G}_{p}\) habe dann \(S_1^{\lambda_1}\cdot S_2^{\lambda_2}\) zum erzeugenden Elemente, wo \(\lambda_1\) und \(\lambda_2\) nicht zugleich \(\equiv 0 \pmod{p}\) sein dürfen. Die \(p\) Zahlenpaare \([\lambda]\), \([\lambda']\), \(\cdots\) sind dann einfach \([i\lambda_1, i\lambda_2]\), wo \(i\) die Werte \(0\), \(1\), \(2\), \(\cdots\), \(p-1\) durchläuft. Die \(p\) Gleichungen \Go{or-eq-911-6}{(6)} ziehen sich auf die einzige Kongruenz:
\[\lambda_1\alpha_1+\nu\lambda_2\alpha_2\equiv 0 \pmod{p}\]
zusammen. Sie ergibt in jedem Falle \(p\) Lösungssysteme \([\alpha_1, \alpha_2]\), welche die zur \(\mathfrak{G}_{p}\) reziproke Gruppe \(\mathfrak{G}_{p}'\) liefern. \emph{Zu der aus \(S_1^{\lambda_1}\cdot S_2^{\lambda_2}\) zu erzeugenden \(\mathfrak{G}_{p}\) erweist sich die hier aus \(S_1^{\nu\lambda_2}\cdot S_2^{-\lambda_1}\) zu erzeugende \(\mathfrak{G}_{p}'\) als reziprok.}

So sind die aus \(S_1\) und \(S_2\) zu erzeugenden Gruppen \(\mathfrak{G}_{p}\) und \(\mathfrak{G}_{p}'\) einander reziprok. Sind die Zahlen \(\lambda_1\), \(\lambda_2\) nicht durch \(p\) teilbar, so sind die beiden reziproken Gruppen \(\mathfrak{G}_{p}\) und \(\mathfrak{G}_{p}'\) nur dann gleich, wenn es eine den Kongruenzen:
\[\nu\lambda_2\equiv i\lambda_1,\quad -\lambda_1\equiv i\lambda_2 \pmod{p}\]
genügende Zahl \(i\) gibt. Dies setzt voraus, daß:
\[\lambda_1^{2}+\nu\lambda_2^{2}\equiv 0 \pmod{p}\]
zutrifft, daß also \(-\nu\) „quadratischer Rest“ von \(p\) ist\Fn{Vgl. „Dirichlet-Dedekind“, S. 75 ff.}. In diesem Falle gibt es zwei sich selbst reziproke Gruppen \(\mathfrak{G}_{p}\). Übrigens ordnen sich die Gruppen \(\mathfrak{G}_{p}\) zu Paaren als einander reziprok zusammen.

Für eine beliebige Abelsche \(\mathfrak{G}_{m}\) seien \(\chi_1\), \(\chi_2\), \(\cdots\), \(\chi_s\) irgendwelche \(s\) von den \(m\) Charakteren. Dann besteht der Satz: \emph{Alle Elemente \(T\) der \(\mathfrak{G}_{m}\), die den \(s\) Gleichungen:}
\[\EqKey{or-eq-914-8}\chi_1(T)=1,\quad \chi_2(T)=1,\cdots,\quad \chi_s(T)=1\tag{8}\]
\emph{genügen, bilden einen Teiler \(\mathfrak{G}_{\mu}\) von \(\mathfrak{G}_{m}\).} Wenn nämlich \(T_a\) und \(T_b\) zu diesen Elementen gehören, so gilt für jeden der \(s\) Charaktere
\[\chi(T_a\cdot T_b)=\chi(T_a)\cdot\chi(T_b)=1,\] \NFolio{FR1}{324}d. h. auch \(T_a\cdot T_b\) gehört zu ihnen. Aus dem Satze von \Go{or-f-FR1-322}{S. 322} geht hervor, daß wir durch den Ansatz \Go{or-eq-914-8}{(8)} jeden Teiler der Gruppe \(\mathfrak{G}_{m}\) gewinnen können. Wir müssen übrigens die zum Teiler \(\mathfrak{G}_{\mu}\) gehörende Gruppe \(\mathfrak{G}_{t}^{(\chi)}\) aus den \(s\) Charakteren \(\chi_1\), \(\chi_2\), \(\cdots\), \(\chi_s\) durch Zusammensetzung erzeugen können. Nach dem eben genannten Satze von \Go{or-f-FR1-322}{S. 322} gehören nämlich die \(s\) Charaktere \(\chi_1\), \(\chi_2\), \(\cdots\), \(\chi_s\) der \(\mathfrak{G}_{t}^{(\chi)}\) an. Würden sie aber noch nicht die gesamte \(\mathfrak{G}_{t}^{(\chi)}\), sondern nur erst einen echten Teiler \(\mathfrak{G}_{t'}^{(\chi)}\) dieser Gruppen\Sic{102} erzeugen, so gäbe es nach dem Satze von \Go{or-f-FR1-322}{S. 322} die zur \(\mathfrak{G}_{t'}\) gehörende reziproke Gruppe \(\mathfrak{G}_{\mu'}\), die \(\mathfrak{G}_{\mu}\) als echten Teiler enthielte. Die Elemente \(T\) wären also noch nicht alle die Gleichungen \Go{or-eq-914-8}{(8)} befriedigenden Elemente von \(\mathfrak{G}_{m}\).

\Head{\SecKey{3.2-s6}\HeadMark{3.2-h915}{§ 6. Zweiseitige Elemente einer Abelschen Gruppe}§ 6. Zweiseitige Elemente einer Abelschen Gruppe.}
Im Anschluß an Benennungen, die in der Theorie der ganzzahligen binären quadratischen Formen bzw. bei einer in dieser Theorie auftretenden wichtigen Abelschen Grupppe\Sic{103}\Fn{Es handelt sich um die Gruppe der Komposition der Klassen quadratischer Formen einer gegebenen Diskriminante. Diese Gruppe wird im dritten Bande des vorliegenden Werkes eine wichtige Rolle spielen.} gebraucht werden, bezeichnet man ein Element \(S\) einer Abelschen Gruppe \(\mathfrak{G}_{m}\), das der Gleichung \(S^{2}=1\) genügt, als ein „\emph{zweiseitiges Element}“. Diese Elemente sind also das Einheitselement und die Elemente der Periode \(2\). Soll außer dem Einheitselemente noch ein zweiseitiges Element auftreten, so muß also die Ordnung \(m\) der Gruppe gerade sein.

Um die Anzahl der zweiseitigen Elemente zu bestimmen, nehmen wir an, daß \(\varkappa\) unter den Invarianten der Gruppe Potenzen von \(2\) sind. Man kann dann nach \Go{or-f-FR1-312}{S. 312} ff. eine Basis \((S_1,\penalty300  S_2,\penalty300  \cdots,\penalty300  S_k)\) so wählen, daß die Perioden \(l_1\), \(l_2\), \(\cdots\), \(l_\varkappa\) der \(\varkappa\) ersten Elemente der Basis gerade, während die übrigen \((k-\varkappa)\) Perioden ungerade sind. Soll das Element:
\[S=S_1^{\lambda_1}\cdot S_2^{\lambda_2}\cdots S_k^{\lambda_k}\]
zweiseitig sein, so muß \(S^{2}=1\) und also:
\[2\lambda_1\equiv 0 \pmod{l_1},\quad 2\lambda_2\equiv 0 \pmod{l_2},\quad \cdots,\quad 2\lambda_k\equiv 0 \pmod{l_k}\]
sein. Die \((k-\varkappa)\) letzten Kongruenzen haben wegen ihrer ungeraden Moduln je nur die eine Lösung \(\lambda\equiv 0\), während die \(\varkappa\) ersten Kongruenzen, die gerade Moduln haben, je zwei Lösungen \(\lambda\equiv 0\) und \(\lambda\equiv\frac{1}{2}l\) haben. Die zweiseitigen Elemente sind also durch:
\[S=S_1^{\alpha_1\frac{l_1}{2}}\cdot S_2^{\alpha_2\frac{l_2}{2}}\cdots S_\varkappa^{\alpha_\varkappa\frac{l_\varkappa}{2}}\tag{1}\]
gegeben, wo das einzelne \(\alpha\) die Werte \(0\) und \(1\) durchläuft. Wir haben also \(2^{\varkappa}\) Kombinationen von Zahlen \(\alpha\) und notieren den Satz: \emph{Es gibt in der Abelschen Gruppe \(\mathfrak{G}_{m}\) mit \(\varkappa\) geraden Invarianten im ganzen \(2^{\varkappa}\) zweiseitige Elemente, die einen Teiler \(\mathfrak{G}_{2^{\varkappa}}\) der Ordnung \(2^{\varkappa}\) bilden.} In der Tat ist leicht ersichtlich, daß zwei zweiseitige Elemente zusammengesetzt stets wieder ein zweiseitiges Element ergeben.

\NFolio{FR1}{325}Irgend ein Charakter \(\chi\) hat für ein zweiseitiges Element \(S\) den Wert \(\chi(S)=\pm 1\), da \(\chi(S)^{2}=\chi(S^{2})=\chi(1)=1\) sein muß. In der Gruppe \(\mathfrak{G}_{m}^{(\chi)}\), die nach \Go{or-f-FR1-319}{S. 319} auf die \(\mathfrak{G}_{m}\) isomorph beziehbar ist, entsprechen den zweiseitigen Elementen \(S\) die sogenannten „\emph{zweiseitigen Charaktere}“. Es handelt sich dabei um die Charaktere, die für \emph{alle} Elemente \(S\) stets nur die Werte \(+1\) oder \(-1\) annehmen können. \emph{Unter den \(m\) Charakteren \(\chi\) sind also im ganzen \(2^{\varkappa}\) zweiseitige enthalten, die für sich einen Teiler \(\mathfrak{G}_{2^{\varkappa}}^{(\chi)}\) in der \(\mathfrak{G}_{m}^{(\chi)}\) bilden.} Die isomorphe Zuordnung der Gruppen \(\mathfrak{G}_{m}\) und \(\mathfrak{G}_{m}^{(\chi)}\) ist nach \Go{or-f-FR1-319}{S. 319} von der Auswahl der Basis \((S_1,\penalty300  S_2,\penalty300  \cdots,\penalty300  S_k)\) und der primitiven Einheitswurzeln \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_k\) abhängig. Indessen ist die Gruppe \(\mathfrak{G}_{2^{\varkappa}}^{(\chi)}\) der zweiseitigen Charaktere einzig und wird also, welche besondere isomorphe Beziehung der Gruppen \(\mathfrak{G}_{m}\) und \(\mathfrak{G}_{m}^{(\chi)}\) auch vorliegen mag, stets der gleichfalls einzigen \(\mathfrak{G}_{2^{\varkappa}}\) der zweiseitigen Elemente entsprechen.

Nach einem \Go{or-f-FR1-322}{S. 322} ausgesprochenen Satze kann man die zur Gruppe \(\mathfrak{G}_{2^{\varkappa}}\) reziproke Gruppe \(\mathfrak{G}_{m\cdot 2^{-\varkappa}}\) als Gruppe aller Elemente erklären, für die die zweiseitigen Charaktere durchweg den Wert \(1\) haben. Auch diese Gruppe \(\mathfrak{G}_{m\cdot 2^{-\varkappa}}\), für die wir die besondere Bezeichnung \(\mathfrak{H}\) einführen, ist ihrer eben gegebenen Erklärung zufolge einzig und also unabhängig von der besonderen etwa gewählten Zuordnung der Gruppen \(\mathfrak{G}_{m}\) und \(\mathfrak{G}_{m}^{(\chi)}\). Für die zum Teiler \(\mathfrak{H}\) gehörenden Nebengruppen gebrauchen wir die Bezeichnungen:
\[\EqKey{or-eq-919-2}\mathfrak{H},\quad \mathfrak{H}_1,\quad \mathfrak{H}_2,\quad \cdots,\quad \mathfrak{H}_{2^{\varkappa}-1}.\tag{2}\]
Sie sind dadurch bestimmt, daß für die \(m\cdot 2^{-\varkappa}\) Elemente der einzelnen Nebengruppe irgend ein zweiseitiger Charakter \(\chi\) stets einen und denselben Wert hat. Man sagt (wieder im Anschluß an eine in der Theorie der ganzzahligen binären quadratischen Formen übliche Sprechweise), \emph{daß die Systeme \Go{or-eq-919-2}{(2)} die \(2^{\varkappa}\) „Geschlechter“ der Elemente der \(\mathfrak{G}_{m}\) liefern.} Im einzelnen Geschlechte sind also immer \(m\cdot 2^{-\varkappa}\) Elemente vereint, die für die \(2^{\varkappa}\) zweiseitigen Charaktere ein und dasselbe Wertsystem liefern. Das erste Geschlecht \(\mathfrak{H}\), das von der zur \(\mathfrak{G}_{2^{\varkappa}}\) reziproken Gruppe geliefert wird, wird insbesondere das „\emph{Hauptgeschlecht}“ genannt. Die Elemente des Hauptgeschlechtes ergeben für die zweiseitigen Charaktere durchweg die Werte \(+1\).

\Head{\SecKey{3.2-s7}\HeadMark{3.2-h920}{§ 7. Gruppe der φ(n) Zahlklassen mod n}§ 7. Gruppe der \(\varphi(n)\) Zahlklassen \(\mkern-8mu\mon{n}\).}
Als Beispiel einer bemerkenswerten Abelschen Gruppe betrachten wir die erste der drei \Go{or-f-FR1-265}{S. 265} ff. betrachteten Gruppen. Unter \(n\) verstehen wir wie damals eine ganze positive Zahl, deren Primfaktorenzerlegung wir jetzt in der Gestalt:
\[\EqKey{or-eq-921-1}n=2^{\nu}\cdot p_1^{\nu_1}\cdot p_2^{\nu_2}\cdots p_k^{\nu_k}\tag{1}\]
schreiben. Die \(p_1\), \(p_2\), \(\cdots\), \(p_k\) seien die verschiedenen ungeraden Primzahlen, die in \(n\) aufgehen, so daß die Exponenten \(\nu_1\), \(\nu_2\), \(\cdots\), \(\nu_k\geqq 1\) sind; der erste Exponent \(\nu\) ist \(\geqq 0\), nämlich \(=0\), wenn \(n\) ungerade ist. Unter den \(n\mon{n}\) zu unterscheidenden Zahlklassen sind \(\varphi(n)\) Klassen nach \Go{or-f-FR1-265}{S. 265} aus Zahlen zusammengesetzt, die teilerfremd gegen \(n\) sind. Diese \NFolio{FR1}{326}Klassen hatten wir damals durch \(K_0\), \(K_1\), \(\cdots\), \(K_{\varphi-1}\) bezeichnet; sie mögen durch diejenigen unter den Zahlen \(1\), \(2\), \(3\), \(\cdots\), \(n-1\) repräsentiert werden, die teilerfremd gegen \(n\) sind, wobei \(K_0\) insbesondere aus allen \(\mkern-8mu\mon{n}\) mit \(1\) kongruenten Zahlen bestehe.

Zum besseren Anschluß an die voraufgehenden Entwicklungen wollen wir jetzt diese \(\varphi(n)\) Zahlklassen durch \(S_0\), \(S_1\), \(\cdots\), \(S_{\varphi-1}\) bezeichnen. \emph{In der Tat bilden sie die Elemente einer Abelschen Gruppe \(\mathfrak{G}_{\varphi}\) der Ordnung \(\varphi(n)\), wobei die Zusammensetzung der Elemente auf die} \Go{or-f-FR1-266}{S. 266} \emph{erklärte elementare Multiplikation der Klassen hinausläuft.} Daß nämlich die Gruppeneigenschaft I, \Go{or-f-FR1-268}{S. 268}, vorliegt, wurde damals bereits auseinandergesetzt. Das assoziative Gesetz II und auch das kommutative Gesetz sind hier selbstverständlich, da es sich um die gewöhnliche Multiplikation bei der Zusammensetzung der Elemente handelt. Die Gruppeneigenschaft III ergibt sich leicht aus der Tatsache, daß die Kongruenz \(ax\equiv 1 \pmod{n}\), in der \(a\) teilerfremd gegen \(n\) ist, eine und nur eine Lösung \(x\) hat, die gleichfalls teilerfremd gegen \(n\) ist\Fn{Siehe „Dirichlet-Dedekind“, S. 45.}. Man bezeichnet diese Lösung kurz durch \(a^{-1}\). Es folgt hieraus, daß es zu jeder unter den \(\varphi(n)\) Zahlklassen \(S\) eine Zahlklasse \(S'\) gibt, die als Produkt \(S\cdot S'\) die durch \(1\) repräsentierte Klasse \(S_0\) ergibt, und die demnach durch \(S^{-1}\) bezeichnet werden mag. Es gibt also zu jedem Elemente \(S\) ein bestimmtes inverses Element \(S^{-1}\). Hieraus folgt die Gruppeneigenschaft III für die \(S_0\), \(S_1\), \(\cdots\), \(S_{\varphi-1}\) sehr leicht. Ist nämlich \(S_i\neq S_k\), so ist z. B. auch \(S_i\cdot S\neq S_k\cdot S\). Wäre nämlich \(S_i\cdot S=S_k\cdot S\), so würde:
\[(S_iS)\cdot S^{-1}=(S_k\cdot S)\cdot S^{-1},\quad S_i\cdot(S\cdot S^{-1})=S_i=S_k\cdot(S\cdot S^{-1})=S_k\]
folgen\Fn{Alle \(n\mon{n}\) zu unterscheidenden Klassen \(K_0\), \(K_1\), \(\cdots\), \(K_{n-1}\) bilden keine Gruppe. Ist nämlich \(K_0\) die durch \(0\) repräsentierte Klasse, so gilt \(K_0\cdot K_i=K_0\cdot K_j\) auch, wenn \(K_i\neq K_j\) ist. Die Gruppeneigenschaft III ist also nicht erfüllt.}.

Da die Periode jedes Elementes \(S\) ein Teiler der Gruppenordnung \(\varphi(n)\) ist, so gilt \(S^{\varphi(n)}=1\). Die \(\varphi(n)^{\text{te}}\) Potenz jeder gegen \(n\) teilerfremden ganzen Zahl \(a\) genügt demnach der Kongruenz:
\[a^{\varphi(n)}\equiv 1 \pmod{n},\tag{2}\]
und insbesondere gilt, falls \(n\) eine Primzahl \(p\) ist:
\[a^{p-1}\equiv 1 \pmod{p}.\tag{3}\]
Die Kongruenz \(\varphi(n)^{\text{ten}}\) Grades:
\[\EqKey{or-eq-923-4}x^{\varphi(n)}\equiv 1 \pmod{n}\tag{4}\]
hat demnach \(\varphi(n)\) inkongruente Lösungen, nämlich die \(\varphi(n)\) inkongruenten gegen \(n\) teilerfremden Zahlen. Die Gruppe \(\mathfrak{G}_{\varphi(n)}\) ist stets und nur dann zyklisch, wenn in ihr ein Element der Periode \(\varphi(n)\) nachweisbar ist. Dann hat die Kongruenz \Go{or-eq-923-4}{(4)} eine Lösung \(x\equiv g\), von der die niederste mit \(1\) kongruente Potenz \(g^{\varphi(n)}\) ist. Von den \(\varphi(n)\) Potenzen:
\[\EqKey{or-eq-923-5}g, g^{2}, g^{3}, \cdots, g^{\varphi-1}, g^{\varphi}\equiv 1\tag{5}\] \NFolio{FR1}{327}können keine zwei kongruent sein. Wäre nämlich \(g^{\nu}\equiv g^{\nu'}\) und etwa \(\nu<\nu'\), so wäre \(g^{\nu'-\nu}\equiv 1 \pmod{n}\), entgegen der Tatsache, daß erst \(g^{\varphi}\equiv 1 \pmod{n}\) ist. Da übrigens die Zahlen \Go{or-eq-923-5}{(5)} alle teilerfremd gegen \(n\) sind, so stellen sie ein volles System inkongruenter gegen \(n\) teilerfremder Zahlen \(\mkern-8mu\mon{n}\) dar. Eine Zahl \(g\) dieser Art bezeichnet man als eine „\emph{primitive Wurzel}“ der Kongruenz \Go{or-eq-923-4}{(4)} oder kurz als eine „\emph{primitive Wurzel}“ von \(n\).

Für die Struktur unserer Gruppe \(\mathfrak{G}_{\varphi}\) ist also vor allem die Frage nach der Existenz primitiver Wurzeln von \(n\) grundlegend. Die Zahlentheorie antwortet hierauf durch folgenden Satz\Fn{Siehe wegen des Beweises „Dirichlet-Dedekind“, S. 67 ff. und S. 332 ff.}: \emph{Es gibt primitive Wurzeln von \(n\) stets und nur dann, wenn \(n\) die Potenz einer ungeraden Primzahl oder das Doppelte einer solchen Potenz oder \(=1\) oder \(2\) oder \(4\) ist. Ist \(n=2^{\nu}\) mit \(\nu\geqq 3\) und also \(\varphi(n)=\varphi(2^{\nu})=2^{\nu-1}\), so stellen die beiden Systeme zu je \(\frac{1}{2}\varphi(n)\) Zahlen:}
\[5, 5^{2}, 5^{3}, \cdots, 5^{2^{\nu-2}}\equiv 1\text{ \emph{und} }-5, -5^{2}, -5^{3}, \cdots, -5^{2^{\nu-2}}\equiv -1\]
\emph{Repräsentanten unserer \(\varphi(n)\) Zahlklassen dar.} Sehen wir von den Fällen \(n=1\) und \(n=2\) ab, so folgt: \emph{Die Gruppe \(\mathfrak{G}_{\varphi(n)}\) ist stets und nur dann zyklisch, wenn \(n\) die Potenz \(p^{\nu}\) einer ungeraden Primzahl \(p\) oder das Doppelte \(2p^{\nu}\) einer solchen Potenz ist, oder wenn \(n=4\) ist. Ist \(n=2^{\nu}\) mit \(\nu\geqq 3\), so ist in \(\mathfrak{G}_{\varphi}\) ein zyklischer Teiler \(\mathfrak{G}_{\frac{1}{2}\varphi}\) nachweisbar.}

Man kann nun leicht eine Basis der Gruppe \(\mathfrak{G}_{\varphi(n)}\) für ein beliebiges \(n\) der Primfaktorenzerlegung \Go{or-eq-921-1}{(1)} von der Bauart der \Go{or-f-FR1-312}{S. 312} ff. betrachteten Basen herstellen. Es seien zunächst \(g_1'\), \(g_2'\), \(\cdots\), \(g_k'\) irgendwelche \(k\) primitiven Wurzeln von \(p_1^{\nu_1}\), \(p_2^{\nu_2}\), \(\cdots\), \(p_k^{\nu_k}\). Die einzelne von ihnen \(g_i'\) kann dann auch durch irgend eine \(\mkern-8mu\mon{p_i^{\nu_i}}\) mit ihr kongruente Zahl \(g_i\) ersetzt werden. Wir machen hiervon Gebrauch, indem wir:
\[g_i=g_i'+h_ip_i^{\nu_i}\equiv 1 \pmod{n\cdot p_i^{-\nu_i}}\]
ansetzen. Eine dieser Kongruenz genügende ganze Zahl \(h_i\) ist stets angebbar, da \(p_i^{\nu_i}\) teilerfremd gegen den Modul \(n\cdot p_i^{-\nu_i}\) ist\Fn{Vgl. „Dirichlet-Dedekind“, S. 45.}. Die Zahl \(g_i\) ist dann eine primitive Wurzel von \(p_i^{\nu_i}\) und genügt, wenn wir zur Abkürzung:
\[\varphi(p_i^{\nu_i})=(p_i-1)p_i^{\nu_i-1}=l_i\tag{6}\]
schreiben, zugleich der Kongruenz:
\[g_i^{l_i}\equiv 1 \pmod{n}.\]
Das der Zahl \(g_i\) entsprechende Element \(S_i\) erzeugt nun einen zyklischen Teiler \(\mathfrak{G}_{l_i}\) der Ordnung \(l_i\) der Gruppe \(\mathfrak{G}_{\varphi(n)}\). In den beiden Fällen \(\nu=0\) und \(\nu=1\), wo \(\varphi(n)=l_1\cdot l_2\cdots l_k\) gilt, erhalten wir ein System von Repräsentanten aller \(\varphi(n)\) Klassen \(S\), indem wir die Produkte bilden:
\[\EqKey{or-eq-925-7}g_1^{\lambda_1}\cdot g_2^{\lambda_2}\cdots g_k^{\lambda_k}\tag{7}\]
und \(\lambda_1\) ein volles Restsystem \(\mkern-8mu\mon{l_1}\) durchlaufen lassen, \(\lambda_2\) ein solches \(\mkern-8mu\mon{l_2}\) usw. Alle \(\varphi(n)\) Zahlen \Go{or-eq-925-7}{(7)} sind nämlich gegen \(n\) teilerfremd, und \NFolio{FR1}{328}man zeigt leicht, daß keine zwei von ihnen \(\mkern-8mu\mon{n}\) kongruent sind\Fn{Würden nämlich die beiden Exponentensysteme \(\lambda_1\), \(\lambda_2\), \(\cdots\), \(\lambda_k\) und \(\lambda_1'\), \(\lambda_2'\), \(\cdots\), \(\lambda_k'\) zwei \(\mkern-8mu\mon{n}\) kongruente Zahlen liefern, so wären diese Zahlen auch \(\mkern-8mu\mon{p_i^{\nu_i}}\) kongruent. Da aber bezüglich dieses Moduls die \((k-1)\) Zahlen \(g_0\Sic{104}\), \(\cdots\), \(g_{i-1}\), \(g_{i+1}\), \(\cdots\), \(g_k\) mit \(1\) kongruent sind, so würde: \[g_i^{\lambda_i'}\equiv g_i^{\lambda_i} \pmod{p_i^{\nu_i}}\] folgen, woraus sich \(\lambda_i'=\lambda_i\) ergibt.}. \emph{Dementsprechend haben wir in den beiden Fällen \(\nu=0\) und \(\nu=1\), d. h. wenn \(n\) entweder ungerade oder das Doppelte einer ungeraden Zahl ist, in \((S_1,\penalty300  S_2,\penalty300  \cdots,\penalty300  S_k)\) eine Basis der Gruppe \(\mathfrak{G}_{\varphi(n)}\).}

Ist zweitens \(\nu=2\), also \(n\) das Vierfache einer ungeraden Zahl, so setze man noch die Zahl \(g'=\frac{1}{2}n+1\) hinzu, die \(\equiv 3 \pmod{4}\) und also primitive Wurzel von \(4\) ist und zugleich der Kongruenz \(g'\equiv 1 \pmod{\frac{1}{4}n}\) genügt. Jetzt hat man \(\varphi(n)=2\cdot l_1\cdot l_2\cdots l_k\) und gewinnt im Ansatze:
\[g'^{\lambda'}\cdot g_1^{\lambda_1}\cdot g_2^{\lambda_2}\cdots g_k^{\lambda_k},\tag{8}\]
wo \(\lambda'\) die Zahlen \(0\) und \(1\) durchläuft und die \(\lambda_1\), \(\lambda_2\), \(\cdots\), \(\lambda_k\) die bisherige Bedeutung haben, ein System von \(\varphi(n)\) gegen \(n\) teilerfremden und \(\mkern-8mu\mon{n}\) inkongruenten Zahlen. Der Zahl \(g'\) entspreche das Element \(S'\). Dann gilt der Satz: \emph{Ist \(\nu=2\) und also \(n\) das Vierfache einer ungeraden Zahl, so hat man in \((S',\penalty300  S_1,\penalty300  S_2,\penalty300  \cdots,\penalty300  S_k)\) eine Basis der Gruppe \(\mathfrak{G}_{\varphi(n)}\).}

Ist drittens \(\nu>2\), so bestimmen wir neben den primitiven Wurzeln \(g_1\), \(g_2\), \(\cdots\), \(g_k\) zwei ganze Zahlen \(g'\) und \(g''\) entsprechend den Bedingungen:
\[g'=h'\cdot 2^{\nu}-1\equiv 1,\quad g''=h''\cdot 2^{\nu}+5\equiv 1 \pmod{n\cdot 2^{-\nu}}.\]
Da \(2^{\nu}\) teilerfremd gegen den Modul \(n\cdot 2^{-\nu}\) ist, so gibt es ganze Zahlen \(h'\) und \(h''\), die diesen Kongruenzen genügen. Nach den obigen Angaben über die Darstellung aller Wurzeln der Kongruenz \Go{or-eq-923-4}{(4)}, falls \(n=2^{\nu}\) ist, haben wir jetzt ein System von \(\varphi(n)\) gegen \(n\) teilerfremden und \(\mkern-8mu\mon{n}\) inkongruenten Zahlen im Ansatze:
\[g'^{\lambda'}\cdot g''^{\lambda''}\cdot g_1^{\lambda_1}\cdot g_2^{\lambda_2}\cdots g_k^{\lambda_k},\tag{9}\]
wenn \(\lambda'\) die Werte \(0\) und \(1\) durchläuft, \(\lambda''\) die Werte \(0\), \(1\), \(2\), \(\cdots\), \(\frac{1}{2}\varphi(2^{\nu})=2^{\nu-2}\Sic{105}\), und wenn \(\lambda_1\), \(\lambda_2\), \(\cdots\), \(\lambda_k\) im obigen Sinne gebraucht werden. Zu den beiden Zahlen \(g'\) und \(g''\) mögen die Elemente \(S'\) und \(S''\) der Gruppe \(\mathfrak{G}_{\varphi(n)}\) gehören. Man hat dann als dritten Satz: \emph{Ist \(\nu\geqq 3\) und also \(n\) durch \(8\) teilbar, so hat man in \((S',\penalty300  S'',\penalty300  S_1,\penalty300  S_2,\penalty300  \cdots,\penalty300  S_k)\) eine Basis der Abelschen Gruppe \(\mathfrak{G}_{\varphi(n)}\).}

In den drei hiernach zu unterscheidenden Fällen sind die Perioden der Basiselemente:
\[l_1=(p_1-1)p_1^{\nu_1-1}, l_2=(p_2-1)p_2^{\nu_2-1}, \cdots, l_k=(p_k-1)p_k^{\nu_k-1},\tag*{1.}\]
\[l'=2,\quad l_1,\quad l_2,\cdots, l_k,\tag*{2.}\]
\[l'=2,\quad l''=2^{\nu-2},\quad l_1,\quad l_2,\cdots, l_k.\tag*{3.}\]
Die in diesen Zahlen \(l\) auftretenden Primzahlpotenzen sind in jedem Falle die „\emph{Invarianten}“ der Gruppe \(\mathfrak{G}_{\varphi(n)}\). Nehmen wir als Beispiel \(n=17640\) \NFolio{FR1}{329}\(=2^{3}\cdot 3^{2}\cdot 5\cdot 7^{2}\), so liegt der Fall 3 vor, und wir haben es mit einer Gruppe \(\mathfrak{G}_{4032}\) der Ordnung \(4032\) zu tun. Die Invarianten dieser Gruppe sind \(4\), \(2\), \(2\), \(2\), \(2\), \(3\), \(3\), \(7\).

Die Anzahl \(\varkappa\) der Invarianten, die Potenzen von \(2\) darstellen, ist in den drei Fällen bzw. gleich \(k\), \(k+1\) und \(k+2\). Entsprechend ist die Anzahl der zweiseitigen Elemente und damit der zweiseitigen Charaktere bzw. \(2^{k}\), \(2\cdot 2^{k}\) und \(4\cdot 2^{k}\). Bei der eben betrachteten \(\mathfrak{G}_{4032}\) bilden die zweiseitigen Elemente eine Gruppe \(\mathfrak{G}_{32}\), und die zugehörige reziproke Gruppe ist eine \(\mathfrak{G}_{126}\). Ist \(n\) eine ungerade Primzahl \(p\), so ist \(\varkappa=1\), und man hat zwei zweiseitige Charaktere, also neben dem Einheitscharakter noch einen zweiten. Dieser zweite zweiseitige Charakter wird durch das \emph{Legendresche Zeichen} \(\left(\frac{a}{p}\right)\) aus der Theorie der quadratischen Reste geliefert, wo \(a\) eine die Zahlklasse \(S\) repräsentierende Zahl ist\Fn{Man vgl. „Dirichlet-Dedekind“, S. 78 ff.}. In der Tat hat das Symbol \(\left(\frac{a}{p}\right)\) für die \((p-1)\) Zahlen \(a\) eines Systems durch \(p\) nicht teilbarer und \(\mkern-8mu\mon{p}\) inkongruenter Zahlen nur die Werte \(+1\) oder \(-1\), so daß dem einzelnen Gruppenelemente \(S\) ein bestimmter unter diesen beiden Werten zugehört. Andererseits genügt das Legendresche Zeichen der Bedingung:
\[\left(\frac{a\cdot b}{p}\right)=\left(\frac{a}{p}\right)\cdot\left(\frac{b}{p}\right),\]
so daß die für einen Gruppencharakter wesentliche Eigenschaft \Go{or-eq-895-1}{(1)}, \Go{or-f-FR1-317}{S. 317}, dem Legendreschen Zeichen in der Tat zukommt. Die Gruppe \(\mathfrak{G}_{2}\) der zweiseitigen Elemente wird hier von den beiden durch \(1\) und \((p-1)\) repräsentierten Zahlklassen geliefert. Die zur \(\mathfrak{G}_{2}\) reziproke Gruppe \(\mathfrak{G}_{\frac{1}{2}(p-1)}\) entspricht den \(\frac{1}{2}(p-1)\) quadratischen Resten von \(p\).

\selectlanguage{german}\frenchspacing
\UnitStart{3.3}{PART THREE, CHAPTER 3}{3.3. Permutationsgruppen}
\Source{Braunschweig: Vieweg, 1924, pp.~329--353}
\PaperTitle{Drittes Kapitel.\NL Permutationsgruppen.}
\Head{\SecKey{3.3-s1}\HeadMark{3.3-h930}{§ 1. Erklärung der Permutationsgruppen}§ 1. Erklärung der Permutationsgruppen.}
Während die bisher entwickelten allgemeinen Sätze über endliche Gruppen unabhängig waren von der besonderen Bedeutung, welche die Elemente der Gruppe \(\mathfrak{G}_{m}\) etwa haben mochten, sollen sich die folgenden Ausführungen auf Gruppen von Permutationen beziehen. Es seien \(n\) gleichartige Dinge vorgelegt, die wir numerieren, und denen wir ihre Nummern \(1\), \(2\), \(3\), \(\cdots\), \(n\) als Namen beilegen. Es gibt dann im ganzen \(n!\) verschiedene Anordnungen dieser Dinge. Eine erste Anordnung der \(n\) Dinge ist \(1\), \(2\), \(3\), \(\cdots\), \(n\), wobei die Nummern ihrer natürlichen Reihenfolge nach angeschrieben sind. Irgend eine der \(n!\) Anordnungen sei durch \(a_1\), \(a_2\), \(a_3\), \(\cdots\), \(a_n\) \NFolio{FR1}{330}bezeichnet, so daß die \(a_k\) die Zahlen \(1\), \(2\), \(3\), \(\cdots\), \(n\) in der fraglichen Anordnung sind. Unter der Operation \(S_a\) wollen wir den gleichzeitigen Ersatz des Dinges \(1\) durch \(a_1\), \(2\) durch \(a_2\) usw., allgemein \(k\) durch \(a_k\) verstehen. Wir nennen diese Operation \(S_a\) eine „\emph{Permutation}“ der \(n\) Dinge, so daß es den \(n!\) Anordnungen \(a_1\), \(a_2\), \(a_3\), \(\cdots\), \(a_n\) entsprechend \(n!\) verschiedene Permutationen der \(n\) Dinge gibt.

Die Permutation \(S_a\) kann symbolisch durch:
\[\EqKey{or-eq-932-1}S_a=\begin{pmatrix} 1, & 2, & 3, & \cdots, & n \\ a_1, & a_2, & a_3, & \cdots, & a_n \end{pmatrix}\tag{1}\]
bezeichnet werden, wobei also dasjenige Ding \(a_k\), durch welches \(k\) ersetzt werden soll, unter \(k\) steht. Die in der oberen Zeile gewählte Anordnung ist ohne Bedeutung. Man kann \(S_a\) auch z. B. so bezeichnen:
\[S_a=\begin{pmatrix} 2, & 5, & 1, & \cdots, & n-3 \\ a_2, & a_5, & a_1, & \cdots, & a_{n-3} \end{pmatrix},\]
wenn nur in der ersten Zeile jedes der \(n\) Dinge einmal untergebracht ist und unter \(k\) allemal \(a_k\) steht. Als eine noch etwas kürzere Bezeichnung von \(S_a\) benutzen wir übrigens \(S_a=(k, a_k)\).

Die Permutation \(S_0=(k, k)\), bei der jedes Ding durch sich selbst ersetzt wird, heißt die „\emph{identische Permutation}“. Da sie das Einheitselement der zu erklärenden Gruppe liefern wird, so bezeichnet man sie auch kurz durch \(1\). Die Permutation \((a_k, k)\), bei der umgekehrt \(a_1\) durch \(1\), \(a_2\) durch \(2\) usw. ersetzt wird, heißt zur Permutation \(S_a\) „\emph{invers}“ und wird durch \(S_a^{-1}\) bezeichnet.

Übt man zuerst \(S_a=(k, a_k)\) und sodann die Permutation \(S_b=(k, b_k)=(a_k, b_{a_k})\) aus, so liegt wieder nur eine Permutation vor, nämlich \((k, b_{a_k})\), die wir symbolisch durch das Produkt \(S_b\cdot S_a\) bezeichnen:
\[S_b\cdot S_a=(k, b_{a_k})=\begin{pmatrix} 1, & 2, & \cdots, & n \\ b_{a_1}, & b_{a_2}, & \cdots, & b_{a_n} \end{pmatrix}.\tag{2}\]
Man kann auch sofort solche symbolische Produkte von drei oder mehr Faktoren bilden, die immer wieder Permutationen liefern. Das System aller \(n!\) Permutationen besitzt also die Gruppeneigenschaft I. Man findet ferner leicht, daß für die fraglichen Produkte das assoziative Gesetz gilt. Ist nämlich neben \(S_a\) und \(S_b\) eine dritte Permutation gegeben durch \(S_c=(k, c_k)=\left(b_{a_k}, c_{b_{a_k}}\right)\), so ist:
\[\EqKey{or-eq-934-3}S_c\cdot(S_b\cdot S_a)=\left(k, c_{b_{a_k}}\right).\tag{3}\]
Andererseits gilt:
\[S_c\cdot S_b=\left(k, c_{b_k}\right)=\left(a_k, c_{b_{a_k}}\right),\]
so daß \((S_c\cdot S_b)\cdot S_a\) zu der unter \Go{or-eq-934-3}{(3)} angegebenen Permutation \(S_c\cdot(S_b\cdot S_a)\) zurückführt. Also ist auch die Gruppeneigenschaft II erfüllt. Sind endlich die Permutationen \(S_b=\left(a_k, b_{a_k}\right)\) und \(S_c=\left(a_k, c_{a_k}\right)\) verschieden, so sind stets auch \(S_b\cdot S_a=\left(k, b_{a_k}\right)\) und \(S_c\cdot S_a=\left(k, c_{a_k}\right)\) verschieden, und ebenso ist \(S_a\cdot S_b\neq S_a\cdot S_c\), so daß auch die Gruppeneigenschaft III vorliegt. \emph{Alle} \NFolio{FR1}{331}\emph{\(n!\) Permutationen von \(n\) Dingen bilden, als Elemente aufgefaßt, eine Gruppe \(\mathfrak{G}_{n!}\) der Ordnung \(n!\), die wir als eine „Permutationsgruppe“ bezeichnen.} Die Anzahl \(n\) der Dinge soll der „\emph{Grad}“ der Gruppe \(\mathfrak{G}_{n!}\) heißen.

Auch jeder Teiler der \(\mathfrak{G}_{n!}\) soll als eine „\emph{Permutationsgruppe}“ gelten. Ihnen gegenüber wird die Gesamtgruppe \(\mathfrak{G}_{n!}\) auch als die „\emph{symmetrische Permutationsgruppe}“ oder kurz als die „\emph{symmetrische Gruppe}“ des Grades \(n\) bezeichnet\Fn{Handelt es sich um die \(n!\) Permutationen von \(n\) Variablen \(x_1\), \(x_2\), \(\cdots\), \(x_n\), so sind die „symmetrischen Funktionen“ (vgl. \Go{or-f-FR1-99}{S. 99}) der \(x_1\), \(x_2\), \(\cdots\), \(x_n\) gegenüber den Operationen der \(\mathfrak{G}_{n!}\) unveränderlich.}. Übrigens sind in der symmetrischen Gruppe \(\mathfrak{G}_{n!}\) alle voraufgehenden Gruppen \(\mathfrak{G}_{(n-1)!}\), \(\mathfrak{G}_{(n-2)!}\), \(\cdots\) als Teiler enthalten. So wird z. B. der Teiler \(\mathfrak{G}_{(n-1)!}\) von allen Permutationen \Go{or-eq-932-1}{(1)} mit \(a_n=n\) geliefert. Wir ziehen hieraus den Schluß, \emph{daß die Permutationsgruppen \(\mathfrak{G}_{n!}\) nicht kommutativ sind.} Die in allen weiter folgenden Gruppen \(\mathfrak{G}_{4!}\), \(\mathfrak{G}_{5!}\), \(\cdots\) enthaltene \(\mathfrak{G}_{6}\) des Grades \(3\) ist nämlich nicht kommutativ. Setzen wir etwa:
\[S_1=\begin{pmatrix} 1, & 2, & 3 \\ 3, & 2, & 1 \end{pmatrix},\quad S_2=\begin{pmatrix} 1, & 2, & 3 \\ 2, & 3, & 1 \end{pmatrix},\]
so findet man leicht:
\[S_2\cdot S_1=\begin{pmatrix} 1, & 2, & 3 \\ 1, & 3, & 2 \end{pmatrix},\quad S_1\cdot S_2=\begin{pmatrix} 1, & 2, & 3 \\ 2, & 1, & 3 \end{pmatrix},\]
so daß in der Tat \(S_1\cdot S_2\neq S_2\cdot S_1\) ist.

Zur Bestimmung der Periode einer Permutation \(S\) und damit der Ordnung des aus \(S\) zu erzeugenden zyklischen Teilers von \(\mathfrak{G}_{n!}\) verfährt man so: Irgend eines der \(n\) Dinge \(\alpha_1\) möge bei Ausübung von \(S\) in \(\alpha_2\) übergehen, \(\alpha_2\) aber in \(\alpha_3\), \(\alpha_3\) in \(\alpha_4\) usw. Man verfolge nun die Reihe \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\cdots\), bis man zum ersten Male zu einem Dinge \(\alpha_{\tau+1}\) gelangt, das in dieser Reihe schon einmal aufgetreten ist. Dann sind die Dinge \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_\tau\) durchweg verschieden, und \(\alpha_{\tau+1}\) ist notwendig gleich \(\alpha_1\). Wäre nämlich \(\alpha_{\tau+1}=\alpha_k\) mit \(k>1\), so würden auch die durch \(S^{-1}\) aus \(\alpha_{\tau+1}\) und \(\alpha_k\) hervorgehenden Dinge \(\alpha_\tau\) und \(\alpha_{k-1}\) gleich sein, und also würde \(\alpha_{\tau+1}\) nicht das erste Ding der Reihe \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\cdots\) sein, das in ihr schon einmal aufgetreten ist. Die \(\tau\) Dinge \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_\tau\) werden durch \(S\), wie man sagt, „im Zyklus permutiert“, und man nennt die Zusammenstellung \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\cdots\), \(\alpha_\tau\) einen „\emph{\(\tau\)-gliedrigen Zyklus}“ der Permutation \(S\).

Ist insbesondere \(\tau=n\), so ist \(S\) die Permutation:
\[\EqKey{or-eq-937-4}S=\begin{pmatrix} \alpha_1, & \alpha_2, & \alpha_3, & \cdots, & \alpha_n \\ \alpha_2, & \alpha_3, & \alpha_4, & \cdots, & \alpha_1 \end{pmatrix}.\tag{4}\]
Diese Permutation \(S\), die bei der in der ersten Zeile stehenden Anordnung jedes Ding durch das folgende, das letzte \(\alpha_n\) aber wieder durch das erste \(\alpha_1\) ersetzt, heißt eine „\emph{zyklische Permutation}“ der \(n\) Dinge; sie erzeugt einen zyklischen Teiler \(\mathfrak{G}_{n}\) der \(\mathfrak{G}_{n!}\). Ist aber \(\tau<n\), so erschöpfen die \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_\tau\) noch nicht alle \(n\) Dinge. Es mögen dann die \(\tau'\) Dinge \(\alpha_1'\), \(\alpha_2'\), \(\cdots\), \(\alpha_{\tau'}'\) einen zweiten \(\tau'\)-gliedrigen Zyklus von \(S\) bilden, sowie vielleicht \(\alpha_1''\), \(\alpha_2''\), \(\cdots\), \(\alpha_{\tau''}''\) einen \(\tau''\)-gliedrigen Zyklus usw. Man hat nun:
\[\EqKey{or-eq-937-5}S=\begin{pmatrix} \alpha_1, & \alpha_2, & \cdots, & \alpha_\tau, & \alpha_1', & \alpha_2', & \cdots, & \alpha_{\tau'}', & \cdots \\ \alpha_2, & \alpha_3, & \cdots, & \alpha_1, & \alpha_2', & \alpha_3', & \cdots, & \alpha_1', & \cdots \end{pmatrix}\tag{5}\] \NFolio{FR1}{332}und findet auf diese Art \(S\) in eine Anzahl von Zyklen aufgelöst. Es gilt dann der Satz: \emph{Die Periode \(\nu\) des Elementes \(S\) und damit die Ordnung \(\nu\) des aus \(S\) zu erzeugenden zyklischen Teilers von \(\mathfrak{G}_{n!}\) ist das kleinste gemeinschaftliche Vielfache der Gliederanzahlen \(\tau\), \(\tau'\), \(\tau''\), \(\cdots\) der einzelnen Zyklen.}

\Head{\SecKey{3.3-s2}\HeadMark{3.3-h938}{§ 2. Transitive und intransitive Gruppen}§ 2. Transitive und intransitive Gruppen.}
Die Anzahl \(n\) nannten wir den „Grad“ der Gruppe \(\mathfrak{G}_{n!}\), insofern diese Gruppe aus allen Permutationen von \(n\) Dingen besteht. Der Begriff des Grades haftet also nur an der Darstellung der \(\mathfrak{G}_{n!}\) durch die Permutationen von \(n\) Dingen. Im gleichen Sinne wollen wir auch jeden Teiler der \(\mathfrak{G}_{n!}\) als eine „Permutationsgruppe \(n^{\text{ten}}\) Grades“ bezeichnen, indem ja auch die Elemente des Teilers Permutationen von \(n\) Dingen sind. Der Teiler \(\mathfrak{G}_{(n-1)!}\) aller Permutationen mit \(\alpha_n\Sic{106}=n\) ist in diesem Sinne eine Permutationsgruppe \(n^{\text{ten}}\) Grades. Aber dieser Teiler ist, wenn man das \(n^{\text{te}}\) Ding einfach fortläßt, auch als Permutationsgruppe \((n-1)^{\text{ten}}\) Grades darstellbar.

Die folgenden Ausführungen über Transitivität und Intransitivität der Permutationsgruppen \(n^{\text{ten}}\) Grades haben gleichfalls nur Bedeutung für die Darstellung dieser Gruppen durch Permutationen von \(n\) Dingen. Diese Begriffe übertragen sich also keineswegs wie alle in den voraufgehenden Kapiteln entwickelten Begriffe und Sätze von einer Gruppe auf alle mit ihr isomorphen Gruppen.

Es sei jetzt \(\mathfrak{G}_{m}\) eine beliebige unserer Permutationsgruppen \(n^{\text{ten}}\) Grades, d. h. ein beliebiger Teiler von \(\mathfrak{G}_{n!}\). Zwei Dinge \(\alpha_1\), \(\alpha_2\) heißen „\emph{durch \(\mathfrak{G}_{m}\) verbunden}“, wenn es eine Permutation \(S\) in \(\mathfrak{G}_{m}\) gibt, die \(\alpha_1\) durch \(\alpha_2\) ersetzt; die gleichfalls in \(\mathfrak{G}_{m}\) enthaltene Permutation \(S^{-1}\) ersetzt dann natürlich \(\alpha_2\) durch \(\alpha_1\). Sind zwei Dinge durch \(\mathfrak{G}_{m}\) mit einem dritten verbunden, so sind sie auch unter sich durch \(\mathfrak{G}_{m}\) verbunden. Sind demnach \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_\tau\) die gesamten mit \(\alpha_1\) durch \(\mathfrak{G}_{m}\) verbundenen Dinge, so ist jedes dieser \(\tau\) Dinge mit jedem unter ihnen, aber mit keinem weiteren Dinge durch \(\mathfrak{G}_{m}\) verbunden.

Ist \(\tau=n\), d. h. ist jedes der \(n\) Dinge mit jedem anderen durch \(\mathfrak{G}_{m}\) verbunden, so heißt die Gruppe \(\mathfrak{G}_{m}\) „\emph{transitiv}“. Ist \(\tau<n\), so können wir ein zweites System durch \(\mathfrak{G}_{m}\) verbundener Dinge \(\alpha_1'\), \(\alpha_2'\), \(\cdots\), \(\alpha_{\tau'}'\) aufstellen, sowie vielleicht ein drittes solches System usw. Zwei aus verschiedenen dieser Systeme entnommene Dinge sind dann durch die \(\mathfrak{G}_{m}\) nicht verbunden. Die \(\mathfrak{G}_{m}\) heißt im Falle \(\tau<n\) „\emph{intransitiv}“, und die verschiedenen Systeme verbundener Dinge nennt man die „\emph{Systeme der Intransitivität}“ von \(\mathfrak{G}_{m}\). Aus der zyklischen Permutation \Go{or-eq-937-4}{(4)}, \Go{or-f-FR1-331}{S. 331}, entsteht offenbar eine transitive Gruppe \(\mathfrak{G}_{n}\). Die Permutation \Go{or-eq-937-5}{(5)}, \Go{or-f-FR1-331}{S. 331}, mit mehr als einem Zyklus erzeugt dagegen eine intransitive zyklische Gruppe, und die verschiedenen Zyklen liefern dabei die Systeme der Intransitivität.

Man kann den Begriff der Transitivität in folgender Art weiter entwickeln. Eine Permutationsgruppe \(n^{\text{ten}}\) Grades \(\mathfrak{G}_{m}\) heißt „\emph{\(k\)-fach transitiv}“, \NFolio{FR1}{333}wenn es bei willkürlicher Auswahl der \(k\) Dinge \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_k\) in \(\mathfrak{G}_{m}\) stets eine Permutation \(S\) der Gestalt:
\[S=\begin{pmatrix} 1, & 2, & 3, & \cdots, & k, & \cdots \\ \alpha_1, & \alpha_2, & \alpha_3, & \cdots, & \alpha_k, & \cdots \end{pmatrix}\]
gibt, die also die \(k\) Dinge \(1\), \(2\), \(\cdots\), \(k\) bzw. in die \(k\) willkürlich gewählten Dinge \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_k\) überführt. Die zu \(S\) inverse Permutation \(S^{-1}\), die gleichfalls in \(\mathfrak{G}_{m}\) enthalten ist, führt dann \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_k\) in \(1\), \(2\), \(\cdots\), \(k\) zurück. Offenbar gibt es in der \(k\)-fach transitiven Gruppe \(\mathfrak{G}_{m}\) stets auch eine Permutation, die \(k\) willkürlich gewählte Dinge \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_k\) bzw. in \(k\) gleichfalls willkürlich gewählte \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_k\) überführt. Genauer wird die Gruppe \(\mathfrak{G}_{m}\) immer dann \(k\)-fach transitiv genannt, wenn sie nicht auch noch \((k+1)\)-fach oder \((k+2)\)-fach usw. transitiv ist.

\Head{\SecKey{3.3-s3}\HeadMark{3.3-h944}{§ 3. Darstellung jeder G\_m als Permutationsgruppe}§ 3. Darstellung jeder \(\mathfrak{G}_{m}\) als Permutationsgruppe.}
Die Permutationsgruppen werden bei den algebraischen Anwendungen der Gruppentheorie grundlegende Bedeutung gewinnen. Für die allgemeine Gruppentheorie sind sie deshalb wichtig, \emph{weil sich jede endliche Gruppe als Permutationsgruppe darstellen läßt.}

Es sei nämlich irgend eine endliche Gruppe \(\mathfrak{G}_{m}\) der Ordnung \(m\) gegeben. \(\mathfrak{G}_{\mu}\) sei ein beliebiger echter Teiler\Fn{Jede \(\mathfrak{G}_{m}\) hat mindestens einen echten Teiler, nämlich \(\mathfrak{G}_{1}\).} von \(\mathfrak{G}_{m}\), und das eine der beiden Systeme von Nebengruppen von \(\mathfrak{G}_{\mu}\) sei:
\[\EqKey{or-eq-946-1}\mathfrak{G}_{\mu},\quad V_1\cdot\mathfrak{G}_{\mu},\quad V_2\cdot\mathfrak{G}_{\mu},\cdots,\quad V_{t-1}\cdot\mathfrak{G}_{\mu},\tag{1}\]
wo \(m=\mu\cdot t\) ist und \(t\) den Index des Teilers \(\mathfrak{G}_{\mu}\) bedeutet. Mit irgend einem Elemente \(S_a\) von \(\mathfrak{G}_{m}\) bilden wir die \(t\) symbolischen Produkte:
\[S_a\cdot\mathfrak{G}_{\mu},\quad S_a\cdot V_1\cdot\mathfrak{G}_{\mu},\cdots,\quad S_a\cdot V_{t-1}\cdot\mathfrak{G}_{\mu};\tag{2}\]
sie stellen wieder die \(t\) Nebengruppen \Go{or-eq-946-1}{(1)} in irgend einer Anordnung dar. In:
\[\EqKey{or-eq-946-3}S_a'=\begin{pmatrix} \mathfrak{G}_{\mu}, & V_1\cdot\mathfrak{G}_{\mu}, & \cdots, & V_{t-1}\cdot\mathfrak{G}_{\mu} \\ S_a\cdot\mathfrak{G}_{\mu}, & S_a\cdot V_1\cdot\mathfrak{G}_{\mu}, & \cdots, & S_a\cdot V_{t-1}\cdot\mathfrak{G}_{\mu} \end{pmatrix}\tag{3}\]
haben wir demnach eine Permutation \(S_a'\) der \(t\) Dinge \Go{or-eq-946-1}{(1)} vor uns, die dem Gruppenelemente \(S_a\) eindeutig zugeordnet ist.

Eine zweite Permutation \(S_b'\) dieser Art:
\[S_b'=\begin{pmatrix} \mathfrak{G}_{\mu}, & V_1\cdot\mathfrak{G}_{\mu}, & \cdots, & V_{t-1}\cdot\mathfrak{G}_{\mu} \\ S_b\cdot\mathfrak{G}_{\mu}, & S_b\cdot V_1\cdot\mathfrak{G}_{\mu}, & \cdots, & S_b\cdot V_{t-1}\cdot\mathfrak{G}_{\mu} \end{pmatrix},\tag{4}\]
die dem Elemente \(S_b\) der Gruppe \(\mathfrak{G}_{m}\) entspricht, kann auch in die Gestalt gekleidet werden:
\[S_b'=\begin{pmatrix} S_a\cdot\mathfrak{G}_{\mu}, & S_a\cdot V_1\cdot\mathfrak{G}_{\mu}, & \cdots, & S_a\cdot V_{t-1}\cdot\mathfrak{G}_{\mu} \\ S_b\cdot S_a\cdot\mathfrak{G}_{\mu}, & S_b\cdot S_a\cdot V_1\cdot\mathfrak{G}_{\mu}, & \cdots, & S_b\cdot S_a\cdot V_{t-1}\cdot\mathfrak{G}_{\mu} \end{pmatrix}.\] \NFolio{FR1}{334}Übt man demnach die Permutationen \(S_a'\) und \(S_b'\) hintereinander auf die \(t\) Dinge \Go{or-eq-946-1}{(1)} aus, so erhält man die Permutation:
\[S_b'\cdot S_a'=\begin{pmatrix} \mathfrak{G}_{\mu}, & V_1\cdot\mathfrak{G}_{\mu}, & \cdots, & V_{t-1}\cdot\mathfrak{G}_{\mu} \\ (S_b\cdot S_a)\cdot\mathfrak{G}_{\mu}, & (S_b\cdot S_a)\cdot V_1\cdot\mathfrak{G}_{\mu}, & \cdots, & (S_b\cdot S_a)\cdot V_{t-1}\cdot\mathfrak{G}_{\mu} \end{pmatrix}.\]
Man gelangt also zu derjenigen Permutation der \(t\) Dinge \Go{or-eq-946-1}{(1)}, die dem Gruppenelemente \(S_b\cdot S_a\) zugeordnet ist. Sind demnach \(S_0'\), \(S_1'\), \(\cdots\), \(S_{m-1}'\) die den Gruppenelementen \(S_0\), \(S_1\), \(\cdots\), \(S_{m-1}\) entsprechenden Permutationen der \(t\) Dinge \Go{or-eq-946-1}{(1)}, wobei \(S_0'\) die dem Einheitselemente \(S_0\) entsprechende identische Permutation ist, so besitzt das System \(S_0'\), \(S_1'\), \(\cdots\), \(S_{m-1}'\) jedenfalls die Gruppeneigenschaft I, da \(S_b'\cdot S_a'\) wieder unter den Permutationen auftritt. Dabei ist \(S_b'\cdot S_a'\) die dem Elemente \(S_b\cdot S_a\) zugeordnete Permutation. Auch die Gruppeneigenschaft II trifft zu, da das assoziative Gesetz für die Zusammensetzung von Permutationen gilt. Endlich ist auch die Gruppeneigenschaft III bei unserem System von Permutationen \(S'\) stets vorhanden, wie schon aus der in Betracht kommenden Darlegung von \Go{or-f-FR1-330}{S. 330} ff. hervorgeht.

Es ist nun zu erörtern, ob die \(m\) Permutationen \(S'\) durchweg verschieden sind oder nicht. Wir erinnern zunächst daran, daß wir alle mit \(\mathfrak{G}_{\mu}\) konjugierten Teiler von \(\mathfrak{G}_{m}\) im System der \(t\) Gruppen:
\[\EqKey{or-eq-948-5}\mathfrak{G}_{\mu},\quad V_1\cdot\mathfrak{G}_{\mu}\cdot V_1^{-1},\quad V_2\cdot\mathfrak{G}_{\mu}\cdot V_2^{-1},\quad \cdots,\quad V_{t-1}\cdot\mathfrak{G}_{\mu}\cdot V_{t-1}^{-1}\tag{5}\]
finden, die aber keineswegs alle verschieden zu sein brauchen. Der Durchschnitt \(\mathfrak{D}_{\nu}\) der Gruppen \Go{or-eq-948-5}{(5)} ist ein Normalteiler der Ordnung \(\nu\) von \(\mathfrak{G}_{m}\), dessen Index \(s\) sich aus \(m=\nu\cdot s\) berechnet. In:
\[\EqKey{or-eq-948-6}U_0\cdot\mathfrak{D}_{\nu}=\mathfrak{D}_{\nu},\quad U_1\cdot\mathfrak{D}_{\nu},\quad U_2\cdot\mathfrak{D}_{\nu},\quad \cdots,\quad U_{s-1}\cdot\mathfrak{D}_{\nu}\tag{6}\]
bilden wir ein System von Nebengruppen des Normalteilers \(\mathfrak{D}_{\nu}\). Man nehme nun an, daß den beiden Elementen \(S_a\) und \(S_b\) die gleiche Permutation entspricht. Dazu ist das Bestehen der \(t\) Gleichungen:
\[S_a\cdot\mathfrak{G}_{\mu}=S_b\cdot\mathfrak{G}_{\mu},\quad S_a\cdot V_1\cdot\mathfrak{G}_{\mu}=S_b\cdot V_1\cdot\mathfrak{G}_{\mu},\quad \cdots,\quad S_a\cdot V_{t-1}\cdot\mathfrak{G}_{\mu}=S_b\cdot V_{t-1}\cdot\mathfrak{G}_{\mu}\]
oder der \(t\) mit ihnen gleichwertigen Gleichungen:
\[\begin{gathered}\mathfrak{G}_{\mu}=(S_a^{-1}\cdot S_b)\cdot\mathfrak{G}_{\mu},\quad V_1\cdot\mathfrak{G}_{\mu}\cdot V_1^{-1}=(S_a^{-1}\cdot S_b)\cdot(V_1\cdot\mathfrak{G}_{\mu}\cdot V_1^{-1}),\quad \cdots,\\ V_{t-1}\cdot\mathfrak{G}_{\mu}\cdot V_{t-1}^{-1}=(S_a^{-1}\cdot S_b)\cdot(V_{t-1}\cdot\mathfrak{G}_{\mu}\cdot V_{t-1}^{-1})\end{gathered}\tag{7}\]
notwendig und hinreichend. Diese Gleichungen bestehen aber stets und nur dann, wenn \(S_a^{-1}\cdot S_b\) in allen Gruppen \Go{or-eq-948-5}{(5)} und also im Durchschnitt \(\mathfrak{D}_{\nu}\) dieser Gruppen enthalten ist. Es muß also \(S_b\) der Nebengruppe \(S_a\cdot\mathfrak{D}_{\nu}\) angehören, oder die beiden Elemente \(S_a\), \(S_b\) müssen in derselben Nebengruppe \Go{or-eq-948-6}{(6)} enthalten sein. Die Elemente \(S\) der einzelnen Nebengruppe \Go{or-eq-948-6}{(6)} liefern die gleiche Permutation der \(t\) Dinge \Go{or-eq-946-1}{(1)}, während zwei Elemente aus verschiedenen Nebengruppen \Go{or-eq-948-6}{(6)} stets verschiedene Permutationen ergeben.

Man hat hiernach im ganzen \(s\) verschiedene Permutationen, die entsprechend den Nebengruppen \Go{or-eq-948-6}{(6)} zweckmäßig durch \(U_0'=1\), \(U_1'\), \(U_2'\), \(\cdots\), \(U_{s-1}'\) bezeichnet werden. Ihre Zusammensetzung führt uns zurück zu der \Go{or-f-FR1-276}{S. 276} besprochenen Zusammensetzung der \(s\) Nebengruppen \Go{or-eq-948-6}{(6)}, die wir \NFolio{FR1}{335}damals als Elemente \(\overline{U}_0\), \(\overline{U}_1\), \(\cdots\), \(\overline{U}_{s-1}\) aufzufassen hatten, und die als solche die zum Normalteiler \(\mathfrak{D}_{\nu}\) gehörende komplementäre Gruppe \(\overline{\mathfrak{G}}_{s}=\mathfrak{G}_{m}/\mathfrak{D}_{\nu}\) bildeten. Man beachte noch, daß die hergestellte Permutationsgruppe \(\mathfrak{G}_{s}'\) der Elemente \(U_0'=1\), \(U_1'\), \(U_2'\), \(\cdots\), \(U_{s-1}'\) transitiv ist; denn dem Elemente \(V_i\) entspricht eine Permutation \Go{or-eq-946-3}{(3)}, die \(\mathfrak{G}_{\mu}\) in \(V_i\cdot\mathfrak{G}_{\mu}\) überführt. Wir sind damit zu folgendem Satze gelangt: \emph{Ist \(\mathfrak{G}_{\mu}\) ein beliebiger Teiler von \(\mathfrak{G}_{m}\), so bilden die den Elementen von \(\mathfrak{G}_{m}\) entsprechenden \(s\) verschiedenen Permutationen \(U_0'=1\), \(U_1'\), \(U_2'\), \(\cdots\), \(U_{s-1}'\) der \(t\) Nebengruppen \Go{or-eq-946-1}{(1)} eine transitive Permutationsgruppe \(\mathfrak{G}_{s}'\) des Grades \(t\), die isomorph ist mit dem Komplemente \(\overline{\mathfrak{G}}_{s}=\mathfrak{G}_{m}/\mathfrak{D}_{\nu}\) des Durchschnittes \(\mathfrak{D}_{\nu}\) aller mit \(\mathfrak{G}_{\mu}\) konjugierten Teiler.}

Ist \(\nu=1\), haben also die konjugierten Teiler \Go{or-eq-948-5}{(5)} nur das Einheitselement gemein, was z. B. stets eintritt, wenn \(\mathfrak{G}_{m}\) einfach ist, so ist die Gruppe \(\overline{\mathfrak{G}}_{s}\) mit der Gruppe \(\mathfrak{G}_{m}\) selbst identisch: \emph{Haben die konjugierten Teiler \Go{or-eq-948-5}{(5)} nur das Element \(1\) gemein, so gelangt man zu einer Darstellung der \(\mathfrak{G}_{m}\) in der Gestalt einer transitiven Permutationsgruppe des Grades \(t\).} Dieser Fall liegt insbesondere vor, wenn wir die nur aus dem Einheitselement \(1\) bestehende \(\mathfrak{G}_{1}\) als Gruppe \(\mathfrak{G}_{\mu}\) wählen, wo alsdann die \(t\) Nebengruppen \Go{or-eq-946-1}{(1)} die Elemente der \(\mathfrak{G}_{m}\) selbst sind. Man gelangt zu dem Satze: \emph{Jede endliche Gruppe \(\mathfrak{G}_{m}\) ist als eine einfach-transitive Permutationsgruppe \(m^{\text{ten}}\) Grades darstellbar, wobei die den Permutationen unterworfenen Dinge die \(m\) Elemente selbst sind.}

Als Beispiel betrachten wir die Gruppe der Drehungen eines regulären Hexaeders in sich. Die Mittelpunkte der Flächen des Hexaeders sind die sechs Ecken eines dem Hexaeder eingeschriebenen regulären Oktaeders. Die fragliche Gruppe, die sich als eine \(\mathfrak{G}_{24}\) der Ordnung \(24\) herausstellt, pflegt man als die „\emph{Oktaedergruppe}“ zu bezeichnen. Um die Ordnung \(24\) der Oktaedergruppe darzutun, beachte man, daß durch die einzelne Drehung eine erste unter den \(6\) Oktaederecken in irgend eine unter ihnen übergeführt wird, was \(6\) Möglichkeiten ergibt. Es gibt dann weiter noch \(4\) Lagen des Oktaeders, bei denen die fragliche Ecke an ihrer neuen Stelle festgehalten ist, was im ganzen \(6\cdot 4\) Drehungen des Oktaeders und damit des Hexaeders in sich liefert. Die „Drehung“, bei der das Oktaeder in Ruhe bleibt, ist als solche mitgezählt; sie liefert das Einheitselement der Oktaedergruppe \(\mathfrak{G}_{24}\).

Um die zyklischen Teiler der \(\mathfrak{G}_{24}\) aufzuzählen, ziehen wir zunächst die drei Oktaederdiagonalen heran, die ein rechtwinkliges Achsenkreuz bilden, und die für das Hexaeder die Verbindungsgeraden je zweier einander gegenüberliegender Flächenmittelpunkte sind. Eine Drehung durch einen Winkel von \(90\) Grad um die einzelne dieser drei Diagonalen führt das Oktaeder in sich über. Damit haben wir ein Element der Periode \(4\) für die \(\mathfrak{G}_{24}\) gewonnen, das einen zyklischen Teiler \(\mathfrak{G}_{4}\) erzeugt. Den drei Diagonalen entsprechen drei konjugierte zyklische \(\mathfrak{G}_{4}\), die außer dem Einheitselemente sechs Elemente der Periode \(4\) und drei Elemente der Periode \(2\) liefern; die drei letzteren erzeugen drei konjugierte Teiler \(\mathfrak{G}_{2}\). Daß die \NFolio{FR1}{336}drei den Oktaederdiagonalen zugehörigen \(\mathfrak{G}_{4}\), \(\mathfrak{G}_{4}'\), \(\mathfrak{G}_{4}''\) konjugiert sind, geht aus der Gleichartigkeit der Diagonalen hervor. Ist \(S\) eine Drehung, die die erste Diagonale in die zweite überführt, so gilt \(\mathfrak{G}_{4}'=S\cdot\mathfrak{G}_{4}\cdot S^{-1}\). Wir betrachten zweitens die vier Hexaederdiagonalen, die beim Oktaeder die Verbindungsgeraden einander gegenüberliegender Flächenmittelpunkte sind. Eine Drehung durch einen Winkel von \(120\) Grad um die einzelne dieser Diagonalen führt das Hexaeder in sich über. Wir erhalten so ein Element der Periode \(3\) für die \(\mathfrak{G}_{24}\), das eine zyklische \(\mathfrak{G}_{3}\) erzeugt. Entsprechend den vier Hexaederdiagonalen gewinnen wir vier konjugierte zyklische \(\mathfrak{G}_{3}\), die neben dem Einheitselemente im ganzen acht Elemente der Periode \(3\) liefern. Endlich betrachte man beim Hexaeder die sechs Verbindungsgeraden diametraler Kantenmittelpunkte, die für das Oktaeder den gleichen Charakter haben. Eine Drehung durch einen Winkel von \(180\) Grad um die einzelne dieser Geraden führt das Hexaeder in sich über. Man gelangt also zu sechs konjugierten zyklischen Teilern der Ordnung \(2\), die wir zum Unterschiede von den drei oben genannten \(\mathfrak{G}_{2}\) durch \(\mathfrak{G}_{2}'\) bezeichnen. Diese \(\mathfrak{G}_{2}'\) liefern sechs Elemente der Periode \(2\). Mit den genannten sechs Elementen der Periode \(4\), den acht Elementen der Periode \(3\), den drei Elementen der Periode \(2\) und den weiteren sechs Elementen der Periode \(2\) sowie dem Einheitselemente ist die \(\mathfrak{G}_{24}\) erschöpft.

Die einzelne \(\mathfrak{G}_{3}\) als eine unter vier konjugierten Gruppen hat nach \Go{or-f-FR1-288}{S. 288} ff. als Normalisator eine \(\mathfrak{G}_{6}\), die nach dem Satze von Frobenius (vgl. \Go{or-f-FR1-295}{S. 295}) nur eine \(\mathfrak{G}_{3}\) enthält. Man hat also ebenfalls vier konjugierte \(\mathfrak{G}_{6}\), deren Durchschnitt nur die \(\mathfrak{G}_{1}\) sein kann. Anderenfalls müßte er ja eine \(\mathfrak{G}_{2}\) sein; aber es gibt keinen Normalteiler \(\mathfrak{G}_{2}\) in der \(\mathfrak{G}_{24}\). Nehmen wir für die oben mit \(\mathfrak{G}_{\mu}\) bezeichnete Gruppe eine dieser \(\mathfrak{G}_{6}\), so ist \(t=4\), und man findet den Satz: \emph{Die Oktaedergruppe \(\mathfrak{G}_{24}\) ist isomorph mit der symmetrischen Permutationsgruppe \(\mathfrak{G}_{4!}\) vierten Grades.}

Die einzelne \(\mathfrak{G}_{4}\) als eine unter drei konjugierten Gruppen hat nach \Go{or-f-FR1-289}{S. 289} als Normalisator eine \(\mathfrak{G}_{8}\). Stellen wir die zur \(\mathfrak{G}_{4}\) gehörende Oktaederdiagonale vertikal, so wird sie erstlich durch die beiden Drehungen der Periode \(2\) um die horizontalen Oktaederdiagonalen in sich übergeführt, zweitens aber auch durch die Drehungen der Periode \(2\) um die beiden horizontalen Verbindungsgeraden von Kantenhalbierungspunkten. Die \(\mathfrak{G}_{8}\) enthält also neben der schon in der \(\mathfrak{G}_{4}\) enthaltenen \(\mathfrak{G}_{2}\) auch noch die beiden anderen \(\mathfrak{G}_{2}\), sowie zwei von den sechs Gruppen \(\mathfrak{G}_{2}'\), die sich zu je zwei auf die drei \(\mathfrak{G}_{8}\) verteilen. Der Durchschnitt der drei Teiler \(\mathfrak{G}_{8}\) besteht also neben dem Einheitselemente aus den drei die \(\mathfrak{G}_{2}\) erzeugenden Elementen der Periode \(2\): \emph{Die drei Elemente der Periode \(2\), die den drei konjugierten \(\mathfrak{G}_{2}\) angehören, bilden mit dem Einheitselemente einen Normalteiler \(\mathfrak{G}_{4}\) der Oktaedergruppe \(\mathfrak{G}_{24}\).} Wählt man als Gruppe \(\mathfrak{G}_{\mu}\) der obigen Betrachtung eine \(\mathfrak{G}_{8}\), so ist:
\[t=3,\quad \nu=4,\quad s=6,\]
und der Durchschnitt \(\mathfrak{D}_{4}\) ist der eben genannte Normalteiler \(\mathfrak{G}_{4}\). \emph{Die zum Normalteiler \(\mathfrak{G}_{4}\) gehörende komplementäre Gruppe \(\overline{\mathfrak{G}}_{6}=\mathfrak{G}_{24}/\mathfrak{G}_{4}\) ist also isomorph zur Permutationsgruppe \(\mathfrak{G}_{6}'\) des Grades \(3\), die die symmetrische \(\mathfrak{G}_{3!}\) dieses Grades ist.}

\NFolio{FR1}{337}\Head{\SecKey{3.3-s4}\HeadMark{3.3-h955}{§ 4. Primitive und imprimitive Gruppen}§ 4. Primitive und imprimitive Gruppen.}
Es sei eine transitive Permutationsgruppe \(\mathfrak{G}_{m}\) vom Grade \(n\) vorgelegt. Die \(n\) Dinge, die den Permutationen der \(\mathfrak{G}_{m}\) unterworfen werden, mögen in eine Anzahl von Systemen, die wir symbolisch durch \(A\), \(A'\), \(A''\), \(\cdots\) bezeichnen:
\[\EqKey{or-eq-956-1}\left\{\begin{array}{lllll}(A), & a_1, & a_2, & \cdots, & a_\sigma, \\ (A'), & a_1', & a_2', & \cdots, & a_{\sigma'}', \\ \hdotsfor{5},\end{array}\right.\tag{1}\]
in der Art zerlegbar sein, daß diese Zerlegung gegenüber jeder Permutation von \(\mathfrak{G}_{m}\) invariant ist. Es sollen nämlich, wenn die Systeme \Go{or-eq-956-1}{(1)} der \(n\) Dinge durch eine beliebige Permutation der \(\mathfrak{G}_{m}\) in die Systeme:
\[\begin{array}{lllll}(B), & b_1, & b_2, & \cdots, & b_\sigma, \\ (B'), & b_1', & b_2', & \cdots, & b_{\sigma'}', \\ \hdotsfor{5},\end{array}\]
übergehen, diese Systeme \(B\), \(B'\), \(\cdots\), als ganze betrachtet (d. h. abgesehen von irgend einer Umordnung der Dinge im einzelnen System), wieder nur die Systeme \(A\), \(A'\), \(\cdots\) in irgend einer Anordnung darstellen.

In der „transitiven“ \(\mathfrak{G}_{m}\) gibt es eine Permutation, die das Element \(a_1^{(i)}\) des beliebigen Systems \(A^{(i)}\) in \(b_1\) überführt. Der Annahme nach geht dann das System \(A^{(i)}\) der \(\sigma^{(i)}\) Dinge \(a_1^{(i)}\), \(a_2^{(i)}\), \(\cdots\), \(a_{\sigma^{(i)}}^{(i)}\) in das System \(B\) der \(\sigma\) Dinge \(b_1\), \(b_2\), \(\cdots\), \(b_\sigma\) über. \emph{Die Anzahlen \(\sigma\), \(\sigma'\), \(\sigma''\), \(\cdots\) der Dinge in den Systemen \Go{or-eq-956-1}{(1)} sind demnach einander gleich \(\sigma=\sigma'=\sigma''=\cdots\), so daß \(\sigma\) ein Teiler des Gruppengrades \(n\) ist.}

Zwei solche Einteilungen der \(n\) Dinge können für jede \(\mathfrak{G}_{m}\) angegeben werden, nämlich die für \(\sigma=n\) und für \(\sigma=1\). Gibt es keine weiteren Anordnungen \Go{or-eq-956-1}{(1)} mit dem bezeichneten invarianten Charakter, so heißt die transitive Gruppe \(\mathfrak{G}_{m}\) „\emph{primitiv}“. Gibt es indessen eine solche Anordnung \Go{or-eq-956-1}{(1)} mit \(1<\sigma<n\), so wird \(\mathfrak{G}_{m}\) „\emph{imprimitiv}“ genannt, und die \(\frac{n}{\sigma}\) Systeme \(A\), \(A'\), \(A''\), \(\cdots\) werden als „\emph{Systeme der Imprimitivität}“ bezeichnet.

Es liege nun eine imprimitive \(\mathfrak{G}_{m}\) vor, so daß, wenn wir \(n=\sigma\cdot t\) setzen, \(t\) ein von \(1\) verschiedener echter Teiler von \(n\) ist. In der „transitiven“ \(\mathfrak{G}_{m}\) gibt es eine Permutation \(T\), die \(a_1\) in ein beliebig gewähltes Ding des ersten Systems \(A\) überführt; \(T\) transformiert dann das ganze System \(A\) in sich, was wir durch \(T(A)=A\) andeuten. \emph{Die gesamten Permutationen \(T_0=1\), \(T_1\), \(T_2\), \(\cdots\), \(T_{\mu-1}\) von \(\mathfrak{G}_{m}\), die \(A\) in sich transformieren, bilden einen Teiler \(\mathfrak{G}_{\mu}\) von \(\mathfrak{G}_{m}\), der intransitiv ist, und dem \(A\) als ein erstes System der Intransitivität zugehört.}

In der „transitiven“ \(\mathfrak{G}_{m}\) gibt es weiter eine Permutation \(V_i\), die \(A\) in ein beliebiges System \(A^{(i)}\) überführt, was durch \(V_i(A)=A^{(i)}\) angedeutet werde. Dann gilt auch:
\[V_i\cdot T_k(A)=A^{(i)},\quad k=0, 1, 2, \cdots, \mu-1.\tag{2}\] \NFolio{FR1}{338}Trifft andererseits auch \(S(A)=A^{(i)}\) zu, so folgt:
\[V_i^{-1}\cdot S(A)=V_i^{-1}(A^{(i)})=A,\]
so daß \(V_i^{-1}\cdot S\) eine Permutation \(T_k\) der \(\mathfrak{G}_{\mu}\) ist und \(S=V_i\cdot T_k\) gilt. \emph{Die Nebengruppe \(V_i\cdot\mathfrak{G}_{\mu}\) besteht aus den gesamten Permutationen der \(\mathfrak{G}_{m}\), die \(A\) in \(A^{(i)}\) überführen, was durch \(V_i\cdot\mathfrak{G}_{\mu}(A)=A^{(i)}\) angedeutet werde.} Nun führt jede Permutation \(S\) von \(\mathfrak{G}_{m}\) das System \(A\) in eines der Systeme \(A\), \(A'\), \(A''\), \(\cdots\), \(A^{(t-1)}\) über. Also ist jedes \(S\) in einer der Nebengruppen \(\mathfrak{G}_{\mu}\), \(V_1\cdot\mathfrak{G}_{\mu}\), \(V_2\cdot\mathfrak{G}_{\mu}\), \(\cdots\), \(V_{t-1}\cdot\mathfrak{G}_{\mu}\) enthalten: \emph{Die \(\mathfrak{G}_{m}\) zerfällt dem Teiler \(\mathfrak{G}_{\mu}\) entsprechend in die \(t\) Nebengruppen:}
\[\mathfrak{G}_{\mu},\quad V_1\cdot\mathfrak{G}_{\mu},\quad V_2\cdot\mathfrak{G}_{\mu},\quad \cdots,\quad V_{t-1}\cdot\mathfrak{G}_{\mu},\tag{3}\]
\emph{so daß:}
\[\mu\cdot t=\mu\cdot\frac{n}{\sigma}=m,\quad \mu=\frac{\sigma m}{n}\]
\emph{gilt und also \(\sigma m\) ein Vielfaches von \(n\) ist.}

Alle mit \(\mathfrak{G}_{\mu}\) konjugierten Teiler erhält man im System der \(t\) Gruppen:
\[\EqKey{or-eq-961-4}\mathfrak{G}_{\mu},\quad \mathfrak{G}_{\mu}'=V_1\cdot\mathfrak{G}_{\mu}\cdot V_1^{-1},\quad \mathfrak{G}_{\mu}''=V_2\cdot\mathfrak{G}_{\mu}\cdot V_2^{-1},\cdots,\quad \mathfrak{G}_{\mu}^{(t-1)}=V_{t-1}\cdot\mathfrak{G}_{\mu}\cdot V_{t-1}^{-1},\tag{4}\]
die natürlich nicht alle verschieden zu sein brauchen und im Falle eines Normalteilers \(\mathfrak{G}_{\mu}\) alle gleich sind. \emph{Offenbar besteht \(V_i\cdot\mathfrak{G}_{\mu}\cdot V_i^{-1}\) aus allen Permutationen von \(\mathfrak{G}_{m}\), die das System \(A^{(i)}\) in sich überführen, und der Durchschnitt:}
\[\mathfrak{G}_{\nu}=\mathfrak{D}\left(\mathfrak{G}_{\mu}, \mathfrak{G}_{\mu}', \mathfrak{G}_{\mu}'', \cdots, \mathfrak{G}_{\mu}^{(t-1)}\right)\tag{5}\]
\emph{ist ein Normalteiler von \(\mathfrak{G}_{m}\), der aus allen Permutationen besteht, die jedes der Systeme \Go{or-eq-956-1}{(1)} in sich transformieren.} Es ist möglich, daß \(\nu=1\) ist, daß also die Gruppen \Go{or-eq-961-4}{(4)} nur das Einheitselement gemein haben. Liegt der andere Extremfall \(\nu=\mu\) vor, ist also bereits \(\mathfrak{G}_{\mu}=\mathfrak{G}_{\nu}\) Normalteiler, \emph{so ist er intransitiv und die Systeme \Go{or-eq-956-1}{(1)} sind seine Systeme der Intransitivität.}

Auch umgekehrt gilt der Satz: \emph{Enthält die transitive Gruppe \(\mathfrak{G}_{m}\) einen intransitiven Normalteiler \(\mathfrak{G}_{\mu}\) einer Ordnung \(\mu>1\), so ist \(\mathfrak{G}_{m}\) imprimitiv, und die Systeme der Intransitivität von \(\mathfrak{G}_{\mu}\) sind für \(\mathfrak{G}_{m}\) Systeme der Imprimitivität.} Die Systeme der Intransitivität von \(\mathfrak{G}_{\mu}\), für die wir die Bezeichnungen \Go{or-eq-956-1}{(1)} benutzen, sind fest bestimmt und insbesondere ist ihre Anzahl eindeutig bestimmt. Die beliebige Permutation \(S\) der \(\mathfrak{G}_{m}\) führe die Systeme \(A\), \(A'\), \(A''\), \(\cdots\) in die oben durch \(B\), \(B'\), \(B''\), \(\cdots\) bezeichneten Systeme über, deren Anzahl also gleich derjenigen der \(A\), \(A'\), \(A''\), \(\cdots\) ist. Dann ist:
\[\mathfrak{G}_{\mu}(A^{(i)})=A^{(i)},\quad S\cdot\mathfrak{G}_{\mu}(A^{(i)})=S(A^{(i)})=B^{(i)},\quad A^{(i)}=S^{-1}(B^{(i)})\]
und also folgt \(S\cdot\mathfrak{G}_{\mu}\cdot S^{-1}(B^{(i)})=B^{(i)}\) oder, da \(\mathfrak{G}_{\mu}\) Normalteiler und also \(S\cdot\mathfrak{G}_{\mu}\cdot S^{-1}=\mathfrak{G}_{\mu}\) ist, \(\mathfrak{G}_{\mu}(B^{(i)})=B^{(i)}\). Das einzelne \(B^{(i)}\) stellt also wieder ein System durch \(\mathfrak{G}_{\mu}\) verbundener Dinge dar oder auch mehrere solche Systeme. Die letztere Möglichkeit ist aber ausgeschlossen, da sonst aus den gesamten \(B\), \(B'\), \(B''\), \(\cdots\) Systeme der Intransitivität für \(\mathfrak{G}_{\mu}\) in einer Anzahl hervorgehen würden, die größer als die Anzahl der \(A\), \(A'\), \(A''\), \(\cdots\) \NFolio{FR1}{339}wäre. Es sind somit die \(B\), \(B'\), \(B''\), \(\cdots\) wieder die Systeme der Intransitivität von \(\mathfrak{G}_{\mu}\) und als solche mit den Systemen \(A\), \(A'\), \(A''\), \(\cdots\), von der Anordnung abgesehen, gleich. Die Zerlegung aller \(n\) Dinge in die Systeme \(A\), \(A'\), \(A''\), \(\cdots\) besitzt hiernach gegenüber jeder Permutation der \(\mathfrak{G}_{m}\) den am Anfang des vorliegenden Paragraphen genannten Charakter der Invarianz. Die Anzahl der Systeme \(A\), \(A'\), \(A''\), \(\cdots\) ist \(>1\), da \(\mathfrak{G}_{\mu}\) intransitiv ist; andererseits ist diese Anzahl \(<n\), da \(\mu>1\) ist. Demnach ist \(\mathfrak{G}_{m}\) imprimitiv, und der aufgestellte Satz ist bewiesen.

Als unmittelbare Folge dieses Satzes ergibt sich auch noch der folgende: \emph{Jeder Normalteiler einer primitiven Gruppe \(\mathfrak{G}_{m}\) ist transitiv.}

\Head{\SecKey{3.3-s5}\HeadMark{3.3-h964}{§ 5. Zyklische Permutationen, Transpositionen und alternierende Gruppe}§ 5. Zyklische Permutationen, Transpositionen und alternierende Gruppe.}
In der Gleichung \Go{or-eq-937-5}{(5)}, \Go{or-f-FR1-331}{S. 331}, ist die einzelne Permutation \(S\) der \(\mathfrak{G}_{n!}\) in eine Anzahl von „\emph{Zyklen}“ aufgelöst. Bei der Permutation \Go{or-eq-937-4}{(4)} daselbst liegt ein einziger Zyklus vor, an dem alle \(n\) Dinge beteiligt sind; sie wurde als eine „\emph{zyklische Permutation}“ der \(n\) Dinge bezeichnet. Fortan soll jede Permutation \(S\) der \(\mathfrak{G}_{n!}\) mit einem einzigen Zyklus als eine zyklische bezeichnet werden, und zwar als eine „\emph{\(\mu\)-gliedrige zyklische Permutation}“, wenn \(\mu\) von den \(n\) Dingen am Zyklus beteiligt sind. Statt der ausführlichen Schreibweise:
\[S=\begin{pmatrix} a_1, & a_2, & \cdots, & a_{\mu-1}, & a_\mu, & a_{\mu+1}, & \cdots, & a_n \\ a_2, & a_3, & \cdots, & a_\mu, & a_1, & a_{\mu+1}, & \cdots, & a_n \end{pmatrix}\]
ist es ausreichend, die \(\mu\)-gliedrige zyklische Permutation \(S\) kurz durch:
\[\EqKey{or-eq-965-1}S=(a_1, a_2, \cdots, a_\mu)\tag{1}\]
zu bezeichnen. Da man den Zyklus mit jedem der \(\mu\) beteiligten Dinge beginnen kann, so hat man die Auswahl zwischen \(\mu\) Schreibweisen \Go{or-eq-965-1}{(1)} für \(S\). \emph{Man hat demnach im ganzen \(\frac{1}{\mu}n(n-1)(n-2)\cdots(n-\mu+1)\) verschiedene \(\mu\)-gliedrige zyklische Permutationen in der \(\mathfrak{G}_{n!}\), die ein System konjugierter Elemente der \(\mathfrak{G}_{n!}\) bilden.} Transformiert man nämlich die Permutation \Go{or-eq-965-1}{(1)} mit:
\[T=\begin{pmatrix} a_1, & a_2, & \cdots, & a_\mu, & \cdots, & a_n \\ 1, & 2, & \cdots, & \mu, & \cdots, & n \end{pmatrix},\]
so findet sich \(T\cdot S\cdot T^{-1}=(1,\penalty300  2,\penalty300  \cdots,\penalty300  \mu)\), so daß die beliebige \(\mu\)-gliedrige zyklische Permutation \Go{or-eq-965-1}{(1)} mit \((1,\penalty300  2,\penalty300  \cdots,\penalty300  \mu)\) konjugiert ist. Andererseits erweist sich jedes mit der Permutation \((1,\penalty300  2,\penalty300  \cdots,\penalty300  \mu)\) konjugierte Element wieder als \(\mu\)-gliedrige zyklische Permutation.

Das Element \Go{or-eq-965-1}{(1)} hat die Periode \(\mu\) und erzeugt also einen zyklischen Teiler \(\mathfrak{G}_{\mu}\) der Ordnung \(\mu\) von \(\mathfrak{G}_{n!}\). Die Potenz \(S^{\nu}\) enthält den Zyklus \(a_k\), \(a_{k+\nu}\), \(a_{k+2\nu}\), \(a_{k+3\nu}\), \(\cdots\), wo die Indizes \(k+\nu\), \(k+2\nu\), \(k+3\nu\), \(\cdots\) nötigenfalls \(\mkern-8mu\mon{\mu}\) auf ihre kleinsten positiven Reste zu reduzieren sind. Soll dieser Zyklus wieder \(\mu\)-gliedrig sein, so ist hierzu hinreichend und notwendig, daß \(\nu\) teilerfremd gegen \(\mu\) ist. Im Teiler \(\mathfrak{G}_{\mu}\) sind demnach im ganzen \(\varphi(\mu)\) verschiedene \(\mu\)-gliedrige zyklische Permutationen enthalten. \NFolio{FR1}{340}Ist \(\nu\) teilerfremd gegen \(\mu\), so ist \(\mathfrak{G}_{\mu}\) auch aus \(S^{\nu}\) erzeugbar, so daß zwei verschiedene \(\mathfrak{G}_{\mu}\) keine \(\mu\)-gliedrige zyklische Permutation gemein haben können. \emph{Demnach treten in der \(\mathfrak{G}_{n!}\) im ganzen:}
\[\frac{n(n-1)(n-2)\cdots(n-\mu+1)}{\mu\cdot\varphi(\mu)}\tag{2}\]
\emph{konjugierte zyklische Teiler auf, die aus \(\mu\)-gliedrigen zyklischen Permutationen erzeugbar sind.}

Für \(\mu=2\) haben wir \(\frac{1}{2}n(n-1)\) einander konjugierte zweigliedrige zyklische Permutationen, die nach \Go{or-f-FR1-49}{S. 49} auch „\emph{Transpositionen}“ genannt werden. Nach \Go{or-eq-937-5}{(5)}, \Go{or-f-FR1-331}{S. 331}, ist jedes Element der Periode \(2\) in eine Anzahl von Transpositionen auflösbar, von denen keine zwei eines der \(n\) Dinge gemeinsam haben. Auch liefert umgekehrt die Zusammensetzung einer Anzahl von Transpositionen, von denen keine zwei ein Ding gemein haben, stets ein Element der Periode \(2\).

Beim Grade \(n=4\) hat man erstlich \(6\) konjugierte viergliedrige zyklische Permutationen, die \(3\) konjugierte zyklische \(\mathfrak{G}_{4}\) liefern. Daran reihen sich \(8\) konjugierte dreigliedrige zyklische Permutationen, die \(4\) konjugierte \(\mathfrak{G}_{3}\) ergeben. Es folgen \(6\) konjugierte zweigliedrige zyklische Permutationen, die \(6\) konjugierte \(\mathfrak{G}_{2}\) erzeugen. Aus diesen sechs Transpositionen setzen sich nach der eben angegebenen Regel die drei Elemente der Periode \(2\) zusammen:
\[\EqKey{or-eq-968-3}(1, 2)\cdot(3, 4),\quad (1, 3)\cdot(4, 2),\quad (1, 4)\cdot(2, 3);\tag{3}\]
sie sind einander konjugiert und erzeugen die drei in den zyklischen \(\mathfrak{G}_{4}\) enthaltenen Teiler \(\mathfrak{G}_{2}\). Wie es sein muß, haben wir hier alle in der Oktaedergruppe \(\mathfrak{G}_{24}\) enthaltenen zyklischen Teiler wiedergewonnen. Man stellt leicht fest, daß zwei unter den drei Elementen \Go{or-eq-968-3}{(3)} zusammengesetzt jedesmal das dritte liefern. Sie liefern also im Verein mit dem Einheitselement eine Gruppe \(\mathfrak{G}_{4}\), die ein Normalteiler der \(\mathfrak{G}_{24}\) ist, da die Elemente \Go{or-eq-968-3}{(3)} nur unter sich konjugiert sind.

Bereits \Go{or-f-FR1-49}{S. 49} wurde gezeigt, daß jede der \(n!\) Permutationen \(S\) aus einer Anzahl von Transpositionen durch Zusammensetzung erzeugt werden kann. Hieraus folgt der Satz: \emph{Ein Teiler der \(\mathfrak{G}_{n!}\), der die \((n-1)\) Transpositionen:}
\[(1, 2),\quad (1, 3),\quad \cdots,\quad (1, n)\tag{4}\]
\emph{oder allgemein die \((n-1)\) Transpositionen, denen ein Ding \(a_l\) gemeinsam ist, enthält, ist die Gesamtgruppe \(\mathfrak{G}_{n!}\).} Es gilt nämlich:
\[(1, a_i)\cdot(1, a_k)\cdot(1, a_i)=(a_i, a_k),\tag{5}\]
so daß der Teiler alle Transpositionen enthält.

Wenn eine Permutation \(S\) auf zwei verschiedene Arten aus Transpositionen aufgebaut ist, so sind nach \Go{or-f-FR1-50}{S. 50} die beiden Anzahlen der zusammengesetzten Transpositionen \(\mkern-8mu\mon{2}\) kongruent. Je nachdem diese Anzahlen gerade oder ungerade sind, heißt \(S\) selbst eine „\emph{gerade}“ oder eine \NFolio{FR1}{341}„\emph{ungerade Permutation}“. Die geraden Permutationen werden auch als solche „\emph{der ersten Art}“ bezeichnet und die ungeraden als solche „\emph{der zweiten Art}“; jede Art enthält nach \Go{or-f-FR1-50}{S. 50} im ganzen \(\frac{1}{2}n!\) Permutationen. Durch Zusammensetzung zweier Permutationen entsteht eine gerade oder eine ungerade Permutation, je nachdem die beiden zusammengesetzten Permutationen von gleicher oder ungleicher Art sind. \emph{Die \(\frac{1}{2}n!\) geraden Permutationen bilden demnach eine Gruppe der Ordnung \(\frac{1}{2}n!\) für sich, und zwar handelt es sich hierbei um einen Normalteiler \(\mathfrak{G}_{\frac{1}{2}n!}\) der \(\mathfrak{G}_{n!}\).} Ist nämlich \(S\) eine gerade Permutation und \(T\) irgend eine, so ist auch \(T\cdot S\cdot T^{-1}\) stets gerade. Der Normalteiler \(\mathfrak{G}_{\frac{1}{2}n!}\) heißt die „\emph{alternierende Gruppe}“ des Grades \(n\)\Fn{Das in \Go{or-eq-187-8}{(8)}, \Go{or-f-FR1-56}{S. 56}, dargestellte „Differenzenprodukt“ von \(n\) Größen bleibt bei den geraden Permutationen dieser Größen unverändert und erfährt bei den ungeraden Permutationen Zeichenwechsel. Man nennt das Differenzenprodukt dieserhalb eine „\emph{alternierende Funktion}“ der \(n\) Größen; sie bleibt unverändert bei den Permutationen der „alternierenden Gruppe“ \(\mathfrak{G}_{\frac{1}{2}n!}\).}.

Die einfachsten geraden Permutationen sind die aus zwei Transpositionen zusammengesetzten. Hier gelten die Regeln:
\[\EqKey{or-eq-971-6}(a_i, a_l)\cdot(a_i, a_k)=(a_i, a_k, a_l),\tag{6}\]
\[\EqKey{or-eq-971-7}(a_k, a_l)\cdot(a_h, a_i)=(a_h, a_k, a_i)\cdot(a_h, a_k, a_l),\tag{7}\]
wo, wie immer bei symbolischen Produkten von Gruppenelementen, die Faktoren von rechts nach links zu lesen sind. Zwei Transpositionen, die eines der \(n\) Dinge gemein haben, liefern eine dreigliedrige zyklische Permutation; haben sie kein Ding gemeinsam, so läßt sich die entstehende Permutation auch als Produkt zweier dreigliedriger zyklischer Permutationen darstellen. Stellt man eine beliebige gerade Permutation \(S\) als Produkt einer geraden Anzahl von Transpositionen dar, so lassen sich diese, wie sie aufeinander folgen, zu Paaren zusammenfassen und nach \Go{or-eq-971-6}{(6)} bzw. \Go{or-eq-971-7}{(7)} ersetzen\Fn{Sind zwei aufeinanderfolgende Transpositionen, die zu einem Paare zusammengefaßt sind, gleich, so ist ihr Produkt gleich \(1\).}. \emph{Jede gerade Permutation ist also als ein Produkt von dreigliedrigen zyklischen Permutationen darstellbar, und umgekehrt ist jedes solche Produkt eine gerade Permutation.} Hieraus ergibt sich leicht der folgende Satz: \emph{Ein Teiler \(\mathfrak{G}_{\mu}\) der \(\mathfrak{G}_{n!}\), der die \((n-2)\) dreigliedrigen zyklischen Permutationen:}
\[\EqKey{or-eq-971-8}(1, 2, 3),\quad (1, 2, 4),\quad (1, 2, 5),\quad \cdots,\quad (1, 2, n)\tag{8}\]
\emph{enthält oder allgemeiner die \((n-2)\) dreigliedrigen zyklischen Permutationen \((a_i, a_k, 1)\), \((a_i, a_k, 2)\), \(\cdots\), die die beiden ersten Dinge \(a_i\), \(a_k\) gemein haben, enthält die \(\mathfrak{G}_{\frac{1}{2}n!}\) und ist also die alternierende Gruppe oder die Gesamtgruppe \(\mathfrak{G}_{n!}\).} Treten nämlich in der \(\mathfrak{G}_{\mu}\) die Permutationen \Go{or-eq-971-8}{(8)} auf, so finden sich auch die \((n-2)\) Permutationen \((2, 1, 3)\), \((2, 1, 4)\), \(\cdots\); denn allgemein ist von den beiden Permutationen \((a_1, a_2, a_3)\) und \((a_2, a_1, a_3)\) \NFolio{FR1}{342}jede die zweite Potenz der anderen. Der Teiler \(\mathfrak{G}_{\mu}\) enthält aber ferner die Permutationen:
\[\begin{aligned}(1, a_1, a_2)&=(2, 1, a_1)\cdot(2, 1, a_2)\cdot(1, 2, a_1),\\ (2, a_1, a_2)&=(1, 2, a_1)\cdot(1, 2, a_2)\cdot(2, 1, a_1),\\ (a_1, a_2, a_3)&=(1, 2, a_1)\cdot(2, a_2, a_3)\cdot(2, 1, a_1)\\ &=(1, 2, a_1)\cdot(1, 2, a_2)\cdot(1, 2, a_3)\cdot(2, 1, a_2)\cdot(2, 1, a_1),\end{aligned}\]
d. h. er enthält alle dreigliedrigen zyklischen Permutationen und also die alternierende Gruppe.

Es besteht weiter der Satz: \emph{Ist der Grad \(n>4\), so ist ein Teiler \(\mathfrak{G}_{\mu}\) der \(\mathfrak{G}_{n!}\), der alle Permutationen \((a_3, a_4)\cdot(a_1, a_2)\) mit vier verschiedenen Dingen \(a_1\), \(a_2\), \(a_3\), \(a_4\) enthält, entweder die alternierende Gruppe \(\mathfrak{G}_{\frac{1}{2}n!}\) oder die Gesamtgruppe.} Sind nämlich \(a_1\), \(a_2\), \(a_3\) irgend drei von den \(n\) Dingen und \(a_4\), \(a_5\) irgend zwei weitere, so enthält \(\mathfrak{G}_{\mu}\) der Annahme nach die beiden Permutationen \((a_4, a_5)\cdot(a_1, a_2)\) und \((a_1, a_3)\cdot(a_4, a_5)\), also auch ihr Produkt:
\[\left((a_1, a_3)\cdot(a_4, a_5)\right)\cdot\left((a_4, a_5)\cdot(a_1, a_2)\right)=(a_1, a_2, a_3),\]
d. h. \(\mathfrak{G}_{\mu}\) enthält alle dreigliedrigen zyklischen Permutationen und also die alternierende Gruppe. Ist \(n=4\), so ist dieser Schluß wegen Fehlens eines Dinges \(a_5\) nicht möglich. Hier erzeugen die Permutationen \Go{or-eq-968-3}{(3)} in der Tat nur erst den Normalteiler \(\mathfrak{G}_{4}\) und noch nicht die alternierende Gruppe \(\mathfrak{G}_{12}\).

Wir können jetzt auch den folgenden wichtigen Satz beweisen: \emph{Die alternierende Gruppe \(\mathfrak{G}_{\frac{1}{2}n!}\) ist, abgesehen allein vom Grade \(n=4\), eine einfache Gruppe.} Bei \(n=2\) besteht die alternierende Gruppe allein aus dem Einheitselement. Bei \(n=3\) ist sie eine zyklische \(\mathfrak{G}_{3}\). Beim Grade \(n=4\) enthält die alternierende Gruppe \(\mathfrak{G}_{12}\) den eben genannten Normalteiler \(\mathfrak{G}_{4}\), ist also eine zusammengesetzte Gruppe. Um den Satz für \(n>4\) zu zeigen, genügt es, in einem Normalteiler \(\mathfrak{G}_{\mu}\) der \(\mathfrak{G}_{\frac{1}{2}n!}\) eine dreigliedrige zyklische Permutation nachzuweisen. Alle dreigliedrigen zyklischen Permutationen sind nämlich nach der am Anfang des Paragraphen durchgeführten Betrachtung schon in der \(\mathfrak{G}_{\frac{1}{2}n!}\) konjugiert\Fn{Die damals zur Transformation benutzte Permutation \(T\) läßt sich, wenn sie ungerade sein sollte, leicht durch eine gerade ersetzen.}. Mit einer solchen Permutation sind also alle im Normalteiler \(\mathfrak{G}_{\mu}\) enthalten, so daß \(\mathfrak{G}_{\mu}\) alle geraden Permutationen enthält und also die \(\mathfrak{G}_{\frac{1}{2}n!}\) selbst ist.

Beim Nachweise einer dreigliedrigen zyklischen Permutation unterscheiden wir mehrere Fälle. Es sei erstlich in \(\mathfrak{G}_{\mu}\) eine Permutation \(S\) enthalten, die vielleicht neben weiteren Zyklen einen Zyklus \(a_1\), \(a_2\), \(\cdots\), \(a_\tau\) mit mehr als drei Gliedern enthält:
\[S=\begin{pmatrix} a_1, & a_2, & \cdots, & a_\tau, & a_{\tau+1}, & \cdots, & a_n \\ a_2, & a_3, & \cdots, & a_1, & b_{\tau+1}, & \cdots, & b_n \end{pmatrix},\quad \tau>3.\]
Man transformiere \(S\) durch \(T=(a_1, a_2, a_3)\) und beachte hier und weiterhin, daß eine dreigliedrige zyklische Permutation gerade ist und \NFolio{FR1}{343}also der \(\mathfrak{G}_{\frac{1}{2}n!}\) angehört. Also ist \(T\cdot S\cdot T^{-1}\) auch in \(\mathfrak{G}_{\mu}\) enthalten und damit auch:
\[\EqKey{or-eq-974-9}U=(T\cdot S\cdot T^{-1})\cdot S^{-1}=T\cdot S\cdot T^{-1}\cdot S^{-1}.\tag{9}\]
Im vorliegenden Falle ist \(U=(a_1, a_2, a_4)\), so daß der Satz als richtig erkannt ist, sobald mindestens eine Permutation in \(\mathfrak{G}_{\mu}\) mit einem Zyklus von mehr als drei Gliedern nachgewiesen ist.

Wir haben jetzt nur noch die Möglichkeit zu prüfen, daß die Permutationen von \(\mathfrak{G}_{\mu}\) ausschließlich zwei- und dreigliedrige Zyklen aufweisen. Kommt ein \(S\) mit mindestens zwei dreigliedrigen Zyklen vor:
\[S=\begin{pmatrix} a_1, & a_2, & a_3, & a_4, & a_5, & a_6, & a_7, & \cdots \\ a_2, & a_3, & a_1, & a_5, & a_6, & a_4, & b_7, & \cdots \end{pmatrix},\]
so setze man \(T=(a_1, a_3, a_4)\) und findet für die in \Go{or-eq-974-9}{(9)} dargestellte Permutation \(U=(a_1,\penalty300  a_2,\penalty300  a_5,\penalty300  a_3,\penalty300  a_4)\), so daß wir auf den schon erledigten Fall 1 zurückkommen. Ist ein \(S\) mit nur einem dreigliedrigen Zyklus, aber mindestens einem zweigliedrigen in \(\mathfrak{G}_{\mu}\) enthalten:
\[S=\begin{pmatrix} a_1, & a_2, & a_3, & a_4, & a_5, & a_6, & \cdots \\ a_2, & a_3, & a_1, & a_5, & a_4, & b_6, & \cdots \end{pmatrix},\]
so setze man \(T=(a_1, a_2, a_4)\) und findet wieder \(U=(a_1,\penalty300  a_2,\penalty300  a_5,\penalty300  a_3,\penalty300  a_4)\). Auch der Fall eines \(S\) mit einem einzigen dreigliedrigen Zyklus und keinem zweigliedrigen ist schon erledigt, da dieses \(S\) eine dreigliedrige zyklische Permutation ist.

Es bleibt jetzt nur noch die Möglichkeit, daß die Permutationen von \(\mathfrak{G}_{\mu}\) nur zweigliedrige Zyklen enthalten. Hat man ein \(S\) mit mindestens drei solchen Zyklen:
\[S=\begin{pmatrix} a_1, & a_2, & a_3, & a_4, & a_5, & a_6, & a_7, & \cdots \\ a_2, & a_1, & a_4, & a_3, & a_6, & a_5, & b_7, & \cdots \end{pmatrix},\]
so führt die Auswahl \(T=(a_1, a_3, a_5)\) zu einem aus \((a_1, a_3, a_5)\) und \((a_2, a_6, a_4)\) zusammengesetzten \(U\), womit wir wieder auf einen schon erledigten Fall zurückkommen. Hat endlich \(S\) nur zwei zweigliedrige Zyklen:
\[S=\begin{pmatrix} a_1, & a_2, & a_3, & a_4, & a_5, & \cdots \\ a_2, & a_1, & a_4, & a_3, & a_5, & \cdots \end{pmatrix},\]
so führt \(T=(a_1, a_2, a_5)\) zu \(U=(a_1, a_5, a_2)\), so daß nunmehr unser Satz in allen Fällen bewiesen ist\Fn{Man beachte, daß im letzten Falle der Beweis nur dadurch gelang, daß \(n>4\) ist und also ein Ding \(a_5\) zur Verfügung steht.}.

Aus dem eben bewiesenen Satze ergibt sich unmittelbar der folgende grundlegende Satz: \emph{Die Kompositionsreihe der symmetrischen Permutationsgruppe \(\mathfrak{G}_{n!}\) des Grades \(n\) ist für \(n\neq 4\) durch \(\mathfrak{G}_{n!}\), \(\mathfrak{G}_{\frac{1}{2}n!}\), \(\mathfrak{G}_{1}\) und im Falle \(n=4\) durch:}
\[\EqKey{or-eq-977-10}\mathfrak{G}_{24},\quad \mathfrak{G}_{12},\quad \mathfrak{G}_{4},\quad \mathfrak{G}_{2},\quad \mathfrak{G}_{1}\tag{10}\]
\emph{gegeben; sie ist eindeutig bestimmt, abgesehen davon, daß im Falle \(n=4\) für die \(\mathfrak{G}_{2}\) die Auswahl unter drei Gruppen freisteht. Die symmetrische} \NFolio{FR1}{344}\emph{Permutationsgruppe ist nur für die ersten vier Grade \(n\) metazyklisch, von \(n=5\) ab aber nicht metazyklisch.} Die Angaben sind einleuchtend; man wolle nur etwa im Anschluß an \Go{or-eq-968-3}{(3)} zeigen, daß die unter \Go{or-eq-977-10}{(10)} auftretende \(\mathfrak{G}_{4}\) kommutativ ist und also jeden der drei Teiler \(\mathfrak{G}_{2}\) als Normalteiler enthält.

Die alternierende Gruppe \(\mathfrak{G}_{12}\) des Grades \(4\) enthält neben den vier Elementen der \(\mathfrak{G}_{4}\) noch die acht Permutationen der Periode \(3\), die vier zyklische Teiler \(\mathfrak{G}_{3}\) liefern. Nach \Go{or-f-FR1-336}{S. 336} ist die symmetrische Gruppe \(\mathfrak{G}_{4!}\) mit der Oktaedergruppe \(\mathfrak{G}_{24}\) isomorph. \emph{Entsprechend ist die alternierende Gruppe \(\mathfrak{G}_{12}\) des Grades \(4\) mit der Gruppe der Drehungen des Tetraeders in sich, kurz „Tetraedergruppe“ genannt, isomorph.} Man stellt zunächst fest, daß die Tetraedergruppe eine \(\mathfrak{G}_{12}\) ist. Sie enthält nämlich vier konjugierte Teiler \(\mathfrak{G}_{3}\), den Drehungen um die vier Tetraederhöhen entsprechend, und drei konjugierte \(\mathfrak{G}_{2}\), den Drehungen um die drei Verbindungsgeraden gegenüberliegender Kantenhalbierungspunkte entsprechend. Die vier \(\mathfrak{G}_{3}\) liefern neben dem Einheitselemente noch acht Elemente der Periode \(3\), die drei \(\mathfrak{G}_{2}\) fügen drei Elemente der Periode \(2\) hinzu. Da die vier \(\mathfrak{G}_{3}\) nur das Einheitselement gemein haben, so ist die Tetraedergruppe \(\mathfrak{G}_{12}\) isomorph mit einer Permutationsgruppe der Ordnung \(12\) und des Grades \(4\) (vgl. \Go{or-f-FR1-335}{S. 335}). Diese Permutationsgruppe \(\mathfrak{G}_{12}'\) muß die acht dreigliedrigen zyklischen Permutationen der \(\mathfrak{G}_{24}\) enthalten; denn sie sind die einzigen Elemente der Periode \(3\) in der \(\mathfrak{G}_{24}\). Die fragliche \(\mathfrak{G}_{12}'\) hat also mit der alternierenden Gruppe \(\mathfrak{G}_{12}\) außer dem Einheitselement sicher noch acht Elemente gemein, ist also mit der \(\mathfrak{G}_{12}\) identisch\Fn{Der Durchschnitt \(\mathfrak{D}(\mathfrak{G}_{12}', \mathfrak{G}_{12})\) könnte sonst als echter Teiler der \(\mathfrak{G}_{12}\) höchstens die Ordnung \(6\) haben.}.

Daß die Oktaedergruppe \(\mathfrak{G}_{24}\) einen mit der Tetraedergruppe isomorphen Teiler \(\mathfrak{G}_{12}\) enthalten muß, ist auch anschaulich einleuchtend. Die acht dreieckigen Seitenflächen des Oktaeders kann man in der Art in zwei Systeme zu je vier zerlegen, daß die vier Dreiecke des einzelnen Systems nur in Oktaederecken, aber nicht in Kanten zusammenhängen. Durch Verlängerung der vier Flächen des einzelnen Systems entsteht je ein Tetraeder; jedes dieser beiden Tetraeder nennt man ein „Gegentetraeder“ des anderen. \(12\) unter den \(24\) Oktaederdrehungen führen jedes der Tetraeder in sich über, die \(12\) übrigen tauschen die beiden Gegentetraeder aus.

In der symmetrischen Gruppe \(\mathfrak{G}_{120}\) des Grades \(5\) hat man nach den Abzählungen von \Go{or-f-FR1-339}{S. 339} zunächst \(24\) fünfgliedrige zyklische Permutationen, die \(6\) auch schon in der alternierenden \(\mathfrak{G}_{60}\) enthaltene konjugierte \(\mathfrak{G}_{5}\) liefern. Daran reihen sich \(30\) viergliedrige zyklische Permutationen, die \(15\) konjugierte zyklische Gruppen \(\mathfrak{G}_{4}\) ergeben. Sie sind noch nicht in der \(\mathfrak{G}_{60}\) enthalten, wohl aber die in ihnen enthaltenen Teiler \(\mathfrak{G}_{2}\). Es folgen \(20\) dreigliedrige zyklische Permutationen, die \(10\) bereits der \(\mathfrak{G}_{60}\) angehörende konjugierte \(\mathfrak{G}_{3}\) ergeben. Endlich hat man an zyklischen Permutationen noch \(10\) Transpositionen, die \(10\) noch nicht zur \(\mathfrak{G}_{60}\) gehörende konjugierte Teiler \(\mathfrak{G}_{2}\) liefern. Aus ihnen stellt man in der Gestalt \((a_1, a_2)\cdot(a_3, a_4)\) im \NFolio{FR1}{345}ganzen \(15\) weitere Elemente der Periode \(2\) her, die zugleich die zweiten Potenzen der obigen viergliedrigen zyklischen Permutationen sind, die \(15\) in den \(\mathfrak{G}_{4}\) enthaltene Teiler \(\mathfrak{G}_{2}\) darstellen und als solche konjugiert sind. Die Elemente der \(\mathfrak{G}_{60}\) sind damit vollständig aufgezählt, nämlich \(24\) Elemente der Periode \(5\), \(20\) der Periode \(3\), \(15\) der Periode \(2\) und das Einheitselement. Die übrigen \(60\) Elemente der \(\mathfrak{G}_{120}\) sind die \(30\) Elemente der Periode \(4\), die \(10\) Transpositionen und \(20\) noch nicht genannte Elemente der Periode \(6\) von der Gestalt \((a_1,\penalty300  a_2,\penalty300  a_3)\cdot(a_4,\penalty300  a_5)\), die \(10\) konjugierte zyklische Teiler \(\mathfrak{G}_{6}\) für die \(\mathfrak{G}_{120}\) liefern.

In der alternierenden Gruppe \(\mathfrak{G}_{60}\) haben wir genau die zyklischen Teiler der Ikosaedergruppe wiedergewonnen. In der Tat besteht der schon \Go{or-f-FR1-308}{S. 308} genannte Satz: \emph{Die beim Grade \(5\) auftretende alternierende Gruppe \(\mathfrak{G}_{60}\) ist isomorph mit der Ikosaedergruppe.} Diese Tatsache folgt bereits aus der Einfachheit der alternierenden Gruppe \(\mathfrak{G}_{60}\); denn es gibt nach \Go{or-f-FR1-308}{S. 308}, von der besonderen Einkleidung abgesehen, überhaupt nur \emph{eine} einfache Gruppe \(\mathfrak{G}_{60}\) der Ordnung \(60\). Die Behauptung folgt aber auch leicht nach einem Satze von \Go{or-f-FR1-335}{S. 335} aus der Existenz der \Go{or-f-FR1-307}{S. 307} in der „einfachen“ Ikosaedergruppe aufgewiesenen fünf konjugierten Teiler \(\mathfrak{G}_{12}\) der Ordnung \(12\).

Die einzelne dieser fünf \(\mathfrak{G}_{12}\) enthält nach \Go{or-f-FR1-307}{S. 307} eine kommutative \(\mathfrak{G}_{4}\), die neben dem Einheitselemente drei Elemente der Periode \(2\) aufweist, sowie vier zyklische \(\mathfrak{G}_{3}\), die in der \(\mathfrak{G}_{12}\) konjugiert sind\Fn{Unter Aufnahme der Bezeichnungen von \Go{or-f-FR1-307}{S. 307} folgt nämlich: \[V\cdot S=T\cdot V,\quad S\cdot V\cdot S^{-1}=(S\cdot T)\cdot V=U\cdot V.\] \(U\cdot V\) ist in der \(\mathfrak{G}_{12}\), aber nicht in der \(\mathfrak{G}_{4}\) enthalten, hat also die Periode \(3\) und kann weder gleich \(V\) noch gleich \(V^{2}\) sein. Ist \(\mathfrak{G}_{3}\) die aus \(V\) zu erzeugende Gruppe, so ist hiernach \(S\cdot\mathfrak{G}_{3}\cdot S^{-1}=\mathfrak{G}_{3}'\) eine zweite der vier \(\mathfrak{G}_{3}\) und man erkennt in \(T\cdot\mathfrak{G}_{3}\cdot T^{-1}\) und \(U\cdot\mathfrak{G}_{3}\cdot U^{-1}\) leicht die dritte und vierte. Also sind die \(\mathfrak{G}_{3}\) konjugierte Teiler der \(\mathfrak{G}_{12}\).}. Nach dem Satze von \Go{or-f-FR1-335}{S. 335} ist die \(\mathfrak{G}_{12}\) also mit einer Permutationsgruppe des Grades \(4\) und demnach (vgl. \Go{or-f-FR1-344}{S. 344}) mit der Tetraedergruppe isomorph: \emph{In der Ikosaedergruppe \(\mathfrak{G}_{60}\) sind fünf konjugierte Teiler \(\mathfrak{G}_{12}\) enthalten, die mit der Tetraedergruppe isomorph sind.}

\Head{\SecKey{3.3-s6}\HeadMark{3.3-h983}{§ 6. Sätze über transitive Permutationsgruppen}§ 6. Sätze über transitive Permutationsgruppen.}
Unter einigen Sätzen über transitive Permutationsgruppen stellen wir den folgenden voran: \emph{Eine transitive Permutationsgruppe \(\mathfrak{G}_{\mu}\) vom Grade \(n\), die mindestens eine Transposition enthält, ist entweder die symmetrische Gruppe \(\mathfrak{G}_{n!}\), oder sie ist imprimitiv.}

Wir bezeichnen die eine in \(\mathfrak{G}_{\mu}\) sicher auftretende Transposition durch \((a_1, a_2)\). Im ganzen seien an Transpositionen, an denen \(a_1\) teilnimmt, die folgenden in \(\mathfrak{G}_{\mu}\) enthalten:
\[(a_1, a_2), (a_1, a_3), (a_1, a_4), \cdots, (a_1, a_\nu),\tag{1}\]
so daß \(2\leqq\nu\leqq n\) gilt. Das System der \(\nu\) Dinge \(a_1\), \(a_2\), \(\cdots\), \(a_\nu\) heiße \(A\):
\[\EqKey{or-eq-985-2}(A)\quad a_1, a_2, a_3, \cdots, a_\nu.\tag{2}\] \NFolio{FR1}{346}Ist \(\nu=n\), so ist die \(\mathfrak{G}_{\mu}\) nach einem Satze von \Go{or-f-FR1-340}{S. 340} die Gesamtgruppe \(\mathfrak{G}_{n!}\). Für \(\nu<n\) ist \(\mathfrak{G}_{\mu}\) ein echter Teiler der \(\mathfrak{G}_{n!}\), und dann ist zu zeigen, daß \(\mathfrak{G}_{\mu}\) imprimitiv ist. Im Falle \(\nu<n\) enthält \(\mathfrak{G}_{\mu}\) nach dem eben genannten Satze die \(\mathfrak{G}_{\nu!}\) der Permutationen, die die \(a_1\), \(a_2\), \(\cdots\), \(a_\nu\) auf alle Arten umstellen und die \(a_{\nu+1}\), \(\cdots\), \(a_n\) an ihren Stellen lassen. In der \(\mathfrak{G}_{\nu!}\) und damit in der \(\mathfrak{G}_{\mu}\) finden sich demnach alle Transpositionen von zwei Dingen des Systems \(A\). Es kann aber in \(\mathfrak{G}_{\mu}\) keine Transposition eines Dinges \Go{or-eq-985-2}{(2)} mit einem dem Systeme \(A\) fremden Dinge auftreten. Fände sich nämlich \((a_i, a_{\nu+k})\) mit \(i\leqq\nu\), \(k>0\) in \(\mathfrak{G}_{\mu}\), so würde entgegen der Voraussetzung auch:
\[(a_1, a_i)\cdot(a_i, a_{\nu+k})\cdot(a_1, a_i)=(a_1, a_{\nu+k})\]
vorkommen.

Irgend eine Permutation \(T_1\) der \(\mathfrak{G}_{\mu}\) führe nun \(A\) in das System:
\[(A')\quad a_1', a_2', a_3', \cdots, a_\nu'\tag{3}\]
der \(\nu\) verschiedenen Dinge \(a_1'\), \(a_2'\), \(\cdots\), \(a_\nu'\) über. Sind \(a_i\) und \(a_k\) irgend zwei Dinge aus \(A\), so findet sich mit \((a_i, a_k)\) in \(\mathfrak{G}_{\mu}\) auch die Transposition:
\[T_1\cdot(a_i, a_k)\cdot T_1^{-1}=(a_i', a_k').\]
Der Fall, daß eines der Dinge \(a_i'\), \(a_k'\) dem System \(A\) angehört, das andere ihm aber fremd ist, kann nicht auftreten. Durch \(T_1\) wird also \(A\) entweder in sich oder in ein System \(A'\) übergeführt, das mit \(A\) kein Ding gemein hat.

Man stelle nun alle verschiedenen Systeme:
\[\EqKey{or-eq-987-4}\left\{\begin{array}{llllll}(A) & a_1, & a_2, & a_3, & \cdots, & a_\nu, \\ (A') & a_1', & a_2', & a_3', & \cdots, & a_\nu', \\ (A'') & a_1'', & a_2'', & a_3'', & \cdots, & a_\nu'', \\ \hdotsfor{6}\end{array}\right.\tag{4}\]
auf, die aus \(A\) durch Permutationen \(T_1\), \(T_2\), \(\cdots\) von \(\mathfrak{G}_{\mu}\) gewinnbar sind. Als verschieden gelten zwei Systeme, wenn in einem mindestens ein dem anderen Systeme fremdes Ding auftritt. Daß \(A\) mit keinem der Systeme \(A'\), \(A''\), \(\cdots\) ein Ding gemein haben kann, steht bereits fest. Aber auch keine zwei der übrigen Systeme können ein Ding gemein haben. Wäre nämlich \(a_i^{(r)}=a_k^{(s)}\) oder wäre, wie wir kurz schreiben können, \(T_r(a_i)=T_s(a_k)\), so wäre \(a_i=T_r^{-1}\cdot T_s(a_k)\), d. h. \(T_r^{-1}\cdot T_s\) würde \(a_k\) in \(a_i\) und also \(A\) in sich überführen. Es wäre also \(T_r(A)=T_s(A)\), d. h. die Systeme \(A_r^{(r)}\Sic{107}\) und \(A^{(s)}\) hätten alle Dinge gemein und wären also nicht verschieden. Da nun \(\mathfrak{G}_{\mu}\) transitiv ist, so kommt jedes der \(n\) Dinge in einem und nur einem Systeme \Go{or-eq-987-4}{(4)} vor, und die dem Intervall \(2\leqq\nu<n\) angehörende Zahl \(\nu\) ist ein Teiler von \(n\). Irgend eine Permutation von \(\mathfrak{G}_{\mu}\) kann nun aus den Systemen \Go{or-eq-987-4}{(4)} nicht noch neue Systeme herstellen, muß vielmehr diese Systeme, abgesehen von einer Umordnung der Dinge im einzelnen System, untereinander permutieren. Da \(2\leqq\nu<n\) ist, so ist damit die Gruppe \(\mathfrak{G}_{\mu}\) tatsächlich als imprimitiv erkannt.

Neben der bereits in \(\mathfrak{G}_{\mu}\) nachgewiesenen Gruppe \(\mathfrak{G}_{\nu!}\) enthält \(\mathfrak{G}_{\mu}\) auch die mit \(\mathfrak{G}_{\nu!}\) konjugierten Teiler:
\[T_1\cdot\mathfrak{G}_{\nu!}\cdot T_1^{-1}=\mathfrak{G}_{\nu!}',\quad T_2\cdot\mathfrak{G}_{\nu!}\cdot T^{-1}\Sic{108}=\mathfrak{G}_{\nu!}'',\cdots,\tag{5}\] \NFolio{FR1}{347}deren Bedeutung durch folgenden Satz gekennzeichnet ist: \emph{In der \(\mathfrak{G}_{\mu}\) sind als konjugierte Teiler die Gruppen \(\mathfrak{G}_{\nu!}\), \(\mathfrak{G}_{\nu!}'\), \(\mathfrak{G}_{\nu!}''\), \(\cdots\) enthalten, deren einzelne die \(\nu!\) Permutationen enthält, die die Dinge eines einzelnen Systems \Go{or-eq-987-4}{(4)} auf alle Arten umstellen, die \((n-\nu)\) übrigen Dinge aber an ihrer Stelle lassen.}

Ein dem ersten ähnlicher und ähnlich zu beweisender Satz ist der folgende: \emph{Eine transitive Permutationsgruppe \(\mathfrak{G}_{\mu}\) des Grades \(n\), die mindestens eine dreigliedrige zyklische Permutation enthält, hat entweder die alternierende Gruppe \(\mathfrak{G}_{\frac{1}{2}n!}\) als Teiler, oder sie ist imprimitiv.}

\(\mathfrak{G}_{\mu}\) enthalte \((a_1, a_2, a_3)\) und insgesamt an dreigliedrigen zyklischen Permutationen, die \(a_1\) und \(a_2\) enthalten, die folgenden \((\nu-2)\):
\[(a_1, a_2, a_3),\quad (a_1, a_2, a_4),\cdots,\quad (a_1, a_2, a_\nu)\tag{6}\]
sowie ihre inversen Permutationen, jedoch keine weiteren. Ist \(\nu=n\), so ist nach einem Satze von \Go{or-f-FR1-341}{S. 341} die alternierende Gruppe \(\mathfrak{G}_{\frac{1}{2}n!}\) in \(\mathfrak{G}_{\mu}\) enthalten. Für \(\nu<n\) ist dies aber nicht der Fall, da z. B. \((a_1, a_2, a_{\nu+1})\) in \(\mathfrak{G}_{\frac{1}{2}n!}\), aber nicht in \(\mathfrak{G}_{\mu}\) auftritt. Jetzt haben wir \(\mathfrak{G}_{\mu}\) als imprimitiv nachzuweisen.

Die \(\mathfrak{G}_{\mu}\) enthält nach dem eben genannten Satze die alternierende \(\mathfrak{G}_{\frac{1}{2}\nu!}\), die dem System \(A\) zugehört, und deren Permutationen die \(a_{\nu+1}\), \(\cdots\), \(a_n\) an ihren Stellen lassen. In \(\mathfrak{G}_{\mu}\) finden sich demnach alle dreigliedrigen zyklischen Permutationen, die man aus den Dingen von \(A\) herstellen kann; denn diese Permutationen sind gerade. Hiermit sind aber alle dreigliedrigen zyklischen Permutationen von \(\mathfrak{G}_{\mu}\), an denen Dinge aus \(A\) beteiligt sind, erschöpft. Fände sich nämlich in \(\mathfrak{G}_{\mu}\) ein \((a_i, a_k, a_{\nu+l})\) mit \(i\leqq\nu\), \(k\leqq\nu\), \(l>0\), so würde sich außer den \((\nu-2)\) Permutationen \((a_i, a_k, a_h)\), wo \(a_h\) das System \(A\) ohne \(a_i\), \(a_k\) durchläuft, noch \((a_i, a_k, a_{\nu+l})\) in \(\mathfrak{G}_{\mu}\) finden, also die ganze zum System \(a_1\), \(a_2\), \(\cdots\), \(a_\nu\), \(a_{\nu+l}\) gehörende \(\mathfrak{G}_{\frac{1}{2}(\nu+1)!}\) und damit z. B. auch \((a_1, a_2, a_{\nu+l})\), was jedoch nicht der Fall ist. Kommt andererseits in \(\mathfrak{G}_{\mu}\) die Permutation \((a_i, a_{\nu+k}, a_{\nu+l})\) mit \(i\leqq\nu\), \(k>0\), \(l>0\) vor, so findet sich auch:
\[(a_i, a_g, a_h)\cdot(a_i, a_{\nu+k}, a_{\nu+l})\cdot(a_i, a_h, a_g)=(a_g, a_{\nu+k}, a_{\nu+l}),\]
wo \(a_g\) und \(a_h\) irgend zwei von \(a_i\) verschiedene Dinge aus \(A\) sind\Fn{Es gilt jetzt \(\nu\geqq 3\).}. Es würden sich also alle \(\nu\) Permutationen \((a_1, a_{\nu+k}, a_{\nu+l})\), \((a_2, a_{\nu+k}, a_{\nu+l})\), \(\cdots\), \((a_\nu, a_{\nu+k}, a_{\nu+l})\) finden, damit die zum System \(a_1\), \(a_2\), \(\cdots\), \(a_\nu\), \(a_{\nu+k}\), \(a_{\nu+l}\) gehörende \(\mathfrak{G}_{\frac{1}{2}(\nu+2)!}\) und also entgegen der Annahme z. B. auch \((a_1, a_2, a_{\nu+k})\).

Es werde nun \(A\) wie oben durch ein beliebiges Element \(T_1\) von \(\mathfrak{G}_{\mu}\) in das System \(A'\) der \(\nu\) verschiedenen Dinge \(a_1'\), \(a_2'\), \(\cdots\), \(a_\nu'\) übergeführt. Mit \((a_i, a_k, a_l)\) ist dann in \(\mathfrak{G}_{\mu}\) auch:
\[T_1\cdot(a_i, a_k, a_l)\cdot T_1^{-1}=(a_i', a_k', a_l')\]
enthalten. Von den Dingen \(a_i'\), \(a_k'\), \(a_l'\) gehört demnach entweder keines oder alle dem Systeme \(A\) an. Eine beliebige Permutation von\Sic{109} \(T_1\) aus \(\mathfrak{G}_{\mu}\) führt \NFolio{FR1}{348}also \(A\) entweder in sich über oder in ein System \(A'\), das mit \(A\) kein Ding gemein hat. Von hier ab gestaltet sich der Beweis genau so wie der des ersten Satzes. Als Zusatz merken wir noch an: \emph{In \(\mathfrak{G}_{\mu}\) sind als konjugierte Teiler die Gruppen:}
\[\mathfrak{G}_{\frac{1}{2}\nu!},\quad T_1\cdot\mathfrak{G}_{\frac{1}{2}\nu!}\cdot T_1^{-1}=\mathfrak{G}_{\frac{1}{2}\nu!}',\quad T_2\cdot\mathfrak{G}_{\frac{1}{2}\nu!}\cdot T_1^{-1}\Sic{110}=\mathfrak{G}_{\frac{1}{2}\nu!}'',\cdots\tag{7}\]
\emph{enthalten, deren einzelne die \(\frac{1}{2}\nu!\) geraden Permutationen der \(\nu\) Dinge des einzelnen Systems \Go{or-eq-987-4}{(4)} enthält und die \((n-\nu)\) übrigen Dinge unberührt läßt.}

\Head{\SecKey{3.3-s7}\HeadMark{3.3-h993}{§ 7. Sätze über die Indizes der Teiler von G\_(n!)}§ 7. Sätze über die Indizes der Teiler von \(\mathfrak{G}_{n!}\).}
Eine letzte Reihe von Sätzen über Permutationsgruppen, die hier mitgeteilt werden sollen, bezieht sich auf untere Schranken für die Indizes der Teiler der symmetrischen Gruppe \(\mathfrak{G}_{n!}\) und damit auf obere Schranken für die Ordnungen der Teiler. Bei jedem Grade \(n\) haben wir zunächst die alternierende \(\mathfrak{G}_{\frac{1}{2}n!}\) als Normalteiler des Index \(2\). Weiter sind gelegentlich die Teiler \(\mathfrak{G}_{(n-1)!}\) des Index \(n\) erwähnt, deren Permutationen eines der \(n\) Dinge an seiner Stelle lassen und die \((n-1)\) übrigen auf alle Arten umstellen. Diese Teiler werden bei den folgenden Überlegungen mehrfach benutzt werden.

Leicht beweisbar ist zunächst der folgende Satz: \emph{Der Index \(t\) eines imprimitiven Teilers \(\mathfrak{G}_{\mu}\) der \(\mathfrak{G}_{n!}\) ist stets größer als der Grad \(n\), abgesehen vom Falle \(n=4\), wo \(t\geqq 3\) gilt.} Es mögen für die \(\mathfrak{G}_{\mu}\) \(\tau\) Systeme \Go{or-eq-956-1}{(1)}, \Go{or-f-FR1-337}{S. 337}, der Imprimitivität \(A_1\), \(A_2\), \(\cdots\), \(A_\tau\) zu je \(\sigma\) Dingen vorliegen, so daß \(\sigma\cdot\tau=n\) gilt und keine der Zahlen \(\sigma\), \(\tau\) gleich \(1\) ist. Das einzelne Element von \(\mathfrak{G}_{\mu}\) bewirkt eine der \(\tau!\) Umstellungen der Systeme \(A\) und überdies im einzelnen der \(\tau\) Systeme eine der \(\sigma!\) Permutationen der \(\sigma\) diesem System angehörenden Dinge. Also gehört das Element einem Systeme von \(\tau!\cdot(\sigma!)^{\tau}\) Permutationen der \(\mathfrak{G}_{n!}\) an, so daß:
\[\EqKey{or-eq-995-1}\mu\leqq\tau!\cdot(\sigma!)^{\tau},\quad t\geqq\frac{n!}{\tau!(\sigma!)^{\tau}}\tag{1}\]
gilt. Im Fall \(n=4\) gilt \(\sigma=\tau=2\), und man findet \(t\geqq 3\). Für \(n>4\) ergibt sich durch Entwicklung der rechten Seite der letzten Ungleichung \Go{or-eq-995-1}{(1)}:
\[\begin{gathered}t\geqq\frac{(\tau+1)(\tau+2)\cdots n}{(2\cdot 3\cdots\sigma)^{\tau}}\\ =\frac{n}{2}\cdot\left(\frac{\tau+1}{2}\cdot\frac{\tau+2}{2}\cdots\frac{2\tau-1}{2}\right)\cdot\left(\frac{2\tau}{3}\cdot\frac{2\tau+1}{3}\cdots\frac{3\tau-1}{3}\right)\cdots\\ \left(\frac{(\sigma-1)\tau}{\sigma}\cdot\frac{(\sigma-1)\tau+1}{\sigma}\cdots\frac{n-1}{\sigma}\right),\end{gathered}\]
woraus sich, da \(\tau\geqq 2\) und \(n>4\) gilt, leicht ergibt:
\[t>\frac{n}{2}\left(\frac{\tau+1}{2}\right)^{\tau-1}\cdot\left(\frac{2\tau}{3}\right)^{\tau}\cdot\left(\frac{3\tau}{4}\right)^{\tau}\cdots\left(\frac{(\sigma-1)\tau}{\sigma}\right)^{\tau}.\tag{2}\] \NFolio{FR1}{349}Die Quotienten \(\frac{2\tau}{3}\), \(\frac{3\tau}{4}\), \(\cdots\), \(\frac{(\sigma-1)\tau}{\sigma}\) sind wegen \(\tau\geqq 2\) alle größer als \(1\). Der Faktor \(\left(\frac{\tau+1}{2}\right)^{\tau-1}\) ist \(>2\), sobald \(\tau\geqq 3\) ist. Für \(\tau=2\) aber gilt:
\[\left(\frac{\tau+1}{2}\right)^{\tau-1}\cdot\left(\frac{2\tau}{3}\right)^{\tau}=\frac{3}{2}\cdot\left(\frac{4}{3}\right)^{2}=\frac{8}{3}>2.\]
Also ist \(t>n\), wie behauptet wurde.

In ähnlicher Art zeigt man den Satz: \emph{Der Index \(t\) eines intransitiven Teilers \(\mathfrak{G}_{\mu}\) der \(\mathfrak{G}_{n!}\) ist, wenn man von den oben erwähnten Teilern \(\mathfrak{G}_{(n-1)!}\) absieht, gleichfalls stets größer als der Grad \(n\).} Unter den Systemen der Intransitivität greife man eines heraus, das eine möglichst geringe Anzahl von Dingen enthält. Diese Anzahl sei \(\nu\), so daß \(\nu\leqq n-\nu\) gilt\Fn{Das Gleichheitszeichen gilt nur dann, wenn zwei Systeme der Intransitivität mit je \(\frac{1}{2}n\) Dingen vorliegen.}. Ein Element von \(\mathfrak{G}_{\mu}\) permutiert dann die \(\nu\) Dinge jenes Systems unter sich und ebenso die \((n-\nu)\) übrigen Dinge, gehört also einem System von \(\nu!(n-\nu)!\) Permutationen der \(\mathfrak{G}_{n!}\) an. Man findet also jetzt:
\[\mu\leqq\nu!(n-\nu)!,\quad t\geqq\frac{n!}{\nu!(n-\nu)!}=\binom{n}{\nu},\tag{3}\]
so daß der Index nicht kleiner als der \(\nu^{\text{te}}\) Binomialkoeffizient der \(n^{\text{ten}}\) Potenz ist. Für \(\nu=1\) hat man \(t\geqq n\), und hier trifft das Gleichheitszeichen für eine der oben genannten \(\mathfrak{G}_{(n-1)!}\) und nur für diese zu. Ist \(\nu>1\), so ist immer \(t>n\). Wir können dem damit bewiesenen Satze auch die folgende Gestalt geben: \emph{Die Ordnung \(\mu\) eines intransitiven Teilers \(\mathfrak{G}_{\mu}\), der mindestens ein System der Intransitivität mit nur einem Dinge aufweist, ist ein Divisor von \((n-1)!\); tritt kein System der Intransitivität mit nur einem Dinge auf, so ist die Ordnung \(\mu\) kleiner als \((n-2)!2!\).}

Für die transitiven Gruppen gilt der Satz: \emph{Ist der Grad \(n>6\), so ist der Index eines transitiven und primitiven echten Teilers \(\mathfrak{G}_{\mu}\) der symmetrischen Gruppe \(\mathfrak{G}_{n!}\), abgesehen von der alternierenden \(\mathfrak{G}_{\frac{1}{2}n!}\), stets größer als \(n\).}

Es sei nämlich \(\mathfrak{G}_{\mu}\) ein die alternierende \(\mathfrak{G}_{\frac{1}{2}n!}\) nicht enthaltender transitiver und primitiver Teiler des Index \(t\). Das System der Nebengruppen von \(\mathfrak{G}_{\mu}\) sei:
\[\mathfrak{G}_{\mu},\quad \mathfrak{G}_{\mu}\cdot U_1,\quad \mathfrak{G}_{\mu}\cdot U_2,\cdots,\quad \mathfrak{G}_{\mu}\cdot U_{t-1}.\tag{4}\]
In \(\mathfrak{G}_{\mu}\) kommt nach dem ersten Satze von \Go{or-3.3-s6}{§ 6} (\Go{or-f-FR1-345}{S. 345}) keine der \((n-1)\) Transpositionen \((1, 2)\), \((1, 3)\), \(\cdots\), \((1, n)\) vor, diese müssen sich vielmehr in den \((n\Sic{111}-1)\) Nebengruppen \(\mathfrak{G}_{\mu}\cdot U_1\), \(\mathfrak{G}_{\mu}\cdot U_2\), \(\cdots\), \(\mathfrak{G}_{\mu}\cdot U_{t-1}\) finden. Ist demnach \(t<n\), so enthält sicher eine der Nebengruppen mindestens zwei jener Transpositionen. Es möge \(\mathfrak{G}_{\mu}\cdot U_l\) die beiden Transpositionen \((1, a_i)\) und \((1, a_k)\) enthalten, so daß zwei Elemente \(T_\alpha\) und \(T_\beta\) in \(\mathfrak{G}_{\mu}\) auftreten, für die:
\[T_\alpha\cdot U_l=(1, a_i),\quad T_\beta\cdot U_l=(1, a_k)\] \NFolio{FR1}{350}gilt. Da \((1, a_k)\) die Periode \(2\) hat, so kann man auch \((1, a_k)=U_l^{-1}\cdot T_\beta^{-1}\) schreiben und findet:
\[T_\alpha\cdot T_\beta^{-1}=(T_\alpha\cdot U_l)\cdot(U_l^{-1}\cdot T_\beta^{-1})=(1, a_i)\cdot(1, a_k)=(1, a_k, a_i)\]
als eine in \(\mathfrak{G}_{\mu}\) enthaltene Permutation. Also müßte \(\mathfrak{G}_{\mu}\) der Annahme entgegen die \(\mathfrak{G}_{\frac{1}{2}n!}\) enthalten (vgl. den dritten Satz von \Go{or-3.3-s6}{§ 6}, \Go{or-f-FR1-347}{S. 347}). Die Annahme \(t<n\) ist also nicht haltbar, so daß \(t\geqq n\) zutrifft.

Es ist hiernach allein noch zu prüfen, ob etwa \(t=n\) sein kann. Wir hätten dann mit einer Gruppe \(\mathfrak{G}_{(n-1)!}\) zu tun und die \((n-1)\) Transpositionen \((1, 2)\), \((1, 3)\), \(\cdots\), \((1, n)\) müßten sich auf die Nebengruppen \(\mathfrak{G}_{(n-1)!}\cdot U_1\), \(\mathfrak{G}_{(n-1)!}\cdot U_2\), \(\cdots\), \(\mathfrak{G}_{(n-1)!}\cdot U_{n-1}\) in der Art verteilen, daß in jeder eine und nur eine jener Transpositionen auftritt. Man kann in diesem Falle die Nebengruppen in die Gestalt setzen:
\[\mathfrak{G}_{(n-1)!},\quad \mathfrak{G}_{(n-1)!}\cdot(1, 2),\quad \mathfrak{G}_{(n-1)!}\cdot(1, 3),\cdots,\quad \mathfrak{G}_{(n-1)!}\cdot(1, n).\tag{5}\]
Irgend eine weitere Transposition \((a_i, a_k)\) kann weder in der \(\mathfrak{G}_{(n-1)!}\) noch in einer der Nebengruppen \(\mathfrak{G}_{(n-1)!}\cdot(1, a_i)\), \(\mathfrak{G}_{(n-1)!}\cdot(1, a_k)\) auftreten. Daß die \(\mathfrak{G}_{(n-1)!}\) selbst von Transpositionen frei ist, steht nach dem ersten Satze von \Go{or-3.3-s6}{§ 6} (\Go{or-f-FR1-345}{S. 345}) bereits fest. Wäre aber \((a_i, a_k)=T_\gamma\cdot(1, a_i)\), so wäre \(T_\gamma=(1, a_k, a_i)\), was nach dem dritten Satze von \Go{or-3.3-s6}{§ 6} (\Go{or-f-FR1-347}{S. 347}) ausgeschlossen ist. Es findet sich also \((a_i, a_k)\) in einer Nebengruppe \(\mathfrak{G}_{(n-1)!}\cdot(1, a_l)\), wo \(a_l\) von \(1\), \(a_i\) und \(a_k\) verschieden ist. Aus \((a_i, a_k)=T_\gamma\cdot(1, a_l)\) folgt, daß der Teiler \(\mathfrak{G}_{(n-1)!}\) die Permutation:
\[\EqKey{or-eq-999-6}(a_i, a_k)\cdot(1, a_l)\tag{6}\]
der Periode \(2\) enthält.

Alle Permutationen der Gruppe \(\mathfrak{G}_{(n-1)!}\), die das erste Ding unberührt lassen, bilden einen echten Teiler \(\mathfrak{G}_{\lambda}\) von \(\mathfrak{G}_{(n-1)!}\). Da die letztere Gruppe transitiv ist, so finden sich in ihr \((n-1)\) Permutationen \(V_1\), \(V_2\), \(\cdots\), \(V_{n-1}\), die das erste Ding bzw. in die Dinge \(2\), \(3\), \(\cdots\), \(n\) überführen. Dann führen alle Permutationen der Nebengruppe \(V_h\cdot\mathfrak{G}_{\lambda}\) das Ding \(1\) in \((h+1)\) über. Auch sind damit alle Permutationen der \(\mathfrak{G}_{(n-1)!}\) erschöpft, die \(1\) in \((h+1)\) überführen. Ist nämlich \(T\) eine Permutation dieser Art, so ist \(V_h^{-1}\cdot T\) in \(\mathfrak{G}_{\lambda}\) und also \(T\) in \(V_h\cdot\mathfrak{G}_{\lambda}\) enthalten. In \(\mathfrak{G}_{\lambda}\), \(V_1\cdot\mathfrak{G}_{\lambda}\), \(V_2\cdot\mathfrak{G}_{\lambda}\), \(\cdots\), \(V_{n-1}\cdot\mathfrak{G}_{\lambda}\) hat man \(n\) verschiedene Nebengruppen, die die \(\mathfrak{G}_{(n-1)!}\) vollständig erschöpfen. \(\mathfrak{G}_{\lambda}\) ist also ein Teiler des Index \(n\) der \(\mathfrak{G}_{(n-1)!}\), so daß sich die Ordnung \(\lambda\) zu:
\[\EqKey{or-eq-1000-7}\lambda=\frac{(n-1)!}{n}\tag{7}\]
berechnet\Fn{Ist \(n\) eine Primzahl, so ist das in \Go{or-eq-1000-7}{(7)} berechnete \(\lambda\) gebrochen. Dann ist also die Annahme \(t=n\) nicht haltbar und \(t>n\) bereits bewiesen.}.

Die Dinge \(2\), \(3\), \(\cdots\), \(n\) sind durch die \(\mathfrak{G}_{\lambda}\) noch verbunden (vgl. \Go{or-f-FR1-332}{S. 332}). Wäre nämlich \(\mathfrak{G}_{\lambda}\) als Permutationsgruppe \((n-1)^{\text{ten}}\) Grades der Dinge \(2\), \(3\), \(\cdots\), \(n\) intransitiv, so wäre nach dem letzten Satze entweder \((n-2)!\) durch \(\lambda\) teilbar oder es müßte \((n-3)!2!\geqq\lambda\) sein. Im ersten Falle \NFolio{FR1}{351}wäre zufolge \Go{or-eq-1000-7}{(7)} der Quotient \(\frac{n}{n-1}\) eine ganze Zahl, was für \(n>2\) und also bei der für uns gültigen Voraussetzung \(n>6\) nicht zutrifft. Im letzten Falle wäre:
\[(n-3)!2!\geqq\frac{(n-1)!}{n},\quad 2n\geqq(n-1)(n-2),\]
was für \(n>4\) nicht zutrifft.

Alle Permutationen der \(\mathfrak{G}_{\lambda}\), die das Ding \(2\) unberührt lassen, bilden hiernach einen echten Teiler \(\mathfrak{G}_{\varkappa}\) der \(\mathfrak{G}_{\lambda}\), der auch als Gruppe aller Permutationen der \(\mathfrak{G}_{(n-1)!}\) erklärt werden kann, die \(1\) und \(2\) unberührt lassen. In der \(\mathfrak{G}_{\lambda}\) finden sich \((n-2)\) Permutationen \(W_1\), \(W_2\), \(\cdots\), \(W_{n-2}\), die \(2\) bzw. in \(3\), \(4\), \(\cdots\), \(n\) überführen. Wie oben erkennen wir in \(\mathfrak{G}_{\varkappa}\), \(W_1\cdot\mathfrak{G}_{\varkappa}\), \(W_2\cdot\mathfrak{G}_{\varkappa}\), \(\cdots\), \(W_{n-2}\cdot\mathfrak{G}_{\varkappa}\) ein System von Nebengruppen für \(\mathfrak{G}_{\varkappa}\) als Teiler von \(\mathfrak{G}_{\lambda}\), so daß die Ordnung \(\varkappa\) sich zu:
\[\varkappa=\frac{\lambda}{n-1}=\frac{(n-2)!}{n}\tag{8}\]
berechnet. Es wiederholt sich die Frage, ob \(\mathfrak{G}_{\varkappa}\) in bezug auf die Dinge \(2\), \(3\)\Sic{112}, \(\cdots\), \(n\) intransitiv sein kann. Dann müßte nach dem letzten Satze entweder \((n-3)!\) durch \(\varkappa\) teilbar sein oder \((n-4)!2!\geqq\varkappa\) zutreffen. Im ersten Falle wäre \(\frac{n}{n-2}\) eine ganze Zahl, was aber für \(n>4\) nicht zutrifft. Im zweiten Falle würde:
\[(n-4)!2!\geqq\frac{(n-2)!}{n},\quad 2n\geqq(n-2)(n-3)\]
zutreffen, was für \(n>6\) ausgeschlossen ist. Also ist \(\mathfrak{G}_{\varkappa}\) eine transitive Gruppe \((n-2)^{\text{ten}}\) Grades.

Man bilde wieder den echten Teiler \(\mathfrak{G}_{\iota}\) von \(\mathfrak{G}_{\varkappa}\), der aus allen das Ding \(3\) unberührt lassenden Permutationen von \(\mathfrak{G}_{\varkappa}\) besteht und also alle Permutationen der \(\mathfrak{G}_{(n-1)!}\) zusammenfaßt, die die Dinge \(1\), \(2\), \(3\) unberührt lassen. Wie bisher finden wir:
\[\iota=\frac{\varkappa}{n-2}=\frac{(n-3)!}{n}.\tag{9}\]
Es ist jetzt hinreichend festzustellen, daß die Permutationen von \(\mathfrak{G}_{\iota}\) nicht sämtlich eines der \((n-3)\) Dinge \(4\), \(5\), \(\cdots\), \(n\) fest lassen können. In diesem Falle wäre nämlich nach dem letzten Satze \(\frac{n}{n-3}\) eine ganze Zahl, was für \(n>6\) ausgeschlossen ist.

Man wähle nun in \Go{or-eq-999-6}{(6)} für \(a_i\) und \(a_k\) die Dinge \(2\) und \(3\). In \(\mathfrak{G}_{(n-1)!}\) ist dann eine Permutation:
\[T=(2, 3)\cdot(1, a_l)\]
nachweisbar, wo \(a_l\) eines der Dinge \(4\), \(5\), \(\cdots\), \(n\) ist. In \(\mathfrak{G}_{\iota}\) und also in \(\mathfrak{G}_{(n-1)!}\) ist ferner eine Permutation enthalten, die \(a_l\) in ein anderes unter den \((n-3)\) Dingen \(4\), \(5\), \(\cdots\), \(n\), etwa in \(a_m\) überführt. Ist \(T'\) diese Permutation, so folgt:
\[T'\cdot T\cdot T'^{-1}=T'\cdot(2, 3)\cdot(1, a_l)\cdot T'^{-1}=(1, a_m)\cdot(2, 3),\] \NFolio{FR1}{352}und also ist in der \(\mathfrak{G}_{(n-1)!}\) auch:
\[T\cdot(1, a_m)\cdot(2, 3)=(2, 3)\cdot(1, a_l)\cdot(1, a_m)\cdot(2, 3)=(1, a_m, a_l)\]
enthalten. Dann aber wäre die \(\mathfrak{G}_{(n-1)!}\) nach dem dritten Satze von \Go{or-3.3-s6}{§ 6} (\Go{or-f-FR1-347}{S. 347}) der Annahme zuwider imprimitiv. Der Beweis unseres Satzes ist damit beendet.

Den ersten der entwickelten Sätze betreffend stellen wir fest, \emph{daß in der bei \(n=4\) eintretenden \(\mathfrak{G}_{24}\) tatsächlich drei konjugierte imprimitive Teiler \(\mathfrak{G}_{8}\) des Index \(3\) existieren.} Die einzelne der in der Oktaedergruppe enthaltenen zyklischen \(\mathfrak{G}_{4}\) ist nämlich als eine unter drei konjugierten Gruppen Normalteiler einer \(\mathfrak{G}_{8}\). So ist die aus \(S=(1,\penalty300  2,\penalty300  3,\penalty300  4)\) zu erzeugende \(\mathfrak{G}_{4}\) mit der Transposition \(T=(1, 3)\) vertauschbar. In \(\mathfrak{G}_{8}=\mathfrak{G}_{4}+\mathfrak{G}_{4}\cdot T\) hat man also einen transitiven Teiler, der \(1\), \(3\) und \(2\), \(4\) zu Systemen der Imprimitivität hat.

Endlich ist betreffs des letzten Satzes noch zu untersuchen, ob für \(n\leqq 6\) in der \(\mathfrak{G}_{n!}\) transitive und primitive Teiler \(\mathfrak{G}_{(n-1)!}\) des Index \(n\) auftreten können. In der \(\mathfrak{G}_{3!}\) treten nur drei intransitive Teiler \(\mathfrak{G}_{2}\) auf. Ein Teiler \(\mathfrak{G}_{6}\) der \(\mathfrak{G}_{24}\) enthält nach dem Satze von Frobenius (vgl. \Go{or-f-FR1-295}{S. 295}) eine und nur eine \(\mathfrak{G}_{3}\), die also in der \(\mathfrak{G}_{6}\) Normalteiler sein muß. Da die Oktaedergruppe vier konjugierte \(\mathfrak{G}_{3}\) enthält, so ist die einzelne \(\mathfrak{G}_{3}\) in der Tat Normalteiler in einer \(\mathfrak{G}_{6}\), die neben der \(\mathfrak{G}_{3}\) noch drei Permutationen der Periode \(2\) enthält. Ist \(T\) eine der letzteren und \(S\) die erzeugende Permutation der \(\mathfrak{G}_{3}\), so kann \(T\cdot S\cdot T^{-1}\) nicht gleich \(S\) sein. In diesem Falle wären nämlich \(S\) und \(T\) vertauschbar, und \(S\cdot T\) hätte die Periode \(6\); Permutationen dieser Periode kommen aber in der Oktaedergruppe nicht vor. Also ist \(T\cdot S\cdot T^{-1}=S^{2}\). Nun zeigt man sofort, daß \(S=(1, 2, 3)\) durch die drei Transpositionen \((1, 2)\), \((1, 3)\), \((2, 3)\) in \(S^{2}\) transformiert wird. Die zugehörige \(\mathfrak{G}_{6}\) ist aber intransitiv, da sie das Ding \(4\) unberührt läßt. Also besteht der letzte Satz auch für \(n=4\). Daß er für \(n=5\) gilt, ist bereits durch die Note \Go{or-f-FR1-350}{S. 350} festgestellt.

Es bleibt jetzt allein noch der Fall \(n=6\), und dieser ist in der Tat ein Ausnahmefall: \emph{In der \(\mathfrak{G}_{720}\) des sechsten Grades tritt außer den sechs konjugierten intransitiven \(\mathfrak{G}_{120}\), deren einzelne je eines der sechs Dinge unberührt läßt, ein zweites System von sechs konjugierten transitiven und primitiven Teilern \(\mathfrak{G}_{120}\) auf, die gleichfalls der symmetrischen Gruppe \(\mathfrak{G}_{120}\) des Grades \(5\) isomorph sind.}

Den Beweis dieses merkwürdigen Satzes führen wir mittels einer Betrachtung, die zugleich als Überleitung zu den Überlegungen der folgenden Kapitel dienen kann. Wir wählen als die sechs Dinge sechs unabhängige Variable \(x_1\), \(x_2\), \(\cdots\), \(x_6\) und bilden die \(15\) Produkte zu je zwei verschiedenen \(x\). Aus diesen \(15\) Produkten lassen sich im ganzen \(15\) dreigliedrige Summen von der Art herstellen, daß in der einzelnen Summe alle sechs Variablen \(x\) auftreten. Weiter kann man auf sechs Arten je fünf dieser dreigliedrigen Summen in der Art zu einem Systeme zusammenstellen, daß im einzelnen Systeme gerade genau alle \(15\) Produkte \(x_ix_k\) sich finden. Die einzelne \NFolio{FR1}{353}dreigliedrige Summe ist dabei immer an zwei Systemen beteiligt, so z. B. die Summe \(x_1x_2+x_3x_4+x_5x_6\) an den beiden Systemen:
\[\EqKey{or-eq-1008-10}\left\{\begin{array}{ll}x_1x_2+x_3x_4+x_5x_6, & x_1x_2+x_3x_4+x_5x_6, \\ x_1x_3+x_2x_6+x_4x_5, & x_1x_3+x_2x_5+x_4x_6, \\ x_1x_4+x_2x_5+x_3x_6, & x_1x_4+x_2x_6+x_3x_5, \\ x_1x_5+x_2x_3+x_4x_6, & x_1x_5+x_2x_4+x_3x_6, \\ x_1x_6+x_2x_4+x_3x_5, & x_1x_6+x_2x_3+x_4x_5.\end{array}\right.\tag{10}\]

Bei Ausübung einer Permutation der \(\mathfrak{G}_{720}\) permutieren sich die \(15\) Produkte \(x_ix_k\) untereinander, ebenso die \(15\) dreigliedrigen Summen und ebenso auch die sechs Systeme zu je fünf Summen. Alle Permutationen, die das einzelne dieser sechs Systeme in sich überführen, bilden einen Teiler \(\mathfrak{G}_{\mu}\) der \(\mathfrak{G}_{720}\). Um etwa das erste System \Go{or-eq-1008-10}{(10)} weiter zu untersuchen, nennen wir die fünf zugehörigen dreigliedrigen Summen kurz \(y_1\), \(y_2\), \(y_3\), \(y_4\), \(y_5\) und stellen fest, daß den drei folgenden Permutationen \(S\), \(T\), \(U\) der \(x\) die danebengestellten Permutationen \(S'\), \(T'\), \(U'\) der \(y\) entsprechen:
\[\begin{array}{ll}S=(x_1, x_2, x_3, x_5, x_4), & S'=(y_1, y_4, y_5, y_2, y_3), \\ T=(x_1, x_2, x_3, x_6), & T'=(y_1, y_4, y_3, y_5), \\ U=(x_1, x_3)\cdot(x_4, x_5), & U'=(y_1, y_4)\cdot(y_3, y_5).\end{array}\]
Die Permutationen \(S\), \(T\), \(U\) transformieren also das System der fünf Summen \(y\) in sich. Dasselbe gilt demnach auch von allen Permutationen, die aus \(S\), \(T\) und \(U\) zusammensetzbar sind. Unter ihnen ist \(S\cdot T^{2}\) von der Periode \(3\) und bewirkt eine zyklische Permutation der Periode \(3\) der \(y\):
\[S\cdot T^{2}=(x_1, x_5, x_4)\cdot(x_2, x_6, x_3),\quad S'\cdot T'^{2}=(y_2, y_3, y_4).\]
Durch \(U\) wird \(T\) in \(T^{-1}\) transformiert und entsprechend \(T'\) durch \(U'\) in \(T'^{-1}\):
\[\begin{aligned}U\cdot T\cdot U^{-1}&=(x_6, x_3, x_2, x_1)=T^{-1},\\ U'\cdot T'\cdot U'^{-1}&=(y_5, y_3, y_4, y_1)=T'^{-1}.\end{aligned}\]
Die aus \(T\) zu erzeugende \(\mathfrak{G}_{4}\) ist also mit \(U\) vertauschbar, so daß in der aufzustellenden \(\mathfrak{G}_{\mu}\) ein Teiler \(\mathfrak{G}_{8}=\mathfrak{G}_{4}+\mathfrak{G}_{4}\cdot U\) enthalten ist. Die Ordnung \(\mu\) ist also durch \(5\), \(3\) und \(8\), d. h. durch \(120\) teilbar. Sie kann aber auch nicht größer als \(120\) sein, da wir sechs ineinander durch Permutationen der \(\mathfrak{G}_{720}\) transformierbare Systeme zu je fünf dreigliedrigen Summen haben und damit zugleich sechs konjugierte \(\mathfrak{G}_{\mu}\).

Die gewonnene \(\mathfrak{G}_{120}\) ist transitiv, da durch die aus \(S\) zu erzeugende \(\mathfrak{G}_{5}\) bereits \(x_1\), \(x_2\), \(x_3\), \(x_4\), \(x_5\) verbunden sind und \(x_3\) durch \(T\) in \(x_6\) übergeht. Die \(\mathfrak{G}_{120}\) ist isomorph mit der Gruppe der \(y\)-Permutationen, d. i. mit der symmetrischen \(\mathfrak{G}_{120}\) des Grades \(5\). Es bleibt demnach nur noch übrig, daß wir die Primitivität der \(\mathfrak{G}_{120}\) dartun. Bei einer imprimitiven Gruppe \(6^{\text{ten}}\) Grades hat man entweder drei Systeme der Imprimitivität zu je zwei Dingen oder zwei Systeme zu je drei Dingen. Im ersten Falle würde \(x_6\) mit einem der fünf Dinge \(x_1\), \(x_2\), \(x_3\), \(x_4\), \(x_5\) zusammenstehen; doch würde diese Zusammenstellung bereits durch \(S\) gestört. Ebenso würde jede Zusammenstellung \(x_i\), \(x_k\), \(x_6\) durch \(S\) gestört. Damit ist der Satz vollständig bewiesen.

\selectlanguage{german}\frenchspacing
\UnitStart{3.4}{PART THREE, CHAPTER 4}{3.4. Grundsätze der Galoisschen Gleichungstheorie}
\Source{Braunschweig: Vieweg, 1924, pp.~354--398}
\PaperTitle{\NFolio{FR1}{354}Viertes Kapitel.\NL Grundsätze der Galoisschen Gleichungstheorie.}
\Head{\SecKey{3.4-s1}\HeadMark{3.4-h1011}{§ 1. Zahlkörper und zugehörige Funktionen}§ 1. Zahlkörper und zugehörige Funktionen.}
Für die Begründung der Galoisschen Gleichungstheorie bedarf man neben dem Gruppenbegriffe noch des von \Sp{Dedekind}\Fn{Vgl. die 1871 erschienene 2. Auflage des \Go{or-f-FR1-266}{S. 266} genannten Werkes, S. 424.} eingeführten \emph{Körperbegriffs.} Ein System konstanter Zahlen wird ein „\emph{Zahlenkörper}“ oder „\emph{Zahlkörper}“ oder kurz „\emph{Körper}“ \(\mathfrak{K}\) genannt, wenn mit irgend zwei Zahlen \(a\), \(b\) des Systems auch \((a+b)\), \((a-b)\), \(a\cdot b\) und, falls \(b\neq 0\) gilt, auch \(a:b\) im System enthalten ist. Irgend eine rationale Rechnung, auf Zahlen von \(\mathfrak{K}\) angewandt, ergibt stets wieder eine Zahl von \(\mathfrak{K}\), wenn man nur allemal die Division durch \(0\) vermeidet\Fn{Der Körperbegriff kann in ähnlicher Weise allgemeiner gefaßt werden, wie dies oben (\Go{or-f-FR1-267}{S. 267} ff.) beim Begriff der Gruppe geschah. An Stelle der Zahlen, die einen Körper zusammensetzen, treten dann irgendwie erklärte „Elemente“ in endlicher oder unendlicher Anzahl. Für diese Elemente werden \emph{zwei} Kompositionsvorschriften zugrunde gelegt, die „Addition“ und „Multiplikation“ genannt werden. (Bei der Erklärung des Gruppenbegriffs wurde nur eine Kompositionsvorschrift, die „Multiplikation“ der Elemente, zugrunde gelegt.) Über die nähere Eigenart dieser Kompositionsvorschriften wird nichts weiter vorausgesetzt, als daß für sie die Elementarregeln der Algebra (das kommutative Gesetz, das assoziative Gesetz usw. der Addition und Multiplikation) gültig sind. Im übrigen wird der Körperbegriff unter diesen allgemeinen Voraussetzungen entsprechend erklärt wie im Texte. Diesen allgemeinen Körperbegriff hat zunächst \Sp{Weber} in der Abhandlung „Die allgemeinen Grundlagen der Galoisschen Gleichungstheorie“, Math. Ann., Bd. 43 (1893) aufgestellt. Dann aber ist auf ihn E. \Sp{Steinitz} in den Jahren 1908 bis 1910 ausführlich eingegangen in der Arbeit „Algebraische Theorie der Körper“, Journ. f. Math., Bd. 137 (1910) und hat gezeigt, daß es sich hier um eine fruchtbare Erweiterung des ursprünglichen Zahlkörperbegriffs handelt. Er fand eine grundlegende Einteilung aller Körper in solche „der Charakteristik \(0\)“ und solche, deren „Charakteristik eine Primzahl \(p\)“ ist. Die Zahlenkörper, sowie die späterhin im Texte zu betrachtenden „Funktionenkörper“ gehören zu denen der Charakteristik \(0\). Auf diese Körper beziehen sich die im Texte zu entwickelnden Grundsätze der Galoisschen Theorie. Dagegen hat sich gezeigt, daß sich die Sätze dieser Theorie wenigstens nicht auf alle Körper einer Charakteristik \(p\) ohne jede Einschränkung übertragen lassen.}.

Der zunächst zulässige Fall, daß \(\mathfrak{K}\) nur aus der Zahl \(0\) besteht, sei ausgeschlossen. \(\mathfrak{K}\) enthält also sicher mindestens eine von \(0\) verschiedene Zahl \(a\), dann aber auch die Zahl \(a:a=1\) und damit sogleich alle reellen rationalen Zahlen. \emph{Die reellen rationalen Zahlen bilden in ihrer Gesamtheit selbst einen Körper, der in jedem Zahlkörper \(\mathfrak{K}\) enthalten ist.} Allgemein wollen wir einen Körper \(\mathfrak{K}'\), dessen sämtliche Zahlen in einem Körper \(\mathfrak{K}\) enthalten sind, als einen „\emph{Teiler}“ des Körpers \(\mathfrak{K}\) bezeichnen, und zwar als einen \emph{echten Teiler}, wenn \(\mathfrak{K}\) durch \(\mathfrak{K}'\) noch nicht erschöpft wird. Der Körper der rationalen Zahlen, der auch kurz der „\emph{rationale Körper}“ heiße, \NFolio{FR1}{355}ist also ein Teiler jedes Körpers \(\mathfrak{K}\). Ein weiteres Beispiel eines Zahlkörpers liefert das System aller Zahlen \((a+ib)\) mit rationalen \(a\), \(b\). Die gesamten reellen und komplexen Zahlen bilden auch einen Körper, in dem jeder Körper \(\mathfrak{K}\) als Teiler enthalten ist.

Aus irgend einem Systeme endlich vieler oder unendlich vieler Zahlen, das noch keinen Körper darstellt, kann man stets einen eindeutig bestimmten Körper bilden, indem man dem System alle diejenigen Zahlen hinzufügt, die aus seinen Zahlen durch rationale Rechnungen gewinnbar sind. Die Division durch \(0\) ist dabei natürlich wieder ausgeschlossen, ebenso der Fall, daß das System aus der Zahl \(0\) allein besteht. Man könnte den fraglichen Körper als den „\emph{Rationalitätsbereich}“ des gegebenen Systems bezeichnen\Fn{\Sp{Kronecker} benutzt allgemein die Bezeichnung „\emph{Rationalitätsbereich}“ statt „Körper“.}.

Es sei jetzt irgend ein bestimmter Zahlkörper \(\mathfrak{K}\) vorgelegt. Eine rationale ganze Funktion einer Variablen \(z\):
\[\EqKey{or-eq-1015-1}f(z)=a_0z^{n}+a_1z^{n-1}+a_2z^{n-2}+\cdots+a_n\tag{1}\]
heiße eine „\emph{Funktion im Körper \(\mathfrak{K}\)}“ oder kurz eine „\emph{Funktion in \(\mathfrak{K}\)}“, falls die Koeffizienten \(a_0\), \(a_1\), \(\cdots\), \(a_n\) dem Körper \(\mathfrak{K}\) angehören. Damit der Grad \(n\) in \Go{or-eq-1015-1}{(1)} wirklich vorliegt, gelte der Koeffizient \(a_0\) des höchsten Gliedes stets als von \(0\) verschieden. Jede von \(0\) verschiedene Zahl aus \(\mathfrak{K}\) haben wir dann als eine „\emph{Funktion nullten Grades in \(\mathfrak{K}\)}“ anzusehen. Die Zahl \(0\) steht als „\emph{identisch verschwindende Funktion in \(\mathfrak{K}\)}“ für sich.

Die Summe und die Differenz zweier Funktionen in \(\mathfrak{K}\) stellen wieder Funktionen in \(\mathfrak{K}\) dar. Ebenso ist das Produkt zweier Funktionen in \(\mathfrak{K}\) wieder eine Funktion in \(\mathfrak{K}\), deren Grad gleich der Summe der Grade der Faktoren ist. Läßt sich andererseits \(f(z)\) als Produkt \(f(z)=\chi_1(z)\cdot\chi_2(z)\) zweier Funktionen in \(\mathfrak{K}\) darstellen, so heißt jede der Funktionen \(\chi_1(z)\), \(\chi_2(z)\) ein „\emph{Teiler}“ der Funktion \(f(z)\). Es ist einleuchtend, daß \(f(z)\) jede Funktion nullten Grades in \(\mathfrak{K}\) zum Teiler hat, und daß auch jedes Produkt von \(f(z)\) und einer Funktion nullten Grades in \(\mathfrak{K}\) Teiler von \(f(z)\) ist.

\Head{\SecKey{3.4-s2}\HeadMark{3.4-h1017}{§ 2. Reduzibele und irreduzibele Funktionen in K}§ 2. Reduzibele und irreduzibele Funktionen in \(\mathfrak{K}\).}
Die nächsten Überlegungen schließen sich an die Entwicklungen von \Go{or-f-FR1-11}{S. 11} ff. über den größten gemeinsamen Teiler zweier Funktionen an. Es handele sich um die beiden Funktionen \(f(z)\) und \(\varphi(z)\) in \(\mathfrak{K}\), deren Grade \(n\) bzw. \(m\) als von \(0\) verschieden vorausgesetzt werden\Fn{Ist der Grad \(m\) von \(\varphi(z)\) gleich \(0\), d. h. ist \(\varphi(z)\) eine von \(0\) verschiedene Konstante, so gestalten sich die Sätze über den größten gemeinsamen Teiler von \(f(z)\) und \(\varphi(z)\) sehr einfach.}. Den größten gemeinschaftlichen Teiler von \(f(z)\) und \(\varphi(z)\) bezeichnen wir nach \Go{or-eq-49-2}{(2)}, \Go{or-f-FR1-11}{S. 11}, durch:
\[\chi(z)=z^{\nu}+c_1z^{\nu-1}+c_2z^{\nu-2}+\cdots+c_\nu.\tag{1}\]
Der Grad \(\nu\) ist jedenfalls \(\leqq n\) und \(\leqq m\). Man spricht nur dann von einem gemeinsamen Teiler, wenn \(\nu>0\) ist; ist hingegen \(\chi(z)=1\), so heißen die beiden Funktionen \(f(z)\) und \(\varphi(z)\) teilerfremd.

\NFolio{FR1}{356}Nach den Rechnungen von \Go{or-f-FR1-14}{S. 14} ist auch \(\chi(z)\) eine Funktion in \(\mathfrak{K}\), da sich die Koeffizienten \(c\) von \(\chi(z)\) rational in denen von \(f(z)\) und \(\varphi(z)\) berechnen. Nach \Go{or-f-FR1-12}{S. 12} gibt es zwei ganze Funktionen \(F(z)\) und \(\Phi(z)\), die die Gleichung:
\[\EqKey{or-eq-1019-2}F(z)f(z)+\Phi(z)\varphi(z)=\chi(z)\tag{2}\]
und also im Falle teilerfremder \(f(z)\), \(\varphi(z)\) die Gleichung:
\[\EqKey{or-eq-1019-3}F(z)f(z)+\Phi(z)\varphi(z)=1\tag{3}\]
identisch befriedigen. Im Falle der Gleichung \Go{or-eq-1019-3}{(3)} sind die beiden Funktionen \(F(z)\) und \(\Phi(z)\) eindeutig bestimmt, wenn wir noch fordern, daß ihre Grade \(<m\) bzw. \(<n\) sein sollen (vgl. \Go{or-f-FR1-12}{S. 12} ff.). Auch \(F(z)\) und \(\Phi(z)\) sind in diesem Falle Funktionen in \(\mathfrak{K}\) (vgl. \Go{or-f-FR1-14}{S. 14} ff.).

Es seien jetzt insbesondere \(f(z)\) und \(\varphi(z)\) teilerfremde Funktionen in \(\mathfrak{K}\). Jede Funktion \(G(z)\) in \(\mathfrak{K}\) läßt sich mittels zweier weiteren Funktionen \(F(x)\) und \(\Phi(x)\)\Sic{113} in der Gestalt:
\[\EqKey{or-eq-1020-4}G(z)=F(z)f(z)+\Phi(z)\varphi(z)\tag{4}\]
darstellen. Diese Darstellung ist eindeutig bestimmt, wenn wir noch fordern, daß der Grad von \(\Phi(z)\) kleiner als der Grad \(n\) von \(f(z)\) sein soll (vgl. \Go{or-f-FR1-13}{S. 13}). In diesem Falle sind mit \(G(z)\) auch \(F(z)\) und \(\Phi(z)\) Funktionen in \(\mathfrak{K}\) (vgl. \Go{or-f-FR1-13}{S. 13} ff.). Aus \Go{or-eq-1019-3}{(3)} läßt sich leicht der folgende Satz ablesen: \emph{Sind \(f(z)\), \(\varphi(z)\) und \(g(z)\) Funktionen in \(\mathfrak{K}\), von denen die beiden ersten teilerfremd sind, und hat \(g(z)\cdot\varphi(z)\) den Teiler \(f(z)\), so hat auch die Funktion \(g(z)\) den Teiler \(f(z)\).} Aus \Go{or-eq-1019-3}{(3)} folgt nämlich:
\[g(z)=f(z)\cdot\left(g(z)\cdot F(z)\right)+\left(g(z)\cdot\varphi(z)\right)\cdot\Phi(z).\]
Da rechts beide Glieder den Teiler \(f(z)\) haben, so ist \(f(z)\) auch Teiler von \(g(z)\).

Ein Begriff von grundlegender Bedeutung ist nun der der „\emph{Irreduzibilität}“. Die Funktion \(f(z)\) heißt „\emph{in \(\mathfrak{K}\) reduzibel}“, falls sie eine Funktion \(\chi(z)\) in \(\mathfrak{K}\) mit einem Grade, der \(>0\) und \(<n\) ist, zum Teiler hat; gibt es keinen solchen Teiler, so heißt \(f(z)\) „\emph{in \(\mathfrak{K}\) irreduzibel}“. Der Zusatz „\emph{in \(\mathfrak{K}\)}“ darf, wenn er sich von selbst versteht, auch fortbleiben. \emph{Eine reduzibele Funktion \(f(z)\) ist in das Produkt \(f(z)=\chi(z)\cdot\chi_1(z)\) zweier Funktionen in \(\mathfrak{K}\) spaltbar, deren Grade zwischen \(0\) und \(n\) liegen.} Sie hat nämlich einen Teiler \(\chi(z)\), und man findet durch Division von \(f(z)\) mit \(\chi(z)\) eine zweite Funktion \(\chi_1(z)\) in \(\mathfrak{K}\), deren Produkt mit \(\chi(z)\) die Funktion \(f(z)\) liefert. Die Summe der Grade von \(\chi(z)\) und \(\chi_1(z)\) ist natürlich gleich \(n\).

Ist \(\mathfrak{K}\) der Körper aller Zahlen, so ist jede Funktion \(f(z)\) eines Grades \(n>1\) reduzibel; denn sie ist nach dem Hauptsatze der Algebra in \(n\) Faktoren ersten Grades zerlegbar, die im vorliegenden Falle lauter „Funktionen in \(\mathfrak{K}\)“ sind. Ist \(\mathfrak{K}\) der Körper aller reellen Zahlen, so ist sicher jede Funktion \(f(z)\) in \(\mathfrak{K}\) eines Grades \(n>2\) reduzibel; sie ist nämlich in \(\mathfrak{K}\) in Faktoren ersten oder zweiten Grades spaltbar.

Es besteht der Satz: \emph{Ist von den beiden Funktionen \(f(z)\) und \(\varphi(z)\) in \(\mathfrak{K}\) die erste irreduzibel, so sind \(f(z)\) und \(\varphi(z)\) entweder teilerfremd oder} \NFolio{FR1}{357}\emph{\(\varphi(z)\) hat den Teiler \(f(z)\).} Sind sie nämlich nicht teilerfremd, so haben sie einen größten gemeinsamen Teiler \(\chi(z)\) eines Grades \(\nu\), der dem Intervall \(0<\nu\leqq n\) angehört. Da \(f(z)\) irreduzibel ist, so ist nur \(\nu=n\) zulässig. Es ist also \(f(z)=c\chi(z)\), wo \(c\) eine Zahl aus \(\mathfrak{K}\) ist. Mit \(\chi(z)\) ist auch \(c\chi(z)\), also \(f(z)\), ein Teiler von \(\varphi(z)\). Als Folgerung ergibt sich: \emph{Zwei irreduzibele Funktionen \(f(z)\) und \(\varphi(z)\) sind entweder teilerfremd, oder die eine ist bis auf einen Faktor, der eine Zahl aus \(\mathfrak{K}\) ist, mit der anderen identisch.} Sind sie nämlich nicht teilerfremd, so ist jede Funktion ein Teiler der anderen. \emph{Eine irreduzibele Funktion \(f(z)\) ist stets teilerfremd zu ihrer Ableitung \(f'(z)\).} Es kann nämlich \(f'(z)\) als Funktion \((n-1)^{\text{ten}}\) Grades in \(\mathfrak{K}\) nicht durch \(f(z)\) teilbar sein.

Endlich besteht der Satz: \emph{Eine reduzibele Funktion \(f(z)\) ist nur auf eine Art als Produkt irreduzibeler Funktionen darstellbar, abgesehen davon, daß die einzelne der irreduzibelen Funktionen noch um eine Zahl aus \(\mathfrak{K}\) als Faktor abgeändert werden mag.} Gestattet nämlich \(f(z)\) die beiden Zerlegungen:
\[\chi_1(z)\cdot\chi_2(z)\cdots\chi_\lambda(z)\text{ und }\psi_1(z)\cdot\psi_2(z)\cdots\psi_\mu(z)\]
in irreduzibele Faktoren, so ist \(\psi_1(z)\) Teiler des Produktes von \(\chi_1(z)\) und \(\chi_2(z)\cdots\chi_\lambda(z)\). Da \(\psi_1(z)\) und \(\chi_1(z)\) irreduzibel sind, so sind diese Funktionen entweder bis auf einen Faktor aus \(\mathfrak{K}\) identisch, oder sie sind teilerfremd. Im letzteren Falle ist \(\psi_1(z)\) Teiler von \(\chi_2(z)\chi_3(z)\cdots\chi_\lambda(z)\). Indem man dann die gleiche Schlußweise für \(\psi_1(z)\) und das Produkt von \(\chi_2(z)\) und \(\chi_3(z)\cdots\chi_\lambda(z)\) wiederholt und nötigenfalls in derselben Weise fortfährt, ergibt sich, daß \(\psi_1(x\Sic{114})\) notwendig unter den Funktionen \(\chi_1(z)\), \(\chi_2(z)\), \(\cdots\), \(\chi_\lambda(z)\), vielleicht von einem Faktor aus \(\mathfrak{K}\) abgesehen, auftreten muß. Die Fortsetzung des Beweises ist einleuchtend; man setzt die um die Faktoren \(\psi_1(z)\) gekürzten beiden Produkte einander gleich und verfährt hierauf mit \(\psi_2(z)\) ebenso wie mit \(\psi_1(z)\) usw.

\Head{\SecKey{3.4-s3}\HeadMark{3.4-h1025}{§ 3. Algebraische Zahlen in bezug auf einen Zahlkörper}§ 3. Algebraische Zahlen in bezug auf einen Zahlkörper.}
Indem man eine Funktion \(f(z)\) in \(\mathfrak{K}\) gleich \(0\) setzt, entsteht eine „\emph{Gleichung im Körper \(\mathfrak{K}\)}“ oder kurz eine „\emph{Gleichung in \(\mathfrak{K}\)}“, die „\emph{in \(\mathfrak{K}\) reduzibel}“ oder „\emph{irreduzibel}“ heißt, je nachdem die Funktion \(f(z)\) in \(\mathfrak{K}\) reduzibel oder irreduzibel ist. Auch hier läßt man, wenn über den Körper \(\mathfrak{K}\) kein Zweifel ist, den Zusatz „in \(\mathfrak{K}\)“ gewöhnlich fort. Zwei Gleichungen \(f(z)=0\) und \(\varphi(z)=0\) in \(\mathfrak{K}\) haben keine gemeinsame Wurzel, wenn die Funktionen \(f(z)\) und \(\varphi(z)\) teilerfremd sind. In diesem Falle besteht nämlich eine Gleichung \Go{or-eq-1019-3}{(3)}, \Go{or-f-FR1-356}{S. 356}, identisch, so daß für\Sic{115} eine Wurzel \(z=\alpha\) von \(f(z)=0\) nicht auch noch die Gleichung \(\varphi(z)=0\) befriedigen kann. Haben \(f(z)\) und \(\varphi(z)\) indessen einen größten gemeinsamen Teiler \(\chi(z)\) eines Grades \(\nu>0\), so ist zufolge \Go{or-eq-1019-2}{(2)}, \Go{or-f-FR1-356}{S. 356}, jede gemeinsame Wurzel von \(f(z)=0\) und \(\varphi(z)=0\) zugleich eine Wurzel der Gleichung \(\chi(z)=0\), wie auch umgekehrt jede Lösung von \(\chi(z)=0\) die beiden Gleichungen \(f(z)=0\) und \(\varphi(z)=0\) zugleich befriedigt.

\NFolio{FR1}{358}Aus den Sätzen des vorigen Paragraphen ergeben sich unmittelbar einige weitere Folgerungen: \emph{Eine irreduzibele Gleichung \(f(z)=0\) kann keine mehrfache Lösung besitzen.} Eine solche mehrfache Wurzel würde nämlich auch die Gleichung \(f'(z)=0\) befriedigen; aber eine irreduzibele Funktion \(f(z)\) ist zu ihrer Ableitung \(f'(z)\) teilerfremd. \emph{Ist von den beiden Gleichungen \(f(z)=0\) und \(\varphi(z)=0\) in \(\mathfrak{K}\) die erste irreduzibel, so wird die zweite entweder durch keine oder durch alle Wurzeln der ersten befriedigt.} Die beiden Funktionen \(f(z)\) und \(\varphi(z)\) sind nämlich entweder teilerfremd oder \(\varphi(z)\) hat den Teiler \(f(z)\). \emph{Zwei in \(\mathfrak{K}\) irreduzibele Gleichungen haben entweder keine Wurzel gemeinsam oder die linke Seite der einen weicht von derjenigen der anderen nur um einen konstanten Faktor (eine Zahl aus \(\mathfrak{K}\)) ab.}

Grundlegend ist nun die folgende Erklärung: \emph{Eine Zahl \(\theta\) heißt „algebraisch in bezug auf einen Körper \(\mathfrak{K}\)“, wenn sie die Wurzel einer „Gleichung in \(\mathfrak{K}\)“ ist.} Ist diese Gleichung reduzibel, so hat ihre linke Seite mindestens einen irreduzibelen Faktor, der für \(\theta\) verschwindet. Dieser Faktor sei vom \(n^{\text{ten}}\) Grade und liefere für \(\theta\) die in \(\mathfrak{K}\) irreduzibele Gleichung:
\[\EqKey{or-eq-1028-1}f(z)=z^n+a_1z^{n-1}+a_2z^{n-2}+\cdots+a_n=0\tag{1}\]
mit dem höchsten Koeffizienten \(1\). Aus dem letzten Satze ergibt sich, \emph{daß jede in bezug auf \(\mathfrak{K}\) algebraische Zahl \(\theta\) einer eindeutig bestimmten in \(\mathfrak{K}\) irreduzibelen Gleichung der Gestalt \Go{or-eq-1028-1}{(1)} genügt.} Ist der Grad \(n=1\), so ist \(\theta\) in \(\mathfrak{K}\) enthalten. Für \(n>1\) hat die Gleichung \Go{or-eq-1028-1}{(1)} \(n\) verschiedene Wurzeln \(\theta\), \(\theta'\), \(\theta''\), \(\cdots\), \(\theta^{(n-1)}\), die als \(n\) „\emph{konjugierte}“ in bezug auf \(\mathfrak{K}\) algebraische Zahlen bezeichnet werden, und von denen keine in \(\mathfrak{K}\) enthalten ist. Es hätte nämlich sonst \(f(z)\) eine lineare Funktion in \(\mathfrak{K}\) als Teiler.

Unter der „\emph{Adjunktion}“ von \(\theta\) zum Körper \(\mathfrak{K}\) versteht man den Zusatz der Zahl \(\theta\) und aller durch rationale Rechnungen aus \(\theta\) und Zahlen von \(\mathfrak{K}\) berechenbarer Zahlen zum Körper \(\mathfrak{K}\)\Fn{Natürlich bleibt die Division durch \(0\) wieder ausgeschlossen.}. Die Adjunktion führt wieder zu einem Körper, der durch \((\mathfrak{K},\theta)\) bezeichnet werden mag. Der Körper \(\mathfrak{K}\) ist offenbar in \((\mathfrak{K},\theta)\) enthalten und ist also ein „\emph{Teiler}“ des Körpers \((\mathfrak{K},\theta)\). Ist \(\theta\) in \(\mathfrak{K}\) enthalten, d. h. ist \(n=1\), so ist \((\mathfrak{K},\theta)\) mit dem Körper \(\mathfrak{K}\) identisch, d. h. \((\mathfrak{K},\theta)\) besteht aus allen Zahlen von \(\mathfrak{K}\) und nur aus diesen. Ist \(n>1\) und also \(\theta\) nicht in \(\mathfrak{K}\) enthalten, so bewirkt die Adjunktion eine Erweiterung des Körpers \(\mathfrak{K}\); in diesem Falle ist \(\mathfrak{K}\) ein „\emph{echter Teiler}“ von \((\mathfrak{K},\theta)\).

Jede Zahl \(\zeta\) des Körpers \((\mathfrak{K},\theta)\) ist in der Gestalt:
\[\zeta=\frac{\psi(\theta)}{\varphi(\theta)}\tag{2}\]
darstellbar, wo \(\varphi(z)\) und \(\psi(z)\) Funktionen in \(\mathfrak{K}\) sind und \(\varphi(\theta)\neq 0\) ist. Die beiden Funktionen \(f(z)\) und \(\varphi(z)\) sind also teilerfremd. Hieraus aber ergibt sich nach dem an \Go{or-eq-1020-4}{(4)}, \Go{or-f-FR1-356}{S. 356}, angeschlossenen Satze, daß \(\psi(z)\) in der Gestalt:
\[\EqKey{or-eq-1030-3}\psi(z)=h(z)f(z)+g(z)\varphi(z)\tag{3}\] \NFolio{FR1}{359}mittels zweier Funktionen \(g(z)\), \(h(z)\) in \(\mathfrak{K}\) darstellbar ist, deren erste den Grad \(n\) von \(f(z)\) nicht erreicht. Wir schreiben demnach:
\[g(z)=c_0+c_1z+c_2z^2+\cdots+c_{n-1}z^{n-1},\tag{4}\]
wo die \(c\) Zahlen aus \(\mathfrak{K}\) sind. Setzt man jetzt \(z=\theta\) in \Go{or-eq-1030-3}{(3)} ein, so folgt:
\[\psi(\theta)=g(\theta)\cdot\varphi(\theta),\]
da \(f(\theta)=0\) ist. Man gelangt zu dem Satze: \emph{Jede Zahl \(\theta\Sic{116}\) des Körpers \((\mathfrak{K},\theta)\) ist in der Gestalt:}
\[\EqKey{or-eq-1030-5}\zeta=c_0+c_1\theta+c_2\theta^2+\cdots+c_{n-1}\theta^{n-1}\tag{5}\]
\emph{mit Zahlen \(c\) aus \(\mathfrak{K}\) darstellbar, wie auch umgekehrt jeder Ausdruck \Go{or-eq-1030-5}{(5)} eine Zahl aus \((\mathfrak{K},\theta)\) ist; dabei ist die Darstellung \Go{or-eq-1030-5}{(5)} für die einzelne Zahl \(\zeta\) aus \((\mathfrak{K},\theta)\) eindeutig bestimmt.} Würde nämlich neben \Go{or-eq-1030-5}{(5)} für die gleiche Zahl \(\zeta\) auch noch die Darstellung:
\[\zeta=c_0'+c_1'\theta+c_2'\theta^2+\cdots+c_{n-1}'\theta^{n-1}\]
gelten, so fände man durch Subtraktion dieser Gleichung von \Go{or-eq-1030-5}{(5)}, daß \(\theta\) eine Wurzel der höchstens auf den Grad \((n-1)\) steigenden Gleichung in \(\mathfrak{K}\):
\[(c_{n-1}-c_{n-1}')z^{n-1}+(c_{n-2}-c_{n-2}')z^{n-2}+\cdots+(c_1-c_1')z+(c_0-c_0')=0\]
sein müßte. Sie müßte also durch alle \(n\) verschiedenen Wurzeln der irreduzibelen Gleichung \(f(z)=0\) befriedigt werden, was jedoch nicht möglich ist, wenn nicht \(c_0'=c_0\), \(c_1'=c_1\), \(\cdots\), \(c_{n-1}'=c_{n-1}\) zutrifft.

Es sei jetzt die Zahl \(\theta_1\) algebraisch in bezug auf den Körper \((\mathfrak{K},\theta)\) und genüge der Gleichung:
\[h(z,\theta)=z^l+d_1(\theta)z^{l-1}+d_2(\theta)z^{l-2}+\cdots+d_l(\theta)=0,\]
deren Koeffizienten \(d(\theta)\) als Zahlen des Körpers \((\mathfrak{K},\theta)\) die Gestalt \Go{or-eq-1030-5}{(5)} haben. Man bilde das Produkt:
\[H(z)=h(z,\theta)\cdot h(z,\theta')\cdot h(z,\theta'')\cdots h(z,\theta^{(n-1)}),\tag{6}\]
dessen Faktoren man gewinnt, indem man in \(h(z,\theta)\) der Reihe nach die \(n\) mit \(\theta\) konjugierten Zahlen, d. h. die \(n\) Wurzeln der irreduzibelen Gleichung \Go{or-eq-1028-1}{(1)} einsetzt. \(H(z)\) ist dann in Abhängigkeit von den \(\theta\), \(\theta'\), \(\cdots\), \(\theta^{(n-1)}\) eine ganze symmetrische Funktion, deren „Koeffizienten“ Funktionen in \(\mathfrak{K}\) sind. Nach dem Hauptsatze der Theorie der symmetrischen Funktionen (vgl. \Go{or-f-FR1-107}{S. 107}) läßt sich \(H(z)\) umrechnen auf eine rationale ganze Funktion der Koeffizienten \(a_1\), \(a_2\), \(\cdots\), \(a_n\) von \Go{or-eq-1028-1}{(1)}, wobei die Koeffizienten dieser Funktion der \(a\) ganzzahlige lineare homogene Verbindungen der eben genannten „Funktionen in \(\mathfrak{K}\)“ sind. Also ist \(H(z)=0\) eine „Gleichung in \(\mathfrak{K}\)“, und da \(H(\theta_1)=0\) ist, so ist \(\theta_1\) algebraisch in bezug auf \(\mathfrak{K}\): \emph{Ist \(\theta\) algebraisch in bezug auf \(\mathfrak{K}\) und \(\theta_1\) algebraisch in bezug auf \((\mathfrak{K},\theta)\), so ist \(\theta_1\) auch algebraisch in bezug auf \(\mathfrak{K}\).}

\NFolio{FR1}{360}\Head{\SecKey{3.4-s4}\HeadMark{3.4-h1032}{§ 4. Gleichzeitige Adjunktion mehrerer algebraischer Zahlen}§ 4. Gleichzeitige Adjunktion mehrerer algebraischer Zahlen.}
Man verstehe unter \(\theta_1\) und \(\theta_2\) zwei verschiedene in bezug auf \(\mathfrak{K}\) algebraische Zahlen, die den irreduzibelen Gleichungen \(f_1(z)=0\), \(f_2(z)=0\) der Grade \(n_1\), \(n_2\) mit den höchsten Koeffizienten \(1\) genügen. Es sei nicht ausgeschlossen, daß diese beiden Gleichungen identisch sind, in welchem Falle \(\theta_1\) und \(\theta_2\) zwei konjugierte algebraische Zahlen in bezug auf \(\mathfrak{K}\) sind. Da die Koeffizienten von \(f_2(z)\) in \(\mathfrak{K}\) und also in \((\mathfrak{K},\theta_1)\) enthalten sind, so ist \(\theta_2\) auch in bezug auf \((\mathfrak{K},\theta_1)\) eine algebraische Zahl. Sollte \(\theta_2\) bereits in \((\mathfrak{K},\theta_1)\) enthalten sein, so liefert die Adjunktion von \(\theta_2\) zu \((\mathfrak{K},\theta_1)\) keine Erweiterung dieses Körpers. In diesem Falle ist der durch Adjunktion von \(\theta_2\) zu \((\mathfrak{K},\theta_1)\) entstehende, durch \((\mathfrak{K},\theta_1,\theta_2)\) zu bezeichnende Körper bereits durch seinen Teiler \((\mathfrak{K},\theta_1)\) erschöpft. Ist \(\theta_2\) nicht in \((\mathfrak{K},\theta_1)\) enthalten, so ist \((\mathfrak{K},\theta_1)\) ein echter Teiler von \((\mathfrak{K},\theta_1,\theta_2)\). In jedem Falle lassen sich die Zahlen des Körpers \((\mathfrak{K},\theta_1,\theta_2)\) in der Gestalt:
\[\EqKey{or-eq-1033-1}C_0+C_1\theta_2+C_2\theta_2^2+\cdots+C_{n_2-1}\theta_2^{n_2-1}\tag{1}\]
durch \(\theta_2\) mit Koeffizienten \(C\) des Körpers \((\mathfrak{K},\theta_1)\) darstellen\Fn{Die Darstellung \Go{or-eq-1033-1}{(1)} ist für die einzelne Zahl des Körpers \((\mathfrak{K},\theta_1,\theta_2)\) nur dann eindeutig bestimmt, wenn \(f_2(z)\) auch im Körper \((\mathfrak{K},\theta_1)\) irreduzibel ist. Ist dies nicht der Fall, so befriedigt \(\theta_2\) eine in \((\mathfrak{K},\theta_1)\) irreduzibele Gleichung eines Grades \(n_2'<n_2\). Für die einzelne Zahl von \((\mathfrak{K},\theta_1,\theta_2)\) existiert dann eine eindeutig bestimmte Darstellung \Go{or-eq-1033-1}{(1)} vom Grade \((n_2'-1)\). Der Umstand, daß die Darstellung \Go{or-eq-1033-1}{(1)} der einzelnen Zahl von \((\mathfrak{K},\theta_1,\theta_2)\) vorkommendenfalls nicht eindeutig ist, berührt die weitere Überlegung nicht.}. Trägt man für die \(C\) ihre Darstellungen \Go{or-eq-1030-5}{(5)}, \Go{or-f-FR1-359}{S. 359}, als Zahlen des Körpers \((\mathfrak{K},\theta_1)\) ein, so nimmt die Darstellung \Go{or-eq-1033-1}{(1)} der Zahlen von \((\mathfrak{K},\theta_1,\theta_2)\) die Gestalt an:
\[\EqKey{or-eq-1033-2}\sum_{\lambda,\mu}c_{\lambda\mu}\theta_1^\lambda\theta_2^\mu,\quad\lambda=0,1,\cdots,n_1-1,\quad\mu=0,1,\cdots,n_2-1,\tag{2}\]
wo die \(c_{\lambda\mu}\) Zahlen aus \(\mathfrak{K}\) sind. Umgekehrt ist jeder Ausdruck \Go{or-eq-1033-2}{(2)} eine Zahl aus \((\mathfrak{K},\theta_1,\theta_2)\). Man gelangt offenbar zu dem gleichen Körper \((\mathfrak{K},\theta_1,\theta_2)\), wenn man zu \(\mathfrak{K}\) zunächst \(\theta_2\) und sodann zu \((\mathfrak{K},\theta_2)\) die Zahl \(\theta_1\) adjungiert. Man kann auch \((\mathfrak{K},\theta_1,\theta_2)\) durch gleichzeitige Adjunktion von \(\theta_1\) und \(\theta_2\) zu \(\mathfrak{K}\) entstanden denken; denn eine rationale Funktion von \(\theta_1\) und \(\theta_2\) mit Koeffizienten aus \(\mathfrak{K}\) kann sowohl als eine rationale Funktion von \(\theta_2\) mit Koeffizienten aus \((\mathfrak{K},\theta_1)\) wie auch als eine rationale Funktion von \(\theta_1\) mit Koeffizienten des Körpers \((\mathfrak{K},\theta_2)\) geschrieben werden.

Diese Betrachtung ist zunächst zu verallgemeinern. Es seien \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_m\) irgendwelche \(m\) verschiedene in bezug auf \(\mathfrak{K}\) algebraische Zahlen, die den \(m\) irreduzibelen Gleichungen \(f_1(z)=0\), \(f_2(z)=0\), \(\cdots\), \(f_m(z)=0\) mit den höchsten Koeffizienten \(1\) genügen. Die Gleichungen brauchen keineswegs alle verschieden zu sein, können vielmehr teilweise oder sogar alle übereinstimmen; im letzteren Falle ist natürlich \(m\) nicht größer als der Grad der Gleichung. Sind \(n_1\), \(n_2\), \(\cdots\), \(n_m\) die Grade der Gleichungen, so entsteht \NFolio{FR1}{361}durch Adjunktion der Zahlen \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_m\) zu \(\mathfrak{K}\) ein durch \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_m)\) zu bezeichnender Zahlkörper, dessen Zahlen \(\Theta\) in der Gestalt:
\[\EqKey{or-eq-1034-3}\Theta=\sum_{\lambda,\mu,\cdots}c_{\lambda\mu\nu\ldots}\theta_1^\lambda\theta_2^\mu\theta_3^\nu\cdots,\quad\lambda=0,1,\cdots,n_1-1,\quad\mu=0,1,\cdots,n_2-1,\cdots\tag{3}\]
mit Koeffizienten \(c\) aus \(\mathfrak{K}\) darstellbar sind. Andererseits ist jeder solche Ausdruck \Go{or-eq-1034-3}{(3)} eine Zahl aus \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_m)\). Der Beweis folgt einfach, indem man die oben den Körper \((\mathfrak{K},\theta_1,\theta_2)\) begründende Betrachtung durch Zusatz weiterer Zahlen \(\theta_3\), \(\cdots\) schrittweise fortsetzt.

Hier schließt sich nun ein für den Entwicklungsgang der Galoisschen Theorie grundlegender Satz an, der folgende Tatsache feststellt: \emph{Ein durch Adjunktion irgend einer Anzahl in bezug auf \(\mathfrak{K}\) algebraischer Zahlen \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_m\) zu \(\mathfrak{K}\) entstehender Körper \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_m)\) kann auch hergestellt werden durch Adjunktion einer einzigen in bezug auf \(\mathfrak{K}\) algebraischen Zahl \(\eta\), die in der Gestalt:}
\[\EqKey{or-eq-1035-4}\eta=\gamma_1\theta_1+\gamma_2\theta_2+\cdots+\gamma_m\theta_m\tag{4}\]
\emph{mittels ganzer Zahlen \(\gamma_1\), \(\gamma_2\), \(\cdots\), \(\gamma_m\) darstellbar ist.}

Um diesen Satz zu zeigen, verstehe man unter \(\eta\) zunächst die folgende lineare homogene Funktion von \(m\) unabhängigen Variablen \(z_1\), \(z_2\), \(\cdots\), \(z_m\):
\[\EqKey{or-eq-1036-5}\eta=z_1\theta_1+z_2\theta_2+z_3\theta_3+\cdots+z_m\theta_m.\tag{5}\]
Nun ist \(\theta_1\) eine unter \(n_1\) „verschiedenen“ konjugierten Zahlen \(\theta_1\), \(\theta_1'\), \(\cdots\), \(\theta_1^{(n_1-1)}\), ebenso \(\theta_2\) eine von \(n_2\) verschiedenen Zahlen \(\theta_2\), \(\theta_2'\), \(\cdots\), \(\theta_2^{(n_2-1)}\) usw. Ersetzt man in \Go{or-eq-1036-5}{(5)} den Koeffizienten \(\theta_1\) von \(z_1\) der Reihe nach durch alle \(n_1\) konjugierten Zahlen \(\theta_1\), \(\theta_1'\), \(\cdots\), \(\theta_1^{(n_1-1)}\) und sodann bei jedem dieser \(n_1\) Koeffizienten von \(z_1\) die Zahl \(\theta_2\) durch alle \(n_2\) konjugierten Zahlen \(\theta_2\), \(\theta_2'\), \(\cdots\), \(\theta_2^{(n_2-1)}\) und fährt ebenso fort, so entstehen \(N=n_1\cdot n_2\cdots n_m\) Funktionen \(\eta\), \(\eta'\), \(\eta''\), \(\cdots\), \(\eta^{(N-1)}\), von denen keine zwei identisch sind. Die \(\frac{1}{2}N(N-1)\) Differenzen:
\[\EqKey{or-eq-1036-6}\eta-\eta',\quad\eta-\eta'',\quad\cdots,\quad\eta-\eta^{(N-1)},\quad\eta'-\eta'',\quad\cdots,\quad\eta^{(N-2)}-\eta^{(N-1)}\tag{6}\]
liefern demnach lauter lineare Funktionen der \(m\) Variablen \(z_1\), \(z_2\), \(\cdots\), \(z_m\), von denen keine identisch verschwindet.

Nach dem Satze von \Go{or-f-FR1-96}{S. 96} kann man demnach den \(m\) Argumenten \(z\) solche ganzzahlige Werte \(\gamma_1\), \(\gamma_2\), \(\cdots\), \(\gamma_m\) beilegen, daß für sie keine der \(\frac{1}{2}N(N-1)\) Funktionen \Go{or-eq-1036-6}{(6)} verschwindet. Die diesen \(\gamma\) zugehörigen Werte der \(N\) Funktionen \(\eta\), \(\eta'\), \(\cdots\), \(\eta^{(N-1)}\) sind demnach durchgängig verschieden. Wir nennen diese Werte jetzt insbesondere \(\eta\), \(\eta'\), \(\cdots\), \(\eta^{(N-1)}\) und benutzen den ersten als die schon unter \Go{or-eq-1035-4}{(4)} in Ansatz gebrachte Zahl \(\eta\).

Man stelle nun mittels einer Variablen \(Z\) und der \(N\) eben genannten Zahlen \(\eta\), \(\eta'\), \(\cdots\), \(\eta^{(N-1)}\) die ganze Funktion \(N^{\text{ten}}\) Grades:
\[F(Z)=(Z-\eta)(Z-\eta')(Z-\eta'')\cdots(Z-\eta^{(N-1)})\]
her, die nach abfallenden Potenzen von \(Z\) geordnet die Gestalt habe:
\[F(Z)=Z^N+A_1Z^{N-1}+A_2Z^{N-2}+\cdots+A_N.\tag{7}\] \NFolio{FR1}{362}Die Koeffizienten \(A\) sind, vom Vorzeichen abgesehen, die symmetrischen Grundfunktionen der \(\eta\), \(\eta'\), \(\cdots\), \(\eta^{(N-1)}\). Trägt man für die \(\eta\), \(\eta'\), \(\cdots\) ihre ganzzahligen Ausdrücke in den \(\theta\) ein, so stellen sich die \(A\) als ganze ganzzahlige Funktionen der Wurzeln der \(m\) Gleichungen:
\[f_1(z)=0,\quad f_2(z)=0,\quad\cdots,\quad f_m(z)=0\]
dar, und zwar sind sie symmetrisch in den Wurzeln jeder dieser Gleichungen\Fn{Also z. B. in den \(\theta_1\), \(\theta_1'\), \(\cdots\), \(\theta_1^{(n_1-1)}\) „als Wurzeln von \(f_1(z)=0\)“, woran man festhalten wolle, wenn etwa die Gleichung \(f_1(z)=0\) sich nochmals unter den weiteren Gleichungen \(f_2(z)=0\), \(f_3(z)=0\), \(\cdots\) finden sollte.}. Man rechne nun die \(A\) zunächst als symmetrische Funktionen der \(n_1\) Wurzeln von \(f_1(z)=0\) in rationale ganze Funktionen der Koeffizienten dieser Gleichung um, wobei nach dem Satze von \Go{or-f-FR1-107}{S. 107} als „Koeffizienten“ ganze ganzzahlige Funktionen der Wurzeln von \(f_2(z)=0\), \(\cdots\), \(f_m(z)=0\) auftreten, die wieder in den Wurzeln jeder dieser Gleichungen symmetrisch sind. Durch Wiederholung des gleichen Verfahrens für die Wurzeln von \(f_2(z)=0\) usw. gelangt man schließlich für die \(A\) zu ganzen ganzzahligen Ausdrücken in den Koeffizienten aller Gleichungen \(f_1(z)=0\), \(f_2(z)=0\), \(\cdots\), \(f_m(z)=0\), so daß die \(A\) Zahlen aus \(\mathfrak{K}\) sind: \emph{Hiernach ist \(F(Z)=0\) eine Gleichung in \(\mathfrak{K}\) und \(\eta\) eine in bezug auf \(\mathfrak{K}\) algebraische Zahl; dabei gilt für die Ableitung \(F'(Z)\) die Ungleichung \(F'(\eta)\neq 0\), da die Gleichung \(F(Z)=0\) keine mehrfachen Wurzeln hat.}

Jede Zahl \(\Theta\) des Körpers \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_m)\) ist nun in der Gestalt \Go{or-eq-1034-3}{(3)} darstellbar. Indem wir in dieser Darstellung die \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_m\) durch alle \(N\) Kombinationen der Wurzeln von \(f_1(z)=0\), \(f_2(z)=0\), \(\cdots\), \(f_m(z)=0\) ersetzen, erhalten wir \(N\) Zahlen \(\Theta\), \(\Theta'\), \(\cdots\) \(\Theta^{(N-1)}\), die den \(N\) Zahlen \(\eta\), \(\eta'\), \(\cdots\), \(\eta^{(N-1)}\) eindeutig zugeordnet sind. Man bilde alsdann den Ausdruck
\[\EqKey{or-eq-1039-8}\frac{F(Z)}{Z-\eta}\Theta+\frac{F(Z)}{Z-\eta'}\Theta'+\cdots+\frac{F(Z)}{Z-\eta^{(N-1)}}\Theta^{(N-1)}=H(Z)\tag{8}\]
und findet durch Entwicklung der linken Seite nach fallenden Potenzen von \(Z\) für \(H(Z)\) die Darstellung:
\[H(Z)=B_1Z^{N-1}+B_2Z^{N-2}+\cdots+B_N\tag{9}\]
als ganze Funktion \((N-1)^{\text{ten}}\) Grades von \(Z\). Dabei sind die Koeffizienten \(B\) ganze symmetrische Funktionen der Wurzeln jeder der \(m\) Gleichungen \(f_1(z)=0\), \(f_2(z)=0\), \(\cdots\), \(f_m(z)=0\) mit Koeffizienten aus \(\mathfrak{K}\). Nach dem Satze von \Go{or-f-FR1-107}{S. 107} folgern wir hieraus wie soeben, daß \(H(Z)\) eine Funktion in \(\mathfrak{K}\) ist.

Setzt man \(Z=\eta\) in \Go{or-eq-1039-8}{(8)} ein, so folgt:
\[\EqKey{or-xq-362-10}\Theta=\frac{H(\eta)}{F'(\eta)},\tag{10}\]
wo für den Nenner, wie oben bemerkt, \(F'(\eta)\neq 0\) gilt. Jede Zahl \(\Theta\) des Körpers \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_m)\) ist also im Körper \((\mathfrak{K},\eta)\) enthalten. Andererseits ist \(\eta\) und damit überhaupt jede Zahl des Körpers \((\mathfrak{K},\eta)\) auch im \NFolio{FR1}{363}Körper \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_m)\) enthalten. Diese beiden Körper sind also, insofern sie das gleiche Zahlensystem darstellen, einander gleich, womit der aufgestellte Satz als richtig erkannt ist.

Übrigens kann man den Körper \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_m)\) auch in der Weise herstellen, daß \(\theta_2\) algebraisch in bezug auf \((\mathfrak{K},\theta_1)\) ist, \(\theta_3\) algebraisch in bezug auf \((\mathfrak{K},\theta_1,\theta_2)\), \(\theta_4\) algebraisch in bezug auf \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \theta_3)\) usw. Nach dem Schlußsatze von \Go{or-3.4-s3}{§ 3}, \Go{or-f-FR1-359}{S. 359}, ist nämlich zunächst \(\theta_2\) auch algebraisch in bezug auf \(\mathfrak{K}\); ebenso ist, da wir \((\mathfrak{K},\theta_1,\theta_2)\) als einen Körper \((\mathfrak{K},\eta_1)\) darstellen können, nach jenem Satze auch \(\theta_3\) algebraisch in bezug auf \(\mathfrak{K}\), und man schließt in derselben Art weiter, daß auch \(\theta_4\), \(\theta_5\), \(\cdots\) algebraisch in bezug auf \(\mathfrak{K}\) sind. \emph{Auch der in dieser Art durch nacheinanderfolgende Adjunktionen entstehende Körper \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_m)\) ist als ein Körper \((\mathfrak{K},\eta)\) mittels einer einzigen Adjunktion herstellbar.}

\Head{\SecKey{3.4-s5}\HeadMark{3.4-h1042}{§ 5. Primitive und imprimitive Zahlen eines Körpers (K,θ)}§ 5. Primitive und imprimitive Zahlen eines Körpers \((\mathfrak{K},\theta)\).}
Die in bezug auf \(\mathfrak{K}\) algebraische Zahl \(\theta\) genüge der in \(\mathfrak{K}\) irreduzibelen Gleichung \(n^{\text{ten}}\) Grades:
\[\EqKey{or-eq-1043-1}f(z)=z^n+a_1z^{n-1}+a_2z^{n-2}+\cdots+a_n=0.\tag{1}\]
Entsprechend heiße fortan \((\mathfrak{K},\theta)\) ein „\emph{algebraischer Körper \(n^{\text{ten}}\) Grades in bezug auf \(\mathfrak{K}\)}“. Ist \(n=1\), so gilt \((\mathfrak{K},\theta)=\mathfrak{K}\), d. h. beide Körper \((\mathfrak{K},\theta)\) und \(\mathfrak{K}\) stellen dasselbe Zahlensystem dar. Ist \(n>1\), so ist \(\theta\) nicht in \(\mathfrak{K}\) enthalten, und also umfaßt \((\mathfrak{K},\theta)\) den Körper \(\mathfrak{K}\), ohne durch ihn erschöpft zu werden. Ist allgemein \(\mathfrak{K}\) in \(\mathfrak{K}'\) enthalten, so wollten wir \(\mathfrak{K}\) einen „Teiler“ von \(\mathfrak{K}'\) nennen, und zwar einen echten Teiler, wenn \(\mathfrak{K}'\) durch \(\mathfrak{K}\) noch nicht erschöpft wird. Symbolisch mag dies Sachverhältnis durch \(\mathfrak{K}\leqq\mathfrak{K}'\) oder \(\mathfrak{K}'\geqq\mathfrak{K}\) ausgedrückt werden, wo die Ungleichheitszeichen gelten, wenn es sich um einen echten Teiler handelt. Für \(n>1\) gilt demnach \(\mathfrak{K}<(\mathfrak{K},\theta)\).

Die \(n\) durchweg verschiedenen Wurzeln von \Go{or-eq-1043-1}{(1)} mögen fortan durch \(\theta=\theta_1\), \(\theta_2\), \(\theta_3\), \(\cdots\), \(\theta_n\) bezeichnet werden. Nach \Go{or-f-FR1-358}{S. 358} heißen sie \(n\) „konjugierte“ in bezug auf \(\mathfrak{K}\) algebraische Zahlen. Entsprechend werden die Körper \((\mathfrak{K},\theta)=(\mathfrak{K},\theta_1)\), \((\mathfrak{K},\theta_2)\), \(\cdots\), \((\mathfrak{K},\theta_n)\) als \(n\) „\emph{konjugierte}“ \emph{in bezug auf \(\mathfrak{K}\) algebraische Körper} bezeichnet. Nach \Go{or-f-FR1-359}{S. 359} ist die einzelne Zahl \(\zeta\) aus \((\mathfrak{K},\theta)\) auf eine und nur eine Art in der Gestalt:
\[\zeta=c_0+c_1\theta+c_2\theta^2+\cdots+c_{n-1}\theta^{n-1}\tag{2}\]
mittels Zahlen \(c\) aus \(\mathfrak{K}\) darstellbar. Setzen wir mit denselben \(c\):
\[\zeta_i=c_0+c_1\theta_i+c_2\theta_i^2+\cdots+c_{n-1}\theta_i^{n-1},\quad i=1,2,\cdots,n,\tag{3}\]
so erscheinen die gesamten Zahlen der \(n\) konjugierten Körper \((\mathfrak{K},\theta_i)\) eindeutig einander zugeordnet. Ein solches System einander zugeordneter Zahlen \(\zeta=\zeta_1\), \(\zeta_2\), \(\zeta_3\), \(\cdots\), \(\zeta_n\) nennen wir wieder ein System „\emph{konjugierter}“ Zahlen.

Man bilde mittels einer Variablen \(w\) die Gleichung \(n^{\text{ten}}\) Grades:
\[g(w)=(w-\zeta_1)(w-\zeta_2)\cdots(w-\zeta_n),\tag{4}\] \NFolio{FR1}{364}die nach abfallenden Potenzen von \(w\) geordnet die Gestalt habe:
\[\EqKey{or-eq-1045-5}g(w)=w^n+b_1w^{n-1}+b_2w^{n-2}+\cdots+b_n=0.\tag{5}\]
Nach dem Satze von \Go{or-f-FR1-107}{S. 107} über symmetrische Funktionen sind die Koeffizienten \(b\) Zahlen aus \(\mathfrak{K}\), und also ist \(g(w)=0\) eine Gleichung in \(\mathfrak{K}\). Zugleich erkennen wir nach \Go{or-f-FR1-164}{S. 164} in ihr eine \emph{Tschirnhausresolvente} der Gleichung \Go{or-eq-1043-1}{(1)}, die aus \Go{or-eq-1043-1}{(1)} durch die Tschirnhaustransformation:
\[\EqKey{or-eq-1045-6}w=c_0+c_1z+c_2z^2+\cdots+c_{n-1}z^{n-1}\tag{6}\]
hervorgeht. Umgekehrt ist einleuchtend, \emph{daß jede Tschirnhaustransformation \Go{or-eq-1045-6}{(6)} mit Koeffizienten \(c\) aus \(\mathfrak{K}\) eine Resolvente \Go{or-eq-1045-5}{(5)} der Gleichung \Go{or-eq-1043-1}{(1)} liefert, deren Wurzeln \(n\) konjugierte Zahlen der Körper \((\mathfrak{K},\theta_i)\) sind.}

Man zerlege die Funktion \(g(w)\) in ihre in \(\mathfrak{K}\) irreduzibelen Faktoren:
\[g(w)=h_1(w)\cdot h_2(w)\cdots h_\mu(w),\tag{7}\]
denen man, damit sie eindeutig bestimmt sind, die höchsten Koeffizienten \(1\) verleihe. Irgend einer der Faktoren liefert eine Gleichung \(h(w)=0\) in \(\mathfrak{K}\), die durch mindestens eine Zahl \(\zeta_i\) befriedigt wird. Die zugehörige Zahl \(\theta_i\) genügt dann der Gleichung in \(\mathfrak{K}\):
\[\EqKey{or-eq-1046-8}h(c_0+c_1z+c_2z^2+\cdots+c_{n-1}z^{n-1})=0,\tag{8}\]
die demgemäß mit der irreduzibelen Gleichung \Go{or-eq-1043-1}{(1)} die Lösung \(\theta_i\) gemein hat. Nach einem \Go{or-f-FR1-358}{S. 358} aufgestellten Satze wird demnach die Gleichung \Go{or-eq-1046-8}{(8)} auch durch die übrigen \((n-1)\) Zahlen \(\theta\) befriedigt, und also genügen der Gleichung \(h(w)=0\) alle \emph{verschiedenen} unter den \(n\) Zahlen \(\zeta_1\), \(\zeta_2\), \(\cdots\), \(\zeta_n\), und zwar (da \(h(w)=0\) irreduzibel ist) jede auch nur einmal. Weitere Wurzeln kann \(h(w)=0\) nicht haben, da ihre linke Seite ein Teiler von \(g(w)\) ist. Diese Betrachtung gilt für jeden der \(\mu\) Faktoren \(h(w)\): \emph{Die linke Seite der Tschirnhausresolvente \(g(w)=0\) ist die \(\mu^{\text{te}}\) Potenz einer in \(\mathfrak{K}\) irreduzibelen Funktion \(h(w)\) vom Grade \(\nu\), wo \(\mu\cdot\nu=n\) zutrifft; die \(n\) konjugierten Zahlen \(\zeta_1\), \(\zeta_2\), \(\cdots\), \(\zeta_n\) sind zu je \(\mu\) einander gleich und stellen also nur \(\nu\) verschiedene Zahlen dar, die die Lösungen der in \(\mathfrak{K}\) irreduzibelen Gleichung \(h(w)=0\) sind.}

Wir unterscheiden nun die beiden Fälle \(\mu=1\) und \(\mu>1\), indem wir folgende Bezeichnung einführen: \emph{Eine Zahl \(\zeta\) aus \((\mathfrak{K},\theta)\) soll eine „primitive Zahl“ dieses Körpers heißen, wenn die \(n\) konjugierten Zahlen \(\zeta_1=\zeta\), \(\zeta_2\), \(\zeta_3\), \(\cdots\), \(\zeta_n\) durchgehends verschieden sind; anderenfalls heißt \(\zeta\) „imprimitiv“}\Fn{Hier gilt \(n>1\), da für \(n=1\) die Unterscheidung primitiver und imprimitiver Zahlen ihre Bedeutung verliert.}. Es ist leicht zu zeigen, daß es in \((\mathfrak{K},\theta)\) unbegrenzt viele primitive Zahlen gibt. Man bilde nämlich mit \(n\) unabhängigen Variablen \(z\) die \(n\) Funktionen:
\[\psi_i=z_0+z_1\theta_i+z_2\theta_i^2+\cdots+z_{n-1}\theta_i^{n-1},\quad i=1,2,\cdots,n.\]
Keine zwei dieser \(n\) Funktionen sind identisch, da sie in den Gliedern mit \(z_1\) lauter verschiedene Koeffizienten \(\theta_i\) haben. Also verschwindet von den \(\frac{1}{2}n(n-1)\) Funktionen \((\psi_1-\psi_2)\), \((\psi_1-\psi_3)\), \(\cdots\), \((\psi_{n-1}-\psi_n)\) keine identisch. \NFolio{FR1}{365}Nach den Darlegungen von \Go{or-f-FR1-361}{S. 361} ff. kann man demnach auf unendlich viele Arten für die \(z\) ein System rationaler ganzer Zahlen \(\gamma_0\), \(\gamma_1\), \(\cdots\), \(\gamma_{n-1}\) eintragen, für welches keiner der Funktionswerte \((\psi_1-\psi_2)\), \((\psi_1-\psi_3)\), \(\cdots\), \((\psi_{n-1}-\psi_n)\) gleich \(0\) ist. Jedes solche System \(\gamma_0\), \(\gamma_1\), \(\cdots\), \(\gamma_{n-1}\) liefert dann eine primitive Zahl:
\[\EqKey{or-eq-1047-9}\zeta=\gamma_0+\gamma_1\theta+\gamma_2\theta^2+\cdots+\gamma_{n-1}\theta^{n-1}.\tag{9}\]
\emph{Man kann also bereits mit Hilfe rationaler ganzer Zahlen \(\gamma\) unendlich viele primitive Zahlen \Go{or-eq-1047-9}{(9)} des Körpers \((\mathfrak{K},\theta)\) bilden.}

Es sei jetzt \(\zeta\) eine beliebige primitive Zahl aus \((\mathfrak{K},\theta)\) und \(g(w)=0\) die zugehörige in \(\mathfrak{K}\) irreduzibele Resolvente \(n^{\text{ten}}\) Grades, so daß \(g'(\zeta)\neq 0\) ist. Die mit \(\zeta\) konjugierten Zahlen seien wie bisher durch \(\zeta_1=\zeta\), \(\zeta_2\), \(\zeta_3\), \(\cdots\), \(\zeta_n\) bezeichnet. Es sei weiter \(\eta\) irgend eine Zahl aus \((\mathfrak{K},\theta)\), und es seien \(\eta_1=\eta\), \(\eta_2\), \(\eta_3\), \(\cdots\), \(\eta_n\) die mit \(\eta\) konjugierten Zahlen. Genau wie \Go{or-f-FR1-362}{S. 362} erkennen wir dann in dem Aggregate:
\[\frac{g(w)}{w-\zeta_1}\eta_1+\frac{g(w)}{w-\zeta_2}\eta_2+\cdots+\frac{g(w)}{w-\zeta_n}\eta_n=H(w)\tag{10}\]
eine Funktion \((n-1)^{\text{ten}}\) Grades \(H(w)\) in \(\mathfrak{K}\). Setzt man insbesondere \(w=\zeta_1=\zeta\) ein, so folgt:
\[\EqKey{or-xq-365-11}\eta=\frac{H(\zeta)}{g'(\zeta)},\tag{11}\]
wo der Nenner nicht verschwindet. Hiernach ist jede Zahl \(\eta\) aus \((\mathfrak{K},\theta)\) im Körper \((\mathfrak{K},\zeta)\) enthalten. Da andererseits \(\zeta\) und also jede Zahl aus \((\mathfrak{K},\zeta)\) in \((\mathfrak{K},\theta)\) auftritt, so gilt \((\mathfrak{K},\zeta)=(\mathfrak{K},\theta)\): \emph{Durch Adjunktion irgend einer primitiven Zahl \(\zeta\) von \((\mathfrak{K},\theta)\) zum Körper \(\mathfrak{K}\) entsteht immer bereits der gesamte Körper \((\mathfrak{K},\theta)\).}

Demgegenüber befriedigt eine imprimitive Zahl \(\zeta\) des Körpers eine in \(\mathfrak{K}\) irreduzibele Gleichung \(h(w)=0\) eines Grades \(\nu<n\). Jetzt ist \((\mathfrak{K},\zeta)\) ein in bezug auf \(\mathfrak{K}\) algebraischer Körper \(\nu^{\text{ten}}\) Grades, dessen sämtliche Zahlen Wurzeln irreduzibeler Gleichungen in \(\mathfrak{K}\) mit Graden \(\leqq\nu\) sind. Also tritt in \((\mathfrak{K},\zeta)\) keine primitive Zahl von \((\mathfrak{K},\theta)\) auf: \emph{Ist \(\zeta\) eine imprimitive Zahl des Körpers \((\mathfrak{K},\theta)\), so gilt \((\mathfrak{K},\zeta)<(\mathfrak{K},\theta)\), d. h. \((\mathfrak{K},\zeta)\) ist nur erst ein echter Teiler von \((\mathfrak{K},\theta)\).}

Die Zahlen von \(\mathfrak{K}\) sind imprimitive Zahlen von \((\mathfrak{K},\theta)\). Kommen außer ihnen nur primitive Zahlen in \((\mathfrak{K},\theta)\) vor, so heißt dieser Körper \((\mathfrak{K},\theta)\) ein „\emph{primitiver Körper}“; anderenfalls wird er „\emph{imprimitiv}“ genannt. Ist \((\mathfrak{K},\theta)\) imprimitiv, und ist \(\zeta\) eine noch nicht in \(\mathfrak{K}\) enthaltene imprimitive Zahl von \((\mathfrak{K},\theta)\), so gilt \(\mathfrak{K}<(\mathfrak{K},\zeta)<(\mathfrak{K},\theta)\). Es besteht der Satz: \emph{Ist \(\mathfrak{K}'\) ein die Bedingung \(\mathfrak{K}<\mathfrak{K}'<(\mathfrak{K},\theta)\) erfüllender Körper, der also \(\mathfrak{K}\) als echten Teiler enthält und selbst in \((\mathfrak{K},\theta)\) als echter Teiler enthalten ist, so ist \((\mathfrak{K},\theta)\) imprimitiv, und \(\mathfrak{K}'\) ist in der Gestalt \((\mathfrak{K},\zeta)\) aus \(\mathfrak{K}\) durch Adjunktion einer noch nicht in \(\mathfrak{K}\) enthaltenen imprimitiven Zahl \(\zeta\) von \((\mathfrak{K},\theta)\) herstellbar.} Daß \((\mathfrak{K},\theta)\) in diesem Falle imprimitiv ist, folgt unmittelbar. Ist nämlich \(\zeta_1\) eine noch nicht in \(\mathfrak{K}\) enthaltene Zahl von \(\mathfrak{K}'\), so ist \(\mathfrak{K}<(\mathfrak{K},\zeta_1)\leqq\mathfrak{K}'<(\mathfrak{K},\theta)\). Gilt \((\mathfrak{K},\zeta_1)=\mathfrak{K}'\), so ist der Satz bewiesen. Ist aber \((\mathfrak{K},\zeta_1)<\mathfrak{K}'\), so habe \NFolio{FR1}{366}\((\mathfrak{K},\zeta_1)\) als ein in bezug auf \(\mathfrak{K}\) algebraischer Körper den Grad \(\nu_1\), der der Ungleichung \(1<\nu_1<n\) genügt. Ist dann \(\zeta_2'\) eine noch nicht in \((\mathfrak{K},\zeta_1)\) enthaltene Zahl von \(\mathfrak{K}'\), so gilt \((\mathfrak{K},\penalty300 \zeta_1)<(\mathfrak{K},\penalty300 \zeta_1,\penalty300 \zeta_2')\leqq\mathfrak{K}'\). Nach \Go{or-f-FR1-361}{S. 361} ist aber \((\mathfrak{K},\zeta_1,\zeta_2')\) auch durch Adjunktion einer einzigen Zahl \(\zeta_2\) aus \(\mathfrak{K}\Sic{117}\) als Körper \((\mathfrak{K},\zeta_2)\) herstellbar, der als algebraisch in bezug auf \(\mathfrak{K}\) den Grad \(\nu_2\) habe. Aus \((\mathfrak{K},\zeta_1)<(\mathfrak{K},\zeta_2)\) folgt, daß \(\zeta_1\) eine imprimitive Zahl von \((\mathfrak{K},\zeta_2)\) ist, und daß also \(\nu_1<\nu_2\) gilt. Andererseits ist \(\nu_2<n\) wegen \((\mathfrak{K},\zeta_2)<(\mathfrak{K},\theta)\). Sollte auch noch \((\mathfrak{K},\zeta_2)<\mathfrak{K}'\) sein, so gelangen wir durch Wiederholung der gleichen Schlußweise zu einem Körper \((\mathfrak{K},\zeta_3)\), der die Bedingung \((\mathfrak{K},\zeta_3)\leqq\mathfrak{K}'\) befriedigt, und dessen Grad \(\nu_3\) in bezug auf \(\mathfrak{K}\) der Ungleichung \(\nu_2<\nu_3<n\) genügt. Die nötigenfalls weiter fortgesetzte Schlußweise muß nach einer endlichen Anzahl von Schritten zu einer Zahl \(\zeta_k=\zeta\) führen, die \((\mathfrak{K},\zeta)=\mathfrak{K}'\) liefert; denn die Grade \(\nu_1\), \(\nu_2\), \(\nu_3\), \(\cdots\) bilden eine Reihe wachsender positiver ganzer Zahlen, die alle \(<n\) sind. Der aufgestellte Satz ist damit bewiesen.

Einige einfache Folgerungen seien noch genannt: \emph{Ein in bezug auf \(\mathfrak{K}\) algebraischer Körper \((\mathfrak{K},\theta)\) ist primitiv, wenn der Grad \(n\) eine Primzahl ist.} Die im zweiten obigen Satze auftretende Zerlegung \(n=\mu\cdot\nu\) heißt hier nämlich entweder \(n=1\cdot n\) oder \(n=n\cdot 1\). Weiter gilt bei irgend einem \(n\) der Satz: \emph{Ein die Bedingung:}
\[\mathfrak{K}<\mathfrak{K}'\leqq(\mathfrak{K},\theta)\tag{12}\]
\emph{erfüllender Körper \(\mathfrak{K}'\) ist, falls er in bezug auf \(\mathfrak{K}\) algebraisch vom \(n^{\text{ten}}\) Grade ist, notwendig gleich \((\mathfrak{K},\theta)\).} Stellt man nämlich, wie oben, \(\mathfrak{K}'\) als einen Körper \((\mathfrak{K},\zeta)\) dar, so genügt \(\zeta\) einer irreduzibelen Gleichung \(n^{\text{ten}}\) Grades in \(\mathfrak{K}\) und ist also eine primitive Zahl von \((\mathfrak{K},\theta)\), so daß \(\mathfrak{K}'=(\mathfrak{K},\zeta)=(\mathfrak{K},\theta)\) gilt.

\Head{\SecKey{3.4-s6}\HeadMark{3.4-h1052}{§ 6. Galoissche Körper und Galoissche Resolventen}§ 6. Galoissche Körper und Galoissche Resolventen.}
Es seien, wie bisher, \(n\) konjugierte, in bezug auf \(\mathfrak{K}\) algebraische Körper \((\mathfrak{K},\theta)=(\mathfrak{K},\theta_1)\), \((\mathfrak{K},\theta_2)\), \(\cdots\), \((\mathfrak{K},\theta_n)\) vorgelegt, wobei \(\theta\) Wurzel der in \(\mathfrak{K}\) irreduzibelen Gleichung \Go{or-eq-1043-1}{(1)}, \Go{or-f-FR1-363}{S. 363}, ist. Die Ungleichheit der \(n\) Zahlen \(\theta\) zieht keineswegs die Ungleichheit der \(n\) konjugierten Körper nach sich. Ist z. B. die Zahl \(\theta_i\) in \((\mathfrak{K},\theta)\) enthalten, so besteht eine Gleichung:
\[\EqKey{or-eq-1053-1}\theta_i=c_{i0}+c_{i1}\theta+c_{i2}\theta^2+\cdots+c_{i,n-1}\theta^{n-1},\tag{1}\]
wo die \(c\) hier und bei den zunächst folgenden Rechnungen stets Zahlen aus \(\mathfrak{K}\) sind. Umgekehrt ist \(\theta_i\), falls eine solche Gleichung \Go{or-eq-1053-1}{(1)} besteht, in \((\mathfrak{K},\theta)\) enthalten. Es ist dann also \((\mathfrak{K},\theta_i)\leqq(\mathfrak{K},\theta)\), und zwar gilt hier nach dem Schlußsatze von \Go{or-3.4-s5}{§ 5} das Gleichheitszeichen, da \((\mathfrak{K},\theta_i)\) vom \(n^{\text{ten}}\) Grade in bezug auf \(\mathfrak{K}\) ist. Es gestattet demnach auch umgekehrt \(\theta\) eine Darstellung der Gestalt \Go{or-eq-1053-1}{(1)} in \(\theta_i\).

Wir stellen nun folgende grundlegende Erklärung auf: \emph{Der Körper \(n^{\text{ten}}\) Grades \((\mathfrak{K},\theta)\) soll ein „Galoisscher Körper“ oder „Normalkörper“ in bezug auf \(\mathfrak{K}\) heißen, wenn er mit seinen sämtlichen konjugierten Körpern gleich ist.} Der Zusatz „in bezug auf \(\mathfrak{K}\)“ mag auch fortbleiben, wenn über \NFolio{FR1}{367}den Zahlkörper \(\mathfrak{K}\) kein Zweifel herrscht. Ein notwendiges und hinreichendes Kennzeichen für einen Normalkörper ist das Bestehen von \(n\) Gleichungen \Go{or-eq-1053-1}{(1)} für alle Indizes \(i=1,\penalty300 2,\penalty300 \cdots,\penalty300 n\). Die erste Gleichung heißt natürlich \(\theta_1=\theta\). Überhaupt ist im Falle eines Normalkörpers \((\mathfrak{K},\theta)\) jedes \(\theta_i\) durch jedes \(\theta_k\) in der Gestalt \Go{or-eq-1053-1}{(1)} darstellbar. Selbstverständlich ist der Satz, \emph{daß ein Normalkörper mit seiner einzelnen Zahl \(\zeta\) alle mit \(\zeta\) konjugierten Zahlen enthält.}

Es ist nun sehr leicht, einen beliebigen Körper \(n^{\text{ten}}\) Grades \((\mathfrak{K},\theta)\) durch Adjunktion zu einem in bezug auf \(\mathfrak{K}\) Galoisschen Körper zu erweitern. Ein solcher müßte mit \(\theta\) sogleich alle konjugierten Zahlen \(\theta_1=\theta\), \(\theta_2\), \(\theta_3\), \(\cdots\), \(\theta_n\) enthalten, würde also \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) als Teiler haben. Es besteht aber der Satz: \emph{Der durch gleichzeitige Adjunktion der \(n\) konjugierten Zahlen \(\theta_1=\theta\), \(\theta_2\), \(\theta_3\), \(\cdots\), \(\theta_n\) entstehende Körper \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) ist selbst ein Galoisscher Körper in bezug auf \(\mathfrak{K}\) und könnte demnach als der „kleinste“, den Teiler \((\mathfrak{K},\theta)\) enthaltende Galoissche Körper bezeichnet werden.} Der Körper \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) kann nämlich nach \Go{or-f-FR1-361}{S. 361} auch als ein Körper \((\mathfrak{K},\eta)\) durch Adjunktion einer einzigen Zahl:
\[\eta=\gamma_1\theta_1+\gamma_2\theta_2+\cdots+\gamma_n\theta\Sic{118}\tag{2}\]
mit rationalen ganzen Koeffizienten \(\gamma\) hergestellt werden\Fn{Der damaligen Überlegung liegt die Annahme der Verschiedenheit der \(n\) Zahlen \(\theta_i\) zugrunde. Dagegen brauchen die Gleichungen \(f_i(z)=0\), deren Lösungen die \(\theta_i\) sind, nicht durchweg verschieden zu sein, dürfen vielmehr, wie damals hervorgehoben wurde, sogar alle gleich sein. Dieser Fall liegt hier vor.}. Die Zahl \(\eta\) genügt einer Gleichung in \(\mathfrak{K}\) vom Grade \(N=n^n\), deren Wurzeln alle in der Gestalt:
\[\EqKey{or-eq-1055-3}\gamma_1\theta_i+\gamma_2\theta_k+\cdots+\gamma_n\theta_l\tag{3}\]
enthalten sind. Der eindeutig bestimmte irreduzibele Bestandteil dieser Gleichung, der \(\eta\) zur Wurzel hat, werde jetzt durch \(F(Z)=0\) bezeichnet und habe den Grad \(m\)\Fn{Man versehe der Bestimmtheit halber \(F(Z)\) mit dem höchsten Koeffizienten \(1\).}. Da alle Wurzeln dieser Gleichung die Gestalt \Go{or-eq-1055-3}{(3)} haben, so sind sie in \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) enthalten, so daß alle mit \(\eta\) konjugierten Zahlen wieder dem Körper \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)=(\mathfrak{K},\penalty300 \eta)\) angehören. Dieser Körper ist also tatsächlich ein Normalkörper in bezug auf \(\mathfrak{K}\).

Die Voraussetzungen des letzten Satzes sind noch einer wesentlichen Erweiterung fähig. Um den Satz von \Go{or-f-FR1-361}{S. 361} anwenden zu können, sind die \(\theta_1=\theta\), \(\theta_2\), \(\theta_3\), \(\cdots\), \(\theta_n\) als durchgängig verschieden vorauszusetzen. Sie dürfen die gesamten Lösungen einer Anzahl „verschiedener“, in \(\mathfrak{K}\) irreduzibeler Gleichungen sein oder auch, was auf dasselbe hinausläuft, die gesamten Lösungen einer in \(\mathfrak{K}\) \emph{reduzibelen} Gleichung \(f(z)=0\) vom \(n^{\text{ten}}\) Grade. Wesentlich ist dabei nur, daß die Gleichung keine mehrfache Wurzeln hat, daß also \(f'(z)\) für keines der \(\theta\) verschwindet. Der Beweis, daß \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)=(\mathfrak{K},\penalty300 \eta)\) auch dann ein Normalkörper ist, wird genau wie eben geführt. Die für \(\eta\) aufgestellte Gleichung \(F(Z)=0\) vom Grade \(m\) ist auch jetzt in \(\mathfrak{K}\) irreduzibel: \emph{Ist \(f(z)=0\) eine reduzibele oder} \NFolio{FR1}{368}\emph{irreduzibele Gleichung \(n^{\text{ten}}\) Grades in \(\mathfrak{K}\) mit den \(n\) durchgängig verschiedenen Lösungen \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\), so ist \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)=(\mathfrak{K},\penalty300 \eta)\) der „kleinste“ in bezug auf \(\mathfrak{K}\) Galoissche Körper, der mindestens eine Wurzel jedes irreduzibelen Bestandteils von \(f(z)=0\) enthält}\Fn{Er enthält natürlich auch die übrigen Wurzeln des einzelnen irreduzibelen Bestandteiles.}\emph{; dabei ist \(\eta\) die Wurzel einer in \(\mathfrak{K}\) irreduzibelen Gleichung \(F(Z)=0\) vom Grade \(m\).}

Bezeichnet man jetzt allgemein die Zahlen des Galoisschen Körpers \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) durch \(\eta\), so ist jede von ihnen als rationale Funktion:
\[\EqKey{or-eq-1057-4}\eta=R(\theta_1,\theta_2,\cdots,\theta_n)\tag{4}\]
der \(\theta\) mit Koeffizienten aus \(\mathfrak{K}\) darstellbar, und jeder solche Ausdruck \Go{or-eq-1057-4}{(4)} liefert eine Zahl des Galoisschen Körpers. Jede \emph{primitive} Zahl \(\eta\) dieses Körpers genügt einer in \(\mathfrak{K}\) \emph{irreduzibelen} Gleichung \(m^{\text{ten}}\) Grades, die wir gleich wieder durch:
\[\EqKey{or-eq-1057-5}F(Z)=0\tag{5}\]
bezeichnen und eine „\emph{Galoissche Resolvente}“ der Gleichung \(f(z)=0\) nennen, mag die letztere Gleichung in \(\mathfrak{K}\) reduzibel oder irreduzibel sein. Betrachtet man den Körper \((\mathfrak{K},\eta)\), unabhängig von \((\mathfrak{K},\theta)\) und von der Gleichung \(f(z)=0\), als einen durch Adjunktion von \(\eta\) zu \(\mathfrak{K}\) entstehenden „\emph{Normalkörper}“, so erscheint es zweckmäßiger, die Gleichung \Go{or-eq-1057-5}{(5)} als eine „\emph{Normalgleichung}“ zu bezeichnen. Dann gilt nach den am Anfang des Paragraphen gegebenen Erklärungen der Satz: \emph{Eine irreduzibele Gleichung \(m^{\text{ten}}\) Grades in \(\mathfrak{K}\) ist dadurch als eine „Normalgleichung“ charakterisiert, daß jede ihrer Lösungen \(\eta_i\) in einer beliebigen unter ihnen \(\eta_k\) in der Gestalt:}
\[\eta_i=c_{i0}^{(k)}+c_{i1}^{(k)}\eta_k+c_{i2}^{(k)}\eta_k^2+\cdots+c_{i,m-1}^{(k)}\eta_k^{m-1}\tag{6}\]
\emph{mit Koeffizienten \(c\) aus \(\mathfrak{K}\) darstellbar ist.} Da alle Zahlen \(\eta_2\), \(\eta_3\), \(\cdots\), \(\eta_m\) in \((\mathfrak{K},\eta_1)\) enthalten sind und also \((\mathfrak{K},\penalty300 \eta_1,\penalty300 \eta_2,\penalty300 \cdots,\penalty300 \eta_m)=(\mathfrak{K},\penalty300 \eta_1)\) ist, so kann man auch sagen, \emph{eine Normalgleichung sei dadurch charakterisiert, daß sie ihre eigene Galoissche Resolvente ist.}

Die Bedeutung der Galoisschen Resolvente geht aus folgender Betrachtung hervor: Man bezeichnet, falls irgend ein Zahlkörper vorgelegt ist, die Zahlen dieses Körpers \(\mathfrak{K}\) als „\emph{rational bekannte}“ Größen. Ist eine Gleichung \(f(z)=0\) zu lösen, so gelten zunächst jedenfalls die Koeffizienten dieser Gleichung als „rational bekannt“, damit aber auch alle Zahlen, die sich in diesen Koeffizienten als rationale Ausdrücke mit rationalen Zahlenkoeffizienten darstellen. Wir behalten uns vor, entweder den Körper dieser Zahlen oder einen erweiterten Körper, der aus ihm durch Adjunktion weiterer geeignet gewählter Zahlen entsteht, als Körper \(\mathfrak{K}\) der Betrachtung zugrunde zu legen. Ist nun eine Gleichung \(f(z)=0\) eines Grades \(n>1\) in \(\mathfrak{K}\) irreduzibel oder \(f(z)\) doch wenigstens nicht in lauter „lineare Faktoren in \(\mathfrak{K}\)“ zerfallbar, so gehören die Wurzeln dieser Gleichung noch nicht oder doch wenigstens noch nicht alle zu den „rational bekannten“ Größen. Aber es besteht der Satz: \emph{Hat man eine einzige Wurzel \(\eta\) einer Galoisschen} \NFolio{FR1}{369}\emph{Resolvente \Go{or-eq-1057-5}{(5)} von \(f(z)=0\) gewonnen und die Erweiterung des Körpers \(\mathfrak{K}\) durch Adjunktion von \(\eta\) zum Körper \((\mathfrak{K},\eta)\) vollzogen, so sind nicht nur alle übrigen Wurzeln der Galoisschen Resolvente, sondern auch alle Wurzeln der Gleichung \(f(z)=0\) selbst rational bekannte Größen.}

\Head{\SecKey{3.4-s7}\HeadMark{3.4-h1059}{§ 7. Gruppe der Transformationen eines Normalkörpers in sich}§ 7. Gruppe der Transformationen eines Normalkörpers in sich.}
Ein in bezug auf \(\mathfrak{K}\) Galoisscher Körper enthalte wie soeben \(\eta\) als primitive Zahl, die der in \(\mathfrak{K}\) irreduzibelen Normalgleichung \(F(Z)=0\) genügt. Jede Zahl \(\zeta\) aus \((\mathfrak{K},\eta)\) ist in einer und nur einer Art in der Gestalt:
\[\EqKey{or-eq-1060-1}\zeta=c_0+c_1\eta+c_2\eta^2+\cdots+c_{m-1}\eta^{m-1}\tag{1}\]
mittels Zahlen \(c\) aus \(\mathfrak{K}\) darstellbar, wenn, wie bisher, \(m\) der Grad der Gleichung \(F(Z)=0\) und damit des Körpers \((\mathfrak{K},\eta)\) ist. Die mit \(\zeta\) konjugierten Zahlen bezeichnen wir wieder durch \(\zeta_1=\zeta\), \(\zeta_2\), \(\zeta_3\), \(\cdots\), \(\zeta_m\). Sie sind durchgängig verschieden, falls \(\zeta\) primitiv ist; anderenfalls werden sie zu je \(\mu\) einander gleich und stellen nur noch \(\nu\) verschiedene Zahlen \(\zeta_1=\zeta\), \(\zeta_2\), \(\cdots\), \(\zeta_\nu\) dar, wo \(\mu\) ein von \(1\) verschiedener Teiler von \(m\) ist und \(m=\mu\cdot\nu\) gilt. Schließt man den Fall \(\mu=1\), \(\nu=m\) mit ein, so kann man ein System konjugierter Zahlen des Normalkörpers allgemein durch \(\zeta_1\), \(\zeta_2\), \(\cdots\), \(\zeta_\nu\) bezeichnen.

Man ersetze nun im Ausdruck \Go{or-eq-1060-1}{(1)} der beliebigen Zahl \(\zeta\) von \((\mathfrak{K},\eta)\) die Zahl \(\eta=\eta_1\) durch irgend ein \(\eta_\alpha\) aus der Reihe der \(m\) konjugierten Zahlen \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_m\), die alle in \((\mathfrak{K},\eta)\) enthalten sind. Dabei geht die Zahl \(\zeta\) in eine mit ihr konjugierte Zahl über. Keine zwei verschiedene Zahlen \(\zeta\) und:
\[\zeta'=c_0'+c_1'\eta+c_2'\eta^2+\cdots+c_{m-1}'\eta^{m-1}\]
können in ein und dieselbe Zahl übergeführt werden. Sonst wäre nämlich:
\[\begin{aligned}&(c_{m-1}-c_{m-1}')\eta_\alpha^{m-1}+(c_{m-2}-c_{m-2}')\eta_\alpha^{m-2}+\cdots\\&\quad+(c_1-c_1')\eta_\alpha+(c_0-c_0')=0,\end{aligned}\]
so daß wegen der Irreduzibilität der Gleichung \(F(Z)=0\) die Gleichungen \(c_0'=c_0\), \(c_1'=c_1\), \(\cdots\), \(c_{m-1}'=c_{m-1}\) und also der Annahme entgegen \(\zeta'=\zeta\) folgen würde. \emph{Bei dem Ersatz von \(\eta\) durch \(\eta_\alpha\) erfahren die konjugierten Zahlen \(\zeta_1\), \(\zeta_2\), \(\cdots\), \(\zeta_\nu\) des einzelnen Systems eine bestimmte „Permutation“.} Diese \(\nu\) konjugierten Zahlen sind alle im Normalkörper \((\mathfrak{K},\eta)\) enthalten. Der Ersatz von \(\eta\) durch \(\eta_\alpha\) bewirkt also eine Umordnung der Zahlen von \((\mathfrak{K},\eta)\), wobei jedes System konjugierter Zahlen in sich übergeht. Wir nennen diese Umordnung eine „\emph{Transformation des Normalkörpers in sich}“ und bezeichnen sie durch \(S_{\alpha-1}\), damit durch \(S_0\) die „\emph{identische Transformation}“, bei der \(\eta_1\) in \(\eta_1\) und also jede Zahl \(\zeta\) in sich übergeht, dargestellt wird; \(S_0\) wird das „Einheitselement“ einer sogleich zu erklärenden Gruppe bilden. \emph{Im ganzen hat man \(m\) solche Transformationen \(S_0\), \(S_1\), \(S_2\), \(\cdots\), \(S_{m-1}\) des Normalkörpers in sich.} Man gewinnt sie, indem man der Reihe nach \(\eta_1\) durch \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_m\) ersetzt. Zur Darstellung \NFolio{FR1}{370}dieser Transformationen genügt es, ein einzelnes System konjugierter primitiver Zahlen heranzuziehen, z. B. die \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_m\). Der einzelnen Transformation \(S_{\alpha-1}\) des Normalkörpers in sich entspricht dann eine wieder durch \(S_{\alpha-1}\) zu bezeichnende Permutation:
\[\EqKey{or-eq-1061-2}S_{\alpha-1}=\begin{pmatrix}\eta_1, & \eta_2, & \cdots, & \eta_m \\ \eta_{\alpha_1}, & \eta_{\alpha_2}, & \cdots, & \eta_{\alpha_m}\end{pmatrix}\tag{2}\]
der \(m\) Zahlen \(\eta_1\), \(\eta_2\), \(\eta_3\), \(\cdots\), \(\eta_m\), wobei der gleichmäßigen Schreibweise halber \(\eta_{\alpha_1}\) für \(\eta_\alpha\) geschrieben ist.

Es ist nun zunächst eine Zwischenbetrachtung einzuschalten, die eine wichtige, auf der Irreduzibilität der Gleichung \(F(Z)=0\) beruhende Eigenschaft der Transformationen \(S\) klarstellt. Es seien:
\[R_1(z)=\frac{h_1(z)}{g_1(z)},\quad R_2(z)=\frac{h_2(z)}{g_2(z)}\]
irgend zwei rationale Funktionen einer Variablen \(z\) mit Koeffizienten aus \(\mathfrak{K}\). Die beiden Funktionen \(h(z)\), \(g(z)\) des einzelnen Quotienten dürfen teilerfremd vorausgesetzt werden, da ein vielleicht zunächst auftretender größter gemeinsamer Teiler, der selbst eine Funktion in \(\mathfrak{K}\) wäre, forthebbar ist. Es besteht dann der Satz: \emph{Haben die Funktionen \(R_1(z)\) und \(R_2(z)\) für \(z=\eta=\eta_1\) zwei einander gleiche endliche Werte \(R_1(\eta)=R_2(\eta)\), so haben sie für „jede“ der \(m\) konjugierten Zahlen \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_m\) gleiche endliche Werte:}
\[\EqKey{or-eq-1062-3}R_1(\eta_\alpha)=R_2(\eta_\alpha),\quad\alpha=1,2,\cdots,m.\tag{3}\]

Der Annahme nach gelten nämlich die drei Bedingungen:
\[\EqKey{or-eq-1063-4}g_1(\eta)\neq 0,\quad g_2(\eta)\neq 0,\quad g_1(\eta)h_2(\eta)-g_2(\eta)h_1(\eta)=0,\tag{4}\]
wo linker Hand drei Funktionen in \(\mathfrak{K}\) stehen. Die beiden ersten Bedingungen gelten, weil die \(g(z)\), \(h(z)\) des einzelnen Quotienten \(R(z)\) als teilerfremd für keinen Wert \(z\) zugleich verschwinden und also für \(g(\eta)=0\) der Wert \(R(\eta)\) nicht endlich sein könnte. Auf Grund des zweiten in \Go{or-3.4-s3}{§ 3} (\Go{or-f-FR1-358}{S. 358}) aufgestellten Satzes ergibt sich nun aus \Go{or-eq-1063-4}{(4)} mit Rücksicht auf die Irreduzibilität von \(F(Z)=0\) in \(\mathfrak{K}\):
\[g_1(\eta_\alpha)\neq 0,\quad g_2(\eta_\alpha)\neq 0,\quad g_1(\eta_\alpha)h_2(\eta_\alpha)-g_2(\eta_\alpha)h_1(\eta_\alpha)=0\]
und damit die Gleichung \Go{or-eq-1062-3}{(3)} für jede der \(m\) Zahlen \(\eta_\alpha\).

Der bewiesene Satz läßt sich leicht zu folgendem wichtigen Satze verallgemeinern: \emph{Besteht zwischen irgendwelchen Zahlen \(\zeta\), \(\zeta'\), \(\zeta''\), \(\cdots\), \(\overline{\zeta}\), \(\overline{\zeta}'\), \(\overline{\zeta}''\), \(\cdots\) aus \((\mathfrak{K},\eta)\) eine Gleichung:}
\[\EqKey{or-eq-1064-5}R_1(\zeta,\zeta',\zeta'',\cdots)=R_2(\overline{\zeta},\overline{\zeta}',\overline{\zeta}'',\cdots),\tag{5}\]
\emph{in der rechts und links rationale Ausdrücke endlicher Zahlwerte mit Koeffizienten aus \(\mathfrak{K}\) stehen, so sind auch die beiden Zahlenwerte \(R_1(\zeta_\alpha,\penalty300 \zeta_\alpha',\penalty300 \zeta_\alpha'',\penalty300 \cdots)\) und \(R_2(\overline{\zeta}_\alpha,\penalty300 \overline{\zeta}_\alpha',\penalty300 \overline{\zeta}_\alpha'',\penalty300 \cdots)\) endlich und einander gleich:}
\[R_1(\zeta_\alpha,\zeta_\alpha',\zeta_\alpha'',\cdots)=R_2(\overline{\zeta}_\alpha,\overline{\zeta}_\alpha',\overline{\zeta}_\alpha'',\cdots),\tag{6}\] \NFolio{FR1}{371}\emph{wo die \(\zeta_\alpha\), \(\zeta_\alpha'\), \(\zeta_\alpha''\), \(\cdots\), \(\overline{\zeta}_\alpha\), \(\overline{\zeta}_\alpha'\), \(\overline{\zeta}_\alpha''\), \(\cdots\) aus den \(\zeta\), \(\zeta'\), \(\zeta''\), \(\cdots\), \(\overline{\zeta}\), \(\overline{\zeta}'\), \(\overline{\zeta}''\), \(\cdots\) durch die Transformation \(S_{\alpha-1}\) des Normalkörpers in sich hervorgehen.} Man wolle nämlich für die \(\zeta\), \(\zeta'\), \(\cdots\), \(\overline{\zeta}\), \(\overline{\zeta}'\), \(\cdots\) ihre Ausdrücke \Go{or-eq-1060-1}{(1)} in \(\eta\) eintragen und für die \(\zeta_\alpha\), \(\zeta_\alpha'\), \(\cdots\), \(\overline{\zeta}_\alpha\), \(\overline{\zeta}_\alpha'\), \(\cdots\) ihre entsprechenden Ausdrücke in \(\eta_\alpha\). Dann ist der Satz eine unmittelbare Folge des voraufgehenden.

Es gehe nun die beliebige Zahl \(\zeta'\) aus \((\mathfrak{K},\eta)\) durch \(S_{\beta-1}\) in \(\zeta''\) über. Statt durch \(\eta=\eta_1\) können wir \(\zeta'\) auch durch irgend eine der mit \(\eta\) konjugierten Zahlen \(\eta_\alpha\) in der Gestalt:
\[\zeta'=c_0'+c_1'\eta_\alpha+c_2'\eta_\alpha^2+\cdots+c_{m-1}'\eta_\alpha^{m-1}\]
mit Zahlen \(c'\) aus \(\mathfrak{K}\) darstellen. Sehen wir diese Beziehung als eine Gleichung \Go{or-eq-1064-5}{(5)} an, so folgt, wenn \(\eta_\alpha\) durch \(S_{\beta-1}\) in \(\eta_{\beta_\alpha}\) übergeht:
\[\EqKey{or-eq-1065-7}\zeta''=c_0'+c_1'\eta_{\beta_\alpha}+c_2'\eta_{\beta_\alpha}^2+\cdots+c_{m-1}'\eta_{\beta_\alpha}^{m-1}.\tag{7}\]
Die Transformation \(S_{\beta-1}\) des Normalkörpers in sich kann man also nicht nur dadurch ausüben, daß man alle Zahlen von \((\mathfrak{K},\eta)\) durch \(\eta_1\) ausdrückt und \(\eta_1\) durch \(\eta_{\beta_1}\) ersetzt, sondern auch dadurch, daß man alle Zahlen von \((\mathfrak{K},\eta)\) durch \(\eta_\alpha\) darstellt und \(\eta_\alpha\) durch \(\eta_{\beta_\alpha}\) ersetzt.

Hieraus geht die Möglichkeit der Zusammensetzung der \(m\) Transformationen des Normalkörpers in sich hervor. Übt man zunächst die Transformation \(S_{\alpha-1}\) aus, die \(\eta_1=\eta\) in \(\eta_{\alpha_1}=\eta_\alpha\) überführt, und hierauf die Transformation \(S_{\beta-1}\), die \(\eta\) in \(\eta_\beta\) und also \(\eta_\alpha\) in \(\eta_{\beta_\alpha}\) überführt, während eine beliebige Zahl \(\zeta\) durch \(S_{\alpha-1}\) in \(\zeta'\), diese Zahl \(\zeta'\) durch \(S_{\beta-1}\) in \(\zeta''\) überführt wird, so gelangt man von \(\zeta\) direkt zu \(\zeta''\) zufolge \Go{or-eq-1065-7}{(7)} dadurch, daß man \(\eta\) durch \(\eta_{\beta_\alpha}\) ersetzt. Diese durch \(S_{\beta-1}\cdot S_{\alpha-1}\) zu bezeichnende Transformation ist wieder unter unseren \(m\) Transformationen enthalten; sie schreibt sich als Permutation der \(\eta\), wenn wir die Bezeichnung \Go{or-eq-1061-2}{(2)} für \(S_{\alpha-1}\) aufnehmen und für \(S_{\beta-1}\) entsprechend:
\[S_{\beta-1}=\begin{pmatrix}\eta_1, & \eta_2, & \cdots, & \eta_m \\ \eta_{\beta_1}, & \eta_{\beta_2}, & \cdots, & \eta_{\beta_m}\end{pmatrix}\]
schreiben, in der folgenden Gestalt:
\[S_{\beta-1}\cdot S_{\alpha-1}=\begin{pmatrix}\eta_1, & \eta_2, & \cdots, & \eta_m \\ \eta_{\beta_{\alpha_1}}, & \eta_{\beta_{\alpha_2}}, & \cdots, & \eta_{\beta_{\alpha_m}}\end{pmatrix}.\]
Das System der \(m\) Transformationen des Normalkörpers \((\mathfrak{K},\eta)\) in sich besitzt also die erste Gruppeneigenschaft von \Go{or-f-FR1-268}{S. 268}.

Für Systeme von Permutationen von \(m\) Dingen wurde nun \Go{or-f-FR1-330}{S. 330} bereits allgemein das Zutreffen der zweiten und dritten Gruppeneigenschaft erkannt. Durch die Permutationen der \(m\) Zahlen \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_m\) sind aber die Transformationen des Normalkörpers in sich eindeutig festgelegt. Wir sind damit zu dem wichtigen Satze gelangt: \emph{Die \(m\) Transformationen \(S_0\), \(S_1\), \(\cdots\), \(S_{m-1}\) des in bezug auf \(\mathfrak{K}\) Galoisschen Körpers \((\mathfrak{K},\eta)\) \(m^{\text{ten}}\) Grades in sich bilden eine Gruppe \(\mathfrak{G}_m\) der \(m^{\text{ten}}\) Ordnung, die sich für die \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_m\), sowie überhaupt für jedes System konjugierter primitiver Zahlen von \((\mathfrak{K},\eta)\) als eine Permutationsgruppe \(\mathfrak{G}_m\) des \(m^{\text{ten}}\) Grades darstellt.}

\NFolio{FR1}{372}Unter den \(m\) Permutationen der \(\eta\) gibt es eine und nur eine, die \(\eta_1\) in die beliebig gewählte konjugierte Zahl \(\eta_\alpha\) überführt, nämlich \(S_{\alpha-1}\). Sie führt dann \(\eta_2\) in die bestimmte Zahl \(\eta_{\alpha_2}\), nicht mehr in eine frei wählbare unter den konjugierten Zahlen über. Nach \Go{or-f-FR1-332}{S. 332} folgt hieraus: \emph{Die Gruppe \(\mathfrak{G}_m\) als Permutationsgruppe \(m^{\text{ten}}\) Grades für \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_m\) oder für ein anderes System von \(m\) konjugierten primitiven Zahlen des Körpers ist „einfach transitiv“.}

\Head{\SecKey{3.4-s8}\HeadMark{3.4-h1069}{§ 8. Galoissche Gruppe einer Gleichung f(z) = 0}§ 8. Galoissche Gruppe einer Gleichung \(f(z)=0\).}
Wir knüpfen an die unter \Go{or-eq-1028-1}{(1)}, \Go{or-f-FR1-358}{S. 358}, gegebene Gleichung in \(\mathfrak{K}\) mit den \(n\) verschiedenen Wurzeln \(\theta=\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\) an. Die linke Seite \(f(z)\) der Gleichung sei in \(\nu\) irreduzibele Faktoren \(f_1(z)\), \(f_2(z)\), \(\cdots\), \(f_\nu(z)\) der Grade \(n_1\), \(n_2\), \(\cdots\), \(n_\nu\) spaltbar:
\[f(z)=f_1(z)\cdot f_2(z)\cdots f_\nu(z),\quad n=n_1+n_2+\cdots+n_\nu,\tag{1}\]
wobei der Fall einer irreduzibelen Funktion \(f(z)\) mit \(\nu=1\) eingeschlossen sei. Der zugehörige Galoissche Körper \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) sei wieder mittels einer Wurzel \(\eta\) der zu \(f(z)=0\) gehörenden Galoisschen Resolvente \(F(Z)=0\) vom Grade \(m\) als Körper \((\mathfrak{K},\eta)\) darstellbar. Ist \(\theta_1=\theta\) eine primitive Zahl von \((\mathfrak{K},\eta)\), so ist \(\nu=1\) und \(n=m\), und wir haben in \(f(z)=0\) eine Normalgleichung. Liegt dieser Fall nicht vor, so ist \(\theta\) eine imprimitive Zahl von \((\mathfrak{K},\eta)\).

Zur eindeutigen Darstellung der Transformationen \(S\) der Gruppe \(\mathfrak{G}_m\) kann man an Stelle der Permutationen der \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_m\) auch die ihnen entsprechenden Permutationen:
\[\EqKey{or-eq-1071-2}S_{\alpha-1}=\begin{pmatrix}\theta_1, & \theta_2, & \cdots, & \theta_n \\ \theta_{\alpha_1}, & \theta_{\alpha_2}, & \cdots, & \theta_{\alpha_n}\end{pmatrix}.\tag{2}\]
der \(n\) Wurzeln \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\) der Gleichung \(f(z)=0\) benutzen. Es können nämlich keine zwei verschiedene Transformationen \(S_i\) und \(S_k\) eine und dieselbe Permutation der \(\theta\) liefern. Es würde ja sonst durch die Transformation \(S_k^{-1}\cdot S_i\) jede der \(n\) Zahlen \(\theta\) und also überhaupt jede Zahl des Körpers \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) in sich übergeführt, so daß man \(S_k^{-1}\cdot S_i=S_0=1\) und also \(S_i=S_k\) finden würde. Hieran schließt sich die grundlegende Erklärung: \emph{Die von den Transformationen des Galoisschen Körpers \((\mathfrak{K},\eta)\) in sich gelieferten \(m\) Permutationen der \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\) ergeben eine besondere Einkleidung der Gruppe \(\mathfrak{G}_m\) als einer Permutationsgruppe \(m^{\text{ter}}\) Ordnung \(n^{\text{ten}}\) Grades, die man als die „Galoissche Gruppe“ der Gleichung \(f(z)=0\) bezeichnet.}

Nach \Go{or-f-FR1-369}{S. 369} geht eine Wurzel \(\theta\) eines einzelnen irreduzibelen Bestandteiles der Gleichung \(f(z)=0\) bei den Transformationen der \(\mathfrak{G}_m\) stets nur wieder in Wurzeln dieses Bestandteiles über. Auch kann eine erste dieser Wurzeln durch eine geeignete Transformation in jede andere übergeführt werden. Gegenüber den Permutationen \Go{or-eq-1071-2}{(2)} bilden also die Wurzeln des einzelnen irreduzibelen Bestandteiles von \(f(z)=0\) ein „System miteinander verbundener Dinge“ (vgl. \Go{or-f-FR1-332}{S. 332}). Man unterscheide jetzt die beiden Fälle \NFolio{FR1}{373}\(\nu=1\) und \(\nu>1\) und findet den Satz: \emph{Die Galoissche Gruppe \(\mathfrak{G}_m\) der Gleichung \(f(z)=0\) ist transitiv oder intransitiv, je nachdem die Gleichung in \(\mathfrak{K}\) irreduzibel oder reduzibel ist.} Im letzten Falle bilden die \(\nu\) Systeme der Wurzeln der einzelnen irreduzibelen Bestandteile die „Systeme der Intransitivität“.

Um einige weitere wichtige Sätze über die Galoissche Gruppe einer Gleichung aufzustellen, verstehen wir unter \(R(\theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) wie oben eine rationale Funktion der \(\theta\) mit Koeffizienten aus \(\mathfrak{K}\). Ist der Wert von \(R(\theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) eine bereits in \(\mathfrak{K}\) enthaltene Zahl \(c\), so sagt man, es bestehe für die \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\) die „rationale Gleichung in \(\mathfrak{K}\)“:
\[\EqKey{or-eq-1073-3}R(\theta_1,\theta_2,\cdots,\theta_n)=c.\tag{3}\]
Da \(c\) durch die Transformationen der \(\mathfrak{G}_m\) in sich übergeführt wird, während die \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_m\Sic{119}\) die Permutationen der Galoisschen Gruppe erfahren, so folgt aus dem zweiten Satze von \Go{or-f-FR1-370}{S. 370} sofort: \emph{Jede rationale Gleichung in \(\mathfrak{K}\), die für \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\) zutrifft, geht wieder in eine gültige Gleichung über, falls man die \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\) einer beliebigen Permutation der Galoisschen Gruppe \(\mathfrak{G}_m\) unterwirft.} Umgekehrt gilt der Satz: \emph{Ein rationaler Ausdruck \(R(\theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) mit einem endlichen Zahlwerte, der sich gegenüber den Permutationen der Galoisschen Gruppe \(\mathfrak{G}_m\) nicht ändert, stellt eine Zahl aus \(\mathfrak{K}\) dar.} Es ist nämlich \(R(\theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) eine Zahl aus \((\mathfrak{K},\eta)\), die nur mit sich selbst konjugiert ist, also \(\mathfrak{K}\) angehört. Sind die als „rational bekannt“ geltenden Zahlen diejenigen von \(\mathfrak{K}\), so kann man auch sagen: \emph{Ein rationaler Ausdruck \(R(\theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) der Wurzeln von \(f(z)=0\), der seinen Wert gegenüber den Permutationen der Galoisschen Gruppe nicht ändert, ist „rational bekannt“.}

Der erste dieser drei Sätze gestattet folgende Umkehrung: \emph{Eine Permutation der \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\), die „jede“ zwischen den \(\theta\) bestehende rationale Gleichung in \(\mathfrak{K}\) wieder in eine gültige Gleichung überführt, ist in der Galoisschen Gruppe \(\mathfrak{G}_m\) enthalten, so daß diese \(\mathfrak{G}_m\) auch als Gruppe aller Permutationen der Wurzeln \(\theta\) von \(f(z)=0\) erklärt werden kann, bei denen „alle“ für die \(\theta\) bestehenden rationalen Gleichungen \Go{or-eq-1073-3}{(3)} wieder in gültige Gleichungen übergehen.} Man kann nämlich mittels rationaler ganzer Zahlen \(\gamma\) eine Zahl:
\[\EqKey{or-eq-1074-4}\eta=\gamma_1\theta_1+\gamma_2\theta_2+\cdots+\gamma_n\theta_n\tag{4}\]
so wählen, daß alle \(n!\) Zahlen \(\eta_1=\eta\), \(\eta_2\), \(\eta_3\), \(\cdots\), die aus \Go{or-eq-1074-4}{(4)} durch die \(n!\) verschiedenen Permutationen der \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\) hervorgehen, durchweg verschiedene Werte haben (vgl. \Go{or-f-FR1-361}{S. 361} ff.). In der Reihe \(\eta_1\), \(\eta_2\), \(\cdots\) mögen die \(m\) in \((\mathfrak{K},\eta)\) mit \(\eta=\eta_1\) konjugierten Zahlen an erster Stelle stehen. Sie gehen aus \Go{or-eq-1074-4}{(4)} durch die Permutationen der Galoisschen Gruppe \(\mathfrak{G}_m\) hervor, während der Rest von den nicht in der \(\mathfrak{G}_m\) enthaltenen \((n!-m)\) Permutationen herrührt\Fn{Es gelte \(m<n!\), da für \(m=n!\) der zu beweisende Satz selbstverständlich ist.}. Ist \(F(Z)=0\) die zur Zahl \Go{or-eq-1074-4}{(4)} gehörende Galoissche Resolvente von \(f(z)=0\), so gilt:
\[\EqKey{or-eq-1074-5}F(\eta_1)=0,\quad F(\eta_2)=0,\quad\cdots,\quad F(\eta_m)=0\tag{5}\] \NFolio{FR1}{374}sowie andererseits:
\[\EqKey{or-eq-1074-6}F(\eta_{m+1})\neq 0,\quad F(\eta_{m+2})\neq 0,\quad\cdots,\quad F(\eta_{n!})\neq 0,\tag{6}\]
da die Gleichung \(m^{\text{ten}}\) Grades \(F(Z)=0\) nur die \(m\) Wurzeln \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_m\) hat und durch die von diesen verschiedenen Zahlen \(\eta_{m+1}\), \(\cdots\), \(\eta_{n!}\) nicht erfüllt wird. Trägt man in \(F(\eta_1)=0\) für \(\eta_1=\eta\) den Ausdruck \Go{or-eq-1074-4}{(4)} in den \(\theta\) ein, so folgt:
\[F(\gamma_1\theta_1+\gamma_2\theta_2+\cdots+\gamma_n\theta_n)=0\]
als eine für die \(\theta\) gültige rationale Gleichung in \(\mathfrak{K}\). Wenn nun diese Gleichung durch eine Permutation der \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\) wieder in eine richtige Gleichung:
\[F(\gamma_1\theta_i+\gamma_2\theta_k+\cdots+\gamma_n\theta_l)=0\]
übergeführt werden soll, so kann es sich zufolge \Go{or-eq-1074-5}{(5)} und \Go{or-eq-1074-6}{(6)} nur um eine der \(m\) ersten Permutationen handeln, die den Übergängen von \(\eta_1\) zu den konjugierten Zahlen \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_m\) entsprechen. Die fragliche Permutation gehört also tatsächlich der Galoisschen Gruppe \(\mathfrak{G}_m\) an.

\Head{\SecKey{3.4-s9}\HeadMark{3.4-h1075}{§ 9. Imprimitive Gleichungen}§ 9. Imprimitive Gleichungen.}
Die Gleichung \(f(z)=0\) sei in \(\mathfrak{K}\) irreduzibel, so daß ihre Galoissche Gruppe \(\mathfrak{G}_m\) transitiv ist. Es sei nun der durch Adjunktion der einzelnen Wurzel \(\theta\) zu \(\mathfrak{K}\) entstehende Körper \((\mathfrak{K},\theta)\) im Sinne von \Go{or-f-FR1-365}{S. 365} imprimitiv und \(\zeta=R(\theta)\) eine nicht in \(\mathfrak{K}\) enthaltene imprimitive Zahl aus \((\mathfrak{K},\theta)\), so daß:
\[\mathfrak{K}<(\mathfrak{K},\zeta)<(\mathfrak{K},\theta)\]
gilt. Es möge in diesem Falle auch \(f(z)=0\) als eine „\emph{imprimitive Gleichung}“ bezeichnet werden. Die \(n\) mit \(\zeta\) konjugierten Zahlen sind zu je \(\mu\) einander gleich und stellen nur \(\nu\) verschiedene Zahlen dar; dabei ist \(\mu\) ein von \(1\) und \(n\) verschiedener Teiler der Zahl \(n\), und es gilt \(n=\mu\cdot\nu\) (vgl. auch \Go{or-f-FR1-337}{S. 337} ff.). Wir ordnen die \(n\) mit \(\theta\) konjugierten Zahlen dementsprechend in \(\nu\) Zeilen zu je \(\mu\) Zahlen:
\[\EqKey{or-eq-1076-1}\left\{\begin{matrix}\theta_1, & \theta_2, & \cdots, & \theta_\mu, \\ \theta_{\mu+1}, & \theta_{\mu+2}, & \cdots, & \theta_{2\mu}, \\ \theta_{2\mu+1}, & \theta_{2\mu+2}, & \cdots, & \theta_{3\mu}, \\ \hdotsfor{4}\end{matrix}\right.\tag{1}\]
in der Art an, daß die \(\theta\) der \(i^{\text{ten}}\) Zeile, an Stelle von \(\theta\) in \(\zeta=R(\theta)\) eingesetzt, übereinstimmend die mit \(\zeta\) konjugierte Zahl \(\zeta_i\) liefern. Für irgend zwei Zahlen \(\theta_\alpha\) und \(\theta_\beta\) gilt dann:
\[\EqKey{or-eq-1076-2}R(\theta_\alpha)=R(\theta_\beta)\text{ oder }R(\theta_\alpha)\neq R(\theta_\beta),\tag{2}\]
je nachdem \(\theta_\alpha\) und \(\theta_\beta\) in der gleichen Zeile \Go{or-eq-1076-1}{(1)} oder in verschiedenen Zeilen stehen. Nach den Sätzen von \Go{or-3.4-s8}{§ 8} geht nun bei einer Permutation der Galoisschen Gruppe \(\mathfrak{G}_m\) aus einer Gleichung \Go{or-eq-1076-2}{(2)} stets wieder eine Gleichung und aus einer Ungleichung \Go{or-eq-1076-2}{(2)} eine Ungleichung hervor. Die Zeilenanordnung \Go{or-eq-1076-1}{(1)} ist also gegenüber der \(\mathfrak{G}_m\) in der Art invariant, daß bei ihren \NFolio{FR1}{375}Permutationen die Zeilen \Go{or-eq-1076-1}{(1)}, abgesehen von ihrer Anordnung sowie von der Anordnung der Zahlen in der einzelnen Zeile, erhalten bleiben. Nach der Erklärung von \Go{or-f-FR1-337}{S. 337} folgt: \emph{Die Galoissche Gruppe \(\mathfrak{G}_m\) der imprimitiven Gleichung \(f(z)=0\) ist eine „imprimitive Gruppe“, und die Zeilen \Go{or-eq-1076-1}{(1)} liefern die „Systeme der Imprimitivität“.}

Hieran schließt sich folgende Betrachtung über die Lösung der imprimitiven Gleichung \(f(z)=0\). Man verstehe unter:
\[\EqKey{or-eq-1077-3}\sigma=R(\theta_1,\theta_2,\cdots,\theta_\mu)\tag{3}\]
irgend eine rationale symmetrische Funktion der \(\theta\) der ersten Zeile \Go{or-eq-1076-1}{(1)} mit Koeffizienten aus \(\mathfrak{K}\). Indem man die \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_\mu\) in \(R\) durch die \(\theta\) der \(i^{\text{ten}}\) Zeile ersetzt, trete an Stelle von \(\sigma=\sigma_1\) der Wert \(\sigma_i\). Man hat dann in \(\sigma_1=\sigma\), \(\sigma_2\), \(\cdots\), \(\sigma_\nu\) ein System von Zahlen, die sich gegenüber den Permutationen der \(\mathfrak{G}_m\) genau so permutieren, wie die \(\zeta_1\), \(\zeta_2\), \(\cdots\), \(\zeta_\nu\). Die in \(\mathfrak{K}\) irreduzibele Gleichung \(\nu^{\text{ten}}\) Grades, deren Wurzeln \(\zeta_1\), \(\zeta_2\), \(\cdots\), \(\zeta_\nu\) sind, sei wie \Go{or-f-FR1-364}{S. 364} durch \(h(w)=0\) bezeichnet. Man bilde dann den Ausdruck \((\nu-1)^{\text{ten}}\) Grades in \(w\):
\[\EqKey{or-eq-1077-4}\frac{h(w)}{w-\zeta_1}\sigma_1+\frac{h(w)}{w-\zeta_2}\sigma_2+\cdots+\frac{h(w)}{w-\zeta_\nu}\sigma_\nu=H(w),\tag{4}\]
dessen Koeffizienten sich rational in \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\) mit Koeffizienten aus \(\mathfrak{K}\) darstellen. Bei Ausübung irgend einer Permutation der \(\mathfrak{G}_m\) erfahren aber, wie bemerkt, die \(\sigma_1\), \(\sigma_2\), \(\cdots\), \(\sigma_\nu\) die gleiche Permutation wie die \(\zeta_1\), \(\zeta_2\), \(\cdots\), \(\zeta_\nu\), so daß \(H(w)\) in sich übergeführt wird. Die Koeffizienten von \(H(w)\) sind also Zahlen des Körpers \(\mathfrak{K}\), und \(H(w)\) ist eine Funktion \((\nu-1)^{\text{ten}}\) Grades in \(\mathfrak{K}\). Setzt man \(w=\zeta=\zeta_1\) in \Go{or-eq-1077-4}{(4)} ein, so folgt:
\[\sigma=\frac{H(\zeta)}{h'(\zeta)},\tag{5}\]
wo \(h'(\zeta)\neq 0\) ist. \emph{Also gehört jede durch einen rationalen symmetrischen Ausdruck \Go{or-eq-1077-3}{(3)} gegebene Zahl \(\sigma\) dem die Bedingung \(\mathfrak{K}<(\mathfrak{K},\zeta)<(\mathfrak{K},\theta)\) erfüllenden Körper \((\mathfrak{K},\zeta)\) an.}

Bildet man daraufhin die Gleichung \(\mu^{\text{ten}}\) Grades:
\[g(z)=(z-\theta_1)(z-\theta_2)\cdots(z-\theta_\mu)=0,\tag{6}\]
so sind deren Koeffizienten Zahlen des Körpers \((\mathfrak{K},\zeta)\). Übrigens ist einleuchtend, daß sich die durchgeführte Betrachtung auf alle mit \((\mathfrak{K},\zeta)\) konjugierten Körper \((\mathfrak{K},\zeta_i)\) übertragen läßt. Im Falle der imprimitiven Gleichung \(f(z)=0\) kann man den Lösungsprozeß in zwei Schritte zerlegen: \emph{Man löst zunächst die Gleichung \(\nu^{\text{ten}}\) Grades \(h(w)=0\) in \(\mathfrak{K}\) und gewinnt mittels der Adjunktionen ihrer Wurzeln zu \(\mathfrak{K}\) die \(\nu\) Körper \((\mathfrak{K},\zeta_i)\); für die Wurzeln \(\theta\) der \(i^{\text{ten}}\) Zeile \Go{or-eq-1076-1}{(1)} besteht dann eine weiter zu lösende Gleichung \(\mu^{\text{ten}}\) Grades in \((\mathfrak{K},\zeta_i)\).}

Die vorstehende Betrachtung ist umkehrbar. Wir gehen von einer in \(\mathfrak{K}\) irreduzibelen Gleichung mit einer imprimitiven Galoisschen Gruppe \(\mathfrak{G}_m\) \NFolio{FR1}{376}aus, deren Systeme der Imprimitivität wir in der Gestalt \Go{or-eq-1076-1}{(1)} anschreiben. Man bilde mit einer Variablen \(z\) folgende \(\nu\) Funktionen:
\[\EqKey{or-eq-1079-7}\left\{\begin{matrix}g_1(z)=(z-\theta_1)(z-\theta_2)(z-\theta_3)\cdots(z-\theta_\mu), \\ g_2(z)=(z-\theta_{\mu+1})(z-\theta_{\mu+2})\cdots(z-\theta_{2\mu}), \\ g_3(z)=(z-\theta_{2\mu+1})(z-\theta_{2\mu+2})\cdots(z-\theta_{3\mu}), \\ \hdotsfor{1}\end{matrix}\right.\tag{7}\]
deren erste auch kurz \(g(z)\) genannt werden möge, und von denen keine zwei identisch sind. Es läßt sich dann, wie man auf Grund des Satzes von \Go{or-f-FR1-96}{S. 96} in üblicher Art zeigt, \(z\) als rationale ganze Zahl \(\gamma\) so wählen, daß die \(\nu\) Funktionswerte:
\[\EqKey{or-eq-1079-8}\zeta_1=g_1(\gamma),\quad\zeta_2=g_2(\gamma),\quad\cdots,\quad\zeta_\nu=g_\nu(\gamma),\tag{8}\]
die Zahlen des Galoisschen Körpers \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) sind, durchweg verschieden ausfallen. Da wir in \Go{or-eq-1076-1}{(1)} die Systeme der Imprimitivität der \(\mathfrak{G}_m\) vor uns haben, so werden sich die Zahlen \Go{or-eq-1079-8}{(8)} bei Ausübung der Permutationen der \(\mathfrak{G}_m\) selbst nur unter sich permutieren. Daraus folgt, daß die mittels einer Variablen \(w\) angesetzte ganze Funktion:
\[h(w)=(w-\zeta_1)(w-\zeta_2)\cdots(w-\zeta_\nu)\]
in ausmultiplizierter Gestalt:
\[h(w)=w^\nu+c_1w^{\nu-1}+c_2w^{\nu-2}+\cdots+c_\nu\tag{9}\]
Koeffizienten \(c\) aus \(\mathfrak{K}\) hat. Dabei besteht der Satz: \emph{Die Gleichung \(h(w)=0\) ist eine in \(\mathfrak{K}\) irreduzibele Gleichung.} Anderenfalls würde nämlich \(\zeta_1\) einer Gleichung:
\[\EqKey{or-eq-1079-10}\zeta^{\nu'}+c_1'\zeta^{\nu'-1}+c_2'\zeta^{\nu'-2}+\cdots+c_{\nu'}'=0\tag{10}\]
eines Grades \(\nu'<\nu\) mit Koeffizienten \(c'\) aus \(\mathfrak{K}\) genügen. Trägt man für \(\zeta=\zeta_1\) den Ausdruck \Go{or-eq-1079-8}{(8)} ein, so entsteht eine für die \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_\mu\) gültige Gleichung. In der „transitiven“ \(\mathfrak{G}_m\) gibt es nun eine Permutation, die die erste Zeile \Go{or-eq-1076-1}{(1)} in eine beliebige, etwa \(i^{\text{te}}\), überführt. Sie ersetzt \(\zeta\) durch \(\zeta_i\), und da die zwischen den \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_\mu\) gewonnene Relation wieder eine richtige Gleichung liefert, so wird die Gleichung \Go{or-eq-1079-10}{(10)} durch alle \(\nu\) verschiedenen Zahlen \Go{or-eq-1079-8}{(8)} befriedigt, so daß \(\nu'<\nu\) unmöglich ist.

Wir bilden, wie in \Go{or-eq-1077-3}{(3)}, irgend eine rationale symmetrische Funktion \(\sigma\) der \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_\mu\) mit Koeffizienten aus \(\mathfrak{K}\) und stellen den \(\nu\) Zeilen \Go{or-eq-1076-1}{(1)} entsprechend sogleich das System der \(\nu\) Ausdrücke \(\sigma_1=\sigma\), \(\sigma_2\), \(\cdots\), \(\sigma_\nu\) wie oben her. Gegenüber den Permutationen der \(\mathfrak{G}_m\) erfahren die \(\sigma\), die wieder Zahlen des Galoisschen Körpers \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) sind, genau dieselben Permutationen wie die \(\zeta_1\), \(\zeta_2\), \(\cdots\), \(\zeta_\nu\). Unter Wiederholung der an den Ansatz \Go{or-eq-1077-4}{(4)} angeschlossenen Überlegung finden wir, daß auch hier die Zahl \(\sigma\) dem Körper \((\mathfrak{K},\zeta)\) angehört. Multipliziert man nun die \(\mu\) Linearfaktoren der ersten Funktion \Go{or-eq-1079-7}{(7)} aus, so entsteht eine ganze Funktion \(\mu^{\text{ten}}\) Grades, deren Koeffizienten solche symmetrische Funktionen \(\sigma\), also Zahlen aus \((\mathfrak{K},\zeta)\) sind. Die durch Nullsetzen dieser Funktion entstehende Gleichung schreiben wir dieserhalb:
\[\EqKey{or-eq-1080-11}g(z,\zeta)=0\text{ oder }g(z,\zeta_1)=0;\tag{11}\] \NFolio{FR1}{377}sie hat die Wurzeln \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_\mu\). Setzen wir irgend eines dieser \(\theta\) in \Go{or-eq-1080-11}{(11)} ein, so ist \(g(\theta,\zeta)=0\) eine gültige Gleichung zwischen Zahlen des Galoisschen Körpers. Sie geht durch Ausübung einer Permutation der \(\mathfrak{G}_m\), die die erste Zeile \Go{or-eq-1076-1}{(1)} in eine beliebige, etwa \(i^{\text{te}}\), überführt, in die Gleichung:
\[\EqKey{or-eq-1080-12}g(z,\zeta_i)=0\tag{12}\]
über, wo \(z\) jede Zahl \(\theta\) der \(i^{\text{ten}}\) Zeile \Go{or-eq-1076-1}{(1)} bedeuten darf. \emph{In \Go{or-eq-1080-12}{(12)} haben wir also die Gleichung \(\mu^{\text{ten}}\) Grades für die Zahlen \(\theta\) der \(i^{\text{ten}}\) Zeile.}

Die Zahl \(\theta=\theta_1\) steht in der ersten Zeile \Go{or-eq-1076-1}{(1)}, die Zahlen der übrigen Zeilen sind von \(\theta\) verschieden. Hieraus folgt:
\[g(\theta,\zeta)=0,\quad g(\theta,\zeta_2)\neq 0,\quad g(\theta,\zeta_3)\neq 0,\quad\cdots,\quad g(\theta,\zeta_\nu)\neq 0.\]
Die in \(w\) auf den Grad \((\nu-1)\) ansteigende Gleichung \(g(\theta,w)=0\) hat demnach mit der Gleichung \(h(w)=0\) eine und nur eine Wurzel, nämlich \(w=\zeta\) gemein. Der größte gemeinsame Faktor \((w-\zeta)\) der beiden Funktionen \(g(\theta,w)\) und \(h(w)\) von \(w\) berechnet sich aber aus ihnen durch einen rationalen Divisionsprozeß, so daß sich \(\zeta\) als rationale Funktion von \(\theta\) mit Koeffizienten aus \(\mathfrak{K}\) darstellen läßt. Damit haben wir die Umkehrung des oben bewiesenen Satzes gewonnen: \emph{Die Zahl \(\zeta\) gehört bereits dem Körper \((\mathfrak{K},\theta)\) an, und zwar wegen \(1<\nu<n\) als imprimitive Zahl: Ist die Galoissche Gruppe \(\mathfrak{G}_m\) der irreduzibelen Gleichung \(f(z)=0\) imprimitiv, so ist auch der Körper \((\mathfrak{K},\theta)\) imprimitiv, und die Lösung der Gleichung \(f(z)=0\) läßt sich in die oben beschriebenen zwei Schritte zerlegen.}

Wir schließen hieran die folgende, für die Fortsetzung der Untersuchung grundlegende Betrachtung: Nach \Go{or-f-FR1-337}{S. 337} enthält die Galoissche Gruppe \(\mathfrak{G}_m\) einen intransitiven Teiler \(\mathfrak{G}_\lambda\) einer dem Intervall \(\mu\leqq\lambda<m\) angehörenden Ordnung \(\lambda\), bestehend aus allen Permutationen \(T_0=1\), \(T_1\), \(\cdots\), \(T_{\lambda-1}\) der \(\mathfrak{G}_m\), die die erste Zeile \Go{or-eq-1076-1}{(1)} in sich transformieren. In \(\zeta\) haben wir eine Zahl des Galoisschen Körpers vor uns, die bei den von \(\mathfrak{G}_\lambda\) gelieferten Transformationen des Körpers in sich stets nur in sich selbst übergeführt wird. Sie ist die Wurzel einer in \(\mathfrak{K}\) irreduzibelen Gleichung \(\nu^{\text{ten}}\) Grades \(h(w)=0\). Nach Berechnung von \(\zeta\) und Adjunktion zu \(\mathfrak{K}\) wird \(f(z)\) im Körper \((\mathfrak{K},\zeta)\) reduzibel und gestattet die Abspaltung eines Faktors \(g(z)\) mit Koeffizienten des Körpers \((\mathfrak{K},\zeta)\), dessen Wurzeln \(\theta_1=\theta\), \(\theta_2\), \(\cdots\), \(\theta_\mu\) sind.

Um diese Verhältnisse in ihrer allgemeinen Bedeutung zu erfassen, lassen wir zunächst aus formalen Gründen, den Darlegungen am Schlusse von \Go{or-3.4-s6}{§ 6} (\Go{or-f-FR1-368}{S. 368}) folgend, die \emph{Galoissche Resolvente} \(F(Z)=0\) an Stelle der Gleichung \(f(z)=0\) treten. Die Galoissche Gruppe \(\mathfrak{G}_m\) nimmt alsdann die Gestalt der einfach transitiven Gruppe der Permutationen der \(\eta\) an. Als „rational bekannt“ gelten zunächst nur die Zahlen des Körpers \(\mathfrak{K}\), gesucht wird „eine“ Wurzel \(\eta\) von \(F(Z)=0\). Wir fragen, wie der Prozeß der Berechnung von \(\eta\) systematisch in einzelne einfachste Schritte zerlegt werden kann. Die Zahlen von \(\mathfrak{K}\) werden durch alle Permutationen der \(\mathfrak{G}_m\) in sich übergeführt, sie sind „invariant“ gegenüber der gesamten \(\mathfrak{G}_m\). Die gesuchte Zahl \(\eta\) ist invariant nur gegenüber dem Normalteiler \(\mathfrak{G}_1\) \NFolio{FR1}{378}erster Ordnung. Die \emph{Kompositionsreihe} der \(\mathfrak{G}_m\) (vgl. \Go{or-f-FR1-279}{S. 279} ff.) wird uns, wie wir sehen werden, mit einer Kette größter Normalteiler versehen, deren zugehörige Zahlen schrittweise durch Lösung einer Kette von Gleichungen auseinander zu berechnen sein werden. Die Einzelauflösungen dieser Gleichungen werden die einfachsten Schritte sein, in die die Lösung von \(F(Z)=0\) und damit von \(f(z)=0\) zerlegbar ist.

\Head{\SecKey{3.4-s10}\HeadMark{3.4-h1084}{§ 10. Teiler der Galoisschen Gruppe G\_m und zugehörige Zahlen}§ 10. Teiler der Galoisschen Gruppe \(\mathfrak{G}_m\) und zugehörige Zahlen.}
Wie soeben bemerkt wurde, sollen sich die nächsten Überlegungen an die Galoissche Resolvente \(F(Z)=0\) der ursprünglich vorgelegten Gleichung \(f(z)=0\) anschließen. Der Galoissche Körper wird also in der Gestalt \((\mathfrak{K},\eta)\) benutzt und die Galoissche Gruppe in der Gestalt einer einfach transitiven Permutationsgruppe \(\mathfrak{G}_m\) des Grades \(m\) der Zahlen \(\eta_1=\eta\), \(\eta_2\), \(\cdots\), \(\eta_m\). Irgend eine Zahl \(\zeta\) des Körpers \((\mathfrak{K},\eta)\) ist in einer und nur einer Art als rationale ganze Funktion \((m-1)^{\text{ten}}\) Grades von \(\eta\) mit Koeffizienten \(c\) aus \(\mathfrak{K}\) darstellbar. Die \(m\) mit \(\zeta\) konjugierten Zahlen sind zu je \(\mu\) einander gleich (vgl. \Go{or-f-FR1-364}{S. 364}), wo \(\mu\) ein Teiler von \(m\) ist, unter Einschluß von \(\mu=m\) und \(\mu=1\). Für \(\mu=m\) ist \(\zeta\) schon in \(\mathfrak{K}\) enthalten, für \(\mu=1\) ist \(\zeta\) eine primitive Zahl von \((\mathfrak{K},\eta)\).

Die Zahl \(\zeta\) geht durch die \(m\) Permutationen der \(\mathfrak{G}_m\) in ihre konjugierten Zahlen über. Unter diesen Permutationen treten also gewisse \(\mu\), die wir \(T_0=1\), \(T_1\), \(\cdots\), \(T_{\mu-1}\) nennen, auf, die \(\zeta=\zeta_1\) in sich überführen. Diese \(\mu\) Permutationen bilden in der \(\mathfrak{G}_m\) einen Teiler \(\mathfrak{G}_\mu\) der Ordnung \(\mu\), dessen Index \(\frac{m}{\mu}=t\) die bisher mit \(\nu\) bezeichnete ganze Zahl ist. Wir nennen \(\mathfrak{G}_\mu\) „\emph{den zur Zahl \(\zeta\) gehörenden Teiler der \(\mathfrak{G}_m\)}“ und umgekehrt \(\zeta\) „\emph{eine zum Teiler \(\mathfrak{G}_\mu\) gehörende Zahl}“. Zu einer Zahl \(\zeta\) von \(\mathfrak{K}\) gehört dann die \(\mathfrak{G}_m\) selbst als Teiler, zu einer primitiven Zahl des Körpers \((\mathfrak{K},\eta)\) aber die \(\mathfrak{G}_1\).

Ein System von Nebengruppen des Teilers \(\mathfrak{G}_\mu\) sei durch:
\[\EqKey{or-eq-1087-1}\mathfrak{G}_\mu,\quad V_1\cdot\mathfrak{G}_\mu,\quad V_2\cdot\mathfrak{G}_\mu,\quad\cdots,\quad V_{t-1}\cdot\mathfrak{G}_\mu\tag{1}\]
gegeben. Die Permutationen der Nebengruppe \(V_{i-1}\cdot\mathfrak{G}_\mu\) führen \(\zeta\) in eine und dieselbe konjugierte Zahl \(\zeta_i\) über; allen \(t\) Nebengruppen \Go{or-eq-1087-1}{(1)} entsprechen auf diese Weise die \(t(=\nu)\) verschiedenen konjugierten Zahlen \(\zeta_1=\zeta\), \(\zeta_2\), \(\cdots\), \(\zeta_t\). Zur Zahl \(\zeta_i\) ihrerseits gehört der mit \(\mathfrak{G}_\mu\) konjugierte Teiler \(V_{i-1}\cdot\mathfrak{G}_\mu\cdot V_{i-1}^{-1}\). Natürlich brauchen die \(t\) mit \(\mathfrak{G}_\mu\) konjugierten Teiler:
\[\EqKey{or-eq-1087-2}\mathfrak{G}_\mu,\quad V_1\cdot\mathfrak{G}_\mu\cdot V_1^{-1},\quad V_2\cdot\mathfrak{G}_\mu\cdot V_2^{-1},\quad\cdots,\quad V_{t-1}\cdot\mathfrak{G}_\mu\cdot V_{t-1}^{-1},\tag{2}\]
die in dieser Art den \(t\) konjugierten Zahlen \(\zeta=\zeta_1\), \(\zeta_2\), \(\cdots\), \(\zeta_t\) entsprechen, keineswegs alle voneinander verschieden zu sein.

Grundlegend ist nun der folgende Satz: \emph{Zu jedem Teiler \(\mathfrak{G}_\mu\) von \(\mathfrak{G}_m\) gibt es im Körper \((\mathfrak{K},\eta)\) unendlich viele zugehörige Zahlen; ist \(\zeta\) irgend eine dieser Zahlen, so ist jede andere, sowie überhaupt jede Zahl, die zu einem \(\mathfrak{G}_\mu\) enthaltenden Teiler gehört, im Körper \((\mathfrak{K},\zeta)\) enthalten und also rational} \NFolio{FR1}{379}\emph{in \(\zeta\) mit Koeffizienten aus \(\mathfrak{K}\) darstellbar}\Fn{Dieser Satz wird nach \Sp{Lagrange} benannt; vgl. dessen „Réflexions sur la résolution algébrique des équations“, Abhandlg. der Berliner Akademie von 1770 und 1771. In allgemeiner Fassung ist der Satz allerdings erst von \Sp{Galois} aufgestellt.}. Für \(\mu=m\) ist der Satz selbstverständlich, für \(\mu=1\) ist er \Go{or-f-FR1-365}{S. 365} bewiesen. Wir setzen also beim Beweise \(1<\mu<m\) voraus. Der Beweis ergibt sich aber vermöge einer schon öfter ausgeübten Überlegung, die wir in folgender Gestalt wiederholen:

Die mit \(\eta\) konjugierten Zahlen bezeichnen wir so, daß \(\eta=\eta_1\) durch die Permutationen des Teilers \(\mathfrak{G}_\mu\) in die in der ersten Zeile \Go{or-eq-1089-3}{(3)} stehenden Zahlen \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_m\Sic{120}\) übergeht, während diese ganze Zeile durch die Permutation \(V_i\) in die Zeile \(\eta_{i\mu+1}\), \(\eta_{i\mu+2}\), \(\cdots\), \(\eta_{(i+1)\mu}\) übergeführt wird:
\[\EqKey{or-eq-1089-3}\left\{\begin{matrix}\eta_1, & \eta_2, & \cdots, & \eta_\mu, \\ \eta_{\mu+1}, & \eta_{\mu+2}, & \cdots, & \eta_{2\mu}, \\ \eta_{2\mu+1}, & \eta_{2\mu+2}, & \cdots, & \eta_{3\mu}, \\ \hdotsfor{4}\end{matrix}\right.\tag{3}\]
Man bilde die \(\mu\) symmetrischen Grundfunktionen \(\sigma_1^{(i)}\), \(\sigma_2^{(i)}\), \(\cdots\), \(\sigma_\mu^{(i)}\) der in der Zeile \(\eta_{i\mu+1}\), \(\eta_{i\mu+2}\), \(\cdots\) stehenden \(\eta\) und gewinnt so \(t\) neue Zahlenreihen:
\[\EqKey{or-eq-1089-4}\left\{\begin{matrix}\sigma_1, & \sigma_2, & \cdots, & \sigma_\mu, \\ \sigma_1', & \sigma_2', & \cdots, & \sigma_\mu', \\ \sigma_1'', & \sigma_2'', & \cdots, & \sigma_\mu'', \\ \hdotsfor{4}\end{matrix}\right.\tag{4}\]
von denen keine zwei einander gleich sind, da sonst die \(\eta\) der beiden entsprechenden Zeilen \Go{or-eq-1089-3}{(3)}, von der Anordnung abgesehen, übereinstimmen würden. Nach dem Satze von \Go{or-f-FR1-96}{S. 96} läßt sich demnach zufolge einer schon oft ausgeübten Überlegung auf unendlich viele Arten ein System von \(\mu\) ganzen Zahlen \(\gamma_1\), \(\gamma_2\), \(\cdots\), \(\gamma_\mu\) so wählen, daß die \(t\) Zahlen von \((\mathfrak{K},\eta)\):
\[\EqKey{or-eq-1089-5}\gamma_1\sigma_1+\gamma_2\sigma_2+\cdots+\gamma_\mu\sigma_\mu,\quad\gamma_1\sigma_1'+\gamma_2\sigma_2'+\cdots+\gamma_\mu\sigma_\mu',\quad\cdots\tag{5}\]
durchweg voneinander verschieden sind. Die erste dieser Zahlen gehört zum Teiler \(\mathfrak{G}_\mu\). Die Permutationen der \(\mathfrak{G}_\mu\) vertauschen nämlich die \(\eta\) der ersten Zeile \Go{or-eq-1089-3}{(3)} nur unter sich und lassen demnach die \(\sigma\) der ersten Zeile \Go{or-eq-1089-4}{(4)} unverändert. Die übrigen Zahlen \Go{or-eq-1089-5}{(5)} gehen aus der ersten durch die Permutationen \(V_1\), \(V_2\), \(\cdots\), \(V_{t-1}\) hervor und sind also die mit der ersten konjugierten Zahlen. In:
\[\zeta=\gamma_1\sigma_1+\gamma_2\sigma_2+\cdots+\gamma_\mu\sigma_\mu\tag{6}\]
haben wir eine zum Teiler \(\mathfrak{G}_\mu\) gehörende Zahl gewonnen. Die mittels einer Variablen \(w\) angesetzte Funktion:
\[g(w)=(w-\zeta_1)(w-\zeta_2)\cdots(w-\zeta_t)\tag{7}\]
liefert, nach abfallenden Potenzen von \(w\) geordnet, eine Funktion in \(\mathfrak{K}\) vom Grade \(t\), die nach \Go{or-f-FR1-364}{S. 364} im Körper \(\mathfrak{K}\) irreduzibel ist.

\NFolio{FR1}{380}Es sei nun \(\zeta'\) irgend eine Zahl aus \((\mathfrak{K},\eta)\), die durch die Permutationen des Teilers \(\mathfrak{G}_\mu\) in sich übergeführt wird; sie gehört dann entweder auch zum Teiler \(\mathfrak{G}_\mu\) oder zu einem \(\mathfrak{G}_\mu\) in sich enthaltenden Teiler. Durch \(1\), \(V_1\), \(V_2\), \(\cdots\), \(V_{t-1}\) werde \(\zeta'=\zeta_1'\) in die Zahlen \(\zeta_1'\), \(\zeta_2'\), \(\cdots\), \(\zeta_t'\) übergeführt, die also nicht alle verschieden zu sein brauchen. Durch Division von \(g(w)\) mit \((w-\zeta_1)\) stellt man fest, daß:
\[\EqKey{or-eq-1090-8}\frac{g(w)}{w-\zeta}\cdot\zeta'=\frac{g(w)}{w-\zeta_1}\cdot\zeta_1'\tag{8}\]
eine Funktion des Grades \((t-1)\) von \(w\) ist, deren Koeffizienten Zahlen aus \((\mathfrak{K},\eta)\) sind, die alle durch die Permutationen des Teilers \(\mathfrak{G}_\mu\) in sich übergeführt werden. Durch die Permutationen \(1\), \(V_1\), \(V_2\), \(\cdots\), \(V_{t-1}\) geht die Funktion \Go{or-eq-1090-8}{(8)} in die \(t\) „konjugierten Funktionen“:
\[\EqKey{or-eq-1090-9}\frac{g(w)}{w-\zeta_1}\cdot\zeta_1',\quad\frac{g(w)}{w-\zeta_2}\cdot\zeta_2',\quad\cdots,\quad\frac{g(w)}{w-\zeta_t}\cdot\zeta_t'\tag{9}\]
über, die sich bei Ausübung irgendwelcher Permutationen der \(\mathfrak{G}_m\) untereinander permutieren. Die Summe der Funktionen \Go{or-eq-1090-9}{(9)} bleibt demnach bei allen Permutationen der \(\mathfrak{G}_m\) unverändert und erweist sich also als eine „Funktion in \(\mathfrak{K}\)“ vom Grade \((t-1)\):
\[\frac{g(w)}{w-\zeta_1}\cdot\zeta_1'+\frac{g(w)}{w-\zeta_2}\cdot\zeta_2'+\cdots+\frac{g(w)}{w-\zeta_t}\cdot\zeta_t'=h(w).\tag{10}\]
Wie üblich gewinnt man hieraus für \(w=\zeta_1=\zeta\):
\[\zeta'=\frac{h(\zeta)}{g'(\zeta)},\tag{11}\]
so daß \(\zeta'\) in der Tat dem Körper \((\mathfrak{K},\zeta)\) angehört. Damit ist der aufgestellte Satz bewiesen.

Man kann den Satz auch im Anschluß an die ursprünglich vorgelegte Gleichung \(n^{\text{ten}}\) Grades \(f(z)=0\) aussprechen. Der Galoissche Körper ist dann in der Gestalt \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) zu erklären, und die \(\mathfrak{G}_m\) ist die als Galoissche Gruppe der Gleichung erklärte Permutationsgruppe \(\mathfrak{G}_m\) der \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\). Nach \Sp{Kronecker} bezeichnet man eine Zahl des Galoisschen Körpers, d. h. einen rationalen Ausdruck \(R(\theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) mit Koeffizienten aus \(\mathfrak{K}\), als eine „\emph{natürliche Irrationalität}“ der Gleichung \(f(z)=0\), während man eine beim Auflösungsprozeß der Gleichung \(f(z)=0\) etwa zu benutzende Zahl, die dem Körper \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) nicht angehört, eine „\emph{akzessorische Irrationalität}“ der Gleichung nennt.

Der oben bewiesene Satz betrifft die natürlichen Irrationalitäten und die ihnen zugehörigen Teiler \(\mathfrak{G}_\mu\). Man kann ihn auch in folgender Gestalt aussprechen: \emph{Zu jedem Teiler \(\mathfrak{G}_\mu\) der Galoisschen Gruppe \(\mathfrak{G}_m\) der Gleichung \(f(z)=0\) gibt es unendlich viele zugehörige natürliche Irrationalitäten; in einer unter ihnen ist jede andere, sowie jede natürliche Irrationalität, die zu einem \(\mathfrak{G}_\mu\) umfassenden Teiler gehört, rational mit Koeffizienten aus \(\mathfrak{K}\) darstellbar.}

\NFolio{FR1}{381}\Head{\SecKey{3.4-s11}\HeadMark{3.4-h1093}{§ 11. System der Resolventen einer Gleichung f(z) = 0}§ 11. System der Resolventen einer Gleichung \(f(z)=0\).}
Es sei:
\[\EqKey{or-eq-1094-1}\zeta=c_0+c_1\eta+c_2\eta^2+\cdots+c_{m-1}\eta^{m-1}\tag{1}\]
irgend eine Zahl des Körpers \((\mathfrak{K},\eta)\). Ersetzt man in dem rechts stehenden Ausdrucke \(\eta=\eta_1\) der Reihe nach durch alle Wurzeln von \(F(Z)=0\), so gewinnt man im ganzen \(m\) Ausdrücke, die den \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_m\) zugeordnet sind, und die gegenüber den Permutationen der \(\eta\) genau die gleichen Permutationen erfahren. Ist die Zahl \Go{or-eq-1094-1}{(1)} eine primitive im Körper \((\mathfrak{K},\eta)\), so liefern die fraglichen \(m\) Ausdrücke die \(m\) in diesem Falle durchweg verschiedenen mit \(\zeta=\zeta_1\) konjugierten Zahlen. Die \(m\) Permutationen der \(\zeta\) sind dann gleichfalls verschieden und bilden eine einfach transitive Gruppe \(\mathfrak{G}_m\), die ein neuer Ausdruck für die Gruppe der Transformationen des Galoisschen Körpers in sich ist. Gehört \(\zeta\) zu einem Teiler \(\mathfrak{G}_\mu\) von \(\mathfrak{G}_m\) mit \(\mu>1\), so handelt es sich um eine imprimitive Zahl, und man hat dann \(t=\frac{m}{\mu}\) verschiedene konjugierte Zahlen \(\zeta=\zeta_1\), \(\zeta_2\), \(\cdots\), \(\zeta_t\). Der \emph{Grad} der Permutationen der \(\zeta\) reduziert sich demnach von \(m\) auf \(t\). Auch die Anzahl der verschiedenen Permutationen der \(\zeta\) und damit die Ordnung ihrer Gruppe kann kleiner als \(m\) sein. Die Feststellung der hierbei vorliegenden Verhältnisse liefert die im Mittelpunkte der Galoisschen Gleichungstheorie stehenden Sätze.

Die konjugierten Zahlen \(\zeta_1=\zeta\), \(\zeta_2\), \(\cdots\), \(\zeta_t\) waren die Wurzeln einer in \(\mathfrak{K}\) irreduzibelen Gleichung des Grades \(t\):
\[\EqKey{or-eq-1095-2}g(w)=w^t+b_1w^{t-1}+b_2w^{t-2}+\cdots+b_t=0,\tag{2}\]
deren \(\mu^{\text{te}}\) Potenz aus \(F(Z)=0\) vermöge der Tschirnhaustransformation:
\[w=c_0+c_1Z+c_2Z^2+\cdots+c_{m-1}Z^{m-1}\tag{3}\]
hervorgeht. Wir wollen jede Gleichung der Art \Go{or-eq-1095-2}{(2)} als eine „\emph{rationale Resolvente}“ der Gleichung \(f(z)=0\) bezeichnen, insofern ihre Wurzeln rationale Funktionen der \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\) mit Koeffizienten aus \(\mathfrak{K}\) sind. Die mit \(\mathfrak{G}_\mu\) konjugierten Teiler seien wieder durch \Go{or-eq-1087-2}{(2)}, \Go{or-f-FR1-378}{S. 378}, gegeben; zu ihnen gehören bzw. die \(t\) Wurzeln \(\zeta_1=\zeta\), \(\zeta_2\), \(\cdots\), \(\zeta_t\) der Resolvente \Go{or-eq-1095-2}{(2)}.

Der Durchschnitt der \(t\) Teiler \Go{or-eq-1087-2}{(2)}, \Go{or-f-FR1-378}{S. 378}:
\[\mathfrak{D}\left(\mathfrak{G}_\mu,V_1\cdot\mathfrak{G}_\mu\cdot V_1^{-1},\cdots,V_{t-1}\cdot\mathfrak{G}_\mu\cdot V_{t-1}^{-1}\right)=\mathfrak{G}_\lambda\tag{4}\]
ist ein \emph{Normalteiler} der \(\mathfrak{G}_m\), dessen Ordnung \(\lambda\) dem Intervall \(1\leqq\lambda\leqq\mu\) angehört. \(\mathfrak{G}_\lambda\) besteht aus allen Permutationen der \(\mathfrak{G}_m\), die jede einzelne der \(t\) Zahlen \(\zeta_1\), \(\zeta_2\), \(\cdots\), \(\zeta_t\) in sich selbst überführen. Ein System von Nebengruppen des Teilers \(\mathfrak{G}_\lambda\) sei:
\[\EqKey{or-eq-1096-5}\mathfrak{G}_\lambda,\quad U_1\cdot\mathfrak{G}_\lambda,\quad U_2\cdot\mathfrak{G}_\lambda,\quad\cdots,\quad U_{m'-1}\cdot\mathfrak{G}_\lambda,\tag{5}\]
unter \(m'=\frac{m}{\lambda}\) den Index von \(\mathfrak{G}_\lambda\) als Teiler von \(\mathfrak{G}_m\) verstanden. Nach \Go{or-f-FR1-276}{S. 276} ist die zum Normalteiler \(\mathfrak{G}_\lambda\) \emph{komplementäre Gruppe}:
\[\mathfrak{G}_m/\mathfrak{G}_\lambda=\mathfrak{G}_{m'}'\tag{6}\] \NFolio{FR1}{382}eine aus den Nebengruppen \Go{or-eq-1096-5}{(5)} als Elementen bestehende Gruppe \(\mathfrak{G}_{m'}'\) der Ordnung \(m'\), die auf die \(\mathfrak{G}_m\) \(1\)-\(\lambda\)-deutig homomorph bezogen ist.

Da die \(\mathfrak{G}_\lambda\) aus allen Permutationen der \(\mathfrak{G}_m\) besteht, die jede der \(t\) Zahlen \(\zeta\) in sich überführen, so bewirken zwei Permutationen aus der gleichen Nebengruppe \(U_i\cdot\mathfrak{G}_\lambda\) eine und dieselbe, etwa \(S_i'\) zu nennende Permutation der \(\zeta\). Zwei Permutationen aus verschiedenen Nebengruppen \(U_i\cdot\mathfrak{G}_\lambda\) und \(U_k\cdot\mathfrak{G}_\lambda\) liefern aber verschiedene Permutationen \(S_i'\) und \(S_k'\) der \(t\) Zahlen \(\zeta\). Wären nämlich diese \(S_i'\), \(S_k'\) gleich, so wäre \(U_k^{-1}\cdot U_i\) in \(\mathfrak{G}_\lambda\) enthalten. Die Permutationen der \(\zeta\) sind also den \(m'\) Nebengruppen \Go{or-eq-1096-5}{(5)} eindeutig zugeordnet und verhalten sich bei Zusammensetzung wie diese Nebengruppen. Es besteht also folgender Satz: \emph{Gegenüber den \(m\) Permutationen der Galoisschen Gruppe \(\mathfrak{G}_m\) erfahren die \(t\) Wurzeln \(\zeta_1\), \(\zeta_2\), \(\cdots\), \(\zeta_t\) der rationalen Resolvente \Go{or-eq-1095-2}{(2)} im ganzen \(m'\) Permutationen \(S_0'=1\), \(S_1'\), \(\cdots\), \(S_{m'-1}'\), die eine mit der komplementären Gruppe \(\mathfrak{G}_m/\mathfrak{G}_\lambda\) isomorphe und also auf die \(\mathfrak{G}_m\) \(1\)-\(\lambda\)-deutig homomorph bezogene Gruppe \(\mathfrak{G}_{m'}'\) bilden.}

Ist \(\lambda=1\) und also \(m'=m\), so ist die Permutationsgruppe \(\mathfrak{G}_{m'}'\) mit der \(\mathfrak{G}_m\) isomorph und stellt die „Galoissche Gruppe“ der Gleichung \Go{or-eq-1095-2}{(2)} dar. Die Gleichung \Go{or-eq-1095-2}{(2)} heißt dann eine „\emph{Totalresolvente}“. Der Körper \((\mathfrak{K},\penalty300 \zeta_1,\penalty300 \zeta_2,\penalty300 \cdots,\penalty300 \zeta_t)\) ist unser Galoisscher Körper \((\mathfrak{K},\eta)\), und mit der vollständigen Auflösung der Gleichung \Go{or-eq-1095-2}{(2)} ist auch die von \(f(z)=0\) geleistet. Ist hingegen \(\lambda>1\), so heißt die Gleichung \Go{or-eq-1095-2}{(2)} eine „\emph{Partialresolvente}“. Man bilde wieder für die Resolvente \Go{or-eq-1095-2}{(2)} den Galoisschen Körper:
\[\mathfrak{K}'=(\mathfrak{K},\zeta_1,\zeta_2,\cdots,\zeta_t),\tag{7}\]
den man mittels irgend einer zum Teiler \(\mathfrak{G}_\lambda\) gehörenden Zahl \(\eta'\) auch als Körper \(\mathfrak{K}'=(\mathfrak{K},\eta')\) darstellen kann: \emph{Diese Zahl \(\eta'\) genügt dann einer in \(\mathfrak{K}\) irreduzibelen „Normalgleichung“:}
\[\EqKey{or-eq-1098-8}G(W)=0\tag{8}\]
\emph{vom Grade \(m'\), die eine „Galoissche Resolvente“ der Gleichung \Go{or-eq-1095-2}{(2)} ist; die Gruppe \(\mathfrak{G}_{m'}'\) der Transformationen des Körpers \(\mathfrak{K}'\) in sich liefert in der Gestalt der Permutationsgruppe der \(S_0'=1\), \(S_1'\), \(\cdots\), \(S_{m'-1}'\) die „Galoissche Gruppe“ der Gleichung \Go{or-eq-1095-2}{(2)}.}

Der Teiler \(\mathfrak{G}_\lambda\) ist als Permutationsgruppe der \(\eta_1=\eta\), \(\eta_2\), \(\cdots\) intransitiv und besitzt \(m'\) Systeme der Intransitivität zu je \(\lambda\) Zahlen \(\eta\). Ein beliebiges dieser Systeme sei \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_\lambda\). Die symmetrischen Grundfunktionen dieser \(\lambda\) Zahlen \(\eta\) gehören zur \(\mathfrak{G}_\lambda\) und sind also Zahlen des Körpers \(\mathfrak{K}'=(\mathfrak{K},\eta')\). Die \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_\lambda\) sind demnach die Wurzeln einer Gleichung:
\[H(Z)=(Z-\eta_1)(Z-\eta_2)\cdots(Z-\eta_\lambda)=0,\tag{9}\]
die nach abfallenden Potenzen von \(Z\) geordnet eine „Gleichung in \(\mathfrak{K}'\)“ darstellt, die in diesem Körper irreduzibel ist. Ist nämlich \(h(Z,\eta')\) der in \((\mathfrak{K},\eta')\) irreduzibele Bestandteil von \(H(Z)\) mit der Wurzel \(\eta_1\), so besteht zwischen \(\eta_1\) und \(\eta'\) die Gleichung \(h(\eta_1,\eta')=0\) mit Koeffizienten aus \(\mathfrak{K}\). Sie bleibt bei den Permutationen der \(\mathfrak{G}_m\), also insbesondere bei denen der \(\mathfrak{G}_\lambda\) richtig. Diese Permutationen führen \(\eta_1\) in \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_\lambda\) über, \(\eta'\) aber in sich. Also gelten auch die Gleichungen \(h(\eta_2,\eta')=0\), \(\cdots\), \(h(\eta_\lambda,\eta')=0\), \NFolio{FR1}{383}d. h. \(h(Z,\eta')\) ist in \(Z\) vom Grade \(\lambda\) und demnach mit \(H(Z)\) identisch. Übrigens führen die Permutationen der einzelnen zu \(\mathfrak{G}_\lambda\) gehörenden Nebengruppe die Zahl \(\eta'\) in eine ihrer konjugierten Zahlen über, das System \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_\lambda\) aber in eines der \(m'\) Systeme der Intransitivität des Teilers \(\mathfrak{G}_\lambda\). Damit ist folgender Satz gewonnen: \emph{In dem nach Adjunktion von \(\eta'\) zu \(\mathfrak{K}\) entstehenden Körper \(\mathfrak{K}'=(\mathfrak{K},\eta')\) ist die ursprüngliche Galoissche Resolvente \(F(Z)=0\) reduzibel und zerfällt in \(m'\) irreduzibele Gleichungen in \(\mathfrak{K}'\) vom Grade \(\lambda\), deren einzelne \(H(Z)=0\) je eines der \(m'\) genannten Systeme der Intransitivität von \(\mathfrak{G}_\lambda\) zum System der Wurzeln hat; aus einer Gleichung \(H(Z)=0\) gehen die übrigen hervor, indem man die in den Koeffizienten von \(H(Z)\) auftretende Zahl \(\eta'\) durch ihre konjugierten Zahlen ersetzt.}

Die einzelne in \(\mathfrak{K}'\) irreduzibele Gleichung \(\lambda^{\text{ten}}\) Grades \(H(Z)=0\) liefert \((\mathfrak{K}',\penalty300 \eta_1,\penalty300 \eta_2,\penalty300 \cdots,\penalty300 \eta_\lambda)\) als Galoisschen Körper, der natürlich mit \((\mathfrak{K},\eta)\) identisch und auch als Körper \((\mathfrak{K}',\eta_1)\) erklärbar ist. Die \(\lambda\) Transformationen dieses Körpers in sich werden gewonnen, indem man \(\eta_1\) der Reihe nach durch \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_\lambda\) ersetzt. Man gelangt dabei zu den \(\lambda\) Permutationen der \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_\lambda\), die vom Teiler \(\mathfrak{G}_\lambda\) für dieses System der Intransitivität geliefert werden. In dieser Gestalt einer Permutationsgruppe \(\lambda^{\text{ten}}\) Grades ist dann die \(\mathfrak{G}_\lambda\) wieder einfach transitiv: \emph{Die einzelne in \(\mathfrak{K}'\) irreduzibele Gleichung \(\lambda^{\text{ten}}\) Grades \(H(Z)=0\) ist eine Normalgleichung, deren Galoissche Gruppe die als Permutationsgruppe \(\lambda^{\text{ten}}\) Grades geschriebene Gruppe \(\mathfrak{G}_\lambda\) ist.}

Die Aufgabe der Berechnung der Wurzeln der Resolvente \Go{or-eq-1095-2}{(2)} ist durch die vorstehende Entwicklung ersetzt durch die Aufgabe, die Normalgleichung \Go{or-eq-1098-8}{(8)} zu lösen, wobei die Auffindung einer Wurzel genügt, mit der alle übrigen rational bekannt sind. Statt bei der am Anfang des Paragraphen aufgeworfenen Frage an ein System konjugierter Teiler \(\mathfrak{G}_\mu\), \(V_1\cdot\mathfrak{G}_\mu\cdot V_1^{-1}\), \(\cdots\) anzuknüpfen, erscheint es ausreichend, nur mit Normalteilern \(\mathfrak{G}_\lambda\) zu arbeiten. Die gefundenen Ergebnisse, die die Galoissche Theorie begründen, fassen wir nochmals in folgender Gestalt zusammen: \emph{Ist \(\mathfrak{G}_\lambda\) ein Normalteiler der Galoisschen Gruppe \(\mathfrak{G}_m\), so genügt eine zu \(\mathfrak{G}_\lambda\) gehörende natürliche Irrationalität \(\eta'\) von \(f(z)=0\) einer in \(\mathfrak{K}\) irreduzibelen Normalgleichung \Go{or-eq-1098-8}{(8)} des Grades \(m'=\frac{m}{\lambda}\), deren Galoissche Gruppe durch das Komplement \(\mathfrak{G}_m/\mathfrak{G}_\lambda\) von \(\mathfrak{G}_\lambda\) geliefert wird; nach Adjunktion von \(\eta'\) zu \(\mathfrak{K}\) wird die ursprüngliche Galoissche Resolvente \(F(Z)=0\) im Körper \(\mathfrak{K}'=(\mathfrak{K},\eta')\) reduzibel und liefert nach Zerlegung \(m'\) in \(\mathfrak{K}'\) irreduzibele, innerhalb \((\mathfrak{K},\eta)\) „konjugierte“ Gleichungen \(\lambda^{\text{ten}}\) Grades \(H(Z)=0\), die wieder „Normalgleichungen“ sind, und für deren einzelne \(\mathfrak{G}_\lambda\) die Galoissche Gruppe liefert.}

\Head{\SecKey{3.4-s12}\HeadMark{3.4-h1102}{§ 12. Auflösungsprozeß einer Gleichung f(z) = 0}§ 12. Auflösungsprozeß einer Gleichung \(f(z)=0\).}
Ist eine Gleichung \(n^{\text{ten}}\) Grades:
\[\EqKey{or-eq-1103-1}f(z)=z^n+a_1z^{n-1}+a_2z^{n-2}+\cdots+a_n=0\tag{1}\]
zu lösen, so denken wir als Körper \(\mathfrak{K}\) den durch die Koeffizienten der Gleichung festgelegten Körper:
\[\EqKey{or-eq-1103-2}\mathfrak{K}=(\mathfrak{R},a_1,a_2,\cdots,a_n)\tag{2}\] \NFolio{FR1}{384}zugrunde gelegt, wo \(\mathfrak{R}\) der „rationale Körper“ ist. Im Körper \(\mathfrak{K}\) sei die Gleichung \Go{or-eq-1103-1}{(1)} als irreduzibel vorausgesetzt, da man anderenfalls die Betrachtung an einen irreduzibelen Faktor von \(f(z)\) anknüpfen kann. Die vollständige Lösung der Gleichung \Go{or-eq-1103-1}{(1)}, d. h. die Berechnung aller Wurzeln \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\) dieser Gleichung läuft auf die Auflösung einer zugehörigen Galoisschen Resolvente \(F(z)=0\) hinaus, wobei die Berechnung „einer“ Wurzel \(\eta\) dieser Resolvente hinreichend ist. Man hat in der Tat in \((\mathfrak{K},\eta)\) den am wenigsten umfassenden Zahlkörper, in dem alle Wurzeln \(\theta\) rational bekannt sind.

Der Übergang von \(\mathfrak{K}\) zu \((\mathfrak{K},\eta)\) ist zerlegbar in eine Reihe einfachster Schritte, die durch die Sätze des vorigen Paragraphen sowie durch die \Go{or-f-FR1-280}{S. 280} ff. entwickelten Sätze über die Kompositionsreihe der Galoisschen Gruppe \(\mathfrak{G}_m\) vorgezeichnet ist. Diese \(\mathfrak{G}_m\) besitze nämlich die Kompositionsreihe:
\[\EqKey{or-eq-1104-3}\mathfrak{G}_m,\quad\mathfrak{G}_{m_1},\quad\mathfrak{G}_{m_2},\quad\cdots,\quad\mathfrak{G}_1\tag{3}\]
und als zugehörige Indexreihe:
\[\frac{m}{m_1}=t_1,\quad\frac{m_1}{m_2}=t_2,\quad\frac{m_2}{m_3}=t_3,\quad\cdots,\tag{4}\]
wobei das Produkt der Indizes \(t_1\cdot t_2\cdot t_3\cdots=m\) ist. Die Komplemente der einzelnen Gruppen \Go{or-eq-1104-3}{(3)} jeweils bezüglich der voraufgehenden:
\[\mathfrak{G}_m/\mathfrak{G}_{m_1}=\mathfrak{G}_{t_1},\quad\mathfrak{G}_{m_1}/\mathfrak{G}_{m_2}=\mathfrak{G}_{t_2},\quad\cdots\tag{5}\]
sind \emph{einfache Gruppen}, d. h. keine der Gruppen \(\mathfrak{G}_t\) enthält einen Normalteiler (außer \(\mathfrak{G}_t\) und \(\mathfrak{G}_1\)).

Man wende nun den Schlußsatz von \Go{or-3.4-s11}{§ 11} an, indem man für die daselbst \(\mathfrak{G}_\lambda\) genannte Gruppe den „größten“ Normalteiler \(\mathfrak{G}_{m_1}\) einträgt. Die zugehörige Gleichung \Go{or-eq-1098-8}{(8)}, \Go{or-f-FR1-382}{S. 382}, werde jetzt durch \(G_1(w)=0\) bezeichnet; sie ist eine „Normalgleichung“ vom Grade \(t_1\) und der Galoisschen Gruppe \(\mathfrak{G}_{t_1}\), die einfach ist. Es genügt, „eine“ Wurzel \(\zeta_1\) dieser Gleichung zu bestimmen, deren Adjunktion zu \(\mathfrak{K}\) den Körper \(\mathfrak{K}_1=(\mathfrak{K},\zeta_1)\) liefere. In \(\mathfrak{K}_1\) ist die Galoissche Resolvente \(F(z)=0\) reduzibel, nämlich in \(t_1\) irreduzibele Gleichungen \(m_1^{\text{ten}}\) Grades zerfällbar. Eine beliebige unter ihnen sei \(F_1(z)=0\), die dann wieder eine Normalgleichung ist und \(\mathfrak{G}_{m_1}\) zur Galoisschen Gruppe besitzt. Da es genügt, „eine“ Lösung der ursprünglichen Normalgleichung zu berechnen, so ist es gestattet, die weitere Betrachtung auf die Lösung der Gleichung \(F_1(z)=0\) zu beschränken: \emph{Durch Lösung der Normalgleichung \(G_1(w)=0\) mit „einfacher“ Galoisscher Gruppe ist es gelungen, die Aufgabe der Berechnung einer Wurzel \(\eta\) der Normalgleichung \(F(z)=0\) \(m^{\text{ten}}\) Grades mit der Gruppe \(\mathfrak{G}_m\) zu reduzieren auf die Aufgabe der Berechnung einer Wurzel der Normalgleichung \(F_1(z)=0\) des verminderten Grades \(m_1\) und der Galoisschen Gruppe \(\mathfrak{G}_{m_1}\) der verminderten Ordnung \(m_1\).}

Man wiederholt nun die gleiche Überlegung, indem man in \(\mathfrak{G}_{m_1}\) den größten Normalteiler \(\mathfrak{G}_{m_2}\) aufgreift und in derselben Weise fortfährt. Nach einer endlichen Anzahl von Schritten gelangt man zur „Gruppe“ \(\mathfrak{G}_1\) \NFolio{FR1}{385}und damit zur Kenntnis der gewünschten Wurzel \(\eta\) von \(F(z)=0\): \emph{Die Aufsuchung einer Wurzel \(\eta\) von \(F(z)=0\) und damit die Lösung der vorgelegten Gleichung \(f(z)=0\) wird geleistet, indem man für die endliche Kette von Normalgleichungen:}
\[\EqKey{or-eq-1106-6}G_1(w)=0,\quad G_2(w)=0,\quad G_3(w)=0,\quad\cdots\tag{6}\]
\emph{mit den die Bedingung \(t_1\cdot t_2\cdot t_3\cdots=m\) erfüllenden Graden \(t_1\), \(t_2\), \(t_3\), \(\cdots\) je eine Wurzel \(\zeta_1\), \(\zeta_2\), \(\zeta_3\), \(\cdots\) berechnet; die einzelne Gleichung \(G_\nu(w)=0\) ist irreduzibel im Körper:}
\[\mathfrak{K}_{\nu-1}=(\mathfrak{K},\zeta_1,\zeta_2,\cdots,\zeta_{\nu-1})\tag{7}\]
\emph{und hat die „einfache“ Galoissche Gruppe \(\mathfrak{G}_{t_\nu}\). Ist die letzte Gruppe \(\mathfrak{G}_1\) der Reihe \Go{or-eq-1104-3}{(3)} erreicht, so liegt für die gesuchte Wurzel \(\eta\) eine „lineare“ Gleichung vor, d. h. \(\eta\) ist bekannt.}

Über die verschiedenen möglichen Kompositionsreihen einer \(\mathfrak{G}_m\) ist \Go{or-f-FR1-280}{S. 280} ein Satz ausgesprochen. Aus ihm folgt: \emph{Irgend eine andere Kompositionsreihe der Galoisschen Gruppe \(\mathfrak{G}_m\) unserer Gleichung \(f(z)=0\) liefert an Stelle von \Go{or-eq-1106-6}{(6)} eine Kette von Normalgleichungen, die der Anzahl nach sowie (abgesehen von der Reihenfolge) in den Graden und den Galoisschen Gruppen mit den Gleichungen \Go{or-eq-1106-6}{(6)} übereinstimmen.} Zwei isomorphe Gruppen gelten hierbei als gleich. Damit haben wir die abschließenden Sätze der Galoisschen Gleichungstheorie erreicht.

Der entwickelten Auffassung entsprechend besteht der Prozeß der Lösung der Gleichung \Go{or-eq-1103-1}{(1)} im wesentlichen darin, daß man zu dem in \Go{or-eq-1103-2}{(2)} gegebenen Körper \(\mathfrak{K}\) eine oder mehrere solche Zahlen adjungiert, daß in dem erweiterten Körper die Funktion \(f(z)\) oder auch die linke Seite \(F(z)\) der Galoisschen Resolvente in lineare Faktoren zerfällbar wird. Jede solche Zahl heißt, insofern sie dem durch den Körper \(\mathfrak{K}\) gegebenen „Rationalitätsbereiche“ nicht angehört, eine „Irrationalität“ (vgl. \Go{or-f-FR1-380}{S. 380}). Zur Lösung von \(f(z)=0\) ist die Adjunktion solcher Irrationalitäten notwendig und hinreichend, daß der erweiterte Körper der Galoissche Körper von \(f(z)=0\) wird. Der Prozeß der Lösung ist in einzelne Schritte zerlegbar. Einen Teil der Aufgabe erledigen wir dadurch, daß wir eine Adjunktion vornehmen, die irgend eine Zerfällung (wenn auch noch nicht in lineare Faktoren) der in \(\mathfrak{K}\) irreduzibelen Funktion \(F(z)\) ermöglicht. Dies geschehe durch Adjunktion einer Irrationalität \(\varepsilon\) oder mehrerer solcher \(\varepsilon\), \(\varepsilon'\), \(\cdots\). Im Körper \((\mathfrak{K},\penalty300 \varepsilon,\penalty300 \varepsilon',\penalty300 \cdots)\) gestatte \(F(z)=0\) die Abspaltung der Gleichung \(g(z)=0\). Die Koeffizienten von \(g(z)\) sind dann im Körper \((\mathfrak{K},\penalty300 \varepsilon,\penalty300 \varepsilon',\penalty300 \cdots)\), andererseits aber auch (als symmetrische Grundfunktionen gewisser Wurzeln \(\eta\) von \(F(z)=0\)) im Galoisschen Körper der Gleichung \(f(z)=0\) enthalten; sie gehören also dem größten gemeinsamen Teiler dieses Galoisschen Körpers und des Körpers \((\mathfrak{K},\penalty300 \varepsilon,\penalty300 \varepsilon',\penalty300 \cdots)\) an. Dieser gemeinsame Teiler ist selbst ein Körper, der als Teiler des Galoisschen Körpers bereits durch Adjunktion „\emph{natürlicher Irrationalitäten}“ von \(f(z)=0\) zu \(\mathfrak{K}\) herstellbar ist. Es besteht also der Satz: \emph{Jede mögliche Zerfällung der Gleichung \(F(z)=0\) ist allein schon durch Adjunktion „natürlicher Irrationalitäten“ erzielbar,} \NFolio{FR1}{386}\emph{so daß die Adjunktion „akzessorischer Irrationalitäten“, wenn sie sich aus praktischen Gründen empfehlen sollte, nur die Bedeutung haben kann, daß man mit ihrer Hilfe geeignete natürliche Irrationalitäten zur Zerfällung der Gleichung \(F(z)=0\) aufzubauen imstande ist.}

\Head{\SecKey{3.4-s13}\HeadMark{3.4-h1109}{§ 13. Begriff des Affektes einer Gleichung f(z) = 0}§ 13. Begriff des Affektes einer Gleichung \(f(z)=0\).}
Die Galoissche Gruppe einer Gleichung \(n^{\text{ten}}\) Grades \Go{or-eq-1103-1}{(1)}, \Go{or-f-FR1-383}{S. 383}, ist in ihrer Gestalt als Permutationsgruppe der Wurzeln \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\) ein Teiler der symmetrischen Gruppe \(\mathfrak{G}_{n!}\) aller \(n!\) Permutationen der \(\theta\), so daß die Ordnung \(m\) der Galoisschen Gruppe \(\mathfrak{G}_m\) ein Teiler der Zahl \(n!\) ist. Man sagt nach \Sp{Kronecker}, die Gleichung \(n^{\text{ten}}\) Grades \(f(z)=0\) habe einen „\emph{Affekt}“, wenn die Ordnung \(m\) der Galoisschen Gruppe ein \emph{echter} Teiler von \(n!\) ist; der ganzzahlige Quotient:
\[q=\frac{n!}{m}\tag{1}\]
heiße die „\emph{Höhe}“ des Affektes. Ist \(m=n!\) und also \(q=1\), so heißt die Gleichung \(f(z)=0\) „\emph{affektlos}“.

Von \Sp{Hilbert}\Fn{In der Arbeit „Über die Irreduzibilität ganzer rationaler Funktionen mit ganzzahligen Koeffizienten“, Journ. f. Math., Bd. 110 (1892).} ist der Satz bewiesen, \emph{daß es bei jedem \(n\) bereits unendlich viele Gleichungen \(f(z)=0\) mit rationalen Koeffizienten \(a_1\), \(a_2\), \(\cdots\), \(a_n\) gibt, die im zugehörigen Körper \Go{or-eq-1103-2}{(2)}, \Go{or-f-FR1-383}{S. 383}, der in diesem Falle der rationale Körper \(\mathfrak{R}\) selbst ist, affektlos sind und also die \(\mathfrak{G}_{n!}\) zur Galoisschen Gruppe haben.} Es ist sogar möglich, die \((n-1)\) ersten Koeffizienten \(a_1\), \(a_2\), \(\cdots\), \(a_{n-1}\) unter Einhaltung gewisser Vorschriften als rationale Zahlen willkürlich zu wählen, worauf für \(a_n\) immer noch unendlich viele rationale Zahlen derart eingesetzt werden können, daß \(f(z)\) eine im rationalen Körper affektlose Gleichung wird\Fn{\Sp{Hilbert} zeigt in der eben genannten Arbeit auch den weiteren Satz, daß es für jeden Grad \(n\) unendlich viele Gleichungen \(f(z)=0\) mit rationalen Koeffizienten gibt, deren Gruppe im rationalen Körper \(\mathfrak{R}\) die alternierende \(\mathfrak{G}_{\frac{1}{2}n!}\) ist.}.

Die Hilbertsche Betrachtung arbeitet zum Teil mit funktionentheoretischen Überlegungen, die hier nicht entwickelt werden können\Fn{Die Untersuchungsrichtung Hilberts ist späterhin erfolgreich von Fräulein E. \Sp{Noether} aufgenommen in der Abhandlung „Gleichungen mit vorgeschriebener Gruppe“, Math. Ann., Bd. 78 (1916). Es wird die Frage nach der Existenz von Gleichungen \(n^{\text{ten}}\) Grades mit beliebig vorgeschriebener Gruppe und bei Zugrundelegung irgend eines Körpers \(\mathfrak{K}\) behandelt.}. Indessen ist es \Sp{Weber}\Fn{Vgl. dessen Abhandlung „Zur Theorie der ganzzahligen algebraischen Gleichungen“ in den „Papers published by the american mathematical society“, Bd. I (Chicago congress papers), New York (1896).} gelungen, den fraglichen Satz wenigstens für Primzahlgrade \(n\) durch folgende fast ausschließlich algebraische Überlegung zu beweisen:

\NFolio{FR1}{387}Es wird zunächst ein schon von \Sp{Eisenstein}\Fn{In der Arbeit „Über die Irreduzibilität und einige andere Eigenschaften der Gleichungen, von denen die Teilung der ganzen Lemniskate abhängt“, Journ. f. Math., Bd. 39 (1850).} verwendeter Irreduzibilitätssatz festgestellt. Die ganze ganzzahlige Funktion beliebigen Grades \(n\):
\[\EqKey{or-eq-1113-2}g(z)=c_0z^n+c_1z^{n-1}+c_2z^{n-2}+\cdots+c_n\tag{2}\]
sei „ursprünglich“ oder „primitiv“\Fn{Vgl. S. 5. Es wird hier die Bezeichnung „ursprünglich“ vorgezogen, da die Bezeichnung „primitiv“ in den Entwicklungen des Textes einen anderen Sinn besitzt.}, d. h. die Koeffizienten haben keinen allen gemeinsamen Teiler. \emph{Gibt es irgend eine Primzahl \(p\), die zwar nicht in \(c_0\), aber in \(c_1\), \(c_2\), \(\cdots\), \(c_{n-1}\) aufgeht, so ist \(g(z)\) im rationalen Körper \(\mathfrak{R}\) sicher irreduzibel, falls auch \(c_n\) durch \(p\), aber nicht durch \(p^2\) teilbar ist.} Man nehme nämlich an, es gäbe eine Zerlegung von \(g(z)\):
\[g(z)=(\alpha_0z^\mu+\alpha_1z^{\mu-1}+\cdots+\alpha_\mu)(\beta_0z^\nu+\beta_1z^{\nu-1}+\cdots+\beta_\nu)\tag{3}\]
in zwei „Funktionen in \(\mathfrak{R}\)“, deren Grade \(\mu>0\), \(\nu>0\) seien. Nach \Go{or-f-FR1-6}{S. 6} dürfen wir beide Faktoren wieder als ganzzahlige „ursprüngliche“ Funktionen anschreiben. Dann ist zufolge \(c_n=\alpha_\mu\beta_\nu\) eine der beiden Zahlen \(\alpha_\mu\), \(\beta_\nu\), aber nicht die andere durch \(p\) teilbar. Es sei etwa \(\beta_\nu\equiv 0 \pmod{p}\). Da der zweite Faktor von \(g(z)\) ursprünglich ist, so gibt es in der Reihe der Zahlen \(\beta_\nu\), \(\beta_{\nu-1}\), \(\beta_{\nu-2}\), \(\cdots\) eine erste, etwa \(\beta_k\), die nicht durch \(p\) teilbar ist. Dann ist aber auch:
\[\beta_k\alpha_\mu+\beta_{k+1}\alpha_{\mu-1}+\beta_{k+2}\alpha_{\mu-2}+\cdots=c_{n-\nu+k}\]
nicht durch \(p\) teilbar. Es müßte also \(n-\nu+k=0\) und \(\nu-k=n\) sein, was aber nicht zutrifft, da schon \(\nu<n\) ist. Die Irreduzibilität von \(g(z)\) steht also fest.

Wir stellen weiter folgenden Satz auf: \emph{Man kann für jeden Grad \(n>2\)}\Fn{Die Fälle \(n=1\) und \(n=2\) erledigen sich bei den im Texte vorliegenden Fragen unmittelbar.} \emph{Gleichungen mit rationalen Zahlenkoeffizienten \(a\) bilden:}
\[\EqKey{or-eq-1114-4}f(z)=z^n+a_1z^{n-1}+a_2z^{n-2}+\cdots+a_n=0,\tag{4}\]
\emph{die \((n-2)\) reelle Wurzeln und ein Paar konjugiert komplexer Wurzeln haben, und die im rationalen Körper \(\mathfrak{R}\) irreduzibel sind.} Man wähle irgend zwei konjugiert komplexe Zahlen \(\theta_1\), \(\theta_2\) und \((n-2)\) „verschiedene“ reelle Zahlen \(\theta_3\), \(\theta_4\), \(\cdots\), \(\theta_n\) und bilde die Gleichung:
\[h(z)=(z-\theta_1)(z-\theta_2)(z-\theta_3)\cdots(z-\theta_n)=0,\]
die geordnet die Gestalt haben möge:
\[\EqKey{or-eq-1114-5}h(z)=z^n+b_1z^{n-1}+b_2z^{n-2}+\cdots+b_n=0.\tag{5}\]
Nach \Go{or-f-FR1-93}{S. 93} sind die Wurzeln „stetige“ Funktionen der Koeffizienten. Läßt man nur solche Änderungen der reellen Koeffizienten \(b\) zu, daß die Diskriminante der Gleichung \Go{or-eq-1114-5}{(5)} von \(0\) verschieden bleibt, so sind auch \NFolio{FR1}{388}nach der Änderung \(\theta_1\), \(\theta_2\) noch konjugiert komplex und \(\theta_3\), \(\theta_4\), \(\cdots\), \(\theta_n\) reell und verschieden, da eine Änderung in dieser Hinsicht nur nach vorhergehendem Zusammenfall zweier Wurzeln eintreten kann. Es läßt sich also eine positive Zahl \(\delta\) so klein wählen, daß, wenn wir die \(b_k\) unter Obacht auf \(|a_k-b_k|<\delta\) durch reelle Zahlen \(a_k\) ersetzen, auch die abgeänderte Gleichung \Go{or-eq-1114-4}{(4)} zwei konjugiert komplexe und \((n-2)\) verschiedene reelle Wurzeln hat. Man wähle nun eine Primzahl \(p\), setze \(\frac{\delta}{p}=\delta'\) und entnehme den Intervallen:
\[\frac{b_k}{p}-\delta'<\frac{d_k}{e_k}<\frac{b_k}{p}+\delta'\]
irgend \(n\) rationale Brüche \(\frac{d_1}{e_1}\), \(\frac{d_2}{e_2}\), \(\cdots\), \(\frac{d_n}{e_n}\), deren Zähler und Nenner nicht durch \(p\) teilbar sind. Die mit \(p\) multiplizierten Brüche liefern Zahlen \(a_k\) der vorgeschriebenen Intervalle. Ist \(c_0\) das gleichfalls durch \(p\) nicht teilbare kleinste gemeinschaftliche Vielfache der \(e_1\), \(e_2\), \(\cdots\), \(e_n\), so gilt:
\[a_1=\frac{c_1}{c_0},\quad a_2=\frac{c_2}{c_0},\quad\cdots,\quad a_n=\frac{c_n}{c_0},\]
wo die ganzen Zahlen \(c\) den an die Koeffizienten der ganzen Funktion \Go{or-eq-1113-2}{(2)} gestellten Bedingungen genügen. Die Gleichung \(g(z)=0\) hat aber, wie von der Gleichung \Go{or-eq-1114-4}{(4)} gefordert wurde, zwei konjugiert komplexe und \((n-2)\) reelle Wurzeln.

Es ist nun leicht zu zeigen, \emph{daß wenigstens immer dann, wenn \(n\) eine Primzahl ist, die hergestellte Gleichung \Go{or-eq-1114-4}{(4)} affektlos ist.} Wenn man nämlich zum Körper \((\mathfrak{R},\penalty300 a_1,\penalty300 a_2,\penalty300 \cdots,\penalty300 a_n)\), der der rationale Körper \(\mathfrak{R}\) selbst ist, die reellen Wurzeln \(\theta_3\), \(\theta_4\), \(\cdots\), \(\theta_n\) adjungiert, ist in \((\mathfrak{R},\penalty300 \theta_3,\penalty300 \theta_4,\penalty300 \cdots,\penalty300 \theta_n)\) der Galoissche Körper der Gleichung \Go{or-eq-1114-4}{(4)} noch nicht erreicht; denn die „komplexen“ Zahlen \(\theta_1\), \(\theta_2\) sind noch nicht in dem „reellen“ Körper \((\mathfrak{R},\penalty300 \theta_3,\penalty300 \theta_4,\penalty300 \cdots,\penalty300 \theta_n)\) enthalten. Es bleibt noch eine normale Hilfsgleichung \emph{zweiten} Grades zur Bestimmung der \(\theta_1\), \(\theta_2\) zu lösen, so daß wir in der Kompositionsreihe der Galoisschen Gruppe \(\mathfrak{G}_m\) der Gleichung \Go{or-eq-1114-4}{(4)} erst bis zum vorletzten Gliede, der Galoisschen Gruppe jener Gleichung zweiten Grades, gelangt sind. Diese Gruppe ist eine \(\mathfrak{G}_2\), bestehend aus der identischen Permutation und der Transposition \((\theta_1,\theta_2)\), welche letztere demnach auch unter den \(m\) Permutationen der Galoisschen Gruppe \(\mathfrak{G}_m\) auftritt. Da diese \(\mathfrak{G}_m\) transitiv ist, so ist sie nach einem Satze von \Go{or-f-FR1-345}{S. 345} entweder imprimitiv, oder sie ist die \(\mathfrak{G}_{n!}\). Der erste dieser beiden Fälle kann nicht eintreten, da \(n\) eine Primzahl ist (vgl. \Go{or-f-FR1-337}{S. 337}). Also ist die Galoissche Gruppe der Gleichung \Go{or-eq-1114-4}{(4)} in der Tat die \(\mathfrak{G}_{n!}\)\Fn{Der Beweis der Existenz unendlich vieler affektloser Gleichungen im rationalen Körper bei beliebigem Grade \(n\) ist mit algebraischen Methoden neuerdings von verschiedenen Autoren erfolgreich geführt. Einen besonders einfachen Gedankengang fand O. \Sp{Perron} in der Abhandlung „Über Gleichungen ohne Affekt“, Heidelberger Berichte von 1923. Die sonst noch in Betracht kommenden Arbeiten sind am Anfang dieser Abhandlung zusammengestellt.}.

\NFolio{FR1}{389}\Head{\SecKey{3.4-s14}\HeadMark{3.4-h1116}{§ 14. Allgemeine Gleichung nten Grades}§ 14. Allgemeine Gleichung \(n^{\text{ten}}\) Grades.}
Die entwickelte Darstellung der Galoisschen Theorie knüpfte an eine gegebene Gleichung mit „konstanten“ Koeffizienten an. Andere Darstellungen gehen von der Annahme aus, die Koeffizienten \(a_1\), \(a_2\), \(\cdots\), \(a_n\) der Gleichung seien wenigstens zunächst \(n\) unabhängige Variable\Fn{Man vgl. z. B. das Buch von E. \Sp{Netto}, „Substitutionentheorie und ihre Anwendung auf die Algebra“, Leipzig (1882). Die in \Go{or-3.4-s13}{§ 14}\Sic{121} genannten Untersuchungen von \Sp{Hilbert} und von E. \Sp{Noether} gehen von der Annahme aus, daß die Koeffizienten rationale Funktionen einer Anzahl unbestimmter Parameter sind mit numerischen Koeffizienten eines zugrunde zu legenden Zahlkörpers \(\mathfrak{K}\).}, wo dann auch die Wurzeln \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\) unabhängige Variable sind. Man spricht dann von der „\emph{allgemeinen}“ \emph{Gleichung \(n^{\text{ten}}\) Grades:}
\[\EqKey{or-eq-1117-1}f(z)=z^n+a_1z^{n-1}+a_2z^{n-2}+\cdots+a_n=0.\tag{1}\]
Der Körper:
\[\mathfrak{K}=(\mathfrak{R},a_1,a_2,\cdots,a_n)\tag{2}\]
ist dann nicht mehr ein Zahlenkörper, sondern ein „\emph{Funktionenkörper}“, bestehend aus allen rationalen Funktionen der \(a_1\), \(a_2\), \(\cdots\), \(a_n\) mit rationalen Zahlenkoeffizienten. Eine Wurzel \(\theta\) der Gleichung \Go{or-eq-1117-1}{(1)} wird zu einer „\emph{algebraischen Funktion}“ der \(n\) Argumente \(a\). Die Grundsätze der Galoisschen Theorie behalten für die allgemeine Gleichung \(n^{\text{ten}}\) Grades ihre Gültigkeit. Alle gruppentheoretischen Entwicklungen bleiben unberührt, da es gleichgültig ist, ob die Permutationen sich auf \(n\) konstante oder \(n\) variable Größen \(\theta\) beziehen. Der Galoissche Körper \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\), der auch als Körper \((\mathfrak{R},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) erklärt werden kann\Fn{Man wolle nur beachten, daß die \(a_1\), \(a_2\), \(\cdots\), \(a_n\) als symmetrische Grundfunktionen der \(\theta\) ohnehin im Körper \((\mathfrak{R},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) enthalten sind.}, ist wieder ein „Funktionenkörper“. In solchen Körpern tritt an die Stelle der „Gleichheit von Zahlen“ in Zahlkörpern der Begriff der „Gleichheit“, d. h. der „\emph{Identität}“ von Funktionen.

Man bilde nun mit \(n\) durchgängig verschiedenen rationalen ganzen Zahlen \(\gamma\) die Funktion:
\[\EqKey{or-eq-1118-3}\eta=\gamma_1\theta_1+\gamma_2\theta_2+\cdots+\gamma_n\theta_n\tag{3}\]
dieses Körpers. Sie geht bei den \(n!\) verschiedenen Permutationen der \(\theta\) in \(n!\) durchweg verschiedene Funktionen \(\eta_1=\eta\), \(\eta_2\), \(\eta_3\), \(\cdots\), \(\eta_{n!}\) über, die man auch dadurch herstellen kann, daß man die \(\theta\) unverändert läßt und die Zahlen \(\gamma_1\), \(\gamma_2\), \(\cdots\), \(\gamma_n\) allen \(n!\) Permutationen unterwirft. Die mittels einer weiteren Variablen \(Z\) angesetzte Gleichung:
\[F(Z)=(Z-\eta_1)(Z-\eta_2)\cdots(Z-\eta_{n!})=0\tag{4}\]
ergibt nach abfallenden Potenzen von \(Z\) geordnet auf Grund des Hauptsatzes über symmetrische Funktionen eine „\emph{Gleichung in \(\mathfrak{K}\)}“:
\[\EqKey{or-eq-1118-5}F(Z)=Z^{n!}+b_1Z^{n!-1}+b_2Z^{n!-2}+\cdots+b_{n!}=0.\tag{5}\] \NFolio{FR1}{390}\emph{Diese Gleichung ist, so lange die \(\theta\) unabhängige Variable bleiben, in \(\mathfrak{K}\) sicher irreduzibel.} Wäre nämlich \(F(Z)\) reduzibel, so sei \(\varphi(Z)\) ein den Grad \(n!\) nicht erreichender Teiler von \(F(Z)\) mit Koeffizienten aus \(\mathfrak{K}\), der die Funktion \(\eta\) zur Wurzel hat. Setzt man in die Gleichung \(\varphi(\eta)=0\) für \(\eta\) den Ausdruck \Go{or-eq-1118-3}{(3)} und für die Koeffizienten ihre Darstellungen in den \(a\), für diese sodann ihre Ausdrücke in den \(\theta\) ein, so ergibt sich eine für die „unabhängigen“ Variablen \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\) identisch gültige Gleichung. Sie muß also unverändert gültig bleiben, wenn man die \(\theta\) irgend einer der \(n!\) Permutationen unterwirft. Dabei bleiben die Koeffizienten von \(\varphi(\eta)\) als in den \(\theta\) symmetrisch unverändert, während \(\eta\) in jede der Funktionen \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{n!}\) überführbar ist. Die Gleichung \(\varphi(Z)=0\) hat also alle \(n!\) verschiedenen Funktionen \(\eta\) zu Wurzeln und besitzt der Annahme entgegen den Grad \(n!\). \emph{Die Gleichung \Go{or-eq-1118-5}{(5)} liefert demnach als irreduzibel eine Galoissche Resolvente der allgemeinen Gleichung \(n^{\text{ten}}\) Grades \(f(z)=0\), die die symmetrische Gruppe \(\mathfrak{G}_{n!}\) aller \(n!\) Permutationen der \(\theta\) zur Galoisschen Gruppe hat und demnach als „affektlos“ zu bezeichnen ist.}

Durch Übertragung der Entwicklungen von \Go{or-f-FR1-360}{S. 360} ff. zeigt man, daß der Galoissche Körper \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) auch durch Adjunktion der Zahl \Go{or-eq-1118-3}{(3)} zu \(\mathfrak{K}\) in der Gestalt \((\mathfrak{K},\eta)\) darstellbar ist. Es handelt sich um einen algebraischen Funktionenkörper \(n!^{\text{ten}}\) Grades in bezug auf \(\mathfrak{K}\), dessen einzelne Funktion \(\zeta\) auf eine und nur eine Art in der Gestalt:
\[\zeta=c_0+c_1\eta+c_2\eta^2+\cdots+c_{n!-1}\eta^{n!-1}\tag{6}\]
darstellbar ist, unter den \(c\) Größen des ursprünglichen Körpers \(\mathfrak{K}\) verstanden. Der Ersatz von \(\eta\) durch irgend eine Lösung der Gleichung \Go{or-eq-1118-5}{(5)} liefert eine Transformation von \((\mathfrak{K},\eta)\) in sich, und die gesamten \(n!\) Transformationen liefern als Permutationen der \(\theta\) geschrieben die Galoissche Gruppe \(\mathfrak{G}_{n!}\) der allgemeinen Gleichung \(n^{\text{ten}}\) Grades. Die einzigen für die Wurzeln \(\theta\) gültigen Gleichungen haben die Gestalt:
\[\Psi(\theta_1,\theta_2,\cdots,\theta_n)=R(a_1,a_2,\cdots,a_n),\tag{7}\]
wo links eine symmetrische Funktion der \(\theta\) und rechts ihr rationaler Ausdruck in den \(a\) steht. Sie geht durch jede Permutation der \(\mathfrak{G}_{n!}\) wieder in eine richtige Gleichung über. Ersetzt man die \(a_1\), \(a_2\), \(\cdots\), \(a_n\) durch ihre Ausdrücke in den \(\theta\), so geht die Relation natürlich in eine identische Gleichung für die \(\theta\) über.

Die Entwicklungen in \Go{or-3.4-s10}{§ 10} übertragen sich hier, ohne grundsätzlich in ihren Schlußweisen geändert zu werden, auf eine Lehre von den „\emph{einförmigen}“ und „\emph{mehrförmigen Funktionen}“ der \(\theta\) und ihren zugehörigen Gruppen \(\mathfrak{G}_\mu\). Es handelt sich dabei nur um rationale Funktionen \(\zeta(\theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) mit Koeffizienten aus \(\mathfrak{K}\), d. h. um Funktionen des Körpers \((\mathfrak{K},\eta)\). Alle Permutationen der \(\mathfrak{G}_{n!}\), die eine einzelne solche Funktion \(\zeta\) in sich transformieren, bilden einen Teiler \(\mathfrak{G}_\mu\) der \(\mathfrak{G}_{n!}\), der als „\emph{zur Funktion \(\zeta\) gehörig}“ bezeichnet wird; umgekehrt heißt \(\zeta\) „\emph{eine zum Teiler \(\mathfrak{G}_\mu\) gehörende Funktion}“. Ist \(t\) der Index des Teilers \(\mathfrak{G}_\mu\), gilt also \(\mu\cdot t=n!\), so geht \(\zeta\) durch die gesamten Permutationen der \(\mathfrak{G}_{n!}\) in \(t\) verschieden geformte \NFolio{FR1}{391}Funktionen über, die wieder einander „\emph{konjugiert}“ heißen. Die Funktion \(\zeta\) möge in diesem Falle als „\emph{\(t\)-förmig}“ bezeichnet werden. Die „einförmigen“ Funktionen sind natürlich die symmetrischen Funktionen der \(\theta\); die in \Go{or-eq-1118-3}{(3)} dargestellte Funktion ist \(n!\)-förmig. Andererseits ist z. B. die Funktion \(\zeta=\theta_1\) \(n\)-förmig und gehört zu dem Teiler \(\mathfrak{G}_{(n-1)!}\), der aus allen Permutationen der \(\theta_2\), \(\theta_3\), \(\cdots\), \(\theta_n\) besteht. Endlich ist z. B. \(\zeta=\theta_1+\theta_2\) eine \(\frac{1}{2}n(n-1)\)-förmige Funktion, die zu einer leicht näher zu charakterisierenden Gruppe \(\mathfrak{G}_{2(n-2)!}\) gehört; ihre verschiedenen Formen sind die Summen \((\theta_i+\theta_k)\) mit \(i\neq k\). Man wolle die Überlegungen des \Go{or-3.4-s10}{§ 10} im einzelnen wiederholen und gelangt insbesondere wieder zu dem Satze von \Sp{Lagrange}: \emph{Zu jedem Teiler \(\mathfrak{G}_\mu\) von \(\mathfrak{G}_{n!}\) gehören unendlich viele Funktionen; ist \(\zeta\) eine von ihnen, so ist jede andere sowie überhaupt jede Funktion, die zu einem die \(\mathfrak{G}_\mu\) enthaltenden Teiler gehört, im Körper \((\mathfrak{K},\zeta)\) enthalten, also rational durch \(\zeta\) mit Koeffizienten aus \(\mathfrak{K}\) darstellbar.} Dieser Satz bildet das wesentlichste Hlfsmittel\Sic{122} bei den weiteren Schlußweisen der Galoisschen Theorie.

Insbesondere entwickelt man mit dem Lagrangeschen Satze die Lehre vom \emph{Systeme der „rationalen Resolventen“} der Gleichung \(f(z)=0\) wie in \Go{or-3.4-s11}{§ 11}. Die Aufgabe der vollständigen Lösung der Gleichung \(f(z)=0\) wird wieder ersetzt durch die Aufgabe, eine Wurzel der Galoisschen Resolvente \(F(Z)=0\) zu finden. Sie ist eine „\emph{Normalgleichung}“, so daß mit der Gewinnung einer Wurzel \(\eta\) alle Wurzel\Sic{123} „rational bekannt“, d. h. im Funktionenkörper \((\mathfrak{K},\eta)\) enthalten sind. Wie die Aufgabe entsprechend dem Theoreme von \Go{or-f-FR1-383}{S. 383} in einzelne einfachere Schritte zerlegbar ist, lehrt die \emph{Kompositionsreihe} der Galoisschen Gruppe \(\mathfrak{G}_{n!}\). Diese aber besteht nach \Go{or-f-FR1-343}{S. 343} allein aus den drei Gliedern:
\[\mathfrak{G}_{n!},\quad\mathfrak{G}_{\frac{1}{2}n!},\quad\mathfrak{G}_1,\tag{8}\]
falls nicht der einzige Ausnahmefall \(n=4\) vorliegt, wo die Kompositionsreihe die fünf Glieder:
\[\mathfrak{G}_{24},\quad\mathfrak{G}_{12},\quad\mathfrak{G}_4,\quad\mathfrak{G}_2,\quad\mathfrak{G}_1\tag{9}\]
umfaßt\Fn{Die beiden niedersten Fälle \(n=1\) und \(n=2\) dürfen als ausgeschlossen gelten.}. Die alternierende Gruppe \(\mathfrak{G}_{\frac{1}{2}n!}\) war in der Tat eine „einfache“ Gruppe: \emph{Die Galoissche Theorie liefert also, wenn nicht der Fall \(n=4\) vorliegt, für die „allgemeine“ Gleichung \(n^{\text{ten}}\) Grades sowie für jede „affektlose“ Gleichung dieses Grades die nur geringfügige Ausbeute, daß die Lösung zerlegt werden kann in die Lösungen zweier Normalgleichungen mit „einfachen“ Galoisschen Gruppen, nämlich einer Gleichung zweiten Grades und einer Gleichung des Grades \(\frac{1}{2}n!\), deren Galoissche Gruppe der alternierenden Gruppe \(\mathfrak{G}_{\frac{1}{2}n!}\) isomorph ist.} Die Gleichung zweiten Grades hat als eine Wurzel eine „\emph{zweiförmige Funktion}“ der \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\), die zur alternierenden Gruppe \(\mathfrak{G}_{\frac{1}{2}n!}\) gehört. Die einfachste Funktion dieser Art ist das „\emph{Differenzenprodukt}“:
\[(\theta_1-\theta_2)(\theta_1-\theta_3)\cdots(\theta_1-\theta_n)(\theta_2-\theta_3)\cdots(\theta_{n-1}-\theta_n)\] \NFolio{FR1}{392}und damit die Quadratwurzel \(\sqrt{D}\) der Diskriminante \(D\) der Gleichung \(f(z)=0\). Die zu lösende Gleichung zweiten Grades ist also \(w^2=D\), wo man sich für \(D\) den rationalen Ausdruck der Diskriminante in den Koeffizienten \(a_1\), \(a_2\), \(\cdots\), \(a_n\) eingetragen zu denken hat.

Soll die Gleichung \(F(Z)=0\) im Körper \(\mathfrak{K}\) reduzibel sein, so können zufolge der obigen Überlegung die \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\) nicht mehr voneinander unabhängig sein. Die in \Go{or-eq-1118-3}{(3)} gegebene Wurzel \(\eta\) der Gleichung \Go{or-eq-1118-5}{(5)} möge dem in \(\mathfrak{K}\) irreduzibelen Bestandteile:
\[G(Z)=0\tag{10}\]
des Grades \(m\) der Gleichung \Go{or-eq-1118-5}{(5)} genügen, wo also jetzt \(m<n!\) sein soll. Der Galoissche Körper \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)=(\mathfrak{K},\penalty300 \eta)\) ist demnach jetzt ein in bezug auf \(\mathfrak{K}\) algebraischer Körper \(m^{\text{ten}}\) Grades, dessen einzelne Funktion \(\zeta\) in einer und nur einer Art in der Gestalt:
\[\EqKey{or-eq-1122-11}\zeta=c_0+c_1\eta+c_2\eta^2+\cdots+c_{m-1}\eta^{m-1}\tag{11}\]
mit Koeffizienten \(c\) aus \(\mathfrak{K}\) darstellbar ist. Über die Gruppe \(\mathfrak{G}_m\) der Transformationen dieses Körpers in sich gelten die Ausführungen von \Go{or-f-FR1-366}{S. 366} ff. Die einzelne Funktion \Go{or-eq-1122-11}{(11)} ist eine von \(m\) konjugierten (nicht notwendig verschiedenen) Funktionen, die bei den Transformationen der \(\mathfrak{G}_m\) untereinander permutiert werden. In ihrer Gestalt als Permutationsgruppe \(\mathfrak{G}_m\) der \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\) ist die \(\mathfrak{G}_m\) die Galoissche Gruppe der Gleichung \(f(z)=0\).

In dieser letzteren Gestalt ist die \(\mathfrak{G}_m\) ein echter Teiler der \(\mathfrak{G}_{n!}\) aller \(\theta\)-Permutationen des Index \(q\), wo \(q\) die Höhe des Affektes ist. Bilden wir irgend eine zur \(\mathfrak{G}_m\) gehörende, also \(q\)-förmige Funktion der \(\theta\) (in der nach dem Satze von Lagrange alle übrigen Funktionen dieser Art rational mit Koeffizienten von \(\mathfrak{K}\) darstellbar sind):
\[\zeta=\varphi(\theta_1,\theta_2,\cdots,\theta_n),\tag{12}\]
so haben wir damit eine Funktion des Körpers \((\mathfrak{K},\eta)\) gewonnen, die nur mit sich selbst konjugiert ist und also bereits eine Funktion \(c_0\) von \(\mathfrak{K}\) darstellt. Es besteht also eine Gleichung:
\[\EqKey{or-eq-1123-13}\varphi(\theta_1,\theta_2,\cdots,\theta_n)=c_0,\tag{13}\]
wo links eine Funktion steht, die gegenüber den \(n!\) Permutationen der \(\theta\) im ganzen \(q\) Gestalten annimmt und also wegen \(q>1\) nicht symmetrisch ist. Drückt man \(c_0\) und die in den Koeffizienten von \(\varphi\) auftretenden \(a_1\), \(a_2\), \(\cdots\), \(a_n\) durch die \(\theta\) aus (nämlich als symmetrische Funktionen der \(\theta\)), so ergibt sich aus \Go{or-eq-1123-13}{(13)} eine für die \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\) gültige, aber nicht in ihnen symmetrische Gleichung:
\[\EqKey{or-eq-1123-14}\Phi(\theta_1,\theta_2,\cdots,\theta_n)=0\tag{14}\]
mit rationalen Zahlenkoeffizienten, die nur gegenüber der \(\mathfrak{G}_m\), aber nicht bei Ausübung der übrigen Permutation\Sic{124} der \(\theta\) richtig bleibt. \emph{Die Gleichung \Go{or-eq-1123-14}{(14)} besteht also nicht identisch in den \(\theta\), sondern stellt eine die \(\theta\) aneinander bindende Beziehung dar}, auf deren Existenz wir bereits oben bei einer Gleichung \(f(z)=0\) mit „Affekt“ schlossen. Eine zur Gruppe \(\mathfrak{G}_m\) \NFolio{FR1}{393}gehörende Funktion \(\varphi(\theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) bezeichnet man im vorliegenden Falle als eine „\emph{Affektfunktion}“ der Gleichung \(f(z)=0\). Der „\emph{Affekt}“ der Gleichung \(f(z)=0\) kann also dahin charakterisiert werden, \emph{daß eine Affektfunktion, obschon sie in den \(\theta\) noch nicht symmetrisch ist, ihrem Wert nach gleich einer im Körper \(\mathfrak{K}\) auftretenden Funktion \(c_0\) ist.}

\Head{\SecKey{3.4-s15}\HeadMark{3.4-h1124}{§ 15. Lösung der allgemeinen Gleichung vierten Grades}§ 15. Lösung der allgemeinen Gleichung vierten Grades.}
Die allgemeine Gleichung vierten Grades ist nach \Go{or-f-FR1-391}{S. 391} die einzige unter den „allgemeinen Gleichungen“, deren Auflösungsprozeß auf eine Kette von mehr als zwei normalen Hilfsgleichungen führte, nämlich auf vier Normalgleichungen, von denen eine kubisch und drei quadratisch sind. Bei der näheren Darlegung der hier eintretenden Verhältnisse benutzen wir die Bezeichnungen von \Go{or-f-FR1-138}{S. 138} ff. der biquadratischen binären Form und ihrer Invarianten. Der Koeffizient \(a_0\) des ersten Gliedes werde indessen gleich \(1\) gesetzt, so daß die zu lösende Gleichung die Gestalt hat:
\[\EqKey{or-eq-1125-1}z^4+4a_1z^3+6a_2z^2+4a_3z+a_4=0;\tag{1}\]
auch mögen die Wurzeln wie in den voraufgehenden Entwicklungen \(\theta_1\), \(\theta_2\), \(\theta_3\), \(\theta_4\) genannt werden. Die drei „irrationalen Invarianten“ \(j_1\), \(j_2\), \(j_3\) sind dann durch:
\[\EqKey{or-eq-1125-2}j_1=(\theta_1-\theta_2)(\theta_3-\theta_4),\quad j_2=(\theta_1-\theta_3)(\theta_4-\theta_2),\quad j_3=(\theta_1-\theta_4)(\theta_2-\theta_3)\tag{2}\]
gegeben. Für die beiden rationalen Invarianten \(g_2\), \(g_3\) gelten die Darstellungen \Go{or-eq-405-7}{(7)}, \Go{or-f-FR1-139}{S. 139}; die Diskriminante \(\Delta\) ist nach \Go{or-eq-407-12}{(12)}, \Go{or-f-FR1-141}{S. 141}, durch:
\[\Delta=g_2^3-27g_3^2\tag{3}\]
gegeben. Das „Differenzenprodukt“ der Wurzeln ist als Produkt \(j_1\cdot j_2\cdot j_3\) darstellbar und hängt nach den Rechnungen von \Go{or-f-FR1-141}{S. 141} ff. mit der Diskriminante durch die folgende Gleichung zusammen:
\[\EqKey{or-eq-1125-4}j_1j_2j_3=16\sqrt{\Delta}.\tag{4}\]
Weiter notieren wir noch die beiden aus \Go{or-eq-403-3}{(3)} und \Go{or-eq-404-5}{(5)}, \Go{or-f-FR1-138}{S. 138}, folgenden Gleichungen:
\[\EqKey{or-eq-1125-5}j_1+j_2+j_3=0,\quad j_1j_2+j_1j_3+j_2j_3=-12g_2.\tag{5}\]

Die Galoissche Gruppe \(\mathfrak{G}_{24}\) der allgemeinen biquadratischen Gleichung \Go{or-eq-1125-1}{(1)} ist mit der \emph{Oktaedergruppe} isomorph, die alternierende Gruppe \(\mathfrak{G}_{12}\) aber mit der \emph{Tetraedergruppe} (vgl. \Go{or-f-FR1-336}{S. 336} und 344). Die \(\mathfrak{G}_{12}\) ist der größte Normalteiler der \(\mathfrak{G}_{24}\), und ihr entspricht die zuerst zu lösende \emph{Hilfsgleichung zweiten Grades:}
\[\EqKey{or-eq-1126-6}w^2=\Delta.\tag{6}\]
Zum Körper \(\mathfrak{K}=(\mathfrak{R},\penalty300 a_1,\penalty300 a_2,\penalty300 a_3,\penalty300 a_4)\) ist nun also zunächst \(\sqrt{\Delta}\) zu adjungieren, womit wir zum Körper \((\mathfrak{K},\sqrt{\Delta})\) gelangen. In der \(\mathfrak{G}_{12}\) ist die aus den Permutationen:
\[\EqKey{or-eq-1126-7}1,\quad(\theta_1,\theta_2)\cdot(\theta_3,\theta_4),\quad(\theta_1,\theta_3)\cdot(\theta_4,\theta_2),\quad(\theta_1,\theta_4)\cdot(\theta_2,\theta_3)\tag{7}\] \NFolio{FR1}{394}bestehende \(\mathfrak{G}_4\) der größte Normalteiler des Index \(3\), der somit die \emph{kubische Resolvente} liefert. Zur Gruppe \(\mathfrak{G}_4\) aber gehören die drei Funktionen \Go{or-eq-1125-2}{(2)}, die durch die in der \(\mathfrak{G}_{12}\) enthaltenen\Sic{125} Permutation \((\theta_2,\theta_3,\theta_4)\) der Periode \(3\) selbst zyklisch permutiert werden und also konjugiert sind. Die \emph{kubische Normalgleichung}, der sie genügen, hat zufolge \Go{or-eq-1125-5}{(5)} und \Go{or-eq-1125-4}{(4)} die Gestalt:
\[\EqKey{or-eq-1126-8}w^3-12g_2w-16\sqrt{\Delta}=0.\tag{8}\]
Nach der Kardanischen Formel (\Go{or-f-FR1-178}{S. 178}) berechnen sich die Lösungen \(j\) so:
\[j=2\sqrt[3]{\sqrt{\Delta}+3i\sqrt{3}g_3}+2\sqrt[3]{\sqrt{\Delta}-3i\sqrt{3}g_3},\tag{9}\]
wo das Produkt der beiden Kubikwurzeln gleich \(g_2\) ist.

Adjungieren wir \(j=j_1\) zum Körper \((\mathfrak{K},\sqrt{\Delta})\), so sind nach dem Lagrangeschen Satze (\Go{or-f-FR1-391}{S. 391}) auch \(j_2\) und \(j_3\) in \((\mathfrak{K},\sqrt{\Delta},j)\) enthalten. Dies bestätigt sich sehr leicht. Nach \Go{or-eq-404-5}{(5)}, \Go{or-f-FR1-138}{S. 138}, gilt:
\[\EqKey{or-eq-1127-10}(j_1-j_2)(j_1-j_3)\cdot(j_3-j_2)=432g_3.\tag{10}\]
Für das Produkt der beiden ersten Faktoren links folgt aus \Go{or-eq-1125-5}{(5)}, \Go{or-eq-1125-4}{(4)} und der für \(w=j_1\) gebildeten Gleichung \Go{or-eq-1126-8}{(8)}:
\[(j_1-j_2)(j_1-j_3)=2j_1^2+j_2j_3=2j_1^2+\frac{16\sqrt{\Delta}}{j_1}=\frac{24g_2j_1+48\sqrt{\Delta}}{j_1},\]
so daß man aus \Go{or-eq-1127-10}{(10)} folgert:
\[j_3-j_2=\frac{18g_3j}{g_2j_1+2\sqrt{\Delta}}=-\frac{4g_2^2}{3g_3}-\frac{\sqrt{\Delta}}{3g_3}j_1+\frac{g_2}{6g_3}j_1^2.\]
Da weiter \(j_3+j_2=-j_1\) ist, so sind die Darstellungen von \(j_2\) und \(j_3\) im Körper \((\mathfrak{K},\sqrt{\Delta},j)\):
\[\left\{\begin{aligned}12g_3j_2&=+8g_2^2-(6g_3-2\sqrt{\Delta})j-g_2j^2,\\12g_3j_3&=-8g_2^2-(6g_3+2\sqrt{\Delta})j+g_2j^2.\end{aligned}\right.\tag{11}\]

In der \(\mathfrak{G}_4\) sind drei größte Normalteiler \(\mathfrak{G}_2\), \(\mathfrak{G}_2'\), \(\mathfrak{G}_2''\) enthalten, die aus den drei unter \Go{or-eq-1126-7}{(7)} genannten und durch \(S\), \(S'\), \(S''\) zu bezeichnenden Permutationen der Periode \(2\) erzeugbar sind. Die drei Funktionen:
\[\EqKey{or-eq-1128-12}\begin{gathered}\zeta=\theta_1+\theta_2-\theta_3-\theta_4,\quad\zeta'=\theta_1-\theta_2+\theta_3-\theta_4,\\\zeta''=\theta_1-\theta_2-\theta_3+\theta_4\end{gathered}\tag{12}\]
gehören den \(S\), \(S'\), \(S''\) in der Weise zu, daß z. B. \(\zeta\) durch \(S\) in sich transformiert wird und bei Ausübung von \(S'\) und \(S''\) Zeichenwechsel erleidet\Fn{\(\zeta\) ist eine sechsförmige Funktion mit den sechs Gestalten \(\pm\zeta\), \(\pm\zeta'\), \(\pm\zeta''\), gehört also zu einer \(\mathfrak{G}_4\), und zwar zu der aus \(1\), \((\theta_1,\theta_2)\), \((\theta_3,\theta_4)\), \(S\) bestehenden Gruppe. Indessen ist \((\mathfrak{K},\penalty300 \sqrt{\Delta},\penalty300 j,\penalty300 \zeta)\) natürlich derselbe Körper, den man aus \((\mathfrak{K},\sqrt{\Delta},j)\) durch Adjunktion einer zur \(\mathfrak{G}_2\) gehörenden Funktion erhält.}.

Zur Darstellung von \(\zeta^2\) als Funktion des Körpers \((\mathfrak{K},\sqrt{\Delta},j)\) dient folgende Rechnung: Aus der ersten Gleichung \Go{or-eq-1128-12}{(12)} und der Gleichung:
\[\theta_1+\theta_2+\theta_3+\theta_4=-4a_1\] \NFolio{FR1}{395}folgt leicht:
\[\EqKey{or-eq-1129-13}\zeta^2-16a_1^2=-4(\theta_1+\theta_2)(\theta_3+\theta_4).\tag{13}\]
Andererseits ergibt sich aus \Go{or-eq-1125-2}{(2)} und der Darstellung des Gleichungskoeffizienten \(6a_2\) in den Wurzeln:
\[\begin{aligned}j_2-j_3&=(\theta_1+\theta_2)(\theta_3+\theta_4)-2(\theta_1\theta_2+\theta_3\theta_4),\\6a_2&=(\theta_1+\theta_2)(\theta_3+\theta_4)+(\theta_1\theta_2+\theta_3\theta_4),\end{aligned}\]
so daß man:
\[j_2-j_3+12a_2=3(\theta_1+\theta_2)(\theta_3+\theta_4)\]
findet. Aus \Go{or-eq-1129-13}{(13)} ergibt sich demnach:
\[3\zeta^2+4(j_2-j_3)-48(a_1^2-a_2)=0,\tag{14}\]
so daß \(\zeta\) die Lösung der folgenden \emph{Gleichung zweiten Grades in} \((\mathfrak{K},\sqrt{\Delta},j)\) ist:
\[\EqKey{or-eq-1129-15}9g_3w^2=(144g_3(a_1^2-a_2)-16g_2^2)-4\sqrt{\Delta}j+2g_2j^2.\tag{15}\]
Nach Lösung dieser Gleichung und Adjunktion von \(\zeta\) gelangt man zum Körper \((\mathfrak{K},\penalty300 \sqrt{\Delta},\penalty300 j,\penalty300 \zeta)\). Bei Ausübung der Permutation \((\theta_2,\theta_3,\theta_4)\) geht die Funktion \(\zeta\) in \(\zeta'\) über, während sich die \(j_1\), \(j_2\), \(j_3\) zyklisch permutieren. Die Funktion \(\zeta'\) genügt demnach der Gleichung:
\[3\zeta'^2+4(j_3-j_1)-48(a_1^2-a_2)=0,\tag{16}\]
so daß sich an \Go{or-eq-1126-6}{(6)}, \Go{or-eq-1126-8}{(8)} und \Go{or-eq-1129-15}{(15)} als \emph{letzte quadratische Hilfsgleichung:}
\[9g_3w^2=(144g_3(a_1^2-a_2)+8g_2^2)+(18g_3+2\sqrt{\Delta})j-g_2j^2\tag{17}\]
anreiht.

Nach Adjunktion der Wurzel \(\zeta'\) dieser in \((\mathfrak{K},\penalty300 \sqrt{\Delta},\penalty300 j,\penalty300 \zeta)\) irreduzibelen Gleichung zweiten Grades erhält man in \((\mathfrak{K},\penalty300 \sqrt{\Delta},\penalty300 j,\penalty300 \zeta,\penalty300 \zeta')\) den Galoisschen Körper der biquadratischen Gleichung \Go{or-eq-1125-1}{(1)}. Diesem Körper muß demnach zunächst auch die Funktion \(\zeta''\) angehören. Die Darstellung von \(\zeta''\) ist so zu gewinnen: Zufolge \Go{or-eq-1128-12}{(12)} ist das Produkt der \(\zeta\), \(\zeta'\), \(\zeta''\) eine ganze ganzzahlige symmetrische Funktion der \(\theta\), die homogen vom dritten Grade ist und insbesondere das Glied \(\theta_1^3\) enthält. Es ist also \(\zeta\cdot\zeta'\cdot\zeta''\) nach einem Satze von \Go{or-f-FR1-107}{S. 107} eine ganze ganzzahlige Funktion dritten Grades von \(4a_1\), \(6a_2\), \(4a_3\), \(a_4\), die isobar vom Gewichte \(3\) ist. Man hat damit den Ansatz:
\[\zeta\cdot\zeta'\cdot\zeta''=\alpha(4a_1)^3+\beta(4a_1\cdot 6a_2)+\gamma 4a_3,\]
wo \(\alpha\), \(\beta\), \(\gamma\) ganze Zahlen sind. Indem man rechts und links die \(\theta\) einführt, entsteht eine in diesen \(\theta\) identische Gleichung, und einige besondere Auswahlen von Werten \(\theta\) gestatten die Bestimmung von \(\alpha\), \(\beta\) und \(\gamma\): Man findet:
\[\zeta\cdot\zeta'\cdot\zeta''=-64a_1^3-96\Sic{126}a_1a_2-32a_3.\tag{18}\]
Natürlich sind nun auch die \(\theta\) einzeln „rational bekannt“; sie berechnen sich aus:
\[-4a_1=\theta_1+\theta_2+\theta_3+\theta_4\] \NFolio{FR1}{396}und den drei Gleichungen \Go{or-eq-1128-12}{(12)} so:
\[\left\{\begin{aligned}4\theta_1&=-4a_1+\zeta+\zeta'+\zeta'',\\4\theta_2&=-4a_1+\zeta-\zeta'-\zeta'',\\4\theta_3&=-4a_1-\zeta+\zeta'-\zeta'',\\4\theta_4&=-4a_1-\zeta-\zeta'+\zeta''.\end{aligned}\right.\tag{19}\]

Es stellt sich hier noch die Frage ein, welche Rolle die in \Go{or-eq-413-30}{(30)}, \Go{or-f-FR1-143}{S. 143}, gewonnene kubische Gleichung:
\[\EqKey{or-eq-1131-20}4z^3-g_2z-g_3=0,\tag{20}\]
deren Wurzeln die durch:
\[12e_1=j_2-j_3,\quad 12e_2=j_3-j_1,\quad 12e_3=j_1-j_2\]
gegebenen \(e_1\), \(e_2\), \(e_3\)\Sic{127} in der Galoisschen Theorie der biquadratischen Gleichung spielt. Es fanden sich in der \(\mathfrak{G}_{24}\) oben (\Go{or-f-FR1-352}{S. 352}) drei konjugierte imprimitive Teiler \(\mathfrak{G}_8\), die aus dem Normalteiler \(\mathfrak{G}_4\) durch Zusatz der drei konjugierten zyklischen \(\mathfrak{G}_4\) hervorgingen, und deren Durchschnitt der Normalteiler \(\mathfrak{G}_4\) war. Zu diesen drei \(\mathfrak{G}_8\) gehören die Funktionen \(e_1\), \(e_2\), \(e_3\). Im Sinne von \Go{or-f-FR1-382}{S. 382} ist also die Gleichung \Go{or-eq-1131-20}{(20)} eine „Partialresolvente“ der biquadratischen Gleichung, deren Lösung von der \(\mathfrak{G}_{24}\) mit Umgehung der \(\mathfrak{G}_{12}\) direkt zum Normalteiler \(\mathfrak{G}_4\) führt. Eine Normalgleichung liegt in \Go{or-eq-1131-20}{(20)} \emph{nicht} vor; erst wenn zwei ihrer Wurzeln adjungiert sind, ist die dritte „rational bekannt“. Auf dem durch die Kompositionsreihe vorgezeichneten Wege konnte sich demnach die Resolvente \Go{or-eq-1131-20}{(20)} nicht einfinden.

\Head{\SecKey{3.4-s16}\HeadMark{3.4-h1132}{§ 16. Lösung der allgemeinen Gleichung dritten Grades}§ 16. Lösung der allgemeinen Gleichung dritten Grades.}
Auch die Lösung der allgemeinen Gleichung dritten Grades kann um so mehr als willkommenes Beispiel für die Galoissche Theorie dienen, als gewisse hierbei hervortretende Gesichtspunkte im nächsten Kapitel grundlegende Bedeutung gewinnen und also zu den weiter folgenden Entwicklungen hinführen. Wir geben die allgemeine kubische Gleichung in der Gestalt:
\[\EqKey{or-eq-1133-1}f(z)=z^3+a_1z^2+a_2z+a_3=0\tag{1}\]
und haben für ihre Diskriminante nach \Go{or-eq-335-14}{(14)}, \Go{or-f-FR1-110}{S. 110}, die Darstellung:
\[\EqKey{or-eq-1133-2}D=a_1^2a_2^2+18a_1a_2a_3-4a_1^3a_3-4a_2^3-27a_3^2.\tag{2}\]
Die Quadratwurzel aus \(D\) erklären wir als Differenzenprodukt der drei Wurzeln \(\theta_1\), \(\theta_2\), \(\theta_3\) durch:
\[\sqrt{D}=(\theta_1-\theta_2)(\theta_2-\theta_3)(\theta_3-\theta_1).\tag{3}\]

Als eine sechsförmige Funktion der Wurzeln kann man \(\eta=\theta_1-\theta_2\) benutzen; ihre sechs Formen sind:
\[\EqKey{or-eq-1134-4}\eta=\eta_1=\theta_1-\theta_2,\quad\eta_2=\theta_2-\theta_3,\quad\eta_3=\theta_3-\theta_1\tag{4}\]
und \(-\eta_1\), \(-\eta_2\), \(-\eta_3\). Man stelle die symmetrischen Grundfunktionen der sechs \(\eta\) durch die \(\theta\) und darauf durch die \(a_1\), \(a_2\), \(a_3\) dar und findet, daß \NFolio{FR1}{397}\(\eta\) eine Wurzel der im Körper \(\mathfrak{K}=(\mathfrak{R},\penalty300  a_1,\penalty300  a_2,\penalty300  a_3)\) irreduzibelen Galoisschen Resolvente:
\[\EqKey{or-eq-1134-5}Z^6-(2a_1^2-6a_2)Z^4+(a_1^4-6a_1^2a_2+9a_2^2)Z^2-D=0\tag{5}\]
ist. Nach Adjunktion von \(\sqrt{D}\) wird diese Gleichung im Körper \(\left(\mathfrak{K}, \sqrt{D}\right)\) reduzibel und zerfällt in die beiden kubischen Normalgleichungen:
\[\EqKey{or-eq-1134-6}Z^3-(a_1^2-3a_2)Z\mp\sqrt{D}=0,\tag{6}\]
die die alternierende \(\mathfrak{G}_3\) zur Galoisschen Gruppe haben. Die Gleichung \Go{or-eq-1134-6}{(6)} mit dem oberen Zeichen im letzten Gliede:
\[\EqKey{or-eq-1134-7}F_1(Z)=Z^3-(a_1^2-3a_2)Z-\sqrt{D}=0\tag{7}\]
hat die drei unter \Go{or-eq-1134-4}{(4)} genannten Wurzeln \(\eta_1=\eta\), \(\eta_2\), \(\eta_3\).

Da die Gleichung \Go{or-eq-1134-7}{(7)} die \(\mathfrak{G}_3\) zur Galoisschen Gruppe hat, so muß die Quadratwurzel ihrer Diskriminante \(D_1\) bereits dem Körper \((\mathfrak{K}, \sqrt{D})\) angehören. In der Tat findet man entsprechend der Formel \Go{or-eq-1133-2}{(2)} für die Gleichung \Go{or-eq-1134-7}{(7)} als Diskriminante:
\[\EqKey{or-eq-1135-8}D_1=4(a_1^2-3a_2)^3-27D=(2a_1^3-9a_1a_2+27a_3)^2,\tag{8}\]
sowie nach Bestimmung eines Vorzeichens:
\[\sqrt{D_1}=(\eta_1-\eta_2)(\eta_2-\eta_3)(\eta_3-\eta_1)=2a_1^3-9a_1a_2+27a_3.\tag{9}\]
Da die Gleichung \Go{or-eq-1134-7}{(7)} eine Normalgleichung ist, so müssen sich z. B. in der Wurzel \(\eta_1=\eta\) die beiden anderen Wurzeln \(\eta_2\) und \(\eta_3\) rational mit Koeffizienten aus \((\mathfrak{K}, \sqrt{D})\) darstellen. Da \(F_1'(\eta_1)=F_1'(\eta)=(\eta_1-\eta_2)(\eta_1-\eta_3)\) ist, so hat man:
\[\eta_3-\eta_2=\frac{\sqrt{D_1}}{F_1'(\eta)},\quad \eta_3+\eta_2=-\eta_1=-\eta,\]
woraus man die fraglichen Darstellungen von \(\eta_2\) und \(\eta_3\) in der Gestalt:
\[2\eta_2=-\eta-\frac{\sqrt{D_1}}{F_1'(\eta)},\quad 2\eta_3=-\eta+\frac{\sqrt{D_1}}{F_1'(\eta)}\tag{10}\]
gewinnt. In der Gestalt:
\[\eta_2, \eta_3=-\frac{3\eta^3-(a_1^2-3a_2)\eta\pm(2a_1^3-9a_1a_2+27a_3)}{6\eta^2-2(a_1^2-3a_2)}\tag{11}\]
entsprechen diese Gleichungen der Tatsache, daß alle Lösungen der Galoisschen Resolvente \Go{or-eq-1134-5}{(5)} in einer unter ihnen rational mit Koeffizienten aus \(\mathfrak{K}\) darstellbar sind.

Die Auflösung der kubischen Normalgleichung \Go{or-eq-1134-7}{(7)} mit der „einfachen“ Galoisschen Gruppe \(\mathfrak{G}_3\) ist die nun noch zu lösende Aufgabe, deren Durchführung zu wesentlichen neuen Gesichtspunkten hinführt. Die Lösung wird mittels einer \emph{Kubikwurzel} oder also mittels der \emph{Lösung einer reinen Gleichung \(w^3=c\)} vom dritten Grade vermittelt. Eine solche Gleichung kann nicht zu den „rationalen Resolventen“ der vorgelegten kubischen \NFolio{FR1}{398}Gleichung gehören, da sonst ihre Wurzeln und damit deren Quotienten, die komplexen dritten Wurzeln der Einheit:
\[\EqKey{or-eq-1136-12}\varepsilon=\frac{-1+i\sqrt{3}}{2},\quad \varepsilon^2=\frac{-1+i\sqrt{3}}{2}\Sic{128},\tag{12}\]
dem Galoisschen Körper der Gleichung \Go{or-eq-1133-1}{(1)} angehören würden. Dieser Körper \((\mathfrak{R},\penalty300  \theta_1,\penalty300  \theta_2,\penalty300  \theta_3)\) besteht aber aus den rationalen Funktionen der „unabhängigen Variablen“ \(\theta\) mit rationalen Zahlenkoeffizienten, enthält also die komplexen Einheitswurzeln \Go{or-eq-1136-12}{(12)} nicht. Wenn wir deshalb hier zur Lösung unserer kubischen Gleichung \Go{or-eq-1133-1}{(1)} eine „reine“ Gleichung \(w^3=c\) heranziehen, so ist die letztere als eine „\emph{irrationale Resolvente}“ der kubischen Gleichung zu bezeichnen. Die dritten Wurzeln der Einheit \Go{or-eq-1136-12}{(12)} aber sind im Sinne von \Go{or-f-FR1-380}{S. 380} „\emph{akzessorische Irrationalitäten}“, durch deren Vermittlung wir die zu findenden „natürlichen“ Irrationalitäten aufbauen.

Die Durchführung der Rechnung gestaltet sich so: Man adjungiert \(\varepsilon\) zum Körper \(\mathfrak{K}\) und bildet in dem entsprechenden Galoisschen Körper \((\mathfrak{K}, \varepsilon, \eta)\) die Funktionen:
\[\EqKey{or-eq-1137-13}w_1=\eta_1+\varepsilon\eta_2+\varepsilon^2\eta_3,\quad w_2=\eta_1+\varepsilon^2\eta_2+\varepsilon\eta_3,\tag{13}\]
die als „\emph{Lagrangesche Solventen}“ bezeichnet werden sollen\Fn{Vgl. die \Go{or-f-FR1-379}{S. 379} genannte Abhandlung von \Sp{Lagrange}. Man sagte sonst „Lagrangesche Resolvente“. Das ist aber unzweckmäßig, da der Begriff „Resolvente“ in anderem Sinne festgelegt ist.}. Dann folgt:
\[w_1^3=\eta_1^3+\eta_2^3+\eta_3^3+6\eta_1\eta_2\eta_3+3\varepsilon A+3\varepsilon^2B,\]
wo \(A\) und \(B\) die Bedeutungen haben:
\[A=\eta_1^2\eta_2+\eta_2^2\eta_3+\eta_3^2\eta_1,\quad B=\eta_1\eta_2^2+\eta_2\eta_3^2+\eta_3\eta_1^2.\]
Nun gilt zufolge der Gestalt der Gleichung \Go{or-eq-1134-7}{(7)} nach \Go{or-eq-317-14}{(14)}, \Go{or-f-FR1-103}{S. 103}:
\[\eta_1^3+\eta_2^3+\eta_3^3+6\eta_1\eta_2\eta_3=9\sqrt{D},\]
während man für die Ausdrücke \(A\) und \(B\) die Gleichungen hat:
\[A+B=-3\sqrt{D},\quad A-B=-\sqrt{D_1}.\]
Man berechnet daraufhin für \(w_1^3\) und entsprechend für \(w_2^3\) die Ausdrücke:
\[\EqKey{or-eq-1137-14}w_1^3=\frac{3}{2}\left(9\sqrt{D}-i\sqrt{3}\sqrt{D_1}\right),\quad w_2^3=\frac{3}{2}\left(9\sqrt{D}+i\sqrt{3}\sqrt{D_1}\right).\tag{14}\]
wobei man nicht übersehen wolle, daß \(\sqrt{D_1}\) dem Körper \(\mathfrak{K}\) angehört. Aus \Go{or-eq-1137-13}{(13)} oder auch aus \Go{or-eq-1137-14}{(14)} unter Vermittlung von \Go{or-eq-1135-8}{(8)} ergibt sich:
\[\EqKey{or-eq-1137-15}w_1\cdot w_2=3(a_1^2-3a_2).\tag{15}\]

In den reinen kubischen Gleichungen \Go{or-eq-1137-14}{(14)} hat man die „\emph{irrationalen Resolventen}“ der kubischen Gleichung gewonnen, durch deren Vermittlung die Gleichung \Go{or-eq-1134-7}{(7)} gelöst werden sollte. Die Wurzeln \(w_1\) und \(w_2\) sind durch \Go{or-eq-1137-15}{(15)} einander eindeutig zugeordnet. Ist ein erstes dieser Beziehung \Go{or-eq-1137-15}{(15)} genügendes Wurzelpaar \(w_1\), \(w_2\), so treten neben dasselbe die beiden weiteren Paare \(\varepsilon w_1\), \(\varepsilon^2w_2\) und \(\varepsilon^2w_1\), \(\varepsilon w_2\). Aus \Go{or-eq-1137-13}{(13)} und \(\eta_1+\eta_2+\eta_3=0\) ergibt sich nun:
\[3\eta_1=w_1+w_2,\quad 3\eta_2=\varepsilon^2w_1+\varepsilon w_2,\quad 3\eta_3=\varepsilon w_1+\varepsilon^2w_2.\tag{16}\] \NFolio{FR1}{399}Mit den rechts stehenden Summen kehren wir also zu „natürlichen Irrationalitäten“ der kubischen Gleichung \Go{or-eq-1133-1}{(1)} zurück. Für die Wurzeln der Gleichung \Go{or-eq-1133-1}{(1)} aber ergibt sich endlich:
\[3\theta_1=\eta_1-\eta_3-a_1,\quad 3\theta_2=\eta_2-\eta_1-a_1,\quad 3\theta_3=\eta_3-\eta_2-a_1.\tag{17}\]

In formaler Hinsicht ist es noch etwas einfacher, die Betrachtung ohne Vermittlung der Galoisschen Resolvente \Go{or-eq-1134-5}{(5)} direkt an die Gleichung \Go{or-eq-1133-1}{(1)} anzuknüpfen, die nach Adjunktion von \(\sqrt{D}\) selbst zu einer Normalgleichung mit der Galoisschen Gruppe \(\mathfrak{G}_3\) wird. Die Lösungen \(\theta_2\) und \(\theta_3\) stellen sich dann in \(\theta_1=\theta\) rational mit Koeffizienten aus \((\mathfrak{K}, \sqrt{D})\) so dar:
\[2\theta_2=-a_1-\theta-\frac{\sqrt{D}}{f'(\theta)},\quad 2\theta_3=-a_1-\theta+\frac{\sqrt{D}}{f'(\theta)}.\tag{18}\]
Als Lagrangesche Solventen aber benutzt man:
\[v_1=\theta_1+\varepsilon\theta_2+\varepsilon^2\theta_3,\quad v_2=\theta_1+\varepsilon^2\theta_2+\varepsilon\theta_3,\tag{19}\]
die reinen kubischen Gleichungen in \((\mathfrak{K}, \varepsilon, \sqrt{D})\) genügen.

\selectlanguage{german}\frenchspacing
\UnitStart{3.5}{PART THREE, CHAPTER 5}{3.5. Algebraisch lösbare Gleichungen}
\Source{Braunschweig: Vieweg, 1924, pp.~399--461}
\PaperTitle{Fünftes Kapitel.\NL Algebraisch lösbare Gleichungen.}
\Head{\SecKey{3.5-s1}\HeadMark{3.5-h1140}{§ 1. Einheitswurzeln und Kreisteilungsgleichungen}§ 1. Einheitswurzeln und Kreisteilungsgleichungen.}
Während der Hauptsatz der Galoisschen Theorie (\Go{or-f-FR1-383}{S. 383}) sich für die Lösung der allgemeinen Gleichung \(n^{\text{ten}}\) Grades sowie jeder affektlosen Gleichung dieses Grades zunächst als wenig ergiebig erwies, kann dieser Satz bei Gleichungen \(n^{\text{ten}}\)\Sic{129}, deren Galoissche Gruppe weder die symmetrische \(\mathfrak{G}_{n!}\) noch die alternierende \(\mathfrak{G}_{\frac{1}{2}n!}\) ist, weit wichtiger werden. In dieser Hinsicht liefern die sogenannten „Kreisteilungsgleichungen“, deren Theorie \Sp{Gauß} in der sectio septima der „Disquisitiones arithmeticae“ geschaffen hat, nicht nur wichtige Beispiele, sondern sie sind zugleich für weitere hier in Betracht kommende Klassen von Gleichungen von grundlegender Bedeutung. Der Gedankengang der Gaußschen Theorie entspricht den allgemeinen Auffassungen der Galoisschen Gleichungstheorie, so daß diese Theorie in der Gaußschen Behandlung der Kreisteilungsgleichungen vorweggenommen ist. Es folgen hier zunächst Ausführungen über Erklärung, Irreduzibilität und Diskriminante der Kreisteilungsgleichungen.

Als eine „Wurzel \(n^{\text{ten}}\) Grades der Einheit“ oder kurz „\emph{\(n^{\text{te}}\) Einheitswurzel}“ bezeichnen wir jede reelle oder komplexe Zahl, die der Gleichung \(n^{\text{ten}}\) Grades:
\[\EqKey{or-eq-1142-1}g(z)=z^n-1=0\tag{1}\]
genügt. Da die Gleichung \(g'(z)=nz^{n-1}=0\) mit \Go{or-eq-1142-1}{(1)} keine Wurzel gemein hat, so hat \Go{or-eq-1142-1}{(1)} keine mehrfache Wurzel, so daß es genau \(n\) verschiedene \NFolio{FR1}{400}\(n^{\text{te}}\) Einheitswurzeln gibt. In transzendenter Gestalt handelt es sich um die \(n\) Zahlen:
\[\EqKey{or-eq-1142-2}1, e^{\frac{2i\pi}{n}}, e^{2\frac{2i\pi}{n}}, e^{3\frac{2i\pi}{n}}, \cdots, e^{(n-1)\frac{2i\pi}{n}}.\tag{2}\]
Schreibt man abkürzend:
\[e^{\frac{2i\pi}{n}}=\varepsilon,\tag{3}\]
so sind alle \(n\) Wurzeln \(n^{\text{ten}}\) Grades der Einheit durch die Potenzen:
\[\EqKey{or-eq-1142-4}\varepsilon^0=1, \varepsilon, \varepsilon^2, \varepsilon^3, \cdots, \varepsilon^{n-1}\tag{4}\]
gegeben. Für irgend zwei ganze Zahlen \(k\) und \(l\) sind die Potenzen \(\varepsilon^k\) und \(\varepsilon^l\) einander gleich oder nicht, je nachdem \(k\equiv l \pmod{n}\) gilt oder nicht. Offenbar stellen das Produkt und der Quotient zweier \(n^{\text{ten}}\) Einheitswurzeln stets wieder \(n^{\text{te}}\) Einheitswurzeln dar.

Die Bildpunkte der \(n\) Zahlen \Go{or-eq-1142-2}{(2)} in der Ebene der komplexen Variablen \(z\) liefern die Ecken eines dem Kreise des Radius 1 um den Nullpunkt eingeschriebenen regulären Polygons von \(n\) Seiten und teilen also den Kreis in \(n\) gleiche Teile. Im Anschluß hieran heißt die Gleichung \Go{or-eq-1142-1}{(1)} die „\emph{reduzibele Kreisteilungsgleichung des Grades \(n\)}“. Sie ist im rationalen Körper \(\mathfrak{R}\) stets reduzibel, da für jedes \(n>1\):
\[g(z)=(z-1)(z^{n-1}+z^{n-2}+\cdots+z+1)\tag{5}\]
gilt. Der Fall \(n=1\) bleibt als gegenstandslos beiseite.

Ist \(k\) eine der \(\varphi(n)\) in der Reihe 1, 2, 3, \(\cdots\), \(n-1\) auftretenden gegen \(n\) teilerfremden Zahlen\Fn{Die Anzahl \(\varphi(n)\) ist durch \Go{or-eq-722-3}{(3)}, \Go{or-f-FR1-265}{S. 265}, gegeben.}, so heißt \(\varepsilon^k\) eine „\emph{primitive \(n^{\text{te}}\) Einheitswurzel}“. Zur Abkürzung setzen wir \(\varphi(n)=m\) und bezeichnen die \(m\) primitiven \(n^{\text{ten}}\) Einheitswurzeln durch:
\[\EqKey{or-eq-1144-6}\varepsilon_1=\varepsilon, \varepsilon_2, \varepsilon_3, \cdots, \varepsilon_m,\tag{6}\]
etwa in der Reihenfolge, wie die Zahlen \(k\) in der Reihe 1, 2, \(\cdots\), \(n-1\) aufeinanderfolgen. Unter den Zahlen 0, \(k\), \(2k\), \(3k\), \(\cdots\), \((n-1)k\) sind keine zwei \(\mkern-8mu\mon{n}\) kongruent, diese Zahlen können demnach gleichfalls als „Repräsentanten“ der \(n\) \(\mkern-8mu\mon{n}\) inkongruenten Zahlklassen gelten (vgl. \Go{or-f-FR1-265}{S. 265}). Hieraus folgt: \emph{Ist \(\varepsilon_l=\varepsilon^k\) irgend eine primitive \(n^{\text{te}}\) Einheitswurzel, so sind alle \(n\) Einheitswurzeln dieses Grades \(n\) als die Potenzen:}
\[\EqKey{or-eq-1144-7}\varepsilon_l^0=1, \varepsilon_l, \varepsilon_l^2, \varepsilon_l^3, \cdots, \varepsilon_l^{n-1}\tag{7}\]
\emph{darstellbar.} Bei einer primitiven \(n^{\text{ten}}\) Einheitswurzel \(\varepsilon_l\) ist \(\varepsilon_l^n\) die niederste Potenz mit positivem Exponenten, die gleich 1 ist. Die \(m\) primitiven \(n^{\text{ten}}\) Einheitswurzeln werden in der Reihe \Go{or-eq-1144-7}{(7)} wieder von den Exponenten \(k'\) geliefert, die gegen \(n\) teilerfremd sind. Man folgert hieraus den Satz: \emph{Ist \(k\) teilerfremd gegen \(n\), so sind \(\varepsilon_1^k\), \(\varepsilon_2^k\), \(\cdots\), \(\varepsilon_m^k\) wieder die \(m\) primitiven \(n^{\text{ten}}\) Einheitswurzeln in irgend einer Reihenfolge.}

\NFolio{FR1}{401}Es sei jetzt \(t\) irgend ein Teiler von \(n\), und es gelte \(n=t\cdot n'\). Unter den \(n\) Zahlen 0, 1, 2, \(\cdots\), \(n-1\) haben dann die \(n'\) Zahlen 0, \(t\), \(2t\), \(3t\), \(\cdots\), \((n'-1)t\) mit \(n\) den Teiler \(t\) gemein. Diesen Zahlen gehören die \(n'\) Einheitswurzeln:
\[\varepsilon^0=1, \varepsilon^t, \varepsilon^{2t}, \varepsilon^{3t}, \cdots, \varepsilon^{(n'-1)t}\tag{8}\]
\(n^{\text{ten}}\) Grades zu, die, so oft \(t>1\) ist, als „\emph{imprimitive \(n^{\text{te}}\) Einheitswurzeln}“ bezeichnet werden. Es handelt sich natürlich einfach um die gesamten Einheitswurzeln des Grades \(n'=\frac{n}{t}\) und unter ihnen insbesondere um die \(\varphi(n')=\varphi\left(\frac{n}{t}\right)\) primitiven Einheitswurzeln des Grades \(n'\). Die letzteren sind dadurch charakterisiert, daß die \(n'^{\text{te}}\) Potenz der einzelnen von ihnen die niederste Potenz mit positivem Exponenten ist, die gleich 1 ist. Es finden sich also unter den Zahlen \Go{or-eq-1142-4}{(4)} die \(\varphi(n')\) primitiven Einheitswurzeln jedes Teilers \(n'\) von \(n\), unter Einschluß von \(n'=1\) und \(n'=n\). Andererseits sind damit auch alle Einheitswurzeln \Go{or-eq-1142-4}{(4)} erschöpft, da jede von ihnen einem bestimmten Teiler \(n'\) von \(n\) als primitive Einheitswurzel des Grades \(n'\) angehört. Es ergibt sich die Gleichung:
\[\sum_{t}\varphi\left(\frac{n}{t}\right)=n,\tag{9}\]
wo sich die Summe auf alle Teiler \(t\) von \(n\), unter Einschluß von \(t=1\) und \(t=n\) bezieht\Fn{Vgl. „Dirichlet-Dedekind“, S. 25.}.

Es besteht der Satz: \emph{Die \(m=\varphi(n)\) primitiven \(n^{\text{ten}}\) Einheitswurzeln \Go{or-eq-1144-6}{(6)} genügen einer Gleichung:}
\[\EqKey{or-eq-1146-10}f(z)=z^m+a_1z^{m-1}+a_2z^{m-2}+\cdots+a_m=0\tag{10}\]
\emph{\(m^{\text{ten}}\) Grades mit ganzzahligen Koeffizienten, die wir unter Vorbehalt späterer Begründung als die „irreduzibele Kreisteilungsgleichung des Grades \(n\)“ bezeichnen.} Der Beweis der Ganzzahligkeit der Koeffizienten \(a\) ergibt sich leicht durch den Schluß der vollständigen Induktion. Zunächst ist der Satz im Falle eines Primzahlgrades \(n=p\) einleuchtend; denn hier hat man:
\[\EqKey{or-eq-1146-11}f(z)=z^{p-1}+z^{p-2}+\cdots+z+1=0\tag{11}\]
als Gleichung für die \((p-1)\) primitiven Einheitswurzeln. Ist \(n=p^{\nu}\) eine Primzahlpotenz mit \(\nu>1\), so hat man neben den \((p^{\nu}-p^{\nu-1})\) primitiven Einheitswurzeln noch \(p^{\nu-1}\) imprimitive, die einfach die gesamten \(p^{\nu-1}\) Einheitswurzeln des Grades \(p^{\nu-1}\) sind. Für die irreduzibele Kreisteilungsgleichung des Grades \(p^{\nu}\) folgt also:
\[\EqKey{or-eq-1146-12}\begin{gathered} f(z)=\frac{z^{p^{\nu}}-1}{z^{p^{\nu-1}}-1} \\ =z^{(p-1)p^{\nu-1}}+z^{(p-2)p^{\nu-1}}+z^{(p-3)p^{\nu-1}}+\cdots+z^{p^{\nu-1}}+1=0. \end{gathered}\tag{12}\]
Es sei nun der Satz bereits als richtig erkannt für alle Grade, die mindestens einen Primfaktor weniger als \(n\) haben. Dann ist zu zeigen, daß er auch für \(n\) gilt. Man hat aber:
\[g(z)=z^n-1=f(z)\cdot h(z),\tag{13}\] \NFolio{FR1}{402}wo \(f(z)\) die linke Seite der Gleichung \Go{or-eq-1146-10}{(10)} bedeutet und \(h(z)\) das Produkt der linken Seiten aller irreduzibelen Kreisteilungsgleichungen, die zu den echten Teilern von \(n\) als Graden gehören. Es ist also \(h(z)\) eine ganze ganzzahlige Funktion \((n-m)^{\text{ten}}\) Grades mit dem höchsten Gliede \(z^{n-m}\). Also ergeben sich bei der Division von \(g(z)\) durch \(h(z)\) auch für \(f(z)\) ganzzahlige Koeffizienten \(a\), womit der Satz allgemein bewiesen ist.

Aus \Go{or-eq-1146-11}{(11)} und \Go{or-eq-1146-12}{(12)} folgt: \emph{Die Summe aller primitiven Einheitswurzeln eines Primzahlgrades \(p\) ist gleich \(-1\); die Summe aller primitiven Einheitswurzeln eines Grades \(p^{\nu}\) mit \(\nu>1\) ist gleich \(0\).} Weiter folgt: \emph{Für die linke Seite \(f(z)\) der irreduzibelen Kreisteilungsgleichung eines Grades \(p^{\nu}\), unter Einschluß von \(\nu=1\), gilt die Regel \(f(1)=p\).} Hat \(n\) mindestens zwei verschiedene Primfaktoren, so setze man:
\[n=p_1^{\nu_1}\cdot p_2^{\nu_2}\cdot p_3^{\nu_3}\cdots.\tag{14}\]
Jetzt ist \(g(z)\) das Produkt der linken Seiten der irreduzibelen Kreisteilungsgleichungen für alle Teiler \(t\) von \(n\). Wir bezeichnen diese Gleichungen für den Augenblick durch \(f_t(z)=0\) und haben dann:
\[g(z)=\prod_{t}f_t(z).\]
Lassen wir den Teiler \(t=1\) und damit rechts und links in der letzten Gleichung den Faktor \((z-1)\) fort, so folgt:
\[z^{n-1}+z^{n-2}+\cdots+z+1=\prod_{t}{}'f_t(z),\]
wo durch den Index am Produktzeichen angedeutet sein soll, daß der Teiler \(t=1\) auszulassen ist. Für \(z=1\) folgt:
\[\EqKey{or-eq-1147-15}\prod_{t}{}'f_t(1)=n.\tag{15}\]
Alle Faktoren linker Hand sind ganze Zahlen, und zwar sind die den \(\nu\Sic{130}\) Teilern \(t=p_1\), \(p_1^2\), \(\cdots\), \(p_1^{\nu_1}\) entsprechenden Faktoren alle gleich \(p_1\), so daß sie für das Produkt den Faktor \(p_1^{\nu_1}\) liefern. Die Primzahlpotenzen \(t\) liefern also für sich genommen schon das Produkt \(n\), so daß die den übrigen Teilern \(t\) von \(n\) entsprechenden Faktoren des Produktes \Go{or-eq-1147-15}{(15)} sämtlich gleich \(\pm 1\) sein müssen. Das Produkt dieser übrigbleibenden Faktoren ist jedenfalls gleich \(+1\). Durch den Schluß der vollständigen Induktion zeigt man leicht, daß sie alle gleich \(+1\) sind. Ist nämlich \(\nu_1+\nu_2+\nu_3+\cdots=N\) die Anzahl der Primfaktoren von \(n\), so haben alle Teiler \(t\), abgesehen von \(t=n\), weniger als \(N\) Primfaktoren. Ist \(N=2\), so kommt nur ein Faktor \(f_t(1)=f_{p_1\cdot p_2}(1)\) vor, der dann notwendig gleich 1 ist. Wir nehmen an, daß für ein \(t\) mit höchstens \((N-1)\) Primfaktoren, die nicht alle gleich sind, \(f_t(1)=+1\) bereits bewiesen sei. Das Produkt der fraglichen Faktoren, dessen Wert schon zu \(+1\) festgestellt wurde, hat aber nur einen Faktor \(f_t(1)\), nämlich \(f_n(1)\), dessen \(t\) mehr als \((N-1)\), nämlich \(N\) Primfaktoren hat. Da die übrigen Faktoren und auch das Produkt gleich \(+1\) sind, so ist auch \(f_n(1)=+1\): \emph{Die linke Seite der irreduzibelen Kreisteilungsgleichung des Grades \(n\) nimmt für \(z=1\) den Wert \(p\) an, falls \(n\) eine Primzahlpotenz \(p^{\nu}\) ist, und den Wert \(+1\), falls \(n\) mindestens zwei verschiedene Primfaktoren hat.}

\NFolio{FR1}{403}Ist \(n=n_1\cdot n_2\) das Produkt zweier teilerfremder Zahlen \(n_1\), \(n_2\), so ist 1 die einzige Einheitswurzel, die sich sowohl unter den \(n_1\) Einheitswurzeln des Grades \(n_1\) als den \(n_2\) des Grades \(n_2\) findet. Soll nämlich, unter \(\varepsilon_1\) und \(\varepsilon_2\) zwei primitive Einheitswurzeln der Grade \(n_1\), \(n_2\) verstanden, \(\varepsilon_1^{\nu_1}=\varepsilon_2^{\nu_2}\) gelten, so folgt durch Erheben zur Potenz \(n_2\):
\[(\varepsilon_1^{n_2})^{\nu_1}=(\varepsilon_2^{n_2})^{\nu_2}=1.\]
Da aber \(\varepsilon_1^{n_2}\) gleichfalls eine primitive Einheitswurzel des Grades \(n_1\) ist, so folgt \(\nu_1\equiv 0 \pmod{n_1}\), und aus \(1=\varepsilon_1^{\nu_1}=\varepsilon_2^{\nu_2}\) ist die Behauptung ersichtlich. Sind weiter \(\varepsilon_1\), \(\varepsilon_2\) irgend zwei Einheitswurzeln der Grade \(n_1\), \(n_2\), so ist \(\varepsilon=\varepsilon_1\cdot\varepsilon_2\) eine Einheitswurzel \(n^{\text{ten}}\) Grades; denn es gilt:
\[\varepsilon^n=(\varepsilon_1\cdot\varepsilon_2)^{n_1\cdot n_2}=(\varepsilon_1^{n_1})^{n_2}\cdot(\varepsilon_2^{n_2})^{n_1}=1.\]
Sind auch \(\varepsilon_1'\), \(\varepsilon_2'\) Einheitswurzeln der Grade \(n_1\), \(n_2\), so folgt aus \(\varepsilon_1'\cdot\varepsilon_2'=\varepsilon_1\cdot\varepsilon_2\) notwendig \(\varepsilon_1'=\varepsilon_1\), \(\varepsilon_2'=\varepsilon_2\); denn man hat:
\[\varepsilon_1'\cdot\varepsilon_1^{-1}=\varepsilon_2\cdot\varepsilon_2'^{-1},\]
und da links eine Einheitswurzel des Grades \(n_1\), rechts eine solche des Grades \(n_2\) steht, so sind nach der vorausgeschickten Betrachtung beide gleich 1, also \(\varepsilon_1'=\varepsilon_1\), \(\varepsilon_2'=\varepsilon_2\). Da man \(n_1\) Einheitswurzeln des Grades \(n_1\), \(n_2\) des Grades \(n_2\) und \(n=n_1\cdot n_2\) des Grades \(n\) hat, so folgt: \emph{Ist \(n=n_1\cdot n_2\) das Produkt zweier teilerfremder Zahlen, so ist jede Einheitswurzel \(n^{\text{ten}}\) Grades in einer und nur einer Art als Produkt zweier Einheitswurzeln der Grade \(n_1\), \(n_2\) darstellbar.}

Ist von den Faktoren des Produktes \(\varepsilon_1\cdot\varepsilon_2\) einer, etwa der erste \(\varepsilon_1\), eine imprimitive Einheitswurzel \(n_1^{\text{ten}}\) Grades, und zwar eine primitive des Grades \(n_1'\), der ein echter Teiler von \(n_1\) ist, so ist \(\varepsilon_1\cdot\varepsilon_2\) eine Einheitswurzel des Grades \(n_1'\cdot n_2\), also eine imprimitive Wurzel des Grades \(n=n_1\cdot n_2\). Soll demnach \(\varepsilon=\varepsilon_1\cdot\varepsilon_2\) eine primitive Einheitswurzel \(n^{\text{ten}}\) Grades sein, so müssen \(\varepsilon_1\) und \(\varepsilon_2\) solche der Grade \(n_1\) und \(n_2\) sein. Nun hat man nur \(\varphi(n_1)\) primitive \(\varepsilon_1\) und \(\varphi(n_2)\) primitive \(\varepsilon_2\), also \(\varphi(n_1)\cdot\varphi(n_2)\) Produkte \(\varepsilon_1\cdot\varepsilon_2\). Da die Anzahl der primitiven \(\varepsilon\) des Grades \(n\) aber \(\varphi(n)=\varphi(n_1)\cdot\varphi(n_2)\) ist, so folgt: \emph{Jede primitive Einheitswurzel \(\varepsilon\) des Grades \(n\) ist in einer und nur einer Art als Produkt \(\varepsilon_1\cdot\varepsilon_2\) zweier primitiver Einheitswurzeln \(\varepsilon_1\), \(\varepsilon_2\) der Grade \(n_1\), \(n_2\) darstellbar, wie auch umgekehrt jedes solche Produkt ein primitives \(\varepsilon\) des Grades \(n\) liefert.}

\Head{\SecKey{3.5-s2}\HeadMark{3.5-h1150}{§ 2. Irreduzibilität der Kreisteilungsgleichung}§ 2. Irreduzibilität der Kreisteilungsgleichung.}
Seitdem \Sp{Gauß} in § 341 der „Disquisitiones arithmeticae“ die Irreduzibilität der Kreisteilungsgleichung \Go{or-eq-1146-10}{(10)}, \Go{or-f-FR1-401}{S. 401}, im rationalen Körper \(\mathfrak{R}\) für den Fall eines Primzahlgrades \(n=p\) nachgewiesen hatte, ist dieser Gegenstand für Primzahlen und Primzahlpotenzen \(n\) sowie für zusammengesetzte Grade \(n\) oft behandelt. Es mag hier zunächst eine für den Fall \(n=p^{\nu}\) gültige Überlegung \Sp{Kroneckers}\Fn{„Démonstration de l'irréductibilité etc.“, Journ. de math., sér. II, Bd. 1 (1856).} ausgeführt werden.

\NFolio{FR1}{404}Wäre die für \(n=p^{\nu}\) in \Go{or-eq-1146-12}{(12)}, \Go{or-f-FR1-401}{S. 401}, gegebene Kreisteilungsgleichung \(f(z)=0\), sei\Sic{131} im rationalen Körper \(\mathfrak{R}\) reduzibel, so mag gesetzt werden:
\[\EqKey{or-eq-1152-1}f(z)=\varphi(z)\cdot\psi(z)=0,\tag{1}\]
wo wir \(\varphi(z)\) und \(\psi(z)\) mit den höchsten Koeffizienten 1 versehen können. Die übrigen Koeffizienten sind dann nach dem Gaußschen Satze von \Go{or-f-FR1-6}{S. 6} ganze Zahlen. Da \(\varphi(1)\), \(\psi(1)\) von 0 verschiedene ganze Zahlen sind und \(f(1)=p\) ist, so folgt \(\varphi(1)\cdot\psi(1)=p\), so daß eine der ganzen Zahlen \(\varphi(1)\) und \(\psi(1)\) gleich \(\pm 1\) und die andere gleich \(\pm p\) ist. Es sei etwa:
\[\EqKey{or-eq-1152-2}\varphi(1)=\pm 1.\tag{2}\]

Ist \(\varepsilon\) irgend eine primitive \(n^{\text{te}}\) Einheitswurzel, so sind alle in der Reihe \(\varepsilon\), \(\varepsilon^2\), \(\cdots\), \(\varepsilon^{p-1}\), \(\varepsilon^{p+1}\), \(\cdots\) enthalten, wo die Exponenten die \(m=\varphi(n)\) durch \(p\) nicht teilbaren Zahlen der Reihe 1, 2, \(\cdots\), \(n-1\) sind. Unter diesen Wurzeln finden sich auch alle Lösungen der Gleichung \(\varphi(z)=0\), so daß:
\[\varphi(\varepsilon)\cdot\varphi(\varepsilon^2)\cdots\varphi(\varepsilon^{p-1})\cdot\varphi(\varepsilon^{p+1})\cdots=0\]
gilt und damit die Gleichung:
\[\varphi(z)\cdot\varphi(z^2)\cdots\varphi(z^{p-1})\cdot\varphi(z^{p+1})\cdots=0\]
für jede primitive Einheitswurzel \(\varepsilon\) \(n^{\text{ten}}\) Grades, d. h. für alle \(m\) \emph{verschiedenen} Wurzeln von \(f(z)=0\) erfüllt ist. Es muß demnach die linke Seite der letzten Gleichung den Faktor \(f(z)\) besitzen:
\[\varphi(z)\cdot\varphi(z^2)\cdots\varphi(z^{p-1})\cdot\varphi(z^{p+1})\cdots=f(z)\cdot\chi(z),\]
wo \(\chi(z)\) zufolge des Gaußschen Satzes (\Go{or-f-FR1-6}{S. 6}) wieder eine ganzzahlige Funktion ist. Trägt man \(z=1\) ein und beachtet, daß die Anzahl \(m\) der Faktoren links eine gerade Zahl ist, so folgt wegen \Go{or-eq-1152-2}{(2)} die Gleichung \(1=p\cdot\chi(1)\), wo \(\chi(1)\) eine ganze Zahl ist. Da diese Gleichung einen Widerspruch einschließt, so ist die Zerfällung \Go{or-eq-1152-1}{(1)} ausgeschlossen, \emph{d. h. die Kreisteilungsgleichung \Go{or-eq-1146-12}{(12)}, \Go{or-f-FR1-401}{S. 401}, im Falle einer Primzahlpotenz \(n=p^{\nu}\) ist im rationalen Körper \(\mathfrak{R}\) irreduzibel.}

Für den Fall eines beliebigen zusammengesetzten Grades \(n\) folgen wir dem Gedankengange \Sp{Dedekinds}\Fn{Man vgl. dessen Arbeit „Beweis für die Irreduzibilität der Kreisteilungsgleichungen“, Journ. f. Math., Bd. 54, S. 27 (1856).}. Erhebt man irgend eine Summe \((u+v+w+\cdots)\) von Größen \(u\), \(v\), \(w\), \(\cdots\) in die \(p^{\text{te}}\) Potenz, wo \(p\) eine beliebige Primzahl ist, so gilt:
\[\EqKey{or-eq-1154-3}(u+v+w+\cdots)^p\equiv u^p+v^p+w^p+\cdots \pmod{p},\tag{3}\]
wenn wir zwei ganze Funktionen beliebiger Argumente \(\mkern-8mu\mon{p}\) kongruent nennen, falls sie, gehörig geordnet, bei den in den Argumenten gleichgebauten Gliedern \(\mkern-8mu\mon{p}\) kongruente Koeffizienten haben. Zum Beweise von \Go{or-eq-1154-3}{(3)} hat man nur zu beachten, daß alle Polynomialkoeffizienten der \(p^{\text{ten}}\) Potenz, abgesehen von den bei den Gliedern \(u^p\), \(v^p\), \(\cdots\) auftretenden Koeffizienten 1 nach einem Satze von \Go{or-f-FR1-27}{S. 27} durch \(p\) teilbar sind.

\NFolio{FR1}{405}Es sei nun eine beliebige Gleichung \(\mu^{\text{ten}}\) Grades:
\[g(z)=z^{\mu}+b_1z^{\mu-1}+b_2z^{\mu-2}+\cdots+b_{\mu}=0\tag{4}\]
mit ganzzahligen Koeffizienten \(b\) vorgelegt, deren Wurzeln wir zunächst ohne Beziehung auf die voraufgehenden Entwicklungen \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_{\mu}\) nennen. Die \(-b_1\), \(+b_2\), \(-b_3\), \(\cdots\) sind die symmetrischen Grundfunktionen der \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_{\mu}\):
\[\begin{gathered} -b_1=\varepsilon_1+\varepsilon_2+\cdots+\varepsilon_{\mu},\quad +b_2=\varepsilon_1\varepsilon_2+\varepsilon_1\varepsilon_3+\cdots, \\ -b_3=\varepsilon_1\varepsilon_2\varepsilon_3+\varepsilon_1\varepsilon_2\varepsilon_4+\cdots,\quad \cdots. \end{gathered}\tag{5}\]
Man verstehe jetzt unter \(p\) irgend eine Primzahl und bilde die Gleichung \(\mu^{\text{ten}}\) Grades, deren Wurzeln die \(p^{\text{ten}}\) Potenzen der Zahlen \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_{\mu}\) sind:
\[\EqKey{or-eq-1155-6}G(z)=(z-\varepsilon_1^p)(z-\varepsilon_2^p)\cdots(z-\varepsilon_{\mu}^p)=z^{\mu}+c_1z^{\mu-1}+\cdots+c_{\mu}=0.\tag{6}\]
Die Koeffizienten \(c\) dieser Gleichung sind als ganze ganzzahlige symmetrische Funktionen der \(\varepsilon\) wegen der ganzzahligen \(b\) nach dem Hauptsatze von \Go{or-f-FR1-107}{S. 107} gleichfalls ganze Zahlen. Mit Benutzung der Regel \Go{or-eq-1154-3}{(3)} und des Fermatschen Satzes (vgl. \Go{or-f-FR1-296}{S. 296}) findet sich:
\[\left\{\begin{array}{l} -c_1=\varepsilon_1^p+\varepsilon_2^p+\cdots\equiv(\varepsilon_1+\varepsilon_2+\cdots)^p\equiv(-b_1)^p\equiv-b_1, \\ +c_2=\varepsilon_1^p\cdot\varepsilon_2^p+\varepsilon_1^p\varepsilon_3^p+\cdots\equiv(\varepsilon_1\varepsilon_2+\varepsilon_1\varepsilon_3+\cdots)^p\equiv b_2^p\equiv b_2, \\ \hdotsfor{1} \end{array}\right\}\pmod{p}\FnM{or4},\tag{7}\]\FnT{or4}{Wegen der Vorzeichen beachte man, daß im Falle \(p=2\) jede Zahl \(\mkern-8mu\mon{p}\) ihrer entgegengesetzten Zahl kongruent ist}
so daß man die Kongruenz gewinnt:
\[\EqKey{or-eq-1155-8}G(z)\equiv g(z) \pmod{p}.\tag{8}\]
Dabei besteht der Satz: \emph{Ist \(g(z)\) im rationalen Körper \(\mathfrak{R}\) irreduzibel, und sind die Zahlen \(\varepsilon_1^p\), \(\varepsilon_2^p\), \(\cdots\), \(\varepsilon_{\mu}^p\) durchweg verschieden, so ist auch \(G(z)\) in \(\mathfrak{R}\) irreduzibel.} Ist nämlich \(h(z)=0\) der irreduzibele Bestandteil der Gleichung \Go{or-eq-1155-6}{(6)}, der die Wurzel \(\varepsilon_1^p\) hat, so hat die „Gleichung \(h(z^p)=0\) in \(\mathfrak{R}\)“ mit der irreduzibelen Gleichung \(g(z)=0\) die Wurzel \(\varepsilon_1\) und also nach \Go{or-f-FR1-358}{S. 358} alle Wurzeln \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_{\mu}\) gemein. Es gilt also auch:
\[h(\varepsilon_2^p)=0,\quad h(\varepsilon_3^p)=0,\quad \cdots,\quad h(\varepsilon_{\mu}^p)=0,\]
d. h. \(h(z)\) ist mit \(G(z)\) identisch.

Es bedeute nun wieder \(\varepsilon\) eine der \(m\) primitiven Einheitswurzeln des beliebigen Grades \(n\), und es sei \(g(z)=0\) der in \(\mathfrak{R}\) irreduzibele Bestandteil \(\mu^{\text{ten}}\) Grades der Gleichung \Go{or-eq-1146-10}{(10)}, \Go{or-f-FR1-401}{S. 401}, der \(\varepsilon\) zur Wurzel hat. Der höchste Koeffizient von \(g(z)\) werde gleich 1 genommen, die übrigen Koeffizienten sind dann nach dem Gaußschen Satze von \Go{or-f-FR1-6}{S. 6} ganze Zahlen. Ist \(\nu\) eine zu \(n\) teilerfremde Zahl, so ist auch \(\varepsilon^{\nu}\) primitiv, und alle Wurzeln von \Go{or-eq-1146-10}{(10)}, \Go{or-f-FR1-401}{S. 401}, sind als solche Potenzen \(\varepsilon^{\nu}\) darstellbar. Können wir zeigen, daß für jedes \(\nu\) die Gleichung \(g(\varepsilon^{\nu})=0\) gilt, so hat die irreduzibele Gleichung \(g(z)=0\) alle \(\mu\Sic{132}\) Wurzeln von \Go{or-eq-1146-10}{(10)}, \Go{or-f-FR1-401}{S. 401}, ist also mit jener Gleichung \(f(z)=0\) identisch, deren Irreduzibilität damit bewiesen sein würde.

\NFolio{FR1}{406}Besonders wichtig ist nun, \emph{daß es genügt, die Gleichung \(g(\varepsilon^p)=0\) für jede in \(n\) nicht aufgehende Primzahl \(p\) zu zeigen.} Ist dies geschehen, so können wir in folgender Art schließen: Aus \(g(\varepsilon^p)=0\) folgt, daß die Gleichung \(g(z^p)\Sic{133}\) mit der irreduzibelen Gleichung \(g(z)=0\) die Wurzel \(\varepsilon\) gemein hat und also durch alle \(\mu\) Lösungen von \(g(z)=0\) befriedigt wird. Da zu diesen Lösungen auch \(\varepsilon^{p'}\) gehört, unter \(p'\) eine mit \(p\) gleiche oder ungleiche, in \(n\) nicht aufgehende Primzahl verstanden, so folgt \(g(\varepsilon^{pp'})=0\). In derselben Weise weiter schließend findet man auch:
\[g(\varepsilon^{pp'p''})=0,\quad g(\varepsilon^{pp'p''p'''})=0,\quad \cdots,\]
also \(g(\varepsilon^{\nu})=0\) für jedes gegen \(n\) teilerfremde \(\nu\). Der Beweis der Irreduzibilität der Kreisteilungsgleichung \Go{or-eq-1146-10}{(10)}, \Go{or-f-FR1-401}{S. 401}, hängt jetzt also an dem Nachweise von \(g(\varepsilon^p)=0\) für jede in \(n\) nicht aufgehende Primzahl \(p\).

Es seien nun \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_{\mu}\) die Wurzeln von \(g(z)=0\) und \(p\) irgend eine in \(n\) nicht enthaltene Primzahl. Nach dem letzten Satze von \Go{or-f-FR1-400}{S. 400} sind dann \(\varepsilon_1^p\), \(\varepsilon_2^p\), \(\cdots\), \(\varepsilon_{\mu}^p\) durchweg \emph{verschieden}, so daß nach der vorausgesandten Betrachtung die zugehörige Gleichung \Go{or-eq-1155-6}{(6)} ebenso wie \(g(z)=0\) in \(\mathfrak{R}\) irreduzibel ist. Nach \Go{or-f-FR1-358}{S. 358} sind somit die Gleichungen \(g(z)=0\) und \(G(z)=0\) entweder miteinander identisch --- und dann hat auch \(g(z)=0\) die Wurzel \(z=\varepsilon^p\) der anderen Gleichung, es ist \(g(\varepsilon^p)=0\), und damit ist die Irreduzibilität der Gleichung \Go{or-eq-1146-10}{(10)}, \Go{or-f-FR1-401}{S. 401}, erkannt --- oder die Gleichungen \(g(z)=0\) und \(G(z)=0\) haben keine Wurzel gemein. Dann läßt sich aber leicht ein Widerspruch aufweisen. Die beiden teilerfremden Funktionen \(g(z)\) und \(G(z)\) sind nämlich Teiler von \((z^n-1)\). Man setze also:
\[z^n-1=g(z)G(z)\varphi(z)\]
und hat auch in \(\varphi(z)\) eine ganze ganzzahlige Funktion (vgl. den Satz von Gauß, \Go{or-f-FR1-6}{S. 6}). Aus \Go{or-eq-1155-8}{(8)} folgt:
\[\EqKey{or-eq-1158-9}z^n-1\equiv\left(g(z)\right)^2\varphi(z) \pmod{p}\tag{9}\]
sowie weiter durch Differentiation nach \(z\):
\[\EqKey{or-eq-1158-10}nz^{n-1}\equiv g(z)\psi(z) \pmod{p},\tag{10}\]
wo auch \(\psi(z)\) eine ganze ganzzahlige Funktion ist. Aus \Go{or-eq-1158-9}{(9)} und \Go{or-eq-1158-10}{(10)} ergibt sich:
\[n\equiv g(z)\left(z\psi(z)-ng(z)\varphi(z)\right) \pmod{p}.\]
Der Klammerausdruck rechts liefere nach abfallenden Potenzen von \(z\) geordnet die ganze ganzzahlige Funktion \(\chi(z)\); dann ist:
\[\EqKey{or-eq-1158-11}g(z)\chi(z)\equiv n \pmod{p}.\tag{11}\]
Dies Ergebnis schließt einen Widerspruch ein. Man kann nämlich in \(\chi(z)\) ohne Änderung der Kongruenz \Go{or-eq-1158-11}{(11)} alle Glieder fortlassen, deren Koeffizienten durch \(p\) teilbar sind. Es müssen dann noch Glieder übrig bleiben, da \(g(z)\chi(z)\equiv n\) und nicht \(\equiv 0 \pmod{p}\) ist. Ist \(e_0z^{\lambda}\) das höchste verbliebene Glied, so ist \(e_0z^{\lambda+\mu}\) das höchste Glied in dem nach abfallenden Potenzen von \(z\) geordneten Produkte \(g(z)\chi(z)\). Aber in diesem Produkte ist zufolge \Go{or-eq-1158-11}{(11)} nur das Absolutglied teilerfremd gegen \(p\), so daß \(\lambda=0\), \NFolio{FR1}{407}\(\mu=0\) im Widerspruch zu \(\mu>0\) folgen würde. Die Annahme, die Funktionen \(g(z)\) und \(G(z)\) seien verschieden, ist also nicht haltbar, \emph{und damit ist die Irreduzibilität der Kreisteilungsgleichung \Go{or-eq-1146-10}{(10)}, \Go{or-f-FR1-401}{S. 401}, des beliebigen Grades \(n\) bewiesen.}

Es schließt sich hieran noch der allgemeinere Satz: \emph{Die in \Go{or-eq-1146-10}{(10)}, \Go{or-f-FR1-401}{S. 401}, gegebene Kreisteilungsgleichung \(f(z)=0\) des Grades \(n\) ist irreduzibel auch in einem Körper \(\mathfrak{K}\), der aus \(\mathfrak{R}\) durch Adjunktion irgendwelcher Einheitswurzeln von Graden entsteht, die gegen \(n\) teilerfremd sind.} Sind \(n'\), \(n''\), \(\cdots\) die Grade der adjungierten Wurzeln \(\eta'\), \(\eta''\), \(\cdots\), so können diese als Einheitswurzeln des Grades \(l\) angesehen werden, wo \(l\) das kleinste gemeinschaftliche Vielfache von \(n'\), \(n''\), \(\cdots\) ist. Der Körper \((\mathfrak{R},\penalty300  \eta',\penalty300  \eta'',\penalty300  \cdots)\) ist dann ein Teiler des Körpers \(\mathfrak{K}=(\mathfrak{R}, \eta)\), wenn \(\eta\) eine primitive Einheitswurzel des gegen \(n\) teilerfremden Grades \(l\) ist. Wir dürfen also sogleich die Frage der Reduzibilität von \(f(z)\) im Körper \(\mathfrak{K}=(\mathfrak{R}, \eta)\) aufwerfen.

Ist nun \(\varepsilon\) eine primitive Einheitswurzel \(n^{\text{ten}}\) Grades, so ist \(\varepsilon\eta\) eine solche des Grades \(ln\) (vgl. \Go{or-f-FR1-403}{S. 403}). Da \(l\) und \(n\) teilerfremd sind, so kann man zwei ganze Zahlen \(\lambda\) und \(\nu\) angeben, die der Gleichung:
\[\EqKey{or-eq-1160-12}\lambda l+\nu n=1\tag{12}\]
genügen\Fn{Die Zahlen 0, \(n\), \(2n\), \(3n\), \(\cdots\), \((l-1)n\) bilden ein System von \(l\) \(\mkern-8mu\mon{l}\) inkongruenten Zahlen, von denen eine, etwa \(\nu n\), in die durch 1 repräsentierte Zahlklasse \(\mkern-8mu\mon{l}\) hineingehört. Aus \(\nu n\equiv 1 \pmod{l}\) folgt die Existenz einer die Gleichung \(\nu n-1=-\lambda l\) befriedigenden ganzen Zahl \(\lambda\).}. Aus \Go{or-eq-1160-12}{(12)} ergibt sich für die primitive Wurzel \(\theta=\varepsilon\eta\) des Grades \(ln\):
\[\EqKey{or-eq-1160-13}\theta^{\lambda l}=\varepsilon^{1-\nu n}\cdot\eta^{\lambda l}=\varepsilon,\quad \theta^{\nu n}=\varepsilon^{\nu n}\cdot\eta^{1-\lambda l}=\eta.\tag{13}\]

Es sei nun \(h(z, \eta)=0\) der im Körper \(\mathfrak{K}\) irreduzibele Bestandteil von \(f(z)=0\), der die Wurzel \(z=\varepsilon\) hat. Dann gilt zufolge \Go{or-eq-1160-13}{(13)}:
\[\EqKey{or-eq-1161-14}h(\theta^{\lambda l}, \theta^{\nu n})=0\tag{14}\]
als eine für \(\theta\) gültige „Gleichung in \(\mathfrak{R}\)“. Wegen der Irreduzibilität der Kreisteilungsgleichung des Grades \(ln\) bleibt die Gleichung \Go{or-eq-1161-14}{(14)} richtig, wenn man \(\theta\) durch irgend eine Potenz \(\theta^k\) mit einem gegen \(ln\) teilerfremden \(k\) ersetzt:
\[\EqKey{or-eq-1161-15}h(\theta^{k\lambda l}, \theta^{k\nu n})=0.\tag{15}\]
Ein solches \(k\) erhält man, wenn man \(k=\varkappa l+1\) setzt und \(\varkappa\) als ganze, die Kongruenz:
\[k=\varkappa l+1\equiv\mu \pmod{n}\]
befriedigende Zahl wählt, unter \(\mu\) eine „beliebige“ zu \(n\) teilerfremde Zahl verstanden\Fn{Die Kongruenz ist für \(\varkappa\) lösbar, da der Koeffizient \(l\) von \(\varkappa\) teilerfremd gegen den Modul \(n\) ist.}. Trägt man \(k\) in \Go{or-eq-1161-15}{(15)} ein, so folgt wegen \Go{or-eq-1160-13}{(13)}:
\[h(\varepsilon^{\mu}, \eta)=0,\]
so daß die Gleichung \(h(z, \eta)=0\) durch alle Wurzeln von \(f(z)=0\) befriedigt wird und also mit \(f(z)=0\) identisch ist. Also ist \(f(z)\) auch in \(\mathfrak{K}\) irreduzibel.

\NFolio{FR1}{408}\Head{\SecKey{3.5-s3}\HeadMark{3.5-h1162}{§ 3. Diskriminante der Kreisteilungsgleichung bei Primzahlgrad}§ 3. Diskriminante der Kreisteilungsgleichung bei Primzahlgrad.}
Ist der Grad \(n\) eine ungerade Primzahl \(p\), so hat die irreduzibele Kreisteilungsgleichung die Gestalt:
\[\EqKey{or-eq-1163-1}f(z)=z^{p-1}+z^{p-2}+\cdots+z+1=0.\tag{1}\]
Um die Diskriminante \(D\) dieser Gleichung zu berechnen, legen wir für \(D\) die Darstellung \Go{or-eq-337-15}{(15)}, \Go{or-f-FR1-111}{S. 111}, zugrunde:
\[\EqKey{or-eq-1163-2}D=(-1)^{\frac{p-1}{2}}f'(\varepsilon_1)f'(\varepsilon_2)\cdots f'(\varepsilon_{p-1}),\tag{2}\]
unter \(\varepsilon_1=\varepsilon\), \(\varepsilon_2=\varepsilon^2\), \(\varepsilon_3=\varepsilon^3\), \(\cdots\) die \((p-1)\) primitiven \(p^{\text{ten}}\) Einheitswurzeln in der \Go{or-f-FR1-400}{S. 400} vereinbarten Reihenfolge verstanden\Fn{Wegen der Gleichung \Go{or-eq-1163-2}{(2)} beachte man, daß der Koeffizient des höchsten Gliedes der Gleichung \Go{or-eq-1163-1}{(1)} gleich 1 ist, und daß für jede ungerade Zahl \(p\) \(\mkern-8mu\mon{2}\) die Kongruenz \(\frac{1}{2}(p-1)(p-2)\equiv\frac{1}{2}(p-1)\) gültig ist.}. Durch Differentiation der Gleichung \(z^p-1=(z-1)f(z)\) nach \(z\) folgt:
\[pz^{p-1}=f(z)+(z-1)f'(z)\]
und hieraus, wenn man \(z=\varepsilon_k\) setzt:
\[p\varepsilon_k^{p-1}=-(1-\varepsilon_k)f'(\varepsilon_k).\]
Da \((p-1)\) gerade und das Produkt der \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_{p-1}\) zufolge \Go{or-eq-1163-1}{(1)} gleich 1 ist, so hat man:
\[p^{p-1}=\prod_{k=1}^{p-1}f'(\varepsilon_k)\cdot\prod_{k=1}^{p-1}(1-\varepsilon_k)=(-1)^{\frac{p-1}{2}}D\cdot f(1).\]
Da \(f(1)=p\) ist, so folgt: \emph{Die Diskriminante \(D\) der irreduzibelen Kreisteilungsgleichung des Primzahlgrades \(p\) hat den Wert:}
\[\EqKey{or-xq-408-3}D=(-1)^{\frac{p-1}{2}}p^{p-2}.\tag{3}\]

Das Differenzenprodukt:
\[\EqKey{or-eq-1164-4}\begin{array}{r} P=(\varepsilon_1-\varepsilon_2)(\varepsilon_1-\varepsilon_3)(\varepsilon_1-\varepsilon_4)\cdots(\varepsilon_1-\varepsilon_{p-1}) \\ \cdot(\varepsilon_2-\varepsilon_3)(\varepsilon_2-\varepsilon_4)\cdots(\varepsilon_2-\varepsilon_{p-1}) \\ \hdotsfor{1} \\ \cdot(\varepsilon_{p-2}-\varepsilon_{p-1}) \end{array}\tag{4}\]
der \((p-1)\) Wurzeln von \Go{or-eq-1163-1}{(1)}, dessen Quadrat die Diskriminante \(D\) liefert, ist somit bis auf das Vorzeichen auch bereits bestimmt:
\[P=\pm p^{\frac{p-3}{2}}\cdot i^{\frac{p-1}{2}}\sqrt{p}.\tag{5}\]
Die Feststellung des Vorzeichens aber erweist sich als umständlich. Um diese Aufgabe sogleich unter etwas allgemeineren Voraussetzungen zu lösen, bemerken wir, daß alle Wurzeln von \Go{or-eq-1163-1}{(1)} nach \Go{or-f-FR1-400}{S. 400} als die \((p-1)\) \NFolio{FR1}{409}ersten Potenzen irgend einer unter ihnen \(\varepsilon_k\) darstellbar sind. Schreiben wir an Stelle von \Go{or-eq-1164-4}{(4)}:
\[\EqKey{or-eq-1164-6}\begin{array}{r} P_k=(\varepsilon_k-\varepsilon_k^2)(\varepsilon_k-\varepsilon_k^3)(\varepsilon_k-\varepsilon_k^4)\cdots(\varepsilon_k-\varepsilon_k^{p-1}) \\ \cdot(\varepsilon_k^2-\varepsilon_k^3)(\varepsilon_k^2-\varepsilon_k^4)\cdots(\varepsilon_k^2-\varepsilon_k^{p-1}) \\ \hdotsfor{1} \\ \cdot(\varepsilon_k^{p-2}-\varepsilon_k^{p-1}), \end{array}\tag{6}\]
so haben wir \((p-1)\) Darstellungen des Differenzenproduktes, die abgesehen vom Vorzeichen, alle den gleichen Wert haben. Wir schreiben nun, unter \(\zeta_k\) den Wert \(+1\) oder \(-1\) verstanden:
\[\EqKey{or-eq-1164-7}P_k=\zeta_k\cdot p^{\frac{p-3}{2}}\cdot i^{\frac{p-1}{2}}\sqrt{p}\tag{7}\]
und haben die Abhängigkeit des Zeichens \(\zeta_k\) von der Auswahl der Zahl \(k\) festzustellen. Die Quadratwurzel \(\sqrt{p}\) soll hierbei mit positivem Vorzeichen genommen werden.

Die \(\frac{(p-1)(p-2)}{2}\) Faktoren des Produktes \Go{or-eq-1164-6}{(6)} sind in einem dreieckigen Schema angeordnet. Wir greifen zunächst die \(\frac{p-1}{2}\) in der einen Mittellinie stehenden Faktoren \((\varepsilon_k-\varepsilon_k^{p-1})\), \((\varepsilon_k^2-\varepsilon_k^{p-2})\), \(\cdots\) auf und fassen sie zu dem Teilprodukte zusammen:
\[\EqKey{or-eq-1165-8}P_k'=(\varepsilon_k-\varepsilon_k^{p-1})(\varepsilon_k^2-\varepsilon_k^{p-2})\cdots\left(\varepsilon_k^{\frac{p-1}{2}}-\varepsilon_k^{\frac{p+1}{2}}\right),\tag{8}\]
dem wir auch die Gestalt geben können:
\[\EqKey{or-eq-1165-9}P_k'=2^{\frac{p-1}{2}}\cdot i^{\frac{p-1}{2}}\sin\frac{2k\pi}{p}\cdot\sin\frac{4k\pi}{p}\cdots\sin\frac{(p-1)k\pi}{p}\tag{9}\]
Von je zwei zur Mittellinie symmetrisch stehenden Faktoren \((\varepsilon_k^l-\varepsilon_k^m)\) und \((\varepsilon_k^{p-m}-\varepsilon_k^{p-l})\) geht der eine in den anderen durch Vorzeichenwechsel des reellen Bestandteiles über. Je zwei solche Faktoren liefern also ein reelles und negatives Produkt. Da wir:
\[\frac{1}{2}\left(\frac{(p-1)(p-2)}{2}-\frac{p-1}{2}\right)=\frac{(p-1)(p-3)}{4},\]
also eine gerade Anzahl\Fn{Von den geraden Zahlen \((p-1)\) und \((p-3)\) ist eine durch 4 teilbar.} solcher Faktorenpaare haben, so ist ihr Gesamtprodukt reell und positiv. Hiernach ist, wie man durch Vergleich von \Go{or-eq-1164-7}{(7)} und \Go{or-eq-1165-9}{(9)} findet, das gesuchte Vorzeichen \(\zeta_k\) mit dem Vorzeichen des in \Go{or-eq-1165-9}{(9)} rechts stehenden Sinus-Produktes gleich:
\[\zeta_k=\operatorname{sgn}\left(\sin\frac{2k\pi}{p}\cdot\sin\frac{4k\pi}{p}\cdots\sin\frac{(p-1)k\pi}{p}\right).\tag{10}\]

Um dies Vorzeichen zu bestimmen, haben wir die Zahlen \(k\), \(2k\), \(3k\), \(\cdots\), \(\frac{p-1}{2}k\) \(\mkern-8mu\mon{p}\) auf ihre „absolut“ kleinsten Reste, d. h. auf Zahlen der Reihe:
\[-\frac{p-1}{2}, \cdots, -2, -1, 1, 2, \cdots, \frac{p-1}{2}\] \NFolio{FR1}{410}zu reduzieren. Dann ist \(\zeta_k\) gleich \(+1\) oder \(-1\), je nachdem hierbei eine gerade oder ungerade Anzahl negativer Reste gewonnen wird. Absolut genommen sind die Reste wieder die Zahlen 1, 2, \(\cdots\), \(\frac{p-1}{2}\); denn für keine zwei verschiedene Zahlen \(\alpha\), \(\beta\) aus der Reihe 1, 2, \(\cdots\), \(\frac{p-1}{2}\) kann eine der Kongruenzen:
\[\alpha k\equiv\beta k,\quad \alpha k\equiv-\beta k \pmod{p}\]
bestehen. Das Produkt der Zahlen \(k\), \(2k\), \(3k\), \(\cdots\), \(\frac{p-1}{2}k\) ist also kongruent dem Produkte der positiv genommenen Reste 1, 2, \(\cdots\), \(\frac{p-1}{2}\), multipliziert mit dem Signum \(\zeta_k\):
\[k\cdot 2k\cdot 3k\cdots\frac{p-1}{2}k\equiv\zeta_k\cdot 1\cdot 2\cdots\frac{p-1}{2} \pmod{p},\]
woraus sich:
\[\zeta_k\equiv k^{\frac{p-1}{2}} \pmod{p}\tag{11}\]
ergibt. Hiermit sind wir zu bekannten Elementarsätzen der Zahlentheorie zurückgeführt und erkennen in \(\zeta_k\) das \emph{Legendresche Zeichen} \(\left(\frac{k}{p}\right)\) aus der Theorie der „quadratischen Reste“\Fn{Vgl. das Nähere bei „Dirichlet-Dedekind“, S. 75 ff.}. Als Ergebnis ist zu notieren: \emph{Das Differenzenprodukt \Go{or-eq-1164-6}{(6)} hat den Wert:}
\[\EqKey{or-eq-1166-12}P_k=\left(\frac{k}{p}\right)p^{\frac{p-3}{2}}i^{\frac{p-1}{2}}\sqrt{p}\tag{12}\]
\emph{mit positiv genommener Wurzel \(\sqrt{p}\).}

Das Teilprodukt \Go{or-eq-1165-8}{(8)} kann in folgende zwei Gestalten gesetzt werden:
\[\begin{aligned} P_k'&=(-1)^{\frac{p-1}{2}}\varepsilon_k^{-1}\cdot\varepsilon_k^{-2}\cdots\varepsilon_k^{-\frac{p-1}{2}}(1-\varepsilon_k^2)(1-\varepsilon_k^4)\cdots(1-\varepsilon_k^{p-1}), \\ P_k'&=\varepsilon_k\cdot\varepsilon_k^2\cdots\varepsilon_k^{\frac{p-1}{2}}(1-\varepsilon_k^{p-2})(1-\varepsilon_k^{p-4})\cdots(1-\varepsilon_k). \end{aligned}\]
Durch Multiplikation dieser beiden Gleichungen miteinander folgt:
\[\begin{aligned} P_k'^2&=(-1)^{\frac{p-1}{2}}(1-\varepsilon_k)(1-\varepsilon_k^2)(1-\varepsilon_k^3)\cdots(1-\varepsilon_k^{p-1}) \\ &=(-1)^{\frac{p-1}{2}}f(1)=(-1)^{\frac{p-1}{2}}p. \end{aligned}\]
Da nun \(P_k'\) durch Multiplikation mit einem „positiven“ Faktor in \(P_k\) übergeht, so ergibt der Vergleich mit \Go{or-eq-1166-12}{(12)} als Wert des Teilproduktes \(P_k'\):
\[P_k'=\left(\frac{k}{p}\right)i^{\frac{p-1}{2}}\sqrt{p},\tag{13}\]
wo die Quadratwurzel \(\sqrt{p}\) \emph{positiv} zu nehmen ist.

\Head{\SecKey{3.5-s4}\HeadMark{3.5-h1168}{§ 4. Metazyklische, Abelsche und zyklische Gleichungen}§ 4. Metazyklische, Abelsche und zyklische Gleichungen.}
Nach den hiermit beendeten Feststellungen über die Kreisteilungsgleichungen knüpfen wir wieder an eine beliebige Gleichung \(n^{\text{ten}}\) Grades:
\[\EqKey{or-eq-1169-1}f(z)=z^n+a_1z^{n-1}+a_2z^{n-2}+\cdots+a_n=0\tag{1}\] \NFolio{FR1}{411}an, deren Koeffizienten einem zugrunde zu legenden Körper \(\mathfrak{K}\) angehören. Es bleibe dahingestellt, ob \(\mathfrak{K}\) der Körper \((\mathfrak{R},\penalty300  a_1,\penalty300  a_2,\penalty300  \cdots,\penalty300  a_n)\) ist oder aus diesem Körper durch Adjunktion weiterer Zahlen hervorgeht. Die Irreduzibilität von \(f(z)\) in \(\mathfrak{K}\) ist zwar nicht eine unbedingte Voraussetzung für alle weiter folgenden Betrachtungen. Jede Galoissche Resolvente von \Go{or-eq-1169-1}{(1)} ist indessen in \(\mathfrak{K}\) irreduzibel, und da der Lösungsprozeß nach dem Hauptsatze von \Go{or-f-FR1-383}{S. 383} an eine solche Resolvente anknüpft, so bedeutet es keine wesentliche Beschränkung, wenn wir auch die Gleichung \Go{or-eq-1169-1}{(1)} weiterhin als \emph{in \(\mathfrak{K}\) irreduzibel} voraussetzen\Fn{Bei einer in \(\mathfrak{K}\) reduzibelen Gleichung wird man zweckmäßig zunächst die Zerlegung vornehmen und die nachfolgende Betrachtung an die einzelnen irreduzibelen Bestandteile anknüpfen.}. Wir erinnern daran, daß eine in \(\mathfrak{K}\) nicht enthaltene Zahl als eine „\emph{natürliche Irrationalität}“ der Gleichung \Go{or-eq-1169-1}{(1)} bezeichnet wird, falls sie dem Galoisschen Körper der Gleichung \Go{or-eq-1169-1}{(1)} angehört. Eine diesem Körper nicht angehörende Zahl, die beim Lösungsprozesse der Gleichung etwa benutzt wird, heißt demgegenüber eine „\emph{akzessorische Irrationalität}“ der Gleichung \Go{or-eq-1169-1}{(1)}.

Die Gleichung \Go{or-eq-1169-1}{(1)} soll nun eine „\emph{metazyklische Gleichung}“ genannt werden, falls ihre Galoissche Gruppe \(\mathfrak{G}_m\) metazyklisch ist. Die Indexreihe der \(\mathfrak{G}_m\) besteht dann aus lauter \emph{Primzahlen} \(t_1\), \(t_2\), \(t_3\), \(\cdots\), deren Produkt gleich \(m\) ist. Nach dem Hauptsatze von \Go{or-f-FR1-383}{S. 383} besteht der Lösungsprozeß der metazykischen\Sic{134} Gleichung \Go{or-eq-1169-1}{(1)} in der Lösung einer Kette von Normalgleichungen der Grade \(t_1\), \(t_2\), \(t_3\), \(\cdots\) mit \emph{einfachen} Galoisschen Gruppen \(\mathfrak{G}_{t_1}\), \(\mathfrak{G}_{t_2}\), \(\mathfrak{G}_{t_3}\), \(\cdots\), die als Gruppen von Primzahlordnung \emph{zyklisch} sind.

Zu den metazyklischen Gruppen gehören insbesondere die kommutativen oder Abelschen Gruppen. Die in \(\mathfrak{K}\) irreduzibele Gleichung \Go{or-eq-1169-1}{(1)} heiße eine „\emph{Abelsche Gleichung}“, wenn ihre Galoissche Gruppe \(\mathfrak{G}_m\) eine kommutative oder Abelsche Gruppe ist. Bezeichnen wir die Wurzeln der Gleichung durch \(\theta=\theta_0\), \(\theta_1\), \(\cdots\), \(\theta_{n-1}\), so gibt es in der „transitiven“ Gruppe \(\mathfrak{G}_m\) der Gleichung \Go{or-eq-1169-1}{(1)} sicher \(n\) Permutationen \(S_0=1\), \(S_1\), \(S_2\), \(\cdots\), \(S_{n-1}\), von denen \(S_k\) die Wurzel \(\theta=\theta_0\) durch \(\theta_k\) ersetzt. \emph{Diese \(n\) Permutationen bilden bereits die ganze Galoissche Gruppe der Gleichung \Go{or-eq-1169-1}{(1)}.} Es liefern nämlich alle Permutationen dieser Gruppe, die \(\theta_0\) in sich selbst überführen, einen Teiler \(\mathfrak{G}_{\mu}\). Der konjugierte Teiler \(S_k\cdot\mathfrak{G}_{\mu}\cdot S_k^{-1}\) umfaßt dann alle Permutationen der Galoisschen Gruppe, die \(\theta_k\) in sich überführen. Aber eine kommutative Gruppe hat nur Normalteiler, so daß \(S_k\cdot\mathfrak{G}_{\mu}\cdot S_k^{-1}=\mathfrak{G}_{\mu}\) ist. Also wird durch die Permutationen der \(\mathfrak{G}_{\mu}\) jede Wurzel \(\theta_k\) in sich übergeführt, so daß \(\mathfrak{G}_{\mu}\) nur aus der identischen Permutation 1 besteht. Führt neben \(S_k\) auch \(S_k'\) die Wurzel \(\theta_0\) in \(\theta_k\) über, so führt \(S_k^{-1}\cdot S_k'\) die Wurzel \(\theta_0\) in sich selbst über, so daß \(S_k^{-1}\cdot S_k'=1\) und also \(S_k'=S_k\) folgt. Es gibt also eine und nur eine Permutation \(S_k\) in der Galoisschen Gruppe, die \(\theta_0\) in \(\theta_k\) überführt, womit der aufgestellte Satz bewiesen ist. Es schließt sich nach \Go{or-f-FR1-383}{S. 383} ff. unmittelbar der folgende Satz an: \emph{Die Galoissche Gruppe der in \(\mathfrak{K}\) irreduzibelen Abelschen Gleichung \(n^{\text{ten}}\) Grades ist eine einfach transitive \(\mathfrak{G}_n\) der Ordnung \(n\), der Galoissche Körper ist als Körper \(n^{\text{ten}}\) Grades} \NFolio{FR1}{412}\emph{bereits durch \((\mathfrak{K}, \theta)\) gegeben; es handelt sich hier also um eine Normalgleichung, die ihre eigene Galoissche Resolvente ist.}

Jede Wurzel \(\theta_k\) der Abelschen Gleichung ist in einer ersten unter ihnen \(\theta=\theta_0\) rational mit Koeffizienten aus \(\mathfrak{K}\) in der Gestalt \(\theta_k=R_k(\theta)\) darstellbar. Übt man die Permutation \(S_l\) aus, so bleibt diese Gleichung zwischen \(\theta_k\) und \(\theta\) auch für die Wurzeln \(\theta_m\) und \(\theta_l=R_l(\theta)\), in welche \(\theta_k\) und \(\theta\) durch \(S_l\) übergeführt werden, bestehen:
\[\theta_m=R_k\left(R_l(\theta)\right).\]
Die Wurzel \(\theta_m\) geht hiernach aus \(\theta\) durch die Permutation \(S_l\cdot S_k\) hervor. Die gleiche Wirkung übt auch \(S_k\cdot S_l\) aus, so daß wir auch:
\[\theta_m=R_l\left(R_k(\theta)\right)\]
finden. Wir erinnern daran, daß wir der Gleichung \(\theta_k=R_k(\theta)\) die Gestalt:
\[\EqKey{or-eq-1172-2}\theta_k=R_k(\theta)=c_{k,0}+c_{k,1}\theta+c_{k,2}\theta^2+\cdots+c_{k,n-1}\theta^{n-1}\tag{2}\]
mit Koeffizienten \(c\) aus \(\mathfrak{K}\) geben können: \emph{Bei einer Abelschen Gleichung ist jede Wurzel \(\theta_k\) in einer ersten unter ihnen \(\theta\) rational in der Gestalt \Go{or-eq-1172-2}{(2)} darstellbar, und je zwei dieser \(n\) Funktionen befriedigen die Bedingung:}
\[R_k\left(R_l(\theta)\right)=R_l\left(R_k(\theta)\right).\tag{3}\]
Vielfach stellt man diesen Satz zur Begriffserklärung einer irreduzibelen Abelschen Gleichung an die Spitze.

Der Galoissche Körper \((\mathfrak{R},\penalty300  \varepsilon_1,\penalty300  \varepsilon_2,\penalty300  \cdots,\penalty300  \varepsilon_m)\) der irreduzibelen Kreisteilungsgleichung \Go{or-eq-1146-10}{(10)}, \Go{or-f-FR1-401}{S. 401}, des Grades \(n\) ist, wenn wir \(\varepsilon_1=\varepsilon\) schreiben, bereits als Körper \((\mathfrak{R}, \varepsilon)\) darstellbar. Die fragliche Kreisteilungsgleichung ist also eine „\emph{Normalgleichung}“. Die \(m\) Transformationen des Galoisschen Körpers werden dadurch hergestellt, daß man die erste primitive Einheitswurzel \(\varepsilon\) des Grades \(n\) nach und nach ersetzt durch alle \(m\) Wurzeln \(\varepsilon_1=\varepsilon\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_m\), die Potenzen von \(\varepsilon\) sind. Wird \(\varepsilon\) bei Ausübung von \(S\) durch \(\varepsilon^k\), bei Ausübung von \(S'\) aber durch \(\varepsilon^l\) ersetzt, so bewirken die beiden Transformationen \(S'\cdot S\) und \(S\cdot S'\) einen und denselben Ersatz von \(\varepsilon\) durch \(\varepsilon^{k\cdot l}\). Also gilt für die Galoissche Gruppe \(\mathfrak{G}_m\) der irreduzibelen Kreisteilungsgleichung die Regel \(S'\cdot S=S\cdot S'\): \emph{Die irreduzibele Kreisteilungsgleichung des Grades \(n\) ist eine Abelsche Gleichung, wobei der zugrundeliegende Körper der rationale Körper \(\mathfrak{R}\) ist oder auch aus \(\mathfrak{R}\) durch Adjunktion irgendwelcher Einheitswurzeln entstanden sein mag, deren Grade teilerfremd gegen \(n\) sind}\Fn{Man vgl. den Schlußsatz in \Go{or-3.5-s2}{§ 2}, \Go{or-f-FR1-407}{S. 407}.}. Nach einem von \Sp{Kronecker} aufgestellten Satze, der in einem späteren Teile des vorliegenden Werkes zu behandeln sein wird, ist umgekehrt jede Abelsche Gleichung im rationalen Körper \(\mathfrak{R}\) eine Kreisteilungsgleichung oder eine rationale Resolvente einer solchen.

Zu den Abelschen Gruppen gehören insbesondere alle „zyklischen Gruppen“, deren Elemente sämtlich aus einem \emph{einzigen} unter ihnen erzeugbar sind. Die in \(\mathfrak{K}\) irreduzibele Gleichung \Go{or-eq-1169-1}{(1)} soll als eine „\emph{zyklische Gleichung}“ bezeichnet werden, falls ihre Galoissche Gruppe eine zyklische \NFolio{FR1}{413}Gruppe ist. Da sich die zyklischen Gleichungen den Abelschen unterordnen, \emph{so ist jede zyklische Gleichung eine Normalgleichung, und die Ordnung ihrer Galoisschen Gruppe ist gleich dem Grade \(n\) der Gleichung.}

Da jede Gruppe von Primzahlordnung zyklisch ist, so gilt umgekehrt der Satz: \emph{Jede Normalgleichung eines Primzahlgrades \(n\) ist eine zyklische Gleichung.} Weiter folgt unmittelbar: \emph{Der Auflösungsprozeß einer metazyklischen Gleichung der Galoisschen Gruppe \(\mathfrak{G}_m\) besteht in der Lösung einer Kette zyklischer Gleichungen der Primzahlgrade \(t_1\), \(t_2\), \(t_3\), \(\cdots\), wobei das Produkt dieser Grade \(t_1\cdot t_2\cdot t_3\cdots\) gleich der Gruppenordnung \(m\) ist.} Hiernach ist die weiter zu behandelnde Aufgabe die Lösung der zyklischen Gleichungen von Primzahlgrad.

\Head{\SecKey{3.5-s5}\HeadMark{3.5-h1176}{§ 5. Lösung der zyklischen Gleichungen von Primzahlgrad}§ 5. Lösung der zyklischen Gleichungen von Primzahlgrad.}
Es sei eine in einem Körper \(\mathfrak{K}\) irreduzibele zyklische Gleichung:
\[\EqKey{or-eq-1177-1}f(z)=z^p+a_1z^{p-1}+a_2z^{p-2}+\cdots\Sic{135} a_p=0\tag{1}\]
des Primzahlgrades \(p\) vorgelegt, deren Wurzeln durch \(\theta=\theta_0\), \(\theta_1\), \(\cdots\), \(\theta_{p-1}\) bezeichnet werden mögen. Die Galoissche Gruppe \(\mathfrak{G}_p\) ist aus irgend einer ihrer von der identischen Permutation verschiedenen Permutationen erzeugbar. Wir wählen eine erzeugende Permutation \(S\) und ordnen die Wurzeln so, daß:
\[S=(\theta_0, \theta_1, \theta_2, \cdots, \theta_{p-1})\tag{2}\]
ist. Dabei darf \(\theta_0\) noch unter den Wurzeln willkürlich gewählt werden. Nach Auswahl von \(\theta_0\) aber sind dann die \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_{p-1}\) durch \(S\) bestimmt. Man wolle hierbei nur beachten, daß \(S\) nicht aus mehreren Zyklen bestehen kann; diese würden nämlich für die \(\mathfrak{G}_p\) Systeme der Intransitivität liefern, während doch \(\mathfrak{G}_p\) transitiv ist.

Wir verstehen unter \(\varepsilon\) eine zunächst beliebig gewählte primitive \(p^{\text{te}}\) Einheitswurzel und adjungieren \(\varepsilon\) zu \(\mathfrak{K}\). Der Körper \((\mathfrak{K}, \varepsilon)\) ist gleich \(\mathfrak{K}\), falls \(\varepsilon\) in \(\mathfrak{K}\) enthalten ist. Ist dies nicht der Fall, so ist \(\varepsilon\) eine \emph{akzessorische} Irrationalität der Gleichung \Go{or-eq-1177-1}{(1)}. Es ist nämlich \(\varepsilon\) in bezug auf \(\mathfrak{R}\) und also in bezug auf \(\mathfrak{K}\) eine algebraische Zahl höchstens \((p-1)^{\text{ten}}\) Grades, während der Galoissche Körper \((\mathfrak{K}, \theta)\) außer den Zahlen von \(\mathfrak{K}\) nur primitive Zahlen enthält, die in bezug auf \(\mathfrak{K}\) algebraisch vom Grade \(p\) sind. Eine Reduktion der Galoisschen Gruppe \(\mathfrak{G}_p\) tritt also nach Adjunktion von \(\varepsilon\) nicht ein, und also bleibt die Gleichung \Go{or-eq-1177-1}{(1)} auch nach dieser Adjunktion irreduzibel.

Unter dem Symbol \((\varepsilon^k, \theta)\) verstehen wir die „\emph{Lagrangesche Solvente}“ (vgl. \Go{or-f-FR1-398}{S. 398}):
\[\EqKey{or-eq-1179-3}(\varepsilon^k, \theta)=\theta_0+\varepsilon^{-k}\theta_1+\varepsilon^{-2k}\theta_2+\cdots+\varepsilon^{-(p-1)k}\theta_{p-1},\tag{3}\]
wo \(k\) eine der Zahlen 1, 2, 3, \(\cdots\), \(p-1\) ist. Bei Ausübung der Permutation \(S\) geht diese Solvente in:
\[\EqKey{or-eq-1179-4}(\varepsilon_k\Sic{136}, \theta)'=\theta_1+\varepsilon^{-k}\theta_2+\varepsilon^{-2k}\theta_3+\cdots+\varepsilon^{-(p-1)k}\theta_0=\varepsilon^k(\varepsilon^k, \theta)\tag{4}\] \NFolio{FR1}{414}über, ändert sich also nur um den Faktor \(\varepsilon^k\). Somit bleibt die \(p^{\text{te}}\) Potenz von \((\varepsilon^k, \theta)\) bei Ausübung von \(S\) und also gegenüber allen Permutationen der Galoischen\Sic{137} Gruppe \(\mathfrak{G}_p\) unverändert und stellt demnach eine Zahl \(c_k\) des Körpers \((\mathfrak{K}, \varepsilon)\) dar. Man gelangt so zu den Gleichungen:
\[(\varepsilon^k, \theta)^p=c_k,\quad (\varepsilon^k, \theta)=\sqrt[p]{c_k}.\tag{5}\]

Es ist möglich, die primitive Einheitswurzel \(\varepsilon\) so auszuwählen, daß:
\[\EqKey{or-eq-1180-6}(\varepsilon, \theta)=\sqrt[p]{c_1}=\sqrt[p]{c}\neq 0\tag{6}\]
gilt. Schreibt man nämlich ausführlich:
\[\EqKey{or-eq-1180-7}\left\{\begin{array}{c} \theta_0+\theta_1+\theta_2+\cdots+\theta_{p-1}=-a_1, \\ \theta_0+\varepsilon^{-1}\theta_1+\varepsilon^{-2}\theta_2+\varepsilon^{-3}\theta_3+\cdots+\varepsilon^{-(p-1)}\theta_{p-1}=(\varepsilon, \theta), \\ \theta_0+\varepsilon^{-2}\theta_1+\varepsilon^{-4}\theta_2+\varepsilon^{-6}\theta_3+\cdots+\varepsilon^{-2(p-1)}\theta_{p-1}=(\varepsilon^2, \theta), \\ \hdotsfor{1} \\ \theta_0+\varepsilon^{-(p-1)}\theta_1+\varepsilon^{-2(p-1)}\theta_2+\cdots+\varepsilon^{-(p-1)(p-1)}\theta_{p-1}=(\varepsilon^{p-1}, \theta), \end{array}\right.\tag{7}\]
so berechnet sich \(\theta_k\) hieraus in der Gestalt:
\[\EqKey{or-eq-1180-8}p\theta_k=-a_1+\varepsilon^k(\varepsilon, \theta)+\varepsilon^{2k}(\varepsilon^2, \theta)+\cdots+\varepsilon^{(p-1)k}(\varepsilon^{p-1}, \theta).\tag{8}\]
Nach Multiplikation der Gleichungen \Go{or-eq-1180-7}{(7)} mit 1, \(\varepsilon^k\), \(\varepsilon^{2k}\), \(\cdots\), \(\varepsilon^{(p-1)k}\) und Addition wird nämlich der Koeffizient von \(\theta_k\) gleich \(p\), während der einer anderen Wurzel \(\theta_l\) die Summe aller \(p\) Einheitswurzeln \(p^{\text{ten}}\) Grades, also 0 ist. Hätten alle \((p-1)\) Ausdrücke \Go{or-eq-1179-3}{(3)} den Wert 0, so wäre \(\theta_k\) bereits in \(\mathfrak{K}\) enthalten. Wir können also \(\varepsilon\) entsprechend der Forderung \Go{or-eq-1180-6}{(6)} gewählt denken.

Die Lagrangesche Solvente \((\varepsilon, \theta)\) nimmt je nach der Auswahl der ersten Wurzel \(\theta_0\) jeden der \(p\) Werte der \(p^{\text{ten}}\) Wurzel \(\sqrt[p]{c}\) an. Haben wir \(\sqrt[p]{c}\) eindeutig gewählt, und ist damit \(\theta_0\) bestimmt, so sind auch alle weiteren Werte \((\varepsilon^2, \theta)=\sqrt[p]{c_2}\), \((\varepsilon^3, \theta)=\sqrt[p]{c_3}\), \(\cdots\) eindeutig bestimmt. Es ist nämlich zufolge \Go{or-eq-1179-4}{(4)} das Produkt \((\varepsilon, \theta)^{p-k}(\varepsilon^k, \theta)\) unveränderlich bei Ausübung von \(S\) und stellt somit eine Zahl \(C_k\) des Körpers \((\mathfrak{K}, \varepsilon)\) dar. Daraus aber folgt:
\[(\varepsilon, \theta)^{p-k}(\varepsilon^k, \theta)=C_k,\quad c\cdot(\varepsilon^k, \theta)=C_k\left(\sqrt[p]{c}\right)^k.\tag{9}\]
Trägt man die gewonnenen Werte \((\varepsilon^k, \theta)\) in \Go{or-eq-1180-8}{(8)} ein, so folgt:
\[cp\cdot\theta_k=-a_1c+C_1\left(\varepsilon^k\sqrt[p]{c}\right)+C_2\left(\varepsilon^k\sqrt[p]{c}\right)^2+\cdots+C_{p-1}\left(\varepsilon^k\sqrt[p]{c}\right)^{p-1},\tag{10}\]
wo \(C_1=c\), \(C_2\), \(\cdots\), \(C_{p-1}\) Zahlen aus \((\mathfrak{K}, \varepsilon)\) sind. Hiermit ist folgender wichtiger Satz bewiesen: \emph{Die im Körper \(\mathfrak{K}\) zyklische Gleichung \Go{or-eq-1177-1}{(1)} des Primzahlgrades \(p\) ist nach Adjunktion der Einheitswurzel \(p^{\text{ten}}\) Grades \(\varepsilon\) abgesehen von rationalen Rechnungen durch eine einzige Radizierung, nämlich die Berechnung der \(p^{\text{ten}}\) Wurzel aus der Zahl \(c\) des Körpers \((\mathfrak{K}, \varepsilon)\) vollständig lösbar.}

\NFolio{FR1}{415}Schreibt man \(c\) als komplexe Zahl in der Gestalt \(c=re^{\vartheta i}\), so läuft die eben genannte Radizierung auf die Berechnung von:
\[\EqKey{or-eq-1182-11}\sqrt[p]{c}=\sqrt[p]{r}e^{\frac{\vartheta}{p}i}\tag{11}\]
und also auf \emph{die Berechnung der reellen \(p^{\text{ten}}\) Wurzel aus einer reellen positiven Zahl \(r\) und die Teilung eines Winkels \(\vartheta\) in \(p\) gleiche Teile} hinaus. Es ist bemerkenswert, daß im Falle eines \emph{reellen} Körpers \(\mathfrak{K}\) und also reeller Koeffizienten \(a_1\), \(a_2\), \(\cdots\), \(a_p\) noch eine Vereinfachung eintritt. Es sei:
\[\EqKey{or-eq-1182-12}F(\theta_0, \theta_1, \cdots, \theta_{p-1})=0\tag{12}\]
irgend eine „Gleichung in \(\mathfrak{K}\)“, die für die Wurzeln \(\theta\) gültig ist. Eine Permutation der \(\theta\), die jede solche Gleichung wieder in eine gültige Gleichung überführt, gehört der Galoisschen Gruppe \(\mathfrak{G}_p\) an. Treten komplexe Lösungen auf, so ist der Ersatz der \(\theta_k\) durch die konjugiert komplexen Zahlen eine solche Permutation, da die Koeffizienten der Gleichung \Go{or-eq-1182-12}{(12)} reell sind. Die fragliche Permutation hat aber die Periode 2 und kann also für \(p>2\) nicht in der Gruppe \(\mathfrak{G}_p\) enthalten sein: \emph{Ist der Körper \(\mathfrak{K}\) reell, so kann die in diesem Falle reelle zyklische Gleichung \Go{or-eq-1177-1}{(1)} vom Primzahlgrad \(p\), sobald \(p>2\) ist, niemals eine komplexe Lösung haben}\Fn{Die Betrachtung überträgt sich leicht auf zyklische Gleichungen beliebigen Grades \(n\) in „reellen“ Körpern \(\mathfrak{K}\). Treten komplexe Wurzeln auf, so ist die fragliche Permutation der Periode 2 notwendig die Potenz \(S^{\frac{1}{2}n}\) der erzeugenden Permutation \(S=(\theta_0,\penalty300  \theta_1,\penalty300  \cdots,\penalty300  \theta_{n-1})\), was natürlich ein gerades \(n\) voraussetzt. Durch jene Permutation aber wird keine einzige Wurzel in sich übergeführt: \emph{Eine in einem reellen Körper \(\mathfrak{K}\) zyklische Gleichung beliebigen Grades \(n\) hat, falls \(n\) ungerade ist, niemals komplexe Wurzeln; ist aber \(n\) gerade, so hat sie entweder nur reelle oder nur komplexe Wurzeln.} Die übrigen Entwicklungen des Textes lassen sich auch auf zusammengesetzte Grade \(n\) übertragen; nur macht die Forderung \Go{or-eq-1180-6}{(6)} Umstände, die aber überwunden werden können.}. Eine reelle kubische Gleichung wird nach Adjunktion der Quadratwurzel ihrer Diskriminante \(D\) zyklisch (vgl. \Go{or-f-FR1-397}{S. 397}). Für \(D>0\) müssen also die Wurzeln der Gleichung reell sein, was nach \Go{or-f-FR1-187}{S. 187} ff. zutrifft.

Das Produkt \((\varepsilon, \theta)\cdot(\varepsilon^{-1}, \theta)\), das zufolge \Go{or-eq-1179-4}{(4)} durch \(S\) in sich transformiert wird, ist jetzt eine \emph{reelle} Zahl des Körpers \((\mathfrak{K}, \varepsilon)\), also eine Zahl des Körpers \(\left(\mathfrak{K}, \cos\frac{2\pi}{p}\right)\). Wir schreiben \((\varepsilon, \theta)\cdot(\varepsilon^{-1}, \theta)=e\) und finden für die in \Go{or-eq-1182-11}{(11)} rechts stehende \(p^{\text{te}}\) Wurzel:
\[\sqrt[p]{r}=\sqrt{e}.\tag{13}\]
\emph{Im Falle eines reellen Körpers \(\mathfrak{K}\) liegt also die Vereinfachung vor, daß die einzige zur Lösung der zyklischen Gleichung erforderliche Radizierung in der Ausziehung einer „Quadratwurzel“ aus einer positiven Zahl des reellen Körpers \(\left(\mathfrak{K}, \cos\frac{2\pi}{p}\right)\) und der Teilung eines Winkels in \(n\Sic{138}\) gleiche Teile besteht.}

Die einzige über das Gebiet der rationalen Rechnungen hinausgehende Operation, die zur Lösung einer zyklischen Gleichung des Primzahlgrades \(p\) erforderlich ist, war die Berechnung der \(p^{\text{ten}}\) Wurzel einer bekannten Zahl \(c\). \NFolio{FR1}{416}Bekannt war diese Zahl aber erst nach Adjunktion von \(\varepsilon\), wobei die Berechnung von \(\varepsilon\) auf die Lösung der Kreisteilungsgleichung des Grades \(p\) und damit auf die Lösung einer Kette zyklischer Gleichungen zurückkommt, deren Grade \(<p\) sind (vgl. \Go{or-f-FR1-383}{S. 383} ff. und \Go{or-3.5-s6}{§ 6} ff.). Nach Adjunktion von \(\varepsilon\) ist die Lösung der zyklischen Gleichung somit zurückgeführt auf die Lösung einer sogenannten „\emph{reinen Gleichung}“ \(p^{\text{ten}}\) Grades \(z^p=c\).

Stellt man eine solche reine Gleichung:
\[\EqKey{or-eq-1185-14}z^p=c\tag{14}\]
an die Spitze der Betrachtung, um den algebraischen Charakter der Radizierung zu kennzeichnen, so ist zunächst folgender Satz auszusprechen: \emph{Die Gleichung \Go{or-eq-1185-14}{(14)} ist in einem die Zahl \(c\) enthaltenden Körper \(\mathfrak{K}\) entweder irreduzibel oder \(c\) ist die \(p^{\text{te}}\) Potenz einer Zahl \(b\) aus \(\mathfrak{K}\).} Gibt es nämlich eine Zerlegung:
\[z^p-c=g(z)\cdot h(z)\]
mit zwei Funktionen \(g(z)\) und \(h(z)\) in \(\mathfrak{K}\), deren Grade \(<p\) sind, so sei \(q\) der Grad von \(g(z)\). Die \(q\) Wurzeln von \(g(z)=0\) haben alle die Gestalt \(\varepsilon^{\lambda}\sqrt[p]{c}\) mit ganzen Zahlen \(\lambda\), und da ihr Produkt vielleicht vom Vorzeichen abgesehen das Absolutglied von \(g(z)\), also eine Zahl aus \(\mathfrak{K}\) liefert, so gilt:
\[\EqKey{or-eq-1185-15}\varepsilon^{\mu}\left(\sqrt[p]{c}\right)^q=a,\tag{15}\]
wo \(\mu\) eine ganze Zahl bedeutet und \(a\) in \(\mathfrak{K}\) enthalten ist. Durch Erheben zur \(p^{\text{ten}}\) Potenz folgt aus \Go{or-eq-1185-15}{(15)}:
\[\EqKey{or-eq-1185-16}c^q=a^p.\tag{16}\]
Nun sind \(p\) und \(q\) teilerfremd, so daß man zwei ganze Zahlen \(\alpha\), \(\beta\) angeben kann, die die Gleichung \(\alpha p+\beta q=1\) befriedigen. Mit Benutzung von \Go{or-eq-1185-16}{(16)} findet man dann:
\[c=c^{\alpha p}\cdot c^{\beta q}=c^{\alpha p}\cdot a^{\beta p}=(c^{\alpha}\cdot a^{\beta})^p=b^p,\]
wo \(b\) eine Zahl aus \(\mathfrak{K}\) ist. Damit ist der aufgestellte Satz bewiesen.

Liegt nun dieser Fall der Reduzibilität von \Go{or-eq-1185-14}{(14)} vor, so sind die Wurzeln dieser Gleichung \(b\), \(\varepsilon b\), \(\varepsilon^2b\), \(\cdots\), \(\varepsilon^{p-1}b\). \emph{Ihre Auflösung kommt also einfach auf die der Kreisteilungsgleichung für den \(p^{\text{ten}}\) Grad zurück.} Man kann auch sagen, die Gleichung sei nach Adjunktion von \(\varepsilon\) gelöst.

Im Falle der Irreduzibilität sei \(\theta=\sqrt[p]{c}\) eine der Wurzeln, in der sich alle in der Gestalt \(\theta\), \(\varepsilon\theta\), \(\varepsilon^2\theta\), \(\cdots\), \(\varepsilon^{p-1}\theta\) darstellen. Die Einheitswurzel \(\varepsilon\) gehört also dem Galoisschen Körper der Gleichung \Go{or-eq-1185-14}{(14)} an. Ist \(\varepsilon\) noch nicht in \(\mathfrak{K}\) enthalten, so bleibt die Gleichung \Go{or-eq-1185-14}{(14)} gleichwohl auch im Körper \((\mathfrak{K}, \varepsilon)\) irreduzibel. Man zeigt dies genau wie vorhin, nur daß man \((\mathfrak{K}, \varepsilon)\) an Stelle von \(\mathfrak{K}\) treten läßt. Die Zahl \(c\) würde sich im Falle der Reduzibilität der Gleichung \Go{or-eq-1185-14}{(14)} als \(p^{\text{te}}\) Potenz einer Zahl \(b\) aus \((\mathfrak{K}, \varepsilon)\) ergeben, und wir fänden \(\theta=b\), \(\varepsilon b\), \(\varepsilon^2b\), \(\cdots\), \(\varepsilon^{p-1}b\) als Wurzeln von \Go{or-eq-1185-14}{(14)}, \NFolio{FR1}{417}die einem algebraischen Körper \((p-1)^{\text{ten}}\) Grades in bezug auf \(\mathfrak{K}\) angehören, während schon \((\mathfrak{K}, \theta)\) ein Körper \(p^{\text{ten}}\) Grades ist. Setzen wir \((\mathfrak{K}, \varepsilon)=\mathfrak{K}'\), so ist jede Wurzel von \Go{or-eq-1185-14}{(14)} in \((\mathfrak{K}', \theta)\) enthalten. Die Gleichung \Go{or-eq-1185-14}{(14)} ist also in bezug auf \(\mathfrak{K}'\) eine Normalgleichung und damit wegen des Primzahlgrades eine zyklische Gleichung. \emph{Die Ausziehung einer \(p^{\text{ten}}\) Wurzel führt uns also umgekehrt wieder zu einer zyklischen Gleichung des Primzahlgrades \(p\) zurück.}

Hinzuzusetzen ist noch, daß im Falle eines zusammengesetzten Wurzelgrades:
\[n=p_1\cdot p_2\cdot p_3\cdots\]
mit gleichen oder verschiedenen Primzahlen \(p\) die Ausziehung einer Wurzel \(n^{\text{ten}}\) Grades auf eine Kette von Wurzelziehungen der Grade \(p_1\), \(p_2\), \(p_3\), \(\cdots\) hinausläuft. Entsprechend wird eine zyklische Gleichung \(n^{\text{ten}}\) Grades nach \Go{or-f-FR1-384}{S. 384} durch Lösung einer Kette zyklischer Gleichungen der Primzahlgrade \(p_1\), \(p_2\), \(p_3\), \(\cdots\) aufgelöst (vgl. \Go{or-f-FR1-411}{S. 411}).

Hieran schließt sich noch folgende Bemerkung: Es sei \(f(z)=0\) eine irreduzibele Normalgleichung \emph{ungeraden} Grades in einem \emph{reellen} Körper \(\mathfrak{K}\). Diese Gleichung hat mindestens eine reelle Wurzel \(\theta\), und da jede andere Wurzel im Körper \((\mathfrak{K}, \theta)\) enthalten ist, \emph{so hat sie nur reelle Wurzeln.} Der Galoissche Körper der Gleichung ist also reell, so daß auch alle irreduzibelen Hilfsgleichungen, die den Lösungsprozeß von \(f(z)=0\) bewerkstelligen, selbst wieder Normalgleichungen sind, die in bezug auf die gerade erreichten Körper irreduzibel sind, ungeraden Grad besitzen (wegen der ungeraden Ordnung der Gruppe von \(f(z)=0\)) und also ausschließlich reelle Wurzeln haben. Hieraus folgt, \emph{daß keine reine Gleichung der Gestalt \Go{or-eq-1185-14}{(14)} unter den Hilfsgleichungen auftritt.} Es dürfte nämlich \(c\), wenn diese Gleichung überhaupt eine Erweiterung des bis dahin erreichten Körpers bewirken soll, nicht die \(p^{\text{te}}\) Potenz einer Zahl dieses Körpers sein. Dann aber ist die Gleichung irreduzibel und hat (wegen des ungeraden \(p\)) nicht mehr ausschließlich reelle Lösungen, kommt also nicht unter den fraglichen Hilfsgleichungen vor. Auch eine reine Gleichung mit zusammengesetztem Grade kann nicht auftreten, da eine solche durch eine Kette von Gleichungen \Go{or-eq-1185-14}{(14)} mit Primzahlgraden ersetzbar sein würde: \emph{Bei der Lösung einer irreduzibelen Normalgleichung ungeraden Grades in einem „reellen“ Körper kann allein durch Berechnung und Adjunktion eines „reellen“ Radikals ein Fortschritt des Lösungsprozesses nicht erzielt werden.}

Dieser Fall liegt vor bei einer reellen kubischen Gleichung mit positiver Diskriminante \(D\). Nach Adjunktion von \(\sqrt{D}\) bleibt der Körper reell, die Gleichung aber wird zu einer Normalgleichung, nämlich zu einer zyklischen. Obschon also die Wurzeln der kubischen Gleichung wegen \(D>0\) alle drei reell sind, ist doch die Berechnung der Wurzeln allein durch \emph{reelle} Radikale unmöglich; man hat den seit lange bekannten „casus irreducibilis“ der kubischen Gleichungen. Das gleiche Sachverhältnis liegt aber zufolge des aufgestellten Satzes überhaupt bei irreduzibelen Normalgleichungen ungeraden Grades in reellen Körpern vor.

\NFolio{FR1}{418}\Head{\SecKey{3.5-s6}\HeadMark{3.5-h1191}{§ 6. Die Resolventen der Kreisteilungsgleichung}§ 6. Die Resolventen der Kreisteilungsgleichung.}
Die irreduzibele Kreisteilungsgleichung \Go{or-eq-1146-10}{(10)}, \Go{or-f-FR1-401}{S. 401}, des Grades \(n\) hat die Wurzeln \(\varepsilon_0=\varepsilon\), \(\varepsilon_1=\varepsilon^{\nu_1}\), \(\varepsilon_2=\varepsilon^{\nu_2}\), \(\cdots\), \(\varepsilon_{m-1}=\varepsilon^{\nu_{m-1}}\), wo \(\varepsilon\) eine primitive \(n^{\text{te}}\) Einheitswurzel ist und 1, \(\nu_1\), \(\nu_2\), \(\cdots\), \(\nu_{m-1}\) ein System von \(m=\varphi(n)\) \(\mkern-8mu\mon{n}\) inkongruenten und gegen \(n\) teilerfremden ganzen Zahlen bedeuten. Bei der einzelnen Transformation des zugehörigen Galoisschen Körpers in sich wird \(\varepsilon\) durch eine der konjugierten Zahlen \(\varepsilon^{\nu_k}\) ersetzt, wobei die übrigen Zahlen \(\varepsilon^{\nu_1}\), \(\varepsilon^{\nu_2}\), \(\cdots\) durch \(\varepsilon^{\nu_k\nu_1}\), \(\varepsilon^{\nu_k\nu_2}\), \(\cdots\) ersetzt werden. Die Galoissche Gruppe \(\mathfrak{G}_m\) der Kreisteilungsgleichung ist demnach isomorph mit der \Go{or-f-FR1-325}{S. 325} ff. in \Go{or-3.2-s7}{§ 7} daselbst untersuchten Gruppe \(\mathfrak{G}_{\varphi(n)}\) der \(\varphi(n)\) gegen \(n\) teilerfremden Zahlklassen. Aus dem Satze von \Go{or-f-FR1-327}{S. 327} über die Existenz „\emph{primitiver Kongruenzwurzel}“ von \(n\)\Fn{Zum Unterschiede von den primitiven Einheitswurzeln nennen wir die \Go{or-f-FR1-327}{S. 327} eingeführten „primitiven Wurzeln“ \(g\) von \(n\) genauer „primitive Kongruenzwurzeln“.} ergibt sich sofort: \emph{Die irreduzibele Kreisteilungsgleichung des Grades \(n\) ist nur dann eine zyklische Gleichung, wenn \(n\) die Potenz einer ungeraden Primzahl oder das Doppelte einer solchen Potenz oder gleich 2 oder 4 ist.} In jedem Falle ist sie aber nach \Go{or-f-FR1-326}{S. 326} eine Abelsche Gleichung.

Ist \(n\) das Produkt \(n_1\cdot n_2\) zweier teilerfremder Zahlen, so ist jede primitive Einheitswurzel des Grades \(n\) als Produkt zweier solchen Wurzeln der Grade \(n_1\) und \(n_2\) darstellbar. Ist die Zerlegung von \(n\) in ein Produkt von Potenzen verschiedener Primzahlen:
\[n=p_1^{\nu_1}\cdot p_2^{\nu_2}\cdot p_3^{\nu_3}\cdots,\tag{1}\]
so sind nach Berechnung der primitiven Einheitswurzeln der Grade \(p_1^{\nu_1}\), \(p_2^{\nu_2}\), \(p_3^{\nu_3}\), \(\cdots\) mit ihnen auch die Einheitswurzeln \(n^{\text{ten}}\) Grades rational bekannt. Die Betrachtung darf also eingeschränkt werden auf den Fall, daß der Grad \(n\) eine Primzahlpotenz \(p^{\nu}\) ist. Die Ordnung \(m\) der Galoisschen Gruppe schreiben wir dann
\[m=\varphi(p^{\nu})=p^{\nu-1}(p-1)=t_1\cdot t_2\cdot t_3\cdots p^{\nu-1},\tag{2}\]
wo \(t_1\), \(t_2\), \(t_3\), \(\cdots\) die Primfaktoren von \((p-1)\) sind. \emph{Die Berechnung der Einheitswurzeln des Grades \(n=p^{\nu}\) erfordert also die Lösung einer Kette zyklischer Gleichungen der primzahligen Grade \(t_1\), \(t_2\), \(\cdots\) und einer Kette von \((\nu-1)\) zyklischen Gleichungen \(p^{\text{ten}}\) Grades.}

Dies ist auch aus der Gestalt \Go{or-eq-1146-12}{(12)}, \Go{or-f-FR1-401}{S. 401}, der in Rede stehenden Gleichung einleuchtend. Die zyklischen Gleichungen der Grade \(t_1\), \(t_2\), \(t_3\), \(\cdots\) dienen der Lösung der Gleichung:
\[\EqKey{or-eq-1194-3}f(z)=z^{p-1}+z^{p-2}+\cdots+z+1=0\tag{3}\]
und also der Berechnung etwa der primitiven Einheitswurzel \(p^{\text{ten}}\) Grades \(e^{\frac{2i\pi}{p}}\). Die \((\nu-1)\) dann noch folgenden Gleichungen sind einfach die reinen Gleichungen:
\[z^p=e^{\frac{2i\pi}{p}},\quad z^p=e^{\frac{2i\pi}{p^2}}, \cdots, z_p\Sic{139}=e^{\frac{2i\pi}{p^{\nu-1}}},\tag{4}\] \NFolio{FR1}{419}die durch eine Kette von \((\nu-1)\) Wurzelziehungen \(p^{\text{ten}}\) Grades zu lösen sind. Diese Gleichungen sind durch die Betrachtungen von \Go{or-3.5-s5}{§ 5} erledigt, so daß nur noch die Gleichung \Go{or-eq-1194-3}{(3)} für den Primzahlgrad \(p\) als Gegenstand der weiteren Untersuchung verbleibt.

Zur Darstellung der Galoisschen Gruppe \(\mathfrak{G}_{p-1}\) der Gleichung \Go{or-eq-1194-3}{(3)} ziehen wir eine primitive Kongruenzwurzel \(g\) der Primzahl \(p\) heran und haben dann in \(g^0=1\), \(g\), \(g^2\), \(\cdots\), \(g^{p-2}\) ein System von \((p-1)\) inkongruenten durch \(p\) nicht teilbaren Zahlen \(\mkern-8mu\mon{p}\) (vgl. \Go{or-f-FR1-326}{S. 326} ff.). Die \((p-1)\) Lösungen von \Go{or-eq-1194-3}{(3)} lassen sich dann in einer unter ihnen \(\varepsilon\) in der Gestalt:
\[\EqKey{or-eq-1195-5}\varepsilon_0=\varepsilon,\quad \varepsilon_1=\varepsilon^g,\quad \varepsilon_2=\varepsilon^{g^2},\quad \varepsilon_3=\varepsilon^{g^3},\quad \cdots,\quad \varepsilon_{p-2}=\varepsilon^{g^{p-2}}\tag{5}\]
darstellen. Die \(\mathfrak{G}_{p-1}\) ist nun erzeugbar aus der Permutation \(S\), die \(\varepsilon_0=\varepsilon\) durch \(\varepsilon_1=\varepsilon^g\) ersetzt; dabei erkennt man aus \Go{or-eq-1195-5}{(5)} sofort, daß diese Permutation \(S\) durch:
\[S=(\varepsilon_0, \varepsilon_1, \varepsilon_2, \cdots, \varepsilon_{p-2})\tag{6}\]
gegeben ist.

Für jede Zerlegung \(p-1=\mu\cdot t\) von \(p-1\) in zwei ganzzahlige positive Faktoren \(\mu\), \(t\) gibt es einen Normalteiler \(\mathfrak{G}_{\mu}\) der Galoisschen Gruppe \(\mathfrak{G}_{p-1}\), der aus den \(\mu\) Permutationen \(T_0=1\), \(T_1=S^t\), \(T_2=S^{2t}\), \(\cdots\), \(T_{\mu-1}=S^{(\mu-1)t}\) besteht und aus der zweiten unter ihnen erzeugbar ist. Diese Permutation \(T=S^t\) besteht aus \(t\) Zyklen mit je \(\mu\) Gliedern:
\[(\varepsilon_0, \varepsilon_t, \varepsilon_{2t}, \cdots, \varepsilon_{(\mu-1)t})\cdot(\varepsilon_1, \varepsilon_{t+1}, \cdots, \varepsilon_{(\mu-1)t+1})\cdots(\varepsilon_{t-1}, \varepsilon_{2t-1}, \cdots, \varepsilon_{\mu t-1}).\tag{7}\]

Die einzelne Zahl des Galoisschen Körpers \((\mathfrak{R}, \varepsilon)\) ist nun in einer und nur einer Art in der Gestalt:
\[\EqKey{or-eq-1197-8}c_0\varepsilon_0+c_1\varepsilon_1+\cdots+c_{p-2}\varepsilon_{p-2}\tag{8}\]
mit rationalen Zahlen \(c\) darstellbar\Fn{Die Zahlen von \((\mathfrak{R}, \varepsilon)\) sind zunächst in der Gestalt: \[c_0'+c_1'\varepsilon+c_2'\varepsilon^2+\cdots+c_{p-2}'\varepsilon^{p-2}\] gegeben. Hier setze man: \[c_0'=-c_0'(\varepsilon+\varepsilon^2+\cdots+\varepsilon^{p-1})\] und beachte, daß die \(\varepsilon_0\), \(\varepsilon_1\), \(\cdots\), \(\varepsilon_{p-2}\), von der Reihenfolge abgesehen, die Potenzen \(\varepsilon\), \(\varepsilon^2\), \(\varepsilon^3\), \(\cdots\), \(\varepsilon^{p-1}\) sind.}. Soll eine zum Teiler \(\mathfrak{G}_{\mu}\) gehörende Zahl \(\zeta\) vorliegen, muß die Zahl \Go{or-eq-1197-8}{(8)} durch die Permutation \(T\) in sich übergeführt werden, d. h. es muß:
\[\begin{array}{rl} c_0 & =c_t=c_{2t}=\cdots=c_{(\mu-1)t}, \\ c_1 & =c_{t+1}=c_{2t+1}=\cdots, \\ \hdotsfor{2} \\ c_{t-1} & =c_{2t-1}=\cdots=c_{\mu t-1} \end{array}\]
sein. Schreibt man zur Abkürzung:
\[\EqKey{or-eq-1197-9}\left\{\begin{array}{rl} \eta_0 & =\varepsilon_0+\varepsilon_t+\varepsilon_{2t}+\cdots+\varepsilon_{(\mu-1)t}, \\ \eta_1 & =\varepsilon_1+\varepsilon_{t+1}+\varepsilon_{2t+1}+\cdots+\varepsilon_{(\mu-1)t+1}, \\ \hdotsfor{2} \\ \eta_{t-1} & =\varepsilon_{t-1}+\varepsilon_{2t-1}+\varepsilon_{3t-1}+\cdots+\varepsilon_{\mu t-1}, \end{array}\right.\tag{9}\] \NFolio{FR1}{420}so ergibt sich der Satz: \emph{Jede zum Teiler \(\mathfrak{G}_{\mu}\) gehörende Zahl \(\zeta\) des Körpers \((\mathfrak{K}\Sic{140}, \varepsilon)\) ist auf eine und nur eine Art in den Ausdrücken \Go{or-eq-1197-9}{(9)} mit Hilfe rationaler Koeffizienten \(c\) linear und homogen darstellbar:}
\[\EqKey{or-eq-1197-10}\zeta=c_0\eta_0+c_1\eta_1+c_2\eta_2+\cdots+c_{t-1}\eta_{t-1},\tag{10}\]
\emph{und umgekehrt ist jeder solche Ausdruck eine zum Teiler \(\mathfrak{G}_{\mu}\) gehörende Zahl.} Die \(t\) Ausdrücke \(\eta_0\), \(\eta_1\), \(\cdots\), \(\eta_{t-1}\) selbst nennt man \(t\) konjugierte „\emph{\(\mu\)-gliedrige Perioden}“ der Einheitswurzeln. \emph{Sie sind die Lösungen einer Resolvente des Grades \(t\) der Kreisteilungsgleichung \Go{or-eq-1194-3}{(3)} mit ganzzahligen Koeffizienten\Fn{Diese Koeffizienten werden von ganzen „ganzzahligen“ symmetrischen Funktionen der Einheitswurzeln geliefert.}; die Resolvente ist wieder zyklisch, und nach Berechnung einer ihrer Wurzeln \(\eta\) wird die Gleichung \Go{or-eq-1194-3}{(3)} im Körper \((\mathfrak{R}, \eta)\) in \(t\) konjugierte zyklische Gleichungen \(\mu^{\text{ten}}\) Grades zerfällbar.} Dies ergibt sich unmittelbar aus den Hauptsätzen der Galoisschen Theorie.

Zur Aufstellung der Resolvente kann man in folgender Art vorgehen: Man setze \(\eta=\eta_0\) und bilde die \(t\) Produkte \(\eta\eta_0\), \(\eta\eta_1\), \(\eta\eta_2\), \(\cdots\), \(\eta\eta_{t-1}\), die zum Teiler \(\mathfrak{G}_{\mu}\) gehörende Zahlen aus \((\mathfrak{R}, \varepsilon)\) sind und sich also in der Gestalt \Go{or-eq-1197-10}{(10)} darstellen lassen:
\[\EqKey{or-eq-1198-11}\eta\eta_k=c_{k0}\eta_0+c_{k1}\eta_1+c_{k2}\eta_2+\cdots+c_{k,t-1}\eta_{t-1},\quad k=0, 1, 2, \cdots, t-1.\tag{11}\]
Die Koeffizienten \(c\) sind \emph{ganze} Zahlen. Die \(\eta_0\), \(\eta_1\), \(\cdots\), \(\eta_{t-1}\) befriedigen demnach die \(t\) linearen homogenen Gleichungen:
\[\begin{array}{lllll} (c_{00}-\eta)\eta_0 & +c_{01}\eta_1 & +c_{02}\eta_2 & +\cdots+c_{0,t-1}\eta_{t-1} & =0, \\ c_{10}\eta_0 & +(c_{11}-\eta)\eta_1 & +c_{12}\eta_2 & +\cdots+c_{1,t-1}\eta_{t-1} & =0, \\ \hdotsfor{5} \\ c_{t-1,0}\eta_0 & +c_{t-1,1}\eta_1 & +c_{t-1,2}\eta_2 & +\cdots+(c_{t-1,t-1}-\eta)\eta_{t-1} & =0, \end{array}\]
deren Determinante somit verschwinden muß:
\[\begin{vmatrix} c_{00}-\eta, & c_{01}, & c_{02}, & \cdots, & c_{0,t-1} \\ c_{10}, & c_{11}-\eta, & c_{12}, & \cdots, & c_{1,t-1} \\ \hdotsfor{5} \\ c_{t-1,0}, & c_{t-1,1}, & c_{t-1,2}, & \cdots, & c_{t-1,t-1}-\eta \end{vmatrix}=0.\]
\emph{Die Resolvente des Grades \(t\) der Kreisteilungsgleichung ist hiernach gegeben durch:}
\[\EqKey{or-eq-1198-12}g(w)=(-1)^t\begin{vmatrix} c_{00}-w, & c_{01}, & c_{02}, & \cdots, & c_{0,t-1} \\ c_{10}, & c_{11}-w, & c_{12}, & \cdots, & c_{1,t-1} \\ \hdotsfor{5} \\ c_{t-1,0}, & c_{t-1,1}, & c_{t-1,2}, & \cdots, & c_{t-1,t-1}-w \end{vmatrix}=0.\tag{12}\]

Die Koeffizienten \(c\) sind leicht bestimmbar. Setzt man zur Abkürzung:
\[g^k\equiv\varkappa,\quad g^l\equiv\lambda \pmod{p},\]
so gilt:
\[\eta_k=\sum_{\alpha=0}^{\mu-1}\varepsilon^{\varkappa g^{\alpha t}},\quad \eta_l=\sum_{\beta=0}^{\mu-1}\varepsilon^{\lambda g^{\beta t}},\] \NFolio{FR1}{421}so daß man für das Produkt der beiden Perioden \(\eta_k\) und \(\eta_l\) den Ansatz:
\[\eta_k\cdot\eta_l=\sum_{\alpha, \beta}\varepsilon^{\varkappa g^{\alpha t}+\lambda g^{\beta t}}\]
findet, wo \(\alpha\) und \(\beta\) unabhängig voneinander volle Restsysteme \(\mkern-8mu\mon{\mu}\) durchlaufen. Man wolle bei stehendem \(\alpha\) zunächst in bezug auf \(\beta\) summieren und beachte, daß eine Abänderung von \(\beta\) um ein Vielfaches von \(\mu\) das einzelne Glied der Summe nicht ändert. Da nun bei festem \(\alpha\) mit \(\beta\) auch \((\alpha+\beta)\) ein volles Restsystem \(\mkern-8mu\mon{\mu}\) durchläuft, so ist:
\[\eta_k\eta_l=\sum_{\alpha}\left(\sum_{\beta}\varepsilon^{(\varkappa+\lambda g^{\beta t})g^{\alpha t}}\right)\]
oder bei Umkehrung der Summationsfolge:
\[\eta_k\eta_l=\sum_{\beta}\left(\sum_{\alpha}\varepsilon^{(\varkappa+\lambda g^{\beta t})g^{\alpha t}}\right).\]
Die innere Summe hat den Wert:
\[\mu=-\mu\eta_0-\mu\eta_1-\cdots-\mu\eta_{t-1},\]
falls \(\varkappa+\lambda g^{\beta t}\equiv 0 \pmod{p}\) ist. Trifft diese Kongruenz nicht zu, so stellt die für das einzelne \(\beta\) gebildete Summe selbst eine der Perioden \Go{or-eq-1197-9}{(9)} dar, so daß die lineare homogene Darstellung von \(\eta_k\eta_l\) in den \(\eta_0\), \(\eta_1\), \(\cdots\), \(\eta_{t-1}\) damit bereits gewonnen ist.

Mit einer Lösung \(\eta=\eta_0\) der Resolvente \Go{or-eq-1198-12}{(12)} sind die übrigen rational bekannt und in der Gestalt:
\[\EqKey{or-eq-1200-13}\eta_k=e_{k_0}+e_{k_1}\eta+e_{k_2}\Sic{141}\eta^2+\cdots+e_{k,t-1}\eta^{t-1}\tag{13}\]
darstellbar, wo die \(e\) rationale Zahlen sind. Man gewinnt diese Darstellungen, indem man durch wiederholte Anwendung von \Go{or-eq-1198-11}{(11)} die Potenzen \(\eta^2\), \(\eta^3\), \(\cdots\), \(\eta^{t-1}\) linear und homogen in \(\eta_0\), \(\eta_1\), \(\cdots\), \(\eta_{t-1}\) ausdrückt und die entstehenden Gleichungen unter Hinzunahme von:
\[1=-\eta_0-\eta_1-\cdots-\eta_{t-1},\quad \eta=\eta_0\]
nach \(\eta_0\), \(\eta_1\), \(\cdots\), \(\eta_{t-1}\) auflöst. Übrigens ist die Galoissche Gruppe der Resolvente \Go{or-eq-1198-12}{(12)} die aus der zyklischen Permutation:
\[U=(\eta_0, \eta_1, \eta_2, \cdots, \eta_{t-1})\tag{14}\]
zu erzeugende \(\mathfrak{G}_t\).

Hat man die Resolvente gelöst und durch Adjunktion von \(\eta\) den Körper \((\mathfrak{R}, \eta)\) hergestellt, \emph{so wird die Kreisteilungsgleichung in ihm reduzibel und zerfällt in \(t\) konjugierte Gleichungen in \((\mathfrak{R}, \eta)\), deren einzelne die \(t\Sic{142}\) in der zugehörigen Periode \Go{or-eq-1197-9}{(9)} vereinigten Einheitswurzeln zu Lösungen hat} (vgl. \Go{or-f-FR1-383}{S. 383}). Der einzelne jetzt noch irreduzibele Bestandteil der Kreisteilungsgleichung ist also:
\[\begin{gathered} h_k(z)=(z-\varepsilon_k)(z-\varepsilon_{t+k})(z-\varepsilon_{2t+k})\cdots(z-\varepsilon_{(\mu-1)t+k})=0, \\ k=0, 1, \cdots, t-1 \end{gathered}\tag{15}\]
oder nach abfallenden Potenzen von \(z\) geordnet:
\[\EqKey{or-eq-1201-16}h_k(z)=z^{\mu}+b_1^{(k)}z^{\mu-1}+b_2^{(k)}z^{\mu-2}+\cdots+b_{\mu}^{(k)}=0\tag{16}\] \NFolio{FR1}{422}mit Koeffizienten \(b\) aus \((\mathfrak{R}, \eta)\). Jede dieser Gleichungen ist wieder zyklisch, und ihre Galoissche Gruppe ist die aus:
\[T=(\varepsilon_k, \varepsilon_{t+k}, \varepsilon_{2t+k}, \cdots, \varepsilon_{(\mu-1)t+k})\tag{17}\]
zu erzeugende \(\mathfrak{G}_{\mu}\).

Der einzelne Koeffizient \(b\) stellt sich zunächst als ein lineares ganzzahliges Aggregat der Einheitswurzeln \(p^{\text{ten}}\) Grades dar. Da dies Aggregat aber durch die Permutation \(T\) in sich übergeführt wird, so lassen sich die Glieder zu Perioden \Go{or-eq-1197-9}{(9)} zusammenfassen, \emph{so daß sich \(b\) als lineare ganzzahlige Funktion der Perioden \Go{or-eq-1197-9}{(9)} darstellt.} Mit Benutzung der Relation \(1=-\eta_0-\eta_1-\cdots-\eta_{t-1}\) kann man die \(b\) insbesondere als lineare homogene ganzzahlige Ausdrücke in den \(\eta_0\), \(\eta_1\), \(\cdots\), \(\eta_{t-1}\) darstellen. Übrigens lassen sich aus dem fertigen Ausdrucke von \(h_0(z)=0\) die anderen Gleichungen \Go{or-eq-1201-16}{(16)} einfach durch Ausübung der Permutation \(U\) herstellen.

Man kann zur Berechnung der Koeffizienten \(b\) von \(h_0(z)=0\) auch so verfahren, daß man an die Potenzsummen:
\[p_{\varkappa}=\varepsilon^{\varkappa}+\varepsilon^{\varkappa g^t}+\varepsilon^{\varkappa g^{2t}}+\cdots+\varepsilon^{\varkappa g^{(\mu-1)t}},\quad \varkappa=1, 2, \cdots, \mu\tag{18}\]
der Wurzeln dieser Gleichung anknüpft. Bestimmt man für das einzelne \(\varkappa\) den zugehörigen Exponenten \(k\) aus \(g^k\equiv\varkappa \pmod{p}\), so wird:
\[p_{\varkappa}=\varepsilon^{g^k}+\varepsilon^{g^{k+t}}+\varepsilon^{g^{k+2t}}+\cdots+\varepsilon^{g^{k+(\mu-1)t}},\]
und man erkennt in \(p_{\varkappa}\) sofort die Periode \(\eta_{k_0}\), wo \(k_0\) der kleinste, nicht negative Rest von \(k\) \(\mkern-8mu\mon{t}\) ist. Aus den Potenzsummen und damit aus den Perioden finden sich dann die Koeffizienten \(b\) vermittelst der Newtonschen Formeln (\Go{or-f-FR1-102}{S. 102}). Die höheren Potenzen und Produkte der Perioden sind dann noch vermittelst der obigen Formeln \Go{or-eq-1198-11}{(11)} homogen und linear in den \(\eta_0\), \(\eta_1\), \(\cdots\), \(\eta_{t-1}\) darzustellen. Ersetzt man endlich die \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{t-1}\) durch ihre Ausdrücke \Go{or-eq-1200-13}{(13)} in \(\eta_0=\eta\), so findet man für die \(b\) ganze rationale Darstellungen \((t-1)^{\text{ten}}\) Grades in \(\eta\) mit rationalen Zahlenkoeffizienten.

Als Beispiel diene der Grad \(p=13\), wo \(g=2\) als primitive Kongruenzwurzel benutzt werden möge. Die Potenzen von \(g\) stellen wir tabellarisch zusammen:
\[\begin{array}{rrrrrrrrrrrrr} k= & 0, & 1, & 2, & 3, & 4, & 5, & 6, & 7, & 8, & 9, & 10, & 11 \\ g^k\equiv & 1, & 2, & 4, & 8, & 3, & 6, & 12, & 11, & 9, & 5, & 10, & 7. \end{array}\]
Die sechsgliedrigen Perioden:
\[\eta_0=\varepsilon+\varepsilon^4+\varepsilon^3+\varepsilon^{12}+\varepsilon^9+\varepsilon^{10},\quad \eta_1=\varepsilon^2+\varepsilon^8+\varepsilon^6+\varepsilon^{11}+\varepsilon^5+\varepsilon^7\]
sind die Lösungen der quadratischen Resolvente:
\[w^2+w-3=0.\]
Nach Adjunktion von \(\eta=\eta_0\) zerfällt die Kreisteilungsgleichung in die beiden in \((\mathfrak{R}, \eta)\) irreduzibelen Gleichungen sechsten Grades:
\[\begin{gathered} z^6-\eta z^5+2z^4-(1+\eta)z^3+2z^2-\eta z+1=0, \\ z^6+(1+\eta)z^5+2z^4+\eta z^3+2z^2+(1+\eta)z+1=0. \end{gathered}\]

\NFolio{FR1}{423}Die drei viergliedrigen Perioden sind:
\[\eta_0=\varepsilon+\varepsilon^8+\varepsilon^{12}+\varepsilon^5,\quad \eta_1=\varepsilon^2+\varepsilon^3+\varepsilon^{11}+\varepsilon^{10},\quad \eta_2=\varepsilon^4+\varepsilon^6+\varepsilon^9+\varepsilon^7.\]
Für \(\eta_0^2\), \(\eta_0\eta_1\), \(\eta_0\eta_2\) ergeben sich folgende lineare homogene Ausdrücke in den \(\eta_0\), \(\eta_1\), \(\eta_2\):
\[\eta_0^2=-4\eta_0-3\eta_1-2\eta_2,\quad \eta_0\eta_1=\eta_0+2\eta_1+\eta_2,\quad \eta_0\eta_2=2\eta_0+\eta_1+\eta_2.\]
Die Determinante \Go{or-eq-1198-12}{(12)} liefert daraufhin als kubische Resolvente:
\[w^3+w^2-4w+1=0.\]
Die Ausdrücke \Go{or-eq-1200-13}{(13)} der \(\eta_1\) und \(\eta_2\) in \(\eta=\eta_0\) sind:
\[\eta_1=2-2\eta_0-\eta_0^2,\quad \eta_2=-3+\eta_0+\eta_0^2.\]
Die Gleichung vierten Grades \(h_0(z)=0\) ist:
\[z^4-\eta_0z^3-(2\eta_0+2\eta_1+\eta_2)z^2-\eta_0z+1=0\]
oder bei Darstellung der Koeffizienten in \(\eta=\eta_0\) allein:
\[z^4-\eta z^3-(1-\eta-\eta^2)z^2-\eta z+1=0.\]
Die beiden anderen Gleichungen folgen hieraus durch zyklische Permutation der \(\eta_0\), \(\eta_1\), \(\eta_2\).

Weiter haben wir die vier dreigliedrigen Perioden zu nennen:
\[\begin{array}{ll} \eta_0=\varepsilon+\varepsilon^3+\varepsilon^9, & \eta_2=\varepsilon^4+\varepsilon^{12}+\varepsilon^{10}, \\ \eta_1=\varepsilon^2+\varepsilon^6+\varepsilon^5, & \eta_3=\varepsilon^8+\varepsilon^{11}+\varepsilon^7. \end{array}\]
Aus den vier Gleichungen:
\[\begin{array}{ll} \eta_0^2=\eta_1+2\eta_2, & \eta_0\eta_2=-3\eta_0-2\eta_1-3\eta_2-2\eta_3, \\ \eta_0\eta_1=\eta_0+\eta_1+\eta_3, & \eta_0\eta_3=\eta_0+\eta_2+\eta_3 \end{array}\]
ergibt sich nach der Regel \Go{or-eq-1198-12}{(12)} als biquadratische Resolvente
\[w^4+w^3+2w^2-4w+3=0,\]
deren Lösungen \(\eta_1\), \(\eta_2\), \(\eta_3\) sich in \(\eta=\eta_0\) nur erst mit gebrochenen Koeffizienten darstellen:
\[\begin{gathered} \eta_1=-2+\frac{4}{3}\eta_0+\eta_0^2+\frac{2}{3}\eta_0^3,\quad \eta_2=1-\frac{2}{3}\eta_0-\frac{1}{3}\eta_0^3, \\ \eta_3=-\frac{5}{3}\eta_0-\eta_0^2-\frac{1}{3}\eta_0^3. \end{gathered}\]
Der eine der vier irreduzibelen Bestandteile der Kreisteilungsgleichung ist:
\[z^3-\eta_0z^2+\eta_2z-1=0\]
oder in der anderen Darstellung:
\[z^3-\eta z^2+(1-\frac{2}{3}\eta-\frac{1}{3}\eta^3)z-1=0.\]

Endlich sind noch die sechs zweigliedrigen Perioden zu nennen:
\[\begin{array}{lll} \eta_0=\varepsilon+\varepsilon^{12}, & \eta_1=\varepsilon^2+\varepsilon^{11}, & \eta_2=\varepsilon^4+\varepsilon^9, \\ \eta_3=\varepsilon^8+\varepsilon^5, & \eta_4=\varepsilon^3+\varepsilon^{10}, & \eta_5=\varepsilon^6+\varepsilon^7 \end{array}\]
mit der Resolvente sechsten Grades:
\[w^6+w^5-5w^4-4w^3+6w^2+3w-1=0.\] \NFolio{FR1}{424}Die Darstellungen der \(\eta_1\), \(\eta_2\), \(\cdots\) in \(\eta_0\) sind:
\[\begin{gathered} \eta_1=-2+\eta_0^2,\quad \eta_2=2-4\eta_0^2+\eta_0^4,\quad \eta_3=5\eta_0-5\eta_0^3+\eta_0^5, \\ \eta_4=-3\eta_0+\eta_0^3,\quad \eta_5=-2+9\eta_0^2-6\eta_0^4+\eta_0^6. \end{gathered}\]
Der erste in \((\mathfrak{R}, \eta)\) irreduzibele Bestandteil der Kreisteilungsgleichung ist:
\[z^2-\eta z+1=0.\]

\Head{\SecKey{3.5-s7}\HeadMark{3.5-h1208}{§ 7. Die quadratische Resolvente der Kreisteilungsgleichung}§ 7. Die quadratische Resolvente der Kreisteilungsgleichung.}
Nach den Ausführungen in \Go{or-3.5-s6}{§ 6} hat die Kreisteilungsgleichung \Go{or-eq-1194-3}{(3)}, \Go{or-f-FR1-418}{S. 418}, für jeden Grad \(p\) eine quadratische Resolvente, deren Lösungen die beiden \(\frac{1}{2}(p-1)\)-gliedrigen Perioden:
\[\EqKey{or-eq-1209-1}\left\{\begin{aligned} \eta_0&=\varepsilon+\varepsilon^{g^2}+\varepsilon^{g^4}+\varepsilon^{g^6}+\cdots+\varepsilon^{g^{p-3}} \\ \eta_1&=\varepsilon^g+\varepsilon^{g^3}+\varepsilon^{g^5}+\varepsilon^{g^7}+\cdots+\varepsilon^{g^{p-2}} \end{aligned}\right.\tag{1}\]
sind. Die bei \(\eta_0\) auftretenden Exponenten der \(\varepsilon\) sind die \(\frac{1}{2}(p-1)\) quadratischen Reste der Primzahl \(p\), während die Exponenten bei \(\eta_1\) die \(\frac{1}{2}(p-1)\) quadratischen Nichtreste sind. Die \((p-1)\) primitiven Einheitswurzeln, die die Glieder der beiden Summen \Go{or-eq-1209-1}{(1)} sind, sind paarweise einander als reziprok zugeordnet. Ist \(p\equiv 1 \pmod{4}\), so ist \(-1\) quadratischer Rest von \(p\). Dann finden sich zwei einander reziproke Einheitswurzeln stets in der gleichen Summe \Go{or-eq-1209-1}{(1)}. Dagegen finden sie sich für \(p\equiv-1 \pmod{4}\) stets in verschiedenen Summen \Go{or-eq-1209-1}{(1)}. Wenn wir also \(\eta_0\cdot\eta_1\) berechnen, indem wir jedes Glied der einen Summe \Go{or-eq-1209-1}{(1)} mit jedem der anderen multiplizieren, so tritt bei \(p\equiv 1 \pmod{4}\) eine Summe von \(\left(\frac{p-1}{2}\right)^2\) „primitiven“ \(p^{\text{ten}}\) Wurzeln der Einheit auf, während sich bei \(p\equiv-1 \pmod{4}\) eine Summe von:
\[\left(\frac{p-1}{2}\right)^2-\frac{p-1}{2}=\frac{p-1}{2}\cdot\frac{p-3}{2}\]
„primitiven“ Einheitswurzeln \(p^{\text{ten}}\) Grades und außerdem \(\frac{p-1}{2}\) Male das Glied 1 einstellt. Dabei muß, da \(\eta_0\cdot\eta_1\) eine ganze Zahl ist, beide Male jede primitive Einheitswurzel ebenso oft auftreten, wie jede andere. Man findet auf diese Weise:
\[\begin{array}{ll} \eta_0\eta_1=\frac{p-1}{4}(\varepsilon+\varepsilon^2+\varepsilon^3+\cdots+\varepsilon^{p-1})=-\frac{p-1}{4}, & p\equiv+1 \pmod{4}, \\[7pt] \eta_0\eta_1=\frac{p-1}{2}+\frac{p-3}{4}(\varepsilon+\varepsilon^2+\cdots+\varepsilon^{p-1})=\frac{p+1}{4}, & p\equiv-1 \pmod{4}. \end{array}\]
\emph{Die quadratische Resolvente der Kreisteilungsgleichung hat also die Gestalt:}
\[\left\{\begin{array}{ll} w^2+w-\frac{p-1}{4}=0, & p\equiv+1 \pmod{4}, \\[7pt] w^2+w+\frac{p+1}{4}=0, & p\equiv-1 \pmod{4}, \end{array}\right.\tag{2}\] \NFolio{FR1}{425}\emph{so daß man für die beiden \(\frac{1}{2}(p-1)\)-gliedrigen Perioden \Go{or-eq-1209-1}{(1)} die Werte:}
\[\EqKey{or-eq-1209-3}\eta=\frac{-1\pm\sqrt{p}}{2},\quad \eta=\frac{-1\pm i\sqrt{p}}{2}\tag{3}\]
\emph{gewinnt, je nachdem \(p\equiv+1\) oder \(-1 \pmod{4}\) gilt.}

Die Entscheidung der Frage, welches Vorzeichen in \Go{or-eq-1209-3}{(3)} die erste Periode \(\eta_0\) liefert, erfordert die Auswahl der Einheitswurzel \(\varepsilon\). Die Perioden \(\eta_0\) und \(\eta_1\) bleiben unverändert bei Ausübung einer Permutation der aus:
\[T=\left(\varepsilon, \varepsilon^{g^2}, \varepsilon^{g^4}, \cdots, \varepsilon^{g^{p-3}}\right)\]
zu erzeugenden \(\mathfrak{G}_{\frac{p-1}{2}}\), also bei Ersatz von \(\varepsilon\) durch \(\varepsilon^a\), wo \(a\) ein quadratischer Rest von \(p\) ist. Dagegen tauschen sich \(\eta_0\) und \(\eta_1\) aus, wenn man \(\varepsilon\) durch \(\varepsilon^b\) mit einem Nichtreste \(b\) ersetzt. Man wähle nun etwa \(\varepsilon=e^{\frac{2i\pi}{p}}\) und verstehe unter \(A\) den Wert der Summe:
\[\EqKey{or-eq-1210-4}A=\sum_{\nu=0}^{p-1}\varepsilon^{\nu^2}=\sum_{\nu=0}^{p-1}e^{\frac{\nu^22i\pi}{p}}.\tag{4}\]
In dieser Summe kommt außer dem Gliede 1 jedes Glied der Periode \(\eta_0\) zweimal vor. Die Summe hat also den Wert \((2\eta_0+1)\), und wir haben unter Zusammenfassung der beiden Fälle \Go{or-eq-1209-3}{(3)}:
\[\EqKey{or-eq-1210-5}A=2\eta_0+1=\pm i^{\left(\frac{p-1}{2}\right)^2}\sqrt{p},\tag{5}\]
wo \(\sqrt{p}\) positiv genommen sein soll.

Der Bestimmung des Vorzeichens in \Go{or-eq-1210-5}{(5)} und damit der endgültigen Berechnung des Summenwertes \(A\) der Reihe \Go{or-eq-1210-4}{(4)} hat \Sp{Gauß} eine besondere Abhandlung gewidmet\Fn{„Summatio quarumdam serierum singularium“, Gaußsche Werke, Bd. 2.}. Nach ihm hat man die Summe \Go{or-eq-1210-4}{(4)} als eine „\emph{Gaußsche Summe}“ bezeichnet. Später ist die Frage der Vorzeichenbestimmung in \Go{or-eq-1210-5}{(5)} von verschiedenen Seiten mit anderen Mitteln behandelt. Der folgende Gedankengang, der an Kürze nichts zu wünschen übrig läßt, ist von F. \Sp{Mertens} gefunden\Fn{„Über die Gaußischen Summen“, Sitzungsber. der Berl. Akad. von 1896.}.

Man folgert zunächst aus \Go{or-eq-1210-4}{(4)} leicht die Gleichung:
\[\EqKey{or-eq-1212-6}(1+i^p)A=\sum_{\nu=0}^{2p-1}e^{\frac{\nu^2\pi i}{2p}}.\tag{6}\]
Die Werte \(\nu=0\), 2, 4, \(\cdots\), \(2p-2\) liefern hier nämlich die Glieder der Summe \Go{or-eq-1210-4}{(4)} wieder. Statt der Zahlen \(\nu=1\), 3, 5, \(\cdots\), \(2p-1\) können wir irgend ein System ungerader \(\mkern-8mu\mon{2p}\) inkongruenter Zahlen in der letzten Summe zulassen. Ersetzt man aber \(\nu\) durch \((p+2\mu)\) und läßt \(\mu\) die Werte 0, 1, 2, \(\cdots\), \(p-1\) durchlaufen, so ergeben die zugehörigen Summenglieder:
\[\sum_{\mu=0}^{p-1}e^{(p+2\mu)^2\frac{\pi i}{2p}}=\sum_{\mu=0}^{p-1}e^{\frac{p\pi i}{2}+\frac{\mu^22i\pi}{p}}=i^pA,\] \NFolio{FR1}{426}womit die Formel \Go{or-eq-1212-6}{(6)} bewiesen ist. Man bilde jetzt die neue Summe:
\[\EqKey{or-eq-1212-7}B=\sum_{\nu=0}^{8p-1}e^{\frac{\nu^2\pi i}{8p}}=\sum_{\nu=0}^{4p-1}e^{\frac{\nu^2\pi i}{8p}}+\sum_{\nu=4p}^{8p-1}e^{\frac{\nu^2\pi i}{8p}}.\tag{7}\]
Die letzte Summe rechts können wir auch so schreiben:
\[\sum_{\nu=4p}^{8p-1}e^{\frac{\nu^2\pi i}{8p}}=\sum_{\nu=0}^{4p-1}e^{\frac{(4p+\nu)^2\pi i}{8p}}=\sum_{\nu=0}^{4p-1}(-1)^{\nu}e^{\frac{\nu^2\pi i}{8p}},\]
so daß wir für \(B\) auch schreiben können:
\[\EqKey{or-eq-1212-8}B=\sum_{\nu=0}^{4p-1}\left(1+(-1)^{\nu}\right)e^{\frac{\nu^2\pi i}{8p}}=2\sum_{\mu=0}^{2p-1}e^{\frac{\mu^2\pi i}{2p}}.\tag{8}\]
Man wolle nur beachten, daß die letzte auf \(\nu\) bezogene Summe für die ungeraden \(\nu\) lauter verschwindende Glieder hat und also nur für die geraden \(\nu=2\mu\) auszuführen ist. Übrigens sind die beiden Summen in \Go{or-eq-1212-7}{(7)} rechts gleich, wie man leicht sieht, wenn man in der zweiten dieser Summen \(\nu=8p-\mu\) setzt und \(\mu\) von 1 bis \(4p\) oder (was auf dasselbe hinauskommt) von 0 bis \((4p-1)\) führt. Es ist somit auch:
\[B=2\sum_{\nu=0}^{4p-1}e^{\frac{\nu^2\pi i}{8p}},\]
und wir finden aus \Go{or-eq-1210-5}{(5)}, \Go{or-eq-1212-6}{(6)} und \Go{or-eq-1212-8}{(8)}:
\[\pm(1+i^p)i^{\left(\frac{p-1}{2}\right)^2}\sqrt{p}=\pm(1+i)\sqrt{p}=\sum_{\nu=0}^{4p-1}e^{\frac{\nu^2\pi i}{8p}}\]
oder nach Sonderung der reellen und imaginären Bestandteile:
\[\EqKey{or-eq-1212-9}\pm\sqrt{p}=\sum_{\nu=0}^{4p-1}\cos\frac{\nu^2\pi}{8p}=\sum_{\nu=1}^{4p-1}\sin\frac{\nu^2\pi}{8p}\tag{9}\]
mit positiv genommenem Werte \(\sqrt{p}\).

Man setze nun zur Abkürzung:
\[\frac{\pi}{64p}=\omega\tag{10}\]
und ziehe aus der Gleichung:
\[\sin^2(2\nu+1)^2\omega-\sin^2(2\nu-1)^2\omega=\sin 8\nu\omega\cdot\sin(8\nu^2+2)\omega\]
die Folgerung:
\[\begin{gathered} \sin(8\nu^2+2)\omega=\sin 2\omega\cos 8\nu^2\omega+\cos 2\omega\sin 8\nu^2\omega \\ =\frac{\sin^2(2\nu+1)^2\omega-\sin^2(2\nu-1)^2\omega}{\sin 8\nu\omega}. \end{gathered}\]
Man setze \(\nu=1\), 2, 3, \(\cdots\), \(4p-1\) und addiere die entstehenden Gleichungen. Mit Benutzung von \Go{or-eq-1212-9}{(9)} ergibt sich:
\[\begin{gathered} -\sin 2\omega\pm\sqrt{p}(\cos 2\omega+\sin 2\omega)=\frac{\sin^2 9\omega-\sin^2\omega}{\sin 8\omega} \\ +\frac{\sin^2 25\omega-\sin^2 9\omega}{\sin 16\omega}+\cdots+\frac{\sin^2(8p-1)^2\omega-\sin^2(8p-3)^2\omega}{\sin 8(4p-1)\omega} \end{gathered}\] \NFolio{FR1}{427}oder nach Umordnung der Glieder:
\[\begin{aligned} &\pm\sqrt{p}(\cos 2\omega+\sin 2\omega)=\sin\omega\left(\frac{\sin 2\omega}{\sin\omega}-\frac{\sin\omega}{\sin 8\omega}\right) \\ &+\sin^2 9\omega\left(\frac{1}{\sin 8\omega}-\frac{1}{\sin 16\omega}\right)+\sin^2 25\omega\left(\frac{1}{\sin 16\omega}-\frac{1}{\sin 24\omega}\right)+\cdots \\ &+\sin^2(8p-3)^2\omega\left(\frac{1}{\sin 8(4p-3)\omega}\Sic{143}-\frac{1}{\sin 8(4p-1)\omega}\right)+\frac{\sin^2(8p-1)^2\omega}{\sin 8(4p-1)\omega}. \end{aligned}\]
Die links in der Klammer stehende Summe ist positiv, da \(0<\omega<\frac{\pi}{180}\) ist. Da weiter:
\[\sin\omega>0,\quad \sin 8\omega>0,\quad \sin 2\omega\sin 8\omega>\sin^2\omega\]
gilt, so ist das erste Glied des rechts stehenden Aggregates positiv. Endlich haben wir die Ungleichungen:
\[0<8\omega<16\omega<\cdots<8(4p-1)\omega=\frac{(4p-1)\pi}{8p}<\frac{\pi}{2}\]
und also:
\[\frac{1}{\sin 8\omega}>\frac{1}{\sin 16\omega}>\frac{1}{\sin 24\omega}>\cdots>\frac{1}{\sin 8(4p-1)\omega}>0,\]
so daß auch alle weiteren Glieder des in der letzten Gleichung rechts stehenden Aggregats positiv sind. Linker Hand gilt demnach das \emph{obere} Zeichen: \emph{Die \(\frac{1}{2}(p-1)\)-gliedrigen Perioden \(\eta_0\), \(\eta_1\) haben die Werte:}
\[\EqKey{or-eq-1213-11}\eta_0=\frac{-1+\sqrt{p}}{2},\quad \eta_1=\frac{-1-\sqrt{p}}{2}\quad\text{ bzw. }\quad \eta_0=\frac{-1+i\sqrt{p}}{2},\quad \eta_1=\frac{-1-i\sqrt{p}}{2},\tag{11}\]
\emph{falls \(\varepsilon=e^{\frac{2a\pi i}{p}}\) ist, unter \(a\) einen quadratischen Rest von \(p\) verstanden; ist indessen \(\varepsilon=e^{\frac{2b\pi i}{p}}\) mit einem Nichtreste \(b\) von \(p\), so sind in \Go{or-eq-1213-11}{(11)} überall die Vorzeichen vor \(\sqrt{p}\) zu ändern.} Unter Benutzung des Legendreschen Zeichens kann man auch sagen: \emph{Die Gaußsche Summe hat den Wert:}
\[\EqKey{or-xq-427-12}\sum_{\nu=0}^{p-1}e^{\nu^2\frac{2k\pi i}{p}}=\left(\frac{k}{p}\right)i^{\left(\frac{p-1}{2}\right)^2}\sqrt{p},\tag{12}\]
\emph{wo überall \(\sqrt{p}\) positiv zu nehmen ist.}

Die beiden Gleichungen des Grades \(\frac{1}{2}(p-1)\), in die die Kreisteilungsgleichung nach Adjunktion von \(\eta_0\) zerfällt, haben für \(p>3\) die Gestalten:
\[\EqKey{or-eq-1214-13}\left\{\begin{aligned} &z^{\frac{p-1}{2}}-\eta_0z^{\frac{p-3}{2}}+\cdots+(-1)^{\frac{p-1}{2}}=0, \\ &z^{\frac{p-1}{2}}+(1+\eta_0)z^{\frac{p-3}{2}}+\cdots+(-1)^{\frac{p-1}{2}}=0, \end{aligned}\right.\tag{13}\]
da man leicht feststellt, daß für \(p>3\) die Summe der quadratischen Reste von \(p\) und ebenso die Summe der Nichtreste durch \(p\) teilbar ist. Für \(p\equiv 1 \pmod{4}\) handelt es sich hier um „\emph{reziproke}“ Gleichungen, da mit \(z\) auch \(z'=z^{-1}\) die einzelne Gleichung befriedigt. Ist indessen \(p\equiv-1\) \NFolio{FR1}{428}\(\pmod{4}\), so werden die beiden Gleichungen \Go{or-eq-1214-13}{(13)} durch die Substitution \(z'=z^{-1}\) ineinander transformiert. Man hat also z. B. für die erste Gleichung \Go{or-eq-1214-13}{(13)} die Gestalt:
\[\left\{\begin{aligned} &z^{\frac{p-1}{2}}-\eta_0z^{\frac{p-3}{2}}+\cdots-\eta_0z+1=0,\quad p\equiv 1 \pmod{4}, \\ &z^{\frac{p-1}{2}}-\eta_0z^{\frac{p-3}{2}}+\cdots-(1+\eta_0)z-1=0,\quad p\equiv-1 \pmod{4}. \end{aligned}\right.\tag{14}\]

Im übrigen gelten für die Berechnung der Koeffizienten die allgemeinen Regeln des vorigen Paragraphen. Die \(k^{\text{te}}\) Potenzsumme \(p_k\) der Wurzeln der ersten Gleichung \Go{or-eq-1214-13}{(13)} ist \(\eta_0\) oder \(\eta_1\), je nachdem \(k\) quadratischer Rest oder Nichtrest von \(p\) ist:
\[2p_k=\left(1+\left(\frac{k}{p}\right)\right)\eta_0+\left(1-\left(\frac{k}{p}\right)\right)\eta_1,\tag{15}\]
so daß man unter Heranziehung des quadratischen Reziprozitätsgesetzes leicht die \(p_2\), \(p_3\), \(\cdots\) bestimmt. Die Koeffizienten \(b_2\), \(b_3\), \(\cdots\) der ersten Gleichung \Go{or-eq-1214-13}{(13)} berechnet man dann nach und nach auf Grund der Rekursionsformel:
\[-kb_k=p_k+b_1p_{k-1}+b_2p_{k-2}+\cdots+b_{k-1}p_1\tag{16}\]
[vgl. \Go{or-eq-315-9}{(9)}, \Go{or-f-FR1-102}{S. 102}], und zwar etwa als ganzzahlige lineare Funktion von \(\eta_0\). Man hat dabei von den Ausdrücken für \(\eta_1\), \(\eta_0^2\) und \(\eta_0\eta_1\) in \(\eta_0\) Gebrauch zu machen:
\[\begin{gathered} \eta_1=-1-\eta_0,\quad \eta_0\eta_1=\frac{1}{4}\left(1-(-1)^{\frac{p-1}{2}}p\right), \\ \eta_0^2=\frac{1}{4}\left(-1+(-1)^{\frac{p-1}{2}}p\right)-\eta_0. \end{gathered}\tag{17}\]
So findet man z. B. als erste Gleichung \Go{or-eq-1214-13}{(13)} für \(p=31\):
\[\begin{aligned} &z^{15}-\eta_0z^{14}-(4+\eta_0)z^{13}-(5-\eta_0)z^{12}+(2+2\eta_0)z^{11}+4z^{10} \\ &-(2+\eta_0)z^9-(2-\eta_0)z^8+(3+\eta_0)z^7+(1-\eta_0)z^6-4z^5 \\ &+2\eta_0z^4+(6+\eta_0)z^3+(3-\eta_0)z^2-(1+\eta_0)z-1=0. \end{aligned}\tag{18}\]
Trägt man für \(\eta_0\) seinen Wert \Go{or-eq-1213-11}{(11)} ein und fügt den Faktor 2 hinzu, so kann man diese Gleichung in die Gestalt kleiden:
\[\begin{aligned} &(2z^{15}+z^{14}-7z^{13}-11z^{12}+2z^{11}+8z^{10}-3z^9-5z^8+5z^7 \\ &+3z^6-8z^5-2z^4+11z^3+7z^2-z-2)-i\sqrt{31}(z^{14}+z^{13} \\ &-z^{12}-2z^{11}+z^9-z^8-z^7+z^6-2z^4-z^3+z^2+z)=0. \end{aligned}\tag{19}\]

Die mit 2 multiplizierten Gleichungen \Go{or-eq-1214-13}{(13)} lassen sich stets in die Gestalt setzen:
\[\Phi(z)\mp i^{\left(\frac{p-1}{2}\right)^2}\sqrt{p}\Psi(z)=0,\tag{20}\]
wo \(\Phi\) und \(\Psi\) ganze ganzzahlige Funktionen der Grade \(\frac{p-1}{2}\) und \(\frac{p-3}{2}\) von \(z\) mit den höchsten Koeffizienten 2 und 1 sind. Dabei gilt:
\[z^{\frac{p-1}{2}}\Phi\left(\frac{1}{z}\right)=\pm\Phi(z),\quad z^{\frac{p-3}{2}}\Sic{144}\Psi\left(\frac{1}{z}\right)=\Psi(z),\tag{21}\]
wo das obere oder untere Zeichen gilt, je nachdem \(p\equiv 1\) oder \(-1 \pmod{4}\) ist.

\NFolio{FR1}{429}\Head{\SecKey{3.5-s8}\HeadMark{3.5-h1217}{§ 8. Die Lagrangeschen Solventen der Kreisteilungsgleichung}§ 8. Die Lagrangeschen Solventen der Kreisteilungsgleichung.}
Für die weitere Behandlung der Kreisteilungsgleichungen sind ihre „\emph{Lagrangeschen Solventen}“ von wesentlicher Bedeutung. Wir verstehen wie bisher unter \(\varepsilon\) eine primitive \(p^{\text{te}}\) Einheitswurzel und unter \(g\) eine primitive Kongruenzwurzel von \(p\) und führen eine primitive \((p-1)^{\text{te}}\) Einheitswurzel \(\alpha\) ein. Mit ihrer Hilfe bilden wir entsprechend den Gleichungen \Go{or-eq-1137-13}{(13)}, \Go{or-f-FR1-398}{S. 398}, die Solvente:
\[\EqKey{or-eq-1218-1}(\alpha^{\mu}, \varepsilon)=\sum_{\varkappa=0}^{p-2}\alpha^{\mu\varkappa}\varepsilon^{g^{\varkappa}},\tag{1}\]
wobei \(\mu\) eine ganze Zahl ist, die als Exponent der \((p-1)^{\text{ten}}\) Einheitswurzel auf die Werte 0, 1, 2, \(\cdots\), \(p-2\) beschränkt werden darf. Für \(\mu=0\) hat man natürlich einfach \((1, \varepsilon)=-1\).

Setzt man:
\[g^{\varkappa}\equiv k \pmod{p},\tag{2}\]
so beschreibt \(k\) \(\mkern-8mu\mon{p}\) ein Restsystem 1, 2, 3, \(\cdots\), \(p-1\) nicht durch \(p\) teilbarer Zahlen, falls \(\varkappa\) die Zahlen 0, 1, 2, \(\cdots\), \(p-2\) durchläuft. Man bezeichnet in den Elementen der Zahlentheorie\Fn{Vgl. „Dirichlet-Dedekind“, S. 67 ff.} die Zahl \(\varkappa\) als den „\emph{Index}“ der Zahl \(k\) und schreibt \(\varkappa=\operatorname{ind}k\), so daß jeder der Reste 1, 2, 3, \(\cdots\), \(p-1\) eine bestimmte unter den Zahlen 0, 1, 2, \(\cdots\), \(p-2\) als Index erhält\Fn{Im Jahre 1839 veröffentlichte \Sp{Jacobi} im „Canon arithmeticus“ Tafeln der Indizes für alle Primzahlen \(p\) unter 1000.}. Die Indizes genügen entsprechend einer bekannten Logarithmenregel der Kongruenz:
\[\EqKey{or-eq-1219-3}\operatorname{ind}(k\cdot l)\equiv\operatorname{ind}k+\operatorname{ind}l \pmod{p-1},\tag{3}\]
die man unmittelbar aus der Kongruenz abliest:
\[k\cdot l\equiv g^{\operatorname{ind}k}\cdot g^{\operatorname{ind}l}\equiv g^{\operatorname{ind}k+\operatorname{ind}l} \pmod{p}.\]

Die Lagrangesche Solvente \Go{or-eq-1218-1}{(1)} läßt sich in die Gestalt umschreiben:
\[\EqKey{or-xq-429-4}(\alpha^{\mu}, \varepsilon)=\sum_{k=1}^{p-1}\alpha^{\mu\operatorname{ind}k}\varepsilon^k.\tag{4}\]
Mittels dieser Schreibweise ist es leicht, einige wichtige Regeln über Produkte zweier Solventen abzuleiten. Zunächst gilt:
\[(\alpha^{\mu}, \varepsilon)(\alpha^{\nu}, \varepsilon)=\sum_{k=1}^{p-1}\sum_{l=1}^{p-1}\alpha^{\mu\operatorname{ind}k+\nu\operatorname{ind}l}\varepsilon^{k+l}.\]
Da bei stehendem \(k\) mit \(l\) auch \(kl\) \(\mkern-8mu\mon{p}\) ein System inkongruenter, durch \(p\) nicht teilbarer Zahlen durchläuft, so kann man mit Benutzung von \Go{or-eq-1219-3}{(3)}:
\[(\alpha^{\mu}, \varepsilon)(\alpha^{\nu}, \varepsilon)=\sum_{k=1}^{p-1}\left(\alpha^{(\mu+\nu)\operatorname{ind}k}\sum_{l=1}^{p-1}\alpha^{\nu\operatorname{ind}l}\varepsilon^{k(l+1)}\right)\] \NFolio{FR1}{430}schreiben, oder wenn man die Summationsfolge umkehrt:
\[\EqKey{or-eq-1220-5}(\alpha^{\mu}, \varepsilon)(\alpha^{\nu}, \varepsilon)=\sum_{l=1}^{p-1}\left(\alpha^{\nu\operatorname{ind}l}\sum_{k=1}^{p-1}\alpha^{(\mu+\nu)\operatorname{ind}k}\varepsilon^{k(l+1)}\right).\tag{5}\]

Ist nun erstlich \(\mu\equiv-\nu \pmod{p-1}\), so hat die innere Summe den Wert \(-1\) oder \((p-1)\), je nachdem \(l=1\), 2, \(\cdots\), \(p-2\) oder \(=p-1\) ist:
\[\EqKey{or-eq-1221-6}(\alpha^{\nu}, \varepsilon)(\alpha^{-\nu}, \varepsilon)=-\sum_{l=1}^{p-1}\alpha^{\nu\operatorname{ind}l}+p\alpha^{\nu\operatorname{ind}(p-1)}.\tag{6}\]
Nun durchläuft \(\operatorname{ind}l\) in der ersten Summe ein Restsystem \(\mkern-8mu\mon{(p-1)}\). Gilt \(\nu\not\equiv 0 \pmod{p-1}\), so ist \(\alpha^{\nu}\) eine von 1 verschiedene \((p-1)^{\text{te}}\) Einheitswurzel, so daß die Summe in \Go{or-eq-1221-6}{(6)} rechts verschwindet. Andererseits gilt:
\[\operatorname{ind}(p-1)=\frac{p-1}{2},\quad \alpha^{\operatorname{ind}(p-1)}=-1,\]
so daß man zu dem Satze gelangt: \emph{Ist \(\nu\not\equiv 0 \pmod{p-1}\), so gilt für das Produkt der beiden Solventen \((\alpha^{\nu}, \varepsilon)\) und \((\alpha^{-\nu}, \varepsilon)\) die Regel:}
\[\EqKey{or-eq-1221-7}(\alpha^{\nu}, \varepsilon)(\alpha^{-\nu}, \varepsilon)=(-1)^{\nu}p.\tag{7}\]
Für \(\nu\equiv 0 \pmod{p-1}\) besteht diese Regel indessen nicht, da, wie schon oben bemerkt, \((\alpha^0, \varepsilon)=(1, \varepsilon)=-1\) ist.

Ist zweitens \(\mu+\nu\not\equiv 0 \pmod{p-1}\), so verschwindet für \(l=p-1\) die innere Summe \Go{or-eq-1220-5}{(5)}, da für diesen Wert von \(l\) einmal \(\varepsilon^{k(l+1)}=1\) ist und andererseits \(\alpha^{\mu+\nu}\) eine von 1 verschiedene \((p-1)^{\text{te}}\) Wurzel der Einheit ist. Man darf also an Stelle von \Go{or-eq-1220-5}{(5)} auch schreiben:
\[(\alpha^{\mu}, \varepsilon)(\alpha^{\nu}, \varepsilon)=\sum_{l=1}^{p-2}\left(\alpha^{\nu\operatorname{ind}l}\sum_{k=1}^{p-1}\alpha^{(\mu+\nu)\operatorname{ind}k}\varepsilon^{k(l+1)}\right).\]
Den rechts stehenden Ausdruck können wir auf Grund von \Go{or-eq-1219-3}{(3)} auch in:
\[(\alpha^{\mu}, \varepsilon)(\alpha^{\nu}, \varepsilon)=\sum_{l=1}^{p-2}\left(\alpha^{\nu\operatorname{ind}l-(\mu+\nu)\operatorname{ind}(l+1)}\sum_{k=1}^{p-1}\alpha^{(\mu+\nu)\operatorname{ind}k(l+1)}\varepsilon^{k(l+1)}\right)\]
umschreiben. Da nun wegen \(l+1\not\equiv 0 \pmod{p}\) mit \(k\) auch \(k(l+1)\) ein System \(\mkern-8mu\mon{p}\) inkongruenter, durch \(p\) nicht teilbarer Zahlen durchläuft, so liefert die innere Summe unabhängig von \(l\) die Solvente \((\alpha^{\mu+\nu}, \varepsilon)\). Zur Abkürzung setzen wir:
\[\EqKey{or-eq-1222-8}\sum_{l=1}^{p-2}\alpha^{\nu\operatorname{ind}l-(\mu+\nu)\operatorname{ind}(l+1)}=\psi_{\mu,\nu}(\alpha)\tag{8}\]
und haben dann den Satz gewonnen: \emph{Ist \(\mu+\nu\not\equiv 0 \pmod{p-1}\), so ist das Produkt der beiden Solventen \((\alpha^{\mu}, \varepsilon)\) und \((\alpha^{\nu}, \varepsilon)\) gleich der mit \(\psi_{\mu,\nu}(\alpha)\) multiplizierten Solvente \((\alpha^{\mu+\nu}, \varepsilon)\):}
\[\EqKey{or-eq-1222-9}(\alpha^{\mu}, \varepsilon)(\alpha^{\nu}, \varepsilon)=\psi_{\mu,\nu}(\alpha)\cdot(\alpha^{\mu+\nu}, \varepsilon),\tag{9}\]
\emph{wo \(\psi_{\mu,\nu}(\alpha)\) die durch \Go{or-eq-1222-8}{(8)} erklärte ganzzahlige lineare Verbindung von Einheitswurzeln \((p-1)^{\text{ten}}\) Grades ist.} Die Relation \Go{or-eq-1222-9}{(9)} bleibt auch dann gültig, wenn eine der Zahlen \(\mu\), \(\nu\) \(\mkern-8mu\mon{(p-1)}\) mit 0 kongruent ist, wobei \NFolio{FR1}{431}\((1, \varepsilon)=-1\) und \(\psi_{\mu,0}(\alpha)=-1\) bzw. \(\psi_{0,\nu}(\alpha)=-1\) gilt. Die beiden letzten Angaben kann man auch aus \Go{or-eq-1222-8}{(8)} ablesen, und zwar die Gleichung \(\psi_{\mu,0}(\alpha)=-1\) unmittelbar, die Gleichung \(\psi_{0,\nu}(\alpha)=-1\) aber vermöge einer kurzen Überlegung\Fn{Ist \(l^{-1}\) der Rest von \(p\), der mit \(l\) multipliziert ein mit 1 kongruentes Produkt liefert, so hat man \(\operatorname{ind}l^{-1}\equiv-\operatorname{ind}l \pmod{p-1}\), so daß aus \Go{or-eq-1222-8}{(8)}: \[\psi_{0,\nu}(\alpha)=\sum_{l=1}^{p-2}\alpha^{-\nu(\operatorname{ind}l^{-1}+\operatorname{ind}(l+1))}=\sum_{l=1}^{p-2}\alpha^{-\nu\operatorname{ind}(1+l^{-1})}\] folgt. Da nun mit \(l\) auch \(l^{-1}\) \(\mkern-8mu\mon{p}\) die Zahlen 1, 2, \(\cdots\), \(p-2\) durchläuft, so ergibt sich \(\psi_{0,\nu}(\alpha)=-1\).}.

Da die Beziehung \Go{or-eq-1222-9}{(9)} bei Austausch von \(\mu\) und \(\nu\) in sich übergeht, so gilt für die Ausdrücke \(\psi_{\mu,\nu}(\alpha)\) die Regel:
\[\EqKey{or-eq-1223-10}\psi_{\nu,\mu}(\alpha)=\psi_{\mu,\nu}(\alpha).\tag{10}\]
Man kann diese Regel auch leicht direkt am Ausdruck \Go{or-eq-1222-8}{(8)} von \(\psi_{\mu,\nu}(\alpha)\) bestätigen mittels einer Überlegung, die sich an die letzte Note anschließt.

Um eine weitere Beziehung zwischen den Funktionen \(\psi_{\mu,\nu}(\alpha)\) von \(\alpha\) zu gewinnen, tragen wir \(-\mu-\nu\) an Stelle von \(\mu\) in \Go{or-eq-1222-9}{(9)} ein und haben dann \(\mu\not\equiv 0 \pmod{p-1}\) vorauszusetzen:
\[(\alpha^{-\mu-\nu}, \varepsilon)(\alpha^{\nu}, \varepsilon)=\psi_{-\mu-\nu,\nu}(\alpha)(\alpha^{-\mu}, \varepsilon).\]
Fügt man rechts und links den Faktor \((\alpha^{\mu+\nu}, \varepsilon)(\alpha^{\mu}, \varepsilon)\) hinzu, so ist, falls an der Voraussetzung \(\mu+\nu\not\equiv 0 \pmod{p-1}\) festgehalten wird, nach der Regel \Go{or-eq-1221-7}{(7)}:
\[(-1)^{\mu+\nu}p(\alpha^{\mu}, \varepsilon)(\alpha^{\nu}, \varepsilon)=(-1)^{\mu}p\cdot\psi_{-\mu-\nu,\nu}(\alpha)(\alpha^{\mu+\nu}, \varepsilon).\]
Der Vergleich mit der Gleichung \Go{or-eq-1222-9}{(9)} liefert den folgenden Satz: \emph{Gilt \(\mu\not\equiv 0\), \(\mu+\nu\not\equiv 0 \pmod{p-1}\), so besteht für die Ausdrücke \(\psi\) die Regel:}
\[\EqKey{or-eq-1224-11}\psi_{-\mu-\nu,\nu}(\alpha)=(-1)^{\nu}\psi_{\mu,\nu}(\alpha).\tag{11}\]

Ersetzt man \(\alpha\) durch die gleichfalls primitive \((p-1)^{\text{te}}\) Einheitswurzel \(\alpha^{-1}\), so folgt aus \Go{or-eq-1222-9}{(9)}:
\[(\alpha^{-\mu}, \varepsilon)(\alpha^{-\nu}, \varepsilon)=\psi_{\mu,\nu}(\alpha^{-1})(\alpha^{-\mu-\nu}, \varepsilon).\]
Man multipliziere diese Gleichung mit \Go{or-eq-1222-9}{(9)}, wende wiederholt die Regel \Go{or-eq-1221-7}{(7)} an und wird den Satz finden: \emph{Gilt \(\mu\not\equiv 0\), \(\nu\not\equiv 0\), \(\mu+\nu\not\equiv 0 \pmod{p-1}\), so besteht die Regel:}
\[\EqKey{or-eq-1225-12}\psi_{\mu,\nu}(\alpha)\psi_{\mu,\nu}(\alpha^{-1})=p.\tag{12}\]

Weder \((\alpha^0, \varepsilon)=-1\) noch eine der Solventen \((\alpha, \varepsilon)\), \((\alpha^2, \varepsilon)\), \(\cdots\) ist gleich 0, wie aus \Go{or-eq-1221-7}{(7)} sofort hervorgeht. Man hat nun, wenn \(\lambda+\mu\not\equiv 0\), \(\lambda+\mu+\nu\not\equiv 0 \pmod{p-1}\) gilt, zufolge \Go{or-eq-1222-9}{(9)}:
\[\begin{aligned} (\alpha^{\lambda}, \varepsilon)(\alpha^{\mu}, \varepsilon)&=\psi_{\lambda,\mu}(\alpha)(\alpha^{\lambda+\mu}, \varepsilon), \\ (\alpha^{\lambda+\mu}, \varepsilon)(\alpha^{\nu}, \varepsilon)&=\psi_{\lambda+\mu,\nu}(\alpha)(\alpha^{\lambda+\mu+\nu}, \varepsilon). \end{aligned}\]
Man multipliziere beide Gleichungen und hebe den von 0 verschiedenen gemeinsamen Faktor \((\alpha^{\lambda+\mu}, \varepsilon)\) der rechten und linken Seite fort:
\[(\alpha^{\lambda}, \varepsilon)(\alpha^{\mu}, \varepsilon)(\alpha^{\nu}, \varepsilon)=\psi_{\lambda,\mu}(\alpha)\psi_{\lambda+\mu,\nu}(\alpha)(\alpha^{\lambda+\mu+\nu}, \varepsilon).\] \NFolio{FR1}{432}Sind auch \((\lambda+\nu)\) und \((\mu+\nu)\) nicht durch \((p-1)\) teilbar, so können wir eine entsprechende Gleichung mit einer beliebigen anderen Reihenfolge der drei Exponenten \(\lambda\), \(\mu\), \(\nu\) ansetzen. Aus der Bauart der Gleichungen folgt der Satz: \emph{Sind die Bedingungen erfüllt:}
\[\mu+\nu\not\equiv 0,\quad \nu+\lambda\not\equiv 0,\quad \lambda+\mu\not\equiv 0,\quad \lambda+\mu+\nu\not\equiv 0 \pmod{p-1},\]
\emph{so bleibt der Wert des Produktes \(\psi_{\lambda,\mu}(\alpha)\psi_{\lambda+\mu,\nu}(\alpha)\) gegenüber einer beliebigen Permutation der drei Zahlen \(\lambda\), \(\mu\), \(\nu\) unverändert, so daß man z. B. die Beziehung findet:}
\[\EqKey{or-eq-1226-13}\psi_{\lambda,\mu}(\alpha)\psi_{\lambda+\mu,\nu}(\alpha)=\psi_{\mu,\nu}(\alpha)\psi_{\mu+\nu,\lambda}(\alpha).\tag{13}\]

Wir nehmen die erste der beiden Zahlen \(\mu\), \(\nu\) jetzt als Multiplum der zweiten \(\nu\) und setzen zu diesem Zwecke etwa \(\mu\nu\) an Stelle von \(\mu\). Zur Abkürzung werde gesetzt:
\[\alpha^{\nu}=\beta,\tag{14}\]
so daß \(\beta\) eine beliebige \((p-1)^{\text{te}}\) Einheitswurzel sein kann; nur wird in den nächsten Formeln der Fall \(\beta=1\) ausgeschlossen sein, da \(\nu\not\equiv 0 \pmod{p-1}\) zu fordern sein wird. Wir finden zunächst, wenn wir \(\mu\nu\) statt \(\nu\) in \Go{or-eq-1221-7}{(7)} eintragen, \emph{die unter der Bedingung \(\beta^{\mu}\neq 1\) gültige Regel:}
\[\EqKey{or-eq-1227-15}(\beta^{\mu}, \varepsilon)(\beta^{-\mu}, \varepsilon)=(-1)^{\mu\nu}p.\tag{15}\]
Aus \Go{or-eq-1218-1}{(1)} geht hervor:
\[\EqKey{or-eq-1227-16}(\alpha^{\mu\nu}, \varepsilon)=(\beta^{\mu}, \varepsilon)=\varepsilon+\beta^{\mu}\varepsilon^g+\beta^{2\mu}\varepsilon^{g^2}+\cdots+\beta^{(p-2)\mu}\varepsilon^{g^{p-2}}.\tag{16}\]
Auf diese mit der \((p-1)^{\text{ten}}\) Einheitswurzel \(\beta\) gebildeten Ausdrücke möge die für \(\mu\nu\) statt \(\mu\) angesetzte Beziehung \Go{or-eq-1222-9}{(9)} umgeschrieben werden. Es folgt der Satz: \emph{Ist:}
\[\EqKey{or-eq-1227-17}(\mu+1)\nu\not\equiv 0 \pmod{p-1},\tag{17}\]
\emph{so gilt die Beziehung:}
\[\EqKey{or-eq-1227-18}(\beta^{\mu}, \varepsilon)(\beta, \varepsilon)=\psi_{\mu}(\beta)(\beta^{\mu+1}, \varepsilon),\tag{18}\]
\emph{wo \(\psi_{\mu}(\beta)\) die folgende Bedeutung hat:}
\[\EqKey{or-eq-1227-19}\psi_{\mu}(\beta)=\sum_{l=1}^{p-2}\beta^{\operatorname{ind}l-(\mu+1)\operatorname{ind}(l+1)}.\tag{19}\]
Ist \(\nu\) teilerfremd gegen \((p-1)\), so genügt man der Forderung \Go{or-eq-1227-17}{(17)} mit allen Zahlen \(\mu=1\), 2, 3, \(\cdots\), \(p-3\). Hat aber \(\nu\) den größten gemeinsamen Teiler \(\nu'\) mit \((p-1)\), ist etwa \((p-1)=\nu'\cdot t\), so wird man der Forderung \Go{or-eq-1227-17}{(17)} jedenfalls mit den Zahlen \(\mu=1\), 2, \(\cdots\), \(t-2\) genügen.

Man nehme jetzt \(\nu\) als irgend einen von \((p-1)\) selbst verschiedenen Teiler von \((p-1)\) an und setze \(p-1=\nu t\), wobei \(\beta\) zu einer primitiven Einheitswurzel des Grades \(t\) wird. Dann gilt \(\beta^{t\mu}=1\), \(\beta^{(t+1)\mu}=\beta^{\mu}\), \(\cdots\) und das Aggregat \Go{or-eq-1227-16}{(16)} geht über in:
\[\EqKey{or-eq-1228-20}(\beta^{\mu}, \eta)=\eta_0+\beta^{\mu}\eta_1+\beta^{2\mu}\eta_2+\cdots+\beta^{(t-1)\mu}\eta_{t-1},\tag{20}\] \NFolio{FR1}{433}wo die \(\eta\) die entsprechend \Go{or-eq-1197-9}{(9)}, \Go{or-f-FR1-419}{S. 419}, zu bildenden \(\nu\)-gliedrigen Perioden der \(p^{\text{ten}}\) Einheitswurzeln sind. \emph{Für diese „Lagrangeschen Solventen der \(\nu\)-gliedrigen Perioden“ haben wir dann entsprechend \Go{or-eq-1227-15}{(15)} und \Go{or-eq-1227-18}{(18)} die Beziehungen:}
\[\EqKey{or-eq-1228-21}(\beta^{\mu}, \eta)(\beta^{-\mu}, \eta)=(-1)^{\mu\nu}p,\tag{21}\]
\[\EqKey{or-eq-1228-22}(\beta^{\mu}, \eta)(\beta, \eta)=\psi_{\mu}(\beta)(\beta^{\mu+1}, \eta),\tag{22}\]
\emph{wo \(\mu\) eine der Zahlen \(\mu=1\), 2, 3, \(\cdots\), \(t-2\) bedeutet und \(\psi_{\mu}(\beta)\) durch \Go{or-eq-1227-19}{(19)} gegeben ist.}

Für die Ausdrücke \Go{or-eq-1227-19}{(19)} ergeben sich aus den Regeln \Go{or-eq-1223-10}{(10)} ff. noch einige Folgerungen. Zunächst folgt aus \Go{or-eq-1223-10}{(10)}:
\[\psi_{\mu}(\beta)=\psi_{\mu\nu,\nu}(\alpha)=\psi_{\nu,\mu\nu}(\alpha),\]
so daß man zufolge \Go{or-eq-1222-8}{(8)} den Ausdruck \(\psi_{\mu}(\beta)\) statt durch \Go{or-eq-1227-19}{(19)} auch durch:
\[\EqKey{or-eq-1229-23}\psi_{\mu}(\beta)=\sum_{l=1}^{p-2}\beta^{\mu\operatorname{ind}l-(\mu+1)\operatorname{ind}(l+1)}\tag{23}\]
erklären kann.

Die Zahl \(\beta\) ist irgend eine primitive Einheitswurzel des Grades \(t\). Ist \(\varkappa\) irgend eine gegen \(t\) teilerfremde Zahl der Reihe 1, 2, 3, \(\cdots\), \((t-2)\), so kann man an Stelle von \(\beta\) auch \(\beta^{\varkappa}\) gebrauchen und hat dann zufolge \Go{or-eq-1229-23}{(23)}:
\[\psi_{\mu}(\beta^{\varkappa})=\sum_{l=1}^{p-2}\beta^{\varkappa\mu\operatorname{ind}l-(\varkappa+\varkappa\mu)\operatorname{ind}(l+1)}.\]
Wählt man für \(\mu\) diejenige unter den Zahlen 1, 2, \(\cdots\), \(t-2\), die der Kongruenz \(\varkappa\mu\equiv 1 \pmod{t}\) genügt, so liefert die rechte Seite der letzten Gleichung den Ausdruck \(\psi_{\varkappa}(\beta)\). Es besteht also der Satz: \emph{Ist \(\beta\) eine primitive Einheitswurzel des Grades \(t\), \(\varkappa\) eine gegen \(t\) teilerfremde Zahl der Reihe 1, 2, \(\cdots\), \(t-2\), und ist \(\mu\) die Lösung der Kongruenz \(\varkappa\mu\equiv 1 \pmod{t}\), die von \(\mu=t-1\) verschieden ist, so gilt:}
\[\EqKey{or-eq-1230-24}\psi_{\mu}(\beta^{\varkappa})=\psi_{\varkappa}(\beta).\tag{24}\]
Hat man ein einzelnes \(\psi_{\mu}(\beta)\) berechnet, so findet sich daraus \(\psi_{\varkappa}(\beta)\) einfach durch Ersatz von \(\beta\) durch \(\beta^{\varkappa}\).

Es sei auch weiterhin \(p-1=\nu t\). Trägt man in die Gleichung \Go{or-eq-1224-11}{(11)} an Stelle von \(\mu\) das Produkt \(\mu\nu\) ein, so folgt:
\[\psi_{-\mu-1}(\beta)=(-1)^{\nu}\psi_{\mu}(\beta).\]
\emph{Genügt \(\lambda\) der Kongruenz:}
\[\lambda+\mu+1\equiv 0 \pmod{t},\tag{25}\]
\emph{so gilt die Gleichung:}
\[\EqKey{or-eq-1231-26}\psi_{\lambda}(\beta)=(-1)^{\nu}\psi_{\mu}(\beta).\tag{26}\]
Mit \(\mu\) ist auch \(\lambda\) in der Reihe 1, 2, \(\cdots\), \(t-2\) enthalten.

Hieran reihen wir weiter die aus \Go{or-eq-1225-12}{(12)} hervorgehende Beziehung:
\[\EqKey{or-eq-1232-27}\psi_{\mu}(\beta)\psi_{\mu}(\beta^{-1})=p.\tag{27}\] \NFolio{FR1}{434}Man setze endlich in die Relation \Go{or-eq-1226-13}{(13)} für \(\lambda\) und \(\mu\) die Zahlen \(2\mu\nu\) und \(\nu\) ein, wobei entsprechend den damaligen Voraussetzungen:
\[2\nu\not\equiv 0,\quad (2\mu+1)\nu\not\equiv 0,\quad 2\nu(\mu+1)\not\equiv 0 \pmod{p-1}\]
zu fordern ist. Diese Bedingungen kann man wegen \(p-1=\nu t\) in die Gestalt:
\[\EqKey{or-eq-1232-28}2\not\equiv 0,\quad 2\mu+1\not\equiv 0,\quad 2\mu+2\not\equiv 0 \pmod{t}\tag{28}\]
kleiden. Berücksichtigt man noch, daß \(\psi_{2\nu,2\mu\nu}(\alpha)=\psi_{\mu}(\alpha^{2\nu})=\psi_{\mu}(\beta^2)\) ist, so ergibt sich bei Gültigkeit der Bedingungen \Go{or-eq-1232-28}{(28)} die Beziehung:
\[\EqKey{or-eq-1232-29}\psi_{2\mu}(\beta)\psi_{2\mu+1}(\beta)=\psi_1(\beta)\psi_{\mu}(\beta^2).\tag{29}\]

Für die Lösung der Kreisteilungsgleichung mittels Lagrangescher Solvente ist die Kenntnis der Ausdrücke \(\psi_{\mu}(\beta)\) erforderlich. Für ihre Berechnung sind die Relationen \Go{or-eq-1230-24}{(24)} ff. wertvoll. Diese Relationen sind abgesehen von \Go{or-eq-1232-27}{(27)} unabhängig davon, welche \(\mkern-8mu\mon{t}\) mit 1 kongruente Zahl \(p\) vorliegen mag. Ist z. B. \(t=7\), so gelten für die fünf Ausdrücke \(\psi_1(\beta)\), \(\psi_2(\beta)\), \(\cdots\), \(\psi_5(\beta)\), da \(\nu\) in diesem Falle gerade ist, zufolge \Go{or-eq-1231-26}{(26)} die Beziehungen:
\[\EqKey{or-eq-1233-30}\psi_4(\beta)=\psi_2(\beta),\quad \psi_5(\beta)=\psi_1(\beta).\tag{30}\]
Aus \Go{or-eq-1230-24}{(24)} folgen die vier Gleichungen:
\[\EqKey{or-eq-1233-31}\psi_2(\beta^4)=\psi_4(\beta),\quad \psi_3(\beta^5)=\psi_5(\beta),\quad \psi_4(\beta^2)=\psi_2(\beta),\quad \psi_5(\beta^3)=\psi_3(\beta),\tag{31}\]
von denen die beiden letzten aus den beiden ersten folgen. Der Ausdruck \(\psi_2(\beta)\) genügt demnach der Gleichung:
\[\psi_2(\beta)=\psi_2(\beta^2)=\psi_2(\beta^4)\tag{32}\]
und läßt sich also mit Benutzung der für \(\beta\) gültigen Kreisteilungsgleichung des Grades 7 in die Gestalt kleiden:
\[\psi_2(\beta)=a+b(\beta+\beta^2+\beta^4),\]
wo \(a\) und \(b\) ganze Zahlen sind. Hierfür kann man auch schreiben:
\[\psi_2(\beta)=a+b\frac{-1+i\sqrt{7}}{2}\]
und folgert dann weiter aus \Go{or-eq-1232-27}{(27)}:
\[4p=(2a-b)^2+7b^2.\]
Wäre \(b\) ungerade, so würde die rechte Seite dieser Gleichung durch 8 teilbar sein, während links eine \(\mkern-8mu\mon{8}\) mit 4 kongruente Zahl steht. Also kann man \(b=2c\) mit ganzzahligem \(c\) setzen und findet:
\[\EqKey{or-eq-1233-33}p=(a-c)^2+7c^2,\tag{33}\]
eine Gleichung, die man auf Grund einiger Sätze über ganzzahlige binäre quadratische Formen leicht weiter behandeln könnte. Für \(p=29\) findet man
\[\psi_2(\beta)=1+4\beta+4\beta^2+4\beta^4\] \NFolio{FR1}{435}aus \Go{or-eq-1227-19}{(19)} durch direkte Rechnung, so daß hier \(a=1\), \(c=2\) in Übereinstimmung mit \Go{or-eq-1233-33}{(33)} gilt. Weiter folgt aus \Go{or-eq-1233-31}{(31)} und \Go{or-eq-1233-30}{(30)}:
\[\psi_3(\beta)=\psi_1(\beta^3),\quad \psi_5(\beta)=\psi_1(\beta),\]
so daß man nur noch \(\psi_1(\beta)\) zu berechnen hätte. Im Falle \(p=29\) findet man durch direkte Berechnung von \(\psi_1(\beta)\) aus \Go{or-eq-1227-19}{(19)}:
\[\begin{aligned} \psi_1(\beta)&=-4\beta^2+2\beta^4-\beta^5+2\beta^6, \\ \psi_3(\beta)&=-\beta+2\beta^4+2\beta^5-4\beta^6. \end{aligned}\]
Die aus \Go{or-eq-1232-27}{(27)} und \Go{or-eq-1232-29}{(29)} folgenden Beziehungen:
\[\psi_1(\beta)\psi_1(\beta^{-1})=29,\quad \psi_3(\beta)\psi_3(\beta^{-1})=29,\quad \psi_2(\beta)\psi_3(\beta)=\psi_1(\beta)\psi_1(\beta^2)\]
findet man leicht bestätigt.

\Head{\SecKey{3.5-s9}\HeadMark{3.5-h1234}{§ 9. Lösung der Kreisteilungsgleichung}§ 9. Lösung der Kreisteilungsgleichung.}
Die allgemeinen Sätze der Galoisschen Theorie liefern den Ansatz zur Lösung der im rationalen Körper \(\mathfrak{R}\) irreduzibelen Kreisteilungsgleichung:
\[\EqKey{or-eq-1235-1}x^{p-1}+x^{p-2}+\cdots+x+1=0.\tag{1}\]
Die Indexreihe der Galoisschen Gruppe \(\mathfrak{G}_{p-1}\) dieser Gleichung wird von den Primteilern \(t_1\), \(t_2\), \(t_3\), \(\cdots\) der Zahl \(p-1=t_1\cdot t_2\cdot t_3\cdots\) geliefert. Die einzelne Hilfsgleichung des Grades \(t_{\nu}\) ist zyklisch und ist zufolge \Go{or-f-FR1-416}{S. 416} ff. nach Adjunktion einer primitiven Einheitswurzel des Grades \(t_{\nu}\) durch eine reine Gleichung dieses Grades und also durch eine Wurzelziehung des Grades \(t_{\nu}\) lösbar. Alle zu adjungierenden Einheitswurzeln sind im Körper \(\mathfrak{K}=(\mathfrak{R}, \alpha)\) enthalten, wo \(\alpha\) wie soeben eine primitive Einheitswurzel \((p-1)^{\text{ten}}\) Grades ist. Die Größe \(\alpha\), die eine „akzessorische Irrationalität“ der Gleichung \Go{or-eq-1235-1}{(1)} ist, wird durch Lösung von Kreisteilungsgleichungen mit Graden unterhalb \(p\) gewonnen. \emph{Im Körper \(\mathfrak{K}\) ist dann aber die Kreisteilungsgleichung \Go{or-eq-1235-1}{(1)} durch eine Kette von Wurzelziehungen der Grade \(t_1\), \(t_2\), \(t_3\), \(\cdots\) lösbar.} Für die Berechnung von \(\alpha\) gelten die \Go{or-f-FR1-418}{S. 418} dargelegten Verhältnisse. Man findet \(\alpha\) durch Lösung von Kreisteilungsgleichungen von Primzahlgraden \(<p\) und durch Wurzelziehungen. Somit gilt der Satz: \emph{Die Kreisteilungsgleichungen sind im rationalen Körper \(\mathfrak{R}\) „algebraisch“, d. h. allein durch rationale Rechnungen und Wurzelziehungen lösbar.}

Die Zurückführung der Kreisteilungsgleichung \Go{or-eq-1235-1}{(1)} auf reine Gleichungen wird durch die in \Go{or-3.5-s8}{§ 8} eingeführten Lagrangeschen Solventen vollzogen. Wir setzen \(p-1=\nu\cdot t\), wo \(t>1\) und nicht notwendig primzahlig ist, und verstehen unter \(\beta\) wieder eine primitive Einheitswurzel des Grades \(t\). Nach \Go{or-eq-1228-22}{(22)}, \Go{or-f-FR1-433}{S. 433}, setzen wir dann die Gleichungen an:
\[\begin{array}{rl} (\beta, \eta)(\beta, \eta) & =\psi_1(\beta)(\beta^2, \eta), \\ (\beta^2, \eta)(\beta, \eta) & =\psi_2(\beta)(\beta^3, \eta), \\ (\beta^3, \eta)(\beta, \eta) & =\psi_3(\beta)(\beta^4, \eta), \\ \hdotsfor{2} \\ (\beta^{\mu-1}, \eta)(\beta, \eta) & =\psi_{\mu-1}(\beta)(\beta^{\mu}, \eta). \end{array}\] \NFolio{FR1}{436}Zufolge \Go{or-eq-1228-21}{(21)}, \Go{or-f-FR1-433}{S. 433}, kann keine der hier auftretenden Solventen verschwinden. Aus dem Produkte der vorstehenden Gleichungen läßt sich somit der gemeinsame von 0 verschiedene Faktor \((\beta^2,\penalty300  \eta)(\beta^3,\penalty300  \eta)\cdots(\beta^{\mu-1},\penalty300  \eta)\) der rechten und linken Seite fortheben:
\[\EqKey{or-eq-1236-2}(\beta, \eta)^{\mu}=\psi_1(\beta)\psi_2(\beta)\cdots\psi_{\mu-1}(\beta)\cdot(\beta^{\mu}, \eta).\tag{2}\]
Man setze insbesondere \(\mu=t-1\) und füge rechts und links noch den Faktor \((\beta, \eta)\) hinzu. Für das rechts auftretende Produkt \((\beta, \eta)(\beta^{t-1}, \eta)\) darf man nach \Go{or-eq-1228-21}{(21)}, \Go{or-f-FR1-433}{S. 433}, den Wert \((-1)^{\nu}p\) setzen und gewinnt so:
\[\EqKey{or-eq-1236-3}(\beta, \eta)^t=(-1)^{\nu}p\psi_1(\beta)\psi_2(\beta)\cdots\psi_{t-2}(\beta).\tag{3}\]

Die Gleichungen \Go{or-eq-1236-2}{(2)} und \Go{or-eq-1236-3}{(3)} im Verein mit den aus \Go{or-eq-1228-20}{(20)}, \Go{or-f-FR1-432}{S. 432}, folgenden Gleichungen:
\[\EqKey{or-eq-1237-4}\left\{\begin{array}{llll} \eta_0+\beta\eta_1 & +\beta^2\eta_2 & +\cdots+\beta^{t-1}\eta_{t-1} & =(\beta, \eta), \\ \eta_0+\beta^2\eta_1 & +\beta^4\eta_2 & +\cdots+\beta^{2(t-1)}\eta_{t-1} & =(\beta^2, \eta), \\ \eta_0+\beta^3\eta_1 & +\beta^6\eta_2 & +\cdots+\beta^{3(t-1)}\eta_{t-1} & =(\beta^3, \eta), \\ \hdotsfor{4} \\ \eta_0+\beta^{t-1}\eta_1 & +\beta^{2(t-1)}\eta_2 & +\cdots+\beta^{(t-1)^2}\eta_{t-1} & =(\beta^{t-1}, \eta) \end{array}\right.\tag{4}\]
begründen die Lösung der unter \Go{or-eq-1198-12}{(12)}, \Go{or-f-FR1-420}{S. 420}, angesetzten Resolvente \(t^{\text{ten}}\) Grades \(g(w)=0\) der Kreisteilungsgleichung, deren Wurzeln die \(\nu\)-gliedrigen Perioden \(\eta_0\), \(\eta_1\), \(\cdots\), \(\eta_{t-1}\) sind: \emph{Aus \Go{or-eq-1236-3}{(3)} folgt \((\beta, \eta)\) durch Ausziehen einer Wurzel \(t^{\text{ten}}\) Grades aus einer Zahl des Körpers \((\mathfrak{R}, \beta)\), worauf sich weiter \((\beta^2, \eta)\), \((\beta^3, \eta)\), \(\cdots\), \((\beta^{t-1}, \eta)\) aus \Go{or-eq-1236-2}{(2)} und:}
\[\EqKey{or-eq-1237-5}(\beta, \eta)(\beta^{t-1}, \eta)=(-1)^{\nu}p\tag{5}\]
\emph{rational in \((\beta, \eta)\) berechnen. Die Periode \(\eta_{\varkappa}\) gewinnt man dann aus \Go{or-eq-1237-4}{(4)} und:}
\[\eta_0+\eta_1+\eta_2+\cdots+\eta_{t-1}=-1\tag{6}\]
\emph{in der Gestalt:}
\[\Sic{145}\eta_{\varkappa}=-1+\beta^{-\varkappa}(\beta, \eta)+\beta^{-2\varkappa}(\beta^2, \eta)+\beta^{-3\varkappa}(\beta^3, \eta)+\cdots+\beta^{-(t-1)\varkappa}(\beta^{t-1}, \eta).\tag{7}\]

Man kann hierbei \(\nu=1\), \(t=p-1\) nehmen, wo alsdann an Stelle der \((\beta, \eta)\) die Solventen \((\alpha, \varepsilon)\) treten und an die Stelle der Perioden \(\eta_{\varkappa}\) die einzelnen Wurzeln \(\varepsilon_{\varkappa}\). Andererseits entspricht es den Auffassungen der Galoisschen Theorie, nur mit zyklischen Gleichungen von Primzahlgrad zu arbeiten und für \(t\) in der vorstehenden Entwicklung einen ersten Primteiler \(t\),\Sic{146} von \((p-1)\) zu setzen. Die weiter sich anschließenden zyklischen Hilfsgleichungen von Primzahlgrad sind dann nach den allgemeinen Regeln von \Go{or-f-FR1-413}{S. 413} ff. zu behandeln.

Als Beispiel werde zunächst der Grad \(p=13\) behandelt. Ist \(\varepsilon=e^{\frac{2i\pi}{13}}\), so befriedigt die Periode:
\[\eta=\varepsilon+\varepsilon^4+\varepsilon^3+\varepsilon^{12}+\varepsilon^9+\varepsilon^{10}\]
die \Go{or-f-FR1-422}{S. 422} angegebene quadratische Resolvente und hat den Wert:
\[\eta=\frac{-1+\sqrt{13}}{2}.\] \NFolio{FR1}{437}Im Körper \((\mathfrak{R}, \eta)\) wird die Kreisteilungsgleichung reduzibel und liefert für die sechs Glieder der Periode \(\eta\) die Gleichung sechsten Grades (vgl. \Go{or-f-FR1-422}{S. 422}):
\[\EqKey{or-eq-1239-8}z^{6}-\eta z^{5}+2z^{4}-(1+\eta)z^{3}+2z^{2}-\eta z+1=0.\tag{8}\]
Die \Go{or-f-FR1-423}{S. 423} gleichfalls angegebene biquadratische Resolvente wird im Körper \((\mathfrak{R}, \eta)\) auch reduzibel und liefert für die beiden Perioden:
\[\zeta=\varepsilon+\varepsilon^{3}+\varepsilon^{9},\quad \zeta'=\varepsilon^{4}+\varepsilon^{12}+\varepsilon^{10}=\eta-\zeta\]
die quadratische Gleichung:
\[w^{2}-\eta w+(2-\eta)=0\]
mit den beiden Lösungen:
\[\zeta, \zeta'=\frac{-1+\sqrt{13}}{4}\pm\frac{i}{2}\sqrt{\frac{13-3\sqrt{13}}{2}}.\]
Nach Adjunktion von \(\zeta\) wird auch die Gleichung \Go{or-eq-1239-8}{(8)} reduzibel und liefert nach \Go{or-f-FR1-423}{S. 423} für \(\varepsilon\), \(\varepsilon^{3}\), \(\varepsilon^{9}\) die zyklische kubische Gleichung:
\[z^{3}-\zeta z^{2}+\zeta' z-1=0,\]
die nach \Go{or-f-FR1-413}{S. 413} ff. mittels einer Kubikwurzel lösbar ist.

Das Beispiel \(p=17\) ist geschichtlich bemerkenswert, weil \Sp{Gauß} hier die Lösbarkeit der Kreisteilungsgleichung durch vier Quadratwurzeln erkannte und daraus die Konstruierbarkeit des regulären Polygons von 17 Ecken mittels des Zirkels und des Lineals feststellte. Man könnte hier mit den Resolventen\Sic{147} \((\beta, \eta)\) arbeiten, die zur Zerlegung von \(p-1=16\) in die Faktoren \(\nu=2\), \(t=8\) gehören. Doch ist es noch einfacher, die Kreisteilungsgleichung auf eine Kette von vier quadratischen Gleichungen zurückzuführen.

Wählt man \(g=3\) als primitive Wurzel von 17, so berechnen sich zunächst die beiden achtgliedrigen Perioden nach \Go{or-eq-1209-1}{(1)}, \Go{or-f-FR1-424}{S. 424}, zu:
\[\begin{aligned} \varepsilon+\varepsilon^{9}+\varepsilon^{13}+\varepsilon^{15}+\varepsilon^{16}+\varepsilon^{8}+\varepsilon^{4}+\varepsilon^{2}&=\frac{-1+\sqrt{17}}{2}, \\ \varepsilon^{3}+\varepsilon^{10}+\varepsilon^{5}+\varepsilon^{11}+\varepsilon^{14}+\varepsilon^{7}+\varepsilon^{12}+\varepsilon^{6}&=\frac{-1-\sqrt{17}}{2}, \end{aligned}\]
falls \(\varepsilon=e^{\frac{2i\pi}{17}}\) ist. Von den viergliedrigen Perioden:
\[\begin{aligned} \eta_0&=\varepsilon+\varepsilon^{13}+\varepsilon^{16}+\varepsilon^{4},\quad & \eta_1&=\varepsilon^{9}+\varepsilon^{15}+\varepsilon^{8}+\varepsilon^{2}, \\ \eta_2&=\varepsilon^{3}+\varepsilon^{5}+\varepsilon^{14}+\varepsilon^{12},\quad & \eta_3&=\varepsilon^{10}+\varepsilon^{11}+\varepsilon^{7}+\varepsilon^{6} \end{aligned}\]
genügen alsdann die beiden ersten, wie man leicht feststellt, der Gleichung:
\[w^{2}+\frac{1-\sqrt{17}}{2}w-1=0\]
mit den beiden Wurzeln:
\[\eta_0, \eta_1=\frac{-1+\sqrt{17}}{4}\pm\sqrt{\frac{17-\sqrt{17}}{8}},\] \NFolio{FR1}{438}die beiden letzten aber der Gleichung:
\[w^{2}+\frac{1+\sqrt{17}}{2}w-1=0\]
mit den Wurzeln:
\[\eta_2, \eta_3=\frac{-1-\sqrt{17}}{4}\pm\sqrt{\frac{17+\sqrt{17}}{8}}.\]
Die Bestimmung der Vorzeichen macht keine Schwierigkeit, wenn man die Lage der Bildpunkte der Einheitswurzeln \(\varepsilon\), \(\varepsilon^{2}\), \(\varepsilon^{3}\), \(\cdots\) in der Zahlenebene in Betracht zieht. Die Lösung der dritten quadratischen Gleichung führt zur Kenntnis der zweigliedrigen Perioden. Insbesondere sind die beiden Perioden \((\varepsilon+\varepsilon^{16})\) und \((\varepsilon^{4}+\varepsilon^{13})\) die Wurzeln der quadratischen Gleichung:
\[w^{2}-\eta_0 w+\eta_2=0\]
und man findet bei richtiger Bestimmung des Vorzeichens:
\[\begin{aligned} \varepsilon+\varepsilon^{16}=2\cos\frac{2\pi}{17}=\frac{-1+\sqrt{17}}{8}&+\frac{1}{4}\sqrt{\frac{17-\sqrt{17}}{2}} \\ &+\frac{1}{4}\sqrt{(3+\sqrt{17})\left(\sqrt{17}-\sqrt{\frac{17-\sqrt{17}}{2}}\right)}. \end{aligned}\]
Die letzte Quadratwurzel, die zur endgültigen Lösung der Kreisteilungsgleichung noch zu ziehen ist, bezweckt die Berechnung von \(\sin\frac{2\pi}{7}\Sic{148}\) aus \(\cos\frac{2\pi}{7}\Sic{149}\). Alle Quadratwurzeln der vorstehenden Rechnung sind positiv zu nehmen.

\Head{\SecKey{3.5-s10}\HeadMark{3.5-h1242}{§ 10. Kubische und biquadratische Resolventen der Kreisteilungsgleichung}§ 10. Kubische und biquadratische Resolventen der Kreisteilungsgleichung.}
Die Kreisteilungsgleichung des Grades \(p\) hat stets und nur dann eine kubische Resolvente, wenn die Primzahl \(p\equiv 1 \pmod{3}\) ist, also in den Fällen:
\[p=7, 13, 19, 31, 37, 43, 61, 67, 73, 79, \cdots.\]
Es handelt sich dabei um die kubische Gleichung, deren Wurzeln die \(\frac{1}{3}(p-1)\)-gliedrigen Perioden:
\[\EqKey{or-eq-1243-1}\left\{\begin{aligned} \eta_0&=\varepsilon+\varepsilon^{g^{3}}+\varepsilon^{g^{6}}+\varepsilon^{g^{9}}+\cdots+\varepsilon^{g^{p-4}}, \\ \eta_1&=\varepsilon^{g}+\varepsilon^{g^{4}}+\varepsilon^{g^{7}}+\varepsilon^{g^{10}}+\cdots+\varepsilon^{g^{p-3}}, \\ \eta_2&=\varepsilon^{g^{2}}+\varepsilon^{g^{5}}+\varepsilon^{g^{8}}+\varepsilon^{g^{11}}+\cdots+\varepsilon^{g^{p-2}} \end{aligned}\right.\tag{1}\]
sind.

Um die Gestalt der kubischen Resolvente aufzustellen, notieren wir zunächst die Gleichung:
\[\EqKey{or-eq-1244-2}\eta_0+\eta_1+\eta_2=-1.\tag{2}\]
Indem wir sodann unter \(\varrho\) die dritte Wurzel der Einheit:
\[\varrho=e^{\frac{2i\pi}{3}}=\frac{-1+i\sqrt{3}}{2}\tag{3}\] \NFolio{FR1}{439}verstehen, stellen wir die Solventen:
\[\EqKey{or-eq-1244-4}(\varrho, \eta)=\eta_0+\varrho\eta_1+\varrho^{2}\eta_2,\quad (\varrho^{2}, \eta)=\eta_0+\varrho^{2}\eta_1+\varrho\eta_2\tag{4}\]
her und bilden den einzigen im vorliegenden Falle eintretenden Ausdruck \(\psi_1(\varrho)=\psi(\varrho)\), der nach \Go{or-eq-1227-19}{(19)}, \Go{or-f-FR1-432}{S. 432}, da \(-2\equiv 1 \pmod{3}\) ist, so geschrieben werden kann:
\[\EqKey{or-eq-1244-5}\psi(\varrho)=\sum_{l=1}^{p-2}\varrho^{\operatorname{ind}l+\operatorname{ind}(l+1)}.\tag{5}\]
Indem man in dem entwickelten Ausdrucke von \(\psi(\varrho)\) für \(\varrho^{2}\) überall \(-1-\varrho\) einträgt, nimmt \(\psi(\varrho)\) die Gestalt:
\[\EqKey{or-eq-1244-6}\psi(\varrho)=a+b\varrho\tag{6}\]
mit zwei ganzen Zahlen \(a\), \(b\) an. Zufolge \Go{or-eq-1232-27}{(27)}, \Go{or-f-FR1-433}{S. 433}, gilt dann:
\[\EqKey{or-eq-1244-7}\psi(\varrho)\psi(\varrho^{2})=(a+b\varrho)(a+b\varrho^{2})=a^{2}-ab+b^{2}=p.\tag{7}\]
Weiter folgt aus \Go{or-eq-1228-21}{(21)}, \Go{or-f-FR1-433}{S. 433}:
\[\EqKey{or-eq-1244-8}(\varrho, \eta)(\varrho^{2}, \eta)=p,\tag{8}\]
sowie aus \Go{or-eq-1236-3}{(3)}, \Go{or-f-FR1-436}{S. 436}:
\[\EqKey{or-eq-1244-9}(\varrho, \eta)^{3}=p\psi(\varrho),\quad (\varrho^{2}, \eta)^{3}=p\psi(\varrho^{2}).\tag{9}\]

Zur Bestimmung der Koeffizienten der kubischen Resolvente sind die symmetrischen Funktionen der Perioden \Go{or-eq-1243-1}{(1)} weiter zu bestimmen. Aus \Go{or-eq-1244-8}{(8)}, \Go{or-eq-1244-4}{(4)} und \Go{or-eq-1244-2}{(2)} folgt:
\[\begin{aligned} \eta_0^{2}+\eta_1^{2}+\eta_2^{2}-\eta_1\eta_2-\eta_2\eta_0-\eta_0\eta_1&=p, \\ \eta_0^{2}+\eta_1^{2}+\eta_2^{2}+2\eta_1\eta_2+2\eta_2\eta_0+2\eta_0\eta_1&=1. \end{aligned}\]
Hieraus ergibt sich:
\[\EqKey{or-eq-1245-10}\eta_0^{2}+\eta_1^{2}+\eta_2^{2}=\frac{1}{3}(2p+1),\quad \eta_0\Sic{150}\eta_2+\eta_2\eta_0+\eta_0\eta_1=-\frac{1}{3}(p-1).\tag{10}\]

Etwas umständlicher ist die Feststellung des Wertes von \(\eta_0\eta_1\eta_2\), der ganzzahlig ist und durch \(c\) bezeichnet werden möge. Zunächst schreibe man unter Benutzung der Abkürzungen:
\[\begin{gathered} \eta_0^{3}+\eta_1^{3}+\eta_2^{3}=u,\quad \eta_0^{2}\eta_1+\eta_1^{2}\eta_2+\eta_2^{2}\eta_0=v, \\ \eta_0\eta_1^{2}+\eta_1\eta_2^{2}+\eta_2\eta_0^{2}=v' \end{gathered}\]
die beiden Gleichungen \Go{or-eq-1244-9}{(9)} in die Gestalten um:
\[\EqKey{or-eq-1246-11}\left\{\begin{aligned} u+3\varrho v+3\varrho^{2}v'+6c&=p(a+b\varrho), \\ u+3\varrho^{2}v+3\varrho v'+6c&=p(a+b\varrho^{2}), \end{aligned}\right.\tag{11}\]
woraus man durch Addition unter Benutzung der Abkürzung \(2a-b=A\):
\[2u-3v-3v'+12c=p(2a-b)=pA\]
findet. Durch Erheben der Gleichung \Go{or-eq-1244-2}{(2)} zur dritten Potenz folgt:
\[u+3v+3v'+6c=-1,\]
so daß durch Addition dieser Gleichung zur voraufgehenden:
\[\EqKey{or-eq-1246-12}3u+18c=Ap-1\tag{12}\] \NFolio{FR1}{440}gefunden wird. Aus der dritten Newtonschen Formel \Go{or-eq-315-9}{(9)}, \Go{or-f-FR1-102}{S. 102}, ergibt sich aber weiter mit Rücksicht auf \Go{or-eq-1244-2}{(2)} und \Go{or-eq-1245-10}{(10)}:
\[3c=u+p,\]
so daß man mit Benutzung von \Go{or-eq-1246-12}{(12)}:
\[\EqKey{or-eq-1246-13}27c=(A+3)p-1=(2a-b+3)p-1\tag{13}\]
findet. Nachdem man auf Grund von \Go{or-eq-1244-5}{(5)} und \Go{or-eq-1244-6}{(6)} die Zahlen \(a\) und \(b\) festgestellt hat, wird \(c\) und damit das Absolutglied \(-c\) der kubischen Resolvente aus \Go{or-eq-1246-13}{(13)} berechnet.

Praktisch ist zur Bestimmung von \(c\) der folgende Weg vorzuziehen: Aus \Go{or-eq-1244-7}{(7)} folgt:
\[\EqKey{or-eq-1247-14}4p=A^{2}+3b^{2},\tag{14}\]
also wegen \Go{or-eq-1246-13}{(13)}:
\[4\cdot 27c=(A+3)(A^{2}+3b^{2})-4=(A^{3}+3A^{2}-4)+3b^{2}(A+3).\]
Da \(p\equiv 1 \pmod{3}\) ist, so folgt aus \Go{or-eq-1246-13}{(13)} auch \(A\equiv 1 \pmod{3}\). Schreibt man demnach \(A=3h+1\), so erweist sich \((A^{3}+3A^{2}-4)\) als Multiplum von 27. Also ist auch \(3b^{2}(A+3)\equiv 0 \pmod{27}\) und damit \(b\equiv 0 \pmod{3}\). Schreibt man dementsprechend \(b=3B\) mit ganzzahligem \(B\), so folgt aus \Go{or-eq-1247-14}{(14)}:
\[4p=A^{2}+27B^{2}.\tag{15}\]
Für die am Anfang des Paragraphen genannten Grade \(p\) bestimmt man demnach die Zahlen \(A\) unter Rücksicht auf \(A\equiv 1 \pmod{3}\) leicht zu:
\[A=1, -5, 7, 4, -11, -8, 1, -5, 7, -17, \cdots.\]
Für die fraglichen Grade \(p\) gelangt man somit zu folgenden fertigen Gleichungen:
\[\begin{aligned} p&=7, & w^{3}+w^{2}-2w-1&=0, & p&=13, & w^{3}+w^{2}-4w+1&=0, \\ p&=19, & w^{3}+w^{2}-6w-7&=0, & p&=31, & w^{3}+w^{2}-10w-8&=0, \\ p&=37, & w^{3}+w^{2}-12w+11&=0, & p&=43, & w^{3}+w^{2}-14w+8&=0, \\ p&=61, & w^{3}+w^{2}-20w-9&=0, & p&=67, & w^{3}+w^{2}-22w+5&=0, \\ p&=73, & w^{3}+w^{2}-24w-27&=0, & p&=79, & w^{3}+w^{2}-26w+41&=0. \end{aligned}\]

Für die Quadratwurzel aus der Diskriminante \(D\) der kubischen Resolvente findet man:
\[\sqrt{D}=(\eta_0-\eta_1)(\eta_0-\eta_2)(\eta_1-\eta_2)=v-v'.\]
Durch Subtraktion der Gleichungen \Go{or-eq-1246-11}{(11)} voneinander gewinnt man das Ergebnis \(3(v-v')=pb\), so daß:
\[3\sqrt{D}=pb,\quad \sqrt{D}=pB\tag{16}\]
gilt. Wir finden demnach \(D>0\), \emph{so daß nach} \Go{or-f-FR1-187}{S. 187} ff. \emph{die kubische Resolvente drei reelle Wurzeln \(\eta_0\), \(\eta_1\), \(\eta_2\) hat.} Führt man übrigens \(y=3w+1\) als neue Unbekannte ein, so nimmt die kubische Resolvente die Gestalt an:
\[\EqKey{or-eq-1248-17}y^{3}-3py-Ap=0.\tag{17}\] \NFolio{FR1}{441}Für die vier Werte von \(y\):
\[\EqKey{or-eq-1248-18}-2\sqrt{p},\quad -\sqrt{p},\quad +\sqrt{p},\quad +2\sqrt{p}\tag{18}\]
nimmt die linke Seite der Gleichung \Go{or-eq-1248-17}{(17)} bzw. die Werte an:
\[-p(2\sqrt{p}+A),\quad +p(2\sqrt{p}-A),\quad -p(2\sqrt{p}+A),\quad p(2\sqrt{p}-A),\]
die, da \(|A|<2\sqrt{p}\) ist, abwechselnd positiv und negativ sind: \emph{Die drei Wurzeln der kubischen Gleichung} \Go{or-eq-1248-17}{(17)}, \emph{d. h. die drei reellen Werte \((3\eta_0+1)\), \((3\eta_1+1)\), \((3\eta_2+1)\) liegen demnach in den drei durch die vier Werte} \Go{or-eq-1248-18}{(18)} \emph{eingegrenzten Intervallen.}

Ist \(p\equiv 1 \pmod{4}\), so gibt es eine biquadratische Resolvente der Kreisteilungsgleichung. Hier kommen also die Primzahlgrade:
\[p=5, 13, 17, 29, 37, 41, 53, 61, 73, \cdots\]
in Betracht. Die \(\frac{1}{4}(p-1)\)-gliedrigen Perioden \(\eta_0\), \(\eta_1\), \(\eta_2\), \(\eta_3\) sind nach \Go{or-eq-1195-5}{(5)} und \Go{or-eq-1197-9}{(9)}, \Go{or-f-FR1-419}{S. 419}, anzusetzen, wobei \(\varepsilon\) die primitive \(p^{\text{te}}\) Einheitswurzel \(e^{\frac{2i\pi}{p}}\) sein möge. Die Summen \((\eta_0+\eta_2)\) und \((\eta_1+\eta_3)\) sind dann die \(\frac{1}{2}(p-1)\)-gliedrigen Perioden, so daß nach \Go{or-eq-1209-3}{(3)}, \Go{or-f-FR1-425}{S. 425}, die Gleichungen gelten:
\[\EqKey{or-eq-1249-19}\eta_0+\eta_2=\frac{-1+\sqrt{p}}{2},\quad \eta_1+\eta_3=\frac{-1-\sqrt{p}}{2},\quad \eta_0-\eta_1+\eta_2-\eta_3=\sqrt{p}.\tag{19}\]
Man hat hier in die Gleichungen von \Go{or-f-FR1-432}{S. 432} ff. für \(\beta\) die imaginäre Einheit \(i\) zu setzen und findet aus \Go{or-eq-1227-19}{(19)}, \Go{or-f-FR1-432}{S. 432}:
\[\EqKey{or-eq-1249-20}\psi_2(i)=\sum_{l=1}^{p-2}i^{\operatorname{ind}(l^{2}+l)}=a+ib,\tag{20}\]
wo \(a\) und \(b\) ganze Zahlen sind. Aus \Go{or-eq-1231-26}{(26)}, \Go{or-f-FR1-433}{S. 433}, ergibt sich dann weiter:
\[\psi_1(i)=(-1)^{\frac{p-1}{4}}\psi_2(i)=(-1)^{\frac{p-1}{4}}(a+ib).\tag{21}\]

Es möge nun zunächst die Gleichung zweiten Grades für \(\eta_0\) und \(\eta_2\) gebildet werden. Aus:
\[(i, \eta)=\eta_0+i\eta_1-\eta_2-i\eta_3,\quad (-i, \eta)=\eta_0-i\eta_1-\eta_2+i\eta_3\]
folgt:
\[4\eta_0^{2}+4\eta_2^{2}-8\eta_0\eta_2=(i, \eta)^{2}+(-i, \eta)^{2}+2(i, \eta)(-i, \eta).\]
Aus \Go{or-eq-1236-2}{(2)}, \Go{or-f-FR1-436}{S. 436}, aber findet man:
\[\begin{gathered} (i, \eta)^{2}=\psi_1(i)(-1, \eta)=(-1)^{\frac{p-1}{4}}(a+ib)\sqrt{p}, \\ (-i, \eta)^{2}=(-1)^{\frac{p-1}{4}}(a-ib)\sqrt{p}, \end{gathered}\]
während sich \((i, \eta)\cdot(-i, \eta)\) aus \Go{or-eq-1237-5}{(5)}, \Go{or-f-FR1-436}{S. 436}, zu \((-1)^{\frac{p-1}{4}}p\) bestimmt. Es folgt:
\[4\eta_0^{2}+4\eta_2^{2}-8\eta_0\eta_2=2(-1)^{\frac{p-1}{4}}(p+a\sqrt{p}),\]
und da andererseits zufolge \Go{or-eq-1249-19}{(19)}:
\[4\eta_0^{2}+4\eta_2^{2}+8\eta_0\eta_2=p+1-2\sqrt{p}\] \NFolio{FR1}{442}ist, so findet man für das Produkt \(\eta_0\eta_2\) den Wert:
\[\eta_0\eta_2=\frac{1}{16}\left(p+1-2\sqrt{p}-2(-1)^{\frac{p-1}{4}}(p+a\sqrt{p})\right).\tag{22}\]
\emph{Die quadratische Gleichung für \(\eta_0\) und \(\eta_2\) hat hiernach die Gestalt:}
\[w^{2}+\frac{1-\sqrt{p}}{2}w+\frac{1}{16}\left(p+1-2\sqrt{p}-2(-1)^{\frac{p-1}{4}}(p+a\sqrt{p})\right)=0\]
\emph{oder bei etwas anderer Gliederanordnung:}
\[\begin{gathered} w^{2}+\frac{1}{2}w+\frac{1}{16}\left(p+1-2(-1)^{\frac{p-1}{4}}p\right) \\ -\sqrt{p}\left(\frac{1}{2}w+\frac{1}{8}\left(1+(-1)^{\frac{p-1}{4}}a\right)\right)=0. \end{gathered}\tag{23}\]

Durch Zeichenwechsel von \(\sqrt{p}\) gewinnt man hieraus die quadratische Gleichung für \(\eta_1\), \(\eta_3\). \emph{Das Produkt beider Gleichungen liefert sodann die biquadratische Resolvente in der Gestalt:}
\[\EqKey{or-eq-1251-24}\begin{gathered} \left(w^{2}+\frac{1}{2}w+\frac{1}{16}\left(p+1-2(-1)^{\frac{p-1}{4}}p\right)\right)^{2} \\ -p\left(\frac{1}{2}w+\frac{1}{8}\left(1+(-1)^{\frac{p-1}{4}}a\right)\right)^{2}=0. \end{gathered}\tag{24}\]
Unterscheiden wir die beiden Fälle \(p\equiv 1\) und \(p\equiv 5 \pmod{8}\), so gilt im ersten Falle:
\[\begin{aligned} w^{4}+w^{3}-\frac{3}{8}(p-1)w^{2}&-\frac{1}{16}(2ap+3p-1)w \\ &+\frac{1}{256}\left((p-1)^{2}-4p(a+1)^{2}\right)=0, \end{aligned}\tag{25}\]
für \(p\equiv 5 \pmod{8}\) aber:
\[\begin{aligned} w^{4}+w^{3}+\frac{1}{8}(p+3)w^{2}&+\frac{1}{16}(2ap+p+1)w \\ &+\frac{1}{256}\left((3p+1)^{2}-4p(a-1)^{2}\right)=0. \end{aligned}\tag{26}\]
Besonders einfach gestaltet sich die Gleichung \Go{or-eq-1251-24}{(24)}, wenn man \(y=4w+1\) als Unbekannte einführt: man findet:
\[\EqKey{or-eq-1251-27}\left\{\begin{aligned} (y^{2}-p)^{2}-4p(y+a)^{2}&=0\quad\text{für}\quad p\equiv 1 \pmod{8}, \\ (y^{2}+3p)^{2}-4p(y-a)^{2}&=0\quad\text{für}\quad p\equiv 5 \pmod{8}, \end{aligned}\right.\tag{27}\]

Aus \Go{or-eq-1232-27}{(27)}, \Go{or-f-FR1-433}{S. 433}, und der obigen Gleichung \Go{or-eq-1249-20}{(20)} folgt:
\[\psi_2(i)\psi_2(-i)=a^{2}+b^{2}=p.\]
Da der Koeffizient von \(w\) in der Resolvente eine ganze Zahl ist, gilt:
\[(a+1)p+(-1)^{\frac{p-1}{4}}\frac{p-1}{2}\equiv 0 \pmod{8},\]
so daß man:
\[\EqKey{or-eq-1252-28}a\equiv -1\quad\text{oder}\quad \equiv +1 \pmod{4}\tag{28}\] \NFolio{FR1}{443}findet, je nachdem \(p\equiv 1\) oder \(\equiv 5 \pmod{8}\) gilt. Hiernach ist \(b\) eine gerade Zahl, so daß, wenn man \(b=2c\) schreibt, für \(p\) die Darstellung:
\[\EqKey{or-eq-1252-29}p=a^{2}+4c^{2}\tag{29}\]
folgt. Für die oben notierten niederen Werte \(p\) wird man aus \Go{or-eq-1252-29}{(29)} und \Go{or-eq-1252-28}{(28)} die Zahlen \(a\) sofort eindeutig bestimmen und gewinnt als fertige Resolventen für \(p=13, 17, \cdots\) die folgenden Gleichungen:
\[\begin{aligned} p&=13,\quad w^{4}+w^{3}+2w^{2}-4w+3=0, \\ p&=17,\quad w^{4}+w^{3}-6w^{2}-w+1=0, \\ p&=29,\quad w^{4}+w^{3}+4w^{2}-9\Sic{151}w+23=0, \\ p&=37,\quad w^{4}+w^{3}+5w^{2}+7w+49=0, \\ p&=41,\quad w^{4}+w^{3}-15w^{2}+18w-4=0, \\ p&=53,\quad w^{4}+w^{3}+7w^{2}-43w+47=0, \\ p&=61,\quad w^{4}+w^{3}+8w^{2}+42w+117=0, \\ p&=73,\quad w^{4}+w^{3}-27w^{2}-41w+2=0. \end{aligned}\]

Der zyklische Charakter der biquadratischen Resolventen ist aus \Go{or-eq-1251-27}{(27)} unmittelbar einleuchtend. Diese Gleichungen sind durch je zwei Quadratwurzeln lösbar. Die erste Gleichung \Go{or-eq-1251-27}{(27)} hat die vier reellen Lösungen:
\[y=\sqrt{p}\pm\sqrt{2(p+a\sqrt{p})},\quad y=-\sqrt{p}\pm\sqrt{2(p-a\sqrt{p})},\]
die zweite aber die vier paarweise konjugiert komplexen Lösungen:
\[y=\sqrt{p}\pm i\sqrt{2(p+a\sqrt{p})},\quad y=-\sqrt{p}\pm i\sqrt{2(p-a\sqrt{p})}.\]
Man beachte, daß aus \Go{or-eq-1252-29}{(29)} die Ungleichung folgt:
\[|a|<\sqrt{p}.\]

\Head{\SecKey{3.5-s11}\HeadMark{3.5-h1254}{§ 11. Metazyklische Gleichungen von Primzahlgrad}§ 11. Metazyklische Gleichungen von Primzahlgrad.}
Die Theorie der metazyklischen Gleichungen hat für den Fall eines Primzahlgrades \(p\) eine wesentliche Fortentwicklung gefunden. Eine gegebene Gleichung \(f(z)=0\) dieses Grades \(p\) sei in einem zunächst vorgelegten Körper irreduzibel und metazyklisch. Der Lösungsprozeß sei durch Adjunktion geeigneter Irrationalitäten und entsprechende Erniedrigung der Galoisschen Gruppe bereits so weit getrieben, daß die Gleichung \(f(z)=0\) zwar in dem damit erreichten Körper \(\mathfrak{K}\) noch irreduzibel ist, daß aber die nächste Adjunktion die Zerfällung der Gleichung zur Folge hat. Die ursprüngliche Gruppe der Gleichung sei auf eine \(\mathfrak{G}_{m}\) reduziert, die also bei Zugrundelegung des Körpers \(\mathfrak{K}\) die Galoissche Gruppe unserer Gleichung ist. Der Übergang zu dem in der Kompositionsreihe auf \(\mathfrak{G}_{m}\) folgenden größten Normalteiler \(\mathfrak{G}_{\mu}\) von \(\mathfrak{G}_{m}\) sollte die Zerfällung der Gleichung bewirken, so daß \(\mathfrak{G}_{\mu}\) ein intransitiver Normalteiler von \(\mathfrak{G}_{m}\) ist.

Auf die hier vorliegenden Verhältnisse finden nun die Darlegungen von \Go{or-f-FR1-338}{S. 338} ff. unmittelbar Anwendung. Die Systeme der Intransitivität von \(\mathfrak{G}_{\mu}\) haben für \(\mathfrak{G}_{m}\) den Charakter von Systemen der Imprimitivität. In \NFolio{FR1}{444}jedem Systeme ist also die gleiche Anzahl \(\sigma\) von Wurzeln der Gleichung \(f(z)=0\) enthalten. Da hierbei aber \(\sigma\) ein von \(p\) verschiedener Teiler des Grades \(p\) ist, so ist notwendig \(\sigma=1\). Die Gruppe \(\mathfrak{G}_{\mu}\) ist also die \(\mathfrak{G}_{1}\), und aus den Formeln von \Go{or-f-FR1-338}{S. 338} folgt \(m=p\). Es gilt also der Satz: \emph{Die metazyklische Gleichung \(f(z)=0\) des Primzahlgrades \(p\) wird erst bei der letzten Adjunktion reduzibel und zerfällt dann sofort in \(p\) lineare Faktoren; vor der letzten Adjunktion ist sie eine zyklische Gleichung mit einer Galoisschen Gruppe \(\mathfrak{G}_{p}\) der Ordnung \(p\).}

Die Gruppe \(\mathfrak{G}_{p}\) als eine solche der Primzahlordnung \(p\) ist zyklisch und aus irgend einer ihrer \((p-1)\) von der identischen Permutation verschiedenen Permutationen \(S\) erzeugbar. Wir denken die Wurzeln \(\theta_0\), \(\theta_1\), \(\cdots\), \(\theta_{p-1}\) der Gleichung so geordnet, daß \(S\) aus dem Zyklus besteht:
\[S=(\theta_0, \theta_1, \theta_2, \cdots, \theta_{p-1}).\tag{1}\]

Es soll nun eine Schreibweise der Permutationen der \(\mathfrak{G}_{p}\) eingeführt werden, die für die Fortsetzung unserer Überlegung grundlegend wird. Als Indizes der Wurzeln \(\theta\) sollen auch andere ganze Zahlen zugelassen werden, wobei je zwei Indizes, die \(\mkern-8mu\mon{p}\) kongruent sind, die gleiche Wurzel liefern sollen. Es soll also \(\theta_l=\theta_{l\pm p}=\theta_{l\pm 2p}=\cdots\) gelten. Es ist dann möglich, die Potenz \(S^{\beta}\) der Permutation \(S\) durch die auf die Indizes \(l\) auszuübende „Substitution“:
\[\EqKey{or-eq-1258-2}l'\equiv l+\beta \pmod{p}\tag{2}\]
zu charakterisieren, die wir gleich selbst wieder durch \(S\) bezeichnen wollen. Die \(p\) Substitutionen \(S^{0}=1\), \(S\), \(S^{2}\), \(\cdots\), \(S^{p-1}\) bilden dann, indem wir \(\mkern-8mu\mon{p}\) kongruente Indizes \(l\) als nicht wesentlich verschieden ansehen, gegenüber Zusammensetzung eine Gruppe \(\mathfrak{G}_{p}\), die eine Darstellungsform unserer Gruppe der Gleichung \(f(z)=0\) ist.

Es ist nun möglich, die \(\mathfrak{G}_{p}\) der Substitutionen \Go{or-eq-1258-2}{(2)} dadurch zu erweitern, daß wir die linearen Substitutionen:
\[\EqKey{or-eq-1259-3}l'\equiv\alpha l+\beta \pmod{p}\tag{3}\]
mit irgendwelchen durch \(p\) nicht teilbaren ganzen Zahlen \(\alpha\) hinzufügen. Dabei soll natürlich auch \(\alpha\mon{p}\) beliebig reduzierbar sein, so daß als wesentlich neu nur die Substitutionen mit \(\alpha=2,\penalty300  3,\penalty300  \cdots,\penalty300  p-1\) hinzukommen. \emph{Wir haben also im ganzen \(p(p-1)\) inkongruente Substitutionen, die gegenüber der Zusammensetzung eine als „metazyklische Kongruenzgruppe der \(p^{\text{ten}}\) Stufe“ zu bezeichnende \(\mathfrak{G}_{p(p-1)}\) bilden.} Das Gesetz der Zusammensetzung dieser Substitutionen ist sehr einfach. Übt man zuerst die etwa mit \(T\) zu bezeichnende Substitution \Go{or-eq-1259-3}{(3)} und dann die \(T'\) zu nennende Substitution der Koeffizienten \(\alpha'\), \(\beta'\) aus, so gelangt man zur Substitution \(T'\cdot T\):
\[\EqKey{or-eq-1259-4}l'\equiv\alpha\alpha' l+(\alpha'\beta+\beta') \pmod{p},\tag{4}\]
die gleichfalls einen durch \(p\) nicht teilbaren ersten Koeffizienten hat. Jede Substitution \(T\) besitzt eine bestimmte inverse Substitution \(T^{-1}\):
\[l'\equiv\alpha^{-1}l-\alpha^{-1}\beta \pmod{p},\tag{5}\] \NFolio{FR1}{445}wo \(\alpha^{-1}\) diejenige unter den Zahlen \(1,\penalty300  2,\penalty300  \cdots,\penalty300  p-1\) ist, die mit \(\alpha\) multipliziert \(\mkern-8mu\mon{p}\) ein mit 1 kongruentes Produkt liefert. Der Nachweis der Gruppeneigenschaften II und III, \Go{or-f-FR1-268}{S. 268}, ist leicht geführt.

Trägt man in \Go{or-eq-1259-3}{(3)} für \(l\) der Reihe nach die Zahlen \(0,\penalty300  1,\penalty300  2,\penalty300  \cdots,\penalty300  p-1\) ein, so sind keine zwei der entstehenden Zahlen \(l'\mon{p}\) kongruent, so daß die \(l'\) wieder die Zahlen \(0,\penalty300  1,\penalty300  2,\penalty300  \cdots,\penalty300  p-1\) in irgend einer Reihenfolge sind. Der einzelnen Substitution \(T\) entspricht also eine wieder durch \(T\) zu bezeichnende Permutation der \(p\) Wurzeln \(\theta_l\), bei der die einzelne Wurzel \(\theta_l\) durch \(\theta_{\alpha l+\beta}\) ersetzt erscheint. Das Gesetz der Zusammensetzung dieser Permutationen ist wieder durch \Go{or-eq-1259-4}{(4)} gegeben, \emph{so daß wir zu einer Darstellung der metazyklischen Kongruenzgruppe \(p^{\text{ter}}\) Stufe als Permutationsgruppe der \(p\) Wurzeln von \(f(z)=0\) gelangen.}

Es ist sehr leicht, die in der \(\mathfrak{G}_{p(p-1)}\) enthaltenen Teiler, die sämtlich als \emph{„Kongruenzgruppen \(p^{\text{ter}}\) Stufe“} bezeichnet werden sollen, aufzuzählen. Eine beliebige Substitution \(T\) von \(\mathfrak{G}_{p(p-1)}\) schreiben wir mit Hilfe einer primitiven Einheitswurzel\Sic{152} \(g\) der Primzahl \(p\) in der Gestalt:
\[\EqKey{or-eq-1261-6}l'\equiv g^{\nu}l+\beta \pmod{p},\tag{6}\]
wo \(\nu\) ein volles Restsystem \(\mkern-8mu\mon{(p-1)}\) und \(\beta\) ein solches \(\mkern-8mu\mon{p}\) durchläuft. Für \(\nu=0\) stellen sich die Substitutionen des zyklischen Teilers \(\mathfrak{G}_{p}\) ein, der aus der oben mit \(S\) bezeichneten Substitution erzeugbar ist. Die Substitution \(T\) mit \(\nu=1\), \(\beta=0\) hat die Periode \((p-1)\) und erzeugt die aus den \((p-1)\) Substitutionen:
\[\EqKey{or-eq-1261-7}l'\equiv gl,\quad l'\equiv g^{2}l,\quad l'\equiv g^{3}l,\quad \cdots,\quad l'\equiv g^{p-1}l\equiv l \pmod{p}\tag{7}\]
bestehenden Substitutionen\Sic{153}. Mit dieser Substitution \(T\) konjugiert ist die Substitution \(S^{\varkappa}\cdot T\cdot S^{-\varkappa}\):
\[l'\equiv gl+\varkappa(1-g) \pmod{p}.\]
Da \((1-g)\) nicht durch \(p\) teilbar ist, so kann \(\varkappa(1-g)\) durch zweckmäßige Auswahl von \(\varkappa\) mit jeder beliebigen Zahl \(\beta\mon{p}\) kongruent gemacht werden. Also sind alle \(p\) Substitutionen:
\[\EqKey{or-eq-1261-8}l'\equiv gl,\quad l'\equiv gl+1,\quad l'\equiv gl+2,\quad \cdots,\quad l'\equiv gl+(p-1) \pmod{p}\tag{8}\]
konjugiert und erzeugen ebenso viele konjugierte zyklische Teiler \(\mathfrak{G}_{p-1}\) der Ordnung \((p-1)\). Keine zwei diese\Sic{154} \(\mathfrak{G}_{p-1}\) haben außer der identischen Substitution eine Substitution gemein. Die \(\nu^{\text{te}}\) Potenz von \(l'\equiv gl+\beta\) ist nämlich:
\[l'\equiv g^{\nu}l+(g^{\nu-1}+g^{\nu-2}+\cdots+g+1)\beta \pmod{p}\]
und kann auch:
\[l'\equiv g^{\nu}l+(g-1)^{-1}(g^{\nu}-1)\beta \pmod{p}\]
geschrieben werden. Ist \(\nu<p-1\), so ist die Zahl \((g-1)^{-1}(g^{\nu}-1)\) nicht durch \(p\) teilbar, so daß mit \(\beta\) in der Tat auch \((g-1)^{-1}(g^{\nu}-1)\beta\) ein Restsystem \(\mkern-8mu\mon{p}\) durchläuft. Für \(\nu<p-1\) sind also die \(\nu^{\text{ten}}\) Potenzen der Substitutionen \Go{or-eq-1261-8}{(8)} durchweg verschieden. Es sei \(T\) wieder die erste Substitution \Go{or-eq-1261-7}{(7)} und \(T^{e}\) eine Potenz von \(T\). Die Zahl \(e\) habe mit \((p-1)\) \NFolio{FR1}{446}den größten gemeinsamen Teiler \(t\), und es sei \(p-1=\mu\cdot t\). Durch Wiederholung von \(T^{e}\) erhält man dann im ganzen die \(\mu\) Substitutionen:
\[\EqKey{or-eq-1261-9}l'\equiv g^{t}l,\quad l'\equiv g^{2t}l,\quad l'\equiv g^{3t}l,\quad \cdots,\quad l'\equiv g^{\mu t}l\equiv l \pmod{p},\tag{9}\]
die einen zyklischen Teiler \(\mathfrak{G}_{\mu}\) der \(\mathfrak{G}_{p-1}\) bilden. Hiermit sind alle zyklischen Teiler der \(\mathfrak{G}_{p(p-1)}\) aufgezählt: \emph{Die \(\mathfrak{G}_{p(p-1)}\) enthält den zyklischen Normalteiler \(\mathfrak{G}_{p}\) sowie \(p\) konjugierte zyklische Teiler \(\mathfrak{G}_{p-1}\). Außerdem treten nur noch als in den letzteren enthalten \(p\) konjugierte zyklische Teiler \(\mathfrak{G}_{\mu}\) für jeden Teiler \(\mu\) von \((p-1)\) auf.}

Irgend ein nicht-zyklischer Teiler der \(\mathfrak{G}_{p(p-1)}\) muß notwendig mindestens eine Substitution \Go{or-eq-1261-6}{(6)} mit einem dem Intervalle \(0<\nu<p-1\) angehörenden Exponenten \(\nu\) enthalten. Da sich alle im Teiler auftretenden Koeffizienten \(g^{\nu}\) gegenüber Multiplikation reproduzieren, so handelt es sich wie in \Go{or-eq-1261-9}{(9)} um ein Koeffizientensystem \(g^{t}\), \(g^{2t}\), \(\cdots\), \(g^{\mu t}\equiv 1\), wo \(t\) ein Teiler von \((p-1)\) und \(\mu t=p-1\) ist. Liefert der Teiler für den einzelnen Koeffizienten \(g^{\varkappa t}\) nur eine Substitution \(l'\equiv g^{\varkappa t}l+\beta_{\varkappa}\), so ist er aus \(l'\equiv g^{t}l+\beta_1\) erzeugbar, so daß wir eine der zyklischen \(\mathfrak{G}_{\mu}\) erhalten. Mindestens bei einem Koeffizienten \(g^{\varkappa t}\) treten demnach, da der Teiler nicht-zyklisch sein soll, wenigstens zwei Substitutionen:
\[\EqKey{or-eq-1262-10}l'\equiv g^{\varkappa t}l+\beta,\quad l'\equiv g^{\varkappa t}l+\beta' \pmod{p}\tag{10}\]
auf, die \(U\) und \(V\) genannt werden mögen. Ist \(\varkappa=0\), so findet sich die \(\mathfrak{G}_{p}\) im vorliegenden Teiler, da mindestens eine der Zahlen \(\beta\), \(\beta'\) in \Go{or-eq-1262-10}{(10)} von 0 verschieden ist. Gilt aber \(0<\varkappa<\mu\), so ist \(V\cdot U^{-1}\) durch:
\[l'\equiv l+(\beta'-\beta) \pmod{p}\]
gegeben, so daß der Teiler wieder die Gruppe \(\mathfrak{G}_{p}\) enthält. Dann aber besteht der Teiler gerade genau aus allen Substitutionen:
\[l'\equiv g^{\varkappa t}l,\quad l'\equiv g^{\varkappa t}l+1,\quad l'\equiv g^{\varkappa t}l+2,\quad \cdots,\quad l'\equiv g^{\varkappa t}l+(p-1),\tag{11}\]
wo \(\varkappa\) die Zahlen \(1,\penalty300  2,\penalty300  \cdots,\penalty300  \mu\) durchläuft. \emph{An nicht-zyklischen Teilern gibt es für jeden von 1 und \((p-1)\) verschiedenen Teiler \(\mu\) von \((p-1)\) in der \(\mathfrak{G}_{p(p-1)}\) einen und nur einen Teiler \(\mathfrak{G}_{\mu p}\) der Ordnung \(\mu p\), der als einzig einen Normalteiler darstellt.}

Eine Kompositionsreihe für die \(\mathfrak{G}_{p(p-1)}\) ergibt sich hieraus sofort. Man zerlege \((p-1)\) in seine Primfaktoren:
\[\EqKey{or-eq-1263-12}p-1=t_1\cdot t_2\cdot t_3\cdots.\tag{12}\]
\emph{Als Kompositionsreihe findet man für die \(\mathfrak{G}_{p(p-1)}\):}
\[\mathfrak{G}_{p(p-1)}, \mathfrak{G}_{p\cdot t_2t_3t_4\cdots}, \mathfrak{G}_{p\cdot t_3t_4\cdots}, \cdots, \mathfrak{G}_{p}, \mathfrak{G}_{1}.\tag{13}\]
Den verschiedenen Anordnungen der Primfaktoren in \Go{or-eq-1263-12}{(12)} entsprechen die verschiedenen möglichen Kompositionsreihen. Die vorletzte Gruppe der Reihe ist aber allemal die \(\mathfrak{G}_{p}\). Da die Indexreihe aus den Primzahlen \(t_1\), \(t_2\), \(t_3\), \(\cdots\), \(p\) besteht, so rechtfertigt sich die Benennung der \(\mathfrak{G}_{p(p-1)}\) als der „metazyklischen“ Kongruenzgruppe \(p^{\text{ter}}\) Stufe.

Kleidet man die Teiler der \(\mathfrak{G}_{p(p-1)}\) in ihre Gestalt als Permutationsgruppen der \(\theta_0\), \(\theta_1\), \(\cdots\), \(\theta_{p-1}\), so gilt folgender Satz: \emph{Der zyklische Teiler} \NFolio{FR1}{447}\emph{\(\mathfrak{G}_{p}\), sowie alle nicht-zyklischen Teiler der \(\mathfrak{G}_{p(p-1)}\), sind als Permutationsgruppen transitiv, die zyklischen Teiler \(\mathfrak{G}_{p-1}\) und damit auch die in ihnen enthaltenen Teiler sind intransitiv.} In der Tat ist die \(\mathfrak{G}_{p}\) einfach transitiv und die nicht-zyklischen Teiler als die \(\mathfrak{G}_{p}\) enthaltend sind demnach gleichfalls transitiv. Eine \(\mathfrak{G}_{p-1}\) kann aber schon deshalb nicht mehr transitiv sein, weil ihre Ordnung \(<p\) ist. Durch \(\nu\)-malige Anwendung der Substitution \(l'\equiv gl+\beta\) geht der Index \(l\) in:
\[l'\equiv g^{\nu}l+(g^{\nu-1}+g^{\nu-2}+\cdots+g+1)\beta\equiv g^{\nu}l+(g-1)^{-1}(g^{\nu}-1)\beta\]
über. Soll \(l'\equiv l \pmod{p}\) sein, so folgt:
\[(g^{\nu}-1)\left(l+(g-1)^{-1}\beta\right)\equiv 0 \pmod{p}.\]
Diese Kongruenz ist unabhängig von \(\nu\) für den durch:
\[\EqKey{or-eq-1264-14}l\equiv -(g-1)^{-1}\beta \pmod{p}\tag{14}\]
gegebenen Index erfüllt, für einen anderen Index aber nur erst, wenn \(\nu\) den Wert \((p-1)\) erreicht hat: \emph{Die einzelne zyklische \(\mathfrak{G}_{p-1}\) läßt als Permutationsgruppe eine der Wurzeln \(\theta\) an Ort und Stelle, während sie die \((p-1)\) anderen \(\theta\) zyklisch permutiert.}

Es besteht nun die folgende merkwürdige und für die Fortsetzung unserer Betrachtung grundlegende Tatsache: \emph{Ist irgend eine unserer transitiven Kongruenzgruppen \(\mathfrak{G}_{\mu p}\) Normalteiler einer Permutationsgruppe \(\mathfrak{G}\) der \(\theta_0\), \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_{p-1}\), so ist auch \(\mathfrak{G}\) eine Kongruenzgruppe und also in der \(\mathfrak{G}_{p(p-1)}\) enthalten.}

Es sei nämlich:
\[U=\begin{pmatrix} \theta_0, & \theta_1, & \theta_2, & \cdots, & \theta_{p-1} \\ \theta_{\beta_0}, & \theta_{\beta_1}, & \theta_{\beta_2}, & \cdots, & \theta_{\beta_{p-1}} \end{pmatrix}\tag{15}\]
eine beliebige Permutation aus \(\mathfrak{G}\) und also \(\beta_0\), \(\beta_1\), \(\cdots\), \(\beta_{p-1}\) eine gewisse Anordnung der Zahlen \(0,\penalty300  1,\penalty300  2,\penalty300  \cdots,\penalty300  p-1\). Wir können dann mittels der Lagrangeschen Interpolationsformel \Go{or-eq-108-5}{(5)}, \Go{or-f-FR1-31}{S. 31}, eine Darstellung von \(U\) durch eine Substitution:
\[\EqKey{or-eq-1266-16}l'\equiv\varphi(l) \pmod{p}\tag{16}\]
herstellen. Zu diesem Zwecke müßten wir eine Funktion \(\varphi(x)\) bilden, die für die ganzzahligen Argumente \(x=0,\penalty300  1,\penalty300  2,\penalty300  \cdots,\penalty300  p-1\) bzw. die ganzzahligen Werte \(\beta_0\), \(\beta_1\), \(\cdots\), \(\beta_{p-1}\) annimmt. Eine solche ganze Funktion höchstens \((p-1)^{\text{ten}}\) Grades wird nun gerade von der Interpolationsformel geliefert. Wir setzen:
\[\psi(x)=x(x-1)(x-2)\cdots(x-p+1)\]
und haben dann einfach:
\[\EqKey{or-eq-1266-17}\begin{gathered} \varphi(x)=\psi(x)\left(\frac{\beta_0}{x\psi'(0)}+\frac{\beta_1}{(x-1)\psi'(1)}+\frac{\beta_2}{(x-2)\psi'(2)}+\cdots\right. \\ \left.\cdots+\frac{\beta_{p-1}}{(x-p+1)\psi'(p-1)}\right). \end{gathered}\tag{17}\]

\NFolio{FR1}{448}Es besteht nun die Kongruenz:
\[(x-1)(x-2)(x-3)\cdots(x-p+1)\equiv x^{p-1}-1 \pmod{p}\]
identisch; denn sie hat die \((p-1)\) Lösungen \(1,\penalty300  2,\penalty300  3,\penalty300  \cdots,\penalty300  p-1\) (zufolge des Fermatschen Satzes, \Go{or-f-FR1-296}{S. 296}), während sie nach Zusammenfassung gleich hoher Potenzen von \(x\) den Grad \((p-1)\) nicht mehr erreicht\Fn{Vgl. „Dirichlet-Dedekind“, S. 59.}. Somit gilt für alle ganzzahligen \(x\):
\[\EqKey{or-eq-1267-18}\psi(x)\equiv x^{p}-x,\quad \psi'(x)\equiv px^{p-1}-1\equiv -1 \pmod{p}.\tag{18}\]
Multipliziert man daraufhin die Gleichung \Go{or-eq-1266-17}{(17)} mit der Kongruenz:
\[-1\equiv\psi'(0)\cdot\psi'(1)\cdot\psi'(2)\cdots\psi'(p-1) \pmod{p},\]
so ergibt sich mit Benutzung der zweiten Kongruenz \Go{or-eq-1267-18}{(18)} die für alle ganzzahligen \(x\) gültige Kongruenz:
\[-\varphi(x)\equiv\beta_0\frac{\psi(x)}{x}+\beta_1\frac{\psi(x)}{x-1}+\beta_2\frac{\psi(x)}{x-2}+\cdots+\beta_{p-1}\frac{\psi(x)}{x-p+1}, \pmod{p}.\]
Nun dürfen wir in der Kongruenz \Go{or-eq-1266-16}{(16)} die ganzzahligen Werte \(\varphi(l)\) um beliebige Vielfache von \(p\) ändern. Wir können demnach für unseren Zweck auch unmittelbar mit der ganzzahligen Funktion arbeiten:
\[\varphi(x)=-\beta_0\frac{\psi(x)}{x}-\beta_1\frac{\psi(x)}{x-1}-\beta_2\frac{\psi(x)}{x-2}-\cdots-\beta_{p-1}\frac{\psi(x)}{x-p+1}.\tag{19}\]

Nun ist \(\mathfrak{G}_{\mu p}\) ein Normalteiler von \(\mathfrak{G}\), so daß die in \(\mathfrak{G}_{\mu p}\) enthaltene Permutation \(S\) durch \(U\) in eine Permutation von \(\mathfrak{G}_{\mu p}\) transformiert wird. Da aber die Permutationen der Periode \(p\) von \(\mathfrak{G}_{\mu p}\) allein die Potenzen von \(S\) sind, so besteht die Gleichung:
\[U\cdot S\cdot U^{-1}=S^{\alpha},\quad U\cdot S=S^{\alpha}\cdot U\]
mit einem gewissen ganzzahligen Exponenten \(\alpha\). Aus der letzten Gestalt dieser Gleichung ergibt sich als für alle ganzzahligen \(x\) gültig:
\[\varphi(x+1)\equiv\varphi(x)+\alpha \pmod{p}\]
sowie durch wiederholte Anwendung dieser Regel:
\[\begin{gathered} \varphi(x+2)\equiv\varphi(x)+2\alpha,\quad \varphi(x+3)\equiv\varphi(x)+3\alpha,\quad \cdots, \\ \varphi(x+l)\equiv\varphi(x)+l\alpha \pmod{p}. \end{gathered}\]
In der letzten dieser Kongruenzen setze man endlich \(x=0\) und damit \(\varphi(0)=\beta_0\) ein. Unter Fortlassung des Index 0 ergibt sich:
\[\varphi(l)\equiv\alpha l+\beta \pmod{p},\]
womit wir in \(U\) tatsächlich eine unserer linearen Substitutionen erkannt haben. Der aufgestellte Satz ist damit bewiesen.

Eine metazyklische Gleichung \(f(z)=0\) ist nach \Go{or-f-FR1-411}{S. 411} durch eine Kette von Radizierungen lösbar. Sie ist, wie man sagt, \emph{„algebraisch lösbar“}, und umgekehrt ist jede algebraisch lösbare Gleichung metazyklisch. Eine \NFolio{FR1}{449}im zugrunde liegenden Körper \(\mathfrak{K}\) irreduzibele metazyklische Gleichung vom Primzahlgrade \(p\) enthält in der Kompositionsreihe ihrer Galoisschen Gruppe als vorletztes Glied die zyklische \(\mathfrak{G}_{p}\), wie am Anfang dieses Paragraphen festgestellt wurde. Indem wir in der Kompositionsreihe zurückgehen, gewinnen wir aus dem zuletzt bewiesenen Satze folgende Erkenntnis: \emph{Die Galoissche Gruppe einer irreduzibelen metazyklischen Gleichung \(f(z)=0\) des Primzahlgrades \(p\) ist eine unserer transitiven Kongruenzgruppen \(\mathfrak{G}_{\mu p}\), und umgekehrt ist natürlich jede Gleichung \(p^{\text{ten}}\) Grades, die eine der \(\mathfrak{G}_{\mu p}\) zur Galoisschen Gruppe hat, eine irreduzibele metazyklische Gleichung.} Die Kompositionsreihe der \(\mathfrak{G}_{\mu p}\) stellen wir, wie oben, im Anschluß an die Primfaktorenzerlegung von \(\mu\) auf.

Es sei insbesondere die \(\mathfrak{G}_{p(p-1)}\) die Galoissche Gruppe von \(f(z)=0\). Adjungiert man eine Wurzel \(\theta_k\) der Gleichung, so wird diese reduzibel und gestattet die Abspaltung einer linearen Gleichung im Körper \((\mathfrak{K}, \theta_k)\). Die Galoissche Gruppe reduziert sich auf einen intransitiven Teiler der \(\mathfrak{G}_{p(p-1)}\), der \(\theta_k\) zu einem System der Intransitivität hat, d. h. nach \Go{or-eq-1264-14}{(14)} auf die aus der Substitution \(l'\equiv gl-k(g-1)\) zu erzeugende zyklische Gruppe \(\mathfrak{G}_{p-1}\). Die noch übrig bleibende Gleichung \((p-1)^{\text{ten}}\) Grades ist also zyklisch, so daß nach Adjunktion einer ihrer Wurzeln \(\theta_i\) alle weiteren Wurzeln rational bekannt sind. Zu dem gleichen Ergebnis gelangt man in jedem anderen Falle, daß die Galoissche Gruppe der Gleichung \(f(z)=0\) irgend eine \(\mathfrak{G}_{\mu p}\) ist. Adjungiert man zwei beliebige Wurzeln \(\theta_i\), \(\theta_k\), so reduziert sich die Galoissche Gruppe auf einen intransitiven Teiler der \(\mathfrak{G}_{\mu p}\), der jedenfalls \(\theta_i\) und \(\theta_k\) zu zwei Systemen der Intransitivität hat. Die einzige Permutation der \(\mathfrak{G}_{\mu p}\), die \(\theta_i\) und \(\theta_k\) zugleich in sich überführt, ist aber die identische. Der fragliche Teiler der \(\mathfrak{G}_{\mu p}\) ist also die \(\mathfrak{G}_{1}\), so daß allgemein der folgende Satz gilt: \emph{In irgend zwei Wurzeln \(\theta_i\), \(\theta_k\) einer metazyklischen Gleichung des Primzahlgrades \(p\) sind alle Wurzeln dieser Gleichung rational mit Koeffizienten aus \(\mathfrak{K}\) darstellbar.} Es braucht kaum bemerkt zu werden, daß für \(\mu=1\), d. h. wenn die Galoissche Gruppe \(\mathfrak{G}_{p}\) vorliegt, die Gleichung zyklisch wird, und daß dann alle Wurzeln bereits in einer unter ihnen rational darstellbar sind.

Der letzte Satz ist umkehrbar: \emph{Sind alle Wurzeln einer irreduzibelen Gleichung \(f(z)=0\) des Primzahlgrades \(p\) rational in zwei beliebigen unter ihnen mit Koeffizienten des zugrunde liegenden Körpers \(\mathfrak{K}\) darstellbar, so ist die Gleichung \(f(z)=0\) in \(\mathfrak{K}\) metazyklisch und also durch eine Kette von Wurzelziehungen lösbar.} Man hat also hier mit einem hinreichenden und notwendigen Kennzeichen für metazyklische Gleichungen zu tun. Zugleich ist die Benennung der Gleichung \(f(z)=0\) als einer „metazyklischen“ gerechtfertigt, insofern sich diese Gleichungen unmittelbar an die zyklischen anschließen, bei denen alle Wurzeln in einer unter ihnen rational darstellbar sind\Fn{Man beachte, daß es sich hier natürlich nur um Gleichungen von Primzahlgrad handelt.}.

Zum Beweise der aufgestellten Behauptung nehmen wir an, daß eine Gleichung \(f(z)=0\) des Primzahlgrades \(p\) vorgelegt sei, die im Körper \(\mathfrak{K}\) \NFolio{FR1}{450}irreduzibel sei und die Galoissche Gruppe \(\mathfrak{G}_{m}\) habe, und daß irgend eine ihrer Wurzeln \(\theta_k\) in zwei beliebigen unter ihnen \(\theta_0\), \(\theta_1\) rational in der Gestalt \(\theta_k=R(\theta_0, \theta_1)\) darstellbar sei. Die Gleichung \(\theta_k=R(\theta_0, \theta_1)\) bleibt richtig gegenüber jeder Permutation der \(\mathfrak{G}_{m}\). Eine Permutation der \(\mathfrak{G}_{m}\), die \(\theta_0\) und \(\theta_1\) in sich überführt, ordnet demnach jedes \(\theta_k\) sich selbst zu und ist also die identische Permutation. Da \(\theta_0\) und \(\theta_1\) hierbei irgend zwei Wurzeln von \(f(z)=0\) sind, so enthält die \(\mathfrak{G}_{m}\) außer der identischen Permutation überhaupt keine einzige Permutation, die „zwei“ Wurzeln in sich überführt.

Irgend eine Permutation der \(\mathfrak{G}_{m}\) lösen wir nun in ihre mehrgliedrigen Zyklen:
\[\EqKey{or-eq-1273-20}(\theta_i, \theta_k, \cdots)(\theta_l, \cdots)\cdots\tag{20}\]
auf\Fn{D. h. sollte die Permutation eine Wurzel an Ort und Stelle lassen, so nehmen wir diese in die Darstellung \Go{or-eq-1273-20}{(20)} nicht mit auf.} und denken die Zyklen, falls sie verschiedene Gliederanzahlen haben, nach wachsender Gliederanzahl angeordnet. Ist \(h\) die Gliederanzahl des ersten Zyklus, so läßt die \(h^{\text{te}}\) Potenz der Permutation \Go{or-eq-1273-20}{(20)} die Wurzeln des ersten Zyklus an Ort und Stelle, ist also nach der eben vorausgeschickten Betrachtung die identische Permutation, so daß überhaupt keine Zyklen mit mehr als \(h\) Gliedern auftreten. Da aber \(h\) die kleinste Anzahl der Glieder eines Zyklus ist, so haben alle Zyklen der Permutation \Go{or-eq-1273-20}{(20)} gleiche Gliederanzahl.

Infolge der bisherigen Betrachtung besteht \(\mathfrak{G}_{m}\) außer der identischen Permutation aus zwei Arten von Permutationen. Eine Permutation der ersten Art läßt keine Wurzel \(\theta\) an Ort und Stelle und besteht demnach, da \(p\) Primzahl ist, nur aus einem \(p\)-gliedrigen Zyklus. Eine solche Permutation hat die Periode \(p\) und erzeugt einen zyklischen Teiler \(\mathfrak{G}_{p}\). Es möge \(\mathfrak{G}_{m}\) im ganzen \(\lambda\) Teiler \(\mathfrak{G}_{p}\) aufweisen, die, abgesehen von der identischen Permutation, \(\lambda(p-1)\) Permutationen der \(\mathfrak{G}_{m}\) erschöpfen. Eine Permutation der zweiten Art läßt eine Wurzel an ihrer Stelle und besteht, was wir übrigens nicht weiter zu benutzen brauchen, aus einer Reihe von Zyklen gleicher Gliederanzahl.

Es sei nun \(\mathfrak{G}_{\nu}\) der Teiler von \(\mathfrak{G}_{m}\), der alle \(\theta_0\) unverändert lassenden Permutationen von \(\mathfrak{G}_{m}\) umfaßt. Ferner seien \(S_1\), \(S_2\), \(\cdots\), \(S_{p-1}\) Permutationen der „transitiven“ \(\mathfrak{G}_{m}\), die \(\theta_0\) bzw. in \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_{p-1}\) überführen. Dann stellt die Nebengruppe \(S_k\cdot\mathfrak{G}_{\nu}\) genau alle Permutationen\Sic{155}, die \(\theta_0\) in \(\theta_k\) verwandeln. Da aber jede Permutation von \(\mathfrak{G}_{m}\) \(\theta_0\) in irgend ein \(\theta_k\) überführt, so gilt:
\[\mathfrak{G}_{m}=\mathfrak{G}_{\nu}+S_1\cdot\mathfrak{G}_{\nu}+S_2\cdot\mathfrak{G}_{\nu}+\cdots+S_{p-1}\cdot\mathfrak{G}_{\nu},\]
und wir finden \(\nu p=m\).

Es ergibt sich weiter, daß der mit \(\mathfrak{G}_{\nu}\) konjugierte Teiler:
\[\mathfrak{G}_{\nu}^{(k)}=S_k\cdot\mathfrak{G}_{\nu}\cdot S_k^{-1}\]
alle Permutationen von \(\mathfrak{G}_{m}\) zusammenfaßt, die \(\theta_k\) in sich überführen. Diese \(p\) konjugierten Teiler liefern, abgesehen von der identischen Permutation, \NFolio{FR1}{451}noch \(p(\nu-1)\) Permutationen. Hiermit aber sind alle Permutationen von \(\mathfrak{G}_{m}\) erschöpft, so daß wir:
\[1+\lambda(p-1)+p(\nu-1)=m\]
finden. Trägt man \(m=\nu p\) ein, so folgt \(\lambda=1\). Die \(\mathfrak{G}_{m}\) enthält also nur \emph{einen} Teiler \(\mathfrak{G}_{p}\) der Ordnung \(p\), der dieserhalb \emph{Normalteiler} ist. Wir ordnen die Wurzeln \(\theta\) so an, daß der Teiler \(\mathfrak{G}_{p}\) unmittelbar unsere zyklische Kongruenzgruppe \(p^{\text{ter}}\) Stufe \(\mathfrak{G}_{p}\) ist. Dann erweist sich nach dem Hauptsatze von \Go{or-f-FR1-447}{S. 447} auch die \(\mathfrak{G}_{m}\) als eine Kongruenzgruppe \(p^{\text{ter}}\) Stufe. Damit ist der Beweis des aufgestellten Satzes beendet.

Ist \(\mathfrak{K}\) reell, so hat die Gleichung \(f(z)=0\), wenn wir vom Falle \(p=2\) absehen, mindestens eine reelle Wurzel. Ist noch eine zweite Wurzel reell, so sind nach den aufgestellten Sätzen alle Wurzeln reell. Es besteht demnach der Satz: \emph{Eine in einem reellen Körper \(\mathfrak{K}\) irreduzibele metazyklische Gleichung eines ungeraden Primzahlgrades \(p\) hat entweder lauter reelle Wurzeln oder nur eine.} Die Diskriminante \(D\) der Gleichung als Quadrat des Differenzenproduktes setzt sich aus Faktoren \((\theta_i-\theta_k)^{2}\) zusammen. Sind alle Wurzeln reell, so sind alle diese Faktoren positiv. Ist nur eine Wurzel reell, so tritt, falls nicht \(\theta_i\) und \(\theta_k\) konjugiert sind, mit dem einzelnen Faktor \((\theta_i-\theta_k)^{2}\) stets auch der konjugierte Faktor auf, der mit ihm ein reelles positives Produkt liefert. Die Faktoren \((\theta_i-\theta_k)^{2}\) mit konjugierten \(\theta_i\), \(\theta_k\) treten aber einzeln auf; bei ihnen ist \((\theta_i-\theta_k)\) rein imaginär und also \((\theta_i-\theta_k)^{2}\) reell und negativ. Die Diskriminante \(D\) ist stets reell, und zwar hat sie das Vorzeichen \((-1)^{\frac{p-1}{2}}\), wenn der Fall \emph{einer} reellen Wurzel vorliegt: \emph{Im fraglichen Falle eines reellen Körpers ist die Diskriminante \(D\) stets positiv, wenn \(p\equiv 1 \pmod{4}\) ist; ist indessen \(p\equiv 3 \pmod{4}\), so hat man lauter reelle Wurzeln oder nur eine, je nachdem \(D\) positiv oder negativ ist.}

\Head{\SecKey{3.5-s12}\HeadMark{3.5-h1278}{§ 12. Verhalten der Lagrangeschen Solventen gegenüber der Gruppe G\_(p(p − 1))}§ 12. Verhalten der Lagrangeschen Solventen gegenüber der Gruppe \(\mathfrak{G}_{p(p-1)}\).}
Um die Auflösung der metazyklischen Gleichungen von Primzahlgrad \(p\) vorzubereiten, ist eine Untersuchung über das Verhalten der Lagrangeschen Solventen gegenüber der metazyklischen Kongruenzgruppe \(\mathfrak{G}_{p(p-1)}\) vorauszusenden. Es sei ein Körper \(\mathfrak{K}\) zugrunde gelegt, in dem die Kreisteilungsgleichung des Grades \(p\) irreduzibel ist. Es seien ferner \(z_0\), \(z_1\), \(z_2\), \(\cdots\), \(z_{p-1}\) unabhängige Variable. Dann ist die Kreisteilungsgleichung auch im Körper \(\mathfrak{K}'=(\mathfrak{K},\penalty300  z_0,\penalty300  z_1,\penalty300  \cdots,\penalty300  z_{p-1})\) irreduzibel. Würde nämlich ihre linke Seite in Faktoren mit Graden \(<p\Sic{156}\) und Koeffizienten aus \(\mathfrak{K}'\) zerfallen, die nicht alle identisch verschwinden dürften, so gebe man den \(z\) solche rationale Zahlwerte, daß die nicht identisch verschwindenden Koeffizienten von 0 verschieden sind, was nach \Go{or-f-FR1-96}{S. 96} möglich ist. Es läge dann eine Zerlegung der Kreisteilungsgleichung im Körper \(\mathfrak{K}\) vor, während sie doch in diesem Körper irreduzibel sein sollte. Auch in jedem Teiler des Körpers \(\mathfrak{K}'\) wird dann die Kreisteilungsgleichung irreduzibel sein.

\NFolio{FR1}{452}Adjungieren wir eine primitive Einheitswurzel \(\varepsilon\) des Grades \(p\) zum Körper \(\mathfrak{K}'\), so ist jede Funktion des Körpers \((\mathfrak{K}', \varepsilon)\) in einer und nur einer Art in der Gestalt:
\[\EqKey{or-eq-1280-1}c_0+c_1\varepsilon+c_2\varepsilon^{2}+\cdots+c_{p-2}\varepsilon^{p-2}\tag{1}\]
mit Koeffizienten \(c\) aus \(\mathfrak{K}'\) darstellbar. Ist \(\mathfrak{G}\) irgend eine Permutationsgruppe der \(z_0\), \(z_1\), \(\cdots\), \(z_{p-1}\), so hat eine Funktion des Körpers \((\mathfrak{K}', \varepsilon)\), die durch die Permutationen von \(\mathfrak{G}\) in sich transformiert wird, in der Darstellung \Go{or-eq-1280-1}{(1)} wegen der Eindeutigkeit dieser Darstellung, Koeffizienten \(c\), \emph{die ihrerseits zur Gruppe \(\mathfrak{G}\) gehören, d. h. durch deren Permutationen in sich transformiert werden.} Hat überdies die Funktion die Eigenschaft unverändert zu bleiben, wenn \(\varepsilon\) durch eine beliebige primitive \(p^{\text{te}}\) Einheitswurzel ersetzt wird, \emph{so verschwinden in der Darstellung} \Go{or-eq-1280-1}{(1)} \emph{alle Koeffizienten \(c_1\), \(c_2\), \(\cdots\), \(c_{p-2}\), so daß die Funktion eine zur Gruppe \(\mathfrak{G}\) gehörende Funktion des Körpers \(\mathfrak{K}'\) ist.} Die Funktion gestattet dann nämlich die \((p-1)\) Darstellungen:
\[c_0+c_1\varepsilon^{g^{\nu}}+c_2\varepsilon^{2g^{\nu}}+c_3\varepsilon^{3g^{\nu}}+\cdots+c_{p-2}\varepsilon^{(p-2)g^{\nu}},\quad \nu=0, 1, 2, \cdots, p-2,\]
deren durch \((p-1)\) geteilte Summe die weitere Darstellung:
\[c_0-\frac{1}{p-1}(c_1+c_2+\cdots+c_{p-2})\]
liefert, in der Glieder mit \(\varepsilon\), \(\varepsilon^{2}\), \(\cdots\), \(\varepsilon^{p-2}\) nicht auftreten. Aus der Eindeutigkeit der Darstellung folgt also \(c_1=0\), \(c_2=0\), \(\cdots\), \(c_{p-2}=0\).

Um die Permutationen der metazyklischen Kongruenzgruppe \(\mathfrak{G}_{p(p-1)}\) bequem auf die \(z_0\), \(z_1\), \(\cdots\), \(z_{p-1}\) ausüben zu können, lassen wir beliebige Zahlen \(l\) als Indizes der \(z\) zu und benutzen also die \(z\) mit \(\mkern-8mu\mon{p}\) kongruenten Indizes als Bezeichnungen für die gleiche Variable \(z\). Die \(\mathfrak{G}_{p(p-1)}\) ist erzeugbar aus den beiden durch \(S\) und \(T\) zu bezeichnenden Substitutionen:
\[(S)\quad l'\equiv l+1,\quad (T)\quad l'\equiv gl \pmod{p},\tag{2}\]
da sich die beliebige Substitution \(l'\equiv g^{\nu}l+\beta\) in der Gestalt \(S^{\beta}\cdot T^{\nu}\) darstellen läßt, wo \(\nu\) ein Restsystem \(\mkern-8mu\mon{(p-1)}\) und \(\beta\) ein solches \(\mkern-8mu\mon{p}\) durchläuft. Die Ergebnisse der Ausübungen der Permutationen \(S\) und \(T\) auf die Lagrangesche Solvente:
\[(\varepsilon, z)=z_0+\varepsilon z_1+\varepsilon^{2}z_2+\cdots+\varepsilon^{p-1}z_{p-1}\tag{3}\]
bezeichnen wir durch \(S(\varepsilon, z)\) und \(T(\varepsilon, z)\). Man findet:
\[\begin{aligned} S(\varepsilon, z)&=z_1+\varepsilon z_2+\varepsilon^{2}z_3+\cdots+\varepsilon^{p-1}z_0=\varepsilon^{-1}\cdot(\varepsilon, z), \\ T(\varepsilon, z)&=z_0+\sum_{k=1}^{p-1}\varepsilon^{k}z_{gk}=z_0+\sum_{l=1}^{p-1}\varepsilon^{g^{-1}l}z_l=(\varepsilon^{g^{-1}}, z), \end{aligned}\]
da mit \(k\) auch \(l=gk\) ein System \(\mkern-8mu\mon{p}\) inkongruenter und durch \(p\) nicht teilbarer Zahlen durchläuft. \emph{Die Permutationen \(S\) und \(T\) üben auf die Solvente \((\varepsilon, z)\) die Wirkung aus:}
\[\EqKey{or-eq-1281-4}S(\varepsilon, z)=\varepsilon^{-1}\cdot(\varepsilon, z),\quad T(\varepsilon, z)=(\varepsilon^{g^{-1}}, z),\tag{4}\] \NFolio{FR1}{453}\emph{woraus für die zu \(S\) und \(T\) inversen Permutationen \(S^{-1}\) und \(T^{-1}\) folgt:}
\[S^{-1}(\varepsilon, z)=\varepsilon\cdot(\varepsilon, z),\quad T^{-1}(\varepsilon, z)=(\varepsilon^{g}, z).\tag{5}\]
Hier ist \(\varepsilon\) irgend eine primitive \(p^{\text{te}}\) Einheitswurzel.

Zufolge \Go{or-eq-1281-4}{(4)} gehören die Funktionen:
\[\EqKey{or-eq-1282-6}(\varepsilon, z)^{p},\quad (\varepsilon^{\nu}, z)\cdot(\varepsilon, z)^{-\nu},\quad \nu=1, 2, 3, \cdots, p-1\tag{6}\]
zu der aus \(S\) zu erzeugenden zyklischen \(\mathfrak{G}_{p}\). \emph{Bei Darstellung der Funktionen} \Go{or-eq-1282-6}{(6)} \emph{in der Gestalt} \Go{or-eq-1280-1}{(1)} \emph{werden die Koeffizienten \(c\) demnach zur zyklischen Gruppe \(\mathfrak{G}_{p}\) gehörende rationale Funktionen der \(z\) mit rationalen Zahlenkoeffizienten.} Man setze insbesondere \(\nu=g\) und trage für \(\varepsilon\) der Reihe nach alle primitiven \(p^{\text{ten}}\) Einheitswurzeln ein. Man findet so die \((p-1)\) zur \(\mathfrak{G}_{p}\) gehörenden Funktionen:
\[\EqKey{or-eq-1282-7}\left\{\begin{aligned} (\varepsilon^{g}, z)(\varepsilon, z)^{-g}&=\varphi_0(\varepsilon, z), \\ (\varepsilon^{g^{2}}, z)(\varepsilon^{g}, z)^{-g}&=\varphi_1(\varepsilon, z), \\ \hdotsfor{2} \\ (\varepsilon^{g^{p-1}}, z)(\varepsilon^{g^{p-2}}, z)^{-g}&=\varphi_{p-2}(\varepsilon, z). \end{aligned}\right.\tag{7}\]
Dann gilt offenbar:
\[\varphi_k(\varepsilon, z)=\varphi_0(\varepsilon^{g^{k}}, z),\quad k=1, 2, \cdots, p-2,\tag{8}\]
und übrigens sind diese Funktionen bei unabhängig variablen \(z\) durchweg verschieden, da je zwei aus verschiedenen linearen Funktionen zusammengesetzt sind.

Bei Ausübung der Permutation \(T^{-1}\) auf die \(z\) erfahren die \((p-1)\) Funktionen \(\varphi\) die zyklische Permutation \((\varphi_0,\penalty300  \varphi_1,\penalty300  \varphi_2,\penalty300  \cdots,\penalty300  \varphi_{p-2})\). Wir verstehen unter:
\[\EqKey{or-eq-1283-9}F(\varphi_0, \varphi_1, \varphi_2, \cdots, \varphi_{p-2})\tag{9}\]
eine „zyklische Funktion“ der \((p-1)\) Argumente \(\varphi\), d. h. eine Funktion, die durch die Permutation \((\varphi_0,\penalty300  \varphi_1,\penalty300  \varphi_2,\penalty300  \cdots,\penalty300  \varphi_{p-2})\) in sich übergeführt wird und damit gegenüber der aus \((\varphi_0,\penalty300  \varphi_1,\penalty300  \varphi_2,\penalty300  \cdots,\penalty300  \varphi_{p-2})\) zu erzeugenden zyklischen Gruppe \(\mathfrak{G}_{p-1}\) unveränderlich ist\Fn{Im Sinne von \Go{or-f-FR1-390}{S. 390} ist \(F(\varphi_0,\penalty300  \varphi_1,\penalty300  \cdots,\penalty300  \varphi_{p-2})\) gegenüber der Gesamtgruppe aller \((p-1)!\) Permutationen der \(\varphi\) eine „\((p-2)!\)-förmige“ Funktion.}. Als Funktion der \(z_0\), \(z_1\), \(\cdots\), \(z_{p-1}\) ist dann \(F\) gegenüber der Permutation \(T^{-1}\) unveränderlich, und da die \(\varphi\) einzeln durch die Permutation \(S\) in sich übergeführt werden, \emph{so gehört die zyklische Funktion} \Go{or-eq-1283-9}{(9)} \emph{zur metazyklischen Gruppe \(\mathfrak{G}_{p(p-1)}\) und liefert also bei Darstellung in der Gestalt} \Go{or-eq-1280-1}{(1)} \emph{als Koeffizienten \(c\) Funktionen von \(z\), die ihrerseits zur Gruppe \(\mathfrak{G}_{p(p-1)}\) gehören.}

Die Funktionen \Go{or-eq-1282-7}{(7)} erfahren auch dann die zyklische Permutation \((\varphi_0,\penalty300  \varphi_1,\penalty300  \varphi_2,\penalty300  \cdots,\penalty300  \varphi_{p-2})\), wenn man \(\varepsilon\) durch \(\varepsilon^{g}\) ersetzt. Die zyklische Funktion \Go{or-eq-1283-9}{(9)} möge insbesondere mit Koeffizienten des ursprünglichen Körpers \(\mathfrak{K}\) aufgebaut sein. Dann ergibt sich aus der am Anfang des Paragraphen vorausgeschickten Betrachtung der Satz: \emph{Hat die zyklische Funktion \(F(\varphi_0,\penalty300  \varphi_1,\penalty300  \cdots,\penalty300  \varphi_{p-2})\) Koeffizienten aus \(\mathfrak{K}\), tritt also die Einheitswurzel \(\varepsilon\) nur als Argument der Funktionen \(\varphi\), aber nicht in den Koeffizienten} \NFolio{FR1}{454}\emph{auf, so verschwinden in der Gestalt} \Go{or-eq-1280-1}{(1)} \emph{von \(F\) alle Koeffizienten \(c_1\), \(c_2\), \(\cdots\), \(c_{p-2}\), so daß sich \(F\) als eine zur metazyklischen Gruppe \(\mathfrak{G}_{p(p-1)}\) gehörende Funktion \(c_0\) der \(z_0\), \(z_1\), \(\cdots\), \(z_{p-1}\) mit Koeffizienten aus \(\mathfrak{K}\) darstellt.}

Da \(g^{p-1}\equiv 1 \pmod{p}\) und also \((\varepsilon^{g^{p-1}}, z)=(\varepsilon, z)\) gilt, so folgt aus \Go{or-eq-1282-7}{(7)}:
\[\EqKey{or-eq-1285-10}(\varepsilon, z)^{1-g^{p-1}}=\varphi_0^{g^{p-2}}\varphi_1^{g^{p-3}}\varphi_2^{g^{p-4}}\cdots\varphi_{p-3}^{g}\varphi_{p-2}.\tag{10}\]
Es sei nun \(g_0\) eine fest gewählte primitive Kongruenzwurzel von \(p\), und es werde \(g=g_0+np\) gesetzt, wobei wir über \(n\) als ganze Zahl noch verfügen dürfen. Dann gilt die Kongruenz:
\[g^{p-1}\equiv g_0^{p-1}+np(p-1)g_0^{p-2}\equiv g_0^{p-1}-npg_0^{p-2} \pmod{p^{2}},\]
woraus sich weiter ergibt:
\[\frac{1-g^{p-1}}{p}\equiv\frac{1-g_0^{p-1}}{p}+ng_0^{p-2} \pmod{p}.\]
Da \(g_0^{p-2}\) teilerfremd gegen den Modul \(p\) ist, so kann man über die ganze Zahl \(n\) so verfügen, daß:
\[ng_0^{p-2}\equiv\frac{g_0^{p-1}-1}{p}+1\text{ und also }\frac{1-g^{p-1}}{p}\equiv 1 \pmod{p}\]
wird. Man darf demnach:
\[1-g^{p-1}=p-\nu p^{2}\]
setzen, wo \(\nu\) eine ganze Zahl ist. Die Gleichung \Go{or-eq-1285-10}{(10)} kann man somit umschreiben in:
\[\EqKey{or-eq-1285-11}(\varepsilon, z)^{p}=\left(\psi_0(\varepsilon, z)\right)^{p}\varphi_0^{g^{p-2}}\varphi_1^{g^{p-3}}\cdots\varphi_{p-3}^{g}\varphi_{p-2},\tag{11}\]
wo \(\psi_0(\varepsilon, z)\) die Bedeutung hat:
\[\EqKey{or-eq-1285-12}\psi_0(\varepsilon, z)=(\varepsilon, z)^{p\nu}\tag{12}\]
und also eine zur zyklischen Gruppe \(\mathfrak{G}_{p}\) gehörende Funktion der \(z_0\), \(z_1\), \(\cdots\), \(z_{p-1}\) darstellt.

Ersetzt man \(\varepsilon\) durch \(\varepsilon^{g^{k}}\), so geht die Funktion \Go{or-eq-1285-12}{(12)} über in:
\[\psi_0(\varepsilon^{g^{k}}, z)=\psi_k(\varepsilon, z)=(\varepsilon^{g^{k}}, z)^{p\nu}.\tag{13}\]
Bildet man diese Formel für beliebige ganze Zahlen \(k\), so sind natürlich zwei Funktionen \(\psi_k\), deren Indizes \(\mkern-8mu\mon{(p-1)}\) kongruent sind, identisch. Auch bei den Funktionen \(\varphi_k\) und den gleich zu erklärenden Funktionen \(\chi_k\) wollen wir beliebige ganzzahlige Indizes zulassen, wobei dann allemal zwei Funktionen \(\varphi\) und ebenso zwei \(\chi\) identisch sein sollen, wenn die Indizes \(\mkern-8mu\mon{(p-1)}\) kongruent sind. Der Ersatz von \(\varepsilon\) durch \(\varepsilon^{g^{k}}\) führt alsdann die Gleichung \Go{or-eq-1285-11}{(11)} über in:
\[\EqKey{or-eq-1286-14}(\varepsilon^{g^{k}}, z)^{p}=\psi_k^{p}\cdot\varphi_k^{g^{p-2}}\varphi_{k+1}^{g^{p-3}}\cdots\varphi_{k+p-3}^{g}\varphi_{k+p-2}.\tag{14}\]

Es mögen hier noch die Exponenten der Funktionen \(\varphi\) bezüglich des Moduls \(p\) auf ihre kleinsten positiven Reste reduziert werden. Wir setzen:
\[\EqKey{or-eq-1287-15}g^{l}=pq_l+r_l,\quad 0<r_l<p,\tag{15}\] \NFolio{FR1}{455}wo dann \(r_0\), \(r_1\), \(\cdots\), \(r_{p-2}\) die Zahlen \(1,\penalty300  2,\penalty300  3,\penalty300  \cdots,\penalty300  p-1\) in bestimmter Reihenfolge sind und insbesondere \(r_0=1\) ist. Man beachte, daß bei Änderung von \(g\) um ein Vielfaches von \(p\) die Reste \(r_l\) unverändert bleiben. Benutzen wir noch die Abkürzung:
\[\psi_k\cdot\varphi_k^{q_{p-2}}\varphi_{k+1}^{q_{p-3}}\cdots\varphi_{k+p-3}^{q_1}=\chi_k(\varepsilon, z),\tag{16}\]
so geht die Gleichung \Go{or-eq-1286-14}{(14)} über in:
\[\EqKey{or-eq-1287-17}(\varepsilon^{r_k}, z)^{p}=\chi_k^{p}\cdot\varphi_k^{r_{p-2}}\varphi_{k+1}^{r_{p-3}}\cdots\varphi_{k+p-2}^{r_0}.\tag{17}\]

Von den beiden Funktionssystemen \(\psi_0\), \(\psi_1\), \(\psi_2\), \(\cdots\) und \(\chi_0\), \(\chi_1\), \(\chi_2\), \(\cdots\) gelten die oben für die \(\varphi_0\), \(\varphi_1\), \(\varphi_2\), \(\cdots\) ausgesprochenen Sätze. \emph{Sie werden durch die Permutation \(S\) der \(z\) in sich transformiert, während sie sowohl bei Ausübung von \(T^{-1}\), wie auch beim Ersatz von \(\varepsilon\) durch \(\varepsilon^{g}\) die zyklische Permutation \((\psi_0,\penalty300  \psi_1,\penalty300  \psi_2,\penalty300  \cdots,\penalty300  \psi_{p-2})\) bzw. \((\chi_0,\penalty300  \chi_1,\penalty300  \chi_2,\penalty300  \cdots,\penalty300  \chi_{p-2})\) erfahren. Eine zyklische Funktion \(F(\psi_0,\penalty300  \psi_1,\penalty300  \cdots,\penalty300  \psi_{p-2})\) bzw. \(F(\chi_0,\penalty300  \chi_1,\penalty300  \cdots,\penalty300  \chi_{p-2})\) mit Koeffizienten aus \(\mathfrak{K}\) ist eine zur metazyklischen Gruppe \(\mathfrak{G}_{p(p-1)}\) gehörende Funktion der \(z\) mit Koeffizienten aus \(\mathfrak{K}\).}

Es sei jetzt \(\omega_0\), \(\omega_1\), \(\cdots\), \(\omega_{p-2}\) irgend ein besonderes System von Funktionen des Körpers \((\mathfrak{K},\penalty300  z_0,\penalty300  z_1,\penalty300  \cdots,\penalty300  z_{p-1},\penalty300  \varepsilon)\), das gegenüber \(S\), \(T^{-1}\) und dem Ersatz von \(\varepsilon\) durch \(\varepsilon^{g}\) die eben genannten Eigenschaften besitzt. Dann gilt der Satz: \emph{Sind keine zwei unter den Funktionen \(\omega\) identisch, so ist jedes Funktionssystem \(\eta_0\), \(\eta_1\), \(\cdots\), \(\eta_{p-2}\) des Körpers, das gegenüber \(S\), \(T^{-1}\) und dem Ersatz von \(\varepsilon\) durch \(\varepsilon^{g}\) die fraglichen Eigenschaften hat, in der Gestalt:}
\[\EqKey{or-eq-1289-18}\eta_k=R(\omega_k),\quad k=0, 1, 2, \cdots, p-2\tag{18}\]
\emph{darstellbar, wo \(R\) eine rationale Funktion mit Koeffizienten des Körpers \((\mathfrak{K},\penalty300  z_0,\penalty300  z_1,\penalty300  \cdots,\penalty300  z_{p-1})\) ist, die zur Gruppe \(\mathfrak{G}_{p(p-1)}\) gehören.}

Der Beweis wird durch eine im vorigen Kapitel oft ausgeübte Überlegung geführt. Mittels einer Variablen \(Z\) bilden wir die Funktion \((p-1)^{\text{ten}}\) Grades:
\[(Z-\omega_0)(Z-\omega_1)(Z-\omega_2)\cdots(Z-\omega_{p-2})=G(Z),\tag{19}\]
die durch die Permutationen \(S\) und \(T^{-1}\) sowie beim Ersatz von \(\varepsilon\) durch \(\varepsilon^{g}\) in sich übergeführt wird. Also hat \(G(Z)\), nach Potenzen von \(Z\) geordnet, Koeffizienten aus \((\mathfrak{K},\penalty300  z_0,\penalty300  z_1,\penalty300  \cdots,\penalty300  z_{p-1})\), die zur Gruppe \(\mathfrak{G}_{p(p-1)}\) gehören. Aber auch in:
\[\EqKey{or-eq-1290-20}\frac{\eta_0G(Z)}{Z-\omega_0}+\frac{\eta_1G(Z)}{Z-\omega_1}+\cdots+\frac{\eta_{p-2}G(Z)}{Z-\omega_{p-2}}=H(Z)\tag{20}\]
liegt eine Funktion \((p-2)^{\text{ten}}\) Grades vor, die gegenüber \(S\), \(T^{-1}\) und dem Ersatz von \(\varepsilon\) durch \(\varepsilon^{g}\) das wiederholt genannte Verhalten zeigt und also, nach Potenzen von \(Z\) geordnet, Koeffizienten des Körpers \((\mathfrak{K},\penalty300  z_0,\penalty300  z_1,\penalty300  \cdots,\penalty300  z_{p-1})\) besitzt, die zur \(\mathfrak{G}_{p(p-1)}\) gehören. Erklärt man nun die rationale Funktion \(R(Z)\) durch:
\[R(Z)=\frac{H(Z)}{G'(Z)},\tag{21}\] \NFolio{FR1}{456}so ergibt die Substitution \(Z=\omega_k\) in \Go{or-eq-1290-20}{(20)} die zu beweisende Gleichung \Go{or-eq-1289-18}{(18)}. Es ist hiernach z. B. möglich, das Funktionssystem der \(\varphi\), von denen ja keine zwei identisch sind, zur Darstellung der beiden anderen Funktionssysteme der \(\psi\) und \(\chi\) in der Gestalt \Go{or-eq-1289-18}{(18)} heranzuziehen.

\Head{\SecKey{3.5-s13}\HeadMark{3.5-h1291}{§ 13. Lösung der metazyklischen Gleichungen eines Primzahlgrades}§ 13. Lösung der metazyklischen Gleichungen eines Primzahlgrades.}
Die Rechnungen in \Go{or-3.5-s12}{§ 12} dienen dem Zwecke, entwickelte Ausdrücke für die Wurzeln einer in einem vorgelegten Körper \(\mathfrak{K}\) irreduzibelen metazyklischen Gleichung \(f(z)=0\) des Primzahlgrades \(p\) zu gewinnen. Dieses Problem ist von \Sp{Abel} in Angriff genommen\Fn{„Sur la résolution algébrique des équations“, gesammelte Werke, neue Ausgabe von Sylow und Lie, Bd. 2, S. 217 ff.} und späterhin von \Sp{Kronecker} gelöst\Fn{„Über die algebraisch auflösbaren Gleichungen“, Berichte der Berl. Akad. von 1853 und 1856.}. In neuer Weise wurden die Ergebnisse durch \Sp{Weber}\Fn{„Über algebraisch auflösbare Gleichungen von Primzahlgrad“, Berichte der Marburger Ges. zur Beförderung der Naturwiss. von 1892 oder „Lehrbuch der Algebra“, Bd. 1, S. 680 ff.} dargestellt. Die folgende Behandlung schließt sich an Weber an, wenn hierbei auch nicht ausführlich auf die möglichen verschiedenen Fälle eingegangen wird und demnach nicht für alle Fälle die einfachsten Ausdrücke für die Wurzeln gewonnen werden\Fn{Eine in dieser Hinsicht erschöpfende Behandlung des Gegenstandes ist erst von A. \Sp{Wiman} gegeben; siehe dessen Abhandlung „Über metazyklische Gleichungen von Primzahlgrad“, Acta mathem., Bd. 27, S. 163 (1903).}.

In den Gleichungen des \Go{or-3.5-s12}{§ 12} sollen jetzt an die Stelle der unabhängigen Variablen \(z_0\), \(z_1\), \(z_2\), \(\cdots\), \(z_{p-1}\) die Wurzeln \(\theta_0\), \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_{p-1}\) der Gleichung \(f(z)=0\) eingetragen werden. Beim Gebrauche des Schlußsatzes von \Go{or-3.5-s12}{§ 12} benutzen wir als Funktionen \(\omega_k\) die \(\varphi_k(\varepsilon, z)\). Damit die Nenner der Ausdrücke \(R(\omega_k)\) nicht verschwinden, wenn man an Stelle der \(z\) die \(\theta\) einträgt, ist zu fordern, \emph{daß die \((p-1)\) Zahlwerte:}
\[\varphi_0(\varepsilon, \theta),\quad \varphi_1(\varepsilon, \theta),\quad \cdots,\quad \varphi_{p-2}(\varepsilon, \theta)\]
\emph{endlich und voneinander verschieden sind}, was insbesondere zur Voraussetzung hat, \emph{daß die Lagrangesche Solvente \((\varepsilon, \theta)\) für keine der \((p-1)\) primitiven \(p^{\text{ten}}\) Einheitswurzeln \(\varepsilon\) verschwindet.}

Diese Forderung können wir indessen umgehen, indem wir folgenden Satz aufstellen: \emph{Mag die genannte Annahme für die vorgelegte Gleichung \(f(z)=0\) zutreffen oder nicht, es ist jedenfalls möglich, durch eine Transformation:}
\[\EqKey{or-eq-1294-1}x=\alpha_0+\alpha_1z+\alpha_2z^{2}+\cdots+\alpha_{p-1}z^{p-1}\tag{1}\]
\emph{mit rationalen Koeffizienten \(\alpha\) zu einer Tschirnhausresolvente \(g(x)=0\) überzugehen, bei der die Annahme zutrifft.}

Die den \(\theta_0\), \(\theta_1\), \(\cdots\), \(\theta_{p-1}\) entsprechenden Wurzeln \(\xi_0\), \(\xi_1\), \(\cdots\), \(\xi_{p-1}\) der Resolvente seien voneinander verschieden, d. h. die Diskriminante der Resolvente soll nicht verschwinden. Dann ist \(\xi_k\) eine primitive Zahl des \NFolio{FR1}{457}Körpers \((\mathfrak{K}, \theta_k)\), so daß \((\mathfrak{K}, \xi_k)=(\mathfrak{K}, \theta_k)\) ist. Man hat demnach auch umgekehrt eine Transformation:
\[z=\beta_0+\beta_1x+\beta_2x^{2}+\cdots+\beta_{p-1}x^{p-1},\tag{2}\]
die die \(\xi_k\) wieder in die \(\theta_k\) zurückführt und \(g(x)=0\) in die Gleichung \(f(z)=0\) zurücktransformiert. Zum Beweise des aufgestellten Satzes schreiben wir ausführlich:
\[\EqKey{or-eq-1295-3}\left\{\begin{aligned} \xi_0&=\alpha_0+\alpha_1\theta_0+\alpha_2\theta_0^{2}+\cdots+\alpha_{p-1}\theta_0^{p-1}, \\ \xi_1&=\alpha_0+\alpha_1\theta_1+\alpha_2\theta_1^{2}+\cdots+\alpha_{p-1}\theta_1^{p-1}, \\ \hdotsfor{2} \\ \xi_{p-1}&=\alpha_0+\alpha_1\theta_{p-1}+\alpha_2\theta_{p-1}^{2}+\cdots+\alpha_{p-1}\theta_{p-1}^{p-1}, \end{aligned}\right.\tag{3}\]
und fassen die \(\alpha_0\), \(\alpha_1\), \(\cdots\), \(\alpha_{p-1}\) vorerst als unabhängige Variable\Sic{157}, während die \(\theta\) ihre Bedeutung behalten sollen. Die Determinante des Gleichungssystems \Go{or-eq-1295-3}{(3)} als Differenzenprodukt der \(\theta\) ist von 0 verschieden, so daß zunächst auch die \(\xi_0\), \(\xi_1\), \(\cdots\), \(\xi_{p-1}\) unabhängige Variable sind. Man bilde nun die Lagrangeschen Solventen \((\varepsilon, \xi)\), \((\varepsilon^{g}, \xi)\), \(\cdots\), \((\varepsilon^{g^{p-2}}, \xi)\), die \((p-1)\) voneinander verschiedene und nicht identisch verschwindende Funktionen der \(\xi\) darstellen. Auch die Diskriminante der Resolvente ist also eine nicht identisch verschwindende Funktion der \(\xi\). Aus den Solventen stelle man nach Vorschrift von \Go{or-eq-1282-7}{(7)}, \Go{or-f-FR1-453}{S. 453}, die Funktionen:
\[\varphi_0(\varepsilon, \xi),\quad \varphi_1(\varepsilon, \xi),\quad \cdots,\quad \varphi_{p-2}(\varepsilon, \xi)\]
her. Dann wird auch:
\[\EqKey{or-eq-1295-4}\varphi_i(\varepsilon, \xi)-\varphi_k(\varepsilon, \xi)\tag{4}\]
für irgend ein Paar verschiedener Indizes \(i\), \(k\) nach \Go{or-f-FR1-453}{S. 453} eine nicht identisch verschwindende Funktion der \(\xi\). Durch Vermittlung von \Go{or-eq-1295-3}{(3)} aber werden alle diese Funktionen zu nicht identisch verschwindenden Funktionen der \(\alpha_0\), \(\alpha_1\), \(\cdots\), \(\alpha_{p-1}\). Nach einem oft angewandten Satze von \Go{or-f-FR1-96}{S. 96} kann man den \(\alpha_0\), \(\alpha_1\), \(\cdots\), \(\alpha_{p-1}\) daraufhin solche rationale Zahlwerte geben, daß für sie weder die Diskriminante noch eine der Solventen, noch endlich eine der Differenzen \Go{or-eq-1295-4}{(4)} verschwindet. Damit ist der aufgestellte Satz bewiesen.

Wir stellen uns nun auf den Standpunkt, daß die Lösungen von \(f(z)=0\) mit denen der Tschirnhausresolvente \(g(x)=0\) zugleich mitgegeben sind. Wir dürfen demnach auch mit der letzteren arbeiten oder auch von der Annahme ausgehen, daß die ursprünglich vorgelegte Gleichung \(f(z)=0\) sogleich die oben gestellte Bedingung befriedige. Man mag dann etwa hinterher auch noch die Wirkung der Tschirnhaustransformation auf die Gestalt der Wurzeln feststellen, um in jedem Falle ein Ergebnis über die Darstellung der Wurzeln einer irreduzibelen metazyklischen Gleichung von Primzahlgrad \(p\) zu gewinnen.

Es gelte nun also die Annahme, daß für die Wurzeln \(\theta_0\), \(\theta_1\), \(\cdots\), \(\theta_{p-1}\) der in \(\mathfrak{K}\) irreduzibelen metazyklischen Gleichung \(f(z)=0\) die Solventen \((\varepsilon^{g^{k}}, \theta)\) von 0 verschieden sind und lauter verschiedene Zahlwerte:
\[\EqKey{or-eq-1297-5}\varphi_0=\varphi_0(\varepsilon, \theta),\quad \varphi_1=\varphi_1(\varepsilon, \theta),\quad \cdots,\quad \varphi_{p-2}=\varphi_{p-2}(\varepsilon, \theta)\tag{5}\] \NFolio{FR1}{458}liefern. Sie sind die Wurzeln einer Gleichung \((p-1)^{\text{ten}}\) Grades:
\[G(Z)=(Z-\varphi_0)(Z-\varphi_1)(Z-\varphi_2)\cdots(Z-\varphi_{p-2})=0,\tag{6}\]
welche nach Potenzen von \(Z\) geordnet:
\[\EqKey{or-eq-1297-7}G(Z)=Z^{p-1}+C_1Z^{p-2}+C_2Z^{p-3}+\cdots+C_{p-1}=0\tag{7}\]
Koeffizienten \(C\) aus \((\mathfrak{K},\penalty300  \theta_0,\penalty300  \theta_1,\penalty300  \cdots,\penalty300  \theta_{p-1})\) erhält, die zur \(\mathfrak{G}_{p(p-1)}\) und damit zur Galoisschen Gruppe der Gleichung \(f(z)=0\) gehören, also im Körper \(\mathfrak{K}\) enthalten oder „rational bekannt“ sind. Die Zahlen \Go{or-eq-1297-5}{(5)} gehören zum Normalteiler \(\mathfrak{G}_{p}\) der Gruppe, so daß wir in \Go{or-eq-1297-7}{(7)} eine Resolvente der Gleichung \(f(z)=0\) vor uns haben, deren Galoissche Gruppe die zur \(\mathfrak{G}_{p}\) komplementäre Gruppe \(\mathfrak{G}_{p(p-1)}/\mathfrak{G}_{p}=\mathfrak{G}_{p-1}\) ist. \emph{Die Gleichung} \Go{or-eq-1297-7}{(7)} \emph{ist also eine Normalgleichung mit zyklischer Gruppe \(\mathfrak{G}_{p-1}\), und jede ihrer Wurzeln ist in einer beliebigen unter ihnen rational darstellbar.}

Nach dem Schlußsatze von \Go{or-3.5-s12}{§ 12} gibt es für die gleichfalls von 0 verschiedenen Zahlen:
\[\chi_0=\chi_0(\varepsilon, \theta),\quad \chi_1=\chi_1(\varepsilon, \theta),\quad \cdots,\quad \chi_{p-2}=\chi_{p-2}(\varepsilon, \theta)\tag{8}\]
eine rationale Funktion \(R\) mit Koeffizienten aus \(\mathfrak{K}\), so daß die Darstellungen gelten:
\[\chi_0=R(\varphi_0),\quad \chi_1=R(\varphi_1),\quad \cdots,\quad \chi_{p-2}=R(\varphi_{p-2}).\tag{9}\]
\emph{Auch die Zahlen \(\chi\) sind demnach bereits in einer unter den Zahlen} \Go{or-eq-1297-5}{(5)} \emph{rational mit Koeffizienten aus \(\mathfrak{K}\) darstellbar.}

Man setze nun in die Gleichung \Go{or-eq-1287-17}{(17)}, \Go{or-f-FR1-455}{S. 455}, für die \(z\) die Wurzeln \(\theta\) der metazyklischen Gleichung ein und benutze die Abkürzungen:
\[\varphi_k^{r_{p-2}}\varphi_{k+1}^{r_{p-3}}\cdots\varphi_{k+p-2}^{r_0}=\Phi_k,\quad k=0, 1, 2, \cdots, p-2,\tag{10}\]
womit wir \((p-1)\) nicht verschwindende Zahlen gewonnen haben, \emph{die sich rational aus den Wurzeln der Resolvente} \Go{or-eq-1297-7}{(7)} \emph{aufbauen.} Durch Ausziehen der \(p^{\text{ten}}\) Wurzeln ergibt sich:
\[\EqKey{or-eq-1299-11}(\varepsilon^{r_k}, \theta)=\chi_k\sqrt[p]{\Phi_k},\quad k=0, 1, 2, \cdots, p-2.\tag{11}\]
\emph{Diese \((p-1)\) Wurzeln \(p^{\text{ten}}\) Grades sind mit einer unter ihnen eindeutig bestimmt.} Da nämlich nach \Go{or-eq-1282-7}{(7)}, \Go{or-f-FR1-453}{S. 453}:
\[(\varepsilon^{r_k}, \theta)(\varepsilon^{r_{k-1}}, \theta)^{-g}=\varphi_{k-1}\]
gilt, so folgt aus \Go{or-eq-1299-11}{(11)}:
\[\EqKey{or-eq-1299-12}\chi_k\sqrt[p]{\Phi_k}=\varphi_{k-1}\chi_{k-1}^{g}\left(\sqrt[p]{\Phi_{k-1}}\right)^{g},\tag{12}\]
woraus die Behauptung hervorgeht.

Nun gilt \(\theta_0+\theta_1+\cdots+\theta_{p-1}=A\), wo \(A\) eine Zahl aus \(\mathfrak{K}\) ist. Addieren wir zu dieser Gleichung die \((p-1)\) Gleichungen \Go{or-eq-1299-11}{(11)}, so folgt:
\[\EqKey{or-eq-1300-13}p\theta_0=A+\chi_0\sqrt[p]{\Phi_0}+\chi_1\sqrt[p]{\Phi_1}+\cdots+\chi_{p-2}\sqrt[p]{\Phi_{p-2}},\tag{13}\]
wo die \(p^{\text{ten}}\) Wurzeln aus einer unter ihnen, etwa \(\sqrt[p]{\Phi_0}\), entsprechend der Regel \Go{or-eq-1299-12}{(12)} zu bestimmen sind. Für einen beliebigen Index \(l\) findet man:
\[\EqKey{or-eq-1300-14}p\theta_l=A+\varepsilon^{-lr_0}\chi_0\sqrt[p]{\Phi_0}+\varepsilon^{-lr_1}\chi_1\sqrt[p]{\Phi_1}+\cdots+\varepsilon^{-lr_{p-2}}\chi_{p-2}\sqrt[p]{\Phi_{p-2}},\tag{14}\] \NFolio{FR1}{459}wobei die \((p-1)\) Wurzeln \(p^{\text{ten}}\) Grades \(\sqrt[p]{\Phi_k}\) genau dieselben Werte haben wie in \Go{or-eq-1300-13}{(13)}. Trägt man an Stelle von \(\sqrt[p]{\Phi_k}\) und \(\sqrt[p]{\Phi_{k-1}}\) in \Go{or-eq-1299-12}{(12)} die Werte \(\varepsilon^{-lr_k}\sqrt[p]{\Phi_k}\) und \(\varepsilon^{-lr_{k-1}}\sqrt[p]{\Phi_{k-1}}\) ein, so bleibt die Gleichung \Go{or-eq-1299-12}{(12)} bei der Bedeutung der ganzen Zahlen \(r_k\) [vgl. \Go{or-eq-1287-15}{(15)}, \Go{or-f-FR1-454}{S. 454}] richtig. Man kann demnach dem gewonnenen Ergebnis auch die Gestalt verleihen: \emph{Die \(p\) Wurzeln der in \(\mathfrak{K}\) irreduzibelen metazyklischen Gleichung \(f(z)=0\) des Primzahlgrades \(p\) sind gegeben durch:}
\[\EqKey{or-eq-1300-15}\theta=p^{-1}(A+\chi_0\sqrt[p]{\Phi_0}+\chi_1\sqrt[p]{\Phi_1}+\cdots+\chi_{p-2}\sqrt[p]{\Phi_{p-2}}),\tag{15}\]
\emph{wo für \(\sqrt[p]{\Phi_0}\) nach und nach alle \(p\) Werte dieser Wurzel einzutragen sind und die übrigen Wurzeln \(\sqrt[p]{\Phi_1}\), \(\cdots\), \(\sqrt[p]{\Phi_{p-2}}\) durch \(\sqrt[p]{\Phi_0}\) in jedem Falle entsprechend der Regel} \Go{or-eq-1299-12}{(12)} \emph{eindeutig bestimmt sind.}

Es soll jetzt die Wirkung einer Tschirnhaustransformation \Go{or-eq-1294-1}{(1)} auf das gewonnene Ergebnis festgestellt werden. Wir nehmen etwa an, daß von vornherein nicht feststehe, ob die Gleichung \(f(z)=0\) die Forderung der Verschiedenheit der Zahlen \(\varphi_0\), \(\varphi_1\), \(\cdots\), \(\varphi_{p-2}\) erfülle, daß diese Forderung jedoch für die Tschirnhausresolvente \(g(x)=0\) zutreffe. Wir beziehen dann die vorstehende Entwicklung auf diese Resolvente und können durch folgende Überlegung zur Gleichung \(f(z)=0\) zurückgehen. Wir erklären zunächst bei unabhängig variablen \(x\) und \(z\), die durch die Gleichung \Go{or-eq-1294-1}{(1)} mit rationalen \(\alpha\) zusammenhängen, die \((p-1)\) Quotienten:
\[\EqKey{or-eq-1301-16}\frac{(\varepsilon^{r_k}, z)}{(\varepsilon^{r_k}, x)}=\frac{(\varepsilon^{g^{k}}, z)}{(\varepsilon^{g^{k}}, x)}=\tau_k(\varepsilon, x),\quad k=0, 1, \cdots, p-2,\tag{16}\]
die einzeln bei der Permutation \(S\) in sich übergehen, da die Ausübung dieser Permutation auf die \(x\) die gleiche Permutation der \(z\) nach sich zieht. Ebenso findet man, daß die \(\tau\) bei der Permutation \(T^{-1}\) die zyklische Permutation \((\tau_0,\penalty300  \tau_1,\penalty300  \cdots,\penalty300  \tau_{p-2})\) erfahren. Die gleiche Permutation findet statt, wenn \(\varepsilon\) durch \(\varepsilon^{g}\) ersetzt wird. Nach dem Schlußsatze von \Go{or-3.5-s12}{§ 12} gibt es also eine rationale Funktion \(R\) mit zur \(\mathfrak{G}_{p(p-1)}\) gehörenden Koeffizienten des Körpers \((\mathfrak{K},\penalty300  x_0,\penalty300  x_1,\penalty300  \cdots,\penalty300  x_{p-1})\) von der Art, daß die Darstellungen gelten:
\[\tau_k(\varepsilon, x)=R\left(\varphi_k(\varepsilon, x)\right),\quad k=0, 1, \cdots, p-2.\tag{17}\]

Man trage nun für die \(x\) die Wurzeln \(\xi\) der Tschirnhausresolvente ein und entsprechend für die \(z\) die Wurzeln \(\theta\) von \(f(z)=0\). Dann bleiben die Nenner der Quotienten \Go{or-eq-1301-16}{(16)} von 0 verschieden, und wir finden:
\[(\varepsilon^{r_k}, \theta)=R(\varphi_k)(\varepsilon^{r_k}, \xi)=R(\varphi_k)\chi_k\sqrt[p]{\Phi_k},\tag{18}\]
wo die Koeffizienten von \(R\) Zahlen aus \(\mathfrak{K}\) sind. \emph{An Stelle der Gleichung} \Go{or-eq-1300-15}{(15)} \emph{tritt jetzt für die Wurzeln der metazyklischen Gleichung \(f(z)=0\) die Darstellung:}
\[\theta=p^{-1}\left(A+\chi_0R(\varphi_0)\sqrt[p]{\Phi_0}+\chi_1R(\varphi_1)\sqrt[p]{\Phi_1}+\cdots+\chi_{p-2}R(\varphi_{p-2})\sqrt[p]{\Phi_{p-2}}\right).\tag{19}\] \NFolio{FR1}{460}\emph{Es muß hierbei dahingestellt bleiben, ob einige der Zahlen:}
\[R(\varphi_0),\quad R(\varphi_1),\quad \cdots,\quad R(\varphi_{p-2})\]
\emph{verschwinden; jedoch können sicher nicht alle gleich 0 sein, da sonst die \(\theta\) rationale Zahlen wären.}

\Head{\SecKey{3.5-s14}\HeadMark{3.5-h1303}{§ 14. Reelle metazyklische Gleichungen eines Primzahlgrades}§ 14. Reelle metazyklische Gleichungen eines Primzahlgrades.}
Eine bemerkenswerte Folgerung läßt sich an die vorstehende Entwicklung noch für den Fall anschließen, daß der Körper \(\mathfrak{K}\) \emph{reell} ist. Die Gleichung \(f(z)=0\) des ungeraden Grades \(p\) hat dann jedenfalls eine reelle Wurzel. Ist noch eine zweite Wurzel reell, so sind nach einem \Go{or-f-FR1-451}{S. 451} aufgestellten Satze über irreduzibele metazyklische Gleichungen von Primzahlgrad alle Wurzeln reell. Man hat also die beiden Fälle zu unterscheiden, \emph{daß die Gleichung \(f(z)=0\) entweder lauter reelle Wurzeln hat oder eine reelle Wurzel und \(\frac{1}{2}(p-1)\) Paare konjugiert komplexer Wurzeln.} Die zyklische Gleichung \Go{or-eq-1297-7}{(7)}, \Go{or-f-FR1-458}{S. 458}, ist gleichfalls eine Gleichung im reellen Körper \(\mathfrak{K}\). Hier gilt also nach der Note von \Go{or-f-FR1-415}{S. 415} der Satz: \emph{Die zyklische Gleichung} \Go{or-eq-1297-7}{(7)}, \Go{or-f-FR1-458}{S. 458}, \emph{hat entweder lauter reelle Wurzeln oder \(\frac{1}{2}(p-1)\) Paare konjugiert komplexer Wurzeln.}

Hat die zyklische Gleichung lauter reelle Wurzeln, so sind die Zahlen \(\varphi_k\), \(\chi_k\) und \(\Phi_k\) durchweg reell, und man genügt dann den Relationen \Go{or-eq-1299-12}{(12)}, \Go{or-f-FR1-458}{S. 458}, jedenfalls dadurch, daß man alle \(p^{\text{ten}}\) Wurzeln \(\sqrt[p]{\Phi_k}\) reell wählt. Dann aber ist zufolge \Go{or-eq-1300-14}{(14)}, \Go{or-f-FR1-458}{S. 458}, die Wurzel \(\theta_0\) reell, während \(\theta_l\) und \(\theta_{p-l}\) konjugiert komplex ausfallen.

Sind hingegen die Wurzeln \(\varphi_0\), \(\varphi_1\), \(\cdots\), \(\varphi_{p-2}\) komplex, und ist \(U\) die erzeugende Permutation der Galoisschen Gruppe der Gleichung \Go{or-eq-1297-7}{(7)}, \Go{or-f-FR1-458}{S. 458}, die auf die \(\varphi\) die zyklische Permutation \((\varphi_0,\penalty300  \varphi_1,\penalty300  \varphi_2,\penalty300  \cdots,\penalty300  \varphi_{p-2})\) ausübt, so ist \(U^{\frac{1}{2}(p-1)}\) nach der Note von \Go{or-f-FR1-415}{S. 415} diejenige Permutation, die das einzelne \(\varphi_k\) in seinen konjugiert komplexen Wert überführt. Also sind je zwei Zahlen \(\varphi_k\) und \(\varphi^{k+\frac{1}{2}(p-1)}\Sic{158}\) konjugiert komplex. Nun folgert man aus \Go{or-eq-1299-12}{(12)}, \Go{or-f-FR1-458}{S. 458}:
\[\EqKey{or-eq-1306-1}\sqrt[p]{\Phi_{k+\frac{1}{2}(p-1)}}=\Psi(\varphi_k)\left(\sqrt[p]{\Phi_k}\right)^{g^{\frac{p-1}{2}}},\quad k=0, 1, \cdots, \frac{p-3}{2},\tag{1}\]
wo \(\Psi\) eine rationale Funktion mit Koeffizienten aus \(\mathfrak{K}\) ist\Fn{Man kann alle Zahlen \(\varphi\), \(\chi\) rational durch eine der Zahlen \(\varphi\) darstellen und kann also zu diesem Zwecke \(\varphi_k\) heranziehen.}. Aus \Go{or-eq-1306-1}{(1)} folgt:
\[\sqrt[p]{\Phi_k}\sqrt[p]{\Phi_{k+\frac{1}{2}(p-1)}}=\Psi(\varphi_k)\left(\sqrt[p]{\Phi_k}\right)^{1+g^{\frac{p-1}{2}}}.\tag{2}\]
Da der auf der rechten Seite auftretende Exponent \(1+g^{\frac{1}{2}(p-1)}\) durch \(p\) teilbar ist, so stellt die rechte Seite eine rationale Funktion \(X(\varphi_k)\) von \(\varphi_k\) mit Koeffizienten aus \(\mathfrak{K}\) dar:
\[\EqKey{or-eq-1306-3}\sqrt[p]{\Phi_k}\sqrt[p]{\Phi_{k+\frac{1}{2}(p-1)}}=X(\varphi_k).\tag{3}\]

\NFolio{FR1}{461}Man kann diese Entwicklung auch auf die Indizes \(k=\frac{p-1}{2}, \cdots, p-2\) mitbeziehen und hat dann nur den Index \(\left(k+\frac{1}{2}(p-1)\right)\mon{(p-1)}\) zu reduzieren. Aus \Go{or-eq-1306-3}{(3)} ergibt sich dann:
\[X\left(\varphi_{k+\frac{1}{2}(p-1)}\right)=X(\varphi_k),\tag{4}\]
so daß sich die Funktion \(X(\varphi_k)\), deren Koeffizienten als Zahlen aus \(\mathfrak{K}\) reell sind, nicht ändert, wenn \(\varphi_k\) durch seinen konjugiert komplexen Wert ersetzt wird. Demnach ist \(X(\varphi_k)\) eine \emph{reelle} Zahl. Dann aber geht aus \Go{or-eq-1306-3}{(3)} hervor, daß die beiden Zahlen:
\[\EqKey{or-eq-1307-5}\sqrt[p]{\Phi_k}\text{ und }\sqrt[p]{\Phi_{k+\frac{1}{2}(p-1)}}\tag{5}\]
konjugiert komplex sind. Dies gilt nämlich zunächst von ihren \(p^{\text{ten}}\) Potenzen. Somit ist die zweite Zahl \Go{or-eq-1307-5}{(5)} das Produkt einer \(p^{\text{ten}}\) Wurzel der Einheit mit dem konjugierten Werte der ersten Zahl. Diese Einheitswurzel kann aber nur gleich 1 sein, da das Produkt beider Zahlen \Go{or-eq-1307-5}{(5)}, wie festgestellt wurde, reell ist.

Nimmt man endlich noch hinzu, daß nach \Go{or-eq-1287-15}{(15)}, \Go{or-f-FR1-454}{S. 454}:
\[r_{k+\frac{1}{2}(p-1)}\equiv -r_k \pmod{p}\]
ist, so findet man, daß in der Summe \Go{or-eq-1300-14}{(14)}, \Go{or-f-FR1-458}{S. 458}, die Glieder paarweise konjugiert komplex sind. Also ist \(\theta_l\) reell. Damit ist der Satz bewiesen: \emph{Hat die zyklische Gleichung} \Go{or-eq-1297-7}{(7)}, \Go{or-f-FR1-458}{S. 458}, \emph{lauter reelle Wurzeln, so hat die metazyklische Gleichung \(f(z)=0\) eine reelle Lösung und \(\frac{1}{2}(p-1)\) Paare konjugiert komplexer Lösungen; hat indessen die zyklische Gleichung \(\frac{1}{2}(p-1)\) Paare konjugiert komplexer Lösungen, so sind die \(p\) Wurzeln der metazyklischen Gleichung durchweg reell.} Der Fall der reellen kubischen Gleichungen liefert hierfür das einfachste Beispiel.

\ShortRule
Es lag schon in der Absicht \Sp{Abels}\Fn{Vgl. die aus dem Nachlaß \Sp{Abels} herausgegebene Abhandlung „Sur la résolution algébrique des équations“, Bd. 2 der von Sylow und Lie veranstalteten Ausgabe der Werke Abels, S. 217 ff.} Entwicklungen der vorstehenden Art für die Fälle weiterzuführen, daß der Grad der algebraisch lösbaren Gleichung eine Primzahlpotenz oder irgend eine zusammengesetzte Zahl ist. Untersuchungen in dieser Richtung sind in der Folgezeit auch mehrfach durchgeführt. Aber das lebhaftere Interesse der Algebra hat sich anderen Fragen zugewandt. Die „nicht-metazyklischen“ und also nicht mehr durch Wurzelziehungen lösbaren Gleichungen waren es, die in der zweiten Hälfte des vorigen Jahrhunderts in den Vordergrund der Entwicklung traten. An einfachen, aber nicht-zyklischen Gruppen niederster Ordnung fanden wir die Gruppen \(\mathfrak{G}_{60}\), \(\mathfrak{G}_{168}\), \(\mathfrak{G}_{360}\), \(\mathfrak{G}_{504}\), \(\mathfrak{G}_{660}\), \(\cdots\), von denen die erste die alternierende Permutationsgruppe fünften Grades ist und also zur Theorie der allgemeinen Gleichung fünften Grades hinführt. Den mit diesen Gruppen zusammenhängenden algebraischen Problemen ist die nächste Fortsetzung unserer Darstellung gewidmet.

\selectlanguage{german}\frenchspacing
\UnitStart{X}{INDEX}{Register}
\Source{Braunschweig: Vieweg, 1924, pp.~463--468}
\PaperTitle{\NFolio{FR1}{463}Register.}
\Center{[Ein Strich bedeutet die Wiederholung des Stichwortes. Die Zahlen geben die Seiten an. Beim einzelnen Stichwort folgen die Angaben nach steigender Seitenzahl.]}
\Sp{Abelsche} Gruppen, Erklärung 268, ausführliche Theorie 310 ff. --- Gleichungen 411 ff.

\Sp{Abfolge} bei Anordnungen von \(n\) Dingen 49.

\Sp{Ableitung} einer ganzen Funktion 28. --- einer Funktion mehrerer Variablen 39. --- einer Determinante nach einem ihrer Elemente 56.

\Sp{Adjunktion} einer Zahl zu einem Körper 358. --- mehrerer Zahlen 360 ff.

\Sp{Affekt} einer Gleichung 386, 393. ---lose Gleichungen im rationalen Körper 386 ff. ---funktion einer Gleichung 393.

\Sp{Akzessorische Irrationalität} 380.

\Sp{Algebraisch}. ---e Rechnungen 3. ---e Zahlen in bezug auf einen Körper 358. ---e Körper \(n^{\text{ten}}\) Grades 363. ---e Funktionen 389. --- lösbare Gleichungen 399, insbesondere metazyklische Gleichungen von Primzahlgrad 448 ff.

\Sp{Allgemeine Gleichung} \(n^{\text{ten}}\) Grades 389 ff., vierten Grades 393, dritten Grades 396.

\Sp{Alternierende} Gruppe 341 ff., 391, Nachweis ihrer Einfachheit 342. --- Funktion 341.

\Sp{Analytische} Sätze über ganze Funktionen 83 ff.

\Sp{Anordnungen} von \(n\) Dingen 48.

\Sp{Arithmetische Reihen} höherer Ordnung 24.

\Sp{Auffolge} bei Anordnungen von \(n\) Dingen 49.

\Sp{Auflösbare Gruppen} 300.

\Sp{Basis} einer Abelschen Gruppe 312.

\Sp{Bernoullische Näherungsmethode} zur Wurzelberechnung 245.

\Sp{Bézoutiante} einer Gleichung 180, 189 ff.

\Sp{Bézoutscher Satz} 123.

\Sp{Bilineare Formen} 150.

\Sp{Binomialkoeffizient} 19.

\Sp{Binomischer Lehrsatz} 19.

\Sp{Biquadratische} binäre Form 138 ff. --- Gleichung, deren Lösung 183 ff., 393 ff. --- Resolventen der Kreisteilungsgleichung 441.

\Sp{Budan-Fourierscher Satz} 197.

\Sp{Cardanische Formel} 178.

\Sp{Cartesischer Satz} über die Anzahl positiver Wurzeln einer Gleichung 197.

\Sp{Charaktere} einer Abelschen Gruppe 317 ff.

\Sp{Charakteristikentheorie} von Kronecker 227 ff.

\Sp{Cramerscher Satz} über Lösung linearer Gleichungen 77.

\Sp{Determinante} von \(n^{2}\) Größen 51. Geränderte ---n 59. Reziproke ---n 66. Symmetrische --- 73. --- eines Systems linearer Gleichungen 77. Funktional--- 131, 151. Hessesche --- 131, 151. --- einer bilinearen und einer quadratischen Form 150 ff.

\Sp{Differentialquotient} einer Funktion 28. --- einer Funktion mehrerer Variablen 40.

\NFolio{FR1}{464}\Sp{Differenzen} erster und höherer Ordnung einer Funktion 21 ff.

\Sp{Differenzenprodukt} von \(n\) Größen 56, 108. --- der \(n\) Wurzeln einer Gleichung 391. --- der primitiven Einheitswurzeln von Primzahlgrad 409.

\Sp{Diskriminante} einer Funktion dritten Grades 16. --- einer Funktion oder Gleichung \(n^{\text{ten}}\) Grades 110. --- der Kreisteilungsgleichung 408.

\Sp{Division} ganzer Funktionen durcheinander 7. --- durch eine lineare Funktion 8.

\Sp{Doppelverhältnis} von vier Größen 128.

\Sp{Dreigliedrige} (trinomische) \Sp{Gleichungen}, deren Lösung 260 ff.

\Sp{Durchschnitt} mehrerer Gruppen 275.

\Sp{Einfache Gruppen} 274. --- --- niederer Ordnungen, die nicht-metazyklisch sind 304 ff.

\Sp{Einförmige Funktionen} bei Permutationsgruppen 390.

\Sp{Eingrenzung} der Wurzeln einer Gleichung 194.

\Sp{Einheitscharakter} einer Abelschen Gruppe 318.

\Sp{Einheitselement} einer Gruppe 269.

\Sp{Einheitswurzel} \(n^{\text{ten}}\) Grades 399 ff. Primitive (imprimitive) \(n^{\text{te}}\) --- 400.

\Sp{Elementarteiler} 163.

\Sp{Element} einer Matrix oder Determinante 50. --- einer Gruppe 267. Einheits--- einer Gruppe 268. Inverse ---e einer Gruppe 268. Vertauschbare ---e einer Gruppe 268. Konjugierte ---e einer Gruppe 272. Isolierte ---e einer Gruppe 288. --- eines Körpers 354.

\Sp{Elimination} bei zwei Variablen 121.

\Sp{Erzeugende} Funktion einer arithmetischen Reihe der \(n^{\text{ten}}\) Ordnung 25. --- Elemente von Gruppen 272.

\Sp{Eulerscher Satz} über homogene Funktionen 41.

\Sp{Fakultät} einer ganzen Zahl 18.

\Sp{Folge, Folge-Folge, Folge-Wechsel} bei Systemen reeller Zahlen 187, 199.

\Sp{Formen}. Binäre, ternäre usw. --- 37. Binäre --- \(n^{\text{ten}}\) Grades, ihre Invariantentheorie 124 ff., speziell für kubische Formen 132, für biquadratische 138. Bilineare --- 150. Quadratische --- von \(n\) Variablen 151. Definite und indefinite --- 158. Positive und negative --- 158.

\Sp{Frobeniussche Sätze} über endliche Gruppen 295 ff.

\Sp{Funktionaldeterminante} zweier binärer Formen 131. --- von \(n\) Formen mit \(n\) Variablen 151.

\Sp{Funktion}. Ganze ---en 4. Rationale ---en 9. Echt (unecht) gebrochene rationale ---en 9. ---en von mehreren Variablen 36. Homogene ---en mehrerer Variablen 40. Symmetrische ---en 99. Symmetrische Grund---en 100. --- in einem Körper 355. Einförmige und mehrförmige ---en bei Permutationsgruppen 390. Zyklische ---en 453.

\Sp{Galoissche} Resolvente 368. ---r Körper 366. --- Gruppe einer Gleichung 372. --- Gleichungstheorie, ihre Hauptsätze 381 ff.

Gaußscher Satz über das Produkt zweier ganzer Funktionen mit rationalen Koeffizienten 6. ---scher Beweis des Hauptsatzes der Algebra 234. ---sche Summen 425.

\Sp{Geschlechter} von Elementen einer Abelschen Gruppe 325.

\Sp{Gewicht} bei symmetrischen Funktionen 103. --- der Invariante einer binären Form 128.

\Sp{Gleichberechtigte} Elemente, Teiler (Untergruppen) einer Gruppe 272 ff.

\Sp{Gleichmäßige Stetigkeit} einer Funktion in einem Bereiche 87.

\Sp{Gleichungen}. Auflösung linearer --- 77 ff. Auflösung homogener linearer --- 79 ff. Allgemeine Sätze über Auflösbarkeit der --- 84 ff. Numerische Lösung reeller --- 242 ff. --- in einem Körper 357. Normal--- 368. Imprimitive --- 374 ff. Affektlose --- 386. Allgemeine --- höherer Grade 389 ff. Metazyklische, Abelsche und zyklische --- 411. Reine --- 416. Metazyklische --- von Primzahlgrad 443 ff., ihre Lösung 456 ff.

\Sp{Grad} einer ganzen Funktion \(f(x)\) 4. --- einer Klasse von Elementen oder Teilern einer Gruppe 288. --- einer Permutationsgruppe 331.

\Sp{Graeffesche Näherungsmethode} zur Wurzelberechnung 246.

\Sp{Grundfunktionen}, symmetrische 100.

\NFolio{FR1}{465}\Sp{Gruppe}, ihre Begriffserklärung 268. Kommutative oder Abelsche --- 268. Zyklische --- 272. Isomorphe ---n 273. Einfache ---, zusammengesetzte --- 274. Komplementäre --- 276. Homomorphe ---n 277 ff. Metazyklische --- 284. Auflösbare --- 300. Permutations---n, allgemeine Theorie 329 ff. Symmetrische --- 331. Transitive, intransitive --- 332. Primitive, imprimitive --- 337. Alternierende --- 341. --- der Transformationen eines Galoisschen Körpers in sich 371. Galoissche --- einer Gleichung 372. Kongruenz--- \(p^{\text{ter}}\) Stufe 444.

\Sp{Harriotscher Satz} über die Anzahl positiver Wurzeln einer Gleichung 197.

\Sp{Hauptgeschlecht} von Elementen einer Abelschen Gruppe 325.

\Sp{Hauptglied} einer Determinante 51.

\Sp{Hauptminoren} einer Determinante 52.

\Sp{Hauptsatz} über Reduzibilität der ganzen Funktionen \(f(x,\penalty300  y,\penalty300  z,\penalty300  \cdots)\) 44. --- der Algebra 84, sein Beweis 90 ff. --- über symmetrische Funktionen 107. --- der Galoisschen Theorie 383.

\Sp{Hermitesche} Behandlung der Tschirnhaustransformation 166. --- Sätze über Wurzelanzahlen in Intervallen 219.

\Sp{Hessesche Determinante} (oder Form) einer binären Form 131, einer quadratischen Form von \(n\) Variablen 151.

\Sp{Homogene} Funktionen 40. --- Variable im binären Gebiete 124.

\Sp{Homomorphismus} von Gruppen 277 ff.

\Sp{Höhe} des Affektes einer Gleichung 386.

\Sp{Hurwitzsche Sätze} über Wurzelanzahlen in Intervallen und Bereichen 225 ff., 235 ff.

\Sp{Ikosaedergruppe} 266, 307 ff., als Permutationsgruppe 308, 345.

\Sp{Imprimitive} Gruppen 337. --- Zahlen eines algebraischen Körpers 364. --- algebraische Körper 365. --- Gleichungen 374 ff. --- Einheitswurzeln \(n^{\text{ten}}\) Grades 401.

\Sp{Index} des Teilers einer Gruppe 271. ---reihe einer Gruppe 280. --- einer Zahl bezüglich einer primitiven Kongruenzwurzel 429.

\Sp{Interpolation} mittels ganzer Funktionen 20. ---sformel von Lagrange 31.

\Sp{Intransitive} Gruppen 332.

\Sp{Invariante} einer binären Form 127. Absolute --- 128. Irrationale --- einer binären Form 128. Simultane ---n mehrerer Formen 128. ---n der binären kubischen Form 132 ff., der binären biquadratischen Form 138 ff. ---n einer Abelschen Gruppe 314 ff.

\Sp{Inverse Elemente} einer Gruppe 268.

\Sp{Inversion} bei Permutationen 49.

\Sp{Irrationale} Zahlen 2. --- Invarianten 128. --- Resolvente der kubischen Gleichung 398.

\Sp{Irrationalität} 380, 385. Natürliche --- einer Gleichung 380, 385, akzessorische 380.

\Sp{Irreduzibilität} von Funktionen \(f(x, y, \cdots)\) 44. --- einer Determinante 57, einer Diskriminante 110, einer Resultante 114. --- von Funktionen oder Gleichungen in einem Körper 356. ---ssatz von Eisenstein 387. --- der Kreisteilungsgleichungen 403 ff.

\Sp{Isobare} symmetrische Funktionen 103.

\Sp{Isolierte Elemente} einer Gruppe 288.

\Sp{Isomorphismus} von Gruppen 273.

\Sp{Kanonische Gestalt} der binären kubischen Form 134, der binären biquadratischen Form 140. --- --- einer quadratischen Form von \(n\) Variablen 154 ff.

\Sp{Kettenbrüche}, Elementarsätze 248.

\Sp{Klassen} von Zahlen \(\mkern-8mu\mon{n}\) 265. --- von Elementen und Teilern einer Gruppe 288.

\Sp{Kogrediente} Variablenreihen 126, 151.

\Sp{Kommutative Gruppe} 268.

\Sp{Kommutator} zweier Gruppenelemente 289. ---gruppe 290.

\Sp{Komplementäre Gruppe} 276.

\Sp{Komplement} eines Minors einer Determinante 54, 58. --- eines Normalteilers einer Gruppe 276.

\Sp{Kompositionsreihe} einer Gruppe 280. --- der symmetrischen Gruppe 343.

\Sp{Kongruenz} bezüglich eines Zahlmoduls 265.

\Sp{Kongruenzgruppe} \(p^{\text{ter}}\) Stufe 444.

\NFolio{FR1}{466}\Sp{Konjugierte} Teiler einer Gruppe 273. --- algebraische Zahlen 358, 363. --- algebraische Körper 363.

\Sp{Kovariante} einer binären Form 129. Simultane --- mehrerer Formen 129. ---n der binären kubischen Form 132 ff., der binären biquadratischen Form 144 ff.

\Sp{Körper} (Zahlkörper), allgemeine Erklärung 354. Rationaler --- 354. Algebraischer --- 359. Konjugierte algebraische --- 363. Primitive, imprimitive --- 365. Galoisscher ---, Normal--- 366.

\Sp{Kreisteilungsgleichung} 399. Reduzibele --- \(n^{\text{ten}}\) Grades 400, irreduzibele 401. Resolventen der --- 418 ff., 424, 438. Lösung der ---en 435 ff., für den \(17^{\text{ten}}\) Grad 437.

\Sp{Kubische} binäre Formen \(f(x, y)\) 132. --- Gleichungen, trigonometrische Lösung 258. Lösung der allgemeinen ---n Gleichung 396. --- Resolventen der Kreisteilungsgleichung 438.

\Sp{Kugelfunktionen} von Legendre 211.

\Sp{Lagrangesche} Interpolationsformel 31. --- Näherungsmethode zur Wurzelberechnung 251. ---r Satz 379, 391. --- Solventen 398, 413, der Kreisteilungsgleichung 429, bei den \(\nu\)-gliedrigen Perioden der Einheitswurzeln 433. --- Solventen bei metazyklischen Gleichungen von Primzahlgrad 451 ff.

\Sp{Laguerresche Näherungsmethode} zur Wurzelberechnung 252.

\Sp{Laplacescher Satz} über Determinanten 59.

\Sp{Legendresche} Polynome 211. ---s Zeichen 329, 410.

\Sp{Linear-abhängige} (unabhängige) Größensysteme 70. --- --- Funktionen 72.

\Sp{Lineare} Gleichungen, deren Lösung 77 ff. --- Faktoren einer ganzen Funktion \(n^{\text{ten}}\) Grades 85. --- Substitutionen (Transformationen) bei einer Variablen 124, bei \(n\) Variablen 148 ff.

\Sp{Matrix} von \(m\cdot n\) Größen 50. Zeilen und Spalten einer --- 50. Symmetrische --- 73.

\Sp{Matrizenalgebra} 61.

\Sp{Mehrförmige Funktionen} bei Permutationsgruppen 390.

\Sp{Metazyklische} Gruppe 284. --- Gleichungen 411, von Primzahlgrad 443 ff., ihre Lösung 456 ff. --- Kongruenzgruppe \(p^{\text{ter}}\) Stufe 444. Reelle --- Gleichungen von Primzahlgrad 460.

\Sp{Minor} einer Determinante 52. Haupt---en 52. Konjugierte ---en 52.

\Sp{Multiplikationsregel} der Matrizen 61, der Determinanten 63.

\Sp{Natürliche Irrationalität} 380, 385.

\Sp{Näherungsmethode} zur Wurzelberechnung von Newton 242, von Bernoulli und Graeffe 245, von Lagrange 248, von Laguerre 252.

\Sp{Nebengruppen} 270. Inverse --- 271.

\Sp{Newtonsche} Formeln über Potenzsummen und symmetrische Grundfunktionen 102. --- Näherungsmethode zur Wurzelberechnung 242.

\Sp{Newton-Sylvesterscher Satz} über die Anzahl reeller Wurzeln in einem Intervalle 202 ff.

\Sp{Normalgleichung}, Begriffserklärung 368.

\Sp{Normalisator} eines Gruppenteilers 289.

\Sp{Normalkörper}, Begriffserklärung 366.

\Sp{Normalteiler} einer Gruppe 274. Größter --- 278.

\Sp{Oktaedergruppe} 335, als Permutationsgruppe vierten Grades 336.

\Sp{Ordnung} einer Determinante 51. --- einer symmetrischen \(S\)-Funktion 100. --- einer Gruppe 268.

\Sp{Partialbruchzerlegung} einer rationalen Funktion 32, bei mehrfachen Linearfaktoren des Nenners 34.

\Sp{Partialresolvente} einer Gleichung 382.

\Sp{Periode} eines Gruppenelementes 272. Mehrgliedrige ---n aus Einheitswurzeln 419 ff., beim \(13^{\text{ten}}\) Grade 422 ff.

\Sp{Permutation} von \(n\) Dingen 48. Identische --- 48. Gerade und ungerade ---en 49, 340. ---sgruppen 329 ff. Zyklische --- 331. ---en der ersten und der zweiten Art 340.

\Sp{Polare} einer Form von \(m\) Variablen 41, bei binären Formen 130.

\Sp{Polynomialkoeffizienten} 27.

\Sp{Polynomischer Lehrsatz} 26.

\Sp{Potenzsummen} von \(n\) Größen 101.

\NFolio{FR1}{467}\Sp{Primitive} Funktionen 5. --- Wurzeln (Kongruenzwurzeln) einer Primzahl oder zusammengesetzten Zahl 327. --- Gruppen 337. --- Zahlen eines algebraischen Körpers 364. --- algebraische Körper 365. --- \(n^{\text{te}}\) Einheitswurzel 400.

\Sp{Produkt} zweier Matrizen 61, zweier Determinanten 62. Symbolisches --- zweier Elemente einer Gruppe 268.

\Sp{Rang} einer Matrix 52. --- einer Determinante 52. --- einer quadratischen und einer bilinearen Form 153.

\Sp{Rational-bekannte} Größen 368.

\Sp{Rationale} Zahlen, Rechnungen, Brüche, Punkte 2. --- Funktionen 9, 34 ff. ---r Körper 354. --- Resolventen einer Gleichung 381 ff.

\Sp{Rationalitätsbereich} 355.

\Sp{Ränderung} einer Determinante 59.

\Sp{Realität} der Wurzeln bei reellen Gleichungen niederen Grades 186 ff., allgemein 189 ff., bei metazyklischen Gleichungen von Primzahlgrad 451, 460 ff.

\Sp{Reduzibilität} von Funktionen \(f(x, y, \cdots)\) 44. --- von Funktionen oder Gleichungen in einem Körper 356.

\Sp{Reihe der Zusammensetzung} einer Gruppe 280.

\Sp{Reine Gleichungen} 416.

\Sp{Resolvente}. Tschirnhaus--- 164. Galoissche ---n 368. Rationale ---n einer Gleichung 381 ff. Total---, Partial--- einer Gleichung 382. ---n der Kreisteilungsgleichung 418 ff., quadratische 424 ff., kubische und biquadratische 438 ff.

\Sp{Resultante} zweier Funktionen zweiten Grades 16, zweier Funktionen beliebigen Grades 113 ff.

\Sp{Reziproke} einer Determinante 66. --- Gruppen innerhalb Abelscher Gruppen 322.

\Sp{Rollescher Satz} 204, in invarianter Gestalt 207 ff.

\Sp{Säkulargleichung} 213.

\Sp{Schnitt} nach Dedekind 2.

\Sp{Signatur} einer reellen quadratischen Form 191.

\Sp{Solvente} von Lagrange bei kubischen Gleichungen 398, 413, bei der Kreisteilungsgleichung 429, bei den \(\nu\)-gliedrigen Perioden der Einheitswurzeln 433.

\Sp{Spalten} einer Matrix oder einer Determinante 50. ---index 51.

\Sp{Stetigkeit} von Zahlensystemen 3. --- der ganzen Funktionen 87. --- der Wurzeln einer Gleichung 93.

\Sp{Sturmsche Ketten} 211.

\Sp{Sturmscher Satz} 211.

\Sp{Substitutionen}, lineare bei einer oder zwei Variablen 124, bei \(n\) Variablen 148 ff. Singuläre (nicht-singuläre) --- 149. Lineare --- in Gestalt von Kongruenzen \(\mkern-8mu\mon{p}\) 444 ff.

\Sp{Sylowsche Sätze} über endliche Gruppen 291 ff.

Sylvesterscher Determinantensatz 68.

\Sp{Symmetrische} Matrizen und Determinanten 73. --- Funktionen 99. --- \(S\)-Funktionen 99. --- Grundfunktionen 100.

\Sp{Systeme} der Intransitivität 332, der Imprimitivität 337.

\Sp{Taylorsche Formel} für eine Funktion \(f(x)\) 29, für eine Funktion mehrerer Variablen 40.

\Sp{Teilbarkeit} der ganzen Funktionen 10.

\Sp{Teiler} einer imprimitiven ganzen ganzzahligen Funktion 6. Größter gemeinsamer --- zweier ganzer Funktionen 11, seine Berechnung 13, als Determinante dargestellt 120. --- einer Gruppe 270. Echter --- einer Gruppe 270. Konjugierte --- einer Gruppe 273. Normal--- einer Gruppe 274. --- eines Körpers 354. Echter --- eines Körpers 354.

\Sp{Teilerfremde} (relativ prime) ganze Funktionen 11, bei mehreren Variablen 44.

\Sp{Teilnenner} eines Kettenbruchs 248.

\Sp{Tetraedergruppe}, als Permutationsgruppe vierten Grades 344.

\Sp{Totalresolvente} einer Gleichung 382.

\Sp{Transformationen}, lineare 124, bei \(n\) Variablen 148 ff. --- höheren Grades 163 ff. --- eines Galoisschen Körpers in sich 371.

\Sp{Transitive Gruppen} 332. \(k\)-fach --- --- 332.

\Sp{Transposition} bei Permutationen 49, 340.

\NFolio{FR1}{468}\Sp{Trägheitsgesetz} der quadratischen Formen 157.

\Sp{Trinomische Gleichungen} 260 ff.

\Sp{Tschirnhausresolvente} einer Gleichung 164. --- der kubischen Gleichung 175. --- in Gestalt einer Determinante 179.

\Sp{Tschirnhaustransformation} 164. Hermitesche (invariante) Gestalt der --- 166 ff.

\Sp{Unterdeterminante} 52.

\Sp{Untergruppe} 270. Ausgezeichnete --- 274.

\Sp{Ursprüngliche Funktion} 387.

\Sp{Wechsel, Wechsel-Folge, Wechsel-Wechsel} bei Systemen reeller Zahlen 187, 199.

\Sp{Wurzel} einer algebraischen Gleichung 83, ihre Stetigkeit 93.

\Sp{Zahlen}, natürliche, positive und negative 1. ---linie 1. Rationale, irrationale --- 2. Reelle, komplexe --- 3. ---ebene 3. Algebraische --- in bezug auf einen Körper 358.

\Sp{Zahlklassen} \(\mkern-8mu\mon{n}\) 265.

\Sp{Zahlkörper} s. Körper.

\Sp{Zeile} einer Matrix oder einer Determinante 50. ---nindex 51.

\Sp{Zweiseitige} Elemente einer Abelschen Gruppe 324. --- Charaktere einer Abelschen Gruppe 325.

\Sp{Zyklische} Gruppe 272. --- Permutation 331, 339 ff. --- Gleichungen 412, von Primzahlgrad 413 ff. --- Funktionen 453.

\Volume{II}{1}
\selectlanguage{german}\frenchspacing
\clearpage\AtKey{\Here-1}\BookStart{Zweiter Band\\ Ausführungen über Gleichungen niederen Grades}{II. Ausführungen über Gleichungen niederen Grades (1926)}
\UnitStart{V}{PREFACE}{Vorwort}
\Source{Braunschweig: Vieweg, 1926, pp.~III--IV}
\PaperTitle{\NFolio{FR2}{III}Vorwort.}
Einige kurze Angaben über den Gesamtplan meines Algebrawerkes findet man im Vorwort zum ersten vor zwei Jahren erschienenen Bande. Diesem Plane entsprechend behandelt der zweite nun zur Ausgabe gelangende Band die niedersten nicht mehr metazyklischen und also nicht mehr algebraisch lösbaren Gleichungen. Es handelt sich um die in den letzten sieben Jahrzehnten entstandenen Theorien der Gleichungen fünften, sechsten und siebenten Grades. Die hier gebotene Darstellung ist wesentlich durch den Grundsatz beherrscht, die das Gebiet der Algebra übersteigenden, also transzendenten Hilfsmittel der Gleichungslösung klar von dem algebraischen Teile der einzelnen Theorie zu sondern und die Notwendigkeit des transzendenten Teiles darzutun. Es ist nicht so, daß das Eingreifen der elliptischen Modulfunktionen in den Lösungsprozeß der allgemeinen Gleichung fünften Grades als eine der Algebra fremdartige, vereinzelt dastehende Entwicklung anzusehen ist. Vielmehr hat man allemal die „algebraische“ Entwicklung bis zur Formulierung des einfachsten jeweils zugrunde liegenden „Normalproblems“ zu treiben, dieses letztere dann aber durch die naturgemäß dem Normalproblem als verwandt zugehörigen automorphen Funktionen auf „transzendentem“ Wege zu lösen. Darüber hinaus habe ich der transzendenten Theorie auch schon bei der „Begründung“ der algebraischen Entwicklungen eine Rolle zugewiesen. Kein anderer Weg eröffnet uns so schnell und tief den Eingang in die algebraische Seite der einzelnen Theorie; das Beispiel der Valentinergruppe dürfte in dieser Hinsicht überzeugend wirken.

Auch beim vorliegenden zweiten Bande habe ich \Sp{Webers} Namen mit in den Titel des Buches aufgenommen. Ich darf zur Begründung dieses Vorgehens darauf hinweisen, daß der Gedankengang des letzten, zum Teil auch des vorletzten Kapitels, die beide freilich mit den übrigen Teilen des Bandes nur in loserem Zusammenhang stehen, entsprechend dem Vorbilde des Weberschen Werkes gestaltet ist. Auch \NFolio{FR2}{IV}bei einigen Erörterungen im Kapitel über die allgemeine Gleichung fünften Grades habe ich das Webersche Werk benutzen können. In den beiden ersten Abschnitten aber habe ich in ausgedehntestem Maße die Grundgedanken der algebraischen Forschungen meines verewigten Lehrers und lieben Freundes \Sp{Felix Klein} zur Geltung gebracht. Ich habe ihm während der Entstehung des vorliegenden Bandes noch über die vielfältig neuen und überraschenden Wendungen, die die Entwicklung annahm, regelmäßig Bericht erstatten können. Stets unvergessen wird mir mein letztes Zusammensein mit ihm bleiben. Bei der Rückkehr von der Darmstädter Hochschultagung im Januar 1925 durfte ich eine Stunde an seinem Krankenbette weilen und konnte ihm über den Abschluß meiner Untersuchung über die allgemeine Gleichung sechsten Grades berichten. Voll Freude und mit dem lebhaftesten Interesse nahm er meinen Bericht entgegen, und sein lebendiger Geist ließ das Siechtum des Körpers fast völlig vergessen. Es war eine glückliche Fügung meines Lebens, daß ich in jungen Jahren in Felix Klein den begeisternden Führer fand, und daß ich alle die Jahrzehnte lang ihm wissenschaftlich und persönlich so nahe treten durfte. Er ist mir stets ein leuchtendes Vorbild gewesen, und ich schließe mit dem Wunsche, daß auch dieses Buch Zeugnis von der Dankbarkeit ablegen möge, die ich stets für ihn empfunden habe.

\Sp{Bad Harzburg}, den 25. April 1926.

\Right{\textbf{Robert Fricke.}}
\selectlanguage{german}\frenchspacing
\UnitStart{E}{INTRODUCTION}{Einleitung}
\Source{Braunschweig: Vieweg, 1926, p.~1}
\PaperTitle{\NFolio{FR2}{1}Einleitung.}
Zufolge der Galoisschen Gleichungstheorie besitzt eine algebraische Gleichung mit einer Unbekannten in der \emph{Galoisschen Gruppe}, die ihr bei Zugrundelegung eines bestimmten Zahlen- oder Funktionenkörpers zukommt, ein für den Auflösungsprozeß der Gleichung wichtiges Attribut [vgl. \GoV{I}{or-f-FR1-372}{I, 372} ff.\Fn{\GoV{I}{or-f-FR1-372}{I, 372} bedeutet Bd. \GoV{I}{or-f-FR1-372}{I, S. 372}.}]. Will man demnach ein Einteilungsprinzip für die mit der Auflösung der Gleichungen im Zusammenhang stehenden Probleme aufstellen, so erscheint es richtiger, statt nach dem Grade \(n\) der Gleichung, vielmehr nach der Ordnung \(m\) der Galoisschen Gruppe \(\mathfrak{G}_{m}\) anzuordnen.

Unter dem ersten Hundert der Ordnungen \(m\) findet sich nun nach \GoV{I}{or-f-FR1-310}{I, 310} nur eine einzige Gruppe \(\mathfrak{G}_{m}\), die nicht-metazyklisch ist, nämlich die Gruppe \(\mathfrak{G}_{60}\), die durch die 60 geraden Vertauschungen von fünf Dingen gegeben ist. Diese „alternierende Permutationsgruppe fünften Grades“, auf die sich die Galoissche Gruppe der „allgemeinen Gleichung fünften Grades“ nach Adjunktion der Quadratwurzel aus der Diskriminante reduziert, ist nach \GoV{I}{or-f-FR1-308}{I, 308} mit der „Ikosaedergruppe“ \(\mathfrak{G}_{60}\) isomorph. Dieser Umstand liefert die Grundlage für die Behandlung der Gruppe \(\mathfrak{G}_{60}\) und der allgemeinen Gleichung vom fünften Grade, die im ersten Abschnitt gegeben werde. Die Darstellung wird sich nach einem ersten Kapitel über endliche Gruppen linearer Substitutionen insbesondere zu den endlichen Gruppen binärer Substitutionen wenden, wobei dann eben die Ikosaedergruppe das Hauptinteresse in Anspruch nehmen wird.

Die beiden weiter folgenden einfachen nicht-metazyklischen Gruppen sind nach \GoV{I}{or-f-FR1-310}{I, 310} eine \(\mathfrak{G}_{168}\) und eine \(\mathfrak{G}_{360}\), deren letztere als die alternierende Permutationsgruppe sechsten Grades erklärt werden kann und also zur Theorie der allgemeinen Gleichung sechsten Grades in derselben Beziehung steht, wie die Ikosaedergruppe zu derjenigen der allgemeinen Gleichung vom fünften Grade. Beide Gruppen sind als solche ternärer linearer Substitutionen darstellbar, ein Umstand, den wir im zweiten Abschnitt wieder zur Grundlage für die Behandlung der algebraischen Theorie der Gruppen \(\mathfrak{G}_{168}\) und \(\mathfrak{G}_{360}\) benutzen werden.

Der dritte Abschnitt des vorliegenden zweiten Bandes wird einigen algebraischen Problemen gewidmet sein, die der analytischen Geometrie entstammen.

\selectlanguage{german}\frenchspacing
\clearpage\VolumeStart{1.1}{Erster Abschnitt. Endliche Gruppen binärer Substitutionen und Gleichungen fünften Grades}
\UnitStart{1.1}{PART ONE, CHAPTER 1}{1.1. Einleitende Sätze über Gruppen linearer Substitutionen}
\Source{Braunschweig: Vieweg, 1926, pp.~2--23}
\PaperTitle{\NFolio{FR2}{2}Erstes Kapitel.\NL Einleitende Sätze über Gruppen linearer Substitutionen.}
\Head{\SecKey{1.1-s1}\HeadMark{1.1-h8}{§ 1. Erklärung und Zusammensetzung linearer Substitutionen}§ 1. Erklärung und Zusammensetzung linearer Substitutionen.}
Die \(n\) komplexen Variablen \(z_1\), \(z_2\), \(\cdots\), \(z_n\) sollen einer durch \(S\) zu bezeichnenden \emph{homogenen linearen Substitution}:
\[\EqKey{or-eq-9-1}\left\{\begin{aligned} z_1'&=\alpha_{11}z_1+\alpha_{12}z_2+\cdots+\alpha_{1n}z_n,\\ z_2'&=\alpha_{21}z_1+\alpha_{22}z_2+\cdots+\alpha_{2n}z_n,\\ \hdotsfor{2},\\ z_n'&=\alpha_{n1}z_1+\alpha_{n2}z_2+\cdots+\alpha_{nn}z_n \end{aligned}\right.\tag{1}\]
unterworfen werden. Die Anzahl \(n\) der Variablen heißt die „\emph{Dimension}“ der Substitution \(S\). In den niedersten Fällen \(n=1\), 2, 3 und 4 spricht man von \emph{unären}, \emph{binären}, \emph{ternären} und \emph{quaternären Substitutionen}. Die Koeffizienten \(\alpha_{ik}\) sind beliebige komplexe Zahlen, ihre durch \(\mathfrak{a}\) zu bezeichnende Matrix heißt die „\emph{Matrix}“ der Substitution \(S\) und deren Determinante \(D\) die „\emph{Determinante}“ von \(S\). Ist \(D=0\), so heißt \(S\) „\emph{singulär}“, anderenfalls „\emph{nicht-singulär}“. Ist nichts weiter gesagt, so gilt die Substitution als nicht-singulär\Fn{Ist \(D=0\), so sind nach \GoV{I}{or-f-FR1-72}{I, 72} die \(z_1'\), \(z_2'\), \(\cdots\), \(z_n'\) linear abhängig.}.

Sind nur die in der einen Diagonale der Matrix \(\mathfrak{a}\) stehenden Elemente \(\alpha_{11}\), \(\alpha_{22}\), \(\cdots\), \(\alpha_{nn}\) von 0 verschieden, hat also \(S\) die Gestalt:
\[z_1'=\alpha_{11}z_1,\quad z_2'=\alpha_{22}z_2,\quad \cdots,\quad z_n'=\alpha_{nn}z_n,\tag{2}\]
so spricht man von einer „\emph{multiplikativen Substitution}“ und nennt \(\alpha_{11}\), \(\alpha_{22}\), \(\cdots\), \(\alpha_{nn}\) die „\emph{Multiplikatoren}“ von \(S\). Sind dabei insbesondere alle Multiplikatoren einander gleich, so hat man eine „\emph{Ähnlichkeitssubstitution}“:
\[\EqKey{or-eq-10-3}z_1'=\alpha z_1,\quad z_2'=\alpha z_2,\quad \cdots,\quad z_n'=\alpha z_n.\tag{3}\] \NFolio{FR2}{3}Ist hier endlich noch \(\alpha=1\), so liegt die „\emph{identische Substitution}“ vor, die mit Rücksicht auf ihr Verhalten bei Zusammensetzung der Substitutionen durch das Symbol 1 bezeichnet wird.

Man übe jetzt auf die in \Go{or-eq-9-1}{(1)} berechneten \(z_1'\), \(z_2'\), \(\cdots\), \(z_n'\) eine zweite Substitution \(S'\) der Koeffizienten \(\alpha_{ik}'\) aus:
\[z_i''=\alpha_{i1}'z_1'+\alpha_{i2}'z_2'+\cdots+\alpha_{in}'z_n',\quad i=1, 2, \cdots, n\tag{4}\]
Dabei findet man durch Eintragen der Ausdrücke \Go{or-eq-9-1}{(1)} der \(z_k'\), daß auch die neuen Variablen \(z_1''\), \(z_2''\), \(\cdots\), \(z_n''\) mit den ursprünglichen \(z_1\), \(z_2\), \(\cdots\), \(z_n\) durch eine lineare Substitution \(S''\):
\[z_i''=\alpha_{i1}''z_1+\alpha_{i2}''z_2+\cdots+\alpha_{in}''z_n,\quad i=1, 2, \cdots, n\tag{5}\]
zusammenhängen, und zwar gilt dabei:
\[\EqKey{or-eq-11-6}\alpha_{ik}''=\alpha_{i1}'\alpha_{1k}+\alpha_{i2}'\alpha_{2k}+\cdots+\alpha_{in}'\alpha_{nk},\quad i, k=1, 2, \cdots, n\tag{6}\]

Man sagt, die Substitution \(S''\) entstehe aus \(S\) und \(S'\) durch „\emph{Zusammensetzung}“, und bezeichnet \(S''\) symbolisch als „\emph{Produkt}“ \(S'\cdot S\) von \(S\) und \(S'\), wobei wir bei Produkten von Gruppenelementen (s. \GoV{I}{or-f-FR1-267}{I, 267}) die Anordnung der Faktoren von rechts nach links zu lesen haben. Für die Matrizen \(\mathfrak{a}\), \(\mathfrak{a}'\) und \(\mathfrak{a}''\) der drei Substitutionen \(S\), \(S'\) und \(S''\) gilt das in \GoV{I}{or-f-FR1-61}{I, 61} aufgestellte Multiplikationsgesetz des Produktes \(\mathfrak{a}''=\mathfrak{a}'\cdot\mathfrak{a}\). Die Determinante \(D''\) von \(S''=S'\cdot S\) ist nach \GoV{I}{or-f-FR1-63}{I, 63} gleich dem \emph{Produkt} \(D''=D'\cdot D\) der Determinanten \(D'\) und \(D\) von \(S'\) und \(S\). Danach ist \(S''\) stets und nur dann nicht-singulär, wenn \(S\) und \(S'\) nicht-singulär sind.

Da nach \GoV{I}{or-f-FR1-62}{I, 62} für die Produkte von Matrizen das kommutative Gesetz nicht gilt, so gilt dieses Gesetz auch für Produkte von Substitutionen nicht, \emph{d. h. die Substitutionen \(S'\cdot S\) und \(S\cdot S'\) sind im allgemeinen verschieden.} Dies schließt nicht aus, daß in besonderen Fällen \(S'\cdot S=S\cdot S'\) gelten kann. Die Substitutionen \(S\) und \(S'\) heißen dann „\emph{vertauschbar}“ oder „\emph{kommutativ}“. So ist z. B. jede Substitution \Go{or-eq-9-1}{(1)} mit einer Ähnlichkeitssubstitution \Go{or-eq-10-3}{(3)} vertauschbar, da man bei beiden Anordnungen der Substitutionen \(\alpha_{ik}''=\alpha\cdot\alpha_{ik}\) als Koeffizienten erhält. Übrigens bezeichnet man alle Substitutionen, die aus einer beliebigen Substitution \(S\) durch Zusammensetzung mit Ähnlichkeitssubstitutionen hervorgehen, als mit \(S\) „\emph{ähnliche Substitutionen}“.

Die Zusammensetzung der Substitutionen ist bereits in \GoV{I}{or-f-FR1-148}{I, 148} ff. behandelt\Fn{Die einzelne Substitution \(S\) ist daselbst in derjenigen Gestalt geschrieben, die aus der hier vorgelegten Gestalt \Go{or-eq-9-1}{(1)} durch Auflösung nach \(z_1\), \(z_2\), \(\cdots\), \(z_n\) hervorgeht.}. Insbesondere ist daselbst unter (6) für mehrgliedrige symbolische Produkte von Substitutionen das „\emph{assoziative Gesetz}“:
\[S''\cdot(S'\cdot S)=(S''\cdot S')\cdot S\tag{7}\]
bewiesen.

\NFolio{FR2}{4}Ist die durch \Go{or-eq-9-1}{(1)} gegebene Substitution \(S\) nicht singulär, so sind die Gleichungen \Go{or-eq-9-1}{(1)} nach \(z_1\), \(z_2\), \(\cdots\), \(z_n\) lösbar und liefern:
\[\EqKey{or-eq-15-8}\left\{\begin{aligned} z_1&=\beta_{11}z_1'+\beta_{21}z_2'+\cdots+\beta_{n1}z_n',\\ z_2&=\beta_{12}z_1'+\beta_{22}z_2'+\cdots+\beta_{n2}z_n',\\ \hdotsfor{2},\\ z_n&=\beta_{1n}z_1'+\beta_{2n}z_2'+\cdots+\beta_{nn}z_n', \end{aligned}\right.\tag{8}\]
wo:
\[\beta_{ik}=\frac{A_{ik}}{D}\tag{9}\]
gilt und \(A_{ik}\) das Komplement des Elements \(\alpha_{ik}\) der Matrix \(\mathfrak{a}\) ist (vgl. \GoV{I}{or-f-FR1-77}{I, 77}). Die Substitution \Go{or-eq-15-8}{(8)} heißt zu \(S\) „\emph{invers}“ und wird durch \(S^{-1}\) bezeichnet; auch diese Substitution \(S^{-1}\) ist nicht-singulär, da nach \GoV{I}{or-f-FR1-66}{I, 66} ihre Determinante den Wert \(D^{-1}\) hat. Zu \(S^{-1}\) ist die ursprüngliche Substitution \(S\) wieder invers. Je zwei einander inverse Substitutionen geben, in jeder der beiden Anordnungen zusammengesetzt, stets die identische Substitution:
\[S\cdot S^{-1}=1,\quad S^{-1}\cdot S=1.\]

Zu einer aus zwei nicht-singulären Substitutionen \(S\), \(S'\) zusammengesetzten Substitution \(S'\cdot S\) invers ist die Substitution \(S^{-1}\cdot S'^{-1}\):
\[(S'\cdot S)^{-1}=S^{-1}\cdot S'^{-1}.\tag{10}\]
Nach dem assoziativen Gesetz gilt nämlich:
\[(S'\cdot S)\cdot(S^{-1}\cdot S'^{-1})=S'\cdot(S\cdot S^{-1})\cdot S'^{-1}=S'\cdot S'^{-1}=1.\]

\Head{\SecKey{1.1-s2}\HeadMark{1.1-h17}{§ 2. Pole und charakteristische Gleichung einer Substitution}§ 2. Pole und charakteristische Gleichung einer Substitution.}
Zur Erleichterung der Darstellung bedienen wir uns einer geometrischen Sprechweise, indem wir die \(z_1\), \(z_2\), \(\cdots\), \(z_n\) als homogene Koordinaten eines Raumes \(R_{n-1}\) von \((n-1)\) Dimensionen deuten\Fn{Einen anschaulichen Sinn besitzt diese Sprechweise natürlich nur für die niedersten Fälle \(n\leqq 4\) und auch da nur für reelle Werte \(z\).}. Dem einzelnen System endlicher, nicht durchweg verschwindender Werte \(z\) gehört dann ein bestimmter „Punkt“ des Raumes \(R_{n-1}\) zu, den wir symbolisch durch \((z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_n)\) bezeichnen. Die Koordinaten \(z\) des Punktes dürfen dabei noch mit einem beliebigen von 0 verschiedenen gemeinsamen Faktor \(\mu\) versehen werden, ohne daß sie aufhören, den gleichen Punkt darzustellen. Alle Wertsysteme \(z_1'\), \(z_2'\), \(\cdots\), \(z_n'\), die aus einem ersten \(z_1\), \(z_2\), \(\cdots\), \(z_n\) durch Ähnlichkeitssubstitutionen hervorgehen, stellen demnach den gleichen Punkt im \(R_{n-1}\) dar.

Eine nicht-singuläre Substitution \(S\) ordnet einem beliebigen Punkte \((z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_n)\) des \(R_{n-1}\) umkehrbar eindeutig einen Punkt \((z_1',\penalty300  z_2',\penalty300  \cdots,\penalty300  z_n')\) zu oder transformiert \((z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_n)\) in \((z_1',\penalty300  z_2',\penalty300  \cdots,\penalty300  z_n')\). Dabei werden \NFolio{FR2}{5}entsprechend der eben gegebenen Ausführung alle mit \(S\) ähnlichen Substitutionen die gleiche Zuordnung der Punkte zu Paaren darstellen.

Ein Punkt \((z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_n)\), der durch die Substitution \(S\) in sich transformiert wird, heißt ein „\emph{Fixpunkt}“ oder „\emph{Pol}“ von \(S\). Die Koordinaten \(z_1\), \(z_2\), \(\cdots\), \(z_n\) des Poles werden also durch \(S\) in \(n\) Werte \(z_1'\), \(z_2'\), \(\cdots\), \(z_n'\) transformiert, die den \(z_1\), \(z_2\), \(\cdots\), \(z_n\) abgesehen von einem gemeinsamen Faktor \(\mu\) gleich sind:
\[z_1'=\mu z_1,\quad z_2'=\mu z_2,\quad \cdots,\quad z_n'=\mu z_n.\]

Trägt man diese Werte der \(z_1'\), \(z_2'\), \(\cdots\), \(z_n'\) in den Ausdruck \Go{or-eq-9-1}{(1)}, \Go{or-f-FR2-2}{S. 2} der Substitution \(S\) ein, so folgen für die Koordinaten \(z_1\), \(z_2\), \(\cdots\), \(z_n\) des Poles die \(n\) linearen homogenen Gleichungen:
\[\EqKey{or-eq-21-1}\left\{\begin{aligned} (\alpha_{11}-\mu)z_1+\alpha_{12}z_2+\cdots+\alpha_{1n}z_n&=0,\\ \alpha_{21}z_1+(\alpha_{22}-\mu)z_2+\cdots+\alpha_{2n}z_n&=0,\\ \hdotsfor{2},\\ \alpha_{n1}z_1+\alpha_{n2}z_2+\cdots+(\alpha_{nn}-\mu)z_n&=0. \end{aligned}\right.\tag{1}\]
Umgekehrt liefert jede Lösung dieses Gleichungssystems in \(n\) nicht durchweg verschwindenden \(z_1\), \(z_2\), \(\cdots\), \(z_n\) einen Pol für \(S\).

Nach \GoV{I}{or-f-FR1-79}{I, 79} ff. gibt es stets und nur dann mindestens ein solches Lösungssystem, wenn der Rang der Determinante der \(n\) Gleichungen \Go{or-eq-21-1}{(1)} kleiner als \(n\) ist. Dann verschwindet diese Determinante
\[\EqKey{or-eq-22-2}\begin{vmatrix} \alpha_{11}-\mu, & \alpha_{12}, & \cdots, & \alpha_{1n} \\ \alpha_{21}, & \alpha_{22}-\mu, & \cdots, & \alpha_{2n} \\ \hdotsfor{4} \\ \alpha_{n1}, & \alpha_{n2}, & \cdots, & \alpha_{nn}-\mu \end{vmatrix}=0.\tag{2}\]
Die mit \((-1)^{n}\) multiplizierte linke Seite dieser Gleichung soll mit \(G(\mu)\) bezeichnet werden und liefere, nach abfallenden Potenzen von \(\mu\) entwickelt, an Stelle von \Go{or-eq-22-2}{(2)} die Gleichung:
\[\EqKey{or-eq-22-3}G(\mu)=\mu^{n}+A_1\mu^{n-1}+A_2\mu^{n-2}+\cdots+A_n=0.\tag{3}\]
Sie heißt die „\emph{charakteristische Gleichung}“ der Substitution \(S\). Indem wir auch weiter \(S\) als nicht-singulär voraussetzen, ist \(A_n\neq 0\). Die Gleichung \Go{or-eq-22-3}{(3)} hat dann \(n\) von 0 verschiedene Lösungen, die natürlich nicht alle verschieden zu sein brauchen. Hat für eine einzelne Lösung \(\mu\) die Determinante \Go{or-eq-22-2}{(2)} den Rang \(r\), so haben die Gleichungen \Go{or-eq-21-1}{(1)} nach \GoV{I}{or-f-FR1-81}{I, 81} ff. im ganzen \((n-r)\) linear-unabhängige Lösungen, in denen alle Lösungen nach den daselbst angegebenen Regeln darstellbar sind. Im einfachsten Falle \(r=n-1\) hat \(S\) einen einzigen der fraglichen Lösung \(\mu\) entsprechenden Pol.

Es soll jetzt die Wirkung einer Koordinatentransformation im \(R_{n-1}\) auf die Gestalt der Substitutionen \(S\) festgestellt werden. Die neuen \NFolio{FR2}{6}Koordinaten mögen \(\overline{z}_1\), \(\overline{z}_2\), \(\cdots\), \(\overline{z}_n\) heißen und sollen aus den alten durch die nicht-singuläre Substitution:
\[\left\{\begin{aligned} \overline{z}_1&=\tau_{11}z_1+\tau_{12}z_2+\cdots+\tau_{1n}z_n,\\ \overline{z}_2&=\tau_{21}z_1+\tau_{22}z_2+\cdots+\tau_{2n}z_n,\\ \hdotsfor{2}\\ \overline{z}_n&=\tau_{n1}z_1+\tau_{n2}z_2+\cdots+\tau_{nn}z_n \end{aligned}\right.\tag{4}\]
hervorgehen. Diese Substitution werde mit \(T\) bezeichnet, ihre Determinante habe den Wert \(\Delta\). Rechnet man nun eine beliebige Substitution \(S\) auf die neuen Koordinaten um, so gelangt man zur Substitution:
\[\overline{S}=T\cdot S\cdot T^{-1},\tag{5}\]
von der man sagt, \emph{sie gehe aus \(S\) durch Transformation mit der Substitution \(T\) hervor.} Umgekehrt wird \(\overline{S}\) durch Transformation mit \(T^{-1}\) wieder in \(S\) übergeführt. Da \(T^{-1}\) die Determinante \(\Delta^{-1}\) hat, \emph{so haben zwei ineinander transformierbare Substitutionen \(S\) und \(\overline{S}\) stets gleiche Determinanten.} Sie sind demnach immer zugleich nicht-singulär.

Weiter stellen wir die Wirkung einer Transformation von \(S\) durch eine Substitution \(T\) auf die charakteristische Gleichung von \(S\) fest. Die Koeffizienten von \(\overline{S}\) seien mit \(\overline{\alpha}_{ik}\) bezeichnet. Ihre Matrix berechnet man, indem man die Matrizen von \(T\), \(S\) und \(T^{-1}\) unter Zugrundelegung des Gesetzes \Go{or-eq-11-6}{(6)} \Go{or-f-FR2-3}{S. 3} für Substitutionenprodukte miteinander multipliziert. Eben dieselben Koeffizienten \(\overline{\alpha}_{ik}\) stellen sich dann auch bei folgender Rechnung ein: Wir multiplizieren erstlich die Determinante \(\Delta\) von \(T\) mit der auf der linken Seite von \Go{or-eq-22-2}{(2)} stehenden, durch \(D(\mu)\) zu bezeichnenden Determinante, in der wir \(\mu\) als unabhängige Variable fassen. Das Ergebnis ist:
\[\EqKey{or-eq-24-6}\Delta\cdot D(\mu)=\begin{vmatrix} \alpha_{11}'-\mu\tau_{11}, & \alpha_{12}'-\mu\tau_{12}, & \cdots, & \alpha_{1n}'-\mu\tau_{1n} \\ \alpha_{21}'-\mu\tau_{21}, & \alpha_{22}'-\mu\tau_{22}, & \cdots, & \alpha_{2n}'-\mu\tau_{2n} \\ \hdotsfor{4} \\ \alpha_{n1}'-\mu\tau_{n1}, & \alpha_{n2}'-\mu\tau_{n2}, & \cdots, & \alpha_{nn}\Sic{1}-\mu\tau_{nn} \end{vmatrix}\tag{6}\]
unter \(\alpha_{ik}'\) die Koeffizienten der Substitution \(T\cdot S\) verstanden. Die Matrix von \(T^{-1}\) ist:
\[\EqKey{or-eq-24-7}\left\{\begin{matrix} t_{11}\cdot\Delta^{-1}, & t_{21}\cdot\Delta^{-1}, & \cdots, & t_{n1}\cdot\Delta^{-1}, \\ t_{12}\cdot\Delta^{-1}, & t_{22}\cdot\Delta^{-1}, & \cdots, & t_{n2}\cdot\Delta^{-1}, \\ \hdotsfor{4} \\ t_{1n}\cdot\Delta^{-1}, & t_{2n}\cdot\Delta^{-1}, & \cdots, & t_{nn}\cdot\Delta^{-1}, \end{matrix}\right.\tag{7}\]
wobei \(t_{ik}\) das Komplement von \(\tau_{ik}\) in der Determinante \(\Delta\) ist. Setzt man als dritten Faktor in \Go{or-eq-24-6}{(6)} die zugehörige Determinante \(\Delta^{-1}\) hinzu, so ergibt sich immer bei Benutzung der Multiplikationsregel \Go{or-eq-11-6}{(6)} \Go{or-f-FR2-3}{S. 3} und \NFolio{FR2}{7}Heranziehung der Formeln \GoV{I}{or-eq-183-2}{(2)} und \GoV{I}{or-eq-185-4}{(4)} in \GoV{I}{or-f-FR1-54}{I, 54}, angewandt auf die Determinante \(\Delta\):
\[\Delta\cdot D(\mu)\cdot\Delta^{-1}=\begin{vmatrix} \overline{\alpha}_{11}-\mu, & \overline{\alpha}_{12}, & \cdots, & \overline{\alpha}_{1n} \\ \overline{\alpha}_{21}, & \overline{\alpha}_{22}-\mu, & \cdots, & \overline{\alpha}_{2n} \\ \hdotsfor{4} \\ \overline{\alpha}_{n1}, & \overline{\alpha}_{n2}, & \cdots, & \overline{\alpha}_{nn}-\mu, \end{vmatrix}\tag{8}\]
wo in den \(\overline{\alpha}_{ik}\) die Koeffizienten der transformierten Substitution \(\overline{S}\) erreicht sind. Diese bei variablem \(\mu\) gültige Gleichung hat rechts \((-1)^{n}\overline{G}(\mu)\), wenn \(\overline{G}(\mu)=0\) die charakteristische Gleichung der transformierten Substitution ist. Links aber steht nach Forthebung von \(\Delta\) gegen \(\Delta^{-1}\) einfach \((-1)^{n}G(\mu)\). Es gilt demnach die Gleichung:
\[G(\mu)=\overline{G}(\mu)\]
in \(\mu\) identisch. Hiermit ist der folgende wichtige Satz bewiesen: \emph{Die Koeffizienten \(A_1\), \(A_2\), \(\cdots\), \(A_n\) der charakteristischen Gleichung} \Go{or-eq-22-3}{(3)} \emph{sind \(n\) „Invarianten“ der Substitution \(S\), die ihren Wert unverändert erhalten gegenüber einer Transformation von \(S\) durch irgend eine nicht-singuläre Substitution \(T\).} Für das Absolutglied, das von der Determinante der Substitution geliefert wird, war die Invarianz oben schon festgestellt.

Die \(n\) von 0 verschiedenen Wurzeln \(\mu\) der charakteristischen Gleichung unserer nicht-singulären Substitution \(S\) heißen die „\emph{Multiplikatoren}“ von \(S\) (wegen ihrer in \Go{or-1.1-s3}{§ 3} hervortretenden Bedeutung). Sie sind \(n\) „\emph{irrationale Invarianten}“ von \(S\), denen gegenüber die \(A\) als die \(n\) „\emph{rationalen Invarianten}“ der Substitution bezeichnet werden.

\Head{\SecKey{1.1-s3}\HeadMark{1.1-h26}{§ 3. Normalgestalt einer linearen Substitution}§ 3. Normalgestalt einer linearen Substitution.}
Es sei \(\mu_1\) eine erste Wurzel der charakteristischen Gleichung einer vorgelegten nicht-singulären Substitution \(S\). Man setze \(\mu_1\) für \(\mu\) in \Go{or-eq-21-1}{(1)} \Go{or-f-FR2-5}{S. 5} ein und kann dann ein System nicht durchgängig verschwindender Lösungen dieser Gleichungen angeben, die wir \(z_1=\sigma_{11}\), \(z_2=\sigma_{12}\), \(\cdots\), \(z_n=\sigma_{1n}\) nennen. Diese Zahlen sollen zu Elementen der ersten Spalte der Matrix einer durch \(T^{-1}\) zu bezeichnenden Substitution gesetzt werden, deren übrige Elemente wir so wählen, daß \(T^{-1}\) und damit auch die zugehörige inverse Substitution \(T\) nicht-singulär ausfallen. Die Matrix von \(S\cdot T^{-1}\) hat dann zufolge \Go{or-eq-21-1}{(1)} \Go{or-f-FR2-5}{S. 5} in der ersten Spalte die Elemente \(\mu_1\sigma_{11}\), \(\mu_1\sigma_{12}\), \(\cdots\), \(\mu_1\sigma_{1n}\). Andererseits hat die Substitution \(T\) in ihrer ersten Zeile als Elemente die durch die Determinante von \(T^{-1}\) geteilten Komplemente der Elemente \(\sigma_{11}\), \(\sigma_{12}\), \(\cdots\), \(\sigma_{1n}\) der ersten Spalte von \(T^{-1}\). Rechnen wir also die Matrix von \(T\cdot(S\cdot T^{-1})\) wie immer nach der Regel \Go{or-eq-11-6}{(6)} \Go{or-f-FR2-3}{S. 3} aus, so wird das erste Element nach \GoV{I}{or-eq-183-2}{(2)} in \GoV{I}{or-f-FR1-54}{I, 54} gleich \(\mu_1\). Die weiteren Zeilen von \(T\) aber liefern nach Formel \GoV{I}{or-eq-185-4}{(4)} in \GoV{I}{or-f-FR1-55}{I, 55} für die übrigen Elemente der ersten Spalte der Matrix von \(T\cdot(S\cdot T^{-1})\) durchweg \NFolio{FR2}{8}den Wert 0. Die übrigen Elemente der transformierten Substitution nennen wir wieder \(\alpha_{ik}\) und haben also für die Matrix dieser Substitution die Gestalt:
\[\EqKey{or-eq-27-1}\left\{\begin{matrix} \mu_1, & \alpha_{12}, & \alpha_{13}, & \cdots, & \alpha_{1n}, \\ 0, & \alpha_{22}, & \alpha_{23}, & \cdots, & \alpha_{2n}, \\ \hdotsfor{5} \\ 0, & \alpha_{n2}, & \alpha_{n3}, & \cdots, & \alpha_{nn}. \end{matrix}\right.\tag{1}\]

Die \((n-1)\) übrigen Multiplikatoren \(\mu_2\), \(\mu_3\), \(\cdots\), \(\mu_n\) der ursprünglichen Substitution \(S\) werden wegen der Invarianz der charakteristischen Gleichung von der Gleichung \((n-1)^{\text{ten}}\) Grades:
\[\begin{vmatrix} \alpha_{22}-\mu, & \alpha_{23}, & \cdots, & \alpha_{2n} \\ \alpha_{32}, & \alpha_{33}-\mu, & \cdots, & \alpha_{3n} \\ \hdotsfor{4} \\ \alpha_{n2}, & \alpha_{n3}, & \cdots, & \alpha_{nn}-\mu \end{vmatrix}=0\tag{2}\]
geliefert. Wir wollen dann für eine zweite Transformation eine neue nicht-singuläre Substitution \(T\) heranziehen, welche sich nur noch auf die Veränderlichen \(z_2\), \(z_3\), \(\cdots\), \(z_n\) bezieht und also insbesondere \(z_1\) unverändert läßt. Es wird somit \(T\) eine Matrix:
\[\EqKey{or-eq-28-3}\left\{\begin{matrix} 1, & 0, & 0, & \cdots, & 0, \\ 0, & \tau_{22}, & \tau_{23}, & \cdots, & \tau_{2n}, \\ \hdotsfor{5} \\ 0, & \tau_{n2}, & \tau_{n3}, & \cdots, & \tau_{nn} \end{matrix}\right.\tag{3}\]
und demnach zufolge \Go{or-eq-24-7}{(7)} \Go{or-f-FR2-6}{S. 6} die inverse Substitution \(T^{-1}\) eine solche der Gestalt:
\[\EqKey{or-eq-28-4}\left\{\begin{matrix} 1, & 0, \quad 0, & \cdots, & 0, \\ 0, & t_{22}\cdot\Delta^{-1}, & \cdots, & t_{n2}\cdot\Delta^{-1}, \\ \hdotsfor{4} \\ 0, & t_{2n}\cdot\Delta^{-1}, & \cdots, & t_{nn}\cdot\Delta^{-1} \end{matrix}\right.\tag{4}\]
haben. Heißt die durch die erste Transformation erreichte Substitution der Matrix \Go{or-eq-27-1}{(1)} gleich wieder \(S\), so erzielt man die Matrix der Substitution \(T\cdot S\cdot T^{-1}\) durch Multiplikation der Matrizen \Go{or-eq-28-4}{(4)}, \Go{or-eq-27-1}{(1)} und \Go{or-eq-28-3}{(3)}. Die Matrix von \(T\cdot S\) hat die erste Zeile und die erste Spalte mit \Go{or-eq-27-1}{(1)} gemein, und die übrigen Elemente ergeben sich durch Multiplikation der beiden \((n-1)\)-reihigen Matrizen:
\[\EqKey{or-eq-28-5}\left\{\begin{matrix} \tau_{22}, & \tau_{23}, & \cdots, & \tau_{2n}, \\ \hdotsfor{4} \\ \tau_{n2}, & \tau_{n3}, & \cdots, & \tau_{nn}, \end{matrix}\quad \begin{matrix} \alpha_{22}, & \alpha_{23}, & \cdots, & \alpha_{2n}, \\ \hdotsfor{4} \\ \alpha_{n2}, & \alpha_{n3}, & \cdots, & \alpha_{nn}. \end{matrix}\right.\tag{5}\]
Der Zusatz des Faktors \Go{or-eq-28-4}{(4)} ergibt für \((T\cdot S)\cdot T^{-1}\) eine Matrix, die mit \Go{or-eq-27-1}{(1)} in der ersten Spalte übereinstimmt, während die außerhalb der \NFolio{FR2}{9}ersten Zeile und der ersten Spalte stehenden Elemente durch Multiplikation von:
\[\begin{matrix} t_{22}\cdot\Delta^{-1}, & \cdots, & t_{n2}\cdot\Delta^{-1}, \\ \hdotsfor{3} \\ t_{2n}\cdot\Delta^{-1}, & \cdots, & t_{nn}\cdot\Delta^{-1} \end{matrix}\]
mit dem Produkt der Matrizen \Go{or-eq-28-5}{(5)} erhalten werden. Die neue Substitution hat also, abgesehen von ihrer ersten Gleichung, die nur noch auf die \(\overline{z}_2\), \(\overline{z}_3\), \(\cdots\), \(\overline{z}_n\) bezogene Gestalt:
\[\begin{aligned} \overline{z}_2'&=\overline{\alpha}_{22}\overline{z}_2+\overline{\alpha}_{23}\overline{z}_3+\cdots+\overline{\alpha}_{2n}\overline{z}_n,\\ \overline{z}_3'&=\overline{\alpha}_{32}\overline{z}_2+\overline{\alpha}_{33}\overline{z}_3+\cdots+\overline{\alpha}_{3n}\overline{z}_n,\\ \hdotsfor{2}\\ \overline{z}_n'&=\overline{\alpha}_{n2}\overline{z}_2+\overline{\alpha}_{n3}\overline{z}_3+\cdots+\overline{\alpha}_{nn}\overline{z}_n, \end{aligned}\]
die aus der von ihrer ersten Gleichung befreiten ursprünglichen Substitution \(S\) einfach durch Transformation mittels der Substitution der Dimension \((n-1)\) und der ersten Matrix \Go{or-eq-28-5}{(5)} entsteht.

Diese Transformation kann nun unter Bevorzugung eines zweiten Multiplikators \(\mu_2\) genau so vollzogen werden, wie die am Anfang des Paragraphen für \(\mu_1\) ausgeführte Transformation. Wir gelangen dabei zu einer transformierten Substitution, deren Matrix die Gestalt:
\[\EqKey{or-eq-29-6}\left\{\begin{matrix} \mu_1, & \alpha_{12}, & \alpha_{13}, & \cdots, & \alpha_{1n}, \\ 0, & \mu_2, & \alpha_{23}, & \cdots, & \alpha_{2n}, \\ 0, & 0, & \alpha_{33}, & \cdots, & \alpha_{3n}, \\ \hdotsfor{5} \\ 0, & 0, & \alpha_{n3}, & \cdots, & \alpha_{nn} \end{matrix}\right.\tag{6}\]
hat, wobei die \(\alpha\) natürlich in neuer Bedeutung gebraucht sind.

Diese Betrachtung ist entsprechend fortsetzbar. Wir transformieren drittens durch eine Substitution der Matrix:
\[\begin{matrix} 1, & 0, & 0, & \cdots, & 0, \\ 0, & 1, & 0, & \cdots, & 0, \\ 0, & 0, & \tau_{33}, & \cdots, & \tau_{3n}, \\ \hdotsfor{5} \\ 0, & 0, & \tau_{n3}, & \cdots, & \tau_{nn} \end{matrix}\]
und finden leicht, daß in der transformierten Substitution wieder dieselben beiden ersten Spalten wie in \Go{or-eq-29-6}{(6)} vorliegen, während sich die außerhalb der beiden ersten Zeilen und beiden ersten Spalten stehenden Elemente genau so berechnen, als handelte es sich um Transformation \NFolio{FR2}{10}einer Substitution der Dimension \((n-2)\). Insbesondere kann man also zu einer transformierten Substitution der folgenden Matrix gelangen:
\[\begin{matrix} \mu_1, & \alpha_{12}, & \alpha_{13}, & \alpha_{14}, & \cdots, & \alpha_{1n}, \\ 0, & \mu_2, & \alpha_{23}, & \alpha_{24}, & \cdots, & \alpha_{2n}, \\ 0, & 0, & \mu_3, & \alpha_{34}, & \cdots, & \alpha_{3n}, \\ 0, & 0, & 0, & \alpha_{44}, & \cdots, & \alpha_{4n}, \\ \hdotsfor{6} \\ 0, & 0, & 0, & \alpha_{n4}, & \cdots, & \alpha_{nn}. \end{matrix}\]

Transformiert man nacheinander mittels der Substitutionen \(T\), \(T'\), \(T''\), \(\cdots\), so läßt sich das Ergebnis auch durch eine einzige Transformation mittels \(\cdots\ T''\cdot T'\cdot T\) erzielen. Sind aber alle \(T\), \(T'\), \(T''\), \(\cdots\) nicht-singulär, so gilt dasselbe von \(\cdots\ T''\cdot T'\cdot T\). Durch Zusammenfassung gewisser \((n-1)\) Transformationen gelangen wir zu dem Satze: \emph{Die vorgelegte nicht-singuläre Substitution \(S\) kann mittels einer nicht-singulären Substitution in eine neue Gestalt der Matrix:}
\[\EqKey{or-eq-31-7}\left\{\begin{matrix} \mu_1, & \alpha_{12}, & \alpha_{13}, & \cdots, & \alpha_{1n}, \\ 0, & \mu_2, & \alpha_{23}, & \cdots, & \alpha_{2n}, \\ 0, & 0, & \mu_3, & \cdots, & \alpha_{3n}, \\ \hdotsfor{5} \\ 0, & 0, & 0, & \cdots, & \mu_n \end{matrix}\right.\tag{7}\]
\emph{transformiert werden, wo die \(\mu_1\), \(\mu_2\), \(\cdots\), \(\mu_n\) die Multiplikatoren von \(S\) in irgend einer Reihenfolge sind, und wo auf der einen Seite der Diagonale lauter Nullen stehen.}

Kommen unter den Multiplikatoren einander gleiche vor, so wollen wir die Bestimmung treffen, daß gleiche Multiplikatoren in der Diagonale der Matrix \Go{or-eq-31-7}{(7)} stets unmittelbar hintereinander angeordnet werden sollen. Sind nicht alle Multiplikatoren gleich, so läßt sich eine weitere Vereinfachung der Substitution durch Transformation erzielen. Man transformiere mittels einer Substitution \(T\) der folgenden Gestalt:
\[\EqKey{or-eq-32-8}\left\{\begin{gathered} \overline{z}_1=z_1,\quad \cdots,\quad \overline{z}_{i-1}=z_{i-1},\quad \overline{z}_i=z_i+\tau z_k,\\ \overline{z}_{i+1}=z_{i+1},\quad \cdots,\quad \overline{z}_n=z_n, \end{gathered}\right.\tag{8}\]
wobei \(k>i\) gelte. Es soll also nur die \(i^{\text{te}}\) Variable eine Änderung erfahren. Die zu \(T\) inverse Substitution \(T^{-1}\) ist:
\[\left\{\begin{gathered} z_1=\overline{z}_1,\quad \cdots,\quad z_{i-1}=\overline{z}_{i-1},\quad z_i=\overline{z}_i-\tau\overline{z}_k,\\ z_{i+1}=\overline{z}_{i+1},\quad \cdots,\quad z_n=\overline{z}_n. \end{gathered}\right.\tag{9}\]
Man stellt mittels dieser Formeln leicht direkt die Matrix der transformierten Substitution \(T\cdot S\cdot T^{-1}\) her, unter \(S\) die Substitution der Matrix \Go{or-eq-31-7}{(7)} verstanden. Es zeigt sich, daß sich gegenüber \Go{or-eq-31-7}{(7)} nur die \NFolio{FR2}{11}Elemente der \(i^{\text{ten}}\) Zeile vom \(k^{\text{ten}}\) bis zum letzten und die Elemente der \(k^{\text{ten}}\) Spalte vom ersten bis zum \(i^{\text{ten}}\) ändern. Die neuen Elemente sind:
\[\left\{\begin{matrix} \cdots, & \alpha_{1k}-\tau\alpha_{1i}, & \hdotsfor{3} \\ \cdots, & \alpha_{2k}-\tau\alpha_{2i}, & \hdotsfor{3} \\ \hdotsfor{5} \\ \cdots, & \alpha_{ik}-\tau(\mu^{i}\Sic{2}-\mu_k), & \alpha_{i,k+1}+\tau\alpha_{k,k+1}, & \cdots, & \alpha_{in}+\tau\alpha_{kn}, \\ \hdotsfor{5} \end{matrix}\right.\tag{10}\]

Falls nun \(\mu_i\neq\mu_k\) gilt, können wir die noch verfügbare Zahl \(\tau\) aus der Gleichung:
\[\alpha_{ik}-\tau(\mu_i-\mu_k)=0\]
als endliche Zahl berechnen. Die Transformation durch die Substitution \Go{or-eq-32-8}{(8)} führt zu einer neuen Gestalt unserer Substitution \(S\), in der an Stelle des bisherigen Elementes \(\alpha_{ik}\) der Wert 0 getreten ist. Dabei bleiben alle Elemente einer späteren als \(i^{\text{ten}}\) Zeile und alle Elemente einer früheren als \(k^{\text{ten}}\) Spalte unverändert. Man nehme nun an, daß die Multiplikatoren \(\mu_n\), \(\mu_{n-1}\), \(\cdots\), \(\mu_{l+1}\) einander gleich seien, während von \(\mu_l\) an neue Werte auftreten. Wir können dann hintereinander Transformationen ausführen, die nach und nach die Elemente \(\alpha_{l,l+1}\), \(\alpha_{l,t+2}\Sic{3}\), \(\cdots\), \(\alpha_{l,n}\) der \(l^{\text{ten}}\) Zeile durch 0 ersetzen. Gilt dann etwa weiter \(\mu_l=\mu_{l-1}=\mu_{l-2}=\cdots=\mu_{m+1}\), während mit \(\mu_m\) wieder ein neuer Wert einsetzt, so können wir in gleicher Weise so transformieren, daß \(\alpha_{l-1,l+1}\), \(\cdots\), \(\alpha_{l-1,n}\), sodann \(\alpha_{l-2,l+1}\), \(\cdots\), \(\alpha_{l-2,n}\) usw., endlich \(\alpha_{m+1,l+1}\), \(\cdots\), \(\alpha_{m+1,n}\) durch 0 ersetzt werden, d. h. es sind immer die letzten \((n-l)\) Elemente dieser Zeilen durch 0 ersetzt. Da aber \(\mu_m\) von allen folgenden Multiplikatoren verschieden ist, so können wir in der \(m^{\text{ten}}\) und in den voraufgehenden Zeilen sogar die letzten \((n-m)\) Elemente auf 0 transformieren. Durch Fortsetzung dieses Verfahrens gelangen wir zu der aufzustellenden Normalgestalt unserer Substitution \(S\). Da alle zur Transformation benutzten Substitutionen \(T\) nicht-singulär sind, so ergibt sich der Satz: \emph{Eine nicht singuläre Substitution \(S\) ist durch Transformation mittels einer gleichfalls nicht-singulären Substitution auf eine Normalgestalt von der Matrix} \Go{or-eq-31-7}{(7)} \emph{überführbar, in der die Multiplikatoren \(\mu\) in irgend einer Art so angeordnet sind, daß gleiche Multiplikatoren stets unmittelbar hintereinander stehen, und in der auch oberhalb der Diagonale jedes Element \(\alpha_{ik}\) verschwindet, so oft \(\mu_i\neq\mu_k\) gilt.} In der Matrix \Go{or-eq-31-7}{(7)} zeigen also die nicht verschwindenden Elemente eine treppenförmige Anordnung.

In dem gewonnenen Ergebnis ist als Spezialfall der folgende Satz enthalten: \emph{Eine nicht-singuläre Substitution \(S\) mit lauter verschiedenen (nicht-verschwindenden) Multiplikatoren \(\mu_1\), \(\mu_2\), \(\cdots\), \(\mu_n\) ist in die Gestalt:}
\[\EqKey{or-eq-34-11}z_1'=\mu_1z_1,\quad z_2'=\mu_2z_2,\quad \cdots,\quad z_n'=\mu_nz_n,\tag{11}\]
\emph{d. h. in eine „multiplikative Substitution“ transformierbar.}

\NFolio{FR2}{12}\Head{\SecKey{1.1-s4}\HeadMark{1.1-h35}{§ 4. Endliche Gruppen linearer Substitutionen}§ 4. Endliche Gruppen linearer Substitutionen.}
In \GoV{I}{or-f-FR1-268}{I, 268} sind drei charakteristische Kennzeichen dafür angegeben, daß \(m\) Elemente eine „Gruppe“ der endlichen Ordnung \(m\) bilden. Sind die Elemente insbesondere nicht-singuläre Substitutionen \(S\) der Dimension \(n\), so ist bereits das erste Kennzeichen hinreichend: \emph{Ein System von \(m\) verschiedenen nicht-singulären Substitutionen der Dimension \(n\) bildet eine Gruppe \(\mathfrak{G}_{m}\) der Ordnung \(m\), falls irgend zwei Substitutionen des Systems zusammengesetzt stets wieder eine Substitution des Systems liefern.} Das Gruppenkennzeichen II, das assoziative Gesetz betreffend, ist nach \Go{or-f-FR2-3}{S. 3} bei den linearen Substitutionen stets vorhanden. Aber auch das Kennzeichen III trifft hier immer zu. Besteht nämlich z. B. für drei Substitutionen \(S\), \(S'\) und \(S''\) des Systems die Gleichung \(S\cdot S'=S\cdot S''\), so folgt durch Zusatz des Faktors \(S^{-1}\), mag diese zu \(S\) inverse Substitution dem System angehören oder nicht, wegen des assoziativen Gesetzes:
\[S^{-1}\cdot(S\cdot S')=S^{-1}\cdot(S\cdot S''),\quad (S^{-1}\cdot S)\cdot S'=(S^{-1}\cdot S)\cdot S'',\quad S'=S''.\]

Die Substitutionen einer vorgelegten Gruppe \(\mathfrak{G}_{m}\) bezeichnen wir nun mit \(S_0=1\), \(S_1\), \(S_2\), \(\cdots\), \(S_{m-1}\), unter \(S_0\) die in der \(\mathfrak{G}_{m}\) sicher auftretende identische Substitution verstanden. Weiter aber tritt nach \GoV{I}{or-f-FR1-271}{I, 271} mit der einzelnen Substitution stets auch ihre inverse Substitution in der \(\mathfrak{G}_{m}\) auf. Transformieren wir die \(m\) Substitutionen der \(\mathfrak{G}_{m}\) zugleich durch eine und dieselbe Substitution \(T\), so bilden die \(m\) transformierten Substitutionen eine mit \(\mathfrak{G}_{m}\) isomorphe Gruppe, die wir durch \(T\cdot\mathfrak{G}_{m}\cdot T^{-1}\) bezeichnen und auch wohl einfach als eine neue Gestalt der \(\mathfrak{G}_{m}\) auffassen.

Wir transformieren nun so, daß eine beliebig aus der \(\mathfrak{G}_{m}\) herausgegriffene Substitution \(S\) die am Schluß von \Go{or-1.1-s3}{§ 3} beschriebene Normalgestalt annimmt. Dabei mag \(\cdots=\mu_{i-2}=\mu_{i-1}=\mu_i\) gelten, während von \(\mu_{i+1}\) an neue Multiplikatoren auftreten. Dann hat die Substitution \(S\) die Gestalt:
\[\cdots,\quad z_{i-1}'=\mu z_{i-1}+\alpha z_i,\quad z_i'=\mu z_i,\quad \cdots,\]
wo zur Abkürzung \(\mu\) für \(\mu_{i-1}=\mu_i\) und \(\alpha\) für \(\alpha_{i-1,i}\) gesetzt ist. Die \(\nu^{\text{te}}\) Potenz \(S^{\nu}\) von \(S\) wird also, wie man durch Induktion leicht zeigt, die Gleichungen enthalten:
\[z_{i-1}'=\mu^{\nu}z_{i-1}+\nu\mu^{\nu-1}\alpha z_i,\quad z_i'=\mu^{\nu}z_i.\]
Nun ist die Periode von \(S\) nach \GoV{I}{or-f-FR1-272}{I, 272} ein Teiler der Gruppenordnung \(m\). Versteht man unter \(\nu\) die Periode, so gilt in den letzten Gleichungen:
\[\mu^{\nu}=1,\quad \nu\mu^{\nu-1}\alpha=0.\]
Somit verschwindet \(\alpha\), und \(\mu\) ist eine \(m^{\text{te}}\) Wurzel der Einheit. Nehmen wir noch die \((i-2)^{\text{te}}\) Gleichung von \(S\) hinzu, so ist:
\[z_{i-2}'=\mu z_{i-2}+\alpha z_{i-1}+\alpha'z_i,\quad z_{i-1}'=\mu z_{i-1},\quad z_i'=\mu z_i\] \NFolio{FR2}{13}ein Ausschnitt aus \(S\), wo \(\alpha\) und \(\alpha'\) statt \(\alpha_{i-2,i-1}\) und \(\alpha_{i-2,i}\) gesetzt ist, \(S^{\nu}\) enthält somit die Gleichungen:
\[\begin{gathered} z_{i-2}'=\mu^{\nu}z_{i-2}+\nu\mu^{\nu-1}\alpha z_{i-1}+\nu\mu^{\nu-1}\alpha'z_i,\\ z_{i-1}'=\mu^{\nu}z_{i-1},\quad z_i'=\mu^{\nu}z_i. \end{gathered}\]
Wie soeben ziehen wir den Schluß, daß \(\alpha=0\), \(\alpha'=0\) gelten muß. Durch Fortsetzung der Überlegung in gleicher Art gelangt man zu dem Ergebnis: \emph{In einer endlichen Gruppe \(\mathfrak{G}_{m}\) linearer Substitutionen treten nur Substitutionen \(S\) auf, die auf die Normalgestalt gebracht „multiplikativ“ sind:}
\[\EqKey{or-eq-38-1}z_1'=\mu_1z_1,\quad z_2'=\mu_2z_2,\quad \cdots,\quad z_n'=\mu_nz_n;\tag{1}\]
\emph{die Multiplikatoren aber sind durchweg \(m^{\text{te}}\) Wurzeln der Einheit.}

In der \(\mathfrak{G}_{m}\) mögen im ganzen \(\lambda\) Ähnlichkeitssubstitutionen enthalten sein, unter ihnen die identische Substitution. Da eine Ähnlichkeitssubstitution nach \Go{or-f-FR2-3}{S. 3} mit jeder Substitution vertauschbar ist, \emph{so bilden jene \(\lambda\) Ähnlichkeitssubstitutionen einen Normalteiler \(\mathfrak{G}_{\lambda}\) von \(\mathfrak{G}_{m}\).} Die einzelne zugehörige Nebengruppe besteht jeweils aus den \(\lambda\) Substitutionen der \(\mathfrak{G}_{m}\), die mit einer unter ihnen ähnlich sind. \emph{Die Gruppe \(\mathfrak{G}_{m}\) reduziert sich demnach auf das Komplement \(\overline{\mathfrak{G}}_{\frac{m}{\lambda}}\) des Normalteilers \(\mathfrak{G}_{\lambda}\), falls man je die \(\lambda\) miteinander ähnlichen Substitutionen der \(\mathfrak{G}_{m}\) als nicht voneinander verschieden ansieht.} Ist \(\mu=e^{\frac{2i\pi}{m}\beta}\) ein in der \(\mathfrak{G}_{\lambda}\) auftretender Multiplikator, so ist dessen \(\lambda^{\text{te}}\) Potenz gleich 1, so daß \(\beta\lambda\) ein Vielfaches \(km\) von \(m\) ist. Es folgt also:
\[\mu=e^{\frac{2i\pi}{\lambda}k},\]
und da wir \(\lambda\) verschiedene Multiplikatoren dieser Art haben, so kommen alle Zahlen \(k=0,\penalty300  1,\penalty300  2,\penalty300  \cdots,\penalty300  \lambda-1\) zur Geltung. Der Teiler \(\mathfrak{G}_{\lambda}\) ist somit \emph{zyklisch} und aus der Substitution erzeugbar:
\[z_1'=e^{\frac{2i\pi}{\lambda}}z_1,\quad z_2'=e^{\frac{2i\pi}{\lambda}}z_2,\quad \cdots.\tag{2}\]

Im Falle \(n=1\) hat jede in der \(\mathfrak{G}_{m}\) enthaltene Substitution die Gestalt:
\[z'=e^{\frac{2i\pi}{m}k}z,\tag{3}\]
und da wir \(m\) verschiedene Substitutionen dieser Art haben müssen, so müssen alle Zahlen \(k=0,\penalty300  1,\penalty300  2,\penalty300  \cdots,\penalty300  m-1\) zur Geltung kommen. Es existiert also für jede natürliche Zahl \(m\) eine und nur eine Gruppe \(\mathfrak{G}_{m}\), die die zyklische Bauart besitzt. Diese Gruppen sind also noch sehr einfach; sie spielen in den folgenden Entwicklungen nur eine beiläufige Rolle.

\NFolio{FR2}{14}\Head{\SecKey{1.1-s5}\HeadMark{1.1-h41}{§ 5. Invarianten endlicher Gruppen G\_m}§ 5. Invarianten endlicher Gruppen \(\mathfrak{G}_{m}\).}
Eine \emph{Form} \(f(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_n)\), d. h. eine rationale ganze homogene Funktion mindestens ersten Grades\Fn{Formen nullten Grades, d. h. von 0 verschiedene Konstante, sollen also ausgeschlossen sein.} der \(n\) unabhängigen Variablen \(z_1\), \(z_2\), \(\cdots\), \(z_n\), die bei Ausübung der Substitutionen \(S_0=1\), \(S_1\), \(S_2\), \(\cdots\), \(S_{m-1}\) einer vorgelegten Gruppe \(\mathfrak{G}_{m}\), abgesehen von konstanten Faktoren, in sich selbst übergeht, heißt eine \emph{„Invariante“ der Gruppe \(\mathfrak{G}_{m}\)}. Sind die \(m\) konstanten Faktoren alle gleich 1, so heißt \(f\) eine „\emph{absolute}“ Invariante, anderenfalls eine „\emph{relative}“. Wir bezeichnen die den \(m\) Substitutionen \(S_0=1\), \(S_1\), \(S_2\), \(\cdots\), \(S_{m-1}\) entsprechenden Faktoren durch \(\sigma_0=1\), \(\sigma_1\), \(\sigma_2\), \(\cdots\), \(\sigma_{m-1}\) und nennen ihre Zusammenstellung das „\emph{Faktorensystem}“ der Invariante \(f\). Ist \(S_b\cdot S_a=S_c\), so gilt für die zugehörigen Faktoren \(\sigma_b\cdot\sigma_a=\sigma_c\), eine Regel, die sich sofort auf mehrgliedrige Produkte überträgt. Hieraus folgt, da der identischen Substitution der Faktor 1 entspricht, leicht der Satz: \emph{Der zu einer Substitution \(S\) gehörende Faktor \(\sigma\) einer Invariante \(f\) ist eine \(\nu^{\text{te}}\) Wurzel der Einheit, unter \(\nu\) die Periode von \(S\) verstanden.} Alle Faktoren \(\sigma\) sind demnach \(m^{\text{te}}\) Einheitswurzeln und als solche Potenzen der primitiven Einheitswurzel \(\varepsilon=e^{\frac{2i\pi}{m}}\) dieses Grades.

Weiter besteht der Satz: \emph{Alle Substitutionen der \(\mathfrak{G}_{m}\), die für eine Invariante \(f\) den Faktor 1 liefern, bilden einen Normalteiler \(\mathfrak{G}_{l}\), dessen Komplement zyklisch ist.} Es mögen im ganzen die \(l\) Substitutionen \(T_0=1\), \(T_1\), \(T_2\), \(\cdots\), \(T_{l-1}\) den Faktor 1 liefern. Mit \(T_a\) und \(T_b\) ergibt auch \(T_b\cdot T_a\) den Faktor 1, so daß die \(l\) Substitutionen \(T\) einen Teiler \(\mathfrak{G}_{l}\) der \(\mathfrak{G}_{m}\) bilden. Mit \(T\) liefert auch \(S\cdot T\cdot S^{-1}\) bei beliebigem der \(\mathfrak{G}_{m}\) entnommenen \(S\) den Faktor 1, so daß \(\mathfrak{G}_{l}\) ein Normalteiler ist. Sind \(S\) und \(S'\) beliebige Substitutionen der \(\mathfrak{G}_{m}\), so gehört zu \(S^{-1}\cdot S'^{-1}\cdot S\cdot S'\) der Faktor 1, so daß \(\mathfrak{G}_{l}\) die Kommutatorgruppe von \(\mathfrak{G}_{m}\) als Teiler enthält. Nach \GoV{I}{or-f-FR1-290}{I, 290} ist also das Komplement von \(\mathfrak{G}_{l}\) kommutativ. Die zyklische Struktur dieses Komplementes ergibt sich so: Man setze \(m\cdot l^{-1}=t\) und bilde die zu \(\mathfrak{G}_{l}\) gehörenden Nebengruppen \(\mathfrak{G}_{l}\), \(V_1\cdot\mathfrak{G}_{l}\), \(V_2\cdot\mathfrak{G}_{l}\), \(\cdots\), \(V_{t-1}\cdot\mathfrak{G}_{l}\), denen, wie man leicht zeigt, \(t\) verschiedene bei der vorliegenden Invariante \(f\) überhaupt auftretende Faktoren:
\[\EqKey{or-eq-43-1}\sigma_0=1,\quad \sigma_1=\varepsilon^{k_1},\quad \sigma_2=\varepsilon^{k_2},\quad \cdots,\quad \sigma_{t-1}=\varepsilon^{k_{t-1}}\tag{1}\]
entsprechen. Die Faktoren (und damit die Nebengruppen) seien so geordnet, daß die Zahlen \(k\), die dem Intervall \(0<k<m\) angehören mögen, nach steigender Größe aufeinander folgen. Da inverse Substitutionen reziproke Multiplikatoren liefern, so kommt mit dem einzelnen \(k\) auch \((m-k)\) vor. Die Faktoren \Go{or-eq-43-1}{(1)} reproduzieren sich gegenüber Multiplikation und geben dabei eine Darstellung des Komplementes \(\overline{\mathfrak{G}}_{t}\) von \(\mathfrak{G}_{l}\). Die \(t\) Exponenten \(k_0=0\), \(k_1\), \(k_2\), \(\cdots\), \(k_{t-1}\) reproduzieren sich also \(\mkern-8mu\mon{m}\) genommen gegenüber Addition und wegen des Auftretens von \NFolio{FR2}{15}\((m-k)\) mit \(k\) auch gegenüber Subtraktion. Es kommen somit jedenfalls auch die Vielfachen \(k_1\), \(2k_1\), \(3k_1\), \(4k_1\), \(\cdots\) des kleinsten positiven Exponenten \(k_1\) vor. Träte aber zwischen zwei aufeinander folgenden unter diesen Vielfachen noch ein weiterer Exponent \(k\) auf, so gäbe es zufolge der voraufgehenden Ausführungen auch noch einen zwischen 0 und \(k_1\) gelegenen, so daß \(k_1\) nicht der kleinste positive Exponent wäre. Also sind die \(k\) einfach die Vielfachen von \(k_1\), womit die zyklische Bauart von \(\overline{\mathfrak{G}}_{t}\) deutlich ist. Das System \Go{or-eq-43-1}{(1)} der Faktoren aber lautet:
\[\EqKey{or-eq-43-2}\sigma_0=1,\quad \sigma_1=\varepsilon^{l},\quad \sigma_2=\varepsilon^{2l},\quad \cdots,\quad \sigma_{t-1}=\varepsilon^{(t-1)l}.\tag{2}\]

Ist andererseits \(\mathfrak{G}_{l}\) ein beliebiger Normalteiler von \(\mathfrak{G}_{m}\) mit zyklischem Komplemente \(\overline{\mathfrak{G}}_{\frac{m}{l}}=\overline{\mathfrak{G}}_{t}\), so ist nach \GoV{I}{or-f-FR1-290}{I, 290} in \(\mathfrak{G}_{l}\) die Kommutatorgruppe von \(\mathfrak{G}_{m}\) enthalten. Das System der \(t\) Einheitswurzeln des Grades \(t\), wie es ja auch in \Go{or-eq-43-2}{(2)} vorliegt, heiße dann ein „\emph{theoretisch mögliches Faktorensystem}“. Auf die Frage, inwieweit zu irgend einem solchen Faktorensystem Invarianten wirklich vorkommen, gehen wir unten ein.

Entsprechend der Erklärung in \GoV{I}{or-f-FR1-129}{I, 129} fassen wir den Begriff einer Kovariante bei \(n\) Variablen. Eine Form \(K(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_n)\) heißt eine Kovariante irgend einer gegebenen Form \(f(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_n)\), wenn \(K\) in den Koeffizienten von \(f\) rational, ganz und homogen aufgebaut ist, und wenn \(K\) bei Ausübung irgend einer nicht-singulären Substitution\Fn{Von der Gruppe \(\mathfrak{G}_{m}\) ist hier zunächst nicht die Rede.}, abgesehen von einer ganzzahligen Potenz der Substitutionsdeterminante als Faktor, in den gleichgebauten Ausdruck \(K'(z_1',\penalty300  z_2',\penalty300  \cdots,\penalty300  z_n')\) der transformierten \(z\) und der Koeffizienten der transformierten Form \(f'(z_1',\penalty300  z_2',\penalty300  \cdots,\penalty300  z_n')\) übergeht. Ist nun \(f\) wieder eine Invariante unserer \(\mathfrak{G}_{m}\), und werden zur Transformation nur noch Substitutionen \(S\) der \(\mathfrak{G}_{m}\) zugelassen, so sind in jedem Falle die Koeffizienten der transformierten Form \(f'(z_1',\penalty300  z_2',\penalty300  \cdots,\penalty300  z_n')\) bis auf einen gemeinsamen Faktor \(\mu\) gleich den ursprünglichen Koeffizienten. Also hat auch \(K'(z_1',\penalty300  z_2',\penalty300  \cdots,\penalty300  z_n')\) nach Absonderung einer in allen Gliedern als gemeinsamer Faktor auftretenden Potenz von \(\mu\) wieder die Koeffizienten von \(K(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_n)\). \emph{Durch Bildung von Kovarianten für irgend eine schon gewonnene Invariante \(f\) von \(\mathfrak{G}_{m}\) findet man demnach neue Invarianten dieser Gruppe.}

\Head{\SecKey{1.1-s6}\HeadMark{1.1-h46}{§ 6. Existenz und Darstellung der Invarianten einer G\_m}§ 6. Existenz und Darstellung der Invarianten einer \(\mathfrak{G}_{m}\).}
Zur Herstellung von Invarianten für eine vorgelegte Gruppe \(\mathfrak{G}_{m}\) linearer Substitutionen der \(n\) unabhängigen Variablen \(z_1\), \(z_2\), \(\cdots\), \(z_n\) bilde man irgend eine lineare Form:
\[\EqKey{or-eq-47-1}\varphi(z)=c_1z_1+c_2z_2+\cdots+c_nz_n\tag{1}\] \NFolio{FR2}{16}und übe auf die \(z\) die \(m\) Substitutionen \(S_0=1\), \(S_1\), \(S_2\), \(\cdots\), \(S_{m-1}\) der \(\mathfrak{G}_{m}\) aus. \(S_i\) möge die \(z_1\), \(z_2\), \(\cdots\) in \(z_1^{(i)}\), \(z_2^{(i)}\), \(\cdots\) überführen, wobei also die \(z_1^{(0)}\), \(z_2^{(0)}\), \(\cdots\) einfach die \(z_1\), \(z_2\), \(\cdots\) sind. Die \(m\) Ausdrücke:
\[\EqKey{or-eq-47-2}\varphi(z^{(i)})=c_1z_1^{(i)}+c_2z_2^{(i)}+\cdots+c_nz_n^{(i)},\quad i=0, 1, 2, \cdots, m-1\tag{2}\]
sind dann vermöge der Substitutionen \(S\) der \(\mathfrak{G}_{m}\) [vgl. \Go{or-eq-9-1}{(1)} \Go{or-f-FR2-2}{S. 2}] ebenso viele lineare Formen der \(z_1\), \(z_2\), \(\cdots\), und es werden sich diese \(m\) Formen bei Ausübung irgend einer Substitution der Gruppe \(\mathfrak{G}_{m}\) nur untereinander permutieren. \emph{Ihr Produkt ist also eine Invariante der \(\mathfrak{G}_{m}\), und zwar vom \(m^{\text{ten}}\) Grade in den \(z\).}

Diese Invariante ist absolut. Jedoch kann eine Erweiterung des Ansatzes gelegentlich auch zu relativen Invarianten führen. Es sei \(S\) die erzeugende Substitution eines zyklischen Teilers \(\mathfrak{G}_{\nu}\) der Ordnung \(\nu\) von \(\mathfrak{G}_{m}\). Dann kann man durch Einführung geeigneter neuer Koordinaten \(\overline{z}_1\), \(\overline{z}_2\), \(\cdots\), \(\overline{z}_n\) die Substitution \(S\) in die Gestalt \Go{or-eq-34-11}{(11)} \Go{or-f-FR2-11}{S. 11} transformieren, wo die Multiplikatoren \(\mu\) Einheitswurzeln \(\nu^{\text{ten}}\) Grades sind. Nimmt man einen der \(n\) Ausdrücke dieser neuen Koordinaten in den \(z_1\), \(z_2\), \(\cdots\), \(z_n\) als Form \(\varphi(z)\), so ist diese Form \(\varphi(z)\) eine (relative) Invariante des Teilers \(\mathfrak{G}_{\nu}\), und die \(m\) Ausdrücke \Go{or-eq-47-2}{(2)} werden, abgesehen von konstanten Faktoren, zu je \(\nu\) einander gleich. \emph{Somit ist das Produkt der \(m\) Formen} \Go{or-eq-47-2}{(2)} \emph{in diesem Falle die \(\nu^{\text{te}}\) Potenz einer Form des Grades \(m\nu^{-1}\), die eine Invariante der \(\mathfrak{G}_{m}\) ist.} Sie bleibt nämlich gegenüber den Substitutionen der \(\mathfrak{G}_{m}\) entweder unverändert oder nimmt als Faktor eine \(\nu^{\text{te}}\) Wurzel der Einheit an. Eine relative Invariante kann natürlich nur dann vorliegen, wenn \(\mathfrak{G}_{m}\) einen Normalteiler mit zyklischem Komplement einer in \(\nu\) aufgehenden Ordnung hat.

Jedenfalls ist hiernach infolge der willkürlich wählbaren Koeffizienten \(c\) in \Go{or-eq-47-1}{(1)} \emph{die Existenz unendlich vieler absoluter Invarianten der Gruppe \(\mathfrak{G}_{m}\)} sichergestellt. Auch kann man aus bereits erhaltenen Invarianten durch Bildung rationaler ganzer Funktionen derselben, die in den \(z_1\), \(z_2\), \(\ldots\), \(z_n\) homogen sind, neue absolute Invarianten herstellen. Hierbei besteht der wichtige Satz: \emph{Die gesamten absoluten Invarianten der Gruppe \(\mathfrak{G}_{m}\) sind in einer endlichen Anzahl unter ihnen als rationale ganze Funktionen darstellbar.} Diese Aussage wird als der „Satz von der Endlichkeit des Invariantensystems“ einer Gruppe \(\mathfrak{G}_{m}\) bezeichnet, womit also nicht etwa gemeint ist, daß die \(\mathfrak{G}_{m}\) überhaupt nur endlich viele Invarianten besäße. Der erste Beweis des Satzes ist von \Sp{Hilbert} im Jahre 1890 gegeben\Fn{„Über die Theorie der algebraischen Formen“, Math. Ann. Bd. 41\Sic{4}, S. 473 ff. Vgl. hierzu auch \Sp{Weber}, Lehrb. d. Algebr. (2. Aufl.) Bd. 2, S. 231 ff.}. Einen elementaren Beweis, der zugleich eine Vertiefung des Satzes brachte, fand Frln. E. \Sp{Noether} im Jahre 1915\Fn{„Der Endlichkeitssatz der Invarianten endlicher Gruppen“, Math. Ann. Bd. 77, S. 89 ff.}. Dieser Beweis arbeitet mit der folgenden Überlegung.

\NFolio{FR2}{17}Es sei eine beliebige absolute Invariante der Gruppe \(\mathfrak{G}_{m}\):
\[\EqKey{or-eq-50-3}f(z_1, z_2, \cdots, z_n)=\sum_{\alpha, \beta, \ldots}C_{\alpha, \beta, \ldots}z_1^{\alpha}z_2^{\beta}\cdots,\quad \alpha+\beta+\cdots=r\tag{3}\]
vorgelegt, deren Grad mit \(r\) bezeichnet wird. Durch die Substitution \(S_i\) der \(\mathfrak{G}_{m}\) mögen die \(z_1\), \(z_2\), \(\cdots\), \(z_n\) in \(z_1^{(i)}\), \(z_2^{(i)}\), \(\cdots\), \(z_n^{(i)}\) übergeführt werden. Übt man auf die Gleichung \Go{or-eq-50-3}{(3)} die \((m-1)\) Substitutionen \(S_1\), \(S_2\), \(\cdots\), \(S_{m-1}\) aus und addiert die Ergebnisse zur Gleichung \Go{or-eq-50-3}{(3)}, so ergibt die Teilung der Summe durch \(m\) für die Invariante \(f\) die Darstellung:
\[f=\frac{1}{m}\sum_{\alpha, \beta, \ldots}C_{\alpha, \beta, \ldots}(z_1^{\alpha}z_2^{\beta}\cdots+z_1'^{\alpha}z_2'^{\beta}\cdots+z_1''^{\alpha}z_2''^{\beta}\cdots+\cdots).\tag{4}\]
Der rechts in der Klammer stehende Ausdruck bleibt für sich genommen bei allen Substitutionen der \(\mathfrak{G}_{m}\) unverändert. Schreiben wir somit:
\[\EqKey{or-eq-50-5}J_{\alpha, \beta, \ldots}=z_1^{\alpha}z_2^{\beta}\cdots+z_1'^{\alpha}z_2'^{\beta}\cdots+z_1''^{\alpha}\cdot z_2''^{\beta}\cdots+\cdots,\tag{5}\]
so haben wir in diesem Ausdruck eine absolute Invariante des Grades \(r\), und man kann \(f\) als lineare homogene Funktion solcher Invarianten \Go{or-eq-50-5}{(5)}:
\[\EqKey{or-eq-50-6}f=\sum_{\alpha, \beta, \ldots}\frac{1}{m}C_{\alpha, \beta, \ldots}J_{\alpha, \beta, \ldots}\tag{6}\]
darstellen\Fn{Die Frage des etwaigen identischen Verschwindens eines Ausdrucks \Go{or-eq-50-5}{(5)} braucht nicht erörtert zu werden. Da nämlich \(f\) als nicht identisch verschwindend angenommen ist, so treten in \Go{or-eq-50-6}{(6)} rechts sicher Glieder mit nicht identisch verschwindenden \(J_{\alpha, \beta, \ldots}\) auf.}. Wenn wir also für alle Invarianten \(J_{\alpha, \beta, \ldots}\) den „Endlichkeitssatz“ zeigen können, so ist dieser Satz damit allgemein bewiesen.

Man setze nun mit \(n\) unbestimmten Größen \(u_1\), \(u_2\), \(\cdots\), \(u_n\) die Summe:
\[u_1z_1+u_2z_2+\cdots+u_nz_n\]
an, die durch die \(m\) Substitutionen 1, \(S_1\), \(S_2\), \(\cdots\), \(S_{m-1}\) in die \(m\) Summen
\[\EqKey{or-eq-51-7}\left\{\begin{aligned} &u_1z_1+u_2z_2+\cdots+u_nz_n,\\ &u_1z_1'+u_2z_2'+\cdots+u_nz_n',\\ &u_1z_1''+u_2z_2''+\cdots+u_nz_n'',\\ \hdotsfor{2} \end{aligned}\right.\tag{7}\]
übergeführt wird. Die \(r^{\text{te}}\) Potenzsumme \(p_r\) der \(m\) Größen \Go{or-eq-51-7}{(7)}:
\[p_r=(u_1z_1+u_2z_2+\cdots+u_nz_n)^{r}+(u_1z_1'+u_2z_2'+\cdots+u_nz_n')^{r}+\cdots\tag{8}\]
entwickle man dadurch, daß man rechts auf die einzelne \(r^{\text{te}}\) Potenz den polynomischen Lehrsatz \GoV{I}{or-eq-95-5}{(5)} in \GoV{I}{or-f-FR1-27}{I, 27} anwendet und allemal die in den \(u\) gleichgebauten Glieder zusammenfaßt. Es ergibt sich so für \(p_r\) die Darstellung:
\[\EqKey{or-eq-51-9}p_r=\sum_{\alpha, \beta, \ldots}\binom{r}{\alpha, \beta, \ldots}J_{\alpha, \beta, \ldots}u_1^{\alpha}u_2^{\beta}\cdots,\quad r=\alpha+\beta+\cdots,\tag{9}\] \NFolio{FR2}{18}wo sich die Summe auf alle Zerlegungen der Zahl \(r\) in Summen nicht-negativer ganzer Zahlen \(\alpha\), \(\beta\), \(\cdots\) bezieht, die Klammersymbole die ganzzahligen Polynomialkoeffizienten sind und die \(J_{\alpha, \beta, \ldots}\) unsere Invarianten \Go{or-eq-50-5}{(5)} bedeuten. Dabei treten die gesamten nicht identisch verschwindenden Invarianten \Go{or-eq-50-5}{(5)} des Grades \(r\) als Koeffizienten der Entwicklung \Go{or-eq-51-9}{(9)} wirklich auf.

Nun sind die Potenzsummen \(p_{m+1}\), \(p_{m+2}\), \(\cdots\) als symmetrische Funktionen der \(m\) Größen \Go{or-eq-51-7}{(7)} rationale ganze Funktionen mit rationalen Zahlenkoeffizienten in den \(m\) symmetrischen Grundfunktionen dieser \(m\) Größen, also wegen \GoV{I}{or-xq-103-13}{(13)} in \GoV{I}{or-f-FR1-103}{I, 103} auch in den \(m\) ersten Potenzsummen \(p_1\), \(p_2\), \(\cdots\), \(p_m\) der \(m\) Größen \Go{or-eq-51-7}{(7)}:
\[p_r=G_r(p_1, p_2, \cdots, p_m),\quad r=m+1, m+2, \cdots\tag{10}\]

Diese Gleichung ist in den Größen \Go{or-eq-51-7}{(7)} und also auch in den \(z\) und \(u\) eine identische. Der rechts stehende Ausdruck ist demnach in den \(u\) homogen vom Grade \(r\) und ergebe, in bezug auf die \(u\) geordnet:
\[\EqKey{or-eq-53-11}p_r=\sum_{\alpha, \beta, \ldots}\Phi_{\alpha, \beta, \ldots}(J, J', \cdots).u_1^{\alpha}u_2^{\beta}\cdots,\quad \alpha+\beta+\cdots=r,\tag{11}\]
wo die Koeffizienten \(\Phi\) ganze Funktionen der Invarianten \Go{or-eq-50-5}{(5)} der \(m\) ersten Grade sind, deren Anzahl endlich ist. Wegen des identischen Bestehens dieser Gleichung in den \(u\) ergibt der Vergleich von \Go{or-eq-51-9}{(9)} und \Go{or-eq-53-11}{(11)} die Gleichung:
\[\EqKey{or-eq-53-12}\binom{r}{\alpha, \beta, \ldots}J_{\alpha, \beta, \ldots}=\Phi_{\alpha, \beta, \ldots}(J, J', \cdots).\tag{12}\]

Damit ist der Endlichkeitssatz bewiesen und in folgender Art vertieft: \emph{Jede absolute Invariante \(f\) der Gruppe \(\mathfrak{G}_{m}\) ist als rationale ganze Funktion der endlich vielen Invarianten} \Go{or-eq-50-5}{(5)} \emph{der ersten \(m\) Grade darstellbar, wobei insbesondere in den Darstellungen} \Go{or-eq-53-12}{(12)} \emph{nur rationale Zahlenkoeffizienten auftreten.}

Für die Darstellung relativer Invarianten \(f(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_n)\) der \(\mathfrak{G}_{m}\) ist der zweite Satz von \Go{or-1.1-s5}{§ 5}, \Go{or-f-FR2-14}{S. 14} zugrunde zu legen. Es gehöre \(f\) als absolute Invariante zum Normalteiler \(\mathfrak{G}_{l}\) des Index \(t=m\cdot l^{-1}\), und es seien \(\mathfrak{G}_{l}\), \(V_1\cdot\mathfrak{G}_{l}\), \(V_2\mathfrak{G}_{l}\), \(\cdots\) die \(t\) zugehörigen Nebengruppen, denen die Multiplikatoren 1, \(\varepsilon^{l}\), \(\varepsilon^{2l}\), \(\cdots\) wie \Go{or-f-FR2-15}{S. 15} zugehören. Setzt man \(f\) wieder in der Gestalt \Go{or-eq-50-3}{(3)} an und übt auf diese Gleichung die \(m\) Substitutionen der \(\mathfrak{G}_{m}\) aus, so bleibt die linke Seite bei den \(l\) Substitutionen der \(\mathfrak{G}_{l}\) unverändert, bei den \(l\) Substitutionen von \(V_1\cdot\mathfrak{G}_{l}\) nimmt sie den Faktor \(\varepsilon^{l}\), bei denen von \(V_2\cdot\mathfrak{G}_{l}\) den Faktor \(\varepsilon^{2l}\) usw. an. Hieraus folgt eine Darstellung:
\[\EqKey{or-eq-55-13}f=\frac{1}{m}\sum_{\alpha, \beta, \ldots}C_{\alpha, \beta, \ldots}(j_{\alpha, \beta, \ldots}+\varepsilon^{-l}j_{\alpha, \beta, \ldots}'+\varepsilon^{-2l}j_{\alpha, \beta, \ldots}''+\cdots),\tag{13}\]
wo \(j_{\alpha, \beta, \ldots}\) die Summe der Glieder ist, die aus \(z_1^{\alpha}\cdot z_2^{\beta}\cdots\) durch die Substitutionen von \(\mathfrak{G}_{l}\) hervorgehen, und die \(j_{\alpha, \beta, \ldots}'\), \(j_{\alpha, \beta, \ldots}''\), \(\cdots\) aus \(j_{\alpha, \beta, \ldots}\) durch \NFolio{FR2}{19}die Substitutionen \(V_1\), \(V_2\), \(\cdots\) entstehen. Da die \(\mathfrak{G}_{l}\) ein Normalteiler der \(\mathfrak{G}_{m}\) ist, so folgt der Satz: \emph{Die \(j_{\alpha, \beta, \ldots}\), \(j_{\alpha, \beta, \ldots}'\), \(\cdots\) sind absolute Invarianten der \(\mathfrak{G}_{l}\) und als solche rational und ganz darstellbar in einer endlichen Anzahl solcher Invarianten, deren Grade \(\leqq l\) sind; in den \(j_{\alpha, \beta, \ldots}\), \(j_{\alpha, \beta, \ldots}'\), \(j_{\alpha, \beta, \ldots}''\), \(\cdots\), die alle aus der ersten unter ihnen durch die Substitutionen 1, \(V_1\), \(V_2\), \(\cdots\) hervorgehen, ist jede relative Invariante des in Rede stehenden Faktorensystems in der Gestalt} \Go{or-eq-55-13}{(13)} \emph{darstellbar.} Auf der anderen Seite kann man in der Gestalt:
\[j_{\alpha, \beta, \ldots}+\varepsilon^{-l}j_{\alpha, \beta, \ldots}'+\varepsilon^{-2l}j_{\alpha, \beta, \ldots}''+\cdots\tag{14}\]
aus einer beliebigen absoluten Invariante \(j_{\alpha, \beta, \ldots}\) von \(\mathfrak{G}_{l}\) einen Ausdruck herstellen, der, sofern er nicht identisch verschwindet, eine relative Invariante des Faktorensystems \(\varepsilon^{0}=1\), \(\varepsilon^{l}\), \(\varepsilon^{2l}\), \(\cdots\) darstellt. Aus den Entwicklungen des nächsten Paragraphen wird hervorgehen, \emph{daß für jedes theoretisch mögliche Faktorensystem auf diese Weise relative Invarianten gebildet werden können.}

\Head{\SecKey{1.1-s7}\HeadMark{1.1-h56}{§ 7. Formenproblem einer endlichen Gruppe G\_m}§ 7. Formenproblem einer endlichen Gruppe \(\mathfrak{G}_{m}\).}
Unter den Invarianten \Go{or-eq-50-5}{(5)} \Go{or-f-FR2-17}{S. 17} der \(\mathfrak{G}_{m}\) mit Graden \(\leqq m\) denken wir uns ein System:
\[\EqKey{or-eq-57-1}J, J', J'', \cdots, J^{(p-1)}\tag{1}\]
derart ausgesucht, daß alle übrigen Invarianten rational und ganz in diesen Invarianten \Go{or-eq-57-1}{(1)} darstellbar sind, daß aber in dieser Weise keine unter den \(p\) Invarianten \Go{or-eq-57-1}{(1)} durch die übrigen dargestellt werden kann. Drücken wir alle Glieder der einzelnen Summe \Go{or-eq-50-5}{(5)} \Go{or-f-FR2-17}{S. 17} durch die ursprünglichen \(z_1\), \(z_2\), \(\cdots\), \(z_n\) mittels der Substitutionen der \(\mathfrak{G}_{m}\) aus, so erhalten wir für die \(J\) Darstellungen in \(z_1\), \(z_2\), \(\cdots\), \(z_n\) mit Koeffizienten eines Körpers, der aus dem rationalen Körper durch Adjunktion der in den Substitutionen auftretenden Koeffizienten hervorgeht. Dabei ist aber sehr wohl möglich, daß die Koeffizienten in den Darstellungen der \(J\) bereits in einem echten Teiler dieses Körpers, ja vielleicht sogar im rationalen Körper enthalten sind.

Ist \(p>n\), so bestehen zwischen den Invarianten \Go{or-eq-57-1}{(1)} \((p-n)\) algebraische Relationen:
\[\EqKey{or-eq-58-2}\left\{\begin{aligned} \Psi_1(J, J', J'', \cdots, J^{(p-1)})&=0,\\ \Psi_2(J, J', J'', \cdots, J^{(p-1)})&=0,\\ \hdotsfor{2}, \end{aligned}\right.\tag{2}\]
die man durch Elimination der \(n\) unabhängigen Variablen \(z_1\), \(z_2\), \(\cdots\), \(z_n\) aus den Darstellungen der \(p\) absoluten Invarianten in ihnen gewinnen kann, und deren Koeffizienten demselben Körper angehören wie die \NFolio{FR2}{20}Koeffizienten dieser Darstellungen. Übrigens denken wir diese Darstellungen in der Gestalt:
\[\EqKey{or-eq-58-3}\left\{\begin{aligned} J&=\psi(z_1, z_2, \cdots, z_n),\\ J'&=\psi_1(z_1, z_2, \cdots, z_n),\\ \hdotsfor{2},\\ J^{(p-1)}&=\psi_{p-1}(z_1, z_2, \cdots, z_n) \end{aligned}\right.\tag{3}\]
wirklich gegeben, wo also die \(\psi\) rationale ganze Funktionen mit Graden \(\leqq m\) in den \(z\) sind.

Hieran schließt sich das folgende von \Sp{Klein}\Fn{Man vergleiche die Abhandlungen „Über die Auflösung gewisser Gleichungen vom siebenten und achten Grade“, Math. Ann., Bd. 15 oder Ges. math. Abh., Bd. 2, S. 390 und „Zur Theorie der allgemeinen Gleichungen sechsten und siebenten Grades“, Math. Ann., Bd. 28 oder Ges. math. Abh., Bd. 2, S. 439. Siehe auch \Sp{Kleins} „Vorlesungen über das Ikosaeder und die Auflösung der Gleichungen vom fünften Grade„ (Leipzig 1884), S. 126.} aufgestellte und für seine algebraischen Schöpfungen grundlegende „Formenproblem der Gruppe \(\mathfrak{G}_{m}\)“: \emph{Es seien \(p\) die Relationen} \Go{or-eq-58-2}{(2)} \emph{befriedigende Werte der Invarianten} \Go{or-eq-57-1}{(1)} \emph{irgendwie gegeben; es sollen durch Lösung der Gleichungen} \Go{or-eq-58-3}{(3)} \emph{die gesamten zugehörigen Wertsysteme \(z_1\), \(z_2\), \(\cdots\), \(z_n\) gefunden werden.} Mit einem Wertsystem gehören natürlich immer gleich \(m\) solche, die aus jenem ersten durch die Substitutionen der \(\mathfrak{G}_{m}\) hervorgehen, zu den gegebenen \(J\), \(J'\), \(\cdots\), \(J^{(p-1)}\); denn gegenüber diesen Substitutionen sind ja die \(J\), \(J'\), \(\cdots\), \(J^{(p-1)}\) invariant. Denkt man die absoluten Invarianten variabel, so ist das Problem so zu charakterisieren: Zu dem Zahlkörper \(\mathfrak{K}\), der durch die Koeffizienten in den Ausdrücken \Go{or-eq-58-3}{(3)} rechts gegeben ist, adjungiere man die an die Relationen \Go{or-eq-58-2}{(2)} gebundenen komplexen Variablen \(J\), \(J'\), \(\cdots\), \(J^{(p-1)}\). \emph{Dann sollen die \(z_1\), \(z_2\), \(\cdots\), \(z_n\) aus} \Go{or-eq-58-3}{(3)} \emph{als in bezug auf den Körper \((\mathfrak{K},\penalty300  J,\penalty300  J',\penalty300  \cdots,\penalty300  J^{(p-1)})\) algebraische Funktionen berechnet werden.}

Zur Charakterisierung dieses Formenproblems diene zunächst seine Umformung in ein gewöhnliches Problem der Auflösung einer Gleichung. Wie \Go{or-f-FR2-17}{S. 17} setzen wir mit zunächst unbestimmten Koeffizienten \(u\) die lineare Form an:
\[\EqKey{or-eq-60-4}w=u_1z_1+u_2z_2+\cdots+u_nz_n.\tag{4}\]
Durch Ausübung einer in \Go{or-eq-9-1}{(1)} \Go{or-f-FR2-2}{S. 2} gegebenen Substitution \(S\) von \(\mathfrak{G}_{m}\) geht \(w\) über in:
\[w'=u_1z_1'+u_2z_2'+\cdots+u_nz_n'\]
oder wieder nach \(z_1\), \(z_2\), \(\cdots\), \(z_n\) geordnet in:
\[w'=u_1'z_1+u_2'z_2+\cdots+u_n'z_n,\] \NFolio{FR2}{21}wo die \(u_1'\), \(u_2'\), \(\cdots\), \(u_n'\) sich in den \(u_1\), \(u_2\), \(\cdots\), \(u_n\) durch die zu \(S\) gehörende „transponierte Substitution“ \(\overline{S}\):
\[\left\{\begin{aligned} u_1'&=\alpha_{11}u_1+\alpha_{21}u_2+\cdots+\alpha_{n1}u_n,\\ u_2'&=\alpha_{12}u_1+\alpha_{22}u_2+\cdots+\alpha_{n2}u_n,\\ \hdotsfor{2}\\ u_n'&=\alpha_{1n}u_1+\alpha_{2n}u_2+\cdots+\alpha_{nn}u_n \end{aligned}\right.\tag{5}\]
darstellen. Nun gilt von vornherein als selbstverständlich, daß keine zwei Substitutionen der \(\mathfrak{G}_{m}\), also auch keine zwei der transponierten Substitutionen identisch sind. Geht demnach die Form \Go{or-eq-60-4}{(4)} durch die Substitutionen \(S_0=1\), \(S_1\), \(S_2\), \(\cdots\) in die \(m\) Formen:
\[\EqKey{or-eq-60-6}\left\{\begin{aligned} w&=u_1z_1+u_2z_2+\cdots+u_nz_n,\\ w'&=u_1'z_1+u_2'z_2+\cdots+u_n'z_n,\\ \hdotsfor{2}\\ w^{(m-1)}&=u_1^{(m-1)}z_1+\cdots+u_n^{(m-1)}z_n \end{aligned}\right.\tag{6}\]
über, so wird die Differenz keiner zwei dieser \(m\) Formen lauter in den \(u\) identisch verschwindende Koeffizienten erhalten. Nach dem Satze in \GoV{I}{or-f-FR1-96}{I, 96} können wir demnach für die \(u\) ein System von \(n\) ganzen Zahlen in der Art eintragen, daß keine zwei der \(m\) Formen \Go{or-eq-60-6}{(6)} in den \(z\) identisch werden.

Aus den so gewonnenen durchweg verschiedenen \(m\) Formen bilden wir mittels einer Variablen \(Z\) die ganze Funktion \(m^{\text{ten}}\) Grades von \(Z\):
\[\mathfrak{G}(Z)=(Z-w)(Z-w')(Z-w'')\cdots(Z-w^{(m-1)}),\tag{7}\]
die entwickelt und gleich 0 gesetzt die Gleichung \(m^{\text{ten}}\) Grades mit den Lösungen \(w\), \(w'\), \(w''\), \(\cdots\) liefert:
\[\EqKey{or-eq-61-8}\mathfrak{G}(Z)=Z^{m}+C_1Z^{m-1}+C_2Z^{m-2}+\cdots+C_m=0.\tag{8}\]

Bei Ausübung der Substitutionen der \(\mathfrak{G}_{m}\) permutieren sich die \(m\) Formen \Go{or-eq-60-6}{(6)}, so daß ihre symmetrischen Funktionen und damit die Koeffizienten der Gleichung \Go{or-eq-61-8}{(8)} absolute Invarianten sind und sich als solche rational und ganz in den \(p\) Invarianten \Go{or-eq-57-1}{(1)} darstellen. Die Koeffizienten der linearen Formen \Go{or-eq-60-6}{(6)} gehören dem Zahlkörper an, der aus dem rationalen Körper durch Adjunktion der Substitutionskoeffizienten hervorgeht. Demnach werden auch die Koeffizienten in den Ausdrücken der \(C_1\), \(C_2\), \(\cdots\) durch die \(J\), \(J'\), \(\cdots\) diesem Körper angehören, können aber auch schon in einem echten Teiler dieses Körpers enthalten sein. Wir bezeichnen den durch die fraglichen Koeffizienten gegebenen Körper mit \(\mathfrak{K}'\) und haben damit der Gleichung \Go{or-eq-61-8}{(8)} den Körper:
\[\EqKey{or-eq-62-9}(\mathfrak{K}', J, J', \cdots, J^{(p-1)})\tag{9}\]
zugrunde zu legen.

Es besteht der Satz: \emph{Die Gleichung} \Go{or-eq-61-8}{(8)} \emph{ist im Funktionenkörper} \Go{or-eq-62-9}{(9)} \emph{irreduzibel und bleibt auch dann irreduzibel, wenn man zum Körper} \Go{or-eq-62-9}{(9)} \NFolio{FR2}{22}\emph{irgendwelche „numerische“ Irrationalitäten adjungiert.} Würde nämlich dieser Satz nicht gelten, so würde eine Gleichung:
\[\EqKey{or-eq-63-10}g(Z)=D_0Z^{l}+D_1Z^{l-1}+\cdots+D_l=0\tag{10}\]
eines Grades \(l<m\) mit Koeffizienten, die irgendwelche absolute Invarianten der \(\mathfrak{G}_{m}\) sind, angebbar sein, die durch die Form \(w\) der \(n\) unabhängigen Variablen \(z_1\), \(z_2\), \(\cdots\), \(z_n\) erfüllt würde. Die Darstellung der \(D\) durch die \(z_1\), \(z_2\), \(\cdots\), \(z_n\) und die Eintragung von \(w\) für \(Z\) würde zu einer in den \(z\) identischen Gleichung führen. Sie würde also auch gelten, wenn wir für \(z_1\), \(z_2\), \(\cdots\), \(z_n\) irgend eines der \(m\) Systeme \(z_1'\), \(z_2'\), \(\cdots\); \(z_1''\), \(z_2''\), \(\cdots\); \(\cdots\) einführten. Hierbei würden sich die Koeffizienten \(D\) nicht ändern, während \(w\) in \(w'\), \(w''\), \(\cdots\) überginge. Die Gleichung \Go{or-eq-63-10}{(10)} müßte also durch die \(m\) „verschiedenen“ Formen \(w\), \(w'\), \(w''\), \(\cdots\) erfüllt werden, d. h. es wäre \(l\geqq m\). Damit ist der Irreduzibilitätssatz bewiesen.

Man verstehe wie in \Go{or-eq-47-1}{(1)} \Go{or-f-FR2-15}{S. 15} unter \(\varphi\) eine beliebige lineare Form etwa mit rationalen Koeffizienten. Durch die Substitutionen der \(\mathfrak{G}_{m}\) gehe \(\varphi\) in \(\varphi\), \(\varphi'\), \(\cdots\), \(\varphi^{(m-1)}\) über, wo alsdann in den Koeffizienten dieser linearen Formen auch die Substitutionskoeffizienten auftreten. Wie in \GoV{I}{or-f-FR1-362}{I, 362} ff. wiederholt ausgeführt wurde, schließe man hieran den Ansatz:
\[\EqKey{or-eq-64-11}\frac{\mathfrak{G}(Z)}{Z-w}\varphi+\frac{\mathfrak{G}(Z)}{Z-w'}\varphi'+\cdots+\frac{\mathfrak{G}(Z)}{Z-w^{(m-1)}}\varphi^{(m-1)}=H(Z)\tag{11}\]
und hat in \(H(Z)\) eine Funktion \((m-1)^{\text{ten}}\) Grades, deren Koeffizienten absolute Invarianten und als solche rationale ganze Funktionen der \(J\), \(J'\), \(\cdots\) sind. Diese Koeffizienten gehören also dem Funktionenkörper \Go{or-eq-62-9}{(9)} an, zu dem nur nötigenfalls noch numerische Irrationalitäten zu adjungieren sind, die indessen dem Körper der Substitutionskoeffizienten angehören. Setzt man in \Go{or-eq-64-11}{(11)} insbesondere \(Z=w\), so folgt:
\[\varphi=\frac{H(w)}{\mathfrak{G}'(w)},\tag{12}\]
so daß die Form \(\varphi\) rational in einer ersten Lösung \(w\) der Gleichung \Go{or-eq-61-8}{(8)} darstellbar ist. Für \(\varphi\) können wir insbesondere eine einzelne Variable \(z_i\) wählen. Wir gelangen so zu dem Ergebnis: \emph{Jede der Variablen \(z_1\), \(z_2\), \(\cdots\), \(z_n\) und damit jede der Formen} \Go{or-eq-60-6}{(6)} \emph{sowie überhaupt jede rationale Funktion der \(z\) ist nach Adjunktion einer einzigen beliebig wählbaren Lösung \(w\) der Gleichung} \Go{or-eq-61-8}{(8)} \emph{zum Funktionenkörper} \Go{or-eq-62-9}{(9)} \emph{rational bekannt.} Es sind dabei freilich nötigenfalls noch \emph{numerische} Irrationalitäten zu adjungieren; für die Berechnung der \(z\) einzeln und der Formen \Go{or-eq-60-6}{(6)} genügt jedenfalls die Adjunktion der Substitutionskoeffizienten.

Aus diesen Darlegungen ergibt sich mit Benutzung der in \GoV{I}{or-f-FR1-368}{I, 368} entwickelten Grundsätze: \emph{Die im Körper} \Go{or-eq-62-9}{(9)} \emph{irreduzibele Gleichung} \Go{or-eq-61-8}{(8)} \emph{ist eine „Normalgleichung“ mit einer Galoisschen Gruppe, die mit unserer Substitutionsgruppe \(\mathfrak{G}_{m}\) isomorph ist.} In der Tat ist ja nach den nötigen \NFolio{FR2}{23}numerischen Adjunktionen in dem durch Zusatz einer Lösung der Gleichung \Go{or-eq-61-8}{(8)} zu \Go{or-eq-62-9}{(9)} gewonnenen Körper bereits der Galoissche Körper jener Gleichung gewonnen. Die \(m\) Transformationen dieses Körpers in sich, bei denen etwa \(w\) der Reihe nach in \(w\), \(w'\), \(w''\), \(\cdots\) übergeht, werden aber gerade durch unsere \(m\) Substitutionen der \(\mathfrak{G}_{m}\) geliefert.

Fassen wir die \(\mathfrak{G}_{m}\) in ihrer eigentlichen Gestalt als die Galoissche Gruppe von \Go{or-eq-61-8}{(8)}, d. h. als Permutationsgruppe der \(w\), \(w'\), \(\cdots\), und wenden die in \GoV{I}{or-f-FR1-378}{I, 378} entwickelten Prinzipien an, so können wir z. B. für einen beliebigen Normalteiler \(\mathfrak{G}_{l}\) mit zyklischem Komplement \(\overline{\mathfrak{G}}_{t}\) eine gegenüber der \(\mathfrak{G}_{l}\) invariante Funktion der \(w\), \(w'\), \(\cdots\) und also der \(z_1\), \(z_2\), \(\cdots\) bilden, die im eigentlichen Sinne der \(\mathfrak{G}_{l}\) zugehört, d. h. gegenüber der gesamten \(\mathfrak{G}_{m}\) in \(t\) durchweg verschiedene Funktionen übergeht. Von hieraus erkennt man ohne Mühe die \emph{Existenz von relativen Invarianten unserer Gruppe \(\mathfrak{G}_{m}\) für jedes theoretisch mögliche Faktorensystem} (vgl. \Go{or-f-FR2-19}{S. 19}).

Die vorstehenden allgemeinen Entwicklungen finden später ihre Einzeldurchführung an wichtigen und fruchtbaren Beispielen. Hier mögen vorerst nur noch folgende allgemeine Bemerkungen über die Bedeutung der Formenprobleme folgen. Ist bei der eben beendeten Überlegung das Formenproblem der Substitutionsgruppe \(\mathfrak{G}_{m}\) umgewandelt in die Aufgabe der Lösung der Gleichung \Go{or-eq-61-8}{(8)} mit einer zur \(\mathfrak{G}_{m}\) isomorphen Galoisschen Gruppe, so kann man umgekehrt versuchen, die Lösung einer Gleichung durch ein äquivalentes Formenproblem einer Substitutionsgruppe \(\mathfrak{G}_{m}\) zu ersetzen, die mit der Galoisschen Gruppe der Gleichung isomorph ist.

In dieser Hinsicht mag zunächst erwähnt werden, daß die Lösung der „allgemeinen“ Gleichung \(n^{\text{ten}}\) Grades (vgl. \GoV{I}{or-f-FR1-389}{I, 389}):
\[\EqKey{or-eq-68-13}z^{n}+a_1z^{n-1}+a_2z^{n-2}+\cdots+a_n=0\tag{13}\]
unmittelbar als ein Formenproblem der Dimension \(n\) aufgefaßt werden kann, wobei die „Dimension des Formenproblems“ natürlich die der Substitutionen ist. Schreiben wir die Permutationen der symmetrischen Gruppe der \(n\) Lösungen \(z_1\), \(z_2\), \(\cdots\), \(z_n\):
\[z_1'=z_{i_1},\quad z_2'=z_{i_2},\quad \cdots,\quad z_n'=z_{i_n},\]
wo \(i_1\), \(i_2\), \(\cdots\), \(i_n\) die \(n\) Indizes 1, 2, \(\cdots\), \(n\) in irgend einer Anordnung sind, so hat jene \(\mathfrak{G}_{n!}\) die Gestalt einer Substitutionsgruppe. Ein System voneinander unabhängiger Invarianten, in denen alle Invarianten dieser Gruppe (d. h. alle rationalen ganzen symmetrischen Funktionen der \(n\) Wurzeln \(z_1\), \(z_2\), \(\cdots\), \(z_n\)) rational und ganz darstellbar sind, hat man in den \(n\) symmetrischen Grundfunktionen der \(z_1\), \(z_2\), \(\cdots\), \(z_n\), die gleich den \(-a_1\), \(a_2\), \(-a_3\), \(\cdots\) sind. Die Vorlage der Gleichung \Go{or-eq-68-13}{(13)} kommt also auf die Angabe der \(n\) Werte jener Invarianten hinaus. Man sieht, daß das zugehörige Formenproblem unmittelbar die Auffindung der Gleichungswurzeln verlangt.

Ist es möglich, die Lösung einer Gleichung auf verschiedene Formenprobleme zurückzuführen, so hat man dem mit der niedrigsten Dimensionenanzahl \NFolio{FR2}{24}\(n\) den Vorzug zu geben. Dieser Auffassung entsprechend sind die Gleichungen als die einfachsten anzusehen, die auf \emph{eindimensionale Formenprobleme} oder auf solche mit \emph{unärer} Gruppe zurückführbar sind. Nach \Go{or-f-FR2-13}{S. 13} haben wir für jede Anzahl \(m\) eine und nur eine unäre Gruppe \(\mathfrak{G}_{m}\), die aus den \(m\) Substitutionen:
\[z'=e^{\frac{2i\pi}{m}k}z,\quad k=0, 1, 2, \cdots, m-1\]
besteht. Relative Invariante ist jede Potenz der einen Variablen \(z\); eine absolute Invariante ist \(z^{m}\), und jede absolute Invariante ist als Potenz von \(z^{m}\) darstellbar. Das Formenproblem fordert die Bestimmung von \(z\) bei gegebenem Werte von \(z^{m}=c\). \emph{Die eindimensionalen Formenprobleme kommen demnach einfach auf die Aufgabe der Lösung der reinen Gleichungen \(z^{m}=c\) zurück.} Hieran schließen sich als nächste Fälle die Formenprobleme der endlichen Gruppen binärer Substitutionen, zu deren Untersuchung wir uns jetzt wenden.

\selectlanguage{german}\frenchspacing
\UnitStart{1.2}{PART ONE, CHAPTER 2}{1.2. Polyedergruppen}
\Source{Braunschweig: Vieweg, 1926, pp.~24--51}
\PaperTitle{Zweites Kapitel.\NL Polyedergruppen\Fn{Die folgende Darstellung bezieht sich zwecks näherer Begründung und Weiterführung vielfach auf die Veröffentlichungen von F. \Sp{Klein} und diejenigen des \Sp{Verfassers}. Es handelt sich um folgende Werke: \Sp{Klein}, „Vorlesungen über das Ikosaeder und die Auflösung der Gleichungen vom fünften Grade“ (Leipzig 1884), zitiert durch „Ikos.“; \Sp{Klein} und \Sp{Fricke}, „Vorlesungen über die Theorie der elliptischen Modulfunktionen“, 2 Bde. (Leipzig 1890 und 1892), zitiert durch „Modulfunkt.“; \Sp{Fricke} und \Sp{Klein}, „Vorlesungen über die Theorie der automorphen Funktionen“, 2 Bde. (Leipzig 1897 und 1912), zitiert durch „Autom. Funkt.“; \Sp{Fricke}, „Die elliptischen Funktionen und ihre Anwendungen“, bisher 2 Bde. (Leipzig 1916 und 1922), zitiert durch „Ellipt. Funkt.“; \Sp{Klein}, „Gesammelte mathematische Abhandlungen“, 3 Bde. (Berlin 1921, 1922 und 1923), zitiert durch „Ges. Abh.“, stets unter Angabe der Band- und Seitenzahl. Die Entstehungszeit der Abhandlungen \Sp{Kleins} ist aus dem letzten Werke zu ersehen.}.}
\Head{\SecKey{1.2-s1}\HeadMark{1.2-h70}{§ 1. Einteilung der linearen Substitutionen einer Variablen}§ 1. Einteilung der linearen Substitutionen einer Variablen.}
Die binären nicht-singulären Substitutionen schreiben wir fortan in der Gestalt:
\[\EqKey{or-eq-71-1}z_1'=\alpha z_1+\beta z_2,\quad z_2'=\gamma z_1+\delta z_2.\tag{1}\]
In einer vorgelegten \(\mathfrak{G}_{m}\) solcher Substitutionen mögen \(\lambda\) Ähnlichkeitssubstitutionen enthalten sein, die nach \Go{or-f-FR2-13}{S. 13} einen Normalteiler \(\mathfrak{G}_{\lambda}\) bilden. Die \(\mathfrak{G}_{m}\) reduziert sich auf das zugehörige Komplement \(\overline{\mathfrak{G}}_{\frac{m}{\lambda}}\), falls man in ihr jeweils die \(\lambda\) miteinander ähnlichen Substitutionen als nicht verschieden ansieht. Diese Auffassung läßt sich in der Art sehr einfach \NFolio{FR2}{25}verwirklichen, daß man von den beiden „\emph{homogenen Variablen}“ \(z_1\), \(z_2\) zu ihrem Quotienten \(z=z_1:z_2\) übergeht und an die Stelle der homogenen binären Substitution \Go{or-eq-71-1}{(2\Sic{5})} die gebrochene lineare Substitution der einen Variablen \(z\) treten läßt:
\[\EqKey{or-eq-71-2}z'=\frac{\alpha z+\beta}{\gamma z+\delta}.\tag{2}\]
Man sagt auch, die Substitution \Go{or-eq-71-1}{(1)} sei hier in die „\emph{nicht-homogene Gestalt}“ gesetzt. In der Tat kann man in \Go{or-eq-71-2}{(2)} die vier Koeffizienten um einen beliebigen, von 0 verschiedenen gemeinsamen Faktor ändern, ohne damit die „nicht-homogene Substitution“ \Go{or-eq-71-2}{(2)} selbst wesentlich zu ändern. Allen einander ähnlichen Substitutionen entspricht demnach dieselbe Substitution \Go{or-eq-71-2}{(2)}.

Die Unbestimmtheit der Koeffizienten der einzelnen Substitution \Go{or-eq-71-2}{(2)} hebt man wenigstens teilweise dadurch fort, daß man:
\[\EqKey{or-eq-72-3}\alpha\delta-\beta\gamma=1\tag{3}\]
vorschreibt und damit, wie man sagt, die Substitution \Go{or-eq-71-2}{(2)} „\emph{unimodular}“ schreibt. Aber auch dann ist noch ein gemeinsamer Zeichenwechsel der Koeffizienten ohne wesentliche Änderung der Substitution möglich.

Sehen wir von der Substitutionsdeterminante \Go{or-eq-72-3}{(3)} des konstanten Wertes 1 ab, so hat die unimodulare Substitution \Go{or-eq-71-2}{(2)} nur noch \emph{eine rationale Invariante} (vgl. \Go{or-f-FR2-7}{S. 7}), die fortan durch \(j\) bezeichnet werden soll und gegeben ist durch:
\[j=\alpha+\delta.\tag{4}\]
Die charakteristische Gleichung \Go{or-eq-22-3}{(3)} \Go{or-f-FR2-5}{S. 5} hat die Gestalt:
\[\mu^{2}-j\mu+1=0\tag{5}\]
und ergibt für die beiden Multiplikatoren die zueinander reziproken Werte:
\[\EqKey{or-eq-73-6}\mu=\frac{1}{2}(j\pm\sqrt{j^{2}-4}).\tag{6}\]

Deutet man die komplexen Werte von \(z\) und \(z'\) in der gleichen Ebene, so wird diese durch eine einzelne Substitution \Go{or-eq-71-2}{(2)} umkehrbar eindeutig und winkeltreu auf sich selbst bezogen. Dabei treten \emph{zwei} sich selbst zugeordnete Punkte oder „\emph{Pole}“ („Fixpunkte“) der Substitution auf (vgl. \Go{or-f-FR2-5}{S. 5}), die durch die Lösungen der quadratischen Gleichung:
\[\gamma z^{2}+(\delta-\alpha)z-\beta=0\tag{7}\]
geliefert werden. Für \(\gamma\neq 0\) liegen die Pole an den endlichen Stellen:
\[\EqKey{or-eq-74-8}z=\frac{1}{2\gamma}(\alpha-\delta\pm\sqrt{j^{2}-4}),\tag{8}\]
für \(\gamma=0\), \(\alpha\neq\delta\) ist nur ein Pol im Endlichen, und zwar bei:
\[z=\frac{\beta}{\delta-\alpha}\tag{9}\] \NFolio{FR2}{26}gelegen, während der andere im Punkte \(z=\infty\) liegt, und endlich für \(\gamma=0\), \(\alpha=\delta\), \(\beta\neq 0\) fallen beide Pole im Punkte \(z=\infty\) zusammen.

Eine Klasseneinteilung der Substitutionen \Go{or-eq-71-2}{(2)}, deren Zweckmäßigkeit aus den folgenden Entwicklungen hervorgehen wird, hat \Sp{Klein}\Fn{Vgl. „Ges. Abh.“ III, 25 und 661 und etwa „Autom. Funkt.“ I, 7 ff.} durchgeführt. Die unimodulare Substitution heißt „\emph{loxodromisch}“, falls ihre Invariante \(j\) nicht reell ist; die Substitutionen mit reellen Invarianten aber werden in die drei Klassen der „\emph{elliptischen}“, der „\emph{parabolischen}“ und der „\emph{hyperbolischen Substitutionen}“ eingeteilt, je nachdem für die reelle Invariante \(j\) die Bedingung \(|j|<2\), \(|j|=2\) oder \(|j|>2\) zutrifft. Die identische Substitution, die \(|j|=2\) und natürlich reelles \(j\) hat, soll jedoch für sich stehen, d. h. nicht etwa den parabolischen Substitutionen zugerechnet werden. Aus den vorstehenden Angaben, insbesondere der Gleichung \Go{or-eq-74-8}{(8)} folgt: \emph{Eine parabolische Substitution hat zusammenfallende Pole, bei einer Substitution der drei anderen Arten liegen die beiden Pole getrennt.}

Wir nehmen für die Substitutionen \Go{or-eq-71-2}{(2)} die symbolischen Bezeichnungen \(S\), \(T\), \(\cdots\) wieder auf und geben die einzelne Substitution durch bloße Nennung ihrer Koeffizienten etwa in der Gestalt \(S=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\). Zufolge \Go{or-eq-73-6}{(6)} sind, abgesehen von der identischen Substitution, nur bei einer parabolischen Substitution die beiden Multiplikatoren einander gleich, bei einer Substitution der übrigen Arten sind sie verschieden und einander reziprok. Aus dem Satze von \Go{or-f-FR2-11}{S. 11} über die Normalgestalten der Substitutionen ergibt sich: \emph{Jede unserer unimodularen Substitutionen} \Go{or-eq-71-2}{(2)} \emph{kann durch Transformation mittels einer Substitution \(T\) in die erste oder zweite der nachfolgenden Gestalten:}
\[\EqKey{or-eq-76-10}S=\begin{pmatrix} 1, & \beta \\ 0, & 1 \end{pmatrix},\quad S=\begin{pmatrix} \mu, & 0 \\ 0, & \mu^{-1} \end{pmatrix}\tag{10}\]
\emph{übergeführt werden, je nachdem sie parabolisch ist oder nicht.} Die beiden Pole einer parabolischen Substitution \Go{or-eq-76-10}{(10)} fallen im Punkte \(z=\infty\) zusammen, diejenigen einer nicht-parabolischen Substitution \Go{or-eq-76-10}{(10)} liegen bei \(z=0\) und \(z=\infty\).

\Head{\SecKey{1.2-s2}\HeadMark{1.2-h77}{§ 2. Veranschaulichung der linearen Substitutionen einer Variablen}§ 2. Veranschaulichung der linearen Substitutionen einer Variablen.}
Die durch eine lineare Substitution \(S\) gegebene Abbildung der \(z\)-Ebene auf sich selbst ist dadurch ausgezeichnet, \emph{daß Kreise der \(z\)-Ebene stets wieder in Kreise übergeführt werden.} Dabei sind \emph{die Geraden der \(z\)-Ebene den Kreisen zuzurechnen}, nämlich als solche des Radius \(\infty\). Die fragliche konforme Abbildung wird deshalb auch als eine „\emph{Kreisverwandtschaft}“ \NFolio{FR2}{27}bezeichnet\Fn{Vgl. \Sp{Moebius}, „Die Theorie der Kreisverwandtschaft in rein geometrischer Darstellung“, Abh. der Leipz. Ges. der Wiss., Bd. 2 (1855) oder \Sp{Moebius}, Ges. Werke, Bd. 2. Man vgl. auch „Modulfunkt.“ I, 82 und „Ellipt. Funkt.“ I, 66.}. Man bestätigt dies unmittelbar an den beiden eben unter \Go{or-eq-76-10}{(10)} gewonnenen Substitutionen\Fn{An der unimodularen Gestalt der Substitutionen ist bei den nächsten Rechnungen nicht durchweg festgehalten.}:
\[\EqKey{or-eq-78-1}z'=z+\beta,\quad z'=\mu^{2}z,\tag{1}\]
deren zweite man unter Benutzung der Polardarstellung \(re^{\vartheta i}\) für den Koeffizienten \(\mu^{2}\) aus den beiden Substitutionen:
\[\EqKey{or-eq-78-2}z'=e^{\vartheta i}z,\quad z'=rz\tag{2}\]
zusammensetzen kann. Die durch die parabolische Substitution \Go{or-eq-78-1}{(1)} vermittelte Abbildung wird durch eine \emph{Translation} der \(z\)-Ebene hergestellt, bei der der Nullpunkt in den Punkt \(\beta\) rückt; die erste Substitution \Go{or-eq-78-2}{(2)} bedeutet eine \emph{Drehung} der \(z\)-Ebene um den Nullpunkt und die zweite eine \emph{Ähnlichkeitstransformation}. Alle drei Transformationen erkennt man unmittelbar als Kreisverwandtschaften. Der gleiche Charakter kommt demnach auch der aus ihnen zusammensetzbaren beliebigen \emph{ganzen} linearen Substitution zu:
\[z'=\alpha z+\beta.\tag{3}\]

Die zunächst wieder unimodular geschriebene beliebige Substitution \Go{or-eq-71-2}{(2)} \Go{or-f-FR2-25}{S. 25} mit \(\gamma\neq 0\) läßt sich in die Gestalt:
\[z'=\frac{-1}{\gamma^{2}z+\gamma\delta}+\frac{\alpha}{\gamma}\]
umrechnen und also aus folgenden vier Substitutionen zusammensetzen:
\[z'=\gamma^{2}z,\quad z'=z+\gamma\delta,\quad z'=\frac{-1}{z},\quad z'=z+\frac{\alpha}{\gamma}.\]
Drei von ihnen sind ganze Substitutionen, die dritte liefert unter Benutzung der Schreibweise \(z=x+iy\) für die rechtwinkligen Koordinaten \(x\), \(y\):
\[x'=\frac{-x}{x^{2}+y^{2}},\quad y'=\frac{y}{x^{2}+y^{2}},\tag{4}\]
woraus der Charakter dieser Substitution als einer Kreisverwandtschaft leicht folgt.

\Sp{Klein}\Fn{Vgl. „Modulfunkt.“ I, 165 ff.} veranschaulicht eine Substitution \(S\) durch eine stetige Umformung der \(z\)-Ebene in sich, was hier für die weiterhin allein in Betracht kommenden nicht-loxodromischen Substitutionen ausgeführt werden soll. Es kommen also nur reelle Invarianten \(j=\alpha+\delta\) in Betracht. Die Substitution \(S\) liege zunächst in der Normalgestalt \Go{or-eq-76-10}{(10)} \NFolio{FR2}{28}\Go{or-f-FR2-26}{S. 26} vor. Ist \(|j|<2\) und also \(S\) elliptisch, so ist \(\mu\) eine komplexe Zahl des absoluten Betrages 1. Man schreibe:
\[\mu=\frac{1}{2}(j+\sqrt{j^{2}-4})=\cos\frac{\vartheta}{2}+i\sin\frac{\vartheta}{2}=e^{\frac{1}{2}\vartheta i}\tag{5}\]
und gelangt zur ersten Substitution \Go{or-eq-78-2}{(2)}. Die Veranschaulichung von \(S\) ist einfach mittels einer Drehung der \(z\)-Ebene um den Nullpunkt durch den Winkel \(\vartheta\) gegeben. Die konzentrischen Kreise um den Nullpunkt, längs deren die einzelnen Punkte der \(z\)-Ebene laufen, heißen die „\emph{Bahnlinien}“ von \(S\), die zu ihnen senkrecht verlaufenden Geraden durch den Nullpunkt werden ihre „\emph{Niveaulinien}“ genannt. Ist \(|j|>2\) und also \(S\) hyperbolisch, so ist \(\mu\) reell und \(\mu^{2}=r\) positiv, und man gelangt zur zweiten Substitution \Go{or-eq-78-2}{(2)}. Sie wird, der Ähnlichkeitstransformation entsprechend, durch eine stetige Dehnung \((r>1)\) oder Zusammenziehung \((r<1)\) der \(z\)-Ebene versinnlicht, bei der der einzelne Punkt \(z\) auf der durch den Nullpunkt ziehenden Geraden nach dem Punkte \(z'=rz\) hinläuft. Die vom Nullpunkt ausstrahlenden Geraden sind jetzt die „\emph{Bahnlinien}“ und die sie senkrecht schneidenden konzentrischen Kreise um den Nullpunkt die „\emph{Niveaulinien}“. Ist \(|j|=2\), so haben wir die parabolische Substitution \Go{or-eq-78-1}{(1)}. Sie wird versinnlicht durch die Parallelverschiebung der \(z\)-Ebene, welche den Nullpunkt nach dem Punkte \(z=\beta\) führt. „\emph{Bahnlinien}“ sind jetzt die Geraden, die die Verschiebungsrichtung haben, „\emph{Niveaulinien}“ die zu ihnen senkrecht verlaufenden Geraden.

\Figs{\OneFig{FR2_028.1}{1}}
Eine beliebige Substitution \(S\) mit reeller Invariante \(j\) wird durch Transformation mittels einer geeignet gewählten Substitution \(T\) in eine \NFolio{FR2}{29}der drei besprochenen Normalgestalten übergeführt. Indem man von der zu dieser Normalgestalt gehörenden Bewegung der \(z\)-Ebene in sich das durch die Substitution \(T^{-1}\) gegebene kreisverwandte Abbild nimmt, gelangt man zur Veranschaulichung der Substitution \(S\). Die im Falle \(|j|\neq 2\) soeben bei \(z=0\) und \(z=\infty\) gelegenen Pole werden durch \(T^{-1}\) an die beiden durch \Go{or-eq-74-8}{(8)} \Go{or-f-FR2-25}{S. 25} gelegenen\Sic{6} Stellen \(z_1\), \(z_2\) verlegt. \emph{Die Bahn- und die Niveaulinien werden dann von der Schar der Kreise durch die Pole \(z_1\), \(z_2\) und der zugehörigen orthogonalen Kreisschar geliefert.} \Go{or-fig-FR2_028.1}{Fig. 1} versinnlicht den Fall einer hyperbolischen Substitution, wo die mit Pfeilen versehenen Kreise die Bahnlinien sind. Im elliptischen Falle sind sie die Niveaulinien, während die andere Kreisschar die Bahnlinien darstellt. Die Versinnlichung einer parabolischen Substitution \((|j|=2)\) kann als Grenzfall der \Go{or-fig-FR2_028.1}{Fig. 1} für den Zusammenfall von \(z_1\) und \(z_2\) angesehen werden: \emph{Liegt der Pol \(z_0\) der parabolischen Substitution \(S\) im Endlichen, so werden die Bahnlinien von einer gewissen Schar einander im Punkte \(z_0\) berührender Kreise geliefert, die Niveaulinien aber von der zugehörigen orthogonalen Kreisschar.}

\Head{\SecKey{1.2-s3}\HeadMark{1.2-h83}{§ 3. Projektion der z-Ebene auf eine Kugelfläche}§ 3. Projektion der \(z\)-Ebene auf eine Kugelfläche.}
Neben der \(z\)-Ebene benutzen wir eine Kugelfläche als Trägerin der Werte der komplexen Variablen \(z=x+iy\). Die \(z\)-Ebene denken wir horizontal und legen um ihren Nullpunkt eine Kugel des Radius 1. Rechtwinklige Raumkoordinaten \(\xi\), \(\eta\), \(\zeta\) mögen so eingeführt werden, daß die \(z\)-Ebene die \(\xi\), \(\eta\)-Ebene wird und in ihr die positive reelle \(z\)-Achse die positive \(\xi\)-Achse liefert. Die positive \(\zeta\)-Achse weise nach oben.

Die \(z\)-Ebene wird nun \emph{stereographisch} auf die Kugelfläche projiziert, wie dies \Go{or-fig-FR2_029.2}{Fig. 2} in irgend einer durch die \(\zeta\)-Achse laufenden, also vertikal gedachten Diametralebene der Kugel darstellt. Das Projektionszentrum soll also der tiefste Punkt der Kugel sein. Der einzelne Punkt \(P\) der Ebene gehe in den Punkt \(P'\) der Kugel über. Insbesondere geht der Punkt \(z=0\) in den höchsten Punkt der Kugelfläche über, der Punkt \(\infty\) aber in den tiefsten. Ist \(P\) der Bildpunkt von \(z=x+iy\) und hat \(P'\) die Koordinaten \(\xi\), \(\eta\), \(\zeta\), so gilt erstlich:
\[\EqKey{or-eq-85-1}\xi^{2}+\eta^{2}+\zeta^{2}=1,\tag{1}\]
und die \(\xi\), \(\eta\), \(\zeta\) berechnen sich aus den \(x\), \(y\) durch die Gleichungen:
\[\xi=\frac{2x}{1+x^{2}+y^{2}},\quad \eta=\frac{2y}{1+x^{2}+y^{2}},\quad \zeta=\frac{1-x^{2}-y^{2}}{1+x^{2}+y^{2}},\tag{2}\] \NFolio{FR2}{30}während umgekehrt:
\[\EqKey{or-eq-85-3}x=\frac{\xi}{1+\zeta},\quad y=\frac{\eta}{1+\zeta},\quad z=x+iy=\frac{\xi+i\eta}{1+\zeta}\tag{3}\]
ist (vgl. \Go{or-fig-FR2_029.2}{Fig. 2}).

\Figs{\OneFig{FR2_029.2}{2}}
Es besteht der Satz: \emph{Die stereographische Projektion stellt eine winkeltreue Abbildung der \(z\)-Ebene auf die Kugelfläche dar, bei der die Kreise der Ebene (unter Einschluß der Geraden) die Kreise der Kugelfläche liefern.} Zum Beweis lege man die Tangentialebene im Punkte \(P'\) an die Kugel, die die Ebene der \Go{or-fig-FR2_029.2}{Fig. 2} in der Geraden \(P'Q\) schneidet. Dann gilt \(\overline{PQ}=\overline{P'Q}\). Die Schenkel der Winkel des Scheitelpunktes \(P\) werden auf die Kugeloberfläche und damit auf die Tangentialebene mittels des Ebenenbüschels der Achse \(PP'\) projiziert. Wegen \(\overline{PQ}=\overline{P'Q}\) ist die Projektion auf die Tangentialebene und damit auf die Kugeloberfläche winkeltreu. Andererseits wird der Kreis der \(z\)-Ebene von der Gleichung:
\[a(x^{2}+y^{2})+bx+cy+d=0\]
zufolge \Go{or-eq-85-3}{(3)} auf den Schnitt der Kugelfläche mit der durch:
\[b\xi+c\eta+(d-a)\zeta+(d+a)=0\]
gegebenen Ebene, d. i. also wieder auf einen Kreis abgebildet.

Besonders anschaulich wird die Versinnlichung der nicht-loxodromischen Substitutionen \(S\). Ist \(|j|\neq 2\), so liegen die beiden Pole auf der Kugelfläche getrennt. Durch die sie verbindende Sehne und ihre konjugierte Polare lege man die beiden Ebenenbüschel, die auf der Kugelfläche die Bahn- und Niveaulinien ausschneiden. Im parabolischen Falle treten an Stelle der Sehne und ihrer Polare zwei einander senkrecht kreuzende Kugeltangenten. Sind die beiden Pole \(z_1\), \(z_2\) insbesondere diametral auf der Kugel, und ist \(|j|<2\), d. h. ist \(S\) elliptisch, so sind die Niveaulinien die zu diesen beiden Polen gehörenden Meridianhalbkreise, und die Bahnlinien werden von den Parallelkreisen geliefert. In diesem Falle wird \(S\) durch eine gewöhnliche Drehung der Kugel um einen Durchmesser versinnlicht: \emph{Die gesamten Drehungen der Kugeloberfläche in sich um Durchmesser stellen gerade die gesamten elliptischen Substitutionen \(S\) dar, deren Pole auf der Kugelfläche jeweils diametral liegen}\Fn{Einer „loxodromischen“ Substitution \(z'=re^{\vartheta i}z\) entspricht eine stetige Umformung der Kugel in sich, bei der die „Bahnlinien“ sogenannte „Loxodromen“ sind.}.

Um diese besonderen elliptischen Substitutionen durch Formeln darzustellen, berechnen wir für irgend zwei diametrale Punkte \((\xi, \eta, \zeta)\) und \((-\xi, -\eta, -\zeta)\), die wir als Pole nehmen wollen, die Werte:
\[\EqKey{or-eq-89-4}z_1=\frac{\xi+i\eta}{1+\zeta},\quad z_2=-\frac{\xi+i\eta}{1-\zeta}=-\frac{1+\zeta}{\xi-i\eta},\tag{4}\] \NFolio{FR2}{31}von denen jeder gleich dem negativ und reziprok genommenen konjugiert komplexen Werte des anderen ist. Die zugehörige Substitution habe die Invariante:
\[j=2\cos\frac{\vartheta}{2},\tag{5}\]
drehe also die Kugel um den Winkel \(\vartheta\). Durch Transformation mittels der Substitution:
\[\overline{z}=\frac{z-z_1}{z-z_2},\]
die die Pole \(z_1\), \(z_2\) nach \(\overline{z}_1=0\), \(\overline{z}_2=\infty\) verlegt, gelangt man zur Normalgestalt \(\overline{z}'=e^{\vartheta i}\overline{z}\). Die Substitution kann also, in \(z\) geschrieben, in die Gestalt gesetzt werden:
\[\EqKey{or-eq-89-6}\frac{z'-z_1}{z'-z_2}=e^{\vartheta i}\frac{z-z_1}{z-z_2}.\tag{6}\]

Trägt man für \(z_1\), \(z_2\) die Werte \Go{or-eq-89-4}{(4)} ein und löst nach \(z'\) auf, so gelangt man bei unimodularer Schreibweise zur Substitution:
\[\EqKey{or-eq-90-7}z'=\frac{(A+iB)z+(C+iD)}{(-C+iD)z+(A-iB)},\tag{7}\]
wo \(A\), \(B\), \(C\), \(D\) die folgenden vier reellen Größen sind:
\[A=\cos\frac{\vartheta}{2},\quad B=\zeta\sin\frac{\vartheta}{2},\quad C=\eta\sin\frac{\vartheta}{2},\quad D=-\xi\sin\frac{\vartheta}{2},\tag{8}\]
die in der Tat die Gleichung:
\[A^{2}+B^{2}+C^{2}+D^{2}=1\tag{9}\]
befriedigen. \emph{Die Bauart der unimodularen elliptischen Substitution} \Go{or-eq-90-7}{(7)} \emph{ist also die, daß der erste und vierte Koeffizient konjugiert komplex sind, und ebenso der zweite und der negativ genommene dritte.}

Ist umgekehrt eine beliebige von der identischen Substitution verschiedene unimodulare Substitution \Go{or-eq-90-7}{(7)} gegeben, so berechne man \(\vartheta\), sowie \(\xi\), \(\eta\), \(\zeta\) aus:
\[\left\{\begin{gathered} \cos\frac{\vartheta}{2}=A,\quad \sin\frac{\vartheta}{2}=\sqrt{1-A^{2}},\quad \xi=\frac{-D}{\sqrt{1-A^{2}}},\\ \eta=\frac{C}{\sqrt{1-A^{2}}},\quad \zeta=\frac{B}{\sqrt{1-A^{2}}} \end{gathered}\right.\tag{10}\]
bei beliebiger Auswahl des Vorzeichens der Quadratwurzel. Die beiden Punkte \((\xi, \eta, \zeta)\) und \((-\xi, -\eta, -\zeta)\) liegen auf der Kugelfläche, und zwar diametral. Erklären wir zwei zugehörige Werte \(z_1\), \(z_2\) durch \Go{or-eq-89-4}{(4)}, so läßt sich die Substitution auf die Gestalt \Go{or-eq-89-6}{(6)} umrechnen: \emph{Die gesamten Drehungen der Kugel um ihre Durchmesser werden gerade genau von allen unimodularen elliptischen Substitutionen} \Go{or-eq-90-7}{(7)} \emph{geliefert.} Die identische Substitution \Go{or-eq-90-7}{(7)}, die \(A=\pm 1\), \(B=C=D=0\) hat, wird \NFolio{FR2}{32}früherer Festsetzung entsprechend nicht zu den elliptischen Substitutionen gerechnet.

Es besteht der Satz: \emph{Die unimodularen elliptischen Substitutionen} \Go{or-eq-90-7}{(7)} \emph{im Verein mit der identischen Substitution, d. h. alle unimodularen Substitutionen} \Go{or-eq-90-7}{(7)} \emph{mit reellen \(A\), \(B\), \(C\), \(D\) bilden eine Gruppe unendlicher Ordnung.} Irgend zwei Substitutionen:
\[S=\begin{pmatrix} A+iB, & C+iD \\ -C+iD, & A-iB \end{pmatrix},\quad S'=\begin{pmatrix} A'+iB', & C'+iD' \\ -C'+iD', & A'-iB' \end{pmatrix}\tag{11}\]
liefern nämlich zusammengesetzt:
\[S''=S'\cdot S=\begin{pmatrix} A''+iB'', & C''+iD'' \\ -C''+iD'', & A''-iB'' \end{pmatrix},\tag{12}\]
wo sich die \(A''\), \(B''\), \(C''\), \(D''\) wieder als reelle Größen durch:
\[\left\{\begin{aligned} A''&=A'A-B'B-C'C-D'D,\\ B''&=A'B+B'A+C'D-D'C,\\ C''&=A'C-B'D+C'A+D'B,\\ D''&=A'D+B'C-C'B+D'A \end{aligned}\right.\tag{13}\]
berechnen. Außerdem ist \(S''\) unimodular, da dies von \(S\) und \(S'\) gilt. Der aufgestellte Satz entspricht der Tatsache, daß die Verschiebungen der Kugelfläche in sich in ihrer Gesamtheit eine Gruppe bilden. Jede solche Verschiebung ist nämlich eine Drehung um einen Kugeldurchmesser\Fn{Weitere Ausführungen über die letzten Entwicklungen findet man in „Ikos.“, S. 36.}.

\Head{\SecKey{1.2-s4}\HeadMark{1.2-h93}{§ 4. Diophantische Gleichung für die Gruppen G\_m}§ 4. Diophantische Gleichung für die Gruppen \(\mathfrak{G}_{m}\).}
Entsprechend den Entwicklungen von \Go{or-f-FR2-25}{S. 25} ff. suchen wir jetzt zunächst alle endlichen Gruppen \(\mathfrak{G}_{m}\) von unimodularen Substitutionen:
\[z'=\frac{\alpha z+\beta}{\gamma z+\delta},\quad \alpha\delta-\beta\gamma=1\tag{1}\]
zu bestimmen, für die wir die Bezeichnung \(z'=S(z)\) beibehalten. Der kleinste positive Exponent \(\nu\), für den \(S^{\nu}=1\) ist, heißt die „\emph{Periode}“ von \(S\) (vgl. \GoV{I}{or-f-FR1-272}{I, 272}). Aus den Normalgestalten \Go{or-eq-76-10}{(10)} \Go{or-f-FR2-26}{S. 26} und \Go{or-eq-78-2}{(2)} \Go{or-f-FR2-27}{S. 27} folgt, daß eine parabolische, hyperbolische oder loxodromische Substitution keine endliche Periode hat\Fn{Zwei ineinander transformierbare Substitutionen \(S\) und \(T\cdot S\cdot T^{-1}\) haben offenbar stets die gleiche Periode.}. \emph{In der \(\mathfrak{G}_{m}\) finden sich neben der identischen Substitution \(S_0=1\) ausschließlich elliptische Substitutionen, deren Perioden \(\nu\) in der Gruppenordnung \(m\) aufgehen}\Fn{Vgl. den an \Go{or-eq-38-1}{(1)} \Go{or-f-FR2-13}{S. 13} angeschlossenen Satz.}.

Zweitens gilt der Satz: \emph{Zwei elliptische Substitutionen \(S\) und \(S'\) der endlichen Gruppe \(\mathfrak{G}_{m}\) haben entweder beide Pole gemein oder keinen.} Auch diese Eigenschaft ist von einer Transformation der Gruppe unabhängig. \NFolio{FR2}{33}Man nehme demnach etwa an, daß \(S\) und \(S'\) den Pol \(\infty\) gemein haben, und daß der zweite Pol von \(S\) bei \(z=0\) gelegen ist. Dann hat man:
\[S=\begin{pmatrix} \alpha, & 0 \\ 0, & \delta \end{pmatrix},\quad S'=\begin{pmatrix} \alpha', & \beta' \\ 0, & \delta' \end{pmatrix}\]
und berechnet für den Kommutator dieser Substitutionen (vgl. \GoV{I}{or-f-FR1-289}{I, 289}):
\[S^{-1}\cdot S'^{-1}\cdot S\cdot S'=\begin{pmatrix} 1, & (1-\delta^{2})\beta'\delta' \\ 0, & 1 \end{pmatrix}.\]
Da parabolische Substitutionen in der Gruppe nicht vorkommen, so gilt \((1-\delta^{2})\beta'\delta'=0\). Nun aber gilt \(\delta\neq\pm 1\), \(\delta'\neq 0\), so daß \(\beta'=0\) folgt. \(S'\) hat also auch den zweiten Pol mit \(S\) gemein, woraus die Behauptung hervorgeht.

Hieran reiht sich der weitere Satz: \emph{Alle Substitutionen der \(\mathfrak{G}_{m}\) mit dem gemeinsamen Polpaare \(z=e\), \(z=e'\) bilden im Verein mit \(S_0=1\) einen zyklischen Teiler \(\mathfrak{G}_{\mu}\).} Haben \(S\) und \(S'\) die Pole \(e\), \(e'\), so werden diese Punkte auch durch \(S'\cdot S\) in sich transformiert, woraus die Gruppeneigenschaft des fraglichen Systems von Substitutionen einleuchtend ist. Handelt es sich um einen Teiler \(\mathfrak{G}_{\mu}\) der Ordnung \(\mu\), so geht die Periode jeder zugehörigen Substitution in \(\mu\) auf. Bei Benutzung der Schreibweise \Go{or-eq-89-6}{(6)} \Go{or-f-FR2-31}{S. 31} kann man also die Substitutionen von \(\mathfrak{G}_{\mu}\) so schreiben:
\[\frac{z'-e}{z'-e'}=e^{\frac{2i\pi}{\mu}k}\frac{z-e}{z-e'},\tag{2}\]
wo \(k\) auf die Zahlen des Intervalls \(0\leqq k<\mu\) beschränkt werden kann und für \(k=0\) die identische Substitution vorliegt. Da sich \(\mu\) verschiedene Substitutionen ergeben müssen, so kommen \emph{alle} Zahlen \(k=0,\penalty300  1,\penalty300  2,\penalty300  \cdots,\penalty300  \mu-1\) zur Geltung. Also ist die \(\mathfrak{G}_{\mu}\) aus der zu \(k=1\) gehörenden Substitution erzeugbar, womit sie als zyklisch erkannt ist. Die Gruppe \(\mathfrak{G}_{\mu}\) heißt ein \emph{„größter“ zyklischer Teiler} von \(\mathfrak{G}_{m}\), da sie nicht in einem noch umfassenderen zyklischen Teiler der \(\mathfrak{G}_{m}\) enthalten sein kann. \emph{Zwei verschiedene größte zyklische Teiler \(\mathfrak{G}_{\mu}\) und \(\mathfrak{G}_{\mu'}\) haben, abgesehen von \(S_0=1\), keine gemeinsame Substitution.} Zwei elliptische Substitutionen \(S\), \(S'\) aus \(\mathfrak{G}_{\mu}\) und \(\mathfrak{G}_{\mu'}\) haben nämlich verschiedene Polpaare.

Zwei Punkte der \(z\)-Ebene, die durch Substitutionen der \(\mathfrak{G}_{m}\) ineinander überführbar sind, heißen „\emph{bezüglich der Gruppe \(\mathfrak{G}_{m}\) äquivalent}“. Miteinander äquivalent sind also allemal die Punkte:
\[\EqKey{or-eq-97-3}z_0,\quad z_1=S_1(z_0),\quad z_2=S_2(z_0),\quad \cdots,\quad z_{m-1}=S_{m-1}(z_0).\tag{3}\]
Die \(m\) äquivalenten Punkte \Go{or-eq-97-3}{(3)} liegen getrennt, so oft \(z_0\) nicht Pol einer elliptischen Substitution der \(\mathfrak{G}_{m}\) ist. Ist indessen \(z_0\) einer der beiden Pole eines größten zyklischen Teilers \(\mathfrak{G}_{\mu}\) des Index \(t=m\cdot\mu^{-1}\), so rücken die \(m\) Punkte \Go{or-eq-97-3}{(3)} zu je \(\mu\) an \(t\) verschiedene Stellen. Jede dieser Stellen ist dann Pol für \((\mu-1)\) elliptische Substitutionen, die im Verein \NFolio{FR2}{34}mit \(S_0=1\) einen mit \(\mathfrak{G}_{\mu}\) konjugierten Teiler bilden. Stellt man nämlich die Nebengruppen:
\[\mathfrak{G}_{\mu},\quad V_1\mathfrak{G}_{\mu},\quad V_2\cdot\mathfrak{G}_{\mu},\quad \cdots,\quad V_{t-1}\mathfrak{G}_{\mu}\]
her, so transformieren die Substitutionen der einzelnen Nebengruppe \(z_0\) in einen und denselben Punkt. \(V_i\) und \(V_k\) mit \(i\neq k\) liefern aber verschiedene Punkte \(V_i(z_0)\) und \(V_k(z_0)\), weil sonst \(z_0\) durch \(V_i^{-1}\cdot V_k\) in sich transformiert würde, während doch diese Substitution nicht dem Teiler \(\mathfrak{G}_{\mu}\) angehört. Wenn wir demnach sagen, daß die \((m-1)\) elliptischen Substitutionen der \(\mathfrak{G}_{m}\) im ganzen \((2m-2)\) Pole liefern, so ist der einzelne Pol, falls er zu einem größten zyklischen Teiler \(\mathfrak{G}_{\mu}\) gehört, dabei \((\mu-1)\)-fach gezählt, und die \(t\) eben betrachteten äquivalenten Pole erschöpfen von der Gesamtzahl aller \((2m-2)\) Pole im ganzen:
\[t(\mu-1)=m\mu^{-1}(\mu-1)=m\left(1-\frac{1}{\mu}\right)\tag{4}\]
Pole.

Sind durch dieses System äquivalenter Pole noch nicht alle \((2m-2)\) Pole erschöpft, so schreiben wir \(\mu_1\) statt der eben mit \(\mu\) bezeichneten Zahl und mögen durch ein zweites System äquivalenter Pole weitere \(m\mu_2^{-1}(\mu_2-1)\) Pole erschöpfen. Lassen sich alle \((2m-2)\) Pole in \(k\) solche Systeme zerlegen, so gilt offenbar:
\[2m-2=m\mu_1^{-1}(\mu_1-1)+m\mu_2^{-1}(\mu_2-1)+\cdots+m\mu_k^{-1}(\mu_k-1)\]
oder nach Division durch \(m\):
\[\EqKey{or-eq-98-5}2-\frac{2}{m}=\left(1-\frac{1}{\mu_1}\right)+\left(1-\frac{1}{\mu_2}\right)+\cdots+\left(1-\frac{1}{\mu_k}\right).\tag{5}\]
Hiermit haben wir eine \emph{diophantische Gleichung für die Anzahlen \(m\), \(\mu_1\), \(\mu_2\), \(\cdots\), \(\mu_k\)} gewonnen.

Da die Zahlen \(m=1\) und \(\mu=1\) nicht in Betracht kommen, so gilt:
\[\EqKey{or-eq-99-6}1\leqq 2-\frac{2}{m}<2,\quad \frac{1}{2}\leqq 1-\frac{1}{\mu}<1.\tag{6}\]
Hieraus folgt für die rechte Seite der Gleichung \Go{or-eq-98-5}{(5)}:
\[\frac{k}{2}\leqq\left(1-\frac{1}{\mu_1}\right)+\left(1-\frac{1}{\mu_2}\right)+\cdots+\left(1-\frac{1}{\mu_k}\right)<k,\]
woraus sich wegen \Go{or-eq-98-5}{(5)} und der ersten Formel \Go{or-eq-99-6}{(6)}:
\[1\leqq 2-\frac{2}{m}<k,\quad \frac{k}{2}\leqq 2-\frac{2}{m}<2\] \NFolio{FR2}{35}ergibt. Es bleiben also nur die beiden Möglichkeiten \(k=2\) und \(k=3\). Man gelangt leicht zu folgendem Ergebnis: \emph{Es gibt im ganzen nur die folgenden fünf Lösungen der diophantischen Gleichung} \Go{or-eq-98-5}{(5)}:
\[\begin{array}{rlllll} \text{I.} & k=2, & \mu_1=m, & \mu_2=m, & & \\ \text{II.} & k=3, & \mu_1=2, & \mu_2=2, & \mu_3=\frac{1}{2}m, & \\[7pt] \text{III.} & k=3, & \mu_1=2, & \mu_2=3, & \mu_3=3, & m=12, \\ \text{IV.} & k=3, & \mu_1=2, & \mu_2=3, & \mu_3=4, & m=24, \\ \text{V.} & k=3, & \mu_1=2, & \mu_2=3, & \mu_3=5, & m=60, \end{array}\]
\emph{wobei im Falle} I \emph{die Zahl \(m\geqq 3\Sic{7}\) ist und übrigens beliebig wählbar ist, während im Falle} II \emph{die Zahl \(m\) gerade und \(\geqq 4\) ist.} Im Falle \(k=2\) folgt nämlich aus \Go{or-eq-98-5}{(5)}:
\[\frac{m}{\mu_1}+\frac{m}{\mu_2}=2,\tag{7}\]
und da \(\mu_1\) und \(\mu_2\) Teiler von \(m\) sind, so stehen hier links in beiden Gliedern ganze positive Zahlen, die demnach nur gleich 1 sein können. Daraus ergibt sich I als einzige Lösung mit \(k=2\). Ist \(k=3\), so nimmt die diophantische Gleichung \Go{or-eq-98-5}{(5)} die Gestalt an:
\[\EqKey{or-eq-99-8}\frac{1}{\mu_1}+\frac{1}{\mu_2}+\frac{1}{\mu_3}=1+\frac{2}{m}.\tag{8}\]
Wären alle Zahlen \(\mu\geqq 3\), so wäre die linke Seite \(\leqq 1\), während die rechte \(>1\) ist. Also ist mindestens ein \(\mu=2\), und wir setzen etwa \(\mu_1=2\). Gleichung \Go{or-eq-99-8}{(8)} ergibt dann weiter:
\[\EqKey{or-eq-99-9}\frac{1}{\mu_2}+\frac{1}{\mu_3}=\frac{1}{2}+\frac{2}{m}.\tag{9}\]
Also können nicht beide Zahlen \(\mu_2\) und \(\mu_3\) größer als 3 sein. Wir setzen demnach \(\mu_2\) zuerst gleich 2 und dann gleich 3. Für \(\mu_2=2\) gelangen wir zur Lösung II, in der \(m\) als gerade Zahl oberhalb 2 willkürlich wählbar bleibt. Für \(\mu_2=3\) folgt aus \Go{or-eq-99-9}{(9)}:
\[\frac{1}{\mu_3}=\frac{1}{6}+\frac{2}{m},\]
so daß nur noch die drei Werte \(\mu_3=3\), 4 und 5 brauchbar bleiben\Fn{\(\mu_3=2\) würde zum Falle II mit \(m=6\) und umgestellten Zahlen \(\mu\) zurückführen.}. Wir gelangen zu den drei Lösungen III, IV und V.

\Head{\SecKey{1.2-s5}\HeadMark{1.2-h100}{§ 5. Existenz der endlichen Gruppen G\_m}§ 5. Existenz der endlichen Gruppen \(\mathfrak{G}_{m}\).}
Es ist jetzt die Frage, ob dem einzelnen der eben aufgestellten fünf Zahlensysteme I bis V eine Gruppe \(\mathfrak{G}_{m}\) von linearen Substitutionen \(S\) entspricht, und wie viele verschiedene Gruppen ihm etwa zugehören \NFolio{FR2}{36}mögen. Zwei Gruppen, die ineinander transformierbar sind, werden wir dabei nicht als wesentlich verschieden ansehen. Von vornherein ist einleuchtend, daß wir hier zu den in \GoV{I}{or-f-FR1-266}{I, 266}, 307, 335 und 344 wiederholt betrachteten Gruppen der Drehungen der regulären Polyeder in sich zurückgeführt werden müssen; denn z. B. ein mit der \(z\)-Kugel konzentrisches Ikosaeder liefert in seinen sechzig Drehungen in sich sechzig eine Gruppe \(\mathfrak{G}_{60}\) bildende Substitutionen der Gestalt \Go{or-eq-90-7}{(7)} \Go{or-f-FR2-31}{S. 31}. Es läßt sich nun aber zeigen, \emph{daß jeder der fünf Zahlenzusammenstellungen eine und im wesentlichen, d. h. von Transformation abgesehen, auch nur eine Gruppe \(\mathfrak{G}_{m}\) von Substitutionen \(S\) zugehört, wobei die letzten drei Fälle die Gruppen des Tetraeders, des Oktaeders und des Ikosaeders liefern.} Dies ist im einzelnen darzulegen und jedesmal eine zweckmäßige Normalgestalt der betreffenden Gruppe anzugeben. Wir halten dabei wenigstens nicht stets an der unimodularen Schreibweise der Substitutionen fest\Fn{Vgl. hier überall „Ikos.“, Abschn. I, Kap. 1 und 2.}.

Im ersten Falle \(\mu_1=m\), \(\mu_2=m\) haben wir nur zwei miteinander nicht äquivalente Pole, deren jeder bei der ganzen \(\mathfrak{G}_{m}\) festbleibt. Wir gelangen zur \emph{zyklischen Gruppe \(\mathfrak{G}_{m}\)}, als deren Normalgestalt wir:
\[\EqKey{or-eq-102-1}z'=e^{\frac{2\lambda i\pi}{m}}z,\quad \lambda=0, 1, 2, \cdots, m-1\tag{1}\]
benutzen.

Im Falle II ist \(m\) gerade und werde gleich \(2n\) gesetzt. Hier liefert \(\mu_3=n\) zwei miteinander äquivalente Pole, deren jeder bei einer größten zyklischen \(\mathfrak{G}_{n}\) erhalten bleibt. Da wegen \(\mu_1=2\), \(\mu_2=2\) alle weiteren Pole zu größten zyklischen \(\mathfrak{G}_{2}\) gehören, so sind jene beiden ersten Pole diejenigen eines zyklischen Teilers \(\mathfrak{G}_{n}\). Wir nehmen für die \(\mathfrak{G}_{n}\) die Normalgestalt \Go{or-eq-102-1}{(1)} in Anspruch. Alle \(n\) noch fehlenden Substitutionen der \(\mathfrak{G}_{2n}\) sind wegen \(\mu_1=2\), \(\mu_2=2\) von der Periode 2. Eine einzelne von ihnen, \(S\), tauscht die Pole 0 und \(\infty\) der \(\mathfrak{G}_{n}\) aus, so daß \(S=\begin{pmatrix} 0, & \beta \\ \gamma, & 0 \end{pmatrix}\) gilt. Da man noch mit einer beliebigen Substitution \(\overline{z}=az\) transformieren kann, ohne die Pole 0 und \(\infty\) von \(\mathfrak{G}_{n}\) zu ändern, so ist erreichbar, daß der eine Pol von \(S\) in den Punkt \(z=i\) rückt. \(S\) hat dann, unimodular geschrieben, die Gestalt \(\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix}\), so daß wir zu der aus den Substitutionen:
\[\EqKey{or-eq-103-2}z'=e^{\frac{2\lambda i\pi}{n}}z,\quad z'=\frac{-e^{\frac{2\lambda i\pi}{n}}}{z},\quad \lambda=0, 1, 2, \cdots, n-1\tag{2}\]
bestehenden \(\mathfrak{G}_{2n}\) gelangen.

Um die der \(\mathfrak{G}_{2n}\) entsprechenden Kugeldrehungen zu versinnlichen, denken wir die Kugel in der Anordnung von \Go{or-f-FR2-29}{S. 29} mit den Werten \(z\) belegt. Der höchste und der tiefste Punkt liefern die Pole von \(\mathfrak{G}_{n}\), und der zugehörige „Äquator“ trägt die \(z\) vom absoluten Betrage 1. Man beschreibe in den Äquator ein reguläres Polygon von \(n\) Seiten ein, dessen erste Ecke bei \(z=i\) liegt, und denke die Fläche dieses Polygons \NFolio{FR2}{37}doppelseitig, so daß man die Vorstellung eines „Zweiflächners“ oder „Dieders“ gewinnt. Die \(\mathfrak{G}_{2n}\) besteht aus allen Drehungen der Kugel in sich, bei denen das Dieder in sich übergeführt wird: Die gewonnene Gruppe heißt dieserhalb „\emph{Diedergruppe}“ \(\mathfrak{G}_{2n}\). Sie enthält die \(\mathfrak{G}_{n}\) der \(n\) Drehungen um die Kugelachse als Normalteiler. Weiter ist zu unterscheiden, ob \(n\) ungerade oder gerade ist. Bei ungeradem \(n\) hat man \(n\) konjugierte \(\mathfrak{G}_{2}\), den Umklappungen des Polygons um seine \(n\) äquivalenten Symmetrielinien entsprechend. Bei geradem \(n\) hat das Polygon zwei Systeme zu je \(\frac{1}{2}n\) äquivalenten Symmetrielinien, nämlich die \(\frac{1}{2}n\) Diagonalen und die \(\frac{1}{2}n\) Mittellinien. Entsprechend enthält hier die \(\mathfrak{G}_{2n}\) zwei Systeme zu je \(\frac{1}{2}n\) konjugierten \(\mathfrak{G}_{2}\)\Fn{Vgl. das Nähere in „Ikos.“, S. 11.}.

Für \(n=2\) erhält man die als „\emph{Vierergruppe}“ bezeichnete Diedergruppe \(\mathfrak{G}_{4}\), die bei der gewählten Normaldarstellung aus den Substitutionen:
\[\EqKey{or-eq-105-3}z'=z,\quad z'=-z,\quad z'=\frac{-1}{z},\quad z'=\frac{1}{z}\tag{3}\]
besteht\Fn{Vgl. „Ikos.“, S. 12.}. Jede der drei letzten Substitutionen erzeugt einen Normalteiler \(\mathfrak{G}_{2}\); in der Tat erweisen sich je zwei dieser Substitutionen als kommutativ.

Das Zahlensystem III liefert wegen \(\mu_1=2\), \(m=12\) zunächst sechs äquivalente Pole für größte zyklische \(\mathfrak{G}_{2}\), und da alle weiteren Pole zu zyklischen \(\mathfrak{G}_{3}\) gehören, so ergeben diese sechs Pole die drei Polpaare für drei konjugierte \(\mathfrak{G}_{2}\). Nach \GoV{I}{or-f-FR1-289}{I, 289} hat die einzelne \(\mathfrak{G}_{2}\) als eine unter drei konjugierten Gruppen als Normalisator eine \(\mathfrak{G}_{4}\), die auch die beiden anderen \(\mathfrak{G}_{2}\) enthalten muß, da alle weiteren Substitutionen der \(\mathfrak{G}_{12}\) wegen \(\mu_2=3\), \(\mu_3=3\) die Periode 3 haben. Aus dem gleichen Grunde ist die \(\mathfrak{G}_{4}\) ein Normalteiler der \(\mathfrak{G}_{12}\) und stellt als nicht-zyklisch notwendig eine Vierergruppe dar. Wir nehmen die Gestalt \Go{or-eq-105-3}{(3)} für diese Gruppe in Anspruch und schreiben ihre von \(S_0=1\) verschiedenen Substitutionen unimodular:
\[\EqKey{or-eq-106-4}S_1=\begin{pmatrix} i, & 0 \\ 0, & -i \end{pmatrix},\quad S_2=\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix},\quad S_3=\begin{pmatrix} 0, & i \\ i, & 0 \end{pmatrix}.\tag{4}\]
Die übrigen acht Permutationen\Sic{8}, die sämtlich die Periode 3 haben, sind mit den Substitutionen \Go{or-eq-106-4}{(4)} nicht kommutativ. Bei Transformation mit einer unter ihnen, die \(T\) heiße, werden demnach die Substitutionen \Go{or-eq-106-4}{(4)} zyklisch permutiert, etwa in der Anordnung:
\[\EqKey{or-eq-106-5}T\cdot S_1\cdot T^{-1}=S_2,\quad T\cdot S_2\cdot T^{-1}=S_3,\quad T\cdot S_3\cdot T^{-1}=S_1.\tag{5}\]
\(T^{2}\) wird dann die inverse zyklische Permutation der \(S\) hervorbringen. Vier unter den acht Substitutionen der Periode 3 werden demnach die zyklische Permutation \Go{or-eq-106-5}{(5)} der \(S\) bewirken. Übrigens ist wegen der Beziehungen \(S_1\cdot S_2=S_3\), \(S_2\cdot S_3=S_1\) die dritte Gleichung \Go{or-eq-106-5}{(5)} eine Folge \NFolio{FR2}{38}der beiden ersten. Diese beiden Gleichungen nehmen, wenn wir \(T\) unimodular mit beliebigen Koeffizienten \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) ansetzen, die Gestalten an:
\[\begin{pmatrix} (\alpha\delta+\beta\gamma)i, & -2\alpha\beta i \\ 2\gamma\delta i, & -(\alpha\delta+\beta\gamma)i \end{pmatrix}=\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix},\quad \begin{pmatrix} \alpha\gamma+\beta\delta, & -\alpha^{2}-\beta^{2} \\ \gamma^{2}+\delta^{2}, & -\alpha\gamma-\beta\delta \end{pmatrix}=\begin{pmatrix} 0, & i \\ i, & 0 \end{pmatrix}.\]
Hieraus gewinnt man hinreichend viele Gleichungen zur Bestimmung der \(\alpha\), \(\beta\), \(\gamma\), \(\delta\). Es findet sich, daß es überhaupt nur die folgenden vier Substitutionen gibt, die die Bedingung \Go{or-eq-106-5}{(5)} erfüllen:
\[\EqKey{or-eq-106-6}\begin{pmatrix} \frac{1+i}{2}, & -\frac{1+i}{2} \\[7pt] \frac{1-i}{2}, & \frac{1-i}{2} \end{pmatrix},\quad \begin{pmatrix} \frac{1+i}{2}, & \frac{1+i}{2} \\[7pt] -\frac{1-i}{2}, & \frac{1-i}{2} \end{pmatrix},\quad \begin{pmatrix} \frac{1-i}{2}, & -\frac{1-i}{2} \\[7pt] \frac{1+i}{2}, & \frac{1+i}{2} \end{pmatrix},\quad \begin{pmatrix} \frac{1-i}{2}, & \frac{1-i}{2} \\[7pt] -\frac{1+i}{2}, & \frac{1+i}{2} \end{pmatrix}.\tag{6}\]
Sie stellen die Drehungen der Kugel durch den Winkel \(\frac{2}{3}\pi\) um die vier Achsen der zum Koordinatenkreuz \(\xi\), \(\eta\), \(\zeta\) gehörenden Raumoktanten dar. Man gewinnt im Falle III nur eine Gruppe \(\mathfrak{G}_{12}\), nämlich die \emph{Tetraedergruppe}, für die wir in den Substitutionen \Go{or-eq-106-4}{(4)} und \Go{or-eq-106-6}{(6)} und den vier Quadraten der letzteren eine Normaldarstellung besitzen.

Im Falle IV hat man wegen \(\mu_3=4\), \(m=24\) sechs äquivalente Pole für zyklische \(\mathfrak{G}_{4}\), die, da sonst nur zyklische \(\mathfrak{G}_{2}\) und \(\mathfrak{G}_{3}\) auftreten, zu Paaren vereinigt, die Polpaare für drei konjugierte größte zyklische Teiler \(\mathfrak{G}_{4}\) liefern. Nach \GoV{I}{or-f-FR1-289}{I, 289} hat die einzelne \(\mathfrak{G}_{4}\) als Normalisator eine \(\mathfrak{G}_{8}\), die den Diedertypus haben muß. Die erste \(\mathfrak{G}_{8}\) bestehe aus den Substitutionen:
\[\EqKey{or-eq-107-7}\left\{\begin{array}{llll} 1, & S, & S^{2}=T, & S^{3}, \\ U, & S\cdot U, & S^{2}\cdot U, & S^{3}\cdot U, \end{array}\right.\tag{7}\]
wobei in der zweiten Zeile vier Substitutionen der Periode 2 stehen. Für die beiden mit \(\mathfrak{G}_{8}\) konjugierten \(\mathfrak{G}_{8}'\), \(\mathfrak{G}_{8}''\) benutzen wir die Bezeichnungen 1, \(S'\), \(\cdots\) und 1, \(S''\)\Sic{9} der Substitutionen. In der \(\mathfrak{G}_{24}\) kommen neben den drei konjugierten Substitutionen \(T\), \(T'\) und \(T''\) der Periode 2 wegen \(\mu_1=2\), \(\mu_2=3\) nur noch sechs weitere konjugierte Substitutionen der Periode 2 vor. Tritt weder \(T'\) noch \(T''\) in der zweiten Zeile \Go{or-eq-107-7}{(7)} auf, setzen sich also die zweiten Zeilen der Gruppen \(\mathfrak{G}_{8}\), \(\mathfrak{G}_{8}'\), \(\mathfrak{G}_{8}''\) nur aus den letzten sechs Substitutionen zusammen, so gibt es zwei dieser Substitutionen, die sowohl in der Reihe \(U\), \(S\cdot U\), \(S^{2}\cdot U\), \(S^{3}\cdot U\) als auch in \(U'\), \(S'\cdot U'\), \(S'^{2}\cdot U'\), \(S'^{3}\cdot U'\) auftreten. Nun können wir unter \(U\) irgend eine der vier nicht in der zyklischen \(\mathfrak{G}_{4}\) enthaltene Substitution\Sic{10} der \(\mathfrak{G}_{8}\) verstehen. Im fraglichen Falle dürfen wir also \(U'=U\) setzen, worauf eine der Substitutionen \(S\cdot U\), \(S^{2}\cdot U\), \(S^{3}\cdot U\) auch in der Reihe \(S'\cdot U\), \(S'^{2}\cdot U\), \(S'^{3}\cdot U\) enthalten ist. Dies ist aber nicht möglich, da sonst eine der Substitutionen \(S'\), \(S'^{2}\), \(S'^{3}\) zuwider einem \Go{or-f-FR2-33}{S. 33} aufgestellten Satze in der \(\mathfrak{G}_{4}\) enthalten wäre. Es findet sich also mindestens eine der Substitutionen \(T'\) und \(T''\), etwa \(T'\), in der zweiten Zeile \Go{or-eq-107-7}{(7)}. Somit ist \(T'\) im Normalisator der \(\mathfrak{G}_{4}\) enthalten, so daß \(T\) und \(T'\) kommutativ sind. Mit \(T\) und \(T'\) ist \NFolio{FR2}{39}auch \(T\cdot T'=T'\cdot T\) von der Periode 2, und da diese Substitution in der \(\mathfrak{G}_{24}\) nur in die drei Substitutionen
\[T\cdot T'=T'\cdot T,\quad T'\cdot T''=T''\cdot T',\quad T''\cdot T=T\cdot T''\]
transformierbar ist, so haben wir hier notwendig wieder die drei Substitutionen \(T''\), \(T\), \(T'\) vor uns: Die drei konjugierten Substitutionen \(T\), \(T'\), \(T''\) der Periode 2 bilden in der \(\mathfrak{G}_{24}\) einen Normalteiler \(\mathfrak{G}_{4}\), der den \emph{Vierertypus} besitzen muß.

Für diese \(\mathfrak{G}_{4}\) nehmen wir die Darstellung \Go{or-eq-105-3}{(3)} in Anspruch. Dann erledigen sich zunächst sofort die der Anzahl \(\mu_2=3\) entsprechenden acht Substitutionen der Periode 3. Es sind die eben im Falle III berechneten Substitutionen \Go{or-eq-106-6}{(6)} und ihre zweiten Potenzen; die Tetraedergruppe in der oben festgestellten Normalgestalt finden wir als Normalteiler \(\mathfrak{G}_{12}\) der \(\mathfrak{G}_{24}\).

Die einzelne der noch fehlenden zwölf Substitutionen wird immer eine der drei Substitutionen:
\[T=\begin{pmatrix} i, & 0 \\ 0, & -i \end{pmatrix},\quad T'=\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix},\quad T''=\begin{pmatrix} 0, & i \\ i, & 0 \end{pmatrix}\]
in sich transformieren und die beiden anderen permutieren. Um z. B. die in \Go{or-eq-107-7}{(7)} dargestellte \(\mathfrak{G}_{8}\) in allgemeinster Weise zu bilden, haben wir die unimodulare Substitution \(S\) mit den Polen 0 und \(\infty\), also in der Gestalt \(S=\begin{pmatrix} \alpha, & 0 \\ 0, & \alpha^{-1} \end{pmatrix}\) so zu bilden, daß:
\[S^{2}=\begin{pmatrix} \alpha^{2}, & 0 \\ 0, & \alpha^{-2} \end{pmatrix}=\begin{pmatrix} i, & 0 \\ 0, & -i \end{pmatrix}\]
wird. Man findet nur die beiden einander inversen Substitutionen\Fn{Man vergesse nicht, daß gleichzeitiger Zeichenwechsel der vier Koeffizienten einer Substitution statthaft ist.}:
\[\EqKey{or-eq-109-8}S=\begin{pmatrix} \frac{1+i}{\sqrt{2}}, & 0 \\[7pt] 0, & \frac{1-i}{\sqrt{2}} \end{pmatrix},\quad \begin{pmatrix} \frac{1-i}{\sqrt{2}}, & 0 \\[7pt] 0, & \frac{1+i}{\sqrt{2}} \end{pmatrix}.\tag{8}\]
Also gibt es nur eine einzige solche \(\mathfrak{G}_{8}\). Auch im Falle IV gelangen wir nur zu einer einzigen Gruppe \(\mathfrak{G}_{24}\), die demnach die sich hier einstellende \emph{Oktaedergruppe} ist; ihre Normaldarstellung aber gewinnen wir durch Zusammensetzung der Tetraedergruppe \Go{or-eq-106-4}{(4)}, \Go{or-eq-106-6}{(6)} mit der in \Go{or-eq-109-8}{(8)} angegebenen Substitution \(S\) der Periode 4.

In einer zu dem Zahlensysteme \(\mu_1=2\), \(\mu_2=3\), \(\mu_3=5\), \(m=60\) gehörenden Gruppe \(\mathfrak{G}_{60}\) findet man eben diesen Zahlen \(\mu\) entsprechend 15 konjugierte größte zyklische Teiler \(\mathfrak{G}_{2}\), 10 ebensolche \(\mathfrak{G}_{3}\) und 6 Teiler \(\mathfrak{G}_{5}\). Nach \GoV{I}{or-f-FR1-306}{I, 306} ist die \(\mathfrak{G}_{60}\) einfach und nach \GoV{I}{or-f-FR1-308}{I, 308} mit der Ikosaedergruppe \(\mathfrak{G}_{60}\) isomorph. Eine einzelne der sechs konjugierten \(\mathfrak{G}_{5}\) hat als Normalisator eine \(\mathfrak{G}_{10}\) vom Diedertypus. Für eine dieser \(\mathfrak{G}_{10}\) nehmen \NFolio{FR2}{40}wir die Gestalt \Go{or-eq-103-2}{(2)} der Diedergruppe in Anspruch und können diese \(\mathfrak{G}_{10}\) demnach aus den beiden unimodular geschriebenen Substitutionen:
\[\EqKey{or-eq-110-9}S=\begin{pmatrix} \varepsilon^{3}, & 0 \\ 0, & \varepsilon^{2} \end{pmatrix},\quad U=\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix},\quad \varepsilon=e^{\frac{2i\pi}{5}}\tag{9}\]
erzeugen. Es sei nun \(T=\begin{pmatrix} \alpha, & \beta \\ \gamma, & -\alpha \end{pmatrix}\) irgend eine unimodular geschriebene Substitution der Periode 2 aus \(\mathfrak{G}_{60}\). Dann gehören auch die Substitutionen \(S\cdot T\), \(T\cdot U\) und \(S\cdot T\cdot U\) der \(\mathfrak{G}_{60}\) an; ihre Invarianten, die sich zu:
\[j=\alpha(\varepsilon^{3}-\varepsilon^{2}),\quad j'=\beta-\gamma,\quad j''=\varepsilon^{3}\beta-\varepsilon^{2}\gamma\tag{10}\]
berechnen, sind demnach reell. Aus der Realität von \(j\) und \(j'\) folgt, daß \(\alpha\) rein imaginär ist, und daß die imaginären Bestandteile von \(\beta\) und \(\gamma\) übereinstimmen:
\[\alpha=iB,\quad \beta=C+iD,\quad \gamma=C'+iD.\]
Aus der Gleichung:
\[-\alpha^{2}-\beta\gamma=B^{2}-CC'+D^{2}-(C+C')iD=1\]
folgt weiter, daß entweder \(D=0\) oder \(C+C'=0\) gilt. Ist \(D=0\), so benutze man die Realität von:
\[j''=C\varepsilon^{3}-C'\varepsilon^{2}=(C-C')\cos\frac{6\pi}{5}+i(C+C')\sin\frac{6\pi}{5}\]
und findet \(C+C'=0\). Die Substitution \(T\) hat also die Gestalt \Go{or-eq-90-7}{(7)} \Go{or-f-FR2-31}{S. 31} einer Drehung der \(z\)-Kugel um einen Durchmesser.

Die Substitution \(U\), deren Drehungsachse die \(\eta\)-Achse des Koordinatensystems ist, hat als Normalisator eine Vierergruppe \(\mathfrak{G}_{4}\), die neben 1 und \(U\) die Substitutionen \(T\) und \(U\cdot T\) enthalte. Die Drehungsachsen von \(U\), \(T\) und \(U\cdot T\) bilden ein rechtwinkliges Achsenkreuz, so daß insbesondere die Achsen von \(U\cdot T\) und \(T\) in der \(\xi\), \(\zeta\)-Ebene liegen und im Nullpunkt zueinander senkrecht stehen. In jedem der vier Quadranten des Achsenkreuzes der \(\xi\), \(\zeta\)-Ebene liegt demnach eine Halbachse, und in einem der beiden längs der positiven \(\zeta\)-Achse benachbarten Quadranten bildet die betreffende Halbachse mit der positiven \(\zeta\)-Achse einen Winkel \(\leqq\frac{\pi}{4}\). Sollte dies der auf seiten der negativen \(\xi\)-Achse liegende Quadrant sein, so transformiere man noch durch \(\overline{z}=-z\), eine Substitution, die sowohl \(S\) als auch \(U\) in sich transformiert. Dann bildet die Halbachse mit der positiven \(\zeta\)-Achse auf seiten der positiven \(\xi\)-Achse einen Winkel \(\leqq\frac{\pi}{4}\). Die dieser Halbachse zugehörige Substitution der Periode 2 sei \(T\); sie hat zufolge elementarer Betrachtung die Gestalt:
\[\EqKey{or-eq-111-11}T=\begin{pmatrix} iB, & iD \\ iD, & -iB \end{pmatrix},\quad \frac{1}{\sqrt{2}}\leqq B<1,\quad D=-\sqrt{1-B^{2}}.\tag{11}\] \NFolio{FR2}{41}Die Invariante \(j\) von \(S\cdot T\) ist nun:
\[\EqKey{or-eq-111-12}j=iB(\varepsilon^{3}-\varepsilon^{2})=2B\sin\frac{4\pi}{5}=B\sqrt{\frac{5-\sqrt{5}}{2}}.\tag{12}\]
Aber als von 0 verschiedene, positiv genommene Invarianten treten in der \(\mathfrak{G}_{60}\) nur die drei auf:
\[j=1,\quad j'=2\cos\frac{2\pi}{5}=\frac{-1+\sqrt{5}}{2},\quad j''=-2\cos\frac{4\pi}{5}=\frac{1+\sqrt{5}}{2}.\]
Wäre die Invariante \Go{or-eq-111-12}{(12)} gleich \(j'\) oder \(j''\), so wäre \(B\) gleich \(\sqrt{\frac{5-\sqrt{5}}{10}}\) bzw. gleich \(\sqrt{\frac{2+\sqrt{5}}{\sqrt{5}}}\). Keiner dieser beiden Werte gehört dem in \Go{or-eq-111-11}{(11)} für \(B\) angegebenen Intervalle an. Also ist \(j=1\) und man findet mit Benutzung der Beziehung:
\[\EqKey{or-eq-111-13}\varepsilon-\varepsilon^{2}-\varepsilon^{3}+\varepsilon^{4}=\sqrt{5}\tag{13}\]
für \(iB\) und \(iD\) leicht die Darstellungen:
\[iB=\frac{\varepsilon-\varepsilon^{4}}{\sqrt{5}},\quad iD=-\frac{\varepsilon^{2}-\varepsilon^{3}}{\sqrt{5}}.\]
Es gibt hiernach nur eine einzige brauchbare Substitution \(T\) und, da die \(\mathfrak{G}_{60}\) aus \(S\), \(T\), \(U\) erzeugbar ist\Fn{\(T\) und \(U\) erzeugen die Vierergruppe \(\mathfrak{G}_{4}\), \(S\) ist von der Periode 5 und \(S\cdot T\) von der Periode 3, so daß die aus \(S\), \(T\), \(U\) zu erzeugende Gruppe eine durch \(3\cdot 4\cdot 5\) teilbare Ordnung hat. Sie ist also die \(\mathfrak{G}_{60}\).}, auch nur eine einzige \(\mathfrak{G}_{60}\), nämlich die \emph{Ikosaedergruppe.}

Der am Anfang von \Go{or-1.2-s5}{§ 5} aufgestellte Satz über die Existenz der Gruppen \(\mathfrak{G}_{m}\) ist hiermit im vollen Umfang bewiesen. Die gewonnenen Gruppen unter Einschluß der zyklischen und der Diedergruppen mögen hinfort die „\emph{Polyedergruppen}“ genannt werden.

\Head{\SecKey{1.2-s6}\HeadMark{1.2-h113}{§ 6. Normalgestalt der Ikosaedergruppe}§ 6. Normalgestalt der Ikosaedergruppe.}
Die Ikosaedergruppe möge ihrer größeren Bedeutung halber noch etwas genauer betrachtet werden. Die Festlegung der ersten soeben in \Go{or-eq-110-9}{(9)} gegebenen Substitution \(S\) läuft darauf hinaus, das Ikosaeder der \(z\)-Kugel so einzuschreiben, daß die beiden diametralen Punkte \(z=0\) und \(z=\infty\), d. h. bei der \Go{or-f-FR2-29}{S. 29} vereinbarten Lage der Kugel der höchste und der tiefste Kugelpunkt zwei Ikosaederecken tragen. Der horizontale größte Kugelkreis halbiert dann gerade 10 Ikosaederkanten\Fn{Man veranschauliche sich diese Angaben an einem Modell des Ikosaeders.} und liefert in diesen 10 Kantenmitten die 5 Polpaare für die 5 Teiler \(\mathfrak{G}_{2}\), die in der aus \(S\) und \(U\) zu erzeugenden Diedergruppe \(\mathfrak{G}_{10}\) enthalten sind. Das Ikosaeder ist um die Vertikalachse so gedreht, daß eines dieser fünf Polpaare \NFolio{FR2}{42}(zur Substitution \(U\) gehörig) von der \(\eta\)-Achse ausgeschnitten wird. Diese Anordnung bleibt aber auch dann noch bestehen, wenn wir das Ikosaeder um seine Vertikalachse durch \(180^{0}\) drehen. Von den beiden so noch möglichen Lagen ist in \Go{or-1.2-s5}{§ 5} diejenige bevorzugt, bei der sich am Punkte \(z=0\) (höchsten Punkte der Kugel) in Richtung der positiven reellen \(z\)-Achse unmittelbar eine Ikosaederkante anreiht. Die Mitte dieser Kante ist der eine Pol der Substitution \(T\).

Es besteht nun der Satz: \emph{Die Ikosaedergruppe \(\mathfrak{G}_{60}\) ist bereits aus den beiden Substitutionen:}
\[\EqKey{or-eq-115-1}S=\begin{pmatrix} \varepsilon^{3}, & 0 \\ 0, & \varepsilon^{2} \end{pmatrix},\quad T=\begin{pmatrix} \frac{\varepsilon-\varepsilon^{4}}{\sqrt{5}}, & -\frac{\varepsilon^{2}-\varepsilon^{3}}{\sqrt{5}} \\[7pt] -\frac{\varepsilon^{2}-\varepsilon^{3}}{\sqrt{5}}, & -\frac{\varepsilon-\varepsilon^{4}}{\sqrt{5}} \end{pmatrix}\tag{1}\]
\emph{erzeugbar, so daß sich insbesondere \(U\) in \(S\) und \(T\) darstellen lassen muß.} Da nämlich \(S\), \(T\) und \(S\cdot T\) die Perioden 5, 2 und 3 haben, so erzeugen \(S\) und \(T\) einen Teiler einer durch 30 teilbaren Ordnung. Der einzige solche Teiler ist die \(\mathfrak{G}_{60}\) selbst, da nach \GoV{I}{or-f-FR1-308}{I, 308} kein Teiler \(\mathfrak{G}_{30}\) auftritt. Um \(U\) in \(S\) und \(T\) darzustellen, berechne man unter Benutzung der Schreibweise \Go{or-eq-111-11}{(11)} \Go{or-f-FR2-40}{S. 40} für \(T\) die Substitutionen:
\[T\cdot S^{2}\cdot T\cdot S^{3}=\begin{pmatrix} B^{2}+D^{2}\varepsilon^{3}, & BD(\varepsilon^{2}-1) \\ BD(1-\varepsilon^{3}), & B^{2}+D^{2}\varepsilon^{2} \end{pmatrix},\quad U\cdot S^{3}\cdot T=\begin{pmatrix} -iD\varepsilon, & iB\varepsilon \\ iB\varepsilon^{4}, & iD\varepsilon^{4} \end{pmatrix}.\]
Trägt man die inzwischen berechneten Werte von \(B\) und \(D\) ein, so erweisen sich diese beiden Substitutionen als gleich. Hieraus folgt als Darstellung von \(U\) in \(S\) und \(T\):
\[U=T\cdot S^{2}\cdot T\cdot S^{3}\cdot T\cdot S^{2}.\tag{2}\]

Durch Zusammensetzung der Substitutionen \(S\), \(T\) und \(U\) findet man die folgende \emph{Normaldarstellung der Ikosaedergruppe,} wie sie der oben bezeichneten Anordnung des Ikosaeders in der \(z\)-Kugel entspricht:
\[\begin{aligned} S^{\varkappa}&=\begin{pmatrix} \varepsilon^{3\varkappa}, & 0 \\ 0, & \varepsilon^{2\varkappa} \end{pmatrix},\quad S^{\varkappa}\cdot T\cdot S^{\lambda}=\begin{pmatrix} \varepsilon^{3(\varkappa+\lambda)}\frac{\varepsilon-\varepsilon^{4}}{\sqrt{5}}, & -\varepsilon^{3\varkappa+2\lambda}\frac{\varepsilon^{2}-\varepsilon^{3}}{\sqrt{5}} \\[7pt] -\varepsilon^{2\varkappa+3\lambda}\frac{\varepsilon^{2}-\varepsilon^{3}}{\sqrt{5}}, & -\varepsilon^{2(\varkappa+\lambda)}\frac{\varepsilon-\varepsilon^{4}}{\sqrt{5}} \end{pmatrix}, \\ U\cdot S^{\varkappa}&=\begin{pmatrix} 0, & -\varepsilon^{2\varkappa} \\ \varepsilon^{3\varkappa}, & 0 \end{pmatrix},\quad U\cdot S^{\varkappa}\cdot T\cdot S^{\lambda}=\begin{pmatrix} \varepsilon^{2\varkappa+3\lambda}\frac{\varepsilon^{2}-\varepsilon^{3}}{\sqrt{5}}, & \varepsilon^{2(\varkappa+\lambda)}\frac{\varepsilon-\varepsilon^{4}}{\sqrt{5}} \\[7pt] \varepsilon^{3(\varkappa+\lambda)}\frac{\varepsilon-\varepsilon^{4}}{\sqrt{5}}, & -\varepsilon^{3\varkappa+2\lambda}\frac{\varepsilon^{2}-\varepsilon^{3}}{\sqrt{5}} \end{pmatrix}, \end{aligned}\]
wo \(\varkappa\) und \(\lambda\) unabhängig voneinander die Zahlen 0, 1, 2, 3, 4 durchlaufen sollen. Es liegen hier in der Tat 60 verschiedene Substitutionen vor, die die Gruppe \(\mathfrak{G}_{60}\) erschöpfen. Man müßte also neben der identischen Substitution \(S^{0}=1\) noch 15 Substitutionen der Periode 2, 20 solche der Periode 3 und 24 der Periode 5 nachweisen können. Die Substitutionen \(S\), \(S^{2}\), \(S^{3}\), \(S^{4}\) haben die Periode 5 und alle fünf Substitutionen \(U\cdot S^{\varkappa}\) die \NFolio{FR2}{43}Periode 2. Von den 50 Substitutionen \(S^{\varkappa}\cdot T\cdot S^{\lambda}\), \(U\cdot S^{\varkappa}\cdot T\cdot S^{\lambda}\) müssen also 20 die Periode 5, ebenso viele die Periode 3 und 10 die Periode 2 haben. In der Tat haben die Invariante \(j=0\) und also die Periode 2 die 10 Substitutionen:
\[S^{\varkappa}\cdot T\cdot S^{-\varkappa},\quad U\cdot S^{\varkappa}\cdot T\cdot S^{\varkappa},\quad \varkappa=0, 1, 2, 3, 4,\]
weiter liegt die Invariante \(j=\pm 1\) und also die Periode 3 bei den 20 Substitutionen:
\[S^{\varkappa}\cdot T\cdot S^{-\varkappa\pm 1},\quad U\cdot S^{\varkappa}\cdot T\cdot S^{\varkappa\mp 2},\quad \varkappa=0, 1, 2, 3, 4\]
vor, während 10 von den 20 Substitutionen:
\[S^{\varkappa}\cdot T\cdot S^{-\varkappa\pm 2},\quad U\cdot S^{\varkappa}\cdot T\cdot S^{\varkappa\mp 1},\quad \varkappa=0, 1, 2, 3, 4\]
die Invariante \(\pm(\varepsilon+\varepsilon^{4})\) und die 10 übrigen \(\mp(\varepsilon^{2}+\varepsilon^{3})\) als Invariante, also alle 20 die Periode 5 haben.

Neben den schon in \GoV{I}{or-f-FR1-306}{I, 306} aufgezählten zyklischen Teilern der \(\mathfrak{G}_{60}\) mögen hier auch die nicht-zyklischen Teiler der Ikosaedergruppe angegeben werden. Teiler \(\mathfrak{G}_{30}\) treten nach \GoV{I}{or-f-FR1-308}{I, 308} nicht auf. Ein Teiler \(\mathfrak{G}_{20}\) würde nach dem Sylowschen Satze (\GoV{I}{or-f-FR1-294}{I, 294}) nur einen zyklischen Teiler \(\mathfrak{G}_{5}\) enthalten (da er nicht alle sechs \(\mathfrak{G}_{5}\) enthalten kann) und müßte übrigens sein eigener Normalisator sein (da er sonst ein Normalteiler wäre). Also gäbe es drei konjugierte \(\mathfrak{G}_{20}\) und damit nur drei konjugierte \(\mathfrak{G}_{5}\), während es doch deren sechs gibt. Also kommt kein Teiler \(\mathfrak{G}_{20}\) vor. In einem Teiler \(\mathfrak{G}_{15}\) wäre nach dem Satze von \Sp{Frobenius} (\GoV{I}{or-f-FR1-295}{I, 295}) ein und nur ein Teiler \(\mathfrak{G}_{5}\) enthalten, was auf Grund der eben schon vollzogenen Überlegung zu einem Widerspruch führt. Ein Teiler \(\mathfrak{G}_{12}\) kann weder zyklisch noch diedrisch sein, da in der \(\mathfrak{G}_{60}\) zyklische \(\mathfrak{G}_{12}\) und \(\mathfrak{G}_{6}\) nicht auftreten. Ein Teiler \(\mathfrak{G}_{12}\) stellt also notwendig eine Tetraedergruppe dar, und solcher Gruppen gibt es in der \(\mathfrak{G}_{60}\) nach \GoV{I}{or-f-FR1-307}{I, 307} fünf konjugierte, aber auch nicht mehr; denn in der \(\mathfrak{G}_{60}\) sind nur fünf konjugierte Vierergruppen \(\mathfrak{G}_{4}\) enthalten, zu denen die \(\mathfrak{G}_{12}\) als Normalisatoren gehören. Teiler \(\mathfrak{G}_{10}\) und \(\mathfrak{G}_{6}\) sind notwendig diedrisch. Man stellt sofort sechs konjugierte \(\mathfrak{G}_{10}\) und zehn konjugierte \(\mathfrak{G}_{6}\) fest, die die Normalisatoren der zyklischen \(\mathfrak{G}_{5}\) und \(\mathfrak{G}_{3}\) sind. Nehmen wir noch die fünf konjugierten Vierergruppen \(\mathfrak{G}_{4}\) hinzu, so sind damit alle nicht-zyklischen Teiler der \(\mathfrak{G}_{60}\) aufgezählt. Wegen der späteren Verwendung merken wir noch den Satz an: \emph{Die Teiler der Ikosaedergruppe von kleinstem Index, nämlich dem Index 5, sind die fünf konjugierten Tetraedergruppen \(\mathfrak{G}_{12}\); daran reihen sich mit dem nächst höheren Index 6 die sechs konjugierten Diedergruppen \(\mathfrak{G}_{10}\).}

\Head{\SecKey{1.2-s7}\HeadMark{1.2-h118}{§ 7. Erweiterte Polyedergruppen}§ 7. Erweiterte Polyedergruppen.}
Die unendliche Gruppe \(\mathfrak{G}\) aller Drehungen der \(z\)-Kugel um ihren Mittelpunkt besteht nach \Go{or-f-FR2-31}{S. 31} ff. aus allen linearen Substitutionen:
\[\EqKey{or-eq-119-1}z'=\frac{(A+iB)z+(C+iD)}{(-C+iD)z+(A-iB)},\quad A^{2}+B^{2}+C^{2}+D^{2}=1\tag{1}\] \NFolio{FR2}{44}mit irgendwelchen reellen Zahlen \(A\), \(B\), \(C\), \(D\), die die unter \Go{or-eq-119-1}{(1)} beigefügte Gleichung erfüllen. Diese Gruppe ist einer wichtigen Erweiterung fähig, die zunächst ohne Bezugnahme auf die Polyedergruppen besprochen werden soll. Versteht man unter \(\overline{z}\) fortan den zu \(z\) konjugiert komplexen Wert, so wird durch die weiterhin mit \(\overline{S}_{0}\) zu bezeichnende Transformation des einzelnen Kugelpunktes \(z\) in den Punkt:
\[\EqKey{or-eq-119-2}z'=\frac{-1}{\overline{z}}\tag{2}\]
jeder Kugelpunkt in seinen diametralen übergeführt\Fn{Die Transformation läuft auf einen gleichzeitigen Zeichenwechsel der drei Koordinaten \(\xi\), \(\eta\), \(\zeta\) hinaus, woraus mit Hilfe der Gleichungen \Go{or-eq-85-1}{(1)} und \Go{or-eq-85-3}{(3)} \Go{or-f-FR2-29}{S. 29} ff. leicht die Darstellung durch die Substitution \Go{or-eq-119-2}{(2)} gewonnen wird.}. Die Transformation heiße deshalb kurz „\emph{Diametralsymmetrie}“. Durch eine einfache Rechnung zeigt man, \emph{daß die Diametralsymmetrie mit jeder im Ansatz} \Go{or-eq-119-1}{(1)} \emph{enthaltenen Substitution \(S\) vertauschbar ist.} Die Gruppe \(\mathfrak{G}\) wird demnach durch Zusatz von \(\overline{S}_{0}\) zu einer Gruppe:
\[\overline{\mathfrak{G}}=\mathfrak{G}+\overline{S}_{0}\cdot\mathfrak{G}\tag{3}\]
erweitert, in der \(\mathfrak{G}\) ein Normalteiler des Index 2 ist. Neu hinzu kommen die Substitutionen:
\[\EqKey{or-eq-119-4}z'=\frac{(C+iD)\overline{z}-(A+iB)}{(A-iB)\overline{z}+(C-iD)}\tag{4}\]
oder, wie wir zum besseren Anschluß an \Go{or-eq-119-1}{(1)} unter Ersatz von \(A\), \(B\), \(C\), \(D\) durch \(-C\), \(-D\), \(A\), \(B\) schreiben:
\[\EqKey{or-eq-119-5}z'=\frac{(A+iB)\overline{z}+(C+iD)}{(-C+iD)\overline{z}+(A-iB)},\quad A^{2}+B^{2}+C^{2}+D^{2}=1.\tag{5}\]
Sie werden als „\emph{Substitutionen zweiter Art}“ und ihnen gegenüber die Substitutionen \Go{or-eq-119-1}{(1)} als solche der „\emph{ersten Art}“ bezeichnet. Als Symbole für die Substitutionen \Go{or-eq-119-5}{(5)} benutzen wir \(\overline{S}\), \(\overline{T}\), \(\cdots\).

Soll \(\overline{S}=\overline{S}_{0}\cdot S\) die Periode 2 haben, so muß:
\[\overline{S}^{2}=(\overline{S}_{0}\cdot S)^{2}=\overline{S}_{0}^{2}\cdot S^{2}=S^{2}=1\tag{6}\]
gelten, also \(S\) entweder die identische Substitution sein, was zu \(\overline{S}=\overline{S}_{0}\) führt, oder die Periode 2 besitzen, was in \Go{or-eq-119-4}{(4)} das Verschwinden von \(A\) und also in \Go{or-eq-119-5}{(5)} das von \(C\) fordert. Im letzteren Falle gelangt man zur Substitution:
\[\EqKey{or-eq-120-7}z'=\frac{(A+iB)\overline{z}+iD}{iD\overline{z}+(A-iB)},\quad A^{2}+B^{2}+D^{2}=1,\tag{7}\]
die die Eigenschaft besitzt, daß sie jeden Punkt des Kreises:
\[\EqKey{or-eq-120-8}D(x^{2}+y^{2})-2Bx+2Ay-D=0\tag{8}\] \NFolio{FR2}{45}in sich selbst transformiert. Nach \Go{or-f-FR2-30}{S. 30} wird dieser Kreis auf der Kugel durch die Ebene:
\[\EqKey{or-eq-120-9}B\xi-A\eta+D\zeta=0\tag{9}\]
ausgeschnitten und stellt also einen größten Kugelkreis dar. Man kann auch durch geeignete Auswahl von \(A\), \(B\), \(D\) zu jedem gewünschten größten Kugelkreis gelangen. Die Substitution \Go{or-eq-120-7}{(7)} stellt einfach eine \emph{Spiegelung} (im elementaren Sinne) der \(z\)-Kugel an der Diametralebene \Go{or-eq-120-9}{(9)} oder an dem von ihr ausgeschnittenen größten Kugelkreis \Go{or-eq-120-8}{(8)} dar. Es ist dies aus der Zusammensetzung der Substitution \Go{or-eq-120-7}{(7)} aus einer Substitution \(S\) der Periode 2 mit der Diametralsymmetrie \(\overline{S}_{0}\) einleuchtend; der Kreis \Go{or-eq-120-8}{(8)} ist der „Äquator“ zu den beiden Polen der Substitution \(S\). In der \(z\)-Ebene tauscht die Transformation \Go{or-eq-120-7}{(7)} das Innere des Kreises \Go{or-eq-120-8}{(8)} mit dem Äußeren aus; es handelt sich um die als „\emph{Inversion}“ oder „\emph{Transformation durch reziproke Radien}“ oder kurz „\emph{Spiegelung}“ am Kreise \Go{or-eq-120-8}{(8)} bezeichnete Umformung der \(z\)-Ebene in sich, und der Kreis \Go{or-eq-120-8}{(8)} heißt der „\emph{Inversionskreis}“ oder auch der „\emph{Symmetriekreis}“ der Spiegelung\Fn{Man hat in \Go{or-eq-120-8}{(8)} mit allen Kreisen der \(z\)-Ebene zu tun, die den „Einheitskreis“, d. h. den Kreis des Radius 1 um den Nullpunkt, jeweils in zwei diametralen Punkten schneiden. Vgl. übrigens wegen weiterer Ausführungen „Modulfunkt.“ I, 85 oder „Ellipt. Funkt.“ I, 73.}. \emph{Die Substitutionen zweiter Art} \Go{or-eq-119-5}{(5)} \emph{der Periode 2 sind außer der Diametralsymmetrie \(\overline{S}_{0}\) die Spiegelungen} \Go{or-eq-120-7}{(7)} \emph{an größten Kugelkreisen.}

Da die Diametralsymmetrie \(\overline{S}_{0}\) mit jeder Substitution \Go{or-eq-119-1}{(1)} vertauschbar ist, so entsteht aus jeder Polyedergruppe \(\mathfrak{G}_{m}\) durch Zusatz von \(\overline{S}_{0}\) eine „\emph{erweiterte Polyedergruppe}“ \(\overline{\mathfrak{G}}_{2m}=\mathfrak{G}_{m}+\overline{S}_{0}\cdot\mathfrak{G}_{m}\), in der die ursprüngliche Gruppe \(\mathfrak{G}_{m}\) ein Normalteiler des Index 2 ist. Die Erweiterungsfähigkeit der \(\mathfrak{G}_{m}\) ist auch anschaulich einleuchtend. Das Oktaeder und Ikosaeder werden durch die Diametralsymmetrie in sich übergeführt, und in den erweiterten Gruppen \(\overline{\mathfrak{G}}_{48}\) und \(\overline{\mathfrak{G}}_{120}\) sind demnach, wie wir sogleich am Beispiel des Ikosaeders ausführen, die Spiegelungen an allen Symmetrieebenen des Polyeders enthalten. Anders liegen die Verhältnisse beim Tetraeder, das durch \(S_{0}\Sic{11}\) in das Gegentetraeder übergeführt wird; das letztere wird auch durch die Drehungen der ursprünglichen \(\mathfrak{G}_{12}\) in sich übergeführt. In der erweiterten Tetraedergruppe \(\overline{\mathfrak{G}}_{24}\) treten demnach an Spiegelungen nur diejenigen drei auf, die das Tetraeder mit dem Gegentetraeder austauschen\Fn{Es gibt eine zweite erweiterte Tetraedergruppe \(\overline{\mathfrak{G}}'_{24}\), in der die sechs Spiegelungen an den sechs Symmetrieebenen des Tetraeders enthalten sind; vgl. darüber „Modulfunkt.“ I, 104. Beide Gruppen \(\overline{\mathfrak{G}}_{24}\) und \(\overline{\mathfrak{G}}'_{24}\) sind in der erweiterten Oktaedergruppe \(\overline{\mathfrak{G}}_{48}\) enthalten.}.

Zur Erläuterung diene das für uns wichtigste Beispiel der Ikosaedergruppe. Die 15 Substitutionen der Periode 2 in der \(\mathfrak{G}_{60}\) ergeben nach der obigen Darlegung die 15 Spiegelungen der erweiterten Ikosaedergruppe an den Symmetrieebenen des Ikosaeders. \emph{Die 15 zugehörigen größten} \NFolio{FR2}{47}\emph{Kugelkreise liefern dann eine Zerlegung der Kugelfläche in 120 abwechselnd symmetrische und kongruente sphärische Dreiecke der Winkel \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{5}\), die als die „ikosaedrische Kugelteilung“ bezeichnet wird und in} \Go{or-fig-FR2_046.3}{Fig. 3} \emph{dargestellt ist.} Man denke hier die \(z\)-Kugel von oben angesehen, so daß der Mittelpunkt der Figur der Nullpunkt \(z=0\) ist. Die Ecken der Einteilung sind die Pole der Substitutionen der \(\mathfrak{G}_{60}\). Den 10 um \(z=0\) herumliegenden Dreiecken entspricht eine Fläche des Dodekaeders, 6 um einen Pol einer Substitution der Periode 3 herumliegende Dreiecke aber liefern eine Ikosaederfläche.

\Figs{\OneFig{FR2_046.3}{3}}
\Figs{\OneFig{FR2_046.4}{4}}
In \Go{or-fig-FR2_046.4}{Fig. 4} ist die stereographische Projektion der ikosaedrischen Kugelteilung auf die \(z\)-Ebene dargestellt\Fn{Entsprechend der vorletzten Note wird hier der Einheitskreis je in zwei diametralen Punkten vom einzelnen der 15 Symmetriekreise geschnitten. Man suche in \Go{or-fig-FR2_046.4}{Fig. 4} insbesondere die auf dem Einheitskreis gelegenen 10 Pole der Substitutionen \(U\cdot S^{\varkappa}\) auf.}. In \Go{or-fig-FR2_046.3}{Fig. 3} und \Go{or-fig-FR2_046.4}{4} sind die Dreiecke, um sie als solche noch besser hervortreten zu lassen, abwechselnd schraffiert und frei gelassen. Eine Substitution erster Art der \(\overline{\mathfrak{G}}_{120}\) transformiert dann ein schraffiertes Dreieck stets wieder in ein solches und ebenso ein freies Dreieck wieder in ein freies. Die Substitutionen zweiter Art dagegen tauschen die Dreiecke der beiden Arten aus. Man mache sich deutlich, daß man zu der gesamten ikosaedrischen Kugelteilung gelangt, wenn man an ein einzelnes der 120 Dreiecke anknüpft, dies längs seiner Seiten spiegelt und den Spiegelungsprozeß mit den so neu zu gewinnenden Dreiecken weiter und weiter fortsetzt\Fn{Siehe wegen aller weiteren Ausführungen auch für die übrigen Polyedergruppen „Modulfunkt.“ I, 75, 104 und 197 ff.}.

\Head{\SecKey{1.2-s8}\HeadMark{1.2-h126}{§ 8. Diskontinuitätsbereich einer Gruppe}§ 8. Diskontinuitätsbereich einer Gruppe.}
Es sei \(\mathfrak{G}\) eine der ursprünglichen oder erweiterten Polyedergruppen. Unter Aufnahme einer \Go{or-f-FR2-33}{S. 33} eingeführten Bezeichnung nennen wir zwei Punkte \(z\) und \(z'\) bezüglich \(\mathfrak{G}\) „\emph{äquivalent}“, falls es in \(\mathfrak{G}\) eine Substitution gibt, die \(z\) in \(z'\) überführt. Hieran reiht sich die Erklärung eines von \Sp{Klein} eingeführten grundlegenden Begriffes: \emph{Man bezeichnet als „Diskontinuitätsbereich“ der Gruppe \(\mathfrak{G}\)} [abgekürzt „\textbf{DB}“ geschrieben\Fn{Bereiche werden wie in \GoV{I}{or-f-FR1-87}{I, 87} ff. durch Fettschrift gekennzeichnet.}] \emph{einen Bereich der \(z\)-Ebene oder \(z\)-Kugel, der für jeden Punkt \(z\) einen und nur einen bezüglich \(\mathfrak{G}\) äquivalenten Punkt aufweist}\Fn{\Sp{Klein} bediente sich ursprünglich der Benennung „Fundamentalpolygon“ einer Gruppe, vgl. „Ges. Abh.“ III, 35. Der Begriff „Fundamentalbereich“ wurde später in etwas allgemeinerer Bedeutung gebraucht, vgl. „Ges. Abh.“ III, 637 und „Aut. Funkt.“ II, 4.}. Zur Erläuterung diene zunächst die erweiterte Ikosaedergruppe \(\overline{\mathfrak{G}}_{120}\). Ein einzelnes aus der ikosaedrischen Kugelteilung beliebig herausgegriffenes Dreieck, z. B. das \NFolio{FR2}{48}schraffierte Dreieck, das am Nullpunkt \(z=0\) zunächst sich an die positive reelle \(z\)-Achse anlagert, und das die bei:
\[\EqKey{or-eq-127-1}\left\{\begin{aligned} z_{0}=0,\quad z_{1}&=-\frac{1+\sqrt{5}}{2}+\sqrt{\frac{5+\sqrt{5}}{2}}, \\ z_{2}&=\varepsilon^{2}\left(\frac{3+\sqrt{5}}{4}-\sqrt{\frac{15+3\sqrt{5}}{8}}\right) \end{aligned}\right.\tag{1}\]
gelegenen Pole der Substitutionen \(S\), \(T\) und \(T\cdot S\) zu Ecken hat, ist ein \textbf{DB} der \(\overline{\mathfrak{G}}_{120}\). In der Tat sind keine zwei verschiedene Punkte dieses Dreiecks äquivalent, während andererseits irgend ein Punkt eines freien oder schraffierten Dreiecks mit dem homologen Punkte des ausgewählten Dreiecks äquivalent ist.

Einen \textbf{DB} für die ursprüngliche Ikosaedergruppe \(\mathfrak{G}_{60}\) kann man dadurch bilden, daß man dem eben herausgegriffenen Dreieck sein Spiegelbild längs der reellen \(z\)-Achse anfügt. Als ein \textbf{DB} der \(\mathfrak{G}_{60}\) entsteht so das \emph{Dreieckspaar} der ikosaedrischen Kugelteilung, das neben den Ecken \Go{or-eq-127-1}{(1)} noch die zu \(z_{2}\) konjugierte, den einen Pol der Substitution \(S\cdot T\) bildende Ecke:
\[\overline{z}_{2}=\varepsilon^{3}\left(\frac{3+\sqrt{5}}{4}-\sqrt{\frac{15+3\sqrt{5}}{8}}\right)\tag{2}\]
besitzt. Hierbei ist indessen ein Vorbehalt zu machen. Es sind nämlich je zwei homologe Randpunkte auf den Seiten \(z_{0}z_{2}\) und \(z_{0}\overline{z}_{2}\) des Dreieckspaares äquivalent, indem der eine durch \(S\) in den anderen transformiert wird, und ebenso sind je zwei homologe Randpunkte auf den Seiten \(z_{1}z_{2}\) und \(z_{1}\overline{z}_{2}\) äquivalent, indem sie durch \(T\) ineinander transformiert werden. Man begegnet diesem Hindernis dadurch, daß man etwa nur die auf den beiden Seiten \(z_{0}z_{2}\) und \(z_{1}z_{2}\) gelegenen Randpunkte, nicht jedoch die übrigen, als dem Dreieckspaar angehörig ansieht. Dann ist in der Tat jeder Punkt \(z\) mit einem und nur einem Punkte des Dreieckspaares bezüglich der Gruppe \(\mathfrak{G}_{60}\) äquivalent.

Schneidet man von dem \textbf{DB} einer Gruppe \(\mathfrak{G}\) ein beliebiges Stück ab und ersetzt dies durch ein äquivalentes Stück, so ist auch der in dieser Art abgeänderte Bereich noch ein \textbf{DB} der Gruppe. Man spricht in diesem Sinne von einer „\emph{erlaubten Abänderung}“ eines \textbf{DB}. Bei einer unserer Polyedergruppen \emph{erster} Art, d. h. einer solchen, die noch nicht durch Substitutionen zweiter Art erweitert ist, kann man insbesondere eine erlaubte Abänderung stets in der Art vornehmen, daß der \textbf{DB} ein zusammenhängender, d. h. aus einem Stücke bestehender Bereich bleibt. Mit Rücksicht auf die späteren Anwendungen möge dies erstlich am \textbf{DB} der Tetraedergruppe \(\mathfrak{G}_{12}\) erläutert werden, die wir in der Normalgestalt \Go{or-eq-106-4}{(4)}, \Go{or-eq-106-6}{(6)} \Go{or-f-FR2-37}{S. 37} ff. gegeben annehmen.

Erweitern wir die \(\mathfrak{G}_{12}\) durch die Diametralsymmetrie zur \(\overline{\mathfrak{G}}_{24}\), so finden sich in der \(\overline{\mathfrak{G}}_{24}\) drei den Substitutionen \Go{or-eq-106-4}{(4)} \Go{or-f-FR2-37}{S. 37} entsprechende \NFolio{FR2}{49}Spiegelungen, deren Symmetriekreise auf der Kugel durch die drei Koordinatenebenen \(\xi=0\), \(\eta=0\), \(\zeta=0\) ausgeschnitten werden. Es entsteht die Einteilung der Kugelfläche in acht Oktanten, die zu der durch die Diametralsymmetrie erweiterten Vierergruppe \(\overline{\mathfrak{G}}_{8}\) gehört. \Go{or-fig-FR2_049.5}{Fig. 5} zeigt die Projektion auf die \(z\)-Ebene, wo die Oktanten abwechselnd schraffiert und frei gelassen sind. Verbindet man den Mittelpunkt jedes Oktanten mit den drei Ecken durch die größten Kugelkreise\Fn{In \Go{or-fig-FR2_049.5}{Fig. 5} stark ausgezogen.}, so zerfällt jeder Oktant in drei bezüglich der \(\mathfrak{G}_{12}\) äquivalente Dreiecke. Ein einzelnes dieser Dreiecke, z. B. das in \Go{or-fig-FR2_049.5}{Fig. 5} mit \(ABC\) bezeichnete, ist ein \textbf{DB} der \(\overline{\mathfrak{G}}_{24}\), und als einen \textbf{DB} der \(\mathfrak{G}_{12}\) kann man z. B. das Dreieckspaar \(ABCD\) benutzen. Dabei sind freilich die Randpunkte wieder zu Paaren äquivalent; es gehen nämlich die Seiten \(AB\) und \(AD\) in \(CB\) bzw. \(CD\) über durch die in der \(\mathfrak{G}_{12}\) enthaltenen Substitutionen:
\[\EqKey{or-eq-130-3}\begin{pmatrix} \frac{1+i}{2}, & \frac{1+i}{2} \\[7pt] -\frac{1-i}{2}, & \frac{1-i}{2} \end{pmatrix},\quad \begin{pmatrix} \frac{1-i}{2}, & \frac{1-i}{2} \\[7pt] -\frac{1+i}{2}, & \frac{1+i}{2} \end{pmatrix}.\tag{3}\]
\Go{or-fig-FR2_049.6}{Fig. 6} zeigt nun einen \textbf{DB} der \(\mathfrak{G}_{12}\), der durch eine erlaubte Abänderung aus dem eben konstruierten \textbf{DB} hervorgeht, wobei der Deutlichkeit halber der Maßstab etwas größer gewählt wurde. Die Stücke \(AA'B\) und \(AA'D\) sind durch die äquivalenten Stücke \(CC'B\) und \(CC''D\) ersetzt. Der \textbf{DB} der \(\mathfrak{G}_{12}\) ist nun das Fünfeck \(A'BC'C''D\), wobei die Seiten \(A'B\) und \(A'D\) wieder durch die Substitutionen \Go{or-eq-130-3}{(3)} in \(C'B\) bzw. \(C''D\) übergehen und die beiden Hälften \(CC'\) und \(CC''\) der fünften Seite durch die erste Substitution \Go{or-eq-106-4}{(4)} \Go{or-f-FR2-37}{S. 37} ineinander transformiert werden.

\Figs{\OneFig{FR2_049.5}{5}}
\Figs{\OneFig{FR2_049.6}{6}}
\NFolio{FR2}{50}\Head{\SecKey{1.2-s9}\HeadMark{1.2-h133}{§ 9. Homogene Polyedergruppen}§ 9. Homogene Polyedergruppen.}
Wir gehen jetzt von den nicht-homogenen Substitutionen zu den homogenen:
\[z_{1}'=\alpha z_{1}+\beta z_{2},\quad z_{2}'=\gamma z_{1}+\delta z_{2},\quad \alpha\delta-\beta\gamma=1\tag{1}\]
zurück, die wir nach wie vor unimodular schreiben, und für die wir die symbolische Bezeichnung \(S=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) beibehalten. Von der einzelnen Substitution \(S=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) gilt also jetzt die etwa durch \(-S\) zu bezeichnende Substitution \(\begin{pmatrix} -\alpha, & -\beta \\ -\gamma, & -\delta \end{pmatrix}\) als verschieden. \(S\) geht in \(-S\) durch Zusammensetzung mit der abgekürzt durch \(-1\) zu bezeichnenden Substitution \(\begin{pmatrix} -1, & 0 \\ 0, & -1 \end{pmatrix}\) über. Auf Grund des Gesetzes \Go{or-eq-11-6}{(6)} \Go{or-f-FR2-3}{S. 3} der Zusammensetzung zweier Substitutionen oder auch durch Rückgang auf die Normalgestalt \Go{or-eq-34-11}{(11)} \Go{or-f-FR2-11}{S. 11} beweist man leicht den Satz: \emph{Die Periode 2 hat allein die Substitution \(-1\), und weiter liegt die Periode 3, 4, 5, 6, 8, 10 vor, je nachdem die Invariante der Substitution bzw. den Wert hat:}
\[j=-1, 0,\quad \frac{-1\pm\sqrt{5}}{2}, 1, \pm\sqrt{2},\quad \frac{1\pm\sqrt{5}}{2}.\tag{2}\]

Ist nun \(\mathfrak{G}_{m}\) irgend eine unserer Polyedergruppen, so ordnen wir ihrer einzelnen (nicht-homogenen) Substitution \(S\) die beiden homogenen Substitutionen \(S\) und \(-S\) zu. Da die Substitution \(-1\) mit jeder Substitution \(S\) vertauschbar ist, \emph{so bilden die so zu gewinnenden homogenen Substitutionen eine im Sinne von} \GoV{I}{or-f-FR1-277}{I, 277} \emph{der \(\mathfrak{G}_{m}\)} 1-2-\emph{deutig homomorphe Gruppe \(\mathfrak{G}_{2m}\) der doppelten Ordnung \(2m\), die als eine „homogene Polyedergruppe“ bezeichnet werden soll.} In der \(\mathfrak{G}_{2m}\) liefern die beiden Substitutionen 1 und \(-1\) einen Normalteiler \(\mathfrak{G}_{2}\), dessen Komplement natürlich wieder die „nicht-homogene Polyedergruppe“ \(\mathfrak{G}_{m}\) ist.

Was die Struktur dieser homogenen Polyedergruppen angeht, \emph{so stellen sie, abgesehen von den zyklischen Gruppen, lauter neue Typen dar.} Die homogene zyklische Gruppe \(\mathfrak{G}_{2m}\), die bei der Normaldarstellung aus der Substitution:
\[\EqKey{or-eq-136-3}z_{1}'=e^{\frac{\pi i}{m}}z_{1},\quad z_{2}'=e^{-\frac{\pi i}{m}}z_{2}\tag{3}\]
erzeugbar ist, ist wieder zyklisch.

Die homogene Diedergruppe \(\mathfrak{G}_{4n}\), die entsprechend der Normaldarstellung \Go{or-eq-103-2}{(2)} \Go{or-f-FR2-36}{S. 36} aus den beiden Substitutionen:
\[\EqKey{or-eq-137-4}\left\{\begin{aligned} z_{1}'&=e^{\frac{\pi i}{n}}z_{1},\quad z_{2}'=e^{-\frac{\pi i}{n}}z_{2}, \\ z_{1}'&=-z_{2},\quad z_{2}'=z_{1} \end{aligned}\right.\tag{4}\]
erzeugbar ist, enthält einen zyklischen Normalteiler, der aus der ersten Substitution \Go{or-eq-137-4}{(4)} erzeugt wird, und \(n\) Teiler \(\mathfrak{G}_{4}\). Diese \(n\) \(\mathfrak{G}_{4}\) sind bei \NFolio{FR2}{51}ungeradem \(n\) alle konjugiert, bei geradem \(n\) ergeben sie zwei Systeme zu je \(\frac{1}{2}n\) konjugierten Teilern. Für \(n=2\) gelangt man zur homogenen Vierergruppe \(\mathfrak{G}_{8}\), die aus den beiden Substitutionen:
\[S=\begin{pmatrix} i, & 0 \\ 0, & -i \end{pmatrix},\quad T=\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix}\tag{5}\]
erzeugbar ist. Diese \(\mathfrak{G}_{8}\) enthält, ohne kommutativ zu sein\Fn{Es ist nämlich z. B. \(S\cdot T\neq T\cdot S\).}, nur Normalteiler, nämlich drei \(\mathfrak{G}_{4}\) und ihnen gemeinsam einen Teiler \(\mathfrak{G}_{2}\). Die \(\mathfrak{G}_{8}\) wird wegen ihrer Beziehung zur Hamiltonschen Quaternionenrechnung\Fn{Man vergleiche die Regeln der Zusammensetzung der drei Substitutionen \(S\), \(T\), \(U=S\cdot T\) mit den Regeln der Multiplikation der drei Einheiten \(i\), \(j\), \(k\) in der Quaternionenrechnung.} als „\emph{Quaternionengruppe}“ bezeichnet. Sie ist das niederste Beispiel einer „\emph{Hamiltonschen Gruppe}“; so bezeichnet \Sp{Dedekind}\Fn{„Über Gruppen, deren sämtliche Teiler Normalteiler sind“, Math. Ann. Bd. 48.} jede Gruppe, die, ohne kommutativ zu sein, nur Normalteiler besitzt.

Die homogene Tetraedergruppe \(\mathfrak{G}_{24}\) enthält als umfassendste zyklische Teiler vier konjugierte \(\mathfrak{G}_{6}\) und drei konjugierte \(\mathfrak{G}_{4}\), die als homogene Gruppen den umfassendsten zyklischen Teilern der nicht-homogenen Tetraedergruppe zugehören. Entsprechendes gilt bei den homogenen Gruppen des Oktaeders und Ikosaeders.

Allgemein hat man zwei Arten von Teilern bei den homogenen Polyedergruppen zu unterscheiden, nämlich solche, die die Substitution \(-1\) enthalten und also 1-2-deutig homomorph auf entsprechende Teiler der nicht-homogenen Gruppen bezogen sind, und solche, die \(-1\) nicht enthalten und also \emph{isomorph} mit den entsprechenden nicht-homogenen Teilern sind. Gruppen der zweiten Art, die also keine Ähnlichkeitstransformationen (natürlich von 1 abgesehen) enthalten, werden als „\emph{reine}“ Gruppen bezeichnet. Jeder Teiler \(\mathfrak{G}_{\mu}\) einer unserer Gruppen von gerader Ordnung \(\mu\) enthält nach dem Sylowschen Satze (vgl. \GoV{I}{or-f-FR1-291}{I, 291}) einen Teiler \(\mathfrak{G}_{2}\), und der einzige solche Teiler, den es gibt, besteht aus den Substitutionen \(-1\) und 1. Andererseits hat jeder Teiler \(\mathfrak{G}_{\mu}\), der diese \(\mathfrak{G}_{2}\) enthält, gerade Ordnung \(\mu\). Also gehören zur ersten Art alle Teiler \(\mathfrak{G}_{\mu}\) gerader Ordnung \(\mu\), zur zweiten Art also zu den reinen Gruppen alle Teiler ungerader Ordnung \(\mu\).

Die einzigen Teiler ungerader Ordnung, die bei den nicht-homogenen Polyedergruppen auftreten, sind nun die \emph{zyklischen} Teiler \(\mathfrak{G}_{\mu}\) \emph{ungerader} Ordnung \(\mu\). Die zugehörige homogene Gruppe \(\mathfrak{G}_{2\mu}\) ist entsprechend \Go{or-eq-136-3}{(3)} aus der Substitution:
\[z_{1}'=e^{\frac{\pi i}{\mu}}z_{1},\quad z_{2}'=e^{-\frac{\pi i}{\mu}}z_{2}\tag{6}\]
erzeugbar. In dieser \(\mathfrak{G}_{2\mu}\) weist man nun in der Tat sofort einen mit der nicht-homogenen \(\mathfrak{G}_{\mu}\) isomorphen Teiler nach, der einfach als erzeugende Substitution:
\[z_{1}'=-e^{\frac{\pi i}{\mu}}z_{1},\quad z_{2}'=-e^{-\frac{\pi i}{\mu}}z_{2}\tag{7}\] \NFolio{FR2}{52}hat. \emph{Die in den homogenen Polyedergruppen \(\mathfrak{G}_{2m}\) enthaltenen Teiler sind} 1-2-\emph{deutig homomorph auf die entsprechenden Teiler der nicht-homogenen Gruppen \(\mathfrak{G}_{m}\) bezogen, mit alleiniger Ausnahme der zyklischen Teiler ungerader Ordnung der \(\mathfrak{G}_{2m}\), die den entsprechenden zyklischen Teilern der \(\mathfrak{G}_{m}\) isomorph sind.}

Um zu dem ursprünglichen Ansatz am Eingang dieses Kapitels (\Go{or-f-FR2-24}{S. 24}) zurückzukehren, würde jetzt noch übrigbleiben, die gewonnenen homogenen Gruppen mit zyklischen Gruppen \(\mathfrak{G}_{\lambda}\) von Ähnlichkeitstransformationen:
\[z_{1}'=e^{\frac{2i\pi}{\lambda}k}z_{1},\quad z_{2}'=e^{\frac{2i\pi}{\lambda}k}z_{2},\quad k=0, 1, 2, \cdots, \lambda-1\tag{8}\]
zusammenzusetzen. Doch haben die so entstehenden Gruppen weiterhin kein besonderes Interesse.

\selectlanguage{german}\frenchspacing
\UnitStart{1.3}{PART ONE, CHAPTER 3}{1.3. Ikosaedergleichung und ihre Resolventen}
\Source{Braunschweig: Vieweg, 1926, pp.~52--75}
\PaperTitle{Drittes Kapitel.\NL Ikosaedergleichung und ihre Resolventen.}
\Head{\SecKey{1.3-s1}\HeadMark{1.3-h142}{§ 1. Invarianten der Ikosaedergruppe}§ 1. Invarianten der Ikosaedergruppe.}
Die Invarianten der homogenen Polyedergruppen \(\mathfrak{G}_{2m}\) und die zugehörigen Formenprobleme sind leicht nach den allgemeinen Regeln von \Go{or-f-FR2-15}{S. 15} ff. aufzustellen. Diese Formenprobleme sind aber für uns keineswegs alle von gleicher Bedeutung. Man erkannte nämlich leicht in den Polyedergruppen mit alleiniger Ausnahme der Ikosaedergruppe „metazyklische Gruppen“ (vgl. \GoV{I}{or-f-FR1-284}{I, 284}). Die nicht-homogene Ikosaedergruppe \(\mathfrak{G}_{60}\) aber liefert uns gerade die erste derjenigen einfachen nicht-metazyklischen Gruppen, deren nähere algebraische Erforschung zufolge der Einleitung (\Go{or-f-FR2-1}{S. 1}) Gegenstand unserer neuen Entwicklungen sein sollte. Wir wenden uns demnach sogleich zur Ikosaedergruppe\Fn{Siehe wegen der übrigen Gruppen „Ikos.“, S. 62 ff.}.

Setzt man nach Vorschrift von \Go{or-f-FR2-16}{S. 16} absolute Invarianten der Ikosaedergruppe \(\mathfrak{G}_{60}\) als Produkte „äquivalenter“ linearer Formen an, d. h. solcher Formen, die aus einer unter ihnen durch die Substitutionen der Gruppe hervorgehen, so gelangt man zu Formen \(60^{\text{sten}}\) Grades, deren Nullpunkte 60 äquivalente Punkte \(z\) der ikosaedrischen Kugelteilung sind. Entsprechend den Ausführungen von \Go{or-f-FR2-16}{S. 16} haben wir dabei drei besondere Fälle zu nennen. Rücken die 60 äquivalenten Punkte zu je dreien in die Mittelpunkte der 20 Ikosaederflächen zusammen, so ist die Form die dritte Potenz einer Form \(20^{\text{sten}}\) Grades, die \(\varphi(z_{1}, z_{2})\) heiße und vielleicht erst eine relative Invariante darstellt. Entsprechend gelangen wir zu einer Invariante \(30^{\text{sten}}\) Grades \(\psi(z_{1}, z_{2})\), deren Nullpunkte die 30 Kantenmitten des Ikosaeders sind, und endlich zu einer Form \NFolio{FR2}{53}\(12^{\text{ten}}\) Grades \(\chi(z_{1}, z_{2})\), deren Nullpunkte die 12 Ikosaederecken sind. Diese drei Invarianten sollen als die „\emph{Grundformen}“ des Ikosaeders bezeichnet werden.

Um zu prüfen, ob die Grundformen relative oder absolute Invarianten sind, und um die Grundformen wirklich aufzustellen, denken wir die Ikosaedergruppe in der Normalgestalt von \Go{or-f-FR2-42}{S. 42} gegeben und behalten die Bezeichnung \(S\), \(T\) und \(U\) für die daselbst so benannten Substitutionen bei. Da \(T\) als homogene Substitution die Periode 4 hat, aber \(T^{2}=-1\) ist, so wird z. B. die Form \(\chi(z_{1}, z_{2})\) als solche geraden Grades gegenüber \(T\) höchstens Zeichenwechsel erfahren können. Indessen ist die fünfte Potenz von \(\chi(z_{1}, z_{2})\) absolut invariant, so daß \(\chi(z_{1}, z_{2})\) selbst gegenüber irgend einer Substitution der Gruppe höchstens eine fünfte Einheitswurzel als Faktor annehmen kann. Also bleibt \(\chi(z_{1}, z_{2})\) gegenüber \(T\) absolut invariant. Ebenso findet man, daß \(\chi(z_{1}, z_{2})\) gegenüber \(S\cdot T\) unverändert bleibt. Dann aber ist diese Form auch invariant gegenüber \(S=(S\cdot T)\cdot T^{-1}\) und damit gegenüber allen Substitutionen der Gruppe, die ja aus \(S\) und \(T\) erzeugbar ist. Ebenso verfährt man bei den beiden anderen Formen: \emph{Die drei Grundformen \(\psi\), \(\varphi\), \(\chi\) des Ikosaeders sind absolute Invarianten der Ikosaedergruppe.}

Nach \Go{or-f-FR2-15}{S. 15} ist jede Kovariante einer Grundform selbst wieder eine Invariante der \(\mathfrak{G}_{60}\). Zufolge \GoV{I}{or-f-FR1-131}{I, 131} haben wir eine solche Kovariante in der Hesseschen Determinante der Grundform \(12^{\text{ten}}\) Grades \(\chi(z_{1}, z_{2})\). Diese Hessesche Determinante ist vom \(20^{\text{sten}}\) Grade und muß demnach zur Grundform \(\varphi(z_{1}, z_{2})\) führen; denn diese ist die einzige Invariante \(20^{\text{sten}}\) Grades bis auf einen konstanten Faktor, der hier zunächst überall bei unseren Formen noch zugesetzt werden mag. Wir haben ferner nach \GoV{I}{or-eq-383-11}{(11)} in \GoV{I}{or-f-FR1-131}{I, 131} eine Invariante \(30^{\text{sten}}\) Grades in der Funktionaldeterminante von \(\varphi(z_{1}, z_{2})\) und \(\chi(z_{1}, z_{2})\). Diese muß dann zur Grundform \(\psi(z_{1}, z_{2})\) führen, die als einzige Invariante des Grades 30 wieder bis auf einen konstanten Faktor eindeutig bestimmt ist. Indem wir den Zusatz geeigneter Faktoren vorbehalten, merken wir den Satz an: \emph{Die Grundform \(\varphi(z_{1}, z_{2})\) ist die Hessesche Determinante von \(\chi(z_{1}, z_{2})\), während die Grundform \(\psi(z_{1}, z_{2})\) die Funktionaldeterminante von \(\varphi(z_{1}, z_{2})\) und \(\chi(z_{1}, z_{2})\) ist.}

Zur wirklichen Gewinnung der Form \(\chi(z_{1}, z_{2})\) beachte man, daß die „lineare Form“ \(z_{1}\) ihren Nullpunkt in einer Ikosaederecke hat. Entsprechend geht sie, abgesehen von konstanten Faktoren, durch die Substitutionen der homogenen Ikosaedergruppe in nur 12 verschiedene lineare Formen:
\[z_{1},\quad z_{2},\quad (\varepsilon-\varepsilon^{4})\varepsilon^{3\varkappa}z_{1}-(\varepsilon^{2}-\varepsilon^{3})\varepsilon^{2\varkappa}z_{2},\quad (\varepsilon^{2}-\varepsilon^{3})\varepsilon^{3\varkappa}z_{1}+(\varepsilon-\varepsilon^{4})\varepsilon^{2\varkappa}z_{2}\]
mit \(\varkappa=0,\penalty300  1,\penalty300  2,\penalty300  3,\penalty300  4\) über, wie die \Go{or-f-FR2-42}{S. 42} angegebene Normalgestalt der Ikosaedergruppe lehrt. Das Produkt dieser zwölf Formen kürzen wir noch um den Faktor \(-25\sqrt{5}\) und gewinnen damit die Grundform:
\[\EqKey{or-eq-147-1}\chi(z_{1}, z_{2})=z_{1}z_{2}(z_{1}^{10}+11z_{1}^{5}z_{2}^{5}-z_{2}^{10}).\tag{1}\] \NFolio{FR2}{54}Zufolge des letzten Satzes stellen wir dann weiter die Formen \(\varphi(z_{1}, z_{2})\) und \(\psi(z_{1}, z_{2})\) so dar:
\[\varphi(z_{1}, z_{2})=\frac{-1}{121}\begin{vmatrix} \frac{\partial^{2}\chi}{\partial z_{1}^{2}}, & \frac{\partial^{2}\chi}{\partial z_{1}\partial z_{2}} \\[7pt] \frac{\partial^{2}\chi}{\partial z_{2}\partial z_{1}}, & \frac{\partial^{2}\chi}{\partial z_{2}^{2}} \end{vmatrix},\quad \psi(z_{1}, z_{2})=\frac{1}{20}\begin{vmatrix} \frac{\partial\varphi}{\partial z_{1}}, & \frac{\partial\varphi}{\partial z_{2}} \\[7pt] \frac{\partial\chi}{\partial z_{1}}, & \frac{\partial\chi}{\partial z_{2}} \end{vmatrix}\tag{2}\]
und gewinnen damit aus \Go{or-eq-147-1}{(1)} leicht folgende Gestalten der beiden Grundformen \(\varphi\) und \(\psi\):
\[\varphi(z_{1}, z_{2})=(z_{1}^{20}+z_{2}^{20})-228(z_{1}^{15}z_{2}^{5}-z_{1}^{5}z_{2}^{15})+494z_{1}^{10}z_{2}^{10},\tag{3}\]
\[\left\{\begin{aligned} \psi(z_{1}, z_{2})&=(z_{1}^{30}+z_{2}^{30})+522(z_{1}^{25}z_{2}^{5}-z_{1}^{5}z_{2}^{25}) \\ &-10005(z_{1}^{20}z_{2}^{10}+z_{1}^{10}z_{2}^{20}). \end{aligned}\right.\tag{4}\]

Mittels zweier nicht zugleich verschwindender Parameter \(a\), \(b\) stelle man aus \(\varphi\) und \(\psi\) die Schar von Formen \(60^{\text{sten}}\) Grades:
\[\EqKey{or-eq-148-5}a\varphi(z_{1}, z_{2})^{3}+b\psi(z_{1}, z_{2})^{2}\tag{5}\]
her. Man kann dann über das Verhältnis \(a:b\) der Parameter \(a\), \(b\) in einer und nur einer Weise so verfügen, daß die Form \Go{or-eq-148-5}{(5)} an einer beliebig vorgeschriebenen Stelle des \textbf{DB} der Ikosaedergruppe (vgl. \Go{or-f-FR2-48}{S. 48}) verschwindet, da diese Forderung für \(a\), \(b\) eine Gleichung ersten Grades mit nicht zugleich verschwindenden Koeffizienten liefert. Die Form \Go{or-eq-148-5}{(5)} als solche vom \(60^{\text{sten}}\) Grade hat nun im ganzen 60 Nullpunkte auf der \(z\)-Kugel, die, insofern wir in \Go{or-eq-148-5}{(5)} eine Invariante vor uns haben, 60 bezüglich der \(\mathfrak{G}_{60}\) äquivalente Punkte darstellen. Diese 60 Punkte fallen für \(b=0\) zu je drei in die 20 Flächenmitten des Ikosaeders und für \(a=0\) zu je zwei in die 30 Kantenmitten. Weiter ist dann zunächst festzustellen, wie wir \(a\) und \(b\) zu wählen haben, damit die 60 Nullpunkte zu je fünf in die 12 Ikosaederecken fallen. In diesem Falle liefert die Form \Go{or-eq-148-5}{(5)} bis auf einen konstanten Faktor \(c\) die fünfte Potenz von \(\chi(z_{1}, z_{2})\), so daß die Gleichung:
\[a\varphi(z_{1}, z_{2})^{3}+b\psi(z_{1}, z_{2})^{2}=c\chi(z_{1}, z_{2})^{5}\]
identisch besteht. Da \(a\neq 0\) ist, so darf \(a=1\) gesetzt werden. Dann gilt weiter \(b=-1\), da \(\chi\) mit \(z_{2}\) verschwindet und also der links stehende Ausdruck kein von \(z_{2}\) unabhängiges Glied aufweisen darf. Wir tragen endlich \(z_{1}=1\), \(z_{2}=1\) und also \(\varphi=4\cdot 124\), \(\psi=-8\cdot 2501\), \(\chi=11\) ein, woraus sich \(c=-12^{3}\) ergibt: \emph{Die eine nach} \Go{or-f-FR2-19}{S. 19} \emph{zwischen den drei Invarianten \(\varphi\), \(\psi\) und \(\chi\) bestehende identische Relation ist somit gegeben durch:}
\[\EqKey{or-eq-148-6}\varphi^{3}-\psi^{2}+12^{3}\chi^{5}=0.\tag{6}\]

\NFolio{FR2}{55}In Übereinstimmung mit den Ausführungen von \Go{or-f-FR2-18}{S. 18} besteht ferner der Satz: \emph{Jede Invariante \(J(z_{1}, z_{2})\) der Ikosaedergruppe ist mittels der drei Grundformen \(\varphi\), \(\psi\), \(\chi\) in der Gestalt:}
\[\EqKey{or-eq-149-7}J(z_{1}, z_{2})=c\varphi^{k}\psi^{l}\chi^{m}\prod_{\nu=1}^{n}(a_{\nu}\varphi^{3}+b_{\nu}\psi^{2})\tag{7}\]
\emph{darstellbar.} Die Invariante ist nämlich durch ihre Nullpunkte bis auf einen konstanten Faktor \(c\) bestimmt. Das System dieser Nullpunkte geht aber bei allen Drehungen der Ikosaedergruppe in sich über. Der Darstellung \Go{or-eq-149-7}{(7)} liegt die Annahme zugrunde, daß in den Flächenmitten des Ikosaeders je ein \(k\)-facher Nullpunkt liegt, in den Kantenmitten je ein \(l\)-facher und in den Ecken je ein \(m\)-facher, während darüber hinaus im \textbf{DB} der \(\mathfrak{G}_{60}\) noch \(n\) einfache Nullpunkte auftreten, die aber auch zu Nullpunkten höherer Ordnung zusammenrücken dürfen.

\Head{\SecKey{1.3-s2}\HeadMark{1.3-h150}{§ 2. Formenproblem der Ikosaedergruppe}§ 2. Formenproblem der Ikosaedergruppe.}
Nach den Regeln von \Go{or-f-FR2-20}{S. 20} ff. ist das Formenproblem der Ikosaedergruppe \(\mathfrak{G}_{120}\) in folgender Art anzusetzen: Es werden drei an die Bedingung:
\[u^{3}-v^{2}+12^{3}w^{5}=0\tag{1}\]
gebundene, im übrigen aber frei wählbare komplexe Zahlen \(u\), \(v\), \(w\) vorgeschrieben, und es sollen dann die drei Gleichungen:
\[\varphi(z_{1}, z_{2})=u,\quad \psi(z_{1}, z_{2})=v,\quad \chi(z_{1}, z_{2})=w\tag{2}\]
nach \(z_{1}\), \(z_{2}\) gelöst werden. Der algebraische Charakter dieses Problems ist bereits durch die allgemeinen Darlegungen von \Go{or-f-FR2-21}{S. 21} ff. erschöpfend bezeichnet. Da die Koeffizienten der Grundformen rationale ganze Zahlen sind, so ist der zunächst zugrunde zu legende Funktionenkörper:
\[(\mathfrak{R}, u, v, w),\tag{3}\]
wo \(\mathfrak{R}\) der rationale Zahlkörper ist. Es besteht dann der Satz: \emph{Das Formenproblem der Ikosaedergruppe \(\mathfrak{G}_{120}\) hat 120 Lösungen \(z_{1}\), \(z_{2}\), die nach den nötigen Adjunktionen numerischer Irrationalitäten aus einer unter ihnen rational, nämlich mittels der 120 Substitutionen der \(\mathfrak{G}_{120}\), berechenbar sind.} Aus der Normalgestalt der \(\mathfrak{G}_{120}\) geht hervor, \emph{daß bei Darstellung aller Lösungen durch eine die Adjunktion der primitiven fünften Wurzel der Einheit \(\varepsilon\) als numerischer Irrationalität erforderlich und hinreichend ist.}

Im Funktionenkörper \((\mathfrak{R},\penalty300  \varepsilon,\penalty300  u,\penalty300  v,\penalty300  w)\) ist das Formenproblem gleichwertig mit der Aufgabe der Lösung einer Normalgleichung \(120^{\text{sten}}\) Grades, deren Galoissche Gruppe mit der homogenen Ikosaedergruppe \(\mathfrak{G}_{120}\) isomorph ist. Die Kompositionsreihe dieser \(\mathfrak{G}_{120}\) ist nun durch \(\mathfrak{G}_{120}\), \(\mathfrak{G}_{2}\), \(\mathfrak{G}_{1}\) gegeben, wo \(\mathfrak{G}_{2}\) der aus den beiden Substitutionen 1 und \(-1\) bestehende Normalteiler ist. Irgend einem Normalteiler der \(\mathfrak{G}_{120}\) ist \NFolio{FR2}{56}nämlich bei der 1-2-deutigen Beziehung der \(\mathfrak{G}_{120}\) auf die nicht-homogene \(\mathfrak{G}_{60}\) wieder ein Normalteiler der \(\mathfrak{G}_{60}\) zugeordnet. Die \(\mathfrak{G}_{60}\) hat aber nur die Normalteiler \(\mathfrak{G}_{60}\) und \(\mathfrak{G}_{1}\), von denen der letztere die genannte Gruppe \(\mathfrak{G}_{2}\) liefert. Das zugehörige Komplement \(\overline{\mathfrak{G}}_{60}=\mathfrak{G}_{120}/\mathfrak{G}_{2}\) ist mit der nicht-homogenen Ikosaedergruppe isomorph\Fn{Während die \(\mathfrak{G}_{60}\) isomorph ist mit der alternierenden Permutationsgruppe fünften Grades, hat die \(\mathfrak{G}_{120}\) mit der symmetrischen Permutationsgruppe dieses Grades, wie man sieht, nichts zu tun.}.

Nach den Grundsätzen der Galoisschen Theorie (\GoV{I}{or-f-FR1-383}{I, 383} ff.) ist somit die Lösung des Formenproblems der Ikosaedergruppe oder die Lösung der gleichwertigen Normalgleichung \(120^{\text{sten}}\) Grades in zwei Schritte zerlegbar: \emph{Nach Lösung einer Normalgleichung \(60^{\text{sten}}\) Grades mit der einfachen Galoisschen Gruppe \(\mathfrak{G}_{60}\) hat man nur noch der \(\mathfrak{G}_{2}\) entsprechend eine Quadratwurzel zu ziehen.}

Zur Herstellung der Gleichung \(60^{\text{sten}}\) Grades bilde man aus \(z_{1}\), \(z_{2}\) den Quotienten \(z=z_{1}:z_{2}\), der gegenüber der \(\mathfrak{G}_{2}\) invariant ist. Man wird hierdurch zur nicht-homogenen \(\mathfrak{G}_{60}\) zurückgeführt. Entsprechend stelle man aus den Grundformen der Ikosaedergruppe die gebrochene Funktion:
\[\EqKey{or-eq-154-4}Z=-\frac{\varphi^{3}}{12^{3}\chi^{5}}=1-\frac{\psi^{2}}{12^{3}\chi^{5}}\tag{4}\]
nullter Dimension in den \(z_{1}\), \(z_{2}\) her, die demnach von \(z\) allein abhängt. In entwickelter Gestalt kann man die beiden in \Go{or-eq-154-4}{(4)} gegebenen Darstellungen von \(Z\) in der Proportion zusammenfassen:
\[\EqKey{or-eq-154-5}\begin{aligned} Z:(Z-1):1&=\left((z^{20}+1)-228(z^{15}-z^{5})+494z^{10}\right)^{3} \\ &:\left((z^{30}+1)+522(z^{25}-z^{5})-10005(z^{20}+z^{10})\right)^{2} \\ &:-12^{3}\left(z(z^{10}+11z^{5}-1)\right)^{5}. \end{aligned}\tag{5}\]

Hier haben wir die „\emph{Ikosaedergleichung}“ vor uns, die im Mittelpunkte von \Sp{Kleins} Theorie des Ikosaeders steht\Fn{Vgl. „Ikos.“, S. 60 ff.}. Sie ist \emph{im Funktionenkörper \((\mathfrak{R}, \varepsilon, Z)\) irreduzibel} und bleibt auch bei Adjunktion weiterer „numerischer“ Irrationalitäten irreduzibel (vgl. \Go{or-f-FR2-21}{S. 21} ff.). Sie ist eine \emph{Normalgleichung} mit einer zur Ikosaeder-\(\mathfrak{G}_{60}\) isomorphen Galoisschen Gruppe, und ihre sämtlichen Wurzeln berechnen sich aus einer ersten unter ihnen mittels der sechzig Substitutionen der nicht-homogenen Ikosaedergruppe.

Nach Lösung der Ikosaedergleichung \Go{or-eq-154-5}{(5)} erfordert die Erledigung des Formenproblems nur noch das Ausziehen einer Quadratwurzel. Man kann zu diesem Zwecke an die Gleichung:
\[\frac{\varphi(z_{1}, z_{2})\chi(z_{1}, z_{2})}{\psi(z_{1}, z_{2})}=z_{2}^{2}\frac{\varphi(z, 1)\chi(z, 1)}{\psi(z, 1)}\] \NFolio{FR2}{57}anknüpfen. Die fragliche Quadratwurzel ist also:
\[\EqKey{or-eq-156-6}z_{2}=\pm\sqrt{\frac{uw\psi(z, 1)}{v\varphi(z, 1)\chi(z, 1)}},\tag{6}\]
wo man für \(z\) eine Lösung der Ikosaedergleichung einzusetzen hat.

Entsprechend den rationalen Koeffizienten der Ikosaedergleichung \Go{or-eq-154-5}{(5)} hat man der algebraischen Behandlung dieser Gleichung zunächst den Funktionenkörper \((\mathfrak{R}, Z)\) zugrunde zu legen. Der Galoissche Körper der Ikosaedergleichung enthält mit den beiden Wurzeln \(z\) und \(\varepsilon z\) dieser Gleichung auch ihren Quotienten \(\varepsilon\), \emph{so daß die primitive fünfte Einheitswurzel \(\varepsilon\) eine „natürliche“ Irrationalität der Ikosaedergleichung ist.} Der Galoissche Körper der Ikosaedergleichung ist dann einfach der Körper \((\mathfrak{R}, \varepsilon, z)\); denn dieser Körper enthält \((\mathfrak{R}, Z)\) als echten Teiler, und in ihm sind alle sechzig Lösungen der Ikosaedergleichung enthalten. \emph{In bezug auf \((\mathfrak{R}, Z)\) ist nun \((\mathfrak{R}, \varepsilon, z)\) ein Körper des Grades \(4\cdot 60\), und entsprechend hat die Ikosaedergleichung} \Go{or-eq-154-5}{(5)} \emph{vor Adjunktion von \(\varepsilon\) eine Galoissche Gruppe \(\mathfrak{G}_{240}\) der Ordnung 240, in der die \(\mathfrak{G}_{60}\) ein Normalteiler des Index 4 ist.} Man gewinnt die \(\mathfrak{G}_{240}\) aus der als Permutationsgruppe hergestellten \(\mathfrak{G}_{60}\) durch Zusatz der zyklischen Gruppe \(\mathfrak{G}_{4}\), die man durch wiederholten Ersatz von \(\varepsilon\) durch \(\varepsilon^{2}\) erzeugt. Bei diesem Ersatz gehen die Ikosaedersubstitutionen (vgl. \Go{or-f-FR2-42}{S. 42}) ineinander über, so daß in der Tat die \(\mathfrak{G}_{60}\) einen Normalteiler darstellt.

In diesem Zusammenhang kann man eine wichtige funktionentheoretische Erklärung für die Gruppe \(\mathfrak{G}_{60}\) geben. Durch \Go{or-eq-154-5}{(5)} ist \(Z\) als eine Funktion \(60^{\text{sten}}\) Grades von \(z\) gegeben in der Art, daß einem beliebig vorgeschriebenen komplexen Werte \(Z\) ein System von 60 bezüglich der \(\mathfrak{G}_{60}\) äquivalenten Punkten \(z\) der \(z\)-Kugel zugehört, in denen die fragliche rationale Funktion den vorgeschriebenen Wert \(Z\) annimmt. Diese 60 Punkte sind im allgemeinen durchweg verschieden. Nur für \(Z=0\) fallen die 60 äquivalenten Punkte \(z\) zu je 3 in die 20 Flächenmitten des Ikosaeders (Nullpunkte der Grundform \(\varphi\)), für \(Z=1\) fallen sie zu je 2 in die 30 Kantenhalbierungspunkte und für \(Z=\infty\) zu je 5 in die 12 Ikosaederecken. Bildet man demnach die \(z\)-Kugel mittels der Funktion \(Z\) auf die \(Z\)-Ebene ab, so gelangt man zu einer \emph{60-blättrigen Riemannschen Fläche über der \(Z\)-Ebene,} deren einzelnes Blatt einem Dreieckspaare der ikosaedrischen Kugelteilung entspricht. Diese Fläche ist nur bei \(Z=0\), 1 und \(\infty\) verzweigt, und zwar finden sich bei \(Z=0\) zwanzig dreiblättrige Verzweigungspunkte, bei \(Z=1\) dreißig zweiblättrige und bei \(Z=\infty\) zwölf fünfblättrige\Fn{Über derartige „regulär verzweigte Riemannsche Flächen“ vergleiche man \Sp{Klein}, „Ges. Abh.“ III, 656 und 121 ff. sowie „Modulfunkt.“ I, 319 und 333.}.

Auf dieser Fläche ist nun die 60-deutige algebraische Funktion \(z\) von \(Z\) eine eindeutige Funktion des Ortes. Dabei stellen sich alle 60 Zweige in einem ersten, der \(z\) heiße, durch die 60 Substitutionen der \NFolio{FR2}{58}nicht-homogenen \(\mathfrak{G}_{60}\) dar. Da die Fläche zusammenhängend ist, so ist es möglich, von einem ersten, den Zweig \(z\) tragenden Blatte durch Umläufe um die Verzweigungspunkte zu allen übrigen Blättern zu gelangen und damit auch \(z\) stetig in alle übrigen Zweige unserer algebraischen Funktion überzuführen. Man kann das Sachverhältnis auch so auffassen, daß man nur mit der einfachen \(Z\)-Ebene arbeitet und die 60 Wurzeln \(z\), \(z'\), \(z''\), \(\cdots\) der Ikosaedergleichung in irgend einer Anordnung nebeneinander stellt. Bei irgend einem geschlossenen Umlauf von \(Z\) in seiner Ebene von einer Anfangsstelle \(Z\) aus zu dieser Stelle zurück reproduzieren sich die Wurzeln in einer gewissen Reihenfolge \(z^{(i)}\), \(z^{(k)}\), \(z^{(l)}\), \(\cdots\). Damit die Wurzeln eindeutig fortsetzbar sind, wolle man bei den geschlossenen Umläufen nur die Verzweigungspunkte \(Z=0\), 1 und \(\infty\) vermeiden. Die auf diese Weise zu gewinnenden Permutationen der 60 Wurzeln der Ikosaedergleichung bilden dann gerade die mit der Ikosaeder-\(\mathfrak{G}_{60}\) isomorphe, einfach transitive Permutationsgruppe \(\mathfrak{G}_{60}\), die die Galoissche Gruppe der Ikosaedergleichung bei Zugrundelegung des Körpers \((\mathfrak{R}, \varepsilon, Z)\) ist. Entsprechend ihrer Herstellung mittels der geschlossenen Umläufe des einen in der Ikosaedergleichung auftretenden „\emph{Parameters}“ \(Z\) in seiner Ebene heißt die fragliche Permutationsgruppe die „\emph{Monodromiegruppe}“ der Gleichung \Go{or-eq-154-5}{(5)}\Fn{Die Monodromiegruppe ist von \Sp{Hermite} eingeführt; vgl. die Pariser Compt. Rend., Bd. 32, S. 458 (1851).}.

Wir haben also hier sowie weiterhin bei der Betrachtung von Gleichungen mit einem Parameter, d. h. bei der Untersuchung von algebraischen Funktionen eines Argumentes, zwischen der „Galoisschen Gruppe“ und der „Monodromiegruppe“ zu unterscheiden. Für unsere Ikosaedergleichung ist die Galoissche Gruppe bezüglich des Körpers \((\mathfrak{R}, Z)\) die oben bezeichnete \(\mathfrak{G}_{240}\), und erst nach Adjunktion von \(\varepsilon\) reduziert sich die Galoissche Gruppe auf die Monodromiegruppe \(\mathfrak{G}_{60}\).

\Head{\SecKey{1.3-s3}\HeadMark{1.3-h161}{§ 3. Resolvente fünften Grades der Ikosaedergleichung}§ 3. Resolvente fünften Grades der Ikosaedergleichung.}
Nach \GoV{I}{or-f-FR1-381}{I, 381} ff. entspricht den umfassendsten echten Teilern der Ikosaeder-\(\mathfrak{G}_{60}\), nämlich den fünf konjugierten Tetraeder-\(\mathfrak{G}_{12}\) eine Resolvente niedersten, nämlich fünften Grades der Ikosaedergleichung. Zur Aufstellung dieser Resolvente benutzen wir eine von \Sp{Klein} erdachte funktionentheoretisch-geometrische Methode, die er mit großem Erfolg insbesondere bei der Untersuchung der Modulargleichungen der elliptischen Funktionen angewandt hat\Fn{Vgl. „Ges. Abh.“ III, 35 ff. und insbesondere III, 81 ff.}.

Die \Go{or-f-FR2-42}{S. 42} mit \(T\) und \(U\) bezeichneten Substitutionen der \(\mathfrak{G}_{60}\) liefern in \(T\), \(U\), \(T\cdot U\), 1 eine der fünf Vierergruppen \(\mathfrak{G}_{4}\). Die durch die Diametralsymmetrie erweiterte \(\overline{\mathfrak{G}}_{8}\) enthält drei Spiegelungen, deren Symmetriekreise die reelle \(z\)-Achse und die beiden aus \Go{or-fig-FR2_046.4}{Fig. 4} (S. 46) leicht herausfindbaren, zu dieser Achse senkrecht verlaufenden Symmetriekreise \NFolio{FR2}{59}der ikosaedrischen Teilung sind. Sie zerlegen die Kugeloberfläche in acht bezüglich der \(\overline{\mathfrak{G}}_{8}\) äquivalente Oktanten. In zwei benachbarten unter diesen acht Oktanten grenzen wir nun genau nach Vorschrift von \Go{or-fig-FR2_049.6}{Fig. 6} (\Go{or-f-FR2-49}{S. 49}) einen \textbf{DB} für den Normalisator der \(\mathfrak{G}_{4}\), d. h. für die zugehörige Tetraeder-\(\mathfrak{G}_{12}\) in Gestalt eines Fünfecks ein. Das hierneben in \Go{or-fig-FR2_059.7}{Fig. 7} gezeichnete Fünfeck trägt dieselben Eckenbezeichnungen wie das Fünfeck der \Go{or-fig-FR2_049.6}{Fig. 6}\Fn{Der \textbf{DB} der Tetraeder-\(\mathfrak{G}_{12}\) wird also von einer Fläche des Dodekaeders geliefert.}. Wie damals sind bezüglich der \(\mathfrak{G}_{12}\) die Seiten \(A'B\) und \(C'B\) äquivalent, ebenso die Seiten \(A'D\) und \(C''D\), sowie \(CC'\) und \(CC''\). Die jeweils zuerst genannten Seiten dieser drei Paare gehen in die äquivalenten bzw. durch die Substitutionen \(S\cdot T\cdot S^{3}\), \(S^{4}\cdot T\cdot S^{2}\), \(T\) der \(\mathfrak{G}_{12}\) über. Der gewonnene \textbf{DB} der \(\mathfrak{G}_{12}\) besteht aus fünf Dreieckspaaren der ikosaedrischen Kugelteilung, die sich rings um den Nullpunkt \(z=0\) herumlagern, und die aus dem oben (\Go{or-f-FR2-48}{S. 48}) ausgewählten \textbf{DB} der Ikosaeder-\(\mathfrak{G}_{60}\) durch die fünf Substitutionen 1, \(S\), \(S^{2}\), \(S^{3}\), \(S^{4}\) entstehen. Dem entspricht die Zerlegung:
\[\mathfrak{G}_{60}=\mathfrak{G}_{12}+\mathfrak{G}_{12}\cdot S+\mathfrak{G}_{12}\cdot S^{2}+\mathfrak{G}_{12}\cdot S^{3}+\mathfrak{G}_{12}\cdot S^{4}\tag{1}\]
der \(\mathfrak{G}_{60}\) in fünf zur \(\mathfrak{G}_{12}\) gehörende Nebengruppen.

\Figs{\OneFig{FR2_059.7}{7}}
Bei der Tetraeder-\(\mathfrak{G}_{12}\) kann man genau so, wie es oben bei der Ikosaedergruppe ausgeführt wurde, aus den Invarianten eine rationale Funktion \(\zeta\) zwölften Grades von \(z\) herstellen, die einen beliebig vorgeschriebenen komplexen Wert in einem und nur einem Punkte des \textbf{DB} der \(\mathfrak{G}_{12}\) annimmt. Dabei wolle man beachten, daß diese Funktion \(\zeta\) noch nicht eindeutig bestimmt ist; in der Tat hat auch jede lineare Funktion:
\[\zeta'=\frac{a\zeta+b}{c\zeta+d}\tag{2}\]
von \(\zeta\) die eben von \(\zeta\) genannte Eigenschaft. Man kann von diesem Umstande in der Art Gebrauch machen, daß man für \(\zeta'\) an irgend drei verschiedenen Punkten des \textbf{DB} drei willkürlich gewählte verschiedene Werte vorschreibt\Fn{Daraus ergeben sich nämlich drei lineare homogene Gleichungen für die vier Koeffizienten \(a\), \(b\), \(c\), \(d\).}. Wir lassen den Index bei \(\zeta'\) gleich wieder fallen und schreiben etwa vor, daß \(\zeta\) im Mittelpunkt \(z=0\) des \textbf{DB} unendlich wird, im Punkte \(C\) verschwindet und in den drei äquivalenten Ecken \(A\Sic{12}\), \(C'\), \(C''\) des \textbf{DB} den Wert 3 annimmt.

Der Ordnung 12 der ausgewählten \(\mathfrak{G}_{12}\) entsprechend ist \(\zeta\) eine rationale Funktion \(12^{\text{ten}}\) Grades von \(z\), und zwar wird sich zeigen, daß \NFolio{FR2}{60}diese Funktion dem Körper \((\mathfrak{R}, z)\) angehört. Sie ist eine unter fünf konjugierten Funktionen:
\[\EqKey{or-eq-166-3}\zeta(z),\quad \zeta(\varepsilon^{4}z),\quad \zeta(\varepsilon^{3}z),\quad \zeta(\varepsilon^{2}z),\quad \zeta(\varepsilon z),\tag{3}\]
die im Sinne der allgemeinen Grundsätze der Galoisschen Theorie (vgl. \GoV{I}{or-f-FR1-378}{I, 378} und 389 ff.) zu den fünf Tetraedergruppen \(\mathfrak{G}_{12}\), \(S^{-1}\cdot\mathfrak{G}_{12}\cdot S\), \(S^{-2}\cdot\mathfrak{G}_{12}\cdot S^{2}\), \(\cdots\) gehören. Diese fünf Funktionen \Go{or-eq-166-3}{(3)} sind nun die Wurzeln der aufzustellenden Resolvente fünften Grades der Ikosaedergleichung. Man würde diese Resolvente gewinnen können, indem man aus dem Ausdruck von \(\zeta\) als rationale Funktion von \(z\) und der Ikosaedergleichung \(z\) eliminiert. Hier setzt nun aber die Methode von \Sp{Klein} zur Herstellung der Resolvente ein, die uns gestattet, diese Gleichung mit einem Mindestmaß von Rechnung herzustellen.

Die algebraische Beziehung zwischen \(\zeta\) und \(Z\) ist so, daß dem Einzelwert \(\zeta\) (zwölf äquivalenten Stellen \(z\)) stets nur ein Wert \(Z\) zugehört, umgekehrt dem Einzelwert \(Z\) aber (fünf Systemen zu je zwölf bezüglich der \(\mathfrak{G}_{12}\) äquivalenten \(z\)) immer fünf Werte \Go{or-eq-166-3}{(3)}. Somit ist einfach \(Z\) eine rationale Funktion fünften Grades von \(\zeta\), und insbesondere eine ganze rationale Funktion, da \(Z\) nur mit \(\zeta\) unendlich wird. Um diese Funktion anzusetzen, denke man den in \Go{or-fig-FR2_059.7}{Fig. 7} dargestellten \textbf{DB} der Tetraeder-\(\mathfrak{G}_{12}\) durch die Funktion \(Z\) auf eine fünfblättrige geschlossene Riemannsche Fläche über der \(Z\)-Ebene abgebildet, wobei die Abbilder der durch die \(\mathfrak{G}_{12}\) aufeinander bezogenen Seiten \(A'B\) und \(C'B\) usw. zum Zusammenschluß zu bringen sind. Die Fläche ist wieder nur bei \(Z=0\), 1 und \(\infty\) verzweigt, und zwar entnimmt man aus der Zuordnung der Seiten des \textbf{DB} leicht folgende Angaben: Bei \(Z=0\) laufen zwei Blätter isoliert (den Ecken \(B\) und \(D\) entsprechend), die übrigen bilden einen dreiblättrigen Verzweigungspunkt (den Ecken \(A'\), \(C'\), \(C''\) entsprechend); bei \(Z=1\) verläuft ein Blatt isoliert (dem Punkte \(C\) entsprechend), und weiter liegen hier zwei zweiblättrige Verzweigungspunkte (den Mitten der Seiten \(A'B\), \(C'B\) und \(A'D\), \(C''D\) entsprechend); bei \(Z=\infty\) hat man (dem Punkte \(z=0\) entsprechend) einen fünfblättrigen Verzweigungspunkt.

Diesen Angaben entsprechen die beiden Ansätze:
\[\EqKey{or-eq-168-4}cZ=(\zeta^{2}+a\zeta+b)(\zeta-3)^{3},\quad c(Z-1)=\zeta(\zeta^{2}+d\zeta+e)^{2}\tag{4}\]
für die zu gewinnende Funktion \(Z\) von \(\zeta\). Man hat nur zu beachten, daß im dreiblättrigen Verzweigungspunkt bei \(Z=0\) vorschriftsgemäß \(\zeta=3\) ist, und daß bei \(Z=1\) in dem hier isoliert verlaufenden Blatte \(\zeta=0\) zutreffen sollte.

Aus \Go{or-eq-168-4}{(4)} folgt die in \(\zeta\) identisch bestehende Gleichung:
\[\EqKey{or-eq-169-5}(\zeta^{2}+a\zeta+b)(\zeta-3)^{3}-c=\zeta(\zeta^{2}+d\zeta+e)^{2},\tag{5}\]
die durch Differentiation nach \(\zeta\) zu der weiteren identischen Gleichung:
\[\left(5\zeta^{2}+(4a-6)\zeta+3(b-a)\right)(\zeta-3)^{2}=(5\zeta^{2}+3d\zeta+e)(\zeta^{2}+d\zeta+e)\] \NFolio{FR2}{61}hinführt. Da \((\zeta^{2}+d\zeta+e)\) nicht durch \((\zeta-3)\) teilbar ist, so spaltet sich diese Gleichung in die beiden:
\[\begin{aligned} 5\zeta^{2}+3d\zeta+e&=5(\zeta^{2}-6\zeta+9), \\ 5\zeta^{2}+(4a-6)\zeta+3(b-a)&=5(\zeta^{2}+d\zeta+e). \end{aligned}\]
Der Vergleich der Koeffizienten ergibt:
\[3d=-30,\quad e=45,\quad 4a-6=5d,\quad 3(b-a)=5e\]
und damit
\[a=-11,\quad b=64,\quad d=-10,\quad e=45.\]
Trägt man diese Werte in \Go{or-eq-169-5}{(5)} ein und setzt \(\zeta=3\), so folgt:
\[-c=3(9-10\cdot 3+45)^{2}=3\cdot 24^{2}=12^{3}=1728.\]
\emph{Die Resolvente fünften Grades der Ikosaedergleichung nimmt für die ausgewählte Funktion \(\zeta\) eine Gestalt an, die wir wie die Ikosaedergleichung} \Go{or-eq-154-5}{(5)} \Go{or-f-FR2-56}{S. 56} \emph{selbst als Proportion schreiben:}
\[\EqKey{or-eq-169-6}\begin{aligned} Z:(Z-1):1&=(\zeta^{2}-11\zeta+64)(\zeta-3)^{3} \\ &:\zeta(\zeta^{2}-10\zeta+45)^{2} \\ &:-1728. \end{aligned}\tag{6}\]
Die Funktion \(\zeta\) nimmt demnach in den Eckpunkten \(B\) und \(D\) des \textbf{DB} der \(\mathfrak{G}_{12}\) die Werte \(\frac{1}{2}(11\pm 3i\sqrt{15})\) an, in den Mittelpunkten der Seiten \(A'B\) usw. aber die Werte \((5\pm 2i\sqrt{5})\).

Die Darstellung von \(\zeta\) als „natürliche Irrationalität“ der Ikosaedergleichung, d. h. als Funktion des Körpers \((\mathfrak{R}, \varepsilon, z)\), gewinnt man so: Die zwölf Pole dieser rationalen Funktion sind die Ikosaederecken und also die Nullpunkte der Funktion \(z(z^{10}+11z^{5}-1)\) und der Punkt \(z=\infty\). Die zwölf Nullpunkte von \(\zeta\) sind die bezüglich der Tetraeder-\(\mathfrak{G}_{12}\) mit der Stelle \(C\) der \Go{or-fig-FR2_059.7}{Fig. 7} äquivalenten Punkte, d. h. sie fallen zu Paaren in die sechs Schnittpunkte der Symmetriekreise der oben genannten erweiterten Vierergruppe \(\overline{\mathfrak{G}}_{8}\). Diese drei Kreise haben die Gleichungen:
\[\begin{gathered} y=0,\quad (x^{2}+y^{2}-1)\cos\frac{2\pi}{5}+x=0, \\ (x^{2}+y^{2}-1)\cos\frac{4\pi}{5}+x=0, \end{gathered}\]
wo wie oben (\Go{or-f-FR2-29}{S. 29} ff.) \(z=x+iy\) gesetzt ist. Es handelt sich also um die vier reellen Nullpunkte der Funktion:
\[\begin{gathered} \left((z^{2}-1)+(1+\sqrt{5})z\right)\left((z^{2}-1)+(1-\sqrt{5})z\right) \\ =z^{4}+2z^{3}-6z^{2}-2z+1 \end{gathered}\] \NFolio{FR2}{62}und außerdem um die Pole \(z=\pm i\) der Substitution \(U\). Von hieraus gewinnt man leicht den Satz: \emph{Die zur ausgesuchten Tetraeder-\(\mathfrak{G}_{12}\) gehörende Funktion \(\zeta\) ist im Körper \((\mathfrak{R}, z)\) enthalten und gegeben durch:}
\[\EqKey{or-eq-170-7}\zeta=\frac{(z^{6}+2z^{5}-5z^{4}-5z^{2}-2z+1)^{2}}{z(z^{10}+11z^{5}-1)}.\tag{7}\]
Nach den bisherigen Angaben ist \(\zeta\) das Produkt einer Konstanten \(c\) und der hier rechts stehenden Funktion. Für \(\lim z=\infty\) findet man dann unter Zuziehung von \Go{or-eq-169-6}{(6)}:
\[\zeta=cz,\quad -12^{3}Z=\zeta^{5}=c^{5}z^{5},\]
so daß der Vergleich mit der Ikosaedergleichung \Go{or-eq-154-5}{(5)} \Go{or-f-FR2-56}{S. 56} die Folgerung \(c^{5}=1\) gestattet. Da nun für reelles \(z\) auch \(\zeta\) reell sein muß, so gilt in der Tat \(c=1\). Die Eintragung des Ausdrucks \Go{or-eq-170-7}{(7)} für \(\zeta\) in \Go{or-eq-169-6}{(6)} führt zur Ikosaedergleichung \Go{or-eq-154-5}{(5)} \Go{or-f-FR2-56}{S. 56} zurück.

\Head{\SecKey{1.3-s4}\HeadMark{1.3-h171}{§ 4. Weitere Gestalten der Resolvente fünften Grades}§ 4. Weitere Gestalten der Resolvente fünften Grades.}
Die Einfachheit der eben gewonnenen Resolvente \Go{or-eq-169-6}{(6)} gründet sich auf die günstige Auswahl der zur Tetraeder-\(\mathfrak{G}_{12}\) gehörenden Funktion \(\zeta\). Sie wird noch überboten, falls wir die homogenen Variablen \(z_{1}\), \(z_{2}\) wieder einführen und damit auch „Formen“ der Tetraedergruppe als Unbekannte von Resolventen zulassen. Wir verstehen erstlich unter \(f(z_{1}, z_{2})\) die Form sechsten Grades:
\[\EqKey{or-eq-172-1}f(z_{1}, z_{2})=(z_{1}^{6}+z_{2}^{6})+2z_{1}z_{2}(z_{1}^{4}-z_{2}^{4})-5z_{1}^{2}z_{2}^{2}(z_{1}^{2}+z_{2}^{2}),\tag{1}\]
deren Nullpunkte die sechs Schnittpunkte der drei Symmetriekreise der durch die Diametralsymmetrie erweiterten \(\mathfrak{G}_{12}\) sind. Da \(f(z_{1}, z_{2})\) gegenüber der Substitution \(-1\) invariant ist, so werden die 16 Substitutionen der homogenen Tetraedergruppe, die den Perioden 3 und 6 angehören, die Form \(f(z_{1}, z_{2})\) bis auf multiplikative dritte Einheitswurzeln reproduzieren. Indessen ist nach der aus \Go{or-eq-170-7}{(7)} \Go{or-1.3-s3}{§ 3} folgenden Gleichung:
\[\EqKey{or-eq-172-2}f(z_{1}, z_{2})=\sqrt{\zeta(z)\chi(z_{1}, z_{2})}\tag{2}\]
das Quadrat von \(f(z_{1}, z_{2})\) gegenüber jenen 16 Substitutionen absolut invariant, so daß die dritten Einheitswurzeln durchweg gleich 1 sind. Somit ist \(f(z_{1}, z_{2})\) gegenüber den 16 Substitutionen und also gegenüber allen 24 Substitutionen der homogenen Tetraedergruppe absolut invariant.

Hiernach gewinnt man durch die Substitutionen der Ikosaeder-\(\mathfrak{G}_{120}\) aus der Form \Go{or-eq-172-1}{(1)} im ganzen fünf konjugierte Formen, die wir durch Ausübung der Substitutionen 1, \(S\), \(S^{2}\), \(S^{3}\), \(S^{4}\) herstellen und:
\[\EqKey{or-eq-173-3}\left\{\begin{aligned} f_{\nu}(z_{1}, z_{2})&=(\varepsilon^{3\nu}z_{1}^{6}+\varepsilon^{2\nu}z_{2}^{6})+2z_{1}z_{2}(\varepsilon^{2\nu}z_{1}^{4}-\varepsilon^{3\nu}z_{2}^{4}) \\ &-5z_{1}^{2}z_{2}^{2}(\varepsilon^{\nu}z_{1}^{2}+\varepsilon^{4\nu}z_{2}^{2}) \end{aligned}\right.\tag{3}\]
nennen, wo \(\nu=0,\penalty300  1,\penalty300  2,\penalty300  3,\penalty300  4\) zu setzen ist. Diese fünf Formen sind nun die Wurzeln einer Gleichung fünften Grades, deren Koeffizienten \NFolio{FR2}{63}Invarianten der Ikosaeder-\(\mathfrak{G}_{120}\) und als solche durch die Grundformen \(\varphi\), \(\psi\), \(\chi\) darstellbar sind. Diese Gleichung ergibt sich aber sofort aus der Resolvente \Go{or-eq-169-6}{(6)} \Go{or-1.3-s3}{§ 3} und der Ikosaedergleichung. Man hat nämlich, falls man die Ikosaedergleichung in die abgekürzte Gestalt:
\[\EqKey{or-eq-173-4}Z:(Z-1):1=\varphi^{3}:\psi^{2}:-1728\chi^{5}\tag{4}\]
setzt, zunächst die Gleichung:
\[\chi^{5}\zeta(\zeta^{2}-10\zeta+45)^{2}=-1728\chi^{5}(Z-1)=\psi^{2}.\]
Nach Einführung von \(f\) auf Grund von \Go{or-eq-172-2}{(2)} und Ausziehen der Quadratwurzel folgt:
\[f(f^{4}-10\chi f^{2}+45\chi^{2})=\pm\psi.\]
In dieser für \(z_{1}\), \(z_{2}\) identischen Gleichung muß rechts das obere Zeichen gelten, wie man durch Eintragung von \(z_{1}=1\), \(z_{2}=0\) leicht zeigt. \emph{Die Resolvente fünften Grades in homogener Gestalt als solcher mit den fünf Lösungen} \Go{or-eq-173-3}{(3)} \emph{hat die Gestalt:}
\[\EqKey{or-eq-173-5}f^{5}-10\chi f^{3}+45\chi^{2}f-\psi=0.\tag{5}\]
Man gelangt zu einer Gleichung fünften Grades, in der die vierte und die zweite Potenz der Unbekannten \(f\) ausfallen. Gleichungen fünften Grades dieser Gestalt bezeichnet \Sp{Klein} als „\emph{Diagonalgleichungen}“\Fn{Vgl. wegen der Begründung dieser Benennung „Ikos.“, S. 166.}.

Will man von \Go{or-eq-173-5}{(5)} zu einer nicht-homogenen Resolvente, ohne zu quadrieren, zurückgelangen, so kann man die vom Quotienten \(z=z_{1}:z_{2}\) allein abhängende Funktion:
\[F(z)=\frac{12\chi(z_{1}, z_{2})^{2}f(z_{1}, z_{2})}{\psi(z_{1}, z_{2})}\tag{6}\]
als Unbekannte einer Gleichung fünften Grades einführen. Für diese Gleichung berechnet man aus \Go{or-eq-173-5}{(5)} leicht die Gestalt:
\[\EqKey{or-eq-174-7}48(Z-1)^{2}F^{5}+40(Z-1)F^{3}+15F-4=0.\tag{7}\]
Als rationale Funktion von \(\zeta\) ist \(F\), wie man leicht feststellt, durch:
\[F=\frac{12}{\zeta^{2}-10\zeta+45}\tag{8}\]
gegeben.

Auch die Hessesche Determinante von \(f(z_{1}, z_{2})\) ist eine Invariante der Tetraeder-\(\mathfrak{G}_{12}\). Sie ist vom achten Grade in den \(z_{1}\), \(z_{2}\), und man findet, wenn man:
\[\begin{vmatrix} \frac{\partial^{2}f}{\partial z_{1}^{2}}, & \frac{\partial^{2}f}{\partial z_{1}\partial z_{2}} \\[7pt] \frac{\partial^{2}f}{\partial z_{2}\partial z_{1}}, & \frac{\partial^{2}f}{\partial z_{2}^{2}} \end{vmatrix}=-400h(z_{1}, z_{2})\] \NFolio{FR2}{64}setzt, für \(h(z_{1}, z_{2})\) den Ausdruck:
\[\left\{\begin{aligned} h(z_{1}, z_{2})&=(z_{1}^{8}+z_{2}^{8})-z_{1}z_{2}(z_{1}^{6}-z_{2}^{6})+7z_{1}^{2}z_{2}^{2}(z_{1}^{4}+z_{2}^{4}) \\ &+7z_{1}^{3}z_{2}^{3}(z_{1}^{2}-z_{2}^{2}). \end{aligned}\right.\tag{9}\]
Durch die Substitutionen der Ikosaedergruppe geht die Form \(h(z_{1}, z_{2})\) im ganzen in die fünf konjugierten Formen:
\[\EqKey{or-eq-175-10}\left\{\begin{aligned} h_{\nu}(z_{1}, z_{2})&=(\varepsilon^{4\nu}z_{1}^{8}+\varepsilon^{\nu}z_{2}^{8})-z_{1}z_{2}(\varepsilon^{3\nu}z_{1}^{6}-\varepsilon^{2\nu}z_{2}^{6}) \\ &+7z_{1}^{2}z_{2}^{2}(\varepsilon^{2\nu}z_{1}^{4}+\varepsilon^{3\nu}z_{2}^{4})+7z_{1}^{3}z_{2}^{3}(\varepsilon^{\nu}z_{1}^{2}-\varepsilon^{4\nu}z_{2}^{2}) \end{aligned}\right.\tag{10}\]
über, die die Wurzeln einer weiteren Gestalt der Resolvente fünften Grades sind. Man könnte diese Resolvente gleichfalls leicht aus \Go{or-eq-169-6}{(6)} \Go{or-f-FR2-61}{S. 61} ableiten. Doch möge an diesem Beispiel eine andere Schlußweise erläutert werden.

Die Koeffizienten der fraglichen Gleichung sind Invarianten der Ikosaeder-\(\mathfrak{G}_{120}\) der durch 8 teilbaren Grade 8, 16, 24, 32 und 40. Nach \Go{or-eq-149-7}{(7)} \Go{or-f-FR2-55}{S. 55} gibt es aber für diese Grade an nicht verschwindenden Invarianten der \(\mathfrak{G}_{120}\) bis auf konstante Faktoren nur die drei Invarianten \(\chi^{2}\), \(\varphi\chi\) und \(\varphi^{2}\) der Grade 24, 32 und 40. Für die Resolvente gilt somit der Ansatz:
\[h^{5}+a\chi^{2}h^{2}+b\varphi\chi h+c\varphi^{2}=0,\]
wo \(a\), \(b\), \(c\) konstante Faktoren sind. Nun muß diese Gleichung in \(z_{1}\) und \(z_{2}\) identisch bestehen. Ordnen wir aber unter Eintragung der Ausdrücke von \(h\), \(\varphi\) und \(\chi\) in den \(z_{1}\), \(z_{2}\) die linke Seite dieser Gleichung nach abfallenden Potenzen von \(z_{1}\), so liefern die drei ersten Glieder die Gleichung:
\[(c+1)z_{1}^{40}+(b-5)z_{1}^{39}z_{2}+(a-b+45)z_{1}^{38}z_{2}^{2}+\cdots=0.\]
Diese Gleichung soll also identisch bestehen, und also ist \(c=-1\), \(b=5\) und \(a=-40\). \emph{Die homogene Resolvente fünften Grades mit den fünf konjugierten Formen} \Go{or-eq-175-10}{(10)} \emph{als Wurzeln ist:}
\[\EqKey{or-eq-176-11}h^{5}-40\chi^{2}h^{2}+5\varphi\chi h-\varphi^{2}=0.\tag{11}\]
Wir sind hier zu einer sogenannten „\emph{Hauptgleichung}“ fünften Grades im Sinne \Sp{Kleins} geführt, d. h. zu einer Gleichung, in der die vierte und die dritte Potenz der Unbekannten nicht auftreten\Fn{Vgl. „Ikos.“, S. 160.}.

Will man die Gleichung \Go{or-eq-176-11}{(11)} so umschreiben, daß sie nur vom Quotienten \(z\) der homogenen Variablen \(z_{1}\), \(z_{2}\) abhängt, so führe man etwa die von \(z\) allein abhängende Funktion:
\[\EqKey{or-eq-177-12}H(z)=\frac{12h(z_{1}, z_{2})\chi(z_{1}, z_{2})}{\varphi(z_{1}, z_{2})}\tag{12}\]
ein. Man findet dann unter Benutzung der Ikosaedergleichung \Go{or-eq-173-4}{(4)}:
\[\EqKey{or-eq-177-13}ZH^{5}+40H^{2}-60H+144=0\tag{13}\] \NFolio{FR2}{65}als Gestalt der Resolvente fünften Grades. Die Darstellung von \(H\) als rationale Funktion von \(\zeta\) erhält man durch folgende Überlegung: Die acht Nullpunkte von \(h(z_{1}, z_{2})\) bilden ein bezüglich der Tetraeder-\(\mathfrak{G}_{12}\) invariantes Punktsystem. Hierbei kann es sich nur handeln um die vier Tetraederecken, je doppelt gezählt, oder um die vier doppelt gezählten Flächenmitten oder um das aus den Ecken und Flächenmitten zusammengesetzte Punktsystem. Der letzte Fall trifft zu, da \(h\) nicht das Quadrat einer Form vierten Grades ist. Also sind die Nullpunkte von \(h\) die Punkte \(B\) und \(D\) des \textbf{DB} der \Go{or-fig-FR2_059.7}{Fig. 7} \Go{or-f-FR2-59}{S. 59} und die mit ihnen bezüglich der \(\mathfrak{G}_{12}\) äquivalenten Punkte. Somit ist \(h\) Teiler der Ikosaederform \(\varphi\), und in der Tat bestätigt dies die Rechnung; man findet:
\[\varphi(z_{1}, z_{2})=g(z_{1}, z_{2})\cdot h(z_{1}, z_{2}),\]
wo die Form \(12^{\text{ten}}\) Grades \(g\) gegeben ist durch:
\[\left\{\begin{aligned} g(z_{1}, z_{2})&=(z_{1}^{12}+z_{2}^{12})+z_{1}z_{2}(z_{1}^{10}-z_{2}^{10})-6z_{1}^{2}z_{2}^{2}(z_{1}^{8}+z_{2}^{8}) \\ &-20z_{1}^{3}z_{2}^{3}(z_{1}^{6}-z_{2}^{6})+15z_{1}^{4}z_{2}^{4}(z_{1}^{4}+z_{2}^{4})-24z_{1}^{5}z_{2}^{5}(z_{1}^{2}-z_{2}^{2}) \\ &+11z_{1}^{6}z_{2}^{6}. \end{aligned}\right.\tag{14}\]

Die rechte Seite der Gleichung \Go{or-eq-177-12}{(12)} kürzt sich demnach so:
\[H(z)=\frac{12\chi(z_{1}, z_{2})}{g(z_{1}, z_{2})},\tag{15}\]
so daß \(H\) als Quotient zweier Tetraederformen \emph{zwölften} Grades eine lineare Funktion von \(\zeta\) ist. Der Nullpunkt von \(H\) liegt im Mittelpunkt \(z=0\) des \textbf{DB} (\Go{or-fig-FR2_059.7}{Fig. 7}, \Go{or-f-FR2-59}{S. 59}), wo \(\zeta=\infty\) ist, während der Pol von \(H\) sich in den äquivalenten Ecken \(A'\), \(C'\), \(C''\) findet, wo \(\zeta=3\) ist. Die Darstellung von \(H\) als rationale Funktion von \(\zeta\) ist hiernach:
\[\EqKey{or-eq-178-16}H(z)=\frac{12}{\zeta-3},\tag{16}\]
wobei man den im Zähler zugesetzten Faktor 12 leicht bestätigt. Für den auf der reellen \(z\)-Achse gelegenen Punkt \(C\) des \textbf{DB} der \Go{or-fig-FR2_059.7}{Fig. 7}, wo \(\zeta=0\) und \(Z=1\) zutrifft, ist nämlich \(H\) reell. Die Gleichung \Go{or-eq-177-13}{(13)} aber wird für \(Z=1\) reduzibel und liefert:
\[(H+4)(H^{2}-2H+6)^{2}=0,\]
so daß nur der reelle Wert \(H=-4\) für \(\zeta=0\) in Betracht kommt. Zur Bestätigung trage man den Wert \Go{or-eq-178-16}{(16)} von \(H\) in \Go{or-eq-177-13}{(13)} ein:
\[Z\frac{12^{5}}{(\zeta-3)^{5}}+40\frac{12^{2}}{(\zeta-3)^{2}}-60\frac{12}{\zeta-3}+144=0,\]
woraus man sofort:
\[-12^{3}Z=(\zeta-3)^{3}\left((\zeta-3)^{2}-5(\zeta-3)+40\right),\]
d. h. die Resolvente \Go{or-eq-169-6}{(6)} \Go{or-f-FR2-61}{S. 61} wieder gewinnt.

\NFolio{FR2}{66}\Head{\SecKey{1.3-s5}\HeadMark{1.3-h179}{§ 5. Diskriminanten der Resolventen fünften Grades}§ 5. Diskriminanten der Resolventen fünften Grades.}
Die fünf Wurzeln einer einzelnen der aufgestellten Resolventen fünften Grades sind bei Ausübung der Substitution \(-1\) invariant; denn sie sind entweder nur von \(z\) abhängig oder Formen geraden Grades der \(z_{1}\), \(z_{2}\). Die Substitution \(S\) permutiert die fünf Wurzeln zyklisch; diese Permutation ist gerade. Die Substitution \(T\) ist nur in \emph{einer} Tetraedergruppe enthalten, so daß sie eine Wurzel unverändert läßt und die vier anderen paarweise austauscht; auch diese Permutation ist gerade. Aus \(S\) und \(T\) ist die ganze Ikosaedergruppe erzeugbar. Da die fünf Tetraedergruppen nur die Substitution 1 gemeinsam enthalten, so liefert nur diese die identische Permutation der Wurzeln. Es besteht also der Satz: \emph{Die fünf Wurzeln der einzelnen Resolvente fünften Grades erfahren bei Ausübung der Ikosaedersubstitutionen die sechzig geraden Vertauschungen, so daß ihr Differenzenprodukt stets eine Invariante der Ikosaedergruppe darstellt.}

Soll die Resolvente \Go{or-eq-173-5}{(5)} \Go{or-f-FR2-63}{S. 63} eine Doppelwurzel \(f\) haben, so muß für diese Wurzel auch die durch Differentiation nach \(f\) entstehende Gleichung gelten:
\[5(f^{4}-6\chi f^{2}+9\chi^{2})=5(f^{2}-3\chi)^{2}=0.\]
Trägt man den hieraus folgenden Wert \(f=\pm\sqrt{3\chi}\) in die Resolvente ein, so ergibt sich:
\[\pm 24\chi^{2}\sqrt{3\chi}=\psi,\]
so daß wegen \Go{or-eq-148-6}{(6)} \Go{or-f-FR2-54}{S. 54} eine Doppelwurzel \(f\) nur für \(\varphi=0\) eintreten kann. Das Differenzenprodukt der fünf Wurzeln \Go{or-eq-173-3}{(3)} \Go{or-f-FR2-62}{S. 62}:
\[\EqKey{or-eq-181-1}P_{f}(z_{1}, z_{2})=\prod_{\nu<\nu'}(f_{\nu}-f_{\nu'})\tag{1}\]
als Ikosaederform \(60^{\text{sten}}\) Grades mit dem Faktor \(\varphi\) ist zufolge \Go{or-eq-149-7}{(7)} \Go{or-f-FR2-55}{S. 55}, abgesehen von einem konstanten Faktor, notwendig die dritte Potenz von \(\varphi\). Diesen Faktor bestimmt man durch Eintragen der Werte \(z_{1}=1\), \(z_{2}=0\), wobei das Differenzenprodukt die Gestalt annimmt:
\[P_{f}(1, 0)=\prod_{\nu<\nu'}(\varepsilon^{3\nu}-\varepsilon^{3\nu'})=25\sqrt{5},\]
wie man mit Hilfe der Gleichung \Go{or-eq-111-13}{(13)} \Go{or-f-FR2-41}{S. 41} leicht ausrechnet. Da \(\varphi(1, 0)=1\) ist, so folgt: \emph{Das Differenzenprodukt} \Go{or-eq-181-1}{(1)} \emph{der Resolvente fünften Grades} \Go{or-eq-173-5}{(5)} \Go{or-f-FR2-63}{S. 63} \emph{ist:}
\[P_{f}(z_{1}, z_{2})=\prod_{\nu<\nu'}(f_{\nu}-f_{\nu'})=25\sqrt{5}\varphi(z_{1}, z_{2})^{3},\tag{2}\]
\emph{woraus man mit Hilfe der Ikosaedergleichung} \Go{or-eq-154-4}{(4)} \Go{or-f-FR2-56}{S. 56} \emph{für die Resolvente} \Go{or-eq-174-7}{(7)} \Go{or-f-FR2-63}{S. 63} \emph{als Differenzenprodukt berechnet:}
\[P_{F}(z)=\prod_{\nu<\nu'}(F_{\nu}-F_{\nu'})=\frac{25\sqrt{5}Z}{144(Z-1)^{5}}.\tag{3}\]

\NFolio{FR2}{67}Das Differenzenprodukt der fünf Wurzeln \Go{or-eq-175-10}{(10)} der Resolvente \Go{or-eq-176-11}{(11)} \Go{or-f-FR2-64}{S. 64} ist eine Invariante \(80^{\text{sten}}\) Grades, die jedenfalls den Teiler \(\varphi\) hat, da die Resolvente für \(\varphi=0\) die Doppelwurzel \(h=0\) hat. Man kann die Resolvente nach Zusatz des Faktors \(12^{5}\chi^{5}\) in die Gestalt kleiden:
\[\begin{gathered} (12h\chi)^{5}-40\cdot 12^{3}\chi^{5}(12h\chi)^{2}+60\cdot 12^{3}\chi^{5}\varphi(12h\chi) \\ -144\cdot 12^{3}\chi^{5}\varphi^{2}=0. \end{gathered}\]
Gilt \(\psi=0\), so kann man hier zufolge \Go{or-eq-148-6}{(6)} \Go{or-f-FR2-54}{S. 54} für \(12^{3}\chi^{5}\) den Wert \(-\varphi^{3}\) eintragen und findet:
\[(12h\chi)^{5}+40\varphi^{3}(12h\chi)^{2}-60\varphi^{4}(12h\chi)+144\varphi^{5}=0,\]
eine Gleichung, die reduzibel ist und zufolge ihrer Gestalt:
\[(12h\chi+4\varphi)\left((12h\chi)^{2}-2(12h\chi)\varphi+6\varphi^{2}\right)^{2}=0\]
zwei Doppelwurzeln hat. Das gesuchte Differenzenprodukt \(P_{h}(z_{1}, z_{2})\) muß also auch mit \(\psi\) verschwinden und hat somit den Teiler \(\varphi\cdot\psi\). Der noch übrig bleibende Faktor ist vom \(30^{\text{sten}}\) Grade und muß demnach, von einem konstanten Faktor abgesehen, notwendig wieder gleich \(\psi\) sein. Der konstante Faktor bestimmt sich gerade wie oben durch Eintragen der Werte \(z_{1}=1\), \(z_{2}=0\) zu \(25\sqrt{5}\). \emph{Das Differenzenprodukt der Resolvente} \Go{or-eq-176-11}{(11)} \Go{or-f-FR2-64}{S. 64} \emph{gestattet als Invariante der Ikosaedergruppe die Darstellung:}
\[P_{h}(z_{1}, z_{2})=\prod_{\nu<\nu'}(h_{\nu}-h_{\nu'})=25\sqrt{5}\varphi(z_{1}, z_{2})\cdot\psi(z_{1}, z_{2})^{2},\tag{4}\]
\emph{woraus man mit Hilfe der Ikosaedergleichung} \Go{or-eq-154-4}{(4)} \Go{or-f-FR2-56}{S. 56} \emph{für das Differenzenprodukt der fünf Wurzeln der Gleichung} \Go{or-eq-177-13}{(13)} \Go{or-f-FR2-64}{S. 64} \emph{erhält:}
\[\EqKey{or-eq-182-5}P_{H}(z)=\prod_{\nu<\nu'}(H_{\nu}-H_{\nu'})=518400\sqrt{5}\frac{Z-1}{Z^{3}}.\tag{5}\]

Endlich ergibt sich aus \Go{or-eq-178-16}{(16)} \Go{or-f-FR2-65}{S. 65}:
\[\zeta_{\nu}-\zeta_{\nu'}=\frac{-12}{H_{\nu}H_{\nu'}}(H_{\nu}-H_{\nu'}).\]
Das Produkt der fünf Funktionen \(H_{\nu}\) berechnet sich aber aus \Go{or-eq-177-13}{(13)} \Go{or-f-FR2-64}{S. 64} zu \(-12^{2}\cdot Z^{-1}\). Auf Grund von \Go{or-eq-182-5}{(5)} gelangt man demnach zu dem Satze: \emph{Das Differenzenprodukt der fünf Wurzeln \(\zeta\) der Resolvente} \Go{or-eq-169-6}{(6)} \Go{or-f-FR2-61}{S. 61} \emph{stellt sich in \(Z\) wie folgt dar:}
\[P_{\zeta}(z_{1}, z_{2})=\prod_{\nu<\nu'}(\zeta_{\nu}-\zeta_{\nu'})=12^{6}\cdot 25\sqrt{5}Z(Z-1).\tag{6}\]

Wie es sein muß, ist die Diskriminante stets im Körper \((\mathfrak{R}, Z)\) bzw. \((\mathfrak{R},\penalty300  \varphi,\penalty300  \psi,\penalty300  \chi)\) enthalten. \emph{Dagegen tritt in den Differenzenprodukten die numerische Irrationalität \(\sqrt{5}\) auf, die somit in jedem Falle eine natürliche Irrationalität der Resolvente fünften Grades ist.} Der algebraische \NFolio{FR2}{68}Charakter der einzelnen Resolvente fünften Grades liegt hiernach am Tage. Sie ist im Körper \((\mathfrak{R}, Z)\) bzw. \((\mathfrak{R},\penalty300  \varphi,\penalty300  \psi,\penalty300  \chi)\) eine \emph{irreduzible} und \emph{affektlose} Gleichung fünften Grades, indem ihre Galoissche Gruppe die symmetrische Permutationsgruppe \(\mathfrak{G}_{120}\) ist. Entsprechend den Sätzen in \GoV{I}{or-f-FR1-391}{I, 391} ff. reduziert sich die Galoissche Gruppe nach Adjunktion der Wurzel der Diskriminante, d. h. hier der natürlichen Irrationalität \(\sqrt{5}\) auf die alternierende \(\mathfrak{G}_{60}\), die zufolge des ersten Satzes im vorliegenden Paragraphen die \emph{Monodromiegruppe} der Resolvente ist (vgl. \Go{or-f-FR2-58}{S. 58}). Im Sinne von \GoV{I}{or-f-FR1-382}{I, 382} ist die Gleichung fünften Grades bei Zugrundelegung des Körpers \((\mathfrak{R}, Z)\) bzw. \((\mathfrak{R},\penalty300  \varphi,\penalty300  \psi,\penalty300  \chi)\) eine \emph{Partialresolvente} der Ikosaedergleichung. Die Galoissche \(\mathfrak{G}_{120}\) der Resolvente ist das Komplement eines Normalteilers \(\mathfrak{G}_{2}\) der Galoisschen Gruppe \(\mathfrak{G}_{240}\) der Ikosaedergleichung. Dieser Normalteiler \(\mathfrak{G}_{2}\) ist leicht angebbar. Der Ersatz von \(\varepsilon\) durch \(\varepsilon^{2}\) liefere die Permutation \(V\), die von den Wurzeln der Resolvente eine unverändert läßt (nämlich \(\zeta_{0}\), \(f_{0}\), \(\cdots\)) und die anderen vier zyklisch permutiert. \(V^{2}\) bewirkt dann dieselbe Permutation wie die Ikosaedersubstitution \(U\), so daß die Operationen 1, \(V^{2}\cdot U\) den fraglichen Teiler \(\mathfrak{G}_{2}\) bilden. Auch nach Adjunktion von \(\sqrt{5}\) bleibt die Gleichung fünften Grades eine Partialresolvente, dagegen wird sie nach Adjunktion von \(\varepsilon\) eine \emph{Totalresolvente} der Ikosaedergleichung; denn jetzt sind die beiderseitigen Galoisschen Gruppen isomorphe \(\mathfrak{G}_{60}\). \emph{Auch die homogenen Gleichungen} \Go{or-eq-173-5}{(5)} \Go{or-f-FR2-63}{S. 63} \emph{und} \Go{or-eq-176-11}{(11)} \Go{or-f-FR2-64}{S. 64} \emph{sind für das Formenproblem der Ikosaedergruppe nur Partialresolventen;} denn die symmetrische \(\mathfrak{G}_{120}\) fünften Grades ist keineswegs mit der homogenen Ikosaeder-\(\mathfrak{G}_{120}\) isomorph. Nach Adjunktion von \(\varepsilon\) muß zwar die Lösung \(z\) der Ikosaedergleichung nach Lösung einer Resolvente fünften Grades rational bekannt sein. Aber durch diese Lösung kann die letzte Quadratwurzel (\Go{or-f-FR2-57}{S. 57}) bei Lösung des Formenproblems, die zur Kenntnis von \(z_{1}\), \(z_{2}\) einzeln führt, noch nicht mit erledigt sein. Dies geht auch unmittelbar aus der Überlegung am Anfang des vorliegenden Paragraphen hervor.

Die Rechnung bestätigt die hier gezogenen Schlüsse. Besonders einfach gestaltet sich die Berechnung von \(z\) nach Adjunktion von \(\varepsilon\) aus den Wurzeln der Resolvente \Go{or-eq-176-11}{(11)} \Go{or-f-FR2-64}{S. 64}. Aus der Gestalt \Go{or-eq-175-10}{(10)} \Go{or-f-FR2-64}{S. 64} der \(h_{\nu}(z_{1}, z_{2})\) findet man leicht die vier Gleichungen:
\[\left\{\begin{aligned} \sum_{\nu=0}^{4}\varepsilon^{\nu}h_{\nu}(z_{1}, z_{2})&=5z_{1}^{3}(z_{1}^{5}-7z_{2}^{5}), \\ \sum_{\nu=0}^{4}\varepsilon^{2\nu}h_{\nu}(z_{1}, z_{2})&=-5z_{1}^{2}z_{2}(z_{1}^{5}-7z_{2}^{5}), \\ \sum_{\nu=0}^{4}\varepsilon^{3\nu}h_{\nu}(z_{1}, z_{2})&=5z_{1}z_{2}^{2}(7z_{1}^{5}+z_{2}^{5}), \\ \sum_{\nu=0}^{4}\varepsilon^{4\nu}h_{\nu}(z_{1}, z_{2})&=5z_{2}^{3}(7z_{1}^{5}+z_{2}^{5}), \end{aligned}\right.\tag{7}\] \NFolio{FR2}{69}aus denen man für \(z\) die beiden Ausdrücke folgert:
\[\EqKey{or-eq-185-8}z=-\frac{\sum\limits_{\nu}\varepsilon^{\nu}h_{\nu}}{\sum\limits_{\nu}\varepsilon^{2\nu}h_{\nu}}=\frac{\sum\limits_{\nu}\varepsilon^{3\nu}h_{\nu}}{\sum\limits_{\nu}\varepsilon^{4\nu}h_{\nu}}.\tag{8}\]
Die eine der beiden in \Go{or-eq-185-8}{(8)} vereinten Gleichungen für \(z\) geht in die andere über, indem man die vorhin mit \(V^{2}\cdot U\) bezeichnete Operation ausübt. Die \(h_{\nu}\) bleiben dabei unverändert, \(\varepsilon\) ist durch \(\varepsilon^{4}\) zu ersetzen und \(z\) durch \(-z^{-1}\), da die Permutation \(V^{2}\) der 60 Wurzeln der Ikosaedergleichung \(z\) an seiner Stelle läßt.

\Head{\SecKey{1.3-s6}\HeadMark{1.3-h186}{§ 6. Resolvente sechsten Grades der Ikosaedergleichung}§ 6. Resolvente sechsten Grades der Ikosaedergleichung.}
Weit leichter ist die Resolvente sechsten Grades zugänglich, die den sechs konjugierten Teilern \(\mathfrak{G}_{10}\) der Ikosaeder-\(\mathfrak{G}_{60}\) vom Diedertypus entspricht. Eine dieser \(\mathfrak{G}_{10}\) ist die aus den Ikosaedersubstitutionen \(S\) und \(U\) zu erzeugende Gruppe, der als Funktion z. B. der Ausdruck \((z^{5}-z^{-5})\) zugehört. Um besseren Anschluß an die Ikosaedergleichung zu gewinnen, wollen wir jedoch statt dieses Ausdrucks seine lineare Funktion:
\[\EqKey{or-eq-187-1}\xi=\frac{125}{z^{5}-z^{-5}+11}=\frac{125z_{1}^{6}z_{2}^{6}}{\chi(z_{1}, z_{2})}\tag{1}\]
als Wurzel für eine zunächst aufzustellende Gestalt der Resolvente sechsten Grades benutzen. Dann gilt umgekehrt:
\[\EqKey{or-eq-187-2}z^{5}-\frac{1}{z^{5}}=\frac{125}{\xi}-11.\tag{2}\]

Die Ikosaedergleichung \Go{or-eq-154-5}{(5)} \Go{or-f-FR2-56}{S. 56} läßt sich in die Gestalt setzen:
\[\begin{aligned} Z:(Z-1):1&=\left((z^{5}-z^{-5})^{2}-228(z^{5}=z^{-5}\Sic{13})+496\right)^{3} \\ &:\left((z^{5}-z^{-5})^{2}+4\right)\left((z^{5}-z^{-5})^{2}+522(z^{5}-z^{-5})-10004\right)^{2} \\ &:-12^{3}\left((z^{5}-z^{-5})+11\right)^{5}. \end{aligned}\]
Trägt man für \((z^{5}-z^{-5})\) den Ausdruck \Go{or-eq-187-2}{(2)} in \(\xi\) ein, so führt die Umrechnung der entstehenden Gleichung zu folgendem Satze: \emph{Die Resolvente sechsten Grades der Ikosaedergleichung, deren erste Wurzel die durch} \Go{or-eq-187-1}{(1)} \emph{erklärte Funktion \(\xi\) ist, kann in die Gestalt gekleidet werden:}
\[\EqKey{or-eq-188-3}\left\{\begin{aligned} Z:(Z-1):1&=(\xi^{2}-10\xi+5)^{3} \\ &:(\xi^{2}-22\xi+125)(\xi^{2}-4\xi-1)^{2} \\ &:-12^{3}\xi. \end{aligned}\right.\tag{3}\]

Eine zweite Gestalt der Resolvente sechsten Grades, die leicht aus \Go{or-eq-188-3}{(3)} entnommen werden könnte, die aber auch auf anderem Wege herstellbar ist und damit einen neuen Beweis der Gleichung \Go{or-eq-188-3}{(3)} liefert, gewinnt man in folgender Art: Das Produkt \(z_{1}\cdot z_{2}\) ist gegenüber der homogenen Substitution \(S\) (vgl. \Go{or-f-FR2-42}{S. 42}) invariant und erfährt bei \NFolio{FR2}{70}Ausübung von \(U\) Zeichenwechsel. Somit gehört die biquadratische Form \(z_{1}^{2}z_{2}^{2}\) zur homogenen Diedergruppe \(\mathfrak{G}_{2\cdot 10}\), die aus \(S\) und \(U\) erzeugt wird. Für die Rechnung ist es zweckmäßiger, \(5z_{1}^{2}z_{2}^{2}\) einzuführen, eine Form der \(\mathfrak{G}_{2\cdot 10}\), die wir durch:
\[\EqKey{or-eq-189-4}g_{\infty}(z_{1}, z_{2})=5z_{1}^{2}z_{2}^{2}\tag{4}\]
bezeichnen\Fn{Die Wahl des Index \(\infty\) und weiterhin der Indizes 0, 1, 2, 3, 4 bei den biquadratischen Formen \(g\) rührt von der Bedeutung dieser Formen in der Theorie der elliptischen Modulfunktionen her.}. Durch die fünf Substitutionen \(T\), \(S\cdot T\), \(S^{2}\cdot T\), \(S^{3}\cdot T\), \(S^{4}\cdot T\) geht die Form \Go{or-eq-189-4}{(4)} zufolge \Go{or-eq-115-1}{(1)} \Go{or-f-FR2-42}{S. 42} über in die fünf untereinander und von \(g_{\infty}\) verschiedenen Formen:
\[\EqKey{or-eq-189-5}g_{\nu}(z_{1}, z_{2})=(\varepsilon^{\nu}z_{1}^{2}+z_{1}z_{2}-\varepsilon^{4\nu}z_{2}^{2})^{2},\quad \nu=0, 1, 2, 3, 4,\tag{5}\]
die demnach mit \(g_{\infty}\) sechs konjugierte Formen der Diedergruppen liefern.

Setzen wir nun die Gleichung an, deren Lösungen diese Formen sind, so sind deren Koeffizienten Invarianten der Ikosaedergruppe, und da die Invarianten niedersten Grades, von konstanten Faktoren abgesehen, \(\chi\), \(\varphi\), \(\chi^{2}\) der Grade 12, 20 und 24 sind, so hat man den Ansatz:
\[g^{6}+a\chi g^{3}+b\varphi g+c\chi^{2}=0\tag{6}\]
für die Resolvente. Das Produkt \(c\chi^{2}\) ist zufolge \Go{or-eq-189-4}{(4)} und \Go{or-eq-189-5}{(5)} gleich \(5\chi^{2}\), so daß \(c=5\) ist. Trägt man weiter:
\[g=5z_{1}^{2}z_{2}^{2},\quad \chi=z_{1}z_{2}(z_{1}^{10}+11z_{1}^{5}z_{2}^{5}-z_{2}^{10})\]
ein und hebt durch \(5z_{1}^{2}z_{2}^{2}\), so folgt:
\[5^{5}z_{1}^{10}z_{2}^{10}+a25z_{1}^{4}z_{2}^{4}\chi+b\varphi+(z_{1}^{10}+11z_{1}^{5}z_{2}^{5}-z_{2}^{10})^{2}=0\]
als eine in den \(z_{1}\), \(z_{2}\) identische Gleichung. Für \(z_{1}=1\), \(z_{2}=0\) folgt \(b+1=0\), so daß \(b=-1\) ist. Weiter ergibt sich für \(z_{1}=1\), \(z_{2}=1\):
\[5^{5}+11\cdot 25a-496+121=0,\quad a=-10.\]
\emph{Die Resolvente sechsten Grades der Ikosaedergleichung, deren Lösungen die sechs Formen \(g\) sind, hat die Gestalt:}
\[\EqKey{or-eq-190-7}g^{6}-10\chi g^{3}-\varphi g+5\chi^{2}=0.\tag{7}\]
Um hieraus eine nur vom Quotienten \(z=z_{1}:z_{2}\) abhängende Resolvente herzustellen, setze man etwa:
\[\EqKey{or-eq-190-8}G(z)=\frac{g(z_{1}, z_{2})\varphi(z_{1}, z_{2})}{12\chi(z_{1}, z_{2})^{2}}.\tag{8}\]
Die Gleichung \Go{or-eq-190-7}{(7)} geht dann in folgende Gleichung für \(G\) über:
\[\EqKey{or-eq-190-9}G^{6}+10ZG^{3}-12Z^{2}G+5Z^{2}=0.\tag{9}\]

Der Zusammenhang der Form \(g(z_{1}, z_{2})\) mit der Funktion \(\xi(z)\) ist durch:
\[\EqKey{or-eq-191-10}g(z_{1}, z_{2})^{3}=\xi(z)\chi(z_{1}, z_{2})\tag{10}\] \NFolio{FR2}{71}hergestellt. Die Gleichung \Go{or-eq-190-7}{(7)} liefert dabei:
\[(\xi^{2}-10\xi+5)\chi^{2}=\varphi\sqrt[3]{\xi\chi},\]
woraus man durch Erheben zur dritten Potenz unter Benutzung der Ikosaedergleichung \Go{or-eq-154-4}{(4)} \Go{or-f-FR2-56}{S. 56} die Resolvente \Go{or-eq-188-3}{(3)} wiedergewinnt.

Zufolge \Go{or-eq-189-4}{(4)} und \Go{or-eq-189-5}{(5)} sind auch noch die Quadratwurzeln der Formen \(g\) rational in den \(z_{1}\), \(z_{2}\):
\[\EqKey{or-eq-192-11}\sqrt{g_{\infty}}=\sqrt{5}z_{1}z_{2},\quad \sqrt{g_{\nu}}=\varepsilon^{\nu}z_{1}^{2}+z_{1}z_{2}-\varepsilon^{4\nu}z_{2}^{2},\quad \nu=0, 1, \cdots, 4;\tag{11}\]
sie gehören zu den fünf\Sic{14} konjugierten zyklischen Teilern \(\mathfrak{G}_{2\cdot 5}\) der homogenen Ikosaedergruppe. In den drei quadratischen Verbindungen:
\[\EqKey{or-eq-192-12}u_{0}=z_{1}z_{2},\quad u_{1}=z_{1}^{2},\quad u_{2}=-z_{2}^{2},\tag{12}\]
die an die Beziehung:
\[u_{0}^{2}+u_{1}u_{2}=0\tag{13}\]
gebunden sind, stellen sich die Quadratwurzeln der Formen \(g\) so dar:
\[\EqKey{or-eq-192-14}\sqrt{g_{\infty}}=\sqrt{5}u_{0},\quad \sqrt{g_{\nu}}=u_{0}+\varepsilon^{\nu}u_{1}+\varepsilon^{4\nu}u_{2}.\tag{14}\]
\emph{Die durch} \Go{or-eq-192-11}{(11)} \emph{eindeutig erklärten Quadratwurzeln der Formen \(g\) sind hiernach durch die folgenden Beziehungen aneinander gebunden:}
\[\EqKey{or-eq-192-15}\left\{\begin{aligned} -\sqrt{5}\sqrt{g_{\infty}}+\sqrt{g_{0}}+\sqrt{g_{1}}+\sqrt{g_{2}}+\sqrt{g_{3}}+\sqrt{g_{4}}&=0, \\ \sqrt{g_{0}}+\varepsilon^{2}\sqrt{g_{1}}+\varepsilon^{4}\sqrt{g_{2}}+\varepsilon\sqrt{g_{3}}+\varepsilon^{3}\sqrt{g_{4}}&=0, \\ \sqrt{g_{0}}+\varepsilon^{3}\sqrt{g_{1}}+\varepsilon\sqrt{g_{2}}+\varepsilon^{4}\sqrt{g_{3}}+\varepsilon^{2}\sqrt{g_{4}}&=0. \end{aligned}\right.\tag{15}\]

Gegenüber den binären linearen Substitutionen der homogenen Ikosaedergruppe müssen sich die \(u_{0}\), \(u_{1}\), \(u_{2}\) ternär linear substituieren. Da sie bei der Substitution \(-1\) einzeln unverändert bleiben, \emph{so gelangen wir nur zu einer \(\mathfrak{G}_{60}\) von sechzig ternären Substitutionen der \(u\), die mit der nicht-homogenen Ikosaeder-\(\mathfrak{G}_{60}\) isomorph ist und erzeugt werden kann aus den beiden wieder mit \(S\) und \(T\) zu bezeichnenden Substitutionen:}
\[u_{0}'=u_{0},\quad u_{1}'=\varepsilon u_{1},\quad u_{2}'=\varepsilon^{4}u_{2},\tag{S}\]
\[\left\{\begin{aligned} \sqrt{5}u_{0}'&=u_{0}+u_{1}+u_{2}, \\ \sqrt{5}u_{1}'&=2u_{0}+(\varepsilon^{2}+\varepsilon^{3})u_{1}+(\varepsilon+\varepsilon^{4})u_{2}, \\ \sqrt{5}u_{2}'&=2u_{0}+(\varepsilon+\varepsilon^{4})u_{1}+(\varepsilon^{2}+\varepsilon^{3})u_{2}. \end{aligned}\right.\tag{T}\]
Die Substitutionen dieser ternären \(\mathfrak{G}_{60}\) sind \emph{unimodular}, und sie transformieren die quadratische Form \((u_{0}^{2}+u_{1}u_{2})\) in sich\Fn{Über die Theorie der ternären \(\mathfrak{G}_{60}\) bei unabhängig variablen \(u\), über ihre Invarianten und ihr Formenproblem vergleiche man „Ikos.“, S. 211 ff.}.

Die Resolvente \Go{or-eq-190-7}{(7)} wird als eine „\emph{Jacobische Gleichung}“ bezeichnet. \Sp{Jacobi}\Fn{Vgl. dessen „Notices sur les fonctions elliptiques“ im Journ. f. Math., Bd. 3, S. 308 oder \Sp{Jacobis} Werke, Bd. 1, S. 261.} fand in den „Multiplikatorgleichungen“, die er für die Transformation \NFolio{FR2}{72}der elliptischen Funktionen bei primzahligem Grade \(n\) aufstellte, Gleichungen \((n+1)^{\text{ten}}\) Grades, bei denen die Quadratwurzeln der \((n+1)\) Lösungen sich mittels der Einheitswurzeln \(n^{\text{ten}}\) Grades genau so in \(\frac{1}{2}(n+1)\) Größen \(u_{0}\), \(u_{1}\), \(u_{2}\), \(\cdots\), \(u_{\frac{n-1}{2}}\) darstellen lassen, wie dies für \(n=5\) in \Go{or-eq-192-14}{(14)} vorliegt. Auch die Relationen \Go{or-eq-192-15}{(15)} verallgemeinern sich dabei\Fn{Über den allgemeinen Begriff der „Jacobischen Gleichungen“ und insbesondere über diejenigen vom sechsten Grade vgl. „Ikos.“, S. 148 ff. und 223 ff.}.

\Head{\SecKey{1.3-s7}\HeadMark{1.3-h195}{§ 7. Diskriminante der Resolvente sechsten Grades}§ 7. Diskriminante der Resolvente sechsten Grades.}
Die Form \(g_{\infty}\) wird durch die Substitution \(S\) in sich transformiert, die übrigen fünf Formen \(g_{\nu}\) aber werden durch \(S\) zyklisch permutiert, so daß alle sechs Formen \(g\) durch \(S\) eine gerade Permutation erfahren. Die Substitution \(T\) ist in zweien unter den sechs konjugierten Diedergruppen \(\mathfrak{G}_{2\cdot 10}\) enthalten\Fn{In der nicht-homogenen Ikosaeder-\(\mathfrak{G}_{60}\) sind 15 konjugierte Substitutionen der Periode 2 enthalten, die sechs Dieder-\(\mathfrak{G}_{10}\) enthalten aber im ganzen 30 solche Substitutionen, so daß jede derselben in der Tat in zwei Diedergruppen auftritt.}. Es werden also zwei Formen \(g\) durch \(T\) in sich transformiert, und die übrigen vier werden, da alle \(g\) bei \(T^{2}=-1\) in sich selbst übergehen, durch Ausübung von \(T\) zu Paaren ausgetauscht. Damit ist wieder eine gerade Permutation aller sechs \(g\) gegeben. Wir notieren sogleich den Satz: \emph{Die Monodromiegruppe der Resolvente sechsten Grades besteht aus 60, den Ikosaedersubstitutionen entsprechenden „geraden“ Permutationen der sechs Wurzeln.}

Hiernach ist das Differenzenprodukt:
\[P_{g}(z_{1}, z_{2})=\prod_{\mu=0}^{4}(g_{\infty}-g_{\mu})\cdot\prod_{\nu<\nu'}(g_{\nu}-g_{\nu'})\tag{1}\]
der sechs Wurzeln \Go{or-eq-189-4}{(4)} und \Go{or-eq-189-5}{(5)} \Go{or-f-FR2-70}{S. 70} der Resolvente \Go{or-eq-190-7}{(7)} \Go{or-f-FR2-70}{S. 70} eine Invariante der Ikosaedergruppe, und zwar eine solche \(60^{\text{sten}}\) Grades. Diese Invariante hat den Faktor \(\psi(z_{1}, z_{2})\), und da nach Abtrennung desselben ein invarianter Faktor \(30^{\text{sten}}\) Grades übrig bleibt, so ist sie, abgesehen von einem konstanten Faktor, gleich dem Quadrat der Grundform \(\psi\). Es hat nämlich die Resolvente für \(\psi=0\) zwei Doppelwurzeln, was man am leichtesten an der Gleichung \Go{or-eq-190-9}{(9)} \Go{or-f-FR2-70}{S. 70} sieht, die für \(Z=1\) die Gestalt:
\[(G^{2}+G-1)^{2}(G^{2}-2G+5)=0\]
annimmt\Fn{Wegen der Beziehung \Go{or-eq-190-8}{(8)} \Go{or-f-FR2-70}{S. 70} hat dann auch die Gleichung \Go{or-eq-190-7}{(7)} daselbst für \(\psi=0\) zwei Doppelwurzeln.}. Den konstanten Faktor bestimmt man wie üblich durch Eintragung der Werte \(z_{1}=1\), \(z_{2}=0\). \emph{Das Differenzenprodukt der sechs} \NFolio{FR2}{73}\emph{Wurzeln der Resolvente} \Go{or-eq-190-7}{(7)} \Go{or-f-FR2-70}{S. 70} \emph{ist als Invariante der Ikosaedergruppe gegeben durch:}
\[\EqKey{or-eq-197-2}P_{g}(z_{1}, z_{2})=-25\sqrt{5}\psi(z_{1}, z_{2})^{2},\tag{2}\]
\emph{woraus man mit Hilfe der Ikosaedergleichung} \Go{or-eq-154-4}{(4)} \Go{or-f-FR2-56}{S. 56} \emph{als Differenzenprodukt der Wurzeln der Resolvente} \Go{or-eq-190-9}{(9)} \Go{or-f-FR2-70}{S. 70} \emph{berechnet:}
\[\EqKey{or-eq-197-3}P_{G}(z)=-12^{3}\cdot 25\sqrt{5}Z^{5}(Z-1).\tag{3}\]

Sind \(g\) und \(g'\) zwei verschiedene Wurzeln der Gleichung \Go{or-eq-190-7}{(7)} \Go{or-f-FR2-70}{S. 70}, so besteht zufolge dieser Gleichung in den \(z_{1}\), \(z_{2}\) die Gleichung:
\[g^{6}-g'^{6}-10\chi(g^{3}-g'^{3})=\varphi(g-g')\]
identisch. Da \(g'\) nicht mit \(g\) identisch ist, so besteht auch:
\[(g^{3}+g'^{3}-10\chi)(g^{2}+gg'+g'^{2})=\varphi\]
identisch. Die Form achten Grades \((g^{2}+gg'+g'^{2})\) verschwindet also nur in Mittelpunkten von Ikosaederflächen. Nun hat man:
\[g^{3}-g'^{3}=(g-g')(g^{2}+gg'+g'^{2})\]
und findet hieraus für das Differenzenprodukt der sechs Kuben der Formen \(g\):
\[\prod_{\mu=0}^{4}(g_{\infty}^{3}-g_{\mu}^{3})\prod_{\nu<\nu'}(g_{\nu}^{3}-g_{\nu'}^{3})=P_{g}\cdot\prod(g^{2}+gg'+g'^{2}),\]
wo rechts das dem links stehenden Produkt gleich gebildete Produkt der 15 Faktoren \((g^{2}+gg'+g'^{2})\) gemeint ist. Nach der voraufgesandten Überlegung ist dies Produkt, abgesehen von einem konstanten Faktor, gleich der sechsten Potenz der Form \(\varphi\). Setzt man noch für \(P_{g}\) seinen Wert \Go{or-eq-197-2}{(2)} ein, so hat man den Ansatz:
\[\EqKey{or-eq-198-4}\prod_{\mu=0}^{4}(g_{\infty}^{3}-g_{\mu}^{3})\prod_{\nu<\nu'}(g_{\nu}^{3}-g_{\nu'}^{3})=c\varphi^{6}\psi^{2},\tag{4}\]
wobei man \(c\) durch Eintragen der Werte \(z_{1}=1\), \(z_{2}=0\) zu:
\[c=-\prod_{\mu=0}^{4}\varepsilon^{\mu}\cdot\prod_{\nu<\nu'}(\varepsilon^{\nu}-\varepsilon^{\nu'})=25\sqrt{5}\]
berechnet. Die Gleichung \Go{or-eq-198-4}{(4)} liefert nun zufolge \Go{or-eq-191-10}{(10)} \Go{or-f-FR2-70}{S. 70}:
\[P_{\xi}(z)\cdot\chi^{15}=25\sqrt{5}\varphi^{6}\psi^{2}.\]
Mit Benutzung der Ikosaedergleichung \Go{or-eq-154-4}{(4)} \Go{or-f-FR2-56}{S. 56} folgt: \emph{Das Differenzenprodukt \(P_{\xi}(z)\) der sechs Wurzeln \(\xi\) der Resolvente sechsten Grades} \Go{or-eq-188-3}{(3)} \Go{or-f-FR2-69}{S. 69} \emph{stellt sich als rationale Funktion von \(Z\) so dar:}
\[\EqKey{or-eq-198-5}P_{\xi}(z)=-12^{9}\cdot 25\sqrt{5}Z^{2}(Z-1).\tag{5}\]

Die Diskriminanten für die verschiedenen Gestalten der Resolvente sechsten Grades sind durch die Formeln \Go{or-eq-197-2}{(2)}, \Go{or-eq-197-3}{(3)} und \Go{or-eq-198-5}{(5)} unmittelbar \NFolio{FR2}{74}mitgegeben. Sie gehören, wie es sein muß, dem durch die Koeffizienten der Resolvente festgelegten Körper \((\mathfrak{R},\penalty300  \varphi,\penalty300  \psi,\penalty300  \chi)\) bzw. \((\mathfrak{R}, Z)\) an. \emph{Die Adjunktion der Quadratwurzel der Diskriminante läuft auch hier auf die Adjunktion von \(\sqrt{5}\) hinaus, worin wieder eine natürliche Irrationalität der Resolvente gewonnen ist.} Auch die übrigen algebraischen Folgerungen schließen sich denen bei der Resolvente fünften Grades genau an. \emph{Die Galoissche Gruppe der Resolvente sechsten Grades ist wie die der Resolvente fünften Grades das Komplement des aus den Operationen 1 und \(V^{2}\cdot U\) bestehenden Normalteilers \(\mathfrak{G}_{2}\) der Galoisschen Gruppe \(\mathfrak{G}_{4\cdot 60}\) der Ikosaedergleichung.} In der Tat bleiben zufolge \Go{or-eq-189-4}{(4)} und \Go{or-eq-189-5}{(5)} \Go{or-f-FR2-70}{S. 70} die \(g\) einzeln bei Ausübung der Operation \(V^{2}\cdot U\) unverändert. Betreffs des Charakters unserer Gleichungen sechsten Grades als Partial- bzw. Totalresolventen der Ikosaedergleichung gelten unverändert die bei der Resolvente fünften Grades gemachten Angaben. Erst nach Adjunktion von \(\varepsilon\) haben wir in den Gleichungen sechsten Grades \emph{Totalresolventen} der Ikosaedergleichung. Entsprechend ist die Lösung \(z\) der Ikosaedergleichung nach Adjunktion von \(\varepsilon\) rational in den Wurzeln einer Resolvente sechsten Grades darstellbar. Aus \Go{or-eq-189-5}{(5)} \Go{or-f-FR2-70}{S. 70} leitet man z. B. leicht die Gleichungen ab:
\[\sum_{\nu=0}^{4}\varepsilon^{4\nu}g_{\nu}=2zg_{\infty},\quad \sum_{\nu=0}^{4}\varepsilon^{\nu}g_{\nu}=-2z^{-1}g_{\infty},\tag{6}\]
die wieder durch die Operation \(V^{2}\cdot U\) ineinander überführbar sind.

\Head{\SecKey{1.3-s8}\HeadMark{1.3-h200}{§ 8. Beziehung zwischen den beiden Resolventen fünften und sechsten Grades}§ 8. Beziehung zwischen den beiden Resolventen fünften und sechsten Grades.}
Die untersuchten Gleichungen fünften und sechsten Grades gehören als Partialresolventen der Ikosaedergleichung zu dem gleichen Normalteiler \(\mathfrak{G}_{2}\) der Galoisschen Gruppe \(\mathfrak{G}_{4\cdot 60}\) der Ikosaedergleichung. Hieraus ergibt sich, \emph{daß sich die einzelne Wurzel der einen unserer beiden Resolventen stets als eine rationale Funktion der Wurzeln der anderen Resolvente darstellen lassen muß, wobei in den Koeffizienten als einzige Irrationalität \(\sqrt{5}\) auftreten darf, die ja für beide Resolventen eine „natürliche“ ist.}

Die fragliche Darstellung z. B. der ersten Lösung \(\xi\) der Resolvente sechsten Grades in den fünf Wurzeln der Resolvente fünften Grades \Go{or-eq-173-5}{(5)} \Go{or-f-FR2-63}{S. 63} ist leicht angebbar. Wir entnehmen aus \Go{or-eq-173-3}{(3)} \Go{or-f-FR2-62}{S. 62}:
\[\sum_{\nu=0}^{4}\varepsilon^{\nu}f_{\nu}=-25z_{1}^{2}z_{2}^{4},\quad \sum_{\nu=0}^{4}\varepsilon^{4\nu}f_{\nu}=-25z_{1}^{4}z_{2}^{2},\]
und folgern hieraus durch Multiplikation und Benutzung von \Go{or-eq-189-4}{(4)} und \Go{or-eq-191-10}{(10)} \Go{or-f-FR2-70}{S. 70}:
\[\left(\sum_{\nu}\varepsilon^{\nu}f_{\nu}\right)\cdot\left(\sum_{\nu}\varepsilon^{4\nu}f_{\nu}\right)=625z_{1}^{6}z_{2}^{6}=5\xi\chi(z_{1}, z_{2}),\]
wobei sich hier und in den nächsten Formeln die Summation stets auf die Zahlen \(\nu=0,\penalty300  1,\penalty300  2,\penalty300  3,\penalty300  4\) bezieht. Durch Entwicklung der linken Seite \NFolio{FR2}{75}der letzten Gleichung gelangt man mit Benutzung des Umstandes, daß die beiden ersten Potenzsummen der \(f_{\nu}\) verschwinden, leicht zu dem Satze: \emph{Die erste Wurzel \(\xi\) der Resolvente sechsten Grades stellt sich in den Lösungen der Resolvente fünften Grades} \Go{or-eq-173-5}{(5)} \Go{or-f-FR2-63}{S. 63} \emph{so dar:}
\[\sqrt{5}\xi\chi=\sum_{\nu}f_{\nu}f_{\nu+1},\tag{1}\]
\emph{wo die Indizes der Lösungen \(f\) nötigenfalls \(\mkern-8mu\mon{5}\) zu reduzieren sind.} Die den Substitutionen \(T\), \(S\cdot T\), \(S^{2}\cdot T\), \(S^{3}\cdot T\), \(S^{4}\cdot T\) entsprechenden Permutationen der \(f_{\nu}\) führen zur Darstellung der übrigen Wurzeln der Resolvente \Go{or-eq-188-3}{(3)} \Go{or-f-FR2-69}{S. 69}\Fn{Man vergleiche hiermit die Entwicklungen von \Sp{Kronecker}, über die in „Ikos.“, S. 153 ff. berichtet ist.}.

Um die umgekehrte Aufgabe zu lösen, knüpfen wir an das Differenzenprodukt \(P_{g}\) der Resolvente sechsten Grades \Go{or-eq-190-7}{(7)} \Go{or-f-FR2-70}{S. 70} an. Aus der Darstellung \Go{or-eq-197-2}{(2)} \Go{or-f-FR2-73}{S. 73} von \(P_{g}\) geht hervor, daß die vier Nullpunkte der einzelnen der 15 konjugierten Formen \((g-g')\) vierten Grades in vier Kantenhalbierungspunkten des Ikosaeders liegen. Insbesondere liegen die vier Nullpunkte von \((g_{\infty}-g_{0})\) auf der reellen \(z\)-Achse an den Stellen:
\[z=-\frac{1+\sqrt{5}}{2}\pm\sqrt{\frac{5+\sqrt{5}}{2}},\quad z=-\frac{1-\sqrt{5}}{2}\pm\sqrt{\frac{5-\sqrt{5}}{2}},\]
also in den vier auf diesem Symmetriekreis der Ikosaederteilung (vgl. \Go{or-fig-FR2_046.4}{Fig. 4}, S. 46) gelegenen Kantenhalbierungspunkten. Die Form \((g_{\infty}-g_{0})\) wird dementsprechend, vom Vorzeichen abgesehen, durch die Substitutionen \(T\) und \(T\cdot U\), also auch durch \(U\) in sich transformiert. Der Form \((g_{\infty}-g_{0})\) gehört hiernach eindeutig ein Symmetriekreis, nämlich die reelle \(z\)-Achse, und gleichfalls eindeutig eine der 15 Substitutionen der Periode 2 an, nämlich \(U\), deren Drehungsachse zur Diametralebene des Symmetriekreises senkrecht steht.

Nun gehört zu der in \Go{or-eq-170-7}{(7)} \Go{or-f-FR2-62}{S. 62} gegebenen ersten Wurzel \(\zeta\) der Resolvente fünften Grades gerade die aus 1, \(T\), \(U\), \(T\cdot U\) bestehende Vierergruppe \(\mathfrak{G}_{4}\). Durch Ausübung einer in der zugehörigen Tetraeder-\(\mathfrak{G}_{12}\) enthaltenen Substitution der Periode 3 findet man von \((g_{\infty}-g_{0})\) aus als Formen, die den beiden anderen Symmetriekreisen der Vierergruppe entsprechen, \((g_{1}-g_{4})\) und \((g_{2}-g_{3})\). Das Produkt aller drei Formen hat demnach in den sechs Schnittpunkten jener drei Symmetriekreise je einen Nullpunkt zweiter Ordnung. Genau diese Punkte, einfach gezählt, sind nun aber die Nullpunkte der in \Go{or-eq-172-1}{(1)} \Go{or-f-FR2-62}{S. 62} gegebenen Form sechsten Grades \(f(z_{1}, z_{2})\). Also gilt der Ansatz:
\[(g_{\infty}-g_{0})(g_{1}-g_{4})(g_{2}-g_{3})=cf(z_{1}, z_{2})^{2},\]
wo \(c\) eine Konstante ist. Indem man \(z_{1}=1\), \(z_{2}=0\) einsetzt, folgt \(c=\sqrt{5}\). Dieses Ergebnis kann auch durch direkte Rechnung bestätigt werden, wenn man für die \(g\) ihre Ausdrücke \Go{or-eq-189-4}{(4)} und \Go{or-eq-189-5}{(5)} \Go{or-f-FR2-70}{S. 70} einträgt. \NFolio{FR2}{76}Mit Benutzung von \Go{or-eq-172-2}{(2)} \Go{or-f-FR2-62}{S. 62} gelangt man zu dem Ergebnis: \emph{Die erste Wurzel \(\zeta\) der Resolvente fünften Grades} \Go{or-eq-169-6}{(6)} \Go{or-f-FR2-61}{S. 61} \emph{stellt sich in den Wurzeln der Resolvente sechsten Grades} \Go{or-eq-190-7}{(7)} \Go{or-f-FR2-70}{S. 70} \emph{so dar:}
\[\EqKey{or-eq-204-2}\sqrt{5}\zeta\chi=(g_{\infty}-g_{0})(g_{1}-g_{4})(g_{2}-g_{3}).\tag{2}\]
Zur Darstellung der übrigen Wurzeln \(\zeta\) hat man bei unverändertem \(g_{\infty}\) die fünf Größen \(g_{0}\), \(g_{1}\), \(g_{2}\), \(g_{3}\), \(g_{4}\) zyklisch zu permutieren\Fn{Mittels einer Transformation der Gestalt \Go{or-eq-204-2}{(2)} hat bereits \Sp{Hermite} aus der Modulargleichung sechsten Grades für die Transformation der elliptischen Funktionen des Primzahlgrades 5 die in diesem Falle existierende Resolvente fünften Grades hergestellt. Vergleiche die Abhandlung „Sur la résolution de l'équation du cinquième degré“, Compt. Rend., Bd. 46 (1859\Sic{15}).}.

\selectlanguage{german}\frenchspacing
\UnitStart{1.4}{PART ONE, CHAPTER 4}{1.4. Transzendente Lösung der Ikosaedergleichung}
\Source{Braunschweig: Vieweg, 1926, pp.~76--99}
\PaperTitle{Viertes Kapitel.\NL Transzendente Lösung der Ikosaedergleichung.}
\Head{\SecKey{1.4-s1}\HeadMark{1.4-h205}{§ 1. Einführung der Modulgruppe G}§ 1. Einführung der Modulgruppe \(\mathfrak{G}\).}
Die bei der Teilung und Transformation der elliptischen Funktionen auftretenden algebraischen Gleichungen haben verschiedentlich fördernd in die Entwicklung der Algebra des vorigen Jahrhunderts eingegriffen. Die sogenannten allgemeinen Teilungsgleichungen und der Prozeß ihrer Lösung haben für \Sp{Abel} das Vorbild abgegeben bei der Entwicklung der Lösung der späterhin nach ihm benannten Gleichungen. Die Modulargleichungen für Transformation eines Primzahlgrades waren für \Sp{Galois} führend bei der Ausbildung seiner gruppentheoretischen Grundsätze. Die Auflösungsmethoden der Gleichung fünften Grades durch elliptische Funktionen, die Ende der fünfziger Jahre des vorigen Jahrhunderts durch \Sp{Hermite}, \Sp{Kronecker} und \Sp{Brioschi} entwickelt wurden, knüpfen an die Modular- und Multiplikatorgleichungen an, die bei Transformation fünften Grades der elliptischen Funktionen auftreten, und stehen in engstem Zusammenhang mit den Entwicklungen des vorigen Kapitels über die Resolventen der Ikosaedergleichung. Die eigentliche Grundlage zum Verständnis dieser Gegenstände gewinnt man in der transzendenten Lösung der Ikosaedergleichung durch elliptische Modulfunktionen. Um sie darzulegen, müssen wir uns mit einigen Hauptsätzen über elliptische Modulfunktionen bekannt machen, die wir auch für andere spätere Untersuchungen zur Verfügung haben müssen. Wegen aller weiteren Ausführungen ist auf die Spezialwerke (vgl. die Note \Go{or-f-FR2-24}{S. 24}) zu verweisen\Fn{Vergleiche hierzu die Vorbemerkungen, die \Sp{Klein} in Bd. 3, S. 3 der „Ges. Abh.“ dem Wiederabdruck seiner Arbeiten über elliptische Modulfunktionen vorausgesandt hat.}.

\NFolio{FR2}{77}Unter \(\omega=\xi+i\eta\) wird eine komplexe Variable verstanden\Fn{In der Theorie der elliptischen Funktionen ist \(\omega\) der Quotient der Perioden des elliptischen Integrals erster Gattung. Zwecks leichterer Bezugnahme auf die Spezialwerke wird die Bezeichnung \(\omega\) hier beibehalten.}, die einer \emph{ganzzahligen unimodularen Substitution:}
\[\EqKey{or-eq-207-1}\omega'=\frac{\alpha\omega+\beta}{\gamma\omega+\delta},\quad \alpha\delta-\beta\gamma=1\tag{1}\]
unterworfen werden soll. Wir stellen die Substitutionen \Go{or-eq-207-1}{(1)} wieder abkürzend durch das Symbol \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) dar und bedienen uns für sie der Bezeichnungen \(S\), \(T\) usw. Wie \Go{or-f-FR2-25}{S. 25} bei den damaligen nicht-homogenen Substitutionen kann man auch hier einen gleichzeitigen Zeichenwechsel der vier ganzzahligen Koeffizienten ohne Änderung der Substitution vornehmen. Durch Zusammensetzung zweier Substitutionen:
\[S=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix},\quad S'=\begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix}\tag{2}\]
nach der Regel \Go{or-eq-11-6}{(6)} \Go{or-f-FR2-3}{S. 3} gelangt man zur Substitution:
\[S'\cdot S=\begin{pmatrix} \alpha'\alpha+\beta'\gamma, & \alpha'\beta+\beta'\delta \\ \gamma'\alpha+\delta'\gamma, & \gamma'\beta+\delta'\delta \end{pmatrix},\]
die wieder ganzzahlig und, wie man leicht feststellt, unimodular ist: \emph{Die Gesamtheit der ganzzahligen unimodularen Substitutionen} \Go{or-eq-207-1}{(1)} \emph{bildet eine Gruppe \(\mathfrak{G}\), die die Grundlage der Theorie der elliptischen Modulfunktionen bildet und als „Modulgruppe“ bezeichnet wird.}

Zwei durch eine Substitution \Go{or-eq-207-1}{(1)} der Modulgruppe \(\mathfrak{G}\) verbundene Punkte \(\omega\) und \(\omega'\) heißen bezüglich \(\mathfrak{G}\) „\emph{äquivalent}“. Aus \Go{or-eq-207-1}{(1)} folgt, wenn man \(\omega=\xi+i\eta\), \(\omega'=\xi'+i\eta'\) schreibt:
\[\EqKey{or-eq-208-3}\xi'=\frac{\alpha\gamma(\xi^{2}+\eta^{2})+(\alpha\delta+\beta\gamma)\xi+\beta\delta}{(\gamma\xi+\delta)^{2}+(\gamma\eta)^{2}},\quad \eta'=\frac{\eta}{(\gamma\xi+\delta)^{2}+(\gamma\eta)^{2}}.\tag{3}\]
Ist demnach \(\eta\neq 0\), so haben stets \(\eta'\) und \(\eta\) das gleiche Vorzeichen. Den durch \(\eta>0\) charakterisierten Teil der \(\omega\)-Ebene nennen wir die \emph{positive \(\omega\)-Halbebene,} den Bereich mit \(\eta<0\) aber die \emph{negative \(\omega\)-Halbebene.} Die mit einem Punkte der einzelnen Halbebene äquivalenten Punkte gehören dann zufolge \Go{or-eq-208-3}{(3)} stets der gleichen Halbebene an, und ein Punkt der reellen \(\omega\)-Achse kann bezüglich \(\mathfrak{G}\) stets nur wieder mit einem reellen Punkte \(\omega\) äquivalent sein. Dabei ist der Punkt \(\infty\) den reellen Punkten zuzurechnen.

Da die Invariante \(j=\alpha+\delta\) von \(S\) eine ganze Zahl ist, so ergibt sich aus \Go{or-f-FR2-26}{S. 26} ff.: \emph{Alle Substitutionen der Modulgruppe \(\mathfrak{G}\) sind nicht-loxodromisch, und zwar hat man für \(\alpha+\delta=0\) elliptische Substitutionen der Periode 2, für \(|\alpha+\delta|=1\) eben solche der Periode 3, für \(|\alpha+\delta|=2\) neben der identischen Substitution parabolische Substitutionen und endlich für \(|\alpha+\delta|>2\) hyperbolische.} Zufolge \Go{or-eq-74-8}{(8)} \Go{or-f-FR2-25}{S. 25} liegen die beiden Pole einer elliptischen Substitution in zwei zur reellen \NFolio{FR2}{78}Achse symmetrischen Punkten der \(\omega\)-Halbebenen, während die Pole der parabolischen und hyperbolischen Substitutionen auf der reellen \(\omega\)-Achse liegen, und zwar diejenigen der parabolischen in rationalen Punkten.

Wie die Polyedergruppen (\Go{or-f-FR2-50}{S. 50}), so kann man auch die Modulgruppe \(\mathfrak{G}\) zu einer \emph{homogenen} Gruppe ausgestalten. Man spaltet \(\omega\) in den Quotienten \(\omega_{1}:\omega_{2}\) zweier homogener Variablen \(\omega_{1}\), \(\omega_{2}\)\Fn{Es sind in der Theorie der elliptischen Funktionen die \(\omega_{1}\), \(\omega_{2}\) dann einfach die beiden Perioden des elliptischen Integrals erster Gattung.} und läßt der nicht-homogenen Substitution \Go{or-eq-207-1}{(1)} die beiden homogenen:
\[\left\{\begin{aligned} \omega_{1}'&=+\alpha\omega_{1}+\beta\omega_{2},\quad \omega_{2}'=+\gamma\omega_{1}+\delta\omega_{2}, \\ \omega_{1}'&=-\alpha\omega_{1}-\beta\omega_{2},\quad \omega_{2}'=-\gamma\omega_{1}-\delta\omega_{2} \end{aligned}\right.\tag{4}\]
entsprechen, von denen die eine aus der anderen durch Zusammensetzung mit der symbolisch durch \(-1\) zu bezeichnenden Substitution \(\omega_{1}'=-\omega_{1}\), \(\omega_{2}'=-\omega_{2}\) hervorgeht. Wenn wir hier auch mit Gruppen unendlicher Ordnung zu tun haben, so wird doch sofort folgender Satz verständlich sein: \emph{Die beiden Substitutionen 1 und \(-1\) bilden einen Normalteiler der homogenen Modulgruppe, und das zugehörige Komplement ist mit der nicht-homogenen Modulgruppe isomorph.}

Während die Polyedergruppe (\Go{or-f-FR2-43}{S. 43} ff.) mittels der Diametralsymmetrie der \(z\)-Kugel durch Hinzunahme von „Substitutionen zweiter Art“ erweitert wurde, ist bei der Modulgruppe \(\mathfrak{G}\) eine andere Art der Erweiterung am Platze. Ist \(\overline{\omega}=\xi-i\eta\) der zu \(\omega\) konjugiert komplexe Wert, so hat der Übergang von \(\omega\) zu \(\omega'=-\overline{\omega}\) die Bedeutung einer Spiegelung der \(\omega\)-Ebene an der imaginären Achse, wobei wieder jede der beiden Halbebenen in sich selbst übergeführt wird. Diese Spiegelung transformiert die einzelne Substitution
\[S=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\text{ in }S'=\begin{pmatrix} \alpha, & -\beta \\ -\gamma, & \delta \end{pmatrix}\]
und also die nicht-homogene Modulgruppe \(\mathfrak{G}\) in sich. Wenn wir demnach jene Spiegelung durch \(\overline{U}\) bezeichnen, so gewinnen wir durch Zusammensetzung aller Substitutionen „erster“ Art \Go{or-eq-207-1}{(1)} mit \(\overline{U}\) ebenso viele \emph{ganzzahlige unimodulare Substitutionen „zweiter“ Art:}
\[\EqKey{or-eq-211-5}\omega'=\frac{\alpha\overline{\omega}-\beta}{\gamma\overline{\omega}-\delta},\quad \alpha\delta-\beta\gamma=1,\tag{5}\]
die zusammen mit den Substitutionen \Go{or-eq-207-1}{(1)} \emph{die „erweiterte“ Modulgruppe \(\overline{\mathfrak{G}}\)} bilden:
\[\overline{\mathfrak{G}}=\mathfrak{G}+\mathfrak{G}\cdot\overline{U}.\tag{6}\]

Wie bei den erweiterten Polyedergruppen sind auch hier die \emph{Spiegelungen} unter den Substitutionen \Go{or-eq-211-5}{(5)} wichtig. Die zweite Potenz der Substitution \Go{or-eq-211-5}{(5)} ist:
\[\omega'=\frac{(\alpha^{2}-\beta\gamma)\omega-\beta(\alpha-\delta)}{\gamma(\alpha-\delta)\omega+(\delta^{2}-\beta\gamma)}.\] \NFolio{FR2}{79}Soll sie die identische Substitution sein, so ist hierzu die Bedingung \(\delta=\alpha\) hinreichend und notwendig. \emph{Die in der erweiterten Modulgruppe \(\overline{\mathfrak{G}}\) enthaltenen Substitutionen zweiter Art der Periode 2 sind die folgenden:}
\[\EqKey{or-eq-212-7}\omega'=\frac{\alpha\overline{\omega}-\beta}{\gamma\overline{\omega}-\alpha},\quad \alpha^{2}-\beta\gamma=1;\tag{7}\]
\emph{die einzelne Substitution} \Go{or-eq-212-7}{(7)} \emph{stellt eine „Spiegelung“ von der} S. 44 ff. \emph{näher charakterisierten Art dar und hat als „Symmetrie-“ oder „Inversionskreis“ den die reelle \(\omega\)-Achse senkrecht schneidenden Kreis:}
\[\EqKey{or-eq-212-8}\gamma(\xi^{2}+\eta^{2})-2\alpha\xi+\beta=0,\quad \alpha^{2}-\beta\gamma=1.\tag{8}\]

\Head{\SecKey{1.4-s2}\HeadMark{1.4-h213}{§ 2. Dreiecksnetz und DB der Modulgruppe}§ 2. Dreiecksnetz und DB der Modulgruppe.}
Indem man in der einzelnen, etwa der positiven \(\omega\)-Halbebene die Symmetriehalbkreise \Go{or-eq-212-8}{(8)} aller in \(\overline{\mathfrak{G}}\) enthaltenen Spiegelungen gezeichnet denkt, entsteht eine eigentümliche Figur in dieser Halbebene, die zu einem äußerst wertvollen Hilfsmittel für die Entwicklung der Theorie der elliptischen Modulfunktionen geworden ist. Man kann diese Kreise leicht in eine übersichtliche Anordnung bringen. Zunächst hat man für \(\gamma=0\) unendlich viele gerade Linien:
\[\EqKey{or-eq-214-1}2\xi=\beta,\quad \beta=0, \pm 1, \pm 2, \pm 3, \cdots,\tag{1}\]
die zur reellen \(\omega\)-Achse senkrecht verlaufen und mit der imaginären Achse beginnend je im Abstand \(\frac{1}{2}\) aufeinander folgen. Ist \(\gamma\neq 0\), so mag man, da ein gemeinsamer Zeichenwechsel von \(\alpha\), \(\beta\), \(\gamma\) statthaft ist, \(\gamma>0\) setzen. Aus \Go{or-eq-212-8}{(8)} \Go{or-1.4-s1}{§ 1} folgt dann als Gleichung des Symmetriekreises:
\[\left(\xi-\frac{\alpha}{\gamma}\right)^{2}+\eta^{2}=\left(\frac{1}{\gamma}\right)^{2},\tag{2}\]
und zwar haben wir hier alle positiven ganzen Zahlen \(\gamma=1,\penalty300  2,\penalty300  3,\penalty300  \cdots\) zuzulassen, und für das einzelne \(\gamma\) hat \(\alpha\) alle positiven und negativen, der Kongruenz:
\[\alpha^{2}\equiv 1 \pmod{\gamma}\]
genügenden ganzen Zahlen zu durchlaufen. Man hat also die Kreise des Radius 1 um die ganzzahligen Punkte \(\omega=0,\penalty300  \pm 1,\penalty300  \pm 2,\penalty300  \cdots\), sodann die Kreise des Radius \(\frac{1}{2}\) um die Punkte \(\omega=\pm\frac{1}{2},\penalty300  \pm\frac{3}{2},\penalty300  \pm\frac{5}{2},\penalty300  \cdots\), weiter die Kreise des Radius \(\frac{1}{3}\) um die Punkte \(\omega=\pm\frac{1}{3},\penalty300  \pm\frac{2}{3},\penalty300  \pm\frac{4}{3},\penalty300  \pm\frac{5}{3},\penalty300  \cdots\), die Kreise des Radius \(\frac{1}{4}\) um die Punkte \(\omega=\pm\frac{1}{4},\penalty300  \pm\frac{3}{4},\penalty300  \pm\frac{5}{4},\penalty300  \cdots\) usw.

Eine eingehende Untersuchung der durch die gesamten Symmetriekreise der in \(\overline{\mathfrak{G}}\) enthaltenen Spiegelungen entstehende\Sic{16} Einteilung der positiven \(\omega\)-Halbebene findet man z. B. in „Ellipt. Funkt.“ I, 285 ff. \emph{Es} \NFolio{FR2}{80}\emph{entsteht eine lückenlose Überspannung der gesamten \(\omega\)-Halbebene durch ein Netz von unendlich vielen Kreisbogendreiecken mit den Winkeln \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), 0.} Die nebenstehende \Go{or-fig-FR2_080.8}{Fig. 8}, in welcher einige Dreiecke dieses Netzes gezeichnet und zur Erleichterung der Anschauung abwechselnd schraffiert sind, möge eine anschauliche Vorstellung dieses Netzes vermitteln. Es sind einige Werte \(\omega\) eingetragen, wobei \(\varrho\) die dritte Wurzel der Einheit \(\frac{-1+i\sqrt{3}}{2}\) bedeutet.

\Figs{\OneFig{FR2_080.8}{8}}
Der Schlüssel zum Verständnis dieser Figur ist durch den Satz gegeben, daß die einzelne Spiegelung \Go{or-eq-212-7}{(7)} \Go{or-1.4-s1}{§ 1} durch irgend eine Substitution der Gruppe \(\overline{\mathfrak{G}}\) wieder in eine Spiegelung transformiert wird, und daß demnach das System aller Halbkreise \Go{or-eq-212-8}{(8)} \Go{or-1.4-s1}{§ 1} durch jede Substitution der erweiterten Modulgruppe in sich übergeführt wird. Insbesondere wird also durch Spiegelung oder Transformation durch reziproke Radien an einem einzelnen der Halbkreise \Go{or-eq-212-8}{(8)} die ganze Halbkreisfigur in sich übergeführt. Man betrachte speziell die drei Symmetriekreise:
\[\xi=0,\quad 2\xi+1=0,\quad \xi^{2}+\eta^{2}=1,\tag{3}\]
von denen zwei parallele Gerade sind, und deren Spiegelungen durch \(\overline{U}\), \(\overline{T}\), \(\overline{S}\) bezeichnet werden mögen:
\[\EqKey{or-eq-217-4}\omega'=\overline{S}(\omega)=\frac{1}{\overline{\omega}},\quad \omega'=\overline{T}(\omega)=-\overline{\omega}-1,\quad \omega'=\overline{U}(\omega)=-\overline{\omega}.\tag{4}\]
Sie grenzen das in der \Go{or-fig-FR2_080.8}{Fig. 8} schraffierte Dreieck mit den Ecken \(\omega=\varrho\), \(i\) und \(i\infty\) ein, das wir als das „\emph{erste Dreieck}“ des ganzen Netzes bezeichnen \NFolio{FR2}{81}wollen\Fn{Ein eigentliches Dreieck liegt erst bei Projektion der Figur auf die „\(\omega\)-Kugel“ vor.}. Durch die Spiegelungen \Go{or-eq-217-4}{(4)} geht das erste Dreieck in die drei benachbarten, in \Go{or-fig-FR2_080.8}{Fig. 8} frei gelassenen Dreiecke über. Wir wollen diesen Dreiecken, den Spiegelungen \Go{or-eq-217-4}{(4)} entsprechend, die Namen \(\overline{S}\), \(\overline{T}\) und \(\overline{U}\) erteilen und belegen entsprechend das erste Dreieck mit dem Symbol 1 der identischen Substitution als Namen. Das Dreieck \(\overline{S}\), das mit seiner Ecke des Winkels 0 an den Punkt \(\omega=0\) der reellen \(\omega\)-Achse heranreicht, geht durch die Spiegelungen an seinen drei Seiten wieder in drei benachbarte Dreiecke über, von denen eines das erste Dreieck 1 ist. Die beiden anderen würde man aus dem Dreieck 1 mittels der Substitutionen \(\overline{S}\cdot\overline{U}\) und \(\overline{S}\cdot\overline{T}\) herstellen können; sie mögen wieder diese Substitutionen als Namen bekommen. \emph{Man kann nun das ganze Dreiecksnetz durch Fortsetzung des eingeleiteten Spiegelungsprozesses vom Dreieck 1 aus herstellen, wobei nach und nach die ganze \(\omega\)-Halbebene einfach und ohne Lücke von Kreisbogendreiecken überspannt wird, die sich um ihre im Innern der Halbebene gelegenen Ecken zu sechs bzw. vier glatt aneinanderreihen.} Der Prozeß kommt nicht zum Abschluß, vielmehr folgen gegen die reelle \(\omega\)-Achse hin immer neue Dreiecke, die kleiner und kleiner werden.

Es besteht nun der leicht beweisbare Satz: \emph{Für den Bereich der positiven \(\omega\)-Halbebene ist das Dreieck 1 ein} \textbf{DB} \emph{der erweiterten Modulgruppe \(\overline{\mathfrak{G}}\)}\Fn{Es wird leicht verständlich sein, wenn hier der Begriff des \textbf{DB} nur auf einen Teil der \(\omega\)-Ebene, nämlich die positive \(\omega\)-Halbebene angewandt wird.}. Da nämlich die ganze \(\omega\)-Halbebene einfach und lückenlos von Dreiecken des Netzes überspannt ist, so findet jeder Punkt dieser Halbebene, als einem bestimmten Dreieck angehörig, im homologen Punkte des Dreiecks 1 einen äquivalenten. Es können aber im Dreieck 1 keine zwei verschiedene miteinander äquivalente Punkte auftreten. Es müßte nämlich sonst eine von 1 verschiedene Substitution in \(\overline{\mathfrak{G}}\) geben, die das Dreieck 1 in sich überführt. Aber diese Substitution, als eine „konforme“ Abbildung des Dreiecks 1 auf sich selbst darstellend, müßte jede der Ecken \(\varrho\), \(i\) und \(i\infty\) einzeln in sich transformieren. Das tut indessen nur die identische Substitution 1, wie man leicht ausrechnet.

Wir haben oben die ersten beim Spiegelungsprozeß vom Dreieck 1 aus hergestellten Dreiecke des Netzes mit denjenigen Substitutionen, durch die sie aus dem Dreieck 1 hergestellt werden, als Namen versehen. Dabei war das Dreieck 1 zunächst von den Dreiecken \(\overline{S}\), \(\overline{T}\), \(\overline{U}\) umgeben, das Dreieck \(\overline{S}\) entsprechend von den Dreiecken \(\overline{S}\cdot\overline{S}=1\), \(\overline{S}\cdot\overline{T}\), \(\overline{S}\cdot\overline{U}\). Ist man beim Spiegelungsprozeß bis zu einem Dreieck des Netzes gelangt, das durch die Substitution erster oder zweiter Art \(V\) aus 1 entsteht, so sind die drei mit \(V\) unmittelbar benachbarten Dreiecke durch \(V\cdot\overline{S}\), \(V\cdot\overline{T}\), \(V\cdot\overline{U}\) zu benennen, soweit sie nicht schon ihre Benennung gefunden haben, \NFolio{FR2}{82}d. h. dem bereits hergestellten Netze angehören. Der Fortschritt zu benachbarten Dreiecken läuft also immer nur darauf hinaus, den symbolischen Produkten, die bis dahin als Namen der Dreiecke Verwendung fanden, einen weiteren Faktor \(\overline{S}\) oder \(\overline{T}\) oder \(\overline{U}\) vorzusetzen\Fn{Man beachte, daß die Faktoren der symbolischen Produkte von rechts nach links zu lesen sind.}. Alle Dreiecke des Netzes erhalten als Namen symbolische Produkte der Faktoren \(\overline{S}\), \(\overline{T}\), \(\overline{U}\). Damit ist der Satz gewonnen: \emph{Alle Substitutionen der erweiterten Modulgruppe sind als symbolische Produkte der Faktoren \(\overline{S}\), \(\overline{T}\), \(\overline{U}\) darstellbar, d. h. die Modulgruppe \(\overline{\mathfrak{G}}\) ist aus den Substitutionen \(\overline{S}\), \(\overline{T}\), \(\overline{U}\) erzeugbar.} Da hierbei die Relationen:
\[\EqKey{or-eq-219-5}\overline{S}^{2}=1,\quad \overline{T}^{2}=1,\quad \overline{U}^{2}=1\tag{5}\]
zu beachten sind, so hat man nur solche symbolischen Produkte zuzulassen, in denen niemals zwei aufeinander folgende Faktoren gleich sind.

Man wird nun bei den eben betrachteten Produkten zu einer Substitution erster oder zweiter Art geführt, je nachdem die Anzahl der Faktoren gerade oder ungerade ist. Fassen wir in einem Produkt mit gerader Faktorenanzahl, das also eine Substitution \(V\) der ursprünglichen Modulgruppe \(\mathfrak{G}\) darstellt, die Faktoren zu Paaren zusammen, so läßt sich \(V\) als ein symbolisches Produkt von Faktoren \(\overline{U}\cdot\overline{T}\), \(\overline{S}\cdot\overline{U}\), \(\overline{T}\cdot\overline{S}\), \(\overline{T}\cdot\overline{U}\), \(\overline{U}\cdot\overline{S}\), \(\overline{S}\cdot\overline{T}\) darstellen. Die drei ersten Substitutionen mögen durch \(S\), \(T\), \(U\) bezeichnet werden; die drei letzten sind zu ihnen invers:
\[\EqKey{or-eq-220-6}\left\{\begin{aligned} S&=\overline{U}\cdot\overline{T},\quad T=\overline{S}\cdot\overline{U},\quad U=\overline{T}\cdot\overline{S}, \\ S^{-1}&=\overline{T}\cdot\overline{U},\quad T^{-1}=\overline{U}\cdot\overline{S},\quad U^{-1}=\overline{S}\cdot\overline{T}. \end{aligned}\right.\tag{6}\]
Aus \Go{or-eq-217-4}{(4)} folgt:
\[\EqKey{or-eq-220-7}S=\begin{pmatrix} 1, & 1 \\ 0, & 1 \end{pmatrix},\quad T=\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix},\quad U=\begin{pmatrix} 1, & 1 \\ -1, & 0 \end{pmatrix},\tag{7}\]
so daß \(S\) parabolisch mit dem Pole \(\infty\) ist, \(T\) elliptisch von der Periode 2 mit den Polen \(\pm i\) und \(U\) elliptisch von der Periode 3 mit den Polen \(\varrho\) und \(\varrho^{2}\) ist:
\[T^{2}=1,\quad U^{3}=1.\tag{8}\]
Aus den drei letzten Gleichungen \Go{or-eq-220-6}{(6)} folgt noch wegen \Go{or-eq-219-5}{(5)}:
\[S^{-1}\cdot T^{-1}\cdot U^{-1}=1,\quad U=S^{-1}\cdot T^{-1},\quad U^{-1}=U^{2}=T\cdot S.\tag{9}\]
Da auch \(U^{-1}\) die Periode 3 hat, so besteht zwischen \(S\) und \(T\) die Beziehung:
\[T\cdot S\cdot T\cdot S\cdot T\cdot S=1.\tag{10}\]
Für die letzten vier Substitutionen \Go{or-eq-220-6}{(6)} findet man hiernach die Darstellungen:
\[U=T\cdot S\cdot T\cdot S,\quad S^{-1}=T\cdot S\cdot T\cdot S\cdot T,\quad T^{-1}=T,\quad U^{-1}=T\cdot S\tag{11}\] \NFolio{FR2}{83}in \(S\) und \(T\). Damit hat sich der Satz ergeben: \emph{Jede Substitution \(V\) der ursprünglichen Modulgruppe \(\mathfrak{G}\) ist als symbolisches Produkt:}
\[\EqKey{or-eq-220-12}V=S^{m_{1}}\cdot T\cdot S^{m_{2}}\cdot T\cdot S^{m_{3}}\cdots T\cdot S^{m_{\nu}}\tag{12}\]
\emph{darstellbar, wo die \(m\) ganze positive Zahlen sind, von denen die erste und letzte auch verschwinden kann}\Fn{Wäre auch \(m_{2}=0\), so könnten wir die beiden aufeinanderfolgenden Faktoren \(T\) zu \(T^{2}=1\) zusammen ziehen.}; \emph{\(S\) und \(T\) sind hiernach erzeugende Substitutionen der ursprünglichen Modulgruppe.} Zufolge \Go{or-eq-220-7}{(7)} entspricht der Darstellung \Go{or-eq-220-12}{(12)} die „\emph{Kettenbruchentwicklung}“ der Substitution \(V\):
\[\omega'=m_{1}-\frac{1}{m_{2}-\frac{1}{m_{3}-\frac{1}{m_{4}-\ddots-\frac{1}{\omega+m_{\nu}}}}}\tag{13}\]

\Figs{\OneFig{FR2_083.9}{9}}
Durch die gesamten Substitutionen \(V\) der ursprünglichen Modulgruppe \(\mathfrak{G}\) wird das Dreieck 1 in alle schraffierten Dreiecke des Netzes übergeführt, das zur rechten Seite der imaginären Achse liegende Dreieck \(\overline{U}\) aber in alle freien Dreiecke dieses Netzes. Es möge nun das Dreieck 1 mit dem benachbarten Dreieck \(\overline{U}\), wie in \Go{or-fig-FR2_083.9}{Fig. 9} angegeben ist, zu einem „ersten Dreieckspaar“ zusammengefügt werden und entsprechend jedes weitere schraffierte Dreieck \(V\) mit seinem benachbarten Dreieck \(V\cdot\overline{U}\), das nicht schraffiert ist, zu einem weiteren Dreieckspaare, dem wir den Namen \(V\) verleihen. Das erste Dreieckspaar, mit dem Namen 1 der identischen Substitution belegt, geht dann durch die gesamten Substitutionen der Modulgruppe \(\mathfrak{G}\) in alle Dreieckspaare über, die die \(\omega\)-Halbebene lückenlos und einfach mit einem Netze von Dreieckspaaren bedecken. Diese Betrachtung führt uns zu dem Satze: \emph{Bei Beschränkung auf die positive \(\omega\)-Halbebene ist das in} \Go{or-fig-FR2_083.9}{Fig. 9} \emph{dargestellte erste Dreieckspaar 1 ein} \textbf{DB} \emph{der ursprünglichen Modulgruppe \(\mathfrak{G}\).} Jeder Punkt im Innern eines Dreieckspaares findet nämlich im homologen Punkte des Paares 1 einen äquivalenten. Zwei Innenpunkte des Paares 1, die verschieden sind, können aber nicht äquivalent sein, da der eine durch eine von 1 verschiedene Substitution \(V\) in einen Innenpunkt des Paares \(V\) übergeführt wird. Allein die Randpunkte des Paares 1 erweisen sich zu Paaren als äquivalent. In der Tat ist der einzelne Punkt \(\omega\) des linken geradlinigen Randes des Bereiches der \Go{or-fig-FR2_083.9}{Fig. 9} mit dem homologen Punkte \(\omega'=\omega+1\) der rechts liegenden Randgeraden äquivalent, und ebenso ist ein Punkt \(\omega\) \NFolio{FR2}{84}des die Punkte \(\varrho\) und \(i\) verbindenden Kreissegments mit dem symmetrisch liegenden Punkte \(\omega'=\frac{-1}{\omega}\) des Kreissegments zwischen \(-\varrho^{2}\) und \(i\) äquivalent. Man wolle demnach die Randpunkte des ersten Dreieckspaares nur insoweit dem Paare als angehörig ansehen, als sie dem in \Go{or-fig-FR2_083.9}{Fig. 9} stark ausgezogenen Randstücke angehören. Dann genügt das Dreieckspaar allen Anforderungen eines \textbf{DB} der Modulgruppe \(\mathfrak{G}\) für die positive \(\omega\)-Halbebene\Fn{Entsprechend ist der bezüglich der reellen \(\omega\)-Achse zum ersten Dreieckspaar symmetrische Bereich ein \textbf{DB} der Gruppe \(\mathfrak{G}\) für die negative \(\omega\)-Halbebene.}.

\Head{\SecKey{1.4-s3}\HeadMark{1.4-h223}{§ 3. Modulfunktion J(ω)}§ 3. Modulfunktion \(J(\omega)\).}
Wie bei einer endlichen Gruppe linearer Substitutionen können wir auch bei der homogenen Modulgruppe \(\mathfrak{G}\) den Begriff einer zugehörigen \emph{Invariante} bilden. Wir verstehen darunter eine homogene Funktion der beiden Argumente \(\omega_{1}\), \(\omega_{2}\), die unverändert bleibt, wenn wir auf \(\omega_{1}\), \(\omega_{2}\) irgend eine Substitution der homogenen Modulgruppe ausüben. Wir nennen eine solche Invariante eine „\emph{Modulform}“, falls ihre Dimension in den \(\omega_{1}\), \(\omega_{2}\) eine von 0 verschiedene ganze Zahl ist, und insbesondere eine „\emph{Modulfunktion}“, wenn sie in \(\omega_{1}\), \(\omega_{2}\) von der Dimension 0 ist und also nur vom Quotienten \(\omega\) der \(\omega_{1}\), \(\omega_{2}\) abhängt.

Der wichtigste Zugang zur Theorie dieser Modulfunktionen und Modulformen ist die Theorie der doppeltperiodischen oder elliptischen Funktionen in der von \Sp{Weierstrass} gegebenen Gestalt\Fn{Vgl. hierzu die Darstellung in „Ellipt. Funkt.“ I, insbesondere S. 279 ff.}. Man lernt hierbei nicht nur von vornherein die Bedeutung der Modulfunktionen für die elliptischen Funktionen kennen, sondern entnimmt umgekehrt aus der Theorie der letzteren Funktionen wichtige analytische Darstellungen der Modulfunktionen. Für den Zweck des vorliegenden Exkurses über Modulfunktionen ist ein anderer Weg vorteilhafter, der zuerst von \Sp{Dedekind}\Fn{In dem „Schreiben an Herrn Borchardt über die Theorie der elliptischen Modulfunktionen“, Journ. f. Math., Bd. 83, S. 265 (1877).} eingeschlagen ist, und der späterhin von \Sp{Klein} ganz allgemein für den Existenzbeweis automorpher Funktionen entwickelt wurde.

Nach den Riemannschen Grundsätzen über die Abbildung einfach zusammenhängender Bereiche aufeinander gibt es eine Funktion \(J(\omega)\), die die Fläche des ersten Dreiecks der Teilung der \(\omega\)-Halbebene auf die oberhalb der reellen \(J\)-Achse gelegene positive \(J\)-Halbebene abbildet. Eine beliebige gebrochene lineare Funktion von \(J\) mit reellen Koeffizienten leistet die gleiche Abbildung des Dreiecks 1. Unter den \(\infty^{3}\) so zur Verfügung stehenden Funktionen \(J(\omega)\) wählen wir eine bestimmte dadurch aus, daß wir die Festsetzung treffen:
\[J(\varrho)=0,\quad J(i)=1,\quad J(i\infty)=\infty.\tag{1}\] \NFolio{FR2}{85}Der Rand des Dreiecks 1 wird also in der Art auf die reelle \(J\)-Achse abgebildet, daß die Ecken des Dreiecks die Punkte \(J=0\), 1 und \(\infty\) liefern. An diesen Stellen hört die Abbildung auf, konform zu sein, insofern sich die Dreieckswinkel \(\frac{\pi}{3}\), \(\frac{\pi}{2}\), 0 auf Winkel der Größe \(\pi\) in der \(J\)-Ebene übertragen.

Setzt man nun die Funktion \(J(\omega)\) über den Rand des Dreiecks 1 hinaus in eines der drei benachbarten Dreiecke fort, so gelangt man zu einem äußerst einfachen „\emph{Gesetze der Symmetrie}“, das der Dedekindschen Betrachtung implizite zugrunde liegt, mit aller Ausführlichkeit aber in den Arbeiten von H. A. \Sp{Schwarz}\Fn{Vgl. die Abhandlung „Über einige Abbildungsaufgaben“, Journ. f. Math., Bd. 70, S. 105 (1869). Siehe auch „Modulfunkt.“ I, 88 ff.} zur Benutzung kommt: \emph{Bildet eine analytische Funktion \(w=f(z)\) einen Kreisbogen der \(z\)-Ebene auf ein Stück der reellen \(w\)-Achse ab, so tragen bei der Fortsetzung der Funktion zwei Punkte \(z\), die durch Inversion oder Spiegelung am Kreisbogen ineinander übergehen, konjugiert komplexe Funktionswerte \(w\).} Hieraus folgt sofort, daß die in eines der mit 1 benachbarten Dreiecke fortgesetzte Funktion \(J(\omega)\) dieses Dreieck auf die negative \(J\)-Halbebene in der Art abbildet, daß in zwei bezüglich \(\overline{\mathfrak{G}}\) äquivalenten Punkten dieser beiden Dreiecke stets konjugiert komplexe Werte \(J\) stattfinden. Gehen wir aufs neue über den Rand des zweiten Dreiecks in ein weiteres schraffiertes Dreieck, so wird dieses durch \(J(\omega)\) wieder auf die positive \(J\)-Halbebene in der Art abgebildet, daß äquivalente Punkte des ersten und dritten Dreiecks gleiche Werte \(J\) tragen. Dieser Prozeß ist über das ganze Dreiecksnetz hin fortsetzbar und führt zu dem für die Theorie der Modulfunktionen grundlegenden Satze: \emph{Die Funktion \(J(\omega)\) ist eine im ganzen Bereich der positiven \(\omega\)-Halbebene existierende eindeutige Funktion von \(\omega\), die in den bezüglich \(\mathfrak{G}\) äquivalenten Punkten gleiche Werte hat:}
\[J\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)=J(\omega),\tag{2}\]
\emph{und die einen einzelnen komplexen Wert im \textbf{DB} der Modulgruppe \(\mathfrak{G}\) und damit überhaupt im einzelnen Dreieckspaar des Netzes nur einmal annimmt}\Fn{Vgl. „Modulfunkt.“ I, 113 ff. oder „Ellipt. Funkt.“ I, 301 ff.}.

\Head{\SecKey{1.4-s4}\HeadMark{1.4-h228}{§ 4. Modulformen g\_2, g\_3 und Δ}§ 4. Modulformen \(g_2\), \(g_3\) und \(\Delta\).}
Die Modulfunktion \(J(\omega)\) nimmt gegenüber der Modulgruppe \(\mathfrak{G}\) dieselbe Stellung ein wie die durch die Ikosaedergleichung \Go{or-eq-154-5}{(5)} \Go{or-f-FR2-56}{S. 56} erklärte Funktion \(Z(z)\) gegenüber der Ikosaedergruppe \(\mathfrak{G}_{60}\). \(Z\) war eine eindeutige Funktion von \(z\), die bei den 60 Substitutionen der \(\mathfrak{G}_{60}\) unverändert bleibt und im \textbf{DB} der \(\mathfrak{G}_{60}\) jeden vorgeschriebenen komplexen Wert nur einmal annimmt. Wie wir nun oben (\Go{or-f-FR2-53}{S. 53} ff.) neben \(Z(z)\) die drei Grundformen \NFolio{FR2}{86}\(\varphi(z_1, z_2)\), \(\psi(z_1, z_2)\), \(\chi(z_1, z_2)\) der Ikosaedergruppe hatten, deren Nullpunkte in den Ecken der bei der Ikosaederteilung der Kugel auftretenden Dreiecke liegen, so reihen sich an \(J(\omega)\) drei „\emph{Modulformen}“:
\[\EqKey{or-eq-229-1}g_2(\omega_1, \omega_2),\quad g_3(\omega_1, \omega_2),\quad \Delta(\omega_1, \omega_2),\tag{1}\]
welche die entsprechende Stellung bei der homogenen Modulgruppe \(\mathfrak{G}\) einnehmen.

Die natürlichste Einführung dieser Größen ist wieder die Theorie der elliptischen Funktionen, wo \(g_2\), \(g_3\) die \emph{Invarianten} und \(\Delta\) die \emph{Diskriminante} der biquadratischen „\emph{Verzweigungsform}“ sind, die ein elliptisches Gebilde algebraisch begründet, und wo insbesondere \(g_2\) und \(g_3\) als Koeffizienten in der Weierstrassschen Normalgestalt des Integrals erster Gattung auftreten\Fn{Vgl. „Ellipt. Funkt.“ I, 118.}. Indessen ist es ein für den vorliegenden Zweck gangbarer Weg, die Modulformen \Go{or-eq-229-1}{(1)} durch einen „Differentiationsprozeß“ direkt aus \(J(\omega)\) herzustellen\Fn{Vgl. die ausführliche Darstellung in „Ellipt. Funkt.“ I, 313 ff.}.

Ist eine beliebige Substitution von \(\mathfrak{G}\) durch:
\[\EqKey{or-eq-231-2}\omega'=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\tag{2}\]
gegeben, so findet man durch Differentiation nach \(\omega\) der Gleichung:
\[\begin{gathered} J(\omega')=J\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)=J(\omega), \\ \frac{dJ(\omega')}{d\omega'}\cdot\frac{d\omega'}{d\omega}=\frac{1}{(\gamma\omega+\delta)^{2}}\frac{dJ(\omega')}{d\omega'}=\frac{dJ(\omega)}{d\omega} \end{gathered}\]
und hieraus durch Division mit \(\omega_2^{2}\) bei Einführung der zu \Go{or-eq-231-2}{(2)} gehörenden homogenen Substitution:
\[\EqKey{or-eq-231-3}\omega_1'=\alpha\omega_1+\beta\omega_2,\quad \omega_2'=\gamma\omega_1+\delta\omega_2,\tag{3}\]
\[\EqKey{or-eq-231-4}\frac{dJ(\omega')}{\omega_2'^{2}\cdot d\omega'}=\frac{dJ(\omega)}{\omega_2^{2}\cdot d\omega}.\tag{4}\]
Für die hier auftretenden Nenner gilt folgende Rechnung. Aus \Go{or-eq-231-3}{(3)} ergibt sich zunächst durch Differentiation:
\[\EqKey{or-eq-231-5}d\omega_1'=\alpha\,d\omega_1+\beta\,d\omega_2,\quad d\omega_2'=\gamma\,d\omega_1+\delta\,d\omega_2.\tag{5}\]
Aus \Go{or-eq-231-3}{(3)} und \Go{or-eq-231-5}{(5)} folgt, daß der symbolisch durch \((\omega, d\omega)\) zu bezeichnende zweigliedrige Differentialausdruck:
\[\EqKey{or-eq-231-6}(\omega, d\omega)=\omega_1 d\omega_2-\omega_2 d\omega_1=-\omega_2^{2}d\omega\tag{6}\]
gegenüber den Substitutionen der homogenen Gruppe \(\mathfrak{G}\) invariant ist:
\[(\omega', d\omega')=(\omega, d\omega).\]
Der Gleichung \Go{or-eq-231-4}{(4)} geben wir nach Zusatz des Faktors \(-1\) die Gestalt:
\[\EqKey{or-eq-231-7}\frac{dJ(\omega')}{(\omega', d\omega')}=\frac{dJ(\omega)}{(\omega, d\omega)}\tag{7}\] \NFolio{FR2}{87}und haben demnach in dem hier rechts stehenden Ausdruck eine erste \emph{Modulform der Dimension \(-2\) in den \(\omega_1\), \(\omega_2\)} gewonnen.

Es sollen nun die Nullpunkte und Pole dieser Modulform festgestellt werden, wobei man sich auf den \textbf{DB} der Gruppe \(\mathfrak{G}\) beschränken kann. Wegen der Winkeltreue der Abbildung können Nullpunkte oder Pole nur in den Punkten \(\varrho\), \(i\) und \(i\infty\) des \textbf{DB} auftreten. An den beiden ersten Stellen der \(\omega\)-Halbebene haben \(J\) bzw. \((J-1)\) Nullpunkte der Ordnung 3 und 2, also die Form \Go{or-eq-231-7}{(7)} solche der Ordnung 2 und 1. Um das Verhalten im Zipfel bei \(\omega=i\infty\) des \textbf{DB} festzustellen, bemerken wir, daß dieser Zipfel des \textbf{DB} durch das Quadrat der Exponentialfunktion:
\[\EqKey{or-eq-232-8}q=e^{\pi i\omega}=e^{\frac{\pi i\omega_1}{\omega_2}}\tag{8}\]
auf die einfach bedeckte geschlossene Umgebung des Nullpunktes der \(q^{2}\)-Ebene abgebildet wird. Wir haben hier die Entwicklungsgröße \(q\), die seit \Sp{Jacobi} in der Theorie der elliptischen Funktionen aufs vielfältigste gebraucht ist und auch weiterhin oft Verwendung finden wird. Da \(J\) im Nullpunkt der \(q^{2}\)-Ebene einen Pol erster Ordnung hat, so gilt eine Entwicklung der Gestalt:
\[\EqKey{or-eq-232-9}J(\omega)=c_{-1}q^{-2}+c_0+c_1q^{2}+c_2q^{4}+\cdots.\tag{9}\]
Wir bringen die Sachlage dadurch zum Ausdruck, daß wir sagen, \(J(\omega)\) \emph{habe im Zipfel des \textbf{DB} bei \(\omega=i\infty\) einen Pol erster Ordnung.}

\noindent Aus \Go{or-eq-232-9}{(9)} ergibt sich nun leicht:
\[\frac{dJ(\omega)}{(\omega, d\omega)}=\frac{2\pi i}{\omega_2^{2}}(c_{-1}q^{-2}-c_1q^{2}-2c_2q^{4}-\cdots).\tag{10}\]
Man berücksichtigt hier nur die in der Klammer stehende Entwicklung, indem man sagt, die Modulform \Go{or-eq-231-7}{(7)} habe im Zipfel des \textbf{DB} bei \(\omega=i\infty\) einen Pol erster Ordnung.

Man kann nun aus Potenzen der Modulform \Go{or-eq-231-7}{(7)} durch Division mit geeigneten Potenzen von \(J\) und \((J-1)\) \emph{drei „ganze“, d. h. polfreie Modulformen der Dimensionen \(-4\), \(-6\) und \(-12\) herstellen, von denen die erste einfache Nullpunkte nur an den mit \(\omega=\varrho\) äquivalenten Stellen hat, die zweite ebensolche nur an den mit \(\omega=i\) äquivalenten Stellen, während die dritte je einen einfachen Nullpunkt im Zipfel des \textbf{DB} bei \(\omega=i\infty\) und in den Spitzen der übrigen Dreieckspaare hat.} In der Tat stellt man diese Art des Verschwindens leicht an den folgenden drei Ausdrücken fest:
\[\EqKey{or-eq-234-11}\left\{\begin{aligned} g_2(\omega_1, \omega_2)&=-\frac{\pi^{2}}{3J(J-1)}\left(\frac{dJ(\omega)}{(\omega, d\omega)}\right)^{2}, \\ g_3(\omega_1, \omega_2)&=+\frac{\pi^{3}i}{27J^{2}(J-1)}\left(\frac{dJ(\omega)}{(\omega, d\omega)}\right)^{3}, \\ \Delta(\omega_1, \omega_2)&=-\frac{\pi^{6}}{27J^{4}(J-1)^{3}}\left(\frac{dJ(\omega)}{(\omega, d\omega)}\right)^{6}, \end{aligned}\right.\tag{11}\] \NFolio{FR2}{88}in denen wir die drei bereits unter \Go{or-eq-229-1}{(1)} genannten Modulformen gewonnen haben. Die numerischen Faktoren sind hinzugesetzt, damit \(g_2\), \(g_3\) und \(\Delta\) unmittelbar auf die oben schon genannten, aus den algebraischen Grundlagen der elliptischen Funktionen entspringenden Invarianten hinauskommen. Aus \Go{or-eq-234-11}{(11)} ergibt sich:
\[\EqKey{or-eq-234-12}\Delta=g_2^{3}-27g_3^{2}\tag{12}\]
als ein Ausdruck für \(\Delta\) in \(g_2\) und \(g_3\). Andererseits folgt als Darstellung der Modulfunktion \(J\) in den Modulformen:
\[\EqKey{or-eq-234-13}J:(J-1):1=g_2^{3}:27g_3^{2}:\Delta,\tag{13}\]
die in dieser Gestalt genau der Ikosaedergleichung \Go{or-eq-173-4}{(4)} \Go{or-f-FR2-63}{S. 63} entspricht. Faßt man die \(g_2\), \(g_3\), \(\Delta\) als Formen der Argumente \(\omega_1\), \(\omega_2\), so hat man hier die Gleichung, die in „Modulfunkt.“ I, 125 als „\emph{Modulgleichung}“ eingeführt wurde.

Wir sind damit zu den Formeln \GoV{I}{or-eq-407-12}{(12)} und \GoV{I}{or-eq-408-14}{(14)} in \GoV{I}{or-f-FR1-141}{I, 141} zurückgeführt, wo man übrigens ausführlich die algebraische Begründung der \(g_2\), \(g_3\) als der rationalen Invarianten der in \GoV{I}{or-f-FR1-138}{I, 138} unter (1) gegebenen biquadratischen binären Form \(f(x, y)\) dargestellt findet. Jetzt ist die Abhängigkeit der \(g_2\), \(g_3\) und \(\Delta\) von den Perioden \(\omega_1\), \(\omega_2\) des elliptischen Integrals erster Gattung:
\[\int\frac{x\,dy-y\,dx}{\sqrt{f(x, y)}}\]
hervorgekehrt, und es ist für unsere Zwecke vor allem wünschenswert, daß wir wenigstens eine analytische Darstellung der \(g_2\), \(g_3\) und \(\Delta\) in dieser Abhängigkeit von \(\omega_1\) und \(\omega_2\) kennenlernen. Wir bevorzugen hierbei Potenzreihen nach der Jacobischen Entwicklungsgröße \(q\), wie man sie z. B. in „Ellipt. Funkt.“ I, 271 ff. ausführlich behandelt findet. Für \(g_2\) und \(g_3\) hat man die Reihen:
\[\left\{\begin{aligned} g_2(\omega_1, \omega_2)&=\left(\frac{2\pi}{\omega_2}\right)^{4}\left(\frac{1}{12}+20\sum_{n=1}^{\infty}\chi_3(n)q^{2n}\right), \\ g_3(\omega_1, \omega_2)&=\left(\frac{2\pi}{\omega_2}\right)^{6}\left(\frac{1}{216}-\frac{7}{3}\sum_{n=1}^{\infty}\chi_5(n)q^{2n}\right), \end{aligned}\right.\tag{14}\]
wo \(\chi_k(n)\) die ganzzahlige Summe der \(k^{\text{ten}}\) Potenzen aller Teiler von \(n\) (unter Einschluß von 1 und \(n\)) ist. Die Anfangsglieder sind:
\[\left\{\begin{aligned} g_2(\omega_1, \omega_2)&=\left(\frac{2\pi}{\omega_2}\right)^{4}\left(\frac{1}{12}+20q^{2}+180q^{4}+560q^{6}+1460q^{8}+\cdots\right), \\ g_3(\omega_1, \omega_2)&=\left(\frac{2\pi}{\omega_2}\right)^{6}\left(\frac{1}{216}-\frac{7}{3}q^{2}-77q^{4}-\frac{1708}{3}q^{6}-\frac{7399}{3}q^{8}-\cdots\right). \end{aligned}\right.\tag{15}\] \NFolio{FR2}{89}Die Reihen sind konvergent für \(|q|<1\), eine Bedingung, die für den ganzen Bereich der positiven \(\omega\)-Halbebene und nur für diesen zutrifft. Für \(\Delta(\omega_1, \omega_2)\) ist am bekanntesten die Produktdarstellung:
\[\EqKey{or-xq-89-16}\Delta(\omega_1, \omega_2)=\left(\frac{2\pi}{\omega_2}\right)^{12}q^{2}\left(\prod_{n=1}^{\infty}(1-q^{2n})\right)^{24},\tag{16}\]
über die man „Ellipt. Funkt.“ I, 313 vergleichen wolle. Die Anfangsglieder der Potenzreihe sind:
\[\EqKey{or-eq-235-17}\Delta(\omega_1, \omega_2)=\left(\frac{2\pi}{\omega_2}\right)^{12}(q^{2}-24q^{4}+252q^{6}-1472q^{8}+\cdots).\tag{17}\]
Die Anfangsglieder der Potenzreihe für \(J(\omega)\) sind:
\[\EqKey{or-eq-235-18}J(\omega)=\frac{1}{1728}q^{-2}+\frac{31}{72}+\frac{1823}{16}q^{2}+\cdots.\tag{18}\]
Die von H. \Sp{Weber} mit \(j(\omega)\) bezeichnete Funktion \(12^{3}\cdot J(\omega)\) hat eine Potenzreihe mit durchweg ganzzahligen Koeffizienten. Die ersten Glieder sind:
\[j(\omega)=q^{-2}+744+196\,884q^{2}+\cdots.\tag{19}\]
Die Konvergenzbedingung aller dieser Reihen ist \(|q|<1\)\Fn{Betreffs der Abbildung der \(\omega\)-Halbebene auf die \(q^{2}\)-Ebene vergleiche man Fig. 63 in „Ellipt. Funkt.“ I, 300. Aus der Eigenart dieser Abbildung ergibt sich eine Folgerung über die Schnelligkeit der Konvergenz der Potenzreihen nach \(q\), falls \(\omega\) dem \textbf{DB} der Gruppe \(\mathfrak{G}\) angehört, worüber das Nähere a. a. O. in der ersten Note S. 299 gesagt ist.}.

Daß die \(g_2\), \(g_3\), \(\Delta\), \(J\) gegenüber allen Substitutionen der Modulgruppe \(\mathfrak{G}\) unveränderlich sind, geht freilich aus diesen Reihendarstellungen nicht unmittelbar hervor. Nur ihre Invarianz bei Ausübung der unter \Go{or-eq-220-7}{(7)} \Go{or-f-FR2-82}{S. 82} gegebenen Substitution \(S\) ist sofort einleuchtend, da bereits \(q^{2}\) selbst diese Invarianz hat.

\Head{\SecKey{1.4-s5}\HeadMark{1.4-h237}{§ 5. Formenproblem der Modulgruppe}§ 5. Formenproblem der Modulgruppe.}
Das \Go{or-f-FR2-19}{S. 19} ff. für irgend eine endliche Gruppe linearer Substitutionen und \Go{or-f-FR2-55}{S. 55} ff. insbesondere für die Ikosaedergruppe besprochene „\emph{Formenproblem}“ kann auch auf die Modulgruppe \(\mathfrak{G}\) übertragen werden. Es handelt sich dabei um die Aufgabe, \emph{aus drei beliebigen an die Bedingung} \Go{or-eq-234-12}{(12)} \Go{or-f-FR2-88}{S. 88} \emph{gebundenen komplexen Werten \(g_2\), \(g_3\), \(\Delta\) die zugehörigen \(\omega_1\), \(\omega_2\) zu bestimmen.} Man soll also einfach für ein durch seine rationalen Invarianten \(g_2\), \(g_3\) gegebenes elliptisches Integral erster Gattung die Perioden \(\omega_1\), \(\omega_2\) bestimmen.

Die Lösung der Aufgabe setzt sich aus einem transzendenten und einem algebraischen Teile zusammen. Der transzendente Teil besteht \emph{in} \NFolio{FR2}{90}\emph{der Berechnung des Periodenquotienten \(\omega\) aus gegebenem Werte \(J\)}\Fn{Man kann sagen, es handele sich um die Lösung der „Modulgleichung“, in der wir \(J\) als gegeben und \(\omega\) als Unbekannte ansehen.}. Hierauf kommen wir sogleich zurück. Mit \(\omega\) gelten dann als bekannt auch:
\[\begin{aligned} g_2(\omega, 1)&=(2\pi)^{4}\left(\frac{1}{12}+20q^{2}+\cdots\right), \\ g_3(\omega, 1)&=(2\pi)^{6}\left(\frac{1}{216}-\frac{7}{3}q^{2}-\cdots\right). \end{aligned}\]
Die Berechnung von \(\omega_1\) und \(\omega_2\) einzeln ist dann nur noch durch eine \emph{Quadratwurzelziehung} zu leisten [vgl. \Go{or-eq-156-6}{(6)} \Go{or-f-FR2-57}{S. 57}]:
\[\omega_2=\pm\sqrt{\frac{g_2\cdot g_3(\omega, 1)}{g_3\cdot g_2(\omega, 1)}},\quad \omega_1=\omega\cdot\omega_2.\tag{1}\]

Die Berechnung von \(\omega\) aus gegebenem \(J\) stützt sich auf die Tatsache, daß die mit dem Faktor \(\sqrt[12]{\Delta}\) multiplizierten Perioden als Funktionen von \(J\) der \emph{hypergeometrischen Differentialgleichung:}
\[J(J-1)\frac{d^{2}\Omega}{dJ^{2}}+\left(\frac{7}{6}J-\frac{2}{3}\right)\frac{d\Omega}{dJ}+\frac{1}{144}\Omega=0\tag{2}\]
genügen\Fn{Vgl. hierzu die ausführliche Darstellung in „Ellipt. Funkt.“ I, 323 ff.}. Die hypergeometrische Differentialgleichung ist allgemein integrierbar durch die „hypergeometrische Reihe“:
\[F(\alpha, \beta, \gamma; z)=1+\frac{\alpha\cdot\beta}{1\cdot\gamma}z+\frac{\alpha(\alpha+1)\beta(\beta+1)}{1\cdot 2\cdot\gamma(\gamma+1)}z^{2}+\cdots\tag{3}\]
und die mit ihr nahe verwandte Reihe\Fn{Vgl. hierüber die allgemeinen Erörterungen über die hypergeometrische Differentialgleichung in „Ellipt. Funkt.“ I, 105 ff.}:
\[\left\{\begin{aligned} F_1(\alpha, \beta; z)&=\frac{\alpha\cdot\beta}{1\cdot 1}\left(\frac{1}{\alpha}+\frac{1}{\beta}-\frac{2}{1}\right)z+\frac{\alpha(\alpha+1)\beta(\beta+1)}{1\cdot 2\cdot 1\cdot 2} \\ &\quad\left(\frac{1}{\alpha}+\frac{1}{\alpha+1}+\frac{1}{\beta}+\frac{1}{\beta+1}-\frac{2}{1}-\frac{2}{2}\right)z^{2}+\cdots. \end{aligned}\right.\tag{4}\]

Unter den verschiedenen Darstellungen, welche sich aus dieser Theorie für den Periodenquotienten \(\omega\) ergeben, notieren wir die folgende:
\[\EqKey{or-eq-241-5}2i\pi\omega=-\ln J-3\ln 12+\frac{F_1\left(\frac{1}{12}, \frac{5}{12}; \frac{1}{J}\right)}{F\left(\frac{1}{12}, \frac{5}{12}, 1; \frac{1}{J}\right)}.\tag{5}\] \NFolio{FR2}{91}Die benutzten Reihen konvergieren für \(|J|>1\). Nimmt man den „Hauptwert“ des natürlichen Logarithmus \(\ln J\), so gehört die gewonnene Lösung \(\omega\) dem \textbf{DB} der Modulgruppe \(\mathfrak{G}\) an. Die übrigen Lösungen gehen aus diesem \(\omega\) durch die Substitutionen der Gruppe \(\mathfrak{G}\) hervor\Fn{Darstellungen von \(\omega\) durch die Reihe \(F(\alpha, \beta, \gamma; z)\) allein, falls \(|J|<1\) oder \(|J-1|<1\) gilt, findet man in den Formeln (7) und (8) in „Ellipt. Funkt.“ I, 334.}.

\Head{\SecKey{1.4-s6}\HeadMark{1.4-h242}{§ 6. Hauptkongruenzgruppe fünfter Stufe}§ 6. Hauptkongruenzgruppe fünfter Stufe.}
Zwei nicht-homogene Substitutionen \(V=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) und \(V'=\begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix}\) heißen modulo \(n\) kongruent, \(V'\equiv V \pmod{n}\), falls die Kongruenzen:
\[\alpha'\equiv\pm\alpha,\quad \beta'\equiv\pm\beta,\quad \gamma'\equiv\pm\gamma,\quad \delta'\equiv\pm\delta \pmod{n}\tag{1}\]
gelten, wo entweder nur die oberen oder nur die unteren Vorzeichen zutreffen. Aus dem \Go{or-f-FR2-77}{S. 77} angegebenen Gesetz der Zusammensetzung zweier Substitutionen ergeben sich leicht die Folgerungen: Ist \(V_1'\equiv V_1\) und \(V_2'\equiv V_2 \pmod{n}\), so ist auch \(V_1'\cdot V_2'\equiv V_1\cdot V_2 \pmod{n}\). Ist eine der beiden Substitutionen \(V\), \(V'\) mit der identischen Substitution 1 kongruent, so ist \(V'\cdot V\) mit der anderen kongruent. Ist eine der Substitutionen \(V\), \(V'\) mit der inversen Substitution der anderen kongruent, so gilt \(V'\cdot V\equiv 1 \pmod{n}\). Hieran schließt sich der Satz: \emph{Alle Substitutionen der nicht-homogenen Modulgruppe \(\mathfrak{G}\), die \(\mkern-8mu\mon{n}\) mit 1 kongruent sind:}
\[\alpha\equiv\delta\equiv\pm 1,\quad \beta\equiv\gamma\equiv 0 \pmod{n},\tag{2}\]
\emph{bilden einen Normalteiler der Gruppe \(\mathfrak{G}\).} Daß sie einen Teiler bilden, geht aus den beiden ersten der drei vorausgesandten Sätze hervor. Daß dieser Teiler ein normaler ist, folgt aus den beiden letzten Sätzen. Der Teiler wird „\emph{Hauptkongruenzgruppe \(n^{\text{ter}}\) Stufe}“ genannt und soll durch \(\mathfrak{H}_n\) bezeichnet werden\Fn{Vgl. hier und weiterhin „Modulfunkt.“ I, 387 ff. und „Ellipt. Funkt.“ II, 218 ff.}.

Die Substitutionen der einzelnen zu \(\mathfrak{H}_n\) gehörenden Nebengruppe sind \(\mkern-8mu\mon{n}\) kongruent, zwei aus verschiedenen Nebengruppen entnommene Substitutionen aber inkongruent. Reduziert man in den Substitutionen der einzelnen Nebengruppe die Koeffizienten \(\mkern-8mu\mon{n}\) auf ihre kleinsten nicht-negativen Reste, so liefert die Nebengruppe ein Zahlenquadrupel \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), das die Kongruenz:
\[\EqKey{or-eq-244-3}\alpha\delta-\beta\gamma\equiv 1 \pmod{n}\tag{3}\]
befriedigt. Andererseits gibt es zu jeder Lösung dieser Kongruenz in ganzen Zahlen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) auch sicher \(\mkern-8mu\mon{n}\) kongruente Substitutionen in der Modulgruppe \(\mathfrak{G}\)\Fn{Einen Beweis hierfür findet man in „Ellipt. Funkt.“ II, 223. In den weiterhin in Betracht kommenden Fällen wird die Behauptung leicht nachträglich eingelöst werden können.}. Da sich die Entwicklungen in \GoV{I}{or-f-FR1-275}{I, 275} ff. über \NFolio{FR2}{92}die Komplemente der Normalteiler endlicher Gruppen ohne wesentliche Änderung auf unendliche Gruppen übertragen, so ergibt sich der Satz: \emph{Der Index der Hauptkongruenzgruppe \(n^{\text{ter}}\) Stufe als Normalteiler der Modulgruppe und damit die Ordnung des zugehörigen Komplements ist gleich der Anzahl inkongruenter Lösungen der Kongruenz} \Go{or-eq-244-3}{(3)}, \emph{wobei zwei Lösungen, die durch gleichzeitigen Zeichenwechsel der \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) der einen Lösung einander kongruent werden, als nicht verschieden gelten}\Fn{Die fragliche Anzahl ist: \[\EqKey{or-eq-244-4}\frac{1}{2}n^{3}\left(1-\frac{1}{p_1^{2}}\right)\left(1-\frac{1}{p_2^{2}}\right)\left(1-\frac{1}{p_3^{2}}\right)\cdots,\tag{4}\] wo \(p_1\), \(p_2\), \(p_3\), \(\cdots\) die „verschiedenen“ in \(n\) aufgehenden Primzahlen sind.}.

Man trägt den bei der fraglichen komplementären Gruppe vorliegenden Verhältnissen dadurch Rechnung, daß man \(V\equiv\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} \pmod{n}\) schreibt und bei der Zusammensetzung der Substitutionen die Koeffizienten der erzeugten Substitution stets wieder \(\mkern-8mu\mon{n}\) reduziert. Man kann auch so verfahren, \emph{daß man \(\mkern-8mu\mon{n}\) kongruente Substitutionen als nicht verschieden ansieht, wobei sich die unendliche Gruppe \(\mathfrak{G}\), \(\mkern-8mu\mon{n}\) reduziert, auf das Komplement von \(\mathfrak{H}_n\) zusammenzieht}\Fn{\Sp{Weber} bezeichnet die so erklärte endliche Gruppe als eine „Kongruenzgruppe“, eine Sprechweise, der wir in einem späteren Kapitel gelegentlich folgen werden.}.

Im Falle \(n=5\) knüpfen wir, unter \(j=\alpha+\delta\) wie \Go{or-f-FR2-77}{S. 77} die Invariante der einzelnen Substitution verstanden, an die Kongruenzen:
\[\EqKey{or-eq-246-5}V\equiv\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix},\quad V^{2}\equiv\begin{pmatrix} \alpha j-1, & \beta j \\ \gamma j, & \delta j-1 \end{pmatrix},\quad V^{3}\equiv\begin{pmatrix} \alpha(j^{2}-1)-j, & \beta(j^{2}-1) \\ \gamma(j^{2}-1), & \delta(j^{2}-1)-j \end{pmatrix},\cdots\tag{5}\]
zunächst den Satz: \emph{Im Komplement der Hauptkongruenzgruppe \(\mathfrak{H}_5\) fünfter Stufe haben die Substitutionen \(V\) die Perioden 2, 3 oder 5, je nachdem \(j\equiv 0\), \(j\equiv\pm 1\) oder \(j\equiv\pm 2 \pmod{5}\) ist, abgesehen davon, daß bei \(j\equiv\pm 2\) auch noch die identische Substitution hinzukommt.} Die Fälle \(j\equiv 0\) und \(j\equiv\pm 1\) erledigen sich aus \Go{or-eq-246-5}{(5)} sofort. Im dritten Falle zieht man aus \(\alpha+\delta\equiv\pm 2\) leicht die Folgerung, daß \(V^{3}\) mit der inversen Substitution von \(V^{2}\) kongruent ist, woraus \(V^{5}\equiv 1\) folgt.

Für \(j\equiv 0\) ist nun die Anzahl wesentlich verschiedener, d. h. durch Zeichenwechsel der \(\alpha\), \(\beta\), \(\gamma\) nicht ineinander überführbarer Lösungen der Kongruenz:
\[\beta\gamma\equiv-\alpha^{2}-1 \pmod{5}\]
abzuzählen. Ist \(\alpha\equiv 0\), so darf man \(\beta\) auf die „beiden“ Werte 1, 2 beschränken, wobei in beiden Fällen \(\gamma\equiv-\beta^{-1} \pmod{5}\) eindeutig mitbestimmt ist. Ist \(\alpha\equiv 1\), so ist \(\beta\) auf die „vier“ Werte 1, 2, 3, 4 beschränkt und in jedem dieser vier Fälle \(\gamma\equiv-2\beta^{-5}\Sic{17} \pmod{5}\) eindeutig mitbestimmt. Ist endlich \(\alpha\equiv 2\), so gilt \(\beta\gamma\equiv 0 \pmod{5}\), so daß eine der beiden Zahlen \(\beta\), \(\gamma\) durch 5 teilbar ist und dann die andere willkürlich bleibt. Dies gibt „neun“ inkongruente Zahlenpaare \(\beta\), \(\gamma\). Da \NFolio{FR2}{93}die Fälle \(\alpha\equiv 3\) und 4 durch Zeichenwechsel auf die schon abgezählten Lösungen mit \(\alpha\equiv 2\) und 1 zurückkommen, so haben wir 15 inkongruente Substitutionen mit \(j\equiv 0 \pmod{5}\). Da wir wegen des wiederholt genannten Zeichenwechsels nur noch die beiden Möglichkeiten \(j\equiv 1\) und \(j\equiv 2 \pmod{5}\) zu verfolgen brauchen, so gilt es noch, die Anzahl der Lösungen der Kongruenzen:
\[j\equiv 1,\quad \delta\equiv 1-\alpha,\quad -\beta\gamma\equiv\alpha^{2}-\alpha+1 \pmod{5}\]
sowie weiter der Kongruenzen:
\[j\equiv 2,\quad \delta\equiv 2-\alpha,\quad -\beta\gamma\equiv(\alpha-1)^{2} \pmod{5}\]
abzuzählen. Die Zahl \(\alpha\) hat beide Male alle Reste 0, 1, 2, 3, 4 zu durchlaufen. Da stets \(\alpha^{2}-\alpha+1\not\equiv 0\) gilt, so ist im Falle \(j\equiv 1\) für jedes \(\alpha\) die Zahl \(\beta\) auf die Reste 1, 2, 3, 4 zu beschränken, worauf dann \(\gamma\) eindeutig aus:
\[\gamma\equiv-\beta^{-1}(\alpha^{2}-\alpha+1) \pmod{5}\]
zu bestimmen ist. Also liefert \(j\equiv 1\) im ganzen 20 Lösungen. Bei \(j\equiv 2\) ergibt \(\alpha\equiv 1\) wieder \(\beta\gamma\equiv 0\), also 9 Lösungen. Bei den übrigen vier Resten \(\alpha\) ist \(\beta\not\equiv 0\) und \(\gamma\equiv-\beta^{-1}(\alpha-1)^{2}\), was im ganzen 16 Lösungen liefert. Unter diesen 25 Substitutionen ist die identische enthalten. Hiermit ist folgender Satz bewiesen: \emph{Das Komplement der Hauptkongruenzgruppe fünfter Stufe \(\mathfrak{H}_5\) ist eine Gruppe \(\mathfrak{G}_{60}\) mit 15 Substitutionen der Periode 2, 20 Substitutionen der Periode 3, 24 Substitutionen der Periode 5 und der identischen Substitution.}

Als Substitution der Periode 2 ist insbesondere \(T\equiv\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix}\) in der \(\mathfrak{G}_{60}\) enthalten. Eine Substitution \(V\equiv\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\), die \(T\) in sich transformiert, muß die Kongruenz befriedigen:
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\cdot\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix}\equiv\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix}\cdot\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} \pmod{5}.\]
Man stellt leicht fest, daß dem im ganzen die folgenden vier Substitutionen:
\[V\equiv 1,\quad \begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix},\quad \begin{pmatrix} 0, & 2 \\ 2, & 0 \end{pmatrix},\quad \begin{pmatrix} 2, & 0 \\ 0, & 3 \end{pmatrix}\]
genügen. \(T\) hat somit als Normalisator eine \(\mathfrak{G}_4\) vom Vierertypus, so daß alle 15 Substitutionen der Periode 2 konjugiert sind. Dabei reihen sie sich zu fünf konjugierten Vierergruppen zusammen. Damit steht der Satz fest: \emph{Das Komplement der Hauptkongruenzgruppe fünfter Stufe \(\mathfrak{H}_5\) ist isomorph mit der Ikosaedergruppe \(\mathfrak{G}_{60}\)}\Fn{Hieran schließen sich die Sätze: Die Modulgruppe reduziert sich \(\mkern-8mu\mon{4}\) auf eine mit der Oktaedergruppe isomorphe \(\mathfrak{G}_{24}\), \(\mkern-8mu\mon{3}\) auf eine mit der Tetraedergruppe isomorphe \(\mathfrak{G}_{12}\) und endlich \(\mkern-8mu\mon{2}\) auf eine mit der Dieder-\(\mathfrak{G}_6\) isomorphe Gruppe. Vgl. darüber „Modulfunkt.“ I, 353 ff.}. Es ist jetzt auch einleuchtend, daß man bei Reduktion der Modulgruppe \(\mathfrak{G}\) \(\mkern-8mu\mon{5}\) alle 60 den 60 inkongruenten Lösungen der Kongruenz \Go{or-eq-244-3}{(3)} \Go{or-f-FR2-91}{S. 91} entsprechenden Substitutionen \NFolio{FR2}{94}erhält. Anderenfalls würde sich die Modulgruppe \(\mathfrak{G}\) \(\mkern-8mu\mon{5}\) auf eine Gruppe reduzieren, die mit einem echten Teiler der Ikosaeder-\(\mathrm{G}_{60}\Sic{18}\) isomorph wäre. Aber dieser Teiler enthielte, den Substitutionen \(S\), \(T\) und \(U\) von \(\mathfrak{G}\) entsprechend, zyklische Teiler \(\mathfrak{G}_5\), \(\mathfrak{G}_2\) und \(\mathfrak{G}_3\), hätte also die Ordnung 30. Indessen gibt es in der Ikosaeder-\(\mathfrak{G}_{60}\) keinen Teiler \(\mathfrak{G}_{30}\).

Durch Übertragung der Betrachtung von \GoV{I}{or-f-FR1-277}{I, 277} ff. finden wir einen 1-\(\infty\)-deutigen Homomorphismus zwischen dem Komplement \(\mathfrak{G}_{60}\) der \(\mathfrak{H}_5\) und der Modulgruppe \(\mathfrak{G}\). Dabei entspricht jedem Teiler \(\mathfrak{G}_{\mu}\) der Ordnung \(\mu\) und des Index \(60\cdot\mu^{-1}\) der \(\mathfrak{G}_{60}\) ein „größter“ Teiler der Modulgruppe \(\mathfrak{G}\) des gleichen Index \(60\cdot\mu^{-1}\). Dieser Teiler besteht aus allen jenen Nebengruppen der \(\mathfrak{H}_5\), die als Elemente der \(\mathfrak{G}_{60}\) den Teiler \(\mathfrak{G}_{\mu}\) bilden. Alle so zu gewinnenden Teiler der Modulgruppe \(\mathfrak{G}\), die offenbar die Hauptkongruenzgruppe \(\mathfrak{H}_5\) als gemeinsamen Teiler enthalten, heißen gleichfalls „\emph{Kongruenzgruppen fünfter Stufe}“; sie sind ja sämtlich durch Angabe von Kongruenzen, denen die Substitutionskoeffizienten genügen sollen, erklärbar. So entspricht den fünf konjugierten Teilern \(\mathfrak{G}_{12}\) der \(\mathfrak{G}_{60}\) ein System von fünf konjugierten Kongruenzgruppen fünfter Stufe vom Index 5, ebenso den sechs konjugierten Teilern \(\mathfrak{G}_{10}\) sechs Kongruenzgruppen fünfter Stufe des Index 6 usw.\Fn{Allgemeine Angaben über das von \Sp{Klein} aufgestellte „Prinzip der Stufenteilung“ findet man in „Ellipt. Funkt.“ I, 374; es ist für die gesamte Theorie der elliptischen Funktionen im höchsten Grade aufklärend und fördernd gewesen. Das Werk „Ellipt. Funkt.“ ist ganz auf dem Stufenprinzip aufgebaut und entwickelt ausführlich die Theorie der elliptischen Funktionen erster Stufe (\Sp{Weierstrass}) sowie der zweiten Stufe (\Sp{Jacobi}).}.

\Head{\SecKey{1.4-s7}\HeadMark{1.4-h250}{§ 7. Modulfunktionen fünfter Stufe}§ 7. Modulfunktionen fünfter Stufe.}
In der eben betrachteten \(\mathfrak{G}_{60}\), dem Komplement der \(\mathfrak{H}_5\), ist ein zyklischer Teiler \(\mathfrak{G}_5\) enthalten, der aus der Substitution \(S\equiv\begin{pmatrix} 1, & 1 \\ 0, & 1 \end{pmatrix}\) erzeugt wird. Ihm entspricht eine etwa durch \(\mathfrak{G}_{(12)}\) zu bezeichnende Kongruenzgruppe fünfter Stufe vom Index 12, die durch die Kongruenzen:
\[\alpha\equiv\delta\equiv\pm 1,\quad \gamma\equiv 0 \pmod{5}\]
zu erklären ist\Fn{Damit der Index 12 nicht als Gruppenordnung gelesen wird, ist er an der Bezeichnung \(\mathfrak{G}_{(12)}\) in Klammern gesetzt.}. Die Überlegung von \Go{or-f-FR2-78}{S. 78} zeigt, daß \(\mathfrak{G}_{(12)}\) durch Zusatz der Spiegelung \(\overline{U}\) zu einem Teiler des Index 12:
\[\overline{\mathfrak{G}}_{(12)}=\mathfrak{G}_{(12)}+\mathfrak{G}_{(12)}\cdot\overline{U}\]
der Modulgruppe \(\overline{\mathfrak{G}}\) erweiterungsfähig ist. Dieser \(\overline{\mathfrak{G}}_{(12)}\) gehören alle Spiegelungen \Go{or-eq-212-7}{(7)} \Go{or-f-FR2-79}{S. 79} mit \(\gamma\equiv 0 \pmod{5}\) an; denn aus \Go{or-eq-212-8}{(8)} \Go{or-f-FR2-79}{S. 79} folgt:
\[\EqKey{or-eq-251-1}\alpha^{2}\equiv 1 \pmod{\gamma},\tag{1}\]
so daß \(\alpha\mon{5}\) auf die Zahlklassen \(\pm 1\), wie zu fordern ist, beschränkt erscheint. Unter diesen Spiegelungen treten zunächst für \(\gamma=0\) alle \NFolio{FR2}{95}Geraden \Go{or-eq-214-1}{(1)} \Go{or-f-FR2-79}{S. 79} der Dreiecksteilung der \(\omega\)-Halbebene auf. Weiter hat man \(\gamma=5\), 10, 15, 20, \(\cdots\) zu setzen, die der Kongruenz \Go{or-eq-251-1}{(1)} genügenden ganzen Zahlen \(\alpha\) zu bestimmen\Fn{Vgl. wegen der Anzahl inkongruenter Lösungen dieser Kongruenz die Angaben bei „Dirichlet-Dedekind“ (s. die Note in \GoV{I}{or-f-FR1-266}{I, 266}) S. 87.} und für jedes Paar \(\alpha\), \(\gamma\) den Halbkreis zu zeichnen, der die reelle \(\omega\)-Achse in den beiden Punkten \(\frac{\alpha\pm 1}{\gamma}\) unter rechtem Winkel erreicht.

\Figs{\OneFig{FR2_095.10}{10}}
Man zeichne nun insbesondere die beiden Halbkreise, die den Zahlenpaaren \(\alpha=1\), \(\gamma=5\) und \(\alpha=9\), \(\gamma=20\) zugehören. Sie sind in \Go{or-fig-FR2_095.10}{Fig. 10} gezeichnet und bilden mit zwei Geraden des Dreiecksnetzes den Rand eines Kreisbogenvierecks der Ecken 0, \(\frac{2}{5}\), \(\frac{1}{2}\), \(i\infty\), in das, wie man leicht zeigt, keiner der übrigen Symmetriehalbkreise der \(\overline{\mathfrak{G}}_{(12)}\) eindringt\Fn{Man braucht natürlich nur die dem Viereck angehörenden Symmetriekreise des gesamten Dreiecksnetzes daraufhin zu prüfen, ob sie der \(\overline{\mathfrak{G}}_{(12)}\) zugehören.}. Wie bei der Gesamtgruppe \(\overline{\mathfrak{G}}\) gelangt man demnach hier zu dem Satze: \emph{Das Viereck der} \Go{or-fig-FR2_095.10}{Fig. 10} \emph{stellt einen \textbf{DB} der \(\overline{\mathfrak{G}}_{(12)}\) dar und setzt sich dem Index 12 entsprechend, wie die Figur zeigt, aus zwölf Dreiecken der ursprünglichen Teilung zusammen.} Nun gilt:
\[\begin{gathered} \overline{\mathfrak{G}}_{(12)}=\mathfrak{G}_{(12)}+\mathfrak{G}_{(12)}\cdot\overline{U}, \\ \mathfrak{G}_{12}\Sic{19}=\mathfrak{H}_5+\mathfrak{H}_5\cdot S+\mathfrak{H}_5\cdot S^{2}+\mathfrak{H}_5\cdot S^{-2}+\mathfrak{H}_5\cdot S^{-1}. \end{gathered}\]
Man wolle demnach das Viereck der \Go{or-fig-FR2_095.10}{Fig. 10} durch Anfügung seines Spiegelbildes an der imaginären Achse zu einem Doppelviereck ausgestalten und dem letzten die vier durch die Substitutionen \(S^{\pm 1}\), \(S^{\pm 2}\) zu erzielenden äquivalenten Doppelvierecke anfügen. \emph{So entsteht der 120 Dreiecke des ursprünglichen Netzes umspannende Bereich der} \Go{or-fig-FR2_096.11}{Fig. 11} (\Go{or-f-FR2-96}{S. 96}), \emph{in dem man einen \textbf{DB} der Hauptkongruenzgruppe fünfter Stufe \(\mathfrak{H}_5\) erkennt.} Die Randkurven dieses \textbf{DB} sind zu Paaren bezüglich der Gruppe \(\mathfrak{H}_5\) äquivalent. Es geht nämlich die linke gerade Seite durch die Substitution \(S^{5}\) in die rechte über. Im übrigen aber ist die Zusammenordnung der Seiten durch Pfeile angedeutet; es kommen dabei die fünf parabolischen Substitutionen der Pole 0, \(\pm 1\), \(\pm 2\):
\[\begin{pmatrix} 1, & 0 \\ 5, & 1 \end{pmatrix},\quad \begin{pmatrix} 4, & \mp 5 \\ \pm 5, & -6 \end{pmatrix},\quad \begin{pmatrix} 9, & \mp 20 \\ \pm 5, & -11 \end{pmatrix}\]
zur Geltung, ferner die vier parabolischen Substitutionen der Pole \(\pm\frac{1}{2}\), \(\pm\frac{3}{2}\):
\[\begin{pmatrix} 9, & \mp 5 \\ \pm 20, & -11 \end{pmatrix},\quad \begin{pmatrix} 29, & \mp 45 \\ \pm 20, & -31 \end{pmatrix}\] \NFolio{FR2}{96}endlich die hyperbolische Substitution \(\begin{pmatrix} 49, & 120 \\ 20, & 49 \end{pmatrix}\). In der Tat gehören alle diese Substitutionen der Hauptkongruenzgruppe fünfter Stufe \(\mathfrak{H}_5\) an.

Wir haben nun auf folgende wichtige Eigenschaft des \textbf{DB} der \(\mathfrak{H}_5\) aufmerksam zu machen: Denkt man sich diesen in \Go{or-fig-FR2_096.11}{Fig. 11} dargestellten Bereich aus der \(\omega\)-Halbebene herausgeschnitten und sodann die aufeinander bezogenen Randkurven durch Zusammenbiegen um die Spitzen herum bis zum Zusammenfall gebracht, so erhält man einen geschlossenen „einfach zusammenhängenden“ Bereich, d. h. einen Bereich vom Zusammenhang der Kugel. Man bilde nun den \textbf{DB} der \(\mathfrak{H}_5\) mittels der Funktion \(J(\omega)\) auf die \(J\)-Ebene ab. Die 60 Dreieckspaare des \textbf{DB} ergeben 60 übereinander liegende und miteinander verzweigte Blätter über der \(J\)-Ebene. Denken wir dabei die Bilder je zweier einander zugeordneter Randkurven, die Stücke der Ufer der positiven und der negativen \(J\)-Halbebene werden, wie vorhin miteinander verklebt, \emph{so entsteht eine 60-blättrige geschlossene Riemannsche Fläche über der \(J\)-Ebene, die wieder einen einfach zusammenhängenden Bereich darstellt, also im Sinne Riemanns das Geschlecht \(p=0\) hat.} Diese Fläche heiße kurz \(\mathbf{F}_{60}\).

\Figs{\OneFig{FR2_096.11}{11}}
Die mit dem \textbf{DB} der \(\mathfrak{H}_5\) bezüglich dieser Gruppe äquivalenten Bereiche von je 60 Dreieckspaaren des Netzes bedecken nun, dem Begriff des \textbf{DB} entsprechend, die \(\omega\)-Halbebene lückenlos und einfach. Jeder dieser Bereiche wird durch \(J(\omega)\) auf die gleiche \(\mathbf{F}_{60}\) abgebildet. \emph{Es besteht also zwischen der Riemannschen Fläche \(\mathbf{F}_{60}\) und der \(\omega\)-Halbebene eine 1-\(\infty\)-deutige Beziehung, wobei einem Punkte der \(\omega\)-Halbebene ein Punkt} \NFolio{FR2}{97}\emph{der Fläche zugeordnet ist, einem Punkte der Fläche aber ein System unendlich vieler bezüglich der \(\mathfrak{H}_5\) äquivalenter Punkte der \(\omega\)-Halbebene.}

Auf dieser Grundlage führt \Sp{Klein}\Fn{Vgl. hierzu „Modulfunkt.“ I, 574 ff.} den Existenzbeweis der „\emph{Modulfunktionen fünfter Stufe}“, d. h. solcher eindeutiger Funktionen von \(\omega\), die bei den Substitutionen der \(\mathfrak{H}_5\) unverändert bleiben und im \textbf{DB} der \(\mathfrak{H}_5\) frei von wesentlich singulären Punkten sind\Fn{Siehe die allgemeine Begriffsbestimmung einer automorphen Funktion in „Autom. Funkt.“ II, 5.}. Eine solche Funktion wird, in Abhängigkeit von \(J\) aufgefaßt, zu einer Funktion, die auf der \(\mathbf{F}_{60}\) eindeutig und frei von wesentlich singulären Punkten ist, also eine „algebraische Funktion der \(\mathbf{F}_{60}\)“ darstellt; denn sie ist in allen bezüglich der \(\mathfrak{H}_5\) äquivalenten Punkten \(\omega\) von gleichem Werte. Umgekehrt liefert jede algebraische Funktion der \(\mathbf{F}_{60}\), in Abhängigkeit von \(\omega\) aufgefaßt, eine eindeutige Modulfunktion fünfter Stufe; denn die „übereinander“ liegenden Blätter der \(\mathbf{F}_{60}\), die den verschiedenen Zweigen der Funktion entsprechen, liefern „nebeneinander“ liegende Dreieckspaare der \(\omega\)-Halbebene, und dem einzelnen Punkte der \(\mathbf{F}_{60}\) entsprechen bezüglich der \(\mathfrak{H}_5\) äquivalente Punkte \(\omega\). \emph{Es werden hiernach gerade die gesamten Modulfunktionen fünfter Stufe von allen algebraischen Funktionen der \(\mathbf{F}_{60}\) geliefert.}

Nun aber hatte die \(\mathbf{F}_{60}\) das Geschlecht \(p=0\). Auf einer solchen Fläche gibt es \(\infty^{3}\) sogenannte \emph{einwertige} Funktionen, d. h. Funktionen, die einen beliebig vorgeschriebenen komplexen Wert nur einmal auf der Fläche annehmen, und sie sind alle linear-gebrochene Funktionen einer einzelnen unter ihnen\Fn{Vgl. hierzu auch „Ellipt. Funkt.“ I, 94.}. In Abhängigkeit von \(\omega\) bezeichnen wir eine solche einwertige Funktion als eine „\emph{Hauptfunktion fünfter Stufe}“. Wir wählen sogleich eine geeignete Hauptfunktion aus, die \(z(\omega)\) genannt werde, und in der alsdann jede weitere Hauptfunktion \(z'(\omega)\) in der Gestalt:
\[\EqKey{or-eq-258-2}z'=\frac{az+b}{cz+d}\tag{2}\]
darstellbar ist.

Es seien nun 1, \(V_1\), \(V_2\), \(\cdots\) \(V_{59}\) die 60 Substitutionen der Modulgruppe \(\mathfrak{G}\), die das Dreieckspaar 1 in alle 60 Paare des \textbf{DB} der \Go{or-fig-FR2_096.11}{Fig. 11} überführen, und die also den 60 Nebengruppen von \(\mathfrak{H}_5\) zugehören. Ist \(V\) eine beliebige unter jenen Substitutionen, so gehört \(z'(\omega)=z\left(V(\omega)\right)\) als Modulfunktion zur Gruppe \(\mathfrak{H}_5'=V^{-1}\cdot\mathfrak{H}_5\cdot V\). Aber die \(\mathfrak{H}_5\) ist ein Normalteiler, so daß auch \(z'(\omega)\) eine Modulfunktion fünfter Stufe, und zwar eine „Hauptfunktion“ ist: Also ist \(z'\) in der Gestalt \Go{or-eq-258-2}{(2)} durch \(z\) darstellbar: \emph{Die Hauptfunktion \(z(\omega)\) erfährt gegenüber allen Substitutionen von \(\mathfrak{G}\) im ganzen nur 60, von den 1, \(V_1\), \(V_2\), \(\cdots\), \(V_{59}\) bereits gelieferte lineare Substitutionen, die nach} \Go{or-f-FR2-35}{S. 35} ff. \emph{eine Ikosaeder-\(\mathfrak{G}_{60}\) bilden.} Wir \NFolio{FR2}{98}wählen die Hauptfunktion \(z(\omega)\) so aus, daß wir hier unmittelbar die Normalgestalt der Ikosaeder-\(\mathfrak{G}_{60}\) von \Go{or-f-FR2-42}{S. 42} wiedergewinnen, und daß insbesondere den beiden erzeugenden Substitutionen \(S\) und \(T\) der Modulgruppe (\Go{or-f-FR2-82}{S. 82}) die unter \Go{or-eq-115-1}{(1)} \Go{or-f-FR2-42}{S. 42} genannten erzeugenden Substitutionen der Ikosaeder-\(\mathfrak{G}_{60}\) entsprechen\Fn{Die Abbildung des \textbf{DB} der \(\mathfrak{H}_5\) mittels dieser Hauptfunktion \(z(\omega)\) auf die \(z\)-Ebene liefert dann unmittelbar die ikosaedrische Teilung der \Go{or-fig-FR2_046.4}{Fig. 4}, S. 46.}. Im übrigen mag dann noch der Satz genannt werden, daß jede Modulfunktion fünfter Stufe als rationale Funktion von \(z\) darstellbar ist, und daß umgekehrt jede solche rationale Funktion eine Modulfunktion fünfter Stufe liefert.

\Head{\SecKey{1.4-s8}\HeadMark{1.4-h260}{§ 8. Transzendente Lösung der Ikosaedergleichung und ihrer Resolventen}§ 8.\NL Transzendente Lösung der Ikosaedergleichung und ihrer Resolventen.}
Bildet man in der Hauptfunktion \(z(\omega)\) die rationale Funktion \(Z\) \(60^{\text{sten}}\) Grades \Go{or-eq-154-5}{(5)} \Go{or-f-FR2-56}{S. 56}, so entsteht eine einwertige Modulfunktion erster Stufe, d. h. eine solche, die im \textbf{DB} der Gruppe \(\mathfrak{G}\) einen vorgeschriebenen Wert nur einmal annimmt. Da \(Z\) in den Ecken des \textbf{DB} bei \(\varrho\), \(i\) und \(i\infty\) die Werte 0, 1 und \(\infty\) annimmt, so ist unmittelbar \(Z=J(\omega)\), so daß zwischen \(J(\omega)\) und \(z(\omega)\) die Ikosaedergleichung:
\[J:(J-1):1=\varphi(z, 1)^{3}:\psi(z, 1)^{2}:-1728\chi(z, 1)^{5}\tag{1}\]
besteht. \emph{Die gegebene Variable \(Z\) der Ikosaedergleichung und ihre Wurzel \(z\) lassen sich also als eindeutige Modulfunktionen von \(\omega\) darstellen oder es ist, wie man sagt, \(\omega\) eine „uniformisierende Variable“ der Ikosaedergleichung.}

Eine uniformisierende Variable der Ikosaedergleichung ist natürlich bereits \(z\) selbst. Durch die Einführung von \(\omega\) als unabhängiger Variablen gewinnt indessen die Behandlung der Ikosaedergleichung sowie weiterhin auch ihrer Resolventen Anschluß an die ausgedehnten und bekannten Entwicklungen der Theorie der elliptischen Funktionen und ihrer Modulfunktionen, \emph{und es können insbesondere die analytischen Darstellungen dieser Funktionen für eine transzendente Lösung der Ikosaedergleichung und ihrer Resolventen verwertet werden.}

Um dies zunächst für die Ikosaedergleichung selbst näher darzulegen, so wird man erstlich aus dem gegebenen Werte \(Z=J(\omega)\) durch hypergeometrische Reihen [vgl. die Formel \Go{or-eq-241-5}{(5)} \Go{or-f-FR2-90}{S. 90}] das zugehörige \(\omega\) des \textbf{DB} der Modulgruppe \(\mathfrak{G}\) bestimmen. Damit ist dann zugleich die durch \Go{or-eq-232-8}{(8)} \Go{or-f-FR2-87}{S. 87} erklärte Jacobische Entwicklungsgröße ihrem Werte nach festgelegt. Zur Lösung der Ikosaedergleichung gilt es dann, eine geeignete Darstellung von \(z(\omega)\) in \(q\) der Theorie der Modulfunktionen zu entnehmen. Am nächsten liegt eine Darstellung durch die Jacobische \(\vartheta_1\)-Funktion:
\[\vartheta_1(v, q)=2q^{\frac{1}{4}}\sin\pi v-2q^{\frac{9}{4}}\sin 3\pi v+2q^{\frac{25}{4}}\sin 5\pi v-\cdots.\tag{2}\] \NFolio{FR2}{99}Nach \Sp{Klein}\Fn{Vgl. „Ges. Abh.“ III, 186 oder „Modulfunkt.“ II, 383.} gilt nämlich für \(z\) die Darstellung:
\[z=q^{-\frac{3}{5}}\frac{\vartheta_1(\omega, q^{5})}{\vartheta_1(2\omega, q^{5})}=q^{\frac{2}{5}}\frac{\sum\limits_{n=-\infty}^{+\infty}(-1)^{n}q^{5n^{2}+3n}}{\sum\limits_{n=-\infty}^{+\infty}(-1)^{n}q^{5n^{2}+n}}.\tag{3}\]
Aus der ersten damit gewonnenen Lösung \(z\) der Ikosaedergleichung ergeben sich die übrigen 59 Lösungen durch die Ikosaedersubstitutionen.

Die Resolventen der Ikosaedergleichung sind mit der letzteren natürlich zugleich als gelöst anzusehen, insofern die Wurzeln der Resolventen bekannte rationale Funktionen von \(z\) sind. Bemerkenswert ist in dieser Hinsicht nur, daß \Sp{Klein} für die Wurzel \(\xi\) der Resolvente sechsten Grades \Go{or-eq-188-3}{(3)} \Go{or-f-FR2-69}{S. 69} auch unmittelbar einen besonders einfachen Ausdruck durch die Diskriminante \(\Delta(\omega_1, \omega_2)\) aufstellte\Fn{Vgl. hierzu „Ges. Abh.“ III, 49 und „Ellipt. Funkt.“ II, 390 ff.}. \emph{Es gilt nämlich die Darstellung:}
\[\xi=-\sqrt[4]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{5}\right)}{\Delta(\omega_1, \omega_2)}},\tag{4}\]
\emph{wo im Zähler des Radikanden die durch „Transformation fünften Grades“ aus \(\Delta(\omega_1, \omega_2)\) entstehende Modulform fünfter Stufe steht.} Man hat also in der Resolvente eine beim fünften Grade auftretende „Transformationsgleichung“ vor sich\Fn{Vgl. allgemein über die bei Transformation der elliptischen Funktionen auftretenden Gleichungen (Modular- und Multiplikatorgleichungen) „Ellipt. Funkt.“ II, 335 ff.}.

Für die numerische Durchführung der Lösung unserer Gleichungen mittels Modulfunktionen ist die außerordentlich schnelle Konvergenz der Potenzreihen in \(q\), sobald \(\omega\) dem \textbf{DB} der Modulgruppe angehört, wertvoll. Dagegen sind die hypergeometrischen Reihen, die der Berechnung von \(\omega\) dienen, keineswegs schnell konvergent. Man kann überhaupt der Heranziehung von \(\omega\) als „uniformisierender Variablen“ den Vorwurf machen, daß sie einen weiten Umweg bedeute. In der Tat ist ja schon \(z\) selbst als „uniformisierende Variable“ der Ikosaedergleichung brauchbar, und wenn man schon analytische Hilfsmittel zulassen will, so kann man \(z\) direkt in \(Z\) mittels der hypergeometrischen Reihe oder der Riemannschen \(P\)-Funktion darstellen\Fn{Vgl. „Ikos.“, S. 78 ff.}. Gleichwohl ist der Wert der transzendenten Entwicklungen für die Algebra sehr hoch einzuschätzen. Es kommt ihnen eine wichtige heuristische Bedeutung zu, indem sie uns in besonders \NFolio{FR2}{100}zugänglicher Weise neue und wertvolle algebraische Entwicklungen aufdecken werden. Schon das nächste Kapitel liefert hierzu ein interessantes Beispiel.

\selectlanguage{german}\frenchspacing
\UnitStart{1.5}{PART ONE, CHAPTER 5}{1.5. Bringsche Gleichung fünften Grades}
\Source{Braunschweig: Vieweg, 1926, pp.~100--137}
\PaperTitle{Fünftes Kapitel.\NL Bringsche Gleichung fünften Grades.}
\Head{\SecKey{1.5-s1}\HeadMark{1.5-h266}{§ 1. Einführung einer neuen unendlichen Gruppe}§ 1. Einführung einer neuen unendlichen Gruppe.}
Man bilde für eine komplexe Variable \(\zeta\) die unimodularen Substitutionen der beiden Typen:
\[\EqKey{or-eq-267-1}\zeta'=\frac{\alpha\sqrt{2}\zeta+\beta}{\gamma\zeta+\delta\sqrt{2}},\quad \zeta'=\frac{\alpha\zeta+\beta\sqrt{2}}{\gamma\sqrt{2}\zeta+\delta}\tag{1}\]
mit ganzen Zahlen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), die bzw. den Gleichungen genügen:
\[\EqKey{or-eq-267-2}2\alpha\delta-\beta\gamma=1,\quad \alpha\delta-2\beta\gamma=1.\tag{2}\]
Die Rechnung lehrt dann, daß zwei Substitutionen gleicher Typen zusammengesetzt eine Substitution des zweiten Typus liefern, zwei Substitutionen ungleicher Typen aber eine solche des ersten. Daraus ergibt sich der Satz: \emph{Die gesamten Substitutionen} \Go{or-eq-267-1}{(1)} \emph{bilden eine Gruppe unendlicher Ordnung, in der die Substitutionen des zweiten Typus einen Normalteiler des Index 2 liefern.} Die Gruppe werde wieder durch \(\mathfrak{G}\) bezeichnet; liegt eine Verwechslung mit der Modulgruppe nahe, so werde sie durch \(\mathfrak{G}^{(\zeta)}\) und die Modulgruppe ihr gegenüber durch \(\mathfrak{G}^{(\omega)}\) bezeichnet.

Soll eine Substitution \Go{or-eq-267-1}{(1)} elliptisch sein, so muß ihre Invariante \(j=(\alpha+\delta)\sqrt{2}\) bzw. \(j=\alpha+\delta\) absolut \(<2\) sein. Substitutionen mit \(j=0\) kommen bei beiden Typen \Go{or-eq-267-1}{(1)} vor. Soll \(|j|=1\) sein, so würde der zweite Typus vorliegen, und es müßte eine der Zahlen \(\alpha\), \(\delta\) gerade sein, was der zweiten Gleichung \Go{or-eq-267-2}{(2)} widerstreitet. Dagegen treten Substitutionen mit \(|j|=\sqrt{2}\) beim ersten Typus wirklich auf: \emph{Die Gruppe \(\mathfrak{G}\) enthält elliptische Substitutionen der Perioden 2 und 4, sowie weiter nur parabolische und hyperbolische Substitutionen.}

Wir verstehen unter \(\overline{\zeta}\) die zu \(\zeta\) konjugiert komplexe Zahl und stellen fest, daß die Gruppe \(\mathfrak{G}\) durch die Spiegelung \(\zeta'=-\overline{\zeta}\) an der imaginären \(\zeta\)-Achse zu einer Gruppe \(\overline{\mathfrak{G}}\) erweitert werden kann, in der \(\mathfrak{G}\) ein Normalteiler des Index 2 ist\Fn{Man vergleiche die entsprechende Überlegung bei der Modulgruppe \Go{or-f-FR2-78}{S. 78}.}. Die in dieser Gruppe \(\overline{\mathfrak{G}}\) enthaltenen Spiegelungen:
\[\EqKey{or-eq-269-3}\zeta'=\frac{\alpha\sqrt{2}\overline{\zeta}-\beta}{\gamma\overline{\zeta}-\alpha\sqrt{2}},\quad \zeta'=\frac{\alpha\overline{\zeta}-\beta\sqrt{2}}{\gamma\sqrt{2}\overline{\zeta}-\alpha}\tag{3}\] \NFolio{FR2}{101}haben die Symmetriekreise der Gleichungen:
\[\gamma(\xi^{2}+\eta^{2})-2\sqrt{2}\alpha\xi+\beta=0,\quad 2\alpha^{2}-\beta\gamma=1,\tag{4}\]
\[\EqKey{or-eq-269-5}\gamma(\xi^{2}+\eta^{2})-\sqrt{2}\alpha\xi+\beta=0,\quad \alpha^{2}-2\beta\gamma=1.\tag{5}\]
Nur im Falle \Go{or-eq-269-5}{(5)} treten Gerade auf, nämlich für \(\alpha=1\), \(\gamma=0\)
\[\EqKey{or-eq-269-6}\sqrt{2}\xi=\beta,\quad \beta=0, \pm 1, \pm 2, \cdots.\tag{6}\]
Im übrigen haben wir nur eigentliche Kreise:
\[\EqKey{or-eq-269-7}\left(\xi-\frac{\alpha\sqrt{2}}{\gamma}\right)^{2}+\eta^{2}=\left(\frac{1}{\gamma}\right)^{2},\quad 2\alpha^{2}\equiv 1 \pmod{\gamma},\tag{7}\]
\[\EqKey{or-eq-269-8}\left(\xi-\frac{\alpha}{\gamma\sqrt{2}}\right)^{2}+\eta^{2}=\left(\frac{1}{\gamma\sqrt{2}}\right)^{2},\quad \alpha^{2}\equiv 1 \pmod{2\gamma}.\tag{8}\]

Wir entnehmen nun den Ansätzen \Go{or-eq-269-6}{(6)} und \Go{or-eq-269-7}{(7)} die beiden Geraden und den Kreis:
\[\xi=0,\quad \sqrt{2}\xi+1=0,\quad \xi^{2}+\eta^{2}=1,\tag{9}\]
die das in \Go{or-fig-FR2_101.12}{Fig. 12} mit den Ecken \(\zeta=\frac{-1+i}{\sqrt{2}}\), \(i\) und \(i\infty\) versehene schraffierte Dreieck eingrenzen. Der Kreis \Go{or-eq-269-8}{(8)} mit \(\alpha=-1\), \(\gamma=1\) läuft gerade noch durch die Ecke \(\frac{-1+i}{\sqrt{2}}\) dieses Dreiecks hindurch, ebenso der zu \(\alpha=-1\), \(\gamma=1\) gehörende Kreis \Go{or-eq-269-7}{(7)}. Aber keiner der übrigen Kreise \Go{or-eq-269-7}{(7)}, \Go{or-eq-269-8}{(8)} hat einen Punkt mit dem Dreieck gemein. Übt man nun auf dies Kreisbogendreieck der Winkel \(\frac{\pi}{4}\), \(\frac{\pi}{2}\), 0 als „erstes Dreieck“ den Prozeß fortgesetzter Spiegelung aus, der uns oben zum Dreiecksnetz der Modulgruppe \(\mathfrak{G}^{(\omega)}\) führte, so ergibt sich eine lückenlose und einfache Bedeckung der \(\zeta\)-Halbebene mit Kreisbogendreiecken der Winkel \(\frac{\pi}{4}\), \(\frac{\pi}{2}\), 0. Es gilt dann wieder der Satz: \emph{Ein einzelnes Dreieck, z. B. das in} \Go{or-fig-FR2_101.12}{Fig. 12} \emph{durch die Ecken \(\frac{-1+i}{\sqrt{2}}\), \(i\), \(i\infty\) bestimmte, ist ein \textbf{DB} der Gruppe \(\mathfrak{G}^{(\zeta)}\Sic{20}\); das aus diesem Dreieck und seinem Spiegelbild bezüglich der imaginären Achse bestehende Dreieckspaar aber liefert einen \textbf{DB} der ursprünglichen Gruppe \(\mathfrak{G}^{(\zeta)}\), wobei etwa wieder die auf der rechten Seite der imaginären Achse gelegenen Randpunkte als nicht dem Dreieckspaar angehörig angesehen werden sollen.}

\Figs{\OneFig{FR2_101.12}{12}}
Der Beweis gestaltet sich genau so wie bei der Modulgruppe. Jeder Punkt der positiven \(\zeta\)-Halbebene, auf die wir uns hier wieder beschränken, \NFolio{FR2}{102}hat einen homologen im ersten Dreieck der \Go{or-fig-FR2_101.12}{Fig. 12}, der also bezüglich der \(\overline{\mathfrak{G}}\) mit ihm äquivalent ist. Gäbe es innerhalb dieses Dreiecks aber zwei verschiedene bezüglich \(\overline{\mathfrak{G}}\) äquivalente Punkte, so würde die diese Äquivalenz vermittelnde Substitution, die doch das von den Kreisen \Go{or-eq-269-6}{(6)}, \Go{or-eq-269-7}{(7)} und \Go{or-eq-269-8}{(8)} gelieferte Dreiecksnetz in sich transformiert, insbesondere das erste Dreieck der \Go{or-fig-FR2_101.12}{Fig. 12} in sich transformieren. Sie hätte also die drei Ecken zu Polen und wäre also die Substitution 1. Der Übergang zum \textbf{DB} der ursprünglichen Gruppe \(\mathfrak{G}^{(\zeta)}\) vollzieht sich gleichfalls wie bei der Modulgruppe. Wir notieren noch den Satz: \emph{Die Gruppe \(\mathfrak{G}^{(\zeta)}\) ist erzeugbar aus den beiden Substitutionen:}
\[\zeta'=\zeta+\sqrt{2},\quad \zeta'=\frac{-1}{\zeta}.\tag{10}\]

Transformiert man die Substitutionen \Go{or-eq-267-1}{(1)} der Gruppe \(\mathfrak{G}^{(\zeta)}\) auf die Variable:
\[\EqKey{or-eq-273-11}\omega=\zeta\sqrt{2},\tag{11}\]
so nehmen sie die Gestalt an:
\[\EqKey{or-eq-273-12}\omega'=\frac{\alpha\sqrt{2}\omega+\beta\sqrt{2}}{\frac{\gamma}{\sqrt{2}}\omega+\delta\sqrt{2}},\quad \omega'=\frac{\alpha\omega+2\beta}{\gamma\omega+\delta}.\tag{12}\]
Die Substitutionen \Go{or-eq-267-1}{(1)} des zweiten Typus, die in \(\mathfrak{G}^{(\zeta)}\) einen Normalteiler des Index 2 bilden, gehören in der neuen Gestalt zugleich der Modulgruppe \(\mathfrak{G}^{(\omega)}\) an, wo sie, wenn wir zur Schreibweise \Go{or-eq-207-1}{(1)} \Go{or-f-FR2-77}{S. 77} der \(\mathfrak{G}^{(\omega)}\) zurückgehen, die durch \(\beta\equiv 0 \pmod{2}\) erklärte Kongruenzgruppe zweiter Stufe vom Index 3 bilden. Haben zwei unendliche Substitutionsgruppen einen gemeinsamen Teiler, der in jeder der beiden Gruppen endlichen Index hat, so heißen jene beiden Gruppen miteinander „\emph{kommensurabel}“. Es besteht somit der Satz: \emph{Die mittels der Gleichung} \Go{or-eq-273-11}{(11)} \emph{auf \(\omega\) transformierte Gruppe \(\mathfrak{G}^{(\zeta)}\) ist mit der Modulgruppe \(\mathfrak{G}^{(\omega)}\) kommensurabel; der gemeinsame Teiler hat in der \(\mathfrak{G}^{(\zeta)}\) den Index 2 und in der \(\mathfrak{G}^{(\omega)}\) den Index 3.} Der \textbf{DB} des gemeinsamen Teilers ist in \Go{or-fig-FR2_102.13}{Fig. 13} dargestellt: er besteht aus vier Dreiecken der Gruppe \(\mathfrak{G}^{(\zeta)}\), die in der Figur stark umrandet sind, und aus sechs durch Schraffierung hervorgehobenen Dreiecken der \(\mathfrak{G}^{(\omega)}\). Die Randkurven dieses Bereiches sind zu Paaren äquivalent; die bezüglichen Substitutionen sind:
\[\EqKey{or-eq-273-13}\omega'=\omega+2,\quad \omega'=\frac{\omega}{-\omega+1},\tag{13}\]
aus denen der gemeinsame Teiler der beiden Gruppen erzeugbar ist. Wir halten für die Gruppe \(\mathfrak{G}^{(\zeta)}\) an dieser Bezeichnung fest, auch wenn sie \NFolio{FR2}{103}auf \(\omega\) transformiert ist. Den in \(\omega\) dargestellten Durchschnitt beider Gruppen \(\mathfrak{G}^{(\zeta)}\) und \(\mathfrak{G}^{(\omega)}\) nennen wir \(\mathfrak{D}(\mathfrak{G}^{(\zeta)}, \mathfrak{G}^{(\omega)})\) oder kurz \(\mathfrak{D}\). Aus dem Normalteiler \(\mathfrak{D}\) von \(\mathfrak{G}^{(\zeta)}\) entsteht diese letztere Gruppe wieder durch Zusatz der ersten Substitution \Go{or-eq-273-12}{(12)} mit \(\alpha=\delta=0\), \(\beta=-1\), \(\gamma=1\).

\Figs{\OneFig{FR2_102.13}{13}}
\Head{\SecKey{1.5-s2}\HeadMark{1.5-h275}{§ 2. Funktionen der Gruppe G\textasciicircum{}(ζ)}§ 2. Funktionen der Gruppe \(\mathfrak{G}^{(\zeta)}\).}
Zur Bildung von Funktionen der Gruppe \(\mathfrak{G}^{(\zeta)}\) knüpfen wir an die Modulform erster Stufe \(-12^{\text{ter}}\) Dimension \(\Delta(\omega_1, \omega_2)\) an, die im Innern der \(\omega\)-Halbebene überall endlich und von 0 verschieden ist, und schreiben zur Abkürzung:
\[\Delta(\omega_1, \omega_2)=\Delta,\quad \Delta\left(\frac{\omega_1}{\sqrt{2}}, \omega_2\sqrt{2}\right)=\Delta'.\tag{1}\]
Die zweite dieser beiden Funktionen bleibt zwar nicht bei der gesamten Modulgruppe \(\mathfrak{G}^{(\omega)}\) invariant, wohl aber gegenüber den Substitutionen des Durchschnitts \(\mathfrak{D}\), d. h. der durch \(\beta\equiv 0 \pmod{2}\) erklärten Kongruenzgruppe zweiter Stufe, wie aus:
\[\begin{gathered} \Delta\left(\frac{\alpha\omega_1+\beta\omega_2}{\sqrt{2}}, (\gamma\omega_1+\delta\omega_2)\sqrt{2}\right) \\ =\Delta\left(\alpha\frac{\omega_1}{\sqrt{2}}+\frac{\beta}{2}\cdot\omega_2\sqrt{2}, 2\gamma\frac{\omega_1}{\sqrt{2}}+\delta\cdot\omega_2\sqrt{2}\right)=\Delta\left(\frac{\omega_1}{\sqrt{2}}, \omega_2\sqrt{2}\right) \end{gathered}\]
hervorgeht. Somit ist der Quotient:
\[\EqKey{or-eq-276-2}\frac{\Delta'}{\Delta}=\frac{\Delta\left(\frac{\omega_1}{\sqrt{2}}, \omega_2\sqrt{2}\right)}{\Delta(\omega_1, \omega_2)}=Q(\omega)\tag{2}\]
eine Funktion von \(\omega\) allein, die zur Gruppe \(\mathfrak{D}\) gehört und im \textbf{DB} der \Go{or-fig-FR2_102.13}{Fig. 13} abgesehen von den beiden Spitzen bei \(\omega=i\infty\) und \(\omega=0\) allenthalben endlich und von 0 verschieden ist. Aus \Go{or-eq-235-17}{(17)} \Go{or-f-FR2-89}{S. 89} folgt nun:
\[\Delta'=\frac{1}{2^{6}}\left(\frac{2\pi}{\omega_2}\right)^{12}(q-24q^{2}+252q^{3}-\cdots),\]
so daß man für \(64\,Q(\omega)\) als Anfangsglied der Reihenentwicklung:
\[64\,Q(\omega)=q^{-1}+\cdots\]
findet. \(Q(\omega)\) hat demnach in der Spitze \(\omega=i\infty\) des \textbf{DB} der Gruppe \(\mathfrak{D}\) einen Pol erster Ordnung und muß bei \(\omega=0\) einen Nullpunkt dieser Ordnung im \textbf{DB} aufweisen, so daß in \(Q(\omega)\) eine \emph{einwertige} Funktion der Gruppe \(\mathfrak{D}\) vorliegt.

Durch die Substitution:
\[\EqKey{or-eq-277-3}\omega_1'=-\sqrt{2}\omega_2,\quad \omega_2'=\frac{\omega_1}{\sqrt{2}},\tag{3}\] \NFolio{FR2}{104}die den Durchschnitt \(\mathfrak{D}\) zur Gesamtgruppe \(\mathfrak{G}^{(\zeta)}\) ergänzt, wird die Funktion \(Q(\omega)\) zufolge \Go{or-eq-276-2}{(2)} in ihren reziproken Wert transformiert. Somit ist:
\[Q(\omega)+\frac{1}{Q(\omega)}=\frac{\Delta'}{\Delta}+\frac{\Delta}{\Delta'}=\frac{\Delta^{2}+\Delta'^{2}}{\Delta\Delta'}\tag{4}\]
eine einwertige Funktion der \(\mathfrak{G}^{(\zeta)}\), die ihren Pol erster Ordnung im Zipfel \(\omega=i\infty\) des \textbf{DB} hat. Im Pole \(\omega=i\sqrt{2}\) der nicht-homogen geschriebenen Substitution \Go{or-eq-277-3}{(3)} kann man \(\omega_1=i\sqrt{2}\), \(\omega_2=1\) setzen und findet aus \Go{or-eq-276-2}{(2)} mit Rücksicht auf die Dimension \(-12\) der Modulform erster Stufe \(\Delta(\omega_1, \omega_2)\) leicht \(Q(i\sqrt{2})=1\). Durch diese Substitution werden auch die beiden Eckpunkte:
\[\omega=\pm 1+i,\quad \zeta=\frac{\pm 1+i}{\sqrt{2}}\tag{5}\]
des \textbf{DB} der \(\mathfrak{G}^{(\zeta)}\) ineinander transformiert, die aber auch bezüglich \(\mathfrak{D}\) äquivalent sind. Somit liegt in diesen Ecken ein und derselbe Wert \(Q(\omega)\) vor, der zugleich seinem reziproken Werte gleich ist. Da \(Q=1\) nicht mehr in Betracht kommt, so gilt:
\[Q(1+i)=Q(-1+i)=-1.\]
Wir setzen demnach:
\[\EqKey{or-eq-277-6}K(\omega)=\frac{1}{4}\left(Q(\omega)+\frac{1}{Q(\omega)}+2\right)=\frac{(\Delta+\Delta')^{2}}{4\Delta\Delta'}\tag{6}\]
und merken den Satz an: \emph{Die Funktion \(K(\omega)\) nimmt in den Ecken \((\pm 1+i)\), \(i\sqrt{2}\) und \(i\infty\) des in der \(\omega\)-Halbebene gezeichneten \textbf{DB} der Gruppe \(\mathfrak{G}^{(\zeta)}\) die Werte 0, 1 und \(\infty\) an und bildet diesen \textbf{DB} in der Art eindeutig auf die \(K\)-Ebene ab, daß das in} \Go{or-fig-FR2_101.12}{Fig. 12} \emph{schraffierte Dreieck der Ecken \(\frac{-1+i}{\sqrt{2}}\), \(i\), \(i\infty\) die positive \(K\)-Halbebene liefert und das nicht-schraffierte die negative.} Die Anfangsglieder der Reihenentwicklung dieser Funktion \(K(\omega)\) sind gegeben durch:
\[256\,K(\omega)=q^{-1}+104+4372q+96\,256q^{2}+\cdots.\tag{7}\]

Mittels des oben (\Go{or-f-FR2-86}{S. 86} ff.) bei der Modulgruppe \(\mathfrak{G}^{(\omega)}\) angewandten Differentiationsprozesses gelingt es, auch für die Gruppe \(\mathfrak{G}^{(\zeta)}\) drei „\emph{Formen}“ herzustellen, die den Grundformen \(\varphi\), \(\psi\), \(\chi\) der Ikosaedergruppe und den drei Modulformen \(g_2\), \(g_3\), \(\Delta\) entsprechen und wie diese Formen je nur in einem System äquivalenter Punkte einfache Nullpunkte aufweisen. \emph{Diese „Grundformen“ der Gruppe \(\mathfrak{G}^{(\zeta)}\) sind, in Abhängigkeit von \(\omega_1\), \(\omega_2\) geschrieben:}
\[\EqKey{or-eq-278-8}\left\{\begin{aligned} h_1(\omega_1, \omega_2)&=-\frac{4\pi i}{\sqrt{K(K-1)}}\left(\frac{dK}{(\omega, d\omega)}\right), \\ h_2(\omega_1, \omega_2)&=-\frac{16\pi^{2}}{\sqrt{K^{3}(K-1)}}\left(\frac{dK}{(\omega, d\omega)}\right)^{2}, \\ h_4(\omega_1, \omega_2)&=+\frac{\pi^{4}}{K^{3}(K-1)^{2}}\left(\frac{dK}{(\omega, d\omega)}\right)^{4}, \end{aligned}\right.\tag{8}\] \NFolio{FR2}{105}\emph{und sie besitzen die folgenden Reihenentwicklungen:}
\[\EqKey{or-eq-278-9}\left\{\begin{aligned} h_1(\omega_1, \omega_2)&=\left(\frac{2\pi}{\omega_2}\right)^{2}(1+24q+24q^{2}+96q^{3}+\cdots), \\ h_2(\omega_1, \omega_2)&=\left(\frac{2\pi}{\omega_2}\right)^{4}(1-80q-400q^{2}-2240q^{3}+\cdots), \\ h_4(\omega_1, \omega_2)&=\left(\frac{2\pi}{\omega_2}\right)^{8}(q-8q^{2}+12q^{3}+64q^{4}+\cdots). \end{aligned}\right.\tag{9}\]
Das Symbol \((\omega, d\omega)\) bedeutet den durch \Go{or-eq-231-6}{(6)} \Go{or-f-FR2-86}{S. 86} gegebenen zweigliedrigen Differentialausdruck. Der Differentialquotient \(\frac{dK}{(\omega, d\omega)}\) hat nämlich einen Nullpunkt dritter Ordnung im Punkte \((-1+i)\) und einen solchen erster Ordnung im Punkte \(\omega=i\sqrt{2}\). Der Zusatz des Nenners \(\sqrt{K(K-1)}\) hat zur Folge, daß \(h_1(\omega_1, \omega_2)\) einen Nullpunkt erster Ordnung im Punkte \(\omega=-1+i\) und damit in allen äquivalenten Punkten hat, während diese Form im Punkte \(\omega=i\sqrt{2}\) endlich und von 0 verschieden ist. Ebenso findet man, daß \(h_2(\omega_1, \omega_2)\) je einen Nullpunkt erster Ordnung in den mit \(\omega=i\sqrt{2}\) äquivalenten Punkten hat, während \(h_4(\omega_1, \omega_2)\) im Zipfel des \textbf{DB} bei \(\omega=i\infty\) einen Nullpunkt erster Ordnung hat. Als Darstellung von \(K\) in den Formen \Go{or-eq-278-8}{(8)} findet man:
\[\EqKey{or-eq-278-10}K:(K-1):1=h_1^{4}:h_2^{2}:256h_4,\tag{10}\]
eine Gleichung, die sich der „Modulgleichung“ \Go{or-eq-234-13}{(13)} \Go{or-f-FR2-88}{S. 88} genau anschließt.

Gegenüber der Substitution \(\omega'=\omega+2\) sind die drei Formen \(h\) zufolge \Go{or-eq-278-9}{(9)} invariant. Bei Ausübung der Substitution \Go{or-eq-277-3}{(3)} ist zwar \(h_4\) invariant, dagegen erfahren \(h_1\) und \(h_2\) entweder beide Zeichenwechsel oder beide sind gleichfalls invariant, da bei ihrer Definition die Quadratwurzel \(\sqrt{K(K-1)}\) verwendet wurde. Um hierüber zu entscheiden, setze man in:
\[h_1\left(-\sqrt{2}\omega_2, \frac{\omega_1}{\sqrt{2}}\right)=\pm h_1(\omega_1, \omega_2)\]
\(\omega_1=i\sqrt{2}\), \(\omega_2=1\) ein, für welches Argumentpaar \(h_1\) nicht verschwindet:
\[h_1(-\sqrt{2}, i)=\pm h_1(i\sqrt{2}, 1).\]
Da \(h_1\) die Dimension \(-2\) in \(\omega_1\), \(\omega_2\) hat, so folgt:
\[h_1(-\sqrt{2}, i)=\pm h_1(i\sqrt{2}, -i\cdot i)=\pm(-i)^{2}h_1(-\sqrt{2}, i),\]
so daß das untere Zeichen gilt: \emph{Gegenüber der Substitution \(\omega'=\omega+2\) sind alle drei Formen \(h\) invariant; gegenüber der Substitution} \Go{or-eq-277-3}{(3)} \emph{erfahren \(h_1\) und \(h_2\) Zeichenwechsel, während \(h_4\) invariant ist.}

Zur Hauptkongruenzgruppe zweiter Stufe gehört als „Hauptfunktion“ der Legendre-Jacobische Integralmodul \(k^{2}(\omega)\), worüber man etwa „Ellipt. Funkt.“ I, 433 vergleichen wolle. Bei Ausübung der zweiten Substitution \Go{or-eq-273-13}{(13)} \Go{or-f-FR2-102}{S. 102} wird \(k^{2}(\omega)\) in seinen reziproken Wert transformiert, \NFolio{FR2}{106}so daß \(\left(k^{2}(\omega)+k^{-2}(\omega)\right)\) als einwertige Funktion zu der oben mit \(\mathfrak{D}\) bezeichneten Gruppe gehört und also mit der oben bereits ausgewählten einwertigen Funktion \(Q(\omega)\) linear zusammenhängt. Nun hat man als zusammengehörige Werte\Fn{Vgl. hier und weiterhin „Ellipt. Funkt.“ I, 440 ff. und II, 516 ff. Die Funktion \(k^{2}(\omega)\) trägt dort auch die Bezeichnung \(\lambda(\omega)\), und statt \(K(\omega)\) ist \(L(\omega)\) geschrieben.}:
\[\begin{aligned} Q(i\infty)&=\infty, & k^{2}(i\infty)&=0, \\ Q(-1+i)&=-1, & k^{2}(-1+i)&=-1, \\ Q(0)&=0, & k^{2}(0)&=1. \end{aligned}\]
Hieraus folgt für die lineare Beziehung zwischen \(Q\) und \((k^{2}+k^{-2})\):
\[Q=\frac{1}{4}\left(k^{2}+\frac{1}{k^{2}}-2\right)=\frac{(1-k^{2})^{2}}{4k^{2}}=\frac{k'^{4}}{4k^{2}},\tag{11}\]
wo \(k'^{2}=1-k^{2}\) der „komplementäre Integralmodul“ ist. Mit Benutzung von \Go{or-eq-277-6}{(6)} findet man den Satz: \emph{Die Hauptfunktion \(K(\omega)\) der Gruppe \(\mathfrak{G}^{(\zeta)}\) hängt mit dem Integralmodul \(k^{2}(\omega)\) durch die Gleichung zusammen:}
\[\EqKey{or-eq-280-12}K(\omega)=\frac{(1+k^{2})^{4}}{16k^{2}k'^{4}}.\tag{12}\]

Der Kommensurabilität der Gruppen \(\mathfrak{G}^{(\zeta)}\) und \(\mathfrak{G}^{(\omega)}\) entspricht eine algebraische Beziehung zwischen \(K(\omega)\) und \(J(\omega)\), die leicht aufstellbar ist. Wir setzen die Gleichung \Go{or-eq-277-6}{(6)} zunächst in die Gestalt:
\[K:(K-1):1=(Q+1)^{2}:(Q-1)^{2}:4Q.\tag{13}\]
Sie bringt zum Ausdruck, daß im \textbf{DB} der \Go{or-fig-FR2_102.13}{Fig. 13} die beiden Stellen mit \(K=0\) bei \(Q=-1\) zusammenfallen, ebenso die beiden Stellen mit \(K=1\) bei \(Q=1\), während die beiden Pole von \(K\) in den Zipfeln \(\omega=i\infty\) und \(\omega=0\) des \textbf{DB} liegen, wo \(Q=\infty\) und \(Q=0\) gilt. Die Funktion \(J\) ihrerseits ist als rationale Funktion dritten Grades von \(Q\) darstellbar, und aus der Werteverteilung von \(J\) in den durch Schraffierung hervorgehobenen Dreiecken der \Go{or-fig-FR2_102.13}{Fig. 13} liest man den Ansatz ab:
\[\EqKey{or-eq-281-14}J:(J-1):1=(Q+a)^{3}:(Q+1)(Q+b)^{2}:cQ.\tag{14}\]
Im Zipfel \(\omega=i\infty\) gilt demnach angenähert \(cJ=Q^{2}\), und da:
\[12^{3}J=q^{-2}+\cdots,\quad 4^{3}Q=q^{-1}+\cdots\]
die Anfangsglieder der Reihenentwicklungen sind, so folgt \(64c=27\). Man wird demnach den Ansatz \Go{or-eq-281-14}{(14)} besser in die Gestalt kleiden:
\[J:(J-1):1=(4Q+d)^{3}:(Q+1)(8Q+e)^{2}:27Q,\]
wobei \(d\) und \(e\) reell sein müssen, da \(Q\) auf dem Rande des \textbf{DB} und auf der imaginären \(\omega\)-Achse reell ist. Es muß nun die Gleichung:
\[(4Q+d)^{3}-27Q=(Q+1)(8Q+e)^{2}\] \NFolio{FR2}{107}in \(Q\) identisch bestehen. Man trage \(Q=-1\) ein und findet:
\[(d-4)^{3}=-3^{3}\text{ und also }d=1,\]
woraus dann weiter sofort \(e=-1\) folgt. Die Darstellung von \(J\) in \(Q\) ist somit:
\[\EqKey{or-eq-281-15}J:(J-1):1=(4Q+1)^{3}:(Q+1)(8Q-1)^{2}:27Q.\tag{15}\]
Zu einem gegebenen Werte \(K\) gehören nun zwei Werte \(Q\) und \(Q'=Q^{-1}\), und also zwei Werte \(J\) und \(J'\), die zufolge \Go{or-eq-281-15}{(15)} durch:
\[\EqKey{or-eq-281-16}J=\frac{(4Q+1)^{3}}{27Q},\quad J'=\frac{(4Q'+1)^{3}}{27Q'}=\frac{(Q+4)^{3}}{27Q^{2}}\tag{16}\]
gegeben sind. Die beiden symmetrischen Funktionen \((J+J')\) und \(J\cdot J'\) rechnet man mit Hilfe der Gleichung:
\[Q+\frac{1}{Q}=4K-2\]
leicht in rationale Funktionen von \(K\) um. Die Relation zwischen \(J\) und \(K\) ist die in \(J\) quadratische Gleichung mit den beiden in \Go{or-eq-281-16}{(16)} gegebenen Wurzeln \(J\) und \(J'\). Daraus ergibt sich leicht der Satz: \emph{Die zwischen \(J\) und \(K\) bestehende algebraische Beziehung ist:}
\[\EqKey{or-eq-281-17}729J^{2}-54J(512K^{2}-414K+27)+(16K+9)^{3}=0.\tag{17}\]

\Head{\SecKey{1.5-s3}\HeadMark{1.5-h282}{§ 3. Hauptkongruenzgruppe fünfter Stufe}§ 3. Hauptkongruenzgruppe fünfter Stufe.}
Zwei Substitutionen \Go{or-eq-267-1}{(1)} \Go{or-f-FR2-100}{S. 100} von gleichem Typus heißen \(\mkern-8mu\mon{5}\) einander kongruent, wenn ihre Zahlen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) und \(\alpha'\), \(\beta'\), \(\gamma'\), \(\delta'\) die Kongruenzen:
\[\alpha'\equiv\pm\alpha,\quad \beta'\equiv\pm\beta,\quad \gamma'\equiv\pm\gamma,\quad \delta'\equiv\pm\delta \pmod{5}\]
befriedigen, wo entweder nur die oberen oder nur die unteren Zeichen gelten sollen. Heißen die Substitutionen \(V\) und \(V'\), so soll ihre Kongruenz wieder durch \(V'\equiv V \pmod{5}\) bezeichnet werden. Wie \Go{or-f-FR2-91}{S. 91} bei der Modulgruppe \(\mathfrak{G}^{(\omega)}\), so folgert man auch für die \(\mathfrak{G}^{(\zeta)}\) aus dem Gesetz der Zusammensetzung der Substitutionen die Sätze: Ist \(V_1'\equiv V_1\) und \(V_2'\equiv V_2 \pmod{5}\), so gilt auch \(V_1'\cdot V_2'\equiv V_1\cdot V_2 \pmod{5}\). Ist eine der beiden Substitutionen \(V\), \(V'\) mit der identischen Substitution 1 kongruent, so ist \(V'.V\) mit der anderen kongruent. Ist eine der Substitutionen \(V\), \(V'\) mit der inversen Substitution der anderen kongruent, so gilt \(V'.V\equiv 1 \pmod{5}\). Genau wie \Go{or-f-FR2-91}{S. 91} entnimmt man hieraus den Satz: \emph{Alle Substitutionen der \(\mathfrak{G}^{(\zeta)}\), die \(\mkern-8mu\mon{5}\) mit der identischen Substitution 1 kongruent sind und also dem zweiten Typus} \Go{or-eq-267-1}{(1)} \Go{or-f-FR2-100}{S. 106}\Sic{21} \emph{angehören, bilden einen Normalteiler der \(\mathfrak{G}^{(\zeta)}\), der „Hauptkongruenzgruppe fünfter Stufe“ genannt und durch \(\mathfrak{H}_5^{(\zeta)}\) oder kurz \(\mathfrak{H}_5\) bezeichnet werden soll.}

Zu der zugehörigen komplementären Gruppe gelangen wir, wenn wir einander \(\mkern-8mu\mon{5}\) kongruente Substitutionen der \(\mathfrak{G}^{(\zeta)}\) als nicht verschieden \NFolio{FR2}{108}ansehen. Für die Substitutionen dieses Komplements bedienen wir uns dann wieder der Schreibweise durch Kongruenzen:
\[V\equiv\begin{pmatrix} \alpha\sqrt{2}, & \beta \\ \gamma, & \delta\sqrt{2} \end{pmatrix},\quad V\equiv\begin{pmatrix} \alpha, & \beta\sqrt{2} \\ \gamma\sqrt{2}, & \delta \end{pmatrix} \pmod{5},\tag{1}\]
wo \(2\alpha\delta-\beta\gamma\equiv 1\) bzw. \(\alpha\delta-2\beta\gamma\equiv 1 \pmod{5}\) gilt. Im Komplement bilden die Substitutionen des zweiten Typus für sich einen Teiler, der zunächst näher betrachtet werden soll. Für die niedersten Potenzen einer einzelnen solchen Substitution findet man:
\[\EqKey{or-eq-284-2}V\equiv\begin{pmatrix} \alpha, & \beta\sqrt{2} \\ \gamma\sqrt{2}, & \delta \end{pmatrix},\quad V^{2}\equiv\begin{pmatrix} \alpha j-1, & \beta j\sqrt{2} \\ \gamma j\sqrt{2}, & \delta j-1 \end{pmatrix},\quad V^{3}\equiv\begin{pmatrix} \alpha(j^{2}-1)-j, & \beta(j^{2}-1)\sqrt{2} \\ \gamma(j^{2}-1)\sqrt{2}, & \delta(j^{2}-1)-j \end{pmatrix},\tag{2}\]
unter \(j=\alpha+\delta\) die Invariante von \(V\) verstanden. Man darf sich auf die Betrachtung der Fälle \(j\equiv 0\), 1 und 2 \(\pmod{5}\) beschränken, da ein gleichzeitiger Zeichenwechsel der vier Koeffizienten statthaft ist. Aus \Go{or-eq-284-2}{(2)} liest man nun ohne Mühe ab, daß \(V\) die Periode 2, 3 oder 5 hat, je nachdem \(j\equiv 0\), 1 oder 2 ist; nur gehört natürlich auch hier zu \(j\equiv 2\) die identische Substitution. Insbesondere zeigt man für \(j\equiv 2\) leicht \(V^{3}\equiv V^{-2}\), woraus \(V^{5}\equiv 1\) folgt. Die Anzahl der Lösungen der Kongruenz:
\[\alpha\delta-2\beta\gamma\equiv 1 \pmod{5}\tag{3}\]
zählt man in den drei Fällen \(j\equiv 0\), 1 und 2 leicht ab. Indem wir \(2\beta\equiv\beta'\) schreiben, kommen wir sofort auf die 60 inkongruenten Lösungen der Kongruenz \Go{or-eq-244-3}{(3)} \Go{or-f-FR2-91}{S. 91} zurück, die wir \Go{or-f-FR2-92}{S. 92} ff. abzählten. Der aus den Substitutionen des zweiten Typus bestehende Teiler des Komplements der Gruppe \(\mathfrak{H}_5^{(\zeta)}\) ist also wieder mit der Ikosaeder-\(\mathfrak{G}_{60}\) isomorph\Fn{Dem Zweifel, ob sich der aus den Substitutionen des zweiten Typus bestehende Teiler der \(\mathfrak{G}^{(\zeta)}\) \(\mkern-8mu\mon{5}\) nicht vielleicht auf einen „echten“ Teiler der Ikosaeder-\(\mathfrak{G}_{60}\) reduziert, begegnet man durch Angabe der drei Substitutionen \(\begin{pmatrix} 1, & \sqrt{2} \\ -\sqrt{2}, & -1 \end{pmatrix}\), \(\begin{pmatrix} 3, & 2\sqrt{2} \\ 2\sqrt{2}, & 3 \end{pmatrix}\), \(\begin{pmatrix} 1, & \sqrt{2} \\ 0, & 1 \end{pmatrix}\), die in der \(\mathfrak{G}^{(\zeta)}\) auftreten und \(\mkern-8mu\mon{5}\) reduziert Substitutionen der Perioden 2, 3 und 5 liefern. Jener Teiler hätte also eine durch 30 teilbare Ordnung und ist demnach die \(\mathfrak{G}_{60}\) selbst.}.

Für eine Substitution des ersten Typus \Go{or-eq-267-1}{(1)} \Go{or-f-FR2-100}{S. 100} notieren wir, unter \(j=(\alpha+\delta)\sqrt{2}\) die Invariante verstanden:
\[V\equiv\begin{pmatrix} \alpha\sqrt{2}, & \beta \\ \gamma, & \delta\sqrt{2} \end{pmatrix},\quad V^{2}\equiv\begin{pmatrix} \alpha j\sqrt{2}-1, & j\beta \\ j\gamma, & \delta j\sqrt{2}-1 \end{pmatrix}.\tag{4}\]
Dabei können wir \(j\) auf die drei Werte 0, \(\sqrt{2}\) und \(2\sqrt{2}\) beschränken. Man findet: \(V\) hat die Periode 2, 4 oder 6, je nachdem \(j\equiv 0\), \(\sqrt{2}\) oder \(2\sqrt{2}\) zutrifft. Im ersten Falle ist nämlich \(V^{2}\equiv 1\), im zweiten und dritten Falle hat die Substitution des zweiten Typus \(V^{2}\) die Invariante:
\[j'=(\alpha+\delta)\sqrt{2}j-2\equiv j^{2}-2,\]
so daß \(j'\equiv 0\) bzw. \(\equiv 1 \pmod{5}\) gilt. \(V^{2}\) hat also die Periode 2 bzw. 3, so daß \(V\) die Periode 4 bzw. 6 hat, da eine ungerade Periode bei \(V\) ausgeschlossen \NFolio{FR2}{109}ist. Um die Anzahlen dieser Substitutionen der Perioden 2, 4 und 6 abzuzählen, hat man die Anzahlen der zugehörigen Lösungen der Kongruenz:
\[2\alpha\delta-\beta\gamma\equiv 1 \pmod{5}\tag{5}\]
festzustellen. Ist erstlich \(j\equiv 0\) und also \(\delta\equiv-\alpha\), so hat man:
\[-\beta\gamma\equiv 2\alpha^{2}+1 \pmod{5}\]
zu lösen. Für \(\alpha\equiv 0\) hat man zwei, für \(\alpha\equiv 1\) und \(\alpha\equiv 2\) je vier verschiedene Lösungen, so daß man zehn Substitutionen der Periode 2 findet. Für \(j=\sqrt{2}\) und also \(\delta\equiv 1-\alpha\) ist die Kongruenz:
\[-\beta\gamma\equiv 2\alpha^{2}-2\alpha+1 \pmod{5}\]
zu lösen. Für \(\alpha\equiv 2\) und \(\alpha\equiv 4\) findet man je neun, für die übrigen drei Zahlen \(\alpha\) je vier wesentlich verschiedene Lösungen: also ergeben sich 30 Substitutionen der Periode 4. Endlich führt \(j=2\sqrt{2}\), also \(\delta\equiv 2-\alpha\) zur Kongruenz:
\[-\beta\gamma\equiv 2\alpha^{2}-4\alpha+1 \pmod{5}.\]
Da rechts für kein \(\alpha\) eine durch 5 teilbare Zahl steht, hat man beim einzelnen \(\alpha\) je vier Zahlenpaare \(\beta\), \(\gamma\), so daß 20 Substitutionen der Periode 6 vorliegen.

Diese Anzahlen stimmen genau überein mit den in \GoV{I}{or-f-FR1-344}{I, 344} ff. festgestellten Anzahlen ungerader Permutationen der Perioden 2, 4 und 6 von fünf Dingen. In der Tat besteht der Satz: \emph{Das Komplement der Hauptkongruenzgruppe fünfter Stufe \(\mathfrak{H}_5^{(\zeta)}\) ist eine Gruppe \(\mathfrak{G}_{120}\) der Ordnung 120, die isomorph mit der symmetrischen Permutationsgruppe des fünften Grades ist.} Die bereits im Normalteiler \(\mathfrak{G}_{60}\) enthaltenen Teiler \(\mathfrak{G}_{12}\) vom Tetraedertypus bilden nämlich auch in der \(\mathfrak{G}_{120}\) ein System von \emph{fünf} konjugierten Teilern \(\mathfrak{G}_{12}\), deren Durchschnitt nur aus der identischen Substitution 1 besteht. Daraus folgt die Behauptung nach einem bekannten in \GoV{I}{or-f-FR1-335}{I, 335} aufgestellten Satze.

\Head{\SecKey{1.5-s4}\HeadMark{1.5-h287}{§ 4. DB der Hauptkongruenzgruppe fünfter Stufe}§ 4. DB der Hauptkongruenzgruppe fünfter Stufe.}
Zur Gewinnung eines \textbf{DB} der Gruppe \(\mathfrak{H}_5^{(\zeta)}\) verfahren wir wie \Go{or-f-FR2-94}{S. 94} ff. bei der Gruppe \(\mathfrak{H}_5^{(\omega)}\), indem wir zunächst die aus der Substitution \(\zeta'\equiv\zeta+\sqrt{2}\) zu erzeugende zyklische \(\mathfrak{G}_5\) innerhalb der \(\mathfrak{G}_{120}\) heranziehen. Ihr entspricht als Teiler der \(\mathfrak{G}^{(\zeta)}\) eine Kongruenzgruppe fünfter Stufe \(\mathfrak{G}_{(24)}\) des Index 24, deren Substitutionen dem zweiten Typus angehören und die Kongruenzen:
\[\alpha\equiv\delta\equiv\pm 1,\quad \gamma\equiv 0 \pmod{5}\]
erfüllen. Die \(\mathfrak{G}_{(24)}\) ist durch die Spiegelung \(\overline{U}\) an der imaginären \(\zeta\)-Achse zu einer Gruppe \(\overline{\mathfrak{G}}_{(24)}\) erweiterungsfähig, der insbesondere als Spiegelungen \NFolio{FR2}{110}alle Substitutionen des zweiten Typus \Go{or-eq-269-3}{(3)} \Go{or-f-FR2-100}{S. 100} angehören, bei denen \(\gamma\equiv 0 \pmod{5}\) gilt. Die der zweiten Gleichung \Go{or-eq-269-5}{(5)} \Go{or-f-FR2-101}{S. 101} entspringende Kongruenz:
\[\alpha^{2}\equiv 1 \pmod{2\gamma}\tag{1}\]
liefert nämlich für \(\gamma\equiv 0 \pmod{5}\) nur Zahlen \(\alpha\), die \(\equiv\pm 1 \pmod{10}\) sind. Man stellt nun leicht die folgenden niedersten Lösungen dieser Kongruenz fest: \(\alpha=1\) für \(\gamma=5\), \(\alpha=9\) für \(\gamma=20\), \(\alpha=11\) für \(\gamma=20\), \(\alpha=19\) für \(\gamma=30\), \(\alpha=11\) für \(\gamma=15\) und endlich \(\alpha=9\) für \(\gamma=10\). Die zugehörigen Symmetriehalbkreise der betreffenden Spiegelungen in der positiven \(\zeta\)-Halbebene bezeichnen wir durch Zusammenstellung je ihrer beiden Fußpunkte auf der reellen \(\zeta\)-Achse:
\[\left(0, \frac{\sqrt{2}}{5}\right), \left(\frac{\sqrt{2}}{5}, \frac{1}{2\sqrt{2}}\right), \left(\frac{1}{2\sqrt{2}}, \frac{3}{5\sqrt{2}}\right), \left(\frac{3}{5\sqrt{2}}, \frac{\sqrt{2}}{3}\right), \left(\frac{\sqrt{2}}{3}, \frac{2\sqrt{2}}{5}\right), \left(\frac{2\sqrt{2}}{5}, \frac{1}{\sqrt{2}}\right);\]
die Spiegelungen selbst sind gegeben durch:
\[\EqKey{or-eq-288-2}\left\{\begin{aligned} \zeta'&=\frac{\overline{\zeta}}{5\sqrt{2}\overline{\zeta}-1}, & \zeta'&=\frac{9\overline{\zeta}-2\sqrt{2}}{20\sqrt{2}\overline{\zeta}-9}, & \zeta'&=\frac{11\overline{\zeta}-3\sqrt{2}}{20\sqrt{2}\overline{\zeta}-11}, \\ \zeta'&=\frac{19\overline{\zeta}-6\sqrt{2}}{30\sqrt{2}\overline{\zeta}-19}, & \zeta'&=\frac{11\overline{\zeta}-4\sqrt{2}}{15\sqrt{2}\overline{\zeta}-11}, & \zeta'&=\frac{9\overline{\zeta}-4\sqrt{2}}{10\sqrt{2}\overline{\zeta}-9}. \end{aligned}\right.\tag{2}\]
Fügt man noch die beiden Spiegelungen \(\zeta'=-\overline{\zeta}\) und \(\zeta'=-\overline{\zeta}+\sqrt{2}\) mit den Symmetriegeraden der Gleichungen \(\xi=0\) und \(\sqrt{2}\xi=1\) hinzu, so bilden diese mit den sechs genannten Halbkreisen das in \Go{or-fig-FR2_111.14}{Fig. 14} gezeichnete Kreisbogenachteck, in dem wir den \textbf{DB} der \(\overline{\mathfrak{G}}_{(24)}\) gewonnen haben; in der Tat stellt die Fläche dieses Achtecks, wie \Go{or-fig-FR2_111.14}{Fig. 14} zeigt, einen Komplex von 24 Dreiecken des zur \(\mathfrak{G}^{(\zeta)}\) gehörenden Netzes dar.

Fügt man diesem Achteck sein Spiegelbild bezüglich der imaginären \(\zeta\)-Achse an, so entsteht ein \textbf{DB} der Gruppe \(\mathfrak{G}_{(24)}\). Dabei geht der linke gerade Rand in den rechten durch die Substitution \(\zeta'=\zeta+\sqrt{2}\) über, während der einzelne zur Linken von der imaginären Achse gelegene untere Halbkreis in den ihm symmetrisch rechts gelegenen Halbkreis durch eine Substitution der \(\mathfrak{G}_{(24)}\) übergeht. Die betreffenden aus den Spiegelungen \Go{or-eq-288-2}{(2)} sofort zu gewinnenden Substitutionen sind:
\[\EqKey{or-eq-289-3}\left\{\begin{aligned} \zeta'&=\frac{\zeta}{5\sqrt{2}\zeta+1}, & \zeta'&=\frac{9\zeta+2\sqrt{2}}{20\sqrt{2}\zeta+9}, & \zeta'&=\frac{11\zeta+3\sqrt{2}}{20\sqrt{2}\zeta+11}, \\ \zeta'&=\frac{19\zeta+6\sqrt{2}}{30\sqrt{2}\zeta+19}, & \zeta'&=\frac{11\zeta+4\sqrt{2}}{15\sqrt{2}\zeta+11}, & \zeta'&=\frac{9\zeta+4\sqrt{2}}{10\sqrt{2}\zeta+9}, \end{aligned}\right.\tag{3}\]
von denen die erste parabolisch ist, während die übrigen fünf hyperbolisch sind. Diese Substitutionen mögen durch die Symbole \(V_0\), \(V_1\), \(\cdots\), \(V_5\) bezeichnet werden, während die Substitution \(\zeta'=\zeta+\sqrt{2}\) kurz \(S\) heiße.

\NFolio{FR2}{111}Man übe nun auf den \textbf{DB} der \(\mathfrak{G}_{(24)}\) die vier Substitutionen \(S^{\pm 1}\), \(S^{\pm 2}\) aus und füge ihm die vier entstehenden Bereiche an. Von diesen fünf so zusammengefügten Bereichen sind keine zwei bezüglich der \(\mathfrak{H}_5^{(\zeta)}\) äquivalent. Zusammengenommen liefern sie demnach einen \textbf{DB} der Hauptkongruenzgruppe fünfter Stufe \(\mathfrak{H}_5^{(\zeta)}\). Dabei geht der linke gerade Rand in den rechten durch die Substitution \(\zeta'=\zeta+5\sqrt{2}\) über. Aus den sechs in \Go{or-eq-289-3}{(3)} gegebenen Substitutionen \(V_0\), \(V_1\), \(\cdots\), \(V_5\) stellt man weiter durch Zusammensetzung mit geeigneten Potenzen von \(S\) die folgenden sechs in der Gruppe \(\mathfrak{H}_5^{(\zeta)}\) enthaltenen Substitutionen her, die, wie zugleich mit angegeben ist, die zwischen \(\zeta=0\) und \(\zeta=-\frac{1}{\sqrt{2}}\) gelegenen sechs Randkreise in die bezüglich \(\mathfrak{H}_5^{(\zeta)}\) äquivalenten überführen:
\[\left\{\begin{aligned} V_0&=\begin{pmatrix} 1, & 0 \\ 5\sqrt{2}, & 1 \end{pmatrix}, & \left(0, -\frac{\sqrt{2}}{5}\right)&\to\left(0, \frac{\sqrt{2}}{5}\right), \\ S^{2}\cdot V_1&=\begin{pmatrix} 89, & 20\sqrt{2} \\ 20\sqrt{2}, & 9 \end{pmatrix}, & \left(-\frac{\sqrt{2}}{5}, -\frac{1}{2\sqrt{2}}\right)&\to\left(\frac{11\sqrt{2}}{5}, \frac{9}{2\sqrt{2}}\right), \\ S^{2}\cdot V_2&=\begin{pmatrix} 91, & 25\sqrt{2} \\ 20\sqrt{2}, & 11 \end{pmatrix}, & \left(-\frac{1}{2\sqrt{2}}, -\frac{3}{5\sqrt{2}}\right)&\to\left(\frac{9}{2\sqrt{2}}, \frac{23}{5\sqrt{2}}\right), \\ S\cdot V_3&=\begin{pmatrix} 79, & 25\sqrt{2} \\ 30\sqrt{2}, & 19 \end{pmatrix}, & \left(-\frac{3}{5\sqrt{2}}, -\frac{\sqrt{2}}{3}\right)&\to\left(\frac{13}{5\sqrt{2}}, \frac{4\sqrt{2}}{3}\right), \\ S\cdot V_4&=\begin{pmatrix} 41, & 15\sqrt{2} \\ 15\sqrt{2}, & 11 \end{pmatrix}, & \left(-\frac{\sqrt{2}}{3}, -\frac{2\sqrt{2}}{5}\right)&\to\left(\frac{4\sqrt{2}}{3}, \frac{7\sqrt{2}}{5}\right), \\ S^{-1}\cdot V_5&=\begin{pmatrix} 11, & 5\sqrt{2} \\ -10\sqrt{2}, & -9 \end{pmatrix}, & \left(-\frac{2\sqrt{2}}{5}, -\frac{1}{\sqrt{2}}\right)&\to\left(-\frac{3\sqrt{2}}{5}, -\frac{1}{\sqrt{2}}\right) \end{aligned}\right.\tag{4}\] \NFolio{FR2}{112}Die erste und letzte dieser Substitutionen sind parabolisch, die übrigen hyperbolisch. Da die Substitution \(S\) den „Normalteiler“ \(\mathfrak{H}_5^{(\zeta)}\) in sich transformiert, so ist die Randkurvenzuordnung gegenüber \(S\) invariant. Aus den vorstehenden Angaben ergänzt man demnach leicht die Zuordnung der noch nicht genannten Randkurven des \textbf{DB} der Hauptkongruenzgruppe fünfter Stufe.

\Figs{\OneFig{FR2_111.14}{14}}
Schon aus diesen Angaben folgen einige vorläufige Sätze über die Funktionen der Hauptkongruenzgruppe \(\mathfrak{H}_5^{(\zeta)}\). Denken wir den \textbf{DB} der \(\mathfrak{H}_5^{(\zeta)}\) durch die Funktion \(K(\zeta\sqrt{2})\) auf die \(K\)-Ebene abgebildet\Fn{Die Funktion \(K\) wurde durch \Go{or-eq-277-6}{(6)} \Go{or-f-FR2-104}{S. 104} als solche des Arguments \(\omega\) mit der Bezeichnung \(K(\omega)\) eingeführt und ist also als Funktion von \(\zeta\) durch \(K(\zeta\sqrt{2})\) zu bezeichnen.} und dabei die Bilder je zweier einander entsprechender Randkurven zusammengeschlossen, \emph{so entsteht eine 120-blättrige Riemannsche Fläche \(\mathbf{F}_{120}\), die 30 vierblättrige Verzweigungspunkte bei \(K=0\) hat, 60 zweiblättrige bei \(K=1\) und 24 fünfblättrige bei \(K=\infty\) und übrigens unverzweigt ist.} Das Geschlecht dieser Fläche ist \(p=4\). Die letzte Angabe folgt aus der bekannten Gleichung\Fn{Man vergleiche z. B. „Ellipt. Funkt.“ I, 88.}:
\[\EqKey{or-eq-292-5}p=-m+1+\sum_{i=1}^{l}\frac{\nu_i-1}{2},\tag{5}\]
mittels der man das Geschlecht einer \(m\)-blättrigen geschlossenen Riemannschen Fläche mit \(l\) Verzweigungspunkten bestimmt, in denen bzw. \(\nu_1\), \(\nu_2\), \(\cdots\), \(\nu_l\) Blätter zusammenhängen.

Bei einer Riemannschen Fläche eines Geschlechtes \(p>2\) tritt als erste Frage die auf, ob sie hyperelliptisch ist oder nicht. Im ersteren Falle gestattet die Fläche eine eindeutig bestimmte Transformation der Periode 2 in sich mit \((2p+2)\), also in unserem Falle mit zehn sich selbst entsprechenden Punkten. Diese zehn Punkte müßten bei allen sonstigen Transformationen der Fläche in sich nur untereinander permutiert werden. Aber bei unserer \(\mathfrak{G}_{120}\) bilden die 24 Punkte mit \(K=\infty\) das kleinste System äquivalenter Punkte. \emph{Also ist unsere Riemannsche Fläche \(\mathbf{F}_{120}\) nicht hyperelliptisch.} Nach bekannten Sätzen aus der Theorie der algebraischen Funktionen\Fn{Vgl. hierzu die Sätze über die Normalkurve der Funktionen \(\varphi\) einer Riemannschen Fläche des Geschlechtes \(p\), wie man sie z. B. in „Modulfunkt.“ I, 545 ff. entwickelt findet.} hat man demnach bei Benutzung einer geometrischen Sprechweise den folgenden Satz: \emph{Es ist möglich, unsere Riemannschen\Sic{22} Fläche \(\mathbf{F}_{120}\) eindeutig auf eine irreduzibele Raumkurve sechsten Grades abzubilden, die der \(\mathfrak{G}_{120}\) entsprechend durch 120 Kollineationen in sich überführbar ist.} Wir machen uns diese Verhältnisse dadurch zugänglich, daß wir mit der Untersuchung der niedersten Resolventen des „Formenproblems der \(\mathfrak{G}_{120}\)“ beginnen.

\NFolio{FR2}{113}\Head{\SecKey{1.5-s5}\HeadMark{1.5-h294}{§ 5. Bringsche Gleichung fünften Grades}§ 5. Bringsche Gleichung fünften Grades.}
Die 15 Substitutionen der Periode 2 innerhalb des Normalteilers \(\mathfrak{G}_{60}\) der \(\mathfrak{G}_{120}\) ordnen sich zu je drei zusammen und bilden so je im Verein mit der Substitution 1 auch innerhalb der \(\mathfrak{G}_{120}\) fünf konjugierte Vierergruppen \(\mathfrak{G}_4\). Diese haben als Normalisatoren fünf konjugierte \(\mathfrak{G}_{24}\) vom Oktaedertypus\Fn{Bei diesen \(\mathfrak{G}_{24}\) handelt es sich einfach um die fünf konjugierten Permutationsgruppen \(\mathfrak{G}_{4!}\) vierten Grades, die in der symmetrischen Gruppe \(\mathfrak{G}_{5!}\) auftreten (vgl. \GoV{I}{or-f-FR1-336}{I, 336}).}. Den \(\mathfrak{G}_{24}\) entsprechen \emph{fünf konjugierte Kongruenzgruppen fünfter Stufe \(\mathfrak{G}_{(5)}^{(\zeta)}\) des Index 5} innerhalb der \(\mathfrak{G}^{(\zeta)}\).

Eine der Vierergruppen besteht aus den Substitutionen:
\[\EqKey{or-eq-296-1}1, V_1\equiv\begin{pmatrix} 3, & 0 \\ 0, & 2 \end{pmatrix},\quad V_2\equiv\begin{pmatrix} 0, & \sqrt{2} \\ 2\sqrt{2}, & 0 \end{pmatrix},\quad V_3\equiv\begin{pmatrix} 0, & 2\sqrt{2} \\ \sqrt{2}, & 0 \end{pmatrix}\tag{1}\]
Diese \(\mathfrak{G}_4\) wird durch folgende vier Substitutionen:
\[\EqKey{or-eq-296-2}\left\{\begin{aligned} T_1&=\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix}, & T_2&=\begin{pmatrix} \sqrt{2}, & 3 \\ -1, & -\sqrt{2} \end{pmatrix}, \\ T_3&=\begin{pmatrix} \sqrt{2}, & -3 \\ 1, & -\sqrt{2} \end{pmatrix}, & T_4&=\begin{pmatrix} 2\sqrt{2}, & 7 \\ 1, & 2\sqrt{2} \end{pmatrix} \end{aligned}\right.\tag{2}\]
in sich transformiert. Es genügt, um dies einzusehen, die vier Kongruenzen festzustellen:
\[\EqKey{or-eq-296-3}\left\{\begin{aligned} T_1\cdot V_1\cdot T_1^{-1}&\equiv V_1, & T_2\cdot V_1\cdot T_2^{-1}&\equiv V_3, \\ T_3\cdot V_1\cdot T_3^{-1}&\equiv V_3, & T_4\cdot V_1\cdot T_4^{-1}&\equiv V_2. \end{aligned}\right.\tag{3}\]
Irgend zwei unter den fünf Vierergruppen \(\mathfrak{G}_4\) haben nämlich nur die Substitution 1 gemein. Eine \(\mathfrak{G}_4\), die eine der Substitutionen \(V_1\), \(V_2\), \(V_3\) enthält, ist also stets wieder die \(\mathfrak{G}_4\) der Substitutionen \Go{or-eq-296-1}{(1)}, so daß die Behauptung aus den Gleichungen \Go{or-eq-296-3}{(3)} folgt.

Ist \(S\) wie \Go{or-f-FR2-110}{S. 110} ff. die Substitution \(\zeta'=\zeta+\sqrt{2}\), so sind von den fünf, den Substitutionen 1, \(S^{\pm 1}\), \(S^{\pm 2}\) entsprechenden Dreieckspaaren des Dreiecksnetzes der \(\zeta\)-Halbebene keine zwei bezüglich der zur eben betrachteten \(\mathfrak{G}_4\) bzw. zum Normalisator \(\mathfrak{G}_{24}\) gehörenden Kongruenzgruppe \(\mathfrak{G}_{(5)}\) äquivalent, da die aus \(S\) zu erzeugende zyklische Gruppe \(\mathfrak{G}_5\) kein Teiler der zur \(\mathfrak{G}_4\) gehörenden Oktaedergruppe \(\mathfrak{G}_{24}\) ist. Einen \textbf{DB} der Kongruenzgruppe \(\mathfrak{G}_{(5)}\) kann man entsprechend aus den fünf Dreieckspaaren des Netzes, die den Substitutionen 1, \(S^{\pm 1}\), \(S^{\pm 2}\) zugehören, aufbauen. Dieser \textbf{DB} ist in \Go{or-fig-FR2_114.15}{Fig. 15} (\Go{or-f-FR2-114}{S. 114}) dargestellt, wobei die Zuordnung der Randkurven sogleich in der Figur angedeutet ist. Es handelt sich zunächst um die drei elliptischen Substitutionen \(T_1\), \(T_2\), \(T_3\) der Periode 2 mit den Polen \(\zeta=i\), \(\pm\sqrt{2}+i\), die ausführlich unter \Go{or-eq-296-2}{(2)} gegeben sind, \NFolio{FR2}{114}sodann um die hyperbolische Substitution \(T_4\), die unter \Go{or-eq-296-2}{(2)} sich an letzter Stelle findet. Endlich ist noch die in \Go{or-fig-FR2_114.15}{Fig. 15} nicht weiter berücksichtigte Substitution \(\zeta'=\zeta+5\sqrt{2}\) zu nennen, die den linken geradlinigen Rand des \textbf{DB} in den rechten überführt. Aus \Go{or-fig-FR2_114.15}{Fig. 15} folgert man nun sofort den wichtigen Satz: \emph{Der \textbf{DB} der ausgewählten Kongruenzgruppe \(\mathfrak{G}_{(5)}\) ergibt, mittels der Funktion \(K(\zeta\sqrt{2})\) abgebildet, eine fünfblätterige Riemannsche Fläche \(\mathbf{F}_5\) über der \(K\)-Ebene, die bei \(K=0\) einen vierblätterigen Ver-} \emph{zweigungspunkt besitzt, bei \(K=1\) einen zweiblätterigen, bei \(K=\infty\) einen fünfblätterigen, übrigens unverzweigt ist und also das Geschlecht \(p=0\) besitzt.} Zur Bestätigung aller dieser Angaben beachte man nur, daß, wie oben gezeigt wurde, die \(T_1\), \(T_2\), \(T_3\), \(T_4\) die Vierergruppe \(\mathfrak{G}_4\) in sich transformieren und also als unimodulare Substitutionen der Kongruenzgruppe \(\mathfrak{G}_{(5)}\) angehören.

\Figs{\OneFig{FR2_114.15}{15}}
Eine Hauptfunktion (einwertige Funktion) der Gruppe \(\mathfrak{G}_{(5)}\) werde durch \(\sigma(\zeta)\) bezeichnet und durch die Festsetzung eindeutig bestimmt, daß \(\sigma\) in den vier bezüglich \(\mathfrak{G}_{(5)}\) äquivalenten Punkten \(\frac{\pm 1+i}{\sqrt{2}}\), \(\frac{\pm 3+i}{\sqrt{2}}\) gleich 0 werden soll, in den beiden äquivalenten Punkten \(\frac{\pm 5+i}{\sqrt{2}}\) gleich 5 und im Zipfel \(\zeta=i\infty\) gleich \(\infty\). Dann gilt, da \(\sigma=0\) im vierblätterigen Verzweigungspunkt bei \(K=0\) stattfindet, \(\sigma=5\) bei \(K=0\) in dem daselbst isoliert verlaufenden Blatte und \(\sigma=\infty\) im fünfblätterigen Verzweigungspunkte bei \(K=\infty\), für \(K\) als rationale Funktion fünften Grades von \(\sigma\) der Ansatz:
\[\sigma^{4}(\sigma-5)=cK,\]
wo \(c\) eine nichtverschwindende Konstante ist. Bei \(K=1\) liegt noch ein zweiblätteriger Verzweigungspunkt. Also hat die Gleichung:
\[\sigma^{5}-5\sigma^{4}-c=0\]
eine von 0 verschiedene Doppelwurzel, die sich aus der durch Differentiation der letzten Gleichung folgenden Gleichung \(5\sigma^{3}(\sigma-4)=0\) \NFolio{FR2}{115}zu \(\sigma=4\) berechnet. Zusammenfassend haben wir also die Werteverteilung:
\[\left\{\begin{gathered} \sigma\left(\frac{\pm 1+i}{\sqrt{2}}\right)=\sigma\left(\frac{\pm 3+i}{\sqrt{2}}\right)=0,\quad \sigma(\pm 2\sqrt{2}+i)=4, \\ \sigma\left(\frac{\pm 5+i}{\sqrt{2}}\right)=5,\quad \sigma(i\infty)=\infty. \end{gathered}\right.\tag{4}\]
Indem man \(K=1\) und \(\sigma=4\) in die zwischen \(\sigma\) und \(K\) angesetzte Gleichung einträgt, folgt \(c=-256\), und man gelangt zu dem wichtigen Ergebnis: \emph{Die algebraische Beziehung zwischen der erklärten Hauptfunktion \(\sigma(\zeta)\) der Kongruenzgruppe \(\mathfrak{G}_{(5)}\) und der Funktion \(K\) läßt sich in die Gestalt kleiden:}
\[\EqKey{or-eq-299-5}K:(K-1):1=\sigma^{4}(\sigma-5):(\sigma-4)^{2}(\sigma^{3}+3\sigma^{2}+8\sigma+16):-256.\tag{5}\]
Bei gegebenem Werte \(K\) ist somit \(\sigma\) die Lösung der besonders einfach gebauten Gleichung fünften Grades:
\[\EqKey{or-eq-299-6}\sigma^{5}-5\sigma^{4}+256K=0.\tag{6}\]
Nennen wir die besondere zum \textbf{DB} der \Go{or-fig-FR2_114.15}{Fig. 15} gehörende Funktion \(\sigma(\zeta)\) speziell \(\sigma_0\), so sind die fünf Wurzeln der Gleichung \Go{or-eq-299-6}{(6)} gegeben durch:
\[\EqKey{or-eq-299-7}\left\{\begin{gathered} \sigma_0=\sigma(\zeta),\quad \sigma_1=\sigma(\zeta+\sqrt{2}),\quad \sigma_2=\sigma(\zeta+2\sqrt{2}), \\ \sigma_3=\sigma(\zeta+3\sqrt{2}),\quad \sigma_4=\sigma(\zeta+4\sqrt{2}). \end{gathered}\right.\tag{7}\]

Aus \Go{or-eq-299-5}{(5)} folgt bei Benutzung von \Go{or-eq-278-10}{(10)} \Go{or-f-FR2-105}{S. 105}:
\[256K=\frac{h_1^{4}}{h_4}=\sigma^{4}(5-\sigma).\]
Demnach hat man in:
\[\EqKey{or-eq-300-8}\varphi(\omega_1, \omega_2)=\frac{h_1}{\sigma}=\sqrt[4]{(5-\sigma)h_4}\tag{8}\]
eine Form \((-2)^{\text{ter}}\) Dimension in den \(\omega_1\), \(\omega_2\), die gegenüber den Substitutionen der in den \(\omega_1\), \(\omega_2\) homogen geschriebenen Gruppe \(\mathfrak{G}_{(5)}\), vom Vorzeichen abgesehen (vgl. \Go{or-f-FR2-105}{S. 105}), invariant ist. Aus \Go{or-eq-299-6}{(6)} aber ergibt sich: \emph{Die Form \(\varphi\) der Kongruenzgruppe fünfter Stufe \(\mathfrak{G}_{(5)}\) ist die Lösung der Gleichung fünften Grades:}
\[\EqKey{or-eq-300-9}\varphi^{5}-5h_4\varphi+h_1h_4=0,\tag{9}\]
\emph{deren fünf Lösungen aus einer ersten unter ihnen entsprechend den Gleichungen} \Go{or-eq-299-7}{(7)} \emph{in den Gestalten:}
\[\left\{\begin{aligned} \varphi_0&=\varphi(\omega_1, \omega_2), & \varphi_1&=\varphi(\omega_1+2\omega_2, \omega_2), \\ \varphi_2&=\varphi(\omega_1+4\omega_2, \omega_2),\quad \cdots, & \varphi_4&=\varphi(\omega_1+8\omega_2, \omega_2) \end{aligned}\right.\tag{10}\]
\emph{gewonnen werden.} Will man lieber den Gebrauch homogener Variablen \(\omega_1\), \(\omega_2\) vermeiden, so mag man die Funktion:
\[f=-\frac{5}{\sigma}=-\frac{5\varphi}{h_1}\tag{11}\] \NFolio{FR2}{116}einführen, die zufolge \Go{or-eq-299-6}{(6)} die Gleichung fünften Grades befriedigt:
\[\EqKey{or-eq-300-12}f^{5}-\frac{5^{5}}{2^{8}K}(f+1)=0.\tag{12}\]

Nahe mit diesen Gleichungen verwandt ist auch die von \Sp{Hermite}\Fn{„Sur la résolution de l'équation du cinquième degré“, Pariser Compt. Rend., Bd. 46 (1859\Sic{23}).} eingeführte Resolvente fünften Grades der Modulargleichung sechsten Grades, die bei Transformation fünften Grades der elliptischen Funktion auftritt. Man gelangt von \Go{or-eq-299-6}{(6)} aus zu ihr, indem man in Übereinstimmung mit \Go{or-eq-280-12}{(12)} \Go{or-f-FR2-106}{S. 106}:
\[w=\frac{-4\sqrt{5}(1+k^{2})}{\sigma},\quad K=\frac{(1+k^{2})^{4}}{16k^{2}k'^{4}}\tag{13}\]
setzt. In der Tat hat die Hermitesche Gleichung fünften Grades die Gestalt:
\[\EqKey{or-eq-301-14}w^{5}-2^{4}\cdot 5^{3}k^{2}k'^{4}w-2^{6}\cdot 5^{2}\sqrt{5}k^{2}k'^{4}(1+k^{2})=0.\tag{14}\]
Sie ist indessen weniger einfach als die vorstehenden Gleichungen, da ihre Wurzel erst eine Funktion derjenigen Gruppe ist, die der Durchschnitt unserer hier zugrunde gelegten Kongruenzgruppe fünfter Stufe mit der Hauptkongruenzgruppe zweiter Stufe innerhalb der Modulgruppe ist.

Die Gleichungen, zu denen wir gelangt sind, stehen im Mittelpunkt des vorliegenden Kapitels. Legen wir die Gestalten \Go{or-eq-300-9}{(9)} und \Go{or-eq-300-12}{(12)} zugrunde, so handelt es sich hierbei um \emph{Gleichungen fünften Grades, in denen die vierte, dritte und zweite Potenz der Unbekannten nicht auftreten.} Mit \Sp{Klein} bezeichnen wir eine Gleichung fünften Grades dieser besonderen Gestalt als eine „\emph{Bringsche Gleichung}“ und verweisen wegen der Begründung dieser Benennung auf die ausführliche Darstellung in „Ikos“, S. 143. Eine Bringsche Gleichung kann immer in eine \emph{Gleichung fünften Grades mit nur einem „Parameter“} transformiert werden. Hat die Gleichung die Gestalt:
\[z^{5}+a_4z+a_5=0,\tag{15}\]
so liegt, falls einer der Koeffizienten \(a_4\), \(a_5\) verschwindet, eine Gleichung fünften Grades mit nur einem „Parameter“ \(a_5\) bzw. \(a_4\) vor. Sind aber beide Koeffizienten \(a_4\), \(a_5\) von 0 verschieden, so setze man \(z=\frac{a_5}{a_4}v\) und findet die Gleichung:
\[v^{5}+b(v+1)=0,\quad b=\frac{a_4^{5}}{a_5^{4}}\tag{16}\]
mit nur noch einem einzigen Parameter \(b\).

\Head{\SecKey{1.5-s6}\HeadMark{1.5-h303}{§ 6. Transzendente Lösung der Bringschen Gleichung}§ 6. Transzendente Lösung der Bringschen Gleichung.}
Die bei \Sp{Hermite} vorliegende Darstellung der Wurzel \(w\) der Gleichung \Go{or-eq-301-14}{(14)} in den transformierten Werten des Legendre-Jacobischen Integralmoduls \(k^{2}\) findet man auch in „Ellipt. Funkt.“ II, 518 ff. dargestellt. \NFolio{FR2}{117}Mittelbar sind dadurch auch die übrigen Gleichungen fünften Grades von \Go{or-1.5-s5}{§ 5} durch elliptische Modulfunktionen gelöst. Der Wert dieser transzendenten Lösungen der Gleichungen liegt in den Reihenentwicklungen nach Potenzen der Entwicklungsgröße \(q\), die wir jenen Lösungen entnehmen. Diese Potenzreihen ermöglichen die Durchführung algebraischer Entwicklungen. Andererseits gestatten sie angenäherte numerische Lösungen der Gleichungen. Man hat dabei aus den „Parametern“ der Gleichungen, d. h. aus \(K\) bzw. \(h_1\) und \(h_4\), den Wert \(\omega\) bzw. \(\zeta\) zu berechnen, was entweder ähnlich wie die Berechnung von \(\omega\) aus \(J\) durch hypergeometrische Reihen (vgl. \Go{or-f-FR2-90}{S. 90}) oder direkt durch Vermittlung von \(J\) bei Lösung der für \(J\) quadratischen Gleichung \Go{or-eq-281-17}{(17)} \Go{or-f-FR2-107}{S. 107} geschehen kann. Aus \(\omega\) oder \(\zeta\) ist dann der Wert der Entwicklungsgröße:
\[q=e^{\pi i\omega}=e^{\pi i\sqrt{2}\zeta}\]
herzustellen.

Wir können übrigens eine ausreichende Anzahl von Anfangsgliedern der Potenzreihen für die Wurzeln unserer Gleichungen fünften Grades auch ohne weitergehende Entwicklungen über Modulfunktionen auf folgendem Wege gewinnen. Die polfreie Form \((-2)^{\text{ter}}\) Dimension \(\varphi(\omega_1, \omega_2)\) ist entwicklungsfähig in eine Potenzreihe der Gestalt:
\[\varphi(\omega_1, \omega_2)=\left(\frac{2\pi}{\omega_2}\right)^{2}(a_1q^{\frac{1}{5}}+a_2q^{\frac{2}{5}}+a_3q^{\frac{3}{5}}+\cdots),\tag{1}\]
wie aus der Erklärung \Go{or-eq-300-8}{(8)} \Go{or-f-FR2-115}{S. 115} von \(\varphi\) und dem Verhalten von \(\sigma\) im \textbf{DB} der Gruppe \(\mathfrak{G}_{(5)}\) hervorgeht. Da \(\varphi\) polfrei ist, so ist die Reihe im ganzen \textbf{DB} der Hauptkongruenzgruppe \(\mathfrak{H}_5^{(\zeta)}\) konvergent\Fn{In den bis zur reellen Achse heranreichenden Spitzen dieses \textbf{DB} verschwindet \(\varphi(\omega_1, \omega_2)\).}. Man trage diese Entwicklung in die Gleichung \Go{or-eq-300-9}{(9)} \Go{or-f-FR2-115}{S. 115} für \(\varphi\) ein und ersetze \(h_1\) und \(h_4\) durch ihre Potenzreihen \Go{or-eq-278-9}{(9)} \Go{or-f-FR2-105}{S. 105}. Entwickelt man dann die linke Seite der Gleichung nach ansteigenden Potenzen von \(q\), so muß der Koeffizient jedes Gliedes verschwinden, da in \(q\) eine identische Gleichung vorliegt. Hieraus bestimmt sich \(a_1\) bis auf eine multiplikative fünfte Einheitswurzel, während nach deren Bestimmung \(a_2\), \(a_3\), \(\cdots\) sich eindeutig berechnen. Eine der Reihen hat reelle Koeffizienten. Sie liefert die Form \(\varphi_0(\omega_1, \omega_2)\), da die Funktion \(\sigma_0\) zufolge ihrer Erklärung und der Symmetrie des \textbf{DB} der \Go{or-fig-FR2_114.15}{Fig. 15} bezüglich der imaginären \(\omega\)-Achse auf dieser Achse reelle Werte besitzt. Man gelangt zu dem Ergebnis: \emph{Die transzendente Lösung der Bringschen Gleichung} \Go{or-eq-300-9}{(9)} \Go{or-f-FR2-115}{S. 115} \emph{ist gegeben durch:}
\[\EqKey{or-eq-305-2}\left\{\begin{aligned} \varphi_{\nu}(\omega_1, \omega_2)&=\left(\frac{2\pi}{\omega_2}\right)^{2}\left(-\varepsilon^{\nu}q^{\frac{1}{5}}-\varepsilon^{2\nu}q^{\frac{2}{5}}+\varepsilon^{3\nu}q^{\frac{3}{5}}-\varepsilon^{4\nu}q^{\frac{4}{5}}\right. \\ &\quad\left.+*+\varepsilon^{\nu}q^{\frac{6}{5}}+2\varepsilon^{2\nu}q^{\frac{7}{5}}-\varepsilon^{3\nu}q^{\frac{8}{5}}+2\varepsilon^{4\nu}q^{\frac{9}{5}}+*+\cdots\right), \end{aligned}\right.\tag{2}\] \NFolio{FR2}{118}\emph{wo die Sterne andeuten, daß alle Glieder mit ganzzahligen Potenzexponenten ausfallen}\Fn{Dies ist selbstverständlich, da die Summe aller fünf Formen \(\varphi\) identisch verschwindet.}. Für die Lösungen der Gleichungen \Go{or-eq-299-6}{(6)} und \Go{or-eq-300-12}{(12)} \Go{or-1.5-s5}{§ 5} leitet man hieraus leicht auch transzendente Darstellungen ab. Wir merken etwa für die Funktionen \(\sigma\) die Potenzreihen an:
\[\EqKey{or-eq-305-3}\left\{\begin{aligned} \sigma_{\nu}(\omega)&=-\varepsilon^{-\nu}q^{-\frac{1}{5}}+1-2\varepsilon^{\nu}q^{\frac{1}{5}}+4\varepsilon^{2\nu}q^{\frac{2}{5}}-7\varepsilon^{3\nu}q^{\frac{3}{5}} \\ &\quad-12\varepsilon^{4\nu}q^{\frac{4}{5}}+*-4\varepsilon^{\nu}q^{\frac{6}{5}}+13\varepsilon^{2\nu}q^{\frac{7}{5}}-12\varepsilon^{3\nu}q^{\frac{8}{5}}+\cdots, \end{aligned}\right.\tag{3}\]
wo wieder alle Glieder mit ganzzahligen Exponenten, abgesehen vom Absolutgliede, ausfallen\Fn{Vgl. die Gleichung (9) in „Ellipt. Funkt.“ II, 524.}.

Eine erste Verwendung mögen die vorstehenden Reihenentwicklungen bei der Berechnung der Differenzenprodukte der Gleichungen fünften Grades finden. Die Diskriminante \(D_{\sigma}\) der Gleichung \Go{or-eq-299-6}{(6)} \Go{or-f-FR2-115}{S. 115} berechnet man am einfachsten auf Grund der Regel \GoV{I}{or-eq-337-15}{(15)} in \GoV{I}{or-f-FR1-111}{I, 111}, die:
\[D_{\sigma}=\prod_{\nu=0}^{5}\Sic{24}\left(5\sigma_{\nu}^{3}(\sigma_{\nu}-4)\right)=-5^{5}\left(\prod_{\nu}\sigma_{\nu}\right)^{3}\prod_{\nu}(4-\sigma_{\nu})\]
liefert. Zufolge \Go{or-eq-299-6}{(6)} \Go{or-f-FR2-115}{S. 115} aber ist:
\[\prod_{\nu}\sigma_{\nu}=-256K,\quad \prod_{\nu}(4-\sigma_{\nu})=256(K-1);\]
man findet also als \emph{Diskriminante} \(D_{\sigma}\) der genannten Gleichung:
\[\EqKey{or-eq-306-4}D_{\sigma}=5^{5}\cdot 2^{32}K^{3}(K-1).\tag{4}\]
Das Differenzenprodukt \(P_{\sigma}\) der \(\sigma\) sei gegeben durch:
\[P_{\sigma}=\prod_{\nu<\nu'}(\sigma_{\nu}-\sigma_{\nu'}),\]
und entsprechend seien die Differenzenprodukte \(P_{\varphi}\) und \(P_f\) für die Gleichungen \Go{or-eq-300-9}{(9)} und \Go{or-eq-300-12}{(12)} \Go{or-f-FR2-115}{S. 115} ff. erklärt. Dann gilt zufolge \Go{or-eq-300-8}{(8)} \Go{or-f-FR2-115}{S. 115}:
\[P_{\varphi}=h_1^{10}\frac{\prod\limits_{\nu<\nu'}(\sigma_{\nu}-\sigma_{\nu'})}{\left(\prod\limits_{\nu}\sigma_{\nu}\right)^{4}}=\frac{h_4^{4}}{h_1^{6}}P_{\sigma},\]
und da man aus \Go{or-eq-306-4}{(4)} mit Benutzung von \Go{or-eq-278-10}{(10)} \Go{or-f-FR2-105}{S. 105}:
\[P_{\sigma}=\pm 25\sqrt{5}\frac{h_1^{6}h_2}{h_4^{2}}\]
findet, so gilt für \(P_{\varphi}\):
\[P_{\varphi}=\pm 25\sqrt{5}h_2h_4^{2}.\] \NFolio{FR2}{119}Zur Bestimmung des Vorzeichens berechne man auf Grund von \Go{or-eq-305-2}{(2)} das Anfangsglied der Reihenentwicklung für \(P_{\varphi}\), wobei die Gleichung:
\[\prod_{\nu<\nu'}(\varepsilon^{\nu}-\varepsilon^{\nu'})=-25\sqrt{5}\tag{5}\]
zur Benutzung gelangt. Als \emph{Differenzenprodukt} \(P_{\varphi}\) der Wurzeln der Bringschen Gleichung \Go{or-eq-300-9}{(9)} \Go{or-f-FR2-115}{S. 115} findet sich:
\[\EqKey{or-eq-306-6}P_{\varphi}=\prod_{\nu<\nu'}(\varphi_{\nu}-\varphi_{\nu'})=-25\sqrt{5}h_2h_4^{2}.\tag{6}\]
Wir notieren endlich noch für die Gleichung \Go{or-eq-300-12}{(12)} \Go{or-f-FR2-116}{S. 116}:
\[\EqKey{or-eq-306-7}D_f=\frac{5^{25}(K-1)}{2^{32}K^{5}},\quad P_f=-5^{12}\sqrt{5}\frac{h_2h_4^{2}}{h_1^{10}}.\tag{7}\]

\Head{\SecKey{1.5-s7}\HeadMark{1.5-h307}{§ 7. Galoisscher Körper der Bringschen Gleichung}§ 7. Galoisscher Körper der Bringschen Gleichung.}
Die \Go{or-f-FR2-113}{S. 113} mit \(S\) und \(T_1\) bezeichneten Substitutionen mögen jetzt \(S\) und \(T\) genannt werden und als homogene Substitutionen in den Variablen \(\omega_1\), \(\omega_2\) geschrieben werden:
\[(S)\quad \omega_1'=\omega_1+2\omega_2,\quad \omega_2'=\omega_2;\quad (T)\quad \omega_1'=-\sqrt{2}\omega_2,\quad \omega_2'=\frac{\omega_1}{\sqrt{2}}.\]
Aus diesen beiden Substitutionen läßt sich die Gruppe \(\mathfrak{G}^{(\zeta)}\) erzeugen. Bei Ausübung von \(S\) erfahren die fünf Funktion\Sic{25} \(\sigma\) die zyklische Permutation:
\[\EqKey{or-eq-308-1}\sigma_0'=\sigma_1,\quad \sigma_1'=\sigma_2,\quad \sigma_2'=\sigma_3,\quad \sigma_3'=\sigma_4,\quad \sigma_4'=\sigma_0,\tag{1}\]
und ebenso permutieren sich die fünf Wurzeln \(f\) der Gleichung \Go{or-eq-300-12}{(12)} \Go{or-f-FR2-116}{S. 116} und die fünf Wurzeln \(\varphi\) von \Go{or-eq-300-9}{(9)} \Go{or-f-FR2-115}{S. 115}. Andererseits gehört die Substitution \(T\) den drei Gruppen von \(\sigma_0\), \(\sigma_1\), \(\sigma_4\), nicht aber den Gruppen von \(\sigma_2\) und \(\sigma_3\) an. Bei Ausübung der Substitution \(T\) erfahren die \(\sigma\) die Transposition:
\[\EqKey{or-eq-308-2}\sigma_0'=\sigma_0,\quad \sigma_1'=\sigma_1,\quad \sigma_2'=\sigma_3,\quad \sigma_3'=\sigma_2,\quad \sigma_4'=\sigma_4,\tag{2}\]
und die gleiche Permutation erfahren die \(f_{\nu}\), während die \(\varphi_{\nu}\) infolge des in der Erklärung \Go{or-eq-300-8}{(8)} \Go{or-f-FR2-115}{S. 115} auftretenden Faktors \(h_1\) das Verhalten zeigen:
\[\varphi_0'=-\varphi_0,\quad \varphi_1'=-\varphi_1,\quad \varphi_2'=-\varphi_3,\quad \varphi_3'=-\varphi_2,\quad \varphi_4'=-\varphi_4.\tag{3}\]
Aus den beiden Permutationen \Go{or-eq-308-1}{(1)} und \Go{or-eq-308-2}{(2)} läßt sich die gesamte symmetrische Permutationsgruppe \(\mathfrak{G}_{120}\) erzeugen\Fn{Die aus den Permutationen \Go{or-eq-308-1}{(1)} und \Go{or-eq-308-2}{(2)} zu erzeugende Gruppe ist transitiv, da sie die zyklische Permutation \Go{or-eq-308-1}{(1)} enthält, und kann nicht imprimitiv sein, da sie die Primzahl 5 zum Grade hat (vgl. \GoV{I}{or-f-FR1-337}{I, 337}). Sie ist also nach \GoV{I}{or-f-FR1-345}{I, 345} die symmetrische \(\mathfrak{G}_{120}\), da sie die Transposition \Go{or-eq-308-2}{(2)} enthält.}. Bei den fünf Formen \(\varphi\) handelt es sich, wie man sieht, um eine \(\mathfrak{G}_{120}\), die die 60 geraden Permutationen enthält, während die 60 ungeraden Permutationen je mit gleichzeitigem Zeichenwechsel aller fünf \(\varphi\) verbunden sind.

\NFolio{FR2}{120}In der \Go{or-f-FR2-112}{S. 112} eingeführten 120-blätterigen Riemannschen Fläche \(\mathbf{F}_{120}\), auf welche der \textbf{DB} der Hauptkongruenzgruppe \(\mathfrak{H}_5\) durch die Funktion \(K\) abgebildet wird, entspricht der Substitution \(S\) ein Umlauf um den Punkt \(K=\infty\) und der Substitution \(T\) ein solcher um den Punkt \(K=1\). Indem wir den \Go{or-f-FR2-58}{S. 58} eingeführten Begriff der „Monodromiegruppe“ wieder aufnehmen, werden wir zu dem Satze geführt: \emph{Für die Gleichung} \Go{or-eq-299-6}{(6)} \Go{or-f-FR2-115}{S. 115} \emph{und die Bringsche Gleichung} \Go{or-eq-300-12}{(12)} \Go{or-f-FR2-116}{S. 116} \emph{mit dem Parameter \(K\) ist die Monodromiegruppe die symmetrische Permutationsgruppe \(\mathfrak{G}_{120}\).} In dieser Hinsicht unterscheiden sich also diese Gleichungen wesentlich von den im vorigen Kapitel gefundenen Gleichungen fünften Grades mit einem Parameter.

Der Betrachtung des „Galoisschen Körpers“ unserer Gleichung legt man zweckmäßig die fünf Formen \(\varphi_{\nu}(\omega_1, \omega_2)\) zugrunde. Sie sind linear-abhängig, da die Gleichung:
\[\sum_{\nu=0}^{4}\varphi_{\nu}(\omega_1, \omega_2)=0\tag{4}\]
identisch besteht. \emph{Aber es besteht keine weitere lineare homogene Beziehung zwischen ihnen,} da sonst auch bereits zwischen den vier Größen \(\varphi_1\), \(\varphi_2\), \(\varphi_3\), \(\varphi_4\) eine Gleichung:
\[a_1\varphi_1+a_2\varphi_2+a_3\varphi_3+a_4\varphi_4=0,\]
mit nicht durchweg verschwindenden \(a\) bestände. Nach Eintragung der Reihen \Go{or-eq-305-2}{(2)} \Go{or-f-FR2-117}{S. 117} würde man zu den vier Gleichungen:
\[a_1\varepsilon^{k}+a_2\varepsilon^{2k}+a_3\varepsilon^{3k}+a_4\varepsilon^{4k}=0,\quad k=1, 2, 3, 4,\]
gelangen, aus denen indessen nach \GoV{I}{or-f-FR1-79}{I, 79} ff. das Verschwinden aller \(a\) folgt.

Man führe nun das Differential:
\[(\omega, d\omega)=\omega_1 d\omega_2-\omega_2 d\omega_1=-\omega_2^{2}d\omega\tag{5}\]
ein und setze:
\[\frac{-1}{20\pi i}\int\varphi_{\nu}(\omega_1, \omega_2)\cdot(\omega, d\omega)=w_{\nu}(\omega).\tag{6}\]
Dann findet man aus \Go{or-eq-305-2}{(2)} \Go{or-f-FR2-117}{S. 117} für \(\nu=0\), 1, 2, 3, 4:
\[\left\{\begin{aligned} w_{\nu}(\omega)&=\varepsilon^{\nu}q^{\frac{1}{5}}+\frac{1}{2}\varepsilon^{2\nu}q^{\frac{2}{5}}-\frac{1}{3}\varepsilon^{3\nu}q^{\frac{3}{5}}+\frac{1}{4}\varepsilon^{4\nu}q^{\frac{4}{5}}+*-\frac{1}{6}\varepsilon^{\nu}q^{\frac{6}{5}} \\ &\quad-\frac{2}{7}\varepsilon^{2\nu}q^{\frac{7}{5}}+\frac{1}{8}\varepsilon^{3\nu}q^{\frac{8}{5}}-\frac{2}{9}\varepsilon^{4\nu}q^{\frac{9}{5}}+*+\cdots. \end{aligned}\right.\tag{7}\]
Es besteht dann wieder die Relation:
\[\sum_{\nu=0}^{4}w_{\nu}(\omega)=0,\tag{8}\]
jedoch sind die vier Funktionen \(w_1(\omega)\), \(\cdots\), \(w_4(\omega)\) linear-unabhängig. Wie die \(\varphi_{\nu}(\omega_1, \omega_2)\) sind auch \(w_{\nu}(\omega)\) im \textbf{DB} der Hauptkongruenzgruppe \(\mathfrak{H}_5\) überall endlich, ändern sich jedoch gegenüber den Substitutionen dieser Gruppe als Integrale um additive Konstante. Nun hat die dem \textbf{DB} \NFolio{FR2}{121}entsprechende Riemannsche Fläche \(\mathbf{F}_{120}\) über der \(K\)-Ebene das Geschlecht \(p=4\) und ist nicht hyperelliptisch. Wir gelangen zu dem Satze: \emph{Die \(w_{\nu}(\omega)\) sind, in Abhängigkeit von \(w\Sic{26}\) aufgefaßt, Integrale erster Gattung der Riemannschen Fläche \(\mathbf{F}_{120}\) des Geschlechtes \(p=4\), und insbesondere sind \(w_1\), \(w_2\), \(w_3\), \(w_4\) vier linear-unabhängige Integrale, in denen alle weiteren linear darstellbar sind.}

Damit haben wir Anschluß gewonnen an bekannte Sätze über algebraische Funktionen\Fn{Vgl. „Modulfunkt.“ I, 569 ff.}. Wir führen die vier Größen \(\varphi_1\), \(\varphi_2\), \(\varphi_3\), \(\varphi_4\) als homogene Koordinaten im Raume ein oder behalten sogar, wie es \Sp{Klein} in „Ikos.“, S. 162 ff. tut, alle fünf durch die Relation:
\[\varphi_0+\varphi_1+\varphi_2+\varphi_3+\varphi_4=0\tag{9}\]
verbundenen Größen bei, die dann sogenannte „\emph{Pentaederkoordinaten}“ im Raume \(R_3\) von drei Dimensionen liefern. Die Riemannsche Fläche \(\mathbf{F}_{120}\) wird dann durch die Formen \(\varphi_{\nu}(\omega_1, \omega_2)\) auf eine \emph{Raumkurve sechsten Grades des Geschlechtes \(p=4\)} abgebildet, die in der Theorie der algebraischen Funktionen als die „Normalkurve der Formen \(\varphi\)“ bezeichnet wird. Im hier vorliegenden Zusammenhang nennen wir diese Kurve mit \Sp{Klein} („Ikos.“, S. 167) die „\emph{Bringsche Kurve}“. Sie ist im \(R_3\) darstellbar als Schnitt einer Fläche zweiten und einer solchen dritten Grades, die durch die Gleichungen:
\[\EqKey{or-eq-312-10}\left\{\begin{aligned} \varphi_0^{2}+\varphi_1^{2}+\varphi_2^{2}+\varphi_3^{2}+\varphi_4^{2}&=0, \\ \varphi_0^{3}+\varphi_1^{3}+\varphi_2^{3}+\varphi_3^{3}+\varphi_4^{3}&=0 \end{aligned}\right.\tag{10}\]
gegeben sind. Diese Gleichungen aber sind unmittelbare Folgen der Bringschen Gestalt der Gleichung fünften Grades \Go{or-eq-300-9}{(9)} \Go{or-f-FR2-115}{S. 115}. Den 120 \(\mkern-8mu\mon{5}\) inkongruenten Substitutionen der \(\mathfrak{G}^{(\zeta)}\) entsprechen \emph{120 Kollineationen der Bringschen Kurve in sich.} Sie werden von den 60 geraden Permutationen der \(\varphi\) gebildet, sowie den 60 ungeraden Permutationen, letztere je vereint mit einem gleichzeitigen Zeichenwechsel aller fünf Koordinaten.

Aus \Go{or-eq-300-9}{(9)} \Go{or-f-FR2-115}{S. 115} ergeben sich die \emph{Darstellungen von \(h_1\) und \(h_4\) in den Formen \(\varphi_{\nu}\):}
\[\EqKey{or-eq-313-11}\left\{\begin{aligned} 20h_4(\omega_1, \omega_2)&=\varphi_0^{4}+\varphi_1^{4}+\varphi_2^{4}+\varphi_3^{4}+\varphi_4^{4}, \\ h_1(\omega_1, \omega_2)\cdot h_4(\omega_1, \omega_2)&=-\varphi_0\cdot\varphi_1\cdot\varphi_2\cdot\varphi_3\cdot\varphi_4. \end{aligned}\right.\tag{11}\]
Mit Hilfe der Gleichung \Go{or-eq-278-10}{(10)} \Go{or-f-FR2-105}{S. 105} folgt weiter als \emph{Darstellung von \(K\) durch die Formen \(\varphi_{\nu}\):}
\[K=\frac{h_1^{4}}{256h_4}=2^{2}\cdot 5^{5}\frac{\left(\prod\limits_{\nu}\varphi_{\nu}\right)^{4}}{\left(\sum\limits_{\nu}\varphi_{\nu}^{4}\right)^{5}}.\tag{12}\] \NFolio{FR2}{122}Auf der Bringschen Kurve wird hiernach das einzelne System von 120 Punkten mit gegebenem \(K\) ausgeschnitten durch die Fläche \(20^{\text{sten}}\) Grades:
\[2^{2}\cdot 5^{5}\left(\prod_{\nu}\varphi_{\nu}\right)^{4}-K\left(\sum_{\nu}\varphi_{\nu}^{4}\right)^{5}=0.\tag{13}\]
Die Lösung der Galoisschen Resolvente der Bringschen Gleichung läuft, geometrisch gesprochen, darauf hinaus, \emph{bei gegebenem \(K\) die Koordinaten eines der zugehörigen 120 Punkte auf der Bringschen Kurve zu bestimmen.} Die übrigen 119 Punkte sind dann zugleich mit bekannt. Die Gleichwertigkeit des Problems mit der Aufgabe der vollständigen Auflösung der Bringschen Gleichung ist einleuchtend.

\Head{\SecKey{1.5-s8}\HeadMark{1.5-h314}{§ 8. Bringsche Kurve in Tetraederkoordinaten}§ 8. Bringsche Kurve in Tetraederkoordinaten.}
Unter Adjunktion von \(\varepsilon\) stelle man aus den fünf Formen \(\varphi_{\nu}(\omega_1, \omega_2)\) jetzt vier linear-unabhängige Formen \(z_1(\omega_1, \omega_2)\), \(\cdots\), \(z_4(\omega_1, \omega_2)\) durch die den Lagrangeschen Solventen nachgebildeten Ausdrücke:
\[\EqKey{or-eq-315-1}5z_k=\varphi_0+\varepsilon^{k}\varphi_1+\varepsilon^{2k}\varphi_2+\varepsilon^{3k}\varphi_3+\varepsilon^{4k}\varphi_4,\quad k=1, 2, 3, 4,\tag{1}\]
her, in denen sich dann die \(\varphi_{\nu}\) ihrerseits so darstellen:
\[\varphi_{\nu}=\varepsilon^{-\nu}z_1+\varepsilon^{-2\nu}z_2+\varepsilon^{-3\nu}z_3+\varepsilon^{-4\nu}z_4,\quad \nu=0, 1, 2, 3, 4.\tag{2}\]
Als Potenzreihen dieser Formen \(z\) findet man aus \Go{or-eq-305-2}{(2)} \Go{or-f-FR2-117}{S. 117}:
\[\left\{\begin{aligned} z_1(\omega_1, \omega_2)&=-\left(\frac{2\pi}{\omega_2}\right)^{2}q^{\frac{4}{5}}(1-2q+\cdots), \\ z_2(\omega_1, \omega_2)&=+\left(\frac{2\pi}{\omega_2}\right)^{2}q^{\frac{3}{5}}(1-q+\cdots), \\ z_3(\omega_1, \omega_2)&=-\left(\frac{2\pi}{\omega_2}\right)^{2}q^{\frac{2}{5}}(1-2q+\cdots), \\ z_4(\omega_1, \omega_2)&=-\left(\frac{2\pi}{\omega_2}\right)^{2}q^{\frac{1}{5}}(1-q+\cdots) \end{aligned}\right.\tag{3}\]
mit durchweg reellen Koeffizienten. Die \(\mathfrak{G}_{120}\) der Permutationen bzw. Substitutionen der \(\varphi\) transformiert sich auf eine Gruppe von 120 quaternären Substitutionen der \(z_k\), die erzeugbar ist aus den beiden den Substitutionen \(S\) und \(T\) entsprechenden Substitutionen der Determinanten 1 bzw. \(-1\):
\[\EqKey{or-eq-315-4}z_1'=\varepsilon^{4}z_1,\quad z_2'=\varepsilon^{3}z_2,\quad z_3'=\varepsilon^{2}z_3,\quad z_4'=\varepsilon z_4,\tag{4}\]
\[\EqKey{or-eq-315-5}\left\{\begin{aligned} \sqrt{5}z_1'&=-\frac{1+\sqrt{5}}{2}z_1-z_2+z_3+\frac{1-\sqrt{5}}{2}z_4, \\ \sqrt{5}z_2'&=-z_1+\frac{1-\sqrt{5}}{2}z_2-\frac{1+\sqrt{5}}{2}z_3+z_4, \\ \sqrt{5}z_3'&=z_1-\frac{1+\sqrt{5}}{2}z_2+\frac{1-\sqrt{5}}{2}z_3-z_4, \\ \sqrt{5}z_4'&=\frac{1-\sqrt{5}}{2}z_1+z_2-z_3-\frac{1+\sqrt{5}}{2}z_4. \end{aligned}\right.\tag{5}\]

\NFolio{FR2}{123}Man deute nun die \(z\) als „Tetraederkoordinaten“ im Raume und stelle die Bringsche Kurve in ihnen dar. Die in \Go{or-eq-312-10}{(10)} \Go{or-f-FR2-121}{S. 121} links stehenden Potenzsummen der \(\varphi\) geben auf die \(z_k\) umgerechnet:
\[\begin{aligned} \varphi_0^{2}+\varphi_1^{2}+\varphi_2^{2}+\cdots&=10(z_1z_4+z_2z_3), \\ \varphi_0^{3}+\varphi_1^{3}+\varphi_2^{3}+\cdots&=15(z_1^{2}z_3+z_3^{2}z_4+z_4^{2}z_2+z_2^{2}z_1). \end{aligned}\]
\emph{Die Bringsche Kurve wird demnach in Tetraederkoordinaten durch:}
\[\EqKey{or-eq-316-6}z_1z_4+z_2z_3=0,\quad z_1^{2}z_3+z_3^{2}z_4+z_4^{2}z_2+z_2^{2}z_1=0\tag{6}\]
\emph{dargestellt.} Die zweite Gleichung liefert die von \Sp{Clebsch} als „\emph{Diagonalfläche}“ bezeichnete Fläche dritten Grades\Fn{Vgl. das Nähere in „Ikos.“, S. 166.}. Bei den 120 quaternären Substitutionen bleibt die linke Seite der ersten Gleichung \Go{or-eq-316-6}{(6)} absolut invariant, diejenige der zweiten bleibt nur bei den 60 Substitutionen des Normalteilers \(\mathfrak{G}_{60}\) invariant und erfährt im übrigen Zeichenwechsel.

Soll das Problem der Lösung der Galoisschen Resolvente der Bringschen Gleichung mittels der \(z_k\) angesetzt werden, so sind die Gleichungen \Go{or-eq-313-11}{(11)} \Go{or-f-FR2-121}{S. 121} auf die \(z_k\) umzurechnen. Man gelangt, wenn man die Ergebnisse mittels der ersten Gleichung \Go{or-eq-316-6}{(6)} kürzt, zu zwei Ausdrücken:
\[\EqKey{or-eq-317-7}\left\{\begin{aligned} X(z_1, z_2, z_3, z_4)&=z_1^{3}z_2+z_2^{3}z_4+z_4^{3}z_3+z_3^{3}z_1+3z_1z_2z_3z_4, \\ \Phi(z_1, z_2, z_3, z_4)&=z_1^{5}+z_2^{5}+z_4^{5}+z_3^{5} \\ &\quad-10(z_1^{3}z_3z_4+z_2^{3}z_1z_3+z_4^{3}z_2z_1+z_3^{3}z_4z_2), \end{aligned}\right.\tag{7}\]
in denen sich die Formen \(h\) so darstellen:
\[\EqKey{or-eq-317-8}-h_1h_4=\Phi(z_1, z_2, z_4\Sic{27}, z_4),\quad h_4=X(z_1, z_2, z_3, z_4).\tag{8}\]
Weit umständlicher ist die Umrechnung der Gleichung \Go{or-eq-306-6}{(6)} \Go{or-f-FR2-119}{S. 119} für das Differenzenprodukt \(P_{\varphi}\) auf die \(z_k\). Man gelangt hier zu dem Ausdruck zehnten Grades:
\[\EqKey{or-eq-317-9}\left\{\begin{aligned} \Psi(z_1, z_2, z_3, z_4)&=\sum_{k}\left(\frac{k}{5}\right)(z_k^{10}-11z_k^{5}z_{2k}^{5}-126z_k^{5}z_{4k}^{5} \\ &\quad+25z_k^{8}z_{3k}z_{4k}-50z_k^{7}z_{2k}^{2}z_{4k}-75z_k^{6}z_{3k}^{2}z_{4k}^{2}-150z_k^{4}z_{3k}^{3}z_{4k}^{3}), \end{aligned}\right.\tag{9}\]
wo \(k\) die Zahlen 1, 2, 3, 4 durchläuft und \(\left(\frac{k}{5}\right)\) das Legendresche Zeichen ist. An \Go{or-eq-317-8}{(8)} reiht sich dann die Gleichung an:
\[h_2h_4^{2}=\Psi(z_1, z_2, z_3, z_4).\tag{10}\]
Auf Grund von \Go{or-eq-278-10}{(10)} \Go{or-f-FR2-105}{S. 105} ergibt sich der Satz: \emph{Die Funktion \(K\) stellt sich als rationale Funktion auf der Bringschen Kurve dar in der Gestalt:}
\[\EqKey{or-eq-317-11}K:(K-1):1=\Phi^{4}:\Psi^{2}:256X^{5}.\tag{11}\] \NFolio{FR2}{124}Die Lösung der Galoisschen Resolvente der Bringschen Gleichung läuft also darauf hinaus, bei gegebenem Werte \(K\) durch Lösung der Gleichungen \Go{or-eq-316-6}{(6)} und \Go{or-eq-317-11}{(11)} die zugehörigen 120 Wertsysteme für die Verhältnisse der \(z_1\), \(z_2\), \(z_3\), \(z_4\) zu bestimmen.

\Head{\SecKey{1.5-s9}\HeadMark{1.5-h318}{§ 9. Parameterdarstellung der Bringschen Kurve}§ 9. Parameterdarstellung der Bringschen Kurve.}
Die durch die Gleichung:
\[\EqKey{or-eq-319-1}z_1z_4+z_2z_3=0\tag{1}\]
gegebene Fläche zweiten Grades trägt zwei Scharen gerader Linien, deren eine mittels eines Parameters \(\lambda\) darstellbar ist durch:
\[z_1+\lambda z_2=0,\quad z_3-\lambda z_4=0,\tag{2}\]
während die zweite mit dem Parameter \(\mu\) angebbar ist durch:
\[z_1-\mu z_3=0,\quad z_2+\mu z_4=0.\tag{3}\]
Durch jeden Punkt der Fläche läuft eine Gerade der ersten und eine solche der zweiten Schar hindurch\Fn{Man beachte, daß die geometrische Sprechweise hier im übertragenen Sinne gebraucht ist, da sowohl die \(z\) als auch die Parameter \(\lambda\), \(\mu\) beliebige komplexe Größen sind.}. Jedem Punkte der Fläche \Go{or-eq-319-1}{(1)} kommt demnach ein bestimmtes Wertepaar \(\lambda\), \(\mu\) zu, so daß man die beiden Parameter \(\lambda\), \(\mu\) als „Koordinaten“ für die Punkte der Fläche \Go{or-eq-319-1}{(1)} benutzen kann. Man wird demnach auch die auf der Fläche \Go{or-eq-319-1}{(1)} liegende Bringsche Kurve mittels der Parameter \(\lambda\), \(\mu\) zur Darstellung bringen können.

Zunächst möge das Verhalten der Parameter \(\lambda\), \(\mu\) bei den 120 Raumkollineationen unserer Gruppe \(\mathfrak{G}_{120}\) festgestellt werden. Wir setzen:
\[\EqKey{or-eq-320-4}\lambda=-\frac{z_1}{z_2}=\frac{z_3}{z_4},\quad \mu=\frac{z_1}{z_3}=-\frac{z_2}{z_4}\tag{4}\]
und bemerken erstlich, daß bei der Kollineation \Go{or-eq-315-4}{(4)} \Go{or-f-FR2-122}{S. 122} jede der beiden Geradenscharen in sich selbst übergeht. Die Parameter erfahren hierbei die Substitution:
\[\EqKey{or-eq-320-5}\lambda'=\varepsilon\lambda,\quad \mu'=\varepsilon^{2}\mu.\tag{5}\]
Bei der Kollineation \Go{or-eq-315-5}{(5)} \Go{or-f-FR2-122}{S. 122} aber werden beide Scharen ausgetauscht; denn es geht z. B. die durch \(z_1=0\), \(z_3=0\) gegebene Gerade der ersten Schar in die durch:
\[\frac{z_1'}{z_3'}=-\frac{z_2'}{z_4'}=\frac{-1+\sqrt{5}}{2}\] \NFolio{FR2}{125}gegebene Gerade über, die der zweiten Schar angehört. Nach kurzer Zwischenrechnung findet man aus \Go{or-eq-315-5}{(5)} \Go{or-f-FR2-122}{S. 122}, daß dieser Kollineation die Substitutionen:
\[\EqKey{or-eq-320-6}\lambda'=\frac{+\frac{\varepsilon-\varepsilon^{4}}{\sqrt{5}}\mu-\frac{\varepsilon^{2}-\varepsilon^{3}}{\sqrt{5}}}{-\frac{\varepsilon^{2}-\varepsilon^{3}}{\sqrt{5}}\mu-\frac{\varepsilon-\varepsilon^{4}}{\sqrt{5}}},\quad \mu'=\frac{-\frac{\varepsilon-\varepsilon^{4}}{\sqrt{5}}\lambda+\frac{\varepsilon^{2}-\varepsilon^{3}}{\sqrt{5}}}{+\frac{\varepsilon^{2}-\varepsilon^{3}}{\sqrt{5}}\lambda+\frac{\varepsilon-\varepsilon^{4}}{\sqrt{5}}}\tag{6}\]
der Determinanten 1 entsprechen. \emph{Aus den Substitutionen \Go{or-eq-320-5}{(5)} und \Go{or-eq-320-6}{(6)} erzeugt man eine Gruppe \(\mathfrak{G}_{120}\) der Ordnung 120 von Substitutionenpaaren, die eine neue Darstellung unserer bisherigen \(\mathfrak{G}_{120}\) abgibt.}

Der „ungeraden“ Permutation \((\sigma_1,\penalty300  \sigma_2,\penalty300  \sigma_4,\penalty300  \sigma_3)\) der \(\sigma\) entspricht als Substitution der Formen \(\varphi\):
\[\varphi_0'=-\varphi_0,\quad \varphi_1'=-\varphi_2,\quad \varphi_2'=-\varphi_4,\quad \varphi_4'=-\varphi_3,\quad \varphi_3'=-\varphi_1,\]
und diese liefert auf Grund von \Go{or-eq-315-1}{(1)} \Go{or-f-FR2-122}{S. 122} als Substitution der \(z_k\):
\[z_1'=-z_3,\quad z_3'=-z_4,\quad z_4'=-z_2,\quad z_2'=-z_1,\]
sowie damit als entsprechende Substitution der Parameter:
\[\EqKey{or-eq-321-7}\lambda'=-\frac{1}{\mu},\quad \mu'=\lambda.\tag{7}\]
Die Zusammensetzung der Substitutionen \Go{or-eq-321-7}{(7)} und \Go{or-eq-320-6}{(6)} in dieser Reihenfolge führt zu der Substitution
\[\EqKey{or-eq-321-8}\lambda'=\frac{\frac{\varepsilon-\varepsilon^{4}}{\sqrt{5}}\lambda-\frac{\varepsilon^{2}-\varepsilon^{3}}{\sqrt{5}}}{-\frac{\varepsilon^{2}-\varepsilon^{3}}{\sqrt{5}}\lambda-\frac{\varepsilon-\varepsilon^{4}}{\sqrt{5}}},\quad \mu'=\frac{-\frac{\varepsilon^{2}-\varepsilon^{3}}{\sqrt{5}}\mu+\frac{\varepsilon^{4}-\varepsilon}{\sqrt{5}}}{+\frac{\varepsilon^{4}-\varepsilon}{\sqrt{5}}\mu+\frac{\varepsilon^{2}-\varepsilon^{3}}{\sqrt{5}}}.\tag{8}\]
\emph{In \Go{or-eq-320-5}{(5)} und \Go{or-eq-321-8}{(8)} haben wir für \(\lambda\) die erzeugenden Substitutionen \(S\) und \(T\) der nicht-homogenen Ikosaeder-\(\mathfrak{G}_{60}\) wiedergewonnen} [vgl. \Go{or-eq-115-1}{(1)} \Go{or-f-FR2-42}{S. 42}], \emph{während die Substitutionen von \(\mu\) aus denen von \(\lambda\) durch Ersatz von \(\varepsilon\) durch \(\varepsilon^{2}\) hervorgehen}\Fn{Dabei wechselt \(\sqrt{5}\) entsprechend der Gleichung \Go{or-eq-111-13}{(13)} \Go{or-f-FR2-41}{S. 41} das Vorzeichen.}. Aus dieser Darstellung des Normalteilers \(\mathfrak{G}_{60}\) geht dann die \(\mathfrak{G}_{120}\) durch Zusatz der Substitution \Go{or-eq-321-7}{(7)} der Periode 4 hervor.

Zur Darstellung der Bringschen Kurve benutzt man zweckmäßig statt \(\lambda\), \(\mu\) homogene Variable \(\lambda_1\), \(\lambda_2\) und \(\mu_1\), \(\mu_2\), indem man \(\lambda=\frac{\lambda_1}{\lambda_2}\) und \(\mu=\frac{\mu_1}{\mu_2}\) setzt. Dabei genügt man den Gleichungen \Go{or-eq-320-4}{(4)}, indem man:
\[\EqKey{or-eq-322-9}z_1=\lambda_1\mu_1,\quad z_2=-\lambda_2\mu_1,\quad z_3=\lambda_1\mu_2,\quad z_4=\lambda_2\mu_2\tag{9}\] \NFolio{FR2}{126}vorschreibt. An Stelle von \Go{or-eq-320-5}{(5)} und \Go{or-eq-320-6}{(6)} aber treten die homogenen unimodularen Substitutionen:
\[\EqKey{or-eq-322-10}\lambda_1'=\varepsilon^{3}\lambda_1,\quad \lambda_2'=\varepsilon^{2}\lambda_2,\quad \mu_1'=\varepsilon\mu_1,\quad \mu_2'=\varepsilon^{4}\mu_2.\tag{10}\]
\[\EqKey{or-eq-322-11}\left\{\begin{aligned} \sqrt{5}\lambda_1'&=+(\varepsilon-\varepsilon^{4})\mu_1-(\varepsilon^{2}-\varepsilon^{3})\mu_2, & \sqrt{5}\mu_1'&=+(\varepsilon-\varepsilon^{4})\lambda_1-(\varepsilon^{2}-\varepsilon^{3})\lambda_2, \\ \sqrt{5}\lambda_2'&=-(\varepsilon^{2}-\varepsilon^{3})\mu_1-(\varepsilon-\varepsilon^{4})\mu_2, & \sqrt{5}\mu_2'&=-(\varepsilon^{2}-\varepsilon^{3})\lambda_1-(\varepsilon-\varepsilon^{4})\lambda_2. \end{aligned}\right.\tag{11}\]

Zur Darstellung der Bringschen Kurve ist nun einfach die zweite Gleichung \Go{or-eq-316-6}{(6)} \Go{or-f-FR2-123}{S. 123} mittels der Gleichungen \Go{or-eq-322-9}{(9)} auf die \(\lambda\), \(\mu\) umzurechnen. \emph{Als Parameterdarstellung der Bringschen Kurve findet man:}
\[\EqKey{or-eq-323-12}\lambda_1^{3}\mu_1^{2}\mu_2+\lambda_1^{2}\lambda_2\mu_2^{3}-\lambda_2^{3}\mu_1\mu_2^{2}+\lambda_1\lambda_2^{3}\Sic{28}\mu_1^{3}=0.\tag{12}\]
Der Ausdruck sechsten Grades auf der linken Seite dieser Gleichung ändert sich nicht bei Ausübung von \Go{or-eq-322-10}{(10)}, während er gegenüber der Substitution \Go{or-eq-322-11}{(11)} Zeichenwechsel erfährt. Er ist also invariant gegenüber der Ikosaeder-\(\mathfrak{G}_{60}\), die in der \(\mathfrak{G}_{120}\) als Normalteiler enthalten ist.

Trägt man in die rechten Seiten der Gleichungen \Go{or-eq-317-7}{(7)} \Go{or-f-FR2-123}{S. 123} für die \(z\) die Ausdrücke \Go{or-eq-322-9}{(9)} in den \(\lambda\), \(\mu\) ein, so gelangt man zu den beiden folgenden Ausdrücken achten und zehnten Grades in den \(\lambda\), \(\mu\), die wir gleich wieder selbst durch \(X(\lambda, \mu)\) und \(\Phi(\lambda, \mu)\) bezeichnen wollen:
\[\EqKey{or-eq-324-13}X(\lambda, \mu)=\lambda_1^{4}\mu_1\mu_2^{3}-\lambda_2^{4}\mu_1^{3}\mu_2-\lambda_1^{3}\lambda_2\mu_1^{4}+\lambda_1\lambda_2^{3}\mu_2^{4}-3\lambda_1^{2}\lambda_2^{2}\mu_1^{2}\mu_2^{2},\tag{13}\]
\[\EqKey{or-eq-324-14}\left\{\begin{gathered} \Phi(\lambda, \mu)=\lambda_1^{5}\mu_1^{5}+\lambda_1^{5}\mu_2^{5}-\lambda_2^{5}\mu_1^{5}+\lambda_2^{5}\mu_2^{5} \\ -10\lambda_1\lambda_2\mu_1\mu_2(\lambda_1^{3}\mu_1^{2}\mu_2-\lambda_2^{3}\mu_1\mu_2^{2}-\lambda_1^{2}\lambda_2\mu_2^{3}-\lambda_1\lambda_2^{2}\mu_1^{3}). \end{gathered}\right.\tag{14}\]
Ebenso rechnet sich die Gleichung \Go{or-eq-317-9}{(9)} \Go{or-f-FR2-123}{S. 123} um in die Gestalt:
\[\left\{\begin{aligned} \Psi(\lambda, \mu)&=(\lambda_1^{10}+11\lambda_1^{5}\lambda_2^{5}-\lambda_2^{10})(\mu_1^{10}+11\mu_1^{5}\mu_2^{5}-\mu_2^{10}) \\ &-625\lambda_1^{5}\lambda_2^{5}\mu_1^{5}\mu_2^{5}+25[(\lambda_1^{9}\lambda_2+3\lambda_1^{4}\lambda_2^{6})(\mu_1^{8}\mu_2^{2}-2\mu_1^{3}\mu_2^{7}) \\ &-(\lambda_1\lambda_2^{9}-3\lambda_1^{6}\lambda_2^{4})(\mu_1^{2}\mu_2^{8}+2\mu_1^{7}\mu_2^{3}) \\ &+(\lambda_1^{8}\lambda_2^{2}-2\lambda_1^{3}\lambda_2^{7})(\mu_1\mu_2^{9}-3\mu_1^{6}\mu_2^{4}) \\ &-(\lambda_1^{2}\lambda_2^{8}+\lambda_1^{7}\Sic{29}\lambda_2^{3})(\mu_1^{9}\mu_2+3\mu_1^{4}\mu_2^{6})]. \end{aligned}\right.\tag{15}\]
In diesen Ausdrücken stellen sich die \(h_1\), \(h_2\), \(h_4\) so dar:
\[-h_1h_4=\Phi(\lambda, \mu),\quad h_2h_4^{2}=\Psi(\lambda, \mu),\quad h_4=X(\lambda, \mu).\tag{16}\]
Die Darstellung der Funktion \(K\) als rationale Funktion auf der nunmehr durch die Gleichung \Go{or-eq-323-12}{(12)} gegebenen Bringschen Kurve aber ist wieder:
\[K:(K-1):1=\Phi(\lambda, \mu)^{4}:\Psi(\lambda, \mu)^{2}:256X(\lambda, \mu)^{5}.\tag{17}\]
Hieran kann man eine neue Formulierung des Problems der Lösung der Galoisschen Resolvente der Bringschen Gleichung reihen\Fn{Über die Invariantentheorie der aus \Go{or-eq-320-5}{(5)} und \Go{or-eq-320-6}{(6)} zu erzeugenden \(\mathfrak{G}_{120}\) linearer Substitutionen vergleiche man die Abhandlung von \Sp{Gordan} „Über die Auflösung der Gleichungen vom fünften Grade“, Math. Ann. Bd. 13 (1878), sowie die Angaben \Sp{Kleins} in „Ges. Abh.“ II, 380.}.

\NFolio{FR2}{127}\Head{\SecKey{1.5-s10}\HeadMark{1.5-h325}{§ 10. Resolvente sechsten Grades der Bringschen Gleichung}§ 10. Resolvente sechsten Grades der Bringschen Gleichung.}
In der \(\mathfrak{G}_{120}\) sind sechs konjugierte Teiler \(\mathfrak{G}_{5}\) enthalten, deren einzelner als Normalisator einen Teiler \(\mathfrak{G}_{20}\) der Ordnung 20 besitzt. Geht man auf die ursprüngliche Erklärung der \(\mathfrak{G}_{120}\) als \(\mkern-8mu\mon{5}\) reduzierte \(\mathfrak{G}^{(\zeta)}\) zurück, so wird z. B. eine der zyklischen Gruppen \(\mathfrak{G}_{5}\) aus der Substitution \(\begin{pmatrix} 1, & \sqrt{2} \\ 0, & 1 \end{pmatrix}\) erzeugt. Der zugehörige Teiler \(\mathfrak{G}_{20}\) besteht aus allen Substitutionen, die die Kongruenz \(\gamma\equiv 0 \pmod{5}\) befriedigen. Durch die gleiche Kongruenz \(\gamma\equiv 0 \pmod{5}\) ist dann die der Gruppe \(\mathfrak{G}_{20}\) entsprechende Kongruenzgruppe fünfter Stufe erklärt, die einen Teiler \(\mathfrak{G}_{(6)}\) des Index 6 innerhalb der \(\mathfrak{G}^{(\zeta)}\) liefert.

Um einen \textbf{DB} dieser Kongruenzgruppe \(\mathfrak{G}_{(6)}\) zu gewinnen, gehen wir auf die \Go{or-f-FR2-109}{S. 109} mit \(\mathfrak{G}_{(24)}\) bezeichnete Kongruenzgruppe fünfter Stufe des Index 24 zurück, deren Substitutionen \(\mkern-8mu\mon{5}\) mit \(\begin{pmatrix} 1, & \sqrt{2} \\ 0, & 1 \end{pmatrix}\) und den Potenzen dieser Substitution kongruent sind. Der Zusatz der Spiegelung \(\zeta'=-\overline{\zeta}\) an der imaginären \(\zeta\)-Achse führte zu der daselbst mit \(\overline{\mathfrak{G}}_{(24)}\) bezeichneten Gruppe, deren \textbf{DB} in \Go{or-fig-FR2_111.14}{Fig. 14} \Go{or-f-FR2-111}{S. 111} dargestellt ist. Es handelt sich dabei um ein Achteck, dessen acht Randkreise durchweg Symmetriekreise von Spiegelungen der \(\overline{\mathfrak{G}}_{(24)}\) waren. Dieses Achteck hat nun in dem von acht Kreisbogendreiecken umlagerten Pol \(\zeta=\frac{3+i}{5\sqrt{2}}\) der Substitution der Periode 4:
\[\EqKey{or-eq-327-1}\zeta'=\frac{\sqrt{2}\zeta-1}{5\zeta-2\sqrt{2}}\tag{1}\]
einen Mittelpunkt und wird durch diese der \(\mathfrak{G}_{(6)}\) angehörende Substitution und ihre Potenzen in sich transformiert. Der Zusatz der Substitution \Go{or-eq-327-1}{(1)} zur \(\overline{\mathfrak{G}}_{(24)}\) führt zu der durch die Spiegelung \(\zeta'=-\overline{\zeta}\) erweiterten Gruppe \(\overline{\mathfrak{G}}_{(6)}\), deren \textbf{DB} in \Go{or-fig-FR2_127.16}{Fig. 16} dargestellt ist. Die beiden durch einen Pfeil verbundenen Seiten dieses Fünfecks sind vermöge der Substitution \Go{or-eq-327-1}{(1)} äquivalent, während die drei anderen Seiten Symmetriekreise von Spiegelungen der \(\overline{\mathfrak{G}}_{(6)}\) sind. Lagert man nun diesem \textbf{DB} sein Spiegelbild bezüglich der imaginären \(\zeta\)-Achse an, so gelangt man zu dem in \Go{or-fig-FR2_128.17}{Fig. 17} (\Go{or-f-FR2-128}{S. 128}) dargestellten \textbf{DB} unserer Kongruenzgruppe \(\mathfrak{G}_{(6)}\).

\Figs{\OneFig{FR2_127.16}{16}}
Aus der Zusammengehörigkeit der Randkurven dieses \textbf{DB} erkennt man, daß er vermöge der Funktion \(K\) auf eine sechsblätterige Riemannsche Fläche \(\mathbf{F}_{6}\) über der \(K\)-Ebene mit folgender Verzweigung abgebildet wird: \NFolio{FR2}{128}Bei \(K=0\) liegt ein vierblätteriger Verzweigungspunkt, den Bereichecken \(\frac{\pm 1+i}{\sqrt{2}}\), \(\frac{\pm 5+i}{13\sqrt{2}}\) entsprechend, während die beiden übrigen Blätter bei \(K=0\), den Ecken \(\frac{\pm 3+i}{5\sqrt{2}}\) entsprechend, isoliert verlaufen; bei \(K=1\) liegen drei zweiblätterige Verzweigungspunkte; bei \(K=\infty\) findet sich ein fünfblätteriger Verzweigungspunkt, der Spitze \(\zeta=0\) entsprechend, während das letzte Blatt bei \(K=\infty\), der Spitze \(\zeta=i\infty\) entsprechend, isoliert verläuft. Andere Verzweigungspunkte treten nicht auf.

\Figs{\OneFig{FR2_128.17}{17}}
Daß diese Riemannsche Fläche \(\mathbf{F}_{6}\) dem Geschlecht \(p=0\) angehört, ist bereits aus der Zusammengehörigkeit der Randkurven in \Go{or-fig-FR2_128.17}{Fig. 17} einleuchtend. Indem wir also eine geeignete einwertige Funktion \(\tau\) der Fläche aussuchen und \(K\) als rationale Funktion sechsten Grades von \(\tau\) darstellen, wird diese Darstellung, als Gleichung sechsten Grades für \(\tau\) bei gegebenem \(K\) aufgefaßt, \emph{eine Resolvente sechsten Grades der Bringschen Gleichung} liefern. Die Auswahl von \(\tau\) geschieht in der Weise, daß wir die Werte von \(\tau\) in irgend drei Punkten des \textbf{DB} vorschreiben. Es möge zu diesem Zwecke festgesetzt werden:
\[\tau(0)=\infty,\quad \tau(i\infty)=0,\quad \tau\left(\frac{\pm 1+i}{\sqrt{2}}\right)=\tau\left(\frac{\pm 5+i}{13\sqrt{2}}\right)=-1,\tag{2}\]
d. h. \(\tau\) soll in dem fünfblätterigen Verzweigungspunkte bei \(K=\infty\) selbst unendlich werden, im isoliert verlaufenden Blatte bei \(K=\infty\) verschwinden und im vierblätterigen Verzweigungspunkte bei \(K=0\) den Wert \(-1\) haben.

Aus diesen Angaben sowie aus der eben beschriebenen Verzweigung der Fläche \(\mathbf{F}_{6}\) lesen wir für die Darstellung von \(K\) als rationale Funktion sechsten Grades von \(\tau\) die beiden Ansätze ab:
\[\EqKey{or-eq-332-3}K=\frac{(\tau^{2}+a\tau+b)(\tau+1)^{4}}{c\tau},\quad K-1=\frac{(\tau^{3}+\alpha\tau^{2}+\beta\tau+\gamma)^{2}}{c\tau},\tag{3}\]
wo \(a\), \(b\), \(c\), \(\alpha\), \(\beta\), \(\gamma\) noch zu bestimmende Konstante sind. Indem man die aus diesen beiden Gleichungen für die Ableitung von \(K\) nach \(\tau\) folgenden Ausdrücke einander gleichsetzt, folgt nach kurzer Zwischenrechnung als eine in \(\tau\) identisch geltende Gleichung:
\[\EqKey{or-eq-332-4}\left\{\begin{gathered} (\tau+1)^{3}(5\tau^{3}+(4a+1)\tau^{2}+3b\tau-b) \\ =(\tau^{3}+\alpha\tau^{2}+\beta\tau+\gamma)(5\tau^{3}+3\alpha\tau^{2}+\beta\tau-\gamma). \end{gathered}\right.\tag{4}\] \NFolio{FR2}{129}Nun ist der erste Faktor rechter Hand zufolge der Ansätze \Go{or-eq-332-3}{(3)} teilerfremd gegen \((\tau+1)^{3}\). Die identische Gleichung \Go{or-eq-332-4}{(4)} spaltet sich demnach in die zwei Gleichungen:
\[\begin{gathered} 5\tau^{3}+3\alpha\tau^{2}+\beta\tau-\gamma=5(\tau+1)^{3}, \\ 5\tau^{3}+(4a+1)\tau^{2}+3b\tau-b=5(\tau^{3}+\alpha\tau^{2}+\beta\tau+\gamma). \end{gathered}\]
Also ist \(\alpha=5\), \(\beta=15\), \(\gamma=-5\), und die Eintragung dieser Werte in die zweite Gleichung liefert weiter \(a=6\), \(b=25\). Setzt man endlich in die zweite Gleichung \Go{or-eq-332-3}{(3)} die zusammengehörigen Werte \(\tau=-1\), \(K=0\) ein, so folgt:
\[c=(\gamma-\beta+\alpha-1)^{2}=256.\]
Damit ist folgendes Ergebnis gewonnen: \emph{Die aufzustellende Resolvente sechsten Grades der Bringschen Gleichung hat als Gleichung mit der Unbekannten \(\tau\) und dem Parameter \(K\) die Gestalt:}
\[\EqKey{or-eq-332-5}\begin{aligned} K:(K-1):1&=(\tau^{2}+6\tau+25)(\tau+1)^{4} \\ &:(\tau^{3}+5\tau^{2}+15\tau-5)^{2} \\ &:256\tau. \end{aligned}\tag{5}\]
In den beiden Ecken \(\zeta=\frac{\pm 3+i}{5\sqrt{2}}\) des \textbf{DB} wird \(K=0\). Die beiden zugehörigen Werte \(\tau\) sind die Wurzeln von \((\tau^{2}+6\tau+25)\):
\[\tau\left(\frac{\pm 3+i}{5\sqrt{2}}\right)=-3\mp 4\Sic{30}i.\tag{6}\]

\Head{\SecKey{1.5-s11}\HeadMark{1.5-h333}{§ 11. Beziehung der Resolvente sechsten Grades zur Bringschen Kurve}§ 11. Beziehung der Resolvente sechsten Grades zur Bringschen Kurve.}
Der durch \(\gamma\equiv 0 \pmod{5}\) erklärte Teiler \(\mathfrak{G}_{20}\) stellt sich bei Gebrauch der quaternären \(z_k\)-Substitutionen durch die 20 Substitutionen dar, die das Koordinatentetraeder in sich transformieren. In den Parametern, \(\lambda\) und \(\mu\) geschrieben, wird die \(\mathfrak{G}_{20}\) aus den beiden Substitutionen \Go{or-eq-320-5}{(5)} und \Go{or-eq-321-7}{(7)} \Go{or-f-FR2-124}{S. 124} ff. erzeugt, die sich bei homogener Schreibweise so darstellen:
\[\EqKey{or-eq-334-1}\left\{\begin{aligned} \lambda_1'&=\varepsilon^{3}\lambda_1, & \lambda_2'&=\varepsilon^{2}\lambda_2, & \mu_1'&=\varepsilon\mu_1, & \mu_2'&=\varepsilon^{4}\mu_2, \\ \lambda_1'&=\mu_1, & \lambda_2'&=\mu_2, & \mu_1'&=\lambda_2, & \mu_2'&=-\lambda_1. \end{aligned}\right.\tag{1}\]
Aus \Go{or-eq-316-6}{(6)} \Go{or-f-FR2-123}{S. 123} geht hervor, daß die gemeinsamen Punkte der Bringschen Kurve und der Koordinatenebenen \(z_k=0\) allein die vier Tetraederecken sind. Die zum ausgewählten Teiler \(\mathfrak{G}_{20}\) gehörende Lösung \(\tau\) der Resolvente sechsten Grades möge insbesondere \(\tau_{\infty}\) heißen, die fünf übrigen aber \(\tau_0\), \(\tau_1\), \(\cdots\), \(\tau_4\). Es gehe \(\tau_{\infty}\) durch die Substitution \(\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix}\) in \(\tau_0\), diese Wurzel aber durch \(\begin{pmatrix} 1, & k\sqrt{2} \\ 0, & 1 \end{pmatrix}\) in \(\tau_k\) über. Die 20 Nullpunkte der Funktion \(\tau_{\infty}\) fallen zu je fünf an vier Stellen der Bringschen Kurve zusammen, die einfach \NFolio{FR2}{130}die vier Ecken des \(z\)-Tetraeders sind. Es handelt sich hierbei um die vier Stellen, die von den Spitzen:
\[\zeta=i\infty,\quad \frac{\sqrt{2}}{5},\quad \frac{3}{5\sqrt{2}},\quad \frac{2\sqrt{2}}{5}\]
des \textbf{DB} der \Go{or-fig-FR2_111.14}{Fig. 14} \Go{or-f-FR2-111}{S. 111} herrühren.

Die Darstellung von \(\tau_{\infty}\) als rationale Funktion auf der Bringschen Kurve ist aus diesen Darlegungen leicht abzuleiten. Die Form:
\[\psi_{\infty}=-5\lambda_1\lambda_2\mu_1\mu_2\tag{2}\]
reproduziert sich gegenüber den Substitutionen \Go{or-eq-334-1}{(1)} bis auf das Vorzeichen. Das Quadrat dieser Form:
\[\psi_{\infty}^{2}=25\lambda_1^{2}\lambda_2^{2}\mu_1^{2}\mu_2^{2}=-25z_1z_2z_3z_4\tag{3}\]
liefert, gleich 0 gesetzt, im \(z_k\)-Raume die vier Ebenen des Koordinatentetraeders, die die Bringsche Kurve in den vier Tetraederecken schneiden. Teilt man \(\psi_{\infty}^{2}\) durch die in \Go{or-eq-317-7}{(7)} \Go{or-f-FR2-123}{S. 123} gegebene biquadratische Form \(X\), deren 24 Nullpunkte auf der Bringschen Kurve die Punkte mit \(K=\infty\) sind, so erhält man eine zur Gruppe \(\mathfrak{G}_{20}\) und damit zum Diskontinuitätsbereiche der \Go{or-fig-FR2_128.17}{Fig. 17} gehörende Funktion, die nur in den beiden Spitzen \(\zeta=i\infty\) und \(\zeta=0\) des \textbf{DB} verschwinden oder unendlich werden kann. Die Anfangsglieder der Potenzreihen von \(\psi_{\infty}^{2}\) und \(X\) sind:
\[\psi_{\infty}^{2}=25\left(\frac{2\pi}{\omega_2}\right)^{8}q^{2}+\cdots,\quad X=\left(\frac{2\pi}{\omega_2}\right)^{8}q+\cdots,\]
so daß der Quotient dieser beiden Formen das Anfangsglied \(25q\) und also in der Spitze \(\zeta=i\infty\) des \textbf{DB} einen einfachen Nullpunkt hat. In der Spitze bei \(\zeta=0\) liegt demnach ein Pol erster Ordnung. Hiernach ist der Quotient bis auf einen konstanten Faktor mit der Funktion \(\tau\) gleich. Dieser Faktor aber ist selbst gleich 1, da man aus der Resolvente \Go{or-eq-332-5}{(5)} für \(\lim\tau=0\) leicht abliest, daß die Reihenentwicklung von \(\tau\) gleichfalls mit \(25q\) beginnt.

Die mit \(\psi_{\infty}\) konjugierten Formen stellen wir dadurch her, daß wir zunächst die zweite Substitution \Go{or-eq-334-1}{(1)} und sodann die Substitution \Go{or-eq-322-11}{(11)} \Go{or-f-FR2-126}{S. 126} ausüben. Dies führe zur Form \(\psi_0\), die dann durch wiederholte Anwendung der ersten Substitution \Go{or-eq-334-1}{(1)} zu den Formen \(\psi_1\), \(\psi_2\), \(\psi_3\), \(\psi_4\) hinführt. \emph{Die sechs konjugierten Formen \(\psi\) sind gegeben durch:}
\[\left\{\begin{gathered} \psi_{\infty}(\lambda, \mu)=-5\lambda_1\lambda_2\mu_1\mu_2, \\ \psi_k=(\varepsilon^{k}\lambda_1^{2}+\lambda_1\lambda_2-\varepsilon^{4k}\lambda_2^{2})(\varepsilon^{2k}\mu_1^{2}+\mu_1\mu_2-\varepsilon^{3k}\mu_2^{2}),\quad k=0, 1, \cdots, 4, \end{gathered}\right.\tag{4}\]
\emph{und in ihnen stellen sich die Wurzeln der Resolvente} \Go{or-eq-332-5}{(5)} \Go{or-f-FR2-129}{S. 129} \emph{so dar:}
\[\tau_{\infty}=\frac{\psi_{\infty}(\lambda, \mu)^{2}}{X(\lambda, \mu)},\quad \tau_k=\frac{\psi_k(\lambda, \mu)^{2}}{X(\lambda, \mu)},\quad k=0, 1, \cdots, 4.\tag{5}\]
Hierdurch sind die Wurzeln der Resolvente als rationale Funktionen auf der durch \Go{or-eq-323-12}{(12)} \Go{or-f-FR2-126}{S. 126} dargestellten Bringschen Kurve gegeben.

\NFolio{FR2}{131}Aus der Resolvente sechsten Grades folgt durch Multiplikation mit \(h_4^{6}\):
\[h_4^{6}(\tau^{3}+5\tau^{2}+15\tau-5)^{2}=256(K-1)h_4^{6}\tau=h_2^{2}h_4^{5}\tau.\]
Setzt man hier für \(h_4\tau=X\tau\) entsprechend den letzten Gleichungen \(\psi^{2}\) ein, so folgt nach Ausziehen der Quadratwurzel:
\[\psi^{6}+5h_4\psi^{4}+15h_4^{2}\psi^{2}-5h_4^{3}=\pm h_2h_4^{2}\psi.\]
Zur Bestimmung des Vorzeichens trage man:
\[\begin{gathered} \psi=-5z_1z_4=-5\left(\frac{2\pi}{\omega_2}\right)^{4}(q-3q^{2}+\cdots), \\ h_2=\left(\frac{2\pi}{\omega_2}\right)^{4}(1-80q+\cdots),\quad h_4=\left(\frac{2\pi}{\omega_2}\right)^{8}(q-8q^{2}+\cdots) \end{gathered}\]
ein, worauf eine in \(q\) identisch bestehende Gleichung entstehen muß. Man findet, daß das obere Zeichen gilt: \emph{Die sechs konjugierten Formen \(\psi\) befriedigen die Gleichung sechsten Grades:}
\[\EqKey{or-eq-337-6}\psi^{6}+5h_4\psi^{4}+15h_4^{2}\psi^{2}-h_2h_4^{2}\psi-5h_4^{3}=0.\tag{6}\]

Legt man zur Darstellung des Galoisschen Körpers der Bringschen Gleichung \Go{or-eq-300-9}{(9)} \Go{or-f-FR2-115}{S. 115} unmittelbar die Wurzeln dieser Gleichung zugrunde, so findet sich aus \Go{or-eq-315-1}{(1)} \Go{or-f-FR2-122}{S. 122}:
\[\begin{gathered} -5\psi_{\infty}=25z_1z_4 \\ =\sum_{\nu}\varphi_{\nu}^{2}-\frac{1-\sqrt{5}}{2}\sum_{\nu}\varphi_{\nu}\varphi_{\nu+1}-\frac{1+\sqrt{5}}{2}\sum_{\nu}\varphi_{\nu}\varphi_{\nu+2}, \end{gathered}\]
wo \(\nu\) die Werte 0, 1, 2, 3, 4 zu durchlaufen hat und die Indizes der \(\varphi\) nötigenfalls \(\mkern-8mu\mon{5}\) zu reduzieren sind. Da nun in der letzten Gleichung rechts die erste Summe verschwindet und die dritte gleich dem negativ genommenen Werte der zweiten ist, so folgt als \emph{Darstellung von \(\psi_{\infty}\) durch die Wurzeln der Bringschen Gleichung} \Go{or-eq-300-9}{(9)} \Go{or-f-FR2-115}{S. 115}:
\[\EqKey{or-eq-338-7}-\sqrt{5}\psi_{\infty}=\varphi_0\varphi_1+\varphi_1\varphi_2+\varphi_2\varphi_3+\varphi_3\varphi_4+\varphi_4\varphi_0.\tag{7}\]
Da das Verhalten der \(\varphi\) gegenüber den erzeugenden Substitutionen der \(\mathfrak{G}_{120}\) bekannt ist, so gewinnt man leicht entsprechende Ausdrücke für die übrigen Wurzeln der Resolvente \Go{or-eq-337-6}{(6)} in den \(\psi\).

Auf Grund der Gleichungen von \Go{or-f-FR2-115}{S. 115} ff. leitet man aus \Go{or-eq-338-7}{(7)} leicht auch noch die \emph{Darstellung der Wurzel \(\tau_{\infty}\) der Resolvente sechsten Grades} \Go{or-eq-332-5}{(5)} \Go{or-f-FR2-129}{S. 129} \emph{als Funktion des Galoisschen Körpers der Gleichung fünften Grades} \Go{or-eq-299-5}{(5)} \Go{or-f-FR2-115}{S. 115} \emph{ab:}
\[1280K\tau_{\infty}=\left(\sum_{\nu}\sigma_{\nu}\sigma_{\nu+1}\sigma_{\nu+2}\right)^{2}.\]
Da die sechs konjugierten Teiler \(\mathfrak{G}_{20}\) als Durchschnitt die \(\mathfrak{G}_{1}\) haben, so ist die Galoissche Gruppe der Resolvente \Go{or-eq-332-5}{(5)} \Go{or-f-FR2-129}{S. 129} mit der \(\mathfrak{G}_{120}\) isomorph; sie ist zugleich die Monodromiegruppe dieser Gleichung.

\NFolio{FR2}{132}\Head{\SecKey{1.5-s12}\HeadMark{1.5-h340}{§ 12. Beziehung der Bringschen Gleichung zur Resolvente fünften Grades der Ikosaedergleichung}§ 12. Beziehung der Bringschen Gleichung zur Resolvente fünften Grades der Ikosaedergleichung.}
Um die Beziehung der Bringschen Gleichung zur Resolvente fünften Grades der Ikosaedergleichung festzustellen, knüpfen wir an die Gleichung \Go{or-eq-299-5}{(5)} \Go{or-f-FR2-115}{S. 115} an und verstehen unter \(\sigma\) die daselbst für den \textbf{DB} der \Go{or-fig-FR2_114.15}{Fig. 15} erklärte einwertige Funktion. Die zugehörige Gruppe \(\mathfrak{G}_{(5)}\) werde vermöge der Transformation \(\omega=\zeta\sqrt{2}\) auf \(\omega\) umgeschrieben. Sie ist alsdann kommensurabel mit der Modulgruppe, und zwar ist der Durchschnitt ein Teiler \(\mathfrak{G}_{(10)}^{(\zeta)}\) des Index 10 der \(\mathfrak{G}^{(\zeta)}\), der als Teiler des Index 2 in der \(\mathfrak{G}_{(5)}\) enthalten ist. Der \textbf{DB} dieser Gruppe \(\mathfrak{G}_{10}^{(\zeta)}\Sic{31}\) ist in \Go{or-fig-FR2_132.18}{Fig. 18} dargestellt, die man von \Go{or-fig-FR2_114.15}{Fig. 15} \Go{or-f-FR2-114}{S. 114} aus leicht verstehen wird. Die Randkurven dieses \textbf{DB} hängen durch die in \Go{or-eq-296-2}{(2)} \Go{or-f-FR2-113}{S. 113} gegebenen Substitutionen \(T_1\), \(T_2\), \(T_3\), \(T_4\) und die etwa \(T_5\) zu nennende Substitution \(\zeta'=\zeta+5\sqrt{2}\) zusammen. Die drei in \Go{or-fig-FR2_132.18}{Fig. 18} angegebenen Substitutionen, die die unteren Randkurven ineinander überführen, sind dann einfach:
\[V_1=T_1\cdot T_2,\quad V_2=T_3\cdot T_1,\quad V_3=T_4\cdot T_5^{-1}\cdot T_4.\tag{1}\]
Auf \(\omega\) umgerechnet liefern sie die Substitutionen:
\[V_1=\begin{pmatrix} 1, & 2 \\ 1, & 3 \end{pmatrix},\quad V_2=\begin{pmatrix} 3, & 2 \\ 1, & 1 \end{pmatrix},\quad V_3=\begin{pmatrix} 5, & 24 \\ 1, & 5 \end{pmatrix},\tag{2}\]
zu denen dann noch für die beiden Geraden des \textbf{DB} die auf \(\omega\) umgeschriebene Substitution \(T_5=\begin{pmatrix} 1, & 10 \\ 0, & 1 \end{pmatrix}\) tritt. Alle vier Substitutionen sind in der Modulgruppe enthalten, so daß wir hier in der Tat den Durchschnitt der \(\mathfrak{G}_{(5)}\) mit der Modulgruppe \(\mathfrak{G}^{(\omega)}\) vor uns haben.

\Figs{\OneFig{FR2_132.18}{18}}
Die Zuordnung der Randkurven zeigt unmittelbar, daß der \textbf{DB} der \Go{or-fig-FR2_132.18}{Fig. 18} durch \(\sigma\) auf eine zweiblätterige Fläche \emph{des Geschlechts \(p=1\)} über der \(\sigma\)-Ebene abgebildet wird. Man erkennt auch sofort, daß die vier Verzweigungspunkte dieser Fläche von den drei Polen der Substitutionen \(T_1\), \(T_2\), \(T_3\) und den beiden bezüglich der \(\mathfrak{G}_{(5)}\) äquivalenten Ecken \(\omega=\pm 5+i\) herrühren. Zufolge \Go{or-eq-299-5}{(5)} \Go{or-f-FR2-115}{S. 115} liegen sie also in den drei Nullpunkten der ganzen Funktion \((\sigma^{3}+3\sigma^{2}+8\sigma+16)\) und bei \(\sigma=5\). Auf Grund bekannter Sätze notieren wir sogleich das Ergebnis: \emph{Zur} \NFolio{FR2}{133}\emph{Darstellung der Funktionen der Gruppe \(\mathfrak{G}_{(10)}\) hat man zu \(\sigma\) die folgende Quadratwurzel zu adjungieren:}
\[\EqKey{or-eq-343-3}\sqrt{(\sigma-5)(\sigma^{3}+3\sigma^{2}+8\sigma+16)}.\tag{3}\]

Die Gruppe \(\mathfrak{G}_{(10)}^{(\zeta)}\) hat als Teiler der Modulgruppe \(\mathfrak{G}^{(\omega)}\) den Index 15 und ist also durch \(\mathfrak{G}_{(15)}^{(\omega)}\) zu bezeichnen. Lagert man nämlich den Bereich der \Go{or-fig-FR2_132.18}{Fig. 18} in das Dreiecksnetz der \(\mathfrak{G}^{(\omega)}\), so gelangt man zu dem aus 15 Dreieckspaaren zusammengesetzten \textbf{DB} der \Go{or-fig-FR2_133.19}{Fig. 19}. Es ist nun die \(\mathfrak{G}_{(15)}^{(\omega)}\) ein Teiler des Index 3 in einer von jenen fünf konjugiertem\Sic{32} Kongruenzgruppen fünfter Stufe innerhalb der Modulgruppe, die die Resolvente fünften Grades der Ikosaedergleichung:
\[\EqKey{or-eq-344-4}\begin{aligned} J:(J-1):1&=(v^{2}-11v+64)(v-3)^{3} \\ &:v(v^{2}-10v+45)^{2} \\ &:-1728 \end{aligned}\tag{4}\]
liefern\Fn{Es handelt sich um die Gleichung \Go{or-eq-169-6}{(6)} \Go{or-f-FR2-61}{S. 61}. Die damalige Größe \(Z\) ist als Funktion von \(\omega\) die Modulfunktion erster Stufe \(J(\omega)\), die Unbekannte \(\zeta\) der Gleichung werde als Modulfunktion durch \(v(\omega)\) bezeichnet.}. Wir suchen nun eine bestimmte unter den fünf Wurzeln dieser Gleichung als Funktion \(v(\omega)\) von \(\omega\) aus, indem wir den auf der ikosaedrisch geteilten Kugel gelegenen Bereich der \Go{or-fig-FR2_059.7}{Fig. 7} \Go{or-f-FR2-59}{S. 59} auf den in \Go{or-fig-FR2_133.20}{Fig. 20} dargestellten \textbf{DB} einer der fünf konjugierten Kongruenzgruppen \(\mathfrak{G}_{(5)}^{(\omega)}\) übertragen. Die in der \Go{or-fig-FR2_133.20}{Fig. 20} mit \(U_1\), \(U_2\), \(U_3\) bezeichneten Substitutionen sind:
\[\left\{\begin{gathered} U_1=\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix},\quad U_2=\begin{pmatrix} -1, & -3 \\ 1, & 2 \end{pmatrix}, \\ U_3=\begin{pmatrix} 2, & -3 \\ 1, & -1 \end{pmatrix}, \end{gathered}\right.\tag{5}\]
zu denen dann noch die in der Figur nicht näher angegebene Substitution \(U_4=\begin{pmatrix} 1, & 5 \\ 0, & 1 \end{pmatrix}\) tritt. Man zeigt sofort das Bestehen der Gleichungen:
\[V_1=U_1\cdot U_2,\quad V_2=U_3\cdot U_1,\quad V_3=U_4\cdot U_1\cdot U_4,\quad T_5=U_4^{2},\tag{6}\]
die die Gruppe \(\mathfrak{G}_{(15)}^{(\omega)}\) in der Tat als Teiler der \(\mathfrak{G}_{(5)}^{(\omega)}\) charakterisieren.

\Figs{\OneFig{FR2_133.19}{19}}
\Figs{\OneFig{FR2_133.20}{20}}
\NFolio{FR2}{134}Wir haben nun in \(v\) eine dreiwertige und in \(\sigma\) eine zweiwertige Funktion der Gruppe \(\mathfrak{G}_{(15)}^{(\omega)}\), so daß zwischen \(v\) und \(\sigma\) eine algebraische Relation bestehen muß, in der \(v\) auf den zweiten und \(\sigma\) auf den dritten Grad ansteigt. Zur Aufstellung dieser Relation benutzen wir zunächst die Tatsache, daß \(v\) und \(\sigma\) nur zugleich unendlich werden, nämlich in den Spitzen des \textbf{DB}. Schreiben wir die Relation als kubische Gleichung für \(\sigma\), so ist der Koeffizient des Gliedes mit \(\sigma^{3}\) konstant und kann gleich 1 genommen werden. Ebenso ist, wenn wir die Relation als quadratische Gleichung für \(v\) schreiben, der Koeffizient des höchsten Gliedes konstant. Weiter benutze man die Tatsache, daß die beiden Stellen mit \(\sigma=0\) von den Punkten \(\omega=\pm 1+i\), \(\omega=\pm 2+i\) herrühren, denen die beiden Nullpunkte der Funktion \((v^{2}-10v+45)\) entsprechen. Diese Angaben liefern den Ansatz:
\[\EqKey{or-eq-347-7}\sigma^{3}+(\alpha v+\beta)\sigma^{2}+(av+b)\sigma+c(v^{2}-10v+45)=0.\tag{7}\]

Zur Bestimmung der fünf noch unbekannten Koeffizienten setze man die Reihenentwicklungen:
\[\EqKey{or-eq-348-8}\left\{\begin{aligned} \sigma&=-q^{-\frac{1}{5}}+1-2q^{\frac{1}{5}}+4q^{\frac{2}{5}}-7q^{\frac{3}{5}}-12q^{\frac{4}{5}}+*-4q^{\frac{6}{5}}+\cdots, \\ v&=-q^{-\frac{2}{5}}+4+6q^{\frac{2}{5}}-20q^{\frac{4}{5}}+\cdots \end{aligned}\right.\tag{8}\]
ein, deren erste aus \Go{or-eq-305-3}{(3)} \Go{or-f-FR2-118}{S. 118} bekannt ist. Die Reihe für \(v\) muß nach Potenzen von \(q^{\frac{2}{5}}\) fortschreiten und mit der \((-1)^{\text{ten}}\) Potenz beginnen. Man setze sie mit unbestimmten Koeffizienten an, trage sie in \Go{or-eq-344-4}{(4)} ein und fordere, daß die Reihe für \(J(\omega)\) gewonnen wird [vgl. \Go{or-eq-235-18}{(18)} \Go{or-f-FR2-89}{S. 89}]. So gewinnt man die in \Go{or-eq-348-8}{(8)} angegebenen Anfangsglieder. Trägt man die Reihen \Go{or-eq-348-8}{(8)} in \Go{or-eq-347-7}{(7)} ein und ordnet nach ansteigenden Potenzen von \(q^{\frac{1}{5}}\), so muß, da eine in \(\omega\) identische Gleichung vorliegt, der Koeffizient jeder Potenz verschwinden. Hieraus ergeben sich lineare Gleichungen zur Bestimmung der unbekannten Koeffizienten \(\alpha\), \(\beta\), \(a\), \(b\), \(c\). Man gelangt zu folgendem Ergebnis: \emph{Zwischen den ausgesuchten Wurzeln \(\sigma\) und \(v\) unserer beiden Gleichungen fünften Grades besteht die Relation:}
\[\EqKey{or-eq-348-9}\sigma^{3}-(v-1)\sigma^{2}+(3v-21)\sigma-(v^{2}-10v+45)=0,\tag{9}\]
\emph{oder bei Anordnung nach Potenzen von \(v\):}
\[\EqKey{or-eq-348-10}v^{2}+(\sigma^{2}-3\sigma-10)v-(\sigma^{3}+\sigma^{2}-21\sigma-45)=0.\tag{10}\]
Eine Bestätigung des Ergebnisses entnehmen wir aus dem Umstand, daß von den drei Stellen mit \(v=0\) eine bei \(\omega=\pm 5+i\) liegt, wo \(\sigma=5\) gilt, während die beiden anderen bei \(\omega=i\) zusammenfallen. Der kubische Ausdruck in der letzten Klammer der Gleichung \Go{or-eq-348-10}{(10)} muß also das Produkt von \((\sigma-5)\) mit einem Quadrat sein. In der Tat gilt:
\[\sigma^{3}+\sigma^{2}-21\sigma-45=(\sigma-5)(\sigma+3)^{2}.\] \NFolio{FR2}{135}Eine weitere Bestätigung liefert die Lösung der Gleichung \Go{or-eq-348-10}{(10)} nach \(v\), bei der sich die Irrationalität \Go{or-eq-343-3}{(3)} einfinden muß. Man erhält wirklich:
\[\EqKey{or-eq-348-11}2v=-\sigma^{2}+3\sigma+10\pm\sqrt{(\sigma-5)(\sigma^{3}+3\sigma^{2}+8\sigma+16)}.\tag{11}\]
\emph{Die Transformation} \Go{or-eq-348-11}{(11)} \emph{führt die mit der Bringschen Gleichung nahe verwandte Gleichung} \Go{or-eq-299-5}{(5)} \Go{or-f-FR2-115}{S. 115} \emph{in die Resolvente fünften Grades} \Go{or-eq-344-4}{(4)} \emph{der Ikosaedergleichung über, wobei die beiden „Parameter“ \(K\) und \(J\) der Gleichungen durch die Relation} \Go{or-eq-281-17}{(17)} \Go{or-f-FR2-107}{S. 107} \emph{verknüpft sind, die nach \(J\) aufgelöst so lautet:}
\[\EqKey{or-eq-348-12}3^{3}J=(2^{9}K^{2}-2\cdot 3^{2}\cdot 23K+3^{3})\pm(2^{9}K-2\cdot 3^{4})\sqrt{K(K-1)}.\tag{12}\]

Die direkte Bestätigung dieser Angabe kann man auch in der Art vornehmen, daß man in \Go{or-eq-348-12}{(12)} rechts der Gleichung \Go{or-eq-299-5}{(5)} \Go{or-f-FR2-115}{S. 115} entsprechend:
\[K=-\frac{1}{256}(\sigma^{5}-5\sigma^{4})\]
einträgt. Das Ergebnis läßt sich dann nach der nötigen Zwischenrechnung in:
\[-2^{5}\cdot 1728J=((2v)^{2}-22(2v)+256)(2v-6)^{3}\]
umformen, unter \(2v\) den Ausdruck \Go{or-eq-348-11}{(11)} in \(\sigma\) verstanden. Damit ist aber die Gleichung \Go{or-eq-344-4}{(4)} erreicht.

\Head{\SecKey{1.5-s13}\HeadMark{1.5-h350}{§ 13. Beziehung zwischen den beiden Resolventen sechsten Grades}§ 13. Beziehung zwischen den beiden Resolventen sechsten Grades.}
Es möge auch noch kurz die entsprechende Entwicklung für die Resolvente sechsten Grades \Go{or-eq-332-5}{(5)} \Go{or-f-FR2-129}{S. 129} der Bringschen Gleichung und die Resolvente gleichen Grades \Go{or-eq-188-3}{(3)} \Go{or-f-FR2-69}{S. 69} der Ikosaedergleichung angegeben werden. Schreibt man die in der letzten Gleichung auftretenden Größen \(Z\) und \(\xi\) als Modulfunktionen \(J(\omega)\) und \(w(\omega)\), so lautet die fragliche Resolvente:
\[\EqKey{or-eq-351-1}\begin{aligned} J:(J-1):1&=(w^{2}-10w+5)^{3} \\ &:(w^{2}-22w+125)(w^{2}-4w-1)^{2} \\ &:-1728w. \end{aligned}\tag{1}\]

Der Aufstellung der Gleichung \Go{or-eq-332-5}{(5)} \Go{or-f-FR2-129}{S. 129} lag ein Teiler \(\mathfrak{G}_{(6)}^{(\zeta)}\) des Index 6 der Gruppe \(\mathfrak{G}^{(\zeta)}\) zugrunde, dessen \textbf{DB} in \Go{or-fig-FR2_128.17}{Fig. 17} \Go{or-f-FR2-128}{S. 128} dargestellt war. Die in jener Figur durch die Bezeichnungen \(U_1\), \(U_2\), \(\cdots\) charakterisierten Substitutionen der \(\mathfrak{G}_{(6)}^{(\zeta)}\) sind
\[U_1=\begin{pmatrix} 1, & 0 \\ -5\sqrt{2}, & 1 \end{pmatrix},\quad U_2=\begin{pmatrix} \sqrt{2}, & -1 \\ 5, & -2\sqrt{2} \end{pmatrix},\quad U_3=\begin{pmatrix} 2\sqrt{2}, & 1 \\ -5, & -\sqrt{2} \end{pmatrix},\quad U_4=\begin{pmatrix} 1, & \sqrt{2} \\ 0, & 1 \end{pmatrix}.\]
Die \(\mathfrak{G}_{(6)}^{(\zeta)}\) enthält \(\zeta\)-Substitutionen beider Typen (vgl. \Go{or-f-FR2-100}{S. 100}). Ihre Substitutionen des zweiten Typus \Go{or-eq-267-1}{(1)} \Go{or-f-FR2-100}{S. 100} liefern einen Normalteiler des \NFolio{FR2}{136}Index 2, der also als Teiler der \(\mathfrak{G}^{(\zeta)}\) durch \(\mathfrak{G}_{(12)}^{(\zeta)}\) zu bezeichnen ist. Seinen \textbf{DB} gibt \Go{or-fig-FR2_136.21}{Fig. 21}. Die durch die Pfeile näher bezeichneten Substitutionen \(V_1\), \(V_2\), \(\cdots\) sind:
\[\begin{gathered} V_1=U_1=\begin{pmatrix} 1, & 0 \\ -5\sqrt{2}, & 1 \end{pmatrix},\quad V_2=U_2^{2}=\begin{pmatrix} 3, & -\sqrt{2} \\ 5\sqrt{2}, & -3 \end{pmatrix}, \\ V_3=U_3^{2}=\begin{pmatrix} 3, & \sqrt{2} \\ -5\sqrt{2}, & -3 \end{pmatrix},\quad V_4=U_2\cdot U_3=\begin{pmatrix} 9, & 2\sqrt{2} \\ 20\sqrt{2}, & 9 \end{pmatrix}, \\ V_5=U_4=\begin{pmatrix} 1, & \sqrt{2} \\ 0, & 1 \end{pmatrix}. \end{gathered}\]
Auf \(\omega\) umgerechnet haben wir hier die Substitutionen:
\[\begin{gathered} V_1=\begin{pmatrix} 1, & 0 \\ -5, & 1 \end{pmatrix},\quad V_2=\begin{pmatrix} 3, & -2 \\ 5, & -3 \end{pmatrix},\quad V_3=\begin{pmatrix} 3, & 2 \\ -5, & -3 \end{pmatrix}, \\ V_4=\begin{pmatrix} 9, & 4 \\ 20, & 9 \end{pmatrix},\quad V_5=\begin{pmatrix} 1, & 2 \\ 0, & 1 \end{pmatrix}. \end{gathered}\]
In dieser Gestalt liefert die \(\mathfrak{G}_{(12)}^{(\zeta)}\) den Durchschnitt der \(\mathfrak{G}_{(6)}^{(\zeta)}\) mit der Modulgruppe \(\mathfrak{G}^{(\omega)}\) und ist als deren Teiler \(\mathfrak{G}_{(18)}^{(\omega)}\) zu nennen. Die Eintragung des Dreiecksnetzes der \(\mathfrak{G}^{(\omega)}\) liefert den in \Go{or-fig-FR2_137.22}{Fig. 22} dargestellten \textbf{DB} der \(\mathfrak{G}_{(18)}^{(\omega)}\). Sie ist zugleich ein Teiler des Index 3 der durch \(\gamma\equiv 0 \pmod{5}\) charakterisierten Kongruenzgruppe fünfter Stufe, zu der die Resolvente \Go{or-eq-351-1}{(1)} der Ikosaedergleichung gehört.

\Figs{\OneFig{FR2_136.21}{21}}
Die zu den hier bevorzugten Gruppen gehörenden Wurzeln \(\tau\) und \(w\) der beiden Resolventen sind als Funktionen der \(\mathfrak{G}_{(18)}^{(\omega)}\) zwei- bzw. dreiwertig und sind deshalb wieder durch eine algebraische Relation verbunden, in der \(\tau\) auf den dritten und \(w\) auf den zweiten Grad ansteigt. Hier genügen bereits die Anfangsglieder der Reihenentwicklungen und die Betrachtung der Werteverteilung unserer Funktionen im \textbf{DB} zur Gewinnung \NFolio{FR2}{137}der Relation. Wir notieren sogleich das Resultat: \emph{Die beiden ausgewählten Wurzeln \(\tau\) und \(w\) der Gleichungen sechsten Grades sind durch die Relation dritten Grades:}
\[\EqKey{or-eq-354-2}\tau^{3}+\tau^{2}w+5\tau w+w^{2}=0\tag{2}\]
\emph{aneinander gebunden.}

Die Verhältnisse gestalten sich hier deshalb besonders einfach, weil der \textbf{DB} der \Go{or-fig-FR2_137.22}{Fig. 22}, wie man sieht \emph{das Geschlecht \(p=0\)} hat. In der Tat haben wir auch in \Go{or-eq-354-2}{(2)} eine Relation des Geschlechtes 0. Deuten wir \(\tau\) und \(w\) als rechtwinklige Koordinaten, so liefert die Gleichung \Go{or-eq-354-2}{(2)} eine \emph{ebene Kurve dritten Grades mit einem Doppelpunkt} im Nullpunkt. Bekanntlich gewinnt man in diesem Falle eine \emph{einwertige} Funktion \(\lambda\) mittels der Gleichung:
\[\EqKey{or-eq-355-3}w+\lambda\tau=0,\tag{3}\]
d. h. geometrisch gesprochen, indem man die Kurve dritten Grades mit dem Geradenbüschel durch den Doppelpunkt schneidet. In \(\lambda\) müssen dann \(w\) und \(\tau\) rational darstellbar sein. In der Tat findet man aus \Go{or-eq-354-2}{(2)} und \Go{or-eq-355-3}{(3)} sofort:
\[\EqKey{or-eq-355-4}w=-\frac{\lambda^{2}(\lambda-5)}{\lambda-1},\quad \tau=\frac{\lambda(\lambda-5)}{\lambda-1}.\tag{4}\]

\Figs{\OneFig{FR2_137.22}{22}}
Für die Überführung der einen Gleichung sechsten Grades in die andere vermöge der durch \Go{or-eq-354-2}{(2)} gegebenen Transformation bedient man sich zweckmäßig der Vermittlung der Größe \(\lambda\), während man andererseits zwischen \(J\) und \(K\) die \Go{or-f-FR2-103}{S. 103} eingeführte Funktion \(Q=\frac{k'^{4}}{2k^{2}}\Sic{33}\) einschaltet, in der sich \(J\) und \(K\) nach \Go{or-f-FR2-106}{S. 106} ff. so darstellen:
\[\EqKey{or-eq-357-5}J=\frac{(4Q+1)^{3}}{27Q},\quad K=\frac{(Q+1)^{2}}{4Q}.\tag{5}\] \NFolio{FR2}{138}Man kann dann nämlich die leicht feststellbare Darstellung sechsten Grades von \(Q\) in \(\lambda\):
\[\EqKey{or-eq-357-6}Q:(Q+1):1=(\lambda-1)^{5}(\lambda-5):(\lambda^{2}-2\lambda+5)(\lambda^{2}-4\lambda-1)^{2}:64\lambda\tag{6}\]
als Ausgangspunkt nehmen und aus ihr auf Grund von \Go{or-eq-355-4}{(4)} und \Go{or-eq-357-5}{(5)} die beiden Gleichungen sechsten Grades herstellen. Erstlich folgt aus \Go{or-eq-357-6}{(6)} und \Go{or-eq-355-4}{(4)}:
\[\begin{gathered} 16\lambda(4Q+1)=(\lambda-1)^{5}(\lambda-5)+16\lambda \\ =\lambda^{4}(\lambda-5)^{2}+10\lambda^{2}(\lambda-5)(\lambda-1)+5(\lambda-1)^{2}, \\ 16\lambda(4Q+1)=(w^{2}-10w+5)(\lambda-1)^{2}, \\ (16\lambda)^{3}\cdot 27Q=64\cdot 27\lambda^{2}(\lambda-1)^{5}(\lambda-5)=-1728w(\lambda-1)^{6}, \end{gathered}\]
womit durch Vermittlung der ersten Gleichung \Go{or-eq-357-5}{(5)} die Resolvente \Go{or-eq-351-1}{(1)} erreicht ist. Weiter folgt aus der zweiten Gleichung \Go{or-eq-355-4}{(4)}:
\[\begin{gathered} (\tau^{2}+6\tau+25)(\lambda-1)^{2}=(\lambda^{2}-2\lambda+5)^{2}, \\ (\tau+1)(\lambda-1)=\lambda^{2}-4\lambda-1, \end{gathered}\]
woraus man auf Grund von \Go{or-eq-357-6}{(6)} weiter entnimmt:
\[(64\lambda)^{2}(Q+1)^{2}=(\tau^{2}+6\tau+25)(\tau+1)^{4}(\lambda-1)^{6}.\]
Teilt man diese Gleichung durch die wieder aus \Go{or-eq-357-6}{(6)} und \Go{or-eq-355-4}{(4)} folgende Gleichung:
\[(64\lambda)^{2}4Q=256\tau(\lambda-1)^{6},\]
so gelangt man zufolge der zweiten Gleichung \Go{or-eq-357-5}{(5)} zur Resolvente sechsten Grades der Bringschen Gleichung.

\selectlanguage{german}\frenchspacing
\UnitStart{1.6}{PART ONE, CHAPTER 6}{1.6. Allgemeine Gleichung fünften Grades}
\Source{Braunschweig: Vieweg, 1926, pp.~138--181}
\PaperTitle{Sechstes Kapitel.\NL Allgemeine Gleichung fünften Grades.}
\Head{\SecKey{1.6-s1}\HeadMark{1.6-h358}{§ 1. Allgemeine Gleichung und Hauptgleichung fünften Grades}§ 1. Allgemeine Gleichung und Hauptgleichung fünften Grades.}
Nach \GoV{I}{or-f-FR1-391}{I, 391} ist das Ergebnis der Galoisschen Theorie für die allgemeine Gleichung fünften Grades in dem einfachen Satze enthalten, daß bei Zugrundelegung des Funktionenkörpers, der aus dem rationalen Körper durch Adjunktion der Gleichungskoeffizienten entsteht, die Galoissche Gruppe der Gleichung die symmetrische Permutationsgruppe \(\mathfrak{G}_{120}\) ist, daß jedoch nach Adjunktion der Quadratwurzel der Diskriminante die Galoissche Gruppe sich auf die alternierende \(\mathfrak{G}_{60}\) reduziert. Es ist aber hiermit das Interesse an der allgemeinen Gleichung fünften Grades keineswegs erschöpft. Wir haben in den vorangegangenen Kapiteln eine ganze Reihe von Gleichungen fünften Grades betrachtet, sowie ihre Beziehungen zueinander und zu ihren wichtigsten Resolventen untersucht. Das gemeinsame Kennzeichen aller dieser Gleichungen war, \emph{daß sie je} \NFolio{FR2}{139}\emph{nur einen einzigen willkürlich wählbaren Parameter enthalten.} Die allgemeine Gleichung fünften Grades hat, selbst wenn wir den Koeffizienten des höchsten Gliedes gleich 1 nehmen und vermittelst der Transformation \GoV{I}{or-eq-473-1}{(1)} in \GoV{I}{or-f-FR1-165}{I, 165} den Koeffizienten des zweiten Gliedes verschwinden lassen, immer noch \emph{vier willkürliche Parameter.} Wird es vielleicht möglich sein, die Anzahl dieser Parameter durch Tschirnhaustransformation weiter zu reduzieren und schließlich sogar die allgemeine Gleichung auf die behandelten und durch transzendente Prozesse gelösten Gleichungen der vorigen Kapitel zurückzuführen?

Wir schreiben die allgemeine Gleichung fünften Grades mit Binomialkoeffizienten:
\[\EqKey{or-eq-360-1}x^{5}+10ax^{3}+10bx^{2}+5c\Sic{34}+d=0,\tag{1}\]
wobei der Koeffizient des höchsten Gliedes gleich 1 genommen ist und das zweite Glied durch die eben schon genannte Transformation zum Ausfall gebracht wurde. Die Koeffizienten \(a\), \(b\), \(c\), \(d\) gelten als willkürlich wählbare Parameter. Wir nehmen die \Go{or-f-FR2-121}{S. 121} bereits in Benutzung genommene, von \Sp{Klein} eingeführte geometrische Deutung der fünf an die Bedingung:
\[x_0+x_1+x_2+x_3+x_4=0\tag{2}\]
gebundenen Wurzeln \(x_k\) von \Go{or-eq-360-1}{(1)} als homogene Pentaederkoordinaten des Raumes \(\mathbf{R}_{3}\) von drei Dimensionen wieder auf. Die \(x_k\) sind algebraische Funktionen der vier Parameter \(a\), \(b\), \(c\), \(d\). Dem einzelnen System von Werten dieser Parameter gehört alsdann ein bestimmter Punkt \(x_k=\alpha_k\) des \(\mathbf{R}_{3}\) zu oder vielmehr, da die Reihenfolge der Wurzeln irgendwie abgeändert werden mag, ein System von 120 Punkten des \(\mathbf{R}_{3}\), die durch die 120 Vertauschungen der \(\alpha_k\), also durch 120 eine \(\mathfrak{G}_{120}\) bildende Kollineationen des \(\mathbf{R}_{3}\) ineinander übergehen\Fn{Vgl. hier überall „Ikos.“, S. 162 ff.}.

Ist insbesondere auch noch der Koeffizient \(a\) gleich 0, so liegen diese 120 Punkte auf der durch die Gleichung:
\[x_0^{2}+x_1^{2}+x_2^{2}+x_3^{2}+x_4^{2}=0\tag{3}\]
gegebenen Fläche zweiten Grades, die \Sp{Klein} als „\emph{Hauptfläche}“ bezeichnet, und die durch die 120 Kollineationen in sich transformiert wird. Entsprechend heißt eine Gleichung fünften Grades \Go{or-eq-360-1}{(1)} mit verschwindendem \(a\) eine \emph{Hauptgleichung} fünften Grades.

Es wird sich nun zunächst darum handeln, die allgemeine Gleichung \Go{or-eq-360-1}{(1)} in eine Hauptgleichung zu transformieren. Damit in der transformierten Gleichung sich nicht wieder ein Glied mit der vierten Potenz der Unbekannten einfindet, hat man die Tschirnhaustransformation nach \GoV{I}{or-f-FR1-167}{I, 167} in der Gestalt:
\[x'=t_3F_0(x)+t_2F_1(x)+t_1F_2(x)+t_0F_3(x)\tag{4}\] \NFolio{FR2}{140}anzusetzen, wo die Bedeutung der \(F_0(x)\), \(F_1(x)\), \(\cdots\) aus \GoV{I}{or-eq-475-6}{(6)} in \GoV{I}{or-f-FR1-167}{I, 167} hervorgeht. Um zu einer Hauptgleichung zu gelangen, muß nach \GoV{I}{or-f-FR1-180}{I, 180} die Bézoutiante verschwinden. Das ergibt eine quadratische Gleichung für die \(t\). Von diesen vier Größen können dabei noch drei willkürlich, jedoch nicht durchweg verschwindend gewählt werden, woraus alsdann die vierte Größe noch wunschgemäß aus einer quadratischen Gleichung bestimmbar ist. Da nun die \(F_0(x)\), \(F_1(x)\), \(\cdots\) Funktionen steigender Grade sind, so wird man die einfachsten Verhältnisse erzielen, wenn man \(t_0=0\), \(t_1=0\) setzt und \(t_2\) gleich einer von 0 verschiedenen Konstanten, etwa gleich dem Koeffizienten \(10a\) wählt. Schreiben wir also:
\[\alpha_k'=t_3F_0(\alpha_k)+10aF_1(\alpha_k)\]
oder ausführlich:
\[\EqKey{or-eq-362-5}\alpha_k'=t_3\alpha_k+10a(\alpha_k^{2}+4a),\quad k=0, 1, \cdots, 4,\tag{5}\]
so beschreibt, geometrisch gesprochen, der Punkt \(\alpha_k'\) bei gegebenem Punkte \(\alpha_k\) und noch willkürlichem \(t_3\) eine durch den Punkt \(\alpha_k\) laufende Gerade, die die Hauptfläche in zwei Punkten schneidet. Sie entsprechen den beiden Werten \(t_3\), die durch Lösung der vorhin genannten Gleichung zweiten Grades für die \(t\) gewonnen werden.

Die zu lösende Gleichung zweiten Grades ist nun:
\[\sum_{k=1}^{5}\Sic{35}(t_3\alpha_k+10a(\alpha_k^{2}+4a))^{2}=0\]
oder, wenn wir links die Quadrate entwickeln und die Potenzsummen der \(\alpha_k\) durch die Koeffizienten der Gleichung \Go{or-eq-360-1}{(1)} nach \GoV{I}{or-f-FR1-102}{I, 102} ausdrücken, sowie den überflüssigen Faktor \(-20a\) fortheben:
\[t^{2}+30bt+100a(c-6a^{2})=0.\tag{6}\]
Die beiden Lösungen, unter denen \(t\) frei wählbar ist, sind:
\[\EqKey{or-eq-363-7}t=-15b\pm 5\sqrt{24a^{3}-4ac+9b^{2}}.\tag{7}\]
Der Radikand der hier auftretenden Quadratwurzel ist bei unabhängigen Variablen \(a\), \(b\), \(c\) nicht das Quadrat eines rationalen Ausdrucks dieser Größen. Wir haben also das folgende Ergebnis gewonnen: \emph{Die allgemeine Gleichung fünften Grades} \Go{or-eq-360-1}{(1)} \emph{ist nach Adjunktion der Irrationalität:}
\[\EqKey{or-eq-363-8}\sqrt{24a^{3}-4ac+9b^{2}}\tag{8}\]
\emph{zum Körper \((\mathfrak{R},\penalty300  a,\penalty300  b,\penalty300  c)\) mittels der Tschirnhaustransformation:}
\[x'=tx+10a(x^{2}+4a),\tag{9}\]
\emph{unter \(t\) eine der Größen} \Go{or-eq-363-7}{(7)} \emph{verstanden, in eine Hauptgleichung:}
\[\EqKey{or-eq-363-10}x'^{5}+10b'x'^{2}+5c'x'+d'=0\tag{10}\]
\emph{überführbar.}

Es ist leicht zu zeigen, \emph{daß die Quadratwurzel} \Go{or-eq-363-8}{(8)} \emph{eine „akzessorische“ Irrationalität der Gleichung} \Go{or-eq-360-1}{(1)} \emph{ist} (vgl. \GoV{I}{or-f-FR1-380}{I, 380}). Anderenfalls wäre sie \NFolio{FR2}{141}eine rationale Funktion der Wurzeln \(\alpha\) und müßte als solche, da sie gegenüber den Permutationen der Wurzeln sich, abgesehen vom Vorzeichen, reproduziert, zu einem Normalteiler der \(\mathfrak{G}_{120}\) gehören. Der einzige solche Teiler aber ist die alternierende \(\mathfrak{G}_{60}\), und also würde die Wurzel \Go{or-eq-363-8}{(8)} durch die Koeffizienten und die Quadratwurzel der Diskriminante rational darstellbar sein, und zwar insbesondere das Produkt der Wurzel der Diskriminante mit einer rationalen Funktion der Koeffizienten darstellen. Bei der Bauart der Wurzel \Go{or-eq-363-8}{(8)} ist dies ausgeschlossen, wie ein Vergleich mit der in \Go{or-1.6-s2}{§ 2} anzugebenden Diskriminante der Hauptgleichung lehrt.

Übrigens folgt aus \Go{or-eq-362-5}{(5)}:
\[\prod_{i<k}(\alpha_i'-\alpha_k')=\prod_{i<k}(\alpha_i-\alpha_k)\cdot\prod_{i<k}(t+10a(\alpha_i+\alpha_k)),\]
wo das zweite Produkt rechter Hand eine \emph{symmetrische} Funktion der Wurzeln ist. Hieraus ergibt sich der Satz: \emph{Die Quadratwurzel der Diskriminante der Hauptgleichung} \Go{or-eq-363-10}{(10)} \emph{ist, abgesehen von einem Faktor, der eine Funktion des Körpers \((\mathfrak{R},\penalty300  a,\penalty300  b,\penalty300  c,\penalty300  \sqrt{24a^{3}-4ac+9b^{2}})\) ist, gleich der Quadratwurzel der Diskriminante der ursprünglichen Gleichung} \Go{or-eq-360-1}{(1)}. Dies ist mit der Gleichung \GoV{I}{or-eq-489-37}{(37)} in \GoV{I}{or-f-FR1-172}{I, 172} in Übereinstimmung.

\Head{\SecKey{1.6-s2}\HeadMark{1.6-h366}{§ 2. Zwei Scharen von Hauptgleichungen als Resolventen}§ 2. Zwei Scharen von Hauptgleichungen als Resolventen.}
Die erhaltene Hauptgleichung fünften Grades schreiben wir unter Fortlassung der oberen Indizes:
\[\EqKey{or-eq-367-1}x^{5}+10bx^{2}+5cx+d=0,\tag{1}\]
die zugehörigen Funktionen \(F_k(x)\) sind:
\[\left\{\begin{aligned} F_0(x)&=x, \\ F_1(x)&=x^{2}, \\ F_2(x)&=x^{3}+6b, \\ F_3(x)&=x^{4}+10bx+4c. \end{aligned}\right.\tag{2}\]
Wir fragen jetzt, ob es möglich ist, eine weitere Tschirnhaustransformation:
\[\EqKey{or-eq-367-3}x'=t_3F_0(x)+t_2F_1(x)+t_1F_2(x)+t_0F_3(x)\tag{3}\]
in der Art auszuüben, daß die transformierte Gleichung eine Hauptgleichung bleibt. Die Bézoutiante liefert nach \GoV{I}{or-f-FR1-180}{I, 180} den mit \(-2\) multiplizierten Koeffizienten \(10a'\) der dritten Potenz der Unbekannten in der transformierten Gleichung:
\[\EqKey{or-eq-367-4}-20a'=\sum_{i, k}B_{ik}t_it_k,\quad i, k=0, 1, 2, 3,\tag{4}\]
wobei \(B_{ik}=B_{ki}\) gegeben ist durch:
\[B_{ik}=\sum_{l}F_{3-i}(\alpha_l)F_{3-k}(\alpha_l),\quad l=0, 1, \cdots, 4,\tag{5}\] \NFolio{FR2}{142}unter \(\alpha_0\), \(\alpha_1\), \(\cdots\), \(\alpha_4\) die Lösungen der Gleichung \Go{or-eq-367-1}{(1)} verstanden. Als symmetrische Funktionen dieser Wurzeln drücken sich die \(B_{ik}\) rational in den Koeffizienten \(b\), \(c\), \(d\) der Gleichung \Go{or-eq-367-1}{(1)} aus:
\[\EqKey{or-eq-367-6}\left\{\begin{aligned} &B_{00}=20(c^{2}-bd), & &B_{01}=30bc,\quad B_{02}=B_{33}=0, \\ &B_{03}=B_{12}=-5d, & &B_{11}=120b^{2}, \\ &B_{13}=B_{22}=-20c, & &B_{23}=-30b, \end{aligned}\right.\tag{6}\]
so daß wir aus \Go{or-eq-367-4}{(4)} für \(2a'\) gewinnen:
\[\left\{\begin{gathered} 2a'=2(bd-c^{2})t_0^{2}-12b^{2}t_1^{2}+2c(t_2^{2}+2t_1t_3)-6bct_0t_1 \\ +d(t_0t_3+t_1t_2)+6bt_2t_3. \end{gathered}\right.\tag{7}\]

Nach \GoV{I}{or-xq-181-7}{(7)} in \GoV{I}{or-f-FR1-181}{I, 181} ist die fünffache Diskriminante \(|B_{ik}|\) der Bézoutiante gleich der Diskriminante der Gleichung \Go{or-eq-367-1}{(1)}. Es ergibt sich hieraus beiläufig der Satz: \emph{Die Diskriminante \(D\) der Hauptgleichung} \Go{or-eq-367-1}{(1)} \emph{ist gegeben durch:}
\[\EqKey{or-eq-368-8}\left\{\begin{gathered} D=5^{5}(d^{4}+360b^{2}cd^{2}-640bc^{3}d+256c^{5}+3456b^{5}d \\ -2160b^{4}c^{2}). \end{gathered}\right.\tag{8}\]

Es ist nun leicht, zwei Scharen von Transformationen \Go{or-eq-367-3}{(3)} vorschriftsgemäß herzustellen. Wir bedienen uns zum Verständnis der hierhin führenden Überlegung der \Go{or-f-FR2-139}{S. 139} eingeführten geometrischen Deutung von fünf Größen einer verschwindenden Summe als „Pentaederkoordinaten“ im Raume \(\mathbf{R}_{3}\). Den einzelnen Punkt der Koordinaten \(x_0\), \(x_1\), \(x_2\), \(x_3\), \(x_4\) bezeichnen wir kurz durch das Symbol \((x_k)\). Da \(x_4\) stets gleich der negativ genommenen Summe der vier ersten Koordinaten ist, so könnten wir uns auch auf diese beschränken, in denen wir dann gewöhnliche homogene Raumkoordinaten haben.

Es ist nun zunächst einleuchtend, daß die vier Punkte \((F_0(\alpha_k))=(\alpha_k)\), \((F_1(\alpha_k))\), \((F_2(\alpha_k))\), \((F_3(\alpha_k))\) nicht in einer Ebene liegen. Es wären sonst die vier Systeme zu je vier Zahlen:
\[F_i(\alpha_0),\quad F_i(\alpha_1),\quad F_i(\alpha_2),\quad F_i(\alpha_3),\quad i=0, 1, 2, 3,\]
im Sinne von \GoV{I}{or-f-FR1-69}{I, 69} linear abhängig, und also würde die Determinante \(|F_i(\alpha_k)|\) gleich 0 sein. Dann aber wären auch die vier Systeme:
\[F_0(\alpha_k),\quad F_1(\alpha_k),\quad F_2(\alpha_k),\quad F_3(\alpha_k),\quad k=0, 1, 2, 3,\]
linear-abhängig, d. h. es gäbe vier nicht durchweg verschwindende Zahlen \(c_0'\), \(c_1'\), \(c_2'\), \(c_3'\), für die die Gleichungen:
\[c_0'F_0(\alpha_k)+c_1'F_1(\alpha_k)+c_2'F_2(\alpha_k)+c_3'F_3(\alpha_k)=0,\quad k=0, 1, 2, 3,\]
gelten. Dieselbe Gleichung für \(k=4\) wäre eine Folge der drei\Sic{36} vorstehenden Gleichungen\Fn{Dies folgt mit Rücksicht auf die Gleichungen \GoV{I}{or-eq-315-9}{(9)} in \GoV{I}{or-f-FR1-102}{I, 102} aus der allgemeinen Erklärung der Funktionen \(F\) durch die Gleichungen \GoV{I}{or-eq-475-6}{(6)} in \GoV{I}{or-f-FR1-167}{I, 167}.}, und wir hätten in:
\[c_0'F_0(x)+c_1'F_1(x)+c_2'F_2(x)+c_3'F_3(x)=0\] \NFolio{FR2}{143}eine nicht identisch verschwindende Gleichung höchstens vierten Grades mit fünf Lösungen \(\alpha_0\), \(\alpha_1\), \(\cdots\), \(\alpha_4\), was, solange \(D\neq 0\) gilt, ausgeschlossen erscheint. Wir nehmen demnach \(D\neq 0\) an und ziehen noch die Folgerung, daß von den vier Punkten \((F_0(\alpha_k))\), \(\cdots\), \((F_3(\alpha_k))\) keine drei in einer Geraden liegen.

Wir schreiben nun für die vier unbestimmten Größen \(t\) in \Go{or-eq-367-3}{(3)}:
\[t_3=t,\quad t_2=s\tau_2,\quad t_1=s\tau_1,\quad t_0=s\tau_0\]
und führen die Abkürzungen ein:
\[F_0(x)=\Phi(x),\quad \tau_2F_1(x)+\tau_1F_2(x)+\tau_0F_3(x)=\Psi(x),\tag{9}\]
indem wir uns die Verfügung über \(\tau_2\), \(\tau_1\), \(\tau_0\) vorbehalten. Die Tschirnhaustransformation ist dann:
\[\EqKey{or-eq-371-10}x'=t\Phi(x)+s\Psi(x).\tag{10}\]
Sind die \(\tau\) bestimmt, während die \(t\), \(s\) noch variable Parameter sind, so beschreibt der Punkt:
\[(x_k')=(t\Phi(\alpha_k)+s\Psi(\alpha_k))\tag{11}\]
eine durch den Punkt \((\Phi(\alpha_k))=(\alpha_k)\) hindurchlaufende Gerade. Diese Gerade muß, falls die Transformation \Go{or-eq-371-10}{(10)} stets wieder zu einer Hauptgleichung hinführen soll, auf der Hauptfläche liegen. Durch den Punkt \((\alpha_k)\) aber laufen zwei Gerade der Hauptfläche, die durch die Tangentialebene des Berührungspunktes \((\alpha_k)\) ausgeschnitten werden. Es müßte also der Punkt \((\Psi(\alpha_k))\) ein von \((\alpha_k)\) verschiedener Punkt auf der einen oder der anderen dieser beiden Geraden sein. Nun beschreibt aber der Punkt:
\[(\Psi(\alpha_k))=(\tau_2F_1(\alpha_k)+\tau_1F_2(\alpha_k)+\tau_0F_3(\alpha_k))\tag{12}\]
bei variablen Parametern \(\tau\) die durch die drei Punkte \((F_1(\alpha_k))\), \((F_2(\alpha_k))\), \((F_3(\alpha_k))\) hindurchlaufende Ebene, die, wie wir wissen, den Punkt \((\alpha_k)\) nicht enthält. Diese Ebene schneidet die Hauptfläche in einem Kegelschnitt, und auf diesem wird durch die Tangentialebene des Berührungspunktes \((\alpha_k)\) ein Paar von Punkten ausgeschnitten, von denen jeder als Punkt \((\Psi(\alpha_k))\) brauchbar ist. Wir bestimmen demnach die \(\tau\) derart, daß den beiden Bedingungen:
\[\EqKey{or-eq-371-13}\sum_{k}\Phi(\alpha_k)\Psi(\alpha_k)=0,\quad \sum_{k}\Psi(\alpha_k)^{2}=0,\quad k=0, 1, \cdots, 4,\tag{13}\]
genügt wird, von denen die erste zum Ausdruck bringt, daß der Punkt \((\Psi(\alpha_k))\) auf der genannten Tangentialebene der Hauptfläche liegt, während die zweite besagt, daß dieser Punkt der Hauptfläche angehört. Da \(\sum\limits_{k}\Phi(\alpha_k)^{2}=0\) gilt, so ist auch unmittelbar einleuchtend, daß die zweite Potenzsumme der:
\[\alpha_k'=t\Phi(\alpha_k)+s\Psi(\alpha_k)\]
unabhängig von \(s\) und \(t\) verschwindet, falls die beiden Bedingungen \Go{or-eq-371-13}{(13)} erfüllt sind.

\NFolio{FR2}{144}Diese Bedingungen schreiben sich nun explizite:
\[\EqKey{or-eq-372-14}\left\{\begin{aligned} &B_{03}\tau_0+B_{13}\tau_1+B_{23}\tau_2=0, \\ &B_{00}\tau_0^{2}+B_{11}\tau_1^{2}+B_{22}\tau_2^{2}+2B_{12}\tau_1\tau_2+2B_{02}\tau_0\tau_2+2B_{01}\tau_0\tau_1=0, \end{aligned}\right.\tag{14}\]
wo die \(B_{ik}\) die in \Go{or-eq-367-6}{(6)} angegebene Bedeutung haben. Hieraus bestimmen sich die Verhältnisse der \(\tau\) mittels einer Quadratwurzel. Man gibt der Rechnung zweckmäßig die folgende Fassung: Zur Abkürzung setzt man:
\[\begin{aligned} B_{00}\tau_0+B_{10}\tau_1+B_{20}\tau_2&=B_0, \\ B_{01}\tau_0+B_{11}\tau_1+B_{21}\tau_2&=B_1, \\ B_{02}\tau_0+B_{12}\tau_1+B_{22}\tau_2&=B_2, \end{aligned}\]
so daß man die beiden Gleichungen \Go{or-eq-372-14}{(14)} auch so schreiben kann:
\[\EqKey{or-eq-372-15}\left\{\begin{aligned} B_{03}\tau_0+B_{13}\tau_1+B_{23}\tau_2&=0, \\ B_0\tau_0+B_1\tau_1+B_2\tau_2&=0. \end{aligned}\right.\tag{15}\]
Mittels einer zunächst noch unbestimmten Größe \(\tau_3\) stellen wir hieraus die Gleichung her:
\[\EqKey{or-eq-372-16}(B_0+\tau_3B_{03})\tau_0+(B_1+\tau_3B_{13})\tau_1+(B_2+\tau_3B_{23})\tau_2=0\tag{16}\]
und dürfen die zweite Bedingung \Go{or-eq-372-15}{(15)} durch die Gleichung \Go{or-eq-372-16}{(16)} ersetzen. Diese Gleichung lösen wir durch die Annahme:
\[\EqKey{or-eq-372-17}B_0+\tau_3B_{03}=0,\quad B_1+\tau_3B_{13}=\sigma\tau_2,\quad B_2+\tau_3B_{23}=-\sigma\tau_1,\tag{17}\]
die wegen der noch verfügbaren Größe \(\tau_3\) statthaft ist, und in der \(\sigma\) eine weitere noch zu bestimmende Größe bedeutet. Die drei Gleichungen \Go{or-eq-372-17}{(17)} und die noch rückständige erste Gleichung \Go{or-eq-372-15}{(15)} ergeben zur Bestimmung der \(\tau\) die Bedingungen:
\[\EqKey{or-eq-372-18}\left\{\begin{aligned} &B_{00}\tau_0+B_{10}\tau_1+B_{20}\tau_2+B_{30}\tau_3 & &=0, \\ &B_{01}\tau_0+B_{11}\tau_1+(B_{21}-\sigma)\tau_2+B_{31}\tau_3 & &=0, \\ &B_{02}\tau_0+(B_{12}+\sigma)\tau_1+B_{22}\tau_2+B_{32}\tau_3 & &=0, \\ &B_{03}\tau_0+B_{13}\tau_1+B_{23}\tau_2 & &=0. \end{aligned}\right.\tag{18}\]
Damit diese Gleichungen ein System nicht durchweg verschwindender Lösungen \(\tau_0\), \(\tau_1\), \(\tau_2\), \(\tau_3\) besitzen, ist das Verschwinden der vierreihigen Determinante erforderlich:
\[\EqKey{or-eq-372-19}\begin{vmatrix} B_{00}, & B_{10}, & B_{20}, & B_{30} \\ B_{01}, & B_{11}, & B_{21}-\sigma, & B_{31} \\ B_{02}, & B_{12}+\sigma, & B_{22}, & B_{32} \\ B_{03}, & B_{13}, & B_{23}, & 0 \end{vmatrix}=0.\tag{19}\]
Hier haben wir eine quadratische Gleichung für \(\sigma\), und zwar eine reine quadratische Gleichung, da nach Austausch der Zeilen und Spalten wegen \(B_{ik}=B_{ki}\) für \(-\sigma\) dieselbe Gleichung gewonnen wird. Da für \(\sigma=0\) \NFolio{FR2}{145}in \Go{or-eq-372-19}{(19)} links die Diskriminante der Bézoutiante vorliegt, so ist die quadratische Gleichung für \(\sigma\):
\[-B_{03}^{2}\sigma^{2}+\frac{1}{5}D=0,\]
und wir finden zufolge \Go{or-eq-367-6}{(6)} als die beiden Werte von \(\sigma\):
\[\sigma=\pm\frac{\sqrt{5D}}{25d}.\tag{20}\]
Nach Eintragung des ausgewählten Wertes von \(\sigma\) in \Go{or-eq-372-18}{(18)} lösen wir dies Gleichungssystem, indem wir \(\tau_0\), \(\tau_1\), \(\tau_2\) mit drei richtig gewählten Minoren der Determinante \Go{or-eq-372-19}{(19)} gleich setzen. Die berechneten \(\tau\) gehören dem Körper \((\mathfrak{R},\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  \sqrt{5D})\) an, während \(t\) und \(s\) als verfügbare Parameter bestehen bleiben.

Hiermit ist folgender wichtige Satz gewonnen: \emph{Nach Adjunktion der Quadratwurzel aus der fünffachen Diskriminante der Gleichung} \Go{or-eq-367-1}{(1)} \emph{oder der ursprünglichen Gleichung} \Go{or-eq-360-1}{(1)} \Go{or-f-FR2-139}{S. 139}\Fn{Vgl. den Schlußsatz von \Go{or-1.6-s1}{§ 1}, \Go{or-f-FR2-141}{S. 141}.} \emph{kann man mittels der Transformation} \Go{or-eq-371-10}{(10)} \emph{zwei Scharen von Tschirnhausresolventen der Hauptgleichung} \Go{or-eq-367-1}{(1)} \emph{herstellen, die wieder Hauptgleichungen sind; bei Zeichenwechsel von \(\sqrt{5D}\) gehen diese beiden Scharen ineinander über.}

Die erste oben adjungierte Quadratwurzel \Go{or-eq-363-8}{(8)} \Go{or-f-FR2-140}{S. 140} erwies sich als akzessorisch. Über die zweite nunmehr adjungierte Quadratwurzel \(\sqrt{5D}\) ist folgendes auszusagen: \emph{Während der Faktor \(\sqrt{D}\) bekanntlich eine „natürliche“ Irrationalität ist, stellt \(\sqrt{5}\) eine „numerische“ Irrationalität dar, die für die „allgemeine“ Gleichung fünften Grades „akzessorisch“ ist.} Wäre nämlich \(\sqrt{5}\) im Galoisschen Körper \((\mathfrak{R},\penalty300  \alpha_0,\penalty300  \alpha_1,\penalty300  \cdots,\penalty300  \alpha_4)\) der Gleichung \Go{or-eq-367-1}{(1)} enthalten, so würde diese Zahl zur alternierenden \(\mathfrak{G}_{60}\) gehören, und man würde nach dem Lagrangeschen Satze (vgl. \GoV{I}{or-f-FR1-391}{I, 391}) eine Darstellung:
\[\sqrt{5}=R(b, c, d)\sqrt{D}\]
von \(\sqrt{5}\) haben, unter \(R\) eine rationale Funktion mit rationalen Zahlenkoeffizienten verstanden. Der Vergleich mit Gleichung \Go{or-eq-368-8}{(8)} zeigt, \emph{daß \(\sqrt{5}\) stets und nur dann eine natürliche Irrationalität der Hauptgleichung} \Go{or-eq-367-1}{(1)} \emph{ist, wenn der Ausdruck:}
\[\EqKey{or-eq-374-21}d^{4}+360b^{2}cd^{2}-640bc^{3}d+256c^{5}+3456b^{5}d-2160b^{4}c^{2}\tag{21}\]
\emph{das Quadrat eines rationalen Ausdrucks der \(b\), \(c\), \(d\) mit rationalen Zahlenkoeffizienten ist.} Bei willkürlich variablen \(b\), \(c\), \(d\) ist dies nicht der Fall, womit der ausgesprochene Satz bestätigt ist. Im übrigen ist die eben ausgesprochene Bedingung für die Natürlichkeit von \(\sqrt{5}\) bei denjenigen Hauptgleichungen erfüllt, die wir \Go{or-f-FR2-64}{S. 64} ff. als Resolventen fünften Grades der Ikosaedergleichung kennenlernten. Wir erkannten auch bereits \NFolio{FR2}{146}\Go{or-f-FR2-67}{S. 67} in \(\sqrt{5}\) eine natürliche Irrationalität jener Gleichungen. Setzen wir z. B. der Gleichung \Go{or-eq-176-11}{(11)} \Go{or-f-FR2-64}{S. 64} entsprechend:
\[b=-4\chi^{2},\quad c=\varphi\chi,\quad d=-\varphi^{2},\]
so zieht sich der Ausdruck \Go{or-eq-374-21}{(21)} in das folgende Quadrat zusammen:
\[\varphi^{8}+2\cdot 12^{3}\varphi^{5}\chi^{5}+12^{6}\varphi^{2}\chi^{10}=\varphi^{2}(\varphi^{3}+12^{3}\chi^{5})^{2}.\]

\Head{\SecKey{1.6-s3}\HeadMark{1.6-h375}{§ 3. Bringsche Gleichung als Resolvente der allgemeinen Gleichung fünften Grades}§ 3. Bringsche Gleichung als Resolvente der allgemeinen Gleichung fünften Grades.}
Die beiden Scharen von Hauptgleichungen, die wir als Resolventen der allgemeinen Gleichung fünften Grades gefunden haben, entsprechen im Raume \(\mathbf{R}_{3}\) den Punkten zweier auf der Hauptfläche gelegenen Geraden, die sich in demjenigen Punkte dieser Fläche überkreuzen, der durch die Wurzeln der Gleichung \Go{or-eq-367-1}{(1)} \Go{or-f-FR2-141}{S. 141} geliefert wird. Wollen wir dabei nur solche Hauptgleichungen zulassen, die keine neue Adjunktion nötig machen, so werden\Sic{37} freilich die beiden Parameter \(s\) und \(t\) der Transformation \Go{or-eq-371-10}{(10)} \Go{or-f-FR2-143}{S. 143} dem bisher erreichten Körper entnehmen müssen.

Dagegen ist über die beiden bisher adjungierten Quadratwurzeln hinaus eine weitere Adjunktion erforderlich, wenn wir eine Hauptgleichung aus der einzelnen Schar aussuchen wollen, bei der auch noch die dritte Potenzsumme der Wurzeln verschwindet. Diese Forderung liefert für das Verhältnis der Parameter \(t\), \(s\) die \emph{kubische Gleichung:}
\[\EqKey{or-eq-377-1}\sum_{k}(t\Phi(\alpha_k)+s\Psi(\alpha_k))^{3}=0,\tag{1}\]
deren Koeffizienten nach der nötigen Ordnung Größen des Körpers \((\mathfrak{R},\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  \sqrt{5D})\) sind\Fn{Man vergesse nicht, daß in den Koeffizienten \(b\), \(c\), \(d\) der Hauptgleichung \Go{or-eq-367-1}{(1)} \Go{or-f-FR2-141}{S. 141} bereits die erste akzessorische Quadratwurzel enthalten ist.}. Diese kubische Gleichung hat, wie wir später sehen werden, eine Galoissche Gruppe \(\mathfrak{G}_{6}\). \emph{Zur Gewinnung einer Resolvente der Gestalt:}
\[\EqKey{or-eq-377-2}x'^{5}+5c'x'+d'=0,\tag{2}\]
\emph{d. h. also einer „Bringschen Gleichung“, ist die weitere Adjunktion einer Quadratwurzel und einer Kubikwurzel erforderlich.}

Geometrisch ist der Sinn dieser Entwicklung einleuchtend. Der durch die Wurzeln einer Bringschen Gleichung gegebene Raumpunkt ist neben der Hauptfläche auch noch auf der „\emph{Diagonalfläche}“ (vgl. \Go{or-f-FR2-123}{S. 123}):
\[x_0^{3}+x_1^{3}+x_2^{3}+x_3^{3}+x_4^{3}=0\tag{3}\]
und also auf der „\emph{Bringschen Kurve}“ (vgl. \Go{or-f-FR2-121}{S. 121}) gelegen. Diese Kurve wird in der Tat von jeder Geraden der Hauptfläche in drei Punkten geschnitten, wie sie in unserem Falle den drei Lösungen der kubischen Gleichung \Go{or-eq-377-1}{(1)} entsprechen.

\NFolio{FR2}{147}Die Resolvente \Go{or-eq-377-2}{(2)} läßt sich durch die lineare Transformation:
\[x'=\frac{d'}{5c'}x,\quad K=-\frac{d'^{4}}{256c'^{5}}\tag{4}\]
in die unter \Go{or-eq-300-12}{(12)} \Go{or-f-FR2-116}{S. 116} gewonnene \emph{Normalgestalt:}
\[\EqKey{or-eq-379-5}x^{5}-\frac{5^{5}}{2^{8}K}(x+1)=0\tag{5}\]
\emph{der Bringschen Gleichung mit einem einzigen „Parameter“ \(K\)} überführen. Wir haben hiermit eine erste Art der „\emph{Auflösung“ der allgemeinen Gleichung fünften Grades} kennengelernt, wobei man beachten wolle, daß nach \GoV{I}{or-f-FR1-164}{I, 164} ff. mit der Auflösung einer Tschirnhausresolvente stets auch Wurzeln der ursprünglichen Gleichung als bekannt anzusehen sind. \emph{Die Auflösung der allgemeinen Gleichung fünften Grades besteht in der algebraischen Reduktion dieser ursprünglichen Gleichung fünften Grades mit ihren fünf unbestimmten Koeffizienten auf die „einparametrige“ Gleichung} \Go{or-eq-379-5}{(5)}; \emph{wegen der Auflösung dieser Gleichung} \Go{or-eq-379-5}{(5)} \emph{haben wir uns dann auf die transzendenten Prozesse zu berufen, die} \Go{or-f-FR2-117}{S. 117} ff. \emph{besprochen sind.}

Zu diesem Ergebnis war bereits 1858 \Sp{Hermite} in seiner oft genannten Arbeit „Sur la résolution de l'équation du cinquième degré“\Fn{In den Compt. Rend., Bd. 46.} gelangt. Seine Resolvente ist freilich nicht unmittelbar die Gleichung \Go{or-eq-379-5}{(5)}, sondern baut sich als Bringsche Gleichung etwas komplizierter aus dem Jacobischen Integralmodul \(k^{2}\) und dem komplementären Modul \(k'^{2}\) auf\Fn{Vgl. „Ikos.“, S. 148 oder „Ellipt. Funkt.“ II, 520. Vgl. auch oben Gleichung \Go{or-eq-301-14}{(14)} \Go{or-f-FR2-116}{S. 116}.}. Über Wert und Bedeutung der bei \Sp{Hermite} zuerst auftretenden „Auflösung der Gleichung fünften Grades durch elliptische Funktionen“ vgl. man die Bemerkungen am Schluß des vierten Kapitels \Go{or-f-FR2-99}{S. 99}.

An der vorstehenden Entwicklung bleibt unbefriedigend, daß die explizite Gestalt der kubischen Gleichung \Go{or-eq-377-1}{(1)} bereits nicht mehr angegeben wurde. Sie ist zwar durch \Sp{Cayley} wirklich berechnet\Fn{In der Abhandlung „On Tschirnhausen's transformation“, Philosoph. Transactions von 1861 oder „Gesammelte Werke“, Bd. 4.}, hat aber eine so umfängliche Gestalt, daß die weitere Verfolgung des allgemein bezeichneten Entwicklungsganges in die Einzelheiten der Rechnung unersprießlich erscheint.

Endlich finde hier noch eine Bemerkung über die Galoissche Gruppe der Gleichung \Go{or-eq-379-5}{(5)} Platz. In dem durch die bisherigen Adjunktionen erreichten Körper ist die Quadratwurzel der Diskriminante der Gleichung \Go{or-eq-379-5}{(5)} nach \GoV{I}{or-eq-489-37}{(37)} in \GoV{I}{or-f-FR1-172}{I, 172} enthalten. Dagegen gehört diese Quadratwurzel noch nicht dem Körper \((\mathfrak{R}, K)\) an und kann auch nicht durch Adjunktion bloß numerischer Irrationalitäten erreicht werden, wie aus der ersten Gleichung \Go{or-eq-306-7}{(7)} \Go{or-f-FR2-119}{S. 119} hervorgeht. Dem entspricht es, daß die Monodromiegruppe der Bringschen Gleichung \Go{or-eq-379-5}{(5)}, wie schon \Go{or-f-FR2-120}{S. 120} festgestellt wurde, die symmetrische \(\mathfrak{G}_{120}\) ist.

\NFolio{FR2}{148}\Head{\SecKey{1.6-s4}\HeadMark{1.6-h383}{§ 4. Diagonalgleichung fünften Grades mit einem Parameter}§ 4. Diagonalgleichung fünften Grades mit einem Parameter.}
Daß es möglich ist, ohne Lösung einer kubischen Hilfsgleichung, d. h. ohne über den Körper \((\mathfrak{R},\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  \sqrt{5D})\) hinauszugehen, zu einer einparametrigen Resolvente zu gelangen, die gleichfalls enge mit den elliptischen Funktionen zusammenhängt, ist bereits von \Sp{Kronecker} bei seinen Untersuchungen über Gleichungen fünften Grades erkannt\Fn{Brief an Hermite vom Juni 1858, veröffentlicht in den Compt. Rend., Bd. 46 und „Algebraische Mitteilungen“ in den Berliner Monatsberichten von 1861.}. Dieser Gegenstand hat vielfache Behandlungen gefunden und soll hier zunächst nach einer Methode von \Sp{Gordan}\Fn{„Über Gleichungen fünften Grades“ (1886), Math. Ann., Bd. 28.} dargestellt werden, die sich am besten an die voraufgehenden Rechnungen von \Go{or-1.6-s2}{§ 2} anschließt\Fn{Man vgl. auch die Rechnungen, die \Sp{Kiepert} in § 8 seiner Abhandlung „Auflösung der Gleichungen fünften Grades“, Journ. f. Math., Bd. 87 anstellt. Weitere Nachweise folgen unten.}.

Die fünf Systeme zu je fünf in \Go{or-1.6-s2}{§ 2} betrachteten Größen:
\[\Phi(\alpha_i)^{2},\quad \Phi(\alpha_i)\Psi(\alpha_i),\quad \Psi(\alpha_i)^{2},\quad \Phi(\alpha_i),\quad \Psi(\alpha_i),\quad i=0, 1, \cdots, 4,\tag{1}\]
sind linear-abhängig (vgl. \GoV{I}{or-f-FR1-71}{I, 71} ff.); denn die zugehörige fünfreihige Determinante verschwindet, da die Summe der Elemente jeder Spalte verschwindet [vgl. \Go{or-eq-371-13}{(13)} \Go{or-f-FR2-143}{S. 143}]. Es gibt demnach fünf nicht durchgängig verschwindende Größen \(L\), \(M\), \(N\), \(m\), \(n\), für die die folgenden fünf Gleichungen richtig sind:
\[\EqKey{or-eq-385-2}L\Phi(\alpha_i)^{2}+M\Phi(\alpha_i)\Psi(\alpha_i)+N\Psi(\alpha_i)^{2}=m\Phi(\alpha_i)+n\Psi(\alpha_i).\tag{2}\]
Zur Berechnung von \(L\), \(M\), \(N\), \(m\), \(n\) kann man aus dem entwickelten Ausdruck von \Go{or-eq-385-2}{(2)} die Potenzen \(\alpha_i^{8}\), \(\alpha_i^{7}\), \(\alpha_i^{6}\), \(\alpha_i^{5}\) mittels der Hauptgleichung \Go{or-eq-367-1}{(1)} \Go{or-f-FR2-141}{S. 141} entfernen und gelangt so zu einer Gleichung vierten Grades für jede der fünf Wurzeln \(\alpha_i\), in der also jeder Koeffizient verschwinden muß\Fn{Den Fall einer verschwindenden Diskriminante der Gleichung fünften Grades dürfen wir als elementar beiseite lassen.}. Man findet auf diese Weise fünf Gleichungen, von denen zwei die folgenden sind:
\[\EqKey{or-eq-385-3}\left\{\begin{aligned} M\tau_1+N(3c\tau_0^{2}+12b\tau_0\tau_1+\tau_2^{2})-n\tau_0&=0, \\ M\tau_2+N(-d\tau_0^{2}-2c\tau_0\tau_1+2b\tau_1^{2})-n\tau_1&=0. \end{aligned}\right.\tag{3}\]
Aus diesen Gleichungen bestimmt man \(M\), \(N\), \(n\) als Größen des Körpers \(\mathfrak{K}=(\mathfrak{R},\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  \sqrt{5D})\). Eine dritte der fünf Gleichungen erweist sich vermöge der Relationen \Go{or-eq-372-14}{(14)} \Go{or-f-FR2-144}{S. 144} von den Gleichungen \Go{or-eq-385-3}{(3)} abhängig. Die beiden letzten Gleichungen drücken \(L\) und \(m\) in den schon berechneten Größen \(M\), \(N\), \(n\) und mithin gleichfalls als Größen des Körpers \(\mathfrak{K}\) aus.

Wir betrachten nun vorübergehend den Ausdruck
\[\EqKey{or-eq-386-4}L\Phi^{2}+M\Phi\Psi+N\Psi^{2}\tag{4}\] \NFolio{FR2}{149}als quadratische Form mit unabhängig variabel gedachten \(\Phi\), \(\Psi\). Diese Form läßt sich auf vielfache Art als Aggregat zweier quadratischer Glieder darstellen (vgl. \GoV{I}{or-f-FR1-155}{I, 155} ff.). Eine bestimmte unter diesen Darstellungen wird uns mit der auf die Hauptgleichung \Go{or-eq-367-1}{(1)} \Go{or-f-FR2-141}{S. 141} auszuübenden Tschirnhaustransformation versehen. Um diese Darstellung der Form \Go{or-eq-386-4}{(4)} zu gewinnen, verstehen wir unter \(\Phi'\), \(\Psi'\) zwei weitere unabhängige Variable und bilden die identische Gleichung:
\[\EqKey{or-eq-386-5}\left\{\begin{gathered} 4(L\Phi'^{2}+M\Phi'\Psi'+N\Psi'^{2})(L\Phi^{2}+M\Phi\Psi+N\Psi^{2}) \\ =(2L\Phi\Phi'+M(\Phi\Psi'+\Psi\Phi')+2N\Psi\Psi')^{2}-3\Delta(\Psi'\Phi-\Phi'\Psi)^{2}, \end{gathered}\right.\tag{5}\]
unter \(3\Delta\) die Diskriminante:
\[3\Delta=M^{2}-4LN\tag{6}\]
der quadratischen Form \Go{or-eq-386-4}{(4)} verstanden\Fn{Die Aufnahme des Faktors 3 hat den Zweck, die Schlußgleichung möglichst einfach zu gestalten. Übrigens ist die erklärte Größe \(\Delta\) mit der so bezeichneten Modulform erster Stufe nahe verwandt.}. Man trage hier \(\Phi'=n\), \(\Psi'=-m\) ein und erkläre \(k\), \(l\) als zwei Größen des Körpers \(\mathfrak{K}\) durch:
\[\EqKey{or-eq-386-7}k=2Ln-Mm,\quad l=Mn-2Nm.\tag{7}\]
Die Determinante der vier Größen \(k\), \(l\), \(m\), \(n\) heiße \(\delta\):
\[kn-lm=\delta.\tag{8}\]
Aus \Go{or-eq-386-7}{(7)} folgt dann für den ersten Klammerausdruck in \Go{or-eq-386-5}{(5)} links:
\[Ln^{2}-Mnm+Nm^{2}=\frac{1}{2}\delta,\]
und man findet aus \Go{or-eq-386-5}{(5)} als gewünschte Darstellung der Form \Go{or-eq-386-4}{(4)}:
\[\EqKey{or-eq-386-9}2\delta(L\Phi^{2}+M\Phi\Psi+N\Psi^{2})=(k\Phi+l\Psi)^{2}-3\Delta(m\Phi+n\Psi)^{2}.\tag{9}\]

Indem wir fortan unter \(\Phi\) und \(\Psi\) wieder unsere obigen Funktionen verstehen, bauen wir aus den Basen der beiden in \Go{or-eq-386-9}{(9)} rechts stehenden Quadrate die folgende Tschirnhaustransformation auf:
\[\EqKey{or-eq-387-10}x'=\frac{k\Phi(x)+l\Psi(x)}{m\Phi(x)+n\Psi(x)}\tag{10}\]
und nehmen die Determinante \(\delta\) zunächst von 0 verschieden an\Fn{Die rechte Seite von \Go{or-eq-387-10}{(10)} ist entgegen dem sonstigen Brauche als „gebrochene“ Funktion von \(x\) erklärt, wie dies übrigens in \GoV{I}{or-f-FR1-164}{I, 164} bei Einführung der Tschirnhaustransformation wenigstens zuerst gleichfalls angenommen wurde.}. Die Ausübung dieser Transformation auf die Hauptgleichung \Go{or-eq-367-1}{(1)} \Go{or-f-FR2-141}{S. 141} liefere als transformierte Gleichung
\[\EqKey{or-eq-387-11}x'^{5}+5a'x'^{4}+10b'x'^{3}+10c'x'^{2}+5d'x'+e'=0.\tag{11}\]
Ihre Wurzeln mögen durch \(\alpha_i'\) bezeichnet werden.

Neben \Go{or-eq-387-11}{(11)} führen wir noch zwei weitere Gleichungen fünften Grades ein, deren Wurzeln durch:
\[\beta_i=\frac{1}{\alpha_i'\pm\sqrt{3\Delta}},\quad i=0, 1, \cdots, 4,\tag{12}\] \NFolio{FR2}{150}erklärt seien, wobei für die erste Gleichung das obere und für die zweite das untere Vorzeichen gelten soll. Als Darstellung von \(\beta_i\) in der entsprechenden Wurzel \(\alpha_i\) der Hauptgleichung hat man:
\[\beta_i=\frac{m\Phi(\alpha_i)+n\Psi(\alpha_i)}{k\Phi(\alpha_i)+l\Psi(\alpha_i)\pm\sqrt{3\Delta}(m\Phi(\alpha_i)+n\Psi(\alpha_i))}.\tag{13}\]
Gibt man aber in \Go{or-eq-386-9}{(9)} den \(\Phi\), \(\Psi\) wieder die Bedeutung \(\Phi(\alpha_i)\), \(\Psi(\alpha_i)\), so läßt sich aus dieser Gleichung, falls man den links stehenden Klammerausdruck durch \((m\Phi(\alpha_i)+n\Psi(\alpha_i))\), entsprechend der Gleichung \Go{or-eq-385-2}{(2)}, ersetzt und die rechts stehende Differenz der Quadrate in das Produkt zweier Linearfaktoren zerlegt, die Folgerung ziehen:
\[\begin{gathered} \frac{2\delta(m\Phi(\alpha_i)+n\Psi(\alpha_i))}{k\Phi(\alpha_i)+l\Psi(\alpha_i)\pm\sqrt{3\Delta}(m\Phi(\alpha_i)+n\Psi(\alpha_i))}= \\ k\Phi(\alpha_i)+l\Psi(\alpha_i)\mp\sqrt{3\Delta}(m\Phi(\alpha_i)+n\Psi(\alpha_i)). \end{gathered}\]
Für die Wurzeln \(\beta_i\) der beiden fraglichen Gleichungen fünften Grades gelten demnach auch die Darstellungen:
\[2\delta\beta_i=k\Phi(\alpha_i)+l\Psi(\alpha_i)\mp\sqrt{3\Delta}(m\Phi(\alpha_i)+n\Psi(\alpha_i))\tag{14}\]
in den entsprechenden Wurzeln \(\alpha_i\) der gegebenen Hauptgleichung. Hieraus ergibt sich aber das Verschwinden der ersten und zweiten Potenzsummen der \(\beta_i\) [vgl. \Go{or-eq-371-13}{(13)} \Go{or-f-FR2-143}{S. 143}], so daß auch die beiden Gleichungen mit den Wurzeln \(\beta_i\) Hauptgleichungen fünften Grades sind.

Die Gleichung \Go{or-eq-387-11}{(11)} muß also durch jede der beiden Transformationen:
\[x'=z\mp\sqrt{3\Delta}\]
in eine Gleichung fünften Grades für \(z\) umgeformt werden:
\[(z\mp\sqrt{3\Delta})^{5}+5a'(z\mp\sqrt{3\Delta})^{4}+\cdots+5d'(z\mp\sqrt{3\Delta})+e'=0,\]
in der nach Ordnung die Glieder ersten und zweiten Grades ausfallen. Für die Koeffizienten \(a'\), \(b'\), \(\cdots\) ergeben sich hieraus die vier Gleichungen:
\[\begin{gathered} 9\Delta^{2}\mp 12a'\Delta\sqrt{3\Delta}+18b'\Delta\mp 4c'\sqrt{3\Delta}+d'=0, \\ \mp 3\Delta\sqrt{3\Delta}+9a'\Delta\mp 3b'\sqrt{3\Delta}+c'=0, \end{gathered}\]
die paarweise addiert und subtrahiert ergeben:
\[\EqKey{or-eq-389-15}\left\{\begin{gathered} 9\Delta^{2}+18b'\Delta+d'=0,\quad 3a'\Delta+c'=0, \\ \Delta+b'=0,\quad 9a'\Delta+c'=0. \end{gathered}\right.\tag{15}\]

Es sei nun erstlich \(\Delta\neq 0\). Dann liefern die Gleichungen \Go{or-eq-389-15}{(15)}:
\[a'=0,\quad b'=-\Delta,\quad c'=0,\quad d'=9\Delta^{2}.\]
Indem wir uns den Nachweis vorbehalten, daß die beiden Annahmen \(\delta\neq 0\), \(\Delta\neq 0\), abgesehen von speziellen Gleichungen fünften Grades, die als ausgeschlossen gelten dürfen, stets zutreffen, haben wir bei \NFolio{FR2}{151}Fortlassung der oberen Indizes folgendes Ergebnis gewonnen: \emph{Die Hauptgleichung fünften Grades} \Go{or-eq-367-1}{(1)} \Go{or-f-FR2-141}{S. 141} \emph{wird nach Adjunktion der Quadratwurzel \(\sqrt{5D}\) aus der fünffachen Diskriminante durch die Tschirnhaustransformation} \Go{or-eq-387-10}{(10)} \emph{in die „Diagonalgleichung“} (vgl. \Go{or-f-FR2-63}{S. 63}):
\[\EqKey{or-eq-390-16}x^{5}-10\Delta x^{3}+45\Delta^{2}x+e=0\tag{16}\]
\emph{übergeführt, die ihrerseits durch die weitere Transformation:}
\[x=\frac{e}{3\Delta^{2}}y,\quad \frac{9\Delta^{5}}{e^{2}}=w\tag{17}\]
\emph{in die „einparametrige Diagonalgleichung“ übergeht:}
\[\EqKey{or-eq-390-18}y^{5}-10wy^{3}+45w^{2}y+3w^{2}=0.\tag{18}\]
Man beachte, daß die Irrationalität \(\sqrt{3\Delta}\) nicht adjungiert wurde und auch nicht in der Transformation \Go{or-eq-387-10}{(10)} auftritt. Sie ist nur ein vorübergehend benutztes Mittel zur Erleichterung der Rechnung gewesen.

Es bleibt noch übrig, die Möglichkeiten \(\delta=0\) und \(\Delta=0\) zu prüfen. Ist \(\delta=0\), so verschwindet die quadratische Form \Go{or-eq-386-4}{(4)} für \(\Phi=n\), \(\Psi=-m\), hat also den Linearfaktor \((m\Phi+n\Psi)\). Der andere Linearfaktor sei \((\mu\Phi+\nu\Psi)\), wo auch \(\mu\), \(\nu\) Größen des Körpers \(\mathfrak{K}\) sind. Die Gleichung \Go{or-eq-385-2}{(2)} liefert:
\[(m\Phi(\alpha_i)+n\Psi(\alpha_i))(\mu\Phi(\alpha_i)+\nu\Psi(\alpha_i))=m\Phi(\alpha_i)+n\Psi(\alpha_i).\tag{19}\]
Da wir bereits die Gleichungen fünften Grades mit verschwindender Diskriminante ausgeschlossen haben, so kann der rechts stehende in \(\alpha_i\) höchstens auf den vierten Grad ansteigende Ausdruck\Fn{\(m\) und \(n\) verschwinden nicht zugleich, da sonst in \Go{or-eq-385-2}{(2)} alle fünf Koeffizienten \(L\), \(M\), \(\cdots\), \(n\) gleich 0 wären.} nicht für alle fünf \(\alpha_i\) verschwinden. Demnach gibt es mindestens ein \(\alpha_i\), für das:
\[\mu\Phi(\alpha_i)+\nu\Psi(\alpha_i)=1\]
gilt. Also ist unsere Gleichung fünften Grades im Körper \(\mathfrak{K}\) reduzibel, ein Fall, der gleichfalls ausgeschlossen werden darf. Damit erledigt sich die Möglichkeit \(\delta=0\).

Ist zweitens \(\delta\neq 0\), aber \(\Delta=0\), so übe man an Stelle von \Go{or-eq-387-10}{(10)} die Transformation:
\[x'=k\Phi(x)+l\Psi(x)\]
aus, so daß die transformierte Gleichung wieder eine Hauptgleichung ist. Aus \Go{or-eq-385-2}{(2)} und \Go{or-eq-386-9}{(9)} folgt jetzt:
\[2\delta(m\Phi(\alpha_i)+n\Psi(\alpha_i))=(k\Phi(\alpha_i)+l\Psi(\alpha_i))^{2}.\]
Man hat also die beiden Gleichungen:
\[\alpha_i'=k\Phi(\alpha_i)+l\Psi(\alpha_i),\quad \alpha_i'^{2}=2\delta(m\Phi(\alpha_i)+n\Psi(\alpha_i)),\]
aus denen das Verschwinden auch der dritten und vierten Potenzsumme der \(\alpha_i'\) folgt. Wir werden also zu einer \emph{reinen} Gleichung fünften Grades geführt, ein Fall, der gleichfalls als ausgeschlossen gelten darf.

\NFolio{FR2}{152}\Head{\SecKey{1.6-s5}\HeadMark{1.6-h393}{§ 5. Allgemeine Gleichung fünften Grades und Partialresolventen der Ikosaedergleichung}§ 5. Allgemeine Gleichung fünften Grades und Partialresolventen der Ikosaedergleichung.}
Durch die eben gewonnene Diagonalgleichung \Go{or-eq-390-16}{(16)} ist die allgemeine Gleichung fünften Grades an die Resolventen der Ikosaedergleichung angeschlossen. In der Tat ist die genannte Gleichung \Go{or-eq-390-16}{(16)} genau so gebaut, wie die unter \Go{or-eq-173-5}{(5)} \Go{or-f-FR2-63}{S. 63} gewonnene Resolvente der Ikosaedergleichung, in die sie, was die Koeffizienten anlangt, einfach dadurch übergeführt wird, daß man \(\Delta\) und \(-e\) mit den Ikosaederformen \(\chi\) und \(\psi\) gleichsetzt:
\[\Delta=\chi,\quad -e=\psi.\tag{1}\]
\emph{Die Abhängigkeit der Wurzeln unserer Gleichung:}
\[\EqKey{or-eq-394-2}x^{5}-10\Delta x^{3}+45\Delta^{2}x+e=0\tag{2}\]
\emph{von den beiden in der Gleichung noch enthaltenen Parametern \(\Delta\) und \(-e\) ist eben dieselbe, die wir zwischen den} \Go{or-f-FR2-62}{S. 62} \emph{eingeführten Formen \(f_{\nu}\) und den Ikosaederformen \(\chi\), \(\psi\) im dritten Kapitel kennenlernten.}

Hiermit ist eine \emph{zweite Art der Auflösung der allgemeinen Gleichung fünften Grades} gewonnen. \emph{Sie besteht aus dem algebraischen Teile der Überführung der allgemeinen Gleichung fünften Grades durch wiederholte Tschirnhaustransformation in die Gleichung} \Go{or-eq-394-2}{(2)} \emph{und damit in die Resolvente:}
\[\EqKey{or-eq-395-3}f^{5}-10\chi f^{3}+45\chi^{2}f-\psi=0\tag{3}\]
\emph{der Ikosaedergleichung und aus dem transzendenten Teile der Lösung der Gleichung} \Go{or-eq-395-3}{(3)} \emph{durch Modulfunktionen} (vgl. \Go{or-f-FR2-98}{S. 98} ff.). Wir haben hier im wesentlichen diejenige Resolvente erhalten, die \Sp{Brioschi}\Fn{Es kommen die ersten Arbeiten von \Sp{Brioschi} im ersten Bande der Annali di matematica (1858) in Betracht. Vgl. auch „Ikos.“, S. 151, wo die mit den Gleichungen \Go{or-eq-394-2}{(2)} und \Go{or-eq-395-3}{(3)} des Textes im wesentlichen übereinkommende spezielle Brioschische Resolvente unter (26) angegeben ist.} in noch etwas allgemeinerer Gestalt bei seinen ersten Untersuchungen über Gleichungen fünften Grades gewonnen hatte\Fn{Vgl. auch die Abhandlung von \Sp{Brioschi} „Sul metodo di Kronecker per la risoluzione delle equazioni di quinto grado“ von 1858 im ersten Bande der „Atti del Istituto Lombardo“.}.

Die vorstehenden Bemerkungen sind an die zweiparametrigen Gleichungen angeschlossen. Man kann an ihrer Stelle auch die einparametrige Gleichung \Go{or-eq-390-18}{(18)} \Go{or-f-FR2-151}{S. 151} treten lassen, die durch die Transformation:
\[4y=-F,\quad 192w=\frac{1}{1-Z}\tag{4}\]
in die Resolvente \Go{or-eq-174-7}{(7)} \Go{or-f-FR2-63}{S. 63} der Ikosaedergleichung übergeht.

\NFolio{FR2}{153}Die gewonnene zweite Auflösung der allgemeinen Gleichung fünften Grades\Fn{Man könnte sie nach den Darlegungen von \Sp{Klein} in „Ikos.“, S. 151 als die „\emph{Brioschi-Kroneckersche Methode}“ bezeichnen und ihr gegenüber die in \Go{or-1.6-s3}{§ 3}, \Go{or-f-FR2-147}{S. 147} besprochene die „\emph{Hermitesche Auflösungsmethode}“ nennen.} ist jedenfalls der ersten Lösungsmethode dadurch überlegen, daß in ihrem algebraischen Teile außer den beiden oft genannten Quadratwurzeln keine weiteren Irrationalitäten adjungiert werden. Die erste Methode erforderte demgegenüber noch die Lösung einer kubischen Hilfsgleichung, die wir übrigens wegen übergroßer Kompliziertheit nicht einmal aufstellten. Dies Sachverhältnis kann auch dann nicht anders werden, wenn wir über die Diagonalgleichung zur Bringschen Gleichung vorzudringen versuchen. Indessen hat dieser letztere Weg doch den Vorzug, \emph{daß die fragliche kubische Hilfsgleichung alsdann eine sehr zugängliche Gestalt annimmt.} Es handelt sich dann nämlich einfach um die Relation \Go{or-eq-348-9}{(9)} \Go{or-f-FR2-134}{S. 134} dritten bzw. zweiten Grades zwischen der Lösung \(v\) der Resolvente fünften Grades \Go{or-eq-344-4}{(4)} \Go{or-f-FR2-133}{S. 133} der Ikosaedergleichung und der zugehörigen Wurzel \(\sigma\) der Bringschen Gleichung \Go{or-eq-299-5}{(5)} \Go{or-f-FR2-115}{S. 115}\Fn{Noch einfacher ist die kubische Gleichung \Go{or-eq-354-2}{(2)} \Go{or-f-FR2-137}{S. 137} zwischen entsprechenden Wurzeln der Resolventen sechsten Grades.}. Die Diskriminante dieser kubischen Gleichung ist übrigens nicht etwa das Quadrat einer rationalen Funktion von \(v\), woraus eine Bemerkung von \Go{or-f-FR2-146}{S. 146} über die Galoissche Gruppe der kubischen Gleichung hervorgeht.

\Head{\SecKey{1.6-s6}\HeadMark{1.6-h398}{§ 6. Ikosaedergleichung als Resolvente der allgemeinen Gleichung fünften Grades}§ 6. Ikosaedergleichung als Resolvente der allgemeinen Gleichung fünften Grades.}
Als einparametrige Resolvente hat \Sp{Klein} in der Theorie des Ikosaeders und der Gleichungen fünften Grades die \emph{Ikosaedergleichung} in den Mittelpunkt seiner Betrachtung gestellt. Dies setzt voraus, daß die fünfte Wurzel der Einheit \(\varepsilon\), die wie \(\sqrt{5}\) eine \emph{akzessorische} Irrationalität der allgemeinen Gleichung fünften Grades ist, adjungiert wird. Insofern entspricht die Kleinsche Theorie der bekannten Kroneckerschen Forderung, überhaupt keine akzessorischen Irrationalitäten zum Gebrauch zuzulassen, noch weniger, als die im vorletzten Paragraphen vollzogene Transformation, die doch nur \(\sqrt{5}\) als numerische und für die allgemeine Gleichung akzessorische Irrationalität benutzt. Aber gerade die Ikosaedertheorie, die in so hohem Grade zum Verständnis auch der gesamten früheren Entwicklungen über Gleichungen fünften Grades beigetragen hat, zeigt uns, daß man beim Festhalten an der Kroneckerschen Forderung in Unkenntnis über wertvolle und interessante Entwicklungen bleiben würde.

Den Übergang von der allgemeinen Gleichung fünften Grades zur Ikosaedergleichung hat \Sp{Klein} in zwei Arten vollzogen. Die erste Methode knüpft an die Hauptgleichung:
\[\EqKey{or-eq-400-1}x^{5}+10bx^{2}+5cx+d=0\tag{1}\] \NFolio{FR2}{154}an, setzt also bereits die Adjunktion der ersten akzessorischen Quadratwurzel \Go{or-eq-363-8}{(8)} \Go{or-f-FR2-140}{S. 140} der ursprünglichen Gleichung \Go{or-eq-360-1}{(1)} \Go{or-f-FR2-139}{S. 139} voraus. Der Übergang von \Go{or-eq-400-1}{(1)} zur Ikosaedergleichung vollzieht sich dann einfach durch Wiederholung der Überlegung von \Go{or-f-FR2-122}{S. 122} ff., wobei nur an einigen Stellen ein Vorzeichenwechsel in den Formeln einzutreten hat.

Die in eine bestimmte Anordnung gebrachten Wurzeln \(x_0\), \(x_1\), \(\cdots\), \(x_4\) der Hauptgleichung \Go{or-eq-400-1}{(1)} liefern einen gewissen Punkt auf der Hauptfläche, die wir zunächst in „Pentaederkoordinaten“ darstellten. Der erste Schritt ist, daß wir in \(\mathbf{R}_{3}\) durch Benutzung der \emph{Lagrangeschen Solventen} Tetraederkoordinaten \(z_k\) einführen:
\[\EqKey{or-eq-401-2}5z_k=x_0+\varepsilon^{k}x_1+\varepsilon^{2k}x_2+\varepsilon^{3k}x_3+\varepsilon^{4k}x_4=(\varepsilon^{k}, x),\quad k=1, 2, 3, 4\text{\FnM{or1}},\tag{2}\]\FnT{or1}{Bei Einhaltung der Bezeichnung \GoV{I}{or-eq-1179-3}{(3)} in \GoV{I}{or-f-FR1-413}{I, 413} sollte die rechte Seite der Gleichung \text{\Go{or-eq-401-2}{(2)}} eigentlich \((\varepsilon^{-k}, x)\) heißen.}
in denen sich die Pentaederkoordinaten umgekehrt so darstellen:
\[\EqKey{or-eq-401-3}x_{\nu}=\varepsilon^{-\nu}z_1+\varepsilon^{-2\nu}z_2+\varepsilon^{-3\nu}z_3+\varepsilon^{-4\nu}z_4,\quad \nu=0, 1, \cdots, 4.\tag{3}\]
Die symmetrische Permutationsgruppe der \(x\) liefert für die \(z\) eine quaternäre Substitutionsgruppe \(\mathfrak{G}_{120}\), die aus den beiden Substitutionen:
\[z_1'=\varepsilon^{4}z_1,\quad z_2'=\varepsilon^{3}z_2,\quad z_3'=\varepsilon^{2}z_3,\quad z_4'=\varepsilon z_4,\tag{4}\]
\[\left\{\begin{aligned} \sqrt{5}z_1'&=\frac{1+\sqrt{5}}{2}z_1+z_2-z_3+\frac{1-\sqrt{5}}{2}\Sic{38}z_4, \\ \sqrt{5}z_2'&=z_1-\frac{1-\sqrt{5}}{2}z_2+\frac{1+\sqrt{5}}{2}z_3-z_4, \\ \sqrt{5}z_3'&=-z_1+\frac{1+\sqrt{5}}{2}z_2-\frac{1-\sqrt{5}}{2}z_3+z_4, \\ \sqrt{5}z_4'&=-\frac{1-\sqrt{5}}{2}z_1-z_2+z_3+\frac{1+\sqrt{5}}{2}z_4 \end{aligned}\right.\tag{5}\]
erzeugbar sind\Fn{Hier liegt gegenüber den Formeln \Go{or-eq-315-5}{(5)} \Go{or-f-FR2-122}{S. 122} eine Vorzeichenabweichung vor. Der Grund ist, daß die jener Substitution zugrunde liegende Permutation der Formen \(\varphi\) noch mit einem gleichzeitigen Zeichenwechsel der \(\varphi\) kombiniert war. Für die weiteren Formeln ist diese Vorzeichenabweichung ohne Folge, da nur noch Quotienten der \(z\) zur Benutzung kommen.}. Die Substitutionen der quaternären \(\mathfrak{G}_{120}\) haben zur Hälfte die Determinante 1, zur Hälfte \(-1\); die unimodularen Substitutionen liefern den Normalteiler \(\mathfrak{G}_{60}\). Die Gleichung der Hauptfläche in Tetraederkoordinaten ist:
\[z_1z_4+z_2z_3=0.\tag{6}\]
Die Einführung der Koordinaten \(\lambda\), \(\mu\) auf der Hauptfläche geschieht genau wie \Go{or-f-FR2-124}{S. 124} durch die Gleichungen:
\[\EqKey{or-eq-401-7}\lambda=-\frac{z_1}{z_2}=\frac{z_3}{z_4},\quad \mu=\frac{z_1}{z_3}=-\frac{z_2}{z_4}.\tag{7}\] \NFolio{FR2}{155}Die \(\mathfrak{G}_{120}\) setzt sich in eine Gruppe von \(\lambda\), \(\mu\)-Substitutionen um, die aus den beiden Substitutionen \Go{or-eq-320-5}{(5)} und \Go{or-eq-320-6}{(6)} \Go{or-f-FR2-124}{S. 124} ff. erzeugbar ist. Die Spaltung der \(\lambda\), \(\mu\) in homogene Größen \(\lambda_1\), \(\lambda_2\) und \(\mu_1\), \(\mu_2\) geschieht wie \Go{or-f-FR2-125}{S. 125}. Setzt man in Übereinstimmung mit \Go{or-eq-401-7}{(7)}:
\[\EqKey{or-eq-401-8}z_1=\lambda_1\mu_1,\quad z_2=-\lambda_2\mu_1,\quad z_3=\lambda_1\mu_2,\quad z_4=\lambda_2\mu_2,\tag{8}\]
so hat man als homogene erzeugende Substitutionen die unter \Go{or-eq-322-10}{(10)} und \Go{or-eq-322-11}{(11)} \Go{or-f-FR2-126}{S. 126} angegebenen. Der alternierenden Permutationsgruppe der \(x_k\) entspricht jetzt homomorph die \emph{homogene Ikosaedergruppe}, der \(\lambda_1\), \(\lambda_2\) und \(\mu_1\), \(\mu_2\) gleichzeitig unterworfen sind. Die erzeugenden Substitutionen sind:
\[\lambda_1'=\varepsilon^{3}\lambda_1,\quad \lambda_2'=\varepsilon^{2}\lambda_2,\quad \mu_1'=\varepsilon\mu_1,\quad \mu_2'=\varepsilon^{4}\mu_2,\tag{9}\]
\[\left\{\begin{aligned} \sqrt{5}\lambda_1'&=+(\varepsilon-\varepsilon^{4})\lambda_1-(\varepsilon^{2}-\varepsilon^{3})\lambda_2, \\ \sqrt{5}\lambda_2'&=-(\varepsilon^{2}-\varepsilon^{3})\lambda_1-(\varepsilon-\varepsilon^{4})\lambda_2, \\ -\sqrt{5}\mu_1'&=+(\varepsilon^{2}-\varepsilon^{3})\mu_1-(\varepsilon^{4}-\varepsilon)\mu_2, \\ -\sqrt{5}\mu_2'&=-(\varepsilon^{4}-\varepsilon)\mu_1-(\varepsilon^{2}-\varepsilon^{3})\mu_2. \end{aligned}\right.\tag{10}\]
Die \(\lambda\)-Substitution geht in die gleichzeitige \(\mu\)-Substitution durch Ersatz von \(\varepsilon\) durch \(\varepsilon^{2}\) über, wobei \(\sqrt{5}\) Zeichenwechsel erfährt.

Um jetzt von der Hauptgleichung \Go{or-eq-400-1}{(1)} zur Ikosaedergleichung zu gelangen, adjungieren wir auch noch die Quadratwurzel \(\sqrt{D}\) der in \Go{or-eq-368-8}{(8)} \Go{or-f-FR2-142}{S. 142} berechneten Diskriminante \(D\), womit, da \(\varepsilon\) bereits adjungiert ist, auch \(\sqrt{5D}\) rational bekannt ist. Die Gruppe der Gleichung \Go{or-eq-400-1}{(1)} ist dann die alternierende \(\mathfrak{G}_{60}\). Ihre Wurzeln nennen wir in der gewählten Reihenfolge jetzt wieder \(\alpha_0\), \(\alpha_1\), \(\cdots\), \(\alpha_4\). Dem Galoisschen Körper \((\mathfrak{R},\penalty300  \varepsilon,\penalty300  \alpha_0,\penalty300  \alpha_1,\penalty300  \cdots,\penalty300  \alpha_4)\) entnehmen wir die Funktion:
\[\EqKey{or-eq-402-11}\lambda=-\frac{(\varepsilon, \alpha)}{(\varepsilon^{2}, \alpha)}\tag{11}\]
und bilden die ihr zugehörige Resolvente der Gleichung \Go{or-eq-400-1}{(1)} bei Zugrundelegung des Körpers \((\mathfrak{R},\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  \varepsilon,\penalty300  \sqrt{D})\). Den sechzig geraden Permutationen der \(\alpha_0\), \(\alpha_1\), \(\cdots\), \(\alpha_4\) entsprechen die sechzig Ikosaedersubstitutionen von \(\lambda\). Die aus \Go{or-eq-154-4}{(4)} oder \Go{or-eq-154-5}{(5)} \Go{or-f-FR2-56}{S. 56} zu entnehmende rationale Funktion sechzigsten Grades von \(\lambda\):
\[Z(\lambda)=-\frac{\varphi(\lambda, 1)^{3}}{1728\chi(\lambda, 1)^{5}}\tag{12}\]
ist bei diesen 60 Substitutionen invariant und demnach als Funktion der \(\alpha_0\), \(\alpha_1\), \(\cdots\), \(\alpha_4\) eine zur alternierenden \(\mathfrak{G}_{60}\) gehörende, mithin im Körper \((\mathfrak{R},\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  \varepsilon,\penalty300  \sqrt{D})\) enthaltene Funktion. Als solche der variabel zu denkenden Größen \(b\), \(c\), \(d\), \(\sqrt{D}\) heiße sie \(R(b,\penalty300  c,\penalty300  d,\penalty300  \sqrt{D})\). \emph{Dann ist die zur gewählten Funktion} \Go{or-eq-402-11}{(11)} \emph{gehörende Resolvente der Gleichung} \Go{or-eq-400-1}{(1)}:
\[\EqKey{or-eq-402-13}\varphi(\lambda, 1)^{3}+1728R(b, c, d, \sqrt{D})\chi(\lambda, 1)^{5}=0\tag{13}\] \NFolio{FR2}{156}\emph{die Ikosaedergleichung sechzigsten Grades mit dem einen Parameter \(R\).} Sie ist eine „Normalgleichung“, deren Galoissche Gruppe nach den vollzogenen Adjunktionen mit der Ikosaeder-\(\mathfrak{G}_{60}\) isomorph ist.

Wir haben hiermit eine \emph{dritte Methode der Auflösung der allgemeinen Gleichung fünften Grades} gewonnen\Fn{Will man auch hier eine Personalbenennung bevorzugen, so hat man die Methode als Kleinsche zu bezeichnen.}. \emph{Der algebraische Teil dieser Auflösungsart besteht in der Transformation der allgemeinen Gleichung fünften Grades in die einparametrige Ikosaedergleichung} \Go{or-eq-402-13}{(13)}\Fn{Wegen der expliziten Darstellung von \(R(b,\penalty300  c,\penalty300  d,\penalty300  \sqrt{D})\) vgl. man „Ikos.“, S. 182 ff., insbesondere die Gleichungen (35) und (36) S. 193 daselbst.}; \emph{über die transzendente Lösung der Ikosaedergleichung durch Modulfunktionen ist bereits} \Go{or-f-FR2-98}{S. 98} ff. \emph{das Weitere ausgeführt.}

\Sp{Klein}\Fn{Vgl. „Ges. Abh.“ II, 484.} stellt die „Ikosaedergleichung“ in Parallele zu den „reinen Gleichungen“, wobei der Lösung jener Gleichung durch Modulfunktionen die transzendente Lösung der reinen Gleichungen durch den Logarithmus entspricht. Der Anteil der Algebra an der Lösung ist dann auf der einen Seite die Transformation der allgemeinen Gleichung fünften Grades auf die Ikosaedergleichung, auf der anderen Seite die Reduktion allgemeiner zyklischer Gleichungen auf reine Gleichungen\Fn{Vgl. die Entwicklungen in \GoV{I}{or-f-FR1-413}{I, 413} ff.}.

\Head{\SecKey{1.6-s7}\HeadMark{1.6-h405}{§ 7. Schar der Hauptresolventen}§ 7. Schar der Hauptresolventen.}
Über die letzten Sätze des \Go{or-1.6-s6}{§ 6} hinaus ist nun die Ikosaedertheorie, wie schon angedeutet, für das Verständnis auch anderer, zum Teil schon gegebener Entwicklungen sehr wertvoll. Insbesondere gehen wir nochmals zurück auf die beiden Scharen von Hauptresolventen, die in \Go{or-1.6-s2}{§ 2} \Go{or-f-FR2-141}{S. 141} ff. entwickelt wurden. Bei bestimmter Anordnung der Wurzeln wurden uns diese beiden Scharen von Hauptresolventen durch die Punkte derjenigen beiden Geraden der Hauptfläche geliefert, die zu den „Parameterwerten“:
\[\EqKey{or-eq-406-1}\lambda=-\frac{(\varepsilon, \alpha)}{(\varepsilon^{2}, \alpha)},\quad \mu=\frac{(\varepsilon, \alpha)}{(\varepsilon^{3}, \alpha)}\tag{1}\]
gehören, unter \(\alpha_0\), \(\alpha_1\), \(\cdots\), \(\alpha_4\) die Wurzeln der zunächst erreichten Hauptresolvente:
\[\EqKey{or-eq-406-2}x^{5}+10bx^{2}+5cx+d=0\tag{2}\]
verstanden, und zwar in der gewählten Anordnung. Um die beiden Scharen voneinander zu trennen, hatten wir \(\sqrt{5D}\) zu adjungieren, wobei die Bevorzugung eines bestimmten Vorzeichens dieser Quadratwurzel auf die Auswahl einer bestimmten unter den beiden Scharen hinauslief. Wir denken dasjenige Vorzeichen gewählt, das zur Geraden des Parameters \(\lambda\) hinführt. Es hat dann \(\lambda\) den bestimmten Wert \Go{or-eq-406-1}{(1)}, während \(\mu\), um die ganze Gerade zu beschreiben, alle möglichen Werte durchlaufen muß.

\NFolio{FR2}{157}Es ist nun zunächst möglich, die Wurzeln der Hauptresolventen der ausgewählten Schar auf Grund der Formeln von \Go{or-1.6-s6}{§ 6} in einfacher Weise darzustellen. Wir erklären etwa die Werte \(\lambda_1\), \(\lambda_2\) durch:
\[\EqKey{or-eq-407-3}\lambda_1=(\varepsilon, \alpha),\quad \lambda_2=-(\varepsilon^{2}, \alpha),\tag{3}\]
die also mit der Gleichung \Go{or-eq-406-2}{(2)} und der Anordnung ihrer Wurzeln bestimmt sind, und verstehen unter \(\mu_1\), \(\mu_2\) zwei endliche und nicht zugleich verschwindende Variable. \emph{Dann sind entsprechend den Gleichungen} \Go{or-eq-401-3}{(3)} \emph{und} \Go{or-eq-401-8}{(8)} \Go{or-1.6-s6}{§ 6} \emph{die Wurzeln der Hauptresolvente gegeben durch:}
\[\EqKey{or-eq-407-4}x_{\nu}=\varepsilon^{-\nu}\lambda_1\mu_1-\varepsilon^{-2\nu}\lambda_2\mu_1+\varepsilon^{-3\nu}\lambda_1\mu_2+\varepsilon^{-4\nu}\lambda_2\mu_2,\quad \nu=0, 1, \cdots, 4.\tag{4}\]

Die Potenzsummen dieser Größen sind bereits, soweit wir sie hier nötig haben, in den Rechnungen von \Go{or-f-FR2-123}{S. 123} ff. festgestellt. Benutzen wir für die Potenzsummen die Bezeichnungen \GoV{I}{or-eq-313-1}{(1)} in \GoV{I}{or-f-FR1-101}{I, 101}, so ergibt sich:
\[\EqKey{or-eq-408-5}\left\{\begin{aligned} \frac{1}{15}p_3&=\lambda_1^{3}\mu_1^{2}\mu_2+\lambda_1^{2}\lambda_2\mu_2^{3}+\lambda_1\lambda_2^{2}\mu_1^{3}-\lambda_2^{3}\mu_1\mu_2^{2}, \\ \frac{1}{20}p_4&=\lambda_1^{4}\mu_1\mu_2^{3}-\lambda_1^{3}\lambda_2\mu_1^{4}-3\lambda_1^{2}\lambda_2^{2}\mu_1^{2}\mu_2^{2}+\lambda_1\lambda_2^{3}\mu_2^{4}-\lambda_2^{4}\mu_1^{3}\mu_2, \\ \frac{1}{5}p_5&=\lambda_1^{5}(\mu_1^{5}+\mu_2^{5})-10\lambda_1^{4}\lambda_2\mu_1^{3}\mu_2^{2}+10\lambda_1^{3}\lambda_2^{2}\mu_1\mu_2^{4}+10\lambda_1^{2}\lambda_2^{3}\mu_1^{4}\mu_2 \\ &+10\lambda_1\lambda_2^{4}\mu_1^{2}\mu_2^{3}-\lambda_2^{5}(\mu_1^{5}-\mu_2^{5}). \end{aligned}\right.\tag{5}\]
Der in der ersten Gleichung rechts stehende Ausdruck möge durch \(B(\lambda, \mu)\) bezeichnet werden, da er, gleich 0 gesetzt, die auf der Hauptfläche gelegene „Bringsche Kurve“ darstellt. Für die rechten Seiten der zweiten und dritten Gleichung \Go{or-eq-408-5}{(5)} nehmen wir die schon in \Go{or-eq-324-13}{(13)} und \Go{or-eq-324-14}{(14)} \Go{or-f-FR2-126}{S. 126} eingeführten Bezeichnungen \(X(\lambda, \mu)\) und \(\Phi(\lambda, \mu)\) wieder auf. Man gelangt zu dem Satze: \emph{Die ausgewählte Schar der Hauptresolventen ist darstellbar in der Gestalt:}
\[\EqKey{or-eq-408-6}x^{5}-5B(\lambda, \mu)x^{2}-5X(\lambda, \mu)x-\Phi(\lambda, \mu)=0,\tag{6}\]
\emph{wo \(\lambda_1\), \(\lambda_2\) durch} \Go{or-eq-407-3}{(3)} \emph{gegeben sind und \(\mu_1\), \(\mu_2\) zwei endliche, nicht zugleich verschwindende variable Parameter bedeuten.}

Eine dieser Gleichungen ist uns bereits begegnet. Setzt man nämlich:
\[\EqKey{or-eq-409-7}\mu_1=\lambda_1^{2}(\lambda_1^{5}-7\lambda_2^{5}),\quad \mu_2=\lambda_2^{2}(7\lambda_1^{5}+\lambda_2^{5}),\tag{7}\]
so ergibt sich:
\[\EqKey{or-eq-409-8}x_{\nu}=(\varepsilon^{4\nu}\lambda_1^{3}-\varepsilon^{3\nu}\lambda_1^{2}\lambda_2)(\lambda_1^{5}-7\lambda_2^{5})+(\varepsilon^{2\nu}\lambda_1\lambda_2^{2}+\varepsilon^{\nu}\lambda_2^{3})(7\lambda_1^{5}+\lambda_2^{5}),\tag{8}\]
und damit haben wir in etwas veränderter Anordnung die in \Go{or-eq-175-10}{(10)} \Go{or-f-FR2-64}{S. 64} erklärten fünf Formen \(h_{\nu}(\lambda_1, \lambda_2)\) wiedergewonnen: \emph{Für die Parameterwerte} \Go{or-eq-409-7}{(7)} \emph{geht die Gleichung} \Go{or-eq-408-6}{(6)} \emph{in die Resolvente} \Go{or-eq-176-11}{(11)} \Go{or-f-FR2-64}{S. 64} \emph{der Ikosaedergleichung über.} Multipliziert man die Form achten Grades \(h_{\nu}(\lambda_1, \lambda_2)\) mit der in \Go{or-eq-173-3}{(3)} \Go{or-f-FR2-62}{S. 62} gegebenen Form sechsten Grades \(f_{\nu}(\lambda_1, \lambda_2)\), die die Wurzel der Diagonalgleichung \Go{or-eq-173-5}{(5)} \Go{or-f-FR2-63}{S. 63} war, so ergibt sich bei zweckmäßiger Anordnung als Produkt:
\[\EqKey{or-eq-409-9}\begin{aligned} h_{\nu}(\lambda_1, \lambda_2)f_{\nu}(\lambda_1, \lambda_2)&=(\varepsilon^{4\nu}\lambda_1-\varepsilon^{3\nu}\lambda_2)\cdot\lambda_2^{3}(26\lambda_1^{10}-39\lambda_1^{5}\lambda_2^{5}-\lambda_2^{10}) \\ &+(\varepsilon^{2\nu}\lambda_1+\varepsilon^{\nu}\lambda_2)\cdot\lambda_1^{3}(\lambda_1^{10}-39\lambda_1^{5}\lambda_2^{5}-26\lambda_2^{10}). \end{aligned}\tag{9}\] \NFolio{FR2}{158}\emph{Auch diese fünf Formen sind die Wurzeln einer Resolvente fünften Grades der Ikosaedergleichung, die sich der Schar} \Go{or-eq-408-6}{(6)} \emph{einordnet, nämlich für:}
\[\left\{\begin{aligned} \mu_1&=\lambda_2^{3}(26\lambda_1^{10}-39\lambda_1^{5}\lambda_2^{5}-\lambda_2^{10}), \\ \mu_2&=\lambda_1^{3}(\lambda_1^{10}-39\lambda_1^{5}\lambda_2^{5}-26\lambda_2^{10}), \end{aligned}\right.\tag{10}\]
wie man durch Vergleich von \Go{or-eq-407-4}{(4)} und \Go{or-eq-409-9}{(9)} sofort feststellt. Die drei Koeffizienten dieser Resolvente sind Ikosaederformen der Grade 42, 56 und 70, also abgesehen von konstanten Faktoren gleich \(\psi\chi\), \(\varphi\chi^{3}\) und \(\varphi^{2}\psi\). Man bestimmt diese Konstanten leicht und findet als Resolvente fünften Grades der Formen \Go{or-eq-409-9}{(9)}:
\[x^{5}-5\psi\chi x^{2}-5\cdot 27\varphi\chi^{3}x-\varphi^{2}\psi=0.\tag{11}\]

Die Gleichung \Go{or-eq-409-8}{(8)} können wir auch in die Gestalt setzen:
\[h_{\nu}(\lambda_1, \lambda_2)=(\varepsilon^{4\nu}\lambda_1-\varepsilon^{3\nu}\lambda_2)\cdot\lambda_1^{2}(\lambda_1^{5}-7\lambda_2^{5})+(\varepsilon^{2\nu}\lambda_1+\varepsilon^{\nu}\lambda_2)\cdot\lambda_2^{2}(7\lambda_1^{5}+\lambda_2^{5}).\]
Durch Zusatz der Gleichung \Go{or-eq-409-9}{(9)} finden wir ein System linearer Gleichungen für \((\varepsilon^{4\nu}\lambda_1-\varepsilon^{3\nu}\lambda_2)\) und \((\varepsilon^{2\nu}\lambda_1+\varepsilon^{\nu}\lambda_2)\), dessen Determinante man leicht zu \(\varphi(\lambda_1, \lambda_2)\) berechnet. Nach Lösung dieser Gleichungen in bezug auf \((\varepsilon^{4\nu}\lambda_1-\varepsilon^{3\nu}\lambda_2)\), \((\varepsilon^{2\nu}\lambda_1+\varepsilon^{\nu}\lambda_2)\) wolle man die gefundenen Ausdrücke in
\[x_{\nu}=(\varepsilon^{4\nu}\lambda_1-\varepsilon^{3\nu}\lambda_2)\mu_1+(\varepsilon^{2\nu}\lambda_1+\varepsilon^{\nu}\lambda_2)\mu_2\]
eintragen und dabei statt der \(\mu_1\), \(\mu_2\) neue Parameter \(m_1\), \(m_2\) einführen, die man erklärt durch:
\[\left\{\begin{aligned} &\lambda_1^{3}(\lambda_1^{10}-39\lambda_1^{5}\lambda_2^{5}-26\lambda_2^{10})\mu_1-\lambda_2^{3}(26\lambda_1^{10}-39\lambda_1^{5}\lambda_2^{5}-\lambda_2^{10})\mu_2=m_1\varphi\psi, \\ &-\lambda_2^{2}(7\lambda_1^{5}+\lambda_2^{5})\mu_1+\lambda_1^{2}(\lambda_1^{5}-7\lambda_2^{5})\mu_2=m_2\varphi\chi^{2}. \end{aligned}\right.\tag{12}\]
\emph{Die lineare Schar der Wurzeln unserer Hauptresolvente} \Go{or-eq-408-6}{(6)} \emph{stellt sich dann in der Gestalt:}
\[\EqKey{or-eq-410-13}x_{\nu}=m_1(\psi h_{\nu})+m_2(\chi^{2}f_{\nu}h_{\nu})\tag{13}\]
\emph{dar, wo \(m_1\), \(m_2\) zwei endliche, nicht zugleich verschwindende Parameter sind.} Die Zusatzfaktoren \(\psi\) und \(\chi^{2}\) bezwecken, die Ausdrücke \(\psi h_{\nu}\) und \(\chi^{2}f_{\nu}h_{\nu}\) zu Formen gleichen Grades in \(\lambda_1\), \(\lambda_2\) zu machen. Zu den beiden besonderen Resolventen wird man geführt, indem man erstens \(m_1=\psi^{-1}\), \(m_2=0\) und zweitens \(m_1=0\), \(m_2=\chi^{-2}\) setzt.

Die Transformation der Hauptgleichung fünften Grades auf die einparametrige Diagonalgleichung, die in \Go{or-1.6-s4}{§ 4} \Go{or-f-FR2-148}{S. 148} ff. ausgeführt wurde, wird aus den letzten Darlegungen erst verständlich. Es ist nämlich die Wurzelschar \Go{or-eq-410-13}{(13)} eben dieselbe, die wir \Go{or-f-FR2-143}{S. 143} durch:
\[x_{\nu}=t\Phi(\alpha_{\nu})+s\Psi(\alpha_{\nu})\]
darstellten. Die besonderen \Go{or-f-FR2-149}{S. 149} dieser Schar entnommenen Wurzeln:
\[\EqKey{or-eq-411-14}k\Phi(\alpha_{\nu})+l\Psi(\alpha_{\nu}),\quad m\Phi(\alpha_{\nu})+n\Psi(\alpha_{\nu})\tag{14}\] \NFolio{FR2}{159}stellen sich in der Schar \Go{or-eq-410-13}{(13)} einfach in den Gestalten \(f_{\nu}h_{\nu}\), \(h_{\nu}\) dar, d. h. sie liefern unsere beiden vorhin besonders betrachteten Resolventen. Für den Quotienten der Wurzeln \Go{or-eq-411-14}{(14)} haben wir dann:
\[x_{\nu}'=\frac{k\Phi(\alpha_{\nu})+l\Psi(\alpha_{\nu})}{m\Phi(\alpha_{\nu})+n\Psi(\alpha_{\nu})}=\frac{f_{\nu}h_{\nu}}{h_{\nu}}=f_{\nu},\]
so daß die \(x_{\nu}'\) die Wurzeln der Diagonalgleichung \Go{or-eq-395-3}{(3)} \Go{or-f-FR2-152}{S. 152} sind.

\Head{\SecKey{1.6-s8}\HeadMark{1.6-h412}{§ 8. Zweiter Weg von der allgemeinen Gleichung zum Ikosaeder}§ 8. Zweiter Weg von der allgemeinen Gleichung zum Ikosaeder.}
\Sp{Klein} hat noch eine zweite Methode entwickelt, von der allgemeinen Gleichung fünften Grades zum Ikosaeder überzugehen. Wir gehen auch auf diese Methode hier kurz ein, da sie einmal im folgenden Abschnitt auf die Gleichungen sechsten Grades übertragen werden soll und andererseits mit den noch zu besprechenden Untersuchungen von \Sp{Kronecker} und \Sp{Brioschi} über Gleichungen fünften Grades enge zusammenhängt.

Die allgemeine Gleichung fünften Grades wird als gegeben vorausgesetzt, ihre Wurzeln werden wie bisher durch \(\alpha_0\), \(\alpha_1\), \(\cdots\), \(\alpha_4\) bezeichnet. Adjungiert sei sogleich die Quadratwurzel der Diskriminante, also eine natürliche Irrationalität, so daß die Gruppe der Gleichung die alternierende \(\mathfrak{G}_{60}\) ist. Die neue Betrachtung beruht nun namentlich auf dem Gebrauch der \emph{Resolvente sechsten Grades} der Gleichung fünften Grades, die zu den sechs konjugierten Teilern \(\mathfrak{G}_{10}\) vom Diedertypus gehört. Unter \(S\), \(T\) und \(U\) verstehen wir folgende drei Permutationen der \(\mathfrak{G}_{60}\), die den gleichbenannten Ikosaedersubstitutionen entsprechen:
\[\begin{aligned} S&=\begin{pmatrix} \alpha_0, & \alpha_1, & \alpha_2, & \alpha_3, & \alpha_4 \\ \alpha_1, & \alpha_2, & \alpha_3, & \alpha_4, & \alpha_0 \end{pmatrix}, \\ T&=\begin{pmatrix} \alpha_0, & \alpha_1, & \alpha_2, & \alpha_3, & \alpha_4 \\ \alpha_0, & \alpha_2, & \alpha_1, & \alpha_4, & \alpha_3 \end{pmatrix}, \\ U&=\begin{pmatrix} \alpha_0, & \alpha_1, & \alpha_2, & \alpha_3, & \alpha_4 \\ \alpha_4, & \alpha_3, & \alpha_2, & \alpha_1, & \alpha_0 \end{pmatrix}. \end{aligned}\]
\(S\) und \(T\) erzeugen die ganze \(\mathfrak{G}_{60}\), und aus \(S\) und \(U\) entsteht eine erste unter den Diedergruppen \(\mathfrak{G}_{10}\).

Die einfachsten Funktionen der ausgewählten \(\mathfrak{G}_{10}\) sind:
\[\left\{\begin{aligned} \alpha_0\alpha_1+\alpha_1\alpha_2+\alpha_2\alpha_3+\alpha_3\alpha_4+\alpha_4\alpha_0, \\ \alpha_0\alpha_2+\alpha_2\alpha_4+\alpha_4\alpha_1+\alpha_1\alpha_3+\alpha_3\alpha_0, \end{aligned}\right.\tag{1}\]
und es ist nach dem Lagrangeschen Satze in einer unter ihnen und den Koeffizienten der Gleichung sowie der Wurzel \(\sqrt{D}\) jede andere Funktion der \(\mathfrak{G}_{10}\) darstellbar. In den Arbeiten von Kronecker und Brioschi sind indessen andere Funktionen zugrunde gelegt. Kronecker gibt in seiner ersten Mitteilung von 1858 nur kurz an, daß er mit dem Qnadrat\Sic{39} einer ziemlich komplizierten Funktion fünften Grades der \(\alpha_k\) gearbeitet habe\Fn{Die Funktion ist in „Ikos.“, S. 154, unter (29) angegeben.} \NFolio{FR2}{160}und notiert dann nur noch die mit dieser Funktion erhaltenen Ergebnisse. Dabei macht Kronecker entgegen seinem später verfochtenen Prinzip Gebrauch von akzessorischen Irrationalitäten. Bei Brioschi findet sich die Funktion\Fn{Die Indizes der Funktionen werden hier wie \Go{or-f-FR2-70}{S. 70} ff. gewählt.}:
\[\EqKey{or-eq-415-2}v_{\infty}=(\alpha_0-\alpha_1)(\alpha_1-\alpha_2)(\alpha_2-\alpha_3)(\alpha_3-\alpha_4)(\alpha_4-\alpha_0),\tag{2}\]
die nur erst bei \(S\) unverändert bleibt, aber bei Ausübung von \(U\) Zeichenwechsel erfährt. Dasselbe gilt von der Funktion:
\[w_{\infty}=(\alpha_0-\alpha_2)(\alpha_2-\alpha_4)(\alpha_4-\alpha_1)(\alpha_1-\alpha_3)(\alpha_3-\alpha_0),\tag{3}\]
die mit \(v_{\infty}\) multipliziert als Produkt \(\sqrt{D}\) liefert:
\[\EqKey{or-eq-415-4}v_{\infty}\cdot w_{\infty}=\sqrt{D}.\tag{4}\]

Es gehe nun die Funktion \(v_{\infty}\) durch die Permutation \(T\) in \(v_0\) über, \(v_0\) aber durch \(S^{\nu}\) in \(v_{\nu}\); dann hat man ausführlich:
\[\EqKey{or-eq-416-5}\left\{\begin{aligned} v_0&=(\alpha_0-\alpha_2)(\alpha_2-\alpha_1)(\alpha_1-\alpha_4)(\alpha_4-\alpha_3)(\alpha_3-\alpha_0), \\ v_1&=(\alpha_1-\alpha_3)(\alpha_3-\alpha_2)(\alpha_2-\alpha_0)(\alpha_0-\alpha_4)(\alpha_4-\alpha_1), \\ v_2&=(\alpha_2-\alpha_4)(\alpha_4-\alpha_3)(\alpha_3-\alpha_1)(\alpha_1-\alpha_0)(\alpha_0-\alpha_2), \\ v_3&=(\alpha_3-\alpha_0)(\alpha_0-\alpha_4)(\alpha_4-\alpha_2)(\alpha_2-\alpha_1)(\alpha_1-\alpha_3), \\ v_4&=(\alpha_4-\alpha_1)(\alpha_1-\alpha_0)(\alpha_0-\alpha_3)(\alpha_3-\alpha_2)(\alpha_2-\alpha_4). \end{aligned}\right.\tag{5}\]
Entsprechend bezeichnen wir die aus \(w_{\infty}\) hervorgehenden Funktionen durch \(w_0\), \(w_1\), \(\cdots\), \(w_4\). Aus \Go{or-eq-415-2}{(2)} und \Go{or-eq-416-5}{(5)} ergibt sich leicht: Die Wirkung der Permutationen \(S\) und \(T\) auf die sechs Funktionen \(v\) ist:
\[\left\{\begin{aligned} (S)\quad v_{\infty}'=v_{\infty},\quad v_0'=v_1,\quad v_1'=v_2,\quad v_2'=v_3,\quad v_3'=v_4,\quad v_4'=v_0, \\ (T)\quad v_{\infty}'=v_0,\quad v_0'=v_{\infty},\quad v_1'=v_4,\quad v_2'=-v_2,\quad v_3'=-v_3,\quad v_4'=v_1, \end{aligned}\right.\tag{6}\]
und genau dieselben Substitutionen erfahren die sechs Funktionen \(w\), wie aus \Go{or-eq-415-4}{(4)} leicht hervorgeht. In:
\[\EqKey{or-eq-416-7}\beta_{\infty}=(mv_{\infty}+nw_{\infty})^{2},\quad \beta_{\nu}=(mv_{\nu}+nw_{\nu})^{2},\quad \nu=0, 1, \cdots, 4\tag{7}\]
haben wir demnach sechs konjugierte Scharen von Funktionen unserer Diedergruppen \(\mathfrak{G}_{10}\) gewonnen, die sich bei Ausübung der Permutationen \(S\) und \(T\) selbst so permutieren:
\[\EqKey{or-eq-416-8}S=\begin{pmatrix} \beta_{\infty}, & \beta_0, & \beta_1, & \beta_2, & \beta_3, & \beta_4 \\ \beta_{\infty}, & \beta_1, & \beta_2, & \beta_3, & \beta_4, & \beta_0 \end{pmatrix},\quad T=\begin{pmatrix} \beta_{\infty}, & \beta_0, & \beta_1, & \beta_2, & \beta_3, & \beta_4 \\ \beta_0, & \beta_{\infty}, & \beta_4, & \beta_2, & \beta_3, & \beta_1 \end{pmatrix}.\tag{8}\]
Dabei sind \(m\), \(n\) zwei Parameter, über die wir noch verfügen können.

Die aufzustellende Resolvente sechsten Grades wird übrigens nicht unmittelbar die Funktionen \Go{or-eq-416-7}{(7)} zu Wurzeln haben, wenn sie auch mit diesen Funktionen nahe verwandt ist. Wir kommen hierauf unten zurück und verweilen zunächst bei den Quadratwurzeln der \(\beta\), die wir als eindeutige Funktionen der Wurzeln \(\alpha\) so schreiben:
\[\EqKey{or-eq-417-9}\sqrt{\beta_{\infty}}=mv_{\infty}+nw_{\infty},\quad \sqrt{\beta_{\nu}}=mv_{\nu}+nw_{\nu},\quad \nu=0, 1, \cdots, 4.\tag{9}\] \NFolio{FR2}{161}Gegenüber den Permutationen \(S\) und \(T\) zeigen sie das Verhalten der Funktionen \(v\) und \(w\), d. h. sie erfahren die Permutationen \Go{or-eq-416-8}{(8)}, wobei jedoch \(\sqrt{\beta_2}\), \(\sqrt{\beta_3}\) gegenüber \(T\) noch einen Zeichenwechsel erleiden. Hieran schließen wir mit \Sp{Klein}\Fn{Vgl. insbesondere die kurze Skizze des Gedankenganges in „Ges. Abh.“ II, 487 ff.} folgende Betrachtung:

Wir adjungieren die fünfte Einheitswurzel \(\varepsilon\) und führen die beiden homogenen Variablen \(\lambda_1\), \(\lambda_2\) ein, die den Ikosaedersubstitutionen unterworfen werden sollen. Aus ihnen berechnen wir nach \Go{or-eq-192-12}{(12)} \Go{or-f-FR2-71}{S. 71} die Verbindungen zweiten Grades:
\[u_0=\lambda_1\lambda_2,\quad u_1=\lambda_1^{2},\quad u_2=-\lambda_2^{2},\tag{10}\]
die nach \Go{or-f-FR2-71}{S. 71} bei den Erzeugenden \(S\) und \(T\) die ternären Substitutionen:
\[u_0'=u_0,\quad u_1'=\varepsilon u_1,\quad u_2'=\varepsilon^{4}u_2,\tag{\(S\)}\]
\[\left\{\begin{aligned} \sqrt{5}u_0'&=u_0+u_1+u_2, \\ \sqrt{5}u_1'&=2u_0+(\varepsilon^{2}+\varepsilon^{3})u_1+(\varepsilon+\varepsilon^{4})u_2, \\ \sqrt{5}u_2'&=2u_0+(\varepsilon+\varepsilon^{4})u_1+(\varepsilon^{2}+\varepsilon^{3})u_2 \end{aligned}\right.\tag{\(T\)}\]
erfahren. Die Quadratwurzeln \Go{or-eq-417-9}{(9)} seien abgekürzt durch:
\[\EqKey{or-eq-418-11}\sqrt{\beta_{\infty}}=t_{\infty},\quad \sqrt{\beta_{\nu}}=t_{\nu},\quad \nu=0, 1, \cdots, 4\tag{11}\]
bezeichnet. Aus den drei Größen \(u\) stellen wir folgende sechs Ausdrücke:
\[\EqKey{or-eq-418-12}s_{\infty}=\sqrt{5}u_0,\quad s_{\nu}=u_0+\varepsilon^{\nu}u_1+\varepsilon^{-\nu}u_2,\quad \nu=0, 1, \cdots, 4\tag{12}\]
her. Gegenüber den erzeugenden Substitutionen \(S\) und \(T\) der ternären \(\mathfrak{G}_{60}\) der \(u\)-Substitutionen zeigen die \(s\) das Verhalten:
\[s_{\infty}'=s_{\infty},\quad s_0'=s_1,\quad s_1'=s_2,\quad s_2'=s_3,\quad s_3'=s_4,\quad s_4'=s_0,\tag{\(S\)}\]
\[s_{\infty}'=s_0,\quad s_0'=s_{\infty},\quad s_1'=s_4,\quad s_2'=-s_2,\quad s_3'=-s_3,\quad s_4'=s_1,\tag{\(T\)}\]
d. h. die \(s\) zeigen genau dasselbe Verhalten wie die \(t\) bei den Permutationen \(S\), \(T\) der Wurzeln \(\alpha\). Hieraus folgt der Satz: \emph{Die bilineare Verbindung:}
\[\Omega(s, t)=s_{\infty}t_{\infty}+\sum_{\nu=0}^{4}s_{\nu}t_{\nu}\tag{13}\]
\emph{verhält sich invariant, falls man auf die \(\alpha_k\) eine gerade Permutation und gleichzeitig auf \(\lambda_1\), \(\lambda_2\) eine der beiden entsprechenden Ikosaedersubstitutionen ausübt, die eine und dieselbe ternäre \(u\)-Substitution liefern.}

Trägt man für die \(s\) ihre Ausdrücke \Go{or-eq-418-12}{(12)} in \(u_0\), \(u_1\), \(u_2\) ein und ordnet in bezug auf die \(u\), so nimmt \(\Omega\) die Gestalt:
\[\Omega=2A_0u_0+A_1u_1+A_2u_2\tag{14}\] \NFolio{FR2}{162}an, wo \(2A_0\), \(A_1\), \(A_2\) gegeben sind durch:
\[\left\{\begin{aligned} 2A_0&=\sqrt{5}t_{\infty}+t_0+t_1+t_2+t_3+t_4, \\ A_1&=t_0+\varepsilon t_1+\varepsilon^{2}t_2+\varepsilon^{3}t_3+\varepsilon^{4}t_4, \\ A_2&=t_0+\varepsilon^{4}t_1+\varepsilon^{3}t_2+\varepsilon^{2}t_3+\varepsilon t_4. \end{aligned}\right.\tag{15}\]
Wir haben damit drei Funktionen fünften Grades der Wurzeln \(\alpha_k\) konstruiert, die sich gegenüber den geraden Permutationen der \(\alpha_k\) ihrerseits linear und homogen substituieren. Gehen durch die einzelne Permutation die \(u\) in \(u'\) und die \(A\) in \(A'\) über, so gilt, wie wir wissen:
\[2A_0'u_0'+A_1'u_1'+A_2'u_2'=2A_0u_0+A_1u_1+A_2u_2.\]
Man sagt in diesem Falle, daß sich \(2A_0\), \(A_1\), \(A_2\) zu den \(u_0\), \(u_1\), \(u_2\) „\emph{kontragredient}“ substituieren. Insbesondere entsprechen den beiden ternären \(u\)-Substitutionen \(S\) und \(T\) die beiden folgenden Substitutionen der \(A_0\), \(A_1\), \(A_2\):
\[A_0'=A_0,\quad A_1'=\varepsilon^{4}A_1,\quad A_2'=\varepsilon A_2,\tag{\(S\)}\]
\[\left\{\begin{aligned} \sqrt{5}A_0'&=A_0+A_1+A_2, \\ \sqrt{5}A_1'&=2A_0+(\varepsilon^{2}+\varepsilon^{3})A_1+(\varepsilon+\varepsilon^{4})A_2, \\ \sqrt{5}A_2'&=2A_0+(\varepsilon+\varepsilon^{4})A_1+(\varepsilon^{2}+\varepsilon^{3})A_2. \end{aligned}\right.\tag{\(T\)}\]
\emph{Wir gelangen damit zu einer \(\mathfrak{G}_{60}\) ternärer \(A\)-Substitutionen, die sich aus den entsprechenden Substitutionen der \(u\) einfach mittels des Ersatzes von \(\varepsilon\) durch \(\varepsilon^{-1}\) gewinnen lassen.}

Der Übergang zum Ikosaeder geschieht nun auf Grund bekannter projektiv geometrischer Entwicklungen\Fn{Man findet diese ausführlich entwickelt in „Aut. Funkt.“ I, 12 ff.}. Die quadratische Form:
\[\EqKey{or-eq-420-16}\Delta=A_0^{2}+A_1A_2\tag{16}\]
der \(A_0\), \(A_1\), \(A_2\) ist gegenüber den Substitutionen der \(\mathfrak{G}_{60}\) invariant. Deutet man \(A_0\), \(A_1\), \(A_2\) als homogene Koordinaten in der Ebene, so wird durch \(\Delta=0\) ein Kegelschnitt dargestellt, der durch die \(\infty^{3}\) Kollineationen:
\[\EqKey{or-eq-420-17}\left\{\begin{aligned} A_0'&=(\alpha\delta+\beta\gamma)A_0-\beta\delta A_1+\alpha\gamma A_2, \\ A_1'&=-2\gamma\delta A_0+\delta^{2}A_1-\gamma^{2}A_2, \\ A_2'&=+2\alpha\beta A_0-\beta^{2}A_1+\alpha^{2}A_2 \end{aligned}\right.\tag{17}\]
in sich übergeführt wird. Es sei dabei \(\alpha\delta-\beta\gamma=1\); dann ist auch die ternäre Substitution \Go{or-eq-420-17}{(17)} unimodular.

Man kann die Punkte des Kegelschnitts bekanntlich durch einen Parameter \(\zeta\) darstellen, indem man:
\[\EqKey{or-eq-421-18}A_2:A_0:-A_1=\zeta^{2}:\zeta:1\tag{18}\] \NFolio{FR2}{163}vorschreibt. Diese Parameterdarstellung ist auf alle Punkte der projektiven Ebene übertragbar: Einem beliebigen Punkte \(A_0\), \(A_1\), \(A_2\) der Ebene entsprechen als Parameter die beiden Werte:
\[\EqKey{or-eq-421-19}\zeta=\frac{-A_0+\sqrt{\Delta}}{A_1},\quad \overline{\zeta}=\frac{-A_0-\sqrt{\Delta}}{A_1},\tag{19}\]
die im Sinne von \Go{or-eq-421-18}{(18)} als Parameter den beiden Berührungspunkten der von jenem Punkte an den Kegelschnitt laufenden Tangenten zukommen. Bei Ausübung der Transformation \Go{or-eq-420-17}{(17)} erfahren dann \(\zeta\) und \(\overline{\zeta}\) kogredient die Substitutionen:
\[\zeta'=\frac{\alpha\zeta+\beta}{\gamma\zeta+\delta},\quad \overline{\zeta}\Sic{40}=\frac{\alpha\overline{\zeta}+\beta}{\gamma\overline{\zeta}+\delta}.\tag{20}\]
\emph{Die in der ersten Gleichung} \Go{or-eq-421-19}{(19)} \emph{erklärte Größe \(\zeta\) erfährt gegenüber der \(\mathfrak{G}_{60}\) der ternären \(A\)-Substitutionen eine \(\mathfrak{G}_{60}\) linear-gebrochener Substitutionen, und zwar zeigt die Rechnung, daß wir zur ursprünglichen Normalform der Ikosaeder-\(\mathfrak{G}_{60}\) zurückgeführt werden.}

Um die algebraische Bedeutung dieses Ergebnisses zu ermessen, beachte man, daß \(\Delta\) als Funktion der \(\alpha_k\) gegenüber den 60 geraden Permutationen unverändert bleibt und also rational in den Koeffizienten der Gleichung fünften Grades und der Wurzel \(\sqrt{D}\) darstellbar ist\Fn{An numerischen Irrationalitäten würden wir hier nur \(\sqrt{5}\) nötig haben; übrigens sind natürlich die beiden in \Go{or-eq-416-7}{(7)} eingeführten Parameter \(m\), \(n\) noch verfügbar.}. Wir haben damit folgendes Ergebnis gewonnen: \emph{Nach Adjunktion der zweiten, und zwar akzessorischen}\Fn{Es geht dies aus dem unten zu behandelnden „Kroneckerschen Satze“ hervor.} \emph{Quadratwurzel:}
\[\sqrt{\Delta}=\sqrt{A_0^{2}+A_1A_2}\tag{21}\]
\emph{besitzt man in:}
\[\zeta=\frac{-A_0+\sqrt{A_0^{2}+A_1A_2}}{A_1}\tag{22}\]
\emph{eine Funktion der Wurzeln \(\alpha_k\), die sich gegenüber den geraden Vertauschungen der \(\alpha_k\) ikosaedrisch substituiert.} Die weitere Behandlung hat so zu geschehen, daß man den Ausdruck \(\zeta\) in die Ikosaedergleichung \Go{or-eq-154-5}{(5)} \Go{or-f-FR2-56}{S. 56} für \(z\) einträgt und daraufhin \(Z\) rational in den Koeffizienten der gegebenen Gleichung und den beiden adjungierten Quadratwurzeln ausdrückt. So ist auf eine zweite Art die allgemeine Gleichung fünften Grades auf die einparametrige Ikosaedergleichung zurückgeführt\Fn{Wir haben damit eine „zweite Kleinsche Lösungsmethode“ der Gleichung fünften Grades gewonnen, bei der zum Unterschied gegen die erste die natürliche Irrationalität \(\sqrt{D}\) zuerst adjungiert ist und dann erst die akzessorische Quadratwurzel. Über das gegenseitige Verhältnis beider Methoden sowie wegen der weiteren Durchführung der zweiten Methode ist auf „Ikos.“, Abschn. II, Kap. 4 und 5 zu verweisen.}.

\NFolio{FR2}{164}\Head{\SecKey{1.6-s9}\HeadMark{1.6-h423}{§ 9. Formensystem der ternären Ikosaedergruppe}§ 9. Formensystem der ternären Ikosaedergruppe.}
\Sp{Klein} stellt in den Mittelpunkt seiner Entwicklung das „\emph{Formenproblem}“ der ternären Gruppe \(\mathfrak{G}_{60}\) der unimodularen \(A\)-Substitutionen als „Problem der \(A\)“. Die beiden in \Go{or-eq-421-19}{(19)} \Go{or-f-FR2-163}{S. 163} eingeführten variablen Größen \(\zeta\) und \(\overline{\zeta}\) werden je in zwei homogene Variable \(\zeta_1\), \(\zeta_2\) und \(\overline{\zeta}_1\), \(\overline{\zeta}_2\) gespalten, die kogredient die homogenen unimodularen Ikosaedersubstitutionen erfahren sollen. Setzt man dann:
\[\EqKey{or-eq-424-1}A_0=\frac{1}{2}(\zeta_1\overline{\zeta}_2+\zeta_2\overline{\zeta}_1),\quad A_1=-\zeta_2\overline{\zeta}_2,\quad A_2=\zeta_1\overline{\zeta}_1,\tag{1}\]
so erfahren die \(A_0\), \(A_1\), \(A_2\) entsprechend die homogenen unimodularen Substitutionen der \emph{ternären Ikosaedergruppe} \(\mathfrak{G}_{60}\), deren erzeugende Substitutionen \(S\), \(T\) bereits \Go{or-f-FR2-162}{S. 162} angegeben wurden\Fn{Man beachte, daß diese ternäre Gruppe in der homogenen Gestalt eine \(\mathfrak{G}_{60}\) ist, während die homogene binäre Ikosaedergruppe eine \(\mathfrak{G}_{120}\) ist.}.

Eine erste invariante Form der ternären \(\mathfrak{G}_{60}\) ist die in \Go{or-eq-420-16}{(16)} \Go{or-f-FR2-162}{S. 162} eingeführte quadratische Form:
\[\Delta=A_0^{2}+A_1A_2.\tag{2}\]
Deutet man die \(A_0\), \(A_1\), \(A_2\) als homogene Koordinaten in der Ebene, so stellt \(\Delta=0\) einen Kegelschnitt dar, der eindeutig auf die Oberfläche des Ikosaeders bezogen ist. Weitere invariante Formen bildet \Sp{Klein}, indem er bzw. die \(6^{\text{te}}\), \(10^{\text{te}}\) und \(15^{\text{te}}\) Polare\Fn{Vgl. \GoV{I}{or-eq-381-6}{(6)} in \GoV{I}{or-f-FR1-130}{I, 130}.} der Ikosaederformen \(\chi\), \(\varphi\) und \(\psi\) für \(\zeta_1\), \(\zeta_2\) als ursprüngliche und \(\overline{\zeta}_1\), \(\overline{\zeta}_2\) als neue Variable bildet und in den zu gewinnenden Ausdrücken statt der \(\zeta\) auf Grund von \Go{or-eq-424-1}{(1)} die \(A\) einführt. Man gewinnt auf diese Weise drei invariante Formen der Grade 6, 10 und 15 in den \(A\).

Die erste dieser Formen mag noch durch Zusatz eines Gliedes \(\alpha\Delta^{3}\) vereinfacht werden, wo \(\alpha\) eine Konstante ist; auch darf ein konstanter Faktor zugesetzt oder fortgehoben werden. Als besonders einfach findet man auf diese Weise die Form sechsten Grades:
\[\Lambda(A_0, A_1, A_2)=8A_0^{4}A_1A_2-2A_0^{2}A_1^{2}A_2^{2}-A_0(A_1^{5}+A_2^{5})+A_1^{3}A_2^{3}.\tag{3}\]
Entsprechend darf die Form zehnten Grades vereinfacht werden, indem noch ein Bestandteil \((\beta\Lambda\Delta^{2}+\gamma\Delta^{5})\) mit geeignet gewählten Konstanten \(\beta\) und \(\gamma\) zugefügt wird. Hier ergibt sich als einfachste Form:
\[\left\{\begin{aligned} &M(A_0, A_1, A_2)=320A_0^{6}A_1^{2}A_2^{2}-128A_0^{5}(A_1^{5}+A_2^{5}) \\ &-160A_0^{4}A_1^{3}A_2^{3}+80A_0^{3}A_1A_2(A_1^{5}+A_2^{5})+20A_0^{2}A_1^{4}A_2^{4} \\ &-20A_0A_1^{2}A_2^{2}(A_1^{5}+A_2^{5})+(A_1^{10}+A_2^{10}+6A_1^{5}A_2^{5}) \end{aligned}\right.\tag{4}\] \NFolio{FR2}{165}oder bei Benutzung von \(2A_0\) an Stelle von \(A_0\) als erste Veränderliche:
\[\left\{\begin{aligned} &M(A_0, A_1, A_2)=5(2A_0)^{6}A_1^{2}A_2^{2}-4(2A_0)^{5}(A_1^{5}+A_2^{5}) \\ &\quad -10(2A_0)^{4}A_1^{3}A_2^{3}+10(2A_0)^{3}A_1A_2(A_1^{5}+A_2^{5})+5(2A_0)^{2}A_1^{4}A_2^{4} \\ &\quad -10(2A_0)A_1^{2}A_2^{2}(A_1^{5}+A_2^{5})+(A_1^{10}+A_2^{10}+6A_1^{5}A_2^{5}). \end{aligned}\right.\tag{5}\]

Ein anderer rein algebraischer Weg zur Gewinnung dieser Formen, der zugleich ihre geometrische Bedeutung klarlegt, ist der folgende: Durch die Kurve sechsten Grades \(\Lambda=0\) wird auf dem Kegelschnitt \(\Delta=0\) ein System von 12 nur unter sich äquivalenten Punkte\Sic{41} ausgeschnitten, die also die 12 Ikosaederecken sind. Nun werden aber je zwei diametrale Ikosaederecken durch Nullsetzen der sechs linearen Formen:
\[\EqKey{or-eq-427-6}g_{\infty}=\sqrt{5}A_0,\quad g_{\nu}=A_0+\varepsilon^{-\nu}A_1+\varepsilon^{\nu}A_2,\quad \nu=0, 1, 2, 3, 4,\tag{6}\]
auf dem Ikosaeder \(\Delta=0\) ausgeschnitten, deren erste die beiden auf dem Kegelschnitt \(\Delta=0\) gelegenen Pole \((0, 0, 1)\) und \((0, 1, 0)\) der Substitution \(S\) liefert. Bei Ausübung der Substitutionen \(S\) und \(T\) zeigen die linearen Formen \Go{or-eq-427-6}{(6)} das Verhalten:
\[g_{\infty}'=g_{\infty},\quad g_0'=g_1,\quad g_1'=g_2,\quad g_2'=g_3,\quad g_3'=g_4,\quad g_4'=g_0,\tag{S}\]
\[g_{\infty}'=g_0,\quad g_0'=g_{\infty},\quad g_1'=g_4,\quad g_2'=-g_2,\quad g_3'=-g_3,\quad g_4'=g_1.\tag{T}\]
Hiernach liefert das Produkt der sechs Formen \Go{or-eq-427-6}{(6)} eine invariante Form sechsten Grades. Wie man leicht feststellt, gilt zwischen dieser Form sechsten Grades und der obigen Form \(\Lambda\) die Beziehung:
\[\EqKey{or-eq-427-7}A_0\cdot\prod_{\nu=0}^{4}(A_0+\varepsilon^{-\nu}A_1+\varepsilon^{\nu}A_2)=-\Lambda+\Delta^{3}.\tag{7}\]

Um eine ähnliche Erklärung für die invariante Form zehnten Grades zu gewinnen, bilden wir die fünf quadratischen Formen:
\[\EqKey{or-eq-428-8}\left\{\begin{aligned} k_{\nu}=4A_0^{2}-2A_1A_2&+(\eta+1)(\varepsilon^{3\nu}A_1^{2}+\varepsilon^{2\nu}A_2^{2}) \\ &-2(\eta-2)A_0(\varepsilon^{4\nu}A_1+\varepsilon^{\nu}A_2) \end{aligned}\right.\tag{8}\]
für \(\nu=0,\penalty300  1,\penalty300  2,\penalty300  3,\penalty300  4\), wo \(\eta\) die folgende quadratische Irrationalität ist:
\[\eta=\frac{1-i\sqrt{15}}{2}.\tag{9}\]
Gleich 0 gesetzt, liefern sie fünf Kegelschnitte, die den fünf konjugierten Teilern \(\mathfrak{G}_{12}\) vom Tetraedertypus zugeordnet sind. Der einzelne dieser Kegelschnitte schneidet auf dem Ikosaeder \(\Delta=0\) vier Flächenmitten aus. Gegenüber den erzeugenden Substitutionen \(S\) und \(T\) der \(\mathfrak{G}_{60}\) zeigen die Formen \Go{or-eq-428-8}{(8)} das Verhalten:
\[k_0'=k_1,\quad k_1'=k_2,\quad k_2'=k_3,\quad k_3'=k_4,\quad k_4'=k_0,\tag{S}\]
\[k_0'=k_0,\quad k_1'=\varrho k_2,\quad k_2'=\varrho^{2}k_1,\quad k_3'=\varrho^{2}k_4,\quad k_4'=\varrho k_3,\tag{T}\] \NFolio{FR2}{166}wo \(\varrho=\frac{-1+i\sqrt{3}}{2}\) ist. \emph{Die fünf Formen} \Go{or-eq-428-8}{(8)} \emph{sind die Formen niedersten Grades, die gegenüber der \(\mathfrak{G}_{60}\), abgesehen von multiplikativen dritten Einheitswurzeln, die 60 geraden Permutationen erfahren}\Fn{Erst die von \Sp{Klein} in „Ikos.“, S. 222 erklärten fünf \emph{kubischen} Formen \(\delta_{\nu}\) erfahren rein die 60 geraden Permutationen und geben zur Bildung der Brioschischen Resolvente fünften Grades Anlaß.}. Wie man sieht, ist das Produkt der fünf Formen \Go{or-eq-428-8}{(8)} eine invariante Form zehnten Grades. Gleich 0 gesetzt, schneidet sie, wie auch die Gleichung \(M=0\), auf dem Ikosaeder \(\Delta=0\) die 20 Flächenmitten aus. Die Darstellung des Produktes der Formen \Go{or-eq-428-8}{(8)} durch die Formen \(\Delta\), \(\Lambda\), \(M\) ist:
\[\prod_{\nu=0}^{4}k_{\nu}(A_0, A_1, A_2)=-9(5\eta-1)M+480(\eta-2)\Lambda\Delta^{2}+1024\Delta^{5}.\tag{10}\]

Die 15 Substitutionen der Periode 2 stellen als Kollineationen sogenannte \emph{„harmonische Perspektivitäten“} dar. Sich selbst entsprechende Punkte (Pole) einer solchen Kollineation sind erstens die gesamten Punkte einer Geraden, der „Perspektivitätsachse“ sowie weiter ein außerhalb der Achse gelegener Punkt, das „Perspektivitätszentrum“. Die übrigen Punkte der Ebene permutieren sich zu Paaren in der Weise, daß zwei einander entsprechende Punkte mit dem Zentrum auf einer Geraden liegen und durch dies Zentrum sowie den Schnittpunkt ihrer Verbindungsgeraden mit der Achse harmonisch getrennt sind. In bezug auf den Kegelschnitt \(\Delta=0\) ist die Achse die Polare des Zentrums. Die Perspektivitätsachsen der in der \(\mathfrak{G}_{60}\) enthaltenen Substitutionen der Periode 2 sind durch die 15 Gleichungen gegeben:
\[\EqKey{or-eq-429-11}\varepsilon^{4\nu}A_1-\varepsilon^{\nu}A_2=0,\quad (1\pm\sqrt{5})A_0+\varepsilon^{4\nu}A_1+\varepsilon^{\nu}A_2=0,\quad \nu=0, 1, \cdots, 4.\tag{11}\]
Es besteht der Satz: \emph{Das Produkt der linken Seiten der 15 Gleichungen} \Go{or-eq-429-11}{(11)}:
\[\left\{\begin{aligned} &N(A_0, A_1, A_2)=-(A_1^{5}-A_2^{5})\bigl(1024A_0^{10}-3840A_0^{8}A_1A_2 \\ &\quad +3840A_0^{6}A_1^{2}A_2^{2}-352A_0^{5}(A_1^{5}+A_2^{5})-1200A_0^{4}A_1^{3}A_2^{3} \\ &\quad +160A_0^{3}A_1A_2(A_1^{5}+A_2^{5})+100A_0^{2}A_1^{4}A_2^{4} \\ &\quad -10A_0A_1^{2}A_2^{2}(A_1^{5}+A_2^{5})-(A_1^{5}+A_2^{5})^{2}\bigr) \end{aligned}\right.\tag{12}\]
\emph{oder bei Benutzung von \(2A_0\) als erster Veränderlichen:}
\[\left\{\begin{aligned} &N(A_0, A_1, A_2)=-(A_1^{5}-A_2^{5})\bigl((2A_0)^{10}-15(2A_0)^{8}A_1A_2 \\ &\quad +60(2A_0)^{6}A_1^{2}A_2^{2}-11(2A_0)^{5}(A_1^{5}+A_2^{5})-75(2A_0)^{4}A_1^{3}A_2^{3} \\ &\quad +20(2A_0)^{3}A_1A_2(A_1^{5}+A_2^{5})+25(2A_0)^{2}A_1^{4}A_2^{4} \\ &\quad -5(2A_0)A_1^{2}A_2^{2}(A_1^{5}+A_2^{5})-(A_1^{5}+A_2^{5})^{2}\bigr) \end{aligned}\right.\tag{13}\]
\emph{ist bis auf einen konstanten Faktor die einzige existierende invariante Form \(15^{\text{ten}}\) Grades.} Eine (absolute oder relative) Invariante \(15^{\text{ten}}\) Grades \NFolio{FR2}{167}gibt nämlich, gleich 0 gesetzt, eine Kurve \(15^{\text{ten}}\) Grades, die das Ikosaeder \(\Delta=0\) in einem System von 30 nur unter sich äquivalenten Punkten schneidet. Es gibt nur ein solches Punktsystem, nämlich die 30 Kantenhalbierungspunkte, die von den 15 Achsen \Go{or-eq-429-11}{(11)} ausgeschnitten werden. Nun geht die Kurve \(15^{\text{ten}}\) Grades durch die einzelne Perspektivität in sich über und muß demnach, falls sie die zugehörige Achse nicht als Bestandteil enthält, in jedem der beiden Schnittpunkte dieser Achse mit dem Kegelschnitt \(\Delta=0\) den letzteren entweder berühren oder daselbst einen Doppelpunkt haben. In beiden Fällen zählt der Schnitt der Kurve \(15^{\text{ten}}\) Grades mit dem Kegelschnitt doppelt, so daß wir 60 und nicht 30 Schnittpunkte erhalten würden. Die Kurve \(15^{\text{ten}}\) Grades enthält demnach eine und also alle Perspektivitätsachsen, woraus die Behauptung hervorgeht.

Weiter folgt leicht, \emph{daß \(N\) eine absolute Invariante ist.} Wir haben nämlich eine solche auch in der Funktionaldeterminante von \(\Delta\), \(\Lambda\) und \(M\), und diese ist nach dem gerade bewiesenen Satze bis auf einen konstanten Faktor gleich \(N\). Man zeigt in der Tat die Gültigkeit der Gleichung:
\[\begin{vmatrix} \frac{\partial\Delta}{\partial A_0}, & \frac{\partial\Delta}{\partial A_1}, & \frac{\partial\Delta}{\partial A_2} \\[7pt] \frac{\partial\Lambda}{\partial A_0}, & \frac{\partial\Lambda}{\partial A_1}, & \frac{\partial\Lambda}{\partial A_2} \\[7pt] \frac{\partial M}{\partial A_0}, & \frac{\partial M}{\partial A_1}, & \frac{\partial M}{\partial A_2} \end{vmatrix}=-10N(A_0, A_1, A_2).\tag{14}\]

Es gilt nun der Satz: \emph{In \(\Delta\), \(\Lambda\), \(M\) und \(N\) hat man das volle System invarianter Formen der ternären Ikosaeder-\(\mathfrak{G}_{60}\), in denen alle invarianten Formen der \(\mathfrak{G}_{60}\) rational und ganz darstellbar sind.} Aus einer beliebig vorgelegten Form sondere man zunächst die höchste in ihr enthaltene Potenz von \(\Delta\) ab. Der andere Faktor \(\Phi\) ist dann gleichfalls eine Invariante, und zwar eine absolute\Fn{Gegenüber \(S\) und \(T\) zeigt nämlich \(\Phi\) das Verhalten \(\Phi'=\varepsilon^{\nu}\Phi\) bzw. \(\Phi'=\pm\Phi\), und es muß \(\pm\varepsilon^{\nu}\) eine dritte Wurzel der Einheit sein, da \(S\cdot T\) von der Periode 3 ist. Also ist \(\pm\varepsilon^{\nu}=1\), woraus die Behauptung folgt.}. Die Kurve \(\Phi=0\) schneidet auf dem Ikosaeder \(\Delta=0\) ein invariantes Punktsystem aus. Dieses bestehe aus den \(\lambda\)-fach gezählten Ikosaederecken, den \(\mu\)-fach gezählten Flächenmitten, den \(\nu\)-fach gezählten Kantenmitten und weiter einer gewissen Anzahl von Systemen zu je 60 äquivalenten Punkten, das einzelne System in einer gewissen Multiplizität \(\varkappa_{i}\) gezählt. Das einzelne dieser letzteren Systeme, einfach gezählt, können wir nun durch eine Kurve \(30^{\text{sten}}\) Grades, \(\alpha\Lambda^{5}+\beta M^{3}=0\), bei zweckmäßiger Auswahl der Parameter \(\alpha\), \(\beta\) ausschneiden. Es läßt sich daraufhin eine Gleichung:
\[\EqKey{or-eq-431-15}\Lambda^{\lambda}M^{\mu}N^{\nu}\prod_{i}(\alpha_{i}\Lambda^{5}+\beta_{i}M^{3})^{\varkappa_{i}}=0\tag{15}\] \NFolio{FR2}{168}aufbauen, mittels der wir auf dem Kegelschnitte \(\Delta=0\) genau dasselbe Punktsystem ausschneiden wie durch \(\Phi=0\). Ist nun \(\Phi\) nicht bereits mit der linken Seite der Gleichung \Go{or-eq-431-15}{(15)} bis auf einen konstanten Faktor identisch, so wählen wir irgend einen weiteren Punkt auf dem Ikosaeder \(\Delta=0\), in dem alsdann die linke Seite der Gleichung \Go{or-eq-431-15}{(15)} und die Form \(\Phi\) von 0 verschiedene Werte haben. Daraufhin läßt sich eine von 0 verschiedene endliche Konstante \(C\) derart bestimmen, daß die Gleichung:
\[\EqKey{or-eq-431-16}\Phi-C\Lambda^{\lambda}M^{\mu}N^{\nu}\prod_{i}(\alpha_{i}\Lambda^{5}+\beta_{i}M^{3})^{\varkappa_{i}}=0\tag{16}\]
für den gewählten Punkt zutrifft. Durch die nicht identisch verschwindende Gleichung \Go{or-eq-431-16}{(16)} wird alsdann eine Kurve dargestellt, die einen ihrem Grade nach überzähligen Punkt, nämlich den eben gewählten, auf dem Kegelschnitt \(\Delta=0\) ausschneidet und also notwendig diesen Kegelschnitt als Bestandteil enthält. Es möge \(\Delta\) im ganzen \(\delta\)-fach als Faktor in der linken Seite der Gleichung \Go{or-eq-431-16}{(16)} enthalten sein. Wir haben dann zu setzen:
\[\Phi=C\Lambda^{\lambda}M^{\mu}N^{\nu}\prod_{i}(\alpha_{i}\Lambda^{5}+\beta_{i}M^{3})^{\varkappa_{i}}+\Delta^{\delta}\cdot\Phi_1,\tag{17}\]
wo \(\Phi_1\) eine invariante Form der \(\mathfrak{G}_{60}\) von geringerem Grade als \(\Phi\) darstellt. Indem man dieselbe Überlegung auf \(\Phi_1\) anwendet sowie den Prozeß nötigenfalls wiederholt, gelangt man zum Beweise des aufgestellten Satzes.

Die Kurve \(30^{\text{sten}}\) Grades \(\alpha\Lambda^{5}+\beta M^{3}=0\) mit nicht verschwindenden \(\alpha\), \(\beta\) schneidet den Kegelschnitt im allgemeinen in 60 verschiedenen Punkten. Nur für ein gewisses Verhältnis \(\alpha:\beta\) fallen diese 60 Punkte zu Paaren an den 30 Kantenmittelpunkten des Ikosaeders zusammen. Einer dieser Punkte hat die Koordinaten \(A_0=i\), \(A_1=A_2=1\). Indem wir fordern, daß er auf der Kurve \(30^{\text{sten}}\) Grades liegt, ergibt sich, daß die Koinzidenz der 60 Punkte zu Paaren für \(\alpha=12^{3}\), \(\beta=-1\) stattfindet. Die Kurve \(N^{2}=0\) liefert genau den gleichen Schnitt mit dem Kegelschnitt \(\Delta=0\). Da man weiter zeigt, daß die Gleichung:
\[\EqKey{or-eq-432-18}N^{2}+1728\Lambda^{5}-M^{3}=0\tag{18}\]
auch noch für den weiteren Punkt \(A_0=A_1=0\), \(A_2=1\) des Kegelschnitts erfüllt ist, so steht in \Go{or-eq-432-18}{(18)} links eine durch \(\Delta\) teilbare Form:
\[\EqKey{or-eq-432-19}N^{2}+1728\Lambda^{5}-M^{5}\Sic{42}=\Delta\Phi_1.\tag{19}\]
Die Form \(\Phi_1\) stelle man nun im Formensystem \(\Delta\), \(\Lambda\), \(\cdots\) dar, wobei sich zunächst ein Ansatz mit 11 Gliedern ergibt. Die Mehrzahl dieser Glieder aber fällt aus, da in \Go{or-eq-432-19}{(19)} links die Potenzen \(A_0^{30}\), \(A_0^{28}\), \(A_0^{25}\), \(A_0^{23}\) nicht auftreten. Der Ansatz reduziert sich so auf:
\[\begin{aligned} N^{2}+1728\Lambda^{5}-M^{5}\Sic{43}=\alpha M^{2}\Delta^{5}+\beta\Lambda^{2}M\Delta^{4}+\gamma\Lambda^{4}\Delta^{3}&+\delta\Lambda M^{2}\Delta^{2} \\ &+\varepsilon\Lambda^{3}M\Delta. \end{aligned}\] \NFolio{FR2}{169}Die Koeffizienten \(\alpha\), \(\beta\), \(\gamma\), \(\cdots\) bestimmt man sehr leicht durch Eintragung der Ausdrücke der \(\Lambda\), \(M\), \(\cdots\) in den \(A\) und Vergleich der Koeffizienten rechts und links. Es ergibt sich der Satz: \emph{Die zweite Potenz der Form \(N\) läßt sich in den übrigen Formen des Systems in folgender Art darstellen:}
\[\begin{aligned} N^{2}=-1728\Lambda^{5}+M^{3}&+64M^{2}\Delta^{5}-640\Lambda^{2}M\Delta^{4} \\ &+1600\Lambda^{4}\Delta^{3}-80\Lambda M^{2}\Delta^{2}+720\Lambda^{3}M\Delta. \end{aligned}\tag{20}\]
Will man sich auf das Ikosaeder \(\Delta=0\) beschränken, so hat man \(\overline{\zeta}=\zeta\) zu setzen, so daß an Stelle der Gleichungen \Go{or-eq-424-1}{(1)} die folgenden treten:
\[A_0=\zeta_1\zeta_2,\quad A_1=-\zeta_2^{2},\quad A_2=\zeta_1^{2}.\tag{21}\]
Die drei Formen \(\Lambda\), \(M\) und \(N\) liefern dann die Ikosaederformen \(\chi\), \(\varphi\) und \(\psi\) wieder:
\[\left\{\begin{aligned} \Lambda(A_0, A_1, A_2)&=-\chi(\zeta_1, \zeta_2), \\ M(A_0, A_1, A_2)&=\varphi(\zeta_1, \zeta_2), \\ N(A_0, A_1, A_2)&=\psi(\zeta_1, \zeta_2). \end{aligned}\right.\tag{22}\]

\Head{\SecKey{1.6-s10}\HeadMark{1.6-h433}{§ 10. Jacobische Gleichung sechsten Grades}§ 10. Jacobische Gleichung sechsten Grades.}
Die Funktion fünften Grades \(A_0\) der Wurzeln \(\alpha\) der vorgelegten allgemeinen Gleichung fünften Grades bleibt bei der Permutation \(S\) unverändert, während die Permutation \(U\) Zeichenwechsel von \(A_0\) bewirkt. In der Tat erfahren die in \Go{or-eq-418-11}{(11)} \Go{or-f-FR2-161}{S. 161} erklärten Ausdrücke \(t\) gegenüber \(U\) die Substitution:
\[t_{\infty}'=-t_{\infty},\quad t_0'=-t_4,\quad t_1'=-t_3,\quad t_2'=-t_2,\quad t_3'=-t_1,\quad t_4'=-t_0.\]
Also gehört \(A_0^{2}\) zur Dieder-\(\mathfrak{G}_{10}\), die aus \(S\) und \(U\) erzeugt wird. Die aufzustellende Resolvente sechsten Grades der Gleichung fünften Grades soll nun die sein, die:
\[\gamma_{\infty}=5A_0^{2}\tag{1}\]
zu einer ersten Wurzel hat, und deren übrige Wurzeln \(\gamma_0\), \(\gamma_1\), \(\cdots\), \(\gamma_4\) aus \(\gamma_{\infty}\) durch die Permutationen \(T\), \(ST\), \(\cdots\), \(S^{4}T\) entstehen. Aus der Wirkung von \(S\) und \(T\) auf die \(A\) entspringt dann der Satz: \emph{Die Quadratwurzeln der sechs Lösungen \(\gamma\) der aufzustellenden Resolvente sechsten Grades lassen sich in den drei Größen \(A\) so darstellen:}
\[\sqrt{\gamma_{\infty}}=\sqrt{5}A_0,\quad \sqrt{\gamma_{\nu}}=A_0+\varepsilon^{\nu}A_1+\varepsilon^{-\nu}A_2,\quad \nu=0, 1, \cdots, 4;\tag{2}\]
\emph{die Resolvente ist demnach eine „Jakobische Gleichung“ sechsten Grades}\Fn{Vgl. die \Go{or-f-FR2-71}{S. 71} ff. gegebene Erklärung der Jacobischen Gleichungen.}.

Die Koeffizienten dieser Resolvente sechsten Grades sind Formen der ternären Gruppe \(\mathfrak{G}_{60}\) und als solche in den \(\Delta\), \(\Lambda\), \(\cdots\) darstellbar. Wir setzen die Resolvente in der Gestalt:
\[\EqKey{or-eq-435-3}z^{6}+a_1z^{5}+a_2z^{4}+a_3z^{3}+a_4z^{2}+a_5z+a_6=0\tag{3}\] \NFolio{FR2}{170}an und stellen die Potenzsummen ihrer Wurzeln:
\[p_k=5^{k}A_0^{2k}+\sum_{\nu=0}^{4}(A_0+\varepsilon^{\nu}A_1+\varepsilon^{4\nu}A_2)^{2k},\]
als rationale ganze Funktionen der Formen \(\Delta\), \(\Lambda\), \(M\) dar. Man findet für die ersten fünf Potenzsummen nach kurzer Rechnung:
\[\begin{aligned} &p_1=10\Delta,\quad p_2=30\Delta^{2},\quad p_3=10(13\Delta^{3}-3\Lambda), \\ &p_4=70\Delta(9\Delta^{3}-4\Lambda),\quad p_5=10\Delta^{2}(313\Delta^{3}-190\Lambda)+5M. \end{aligned}\]
Die ersten fünf Koeffizienten der Gleichung \Go{or-eq-435-3}{(3)} berechnet man jetzt nach den Formeln \GoV{I}{or-eq-315-9}{(9)} in \GoV{I}{or-f-FR1-102}{I, 102}, das Absolutglied stelle man als Produkt der Wurzeln \(\gamma\) und damit als fünffaches Quadrat der linken Seite der Gleichung \Go{or-eq-427-7}{(7)} \Go{or-f-FR2-165}{S. 165} dar. Es findet sich:
\[\begin{gathered} a_1=-10\Delta,\quad a_2=35\Delta^{2},\quad a_3=-60\Delta^{3}+10\Lambda, \\ a_4=55\Delta^{4}-30\Delta\Lambda,\quad a_5=-26\Delta^{5}+30\Delta^{2}\Lambda-M, \\ a_6=5\Delta^{6}-10\Delta^{3}\Lambda+5\Lambda^{2}. \end{gathered}\]
Hieraus geht hervor, daß man die Resolvente in eine einfachere Form setzen kann, wenn man statt des bisherigen \(z\) in ihr \((z-\Delta)\) als Unbekannte einführt. Man findet nämlich den Satz: \emph{Die zu den erklärten Funktionen \(\gamma\) gehörende Resolvente sechsten Grades der allgemeinen Gleichung fünften Grades ist:}
\[\EqKey{or-eq-435-4}\left\{\begin{aligned} (z-\Delta)^{6}-4\Delta(z-\Delta)^{5}&+10\Lambda(z-\Delta)^{3}-M(z-\Delta) \\ &+(5\Lambda^{2}-\Delta M)=0, \end{aligned}\right.\tag{4}\]
\emph{wo \(\Delta\), \(\Lambda\) und \(M\) die invarianten Formen der ternären \(\mathfrak{G}_{60}\) sind, die sich rational in den Koeffizienten der gegebenen Gleichung und der Wurzel \(\sqrt{D}\) ausdrücken lassen.}

Da die beiden in \Go{or-eq-416-7}{(7)} \Go{or-f-FR2-160}{S. 160} eingeführten Größen \(m\) und \(n\) noch verfügbar sind, so haben wir hier mit einer Schar von Resolventen sechsten Grades zu tun. Entsprechend heißt die erhaltene Gleichung \Go{or-eq-435-4}{(4)} bei unbestimmten \(m\), \(n\) die \emph{allgemeine Jakobische Gleichung sechsten Grades.} \Sp{Kronecker} hat nun den wichtigen Schritt getan, von hier zu einer „speziellen“ Jacobischen Gleichung überzugehen, mit der er Anschluß gewann an die Jacobische Multiplikatorgleichung für die Transformation fünften Grades der elliptischen Funktionen\Fn{Der sich hier darbietende Weg stellt die eigentliche „Kroneckersche Methode der Lösung der allgemeinen Gleichung fünften Grades“ dar, wie er sie bereits 1858 in seinem Briefe an Hermite andeutete. \Sp{Brioschi} hat nicht nur die „Kroneckersche Methode“ ausführlich behandelt, sondern ist dann auch, Hermite folgend, zu der nachmals nach ihm benannten Resolvente fünften Grades zurückgekehrt (vgl. \Go{or-f-FR2-152}{S. 152}).}. Es handelt sich in unseren Bezeichnungen darum, \emph{\(m\) und \(n\) derart zu bestimmen, daß \(\Delta\) verschwindet.} Nun ist \(\Delta\) eine Form zweiten Grades in \(m\), \(n\), deren \NFolio{FR2}{171}Koeffizienten rational in den Koeffizienten der Gleichung fünften Grades und \(\sqrt{D}\) darstellbar sind. In \(\Delta=0\) haben wir also eine Gleichung zweiten Grades für das Verhältnis \(m:n\). Man gelangt zu dem Satze: \emph{Die allgemeine Jacobische Gleichung} \Go{or-eq-435-4}{(4)} \emph{ist nach Adjunktion einer zweiten Quadratwurzel, die nach dem schon} \Go{or-f-FR2-163}{S. 163} \emph{erwähnten Satze von Kronecker notwendig akzessorisch ist, auf eine spezielle Jacobische Gleichung} mit \(\Delta=0\), \emph{also auf die Gleichung:}
\[z^{6}+10\Lambda z^{3}-Mz+5\Lambda^{2}=0\tag{5}\]
\emph{reduzierbar, die ihrerseits sofort auf die Resolvente} \Go{or-eq-190-7}{(7)} \Go{or-f-FR2-70}{S. 70} \emph{der Ikosaedergleichung zurückkommt und also nach} \Go{or-f-FR2-98}{S. 98} ff. \emph{durch Modulfunktionen lösbar ist.}

\Head{\SecKey{1.6-s11}\HeadMark{1.6-h437}{§ 11. Aufstellung einiger Hilfssätze}§ 11. Aufstellung einiger Hilfssätze.}
Die Transformation der allgemeinen Gleichung fünften Grades auf eine Gleichung mit nur \emph{einem} Parameter war nach Adjunktion zweier Quadratwurzeln möglich, von denen eine „akzessorisch“ ist. \Sp{Kronecker}\Fn{Vgl. die „Algebraischen Mitteilungen“ in den Monatsber. der Berl. Akad. von 1861.} hat bereits 1861 die Behauptung aufgestellt, \emph{daß es unmöglich ist, die allgemeine Gleichung fünften Grades bei alleinigem Gebrauch „natürlicher“ Irrationalitäten in eine nur „einparametrige“ Gleichung zu transformieren.}

Man gründet den Beweis dieses „Kroneckerschen Satzes“ auf verschiedene Hilfssätze, von denen ein erster der folgende Satz von \Sp{Lüroth}\Fn{Vgl. dessen Abhandlung „Beweis eines Satzes über rationale Kurven“, Math. Ann. Bd. 9 (1875).} ist. \emph{Sind:}
\[\EqKey{or-eq-439-1}x_1=\frac{\varphi_1(s)}{\psi_1(s)},\quad x_2=\frac{\varphi_2(s)}{\psi_2(s)}\tag{1}\]
\emph{zwei rationale Funktionen von \(s\), wo \(\varphi_1(s)\) und \(\psi_1(s)\) und ebenso \(\varphi_2(s)\), \(\psi_2(s)\) teilerfremde ganze Funktionen darstellen, die nicht zugleich vom Grade 0, d. h. konstant sind, so kann man eine rationale Funktion \(\lambda\) von \(x_1\), \(x_2\) konstruieren:}
\[\EqKey{or-eq-439-2}\lambda=R(x_1, x_2),\tag{2}\]
\emph{in der \(x_1\) und \(x_2\) zugleich rational darstellbar sind:}
\[\EqKey{or-eq-439-3}x_1=R_1(\lambda),\quad x_2=R_2(\lambda).\tag{3}\]

Zum Beweise dieses Satzes führen wir eine zweite von \(s\) unabhängige Variable \(t\) ein und bezeichnen die Werte der Funktionen \Go{or-eq-439-1}{(1)} für das Argument \(t\) durch \(y_1\), \(y_2\):
\[y_1=\frac{\varphi_1(t)}{\psi_1(t)},\quad y_2=\frac{\varphi_2(t)}{\psi_2(t)}.\tag{4}\] \NFolio{FR2}{172}Man hat dann in:
\[\EqKey{or-eq-440-5}\varphi_i(s)\psi_i(t)-\psi_i(s)\varphi_i(t)=X_i(s, t),\quad i=1, 2,\tag{5}\]
zwei nicht identisch verschwindende ganze Funktionen der beiden Variablen \(s\), \(t\). Nach \GoV{I}{or-f-FR1-44}{I, 44} denken wir diese Funktionen in ihre irreduziblen Faktoren zerlegt und nennen das Produkt aller gemeinsamen, einzeln sowohl \(s\) als \(t\) enthaltenden Faktoren von \(X_1\) und \(X_2\) den „größten gemeinsamen Divisor“ von \(X_1\) und \(X_2\). Er werde durch \(D(s, t)\) bezeichnet, und es werde:
\[\EqKey{or-eq-440-6}X_1(s, t)=D(s, t)\chi_1(s, t),\quad X_2(s, t)=D(s, t)\chi_2(s, t)\tag{6}\]
gesetzt, wo \(\chi_1(s, t)\) und \(\chi_2(s, t)\) zwei ganze Funktionen sind, die keinen \(s\) und \(t\) zugleich enthaltenden Faktor mehr gemein haben. \(D(s, t)\) ist nur erst bis auf einen von 0 verschiedenen konstanten Faktor erklärt; wir denken diesen der Bestimmtheit halber irgendwie ausgewählt.

Bei Austausch von \(s\) und \(t\) wechselt \(X_i(s, t)\) das Vorzeichen:
\[X_1(s, t)=-D(t, s)\chi_1(t, s),\quad X_2(s, t)=-D(t, s)\chi_2(t, s).\]
Demgemäß ist \(D(t, s)\) wieder ein gemeinsamer Divisor von \(X_1\), \(X_2\), und zwar ein größter gemeinsamer Divisor, da sonst \(\chi_1\) und \(\chi_2\) noch einen \(s\) und \(t\) enthaltenden Faktor gemein hätten. Hiernach ist \(D(t, s)\) bis auf einen konstanten Faktor gleich \(D(s, t)\). Dieser Faktor kann nur gleich \(\pm 1\) sein, da zweimaliger Austausch von \(s\) und \(t\) zu \(D(s, t)\) zurückführt. Wäre aber \(D(t, s)=D(s, t)\), so würde daraus:
\[\chi_i(t, s)=-\chi_i(s, t)\]
folgen; also wäre \(\chi_i(s, s)=0\), d. h. \(\chi_i(s, t)\) würde als Funktion von \(t\) für \(t=s\) verschwinden und mithin durch \((t-s)\) teilbar sein, entgegen dem Umstande, daß \(\chi_1(s, t)\) und \(\chi_2(s, t)\) keinen \(s\) und \(t\) enthaltenden Faktor gemeinsam haben. Es gilt hiernach:
\[D(t, s)=-D(s, t).\tag{7}\]
Die ganze Funktion \(D(s, t)\) enthält somit den Faktor \((s-t)\) und hat in \(s\) und \(t\) ein und denselben Grad \(m\geqq 1\).

Die wirkliche Berechnung des gemeinsamen Divisors \(D(s, t)\) kann nach dem bekannten „Algorithmus des größten gemeinschaftlichen Faktors“ (vgl. \GoV{I}{or-f-FR1-13}{I, 13} ff.) ausgeführt werden. Man hat dabei eine der beiden Variablen, etwa \(t\), zu bevorzugen und bei den Rechnungen auch gebrochene rationale Funktionen von \(s\) zuzulassen. Man schreibe also unter Bevorzugung von \(t\):
\[\EqKey{or-eq-442-8}\left\{\begin{aligned} X_1(t)&=a_0t^{k}+a_1t^{k-1}+\cdots+a_k, \\ X_2(t)&=b_0t^{l}+b_1t^{l-1}+\cdots+b_l, \end{aligned}\right.\tag{8}\]
wo die \(a\), \(b\) ganze Funktionen von \(s\) sind. Ist etwa \(k\geqq l\), so beginnt man mit der Division von \(X_1(t)\) durch \(X_2(t)\) und erhalte:
\[X_1(t)=Q(t)X_2(t)+P(t),\] \NFolio{FR2}{173}wo \(Q(t)\) der Quotient und \(P(t)\) der Divisionsrest ist. Es ist klar, daß \(P(t)\), mit einer geeigneten ganzen Funktion von \(s\) allein multipliziert, eine wieder durch \(D(s, t)\) teilbare ganze Funktion von \(s\), \(t\) liefert. Bei Fortsetzung des Verfahrens erhält man wie in \GoV{I}{or-f-FR1-14}{I, 14} den größten gemeinsamen Divisor vom vorletzten Divisionsrest her, der hier freilich erst noch durch Multiplikation mit einer ganzen Funktion von \(s\) allein von seinen Nennern befreit werden muß.

Die letzte Überlegung gestattet eine weitere wichtige Angabe über die Bauart des gemeinsamen Divisors \(D(s, t)\). Wenn man schon rationale gebrochene Funktionen von \(s\) bei der Rechnung zuläßt, mag man den Divisionsprozeß statt an die Funktionen \Go{or-eq-442-8}{(8)} auch an die beiden Funktionen:
\[-\frac{X_1(t)}{\psi_1(s)}=\varphi_1(t)-x_1\psi_1(t),\quad -\frac{X_2(t)}{\psi_2(s)}=\varphi_2(t)-x_2\psi_2(t)\]
anknüpfen. Der vorletzte Divisionsrest ist dann eine ganze Funktion \(m^{\text{ten}}\) Grades von \(t\), deren Koeffizienten rational in \(x_1\), \(x_2\) aufgebaut sind. Wir nennen diesen Rest \(f(t, x_1, x_2)\) und haben aus ihm durch Multiplikation mit einer gewissen ganzen Funktion \(g(s)\) von \(s\) allein den Divisor \(D(s, t)\) herzustellen:
\[D(s, t)=g(s)f(t, x_1, x_2).\tag{9}\]

Man verstehe jetzt unter \(\alpha\) und \(\beta\) irgend zwei rationale Zahlen, für die die beiden Funktionen \(m^{\text{ten}}\) Grades \(D(s, \alpha)\) und \(D(s, \beta)\) nicht identisch ausfallen. Dann gewinnt man im Quotienten:
\[\lambda=\frac{D(s, \alpha)}{D(s, \beta)}=\frac{f(\alpha, x_1, x_2)}{f(\beta, x_1, x_2)}=R(x_1, x_2)\tag{10}\]
eine rationale Funktion von \(x_1\), \(x_2\), deren Koeffizienten dem Körper der Koeffizienten der Funktionen \Go{or-eq-439-1}{(1)} angehören. Wir behaupten, daß hiermit die unter \Go{or-eq-439-2}{(2)} angesetzte Funktion gewonnen ist.

Um dies zu zeigen, setzen wir für \(s\) einen beliebigen Wert \(s_1\) ein und betrachten die Gleichung \(D(s_1, t)=0\) des Grades \(m\) für \(t\), die dann jedenfalls die Lösung \(t=s_1\) hat. Ihre gesamten Lösungen seien:
\[\EqKey{or-eq-445-11}t=s_1, s_2, \cdots, s_m.\tag{11}\]
Wir haben dann, da \(D(s, t)\) Teiler der beiden Funktionen \Go{or-eq-440-5}{(5)} ist:
\[\begin{aligned} \varphi_i(s_1)\psi_i(s_{\nu})-\varphi_i(s_{\nu})\psi_i(s_1)&=0, \\ \varphi_i(s_1)\psi_i(s_{\mu})-\varphi_i(s_{\mu})\psi_i(s_1)&=0, \end{aligned}\quad \mu, \nu=1, 2, \cdots, m,\]
zwei Gleichungen, aus denen man leicht weiter:
\[\EqKey{or-eq-445-12}\left\{\begin{aligned} \varphi_i(s_1)\bigl(\varphi_i(s_{\mu})\psi_i(s_{\nu})-\varphi_i(s_{\nu})\psi_i(s_{\mu})\bigr)&=0, \\ \psi_i(s_1)\bigl(\varphi_i(s_{\mu})\psi_i(s_{\nu})-\varphi_i(s_{\nu})\psi_i(s_{\mu})\bigr)&=0 \end{aligned}\right.\tag{12}\] \NFolio{FR2}{174}folgert. Da aber \(\varphi_i(s)\) und \(\psi_i(s)\) als teilerfremde Funktionen für \(s=s_1\) nicht zugleich verschwinden, so ist der unter \Go{or-eq-445-12}{(12)} in Klammern stehende Ausdruck gleich 0:
\[\varphi_i(s_{\mu})\psi_i(s_{\nu})-\varphi_i(s_{\nu})\psi_i(s_{\mu})=X_i(s_{\mu}, s_{\nu})=0,\quad i=1, 2,\tag{13}\]
so daß die beiden Funktionen \(X_1(s, t)\) und \(X_2(s, t)\) allemal verschwinden, wenn man die Argumente mit irgend zwei Wurzeln \Go{or-eq-445-11}{(11)} der Gleichung \(D(s_1, t)=0\) gleichsetzt. Hieraus kann man den Schluß ziehen, daß der für \(s=s_{\mu}\), \(t=s_{\nu}\) verschwindende Bestandteil der beiden Funktionen \(X_i\) notwendig der größte gemeinsame Divisor \(D(s, t)\) ist. Es würden nämlich sonst die beiden in \Go{or-eq-440-6}{(6)} eingeführten teilerfremden Funktionen \(\chi_i(s, t)\) für \(s_{\mu}\), \(s_{\nu}\) verschwinden müssen. Indessen gibt es zufolge \GoV{I}{or-eq-157-4}{(4)} in \GoV{I}{or-f-FR1-47}{I, 47} zwei ganze Funktionen \(F(s, t)\), \(\Phi(s, t)\), die in:
\[F(s, t)\chi_1(s, t)+\Phi(s, t)\chi_2(s, t)=\omega(s)\]
eine ganze Funktion \(\omega(s)\) von \(s\) allein liefern. Sollten also die Funktionen \(\chi_i(s, t)\) für \(s_{\mu}\), \(s_{\nu}\) zugleich verschwinden, so wäre \(s_{\mu}\) auf die endlich vielen Lösungen von \(\omega(s)=0\) beschränkt. Also könnte \(D(s_{\mu}, s_{\nu})\neq 0\) höchstens für endlich viele Lösungssysteme \Go{or-eq-445-11}{(11)} zutreffen\Fn{Man beachte, daß \(s_1\) willkürlich wählbar ist, daß aber mit \(s_1\) das Lösungssystem \Go{or-eq-445-11}{(11)} bestimmt ist.}. Dies ist aber wegen der Stetigkeit von \(D(s, t)\) ausgeschlossen, so daß die Gleichung gilt:
\[D(s_{\mu}, s_{\nu})=0,\quad \mu, \nu=1, 2, \cdots, m.\tag{14}\]

Hiernach haben für unser Größensystem \Go{or-eq-445-11}{(11)} die \(m\) Gleichungen:
\[D(s_1, t)=0,\quad D(s_2, t)=0,\quad \cdots,\quad D(s_m, t)=0\]
\(m^{\text{ten}}\) Grades mit der Unbekannten \(t\) alle ein und dasselbe Lösungssystem. Schreiben wir demnach:
\[\EqKey{or-eq-446-15}D(s, t)=h(s)\cdot D_1(s, t),\tag{15}\]
unter \(h(s)\) den Koeffizienten von \(t^{m}\) in der Gleichung \(D(s, t)=0\) verstanden, so werden für das einzelne System \Go{or-eq-445-11}{(11)} die \(m\) ganzen Funktionen \(D_1(s_1, t)\), \(D_1(s_2, t)\), \(D_1(s_3, t)\), \(\cdots\), \(D_1(s_m, t)\) von \(t\) gleiche Koeffizienten aufweisen, also identisch sein. Man hat insbesondere für die beiden oben gewählten rationalen Zahlen \(\alpha\), \(\beta\):
\[\left\{\begin{aligned} D_1(s_1, \alpha)=D_1(s_2, \alpha)=\cdots=D_1(s_m, \alpha), \\ D_1(s_1, \beta)=D_1(s_2, \beta)=\cdots=D_1(s_m, \beta), \end{aligned}\right.\tag{16}\]
woraus man auf Grund von \Go{or-eq-446-15}{(15)} die Gleichungen gewinnt:
\[\frac{D(s_1, \alpha)}{D(s_1, \beta)}=\frac{D(s_2, \alpha)}{D(s_2, \beta)}=\cdots=\frac{D(s_m, \alpha)}{D(s_m, \beta)}.\tag{17}\] \NFolio{FR2}{175}Man schließt hieraus auf folgenden Satz: Auch die \(m\) Lösungen der Gleichung \(m^{\text{ten}}\) Grades für \(s\):
\[\EqKey{or-eq-446-18}D(s, \alpha)-\lambda D(s, \beta)=0,\tag{18}\]
mit dem Parameter \(\lambda\) bilden allemal ein System \Go{or-eq-445-11}{(11)} zusammengehöriger Werte \(s_1\), \(s_2\), \(\cdots\), \(s_m\).

Für jedes solche Wertsystem \Go{or-eq-445-11}{(11)} ergeben sich nun aus:
\[X_i(s_{\nu}, s_1)=0,\quad \varphi_i(s_{\nu})\psi_i(s_1)-\varphi_i(s_1)\psi_i(s_{\nu})=0\]
die Gleichungen:
\[x_i=\frac{\varphi_i(s_1)}{\psi_i(s_1)}=\frac{\varphi_i(s_2)}{\psi_i(s_2)}=\cdots=\frac{\varphi_i(s_m)}{\psi_i(s_m)},\]
aus denen man weiter folgert:
\[x_i=\frac{1}{m}\sum_{\nu=1}^{m}\frac{\varphi_i(s_{\nu})}{\psi_i(s_{\nu})},\quad i=1, 2.\]
Hiernach sind die \(x_1\), \(x_2\) symmetrische Funktionen der Wurzeln der Gleichung \(m^{\text{ten}}\) Grades \Go{or-eq-446-18}{(18)}, mithin rationale Funktionen der Koeffizienten dieser Gleichung, d. h. rationale Funktionen von \(\lambda\), wobei die Koeffizienten dieser rationalen Funktionen dem Körper der Koeffizienten der Funktionen \Go{or-eq-439-1}{(1)} angehören. Die in dem zu beweisenden Satze behaupteten Darstellungen \Go{or-eq-439-3}{(3)} für \(x_1\), \(x_2\) sind damit tatsächlich gewonnen.

Hieran schließt sich der „verallgemeinerte Lürothsche Satz“: \emph{Sind \(n\geqq 2\) rationale Funktionen von \(s\):}
\[\EqKey{or-eq-448-19}x_1=\frac{\varphi_1(s)}{\psi_1(s)},\quad x_2=\frac{\varphi_2(s)}{\psi_2(s)},\quad \cdots,\quad x_n=\frac{\varphi_n(s)}{\psi_n(n)}\Sic{44}\tag{19}\]
\emph{vorgelegt, wo im einzelnen Quotienten Zähler und Nenner teilerfremde, nicht zugleich dem Grade 0 angehörende ganze Funktionen sind, so kann man eine rationale Funktion:}
\[\lambda=R(x_1, x_2, \cdots, x_n)\tag{20}\]
\emph{konstruieren, in der die \(x_1\), \(x_2\), \(\cdots\), \(x_n\) zugleich rational darstellbar sind.}

Der Beweis gelingt durch den Schluß der vollständigen Induktion. Man nehme den Satz für \((n-1)\) Funktionen \Go{or-eq-448-19}{(19)} als gültig an. Man kann also eine nicht-konstante rationale Funktion:
\[\EqKey{or-eq-449-21}\mu=P(x_1, x_2, \cdots, x_{n-1})\tag{21}\]
angeben, in der die \(x_1\), \(x_2\), \(\cdots\), \(x_{n-1}\) rational sind:
\[x_1=P_1(\mu),\quad x_2=P_2(\mu),\quad \cdots,\quad x_{n-1}=P_{n-1}(\mu).\tag{22}\]
Man hat alsdann:
\[\mu=\frac{\varphi(s)}{\psi(s)},\quad x_n=\frac{\varphi_n(s)}{\psi_n(s)},\tag{23}\] \NFolio{FR2}{176}wo die erste Gleichung aus \Go{or-eq-449-21}{(21)} durch Eintragung der Ausdrücke \Go{or-eq-448-19}{(19)} für \(x_1\), \(x_2\), \(\cdots\), \(x_{n-1}\) gewonnen wird. Nach dem für \(n=2\) bereits bewiesenen Satze gibt es nun eine rationale Funktion:
\[\lambda=Q(\mu, x_n),\]
in der \(\mu\) und \(x_n\) ihrerseits rational darstellbar sind:
\[\mu=Q_1(\lambda),\quad x_n=R_n(\lambda).\]
Aus den vorstehenden Gleichungen folgt weiter:
\[\begin{gathered} \lambda=Q\bigl(P(x_1, x_2, \cdots, x_{n-1}), x_n\bigr)=R(x_1, x_2, \cdots, x_n), \\ x_1=P_1\bigl(Q_1(\lambda)\bigr)=R_1(\lambda), \cdots, x_{n-1}=P_{n-1}\bigl(Q_1(\lambda)\bigr)=R_{n-1}(\lambda), \\ x_n=R_n(\lambda), \end{gathered}\]
womit der verallgemeinerte Lürothsche Satz bewiesen ist. Auch hier gehören die Koeffizienten der Funktionen \(R\) dem durch die Koeffizienten der Funktionen \Go{or-eq-448-19}{(19)} gelieferten Körper an.

Leicht beweisbar ist der folgende zweite Hilfssatz: \emph{Ist jede der beiden Größen \(x\), \(y\) eine rationale Funktion der anderen, so sind sie lineare Funktionen voneinander.} Es sei also:
\[\EqKey{or-eq-450-24}y=\frac{f(x)}{g(x)},\quad x=\frac{\varphi(y)}{\psi(y)},\tag{24}\]
wo beide Male Zähler und Nenner teilerfremde ganze Funktionen sind. Die zweite Gleichung liefert \(\varphi(y)-x\psi(y)=0\) und ergebe nach abfallenden Potenzen von \(y\) geordnet:
\[a_0y^{m}+a_1y^{m-1}+\cdots+a_m=0,\]
wo die Koeffizienten \(a\) lineare Funktionen von \(x\) sind. Trägt man den durch die erste Gleichung \Go{or-eq-450-24}{(24)} gelieferten Ausdruck von \(y\) in \(x\) ein, so folgt:
\[a_0f(x)^{m}+a_1f(x)^{m-1}g(x)+\cdots+a_mg(x)^{m}=0\]
als eine in \(x\) identisch bestehende Gleichung. Setzt man diese Gleichung in die Gestalt:
\[-a_0f(x)^{m}=g(x)\bigl(a_1f(x)^{m-1}+a_2f(x)^{m-2}g(x)+\cdots+a_mg(x)^{m-1}\bigr),\]
so erweist sich \(g(x)\) als Teiler von \(a_0f(x)^{m}\). Da aber \(f(x)\) und \(g(x)\) teilerfremd sind, so ist \(g(x)\) Teiler der linearen Funktion \(a_0\) und also selbst linear oder konstant. Entsprechend folgt aus:
\[-a_mg(x)^{m}=f(x)\bigl(a_0f(x)^{m-1}+a_1f(x)^{m-2}g(x)+\cdots+a_{m-1}g(x)^{m-1}\bigr),\]
daß auch \(f(x)\) linear oder konstant ist, womit der Satz bewiesen ist.

\Head{\SecKey{1.6-s12}\HeadMark{1.6-h451}{§ 12. Resolventen mit einem Parameter}§ 12. Resolventen mit einem Parameter.}
Es sei die allgemeine Gleichung irgend eines Grades \(m\geqq 5\) vorgelegt:
\[\EqKey{or-eq-452-1}z^{m}+a_1z^{m-1}+a_2z^{m-2}+\cdots+a_m=0,\tag{1}\] \NFolio{FR2}{177}deren Wurzeln wir, um ihre unabhängige Veränderlichkeit besser zu kennzeichnen, durch \(z_1\), \(z_2\), \(\cdots\), \(z_m\) bezeichnen. Auch die Koeffizienten \(a_1\), \(a_2\), \(\cdots\), \(a_m\) haben hier also als unabhängige Variable zu gelten. Zum Funktionenkörper \((\mathfrak{R},\penalty300  a_1,\penalty300  a_2,\penalty300  \cdots,\penalty300  a_m)\) möge noch die Quadratwurzel \(\sqrt{D}\) der Diskriminante der Gleichung adjungiert sein, wodurch sich die Galoissche Gruppe der Gleichung \Go{or-eq-452-1}{(1)} auf die alternierende \(\mathfrak{G}_{\frac{1}{2}m!}\) reduziert. Bei der Frage nach der Existenz einer Resolvente:
\[\EqKey{or-eq-452-2}f(x, p)=0\tag{2}\]
mit einem einzigen Parameter \(p\), deren Koeffizienten also rational in \(p\) mit numerischen Koeffizienten aufgebaut sind, nehmen wir den Standpunkt ein, daß „numerische“ Irrationalitäten ohne Einschränkung adjungierbar sind. Dagegen sollen, was die Abhängigkeit von den Variablen \(z_1\), \(z_2\), \(\cdots\), \(z_m\) angeht, allein „natürliche“ Irrationalitäten, d. h. rationale Funktionen der \(z_1\), \(z_2\), \(\cdots\), \(z_m\) zugelassen werden. Es soll also eine erste Wurzel \(x\) der Resolvente \Go{or-eq-452-2}{(2)} eine rationale Funktion:
\[\EqKey{or-eq-452-3}x=g(z_1, z_2, \cdots, z_m)\tag{3}\]
mit irgendwelchen numerischen Koeffizienten sein. Diese Funktion soll noch nicht zur alternierenden \(\mathfrak{G}_{\frac{1}{2}m!}\) gehören, da sonst in \Go{or-eq-452-2}{(2)} eine „Partialresolvente“ ersten Grades vorläge, die kein mit der Lösung der Gleichnng\Sic{45} \Go{or-eq-452-1}{(1)} gleichwertiges Problem darstellt. Durch die Permutationen der \(\mathfrak{G}_{\frac{1}{2}m!}\) gehe die Funktion \Go{or-eq-452-3}{(3)} in \(n>1\) verschiedene Funktionen über, die dann die Lösungen der Resolvente \(n^{\text{ten}}\) Grades \Go{or-eq-452-2}{(2)} sind und durch \(x_1=x\), \(x_2\), \(x_3\), \(\cdots\), \(x_n\) bezeichnet werden mögen. Der Parameter \(p\) ist nach Adjunktion von \(\sqrt{D}\) rational bekannt; als rationale Funktion der Wurzeln \(z\) schreiben wir:
\[p=\chi(z_1, z_2, \cdots, z_m).\tag{4}\]

Es lassen sich nun aus diesen Voraussetzungen mit Hilfe der Sätze des vorigen Paragraphen verschiedene wichtige Folgerungen ziehen. Die Gleichung \Go{or-eq-452-3}{(3)} gehe durch die Permutationen der \(\mathfrak{G}_{\frac{1}{2}m!}\) in die \(n\) verschiedenen Gleichungen:
\[\EqKey{or-eq-453-5}x_k=g_k(z_1, z_2, \cdots, z_m),\quad k=1, 2, \cdots, n,\tag{5}\]
über, wo für \(k=1\) die Gleichung \Go{or-eq-452-3}{(3)} selbst vorliege. Es sei:
\[\EqKey{or-eq-453-6}F(x_1, x_2, \cdots, x_n)\tag{6}\]
eine rationale Funktion der \(x\) und damit der \(z\), die wir dadurch zu einer rationalen Funktion einer einzigen Variablen \(s\) machen, daß wir für die \(z\) die folgenden rationalen Funktionen von \(s\):
\[\EqKey{or-eq-453-7}z_1=h_1(s),\quad z_2=h_2(s),\quad \cdots,\quad z_m=h_m(s)\tag{7}\] \NFolio{FR2}{178}eintragen. Es soll die Tatsache bestehen, daß die Funktion \Go{or-eq-453-6}{(6)} als rationale Funktion von \(s\) identisch verschwindet. Dagegen soll:
\[\EqKey{or-eq-453-8}p=\chi\bigl(h_1(s), h_2(s), \cdots, h_m(s)\bigr)\tag{8}\]
eine nicht mit einer Konstanten identische rationale Funktion von \(s\) sein. Unter diesen Umständen kann man beweisen, \emph{daß die Funktion} \Go{or-eq-453-6}{(6)} \emph{auch bereits als solche der „unabhängigen“ Variablen \(z_1\), \(z_2\), \(\cdots\), \(z_m\) identisch verschwinden muß.}

Um dies zu zeigen, ziehen wir die Monodromiegruppe der Gleichung \Go{or-eq-452-2}{(2)} heran, auf die sich die Galoissche Gruppe dieser Gleichung nötigenfalls nach Adjunktion geeigneter numerischer Irrationalitäten reduziert. Die Permutationen der Monodromiegruppe:
\[\EqKey{or-eq-454-9}\begin{pmatrix} x_1, & x_2, & \cdots, & x_n \\ x_{i_1}, & x_{i_2}, & \cdots, & x_{i_n} \end{pmatrix}\tag{9}\]
üben wir auf die Funktion \Go{or-eq-453-6}{(6)} aus und bilden das Produkt aller Funktionen \(F(x_{i_1},\penalty300  x_{i_2},\penalty300  \cdots,\penalty300  x_{i_n})\), das eine rationale Funktion von \(p\) ist:
\[\EqKey{or-eq-454-10}\prod F(x_{i_1}, x_{i_2}, \cdots, x_{i_n})=H(p).\tag{10}\]
Setzen wir nun für die \(z_1\), \(z_2\), \(\cdots\), \(z_m\) die rationalen Funktionen \Go{or-eq-453-7}{(7)} ein, so ist \(F(x_1,\penalty300  x_2,\penalty300  \cdots,\penalty300  x_n)\) mit 0 identisch. Also verschwindet die linke und mithin auch die rechte Seite von \Go{or-eq-454-10}{(10)} identisch. Da aber \(p\) nicht konstant ist, so muß die im Zähler von \(H(p)\) stehende ganze Funktion von \(p\) identisch verschwinden, d. h. lauter Koeffizienten 0 haben. Hieraus folgt, daß das Produkt \Go{or-eq-454-10}{(10)} auch schon vor der Eintragung der Ausdrücke \Go{or-eq-453-7}{(7)} für die \(z\) identisch verschwindet, also mindestens einen verschwindenden Faktor hat. Ist aber einer gleich 0, so verschwinden sie alle, da sie bei den Permutationen \Go{or-eq-454-9}{(9)} der Monodromiegruppe ihren Wert nicht ändern. Also verschwindet die Funktion \Go{or-eq-453-6}{(6)} für die Wurzeln \(x_1\), \(x_2\), \(\cdots\), \(x_n\), d. h. bei unabhängig variablen \(z_1\), \(z_2\), \(\cdots\), \(z_m\).

Mittels des Lürothschen Satzes gelingt es nun, weiter folgende Tatsache festzustellen: \emph{Die Wurzeln \(x_1\), \(x_2\), \(\cdots\), \(x_n\) der Resolvente \(f(x, p)=0\) mit einem Parameter \(p\) lassen sich als rationale Funktion einer einzigen Größe \(\lambda\) darstellen, die selbst eine rationale Funktion der \(x_1\), \(x_2\), \(\cdots\), \(x_n\) und also auch eine solche der \(m\) unabhängigen Variablen \(z_1\), \(z_2\), \(\cdots\), \(z_m\) ist.} Man setze nämlich für die \(z\) wieder die rationalen Funktionen \Go{or-eq-453-7}{(7)} von \(s\) ein, die man, was keine Schwierigkeit hat, so gewählt denke, daß der in \Go{or-eq-453-8}{(8)} berechnete Ausdruck von \(p\) in \(s\) eine nicht mit einer Konstanten identische rationale Funktion von \(s\) wird. Dann werden auch die \(x_1\), \(x_2\), \(\cdots\), \(x_n\) rationale Funktionen von \(s\), und es läßt sich nach dem verallgemeinerten Lürothschen Satze eine rationale Funktion:
\[\EqKey{or-eq-455-11}\lambda=R(x_1, x_2, \cdots, x_n)\tag{11}\]
konstruieren, in der die rationalen Funktionen \(x_1\), \(x_1\Sic{46}\), \(\cdots\), \(x_n\) von \(s\) selbst rational darstellbar sind:
\[\EqKey{or-eq-455-12}x_1=R_1(\lambda),\quad x_2=R_2(\lambda),\quad \cdots,\quad x_n=R_n(\lambda).\tag{12}\]

\NFolio{FR2}{179}Diese Gleichungen gelten in \(s\) identisch. Da \(p\) eine von einer Konstanten verschiedene rationale Funktion von \(s\) geworden ist, so bleiben sie nach dem eben bewiesenen ersten Satze auch dann noch gültig, wenn wir den \(x\) wieder die Bedeutung der Funktionen \Go{or-eq-453-5}{(5)} der unabhängigen Variablen \(z_1\), \(z_2\), \(\cdots\), \(z_m\) verleihen. Die Größe \(\lambda\) wird dabei die rationale Funktion:
\[\lambda=R\bigl(g_1(z_1, z_2, \cdots), g_2(z_1, z_2, \cdots), \cdots, g_n(z_1, z_2, \cdots)\bigr)\tag{13}\]
der \(z_1\), \(z_2\), \(\cdots\), \(z_m\), wofür wir abkürzend schreiben:
\[\lambda=\overline{R}(z_1, z_2, \cdots, z_m).\tag{14}\]

Man übe jetzt auf die \(z\) die Permutationen der alternierenden \(\mathfrak{G}_{\frac{1}{2}m!}\) aus. Ihr entspricht eine \(\mathfrak{G}_{\frac{1}{2}m!}\) von Permutationen \Go{or-eq-454-9}{(9)} der Wurzeln der Resolvente. Die einzelne Permutation \Go{or-eq-454-9}{(9)} führt die Gleichungen \Go{or-eq-455-11}{(11)} und \Go{or-eq-455-12}{(12)} über in:
\[\lambda'=R(x_{i_1}, x_{i_2}, \cdots, x_{i_n}),\tag{15}\]
\[\EqKey{or-eq-457-16}x_{i_1}=R_1(\lambda'),\quad x_{i_2}=R_2(\lambda'),\quad \cdots,\quad x_{i_n}=R_n(\lambda').\tag{16}\]
Tragen wir für die \(x_{i_1}\), \(x_{i_2}\), \(\cdots\), \(x_{i_n}\) in die erste dieser Gleichungen ihre Ausdrücke \Go{or-eq-455-12}{(12)} in \(\lambda\) ein, so erweist sich \(\lambda'\) als eine rationale Funktion von \(\lambda\). Wenn wir andererseits in \Go{or-eq-455-11}{(11)} für die \(x_1\), \(x_2\), \(\cdots\), \(x_n\) ihre Ausdrücke \Go{or-eq-457-16}{(16)} in \(\lambda'\) eintragen, so erweist sich umgekehrt auch \(\lambda\) als eine rationale Funktion von \(\lambda'\). Also hängen \(\lambda\) und \(\lambda'\) nach dem zweiten Hilfssatze von \Go{or-1.6-s11}{§ 11} (\Go{or-f-FR2-176}{S. 176}) \emph{linear} voneinander ab. Den \(\frac{1}{2}m!\) verschiedenen Permutationen \Go{or-eq-454-9}{(9)} müssen \(\frac{1}{2}m!\) verschiedene lineare Substitutionen von \(\lambda\) entsprechen. Damit haben wir endlich folgenden grundlegenden Satz gewonnen: \emph{Wenn die allgemeine Gleichung \(m^{\text{ten}}\) Grades} \Go{or-eq-452-1}{(1)} \emph{nach Adjunktion der Quadratwurzel aus der Diskriminante eine rationale Resolvente} \Go{or-eq-452-2}{(2)} \emph{mit „einem“ Parameter \(p\) besitzt, so läßt sich stets eine rationale Funktion \(\lambda=\overline{R}(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_m)\) der \(m\) Wurzeln konstruieren, die gegenüber den Substitutionen der alternierenden Gruppe selbst eine \(\mathfrak{G}_{\frac{1}{2}m!}\) linearer Substitutionen:}
\[\lambda'=\frac{\alpha\lambda+\beta}{\gamma\lambda+\delta}\tag{17}\]
\emph{erfährt.}

\Head{\SecKey{1.6-s13}\HeadMark{1.6-h458}{§ 13. Satz von Kronecker}§ 13. Satz von Kronecker.}
Wir sind jetzt imstande, den am Anfang von \Go{or-1.6-s11}{§ 11}, \Go{or-f-FR2-171}{S. 171} aufgestellten Satz von \Sp{Kronecker} zu beweisen. Wir können sogar allgemeiner zeigen, \emph{daß die allgemeine Gleichung eines Grades \(m\geqq 5\) keine rationale Resolvente mit nur „einem“ Parameter haben kann.} Soll nämlich eine solche Resolvente existieren, so läßt sich eine rationale Funktion \(\lambda(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_m)\) der \(m\) unabhängigen Variablen \(z_1\), \(z_2\), \(\cdots\), \(z_m\) \NFolio{FR2}{180}konstruieren, die bei Ausübung der geraden Vertauschungen der \(z\) eine \(\mathfrak{G}_{\frac{1}{2}m!}\) linearer Substitutionen liefert. Es sind nun \Go{or-f-FR2-35}{S. 35} ff. alle existierenden endlichen Gruppen linearer Substitutionen einer Variablen aufgezählt. In Betracht kann überhaupt nur der niederste Grad \(m=5\) kommen, wo die \(\mathfrak{G}_{\frac{1}{2}m!}\) die Ikosaeder-\(\mathfrak{G}_{60}\) ist.

Man hat demnach nur noch folgende Frage zu beantworten: Ist es möglich, eine rationale Funktion \(\lambda\) von fünf „unabhängigen“ Variablen \(z_1\), \(z_2\), \(\cdots\), \(z_5\) zu bilden, die bei den 60 geraden Vertauschungen der \(z\) sechzig eine Ikosaeder-\(\mathfrak{G}_{60}\) bildende lineare Substitution erfährt? Wir stellen die rationale Funktion \(\lambda\) als Quotienten zweier ganzer Funktionen dar:
\[\lambda=\frac{\lambda_1(z_1, z_2, \cdots, z_5)}{\lambda_2(z_1, z_2, \cdots, z_5)},\tag{1}\]
die wir abgekürzt \(\lambda_1(z_k)\), \(\lambda_2(z_k)\) schreiben und als teilerfremd voraussetzen dürfen. Irgend eine der 60 Permutationen führe \(z_k\) in \(z_k'\) über, so daß \(z_1'\), \(z_2'\), \(\cdots\), \(z_5'\) die \(z_1\), \(z_2\), \(\cdots\), \(z_5\) in der betreffenden Anordnung sind. Dann gilt, falls unsere Frage zu bejahen ist:
\[\frac{\lambda_1(z_k')}{\lambda_2(z_k')}=\frac{\alpha\lambda_1(z_k)+\beta\lambda_2(z_k)}{\gamma\lambda_1(z_k)+\delta\lambda_2(z_k)}.\tag{2}\]
Diese Gleichung besteht in den \(z\) identisch. Es ist demnach \(\lambda_1(z_k')\) bis auf einen konstanten Faktor gleich dem rechts stehenden Zähler und \(\lambda_2(z_k')\) gleich dem Produkt des gleichen Faktors mit dem rechts stehenden Nenner.

Wir nehmen diesen gemeinsamen konstanten Faktor in die Koeffizienten \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) auf. Dann entspricht jeder geraden Permutation der \(z\) eine homogene lineare Substitution:
\[\EqKey{or-eq-461-3}\lambda_1(z_k')=\alpha\lambda_1(z_k)+\beta\lambda_2(z_k),\quad \lambda_2(z_k')=\gamma\lambda_1(z_k)+\delta\lambda_2(z_k)\tag{3}\]
der beiden Funktionen \(\lambda_1\), \(\lambda_2\). Nach \Go{or-f-FR2-42}{S. 42} ist die Ikosaeder-\(\mathfrak{G}_{60}\) aus zwei Substitutionen \(S\) und \(T\) erzeugbar, von denen \(S\) die Periode 5 und \(T\) die Periode 2 hat, während \(ST\) eine Substitution der Periode 3 ist. Eine Permutation der Periode \(\nu\) liefert eine Substitution \Go{or-eq-461-3}{(3)}, deren Determinante \((\alpha\delta-\beta\gamma)\) eine \(\nu^{\text{te}}\) Einheitswurzel ist. Den Permutationen \(S\) und \(T\) entsprechen also Substitutionen, deren Determinanten eine fünfte und eine zweite Einheitswurzel sind. Da aber ihr Produkt eine dritte Einheitswurzel ist, so sind alle diese Einheitswurzeln gleich \(+1\). Alle 60 Substitutionen \Go{or-eq-461-3}{(3)} sind demnach \emph{unimodular}.

Man betrachte nun speziell die der Permutation \(T\) der Periode 2 entsprechende Substitution:
\[\EqKey{or-eq-462-4}\lambda_1'=\alpha\lambda_1+\beta\lambda_2,\quad \lambda_2'=\gamma\lambda_1+\delta\lambda_2,\quad \alpha\delta-\beta\gamma=1.\tag{4}\]
Da die zweimalige Ausübung dieser Substitution zur identischen Substitution führt, genügen die Koeffizienten den Bedingungen:
\[\EqKey{or-eq-462-5}\alpha^{2}+\beta\gamma=1,\quad (\alpha+\delta)\beta=0,\quad (\alpha+\delta)\gamma=0,\quad \delta^{2}+\beta\gamma=1.\tag{5}\] \NFolio{FR2}{181}Ist mindestens eine der Zahlen \(\beta\), \(\gamma\) von 0 verschieden, so folgt \(\delta=-\alpha\). Dann liefert die letzte Gleichung \Go{or-eq-462-5}{(5)} im Widerspruch zur letzten Gleichung \Go{or-eq-462-4}{(4)} die Folgerung \(\alpha\delta-\beta\gamma=-1\). Also ist \(\beta=0\), \(\gamma=0\), und man findet, da in \Go{or-eq-462-4}{(4)} die identische Substitution nicht vorliegen kann, als der Permutation \(T\) entsprechend die Substitution
\[\lambda_1'=-\lambda_1,\quad \lambda_2'=-\lambda_2.\]
Dann aber ist \(ST\) von der Periode 10 und nicht, wie es doch zu fordern ist, von der Periode 3. Damit ist ein Widerspruch aufgedeckt. Die aufgeworfene Frage ist also zu verneinen, und der Kroneckersche Satz ist bewiesen. Erst nach Adjunktion der \emph{akzessorischen} Quadratwurzel \Go{or-eq-363-8}{(8)} \Go{or-f-FR2-140}{S. 140} ist die allgemeine Gleichung fünften Grades in eine Hauptgleichung transformierbar, und diese ist dann allerdings nach Adjunktion der „natürlichen“ Irrationalität \(\sqrt{D}\) sowie der reinen Zahl \(\sqrt{5}\) in eine Gleichung mit nur einem Parameter überführbar.

Kronecker hat den fraglichen Satz, wie bereits \Go{or-f-FR2-171}{S. 171} bemerkt wurde, schon im Jahre 1861 ausgesprochen, aber einen Beweis nicht mitgeteilt. Den ersten Beweis des Satzes hat \Sp{Klein} veröffentlicht\Fn{Vgl. „Ikos.“, S. 258 ff. und die 1877 veröffentlichte Abhandlung „Weitere Untersuchungen über das Ikosaeder“, „Ges. Abh.“ II, 379.}: auch \Sp{Gordan} ist dann weiter auf den Gegenstand zurückgekommen\Fn{In der Abhandlung „Über biquadratische Gleichungen“, Math. Ann. Bd. 29 (1887). Über die gegenseitige Beziehung der Beweise von Klein und Gordan vgl. man die Ausführungen M. \Sp{Noethers} in seinem Bericht über Gordan, Math. Ann. Bd. 75, S. 24 ff.}. Kroneckers eigene Erwägungen konnten später aus hinterlassenen Papieren festgestellt werden, worüber \Sp{Klein} in „Ges. Abh.“ II, 503 ausführlich berichtet hat\Fn{Vgl. auch die Angaben \Sp{Kleins} in „Ges. Abh.“ II, 491.}. Die vorliegende Darstellung schließt sich in der Hauptsache an \Sp{Weber}, Algebra II, an, für den seinerseits im wesentlichen Gordan vorbildlich war.

\selectlanguage{german}\frenchspacing
\clearpage\VolumeStart{2.1}{Zweiter Abschnitt. Endliche Gruppen ternärer Substitutionen und zugehörige Gleichungen}
\UnitStart{2.1}{PART TWO, CHAPTER 1}{2.1. Kleinsche Gruppe und zugehörige invariante Formen}
\Source{Braunschweig: Vieweg, 1926, pp.~182--210}
\PaperTitle{\NFolio{FR2}{182}Erstes Kapitel.\NL Kleinsche Gruppe und zugehörige invariante Formen.}
\Head{\SecKey{2.1-s1}\HeadMark{2.1-h464}{§ 1. Kongruenzgruppen siebenter Stufe in der Modulgruppe}§ 1. Kongruenzgruppen siebenter Stufe in der Modulgruppe.}
Nach \GoV{I}{or-f-FR1-310}{I, 310} reiht sich an die Ikosaedergruppe \(\mathfrak{G}_{60}\) als nächste einfache nicht-metazyklische Gruppe eine \(\mathfrak{G}_{168}\) der Ordnung 168 an. Es war eine der schönsten und folgenreichsten Entdeckungen \Sp{Kleins}, daß diese \(\mathfrak{G}_{168}\) als eine \emph{Gruppe ternärer linearer Substitutionen} darstellbar ist\Fn{C. \Sp{Jordan} hat im Journ. f. Math. Bd. 84, S. 89 ff. (1878) den Versuch unternommen, alle endlichen Gruppen ternärer Substitutionen aufzustellen. Doch hat er dabei gerade die beiden interessantesten Gruppen, nämlich die Kleinsche Gruppe und die unten zu besprechende Valentinergruppe, übersehen.}. Auch verdankt man Kleins eigenen Arbeiten, denen dann weiterhin \Sp{Gordan} folgte, die reich entwickelte Theorie dieser ternären Gruppe, so daß es wohl gerechtfertigt erscheint, sie mit Kleins Namen zu belegen.

Einen besonders einfachen Eingang in die Theorie der Kleinschen Gruppe gewinnt man über die Modulgruppe, indem man nach \Go{or-f-FR2-91}{S. 91} ff. innerhalb der nicht-homogenen Modulgruppe die \emph{Hauptkongruenzgruppe siebenter Stufe} \(\mathfrak{H}_{7}\) bildet. Sie ist nach \Go{or-eq-244-4}{(4)} \Go{or-f-FR2-92}{S. 92} ein Normalteiler des Index 168, so daß das Komplement von \(\mathfrak{H}_{7}\) eine \(\mathfrak{G}_{168}\) ist. Man kann auch sagen, daß sich die nicht-homogene Modulgruppe \(\mathfrak{G}\), \(\mkern-8mu\mon{7}\) reduziert, auf eine endliche Gruppe \(\mathfrak{G}_{168}\) zusammenzieht, und es ist daraufhin leicht möglich, über die Struktur dieser \(\mathfrak{G}_{168}\) einige Angaben zu machen.

Wir bezeichnen die Substitutionen wieder wie in \Go{or-eq-246-5}{(5)} \Go{or-f-FR2-92}{S. 92}, wobei sich hier die Kongruenzen natürlich auf den Modul 7 beziehen. Da beim Arbeiten mit der nicht-homogenen Modulgruppe ein gleichzeitiger Zeichenwechsel der vier Koeffizienten ohne Änderung der Substitution \(V\) erlaubt ist, so dürfen wir die Invariante \(j=\alpha+\delta\) auf die vier Reste \(j\equiv 0\), 1, \NFolio{FR2}{183}2, 3 beschränken. Wir ergänzen dann zunächst das Formelsystem \Go{or-eq-246-5}{(5)} \Go{or-f-FR2-92}{S. 92} durch Berechnung von \(V^{4}\):
\[\EqKey{or-eq-467-1}\left\{\begin{aligned} V&\equiv\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix},\quad V^{2}\equiv\begin{pmatrix} \alpha j-1, & \beta j \\ \gamma j, & \delta j-1 \end{pmatrix}, \\ V^{3}&\equiv\begin{pmatrix} \alpha(j^{2}-1)-j, & \beta(j^{2}-1) \\ \gamma(j^{2}-1), & \delta(j^{2}-1)-j \end{pmatrix}, \\ V^{4}&\equiv\begin{pmatrix} \alpha(j^{3}-2j)-(j^{2}-1), & \beta(j^{3}-2j) \\ \gamma(j^{3}-2j), & \delta(j^{3}-2j)-(j^{2}-1) \end{pmatrix}. \end{aligned}\right.\tag{1}\]
Hieraus ergibt sich als erster Satz: \emph{Im Komplement \(\mathfrak{G}_{168}\) der Hauptkongruenzgruppe siebenter Stufe \(\mathfrak{H}_{7}\) hat man Substitutionen der Perioden 2, 3, 7 und 4, je nachdem \(j\equiv 0\), 1, 2 oder \(3 \pmod{7}\) gilt, abgesehen davon, daß sich für \(j\equiv 2\) auch die identische Substitution einstellt.} Die Perioden 2 und 3 für \(j\equiv 0\) bzw. 1 stellt man aus den Formeln \Go{or-eq-467-1}{(1)} sofort fest. Für \(j\equiv 3\) hat \(V^{2}\) die Invariante 0, so daß \(V\) die Periode 4 hat. Für \(j\equiv 2\) erweisen sich \(V^{3}\) und \(V^{4}\) als invers, so daß \(V\) die Periode 7 hat oder die identische Substitution ist.

Um die Anzahl der Substitutionen der verschiedenen Perioden zu bestimmen, haben wir nach \Go{or-f-FR2-92}{S. 92} für den einzelnen Rest \(j\equiv 0\), 1, 2, 3 die Anzahl inkongruenter Lösungen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) der Kongruenz:
\[\EqKey{or-eq-468-2}\alpha\delta-\beta\gamma\equiv 1 \pmod{7}\tag{2}\]
abzuzählen, wobei (wegen des erlaubten Zeichenwechsels der \(\alpha\), \(\beta\), \(\gamma\), \(\delta\)) für \(j\equiv 0\) die Zahl \(\alpha\) auf die Reste 0, 1, 2, 3 beschränkt werden darf, sowie für \(j\equiv 0\), \(\alpha\equiv 0\) die Zahl \(\beta\) auf die Reste 1, 2, 3. Man gelangt ohne Mühe zu dem Satze: \emph{In der Gruppe \(\mathfrak{G}_{168}\) treten 21 Substitutionen der Periode 2 auf, 56 Substitutionen der Periode 3, 48 solche der Periode 7 und 42 der Periode 4, die zusammen mit der Identität die \(\mathfrak{G}_{168}\) erschöpfen.} Ist z. B. die Invariante \(j=\alpha+\delta\equiv 1\), so hat man an Stelle von \Go{or-eq-468-2}{(2)}:
\[-\beta\gamma\equiv\alpha^{2}-\alpha+1 \pmod{7}.\]
Für die beiden Reste \(\alpha\equiv 3\) und 5 gilt also \(\beta\gamma\equiv 0\), eine Kongruenz, die 13 inkongruente Lösungen hat. Für die übrigen fünf Reste \(\alpha\) hat man:
\[-\beta\gamma\equiv\alpha^{2}-\alpha+1\not\equiv 0 \pmod{7}\]
mit je sechs inkongruenten Lösungen. Also hat man in der Tat
\[2\cdot 13+5\cdot 6=56\]
Substitutionen der Periode 3. Die übrigen Abzählungen sind ebenso leicht.

Infolge dieser Abzählungen gibt es in der \(\mathfrak{G}_{168}\) 21 zyklische Teiler \(\mathfrak{G}_{4}\) und in ihnen ebenso viele zyklische Teiler \(\mathfrak{G}_{2}\), ferner 28 zyklische Teiler \(\mathfrak{G}_{3}\) und 8 zyklische Teiler \(\mathfrak{G}_{7}\). Es ist die Frage, inwieweit die zyklischen Teiler gleicher Ordnung konjugiert sind. Zur Entscheidung hierüber knüpfen wir an die drei Substitutionen:
\[\EqKey{or-eq-469-3}S\equiv\begin{pmatrix} 1, & 1 \\ 0, & 1 \end{pmatrix},\quad T\equiv\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix},\quad U\equiv\begin{pmatrix} 1, & 1 \\ -1, & 0 \end{pmatrix}.\tag{3}\] \NFolio{FR2}{184}die den \Go{or-f-FR2-82}{S. 82} eingeführten und durch die Beziehung \(U\cdot T\cdot S=1\) verknüpften erzeugenden Substitutionen der Modulgruppe entsprechen. Um nun zunächst den Normalisator der aus \(T\) zu erzeugenden zyklischen \(\mathfrak{G}_{2}\) zu bestimmen, haben wir alle Substitutionen \(V\) zu sammeln, die mit \(T\) vertauschbar sind, also die Kongruenz \(V\cdot T\equiv T\cdot V\) oder ausführlich:
\[\begin{pmatrix} \beta, & -\alpha \\ \delta, & -\gamma \end{pmatrix}\equiv\begin{pmatrix} -\gamma, & -\delta \\ \alpha, & \beta \end{pmatrix} \pmod{7}\]
befriedigen. Man gelangt zu folgenden acht Substitutionen:
\[\EqKey{or-eq-469-4}\left\{\begin{aligned} &\begin{pmatrix} 2, & 2 \\ -2, & 2 \end{pmatrix},\quad \begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix},\quad \begin{pmatrix} 2, & -2 \\ 2, & 2 \end{pmatrix},\quad \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}, \\ &\begin{pmatrix} 3, & 2 \\ 2, & -3 \end{pmatrix},\quad \begin{pmatrix} -3, & 2 \\ 2, & 3 \end{pmatrix},\quad \begin{pmatrix} -2, & 3 \\ 3, & 2 \end{pmatrix},\quad \begin{pmatrix} 2, & 3 \\ 3, & -2 \end{pmatrix}, \end{aligned}\right.\tag{4}\]
die eine Diedergruppe \(\mathfrak{G}_{8}\) bilden. Die in der ersten Zeile stehenden Substitutionen bilden einen \(T\) enthaltenden zyklischen Teiler \(\mathfrak{G}_{4}\), der die Diedergruppe \(\mathfrak{G}_{8}\) gleichfalls zum Normalisator hat. Es ergibt sich der Satz: \emph{In der \(\mathfrak{G}_{168}\) sind 21 konjugierte zyklische Teiler \(\mathfrak{G}_{4}\) und in ihnen ebenso viele konjugierte Teiler \(\mathfrak{G}_{2}\) enthalten, die als Normalisatoren 21 konjugierte Teiler \(\mathfrak{G}_{8}\) vom Diedertypus besitzen.} Indem man eine entsprechende Entwicklung an die Substitution \(U\) anschließt, folgt weiter: \emph{In der \(\mathfrak{G}_{168}\) sind 28 konjugierte zyklische Teiler \(\mathfrak{G}_{3}\) enthalten, die als Normalisatoren 28 konjugierte Diedergruppen \(\mathfrak{G}_{6}\) besitzen.} Um endlich den Normalisator der aus \(S\) zu erzeugenden zyklischen Gruppe \(\mathfrak{G}_{7}\) zu gewinnen, haben wir die der Kongruenz \(V\cdot S\cdot V^{-1}\equiv S^{\nu}\) oder ausführlich:
\[\begin{pmatrix} 1-\alpha\gamma, & \alpha^{2} \\ -\gamma^{2}, & 1+\alpha\gamma \end{pmatrix}\equiv\begin{pmatrix} 1, & \nu \\ 0, & 1 \end{pmatrix} \pmod{7}\tag{5}\]
genügenden Substitutionen \(V\) zu sammeln. Man gelangt zu den 21 Substitutionen mit \(\gamma\equiv 0\):
\[\begin{pmatrix} 1, & \beta \\ 0, & 1 \end{pmatrix},\quad \begin{pmatrix} 2, & \beta \\ 0, & 4 \end{pmatrix},\quad \begin{pmatrix} 4, & \beta \\ 0, & 2 \end{pmatrix};\tag{6}\]
sie bilden einen Teiler \(\mathfrak{G}_{21}\) der Ordnung 21, der außer der \(\mathfrak{G}_{7}\) noch aus 14 Substitutionen der Periode 3 besteht: \emph{In der \(\mathfrak{G}_{168}\) sind acht konjugierte zyklische Teiler \(\mathfrak{G}_{7}\) und ihnen als Normalisatoren zugehörig acht konjugierte Teiler \(\mathfrak{G}_{21}\) der Ordnung 21 enthalten, von denen einer durch die Kongruenz \(\gamma\equiv 0 \pmod{7}\) charakterisiert ist.}

In der durch \Go{or-eq-469-4}{(4)} gegebenen Dieder-\(\mathfrak{G}_{8}\) sind zwei Vierergruppen enthalten, denen die Substitution \(T\) gemein ist, und von denen eine aus:
\[\EqKey{or-eq-470-7}\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix},\quad \begin{pmatrix} 3, & 2 \\ 2, & -3 \end{pmatrix},\quad \begin{pmatrix} -2, & 3 \\ 3, & 2 \end{pmatrix},\quad \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}\tag{7}\]
besteht. Dieselbe Vierergruppe ist auch noch in den Normalisatoren der zweiten und dritten Substitution \Go{or-eq-470-7}{(7)} enthalten. Wir haben also nicht \NFolio{FR2}{185}zweimal 21, sondern nur zweimal 7 Vierergruppen \(\mathfrak{G}_{4}\). Diese 14 Vierergruppen bilden nun entweder ein System konjugierter Teiler \(\mathfrak{G}_{4}\) oder zwei Systeme von je 7 konjugierten Teilern \(\mathfrak{G}_{4}\). Im ersten Falle hat die einzelne \(\mathfrak{G}_{4}\) als Normalisator eine \(\mathfrak{G}_{12}\) vom Tetraedertypus, im zweiten Falle eine Oktaeder-\(\mathfrak{G}_{24}\). Der letztere Fall muß zutreffen, da die Vierergruppe \Go{or-eq-470-7}{(7)} Normalteiler der Diedergruppe \Go{or-eq-469-4}{(4)} ist und also im Normalisator der Vierergruppe ein zyklischer Teiler \(\mathfrak{G}_{4}\) auftritt, was von der Tetraedergruppe nicht gilt: \emph{In der \(\mathfrak{G}_{168}\) sind zwei Systeme von je sieben kongugierten\Sic{47} Teilern \(\mathfrak{G}_{24}\) enthalten, die den Oktaedertypus besitzen.} Dies sind die Teiler höchster Ordnung in der Gruppe \(\mathfrak{G}_{168}\).

Es ist jetzt leicht zu zeigen, \emph{daß die gewonnene \(\mathfrak{G}_{168}\) einfach ist.} Ein Normalteiler muß vom einzelnen System konjugierter zyklischer Teiler entweder alle oder keinen enthalten. Die Ordnung eines Normalteilers muß sich demnach in der Gestalt darstellen:
\[\EqKey{or-eq-471-8}1+21\varepsilon_1+42\varepsilon_2+48\varepsilon_3+56\varepsilon_4,\tag{8}\]
wo die \(\varepsilon\) eine der Zahlen 0 oder 1 bedeuten, und übrigens \(\varepsilon_2\) nur dann gleich 1 sein kann, wenn auch \(\varepsilon_1=1\) gilt. Soll aber der Wert der Summe \Go{or-eq-471-8}{(8)} ein Teiler von 168 sein, so müssen, wie man leicht feststellt, nur entweder alle \(\varepsilon\) gleich 0 oder alle gleich 1 sein, so daß die \(\mathfrak{G}_{1}\) und die \(\mathfrak{G}_{168}\) die einzigen Normalteiler sind.

\Figs{\OneFig{FR2_185.23}{23}}
Für die Herstellung eines \textbf{DB} der Hauptkongruenzgruppe \(\mathfrak{H}_{7}\) siebenter Stufe ist die Entwicklung von \Go{or-f-FR2-110}{S. 110} ff. vorbildlich. Dem aus der Substitution \(S\) zu erzeugenden zyklischen Teiler \(\mathfrak{G}_{7}\) der \(\mathfrak{G}_{168}\) entspricht innerhalb der nicht-homogenen Modulgruppe eine Kongruenzgruppe siebenter Stufe \(\mathfrak{G}_{(24)}\) des Index 24, deren Substitutionen durch die Kongruenzen:
\[\left\{\begin{aligned} \alpha&\equiv\delta\equiv\pm 1, \\ \gamma&\equiv 0 \end{aligned}\right\} \pmod{7}\tag{9}\]
charakterisiert sind. Durch Zusatz der Spiegelung \(\overline{U}\) an der imaginären \(\omega\)-Achse wird \(\mathfrak{G}_{(24)}\) zu einer Gruppe \(\overline{\mathfrak{G}}_{(24)}\) erweitert, deren \textbf{DB} das in \Go{or-fig-FR2_185.23}{Fig. 23} dargestellte, von lauter Symmetriehalbkreisen begrenzte Sechseck ist. Bezeichnen wir diese Halbkreise je durch Nebeneinanderstellung \NFolio{FR2}{186}der \(\omega\)-Werte in ihren beiden Endpunkten, so gehören zu ihnen die folgenden Spiegelungen:
\[\begin{aligned} &(i\infty, 0), && \omega'=-\overline{\omega}; && \left(0, \frac{2}{7}\right), && \omega'=\frac{\overline{\omega}}{7\overline{\omega}-1}; \\ &\left(\frac{2}{7}, \frac{1}{3}\right), && \omega'=\frac{13\overline{\omega}-4}{42\overline{\omega}-13}; && \left(\frac{1}{3}, \frac{3}{7}\right), && \omega'=\frac{8\overline{\omega}-3}{21\overline{\omega}-8}; \\ &\left(\frac{3}{7}, \frac{1}{2}\right), && \omega'=\frac{13\overline{\omega}-6}{28\overline{\omega}-13}; && \left(\frac{1}{2}, i\infty\right), && \omega'=-\overline{\omega}+1, \end{aligned}\]
die in der Tat alle der Gruppe \(\overline{\mathfrak{G}}_{(24)}\) angehören. Übrigens zählt man in \Go{or-fig-FR2_185.23}{Fig. 23} ab, daß dieses Sechseck sich wirklich aus 24 Kreisbogendreiecken der \(\omega\)-Halbebene zusammensetzt.

Fügt man dem Sechseck der \Go{or-fig-FR2_185.23}{Fig. 23} sein Spiegelbild bezüglich der imaginären \(\omega\)-Achse an, so entsteht ein \textbf{DB} der Gruppe \(\mathfrak{G}_{(24)}\). Von den zehn den Bereich berandenden Halbkreisen sind je zwei bezüglich der imaginären \(\omega\)-Achse symmetrische aufeinander bezogen. Die zugehörigen Substitutionen gewinnt man einfach, indem man die erste der sechs eben genannten Spiegelungen der Reihe nach mit den fünf übrigen kombiniert:
\[\begin{aligned} &\left(-\frac{2}{7}, 0\right) &&\rightarrow\left(0, \frac{2}{7}\right), && \omega'=\frac{\omega}{7\omega+1}, \\ &\left(-\frac{1}{3}, -\frac{2}{7}\right) &&\rightarrow\left(\frac{2}{7}, \frac{1}{3}\right), && \omega'=\frac{13\omega+4}{42\omega+13}, \\ &\left(-\frac{3}{7}, -\frac{1}{3}\right) &&\rightarrow\left(\frac{1}{3}, \frac{3}{7}\right), && \omega'=\frac{8\omega+3}{21\omega+8}, \\ &\left(-\frac{1}{2}, -\frac{3}{7}\right) &&\rightarrow\left(\frac{3}{7}, \frac{1}{2}\right), && \omega'=\frac{13\omega+6}{28\omega+13}, \\ &\left(-\frac{1}{2}, i\infty\right) &&\rightarrow\left(\frac{1}{2}, i\infty\right), && \omega'=\omega+1. \end{aligned}\]
Die ersten vier Substitutionen, von denen eine parabolisch und drei hyperbolisch sind, mögen \(V_1\), \(V_2\), \(V_3\), \(V_4\) genannt werden. An letzter Stelle haben wir einfach die Substitution \(S\).

Man übe nun auf den gewonnenen \textbf{DB} der \(\mathfrak{G}_{(24)}\) die sechs Substitutionen \(S^{\pm 1}\), \(S^{\pm 2}\), \(S^{\pm 3}\) aus und füge ihm die sechs so entstehenden Bereiche an. Von den sieben so aneinander gereihten Bereichen sind keine zwei bezüglich der Hauptkongruenzgruppe \(\mathfrak{H}_{7}\) äquivalent. Zusammengenommen liefern sie demnach einen \textbf{DB} der Hauptkongruenzgruppe \(\mathfrak{H}_{7}\). Hier sind dann zunächst je die beiden in den Spitzen 0, \(\pm 1\), \(\pm 2\), \(\pm 3\) zusammenhängenden Halbkreise durch die konjugierten parabolischen Substitutionen:
\[S^{\nu}\cdot V_1\cdot S^{-\nu}=\begin{pmatrix} 1+7\nu, & -7\nu^{2} \\ 7, & 1-7\nu \end{pmatrix},\quad \nu=-3, -2, \cdots, +3,\] \NFolio{FR2}{187}aufeinander bezogen. Ferner sind je die beiden in den sechs Punkten \(\pm\frac{1}{2}\), \(\pm\frac{3}{2}\), \(\pm\frac{5}{2}\) zusammenstoßenden Halbkreise durch parabolische Substitutionen einander zugeordnet; es handelt sich dabei um die Substitutionen:
\[S^{-\nu}\cdot V_4\cdot S^{\nu-1}=\begin{pmatrix} 28\nu-13, & 28\nu^{2}-28\nu+7 \\ -28, & -28\nu+15 \end{pmatrix},\quad \nu=3, 2, \cdots, -2.\]
Daran reihen sich für die beiden äußersten Halbkreise und die beiden geradlinigen Ränder die Substitutionen:
\[\begin{aligned} &\left(-\frac{7}{2}, -\frac{24}{7}\right) &&\rightarrow\left(\frac{24}{7}, \frac{7}{2}\right), && S^{3}\cdot V_4\cdot S^{3}=\begin{pmatrix} 97, & 336 \\ 28, & 97 \end{pmatrix}, \\ &\left(-\frac{7}{2}, i\infty\right) &&\rightarrow\left(\frac{7}{2}, i\infty\right), && S^{7}=\begin{pmatrix} 1, & 7 \\ 0, & 1 \end{pmatrix}. \end{aligned}\]
Für die 14 noch übrigen Halbkreispaare hat man zunächst die Zusammenordnungen:
\[\begin{aligned} &\left(-\frac{1}{3}, -\frac{2}{7}\right)\rightarrow\left(-\frac{19}{7}, -\frac{8}{3}\right), && S^{-3}\cdot V_2=\begin{pmatrix} 113, & 35 \\ -42, & -13 \end{pmatrix}, \\ &\left(-\frac{3}{7}, -\frac{1}{3}\right)\rightarrow\left(-\frac{8}{3}, -\frac{18}{7}\right), && S^{-3}\cdot V_3=\begin{pmatrix} 55, & 21 \\ -21, & -8 \end{pmatrix}. \end{aligned}\]
Entsprechend sind die letzten 12 Halbkreispaare nach der Vorschrift:
\[\begin{aligned} &\left(-\frac{1}{3}+\nu, -\frac{2}{7}+\nu\right)\rightarrow\left(-\frac{19}{7}+\nu, -\frac{8}{3}+\nu\right), \\ &\left(-\frac{3}{7}+\nu, -\frac{1}{3}+\nu\right)\rightarrow\left(-\frac{8}{3}+\nu, -\frac{18}{7}+\nu\right), \end{aligned}\quad \nu=1, 2, \cdots, 6\]
zusammenzuordnen, wobei jedoch für \(\nu=4\), 5, 6 die in den linken Klammern stehenden Halbkreisendpunkte, die in der angegebenen Gestalt dem \textbf{DB} nicht mehr angehören würden, je um den Betrag 7 zu vermindern sind.

Jedem Teiler \(\mathfrak{G}_{\mu}\) der \(\mathfrak{G}_{168}\) entspricht eine Kongruenzgruppe des Index \(168\cdot\mu^{-1}\), bestehend aus allen Substitutionen der Modulgruppe, die \(\mkern-8mu\mon{7}\) mit den Substitutionen von \(\mathfrak{G}_{\mu}\) kongruent sind. So haben wir als Gruppen von niederstem Index zwei Systeme von je sieben konjugierten Kongruenzgruppen siebenter Stufe vom Index 7, die den Oktaedergruppen \(\mathfrak{G}_{24}\) entsprechen. Es ist wichtig, zu bemerken, \emph{daß die beiden Systeme von je sieben Kongruenzgruppen des Index 7 innerhalb der durch Spiegelungen erweiterten Modulgruppe konjugiert sind.} Die unter \Go{or-eq-469-4}{(4)} angegebene Diedergruppe \(\mathfrak{G}_{8}\) enthält nämlich die beiden, wie oben festgestellt, innerhalb der \(\mathfrak{G}_{168}\) nicht konjugierten Vierergruppen:
\[\EqKey{or-eq-476-10}\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix},\quad \begin{pmatrix} 3, & 2 \\ 2, & -3 \end{pmatrix},\quad \begin{pmatrix} -2, & 3 \\ 3, & 2 \end{pmatrix},\quad \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}\tag{10}\]
und:
\[\EqKey{or-eq-476-11}\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix},\quad \begin{pmatrix} -3, & 2 \\ 2, & 3 \end{pmatrix},\quad \begin{pmatrix} 2, & 3 \\ 3, & -2 \end{pmatrix},\quad \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix},\tag{11}\] \NFolio{FR2}{188}die durch die Spiegelung \(\omega'=-\overline{\omega}\) ineinander transformiert werden. Die beiden diesen Vierergruppen zugehörigen Normalisatoren waren aber zwei innerhalb der \(\mathfrak{G}_{168}\) noch nicht konjugierte Oktaeder-\(\mathfrak{G}_{24}\).

\Head{\SecKey{2.1-s2}\HeadMark{2.1-h477}{§ 2. Erklärung der Kleinschen Gruppe}§ 2. Erklärung der Kleinschen Gruppe.}
An die gruppentheoretischen Darlegungen von \Go{or-2.1-s1}{§ 1} schließt nun \Sp{Klein}\Fn{„Über die Transformation siebenter Ordnung der elliptischen Funktionen“, Math. Ann., Bd. 14 (1878) oder „Ges. Abh.“ III, 90.} die folgende grundlegende Überlegung an. Da die Hauptkongruenzgruppe \(\mathfrak{H}_{7}\) ein Normalteiler der Modulgruppe ist, so wird der \textbf{DB} der Gruppe \(\mathfrak{H}_{7}\) durch alle 168 inkongruenten Substitutionen der Modulgruppe in sich übergeführt. Bilden wir diesen \textbf{DB} mittels der Funktion \(J(\omega)\) auf die \(J\)-Ebene ab, so entsteht eine 168-blättrige Fläche über dieser Ebene, die entsprechend durch 168 eindeutige Transformationen in sich übergeht. Ein einzelnes Blatt der Fläche geht dabei in alle 168 Blätter über, so daß die Fläche von jedem Blatte aus gerade so gebaut ist wie von jedem anderen\Fn{\Sp{Klein} bezeichnet sie dieserhalb als eine „regulär verzweigte Riemannsche Fläche“.}. Die Verzweigung der Fläche ist die folgende: Bei \(J=0\) liegen 56 dreiblättrige Verzweigungspunkte, bei \(J=1\) weiter 84 zweiblättrige und bei \(J=\infty\) endlich 24 siebenblättrige. Weitere Verzweigungspunkte treten nicht auf. Auf Grund der Regel \Go{or-eq-292-5}{(5)} \Go{or-f-FR2-112}{S. 112} wird nun festgestellt, \emph{daß das Geschlecht der 168-blättrigen Fläche \(p=3\) ist.}

Die letzte Tatsache begründet weiter die folgende funktionentheoretische Überlegung: Auf unserer Fläche des Geschlechts 3 existieren drei linear-unabhängige Integrale erster Gattung, die eindeutige Funktionen von \(\omega\) werden und als solche durch \(u_1(\omega)\), \(u_2(\omega)\), \(u_3(\omega)\) bezeichnet seien. Gegenüber den 168 Transformationen der Fläche in sich substituieren sich diese drei Integrale linear und nicht-homogen. Bilden wir aus ihren Differentialen \(du_1\), \(du_2\), \(du_3\) vermittelst des gegenüber allen unimodularen Substitutionen invarianten Differentials:
\[(\omega, d\omega)=\omega_1\cdot d\omega_2-\omega_2\cdot d\omega_1=-\omega_2^{2}\cdot d\omega\tag{1}\]
die drei Modulformen siebenter Stufe \((-2)^{\text{ter}}\) Dimension:
\[\EqKey{or-eq-479-2}x_1=\frac{du_1}{(\omega, d\omega)},\quad x_2=\frac{du_2}{(\omega, d\omega)},\quad x_3=\frac{du_3}{(\omega, d\omega)},\tag{2}\]
\emph{so werden diese gegenüber der homogenen Modulgruppe 168 homogene lineare Substitutionen bilden}\Fn{Man beachte, daß die \(x_1\), \(x_2\), \(x_3\) als Modulformen gerader Dimension bei der Substitution \(\omega_1'=-\omega_1\), \(\omega_2'=-\omega_2\) unverändert bleiben.}, \emph{die eine mit der \(\mathfrak{G}_{168}\) des \Go{or-2.1-s1}{§ 1} isomorphe Gruppe bilden.} Es ist dies diejenige ternäre Gruppe, die wir ihrem Entdecker zu Ehren weiterhin als die \emph{„Kleinsche Gruppe“} bezeichnen.

Aus bekannten funktionentheoretischen Sätzen folgerte \Sp{Klein} weiter die \emph{Existenz einer invarianten Form vierten Grades \(F(x_1, x_2, x_3)\)} der \NFolio{FR2}{189}ternären \(\mathfrak{G}_{168}\). Die 168-blättrige Fläche über der \(J\)-Ebene wird nämlich leicht als nicht-hyperelliptisch erkannt\Fn{Vgl. „Ges. Abh.“ III, 100. Vgl. auch die entsprechende Überlegung oben \Go{or-f-FR2-112}{S. 112} betreffend die damalige Riemannsche Fläche \(\mathbf{F}_{120}\).}. Die \(x\) liefern, als Verhältnisgrößen gesetzt, die sogenannten „Formen \(\varphi\)“ der Fläche und sind durch eine homogene Relation vierten Grades:
\[\EqKey{or-eq-480-3}F(x_1, x_2, x_3)=0,\tag{3}\]
verbunden\Fn{Ausführliches über die Flächen des Geschlechts \(p=3\) findet man bei \Sp{Klein}, „Ges. Abh.“ III, 435 ff.}. Deuten wir die \(x_1\), \(x_2\), \(x_3\) als homogene Koordinaten in der Ebene, so liefert die Gleichung \Go{or-eq-480-3}{(3)} eine doppelpunktfreie Kurve vierten Grades, die der Kleinschen Gruppe entsprechend durch 168 Kollineationen in sich übergeführt wird\Fn{Es handelt sich hier um die sogenannte „Normalkurve der Formen \(\varphi\)“, die bei \(p=3\) dem vierten Grade angehört.}.

Es ist leicht zu sehen, \emph{daß die biquadratische Form \(F(x_1, x_2, x_3)\) eine absolute Invariante der Kleinschen Gruppe ist.} Den Erzeugenden \Go{or-eq-220-7}{(7)} \Go{or-f-FR2-82}{S. 82} der Modulgruppe entsprechend ist nämlich die Kleinsche Gruppe aus zwei Substitutionen \(S\) und \(T\) erzeugbar, die die Bedingungen befriedigen:
\[S^{7}=1,\quad T^{2}=1,\quad (S\cdot T)^{3}=1.\tag{4}\]
Bei Ausübung von \(S\) nimmt demnach \(F\) eine siebente Einheitswurzel \(\varepsilon\) als Faktor an, und ebenso tritt bei \(T\) der Faktor \(\pm 1\) auf. Da aber \(\pm\varepsilon\) eine dritte Einheitswurzel sein muß, so ist \(\varepsilon=1\), und es gilt das obere Vorzeichen, woraus die Behauptung hervorgeht.

\Head{\SecKey{2.1-s3}\HeadMark{2.1-h482}{§ 3. Darstellung der Kleinschen Gruppe in oktaedrischen Koordinaten}§ 3. Darstellung der Kleinschen Gruppe in oktaedrischen Koordinaten.}
In den Originalarbeiten Kleins ist zur Darstellung der ternären \(\mathfrak{G}_{168}\) ein in \Go{or-2.1-s5}{§ 5} näher zu untersuchendes symmetrisches Koordinatensystem zugrunde gelegt, das indessen die Adjunktion der siebenten Einheitswurzel \(\varepsilon=e^{\frac{2i\pi}{7}}\) nötig macht. Demgegenüber gelingt es bei Aufgabe der Symmetrie mit der quadratischen Irrationalität:
\[\varepsilon+\varepsilon^{2}+\varepsilon^{4}=\frac{-1+i\sqrt{7}}{2}\tag{1}\]
auszukommen, was vom algebraischen Standpunkt aus vorzuziehen ist. Die Unsymmetrie der hier zunächst befolgten Darstellung beruht auf der Bevorzugung einer der beiden Vierergruppen \Go{or-eq-476-10}{(10)}, \Go{or-eq-476-11}{(11)} \Go{or-f-FR2-187}{S. 187} bzw. einer der beiden zugehörigen Oktaedergruppe\Sic{48} \(\mathfrak{G}_{24}\). Das einzuführende Koordinatensystem soll entsprechend als ein „oktaedrisches“ bezeichnet werden.

\NFolio{FR2}{190}Die Oktaedergruppe besteht in ihrer projektiven Gestalt aus den Substitutionen, die die Figur des vollständigen Vierseits (vgl. \Go{or-fig-FR2_190.24}{Fig. 24}) in sich überführen\Fn{Vgl. „Autom. Funkt.“ I, 71.}. Die in der Figur stark ausgezogenen Geraden mögen, wie angedeutet, die Seiten des Koordinatendreiecks sein, und dem Punkte \(A\) mögen die Koordinaten \(x_1=1\), \(x_2=1\), \(x_3=1\) erteilt werden. Die \(\mathfrak{G}_{24}\) besteht dann einfach aus den 24 unimodularen ternären Substitutionen, bei denen die Quadrate \(x_1^{2}\), \(x_2^{2}\), \(x_3^{2}\) die sechs möglichen Permutationen erfahren. Der einzelnen Permutation gehören wegen der Forderung, daß die Determinante der Substitution gleich 1 sein soll, stets 4 Substitutionen zu.

\Figs{\OneFig{FR2_190.24}{24}}
Die biquadratische Form \(F(x_1, x_2, x_3)\) als absolute Invariante der \(\mathfrak{G}_{24}\) ist eine symmetrische ganze Funktion zweiten Grades der \(x_1^{2}\), \(x_2^{2}\), \(x_3^{2}\), so daß wir den Ansatz gewinnen:
\[\EqKey{or-eq-486-2}F(x_1, x_2, x_3)=a(x_1^{4}+x_2^{4}+x_3^{4})+b(x_2^{2}x_3^{2}+x_3^{2}x_1^{2}+x_1^{2}x_2^{2}).\tag{2}\]
Bevorzugen wir die andere der beiden Vierergruppen \Go{or-eq-476-10}{(10)} und \Go{or-eq-476-11}{(11)} \Go{or-f-FR2-187}{S. 187}, so gilt der entwickelte Ansatz unverändert. Wir wollen für die entsprechenden Koordinaten \(x_1'\), \(x_2'\), \(x_3'\) schreiben und haben für die biquadratische Form in ihnen den Ansatz:
\[\EqKey{or-eq-486-3}a'(x_1'^{4}+x_2'^{4}+x_3'^{4})+b'(x_2'^{2}x_3'^{2}+x_3'^{2}x_1'^{2}+x_1'^{2}x_2'^{2}).\tag{3}\]
Die den beiden Vierergruppen gemeinsame Substitution der Periode 2 sei die harmonische Perspektivität\Fn{Vgl. über harmonische Perspektivitäten \Go{or-f-FR2-166}{S. 166}.} der Achse \(x_1=0\) und des Poles \(x_2=x_3=0\). Dann ist das Koordinatendreieck des zweiten Systems \(x_1'\), \(x_2'\), \(x_3'\) im ersten durch die drei Geraden:
\[x_1=0,\quad x_2+x_3=0,\quad x_2-x_3=0\]
dargestellt. Nun ist aber die Spiegelung \(\omega'=-\overline{\omega}\), die die beiden Vierergruppen austauscht, eine symmetrische Umlegung der 168-blättrigen Fläche in sich. Es werden also die zu den \(x_1'\), \(x_2'\), \(x_3'\) konjugiert komplexen Werte \(\overline{x}_1'\), \(\overline{x}_2'\), \(\overline{x}_3'\) linear mit den \(x_1\), \(x_2\), \(x_3\) zusammenhängen, und \NFolio{FR2}{191}es wird der Übergang vom einen oktaedrischen Koordinatensystem \(x_1\), \(x_2\), \(x_3\) zum anderen \(x_1'\), \(x_2'\), \(x_3'\) durch eine Substitution der Gestalt:
\[\EqKey{or-eq-486-4}\overline{x}_1'=\alpha x_1,\quad \overline{x}_2'=\beta(x_2+x_3),\quad \overline{x}_3'=\gamma(x_2-x_3)\tag{4}\]
vermittelt werden. Dies ist aber eine Substitution der Periode 2, so daß \(\beta=\gamma\) gilt und also an Stelle von \Go{or-eq-486-4}{(4)} auch geschrieben werden kann:
\[\EqKey{or-eq-486-5}\sigma\overline{x}_1'=\theta x_1,\quad \sigma\overline{x}_2'=x_2+x_3,\quad \sigma\overline{x}_3'=x_2-x_3,\tag{5}\]
unter \(\sigma\) und \(\theta\) noch zu bestimmende Faktoren verstanden.

Wir haben nun die Forderung zu stellen, daß durch diese Substitution \Go{or-eq-486-5}{(5)} die Formen \Go{or-eq-486-2}{(2)} und \Go{or-eq-486-3}{(3)} zusammenhängen. Die durch:
\[\EqKey{or-eq-487-6}\overline{a}'(\overline{x}_1'^{4}+\overline{x}_2'^{4}+\overline{x}_3'^{4})+\overline{b}'(\overline{x}_2'^{2}\overline{x}_3'^{2}+\overline{x}_3'^{2}\overline{x}_1'^{2}+\overline{x}_1'^{2}\overline{x}_2'^{2})=0\tag{6}\]
dargestellte Kurve vierten Grades\Fn{Unter \(\overline{a'}\), \(\overline{b'}\) werden wieder die zu \(a'\), \(b'\) konjugiert komplexen Größen verstanden.} soll also durch \Go{or-eq-486-5}{(5)} in die Kurve \(F(x_1, x_2, x_3)=0\) übergehen. Man findet aber durch Ausübung der Substitution \Go{or-eq-486-5}{(5)} aus \Go{or-eq-487-6}{(6)}:
\[\EqKey{or-eq-487-7}\left\{\begin{aligned} \overline{a}'(\theta^{4}x_1^{4}+2x_2^{4}+2x_3^{4})&+\overline{b}'(x_2^{4}+x_3^{4})+2(6\overline{a}'-\overline{b}')x_2^{2}x_3^{2} \\ &+2\overline{b}'\theta^{2}(x_3^{2}x_1^{2}+x_1^{2}x_2^{2})=0. \end{aligned}\right.\tag{7}\]
Damit wir hier (bis auf einen konstanten Faktor) zur Form \(F(x_1, x_2, x_3)\) geführt werden, müssen die Gleichungen bestehen:
\[\EqKey{or-eq-487-8}\overline{a}'\theta^{4}=2\overline{a}'+\overline{b}',\quad 6\overline{a}'-\overline{b}'=\overline{b}'\theta^{2}.\tag{8}\]
Durch Elimination von \(\overline{a}'\) und \(\overline{b}'\) folgt für \(\theta\) die Gleichung:
\[\theta^{6}+\theta^{4}-2\theta^{2}-8=0.\tag{9}\]
Die reelle Lösung \(\theta^{2}=2\) dieser für \(\theta^{2}\) kubischen Gleichung ist unbrauchbar, da die Kleinsche Gruppe nicht nur aus reellen Kollineationen bestehen kann\Fn{Nach \Go{or-f-FR2-6}{S. 6} ff. kann eine Substitution der Periode 7 nicht ausschließlich \emph{reelle} rationale Invarianten haben.}. Welche von den beiden Lösungen:
\[\theta^{2}=\left(\frac{-1\pm i\sqrt{7}}{2}\right)^{2}\]
wir benutzen, ist gleichgültig, da ein Wechsel einfach auf eine Änderung der Auswahl der Vierergruppe \Go{or-eq-476-10}{(10)} bzw. \Go{or-eq-476-11}{(11)} \Go{or-f-FR2-187}{S. 187} hinausläuft. Wir setzen:
\[\EqKey{or-eq-487-10}\theta=\frac{-1+i\sqrt{7}}{2},\quad \overline{\theta}=\frac{-1-i\sqrt{7}}{2}\tag{10}\]
und schreiben \(\sigma\) in \Go{or-eq-486-5}{(5)} gleich \(\sqrt{2}\), damit die Substitution:
\[\EqKey{or-eq-487-11}\sqrt{2}\overline{x}_1'=\theta x_1,\quad \sqrt{2}\overline{x}_2'=x_2+x_3,\quad \sqrt{2}\overline{x}_3'=x_2-x_3\tag{11}\] \NFolio{FR2}{192}die Periode 2 erhält. Indem wir ferner \(a'=1\) setzen\Fn{Die biquadratische Form darf noch um einen konstanten Faktor geändert werden.}, folgen aus \Go{or-eq-487-8}{(8)} für \(a'\) und \(b'\) die Werte:
\[a'=1,\quad b'=3\overline{\theta}.\]
Die Gleichung \Go{or-eq-487-7}{(7)} geht dann über in:
\[(3\theta+2)(x_1^{4}+x_2^{4}+x_3^{4})-6(\theta-2)(x_2^{2}x_3^{2}+x_3^{2}x_1^{2}+x_1^{2}x_2^{2})=0.\]
Wir erklären nun die Form \(F(x_1, x_2, x_3)\) endgültig als die mit dem Faktor \(\frac{1}{16}(3\overline{\theta}+2)\) multiplizierte linke Seite dieser Gleichung:
\[\EqKey{or-eq-487-12}F(x_1, x_3\Sic{49}, x_3)=x_1^{4}+x_2^{4}+x_3^{4}+3\overline{\theta}(x_2^{2}x_3^{2}+x_3^{2}x_1^{2}+x_1^{2}x_2^{2}).\tag{12}\]

Zur Erzeugung der ternären \(\mathfrak{G}_{168}\) genügt es jetzt, der ausgewählten \(\mathfrak{G}_{24}\) irgend eine Substitution der zweiten \(\mathfrak{G}_{24}\) hinzuzufügen. Diese \(\mathfrak{G}_{24}\) entsteht aus der ersten durch Transformation mittels der kurz durch \(\overline{U}\) zu bezeichnenden Substitution \Go{or-eq-487-11}{(11)}. Die Substitutionen bezeichnen wir weiterhin kurz durch die in Klammern gesetzten Matrizen ihrer Koeffizienten. Diejenigen der bevorzugten \(\mathfrak{G}_{24}\) schreiben wir wie bisher unimodular, während sich die übrigen 144 Substitutionen am bequemsten „\emph{oktomodular}“, d. h. mit der Determinante 8 versehen, schreiben werden. Wir entnehmen der ersten \(\mathfrak{G}_{24}\) die drei Substitutionen:
\[V=\begin{pmatrix} 0, & 0, & 1 \\ 0, & -1, & 0 \\ 1, & 0, & 0 \end{pmatrix},\quad V'=\begin{pmatrix} -1, & 0, & 0 \\ 0, & -1, & 0 \\ 0, & 0, & 1 \end{pmatrix},\quad V''=\begin{pmatrix} 0, & 0, & -1 \\ 0, & -1, & 0 \\ -1, & 0, & 0 \end{pmatrix}\tag{13}\]
und bilden die der \(\mathfrak{G}_{168}\) angehörende Substitution:
\[S=V''\cdot(\overline{U}^{-1}\cdot V\cdot\overline{U})\cdot V'=\begin{pmatrix} -\theta, & -1, & 1 \\ \theta, & -1, & 1 \\ 0, & \overline{\theta}, & \overline{\theta} \end{pmatrix}.\tag{14}\]
Sie hat die Periode 7 und ihre Potenzen sind:
\[\EqKey{or-eq-488-15}\left\{\begin{aligned} S&=\begin{pmatrix} -\theta, & -1, & 1 \\ \theta, & -1, & 1 \\ 0, & \overline{\theta}, & \overline{\theta} \end{pmatrix},\quad S^{2}=\begin{pmatrix} \overline{\theta}, & 0, & \overline{\theta} \\ 1, & -\theta, & -1 \\ 1, & \theta, & -1 \end{pmatrix},\quad S^{3}=\begin{pmatrix} -1, & \theta, & -1 \\ 1, & \theta, & 1 \\ \overline{\theta}, & 0, & -\overline{\theta} \end{pmatrix}, \\ S^{4}&=\begin{pmatrix} -1, & 1, & \theta \\ \overline{\theta}, & \overline{\theta}, & 0 \\ -1, & 1, & -\theta \end{pmatrix},\quad S^{5}=\begin{pmatrix} \theta, & 1, & 1 \\ 0, & -\overline{\theta}, & \overline{\theta} \\ \theta, & -1, & -1 \end{pmatrix},\quad S^{6}=\begin{pmatrix} -\overline{\theta}, & \overline{\theta}, & 0 \\ -1, & -1, & \theta \\ 1, & 1, & \theta \end{pmatrix}. \end{aligned}\right.\tag{15}\]
\emph{Die Kleinsche Gruppe \(\mathfrak{G}_{168}\) setzt sich aus der \(\mathfrak{G}_{24}\) und den Potenzen von \(S\) nun einfach als Summe:}
\[\EqKey{or-eq-488-16}\mathfrak{G}_{168}=\mathfrak{G}_{24}+S\cdot\mathfrak{G}_{24}+S^{2}\cdot\mathfrak{G}_{24}+\cdots+S^{6}\cdot\mathfrak{G}_{24}\tag{16}\]
\emph{zusammen.}

Die Substitutionen der einzelnen Nebengruppe \(S^{\nu}\cdot\mathfrak{G}_{24}\) lassen sich leicht näher beschreiben. Man hat die Spalten der Matrix \(S^{\nu}\) auf alle sechs Arten zu permutieren. Dabei hat man, wenn es sich um eine gerade Permutation handelt, entweder keine oder zwei Spalten im Vorzeichen \NFolio{FR2}{193}zu ändern; handelt es sich indessen um eine ungerade Permutation, so ist entweder eine oder es sind alle drei Spalten im Vorzeichen zu ändern. Dies gibt in beiden Fällen vier Möglichkeiten. Die Periode der einzelnen Substitution hängt von der Invariante \(j\) ab, die bei unimodularer Schreibweise von der Summe und bei oktomodularer Schreibweise von der halben Summe der Diagonalglieder geliefert wird. Es treten folgende Invarianten auf:
\[j=-1, 0, 1, \theta, \overline{\theta},\tag{17}\]
denen die Perioden 2, 3, 4, 7, 7 entsprechen. Es gilt der leicht feststellbare Satz: \emph{In der einzelnen Nebengruppe \(S^{\nu}\cdot\mathfrak{G}_{24}\) sind stets zwei Substitutionen der Periode 2, acht der Periode 3, sechs der Periode 4 und endlich acht der Periode 7 enthalten.} Man hat beim Beweise nur zu beachten, wie sich bei den Spaltenpermutationen und Vorzeichenänderungen die Diagonalglieder der einzelnen Matrix ändern, und wiederholt von der Relation \(\theta+\overline{\theta}=-1\) Gebrauch zu machen. Unter Hinzunahme der Substitutionen der \(\mathfrak{G}_{24}\) finden sich \(9+6\cdot 2=21\) Substitutionen der Periode zwei, \(8+6\cdot 8=56\) Substitutionen der Periode drei, \(6+6\cdot 6=42\) solche der Periode vier und \(6\cdot 8\) von der Periode sieben. Wir sind damit auf die schon \Go{or-f-FR2-183}{S. 183} festgestellte Anzahl zurückgeführt.

Die Gruppeneigenschaft der 168 ternären Substitutionen kann man natürlich jetzt auch durch direkte Rechnung bestätigen. Man hat dabei nur immer von den Relationen:
\[\theta^{2}=-\theta-2,\quad \overline{\theta}^{2}=-\overline{\theta}-2,\quad \theta+\overline{\theta}=-1,\quad \theta\cdot\overline{\theta}=2\tag{18}\]
Gebrauch zu machen. Außerdem hat man, falls zwei Substitutionen aus Nebengruppen \Go{or-eq-488-16}{(16)} kombiniert werden, die neun Koeffizienten der entstehenden Substitution um den gemeinsamen Faktor 2 oder 4 zu kürzen, je nachdem diese Substitution wieder einer Nebengruppe oder der \(\mathfrak{G}_{24}\) angehört. Auch ist es ein Leichtes, die absolute Invarianz der biquadratischen Form \Go{or-eq-487-12}{(12)} zu bestätigen. Es ist hierbei hinreichend, wenn man die Prüfung mittels einer einzigen Substitution aus einer Nebengruppe vollzieht, da die Invarianz gegenüber der \(\mathfrak{G}_{24}\) zutage liegt.

Wir merken endlich noch den Satz an: \emph{Die Kleinsche Gruppe ist aus den beiden Substitutionen:}
\[\EqKey{or-eq-491-19}S=\begin{pmatrix} -\theta, & -1, & 1 \\ \theta, & -1, & 1 \\ 0, & \overline{\theta}, & \overline{\theta} \end{pmatrix},\quad T=\begin{pmatrix} -1, & 0, & 0 \\ 0, & -1, & 0 \\ 0, & 0, & 1 \end{pmatrix}\tag{19}\]
\emph{der Perioden 7 und 2 erzeugbar}\Fn{Wir bezeichnen diese erzeugenden Substitutionen durch dieselben Symbole wie die erzeugenden Substitutionen der Modulgruppe. Doch soll damit nicht behauptet sein, daß die Substitutionen \Go{or-eq-491-19}{(19)} die Wirkung der Substitutionen \Go{or-eq-469-3}{(3)} \Go{or-f-FR2-183}{S. 183} auf die Modulformen \Go{or-eq-479-2}{(2)} \Go{or-f-FR2-188}{S. 188} darstellen.}. Da nämlich \(S\cdot T\) die Periode 3 hat, so erzeugen \(S\) und \(T\) einen Teiler der Ordnung \(42\cdot\nu\). Es gibt aber in \NFolio{FR2}{194}der \(\mathfrak{G}_{168}\) weder Teiler \(\mathfrak{G}_{84}\) noch Teiler \(\mathfrak{G}_{42}\). Ein Teiler \(\mathfrak{G}_{84}\) wäre nämlich, da er kein Normalteiler ist, sein eigener Normalisator, so daß man zwei konjugierte Teiler \(\mathfrak{G}_{84}\), \(\mathfrak{G}_{84}'\) hätte. Da ihr Durchschnitt ein Normalteiler, also die \(\mathfrak{G}_{1}\) ist, so haben die beiden Teiler \(\mathfrak{G}_{84}\), \(\mathfrak{G}_{84}'\) nur die identische Substitution gemeinsam. Nach dem Sylowschen Satze enthalten die \(\mathfrak{G}_{84}\), \(\mathfrak{G}_{84}'\) zyklische Teiler \(\mathfrak{G}_{2}\). Es müßten sich also die 21 konjugierten zyklischen \(\mathfrak{G}_{2}\) in gleicher Anzahl auf die beiden Gruppen \(\mathfrak{G}_{84}\), \(\mathfrak{G}_{84}'\) verteilen, was ein Widerspruch ist. Ebenso zeigt man, daß keine Teiler \(\mathfrak{G}_{42}\) auftreten.

\Head{\SecKey{2.1-s4}\HeadMark{2.1-h492}{§ 4. Geometrische Sätze über die Kollineationsgruppe G\_(168)}§ 4. Geometrische Sätze über die Kollineationsgruppe \(\mathfrak{G}_{168}\).}
Der einzelne Punkt \((x_1, x_2, x_3)\) ist im allgemeinen einer unter 168 verschiedenen bezüglich der Kollineationsgruppe \(\mathfrak{G}_{168}\) äquivalenten Punkten. Eine Herabminderung dieser Anzahl tritt indessen für die Pole der Kollineationen ein, wie jetzt unter besonderer Berücksichtigung der durch Nullsetzen der biquadratischen Form \(F(x_1, x_2, x_3)\) dargestellten Kurve vierten Grades darzulegen ist. Abgekürzt möge diese Kurve weiterhin durch das Symbol \(\mathbf{F}\) bezeichnet werden.

Die 21 konjugierten Substitutionen der Periode 2 bedeuten \emph{„harmonische Perspektivitäten“}. Ihre Pole bilden ein System von 21 nur unter sich äquivalenten Punkten, die nicht auf der Kurve \(\mathbf{F}\) liegen. Einer unter diesen Punkten, nämlich der Pol der Substitution \(T\), ist \((0, 0, 1)\); aus ihm stellt man die übrigen leicht durch die Substitutionen der \(\mathfrak{G}_{168}\) her. Unter diesen Punkten sind neun reell; es handelt sich um die Kreuzungspunkte \emph{zweier} Geraden in \Go{or-fig-FR2_190.24}{Fig. 24} (\Go{or-f-FR2-190}{S. 190}) und um die drei Ecken des Koordinatendreiecks. Die 21 Perspektivitätsachsen, zu denen als reell die neun Geraden von \Go{or-fig-FR2_190.24}{Fig. 24} gehören, sind durch Nullsetzen der folgenden 21 linearen Formen \(p(x_1, x_2, x_3)\) dargestellt:
\[\EqKey{or-eq-494-1}\left\{\begin{aligned} p_0&=2x_1, & p_7&=2x_2, & p_{14}&=2x_3, \\ p_1&=-\theta x_1-x_2+x_3, & p_8&=\theta x_1-x_2+x_3, & p_{15}&=+\overline{\theta}x_2+\overline{\theta}x_3, \\ p_2&=\overline{\theta}x_1+\overline{\theta}x_3, & p_9&=x_1-\theta x_2-x_3, & p_{16}&=+x_1+\theta x_2-x_3, \\ p_3&=-x_1+\theta x_2-x_3, & p_{10}&=x_1+\theta x_2+x_3, & p_{17}&=+\overline{\theta}x_1-\overline{\theta}x_3, \\ p_4&=-x_1+x_2+\theta x_3, & p_{11}&=\overline{\theta}x_1+\overline{\theta}x_2, & p_{18}&=-x_1+x_2-\theta x_3, \\ p_5&=\theta x_1+x_2+x_3, & p_{12}&=-\overline{\theta}x_2+\overline{\theta}x_3, & p_{19}&=+\theta x_1-x_2-x_3, \\ p_6&=-\overline{\theta}x_1+\overline{\theta}x_2, & p_{13}&=-x_1-x_2+\theta x_3, & p_{20}&=+x_1+x_2+\theta x_3, \end{aligned}\right.\tag{1}\]
wie man leicht aus \Go{or-eq-488-15}{(15)} \Go{or-f-FR2-192}{S. 192} folgert. Mit Rücksicht auf spätere Anwendungen stellen wir fest, daß sich gegenüber der Substitution \(S\) je die sieben untereinander angeordneten Formen \(p\) zyklisch permutieren:
\[\left\{\begin{gathered} p_0'=p_1,\quad p_1'=p_2,\quad \cdots,\quad p_6'=p_0,\quad p_7'=p_8,\quad p_8'=p_9,\quad \cdots \\ \cdots,\quad p_{20}'=p_{14}, \end{gathered}\right.\tag{S}\] \NFolio{FR2}{195}während die Wirkung der zweiten erzeugenden Substitution \(T\) die folgende ist:
\[\left\{\begin{aligned} &p_0'=-p_0,\quad p_1'=p_5,\quad p_2'=-p_{17},\quad p_3'=p_9,\quad p_4'=-p_{18}, \\ &p_5'=p_1,\quad p_6'=-p_6,\quad p_7'=-p_7,\quad p_8'=-p_{19},\quad p_9'=p_3, \\ &p_{10}'=-p_{16},\quad p_{11}'=-p_{11},\quad p_{12}'=p_{15},\quad p_{13}'=p_{20},\quad p_{14}\Sic{50}=p_{14}, \\ &p_{15}'=p_{12},\quad p_{16}'=-p_{10},\quad p_{17}'=-p_2,\quad p_{18}'=-p_4, \\ &p_{19}'=-p_8,\quad p_{20}'=p_{13}. \end{aligned}\right.\tag{T}\]

Die Kurve vierten Grades \(\mathbf{F}\) wird durch die 21 Achsen in 84 Punkten geschnitten, die nur unter sich äquivalent sind. Die vier Schnittpunkte der einzelnen Achse werden durch die Substitutionen derjenigen Dieder-\(\mathfrak{G}_{8}\) untereinander ausgetauscht, die zur fraglichen Perspektivität als Normalisator gehört. \Sp{Klein} erkannte in jenen 84 Punkten sofort die sogenannten \emph{„sextaktischen Punkte“} der Kurve \(\mathbf{F}\), d. h. diejenigen Punkte, in denen die Kurve von einem Kegelschnitt sechspunktig berührt wird. \Sp{Cayley} zeigte\Fn{In den „Philosophical Transactions“, Bd. 155, S. 545 (1854\Sic{51}).}, daß eine doppelpunktfreie Kurve \(n^{\text{ten}}\) Grades \(3n(4n-9)\) sextaktische Punkte hat, im Falle \(n=4\) also 84. Auf der 168-blätterigen Riemannschen Fläche über der \(J\)-Ebene handelt es sich einfach um die 84 zweiblättrigen Verzweigungspunkte. Der fragliche Charakter der 84 Punkte wird unmittelbar anschaulich an dem reellen Zuge, den die Kurve vierten Grades bei dem in \Go{or-2.1-s5}{§ 5} zu erklärenden Koordinatensysteme erhält. Hier werden drei Perspektivitätsachsen reell und stellen Symmetrielinien der Kurve dar (vgl. \Go{or-fig-FR2_198.25}{Fig. 25}, \Go{or-f-FR2-198}{S. 198}), deren einzelne die Kurve in zwei reellen Punkten schneidet. Ein Kegelschnitt, der die Kurve \(\mathbf{F}\) in einem dieser Punkte mindestens fünfpunktig schneidet, ist eindeutig bestimmt. Er hat also die fragliche Achse gleichfalls zur Symmetrielinie und schneidet somit die Kurve \(\mathbf{F}\) in einer \emph{geraden} Anzahl von Punkten, hier also in sechs Punkten.

Als Beispiel eines unter den 28 konjugierten Teilern \(\mathfrak{G}_{3}\) nehmen wir den aus der Substitution:
\[\EqKey{or-eq-496-2}x_1'=x_2,\quad x_2'=x_3,\quad x_3'=x_1\tag{2}\]
zu erzeugenden. Der eine Pol \((1, 1, 1)\) liefert ein System von 28 nur unter sich äquivalenten Punkten, die nicht auf der Kurve \(\mathbf{F}\) liegen. Dagegen liegen die beiden anderen Pole:
\[(1, \varrho, \varrho^{2}),\quad (1, \varrho^{2}, \varrho),\quad \varrho=e^{\frac{2i\pi}{3}}\tag{3}\]
auf der Kurve \(\mathbf{F}\) und liefern ein System von 56 nur unter sich äquivalenten Punkten. Es handelt sich hier um die 56 dreiblättrigen Verzweigungspunkte der Riemannschen Fläche über der \(J\)-Ebene oder in kurventheoretischer Sprechweise um \emph{die 56 Berührungspunkte der} \NFolio{FR2}{196}\emph{28 Doppeltangenten} der Kurve vierten Grades \(\mathbf{F}\). Der Beweis folgt einfach durch Angabe der zur Substitution \Go{or-eq-496-2}{(2)} gehörenden Doppeltangente:
\[\EqKey{or-eq-496-4}x_1+x_2+x_3=0.\tag{4}\]
Mittels der Substitutionen der \(\mathfrak{G}_{168}\) stellt man aus \Go{or-eq-496-4}{(4)} ohne Mühe die 27 übrigen Doppeltangenten her. Die Lage der vier reellen unter ihnen wird man in \Go{or-fig-FR2_190.24}{Fig. 24} (\Go{or-f-FR2-190}{S. 190}) leicht nachtragen.

Es bleiben jetzt auf der Kurve \(\mathbf{F}\) als besondere Punkte nur noch die 24, die den siebenblättrigen Verzweigungspunkten der Riemannschen Fläche entsprechen. Nun hat die Kurve vierten Grades \(\mathbf{F}\) im System ihrer 24 Wendepunkte, die durch Nullsetzen ihrer Hesseschen Form\Fn{Die Erklärung der Hesseschen Form ist in \GoV{I}{or-f-FR1-152}{I, 152} durch Formel (21) gegeben. Jedoch ist bei der Berechnung der rechten Seite der obigen Gleichung \Go{or-eq-497-5}{(5)} gegenüber jener Erklärung ein überflüssiger numerischer Faktor fortgelassen.}:
\[\EqKey{or-eq-497-5}\left\{\begin{aligned} \Phi(x_1, x_2, x_3)=2(x_1^{6}+x_2^{6}+x_3^{6})&-5\overline{\theta}(x_1^{4}x_2^{2}+x_1^{2}x_2^{4}+x_2^{4}x_3^{2} \\ &+x_2^{2}x_3^{4}+x_3^{4}x_1^{2}+x_3^{2}x_1^{4})+4(\overline{\theta}-5)\Sic{52}x_1^{2}x_2^{2}x_3^{2} \end{aligned}\right.\tag{5}\]
ausgeschnitten werden, ein invariantes System von 24 Punkten. Da wir auf der Kurve \(\mathbf{F}\) nur ein solches System von 24 Punkten antrafen, so entsprechen den 24 siebenblättrigen Verzweigungspunkten der Riemannschen Fläche \emph{die 24 Wendepunkte der Kurve} \(\mathbf{F}\). Wir kommen auf die 24 Wendetangenten sogleich ausführlicher zurück\Fn{Man vgl. hier überall die Originalarbeit von \Sp{Klein}, „Ges. Abh.“ III, 90 ff.}.

Als nicht auf der Kurve \(\mathbf{F}\) gelegen sind jetzt nur noch die 42 Pole der 21 zyklischen Teiler \(\mathfrak{G}_{4}\) zu nennen, die zu je zwei auf den 21 Perspektivitätsachsen liegen und zusammen mit den 21 Perspektivitätszentren die gesamten Pole der \(\mathfrak{G}_{4}\) liefern. Als Beispiele für dieses letzte System zu 42 nur unter sich äquivalenten Punkten nennen wir die beiden Pole:
\[(e^{\frac{\pi i}{4}}, e^{-\frac{\pi i}{4}}, 0),\quad (e^{-\frac{\pi i}{4}}, e^{\frac{\pi i}{4}}, 0)\tag{6}\]
der aus der Substitution:
\[x_1'=-x_2,\quad x_2'=x_1,\quad x_3'=x_3\tag{7}\]
zu erzeugenden zyklischen Gruppe \(\mathfrak{G}_{4}\). Wir folgern aus diesen Angaben den später zu benutzenden Satz, \emph{daß die 42 fraglichen Pole der \(\mathfrak{G}_{4}\) auf der Kurve sechsten Grades liegen}, die durch Nullsetzen der Hesseschen Form \Go{or-eq-497-5}{(5)} geliefert wird.

\Head{\SecKey{2.1-s5}\HeadMark{2.1-h499}{§ 5. Darstellung der Kleinschen Gruppe in Wendedreieckskoordinaten}§ 5. Darstellung der Kleinschen Gruppe in Wendedreieckskoordinaten.}
An die 24 Wendepunkte der Kurve \(\mathbf{F}\) hat \Sp{Klein} eine Betrachtung angeschlossen, die zu der von ihm benutzten Darstellung der \(\mathfrak{G}_{168}\) führt: Die einzelne Wendetangente schneidet die Kurve \(\mathbf{F}\) neben dem Wendepunkt noch in \emph{einem} vierten Punkte. Alle 24 Wendetangenten liefern in diesen 24 vierten Schnittpunkten ein System nur miteinander äquivalenter \NFolio{FR2}{197}Punkte, die, wie wir wissen, nur wieder die 24 Wendepunkte selbst sein können: \emph{Der vierte Schnittpunkt einer Wendetangente mit der Kurve} \(\mathbf{F}\) \emph{ist demnach stets wieder ein Wendepunkt.} Man reihe nun an eine erste Wendetangente in ihrem vierten Schnittpunkte mit \(\mathbf{F}\) die zugehörige Tangente als zweite Wendetangente, in derem vierten\Sic{53} Schnittpunkt die dritte Wendetangente usw. Die so entstehende Kette von Wendetangenten muß sich nach einer Gliederanzahl, die ein Teiler von 24 ist, schließen. Man beachte nun, daß der erste Wendepunkt Pol eines zyklischen Teilers \(\mathfrak{G}_{7}\) ist, dessen Substitutionen die Wendetangente, mithin den zweiten Wendepunkt, und damit überhaupt die ganze Kette in sich überführen. Aber die \(\mathfrak{G}_{7}\) hat \emph{drei} Pole. Es ergibt sich der Satz: \emph{Die Gliederanzahl der einzelnen Kette der Wendetangenten ist drei, so daß sich die 24 Wendetangenten in acht sogenannte „Wendedreiecke“ anordnen.}

Wir legen nun etwa das zu unserer Substitution \(S\) gehörende Dreieck für ein neues Koordinatensystem \(z_1\), \(z_2\), \(z_3\) zugrunde. Dann erscheint die Substitution \(S\) in der Normalgestalt \Go{or-eq-34-11}{(11)} \Go{or-f-FR2-11}{S. 11}, wo die Multiplikatoren \(\mu\) siebente Wurzeln der Einheit sein müssen (vgl. \Go{or-f-FR2-13}{S. 13}). Die „charakteristische Gleichung“ \Go{or-eq-22-3}{(3)} \Go{or-f-FR2-5}{S. 5} der Substitution \(S\) ist:
\[\mu^{3}-\overline{\theta}\mu^{2}+\theta\mu-1=0.\tag{1}\]
Sie hat die drei Lösungen:
\[\mu_1=\varepsilon^{3},\quad \mu_2=\varepsilon^{5},\quad \mu_3=\varepsilon^{6},\quad \varepsilon=e^{\frac{2i\pi}{7}},\tag{2}\]
wo die Exponenten von \(\varepsilon\) die drei quadratischen Nichtreste von 7 sind. Die Substitution \(S\) hat also die Gestalt:
\[\EqKey{or-eq-501-3}z_1'=\varepsilon^{3}z_1,\quad z_2'=\varepsilon^{5}z_2,\quad z_3'=\varepsilon^{6}z_3.\tag{3}\]

Im Normalisator \(\mathfrak{G}_{21}\) der \(\mathfrak{G}_{7}\) sind Substitutionen der Periode 3 enthalten, die die drei Seiten des ausgewählten Wendedreiecks zyklisch permutieren. Man wähle die \(z\) so, daß eine dieser Permutationen durch:
\[\EqKey{or-eq-502-4}z_1'=z_2,\quad z_2'=z_3,\quad z_3'=z_1\tag{4}\]
gegeben ist\Fn{Durch Auswahl des Koordinatendreiecks sind die Koordinaten \(z\) selbst erst bis auf konstante Faktoren bestimmt.}. Aus \Go{or-eq-501-3}{(3)} und \Go{or-eq-502-4}{(4)} erzeugt man sodann den fraglichen Teiler \(\mathfrak{G}_{21}\). Das von \Sp{Klein} benutzte Koordinatensystem ist also dadurch charakterisiert, \emph{daß bei ihm einem der acht konjugierten Teiler \(\mathfrak{G}_{21}\) eine bevorzugte Stellung eingeräumt ist.} Man hat nur \emph{ein} System von acht konjugierten Teilern \(\mathfrak{G}_{21}\), während man zwei Systeme von je sieben konjugierten oktaedrischen Teilern \(\mathfrak{G}_{24}\) hat, die bei der symmetrischen Umformung \(\overline{U}\) ineinander übergehen. \emph{Bei der Darstellung der Kleinschen Gruppe in „Wendedreieckskoordinaten“ ist demnach zwar die Symmetrie gewahrt, aber dies geht auf Kosten der Adjunktion der siebenten Einheitswurzel \(\varepsilon\), während bei der oben befolgten Darstellung die quadratische Irrationalität \(\theta\) ausreichend war.} Auch hat man bei Benutzung der \NFolio{FR2}{198}oktaedrischen Koordinaten den Vorteil, daß 24 Substitutionen der \(\mathfrak{G}_{168}\) reell und besonders einfach ausfallen.

Die einzigen Ausdrücke vierten Grades der Koordinaten \(z\), die gegenüber der Substitution \Go{or-eq-501-3}{(3)} absolut invariant sind, sind \(z_1^{3}z_2\), \(z_2^{3}z_3\), \(z_3^{3}z_1\). \emph{Die invariante Form vierten Grades der \(\mathfrak{G}_{168}\) hat demnach, da sie auch bei der Substitution} \Go{or-eq-502-4}{(4)} \emph{in sich übergehen muß, in den Wendedreieckskoordinaten die Gestalt:}
\[\EqKey{or-eq-503-5}\boldsymbol{F}(z_1, z_2, z_3)=z_1^{3}z_2+z_2^{3}z_3+z_3^{3}z_1,\tag{5}\]
\emph{woraus man für die zugehörige Hessesche Form sechsten Grades} (nach Fortlassung des Faktors 54) \emph{findet:}
\[\EqKey{or-eq-503-6}\boldsymbol{\Phi}(z_1, z_2, z_3)=5z_1^{2}z_2^{2}z_3^{2}-z_1z_2^{5}-z_2z_3^{5}-z_3z_1^{5}.\tag{6}\]
Die Rationalität der Koeffizienten in \Go{or-eq-503-5}{(5)} und \Go{or-eq-503-6}{(6)} stellt natürlich einen Vorteil der Wendedreieckskoordinaten dar.

Die Kurve \(\boldsymbol{F}(z_1, z_2, z_3)=0\) hat einen geschlossenen reellen Zug, den \Sp{Klein} in seiner Originalarbeit nur erst schematisch skizzierte. Später ist diese reelle Kurve von \Sp{Haskell} in seiner Dissertation\Fn{„Über die zur Kurve \(\lambda^{3}\mu+\mu^{3}\nu+\nu^{3}\lambda=0\) im projektiven Sinne gehörige mehrfache Überdeckung der Ebene“, Göttingen 1889.} genau untersucht und in der sich ergebenden Gestalt von \Sp{Klein} in „Ges. Abh.“ III, 134 aufgenommen. \Go{or-fig-FR2_198.25}{Fig. 25} gibt den fraglichen Kurvenzug wieder. Man bemerkt drei reelle Perspektivitätsachsen, die auf der Kurve die sechs reellen sextaktischen Punkte ausschneiden. Ferner hat man drei reelle Doppeltangenten mit reellen Berührungspunkten (sechs Punkte \(b\)). Endlich erblickt man sechs reelle Wendepunkte \(c\) und zwei reelle Wendedreiecke, von denen das stark ausgezogene das Koordinatendreieck ist\Fn{\Sp{Klein} hat diese Verhältnisse in anschaulicher Weise dadurch verständlich gemacht, daß er den \Go{or-f-FR2-186}{S. 186} ff. beschriebenen \textbf{DB} der Hauptkongruenzgruppe siebenter Stufe \(\mathfrak{H}_{7}\) durch Zusammenbiegung aufeinander bezogener Randkurven zu einer im Raume gelegenen geschlossenen Fläche umwandelt, die dann eine „regulär-symmetrische“ Einteilung in \(2\cdot 168\) Dreiecke trägt. Die Dreiecksseiten setzen sich dabei zu 28 geschlossenen Symmetrielinien der Fläche zusammen, von denen eine bei den ausgewählten Koordinaten den reellen Kurvenzug der \Go{or-fig-FR2_198.25}{Fig. 25} liefert. Die Abfolge der Eckpunkte der regulären Teilung auf der Symmetrielinie ist dabei in der Tat dieselbe wie die der Punkte \(a\), \(b\), \(c\) in \Go{or-fig-FR2_198.25}{Fig. 25}. Man findet das Nähere in „Ges. Abh.“ III, 129.}.

\Figs{\OneFig{FR2_198.25}{25}}
Die reelle Kurve geht durch sechs eine Diedergruppe \(\mathfrak{G}_{6}\) bildende Substitutionen in sich über. Die in der \(\mathfrak{G}_{6}\) enthaltene zyklische \(\mathfrak{G}_{3}\) wird \NFolio{FR2}{199}aus der Substitution \Go{or-eq-502-4}{(4)} erzeugt, die kurz durch \(U\) bezeichnet werden möge. Die drei noch hinzutretenden harmonischen Perspektivitäten, von denen wir eine mit \(T'\) bezeichnen wollen, sind dann sehr leicht feststellbar. Wir bemerken zunächst, daß entsprechend der Struktur der Dieder-\(\mathfrak{G}_{6}\) die Gleichung \(T'\cdot U=U^{2}\cdot T'\) gilt. Sie liefert für die Substitution \(T'\) den Ansatz:
\[\begin{aligned} z_1'&=\alpha z_1+\beta z_2+\gamma z_3, \\ z_2'&=\beta z_1+\gamma z_2+\alpha z_3, \\ z_3'&=\gamma z_1+\alpha z_2+\beta z_3. \end{aligned}\]
Die Bedeutung der Koeffizienten ist einfach die, daß \((\alpha, \beta, \gamma)\) einer der drei von den Ecken des Koordinatendreiecks verschiedenen reellen Wendepunkte ist. Wir können ihn beliebig unter diesen Punkten wählen, womit dann \(T'\) unter den drei reellen Perspektivitäten eindeutig bestimmt ist. Nun zeigt eine ganz kurze Rechnung, daß der reelle Punkt:
\[(\varepsilon-\varepsilon^{6}, \quad \varepsilon^{2}-\varepsilon^{5}, \quad \varepsilon^{4}-\varepsilon^{3})\]
die beiden Formen \Go{or-eq-503-5}{(5)} und \Go{or-eq-503-6}{(6)} verschwinden läßt und also einen der fraglichen Wendepunkte liefert. Wir haben also für \(T'\) den weiteren Ansatz:
\[\begin{aligned} \sigma z_1'&=(\varepsilon-\varepsilon^{6})z_1+(\varepsilon^{2}-\varepsilon^{5})z_2+(\varepsilon^{4}-\varepsilon^{3})z_3, \\ \sigma z_2'&=(\varepsilon^{2}-\varepsilon^{5})z_1+(\varepsilon^{4}-\varepsilon^{3})z_2+(\varepsilon-\varepsilon^{6})z_3, \\ \sigma z_3'&=(\varepsilon^{4}-\varepsilon^{3})z_1+(\varepsilon-\varepsilon^{6})z_2+(\varepsilon^{2}-\varepsilon^{5})z_3. \end{aligned}\]
Eine ternäre Substitution der Periode 2 hat aber bei unimodularer Schreibweise die Invariante \(j=-1\). Es gilt demnach:
\[-\sigma=(\varepsilon-\varepsilon^{6})+(\varepsilon^{4}-\varepsilon^{3})+(\varepsilon^{2}-\varepsilon^{5})=i\sqrt{7},\]
so daß die Substitution \(T'\) die Gestalt hat:
\[\left\{\begin{aligned} -i\sqrt{7}z_1'&=(\varepsilon-\varepsilon^{6})z_1+(\varepsilon^{2}-\varepsilon^{5})z_2+(\varepsilon^{4}-\varepsilon^{3})z_3, \\ -i\sqrt{7}z_2'&=(\varepsilon^{2}-\varepsilon^{5})z_1+(\varepsilon^{4}-\varepsilon^{3})z_2+(\varepsilon-\varepsilon^{6})z_3, \\ -i\sqrt{7}z_3'&=(\varepsilon^{4}-\varepsilon^{3})z_1+(\varepsilon-\varepsilon^{6})z_2+(\varepsilon^{2}-\varepsilon^{5})z_3. \end{aligned}\right.\tag{$T'$}\]
\emph{Aus \(T'\) und der unter} \Go{or-eq-501-3}{(3)} \emph{gegebenen Substitution \(S\) wird die Kleinsche Gruppe unter Zugrundelegung von Wendedreieckskoordinaten erzeugt}\Fn{Man zeigt nämlich sofort, daß \(T'\cdot S\) die Invariante \(j=0\) und also die Periode 3 hat. Die jetzt erhaltenen Substitutionen \(S\), \(T'\) entsprechen genau den Erzeugenden \Go{or-eq-115-1}{(1)} \Go{or-f-FR2-42}{S. 42} der Ikosaedergruppe. Auch in „Modulfunkt.“ I, 704 ff. werden die ternären \(z\)-Substitutionen \(S\) und \(T'\) benutzt. Nur sind die Koordinaten dort \(z_1\), \(z_4\), \(z_2\) (statt hier \(z_1\), \(z_2\), \(z_3\)) genannt, und die hier mit \(S\) bezeichnete Substitution entspricht der Substitution \(\omega'=\omega-1\) der Modulgruppe und ist also zu der dort mit \(S\) bezeichneten Substitution invers.}. Der direkte Nachweis der Invarianz von \(\boldsymbol{F}(z_1, z_2, z_3)\) gegenüber \(T'\) ist etwas umständlicher zu führen als mit oktaedrischen Koordinaten.

\NFolio{FR2}{200}Die Darstellung der gesamten \(\mathfrak{G}_{168}\) in Wendedreieckskoordinaten führt zu einem Bildungsgesetz, das der \Go{or-f-FR2-42}{S. 42} geleisteten Darstellung der Ikosaedergruppe genau entspricht. An die 7 Substitutionen:
\[S^{\varkappa}=\begin{pmatrix} \varepsilon^{3\varkappa}, & 0, & 0 \\ 0, & \varepsilon^{5\varkappa}, & 0 \\ 0, & 0, & \varepsilon^{6\varkappa} \end{pmatrix},\quad \varkappa=0, 1, \cdots, 6,\tag{7}\]
reihen sich zunächst die weiteren 49 Substitutionen \(S^{\varkappa}\cdot T'\cdot S^{\lambda}\), d. h. ausführlich geschrieben:
\[\EqKey{or-eq-507-8}\left\{\begin{aligned} -i\sqrt{7}z_1'&=\varepsilon^{3\varkappa+3\lambda}(\varepsilon-\varepsilon^{6})z_1+\varepsilon^{3\varkappa+5\lambda}(\varepsilon^{2}-\varepsilon^{5})z_2+\varepsilon^{3\varkappa+6\lambda}(\varepsilon^{4}-\varepsilon^{3})z_3, \\ -i\sqrt{7}z_2'&=\varepsilon^{5\varkappa+3\lambda}(\varepsilon^{2}-\varepsilon^{5})z_1+\varepsilon^{5\varkappa+5\lambda}(\varepsilon^{4}-\varepsilon^{3})z_2+\varepsilon^{5\varkappa+6\lambda}(\varepsilon-\varepsilon^{6})z_3, \\ -i\sqrt{7}z_3'&=\varepsilon^{6\varkappa+3\lambda}(\varepsilon^{4}-\varepsilon^{3})z_1+\varepsilon^{6\varkappa+5\lambda}(\varepsilon-\varepsilon^{6})z_2+\varepsilon^{6\varkappa+6\lambda}(\varepsilon^{2}-\varepsilon^{5})z_3, \end{aligned}\right.\tag{8}\]
wo \(\varkappa\) und \(\lambda\) die Zahlen 0, 1, 2, \(\cdots\), 6 durchlaufen. Der Rest besteht aus den \(2\cdot 56\) ähnlich gebauten Substitutionen:
\[U^{\mu}\cdot S^{\varkappa},\quad U^{\mu}\cdot S^{\varkappa}\cdot T'\cdot S^{\lambda},\quad \mu=1, 2,\tag{9}\]
wo \(U\) die zyklische Permutation \Go{or-eq-502-4}{(4)} der \(z\) ist.

Die Transformationsformeln des einen der beiden Koordinatensysteme in das andere stellt man in der Art auf, daß man zunächst nach \Go{or-f-FR2-4}{S. 4} ff. die Pole \((x_1, x_2, x_3)\) der durch \Go{or-eq-491-19}{(19)} \Go{or-f-FR2-193}{S. 193} gegebenen Substitution \(S\) berechnet. Man findet die drei Punkte:
\[(\varepsilon^{5}, -1-\varepsilon-\varepsilon^{2}, \varepsilon+\varepsilon^{6}),\quad (\varepsilon^{6}, -1-\varepsilon^{4}-\varepsilon, \varepsilon^{4}+\varepsilon^{3}),\quad (\varepsilon^{3}, -1-\varepsilon^{2}-\varepsilon^{4}, \varepsilon^{2}+\varepsilon^{5}).\]
Zwei dieser Tripel können auch durch diejenigen ersetzt werden, die aus dem dritten durch zyklische Vertauschungen der \(x\) hervorgehen. Die Gleichungen der Seiten des zugehörigen Poldreiecks sind daraufhin sofort angebbar. Die \(z_1\), \(z_2\), \(z_3\) sind dann so anzusetzen, daß der zyklischen Permutation der \(x\) die der \(z\) entspricht und die Substitution \(S\) in den \(z\) die Gestalt \Go{or-eq-501-3}{(3)} annimmt: \emph{Dem Zusammenhange zwischen den oktaedrischen Koordinaten \(x_1\), \(x_2\), \(x_3\) und den Wendedreieckskoordinaten \(z_1\), \(z_2\), \(z_3\) kann man die Gestalt geben:}
\[\EqKey{or-eq-508-10}\left\{\begin{aligned} z_1&=+x_1-(\varepsilon^{3}+\varepsilon^{4}+\varepsilon^{5})x_2+(\varepsilon^{4}+\varepsilon^{6})x_3, \\ z_2&=+(\varepsilon^{4}+\varepsilon^{6})x_1+x_2-(\varepsilon^{3}+\varepsilon^{4}+\varepsilon^{5})x_3, \\ z_3&=-(\varepsilon^{3}+\varepsilon^{4}+\varepsilon^{5})x_1+(\varepsilon^{4}+\varepsilon^{6})x_2+x_3. \end{aligned}\right.\tag{10}\]
Man zeigt ohne Mühe, daß sich die unter \Go{or-eq-491-19}{(19)} \Go{or-f-FR2-193}{S. 193} gegebene Substitution \(T\) auf die Koordinaten \(z\) in die aus \Go{or-eq-507-8}{(8)} zu entnehmende Substitution \(S^{3}\cdot T'\cdot S^{4}\) umrechnet. Aus der Gestalt der Substitution \(S^{3}\cdot T'\cdot S^{4}\) folgt nämlich leicht:
\[z_1'+z_1=(\varepsilon^{4}+\varepsilon^{6})(z_3'+z_3),\quad z_2'+z_2=-(\varepsilon^{3}+\varepsilon^{4}+\varepsilon^{5})(z_3'+z_3),\]
sowie weiter unter Benutzung der Substitution \Go{or-eq-508-10}{(10)}:
\[z_3'+z_3=2x_3,\quad z_1'+z_1=2x_3(\varepsilon^{4}+\varepsilon^{6}),\quad z_2'+z_2=-2x_3(\varepsilon^{3}+\varepsilon^{4}+\varepsilon^{5}).\] \NFolio{FR2}{201}Aus \Go{or-eq-508-10}{(10)} folgt somit für die der Substitution \(S^{3}\cdot T'\cdot S^{4}\) entsprechende Substitution der \(x\):
\[\begin{aligned} (x_1'+x_1)-(\varepsilon^{3}+\varepsilon^{4}+\varepsilon^{5})(x_2'+x_2)+(\varepsilon^{4}+\varepsilon^{6})(x_3'-x_3)&=0, \\ (\varepsilon^{4}+\varepsilon^{6})(x_1'+x_1)+(x_2'+x_2)-(\varepsilon^{3}+\varepsilon^{4}+\varepsilon^{5})(x_3'-x_3)&=0, \\ -(\varepsilon^{3}+\varepsilon^{4}+\varepsilon^{5})(x_1'+x_1)+(\varepsilon^{4}+\varepsilon^{6})(x_2'+x_2)+(x_3'-x_3)&=0. \end{aligned}\]
Die Determinante dieser für die \((x_1'+x_1)\), \((x_2'+x_2)\), \((x_3'-x_3)\) linearen homogenen Gleichungen ist die der Substitution \Go{or-eq-508-10}{(10)}, also von 0 verschieden. Somit gilt:
\[x_1'+x_1=0,\quad x_2'+x_2=0,\quad x_3'-x_3=0,\]
so daß wir die Substitution \(T\) von \Go{or-f-FR2-193}{S. 193} erhalten.

\Head{\SecKey{2.1-s6}\HeadMark{2.1-h509}{§ 6. Zwei Systeme von quadratischen Oktaederformen}§ 6. Zwei Systeme von quadratischen Oktaederformen.}
Die bevorzugte Oktaedergruppe \(\mathfrak{G}_{24}\) hat als einfachste absolute Invariante diejenige zweiten Grades \((x_1^{2}+x_2^{2}+x_3^{2})\). Diese ist also gegenüber der gesamten Kleinschen Gruppe eine unter \emph{sieben konjugierten quadratischen Oktaederformen, die den sieben konjugierten Teilern \(\mathfrak{G}_{24}\) des einen Systems als Invarianten zugehören.} Wir bezeichnen die mit 4 multiplizierte Form \((x_1^{2}+x_2^{2}+x_3^{2})\) durch \(\psi_0(x_1, x_2, x_3)\) und stellen aus ihr die weiteren sechs Formen durch Ausübung der Substitutionen \(S\), \(S^{2}\), \(\cdots\), \(S^{6}\) her:
\[\EqKey{or-eq-510-1}\left\{\begin{aligned} \psi_0&=4(x_1^{2}+x_2^{2}+x_3^{2}), \\ \psi_1&=-2(\theta+2)x_1^{2}+(\theta+1)(x_2^{2}+x_3^{2})+2(\theta-3)x_2x_3, \\ \psi_2&=-2(\theta+2)x_2^{2}+(\theta+1)(x_3^{2}+x_1^{2})+2(\theta-3)x_3x_1, \\ \psi_3&=-2(\theta+2)x_2^{2}+(\theta+1)(x_3^{2}+x_1^{2})-2(\theta-3)x_3x_1, \\ \psi_4&=-2(\theta+2)x_3^{2}+(\theta+1)(x_1^{2}+x_2^{2})+2(\theta-3)x_1x_2, \\ \psi_5&=-2(\theta+2)x_1^{2}+(\theta+1)(x_2^{2}+x_3^{2})-2(\theta-3)x_2x_3, \\ \psi_6&=-2(\theta+2)x_3^{2}+(\theta+1)(x_1^{2}+x_2^{2})-2(\theta-3)x_1x_2. \end{aligned}\right.\tag{1}\]
Bei den erzeugenden Substitutionen \(S\) und \(T\) der \(\mathfrak{G}_{168}\) erfahren diese Formen die Permutationen:
\[\EqKey{or-eq-510-2}S=(\psi_0, \psi_1, \psi_2, \psi_3, \psi_4, \psi_5, \psi_6),\quad T=(\psi_1, \psi_5)\cdot(\psi_2, \psi_3).\tag{2}\]
Gegenüber der zyklischen Permutation der \(x_1\), \(x_2\), \(x_3\) permutieren sich die drei Formen \(\psi\) zyklisch, deren Indizes die quadratischen Reste von 7 sind, und ebenso die drei Formen \(\psi_{\nu}\) mit den quadratischen Nichtresten \(\nu\).

\NFolio{FR2}{202}Die Ausübung der Substitution \(\overline{U}\) (vgl. \Go{or-eq-487-11}{(11)} \Go{or-f-FR2-191}{S. 191}) auf die Formen \Go{or-eq-510-1}{(1)} führt zu den \emph{sieben konjugierten quadratischen Oktaederformen, die dem zweiten System der sieben konjugierten Teiler \(\mathfrak{G}_{24}\) zugehören:}
\[\EqKey{or-eq-511-3}\left\{\begin{aligned} \overline{\psi}_0&=(\theta+1)(x_1^{2}+x_2^{2}+x_3^{2})-(3\theta+5)(x_2x_3+x_3x_1+x_1x_2), \\ \overline{\psi}_1&=-(3\theta+1)(x_1^{2}+x_2^{2})+2(\theta-1)x_3^{2}, \\ \overline{\psi}_2&=-(3\theta+1)(x_2^{2}+x_3^{2})+2(\theta-1)x_1^{2}, \\ \overline{\psi}_3&=(\theta+1)(x_1^{2}+x_2^{2}+x_3^{2})+(3\theta+5)(x_2x_3+x_3x_1-x_1x_2), \\ \overline{\psi}_4&=-(3\theta+1)(x_3^{2}+x_1^{2})+2(\theta-1)x_2^{2}, \\ \overline{\psi}_5&=(\theta+1)(x_1^{2}+x_2^{2}+x_3^{2})+(3\theta+5)(x_2x_3-x_3x_1+x_1x_2), \\ \overline{\psi}_6&=(\theta+1)(x_1^{2}+x_2^{2}+x_3^{2})+(3\theta+5)(-x_2x_3+x_3x_1+x_1x_2). \end{aligned}\right.\tag{3}\]
Diese Formen erfahren gegenüber den erzeugenden Substitutionen \(S\) und \(T\) die Permutationen:
\[\EqKey{or-eq-511-4}S=(\overline{\psi}_0, \overline{\psi}_1, \overline{\psi}_2, \overline{\psi}_3, \overline{\psi}_4, \overline{\psi}_5, \overline{\psi}_6),\quad T=(\overline{\psi}_0, \overline{\psi}_3)\cdot(\overline{\psi}_5, \overline{\psi}_6).\tag{4}\]
Bei den zyklischen Permutationen der \(x\) zeigen sie dasselbe Verhalten wie die Formen \Go{or-eq-510-1}{(1)}.

Unter den Formen \(\psi\) des einzelnen Systems kommen sechs, aber natürlich auch nur sechs linear-unabhängige vor. Man hat nämlich überhaupt nur die sechs linear-unabhängigen quadratischen Ausdrücke \(x_1^{2}\), \(x_2^{2}\), \(\cdots\), \(x_1x_2\), die sich leicht in den \(\psi\) des einzelnen Systems darstellen lassen. \emph{Die Summe der Formen des einzelnen Systems verschwindet identisch:}
\[\EqKey{or-eq-512-5}\sum_{\nu=0}^{6}\psi_{\nu}=0,\quad \sum_{\nu=0}^{6}\overline{\psi}_{\nu}=0.\tag{5}\]
Indem man die Ausdrücke der \(x_1^{2}\), \(x_2^{2}\), \(\cdots\), \(x_1x_2\) durch die Formen des einen Systems in die Darstellungen des anderen Systems einträgt, \emph{gewinnt man die folgenden wichtigen Beziehungen:}
\[\EqKey{or-eq-512-6}\left\{\begin{aligned} \theta\overline{\psi}_{\nu}&=\psi_{\nu+3}+\psi_{\nu+5}+\psi_{\nu+6}, \\ \overline{\theta}\psi_{\nu}&=\overline{\psi}_{\nu+1}+\overline{\psi}_{\nu+2}+\overline{\psi}_{\nu+4}, \end{aligned}\right.\quad \nu=0, 1, 2, \cdots, 6,\tag{6}\]
\emph{vermöge deren sich die Formen jedes Systems in denen des anderen darstellen.} In \Go{or-eq-512-6}{(6)} hat man rechts die Indizes nötigenfalls \(\mkern-8mu\mon{7}\) zu reduzieren. Man überzeuge sich, daß zufolge \Go{or-eq-512-6}{(6)} die Permutationen der Formen des einen Systems einfache Folgen der Permutationen der Formen des anderen Systems sind.

Da die zyklische Permutation der \(x\) diejenige der \(z\) nach sich zieht, so sind die Formen \(\psi_0\) und \(\overline{\psi}_0\) auch in den \(z_1\), \(z_2\), \(z_3\) symmetrisch gebaut. Man hat also für \(\psi_0\) den Ansatz:
\[\psi_0=a(z_1^{2}+z_2^{2}+z_3^{2})+b(z_2z_3+z_3z_1+z_1z_2).\]
Man findet aber aus \Go{or-eq-508-10}{(10)} \Go{or-f-FR2-200}{S. 200} nach kurzer Rechnung:
\[\begin{aligned} z_1^{2}+z_2^{2}+z_3^{2}&=-\theta\varepsilon^{6}(\varepsilon^{2}-\varepsilon^{5})^{2}\bigl(x_1^{2}+x_2^{2}+x_3^{2}+\overline{\theta}(x_2x_3+x_3x_1+x_1x_2)\bigr), \\ z_2z_3+z_3z_1+z_1z_2&=-\varepsilon^{6}(\varepsilon^{2}-\varepsilon^{5})^{2}\bigl(x_1^{2}+x_2^{2}+x_3^{2}-\overline{\theta}(x_2x_3+x_3x_1+x_1x_2)\bigr) \end{aligned}\] \NFolio{FR2}{203}Es wird weder die Permutationen \Go{or-eq-510-2}{(2)} und \Go{or-eq-511-4}{(4)} noch die Beziehungen \Go{or-eq-512-6}{(6)} stören, wenn man die sämtlichen in den \(z\) geschriebenen Oktaederformen um einen gemeinsamen konstanten Faktor ändert. Wir erklären demnach die Oktaederform \(\boldsymbol{\psi}_0(z_1, z_2, z_3)\) durch:
\[\EqKey{or-eq-513-7}\boldsymbol{\psi}_0=z_1^{2}+z_2^{2}+z_3^{2}+\theta(z_2z_3+z_3z_1+z_1z_2)\tag{7}\]
und finden aus den beiden letzten Gleichungen die Beziehung:
\[-\overline{\theta}\boldsymbol{\psi}_0(z_1, z_2, z_3)=\varepsilon^{6}(\varepsilon^{2}-\varepsilon^{5})^{2}\psi_0(x_1, x_2, x_3)\tag{8}\]
Man gelangt zu dem Ergebnis: \emph{Die Oktaederformen der beiden Systeme schreiben sich in den \(z_1\), \(z_2\), \(z_3\):}
\[\EqKey{or-eq-513-9}\left\{\begin{aligned} \boldsymbol{\psi}_{\nu}&=\varepsilon^{6\nu}z_1^{2}+\varepsilon^{3\nu}z_2^{2}+\varepsilon^{5\nu}z_3^{2}+\theta(\varepsilon^{4\nu}z_2z_3+\varepsilon^{2\nu}z_3z_1+\varepsilon^{\nu}z_1z_2), \\ \overline{\boldsymbol{\psi}}_{\nu}&=\varepsilon^{6\nu}z_1^{2}+\varepsilon^{3\nu}z_2^{2}+\varepsilon^{5\nu}z_3^{2}+\overline{\theta}(\varepsilon^{4\nu}z_2z_3+\varepsilon^{2\nu}z_3z_1+\varepsilon^{\nu}z_1z_2), \end{aligned}\right.\tag{9}\]
\emph{wo \(\nu\) die Werte 0, 1, \(\cdots\), 6 durchläuft; die Permutationen} \Go{or-eq-510-2}{(2)} \emph{und} \Go{or-eq-511-4}{(4)} \emph{und ebenso die Beziehungen} \Go{or-eq-512-5}{(5)} \emph{und} \Go{or-eq-512-6}{(6)} \emph{bleiben in Kraft.} Die Formen \(\boldsymbol{\psi}_{\nu}\) ergeben sich unmittelbar aus \Go{or-eq-513-7}{(7)} durch wiederholte Ausübung der Substitution \(S\). Aus ihnen berechnet man weiter die Formen \(\overline{\boldsymbol{\psi}}_{\nu}\) am einfachsten mittels der Beziehungen \Go{or-eq-512-6}{(6)}.

\Head{\SecKey{2.1-s7}\HeadMark{2.1-h514}{§ 7. System der Invarianten der Kleinschen Gruppe}§ 7. System der Invarianten der Kleinschen Gruppe\Fn{Bei der folgenden Untersuchung ist der Gebrauch der Wendedreieckskoordinaten \(z_1\), \(z_2\), \(z_3\) zweckmäßig, so daß für die invarianten Formen vierten und sechsten Grades die S. 198 eingeführten Bezeichnungen benutzt werden.}.}
Nach \Go{or-f-FR2-189}{S. 189} ist die biquadratische Form \(\boldsymbol{F}\) eine \emph{absolute} Invariante der \(\mathfrak{G}_{168}\). Die damalige Betrachtung zeigt, daß überhaupt jede invariante Form der Kleinschen Gruppe eine absolute Invariante derselben ist. Nach \Go{or-f-FR2-18}{S. 18} lassen sich alle diese Formen in gewissen endlich vielen unter ihnen rational und ganz darstellen. Diese endlich vielen Formen bilden das \emph{„volle Formensystem“} der Gruppe \(\mathfrak{G}_{168}\). \Sp{Klein} hat gezeigt, daß dieses System aus \emph{vier} Formen besteht; zu den uns bereits bekannten Formen \(\boldsymbol{F}\) und \(\boldsymbol{\Phi}\) kommen nur noch zwei Formen hinzu, nämlich eine solche vom \(14^{\text{ten}}\) und eine solche vom \(21^{\text{sten}}\) Grade. Den Beweis dieser grundlegenden Tatsache führt Klein mittels geometrischer Überlegungen, die sich auf die Kurve vierten Grades \(\boldsymbol{F}=0\) stützen. Irgend eine invariante Form der \(\mathfrak{G}_{168}\) enthält entweder die Form \(\boldsymbol{F}\) als Faktor, oder sie liefert, unter \(n\) ihren Grad verstanden, gleich 0 gesetzt eine Kurve \(n^{\text{ten}}\) Grades, die die Kurve \(\boldsymbol{F}=0\) in einem invarianten System von \(4n\) Punkten schneidet. Ein solches System stellt \(4n\) nur untereinander äquivalente Punkte dar. Diese invarianten Punktsysteme der Kurve \(\boldsymbol{F}=0\) werden wir aber nach \Go{or-f-FR2-194}{S. 194} ff. leicht charakterisieren können.

\NFolio{FR2}{204}An invarianten Punktsystemen auf der Kurve vierten Grades haben wir nämlich erstlich die 24 Wendepunkte, die 56 Berührungspunkte der Doppeltangenten und die 84 sextaktischen Punkte, sodann weiter irgendwelche Systeme zu 168 äquivalenten Punkten, die von den eben genannten besonderen Punkten verschieden sind. Irgend ein beliebiges invariantes Punktsystem wird sich aus jenen besonderen Systemen in der Art aufbauen, daß es die 24 Wendepunkte \(\alpha\)-fach enthält, die 56 Berührungspunkte der Doppeltangenten \(\beta\)-fach usw. Ist also \(n\) der Grad irgend einer invarianten Form, die die Form \(\boldsymbol{F}\) nicht als Faktor enthält, so gilt für \(4n\) eine Gleichung:
\[\EqKey{or-eq-516-1}4n=24\alpha+56\beta+84\gamma+168\delta,\tag{1}\]
wo \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) nicht-negative ganze Zahlen sind.

Zwei Formen, die nur um einen konstanten Faktor voneinander verschieden sind, sehen wir als nicht wesentlich verschieden an. Dann folgt aus \Go{or-eq-516-1}{(1)} zunächst, daß es für \(n<6\) außer der Form:
\[\EqKey{or-eq-517-2}\boldsymbol{F}(z_1, z_2, z_3)=z_1^{3}z_2+z_2^{3}z_3+z_3^{3}z_1\tag{2}\]
selbst keine Invarianten der Kleinschen Gruppe geben kann. Weiter haben wir für \(n=6\) nur die uns gleichfalls schon bekannte Form:
\[\EqKey{or-eq-517-3}\boldsymbol{\Phi}(z_1, z_2, z_3)=5z_1^{2}z_2^{2}z_3^{2}-z_1z_2^{5}-z_2z_3^{5}-z_3z_1^{5}.\tag{3}\]
Gäbe es nämlich eine zweite invariante Form \(\boldsymbol{\Phi}'\) dieses Grades, so würde sie, da für sie wieder \(\alpha=1\), \(\beta=0\), \(\gamma=0\), \(\delta=0\) zuträfe, gleichfalls die Wendepunkte der Kurve vierten Grades zu Nullpunkten haben. Dann aber ließe sich ein konstanter Faktor \(\lambda\) so bestimmen, daß die Kurve sechsten Grades \(\boldsymbol{\Phi}'-\lambda\boldsymbol{\Phi}=0\) noch einen beliebigen weiteren Punkt mit der Kurve \(\boldsymbol{F}=0\) gemein hätte. Also würde die Form \((\boldsymbol{\Phi}'-\lambda\boldsymbol{\Phi})\), ohne identisch zu verschwinden, \(\boldsymbol{F}\) als Faktor aufweisen, und der andere Faktor wäre eine Invariante zweiten Grades, was nicht möglich ist.

Für Formen der Grade \(n=7\), 8, \(\cdots\), 11 folgt aus \Go{or-eq-516-1}{(1)} leicht, daß sie \(\boldsymbol{F}\) als Faktor haben müssen. Man hat also nur die beiden Möglichkeiten \(\boldsymbol{F}^{2}\) und \(\boldsymbol{F}\cdot\boldsymbol{\Phi}\) für \(n=8\) und \(n=10\). Für \(n=12\) reiht sich eine Schar von Formen \((\varkappa\boldsymbol{F}^{3}+\lambda\boldsymbol{\Phi}^{2})\) an, die gleich 0 gesetzt:
\[\varkappa\boldsymbol{F}^{3}+\lambda\boldsymbol{\Phi}^{2}=0\tag{4}\]
eine \emph{Schar invarianter Kurven zwölften Grades} liefern, auf die wir unten zurückkommen. Jede dieser Kurven hat in den Wendepunkten der Kurve \(\boldsymbol{F}=0\) vierten Grades 24 Rückkehrpunkte; im übrigen bedeckt die Schar die Koordinatenebene in der Art einfach, daß durch jeden Punkt der Ebene eine und nur eine Kurve der Schar hindurchläuft.

Für \(n=14\) haben wir eine wesentlich neue Lösung der diophantischen Gleichung \Go{or-eq-516-1}{(1)}, nämlich \(\alpha=0\), \(\beta=1\), \(\gamma=\delta=0\). \Sp{Klein} erklärte eine invariante Form dieses Grades durch die mit den \NFolio{FR2}{205}ersten Ableitungen von \(\boldsymbol{\Phi}\) geränderte Hessesche Determinante von \(\boldsymbol{F}\)\Fn{Die Invarianteneigenschaft dieser Determinante wird \Go{or-f-FR2-332}{S. 332} ff. dargelegt.}. Wir setzen:
\[9\,\boldsymbol{\Psi}(z_1, z_2, z_3)=\begin{vmatrix} \frac{\partial^{2}\boldsymbol{F}}{\partial z_1^{2}}, & \frac{\partial^{2}\boldsymbol{F}}{\partial z_1\partial z_2}, & \frac{\partial^{2}\boldsymbol{F}}{\partial z_1\partial z_3}, & \frac{\partial\boldsymbol{\Phi}}{\partial z_1} \\[7pt] \frac{\partial^{2}\boldsymbol{F}}{\partial z_2\partial z_1}, & \frac{\partial^{2}\boldsymbol{F}}{\partial z_2^{2}}, & \frac{\partial^{2}\boldsymbol{F}}{\partial z_2\partial z_3}, & \frac{\partial\boldsymbol{\Phi}}{\partial z_2} \\[7pt] \frac{\partial^{2}\boldsymbol{F}}{\partial z_3\partial z_1}, & \frac{\partial^{2}\boldsymbol{F}}{\partial z_3\partial z_2}, & \frac{\partial^{2}\boldsymbol{F}}{\partial z_3^{2}}, & \frac{\partial\boldsymbol{\Phi}}{\partial z_3} \\[7pt] \frac{\partial\boldsymbol{\Phi}}{\partial z_1}, & \frac{\partial\boldsymbol{\Phi}}{\partial z_2}, & \frac{\partial\boldsymbol{\Phi}}{\partial z_3}, & 0 \end{vmatrix}.\tag{5}\]
Nach der Berechnung von \Sp{Gordan}\Fn{In der Arbeit „Über die typische Darstellung der ternären biquadratischen Form usw.“, Math. Ann. Bd. 17, S. 372 (1880).} ist die entwickelte Gestalt dieser Form:
\[\EqKey{or-eq-519-6}\left\{\begin{aligned} \boldsymbol{\Psi}&=z_1^{14}+z_2^{14}+z_3^{14}-34z_1z_2z_3(z_1^{10}z_2+\cdots)-250z_1z_2z_3(z_1^{3}z_2^{8}+\cdots) \\ &\quad+375z_1^{2}z_2^{2}z_3^{2}(z_1^{6}z_2^{2}+\cdots)+18(z_1^{7}z_2^{7}+\cdots)-126z_1^{3}z_2^{3}z_3^{3}(z_1^{2}z_2^{3}+\cdots), \end{aligned}\right.\tag{6}\]
wo in jeder Klammer noch die aus dem ersten durch zyklische Permutation der \(z\) entstehenden Glieder hinzuzusetzen sind. Offenbar enthält \(\boldsymbol{\Psi}\) die Form \(\boldsymbol{F}\) nicht als Faktor, so daß die Kurve \(14^{\text{ten}}\) Grades \(\boldsymbol{\Psi}=0\) die 56 Berührungspunkte der Doppeltangenten auf der Kurve vierten Grades ausschneidet. Den gleichen Zweck erreicht man übrigens mit den beiden zerfallenden Formen \(14^{\text{ten}}\) Grades:
\[\EqKey{or-eq-519-7}\prod_{\nu=0}^{6}\boldsymbol{\psi}_{\nu}(z_1, z_2, z_3),\quad \prod_{\nu=0}^{6}\overline{\boldsymbol{\psi}}_{\nu}(z_1, z_2, z_3),\tag{7}\]
wo \(\boldsymbol{\psi}_{\nu}\) und \(\overline{\boldsymbol{\psi}}_{\nu}\) die Oktaederformen \Go{or-eq-513-9}{(9)} \Go{or-f-FR2-203}{S. 203} sind. Man überzeugt sich nun sehr leicht wie oben, \emph{daß alle invarianten Formen \(14^{\text{ten}}\) Grades der Gruppe \(\mathfrak{G}_{168}\) eine Schar bilden, die in der Gestalt:}
\[\EqKey{or-eq-519-8}\varkappa\boldsymbol{\Psi}+\lambda\boldsymbol{F}^{2}\boldsymbol{\Phi}\tag{8}\]
\emph{darstellbar ist.} Speziell für die beiden Formen \Go{or-eq-519-7}{(7)} stellt man leicht die Darstellungen fest:
\[\prod_{\nu}\boldsymbol{\psi}_{\nu}=\boldsymbol{\Psi}+(7\theta-62)\boldsymbol{F}^{2}\boldsymbol{\Phi},\quad \prod_{\nu}\overline{\boldsymbol{\psi}}_{\nu}=\boldsymbol{\Psi}+(7\overline{\theta}-62)\boldsymbol{F}^{2}\boldsymbol{\Phi}.\tag{9}\]
Auf die durch Nullsetzen der Form \Go{or-eq-519-8}{(8)} entstehende Schar von Kurven \(14^{\text{ten}}\) Grades kommen wir unten noch zurück.

Für die nächstfolgenden Grade \(n=16\), \(18\) und \(20\) erweisen sich die invarianten Formen wieder durchweg als durch \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\) und \(\boldsymbol{\Psi}\) rational darstellbar. Die niederste in \Go{or-eq-516-1}{(1)} zulässige ungerade Zahl \(n\) ist 21, mit der Lösung \(\alpha=\beta=\delta=0\), \(\gamma=1\) dieser diophantischen Gleichung. Es kann nur eine einzige invariante Form \(21^{\text{sten}}\) Grades \(\boldsymbol{X}(z_1, z_2, z_3)\) \NFolio{FR2}{206}geben. Jede solche Form liefert nämlich, gleich 0 gesetzt, eine Kurve \(21^{\text{sten}}\) Grades, die zufolge \Go{or-eq-516-1}{(1)} die 84 sextaktischen Punkte auf der Kurve vierten Grades ausschneidet. Gäbe es nun zwei wesentlich verschiedene Formen \(\boldsymbol{X}\) und \(\boldsymbol{X}'\), so könnte man zufolge einer schon vorhin dargelegten Überlegung eine Form \((\boldsymbol{X}-\lambda\boldsymbol{X}')\) bilden, die nicht identisch verschwindet und \(\boldsymbol{F}\) als Faktor hat. Es bliebe als zweiter Faktor eine invariante Form \(17^{\text{ten}}\) Grades, was nicht möglich ist. \Sp{Klein} erklärt die Form \(\boldsymbol{X}\) als Funktionaldeterminante der Formen \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\) durch:
\[-14\boldsymbol{X}(z_1, z_2, z_3)=\begin{vmatrix} \frac{\partial\boldsymbol{F}}{\partial z_1}, & \frac{\partial\boldsymbol{F}}{\partial z_2}, & \frac{\partial\boldsymbol{F}}{\partial z_3} \\[7pt] \frac{\partial\boldsymbol{\Phi}}{\partial z_1}, & \frac{\partial\boldsymbol{\Phi}}{\partial z_2}, & \frac{\partial\boldsymbol{\Phi}}{\partial z_3} \\[7pt] \frac{\partial\boldsymbol{\Psi}}{\partial z_1}, & \frac{\partial\boldsymbol{\Psi}}{\partial z_2}, & \frac{\partial\boldsymbol{\Psi}}{\partial z_3} \end{vmatrix}.\tag{10}\]
Nach den Rechnungen von \Sp{Gordan} hat man explizite:
\[\left\{\begin{aligned} \boldsymbol{X}(z_1, z_2, z_3)&=z_1^{21}+z_2^{21}+z_3^{21}-7z_1z_2z_3(z_1^{17}z_2+\cdots)+217z_1z_2z_3(z_1^{3}z_2^{15}+\cdots) \\ &\quad-308z_1^{2}z_2^{2}z_3^{2}(z_1^{13}z_2^{2}+\cdots)-57(z_1^{14}z_2^{7}+\cdots)-289(z_1^{7}z_2^{14}+\cdots) \\ &\quad+4018z_1^{3}z_2^{3}z_3^{3}(z_1^{2}z_2^{10}+\cdots)+637z_1^{3}z_2^{3}z_3^{3}(z_1^{9}z_2^{3}+\cdots) \\ &\quad+1638z_1z_2z_3(z_1^{10}z_2^{8}+\cdots)-6279z_1^{2}z_2^{2}z_3^{2}(z_1^{6}z_2^{9}+\cdots) \\ &\quad+7007z_1^{5}z_2^{5}z_3^{5}(z_1z_2^{5}+\cdots)-10010z_1^{4}z_2^{4}z_3^{4}(z_1^{5}z_2^{4}+\cdots) \\ &\quad+3432\Sic{54}z_1^{7}z_2^{7}z_3^{7}, \end{aligned}\right.\tag{11}\]
wo wieder in jeder Klammer die beiden Glieder zuzufügen sind, die aus dem ersten durch zyklische Permutation der \(z\) entstehen. Diese Form ist in das Produkt von 21 linearen Formen zerlegbar, die gleich 0 gesetzt die 21 \emph{Perspektivitätsachsen} darstellen. Das Produkt dieser 21 Linearformen ist nämlich eine invariante Form \(21^{\text{sten}}\) Grades, und wir haben im wesentlichen nur eine solche Form.

Irgend ein System von 168 getrennt liegenden, bezüglich der \(\mathfrak{G}_{168}\) äquivalenten Punkten der Kurve vierten Grades kann man durch eine Kurve \(42^{\text{sten}}\) Grades der Gleichung:
\[\EqKey{or-eq-521-12}\varkappa\boldsymbol{\Psi}^{3}+\lambda\boldsymbol{\Phi}^{7}=0\tag{12}\]
ausschneiden. Man kann nämlich den Wert \(\varkappa:\lambda\) so wählen, daß die in \Go{or-eq-521-12}{(12)} links stehende Form an einer beliebig vorgeschriebenen Stelle der Kurve vierten Grades verschwindet. Sie verschwindet dann eben auch an allen äquivalenten Stellen.

Es ist jetzt leicht, den folgenden Hauptsatz zu zeigen: \emph{Das volle Formensystem der Kleinschen Gruppe besteht aus den Formen \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\) und \(\boldsymbol{X}\).} Der Beweis gelingt durch den Schluß der vollständigen Induktion. Eine in einer beliebig vorgelegten Form als Faktor auftretende Potenz von \(\boldsymbol{F}\) denken wir fortgehoben. Die restierende Form \(f(z_1, z_2, z_3)\) habe den Grad \(n\) und liefere eine Kurve \(n^{\text{ten}}\) Grades \(f=0\), die auf der Kurve \NFolio{FR2}{207}vierten Grades ein invariantes Punktsystem ausschneidet, das entsprechend der Gleichung \Go{or-eq-516-1}{(1)} aus dem \(\alpha\)-fach gezählten System der Wendepunkte, dem \(\beta\)-fach gezählten System der Berührungspunkte der Doppeltangenten, dem \(\gamma\)-fach gezählten System der sextaktischen Punkte und aus \(\delta\) Systemen zu je 168 unter sich verschiedenen äquivalenten Punkten besteht\Fn{Diese \(\delta\) Systeme brauchen natürlich nicht durchweg verschieden zu sein.}. Es ist dann möglich, eine Form \(n^{\text{ten}}\) Grades:
\[\EqKey{or-eq-522-13}\boldsymbol{\Phi}^{\alpha}\boldsymbol{\Psi}^{\beta}\boldsymbol{X}^{\gamma}\cdot\prod_{i=1}^{\delta}(\varkappa_i\boldsymbol{\Psi}^{3}+\lambda_i\boldsymbol{\Phi}^{7})\tag{13}\]
mit geeigneten Faktoren des Produktes aufzubauen, die gleich 0 gesetzt eine Kurve \(n^{\text{ten}}\) Grades mit genau demselben Schnittpunktsystem auf der Kurve \(\boldsymbol{F}=0\) liefert. Man kann alsdann eine von 0 verschiedene Konstante \(c\) so bestimmen, daß die Form \(n^{\text{ten}}\) Grades:
\[f-c\,\boldsymbol{\Phi}^{\alpha}\boldsymbol{\Psi}^{\beta}\boldsymbol{X}^{\gamma}\prod_{i=1}^{\delta}(\varkappa_i\boldsymbol{\Psi}^{3}+\lambda_i\boldsymbol{\Phi}^{7})\]
noch einen \((4n+1)^{\text{ten}}\) Nullpunkt auf der Kurve \(\boldsymbol{F}=0\) an beliebiger Stelle hat und also wegen dieses überzähligen Nullpunktes den Faktor \(\boldsymbol{F}\) besitzt. Daraus folgt die Möglichkeit der Darstellung
\[f=c\,\boldsymbol{\Phi}^{\alpha}\boldsymbol{\Psi}^{\beta}\boldsymbol{X}^{\gamma}\cdot\prod_{i=1}^{\delta}(\varkappa_i\boldsymbol{\Psi}^{3}+\lambda_i\boldsymbol{\Phi}^{7})+\boldsymbol{F}f_1\]
der Form \(f\), wo \(f_1\) eine Form des Grades \((n-4)\) ist. Hiermit ist der Schluß der vollständigen Induktion begründet, da bis zum Grade \(n=21\) alle invarianten Formen der \(\mathfrak{G}_{168}\) durch \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\) und \(\boldsymbol{X}\) rational und ganz darstellbar sind.

Zwischen den \emph{vier} Formen \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\) und \(\boldsymbol{X}\) der \emph{drei} Variablen \(z_1\), \(z_2\), \(z_3\) muß nun eine algebraische Relation bestehen, die wir noch aufzustellen haben. Die Kurve \(42^{\text{sten}}\) Grades \Go{or-eq-521-12}{(12)} schneidet auf der Kurve \(\boldsymbol{F}=0\) ein System von 168 im allgemeinen getrennt liegenden Punkten aus. Nur für \(\varkappa=0\) fallen diese Punkte zu je 7 in die 24 Wendepunkte, für \(\lambda=0\) zu je drei in die 56 Berührungspunkte der Doppeltangenten und für einen noch festzustellenden Quotienten \(\varkappa:\lambda\) zu je zweien in die 84 sextaktischen Punkte. Diese letzteren Punkte werden, einfach gezählt, durch \(\boldsymbol{X}=0\) ausgeschnitten. Durch Wiederholung der eben an \Go{or-eq-522-13}{(13)} angeschlossenen Überlegung gelangen wir zu dem Ansatz:
\[\EqKey{or-eq-523-14}\boldsymbol{X}^{2}=\varkappa\boldsymbol{\Psi}^{3}+\lambda\boldsymbol{\Phi}^{7}+\boldsymbol{F}\cdot f_1\tag{14}\]
für die in Rede stehende Relation. Hier ist \(f_1\) eine Form \(38^{\text{sten}}\) Grades, die wegen dieses Grades eine rationale ganze Funktion von \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\) und \(\boldsymbol{\Psi}\) allein sein muß. Der rationale Ausdruck von \(f_1\) in \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\) und \(\boldsymbol{\Psi}\) ist leicht mit unbestimmten Koeffizienten anzusetzen. Zur Bestimmung der Koeffizienten kann man den Umstand benutzen, daß die Eintragung der \NFolio{FR2}{208}Ausdrücke der Formen \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\), \(\boldsymbol{X}\) durch die \(z_1\), \(z_2\), \(z_3\) in \Go{or-eq-523-14}{(14)} zu einer in den \(z\) identisch bestehenden Gleichung führen muß. Hieraus entspringen lineare Gleichungen für die unbestimmten Koeffizienten, aus denen diese eindeutig berechenbar sind; denn die Relation \Go{or-eq-523-14}{(14)} ist selbst eindeutig bestimmt. Auf anderem Wege fand übrigens bereits \Sp{Gordan} in der eben genannten Arbeit den fertigen Ausdruck der Relation \Go{or-eq-523-14}{(14)} in der sogleich anzugebenden Gestalt: \emph{Zwischen den vier Formen des vollen Systems der Kleinschen Gruppe \(\mathfrak{G}_{168}\) besteht die Relation:}
\[\EqKey{or-eq-523-15}\left\{\begin{aligned} \boldsymbol{X}^{2}&=\boldsymbol{\Psi}^{3}+2^{6}\cdot 3^{3}\boldsymbol{\Phi}^{7}-2^{3}\cdot 11\boldsymbol{F}^{2}\boldsymbol{\Phi}\boldsymbol{\Psi}^{2}-2^{8}\boldsymbol{F}^{7}\boldsymbol{\Psi}+2^{6}\cdot 17\boldsymbol{F}^{4}\boldsymbol{\Phi}^{2}\boldsymbol{\Psi} \\ &\quad+2^{4}\cdot 3^{2}\cdot 7\boldsymbol{F}\boldsymbol{\Phi}^{4}\boldsymbol{\Psi}-2^{11}\boldsymbol{F}^{9}\boldsymbol{\Phi}+2^{9}\cdot 43\boldsymbol{F}^{6}\boldsymbol{\Phi}^{3}-2^{7}\cdot 7\cdot 67\boldsymbol{F}^{3}\boldsymbol{\Phi}^{5}, \end{aligned}\right.\tag{15}\]
\emph{durch die das Quadrat der Form \(\boldsymbol{X}\) als rationale ganze Funktion der drei anderen Formen dargestellt ist.}

\Head{\SecKey{2.1-s8}\HeadMark{2.1-h524}{§ 8. Invarianten der Kleinschen Gruppe in oktaedrischen Koordinaten}§ 8. Invarianten der Kleinschen Gruppe in oktaedrischen Koordinaten.}
Bedient man sich der ursprünglichen oktaedrischen Koordinaten, so hatte die biquadratische Form nach \Go{or-f-FR2-192}{S. 192} die Gestalt:
\[\EqKey{or-eq-525-1}F(x_1, x_2, x_3)=x_1^{4}+x_2^{4}+x_3^{4}+3\overline{\theta}(x_2^{2}x_3^{2}+x_3^{2}x_1^{2}+x_1^{2}x_2^{2}).\tag{1}\]
Für die invariante Form sechsten Grades \(\Phi(x_1, x_2, x_3)\) gelte hier die folgende Erklärung durch die Hessesche Determinante von \(F\):
\[216(\theta-1)\Phi(x_1, x_2, x_3)=\begin{vmatrix} \frac{\partial^{2}F}{\partial x_1^{2}}, & \frac{\partial^{2}F}{\partial x_1\partial x_2}, & \frac{\partial^{2}F}{\partial x_1\partial x_3} \\[7pt] \frac{\partial^{2}F}{\partial x_2\partial x_1}, & \frac{\partial^{2}F}{\partial x_2^{2}}, & \frac{\partial^{2}F}{\partial x_2\partial x_3} \\[7pt] \frac{\partial^{2}F}{\partial x_3\partial x_1}, & \frac{\partial^{2}F}{\partial x_3\partial x_2}, & \frac{\partial^{2}F}{\partial x_3^{2}} \end{vmatrix}.\tag{2}\]
Man berechnet dann leicht als entwickelte Gestalt von \(\Phi\):
\[\EqKey{or-eq-525-3}\left\{\begin{aligned} \Phi&=2(x_1^{6}+x_2^{6}+x_3^{6})-5\overline{\theta}(x_1^{4}x_2^{2}+x_1^{4}x_3^{2}+x_2^{4}x_1^{2}+x_2^{4}x_3^{2}+x_3^{4}x_1^{2}+x_3^{4}x_2^{2}) \\ &\quad-20(\theta+2)x_1^{2}x_2^{2}x_3^{2}. \end{aligned}\right.\tag{3}\]
Die Formen \Go{or-eq-525-1}{(1)} und \Go{or-eq-525-3}{(3)} sind symmetrische Funktionen von \(x_1^{2}\), \(x_2^{2}\), \(x_3^{2}\) und stellen sich in den symmetrischen Grundfunktionen \(s_1\), \(s_2\), \(s_3\) dieser drei Größen (vgl. \GoV{I}{or-f-FR1-100}{I, 100}) in der folgenden einfachen Gestalt dar:
\[\EqKey{or-eq-525-4}\left\{\begin{aligned} F&=s_1^{2}-(3\theta+5)s_2, \\ \Phi&=2s_1^{3}+(5\theta-1)s_1s_2-7(5\theta+7)s_3. \end{aligned}\right.\tag{4}\]

Die Heranziehung dieser symmetrischen Grundfunktionen \(s_1\), \(s_2\), \(s_3\) gestattet leicht auch die Bildung zweier Formen \(14^{\text{ten}}\) und \(21^{\text{sten}}\) Grades. Eine Form \(14^{\text{ten}}\) Grades gewinnt man am einfachsten in dem durch 4 geteilten Produkte der sieben Oktaederformen \Go{or-eq-510-1}{(1)} \Go{or-f-FR2-201}{S. 201}:
\[4\Psi(x_1, x_2, x_3)=\prod_{\nu=0}^{6}\psi_{\nu}(x_1, x_2, x_3)\tag{5}\] \NFolio{FR2}{209}oder ausführlicher geschrieben:
\[\left\{\begin{aligned} \Psi&=(x_1^{2}+x_2^{2}+x_3^{2})\prod(4(3\theta+2)x_1^{4}+(\theta-1)(x_2^{4}+x_3^{4}) \\ &\quad-8\theta x_1^{2}(x_2^{2}+x_3^{2})+30(\theta-1)x_2^{2}x_3^{2}), \end{aligned}\right.\tag{6}\]
wo sich das Produkt auf die drei Faktoren bezieht, die aus dem in der Klammer angegebenen Ausdruck durch die zyklischen Permutationen der \(x\) hervorgehen. \(\Psi\) ist eine symmetrische Funktion von \(x_1^{2}\), \(x_2^{2}\), \(x_3^{2}\), die in den drei Grundfunktionen vom Grade 7 und vom Gewichte 7 ist. Da sie den Faktor \(s_1\) besitzt, so setzt man sie leicht siebengliedrig mit unbestimmten Koeffizienten an. Vier von den Koeffizienten bestimmen sich durch eine ganz kurze Rechnung, wenn man \(x_3=0\) setzt. Für die drei übrigen Koeffizienten setze man einige spezielle Werte der \(x_1^{2}\), \(x_2^{2}\), \(x_3^{2}\), wie z. B. \(x_1^{2}=1\), \(x_2^{2}=i\), \(x_3^{2}=-i\) oder \(x_1^{2}=1\), \(x_2^{2}=\varrho\), \(x_3^{2}=\varrho^{2}\) ein. Als entwickelten Ausdruck der Form \(\Psi\) gewinnt man:
\[\EqKey{or-eq-526-7}\left\{\begin{aligned} \Psi&=2^{6}s_1^{7}+2^{4}\cdot 7(\theta+11)s_1^{5}s_2-2^{2}\cdot 7^{2}(41\theta-5\cdot 73)s_1^{4}s_3 \\ &\quad+7^{2}(53\theta-3^{3}\cdot 11)s_1^{3}s_2^{2}+2\cdot 7^{2}(421\theta-3\cdot 883)s_1^{2}s_2s_3 \\ &\quad-2^{2}\cdot 7^{3}(11\theta-23)s_1s_2^{3}+7^{3}(7\cdot 41\theta+23\cdot 67)s_1s_3^{2}. \end{aligned}\right.\tag{7}\]

Die Form \(21^{\text{sten}}\) Grades könnte man als Funktionaldeterminante von \(F\), \(\Phi\), \(\Psi\) in bezug auf die \(x_1\), \(x_2\), \(x_3\) darstellen, die sich in das Produkt der Funktionaldeterminante von \(F\), \(\Phi\), \(\Psi\) in bezug auf \(s_1\), \(s_2\), \(s_3\), und derjenigen von \(s_1\), \(s_2\), \(s_3\) in bezug auf die \(x_1\), \(x_2\), \(x_3\) spaltet. Die letztere Determinante ist das Produkt von \(x_1x_2x_3\) und dem Differenzenprodukte der \(x_1^{2}\), \(x_2^{2}\), \(x_3^{2}\), also die Quadratwurzel aus \(D\cdot s_3\), unter \(D\) die Diskriminante der kubischen Gleichung mit den Wurzeln \(x_1^{2}\), \(x_2^{2}\), \(x_3^{2}\) verstanden, die sich nach \GoV{I}{or-f-FR1-110}{I, 110} in den Grundfunktionen so darstellt:
\[D=s_1^{2}s_2^{2}-4s_1^{3}s_3+18s_1s_2s_3-4s_2^{3}-27s_3^{2}.\tag{8}\]
Man kann aber auch die Form \(21^{\text{sten}}\) Grades \(X(x_1, x_2, x_3)\) mittels der Linearformen \Go{or-eq-494-1}{(1)} \Go{or-f-FR2-194}{S. 194} durch die Gleichung erklären:
\[8(\theta-1)X(x_1, x_2, x_3)=\prod_{\nu=0}^{20}p_{\nu}(x_1, x_2, x_3).\tag{9}\]
Man findet dann:
\[\left\{\begin{aligned} X&=-(3\theta+1)x_1x_2x_3(x_1^{2}-x_2^{2})(x_2^{2}-x_3^{2})(x_3^{2}-x_1^{2}) \\ &\cdot\prod((3\theta+2)x_1^{4}+x_2^{4}+x_3^{4}+2(\theta+2)x_1^{2}(x_2^{2}+x_3^{2})-2x_2^{2}x_3^{2}) \end{aligned}\right.\tag{10}\]
oder kürzer geschrieben:
\[\EqKey{or-eq-527-11}\left\{\begin{aligned} X&=-(3\theta+1)\sqrt{Ds_3}\prod(s_1^{2}+2(\theta+1)s_2+(3\theta+1)x_1^{4} \\ &\quad-2(\theta+3)x_2^{2}x_3^{2}), \end{aligned}\right.\tag{11}\] \NFolio{FR2}{210}wo sich die Produkte wieder auf die zyklischen Permutationen der \(x\) beziehen. Aus \Go{or-eq-527-11}{(11)} ergibt sich durch Ausmultiplizieren der drei Klammerausdrücke folgender entwickelte Ausdruck von \(X\):
\[\EqKey{or-eq-527-12}\left\{\begin{aligned} X&=\sqrt{Ds_3}(2^{4}s_1^{6}+2^{3}(3\theta-7)s_1^{4}s_2+2^{2}\cdot 3(23\theta+3^{2}\cdot 5)s_1^{3}s_3 \\ &\quad-(3^{2}\cdot 11\theta+7^{2})s_1^{2}s_2^{2}-2(5\cdot 19\theta+3\cdot 151)s_1s_2s_3 \\ &\quad+2^{2}(3\theta+17)s_2^{3}+(457\theta+3\cdot 11\cdot 19)s_3^{2}). \end{aligned}\right.\tag{12}\]

Den Ausdruck von \(X^{2}\) in den drei anderen Formen kann man mit neun unbestimmten Koeffizienten ansetzen. Diese Relation besteht in den \(s_1\), \(s_2\), \(s_3\) identisch. Indem man dies identische Bestehen fordert und der Reihe nach \(s_3=0\), \(s_1=0\), \(s_2=0\) einträgt, gelingt die Bestimmung der Koeffizienten. Die Rechnung ist indessen umständlich.

\Head{\SecKey{2.1-s9}\HeadMark{2.1-h529}{§ 9. System der acht Wendedreiecke}§ 9. System der acht Wendedreiecke.}
Den acht konjugierten Teilern \(\mathfrak{G}_{21}\) der Kleinschen Gruppe \(\mathfrak{G}_{168}\) gehören als Invarianten acht konjugierte kubische Formen zu, die gleich 0 gesetzt die acht Wendedreiecke darstellen. Da eines dieser Dreiecke das Koordinatendreieck der \(z\) ist, so erscheint hier der Gebrauch der Wendedreieckskoordinaten am Platze. Die Bezeichnung der Indizes dieser acht Formen, die wir \(\varphi_{\infty}\), \(\varphi_0\), \(\varphi_1\), \(\cdots\), \(\varphi_6\) nennen, rührt aus der Theorie der Modulfunktionen siebenter Stufe her. Die erste Form \(\varphi_{\infty}(z_1, z_2, z_3)\) liefere das Koordinatendreieck und sei genauer durch:
\[\varphi_{\infty}=-7z_1z_2z_3\tag{1}\]
gegeben. Sie gehe durch die Substitution \(T'\) von \Go{or-f-FR2-199}{S. 199} in \(\varphi_0\) über, und \(\varphi_0\) werde durch die Substitution \(S^{\nu}\) von \Go{or-f-FR2-197}{S. 197} in \(\varphi_{\nu}\) übergeführt. Eine einfache Rechnung liefert dann folgende Gestalt der \(\varphi_{\nu}\):
\[\left\{\begin{aligned} \varphi_{\nu}&=z_1z_2z_3-\varepsilon^{2\nu}(z_1^{3}-z_2^{2}z_3)-\varepsilon^{\nu}(z_2^{3}-z_3^{2}z_1)-\varepsilon^{4\nu}(z_3^{3}-z_1^{2}z_2) \\ &\quad+2\varepsilon^{3\nu}z_2z_3^{2}+2\varepsilon^{5\nu}z_3z_1^{2}+2\varepsilon^{6\nu}z_1z_2^{2},\quad \nu=0, 1, 2, \cdots, 6. \end{aligned}\right.\tag{2}\]

Gegenüber den Substitutionen der Kleinschen Gruppe bilden die acht kubischen Formen \(\varphi\) eine Gruppe \(\mathfrak{G}_{168}\) von 168 geraden Permutationen, und zwar entsprechen den beiden erzeugenden Substitutionen \(S\) und \(T'\), wie man leicht feststellt, die Permutationen:
\[\left\{\begin{aligned} S&=(\varphi_0, \varphi_1, \varphi_2, \varphi_3, \varphi_4, \varphi_5, \varphi_6), \\ T'&=(\varphi_{\infty}, \varphi_0)\cdot(\varphi_1, \varphi_6)\cdot(\varphi_2, \varphi_3)\cdot(\varphi_4, \varphi_5). \end{aligned}\right.\tag{3}\]

\selectlanguage{german}\frenchspacing
\UnitStart{2.2}{PART TWO, CHAPTER 2}{2.2. Formenproblem der Kleinschen Gruppe und Gleichungen siebenten Grades}
\Source{Braunschweig: Vieweg, 1926, pp.~211--240}
\PaperTitle{\NFolio{FR2}{211}Zweites Kapitel.\NL Formenproblem der Kleinschen Gruppe und Gleichungen siebenten Grades.}
\Head{\SecKey{2.2-s1}\HeadMark{2.2-h532}{§ 1. Ansatz des Formenproblems und Resolvente siebenten Grades}§ 1. Ansatz des Formenproblems und Resolvente siebenten Grades.}
Entsprechend den allgemeinen Ansätzen von \Go{or-f-FR2-19}{S. 19} ff. ist das „Formenproblem“ der ternären Kleinschen Gruppe \(\mathfrak{G}_{168}\) in folgender Art zu formulieren: \emph{Es sollen aus gegebenen Werten der vier invarianten Formen \(F\), \(\Phi\), \(\Psi\), \(X\), die die zwischen diesen Formen bestehende Relation befriedigen müssen, die Argumente, d. h. also entweder die \(x_1\), \(x_2\), \(x_3\) oder die \(z_1\), \(z_2\), \(z_3\) berechnet werden.} Es handelt sich hier um ein „Galoissches Problem“ oder „Normalproblem“ mit 168 Lösungen, insofern mit einer Lösung alle 168 Lösungen rational bekannt sind. In der Tat stellen sich ja alle Lösungen in einer ersten durch die 168 Substitutionen unserer ternären Gruppe \(\mathfrak{G}_{168}\) dar. Arbeiten wir mit den \(x_1\), \(x_2\), \(x_3\), so ist an numerischen Irrationalitäten zum rationalen Körper von vornherein die \emph{ganze algebraische Zahl zweiten Grades \(\theta\)} zu adjungieren. Werden die \(z_1\), \(z_2\), \(z_3\) bevorzugt, so ist sogar die \emph{siebente Einheitswurzel \(\varepsilon\)}, also eine ganze algebraische Zahl sechsten Grades zu adjungieren.

Als „Totalresolventen“ (vgl. \GoV{I}{or-f-FR1-382}{I, 382}) niedersten Grades hat man zwei Gleichungen siebenten Grades, die den beiden Systemen von sieben konjugierten oktaedrischen Teilern \(\mathfrak{G}_{24}\) zugehören. Man stellt diese Gleichungen sehr leicht in der Weise auf, daß man die Potenzsummen der sieben Oktaederformen des einzelnen Systems in den Formen \(F\), \(\Phi\), \(\Psi\) darstellt und dann auf Grund der Regeln von \GoV{I}{or-f-FR1-102}{I, 102} ff. die Koeffizienten der Resolvente berechnet. \emph{Bei Gebrauch der oktaedrischen Koordinaten hat die eine Resolvente [Formensystem} \Go{or-eq-510-1}{(1)} \Go{or-f-FR2-201}{S. 201}] \emph{die Gestalt:}
\[\EqKey{or-eq-534-1}\left\{\begin{gathered} \psi^{7}-14(\theta+1)F\psi^{5}+14(\theta-1)\Phi\psi^{4}+7(11\theta-7)F^{2}\psi^{3} \\ +14(9\theta+19)F\Phi\psi^{2}+7\left(4(\theta+11)F^{3}-(17\theta+11)\Phi^{2}\right)\psi \\ -4\Psi=0 \end{gathered}\right.\tag{1}\]
\emph{und die zweite [Formensystem} \Go{or-eq-511-3}{(3)} \Go{or-f-FR2-202}{S. 202}]:
\[\left\{\begin{gathered} \overline{\psi}^{7}+7(\theta+2\Sic{55})F\overline{\psi}^{5}-7(3\theta+1)\Phi\overline{\psi}^{4}+7(13\theta+15)F^{2}\overline{\psi}^{3} \\ -14(13\theta-1)F\Phi\overline{\psi}^{2}+7\left((31\theta+5)F^{3}-8(\theta+3)\Phi^{2}\right)\overline{\psi} \\ -\left(4\Psi-7(13\theta+31)F^{2}\Phi\right)=0, \end{gathered}\right.\tag{2}\]
\emph{bei Gebrauch der Wendedreieckskoordinaten ist die erste Resolvente [erstes Formensystem} \Go{or-eq-513-9}{(9)} \Go{or-f-FR2-203}{S. 203}]:
\[\EqKey{or-eq-534-3}\left\{\begin{gathered} \boldsymbol{\psi}^{7}-7\theta\boldsymbol{F}\boldsymbol{\psi}^{5}+7\theta\boldsymbol{\Phi}\boldsymbol{\psi}^{4}-7(2\theta+5)\boldsymbol{F}^{2}\boldsymbol{\psi}^{3}+14(2\theta+3)\boldsymbol{F}\boldsymbol{\Phi}\boldsymbol{\psi}^{2} \\ +7\left((3\theta-2)\boldsymbol{F}^{3}-(\theta+3)\boldsymbol{\Phi}^{2}\right)\boldsymbol{\psi}-\left(\boldsymbol{\Psi}+(7\theta-62)\boldsymbol{F}^{2}\boldsymbol{\Phi}\right)=0, \end{gathered}\right.\tag{3}\]
\emph{die bei Ersatz von \(\theta\) durch \(\overline{\theta}\) unmittelbar in die zweite Resolvente übergeht.}

\NFolio{FR2}{212}Nach der vollständigen Lösung einer dieser Gleichungen siebenten Grades sind nur erst die Quadrate und die zweigliedrigen Produkte der \(x\) bzw. \(z\) rational bekannt. Die Berechnung dieser Größen selbst aus den \(\psi\) erfordert noch die Ausziehung einer Quadratwurzel\Fn{Man beachte, daß durch die Angabe des Wertes der Form \(X\) ungeraden Grades die Quadratwurzel eindeutig bestimmt ist.}. Man findet nämlich, wenn man z. B. mit der Resolvente \Go{or-eq-534-1}{(1)} arbeitet, aus \Go{or-eq-510-1}{(1)} \Go{or-f-FR2-201}{S. 201} leicht die folgenden Darstellungen der Quadrate und Produkte der \(x\) in den \(\psi_{\nu}\):
\[\left\{\begin{aligned} 56x_1^{2}&=(\theta+4)\psi_0+(3\theta-2)(\psi_1+\psi_5), \\ 56x_2^{2}&=(\theta+4)\psi_0+(3\theta-2)(\psi_2+\psi_3), \\ 65x_3\Sic{56}&=(\theta+4)\psi_0+(3\theta-2)(\psi_4+\psi_6), \\ 56x_2x_3&=-(\theta+4)(\psi_1-\psi_5), \\ 56x_3x_1&=-(\theta+4)(\psi_2-\psi_3), \\ 56x_1x_2&=-(\theta+4)(\psi_4-\psi_6), \end{aligned}\right.\tag{4}\]
woraus die gemachte Angabe hervorgeht. Die hinzutretende Quadratwurzel ist unentbehrlich, da bei gleichzeitigem Zeichenwechsel der \(x\) die \(\psi_{\nu}\) unverändert bleiben. Arbeitet man mit der Resolvente \Go{or-eq-534-3}{(3)}, so ist, wie bemerkt, \(\varepsilon\) zu adjungieren. Die Quadrate und Produkte der \(z\) werden dann von den „Lagrangeschen Solventen“ (vgl. \GoV{I}{or-f-FR1-413}{I, 413}) der Wurzeln der Gleichung \Go{or-eq-534-3}{(3)} geliefert:
\[\left\{\begin{aligned} 7z_1^{2}&=\sum_{\nu}\varepsilon^{\nu}\boldsymbol{\psi}_{\nu}, &\quad 14z_2z_3&=-(\theta+1)\sum_{\nu}\varepsilon^{3\nu}\boldsymbol{\psi}_{\nu}, \\ 7z_2^{2}&=\sum_{\nu}\varepsilon^{4\nu}\boldsymbol{\psi}_{\nu}, &\quad 14z_3z_1&=-(\theta+1)\sum_{\nu}\varepsilon^{5\nu}\boldsymbol{\psi}_{\nu}, \\ 7z_3^{2}&=\sum_{\nu}\varepsilon^{2\nu}\boldsymbol{\psi}_{\nu}, &\quad 14z_1z_2&=-(\theta+1)\sum_{\nu}\varepsilon^{6\nu}\boldsymbol{\psi}_{\nu}, \end{aligned}\right.\tag{5}\]
wo \(\nu\) die Zahlen 0, 1, 2, \(\cdots\), 6 zu durchlaufen hat. Diese Gleichungen gehen unmittelbar aus \Go{or-eq-513-9}{(9)} \Go{or-f-FR2-203}{S. 203} hervor.

\Head{\SecKey{2.2-s2}\HeadMark{2.2-h536}{§ 2. Spezielle Resolventen siebenten Grades}§ 2. Spezielle Resolventen siebenten Grades.}
Es gibt eine bemerkenswerte Art, die Resolventen siebenten Grades auf einem direkten algebraischen Wege aufzustellen, der allerdings einer transzendenten Begründung bedarf. Nach \Go{or-f-FR2-187}{S. 187} (unten) entspricht dem einzelnen Teiler \(\mathfrak{G}_{\mu}\) innerhalb der \(\mathfrak{G}_{168}\) (aller \(\mkern-8mu\mon{7}\) inkongruenten Substitutionen der Modulgruppe) eine Kongruenzgruppe siebenter Stufe des Index \(168\mu^{-1}\) innerhalb der Modulgruppe. So haben wir den zwei Systemen von je sieben Oktaeder-\(\mathfrak{G}_{24}\) entsprechend \emph{zwei Systeme von je sieben konjugierten Kongruenzgruppen des Index} 7. Der \textbf{DB} einer einzelnen dieser Gruppen muß aus den sieben zu den Substitutionen 1, \(S^{\pm 1}\), \(S^{\pm 2}\), \(S^{\pm 3}\) gehörenden Dreieckspaaren des Dreiecksnetzes der Modulgruppe \NFolio{FR2}{213}zusammensetzbar sein, unter \(S\) die erzeugende Substitution \(\begin{pmatrix} 1, & 1 \\ 0, & 1 \end{pmatrix}\) der Modulgruppe verstanden; denn die zu dieser Substitution gehörende zyklische \(\mathfrak{G}_{7}\) ist in der Oktaeder-\(\mathfrak{G}_{24}\) nicht enthalten. Der fragliche \textbf{DB} ist in \Go{or-fig-FR2_213.26}{Fig. 26} wiedergegeben. Der Versuch zeigt nämlich, daß es im wesentlichen nur eine einzige Art gibt, die Randkurven dieses Bereiches zu Paaren einander zuzuordnen. In der Tat hat diese Zuordnung so zu geschehen, daß man bei der Abbildung des Bereiches vermittelst der Modulfunktion erster Stufe \(J(\omega)\) zu einer siebenblättrigen Riemannschen Fläche über der \(J\)-Ebene mit zulässiger Verzweigung gelangt. Dabei sind aber Verzweigungspunkte nur bei \(J=0\), 1 und \(\infty\) zulässig, und zwar an den beiden ersten Stellen nur drei- bzw. zweiblättrige Verzweigungspunkte. Die Behauptung, es gäbe „im wesentlichen“ nur die in \Go{or-fig-FR2_213.26}{Fig. 26} angegebene Zuordnung der Randkurven des \textbf{DB}, ist so zu verstehen, daß die Zuordnung sowohl durch die Substitutionen \(S^{\pm 1}\), \(S^{\pm 2}\), \(S^{\pm 3}\) als auch durch die Spiegelung \(\overline{U}\) an der imaginären \(\omega\)-Achse und endlich durch \(S^{\pm 1}\cdot\overline{U}\), \(S^{\pm 2}\cdot\overline{U}\), \(S^{\pm 3}\cdot\overline{U}\) versetzt werden kann. Auf diese Art aber erhält man gerade die \textbf{DB} aller \(2\cdot 7\) in Frage stehenden Kongruenzgruppen.

\Figs{\OneFig{FR2_213.26}{26}}
Ehe die algebraische Ausbeute dieses Ansatzes entwickelt wird, gehen wir auf die mit der Modulgruppe kommensurable Gruppe \(\mathfrak{G}^{(\zeta)}\) zurück, auf die wir \Go{or-f-FR2-100}{S. 100} ff. die Theorie der Bringschen Gleichung fünften Grades gründeten. Dieser Gruppe gehörte eine Einteilung der positiven \(\zeta\)-Halbebene in ein Netz von Kreisbogendreiecken der Winkel \(\frac{\pi}{2}\), \(\frac{\pi}{4}\), 0 zu. Arithmetisch waren die Substitutionen dieser Gruppe mittels der Irrationalität \(\sqrt{2}\) zu erklären. Da 2 quadratischer Nichtrest von 5 ist, so lieferte die Hauptkongruenzgruppe fünfter Stufe einen Normalteiler des Index \(2\cdot 60\) in der \(\mathfrak{G}^{(\zeta)}\). Hingegen ist 2 quadratischer Rest von 7, so daß die Hauptkongruenzgruppe siebenter Stufe einen Normalteiler des Index 168 in der \(\mathfrak{G}^{(\zeta)}\) darstellt. \emph{Hier müssen wir also auch wieder zwei Systeme von je sieben konjugierten Kongruenzgruppen des Index} 7 \emph{antreffen.}

Mit \(K(\zeta)\) werde die Funktion bezeichnet, die das Dreieckspaar des neuen Netzes auf die volle \(K\)-Ebene abbildet [vgl. \Go{or-f-FR2-104}{S. 104} ff.]\Fn{Die damalige Funktion \(K(\omega)\) mußte zufolge \Go{or-eq-273-11}{(11)} \Go{or-f-FR2-102}{S. 102} eigentlich durch \(K(\zeta\sqrt{2})\) bezeichnet werden.}. In den \NFolio{FR2}{214}drei Ecken der Winkel \(\frac{\pi}{4}\), \(\frac{\pi}{2}\), 0 nehme \(K\) die Werte 0, 1, \(\infty\) an. Der \textbf{DB} der einzelnen der eben genannten Kongruenzgruppen des Index 7 besteht dann wieder aus sieben nebeneinander gereihten Dreieckspaaren. Verzweigungspunkte über der \(K\)-Ebene können wieder nur bei \(K=0\), 1 und \(\infty\) auftreten, und zwar an den ersten beiden Stellen nur vier- und zweiblättrige bzw. zweiblättrige Verzweigungspunkte. Der \textbf{DB} einer der Gruppen ist in \Go{or-fig-FR2_214.27}{Fig. 27} dargestellt, aus dem die \textbf{DB} der übrigen Gruppen wieder wie im eben besprochenen Falle ableitbar sind. Es gibt zwar, wie der Versuch zeigt, noch drei weitere Zusammenordnungen der Randkurven, die zu siebenblättrigen Riemannschen Flächen mit zulässiger Verzweigung über der \(K\)-Ebene führen. Aber diese drei \textbf{DB} sind symmetrisch und können deshalb für uns nicht in Betracht kommen.

\Figs{\OneFig{FR2_214.27}{27}}
Der \textbf{DB} der \Go{or-fig-FR2_213.26}{Fig. 26} wird durch die Funktion \(J(\omega)\) auf eine siebenblättrige Fläche über der \(J\)-Ebene abgebildet, die bei \(J=0\) zwei dreiblättrige Verzweigungspunkte trägt, bei \(J=1\) zwei zweiblätterige und bei \(J=\infty\) einen siebenblättrigen. Auf Grund der Regel \Go{or-eq-292-5}{(5)} \Go{or-f-FR2-112}{S. 112} stellt man als Geschlecht dieser Fläche \(p=0\) fest. Eine einwertige Funktion der Fläche werde durch \(\sigma\) bezeichnet und so gewählt, daß bei \(J=0\) in dem daselbst isoliert verlaufenden Blatte \(\sigma\) verschwindet, und daß \(\sigma=\infty\) im Punkte \(J=\infty\) zutrifft. Eine dritte Bestimmung, die \(\sigma\) dann endgültig festlegt, bleibe vorbehalten. Die zwischen \(J\) und \(\sigma\) bestehende algebraische Relation, die \(J\) als rationale Funktion siebenten Grades von \(\sigma\) darstellt, kann dann nach der von \Sp{Klein} erdachten Methode\Fn{Vgl. insbesondere wegen der vorliegenden Relation „Ges. Abh.“ III, S. 83 ff.} aus der Verzweigung der Riemannschen Fläche allein bestimmt werden. Aus der Lage der Punkte \(\sigma=0\) und \(\infty\) und der fraglichen Verzweigung folgt nämlich für die Darstellung von \(J\) in \(\sigma\) ein Ansatz, den wir wie früher (\Go{or-f-FR2-60}{S. 60} und 128) in Gestalt der dreigliedrigen Proportion ansetzen:
\[\EqKey{or-eq-542-1}J:(J-1):1=\sigma(\sigma^{2}+a\sigma+7b)^{3}:(\sigma^{3}+c\sigma^{2}+d\sigma+e)(\sigma^{2}+f\sigma+g)^{2}:h.\tag{1}\]
Im Absolutgliede der ersten Klammer rechts ist zur Kürzung der weiteren Rechnung der Faktor 7 aufgenommen. Zufolge \Go{or-eq-542-1}{(1)} muß nun die identische Gleichung gelten:
\[\EqKey{or-eq-542-2}\sigma(\sigma^{2}+a\sigma+7b)^{3}-h=(\sigma^{3}+c\sigma^{2}+d\sigma+e)(\sigma^{2}+f\sigma+g)^{2}.\tag{2}\] \NFolio{FR2}{215}Hieraus ergibt sich durch Differentiation nach \(\sigma\) die weitere identische Gleichung:
\[\begin{gathered} (\sigma^{2}+a\sigma+7b)^{2}(7\sigma^{2}+4a\sigma+7b)=(\sigma^{2}+f\sigma+g)\left(7\sigma^{4}+(6c+5f)\sigma^{3}\right. \\ \left.+(5d+4cf+3g)\sigma^{2}+(4e+3df+2cg)\sigma+(2ef+dg)\right). \end{gathered}\]
Da die beiden ersten Faktoren rechts und links keinen Linearfaktor gemein haben können, so spaltet sich die vorstehende Gleichung in die beiden folgenden Identitäten:
\[\begin{gathered} 7\sigma^{2}+4a\sigma+7b=7(\sigma^{2}+f\sigma+g), \\ 7(\sigma^{2}+a\sigma+7b)^{2}=7\sigma^{4}+(6c+5f)\sigma^{3}+(5d+4cf+3g)\sigma^{2}+\cdots+(2ef+dg). \end{gathered}\]
Für die unbekannten Koeffizienten bestehen demnach die Beziehungen:
\[\begin{gathered} 4a=7f,\quad b=g,\quad 6c+5f=14a,\quad 5d+4cf+3g=7a^{2}+98b, \\ 4e+3df+2cg=98ab,\quad 2ef+dg=343b^{2}. \end{gathered}\]
Wäre nun \(a=0\), so würde \(f=0\), \(c=0\), \(e=0\) folgen. Aus \Go{or-eq-542-1}{(1)} würde also folgen, daß \(\sigma=0\) bei \(J=1\) stattfindet, was indessen nicht der Fall ist. Da hiernach \(a\) von 0 verschieden ist, können wir durch Auswahl irgend eines von 0 verschiedenen Wertes für \(a\) die Funktion \(\sigma\) endgültig festlegen. Es dient unseren Zwecken, wenn wir \(a=7\theta\) setzen. Man hat dann:
\[\begin{gathered} a=7\theta,\quad f=4\theta,\quad c=13\theta,\quad 19b-d=27\theta+54 \\ 3\theta d+e=165\theta b,\quad db+8\theta e=343b^{2}, \end{gathered}\]
wo aus der vierten und fünften Gleichung Ausdrücke von \(d\) und \(e\) in \(b\) folgen. Trägt man diese Ausdrücke in die letzte Gleichung ein, so ergibt sich für \(b\) die quadratische Gleichung:
\[4b^{2}+11(\theta+2)b+8(3\theta+2)=0,\]
deren beide Lösungen uns zu zwei Gleichungen \Go{or-eq-542-1}{(1)} hinführen. Sie entsprechen den beiden unsymmetrischen \textbf{DB}, also den beiden Systemen unserer konjugierten Kongruenzgruppen des Index 7. Wir wählen die Lösung \(b=-\theta-3\) und finden damit folgende Werte der Koeffizienten:
\[\begin{gathered} a=7\theta,\quad b=-(\theta+3),\quad c=13\theta,\quad d=-(46\theta+111), \\ e=-27(5\theta-2),\quad f=4\theta, \end{gathered}\]
während \(g\) mit \(b\) gleich ist. Endlich ergibt sich \(h\) aus \Go{or-eq-542-2}{(2)} für \(\sigma=0\):
\[h=-eg^{2}=27(5\theta-2)(\theta+3)^{2}=-12^{3}.\]
\emph{Die Darstellung von \(J\) als rationale Funktion siebenten Grades von \(\sigma\) ist geleistet durch die Gleichung:}
\[\EqKey{or-eq-542-3}\begin{aligned} &J:(J-1):1= \\ &\sigma\left(\sigma^{2}+7\theta\sigma-7(\theta+3)\right)^{3} \\ &:\left(\sigma^{3}+13\theta\sigma^{2}-(46\theta+111)\sigma-27(5\theta-2)\right)\left(\sigma^{2}+4\theta\sigma-(\theta+3)\right)^{2} \\ &:-12^{3}. \end{aligned}\tag{3}\]

\NFolio{FR2}{216}Der \textbf{DB} der \Go{or-fig-FR2_214.27}{Fig. 27} wird durch \(K(\zeta)\) auf eine siebenblättrige Fläche über der \(K\)-Ebene abgebildet mit folgender Verzweigung: Bei \(K=0\) liegt ein zweiblätteriger und ein vierblätteriger Verzweigungspunkt, bei \(K=1\) finden sich zwei zweiblätterige Verzweigungspunkte und bei \(K=\infty\) ein siebenblätteriger. Auch hier liegt das Geschlecht \(p=0\) vor. Die zugehörige einwertige Funktion werde mit \(\tau\) bezeichnet und so gewählt, daß bei \(K=0\) im isolierten Blatte \(\tau=0\) und im vierblätterigen Verzweigungspunkte \(\tau=i\sqrt{7}=2\theta+1\) ist, und daß \(\tau\) bei \(K=\infty\) selbst unendlich wird. Der Ansatz für die rationale Darstellung von \(K\) als Funktion siebenten Grades von \(\tau\) ist dann:
\[K:(K-1):1=\tau(\tau+a)^{2}\left(\tau-(2\theta+1)\right)^{4}:(\tau^{3}+b\tau^{2}+c\tau+d)(\tau^{2}+e\tau+f)^{2}:g.\]
Die Bestimmung der Koeffizienten \(a\), \(b\), \(\cdots\), \(g\) nach der Methode von \Sp{Klein} erfordert hier etwas mehr Aufwand von Rechnung. \emph{Die rationale Darstellung von \(K\) als Funktion siebenten Grades von \(\tau\) hat die Gestalt:}
\[\EqKey{or-eq-543-4}\begin{aligned} &K:(K-1):1= \\ &\tau\left(\tau-(3\theta-2)\right)^{2}\left(\tau-(2\theta+1)\right)^{4} \\ &:\left(\tau^{3}-2(4\theta+1)\tau^{2}-(8\theta+47)\tau+16(3\theta+1)\right)\left(\tau^{2}-(3\theta+1\Sic{57})\tau-(\theta+2)\right)^{2} \\ &:2^{8}. \end{aligned}\tag{4}\]

Fassen wir nun die Gleichung \Go{or-eq-542-3}{(3)} als eine solche vom siebenten Grade für \(\sigma\) mit dem einen Parameter \(J\) auf, so hat diese eine Monodromiegruppe \(\mathfrak{G}_{168}\) der Ordnung 168. Der zugehörigen Galoisschen Resolvente des Grades 168 entspricht dann einfach jene regulär verzweigte Riemannsche Fläche von 168 Blättern, zu der wir bereits \Go{or-f-FR2-188}{S. 188} vom \textbf{DB} der Hauptkongruenzgruppe siebenter Stufe der Modulgruppe geführt wurden. Danach ist einleuchtend, \emph{daß die Galoissche Resolvente der Gleichung} \Go{or-eq-542-3}{(3)} \emph{einfach auf das Formenproblem der Kleinschen Gruppe in dem besonderen Falle der Gültigkeit der Gleichung \(\boldsymbol{F}(z_1, z_2, z_3)=0\) zurückkommt,} sofern wir die Wendedreieckskoordinaten gebrauchen. In diesem Sinne nennen wir die Gleichung \Go{or-eq-542-3}{(3)} eine „\emph{spezielle Resolvente siebenten Grades}“ des Formenproblems der Kleinschen Gruppe.

Die nähere Betrachtung bestätigt dies. Gilt \(\boldsymbol{F}=0\), so folgt aus der Relation \Go{or-eq-523-15}{(15)} \Go{or-f-FR2-208}{S. 208}:
\[\boldsymbol{X}^{2}=\boldsymbol{\Psi}^{3}+12^{3}\boldsymbol{\Phi}^{7}.\tag{5}\]
Durch die Gleichung:
\[\EqKey{or-eq-545-6}J:(J-1):1=\boldsymbol{\Psi}^{3}:\boldsymbol{X}^{2}:-12^{3}\boldsymbol{\Phi}^{7}\tag{6}\]
erklären wir auf der Kurve vierten Grades \(\boldsymbol{F}=0\) eine 168-wertige Funktion, die in je 168 bezüglich der Kleinschen Gruppe äquivalenten Punkten der Kurve gleiche Werte annimmt, und die insbesondere in den 24 Wendepunkten unendlich wird, in den 56 Berührungspunkten der Doppeltangenten verschwindet und in den 84 sextaktischen Punkten \NFolio{FR2}{217}gleich 1 wird. Setzt man aber den Ausdruck \Go{or-eq-545-6}{(6)} für \(J\) in \Go{or-eq-542-3}{(3)} ein, so folgt:
\[\boldsymbol{\Phi}^{7}\sigma\left(\sigma^{2}+7\theta\sigma-7(\theta+3)\right)^{3}=\boldsymbol{\Psi}^{3}\]
oder nach Ausziehung der Kubikwurzel:
\[\sqrt[3]{\boldsymbol{\Phi}\sigma}\left((\boldsymbol{\Phi}\sigma)^{2}+7\theta\boldsymbol{\Phi}(\boldsymbol{\Phi}\sigma)-7\boldsymbol{\Phi}^{2}(\theta+3)\right)-\boldsymbol{\Psi}=0.\]
Setzen wir aber hier zur Abkürzung:
\[\sqrt[3]{\boldsymbol{\Phi}\sigma}=\boldsymbol{\psi},\tag{7}\]
so gelangen wir in der Tat zu der aus \Go{or-eq-534-3}{(3)} \Go{or-f-FR2-211}{S. 211} für \(\boldsymbol{F}=0\) sich ergebenden „speziellen Resolvente siebenten Grades“ zurück:
\[\boldsymbol{\psi}^{7}+7\theta\boldsymbol{\Phi}\psi^{4}\Sic{58}-7(\theta+3)\boldsymbol{\Phi}^{2}\boldsymbol{\psi}-\boldsymbol{\Psi}=0.\tag{8}\]

Eine entsprechende Betrachtung schließt sich an die Gleichung siebenten Grades \Go{or-eq-543-4}{(4)} für \(\tau\) mit dem einen Parameter \(K\) an. Auch sie hat eine Monodromiegruppe der Ordnung 168, und ihrer Galoisschen Resolvente gehört eine regulär verzweigte 168-blätterige Riemannsche Fläche über der \(K\)-Ebene zu, die bei \(K=0\), 1 und \(\infty\) verzweigt ist. Man hat an diesen Stellen 42 vierblätterige bzw. 84 zweiblätterige und 24 siebenblätterige Verzweigungspunkte. Das Geschlecht dieser Fläche berechnet sich demnach zu \(p=10\). Wie wir später noch ausführlicher dartun werden, \emph{kommt die Galoissche Resolvente der Gleichung} \Go{or-eq-543-4}{(4)} \emph{einfach auf das Formenproblem der Kleinschen Gruppe für den besonderen Fall der Gültigkeit der Gleichung sechsten Grades \(\boldsymbol{\Phi}(z_1, z_2, z_3)=0\) zurück.} In der Tat ist die hierdurch dargestellte Kurve sechsten Grades singularitätenfrei und also vom Geschlechte \(p=10\). An besonderen Punkten haben wir aber auf dieser Kurve sechsten Grades einmal die 24 Schnittpunkte mit der Kurve vierten Grades \(\boldsymbol{F}=0\), sodann die 126 Schnittpunkte mit den 21 Perspektivitätsachsen. Sie zerfallen in ein System von 42 Punkten, die Pole von Substitutionen der Periode 4 sind, und ein weiteres System von 84 Punkten.

Auf der Kurve sechsten Grades wird unsere Funktion \(K\) durch die Proportion erklärt:
\[\EqKey{or-eq-547-9}K:(K-1):1=\boldsymbol{\Psi}^{3}:\boldsymbol{X}^{2}:2^{8}\boldsymbol{F}^{7}\boldsymbol{\Psi},\tag{9}\]
wobei man zu beachten hat, daß die Relation \Go{or-eq-523-15}{(15)} \Go{or-f-FR2-208}{S. 208} im Falle der Gültigkeit der Gleichung \(\boldsymbol{\Phi}=0\) die Gestalt annimmt:
\[\boldsymbol{X}^{2}=\boldsymbol{\Psi}^{3}-2^{8}\boldsymbol{F}^{7}\boldsymbol{\Psi}.\tag{10}\]
Diese Angaben bestätigen wir einfach dadurch, daß die Eintragung des Ausdrucks \Go{or-eq-547-9}{(9)} von \(K\) in die Gleichung \Go{or-eq-543-4}{(4)} zu derjenigen „besonderen Resolvente siebenten Grades“:
\[\EqKey{or-eq-547-11}\boldsymbol{\psi}^{7}-7\theta\boldsymbol{F}\boldsymbol{\psi}^{5}-7(2\theta+5)\boldsymbol{F}^{2}\boldsymbol{\psi}^{3}+7(3\theta-2)\boldsymbol{F}^{3}\boldsymbol{\psi}-\boldsymbol{\Psi}=0\tag{11}\] \NFolio{FR2}{218}führt, die aus der „allgemeinen Resolvente“ \Go{or-eq-534-3}{(3)} \Go{or-f-FR2-211}{S. 211} für \(\boldsymbol{\Phi}=0\) hervorgeht. Wir finden nämlich aus der Gleichung \Go{or-eq-543-4}{(4)} zunächst:
\[\boldsymbol{F}\tau\left(\boldsymbol{F}\tau-(3\theta-2)\boldsymbol{F}\right)^{2}\left(\boldsymbol{F}\tau-(2\theta+1)\boldsymbol{F}\right)^{4}=\boldsymbol{\Psi}^{2}.\]
Setzen wir hier zur Abkürzung:
\[\sqrt{\boldsymbol{F}\tau}=\boldsymbol{\psi}\tag{12}\]
und ziehen rechts und links die Quadratwurzel, so erscheint die Relation \Go{or-eq-547-11}{(11)} wieder.

\Head{\SecKey{2.2-s3}\HeadMark{2.2-h548}{§ 3. Resolvente achten Grades}§ 3. Resolvente achten Grades.}
Nächst den \(2\cdot 7\) Oktaedergruppen sind die acht konjugierten \(\mathfrak{G}_{21}\) der Ordnung 21 die umfassendsten Teiler der \(\mathfrak{G}_{168}\). Ihnen sind die acht konjugierten Wendedreiecke in der Art zugeordnet, daß das einzelne durch die Substitutionen seiner \(\mathfrak{G}_{21}\) in sich transformiert wird und also eine invariante Form dritten Grades der \(\mathfrak{G}_{21}\) liefert. Es ist hier natürlich der Gebrauch der Wendedreieckskoordinaten \(z_1\), \(z_2\), \(z_3\) am Platze. Wir bezeichnen die acht konjugierten kubischen Formen durch \(\varphi_{\infty}\), \(\varphi_0\), \(\varphi_1\), \(\cdots\), \(\varphi_6\), wo die Schreibweise der Indizes \(\infty\), 0, 1, \(\cdots\), 6, wie schon \Go{or-f-FR2-210}{S. 210} bemerkt wurde, einem in der Theorie der Modulfunktionen üblichen Brauche entspricht. Die entwickelte Gestalt der Formen ist bereits \Go{or-f-FR2-210}{S. 210} berechnet: es fand sich:
\[\EqKey{or-eq-549-1}\varphi_{\infty}=-7z_1z_2z_3,\tag{1}\]
\[\EqKey{or-eq-549-2}\begin{aligned} \varphi_{\nu}&=z_1z_2z_3-\varepsilon^{2\nu}(z_1^{3}-z_2^{2}z_3)-\varepsilon^{\nu}(z_2^{3}-z_3^{2}z_1)-\varepsilon^{4\nu}(z_3^{3}-z_1^{2}z_2) \\ &\quad+2\varepsilon^{3\nu}z_2z_3^{2}+2\varepsilon^{5\nu}z_3z_1^{2}+2\varepsilon^{6\nu}z_1z_2^{2},\quad \nu=0, 1, 2, \cdots, 6. \end{aligned}\tag{2}\]
Die erste Form entspricht insbesondere dem Koordinatendreieck.

Die acht Formen \Go{or-eq-549-1}{(1)} und \Go{or-eq-549-2}{(2)} sind die Wurzeln einer Gleichung achten Grades, deren Koeffizienten invariante Formen dritten, sechsten usw. Grades der Kleinschen Gruppe sind. Da es für die ungeraden Grade unterhalb 21 keine invarianten Formen gibt, so fallen in der Gleichung achten Grades alle Glieder mit ungeraden Potenzen der Unbekannten bis auf das lineare Glied aus. Man hat für die Gleichung achten Grades den Ansatz:
\[\EqKey{or-eq-550-3}\begin{aligned} &\varphi^{8}+a\boldsymbol{\Phi}\varphi^{6}+(b\boldsymbol{\Phi}^{2}+c\boldsymbol{F}^{3})\varphi^{4}+(d\boldsymbol{\Phi}^{3}+e\boldsymbol{\Phi}\boldsymbol{F}^{3}+f\boldsymbol{\Psi}\boldsymbol{F})\varphi^{2} \\ &\quad+g\boldsymbol{X}\varphi+(h\boldsymbol{\Phi}^{4}+i\boldsymbol{\Phi}^{2}\boldsymbol{F}^{3}+k\boldsymbol{F}^{6}+l\boldsymbol{\Psi}\boldsymbol{\Phi}\boldsymbol{F})=0, \end{aligned}\tag{3}\]
wo \(a\), \(b\), \(c\), \(\cdots\), \(l\) elf noch zu bestimmende numerische Konstanten sind.

Man berechnet sich nun sehr leicht die Darstellungen der Potenzsummen \(p_2\), \(p_4\), \(p_6\) der \(\varphi\) in den Formen \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\cdots\) und findet dann mit Rücksicht auf das Verschwinden von \(p_1\), \(p_3\), \(p_5\) aus \GoV{I}{or-eq-315-9}{(9)} in \GoV{I}{or-f-FR1-102}{I, 102} die Koeffizienten von \(\varphi^{6}\), \(\varphi^{4}\), \(\varphi^{2}\) in \Go{or-eq-550-3}{(3)}. Zur Berechnung von \(g\) bediene man sich des besonderen Wertsystems \(z_1=1\), \(z_2=z_3=0\), für das
\[\boldsymbol{F}=0,\quad \boldsymbol{\Phi}=0,\quad \boldsymbol{X}=1,\quad \varphi_{\infty}=0,\quad \varphi_{\nu}=-\varepsilon^{2\nu}\] \NFolio{FR2}{219}gilt. Aus \Go{or-eq-550-3}{(3)} aber folgt in diesem Falle einfach \(\varphi^{8}+g\varphi=0\), so daß \(g=1\) zutrifft. Das Absolutglied in \Go{or-eq-550-3}{(3)} liefert, gleich 0 gesetzt, die 24 Wendetangenten. Die Forderung, daß das Absolutglied mit \(z_3\) verschwindet, führt auf Grund von \Go{or-eq-517-2}{(2)}, \Go{or-eq-517-3}{(3)} und \Go{or-eq-519-6}{(6)} \Go{or-f-FR2-204}{S. 204} ff. auf:
\[h=k=l,\quad i=18h,\]
womit das Absolutglied bis auf einen konstanten Faktor bekannt ist. Diesen letzteren berechnet man zweckmäßig durch Benutzung des speziellen Wertsystems \(z_1=z_2=z_3=1\). Man gelangt zu dem Ergebnis: \emph{Die acht kubischen Formen} \Go{or-eq-549-1}{(1)} \emph{und} \Go{or-eq-549-2}{(2)} \emph{der acht konjugierten Teiler \(\mathfrak{G}_{21}\) sind die Lösungen einer Resolvente achten Grades des Formenproblems der Kleinschen Gruppe, die die Gestalt hat:}
\[\EqKey{or-eq-551-4}\begin{aligned} &\varphi^{8}-14\boldsymbol{\Phi}\varphi^{6}+21(3\boldsymbol{\Phi}^{2}-2\boldsymbol{F}^{3})\varphi^{4}-7(10\boldsymbol{\Phi}^{3}+14\boldsymbol{\Phi}\boldsymbol{F}^{3}-\boldsymbol{\Psi}\boldsymbol{F})\varphi^{2} \\ &\quad+\boldsymbol{X}\varphi-7(\boldsymbol{\Phi}^{4}+18\boldsymbol{\Phi}^{2}\boldsymbol{F}^{3}+\boldsymbol{F}^{6}+\boldsymbol{\Psi}\boldsymbol{\Phi}\boldsymbol{F})=0. \end{aligned}\tag{4}\]

Da die \(z\) ohne Änderung der \(\varphi\) noch um eine gemeinsame multiplikative Kubikwurzel der Einheit abgeändert werden können, so sind die \(z_1\), \(z_2\), \(z_3\) allein aus den Wurzeln \(\varphi\) der Resolvente \Go{or-eq-551-4}{(4)} nur erst mit Hilfe einer Kubikwurzel berechenbar. Man findet zwar für die Quotienten der \(z\) die rationalen Ausdrücke:
\[\frac{z_2}{z_3}=-\frac{\sum\limits_{\nu}\varepsilon^{\nu}\varphi_{\nu}}{2\varphi_{\infty}},\quad \frac{z_3}{z_1}=-\frac{\sum\limits_{\nu}\varepsilon^{4\nu}\varphi_{\nu}}{2\varphi_{\infty}},\quad \frac{z_1}{z_2}=-\frac{\sum\limits_{\nu}\varepsilon^{2\nu}\varphi_{\nu}}{2\varphi_{\infty}},\tag{5}\]
wo \(\nu\) die Zahlen 0, 1, \(\cdots\), 6 zu durchlaufen hat; dagegen erhält man erst für die \emph{Kuben} der \(z\) die rationalen Darstellungen:
\[\left\{\begin{gathered} -7z_1^{3}=\varphi_{\infty}\frac{\sum\varepsilon^{2\nu}\varphi_{\nu}}{\sum\varepsilon^{4\nu}\varphi_{\nu}},\quad -7z_2^{3}=\varphi_{\infty}\frac{\sum\varepsilon^{\nu}\varphi_{\nu}}{\sum\varepsilon^{2\nu}\varphi_{\nu}}, \\ -7z_3^{3}=\frac{\sum\varepsilon^{4\nu}\varphi_{\nu}}{\sum\varepsilon^{\nu}\varphi_{\nu}}\Sic{59}. \end{gathered}\right.\tag{6}\]
Gleichwohl ist die Gleichung \Go{or-eq-551-4}{(4)} eine \emph{Totalresolvente} des Formenproblems der Kleinschen Gruppe, da mit Bekanntgabe des Wertes der Form \(\boldsymbol{F}\) die zur Berechnung der \(z\) zunächst erforderliche Kubikwurzel eindeutig bestimmt ist.

Von den beiden speziellen Resolventen achten Grades, die für \(\boldsymbol{F}=0\) und für \(\boldsymbol{\Phi}=0\) eintreten, ist die erste auch einer direkten funktionentheoretischen Betrachtung leicht zugänglich. Man hat hier mit der Transformation siebenten Grades der elliptischen Modulfunktionen zu tun\Fn{Vgl. „Ges. Abhandl.“ III, 46 und 113 sowie „Modulfunkt.“ I, 741 ff.}. Eine der acht konjugierten Kongruenzgruppen des Index 8 innerhalb der Modulgruppe, die den acht \(\mathfrak{G}_{21}\) entsprechen, hat den in \Go{or-fig-FR2_220.28}{Fig. 28} abgebildeten \textbf{DB}. Er besteht aus sieben nebeneinander gereihten \NFolio{FR2}{220}Dreieckspaaren und einem unten angefügten\Fn{Es handelt sich hier einfach um die Kongruenzgruppe der Modulgruppe, die durch \(\beta\equiv 0 \pmod{7}\) erklärt ist.}. Durch die Funktion \(J(\omega)\) wird dieser \textbf{DB} auf eine achtblätterige Riemannsche Fläche über der \(J\)-Ebene mit folgender Verzweigung abgebildet: Bei \(J=0\) verlaufen zwei Blätter isoliert, die anderen sechs hängen zu je dreien in zwei Verzweigungspunkten zusammen; bei \(J=1\) finden sich vier zweiblätterige Verzweigungspunkte und bei \(J=\infty\) ein siebenblätteriger, während dort ein Blatt isoliert verläuft.

\Figs{\OneFig{FR2_220.28}{28}}
Auch diese Fläche hat wieder das Geschlecht \(p=0\), so daß wir mit einer einwertigen Funktion arbeiten können. Wir nennen sie \(\tau\) und bestimmen, daß bei \(J=\infty\) im siebenblätterigen Verzweigungspunkte \(\tau=\infty\) und im isolierten Blatte \(\tau=0\) vorliegen soll, während eine dritte Festsetzung vorbehalten bleibe. Für \(J\) als rationale Funktion achten Grades von \(\tau\) hat man dann den Ansatz:
\[\begin{aligned} J:(J-1):1&=(\tau^{2}+\alpha\tau+\beta)(\tau^{2}+\gamma\tau+\delta)^{3} \\ &:(\tau^{4}+a\tau^{3}+b\tau^{2}+c\tau+d)^{2}:e\tau \end{aligned}\tag{7}\]
mit neun noch zu bestimmenden Zahlen \(\alpha\), \(\beta\), \(\cdots\), wie aus der beschriebenen Verzweigung hervorgeht. Es besteht nun die identische Gleichung:
\[\EqKey{or-eq-555-8}(\tau^{2}+\alpha\tau+\beta)(\tau^{2}+\gamma\tau+\delta)^{3}-e\tau=(\tau^{4}+a\tau^{3}+b\tau^{2}+c\tau+d)^{2}.\tag{8}\]
Man differenziere diese Gleichung nach \(\tau\), multipliziere das Ergebnis mit \(\tau\) und bringe die vorstehende Gleichung in Abzug. Nach Ordnung gelangt man zur weiteren identischen Gleichung:
\[\begin{aligned} &(\tau^{2}+\gamma\tau+\delta)^{2}\left(7\tau^{4}+(6\alpha+4\gamma)\tau^{3}+(5\beta+3\alpha\gamma+\delta)\tau^{2}+2\beta\gamma\tau-\beta\delta\right) \\ &\quad=(\tau^{4}+a\tau^{3}+b\tau^{2}+c\tau+d)(7\tau^{4}+5a\tau^{3}+3b\tau^{2}+c\tau-d). \end{aligned}\]
Nun können die beiden in den ersten Klammern links und rechs\Sic{60} stehenden Ausdrücke Linearfaktoren nicht gemeinsam haben. Die vorstehende Gleichung spaltet sich demnach in die beiden identischen Gleichungen:
\[\begin{gathered} 7\tau^{4}+(6\alpha+4\gamma)\tau^{3}+(5\beta+3\alpha\gamma+\delta)\tau^{2}+2\beta\gamma\tau-\beta\delta=7(\tau^{4}+a\tau^{3}+b\tau^{2}+c\tau+d), \\ 7\tau^{4}+5a\tau^{3}+3b\tau^{2}+c\tau-d=7(\tau^{2}+\gamma\tau+\delta)^{2}. \end{gathered}\] \NFolio{FR2}{221}Hieraus ergeben sich zur Bestimmung der \(\alpha\), \(\beta\) \(\cdots\) die Gleichungen:
\[\begin{gathered} 6\alpha+4\gamma=7a,\quad 5\beta+3\alpha\gamma+\delta=7b, \\ 2\beta\gamma=7c,\quad -\beta\delta=7d,\quad 5a=14\gamma, \\ 3b=7\gamma^{2}+14\delta,\quad c=14\gamma\delta,\quad d=-7\delta^{2}. \end{gathered}\]
Durch die bisherigen Festsetzungen über \(\tau\) ist diese Funktion nur erst bis auf einen noch frei wählbaren konstanten Faktor bestimmt. Wir können über diesen so verfügen, daß \(\gamma=-5\) wird. Dann folgt aus den acht vorstehenden Gleichungen:
\[\begin{gathered} a=-14,\quad \alpha=-13,\quad 3b=175+14\delta, \\ c=-70\delta,\quad d=-7\delta^{2}, \\ 3\beta=128+19\delta,\quad \beta=49\delta. \end{gathered}\]
Es folgt also \(\delta=1\), \(b=63\), \(c=-70\), \(d=-7\), \(\beta=49\). Endlich findet sich \(e\), indem man in der identischen Gleichung \Go{or-eq-555-8}{(8)} rechts und links die Koeffizienten von \(\tau\) gleichsetzt zu \(e=-1728\). Man gelangt somit zu dem Satze: \emph{Die zu den acht konjugierten Kongruenzgruppen siebenter Stufe des Index} 8 \emph{gehörenden mit \(\tau\) konjugierten Funktionen sind die Wurzeln einer Gleichung achten Grades, die wir wie üblich in die Gestalt kleiden:}
\[\EqKey{or-eq-555-9}\begin{aligned} J:(J-1):1&=(\tau^{2}-13\tau+49)(\tau^{2}-5\tau+1)^{3} \\ &:(\tau^{4}-14\tau^{3}+63\tau^{2}-70\tau-7)^{2} \\ &:-1728\tau. \end{aligned}\tag{9}\]
Es ist dies diejenige Gleichung, die \Sp{Klein} bei der Transformation siebenten Grades der elliptischen Funktionen als „Ersatz der Modulargleichung erster Stufe“ benutzt\Fn{Vgl. „Ges. Abh.“ III, 31 ff. und „Modulfunkt.“ II, 58 ff.}. Aus ihr leitet Klein durch einen einfachen Übergang diejenige Gleichung ab, die er als „Multiplikatorgleichung erster Stufe“ für Transformation siebenten Grades bezeichnet\Fn{Über den Zusammenhang der Funktion \(\tau\) mit der \Go{or-f-FR2-87}{S. 87} eingeführten Modulform erster Stufe \(\Delta(\omega_1, \omega_2)\) sehe man „Ges. Abhandl.“ III, 49 und „Modulfunkt.“ II, 64.}. Es handelt sich hierbei einfach um den Übergang von der Gleichung \Go{or-eq-555-9}{(9)} zu der aus \Go{or-eq-551-4}{(4)} für \(\boldsymbol{F}=0\) folgenden speziellen Resolvente:
\[\EqKey{or-eq-555-10}\varphi^{8}-14\boldsymbol{\Phi}\varphi^{6}+63\boldsymbol{\Phi}^{2}\varphi^{4}-70\boldsymbol{\Phi}^{3}\varphi^{2}+\boldsymbol{X}\varphi-7\boldsymbol{\Phi}^{4}=0.\tag{10}\]
Die beiden letzten Glieder der Proportion \Go{or-eq-555-9}{(9)} geben nämlich bei Benutzung der Gleichung \Go{or-eq-545-6}{(6)} \Go{or-f-FR2-216}{S. 216}:
\[\boldsymbol{\Phi}^{7}(\tau^{4}-14\tau^{3}+63\tau^{2}-70\tau-7)^{2}=\boldsymbol{X}^{2}\tau.\]
Multipliziert man mit \(\boldsymbol{\Phi}\) und zieht die Quadratwurzel, so folgt:
\[(\boldsymbol{\Phi}\tau)^{4}-14\boldsymbol{\Phi}(\boldsymbol{\Phi}\tau)^{3}+63\boldsymbol{\Phi}^{2}(\boldsymbol{\Phi}\tau)^{2}-70\boldsymbol{\Phi}^{3}(\boldsymbol{\Phi}\tau)+\boldsymbol{X}\sqrt{\boldsymbol{\Phi}\tau}-7\boldsymbol{\Phi}^{4}=0.\] \NFolio{FR2}{222}Der Vergleich mit \Go{or-eq-555-10}{(10)} zeigt, daß wir:
\[\sqrt{\boldsymbol{\Phi}\tau}=\varphi\tag{11}\]
zu setzen haben, um von der Gleichung \Go{or-eq-555-9}{(9)} aus zur speziellen Resolvente \Go{or-eq-555-10}{(10)} zu gelangen\Fn{Man kann eine entsprechende Theorie für die im Falle \(\Phi=0\) aus \Go{or-eq-551-4}{(4)} folgende spezielle Resolvente achten Grades entwickeln. Nur ist diese Gleichung der funktionentheoretischen Betrachtung nicht mehr so leicht zugänglich, da man hier mit einer achtblätterigen Riemannschen Fläche „des Geschlechts \(p=1\)“ zu arbeiten hat.}.

Über die besondere Resolvente \Go{or-eq-555-10}{(10)} liegt noch eine weitere ausgedehnte Literatur vor. Man hat hier mit einer \emph{Jacobischen Gleichung} zu tun, bei der die Quadratwurzeln der acht Lösungen sich in vier Größen \(A_0\), \(A_1\), \(A_2\), \(A_3\) in folgender Gestalt darstellen lassen\Fn{Vgl. über den Begriff der „Jacobischen Gleichungen“ oben S. 71 ff.}:
\[\left\{\begin{aligned} \sqrt{\varphi_{\infty}}&=-i\sqrt{7}A_0, \\ \sqrt{\varphi_{\nu}}&=A_0+\varepsilon^{6\nu}A_1+\varepsilon^{5\nu}A_2+\varepsilon^{3\nu}A_3. \end{aligned}\right.\tag{12}\]
Besonders leicht lassen sich diese Entwicklungen darstellen, wenn man die \(A_0\), \(A_1\), \(A_2\), \(A_3\) als Modulformen siebenter Stufe einführt und mit ihren nach Potenzen von \(q=e^{\pi i\omega}\) fortschreitenden Reihen arbeitet. Jedoch gelang es \Sp{Klein} auch hier, eine von transzendenten Hilfsmitteln unabhängige rein algebraische Theorie zu schaffen, die mit den „Berührungskurven dritten Grades“ der ebenen Kurve vierten Grades \(\boldsymbol{F}=0\) arbeitet\Fn{Vgl. „Ges. Abhandl.“ III, 115 ff. oder „Modulfunkt.“ I, 716 ff.}.

\Head{\SecKey{2.2-s4}\HeadMark{2.2-h557}{§ 4. Allgemeine Gleichung siebenten Grades mit Galoisscher Gruppe G\_(168)}§ 4. Allgemeine Gleichung siebenten Grades mit Galoisscher Gruppe \(\mathfrak{G}_{168}\).}
Wie oben \Go{or-f-FR2-153}{S. 153} ff. die Behandlung der allgemeinen Gleichung fünften Grades auf die Ikosaedertheorie gegründet wurde, so hat \Sp{Klein}\Fn{„Ges. Abhandl.“ II, 407.} frühzeitig das Problem behandelt, die von ihm entdeckte ternäre Gruppe \(\mathfrak{G}_{168}\) für die Auflösung der allgemeinsten Gleichung siebenten Grades, deren Galoissche Gruppe mit jener ternären \(\mathfrak{G}_{168}\) isomorph ist, zu verwerten. Es gelang ihm, die Lösung einer beliebigen Gleichung dieser Art \emph{rational} auf das Formenproblem der ternären \(\mathfrak{G}_{168}\) zurückzuführen. Die Reduktion auf ein spezielles Formenproblem mit \(F=0\) erforderte indessen die Lösung einer Hilfsgleichung vierten Grades. In unmittelbarem Anschluß an \Sp{Klein} hat \Sp{Gordan}\Fn{„Über Gleichungen siebenten Grades mit einer Gruppe von 168 Substitutionen“ I und II, Math. Ann., Bd. 20 und 25. Der Leser wird gut tun, zunächst das Referat Kleins über die Gordanschen Arbeiten in „Ges. Abhandl.“ II, 426 zur Hand zu nehmen, da die Gordanschen Arbeiten infolge der Durchsetzung mit ungeheuren Rechnungen immer etwas umständlich zu lesen sind.} diesem Gegenstande zwei Abhandlungen gewidmet und über die Affektfunktionen der fraglichen Gleichung ein weiterhin noch zu nennendes Theorem aufgestellt.

\NFolio{FR2}{223}Wir setzen die Gleichung siebenten Grades mit ausfallendem Gliede sechsten Grades in der Gestalt an:
\[\EqKey{or-eq-559-1}f(x)=x^{7}+a_2x^{5}+a_3x^{4}+a_4x^{3}+a_5x^{2}+a_6x+a_7=0;\tag{1}\]
ihre Wurzeln mögen mit \(\alpha_0\), \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_6\) bezeichnet werden. Wir haben die \(\mathfrak{G}_{168}\) als Permutationsgruppe auf zwei Arten aus zwei Permutationen \(S\) und \(T\) erzeugen können, nämlich aus den beiden unter \Go{or-eq-510-2}{(2)} \Go{or-f-FR2-201}{S. 201} bzw. \Go{or-eq-511-4}{(4)} \Go{or-f-FR2-202}{S. 202} angegebenen Permutationen. Die ersten beiden Permutationen:
\[\EqKey{or-eq-559-2}S=(\alpha_0, \alpha_1, \alpha_2, \alpha_3, \alpha_4, \alpha_5, \alpha_6),\quad T=(\alpha_1, \alpha_5)\cdot(\alpha_2, \alpha_3)\tag{2}\]
mögen die Galoissche Gruppe \(\mathfrak{G}_{168}\) der Gleichung \Go{or-eq-559-1}{(1)} erzeugen. Es tritt dann zunächst die Frage auf, wie der „Affekt“ (vgl. \GoV{I}{or-f-FR1-386}{I, 386}) der Gleichung \Go{or-eq-559-1}{(1)} zu charakterisieren ist.

Um hierauf zu antworten, bemerke man, daß die \(\mathfrak{G}_{168}\) \emph{zwei} Systeme von je sieben konjugierten Teilern \(\mathfrak{G}_{24}\) vom Oktaedertypus besitzt. Dem zweiten System entsprechend hat die Gleichung \Go{or-eq-559-1}{(1)} eine Resolvente siebenten Grades, die wir in der Gestalt:
\[\EqKey{or-eq-560-3}\overline{f}(x)=x^{7}+\overline{a}_2x^{5}+\overline{a}_3x^{4}+\overline{a}_4x^{3}+\overline{a}_5x^{2}+\overline{a}_6x+\overline{a}_7=0\tag{3}\]
anschreiben, und deren Wurzeln wir \(\overline{\alpha}_0\), \(\overline{\alpha}_1\), \(\cdots\), \(\overline{\alpha}_6\) nennen. Wie wir diese Resolvente zu erklären haben, ist unmittelbar durch die Gleichungen \Go{or-eq-512-6}{(6)} \Go{or-f-FR2-202}{S. 202} angegeben; wir stellen die Wurzeln \(\overline{\alpha}_{\nu}\) der Resolvente durch die \(\alpha_{\nu}\) in der Gestalt:
\[\EqKey{or-eq-560-4}\theta\overline{\alpha}_{\nu}=\alpha_{\nu+6}+\alpha_{\nu+5}+\alpha_{\nu+3},\quad \nu=0, 1, \cdots, 6,\tag{4}\]
dar\Fn{Gordan schreibt links an Stelle von \(\theta\) den Faktor 2. Das geht auch, ist aber unzweckmäßig, weil dann nämlich neben der „natürlichen“ Irrationalität \(\theta\) der Kleinschen Gruppe im weiteren Verlaufe vermeidbare „akzessorische“ Irrationalitäten sich einfinden würden.}. Dann fällt zunächst tatsächlich auch in \Go{or-eq-560-3}{(3)} das zweite Glied aus. Im übrigen aber permutieren bei Ausübung von \Go{or-eq-559-2}{(2)} auch die \(\overline{\alpha}_{\nu}\) sich nur untereinander, indem sie entsprechend die Umstellungen:
\[\EqKey{or-eq-560-5}S'=(\overline{\alpha}_0, \overline{\alpha}_1, \overline{\alpha}_2, \overline{\alpha}_3, \overline{\alpha}_4, \overline{\alpha}_5, \overline{\alpha}_6),\quad T'=(\overline{\alpha}_0, \overline{\alpha}_3)\cdot(\overline{\alpha}_5, \overline{\alpha}_6)\tag{5}\]
erfahren. Wir gelangen zur zweiten aus \Go{or-eq-511-4}{(4)} \Go{or-f-FR2-202}{S. 202} hervorgehenden Darstellung der Permutations-\(\mathfrak{G}_{168}\). Man kann diese zweite Darstellung auch auf folgendem Wege erhalten: Erzeugt man die erste Darstellung aus \(S^{-1}\) und:
\[S^{-1}\cdot T\cdot S=(\alpha_0, \alpha_4)\cdot(\alpha_1, \alpha_2),\]
so gelangt man durch Transformation mit der Substitution:
\[U=(\alpha_1, \alpha_6)\cdot(\alpha_2, \alpha_5)\cdot(\alpha_3, \alpha_4)\]
zu den Permutationen:
\[\begin{gathered} U^{-1}\cdot S^{-1}\cdot U=(\alpha_0, \alpha_1, \alpha_2, \alpha_3, \alpha_4, \alpha_5, \alpha_6), \\ U^{-1}\cdot S^{-1}\cdot T\cdot S\cdot U=(\alpha_0, \alpha_3)\cdot(\alpha_5, \alpha_6), \end{gathered}\]
die formal mit \Go{or-eq-560-5}{(5)} übereinstimmen.

\NFolio{FR2}{224}Das Verhältnis der beiden Gleichungen \Go{or-eq-559-1}{(1)} und \Go{or-eq-560-3}{(3)} ist ein gegenseitiges. Man findet nämlich aus \Go{or-eq-560-4}{(4)} wegen Verschwindens der Wurzelsummen umgekehrt:
\[\EqKey{or-eq-561-6}\overline{\theta}\alpha_{\nu}=\overline{\alpha}_{\nu+1}+\overline{\alpha}_{\nu+2}+\overline{\alpha}_{\nu+4},\quad \nu=0, 1, \cdots, 6.\tag{6}\]
Es werden nun die symmetrischen Funktionen der Wurzeln der einen Gleichung, auf Grund von \Go{or-eq-561-6}{(6)} bzw. \Go{or-eq-560-4}{(4)} auf die Wurzeln der anderen Gleichung umgerechnet, Ausdrücke ergeben, die gegenüber der \(\mathfrak{G}_{168}\) invariant sind. Man wolle insbesondere die Potenzsummen der \(\overline{\alpha}_{\nu}\) berechnen und sie auf Grund der Formeln von \GoV{I}{or-f-FR1-102}{I, 102} auf die Grundfunktionen umrechnen. Man hat zunächst:
\[s_1=0,\quad \overline{s}_1=0,\quad \theta\overline{s}_2=\overline{\theta}s_2,\]
so daß man hieraus noch keine Affektfunktion gewinnt. Demgegenüber gelangt man bei Berechnung der dritten Potenzsumme zu der Gleichung:
\[(2-\theta)\overline{s}_3=2\boldsymbol{A}_3,\tag{7}\]
wo \(\boldsymbol{A}_3\) der folgende siebengliedrige Ausdruck ist:
\[\EqKey{or-eq-561-8}\boldsymbol{A}_3=\alpha_6\alpha_5\alpha_3+\alpha_0\alpha_6\alpha_4+\alpha_1\alpha_0\alpha_5+\alpha_2\alpha_1\alpha_6+\alpha_0\alpha_3\alpha_2+\alpha_1\alpha_4\alpha_3+\alpha_2\alpha_5\alpha_4.\tag{8}\]
\emph{In \(\boldsymbol{A}_3\) haben wir die einfachste Affektfunktion der Gleichung} \Go{or-eq-559-1}{(1)} \emph{gewonnen, in der nach dem Lagrangeschen Satze in} \GoV{I}{or-f-FR1-378}{I, 378}, \emph{alle übrigen Affektfunktionen mit Hilfe der symmetrischen Grundfunktionen rational darstellbar sind.} In jedem Ausdruck zweiten Grades der \(\alpha\), der gegenüber der \(\mathfrak{G}_{168}\) invariant ist, erkennt man nämlich eine symmetrische Funktion der Wurzeln. Andererseits ist die Funktion \Go{or-eq-561-8}{(8)} der Wurzeln \(\alpha_{\nu}\) gegenüber der symmetrischen Gruppe, wie man leicht feststellt, in der Tat 30-förmig. Aus \Go{or-eq-561-8}{(8)} gewinnt man sogleich als eine Affektfunktion vierten Grades:
\[\EqKey{or-eq-561-9}\begin{aligned} \boldsymbol{A}_4&=\alpha_0\alpha_1\alpha_2\alpha_4+\alpha_1\alpha_2\alpha_3\alpha_5+\alpha_2\alpha_3\alpha_4\alpha_6+\alpha_0\alpha_3\alpha_4\alpha_5+\alpha_1\alpha_4\alpha_5\alpha_6 \\ &\quad+\alpha_0\alpha_2\alpha_5\alpha_6+\alpha_0\alpha_1\alpha_3\alpha_6, \end{aligned}\tag{9}\]
wo sich die Glieder in \Go{or-eq-561-8}{(8)} und \Go{or-eq-561-9}{(9)} rechts als supplementär entsprechen. Durch Ausübung der Substitution:
\[\alpha_0=\overline{\alpha}_0, \alpha_1=\overline{\alpha}_6, \alpha_2=\overline{\alpha}_5, \alpha_3=\overline{\alpha}_4, \alpha_4=\overline{\alpha}_3, \alpha_5=\overline{\alpha}_2, \alpha_6=\overline{\alpha}_1\tag{10}\]
gelangt man zu den Affektfunktionen:
\[\begin{aligned} \overline{\boldsymbol{A}}_3&=\overline{\alpha}_1\overline{\alpha}_2\overline{\alpha}_4+\overline{\alpha}_0\overline{\alpha}_1\overline{\alpha}_3+\overline{\alpha}_6\overline{\alpha}_0\overline{\alpha}_2+\overline{\alpha}_5\overline{\alpha}_6\overline{\alpha}_1+\overline{\alpha}_4\overline{\alpha}_5\overline{\alpha}_0+\overline{\alpha}_3\overline{\alpha}_4\overline{\alpha}_6+\overline{\alpha}_2\overline{\alpha}_3\overline{\alpha}_5, \\ \overline{\boldsymbol{A}}_4&=\overline{\alpha}_0\overline{\alpha}_6\overline{\alpha}_5\overline{\alpha}_3+\overline{\alpha}_6\overline{\alpha}_5\overline{\alpha}_4\overline{\alpha}_2+\overline{\alpha}_5\overline{\alpha}_4\overline{\alpha}_3\overline{\alpha}_1+\overline{\alpha}_4\overline{\alpha}_3\overline{\alpha}_2\overline{\alpha}_0+\overline{\alpha}_3\overline{\alpha}_2\overline{\alpha}_1\overline{\alpha}_6 \\ &\quad+\overline{\alpha}_2\overline{\alpha}_1\overline{\alpha}_0\overline{\alpha}_5+\overline{\alpha}_1\overline{\alpha}_0\overline{\alpha}_6\overline{\alpha}_4 \end{aligned}\]
der Gleichung \Go{or-eq-560-3}{(3)}.

Faßt man die Permutationsgruppe \(\mathfrak{G}_{168}\) der \(\alpha_{\nu}\) als eine endliche Gruppe „septenärer“ linearer Substitutionen auf, so gibt es nach dem Theorem von \Go{or-f-FR2-18}{S. 18} eine endliche Anzahl zugehöriger invarianter Formen, in denen alle diese Formen rational und ganz darstellbar sind. Den näheren Aufschluß hierüber gibt ein Theorem von \Sp{Gordan}, dem im \NFolio{FR2}{225}wesentlichen seine vorhin genannten Arbeiten gewidmet sind. Das Gordansche Theorem lautet: \emph{Die invarianten Formen der Permutations-\(\mathfrak{G}_{168}\) der \(\alpha_{\nu}\) sind rational und ganz darstellbar in den symmetrischen Grundfunktionen der \(\alpha_{\nu}\) und denjenigen Affektfunktionen, die aus den symmetrischen Grundfunktionen der \(\overline{\alpha}_{\nu}\), umgerechnet auf die \(\alpha_{\nu}\), erhalten werden. Dabei sind die Grundfunktionen \(s_6\), \(s_7\) und die aus \(\overline{s}_6\), \(\overline{s}_7\) entstehenden Affektfunktionen rational durch die übrigen darstellbar; zwischen den letzteren aber besteht noch eine Relation, in der \(s_5\) und die „Affektfunktion“ \(\overline{s}_5\) auf den sechsten Grad ansteigen.} Betreffs des Beweises muß auf die Gordansche Darstellung selbst verwiesen werden.

Die von \(\overline{s}_4\) gelieferte Affektfunktion ist, abgesehen von symmetrischen Gliedern und dem Faktor 12:
\[\sum_{\nu}(\alpha_{\nu+3}+\alpha_{\nu+5}+\alpha_{\nu+6})\alpha_{\nu+3}\alpha_{\nu+5}\alpha_{\nu+6}.\]
Um daraufhin z. B. die Funktion \(\boldsymbol{A}_4\) dem Gordanschen Satze entsprechend darzustellen, zerlege man das Produkt \(s_1\boldsymbol{A}_3\) in die beiden Summen:
\[\begin{aligned} s_1\boldsymbol{A}_3&=\sum_{\nu}(\alpha_{\nu}+\alpha_{\nu+1}+\alpha_{\nu+2}+\alpha_{\nu+4})\alpha_{\nu+3}\alpha_{\nu+5}\alpha_{\nu+6} \\ &\quad+\sum_{\nu}(\alpha_{\nu+3}+\alpha_{\nu+5}+\alpha_{\nu+6})\alpha_{\nu+3}\alpha_{\nu+5}\alpha_{\nu+6}. \end{aligned}\]
Die erste Summe erweist sich als mit \((s_4-\boldsymbol{A}_4)\) gleich, so daß wir, da \(s_1=0\) ist, die Darstellung:
\[\boldsymbol{A}_4=s_4+\sum_{\nu}(\alpha_{\nu+3}+\alpha_{\nu+5}+\alpha_{\nu+6})\alpha_{\nu+3}\alpha_{\nu+5}\alpha_{\nu+6}\]
finden.

Die Permutationen der Galoisschen \(\mathfrak{G}_{168}\) lassen sich mittels der Affektfunktion \(\boldsymbol{A}_4\) sehr leicht charakterisieren. Man beachte zunächst, daß die Permutationen durchweg \emph{gerade} sind. Das einzelne Glied von \(\boldsymbol{A}_4\) wird dann durch drei Permutationen der Periode 2 in sich übergeführt, die die anderen sechs Glieder unter sich permutieren. So haben wir für das erste Glied die Permutationen:
\[(\alpha_0, \alpha_1)\cdot(\alpha_2, \alpha_4),\quad (\alpha_0, \alpha_2)\cdot(\alpha_4, \alpha_1),\quad (\alpha_0, \alpha_4)\cdot(\alpha_1, \alpha_2).\tag{11}\]
Insgesamt liefern alle sieben Glieder von \(\boldsymbol{A}_4\) auf diese Weise \emph{die 21 Permutationen der Periode} 2. Man bilde ferner aus den vier Faktoren des ersten Gliedes von \(\boldsymbol{A}_4\) die vier Tripel. Jedes geht durch zwei einander inverse zyklische Permutationen der Periode 3 in sich über. Jeder dieser Permutationen hat man noch eine zyklische Permutation der am ersten Gliede nicht beteiligten \(\alpha_3\), \(\alpha_5\), \(\alpha_6\) hinzuzufügen, und zwar nach folgender Regel:
\[\left\{\begin{aligned} (\alpha_1, \alpha_2, \alpha_4)\cdot(\alpha_6, \alpha_5, \alpha_3),\quad (\alpha_4, \alpha_2, \alpha_1)\cdot(\alpha_3, \alpha_5, \alpha_6), \\ (\alpha_0, \alpha_4, \alpha_2)\cdot(\alpha_6, \alpha_5, \alpha_3),\quad (\alpha_2, \alpha_4, \alpha_0)\cdot(\alpha_3, \alpha_5, \alpha_6), \\ (\alpha_0, \alpha_1, \alpha_4)\cdot(\alpha_6, \alpha_5, \alpha_3),\quad (\alpha_4, \alpha_1, \alpha_0)\cdot(\alpha_3, \alpha_5, \alpha_6), \\ (\alpha_2, \alpha_1, \alpha_0)\cdot(\alpha_6, \alpha_5, \alpha_3),\quad (\alpha_0, \alpha_1, \alpha_2)\cdot(\alpha_3, \alpha_5, \alpha_6). \end{aligned}\right.\tag{12}\] \NFolio{FR2}{226}Die 56 von allen sieben Gliedern von \(\boldsymbol{A}_4\) entsprechend gelieferten Permutationen sind \emph{die 56 Permutationen der Periode} 3 in der \(\mathfrak{G}_{168}\). Das erste Glied geht durch sechs Permutationen der Periode 4 in sich über, die man \((\alpha_0,\penalty300  \alpha_i,\penalty300  \alpha_k,\penalty300  \alpha_l)\) schreiben kann, wo \(\alpha_i\), \(\alpha_k\), \(\alpha_l\) die sechs Anordnungen der \(\alpha_1\), \(\alpha_2\), \(\alpha_4\) durchlaufen soll. Diese Permutationen sind nur erst ungerade. Man hat jeder noch eine Transposition zweier unter den \(\alpha_3\), \(\alpha_5\), \(\alpha_6\) anzufügen:
\[\left\{\begin{aligned} (\alpha_0, \alpha_1, \alpha_2, \alpha_4)\cdot(\alpha_5, \alpha_6),\quad (\alpha_0, \alpha_4, \alpha_2, \alpha_1)\cdot(\alpha_5, \alpha_6), \\ (\alpha_0, \alpha_2, \alpha_1, \alpha_4)\cdot(\alpha_6, \alpha_3),\quad (\alpha_0, \alpha_4, \alpha_1, \alpha_2)\cdot(\alpha_6, \alpha_3), \\ (\alpha_0, \alpha_1, \alpha_4, \alpha_2)\cdot(\alpha_3, \alpha_5),\quad (\alpha_0, \alpha_2, \alpha_4, \alpha_1)\cdot(\alpha_3, \alpha_5). \end{aligned}\right.\tag{13}\]
In dieser Weise liefern die sieben Glieder von \(\boldsymbol{A}_4\) \emph{die 42 Permutationen der Periode} 4 unserer \(\mathfrak{G}_{168}\). In jedem der acht zyklischen Teiler \(\mathfrak{G}_{7}\) ist eine Permutation \((\alpha_0,\penalty300  \alpha_1,\penalty300  \alpha_i,\penalty300  \alpha_k,\penalty300  \alpha_l,\penalty300  \alpha_m,\penalty300  \alpha_n)\) enthalten, aus der der Teiler \(\mathfrak{G}_{7}\) herstellbar ist. Jedenfalls ist einer dieser Teiler aus:
\[\EqKey{or-eq-564-14}(\alpha_0, \alpha_1, \alpha_2, \alpha_3, \alpha_4, \alpha_5, \alpha_6)\tag{14}\]
erzeugbar. Die übrigen sieben Permutationen \((\alpha_0,\penalty300  \alpha_1,\penalty300  \alpha_i,\penalty300  \cdots)\) kann man aus \Go{or-eq-564-14}{(14)} vermöge der Transformation durch jene sieben Permutationen der \(\mathfrak{G}_{168}\) herstellen, die \(\alpha_0\) und \(\alpha_1\) entweder unverändert lassen oder austauschen. Es sind dies erstlich die drei Permutationen:
\[(\alpha_2, \alpha_3)\cdot(\alpha_4, \alpha_6),\quad (\alpha_2, \alpha_4)\cdot(\alpha_3, \alpha_6),\quad (\alpha_2, \alpha_6)\cdot(\alpha_3, \alpha_4),\]
die die Permutation \Go{or-eq-564-14}{(14)} bzw. in:
\[\EqKey{or-eq-564-15}\left\{\begin{gathered} (\alpha_0, \alpha_1, \alpha_3, \alpha_2, \alpha_6, \alpha_5, \alpha_4),\quad (\alpha_0, \alpha_1, \alpha_4, \alpha_6, \alpha_2, \alpha_5, \alpha_3), \\ (\alpha_0, \alpha_1, \alpha_6, \alpha_4, \alpha_3, \alpha_5, \alpha_2) \end{gathered}\right.\tag{15}\]
transformieren, sodann aber die vier Permutationen:
\[\begin{gathered} (\alpha_0, \alpha_1)\cdot(\alpha_2, \alpha_4),\quad (\alpha_0, \alpha_1)\cdot(\alpha_3, \alpha_6), \\ (\alpha_2, \alpha_3, \alpha_4, \alpha_6)\cdot(\alpha_0, \alpha_1),\quad (\alpha_2, \alpha_6, \alpha_4, \alpha_3)\cdot(\alpha_0, \alpha_1), \end{gathered}\]
die \Go{or-eq-564-14}{(14)} bzw. in die inversen der folgenden vier Permutationen transformieren:
\[\EqKey{or-eq-564-16}\left\{\begin{aligned} (\alpha_0, \alpha_1, \alpha_6, \alpha_5, \alpha_2, \alpha_3, \alpha_4),\quad (\alpha_0, \alpha_1, \alpha_3, \alpha_5, \alpha_4, \alpha_6, \alpha_2), \\ (\alpha_0, \alpha_1, \alpha_2, \alpha_5, \alpha_6, \alpha_4, \alpha_3),\quad (\alpha_0, \alpha_1, \alpha_4, \alpha_5, \alpha_3, \alpha_2, \alpha_6). \end{aligned}\right.\tag{16}\]
Aus den acht Permutationen \Go{or-eq-564-14}{(14)}, \Go{or-eq-564-15}{(15)} und \Go{or-eq-564-16}{(16)} entstehen durch Wiederholung \emph{die 48 Permutationen der Periode} 7 in der \(\mathfrak{G}_{168}\).

\Head{\SecKey{2.2-s5}\HeadMark{2.2-h565}{§ 5. Zurückführung der Gleichung siebenten Grades auf das Formenproblem der Kleinschen Gruppe}§ 5. Zurückführung der Gleichung siebenten Grades auf das Formenproblem der Kleinschen Gruppe.}
Wie schon bemerkt, hat \Sp{Klein} die Lösung der allgemeinen Gleichung siebenten Grades \Go{or-eq-559-1}{(1)} \Go{or-f-FR2-223}{S. 223} mit einer Galoisschen Gruppe \(\mathfrak{G}_{168}\) \emph{rational} auf das Formenproblem der ternären \(\mathfrak{G}_{168}\) zurückführen können\Fn{Vgl. „Ges. Abhandl.“ II, 407.}. Wir \NFolio{FR2}{227}beweisen diese Möglichkeit nach einem neuen ganz einfachen Verfahren und vermeiden hierbei den Gebrauch der siebenten Einheitswurzel \(\varepsilon\), adjungieren vielmehr nur die quadratische Irrationalität \(\theta\).

Man führe zunächst neben den oktaedrischen Punktkoordinaten \(x_1\), \(x_2\), \(x_3\) die zugehörigen Linienkoordinaten \(u_1\), \(u_2\), \(u_3\) ein. Sie transformieren sich zu den \(x\) „kontragredient“, d. h. so, daß \((u_1x_1+u_2x_2+u_3x_3)\) stets absolut invariant ist. Die den beiden Substitutionen \Go{or-eq-491-19}{(19)} \Go{or-f-FR2-193}{S. 193} entsprechenden erzeugenden Substitutionen der Kleinschen Gruppe in Linienkoordinaten sind dann:
\[\left\{\begin{aligned} 2u_1'&=-\overline{\theta}u_1-u_2+u_3, \\ 2u_2'&=\overline{\theta}u_1-u_2+u_3, \\ 2u_3'&=\theta u_2+\theta u_3, \end{aligned}\right.\tag{\(S\)}\]
\[u_1'=-u_1,\quad u_2'=-u_2,\quad u_3'=u_3,\tag{\(T\)}\]
so daß die in Linienkoordinaten geschriebenen Substitutionen einfach konjugiert komplex zu denen in Punktkoordinaten sind.

Die 21 Perspektivitätszentren werden durch Nullsetzen ebenso vieler linearer Formen \(P_0(u_1, u_2, u_3)\), \(P_1(u_1, u_2, u_3)\), \(\cdots\), \(P_{20}(u_1, u_2, u_3)\) dargestellt, die aus den Formen \Go{or-eq-494-1}{(1)} \Go{or-f-FR2-194}{S. 194} für die Perspektivitätsachsen als ihnen konjugiert sofort abgeschrieben werden können:
\[\left\{\begin{aligned} P_0&=2u_1, &\quad P_7&=2u_2, &\quad P_{14}&=2u_3, \\ P_1&=-\overline{\theta}u_1-u_2+u_3, &\quad P_8&=\overline{\theta}u_1-u_2+u_3, &\quad P_{15}&=\theta u_2+\theta u_3, \\ P_2&=\theta u_1+\theta u_3, &\quad P_9&=u_1-\overline{\theta}u_2-u_3, &\quad P_{16}&=u_1+\overline{\theta}u_2-u_3, \\ P_3&=-u_1+\overline{\theta}u_2-u_3, &\quad P_{10}&=u_1+\overline{\theta}u_2+u_3, &\quad P_{17}&=\theta u_1-\theta u_3, \\ P_4&=-u_1+u_2+\overline{\theta}u_3, &\quad P_{11}&=\theta u_1+\theta u_2, &\quad P_{18}&=-u_1+u_2-\overline{\theta}u_3, \\ P_5&=\overline{\theta}u_1+u_2+u_3, &\quad P_{12}&=-\theta u_2+\theta u_3, &\quad P_{19}&=\theta\Sic{61} u_1-u_2-u_3, \\ P_6&=-\theta u_1+\theta u_2, &\quad P_{13}&=-u_1-u_2+\overline{\theta}u_3, &\quad P_{20}&=u_1+u_2+\overline{\theta}u_3. \end{aligned}\right.\tag{1}\]
Bei Ausübung von \(S\) und \(T\) verhalten sich die Formen \(P(u_1, u_2, u_3)\) genau so wie die Formen \(p(x_1, x_2, x_3)\), worüber \Go{or-f-FR2-194}{S. 194} ff. zu vergleichen ist:
\[(P_0, P_1, P_2, \cdots, P_6)\cdot(P_7, P_8, P_9, \cdots, P_{13})\cdot(P_{14}, P_{15}, P_{16}, \cdots, P_{20}),\tag{\(S\)}\]
\[\left\{\begin{aligned} P_0'&=-P_0, &\quad P_1'&=P_5, &\quad P_2'&=-P_{17}, &\quad P_3'&=P_9, \\ P_4'&=-P_{18}, &\quad P_5'&=-P_1\Sic{62}, &\quad P_6'&=-P_6, &\quad P_7'&=-P_7, \\ P_8'&=-P_{19}, &\quad P_9'&=P_3, &\quad P_{10}'&=-P_{16}, &\quad P_{11}'&=-P_{11}, \\ P_{12}'&=P_{15}, &\quad P_{13}'&=P_{20}, &\quad P_{14}'&=P_{14}, &\quad P_{15}'&=P_{12}, \\ P_{16}'&=-P_{10}, &\quad P_{17}'&=-P_2, &\quad P_{18}'&=-P_4, &\quad P_{19}'&=-P_8, \\ P_{20}'&=P_{13}. \end{aligned}\right.\tag{\(T\)}\]

\NFolio{FR2}{228}Das nächste Ziel soll nun sein, aus den sieben Wurzeln \(\alpha_{\nu}\) der Gleichung \(f(x)=0\) ein System von 21 konjugierten Funktionen herzustellen, die sich gegenüber den erzeugenden Permutationen:
\[S=(\alpha_0, \alpha_1, \alpha_2, \alpha_3, \alpha_4, \alpha_5, \alpha_5\Sic{63}, \alpha_6),\quad T=(\alpha_1, \alpha_5)\cdot(\alpha_2, \alpha_3)\]
genau so verhalten wie die Formen \(P\). Es ist leicht zu sehen, wie man Funktionen dieser Art bilden kann. Man überlege, daß das Zentrum \(P_0=0\) durch die Substitutionen einer diedrischen \(\mathfrak{G}_{8}\) in sich transformiert wird, die aus den beiden Substitutionen:
\[\EqKey{or-eq-569-2}\left\{\begin{aligned} u_1'&=u_1, &\quad u_2'&=u_3, &\quad u_3'&=-u_2, \\ u_1'&=-u_1, &\quad u_2'&=-u_2, &\quad u_3'&=u_3 \end{aligned}\right.\tag{2}\]
erzeugbar ist. Die erste liefert einen zyklischen Teiler \(\mathfrak{G}_{4}\), bei dem \(P_0\) absolut invariant ist; bei den übrigen vier Substitutionen erleidet \(P_0\) Zeichenwechsel. Den Substitutionen \Go{or-eq-569-2}{(2)} entsprechen die Permutationen:
\[\EqKey{or-eq-569-3}(\alpha_1, \alpha_5)\cdot(\alpha_2, \alpha_6, \alpha_3, \alpha_4),\quad (\alpha_1, \alpha_5)\cdot(\alpha_2, \alpha_3),\tag{3}\]
wie man durch Rückgang auf die Formen \Go{or-eq-510-1}{(1)} \Go{or-f-FR2-201}{S. 201}, die ja die gleichen Permutationen erfahren, feststellt. Man hat nun aus den \(\alpha_{\nu}\) eine gegenüber der \(\mathfrak{G}_{168}\) von Zeichenwechseln abgesehen 21-förmige Funktion herzustellen, die bei der ersten Permutation \Go{or-eq-569-3}{(3)} unverändert bleibt und bei der zweiten Zeichenwechsel erfährt. Die einfachsten Funktionen, die diesen Anforderungen genügen, sind die zweiten Grades:
\[\EqKey{or-eq-569-4}(\alpha_1-\alpha_5)(\alpha_2+\alpha_3-\alpha_4-\alpha_6)\tag{4}\]
und die kubische Funktion:
\[\EqKey{or-eq-569-5}(\alpha_1-\alpha_5)(\alpha_2\alpha_3-\alpha_4\alpha_6).\tag{5}\]
Man würde indessen mit diesen Funktionen unmittelbar noch nicht zum Ziele kommen, und zwar deshalb nicht, weil eine alsbald aufzustellende bilineare Form identisch verschwinden würde. Doch genügt es für unsere Zwecke, wenn wir in beiden Fällen den Faktor \(\alpha_0^{2}\) hinzufügen, der die von den Funktionen erfüllten Bedingungen nicht stört\Fn{Die Wurzel \(\alpha_0\) tritt in den Permutationen \Go{or-eq-569-3}{(3)} nicht auf.}.

Indem wir etwa die Funktion \Go{or-eq-569-4}{(4)} bevorzugen, fügen wir den Faktor \(\alpha_0^{2}\) hinzu und stellen durch wiederholte Ausübung von \(S\) und \(T\) die 21 Funktionen her:
\[\left\{\begin{aligned} A_{\nu}&=\alpha_{\nu}^{2}(\alpha_{\nu+1}-\alpha_{\nu+5})(\alpha_{\nu+2}+\alpha_{\nu+3}-\alpha_{\nu+4}-\alpha_{\nu+6}), \\ A_{\nu+7}&=\alpha_{\nu}^{2}(\alpha_{\nu+2}-\alpha_{\nu+3})(\alpha_{\nu+4}+\alpha_{\nu+6}-\alpha_{\nu+1}-\alpha_{\nu+5}),\quad \nu=0, 1, 2, \cdots, 6. \\ A_{\nu+14}&=\alpha_{\nu}^{2}(\alpha_{\nu+4}-\alpha_{\nu+6})(\alpha_{\nu+1}+\alpha_{\nu+5}-\alpha_{\nu+2}-\alpha_{\nu+3}), \end{aligned}\right.\tag{6}\]
Schreibt man sich das System ganz aus, so erkennt man unmittelbar, daß diese 21 Funktionen sich bei Ausübung der Permutationen \(S\) und \(T\) genau wie die linearen Formen \(P\) substituieren.

\NFolio{FR2}{229}Man bilde nun die Summe der 21 Produkte \(A_kP_k\), die man als Funktion von \(u_1\), \(u_2\), \(u_3\) und von \(\alpha_0\), \(\alpha_1\), \(\cdots\), \(\alpha_6\) durch \(h(u|\alpha)\) bezeichne:
\[\EqKey{or-eq-571-7}h(u|\alpha)=\sum_{k=0}^{20}A_k(\alpha)P_k(u).\tag{7}\]
Dann besteht der Satz: \emph{Die Funktion \(h(u|\alpha)\) ist absolut invariant, so oft die \(u\) einer Substitution der Kleinschen Gruppe unterworfen werden und die \(\alpha\) die entsprechende Permutation erfahren.} Man ordne die Funktion \Go{or-eq-571-7}{(7)} nach den \(u\) an und findet:
\[h(u|\alpha)=u_1x_1(\alpha)+u_2x_2(\alpha)+u_3x_3(\alpha),\tag{8}\]
wo die \(x(\alpha)\) die drei folgenden Funktionen der Wurzeln \(\alpha\) sind:
\[\EqKey{or-eq-571-9}\left\{\begin{aligned} x_1(\alpha)&=(2A_0-A_3-A_4+A_9+A_{10}-A_{13}+A_{16}-A_{18}+A_{20}) \\ &\quad+\theta(A_2-A_6+A_{11}+A_{17})+\overline{\theta}(-A_1+A_5+A_8+A_{19}), \\ x_2(\alpha)&=(-A_1+A_4+A_5+2A_7-A_8-A_{13}+A_{18}-A_{19}+A_{20}) \\ &\quad+\theta(A_6+A_{11}-A_{12}+A_{15})+\overline{\theta}(A_3-A_9+A_{10}+A_{16}), \\ x_3(\alpha)&=(A_1-A_3+A_5+A_8-A_9+A_{10}+2A_{14}-A_{16}-A_{19}) \\ &\quad+\theta(A_2+A_{12}+A_{15}-A_{17})+\overline{\theta}(A_4+A_{13}-A_{18}+A_{20}). \end{aligned}\right.\tag{9}\]
Wir gelangen wegen der Invarianz von \(h(u|\alpha)\) zu dem wichtigen Satze: \emph{Die drei Funktionen vierten Grades der Wurzeln \(\alpha_{\nu}\), die in} \Go{or-eq-571-9}{(9)} \emph{gewonnen sind, erfahren die Substitutionen der in Punktkoordinaten geschriebenen ternären Kleinschen Gruppe \(\mathfrak{G}_{168}\), falls die \(\alpha\) den Permutationen der Galoisschen Gruppe der Gleichung \(f(x)=0\) unterworfen werden.} In der Tat substituieren sich ja die \(x(\alpha)\) mit den \(u\) kontragredient, also kogredient mit den ursprünglichen Punktkoordinaten. Es bleibt nur noch übrig zu beweisen, daß die Ausdrücke \Go{or-eq-571-9}{(9)} nicht identisch verschwinden. Würden sie aber identisch verschwinden, so würde dies auch dann zutreffen, wenn man \(\alpha_3=\alpha_4=\alpha_5=\alpha_6=0\) setzt. In diesem Falle findet man indessen:
\[\begin{aligned} x_1(\alpha)&=\alpha_0\alpha_1\alpha_2\left(2\alpha_0-\alpha_1-\alpha_2-\theta(\alpha_1-\alpha_2)\right), \\ x_2(\alpha)&=\alpha_0\alpha_1\alpha_2\left(\alpha_1+\alpha_2-2\alpha_0-\theta(\alpha_1-\alpha_2)\right), \\ x_3(\alpha)&=\alpha_0\alpha_1\alpha_2(\alpha_1-\alpha_2)\overline{\theta}, \end{aligned}\]
wobei von der Relation \(\theta+\overline{\theta}+1=0\) Gebrauch gemacht wurde\Fn{Hätte man unmittelbar die Funktion \Go{or-eq-569-4}{(4)} oder \Go{or-eq-569-5}{(5)} genommen oder auch nur \(\alpha_0\) hinzugesetzt, so wäre man auf entsprechendem Wege zu identisch verschwindenden Ausdrücken \(x(\alpha)\) gelangt.}.

Die ternäre Kleinsche Gruppe \(\mathfrak{G}_{168}\) ist bei diesen Rechnungen in ihrer oben neu eingeführten auf das oktaedrische Koordinatensystem bezogenen Gestalt benutzt. Dies ist in algebraischer Hinsicht wichtig, weil, wie schon hervorgehoben wurde, auf diese Weise der Gebrauch der \NFolio{FR2}{230}siebenten Einheitswurzel \(\varepsilon\) vermieden wird und nur die quadratische Irrationalität \(\theta\) zu adjungieren ist.

Durch die Gleichungen \Go{or-eq-571-9}{(9)} ist nun in der Tat die Aufgabe der Lösung unserer allgemeinen Gleichung siebenten Grades \(f(x)=0\) mit einer Galoisschen Gruppe \(\mathfrak{G}_{168}\) rational auf das Formenproblem der ternären Gruppe \(\mathfrak{G}_{168}\) zurückgeführt. Wir tragen für die \(x\) in die rechten Seiten der Gleichungen \Go{or-eq-525-4}{(4)}, \Go{or-eq-526-7}{(7)} und \Go{or-eq-527-12}{(12)} \Go{or-f-FR2-208}{S. 208} ff. die Ausdrücke \Go{or-eq-571-9}{(9)} in den \(\alpha_{\nu}\) ein und erhalten dadurch vier rationale ganze Funktionen der \(\alpha_{\nu}\), die gegenüber der \(\mathfrak{G}_{168}\) invariant sind und sich demnach auf Grund des Gordanschen Satzes (\Go{or-f-FR2-225}{S. 225}) rational und ganz in den Koeffizienten \(\alpha_k\), \(\overline{\alpha}_k\)\Sic{64} der Gleichungen \Go{or-eq-559-1}{(1)} und \Go{or-eq-560-3}{(3)} \Go{or-f-FR2-223}{S. 223} darstellen lassen\Fn{Die Koeffizienten \(\overline{\alpha}_k\)\Sic{65} von \Go{or-eq-560-3}{(3)} sind bei gegebener Gleichung \Go{or-eq-559-1}{(1)} als deren Affektfunktionen „rational bekannt“.}. Die Aufgabe, bei gegebenen Werten dieser vier Funktionen die \(x_1\), \(x_2\), \(x_3\) zu berechnen, ist das „Formenproblem“ der Kleinschen Gruppe: \emph{Nach Adjunktion der numerischen Irrationalität zweiten Grades \(\theta\) ist die Lösung der Gleichung siebenten Grades \(f(x)=0\) mit Galoisscher \(\mathfrak{G}_{168}\) auf das Formenproblem der Kleinschen Gruppe rational reduziert, welches letztere die Galoissche Resolvente jener Gleichung vertritt und seinen „Normalcharakter“ dadurch kennzeichnet, daß alle 168 Lösungen in einer unter ihnen mit Hilfe von \(\theta\) linear darstellbar sind.}

\Sp{Klein} hat noch das Problem behandelt, daß\Sic{66} „allgemeine“ Formenproblem der ternären Gruppe \(\mathfrak{G}_{168}\) auf ein „spezielles“ mit \(F=0\) zu reduzieren, und findet, daß hierzu die Lösung einer akzessorischen biquadratischen Gleichung hinreichend und notwendig ist\Fn{Vgl. „Ges. Abhandl.“ II, 421.}. Es gilt dabei, einem beliebigen Punkte \((x_1, x_2, x_3)\) der Koordinatenebene in kovarianter Weise einen Punkt \((y_1, y_2, y_3)\) auf der Kurve vierten Grades \(F=0\) zuzuordnen. Dies kann z. B. in der Art geschehen, daß man die \emph{lineare Polare} des Punktes \((x_1, x_2, x_3)\) in bezug auf die Kurve vierten Grades mit dieser Kurve zum Durchschnitt bringt, was die beiden Gleichungen liefert:
\[\begin{gathered} x_1\left(2x_1^{2}+3\overline{\theta}(x_2^{2}+x_3^{2})\right)y_1+x_2\left(2x_2^{2}+3\overline{\theta}(x_3^{2}+x_1^{2})\right)y_2 \\ +x_3\left(2x_3^{2}+3\overline{\theta}(x_1^{2}+x_2^{2})\right)y_3=0, \\ y_1^{4}+y_2^{4}+y_3^{4}+3\overline{\theta}(y_2^{2}y_3^{2}+y_3^{2}y_1^{2}+y_1^{2}y_2^{2})=0. \end{gathered}\]
Zur Bestimmung eines der vier Schnittpunkte ist hier in der Tat eine Gleichung vierten Grades zu lösen. Diese Entwicklungen würden wichtiger sein, wenn man bei der transzendenten Lösung des Formenproblems der Kleinschen Gruppe allein auf elliptische Modulfunktionen (Fall \(F=0\)) angewiesen wäre und dann allerdings eine „akzessorische“ Gleichung in Kauf nehmen müßte. Dies ist indessen keineswegs der Fall.

\NFolio{FR2}{231}\Head{\SecKey{2.2-s6}\HeadMark{2.2-h575}{§ 6. Lösung der speziellen Formenprobleme der Kleinschen Gruppe}§ 6. Lösung der speziellen Formenprobleme der Kleinschen Gruppe.}
Daß die Lösung des Formenproblems der Kleinschen Gruppe nicht im Gebiete der Algebra zu suchen ist, ist aus dem nicht-metazyklischen Charakter der \(\mathfrak{G}_{168}\) bekannt. Um die Abhängigkeit der \(x_1\), \(x_2\), \(x_3\) von den Werten der Formen \(F\), \(\Phi\), \(\Psi\), \(X\) oder auch die der \(z_1\), \(z_2\), \(z_3\) von den Werten der \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\), \(\boldsymbol{X}\) zu beschreiben, muß man demnach zu den Hilfsmitteln der die Algebra überschreitenden Funktionentheorie seine Zuflucht nehmen. Der Grundgedanke ist dabei, \emph{daß man die Abhängigkeit der \(x_1\), \(x_2\), \(x_3\) von den \(F\), \(\Phi\), \(\Psi\), \(X\) nicht direkt betrachtet, sondern zwischen beide Größensysteme eine neue Veränderliche \(\zeta\) oder zwei homogene Veränderliche \(\zeta_1\), \(\zeta_2\), die aus \(F\), \(\Phi\), \(\Psi\), \(X\) zu berechnen sind, einschaltet, in denen alsdann sowohl die Formen \(F\), \(\Phi\), \(\Psi\), \(X\) wie auch insbesondere die \(x_1\), \(x_2\), \(x_3\) eindeutig darstellbar sind.} Es handelt sich hier um eine sogenannte „\emph{uniformisierende Variable}“ \(\zeta\), deren Existenz und Eigenart durch das „\emph{Grenzkreistheorem}“ der automorphen Funktionen gegeben ist\Fn{Vgl. „Ges. Abhandl.“ III, 627 und „Autom. Funkt.“ II, 408 ff.}.

Dieses Theorem ist hier allerdings nur in den allerniedersten Fällen heranzuziehen. Es sei eine Riemannsche Fläche des Geschlechts \(p=0\), also etwa eine Ebene, gegeben, und auf ihr seien beliebige \(n\) Punkte \(e_1\), \(e_2\), \(\cdots\), \(e_n\) markiert, denen wir \(n\) ganze Zahlen \(l_1\), \(l_2\), \(\cdots\), \(l_n\), die \(\geqq 2\) sind, zuordnen. Man sagt, die Ebene (Riemannsche Fläche) habe die „Signatur“ \((0,\penalty300  n; l_1,\penalty300  l_2,\penalty300  \cdots,\penalty300  l_n)\), wobei die erste Zahl das Geschlecht darstellt. Dann existiert nach dem genannten Theorem auf der Ebene eine und im wesentlichen auch nur eine „linear-polymorphe Funktion“ \(\zeta\)\Fn{Im allgemeinen unendlich-vieldeutige Funktion, die sich bei Umläufen um die Punkte \(e\) linear gebrochen mit reellen Koeffizienten substituiert.}, die die geeignet zerschnittene Ebene auf den \textbf{DB} einer reellen Substitutionsgruppe, in Gestalt eines der „positiven \(\zeta\)-Halbebene“ angehörenden Polygons mit \(n\) „festen Ecken“ der Winkel \(\frac{2\pi}{l_1}\), \(\frac{2\pi}{l_2}\), \(\cdots\), \(\frac{2\pi}{l_n}\), abbildet. Man erteilt diesem \textbf{DB} gleichfalls die „Signatur“ \((0,\penalty300  n; l_1,\penalty300  l_2,\penalty300  \cdots,\penalty300  l_n)\). Das \((2n-6)\)-fache Kontinuum\Fn{Drei von den \(n\) Punkten \(e\) kann man durch lineare Substitution an fest vorgeschriebene Stellen bringen. Es bleiben dann noch \((n-3)\) „komplexe“ Werte \(e\) frei wählbar, so daß tatsächlich ein \(2(n-3)\)-faches Kontinuum vorliegt.} der signierten Ebenen ist umkehrbar eindeutig auf das \((2n-6)\)-fache Kontinuum der \textbf{DB} dieser Signatur bezogen\Fn{Man vgl. wegen alles Näheren „Autom. Funkt.“ I, 383 ff. und II, 440 ff.}. Es kommen weiterhin nur die beiden niedersten Fälle \(n=3\) und \(n=4\) zur Benutzung. Im ersten Falle hat man stets einen symmetrischen \textbf{DB}. Beschreibt man durch die drei Punkte \(e_1\), \(e_2\), \(e_3\) einen Kreis, so wird das Innere (und ebenso das Äußere) dieses Kreises auf ein Kreisbogendreieck der Winkel \(\frac{\pi}{l_1}\), \(\frac{\pi}{l_2}\), \(\frac{\pi}{l_3}\) der \(\zeta\)-Halbebene abgebildet, und wir gelangen, der ganzen Substitutionsgruppe entsprechend, \NFolio{FR2}{232}zu einer schlichten Bedeckung der ganzen \(\zeta\)-Halbebene mit einem Netze solcher Dreiecke\Fn{Die wenigen niederen Fälle, in denen das Netz die ganze \(\zeta\)-Ebene bedeckt, gelten im Texte als ausgeschlossen.}. Im Falle \(n=4\) ist indessen der symmetrische Fall ein besonderer.

Liegt beim Formenproblem der Kleinschen Gruppe der besondere Fall \(F=0\) vor, so kann man entsprechend den Entwicklungen von \Go{or-f-FR2-182}{S. 182} ff. das Formenproblem auch durch \emph{Modulfunktionen} lösen. Doch ist das im Sinne der eben gegebenen Darlegungen als ein Umweg anzusehen. Indessen gelangen wir hier zu der einzigen Entwicklung, die bisher wirklich durchgeführt ist, und zwar unter Gebrauch der Wendedreieckskoordinaten \(z_1\), \(z_2\), \(z_3\). Es sollen hier nur die Ergebnisse zusammengestellt werden; wegen aller weiteren Ausführungen ist auf „Modulfunktionen“ zu verweisen. Im Falle \(\boldsymbol{F}=0\) berechnen sich zunächst die Modulformen erster Stufe \(g_2\), \(g_3\) und \(\Delta\) (vgl. \Go{or-f-FR2-86}{S. 86}) aus den Formen \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\), \(\boldsymbol{X}\) der Kleinschen Gruppe auf Grund der Gleichungen\Fn{Vgl. „Modulf.“ I, 737.}:
\[\boldsymbol{\Phi}=-\Delta,\quad \boldsymbol{\Psi}=12g_2\Delta^{2},\quad \boldsymbol{X}=216g_3\Delta^{3}.\tag{1}\]
Aus \(g_2\), \(g_3\) und \(\Delta\) berechnet man dann die Perioden \(\omega_1\), \(\omega_2\) nach den Regeln von \Go{or-f-FR2-89}{S. 89} ff., womit man die uniformisierenden Variablen sowie weiter die Entwicklungsgröße \(q=e^{\pi i\omega}\) besitzt. Die Lösung des Formenproblems der Kleinschen Gruppe wird dann einfach dadurch geleistet, daß man \(z_1\), \(z_2\), \(z_3\) als Modulfunktionen siebenter Stufe auffaßt und als solche analytisch darstellt. Dies geschieht durch die Reihenentwicklungen (vgl. „Modulf.“ II, 393):
\[\EqKey{or-eq-578-2}\left\{\begin{aligned} z_1&=-\left(\frac{2\pi}{\omega_2}\right)^{2}q^{\frac{8}{7}}(1-4q^{2}+3q^{4}+5q^{6}+\cdots), \\ z_2&=+\left(\frac{2\pi}{\omega_2}\right)^{2}q^{\frac{4}{7}}(1-3q^{2}-q^{4}+8q^{6}+\cdots), \\ z_3&=+\left(\frac{2\pi}{\omega_2}\right)^{2}q^{\frac{2}{7}}(1-3q^{2}+*+4q^{6}+\cdots), \end{aligned}\right.\tag{2}\]
wo durch den Stern in der dritten Reihe darauf aufmerksam gemacht wird, daß das Glied mit \(q^{4}\) ausfällt\Fn{Es liegt hier nur insofern eine kleine Unstimmigkeit vor, als der bisher stets mit \(S\) bezeichneten Substitution nicht die so bezeichnete erzeugende Substitution \(\omega_1'=\omega_1+\omega_2\), \(\omega_2'=\omega_2\) der Modulgruppe entspricht, sondern deren inverse Substitution \(\omega_1'=\omega_1-\omega_2\), \(\omega_2'=\omega_2\).}. Die Koeffizienten sind durchweg ganze Zahlen, die nach einem einfachen zahlentheoretischen Gesetz aus den Exponenten abgeleitet werden können (vgl. „Modulf.“ II, 583). Endlich findet man Darstellungen der \(z\) durch die \(\vartheta_1\)-Funktion in „Modulf.“ II, 394.

\NFolio{FR2}{233}Würde man, der älteren Auffassung folgend, nicht mit dem Galoisschen Problem arbeiten, sondern mit den niedersten Resolventen, nämlich denen achten und siebenten Grades, so würden im Falle \(\boldsymbol{F}=0\) an Stelle des Formenproblems die Modular- und Multiplikatorgleichungen für Transformation siebenten Grades der elliptischen Funktionen und ihre Resolventen siebenten Grades treten. Man würde dann deren Wurzeln als Modulfunktionen bzw. -formen siebenter Stufe in Reihen nach \(q\) darzustellen haben.

In den vorhin allgemein entwickelten Ansatz ordnet sich nun der Gebrauch der Modulfunktionen in folgender Art ein. Wir bilden zunächst vermöge der Gleichung \Go{or-eq-545-6}{(6)} \Go{or-f-FR2-216}{S. 216} aus den Formen \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\), \(\boldsymbol{X}\) die Größe \(J\). Über der \(J\)-Ebene war seinerzeit (\Go{or-f-FR2-188}{S. 188}) der \textbf{DB} der Hauptkongruenzgruppe siebenter Stufe als 168-blättrige Fläche gelagert, die uns zu unserer Kurve vierten Grades \(\boldsymbol{F}=0\) hinführte. Auf Grund des Grenzkreistheorems ist diese Entwicklung umkehrbar. Wir markieren in der \(J\)-Ebene die drei Stellen \(e_1=1\), \(e_2=0\), \(e_3=\infty\) und schreiben die Signatur \((0,\penalty300  3; 2,\penalty300  3,\penalty300  \infty)\) vor. Dann ist die zugehörige linear-polymorphe Funktion \(\omega(J)\), und unser Ansatz führt zur Uniformisierung durch Modulfunktionen.

Hier versteht man nun den Umweg, der beim Gebrauch der Modulfunktionen gemacht wird. Man erzielt nämlich die Uniformisierung bereits mit der Signatur \((0,\penalty300  3; 2,\penalty300  3,\penalty300  7)\) und der zugehörigen polymorphen Funktion \(\zeta(J)\). Wesentlich ist nur, daß sich die 168-blättrige Fläche über der \(J\)-Ebene im Netze der Kreisbogendreiecke der Winkel \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{7}\) auf einen dieses Netz nur einfach bedeckenden Bereich abbildet. Man gelangt zu dem aus 168 Dreieckspaaren zusammengesetzten Bereich, den man in „Ges. Abhandl.“ III, 126 oder in „Modulfunkt.“ I, 370 dargestellt findet, und der bei eingehenderen geometrischen Untersuchungen der fraglichen Riemannschen Fläche von jeher benutzt wurde\Fn{Des besseren Überblicks halber ist die \(\zeta\)-Halbebene bei jener Figur auf die Fläche eines Kreises linear transformiert.}. Der fragliche Bereich ist einfach wieder der \textbf{DB} der Hauptkongruenzgruppe siebenter Stufe innerhalb der Gruppe der \(\zeta\)-Substitutionen, deren arithmetischer Charakter in „Autom. Funkt.“ I, 606 ff. erklärt ist\Fn{Vgl. auch die Abhandlung des \Sp{Verfassers} „Über den arithmetischen Charakter der zu den Verzweigungen \((2, 3, 7)\) und \((2, 4, 7)\) gehörenden Dreiecksfunktionen“, Math. Ann., Bd. 41, S. 443.}. Die Größe \(\zeta\) ist eine eindeutige Funktion von \(\omega\), während umgekehrt \(\omega\) unendlich vieldeutig von \(\zeta\) abhängt. Dies begründet den Vorrang von \(\zeta\) vor \(\omega\) für unseren Zweck der Uniformisierung. Indessen sind die Darstellungen von \(z_1\), \(z_2\), \(z_3\) in \(\zeta\) noch nicht näher untersucht.

Der Fall \(\boldsymbol{\Phi}=0\) unseres Formenproblems besitzt eine ganz entsprechende transzendente Theorie, die indessen nur erst wenig entwickelt ist. Man stelle zunächst fest, daß auf der Kurve sechsten Grades \(\boldsymbol{\Phi}=0\) \NFolio{FR2}{234}die 24 konjugierten Pole der zyklischen Teiler \(\mathfrak{G}_{7}\) liegen, desgleichen die 42 \Go{or-f-FR2-196}{S. 196} näher bezeichneten Pole der zyklischen Teiler \(\mathfrak{G}_{4}\). Indessen läuft die Kurve nicht durch die 21 restierenden Pole der \(\mathfrak{G}_{4}\) (21 Perspektivitätszentren), auch durch keinen Pol eines zyklischen Teilers \(\mathfrak{G}_{3}\). Dagegen wird die Kurve \(\boldsymbol{\Phi}=0\) außer in jenen 42 konjugierten Polen noch in 84 weiteren konjugierten Punkten von den 21 Perspektivitätsachsen geschnitten. Wir gehen nun auf die schon \Go{or-f-FR2-217}{S. 217} erklärte Funktion \(K\) auf der Kurve \(\boldsymbol{\Phi}=0\) zurück, die durch:
\[\EqKey{or-eq-582-3}K:(K-1):1=\boldsymbol{\Psi}^{3}:\boldsymbol{X}^{2}:2^{8}\boldsymbol{F}^{7}\boldsymbol{\Psi}\tag{3}\]
gegeben ist. Sie ist 168-wertig und nimmt ihren einzelnen komplexen Wert immer in 168 bezüglich der \(\mathfrak{G}_{168}\) äquivalenten Punkten an. Diese Punkte liegen im allgemeinen getrennt; jedoch fallen sie für \(K=1\) zu je zweien in 84 getrennt liegenden Punkten zusammen, für \(K=0\) zu je vier in 42 und für \(K=\infty\) zu je sieben in 24 getrennt liegenden Punkten. Wir folgern hieraus sofort: Mittels der Funktion \(K\) wird die Kurve sechsten Grades abgebildet auf eine 168-blättrige Riemannsche Fläche über der \(K\)-Ebene, die 84 bei \(K=1\) gelegene zweiblättrige Verzweigungspunkte, 42 vierblättrige bei \(K=0\) und 24 siebenblättrige bei \(K=\infty\) hat, weitere Verzweigungspunkte aber nicht besitzt. Das Geschlecht dieser Fläche bestimmt sich in der Tat zu \(p=10\) in Übereinstimmung mit dem Geschlecht der doppeltpunktfreien ebenen Kurve sechsten Grades.

Wir markieren nun in der \(K\)-Ebene wieder die Punkte \(e_1=1\), \(e_2=0\), \(e_3=\infty\) und führen die zur Signatur \((0,\penalty300  3; 2,\penalty300  4,\penalty300  7)\) gehörende polymorphe Funktion \(\zeta(K)\) ein und damit das Netz der Kreisbogendreiecke der Winkel \(\frac{\pi}{2}\), \(\frac{\pi}{4}\), \(\frac{\pi}{7}\). Als Hauptergebnis gilt der Satz: \emph{Im Falle \(\boldsymbol{\Phi}=0\) wird die transzendente Lösung des Formenproblems der Kleinschen Gruppe durch automorphe Funktionen der Gruppe der Signatur \((0,\penalty300  3; 2,\penalty300  4,\penalty300  7)\) geliefert.} Was in dieser Hinsicht bereits näher untersucht ist, findet man in „Autom. Funkt.“ I, 606 ff. und der eben genannten Arbeit des Verfassers. Bekannt ist zunächst das arithmetische Gesetz der zugehörigen Gruppe der \(\zeta\)-Substitutionen. Auch konnte leicht gezeigt werden, daß ihre Hauptkongruenzgruppe siebenter Stufe wieder den Index 168 hat, und daß der zugehörige \textbf{DB} zur obigen 168-blättrigen Fläche über der \(K\)-Ebene hinführt. Die \(z_1\), \(z_2\), \(z_3\) sind also auch im Falle \(\boldsymbol{\Phi}=0\) wieder „automorphe Funktionen siebenter Stufe“.

Will man brauchbare analytische Darstellungen der \(z_1\), \(z_2\), \(z_3\) haben, so kann man entsprechend den Erfahrungen beim Falle \(\boldsymbol{F}=0\) den Umweg gehen, daß man die polymorphe Funktion der Signatur \((0,\penalty300  3; 2,\penalty300  4,\penalty300  \infty)\) einführt. Die zugehörige, mit der Modulgruppe kommensurable Gruppe ist \Go{or-f-FR2-100}{S. 100} ff. mit Hilfe der Irrationalität \(\sqrt{2}\) dargestellt. Die Grundformen dieser Gruppe \(h_1\), \(h_2\), \(h_4\) konnten als Modulformen zweiter Stufe erklärt und in die Potenzreihen \Go{or-eq-278-9}{(9)} \Go{or-f-FR2-105}{S. 105} entwickelt werden. In ihnen \NFolio{FR2}{235}stellen sich die Invarianten der Kleinschen Gruppe im Falle \(\boldsymbol{\Phi}=0\) so dar:
\[\boldsymbol{F}=h_4,\quad \boldsymbol{\Psi}=h_1^{2}h_4^{3},\quad \boldsymbol{X}=h_1h_2h_4^{4}\cdot\sqrt{h_4},\tag{4}\]
was ein Vergleich der Gleichung \Go{or-eq-582-3}{(3)} mit der von \Go{or-f-FR2-105}{S. 105} her bekannten Gleichung:
\[K:(K-1):1=h_1^{4}:h_2^{2}:256h_4\]
bestätigt. Da 2 quadratischer Rest von 7 ist, so hat die Hauptkongruenzgruppe siebenter Stufe innerhalb der Gruppe der Signatur \((0,\penalty300  3; 2,\penalty300  4,\penalty300  \infty)\) wieder den Index 168 wie innerhalb der Modulgruppe. In \(z_1\), \(z_2\), \(z_3\) haben wir das einfachste Formensystem dieser Gruppe: als solche Formen sind sie von der \((-2)^{\text{ten}}\) Dimension und ihre Quotienten liefern sechswertige Funktionen. Die den Formeln \Go{or-eq-578-2}{(2)} entsprechenden Reihendarstellungen sind indessen noch nicht näher untersucht.

\Head{\SecKey{2.2-s7}\HeadMark{2.2-h585}{§ 7. Lösung des allgemeinen Formenproblems der Kleinschen Gruppe}§ 7. Lösung des allgemeinen Formenproblems der Kleinschen Gruppe.}
Wir sprechen vom „allgemeinen Formenproblem“ der ternären Gruppe \(\mathfrak{G}_{168}\), wenn keiner der beiden eben behandelten Fälle \(\boldsymbol{F}=0\), \(\boldsymbol{\Phi}=0\) vorliegt. Um jetzt die transzendente Lösung dieses Formenproblems vorzubereiten, führen wir die \emph{Schar der Kurven zwölften Grades}:
\[\EqKey{or-eq-586-1}\varkappa\boldsymbol{\Phi}^{2}+4\boldsymbol{F}^{3}=0\tag{1}\]
ein, deren jede durch die Substitutionen der \(\mathfrak{G}_{168}\) in sich transformiert wird. Für \(\varkappa=0\) liegt die dreifach gezählte Kurve vierten Grades \(\boldsymbol{F}=0\) vor und für \(\varkappa=\infty\) die doppelt gezählte Kurve sechsten Grades \(\boldsymbol{\Phi}=0\). \emph{Alle übrigen Kurven} \Go{or-eq-586-1}{(1)} \emph{sind irreduzibel.} Invariante Faktoren der linken Seite von \Go{or-eq-586-1}{(1)} eines Grades \(m<12\) könnten nur \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\boldsymbol{F}^{2}\) und \(\boldsymbol{F}\cdot\boldsymbol{\Phi}\) sein, die aber ausgeschlossen sind. Hätte also die linke Seite von \Go{or-eq-586-1}{(1)} einen Faktor \(f\) eines Grades \(m<12\), so würde dieser Faktor einem Teiler der \(\mathfrak{G}_{168}\) eines Index \(\mu>1\) angehören, und wir hätten als in der linken Seite von \Go{or-eq-586-1}{(1)} enthalten \(\mu\) konjugierte Faktoren \(f_1=f\), \(f_2\), \(f_3\), \(\cdots\), \(f_{\mu}\). Da \(\mu\geqq 7\) ist, so wäre \(m=1\), und man hätte die drei Möglichkeiten \(\mu=7\), 8 und 12. Indessen gibt es bei der \(\mathfrak{G}_{168}\) kein System von 7 oder von 8 oder von 12 konjugierten Linearformen.

Führt man statt der Wendedreieckskoordinaten \(z_1\), \(z_2\), \(z_3\) durch:
\[x:y:1=z_1:z_2:z_3\]
gewöhnliche kartesische Koordinaten \(x\), \(y\) ein, so wird die Gleichung \Go{or-eq-586-1}{(1)}:
\[4x^{3}+\varkappa y^{2}+\cdots=0,\]
wo alle nicht angegebenen Glieder den Grad 3 übersteigen. Es ergibt sich hieraus, daß die 24 Pole der zyklischen Teiler \(\mathfrak{G}_{7}\), die die gemeinsamen Grundpunkte aller Kurven des Büschels \Go{or-eq-586-1}{(1)} sind, für die irreduziblen Kurven \emph{Rückkehrpunkte} sind. Eine irreduzible Kurve \Go{or-eq-586-1}{(1)}, die \NFolio{FR2}{236}weiter keine singulären Punkte aufweist, hat nach einer bekannten Regel das Geschlecht \(p=31\).

Soll ein weiterer singulärer Punkt auftreten, so sind sogleich alle bezüglich der \(\mathfrak{G}_{168}\) mit ihm äquivalenten Stellen singuläre Punkte des gleichen Charakters. Wir haben also zu untersuchen, was aus der Kurve \Go{or-eq-586-1}{(1)} wird, wenn wir den Parameter \(\varkappa\) so bestimmen, daß sie durch eines der weiteren Polsysteme der \(\mathfrak{G}_{168}\) hindurchläuft\Fn{Man beachte, daß 168 oder auch nur 84 weitere singuläre Punkte nicht auftreten können.}. Es können hierbei nur die 28 konjugierten Pole der zyklischen \(\mathfrak{G}_{3}\) und die 21 Perspektivitätszentren in Betracht kommen, da die übrigen Pole immer nur auf einer der beiden Kurven \(\boldsymbol{F}=0\), \(\boldsymbol{\Phi}=0\) liegen und also für die irreduziblen Kurven \Go{or-eq-586-1}{(1)} nicht in Betracht kommen.

Da \(z_1=1\), \(z_2=1\), \(z_3=1\) die Koordinaten eines der 28 Pole der \(\mathfrak{G}_{3}\) sind, so läuft die irreduzible Kurve der Gleichung:
\[\EqKey{or-eq-589-2}4\boldsymbol{F}^{3}-27\boldsymbol{\Phi}^{2}=0\tag{2}\]
durch die 28 Pole der \(\mathfrak{G}_{3}\) hindurch. Man stellt leicht fest, daß die Kurve in den fraglichen 28 Polen \emph{Doppelpunkte} aufweist, so daß ihr Geschlecht auf \(p=3\) zurückgeht. Wir haben hier die der Kurve vierten Grades zwölfter Klasse \(\boldsymbol{F}=0\) nach dem Dualitätsprinzip entsprechende Kurve zwölften Grades vierter Klasse vor uns, die den 28 Doppeltangenten und 24 Wendepunkten jener Kurve entsprechend 28 Doppelpunkte und 24 Rückkehrpunkte hat.

Die durch die 21 Perspektivitätszentren hindurchlaufende irreduzible Kurve zwölften Grades untersucht man bequemer mit den oktaedrischen Koordinaten \(x_1\), \(x_2\), \(x_3\), wo man etwa das spezielle Zentrum \(x_1=0\), \(x_2=0\) benutzen kann. Es zeigt sich leicht, daß die Kurve wieder \emph{Doppelpunkte} in den 21 Zentren hat, so daß das Geschlecht jetzt auf \(p=10\) herabgeht. Um den zugehörigen Wert des Parameters \(\varkappa\) zu bestimmen, setze man:
\[x_1=0,\quad x_2=0,\quad x_3=\varepsilon^{4}(\varepsilon^{2}+\varepsilon^{5}-\varepsilon^{4}-\varepsilon^{3})\]
in die Transformationsformeln \Go{or-eq-508-10}{(10)} \Go{or-f-FR2-200}{S. 200} ein und findet:
\[\begin{aligned} z_1&=\varepsilon^{2}(\varepsilon+\varepsilon^{6}-\varepsilon^{2}-\varepsilon^{5}), \\ z_2&=\varepsilon(\varepsilon^{4}+\varepsilon^{3}-\varepsilon-\varepsilon^{6}), \\ z_3&=\varepsilon^{4}(\varepsilon^{2}+\varepsilon^{5}-\varepsilon^{4}-\varepsilon^{3}). \end{aligned}\]
Durch Ausübung der Substitution \(S^{4}\) gehe man von hier noch zum reellen Perspektivitätszentrum über:
\[\begin{aligned} z_1&=\varepsilon+\varepsilon^{6}-\varepsilon^{2}-\varepsilon^{5}, \\ z_2&=\varepsilon^{4}+\varepsilon^{3}-\varepsilon-\varepsilon^{6}, \\ z_3&=\varepsilon^{2}+\varepsilon^{5}-\varepsilon^{4}-\varepsilon^{3}. \end{aligned}\] \NFolio{FR2}{237}Eine kurze Rechnung zeigt dann, daß die durch diesen Punkt hindurchlaufende Kurve der Schar \Go{or-eq-586-1}{(1)} die Gleichung hat:
\[\EqKey{or-eq-590-3}\boldsymbol{\Phi}^{2}+4\boldsymbol{F}^{3}=0.\tag{3}\]
Wir notieren also den Satz: \emph{Die irreduziblen Kurven der Schar} \Go{or-eq-586-1}{(1)} \emph{haben das Geschlecht \(p=31\) mit den beiden Ausnahmen} \Go{or-eq-589-2}{(2)} \emph{und} \Go{or-eq-590-3}{(3)}, \emph{wo die Geschlechtszahlen auf \(p=3\) und \(p=10\) zurückgehen.}

Man führe jetzt auch noch die Schar der bezüglich der \(\mathfrak{G}_{168}\) invarianten Kurven \(14^{\text{ten}}\) Grades von der Gleichung:
\[\EqKey{or-eq-591-4}\boldsymbol{\Psi}-8\lambda\boldsymbol{F}^{2}\boldsymbol{\Phi}=0\tag{4}\]
ein, die sämtlich durch die 56 konjugierten Pole der zyklischen \(\mathfrak{G}_{3}\) und die 42 konjugierten Pole der zyklischen \(\mathfrak{G}_{4}\) (Berührungspunkte der Kurven \(\boldsymbol{\Phi}=0\) und \(\boldsymbol{\Psi}=0\)) hindurchlaufen. Abgesehen von diesen Punkten, durch die keine der irreduziblen Kurven \Go{or-eq-586-1}{(1)} hindurchläuft, zieht durch den einzelnen Punkt der Ebene stets eine und nur eine Kurve der Schar \Go{or-eq-591-4}{(4)} hindurch.

Längs der einzelnen irreduziblen Kurve \Go{or-eq-586-1}{(1)} wird nun \(\lambda\) eine eindeutige 168-wertige Funktion, die den einzelnen komplexen Wert in 168 bezüglich der \(\mathfrak{G}_{168}\) äquivalenten Punkten annimmt. Diese Punkte sind im allgemeinen voneinander verschieden, jedoch mit folgenden Ausnahmen: Erstlich fallen für \(\lambda=\infty\) die 168 Punkte zu je 7 in den 24 Polen der \(\mathfrak{G}_{7}\) [Grundpunkten der Schar \Go{or-eq-586-1}{(1)}] zusammen. Sehen wir weiterhin zunächst von den besonderen Kurven \Go{or-eq-589-2}{(2)} und \Go{or-eq-590-3}{(3)} ab, so kommen nur noch die \(12\cdot 21\) Schnittstellen der Kurve \Go{or-eq-586-1}{(1)} mit den Perspektivitätsachsen in Betracht. Da die einzelne Achse durch vier einen zyklischen Teiler \(\mathfrak{G}_{4}\) bildende Substitutionen\Fn{Außerdem wird die Achse durch vier weitere aus der zyklischen \(\mathfrak{G}_{4}\) und der eigenen Perspektivität zu erzeugende Substitutionen in sich übergeführt.} in sich übergeht, so liefern ihre Schnittstellen mit der Kurve \Go{or-eq-586-1}{(1)} drei Systeme von je vier äquivalenten Punkten. Im ganzen hat man also auf der irreduziblen Kurve \Go{or-eq-586-1}{(1)} [abgesehen von den Fällen \Go{or-eq-589-2}{(2)} und \Go{or-eq-590-3}{(3)}] nur noch dreimal ein Zusammenfallen der 168 äquivalenten Punkte zu je zweien an 84 Punkten festzustellen. Schließen wir die beiden speziellen Fälle \Go{or-eq-589-2}{(2)} und \Go{or-eq-590-3}{(3)} aus und nehmen wir an, daß die dreimal 84 eben gewonnenen Stellen durchweg getrennt liegen und zu den Werten \(\lambda=v_1\), \(\lambda=v_2\) und \(\lambda=v_3\) führen, so ergibt sich der Satz: \emph{Die einzelne irreduzible Kurve} \Go{or-eq-586-1}{(1)} \emph{wird durch die Funktion \(\lambda\) auf eine 168-blättrige Fläche über der \(\lambda\)-Ebene abgebildet, die nur an den vier Stellen \(\lambda=v_1\), \(v_2\), \(v_3\) und \(\infty\) verzweigt ist; und zwar liegen an jeder der ersten drei Stellen 84 zweiblättrige Verzweigungspunkte, bei \(\lambda=\infty\) aber 24 siebenblättrige.} Man überzeuge sich, daß diese Fläche wie die Kurve \Go{or-eq-586-1}{(1)} in der Tat das Geschlecht \(p=31\) hat.

Die Lage der Verzweigungsstellen \(v_1\), \(v_2\), \(v_3\) ist nun näher zu untersuchen. Für die in Frage kommenden Stellen der Koordinatenebene \NFolio{FR2}{238}der \(z_1\), \(z_2\), \(z_3\) verschwindet die Form \(\boldsymbol{X}\), so daß zufolge \Go{or-eq-523-15}{(15)} \Go{or-f-FR2-208}{S. 208} die Gleichung gilt:
\[\begin{gathered} \boldsymbol{\Psi}^{3}+2^{6}\cdot 3^{3}\boldsymbol{\Phi}^{7}-2^{3}\cdot 11\boldsymbol{F}^{2}\boldsymbol{\Phi}\boldsymbol{\Psi}^{2}-2^{8}\boldsymbol{F}^{7}\boldsymbol{\Psi}+2^{6}\cdot 17\boldsymbol{F}^{4}\boldsymbol{\Phi}^{2}\boldsymbol{\Psi} \\ +2^{4}\cdot 3^{2}\cdot 7\boldsymbol{F}\boldsymbol{\Phi}^{4}\boldsymbol{\Psi}-2^{11}\boldsymbol{F}^{9}\boldsymbol{\Phi}+2^{9}\cdot 43\boldsymbol{F}^{6}\boldsymbol{\Phi}^{3}-2^{7}\cdot 7\cdot 67\boldsymbol{F}^{3}\boldsymbol{\Phi}^{5}=0. \end{gathered}\]
Eliminiert man \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\) und \(\boldsymbol{\Psi}\) zwischen dieser Gleichung und den Gleichungen \Go{or-eq-586-1}{(1)} und \Go{or-eq-591-4}{(4)}, so ergibt sich:
\[\EqKey{or-eq-593-5}\begin{gathered} \varkappa^{2}\lambda^{3}-11\varkappa^{2}\lambda^{2}+\varkappa(\varkappa^{2}+17\varkappa-3^{2}\cdot 7)\lambda \\ +(\varkappa^{3}+43\varkappa^{2}+7\cdot 67\varkappa+2\cdot 3^{3})=0 \end{gathered}\tag{5}\]
als kubische Gleichung für die drei Werte \(v_1\), \(v_2\), \(v_3\). Wir spalten \(\lambda\) in den Quotienten \(\lambda_1:\lambda_2\) zweier homogenen Variablen, fügen, um auch den Verzweigungspunkt \(\lambda=\infty\) mit zu berücksichtigen, den Faktor \(\lambda_2\) und, um Binomialkoeffizienten zu gewinnen, den Faktor 12 hinzu und erhalten so aus der linken Seite von \Go{or-eq-593-5}{(5)}:
\[\begin{gathered} 4\cdot 3\varkappa^{2}\cdot\lambda_1^{3}\lambda_2-6.22\varkappa^{2}\cdot\lambda_1^{2}\lambda_2^{2}+4(3\varkappa^{3}+51\varkappa^{2}-189\varkappa)\lambda_1\lambda_2^{3} \\ +12(\varkappa^{3}+43\varkappa^{2}+469\varkappa+54)\lambda_2^{4} \end{gathered}\tag{6}\]
als biquadratische „Verzweigungsform“ unserer 168-blättrigen Riemannschen Fläche über der \(\lambda\)-Ebene. Die durch \GoV{I}{or-eq-405-7}{(7)} in \GoV{I}{or-f-FR1-139}{I, 139} erklärten Invarianten \(g_2\), \(g_3\) dieser Form stellen sich in \(\varkappa\) so dar:
\[\left\{\begin{aligned} g_2&=-2^{2}\cdot 3\varkappa^{3}(3\varkappa^{2}-2\cdot 5\cdot 7\varkappa-3^{3}\cdot 7), \\ g_3&=-2^{3}\cdot\varkappa^{4}(3^{2}\cdot 7\varkappa^{3}+7\cdot 13\varkappa^{2}+3^{3}\cdot 7\cdot 17\varkappa+3^{6}), \end{aligned}\right.\tag{7}\]
woraus man für die Diskriminante \(\Delta\) findet:
\[\Delta=-2^{6}\cdot 3^{6}\varkappa^{8}(\varkappa+27)^{3}(\varkappa-1)^{4}.\tag{8}\]
Für die absolute rationale Invariante \(J\) der Verzweigungsform [vgl. Formel \GoV{I}{or-eq-408-14}{(14)} in \GoV{I}{or-f-FR1-141}{I, 141}] ergibt sich daraufhin:
\[\begin{aligned} J:(J-1):1&=\varkappa(3\varkappa^{2}-2\cdot 5\cdot 7\varkappa-3^{3}\cdot 7)^{3} \\ &:-(3^{2}\cdot 7\varkappa^{3}+7\cdot 13\varkappa^{2}+3^{3}\cdot 7\cdot 17\varkappa+3^{6})^{2} \\ &:27(\varkappa+27)^{3}(\varkappa-1)^{4}. \end{aligned}\tag{9}\]

Hieraus geht der wichtige Satz hervor: \emph{Bei den irreduziblen Kurven} \Go{or-eq-586-1}{(1)} \emph{tritt eine Ausartung der Riemannschen Fläche infolge Verschwindens der Diskriminante \(\Delta\) durch Zusammenrücken von Verzweigungsstellen nur für \(\varkappa=-27\) und \(\varkappa=1\), d. h. in den beiden besonderen Fällen} \Go{or-eq-589-2}{(2)} \emph{und} \Go{or-eq-590-3}{(3)} \emph{ein.}

Für \(\varkappa=-27\) nimmt die Gleichung \Go{or-eq-593-5}{(5)} nach Fortlassung des Faktors 27 die Gestalt an:
\[(3\lambda+1)^{2}(3\lambda-35)=0.\] \NFolio{FR2}{239}Aus Gleichung \Go{or-eq-591-4}{(4)} aber geht hervor, daß \(3\lambda=-1\) im Punkte \(z_1=1\), \(z_2=1\), \(z_3=1\) zutrifft. Wir werden zu den 28 konjugierten Polen der zyklischen Teiler \(\mathfrak{G}_{3}\) zurückgeführt, durch deren einzelnen die Kurve \Go{or-eq-589-2}{(2)} zweimal hindurchläuft\Fn{Durch jeden Pol laufen drei Perspektivitätsachsen (vgl. \Go{or-fig-FR2_198.25}{Fig. 25}, \Go{or-f-FR2-198}{S. 198}), so daß der Pol Koinzidenzstelle von drei Paaren bisher zweiblätteriger Verzweigungspunkte ist. Die bisher getrennt liegenden 84 Punktepaare ziehen sich in der Tat auf die 28 getrennt liegenden Pole zusammen.}. Die 168-blätterige Riemannsche Fläche über der \(\lambda\)-Ebene hat nur noch die drei Verzweigungsstellen \(\lambda=\frac{35}{3}\), \(\lambda=-\frac{1}{3}\), \(\lambda=\infty\); und zwar finden sich an der ersten Stelle 84 zweiblätterige Verzweigungspunkte, an der zweiten 56 dreiblätterige und an der dritten 24 siebenblätterige. Wir sind damit zur Riemannschen Fläche des Falles \(\boldsymbol{F}=0\) zurückgeführt.

Für \(\varkappa=1\) nimmt die Gleichung \Go{or-eq-593-5}{(5)} die Gestalt an:
\[(\lambda-9)^{2}(\lambda+7)=0.\]
Die Verhältnisse liegen hier ähnlich wie in dem gerade betrachteten Falle. Durch das einzelne Perspektivitätszentrum ziehen vier Achsen hindurch (vgl. \Go{or-fig-FR2_190.24}{Fig. 24}, \Go{or-f-FR2-190}{S. 190}). Jedes Zentrum ist Koinzidenzstelle von vier Paaren bisher getrennt liegender Schnittpunkte der Achsen mit der Kurve \Go{or-eq-586-1}{(1)}. Da die Kurve \Go{or-eq-590-3}{(3)} aber zweimal durch jedes Zentrum hindurchläuft, so entstehen bei der jetzt in Frage kommenden Koinzidenz zweiblätteriger Verzweigungspunkte 42 vierblätterige Verzweigungspunkte. Die Kurve \Go{or-eq-590-3}{(3)} wird demnach mittels der Funktion \(\lambda\) auf eine 168-blätterige Riemannsche Fläche mit den drei Verzweigungsstellen \(\lambda=-7\), \(\lambda=9\) und \(\lambda=\infty\) abgebildet; und zwar finden sich an der ersten Stelle 84 zweiblätterige Verzweigungspunkte, an der zweiten 42 vierblätterige und an der dritten 24 siebenblätterige. Wir haben damit die Fläche des Falles \(\boldsymbol{\Phi}=0\) wiedergewonnen.

Indem wir die beiden besonderen Fälle \Go{or-eq-589-2}{(2)} und \Go{or-eq-590-3}{(3)} zunächst wieder ausschließen, führen wir für die mit den Punkten \(v_1\), \(v_2\), \(v_3\), \(\infty\) signierte \(\lambda\)-Ebene auf Grund des Grenzkreistheorems die polymorphe Funktion \(\zeta\) der Signatur \((0,\penalty300  4; 2,\penalty300  2,\penalty300  2,\penalty300  7)\) ein. Sie bildet die geeignet zerschnittene \(\lambda\)-Ebene auf den \textbf{DB} einer Grenzkreisgruppe der Signatur \((0,\penalty300  4; 2,\penalty300  2,\penalty300  2,\penalty300  7)\) ab. Nach einem in „Autom. Funkt.“ I, 385 bewiesenen Satze bilden die gesamten Gruppen dieser Signatur ein zweidimensionales Kontinuum, das umkehrbar eindeutig auf das zweidimensionale\Fn{\(\varkappa\) ist ein „komplexer“ Parameter.} Kontinuum der signierten \(\lambda\)-Ebenen bezogen ist. Die Grenzkreisgruppen der Signatur \((0,\penalty300  4; 2,\penalty300  2,\penalty300  2,\penalty300  7)\) sind alle isomorph und enthalten je einen Normalteiler des Index 168.

Liegt keiner der Fälle \Go{or-eq-589-2}{(2)} und \Go{or-eq-590-3}{(3)} vor, so habe unser „allgemeines“ Formenproblem die Lösung \(z_1\), \(z_2\), \(z_3\). Der Punkt dieser Koordinaten liegt dann weder auf der Kurve \(\boldsymbol{F}=0\) noch auf der Kurve \(\boldsymbol{\Phi}=0\) \NFolio{FR2}{240}noch auch auf einer der Kurven \Go{or-eq-589-2}{(2)} und \Go{or-eq-590-3}{(3)}. Durch ihn zieht also eine und nur eine der irreduziblen Kurven \Go{or-eq-586-1}{(1)} des Geschlechtes \(p=31\) hindurch, auf der dann zugleich die gesamten 168 den Lösungen des Formenproblems entsprechenden Punkte liegen. \emph{In der zu dem betreffenden Parameterwerte \(\varkappa\) gehörenden polymorphen Funktion \(\zeta\) von der Signatur \((0,\penalty300  4; 2,\penalty300  2,\penalty300  2,\penalty300  7)\) haben wir die uniformisierende Variable gewonnen, die die transzendente Lösung des Formenproblems vermittelt; in \(\zeta\) sind nicht nur die an die Gleichung} \Go{or-eq-523-15}{(15)} \Go{or-f-FR2-208}{S. 208} \emph{und die Relation} \Go{or-eq-586-1}{(1)} \emph{gebundenen Formen \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\) und \(\boldsymbol{X}\) eindeutige Funktionen der Gesamtgruppe, sondern ebenso sind die \(z_1\), \(z_2\), \(z_3\) als eindeutige automorphe Funktionen von \(\zeta\) eines Normalteilers vom Index} 168 \emph{darstellbar.}

Dieser Ansatz ist bisher noch in keinem Falle zur wirklichen Durchführung gebracht. Auch ist diese Durchführung dadurch erschwert, daß man zur Darstellung der \(z_1\), \(z_2\), \(z_3\) als automorpher Funktionen von \(\zeta\) nur die praktisch recht unbrauchbaren Poincaréschen Reihen zur Verfügung hat. Man wird sich auch hier damit helfen, daß man an Stelle der polymorphen Funktion der Signatur \((0,\penalty300  4; 2,\penalty300  2,\penalty300  2,\penalty300  7)\) diejenige der Signatur \((0,\penalty300  4; 2,\penalty300  2,\penalty300  2,\penalty300  \infty)\) treten läßt, was natürlich theoretisch einen Umweg bedeutet. Der Vorteil aber ist, daß man dann wieder Potenzreihen nach der Exponentialfunktion \(q\) besitzt, die gut konvergieren und überhaupt als „Potenzreihen“ brauchbarer sind als die Poincaréschen Reihen. Doch ist auch in dieser Richtung noch nichts weiter zur Durchführung gebracht.

Man wird noch fragen, was aus unserem Ansatz in den beiden besonderen Fällen \Go{or-eq-589-2}{(2)} und \Go{or-eq-590-3}{(3)} wird. Die Antwort ist einfach: \emph{Es rücken in beiden Fällen zwei elliptische Ecken des} \textbf{DB} \emph{zu einer parabolischen zusammen, und man gelangt beide Male zur polymorphen Funktion der Signatur} \((0,\penalty300  3; 2,\penalty300  \infty,\penalty300  7)\). Vermutlich führen innerhalb dieser Gruppe die Hauptkongruenzgruppen dritter und vierter Stufe zu unseren 168-blätterigen Flächen. Doch ist darüber noch nichts weiter festgestellt. Eine ausführliche Untersuchung über die \emph{symmetrischen} Fälle der Grenzkreisgruppen der Signatur \((0,\penalty300  4; 2,\penalty300  2,\penalty300  2,\penalty300  7)\), und zwar sowohl algebraisch wie transzendent, ist vom \Sp{Verfasser} ausgeführt\Fn{In der Arbeit „Entwicklungen zur Transformation fünfter und siebenter Ordnung einiger speziellen automorphen Funktionen“, Acta math., Bd. 17, S. 388 ff.}.

\selectlanguage{german}\frenchspacing
\UnitStart{2.3}{PART TWO, CHAPTER 3}{2.3. Valentinergruppe und zugehörige invariante Formen}
\Source{Braunschweig: Vieweg, 1926, pp.~241--294}
\PaperTitle{\NFolio{FR2}{241}Drittes Kapitel.\NL Valentinergruppe und zugehörige invariante Formen.}
\Head{\SecKey{2.3-s1}\HeadMark{2.3-h601}{§ 1. Einführung einer neuen unendlichen Substitutionsgruppe G}§ 1. Einführung einer neuen unendlichen Substitutionsgruppe \(\mathfrak{G}\).}
Wir verstehen weiterhin unter \(j\) und \(\overline{j}\) die Lösungen:
\[j=\frac{-1+\sqrt{5}}{2},\quad \overline{j}=\frac{-1-\sqrt{5}}{2}\tag{1}\]
der ganzzahligen quadratischen Gleichung \(x^{2}+x-1=0\). Die „ganzen Zahlen“ des quadratischen Zahlkörpers \((\mathfrak{R}, j)\) sind dann die in der Gestalt \((a+bj)\) mit irgendwelchen rationalen ganzen Zahlen \(a\), \(b\) darstellbaren Zahlen. Wir bilden mit ganzen Zahlen \(A\), \(B\), \(C\), \(D\) des Körpers \((\mathfrak{R}, j)\) und der Quadratwurzel \(\sqrt{j}\) lineare Substitutionen einer komplexen Variablen \(\zeta=\xi+i\eta\) von der Bauart:
\[\EqKey{or-eq-602-2}\zeta'=\frac{\left(A+B\sqrt{j}\right)\zeta+\left(C+D\sqrt{j}\right)}{\left(-C+D\sqrt{j}\right)\zeta+\left(A-B\sqrt{j}\right)}.\tag{2}\]
Es sollen also hier der erste und vierte Koeffizient zwei als „konjugiert“ zu bezeichnende Zahlen \(\left(A\pm B\sqrt{j}\right)\) sein und ebenso der zweite und der negativ genommene dritte. \emph{Diese Bauart bleibt bei Zusammensetzung zweier Substitutionen erhalten.} Üben wir nämlich auf \(\zeta'\) eine Substitution \Go{or-eq-602-2}{(2)} mit den Zahlen \(A'\), \(B'\), \(C'\), \(D'\) aus, so entspringt eine Substitution der gleichen Bauart mit den ganzen Zahlen:
\[\EqKey{or-eq-602-3}\left\{\begin{aligned} A''&=A'A+jB'B-C'C+jD'D, \\ B''&=A'B+B'A+C'D-D'C, \\ C''&=A'C+jB'D+C'A-jD'B, \\ D''&=A'D+B'C-C'B+D'A \end{aligned}\right.\tag{3}\]
des quadratischen Körpers \((\mathfrak{R}, j)\).

Hieraus geht sofort hervor, daß alle unimodularen Substitutionen \Go{or-eq-602-2}{(2)} eine Gruppe bilden. Es besteht aber weiter der wichtige Satz: \emph{Alle quadrimodularen Substitutionen} \Go{or-eq-602-2}{(2)}, \emph{d. h. alle Substitutionen} \Go{or-eq-602-2}{(2)} \emph{der Determinante} 4:
\[\EqKey{or-eq-603-4}A^{2}+C^{2}-j(B^{2}+D^{2})=4,\tag{4}\]
\emph{zu denen insbesondere alle mit 2 erweiterten unimodularen Substitutionen gehören, bilden gleichfalls eine Gruppe \(\mathfrak{G}'\).} Es läßt sich nämlich leicht zeigen, daß für jede quadrimodulare Substitution \Go{or-eq-602-2}{(2)}:
\[\EqKey{or-eq-603-5}A\equiv C,\quad B\equiv D \pmod{2}\tag{5}\] \NFolio{FR2}{242}gilt. Sind also die beiden zusammenzusetzenden Substitutionen quadrimodular, so folgt aus \Go{or-eq-602-3}{(3)}, daß \(A''\), \(B''\), \(C''\), \(D''\) durch 2 teilbar sind. Nach Forthebung des Faktors 2 wird dann die zusammengesetzte Substitution wieder quadrimodular. Die Gültigkeit der Kongruenzen \Go{or-eq-603-5}{(5)} zeigt man so: Es gibt \(\mkern-8mu\mon{4}\) sechzehn Reste für die ganzen Zahlen des Körpers \((\mathfrak{R}, j)\). Für die Summe \((B^{2}+D^{2})\) der Quadrate zweier Zahlen \(B\), \(D\) gilt eine der vier Kongruenzen:
\[\EqKey{or-eq-603-6}B^{2}+D^{2}\equiv 0,\quad 2,\quad 2+2j,\quad 2j \pmod{4},\tag{6}\]
falls \(B\equiv D \pmod{2}\) ist, im Falle \(B\not\equiv D \pmod{2}\) aber eine der sechs Kongruenzen:
\[B^{2}+D^{2}\equiv 1,\quad 3,\quad 1+3j,\quad 3+j,\quad 2+j,\quad 2+3j \pmod{4}.\]
Im letzten Falle \(B\not\equiv D \pmod{2}\) würde sich aus \Go{or-eq-603-4}{(4)} beziehungsweise:
\[A^{2}+C^{2}\equiv j(B^{2}+D^{2})\equiv j,\quad 3j,\quad 3+2j,\quad 1+2j,\quad 1+j,\quad 3+3j \pmod{4}\]
ergeben. Das sind aber gerade die sechs rückständigen Reste, die nicht mit der Summe zweier Quadrate \(\mkern-8mu\mon{4}\) kongruent sein können. Also ist \(B\equiv D \pmod{2}\), und aus \Go{or-eq-603-4}{(4)} folgt, den Kongruenzen \Go{or-eq-603-6}{(6)} entsprechend:
\[A^{2}+C^{2}\equiv j(B^{2}+D^{2})\equiv 0,\quad 2j,\quad 2,\quad 2+2j \pmod{4},\]
so daß in der Tat auch die erste Kongruenz \Go{or-eq-603-5}{(5)} gilt.

Weiter besteht der Satz: \emph{Alle quadrimodularen Substitutionen} \Go{or-eq-602-2}{(2)} \emph{und alle dimodularen, d. h. alle der Determinante} 2:
\[A^{2}+C^{2}-j(B^{2}+D^{2})=2\tag{7}\]
\emph{bilden eine Gruppe, in der die gewonnene Gruppe \(\mathfrak{G}'\) der quadrimodularen Substitutionen einen Normalteiler des Index} 2 \emph{liefert.} Wir verstehen unter \(U\) die besondere dimodulare Substitution:
\[\zeta'=\frac{\zeta-1}{\zeta+1}\tag{\(U\)}\]
der Bauart \Go{or-eq-602-2}{(2)}. Bezeichnen wir zur Abkürzung die Substitution \Go{or-eq-602-2}{(2)} durch das Symbol \([A,\penalty300  B,\penalty300  C,\penalty300  D]\), so zeigt man leicht:
\[U\cdot[A, B, C, D]\cdot U^{-1}=[A, -D, C, B].\]
Hiernach ist \(U\) mit \(\mathfrak{G}'\) vertauschbar, und man hat in \(\mathfrak{G}=\mathfrak{G}'+\mathfrak{G}'\cdot U\) eine Gruppe, die \(\mathfrak{G}'\) als Normalteiler des Index 2 enthält\Fn{Die Substitution \(U^{2}\) gehört der Gruppe \(\mathfrak{G}'\) an.}. Es ist also nur noch zu zeigen, daß die Nebengruppe \(\mathfrak{G}'\cdot U\) gerade aus allen dimodularen Substitutionen \Go{or-eq-602-2}{(2)} besteht. Erstlich hat, wenn \([A,\penalty300  B,\penalty300  C,\penalty300  D]\) eine beliebige Substitution aus \(\mathfrak{G}'\) ist,
\[[A, B, C, D]\cdot U=[\frac{1}{2}(A+C), \frac{1}{2}(B+D), -\frac{1}{2}(A-C), -\frac{1}{2}(B-D)]\]
zufolge \Go{or-eq-603-5}{(5)} vier ganzzahlige Beträge \(\frac{1}{2}(A+C)\), \(\cdots\) und ist dimodular. Ist andererseits \(V\) eine beliebige dimodulare Substitution, so ist \NFolio{FR2}{243}\(V\cdot U^{-1}=V'\) quadrimodular und also \(V=V'\cdot U\) in der Nebengruppe \(\mathfrak{G}'\cdot U\) enthalten.

Als letzten Satz notieren wir: \emph{Die Gruppe \(\mathfrak{G}\) aller quadrimodularen und dimodularen Substitutionen} \Go{or-eq-602-2}{(2)} \emph{hat lauter reelle Substitutionskoeffizienten und ist durch die Spiegelung \(\overline{S}\) an der imaginären \(\zeta\)-Achse:}
\[\zeta'=-\overline{\zeta},\tag{\(\overline{S}\)}\]
\emph{wo \(\overline{\zeta}\) zu \(\zeta\) konjugiert imaginär ist, zu einer Gruppe \(\overline{\mathfrak{G}}=\mathfrak{G}+\mathfrak{G}\cdot\overline{S}\) erweiterungsfähig, in der \(\mathfrak{G}\) ein Normalteiler des Index} 2 \emph{ist.} Der Beweis geht unmittelbar aus der Gleichung hervor:
\[\overline{S}\cdot[A, B, C, D]\cdot\overline{S}=[A, B, -C, -D].\]

\Head{\SecKey{2.3-s2}\HeadMark{2.3-h606}{§ 2. Dreiecksnetz und DB der Gruppe G}§ 2. Dreiecksnetz und DB der Gruppe \(\mathfrak{G}\).}
Es soll festgestellt werden, welche Perioden bei etwaigen elliptischen Substitutionen der Gruppe \(\mathfrak{G}\) vorkommen können. Wechselt man das Vorzeichen von \(\sqrt{5}\), so mögen die ganzen Zahlen \(A\), \(B\), \(C\), \(D\) einer Substitution \([A,\penalty300  B,\penalty300  C,\penalty300  D]\) in \(\overline{A}\), \(\overline{B}\), \(\overline{C}\), \(\overline{D}\) übergehen. Sie befriedigen die Gleichung:
\[\overline{A}^{2}+\overline{C}^{2}+\frac{1+\sqrt{5}}{2}(\overline{B}^{2}+\overline{D}^{2})=4\text{ bzw. }=2,\]
je nachdem die Substitution quadrimodular oder dimodular ist. Da die \(\overline{A}\), \(\overline{B}\), \(\overline{C}\), \(\overline{D}\) reell sind, so folgt:
\[|\overline{A}|\leqq 2\text{ bzw. }|\overline{A}|<\sqrt{2},\tag{1}\]
wo im ersten Falle das Gleichheitszeichen nur für die identische Substitution zutrifft. Das Kennzeichen einer elliptischen Substitution ist aber \(|A|<2\) bzw. \(|A|<\sqrt{2}\), je nachdem eine quadrimodulare oder dimodulare Substitution vorliegt. Die gleichzeitigen Bedingungen \(|\overline{A}|<2\) und \(|A|<2\) erfüllen nur die ganzen Zahlen:
\[A=0,\quad \pm 1,\quad \pm j,\quad \pm\overline{j}\tag{2}\]
und die gleichzeitigen Bedingungen \(|\overline{A}|<\sqrt{2}\), \(|A|<\sqrt{2}\) nur die ganzen Zahlen:
\[A=0\text{ und }A=\pm 1.\tag{3}\]
Bei den quadrimodularen Substitutionen ist der Wert \(A=\pm 1\) unbrauchbar. Man hätte hier \(C\equiv 1 \pmod{2}\) und also:
\[A^{2}+C^{2}\equiv 2,\quad B^{2}+D^{2}\equiv 2+2j \pmod{4},\]
woraus \(B\equiv D\equiv j \pmod{2}\) folgt. Wir setzen demnach:
\[\EqKey{or-eq-607-4}B=j+2b,\quad D=j+2d,\tag{4}\] \NFolio{FR2}{244}wo \(b\) und \(d\) ganze Zahlen des Körpers \((\mathfrak{R}, j)\) sind. Nun folgt aus \Go{or-eq-603-4}{(4)} \Go{or-f-FR2-241}{S. 241} für \(A=\pm 1\) nach Multiplikation mit \((j+1)\):
\[B^{2}+D^{2}=(j+1)(C^{2}-3),\]
sowie wenn wir die Ausdrücke \Go{or-eq-607-4}{(4)} von \(B\) und \(D\) eintragen:
\[2-2j+4j(b+d)+4(b^{2}+d^{2})=(j+1)(C^{2}-3).\]
Setzt man \(b+d=x\) und reduziert \(\mkern-8mu\mon{8}\), so ergibt sich, je nachdem \(C^{2}\equiv 1\) oder \(\equiv 5 \pmod{8}\) gilt:
\[4x^{2}+4jx\equiv 4\text{ bzw. }\equiv 4j \pmod{8}\]
und also nach Fortnahme der Faktoren 4:
\[x^{2}+jx+1\equiv 0\text{ bzw. }x^{2}+jx+j\equiv 0 \pmod{2}.\]
Beide Kongruenzen sind irreduzibel, woraus die Unbrauchbarkeit von \(A=\pm 1\) hervorgeht. Für alle übrigen \(A\) aber werden wir Substitutionen in \(\mathfrak{G}\) finden: \emph{Unter den quadrimodularen Substitutionen treten an} \emph{elliptischen Substitutionen solche der Periode} 2, \emph{nämlich für \(A=0\), und weiter nur noch solche der Periode} 5, \emph{nämlich für \(A=\pm j\) und \(A=\pm\overline{j}\), auf; unter den dimodularen Substitutionen finden sich nur elliptische der Periode} 2 \emph{für \(A=0\) und solche der Periode} 4 \emph{für \(A=\pm 1\).}

\Figs{\OneFig{FR2_244.29}{29}}
Wir stellen nun die drei in der erweiterten Gruppe \(\overline{\mathfrak{G}}\) enthaltenen Spiegelungen:
\[\text{(\(\overline{S}\))}\quad \zeta'=-\overline{\zeta},\qquad \text{(\(\overline{T}\))}\quad \zeta'=\frac{-\overline{\zeta}+1}{\overline{\zeta}+1},\qquad \text{(\(\overline{U}\))}\quad \zeta'=\frac{1+j+\sqrt{j}}{(1+j-\sqrt{j})\overline{\zeta}}\]
zusammen, deren Symmetriehalbkreise der positiven \(\zeta\)-Halbebene durch:
\[\xi=0,\quad \xi^{2}+\eta^{2}+2\xi-1=0,\quad \xi^{2}+\eta^{2}=(1+j)(1+\sqrt{j})\tag{5}\]
gegeben sind und das in der \Go{or-fig-FR2_244.29}{Fig. 29} sichtbare Kreisbogendreieck der mit \(e_0\), \(e_1\), \(e_2\) bezeichneten und bei:
\[\zeta=(1+j+\sqrt{j})\frac{-\sqrt{j}+i\sqrt{2-j}}{2},\quad \frac{1+j+\sqrt{j}}{\sqrt{2}}i,\quad i\tag{6}\] \NFolio{FR2}{245}gelegenen Ecken eingrenzen. Es handelt sich hier um ein Kreisbogendreieck der Winkel \(\frac{\pi}{2}\), \(\frac{\pi}{4}\), \(\frac{\pi}{5}\), aus dem durch fortgesetzte Spiegelung eine lückenlose und einfache Bedeckung der ganzen \(\zeta\)-Halbebene mit einem Netze solcher Dreiecke entsteht (vgl. \Go{or-fig-FR2_244.29}{Fig. 29}). \emph{Hiernach ist die Grenzkreisgruppe der Signatur \((0,\penalty300  3; 2,\penalty300  4,\penalty300  5)\) ein Teiler unserer arithmetisch erklärten Gruppe \(\mathfrak{G}\).}

Wir behaupten weiter, daß außer den in dieser Grenzkreisgruppe bereits vertretenen Spiegelungen weitere auch in der Gruppe \(\mathfrak{G}\) nicht enthalten sind. Dies ist leicht geometrisch zur Evidenz zu bringen. Ein Schnittpunkt zweier Symmetriekreise ist stets Pol einer elliptischen Substitution. Liegt andererseits auf einem Symmetriekreise der Pol einer elliptischen Substitution der Periode \(\nu\), so laufen durch diesen Pol im ganzen \(\nu\) Symmetriekreise hindurch, die sich unter den Winkeln \(\frac{\pi}{\nu}\) schneiden. Enthält nun \(\mathfrak{G}\) noch eine Spiegelung, deren Symmetriekreis dem Netze der \Go{or-fig-FR2_244.29}{Fig. 29} nicht angehört, so zieht auch noch ein solcher Symmetriekreis durch das Innere des Dreiecks \(e_0\), \(e_1\), \(e_2\) hindurch. Dieser Kreis kann durch keine der Ecken \(e_0\) und \(e_2\) laufen, da hier bereits die kleinsten zulässigen Winkel \(\frac{\pi}{5}\) und \(\frac{\pi}{4}\) vorliegen. Würde er durch \(e_1\) hindurchlaufen (und den dort liegenden Winkel \(\frac{\pi}{2}\) halbieren), so würde er die Gegenseite \(e_0\), \(e_2\) im Innern schneiden. Hiernach müßte der fragliche Kreis wenigstens eine der beiden Seiten \(e_0e_1\) und \(e_0e_2\) im Innern schneiden. Soll nun ein Innenpunkt der Seite \(e_0e_1\) Pol einer Substitution der Periode 5 sein, so liefe durch ihn ein Symmetriekreis, der mit \(e_0e_1\) den Winkel \(\frac{\pi}{5}\) bilden würde\Fn{Man denke diesen Symmetriekreis aus dem Kreise \(ce_0e_2d\) mittels einer hyperbolischen Substitution hergestellt, die den Halbkreis \(ae_0e_1b\) zur Bahnkurve hat und von \(a\) nach \(b\) verschiebt.}. Dieser Kreis würde die Seite \(e_1e_2\) unter einem Winkel \(\vartheta\) des Intervalls:
\[\EqKey{or-eq-610-7}\frac{\pi}{4}<\vartheta<\frac{3\pi}{10}\tag{7}\]
erreichen. Diesem Intervall gehört aber überhaupt keiner der zulässigen Winkel \(\frac{m\pi}{4}\), \(\frac{n\pi}{5}\) an, so daß der fragliche Pol nicht auftreten kann. Genau so zeigt man, daß dem Innern der Seite \(e_0e_1\) kein Pol einer elliptischen Substitution der Periode 2 unserer Gruppe \(\mathfrak{G}\) angehören kann. Es würde ein die Seite \(e_0e_1\) senkrecht kreuzender Symmetriekreis auftreten, der \(e_0e_2\) unter einem Winkel \(\vartheta\) des Intervalls \Go{or-eq-610-7}{(7)} schneiden müßte. Eben deshalb kann auch kein Pol einer Substitution der Periode 4 auftreten, denn deren Quadrat wäre ja von der Periode 2. Die Untersuchung etwaiger Pole zu den Perioden 5 und 4 im Innern von \(e_0e_2\) \NFolio{FR2}{246}erledigt sich in derselben Art und mit dem gleichen Erfolg, nur tritt an Stelle von \Go{or-eq-610-7}{(7)} das Intervall:
\[\frac{\pi}{2}<\vartheta<\frac{11\pi}{20}.\]
Würde aber \(e_0e_2\) in einem Innenpunkte \(e\) von einem neuen Symmetriekreise senkrecht gekreuzt, so würde durch die zugehörige Spiegelung entweder der Pol \(e_0\) oder \(e_2\) in einen äquivalenten Pol \(e_2''\) transformiert, der der Dreiecksseite \(e_0e_2\) angehört. Beides ist aber bereits als unmöglich erwiesen.

Da in \(\mathfrak{G}\) nur die Spiegelungen der Grenzkreisgruppe der Signatur \((0, 3; 2, 4\ 5\Sic{67})\) und keine weiteren enthalten sind, so wird das Netz der \Go{or-fig-FR2_244.29}{Fig. 29} durch alle Substitutionen von \(\mathfrak{G}\) und also von \(\overline{\mathfrak{G}}\) in sich transformiert. Die einzelne Substitution von \(\overline{\mathfrak{G}}\) wird demnach das Dreieck \(e_0e_1e_2\) entweder in sich oder in ein anderes Dreieck unseres Netzes transformieren. Das Dreieck wird indessen nur durch die identische Substitution in sich transformiert, da die Eckpunkte \(e_0\), \(e_1\), \(e_2\) notwendig je sich selbst entsprechen müssen. \emph{Also ist das fragliche Kreisbogendreieck ein} \textbf{DB} \emph{der Gruppe \(\overline{\mathfrak{G}}\), und damit haben wir in der in \Go{or-2.3-s1}{§ 1} arithmetisch erklärten Gruppe die Grenzkreisgruppe der Signatur \((0,\penalty300  3; 2,\penalty300  4,\penalty300  5)\) erkannt.} Ein Dreieckspaar des Netzes liefert uns einen \textbf{DB} der ursprünglichen Gruppe \(\mathfrak{G}\). Diese Gruppe ist erzeugbar aus den Substitutionen:
\[S=\overline{T}\cdot\overline{U},\quad T=\overline{U}\cdot\overline{S},\quad U=\overline{S}\cdot\overline{T},\tag{8}\]
die den Relationen genügen:
\[\EqKey{or-eq-611-9}S^5=1,\quad T^2=1,\quad U^4=1,\quad S\cdot T\cdot U=1\tag{9}\]
und entwickelt die Gestalten haben:
\[\EqKey{or-eq-611-10}\left\{\begin{aligned} &S=\begin{pmatrix} 1+j-\sqrt{j}, & -1-j-\sqrt{j} \\ 1+j-\sqrt{j}, & 1+j+\sqrt{j} \end{pmatrix}, \\ &T=\begin{pmatrix} 0, & 1+j+\sqrt{j} \\ -1-j+\sqrt{j}, & 0 \end{pmatrix},\quad U=\begin{pmatrix} 1, & -1 \\ 1, & 1 \end{pmatrix}. \end{aligned}\right.\tag{10}\]
\emph{Wegen der vierten Relation \Go{or-eq-611-9}{(9)} läßt sich \(\mathfrak{G}\) auch bereits aus den beiden Substitutionen \(S\) und \(T\) erzeugen, die die Relationen befriedigen:}
\[S^5=1,\quad T^2=1,\quad (S\cdot T)^4=1.\tag{11}\]
Man kann \(\mathfrak{G}\) statt dessen natürlich auch aus \(T\) und \(U\) sowie auch aus \(U\) und \(S\) erzeugen.

\Head{\SecKey{2.3-s3}\HeadMark{2.3-h612}{§ 3. Hauptkongruenzgruppe dritter Stufe in der Gruppe G}§ 3. Hauptkongruenzgruppe dritter Stufe in der Gruppe \(\mathfrak{G}\).}
Zur Gewinnung von Teilern der Gruppe \(\mathfrak{G}\) kann man das Prinzip der Kongruenzgruppen anwenden. Insbesondere bilden alle Substitutionen von \(\mathfrak{G}\), die die Kongruenzen:
\[\EqKey{or-eq-613-1}B\equiv 0,\quad C\equiv 0,\quad D\equiv 0 \pmod{3}\tag{1}\] \NFolio{FR2}{247}befriedigen, einen als „\emph{Hauptkongruenzgruppe dritter Stufe}“ zu bezeichnenden Normalteiler eines endlichen Index \(\mu\). Daß die Kongruenzen \Go{or-eq-613-1}{(1)} einen Teiler erklären, geht aus der Zusammensetzungsregel \Go{or-eq-602-3}{(3)} \Go{or-f-FR2-241}{S. 241} hervor. Man hat hier nur nötigenfalls \(2A''\), \(2B''\), \(\cdots\) an Stelle von \(A''\), \(B''\), \(\cdots\) zu schreiben, was aber nicht stört, da 2 zu 3 teilerfremd ist. Daß es sich um einen Normalteiler handelt, geht aus den Gleichungen:
\[\begin{gathered} U^{-1}\cdot[A, B, C, D]\cdot U=[A, D, C, -B], \\ T^{-1}\cdot[A, B, C, D]\cdot T=[A, -B, (1+j)C-D, (1+j)(C-D)] \end{gathered}\]
mit Rücksicht darauf hervor, daß \(\mathfrak{G}\) aus \(T\) und \(U\) erzeugbar ist

Die Bestimmung des Index \(\mu\) erfordert eine etwas umständliche Abzählung. Gilt von zwei Substitutionen \(V'\) und \(V\):
\[\EqKey{or-eq-614-2}A'\equiv\sigma A,\quad B'\equiv\sigma B,\quad C'\equiv\sigma C,\quad D'\equiv\sigma D \pmod{3},\tag{2}\]
wo \(\sigma\) eine ganze Zahl des Körpers \((\mathfrak{R}, j)\) ist, so gehört \(V'\cdot V^{-1}\) der Hauptkongruenzgruppe dritter Stufe an Das zugehörige Komplement \(\mathfrak{G}_{\mu}\) erhalten wir demnach durch Reduktion der Gruppe \(\mathfrak{G}\mon{3}\), wobei zwei Substitutionen, die die Kongruenzen \Go{or-eq-614-2}{(2)} erfüllen, als nicht verschieden gelten.

Bei der fraglichen Reduktion wird \(j\) eine „\emph{Galoissche imaginäre Zahl}“, die als Wurzel der irreduziblen Kongruenz:
\[j^2+j+2\equiv 0 \pmod{3}\tag{3}\]
zu erklären ist. Es ist zunächst wegen:
\[A^2+C^2-j(B^2+D^2)\equiv\pm 1 \pmod{3}\tag{4}\]
mit den Determinanten \(+1\) und \(-1\) zu rechnen. Im letzteren Falle aber gelangen wir durch Erweiterung mit dem die Kongruenz \(\sigma^2\equiv -1 \pmod{3}\) erfüllenden Faktor \(\sigma\equiv 1-j\) zu einer Substitution der Determinante 1. Es sind also alle inkongruenten Lösungen der Kongruenz:
\[\EqKey{or-eq-615-5}A^2+C^2-j(B^2+D^2)\equiv 1 \pmod{3}\tag{5}\]
abzuzählen, wobei zwei Lösungen, die durch gleichzeitigen Zeichenwechsel von \(A\), \(B\), \(C\), \(D\) ineinander übergehen, als nicht verschieden gelten\Fn{Man beachte, daß die Kongruenz \(\sigma^2\equiv 1 \pmod{3}\) nur die Lösungen \(\sigma\equiv 1\) und \(\sigma\equiv -1\) hat.}.

Wegen des letzteren Umstandes dürfen wir \(A\) auf die fünf Reste:
\[\EqKey{or-eq-616-6}A\equiv 0, 1, 1-j, j, 1+j \pmod{3}\tag{6}\]
einschränken. Nun ist aber \(A\) diejenige Invariante der Substitution \([A,\penalty300  B,\penalty300  C,\penalty300  D]\) der \(\mathfrak{G}_{\mu}\), die die Periode bestimmt. In der Tat gilt der folgende Satz: \emph{Sieht man von der identischen Substitution ab, so hat \([A,\penalty300  B,\penalty300  C,\penalty300  D]\) die Periode 2, 3, 4 oder 5, je nachdem die erste, zweite, dritte oder eine der beiden letzten Kongruenzen \Go{or-eq-616-6}{(6)} gilt.} Man hat nämlich:
\[V^2\equiv[A^2+1, AB, AC, AD],\tag{7}\]
\[V^4\equiv[A^4-A^2-1, AB(A^2+1), AC(A^2+1), AD(A^2+1)].\tag{8}\] \NFolio{FR2}{248}Für \(A\equiv 0\) folgt also \(V^2\equiv 1\), ohne daß \(V\equiv 1\) wäre. Für \(A\equiv 1-j\) gilt \(A^2+1\equiv 0\) und also \(V^4\equiv 1\), ohne daß \(V^2\equiv 1\) wäre. Für \(A\equiv 1\) (oder besser \(\equiv -1\)) folgt:
\[V^2\equiv[A, -B, -C, -D]\equiv V^{-1} \pmod{3},\]
und also ist \(V\) entweder die identische Substitution, oder es liegt die Periode 3 vor. Ist \(A\equiv j\), so findet man:
\[A^4-A^2-1\equiv j\equiv A,\quad A^3+A\equiv -1,\]
so daß \(V^4\equiv V^{-1}\) wird, ohne daß \(V\equiv 1\) wäre. Also hat \(V\) die Periode 5. Dasselbe gilt, wenn \(A\equiv 1+j\) ist, da man hier für \(V^2\) die Invariante \(j\) und also die Periode 5 feststellt.

Um nun für die einzelne Periode die Anzahl der zugehörigen Substitutionen festzustellen, bemerken wir zunächst, daß die Zahl 3 die fünf quadratischen Reste hat:
\[0, 1, 1-j, -1+j, -1.\]
Durch Bildung der Summen zweier quadratischer Reste findet man den Satz: Die Kongruenz:
\[B^2+D^2\equiv a+bj \pmod{3}\tag{9}\]
ist durch 17 bzw. durch 8 inkongruente Zahlenpaare \(B\), \(D\) zu befriedigen, je nachdem \(a+bj\equiv 0\) oder \(\not\equiv 0 \pmod{3}\) gilt.

Ist nun erstlich \(A\equiv 0\) und also die Kongruenz:
\[B^2+D^2\equiv(1+j)(C^2-1) \pmod{3}\]
zu lösen, so haben wir \(C\) auf die fünf Reste \Go{or-eq-616-6}{(6)} zu beschränken. Für \(C\equiv 1\) haben wir 17 Lösungen, für die übrigen vier Werte \(C\) je 8; doch liefern die acht Lösungen für \(C\equiv 0\) nur vier verschiedene Substitutionen, da man hier noch einen gleichzeitigen Zeichenwechsel von \(B\) und \(D\) vornehmen kann. Die Anzahl der Substitutionen mit \(A\equiv 0\) ist also 45. Für \(A\equiv 1\) ist die Kongruenz:
\[B^2+D^2\equiv(1+j)C^2 \pmod{3}\]
zu lösen. Für \(C\equiv 0\) hat man 17 Lösungen, für die übrigen acht Reste je 8. Man findet also neben der hierher gehörigen identischen Substitution noch weitere 80 mit \(A\equiv 1\). Für \(A\equiv 1-j\) hat man die Anzahl inkongruenter Lösungen der Kongruenz:
\[B^2+D^2\equiv(1+j)(C^2+1) \pmod{3}\]
abzuzählen. In den beiden Fällen \(C\equiv\pm(1-j)\) hat man je 17 Lösungen und für die sieben anderen Reste \(C\) je 8, im ganzen also 90 Lösungen. In den beiden letzten Fällen \(A\equiv j\) und \(A\equiv 1+j\) sind die beiden Kongruenzen:
\[B^2+D^2\equiv(1+j)(C^2+2j),\quad B^2+D^2\equiv(1+j)(C^2+1+j) \pmod{3}\] \NFolio{FR2}{249}zu lösen. Da \(j\) und \(-1-j\) quadratische Nichtreste sind, so stehen rechts für alle neun inkongruenten Zahlen \(C\) nicht durch 3 teilbare Zahlen. Für jeden der neun inkongruenten Reste \(C\) hat man demnach in beiden Fällen acht inkongruente Lösungen, im ganzen somit \(2\cdot 72\) solche Lösungen. Die Gesamtzahl inkongruenter Substitutionen ist:
\[45+1+80+90+2\cdot 72=360,\]
und man gelangt zu dem Satze: \emph{Das Komplement der Hauptkongruenzgruppe dritter Stufe in der Gruppe \(\mathfrak{G}\) ist eine Gruppe \(\mathfrak{G}_{360}\) der Ordnung 360, in der außer der identischen Substitution 45 Substitutionen der Periode 2, 80 Substitutionen der Periode 3, 90 Substitutionen der Periode 4 und 144 der Periode 5 enthalten sind.}

\Head{\SecKey{2.3-s4}\HeadMark{2.3-h619}{§ 4. Zyklische und verwandte Teiler der Gruppe G\_(360)}§ 4. Zyklische und verwandte Teiler der Gruppe \(\mathfrak{G}_{360}\).}
Die in der \(\mathfrak{G}_{360}\) enthaltenen zyklischen Teiler ergeben sich aus dem Schlußsatze von \Go{or-2.3-s3}{§ 3}. Die Frage, inwieweit sie konjugiert sind, entscheidet man durch Aufstellung der zugehörigen Normalisatoren. Erstlich liefert die Substitution \([0,\penalty300  0,\penalty300  1,\penalty300  0]\) einen Teiler \(\mathfrak{G}_{2}\), dessen Normalisator aus allen Substitutionen \(V\equiv[A,\penalty300  B,\penalty300  C,\penalty300  D]\) besteht, die die Bedingung:
\[V\cdot[0, 0, 1, 0]\equiv[0, 0, 1, 0]\cdot V \pmod{3}\]
oder entwickelt:
\[[C, D, -A, -B]\equiv[C, -D, -A, B] \pmod{3}\]
erfüllen. Es gilt also entweder \(B\equiv D\equiv 0\) oder \(A\equiv C\equiv 0\), so daß man zu den acht Substitutionen geführt wird:
\[\EqKey{or-eq-620-1}\left\{\begin{aligned} &[1-j, 0, 1-j, 0], && [0, 0, 1, 0], && [1-j, 0, -1+j, 0], && [1, 0, 0, 0], \\ &[0, j, 0, 1], && [0, 1, 0, -j], && [0, j, 0, -1], && [0, 1, 0, j]. \end{aligned}\right.\tag{1}\]
Diese Substitutionen bilden eine \emph{Diedergruppe} \(\mathfrak{G}_{8}\), die ersten vier aber den in der Diedergruppe \(\mathfrak{G}_{8}\) enthaltenen \emph{zyklischen Teiler} \(\mathfrak{G}_{4}\). Jede mit \([1-j,\penalty300  0,\penalty300  1-j,\penalty300  0]\) vertauschbare Substitution muß auch mit \([0,\penalty300  0,\penalty300  1,\penalty300  0]\) vertauschbar sein, also der \(\mathfrak{G}_{8}\) angehören. Man zeigt, daß \([1-j,\penalty300  0,\penalty300  1-j,\penalty300  0]\) die zyklische \(\mathfrak{G}_{4}\) zum Normalisator hat, diese \(\mathfrak{G}_{4}\) aber die Dieder-\(\mathfrak{G}_{8}\). Es ergibt sich der erste Satz: \emph{Alle 45 Substitutionen der Periode 2 sind konjugiert, desgleichen alle 90 Substitutionen der Periode 4; man hat 45 konjugierte zyklische \(\mathfrak{G}_{4}\) und als ihre Normalisatoren 45 konjugierte diedrische Teiler \(\mathfrak{G}_{8}\).} Der einzelne Teiler \(\mathfrak{G}_{2}\) ist stets in fünf \(\mathfrak{G}_{8}\) enthalten, aber nur in einer Diedergruppe \(\mathfrak{G}_{8}\) als Normalteiler

Unter den 80 Substitutionen der Periode 3 sind speziell die beiden:
\[\EqKey{or-eq-621-2}V_1\equiv[1, 1, 0, 1-j],\quad V_2\equiv[1, 1, 0, -1+j]\tag{2}\] \NFolio{FR2}{250}enthalten, \emph{die nicht konjugiert sind.} Es gäbe sonst eine Substitution \(V\), die die Bedingung \(V\cdot V_2\equiv V_1\cdot V \pmod{3}\) oder ausführlich die Kongruenzen:
\[\begin{aligned} A+jB+(1+jD)\Sic{68}&\equiv\pm(A+jB-(1+j)D), \\ A+B-(1-j)C&\equiv\pm(A+B-(1-j)C), \\ (1+j)B+C-jD&\equiv\pm((1+j)B+C+jD), \\ -(1-j)A-C+D&\equiv\pm((1-j)A+C+D) \end{aligned}\]
befriedigen würde. Die Annahme des unteren Zeichens führt zu der unbrauchbaren Folge \(A\equiv B\equiv C\equiv D\equiv 0\). Gilt aber das obere Zeichen, so folgt:
\[(1-j)A+C\equiv 0,\quad D\equiv 0,\]
worauf sich aus \Go{or-eq-615-5}{(5)} \Go{or-f-FR2-247}{S. 247}:
\[-jB^2\equiv 1,\quad B^2\equiv 2j+2 \pmod{3}\]
ergibt. Indessen ist \((2j+2)\) quadratischer Nichtrest, so daß \(V_1\) und \(V_2\) nicht konjugiert sind.

Aus der Kongruenz:
\[\begin{gathered}{} [1, B, 0, (1-j)B]\cdot[1, B', 0, (1-j)B'] \\ \equiv[1, B+B', 0, (1-j)(B+B')] \end{gathered}\]
ergibt sich der Satz: \emph{Die neun Substitutionen \([1,\penalty300  B,\penalty300  0,\penalty300  (1-j)B]\) bilden einen kommutativen Teiler \(\mathfrak{G}_{9}\), der außer der identischen Substitution acht Substitutionen der Periode 3, unter ihnen \(V_1\) enthält. Ebenso bilden die neun Substitutionen \([1,\penalty300  B,\penalty300  0,\penalty300  (-1+j)B]\) einen kommutativen Teiler \(\mathfrak{G}_{9}\) mit acht Substitutionen der Periode 3, unter ihnen \(V_2\).} Diese beiden \(\mathfrak{G}_{9}\) sind die Normalisatoren der Substitutionen \(V_1\) und \(V_2\); denn man findet für eine Substitution \([A,\penalty300  B,\penalty300  C,\penalty300  D]\), die z. B. mit \(V_1\) vertauschbar sein soll, die Bedingungen \((1-j)B\equiv D\), \(C\equiv 0\), was zu den neun Substitutionen \([1,\penalty300  B,\penalty300  0,\penalty300  (1-j)B]\) zurückführt. \emph{Man hat hiernach zwei Systeme von je 40 konjugierten Substitutionen der Periode 3, wobei das eine System \(V_1\) und das andere \(V_2\) enthält.}

Es soll festgestellt werden, welche unter den Substitutionen der Gestalt \([1,\penalty300  B',\penalty300  0,\penalty300  (1-j)B']\) mit \([1,\penalty300  1,\penalty300  0,\penalty300  1-j]\) konjugiert sind. Es ist also die Frage, ob es eine Substitution \(V\equiv[A,\penalty300  B,\penalty300  C,\penalty300  D]\) gibt, die die Bedingung:
\[V\cdot[1, 1, 0, 1-j]\equiv[1, B', 0, (1-j)B']\cdot V\]
oder ausführlich geschrieben die Kongruenzen:
\[\EqKey{or-eq-623-3}\left\{\begin{aligned} A+jB-(1+j)D&\equiv\pm(A+B'[jB-(1+j)D]), \\ A+B+(1-j)C&\equiv\pm(B+B'[A-(1-j)C]), \\ C-((1+j)B+jD)&\equiv\pm(C+B'[(1+j)B+jD]), \\ (1-j)A-C+D&\equiv\pm(D+B'[(1-j)A+C]) \end{aligned}\right.\tag{3}\] \NFolio{FR2}{251}befriedigt. Gelten die unteren Zeichen, so liefert die zweite und die mit \((j-1)\) multiplizierte vierte Kongruenz:
\[\begin{aligned} A+(1-j)C&\equiv B-B'(A-(1-j)C), \\ A+(1-j)C&\equiv -(1-j)D-B'(A-(1-j)C). \end{aligned}\]
Man findet also:
\[-B\equiv(1-j)D\]
und leitet daraus die vier Kongruenzen ab:
\[\begin{aligned} B+(1-j)D&\equiv 0, & jB-(1+j)D&\equiv 0, \\ (1+j)B+jD&\equiv 0, & B^2+D^2&\equiv 0. \end{aligned}\]
Die erste und dritte Kongruenz \Go{or-eq-623-3}{(3)} ergeben damit \(A\equiv 0\), \(C\equiv 0\), während man im Widerspruch damit aus der Kongruenz \Go{or-eq-615-5}{(5)} \Go{or-f-FR2-247}{S. 247} die Folgerung \(A^2+C^2\equiv 1\) zieht. Also sind in \Go{or-eq-623-3}{(3)} die unteren Zeichen nicht brauchbar. Gelten die oberen Zeichen, so liefern die mit \((1+j)\) multiplizierte erste und die mit \(j\) multiplizierte dritte Kongruenz \Go{or-eq-623-3}{(3)}:
\[(B'-1)(B+(1-j)D)\equiv 0,\quad (B'+1)(B+(1-j)D)\equiv 0.\]
Durch Subtraktion dieser Kongruenzen voneinander folgt bei Benutzung von \Go{or-eq-615-5}{(5)} \Go{or-f-FR2-247}{S. 247}:
\[B+(1-j)D\equiv 0,\quad A^2+C^2\equiv 1.\]
Die mit \(((1-j)A-C)\) multiplizierte letzte Kongruenz \Go{or-eq-623-3}{(3)} ergibt jetzt:
\[((1-j)A-C)^2\equiv B'((1-j)^2A^2-C^2)\equiv -B'(A^2+C^2)\equiv -B',\]
und da \(-1\) quadratischer Rest von 3 ist, so folgt, daß auch \(B'\) quadratischer Rest von 3 sein muß. Wir gelangen zu dem Ergebnis: \emph{Unter den acht Substitutionen \([1,\penalty300  B,\penalty300  0,\penalty300  (1-j)B]\) mit \(B\not\equiv 0\) sind die vier konjugiert, in denen \(B\) quadratischer Rest von 3 ist, und weiter die vier mit quadratischen Nichtresten \(B\), so daß die kommutative \(\mathfrak{G}_{9}\) je vier Substitutionen aus den beiden Systemen von 40 konjugierten Substitutionen der Periode 3 enthält. Jede Substitution der Periode 3 ist mit ihrer inversen Substitution konjugiert.} Wegen der letzten Angabe hat man nur zu berücksichtigen, daß \(-1\) quadratischer Rest von 3 ist. Übrigens wird man diese Entwicklung auf die zweite Substitution \Go{or-eq-621-2}{(2)} leicht Schritt für Schritt mit dem gleichen Ergebnis übertragen.

Da die einzelne kommutative \(\mathfrak{G}_{9}\) je vier Substitutionen aus beiden Systemen von je 40 konjugierten Substitutionen der Periode 3 enthält und jede Substitution dieser Periode nur in einer Gruppe \(\mathfrak{G}_{9}\) (ihrem Normalisator) enthalten ist, so ergibt sich weiter der Satz: \emph{Man hat in der \(\mathfrak{G}_{360}\) zehn kommutative konjugierte Teiler \(\mathfrak{G}_{9}\), die also als Normalisatoren Teiler \(\mathfrak{G}_{36}\) der Ordnung 36 besitzen müssen}\Fn{Dies ist in Übereinstimmung mit den Sylowschen Sätzen in \GoV{I}{or-f-FR1-294}{I, 294}.} Der zur \(\mathfrak{G}_{9}\) der Substitutionen \([1,\penalty300  B,\penalty300  0,\penalty300  (1-j)B]\) gehörende Normalisator ist durch \NFolio{FR2}{252}\(D\equiv(1-j)B\) charakterisiert. Er enthält die neun Substitutionen der Periode 2:
\[\EqKey{or-eq-624-4}[0, B, 1, (1-j)B]\tag{4}\]
und weiter die 18 Substitutionen der Periode 4:
\[[1-j, B, 1-j, (1-j)B],\quad [1-j, B, -1+j, (1-j)B].\tag{5}\]
Die neun Substitutionen \Go{or-eq-624-4}{(4)} bilden mit der \(\mathfrak{G}_{9}\) für sich einen Teiler \(\mathfrak{G}_{18}\). \emph{In der \(\mathfrak{G}_{360}\) finden sich demnach zehn konjugierte Teiler \(\mathfrak{G}_{36}\) und in ihnen ebenso viele konjugierte Teiler \(\mathfrak{G}_{18}\).} Die einzelne zyklische \(\mathfrak{G}_{4}\) tritt immer in zweien unter den zehn konjugierten \(\mathfrak{G}_{36}\) auf.

Soll die Substitution \([j,\penalty300  1-j,\penalty300  0,\penalty300  0]\) der Periode 5 mit \([A,\penalty300  B,\penalty300  C,\penalty300  D]\) vertauschbar sein, so muß:
\[\begin{aligned} &[jA-(1+j)B, & (1-j)A+jB, && jC-(1+j)D, && (1-j)C+jD] \\ \equiv\ &[jA-(1+j)B, & (1-j)A+jB, && jC+(1+j)D, && -(1-j)C+jD] \end{aligned}\]
zutreffen. Hieraus folgt \(C\equiv 0\), \(D\equiv 0\), und die einzigen Substitutionen, die diese Kongruenzen befriedigen, sind die fünf Potenzen von
\[[j, 1-j, 0, 0],\]
wie man leicht durch die Aufsuchung aller Lösungen von \(A^2-jB^2\equiv 1\) feststellt. Die Substitution \([j,\penalty300  1-j,\penalty300  0,\penalty300  0]\) ist also eine unter 72 konjugierten, so daß die gesamten 72 Substitutionen mit der Invariante \(j\) [vierter Fall \Go{or-eq-616-6}{(6)} \Go{or-f-FR2-247}{S. 247}] konjugiert sind und insbesondere je zwei inverse unter ihnen konjugiert ausfallen. Genau die gleichen Aussagen gelten von den 72 Substitutionen mit der Invariante \((1+j)\), die als die zweiten Potenzen der Substitutionen mit \(A=j\) darstellbar sind. Übrigens wird \([j,\penalty300  1-j,\penalty300  0,\penalty300  0]\) durch \([0,\penalty300  0,\penalty300  1,\penalty300  0]\) in die inverse Substitution \([j,\penalty300  -1+j,\penalty300  0,\penalty300  0]\) transformiert, so daß aus diesen beiden Substitutionen eine Diedergruppe \(\mathfrak{G}_{10}\) erzeugt wird, die der Normalisator des aus \([j,\penalty300  1-j,\penalty300  0,\penalty300  0]\) entstehenden zyklischen Teilers \(\mathfrak{G}_{5}\) ist. Wir haben damit das Ergebnis gewonnen: \emph{In der \(\mathfrak{G}_{360}\) sind 72 konjugierte Substitutionen der Periode 5 mit \(A\equiv j\) und ebenso viele konjugierte Substitutionen der gleichen Periode mit \(A\equiv 1+j\) enthalten; sie bilden 36 konjugierte zyklische Teiler \(\mathfrak{G}_{5}\), denen als Normalisatoren ebenso viele konjugierte Teiler \(\mathfrak{G}_{10}\) vom Diedertypus zugehören.}

Es läßt sich jetzt leicht zeigen, \emph{daß die Gruppe \(\mathfrak{G}_{360}\) „einfach“ ist.} Ein Normalteiler enthält nämlich vom einzelnen System konjugierter Substitutionen entweder keine oder alle Substitutionen. Dabei wird, falls die Substitutionen der Periode 4 auftreten, auch das System der 45 Substitutionen der Periode 2 im Normalteiler enthalten sein. Ebenso werden entweder alle 144 Substitutionen der Periode 5 vorkommen oder keine. Die Ordnung \(\mu\) eines Normalteilers ist demnach in der Gestalt:
\[\mu=1+45\varepsilon_1+90\varepsilon_1\varepsilon_2+40\varepsilon_3+40\varepsilon_4+144\varepsilon_5\] \NFolio{FR2}{253}darstellbar, wo die \(\varepsilon\) gleich 0 oder gleich 1 sind. Für einen echten Teiler ist zunächst \(\varepsilon_5=0\), so daß \(\mu\) teilerfremd gegen 5 und also Teiler von 72 sein muß. Somit ist auch \(\varepsilon_2=0\), und man hätte \(\varepsilon_1\), \(\varepsilon_3\), \(\varepsilon_4\) so zu bestimmen, daß:
\[\mu=1+45\varepsilon_1+40\varepsilon_3+40\varepsilon_4\]
in 72 aufgeht. Hieraus folgt \(\varepsilon_1=0\), \(\varepsilon_3=0\), \(\varepsilon_4=0\), womit die Behauptung bewiesen ist.

\Head{\SecKey{2.3-s5}\HeadMark{2.3-h627}{§ 5. Tetraeder-, Oktaeder- und Ikosaedergruppen in der G\_(360)}§ 5. Tetraeder-, Oktaeder- und Ikosaedergruppen in der \(\mathfrak{G}_{360}\).}
Die Forderung der Vertauschbarkeit der beiden Substitutionen \([0,\penalty300  0,\penalty300  1,\penalty300  0]\), \([0,\penalty300  B,\penalty300  C,\penalty300  D]\) der Periode 2 führt zu den Kongruenzen:
\[\EqKey{or-eq-628-1}C\equiv 0,\quad B^2+D^2\equiv -1-j \pmod{3}\tag{1}\]
oder zu \(B\equiv 0\), \(D\equiv 0\). Während die beiden letzten Kongruenzen zur Substitution \([0,\penalty300  0,\penalty300  1,\penalty300  0]\) führen, werden die beiden Kongruenzen \Go{or-eq-628-1}{(1)} von den weiteren vier Substitutionen:
\[[0, 1, 0, j],\quad [0, 1, 0, -j],\quad [0, j, 0, 1],\quad [0, j, 0, -1]\tag{2}\]
und nur von diesen befriedigt. Es handelt sich um die vier Substitutionen der Periode 2, die neben \([0,\penalty300  0,\penalty300  1,\penalty300  0]\) in der Dieder-\(\mathfrak{G}_{8}\) \Go{or-eq-620-1}{(1)} \Go{or-f-FR2-249}{S. 249} enthalten sind. Der Struktur der Dieder-\(\mathfrak{G}_{8}\) entsprechend gelangen wir zu zwei jedenfalls in der \(\mathfrak{G}_{8}\) nicht konjugierten Vierergruppen:
\[[0, 0, 1, 0],\quad [0, 1, 0, j],\quad [0, j, 0, -1],\quad [1, 0, 0, 0],\tag{3}\]
\[[0, 0, 1, 0],\quad [0, 1, 0, -j],\quad [0, j, 0, 1],\quad [1, 0, 0, 0].\tag{4}\]
Da die einzelne Substitution der Periode 2 in zwei Vierergruppen auftritt, so haben wir im ganzen \(2\cdot 45:3=30\) Vierergruppen in der \(\mathfrak{G}_{360}\), die entweder alle konjugiert sind oder zwei Systeme zu je 15 konjugierten \(\mathfrak{G}_{4}\) liefern. Im ersten Falle hat die einzelne \(\mathfrak{G}_{4}\) einen Normalisator \(\mathfrak{G}_{12}\), der bekanntlich den Tetraedertypus besitzt, im zweiten Falle einen Normalisator \(\mathfrak{G}_{24}\) vom Oktaedertypus. Der zweite Fall liegt vor, da der Normalisator, wie wir schon wissen, eine Dieder-\(\mathfrak{G}_{8}\) enthält: \emph{Die \(\mathfrak{G}_{360}\) enthält zwei Systeme von je 15 konjugierten Teilern \(\mathfrak{G}_{24}\) vom Oktaedertypus und in ihnen dann natürlich auch zwei Systeme von je 15 konjugierten Tetraedergruppen \(\mathfrak{G}_{12}\) und Vierergruppen \(\mathfrak{G}_{4}\).}

Die bisher befolgte Methode, von den zyklischen Teilern aus durch Herstellung von Normalisatoren zu nichtzyklischen Teilern zu gelangen, versagt nun bei den wichtigsten Teilern unserer \(\mathfrak{G}_{360}\), nämlich bei zwei Systemen von je sechs konjugierten Teilern \(\mathfrak{G}_{60}\) vom Ikosaedertypus. Um sie zu finden, knüpfen wir an die beiden Substitutionen:
\[\EqKey{or-eq-629-5}\mathbf{S}\equiv[1+j, 1+j, 0, 0],\quad \mathbf{T}\equiv[0, 1, 0, -j]\tag{5}\] \NFolio{FR2}{254}der Perioden 5 und 2 an\Fn{Sie liefern in \(\mathbf{S}\cdot\mathbf{T}\equiv[1,\penalty300  1+j,\penalty300  -j,\penalty300  -1]\) eine Substitution der Periode 3. Hieraus würde nach einem bekannten Satze der Gruppentheorie (vgl. „Modulfunkt.“ I, 456) bereits folgen, daß \(\mathbf{S}\) und \(\mathbf{T}\) eine Ikosaeder-\(\mathfrak{G}_{60}\) erzeugen.} und setzen diese Substitutionen in folgender Art in eine neue Gestalt: Die ganze algebraische Zahl:
\[\varepsilon=-j+(1-j)\sqrt{j}\tag{6}\]
genügt \(\mkern-8mu\mon{3}\) der Kongruenz:
\[\varepsilon^5\equiv 1,\tag{7}\]
und für ihre Potenzen gilt:
\[\left\{\begin{aligned} &\varepsilon\equiv -j+(1-j)\sqrt{j}, && \varepsilon^2\equiv(1+j)-(1+j)\sqrt{j}, \\ &\varepsilon^3\equiv(1+j)+(1+j)\sqrt{j}, && \varepsilon^4\equiv -j-(1-j)\sqrt{j}. \end{aligned}\right.\tag{8}\]
Hieraus folgt weiter:
\[\EqKey{or-eq-629-9}\left\{\begin{aligned} &\varepsilon+\varepsilon^4\equiv j,\quad \varepsilon^2+\varepsilon^3\equiv -1-j, \\ &\varepsilon-\varepsilon^2-\varepsilon^3+\varepsilon^4\equiv 1+2j=\sqrt{5}, \\ &\varepsilon-\varepsilon^4\equiv -(1+2j)\sqrt{j}\equiv -\sqrt{5}\sqrt{j}, \end{aligned}\right.\tag{9}\]
sowie durch Multiplikation der ersten und vierten Kongruenz \Go{or-eq-629-9}{(9)}:
\[\varepsilon^2-\varepsilon^3\equiv -\sqrt{5}j\sqrt{j}.\]
Die beiden letzten Kongruenzen setzen wir in die Gestalten:
\[\frac{\varepsilon-\varepsilon^4}{\sqrt{5}}\equiv -\sqrt{j},\quad \frac{\varepsilon^2-\varepsilon^3}{\sqrt{5}}\equiv -j\sqrt{j}.\tag{10}\]
Mit Hilfe der eingeführten Zahl \(\varepsilon\) schreiben sich die Substitutionen \Go{or-eq-629-5}{(5)} so:
\[\EqKey{or-eq-629-11}\mathbf{S}\equiv\begin{pmatrix} \varepsilon^3, & 0 \\ 0, & \varepsilon^2 \end{pmatrix},\quad \mathbf{T}\equiv\begin{pmatrix} -\frac{\varepsilon-\varepsilon^4}{\sqrt{5}}, & \frac{\varepsilon^2-\varepsilon^3}{\sqrt{5}} \\[7pt] \frac{\varepsilon^2-\varepsilon^3}{\sqrt{5}}, & \frac{\varepsilon-\varepsilon^4}{\sqrt{5}} \end{pmatrix}.\tag{11}\]
Hier sind wir zu den erzeugenden Substitutionen \Go{or-eq-115-1}{(1)} \Go{or-f-FR2-42}{S. 42} der Ikosaedergruppe zurückgeführt, wobei an Stelle der damaligen Gleichungen jetzt Kongruenzen \(\mkern-8mu\mon{3}\) treten und \(\varepsilon\mon{3}\) die Rolle einer fünften Einheitswurzel spielt.

Eine entsprechende Betrachtung kann man an die beiden Substitutionen:
\[\EqKey{or-eq-630-12}\mathbf{S}\equiv[1+j, 1+j, 0, 0],\quad \mathbf{T}'\equiv[0, 1, 0, j]\tag{12}\]
anknüpfen, wobei \(\varepsilon\) im bisherigen Sinne gebraucht wird. Man gelangt wieder zu den Gestalten \Go{or-eq-629-11}{(11)}, nur daß in der zweiten Substitution der zweite und dritte Koeffizient entgegengesetzte Zeichen haben\Fn{Bei der \Go{or-f-FR2-42}{S. 42} betrachteten Ikosaeder-\(\mathfrak{G}_{60}\) hätte man also auf die Substitutionsvariable die Spiegelung an der imaginären Achse vorzunehmen, um die neue Gestalt der Gruppe zu erhalten.}.

\NFolio{FR2}{255}Die beiden so erhaltenen Ikosaedergruppen haben zwar die Substitution \(\mathbf{S}\) gemein. Sie sind aber nicht identisch, da sonst in ihnen auch die Substitution der Periode 4:
\[\mathbf{T}'\cdot\mathbf{T}\equiv[1-j, 0, 1-j, 0]\]
auftreten würde, was ausgeschlossen ist. Die einzelne \(\mathfrak{G}_{60}\) ist ihr eigener Normalisator\Fn{Es wird sogleich bewiesen werden, daß die \(\mathfrak{G}_{60}\) die echten Teiler höchster Ordnung der \(\mathfrak{G}_{360}\) sind.} und gehört demnach einem System von sechs konjugierten Teilern \(\mathfrak{G}_{60}\) an. Da die \(\mathfrak{G}_{60}\) sechs zyklische \(\mathfrak{G}_{5}\) enthält und im ganzen 36 konjugierte \(\mathfrak{G}_{5}\) in der \(\mathfrak{G}_{360}\) auftreten, so findet sich die einzelne \(\mathfrak{G}_{5}\) nur in einer unter den sechs konjugierten \(\mathfrak{G}_{60}\). Die beiden oben aufgestellten \(\mathfrak{G}_{60}\) sind demnach nicht konjugiert: \emph{In der Gruppe \(\mathfrak{G}_{360}\) treten zwei Systeme von je sechs konjugierten Teilern \(\mathfrak{G}_{60}\) vom Ikosaedertypus auf, die durch die beiden aus den Substitutionen \Go{or-eq-629-5}{(5)} bzw. \Go{or-eq-630-12}{(12)} zu erzeugenden \(\mathfrak{G}_{60}\) repräsentiert werden.}

Indem man vom einzelnen echten Teiler nötigenfalls wiederholt zu seinem Normalisator aufsteigt, muß man, da die \(\mathfrak{G}_{360}\) einfach ist, in jedem Falle zu einem \emph{echten} Teiler \(\mathfrak{G}_{\mu}\) höchster Ordnung gelangen, der sein eigener Normalisator ist. Dieser ist dann einer unter \(t\) konjugierten echten Teilern, wo \(\mu\cdot t=360\) ist. Die \(t\) Teiler \(\mathfrak{G}_{\mu}\) haben, da die \(\mathfrak{G}_{360}\) einfach ist, als Durchschnitt nur die \(\mathfrak{G}_{1}\). Zufolge des zweiten Satzes in \GoV{I}{or-f-FR1-335}{I, 335} gelangt man von diesen Teilern aus zu einer Darstellung der \(\mathfrak{G}_{360}\) als transitive Permutationsgruppe des Grades \(t\). Also ist \(t\geqq 6\), und man erkennt, daß die echten Teiler \(\mathfrak{G}_{\mu}\) eine Ordnung \(\mu\leqq 60\) haben. \emph{Die Ikosaedergruppen \(\mathfrak{G}_{60}\) der beiden Systeme sind die echten Teiler höchster Ordnung der \(\mathfrak{G}_{360}\), und diese Gruppe ist als transitive Permutationsgruppe sechsten Grades darstellbar, d. h. sie ist isomorph mit der alternierenden Gruppe \(\mathfrak{G}_{360}\) dieses Grades}\Fn{Die erste Erzeugende \Go{or-eq-611-10}{(10)} \Go{or-f-FR2-246}{S. 246} von der Periode 5 ist in einer und nur einer \(\mathfrak{G}_{60}\) des einzelnen Systems enthalten. Ihr entspricht also eine Permutation, bei der eine \(\mathfrak{G}_{60}\) sich selbst entspricht, während die anderen fünf eine Permutation der Periode 5, d. h. eine zyklische, mithin \emph{gerade} Permutation erfahren. Die Erzeugende \(T\) tritt in zwei Ikosaedergruppen \(\mathfrak{G}_{60}\) des einzelnen Systems auf. Sie transformiert also diese beiden \(\mathfrak{G}_{60}\) in sich und permutiert die übrigen vier \(\mathfrak{G}_{60}\) zu Paaren, so daß wieder eine gerade Permutation vorliegt. Die \(\mathfrak{G}_{360}\) als Permutationsgruppe sechsten Grades ist also diejenige der \emph{geraden} Permutationen.} Als solche werden wir die \(\mathfrak{G}_{360}\) bald unmittelbar darstellen.

\Head{\SecKey{2.3-s6}\HeadMark{2.3-h633}{§ 6. Kongruenzgruppen vom Index 6 und zugehörige Gleichungen sechsten Grades}§ 6. Kongruenzgruppen vom Index 6 und zugehörige Gleichungen sechsten Grades.}
Den zwei Systemen von Ikosaedergruppen \(\mathfrak{G}_{60}\) innerhalb der \(\mathfrak{G}_{360}\) entsprechen zwei Systeme von je sechs konjugierten Kongruenzgruppen dritter Stufe vom Index 6 innerhalb der in \Go{or-2.3-s1}{§ 1}, \Go{or-f-FR2-241}{S. 241} ff., erklärten Gruppe \(\mathfrak{G}\), die wir ihrem Index entsprechend mit \(\mathfrak{G}_{(6)}\) bezeichnen wollen. \NFolio{FR2}{256}Wir stellen zunächst fest, \emph{daß die beiden Systeme dieser \(\mathfrak{G}_{(6)}\) innerhalb der durch Spiegelungen erweiterten Gruppe \(\overline{\mathfrak{G}}\) konjugiert werden.} Transformieren wir nämlich durch die Spiegelung an der imaginären \(\zeta\)-Achse, so läuft dies darauf hinaus, daß in der einzelnen \(\zeta\)-Substitution der zweite und der dritte Koeffizient Zeichenwechsel erfahren. Hierbei tauschen sich die Erzeugendenpaare \Go{or-eq-629-5}{(5)} und \Go{or-eq-630-12}{(12)} \Go{or-f-FR2-253}{S. 253} ff. zweier in \(\mathfrak{G}\) noch nicht konjugierten \(\mathfrak{G}_{60}\) in der Tat aus.

Wählen wir eine \(\mathfrak{G}_{60}\), die die unter \Go{or-eq-611-10}{(10)} \Go{or-f-FR2-246}{S. 246} gegebene erste erzeugende Substitution \(S\) der Gruppe \(\mathfrak{G}\) nicht enthält, so sind die fünf den Punkt \(e_0\) in \Go{or-fig-FR2_244.29}{Fig. 29}, \Go{or-f-FR2-244}{S. 244}, umgebenden Dreieckspaare bezüglich der \(\mathfrak{G}_{(6)}\) inäquivalent. Wir fügen noch, wie in \Go{or-fig-FR2_256.30}{Fig. 30}, das Dreieckspaar \(e_0'e_2e_2'\) an und erhalten dann bei geeigneter Zusammenordnung der Randkurven den \textbf{DB} einer unserer \(\mathfrak{G}_{(6)}\). Jedenfalls gehören die Seiten \(e_0'e_2\) und \(e_0'e_2'\) zusammen. Im übrigen muß die Zusammenordnung unsymmetrisch sein. Es zeigt sich, daß nur zwei Zusammenordnungen brauchbar sind, nämlich die in \Go{or-fig-FR2_256.30}{Fig. 30} angegebene und die bezüglich des Kreisbogens \(e_0e_1e_0'\) zu ihr symmetrische. Führen wir nämlich die Funktion \(L(\zeta)\) ein, die das Doppeldreieck der \(\zeta\)-Halbebene auf die schlichte \(L\)-Ebene abbildet, und zwar derart, daß in den Eckpunkten \(e_2\), \(e_1\), \(e_0\) bzw. die Werte \(L=0, 1, \infty\) stattfinden, so wird der \textbf{DB} der \Go{or-fig-FR2_256.30}{Fig. 30} auf \emph{eine sechsblätterige Riemannsche Fläche über der \(L\)-Ebene} abgebildet, die folgende Verzweigung hat: \emph{Bei \(L=0\) liegen ein zweiblätteriger und ein vierblätteriger Verzweigungspunkt, bei \(L=1\) hat man zwei zweiblätterige Verzweigungspunkte und zwei isoliert verlaufende Blätter und bei \(L=\infty\) einen fünfblätterigen Verzweigungspunkt und ein isoliert verlaufendes Blatt.} Damit haben wir eine bei unserem Dreiecksnetze zulässige Verzweigung gewonnen. Man gewinnt die zur eben beschriebenen Fläche symmetrische Fläche, wenn man die durch Spiegelung am Kreise \(e_0e_1e_0'\) aus \Go{or-fig-FR2_256.30}{Fig. 30} entstehende Zuordnung zugrunde legt. Man wird leicht feststellen, daß alle anderen unsymmetrischen Zuordnungen der Randkurven des \textbf{DB} zu unzulässig verzweigten Riemannschen Flächen hinführen. \emph{Man hat demnach in} \Go{or-fig-FR2_256.30}{Fig. 30} \emph{den} \textbf{DB} \emph{einer der zwölf Kongruenzgruppen \(\mathfrak{G}_{(6)}\) wirklich gewonnen.}

\Figs{\OneFig{FR2_256.30}{30}}
Grundlegend ist nun, \emph{daß die gewonnene sechsblätterige Riemannsche Fläche das Geschlecht \(p=0\) hat.} Es existiert demnach eine eindeutige automorphe Funktion \(\tau(\zeta)\) der ausgesuchten Gruppe \(\mathfrak{G}_{(6)}\), die im \textbf{DB} derselben jeden komplexen Wert nur einmal annimmt. Diese Funktion \(\tau\) genügt als algebraische Funktion von \(L\) einer Gleichung sechsten Grades, \NFolio{FR2}{257}und umgekehrt ist \(L\) eine rationale Funktion sechsten Grades von \(\tau\). Die Funktion \(\tau\) aber wollen wir dadurch eindeutig festlegen, daß wir auf der Riemannschen Fläche bei \(L=\infty\) im isolierten Blatte \(\tau=0\) und ebenda im fünfblätterigen Verzweigungspunkte \(\tau=\infty\) vorschreiben, während bei \(L=0\) im vierblätterigen Verzweigungspunkte \(\tau=1\) zutreffe. In bekannter Weise leiten wir dann aus der Verzweigung der Fläche für die rationale Darstellung von \(L\) durch \(\tau\) den Ansatz ab:
\[\EqKey{or-eq-637-1}L:(L-1):1=(\tau+a)^2(\tau-1)^4:(\tau^2+\alpha\tau+\beta)(\tau^2+\gamma\tau+\delta^2)\Sic{69}:b\tau.\tag{1}\]

Durch Differentiation nach \(\tau\) findet man aus \Go{or-eq-637-1}{(1)}
\[\begin{aligned} b\tau^2\frac{dL}{d\tau}&=(\tau+a)(\tau-1)^3(5\tau^2+(3a-1)\tau+a), \\ b\tau^2\frac{dL}{d\tau}&=(\tau^2+\gamma\tau+\delta)(5\tau^4+(4\alpha+3\gamma)\tau^3+(2\alpha\gamma+3\beta+\delta)\tau^2 \\ &\quad +\beta\gamma\tau-\beta\delta) \end{aligned}\]
Die beiden rechts stehenden ganzen Funktionen sechsten Grades von \(\tau\) sind identisch. Da indessen \((\tau^2+\gamma\tau+\delta)\) keinen der linearen Faktoren \((\tau+a)\), \((\tau-1)\) enthalten kann, so gelten die beiden identischen Gleichungen:
\[\begin{gathered} 5\tau^2+(3a-1)\tau+a=5(\tau^2+\gamma\tau+\delta), \\ 5\tau^4+(4\alpha+3\gamma)\tau^3+(2\alpha\gamma+3\beta+\delta)\tau^2+\beta\gamma\tau-\beta\delta=5(\tau+a)(\tau-1)^3. \end{gathered}\]
Die Vergleichung der Koeffizienten gleich hoher Potenzen rechts und links liefert zur Bestimmung der unbekannten Konstanten \(a\), \(\alpha\), \(\beta\), \(\cdots\) die Gleichungen:
\[\begin{gathered} 3a-1=5\gamma,\quad a=5\delta,\quad 4\alpha+3\gamma=5a-15, \\ 2\alpha\gamma+3\beta+\delta=15-15a,\quad \beta\gamma=15a-5,\quad \beta\delta=5a. \end{gathered}\]
Da \(a\) und \(\delta\) von 0 verschieden sind\Fn{Der Wert \(\tau=0\) findet bei \(L=\infty\) statt.}, so folgt aus der zweiten und sechsten Gleichung \(\beta=25\). Aus der ersten, dritten und fünften Gleichung folgt dann weiter:
\[\EqKey{or-eq-638-2}\alpha=\frac{2}{5}(2a-9),\quad \gamma=\frac{1}{5}(3a-1),\quad \delta=\frac{1}{5}a.\tag{2}\]
Die Einführung dieser Ausdrücke und des Wertes \(\beta\) in die vierte Gleichung ergibt für \(a\) die quadratische Gleichung:
\[a^2+11a+64=0.\]
Wir erhalten, wie es sein muß, zwei Werte \(a\):
\[a=-\frac{1}{2}(11\pm 3i\sqrt{15}),\]
sowie dann weiter aus \Go{or-eq-638-2}{(2)} die entsprechenden Werte \(\alpha\), \(\gamma\), \(\delta\). Den Koeffizienten \(b\) gewinnt man aus \Go{or-eq-637-1}{(1)}, indem man \(\tau=1\), \(L=0\) einträgt und die inzwischen berechneten Werte \(a\), \(\alpha\), \(\beta\), \(\cdots\) benutzt

\NFolio{FR2}{258}Auf diese Weise sind wir zu dem folgenden grundlegenden Ergebnis gelangt: \emph{Die zu den beiden Systemen von je sechs konjugierten Kongruenzgruppen dritter Stufe des Index 6 gehörenden automorphen Funktionen \(\tau(\zeta)\) genügen als algebraische Funktionen von \(L\) den beiden Gleichungen sechsten Grades:}
\[\EqKey{or-eq-639-3}\begin{aligned} L:(L-1):1&=5^3(2\tau-(11\pm 3i\sqrt{15}))^2(\tau-1)^4 \\ &\quad :(5\tau^2-(40\pm 6i\sqrt{15})\tau+125)(10\tau^2 \\ &\quad\quad -(35\pm 9i\sqrt{15})\tau-(11\pm 3i\sqrt{15}))^2 \\ &\quad :\pm 2^{10}\cdot 3^4\cdot i\sqrt{15}\tau. \end{aligned}\tag{3}\]
Verstehen wir unter \(\eta\) die quadratische Irrationalität:
\[\EqKey{or-eq-639-4}\eta=\frac{1-i\sqrt{15}}{2},\tag{4}\]
so läßt sich die Gleichung \Go{or-eq-639-3}{(3)} für das obere Zeichen in die Gestalt setzen:
\[\EqKey{or-eq-639-5}\begin{aligned} L:(L-1):1&=5^3(\tau+(3\eta-7))^2(\tau-1)^4 \\ &\quad :(5\tau^2+2(6\eta-23)\tau+125)(5\tau^2+(9\eta-22)\tau \\ &\quad\quad +(3\eta-7))^2 \\ &\quad :-12^4(2\eta-1)\tau. \end{aligned}\tag{5}\]
Die zweite Gleichung \Go{or-eq-639-3}{(3)} geht aus \Go{or-eq-639-5}{(5)} hervor, wenn man \(\eta\) durch die konjugierte Zahl \(\overline{\eta}\) ersetzt.

\Head{\SecKey{2.3-s7}\HeadMark{2.3-h640}{§ 7. Galoisscher Körper der Gleichungen sechsten Grades}§ 7. Galoisscher Körper der Gleichungen sechsten Grades.}
Unter den beiden erhaltenen Gleichungen sechsten Grades arbeiten wir zunächst mit der Gleichung \Go{or-eq-639-5}{(5)}, der wir die Gestalt geben:
\[\EqKey{or-eq-641-1}5^3(\tau+(3\eta-7))^2(\tau-1)^4+12^4(2\eta-1)L\tau=0.\tag{1}\]
Wegen der Bauart der Koeffizienten hat man hier zum rationalen Körper \(\mathfrak{R}\) zunächst die quadratische Irrationalität \(\eta\) zu adjungieren und nenne den entstehenden quadratischen Zahlkörper \((\mathfrak{R}, \eta)\) kurz \(\mathfrak{K}\). Sodann ist \(\mathfrak{K}\) durch Adjunktion von \(L\) zum Funktionenkörper \((\mathfrak{K}, L)\) auszugestalten. Der Durchschnitt der sechs Ikosaedergruppen des zur Gleichung \Go{or-eq-641-1}{(1)} gehörenden Systems ist die \(\mathfrak{G}_{1}\), und entsprechend ist der Durchschnitt der sechs den \(\mathfrak{G}_{60}\) zugehörigen Kongruenzgruppen dritter Stufe des Index 6 die Hauptkongruenzgruppe dieser Stufe des Index 360. \emph{Die Galoissche Gruppe [Monodromiegruppe]}\Fn{Die Quadratwurzel der Diskriminante der Gleichung \Go{or-eq-641-1}{(1)}, d. h. ihr Differenzenprodukt ist als Funktion der Gesamtgruppe \(\mathfrak{G}\) jedenfalls eine rationale Funktion von \(L\). Nur ist die Frage, ob die Koeffizienten dieser rationalen Funktion dem Körper \(\mathfrak{K}\) angehören, oder ob noch eine numerische Quadratwurzel zu adjungieren ist.} \emph{der Gleichung \Go{or-eq-641-1}{(1)} ist demnach die alternierende Permutationsgruppe \(\mathfrak{G}_{360}\) sechsten Grades.}

\NFolio{FR2}{259}Wir nennen die sechs Wurzeln unserer Gleichung \(\tau_1\), \(\tau_2\), \(\cdots\), \(\tau_6\). Der Galoissche Körper dieser Gleichung entsteht durch Adjunktion von \(\tau_1\), \(\tau_2\), \(\cdots\), \(\tau_6\) zu \((\mathfrak{K}, L)\). Da indessen \(L\) rational in jedem \(\tau\) ist, so wird der Galoissche Körper bereits als Körper \((\mathfrak{K},\penalty300  \tau_1,\penalty300  \tau_2,\penalty300  \cdots,\penalty300  \tau_6)\) gewonnen. Man hat somit in \(\tau_1(\zeta)\), \(\tau_2(\zeta)\), \(\cdots\), \(\tau_6(\zeta)\) ein Funktionssystem für die Hauptkongruenzgruppe dritter Stufe, die wir ihrem Index entsprechend durch \(\mathfrak{G}_{(360)}\) bezeichnen. Auch ohne daß wir den \textbf{DB} dieses Normalteilers wirklich zeichnen, ist einleuchtend, daß er durch die Funktion \(L(\zeta)\) auf eine 360-\emph{blätterige Riemannsche Fläche über der \(L\)-Ebene} abgebildet wird, die nur bei \(L=0, 1, \infty\) verzweigt ist, und zwar trägt sie bei \(L=0\) 90 vierblätterige Verzweigungspunkte, 180 zweiblätterige bei \(L=1\) und 72 fünfblätterige bei \(L=\infty\). Hieraus folgt nach bekannter Regel (vgl. Gleichung \Go{or-eq-292-5}{(5)} \Go{or-f-FR2-112}{S. 112}), \emph{daß die 360-blätterige Riemannsche Fläche das Geschlecht \(p=10\) hat.}

Der \textbf{DB} des Normalteilers \(\mathfrak{G}_{(360)}\) wird durch alle \(\zeta\)-Substitutionen in sich transformiert. Demgemäß gestattet die 360-blätterige Riemannsche Fläche den \(\mkern-8mu\mon{3}\) inkongruenten Substitutionen entsprechend 360 Transformationen in sich, für die wir zunächst die Darstellung durch die 360 geraden Permutationen der \(\tau_1\), \(\tau_2\), \(\cdots\), \(\tau_6\) besitzen. Das Ziel der nächsten Entwicklung ist, die Gruppe der 360 Transformationen der Riemannschen Fläche in sich erheblich einfacher darzustellen.

Wir beweisen zunächst, \emph{daß die Fläche nicht hyperelliptisch sein kann.} Wäre sie nämlich hyperelliptisch, so würde auf ihr eine zweiwertige Funktion \(z(\zeta)\) existieren, die entsprechend den Transformationen der Fläche in sich entweder eine \(\mathfrak{G}_{360}\) oder eine \(\mathfrak{G}_{180}\) linearer Substitutionen von \(z\) liefern würde. Gruppen \(\mathfrak{G}_{180}\) oder \(\mathfrak{G}_{360}\) linearer Substitutionen einer Veränderlichen \(z\) existieren indessen nicht (vgl. \Go{or-f-FR2-35}{S. 35}).

Auf unserer 360-blätterigen Riemannschen Fläche, die wir kurz durch \(\mathbf{F}_{360}\) bezeichnen wollen, liefern nun die „60-wertigen“ \(\tau(\zeta)\) keineswegs das einfachste Funktionssystem. Die zehn Verhältnisgrößen \(\varphi_1\), \(\varphi_2\), \(\cdots\), \(\varphi_{10}\), die man in bekannter Art den zehn linear-unabhängigen Differentialen der ersten Gattung proportional setzt (vgl. „Modulfunkt.“ I, 543 ff. und II, 493 ff.) liefern in ihren Quotienten bereits nur noch 18-wertige Funktionen. Setzt man die \(\varphi_1\), \(\varphi_2\), \(\cdots\), \(\varphi_{10}\) als homogene Koordinaten eines Raumes \(\mathbf{R}_{9}\) von neun Dimensionen an, so wird (vgl. „Modulfunkt.“ I, 569 ff.) die Fläche \(\mathbf{F}_{360}\) auf eine Kurve \(18^{\text{ten}}\) Grades im \(\mathbf{R}_{9}\), die sogenannte „\emph{Normalkurve der \(\varphi\)}“, abgebildet, die entsprechend den Transformationen der Fläche in sich 360 \emph{eine Gruppe bildende Kollineationen in sich} erfährt. Aber selbst hiermit haben wir noch nicht das einfachste Funktionssystem der \(\mathbf{F}_{360}\) erhalten.

Eine Verbesserung können wir zunächst auf folgende Art erzielen: Die in den sechs Ikosaedergruppen des bevorzugten Systems enthaltenen Tetraedergruppen sind alle konjugiert. Da in jeder Ikosaeder-\(\mathfrak{G}_{60}\) fünf Tetraeder-\(\mathfrak{G}_{12}\) auftreten, an solchen \(\mathfrak{G}_{12}\) aber zwei Systeme von je 15 konjugierten Teilern in der \(\mathfrak{G}_{360}\) auftreten, so ist die einzelne \NFolio{FR2}{260}Tetraeder-\(\mathfrak{G}_{12}\) stets in zwei \(\mathfrak{G}_{60}\), und zwar als deren Durchschnitt enthalten. \emph{Kombiniert man die sechs konjugierten Kongruenzgruppen dritter Stufe \(\mathfrak{G}_{(6)}\) in den 15 möglichen Arten zu Paaren, so ist der Durchschnitt der beiden \(\mathfrak{G}_{(6)}\) des einzelnen Paares eine Kongruenzgruppe dritter Stufe \(\mathfrak{G}_{(30)}\) des Index 30, und es entsprechen die in dieser Art entstehenden 15 konjugierten Gruppen \(\mathfrak{G}_{(30)}\) den 15 Tetraeder-\(\mathfrak{G}_{12}\) des einen in der \(\mathfrak{G}_{360}\) enthaltenen Systems.}

Einen \textbf{DB} für eine dieser Gruppen \(\mathfrak{G}_{(30)}\) kann man in der in \Go{or-fig-FR2_260.31}{Fig. 31} gegebenen sternförmigen Gestalt annehmen\Fn{Die Kreisbogendreiecke sind hier so gezeichnet, daß ihr gesamtes Netz die Fläche eines Kreises, nicht die positive \(\zeta\)-Halbebene, überspannt.}. Die \(\mathfrak{G}_{(30)}\) ist der Durchschnitt zweier Gruppen \(\mathfrak{G}_{(6)}\) und \(\mathfrak{G}_{(6)}'\), deren \textbf{DB} durch starkes Ausziehen bzw. Punktieren der Ränder und ihrer Zuordnungen hervorgehoben sind. Je fünf Dreieckspaare, die kranzförmig um den Mittelpunkt der \Go{or-fig-FR2_260.31}{Fig. 31} liegen, sind bezüglich der \(\mathfrak{G}_{(6)}\) äquivalent, erweisen sich jedoch bezüglich der \(\mathfrak{G}_{(6)}'\) als inäquivalent, so daß tatsächlich keine zwei unter den 30 Dreieckspaaren bezüglich des Durchschnitts \(\mathfrak{G}_{(30)}\) äquivalent sind. Die Zuordnung der Randkreise ist zweimal durch Pfeile angedeutet, übrigens durch Buchstaben in der Art, daß \(a\) auf \(a'\), \(b\) auf \(b'\) usw. bezogen ist. Über der \(L\)-Ebene liefert dieser \textbf{DB} eine 30-blätterige Riemannsche Fläche, die bei \(L=0\) einen zweiblätterigen und sieben vierblätterige Verzweigungspunkte hat, bei \(L=1\) vierzehn zweiblätterige und bei \(L=\infty\) sechs fünfblätterige. Hieraus ergibt sich der wichtige Satz, \NFolio{FR2}{261}\emph{daß das Geschlecht dieser Fläche \(p=1\) ist;} es handelt sich hier um eine Grenzkreisgruppe der Signatur \((0,\penalty300  1\Sic{70}; 2,\penalty300  2,\penalty300  2)\).

\Figs{\OneFig{FR2_260.31}{31}}
Zu den Gruppen \(\mathfrak{G}_{(6)}\), \(\mathfrak{G}_{(6)}'\) mögen die Funktionen \(\tau_1(\zeta)\), \(\tau_2(\zeta)\) gehören. Die Funktionen haben ihre Nullpunkte und Pole ausschließlich in den mit \(e\) bezeichneten Punkten des \textbf{DB} der \(\mathfrak{G}_{(30)}\): In \(e_1\) liegt ein Nullpunkt fünfter Ordnung von \(\tau_1(\zeta)\) und ein Pol erster Ordnung von \(\tau_2(\zeta)\), in \(e_2\) umgekehrt ein Nullpunkt fünfter Ordnung von \(\tau_2(\zeta)\) und ein Pol erster Ordnung von \(\tau_1(\zeta)\). In \(e_3\), \(e_4\), \(e_5\) und \(e_6\) aber liegen übereinstimmend Pole erster Ordnung beider Funktionen, so daß ihr Quotient dort endlich und von 0 verschieden ist. Hiernach ist der Quotient von \(\tau_2\) und \(\tau_1\), für den man aus \Go{or-eq-641-1}{(1)} die Darstellung:
\[\EqKey{or-eq-649-2}\frac{\tau_2}{\tau_1}=\frac{(\tau_2+3\eta-7)^2(\tau_2-1)^4}{(\tau_1+3\eta-7)^2(\tau_1-1)^4}\tag{2}\]
ableitet, eine sechswertige Funktion im \textbf{DB} der \(\mathfrak{G}_{(30)}\), die im Punkte \(e_1\) einen Pol sechster Ordnung und in \(e_2\) einen Nullpunkt dieser Ordnung aufweist, im übrigen aber endlich und von 0 verschieden ist. Auch die Quadratwurzel des Quotienten \Go{or-eq-649-2}{(2)} ist, wie aus der rechten Seite dieser Gleichung hervorgeht, eine Funktion der Gruppe \(\mathfrak{G}_{(30)}\). Doch gilt dies nicht mehr von der sechsten Wurzel unseres Quotienten. Diese ist zwar auf der aus dem \textbf{DB} entstehenden Riemannschen Fläche des Geschlechtes \(p=1\) unverzweigt, aber nicht mehr eindeutig, da sie sonst eine \emph{einwertige} Funktion auf dieser Fläche sein würde. Es handelt sich um eine „\emph{Wurzelfunktion}“ auf der Fläche, die sich gegenüber den Substitutionen der \(\mathfrak{G}_{(30)}\) erst bis auf multiplikative dritte Einheitswurzeln reproduziert. Unverändert bleibt die sechste Wurzel bei den Substitutionen desjenigen in der \(\mathfrak{G}_{(30)}\) enthaltenen Normalteilers vom Index 3, der dem Normalteiler \(\mathfrak{G}_{4}\) vom Vierertypus innerhalb der Tetraeder-\(\mathfrak{G}_{12}\) entspricht. Sieht man zwei zueinander reziproke Quotienten als nicht wesentlich verschieden an, so ergibt sich der Satz: \emph{Die 15 wesentlich verschiedenen Quotienten der sechs Verhältnisgrößen:}
\[\EqKey{or-eq-649-3}\sqrt[6]{\tau_1}\quad \sqrt[6]{\tau_2}\quad \sqrt[6]{\tau_3}\quad \sqrt[6]{\tau_4}\quad \sqrt[6]{\tau_5}\quad \sqrt[6]{\tau_6}\tag{3}\]
\emph{sind eindeutige automorphe Funktionen derjenigen 15 konjugierten Kongruenzgruppen \(\mathfrak{G}_{(90)}\) des Index 90, die den 15 konjugierten Vierergruppen des einen Systems entsprechen, und zwar sind sie auf den zugehörigen} \textbf{DB} \emph{dreiwertige Funktionen.}

Daß die sechs Verhältnisgrößen \Go{or-eq-649-3}{(3)} \emph{linear-unabhängig} sind, kann man ohne besondere Mühe aus ihrem Verhalten gegenüber den Substitutionen der \(\mathfrak{G}_{360}\) entnehmen. Dagegen ist nur durch eine etwas weitergehende funktionentheoretische Untersuchung beweisbar, \emph{daß jede Funktion der Hauptkongruenzgruppe \(\mathfrak{G}_{(360)}\), die im} \textbf{DB} \emph{dieser Gruppe zwölfwertig ist} \NFolio{FR2}{262}\emph{und ihre Pole in den zwölf Nullpunkten von \(\sqrt[6]{\tau_1}\) hat, in der sechsfach unendlichen Schar der Funktionen:}
\[\EqKey{or-eq-650-4}\frac{\varkappa_1\sqrt[6]{\tau_1}+\varkappa_2\sqrt[6]{\tau_2}+\cdots+\varkappa_6\sqrt[6]{\tau_6}}{\sqrt[6]{\tau_1}}\tag{4}\]
\emph{mit den Parametern \(\varkappa\) darstellbar ist}\Fn{Es handelt sich im Sinne der Theorie der algebraischen Funktionen um eine sechsfach unendliche Vollschar von Spezialfunktionen (vgl. die gleich folgenden Nachweise). Die Richtigkeit des Satzes ergibt sich aus dem folgenden independenten Aufbau der Valentinergruppe. Die unten zu gewinnenden beiden „allgemeinen“ Resolventen sechsten Grades des Formenproblems der Valentinergruppe werden uns in der Tat für einen gewissen Spezialfall zu unseren beiden Gleichungen sechsten Grades \Go{or-eq-639-3}{(3)} \Go{or-f-FR2-258}{S. 258} zurückführen.}.

Dies vorausgesezt\Sic{71} kommen wir nun leicht durch Anwendung zweier bekannter Sätze der Theorie der algebraischen Funktionen\Fn{Vgl. „Modulfunkt.“ I, 549 und 553.}, nämlich des \Sp{Riemann}-Rochschen Satzes und des \Sp{Brill}-Noetherschen Reziprozitätssatzes, zum einfachsten Funktionssystem der Hauptkongruenzgruppe \(\mathfrak{G}_{(360)}\). Nach dem ersten Satze gilt folgendes: Gibt man \(m\) Punkte auf einer Riemannschen Fläche des Geschlechtes \(p\), so enthält die allgemeinste Funktion, die in jenen \(m\) Punkten Pole erster Ordnung hat, \((m-p+t+1)\) willkürliche Konstante homogen und linear, wo \(t\) die Anzahl linear-unabhängiger Verhältnisgrößen \(\varphi\) ist, die in jenen \(m\) Punkten verschwinden. In unserem Falle gilt \(m=12\), \(p=10\) und \(t=3\); wir haben eine sechsfach unendliche Schar von zwölfwertigen Funktionen \Go{or-eq-650-4}{(4)}. Im Sinne der geometrisch eingekleideten Theorie der algebraischen Funktionen setzt man die sechs Größen \Go{or-eq-649-3}{(3)} zu homogenen Koordinaten eines Raumes von fünf Dimensionen. \emph{In diesem Raume erscheint dann die Riemannsche Fläche \(\mathbf{F}_{360}\) abgebildet auf eine irreduzible Kurve zwölften Grades, die der \(\mathfrak{G}_{360}\) entsprechend durch 360 Kollineationen in sich übergeführt wird.} Diese Kollineationsgruppe, die wir bald explizite darstellen werden, besteht aus den 360 geraden Permutationen der Koordinaten, die dabei in gewisser Art noch multiplikative dritte Einheitswurzeln annehmen.

Gebrauchen wir \(m\), \(p\), \(t\) im eben angegebenen allgemeinen Sinne, so hat der \Sp{Brill}-Noethersche Satz folgenden Inhalt: Setzt man:
\[m'=2p-2-m,\quad t'=m-p+t+1,\]
so folgt aus dem Auftreten einer \(t'\)-fach unendlichen Schar \(m\)-wertiger Funktionen stets die Existenz einer \(t\)-fach unendlichen Schar \(m'\)-wertiger Funktionen, die zur ersteren Schar in einem Verhältnis der Reziprozität steht. In unserem Falle ist \(m'=6\) und \(t=3\). Es ergibt sich der grundlegende Satz: \emph{Auf der Riemannschen Fläche \(\mathbf{F}_{360}\) existiert ein System von drei Verhältnisgrößen \(x_1\), \(x_2\), \(x_3\), deren Quotienten sechswertige} \NFolio{FR2}{263}\emph{Funktionen der Fläche sind; es besteht somit zwischen den \(x\) eine homogene irreduzibele Relation sechsten Grades:}
\[\EqKey{or-eq-652-5}F(x_1, x_2, x_3)=0,\tag{5}\]
\emph{eine ebene Kurve sechsten Grades darstellend, die der \(\mathfrak{G}_{360}\) entsprechend durch 360 Kollineationen in sich übergeführt wird.} Diese Kollineationsgruppe \(\mathfrak{G}_{360}\) ist 1889 auf anderem Wege von \Sp{Valentiner} gefunden\Fn{Vgl. dessen Abhandlung „De endelige Transformationsgruppers-Theorie“ in den Abhandl. der Dänischen Akademie, sechste Reihe, Bd. 5, S. 64. Jordan hatte in seiner \Go{or-f-FR2-182}{S. 182} genannten Untersuchung die Valentinergruppe übersehen.} und soll nach ihm benannt werden. Die spätere Literatur über diese Gruppe wird noch genannt. Die sechs Verhältnisgrößen \Go{or-eq-649-3}{(3)} sind proportional zu gewissen sechs linear-unabhängigen homogenen linearen Verbindungen der Quadrate und Produkte \(x_1^2\), \(x_2^2\), \(x_3^2\), \(x_2x_3\), \(x_3x_1\), \(x_1x_2\) der \(x\). Als die zehn Verhältnisgrößen \(\varphi\) kann man die Verbindungen dritten Grades:
\[x_1^3, x_2^3, x_3^3,\quad x_1^2x_2, x_1^2x_3,\quad x_2^2x_3, x_2^2x_1, x_3^2x_1, x_3^2x_2, x_1x_2x_3\]
der \(x\) benutzen. Daß sowohl diese, wie auch die eben genannten sechs quadratischen Verbindungen linear-unabhängig sind, geht aus der Tatsache hervor, daß die niederste zwischen den \(x\) bestehende Beziehung die irreduzibele Gleichung sechsten Grades \Go{or-eq-652-5}{(5)} ist.

\Head{\SecKey{2.3-s8}\HeadMark{2.3-h653}{§ 8. Herstellung der Valentinergruppe}§ 8. Herstellung der Valentinergruppe.}
Bei der Aufstellung der Valentinergruppe kann man verschiedene Koordinatensysteme benutzen, je nachdem man beabsichtigt, den einen oder den anderen Teiler der Gruppe besonders einfach darzustellen. Wir benutzen zunächst \emph{ikosaedrische Koordinaten} \(z_1\), \(z_2\), \(z_3\), bei deren Gebrauche einer der Teiler \(\mathfrak{G}_{60}\) sich in der Gestalt der \Go{or-f-FR2-161}{S. 161} ff. aufgestellten ternären Ikosaeder-\(\mathfrak{G}_{60}\) darstellt. Diese \(\mathfrak{G}_{60}\) enthielt insbesondere die drei nur durch ihre Koeffizienten charakterisierten Substitutionen:
\[\EqKey{or-eq-654-1}\mathbf{S}=\begin{pmatrix} \varepsilon, & 0, & 0 \\ 0, & 1, & 0 \\ 0, & 0, & \varepsilon^4 \end{pmatrix},\quad \mathbf{T}=\begin{pmatrix} \frac{\varepsilon^2+\varepsilon^3}{\sqrt{5}}, & \frac{2}{\sqrt{5}}, & \frac{\varepsilon+\varepsilon^4}{\sqrt{5}} \\[7pt] \frac{1}{\sqrt{5}}, & \frac{1}{\sqrt{5}}, & \frac{1}{\sqrt{5}} \\[7pt] \frac{\varepsilon+\varepsilon^4}{\sqrt{5}}, & \frac{2}{\sqrt{5}}, & \frac{\varepsilon^2+\varepsilon^3}{\sqrt{5}} \end{pmatrix},\quad \mathbf{U}=\begin{pmatrix} 0, & 0, & -1 \\ 0, & -1, & 0 \\ -1, & 0, & 0 \end{pmatrix}\tag{1}\]
(unter \(\varepsilon\) die fünfte Wurzel der Einheit \(e^{\frac{2i\pi}{5}}\) verstanden) und ist aus den beiden ersten unter ihnen erzeugbar.

Die Herstellung der Valentinergruppe ist nun ganz einfach. Wir suchen uns einen der Teiler \(\mathfrak{G}_{12}\) vom Tetraedertypus aus der \(\mathfrak{G}_{60}\) aus und transformieren der Bequemlichkeit halber die \(z_1\), \(z_2\), \(z_3\) auf solche \emph{oktaedrische Koordinaten} \(x_1\), \(x_2\), \(x_3\), daß die Tetraedergruppe die \Go{or-f-FR2-190}{S. 190} \NFolio{FR2}{264}zugrunde gelegte Gestalt annimmt, bei der die daselbst gezeichnete \Go{or-fig-FR2_190.24}{Fig. 24} des vollständigen Vierseits in sich übergeht. Diese ternäre \(\mathfrak{G}_{12}\) ist nur in einer Weise zu einer ternären Oktaeder-\(\mathfrak{G}_{24}\) erweiterungsfähig. Die Oktaedergruppe ist innerhalb der Valentinergruppe der Normalisator der Tetraeder-\(\mathfrak{G}_{12}\). \emph{Der Zusatz etwa einer Substitution der Periode 4 aus der \(\mathfrak{G}_{24}\) zur anfänglichen Ikosaeder-\(\mathfrak{G}_{60}\) gestattet die ganze Valentinergruppe herzustellen;} denn die \(\mathfrak{G}_{60}\) ist ein umfassendster Teiler der \(\mathfrak{G}_{360}\).

Zur Durchführung dieses Ansatzes wählen wir die \(\mathfrak{G}_{12}\), die die Vierergruppe \(\mathfrak{G}_{4}\) der Substitutionen:
\[1, \mathbf{T}, \mathbf{U}\text{ und }\mathbf{T}\cdot\mathbf{U}=\begin{pmatrix} -\frac{\varepsilon+\varepsilon^4}{\sqrt{5}}, & -\frac{2}{\sqrt{5}}, & -\frac{\varepsilon^2+\varepsilon^3}{\sqrt{5}} \\[7pt] -\frac{1}{\sqrt{5}}, & -\frac{1}{\sqrt{5}}, & -\frac{1}{\sqrt{5}} \\[7pt] -\frac{\varepsilon^2+\varepsilon^3}{\sqrt{5}}, & -\frac{2}{\sqrt{5}}, & -\frac{\varepsilon+\varepsilon^4}{\sqrt{5}} \end{pmatrix}\tag{2}\]
als Normalteiler enthält und in der sich weiter die folgende Substitution der Periode 3 findet:
\[\EqKey{or-eq-656-3}\mathbf{S}^4\cdot\mathbf{T}\cdot\mathbf{S}^2=\begin{pmatrix} \frac{\varepsilon(\varepsilon^2+\varepsilon^3)}{\sqrt{5}}, & \frac{2\varepsilon^4}{\sqrt{5}}, & \frac{\varepsilon^2(\varepsilon+\varepsilon^4)}{\sqrt{5}} \\[7pt] \frac{\varepsilon^2}{\sqrt{5}}, & \frac{1}{\sqrt{5}}, & \frac{\varepsilon^3}{\sqrt{5}} \\[7pt] \frac{\varepsilon^3(\varepsilon+\varepsilon^4)}{\sqrt{5}}, & \frac{2\varepsilon}{\sqrt{5}}, & \frac{\varepsilon^4(\varepsilon^2+\varepsilon^3)}{\sqrt{5}} \end{pmatrix}.\tag{3}\]
Die oktaedrischen Koordinaten \(x_1\), \(x_2\), \(x_3\) führen wir, unter \(\varrho\) die dritte Einheitswurzel \(e^{\frac{2i\pi}{3}}\) verstanden, durch die nicht-singuläre (vgl. \GoV{I}{or-f-FR1-149}{I, 149}) Substitution:
\[\EqKey{or-eq-656-4}\left\{\begin{aligned} \sqrt{5}x_1&=\varrho(\varepsilon^2-\varepsilon^3)(-z_1+2(\varepsilon^2+\varepsilon^3)z_2-z_3), \\ \sqrt{5}x_2&=\sqrt{5}(z_1-z_3), \\ \sqrt{5}x_3&=\varrho^2(\varepsilon-\varepsilon^4)(z_1-2(\varepsilon+\varepsilon^4)z_2+z_3) \end{aligned}\right.\tag{4}\]
ein, deren inverse die folgende Substitution ist:
\[\EqKey{or-eq-656-5}\left\{\begin{aligned} 2\sqrt{5}z_1&=(\varepsilon^2-\varepsilon^3)\varrho^2x_1+\sqrt{5}x_2-(\varepsilon-\varepsilon^4)\varrho x_3, \\ 2\sqrt{5}z_2&=(\varepsilon-\varepsilon^4)\varrho^2x_1+(\varepsilon^2-\varepsilon^3)\varrho x_3, \\ 2\sqrt{5}z_3&=(\varepsilon^2-\varepsilon^3)\varrho^2x_1-\sqrt{5}x_2-(\varepsilon-\varepsilon^4)\varrho x_3. \end{aligned}\right.\tag{5}\]
In den oktaedrischen Koordinaten stellen sich die Substitutionen \(\mathbf{T}\), \(\mathbf{U}\), \(\mathbf{T}\cdot\mathbf{U}\) in den Gestalten dar:
\[\EqKey{or-eq-656-6}\mathbf{T}=\begin{pmatrix} 1, & 0, & 0 \\ 0, & -1, & 0 \\ 0, & 0, & -1 \end{pmatrix},\ \mathbf{U}=\begin{pmatrix} -1, & 0, & 0 \\ 0, & 1, & 0 \\ 0, & 0, & -1 \end{pmatrix},\ \mathbf{T}\cdot\mathbf{U}=\begin{pmatrix} -1, & 0, & 0 \\ 0, & -1, & 0 \\ 0, & 0, & 1 \end{pmatrix},\tag{6}\] \NFolio{FR2}{265}während die Substitution \Go{or-eq-656-3}{(3)} übergeht in:
\[\EqKey{or-eq-656-7}\mathbf{S}^4\cdot\mathbf{T}\cdot\mathbf{S}^2=\begin{pmatrix} 0, & 0, & \varrho^2 \\ \varrho^2, & 0, & 0 \\ 0, & \varrho^2, & 0 \end{pmatrix}.\tag{7}\]
Es ist für später sehr folgenreich, daß hier der gemeinsame Faktor \(\varrho^2\) in den Koeffizienten auftritt. Kommt es uns einstweilen nur auf \emph{Kollineationen} an, so spielt dieser gemeinsame Faktor keine Rolle, so daß wir in \Go{or-eq-656-7}{(7)} einfach eine zyklische Permutation der Koordinaten \(x\) vor uns haben. Wir haben also tatsächtich\Sic{72} die von \Go{or-f-FR2-190}{S. 190} her bekannte Gestalt der Kollineationsgruppe \(\mathfrak{G}_{12}\) vom Tetraedertypus wieder erhalten.

Man kann nun bei Hereinnahme der Oktaeder-\(\mathfrak{G}_{24}\) von \Go{or-f-FR2-190}{S. 190} her in zwei Weisen weitergehen. Entweder man entnimmt der \(\mathfrak{G}_{24}\) etwa eine Substitution der Periode 4, die sicher noch nicht in der \(\mathfrak{G}_{12}\) enthalten ist, rechnet sie auf die ikosaedrischen Koordinaten um und erzeugt aus ihr und der \(\mathfrak{G}_{60}\) die ganze Valentinergruppe. Oder man behält die oktaedrischen Koordinaten bei, rechnet auf Grund von \Go{or-eq-656-4}{(4)} die erste Substitution \Go{or-eq-654-1}{(1)} auf die oktaedrischen Koordinaten \(x_1\), \(x_2\), \(x_3\) um, was:
\[\EqKey{or-eq-657-8}\mathbf{S}=\begin{pmatrix} \frac{1+\sqrt{5}}{4}, & \frac{1}{2}\varrho, & \frac{-1+\sqrt{5}}{4}\varrho^2 \\[7pt] -\frac{1}{2}\varrho^2, & \frac{-1+\sqrt{5}}{4}, & \frac{1+\sqrt{5}}{4}\varrho \\[7pt] \frac{-1+\sqrt{5}}{4}\varrho, & -\frac{1+\sqrt{5}}{4}\varrho^2, & \frac{1}{2} \end{pmatrix}\tag{8}\]
liefert und erzeugt aus dieser Substitution und der in ihrer einfachsten von \Go{or-f-FR2-190}{S. 190} ff. her bekannten Gestalt erscheinenden Oktaeder-\(\mathfrak{G}_{24}\) die ganze Valentinergruppe. \emph{Der zweite Weg, der den Gebrauch der oktaedrischen Koordinaten bedingt, ist in algebraischer Hinsicht der bessere, da man hier, wie sich zeigen wird, mit der Adjunktion einer einzigen numerischen Irrationalität vierten Grades auskommt, während man bei Gebrauch der ikosaedrischen Koordinaten \(\varepsilon\) und \(\varrho\) oder eine mit ihnen äquivalente Irrationalität achten Grades adjungieren muß.} Wir notieren demgemäß das Ergebnis: \emph{Die Valentinergruppe kann erzeugt werden aus der Substitution \Go{or-eq-657-8}{(8)} und der ternären Oktaeder-\(\mathfrak{G}_{24}\) in ihrer einfachsten} \Go{or-f-FR2-190}{S. 190} ff. \emph{angegebenen Gestalt.} Wir behalten uns vor, die erzeugende Substitution \(\mathbf{S}\) späterhin durch eine andere für die Rechnungen zweckmäßigere Substitution zu ersetzen.

Da die Existenz der Valentinergruppe oben durch eine nicht ganz einfache funktionentheoretische Überlegung bewiesen wurde, so ist ein direkter Beweis erwünscht, daß die fraglichen Substitutionen wirklich eine Kollineationsgruppe \(\mathfrak{G}_{360}\) der Ordnung 360 erzeugen, die mit der alternierenden Permutationsgruppe sechsten Grades isomorph ist. Damit \NFolio{FR2}{266}wird dann die Existenz der Valentinergruppe unabhängig von der vorausgesandten transzendenten Theorie sichergestellt sein\Fn{Umgekehrt werden wir hernach von der algebraischen Theorie unserer Gruppe zur transzendenten leicht zurückgelangen.}.

Unter dem eben schon gemachten Vorbehalte betreffs Ersatz von \(\mathbf{S}\) benutzen wir als erzeugende Substitutionen der Valentinergruppe einstweilen die Substitutionen der Perioden 3, 2 und 5:
\[\EqKey{or-eq-659-9}U=\begin{pmatrix} 0, & 1, & 0 \\ 0, & 0, & 1 \\ 1, & 0, & 0 \end{pmatrix},\quad V=\begin{pmatrix} -1, & 0, & 0 \\ 0, & 0, & 1 \\ 0, & 1, & 0 \end{pmatrix},\quad \mathbf{S}.\tag{9}\]
Die ersten beiden Substitutionen erzeugen die bevorzugte Oktaeder-\(\mathfrak{G}_{24}\). Da diese \(\mathfrak{G}_{24}\) ein umfassendster echter Teiler der Valentinergruppe ist, so erzeugt der Zusatz von \(\mathbf{S}\) die Gesamtgruppe.

Die bevorzugte Ikosaeder-\(\mathfrak{G}_{60}\) hatte als absolute Invariante die quadratische Form \((z_1z_3+z_2^2)\), die abgesehen von einem konstanten Faktor sich in den oktaedrischen Koordinaten \(x_1\), \(x_2\), \(x_3\) auf die quadratische Form:
\[\EqKey{or-eq-660-10}x_1^2+\varrho^2x_2^2+\varrho x_3^2\tag{10}\]
umrechnet (mittels der Substitution \Go{or-eq-656-5}{(5)}). Man hat den sechs konjugierten Ikosaeder-\(\mathfrak{G}_{60}\) entsprechend sechs konjugierte Formen dieser Art. Wir setzen ihnen noch die Faktoren 2 hinzu, nennen sie die „Ikosaederformen“ des einen der beiden Systeme und bezeichnen sie durch \(\overline{\varphi}(x_1, x_2, x_3)\) oder auch kurz durch \(\overline{\varphi}\) ohne Angabe der Argumente\Fn{Die Bezeichnung \(\varphi\) behalten wir auch für die Ikosaederformen des anderen Systems bei, die weit übersichtlicher in den \(x\) gebaut sein werden.}. Man berechnet die Formen \(\overline{\varphi}\) einfach dadurch, daß man die erzeugenden Substitutionen \Go{or-eq-659-9}{(9)} wiederholt auf die mit 2 multiplizierte Form \Go{or-eq-660-10}{(10)} ausübt. Man findet das Ergebnis: \emph{Die sechs konjugierten Ikosaederformen des einen der beiden Systeme sind:}
\[\EqKey{or-eq-660-11}\left\{\begin{aligned} \overline{\varphi}_1&=2(x_1^2+\varrho^2x_2^2+\varrho x_3^2), \\ \overline{\varphi}_2&=2(x_1^2+\varrho x_2^2+\varrho^2x_3^2), \\ \overline{\varphi}_3&=-\frac{1}{2}\eta(x_1^2+x_2^2+x_3^2)+(2-\eta)(+x_2x_3+x_3x_1-x_1x_2), \\ \overline{\varphi}_4&=-\frac{1}{2}\eta(x_1^2+x_2^2+x_3^2)+(2-\eta)(+x_2x_3-x_3x_1+x_1x_2), \\ \overline{\varphi}_5&=-\frac{1}{2}\eta(x_1^2+x_2^2+x_3^2)-(2-\eta)(+x_2x_3+x_3x_1+x_1x_2), \\ \overline{\varphi}_6&=-\frac{1}{2}\eta(x_1^2+x_2^2+x_3^2)+(2-\eta)(-x_2x_3+x_3x_1+x_1x_2), \end{aligned}\right.\tag{11}\]
\emph{wo \(\eta\) die quadratische Irrationalität \Go{or-eq-639-4}{(4)}} \Go{or-f-FR2-258}{S. 258} \emph{ist.}

Man wolle nun die Wirkung der drei erzeugenden Substitutionen \Go{or-eq-659-9}{(9)} auf diese Formen explizite feststellen. Man findet:
\[\overline{\varphi}_1'=\varrho\overline{\varphi}_1,\quad \overline{\varphi}_2'=\varrho^2\overline{\varphi}_2,\quad \overline{\varphi}_3'=\overline{\varphi}_6,\quad \overline{\varphi}_4'=\overline{\varphi}_3,\quad \overline{\varphi}_5'=\overline{\varphi}_5,\quad \overline{\varphi}_6'=\overline{\varphi}_4,\tag{\(U\)}\]
\[\overline{\varphi}_1'=\overline{\varphi}_2,\quad \overline{\varphi}_2'=\overline{\varphi}_1,\quad \overline{\varphi}_3'=\overline{\varphi}_3,\quad \overline{\varphi}_4'=\overline{\varphi}_4,\quad \overline{\varphi}_5'=\overline{\varphi}_6,\quad \overline{\varphi}_6'=\overline{\varphi}_5,\tag{\(V\)}\]
\[\overline{\varphi}_1'=\overline{\varphi}_1,\quad \overline{\varphi}_2'=\varrho^2\overline{\varphi}_3,\quad \overline{\varphi}_3'=\varrho\overline{\varphi}_4,\quad \overline{\varphi}_4'=\overline{\varphi}_5,\quad \overline{\varphi}_5'=\varrho^2\overline{\varphi}_6,\quad \overline{\varphi}_6'=\varrho\overline{\varphi}_2.\tag{\(\mathbf{S}\)}\] \NFolio{FR2}{267}Wir betrachten jetzt zunächst nur „Kollineationen“, stellen durch Nullsetzen der sechs Formen \Go{or-eq-660-11}{(11)} \emph{die sechs konjugierten Ikosaederkegelschnitte} des einen Systems dar und sprechen kurz von einem Kegelschnitt \(\overline{\varphi}\). Gegenüber den erzeugenden Kollineationen \Go{or-eq-659-9}{(9)} erfahren die sechs Kegelschnitte \(\overline{\varphi}\) die folgenden drei \emph{geraden} Permutationen:
\[\left\{\begin{gathered} U=(\overline{\varphi}_3, \overline{\varphi}_6, \overline{\varphi}_4),\quad V=(\overline{\varphi}_1, \overline{\varphi}_2)\cdot(\overline{\varphi}_5, \overline{\varphi}_6), \\ \mathbf{S}=(\overline{\varphi}_2, \overline{\varphi}_3, \overline{\varphi}_4, \overline{\varphi}_5, \overline{\varphi}_6). \end{gathered}\right.\tag{12}\]
Die aus diesen Permutationen zu erzeugende Gruppe ist primitiv; denn zufolge der Permutation \(\mathbf{S}\) kann der Kegelschnitt \(\overline{\varphi}_1\) weder mit einem noch mit zwei weiteren Kegelschnitten zu einem System der Imprimitivität zusammengehören. Die Gruppe ist transitiv; denn \(\overline{\varphi}_1\) hängt schon vermöge \(V\) und \(\mathbf{S}\) mit allen übrigen \(\overline{\varphi}\) zusammen. Da in der Gruppe die dreigliedrige zyklische Permutation \(U\) auftritt, so enthält sie nach dem zweiten Satze in \GoV{I}{or-f-FR1-347}{I, 347} die alternierende \(\mathfrak{G}_{360}\) sechsten Grades als Teiler, und da alle drei Permutationen gerade sind, \emph{so ist sie mit der alternierenden Gruppe \(\mathfrak{G}_{360}\) sechsten Grades identisch.}

Es mögen nun in der aus den drei Kollineationen \Go{or-eq-659-9}{(9)} zu erzeugenden Gruppe im ganzen \(\nu\) Kollineationen enthalten sein, die jeden einzelnen der sechs Kegelschnitte \(\overline{\varphi}\) in sich überführen. Die \(\nu\) Kollineationen permutieren dann insbesondere die vier Schnittpunkte:
\[(1, 1, 1),\quad (1, -1, -1),\quad (-1, 1, -1),\quad (-1, -1, 1)\]
der beiden ersten Kegelschnitte \(\overline{\varphi}_1\), \(\overline{\varphi}_2\) untereinander. Man zeigt leicht durch Rechnung oder geometrisch, daß alle Kollineationen, die diese vier Punkte permutieren, unsere bevorzugte Oktaeder-\(\mathfrak{G}_{24}\) bilden. Unter ihnen transformiert \emph{nur} die identische Kollineation alle Kegelschnitte \(\overline{\varphi}\) in sich. Hieraus folgt der Satz \emph{Die Kollineationen \Go{or-eq-659-9}{(9)} erzeugen eine Kollineationsgruppe \(\mathfrak{G}_{360}\) der Ordnung 360, die der alternierenden Permutationsgruppe sechsten Grades isomorph ist.} Hiermit ist die Existenz der Valentinergruppe unabhängig von der funktionentheoretischen Überlegung von \Go{or-f-FR2-259}{S. 259} ff. sichergestellt.

Alle drei Substitutionen \Go{or-eq-659-9}{(9)} sind unimodular. Die aus ihnen zu erzeugende Gruppe ternärer unimodularer Substitutionen hat an Ähnlichkeitssubstitutionen (vgl. \Go{or-f-FR2-2}{S. 2}) entweder nur die identische Substitution oder die drei Substitutionen:
\[\EqKey{or-eq-663-13}x_1'=\varrho^{\nu}x_1,\quad x_2'=\varrho^{\nu}x_2,\quad x_3'=\varrho^{\nu}x_3,\quad \nu=0, 1, 2.\tag{13}\]
Nun rechnet man sich leicht aus:
\[\EqKey{or-eq-663-14}\mathbf{S}^3\cdot(U\cdot V\cdot U)^2\cdot\mathbf{S}^2\Sic{73}\cdot U^2=\begin{pmatrix} \varrho, & 0, & 0 \\ 0, & \varrho, & 0 \\ 0, & 0, & \varrho \end{pmatrix}.\tag{14}\]
Hieraus ergibt sich der Satz: \emph{Die Valentinergruppe ist als die aus den Substitutionen \Go{or-eq-659-9}{(9)} zu erzeugende Gruppe ternärer unimodularer Substitutionen} \NFolio{FR2}{268}\emph{eine \(\mathfrak{G}_{1080}\) der Ordnung 1080; die drei Ähnlichkeitssubstitutionen \Go{or-eq-663-13}{(13)} bilden in ihr einen Normalteiler \(\mathfrak{G}_{3}\), dessen Komplement die Kollineationsgruppe \(\mathfrak{G}_{360}\) ist.}

Es soll noch untersucht werden, ob in der \(\mathfrak{G}_{1080}\) ein mit der Kollineationsgruppe \(\mathfrak{G}_{360}\) isomorpher Teiler existiert. Bezeichnet man die drei Ähnlichkeitssubstitutionen \Go{or-eq-663-13}{(13)} kurz durch die Symbole 1, \(\varrho\), \(\varrho^2\), so besteht die \(\mathfrak{G}_{1080}\) aus 360 Tripeln einander ähnlicher Substitutionen \(W\), \(\varrho\cdot W\), \(\varrho^2\cdot W\). Insbesondere hat man an Substitutionen der Perioden 5 und 15 im ganzen 144 solche Tripel, die 144 Substitutionen der Periode 5 und \(2\cdot 144\) der Periode 15 liefern. Die ersteren 144 Substitutionen der Periode 5 als einzige dieser Periode müßten alle im Teiler \(\mathfrak{G}_{360}\) auftreten. Eine entsprechende Überlegung zeigt, daß im Teiler die Substitution \(V\) der Periode 2 und die Substitution \(U\cdot V\) der Periode 4 auftritt. Also findet sich auch \(U\) in der \(\mathfrak{G}_{360}\). Die drei Substitutionen \(U\), \(V\) und \(\mathbf{S}\) erzeugen aber zufolge \Go{or-eq-663-14}{(14)} die Substitution \(\varrho\) und damit bereits die gesamte \(\mathfrak{G}_{1080}\). Es besteht demnach der Satz: \emph{In der ternären unimodularen Valentinergruppe \(\mathfrak{G}_{1080}\) existiert kein mit der Kollineationsgruppe \(\mathfrak{G}_{360}\) isomorpher Teiler.}

\Head{\SecKey{2.3-s9}\HeadMark{2.3-h665}{§ 9. Invariante sechsten Grades. Erweiterung der G\_(360)}§ 9. Invariante sechsten Grades. Erweiterung der \(\mathfrak{G}_{360}\).}
Die \Go{or-f-FR2-259}{S. 259} eingeführte Riemannsche Fläche \(\mathbf{F}_{360}\) wird durch die drei auf ihr existierenden Verhältnisgrößen \(x_1\), \(x_2\), \(x_3\) auf eine irreduzible ebene Kurve sechsten Grades abgebildet, die durch die Gleichung:
\[\EqKey{or-eq-666-1}F(x_1, x_2, x_3)=0\tag{1}\]
dargestellt werde. Die links stehende Form sechsten Grades ist dann gegenüber den Substitutionen der Valentinergruppe entweder relativ oder absolut invariant. Es kann nur \emph{eine} solche Invariante sechsten Grades geben. Würde nämlich noch eine zweite existieren, so gäbe sie, gleich 0 gesetzt, eine Kurve sechsten Grades, die die irreduzible Kurve \Go{or-eq-666-1}{(1)} in 36 Punkten schneiden würde, die gegenüber der \(\mathfrak{G}_{360}\) nur unter sich äquivalent sind. Nun sind aber auf der \(\mathbf{F}_{360}\) die Punkte im allgemeinen zu je 360 äquivalent. Eine Verringerung dieser Anzahl findet nur bei den Verzweigungspunkten statt, und ein System von 36 Verzweigungspunkten tritt nicht auf (vgl. \Go{or-f-FR2-259}{S. 259}).

Nun ist nach den Formeln \Go{or-eq-660-11}{(11)} ff. \Go{or-f-FR2-266}{S. 266} die dritte Potenzsumme der Formen \(\overline{\varphi}\) eine absolute Invariante der Valentinergruppe, die nicht identisch verschwindet, da in ihrem Ausdruck in den \(x\) das Glied mit \(x_1^6\) einen von 0 verschiedenen Koeffizienten hat. Also haben wir in jener Potenzsumme die gesuchte invariante Form \(F(x_1, x_2, x_3)\). Als absolute Invariante der bevorzugten Oktaeder-\(\mathfrak{G}_{24}\) ist \(F\) eine symmetrische Funktion von \(x_1^2\), \(x_2^2\), \(x_3^2\). Setzen wir noch eine multiplikative Konstante derart \NFolio{FR2}{269}hinzu, daß der Koeffizient des nicht ausfallenden Gliedes mit \(x_1^6\) gleich 1 wird, so gilt der Ansatz:
\[\begin{aligned} F&=x_1^6+x_2^6+x_3^6+a(x_1^4x_2^2+x_1^4x_3^2+x_2^4x_1^2+x_2^4x_3^2+x_3^4x_1^2+x_3^4x_2^2) \\ &\quad +bx_1^2x_2^2x_3^2, \end{aligned}\]
den wir auch noch einfacher in die Gestalt:
\[\EqKey{or-eq-667-2}\begin{aligned} F&=(1-a)(x_1^6+x_2^6+x_3^6)+a(x_1^4+x_2^4+x_3^4)(x_1^2+x_2^2+x_3^2) \\ &\quad +bx_1^2x_2^2x_3^2 \end{aligned}\tag{2}\]
setzen können. Zur Bestimmung von \(a\) und \(b\) kann man (statt die dritte Potenzsumme der \(\overline{\varphi}\) wirklich auszurechnen) auch so verfahren, daß man erstlich die beiden durch \(\mathbf{S}\) äquivalenten Koordinatentripel:
\[(0, -2\varrho^2, 0),\quad \left(-1, \frac{1-\sqrt{5}}{2}\varrho^2, \frac{1+\sqrt{5}}{2}\varrho\right)\]
in \Go{or-eq-667-2}{(2)} einträgt und die beiden entstehenden Werte \(F\) gleichsetzt und dann entsprechend mit den beiden Tripeln:
\[(\varrho^2, \varrho, 1),\quad \left(\frac{1+\sqrt{5}}{2}\varrho^2, \frac{-1+\sqrt{5}}{2}\varrho, 0\right)\]
verfährt. Man gewinnt so für \(a\) und \(b\) die beiden Gleichungen:
\[\begin{gathered} 2^6=19(1-a)+a\frac{25+i\sqrt{15}}{2}+b, \\ 3(1-a)+b=18(1-a)+\frac{33+i\sqrt{15}}{2}a, \end{gathered}\]
durch deren Lösung man die Werte:
\[a=-\frac{3}{4}(5+i\sqrt{15})=\frac{3}{2}(\eta-3),\quad b=3(5-i\sqrt{15})=6(\eta+2)\]
findet. \emph{Die invariante Form sechsten Grades \(F(x_1, x_2, x_3)\) der Valentinergruppe hat bei Gebrauch der oktaedrischen Koordinaten die Gestalt:}
\[\EqKey{or-eq-667-3}\begin{aligned} F&=x_1^6+x_2^6+x_3^6+\frac{3}{2}(\eta-3)(x_1^4x_2^2+x_1^4x_3^2+x_2^4x_1^2+x_2^4x_3^2 \\ &\quad +x_3^4x_1^2+x_3^4x_2^2)+6(\eta+2)x_1^2x_2^2x_3^2; \end{aligned}\tag{3}\]
\emph{sie ist eine absolute Invariante der Gruppe.}

Das so gewonnene Ergebnis ist einer bemerkenswerten und für die Weiterentwicklung wichtigen Bestätigung fähig. Die \Go{or-f-FR2-241}{S. 241} ff. eingeführte Gruppe von \(\zeta\)-Substitutionen ist durch die Spiegelung an der imaginären \(\zeta\)-Achse zu einer Gruppe \(\overline{\mathfrak{G}}\) erweiterungsfähig, in der die Hauptkongruenzgruppe dritter Stufe ein Teiler des Index \(2\cdot 360\) ist. Die \(\mathfrak{G}_{360}\) der Transformationen der Kurve sechsten Grades \(F=0\) in sich ist entsprechend einer Erweiterung auf eine \(\overline{\mathfrak{G}}_{2\cdot 360}\) fähig, wobei 360 lineare Substitutionen von \(x_1\), \(x_2\), \(x_3\) in:
\[x_k'=\alpha_{k1}\overline{x}_1+\alpha_{k2}\overline{x}_2+\alpha_{k3}\overline{x}_3,\quad k=1, 2, 3,\] \NFolio{FR2}{270}hinzukommen, unter \(\overline{x}_l\) den zu \(x_l\) konjugiert komplexen Wert verstanden. Es soll zunächst unter den neu hinzukommenden Substitutionen eine geeignete „Spiegelung“ ausfindig gemacht werden. Diesem Ziele dient die folgende Überlegung:

Der Normalisator der unter \Go{or-eq-656-6}{(6)} \Go{or-f-FR2-264}{S. 264} gegebenen Substitution \(\mathbf{T}\) ist eine Dieder-\(\mathfrak{G}_{8}\), die zwei noch nicht innerhalb der \(\mathfrak{G}_{360}\), wohl aber innerhalb der \(\overline{\mathfrak{G}}_{2\cdot 360}\) konjugierte Vierer-\(\mathfrak{G}_{4}\) mit den gemeinsamen Substitutionen 1 und \(\mathbf{T}\) enthält. Die eine \(\mathfrak{G}_{4}\) enthält außerdem noch \(\mathbf{U}\) und \(\mathbf{T}\cdot\mathbf{U}\) mit den Perspektivitätsachsen \(x_2=0\), \(x_3=0\). Die andere Vierergruppe besteht neben 1 und \(\mathbf{T}\) aus den Substitutionen:
\[\begin{pmatrix} -1, & 0, & 0 \\ 0, & 0, & 1 \\ 0, & 1, & 0 \end{pmatrix},\quad \begin{pmatrix} -1, & 0, & 0 \\ 0, & 0, & -1 \\ 0, & -1, & 0 \end{pmatrix}\]
mit den Perspektivitätsachsen \(x_2+x_3=0\), \(x_2-x_3=0\). Durch die aufzustellende Spiegelung werden also diese beiden Paare von Achsen ausgetauscht, während die Achse \(x_1=0\) von \(\mathbf{T}\) in sich transformiert wird. Nimmt man noch hinzu, daß durch die Spiegelung die beiden Pole \((0, 1, \pm i)\) der in der obigen Dieder-\(\mathfrak{G}_{8}\) enthaltenen zyklischen \(\mathfrak{G}_{4}\) ausgetauscht werden müssen, so gewinnt man für die Spiegelung den Ansatz:
\[\sqrt{2}x_1'=\alpha\overline{x}_1,\quad \sqrt{2}x_2'=\overline{x}_2+\overline{x}_3,\quad \sqrt{2}x_3'=\overline{x}_2-\overline{x}_3,\]
wo \(\alpha\) eine komplexe Zahl\Fn{Wäre \(\alpha\) reell, so wäre die ganze Valentinergruppe reell.} des absoluten Betrages 2\Sic{74} sein muß. Es muß hiernach \(\alpha\) derart bestimmbar sein, daß die für die \(x'\) gebildete Form \(F(x_1', x_2', x_3')\) nach Eintragung der vorstehenden Ausdrücke für die \(x_1'\), \(x_2'\), \(x_3'\), vielleicht von einer multiplikativen Konstanten abgesehen, in:
\[\begin{gathered} \overline{x}_1^6+\overline{x}_2^6+\overline{x}_3^6+\frac{3}{2}(\overline{\eta}-3)(\overline{x}_1^4\overline{x}_2^2+\overline{x}_1^4\overline{x}_3^2+\overline{x}_2^4\overline{x}_1^2+\cdots) \\ +6(\overline{\eta}+2)\overline{x}_1^2\overline{x}_2^2\overline{x}_3^2 \end{gathered}\]
übergeht, unter \(\overline{\eta}\) die zu \(\eta\) konjugiert komplexe Zahl verstanden. Die Rechnung zeigt, \emph{daß dies in der Tat zutrifft, wenn wir \(\alpha\) als die konjugierte Zahl \(\overline{\theta}\) der folgenden ganzen algebraischen Zahl vierten Grades:}
\[\theta=\frac{\sqrt{5}-i\sqrt{3}}{2}\tag{4}\]
\emph{wählen, deren Quadrat unsere Irrationalität \(\eta\) ist.} Damit haben wir das folgende Ergebnis gewonnen: \emph{Die Erweiterung der Valentinergruppe \(\mathfrak{G}_{360}\) zur Gruppe \(\overline{\mathfrak{G}}_{2\cdot 360}\) ist vollziehbar mittels des Zusatzes der Substitution der Periode 2:}
\[\EqKey{or-eq-669-5}\sqrt{2}x_1'=\overline{\theta}\overline{x}_1,\quad \sqrt{2}x_2'=\overline{x}_2+\overline{x}_3,\quad \sqrt{2}x_3'=\overline{x}_2-\overline{x}_3,\tag{5}\] \NFolio{FR2}{271}\emph{der man auch die Gestalt verleihen kann:}
\[\sqrt{2}\overline{x}_1=\theta x_1',\quad \sqrt{2}\overline{x}_2=x_2'+x_3',\quad \sqrt{2}\overline{x}_3=x_2'-x_3'.\tag{6}\]

Eine erste Verwertung dieses Ergebnisses können wir dahingehend vollziehen, daß wir die bisherige erzeugende Substitution \(\mathbf{S}\) der Valentinergruppe durch eine für die Rechnungen zweckmäßigere Substitution ersetzen. Die beiden Substitutionen \(U\) und \(V\) unter \Go{or-eq-659-9}{(9)} \Go{or-f-FR2-266}{S. 266} erzeugen die bevorzugte \(\mathfrak{G}_{24}\). Der Zusatz irgend einer nicht in dieser \(\mathfrak{G}_{24}\) enthaltenen dritten Substitution der \(\mathfrak{G}_{3\cdot 360}\) genügt zur Erzeugung dieser Gruppe. Wir transformieren zunächst die Substitution:
\[x_1'=x_2,\quad x_2'=x_1,\quad x_3'=-x_3\]
durch die Spiegelung \Go{or-eq-669-5}{(5)} und erhalten:
\[2x_1'=\overline{\theta}(x_2+x_3),\quad 2x_2'=\theta x_1-x_2+x_3,\quad 2x_3'=\theta x_1+x_2-x_3.\]
Transformieren wir weiter durch \(U\), so entsteht die dritte der folgenden Substitutionen:
\[\EqKey{or-eq-670-7}U=\begin{pmatrix} 0, & 1, & 0 \\ 0, & 0, & 1 \\ 1, & 0, & 0 \end{pmatrix},\quad V=\begin{pmatrix} -1, & 0, & 0 \\ 0, & 0, & 1 \\ 0, & 1, & 0 \end{pmatrix},\quad W=\begin{pmatrix} -\frac{1}{2}, & \frac{1}{2}\theta, & \frac{1}{2} \\[7pt] \frac{1}{2}\overline{\theta}, & 0, & \frac{1}{2}\overline{\theta} \\[7pt] \frac{1}{2}, & \frac{1}{2}\theta, & -\frac{1}{2} \end{pmatrix},\tag{7}\]
die unimodular ist und die Periode 2 hat. \emph{Die Valentinergruppe \(\mathfrak{G}_{3\cdot 360}\) ist aus den drei unimodularen Substitutionen \(U\), \(V\), \(W\) der Perioden 3, 2 und 2 erzeugbar, so daß zur Darstellung dieser Gruppe die Adjunktion der einen biquadratischen Irrationalität \(\theta\) zum rationalen Körper ausreicht.} Mit \(\theta\) sind natürlich sowohl die dritten Wurzeln der Einheit \(\varrho\) und \(\varrho^2\) als auch \(\sqrt{5}\) rational bekannt, wie aus den Gleichungen:
\[\theta\cdot\overline{\theta}=2,\quad \theta-\overline{\theta}=-i\sqrt{3},\quad \theta+\overline{\theta}=\sqrt{5}\tag{8}\]
hervorgeht\Fn{Der Vergleich mit den Entwicklungen von \Go{or-f-FR2-192}{S. 192} führt zu dem bemerkenswerten Satze: Aus den Substitutionen \Go{or-eq-670-7}{(7)} wird die Kleinsche Gruppe \(\mathfrak{G}_{168}\) oder die Valentinergruppe \(\mathfrak{G}_{1080}\) erzeugt, je nachdem man unter \(\theta\) die quadratische Irrationalität \(\frac{-1+i\sqrt{7}}{2}\) oder die biquadratische \(\frac{\sqrt{5}-i\sqrt{3}}{2}\) versteht. Man wolle nur beachten, daß die Verbindung der in der \(\mathfrak{G}_{168}\) enthaltenen Substitution \(x_1'=x_2\), \(x_2'=-x_1\), \(x_3'=x_3\) mit der unter \Go{or-eq-488-15}{(15)} \Go{or-f-FR2-192}{S. 192} gegebenen Substitution \(S^5\) bei unimodularer Schreibweise genau zur jetzigen Substitution \(W\) führt, nur daß \(\theta\) die in \Go{or-eq-487-10}{(10)} \Go{or-f-FR2-191}{S. 191} angegebene Bedeutung hat.}.

\Head{\SecKey{2.3-s10}\HeadMark{2.3-h671}{§ 10. Zwei Systeme von je sechs Ikosaederformen}§ 10. Zwei Systeme von je sechs Ikosaederformen.}
Dem einen System der sechs ikosaedrischen Teiler \(\mathfrak{G}_{60}\) der Valentinergruppe fanden wir die sechs konjugierten quadratischen Ikosaederformen \Go{or-eq-660-11}{(11)} \Go{or-f-FR2-266}{S. 266} zugeordnet. Ihr Verhalten gegenüber der erzeugenden Substitution \(W\) wird man leicht feststellen. Wir notieren gleich zusammenfassend, \NFolio{FR2}{272}daß sich die Formen \(\overline{\varphi}\) gegenüber den drei erzeugenden Substitutionen \(U\), \(V\), \(W\) so verhalten:
\[\overline{\varphi}_1'=\varrho\overline{\varphi}_1,\quad \overline{\varphi}_2'=\varrho^2\overline{\varphi}_2,\quad \overline{\varphi}_3'=\overline{\varphi}_6,\quad \overline{\varphi}_4'=\overline{\varphi}_3,\quad \overline{\varphi}_5'=\overline{\varphi}_5,\quad \overline{\varphi}_6'=\overline{\varphi}_4,\tag{\(U\)}\]
\[\overline{\varphi}_1'=\overline{\varphi}_2,\quad \overline{\varphi}_2'=\overline{\varphi}_1,\quad \overline{\varphi}_3'=\overline{\varphi}_3,\quad \overline{\varphi}_4'=\overline{\varphi}_4,\quad \overline{\varphi}_5'=\overline{\varphi}_6,\quad \overline{\varphi}_6'=\overline{\varphi}_5,\tag{\(V\)}\]
\[\overline{\varphi}_1'=\varrho^2\overline{\varphi}_3,\quad \overline{\varphi}_2'=\varrho\overline{\varphi}_6,\quad \overline{\varphi}_3'=\varrho\overline{\varphi}_1,\quad \overline{\varphi}_4'=\overline{\varphi}_4,\quad \overline{\varphi}_5'=\overline{\varphi}_5,\quad \overline{\varphi}_6'=\varrho^2\overline{\varphi}_2.\tag{\(W\)}\]

Durch Ausübung der Substitution \Go{or-eq-669-5}{(5)} \Go{or-2.3-s9}{§ 9} auf die Form \(\overline{\varphi}_1\) gewinnt man eine erste Form \(\varphi_1\) des zweiten Systems konjugierter Ikosaederformen, aus der die übrigen fünf Formen am einfachsten durch geeignete Substitutionen der bevorzugten Oktaeder-\(\mathfrak{G}_{24}\) abgeleitet werden. \emph{Das zweite System von sechs konjugierten Ikosaederformen ist:}
\[\EqKey{or-eq-673-1}\left\{\begin{aligned} \varphi_1&=\eta x_1^2-x_2^2-x_3^2+2i\sqrt{3}x_2x_3, \\ \varphi_2&=\eta x_1^2-x_2^2-x_3^2-2i\sqrt{3}x_2x_3, \\ \varphi_3&=-x_1^2+\eta x_2^2-x_3^2+2i\sqrt{3}x_3x_1, \\ \varphi_4&=-x_1^2+\eta x_2^2-x_3^2-2i\sqrt{3}x_3x_1, \\ \varphi_5&=-x_1^2-x_2^2+\eta x_3^2+2i\sqrt{3}x_1x_2, \\ \varphi_6&=-x_1^2-x_2^2+\eta x_3^2-2i\sqrt{3}x_1x_2. \end{aligned}\right.\tag{1}\]

Die sechs Formen jedes der beiden Systeme sind voneinander \emph{linear-unabhängig}; denn es ist beide Male leicht möglich, die sechs quadratischen Verbindungen der \(x_1\), \(x_2\), \(x_3\) linear in den Formen des Systems darzustellen. Es müssen demnach auch die Formen jedes Systems linear in denen des anderen darstellbar sein, was sich sofort bestätigt: \emph{Die Ikosaederformen \(\varphi\) stellen sich in den sechs Formen \(\overline{\varphi}\) des anderen Systems so dar:}
\[\EqKey{or-eq-674-2}\left\{\begin{aligned} (2-\eta)\varphi_1&=(\overline{\varphi}_1+\overline{\varphi}_2)+\varrho(\overline{\varphi}_3+\overline{\varphi}_4)+\varrho^2(\overline{\varphi}_5+\overline{\varphi}_6), \\ (2-\eta)\varphi_2&=(\overline{\varphi}_1+\overline{\varphi}_2)+\varrho^2(\overline{\varphi}_3+\overline{\varphi}_4)+\varrho(\overline{\varphi}_5+\overline{\varphi}_6), \\ (2-\eta)\varphi_3&=\varrho(\overline{\varphi}_1+\overline{\varphi}_3+\overline{\varphi}_6)+\varrho^2(\overline{\varphi}_2+\overline{\varphi}_4+\overline{\varphi}_5), \\ (2-\eta)\varphi_4&=\varrho(\overline{\varphi}_1+\overline{\varphi}_4+\overline{\varphi}_5)+\varrho^2(\overline{\varphi}_2+\overline{\varphi}_3+\overline{\varphi}_6), \\ (2-\eta)\varphi_5&=\varrho^2(\overline{\varphi}_1+\overline{\varphi}_3+\overline{\varphi}_5)+\varrho(\overline{\varphi}_2+\overline{\varphi}_4+\overline{\varphi}_6), \\ (2-\eta)\varphi_6&=\varrho^2(\overline{\varphi}_1+\overline{\varphi}_4+\overline{\varphi}_6)+\varrho(\overline{\varphi}_2+\overline{\varphi}_3+\overline{\varphi}_5), \end{aligned}\right.\tag{2}\]
\emph{sechs Gleichungen, die sich in die folgenden sechs Darstellungen der \(\overline{\varphi}\) durch die Formen \(\varphi\) invertieren:}
\[\left\{\begin{aligned} (2-\overline{\eta})\overline{\varphi}_1&=(\varphi_1+\varphi_2)+\varrho^2(\varphi_3+\varphi_4)+\varrho(\varphi_5+\varphi_6), \\ (2-\overline{\eta})\overline{\varphi}_2&=(\varphi_1+\varphi_2)+\varrho(\varphi_3+\varphi_4)+\varrho^2(\varphi_5+\varphi_6), \\ (2-\overline{\eta})\overline{\varphi}_3&=\varrho^2(\varphi_1+\varphi_3+\varphi_6)+\varrho(\varphi_2+\varphi_4+\varphi_5), \\ (2-\overline{\eta})\overline{\varphi}_4&=\varrho^2(\varphi_1+\varphi_4+\varphi_5)+\varrho(\varphi_2+\varphi_3+\varphi_6), \\ (2-\overline{\eta})\overline{\varphi}_5&=\varrho(\varphi_1+\varphi_3+\varphi_5)+\varrho^2(\varphi_2+\varphi_4+\varphi_6), \\ (2-\overline{\eta})\overline{\varphi}_6&=\varrho(\varphi_1+\varphi_4+\varphi_6)+\varrho^2(\varphi_2+\varphi_3+\varphi_5). \end{aligned}\right.\tag{3}\]

\NFolio{FR2}{273}Der Vorzug des Systems der Formen \(\varphi\) ist in ihrer übersichtlicheren Bauart in den \(x_1\), \(x_2\), \(x_3\) begründet. Ihr Verhalten gegenüber den erzeugenden Substitutionen \(U\), \(V\), \(W\) kann man entweder direkt aus \Go{or-eq-673-1}{(1)} bestimmen oder aus dem Verhalten der \(\overline{\varphi}\) auf Grund der Gleichungen \Go{or-eq-674-2}{(2)} ablesen. Beide Wege führen zu folgendem Ergebnis:
\[\varphi_1'=\varphi_3,\quad \varphi_2'=\varphi_4,\quad \varphi_3'=\varphi_5,\quad \varphi_4'=\varphi_6,\quad \varphi_5'=\varphi_1,\quad \varphi_6'=\varphi_2,\tag{\(U\)}\]
\[\varphi_1'=\varphi_1,\quad \varphi_2'=\varphi_2,\quad \varphi_3'=\varphi_6,\quad \varphi_4'=\varphi_5,\quad \varphi_5'=\varphi_4,\quad \varphi_6'=\varphi_3,\tag{\(V\)}\]
\[\varphi_1'=\varphi_5,\quad \varphi_2'=\varphi_2,\quad \varphi_3'=\varrho\varphi_4,\quad \varphi_4'=\varrho^2\varphi_3,\quad \varphi_5'=\varphi_1,\quad \varphi_6'=\varphi_6.\tag{\(W\)}\]

Einige einfache geometrische Folgerungen mögen sich hier anschließen\Fn{Wegen weiterer Ausführungen ist auf die Originalarbeiten zu verweisen. Am ausführlichsten ist die Valentinergruppe von F. \Sp{Gerbaldi} (Palermo) untersucht. Vgl. dessen in mehreren Fortsetzungen erschienene Arbeit „Sui\Sic{75} gruppo semplice di 360 collineazioni piane“ in den Bdn. 12 ff. der Rendiconti del circ. mathem. di Palermo. Invariantentheoretisch ist die Valentinergruppe schon früher mit größtem Erfolge von A. \Sp{Wiman} (Lund) in der Abhandlung „Über eine einfache Gruppe von 360 ebenen Kollineationen“, Math. Ann. Bd. 47, erforscht.}. Durch Nullsetzen der Formen \(\varphi\) erhalten wir \emph{zwei Systeme von je sechs konjugierten Ikosaederkegelschnitten,} deren einzelner im Sinne von \Go{or-f-FR2-164}{S. 164} als Abbild des Ikosaeders angesehen werden kann. Die beiden Systeme zu je 20 konjugierten zyklischen \(\mathfrak{G}_{3}\) verteilen sich auf die Ikosaeder-\(\mathfrak{G}_{60}\) in der Art, daß die einzelne Gruppe \(\mathfrak{G}_{3}\) immer in drei Gruppen \(\mathfrak{G}_{60}\) enthalten ist. \emph{Indem man die sechs Ikosaeder-\(\mathfrak{G}_{60}\) des einzelnen Systems auf die 20 möglichen Arten zu dreien kombiniert, sind die Durchschnitte je dreier \(\mathfrak{G}_{60}\) die 20 konjugierten \(\mathfrak{G}_{3}\) des einen Systems.} Über die zugehörigen Kegelschnitte aber gilt der Satz: \emph{Zwei unter den drei Seiten des Poldreiecks der \(\mathfrak{G}_{3}\) sind Tangenten des einzelnen Kegelschnitts, die dritte Seite ist die zugehörige Berührungssehne.} Durch Rechnung bestätigt man dies sofort. Man betrachte z. B. die drei durch \(\overline{\varphi}_1=0\), \(\overline{\varphi}_2=0\), \(\overline{\varphi}_5=0\) gegebenen Kegelschnitte, die zu der aus \(U\) zu erzeugenden Gruppe \(\mathfrak{G}_{3}\) mit den drei Polen \((1, 1, 1)\), \((1, \varrho, \varrho^2)\), \((1, \varrho^2, \varrho)\) gehören. Wir notieren noch den Satz: \emph{Die \(2\cdot 60\) Pole der \(\mathfrak{G}_{3}\) bilden zwei Systeme von je 60 nur unter sich äquivalenten Punkten, die übrigens nicht auf der Kurve sechsten Grades \(F(x_1, x_2, x_3)=0\) gelegen sind.}

Kombiniert man eine Ikosaeder-\(\mathfrak{G}_{60}\) des einen Systems mit einer des anderen, was in 36 Arten möglich ist, so ist der Durchschnitt zweier zusammengeordneter \(\mathfrak{G}_{60}\) eine Dieder-\(\mathfrak{G}_{10}\), deren es in der Tat 36 konjugierte gibt. Von den drei Polen der zugehörigen \(\mathfrak{G}_{5}\) liegen zwei auf dem einzelnen Kegelschnitt, der dritte ist der Pol der sie verbindenden Sehne in bezug auf den Kegelschnitt. Es folgt: \emph{Jeder Kegelschnitt des einen Systems ist mit jedem des anderen in doppelter Berührung; die beiden Berührungspunkte liefern zwei Pole der \(\mathfrak{G}_{5}\), der dritte ist der Schnittpunkt der beiden gemeinsamen Tangenten.} Man kann auch so sagen: Der einzelne Ikosaederkegelschnitt wird von den sechs Kegelschnitten des \NFolio{FR2}{274}anderen Systems in zwölf den Ikosaederecken entsprechenden Punkten berührt. Da es auf dem Kegelschnitte nur \emph{ein} System von 12 bezüglich der \(\mathfrak{G}_{60}\) nur unter sich äquivalenten Punkten gibt, so handelt es sich hier um die zwölf von der invarianten Kurve sechsten Grades ausgeschnittenen Punkte. Auf dieser Kurve gelangen wir zu den 72 unter sich äquivalenten Punkten, die den fünfblättrigen Verzweigungspunkten der \(\mathbf{F}_{360}\) entsprechen. Damit folgt noch der Satz: \emph{Die \(3\cdot 36\) Pole der zyklischen \(\mathfrak{G}_{5}\) zerfallen in zwei Systeme von 72 und 36 je nur unter sich äquivalenten Punkten, von denen nur die ersteren auf der Kurve sechsten Grades liegen.}

Die Rechnung bestätigt dies leicht. Die Pole der Substition\Sic{76} \(\mathbf{S}\) der Periode 5 sind die Ecken des ikosaedrischen Koordinatendreiecks. Also haben sie zufolge \Go{or-eq-656-4}{(4)} \Go{or-f-FR2-264}{S. 264} die oktaedrischen Koordinaten:
\[\EqKey{or-eq-678-4}(-\varrho(\varepsilon^2-\varepsilon^3), \pm\sqrt{5}, \varrho^2(\varepsilon-\varepsilon^4)),\quad (\varrho(\varepsilon-\varepsilon^4), 0, \varrho^2(\varepsilon^2-\varepsilon^3)),\tag{4}\]
und die Verbindungsgerade der beiden ersten Punkte \Go{or-eq-678-4}{(4)} hat nach \Go{or-eq-656-5}{(5)} \Go{or-f-FR2-264}{S. 264} die Gleichung:
\[\EqKey{or-eq-678-5}\varrho^2(\varepsilon-\varepsilon^4)x_1+\varrho(\varepsilon^2-\varepsilon^3)x_3=0.\tag{5}\]
Sie ist in der Tat die gemeinsame Polare des dritten Punktes \Go{or-eq-678-4}{(4)} in bezug auf die beiden durch:
\[\EqKey{or-eq-678-6}\left\{\begin{aligned} &\varrho x_1^2+x_2^2+\varrho^2x_3^2=0, \\ &-x_1^2+\eta x_2^2-x_3^2+2i\sqrt{3}x_3x_1=0 \end{aligned}\right.\tag{6}\]
gegebenen Kegelschnitte, die den Formen \(\overline{\varphi}_1\) und \(\varphi_3\) zugehören. Beide Gleichungen \Go{or-eq-678-6}{(6)} sind durch die beiden ersten Punkte \Go{or-eq-678-4}{(4)} befriedigt und ebenfalls die Gleichung \(F(x_1, x_2, x_3)=0\). Das Quadrat der in \Go{or-eq-678-5}{(5)} links stehenden Linearform stellt sich in den beiden quadratischen Ikosaederformen \(\overline{\varphi}_1\) und \(\varphi_3\) in der Gestalt dar:
\[i\sqrt{3}(\varrho^2(\varepsilon-\varepsilon^4)x_1+\varrho(\varepsilon^2-\varepsilon^3)x_3)^2=\varrho\eta\overline{\varphi}_1\Sic{77}-\sqrt{5}\varphi_3.\tag{7}\]

Die für die Theorie der allgemeinen Gleichung sechsten Grades grundlegende Bedeutung der 36 mit dem Punkte \((\varrho(\varepsilon-\varepsilon^4), 0, \varrho^2(\varepsilon^2-\varepsilon^3))\) äquivalenten Punkte und der 36 mit der Geraden \Go{or-eq-678-5}{(5)} äquivalenten Geraden besteht darin, \emph{daß wir hier die kleinste Anzahl „linearer“ Gebilde haben, die bezüglich der \(\mathfrak{G}_{360}\) nur unter sich äquivalent sind.} Es ist hinreichend, wenn wir dies zunächst nur für die 36 Geraden weiter verfolgen, da das Verhalten der 36 Punkte hernach aus dem der Geraden nach dem Dualitätsprinzip zu entnehmen ist. Vor allem müssen wir an Stelle der Geraden mit Linearformen arbeiten, die sich dann freilich gegenüber den Substitutionen der Valentinergruppe nur erst bis auf multiplikative sechste Einheitswurzeln permutieren. Durch Multiplikation der linken Seite von \Go{or-eq-678-5}{(5)} mit einem geeigneten konstanten Faktor gelangen wir zur Linearform \(-\overline{\theta}x_1-(\theta-1)x_3\), die also dem Formenpaar \(\overline{\varphi}_1\), \(\varphi_3\) zugeordnet ist. \emph{Die 36 konjugierten Linearformen sind dann unter Zusatz ihrer entsprechenden Formenpaare \(\overline{\varphi}\), \(\varphi\) durch folgende Tabelle gegeben:}
\NFolio{FR2}{275}\[\begin{aligned} &(\overline{\varphi}_2, \varphi_1), && g_1=\overline{\theta}x_2+(\theta-1)x_3, && (\overline{\varphi}_2, \varphi_2), && g_7=\overline{\theta}x_2-(\theta-1)x_3, \\ &(\overline{\varphi}_2, \varphi_3), && g_2=(\theta-1)x_1+\overline{\theta}x_3, && (\overline{\varphi}_2, \varphi_4), && g_8=-(\theta-1)x_1+\overline{\theta}x_3, \\ &(\overline{\varphi}_2, \varphi_5), && g_3=\overline{\theta}x_1+(\theta-1)x_2, && (\overline{\varphi}_2, \varphi_6), && g_9=\overline{\theta}x_1-(\theta-1)x_2, \\ &(\overline{\varphi}_1, \varphi_2), && g_4=(\theta-1)x_2-\overline{\theta}x_3, && (\overline{\varphi}_1, \varphi_1), && g_{10}=-(\theta-1)x_2-\overline{\theta}x_3, \\ &(\overline{\varphi}_1, \varphi_4), && g_5=-\overline{\theta}x_1+(\theta-1)x_3, && (\overline{\varphi}_1, \varphi_3), && g_{11}=-\overline{\theta}x_1-(\theta-1)x_3, \\ &(\overline{\varphi}_1, \varphi_6), && g_6=(\theta-1)x_1-\overline{\theta}x_2, && (\overline{\varphi}_1, \varphi_5), && g_{12}=-(\theta-1)x_1-\overline{\theta}x_2, \end{aligned}\]
\[\begin{aligned} &(\overline{\varphi}_6, \varphi_1), && g_{13}=(1-\overline{\theta})x_1+x_2+x_3, && (\overline{\varphi}_5, \varphi_1), && g_{19}=(1-\overline{\theta})x_1-x_2-x_3, \\ &(\overline{\varphi}_4, \varphi_3), && g_{14}=x_1+(1-\overline{\theta})x_2+x_3, && (\overline{\varphi}_5, \varphi_3), && g_{20}=-x_1+(1-\overline{\theta})x_2-x_3, \\ &(\overline{\varphi}_3, \varphi_5), && g_{15}=x_1+x_2+(1-\overline{\theta})x_3, && (\overline{\varphi}_5, \varphi_5), && g_{21}=-x_1-x_2+(1-\overline{\theta})x_3, \\ &(\overline{\varphi}_4, \varphi_2), && g_{16}=(1-\overline{\theta})x_1+x_2-x_3, && (\overline{\varphi}_3, \varphi_2), && g_{22}=(1-\overline{\theta})x_1-x_2+x_3, \\ &(\overline{\varphi}_3, \varphi_4), && g_{17}=-x_1+(1-\overline{\theta})x_2+x_3, && (\overline{\varphi}_6, \varphi_4), && g_{23}=x_1+(1-\overline{\theta})x_2-x_3, \\ &(\overline{\varphi}_6, \overline{\varphi}_6\Sic{78}), && g_{18}=x_1-x_2+(1-\overline{\theta})x_3, && (\overline{\varphi}_4, \varphi_6), && g_{24}=-x_1+x_2+(1-\overline{\theta})x_3, \end{aligned}\]
\[\begin{aligned} &(\overline{\varphi}_6, \varphi_2), && g_{25}=\frac{1-\sqrt{5}}{2}((1+\overline{\theta})x_1+x_2+x_3), \\ &(\overline{\varphi}_4, \varphi_4), && g_{26}=\frac{1-\sqrt{5}}{2}(x_1+(1+\overline{\theta})x_2+x_3), \\ &(\overline{\varphi}_3, \varphi_6), && g_{27}=\frac{1-\sqrt{5}}{2}(x_1+x_2+(1+\overline{\theta})x_3), \\ &(\overline{\varphi}_4, \varphi_1), && g_{28}=\frac{1-\sqrt{5}}{2}((1+\overline{\theta})x_1+x_2-x_3), \\ &(\overline{\varphi}_3, \varphi_3), && g_{29}=\frac{1-\sqrt{5}}{2}(-x_1+(1+\overline{\theta})x_2+x_3), \\ &(\overline{\varphi}_6, \varphi_5), && g_{30}=\frac{1-\sqrt{5}}{2}(x_1-x_2+(1+\overline{\theta})x_3), \\ &(\overline{\varphi}_5, \varphi_2), && g_{31}=\frac{1-\sqrt{5}}{2}((1+\overline{\theta})x_1-x_2-x_3), \\ &(\overline{\varphi}_5, \varphi_4), && g_{32}=\frac{1-\sqrt{5}}{2}(-x_1+(1+\overline{\theta})x_2-x_3), \\ &(\overline{\varphi}_5, \varphi_6), && g_{33}=\frac{1-\sqrt{5}}{2}(-x_1-x_2+(1+\overline{\theta})x_3), \\ &(\overline{\varphi}_3, \varphi_1), && g_{34}=\frac{1-\sqrt{5}}{2}((1+\overline{\theta})x_1-x_2+x_3), \\ &(\overline{\varphi}_6, \varphi_3), && g_{35}=\frac{1-\sqrt{5}}{2}(x_1+(1+\overline{\theta})x_2-x_3), \\ &(\overline{\varphi}_4, \varphi_5), && g_{36}=\frac{1-\sqrt{5}}{2}(-x_1+x_2+(1+\overline{\theta})x_3). \end{aligned}\]

\NFolio{FR2}{276}Die Permutationen der Linearformen \(g\) gegenüber den erzeugenden Substitutionen der Valentinergruppe lassen sich ohne weiteres aus den Permutationen der Formen \(\overline{\varphi}\), \(\varphi\) ablesen. Indessen muß man wegen der hinzutretenden multiplikativen sechsten Einheitswurzeln doch die Substitutionen \(U\), \(V\), \(W\) auf die Formen \(g\) ausüben. Man findet als Permutationen der Indizes der Linearformen \(g\), gleich unter Zusatz der in Betracht kommenden sechsten Einheitswurzel:
\[\begin{aligned} U=&\left(\begin{matrix} 1, & 2, & 3, & 4, & 5, & 6, & 7, & 8, & 9, & 10, & 11, & 12, & 13, & 14, & 15, & 16, & 17, & 18, \\ 2, & 3, & 1, & 5, & 6, & 4, & 8, & 9, & 7, & 11, & 12, & 10, & 14, & 15, & 13, & 17, & 18, & 16, \end{matrix}\right. \\ &\left.\begin{matrix} 19, & 20, & 21, & 22, & 23, & 24, & 25, & 26, & 27, & 28, & 29, & 30, & 31, & 32, & 33, & 34, & 35, & 36 \\ 20, & 21, & 19, & 23, & 24, & 22, & 26, & 27, & 25, & 29, & 30, & 28, & 32, & 33, & 31, & 35, & 36, & 34 \end{matrix}\right), \end{aligned}\]
\Wide{\normalsize}{3.5pt}{\[\begin{aligned} V=&\left(\begin{matrix} 1, & 2, & 3, & 4, & 5, & 6, & 7, & 8, & 9, & 10, & 11, & 12, & 13, & 14, & 15, & 16, & 17, & 18, \\ -10, & -6, & 5, & -7, & 3, & -2, & -4, & -12, & 11, & -1, & 9, & -8, & -19, & 24, & 17, & -16, & 15, & 20, \end{matrix}\right. \\ &\left.\begin{matrix} 19, & 20, & 21, & 22, & 23, & 24, & 25, & 26, & 27, & 28, & 29, & 30, & 31, & 32, & 33, & 34, & 35, & 36 \\ -13, & 18, & 23, & -22, & 21, & 14, & -31, & 36, & 29, & -28, & 27, & 32, & -25, & 30, & 35, & -34, & 33, & 26 \end{matrix}\right), \end{aligned}\]}
\[\begin{aligned} W=&\left(\begin{matrix} 1, & 2, & 3, & 4, & 5, & 6, & 7, & 8, & 9, & 10, & 11, & 12, \\ \varrho^2 30, & -\varrho^2 23, & 13, & 22, & 29, & -\varrho^2 27, & \varrho^2 25, & -35, & -18, & -15, & \varrho^2 17, & -\varrho^2 34, \end{matrix}\right. \\ &\begin{matrix} 13, & 14, & 15, & 16, & 17, & 18, & 19, & 20, & 21, & 22, & 23, & 24, \\ 3, & \varrho 26, & -10, & -16, & \varrho 11, & -9, & 21, & -\varrho 32, & 19, & 4, & -\varrho 2, & -24, \end{matrix} \\ &\left.\begin{matrix} 25, & 26, & 27, & 28, & 29, & 30, & 31, & 32, & 33, & 34, & 35, & 36 \\ \varrho 7, & \varrho^2 14, & -\varrho 6, & 36, & 5, & \varrho 1, & -31, & -\varrho^2 20, & -33, & -\varrho 12, & -8, & 28 \end{matrix}\right). \end{aligned}\]

\Head{\SecKey{2.3-s11}\HeadMark{2.3-h681}{§ 11. Zwei Systeme von je 15 Oktaederformen}§ 11. Zwei Systeme von je 15 Oktaederformen.}
Die zu den beiden Systemen von je 15 Oktaeder-\(\mathfrak{G}_{24}\) gehörenden quadratischen Oktaederformen sind weiterhin gleichfalls zu benutzen, wenn sie auch nicht die Bedeutung der Ikosaederformen besitzen. Zwei erste Formen aus den beiden Systemen zu je 15 konjugierten quadratischen Oktaederformen haben wir in:
\[\overline{\psi}_1=4(x_1^2+x_2^2+x_3^2),\quad \psi_1=2(\eta x_1^2+2x_2^2+2x_3^2).\tag{1}\]
Die erste Form ist bekanntlich die absolute Invariante zweiten Grades der bevorzugten Oktaeder-\(\mathfrak{G}_{24}\), und die zweite geht aus der ersten durch die Transformation \Go{or-eq-669-5}{(5)} \Go{or-f-FR2-270}{S. 270} hervor. Mittels der Ikosaederformen stellen sich diese beiden Oktaederformen in der Gestalt:
\[\left\{\begin{aligned} -\eta\overline{\psi}_1&=2(\overline{\varphi}_3+\overline{\varphi}_4+\overline{\varphi}_5+\overline{\varphi}_6), \\ -\overline{\eta}\psi_1&=2(\varphi_3+\varphi_4+\varphi_5+\varphi_6) \end{aligned}\right.\tag{2}\]
dar. Die mit \(\overline{\psi}_1\) bzw. \(\psi_1\) konjugierten Formen gewinnt man am einfachsten, indem man auf die vorstehenden Gleichungen wiederholt die erzeugenden Substitutionen \(U\), \(V\), \(W\) ausübt. Man gelangt in den rechtsseitigen \NFolio{FR2}{277}Klammern beide Male zu den 15 möglichen viergliedrigen Summen der sechs Ikosaederformen, wobei jedoch zwölfmal in zwei Summengliedern noch die Koeffizienten \(\varrho\) und \(\varrho^2\) auftreten. Es ergibt sich dabei als ein weiterhin zu benutzender Satz: \emph{Die 15 konjugierten Oktaederformen des einzelnen Systems permutieren sich gegenüber den erzeugenden Substitutionen \(U\), \(V\), \(W\), abgesehen von gelegentlich auftretenden multiplikativen dritten Einheitswurzeln.} Man braucht zum Beweise nur auf die \Go{or-f-FR2-272}{S. 272} ff. angegebenen Permutationen der Formen \(\overline{\varphi}\), \(\varphi\) zurückzugreifen. Die Permutationen der Oktaederformen hier wirklich herzustellen, ist nicht erforderlich.

Dagegen ist es für weitere Anwendungen erwünscht, explizite die Darstellungen der Oktaederformen \(\overline{\psi}\), \(\psi\) in den \(x_1\), \(x_2\), \(x_3\) zu besitzen: \emph{Bei den Formen \(\overline{\psi}\) treten folgende drei Typen auf:}
\[\EqKey{or-eq-683-3}\left\{\begin{gathered} 4(x_1^2+x_2^2+x_3^2), \\ 2\eta x_1^2+(3-\eta)(x_2^2+x_3^2)-2(1+\eta)x_2x_3, \\ (\eta-1)(x_1^2+\varrho x_2^2+\varrho^2x_3^2)-2(\eta+1)(x_2x_3+\varrho x_3x_1+\varrho^2x_1x_2); \end{gathered}\right.\tag{3}\]
\emph{bei den Formen \(\psi\) aber nur die beiden Typen:}
\[\EqKey{or-eq-683-4}\left\{\begin{gathered} 2(\eta x_1^2+2x_2^2+2x_3^2), \\ \frac{1}{2}(3\eta-4)x_1^2-\frac{1}{2}(\eta-4)(x_2^2+x_3^2)+\eta i\sqrt{3}x_1(x_2+x_3)+3\eta x_2x_3. \end{gathered}\right.\tag{4}\]
Die erste Form \Go{or-eq-683-3}{(3)} steht für sich, die zweite Form \Go{or-eq-683-3}{(3)} repräsentiert sechs gleichgebaute Formen, die durch die Substitutionen der bevorzugten Oktaeder-\(\mathfrak{G}_{24}\) ineinander übergehen, die dritte Form \Go{or-eq-683-3}{(3)} repräsentiert entsprechend acht Oktaederformen. Ebenso repräsentieren die Formen \Go{or-eq-683-4}{(4)} drei bzw. 12 Oktaederformen. Bei der einfachen Bauart jener Oktaeder-\(\mathfrak{G}_{24}\) wird es nicht nötig sein, die beiden Systeme von je 15 konjugierten Formen vollständig anzugeben.

Da die \(\mathfrak{G}_{24}\) drei zyklische \(\mathfrak{G}_{4}\) enthält und in der \(\mathfrak{G}_{360}\) im ganzen 45 konjugierte zyklische \(\mathfrak{G}_{4}\) auftreten, so findet sich die einzelne zyklische Gruppe \(\mathfrak{G}_{4}\) jedesmal in \emph{einer} Oktaedergruppe des einzelnen Systems. Hieraus ergibt sich folgender Satz \emph{Der einzelne Oktaederkegelschnitt befindet sich stets mit drei Kegelschnitten des anderen Systems in doppelter Berührung; die 45 Berührungssehnen sind die Perspektivitätsachsen der in der Valentinergruppe enthaltenen 45 konjugierten Kollineationen der Periode 2.} Zu diesen 45 Achsen gehören zunächst die neun Geraden der \Go{or-fig-FR2_190.24}{Fig. 24}, \Go{or-f-FR2-190}{S. 190}, die durch Nullsetzen der neun Linearformen:
\[\EqKey{or-eq-684-5}4x_1, 4x_2, 4x_3,\quad 2\overline{\theta}(x_2\pm x_3),\quad 2\overline{\theta}(x_3\pm x_1),\quad 2\overline{\theta}(x_1\pm x_2)\tag{5}\]
gegeben sind. Die zu den übrigen 36 Perspektivitätsachsen gehörenden Linearformen setzen sich aus den beiden Typen:
\[\EqKey{or-eq-684-6}2(\theta x_1+x_2+x_3),\quad 2x_1+(\overline{\eta}-\overline{\theta})x_2+(\overline{\eta}+\overline{\theta})x_3\tag{6}\] \NFolio{FR2}{278}zusammen, wobei die erste Form \Go{or-eq-684-6}{(6)} durch die Substitutionen der bevorzugten Oktaeder-\(\mathfrak{G}_{24}\) im ganzen in 12 ähnlich gebaute Formen übergeht, die zweite aber in 24\Fn{Die in den Formen \Go{or-eq-684-5}{(5)} und \Go{or-eq-684-6}{(6)} hinzugefügten Faktoren haben den Zweck, daß sich die 45 Linearformen gegenüber den Substitutionen der Valentinergruppe bis auf multiplikative sechste Einheitswurzeln permutieren. Es ist nicht nötig, dies weiter zu verfolgen.}.

Wir kommen nochmals auf ein Paar von Oktaederkegelschnitten in doppelter Berührung zurück, wobei die Berührungssehne eine der Perspektivitätsachsen ist. So gehört z. B. zu den beiden Kegelschnitten:
\[\EqKey{or-eq-685-7}4(x_1^2+x_2^2+x_3^2)=0,\quad 2(\eta x_1^2+2x_2^2+2x_3^2)=0\tag{7}\]
die durch \(x_1=0\) gegebene Achse, die auf den Kegelschnitten die beiden Pole \((0, 1, \pm i)\) der zugehörigen zyklischen \(\mathfrak{G}_{4}\) ausschneidet. Der dritte Pol ist der Schnittpunkt der beiden Tangenten der Kegelschnitte \Go{or-eq-685-7}{(7)} in ihren beiden Berührungspunkten. Er ist zugleich das Perspektivitätszentrum \((1, 0, 0)\), das zur Achse \(x_1=0\) gehört. Auch die Kurve sechsten Grades \(F=0\) läuft durch die beiden Punkte \((0, 1, \pm i)\) hindurch. Da diese Kurve doppelpunktfrei ist und durch die fragliche Perspektivität in sich übergeht, so hat auch sie mit den beiden Kegelschnitten \Go{or-eq-685-7}{(7)} in den Punkten \((0, 1, \pm i)\) die Tangenten gemein. Man gelangt leicht zu dem Satze: \emph{Der einzelne Oktaederkegelschnitt wird von der Kurve sechsten Grades \(F=0\) in zwölf zu Paaren zusammenfallenden Punkten geschnitten, und die sechs so entstehenden Berührungspunkte sind die sechs Oktaederecken.} Umgekehrt folgt für die Kurve sechsten Grades der Satz: \emph{Indem man das Produkt der 15 Oktaederformen des einen oder des anderen Systems gleich 0 setzt, gewinnt man eine bezüglich der \(\mathfrak{G}_{360}\) invariante reduzible Kurve \(30^{\text{sten}}\) Grades, die die Kurve sechsten Grades \(F=0\) an 90 nur unter sich äquivalenten Punkten berührt; sie entsprechen den 90 vierblättrigen Verzweigungspunkten der Riemannschen Fläche \(\mathbf{F}_{360}\).}

Dem durch die beiden Kegelschnitte \Go{or-eq-685-7}{(7)} festgelegten Büschel gehört auch der durch:
\[\EqKey{or-eq-686-8}\theta\sqrt{5}x_1^2-x_2^2-x_3^2=0\tag{8}\]
gegebene Kegelschnitt an. Auch er berührt also die Kurve sechsten Grades \(F=0\) in den beiden Punkten \((0, 1, \pm i)\). Berechnet man aber die gesamten zwölf Schnittpunkte des Kegelschnitts \Go{or-eq-686-8}{(8)} mit der Kurve \(F=0\), so folgt durch Elimination von \((x_2^2+x_3^2)\) aus den Gleichungen \Go{or-eq-686-8}{(8)} und \(F=0\) als Ergebnis \(x_1^6=0\). Alle zwölf Schnittpunkte koinzidieren also an den beiden Stellen \((0, 1, \pm i)\), an denen der Kegelschnitt \Go{or-eq-686-8}{(8)} von der geraden Linie \(x_1=0\) geschnitten wird. Durch die Kollineation \(x_1'=-x_1\), \(x_2'=x_2\), \(x_3'=-x_3\), die die Punkte \((0, 1, \pm i)\) austauscht, geht aber jede der beiden Kurven in sich über. Also fallen die zwölf \NFolio{FR2}{279}Schnittpunkte zu je sechs an den Stellen \((0, 1, \pm i)\) zusammen. \emph{Hiernach sind die 90 den vierblättrigen Verzweigungspunkten der Fläche \(\mathbf{F}_{360}\) entsprechenden Punkte der Kurve sechsten Grades sextaktisch}\Fn{Vgl. die Note \Go{or-f-FR2-195}{S. 195}.}.

Eine doppelpunktfreie Kurve sechsten Grades hat 270 sextaktische Punkte. Es ist leicht einzusehen, \emph{daß der Rest der 180 übrigen sextaktischen Punkte der Kurve \(F=0\) von den 180 noch nicht genannten Schnittpunkten mit den 45 Perspektivitätsachsen geliefert werden, die den 180 zweiblättrigen Verzweigungspunkten der Riemannschen Fläche entsprechen.} Der im einzelnen dieser Punkte mindestens fünfpunktig berührende Kegelschnitt geht nämlich, da er eindeutig bestimmt ist, wie die Kurve \(F=0\) selbst, durch die betreffende harmonische Perspektivität in sich über. Dieserhalb muß er die Kurve \(F=0\) in einer geraden Anzahl von Punkten, also sechspunktig, berühren.

Übrigens gelangt man auch von den Ikosaederformen sehr leicht zu den Perspektivitätsachsen. Die Differenz der Kuben zweier konjugierter Ikosaederformen zerfällt in das Produkt von sechs Linearformen, die im System der 45 Formen \Go{or-eq-684-5}{(5)}, \Go{or-eq-684-6}{(6)} enthalten sind. In der Tat findet man:
\[\left\{\begin{aligned} \overline{\varphi}_1^3-\overline{\varphi}_2^3&=(x_2\Sic{79}+x_3)(x_2-x_3)(x_3+x_1)(x_3-x_1)(x_1+x_2)(x_1-x_2), \\ \varphi_1^3-\varphi_2^3&=12i\sqrt{3}x_2x_3(\theta x_1+x_2+x_3)(\theta x_1-x_2-x_3) \\ &\quad (\theta x_1+x_2-x_3)(\theta x_1-x_2+x_3) \end{aligned}\right.\tag{9}\]
und beachte, daß die 15 Kubendifferenzen sowohl beim Formensystem \(\overline{\varphi}\) als auch beim System \(\varphi\) untereinander äquivalent sind. Wir notieren den für später wichtigen Satz: \emph{Jedes der beiden Differenzenprodukte:}
\[\EqKey{or-eq-688-10}\prod_{k<l}(\overline{\varphi}_k^3-\overline{\varphi}_l^3),\quad \prod_{k<l}(\varphi_k^3-\varphi_l^3)\tag{10}\]
\emph{stellt bis auf einen konstanten Faktor das Quadrat des Produktes aller 45 Linearformen dar, die gleich 0 gesetzt, die Perspektivitätsachsen liefern.}

\Head{\SecKey{2.3-s12}\HeadMark{2.3-h689}{§ 12. Formensystem der Valentinergruppe}§ 12. Formensystem der Valentinergruppe.}
A. \Sp{Wiman} hat in einer sehr wertvollen Untersuchung\Fn{„Über eine einfache Gruppe von 360 ebenen Kollineationen“, Math. Ann. Bd. 47, S. 531 (1895).}, die zuerst die allgemeine Aufmerksamkeit auf die Valentinergruppe lenkte, das volle Formensystem dieser Gruppe aufgestellt. Er bediente sich hierbei derjenigen invariantentheoretischen Hilfsmittel, die Klein bei der Untersuchung der ternären Gruppe \(\mathfrak{G}_{168}\) angewandt hat, und gelangte zu ganz analogen Ergebnissen wie Klein.

\NFolio{FR2}{280}Indem wir jetzt der Gleichförmigkeit wegen mit \(\boldsymbol{F}\) unsere absolut invariante Form sechsten Grades \Go{or-eq-667-3}{(3)} \Go{or-f-FR2-269}{S. 269} bezeichnen, bilden wir zunächst deren Hessesche Form zwölften Grades und setzen:
\[3^2\Sic{80}\cdot 5^2\cdot\overline{\eta}\boldsymbol{\Phi}(x_1, x_2, x_3)=\begin{vmatrix} \frac{\partial^2\boldsymbol{F}}{\partial x_1^2}, & \frac{\partial^2\boldsymbol{F}}{\partial x_1\partial x_2}, & \frac{\partial^2\boldsymbol{F}}{\partial x_1\partial x_3} \\[7pt] \frac{\partial^2\boldsymbol{F}}{\partial x_2\partial x_1}, & \frac{\partial^2\boldsymbol{F}}{\partial x_2^2}, & \frac{\partial^2\boldsymbol{F}}{\partial x_2\partial x_3} \\[7pt] \frac{\partial^2\boldsymbol{F}}{\partial x_3\partial x_1}, & \frac{\partial^2\boldsymbol{F}}{\partial x_3\partial x_2}, & \frac{\partial^2\boldsymbol{F}}{\partial x_3^2} \end{vmatrix}.\tag{1}\]
Man hat dann in \(\boldsymbol{\Phi}\) eine absolut invariante Form zwölften Grades, deren entwickelte Gestalt die folgende ist:
\[\EqKey{or-eq-691-2}\begin{aligned} \boldsymbol{\Phi}&=2(x_1^{12}+\cdots)-6(\eta-3)(x_1^{10}x_2^2+\cdots)-3(11\eta+7)(x_1^8x_2^4+\cdots) \\ &\quad -12(\eta-28)x_1^2x_2^2x_3^2(x_1^6+\cdots)+4(3\eta+7)(x_1^6x_2^6+\cdots) \\ &\quad +24(3\eta-4)x_1^2x_2^2x_3^2(x_1^4x_2^2+\cdots)-60(\eta+16)x_1^4x_2^4x_3^4, \end{aligned}\tag{2}\]
wo in den Klammern symmetrische Funktionen der \(x_1\), \(x_2\), \(x_3\) der jedesmal angegebenen „Anfangsglieder“ oder „Leitglieder“ stehen. Durch \(\boldsymbol{\Phi}=0\) wird eine Kurve zwölften Grades dargestellt, die auf der Kurve sechsten Grades \(\boldsymbol{F}=0\) ein invariantes System von 72 Punkten ausschneidet. Es handelt sich um die 72 auf der Kurve \(\boldsymbol{F}=0\) gelegenen Pole der zyklischen Teiler \(\mathfrak{G}_{5}\), die die 72 \emph{Wendepunkte} unserer doppelpunktfreien Kurve sechsten Grades sind.

Wir bilden ferner mit Wiman die mit den ersten Ableitungen von \(\boldsymbol{\Phi}\) geränderte Hessesche Determinante von \(\boldsymbol{F}\) (vgl. \Go{or-f-FR2-332}{S. 332}) und setzen:
\[\EqKey{or-eq-692-3}-2^6\cdot 3^4\cdot 5\cdot\overline{\eta}\boldsymbol{\Psi}(x_1, x_2, x_3)=\begin{vmatrix} \frac{\partial^2\boldsymbol{F}}{\partial x_1^2}, & \frac{\partial^2\boldsymbol{F}}{\partial x_1\partial x_2}, & \frac{\partial^2\boldsymbol{F}}{\partial x_1\partial x_3}, & \frac{\partial\boldsymbol{\Phi}}{\partial x_1} \\[7pt] \frac{\partial^2\boldsymbol{F}}{\partial x_2\partial x_1}, & \frac{\partial^2\boldsymbol{F}}{\partial x_2^2}, & \frac{\partial^2\boldsymbol{F}}{\partial x_2\partial x_3}, & \frac{\partial\boldsymbol{\Phi}}{\partial x_2} \\[7pt] \frac{\partial^2\boldsymbol{F}}{\partial x_3\partial x_1}, & \frac{\partial^2\boldsymbol{F}}{\partial x_3\partial x_2}, & \frac{\partial^2\boldsymbol{F}}{\partial x_3^2}, & \frac{\partial\boldsymbol{\Phi}}{\partial x_3} \\[7pt] \frac{\partial\boldsymbol{\Phi}}{\partial x_1}, & \frac{\partial\boldsymbol{\Phi}}{\partial x_2}, & \frac{\partial\boldsymbol{\Phi}}{\partial x_3}, & 0 \end{vmatrix}.\tag{3}\]
Durch Ausrechnung, wenigstens der Anfangsglieder:
\[\boldsymbol{\Psi}=x_1^{30}+x_2^{30}+x_3^{30}+\cdots,\tag{4}\]
zeigt man, daß hier eine nicht identisch verschwindende absolut invariante Form \(30^{\text{sten}}\) Grades vorliegt. Wir nehmen an, daß \(\boldsymbol{\Psi}\) die Form \(\boldsymbol{F}\) nicht als Faktor besitzt\Fn{Diese Annahme würde man in der Weise darzulegen versuchen, daß man \(\Psi\) für einen geeignet auf der Kurve \(\boldsymbol{F}=0\) gewählten Punkt als von 0 verschieden nachweist.}, und bringen die Kurve sechsten Grades mit der \NFolio{FR2}{281}durch \(\boldsymbol{\Psi}=0\) gegebenen invarianten Kurve \(30^{\text{sten}}\) Grades zum Durchschnitt. Man gelangt zu einem invarianten System von 180 Punkten auf der Kurve sechsten Grades. Es gibt nur zwei solche Systeme, nämlich erstens das doppelt gezählte System der 90 Pole der zyklischen Teiler \(\mathfrak{G}_{4}\), die wir nach \Go{or-f-FR2-279}{S. 279} als die sextaktischen Punkte „erster Art“ bezeichnen und zweitens das System der übrigen 180 Schnittpunkte der 45 Perspektivitätsachsen mit der Kurve \(\boldsymbol{F}=0\), die die sextaktischen Punkte „zweiter Art“ heißen mögen\Fn{Auch die sextaktischen Punkte erster Art liegen auf den Perspektivitätsachsen.}. Um die letzteren Punkte kann es sich nicht handeln. Durch die einzelne harmonische Perspektivität wird nämlich die Kurve \(\boldsymbol{\Psi}=0\) in sich transformiert. Da sie als Kurve \(30^{\text{sten}}\) Grades die 45 Perspektivitätsachsen nicht enthalten kann, so müßte sie, falls ein sextaktischer Punkt zweiter Art auf ihr liegt, daselbst entweder mit der Kurve \(\boldsymbol{F}=0\) gleiche durch das Perspektivitätszentrum laufende Tangente haben oder einen mehrfachen Punkt besitzen. Beide Male würde der Schnitt der Kurven \(\boldsymbol{F}=0\), \(\boldsymbol{\Psi}=0\) im fraglichen Punkte doppelt zählen, so daß wir im ganzen \(2\cdot 180\) und nicht 180 Schnittpunkte erhielten. \emph{Die Kurve \(30^{\text{sten}}\) Grades \(\boldsymbol{\Psi}=0\) schneidet die Kurve \(\boldsymbol{F}=0\) in den je doppelt gezählten 90 sextaktischen Punkten erster Art.} Die unten wirklich zu benutzende (reduzible) Kurve \(30^{\text{sten}}\) Grades \(\Psi=0\) wird die Kurve sechsten Grades an den fraglichen 90 Stellen berühren.

Wir bilden endlich die nicht identisch verschwindende Funktionaldeterminante:
\[\boldsymbol{X}(x_1, x_2, x_3)=\begin{vmatrix} \frac{\partial\boldsymbol{F}}{\partial x_1}, & \frac{\partial\boldsymbol{F}}{\partial x_2}, & \frac{\partial\boldsymbol{F}}{\partial x_3} \\[7pt] \frac{\partial\boldsymbol{\Phi}}{\partial x_1}, & \frac{\partial\boldsymbol{\Phi}}{\partial x_2}, & \frac{\partial\boldsymbol{\Phi}}{\partial x_3} \\[7pt] \frac{\partial\boldsymbol{\Psi}}{\partial x_1}, & \frac{\partial\boldsymbol{\Psi}}{\partial x_2}, & \frac{\partial\boldsymbol{\Psi}}{\partial x_3} \end{vmatrix}\tag{5}\]
der drei Formen \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\), die eine absolute Invariante \(45^{\text{sten}}\), also ungeraden Grades ist. \emph{Es kann, von einem konstanten Faktor abgesehen, nur „eine“ invariante Form \(45^{\text{sten}}\) Grades geben; sie ist reduzibel und liefert, gleich 0 gesetzt, die 45 Perspektivitätsachsen.} Durch \(\boldsymbol{X}=0\) wird nämlich auf der Kurve sechsten Grades ein invariantes System von 270 Punkten ausgeschnitten, das entweder aus den gesamten sextaktischen Punkten oder aus den dreifach gezählten sextaktischen Punkten erster Art besteht, da es andere Systeme von 270 nur unter sich äquivalenten Punkten auf der Kurve sechsten Grades nicht gibt. Nun geht sowohl die Kurve \(\boldsymbol{X}=0\) wie die Kurve \(\boldsymbol{F}=0\) durch die einzelne Perspektivität in sich über. Enthält demnach die erstere Kurve nicht die Perspektivitätsachse selbst, so wird sie, wo sie durch einen sextaktischen Punkt der Kurve \NFolio{FR2}{282}\(\boldsymbol{F}=0\) hindurchläuft, diese letztere Kurve entweder geradzahlig berühren oder einen mehrfachen Punkt geradzahliger Vielfachheit haben. In den beiden letzteren Fällen zählt der Schnittpunkt beider Kurven in geradzahliger Vielfachheit, was als nicht zutreffend erkannt wurde. Es enthält also \(\boldsymbol{X}=0\) eine und damit alle Perspektivitätsachsen. Man kann auch algebraisch in folgender Art schließen. Es sei \(\boldsymbol{X}\) zunächst irgend eine absolut invariante Form ungeraden Grades. Da \(\boldsymbol{X}\) bei der in der Valentinergruppe enthaltenen Substitution:
\[x_1'=-x_1,\quad x_2'=-x_3,\quad x_3'=-x_2\]
unverändert bleibt und von ungeradem Grade ist, so erfährt sie bei der Substitution \(x_1'=x_1\), \(x_2'=x_3\), \(x_3'=x_2\), d. h. also bei Austausch von \(x_2\) und \(x_3\), Zeichenwechsel. Somit hat \(\boldsymbol{X}\) den Linearfaktor \((x_2-x_3)\) und also alle 45 konjugierten Linearfaktoren \Go{or-eq-684-5}{(5)}, \Go{or-eq-684-6}{(6)} \Go{or-f-FR2-277}{S. 277}. Die niederste invariante Form ungeraden Grades hat also den Grad 45 und stellt bis auf einen konstanten Faktor das Produkt jener 45 Linearfaktoren dar.

Genau wie bei der Kleinschen Gruppe (vgl. \Go{or-f-FR2-206}{S. 206} ff.) läßt sich nun der Satz beweisen: \emph{Das volle Formensystem der Valentinergruppe besteht aus den vier Formen \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\), \(\boldsymbol{X}\) der Grade 6, 12, 30 und 45.} Zum Beweise betrachten wir die Schar der Kurven \(60^{\text{sten}}\) Grades:
\[\EqKey{or-eq-694-6}\boldsymbol{\Phi}^5+\mu\boldsymbol{\Psi}^2=0\tag{6}\]
mit dem Parameter \(\mu\). Durch geeignete Auswahl von \(\mu\) kann man mittels der Kurve \Go{or-eq-694-6}{(6)} jedes beliebig auf der Kurve \(\boldsymbol{F}=0\) gewählte System von 360 äquivalenten Punkten ausschneiden. Es treten dabei die drei besonderen Fälle ein, daß für \(\mu=0\) die 360 Punkte zu je fünf in den 72 Wendepunkten zusammenfallen, für \(\mu=\infty\)\Fn{Wie wir in leicht verständlichem Sinne sagen dürfen.} zu je vieren in den 90 sextaktischen Punkten erster Art und für einen später zu bestimmenden Wert \(\mu\) zu je zweien in den 180 sextaktischen Punkten zweiter Art. Es sei nun irgend eine absolut invariante Form \(\Omega\) vorgelegt. Wir haben zu zeigen, daß \(\Omega\) eine rationale ganze Funktion von \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\), \(\boldsymbol{X}\) ist. Die höchste in \(\Omega\) aufgehende Potenz von \(\boldsymbol{F}\) denken wir fortgehoben, so daß die noch zu betrachtenden \(\Omega\) gegen \(\boldsymbol{F}\) teilerfremd sind. Ist der Grad \(m\) von \(\Omega\) ungerade, so enthält \(\Omega\), wie man aus der eben vollzogenen algebraischen Überlegung sofort folgert, die Form \(\boldsymbol{X}\) in höchster \emph{ungerader} Potenz. Indem wir also auch die höchste in \(\Omega\) aufgehende Potenz von \(\boldsymbol{X}\) fortheben, verbleibt nur noch eine gegen \(\boldsymbol{X}\) teilerfremde Form \(\Omega\) von geradem Grade \(m\) zu betrachten. Die zugehörige Kurve \(\Omega=0\) schneidet auf der Kurve sechsten Grades die 180 sextaktischen Punkte der zweiten Art entweder überhaupt nicht oder in geradzahliger Vielfachheit aus. Diejenigen durch einen sextaktischen Punkt hindurchlaufenden Zweige der Kurve \(\Omega=0\), die die Kurve sechsten Grades daselbst ungeradzahlig schneiden, treten nämlich \NFolio{FR2}{283}zu Paaren auf, indem die Zweige eines solchen Paares durch die zugehörige Perspektivität ausgetauscht werden. Der Gesamtschnitt der Kurven \(\Omega=0\) und \(\boldsymbol{F}=0\) möge weiter die 72 Wendepunkte je \(\alpha\)-fach, die 90 sextaktischen Punkte erster Art \(\beta'\)-fach und endlich noch eine Anzahl weiterer Systeme von je 360 Punkten enthalten. Da die Anzahl der in die sextaktischen Punkte zweiter Art fallenden Schnittpunkte gleichfalls ein Vielfaches von 360 ist, so gilt:
\[6m=72\alpha+90\beta'+360\gamma.\]
Somit ist wegen des geraden \(m\) auch \(\beta'\) gerade und werde gleich \(2\beta\) gesetzt. Wir können daraufhin eine Form:
\[\EqKey{or-eq-694-7}\boldsymbol{\Phi}^{\alpha}\boldsymbol{\Psi}^{\beta}\prod_{k}(\boldsymbol{\Phi}^5+\mu_k\boldsymbol{\Psi}^2)\tag{7}\]
aufbauen, die gleich 0 gesetzt genau dasselbe Punktsystem auf der Kurve sechsten Grades ausschneidet wie \(\Omega=0\) und also gleichfalls den Grad \(m\) hat\Fn{Die Parameter \(\mu_k\) sind alle endlich und von 0 verschieden. Jeder Faktor im Produkt \Go{or-eq-694-7}{(7)} muß so oft hingeschrieben werden, als es die Vielfachheit des betreffenden Schnittes erfordert. Die sextaktischen Punkte zweiter Art kommen nötigenfalls mit unter den \(k\) Faktoren des Produktes im Ausdruck \Go{or-eq-694-7}{(7)} in Betracht.}. Es ist nun möglich, eine endliche von 0 verschiedene Konstante \(c\) so zu bestimmen, daß die durch:
\[\EqKey{or-eq-694-8}\Omega-c\boldsymbol{\Phi}^{\alpha}\boldsymbol{\Psi}^{\beta}\prod_{k}(\boldsymbol{\Phi}^5+\mu_k\boldsymbol{\Psi}^2)=0\tag{8}\]
gegebene Kurve \(m^{\text{ten}}\) Grades die Kurve sechsten Grades noch in einem neuen \((6m+1)^{\text{sten}}\) Punkte schneidet. Dann enthält die in \Go{or-eq-694-8}{(8)} links stehende Form die irreduzible Funktion \(\boldsymbol{F}\) mindestens in erster Potenz. Tritt die höchste Potenz \(\boldsymbol{F}^{\nu}\) auf, so gilt identisch:
\[\Omega=c\boldsymbol{\Phi}^{\alpha}\boldsymbol{\Psi}^{\beta}\prod_{k}(\boldsymbol{\Phi}^5+\mu_k\boldsymbol{\Psi}^2)+\boldsymbol{F}^{\nu}\cdot\Omega_1,\tag{9}\]
wo \(\Omega_1\) eine neue invariante Form des verminderten geraden Grades \(m_1=m-6\nu\) ist. Hierdurch ist die Basis für ein induktives Schlußverfahren gewonnen. Man hat, um zum Ziele zu kommen, nur noch zu berücksichtigen, daß \(\boldsymbol{F}\), abgesehen von einem konstanten Faktor, die einzige invariante Form sechsten Grades ist, was übrigens auch in der obigen Schlußweise schon enthalten ist.

Eine gewisse Kurve der Schar \Go{or-eq-694-6}{(6)} schneidet auf der Kurve \(\boldsymbol{F}=0\) die 180 sextaktischen Punkte der zweiten Art doppelt gezählt aus. Setzen wir den Faktor \(\boldsymbol{\Psi}\) hinzu, so schneidet die reduzible Kurve \(90^{\text{sten}}\) Grades:
\[\boldsymbol{\Psi}(\boldsymbol{\Phi}^5+\mu\boldsymbol{\Psi}^2)=0\tag{10}\]
alle 270 sextaktischen Punkte doppelt gezählt aus. Dies ist genau dasselbe Schnittsystem, das auch durch die Gleichung \(\boldsymbol{X}^2=0\) geliefert \NFolio{FR2}{284}wird. Wie soeben schließen wir, daß es eine endliche von 0 verschiedene Konstante \(a\) gibt, für welche die Form:
\[\boldsymbol{X}^2-a\boldsymbol{\Psi}(\boldsymbol{\Phi}^5+\mu\boldsymbol{\Psi}^2)\]
den Faktor \(\boldsymbol{F}\) gewinnt. Der andere Faktor vom Grade 84 ist unserem eben bewiesenen Satze zufolge eine rationale ganze Funktion von \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\) und \(\boldsymbol{\Psi}\). Es besteht somit der folgende Satz: \emph{Die vier Formen \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\), \(\boldsymbol{X}\) des vollen Systems sind durch eine algebraische Relation:}
\[\EqKey{or-eq-695-11}\boldsymbol{X}^2=a\boldsymbol{\Psi}(\boldsymbol{\Phi}^5+\mu\boldsymbol{\Psi}^2)+\boldsymbol{F}\cdot G(\boldsymbol{F}, \boldsymbol{\Phi}, \boldsymbol{\Psi})\tag{11}\]
\emph{aneinander gebunden, in der das Quadrat der Form \(\boldsymbol{X}\) als rationale ganze Funktion der drei anderen Formen \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\) dargestellt wird.} Wir kommen auf diese Relation unten zurück [vgl. \Go{or-eq-726-6}{(6)} \Go{or-f-FR2-297}{S. 297}].

\Head{\SecKey{2.3-s13}\HeadMark{2.3-h696}{§ 13. Neue Auswahl des Formensystems der Valentinergruppe}§ 13. Neue Auswahl des Formensystems der Valentinergruppe.}
An Stelle der Bezeichnung \(\boldsymbol{F}\) für die invariante Form sechsten Grades gebrauchen wir hinfort wieder die frühere \(F\). Die Produkte:
\[\Phi(x_1, x_2, x_3)=\prod_{k=1}^{6}\varphi_k,\quad \overline{\Phi}(x_1, x_2, x_3)=\prod_{k=1}^{6}\overline{\varphi}_k\tag{1}\]
sind bei dem Verhalten der Formen \(\varphi\) gegenüber den erzeugenden Substitutionen \(U\), \(V\), \(W\) (vgl. \Go{or-f-FR2-272}{S. 272} ff.) absolut invariante (reduzible) Formen zwölften Grades der Valentinergruppe. Von ihnen steht von vornherein fest, daß sie die Form \(F\) nicht als Faktor enthalten. Es ist demnach möglich, jede dieser Formen an Stelle der Form \(\boldsymbol{\Phi}\) zu benutzen, ohne daß die in \Go{or-2.3-s12}{§ 12} gezogenen Schlüsse Einbuße erfahren. Wir wollen uns weiterhin der sehr übersichtlich darstellbaren Form bedienen:
\[\EqKey{or-eq-697-2}\begin{aligned} \Phi&=\prod_{(3)}((\eta x_1^2-x_2^2-x_3^2)^2+12x_2^2x_3^2) \\ &=(\eta-4)(x_1^{12}+\cdots)+6(3\eta-8)(x_1^{10}x_2^2+\cdots)+3(18\eta+35)(x_1^8x_2^4+\cdots)+\cdots, \end{aligned}\tag{2}\]
wo sich das Produkt auf die drei Faktoren bezieht, die aus dem wirklich angegebenen durch zyklische Permutation der \(x_1\), \(x_2\), \(x_3\) herstellbar sind\Fn{Durch die in Klammern unter das Produktzeichen gesetzte Zahl ist hier und weiterhin die Anzahl der Faktoren des Produktes angegeben.}.

Aus \(\Phi\) und \(F\) können wir die Schar der invarianten Formen:
\[\EqKey{or-eq-698-3}\varkappa\Phi+\lambda F^2\tag{3}\]
zwölften Grades bilden. \emph{In dieser Schar \Go{or-eq-698-3}{(3)} ist jede absolut invariante Form zwölften Grades der Valentinergruppe enthalten.} Eine beliebige invariante Form \(\Omega\) dieses Grades ist nämlich, wenn sie \(\Phi\) oder \(F\) als Teiler hat, in der Gestalt \(\varkappa\Phi\) bzw. \(\lambda F^2\) darstellbar. Ist dies nicht der Fall, so bringe man die Kurve \(\Omega=0\) mit der Kurve sechsten Grades zum Schnitt. Man gelangt zu einem invarianten System von 72 Punkten \NFolio{FR2}{285}der Kurve \(F=0\), also zu den Wendepunkten, die auch von der Kurve \(\Phi=0\) ausgeschnitten werden. Man kann alsdann eine Konstante \(\varkappa\) so bestimmen, daß die Kurve \(\Omega-\varkappa\Phi=0\) in einem beliebigen von den Wendepunkten verschiedenen Punkte die Kurve \(F=0\) schneidet. Dann hat notwendig \((\Omega-\varkappa\Phi)\) den Faktor \(F\) und also die Gestalt \(\lambda F^{2}\), woraus der Satz hervorgeht.

Hiernach ist sowohl \(\overline{\Phi}\) als auch die in \Go{or-eq-691-2}{(2)} \Go{or-f-FR2-280}{S. 280} dargestellte Form \(\boldsymbol{\Phi}\) eine Form der Schar \Go{or-eq-698-3}{(3)}. So findet man z. B. leicht für die Form \(\boldsymbol{\Phi}\) die Darstellung:
\[\EqKey{or-eq-699-4}18\boldsymbol{\Phi}=-(\eta+7)\Phi+4(\eta+1)F^{2},\tag{4}\]
aus der übrigens die Tatsache, daß \(\boldsymbol{\Phi}\) teilerfremd gegen \(F\) ist, unmittelbar hervorgeht.

Reduzible invariante Formen \(30^{\text{sten}}\) Grades haben wir in den Produkten:
\[\EqKey{or-eq-700-5}\Psi(x_1, x_2, x_3)=\prod_{k=1}^{15}\psi_k,\quad \overline{\Psi}(x_1, x_2, x_3)=\prod_{k=1}^{15}\overline{\psi}_k\tag{5}\]
der Oktaederformen beider Systeme. Nach einem \Go{or-f-FR2-277}{S. 277} aufgestellten Satze können diese Formen gegenüber den Substitutionen der Valentinergruppe höchstens multiplikative dritte Einheitswurzeln annehmen. Da indessen die Valentinergruppe aus zwei Substitutionen \(S\) und \(T\) der Perioden 5 und 2 erzeugbar ist, bei denen die Formen \Go{or-eq-700-5}{(5)} komplexe dritte Einheitswurzeln nicht annehmen, \emph{so sind die Formen \(\Psi\), \(\overline{\Psi}\) absolut invariant.} Wir benutzen hinfort an Stelle der Form \(\boldsymbol{\Psi}\) die erste der Formen \Go{or-eq-700-5}{(5)}, für die wir aus \Go{or-eq-683-4}{(4)} \Go{or-f-FR2-277}{S. 277} die Darstellung ablesen:
\[\begin{gathered}\Psi=8\prod_{(3)}(\eta x_1^{2}+2x_2^{2}+2x_3^{2})\\ \cdot\prod_{(12)}\left(\tfrac{1}{2}(3\eta-4)x_1^{2}-\tfrac{1}{2}(\eta-4)(x_2^{2}+x_3^{2})+\eta i\sqrt{3}x_1(x_2+x_3)+3\eta x_2x_3\right),\end{gathered}\tag{6}\]
wobei die Indizes an den Produktzeichen denselben Sinn haben, wie in \Go{or-eq-697-2}{(2)}. Daß diese Form \(\Psi\) weder \(\Phi\) noch \(F\) als Faktor hat, ist einleuchtend. Die Form \(\boldsymbol{\Psi}\) ist in der Gestalt:
\[\boldsymbol{\Psi}=a\Psi+b\Phi^{2}F+c\Phi F^{3}+dF^{5}\]
darstellbar; die Koeffizienten fertig zu berechnen, ist nicht erforderlich.

Im Anschluß an \Go{or-eq-684-5}{(5)} und \Go{or-eq-684-6}{(6)} \Go{or-f-FR2-277}{S. 277} schreiben wir endlich die vierte Form des fortan zu benutzenden vollen Formensystems \(F\), \(\Phi\), \(\Psi\), \(X\) der Valentinergruppe in der Gestalt an:
\[\begin{gathered}X=x_1x_2x_3(x_2^{2}-x_3^{2})(x_3^{2}-x_1^{2})(x_1^{2}-x_2^{2})\cdot\prod_{(12)}(\theta x_1+x_2+x_3)\\ \cdot\prod_{(24)}\left(2x_1+(\overline{\eta}-\overline{\theta})x_2+(\overline{\eta}+\overline{\theta})x_3\right).\end{gathered}\tag{7}\] \NFolio{FR2}{286}wo sich die Produkte auf die 12 bzw. 24 Faktoren beziehen, die aus den angegebenen durch die Substitutionen der bevorzugten Oktaedergruppe hervorgehen.

Natürlich besteht auch zwischen den Formen des neuen Systems eine Relation der Gestalt:
\[\EqKey{or-eq-702-8}X^{2}=a\Psi(\Phi^{5}+\mu\Psi^{2})+F\cdot G(F, \Phi, \Psi),\tag{8}\]
wo \(G\) eine rationale ganze Funktion der \(F\), \(\Phi\), \(\Psi\) vom \(84^{\text{sten}}\) Grade in den \(x_1\), \(x_2\), \(x_3\) ist. Die rechte Seite dieser Gleichung wird später in nahe Beziehung zur Resolvente sechsten Grades des Formenproblems der Valentinergruppe treten (vgl. \Go{or-f-FR2-297}{S. 297}).

\Head{\SecKey{2.3-s14}\HeadMark{2.3-h703}{§ 14. Gebrauch der ikosaedrischen Koordinaten}§ 14. Gebrauch der ikosaedrischen Koordinaten.}
Wenngleich die bisher dargestellte Theorie der Valentinergruppe für die weiteren Entwicklungen eine ausreichende Grundlage liefern würde, so mögen doch hier noch einige ergänzende, auch an und für sich wertvolle Ausführungen über diese Gruppe folgen. Es soll zunächst gezeigt werden, wie man die Behandlung der Gruppe bei Gebrauch der schon \Go{or-f-FR2-263}{S. 263} eingeführten ikosaedrischen Koordinaten \(z_1\), \(z_2\), \(z_3\) begründen kann. Die invarianten Formen der aus den Substitutionen \(\mathbf{S}\) und \(\mathbf{T}\) (vgl. \Go{or-eq-654-1}{(1)} \Go{or-f-FR2-263}{S. 263}) zu erzeugenden ternären Ikosaedergruppe sind in anderen Bezeichnungen \Go{or-f-FR2-164}{S. 263}\Sic{81} gegeben. Die beiden niedersten Formen sind vom zweiten und sechsten Grade und haben in den \(z_1\), \(z_2\), \(z_3\) geschrieben die Gestalten:
\[\EqKey{or-eq-704-1}z_1z_3+z_2^{2},\quad z_1^{3}z_3^{3}-(z_1^{5}+z_3^{5})z_2-2z_1^{2}z_2^{2}z_3^{2}+8z_1z_2^{4}z_3.\tag{1}\]

Die irreduzible Form sechsten Grades der in ikosaedrischen Koordinaten \(z_1\), \(z_2\), \(z_3\) geschriebenen Valentinergruppe muß, da diese Gruppe die aus \(\mathbf{S}\) und \(\mathbf{T}\) erzeugte Ikosaedergruppe \(\mathfrak{G}_{60}\) enthält, darstellbar sein als Summe der zweiten Form \Go{or-eq-704-1}{(1)} und der mit einer noch zu bestimmenden Konstanten \(a\) multiplizierten dritten Potenz der ersten Form \Go{or-eq-704-1}{(1)}, also in der Gestalt:
\[\EqKey{or-eq-705-2}(1+a)z_1^{3}z_3^{3}-(z_1^{5}+z_3^{5})z_2+(3a-2)z_1^{2}z_2^{2}z_3^{2}+(3a+8)z_1z_2^{4}z_3+az_2^{6}.\tag{2}\]
Es gibt in der Valentinergruppe eine zweite mit der ersten \(\mathfrak{G}_{60}\) nicht konjugierte Ikosaeder-\(\mathfrak{G}_{60}'\), die mit der ersten den aus \(\mathbf{S}\) zu erzeugenden zyklischen Teiler \(\mathfrak{G}_{5}\) gemein hat. Legen wir die zweite \(\mathfrak{G}_{60}'\) in ihrer ternären Gestalt mit den zugehörigen Koordinaten \(z_1'\), \(z_2'\), \(z_3'\) zugrunde, so kommen ihr die in den \(z_1'\), \(z_2'\), \(z_3'\) geschriebenen Formen zu und die Invariante sechsten Grades \Go{or-eq-705-2}{(2)} der Valentinergruppe hat dann, vielleicht abgesehen von einem konstanten Faktor, notwendig die Gestalt:
\[\EqKey{or-eq-705-3}\begin{gathered}(1+a')z_1'^{3}z_2'^{3}\Sic{82}-(z_1'^{5}+z_3'^{5})z_2'+(3a'-2)z_1'^{2}z_2'^{2}z_3'^{2}\\ +(3a'+8)z_1'z_2'^{4}z_3'+a'z_2'^{6}.\end{gathered}\tag{3}\] \NFolio{FR2}{287}Das Koordinatendreieck ist beiden Systemen gemeinschaftlich; denn es ist das Poldreieck der Substitution \(\mathbf{S}\). Es gibt demnach eine Substitution:
\[\EqKey{or-eq-705-4}z_1'=\alpha z_1,\quad z_2'=\beta z_2,\quad z_3'=\gamma z_3,\tag{4}\]
die die Form \Go{or-eq-705-3}{(3)} in die mit einer Konstanten \(b\) multiplizierte Form \Go{or-eq-705-2}{(2)} überführt. Dies aber trifft stets und nur dann zu, wenn die folgenden sechs Gleichungen gelten:
\[\EqKey{or-eq-705-5}\left\{\begin{aligned}(1+a')\alpha^{3}\gamma^{3}&=b(1+a),\\ \alpha^{5}\beta=\gamma^{5}\beta&=b,\\ (3a'-2)\alpha^{2}\beta^{2}\gamma^{2}&=b(3a-2),\\ (3a'+8)\alpha\beta^{4}\gamma&=b(3a+8),\\ a'\beta^{6}&=ba.\end{aligned}\right.\tag{5}\]
Aus diesen Gleichungen sind die \(a\), \(a'\), \(b\), \(\alpha\), \(\beta\), \(\gamma\) zu berechnen.

Keine der Konstanten \(a\), \(a'\) verschwindet, d. h. die zweite Form \Go{or-eq-704-1}{(1)} ist nicht bereits eine Form der Valentinergruppe\Fn{Man bestätigt dies aus \Go{or-eq-705-5}{(5)} leicht. Wäre eine der Zahlen \(a\), \(a'\) gleich 0, so würde auch die andere verschwinden, da weder \(\beta\) noch \(b\) verschwinden. Aus \Go{or-eq-705-5}{(5)} bestimmt sich dann die Substitution \Go{or-eq-705-4}{(4)} leicht als eine Potenz von \(\mathbf{S}\).}. Die Elimination von \(b\) führt zu den Gleichungen:
\[\EqKey{or-eq-706-6}\left\{\begin{aligned}a(a'+1)\alpha^{3}\gamma^{3}&=\beta^{6}a'(a+1),\\ a(3a'-2)\alpha^{2}\gamma^{2}&=\beta^{4}a'(3a-2),\\ a(3a'+8)\alpha\gamma&=\beta^{2}a'(3a+8),\\ a\alpha^{5}=a\gamma^{5}&=a'\beta^{5}.\end{aligned}\right.\tag{6}\]
Bezeichnet man die Zahl \(\alpha\gamma\cdot\beta^{-2}\) abkürzend durch \(\delta\), so schreiben sich die ersten drei Gleichungen \Go{or-eq-706-6}{(6)} so:
\[\EqKey{or-eq-706-7}\left\{\begin{aligned}aa'(\delta^{3}-1)+a\delta^{3}-a'&=0,\\ 3aa'(\delta^{2}-1)-2a\delta^{2}+2a'&=0,\\ 3aa'(\delta-1)+8a\delta-8a'&=0,\end{aligned}\right.\tag{7}\]
woraus wegen Nichtverschwindens von \(a\), \(a'\), \(aa'\) für \(\delta\) die Gleichung:
\[\begin{vmatrix}\delta^{3}-1, & \delta^{3}, & -1\\ 3(\delta^{2}-1), & -2\delta^{2}, & 2\\ 3(\delta-1), & 8\delta, & -8\end{vmatrix}=0\]
folgt, die entwickelt die Gestalt annimmt:
\[10\delta(\delta-1)^{2}(4\delta^{2}+7\delta+4)=0.\tag{8}\]
Da \(\alpha\), \(\beta\), \(\gamma\) nicht verschwinden, so ist auch \(\delta\) von 0 verschieden. Auch die Lösung \(\delta=1\) ist unbrauchbar. Da wir nämlich das Auftreten eines Faktors \(b\) bei Ausübung der Substitution \Go{or-eq-705-4}{(4)} vorsahen, dürfen wir einen der Koeffizienten \(\alpha\), \(\beta\), \(\gamma\) frei wählen und setzen etwa \(\beta=1\). Da \NFolio{FR2}{288}für \(\delta=1\) aus \Go{or-eq-706-7}{(7)} die Gleichheit \(a'=a\) folgt, so ergibt sich aus \Go{or-eq-706-6}{(6)} und \(\delta=1\):
\[\alpha^{5}=1,\quad \gamma^{5}=1,\quad \alpha\gamma=1,\quad \alpha=\varepsilon^{\nu},\quad \gamma=\varepsilon^{-\nu},\]
so daß die Substitution \Go{or-eq-705-4}{(4)} wieder eine Potenz von \(\mathbf{S}\) sein würde. Es bleiben demnach für \(\delta\) nur noch die beiden Wurzeln der quadratischen Gleichung:
\[4\delta^{2}+7\delta+4=0.\tag{9}\]
Es mußten sich 2 Werte \(\delta\) ergeben, da oben unentschieden blieb, welche unter den beiden \(\mathbf{S}\) enthaltenden Ikosaedergruppen die vorangestellte Gruppe \(\mathfrak{G}_{60}\) sein sollte. Wir entscheiden hierüber, indem wir die Lösung:
\[\delta=\frac{-7+i\sqrt{15}}{8}=\frac{1}{4}\overline{\eta}^{2}\tag{10}\]
auswählen. Die Auflösung der drei linearen Gleichungen \Go{or-eq-706-7}{(7)} für \(aa'\), \(a\), \(a'\) liefert weiter:
\[aa':a:a'=8\delta:3(4\delta+5):3\delta(5\delta+4),\]
woraus man folgert:
\[a=\frac{8}{3(5\delta+4)}=\frac{5\eta-4}{9},\quad a'=\frac{8\delta}{3(4\delta+5)}=\frac{5\overline{\eta}-4}{9}.\tag{11}\]

Wie schon bemerkt, können wir \(\beta\) willkürlich wählen. Wir erklären \(\beta\) durch die erste der folgenden Gleichungen, worauf sich die weiteren leicht ergeben:
\[\EqKey{or-eq-707-12}\beta=-\tfrac{1}{2}\eta,\quad \alpha\gamma=\beta^{2}\delta=\tfrac{1}{4}\eta^{2}\cdot\tfrac{1}{4}\overline{\eta}^{2}=1.\tag{12}\]
Mit Benutzung des Wertes \(a'\) folgt weiter:
\[a'\beta^{5}=-\frac{5\overline{\eta}-4}{9}\cdot\frac{5\eta+28}{32}=\frac{5\eta-4}{9}=a,\]
so daß aus den letzten Gleichungen \Go{or-eq-706-6}{(6)} und \Go{or-eq-707-12}{(12)} sich:
\[\alpha^{5}=1,\quad \gamma^{5}=1,\quad \alpha\gamma=1,\quad \alpha=\varepsilon^{\nu},\quad \gamma=\varepsilon^{-\nu}\tag{13}\]
ergibt. Die Substitution \Go{or-eq-705-4}{(4)} bleibt für unseren Zweck brauchbar, wenn wir sie noch mit \(\mathbf{S}^{-\nu}\) multiplizieren. Es läuft dies darauf hinaus, daß wir \(\alpha=1\), \(\gamma=1\) setzen dürfen. Damit haben wir den Satz gewonnen: \emph{Mittels der beiden ikosaedrischen Koordinatensystemen\Sic{83} \(z_1\), \(z_2\), \(z_3\) und \(z_1'\), \(z_2'\), \(z_3'\) haben wir die invariante Form sechsten Grades der Valentinergruppe in den Gestalten:}
\[\EqKey{or-eq-707-14}\left\{\begin{aligned}F(z_1, z_2, z_3)&=5(\eta+1)z_1^{3}z_3^{3}-9(z_1^{5}+z_3^{5})z_2\\ &\quad+15(\eta-2)z_1^{2}z_2^{2}z_3^{2}+15(\eta+4)z_1z_2^{4}z_3+(5\eta-4)z_2^{6},\\ F'(z_1', z_2', z_3')&=5(\overline{\eta}+1)z_1'^{3}z_3'^{3}-9(z_1+z_2'^{5}\Sic{84})z_2'\\ &\quad+15(\overline{\eta}-2)z_1'^{2}z_2'^{2}z_3'^{2}+15(\overline{\eta}+4)z_1'z_2'^{4}z_3'+(5\overline{\eta}-4)z_2'^{6}\end{aligned}\right.\tag{14}\] \NFolio{FR2}{289}\emph{anzusetzen; beide Koordinatensysteme hängen durch die Transformation:}
\[z_1'=z_1,\quad z_2'=-\tfrac{1}{2}\eta z_2,\quad z_3'=z_3\tag{15}\]
\emph{zusammen, die für die Formen} \Go{or-eq-707-14}{(14)} \emph{die Relation:}
\[F'(z_1', z_2', z_3')=-\tfrac{1}{2}\eta F(z_1, z_2, z_3)\tag{16}\]
\emph{nach sich zieht.}

Da die Koeffizienten in den beiden Formen \Go{or-eq-707-14}{(14)} konjugiert komplex sind, so können wir die Kurve sechsten Grades \(F(z_1, z_2, z_3)=0\) auch durch die Gleichung \(F'(\overline{z}_1, \overline{z}_2, \overline{z}_3)=0\) geben, unter \(\overline{z}\) den zu \(z\) konjugiert komplexen Wert verstanden. Die linke Seite der letzten Gleichung transformiert sich durch die Substitution:
\[\EqKey{or-eq-708-17}\overline{z}_1=z_1',\quad \overline{z}_2=-\tfrac{1}{2}\eta z_2',\quad \overline{z}_3=z_3',\tag{17}\]
die wir auch:
\[\EqKey{or-eq-708-18}z_1'=\overline{z}_1,\quad z_2'=-\tfrac{1}{2}\overline{\eta}\,\overline{z}_2,\quad z_3'=\overline{z}_3\tag{18}\]
schreiben können, bis auf den Faktor \(-\tfrac{1}{2}\eta\) wieder in die linke Seite der Gleichung \(F(z_1, z_2, z_3)=0\). \emph{In} \Go{or-eq-708-17}{(17)} \emph{oder} \Go{or-eq-708-18}{(18)} \emph{haben wir somit eine „Spiegelung“ wiedergewonnen, die die Kurve sechsten Grades in sich überführt und die beiden Ikosaedergruppen \(\mathfrak{G}_{60}\) und \(\mathfrak{G}_{60}'\) ineinander transformiert.}

Man kann übrigens ein \emph{symmetrisches} ikosaedrisches Koordinatensystem dadurch erklären, daß man neue Koordinaten \(x\), \(y\), \(z\) durch die Transformation:
\[x=-i\sqrt{3}z_1,\quad y=\theta z_2,\quad z=-i\sqrt{3}z_3\tag{19}\]
einführt. Die Spiegelung \Go{or-eq-708-17}{(17)} stellt sich dann nämlich einfach in der Gestalt:
\[x'=-\overline{x},\quad y'=-\overline{y},\quad z'=-\overline{z}\tag{20}\]
dar, woraus hervorgeht, daß die Form \(F\) in den \(x\), \(y\), \(z\) reelle Koeffizienten haben muß. \emph{In der Tat geht die mit dem konstanten Faktor \(9(\eta-2)\) multiplizierte Form \(F\), auf die symmetrischen Ikosaederkoordinaten \(x\), \(y\), \(z\) umgerechnet, in die Form sechsten Grades:}
\[10x^{3}z^{3}-9(x^{5}+z^{5})y-45x^{2}y^{2}z^{2}-135xy^{4}z+27y^{6}\tag{21}\]
\emph{mit reellen rationalen ganzen Koeffizienten über.} Wir haben hier also ein Seitenstück zu den Wendedreieckskoordinaten bei der Kleinschen Gruppe, in denen die Form vierten Grades der \(\mathfrak{G}_{168}\) gleichfalls reelle ganzzahlige Koeffizienten hat. Dafür erfordert die Darstellung der Valentinergruppe in den ikosaedrischen Koordinaten noch die Adjunktion der fünften Einheitswurzel \(\varepsilon\).

\Head{\SecKey{2.3-s15}\HeadMark{2.3-h710}{§ 15. Gebrauch der kanonischen Koordinaten}§ 15. Gebrauch der kanonischen Koordinaten.}
Hatten wir soeben die ikosaedrischen Koordinaten zu einem neuen Wege benutzt, die Valentinergruppe und ihre Invariante sechsten Grades zu gewinnen, so gibt es einen nicht minder interessanten, zum gleichen \NFolio{FR2}{290}Ziele führenden Weg, der an die konjugierten Teiler \(\mathfrak{G}_{36}\) der Kollineationsgruppe \(\mathfrak{G}_{360}\) anknüpft. Jeder dieser Teiler \(\mathfrak{G}_{36}\) enthielt einen kommutativen Normalteiler \(\mathfrak{G}_{9}\), der aus vier zyklischen \(\mathfrak{G}_{3}\) (je zweien aus den beiden Systemen konjugierter \(\mathfrak{G}_{3}\)) zusammengesetzt war.

Mit der \(\mathfrak{G}_{36}\) gewinnen wir Anschluß an die bekannte Theorie \emph{des syzygetischen Büschels von Kurven dritten Grades}\Fn{Vgl. z. B. „Enzyklop. der math. Wiss.“ Bd. 3, Teil 2, S. 493. Im ersten Kapitel des nächsten Abschnitts kommen wir auf das fragliche Büschel ausführlicher zurück.} und der Hesseschen Kollineationsgruppe \(\mathfrak{G}_{216}\), die dieses Büschel und seine neun Grundpunkte (die Wendepunkte der Kurven des Büschels) in sich transformiert. Die einzelne Kurve ist dabei gegenüber einer \(\mathfrak{G}_{18}\) invariant und eine von 12 konjugierten Kurven, die gegenüber der \(\mathfrak{G}_{216}\) die Permutationen einer Tetraedergruppe bilden. Vier Kurven des Büschels zerfallen in die vier Wendedreiseite, und vier Kurven sind äquianharmonisch; sie entsprechen den vier Ecken und den vier Seitenmitten des Tetraeders. Sechs Kurven des Büschels sind harmonisch; diese entsprechen den sechs Kantenmitten des Tetraeders. Die einzelne harmonische Kurve des Büschels geht gerade durch eine Kollineations-\(\mathfrak{G}_{36}\) der in der Valentinergruppe auftretenden Art in sich über und ist innerhalb der Hesseschen Gruppe eine von sechs konjugierten\Fn{Innerhalb der Valentiner-\(\mathfrak{G}_{360}\), die mit der Hesseschen Gruppe den Durchschnitt \(\mathfrak{G}_{36}\) bildet, ist die harmonische Kurve natürlich eine von zehn konjugierten.}.

Diese Angaben sind hier nur beiläufig gemacht. Will man sie etwa bei Gebrauch der oktaedrischen Koordinaten bestätigen, so gehe man von der \(\mathfrak{G}_{36}\) aus, die aus den beiden ersten der nachfolgenden Substitutionen:
\[\left\{\begin{gathered}U=\begin{pmatrix}0, & 1, & 0\\ 0, & 0, & 1\\ 1, & 0, & 0\end{pmatrix},\quad W=\begin{pmatrix}\tfrac{1}{2}, & \tfrac{1}{2}\theta, & -\tfrac{1}{2},\\ -\tfrac{1}{2}\overline{\theta}, & 0, & -\tfrac{1}{2}\overline{\theta}\\ -\tfrac{1}{2}, & \tfrac{1}{2}\theta, & \tfrac{1}{2}\end{pmatrix},\\ U'=\begin{pmatrix}\frac{1}{2}, & \frac{1+\sqrt{5}}{4}\varrho^{2}, & \frac{1-\sqrt{5}}{4}\varrho\\[7pt] \frac{1-\sqrt{5}}{4}\varrho^{2}, & \frac{1}{2}\varrho, & \frac{1+\sqrt{5}}{4}\\[7pt] \frac{1+\sqrt{5}}{4}\varrho, & \frac{1-\sqrt{5}}{4} & \frac{1}{2}\varrho^{2}\end{pmatrix}\end{gathered}\right.\tag{1}\]
erzeugbar ist. Die erste und dritte Substitution sind von der Periode 3 und vertauschbar. Die zweite Substitution ist von der Periode 4, und es gilt:
\[W\cdot U\cdot W^{-1}=U',\quad W\cdot U'\cdot W^{-1}=U^{-1}.\]
Also ist \(W\) im Normalisator der aus den Substitutionen \(U^{\alpha}\cdot U'^{\beta}\) bestehenden kommutativen \(\mathfrak{G}_{9}\) enthalten, so daß durch Zusatz von \(W\) zur \(\mathfrak{G}_{9}\) \NFolio{FR2}{291}der Teiler \(\mathfrak{G}_{36}\) erzeugt wird. Die Poldreiecke von \(U\) und \(U'\) werden durch Nullsetzen der beiden zerlegbaren kubischen Formen:
\[\left\{\begin{aligned}\Delta_1&=x_1^{3}+x_2^{3}+x_3^{3}-3x_1x_2x_3,\\ \Delta_2&=-\eta(x_1^{3}+x_2^{3}+x_3^{3})-3(x_1^{2}x_2+x_1^{2}x_3+x_2^{2}x_1+\cdots+x_3^{2}x_2)\\ &\quad+6x_1x_2x_3\end{aligned}\right.\tag{2}\]
dargestellt, aus denen die Gleichung des syzygetischen Büschels in der Gestalt:
\[\varkappa\Delta_1+\lambda\Delta_2=0\tag{3}\]
hervorgeht. Ohne besonderen Aufwand von Rechnung stellt man die beiden letzten Wendedreiseite des Büschels und damit die Poldreiecke der Substitutionen \(U\cdot U'\) und \(U^{2}\cdot U'\) durch Nullsetzen der Formen
\[\left\{\begin{aligned}\Delta_3&=-\left(2+(1-\sqrt{5})\varrho\right)\Delta_1-\Delta_2,\\ \Delta_4&=-\left(2+(1+\sqrt{5})\varrho^{2}\right)\Delta_1-\Delta_2\end{aligned}\right.\tag{4}\]
dar. Wir verfolgen dies nicht weiter, wollen vielmehr aus den gegebenen Darlegungen einen neuen Ansatz zur Gewinnung der Valentinergruppe und ihrer invarianten Form sechsten Grades herleiten.

Zur Darstellung der 18 Kollineationen, die jede ebene Kurve dritten Grades in sich zuläßt, benutzt \Sp{Klein}\Fn{Vgl. alles Nähere in „Ges. Abh.“ III, S. 217 oder „Modulfunkt.“ II, 246} ein „kanonisches Koordinatensystem“ \(z_1\), \(z_2\), \(z_3\), in dem die Kurve die Gleichung gewinnt:
\[z_1^{2}z_3-4z_2^{3}+g_2z_2z_3^{2}+g_3z_3^{3}=0,\tag{5}\]
wo \(g_2\) und \(g_3\) bis auf numerische Faktoren die beiden Aronholdschen Invarianten sind, die in den Koeffizienten der ursprünglich beliebig angesetzten ternären kubischen Form vom vierten und sechsten Grade sind. Liegt insbesondere der \emph{harmonische} Fall vor, so ist \(g_3=0\), so daß die Kurve dritten Grades durch:
\[\EqKey{or-eq-714-6}z_1^{2}z_3-4z_2^{3}+g_2z_2z_3^{2}=0\tag{6}\]
gegeben ist. Ohne Änderung des Koordinatendreiecks führen wir zur Vereinfachung der Formeln noch die Transformation aus:
\[z_1=y_3\sqrt{2i\sqrt{3}g_2\sqrt{g_2}},\quad z_2=y_1\sqrt{g_2},\quad z_3=y_2 2i\sqrt{3}\tag{7}\]
und behalten auch für die \(y\) den Namen der „kanonischen Koordinaten“ bei. Die Gleichung \Go{or-eq-714-6}{(6)} geht bei Fortlassung eines konstanten Faktors, der allen Gliedern gemeinsam ist, über in:
\[\EqKey{or-eq-714-8}y_1^{3}+3y_1y_2^{2}+3y_2y_3^{2}=0.\tag{8}\]

Wir werden unten einen sehr einfachen Übergang von der hier links stehenden ternären Form:
\[\EqKey{or-eq-715-9}f=y_1^{3}+3y_1y_2^{2}+3y_2y_3^{2}\tag{9}\] \NFolio{FR2}{292}zur invarianten Form sechsten Grades der Valentinergruppe entwickeln. Im übrigen ist der Grund dafür, daß wir diese Methode zur Herstellung der Valentinergruppe hier nur beiläufig behandeln, in dem Umstande zu suchen, daß bereits die Aufstellung der ganzen \(\mathfrak{G}_{36}\) der Kollineationen der Kurve \Go{or-eq-714-8}{(8)} in sich die Adjunktion neuer und umständlicher numerischer Irrationalitäten nötig macht. Legt man als Koordinatendreieck eines der vier Wendedreiseite zugrunde, so nimmt die Kurvengleichung die bekannte Hessesche Gestalt an, und dann allerdings ist die Kollineations-\(\mathfrak{G}_{18}\) außerordentlich einfach darstellbar\Fn{Vgl. darüber das in „Modulfunkt.“ II, 251 ff., sowie unter\Sic{85} \Go{or-f-FR2-335}{S. 335} ff.}. Nun ist die durch 216 geteilte Hessesche Form \(h\) von \(f\) gegeben durch:
\[h=y_1^{2}y_2-y_1y_3^{2}-y_2^{3},\tag{10}\]
so daß das syzygetische Büschel durch:
\[\EqKey{or-eq-715-11}\varkappa f+\lambda h=\varkappa(y_1^{3}+3y_1y_2^{2}+3y_2y_3^{2})+\lambda(y_1^{2}y_2-y_1y_3^{2}-y_2^{3})=0\tag{11}\]
dargestellt ist. Die vier in die Wendedreiseite zerfallenden Kurven \Go{or-eq-715-11}{(11)} bestimmt man leicht durch die Forderung, daß die linke Seite von \Go{or-eq-715-11}{(11)} einen Linearfaktor \((y_1-\mu y_2)\) haben soll. Man gewinnt für \(\mu\) eine biquadratische Gleichung, die die vier durch den Wendepunkt \((0, 0, 1)\) hindurchlaufenden Wendelinien liefert. Wir wählen eine Wurzel \(\mu\) und erhalten ein Wendedreieck, dessen Seiten durch:
\[\EqKey{or-eq-715-12}\left\{\begin{gathered}\sqrt{3+2\sqrt{3}}\,y_1-\sqrt{3}y_2=0,\\ \sqrt[4]{-3+2\sqrt{3}}\,y_1+\sqrt[4]{3}\sqrt[4]{3+2\sqrt{3}}\,y_2\pm\sqrt{3}y_3=0\end{gathered}\right.\tag{12}\]
gegeben sind. In der Tat findet man durch Multiplikation dieser drei Gleichungen die sich dem Ansatze \Go{or-eq-715-11}{(11)} einordnende Gleichung:
\[\sqrt{3}(y_1^{3}+3y_1y_2^{2}+3y_2y_3^{2})+3\sqrt{3+2\sqrt{3}}(y_1^{2}y_2-y_1y_3^{2}-y_2^{3})=0.\]
Die mit geeigneten Konstanten multiplizierten linken Seiten der Gleichungen \Go{or-eq-715-12}{(12)} sind als neue Koordinaten einzuführen, um zur Hesseschen Gleichungsform der Kurve dritten Grades zu gelangen. Wie man sieht, sind für die wirkliche Aufstellung der \(\mathfrak{G}_{18}\) neue Irrationalitäten zu adjungieren.

Bei dieser Sachlage beschränken wir die weitere Entwicklung auf die Herleitung der invarianten Form sechsten Grades der Valentinergruppe. Die zunächst mit beliebigen Koeffizienten angesetzte ternäre kubische Form \(f\) hat eine Schar von Kovarianten sechsten Grades in den Variablen, und achten Grades in den Koeffizienten. Ist \(h\) die Hessesche Form und bezeichnet man mit \(g\) die mit den partiellen ersten \NFolio{FR2}{293}Ableitungen von \(h\) geränderte Hessesche Determinante der gegebenen Grundform \(f\):
\[g=\begin{vmatrix}\frac{\partial^{2}f}{\partial y_1^{2}}, & \frac{\partial^{2}f}{\partial y_1\partial y_2}, & \frac{\partial^{2}f}{\partial y_1\partial y_3}, & \frac{\partial h}{\partial y_1}\\[7pt] \frac{\partial^{2}f}{\partial y_2\partial y_1}, & \frac{\partial^{2}f}{\partial y_2^{2}}, & \frac{\partial^{2}f}{\partial y_2\partial y_3}, & \frac{\partial h}{\partial y_2}\\[7pt] \frac{\partial^{2}f}{\partial y_3\partial y_1}, & \frac{\partial^{2}f}{\partial y_3\partial y_2}, & \frac{\partial^{2}f}{\partial y_3^{2}}, & \frac{\partial h}{\partial y_3}\\[7pt] \frac{\partial h}{\partial g_1}\Sic{86}, & \frac{\partial h}{\partial y_2}, & \frac{\partial h}{\partial y_3}, & 0\end{vmatrix},\tag{13}\]
so haben wir in \(g\) eine erste Kovariante der genannten Grade. Die Schar der Kovarianten ergibt sich bei Heranziehung der Aronholdschen Invariante \(S\) vierten Grades (in den Koeffizienten) in der Gestalt:
\[\EqKey{or-eq-716-14}\varkappa g+\lambda Sfh.\tag{14}\]

Im Falle unserer Form \Go{or-eq-715-9}{(9)} mit numerischen Koeffizienten kommt die gleichfalls numerische Invariante \(S\) nicht weiter in Betracht. Die Form \(g\) ist abgesehen von einem konstanten Faktor gegeben durch:
\[\left\{\begin{aligned}g&=y_3^{6}-9y_3^{4}y_1y_2-y_3^{2}(8y_1^{4}-30y_1^{2}y_2^{2}-6y_2^{4})\\ &\quad-y_1y_2(y_1^{4}-6y_1^{2}y_2^{2}+21y_2^{4})\end{aligned}\right.\tag{15}\]
Für die in der Schar \Go{or-eq-716-14}{(14)} enthaltene „irreduzible“ Form sechsten Grades \(F\) der Valentinergruppe darf \(\varkappa=1\) gesetzt werden. Schreibt man \(\lambda S=-\mu\), so ergibt sich der nur noch eine unbekannte Größe \(\mu\) enthaltende Ansatz:
\[\left\{\begin{aligned}F&=y_3^{6}+(3\mu-9)y_3^{4}y_1y_2+30y_3^{2}y_1^{2}y_2^{2}-(2\mu-6)y_1^{3}y_2^{3}\\ &+y_3^{2}\left((\mu-8)y_1^{4}+(3\mu+6)y_2^{4}\right)-y_1y_2\left((\mu+1)y_1^{4}-(3\mu-21)y_2^{4}\right).\end{aligned}\right.\tag{16}\]

Zur Bestimmung von \(\mu\) beachte man, daß in der \(\mathfrak{G}_{36}\) die Substitution der Periode 4 enthalten ist:
\[\EqKey{or-eq-718-17}y_1'=iy_1,\quad y_2'=-iy_2,\quad y_3'=y_3.\tag{17}\]
Die aus ihr zu erzeugende zyklische \(\mathfrak{G}_{4}\) hat innerhalb der \(\mathfrak{G}_{36}\) nur sich selbst zum Normalisator. Dagegen hat sie innerhalb der Valentinergruppe eine Dieder-\(\mathfrak{G}_{8}\) zum Normalisator, in dem noch vier Substitutionen der Periode 2 vorkommen, die die Substitution \Go{or-eq-718-17}{(17)} in ihre inverse transformieren. Sie werden also die Ecke \((0, 0, 1)\) des Koordinatendreiecks in sich transformieren und die beiden anderen Ecken austauschen, so daß sie bei unimodularer Schreibweise die Gestalt:
\[y_1'=\alpha y_2,\quad y_2'=\alpha^{-1}y_1,\quad y_3'=y_3\tag{18}\] \NFolio{FR2}{294}haben. Gegenüber dieser Substitution müssen somit die beiden biquadratischen Formen:
\[(\mu-8)y_1^{4}+3(\mu+2)y_2^{4},\quad (\mu+1)y_1^{4}-3(\mu-7)y_2^{4}\tag{19}\]
absolut invariant sein. Daraus ergeben sich die beiden Gleichungen:
\[\EqKey{or-eq-718-20}(\mu-8)\alpha^{4}=3(\mu+2),\quad (\mu+1)\alpha^{4}+3(\mu-7)=0.\tag{20}\]
Durch Elimination von \(\alpha\) erhält man für \(\mu\) die quadratische Gleichung:
\[(\mu+1)(\mu+2)+(\mu-7)(\mu-8)=0\]
mit den beiden Lösungen:
\[\EqKey{or-eq-718-21}\mu=3\pm 2i\sqrt{5}.\tag{21}\]
Man kann hiernach das kanonische Koordinatensystem in zwei wesentlich verschiedenen Arten auswählen. Wir bevorzugen das obere Zeichen in \Go{or-eq-718-21}{(21)} und bestimmen einen der vier zugehörigen Werte \(\alpha\) aus \Go{or-eq-718-20}{(20)}:
\[\mu=3+2i\sqrt{3}\Sic{87},\quad \alpha=\frac{\sqrt{2-i\sqrt{5}}}{\sqrt[4]{3}}.\tag{22}\]
Es besteht hiernach der Satz: \emph{Bei Gebrauch der kanonischen Koordinaten stellt sich die invariante Form sechsten Grades der Valentinergruppe in der Gestalt dar:}
\[\left\{\begin{aligned}F&=y_3^{6}+6i\sqrt{5}y_1y_2y_3^{4}+30y_1^{2}y_2^{2}y_3^{2}-4i\sqrt{5}y_1^{3}y_2^{3}\\ &\quad+\left((-5+2i\sqrt{5})y_1^{4}+3(5+2i\sqrt{5})y_2^{4}\right)y_3^{2}\\ &\quad-y_1y_2\left((4+2i\sqrt{5})y_1^{4}+3(4-2i\sqrt{5})y_2^{4}\right),\end{aligned}\right.\tag{23}\]
\emph{und die Valentinergruppe selbst geht aus der Kollineationsgruppe \(\mathfrak{G}_{36}\) durch Zusatz der Substitution der Periode \(2\) hervor:}
\[y_1'=\frac{\sqrt{2-i\sqrt{5}}}{\sqrt[4]{3}}y_2,\quad y_2'=\frac{\sqrt{2+i\sqrt{5}}}{\sqrt{3\sqrt{3}}}y_1,\quad y_3'=y_3.\]

Wegen weiterer Ausführungen über die Valentinergruppe sei auf die \Go{or-f-FR2-279}{S. 279} genannte Arbeit von \Sp{Wiman}, auf die Darstellung des \Sp{Verfassers} in „Autom. Funkt.“ II, 617 ff., sowie namentlich auf die \Go{or-f-FR2-273}{S. 273} namhaft gemachten Untersuchungen von \Sp{Gerbaldi} verwiesen.

\selectlanguage{german}\frenchspacing
\UnitStart{2.4}{PART TWO, CHAPTER 4}{2.4. Formenproblem der Valentinergruppe und allgemeine Gleichung sechsten Grades}
\Source{Braunschweig: Vieweg, 1926, pp.~295--329}
\PaperTitle{\NFolio{FR2}{295}Viertes Kapitel.\NL Formenproblem der Valentinergruppe und allgemeine Gleichung sechsten Grades.}
\Head{\SecKey{2.4-s1}\HeadMark{2.4-h720}{§ 1. Formenproblem der Valentinergruppe und Resolvente sechsten Grades}§ 1. Formenproblem der Valentinergruppe und Resolvente sechsten Grades.}
Der Ansatz des Formenproblems der Valentinergruppe hat in üblicher Weise zu geschehen: \emph{Es seien etwa für die Formen \(F\), \(\Phi\), \(\Psi\), \(X\) vier die Relation} \Go{or-eq-702-8}{(8)} \Go{or-f-FR2-286}{S. 286} \emph{befriedigende Werte vorgeschrieben, zu berechnen sind entweder die zugehörigen Werte \(x_1\), \(x_2\), \(x_3\) selbst oder auch nur ihre Verhältnisse \(x_1:x_2:x_3\).} Das erste Problem hat 1080 Lösungen, die sich in einer unter ihnen durch die Substitutionen der Valentinergruppe \(\mathfrak{G}_{1080}\) darstellen. Das zweite Problem läuft darauf hinaus, einen zu den gegebenen Werten \(F\), \(\Phi\), \(\Psi\), \(X\) gehörenden Punkt \((x_1, x_2, x_3)\) in der Koordinatenebene der \(x\) zu bestimmen. Dieses Problem hat 360 Lösungen, wobei alle 360 Punkte aus einem unter ihnen durch die Kollineationen der Valentinergruppe \(\mathfrak{G}_{360}\) hervorgehen. Ist dieses Problem gelöst, so erfordert die Lösung des umfassenderen Problems nur noch das Ausziehen einer Kubikwurzel.

Die niedersten Resolventen des formulierten Problems sind erstlich \emph{zwei Resolventen sechsten Grades}, die zu den beiden Systemen von je sechs konjugierten Ikosaedergruppen gehören. Hieran reiht sich \emph{eine Resolvente zehnten Grades}, die zu den zehn konjugierten Teilern \(\mathfrak{G}_{36}\) gehört. Endlich folgen \emph{zwei Resolventen \(15^{\text{ten}}\) Grades}, die von den beiden Systemen der Oktaedergruppen geliefert werden. Über alle diese Resolventen hat \Sp{Gerbaldi} höchst ausgedehnte Rechnungen angestellt. Es gelingt ihm, die Resolventen sechsten und zehnten Grades in fertiger Gestalt anzugeben (in den §§ 44 und 55 seiner Abhandlungen). Der Fall \(F=0\) erwies sich funktionentheoretisch zugänglich und ist ausführlich und erschöpfend vom \Sp{Verfasser} untersucht und in „Autom. Funkt.“ II, 553 ff. dargestellt. \emph{Es handelt sich um die Transformation dritten Grades derjenigen automorphen Funktionen, die zur Grenzkreisgruppe der Signatur} \((0,\penalty300  3; 2,\penalty300  4,\penalty300  5)\) \emph{gehören.} Diese Gruppe war es, die uns oben (\Go{or-f-FR2-241}{S. 241} ff.) den Eingang in die Theorie der Valentinergruppe eröffnete. Insbesondere liefert die Resolvente zehnten Grades im Falle \(F=0\) die „Transformationsgleichung“ für den \emph{dritten} Transformationsgrad, die als Resolventen niedersten Grades zwei solche vom sechsten Grade besitzt. Man findet a. a. O. nicht nur diese Gleichungen zehnten und sechsten Grades, sondern auch die beiden Resolventen \(15^{\text{ten}}\) Grades fertig berechnet. Daß die Aufstellung dieser Gleichungen ohne Benutzung transzendenter Hilfsmittel allein durch algebraische Methoden gelangt\Sic{88}, gründet sich auf den Umstand, daß man in allen drei Fällen mit Kongruenzgruppen des Geschlechtes \(p=0\) zu tun hatte.

\NFolio{FR2}{296}Die einfachsten Formen der Teiler \(\mathfrak{G}_{60}\) sind die beiden Systeme zu je sechs Ikosaederformen \(\varphi\) und \(\overline{\varphi}\). Nach \Go{or-f-FR2-272}{S. 272} ff. permutieren sich aber erst die Kuben der Formen des einzelnen Systems gegenüber den Substitutionen der Valentinergruppe und bilden hierbei die alternierende \(\mathfrak{G}_{360}\) des sechsten Grades. Die beiden einfachsten Resolventen sechsten Grades werden demnach die Gleichungen für die dritten Potenzen der Ikosaederformen \(\varphi\), \(\overline{\varphi}\) der beiden Systeme sein. Es mag genügen, wenn wir diejenige Gleichung aufstellen, die die Kuben der unter \Go{or-eq-673-1}{(1)} \Go{or-f-FR2-272}{S. 272} gegebenen Formen \(\varphi\) befriedigen. Man gehe so vor, daß man die Potenzsummen der sechs Formen \(\varphi\) mit durch 3 teilbaren Graden etwa in den Formen \(F\), \(\Phi\), \(\Psi\), die \Go{or-f-FR2-284}{S. 284} ff. eingeführt wurden, zur Darstellung bringt. Aus den Potenzsummen der Kuben \(\varphi_1^{3}\), \(\varphi_2^{3}\), \(\cdots\) berechnen sich dann nach \GoV{I}{or-f-FR1-102}{I, 102} die Koeffizienten der Resolvente. Es ergibt sich der folgende Satz: \emph{Die eine der beiden Resolventen sechsten Grades des Formenproblems der Valentinergruppe, nämlich die Gleichung sechsten Grades, der die Kuben der Ikosaederformen \(\varphi\) genügen, hat, wenn wir mit \(Z\) die Unbekannte bezeichnen, die Gestalt:}
\[\EqKey{or-eq-723-1}\begin{aligned}Z^{6}&+6(\eta+2)FZ^{5}+\left(\tfrac{3}{2}(\eta-3)\Phi+6(11\eta+1)F^{2}\right)Z^{4}-\left(3(\eta+15)\Phi F\right.\\ &\left.-4(51\eta-55)F^{3}\right)Z^{3}-\left(\tfrac{3}{16}(11\eta+1)\Phi^{2}+\tfrac{3}{2}(29\eta+39)\Phi F^{2}\right.\\ &\left.-3(53\eta-145)F^{4}\right)Z^{2}+\left(\tfrac{1}{16}\Psi+\tfrac{3}{16}(123\eta-127)\Phi^{2}F\right.\\ &\left.-16(7\eta+5)\Phi F^{3}\right)Z+\Phi^{3}=0.\end{aligned}\tag{1}\]

Bei dem nicht geringen Umfange der Rechnung, die zur Gewinnung dieser Resolvente aufgewandt werden mußte, ist ein Vergleich mit der schon früher von \Sp{Gerbaldi} berechneten Resolvente erwünscht. Wir führen zu diesem Zwecke an Stelle von \(\Phi\) die Form \(\boldsymbol{\Phi}\) auf Grund der Gleichung \Go{or-eq-699-4}{(4)} \Go{or-f-FR2-285}{S. 285} ein und schreiben der Gleichförmigkeit wegen \(\boldsymbol{F}\) statt \(F\); dagegen wird \(\Psi\) beibehalten. Die Resolvente \Go{or-eq-723-1}{(1)} nimmt dann die Gestalt an:
\[\EqKey{or-eq-724-2}\begin{aligned}Z^{6}&+6(\eta+2)\boldsymbol{F}\cdot Z^{5}-\left(\tfrac{9}{4}(\eta-2)\boldsymbol{\Phi}-66\eta\boldsymbol{F}^{2}\right)Z^{4}-\left(\tfrac{9}{5}(2\eta-31)\boldsymbol{F}\boldsymbol{\Phi}\right.\\ &\left.-\tfrac{8}{5}(114\eta-157)\boldsymbol{F}^{3}\right)Z^{3}-\left(\tfrac{81}{80}(2\eta+3)\boldsymbol{\Phi}^{2}-\tfrac{27}{5}(8\eta+17)\boldsymbol{\Phi}\boldsymbol{F}^{2}\right.\\ &\left.-\tfrac{12}{5}(34\eta-169)\boldsymbol{F}^{4}\right)Z^{2}+\left(\tfrac{1}{16}\Psi+\tfrac{81}{80}(31\eta-1)\boldsymbol{\Phi}^{2}\boldsymbol{F}\right.\\ &\left.+\tfrac{3}{10}(169\eta+919)\boldsymbol{\Phi}\boldsymbol{F}^{3}-\tfrac{1}{5}(835\eta-207)\boldsymbol{F}^{5}\right)Z\\ &+\left(\tfrac{3}{20}(\eta-8)\boldsymbol{\Phi}+\tfrac{2}{5}(\eta+2)\boldsymbol{F}^{2}\right)^{3}=0.\end{aligned}\tag{2}\]
Um die Bezeichnungen Gerbaldis zu erhalten, führen wir die Formen \(A\) und \(H\) sowie die Irrationalität \(c\) durch die Erklärungen:
\[A=-2\boldsymbol{F},\quad H=-\tfrac{9}{2}\boldsymbol{\Phi},\quad c=\tfrac{1}{2}\eta\tag{3}\]
ein. Die Gleichung \Go{or-eq-724-2}{(2)} nimmt dann die Gestalt an:
\[\EqKey{or-eq-724-4}\begin{aligned}Z^{6}&-6(c+1)AZ^{5}+\left((c-1)H+33cA^{2}\right)Z^{4}-\left(\tfrac{1}{5}(4c-31)AH\right.\\ &\left.+\tfrac{1}{5}(228c-157)A^{3}\right)Z^{3}-\left(\tfrac{1}{20}(4c+3)H^{2}+\tfrac{3}{10}(16c+17)A^{2}H\right.\\ &\left.-\tfrac{3}{20}(68c-169)A^{4}\right)Z^{2}+\left(\tfrac{1}{16}\Psi-\tfrac{1}{40}(62c-1)AH^{2}\right.\\ &\left.+\tfrac{1}{120}(338c+919)A^{3}H+\tfrac{1}{160}(1670c-207)A^{5}\right)Z\\ &+\left(\tfrac{1}{5}(c+1)A^{2}-\tfrac{1}{15}(c-4)H\right)^{3}=0.\end{aligned}\tag{4}\] \NFolio{FR2}{297}Dies ist in der Tat die Resolvente, die Gerbaldi in § 44 seiner Abhandlung mitteilt. Es besteht nur der äußerliche Unterschied gegenüber der Gleichung \Go{or-eq-724-4}{(4)}, daß Gerbaldi den Koeffizienten des linearen Gliedes als selbständige invariante Form \(G\) des \(30^{\text{sten}}\) Grades an Stelle von \(\Psi\) benutzt. Es ist einleuchtend, daß man sich aus dem Gesamtsystem der invarianten Formen \(30^{\text{sten}}\) Grades:
\[\EqKey{or-eq-724-5}a\Psi+b\Phi^{2}F+c\Phi F^{3}+dF^{5}\tag{5}\]
je nach Umständen eine geeignete auswählen darf.

Da die Gruppe der Gleichung \Go{or-eq-724-2}{(2)} die alternierende \(\mathfrak{G}_{360}\) ist, so ist die Quadratwurzel ihrer Diskriminante rational bekannt. Dies geht auch unmittelbar aus dem an \Go{or-eq-688-10}{(10)} \Go{or-f-FR2-279}{S. 279} angeschlossenen Satze hervor. Nach ihm ist nämlich das Differenzenprodukt der sechs Lösungen unserer Gleichung sechsten Grades, abgesehen von einem konstanten Faktor, gleich dem Quadrate der Form \(45^{\text{sten}}\) Grades \(X\). Die Diskriminante der allgemeinen Gleichung sechsten Grades ist bekannt\Fn{Ihr allerdings sehr umfänglicher Ausdruck ist z. B. mitgeteilt bei \Sp{Salmon Fiedler}, „Algebra der linearen Transformationen“, 2. Aufl., S. 344 (1877).}. Es besteht demnach keine grundsätzliche Schwierigkeit, diesen Ausdruck der Diskriminante etwa in den Formen \(\Psi\), \(\boldsymbol{\Phi}\), \(\boldsymbol{F}\) herzustellen. Es muß sich zeigen, daß er das Quadrat eines rationalen Ausdrucks in diesen Formen ist. Dieser letztere Ausdruck ist dann bis auf einen konstanten Faktor gleich dem Quadrat der Form \(X\). Wir gelangen so zu der Möglichkeit, die Relation \Go{or-eq-702-8}{(8)} \Go{or-f-FR2-286}{S. 286} oder auch \Go{or-eq-695-11}{(11)} \Go{or-f-FR2-284}{S. 284} wirklich herzustellen.

Es ist nun ein besonderer Erfolg der Gerbaldischen Untersuchungen, daß sie bis zur fertigen Ausrechnung dieser Relation wirklich vorgedrungen sind. Es handelt sich um die Formel (194) in § 60 der Abhandlung von \Sp{Gerbaldi}. Wegen der Wichtigkeit dieser Formel soll sie hier mitgeteilt werden. Dabei bedeuten \(\boldsymbol{F}\) und \(\boldsymbol{\Phi}\) unsere bisher so bezeichneten Formen, \(\boldsymbol{X}\) ist abgesehen von einem konstanten Faktor unsere Form \(45^{\text{sten}}\) Grades, die, gleich 0 gesetzt, die 45 Perspektivitätsachsen darstellt, und \(\boldsymbol{\Psi}\) ist eine für den vorliegenden Zweck besonders geeignete, aus dem System \Go{or-eq-724-5}{(5)} gewählte Form \(30^{\text{sten}}\) Grades\Fn{\(\boldsymbol{\Psi}\) braucht also nicht gerade die oben so bezeichnete Form \Go{or-eq-692-3}{(3)} \Go{or-f-FR2-280}{S. 280} zu sein.}. \emph{Die zwischen den Formen \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\), \(\boldsymbol{X}\) bestehende Relation ist dann nach} \Sp{Gerbaldis} \emph{Rechnungen die folgende:}
\[\EqKey{or-eq-726-6}\begin{aligned}\boldsymbol{X}^{2}&=\boldsymbol{\Psi}^{3}+3(3^{8}\boldsymbol{\Phi}^{5}-2^{4}\cdot 3^{7}\cdot 5\boldsymbol{\Phi}^{4}\boldsymbol{F}^{2}+2^{4}\cdot 3^{5}\cdot 5\cdot 31\boldsymbol{\Phi}^{3}\boldsymbol{F}^{4}\\ &-2^{7}\cdot 3^{5}\cdot 5\cdot 11\boldsymbol{\Phi}^{2}\boldsymbol{F}^{6}+2^{10}\cdot 3^{5}\cdot 5\boldsymbol{\Phi}\boldsymbol{F}^{8}+2^{10}\cdot 31\Sic{89}\boldsymbol{F}^{10})\boldsymbol{\Psi}\\ &+2^{2}\cdot 3^{6}\boldsymbol{F}(3^{6}\cdot 5\boldsymbol{\Phi}^{7}-2^{2}\cdot 3^{7}\cdot 5\boldsymbol{\Phi}^{6}\cdot\boldsymbol{F}^{2}+2^{4}\cdot 3^{3}\cdot 773\boldsymbol{\Phi}^{5}\boldsymbol{F}^{4}\\ &-2^{6}\cdot 3^{5}\cdot 5\cdot 11\boldsymbol{\Phi}^{4}\boldsymbol{F}^{6}+2^{12}\cdot 3^{2}\cdot 5\cdot 7\boldsymbol{\Phi}^{3}\boldsymbol{F}^{8}-2^{13}\cdot 3^{2}\cdot 5^{2}\boldsymbol{\Phi}^{2}\boldsymbol{F}^{10}\\ &+2^{16}\cdot 3^{6}\Sic{90}\cdot 5\boldsymbol{\Phi}\boldsymbol{F}^{12}-2^{18}\cdot 5\boldsymbol{F}^{14}).\end{aligned}\tag{6}\]

\NFolio{FR2}{298}\Head{\SecKey{2.4-s2}\HeadMark{2.4-h727}{§ 2. Spezielle Resolventen sechsten Grades}§ 2. Spezielle Resolventen sechsten Grades.}
Wir erinnern zunächst an die beiden Gleichungen \Go{or-eq-639-3}{(3)} \Go{or-f-FR2-258}{S. 258}, die wir aus den damals betrachteten beiden Systemen konjugierter Kongruenzgruppen dritter Stufe vom Index 6 ableiteten. Im Anschluß an \Go{or-eq-641-1}{(1)} \Go{or-f-FR2-258}{S. 258} können wir die eine dieser Gleichungen in die Gestalt kleiden:
\[\EqKey{or-eq-728-1}\tau^{3}+3(\eta-3)\tau^{2}-3(2\eta-5)\tau+(3\eta-7)=\frac{144}{5\sqrt{5}}\sqrt{(1-2\eta)L\tau}.\tag{1}\]
Aus ihr geht die andere Gleichung einfach dadurch hervor, daß man \(\eta\) durch \(\overline{\eta}\) ersetzt. Man findet, wenn man hernach \(\overline{\eta}\) wieder durch \(1-\eta\) ersetzt:
\[\EqKey{or-eq-728-2}\tau^{3}-3(\eta+2)\tau^{2}+3(2\eta+3)\tau-(3\eta+4)=\frac{144}{5\sqrt{5}}\sqrt{(2\eta-1)L\tau}.\tag{2}\]

Von einer dieser Gleichungen aus haben wir oben (\Go{or-f-FR2-259}{S. 259} ff.) durch eine nicht ganz einfache funktionentheoretische Überlegung die Valentinergruppe eingeführt. Diese Überlegung soll jetzt dadurch sichergestellt werden, daß wir von der Resolvente \Go{or-eq-723-1}{(1)} \Go{or-f-FR2-296}{S. 296} aus umgekehrt zu einer der Gleichungen \Go{or-eq-728-1}{(1)} oder \Go{or-eq-728-2}{(2)} zurückgelangen können. Die \Go{or-f-FR2-259}{S. 259} ff. vielfach genannte 360-blätterige Riemannsche Fläche entspricht der Kurve sechsten Grades \(F=0\). Es handelt sich also hier um diejenige in der allgemeinen Gleichung \Go{or-eq-723-1}{(1)} \Go{or-f-FR2-296}{S. 296} enthaltene „spezielle Resolvente“, die für \(F=0\) eintritt und also die Gestalt hat:
\[\EqKey{or-eq-729-3}\left\{\begin{gathered}(2Z)^{6}+6(\eta-3)\Phi(2Z)^{4}-3(11\eta+1)\Phi^{2}(2Z)^{2}+2\Psi(2Z)\\ +(4\Phi)^{3}=0.\end{gathered}\right.\tag{3}\]

Die in \Go{or-eq-728-1}{(1)} und \Go{or-eq-728-2}{(2)} auftretende Größe \(L\) ist eine 360-wertige Funktion auf der Kurve sechsten Grades \(F=0\), deren Nullpunkte zu je vier in den 90 sextaktischen Punkten erster Art (vgl. \Go{or-f-FR2-281}{S. 281}) zusammenfallen, während die Pole zu je fünf in den 72 Wendepunkten liegen. Demnach ist die rationale Darstellung von \(L\) auf der Kurve sechsten Grades durch:
\[\EqKey{or-eq-730-4}L=c\frac{\Psi^{2}}{\Phi^{5}}\tag{4}\]
geleistet, wo \(c\) eine noch zu bestimmende Konstante ist.

Um eine 60-wertige Funktion zu konstruieren, die zu einem ersten ikosaedrischen Teiler \(\mathfrak{G}_{60}\) gehört, bezeichnen wir die zugehörige Ikosaederform zweiten Grades mit \(\varphi_1\). Es handele sich etwa um die erste Form \Go{or-eq-673-1}{(1)} \Go{or-f-FR2-272}{S. 272}. Zum gleichen Teiler gehört auch das Produkt der fünf übrigen Ikosaederformen \(\varphi_2\), \(\varphi_3\), \(\cdots\), \(\varphi_6\). Wir erklären dann zunächst unabhängig von \Go{or-eq-728-1}{(1)} und \Go{or-eq-728-2}{(2)} eine gewünschte Funktion \(\tau\) der \(\mathfrak{G}_{60}\) durch:
\[\EqKey{or-eq-731-5}\tau=\frac{4\varphi_1^{5}}{\overline{\eta}\cdot\varphi_2\varphi_3\varphi_4\varphi_5\varphi_6}.\tag{5}\] \NFolio{FR2}{299}Die 60 Nullpunkte von \(\tau\) fallen zu je 5 in den 12 Wendepunkten der Kurve sechsten Grades zusammen, die durch den Ikosaederkegelschnitt \(\varphi_1=0\) ausgeschnitten werden. Die 60 Pole liegen in den übrigen 60 Wendepunkten, die bezüglich der \(\mathfrak{G}_{60}\) nur unter sich äquivalent sind. Erweitern wir die rechte Seite der Gleichung \Go{or-eq-731-5}{(5)} mit \(\varphi_1\) und setzen, wie \Go{or-f-FR2-296}{S. 296}, \(\varphi_1^{3}=Z\), so folgt:
\[\tau=\frac{4Z^{2}}{\overline{\eta}\Phi},\quad 2Z=-\sqrt{\overline{\eta}\Phi\tau}.\tag{6}\]
Zufolge \Go{or-eq-729-3}{(3)} befriedigt also die in \Go{or-eq-731-5}{(5)} eingeführte Funktion \(\tau\) der Ikosaeder-\(\mathfrak{G}_{60}\) die Gleichung:
\[\begin{gathered}\overline{\eta}^{3}\Phi^{3}\tau^{3}+6(\eta-3)\Phi\overline{\eta}^{2}\Phi^{2}\tau^{2}-3(11\eta+1)\Phi^{2}\overline{\eta}\Phi\tau+(4\Phi)^{3}\\ =2\Psi\sqrt{\overline{\eta}\Phi\tau}.\end{gathered}\]
Man multipliziere diese Gleichung mit \(\eta^{3}=-(3\eta+4)\) und teile hierauf durch \((4\Phi)^{3}\), wodurch man gewinnt:
\[\tau^{3}-3(\eta+2)\tau^{2}+3(2\eta+3)\tau-(3\eta+4)=\frac{1}{16}\sqrt{(5\eta+28)\frac{\Psi^{2}}{\Phi^{5}}\tau}.\]
Schreiben wir demnach unter Bestimmung der bisher noch unbekannten Konstanten \(c\) an Stelle von \Go{or-eq-730-4}{(4)} genauer:
\[L=-\frac{5^{2}}{2^{16}\cdot 3^{5}}(61\eta-68)\frac{\Psi^{2}}{\Phi^{5}},\tag{7}\]
so geht die letzte Gleichung genau in die Gleichung \Go{or-eq-728-2}{(2)} über, so daß wir tatsächlich zu der zweiten der \Go{or-f-FR2-258}{S. 258} aufgestellten Gleichungen sechsten Grades zurückgelangen. Damit ist der Schlußstein der hier beabsichtigten Darstellung der Valentinergruppe gelegt.

\Head{\SecKey{2.4-s3}\HeadMark{2.4-h732}{§ 3. Notizen über die allgemeine Gleichung sechsten Grades}§ 3. Notizen über die allgemeine Gleichung sechsten Grades.}
Bald nach Herausgabe der „Vorles. über das Ikos.“ unternahm es \Sp{Klein}, die dort entwickelten Prinzipien auf die Auflösung der allgemeinen Gleichungen sechsten und siebenten Grades zu übertragen\Fn{Vgl. die 1886 erschienene Abhandlung „Zur Theorie der allgemeinen Gleichungen sechsten und siebenten Grades“, Math. Ann. Bd. 28 oder „Ges. Abhandl.“ II, 439.}. Es gelang in beiden Fällen, quaternäre Substitutionsgruppen der Ordnungen \(6!\) und \(\tfrac{1}{2}7!\) zu erklären, die der symmetrischen Permutationsgruppe des Grades 6 und der alternierenden des Grades 7 isomorph sind. Diesen Gruppen wurde dann die Rolle zugewiesen, die die Ikosaedergruppe bei der Auflösung der allgemeinen Gleichung fünften Grades spielte.

Diese Entwicklungen wurden, was die Gleichungen sechsten Grades angeht, mit dem Bekanntwerden der Valentinergruppe überflüssig, da es selbstverständlich vorzuziehen ist, an Stelle einer quaternären Gruppe für die allgemeine Gleichung sechsten Grades nach Adjunktion \NFolio{FR2}{300}der Quadratwurzel aus der Diskriminante die ternäre Valentinergruppe zu benutzen. \Sp{Klein} hat dann auch in seiner 1905 erschienenen Arbeit „Über die Auflösung der allgemeinen Gleichungen fünften und sechsten Grades“ („Ges. Abhandl.“ II, 481) die Behandlung der Gleichung sechsten Grades auf die Valentinergruppe gegründet. Er folgt hierbei seiner zweiten in der Ikosaedertheorie entwickelten Lösungsmethode der allgemeinen Gleichung fünften Grades, bei der die Ikosaedergruppe in Gestalt einer ternären \(\mathfrak{G}_{60}\) zugrunde gelegt wird (vgl. oben \Go{or-f-FR2-159}{S. 159} ff.). Die erste dabei zu lösende Aufgabe ist, aus fünf unabhängig veränderlichen Größen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_5\), nämlich den fünf Wurzeln der allgemeinen Gleichung fünften Grades, durch eine Kette algebraischer Operationen möglichst einfachen Charakters, drei Größen \(z_1\), \(z_2\), \(z_3\) zu konstruieren, die die 60 Substitutionen der ternären Ikosaedergruppe erfahren, falls die \(\alpha\) den 60 geraden Permutationen unterworfen werden. Die berechneten \(z_1\), \(z_2\), \(z_3\), in die invarianten Formen der ternären \(\mathfrak{G}_{60}\) eingesetzt, liefern rational bekannte Größen. Die Aufgabe der Berechnung der \(z_1\), \(z_2\), \(z_3\) aus bekanntgegebenen Werten jener invarianten Formen ist das „Formenproblem der ternären Ikosaeder-\(\mathfrak{G}_{60}\)“. Das Ziel des algebraischen Teiles der Theorie der allgemeinen Gleichung fünften Grades war also die Reduktion dieser Gleichung auf das Formenproblem der ternären Ikosaeder-\(\mathfrak{G}_{60}\). Der transzendente Teil der Theorie lehrt dann weiter die Lösung des Formenproblems durch Modulfunktionen (vgl. \Go{or-f-FR2-98}{S. 98} ff.).

Für die Übertragung dieser Theorie auf die allgemeine Gleichung sechsten Grades hat \Sp{Klein} in der zuletzt genannten Arbeit einen ersten Ansatz skizziert. Der eingeschlagene Weg führt indessen zu Schwierigkeiten, und zwar infolge beständigen störenden Auftretens von dritten Einheitswurzeln an unerwünschten Stellen. Dies liegt begründet in dem Umstande, daß die Valentinergruppe zwar als Kollineationsgruppe eine \(\mathfrak{G}_{360}\), aber als ternäre Substitutionsgruppe eine solche der Ordnung \(3\cdot 360\) ist, während die Ikosaedergruppe auch als ternäre Substitutionsgruppe eine \(\mathfrak{G}_{60}\) verbleibt. Die Idee, wie man die fragliche Schwierigkeit überwinden kann, hat Klein ebenfalls gefaßt. Sie entsprang dem einfachen Gedanken, neben Punktkoordinaten \(x_1\), \(x_2\), \(x_3\) in der Ebene (etwa den oktaedrischen) auch \emph{Linienkoordinaten} \(u_1\), \(u_2\), \(u_3\) einzuführen und entsprechend mit \emph{Zwischenformen} zu arbeiten.

Diese Idee nahm \Sp{Gordan} auf und entwickelte sie in einer sehr ausgedehnten Arbeit\Fn{„Über eine Kleinsche Bilinearform“, Math. Ann., Bd. 68 (1910).}. Seiner Eigenart entsprechend ist er an den fraglichen Gegenstand mit den symbolischen Methoden der Invariantentheorie herangegangen, ohne indessen zu abschließenden Ergebnissen zu gelangen. Nach Gordan ist die Idee der „\emph{Kleinschen Bilinearformen}“ (die gleich 0 gesetzt „\emph{Kleinsche Konnexe}“ liefern) von \Sp{Coble}\Fn{„The reduction of the sextic equation to the Valentiner form problem“, Math. Ann., Bd. 70 (1910).} bearbeitet, \NFolio{FR2}{301}und ihm gebührt das Verdienst, nach persönlichem Ideenaustausch mit Klein die algebraische Seite unseres Problems auf einem ersten Wege wirklich zur Durchführung gebracht zu haben. Auch Coble ist wesentlich invariantentheoretisch eingestellt; gruppentheoretisch und geometrisch dringt er noch nicht bis zur Erkenntnis der wahren Einfachheit des Gegenstandes durch. Die nachfolgende Darstellung erwuchs aus einer Untersuchung des \Sp{Verfassers} aus dem Winterhalbjahre 1924/25, über die in den „Gött. Nachr.“ von 1925 (Sitzung vom 15. Mai) berichtet ist.

Was endlich die transzendente Lösung des Formenproblems der Valentinergruppe und damit der allgemeinen Gleichung sechsten Grades angeht, so ist diese zunächst im besonderen Falle \(F=0\) durch unsere oben (\Go{or-f-FR2-241}{S. 241} ff.) zur Einführung in die Theorie der Valentinergruppe gewählte Darstellung unmittelbar gegeben. Wir haben auf die automorphen Funktionen der Grenzkreisgruppe der Signatur \((0,\penalty300  3; 2,\penalty300  4,\penalty300  5)\) zurückzugehen und finden in „Autom. Funkt“ II, 553 ff. eine bereits ausführlich entwickelte Theorie. Wir besitzen in der auf den zehnten Grad ansteigenden „Transformationsgleichung“ für Transformation „dritten“ Grades diejenige Resolvente, die für die allgemeine Gleichung sechsten Grades dieselbe Rolle spielt, wie bei der allgemeinen Gleichung fünften Grades die Modulargleichung für Transformation fünften Grades der elliptischen Funktionen. Liegt indessen der besondere Fall \(F=0\) nicht vor, so werden wir zur Gewinnung geeigneter uniformisierender Variabler Erwägungen anzustellen haben, die sich den Entwicklungen von \Go{or-f-FR2-235}{S. 235} ff. über die Kleinsche Gruppe anschließen.

Ohne Bezugnahme auf die automorphen Funktionen ist ein direkter Ansatz zur transzendenten Lösung des Formenproblems der Valentinergruppe von \Sp{Lachtin}\Fn{„Die Differentialresolvente einer algebraischen Gleichung sechsten Grades allgemeiner Art“, Math. Ann., Bd. 56.} und \Sp{Gordan}\Fn{„Über die partiellen Differentialgleichungen des Valentinerproblems“, Math. Ann., Bd. 61.} entwickelt. Man berechne etwa aus den oktaedrischen Koordinaten \(x_1\), \(x_2\), \(x_3\) die drei Größen nullter Dimension:
\[\EqKey{or-eq-738-1}y_1=\frac{x_1}{\sqrt[6]{F}},\quad y_2=\frac{x_2}{\sqrt[6]{F}},\quad y_3=\frac{x_3}{\sqrt[6]{F}}\tag{1}\]
und stelle aus den Formen \(F\), \(\Phi\), \(\Psi\) die gleichfalls dieser Dimension angehörenden Quotienten:
\[v=\frac{\Psi}{F^{5}},\quad w=\frac{\Phi}{F^{2}}\tag{2}\]
her. Dann befriedigen die drei Größen \Go{or-eq-738-1}{(1)} als Funktionen der unabhängigen Variablen \(u\), \(v\)\Sic{91} drei partielle Differentialgleichungen, welche die zweiten Ableitungen \(\frac{\partial^{2}y}{\partial v^{2}}\), \(\frac{\partial^{2}y}{\partial v\partial w}\), \(\frac{\partial^{2}y}{\partial w^{2}}\), linear in den \(\frac{\partial y}{\partial v}\), \(\frac{\partial y}{\partial w}\), \(y\) ausdrücken. Lachtin zeigt, daß die Koeffizienten dieser Differentialgleichungen \NFolio{FR2}{302}rationale ganze Funktionen von \(v\) und \(w\) sind, für deren Grade er obere Schranken angeben konnte. Gordan drang bis zur wirklichen Aufstellung der partiellen Differentialgleichungen durch. Damit war die Basis für die Gewinnung von Potenzreihen der \(y\) als Funktionen von \(v\), \(w\) erreicht. Um nicht zu weitgehende transzendente Entwicklungen durchzuführen, begnügen wir uns unten damit, den Anschluß an die für die Uniformisierung in Betracht kommenden automorphen Funktionen zu entwickeln. Dieser Standpunkt entspricht der allgemeinen Tendenz unserer Darstellung, die auch bei den Gleichungen fünften und siebenten Grades befolgt wurde.

\Head{\SecKey{2.4-s4}\HeadMark{2.4-h739}{§ 4. Herstellung einer Kleinschen Bilinearform}§ 4. Herstellung einer Kleinschen Bilinearform.}
Zur Gewinnung einer „Kleinschen Bilinearform“, die die Reduktion der allgemeinen Gleichung sechsten Grades auf das Formenproblem der Valentinergruppe vermitteln wird, bedürfen wir zunächst eines Systems konjugierter Linearformen der \(x_1\), \(x_2\), \(x_3\), die bezüglich der Valentinergruppe nur unter sich äquivalent sind. Eine beliebige Linearform, die durch keine von der identischen Substitution verschiedene Substitution der Valentinergruppe in sich übergeführt wird, ist nun abgesehen von multiplikativen dritten Einheitswurzeln eine von 360 verschiedenen konjugierten Formen. Es liegt aber in unserem Interesse, die Anzahl verschiedener Formen möglichst herabzumindern. Würden wir z. B. die Form:
\[x_1+x_2+x_3\]
zugrunde legen, die gleich 0 gesetzt eine Seite des Polardreiecks der Substitution \(U\) der Periode 3 liefert, so würden wir abgesehen von multiplikativen sechsten Einheitswurzeln zu nur 60 verschiedenen konjugierten Formen gelangen. Diese Formen liegen der Cobleschen Untersuchung zugrunde. Erheblich einfacher würde es schon sein, wenn wir die 45 Perspektivitätsachsen heranziehen würden. Doch gelangt man zum einfachsten Ansatze bei Gebrauch der 36 Linearformen \(g\), die \Go{or-f-FR2-275}{S. 275} zusammengestellt sind, und die gleich 0 gesetzt die Verbindungsgeraden je der beiden auf der Kurve sechsten Grades gelegenen Pole der zyklischen Teiler \(\mathfrak{G}_{5}\) liefern.

Das Verhalten dieser 36 Linearformen \(g(x_1, x_2, x_3)\) gegenüber den erzeugenden Substitutionen \(U\), \(V\), \(W\) ist \Go{or-f-FR2-276}{S. 276} angegeben. Sie permutieren sich untereinander; aber es treten dabei noch Zeichenwechsel und multiplikative dritte Einheitswurzeln auf, und in diesem Umstande ist die vorhin (\Go{or-f-FR2-300}{S. 300}) erwähnte Erschwerung unserer Entwicklung begründet.

Zur Überwindung dieser Schwierigkeit führen wir, der Idee \Sp{Kleins} folgend, neben den \(x_1\), \(x_2\), \(x_3\) die zu ihnen „kontragredienten“ Variablen \(u_1\), \(u_2\), \(u_3\) ein, die sich gleichzeitig mit den \(x\) so substituieren, daß der bilineare Ausdruck:
\[\EqKey{or-eq-742-1}(u, x)=u_1x_1+u_2x_2+u_3x_3\tag{1}\] \NFolio{FR2}{303}absolut invariant bleibt. Geometrisch bedeuten die \(u_1\), \(u_2\), \(u_3\) einfach die den Punktkoordinaten \(x_1\), \(x_2\), \(x_3\) entsprechenden Linienkoordinaten. Aus der Gestalt der erzeugenden Substitutionen \(U\), \(V\), \(W\) [vgl. \Go{or-eq-670-7}{(7)} \Go{or-f-FR2-271}{S. 271}] ergibt sich zunächst der Satz: \emph{Wird auf die \(x\) irgend eine Substitution der Valentinergruppe ausgeübt, so erfahren die \(u\) stets gleichzeitig die Substitution mit den konjugiert komplexen Koeffizienten.}

Die zu den \Go{or-f-FR2-275}{S. 275} zusammengestellten 36 Linearformen \(g\) konjugiert komplexen Linearformen der kontragredienten Variablen \(u\) bezeichnen wir durch \(\overline{g}\):
\[\left\{\begin{aligned}&\overline{g}_1(u_1, u_2, u_3)=\theta u_2+(\overline{\theta}-1)u_3,\\ &\overline{g}_2(u_1, u_2, u_3)=(\overline{\theta}-1)u_1+\theta u_3,\\ &\hdotsfor{1}\\ &\overline{g}_{36}(u_1, u_2, u_3)=\frac{1-\sqrt{5}}{2}\left(-u_1+u_2+(1+\theta)u_3\right).\end{aligned}\right.\tag{2}\]
Sie stellen gleich 0 gesetzt die 36 nicht auf der Kurve sechsten Grades gelegenen Pole der zyklischen Teiler \(\mathfrak{G}_{5}\) dar und erfahren gegenüber den erzeugenden Substitutionen \(U\), \(V\), \(W\) der in den \(u\) geschriebenen Valentinergruppe genau dieselben Substitutionen wie die \(g\) (vgl. \Go{or-f-FR2-276}{S. 276}), wobei nur jedesmal die Faktoren \(\varrho\) und \(\varrho^{2}\) auszutauschen sind. Hieraus geht hervor, \emph{daß sich die \(36\) Produkte \(g_{\nu}(x)\overline{g}_{\nu}(u)\), falls die \(x\) und \(u\) als kontragrediente Variable die Substitutionen der Valentinergruppe erfahren, glatt permutieren, ohne daß noch Zeichenwechsel oder multiplikative dritte Einheitswurzeln auftreten.} Wir geben die den erzeugenden Substitutionen \(U\), \(V\), \(W\) entsprechenden Permutationen hier nochmals ausführlich an, indem wir wie \Go{or-f-FR2-276}{S. 276} der Kürze halber nur die Permutationen der Indizes notieren:
\[\begin{gathered}U=\left(\begin{array}{*{18}{r}}1, & 2, & 3, & 4, & 5, & 6, & 7, & 8, & 9, & 10, & 11, & 12, & 13, & 14, & 15, & 16, & 17, & 18,\\ 2, & 3, & 1, & 5, & 6, & 4, & 8, & 9, & 7, & 11, & 12, & 10, & 14, & 15, & 13, & 17, & 18, & 16,\end{array}\right.\\ \left.\begin{array}{*{18}{r}}19, & 20, & 21, & 22, & 23, & 24, & 25, & 26, & 27, & 28, & 29, & 30, & 31, & 32, & 33, & 34, & 35, & 36\\ 20, & 21, & 19, & 23, & 24, & 22, & 26, & 27, & 25, & 29, & 30, & 28, & 32, & 33, & 31, & 35, & 36, & 34\end{array}\right),\end{gathered}\]
\[\begin{gathered}V=\left(\begin{array}{*{18}{r}}1, & 2, & 3, & 4, & 5, & 6, & 7, & 8, & 9, & 10, & 11, & 12, & 13, & 14, & 15, & 16, & 17, & 18,\\ 10, & 6, & 5, & 7, & 3, & 2, & 4, & 12, & 11, & 1, & 9, & 8, & 19, & 24, & 17, & 16, & 15, & 20,\end{array}\right.\\ \left.\begin{array}{*{18}{r}}19, & 20, & 21, & 22, & 23, & 24, & 25, & 26, & 27, & 28, & 29, & 30, & 31, & 32, & 33, & 34, & 35, & 36\\ 13, & 18, & 23, & 22, & 21, & 14, & 31, & 36, & 29, & 28, & 27, & 32, & 25, & 30, & 35, & 34, & 33, & 26\end{array}\right),\end{gathered}\]
\[\begin{gathered}W=\left(\begin{array}{*{18}{r}}1, & 2, & 3, & 4, & 5, & 6, & 7, & 8, & 9, & 10, & 11, & 12, & 13, & 14, & 15, & 16, & 17, & 18,\\ 30, & 23, & 13, & 22, & 29, & 27, & 25, & 35, & 18, & 15, & 17, & 34, & 3, & 26, & 10, & 16, & 11, & 9,\end{array}\right.\\ \left.\begin{array}{*{18}{r}}19, & 20, & 21, & 22, & 23, & 24, & 25, & 26, & 27, & 28, & 29, & 30, & 31, & 32, & 33, & 34, & 35, & 36\\ 21, & 32, & 19, & 4, & 2, & 24, & 7, & 14, & 6, & 36, & 5, & 1, & 31, & 20, & 33, & 12, & 8, & 28\end{array}\right).\end{gathered}\]

\NFolio{FR2}{304}Wir führen nun die allgemeine Gleichung sechsten Grades in der Gestalt:
\[\EqKey{or-eq-744-3}z^{6}+a_1z^{5}+a_2z^{4}+a_3z^{3}+a_4z^{2}+a_5z+a_6=0\tag{3}\]
ein und nennen ihre Wurzeln \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\alpha_4\), \(\alpha_5\), \(\alpha_6\). Die Quadratwurzel der Diskriminante sei zum Körper \((\mathfrak{R},\penalty300  a_1,\penalty300  a_2,\penalty300  \cdots,\penalty300  a_6)\) adjungiert, so daß die Galoissche Gruppe der Gleichung die alternierende Permutationsgruppe sechsten Grades ist, die mit der Valentiner-\(\mathfrak{G}_{360}\) isomorph ist. Diese Permutationsgruppe \(\mathfrak{G}_{360}\) können wir aus drei Permutationen erzeugen, die wir gleich wieder \(U\), \(V\), \(W\) nennen; sie mögen nämlich die Permutationen der \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_6\) sein, die den \Go{or-f-FR2-273}{S. 273} angegebenen Permutationen \(U\), \(V\), \(W\) der sechs Ikosaederformen \(\varphi_1\), \(\varphi_2\), \(\cdots\), \(\varphi_6\), abgesehen von den bei ihnen gelegentlich auftretenden multiplikativen sechsten Einheitswurzeln, gleichgebaut sind. \emph{Die erzeugenden Permutationen der Galoisschen Gruppe \(\mathfrak{G}_{360}\) der Gleichung} \Go{or-eq-744-3}{(3)} \emph{sind dann, wenn wir sie in ihren aus Zyklen zusammengesetzten Gestalten angeben:}
\[\EqKey{or-eq-744-4}\left\{\begin{aligned}U&=(\alpha_1, \alpha_3, \alpha_5)\cdot(\alpha_2, \alpha_4, \alpha_6),\\ V&=(\alpha_3, \alpha_6)\cdot(\alpha_4, \alpha_5),\\ W&=(\alpha_1, \alpha_5)\cdot(\alpha_3, \alpha_4).\end{aligned}\right.\tag{4}\]

Das erste Ziel des algebraischen Teiles der Theorie der allgemeinen Gleichung sechsten Grades ist nun, aus den als unabhängig variabel gedachten Wurzeln \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_6\) drei Größen zu konstruieren, die die Valentinersubstitutionen \(U\), \(V\), \(W\) erfahren, wenn die \(\alpha\) den Permutationen \Go{or-eq-744-4}{(4)} unterworfen werden. Zu diesem Ende stellen wir uns zunächst die Aufgabe, aus den \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_6\) in tunlichst einfacher Art 36 rationale ganze Funktionen aufzubauen, die gegenüber den Permutationen \Go{or-eq-744-4}{(4)} die drei vorhin zusammengestellten Permutationen \(U\), \(V\), \(W\) der 36 Produkte \(g_{\nu}(x)\overline{g}_{\nu}(u)\) erfahren. Es handelt sich um 36 konjugierte Funktionen der 36 Teiler \(\mathfrak{G}_{10}\) vom Diedertypus. Es ist einleuchtend, wie man diese Funktionen zu bilden hat. Die einfachste zur zyklischen Substitution \((\alpha_2,\penalty300  \alpha_3,\penalty300  \alpha_4,\penalty300  \alpha_5,\penalty300  \alpha_6)\) gehörende Funktion, die gegenüber der Galoisschen Gruppe 36-förmig ist, gehört dem zweiten Grade an und hat die Gestalt:
\[\alpha_2\alpha_3+\alpha_3\alpha_4+\alpha_4\alpha_5+\alpha_5\alpha_6+\alpha_6\alpha_2.\]
Aber wir würden aus einem noch näher zu besprechenden Grunde mit dieser Funktion noch nicht zum Ziele kommen. Indessen genügt es, den bei der genannten zyklischen Permutation nicht beteiligten Faktor \(\alpha_1^{2}\) hinzuzusetzen, so daß wir also mit einer Funktion vierten Grades arbeiten werden. Es ist leicht, die 36 gegenüber \(\mathfrak{G}_{360}\) eintretenden Gestalten dieser Funktion herzustellen. Diese 36 Ausdrücke, die wir durch \(A_1(\alpha)\), \(\cdots\), \(A_{36}(\alpha)\) bezeichnen wollen, hat man dann in richtiger \NFolio{FR2}{305}Weise den 36 Produkten \(g_{\nu}(x)\overline{g}_{\nu}(u)\) zuzuordnen, was in folgender Art geschieht:
\[\begin{aligned}A_{1}&=\alpha_1^{2}(\alpha_2\alpha_5+\alpha_2\alpha_6+\alpha_3\alpha_4+\alpha_3\alpha_5+\alpha_4\alpha_6),\\ A_{2}&=\alpha_3^{2}(\alpha_1\alpha_4+\alpha_1\alpha_5+\alpha_2\alpha_4+\alpha_2\alpha_6+\alpha_5\alpha_6),\\ A_{3}&=\alpha_5^{2}(\alpha_1\alpha_2+\alpha_1\alpha_3+\alpha_2\alpha_4+\alpha_3\alpha_6+\alpha_4\alpha_6),\\ A_{4}&=\alpha_2^{2}(\alpha_1\alpha_3+\alpha_1\alpha_4+\alpha_3\alpha_6+\alpha_4\alpha_5+\alpha_5\alpha_6),\\ A_{5}&=\alpha_4^{2}(\alpha_1\alpha_2+\alpha_1\alpha_6+\alpha_2\alpha_5+\alpha_3\alpha_5+\alpha_3\alpha_6),\\ A_{6}&=\alpha_6^{2}(\alpha_1\alpha_4+\alpha_1\alpha_5+\alpha_2\alpha_3+\alpha_2\alpha_5+\alpha_3\alpha_4),\\ A_{7}&=\alpha_2^{2}(\alpha_1\alpha_5+\alpha_1\alpha_6+\alpha_3\alpha_4+\alpha_3\alpha_6+\alpha_4\alpha_5),\\ A_{8}&=\alpha_4^{2}(\alpha_1\alpha_3+\alpha_1\alpha_6+\alpha_2\alpha_3+\alpha_2\alpha_5+\alpha_5\alpha_6),\\ A_{9}&=\alpha_6^{2}(\alpha_1\alpha_2+\alpha_1\alpha_4+\alpha_2\alpha_3+\alpha_3\alpha_5+\alpha_4\alpha_5),\\ A_{10}&=\alpha_1^{2}(\alpha_2\alpha_3+\alpha_2\alpha_4+\alpha_3\alpha_5+\alpha_4\alpha_6+\alpha_5\alpha_6),\\ A_{11}&=\alpha_3^{2}(\alpha_1\alpha_2+\alpha_1\alpha_5+\alpha_2\alpha_6+\alpha_4\alpha_5+\alpha_4\alpha_6),\\ A_{12}&=\alpha_5^{2}(\alpha_1\alpha_3+\alpha_1\alpha_6+\alpha_2\alpha_4+\alpha_2\alpha_6+\alpha_3\alpha_4),\\ A_{13}&=\alpha_1^{2}(\alpha_2\alpha_3+\alpha_2\alpha_5+\alpha_3\alpha_6+\alpha_4\alpha_5+\alpha_4\alpha_6),\\ A_{14}&=\alpha_3^{2}(\alpha_1\alpha_4+\alpha_1\alpha_6+\alpha_2\alpha_5+\alpha_2\alpha_6+\alpha_4\alpha_5),\\ A_{15}&=\alpha_5^{2}(\alpha_1\alpha_4+\alpha_1\alpha_6+\alpha_2\alpha_3+\alpha_2\alpha_4+\alpha_3\alpha_6),\\ A_{16}&=\alpha_2^{2}(\alpha_1\alpha_4+\alpha_1\alpha_5+\alpha_3\alpha_5+\alpha_3\alpha_6+\alpha_4\alpha_6),\\ A_{17}&=\alpha_4^{2}(\alpha_1\alpha_3+\alpha_1\alpha_5+\alpha_2\alpha_5+\alpha_2\alpha_6+\alpha_3\alpha_6),\\ A_{18}&=\alpha_6^{2}(\alpha_1\alpha_3+\alpha_1\alpha_4+\alpha_2\alpha_4+\alpha_2\alpha_5+\alpha_3\alpha_5),\\ A_{19}&=\alpha_1^{2}(\alpha_2\alpha_4+\alpha_2\alpha_6+\alpha_3\alpha_5+\alpha_3\alpha_6+\alpha_4\alpha_5),\\ A_{20}&=\alpha_3^{2}(\alpha_1\alpha_5+\alpha_1\alpha_6+\alpha_2\alpha_4+\alpha_2\alpha_5+\alpha_4\alpha_6),\\ A_{21}&=\alpha_5^{2}(\alpha_1\alpha_3+\alpha_1\alpha_4+\alpha_2\alpha_3+\alpha_2\alpha_6+\alpha_4\alpha_6),\\ A_{22}&=\alpha_2^{2}(\alpha_1\alpha_3+\alpha_1\alpha_6+\alpha_3\alpha_5+\alpha_4\alpha_5+\alpha_4\alpha_6),\\ A_{23}&=\alpha_4^{2}(\alpha_1\alpha_5+\alpha_1\alpha_6+\alpha_2\alpha_3+\alpha_2\alpha_6+\alpha_3\alpha_5),\\ A_{24}&=\alpha_6^{2}(\alpha_1\alpha_3+\alpha_1\alpha_5+\alpha_2\alpha_3+\alpha_2\alpha_4+\alpha_4\alpha_5),\\ A_{25}&=\alpha_2^{2}(\alpha_1\alpha_3+\alpha_1\alpha_5+\alpha_3\alpha_4+\alpha_4\alpha_6+\alpha_5\alpha_6),\\ A_{26}&=\alpha_4^{2}(\alpha_1\alpha_2+\alpha_1\alpha_3+\alpha_2\alpha_6+\alpha_3\alpha_5+\alpha_5\alpha_6),\\ A_{27}&=\alpha_6^{2}(\alpha_1\alpha_2+\alpha_1\alpha_5+\alpha_2\alpha_4+\alpha_3\alpha_4+\alpha_3\alpha_5),\\ A_{28}&=\alpha_1^{2}(\alpha_2\alpha_4+\alpha_2\alpha_5+\alpha_3\alpha_4+\alpha_3\alpha_6+\alpha_5\alpha_6),\\ A_{29}&=\alpha_3^{2}(\alpha_1\alpha_2+\alpha_1\alpha_4+\alpha_2\alpha_5+\alpha_4\alpha_6+\alpha_5\alpha_6),\\ A_{30}&=\alpha_5^{2}(\alpha_1\alpha_2+\alpha_1\alpha_4+\alpha_2\alpha_6+\alpha_3\alpha_4+\alpha_3\alpha_6),\\ A_{31}&=\alpha_2^{2}(\alpha_1\alpha_4+\alpha_1\alpha_6+\alpha_3\alpha_4+\alpha_3\alpha_5+\alpha_5\alpha_6),\\ A_{32}&=\alpha_4^{2}(\alpha_1\alpha_2+\alpha_1\alpha_5+\alpha_2\alpha_3+\alpha_3\alpha_6+\alpha_5\alpha_6),\\ A_{33}&=\alpha_6^{2}(\alpha_1\alpha_2+\alpha_1\alpha_3+\alpha_2\alpha_5+\alpha_3\alpha_4+\alpha_4\alpha_5),\\ A_{34}&=\alpha_1^{2}(\alpha_2\alpha_3+\alpha_2\alpha_6+\alpha_3\alpha_4+\alpha_4\alpha_5+\alpha_5\alpha_6),\\ A_{35}&=\alpha_3^{2}(\alpha_1\alpha_2+\alpha_1\alpha_6+\alpha_2\alpha_4+\alpha_4\alpha_5+\alpha_5\alpha_6),\\ A_{36}&=\alpha_5^{2}(\alpha_1\alpha_2+\alpha_1\alpha_6+\alpha_2\alpha_3+\alpha_3\alpha_4+\alpha_4\alpha_6).\end{aligned}\]
Wie man leicht zeigt, \emph{erfahren diese \(36\) Funktionen der Wurzeln bei Ausübung der drei Permutationen} \Go{or-eq-744-4}{(4)} \emph{in der Tat genau die oben für die \(36\) Produkte \(g_{\nu}(x)\overline{g}_{\nu}(u)\) angegebenen Permutationen \(U\), \(V\), \(W\).}

\NFolio{FR2}{306}Ein Schritt von grundsätzlicher Bedeutung ist nun die Herstellung des folgenden 36-gliedrigen Aggregates:
\[\EqKey{or-eq-746-5}\sum_{\nu=1}^{36}A_{\nu}(\alpha)g_{\nu}(x)\overline{g}_{\nu}(u),\tag{5}\]
das von Gordan als eine „Kleinsche Bilinearform“ bezeichnet wurde, da die Idee der Heranziehung solcher Formen in der Tat von \Sp{Klein} herrührt. Das Wesentliche an dieser Form ist, \emph{daß sie absolut invariant ist, wenn die \(x\) und \(u\) als kontragrediente Variable zugleich die Substitutionen der Valentinergruppe erfahren und gleichzeitig die sechs Größen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_6\) den diesen Substitutionen vermöge} \Go{or-eq-744-4}{(4)} \emph{zugeordneten Permutationen der alternierenden \(\mathfrak{G}_{360}\) unterworfen werden..} In der Tat permutieren sich ja bei den erzeugenden Operationen \(U\), \(V\), \(W\) einfach die 36 Glieder der Summe \Go{or-eq-746-5}{(5)}. Gordan und Coble haben die Kleinschen Bilinearformen dieser Art allgemein mit den symbolischen Methoden der Invariantentheorie zu bearbeiten unternommen. Coble gelangt zu abschließenden Sätzen über die Bildung aller Kleinschen Bilinearformen für die Valentinergruppe. Er zeigt insbesondere, daß diese Formen in den \(\alpha\) mindestens den Grad 4 haben müssen. \emph{In der Tat ist für unsere weiteren Zwecke nur eine solche Kleinsche Bilinearform brauchbar, die in den \(x\) und \(u\) weder identisch verschwindet noch auch auf das Produkt einer Funktion der \(\alpha\) und der bilinearen Form} \Go{or-eq-742-1}{(1)} \Go{or-f-FR2-302}{S. 302} \emph{zurückkommt.} Um dieser Forderung zu genügen, haben wir oben in den Formeln für die Erklärung der \(A(\alpha)\) vor die fünfgliedrigen Klammerausdrücke je noch das Quadrat einer Wurzel \(\alpha\) gesetzt. Die fünfgliedrigen Klammerausdrücke hätten zwar gruppentheoretisch dasselbe geleistet wie die von uns gewählten \(A(\alpha)\); sie hätten indessen keine brauchbare Kleinsche Form \Go{or-eq-746-5}{(5)} geliefert.

Diejenige Kleinsche Form, auf welche Coble bei seinen invariantentheoretischen Entwicklungen geführt wird, ist von unseren Darlegungen aus leicht zu verstehen. An Stelle des Produktes \(g_1(x)\overline{g}_1(u)\) tritt bei ihm die Bilinearform:
\[(x_2u_3+x_3u_2)+(x_3u_1+x_1u_3)+(x_1u_2+x_2u_1)\]
auf, die zu einer Dieder-\(\mathfrak{G}_{6}\) gehört und also eine von 60 konjugierten Formen ist. Man kann diese Form auch in die Gestalt setzen:
\[(x_1+x_2+x_3)(u_1+u_2+u_3)-(u, x),\]
so daß der Cobleschen Theorie die 60 Seiten der Poldreiecke der 20 konjugierten zyklischen Teiler \(\mathfrak{G}_{3}\) des einen Systems zugrunde liegen\Fn{Das Symbol \((u, x)\) ist in Gleichung \Go{or-eq-742-1}{(1)} \Go{or-f-FR2-302}{S. 302} erklärt.}. An Stelle der \(A(\alpha)\) gebraucht Coble eine auch schon früher aufgetretene 60-förmige Funktion vierten Grades der Wurzeln, die sich durchweg aus Wurzeldifferenzen aufbaut. Der letztere Umstand hat eine noch zu nennende günstige Folge, die bei der hier vorliegenden Darstellung allerdings entbehrt werden muß.

\NFolio{FR2}{307}Um die Brauchbarkeit der Form \Go{or-eq-746-5}{(5)} darzulegen, ordnen wir sie nach den Produkten \(u_ix_k\) und setzen sie also in die Gestalt:
\[\EqKey{or-eq-748-6}B_{11}(\alpha)u_1x_1+B_{22}(\alpha)u_2x_2+\cdots+B_{12}(\alpha)u_1x_2+\cdots+B_{23}(\alpha)u_2x_3.\tag{6}\]
Die hierbei auftretenden Koeffizienten haben folgende Bedeutung:
\[\EqKey{or-eq-748-7}\begin{aligned}B_{11}&=2(A_{3}+A_{5}+A_{9}+A_{11}+A_{25}+A_{28}+A_{31}+A_{34})\\ &+(A_{14}+A_{15}+A_{17}+A_{18}+A_{20}+A_{21}+A_{23}+A_{24})\\ &+(3-\sqrt{5})(A_{2}+A_{6}+A_{8}+A_{12}+A_{13}+A_{16}+A_{19}+A_{22})\\ &+\frac{3-\sqrt{5}}{2}(A_{26}+A_{27}+A_{29}+A_{30}+A_{32}+A_{33}+A_{35}+A_{36}),\end{aligned}\tag{7}\]
\[\begin{aligned}B_{12}&=(\eta-\theta)A_{3}-(\overline{\eta}-\overline{\theta})A_{6}-(\eta-\theta)A_{9}+(\overline{\eta}-\overline{\theta})A_{12}\\ &+(1-\theta)A_{13}+(1-\overline{\theta})A_{14}+A_{15}+(1-\theta)A_{16}-(1-\overline{\theta})A_{17}-A_{18}\\ &-(1-\theta)A_{19}-(1-\overline{\theta})A_{20}+A_{21}-(1-\theta)A_{22}+(1-\overline{\theta})A_{23}-A_{24}\\ &+\frac{3-\sqrt{5}}{2}\left((1+\theta)A_{25}+(1+\overline{\theta})A_{26}+A_{27}+(1+\theta)A_{28}-(1+\overline{\theta})A_{29}-A_{30}\right.\\ &\left.-(1+\theta)A_{31}-(1+\overline{\theta})A_{32}+A_{33}-(1+\theta)A_{34}+(1+\overline{\theta})A_{36}\Sic{92}-A_{36}\right),\end{aligned}\tag{8}\]
\[\begin{aligned}B_{13}&=(\overline{\eta}-\overline{\theta})A_{2}-(\eta-\theta)A_{5}-(\overline{\eta}-\overline{\theta})A_{8}+(\eta-\theta)A_{11}\\ &+(1-\theta)A_{13}+A_{14}+(1-\overline{\theta})A_{15}-(1-\theta)A_{16}-A_{17}+(1-\overline{\theta})A_{18}\\ &-(1-\theta)A_{19}+A_{20}-(1-\overline{\theta})A_{21}+(1-\theta)A_{22}-A_{23}-(1-\overline{\theta})A_{24}\\ &+\frac{3-\sqrt{5}}{2}\left((1+\theta)A_{25}+A_{26}+(1+\overline{\theta})A_{27}-(1+\theta)A_{28}-A_{29}+(1+\overline{\theta})A_{30}\right.\\ &\left.-(1+\theta)A_{31}+A_{32}-(1+\overline{\theta})A_{33}+(1+\theta)A_{34}-A_{35}-(1+\overline{\theta})A_{36}\right).\end{aligned}\tag{9}\]
Die Ausdrücke für \(B_{22}\), \(B_{23}\), \(B_{21}\) und \(B_{33}\), \(B_{31}\), \(B_{32}\) gehen hieraus durch einmalige bzw. zweimalige Ausübung der Permutation \(U\) hervor, die je drei \(A_{3\nu+1}\), \(A_{3\nu+2}\), \(A_{3\nu+3}\) zyklisch permutiert. Es zeigt sich, daß \(B_{12}\) und \(B_{21}\) konjugiert komplex aufgebaut sind, ebenso \(B_{13}\) und \(B_{31}\) sowie \(B_{23}\) und \(B_{32}\). Man stellt nun leicht fest, daß \(B_{12}\) die Gestalt hat:
\[B_{12}=\frac{1-\sqrt{5}}{2}(\eta+1)\alpha_1\alpha_2\alpha_3(\alpha_1-\alpha_2)+\cdots,\]
wo die nicht angegebenen Glieder mindestens einen der Faktoren \(\alpha_4\), \(\alpha_5\), \(\alpha_6\) enthalten. Somit verschwindet \(B_{12}\) nicht identisch, so daß, wie bewiesen werden sollte, die Form \Go{or-eq-748-6}{(6)} weder identisch verschwindet, noch sich auf die Gestalt:
\[B(\alpha)(u_1x_1+u_2x_2+u_3x_3)\]
reduziert.

\NFolio{FR2}{308}\Head{\SecKey{2.4-s5}\HeadMark{2.4-h749}{§ 5. Zurückführung der allgemeinen Gleichung sechsten Grades auf das Formenproblem der Valentinergruppe}§ 5. Zurückführung der allgemeinen Gleichung sechsten Grades auf das Formenproblem der Valentinergruppe.}
Das durch Nullsetzen einer Zwischenform dargestellte Gebilde bezeichnet man allgemein als einen „\emph{Konnex}“, wobei der Grad in den \(x\) die „Ordnung“ und der Grad der Zwischenform in den \(u\) die „Klasse“ des Konnexes heißt\Fn{Vgl. z. B. \Sp{Clebsch-Lindemann} „Vorlesungen über Geometrie“ (1. Aufl.), S. 924 ff.}. Insbesondere bezeichnet Coble einen Konnex erster Ordnung und erster Klasse, der wie oben im Anschluß an die allgemeine Gleichung sechsten Grades aufgebaut und durch die \Go{or-f-FR2-306}{S. 306} genannte invariante Eigenschaft ausgezeichnet ist, als einen „\emph{Kleinschen Konnex}“. Ein Konnex erster Ordnung und erster Klasse stellt eine 1-1-deutige Punktkorrespondenz in der Ebene dar; dem einzelnen Punkte \((x_1, x_2, x_3)\) ist der Punkt zugeordnet, der in Linienkoordinaten durch die Gleichung des Konnexes gegeben ist.

Gehen wir sogleich zur Kleinschen Bilinearform \Go{or-eq-748-6}{(6)} \Go{or-f-FR2-307}{S. 307}, so ist natürlich die durch:
\[\EqKey{or-eq-751-1}\sum_{i,k}B_{ik}(\alpha)u_ix_k=0,\quad i, k=1, 2, 3\tag{1}\]
dargestellte Punktkorrespondenz eben dieselbe, die man gewöhnlich durch die Kollineation:
\[\EqKey{or-eq-751-2}\left\{\begin{aligned}\mu x_1'&=B_{11}x_1+B_{12}x_2+B_{13}x_3,\\ \mu x_2'&=B_{21}x_1+B_{22}x_2+B_{23}x_3,\\ \mu x_3'&=B_{31}x_1+B_{32}x_2+B_{33}x_3\end{aligned}\right.\tag{2}\]
darstellt. Das Verschwinden der Determinante der Substitution \Go{or-eq-751-2}{(2)} würde für die vorgelegte Gleichung sechsten Grades, wie wir noch sehen werden, eine gewisse Relation sechsten Grades zwischen den Koeffizienten \(a_1\), \(a_2\), \(\cdots\), \(a_6\) nach sich ziehen. Entsprechendes gilt von der Forderung, daß in \Go{or-eq-751-2}{(2)} eine harmonische Perspektivität vorliege. Insofern wir hier mit der „allgemeinen“ Gleichung sechsten Grades arbeiten, haben wir anzunehmen, \emph{daß in} \Go{or-eq-751-2}{(2)} \emph{und also auch in} \Go{or-eq-751-1}{(1)} \emph{eine Kollineation mit drei und nur drei sich selbst entsprechenden Punkten oder Polen vorliegt.} Daß im übrigen in \Go{or-eq-751-1}{(1)} nicht der „identische Konnex“:
\[u_1x_1+u_2x_2+u_3x_3=0\]
vorliegt, bei dem jeder Punkt sich selbst entspricht, ist bereits in \Go{or-2.4-s4}{§ 4} gezeigt.

Wir wählen unter den drei Polen des Kleinschen Konnexes \Go{or-eq-751-1}{(1)} einen willkürlich aus und nennen seine Koordinaten \(\xi_1\), \(\xi_2\), \(\xi_3\). Es soll der Zusammenhang dieser drei Größen mit der Gleichung sechsten Grades festgestellt werden. Sie lassen sich, wie wir sogleich zeigen werden, nach Lösung einer kubischen Hilfsgleichung rational aus den Wurzeln \(\alpha\) berechnen. Vor allem aber zeigen sie betreffs der \(\mathfrak{G}_{360}\) ein \emph{kovariantes} \NFolio{FR2}{309}\emph{Verhalten.} Nehmen wir einen Wechsel des Koordinatensystems vor, indem wir irgend eine Valentinersubstitution ausüben, und wenden wir auf die Wurzeln \(\alpha\) die zugehörige gerade Permutation an, so geht der Konnex in sich über, so daß die \(\xi_1\), \(\xi_2\), \(\xi_3\) gleichfalls die betreffende Valentinersubstitution, für Punktkoordinaten geschrieben, erfahren. \emph{In den \(\xi_1\), \(\xi_2\), \(\xi_3\) haben wir also die gesuchten Funktionen der sechs Wurzeln gewonnen, welche die Eigenschaft besitzen, die Valentinersubstitutionen zu erfahren, falls wir die Wurzeln \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_6\) den geraden Permutationen unterwerfen.} Man beachte dabei wohl, daß sich die \(\xi_1\), \(\xi_2\), \(\xi_3\) erst mit Hilfe gewisser noch näher zu beschreibender Irrationalitäten aus den Wurzeln berechnen. Es darf demnach nicht überraschen, daß den 360 geraden Permutationen der Wurzeln nicht eine \(\mathfrak{G}_{360}\), sondern eine \(\mathfrak{G}_{3\cdot 360}\) von Substitutionen der \(\xi_1\), \(\xi_2\), \(\xi_3\) entspricht.

Zur Berechnung der \(\xi_1\), \(\xi_2\), \(\xi_3\) hat man nun zunächst die in \(\mu\) kubische Gleichung:
\[\begin{vmatrix}\mu-B_{11}, & B_{12} & B_{13}\\ B_{21}, & \mu-B_{22}, & B_{23}\\ B_{31}, & B_{32}, & \mu-B_{33}\Sic{93}\end{vmatrix}=0\tag{3}\]
zu lösen, deren Wurzeln nach \Go{or-f-FR2-7}{S. 7} die „\emph{irrationalen Invarianten}“ der Substitution \Go{or-eq-751-2}{(2)} sind. In der entwickelten Gestalt der kubischen Gleichung sind die Koeffizienten die „\emph{rationalen Invarianten}“ der Substitution \Go{or-eq-751-2}{(2)}, die gegenüber einer Transformation der Substitution unveränderlich sind. Als Funktionen der \(\alpha\) sind demnach jene Koeffizienten unveränderlich gegenüber den Permutationen der alternierenden Gruppe; sie sind demnach sogar, da sie als ganze Funktionen vierten, achten und zwölften Grades der Wurzeln \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_6\) den Grad 15 des Differenzenproduktes nicht erreichen, symmetrisch in den Wurzeln \(\alpha\) und also rational und ganz in den Koeffizienten \(a_1\), \(a_2\), \(\cdots\), \(a_6\) der Gleichung sechsten Grades. Die entwickelte Gestalt dieser Hilfsgleichung dritten Grades für \(\mu\) ist:
\[\EqKey{or-eq-753-4}\left\{\begin{aligned}&\mu^{3}-3(5-\sqrt{5})(a_1a_3-4a_4)\mu^{2}-2(3-\sqrt{5})(20a_1^{3}a_5-12a_1^{2}a_3^{2}\\ &\quad-8a_1^{2}a_2a_4+30a_1^{2}a_6-78a_1a_2a_5+123a_1a_3a_4-24\Sic{94}a_2^{2}a_4\\ &\quad-9a_2a_3^{2}-72a_2a_6+135a_3a_5-288a_4^{2})\mu-\left(16(7-3\sqrt{5})a_1^{3}a_3^{3}\right.\\ &\quad\left.+72(3-\sqrt{5})a_1a_2a_3^{3}+216(2-\sqrt{5})a_3^{4}+\cdots\right)=0,\end{aligned}\right.\tag{4}\]
wobei die nicht mehr angegebenen Terme des Absolutgliedes mindestens einen der Faktoren \(a_4\), \(a_5\), \(a_6\) enthalten\Fn{Die Berechnung der nicht angegebenen Glieder ist beschwerlich und sehr zeitraubend. \Sp{Coble} kann an der entsprechenden Stelle seiner Theorie eine fertige, aber allerdings höchst umständliche und deshalb für numerische Zwecke wenig brauchbare Hilfsgleichung dritten Grades angeben, da ihm sein Ansatz erlaubt, mit Semiinvarianten zu arbeiten.}. Da zufolge \Go{or-eq-748-7}{(7)} ff. \Go{or-f-FR2-307}{S. 307} die Diagonalglieder \(B_{11}\), \(B_{22}\), \(B_{33}\) reelle Koeffizienten haben, während \NFolio{FR2}{310}übrigens \(B_{ik}\) und \(B_{ki}\) konjugiert komplex gebaut sind, so hat die Gleichung \Go{or-eq-753-4}{(4)} ausschließlich reelle numerische Koeffizienten, d. h. es tritt nur noch \(\sqrt{5}\), aber nicht mehr \(i\sqrt{3}\) in den Koeffizienten der kubischen Gleichung \Go{or-eq-753-4}{(4)} auf.

Die grundlegende Frage, ob die kubische Hilfsgleichung \Go{or-eq-753-4}{(4)} eine Galoissche Gruppe \(\mathfrak{G}_{6}\) der Ordnung 6 hat, kann auch ohne fertige Berechnung des Absolutgliedes bejaht werden. Wäre nämlich die Quadratwurzel der Diskriminante der Gleichung \Go{or-eq-753-4}{(4)} „rational bekannt“, so würde sie dies auch dann noch sein, wenn \(a_1=0\), \(a_4=0\), \(a_5=0\), \(a_6=0\) gesetzt wird. In diesem Falle aber nimmt die kubische Gleichung \Go{or-eq-753-4}{(4)} die Gestalt an:
\[\mu^{3}+18(3-\sqrt{5})a_2a_3^{2}\mu-216(2-\sqrt{5})a_3^{4}=0\tag{5}\]
und ihre Diskriminante ist:
\[-2^{6}\cdot 3^{6}(2-\sqrt{5})^{2}a_3^{6}(4a_2^{3}+27a_3^{2}).\]
Ihre Quadratwurzel gehört also dem zunächst zugrunde zu legenden Körper \((\mathfrak{R},\penalty300  \theta,\penalty300  a_1,\penalty300  a_2,\penalty300  \cdots,\penalty300  a_6)\) nicht an. Die Lösung der Gleichung \Go{or-eq-753-4}{(4)} erfordert demnach das Ausziehen zweier Wurzeln zweiten und dritten Grades. Wir haben damit das wichtige Ergebnis gewonnen: \emph{Nach Adjunktion der ganzen algebraischen Zahl vierten Grades \(\theta\) als numerischer Irrationalität zum Körper \((\mathfrak{R},\penalty300  a_1,\penalty300  a_2,\penalty300  \cdots,\penalty300  a_6)\), ferner einer nicht mehr numerischen Quadratwurzel und einer ebensolchen Kubikwurzel}\Fn{Diese Wurzeln sind jedenfalls nicht beide „natürliche“ Irrationalitäten der Gleichung sechsten Grades, da sonst die Valentinergruppe nicht auf die Ordnung \(3\cdot 360\) ansteigen könnte.} [\emph{die sich bei der Auflösung der Hilfsgleichung} \Go{or-eq-753-4}{(4)} \emph{einstellen}] \emph{sind durch rationale Rechnungen, nämlich durch Auflösung linearer Gleichungen, aus den Wurzeln \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_6\) der allgemeinen Gleichung sechsten Grades} \Go{or-eq-744-3}{(3)} \Go{or-f-FR2-304}{S. 304} \emph{drei Größen \(\xi_1(\alpha)\), \(\xi_2(\alpha)\), \(\xi_3(\alpha)\) berechenbar, die bei den} 360 \emph{geraden Permutationen der Wurzeln die Valentinersubstitutionen erfahren.}

Dieser Satz begründet die Zurückführung der allgemeinen Gleichung sechsten Grades auf das Formenproblem der Valentinergruppe. Setzt man die berechneten Ausdrücke \(\xi_1(\alpha)\), \(\xi_2(\alpha)\), \(\xi_3(\alpha)\) für die Argumente \(x_1\), \(x_2\), \(x_3\) in die invarianten Formen \(F\), \(\Phi\), \(\Psi\), \(X\) der Valentinergruppe ein, so erhält man vier Ausdrücke in den Wurzeln \(\alpha\), die gegenüber den geraden Permutationen derselben unverändert bleiben und also nach Adjunktion der Quadratwurzel der Diskriminante der Gleichung sechsten Grades rational bekannt sind. \emph{Die Berechnung der \(\xi_1\), \(\xi_2\), \(\xi_3\) aus den bekannten Werten \(F\), \(\Phi\), \(\Psi\), \(X\) löst das „Formenproblem der Valentinergruppe“; dieses ist also das „Normalproblem“ oder „Galoissche Problem“, das an Stelle der „Galoisschen Resolvente“ der allgemeinen Gleichung sechsten Grades tritt.} Dem Normalcharakter entsprechend sind mit einer Lösung \(\xi_1\), \(\xi_2\), \(\xi_3\) alle „rational bekannt“, nämlich linear in der ersten Lösung darstellbar. Gegenüber der Galoisschen Resolvente liegt insofern \NFolio{FR2}{311}ein Unterschied vor, als das Formenproblem nicht den Grad 360, sondern \(3\cdot 360\) hat. Es entspricht dies dem Umstande, daß die Zurückführung der Gleichung sechsten Grades auf das fragliche Formenproblem nicht rational vollzogen werden konnte, sondern die Lösung einer kubischen Hilfsgleichung nötig machte.

\Head{\SecKey{2.4-s6}\HeadMark{2.4-h756}{§ 6. Lösung des Formenproblems der Valentinergruppe}§ 6. Lösung des Formenproblems der Valentinergruppe.}
Bei der transzendenten Lösung des Formenproblems der Valentinergruppe könnte man zunächst, den Verhältnissen bei den Gleichungen fünften Grades folgend, den Versuch machen, ein beliebiges Formenproblem durch Vollzug weiterer Adjunktionen auf ein solches mit \(F=0\) zu reduzieren. Man hätte dann den transzendenten Teil des Auflösungsprozesses der allgemeinen Gleichung sechsten Grades in der in „Autom. Funkt.“ II, 553 ff. entwickelten Theorie der \emph{Transformation dritten Grades der automorphen Funktionen der Grenzkreisgruppe von der Signatur} \((0,\penalty300  3; 2,\penalty300  4,\penalty300  5)\) unmittelbar zur Hand. Die daselbst aufgestellte Transformationsgleichung zehnten Grades und ihre beiden Resolventen sechsten Grades\Fn{Letztere sind die beiden oben (\Go{or-f-FR2-257}{S. 257} ff.) betrachteten Gleichungen sechsten Grades.} (durchweg Gleichungen mit nur \emph{einem} Parameter) wären die einfachsten Gleichungen, auf die die allgemeine Gleichung sechsten Grades reduzierbar sein würde. Dieser Abschluß der Theorie würde genau den Entwicklungen entsprechen, die \Sp{Hermite}, \Sp{Kronecker} und \Sp{Brioschi} gegen Ende der fünfziger Jahre des vorigen Jahrhunderts über die allgemeine Gleichung fünften Grades gaben.

Die Reduktion auf ein Problem mit \(F=0\) läuft geometrisch darauf hinaus, einem beliebigen Punkte \((\xi_1, \xi_2, \xi_3)\) der Ebene einen Punkt der Kurve sechsten Grades \(F=0\) kovariant zuzuordnen. Die einfachste Art, dies auszuführen, scheint die zu sein, daß man einen der sechs Schnittpunkte der linearen Polare von \((\xi_1, \xi_2, \xi_3)\) bezüglich der Kurve sechsten Grades mit dieser Kurve auswählt und dem Punkte \((\xi_1, \xi_2, \xi_3)\) zuordnet. Aber hierbei würde selbst wieder eine Gleichung sechsten Grades zu lösen sein. Bei dieser Sachlage wird man von der Reduktion auf ein Problem mit \(F=0\) absehen müssen und einen Gedankengang einschlagen, der an den Darlegungen von \Go{or-f-FR2-235}{S. 235} ff. über die transzendente Lösung des Formenproblems der Kleinschen Gruppe sein Vorbild hat.

Wir benutzen etwa die in der Relation \Go{or-eq-726-6}{(6)} \Go{or-f-FR2-297}{S. 297} miteinander verbundenen Formen \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\), \(\boldsymbol{X}\) und legen die durch die Gleichung:
\[\EqKey{or-eq-759-1}\boldsymbol{\Phi}(x_1, x_2, x_3)-\lambda\boldsymbol{F}(x_1, x_2, x_3)^{2}=0\tag{1}\]
dargestellte \emph{Schar von Kurven zwölften Grades} zugrunde. \emph{Die Kurve zwölften Grades} \Go{or-eq-759-1}{(1)} \emph{ist, abgesehen von gewissen drei Werten des Parameters \(\lambda\), irreduzibel; nur für \(\lambda=\infty\) reduziert sie sich auf die doppelt gezählte Kurve sechsten Grades \(\boldsymbol{F}=0\), und für gewisse zwei endliche} \NFolio{FR2}{312}\emph{Werte des Parameters \(\lambda\) erhalten wir je die sechs Ikosaederkegelschnitte der beiden Systeme.} Invariante Formen eines Grades \(<12\) gibt es nämlich, abgesehen von \(\boldsymbol{F}\), bei der Valentinergruppe nicht, und die kleinste Anzahl konjugierter Formen ist 6, die allein bei den beiden Systemen der Ikosaederkegelschnitte wirklich vorliegt. Die sechs Ikosaederkegelschnitte des einzelnen Systems überkreuzen sich in sechzig Punkten, die die sechzig äquivalenten Pole der zwanzig zyklischen Teiler \(\mathfrak{G}_{3}\) des zugehörigen Systems sind.

Allen Kurven der Schar \Go{or-eq-759-1}{(1)} sind als Grundpunkte gemein die 72 auf der Kurve \(\boldsymbol{F}=0\) gelegenen Pole der zyklischen Teiler \(\mathfrak{G}_{5}\), die auf der Kurve sechsten Grades die Wendepunkte sind. \emph{Im übrigen läuft durch jeden Punkt der Ebene eine und nur eine Kurve der Schar} \Go{or-eq-759-1}{(1)} \emph{hindurch.} Jede Kurve der Schar \Go{or-eq-759-1}{(1)} wird durch die 360 Kollineationen der Valentinergruppe in sich transformiert. Sie ist \emph{im allgemeinen singularitätenfrei} und hat dann \emph{das Geschlecht} \(p=55\). Tritt ein mehrfacher Punkt auf, so sind sogleich alle mit ihm äquivalenten Stellen mehrfache Punkte des gleichen Charakters. Es kommen dabei, falls wir die reduziblen Kurven ausschließen, nur das System der 36 nicht auf der Kurve \(\boldsymbol{F}=0\) gelegenen Pole der zyklischen Teiler \(\mathfrak{G}_{5}\) und das System der 45 Perspektivitätszentren in Betracht. Die durch jene 36 Pole hindurchlaufende Kurve \Go{or-eq-759-1}{(1)} hat daselbst Doppelpunkte, so daß das Geschlecht auf \(p=19\) herabgeht. Desgleichen hat die durch die 45 Perspektivitätszentren hindurchlaufende Kurve \Go{or-eq-759-1}{(1)} daselbst Doppelpunkte und also das Geschlecht \(p=10\).

Wir führen nun neben der Schar \Go{or-eq-759-1}{(1)} die durch die Gleichung:
\[\boldsymbol{\Psi}(x_1, x_2, x_3)-M\boldsymbol{F}(x_1, x_2, x_3)^{5}=0\tag{2}\]
gegebene Schar von Kurven \(30^{\text{sten}}\) Grades ein, deren einzelne gleichfalls durch die 360 Kollineationen der Valentinergruppe in sich transformiert wird. Sie hat also mit der einzelnen durch \Go{or-eq-759-1}{(1)} gegebenen Kurve \(12^{\text{ten}}\) Grades 360 bezüglich der \(\mathfrak{G}_{360}\) äquivalente Punkte gemein. Demgemäß wird:
\[\EqKey{or-eq-761-3}M=\frac{\boldsymbol{\Psi}(x_1, x_2, x_3)}{\boldsymbol{F}(x_1, x_2, x_3)^{5}}\tag{3}\]
auf der einzelnen Kurve \Go{or-eq-759-1}{(1)} eine 360-wertige algebraische Funktion, die den einzelnen komplexen Wert in 360 bezüglich der \(\mathfrak{G}_{360}\) äquivalenten Stellen annimmt. Diese 360 Stellen liegen im allgemeinen getrennt, jedoch mit folgenden Ausnahmen: Erstens fallen die 360 Punkte mit \(M=\infty\) zu je fünf an den 72 Grundpunkten des Büschels \Go{or-eq-759-1}{(1)} zusammen. Zweitens liefern die 540 Schnittpunkte der ausgewählten Kurve \Go{or-eq-759-1}{(1)} mit den 45 Perspektivitätsachsen drei Systeme zu je 180 äquivalenten Punkten\Fn{Man beachte, daß die einzelne Perspektivitätsachse durch acht eine Diedergruppe bildende Kollineationen in sich übergeht, in der jedoch die fragliche Perspektivität selbst enthalten ist.}; wir haben also noch dreimal ein Zusammenfallen der \NFolio{FR2}{313}360 Punkte zu Paaren an 180 Stellen zu konstatieren. Im übrigen liegen je 360 Punkte der Kurve \Go{or-eq-759-1}{(1)} mit gleichem \(M\) getrennt, falls die Kurve \Go{or-eq-759-1}{(1)} irreduzibel ist und \(p=55\) gilt, also keiner der beiden besonderen Fälle mit \(p=19\) bzw. \(p=10\) vorliegt. Indem man in die Relation \Go{or-eq-726-6}{(6)} \Go{or-f-FR2-297}{S. 297} den Perspektivitätsachsen entsprechend \(\boldsymbol{X}=0\) einträgt und im übrigen \(\boldsymbol{\Phi}=\lambda\boldsymbol{F}^{2}\), \(\Psi\Sic{95}=M\boldsymbol{F}^{5}\) setzt, ergibt sich nach Fortheben von \(\boldsymbol{F}^{15}\) die in \(M\) kubische Gleichung:
\[\EqKey{or-eq-761-4}\begin{aligned}M^{3}&+3(3^{8}\lambda^{5}-2^{4}\cdot 3^{7}\cdot 5\lambda^{4}+2^{4}\cdot 3^{5}\cdot 5\cdot 31\lambda^{3}-2^{7}\cdot 3^{5}\cdot 5\cdot 11\lambda^{2}\\ &+2^{10}\cdot 3^{5}\cdot 5\lambda+2^{10}\cdot 31\Sic{96})M+2^{2}\cdot 3^{6}(3^{6}\cdot 5\lambda^{7}-2^{2}\cdot 3^{7}\cdot 5\lambda^{6}\\ &+2^{4}\cdot 3^{3}\cdot 773\lambda^{5}-2^{6}\cdot 3^{5}\cdot 5\cdot 11\lambda^{4}+2^{12}\cdot 3^{2}\cdot 5\cdot 7\lambda^{3}\\ &-2^{13}\cdot 3^{2}\cdot 5^{2}\lambda^{2}+2^{16}\cdot 3^{6}\Sic{97}\cdot 5\lambda-2^{18}\cdot 5)=0,\end{aligned}\tag{4}\]
deren drei Lösungen \(M=e_1\), \(e_2\), \(e_3\) die Werte der Funktion \(M\) sind, bei denen Zusammenfall je der 360 Punkte der Kurve \Go{or-eq-759-1}{(1)} zu Paaren stattfindet. Wir notieren als Ergebnis: \emph{Ist die Kurve} \Go{or-eq-759-1}{(1)} \emph{irreduzibel und liegt keiner der beiden Ausnahmefälle mit \(p=19\) und \(p=10\) vor, so wird die Kurve zwölften Grades} \Go{or-eq-759-1}{(1)} \emph{durch die Funktion} \Go{or-eq-761-3}{(3)} \emph{auf eine \(360\)-blätterige regulär verzweigte Riemannsche Fläche über der \(M\)-Ebene abgebildet, die nur an den vier Stellen \(M=e_1\), \(e_2\), \(e_3\), \(\infty\) verzweigt ist, und zwar liegen an den ersten drei Stellen je \(180\) zweiblätterige Verzweigungspunkte und \(72\) fünfblätterige bei \(M=\infty\); diese Fläche hat tatsächlich das Geschlecht \(p=55\) und gestattet der Valentinergruppe entsprechend \(360\) eindeutige Transformationen in sich.}

Nach dem Grenzkreistheorem ist die einfachste „\emph{uniformisierende Variable}“ für die algebraischen Funktionen der gewonnenen 360-blätterigen Riemannschen Fläche diejenige polymorphe Funktion, die das einzelne Blatt der Fläche auf den „\textbf{DB}“ einer Grenzkreisgruppe von der Signatur \((0,\penalty300  4; 2,\penalty300  2,\penalty300  2,\penalty300  5)\) abbildet. Die Familie dieser Grenzkreisgruppen ist zweidimensional\Fn{Man vergleiche „Autom. Funkt.“ I, 385.} entsprechend dem Umstande, daß der Faktor \(\lambda\) in \Go{or-eq-759-1}{(1)} ein \emph{komplexer} Parameter ist. In der zugehörigen Grenzkreisgruppe ist ein Normalteiler des Index 360 enthalten, dessen Quotientengruppe mit unserer \(\mathfrak{G}_{360}\) isomorph ist, und die von sich aus mittels ihres „\textbf{DB}“ zur obigen 360-blätterigen Riemannschen Fläche zurückführt.

Die transzendente Lösung des Formenproblems der Valentinergruppe hat nun aus folgenden Schritten zu geschehen: Die Werte der Formen \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\), \(\boldsymbol{X}\) gelten als rational bekannt. Der zugehörige Wert des Parameters \(\lambda\) ist aus \Go{or-eq-759-1}{(1)} zu berechnen, womit die in Betracht kommende Kurve zwölften Grades \Go{or-eq-759-1}{(1)} gewonnen ist. Durch Auflösung der Gleichung \Go{or-eq-761-4}{(4)} gewinnt man die Verzweigungsstellen \(e_1\), \(e_2\), \(e_3\) und \(\infty\) der \(M\)-Ebene. Es sind alsdann zweckmäßig an Stelle der polymorphen Funktion \(\zeta\) gleich zwei polymorphe Formen \(\zeta_1\), \(\zeta_2\) einzuführen, die man \NFolio{FR2}{314}als Lösungen einer gewissen linearen Differentialgleichung zweiter Ordnung zu erklären hat. Für diesen Teil der Theorie findet man die allgemeinen Grundlagen in „Autom. Funkt.“ II, 109 ff. entwickelt. \emph{Die Größen \(\xi_1\), \(\xi_2\), \(\xi_3\), die die Lösung des Formenproblems abgeben, sind dann eindeutige automorphe Formen der \(\zeta_1\), \(\zeta_2\), die zum Normalteiler des Index} 360 \emph{in der zugehörigen Gruppe linearer \(\zeta\)-Substitutionen gehören, und man hätte zu ihrer wirklichen Darstellung die Poincaréschen Reihen heranzuziehen.}

Will man dieses Programm wirklich durchführen, so wird man, den Erfahrungen bei den Gleichungen fünften Grades folgend, an Stelle der Grenzkreisgruppen der Signatur \((0,\penalty300  4; 2,\penalty300  2,\penalty300  2,\penalty300  5)\) besser mit denen der Signatur \((0,\penalty300  4; 2,\penalty300  2,\penalty300  2,\penalty300  \infty)\) arbeiten. Hier ändert sich grundsätzlich nichts; aber man hat den Vorteil, daß man bei der Darstellung der \(\xi_1\), \(\xi_2\), \(\xi_3\) an Stelle der Poincaréschen Reihen mit \emph{Potenzreihen} der Entwicklungsgröße:
\[e^{\frac{2i\pi\zeta}{5}}\]
arbeiten kann, die gut konvergent sind.

Was die beiden besonderen Fälle irreduzibeler Kurven \Go{or-eq-759-1}{(1)} mit den Geschlechtszahlen \(p=19\) und \(p=10\) anlangt, so artet die Signatur \((0,\penalty300  4; 2,\penalty300  2,\penalty300  2,\penalty300  5)\) in beiden Fällen durch Zusammenrücken zweier elliptischer Ecken des „\textbf{DB}“ in die Signatur \((0,\penalty300  3; 2,\penalty300  5,\penalty300  \infty)\) aus. Doch gelangt man dabei nicht zu den einfachsten polymorphen Funktionen, die man in jenen beiden Ausnahmefällen benutzen kann. Die letzteren führen vielmehr zu den beiden Signaturen \((0,\penalty300  3; 2,\penalty300  5,\penalty300  5)\) und \((0,\penalty300  3; 2,\penalty300  4,\penalty300  5)\). Jedoch sind diese Fälle, sowie auch die drei Fälle reduzibeler Kurven \Go{or-eq-759-1}{(1)} noch nicht näher untersucht.

\Head{\SecKey{2.4-s7}\HeadMark{2.4-h766}{§ 7. Theorem von Wiman}§ 7. Theorem von Wiman.}
Anhangsweise möge diesem Kapitel noch ein Bericht über sich hier anschließende Untersuchungen hinzugefügt werden. Die bisherigen algebraischen Entwicklungen ordnen sich, wie bereits wiederholt ausgeführt wurde, einer gemeinsamen von \Sp{Klein} herrührenden Auffassung unter. Die Aufgabe, eine reine Gleichung \(n^{\text{ten}}\) Grades \(x^{n}=a\) zu lösen, kleidet sich in ein „unäres Formenproblem“. Dem letzteren liegt eine „unäre Gruppe“ zugrunde, nämlich die aus der Substitution \(x'=\varepsilon x\) zu erzeugende zyklische Gruppe \(\mathfrak{G}_{n}\), unter \(\varepsilon\) eine primitive \(n^{\text{te}}\) Wurzel der Einheit verstanden. Gegeben ist der Wert \(a\) der „invarianten Form“ \(x^{n}\) der \(\mathfrak{G}_{n}\). Bei der „transzendenten Lösung“ des Formenproblems ist \(\zeta=\ln a=n\cdot\ln x\) die „uniformisierende Variable“, in der \(x\) als „eindeutige automorphe Funktion“ \(x=e^{\frac{1}{n}\zeta}\) darstellbar ist. Hieran reiht sich die „allgemeine Gleichung fünften Grades“, die auf das „binäre Formenproblem“ des Ikosaeders zurückgeführt wird, sodann die „allgemeine Gleichung sechsten \NFolio{FR2}{315}Grades“, die auf das „ternäre Formenproblem“ der Valentinergruppe zurückkommt. In den beiden letzten Fällen ist die Quadratwurzel der Diskriminante jeweils adjungiert gedacht.

Es ist nun die Frage, wie diese Entwicklung fortzusetzen ist. Zunächst ist es Klein gelungen (worauf wir noch zurückkommen), die allgemeine Gleichung siebenten Grades nach Adjunktion der Quadratwurzel der Diskriminante auf ein „quaternäres Formenproblem“ zu reduzieren. Andererseits ist es stets möglich, die Aufgabe der Lösung der allgemeinen Gleichung \(n^{\text{ten}}\) Grades als ein Formenproblem mit \((n-1)\) homogenen Variablen oder als ein solches in einem Raume von \((n-2)\) Dimensionen aufzufassen. Man hat einfach die Gleichung mit ausfallendem Gliede \((n-1)^{\text{ten}}\) Grades anzusetzen und die Wurzeln \(x_1\), \(x_2\), \(\cdots\), \(x_n\), die wegen Ausfalls des zweiten Gliedes der Gleichung die Relation:
\[x_1+x_2+\cdots+x_n=0\]
erfüllen, als überzählige Koordinaten eines \((n-2)\)-dimensionalen ebenen Raumes anzusetzen. Die Frage ist dann aber, ob sich nicht, wie in den Anfangsfällen \(n=5\), 6, 7, auch weiterhin Reduktionen auf Formenprobleme mit niedrigerer Dimensionenanzahl vollziehen lassen. \Sp{Klein} hat in seinen 1893 in Evanston bei Chicago gehaltenen Vorlesungen\Fn{Vgl. \Sp{Klein}, „Evanston Colloquium“ (New York 1894), S. 74.} die Vermutung ausgesprochen, daß eine solche Reduktion bei \(n=8\) nicht mehr möglich sei. Diese Vermutung hat \Sp{Wiman} bestätigt\Fn{„Note über die Vertauschungsgruppe von acht Dingen“, Göttinger Nachrichten von 1897, S. 55.}. Im Anschluß hieran ist es \Sp{Wiman} alsdann gelungen, das folgende grundlegende Theorem zu beweisen: \emph{Es gibt für \(n>7\) keine Kollineationsgruppe in einem Raume von weniger als \((n-2)\) Dimensionen, die mit der symmetrischen oder auch nur mit der alternierenden Permutationsgruppe des Grades \(n\) isomorph wäre}\Fn{Vgl. die Abhandlung von \Sp{Wiman}, „Über die Darstellung der symmetrischen und alternierenden Vertauschungsgruppen als Kollineationsgruppen von möglichst geringer Dimensionenanzahl“, Math. Ann. Bd. 52.}.

Es soll hier wenigstens im niedersten Falle \(n=8\) ein Beweis dieses Wimanschen Theorems ausgeführt werden, der sich in der Hauptsache an die Darstellung \Sp{Webers} in Bd. II seiner Algebra, S. 373 ff. anschließt. Es ist genug zu zeigen, daß es keine mit der alternierenden Gruppe des Grades 8 isomorphe Kollineationsgruppe in einem Raume von fünf Dimensionen (also bei sechs homogenen Variablen) geben kann. Dann gibt es daselbst auch keine mit der symmetrischen Permutationsgruppe achten Grades isomorphe Kollineationsgruppe, und um so weniger werden solche Kollineationsgruppen in einem Raume mit noch geringerer Dimensionenanzahl vorkommen. Gibt es aber für die alternierende Gruppe des Grades 8 eine isomorphe Kollineationsgruppe bei sechs homogenen Variablen, so entspricht auch jedem Teiler der ersteren \NFolio{FR2}{316}Gruppe ein isomorpher Teiler in der Kollineationsgruppe. Der zu erbringende Beweis des Wimanschen Theorems beim Grade 8 beruht darauf, daß für einen gleich zu nennenden kommutativen Teiler \(\mathfrak{G}_{8}\) der Permutationsgruppe die Annahme eines isomorphen Teilers der Kollineationsgruppe im Raume von fünf Dimensionen auf einen Widerspruch führt.

Der fragliche kommutative Teiler \(\mathfrak{G}_{8}\) enthält neben der identischen Permutation die sieben geraden Permutationen der Periode 2 der acht wieder durch \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\cdots\), \(\alpha_8\) zu bezeichnenden Wurzeln\Fn{Wir deuten hier und weiterhin die Permutationen der Wurzeln der Gleichung achten Grades nur durch die Permutationen der unteren Indizes 1, 2, 3, \(\cdots\), 8 an.}:
\[\EqKey{or-eq-770-1}\left\{\begin{aligned}S_1&=(1, 2)\cdot(3, 4)\cdot(5, 6)\cdot(7, 8),\\ S_2&=(1, 3)\cdot(2, 4)\cdot(5, 7)\cdot(6, 8),\\ S_3&=(1, 4)\cdot(2, 3)\cdot(5, 8)\cdot(6, 7),\\ S_4&=(1, 5)\cdot(2, 6)\cdot(3, 7)\cdot(4, 8),\\ S_5&=(1, 6)\cdot(2, 5)\cdot(3, 8)\cdot(4, 7),\\ S_6&=(1, 7)\cdot(2, 8)\cdot(3, 5)\cdot(4, 6),\\ S_7&=(1, 8)\cdot(2, 7)\cdot(3, 6)\cdot(4, 5).\end{aligned}\right.\tag{1}\]
Man stellt sofort das Bestehen der folgenden vier Beziehungen fest:
\[\EqKey{or-eq-770-2}\left\{\begin{aligned}&S_1\cdot S_3=S_3\cdot S_1=S_2,\quad S_1\cdot S_5=S_5\cdot S_1=S_4,\\ &S_3\cdot S_5=S_5\cdot S_3=S_6,\quad S_1\cdot S_3\cdot S_5=S_7,\end{aligned}\right.\tag{2}\]
aus denen hervorgeht, daß die Permutationen \(S_0=1\), \(S_1\), \(S_2\), \(\cdots\), \(S_7\) in der Tat eine Abelsche Gruppe \(\mathfrak{G}_{8}\) bilden, für die die drei Substitutionen \(S_1\), \(S_3\), \(S_5\) eine „Basis“ bilden (vgl. \GoV{I}{or-f-FR1-312}{I, 312}).

Ist \(\mathfrak{N}\) der Durchschnitt des Normalisators von \(\mathfrak{G}_{8}\) mit der alternierenden Gruppe, so zeigt man leicht, \emph{daß alle sieben Substitutionen} \Go{or-eq-770-1}{(1)} \emph{innerhalb \(\mathfrak{N}\) konjugiert sind.} Denn die sechs Permutationen:
\[\EqKey{or-eq-771-3}\left\{\begin{aligned}&(2, 3)\cdot(6, 7),\quad (2, 4)\cdot(6, 8),\quad (2, 5)\cdot(4, 7)\\ &(2, 6)\cdot(4, 8),\quad (2, 7)\cdot(4, 5),\quad (2, 8)\cdot(4, 6)\end{aligned}\right.\tag{3}\]
gehören dem Teiler \(\mathfrak{N}\) an und transformieren \(S_1\) bzw. in \(S_2\), \(S_3\), \(\cdots\), \(S_6\Sic{98}\), so daß alle mit \(S_1\) und also auch je zwei unter ihnen innerhalb \(\mathfrak{N}\) konjugiert sind.

Es gilt nun der folgende Hilfssatz: \emph{Sind \(S_i\), \(S_k\), \(S_l\) irgend drei verschiedene Permutationen} \Go{or-eq-770-1}{(1)}, \emph{so gibt es eine gerade Permutation \(T\), die \(S_i\) in sich und \(S_k\) in \(S_l\) transformiert:}
\[\EqKey{or-eq-772-4}T\cdot S_i\cdot T^{-1}=S_i,\quad T\cdot S_k\cdot T^{-1}=S_l.\tag{4}\]
Dieser Satz gilt allgemein, wenn er für \(i=1\) gilt. Ist nämlich:
\[\EqKey{or-eq-772-5}T\cdot S_1\cdot T^{-1}=S_1,\quad T\cdot S_k\cdot T^{-1}=S_l\tag{5}\] \NFolio{FR2}{317}für jede der 30 Kombinationen \(k\), \(l\) zweier Indizes aus der Reihe 2, 3, \(\cdots\), 7, und ist \(U\) die Permutation \Go{or-eq-771-3}{(3)}, die \(S_1\) in \(S_i\) transformiert, so setze man:
\[U\cdot T\cdot U^{-1}=T',\quad U\cdot S_k\cdot U^{-1}=S_{k'},\quad U\cdot S_l\cdot U^{-1}=S_{l'}.\]
Durch Transformation der Gleichungen \Go{or-eq-772-5}{(5)} mit \(U\) folgt dann:
\[\EqKey{or-eq-772-6}T'\cdot S_i\cdot T'^{-1}=S_i,\quad T'\cdot S_{k'}\cdot T'^{-1}=S_{l'}.\tag{6}\]
Die 30 Paare \(S_{k'}\), \(S_{l'}\) haben \(k'\gtrless i\), \(l'\gtrless i\), \(k'\gtrless l'\), da \(k\) und \(l\) von 1 und voneinander verschieden sind. Keine zwei dieser Paare sind identisch, da dies die Identität der betreffenden Paare \(S_k\), \(S_l\) zur Folge hätte. Die Gleichungen \Go{or-eq-772-6}{(6)} beziehen sich also in der Tat auf alle 30 Kombinationen \(k'\), \(l'\) zweier Indizes aus der Reihe 1, 2, \(\cdots\), \(i-1\), \(i+1\), \(\cdots\), 7. Weiter läßt sich zeigen, daß, falls der Satz für \(i=1\), \(k=2\) richtig ist, er auch für \(i=1\) und beliebige \(k\), \(l\), also allgemein besteht. Ist nämlich \(l=2\), so führt der Gebrauch von \(T^{-1}\) an Stelle von \(T\) sofort zum Falle \(k=2\) zurück. Gilt aber \(k>2\), \(l>2\), so gelten der Annahme gemäß Gleichungen:
\[\begin{aligned}T'\cdot S_1\cdot T'^{-1}&=S_1,\quad &T'\cdot S_2\cdot T'^{-1}&=S_k,\\ T''\cdot S_1\cdot T''^{-1}&=S_1,\quad &T''\cdot S_2\cdot T''^{-1}&=S_l.\end{aligned}\]
Aus ihnen ergibt sich leicht:
\[(T''\cdot T'^{-1})\cdot S_1\cdot(T'\cdot T''^{-1})=S_1,\quad (T''\cdot T'^{-1})\cdot S_k\cdot(T'\cdot T''^{-1})=S_l,\]
so daß wir unseren Satz jetzt nur noch für \(i=1\), \(k=2\) und beliebiges \(l\) zu zeigen haben. Wir finden aber leicht:
\[T\cdot S_1\cdot T^{-1}=S_1,\quad T\cdot S_2\cdot T^{-1}=S_l\]
für \(l=3\), 4, 5, 6, 7, falls wir unter \(T\) bzw. die Permutation:
\[(1, 2)\cdot(5, 6),\quad (3, 5)\cdot(4, 6),\quad (3, 6)\cdot(4, 5),\quad (3, 7)\cdot(4, 8),\quad (3, 8)\cdot(4, 7)\]
verstehen. Damit ist der Hilfssatz vollständig bewiesen. Übrigens gehören alle Permutationen \(T\) dem Teiler \(\mathfrak{N}\) an.

Wir nehmen nun an, daß eine mit der alternierenden Gruppe achten Grades isomorphe Kollineationsgruppe in sechs homogenen Variablen \(x_1\), \(x_2\), \(\cdots\), \(x_6\) existiere. In ihr haben wir dann den \(\mathfrak{N}\) und \(\mathfrak{G}_{8}\) entsprechende Teiler, die gleich wieder \(\mathfrak{N}\) und \(\mathfrak{G}_{8}\) heißen mögen; ebenso bezeichnen wir die in ihnen enthaltenen Kollineationen, wie die entsprechenden Permutationen, durch \(S_i\), \(T\), \(U\). In der einzelnen der zugehörigen Substitutionen der \(x_1\), \(x_2\), \(\cdots\), \(x_6\), die wir gleichfalls wieder \(S_i\), \(T\), \(U\) nennen, sind dann nur erst die Quotienten der Koeffizienten eindeutig bestimmt; doch denken wir diese Substitutionen irgendwie bestimmt angeschrieben. In den zwischen den Substitutionen bestehenden Relationen, die den Gleichungen \Go{or-eq-772-4}{(4)} ff. entsprechen, treten dann zunächst immer noch Ähnlichkeitssubstitutionen auf, die wir durch \(A\), \(A'\), \(\cdots\) bezeichnen. Wir erinnern daran, daß eine solche Ähnlichkeitssubstitution der \(x\) mit jeder \NFolio{FR2}{318}Substitution dieser Variablen vertauschbar ist (vgl. \Go{or-f-FR2-3}{S. 3}). Auch die Quadrate der \(S_i\) sind Ähnlichkeitssubstitutionen, da die Kollineationen \(S_i\) die Periode 2 haben.

Es besteht nun die Tatsache, \emph{daß nicht nur je zwei Kollineationen \(S_i\), \(S_k\), sondern auch die Substitutionen \(S_i\), \(S_k\) vertauschbar sind.} Zunächst haben wir für irgend drei verschiedene Indizes \(i\), \(k\), \(l\) aus der Reihe 1, 2, \(\cdots\), 7 die Gleichungen:
\[\EqKey{or-eq-774-7}S_i\cdot S_k=A\cdot S_k\cdot S_i,\tag{7}\]
\[\EqKey{or-eq-774-8}T\cdot S_i\cdot T^{-1}=A'\cdot S_i,\quad T\cdot S_k\cdot T^{-1}=A''\cdot S_l\tag{8}\]
als für die Substitutionen gültig anzusetzen. Transformiert man die Substitution \Go{or-eq-774-7}{(7)} mit \(T\) und benutzt das Produkt der Gleichungen \Go{or-eq-774-8}{(8)}, so folgt:
\[T\cdot S_iS_k\cdot T^{-1}=A\cdot A'A''\cdot S_lS_i=A'A''\cdot S_iS_l.\]
Nach Zusatz der Faktoren \(A'^{-1}\), \(A''^{-1}\) findet man:
\[\EqKey{or-eq-774-9}S_i\cdot S_l=A\cdot S_l\cdot S_i\tag{9}\]
mit der schon in \Go{or-eq-774-7}{(7)} aufgetretenen Ähnlichkeitssubstitution \(A\). Übt man \(S_i\) und dann die Substitution \Go{or-eq-774-7}{(7)} aus, so folgt, da \(S_i^{2}\) als Ähnlichkeitssubstitution mit \(S_k\) vertauschbar ist:
\[S_i\cdot S_k\cdot S_i=A\cdot S_i^{2}\cdot S_k.\tag{10}\]
Beginnt man mit \Go{or-eq-774-7}{(7)} und läßt dann \(S_i\) folgen, so gelangt man zu:
\[S_i^{2}\cdot S_k=A\cdot S_iS_kS_i=A^{2}\cdot S_i^{2}S_k.\]
Hiernach ist \(A^{2}=1\) und also \(A\) entweder die identische Substitution oder die Substitution:
\[x_1'=-x_1,\quad x_2'=-x_2,\quad \cdots,\quad x_6'=-x_6.\]
In beiden Fällen folgt aus \Go{or-eq-774-7}{(7)} und \Go{or-eq-774-9}{(9)}:
\[\EqKey{or-eq-774-11}S_k\cdot S_i=A\cdot S_i\cdot S_k,\quad S_l\cdot S_i=A\cdot S_i\cdot S_l.\tag{11}\]
An Stelle von \(S_l\) möge jetzt die Substitution \(S_k\cdot S_l\) treten, deren zugehörige Kollineation gleichfalls in der \(\mathfrak{G}_{8}\) enthalten ist. An die Stelle von \Go{or-eq-774-8}{(8)} treten dann die zwei Gleichungen:
\[\EqKey{or-eq-774-12}T'\cdot S_i\cdot T'^{-1}=A'''\cdot S_i,\quad T'\cdot S_k\cdot T'^{-1}=A''''\cdot S_kS_l.\tag{12}\]
An die Gleichungen \Go{or-eq-774-7}{(7)} und \Go{or-eq-774-12}{(12)} kann man dieselbe Überlegung anschließen wie oben an \Go{or-eq-774-7}{(7)} und \Go{or-eq-774-8}{(8)}. An Stelle von \Go{or-eq-774-9}{(9)} gelangt man zu dem Ergebnis:
\[\EqKey{or-eq-774-13}S_i\cdot S_kS_l=A\cdot S_kS_l\cdot S_i,\quad S_kS_l\cdot S_i=A\cdot S_i\cdot S_kS_l\tag{13}\]
mit der bisherigen Substitution \(A\). Übt man jetzt die Substitution \Go{or-eq-774-9}{(9)} und dann die erste Substitution \Go{or-eq-774-11}{(11)} aus und berücksichtigt, daß \(S_i^{2}\) eine Ähnlichkeitssubstitution ist, so folgt:
\[S_k\cdot S_i^{2}\cdot S_l=S_k\cdot S_l\cdot S_i^{2}=A^{2}\cdot S_iS_k\cdot S_lS_i,\quad S_k\cdot S_l\cdot S_i=S_i\cdot S_k\cdot S_l;\] \NFolio{FR2}{319}und also liefert der Vergleich mit der zweiten Gleichung \Go{or-eq-774-13}{(13)} endlich \(A=1\) und, wie zu beweisen war, \(S_i\cdot S_k=S_k\cdot S_i\), d. h. die Vertauschbarkeit auch der Substitutionen \(S\).

Nach \Go{or-f-FR2-13}{S. 13} können wir durch geeignete Auswahl des Koordinatensystems der \(x\) erreichen, daß etwa die Substitution \(S_1\) die „Normalgestalt“:
\[\EqKey{or-eq-775-14}x_1'=\mu_1x_1,\quad x_2'=\mu_2x_2,\quad x_3'=\mu_3x_3,\quad \cdots,\quad x_6'=\mu_6x_6\tag{14}\]
annimmt. Hier sind die \(\mu\) die irrationalen Invarianten oder „Multiplikatoren“ der Substitution (vgl. \Go{or-f-FR2-7}{S. 7}). Da \(S_1^{2}\) eine Ähnlichkeitssubstitution ist, so stimmen die \(\mu\), abgesehen vom Vorzeichen, miteinander überein. Wir können jetzt über die Schreibweise von \(S_1\) als Substitution so verfügen, daß die Multiplikatoren gleich \(+1\) oder \(-1\) werden\Fn{Es kann freilich immer noch der gemeinsame Faktor \(-1\) allen Koeffizienten zugefügt werden.}. Es seien \(\alpha\) Multiplikatoren gleich \(-1\) und \((6-\alpha)\) gleich \(+1\). Man kann dann die \(x\) so angeordnet denken, daß die endgültige Gestalt von \(S_1\) als Substitution diese ist:
\[\EqKey{or-eq-775-15}x_1'=-x_1,\quad \cdots,\quad x_{\alpha}'=-x_{\alpha},\quad x_{\alpha+1}'=+x_{\alpha+1},\quad \cdots,\quad x_6'=x_6.\tag{15}\]
Da \(S_1\) von der identischen Substitution verschieden ist, gehört die Anzahl \(\alpha\) dem Intervall \(1\Sic{99}<\alpha<6\) an.

Die Substitution \(S_3\) schreiben wir in der Gestalt an:
\[\EqKey{or-eq-776-16}x_i'=c_{i1}x_1+c_{i2}x_2+\cdots+c_{i6}x_6.\tag{16}\]
Fordern wir aber die Gleichheit der Substitutionen \(S_1\cdot S_3\) und \(S_3\cdot S_1\), so ergibt, falls wir \(S_1\) in der vorläufigen Gestalt \Go{or-eq-775-14}{(14)} benutzen, das Gesetz der Zusammensetzung zweier Substitutionen (vgl. \Go{or-f-FR2-3}{S. 3}):
\[\mu_ic_{ik}=\mu_k\cdot c_{ik}.\tag{17}\]
Ist somit \(\mu_i\neq\mu_k\), so verschwindet \(c_{ik}\). Aus der endgültigen Gestalt \Go{or-eq-775-15}{(15)} von \(S_1\) folgt somit, daß in der Matrix von \(S_3\) nur die \(\alpha^{2}\) links oben und die \((6-\alpha)^{2}\) rechts unten stehenden Koeffizienten von 0 verschieden sein können. Wenn wir demnach jetzt eine nur auf die \(x_1\), \(x_2\), \(\cdots\), \(x_{\alpha}\) bezogene Transformation ausüben, die diesen Teil von \(S_3\) in die „Normalgestalt“ (\Go{or-f-FR2-13}{S. 13}) überführt, so verhält sich dieser Transformation gegenüber \(S_1\) wie eine Ähnlichkeitssubstitution, behält also die Gestalt \Go{or-eq-775-15}{(15)} bei. Ebenso können wir durch eine nur auf \(x_{\alpha+1}\), \(\cdots\), \(x_6\) bezogene Transformation den Rest von \(S_3\) ohne Änderung von \(S_1\) auf die Normalgestalt bringen. Also hat \(S_3\) nun endgültig die Gestalt \Go{or-eq-775-14}{(14)}. Da man übrigens ohne Änderung von \Go{or-eq-775-15}{(15)} die \(\alpha\) ersten Koordinaten noch umordnen darf und ebenfalls die \((6-\alpha)\) letzten, so dürfen wir \(S_3\) in der Gestalt \Go{or-eq-775-14}{(14)} so annehmen, daß die \(\beta\) ersten Multiplikatoren gleich \(-1\), die dann folgenden \((\alpha-\beta)\) gleich \(+1\), die weiter folgenden \(\gamma\) Multiplikatoren gleich \(-1\) und die letzten \((6-\alpha-\gamma)\) gleich \(+1\) sind.

\NFolio{FR2}{320}Nun werde \(S_5\) in der Gestalt \Go{or-eq-776-16}{(16)} angesetzt. Wegen der Vertauschbarkeit mit \(S_1\) können wieder nur die \(\alpha^{2}\) links oben sowie die \((6-\alpha)^{2}\) rechts unten stehenden Koeffizienten von 0 verschieden sein. Nun kommt aber auch noch die Vertauschbarkeit mit \(S_3\) hinzu. In der Matrix jener \(\alpha^{2}\) Koeffizienten können erneut nur die \(\beta^{2}\) links oben und die \((\alpha-\beta)^{2}\) rechts unten stehenden Koeffizienten von 0 verschieden sein, und einen entsprechenden Schluß zieht man über die \((6-\alpha)^{2}\) letzten Koeffizienten \(c\). Es ist klar, daß wir jetzt hintereinander vier Transformationen, die sich einzeln auf \(\beta\), \(\alpha-\beta\), \(\gamma\), \(6-\alpha-\gamma\) Variable beziehen, derart ausüben können, daß ohne Änderung von \(S_1\) und \(S_3\) schließlich auch \(S_5\) die Normalgestalt \Go{or-eq-775-14}{(14)} gewinnt. Natürlich dürfen wir \(S_5\) wieder endgültig so schreiben, daß die Multiplikatoren durchweg gleich \(+1\) oder \(-1\) sind. Erinnern wir uns endlich der Gleichungen \Go{or-eq-770-2}{(2)}, welche \(S_2\), \(S_4\), \(S_6\) und \(S_7\) aus \(S_1\), \(S_3\), \(S_5\) aufbauen, so ergibt sich der Satz: \emph{Man kann die Variablen \(x\) so wählen, daß alle sieben Substitutionen \(S\) die Gestalt} \Go{or-eq-775-14}{(14)} \emph{haben, wo die Multiplikatoren \(\mu\) auf die Werte \(+1\) und \(-1\) beschränkt sind.}

Man hat nun mehrere verschiedene Typen von Substitutionen \(S\) unserer Art je nach der Anzahl \(\pi\) der positiven und \(\nu\) der negativen Multiplikatoren. Bezeichnen wir den einzelnen Typus durch das Symbol \((\pi, \nu)\), so sind diese Typen \((5, 1)\), \((4, 2)\), \((3, 3)\), \((2, 4)\) \((1, 5)\). Arbeiten wir mit Kollineationen, so dürfen wir noch einen gemeinsamen Faktor \(-1\) in die sechs Koeffizienten der einzelnen Substitution \(S\) aufnehmen. Dann aber sind die Typen \((5, 1)\) und \((1, 5)\) nicht wesentlich verschieden und ebensowenig die Typen \((4, 2)\) und \((2, 4)\), so daß wir bei den Kollineationen nur \emph{drei} wesentlich verschiedene Typen haben.

Innerhalb der Gruppe \(\mathfrak{N}\) sind die sieben Substitutionen \(S\) konjugiert; sie haben also nach \Go{or-f-FR2-7}{S. 7} gleiche Systeme von Multiplikatoren (natürlich von deren Anordnung abgesehen). Also gehören die Kollineationen \(S\) alle einem und demselben Typus an. Es kann sich um keinen der Typen \((5, 1)\), \((3, 3)\) handeln; denn zwei Substitutionen aus einem dieser Typen geben zusammengesetzt eine Substitution des Typus \((4, 2)\)\Fn{Bei den Typen \((5, 1)\), \((3, 3)\) ist die Substitutionsdeterminante \(-1\), bei \((4, 2)\) aber gleich \(+1\).}. Hiernach gehören alle sieben Substitutionen \(S\) dem Typus \((4, 2)\) an.

Man zählt leicht ab, daß es im ganzen 15 Substitutionen des Typus \((4, 2)\) gibt, die mit der identischen Substitution eine kommutative Kollineationsgruppe \(\mathfrak{G}_{16}\) liefern. Irgend drei ihrer Substitutionen, die voneinander und von der identischen Substitution verschieden sind, ergeben die Basis für einen kommutativen Teiler \(\mathfrak{G}_{8}\) der \(\mathfrak{G}_{16}\). Wir greifen nun diejenige \(\mathfrak{G}_{8}\) auf, die als Teiler in der als existierend angenommenen Kollineationsgruppe \(\mathfrak{N}\) enthalten ist. Indem wir die einzelne Substitution \(S\) kurz durch Zusammenstellung der Vorzeichen ihrer Koeffizienten bezeichnen, können wir die \(x\) so geordnet denken, daß die \(\mathfrak{G}_{8}\) eine erste \NFolio{FR2}{321}Substitution \(S_i=(-,\penalty300  -,\penalty300  +,\penalty300  +,\penalty300  +,\penalty300  +)\) enthält. Die \(\mathfrak{G}_{8}\) hat dann sicher noch eine zweite Substitution mit gleichen zwei ersten Koeffizienten. Anderenfalls enthielten\Sic{100} sie ja lauter Substitutionen, in denen die beiden ersten Koeffizienten jeweils entgegengesetzt wären; und dann würde doch durch Zusammensetzung zweier solcher Substitutionen sofort eine Substitution \(S\) entstehen, in der die beiden ersten Koeffizienten gleich sind. Da wir ohne Änderung von \(S_i\) die vier Variablen \(x_3\), \(\cdots\), \(x_6\) noch umordnen können, so dürfen wir eine zweite Substitution \(S_k\) in der Gestalt \((+,\penalty300  +,\penalty300  -,\penalty300  -,\penalty300  +,\penalty300  +)\) gegeben annehmen.

Man gehe, unter \(S_l\) irgend eine der übrigen fünf Substitutionen verstanden, auf die Gleichungen \Go{or-eq-774-8}{(8)} zurück. Kombiniert man die erste Gleichung \Go{or-eq-774-8}{(8)} mit sich selbst, so folgt \(A'^{2}=1\). Also ist \(A'\) entweder die identische Substitution oder sie wechselt gleichzeitig die Vorzeichen aller \(x\). Die letztere Möglichkeit ist ausgeschlossen, da das System der Multiplikatoren von \(S_i\) bei Transformation mit \(T\) unverändert bleibt. Es gilt also \(T\cdot S_i=S_i\cdot T\), woraus wie oben folgt, daß in \(T\) nur die vier oben links stehenden Koeffizienten und die 16 rechts unten stehenden von 0 verschieden sein können. Dann aber folgt sofort aus der zweiten Gleichung \Go{or-eq-774-8}{(8)}, daß auch in \(S_l\) die beiden ersten Koeffizienten gleich sind. Also stimmen in jeder der sieben Substitutionen \(S\) die beiden ersten Koeffizienten überein. Man wolle nun dieselbe Betrachtung nur unter Austausch der Rollen von \(S_i\) und \(S_k\) ausführen. Man findet, daß in jeder der sieben Substitutionen \(S\) auch der dritte mit dem vierten Koeffizienten übereinstimmt. Dann aber haben wir überhaupt nur mehr die drei Substitutionen zur Verfügung:
\[\begin{gathered}(-, -, +, +, +, +),\quad (+, +, -, -, +, +),\\ (+, +, +, +, -, -),\end{gathered}\]
so daß es gar keine für uns brauchbare \(\mathfrak{G}_{8}\) gibt. Damit ist endlich das Theorem von \Sp{Wiman} im Falle \(n=8\) bewiesen.

\Head{\SecKey{2.4-s8}\HeadMark{2.4-h782}{§ 8. Quaternäre Kollineationsgruppe für die allgemeine Gleichung siebenten Grades}§ 8. Quaternäre Kollineationsgruppe für die allgemeine Gleichung siebenten Grades.}
Soweit affektlose Gleichungen in Betracht kommen, ist das Programm unserer bisherigen \emph{algebraischen} Entwicklungen zufolge des Wimanschen Satzes bereits mit dem Grade 7 erschöpft. Darüber hinaus ist die algebraische Reduktion der allgemeinen Gleichung \(n^{\text{ten}}\) Grades auf ein Formenproblem von weniger als \((n-2)\) Dimensionen unmöglich, man hätte vielmehr den transzendenten Lösungsprozeß direkt an die Gleichung \(n^{\text{ten}}\) Grades selbst, die man als Formenproblem von \((n-2)\) Dimensionen aufzufassen hat, anzuschließen. Nur beim Grade 7 erscheint es noch möglich, die allgemeine Gleichung auf ein Formenproblem von weniger als fünf Variablen zurückzuführen. In der Tat ist es \Sp{Klein} gelungen, durch eine interessante liniengeometrische Betrachtung eine Kollineationsgruppe \NFolio{FR2}{322}im Raume von drei Dimensionen, also bei vier homogenen Variablen zu konstruieren, die der alternierenden Permutationsgruppe des Grades 7 isomorph ist\Fn{„Zur Theorie der allgemeinen Gleichungen sechsten und siebenten Grades“, Math. Ann., Bd. 28 (1886) oder „Ges. Abhandl.“ II, 439.}.

Um wenigstens die Grundgedanken dieser Entwicklung hier kurz zu skizzieren, nehmen wir die allgemeine Gleichung siebenten Grades der „Hauptgleichung“ fünften Grades (vgl. \Go{or-f-FR2-64}{S. 64}) entsprechend sogleich in der Gestalt an:
\[z^{7}+a_3z^{4}+a_4z^{3}+a_5z^{2}+a_6z+a_7=0,\tag{1}\]
d. h. wir denken von vornherein durch Tschirnhaustransformation eine Gleichung hergestellt, in der das zweite und dritte Glied ausfällt. Die Wurzeln der Gleichung, die \(\alpha_0\), \(\alpha_1\), \(\cdots\), \(\alpha_6\) heißen mögen, genügen dann den beiden Gleichungen:
\[\EqKey{or-eq-784-2}\sum_{k=0}^{6}\alpha_k=0,\quad \sum_{k=0}^{6}\alpha_k^{2}=0.\tag{2}\]

Mittels der siebenten Wurzel der Einheit \(\varepsilon=e^{\frac{2i\pi}{7}}\) bilden wir die sechs Lagrangeschen Solventen (vgl. \GoV{I}{or-f-FR1-413}{I, 413}):
\[\beta_m=\alpha_0+\varepsilon^{m}\alpha_1+\varepsilon^{2m}\alpha_2+\varepsilon^{3m}\alpha_3+\cdots+\varepsilon^{6m}\alpha_6,\quad m=1, 2, \cdots, 6,\tag{3}\]
und finden unter Benutzung der ersten Gleichung \Go{or-eq-784-2}{(2)} die Wurzeln \(\alpha\) in den \(\beta\) umgekehrt so ausgedrückt:
\[\EqKey{or-eq-785-4}7\alpha_n=\varepsilon^{-n}\beta_1+\varepsilon^{-2n}\beta_2+\varepsilon^{-3n}\beta_3+\cdots+\varepsilon^{-6n}\beta_6,\quad n=0, 1, \cdots, 6.\tag{4}\]
Für die zweite Potenzsumme der Wurzeln \(\alpha\) finden wir bei Umrechnung auf die Größen \(\beta\):
\[7(\alpha_0^{2}+\alpha_1^{2}+\alpha_2^{2}+\cdots+\alpha_6^{2})=2(\beta_1\beta_6+\beta_2\beta_5+\beta_3\beta_4).\tag{5}\]

Unter \(S\) und \(T\) mögen die beiden folgenden Permutationen der Wurzeln \(\alpha\) verstanden werden:
\[\EqKey{or-eq-786-6}S=(\alpha_0, \alpha_1, \alpha_2, \cdots, \alpha_6),\quad T=(\alpha_3, \alpha_4).\tag{6}\]
Nach dem ersten Satze von § 6 in \GoV{I}{or-f-FR1-345}{I, 345} erzeugen diese Permutationen \(S\) und \(T\) die symmetrische Permutationsgruppe des siebenten Grades. Drückt man \(\alpha_0\) nach \Go{or-eq-784-2}{(2)} als negative Summe der übrigen Wurzeln aus, so kann man die Permutationen \Go{or-eq-786-6}{(6)} als lineare ganzzahlige Substitutionen von \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_6\) auffassen, und zwar hat dabei \(S\) die Determinante 1 und \(T\) die Determinante \(-1\). Sie erzeugen eine \(\mathfrak{G}_{5040}\) solcher Substitutionen, die der symmetrischen Permutationsgruppe siebenten Grades isomorph ist. Die unimodularen Substitutionen in dieser \(\mathfrak{G}_{5040}\) bilden einen Normalteiler \(\mathfrak{G}_{2520}\), der der alternierenden Permutationsgruppe siebenten Grades isomorph ist.

\NFolio{FR2}{323}Man wolle nun diese Gruppe \(\mathfrak{G}_{5040}\) auf die \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_6\) transformieren; die dieser Transformation dienende Substitution:
\[\beta_m=(\varepsilon^{m}-1)\alpha_1+(\varepsilon^{2m}-1)\alpha_2+\cdots+(\varepsilon^{6m}-1)\alpha_6,\tag{7}\]
wo \(m=1\), 2, \(\cdots\), 6 zu nehmen ist, ist nicht-singulär. Die Substitution \(S\) rechnet sich einfach um auf die Gestalt:
\[\EqKey{or-eq-787-8}\beta_m'=\varepsilon^{-m}\beta_m,\quad m=1, 2, \cdots, 6;\tag{8}\]
auch \(T\) ist nicht schwer anzugeben, wenn auch der Ausdruck etwas komplizierter ist. \emph{Wir gelangen zu einer \(\mathfrak{G}_{5040}\) linearer Substitutionen der \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_6\), die die linke Seite der die \(\beta\) verbindenden Gleichung:}
\[\EqKey{or-eq-787-9}\beta_1\beta_6+\beta_2\beta_5+\beta_3\beta_4=0\tag{9}\]
\emph{zur absoluten Invariante haben und zur Hälfte unimodular sind, zur Hälfte die Determinante \(-1\) haben.} Natürlich besteht der Isomorphismus zu den Permutationsgruppen siebenten Grades fort.

Die letzten Angaben gestatten nun eine sehr einfache geometrische Deutung im Raume von drei Dimensionen. Sind \(x_1\), \(x_2\), \(x_3\), \(x_4\) und \(y_1\), \(y_2\), \(y_3\), \(y_4\) die homogenen Koordinaten zweier Punkte, so sind die Plückerschen Linienkoordinaten \(p_{12}\), \(p_{13}\), \(p_{14}\), \(p_{34}\), \(p_{42}\), \(p_{23}\) der durch diese beiden Punkte hindurchlaufenden Geraden durch:
\[\EqKey{or-eq-788-10}p_{ik}=x_iy_k-x_ky_i\tag{10}\]
gegeben und durch die in den \(x\), \(y\) identische Relation
\[\EqKey{or-eq-788-11}p_{12}p_{34}+p_{13}p_{42}+p_{14}p_{23}=0\tag{11}\]
verbunden. Im übrigen sind die \(p_{ik}\) als homogene Linienkoordinaten willkürlich variabel. Wir können demnach die an die Relation \Go{or-eq-787-9}{(9)} gebundenen Größen \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_6\) als Linienkoordinaten im Raume deuten und setzen zu diesem Zwecke etwa:
\[\EqKey{or-eq-788-12}\left\{\begin{aligned}\beta_6&=p_{12},\quad &\beta_3&=p_{13},\quad &\beta_5&=p_{14},\\ \beta_1&=p_{34},\quad &\beta_4&=p_{42},\quad &\beta_2&=p_{23}.\end{aligned}\right.\tag{12}\]
Die Darstellung der Wurzeln \(\alpha\) in den Linienkoordinaten ist zufolge \Go{or-eq-785-4}{(4)} die folgende:
\[\EqKey{or-eq-788-13}7\alpha_n=\varepsilon^{n}p_{12}+\varepsilon^{4n}p_{13}+\varepsilon^{2n}p_{14}+\varepsilon^{6n}p_{34}+\varepsilon^{3n}p_{42}+\varepsilon^{5n}p_{23}.\tag{13}\]
Es besteht aber der Satz: \emph{Dem einzelnen Wertsystem \(\alpha_0\), \(\alpha_1\), \(\cdots\), \(\alpha_6\) entspricht eindeutig eine Raumgerade, gegeben durch die berechneten Koordinaten \(p_{ik}\); den \(5040\) durch die Permutationen der \(\alpha\) entstehenden Wertsystemen der Wurzeln aber entsprechen ebenso viele Raumgerade, deren Koordinaten \(p_{ik}\) durch die \(5040\) Substitutionen der oben für die \(\beta\) und also \(p_{ik}\) gewonnenen \(\mathfrak{G}_{5040}\) aus den Koordinaten einer ersten dieser Geraden entstehen.}

\NFolio{FR2}{324}Die Rückkehr zu den Punktkoordinaten macht es nötig, neben ihnen auch noch die ihnen entsprechenden Ebenenkoordinaten einzuführen. Bezeichnen wir durch \(u_1\), \(u_2\), \(u_3\), \(u_4\) und \(v_1\), \(v_2\), \(v_3\), \(v_4\) die Koordinaten zweier Ebenen, so sind die Linienkoordinaten ihrer Schnittgeraden \(q_{12}\), \(q_{13}\), \(q_{14}\), \(q_{34}\), \(q_{42}\), \(q_{23}\) durch:
\[q_{ik}=u_iv_k-u_kv_i\tag{14}\]
gegeben. Dabei gilt als Beziehung zu den Koordinaten \(p\) der gleichen Geraden\Fn{Man vergleiche betreffs der Linienkoordinaten die Lehrbücher der Raumgeometrie oder auch die Referate von E. \Sp{Müller}, „Die verschiedenen Koordinatensysteme“ in Bd. III, 1, 1 der Enzyklopädie, S. 722 ff. und von K. \Sp{Zindler}, „Algebraische Liniengeometrie“, ebenda in Bd. III, 2, 2, S. 973 ff.}:
\[\EqKey{or-eq-789-15}\left\{\begin{aligned}q_{12}&=p_{34},\quad &q_{13}&=p_{42},\quad &q_{14}&=p_{23},\\ q_{34}&=p_{12},\quad &q_{42}&=p_{13},\quad &q_{23}&=p_{14}.\end{aligned}\right.\tag{15}\]
Nach einem von \Sp{Klein} aufgestellten Satze\Fn{Vgl. „Ges. Abhandl.“ II, 272.} entspricht nun einer linearen homogenen Transformation der Linienkoordinaten \(p\), bei der die in \Go{or-eq-788-11}{(11)} links stehende quadratische Form absolut invariant ist, entweder eine Raumkollineation oder eine dualistische Transformation (Auswechselung der Punkte und Ebenen), und zwar das erste oder zweite, je nachdem die Determinante der Substitution der \(p\), deren Quadrat gleich \(+1\) ist, selbst den Wert \(+1\) oder \(-1\) hat. Nun lieferten die \(7!\) Permutationen der Wurzeln \(\alpha\) ebenso viele lineare Substitutionen der \(p_{ik}\), und zwar die \(\tfrac{1}{2}7!\) geraden Permutationen solche der Determinante 1 und der Rest solche der Determinante \(-1\). Damit erhalten wir das Hauptergebnis: \emph{Der alternierenden Permutationsgruppe der sieben Wurzeln \(\alpha\) entspricht eine isomorphe Gruppe \(\mathfrak{G}_{2520}\) von Raumkollineationen, der symmetrischen Gruppe aber ebenso eine \(\mathfrak{G}_{5040}\), die neben jenen \(2520\) Kollineationen noch ebenso viele dualistische Umformungen des Raumes enthält.}

Die erzeugenden Operationen, die den Permutationen \Go{or-eq-786-6}{(6)} entsprechen, mögen gleichfalls durch \(S\) und \(T\) bezeichnet werden. Die Permutation \(S\) ergibt zufolge \Go{or-eq-787-8}{(8)} und \Go{or-eq-788-12}{(12)} für die \(p_{ik}\) die Substitution:
\[\left\{\begin{aligned}p_{12}'&=\varepsilon p_{12},\quad &p_{13}'&=\varepsilon^{4}p_{13},\quad &p_{14}'&=\varepsilon^{2}p_{14},\\ p_{34}'&=\varepsilon^{6}p_{34},\quad &p_{42}'&=\varepsilon^{3}p_{42},\quad &p_{23}'&=\varepsilon^{5}p_{23}.\end{aligned}\right.\tag{16}\]
Die ihr entsprechende Kollineation \(S\) ist eindeutig bestimmt. Schreiben wir sie als quaternäre \(x\)-Substitution, so ergibt sich:
\[\pm x_1'=x_1,\quad \pm x_2'=\varepsilon x_2,\quad \pm x_3'=\varepsilon^{4}x_3,\quad \pm x_4'=\varepsilon^{2}x_4,\tag{17}\]
wo entweder nur die oberen oder nur die unteren Zeichen gelten. Beide Vorzeichen aber sind brauchbar. Durch die Operation \(T\), die \(\alpha_3\) und \(\alpha_4\) austauscht, wird die Gleichung \(\alpha_4-\alpha_3=0\) oder in den \(p_{ik}\) geschrieben:
\[\EqKey{or-eq-790-18}(\varepsilon^{4}-\varepsilon^{3})(p_{12}-p_{34})+(\varepsilon-\varepsilon^{6})(p_{14}-p_{23})+(\varepsilon^{2}-\varepsilon^{5})(p_{13}-p_{24}\Sic{101})=0\tag{18}\] \NFolio{FR2}{325}und damit der durch \Go{or-eq-790-18}{(18)} dargestellte lineare Komplex in sich übergeführt. Vermöge dieses Komplexes entspricht jedem Punkte des Raumes eine Ebene (und umgekehrt) und diese dualistische Umformung liefert die gesuchte Gestalt der Operation \(T\). Tragen wir die Ausdrücke \Go{or-eq-788-10}{(10)} in \Go{or-eq-790-18}{(18)} ein und ordnen nach den \(y\), so ergibt sich:
\[\begin{aligned} & y_1\left(-(\varepsilon^4-\varepsilon^3)x_2-(\varepsilon^2-\varepsilon^5)x_3-(\varepsilon-\varepsilon^6)x_4\right) \\ & +y_2\left((\varepsilon^4-\varepsilon^3)x_1+(\varepsilon-\varepsilon^6)x_3-(\varepsilon^2-\varepsilon^5)x_4\right) \\ & +y_3\left((\varepsilon^2-\varepsilon^5)x_1-(\varepsilon-\varepsilon^6)x_2+(\varepsilon^4-\varepsilon^3)x_4\right) \\ & +y_4\left((\varepsilon-\varepsilon^6)x_1+(\varepsilon^2-\varepsilon^5)x_2-(\varepsilon^4-\varepsilon^3)x_3\right)=0 \end{aligned}\]
Unter Aufnahme eines Proportionalitätsfaktors \(\sigma\) haben wir also die dualistische Umformung \(T\) des Raumes in der Gestalt anzusetzen:
\[\EqKey{or-eq-790-19}\left\{\begin{aligned} \sigma u_1&=*+(\varepsilon^4-\varepsilon^3)x_2+(\varepsilon^2-\varepsilon^5)x_3+(\varepsilon-\varepsilon^6)x_4, \\ \sigma u_2&=-(\varepsilon^4-\varepsilon^3)x_1+*-(\varepsilon-\varepsilon^6)x_3+(\varepsilon^2-\varepsilon^5)x_4, \\ \sigma u_3&=-(\varepsilon^2-\varepsilon^5)x_1+(\varepsilon-\varepsilon^6)x_2+*-(\varepsilon^4-\varepsilon^3)x_4, \\ \sigma u_4&=-(\varepsilon-\varepsilon^6)x_1-(\varepsilon^2-\varepsilon^5)x_2+(\varepsilon^4-\varepsilon^3)x_3+*, \end{aligned}\right.\tag{19}\]
wo durch die Sterne auf das Ausfallen der vier Diagonalglieder aufmerksam gemacht wird.

Zur Bestimmung des Faktors \(\sigma\) bezieht \Sp{Klein} die Substitution \(T\) auf die durch \(x_3=0\), \(x_4=0\) gegebene Kante des Koordinatentetraeders. Sie kann als Verbindungsgerade der beiden Tetraederecken:
\[\EqKey{or-eq-791-20}\left\{\begin{aligned} x_1&=\sigma, & x_2&=0, & x_3&=0, & x_4&=0, \\ y_1&=0, & y_2&=\sigma, & y_3&=0, & y_4&=0 \end{aligned}\right.\tag{20}\]
angesehen werden und hat demnach die Linienkoordinaten:
\[\EqKey{or-eq-791-21}p_{12}=\sigma^2,\quad p_{13}=0,\quad p_{14}=0,\quad p_{34}=0,\quad p_{42}=0,\quad p_{23}=0.\tag{21}\]
Den beiden Systemen von Punktkoordinaten \Go{or-eq-791-20}{(20)} entsprechen aber vermöge \Go{or-eq-790-19}{(19)} die beiden Systeme von Ebenenkoordinaten:
\[\left\{\begin{aligned} u_1&=0, & u_2&=\varepsilon^3-\varepsilon^4, & u_3&=\varepsilon^5-\varepsilon^2, & u_4&=\varepsilon^6-\varepsilon, \\ v_1&=\varepsilon^4-\varepsilon^3, & v_2&=0, & v_3&=\varepsilon-\varepsilon^6, & v_4&=\varepsilon^5-\varepsilon^2. \end{aligned}\right.\tag{22}\]
Für die Schnittgerade dieser beiden Ebenen findet man nach \Go{or-eq-789-15}{(15)} die Koordinaten:
\[\EqKey{or-eq-791-23}\left\{\begin{aligned} p_{12}&=q_{34}=-5-\varepsilon-\varepsilon^6, & p_{34}&=q_{12}=-2+\varepsilon+\varepsilon^6, \\ p_{13}&=q_{42}=-\varepsilon+\varepsilon^2+\varepsilon^5-\varepsilon^6, & p_{42}&=q_{13}=\varepsilon-\varepsilon^2-\varepsilon^5+\varepsilon^6, \\ p_{14}&=q_{23}=-\varepsilon^2+\varepsilon^3+\varepsilon^4-\varepsilon^5, & p_{23}&=q_{14}=\varepsilon^2-\varepsilon^3-\varepsilon^4+\varepsilon^5. \end{aligned}\right.\tag{23}\]
Die beiden Systeme von Koordinaten \Go{or-eq-791-21}{(21)} und \Go{or-eq-791-23}{(23)} werden also durch die Substitution \(T\) ausgetauscht. Gehen wir auf die Wurzeln \(\alpha\) zurück, \NFolio{FR2}{326}die wir auf Grund von \Go{or-eq-788-13}{(13)} berechnen, und lassen wir den unter \Go{or-eq-791-21}{(21)} gegebenen \(p_{ik}\) die Werte \(\alpha_0\), \(\alpha_1\), \(\cdots\), \(\alpha_6\) entsprechen, den unter \Go{or-eq-791-23}{(23)} gegebenen aber die Werte \(\alpha_0'\), \(\alpha_1'\), \(\cdots\), \(\alpha_6'\), so müssen die Gleichungen:
\[\begin{gathered} \alpha_0\Sic{102}=\alpha_0,\quad \alpha_1'=\alpha_1,\quad \alpha_2'=\alpha_2,\quad \alpha_3'=\alpha_4,\quad \alpha_4'=\alpha_3, \\ \alpha_5'=\alpha_5,\quad \alpha_6'=\alpha_6 \end{gathered}\]
gelten. Nun folgt aber aus \Go{or-eq-788-13}{(13)} leicht:
\[\begin{gathered} \begin{aligned} 7\alpha_0&=\sigma^2, & 7\alpha_1&=\varepsilon\sigma^2, & 7\alpha_2&=\varepsilon^2\sigma^2, & 7\alpha_3&=\varepsilon^3\sigma^2, \\ 7\alpha_4&=\varepsilon^4\sigma^2, & 7\alpha_5&=\varepsilon^5\sigma^2, & 7\alpha_6&=\varepsilon^6\sigma^2, \end{aligned} \\ \begin{aligned} 7\alpha_0'&=-7, & 7\alpha_1'&=-7\varepsilon, & 7\alpha_2'&=-7\varepsilon^2, & 7\alpha_3'&=-7\varepsilon^4, \\ 7\alpha_4'&=-7\varepsilon^3, & 7\alpha_5'&=-7\varepsilon^5, & 7\alpha_6'&=-7\varepsilon^6. \end{aligned} \end{gathered}\]
Wir finden damit nicht nur den Faktor \(\sigma=\pm i\sqrt{7}\), sondern erhalten wenigstens für die betrachteten speziellen Geraden eine Bestätigung der auf den Ansatz \Go{or-eq-790-19}{(19)} führenden Schlußweise. Als Ergebnis notieren wir: \emph{Die Gruppe \(\mathfrak{G}_{5040}\) von Kollineationen und dualistischen Umformungen des Raumes ist erzeugbar aus den beiden speziellen Operationen:}
\[\pm x_1'=x_1,\quad \pm x_2'=\varepsilon x_2,\quad \pm x_3'=\varepsilon^4x_3,\quad \pm x_4'=\varepsilon^2x_4,\tag{S}\]
\[\left\{\begin{aligned} \pm i\sqrt{7}u_1&=*+(\varepsilon^4-\varepsilon^3)x_2+(\varepsilon^2-\varepsilon^5)x_3+(\varepsilon-\varepsilon^6)x_4, \\ \pm i\sqrt{7}u_2&=-(\varepsilon^4-\varepsilon^3)x_1+*-(\varepsilon-\varepsilon^6)x_3+(\varepsilon^2-\varepsilon^5)x_4, \\ \pm i\sqrt{7}u_3&=-(\varepsilon^2-\varepsilon^5)x_1+(\varepsilon-\varepsilon^6)x_2+*-(\varepsilon^4-\varepsilon^3)x_4, \\ \pm i\sqrt{7}u_4&=-(\varepsilon-\varepsilon^6)x_1-(\varepsilon^2-\varepsilon^5)x_2+(\varepsilon^4-\varepsilon^3)x_3+*. \end{aligned}\right.\tag{T}\]
Wegen des doppelten Vorzeichens entspricht der Kollineationsgruppe \(\mathfrak{G}_{2520}\) zunächst eine \(\mathfrak{G}_{2\cdot 2520}\) quaternärer \(x\)-Substitutionen. Die Frage, ob in dieser \(\mathfrak{G}_{2\cdot 2520}\) ein mit der Kollineationsgruppe isomorpher Teiler \(\mathfrak{G}_{2520}\) von quaternären \(x\)-Substitutionen enthalten ist, hat \Sp{Klein} gerade wie die entsprechende Frage bei der Ikosaedergruppe im negativen Sinne beantwortet.

Eine genaue Untersuchung der Kollineationsgruppe \(\mathfrak{G}_{2520}\) und ihrer invarianten Formen ist noch nicht durchgeführt. Dagegen hat \Sp{Klein} im letzten Teile seiner \Go{or-f-FR2-322}{S. 322} genannten Abhandlung Ausführungen über die Zurückführung der allgemeinen Gleichung siebenten Grades auf das Formenproblem der \(\mathfrak{G}_{2520}\) gegeben.

\Head{\SecKey{2.4-s9}\HeadMark{2.4-h793}{§ 9. Bericht über weitere Untersuchungen}§ 9. Bericht über weitere Untersuchungen.}
Wenn auch bei der allgemeinen Gleichung \(n^{\text{ten}}\) Grades für \(n>7\), wie in \Go{or-2.4-s7}{§ 7} ausgeführt wurde, eine Reduktion auf ein Formenproblem von weniger als \((n-2)\) Dimensionen unmöglich erscheint, so ist doch nicht ausgeschlossen, daß bei Gleichungen mit einem Affekt noch \NFolio{FR2}{327}die bisherige Methode der Auflösung, d. h. die Zurückführung auf ein Formenproblem möglichst geringer Dimension nebst transzendenter Lösung des letzteren Erfolg verspricht. Insbesondere wird es interessieren, inwieweit hierbei die auf die Ordnung 360 nächstfolgenden beiden einfachen nicht-metazyklischen Gruppen \(\mathfrak{G}_{504}\) und \(\mathfrak{G}_{660}\) (vgl. \GoV{I}{or-f-FR1-310}{I, 310}) eine Rolle spielen mögen.

Die erste dieser beiden Gruppen ist von \Sp{Cole} gefunden\Fn{Vgl. neben den schon in \GoV{I}{or-f-FR1-310}{I, 310} genannten Arbeiten die Mitteilung „List of the substitutiongroups of nine letters“, Quarterly Journ., Bd. 26, wo die \(\mathfrak{G}_{504}\) als Permutationsgruppe von neun Dingen erklärt ist.}. Mit ihr haben sich auch \Sp{Wiman}\Fn{Am Schlusse der Note „Über die Vertauschungsgruppe von acht Dingen“, Gött. Nachr. von 1897, S. 62.} und der Verfasser\Fn{In der Abhandlung „Über eine einfache Gruppe von 504 Operationen“, Math. Ann., Bd. 52, S. 321.} beschäftigt. In der zuletzt genannten Arbeit ist eine transzendente Begründung der Gruppe \(\mathfrak{G}_{504}\) gegeben. Sie knüpft an die Grenzkreisgruppe von der Signatur \((0,\penalty300  3; 2,\penalty300  3,\penalty300  7)\), die arithmetisch erklärbar ist mittels desjenigen kubischen Körpers, der zur ganzen algebraischen Zahl:
\[\eta=e^{\frac{2i\pi}{7}}+e^{-\frac{2i\pi}{7}}\tag{1}\]
gehört. Diese Zahl \(\eta\) genügt der kubischen Resolvente:
\[\eta^3+\eta^2-2\eta-1=0\tag{2}\]
der Kreisteilungsgleichung für den siebenten Teilungsgrad. Die fragliche Grenzkreisgruppe baut sich dann aus den quadrimodularen Substitutionen:
\[S=\begin{pmatrix} A+B\sqrt{\eta-1}, & C+D\sqrt{\eta-1} \\ -C+D\sqrt{\eta-1}, & A-B\sqrt{\eta-1} \end{pmatrix}\tag{3}\]
auf, in denen \(A\), \(B\), \(C\), \(D\) ganze Zahlen jenes kubischen Körpers sind, die jedoch noch gewissen Kongruenzen \(\mkern-8mu\mon{2}\) genügen müssen. In der fraglichen Gruppe ist nun ein als Kongruenzgruppe zweiter Stufe erklärbarer Normalteiler des Index 504 enthalten, dessen Quotientengruppe gerade unsere \(\mathfrak{G}_{504}\) liefert. Es ergibt sich hierbei einmal eine sehr bequeme Art, die Struktur der \(\mathfrak{G}_{504}\) zu untersuchen, andererseits wird die \(\mathfrak{G}_{504}\) auf dem fraglichen Wege funktionentheoretisch und algebraisch zugänglich.

In letzterer Hinsicht findet man leicht, daß das zur \(\mathfrak{G}_{504}\) gehörende algebraische Problem als niederste Resolvente eine solche vom neunten Grade besitzt, die sogar in dem durch die genannte Grenzkreisgruppe gegebenen Spezialfalle als Gleichung mit einem Parameter leicht \NFolio{FR2}{328}angebbar ist\Fn{Es handelt sich um die Gleichung, mittels deren \Sp{Goursat} die Kommensurabilität der beiden Grenzkreisgruppen der Signaturen \((0,\penalty300  3; 2,\penalty300  3,\penalty300  7)\) und \((0,\penalty300  3; 2,\penalty300  7,\penalty300  7)\) zum Ausdruck bringt; vgl. dessen „Recherches sur l'équation de Kummer“, Akten der Finnischen Akad. in Helsingfors von 1888, Bd. 15, S. 90 ff.}. \Sp{Wiman} läßt a. a. O. die Möglichkeit offen, daß jene Gleichung neunten Grades auf ein Formenproblem in einem Raume von sechs Dimensionen zurückführbar sei; eine weitere Herabminderung der Dimensionenanzahl aber erklärt er als unmöglich.

Weit ausführlicher ist die Theorie der nächstfolgenden einfachen nicht-metazyklischen Gruppe \(\mathfrak{G}_{660}\) entwickelt. Die Hauptkongruenzgruppe elfter Stufe in der Modulgruppe hat den Index 660, und in der zugehörigen Quotientengruppe hat man eine erste Darstellung der \(\mathfrak{G}_{660}\). Die Gleichungen niedersten Grades, die unsere \(\mathfrak{G}_{660}\) zur Galoisschen Gruppe haben, sind demnach die Modulargleichung zwölften Grades für die Transformation elften Grades der elliptischen Funktionen und ihre beiden von \Sp{Galois} entdeckten Resolventen elften Grades. \Sp{Klein} hat diesem Gegenstande eine ausführliche Untersuchung gewidmet, die sich an seine Theorie der ternären \(\mathfrak{G}_{168}\) anschließt und mit dem gleichen Erfolge trotz erheblich größerer Schwierigkeiten zu Ende geführt ist\Fn{„Über die Transformation elfter Ordnung der elliptischen Funktionen“, Math. Ann., Bd. 15 oder „Ges. Abhandl.“ III, 140 ff.}. Es gelingt ihm, die Resolventen elften Grades, an denen sich bereits Hermite ohne endgültigen Erfolg versucht hatte, in einfachster Gestalt fertig anzugeben, und er entwickelt vor allem die Zurückführung der fraglichen Gleichungen auf ein Formenproblem in fünf Variablen\Fn{Vgl. auch die noch weit ausführlichere Darstellung in „Modulfunkt.“ II, 401 ff.}. Für die dabei eintretende Kollineationsgruppe im Raume von vier Dimensionen kommt dann freilich nur ein „spezielles Formenproblem“ zur Geltung, dem bei der ternären \(\mathfrak{G}_{168}\) das besondere Problem mit verschwindender Invariante vierten Grades \(F\) entspricht. Über das zugehörige allgemeine Formenproblem sind Untersuchungen bisher noch nicht angestellt.

Seit langer Zeit sind diese Entwicklungen ausgedehnt auf die Transformation eines beliebigen Primzahlgrades der elliptischen Funktionen. Ist \(n>11\), so ist die Modulargleichung des Grades \((n+1)\) die niederste Resolvente. Ihre Galoissche Gruppe hat die Ordnung \(\frac{1}{2}n(n^2-1)\) und ist isomorph zur Quotientengruppe, die von der Hauptkongruenzgruppe \(n^{\text{ter}}\) Stufe des Index \(\frac{1}{2}n(n^2-1)\) in der Modulgruppe geliefert wird. Die Darstellung der \(\mathfrak{G}_{168}\) und \(\mathfrak{G}_{660}\) durch Kollineationsgruppen verallgemeinert \Sp{Klein} in der Art, daß er eine mit der Galoisschen Gruppe der Modulargleichung isomorphe Kollineationsgruppe in \(\frac{1}{2}(n-1)\) Variablen konstruiert\Fn{Es ist hierüber zu verweisen auf die Abhandlungen \Sp{Kleins}, „Über gewisse Teilwerte der \(\vartheta\)-Funktion“ und „Über die elliptischen Normalkurven \(n^{\text{ter}}\) Ordnung“ in den „Ges. Abhandl.“ III, 179 und 198. Vgl. auch „Modulfunkt.“ II, 312 ff.}. Überhaupt sind die Transformations- und Teilungsgleichungen \NFolio{FR2}{329}der elliptischen Funktionen, denen von Anbeginn ab die Aufmerksamkeit der Funktionentheoretiker zugewandt war, nicht nur sehr wertvolle Beispiele zur Erläuterung der allgemeinen Grundsätze der Gleichungstheorie, sondern es haben jene Gleichungen in der geschichtlichen Entwicklung der Theorie der algebraischen Gleichungen insbesondere bei Abel und Galois eine wesentliche und sehr fördernde Rolle gespielt. Die nähere Behandlung dieser Gleichungen gehört indessen in die Theorie der elliptischen Funktionen hinein\Fn{Es sei auf den zweiten Band vom Werke des \Sp{Verfassers}: „Die elliptischen Funktionen und ihre Anwendungen“ (Leipzig 1922) verwiesen, wo man eine ausführliche Behandlung der fraglichen Gleichungen im Sinne der hier vertretenen allgemeinen Grundauffassungen der Algebra findet.}.

\selectlanguage{german}\frenchspacing
\clearpage\VolumeStart{3.1}{Dritter Abschnitt. Geometrische Anwendungen der Gruppentheorie}
\UnitStart{3.1}{PART THREE, CHAPTER 1}{3.1. Wendepunkte ebener Kurven dritten Grades}
\Source{Braunschweig: Vieweg, 1926, pp.~330--356}
\PaperTitle{\NFolio{FR2}{330}Erstes Kapitel.\NL Wendepunkte ebener Kurven dritten Grades.}
\Head{\SecKey{3.1-s1}\HeadMark{3.1-h799}{§ 1. Kovarianten der ternären kubischen Form}§ 1. Kovarianten der ternären kubischen Form.}
Es sei eine ternäre kubische Form:
\[\EqKey{or-eq-800-1}F=a_{111}x_1^3+a_{222}x_2^3+\cdots\tag{1}\]
der drei Argumente \(x_1\), \(x_2\), \(x_3\) mit unbestimmten Koeffizienten \(a_{111}\), \(a_{222}\), \(\cdots\) vorgelegt. Diese Form möge, wenn nur die Argumente hervorgehoben werden sollen, durch \(F(x_1, x_2, x_3)\) oder kürzer durch \(F(x)\), und wenn auch die Koeffizienten angedeutet werden sollen, durch \(F(x, a)\) bezeichnet werden.

Eine beliebige nicht-singuläre Substitution der drei homogenen Variablen \(x_1\), \(x_2\), \(x_3\) sei gegeben durch:
\[\EqKey{or-eq-801-2}\left\{\begin{aligned} x_1&=\alpha_{11}x_1'+\alpha_{12}x_2'+\alpha_{13}x_3', \\ x_2&=\alpha_{21}x_1'+\alpha_{22}x_2'+\alpha_{23}x_3', \\ x_3&=\alpha_{31}x_1'+\alpha_{32}x_2'+\alpha_{33}x_3'; \end{aligned}\right.\tag{2}\]
ihre Determinante werde durch \(s\) bezeichnet. Die Form \Go{or-eq-800-1}{(1)} hat alsdann gegenüber der Substitution \Go{or-eq-801-2}{(2)} drei wichtige Kovarianten: Erstens die Hessesche Determinante von \(F\):
\[\EqKey{or-eq-801-3}H(x, a)=\begin{vmatrix} \frac{\partial^2F}{\partial x_1^2}, & \frac{\partial^2F}{\partial x_1\partial x_2}, & \frac{\partial^2F}{\partial x_1\partial x_3} \\[7pt] \frac{\partial^2F}{\partial x_2\partial x_1}, & \frac{\partial^2F}{\partial x_2^2}, & \frac{\partial^2F}{\partial x_2\partial x_3} \\[7pt] \frac{\partial^2F}{\partial x_3\partial x_1}, & \frac{\partial^2F}{\partial x_3\partial x_2}, & \frac{\partial^2F}{\partial x_3^2} \end{vmatrix},\tag{3}\] \NFolio{FR2}{331}zweitens die mit den ersten Ableitungen von \(H\) gerändert\Sic{103} Hessesche Determinante von \(F\):
\[\EqKey{or-eq-801-4}J(x, a)=\begin{vmatrix} \frac{\partial^2F}{\partial x_1^2}, & \frac{\partial^2F}{\partial x_1\partial x_2}, & \frac{\partial^2F}{\partial x_1\partial x_3}, & \frac{\partial H}{\partial x_1} \\[7pt] \frac{\partial^2F}{\partial x_2\partial x_1}, & \frac{\partial^2F}{\partial x_2^2}, & \frac{\partial^2F}{\partial x_2\partial x_3}, & \frac{\partial H}{\partial x_2} \\[7pt] \frac{\partial^2F}{\partial x_3\partial x_1}, & \frac{\partial^2F}{\partial x_3\partial x_2}, & \frac{\partial^2F}{\partial x_3^2}, & \frac{\partial H}{\partial x_3} \\[7pt] \frac{\partial H}{\partial x_1}, & \frac{\partial H}{\partial x_2}, & \frac{\partial H}{\partial x_3}, & 0 \end{vmatrix},\tag{4}\]
drittens die Funktionaldeterminante von \(F\), \(H\) und \(J\):
\[\EqKey{or-eq-801-5}K(x, a)=\begin{vmatrix} \frac{\partial F}{\partial x_1}, & \frac{\partial F}{\partial x_2}, & \frac{\partial F}{\partial x_3} \\[7pt] \frac{\partial H}{\partial x_1}, & \frac{\partial H}{\partial x_2}, & \frac{\partial H}{\partial x_3} \\[7pt] \frac{\partial J}{\partial x_1}, & \frac{\partial J}{\partial x_2}, & \frac{\partial J}{\partial x_3} \end{vmatrix}.\tag{5}\]

Die Grade der Ausdrücke \(H\), \(J\), \(K\) in den Argumenten sind 3, 6, 9 und in den Koeffizienten 3, 8, 12; ihre Gewichte sind 2, 6, 9, so daß bei Ausübung der Substitution \Go{or-eq-801-2}{(2)} die Ausdrücke \(H\), \(J\) und \(K\), gebildet für die neuen Variablen \(x'\) und die neuen Koeffizienten \(a'\), mit den ursprünglichen Ausdrücken durch die Gleichungen verbunden sind:
\[\EqKey{or-eq-802-6}\left\{\begin{gathered} H(x', a')=s^2H(x, a),\quad J(x', a')=s^6J(x, a), \\ K(x', a')=s^9K(x, a), \end{gathered}\right.\tag{6}\]
während für die kubische Grundform \Go{or-eq-800-1}{(1)} die Gleichung:
\[\EqKey{or-eq-802-7}F(x', a')=F(x, a)\tag{7}\]
gilt. Übrigens behalten wir uns vor, die rechten Seiten der Gleichungen \Go{or-eq-801-3}{(3)}, \Go{or-eq-801-4}{(4)} und \Go{or-eq-801-5}{(5)} noch um numerische Faktoren zu ändern.

Die Kovarianz der Ausdrücke \Go{or-eq-801-3}{(3)}, \Go{or-eq-801-4}{(4)} und \Go{or-eq-801-5}{(5)} wurde bereits oben bei den Formen \(F\) vierten und sechsten Grades, die bei den ternären Gruppen \(\mathfrak{G}_{168}\) und \(\mathfrak{G}_{360}\) auftraten, benutzt. Das wirkliche Bestehen dieser Eigenschaft zeigt man durch Übertragung der in \GoV{I}{or-f-FR1-130}{I, 130} ausgeführten Betrachtung auf ternäre Formen. Man führt hierbei \(\xi_1\), \(\xi_2\), \(\xi_3\) als mit den \(x\) kogrediente Variable ein und knüpft an die aus \Go{or-eq-802-7}{(7)} folgende Gleichung:
\[F(x'+t\xi', a')=F(x+t\xi, a)\tag{8}\]
an, wo \(t\) ein Parameter ist. Entwickelt man beiderseits nach Potenzen von \(t\) und setzt die Koeffizienten gleich hoher Potenzen von \(t\) rechts und \NFolio{FR2}{332}links einander gleich, so ergeben sich insbesondere bei den Gliedern mit \(t\) und \(t^2\) die Gleichungen:
\[\left\{\begin{aligned} & \xi_1'\frac{\partial F(x', a')}{\partial x_1'}+\cdots+\xi_3'\frac{\partial F(x', a')}{\partial x_3'}= \\ & \xi_1\frac{\partial F(x, a)}{\partial x_1}+\cdots+\xi_3\frac{\partial F(x, a)}{\partial x_3}, \end{aligned}\right.\tag{9}\]
\[\EqKey{or-eq-803-10}\left\{\begin{aligned} & \xi_1'^2\frac{\partial^2F(x', a')}{\partial x_1'^2}+\cdots+2\xi_2'\xi_3'\frac{\partial^2F(x', a')}{\partial x_2'\partial x_3'}+\cdots= \\ & \xi_1^2\frac{\partial^2F(x, a)}{\partial x_1^2}+\cdots+2\xi_2\xi_3\frac{\partial^2F(x, a)}{\partial x_2\partial x_3}+\cdots. \end{aligned}\right.\tag{10}\]
Die Diskriminante der in \Go{or-eq-803-10}{(10)} rechts stehenden quadratischen Form der \(\xi_1\), \(\xi_2\), \(\xi_3\), die unmittelbar unsere Hessesche Form \Go{or-eq-801-3}{(3)} liefert, ist nach \GoV{I}{or-f-FR1-151}{I, 151} eine Invariante des Gewichts 2. Also sind die Kovarianz von \(H\) und die Gleichung \Go{or-eq-802-6}{(6)} für \(H\) bewiesen.

Entwickelt man die in der Gleichung:
\[H(x'+t\xi', a')=s^2H(x+t\xi, a)\]
rechts und links stehenden Ausdrücke nach Potenzen von \(t\) und setzt die Koeffizienten der in \(t\) linearen Glieder einander gleich, so ergibt sich:
\[\EqKey{or-eq-804-11}\left\{\begin{aligned} & \xi_1'\frac{\partial H(x', a')}{\partial x_1'}+\cdots+\xi_3'\frac{\partial H(x', a')}{\partial x_3'}= \\ & s^2\xi_1\left(\frac{\partial H(x, a)}{\partial x_1}+\cdots+\xi_3\frac{\partial H(x, a)}{\partial x_3}\right)\Sic{104}. \end{aligned}\right.\tag{11}\]
Aus \Go{or-eq-803-10}{(10)} und \Go{or-eq-804-11}{(11)} setzt man die Gleichung zusammen:
\[\EqKey{or-eq-804-12}\left\{\begin{aligned} & \xi_1'^2\frac{\partial^2F(x', a')}{\partial x_1'^2}+\cdots+2\xi_2'\xi_3'\frac{\partial^2F(x', a')}{\partial x_2'\partial x_3'}+\cdots \\ & \quad+\lambda'\left(\xi_1'\frac{\partial H(x', a')}{\partial x_1'}+\cdots\right)= \\ & \xi_1^2\frac{\partial^2F(x, a)}{\partial x_1^2}+\cdots+2\xi_2\xi_3\frac{\partial^2F(x, a)}{\partial x_2\partial x_3}+\cdots \\ & \quad+\lambda\left(\xi_1\frac{\partial H(x, a)}{\partial x}\Sic{105}+\cdots\right), \end{aligned}\right.\tag{12}\]
wo \(\lambda'\) eine neue Variable sein soll und:
\[\EqKey{or-eq-804-13}\lambda=s^2\lambda'\tag{13}\]
gilt. Wir fügen nun \(\lambda\) als vierte Variable den \(\xi_1\), \(\xi_2\), \(\xi_3\) bei und haben dann in \Go{or-eq-804-12}{(12)} rechts eine quaternäre quadratische Form der \(\xi_1\), \(\xi_2\), \(\xi_3\), \(\lambda\). Diese Form geht in die in \Go{or-eq-804-12}{(12)} links stehende Form durch diejenige \NFolio{FR2}{333}quaternäre Substitution über, die aus \Go{or-eq-801-2}{(2)} durch Zusatz der Gleichung \Go{or-eq-804-13}{(13)} entsteht, und deren Determinante:
\[\begin{vmatrix} \alpha_{11}, & \alpha_{12}, & \alpha_{13}, & 0 \\ \alpha_{21}, & \alpha_{22}, & \alpha_{23}, & 0 \\ \alpha_{31}, & \alpha_{32}, & \alpha_{33}, & 0 \\ 0, & 0, & 0, & s^2 \end{vmatrix}=s^3\tag{14}\]
ist. Die Diskriminante der in \Go{or-eq-804-12}{(12)} rechts stehenden Form ist aber unmittelbar unser Ausdruck \Go{or-eq-801-4}{(4)}, dessen Kovarianz und Gewicht 6 damit eine Folge der Gleichung \GoV{I}{or-eq-433-16}{(16)} in \GoV{I}{or-f-FR1-151}{I, 151} ist.

Die Kovarianz der Funktionaldeterminante und ihr Gewicht 9 sind nur durch eine einfache Rechnung beweisbar.

\Head{\SecKey{3.1-s2}\HeadMark{3.1-h806}{§ 2. Wendepunkte der ebenen Kurve dritten Grades}§ 2. Wendepunkte der ebenen Kurve dritten Grades.}
Deutet man \(x_1\), \(x_2\), \(x_3\) als homogene Koordinaten in der Ebene, so wird durch \(F=0\) eine Kurve dritten Grades dargestellt, die wir kurz als die Kurve \(F\) bezeichnen. Eine solche Kurve hat entweder das Geschlecht \(p=1\) oder \(p=0\). Der letztere besondere Fall liegt vor, wenn die Kurve einen Doppelpunkt hat. Dann verschwindet die durch Elimination der \(x\) aus den drei Gleichungen:
\[\EqKey{or-eq-807-1}\frac{\partial F}{\partial x_1}=0,\quad \frac{\partial F}{\partial x_2}=0,\quad \frac{\partial F}{\partial x_3}=0\tag{1}\]
zu gewinnende Diskriminante von \(F\). Die folgenden Entwicklungen sollen sich auf den „allgemeinen Fall“ einer doppelpunktfreien Kurve dritten Grades beziehen.

Durch Nullsetzen der zugehörigen Hesseschen Form \(H\) von \(F\) wird eine zweite Kurve dritten Grades dargestellt, die die „Hessesche Kurve“ der zugrunde gelegten Kurve \(F\) genannt wird und auch kurz als die Kurve \(H\) bezeichnet werden möge. Es soll zunächst kurz die Bedeutung dieser Kurve \(H\) für die Kurve \(F\) in Erinnerung gebracht werden.

Da die Kurve \(F\) doppelpunktfrei ist, so hat sie in jedem ihrer Punkte eine bestimmte Tangente. Wir machen durch Neuwahl der Koordinaten \(x\) einen beliebig gewählten Punkt der Kurve \(F\) zur Ecke \(x_1=0\), \(x_2=0\) des Koordinatendreiecks und wählen die Kurventangente in diesem Punkte zur Seite \(x_1=0\) dieses Dreiecks. Die Form \(F\) hat dann die besondere Gestalt:
\[\EqKey{or-eq-809-2}\begin{aligned} F&=ex_1x_3^2+(ax_1^2+2bx_1x_2+cx_2^2)x_3 \\ &\quad+(\alpha x_1^3+3\beta x_1^2x_2+3\gamma x_1x_2^2+\delta x_2^3), \end{aligned}\tag{2}\]
wo \(e\neq 0\) ist. Die drei Schnittpunkte der Geraden \(x_1=0\) mit der Kurve \(F\) bestimmen sich aus der Gleichung:
\[x_2^2(\delta x_2+cx_3)=0.\] \NFolio{FR2}{334}Wir schließen hieraus, daß im Punkte \(x_1=0\), \(x_2=0\) stets und nur dann ein Wendepunkt der Kurve \(F\) vorliegt, wenn \(c=0\) gilt.

Für die Hessesche Form \(H\) der Form \Go{or-eq-809-2}{(2)} berechnet man:
\[-\frac{1}{8}H=ce^2x_3^3+\left((ace-b^2e+3e^2\gamma)x_1+3e^2\delta x_2\right)x_3^2+\cdots.\tag{3}\]
Soll die Hessesche Kurve auch durch den Punkt \(x_1=0\), \(x_2=0\) der Kurve \(F\) hindurchlaufen, so muß \(ce^2=0\) sein, also muß, da \(e\neq 0\) ist, \(c\) verschwinden. Auch läuft sie, falls \(c=0\) zutrifft, sicher durch diesen Punkt \(x_1=0\), \(x_2=0\) hindurch: \emph{Die Hessesche Kurve \(H\) der gegebenen Kurve \(F\) läuft durch jeden Wendepunkt dieser Kurve hindurch, und umgekehrt ist jeder Schnittpunkt der Kurve \(H\) mit der Kurve \(F\) ein Wendepunkt der letzteren.} Eine Berührung beider Kurven kann an der fraglichen Stelle nicht vorkommen. Es ist nämlich die Tangente der Kurve \(H\) daselbst durch:
\[(3e\gamma-b^2)x_1+3e\delta x_2=0\]
gegeben. Soll sie also mit der Kurve \(F\) die Tangente gemein haben, so würde \(\delta=0\) sein müssen. Für \(c=0\), \(\delta=0\) aber würde die Form \(F\) reduzibel werden, was nicht zutreffen sollte. Beide Kurven haben also neun getrennte Punkte gemein. Hieraus ergibt sich, \emph{daß eine doppelpunktfreie Kurve dritten Grades neun getrennt liegende Wendepunkte hat.}

Man wähle jetzt ein neues Koordinatensystem in der Art aus, daß die Gleichungen \(x_1=0\) und \(x_2=0\) die Wendetangenten in zwei beliebigen Wendepunkten der Kurve \(F\) liefern, während die Gerade \(x_3=0\) die Verbindungslinie dieser Wendepunkte darstellt. Die Form \(F\) nimmt dann eine Gestalt an, die sich auf das einzige Glied mit \(x_3^3\) reduziert, sowohl wenn \(x_1=0\) als auch wenn \(x_2=0\) gesetzt wird. Also gilt nunmehr:
\[\EqKey{or-eq-811-4}F=x_1x_2(ax_1+bx_2+cx_3)+ex_3^3,\tag{4}\]
wo wieder \(e\neq 0\) gilt. Wäre hier etwa \(a=0\), so würde sich der Punkt \(x_2=0\), \(x_3=0\) als ein Doppelpunkt der Kurve herausstellen, dessen Koordinaten dann in der Tat den drei Gleichungen \Go{or-eq-807-1}{(1)} genügen würden. Da ein solcher Punkt nicht auftreten sollte, so gilt \(a\neq 0\); und ebenso findet man, daß auch \(b\neq 0\) ist. Der Schnittpunkt der Geraden:
\[ax_1+bx_2+cx_3=0\tag{5}\]
mit der Seite \(x_3=0\) des Koordinatendreiecks ist also von den beiden auf dieser Seite gelegenen Ecken dieses Dreiecks verschieden. Aus \Go{or-eq-811-4}{(4)} folgt, daß auch dieser Punkt ein Wendepunkt ist. Man gelangt zu dem Satze: \emph{Die Verbindungsgerade irgend zweier Wendepunkte der Kurve dritten Grades \(F\) schneidet auf dieser Kurve noch einen dritten Wendepunkt aus.}

Man bezeichnet eine solche, drei Wendepunkte auf der Kurve \(F\) ausschneidende Gerade als eine „\emph{Wendelinie}“. Von jedem Wendepunkte gehen vier solche Wendelinien aus, so daß man im ganzen zwölf Wendelinien hat. \emph{Man kann die zwölf Wendelinien zu vier „Wendedreiseiten“} \NFolio{FR2}{335}\emph{in der Art zusammen ordnen, daß die drei Seiten des einzelnen dieser Wendedreiseite alle neun Wendepunkte tragen.} Man greife nämlich eine erste Wendelinie \(L_1\) beliebig auf. Von einem nicht auf ihr gelegenen Wendepunkte \(W_1\) ziehen drei Wendelinien nach den auf \(L_1\) gelegenen Wendepunkten. Die vierte von ihm ausziehende Wendelinie sei \(L_2\). Man hat dann neun Wendelinien, die die Punkte von \(L_1\) mit denen von \(L_2\) verbinden. Außer \(L_1\) und \(L_2\) bleibt nur noch eine einzige Wendelinie \(L_3\), an der kein auf \(L_1\) und \(L_2\) gelegener Wendepunkt beteiligt ist. Auf \(L_3\) liegen also die drei letzten Wendepunkte, so daß man in \(L_1\), \(L_2\), \(L_3\) ein erstes Wendedreiseit hat. Da jede Wendelinie an einem und nur einem Wendedreiseit teilnimmt, so hat man in der Tat vier solche Wendedreiseite.

\Head{\SecKey{3.1-s3}\HeadMark{3.1-h813}{§ 3. Das singuläre Koordinatensystem der Kurve dritten Grades}§ 3. Das singuläre Koordinatensystem der Kurve dritten Grades.}
Der eben angegebenen Gestalt \Go{or-eq-811-4}{(4)} der kubischen Form \(F\) liegt ein Koordinatendreieck zugrunde, dessen Seite \(x_3=0\) eine Wendelinie ist. Man kann leicht zu einem neuen Dreieck übergehen, bei dem auch die beiden anderen Seiten Wendelinien sind. Da \(a\) und \(b\) von 0 verschieden sind, haben wir in:
\[\left\{\begin{aligned} ax_1&=\varepsilon x_1'+\varepsilon^2x_2'-\frac{1}{3}cx_3', \\ bx_2&=\varepsilon^2x_1'+\varepsilon x_2'-\frac{1}{3}cx_3', \\ x_3&=x_3' \end{aligned}\right.\quad \varepsilon=e^{\frac{2i\pi}{3}}=\frac{-1+i\sqrt{3}}{2}\tag{1}\]
eine nicht-singuläre Substitution, für die man:
\[\begin{aligned} -(ax_1+bx_2+cx_3)&=x_1'+x_2'-\frac{1}{3}cx_3', \\ -ab.x_1x_2(ax_1+bx_2+cx_3)&=x_1'^3+x_2'^3-\frac{1}{27}c^3x_3'^3+cx_1'x_2'x_3', \end{aligned}\]
findet. Die kubische Form \Go{or-eq-811-4}{(4)} \Go{or-3.1-s2}{§ 2} schreibt sich also in den neuen Koordinaten so:
\[-ab\cdot F=x_1'^3+x_2'^3-(abe+\frac{1}{27}c^3)x_3'^3+cx_1'x_2'x_3'.\]
Der im dritten Gliede rechts auftretende Klammerausdruck gilt als von 0 verschieden, da die Kurve anderenfalls die Ecke \(x_1=0\), \(x_2=0\)\Sic{106} des Koordinatendreiecks zum Doppelpunkt haben würde. Die weitere Substitution:
\[-\sqrt[3]{ab}x_1''=x_1',\quad -\sqrt[3]{ab}x_2''=x_2',\quad 3\sqrt[3]{ab}x_3''=\sqrt[3]{27abe+c^3}x_3'\]
führt unsere kubische Form \(F\) bei Fortlassung der oberen Indizes an den neuen Variablen endlich in die sogenannte „\emph{Hessesche Normalgestalt}“:
\[\EqKey{or-eq-814-2}F=x_1^3+x_2^3+x_3^3+6\theta x_1x_2x_3\tag{2}\]
über, in der nur noch ein einziger durch die Gleichung:
\[-\frac{c}{\sqrt[3]{27abe+c^3}}=2\theta\tag{3}\] \NFolio{FR2}{336}gegebener Parameter \(\theta\) auftritt. Mit \Sp{Klein}\Fn{Vgl. die Abhandlung „Über die elliptischen Normalkurven der \(n^{\text{ten}}\) Ordnung“, Ges. Abhandl. III, 198, § 6.} bezeichnen wir das hiermit erreichte Koordinatensystem \(x_1\), \(x_2\), \(x_3\) als das „\emph{singuläre}“. Das Koordinatendreieck ist, wie bemerkt, ein \emph{Wendedreiseit.} Die Seite \(x_3=0\) ist die bisher schon benutzte Wendelinie, und aus der Symmetrie der Gleichung \Go{or-eq-814-2}{(2)} in den \(x_1\), \(x_2\), \(x_3\) geht hervor, daß auch die beiden anderen Seiten solche Linien sein müssen.

Sieht man projektiv verwandte Kurven als nicht wesentlich verschieden an, \emph{so gibt es zufolge} \Go{or-eq-814-2}{(2)} \emph{nur einfach unendlich viele wesentlich verschiedene doppelpunktfreie Kurven dritten Grades, die insgesamt als die Kurven des Büschels} \Go{or-eq-814-2}{(2)} \emph{mit dem Parameter \(\theta\) darstellbar sind.} Diesem Büschel gehört mit der einzelnen Kurve stets auch deren Hessesche Kurve an, da sich die Hessesche Form der Form \Go{or-eq-814-2}{(2)} nach Fortnahme des numerischen Faktors 216 zu:
\[H=-\theta^2(x_1^3+x_2^3+x_3^3)+(2\theta^3+1)x_1x_2x_3\tag{4}\]
berechnet. Man kann demnach auch von einer partikulären Kurve \Go{or-eq-814-2}{(2)} aus das ganze Büschel durch die Gleichung:
\[\varkappa F+\lambda H=0\tag{5}\]
mit dem Parameter \(\varkappa:\lambda\) darstellen\Fn{Man hat hier das sogenannte „syzygetische Büschel“ von Kurven dritten Grades vor sich.}. Die neun Grundpunkte des Büschels sind die allen Kurven des Büschels gemeinsamen neun Wendepunkte unserer Kurven, deren Koordinaten die folgenden sind:
\[\EqKey{or-eq-815-6}\left\{\begin{aligned} & (0, 1, -1), & & (0, \varepsilon, -\varepsilon^2), & & (0, \varepsilon^2, -\varepsilon), \\ & (-1, 0, 1), & & (-\varepsilon^2, 0, \varepsilon), & & (-\varepsilon, 0, \varepsilon^2), \\ & (1, -1, 0), & & (\varepsilon, -\varepsilon^2, 0), & & (\varepsilon^2, -\varepsilon, 0). \end{aligned}\right.\tag{6}\]
Die zwölf Wendelinien haben die Gleichungen:
\[\left\{\begin{aligned} x_1&=0, & x_2&=0, & x_3&=0, \\ x_1+x_2+x_3&=0, & x_1+\varepsilon x_2+\varepsilon^2x_3&=0, & x_1+\varepsilon^2x_2+\varepsilon x_3&=0, \\ \varepsilon x_1+x_2+x_3&=0, & x_1+\varepsilon x_2+x_3&=0, & x_1+x_2+\varepsilon x_3&=0, \\ \varepsilon^2x_1+x_2+x_3&=0, & x_1+\varepsilon^2x_2+x_3&=0, & x_1+x_2+\varepsilon^2x_3&=0. \end{aligned}\right.\tag{7}\]
Je drei Wendelinien, deren Gleichungen hier in einer Zeile stehen, liefern ein Wendedreiseit. Die vier Wendedreiseite sind demnach durch Nullsetzen der folgenden vier reduzibelen kubischen Formen darstellbar:
\[\Delta_\infty=x_1x_2x_3,\quad \Delta_\nu=x_1^3+x_2^3+x_3^3-3\varepsilon^\nu x_1x_2x_3,\quad \nu=0, 1, 2.\tag{8}\]
\emph{Die vier „Kurven“ \(\Delta=0\) sind im Kurvenbüschel \(F=0\) enthalten}\Fn{Die Kurve \(\Delta_\infty=0\) für den Wert \(\theta=\infty\) des Parameters.}, \emph{und zwar als die einzigen reduzibelen Kurven des Büschels, die man auch dadurch erklären kann, daß sie die einzigen Kurven des Büschels sind,} \NFolio{FR2}{337}\emph{deren einzelne mit ihrer Hesseschen Kurve identisch ist.} Für die „Kurve“ \(\Delta_\infty=0\) ist dies einleuchtend. Im übrigen findet man durch Nullsetzen der drei partiellen Ableitungen der Form \Go{or-eq-814-2}{(2)}:
\[\EqKey{or-eq-815-9}x_1^2=-2\theta x_2x_3,\quad x_2^2=-2\theta x_3x_1,\quad x_3^2=-2\theta x_1x_2.\tag{9}\]
Sollen diese drei Gleichungen bei endlichem \(\theta\) und nicht zugleich verschwindenden \(x\) gelten, so darf kein \(x\) verschwinden. Durch Multiplikation der drei Gleichungen \Go{or-eq-815-9}{(9)} folgt also:
\[\EqKey{or-eq-815-10}8\theta^3=-1,\quad \theta=-\frac{1}{2}\varepsilon^\nu,\quad \nu=0, 1, 2,\tag{10}\]
womit wir die drei Formen \(\Delta_\nu\) gewinnen. Soll andererseits die Hessesche Form \(H\) bis auf einen von den \(x\) unabhängigen Faktor mit der Form \(F\) identisch sein, so muß die Gleichung:
\[(2\theta^3+1)+6\theta^3=0\]
bestehen, was wieder zu den Werten \Go{or-eq-815-10}{(10)} von \(\theta\) hinführt.

\Head{\SecKey{3.1-s4}\HeadMark{3.1-h816}{§ 4. Kollineationsgruppen bei der ebenen Kurve dritten Grades}§ 4. Kollineationsgruppen bei der ebenen Kurve dritten Grades.}
Es ist einleuchtend, daß diejenigen Kollineationen, die die Figur der vier Wendedreiseite in sich überführen, in ihrer Gesamtheit eine Gruppe bilden müssen. Man gelangt hierbei zu einer \emph{Kollineationsgruppe \(\mathfrak{G}_{216}\) der Ordnung 216}, die von C. \Sp{Jordan} als die „\emph{Hessesche Gruppe}“ bezeichnet wurde\Fn{Diese \(\mathfrak{G}_{216}\) und ihre Teiler waren die einzigen wesentlich neuen ternären Kollineationsgruppen, die Jordan bei seinen Untersuchungen über endliche ternäre Gruppen (vgl. \Go{or-f-FR2-182}{S. 182}) auffand.}. \emph{Die Hessesche Gruppe enthält neben anderen Teilern vier konjugierte Teiler \(\mathfrak{G}_{54}\) und als ihren Durchschnitt einen Normalteiler \(\mathfrak{G}_{18}\).} Die Kollineationen des Normalteilers \(\mathfrak{G}_{18}\) transformieren jedes Wendedreiseit einzeln in sich und führen zugleich jede Kurve des Büschels \(F=0\) in sich selbst über. Die einzelne Gruppe \(\mathfrak{G}_{54}\) ist dadurch erklärbar, daß sie die Kollineationen der Hesseschen Gruppe enthält, die eines der vier Wendedreiseite invariant lassen.

Diese Angaben sind mittels der singulären Koordinaten sehr leicht zu bestätigen. Soll eine Kollineation das Koordinatendreieck in sich transformieren und die drei Wendedreiseite \(\Delta_\nu=0\) bis auf die Reihenfolge reproduzieren, so kann man sie in die Gestalt setzen:
\[\EqKey{or-eq-818-1}x_1'=x_i,\quad x_2'=\varepsilon^\alpha x_k,\quad x_3'=\varepsilon^\beta x_l,\quad \alpha, \beta=0, 1, 2,\tag{1}\]
wo \(i\), \(k\), \(l\) eine der sechs Anordnungen der Indizes 1, 2, 3 ist. Dies ergibt in der Tat 54 Kollineationen. Den Normalteiler \(\mathfrak{G}_{18}\) erhält man für \(\beta\equiv-\alpha \pmod{3}\).

Unter den Kollineationen \Go{or-eq-818-1}{(1)} greifen wir insbesondere die folgende durch \(S\) zu bezeichnende:
\[x_1'=x_1,\quad x_2'=x_2,\quad x_3'=\varepsilon x_3\tag{S}\] \NFolio{FR2}{338}auf und reihen ihr die weitere Kollineation an,
\[\left\{\begin{aligned} i\sqrt{3}x_1'&=x_1+x_2+x_3, \\ i\sqrt{3}x_2'&=x_1+\varepsilon x_2+\varepsilon^2x_3, \\ i\sqrt{3}x_3'&=x_1+\varepsilon^2x_2+\varepsilon x_3, \end{aligned}\right.\tag{T}\]
die unimodular geschrieben ist. Man stellt leicht fest, daß \(S\) und \(T\) folgende \emph{gerade} Permutationen der Wendedreiseite bewirken:
\[(\Delta_0, \Delta_1, \Delta_2),\tag{S}\]
\[(\Delta_\infty, \Delta_0)\cdot(\Delta_1, \Delta_2).\tag{T}\]
Aus \(S\) und \(T\) wird die gesamte alternierende Permutationsgruppe \(\mathfrak{G}_{12}\) der vier Wendedreiseite erzeugt. Es folgt: \emph{Der Normalteiler \(\mathfrak{G}_{18}\) der Hesseschen Gruppe liefert als Komplement eine \(\mathfrak{G}_{12}\), die mit der alternierenden Gruppe vierten Grades und also mit der Tetraedergruppe isomorph ist.}

Unmittelbar zur Tetraedergruppe wird man bei Rückgang auf die Form \(F\) geführt. \emph{Die Kurven \(F=0\) unseres Büschels permutieren sich gegenüber der Hesseschen Gruppe \(\mathfrak{G}_{216}\) im allgemeinen zu je zwölf; dabei gehen die zwölf Parameterwerte \(\theta\) aus einem unter ihnen durch die zwölf linearen Substitutionen der Tetraedergruppe \(\mathfrak{G}_{12}\) hervor.} Erzeugende Substitutionen dieser Tetraeder-\(\mathfrak{G}_{12}\) sind die beiden:
\[\theta'=\varepsilon\theta,\tag{S}\]
\[\theta'=\frac{-\theta+1}{2\theta+1},\tag{T}\]
die, wie man leicht feststellt, den eben mit \(S\) und \(T\) bezeichneten Kollineationen entsprechen\Fn{Man vergleiche auch die Angaben von \Go{or-f-FR2-37}{S. 37} über die Tetraedergruppe.}. Als besondere Fälle sind zu nennen erstlich die den vier Tetraederecken entsprechenden Parameterwerte:
\[\theta=\infty,\quad -\frac{1}{2},\quad -\frac{1}{2}\varepsilon,\quad -\frac{1}{2}\varepsilon^2,\tag{2}\]
die die reduzibelen Kurven dritten Grades, d. h. die Wendedreiseite liefern. Daran reihen sich die den vier Flächenmitten des Tetraeders zugehörigen Werte:
\[\theta=0,\quad 1,\quad \varepsilon,\quad \varepsilon^2,\tag{3}\]
die den sogenannten „\emph{harmonischen Fall}“ liefern\Fn{Das zur Kurve dritten Grades gehörende elliptische Gebilde läßt sich dann auf eine zweiblättrige Riemannsche Fläche mit vier Verzweigungspunkten von harmonischem Doppelverhältnis beziehen.}. In diesen beiden Fällen haben wir je nur vier bezüglich der Hesseschen Gruppe sich austauschende Kurven, deren einzelne bei 54 eine \(\mathfrak{G}_{54}\) bildenden Kollineationen invariant bleibt. Endlich haben wir noch den besonderen Fall der den Kantenmitten des Tetraeders entsprechenden sechs Werte:
\[\theta=\frac{-1\pm\sqrt{3}}{2},\quad \frac{-1\pm\sqrt{3}}{2}\varepsilon,\quad \frac{-1\pm\sqrt{3}}{2}\varepsilon^2\tag{4}\] \NFolio{FR2}{339}mit sechs bezüglich der Gruppe \(\mathfrak{G}_{216}\) sich austauschenden Kurven dritten Grades. Die einzelne dieser Kurven geht dann in sich über durch 36 eine \(\mathfrak{G}_{36}\) bildende Kollineationen; man spricht hier vom „\emph{äquianharmonischen Falle}“.

Das Formensystem der Tetraedergruppe und die Tetraedergleichung sind aus den vorstehenden Angaben sofort zu entnehmen. Wir spalten \(\theta\) in den Quotienten \(\theta_1:\theta_2\) zweier homogener Variablen \(\theta_1\), \(\theta_2\) und erklären die erste Grundform \(g_2\) der Tetraedergruppe, deren Nullpunkte die vier Flächenmitten des Tetraeders sind, durch:
\[\EqKey{or-eq-821-5}g_2=12\theta_1(\theta_1^3-\theta_2^3)\tag{5}\]
Daran reiht sich als zweite Grundform \(h\) die durch:
\[432h=\begin{vmatrix} \frac{\partial^2g_2}{\partial\theta_1^2}, & \frac{\partial^2g_2}{\partial\theta_1\partial\theta_2} \\[7pt] \frac{\partial^2g_2}{\partial\theta_2\partial\theta_1}, & \frac{\partial^2g_2}{\partial\theta_2^2} \end{vmatrix}\tag{6}\]
zu erklärende Hessesche Form von \(g_2\); sie hat entwickelt die Gestalt:
\[\EqKey{or-eq-821-7}h=-3\theta_2(8\theta_1^3+\theta_2^3)\tag{7}\]
und liefert, gleich 0 gesetzt, die vier Tetraederecken. An dritter Stelle ist die Funktionaldeterminante \(g_3\) von \(g_2\) und \(h\) zu nennen, gegeben durch:
\[-144g_3=\begin{vmatrix} \frac{\partial g_2}{\partial\theta_1}, & \frac{\partial g_2}{\partial\theta_2} \\[7pt] \frac{\partial h}{\partial\theta_1}, & \frac{\partial h}{\partial\theta_2} \end{vmatrix};\tag{8}\]
ihre entwickelte Gestalt ist:
\[\EqKey{or-eq-821-9}g_3=8\theta_1^6+20\theta_1^3\theta_2^3-\theta_2^6,\tag{9}\]
und ihre Nullpunkte sind die sechs Kantenmitten des Tetraeders. \emph{Die Formen \(g_2\), \(g_3\) und \(h\) bilden das volle Formensystem der Tetraedergruppe \(\mathfrak{G}_{12}\); sie sind aneinander gebunden durch die Relation:}
\[\EqKey{or-eq-821-10}h^3=g_2^3-27g_3^2.\tag{10}\]

Ziehen wir die Gleichungen \Go{or-eq-821-5}{(5)}, \Go{or-eq-821-7}{(7)} und \Go{or-eq-821-9}{(9)} in die Proportion:
\[\EqKey{or-eq-822-11}\begin{aligned} g_2^3:27g_3^2:h^3&=64\theta_1^3(\theta_1^3-\theta_2^3)^3 \\ &\quad:(8\theta_1^6+20\theta_1^3\theta_2^3-\theta_2^6)^2 \\ &\quad:-\theta_2^3(8\theta_1^3+\theta_2^3)^3 \end{aligned}\tag{11}\]
zusammen, so haben wir die \emph{Tetraedergleichung} gewonnen. Die in „Modulfunkt.“ I, 104 unter (1) in nicht-homogener Gestalt gegebene Tetraedergleichung geht aus \Go{or-eq-822-11}{(11)} durch die Substitution:
\[\theta_1:\theta_2=\xi:-2\tag{12}\]
hervor.

\NFolio{FR2}{340}Wir notieren noch als besonderen Satz: \emph{Eine irreduzibele und doppelpunktfreie Kurve dritten Grades gestattet, abgesehen von den beiden besonderen Fällen, die wir als harmonisch und äquianharmonisch bezeichneten, im ganzen} 18 \emph{eine \(\mathfrak{G}_{18}\) bildende Kollineationen in sich, und zwar hat man außer der identischen Kollineation acht solche der Periode} 3 \emph{und neun von der Periode} 2; \emph{die letzteren sind harmonische Perspektivitäten, die die neun Wendepunkte zu Zentren und die zugehörigen neun harmonischen Polaren zu Achsen haben}\Fn{Vom einzelnen Wendepunkte gehen außer der Wendetangente noch drei Tangenten an die Kurve. Die Berührungspunkte dieser Tangenten liegen auf einer Geraden, die die „harmonische Polare“ des Wendepunktes heißt.}. Die neun Perspektivitäten sind innerhalb der \(\mathfrak{G}_{18}\) konjugiert. Man beweise diese Angaben z. B. für den Wendepunkt der Koordinaten \(x_1=0\), \(x_2=1\), \(x_3=-1\), wo die Wendetangente und die harmonische Polare durch die Gleichungen gegeben sind:
\[2\theta x_1-x_2-x_3=0,\quad x_2-x_3=0.\tag{13}\]

\Head{\SecKey{3.1-s5}\HeadMark{3.1-h824}{§ 5. Das kanonische Koordinatensystem bei der Kurve dritten Grades}§ 5. Das kanonische Koordinatensystem bei der Kurve dritten Grades.}
Das bisher benutzte singuläre Koordinatensystem \(x_1\), \(x_2\), \(x_3\) führt zu einer Gleichung für die Kurve dritten Grades, deren Parameter \(\theta\) als eine „\emph{irrationale Invariante}“ zu bezeichnen ist. Die zwölf konjugierten Werte von \(\theta\) sind, wie wir fanden, die Lösungen der Tetraedergleichung. Es soll jetzt ein zweites Koordinatensystem eingeführt werden, das \Sp{Klein}\Fn{Vgl. die erste Note \Go{or-f-FR2-336}{S. 336}.} als „\emph{kanonisch}“ bezeichnet, und das uns zu einer Kurvengleichung mit \emph{rationalen} Invarianten hinführen wird. Die neuen Koordinaten mögen zunächst in vorläufiger Gestalt \(y_1\), \(y_2\), \(y_3\) heißen. Die Seite \(y_3=0\) soll eine Wendetangente sein, die Seite \(y_1=0\) die zugehörige harmonische Polare und die Seite \(y_2=0\) des neuen Koordinatendreiecks eine noch näher zu bestimmende Gerade durch den Berührungspunkt der gewählten Wendetangente \(y_3=0\). Indem wir den Wendepunkt der singulären Koordinaten \(x_1=0\), \(x_2=1\), \(x_3=-1\) bevorzugen, schreiben wir, den vorstehenden Angaben entsprechend:
\[\EqKey{or-eq-825-1}\left\{\begin{aligned} y_1&=x_2-x_3, \\ y_2&=2\eta x_1+x_2+x_3, \\ y_3&=2\theta x_1-x_2-x_3, \end{aligned}\right.\tag{1}\]
wo \(\eta\) noch zu wählen ist. Ebenso behalten wir uns die Änderung der \(y\) um geeignete konstante Faktoren zur endgültigen Fixierung der kanonischen Koordinaten vor.

Die Ausdrücke der alten Koordinaten in den neuen sind:
\[\left\{\begin{aligned} \sigma x_1&=y_2+y_3, \\ \sigma x_2&=(\theta+\eta)y_1+\theta y_2-\eta y_3, \\ \sigma x_3&=-(\theta+\eta)y_1+\theta y_2-\eta y_3, \end{aligned}\right.\quad \sigma=2(\theta+\eta),\tag{2}\] \NFolio{FR2}{341}wo der Proportionalitätsfaktor \(\sigma\) den rechts angegebenen Wert hat. Die bisherige auf die singulären Koordinaten bezogene Gleichung unserer Kurve dritten Grades rechnet sich auf die \(y\) um in die Gestalt:
\[\EqKey{or-eq-826-3}\left\{\begin{aligned} 6(\theta+\eta)^3y_1^2y_3&=(8\theta^3+1)y_2^3+(6\theta^3-18\theta^2\eta+3)y_2^2y_3 \\ &\quad+(12\theta\eta^2-12\theta^2\eta+3)y_2y_3^2+(6\theta\eta^2-2\eta^3+1)y_3^3. \end{aligned}\right.\tag{3}\]
Es soll nun \(\eta\) so bestimmt werden, daß rechter Hand der Koeffizient des zweiten Gliedes verschwindet:
\[\EqKey{or-eq-826-4}6\theta^3-18\theta^2\eta+3=0,\quad \eta=\frac{2\theta^3+1}{6\theta^2}.\tag{4}\]
Daraus ergeben sich für die Koeffizienten der Gleichung \Go{or-eq-826-3}{(3)} in \(\theta\) die Ausdrücke:
\[\begin{gathered} \theta+\eta=\frac{8\theta^3+1}{6\theta^2}, \\ 12\theta\eta^2-12\theta^2\eta+3=-\frac{(8\theta^3+1)(\theta^3-1)}{3\theta^3}, \\ 6\theta\eta^2-2\eta^3+1=\frac{(8\theta^3+1)(8\theta^6+20\theta^3-1)}{108\theta^6}, \end{gathered}\]
und die Gleichung \Go{or-eq-826-3}{(3)} geht nach Fortlassung eines überflüssigen Faktors in die Gestalt über:
\[\EqKey{or-eq-826-5}\left\{\begin{aligned} 3(8\theta^3+1)^2y_1^2y_3&=108\theta^6y_2^3-36\theta^3(\theta^3-1)y_2y_3^2 \\ &\quad+(8\theta^6+20\theta^3-1)y_3^3. \end{aligned}\right.\tag{5}\]

Wir spalten jetzt wieder \(\theta\) in den Quotienten der beiden homogenen Größen \(\theta_1\), \(\theta_2\) und multiplizieren die Gleichung \Go{or-eq-826-5}{(5)} mit \(\theta_2^6\); sie kann dann in die Gestalt gesetzt werden:
\[\begin{gathered} \left((8\theta_1^3+\theta_2^3)i\sqrt{3}y_1\right)^2\cdot(-y_3)=4(3\theta_1^2y_2)^3 \\ -12\theta_1(\theta_1^3-\theta_2^3)(3\theta_1^2y_2)(-y_3)^2-(8\theta_1^6+20\theta_1^3\theta_2^3-\theta_2^6)(-y_3)^3 \end{gathered}\]
Wie man sieht, treten in den beiden letzten Gliedern die Tetraederformen \(g_2\) und \(g_3\) auf. Indem wir das endgültige kanonische Koordinatensystem \(z_1\), \(z_2\), \(z_3\) durch die Festsetzung:
\[\EqKey{or-eq-827-6}(8\theta_1^3+\theta_2^3)i\sqrt{3}y_1=z_1,\quad 3\theta_1^2y_2=z_2,\quad -y_3=z_3\tag{6}\]
einführen, gewinnen wir als \emph{Gleichung der Kurve dritten Grades, bezogen auf die kanonischen Koordinaten:}
\[\EqKey{or-eq-827-7}z_1^2z_3=4z_2^3-g_2z_2z_3^2-g_3z_3^3,\tag{7}\]
wo rechter Hand diejenige Normalgestalt der binären kubischen Form gewonnen ist, die dem elliptischen Integral erster Gattung in der Weierstrassschen Gestalt entspricht\Fn{Vgl. „Ellipt. Funkt.“ I, 123 und 153 sowie die unten folgenden Angaben über die Beziehung zu den elliptischen Funktionen.}.

\NFolio{FR2}{342}Aus \Go{or-eq-827-7}{(7)} ergibt sich leicht die invariante Erklärung der zweiten Seite des kanonischen Koordinatendreiecks. Die drei Schnittpunkte der Kurve mit der harmonischen Polare \(z_1=0\), also die Berührungspunkte der drei außer der Wendetangente vom bevorzugten Wendepunkte an die Kurve laufenden Tangenten, sind durch die Nullpunkte der binären kubischen Form:
\[\varphi(z_2, z_3)=4z_2^3-g_2z_2z_3^2-g_3z_3^3\tag{8}\]
gegeben. Wir bilden nach Vorschrift von \GoV{I}{or-f-FR1-130}{I, 130} die lineare Polare dieser Form:
\[\frac{\partial\varphi}{\partial z_2}\zeta_2+\frac{\partial\varphi}{\partial z_3}\zeta_3=(12z_2^2-g_2z_3^2)\zeta_2-(2g_2z_2z_3+3g_3z_3^2)\zeta_3.\tag{9}\]
Tragen wir insbesondere dem Schnittpunkte der harmonischen Polare mit der Wendetangente entsprechend \(z_3=0\) ein, so ist der Nullpunkt der linearen Polare durch \(\zeta_2=0\) gegeben, also auf der zweiten Seite gelegen. Zusammenfassend können wir folgenden Satz zum Ausdruck bringen: \emph{Das kanonische Koordinatendreieck hat als Seite \(z_3=0\) eine Wendetangente und als Seite \(z_1=0\) die zugehörige harmonische Polare, während die Seite \(z_2=0\) als lineare Polare der Wendetangente in bezug auf die drei anderen vom Wendepunkte an die Kurve laufenden Tangenten bezeichnet werden darf.}

Die ternäre kubische Form hat zwei rationale Invarianten, die von \Sp{Aronhold} aufgestellt wurden und gewöhnlich mit \(S\) und \(T\) bezeichnet werden. Die erste ist in den unbestimmt angesetzten Koeffizienten der Form vom vierten Grade, die zweite vom sechsten Grade. Man findet die entwickelten Ausdrücke der Invarianten \(S\) und \(T\) in \Sp{Salmon-Fiedlers} „Analytischer Geometrie der höheren ebenen Kurven“\Fn{Leipzig 1873.}, S. 232 ff. der ersten Auflage. Trägt man in die daselbst gegebenen Formeln insbesondere die Koeffizienten der Form \Go{or-eq-827-7}{(7)} ein, so ergibt sich:
\[S=-\frac{4}{27}g_2,\quad T=\frac{16}{27}g_3.\tag{10}\]
Hiermit bestätigt sich die oben gemachte Angabe, \emph{daß das kanonische Koordinatensystem zu einer Gleichung der Kurve dritten Grades mit „rationalen“ Invarianten als Koeffizienten führt.} Es steht dies keineswegs im Widerspruch mit der Tatsache, daß das kanonische Koordinatendreieck selbst in \emph{neun} Arten wählbar ist; denn diese neun Dreiecke sind konjugiert bezüglich der Kollineationsgruppe \(\mathfrak{G}_{18}\) der Kurve dritten Grades in sich, so daß der Übergang von einem zu einem anderen Dreieck die Kurvengleichung unverändert läßt. Demgegenüber wurde das oben benutzte singuläre Koordinatendreieck durch jene 18 Kollineationen in sich transformiert; dem Übergang zu einem anderen singulären Koordinatendreieck entsprach demnach eine von der identischen Substitution verschiedene Tetraedersubstitution des Parameters \(\theta\).

\NFolio{FR2}{343}\Head{\SecKey{3.1-s6}\HeadMark{3.1-h830}{§ 6. Berechnung der Wendepunkte in kanonischen Koordinaten}§ 6. Berechnung der Wendepunkte in kanonischen Koordinaten.}
Unter den beiden benutzten normalen Gleichungen der Kurve dritten Grades verdient die auf das kanonische Koordinatensystem bezogene algebraisch insofern den Vorrang, als die Koeffizienten \(g_2\) und \(g_3\) als \emph{rationale} Invarianten der allgemeinen ternären kubischen Form erkannt wurden. Das \emph{Problem der Berechnung der Koordinaten der Wendepunkte} im kanonischen System kommt dann im wesentlichen auf den Übergang zum singulären Koordinatensystem hinaus und ist demnach bereits in den Formeln der letzten Paragraphen gelöst.

Im Sinne der Galoisschen Theorie kann man folgenden Satz aussprechen: \emph{Die Berechnung der kanonischen Koordinaten der neun Wendepunkte einer ebenen Kurve dritten Grades ist gleichwertig mit der Lösung des Formenproblems der Tetraedergruppe.} Dieses Problem fordert die Berechnung von \(\theta_1\), \(\theta_2\) aus gegebenen und durch die Relation \Go{or-eq-821-10}{(10)} \Go{or-f-FR2-339}{S. 339} verbundenen Werten der Tetraederformen:
\[\left\{\begin{aligned} g_2&=12\theta_1(\theta_1^3-\theta_2^3), \\ g_3&=8\theta_1^6+20\theta_1^3\theta_2^3-\theta_2^6, \\ h&=-3\theta_2(8\theta_1^3+\theta_2^3). \end{aligned}\right.\tag{1}\]
Führt man die absolute rationale Invariante \(J\) entsprechend der Gleichung:
\[J:(J-1):1=g_2^3:27g_3^2:h^3\tag{2}\]
ein, so kann man die Aufgabe auch so fassen, \emph{daß die „Tetraedergleichung“:}
\[\begin{aligned} J:(J-1):1&=64\theta^3(\theta^3-1)^3 \\ &\quad:(8\theta^6+20\theta^3-1)^2 \\ &\quad:-(8\theta^3+1)^3 \end{aligned}\tag{3}\]
\emph{zu lösen ist, was bekanntlich das Ausziehen einer Kubikwurzel und zweier Quadratwurzeln erfordert}\Fn{Vgl. „Ikos.“, S. 97 oder die Angaben in \GoV{I}{or-f-FR1-343}{I, 343} ff. über die Tetraedergruppe.}, \emph{und außerdem noch die Quadratwurzel:}
\[\EqKey{or-eq-832-4}\theta_2=\pm\sqrt{\frac{12\theta(\theta^3-1)g_3}{(8\theta^6+20\theta^3-1)g_2}}\tag{4}\]
\emph{ausgezogen werden muß.}

Hat man \(\theta\) und \(\theta_2\) berechnet, so sind \(\theta_1\) und die in \Go{or-eq-826-4}{(4)} \Go{or-f-FR2-341}{S. 341} erklärte Größe \(\eta\) rational bekannt. Man beachte weiter, daß die dritte Einheitswurzel \(\varepsilon\) eine natürliche Irrationalität der Tetraedergleichung ist. Führen wir nicht-homogene Koordinaten \(x\), \(y\) durch die Festsetzung:
\[z_1:z_2:z_3=y:x:1\tag{5}\]
ein, so wird die Kurvengleichung:
\[y^2=4x^3-g_2x-g_3.\tag{6}\] \NFolio{FR2}{344}und es liegt einer der Wendepunkte im Unendlichen. Die acht übrigen Wendepunkte haben zu Paaren gleiche Abszisse \(x\). Wir gewinnen nämlich durch Rückgang auf die singulären Koordinaten \Go{or-eq-815-6}{(6)} \Go{or-f-FR2-336}{S. 336} der Wendepunkte aus den Formeln \Go{or-eq-825-1}{(1)} und \Go{or-eq-827-6}{(6)} \Go{or-3.1-s5}{§ 5} als die vier Wendepunktsabszissen:
\[\EqKey{or-eq-833-7}x=3\theta_1^2,\quad -3\theta_1^2\frac{2\eta-1}{2\theta+1},\quad -3\theta_1^2\frac{2\eta-\varepsilon}{2\theta+\varepsilon},\quad -3\theta_1^2\frac{2\eta-\varepsilon^2}{2\theta+\varepsilon^2}.\tag{7}\]
Die beiden jeweils zugehörigen Ordinaten berechnen sich dann aus den Abszissen einfach durch die Quadratwurzeln:
\[\EqKey{or-eq-833-8}y=\pm\sqrt{4x^3-g_2x-g_3},\tag{8}\]
die natürlich nach Lösung der Tetraedergleichung und Berechnung der Quadratwurzel \Go{or-eq-832-4}{(4)} selbst „rational bekannt“ sind.

Statt mit der Tetraedergleichung zu arbeiten, kann man auch an die \emph{biquadratische Gleichung für die vier endlichen Wendepunktsabszissen} \Go{or-eq-833-7}{(7)} anknüpfen. Die Koeffizienten dieser Gleichung müssen rationale Invarianten sein. In der Tat findet man durch Berechnung der symmetrischen Grundfunktionen der vier Ausdrücke \Go{or-eq-833-7}{(7)} auf Grund der Formeln von \Go{or-3.1-s4}{§ 4} als die fragliche biquadratische Gleichung:
\[\EqKey{or-eq-834-9}x^4-\frac{1}{2}g_2x^2-g_3x-\frac{1}{48}g_2^2=0.\tag{9}\]
Nach Lösung dieser Gleichung, die die Tetraedergleichung zur Galoisschen Resolvente hat, sind dann wieder die Quadratwurzeln \Go{or-eq-833-8}{(8)} zu berechnen\Fn{Die Gleichung \Go{or-eq-834-9}{(9)} ist die spezielle Teilungsgleichung der Weierstrassschen \(\wp\)-Funktion für den dritten Teilungsgrad. Vgl. „Modulfunkt,“ II, 16 und „Ellipt. Funkt.“ II, 245.}.

\Head{\SecKey{3.1-s7}\HeadMark{3.1-h835}{§ 7. Beziehung zu den elliptischen Funktionen}§ 7. Beziehung zu den elliptischen Funktionen.}
Die doppelpunktfreie ebene Kurve dritten Grades wird bekanntlich durch elliptische Funktionen uniformisiert. Wir gehen auf diesen Gegenstand hier nur beiläufig und ohne ausführliche Beweise ein, um die einfache Darstellung der in den voraufgehenden Entwicklungen aufgetretenen Gruppen mittels des elliptischen Integrals erster Gattung und seiner Perioden anzugeben. Die \emph{uniformisierende Variable} für die Koordinaten der Punkte unserer Kurve dritten Grades ist das zu dieser Kurve gehörende algebraische Integral erster Gattung. Bei der funktionentheoretischen Sprechweise tritt an Stelle der Kurve als ihr eindeutiges Abbild die zweiblätterige Riemannsche Fläche über der Ebene der „komplexen“ Variablen \(x\), die zur algebraischen Funktion:
\[\EqKey{or-eq-836-1}y=\sqrt{4x^3-g_2x-g_3}\tag{1}\]
gehört. Die Fläche hat vier Verzweigungspunkte, die bei \(x=\infty\) und in den drei endlichen Nullpunkten \(x=e_1\), \(e_2\), \(e_3\) des Radikanden in \Go{or-eq-836-1}{(1)} \NFolio{FR2}{345}liegen. \emph{Die fragliche uniformisierende Variable ist dann einfach in Gestalt des Weierstrassschen Normalintegrals erster Gattung:}
\[\EqKey{or-eq-836-2}u=\int\limits_{\infty}^{x}\frac{dx}{\sqrt{4x^3-g_2x-g_3}},\tag{2}\]
\emph{das sich bei Gebrauch der kanonischen Koordinaten einfindet, gegeben, und die Koordinaten \(x\), \(y\) sind in \(u\) die eindeutigen elliptischen Funktionen, die Weierstrass einführte und durch:}
\[x=\wp(u),\quad y=\wp'(u)\tag{3}\]
\emph{bezeichnete}\Fn{Man vergleiche „Ellipt. Funkt.“ I, 152 und 198.}. Die Riemannsche Fläche (Kurve dritten Grades) erscheint umkehrbar eindeutig abgebildet auf ein „\emph{Periodenparallelogramm}“ der \(u\)-Ebene, das wir geradlinig und mit den Ecken \(u=0\), \(\omega_2\), \(\omega_1+\omega_2\), \(\omega_1\) annehmen, unter \(\omega_1\), \(\omega_2\) ein „primitives Periodenpaar“ des Integrals \Go{or-eq-836-2}{(2)} verstanden\Fn{Vgl. „Ellipt. Funkt.“ I, 195.}. Punkte der \(u\)-Ebene \(u\) und \(u'\), die durch eine Gleichung
\[u'=u+m_1\omega_1+m_2\omega_2\]
mit ganzen Zahlen \(m_1\), \(m_2\) zusammenhängen, liefern die gleichen Werte sowohl für \(x\) als \(y\) und ergeben also den gleichen Punkt der Kurve.

Für die Verwendung der elliptischen Funktionen in der Theorie der Kurven dritten Grades sind nun das Abelsche Theorem und das Additionstheorem der elliptischen Funktionen grundlegend. Nach dem Abelschen Theorem (vgl. „Ellipt. Funkt.“ I, 214 ff.) liegen drei Punkte der Kurve dritten Grades mit den Integralwerten \(u_1\), \(u_2\), \(u_3\) stets und nur dann auf einer Geraden, wenn die Summe \((u_1+u_2+u_3)\) ein ganzzahliges Multiplum \((m_1\omega_1+m_2\omega_2)\) der Periode ist, oder wenn (bei Gebrauch einer zahlentheoretischen Sprechweise) die Summe \((u_1+u_2+u_3)\) kongruent 0 modulis \(\omega_1\), \(\omega_2\) ist:
\[u_1+u_2+u_3\equiv 0 \pmod{\omega_1, \omega_2}.\tag{4}\]
Sollen an einer dem Werte \(u\) entsprechenden Stelle der Kurve drei konsekutive Punkte auf einer Geraden liegen, d. h. soll die Stelle einen Wendepunkt liefern, so muß \(3u\equiv 0 \pmod{\omega_1, \omega_2}\) sein. Hieraus ergibt sich sofort: \emph{Die neun Stellen:}
\[\EqKey{or-eq-837-5}u=\frac{\lambda\omega_1+\mu\omega_2}{3},\quad \lambda, \mu=0, 1, 2\tag{5}\]
\emph{des Periodenparallelogramms und nur diese liefern Wendepunkte der Kurve.} Wir können demnach die neun Wendepunkte symbolisch durch die neun Restpaare \((\lambda, \mu)\mon{3}\) darstellen. Auch die Existenz der Wendelinien ist unmittelbar einleuchtend. Es liegt nämlich mit zwei verschiedenen \NFolio{FR2}{346}Wendepunkten \((\lambda_1, \mu_1)\), \((\lambda_2, \mu_2)\) immer derjenige dritte \((\lambda_3, \mu_3)\) auf einer Geraden, für den:
\[\lambda_3\equiv-\lambda_1-\lambda_2,\quad \mu_3\equiv-\mu_1-\mu_2 \pmod{3}\]
gilt.

Infolge des Additionstheorems (vgl. „Ellipt. Funkt.“ I, 204) gelten für jeden komplexen Wert \(c\) die Gleichungen:
\[\left\{\begin{aligned} \wp(u+c)&=R_1\left(\wp(u), \wp'(u), \wp(c), \wp'(c)\right), \\ \wp'(u+c)&=R_2\left(\wp(u), \wp'(u), \wp(c), \wp'(c)\right), \end{aligned}\right.\tag{6}\]
wo rechts einfach gebaute rationale Funktionen der angegebenen Argumente stehen. Durch:
\[\left\{\begin{aligned} x'&=R_1\left(x, y, \wp(c), \wp'(c)\right), \\ y'&=R_2\left(x, y, \wp(c), \wp'(c)\right) \end{aligned}\right.\tag{7}\]
haben wir demnach eine umkehrbar eindeutige rationale Transformation der Kurve dritten Grades in sich gewonnen, die wir kurz durch die auf das Integral bezogene Gleichung \(u'=u+c\) darstellen können. Wir gewinnen bereits alle diese Transformationen, wenn wir \(c\) auf das Periodenparallelogramm einschränken; zu ihrer Darstellung werden wir also an Stelle der eben angegebenen Gleichung die Kongruenz:
\[u'\equiv u+c \pmod{\omega_1, \omega_2}\tag{8}\]
benutzen können. Diese Transformationen bilden eine „kontinuierliche Gruppe“ (unendlicher Ordnung). Sie ist auch noch erweiterungsfähig durch Zusatz der dem Zeichenwechsel von \(u\) entsprechenden Transformation \(x'=x\), \(y'=-y\). In transzendenter Gestalt haben wir diese erweiterte Gruppe durch:
\[\EqKey{or-eq-838-9}u'\equiv\pm u+c \pmod{\omega_1, \omega_2}\tag{9}\]
darzustellen. Fragt man nun, ob in dieser erweiterten Gruppe auch „Kollineationen“ auftreten können, so liefert die transzendente Theorie auch hierauf eine sehr einfache Antwort: \emph{Der Substitution} \Go{or-eq-838-9}{(9)} \emph{entspricht stets und nur dann eine Kollineation der Kurve dritten Grades in sich, wenn \(c\) der dritte Teil eines Periodenmultiplums ist; wir erhalten also eine endliche Gruppe \(\mathfrak{G}_{18}\) von Kollineationen der Kurve dritten Grades in sich, die sich transzendent durch:}
\[u'\equiv\pm u+\frac{\lambda\omega_1+\mu\omega_2}{3} \pmod{\omega_1, \omega_2}\tag{10}\]
\emph{darstellt.} Es ist nicht schwer, aus den Formeln des Additionstheorems die 18 Kollineationen unserer \(\mathfrak{G}_{18}\) in kanonischen Koordinaten zu entwickeln; man findet die Rechnung in „Modulfunkt.“ II, 249 durchgeführt.

\NFolio{FR2}{347}Die vier verschiedenen Wendepunktsabszissen \(x\), die wir durch Lösung der Gleichung \Go{or-eq-834-9}{(9)} \Go{or-f-FR2-344}{S. 344} finden, stellen sich jetzt mittels der \(\wp\)-Funktion in den Gestalten:
\[\EqKey{or-eq-839-11}x=\wp\left(\frac{\omega_1}{3}\right),\quad \wp\left(\frac{\omega_2}{3}\right),\quad \wp\left(\frac{\omega_1+\omega_2}{3}\right),\quad \wp\left(\frac{\omega_1+2\omega_2}{3}\right)\tag{11}\]
dar. Es handelt sich um die vier verschiedenen endlichen „\emph{Teilwerte der \(\wp\)-Funktion}“\emph{:}
\[x=\wp\left(\frac{\lambda\omega_1+\mu\omega_2}{3}\right)\tag{12}\]
\emph{vom dritten Teilungsgrade.} Die Gleichung \Go{or-eq-834-9}{(9)} \Go{or-f-FR2-344}{S. 344} heißt entsprechend die „\emph{spezielle Teilungsgleichung}“ der \(\wp\)-Funktion des dritten Teilungsgrades. Die Teilwerte \Go{or-eq-839-11}{(11)} sind „\emph{elliptische Modulformen}“ \emph{dritter Stufe,} insofern sie unverändert bleiben gegenüber den Substitutionen der Hauptkongruenzgruppe dritter Stufe in der Modulgruppe\Fn{Vgl. „Modulfunkt.“ II, 7 ff.}. Diese Kongruenzgruppe ist ein Normalteiler des Index 12 in der gesamten Modulgruppe, dessen Komplement \(\mathfrak{G}_{12}\) mit der Tetraedergruppe isomorph ist\Fn{Vgl. „Modulfunkt.“ I, 354.}. Auf diese Weise werden wir zur Tetraedergruppe zurückgeführt, mit der wir schon oben die Galoissche Gruppe der Gleichung \Go{or-eq-834-9}{(9)} \Go{or-f-FR2-344}{S. 344} isomorph fanden.

Über die speziellen Teilungsgleichungen der elliptischen Funktionen und ihre wichtigsten Resolventen, die Modulargleichungen, die in der Entwicklung der Algebra seit \Sp{Gauß}' und \Sp{Abels} Untersuchungen eine höchst wichtige Rolle gespielt haben, sei allgemein auf „Ellipt. Funkt.“ II verwiesen, betreffs der Teilungsgleichungen insbesondere auf S. 211 ff., betreffs der Modulargleichungen (dort „Transformationsgleichungen“ genannt) auf S. 342 ff.

\Head{\SecKey{3.1-s8}\HeadMark{3.1-h841}{§ 8. Begriff einer Tripelgleichung neunten Grades}§ 8. Begriff einer Tripelgleichung neunten Grades.}
Das Problem der Berechnung der neun Wendepunkte einer Kurve dritten Grades ist in den bisherigen Entwicklungen nur erst in spezieller Gestalt gelöst. Die Besonderheit liegt darin, daß wir die Kurve dritten Grades sogleich in kanonischen Koordinaten gegeben annahmen. Es soll jetzt untersucht werden, wie sich die Lösung unseres Problems bei beliebig gegebener doppelpunktfreier Kurve dritten Grades gestaltet, wobei sich herausstellen muß, welche algebraischen Prozesse über die Lösung der Tetraedergleichung und die Ausziehung einer Quadratwurzel hinaus noch durchzuführen sind, um zur Kenntnis der Wendepunktskoordinaten zu gelangen. Im Mittelpunkt dieser Betrachtung wird der Begriff der „\emph{Tripelgleichung neunten Grades}“ stehen, der zunächst näher zu entwickeln ist.

\NFolio{FR2}{348}Wir denken die Gleichung der Kurve dritten Grades mittels rechtwinkliger kartesischer Koordinaten \(x\), \(y\) in der Gestalt \(F(x, y)=0\) gegeben. Die Koeffizienten der Gleichung mögen zunächst nur der einen Bedingung unterworfen sein, daß die Diskriminante der Gleichung nicht verschwindet, damit kein Doppelpunkt auftritt. Durch \(H(x, y)=0\) sei die Hessesche Kurve der gegebenen Kurve dargestellt. Die Koeffizienten von \(H\) sind in denen von \(F\) ganz und homogen vom dritten Grade. Durch Anordnung nach Potenzen von \(y\) mögen wir finden:
\[\EqKey{or-eq-843-1}\left\{\begin{aligned} F(x, y)&=A_0y^3+A_1y^2+A_2y+A_3=0, \\ H(x, y)&=B_0y^3+B_1y^2+B_2y+B_3=0, \end{aligned}\right.\tag{1}\]
wo \(A_k\) und \(B_k\) ganze Funktionen \(k^{\text{ten}}\) Grades von \(x\) sind, die in den Koeffizienten von \(F\) homogen vom ersten bzw. dritten Grade sind. Numerische Irrationalitäten treten in den \(B_k\) nicht auf.

Die Elimination von \(y\) aus den beiden Gleichungen \Go{or-eq-843-1}{(1)} liefert uns nach den Sätzen über Resultanten in \GoV{I}{or-f-FR1-113}{I, 113} eine Gleichung, deren linke Seite als ganze ganzzahlige Funktion der \(A\), \(B\) aufgebaut ist, und zwar homogen vom Grade 3 sowohl in den \(A\) als in den \(B\). Dabei ist sie in den \(A\) und \(B\) zusammengenommen isobar vom Gewichte 9, so daß sie in \(x\) auf den neunten Grad ansteigt. Schreiben wir demnach das Ergebnis der Elimination von \(y\) in der Gestalt:
\[\EqKey{or-eq-844-2}f(x)=C_0x^9+C_1x^8+\cdots+C_9=0\tag{2}\]
an, so sind die Koeffizienten \(C\) ganze ganzzahlige homogene Ausdrücke zwölften Grades in den Koeffizienten von \(F\). Die neun Lösungen der Gleichung \Go{or-eq-844-2}{(2)} aber sind die Abszissen der neun Wendepunkte unserer Kurve dritten Grades. Wir nehmen an, daß diese neun Abszissen endlich und voneinander verschieden sind, wodurch eine gewisse Beschränkung in der freien Auswahl der Koeffizienten von \(F\) gegeben ist.

Das Fundament der folgenden Überlegung ist nun die Tatsache, daß die Verbindungsgerade irgend zweier Wendepunkte der Kurve dritten Grades auf dieser einen bestimmten dritten Wendepunkt ausschneidet, woraus die Anordnung der neun Wendepunkte auf den zwölf Wendelinien unmittelbar folgte. Durch beliebige zwei Wendepunkte der einzelnen Wendelinie ist dabei jedesmal der dritte Wendepunkt dieser Linie eindeutig bestimmt. Es soll festgestellt werden, welche algebraische Eigenart der Gleichung \Go{or-eq-844-2}{(9)}\Sic{107} dieser Tatsache entspricht.

Ist \(x_i\) irgend eine Wendepunktsabszisse, so liefert, da die neun Wendepunktsabszissen verschieden sind, die Eintragung von \(x_i\) in die Gleichungen \Go{or-eq-843-1}{(1)} zwei kubische Gleichungen für \(y\), die die Wendepunktsordinate \(y_i\) als einzige gemeinsame Lösung haben. Diese Lösung ist durch einen rationalen Divisionsprozeß berechenbar. Man gelangt dabei zu einer rationalen Darstellung:
\[y_i=\varphi(x_i)\tag{3}\] \NFolio{FR2}{349}von \(y_i\) durch \(x_i\), wobei die Koeffizienten dieser Funktion \(\varphi\) in denen von \(F\) rational ohne numerische Irrationalitäten aufgebaut sind. Es seien nun \(x_k\) und \(y_k=\varphi(x_k)\) die Koordinaten irgend eines zweiten Wendepunktes. Dann ist die zu beiden gehörende Wendelinie durch die Gleichung:
\[y=y_k+\frac{y_i-y_k}{x_i-x_k}(x-x_k)\]
dargestellt, die wir auch in die Gestalt setzen können:
\[\EqKey{or-eq-846-4}y=\varphi(x_k)+\frac{\varphi(x_i)-\varphi(x_k)}{x_i-x_k}(x-x_k)\tag{4}\]
Sind \(x_l\), \(y_l\) die Koordinaten des dritten von dieser Wendelinie ausgeschnittenen Wendepunktes, so wird die Eintragung des Ausdrucks \Go{or-eq-846-4}{(4)} für \(y\) in die erste Gleichung \Go{or-eq-843-1}{(1)} eine kubische Gleichung in \(x\) mit den drei Wurzeln \(x_i\), \(x_k\), \(x_l\) liefern. Entfernen wir also durch Division den quadratischen Faktor \((x-x_i)(x-x_k)\) aus der linken Seite dieser Gleichung, so verbleibt eine lineare Gleichung für \(x_l\). \emph{Aus dieser Gleichung berechnen wir für \(x_l\) einen rationalen Ausdruck:}
\[\EqKey{or-eq-846-5}x_l=R(x_i, x_k)\tag{5}\]
\emph{in \(x_i\), \(x_k\) mit Koeffizienten, die aus denen von \(F\) rational ohne numerische Irrationalitäten aufgebaut sind; dabei besteht diese Gleichung} \Go{or-eq-846-5}{(5)} \emph{bei irgend zwei verschiedenen Wendepunktsabszissen \(x_i\), \(x_k\) jedesmal für die dritte von der zugehörigen Wendelinie gelieferte Wendepunksabszisse\Sic{108} \(x_l\).}

Hieran schließt sich folgende Erklärung: \emph{Eine algebraische Gleichung mit einer Unbekannten ohne gleiche Wurzeln, deren Koeffizienten einem vorgegebenen Körper \(\mathfrak{K}\) angehören, soll als eine „Tripelgleichung“ bezeichnet werden, wenn es eine rationale Funktion \(R\) zweier Variablen mit Koeffizienten aus \(\mathfrak{K}\) von folgender Art gibt: Sind \(x_i\) und \(x_k\) zwei beliebige voneinander verschiedene Wurzeln der Gleichung, so ist \(x_l=R(x_i, x_k)\) stets eine von \(x_i\) und \(x_k\) verschiedene dritte Wurzel der Gleichung, und zwar soll die Zusammenordnung der Wurzeln zu Tripeln dabei eine solche sein, daß aus zwei beliebigen Wurzeln des einzelnen Tripels stets die dritte Wurzel dieses Tripels durch die Funktion \(R\) geliefert wird.} Die Gleichung \Go{or-eq-844-2}{(2)} ist eine solche Tripelgleichung neunten Grades. Indem wir also für diesen Grad allgemeine Sätze über die Auflösung der Tripelgleichungen entwickeln, ist damit die Auflösung der Gleichung \Go{or-eq-844-2}{(2)} zugleich mitbehandelt.

\Head{\SecKey{3.1-s9}\HeadMark{3.1-h848}{§ 9. Galoissche Gruppe einer Tripelgleichung neunten Grades}§ 9. Galoissche Gruppe einer Tripelgleichung neunten Grades.}
Es sei jetzt in der Gestalt:
\[\EqKey{or-eq-849-1}f(x)=C_0x^9+C_1x^8+C_2x^7+\cdots+C_9=0\tag{1}\]
eine beliebige Tripelgleichung neunten Grades vorgelegt, für die wir an den Erklärungen und algebraischen Entwicklungen des \Go{or-3.1-s8}{§ 8} festhalten. Die Gewinnung der Galoisschen Gruppe dieser Gleichung beruht auf einer sachgemäßen Bezeichnung ihrer neun Wurzeln. Es handelt sich \NFolio{FR2}{350}dabei für die Unterscheidung der Wurzeln einfach um die Heranziehung der neun \(\mkern-8mu\mon{3}\) inkongruenten Zahlenpaare \(\lambda\), \(\mu\), die in \Go{or-3.1-s7}{§ 7} bei den Teilwerten der Weierstrassschen Funktionen \(\wp\), \(\wp'\) auftraten, und die wir jetzt als Doppelindizes zur Bezeichnung der Wurzeln \(x=\alpha_{\lambda\mu}\) der Gleichung \Go{or-eq-849-1}{(1)} benutzen wollen. Der Erfolg wird zeigen, daß wir bei richtiger Verteilung der Doppelindizes auf die Wurzeln, die natürlich durch die Beziehung zu den elliptischen Funktionen nahegelegt wurde, zu einer ziemlich einfachen Darstellung der Galoisschen Gruppe unserer Tripelgleichung hingeführt werden.

Aus der Definition der Tripelgleichung folgt, daß jede der neun Wurzeln in vier Tripeln vorkommt, und daß daher im ganzen \(4\cdot 9:3=12\) Tripel von Wurzeln auftreten. Wir greifen ein beliebiges unter diesen zwölf Tripeln auf und bezeichnen seine drei Wurzeln durch \(\alpha_{00}\), \(\alpha_{12}\), \(\alpha_{21}\), das Tripel selbst aber durch das Klammersymbol:
\[\EqKey{or-eq-850-2}(\alpha_{00}, \alpha_{12}, \alpha_{21}).\tag{2}\]
Eine beliebige vierte Wurzel \(\alpha_{11}\) bestimmt mit den drei Wurzeln des Tripels \Go{or-eq-850-2}{(2)} drei weitere Tripel mit drei neu hinzukommenden, voneinander verschiedenen Wurzeln, die wir \(\alpha_{22}\), \(\alpha_{10}\), \(\alpha_{01}\) nennen. Diese Tripel sind also:
\[\EqKey{or-eq-850-3}(\alpha_{11}, \alpha_{00}, \alpha_{22}),\quad (\alpha_{11}, \alpha_{12}, \alpha_{10}),\quad (\alpha_{11}, \alpha_{21}, \alpha_{01}).\tag{3}\]
In der Tat können keine zwei dieser drei neuen Wurzeln gleich sein, da sonst zufolge der Erklärung der Tripelgleichung die beiden zugehörigen Tripel \Go{or-eq-850-3}{(3)} gleich sein müßten. Auch müssen sie von den drei Wurzeln \Go{or-eq-850-2}{(2)} verschieden sein, da sonst unter \Go{or-eq-850-3}{(3)} das Tripel \Go{or-eq-850-2}{(2)} wieder vorkäme, während doch \(\alpha_{11}\) in \Go{or-eq-850-2}{(2)} nicht auftritt.

Es bleiben jetzt nur noch zwei Wurzeln übrig, die wir durch \(\alpha_{02}\) und \(\alpha_{20}\) in einer noch vorbehaltenen Anordnung zu bezeichnen haben. Da die Wurzel \(\alpha_{11}\) bereits mit sechs Wurzeln zu den drei Tripeln \Go{or-eq-850-3}{(3)} verbunden ist und \(\alpha_{11}\) noch in einem vierten Tripel vorkommt, so ist dieses vierte Tripel notwendig:
\[(\alpha_{11}, \alpha_{20}, \alpha_{02}).\tag{4}\]

Es gilt nun, die noch übrigen sieben Tripel festzustellen. Wir suchen zunächst zum Wurzelpaar \(\alpha_{00}\), \(\alpha_{20}\), das bisher noch in keinem Tripel auftritt, die dritte Wurzel zu bestimmen. Sie darf weder mit \(\alpha_{00}\) noch mit \(\alpha_{20}\) in einem der bisherigen Tripel verbunden sein. Ausgeschlossen sind also die Wurzeln \(\alpha_{12}\), \(\alpha_{21}\), \(\alpha_{11}\), \(\alpha_{22}\), \(\alpha_{02}\), so daß nur die Wurzeln \(\alpha_{01}\) und \(\alpha_{10}\) in Betracht kommen. Dieselben beiden Wurzeln \(\alpha_{01}\), \(\alpha_{10}\) bleiben auch nur übrig für das zum Paare \(\alpha_{00}\), \(\alpha_{02}\) gehörende Tripel. Nun hatten wir die Verteilung der Bezeichnungen \(\alpha_{02}\), \(\alpha_{20}\) für die beiden zuletzt herangezogenen Wurzeln noch vorbehalten. Wir können demnach diese beiden Bezeichnungen auch noch austauschen und damit erreichen, daß zwei weitere Tripel gegeben sind durch:
\[\EqKey{or-eq-852-5}(\alpha_{00}, \alpha_{20}, \alpha_{10}),\quad (\alpha_{00}, \alpha_{02}, \alpha_{01}).\tag{5}\]

\NFolio{FR2}{351}Von den Tripeln, die \(\alpha_{10}\) enthalten, sind bereits zwei bekannt und unter \Go{or-eq-850-3}{(3)} und \Go{or-eq-852-5}{(5)} gegeben. Die beiden noch zu bestimmenden Tripel mit \(\alpha_{10}\) müssen die Wurzeln \(\alpha_{01}\), \(\alpha_{02}\), \(\alpha_{21}\), \(\alpha_{22}\) enthalten. Die Paare \(\alpha_{01}\), \(\alpha_{21}\) und \(\alpha_{01}\), \(\alpha_{02}\) führen aber zu schon gewonnenen Tripeln, so daß die beiden noch fehlenden Tripel mit \(\alpha_{10}\) die folgenden sind:
\[(\alpha_{10}, \alpha_{01}, \alpha_{22}),\quad (\alpha_{10}, \alpha_{21}, \alpha_{02}).\tag{6}\]
Für \(\alpha_{01}\) fehlt noch ein einziges Tripel. Da diese Wurzel schon mit \(\alpha_{11}\), \(\alpha_{21}\), \(\alpha_{00}\), \(\alpha_{02}\), \(\alpha_{10}\), \(\alpha_{22}\) verbunden vorkommt, so ist das fehlende Tripel:
\[(\alpha_{01}, \alpha_{12}, \alpha_{20}).\tag{7}\]
Endlich stellt man durch Fortsetzung der Betrachtung die beiden folgenden noch fehlenden Tripel fest:
\[(\alpha_{02}, \alpha_{12}, \alpha_{22}),\quad (\alpha_{20}, \alpha_{21}, \alpha_{22}).\tag{8}\]
Damit ist der wichtige Satz gewonnen: \emph{Bei der gewählten Bezeichnung der Wurzeln \(\alpha_{\lambda\mu}\) gehören zu einem Tripel allemal drei Wurzeln \(\alpha_{\lambda_1,\mu_1}\), \(\alpha_{\lambda_2,\mu_2}\), \(\alpha_{\lambda_3,\mu_3}\) zusammen, für deren Indizes die Kongruenzen gelten:}
\[\EqKey{or-eq-853-9}\lambda_1+\lambda_2+\lambda_3\equiv 0,\quad \mu_1+\mu_2+\mu_3\equiv 0 \pmod{3}.\tag{9}\]
Das bei den Teilwerten der elliptischen Funktionen geltende Gesetz gilt also allgemein für die Tripelgleichungen neunten Grades.

Für die Permutationen der neun Wurzeln unserer Tripelgleichung \Go{or-eq-849-1}{(1)} führen wir jetzt eine Darstellung durch Kongruenzen \(\mkern-8mu\mon{3}\) der Indizes \(\lambda\), \(\mu\) ein, die sich an die Entwicklungen in \GoV{I}{or-f-FR1-445}{I, 445} anschließt und aus den damaligen Ansätzen auf induktivem Wege abgeleitet werden könnte. Doch können wir auch bei den einfachen hier vorliegenden Verhältnissen eine direkte Überlegung einschlagen. Wir schreiben:
\[\EqKey{or-eq-854-10}\lambda'\equiv g(\lambda, \mu),\quad \mu'\equiv h(\lambda, \mu) \pmod{3},\tag{10}\]
wo \(g\) und \(h\) zwei ganze ganzzahlige Funktionen von \(\lambda\), \(\mu\) sind, die in keinem dieser beiden Argumente den zweiten Grad übersteigen\Fn{Zufolge des Fermatschen Lehrsatzes würden Funktionen, die in \(\lambda\) und \(\mu\) den zweiten Grad übersteigen, nicht mehr leisten als die Funktionen des Textes.}. Durch diese Kongruenzen ist der einzelnen Wurzel \(\alpha_{\lambda\mu}\) die Wurzel \(\alpha_{\lambda'\mu'}\) zugeordnet. Es gilt der Satz: \emph{Man kann die ganzzahligen Koeffizienten in \(g\) und \(h\) so bestimmen, daß durch} \Go{or-eq-854-10}{(10)} \emph{eine beliebig vorgeschriebene Permutation \(S=(\alpha_{\lambda\mu}, \alpha_{\lambda'\mu'})\) der neun Wurzeln zur Darstellung kommt.} Man schreibe nämlich die beiden Kongruenzen \Go{or-eq-854-10}{(10)} ausführlich:
\[\EqKey{or-eq-854-11}\left\{\begin{aligned} \lambda'&\equiv(a_{00}+a_{01}\mu+a_{02}\mu^2)+(a_{10}+a_{11}\mu+a_{12}\mu^2)\lambda+(a_{20}+a_{21}\mu+a_{22}\mu^2)\lambda^2, \\ \mu'&\equiv(b_{00}+b_{01}\mu+b_{02}\mu^2)+(b_{10}+b_{11}\mu+b_{12}\mu^2)\lambda+(b_{20}+b_{21}\mu+b_{22}\mu^2)\lambda^2 \end{aligned}\right.\tag{11}\]
und betrachte sie einzeln. Die ganzen Zahlen \(a_{ik}\) der ersten Kongruenz sind so zu bestimmen, daß den neun Restpaaren \(\lambda\), \(\mu\) vorgeschriebene Zahlen \(\lambda'\) entsprechen. Daraus ergeben sich für die neun zu bestimmenden \NFolio{FR2}{352}Zahlen \(a_{ik}\) neun lineare Kongruenzen. Die Determinante dieser neun Kongruenzen berechnet sich aber leicht als \(\mkern-8mu\mon{3}\) mit \(-1\) kongruent. Es gibt also (natürlich \(\mkern-8mu\mon{3}\) genommen) ein unserer Forderung genügendes Zahlensystem \(a_{ik}\). Entsprechendes gilt von der zweiten Kongruenz \Go{or-eq-854-11}{(11)}, womit unser Satz bewiesen ist.

Die Galoissche Gruppe unserer Gleichung \Go{or-eq-849-1}{(1)} besteht nun aus der Gesamtheit derjenigen Permutationen ihrer neun Wurzeln, die jede zwischen diesen Wurzeln bestehende Relation wieder in eine für sie gültige Beziehung überführen. Die Begriffserklärung der Tripelgleichung lehrt, daß für jedes Wurzeltripel die Relation \Go{or-eq-846-5}{(5)} \Go{or-f-FR2-349}{S. 349} besteht, wo die Koeffizienten der rationalen Funktion \(R\) dem zugrunde liegenden Körper \(\mathfrak{K}\) angehören. Wesentlich neue Beziehungen aber bestehen zwischen den Wurzeln nicht. Die hier in Frage kommenden Relationen sind also:
\[\alpha_{\lambda_3,\mu_3}=R(\alpha_{\lambda_1,\mu_1}, \alpha_{\lambda_2,\mu_2}),\tag{12}\]
gebildet für alle Systeme von drei Wurzeln, die die Kongruenzen:
\[\EqKey{or-eq-855-13}\lambda_1+\lambda_2+\lambda_3\equiv 0,\quad \mu_1+\mu_2+\mu_3\equiv 0 \pmod{3}\tag{13}\]
befriedigen. Wir haben demnach alle Kongruenzen \Go{or-eq-854-11}{(11)} heranzuziehen, die die zwölf Wurzeltripel untereinander permutieren, also aus drei den Kongruenzen \Go{or-eq-855-13}{(13)} genügenden Restpaaren \(\lambda_1\), \(\mu_1\); \(\lambda_2\), \(\mu_2\); \(\lambda_3\), \(\mu_3\) stets wieder drei Restpaare \(\lambda_1'\), \(\mu_1'\); \(\lambda_2'\), \(\mu_2'\); \(\lambda_3'\), \(\mu_3'\) mit:
\[\EqKey{or-eq-855-14}\lambda_1'+\lambda_2'+\lambda_3'\equiv 0,\quad \mu_1'+\mu_2'+\mu_3'\equiv 0 \pmod{3}\tag{14}\]
herstellen.

Man setze nun erstlich in Übereinstimmung mit \Go{or-eq-855-13}{(13)}:
\[\lambda_1\equiv 0,\quad \lambda_2\equiv 1,\quad \lambda_3\equiv 2,\quad \mu_1\equiv\mu_2\equiv\mu_3\equiv\mu \pmod{3},\]
und findet aus \Go{or-eq-854-11}{(11)} für die Bedingungen \Go{or-eq-855-14}{(14)}:
\[a_{20}+a_{21}\mu+a_{22}\mu^2\equiv 0,\quad b_{20}+b_{21}\mu+b_{22}\mu^2\equiv 0 \pmod{3}.\]
Da diese Kongruenzen für alle drei Reste \(\mu\) gelten müssen, so sind die sechs Zahlen \(a_{20}\), \(a_{21}\), \(a_{22}\), \(b_{20}\), \(b_{21}\), \(b_{22}\) mit \(0\mon{3}\) kongruent. Indem man zweitens wieder in Übereinstimmung mit \Go{or-eq-855-13}{(13)} die besondere Auswahl:
\[\lambda_1\equiv\lambda_2\equiv\lambda_3\equiv\lambda,\quad \mu_1\equiv 0,\quad \mu_2\equiv 1,\quad \mu_3\equiv 2 \pmod{3}\]
trifft, zeigt sich entsprechend, daß auch noch \(a_{02}\), \(a_{12}\), \(b_{02}\), \(b_{12}\equiv 0 \pmod{3}\) sind. Es sind demnach höchstens die Kongruenzen:
\[\left.\begin{aligned} \lambda'&\equiv a_{00}+a_{01}\mu+a_{10}\lambda+a_{11}\lambda\mu \\ \mu'&\equiv b_{00}+b_{01}\mu+b_{10}\lambda+b_{11}\lambda\mu \end{aligned}\right\} \pmod{3}\]
brauchbar. Wir setzen drittens entsprechend \Go{or-eq-855-13}{(13)}:
\[\lambda_1\equiv\mu_1\equiv 0,\quad \lambda_2\equiv\mu_2\equiv 1,\quad \lambda_3\equiv\mu_3\equiv 2 \pmod{3}\]
und finden für die Kongruenzen \Go{or-eq-855-14}{(14)}:
\[2a_{11}\equiv 0,\quad 2b_{11}\equiv 0 \pmod{3},\] \NFolio{FR2}{353}so daß auch \(a_{11}\) und \(b_{11}\) mit 0 kongruent sind. Unter Wechsel der Bezeichnungsweise der Koeffizienten haben wir für unsere Galoissche Gruppe der Tripelgleichung \Go{or-eq-849-1}{(1)} den allgemeinen Ansatz \Go{or-eq-854-11}{(11)} auf die besondere Gestalt zu beschränken:
\[\EqKey{or-eq-856-15}\left\{\begin{aligned} \lambda'&\equiv\alpha\lambda+\beta\mu+\lambda_0 \\ \mu'&\equiv\gamma\lambda+\delta\mu+\mu_0 \end{aligned}\right\} \pmod{3}.\tag{15}\]

Soll nun durch diese Substitution der Indizes \(\lambda\), \(\mu\) eine Permutation der Wurzeln \(\alpha_{\lambda\mu}\) wieder in allen neun Wurzeln dargestellt werden, so ist, wie man leicht feststellt, hierfür hinreichend und notwendig, daß die Determinante \((\alpha\delta-\beta\gamma)\) der Substitution \Go{or-eq-856-15}{(15)} nicht durch 3 teilbar ist, daß also eine der Kongruenzen gilt:
\[\EqKey{or-eq-857-16}\alpha\delta-\beta\gamma\equiv\pm 1 \pmod{3}.\tag{16}\]
Man beachte ferner, daß drei Zahlenpaare \(\lambda_1\), \(\mu_1\); \(\lambda_2\), \(\mu_2\); \(\lambda_3\), \(\mu_3\), die die Kongruenzen \Go{or-eq-855-13}{(13)} erfüllen, durch die Substitution \Go{or-eq-856-15}{(15)} in drei Paare \(\lambda_1'\), \(\mu_1'\); \(\lambda_2'\), \(\mu_2'\); \(\lambda_3'\), \(\mu_3'\) übergeführt werden, die dann auch stets die Kongruenzen \Go{or-eq-855-14}{(14)} befriedigen. \emph{Die Galoissche Gruppe der Tripelgleichung neunten Grades} \Go{or-eq-849-1}{(1)} \emph{besteht aus allen Permutationen ihrer neun Wurzeln, die von den linearen Substitutionen} \Go{or-eq-856-15}{(15)} \emph{geliefert werden; dabei sind die \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\lambda_0\), \(\mu_0\) ganze Zahlen, von denen die ersten vier eine der beiden Kongruenzen} \Go{or-eq-857-16}{(16)} \emph{erfüllen.}

Die Gesamtheit der \(\mkern-8mu\mon{3}\) inkongruenten Substitutionen \Go{or-eq-856-15}{(15)} stellt offenbar eine Gruppe dar, die wir als die \emph{binäre nicht-homogene Kongruenzgruppe dritter Stufe} bezeichnen wollen\Fn{Der Begriff „Kongruenzgruppe“ ist also hier in anderem Sinne gebraucht, wie bei den Teilern der Modulgruppe.}. Mit ihr ist unsere Galoissche Gruppe isomorph; denn es ist leicht zu sehen, daß zwei nicht-kongruente Substitutionen \Go{or-eq-856-15}{(15)} stets auch zwei verschiedene Permutationen der neun Wurzeln der Tripelgleichung ergeben. In dieser Gestalt als Kongruenzgruppe wird sich unsere Gruppe der näheren Untersuchung sehr zugänglich erweisen.

\Head{\SecKey{3.1-s10}\HeadMark{3.1-h859}{§ 10. Ordnung und Struktur der Galoisschen Gruppe einer Tripelgleichung neunten Grades}§ 10. Ordnung und Struktur der Galoisschen Gruppe einer Tripelgleichung neunten Grades.}
Die Ordnung der soeben erklärten Kongruenzgruppe dritter Stufe ist gleich der Anzahl inkongruenter Substitutionen \Go{or-eq-856-15}{(15)} \Go{or-3.1-s9}{§ 9}. Um diese Ordnung zu bestimmen, beachte man, daß zum einzelnen Zahlquadrupel \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), das eine der Kongruenzen \Go{or-eq-857-16}{(16)} befriedigt, immer neun Substitutionen gehören, da \(\lambda_0\), \(\mu_0\) unabhängig voneinander und von den \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) Restsysteme modulo 3 zu durchlaufen haben. Von den 81 inkongruenten Zahlquadrupeln \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) befriedigen, wie man leicht abzählt, 33 die Kongruenz \(\alpha\delta-\beta\gamma\equiv 0\). Die übrigen 48 Quadrupel befriedigen also die Kongruenzen \Go{or-eq-857-16}{(16)} \Go{or-3.1-s9}{§ 9}, und zwar gilt für 24 Quadrupel das obere \NFolio{FR2}{354}und für die übrigen 24 das untere Vorzeichen: \emph{Unsere Kongruenzgruppe und damit die Galoissche Gruppe der Tripelgleichung} \Go{or-eq-849-1}{(1)} \Go{or-3.1-s9}{§ 9} \emph{ist ein\Sic{109} \(\mathfrak{G}_{432}\) der Ordnung} 432.

Die Dekomposition dieser \(\mathfrak{G}_{432}\) in eine Kette größter Normalteiler ist sehr leicht zu leisten. Die zu \Go{or-eq-856-15}{(15)} \Go{or-3.1-s9}{§ 9} inverse Substitution ist:
\[\left\{\begin{aligned} \pm\lambda'&\equiv\delta\lambda-\beta\mu-(\delta\lambda_0-\beta\mu_0), \\ \pm\mu'&\equiv-\gamma\lambda+\alpha\mu+(\gamma\lambda_0-\alpha\mu_0). \end{aligned}\right.\tag{1}\]
Man stellt daraus leicht fest, daß die neun Substitutionen:
\[\EqKey{or-eq-861-2}\lambda'\equiv\lambda+\lambda_0,\quad \mu'\equiv\mu+\mu_0\tag{2}\]
\emph{einen kommutativen Normalteiler \(\mathfrak{G}_{9}\)} bilden. Auf der anderen Seite bilden die 48 Substitutionen:
\[\EqKey{or-eq-861-3}\lambda'\equiv\alpha\lambda+\beta\mu,\quad \mu'\equiv\gamma\lambda+\delta\mu,\quad \alpha\delta-\beta\gamma\equiv\pm 1\tag{3}\]
einen \emph{nicht-normalen Teiler \(\mathfrak{G}_{48}\)}, der als \emph{die homogene Kongruenzgruppe dritter Stufe \(\mathfrak{G}_{48}\)} zu bezeichnen ist. \emph{Dieser Teiler \(\mathfrak{G}_{48}\) kann unmittelbar als Komplement des Normalteilers \(\mathfrak{G}_{9}\) benutzt werden.} Wenn man demnach die \(\mathfrak{G}_{48}\) dekomponiert und zu jedem zu gewinnenden größten Normalteiler die \(\mathfrak{G}_{9}\) der Substitutionen \Go{or-eq-861-2}{(2)} hinzufügt, gewinnt man die Reihe der Zusammensetzung (vgl. \GoV{I}{or-f-FR1-280}{I, 280}) für die Gesamtgruppe \(\mathfrak{G}_{432}\) wenigstens bis zum Normalteiler \(\mathfrak{G}_{9}\).

In der homogenen Kongruenzgruppe \(\mathfrak{G}_{48}\) ist nun zunächst ein Normalteiler \(\mathfrak{G}_{24}\) des Index 2, bestehend aus den Substitutionen:
\[\lambda'\equiv\alpha\lambda+\beta\mu,\quad \mu'\equiv\gamma\lambda+\delta\mu,\quad \alpha\delta-\beta\gamma\equiv 1,\tag{4}\]
enthalten, der als die \emph{unimodulare homogene Kongruenzgruppe dritter Stufe} zu bezeichnen ist. Auf diesen Teiler \(\mathfrak{G}_{24}\) zieht sich die homogene Modulgruppe (vgl. \Go{or-f-FR2-78}{S. 78}) bei Reduktion modulo 3 zusammen. In der \(\mathfrak{G}_{24}\) hat man den (nicht größten) Normalteiler \(\mathfrak{G}_{2}\), bestehend aus den beiden Substitutionen:
\[\lambda'\equiv\pm\lambda,\quad \mu'\equiv\pm\mu.\tag{5}\]
Das Komplement ist diejenige \(\mathfrak{G}_{12}\), auf die sich die nicht-homogene Modulgruppe bei Reduktion \(\mkern-8mu\mon{3}\) zusammenzieht. An dieser \(\mathfrak{G}_{12}\) aber stellt man ohne Mühe den Tetraedertypus fest, so daß man sich weiterhin auf die Dekomposition der Tetraedergruppe \(\mathfrak{G}_{12}\) zu stützen hat.

Hiernach ist die Reihe der Zusammensetzung unserer Gruppe \(\mathfrak{G}_{432}\) leicht angebbar. Man hat zunächst einen Normalteiler \(\mathfrak{G}_{216}\) des Index 2, der aus allen Substitutionen mit \(\alpha\delta-\beta\gamma\equiv 1\) besteht. Entsprechend dem Übergang von der Tetraedergruppe zum Normalteiler \(\mathfrak{G}_{4}\) vom Vierertypus haben wir sodann einen Normalteiler \(\mathfrak{G}_{72}\) des Index 3 in der Gruppe \(\mathfrak{G}_{216}\), bestehend aus allen Substitutionen \Go{or-eq-856-15}{(15)} \Go{or-3.1-s9}{§ 9}, deren Zahlquadrupel einer der acht Kongruenzen:
\[\EqKey{or-eq-863-6}\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\equiv\pm\begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix},\quad \pm\begin{pmatrix} 0, & 1 \\ 2, & 0 \end{pmatrix},\quad \pm\begin{pmatrix} 2, & 1 \\ 1, & 1 \end{pmatrix},\quad \pm\begin{pmatrix} 1, & 1 \\ 1, & 2 \end{pmatrix}\tag{6}\] \NFolio{FR2}{355}genügen\Fn{Gemeint sind natürlich die Kongruenzen: \[\begin{array}{llll} \alpha\equiv 1, & \beta\equiv 0, & \gamma\equiv 0, & \delta\equiv 1, \\ \alpha\equiv-1, & \beta\equiv 0, & \gamma\equiv 0, & \delta\equiv-1, \\ \hdotsfor{4} \end{array}\]}. In der Vierergruppe hat man jetzt die Auswahl zwischen drei Normalteilern \(\mathfrak{G}_{2}\). Wir wählen in der \(\mathfrak{G}_{72}\) etwa den Normalteiler \(\mathfrak{G}_{36}\), dessen Substitutionen die beiden ersten Kongruenzen \Go{or-eq-863-6}{(6)} befriedigen, und weiter in dieser \(\mathfrak{G}_{36}\) den Normalteiler \(\mathfrak{G}_{18}\) aller Substitutionen, die der ersten Kongruenz \Go{or-eq-863-6}{(6)} genügen. Hieran reiht sich weiter der schon genannte kommutative Normalteiler \(\mathfrak{G}_{9}\) aller Substitutionen \Go{or-eq-861-2}{(2)}, bei dem man dann endlich die Auswahl zwischen vier zyklischen Normalteilern \(\mathfrak{G}_{3}\) des Index 3 hat. \emph{Hiernach ist die Reihe der Zusammensetzung der Galoisschen Gruppe \(\mathfrak{G}_{432}\) einer Tripelgleichung neunten Grades durch:}
\[\EqKey{or-eq-863-7}\mathfrak{G}_{432},\quad \mathfrak{G}_{216},\quad \mathfrak{G}_{72},\quad \mathfrak{G}_{36},\quad \mathfrak{G}_{18},\quad \mathfrak{G}_{9},\quad \mathfrak{G}_{3},\quad \mathfrak{G}_{1}\tag{7}\]
\emph{und also die Indexreihe durch} 2, 3, 2, 2, 2, 3, 3 \emph{gegeben, so daß jede Tripelgleichung neunten Grades eine metazyklische Gleichung} (vgl. \GoV{I}{or-f-FR1-410}{I, 410}) \emph{ist.}

Lassen wir die Wurzeln \(\alpha_{\lambda\mu}\) der Tripelgleichung den in \Go{or-eq-837-5}{(5)} \Go{or-f-FR2-345}{S. 345} gegebenen transzendenten Argumenten:
\[u=\frac{\lambda\omega_1+\mu\omega_2}{3}\]
der Wendepunkt\Sic{110} der Kurve dritten Grades entsprechen, so liefert die Kollineationsgruppe \(\mathfrak{G}_{18}\) der Kurve in sich den Normalteiler \(\mathfrak{G}_{18}\) in der Reihe \Go{or-eq-863-7}{(7)}. Der Zusatz der unimodularen \emph{homogenen} Kongruenzgruppe dritter Stufe (Tetraedergruppe) ergibt in der Reihe \Go{or-eq-863-7}{(7)} die \(\mathfrak{G}_{216}\), die sich also mit der Hesseschen Gruppe \(\mathfrak{G}_{216}\) als isomorph erweist.

Beim Festhalten einer Wurzel der Tripelgleichung, z. B. der Wurzel \(\alpha_{00}\), gewinnt man einen nicht-normalen intransitiven Teiler \(\mathfrak{G}_{48}\) der Galoisschen Gruppe \(\mathfrak{G}_{432}\) der Tripelgleichung, der sich mit der homogenen Kongruenzgruppe aller Substitutionen \Go{or-eq-861-3}{(3)} als isomorph erweist. Diese Gruppe ist insbesondere bei der Kurve dritten Grades sehr bekannt: \emph{Wir gelangen zur Galoisschen Gruppe \(\mathfrak{G}_{48}\) der speziellen Teilungsgleichung für den dritten Teilungsgrad, die sich nach Adjunktion der Kubikwurzel der Einheit, d. h. der quadratischen Irrationalität \(\sqrt{-3}\), auf deren „Monodromiegruppe“ \(\mathfrak{G}_{24}\) reduziert.} Diese \(\mathfrak{G}_{24}\) ist dann mit der homogenen \emph{unimodularen} Kongruenzgruppe dritter Stufe isomorph\Fn{Man vgl. das Nähere in „Ellipt. Funkt.“ II, 244 ff.}.

\Head{\SecKey{3.1-s11}\HeadMark{3.1-h866}{§ 11. Notizen über reelle Tripelgleichungen}§ 11. Notizen über reelle Tripelgleichungen.}
Wir schließen noch ein paar Bemerkungen über den besonderen Fall an, daß der zugrunde liegende Zahlkörper und damit auch die Koeffizienten der Tripelgleichung reell sind. Auch die Gleichung:
\[\EqKey{or-eq-867-1}\alpha_{\lambda_3,\mu_3}=R(\alpha_{\lambda_1,\mu_1}, \alpha_{\lambda_2,\mu_2})\tag{1}\] \NFolio{FR2}{356}zwischen den drei Wurzeln eines Tripels hat dann reelle Koeffizienten. Da die Wurzeln des Tripels hier in beliebiger Reihenfolge eingesetzt werden können, so folgt als erster Satz: \emph{Sind in einem Tripel zwei Wurzeln reell oder konjugiert komplex, so ist die dritte Wurzel reell.}

Sind nun nicht alle neun Wurzeln der Tripelgleichung reell, so treten mindestens zwei konjugiert komplexe Wurzeln auf. Sie liefern ein Tripel, dessen dritte Wurzel reell ist. Die einzelne der beiden komplexen Wurzeln kommt aber noch in drei weiteren Tripeln vor, und in diesen Tripeln finden sich nach dem eben aufgestellten Satze mindestens noch drei weitere komplexe Lösungen. Da aber die Anzahl der komplexen Wurzeln gerade ist, so treten jetzt deren mindestens sechs auf. Wir gelangen zu dem Satze: \emph{Eine reelle Tripelgleichung neunten Grades hat entweder nur eine oder nur drei oder lauter reelle Lösungen.}

Liegen eine reelle Lösung und vier Paare konjugiert komplexer Lösungen vor, so bilden diese vier Paare je vereint mit der reellen Wurzel die vier Tripel, an denen die reelle Wurzel beteiligt ist. Von besonderem Interesse ist der Fall von drei reellen und drei Paaren konjugiert komplexer Wurzeln, weil dieser Fall bei der Gleichung für die Wendepunkte einer reellen doppelpunktfreien Kurve dritten Grades vorliegt. Wir wollen hier die drei reellen Wurzeln, die ja zusammen eines der zwölf Tripel bilden, mit \(\alpha_{00}\), \(\alpha_{11}\), \(\alpha_{22}\) bezeichnen. Aus den sechs komplexen Wurzeln bilde man dann zunächst die beiden Tripel:
\[\EqKey{or-eq-869-2}(\alpha_{01}, \alpha_{12}, \alpha_{20}),\quad (\alpha_{10}, \alpha_{21}, \alpha_{02}).\tag{2}\]
In keinem dieser beiden Tripel können zwei konjugierte Wurzeln vorkommen, da sonst die dritte Wurzel reell wäre. Es sind also die drei Wurzeln des ersten Tripels \Go{or-eq-869-2}{(2)} in irgend einer Reihenfolge den drei Wurzeln des zweiten Tripels konjugiert. Hierbei zeigt sich noch der Satz: \emph{Die drei Paare konjugiert komplexer Wurzeln sind den drei reellen Wurzeln zugeordnet in der Art, daß das einzelne Paar mit der zugeordneten reellen Wurzel ein Tripel bildet.} Es kommt z. B. die reelle Wurzel \(\alpha_{00}\) außer im reellen Tripel \((\alpha_{00}, \alpha_{11}, \alpha_{22})\) noch in den drei Tripeln:
\[(\alpha_{00}, \alpha_{12}, \alpha_{21}),\quad (\alpha_{00}, \alpha_{01}, \alpha_{02}),\quad (\alpha_{00}, \alpha_{10}, \alpha_{20})\tag{3}\]
vor. Man nehme nun dem Satze entgegen an, daß mindestens zwei unter den drei Paaren:
\[\EqKey{or-eq-869-4}\alpha_{12}, \alpha_{21},\quad \alpha_{01}, \alpha_{02},\quad \alpha_{10}, \alpha_{20}\tag{4}\]
Paare konjugiert komplexer Wurzeln darstellen würden, dann würden für das dritte Paar auch nur zwei konjugiert komplexe Wurzeln übrigbleiben. Man bilde nun das Tripel \((\alpha_{11}, \alpha_{02}, \alpha_{20})\) und erwäge, daß mit den drei Zahlen \(\alpha_{11}\), \(\alpha_{02}\), \(\alpha_{20}\) auch ihre konjugiert komplexen Zahlen \(\alpha_{11}\), \(\alpha_{01}\), \(\alpha_{10}\) die mit reellen Koeffizienten ausgestattete Gleichung \Go{or-eq-867-1}{(1)} befriedigen, \NFolio{FR2}{357}mithin ein Tripel bilden. Dies ist aber nicht der Fall, da die Bedingung \Go{or-eq-853-9}{(9)} \Go{or-f-FR2-351}{S. 351} eines Tripels nicht erfüllt sein würde. Also findet sich unter \Go{or-eq-869-4}{(4)} höchstens ein Paar konjugiert komplexer Wurzeln. Indem man eine entsprechende Überlegung für die beiden anderen reellen Wurzeln \(\alpha_{11}\), \(\alpha_{22}\) durchführt, gelangt man leicht zum Beweise des Satzes.

\selectlanguage{german}\frenchspacing
\UnitStart{3.2}{PART THREE, CHAPTER 2}{3.2. Doppeltangenten ebener Kurven vierten Grades}
\Source{Braunschweig: Vieweg, 1926, pp.~357--414}
\PaperTitle{Zweites Kapitel.\NL Doppeltangenten ebener Kurven vierten Grades.}
\Head{\SecKey{3.2-s1}\HeadMark{3.2-h870}{§ 1. Anzahl der Doppeltangenten einer ebenen Kurve vierten Grades}§ 1. Anzahl der Doppeltangenten einer ebenen Kurve vierten Grades.}
Die bei der Kleinschen Gruppe auftretende ebene Kurve vierten Grades hatte 28 Doppeltangenten mit 56 getrennt liegenden Berührungspunkten, die wir auf der Kurve in zwei Arten durch je sieben Kegelschnitte ausschneiden konnten. Allgemein ist die Theorie der Doppeltangenten ebener Kurven vierten Grades in algebraischer Hinsicht beziehungsreich und interessant. Diese Theorie soll hier als letztes Beispiel gruppentheoretischer Anwendungen im Gebiete der analytischen Geometrie behandelt werden.

Wir setzen eine irreduzible und doppelpunktfreie ebene Kurve vierten Grades in homogenen Koordinaten \(x_1\), \(x_2\), \(x_3\) durch:
\[\EqKey{or-eq-872-1}F(x_1, x_2, x_3)=0\tag{1}\]
als gegeben voraus und schreiben die linke Seite der Gleichung kurz \(F(x)\). Ein einzelner Punkt der Kurve habe die Koordinaten \(x_1\), \(x_2\), \(x_3\). Die Kurventangente in diesem Punkte ist in variablen Koordinaten \(\xi_1\), \(\xi_2\), \(\xi_3\) durch:
\[\EqKey{or-eq-872-2}\xi_1F_1'(x)+\xi_2F_2'(x)+\xi_3F_3'(x)=0\tag{2}\]
dargestellt, wo \(F_k'\) die partielle Ableitung von \(F\) in bezug auf \(x_k\) ist. Man wähle den Punkt \((\xi_1, \xi_2, \xi_3)\) auf der Tangente beliebig, jedoch vom Berührungspunkte verschieden; dann durchläuft der Punkt:
\[\EqKey{or-eq-872-3}(x_1+t\xi_1,\quad x_2+t\xi_2,\quad x_3+t\xi_3),\tag{3}\]
unter \(t\) einen variablen Parameter verstanden, die fragliche Tangente.

Um alle Schnittpunkte der Tangente \Go{or-eq-872-2}{(2)} mit der Kurve vierten Grades zu berechnen, haben wir die Koordinaten \Go{or-eq-872-3}{(3)} in die Kurvengleichung einzutragen und die in \(t\) auf den vierten Grad ansteigende Gleichung:
\[\EqKey{or-eq-873-4}F(x_1+t\xi_1, x_2+t\xi_2, x_3+t\xi_3)=0\tag{4}\]
nach \(t\) zu lösen. Entwickelt man die linke Seite der Gleichung \Go{or-eq-873-4}{(4)} auf Grund von \GoV{I}{or-eq-136-8}{(8)} in \GoV{I}{or-f-FR1-41}{I, 41} nach Polaren und damit zugleich nach Potenzen von \(t\), so fallen wegen \Go{or-eq-872-1}{(1)} und \Go{or-eq-872-2}{(2)} das Absolutglied und das Glied mit \(t\) \NFolio{FR2}{358}aus, entsprechend dem Umstande, daß zwei von den vier Wurzeln \(t\) gleich 0 sind. Die dritte und vierte Wurzel genügen der quadratischen Gleichung:
\[\EqKey{or-eq-873-5}P_2(x|\xi)+P_3(x|\xi)t+P_4(x|\xi)t^2=0,\tag{5}\]
wo \(P_\nu(x|\xi)\) oder ausführlich \(P_\nu(x_1,\penalty300  x_2,\penalty300  x_3|\xi_1,\penalty300  \xi_2,\penalty300  \xi_3)\) die \(\nu^{\text{te}}\) Polare von \(F(x)\) in bezug auf den Punkt \((\xi_1, \xi_2, \xi_3)\) ist. Benutzt man die Beziehung \GoV{I}{or-eq-136-9}{(9)} in \GoV{I}{or-f-FR1-42}{I, 42}, so schreiben sich diese Polaren ausführlich so am einfachsten:
\[\begin{aligned} 2P_2&=F_{11}''(\xi)x_1^2+F_{22}''(\xi)x_2^2+\cdots+2F_{23}''(\xi)x_2x_3\FnM{or2}, \\ P_3&=F_1'(\xi)x_1+F_2'(\xi)x_2+F_3'(\xi)x_3, \\ P_4&=F(\xi). \end{aligned}\]\par\nobreak \FnT{or2}{Mit \(F_{ik}''\) ist die zweite partielle Ableitung von \(F\) nach \(x_i\) und \(x_k\) gemeint.}

Damit in der betrachteten Tangente eine Doppeltangente der Kurve vierten Grades vorliegt, ist hinreichend und notwendig, daß die Gleichung zweiten Grades \Go{or-eq-873-5}{(5)} zusammenfallende Wurzeln hat, oder daß die Diskriminante \(\Delta(x_1,\penalty300  x_2,\penalty300  x_3|\xi_1,\penalty300  \xi_2,\penalty300  \xi_3)\) dieser Gleichung verschwindet:
\[\EqKey{or-eq-874-6}\Delta(x|\xi)=P_3^2-4P_2P_4=0.\tag{6}\]
Diese Gleichung ist in den \(x\) vom zweiten und in den \(\xi\) vom sechsten Grade. \emph{Sie ist, falls der Punkt \((x_1, x_2, x_3)\) auf der Kurve liegt [Gleichung} \Go{or-eq-872-1}{(1)}] \emph{und falls der Punkt \((\xi_1, \xi_2, \xi_3)\) ein vom Berührungspunkte verschiedener Punkt der Kurventangente im Punkte \((x_1, x_2, x_3)\) ist [Gleichung} \Go{or-eq-872-2}{(2)}], \emph{die notwendige und hinreichende Bedingung dafür, daß der Punkt \((x_1, x_2, x_3)\) der Berührungspunkt einer Doppeltangente der Kurve vierten Grades ist.}

Die Gleichung \Go{or-eq-874-6}{(6)} ist in eine Bedingung für den Berührungspunkt \((x_1, x_2, x_3)\) einer Doppeltangente umzuwandeln, die frei ist von den \(\xi_1\), \(\xi_2\), \(\xi_3\). Wir befriedigen zunächst die Gleichung \Go{or-eq-872-2}{(2)} für die \(\xi_1\), \(\xi_2\), \(\xi_3\) in allgemeinster Art mittels dreier unbestimmter Größen \(b_1\), \(b_2\), \(b_3\), indem wir:
\[\EqKey{or-eq-875-7}\left\{\begin{aligned} \xi_1&=b_2F_3'(x)-b_3F_2'(x), \\ \xi_2&=b_3F_1'(x)-b_1F_3'(x), \\ \xi_3&=b_1F_2'(x)-b_2F_1'(x) \end{aligned}\right.\tag{7}\]
setzen. Der geometrische Sinn dieser Lösung der Gleichung \Go{or-eq-872-2}{(2)}, die nach Eintragung der Ausdrücke \Go{or-eq-875-7}{(7)} für die \(\xi\) in den \(x\) identisch erfüllt ist, ist offenbar der, daß wir auf der Tangente \Go{or-eq-872-2}{(2)} den Punkt \((\xi_1, \xi_2, \xi_3)\) auswählen, in dem sie von der Geraden:
\[b_1\xi_1+b_2\xi_2+b_3\xi_3=0\]
geschnitten wird. Die hier links stehende lineare Form, in den \(x\) statt in den \(\xi\) geschrieben, möge kurz durch \(B(x)\) bezeichnet werden:
\[B(x)=b_1x_1+b_2x_2+b_3x_3.\] \NFolio{FR2}{359}Die Auswahl der linearen Form \(B(x)\) unterliegt nur der einen Beschränkung, daß sie für die Koordinaten \(x_1\), \(x_2\), \(x_3\) des Berührungspunktes unserer Tangente nicht verschwinden darf:
\[\EqKey{or-eq-875-8}B(x)\neq 0,\tag{8}\]
da anderenfalls entgegen unserer Annahme der Punkt \((\xi_1, \xi_2, \xi_3)\) der Tangente der Berührungspunkt wäre.

Trägt man die Ausdrücke \Go{or-eq-875-7}{(7)} der \(\xi\) in unsere Bedingung \Go{or-eq-874-6}{(6)} für den Berührungspunkt einer Doppeltangente ein, so nimmt diese Bedingung die Gestalt an:
\[\Delta\left(x_1, x_2, x_3|b_2F_3'(x)-b_3F_2'(x), \cdots\right)=0.\]
Der hier links stehende Ausdruck, der in den \(x\) vom \(20^{\text{sten}}\) und in den unbestimmten Größen \(b\) vom sechsten Grade ist, möge kurz \(D(x_1,\penalty300  x_2,\penalty300  x_3|b_1,\penalty300  b_2,\penalty300  b_3)\) oder \(D(x|b)\) genannt werden. Die Bedingung für den Berührungspunkt \((x_1, x_2, x_3)\) einer Doppeltangente lautet dann:
\[\EqKey{or-eq-876-9}D(x|b)=0,\tag{9}\]
unter Hinzunahme der Ungleichung \Go{or-eq-875-8}{(8)}. Diese Ungleichung ist wesentlich. In der Tat läuft nach Auswahl der \(b_1\), \(b_2\), \(b_3\) die Kurve \(20^{\text{sten}}\) Grades \Go{or-eq-876-9}{(9)} stets durch die vier Schnittpunkte der Geraden \(B(x)=0\) mit der Kurve vierten Grades hindurch. Ist nämlich \((x_1, x_2, x_3)\) ein solcher Schnittpunkt, so fallen die Punkte \((\xi_1, \xi_2, \xi_3)\) und \((x_1, x_2, x_3)\) zusammen, und es werden für diese Koordinaten \(x_1\), \(x_2\), \(x_3\) nach \GoV{I}{or-xq-42-10}{(10)} in \GoV{I}{or-f-FR1-42}{I, 42} alle Polaren \(P_\nu\) gleich \(F(x)\), also gleich 0, so daß die Gleichung \Go{or-eq-874-6}{(6)} und damit die Gleichung \Go{or-eq-876-9}{(9)} erfüllt ist.

Die eben gefundenen unserem Problem fremden Schnittpunkte der Kurve \(F=0\) mit der Kurve \(20^{\text{sten}}\) Grades \(D(x|b)=0\) sind nun durch eine algebraische Weiterentwicklung dieser Gleichung \Go{or-eq-876-9}{(9)} zu entfernen. Der Punkt \((\xi_1, \xi_2, \xi_3)\) kann für unsere Zwecke durch jeden anderen vom Berührungspunkte \((x_1, x_2, x_3)\) verschiedenen Punkt:
\[\EqKey{or-eq-877-10}(\lambda x_1+\mu\xi_1, \lambda x_2+\mu\xi_2, \lambda x_3+\mu\xi_3),\quad \lambda\Sic{111}\neq 0\tag{10}\]
der Tangente ersetzt werden. Wir stellen zunächst fest, wie sich die Gleichung \Go{or-eq-874-6}{(7)}\Sic{112} bei diesem Ersatz verhält. Entwickelt man die Gleichung:
\[F\left(x+t(\lambda x+\mu\xi)\right)=F\left((1+\lambda t)x+\mu t\xi\right)=(1+\lambda t)^4F\left(x+\frac{\mu t}{1+\lambda t}\xi\right)\]
rechts und links nach Polaren [Gleichung \GoV{I}{or-eq-136-8}{(8)} in \GoV{I}{or-f-FR1-41}{I, 41}], so folgt mit Rücksicht auf das Verschwinden der nullten und ersten Polare:
\[\begin{aligned} & t^2P_2(x|\lambda x+\mu\xi)+t^3P_3(x|\lambda x+\mu\xi)+t^4P_4(x|\lambda x+\mu\xi) \\ & =(1+\lambda t)^2\mu^2t^2P_2(x|\xi)+(1+\lambda t)\mu^3t^3P_3(x|\xi)+\mu^4t^4P_4(x|\xi). \end{aligned}\] \NFolio{FR2}{360}Ordnet man rechts nach Potenzen von \(t\) und setzt die Koeffizienten gleich hoher Potenzen von \(t\) rechts und links einander gleich, so folgt:
\[\begin{aligned} P_2(x|\lambda x+\mu\xi)&=\mu^2P_2(x|\xi), \\ P_3(x|\lambda x+\mu\xi)&=\mu^3P_3(x|\xi)+2\lambda\mu^2P_2(x|\xi), \\ P_4(x|\lambda x+\mu\xi)&=\mu^4P_4(x|\xi)+\lambda\mu^3P_3(x|\xi)+\lambda^2\mu^2P_2(x|\xi), \end{aligned}\]
was man mit Rücksicht auf das Verschwinden von \(P_0\) und \(P_1\) für die vorliegenden Argumente auch aus den entwickelten Ausdrücken der Polaren entnehmen kann. Der in \Go{or-eq-874-6}{(6)} gegebene Ausdruck \(\Delta\) gehorcht demnach für die hier in Betracht kommenden Argumente \(x\), \(\xi\) dem Gesetze:
\[\EqKey{or-eq-877-11}\Delta(x|\lambda x+\mu\xi)=\mu^6\Delta(x|\xi).\tag{11}\]

Wir bestimmen nun die Parameter \(\lambda\), \(\mu\) so, daß der Punkt \Go{or-eq-877-10}{(10)} der Schnittpunkt der Tangente \Go{or-eq-872-2}{(2)} mit der beliebigen, jedoch nicht durch den Berührungspunkt dieser Tangente laufenden Geraden:
\[A(x)=a_1x_1+a_2x_2+a_3x_3=0\]
wird. Entsprechend den Gleichungen \Go{or-eq-875-7}{(7)} haben wir zu setzen:
\[\begin{aligned} \lambda x_1+\mu\xi_1&=a_2F_3'(x)-a_3F_2'(x), \\ \lambda x_2+\mu\xi_2&=a_3F_1'(x)-a_1F_3'(x), \\ \lambda x_3+\mu\xi_3&=a_1F_2'(x)-a_2F_1'(x) \end{aligned}\]
und ziehen aus \Go{or-eq-877-11}{(11)} die Folgerung:
\[\EqKey{or-eq-878-12}D(x|a)=\mu^6D(x|b).\tag{12}\]
Zur näheren Bestimmung von \(\mu\) multipliziere man die soeben für die \((\lambda x+\mu\xi)\) angegebenen drei Ausdrücke mit \(a_1\), \(a_2\), \(a_3\) und addiere, woraus man:
\[\EqKey{or-eq-878-13}\lambda A(x)+\mu A(\xi)=0\tag{13}\]
folgert. Multiplizieren wir dagegen die drei Gleichungen für die \((\lambda x+\mu\xi)\) mit \(b_1\), \(b_2\), \(b_3\) und addieren sodann, so folgt wegen \(B(\xi)=0\):
\[\lambda B(x)=\begin{vmatrix} b_1, & b_2, & b_3 \\ a_1, & a_2, & a_3 \\ F_1'(x), & F_2'(x), & F_3'(x) \end{vmatrix}.\]
Andererseits folgt aus \Go{or-eq-875-7}{(7)}:
\[A(\xi)=\begin{vmatrix} a_1, & a_2, & a_3 \\ b_1, & b_2, & b_3 \\ F_1'(x), & F_2'(x), & F_3'(x) \end{vmatrix},\]
und da die beiden hier rechts stehenden Determinanten entgegengesetzt gleich sind, so folgert man mit Benutzung von \Go{or-eq-878-13}{(13)}:
\[\begin{gathered} \mu A(\xi)=-\lambda\mu B(x)=-\lambda A(x), \\ A(x)=\mu B(x). \end{gathered}\] \NFolio{FR2}{361}Teilt man die Gleichung \Go{or-eq-878-12}{(12)} durch die sechste Potenz der letzten Gleichung, so folgt:
\[\EqKey{or-eq-878-14}\frac{D(x|a)}{A(x)^6}=\frac{D(x|b)}{B(x)^6}.\tag{14}\]
\emph{Der durch die sechste Potenz der linearen Form \(A(x)\) geteilte Ausdruck \(D(x|a)\) ist für die hier in Frage kommenden Argumente \(x\) von den \(a_1\), \(a_2\), \(a_3\) unabhängig.}

Die Gleichung \Go{or-eq-878-14}{(14)} ist unter der Voraussetzung bewiesen, daß der Punkt \((x_1, x_2, x_3)\) ein beliebiger Punkt der gegebenen Kurve vierten Grades ist. Die durch:
\[B(x)^6D(x|a)-A(x)^6D(x|b)=0\]
gegebene Kurve \(26^{\text{sten}}\) Grades enthält demnach die Kurve vierten Grades als einen Bestandteil, so daß die in der letzten Gleichung links stehende Form die irreduzible Form \(F(x)\) nach \GoV{I}{or-f-FR1-43}{I, 43} ff. als Teiler besitzt. Setzen wir demnach:
\[\EqKey{or-eq-879-15}B(x)^6D(x|a)-A(x)^6D(x|b)=F(x)\Phi(x|a, b),\tag{15}\]
so haben wir in \(\Phi(x|a, b)\) eine Form \(22^{\text{sten}}\) Grades der \(x\), die sowohl in den \(a\) als den \(b\) vom sechsten Grade ist.

Um die Bauart dieser Form \(\Phi\) leichter zu übersehen, nehmen wir an, daß sich die Geraden \(A(x)=0\) und \(B(x)=0\) nicht auf der Kurve \(F(x)=0\) schneiden, und wählen diese beiden Geraden zur \(X\)- und \(Y\)-Achse eines vorübergehend zu benutzenden kartesischen Koordinatensystems. Die Gleichung \Go{or-eq-879-15}{(15)} besteht in den \(x\) identisch. Rechnen wir sie auf die neuen Koordinaten \(X\), \(Y\) um, so stehen links lauter Glieder, die entweder durch \(Y^6\) oder durch \(X^6\) teilbar sind. Rechts steht im ersten Faktor ein Ausdruck mit nicht verschwindendem Absolutgliede. Würden, wenn wir im zweiten Faktor alle Glieder, die nicht\Sic{113} mindestens einen der Faktoren \(X^6\), \(Y^6\) enthalten, fortlassen, überhaupt noch Glieder übrigbleiben, so würden von den Gliedern niedersten Grades beim Ausmultiplizieren mit \(F\) (wegen des nicht verschwindenden Absolutgliedes) im Produkte nicht ausfallende Glieder herrühren, die keinen der Faktoren \(X^6\), \(Y^6\) haben. Das aber widerspricht dem identischen Bestehen der Gleichung. Hiernach ist es möglich, die Form \(\Phi\) in die Gestalt zu kleiden:
\[\Phi(x|a, b)=A(x)^6\Phi_1(x|a, b)-B(x)^6\Phi_2(x|a, b),\]
wo \(\Phi_1\) und \(\Phi_2\) Formen \(16^{\text{sten}}\) Grades der \(x\) sind.

Aus \Go{or-eq-879-15}{(15)} ergibt sich nun als identische Gleichung:
\[A(x)^6\left(D(x|b)+F(x)\Phi_1(x|a, b)\right)=B(x)^6\left(D(x|a)+F(x)\Phi_2(x|a, b)\right).\]
Auf Grund der Sätze in \GoV{I}{or-f-FR1-43}{I, 43} ff. findet man, daß \(A(x)^6\) ein Teiler der rechts mit \(B(x)^6\) multiplizierten Form \(20^{\text{sten}}\) Grades ist. Man schreibe:
\[D(x|a)+F(x)\Phi_2(x|a, b)=A(x)^6\Psi(x|a, b)\] \NFolio{FR2}{362}und hat in \(\Psi\) eine Form \(14^{\text{ten}}\) Grades in den \(x\). Wir kleiden diese Gleichung in die Gestalt:
\[\EqKey{or-eq-881-16}\frac{D(x|a)}{A(x)^6}=\Psi(x|a, b)-F(x)\frac{\Phi_2(x|a, b)}{A(x)^6}\tag{16}\]
und tragen nunmehr für die bisherigen unbestimmten Größen \(a\), \(b\) spezielle, etwa rationale Zahlen \(\alpha_1\), \(\alpha_2\), \(\alpha_3\) und \(\beta_1\), \(\beta_2\), \(\beta_3\) ein, für die wir die beiden linearen Formen insbesondere \(\mathbf{A}(x)\) und \(\mathbf{B}(x)\) nennen\Fn{Natürlich sind die rationalen Zahlen \(\alpha\), \(\beta\) so zu wählen, daß sich die Geraden \(\mathbf{A}(x)=0\) und \(\mathbf{B}(x)=0\) nicht auf der Kurve vierten Grades schneiden.}. Die Form \(14^{\text{ten}}\) Grades \(\Psi(x|\alpha, \beta)\), \emph{die außer von den \(x\) nur noch von den Koeffizienten der Form \(F(x)\) abhängt,} bezeichnen wir kurz durch \(X(x)\):
\[\frac{D(x|\alpha)}{\mathbf{A}(x)^6}=X(x)-F(x)\frac{\Phi_2(x|\alpha, \beta)}{\mathbf{A}(x)^6}.\]
Durch Subtraktion der letzten Gleichung von der vorletzten folgt:
\[\frac{D(x|a)}{A(x)^6}-\frac{D(x|\alpha)}{\mathbf{A}(x)^6}=\Psi(x|a, b)-X(x)-F(x)\left(\frac{\Phi_2(x|a, b)}{A(x)^6}-\frac{\Phi_2(x|\alpha, \beta)}{\mathbf{A}(x)^6}\right).\]
Schreibt man für die hier links stehende Differenz auf Grund von \Go{or-eq-879-15}{(15)}:
\[\frac{D(x|a)}{A(x)^6}-\frac{D(x|\alpha)}{\mathbf{A}(x)^6}=F(x)\frac{\Phi(x|a, \alpha)}{\left(A(x)\mathbf{A}(x)\right)^6},\]
so folgt:
\[\Psi(x|a, b)-X(x)=F(x)\left(\frac{\Phi_2(x|a, b)}{A(x)^6}-\frac{\Phi_2(x|\alpha, \beta)}{\mathbf{A}(x)^6}+\frac{\Phi(x|a, \alpha)}{\left(A(x)\mathbf{A}(x)\right)^6}\right).\]
Durch Multiplikation dieser Gleichung mit der sechsten Potenz des Produktes der beiden linearen Formen \(A(x)\) und \(\mathbf{A}(x)\) gelangen wir zu einer identischen Gleichung der Gestalt:
\[A(x)^6\mathbf{A}(x)^6\left(\Psi(x|a, b)-X(x)\right)=F(x)\Omega(x),\]
wo \(\Omega(x)\) eine Form \(22^{\text{sten}}\) Grades ist. Nun ist aber \(F(x)\) teilerfremd gegen \(A(x)\) und \(\mathbf{A}(x)\), so daß \(\Omega(x)\) durch die sechste Potenz des Produktes dieser linearen Formen teilbar ist. Man findet:
\[\Psi(x|a, b)-X(x)=F(x)H(x),\]
wo \(H(x)\) eine Form zehnten Grades ist. Den hieraus sich ergebenden Ausdruck von \(\Psi(x|a, b)\) tragen wir in die Gleichung \Go{or-eq-881-16}{(16)} ein und erhalten bei Gebrauch der Abkürzung:
\[A(x)^6H(x)-\Phi_2(x|a, b)=G(x)\]
für die ganze Funktion \(14^{\text{ten}}\) Grades \(X(x)\) die Darstellung:
\[\EqKey{or-eq-881-17}X(x)=\frac{D(x|a)-F(x)G(x)}{A(x)^6},\tag{17}\]
wo \(G(x)\) eine Form \(16^{\text{ten}}\) Grades ist.

\NFolio{FR2}{363}Durch die Kurve \(20^{\text{sten}}\) Grades \(D(x|a)=0\) werden auf der Kurve vierten Grades \(F(x)=0\) alle Berührungspunkte von Doppeltangenten ausgeschnitten. Wie wir sahen, werden aber auch noch fremde Punkte ausgeschnitten, nämlich die Schnittpunkte der Kurve vierten Grades mit der Geraden \(A(x)=0\), die wir so gewählt denken können, daß sie durch keinen Berührungspunkt einer Doppeltangente hindurchläuft. Zufolge \Go{or-eq-881-17}{(17)} werden alle Berührungspunkte der Doppeltangenten auch durch die Kurve \(14^{\text{ten}}\) Grades \(X(x)=0\) ausgeschnitten. Jene fremden Schnittpunkte aber können jetzt nicht mehr hinzukommen; denn die Kurve \(14^{\text{ten}}\) Grades \(X(x)=0\) ist von der Auswahl der Geraden \(A(x)=0\) unabhängig. Damit ist der folgende Satz bewiesen: \emph{Auf der Kurve vierten Grades \(F(x)=0\) liegen 56 Berührungspunkte von Doppeltangenten; die Zahl der Doppeltangenten ist also 28.} Man könnte hiergegen nur noch einwenden, daß durch unsere Betrachtung die Zahl 28 nur erst als obere Grenze für die Anzahl der Doppeltangenten erwiesen sei; es könne ja möglich sein, daß die Kurve \(F(x)=0\) allemal durch mehrfache Punkte der Kurve \(14^{\text{ten}}\) Grades \(X(x)=0\) hindurchlaufe. Daß dies nicht zutrifft, lehrt das Beispiel der Kleinschen Kurve:
\[x_1^3x_2+x_2^3x_3+x_3^3x_1=0,\tag{18}\]
die in der Tat 28 Doppeltangenten besitzt.

\Head{\SecKey{3.2-s2}\HeadMark{3.2-h883}{§ 2. Steinersche Komplexe von Doppeltangenten}§ 2. Steinersche Komplexe von Doppeltangenten.}
Man wähle eine erste Doppeltangente als Seite \(x_1=0\) des Koordinatendreiecks. Sondert man dann aus allen Gliedern der biquadratischen Form \(F\), die \(x_1\) enthalten, diesen Faktor \(x_1\) ab, so läßt sich \(F\) in die Gestalt:
\[\EqKey{or-eq-884-1}F=x_1\varphi(x_1, x_2, x_3)-\psi(x_2, x_3)^2\tag{1}\]
setzen, wo \(\varphi\) eine kubische Form von \(x_1\), \(x_2\), \(x_3\) ist und \(\psi\) eine quadratische Form von \(x_2\), \(x_3\). Für \(x_1=0\) muß nämlich die biquadratische Gleichung \(F=0\) für das Verhältnis \(x_2:x_3\) zwei Doppelwurzeln haben. Lassen wir im letzten Gliede auch noch \(x_1\) zu, so können wir die Gestalt \Go{or-eq-884-1}{(1)} der biquadratischen Form in dreifach unendlich vielen Arten erzielen. Ist nämlich \(\lambda(x_1, x_2, x_3)\) eine lineare Form mit drei beliebig wählbaren Koeffizienten, so können wir auch:
\[F=x_1(\varphi+2\lambda\psi+x_1\lambda^2)-(\psi+\lambda x_1)^2\tag{2}\]
schreiben, wo in der ersten Klammer wieder eine kubische Form und in der zweiten eine quadratische Form steht.

Irgend eine zweite Doppeltangente sei durch Nullsetzen der in den \(x\) linearen Form \(y_1\) dargestellt. Wir fordern, daß der Kegelschnitt \(\psi+\lambda x_1=0\) durch die beiden Berührungspunkte dieser zweiten Doppeltangente hindurchläuft, womit für die drei Koeffizienten von \(\lambda\) zwei lineare Bedingungen vorgeschrieben sind. Wir wählen \(y_1=0\) zur zweiten Seite des Koordinatendreiecks und nennen der Gleichmäßigkeit \NFolio{FR2}{364}halber die dritte Koordinate \(z\). Die erhaltene Gestalt der biquadratischen Form aber schreiben wir gleich wieder so:
\[\EqKey{or-eq-885-3}F=x_1\varphi(x_1, y_1, z)-\psi(x_1, y_1, z)^2.\tag{3}\]

Für die Koordinaten der beiden Berührungspunkte der Doppeltangente \(y_1=0\) verschwinden \(\psi\) und \(F\), also zufolge \Go{or-eq-885-3}{(3)} auch \(\varphi\). Da in diesen beiden Punkten die Tangente durch \(y_1=0\) gegeben ist, so verschwinden in beiden Punkten die partiellen Ableitungen von \(F\) nach \(x_1\) und \(z\):
\[\begin{aligned} \frac{\partial F}{\partial x_1}&=\varphi+x_1\frac{\partial\varphi}{\partial x_1}-2\psi\frac{\partial\psi}{\partial x_1}=0, \\ \frac{\partial F}{\partial z}&=x_1\frac{\partial\varphi}{\partial z}-2\psi\frac{\partial\psi}{\partial z}=0. \end{aligned}\]
Es folgt also, da an beiden Stellen \(\varphi\) und \(\psi\), nicht aber \(x_1\)\Fn{Würde die Gerade \(x_1=0\) durch eine dieser beiden Stellen hindurchlaufen, so würden beide Gerade die Kurve daselbst zweipunktig schneiden. Die Kurve hätte dann hier einen Doppelpunkt, und die Geraden \(x_1=0\), \(y_1=0\) wären zwei Tangenten vom Doppelpunkt an die Kurve. Indessen sollte die Kurve doppelpunktfrei sein.}, verschwinden:
\[\frac{\partial\varphi(x_1, y_1, z)}{\partial x_1}=0,\quad \frac{\partial\varphi(x_1, y_1, z)}{\partial z}=0.\]
Demnach ist die Gerade \(y_1=0\) auch eine Doppeltangente der Kurve dritten Grades \(\varphi=0\), so daß diese Kurve in die fragliche Gerade und einen Kegelschnitt zerfällt. Entsprechend setzen wir \(\varphi=y_1\chi\) und haben für die biquadratische Form nach Auswahl zweier beliebiger Doppeltangenten \(x_1=0\), \(y_1=0\) die Darstellung:
\[\EqKey{or-eq-886-4}F=x_1y_1\chi-\psi^2,\tag{4}\]
wo \(\chi\) und \(\psi\) quadratische Formen sind.

Diese Gestalt unserer biquadratischen Form ist noch in einfach unendlich vielen Arten erreichbar. Haben wir ein zweites Mal die Gestalt:
\[F=x_1y_1X-\Psi^2\tag{5}\]
erhalten, so folgt als identische Gleichung:
\[\EqKey{or-eq-887-6}x_1y_1(X-\chi)=(\Psi-\psi)(\Psi+\psi).\tag{6}\]
Man nehme nun an, \(x_1\) gehe in dem einen Faktor, \(y_1\) aber im anderen Faktor der rechten Seite dieser Gleichung auf. Dann verschwinden im Schnittpunkte der beiden Geraden \(x_1=0\), \(y_1=0\) beide Faktoren \((\Psi\pm\psi)\) und also auch ihre Differenz \(2\psi\). Infolge von \Go{or-eq-886-4}{(4)} liegt dieser Schnittpunkt auf der Kurve vierten Grades und ist ein Doppelpunkt dieser Kurve. Da nun die Kurve als doppelpunktfrei vorausgesetzt wurde, so ist die Annahme unhaltbar, und also ist \(x_1y_1\) Teiler nur eines der beiden Faktoren in \Go{or-eq-887-6}{(6)} rechts. Da wir über das Vorzeichen von \(\Psi\) \NFolio{FR2}{365}noch verfügen können, so dürfen wir annehmen, daß \(x_1y_1\) in \((\Psi-\psi)\) aufgeht. Dann gilt, da \((\Psi-\psi)\) vom zweiten Grade ist, die identische Gleichung:
\[\Psi=\psi+\mu x_1y_1,\]
wo \(\mu\) eine Konstante ist. Aus \Go{or-eq-887-6}{(6)} folgt:
\[X=\chi+2\mu\psi+\mu^2x_1y_1,\]
und wir haben tatsächlich die einfach unendlich vielen Darstellungen:
\[F=x_1y_1(\chi+2\mu\psi+\mu^2x_1y_1)-(\psi+\mu x_1y_1)^2\tag{7}\]
unserer biquadratischen Form.

Es soll nun die Konstante \(\mu\) derart bestimmt werden, daß die quadratische Form:
\[\EqKey{or-eq-888-8}\chi+2\mu\psi+\mu^2x_1y_1\tag{8}\]
reduzibel wird und in zwei lineare Formen zerfällt, die alsdann durch \(x_2\) und \(y_2\) bezeichnet sein mögen. Für diesen Zerfall ist das Verschwinden der Diskriminante der quadratischen Form \Go{or-eq-888-8}{(8)} charakteristisch. Schreiben wir explizite:
\[\left\{\begin{aligned} \chi&=a_{11}x_1^2+a_{22}y_1^2+a_{33}z^2+2a_{12}x_1y_1+2a_{13}x_1z+2a_{23}y_1z, \\ \psi&=b_{11}x_1^2+b_{22}y_1^2+b_{33}z^2+2b_{12}x_1y_1+2b_{13}x_1z+2b_{23}y_1z, \end{aligned}\right.\tag{9}\]
so liefert die Forderung verschwindender Diskriminante für \(\mu\) die Gleichung fünften Grades:
\[\EqKey{or-eq-888-10}\begin{vmatrix} a_{11}+2\mu b_{11}, & a_{12}+2\mu b_{12}+\frac{1}{2}\mu^2, & a_{13}+2\mu b_{13} \\[7pt] a_{21}+2\mu b_{21}+\frac{1}{2}\mu^2, & a_{22}+2\mu b_{22}, & a_{23}+2\mu b_{23} \\[7pt] a_{31}+2\mu b_{31}, & a_{32}+2\mu b_{32}, & a_{33}+2\mu b_{33} \end{vmatrix}=0.\tag{10}\]
Setzt man eine der fünf Wurzeln \(\mu\) dieser Gleichung in die Form \Go{or-eq-888-8}{(8)} ein, so zerfällt diese in zwei lineare Faktoren. Die den fünf Wurzeln \(\mu\) entsprechenden Zerlegungen der Form \Go{or-eq-888-8}{(8)} nennen wir \(x_2y_2\), \(x_3y_3\), \(\cdots\), \(x_6y_6\), und die zugehörigen quadratischen Formen \((\psi+\mu x_1y_1)\) mögen durch \(\psi_2\), \(\psi_3\), \(\cdots\), \(\psi_6\) bezeichnet werden. Wir haben damit den folgenden Satz gewonnen: \emph{Nach Auswahl eines beliebigen Paares von Doppeltangenten \(x_1=0\), \(y_1=0\) der Kurve vierten Grades läßt sich die Gleichung der letzteren auf fünf Arten in die Gestalt:}
\[\EqKey{or-eq-888-11}x_1y_1x_ky_k-\psi_k^2=0,\quad k=2,3,\cdots,6,\tag{11}\]
\emph{kleiden, wo \(x_k\), \(y_k\) fünf Paare linearer Formen und \(\psi_k\) fünf ihnen entsprechende quadratische Formen sind.}

Es ist aus \Go{or-eq-888-11}{(11)} unmittelbar einleuchtend, daß wir in \(x_k=0\), \(y_k=0\) wieder ein Paar von Doppeltangenten der Kurve vierten Grades dargestellt finden, deren vier Berührungspunkte gleichfalls auf dem Kegelschnitt \(\psi_k=0\) liegen. Man kann demnach dem gewonnenen Ergebnis auch folgende Gestalt verleihen: \emph{Nach Auswahl eines beliebigen Paares von Doppeltangenten \(x_1=0\), \(y_1=0\) gibt es fünf zugehörige} \NFolio{FR2}{366}\emph{weitere Paare \(x_k=0\), \(y_k=0\) von der Art, daß die acht Berührungspunkte des einzelnen der fünf Quadrupel auf der Kurve vierten Grades durch einen Kegelschnitt \(\psi_k=0\) ausgeschnitten werden}\Fn{Die Forderung, daß von den zwölf hier in Frage kommenden Doppeltangenten irgend zwei identisch ausfallen, hat eine Relation zwischen den Koeffizienten \(a_{ik}\), \(b_{ik}\) zur Folge. Man kann demnach zunächst die Koeffizienten so bestimmt denken, daß in keinem Falle ein solches Identischwerden auftritt. Aus funktionentheoretischen Erwägungen weiß man, daß die gesamten doppelpunktfreien Kurven vierten Grades ein einziges Kontinuum bilden. Der Zusammenfall zweier Doppeltangenten bedingt aber (vgl. die voraufgehende Fußnote) das Auftreten zweier Doppelpunkte. Bei den doppelpunktfreien Kurven vierten Grades wird demnach das im Texte betrachtete System stets aus zwölf getrennten Doppeltangenten bestehen.}. Das System der sechs Doppeltangentenpaare \(x_k=0\), \(y_k=0\) heißt nach \Sp{Weber} ein „\emph{Steinerscher Komplex}“ von Doppeltangenten\Fn{Die ersten grundlegenden und weitreichenden Entdeckungen über das Problem der Doppeltangenten der Kurve vierten Grades machte \Sp{Steiner} im Jahre 1852; man vgl. dessen Abhandlung „Eigenschaften der Kurven vierten Grades rücksichtlich ihrer Doppeltangenten“, Journ. f. Math., Bd, 49, S. 265. Unabhängig von Steiner hat zu der gleichen Zeit auch \Sp{Hesse} seine grundlegende Arbeit „Über die Doppeltangenten der Kurven vierter Ordnung“, Journ. f. Math., Bd. 49, S. 279 verfaßt.}. Die frühere Sprechweise „Steinersche Gruppe“ ist wegen der anderen Bedeutung des Begriffs einer „Gruppe“ in der Algebra unzweckmäßig.

Durch \(x_2=0\), \(y_2=0\) und \(x_3=0\), \(y_3=0\) seien jetzt irgend zwei unter den fünf Paaren \(x_k=0\), \(y_k=0\) von Doppeltangenten, die wir dem Paare \(x_1=0\), \(y_1=0\) zugeordnet fanden, dargestellt. Aus den beiden Gestalten:
\[F=x_1y_1x_2y_2-\psi_2^2,\quad F=x_1y_1x_3y_3-\psi_3^2\]
der biquadratischen Form folgen die identischen Gleichungen:
\[\begin{gathered} x_1y_1x_2y_2-\psi_2^2=x_1y_1x_3y_3-\psi_3^2, \\ x_1y_1(x_2y_2-x_3y_3)=(\psi_2-\psi_3)(\psi_2+\psi_3). \end{gathered}\]
Wie oben schließen wir, daß \(x_1y_1\) als Divisor in \emph{einem} der beiden rechts stehenden Faktoren enthalten ist, da die Kurve doppelpunktfrei sein sollte. Wir dürfen demnach, da das Vorzeichen von \(\psi_3\) noch gewechselt werden darf, auf die weiteren identischen Gleichungen schließen:
\[ax_1y_1=\psi_2-\psi_3,\quad x_2y_2-x_3y_3=a(\psi_2+\psi_3),\tag{12}\]
unter \(a\) eine von \(0\) verschiedene Konstante verstanden. Für die quadratische Form \(\psi_2\) ergibt sich hieraus die Gleichung:
\[2a\psi_2=a^2x_1y_1+x_2y_2-x_3y_3,\]
und die biquadratische Form \(F\) gestattet die Darstellung:
\[\EqKey{or-eq-890-13}4a^2F=4a^2x_1y_1x_2y_2-(a^2x_1y_1+x_2y_2-x_3y_3)^2.\tag{13}\]

\NFolio{FR2}{367}Nun dürfen wir die linearen Formen \(x_1\), \(x_2\), \(x_3\) noch um konstante Faktoren ändern, ohne daß ihre Brauchbarkeit Einbuße erleidet. Statt ihrer führen wir \(x_1'\), \(x_2'\), \(x_3'\) durch folgende Gleichungen ein:
\[ax_1=x_1',\quad x_2=ax_2',\quad x_3=ax_3'.\]
Lassen wir dann nach Transformation der Gleichung \Go{or-eq-890-13}{(13)} auf die \(x'\) die oberen Indizes sogleich wieder fort, so ergibt sich nach Forthebung des Faktors \(a^2\) aus der Gleichung \Go{or-eq-890-13}{(13)} für das Vierfache unserer biquadratischen Form \(F\) die Darstellung:
\[4F=4x_1y_1x_2y_2-(x_1y_1+x_2y_2-x_3y_3)^2\]
oder in entwickelter Gestalt:
\[\EqKey{or-eq-891-14}\left\{\begin{aligned} 4F=2x_2y_2x_3y_3&+2x_3y_3x_1y_1+2x_1y_1x_2y_2 \\ &-x_1^2y_1^2-x_2^2y_2^2-x_3^2y_3^2 \end{aligned}\right.\tag{14}\]

Die Symmetrie der rechten Seite in den drei Indizes 1, 2, 3 ist von grundlegender Bedeutung. Wir erkennen, daß alle sechs Paare von Doppeltangenten \(x_k=0\), \(y_k=0\) im Steinerschen Komplex gleichberechtigt sind: \emph{Man wird immer wieder zu dem gleichen Steinerschen Komplex geführt, wenn man die vorstehende Entwicklung an irgend eines der fünf anderen Paare \(x_k=0\), \(y_k=0\) statt an \(x_1=0\), \(y_1=0\) anknüpft.} Da sich aus den 28 Doppeltangenten im ganzen 378 Tangentenpaare bilden lassen, so folgt: \emph{Es gibt bei einer doppelpunktfreien Kurve vierten Grades im ganzen 63 Steinersche Komplexe; jedes Tangentenpaar gehört einem und nur einem dieser Komplexe an.}

\Head{\SecKey{3.2-s3}\HeadMark{3.2-h893}{§ 3. Tripel und Quadrupel von Doppeltangenten}§ 3. Tripel und Quadrupel von Doppeltangenten.}
Die einzelne Doppeltangente, die durch eine Gleichung \(x_k=0\) oder \(y_k=0\) dargestellt ist, wollen wir der Kürze halber durch bloße Angabe der linken Gleichungsseite \(x_k\) oder \(y_k\) charakterisieren. Die sechs Doppeltangentenpaare des einzelnen Steinerschen Komplexes lassen sich wieder zu 15 Paaren kombinieren
\[\EqKey{or-eq-894-1}x_i,\ y_i;\quad x_k,\ y_k,\quad i,\ k=1,2,\cdots,6\tag{1}\]
Das einzelne dieser 15 Tangentenquadrupel \Go{or-eq-894-1}{(1)} ist dadurch charakterisiert, daß die acht Berührungspunkte dieser vier Tangenten auf einem Kegelschnitt gelegen sind und den vollen Schnitt der Kurve vierten Grades mit diesem Kegelschnitt darstellen. Das gleiche Quadrupel wird auch noch von zwei anderen Steinerschen Komplexen geliefert, bei denen die folgenden Paare von Doppeltangentenpaaren vorliegen:
\[\left\{\begin{aligned} &x_i,\ x_k;\quad y_i,\ y_k, \\ &x_i,\ y_k;\quad x_k,\ y_i. \end{aligned}\right.\tag{2}\]
Im übrigen ist aus den Rechnungen des \Go{or-3.2-s2}{§ 2} einleuchtend, daß man \emph{jedes} Quadrupel von Doppeltangenten, bei dem die acht Berührungspunkte auf \NFolio{FR2}{368}einem Kegelschnitt liegen, in den Steinerschen Komplexen, und zwar immer in drei solchen antrifft. Da wir 63 solche Komplexe haben, so folgt der Satz: \emph{Es gibt im ganzen 315 Quadrupel von Doppeltangenten der Kurve vierten Grades von der Art, daß durch die acht Berührungspunkte der Tangenten des einzelnen Quadrupels ein Kegelschnitt hindurchläuft.}

Die Tripel von Doppeltangenten betreffend hat \Sp{Frobenius}\Fn{Vgl. dessen Abhandlung „Über die Beziehungen zwischen den 28 Doppeltangenten einer ebenen Kurve vierter Ordnung“, Journ. f. Math., Bd. 99, S. 275.} im Anschluß an eine Untersuchung über Thetacharakteristiken folgende Bezeichnung eingeführt: Ein \emph{Tripel} von Doppeltangenten der ebenen Kurve vierten Grades heißt „\emph{syzygetisch}“ oder „\emph{azygetisch}“, je nachdem die sechs Berührungspunkte der drei Tangenten des Tripels auf einem Kegelschnitt liegen oder nicht. Aus den bisherigen Darlegungen folgt ohne weiteres der Satz: \emph{Drei Doppeltangenten, die einem und demselben Steinerschen Komplex angehören, und zwar in der Art, daß zwei von ihnen ein Paar dieses Komplexes bilden, wie z. B. die drei Tangenten \(x_1\), \(y_1\), \(x_2\), bilden stets ein syzygetisches Tripel.}

Weiter läßt sich ohne besondere Mühe der folgende Satz zeigen: \emph{Drei Doppeltangenten, die einem und demselben Steinerschen Komplex angehören, ohne daß irgend zwei von ihnen ein Paar dieses Komplexes bilden, wie z. B. die Tangenten \(x_1\), \(x_2\), \(x_3\), liefern stets ein azygetisches Tripel.} Zum Beweise beachte man, daß die drei Geraden \(x_1\), \(x_2\), \(x_3\) nicht durch einen Punkt laufen, da ein solcher Punkt zufolge \Go{or-eq-891-14}{(14)} \Go{or-f-FR2-367}{S. 367} der Kurve vierten Grades angehören würde, und zwar als mehrfacher Punkt, was jedoch ausgeschlossen ist. Wir dürfen demnach die fraglichen drei Tangenten als Seiten des Koordinatendreiecks benutzen und mögen für die Linearformen \(y_1\), \(y_2\), \(y_3\) in den \(x\) die Darstellungen finden:
\[\EqKey{or-eq-896-3}\left\{\begin{aligned} y_1&=\alpha_{11}x_1+\alpha_{12}x_2+\alpha_{13}x_3, \\ y_2&=\alpha_{21}x_1+\alpha_{22}x_2+\alpha_{23}x_3, \\ y_3&=\alpha_{31}x_1+\alpha_{32}x_2+\alpha_{33}x_3. \end{aligned}\right.\tag{3}\]
Aus der Kurvengleichung:
\[\EqKey{or-eq-896-4}\left\{\begin{aligned} 2x_2y_2x_3y_3&+2x_3y_3x_1y_1+2x_1y_1x_2y_2 \\ &-x_1^2y_1^2-x_2^2y_2^2-x_3^2y_3^2=0\FnM{or3} \end{aligned}\right.\tag{4}\]\FnT{or3}{Man kleidet diese Gleichung auch vielfach in die irrationale Gestalt: \[\sqrt{x_1y_1}+\sqrt{x_2y_2}+\sqrt{x_3y_3}=0.\]}
läßt sich der Schluß ziehen, daß keiner der drei Koeffizienten \(\alpha_{11}\), \(\alpha_{22}\), \(\alpha_{33}\) verschwinden kann. Wäre nämlich z. B. \(\alpha_{11}=0\), so würde die Tangente \(y_1\) durch den Schnittpunkt der Tangenten \(x_2\), \(x_3\) laufen, und dieser Punkt würde zufolge \Go{or-eq-896-4}{(4)} der Kurve angehören, und zwar wieder als mehrfacher Punkt. Man berechne nun die Koordinaten der Berührungspunkte der \NFolio{FR2}{369}drei Tangenten \(x_1\), \(x_2\), \(x_3\). Wir haben zufolge \Go{or-eq-896-3}{(3)} und \Go{or-eq-896-4}{(4)} die drei Paare von Gleichungen zu lösen:
\[\EqKey{or-eq-896-5}\left\{\begin{aligned} x_1&=0,&\quad x_2(\alpha_{22}x_2+\alpha_{23}x_3)-x_3(\alpha_{32}x_2+\alpha_{33}x_3)&=0, \\ x_2&=0,&\quad x_3(\alpha_{31}x_1+\alpha_{33}x_3)-x_1(\alpha_{11}x_1+\alpha_{13}x_3)&=0, \\ x_3&=0,&\quad x_1(\alpha_{11}x_1+\alpha_{12}x_2)-x_2(\alpha_{21}x_1+\alpha_{22}x_2)&=0, \end{aligned}\right.\tag{5}\]
von denen jedes Paar für eine der Tangenten die Berührungspunkte liefert. Sollten diese sechs Punkte nun auf einem Kegelschnitte liegen, so sei dessen Gleichung:
\[A_1x_1^2+A_2x_2^2+A_3x_3^2+2A_{23}x_2x_3+2A_{31}x_3x_1+2A_{12}x_1x_2=0.\]
Die drei unter \Go{or-eq-896-5}{(5)} rechts stehenden Gleichungen zweiten Grades müßten also ersetzbar sein durch die drei Gleichungen:
\[\begin{aligned} A_2x_2^2+A_3x_3^2+2A_{23}x_2x_3&=0, \\ A_1x_1^2+A_3x_3^2+2A_{13}x_1x_3&=0, \\ A_1x_1^2+A_2x_2^2+2A_{12}x_1x_2&=0, \end{aligned}\]
woraus wir, unter \(c_1\), \(c_2\) und \(c_3\) drei Konstanten verstanden, die Folgerungen ziehen:
\[\begin{aligned} A_2&=c_1\alpha_{22},&\quad A_3&=-c_1\alpha_{33}, \\ A_3&=c_2\alpha_{33},&\quad A_1&=-c_2\alpha_{11}, \\ A_1&=c_3\alpha_{11},&\quad A_2&=-c_3\alpha_{22}. \end{aligned}\]
Da die \(\alpha_{11}\), \(\alpha_{22}\), \(\alpha_{33}\) nicht verschwinden, so gilt:
\[c_1=-c_3,\quad c_3=-c_2,\quad c_2=-c_1,\]
so daß die Konstanten \(c\) verschwinden und damit auch \(A_1=0\), \(A_2=0\), \(A_3=0\) gewonnen wird. Die Gleichung des fraglichen Kegelschnitts müßte demnach:
\[A_{23}x_2x_3+A_{31}x_3x_1+A_{12}x_1x_2=0\]
sein. Dann aber würde der Kegelschnitt durch die Ecken des Koordinatendreiecks laufen, während doch, wie wir wissen, diese Eckpunkte nicht die Tangentenberührungspunkte sind. Damit ist die Behauptung des letzten Satzes eingelöst.

Weiterhin bezeichnen wir auch ein \emph{Quadrupel} von Doppeltangenten als „\emph{syzygetisch}“, wenn die acht Berührungspunkte der Doppeltangenten des Quadrupels auf einem Kegelschnitte liegen. Andererseits soll irgend ein System von Doppeltangenten „\emph{azygetisch}“ heißen, wenn je drei aus dem System zu entnehmende Doppeltangenten ein azygetisches Tripel bilden.

Irgend einen ersten Steinerschen Komplex bezeichnen wir wie bisher durch:
\[\EqKey{or-eq-898-6}x_1,y_1,\quad x_2,y_2,\quad x_3,y_3,\quad x_4,y_4,\quad x_5,y_5,\quad x_6,y_6.\tag{6}\] \NFolio{FR2}{370}Aus der Kurvengleichung:
\[x_1y_1x_2y_2-\psi_2^2=0\]
ergibt sich dann, daß der zum Tangentenpaare \(x_1\), \(x_2\) gehörende Komplex auch das Paar \(y_1\), \(y_2\) enthalten muß, und daß im Komplex des Paares \(x_1\), \(y_2\) auch das Paar \(x_2\), \(y_1\) auftritt. Wir reihen dementsprechend an den Steinerschen Komplex \Go{or-eq-898-6}{(6)} die beiden folgenden Komplexe an:
\[\EqKey{or-eq-898-7}x_1,x_2,\quad y_1,y_2,\quad \cdots,\tag{7}\]
\[\EqKey{or-eq-898-8}x_1,y_2,\quad x_2,y_1,\quad \cdots.\tag{8}\]
Aus den beiden letzten Sätzen ergibt sich, daß die Komplexe \Go{or-eq-898-6}{(6)} und \Go{or-eq-898-7}{(7)} außer \(x_1\), \(y_1\), \(x_2\), \(y_2\) keine Doppeltangente gemein haben. Käme nämlich z. B. die Doppeltangente \(x_3\) auch im Komplex \Go{or-eq-898-7}{(7)} vor, so wäre \(x_1\), \(x_2\), \(x_3\) nach dem ersten Satze ein syzygetisches Tripel, während doch aus dem zweiten Satze wegen der Stellung von \(x_1\), \(x_2\), \(x_3\) im Komplex \Go{or-eq-898-6}{(6)} folgt, daß diese Doppeltangenten ein azygetisches Tripel bilden. Die gleiche Überlegung zeigt, daß überhaupt je zwei unter den drei Komplexen \Go{or-eq-898-6}{(6)}, \Go{or-eq-898-7}{(7)} und \Go{or-eq-898-8}{(8)} außer \(x_1\), \(x_2\), \(y_1\), \(y_2\) keine Doppeltangente gemein haben. Da nun in jedem dieser Komplexe außer \(x_1\), \(y_1\), \(x_2\), \(y_2\) noch acht weitere Doppeltangenten auftreten, so folgt: In den drei Komplexen \Go{or-eq-898-6}{(6)}, \Go{or-eq-898-7}{(7)} und \Go{or-eq-898-8}{(8)} treten alle 28 Doppeltangenten auf, und zwar die Doppeltangenten \(x_1\), \(y_1\), \(x_2\), \(y_2\) je dreimal, jede der übrigen aber einmal.

Alle in \Go{or-eq-898-7}{(7)} und \Go{or-eq-898-8}{(8)} auftretenden Doppeltangenten außer \(x_2\) und \(y_2\) bilden nun mit \(x_1\), \(y_1\) azygetische Tripel. Da wir das Paar \(x_1\), \(y_1\) zu Anfang beliebig auswählten, so folgt: \emph{Mit einem beliebigen Paare von Doppeltangenten \(x_1\), \(y_1\) bilden genau zehn weitere Doppeltangenten syzygetische Tripel, nämlich die zehn Doppeltangenten, die dem zum Paare \(x_1\), \(y_1\) gehörenden Steinerschen Komplexe angehören.} Hiernach wird jedes syzygetische Tripel durch eine bestimmte vierte Doppeltangente zu einem syzygetischen Quadrupel ergänzt. Der durch die sechs Berührungspunkte des Tripels laufende Kegelschnitt schneidet auf der Kurve vierten Grades auch noch die Berührungspunkte jener vierten Tangente aus. Jedes der 315 syzygetischen Quadrupel liefert uns somit vier syzygetische Tripel. Da wir im ganzen 3276 Tripel von Doppeltangenten haben, so folgt: \emph{Es gibt bei einer doppelpunktfreien Kurve vierten Grades 1260 syzygetische und 2016 azygetische Tripel von Doppeltangenten.}

\Head{\SecKey{3.2-s4}\HeadMark{3.2-h900}{§ 4. Paare und Tripel von Steinerschen Komplexen}§ 4. Paare und Tripel von Steinerschen Komplexen.}
Ein beliebiger unter den 63 Steinerschen Komplexen, den wir symbolisch mit \(K_1\) bezeichnen wollen, setze sich aus den folgenden sechs Tangentenpaaren zusammen:
\[x_1,y_1,\quad x_2,y_2,\quad x_3,y_3,\quad x_4,y_4,\quad x_5,y_5,\quad x_6,y_6.\tag{\(K_1\)}\] \NFolio{FR2}{371}Aus \(K_1\) stellen wir wie in \Go{or-3.2-s3}{§ 3} die beiden weiteren Komplexe:
\[x_1,x_2,\quad y_1,y_2,\quad \cdots,\tag{\(K_2\)}\]
\[x_1,y_2,\quad x_2,y_1,\quad \cdots,\tag{\(K_3\)}\]
her, die im Verein mit \(K_1\), wie wir wissen, bereits alle 28 Doppeltangenten erschöpfen. Bei diesem Prozeß haben wir das Paar:
\[x_1,y_1,\quad x_2,y_2\]
der Tangentenpaare bevorzugt. Nun können wir aber im ganzen 15 Paare
\[x_i,y_i,\quad x_k,y_k\]
von Tangentenpaaren aus dem Komplex \(K_1\) herausgreifen und jedem Paar entsprechend ein Paar von Komplexen bilden
\[x_i,x_k,\quad y_i,y_k,\quad \cdots,\tag{\(K_2'\)}\]
\[x_i,y_k,\quad x_k,y_i,\quad \cdots,\tag{\(K_3'\)}\]
die alle voneinander und von \(K_1\) verschieden sind. Sie erschöpfen insgesamt 31 von den 63 Komplexen.

Um die übrigen Komplexe zu gewinnen, durchlaufe \(z_1\) die 16 in \(K_2\) und \(K_3\) gegenüber \(K_1\) neu auftretenden Doppeltangenten. Die 32 Komplexe:
\[x_1,z_1,\quad \cdots,\tag{\(K_4\)}\]
\[y_1,z_1,\quad \cdots\tag{\(K_5\)}\]
sind dann voneinander und von den 31 schon hergestellten Komplexen verschieden, so daß wir in \(K_1\), \(K_2'\), \(K_3'\), \(K_4\) und \(K_5\) alle 63 Komplexe gewonnen haben.

Es soll nun die Verteilung der Doppeltangenten auf die Komplexe \(K_4\) und \(K_5\) näher untersucht werden. Eine beliebige unter den 16 Doppeltangenten \(z_1\) werde herausgegriffen; sie gehöre, wie wir ohne Beschränkung der Allgemeingültigkeit der Überlegung annehmen dürfen, dem Komplex \(K_2\) an\Fn{Ist \(z_1\) in \(K_3\) enthalten, so genügt der Austausch der Bezeichnungen \(x_1\) und \(y_1\), um zur Annahme des Textes zu gelangen.} und bilde in ihm das Paar \(z_1\), \(z_2\). Die Komplexe \(K_4\) und \(K_5\) schreiben sich dann etwas ausführlicher so:
\[x_1,z_1,\quad x_2,z_2,\quad \cdots,\tag{\(K_4\)}\]
\[y_1,z_1,\quad y_2,z_2,\quad \cdots.\tag{\(K_5\)}\]

Wir stellen nun die folgenden drei Komplexe nebeneinander:
\[x_1,z_1,\quad x_2,z_2,\quad \cdots,\tag{\(K_4\)}\]
\[x_1,x_2,\quad z_1,z_2,\quad \cdots,\tag{\(K_2\)}\]
\[x_1,z_2,\quad x_2,z_1,\quad \cdots,\tag{\(K_6\)}\]
die wie die Komplexe \(K_1\), \(K_2\), \(K_3\) alle 28 Doppeltangenten enthalten. Demnach treten hier auch die beiden Tangenten \(x_3\), \(y_3\) auf, natürlich \NFolio{FR2}{372}nicht als Tangentenpaar, da sie als solches nur in \(K_1\) enthalten sind. In \(K_2\) kann, wie wir schon wissen, weder \(x_3\) noch \(y_3\) vorkommen. Auch können diese Doppeltangenten nicht beide in \(K_4\) oder beide in \(K_6\) enthalten sein; sonst wäre nämlich das Tripel \(x_1\), \(x_3\), \(y_3\) azygetisch, während es doch wegen \(K_1\) syzygetisch ist. Da wir übrigens die Bezeichnungen \(x_3\) und \(y_3\) auch noch austauschen dürfen, so beschränken wir die Allgemeingültigkeit der Betrachtung nicht, wenn wir annehmen, daß die Doppeltangente \(x_3\) in \(K_4\) und \(y_3\) in \(K_6\) enthalten ist. Insbesondere gehöre \(x_3\) in \(K_4\) dem Paare \(x_3\), \(z_3\) an. Die zweite Doppeltangente \(z_3\) dieses Paares kann nicht in \(K_1\) enthalten sein; sonst wäre \(K_4\) wegen seines Paares \(x_3\), \(z_3\) unter den Komplexen \(K_2'\), \(K_3'\) enthalten. Also findet sich \(z_3\) in \(K_2\) oder \(K_3\). Käme aber \(z_3\) in \(K_2\) vor, so wäre \(z_1\), \(z_2\), \(z_3\) ein syzygetisches Tripel, was wegen des Komplexes:
\[x_1,z_1,\quad x_2,z_2,\quad x_3,z_3,\quad \cdots\tag{\(K_4\)}\]
ausgeschlossen ist. Also steckt \(z_3\) im Komplex \(K_3\).

Man betrachte nun die beiden Komplexe:
\[x_2,z_2,\quad x_3,z_3,\quad \cdots,\tag{\(K_4\)}\]
\[x_2,x_3,\quad z_2,z_3,\quad \cdots.\tag{\(K_7\)}\]
Da \(x_2\), \(x_3\), \(y_2\), \(y_3\) ein syzygetisches Quadrupel bilden, so enthält \(K_7\) auch das Paar \(y_2\), \(y_3\), so daß auch die Doppeltangenten \(y_2\), \(y_3\), \(z_2\), \(z_3\) ein syzygetisches Quadrupel bilden. Somit gehören die Paare \(y_2\), \(z_2\) und \(y_3\), \(z_3\) dem gleichen Komplexe an. Man hat demnach genauer:
\[x_1,z_1,\quad x_2,z_2,\quad x_3,z_3,\quad \cdots,\tag{\(K_4\)}\]
\[y_1,z_1,\quad y_2,z_2,\quad y_3,z_3,\quad \cdots.\tag{\(K_5\)}\]

Die gleiche Betrachtung, die wir soeben für das Paar \(x_3\), \(y_3\) ausführten, kann man mit demselben Erfolge auch an jedes der drei letzten Paare des Komplexes \(K_1\) anschließen. Wir finden demnach als endgültige Gestalt der Komplexe \(K_4\) und \(K_5\):
\[x_1,z_1,\quad x_2,z_2,\quad x_3,z_3,\quad x_4,z_4,\quad x_5,z_5,\quad x_6,z_6,\tag{\(K_4\)}\]
\[y_1,z_1,\quad y_2,z_2,\quad y_3,z_3,\quad y_4,z_4,\quad y_5,z_5,\quad y_6,z_6.\tag{\(K_5\)}\]
Die sechs Doppeltangenten \(z_1\), \(z_2\), \(\cdots\), \(z_6\) bilden ein azygetisches System. Da dem Komplex \(K_2\) das Paar \(z_1\), \(z_2\) angehört, so müssen die weiteren vier Doppeltangenten \(z_3\), \(z_4\), \(z_5\), \(z_6\) dem Komplex \(K_3\) angehören, und zwar ohne daß irgend zwei von ihnen in \(K_3\) gepaart wären.

Man erinnere sich nun, daß der Komplex \(K_1\) irgend ein willkürlich herausgegriffener war, und daß sich die 62 übrigen Komplexe aus den 30 Komplexen \(K_2'\), \(K_3'\) und den 32 Komplexen \(K_4\), \(K_5\) zusammensetzen. Es ergibt sich somit der wichtige Satz: \emph{Irgend zwei Steinersche Komplexe haben entweder ein syzygetisches Quadrupel von Doppeltangenten gemein oder aber ein azygetisches System von sechs Doppeltangenten.} Im ersten Falle, also dem eines Paares \(K_1\), \(K_2'\) oder \(K_1\), \(K_3'\), sprechen wir von einem „\emph{syzygetischen Komplexpaare}“. Zu jedem solchen Paare gibt es \NFolio{FR2}{373}noch einen bestimmten dritten Komplex, der dasselbe syzygetische Quadrupel enthält. Drei solche Komplexe, wie \(K_1\), \(K_2'\), \(K_3'\), bilden ein „\emph{syzygetisches Komplextripel}“. Zwei Steinersche Komplexe, die ein azygetisches System von sechs Doppeltangenten gemein haben, mögen ein „\emph{azygetisches Komplexpaar}“ bilden. Zu jedem solchen Komplexpaar gehört dann noch ein dritter Komplex, der mit jedem Komplex des Paares selbst wieder ein azygetisches Paar bildet. Man spricht dann von einem „\emph{azygetischen Komplextripel}“, wie ein solches z. B. von den drei Komplexen \(K_1\), \(K_4\), \(K_5\) gebildet wird. In einem syzygetischen Komplextripel treten alle 28 Doppeltangenten auf, in einem azygetischen indessen nur 18.

\Head{\SecKey{3.2-s5}\HeadMark{3.2-h908}{§ 5. Aronholdsche Siebensysteme}§ 5. Aronholdsche Siebensysteme.}
Aus der Existenz der Steinerschen Komplexe ist einleuchtend, daß es azygetische Systeme zu sechs Doppeltangenten gibt. Durch \Sp{Aronhold} ist die Aufmerksamkeit auf wichtige \emph{azygetische Systeme von sieben Doppeltangenten} gelenkt, die man nach ihm als „\emph{Aronholdsche Siebensysteme}“ bezeichnet\Fn{Vgl. die Aronholdsche Abhandlung „Über den gegenseitigen Zusammenhang der 28 Doppeltangenten einer allgemeinen Kurve vierten Grades“, Berliner Monatsberichte von 1864, S. 499.}. Die Existenz solcher Siebensysteme geht leicht aus den Betrachtungen von \Go{or-3.2-s4}{§ 4} hervor. Es sei in:
\[\EqKey{or-eq-909-1}\left\{\begin{aligned} &x_1,y_1,\quad x_2,y_2,\quad x_3,y_3,\quad x_4,y_4,\quad x_5,y_5,\quad x_6,y_6, \\ &x_1,z_1,\quad x_2,z_2,\quad x_3,z_3,\quad x_4,z_4,\quad x_5,z_5,\quad x_6,z_6 \end{aligned}\right.\tag{1}\]
irgend ein azygetisches Komplexpaar gegeben; \emph{dann haben wir z. B. in:}
\[\EqKey{or-eq-909-2}x_1,\quad x_2,\quad x_3,\quad x_4,\quad x_5,\quad y_6,\quad z_6\tag{2}\]
\emph{ein Aronholdsches Siebensystem.} Die aus \Go{or-eq-909-2}{(2)} herauszugreifenden Tangententripel, die entweder keine der beiden Doppeltangenten \(y_6\), \(z_6\) oder nur eine von ihnen enthalten, sind nämlich wegen \Go{or-eq-909-1}{(1)} alle azygetisch. Der zum Paare \(y_6\), \(z_6\) gehörende Komplex, der das Komplexpaar \Go{or-eq-909-1}{(1)} zum azygetischen Komplextripel ergänzt (in \Go{or-3.2-s4}{§ 4} durch \(K_5\) bezeichnet), enthält aber keine der Doppeltangenten \(x\), so daß auch die fünf Tripel \(x_k\), \(y_6\), \(z_6\) azygetisch sind.

Es besteht nun der folgende Satz: \emph{Irgend sechs Doppeltangenten eines Aronholdschen Siebensystems kommen in einem und nur in einem Steinerschen Komplex vor.} Haben wir ein beliebiges Siebensystem:
\[\EqKey{or-eq-910-3}x_1,\quad x_2,\quad x_3,\quad x_4,\quad x_5,\quad x_6,\quad x_7,\tag{3}\]
so soll zunächst bewiesen werden, daß die sechs Tangenten:
\[\EqKey{or-eq-910-4}x_1,\quad x_2,\quad x_3,\quad x_4,\quad x_5,\quad x_6\tag{4}\]
nicht in zwei verschiedenen Steinerschen Komplexen vorkommen können. Würden zwei solche Komplexe existieren, so bezeichnen wir sie wie \NFolio{FR2}{374}unter \Go{or-eq-909-1}{(1)}. Dieses Komplexpaar ist dann azygetisch. Wir ziehen nun auch noch den Komplex:
\[\EqKey{or-eq-910-5}y_1,z_1,\quad y_2,z_2,\quad y_3,z_3,\quad y_4,z_4,\quad y_5,z_5,\quad y_6,z_6\tag{5}\]
heran, der das Paar \Go{or-eq-909-1}{(1)} zum azygetischen Komplextripel ergänzt, und bilden aus dem Komplex \Go{or-eq-910-5}{(5)} das syzygetische Komplextripel:
\[\EqKey{or-eq-910-6}\left\{\begin{aligned} &y_1,z_1,\quad y_2,z_2,\quad y_3,z_3,\quad \cdots, \\ &y_1,y_2,\quad z_1,z_2,\quad x_1,x_2,\quad \cdots, \\ &y_1,z_2,\quad y_2,x_1\Sic{114},\quad \cdots,\quad \cdots. \end{aligned}\right.\tag{6}\]
In diesem Tripel müßten die fünf Doppeltangenten \(x_3\), \(x_4\), \(x_5\), \(x_6\), \(x_7\) auftreten, und zwar offenbar allein im letzten Komplex \Go{or-eq-910-6}{(6)}; würde nämlich im zweiten Komplex eines dieser \(x_k\) auftreten, so wäre das Tripel \(x_1\), \(x_2\), \(x_k\) syzygetisch. Im letzten Komplex \Go{or-eq-910-6}{(6)} sind aber nur noch vier Tangentenpaare ungenannt. Sollen hier die fünf Tangenten \(x_3\), \(x_4\), \(\cdots\), \(x_7\) untergebracht werden, so müssen mindestens zwei \(x_i\), \(x_k\) gepaart sein. Dann aber weist man sofort syzygetische Tripel \(x_i\), \(x_k\), \(x_l\) nach, was dem azygetischen System \Go{or-eq-910-3}{(3)} widerspricht. Das System \Go{or-eq-910-4}{(4)} kann also höchstens in \emph{einem} Komplex auftreten. Da die Bezeichnungen der sieben Tangenten \Go{or-eq-910-3}{(3)} noch beliebig getauscht werden können, so ist einleuchtend, daß kein aus \Go{or-eq-910-3}{(3)} entnehmbares System von sechs Doppeltangenten in mehr als einem Komplex auftreten kann.

Um zu untersuchen, ob das aus \Go{or-eq-910-3}{(3)} beliebig herausgegriffene System \Go{or-eq-910-4}{(4)} auch wirklich immer in einem Steinerschen Komplex auftritt, entnehmen wir dem System \Go{or-eq-910-4}{(4)} zwei beliebige Doppeltangenten, etwa \(x_1\) und \(x_2\), und bilden den zu diesem Paare gehörenden Komplex:
\[x_1,x_2,\quad y_1,y_2,\quad \cdots.\]
Eines der fünf weiteren Paare dieses Komplexes sei \(y_1\), \(y_2\). Wir bilden dann das syzygetische Komplextripel:
\[x_1,x_2,\quad y_1,y_2,\quad \cdots,\tag{\(K_1\)}\]
\[x_1,y_1,\quad x_2,y_2,\quad \cdots,\tag{\(K_2\)}\]
\[x_1,y_2,\quad x_2,y_1,\quad \cdots,\tag{\(K_3\)}\]
was auf fünf Arten geschehen kann, da wir für \(y_1\), \(y_2\), wie gesagt, fünf Tangentenpaare zur Verfügung haben. Im Tripel \(K_1\), \(K_2\), \(K_3\) kommen die fünf übrigen Tangenten \(x_3\), \(x_4\), \(x_5\), \(x_6\), \(x_7\) sicher vor. In \(K_1\) kann keine dieser Tangenten auftreten, da wir sonst ein syzygetisches Tripel \(x_1\), \(x_2\), \(x_k\) hätten. Aus dem gleichen Grunde können sie in \(K_2\) und \(K_3\) nicht gepaart auftreten. Hiernach müssen sich die \(x_3\), \(x_4\), \(x_5\), \(x_6\), \(x_7\) entweder zu 3 und 2 oder zu 4 und 1 ungepaart auf die Komplexe \(K_2\), \(K_3\) verteilen. Wir prüfen die erste dieser beiden Möglichkeiten und schreiben, da wir nötigenfalls noch die Bezeichnungen \(y_1\), \(y_2\) und damit auch \(K_2\), \(K_3\) austauschen können, den folgenden Ansatz:
\[x_1,y_1,\quad x_2,y_2,\quad x_3,y_3,\quad x_4,y_4,\quad x_5,y_5,\quad \cdots,\tag{\(K_2\)}\]
\[x_1,y_2,\quad x_2,y_1,\quad x_6,y_6,\quad x_7,y_7,\quad \cdots,\quad \cdots,\tag{\(K_3\)}\] \NFolio{FR2}{375}bei dem also drei von den Tangenten \(x_3\), \(x_4\), \(x_5\), \(x_6\), \(x_7\) auf \(K_2\) und zwei auf \(K_3\) entfallen\Fn{Es ist für die nächstfolgende Schlußweise gleichgültig, ob \(x_6\) und \(x_7\) oder zwei andere unter den fünf Tangenten \(x_2\), \(x_3\)\Sic{115}, \(\cdots\), \(x_7\) in \(K_3\) auftreten.}. Nun setze man noch den Komplex:
\[x_6,x_7,\quad y_6,y_7,\quad \cdots\tag{\(K_4\)}\]
hinzu. \(K_4\) und \(K_2\) können kein azygetisches Komplexpaar bilden; denn die Doppeltangenten \(x_1\) und \(y_1\) können in \(K_4\) nicht auftreten, da die Tripel \(x_1\), \(x_6\), \(x_7\) und \(y_1\), \(y_6\), \(y_7\) zufolge \Go{or-eq-910-3}{(3)} und \(K_3\) azygetisch sind. Also bilden \(K_2\) und \(K_4\) ein syzygetisches Komplexpaar und haben demzufolge ein syzygetisches Tangentenquadrupel gemein. Wie man aber auch aus \(K_2\) ein Paar von Tangentenpaaren herausgreift, immer wird in diesem Paare mindestens eine Tangente \(x_k\) aus der Reihe \(x_1\), \(x_2\), \(x_3\), \(x_4\), \(x_5\) enthalten sein. Diese Tangente \(x_k\) tritt dann auch in \(K_4\) auf, und also wäre \(x_k\), \(x_6\), \(x_7\) entgegen dem Siebensystem \Go{or-eq-910-3}{(3)} ein syzygetisches Tripel. Die fünf Tangenten \(x_3\), \(\cdots\), \(x_7\) verteilen sich hiernach auf \(K_2\) und \(K_3\) so, daß in einem Komplex vier und im anderen eine Tangente auftritt. Wir dürfen (wegen der Vertauschbarkeit von \(y_1\), \(y_2\)) in \(K_2\) vier und in \(K_3\) eine annehmen. Es finde sich \(x_n\) in \(K_3\), während die übrigen vier Tangenten \(x_i\), \(x_k\), \(x_l\), \(x_m\) in \(K_2\) enthalten sind:
\[x_1,y_1,\quad x_2,y_2,\quad x_i,y_i,\quad x_k,y_k,\quad x_l,y_l,\quad x_m,y_m,\tag{\(K_2\)}\]
\[x_1,y_2,\quad x_2,y_1,\quad x_n,y_n,\quad \cdots,\quad \cdots,\quad \cdots.\tag{\(K_3\)}\]

Man erinnere sich nun, daß wir im ganzen fünf Komplexpaare dieser Art bilden können. Dabei können keine zwei Paare von Komplexen sich einstellen, bei denen in \(K_3\) die gleiche Tangente \(x_n\) auftritt. Es müßte ja sonst \emph{zwei} Komplexe mit dem System \(x_1\), \(x_2\), \(x_i\), \(x_k\), \(x_l\), \(x_m\) geben, was, wie wir schon wissen, nicht der Fall ist. Somit tritt auch \(x_7\) einmal in \(K_3\) auf; dann aber haben wir in:
\[x_1,y_1,\quad x_2,y_2,\quad x_3,y_3,\quad x_4,y_4,\quad x_5,y_5,\quad x_6,y_6\tag{\(K_2\)}\]
denjenigen Steinerschen Komplex vor uns, dessen Existenz noch zu beweisen war.

\Head{\SecKey{3.2-s6}\HeadMark{3.2-h913}{§ 6. Neue Bezeichnungen der Doppeltangenten nebst Folgerungen}§ 6. Neue Bezeichnungen der Doppeltangenten nebst Folgerungen.}
Im Anschluß an \Sp{Hesse} (vgl. die Note \Go{or-f-FR2-366}{S. 366}) hat \Sp{Cayley}\Fn{Vgl. dessen Abhandlung „Note sur l'algorithme des tangentes double\Sic{116} d'une courbe du quatrième ordre“, Journ. f. Math., Bd. 68, S. 176.} eine neue Bezeichnung der Doppeltangenten eingeführt, die zu einer sehr brauchbaren Darstellung der Systeme von Doppeltangenten durch figürliche Symbole\Fn{Vgl. \Sp{Salmon}, „Treatise on the higher plane curves“ oder die deutsche Bearbeitung von \Sp{Fiedler}, „Analytische Geometrie der höheren ebenen Kurven“, S. 285. Leipzig 1873.} geführt hat. Dieser Entwicklung liegt die Auswahl irgend eines Aronholdschen Siebensystems:
\[\EqKey{or-eq-914-1}x_1,\quad x_2,\quad x_3,\quad x_4,\quad x_5,\quad x_6,\quad x_7\tag{1}\] \NFolio{FR2}{376}zugrunde, dessen Tangenten wir noch kürzer auch kurz durch die sieben Ziffern 1, 2, 3, 4, 5, 6, 7 bezeichnen. Es werde nun die Doppeltangente 1 zunächst abseits gestellt und der nach \Go{or-3.2-s5}{§ 5} eindeutig bestimmte Komplex der übrigen sechs Tangenten \Go{or-eq-914-1}{(1)} eingeführt:
\[\EqKey{or-eq-914-2}x_2,y_2,\quad x_3,y_3,\quad x_4,y_4,\quad x_5,y_5,\quad x_6,y_6,\quad x_7,y_7.\tag{2}\]
Die Tangente \(y_2\) ist durch die ausgesonderte Tangente \(x_1\) als die mit \(x_2\) gepaarte Tangente dieses Komplexes eindeutig bestimmt und kann demnach durch das Symbol \([1,2]\) eindeutig charakterisiert werden. Es ist klar, daß wir in derselben Weise überhaupt die in \Go{or-eq-914-2}{(2)} auftretenden Doppeltangenten \(y_\nu\) durch \([1,\nu]\) bezeichnen können. Sondern wir aus dem Siebensystem \Go{or-eq-914-1}{(1)} die Tangente \(x_\mu\) aus, so können wir entsprechend sechs Doppeltangenten \([\mu,\nu]\) mit den sechs von \(\mu\) verschiedenen Ziffern \(\nu\) erklären.

Da wir die sieben Tangenten im Systeme \Go{or-eq-914-1}{(1)} noch beliebig austauschen können, so erscheinen alle Tangenten \([\mu,\nu]\) als gleichberechtigt. Diese Gleichberechtigung überträgt sich auch auf Tangentensysteme \([\mu,\nu]\), \([\mu',\nu']\), \(\cdots\). Ein Satz, bei dem keine Auszeichnung einer Tangente oder eines Tangentensystems vorliegt, überträgt sich vom System \([\mu,\nu]\), \([\mu',\nu']\), \(\cdots\) sofort auf alle Systeme, die aus ihm durch irgend eine auf die Ziffern 1, 2, \(\cdots\), 7 auszuübende Permutation entsteht\Sic{117}. Wenn wir demnach z. B. zeigen können, daß die beiden Tangenten \([1,2]\) und \([2,1]\) identisch sind, so wird sich daraus sofort ergeben, \emph{daß überhaupt für jede Kombination \(\mu\), \(\nu\) die beiden Tangenten \([\mu,\nu]\) und \([\nu,\mu]\) miteinander identisch sind.} Um aber die Identität von \([1,2]\) und \([2,1]\) darzutun, bilde man den zum System \(x_1\), \(x_3\), \(x_4\), \(x_5\), \(x_6\), \(x_7\) gehörenden Komplex, der mit dem Komplex \Go{or-eq-914-2}{(2)} mehr als vier Tangenten gemeinsam enthält und also mit diesem Komplex ein azygetisches Paar bildet. Dieser Komplex hat notwendig die Gestalt:
\[\EqKey{or-eq-915-3}x_1,y_2,\quad x_3,z_3,\quad x_4,z_4,\quad x_5,z_5,\quad x_6,z_6,\quad x_7,z_7;\tag{3}\]
denn er enthält neben den Paaren mit \(x_3\), \(x_4\), \(\cdots\), \(x_7\) ein Paar mit \(x_1\) und einer der Tangenten des ersten Paares \(x_2\), \(y_2\) von \Go{or-eq-914-2}{(2)}, also mit \(y_2\), da \(x_2\) im Komplex \Go{or-eq-915-3}{(3)} nicht auftreten kann. Es läßt sich demnach \(y_2\) auch als Tangente \([2,1]\) darstellen, womit unsere Behauptung bewiesen ist.

Die sechs Tangenten \([1,2]\), \([1,3]\), \([1,4]\), \(\cdots\), \([1,7]\) sind als Glieder des Komplexes \Go{or-eq-914-2}{(2)} voneinander verschieden. Es sind demnach überhaupt je sechs Tangenten \([\mu,\nu]\) mit der gleichen Ziffer \(\mu\) verschieden, und dasselbe gilt (wegen des Gesetzes \([\mu,\nu]=[\nu,\mu]\)) von je sechs Tangenten mit derselben Ziffer \(\nu\). Die beiden Komplexe \Go{or-eq-914-2}{(2)}, \Go{or-eq-915-3}{(3)} enthalten, wie wir wissen, 18 verschiedene Doppeltangenten. Insbesondere ist also z. B. die Doppeltangente \(z_3=[2,3]\) von der Doppeltangente \(y_4=[1,4]\) verschieden. Wir schließen hieraus sofort weiter auf den Satz: \emph{Irgend zwei Doppeltangenten \([\mu,\nu]\) und \([\mu',\nu']\) ohne} \NFolio{FR2}{377}\emph{gemeinsame Ziffer sind stets verschieden.} Hiernach entsprechen den 21 Kombinationen der sieben Ziffern 1, 2, \(\cdots\), 7 zu Paaren 21 verschiedene Doppeltangenten, die mit den offenbar von ihnen verschiedenen Doppeltangenten 1, 2, \(\cdots\), 7 alle 28 Doppeltangenten erschöpfen.

Als eine erste Folgerung können wir jetzt den Satz beweisen, \emph{daß es kein azygetisches System von acht Doppeltangenten gibt, also auch keines von mehr als acht Doppeltangenten.} Zum Beweise fügen wir dem beliebig gewählten azygetischen Systeme der Doppeltangenten \Go{or-eq-914-1}{(1)} eine der 21 von ihnen verschiedenen Tangenten \([\mu,\nu]\) an und dürfen wegen der Gleichberechtigung dieser Tangenten etwa \(y_2=[1,2]\) wählen. Dann liegt in \(x_1\), \(y_2\), \(x_3\) zufolge \Go{or-eq-915-3}{(3)} ein syzygetisches Tripel vor, womit unser Satz bewiesen ist.

Übrigens gestalten wir die Bezeichnungsweise noch gleichmäßiger, wenn wir auch noch die Ziffer 8 in Gebrauch nehmen und die Doppeltangenten 1, 2, \(\cdots\), 7 fortan durch \([1,8]\), \([2,8]\), \(\cdots\), \([7,8]\) oder auch, unter Ausdehnung des Gesetzes \([\mu,\nu]=[\nu,\mu]\), durch \([8,1]\), \([8,2]\), \(\cdots\), \([8,7]\) bezeichnen. Die 28 Doppeltangenten entsprechen dann den 28 Kombinationen der acht Ziffern 1, 2, \(\cdots\), 8 zu Paaren. Nur dürfen wir dabei nicht übersehen, daß bei der Erklärung unserer Bezeichnungsweise die Ziffer 8 eine Sonderstellung einnimmt. Das wiederholt benutzte Gesetz von der Gleichberechtigung der Tangenten \([\mu,\nu]\) darf demnach bei solchen Systemen von Tangenten, bei denen die Ziffer 8 im Spiele ist, nicht unbeschränkt benutzt werden.

Die neue Bezeichnung der Doppeltangenten wird nun besonders wertvoll, wenn wir sie zu einer weiteren figürlichen Darstellung der Doppeltangenten und der Systeme solcher fortentwickeln. Die einzelne Doppeltangente \([\mu,\nu]\) deuten wir durch einen Strich \(|\) an, an dessen beiden Enden wir die Ziffern \(\mu\) und \(\nu\) angeschrieben denken. Ein Doppeltangentenpaar \([\mu,\nu]\), \([\mu',\nu']\) wird symbolisch durch das Zeichen \(||\) angedeutet, falls die vier Ziffern \(\mu\), \(\nu\), \(\mu'\), \(\nu'\) verschieden sind, und durch das Symbol \(\DtVee\), falls \([\mu,\nu]\) mit \([\mu',\nu']\) eine Ziffer gemeinsam hat. Man wird hiernach für die Tripel von Doppeltangenten sofort die folgenden fünf durch die Symbole:
\[\EqKey{or-eq-919-4}|||,\quad \DtVee|,\quad \DtStarThree,\quad \DtCap,\quad \DtTri\tag{4}\]
darzustellenden Möglichkeiten unterscheiden.

Ehe wir weitergehen, soll sogleich untersucht werden, wie sich mit Hilfe der Zeichen \Go{or-eq-919-4}{(4)} die syzygetischen und die azygetischen Tripel darstellen mögen. Zu diesem Zwecke ergänzen wir die beiden Steinerschen Komplexe \Go{or-eq-914-2}{(2)} und \Go{or-eq-915-3}{(3)} zum azygetischen Komplextripel
\[\EqKey{or-eq-920-5}\left\{\begin{aligned} &x_2,y_2,\quad x_3,y_3,\quad x_4,y_4,\quad x_5,y_5,\quad x_6,y_6,\quad x_7,y_7, \\ &x_1,y_2,\quad x_3,z_3,\quad x_4,z_4,\quad x_5,z_5,\quad x_6,z_6,\quad x_7,z_7, \\ &x_1,x_2,\quad y_3,z_3,\quad y_4,z_4,\quad y_5,z_5,\quad y_6,z_7\Sic{118},\quad y_7,z_7. \end{aligned}\right.\tag{5}\] \NFolio{FR2}{378}Wir untersuchen nun die Zeichen \Go{or-eq-919-4}{(4)} einzeln und beginnen mit \(\DtStarThree\), wo wir wegen der Sonderstellung der Ziffer 8 drei Arten von Tripeln zu unterscheiden haben, je nachdem die Ziffer 8 in keiner, in einer oder in allen drei Doppeltangenten auftritt. Als Repräsentanten dieser drei Arten können wir die folgenden drei Tripel benutzen:
\[\EqKey{or-eq-920-6}\left\{\begin{aligned}{} [1,5],\quad [1,6],\quad [1,7]&=y_5,\ y_6,\ y_7, \\{} [1,6],\quad [1,7],\quad [1,8]&=y_6,\ y_7,\ x_1, \\{} [1,8],\quad [2,8],\quad [3,8]&=x_1,\ x_2,\ x_3. \end{aligned}\right.\tag{6}\]
Nach dem dritten Satze in \Go{or-3.2-s3}{§ 3} sind die beiden ersten Tripel wegen des dritten Komplexes \Go{or-eq-920-5}{(5)} azygetisch. Das dritte Tripel \Go{or-eq-920-6}{(6)} ist als Bestandteil des Siebensystems \Go{or-eq-914-1}{(1)} azygetisch. Beim Zeichen \(\DtVee|\) hat man vier Arten von Tripeln zu unterscheiden, die repräsentierbar sind durch:
\[\left\{\begin{aligned}{} [3,8],\quad [4,8],\quad [1,2]&=x_3,\ x_4,\ y_2, \\{} [4,8],\quad [1,4],\quad [2,3]&=x_4,\ y_4,\ z_3, \\{} [1,2],\quad [1,3],\quad [4,8]&=y_2,\ y_3,\ x_4, \\{} [1,4],\quad [1,5],\quad [2,3]&=y_4,\ y_5,\ z_3. \end{aligned}\right.\tag{7}\]
Man erkennt das erste, dritte und vierte Tripel sofort wegen der Komplexe \Go{or-eq-920-5}{(5)} als azygetisch. Ebenso ist das zweite Tripel azygetisch, da zwar das Paar \(x_4\), \(y_4\), aber nicht die Doppeltangente \(z_3\) im ersten Komplex \Go{or-eq-920-5}{(5)} auftritt. Für das Symbol \(\DtTri\) haben wir zwei Arten von Tripeln, repräsentiert durch:
\[\left\{\begin{aligned}{} [1,8],\quad [2,8],\quad [1,2]&=x_1,\ x_2,\ y_2, \\{} [1,2],\quad [1,3],\quad [2,3]&=y_2,\ y_3,\ z_3. \end{aligned}\right.\tag{8}\]
Beide sind azygetisch, da zwar die Paare \(x_1\), \(x_2\) und \(y_3\), \(z_3\) dem dritten Komplex \Go{or-eq-920-5}{(5)} angehören, nicht aber die Doppeltangente \(y_2\). Auch für das Symbol \(|||\) haben wir zwei Arten von Tripeln, die repräsentierbar sind durch:
\[\EqKey{or-eq-920-9}\left\{\begin{aligned}{} [1,3],\quad [2,4],\quad [5,8]&=y_3,\ z_4,\ x_5, \\{} [1,3],\quad [2,4],\quad [5,6]&=y_3,\ z_4,\ [5,6]. \end{aligned}\right.\tag{9}\]
Zur Entscheidung über die Natur dieser Tripel bilden wir das syzygetische Komplextripel:
\[\EqKey{or-eq-920-10}\left\{\begin{aligned} &y_3,z_4,\quad y_4,z_3,\quad \cdots,\quad \cdots, \\ &y_3,y_4,\quad z_3,z_4,\quad x_3,x_4,\quad \cdots, \\ &y_3,z_3,\quad y_4,z_4,\quad \cdots,\quad \cdots, \end{aligned}\right.\tag{10}\]
in dem alle Doppeltangenten, also auch \([5,8]\) und \([5,6]\) auftreten. Doch können sie sich weder im zweiten noch im dritten Komplex \Go{or-eq-920-10}{(10)} finden, da die beiden Tripel:
\[\begin{aligned} y_3,\ y_4,\ [5,8]&=[1,3],\quad [1,4],\quad [5,8], \\ y_3,\ z_3,\ [5,8]&=[1,3],\quad [2,3],\quad [5,8], \end{aligned}\] \NFolio{FR2}{379}und ebenso die beiden Tripel:
\[\begin{aligned} y_3,\ y_4,\ [5,6]&=[1,3],\quad [1,4],\quad [5,6], \\ y_3,\ z_3,\ [5,6]&=[1,3],\quad [2,3],\quad [5,6] \end{aligned}\]
übereinstimmend das Zeichen \(\DtVee|\) besitzen und also azygetisch sind. Also sind die beiden Tangenten \([5,6]\) und \([5,8]\) im ersten Komplex \Go{or-eq-920-10}{(10)} enthalten, so daß beide Tripel \Go{or-eq-920-9}{(9)} syzygetisch sind. Bei dem noch übrigbleibenden Zeichen \(\DtCap\) hat man wieder drei Arten von Tripeln, die repräsentiert werden können durch:
\[\EqKey{or-eq-920-11}\left\{\begin{aligned}{} [1,2],\quad [2,3],\quad [3,4]&=y_2,\ z_3,\ [3,4], \\{} [1,2],\quad [2,3],\quad [3,8]&=y_2,\ z_3,\ x_3, \\{} [1,8],\quad [2,8],\quad [2,3]&=x_1,\ x_2,\ z_3. \end{aligned}\right.\tag{11}\]
Die beiden letzten Tripel erkennt man aus \Go{or-eq-920-5}{(5)} sofort als syzygetisch. Wegen des ersten Tangententripels \Go{or-eq-920-11}{(11)} bilde man das syzygetische Komplextripel:
\[\EqKey{or-eq-920-12}\left\{\begin{aligned} &y_2,z_3,\quad x_1,x_3,\quad \cdots, \\ &y_2,x_1,\quad z_3,x_3,\quad \cdots, \\ &y_2,x_3,\quad z_3,x_1,\quad \cdots. \end{aligned}\right.\tag{12}\]
Die beiden letzten Komplexe können die Doppeltangente \([3,4]\) nicht enthalten; denn die beiden Tripel:
\[\begin{aligned} y_2,\quad x_1,\quad [3,4]&=[1,2],\quad [1,8],\quad [3,4], \\ y_2,\quad x_3,\quad [3,4]&=[1,2],\quad [3,8],\quad [3,4] \end{aligned}\]
haben das Zeichen \(\DtVee|\) und sind also azygetisch. Also ist die Tangente \([3,4]\) im ersten Komplex \Go{or-eq-920-12}{(12)} enthalten, so daß auch das erste Tripel \Go{or-eq-920-11}{(11)} syzygetisch ist. Unter Zusammenfassung der Ergebnisse finden wir den Satz: \emph{Alle Tripel von Doppeltangenten mit den symbolischen Zeichen:}
\[|||,\quad \DtCap\]
\emph{sind syzygetisch und alle Tripel mit den Zeichen:}
\[\DtVee|,\quad \DtStarThree,\quad \DtTri\]
\emph{sind azygetisch.} Bemerkenswert ist, daß in diesem Ergebnis die Sonderstellung, die die Ziffer 8 im Laufe der bisherigen Entwicklung spielte, nicht mehr hervortritt.

Eine unmittelbare Folge hieraus ist der weitere Satz: \emph{Alle Quadrupel von Doppeltangenten mit den beiden Zeichen:}
\[||||,\quad \DtSquare\]
\emph{sind syzygetisch, während alle Quadrupel mit den Zeichen:}
\[\DtStarFour,\quad \DtTri|,\quad \DtStarThree|,\quad \DtVee\DtVee\]
\emph{azygetisch sind.} Wie man nämlich auch einen Strich fortnehmen mag, es bleibt stets das Zeichen eines syzygetischen bzw. azygetischen Tripels. \NFolio{FR2}{380}Alle übrigen Quadrupel sind weder syzygetisch noch azygetisch. In einem hierher gehörigen Quadrupel ist mindestens ein syzygetisches Tripel und mindestens ein azygetisches enthalten. Ein Beispiel ist das Quadrupel:
\[[1,2],\quad [2,3],\quad [3,1],\quad [1,4],\]
dem das Zeichen \(\DtTriRay\) zukommt\Fn{Wie bereits \Go{or-f-FR2-368}{S. 368} festgestellt wurde, gibt es 315 syzygetische Quadrupel. Beiläufig bemerken wir, daß es 5040 azygetische Quadrupel gibt, während der Rest aus 15 120 Quadrupeln besteht. Vgl. das \Go{or-f-FR2-375}{S. 375} genannte Werk von \Sp{Salmon-Fiedler}, \Go{or-f-FR2-285}{S. 285}.}.

Wir betrachten endlich die symbolischen Zeichen der Aronholdschen Siebensysteme. Eine solche Figur besteht aus sieben Strichen, die so zusammenhängen müssen, daß nicht mehr als acht verschiedene Endpunkte von Strichen vorliegen; denn wir haben nur acht Ziffern zur Verfügung. Aus der Figur darf sich auf keine Weise durch Herausnahme von vier Strichen eine der beiden Figuren \(|||\), \(\DtCap\) herstellen lassen; denn im Siebensystem tritt kein syzygetisches Tripel von Doppeltangenten auf. Die Figur kann demnach nur aus einem zusammenhängenden Strichsystem oder aus zwei solchen bestehen; denn kämen drei Strichsysteme vor, so könnten wir durch Fortnahme von vier Strichen stets die Figur \(|||\) herauslösen. Wir wollen entsprechend die Figur des Siebensystems als „einteilig“ bzw. als „zweiteilig“ bezeichnen. Als einer der Teile kann \(\DtTri\) auftreten. Im übrigen aber kann kein Teil mehr als einen Punkt aufweisen, von dem mindestens zwei Striche ausziehen, da man sonst die Figur \(\DtCap\) herausheben könnte.

Ist die Figur des Siebensystems einteilig, so besteht sie aus einem siebenstrahligen Sterne \(\DtStarSeven\), wie aus den eben gegebenen Darlegungen hervorgeht. Da man jede der acht Ziffern in das Zentrum stellen kann, so haben wir acht Möglichkeiten, und unser anfängliches Siebensystem \Go{or-eq-914-1}{(1)}:
\[[1,8],\quad [2,8],\quad [3,8],\quad [4,8],\quad [5,8],\quad [6,8],\quad [7,8],\]
stellt eines der acht hierher gehörigen Systeme dar.

Ist die Figur zweiteilig, so kann der eine Teil weder aus einem Striche, noch aus zwei Strichen, noch aus einem dreistrahligen Sterne bestehen. In diesen Fällen müßte nämlich der andere Teil ein Stern mit bzw. sechs, fünf oder vier Strahlen sein. Stets würde dabei die Zahl der verschiedenen Strichendpunkte größer als 8 sein. Es bleibt nur die eine Möglichkeit übrig, daß der eine Teil \(\DtTri\) und der andere Teil ein vierstrahliger Stern \(\DtStarFour\) ist. In der Tat kann man auch aus der Figur:
\[\DtTri\ \DtStarFour\] \NFolio{FR2}{381}auf keine Weise durch Fortnahme von vier Strichen eines der beiden Bilder der syzygetischen Tripel herstellen. Ein Beispiel eines hierher gehörenden Aronholdschen Siebensystems ist:
\[[1,2],\quad [1,3],\quad [2,3],\quad [4,5],\quad [4,6],\quad [4,7],\quad [4,8].\]
Nun haben wir \(\binom{8}{3}=56\) Tripel, die als symbolisches Bild \(\DtTriUp\) haben. Nach Auswahl eines dieser Tripel bleiben fünf Ziffern zur Verfügung, von denen wir eine beliebige in das Zentrum des vierstrahligen Sternes stellen können. Wir haben also \(56\cdot 5=280\) Siebensysteme der beschriebenen zweiteiligen Figur. Also besteht der Satz: \emph{Es gibt insgesamt 288 Aronholdsche Siebensysteme, die sich zu 8 bzw. 280 auf die beiden Figuren verteilen:}
\[\DtStarSeven,\quad \DtTri\ \DtStarFour.\]
Aus der Verschiedenheit dieser beiden Symbole darf keineswegs der Schluß auf die Existenz von zwei Typen Aronholdscher Siebensysteme gezogen werden. Unsere ganze symbolische Bezeichnung hängt ja von der freien Auswahl des ersten Siebensystems \Go{or-eq-914-1}{(1)} ab. Ersetzen wir dieses Siebensystem durch eines der 280 Siebensysteme, die wir eben beim Zeichen \(\DtTri\ \DtStarFour\) fanden, so erhält dies neu zugrunde gelegte System als eines unter gewissen acht Systemen jetzt das Zeichen \(\DtStarSeven\).

Die syzygetischen Quadrupel von Doppeltangenten sind, wie oben bemerkt, durch zwei symbolische Figuren dargestellt, nämlich entweder durch vier getrennte Striche oder durch ein Quadrat. Die sechs Tangentenpaare eines Steinerschen Komplexes geben zu zweien kombiniert stets ein syzygetisches Quadrupel. Man stellt daraufhin ziemlich leicht fest, daß es der Bezeichnung nach zwei Typen von Steinerschen Komplexen gibt. Ein Komplex des ersten Typus ist:
\[\EqKey{or-eq-925-13}\left\{\begin{gathered}{} [1,2]\,[3,4],\quad [1,3]\,[2,4],\quad [1,4]\,[2,3],\quad [5,6]\,[7,8], \\{} [5,7]\,[6,8],\quad [5,8]\,[6,7]. \end{gathered}\right.\tag{13}\]
Das Charakteristische ist hier, daß in drei Paaren von Doppeltangentenpaaren\Sic{119} vier unter den acht Ziffern 1, 2, \(\cdots\), 8 auftreten, in den anderen drei Paaren aber der Rest der acht Ziffern. Ein Komplex des zweiten Typus aber liegt vor in:
\[\EqKey{or-eq-925-14}\left\{\begin{gathered}{} [1,7]\,[1,8],\quad [2,7]\,[2,8],\quad [3,7]\,[3,8],\quad [4,7]\,[4,8], \\{} [5,7]\,[5,8],\quad [6,7]\,[6,8]. \end{gathered}\right.\tag{14}\]
Hier kommen zwei unter den acht Ziffern in den beiden Tangenten jedes Paares vor; die übrigen sechs Ziffern aber verteilen sich auf die sechs Paare des Komplexes.

\NFolio{FR2}{382}\Head{\SecKey{3.2-s7}\HeadMark{3.2-h926}{§ 7. Sätze von Aronhold}§ 7. Sätze von Aronhold.}
Grundlegend für die algebraische Behandlung des Doppeltangentenproblems ist folgender von \Sp{Aronhold}\Fn{Vgl. die in der Note \Go{or-f-FR2-373}{S. 373} genannte Abhandlung.} aufgestellte Satz: \emph{Ist bei einer Kurve vierten Grades irgend eines der 288 Siebensysteme von Doppeltangenten gegeben, so können daraus alle übrigen Doppeltangenten rational berechnet werden.}

Zum Beweise dieses Satzes denken wir ein beliebiges Aronholdsches Siebensystem:
\[\EqKey{or-eq-928-1}x_1,\ x_2,\ x_3,\ x_4,\ x_5,\ x_6,\ x_7\tag{1}\]
gegeben, was explizite in folgender Art geschehen kann. Die drei Doppeltangenten \(x_1\), \(x_2\), \(x_3\), die ein azygetisches Tripel bilden, laufen nach \Go{or-f-FR2-368}{S. 368} nicht durch \emph{einen} Punkt und können deshalb als Seiten eines Koordinatendreiecks benutzt werden. Wir wollen alsdann das Siebensystem \Go{or-eq-928-1}{(1)} dadurch explizite gegeben denken, daß wir \(x_4\), \(x_5\), \(x_6\), \(x_7\) als lineare Formen der \(x_1\), \(x_2\), \(x_3\) bekanntgeben:
\[\EqKey{or-eq-928-2}\left\{\begin{aligned} x_4&=a_1x_1+a_2x_2+a_3x_3, \\ x_5&=b_1x_1+b_2x_2+b_3x_3, \\ x_6&=c_1x_1+c_2x_2+c_3x_3, \\ x_7&=d_1x_1+d_2x_2+d_3x_3\FnM{or4}. \end{aligned}\right.\tag{2}\]\par\nobreak \FnT{or4}{Da keine drei unter den sieben Tangenten \text{\Go{or-eq-928-1}{(1)}} durch \emph{einen} Punkt laufen, so sind die zwölf Koeffizienten in \text{\Go{or-eq-928-2}{(2)}} durchweg von 0 verschieden und es verschwindet auch keine der Matrix dieser Koeffizienten zu entnehmende zwei- oder dreireihige Determinante.}

Wir heben nun aus dem Siebensystem \Go{or-eq-928-1}{(1)} der Reihe nach die drei ersten Doppeltangenten heraus und bilden jeweils für die sechs zurückbleibenden Doppeltangenten den Steinerschen Komplex. Nach \Go{or-eq-914-2}{(2)} und \Go{or-eq-915-3}{(3)} \Go{or-f-FR2-376}{S. 376} sind diese Komplexe:
\[\EqKey{or-eq-929-3}\left\{\begin{aligned} &x_2,\xi_3,\quad x_3,\xi_2,\quad x_4,\xi_{41},\quad x_5,\xi_{51},\quad x_6,\xi_{61},\quad x_7,\xi_{71}, \\ &x_3,\xi_1,\quad x_1,\xi_3,\quad x_4,\xi_{42},\quad x_5,\xi_{52},\quad x_6,\xi_{62},\quad x_7,\xi_{72}, \\ &x_1,\xi_2,\quad x_2,\xi_1,\quad x_4,\xi_{43},\quad x_5,\xi_{53},\quad x_6,\xi_{63},\quad x_7,\xi_{73}, \end{aligned}\right.\tag{3}\]
wo wir die neu hinzutretenden Doppeltangenten allgemein durch \(\xi\) bezeichneten und durch untere Indizes unterscheiden. Nach den Bezeichnungen von \Go{or-3.2-s6}{§ 6} gilt:
\[\xi_1=[2,3],\quad \xi_2=[3,1],\quad \xi_3=[1,2],\quad \xi_{41}=[1,4],\quad \cdots.\]
Aus \Go{or-eq-929-3}{(3)} ergibt sich noch als ein weiterer Steinerscher Komplex:
\[x_1,\xi_1,\quad x_2,\xi_2,\quad x_3,\xi_3,\quad \cdots,\tag{4}\]
der mit jedem der Komplexe \Go{or-eq-929-3}{(3)} ein syzygetisches Paar bildet und also keine der vier Doppeltangenten \(x_4\), \(x_5\), \(x_6\), \(x_7\) enthält.

\NFolio{FR2}{383}Unser Ziel soll nun sein, daß wir die Doppeltangenten \(\xi_1\), \(\xi_2\), \(\xi_3\) berechnen, und zwar dadurch, daß wir \(\xi_1\), \(\xi_2\), \(\xi_3\) als lineare Formen der \(x_1\), \(x_2\), \(x_3\) angeben. Die drei Formen \(\xi_1\), \(\xi_2\), \(\xi_3\) werden dabei zunächst noch je um einen willkürlichen Faktor unbestimmt bleiben. Wir können die Willkür dieser Faktoren dadurch beschränken, daß wir die Rechnungen von \Go{or-f-FR2-366}{S. 366} ff., wie sie für die damaligen Tangenten \(x_1\), \(y_1\), \(x_2\), \(y_2\), \(x_3\), \(y_3\) durchgeführt wurden, auf unsere jetzigen Tangenten \(x_1\), \(\xi_1\), \(x_2\), \(\xi_2\), \(x_3\), \(\xi_3\) beziehen und insbesondere also die folgende Gleichung der Kurve vierten Grades fordern:
\[\EqKey{or-eq-930-5}\left\{\begin{aligned} 2x_2\xi_2x_3\xi_3&+2x_3\xi_3x_1\xi_1+2x_1\xi_1x_2\xi_2 \\ &-x_1^2\xi_1^2-x_2^2\xi_2^2-x_3^2\xi_3^2=0. \end{aligned}\right.\tag{5}\]
Doch werden auch dann die \(\xi_1\), \(\xi_2\), \(\xi_3\) um einen \emph{gemeinsamen} konstanten Faktor unbestimmt bleiben, woran man sich unten erinnern wolle.

Die biquadratische Form können wir in folgende drei einander identisch gleiche Gestalten setzen:
\[\EqKey{or-eq-931-6}F=4x_2\xi_2x_3\xi_3-\psi_1^2=4x_3\xi_3x_1\xi_1-\psi_2^2=4x_1\xi_1x_2\xi_2-\psi_3^2,\tag{6}\]
wobei die quadratischen Formen \(\psi\) durch:
\[\EqKey{or-eq-931-7}\left\{\begin{aligned} \psi_1&=-x_1\xi_1+x_2\xi_2+x_3\xi_3, \\ \psi_2&=+x_1\xi_1-x_2\xi_2+x_3\xi_3, \\ \psi_3&=+x_1\xi_1+x_2\xi_2-x_3\xi_3 \end{aligned}\right.\tag{7}\]
gegeben sind\Fn{Vgl. \Go{or-f-FR2-366}{S. 366}. Statt \(4F\) ist hier kurz \(F\) geschrieben.}. Zufolge \Go{or-eq-929-3}{(3)} haben wir auch in \(x_2\), \(\xi_3\), \(x_4\), \(\xi_{41}\) ein syzygetisches Quadrupel. Wir können daher bei geeigneter Verfügung über einen in die Linearform \(\xi_{41}\) aufzunehmenden konstanten Faktor die biquadratische Form \(F\) auch in die Gestalt kleiden
\[\EqKey{or-eq-931-8}F=4x_2\xi_3x_4\xi_{41}-\chi^2,\tag{8}\]
wo \(\chi\) eine bis auf das Vorzeichen bestimmte quadratische Form ist.

Aus \Go{or-eq-931-8}{(8)} und der ersten Darstellung \Go{or-eq-931-6}{(6)} von \(F\) folgt die in den \(x_1\), \(x_2\), \(x_3\) identische Gleichung:
\[4x_2\xi_3(x_3\xi_2-x_4\xi_{41})=(\psi_1-\chi)(\psi_1+\chi).\]
Genau wie \Go{or-f-FR2-364}{S. 364} schließen wir, daß \(x_2\xi_3\) nur in einem der beiden rechts stehenden Faktoren als Divisor enthalten sein kann. Wir wählen das noch verfügbare Vorzeichen von \(\chi\) so, daß dies der erste Faktor ist. Es gibt dann einen von 0 verschiedenen konstanten Faktor \(\lambda_1\), derart, daß \((\psi_1-\chi)\) mit \(2\lambda_1x_2\xi_3\) identisch wird, worauf sich die letzte Gleichung in die beiden Gleichungen spaltet:
\[\psi_1-\chi=2\lambda_1x_2\xi_3,\quad \lambda_1(\psi_1+\chi)=2(x_3\xi_2-x_4\xi_{41}).\]
Ersetzt man in der hieraus folgenden Gleichung:
\[\lambda_1\psi_1=\lambda_1^2x_2\xi_3+x_3\xi_2-x_4\xi_{41}\] \NFolio{FR2}{384}die quadratische Form \(\psi_1\) durch ihren Ausdruck \Go{or-eq-931-7}{(7)}, so folgt:
\[x_4\xi_{41}=x_3\xi_2-\lambda_1(-x_1\xi_1+x_2\xi_2+x_3\xi_3)+\lambda_1^2x_2\xi_3.\]
Genau entsprechende Betrachtungen kann man an die beiden syzygetischen Quadrupel \(x_3\), \(\xi_1\), \(x_4\), \(\xi_{42}\) und \(x_1\), \(\xi_2\), \(x_4\), \(\xi_{43}\) unter Benutzung der zweiten und dritten quadratischen Form \Go{or-eq-931-7}{(7)} anknüpfen. Wir erhalten auf diese Weise insgesamt drei Gleichungen, die bei zyklischer Vertauschung der drei Indizes 1, 2, 3 ineinander übergehen:
\[\EqKey{or-eq-932-9}\left\{\begin{aligned} x_4\xi_{41}&=x_3\xi_2-\lambda_1(x_3\xi_3-x_1\xi_1+x_2\xi_2)+\lambda_1^2x_2\xi_3, \\ x_4\xi_{42}&=x_1\xi_3-\lambda_2(x_1\xi_1-x_2\xi_2+x_3\xi_3)+\lambda_2^2x_3\xi_1, \\ x_4\xi_{43}&=x_2\xi_1-\lambda_3(x_2\xi_2-x_3\xi_3+x_1\xi_1)+\lambda_3^2x_1\xi_2. \end{aligned}\right.\tag{9}\]

Es sollen nun die Konstanten \(\lambda\) bestimmt werden. Wir teilen die zweite Gleichung \Go{or-eq-932-9}{(9)} durch \(\lambda_2\), die dritte durch \(\lambda_3\) und addieren sie sodann. Es folgt als eine in den \(x_1\), \(x_2\), \(x_3\) identisch bestehende Gleichung:
\[\EqKey{or-eq-933-10}x_4\left(\frac{\xi_{42}}{\lambda_2}+\frac{\xi_{43}}{\lambda_3}\right)+x_1\left(2\xi_1-\lambda_3\xi_2-\frac{\xi_3}{\lambda_2}\right)=\xi_1\left(\lambda_2x_3+\frac{x_2}{\lambda_3}\right).\tag{10}\]
Das Tripel der Doppeltangenten \(x_1\), \(\xi_1\), \(x_4\) ist zufolge \Go{or-eq-929-3}{(3)} azygetisch, so daß sich diese drei Tangenten nicht in einem Punkte schneiden (vgl. \Go{or-f-FR2-368}{S. 368}). Zufolge der letzten Gleichung läuft also die durch:
\[\lambda_2x_3+\frac{x_2}{\lambda_3}=0\]
dargestellte Gerade durch den Schnittpunkt der Tangenten \(x_1\), \(x_4\). Umgekehrt wird sich demnach \(x_4\) als lineare Form der \(x_1\), \(x_2\), \(x_3\) so darstellen lassen:
\[x_4=\alpha x_1+\alpha'\left(\lambda_2x_3+\frac{x_2}{\lambda_3}\right).\]
Aber diese Darstellung ist uns unter \Go{or-eq-928-2}{(2)} bekanntgegeben. Wir folgern, daß das Produkt \(\lambda_2\lambda_3\) mit dem Quotienten \(a_3:a_2\) gleich ist. Unter Einführung einer neuen Konstante \(\mu_1\) schreiben wir dementsprechend:
\[\EqKey{or-eq-933-11}\lambda_2=\mu_1a_3,\quad \frac{1}{\lambda_3}=\mu_1a_2.\tag{11}\]
Weiter folgt:
\[\lambda_2x_3+\frac{x_2}{\lambda_3}=\mu_1x_4-\mu_1a_1x_1,\]
und aus \Go{or-eq-933-10}{(10)} berechnet man leicht die weitere in den \(x_1\), \(x_2\), \(x_3\) identisch bestehende Gleichung:
\[\mu_1x_4\left(\frac{\xi_{42}}{\lambda_2}+\frac{\xi_{43}}{\lambda_2}\Sic{120}-\mu_1\xi_1\right)=x_1\left(-\mu_1(2+a_1\mu_1)\xi_1+\frac{\xi_2}{a_2}+\frac{\xi_3}{a_3}\right).\] \NFolio{FR2}{385}Da \(x_1\) und \(x_4\) verschiedene Doppeltangenten sind, so spaltet sich diese Gleichung in die beiden folgenden:
\[\EqKey{or-eq-933-12}\left\{\begin{gathered} \nu_1x_4=-\mu_1(2+a_1\mu_1)\xi_1+\frac{\xi_2}{a_2}+\frac{\xi_3}{a_3}, \\ \frac{\xi_{42}}{\lambda_2}+\frac{\xi_{43}}{\lambda_3}=\mu_1\xi_1+\frac{\nu_1}{\mu_1}x_1. \end{gathered}\right.\tag{12}\]

Wir hatten in \Go{or-eq-933-10}{(10)} die zweite und dritte Gleichung \Go{or-eq-932-9}{(9)} kombiniert. Vereinigen wir entsprechend die dritte und erste und sodann die erste und zweite, so finden wir bei dem gleichen Vorgehen zwei weitere Gleichungspaare, die einfach aus \Go{or-eq-933-12}{(12)} durch zyklische Vertauschung der drei Indizes 1, 2, 3 hervorgehen. So erscheint zunächst die erste Gleichung \Go{or-eq-933-12}{(12)} als eine der folgenden drei Gleichungen:
\[\EqKey{or-eq-934-13}\left\{\begin{aligned} \nu_1x_4&=-\mu_1(2+a_1\mu_1)\xi_1+\frac{\xi_2}{a_2}+\frac{\xi_3}{a_3}, \\ \nu_2x_4&=+\frac{\xi_1}{a_1}-\mu_2(2+a_2\mu_2)\xi_2+\frac{\xi_3}{a_3}, \\ \nu_3x_4&=+\frac{\xi_1}{a_1}+\frac{\xi_2}{a_2}-\mu_3(2+a_3\mu_3)\xi_3. \end{aligned}\right.\tag{13}\]
An Stelle der \(x_1\), \(x_2\), \(x_3\) kann man auch die \(\xi_1\), \(\xi_2\), \(\xi_3\) als Koordinaten gebrauchen. Die drei hier vorliegenden Darstellungen von \(x_4\) in den \(\xi_1\), \(\xi_2\), \(\xi_3\) müssen dann miteinander identisch sein, woraus wir die Folgerungen ziehen:
\[\begin{gathered} -\frac{\mu_1}{\nu_1}(2+a_1\mu_1)=\frac{1}{a_1\nu_2}=\frac{1}{a_1\nu_3}, \\ \frac{1}{a_2\nu_1}=-\frac{\mu_2}{\nu_2}(2+a_2\mu_2)=\frac{1}{a_2\nu_3}, \\ \frac{1}{a_3\nu_1}=\frac{1}{a_3\nu_2}=-\frac{\mu_3}{\nu_3}(2+a_3\mu_3). \end{gathered}\]
Es folgt \(\nu_1=\nu_2=\nu_3\), so daß wir bei den \(\nu\) die Indizes fortlassen können. Weiter folgt:
\[\begin{aligned} -a_1\mu_1(2+a_1\mu_1)&=1,&\quad \mu_1&=-\frac{1}{a_1}, \\ -a_2\mu_2(2+a_2\mu_2)&=1,&\quad \mu_2&=-\frac{1}{a_2}, \\ -a_3\mu_3(2+a_3\mu_3)&=1,&\quad \mu_3&=-\frac{1}{a_3}. \end{aligned}\]
Die Gleichungen \Go{or-eq-934-13}{(13)} nehmen übereinstimmend die Gestalt an:
\[\nu x_4=\frac{\xi_1}{a_1}+\frac{\xi_2}{a_2}+\frac{\xi_3}{a_3},\] \NFolio{FR2}{386}woraus wir mit Benutzung von \Go{or-eq-928-2}{(2)} folgern:
\[\EqKey{or-eq-934-14}\nu(a_1x_1+a_2x_2+a_3x_3)=\frac{\xi_1}{a_1}+\frac{\xi_2}{a_2}+\frac{\xi_3}{a_3}.\tag{14}\]
Durch Eintragung der berechneten Werte \(\mu\) in \Go{or-eq-933-11}{(11)} und in eine entsprechend abzuleitende Gleichung für \(\lambda_1\) erhält man als die gesuchten Werte der drei Konstanten \(\lambda\):
\[\lambda_1=-\frac{a_2}{a_3},\quad \lambda_2=-\frac{a_3}{a_1},\quad \lambda_3=-\frac{a_1}{a_2}.\tag{15}\]

Nun ist auch die zweite Gleichung \Go{or-eq-933-12}{(12)} eine unter dreien, die durch zyklische Permutation der Indizes 1, 2, 3 ineinander übergehen. Ersetzen wir in diesen Gleichungen die \(\mu\) durch ihre inzwischen berechneten Werte und lassen bei den \(\nu\) die Indizes fort, so finden wir bei Zeichenwechsel:
\[\begin{aligned} -\frac{\xi_{42}}{\lambda_2}-\frac{\xi_{43}}{\lambda_3}&=\frac{\xi_1}{a_1}+\nu a_1x_1, \\ -\frac{\xi_{43}}{\lambda_3}-\frac{\xi_{41}}{\lambda_1}&=\frac{\xi_2}{a_2}+\nu a_2x_2, \\ -\frac{\xi_{41}}{\lambda_1}-\frac{\xi_{42}}{\lambda_2}&=\frac{\xi_3}{a_3}+\nu a_3x_3. \end{aligned}\]
Durch Addition dieser Gleichungen folgt bei Benutzung von \Go{or-eq-934-14}{(14)}:
\[\frac{\xi_{41}}{\lambda_1}+\frac{\xi_{42}}{\lambda_2}+\frac{\xi_{43}}{\lambda_3}=-\nu(a_1x_1+a_2x_2+a_3x_3),\]
und also gelten für \(\xi_{41}\), \(\xi_{42}\), \(\xi_{43}\) folgende Darstellungen:
\[\EqKey{or-eq-935-16}\left\{\begin{aligned} \xi_{41}&=\frac{a_2}{a_3}\left(\nu(a_2x_2+a_3x_3)-\frac{\xi_1}{a_1}\right), \\ \xi_{42}&=\frac{a_3}{a_1}\left(\nu(a_3x_3+a_1x_1)-\frac{\xi_2}{a_2}\right), \\ \xi_{43}&=\frac{a_1}{a_2}\left(\nu(a_1x_1+a_2x_2)-\frac{\xi_3}{a_3}\right). \end{aligned}\right.\tag{16}\]

Hier ist nun noch die Konstante \(\nu\) unbekannt. Um weitere Angaben über sie machen zu können, bemerken wir, daß wir bei der auf das Formelsystem \Go{or-eq-931-7}{(7)} folgenden Betrachtung das System der drei Tangentenpaare \(x_4\), \(\xi_{41}\); \(x_4\), \(\xi_{42}\); \(x_4\), \(\xi_{43}\) bevorzugt haben. Wir können genau entsprechende Entwicklungen an die drei Systeme:
\[x_i,\ \xi_{i1},\quad x_i,\ \xi_{i2},\quad x_i,\ \xi_{i3},\quad i=5,6,7,\tag{17}\]
die wir den drei Komplexen \Go{or-eq-929-3}{(3)} entnehmen, anschließen, wobei die drei letzten Gleichungen \Go{or-eq-928-2}{(2)} zur Benutzung gelangen. Es kommen dann vier \NFolio{FR2}{387}Konstanten \(\nu\) in Betracht, die wir durch die Bezeichnungen \(\nu_4\), \(\nu_5\), \(\nu_6\), \(\nu_7\) unterscheiden. An Stelle von \Go{or-eq-934-14}{(14)} tritt ein System von vier Relationen:
\[\EqKey{or-eq-936-18}\left\{\begin{aligned} \nu_4(a_1x_1+a_2x_2+a_3x_3)&=\frac{\xi_1}{a_1}+\frac{\xi_2}{a_2}+\frac{\xi_3}{a_3}, \\ \nu_5(b_1x_1+b_2x_2+b_3x_3)&=\frac{\xi_1}{b_1}+\frac{\xi_2}{b_2}+\frac{\xi_3}{b_3}, \\ \nu_6(c_1x_1+c_2x_2+c_3x_3)&=\frac{\xi_1}{c_1}+\frac{\xi_2}{c_2}+\frac{\xi_3}{c_3}, \\ \nu_7(d_1x_1+d_2x_2+d_3x_3)&=\frac{\xi_1}{d_1}+\frac{\xi_2}{d_2}+\frac{\xi_3}{d_3}. \end{aligned}\right.\tag{18}\]
Hier haben wir \emph{vier} lineare Gleichungen zur Bestimmung der \emph{drei} linearen Formen \(\xi_1\), \(\xi_2\), \(\xi_3\). Eine dieser Gleichungen muß also eine Folge der drei anderen sein. Um die Bedingung für diese Abhängigkeit in symmetrischer Weise anzusetzen, führen wir vier Größen \(\varkappa_4\), \(\varkappa_5\), \(\varkappa_6\), \(\varkappa_7\) ein, die den drei Gleichungen:
\[\EqKey{or-eq-936-19}\left\{\begin{aligned} \frac{\varkappa_4}{a_1}+\frac{\varkappa_5}{b_1}+\frac{\varkappa_6}{c_1}+\frac{\varkappa_7}{d_1}&=0, \\ \frac{\varkappa_4}{a_2}+\frac{\varkappa_5}{b_2}+\frac{\varkappa_6}{c_2}+\frac{\varkappa_7}{d_2}&=0, \\ \frac{\varkappa_4}{a_3}+\frac{\varkappa_5}{b_3}+\frac{\varkappa_6}{c_3}+\frac{\varkappa_7}{d_3}&=0 \end{aligned}\right.\tag{19}\]
genügen sollen. Die Größen \(\varkappa\) sind hierdurch bis auf einen allen gemeinsamen willkürlich bleibenden Faktor bestimmt. Die fragliche Abhängigkeit der Relationen \Go{or-eq-936-18}{(18)} kommt dann durch das Bestehen der drei weiteren Gleichungen:
\[\EqKey{or-eq-936-20}\left\{\begin{aligned} a_1\varkappa_4\nu_4+b_1\varkappa_5\nu_5+c_1\varkappa_6\nu_6+d_1\varkappa_7\nu_7&=0, \\ a_2\varkappa_4\nu_4+b_2\varkappa_5\nu_5+c_2\varkappa_6\nu_6+d_2\varkappa_7\nu_7&=0, \\ a_3\varkappa_4\nu_4+b_3\varkappa_5\nu_5+c_3\varkappa_6\nu_6+d_3\varkappa_7\nu_7&=0 \end{aligned}\right.\tag{20}\]
zum Ausdruck. Aus diesen Gleichungen berechnen sich die \(\nu_4\), \(\nu_5\), \(\nu_6\), \(\nu_7\) bis auf einen ihnen allen gemeinsamen willkürlich bleibenden Faktor.

Daß sich hier ein solcher unbestimmter Faktor einfinden muß, ist oben [gleich hinter der Gleichung \Go{or-eq-930-5}{(5)}] bereits ausdrücklich betont. In der Tat tritt dieser Faktor als ein gemeinsamer in den Lösungen \(\xi_1\), \(\xi_2\), \(\xi_3\) der Gleichungen \Go{or-eq-936-18}{(18)} auf und stellt sich ebenso in den Darstellungen ein, die wir daraufhin für \(\xi_{41}\), \(\xi_{42}\), \(\xi_{43}\) aus \Go{or-eq-935-16}{(16)} herleiten, ebenso endlich in den Darstellungen der neun Doppeltangenten \(\xi_{i1}\), \(\xi_{i2}\), \(\xi_{i3}\), die wir aus den drei weiteren sich an \Go{or-eq-935-16}{(16)} anschließenden Gleichungssystemen entnehmen. Die Berechnung der 15 Doppeltangenten:
\[\xi_k,\quad \xi_{ik},\quad i=4,5,6,7,\quad k=1,2,3\] \NFolio{FR2}{388}selbst aus dem vorgelegten Aronholdschen Siebensystem \Go{or-eq-928-1}{(1)} aber ist wirklich geleistet. Es fehlen nur noch die sechs Doppeltangenten:
\[[4,5],\quad [4,6],\quad [4,7],\quad [5,6],\quad [5,7],\quad [6,7].\]
Wir gewinnen sie sämtlich, wenn wir bei Bildung dreier Steinerschen Komplexe von der Art \Go{or-eq-929-3}{(3)} nicht wie damals die drei Doppeltangenten \(x_1\), \(x_2\), \(x_3\), sondern \(x_7\), \(x_6\), \(x_5\) auszeichnen. Der aufgestellte Satz von Aronhold ist damit vollständig bewiesen.

Ein zweiter Satz von \Sp{Aronhold} besagt: \emph{Für beliebige sieben Gerade in der Ebene kann man im allgemeinen, d. h. wenn gewisse rationale Funktionen der Koeffizienten in den Gleichungen der Geraden nicht verschwinden, durch rationale Rechnungen die Gleichung einer doppeltpunktfreien Kurve vierten Grades herstellen, die jene sieben Geraden zu einem Siebensystem von Doppeltangenten besitzt.} Der Beweis folgt einfach durch Umkehrung der durchlaufenen Entwicklung. Von den sieben Geraden dürfen keine drei durch einen Punkt laufen. Wir wählen drei von den Geraden zu Achsen \(x_1=0\), \(x_2=0\), \(x_3=0\) des Koordinatendreiecks und stellen die vier anderen durch Nullsetzen der vier unter \Go{or-eq-928-2}{(2)} gegebenen linearen Formen \(x_4\), \(x_5\), \(x_6\), \(x_7\) dar. Dann darf keine der Matrix der zwölf Koeffizienten \(a\), \(b\), \(c\), \(d\) zu entnehmende Determinante\Fn{Die Koeffizienten selbst gehören der Matrix als „einreihige“ Determinanten an.} verschwinden. Im übrigen seien die \(a\), \(b\), \(c\), \(d\) zunächst willkürliche Variable. Die \(\xi_1\), \(\xi_2\), \(\xi_3\) bestimmen sich jetzt aus \Go{or-eq-936-18}{(18)}, \Go{or-eq-936-19}{(19)} und \Go{or-eq-936-20}{(20)} rational als lineare Formen der \(x_1\), \(x_2\), \(x_3\), worauf man weiter gleichfalls rational die \(\xi_{i1}\), \(\xi_{i2}\), \(\xi_{i3}\) aus \Go{or-eq-935-16}{(16)} und den drei entsprechenden Gleichungssystemen für \(i=5,6,7\) berechnet. Die Eintragung der für \(\xi_1\), \(\xi_2\), \(\xi_3\) gewonnenen Ausdrücke in die Gleichung \Go{or-eq-930-5}{(5)} ergibt die auf rationalem Wege gewonnene Gleichung einer Kurve vierten Grades. Die Diskriminante dieser Gleichung kann nicht identisch verschwinden, da wir ja oben umgekehrt von unserer doppeltpunktfreien Kurve, die eine von 0 verschiedene Diskriminante hat, zu Gleichungssystemen \Go{or-eq-936-18}{(18)}, \Go{or-eq-936-19}{(19)}, \Go{or-eq-936-20}{(20)} hingelangen konnten, die sich unserem jetzigen Ansatz (wegen der vorausgesetzten Willkür der \(a\), \(b\), \(c\), \(d\)) notwendig einordnen müssen. Endlich kann man von den Gleichungen \Go{or-eq-936-18}{(18)} und \Go{or-eq-935-16}{(16)} zur Darstellung \Go{or-eq-931-8}{(8)} von \(F\) und zu den entsprechenden Darstellungen gelangen, bei denen der Index 4 durch 5, 6 und 7 ersetzt erscheint. Diese Darstellungen gestatten den Schluß, daß \(x_4\), \(x_5\), \(x_6\), \(x_7\) mit \(x_1\), \(x_2\), \(x_3\) ein Aronholdsches Siebensystem für die gewonnene Kurve vierten Grades bilden.

\Head{\SecKey{3.2-s8}\HeadMark{3.2-h939}{§ 8. Galoissche Gruppe der Doppeltangentengleichung}§ 8. Galoissche Gruppe der Doppeltangentengleichung.}
Es soll nun das Doppeltangentenproblem der ebenen Kurve vierten Grades im Sinne der Galoisschen Gleichungstheorie entwickelt werden. Es wird eine ternäre biquadratische Form \(F\) vorgelegt, deren 15 Glieder \NFolio{FR2}{389}unbestimmte Koeffizienten haben. Zugrunde zu legen ist der Körper \(\mathfrak{K}\), der aus dem rationalen Körper durch Adjunktion der 14 unabhängigen Quotienten jener 15 Koeffizienten entsteht. Die 28 Doppeltangenten sind darstellbar durch Nullsetzen einer reduziblen, nämlich eben in 28 lineare Formen zerfällbaren Kovariante \(28^{\text{sten}}\) Grades der Form \(F\). Wir bringen diese Kovariante etwa zum Schnitt mit einer Seite des Koordinatendreiecks, die wir so gewählt denken, daß sich auf ihr keine zwei Doppeltangenten schneiden. Die 28 Schnittpunkte werden dann durch eine Gleichung \(28^{\text{sten}}\) Grades ohne mehrfache Wurzeln bestimmt, die wir kurz die „Doppeltangentengleichung“ nennen wollen.

Um diesen Ansatz noch etwas genauer zu bezeichnen, gestalten wir das Koordinatensystem in ein gewöhnliches kartesisches System \(x\), \(y\) um und nehmen an, daß sich auf der \(x\)-Achse keine zwei Doppeltangenten schneiden. Die Kurve vierten Grades sei durch die Gleichung:
\[F(x,y)=0\tag{1}\]
gegeben. Eine einzelne der 28 Doppeltangenten, die die \(x\)-Achse im Punkte der Abszisse \(\xi\) schneidet, stellen wir durch:
\[\EqKey{or-eq-941-2}y=\theta(x-\xi)\tag{2}\]
dar. Wir haben alsdann in \(\theta\), \(\xi\) ein Wertepaar, für das die in \(x\) biquadratische Gleichung:
\[\EqKey{or-eq-941-3}F\left(x,\theta(x-\xi)\right)=0\tag{3}\]
zwei Doppelwurzeln hat. Auch wird umgekehrt jedes Wertepaar \(\theta\), \(\xi\), für das die Gleichung \Go{or-eq-941-3}{(3)} diese Eigenschaft hat, in \Go{or-eq-941-2}{(2)} eine Doppeltangente liefern. Man ordne die biquadratische Gleichung \Go{or-eq-941-3}{(3)} nach Potenzen von \(x\) und findet leicht, daß sie stets und nur dann zwei Doppelwurzeln hat, wenn gewisse zwei aus den Koeffizienten der biquadratischen Gleichung leicht herstellbare Relationen:
\[\EqKey{or-eq-941-4}g_1(\theta,\xi)=0,\quad g_2(\theta,\xi)=0\tag{4}\]
zutreffen. Die Elimination von \(\theta\) aus diesen beiden Gleichungen liefert uns die Doppeltangentengleichung. Für die einzelne Lösung \(\xi\) berechnen wir den zugehörigen Wert \(\theta\) als gemeinsame Lösung der Gleichungen \Go{or-eq-941-4}{(4)} in Gestalt einer rationalen Funktion von \(\xi\):
\[\EqKey{or-eq-941-5}\theta=R(\xi).\tag{5}\]

Die Wurzeln \(\xi\) der Doppeltangentengleichung ordnen wir, wie die Doppeltangenten selbst, in syzygetische und azygetische Tripel und Quadrupel, in Steinersche Komplexe und in Aronholdsche Siebensysteme. Wir bezeichnen die Wurzeln auch, entsprechend den Doppeltangenten, durch die Symbole \([\mu,\nu]\), wo \(\mu\), \(\nu\) zwei verschiedene Ziffern der Reihe 1, 2, 3, \(\cdots\), 8 sind und stets \([\nu,\mu]=[\mu,\nu]\) gilt.

Sind nun \(t_1(x,y)=0\) und \(t_2(x,y)=0\) die Gleichungen zweier Doppeltangenten, so können wir nach den Rechnungen von \Go{or-f-FR2-364}{S. 364} ff. auf \NFolio{FR2}{390}rationalem Wege die Funktion vierten Grades \(F(x,y)\) in die Gestalt setzen:
\[F(x,y)=t_1t_2\varphi-\psi^2,\tag{6}\]
wobei durch \(\psi=0\) ein Kegelschnitt durch die vier Berührungspunkte der beiden Doppeltangenten \(t_1=0\), \(t_2=0\) dargestellt ist. Unter der Kegelschnittschar:
\[\varphi+2\lambda\psi+\lambda^2t_1t_2=0\]
mit dem Parameter \(\lambda\) gibt es alsdann fünf, den Werten \(\lambda_1\), \(\lambda_2\), \(\cdots\), \(\lambda_5\) des Parameters entsprechend, die in Geradenpaare zerfallen. Bilden wir das Produkt:
\[\Phi=\prod_{i=1}^{5}(\varphi+2\lambda_i\psi+\lambda_i^2t_1t_2),\tag{7}\]
bezogen auf jene fünf Werte \(\lambda\), die die Wurzeln der Gleichung \Go{or-eq-888-10}{(10)} \Go{or-f-FR2-365}{S. 365} sind, so ist dies Produkt rational durch die Koeffizienten von \(F\) und die von \(t_1\) und \(t_2\) darstellbar. Dabei ist \(\Phi\) eine Funktion zehnten Grades von \(x\), \(y\), die reduzibel ist. Die zehn linearen Faktoren, in die \(\Phi\) spaltbar ist, stellen gleich 0 gesetzt die fünf Doppeltangentenpaare dar, die mit dem Paare \(t_1=0\), \(t_2=0\) einen Steinerschen Komplex bilden.

Da die Werte \(\theta\) durch ihre zugehörigen Werte \(\xi\) in der Gestalt \Go{or-eq-941-5}{(5)} rational darstellbar sind, so können die Koeffizienten von \(\Phi\) auch rational durch die beiden zu \(t_1\) und \(t_2\) gehörenden Wurzeln \(\xi_1\), \(\xi_2\) der Doppeltangentengleichung im Körper \(\mathfrak{K}\) dargestellt werden. Setzt man sodann in der Gleichung \(\Phi=0\) die Ordinate \(y=0\), so gewinnt man eine in \(\xi\) auf den zehnten Grad ansteigende Gleichung:
\[\EqKey{or-eq-944-8}\Phi(\xi_1,\xi_2,\xi)=0,\tag{8}\]
deren Koeffizienten rationale Funktionen von \(\xi_1\), \(\xi_2\) (im Körper \(\mathfrak{K}\)) sind, und deren zehn Lösungen \(\xi\) diejenigen zehn Wurzeln der Doppeltangentengleichung sind, die mit den beiden Wurzeln \(\xi_1\), \(\xi_2\) die syzygetischen Tripel zusammensetzen. Hieraus geht folgender Satz hervor: \emph{Es gibt eine im Körper \(\mathfrak{K}\) rationale Funktion \(\Phi(\xi_1,\xi_2,\xi_3)\) mit drei Argumenten, die stets und nur dann verschwindet, wenn \(\xi_1\), \(\xi_2\), \(\xi_3\) ein syzygetisches Tripel von Wurzeln der Doppeltangentengleichung bilden.}

Entsprechend den Sätzen von \Go{or-f-FR2-382}{S. 382} ff. ist durch ein Aronholdsches Siebensystem von Wurzeln:
\[\EqKey{or-eq-945-9}\xi_1,\ \xi_2,\ \xi_3,\ \xi_4,\ \xi_5,\ \xi_6,\ \xi_7\tag{9}\]
jede Wurzel der Doppeltangentengleichung rational ausdrückbar. Es folgt aus den damaligen Entwicklungen, daß wir z. B. für die Wurzel \([1,2]\) oder \(\xi_{12}\) eine Darstellung:
\[\EqKey{or-eq-945-10}\xi_{12}=\Psi(\xi_1,\xi_2\,|\,\xi_3,\xi_4,\xi_5,\xi_6,\xi_7)\tag{10}\]
haben, wo \(\Psi\) eine rationale Funktion bedeutet, die sich nicht ändert, wenn man \(\xi_1\) und \(\xi_2\) vertauscht, oder wenn man auf \(\xi_3\), \(\xi_4\), \(\cdots\), \(\xi_7\) eine beliebige Permutation ausübt. Setzt man aber in \Go{or-eq-945-10}{(10)} an Stelle von \NFolio{FR2}{391}\(\xi_1\), \(\xi_2\) das Paar \(\xi_\mu\), \(\xi_\nu\), so geht \(\xi_{12}\) in die Wurzel \(\xi_{\mu\nu}\) oder \([\mu,\nu]\) über. Im übrigen erinnern wir noch daran, daß den Wurzeln \Go{or-eq-945-9}{(9)} selbst die symbolischen Bezeichnungen \([1,8]\), \([2,8]\), \(\cdots\), \([7,8]\) zukommen.

Hiernach entspricht jeder Permutation der sieben Wurzeln des Siebensystems \Go{or-eq-945-9}{(9)} eine bestimmte Permutation der gesamten 28 Wurzeln unserer Doppeltangentengleichung. Ersetzt man aber weiter das Aronholdsche Siebensystem \Go{or-eq-945-9}{(9)} durch irgend ein anderes unter den 288 Siebensystemen, so zieht dies wiederum zufolge der Darstellungen \Go{or-eq-945-10}{(10)} eine Permutation der 28 Wurzeln unserer Doppeltangentengleichung nach sich. Es gilt alsdann folgender Hauptsatz: \emph{Die Galoissche Gruppe der Doppeltangentengleichung wird erhalten, wenn man von der Darstellung aller 28 Wurzeln \(\xi_{\mu\nu}\) durch das Siebensystem \Go{or-eq-945-9}{(9)} zu den entsprechenden Darstellungen durch alle 288 Siebensysteme übergeht und außerdem in jedem der 288 Fälle die sämtlichen \(7!\) Permutationen der 28 Wurzeln herstellt, die durch die gesamten Permutationen der sieben Wurzeln des Siebensystems entstehen.} Um dies zu zeigen, müssen wir an der fraglichen Gruppe der \(288\cdot 7!\) Permutationen die notwendigen und hinreichenden Kennzeichen nachweisen, die in \GoV{I}{or-f-FR1-372}{I, 372} ff. für die Galoissche Gruppe einer Gleichung entwickelt sind.

Erstlich ist zu beweisen, daß jede Permutation \(S\) der Wurzeln \(\xi\), die alle zwischen den \(\xi\) bestehenden rationalen Relationen wieder in solche überführt, der Gruppe jener \(288\cdot 7!\) Permutationen angehört. Auch jede Potenz von \(S\), also auch \(S^{-1}\), wird dann jede zwischen den Wurzeln gültige Relation wieder in eine solche umformen. Da nun die Gleichung:
\[\Phi(\xi_1,\xi_2,\xi_3)=0\tag{11}\]
für jedes syzygetische Tripel, aber für kein azygetisches gilt, so wird durch \(S\) jedes syzygetische Tripel wieder in ein solches übergeführt. Aber auch jedes azygetische Tripel geht bei Ausübung von \(S\) wieder in ein azygetisches über; sonst würde ja durch \(S^{-1}\) ein syzygetisches Tripel in ein azygetisches übergeführt. Hiernach transformiert \(S\) das Siebensystem \Go{or-eq-945-9}{(9)} wieder in ein Siebensystem:
\[\xi_1',\ \xi_2',\ \xi_3',\ \xi_4',\ \xi_5',\ \xi_6',\ \xi_7',\tag{12}\]
so daß es unter den \(288\cdot 7!\) oben erklärten Permutationen eine, \(S'\), gibt, die auf die Wurzeln \Go{or-eq-945-9}{(9)} die gleiche Änderung ausübt wie \(S\). Nun geht aber auch die Relation:
\[\EqKey{or-eq-947-13}\xi_{\varkappa\lambda}=\Psi(\xi_\varkappa,\xi_\lambda\,|\,\xi_\mu,\xi_\nu,\cdots)\tag{13}\]
durch \(S\) wieder in eine gültige Gleichung über:
\[\xi_{\varkappa\lambda}'=\Psi(\xi_\varkappa',\xi_\lambda'\,|\,\xi_\mu',\xi_\nu',\cdots).\]
Rechts steht der Ausdruck derjenigen Wurzel, in die \(\xi_{\varkappa\lambda}\) durch \(S'\) übergeführt wird. Also ist \(S\), wie zu beweisen war, mit \(S'\) identisch und damit unter den \(288\cdot 7!\) Permutationen enthalten.

\NFolio{FR2}{392}Es ist zweitens zu zeigen, daß irgend eine zwischen den 28 Wurzeln der Doppeltangentengleichung wirklich bestehende rationale Relation mit Koeffizienten des Körpers \(\mathfrak{K}\) durch jede der \(288\cdot 7!\) Permutationen wieder in eine wirklich gültige Relation übergeführt wird. Eine solche Relation sei in:
\[\EqKey{or-eq-948-14}\Omega(\xi_1,\xi_2,\cdots,\xi_7,\xi_{12},\cdots,a,\cdots)=0\tag{14}\]
vorgelegt, wo \(a\), \(\cdots\) die Verhältnisse der Koeffizienten der Kurvengleichung sein sollen. Man kann nun zunächst die \(\xi_{12}\), \(\cdots\) nach \Go{or-eq-947-13}{(13)} rational durch die \(\xi_1\), \(\xi_2\), \(\cdots\), \(\xi_7\) im Körper \(\mathfrak{K}\) darstellen. Sodann lassen sich nach dem ersten Satze von \Go{or-3.2-s7}{§ 7} \Go{or-f-FR2-382}{S. 382} ff., nach welchem die Kurve aus einem vollständigen Siebensystem ihrer Doppeltangenten rational berechenbar ist, die Größen \(a\), \(\cdots\) rational mit numerischen Koeffizienten in den sieben Größenpaaren:
\[\EqKey{or-eq-948-15}\xi_1,\theta_1,\quad \xi_2,\theta_2,\quad \xi_3,\theta_3,\quad \cdots,\quad \xi_7,\theta_7\tag{15}\]
darstellen. Die dadurch entstehende Gleichung muß, da nach dem zweiten Satze von \Go{or-3.2-s7}{§ 7} \Go{or-f-FR2-388}{S. 388} zu irgend sieben Geraden als Doppeltangenten eine Kurve vierten Grades gehört, in den Größen \Go{or-eq-948-15}{(15)} identisch bestehen. Sie wird also richtig bleiben, wenn man die sieben Größenpaare \Go{or-eq-948-15}{(15)} beliebig permutiert oder auch dieselben durch die sieben Größenpaare irgend eines anderen der 288 Siebensysteme in beliebiger Anordnung ersetzt. Das aber läuft einfach darauf hinaus, daß die Gleichung \Go{or-eq-948-14}{(14)} gültig bleibt, wenn man die Wurzeln \(\xi\) einer der \(288\cdot 7!\) Permutationen unterwirft. Damit ist die \(\mathfrak{G}_{288\cdot 7!}\) als die Galoissche Gruppe der Doppeltangentengleichung erkannt.

\Head{\SecKey{3.2-s9}\HeadMark{3.2-h949}{§ 9. Erzeugung der Galoisschen Gruppe der Doppeltangentengleichung}§ 9. Erzeugung der Galoisschen Gruppe der Doppeltangentengleichung.}
Für die 28 Wurzeln der Doppeltangentengleichung benutzten wir die Bezeichnung \(\xi_1\), \(\xi_2\), \(\cdots\), \(\xi_7\), \(\xi_{12}\), \(\xi_{13}\), \(\cdots\), \(\xi_{67}\). Daneben hatten wir die etwas mehr symmetrische Bezeichnung \([\mu,\nu]\), wo \(\mu\), \(\nu\) zwei verschiedene unter den Ziffern 1, 2, \(\cdots\), 8 sind und \([\nu,\mu]=[\mu,\nu]\) gilt. Die Ordnung unserer Galoisschen Gruppe stellten wir bereits fest zu:
\[288\cdot 7!=36\cdot 8!=1\,451\,520.\]

In dieser Gruppe \(\mathfrak{G}_{288\cdot 7!}\) haben wir einen Teiler \(\mathfrak{G}_{7!}\), der von den \(7!\) Permutationen der Wurzeln \(\xi_1\), \(\xi_2\), \(\cdots\), \(\xi_7\) geliefert wird und also mit der symmetrischen Permutationsgruppe des Grades 7 isomorph ist. Die Wurzeln \(\xi_{\mu\nu}\) mit Doppelindex permutieren sich dabei entsprechend ihren Darstellungen:
\[\xi_{\mu\nu}=\Psi(\xi_\mu,\xi_\nu\,|\,\xi_\varkappa,\xi_\lambda,\cdots).\tag{1}\]
Aus den Entwicklungen von \Go{or-f-FR2-377}{S. 377} ff. ergab sich, daß bei der Anordnung der Wurzeln der Doppeltangentengleichung in syzygetische und azygetische Tripel und Quadrupel, in Steinersche Komplexe und in Aronholdsche Siebensysteme die Ziffer 8 als Index völlig gleichberechtigt mit den \NFolio{FR2}{393}Ziffern 1, 2, \(\cdots\), 7 auftritt. Allein auf diesen Anordnungen aber beruhen die gesamten Folgerungen, die wir über die Relationen zwischen den Wurzeln und über die Galoissche Gruppe der Doppeltangentengleichung gezogen haben. Benutzen wir demnach die symmetrische Bezeichnung \([\mu,\nu]\) der Wurzeln, so werden jene Relationen auch gegenüber jeder der \(8!\) Permutationen der Ziffern 1, 2, \(\cdots\), 8 wieder in gültige Relationen übergehen. \emph{Die Galoissche Gruppe \(\mathfrak{G}_{36\cdot 8!}\) hat demnach auch einen Teiler \(\mathfrak{G}_{8!}\) der Ordnung \(8!\) und des Index 36, der mit der symmetrischen Permutationsgruppe des Grades 8 isomorph ist und durch die fraglichen \(8!\) Permutationen hergestellt wird.}

Beim Teiler \(\mathfrak{G}_{7!}\) geht das Siebensystem:
\[\EqKey{or-eq-952-2}[1,8],\quad [2,8],\quad [3,8],\quad \cdots,\quad [7,8]\tag{2}\]
in sich selbst über. Gegenüber dem genannten Teiler \(\mathfrak{G}_{8!}\) aber permutieren sich diejenigen acht Siebensysteme untereinander, denen das Symbol \(\DtStarSeven\) zukommt. Wollen wir also jetzt durch Hinzunahme der sieben\Sic{121} Nebengruppen, die zum Teiler \(\mathfrak{G}_{8!}\) gehören, die Gesamtgruppe herstellen, so sind solche Permutationen heranzuziehen, bei denen ein Siebensystem des eben genannten Symbols in ein solches vom Symbol \(\DtTri\ \DtStarFour\) übergeht. Nun kann ein Siebensystem vom Symbol \(\DtStarSeven\), z. B. das Siebensystem \Go{or-eq-952-2}{(2)}, gerade in 35 wesentlich verschiedenen Arten in ein Siebensystem des zweiten Symbols übergeführt werden; denn wir können aus dem siebenstrahligen Sterne auf \(\binom{7}{3}=35\) Arten ein Tripel von Strahlen herausgreifen und aus den drei Zahlen an den Spitzen dieser Strahlen das Dreieck \(\DtTri\) bilden. Diese 35 Arten des Übergangs vom Siebensystem \Go{or-eq-952-2}{(2)} zu einem Siebensystem des zweiten Symbols sind wieder miteinander gleichberechtigt, so daß uns ein spezielles Beispiel eines solchen Übergangs allgemein über die Eigenart der zugehörigen Permutation der Wurzeln \(\xi\) unterrichten wird.

Nehmen wir etwa als Beispiel die Permutation \(S\), die für die Wurzeln des ersten Siebensystems \Go{or-eq-952-2}{(2)} so lautet:
\[\EqKey{or-eq-953-3}S=\begin{pmatrix}{} [1,8], & [2,8], & [3,8], & [4,8], & [5,8], & [6,8], & [7,8] \\{} [2,3], & [3,1], & [1,2], & [4,8], & [5,8], & [6,8], & [7,8] \end{pmatrix}.\tag{3}\]
Bei dieser Permutation sind die Ziffern 1, 2, 3 gleichberechtigt und ebenso die vier Ziffern 4, 5, 6, 7. Hier ist nun festzustellen, in welche Wurzel die einzelne Wurzel \([\mu,\nu]\), an der die Ziffer 8 nicht beteiligt ist, übergeht. Wegen der gerade genannten Gleichberechtigungen ist es hinreichend, die drei Wurzeln \([1,2]\), \([1,4]\), \([4,5]\) zu betrachten. Wir bilden zu diesem Zwecke erstlich den Steinerschen Komplex:
\[\EqKey{or-eq-953-4}[2,8]\,[1,2],\quad [3,8]\,[1,3],\quad [4,8]\,[1,4],\quad [5,8]\,[1,5],\quad [6,8]\,[1,6],\quad [7,8]\,[1,7],\tag{4}\]
der den Typus \Go{or-eq-925-14}{(14)} \Go{or-f-FR2-381}{S. 381} hat. Aus \Go{or-eq-953-3}{(3)} liest man unmittelbar ab, in welche Wurzeln die sechs Wurzeln \([2,8]\), \([3,8]\), \(\cdots\), \([7,8]\) durch \(S\) übergeführt werden. Der aus \Go{or-eq-953-4}{(4)} entstehende Komplex enthält jedenfalls die Wurzeln \([4,8]\), \([5,8]\), \([6,8]\), \([7,8]\) in den vier letzten Paaren von \NFolio{FR2}{394}Wurzeln. Mithin hat er wieder den Typus \Go{or-eq-925-14}{(14)} \Go{or-f-FR2-381}{S. 381}, und man stellt daraufhin leicht fest, daß man zu:
\[[3,1]\,[3,8],\quad [2,1]\,[2,8],\quad [4,8]\,[1,4],\quad [5,8]\,[5,1],\quad [6,8]\,[6,1],\quad [7,8]\,[7,1]\]
gelangt, also wieder zum Komplex \Go{or-eq-953-4}{(4)} zurück. Somit transformiert die Permutation \(S\) die Wurzel \([1,2]\) in \([3,8]\) und die Wurzel \([1,4]\) in sich selbst. Wir betrachten zweitens den Komplex:
\[\EqKey{or-eq-953-5}[1,8]\,[1,4],\quad [2,8]\,[2,4],\quad [3,8]\,[3,4],\quad [5,8]\,[5,4],\quad [6,8]\,[6,4],\quad [7,8]\,[7,4],\tag{5}\]
die\Sic{122} den Typus \Go{or-eq-925-14}{(14)} \Go{or-f-FR2-381}{S. 381} besitzt. Wie soeben finden wir leicht, daß wir bei Ausübung der Permutation \(S\) aus \Go{or-eq-953-5}{(5)} den folgenden Komplex:
\[[2,3]\,[1,4],\quad [3,1]\,[2,4],\quad [1,2]\,[3,4],\quad [5,8]\,[6,7],\quad [6,8]\,[5,7],\quad [7,8]\,[5,6]\]
erhalten, der den Typus \Go{or-eq-925-13}{(13)} \Go{or-f-FR2-381}{S. 381} besitzt. Durch \(S\) wird hiernach die Wurzel \([4,5]\) in \([6,7]\) übergeführt. Unter Zusammenfassung haben wir für \(S\) die Darstellung:
\[\EqKey{or-eq-953-6}S=\begin{pmatrix}{} [1,2], & [1,4], & [4,5], & \cdots \\{} [3,8], & [1,4], & [6,7], & \cdots \end{pmatrix}.\tag{6}\]

Das Ergebnis läßt sich unter Berücksichtigung der Gleichberechtigung der drei Ziffern 1, 2, 3 und derjenigen der vier Ziffern 4, 5, 6, 7 leicht allgemein aussprechen, wenn wir der Bezeichnung \(S\) zur besseren Charakteristik der Operation \Go{or-eq-953-3}{(3)} in sofort verständlicher Weise die Zusammenstellung der vier Ziffern 4, 5, 6, 7 als Index anhängen. Durch die Bezeichnung \(S_{4,5,6,7}\) ist die fragliche Permutation dann eindeutig bestimmt. Die Reihenfolge der vier Indizes ist natürlich gleichgültig, und wir erhalten alle 35 Permutationen \(S\), wenn wir aus der Ziffernreihe 1, 2, 3, \(\cdots\), 7 die 35 Kombinationen zu vieren herausgreifen. Wir lesen aus \Go{or-eq-953-3}{(3)} und \Go{or-eq-953-6}{(6)} gleich folgendes allgemeine Ergebnis ab: \emph{Durch eine Permutation \(S_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}\) wird die einzelne Wurzel \([\mu,\nu]\) in sich selbst übergeführt, falls nur eine der Ziffern \(\mu\), \(\nu\) im Quadrupel \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\alpha_4\) auftritt; finden sich beide Ziffern \(\mu\), \(\nu\) im Quadrupel \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\alpha_4\) oder kommt in diesem keine der Ziffern \(\mu\), \(\nu\) vor, so geht \([\mu,\nu]\) in \([\mu',\nu']\) über, wo \(\mu\), \(\nu\), \(\mu'\), \(\nu'\) jenes Quadrupel ist oder die vier übrigen unter den acht Ziffern darstellen.} Hieraus ergibt sich sogleich weiter: \emph{Alle 35 Permutationen \(S\) haben die Periode 2.} Die Gesamtgruppe \(\mathfrak{G}_{36\cdot 8!}\) aber erzeugen wir nun einfach durch Hinzunahme der 35 Nebengruppen zum Teiler \(\mathfrak{G}_{8!}\):
\[\mathfrak{G}_{36\cdot 8!}=\mathfrak{G}_{8!}+S^{(1)}\cdot\mathfrak{G}_{8!}+S^{(2)}\cdot\mathfrak{G}_{8!}+\cdots+S^{(35)}\cdot\mathfrak{G}_{8!},\tag{7}\]
wo wir die 35 Permutationen \(S\) der Kürze halber durch obere Indizes unterschieden haben.

Um ein paar weitere noch zu benutzende Formeln aufzustellen, ist es zweckmäßig, die Permutation \(S_{4,5,6,7}\) auch durch \(S_{1,2,3,8}\) darzustellen, indem wir die anderen vier Ziffern als Indizes benutzen. Wir verfahren auch bei einer beliebigen Permutation \(S_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}\) so, wobei dann also in der zweiten Darstellung der Permutation immer die Ziffer 8 als Index \NFolio{FR2}{395}auftritt. Auch bei dieser neuen Darstellung ist die Reihenfolge der Ziffern im Index gleichgültig. Der eben aufgestellte Hauptsatz über die Wirkung der Permutationen \(S\) erleidet auch in der Form keine Änderung bei Gebrauch der zweiten Schreibweise unserer Permutationen. Nach dieser Verabredung können wir zwei verschiedene Permutationen \(S_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}\), \(S_{\alpha_1',\alpha_2',\alpha_3',\alpha_4'}\) immer so schreiben, daß ihre beiden Indizes entweder zwei oder drei Ziffern gemein haben. Es wäre ja auch möglich, daß die beiden Indizes nur eine Ziffer gemein haben. Dann genügt es aber, die eine Permutation durch die andere zur Verfügung stehende Bezeichnung zu belegen, um einen der beiden bezeichneten Fälle zu erhalten, nämlich den, daß die beiden Indizes drei Ziffern gemein haben. Bei der Verwendung unseres eben gewonnenen Hauptsatzes treten nun die Indizes 1, 2, 3, \(\cdots\), 8 wieder gleichberechtigt auf.

Unter \(T\) verstehen wir die Permutation des Teilers \(\mathfrak{G}_{8!}\), die der Permutation:
\[\begin{pmatrix} 1, & 2, & 3, & 4, & 5, & 6, & 7, & 8 \\ \alpha_1, & \alpha_2, & \alpha_3, & \alpha_4, & \alpha_5, & \alpha_6, & \alpha_7, & \alpha_8 \end{pmatrix}\tag{8}\]
der acht Ziffern entspricht. Die Permutation, die einer Transposition der beiden Ziffern \(\mu\), \(\nu\) zugehört, sei durch \((\mu,\nu)\) bezeichnet. Wir notieren dann zunächst in Übereinstimmung mit dem zweiten der beiden obigen Sätze:
\[S_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}\cdot S_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}=1\tag{9}\]
Weiter merken wir die Gleichung an\Fn{Man erinnere sich, daß in symbolischen Produkten von Gruppenelementen die Faktorenfolge von rechts nach links zu lesen ist.}:
\[\EqKey{or-eq-956-10}T\cdot S_{1,2,3,4}=S_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}\cdot T,\tag{10}\]
aus der hervorgeht, daß die 35 Permutationen \(S\) miteinander gleichberechtigt sind. Es ist nicht nötig, die Richtigkeit der Gleichung \Go{or-eq-956-10}{(10)} für alle 28 Wurzeln \(\xi\) durchzuprüfen. Es genügt wegen der Gleichberechtigung der acht Ziffern, allein die drei Wurzeln \([1,2]\), \([1,5]\) und \([5,6]\) zu prüfen; das Symbol \([\mu,\nu]\) der ersten Wurzel hat zwei Ziffern mit dem Quadrupel 1, 2, 3, 4 gemein, das der zweiten eine Ziffer und das der dritten keine. Wiederholt zu verwenden hat man hier und sogleich den vorhin aufgestellten Satz über die Transformation der Wurzeln \([\mu,\nu]\) durch die Permutation \(S\). Es wird nun in der Tat \([1,2]\) sowohl durch die in \Go{or-eq-956-10}{(10)} links wie die rechts stehende Permutation in \([\alpha_3,\alpha_4]\) transformiert. Desgleichen wird \([1,5]\) übereinstimmend in \([\alpha_1,\alpha_5]\) übergeführt und \([5,6]\) in \([\alpha_7,\alpha_8]\). Damit steht die Relation \Go{or-eq-956-10}{(10)} fest.

Bei der Kombination zweier Permutationen \(S\) brauchen wir, wie schon bemerkt, nur zu unterscheiden, ob die Indizes der beiden \(S\) drei Ziffern oder zwei Ziffern gemeinsam haben. In beiden Fällen genügt es, \NFolio{FR2}{396}ein Beispiel zu betrachten, da die übrigen Fälle als mit ihnen gleichberechtigt sich entsprechend erledigen. Wir merken die beiden Regeln an:
\[\EqKey{or-eq-957-11}S_{1,2,3,5}\cdot S_{1,2,3,4}=S_{1,2,3,4}\cdot(4,5),\tag{11}\]
\[\EqKey{or-eq-957-12}S_{1,2,5,6}\cdot S_{1,2,3,4}=S_{1,2,7,8}\cdot(7,8)\cdot(5,6)\cdot(3,4)\cdot(1,2).\tag{12}\]
Bei der Regel \Go{or-eq-957-11}{(11)} genügt es, die acht Wurzeln \([1,2]\), \([1,4]\), \([1,5]\), \([1,6]\), \([4,5]\), \([4,6]\), \([5,6]\), \([6,7]\) zu prüfen. Die einzelne unter ihnen wird in der Tat durch die in \Go{or-eq-957-11}{(11)} einander gleich gesetzten Permutationen in ein und dieselbe Wurzel transformiert. Auch die letzte Regel \Go{or-eq-957-12}{(12)} wird man leicht beweisen.

\Head{\SecKey{3.2-s10}\HeadMark{3.2-h958}{§ 10. Einfachheit der Gruppe der Doppeltangentengleichung}§ 10. Einfachheit der Gruppe der Doppeltangentengleichung.}
Um eine Kompositionsreihe der Galoisschen Gruppe \(\mathfrak{G}_{36\cdot 8!}\) der Doppeltangentengleichung aufzustellen, gehen wir auf die Zerlegung:
\[\EqKey{or-eq-959-1}\mathfrak{G}_{36\cdot 8!}=\mathfrak{G}_{8!}+S^{(1)}\cdot\mathfrak{G}_{8!}+S^{(2)}\cdot\mathfrak{G}_{8!}+\cdots+S^{(35)}\cdot\mathfrak{G}_{8!}\tag{1}\]
zurück, wo der Teiler \(\mathfrak{G}_{8!}\) mit der symmetrischen Permutationsgruppe des Grades 8 isomorph ist. Der Teiler \(\mathfrak{G}_{8!}\) hat seinerseits einen und nur einen\Fn{Natürlich abgesehen von den Teilern \(\mathfrak{G}_{1}\) und \(\mathfrak{G}_{8!}\) der Gruppe \(\mathfrak{G}_{8!}\).} Normalteiler \(\mathfrak{G}_{4\cdot 7!}\), der mit der alternierenden Permutationsgruppe des Grades 8 isomorph ist, und gestattet demnach die Zerlegung:
\[\EqKey{or-eq-959-2}\mathfrak{G}_{8!}=\mathfrak{G}_{4\cdot 7!}+U\cdot\mathfrak{G}_{4\cdot 7!},\tag{2}\]
wo \(U\) eine Permutation ist, die von einer ungeraden Permutation der acht Ziffern, z. B. einer Transposition, geliefert wird.

Es sei nun \(\mathfrak{G}_{\mu}\) irgend ein Normalteiler der Gesamtgruppe, dessen Ordnung \(\mu\) jedoch größer als 1 sein soll, der also nicht aus der identischen Permutation allein bestehen soll. Der Durchschnitt \(\mathfrak{D}(\mathfrak{G}_{\mu},\mathfrak{G}_{8!})\) ist dann ein Normalteiler der Gruppe \(\mathfrak{G}_{8!}\), der entweder nur aus der identischen Permutation besteht oder den Teiler \(\mathfrak{G}_{4\cdot 7!}\) enthält. Wir notieren als ersten Satz: \emph{Hat der Normalteiler \(\mathfrak{G}_{\mu}\) außer der identischen Permutation noch eine weitere Permutation mit \(\mathfrak{G}_{8!}\) gemein, so enthält er die Gruppe \(\mathfrak{G}_{4\cdot 7!}\).}

Es liege nun der Fall vor, daß \(\mathfrak{G}_{\mu}\) die Gruppe \(\mathfrak{G}_{4\cdot 7!}\) enthält. Dann kommt in \(\mathfrak{G}_{\mu}\) z. B. diejenige Permutation der Wurzeln \(\xi\) vor, die der dreigliedrigen zyklischen Permutation \((6,5,4)\) entspricht. Diese Permutation der \(\xi\) möge selbst durch das Symbol \((6,5,4)\) bezeichnet werden. \(\mathfrak{G}_{\mu}\) enthält als Normalteiler auch alle mit \((6,5,4)\) konjugierten Permutationen, also z. B. auch:
\[S_{1,2,3,5}\cdot(6,5,4)\cdot S_{1,2,3,5},\tag{3}\]
da die Permutation \(S_{1,2,3,5}\) die Periode 2 hat. Nach der Regel \Go{or-eq-956-10}{(10)} \Go{or-f-FR2-395}{S. 395} aber gilt:
\[S_{1,2,3,5}\cdot(6,5,4)\cdot S_{1,2,3,5}=S_{1,2,3,5}\cdot S_{1,2,3,4}\cdot(6,5,4).\] \NFolio{FR2}{397}Wenden wir auf das Produkt der beiden ersten Faktoren rechts die Regel \Go{or-eq-957-11}{(11)} \Go{or-f-FR2-396}{S. 396} an, so weisen wir in \(\mathfrak{G}_{\mu}\) auch die Permutation \(S_{1,2,3,4}\cdot(4,\penalty300 5)\cdot(6,\penalty300 5,\penalty300 4)\) und also, da \((6,5,4)\) in \(\mathfrak{G}_{\mu}\) auftritt, auch \(S_{1,2,3,4}\cdot(4,\penalty300 5)\) nach. Damit kommt in \(\mathfrak{G}_{\mu}\) jede Permutation des Systems:
\[S_{1,2,3,4}\cdot(4,5)\cdot\mathfrak{G}_{4\cdot 7!}=S_{1,2,3,4}\cdot\left((4,5)\cdot\mathfrak{G}_{4\cdot 7!}\right)=S_{1,2,3,4}\cdot\mathfrak{N}_{4\cdot 7!}\]
vor, wenn wir der Kürze halber die im letzten Gliede der Formel \Go{or-eq-959-2}{(2)} auftretende Nebengruppe durch das Symbol \(\mathfrak{N}_{4\cdot 7!}\) bezeichnen.

Dies Ergebnis gestattet eine wesentliche Verallgemeinerung. Wir verstehen unter \(T\) die der Permutation:
\[\EqKey{or-eq-962-4}\begin{pmatrix} 1, & 2, & 3, & 4, & 5, & 6, & 7, & 8 \\ \alpha_1, & \alpha_2, & \alpha_3, & \alpha_4, & \alpha_5, & \alpha_6, & \alpha_7, & \alpha_8 \end{pmatrix}\tag{4}\]
der acht Ziffern entsprechende Permutation des Teilers \(\mathfrak{G}_{8!}\). Dabei denken wir \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\alpha_4\) willkürlich gewählt und können dann über die Anordnung \(\alpha_5\), \(\alpha_6\), \(\alpha_7\), \(\alpha_8\) des Ziffernrestes immer noch so verfügen, daß die Permutation \Go{or-eq-962-4}{(4)} nach Wunsch gerade oder ungerade ausfällt, also \(T\) in \(\mathfrak{G}_{4\cdot 7!}\) bzw. \(\mathfrak{N}_{4\cdot 7!}\) enthalten ist. Wählen wir eine gerade Permutation \(T\), so gilt:
\[T^{-1}\cdot\mathfrak{N}_{4\cdot 7!}=\mathfrak{N}_{4\cdot 7!},\]
und da \(S_{1,2,3,4}\cdot\mathfrak{N}_{4\cdot 7!}\) und \(T\) in \(\mathfrak{G}_{\mu}\) auftreten, so findet sich in \(\mathfrak{G}_{\mu}\) auch das ganze Permutationensystem:
\[\EqKey{or-eq-962-5}T\cdot S_{1,2,3,4}\cdot T^{-1}\cdot\mathfrak{N}_{4\cdot 7!}=S_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}\cdot\mathfrak{N}_{4\cdot 7!}.\tag{5}\]
Die rechte Seite dieser Gleichung entsteht aus der linken auf Grund der Regel \Go{or-eq-956-10}{(10)} \Go{or-f-FR2-395}{S. 395}.

Auch die Permutation:
\[S_{1,2,3,4}\cdot(4,6)\cdot(3,5)\cdot S_{1,2,3,4}\]
gehört als mit \((4,6)\cdot(3,5)\) konjugiert dem Normalteiler \(\mathfrak{G}_{\mu}\) an. Auf Grund der Regel \Go{or-eq-956-10}{(10)} \Go{or-f-FR2-395}{S. 395} können wir diese Permutation auch so schreiben:
\[S_{1,2,3,4}\cdot S_{1,2,5,6}\cdot(4,6)\cdot(3,5).\]
Formen wir weiter mit der Regel \Go{or-eq-957-12}{(12)} \Go{or-f-FR2-396}{S. 396} um, so gelangen wir zu der Gestalt:
\[\begin{aligned} &S_{1,2,7,8}\cdot(7,8)\cdot(3,4)\cdot(5,6)\cdot(1,2)\cdot(4,6)\cdot(3,5) \\ &\quad=S_{1,2,7,8}\cdot(1,2)\cdot(3,6)\cdot(4,5)\cdot(7,8). \end{aligned}\]
Da die hier rechts mit \(S_{1,2,7,8}\) multiplizierte Permutation der \(\xi\) von einer geraden Permutation der acht Ziffern herrührt und also dem Teiler \(\mathfrak{G}_{\mu}\) angehört, so finden sich auch \(S_{1,2,7,8}\) und damit alle Permutationen des Systems:
\[\EqKey{or-eq-963-6}S_{1,2,7,8}\cdot\mathfrak{G}_{4\cdot 7!}\tag{6}\]
im Normalteiler \(\mathfrak{G}_{\mu}\). Wie wir nun vorhin aus dem Auftreten von \(S_{1,2,3,4}\cdot\mathfrak{N}_{4\cdot 7!}\) in \(\mathfrak{G}_{\mu}\) schlossen, daß sich überhaupt jedes System \(S_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}\cdot\mathfrak{N}_{4\cdot 7!}\) in \(\mathfrak{G}_{\mu}\) findet, so ergibt sich jetzt, daß mit dem \NFolio{FR2}{398}System \Go{or-eq-963-6}{(6)} die gesamten Permutationen des Systems \(S_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}\cdot\mathfrak{G}_{4\cdot 7!}\) in \(\mathfrak{G}_{\mu}\) vorkommen, wo \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\alpha_4\) irgend ein Quadrupel von Ziffern der Reihe 1, 2, \(\cdots\), 8 ist. Fügen wir das System \Go{or-eq-962-5}{(5)} hinzu, so haben wir in \(\mathfrak{G}_{\mu}\) das System:
\[S_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}\cdot\mathfrak{G}_{4\cdot 7!}+S_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}\cdot\mathfrak{N}_{4\cdot 7!}=S_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}\cdot\mathfrak{G}_{8!},\]
also jede der Nebengruppen in \Go{or-eq-959-1}{(1)} rechts nachgewiesen. Mit \(S_{1,2,3,4}\cdot\mathfrak{G}_{8!}\) kommt auch \(S_{1,2,3,4}\) selbst und damit auch:
\[S_{1,2,3,4}\cdot(S_{1,2,3,4}\cdot\mathfrak{G}_{8!})=(S_{1,2,3,4}\cdot S_{1,2,3,4})\cdot\mathfrak{G}_{8!}=\mathfrak{G}_{8!}\]
vor; \(\mathfrak{G}_{\mu}\) ist also die Gesamtgruppe. Unter Hinzunahme des ersten Satzes folgt als zweiter Satz: \emph{Ein Normalteiler \(\mathfrak{G}_{\mu}\), der mit dem Teiler \(\mathfrak{G}_{8!}\) außer der identischen Permutation noch mindestens eine weitere Permutation gemeinschaftlich hat, ist mit der Gesamtgruppe identisch.}

Soll ein von \(\mathfrak{G}_{1}\) und \(\mathfrak{G}_{36\cdot 8!}\) verschiedener Normalteiler \(\mathfrak{G}_{\mu}\) existieren, so müssen dessen Permutationen, abgesehen von der identischen, durchweg den 35 in \Go{or-eq-959-1}{(1)} rechts stehenden Nebengruppen angehören. Irgend eine Permutation \(S_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}\) kann aber nicht in \(\mathfrak{G}_{\mu}\) auftreten. Da nämlich diese 35 Permutationen zufolge \Go{or-eq-956-10}{(10)} \Go{or-f-FR2-395}{S. 395} alle untereinander konjugiert sind, so treten im Normalteiler \(\mathfrak{G}_{\mu}\) mit einer alle 35 auf. Dann muß sich auch die Permutation:
\[S_{1,2,3,4}\cdot S_{1,2,3,5}\cdot S_{1,2,3,4}=(4,5)\]
finden [vgl. \Go{or-eq-957-11}{(11)} \Go{or-f-FR2-396}{S. 396}]. Diese aber gehört der Gruppe \(\mathfrak{G}_{8!}\) an, was im Widerspruch zu der jetzt gültigen Voraussetzung ist.

Es müßte demnach in \(\mathfrak{G}_{\mu}\) eine Permutation:
\[\EqKey{or-eq-965-7}S_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}\cdot U'\tag{7}\]
auftreten, wo \(U'\) eine nicht identische Permutation des Teilers \(\mathfrak{G}_{8!}\) ist. Dann aber findet sich im Normalteiler \(\mathfrak{G}_{\mu}\) auch jede mit \Go{or-eq-965-7}{(7)} konjugierte Permutation:
\[\EqKey{or-eq-965-8}(T^{-1}\cdot S_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}\cdot T)\cdot(T^{-1}\cdot U'\cdot T).\tag{8}\]
Wir können nach \Go{or-eq-956-10}{(10)} \Go{or-f-FR2-395}{S. 395} die Permutation \(T\) aus dem Teiler \(\mathfrak{G}_{8!}\) derart wählen, daß die in der ersten Klammer unter \Go{or-eq-965-8}{(8)} stehende Permutation gleich \(S_{1,2,3,4}\) wird. Die zweite Klammer umschließt eine nicht identische Permutation des Teilers \(\mathfrak{G}_{8!}\), die \(U\) genannt werde und der nicht identischen Ziffernpermutation:
\[\EqKey{or-eq-965-9}\begin{pmatrix} 1, & 2, & 3, & 4, & 5, & 6, & 7, & 8 \\ \alpha_1, & \alpha_2, & \alpha_3, & \alpha_4, & \alpha_5, & \alpha_6, & \alpha_7, & \alpha_8 \end{pmatrix}\tag{9}\]
entspreche. In der oberen Reihe \Go{or-eq-965-9}{(9)} findet sich mindestens eine Ziffer \(i\), für die \(\alpha_i\) nicht gleich \(i\) ist. Diese Ziffer \(i\) kommt in einem der beiden Quadrupel vor:
\[\EqKey{or-eq-965-10}1,2,3,4,\quad 5,6,7,8.\tag{10}\]
Im gleichen Quadrupel stehen noch drei Ziffern, von denen mindestens zwei von \(\alpha_i\) verschieden sind. Eine von diesen beiden, die \(k\) genannt werde, \NFolio{FR2}{399}wählen wir aus und haben dann sicher in \((i,k)\) und \((\alpha_i,\alpha_k)\) zwei verschiedene Permutationen, da \(\alpha_i\) weder gleich \(i\) noch gleich \(k\) ist. Aus \Go{or-eq-965-9}{(9)} folgern wir:
\[U\cdot(i,k)\cdot U^{-1}=(\alpha_i,\alpha_k).\tag{11}\]

Neben \(S_{1,2,3,4}\cdot U\) gehören auch die Permutationen:
\[U^{-1}\cdot S_{1,2,3,4},\quad (i,k)\cdot S_{1,2,3,4}\cdot U\cdot(i,k)\]
dem Normalteiler an, deren erste zu \(S_{1,2,3,4}\cdot U\) invers ist, während die zweite mit dieser Substitution konjugiert ist. Im Normalteiler findet sich also auch:
\[U^{-1}\cdot S_{1,2,3,4}\cdot(i,k)\cdot S_{1,2,3,4}\cdot U\cdot(i,k)\]
und damit auch:
\[\EqKey{or-eq-966-12}S_{1,2,3,4}\cdot(i,k)\cdot S_{1,2,3,4}\cdot U\cdot(i,k)\cdot U^{-1}.\tag{12}\]
Nach \Go{or-eq-956-10}{(10)} \Go{or-f-FR2-395}{S. 395} gilt:
\[S_{1,2,3,4}\cdot(i,k)=(i,k)\cdot S_{1,2,3,4},\]
da die Ziffern \(i\), \(k\) einem und demselben Quadrupel \Go{or-eq-965-10}{(10)} angehören. Die Permutation \Go{or-eq-966-12}{(12)}, die in \(\mathfrak{G}_{\mu}\) auftritt, läßt sich also auch so schreiben:
\[(i,k)(S_{1,2,3,4})^2\cdot U\cdot(i,k)\cdot U^{-1}=(i,k)\cdot\left(U\cdot(i,k)\cdot U^{-1}\right)=(i,k)\cdot(\alpha_i,\alpha_k)\]
und ist, da \((i,k)\neq(\alpha_i,\alpha_k)\) gilt, eine nicht identische Permutation des Teilers \(\mathfrak{G}_{8!}\). Damit sind wir aufs neue zu einem Widerspruch geführt. Es gilt also der Satz: \emph{Es gibt in der Galoisschen Gruppe der Doppeltangentengleichung keinen von der \(\mathfrak{G}_{1}\) verschiedenen echten Normalteiler, so daß diese Gruppe \(\mathfrak{G}_{36\cdot 8!}\) einfach ist.}

Die Grundsätze der Galoisschen Theorie (vgl. \GoV{I}{or-f-FR1-383}{I, 383} ff.) liefern also hier keine Erleichterung von der Art, daß wir die Lösung der Doppeltangentengleichung auf eine Kette von Lösungen \emph{mehrerer} Resolventen mit Galoisschen Gruppen \emph{geringerer} Ordnungen zurückführen könnten. Insbesondere ist also eine Lösung mit Hilfe zyklischer Gleichungen ausgeschlossen.

Übrigens müssen die \emph{geraden} Permutationen der Wurzeln \(\xi\), die in der Gruppe \(\mathfrak{G}_{36\cdot 8!}\) enthalten sind, notwendig einen Normalteiler derselben bilden. Da das Quadrat jeder Permutation eine gerade Permutation ist, und in der \(\mathfrak{G}_{36\cdot 8!}\) Permutationen mit Perioden, die \(>2\) sind, auftreten, so ist jener Normalteiler mit der Gesamtgruppe gleich. Wir notieren also noch den Satz: \emph{Die Galoissche Gruppe der Doppeltangentengleichung \(28^{\text{sten}}\) Grades ist in der alternierenden Permutationsgruppe des Grades 28 als Teiler enthalten, so daß die Diskriminante jener Gleichung in dem zugrunde liegenden Körper ein reines Quadrat darstellt.}

\NFolio{FR2}{400}\Head{\SecKey{3.2-s11}\HeadMark{3.2-h969}{§ 11. Transitivität der Gruppe der Doppeltangentengleichung}§ 11. Transitivität der Gruppe der Doppeltangentengleichung.}
Die Galoissche Gruppe der Doppeltangentengleichung ist sicher transitiv; denn es gibt bereits im Teiler \(\mathfrak{G}_{8!}\) eine Permutation, die die Wurzel \([1,2]\) in eine beliebig vorgeschriebene Wurzel \([\mu,\nu]\) überführt. Soll die Gruppe mindestens zweifach transitiv sein, so ist hierfür hinreichend und notwendig, daß es unter den Permutationen, die \([1,2]\) in sich überführen, eine gibt, die die Wurzel \([1,3]\) in eine beliebig vorgeschriebene von \([1,2]\) verschiedene Wurzel \([\mu,\nu]\) überführt. Nun geht \([1,3]\) durch die Permutation \((1,2)\), die \([1,2]\) in sich überführt, in die Wurzel \([2,3]\) über. In \(\mathfrak{G}_{8!}\) aber sind weiter Permutationen enthalten, die \([1,2]\) unverändert lassen und \([1,3]\) in \([1,4]\), \([1,5]\), \([1,6]\), \([1,7]\), \([1,8]\), die Wurzel \([2,3]\) aber in \([2,4]\), \([2,5]\), \([2,6]\), \([2,7]\), \([2,8]\) überführen. Im Teiler, der \([1,2]\) unverändert läßt, ist also \([1,3]\) sicher mit allen Wurzeln \([1,\nu]\) und \([2,\nu]\), abgesehen von \([1,2]\), verbunden (vgl. \GoV{I}{or-f-FR1-332}{I, 332}). In diesem Teiler tritt auch eine Permutation auf, die das erste der beiden Siebensysteme:
\[\begin{gathered}{} [1,2],\quad [1,3],\quad [1,4],\quad [1,5],\quad [1,6],\quad [1,7],\quad [1,8], \\{} [1,2],\quad [4,5],\quad [3,4],\quad [3,5],\quad [1,6],\quad [1,7],\quad [1,8] \end{gathered}\]
in das zweite überführt, so daß \([1,3]\) mit \([4,5]\) verbunden ist. Endlich ist \([4,5]\) bereits im Durchschnitt des fraglichen Teilers mit der Gruppe \(\mathfrak{G}_{8!}\) mit allen \([\mu,\nu]\) verbunden, an denen die Ziffern 1 und 2 nicht beteiligt sind. Dreifach transitiv kann die \(\mathfrak{G}_{36\cdot 8!}\) nicht sein; denn es kann kein syzygetisches Wurzeltripel durch eine ihrer Permutationen in ein azygetisches übergeführt werden. \emph{Die Galoissche Gruppe \(\mathfrak{G}_{36\cdot 8!}\) der Doppeltangentengleichung ist genau zweifach transitiv.}

Adjungiert man eine einzelne Wurzel der Doppeltangentengleichung, so genügen die 27 übrigen Wurzeln einer Gleichung, deren Koeffizienten dem erweiterten Körper angehören. Ihre Galoissche Gruppe \(\mathfrak{G}\) aber ist der Teiler der \(\mathfrak{G}_{36\cdot 8!}\), der im Sinne von \GoV{I}{or-f-FR1-378}{I, 378} ff. zur adjungierten Wurzel gehört, also aus allen Permutationen der \(\mathfrak{G}_{36\cdot 8!}\) besteht, die die adjungierte Wurzel unverändert lassen. Diese Gruppe \(\mathfrak{G}\) ist für die übrigen 27 Wurzeln, wie wir sahen, noch transitiv, \emph{so daß die Gleichung \(27^{\text{sten}}\) Grades im erweiterten Körper irreduzibel ist} [vgl. \GoV{I}{or-f-FR1-373}{I, 373}]\Fn{C. F. \Sp{Geiser} hat in der Abhandlung „Über die Doppeltangenten einer ebenen Kurve vierten Grades“, Math. Ann. Bd. 1, S. 129, den Satz aufgestellt, daß eine ebene Kurve vierten Grades stets als Schnitt eines Tangentenkegels aufgefaßt werden kann, der von einem Punkte einer Fläche dritten Grades an diese Fläche läuft. Hieraus ergibt sich ein interessanter Zusammenhang zwischen den 28 Doppeltangenten der Kurve mit den 27 Geraden der Fläche dritten Grades. Aus diesen Entwicklungen kann man den Schluß ziehen, daß die Galoissche Gruppe der Gleichung \(27^{\text{sten}}\) Grades, von der die Lösung des Problems der 27 Geraden auf der Fläche dritten Grades abhängt, isomorph ist mit der Gruppe der im Texte betrachteten Gleichung \(27^{\text{sten}}\) Grades.}.

\NFolio{FR2}{401}Adjungiert man zwei Wurzeln, so gestalten sich die Verhältnisse anders. Die Galoissche Gruppe der übrigbleibenden Gleichung \(26^{\text{sten}}\) Grades ist in der Tat intransitiv, \emph{so daß diese Gleichung reduzibel wird.} Es spaltet sich ein Faktor zehnten Grades ab, der gleich 0 gesetzt die schon unter \Go{or-eq-944-8}{(8)} \Go{or-f-FR2-390}{S. 390} gewonnene Gleichung:
\[\Phi(\xi)=0\tag{1}\]
zehnten Grades mit Koeffizienten des durch die Adjunktion der beiden Wurzeln erweiterten Körpers liefert. Die zehn Lösungen geben diejenigen Wurzeln, die mit den beiden adjungierten Wurzeln syzygetische Wurzeltripel bilden.

Wir weisen endlich noch auf die oft genannte Gruppe \(\mathfrak{G}_{8!}\) hin, die als Teiler der Galoisschen Gruppe \(\mathfrak{G}_{36\cdot 8!}\) den Index 36 hat. Diese Gruppe ist einfach transitiv. Es ist nämlich die Wurzel \([1,2]\) durch die \(\mathfrak{G}_{8!}\) noch mit allen Wurzeln \([\mu,\nu]\) verbunden. Durch den zu \([1,2]\) gehörenden Teiler von \(\mathfrak{G}_{8!}\) ist aber z. B. die Wurzel \([1,3]\) nicht mit \([4,5]\) verbunden, so daß nur noch einfache Transitivität vorliegt. Man verstehe nun unter \(x_1\), \(x_2\), \(\cdots\), \(x_8\) die acht Wurzelprodukte:
\[\EqKey{or-eq-973-2}\left\{\begin{aligned} x_1&=[1,2]\cdot[1,3]\cdot[1,4]\cdot[1,5]\cdot[1,6]\cdot[1,7]\cdot[1,8], \\ x_2&=[2,1]\cdot[2,3]\cdot[2,4]\cdot[2,5]\cdot[2,6]\cdot[2,7]\cdot[2,8], \\ \hdotsfor{2} \end{aligned}\right.\tag{2}\]
Die symmetrischen Funktionen dieser acht Produkte sind Funktionen des Teilers \(\mathfrak{G}_{8!}\). Als solche sind sie nach dem Lagrangeschen Satze (\GoV{I}{or-f-FR1-379}{I, 379}) in einer zweckmäßig gewählten, zur \(\mathfrak{G}_{8!}\) gehörenden Funktion rational darstellbar, die ihrerseits die Lösung einer Gleichung \(36^{\text{sten}}\) Grades mit Koeffizienten des ursprünglich zugrunde gelegten Körpers ist. Nach Adjunktion der fraglichen Wurzel dieser Gleichung werden die acht Größen \Go{or-eq-973-2}{(2)} die Lösungen einer affektfreien Gleichung achten Grades mit Koeffizienten des eben erweiterten Körpers.

\Head{\SecKey{3.2-s12}\HeadMark{3.2-h974}{§ 12. Realität der Doppeltangenten bei reellen Kurven vierten Grades}§ 12. Realität der Doppeltangenten bei reellen Kurven vierten Grades.}
Die Gleichung unserer doppelpunktfreien Kurve vierten Grades habe jetzt reelle Koeffizienten, so daß der zugrunde liegende Zahlkörper reell ist. Mit jeder komplexen Lösung \(\xi\) der Doppeltangentengleichung ist dann auch die zu \(\xi\) konjugiert komplexe Zahl \(\overline{\xi}\) eine Lösung der fraglichen Gleichung, so daß die nicht reellen Doppeltangenten einander zu Paaren konjugiert sind. Für drei syzygetische Doppeltangenten ist die Gleichung \Go{or-eq-944-8}{(8)} \Go{or-f-FR2-390}{S. 390} charakteristisch, deren Koeffizienten jetzt reell sind. Es wird demnach irgend ein syzygetisches System von Doppeltangenten oder Wurzeln \(\xi\) der Doppeltangentengleichung wieder ein solches System liefern, wenn wir alle Wurzeln \(\xi\) zugleich durch ihre konjugierten ersetzen. In derselben Weise folgt aus einem azygetischen System natürlich wieder ein azygetisches.

\NFolio{FR2}{402}Um nicht bei Betrachtung von Steinerschen Komplexen das Wort „komplex“ in doppeltem Sinne zu gebrauchen, sprechen wir besser von „konjugiert imaginären“ Doppeltangenten oder Wurzeln der Doppeltangentengleichung. Ein Steinerscher Komplex \(K\) liefert nun bei Ersatz aller seiner Wurzeln oder Doppeltangenten \(\xi\) durch ihre konjugiert imaginären \(\overline{\xi}\) wieder einen Komplex. Ist dieser zweite Komplex mit dem ersten identisch, so bezeichnen wir \(K\) als einen „\emph{reellen Komplex}“; im anderen Falle sprechen wir von einem Paar „\emph{konjugiert imaginärer Komplexe}“ und nennen den einzelnen einen „\emph{imaginären Komplex}“. In einem reellen Komplex kann niemals eine reelle Tangente \(\xi\) mit einer nicht reellen \(\eta\) gepaart vorkommen. Der Komplex würde sonst neben dem Paare \(\xi\), \(\eta\) das Paar \(\xi\), \(\overline{\eta}\) enthalten, während doch zwei Paare eines Komplexes nie eine Doppeltangente gemein haben. In einem reellen Komplex sind also entweder zwei reelle Tangenten gepaart oder eine imaginäre \(\xi\) mit ihrer konjugierten \(\overline{\xi}\), oder drittens zwei nicht konjugierte imaginäre Tangenten \(\xi\), \(\eta\). Im dritten Falle tritt in dem gleichen Komplex dann auch das zu \(\xi\), \(\eta\) konjugierte Paar der Doppeltangenten \(\overline{\xi}\), \(\overline{\eta}\) auf.

Auch ein Aronholdsches Siebensystem, das wir symbolisch durch \(A\) bezeichnen wollen, geht bei Ersatz aller sieben Doppeltangenten durch ihre konjugiert imaginären wieder in ein Siebensystem \(\overline{A}\) über, das wir als zu \(A\) konjugiert bezeichnen. Gilt \(\overline{A}=A\), so heißt \(A\) „reell“ anderenfalls „imaginär“. In einem reellen Siebensystem ist immer eine ungerade Anzahl von reellen Doppeltangenten enthalten, mindestens also eine.

Wir behandeln zunächst die Frage, ob alle 28 Doppeltangenten imaginär sein können. Trifft dies zu, so wählen wir irgend ein Paar konjugiert imaginärer Tangenten \(\xi\), \(\overline{\xi}\) und setzen eine dritte Doppeltangente \(\eta\) hinzu, die mit dem Paare \(\xi\), \(\overline{\xi}\) ein azygetisches Tripel bildet, und die der Annahme gemäß gleichfalls imaginär ist. Der zum Paare \(\xi\), \(\eta\) gehörende Steinersche Komplex \(K\) kann \(\overline{\xi}\) nicht enthalten (da sonst \(\xi\), \(\eta\), \(\overline{\xi}\) ein syzygetisches Tripel darstellen würden) und ist demnach von seinem konjugierten Komplex \(\overline{K}\) verschieden, also nicht reell. Wir schreiben:
\[\xi,\eta,\quad \xi_1,\eta_1,\quad \xi_2,\eta_2,\quad \xi_3,\eta_3,\quad \xi_4,\eta_4,\quad \xi_5,\eta_5,\tag{\(K\)}\]
\[\overline{\xi},\overline{\eta},\quad \overline{\xi}_1,\overline{\eta}_1,\quad \overline{\xi}_2,\overline{\eta}_2,\quad \overline{\xi}_3,\overline{\eta}_3,\quad \overline{\xi}_4,\overline{\eta}_4,\quad \overline{\xi}_5,\overline{\eta}_5,\tag{\(\overline{K}\)}\]
wo, wie immer, \(\overline{\xi}_\nu\) zu \(\xi_\nu\) und \(\overline{\eta}_\nu\) zu \(\eta_\nu\) konjugiert imaginär ist.

Ein solches Paar ist nun entweder syzygetisch oder azygetisch (vgl. \Go{or-f-FR2-372}{S. 372}). Im ersten Falle haben \(K\) und \(\overline{K}\) vier Doppeltangenten gemein, während die übrigen 16 Doppeltangenten durchweg verschieden sind. Die vier je zweimal auftretenden Tangenten bilden in \(K\) und ebenso in \(\overline{K}\) zwei Paare; die beiden Paare von \(K\) gehen durch Austausch zweier Tangenten in die Paare von \(\overline{K}\) über. Nun kommt aber, wie wir schon wissen, \NFolio{FR2}{403}\(\overline{\xi}\) nicht in \(K\) und eben deshalb \(\xi\) nicht in \(\overline{K}\) vor. Also sind die Paare \(\xi\), \(\eta\) und \(\overline{\xi}\), \(\overline{\eta}\) nicht an den zweimal auftretenden Tangenten beteiligt. Da die fünf letzten Paare in \(K\) noch beliebig umgeordnet werden können, so nehmen wir an, daß \(\xi_1\), \(\eta_1\), \(\xi_2\), \(\eta_2\) die zweimal auftretenden Tangenten sind. Wir fragen, ob eine dieser Tangenten, die wir etwa an die erste Stelle gesetzt denken und also \(\xi_1\) nennen, innerhalb \(\overline{K}\) in einem der drei letzten Paare stecken könnte. Wir denken dann die Tangente so geordnet, daß \(\overline{\xi}_3=\xi_1\) zutrifft. Dann wäre aber auch \(\xi_3=\overline{\xi}_1\), so daß auch das vierte Paar \(\xi_3\), \(\eta_3\) der Annahme entgegen an den doppelt auftretenden Tangenten beteiligt wäre. Hiernach müssen die Tangenten \(\xi_1\), \(\eta_1\), \(\xi_2\), \(\eta_2\), von der Reihenfolge abgesehen, mit den Tangenten \(\overline{\xi}_1\), \(\overline{\eta}_1\), \(\overline{\xi}_2\), \(\overline{\eta}_2\) identisch sein. Es kann aber nicht \(\xi_1=\overline{\xi}_1\) sein, weil keine reelle Tangente vorkommen sollte. Es kann auch nicht \(\xi_1=\overline{\eta}_1\) sein, weil sonst \(\eta_1=\overline{\xi}_1\) wäre, woraus \(\overline{K}=K\) folgen würde. Es kann drittens nicht \(\xi_1=\overline{\xi}_2\) sein, weil sonst das zweite und dritte Paar von \(K\) durch Austausch von \(\xi_1\) und \(\xi_2\) in das zweite und dritte Paar von \(\overline{K}\) überginge, also \(\eta_1=\overline{\eta}_1\) und damit reell wäre. Zu dem gleichen Ergebnis würde die vierte Annahme \(\xi_1=\overline{\eta}_2\) führen. Diese Überlegung zeigt, daß überhaupt das Auftreten zweier syzygetischer, einander konjugierter Komplexe mit der Voraussetzung ausschließlich imaginärer Doppeltangenten unvereinbar ist.

Es bleibt nur die Möglichkeit, das Paar \(K\), \(\overline{K}\) als azygetisch anzunehmen. Das einzelne Paar enthält dann eine Tangente, die auch im anderen Komplex auftritt, während die zweite Tangente dort sich nicht findet. Nun tritt aber \(\xi\) im zweiten Komplex \(\overline{K}\) nicht auf. Es ist nämlich \(\xi\) als imaginär von \(\overline{\xi}\) verschieden; es ist ferner \(\xi\neq\overline{\eta}\), da sonst \(\overline{K}=K\) wäre; es ist endlich \(\xi\) in keinem der letzten fünf Paare von \(\overline{K}\) enthalten, da \(\overline{\xi}\), \(\overline{\eta}\), \(\xi\) ein azygetisches Tripel ist. Also kommt \(\eta\) in \(\overline{K}\) vor (natürlich nicht im ersten Paare), und wir können die Anordnung so treffen, daß \(\eta=\overline{\eta}_1\) und dann auch \(\eta_1=\overline{\eta}\) ist. Vom dritten Paare \(\xi_2\), \(\eta_2\) nennen wir die auch in \(\overline{K}\) auftretende Tangente \(\eta_2\). Da die beiden ersten Paare schon vergriffen sind und \(\eta_2\) offenbar wieder nicht im Paare \(\overline{\xi}_2\), \(\overline{\eta}_2\) vorkommen kann, so dürfen wir \(\eta_2=\overline{\eta}_3\) und dann \(\overline{\eta}_2=\eta_3\) setzen. Unsere beiden Komplexe lauten also:
\[\xi,\eta,\quad \xi_1,\overline{\eta},\quad \xi_2,\eta_2,\quad \xi_3,\overline{\eta}_2,\quad \cdots,\tag{\(K\)}\]
\[\overline{\xi},\overline{\eta},\quad \overline{\xi}_1,\eta,\quad \overline{\xi}_2,\overline{\eta}_2,\quad \overline{\xi}_3,\eta_2,\quad \cdots.\tag{\(\overline{K}\)}\]
Man bilde nun die beiden Komplexe:
\[\eta,\eta_2,\quad \cdots,\tag{\(K'\)}\]
\[\overline{\eta},\overline{\eta}_2,\quad \cdots.\tag{\(\overline{K}'\)}\]
Diese Komplexe sind voneinander verschieden. Es ist nämlich \(\overline{\eta}\) weder gleich \(\eta\) noch gleich \(\eta_2\); auch kann \(\overline{\eta}\) in keinem anderen Paare von \(K'\) \NFolio{FR2}{404}vorkommen, da sonst das Tripel \(\eta\), \(\overline{\eta}\), \(\eta_2\) syzygetisch wäre, während doch diese Tangenten in drei verschiedenen Paaren von \(K\) auftreten und also nach \Go{or-f-FR2-368}{S. 368} ein azygetisches Tripel liefern. Auch \(\overline{\eta}_2\) kommt in \(K'\) nicht vor, da auch das Tripel \(\eta\), \(\eta_2\), \(\overline{\eta}_2\) azygetisch ist. Hiernach bilden \(K'\) und \(\overline{K}'\) ein Paar konjugierter „syzygetischer“ Komplexe, und mit dem Auftreten eines solchen Paares ist, wie wir bereits wissen, die Annahme ausschließlich imaginärer Doppeltangenten unvereinbar. Diese Annahme ist also unhaltbar. Da wir nicht eine ungerade Anzahl imaginärer Doppeltangenten haben können, so folgt als erster Satz: \emph{Unter den 28 Doppeltangenten sind immer mindestens zwei reell.}

Es soll nun bewiesen werden, daß immer mindestens vier reelle Doppeltangenten auftreten. Wir bezeichnen die beiden sicher existierenden reellen Doppeltangenten durch \(x\) und \(y\)\Fn{Reelle Doppeltangenten mögen bei den nächstfolgenden Entwicklungen durch lateinische Buchstaben, imaginäre aber durch griechische gekennzeichnet werden.} und bilden den zum Paare \(x\), \(y\) gehörenden reellen Komplex \(K\). Die fünf übrigen Paare von \(K\) sind entweder reell, oder das einzelne dieser Paare ist sich selbst konjugiert wie \(\xi\), \(\overline{\xi}\), oder sie sind einander zu zweien konjugiert wie \(\xi\), \(\eta\) und \(\overline{\xi}\), \(\overline{\eta}\). Da die Anzahl 5 ungerade ist, so findet sich mindestens ein Paar, das entweder reell oder sich selbst konjugiert ist. Ist das Paar reell, so haben wir unter Hinzunahme von \(x\), \(y\) ein syzygetisches System von vier reellen Doppeltangenten, und dann ist unsere Behauptung bereits bestätigt. Wir haben also anzunehmen, daß ein Paar \(\xi\), \(\overline{\xi}\) auftritt, und bilden dann das syzygetische Komplextripel:
\[x,y,\quad \xi,\overline{\xi},\quad \cdots,\tag{\(K_1\)}\]
\[x,\xi,\quad y,\overline{\xi},\quad \xi_1,\eta_1,\quad \cdots,\tag{\(K_2\)}\]
\[x,\overline{\xi},\quad y,\xi,\quad \overline{\xi}_1,\overline{\eta}_1,\quad \cdots.\tag{\(\overline{K}_2\)}\]
Da \(K_2\) und \(\overline{K}_2\) konjugiert sind und außer \(x\), \(\xi\), \(y\), \(\overline{\xi}\) gemeinsame Doppeltangenten nicht aufweisen, so sind alle weiteren in \(K_2\) und \(\overline{K}_2\) auftretenden Doppeltangenten \(\xi_1\), \(\eta_1\), \(\cdots\) imaginär. Man bilde weiter die beiden einander konjugierten Komplexe:
\[x,\xi_1,\quad \xi,\eta_1,\quad \cdots,\tag{\(K_3\)}\]
\[x,\overline{\xi}_1,\quad \overline{\xi},\overline{\eta}_1,\quad \cdots.\tag{\(\overline{K}_3\)}\]
Die Doppeltangente \(y\) tritt nicht in \(K_3\) auf und damit auch nicht in \(\overline{K}_3\), da sonst \(x\), \(\xi\), \(y\) nach \Go{or-f-FR2-368}{S. 368} ein azygetisches Tripel bilden würden, was dem Komplex \(K_2\) widerspricht. Aus demselben Grunde kann wegen \(K_2\) die Doppeltangente \(\xi\) nicht in \(\overline{K}_3\) und \(\overline{\xi}\) nicht in \(K_3\) auftreten.

Sind nun erstlich die beiden Komplexe \(K_3\), \(\overline{K}_3\) syzygetisch, so muß \(\xi_1\) in \(\overline{K}_3\) vorkommen und \(\overline{\xi}_1\) in \(K_3\); und zwar sind dabei nach der Bauart syzygetischer Komplexe \(\xi_1\) und \(\overline{\xi}_1\) mit einer und derselben Doppeltangente \NFolio{FR2}{405}gepaart, die sich selbst konjugiert, also reell ist und \(z\) heiße. Diese Tangente \(z\) ist von \(x\) und \(y\) verschieden und muß in \(K_1\) auftreten, da nach \Go{or-f-FR2-373}{S. 373} die Komplexe \(K_1\), \(K_2\), \(\overline{K}_2\) alle 28 Doppeltangenten enthalten und \(K_2\), \(\overline{K}_2\) außer \(x\), \(y\), wie wir wissen, nur imaginäre Doppeltangenten aufweisen. In \(K_1\) ist \(z\) mit einer reellen Doppeltangente \(t\) gepaart, so daß wir im fraglichen Falle zweier syzygetischer Komplexe \(K_3\), \(\overline{K}_3\) ein syzygetisches Quadrupel reeller Doppeltangenten \(x\), \(y\), \(z\), \(t\) nachgewiesen haben.

Nun können aber auch die Komplexe \(K_3\), \(\overline{K}_3\) ein azygetisches Paar bilden. Dann tritt \(\xi_1\) nicht in \(\overline{K}_3\) auf. Da auch, wie wir schon feststellten, \(\xi\) in \(\overline{K}_3\) nicht vorkommt, so findet sich \(\eta_1\) in \(\overline{K}_3\). Die mit \(\eta_1\) in \(\overline{K}_3\) gepaarte Doppeltangente tritt dann nicht in \(K_3\) auf und ist also imaginär; wir nennen sie \(\overline{\xi}_2\). Tritt nun in den drei letzten Paaren überhaupt noch eine reelle Tangente auf, so ist sie weder gleich \(x\) noch gleich \(y\). Sie heiße \(z\) und führt genau wie oben zu einem in \(K_1\) enthaltenen reellen syzygetischen Quadrupel. Kommen in den drei letzten Paaren von \(K_3\) aber nur imaginäre Tangenten vor, so sei das vierte Paar von \(K_3\) durch \(\xi_3\), \(\eta_3\) bezeichnet. Da \(K_3\) nicht reell ist, so können \(\xi_3\) und \(\eta_3\) nicht konjugiert sein. Ist \(\xi_3\) die auch in \(\overline{K}_3\) auftretende Doppeltangente, so haben wir:
\[x, \xi_1,\quad \xi, \eta_1,\quad \xi_2, \overline{\eta}_1,\quad \xi_3, \eta_3,\quad \overline{\xi}_3, \eta_4,\quad \cdots,\tag{\(K_3\)}\]
\[x, \overline{\xi}_1,\quad \overline{\xi}, \overline{\eta}_1,\quad \overline{\xi}_2, \eta_1,\quad \overline{\xi}_3, \overline{\eta}_3,\quad \xi_3, \overline{\eta}_4,\quad \cdots.\tag{\(\overline{K}_3\)}\]
Die beiden letzten Paare \(\xi_5\), \(\eta_5\) und \(\overline{\xi}_5\), \(\overline{\eta}_5\) müssen dann eine gemeinsame Doppeltangente haben. Es kann aber nicht \(\xi_5=\overline{\eta}_5\) sein, weil sonst \(\overline{\xi}_5=\eta_5\) folgen würde und \(\overline{K}_3=K_3\) sein müßte. Also ist entweder \(\xi_5=\overline{\xi}_5\) oder \(\eta_5=\overline{\eta}_5\). In beiden Fällen tritt also eine reelle Doppeltangente auf, die wir besser durch \(z\) bezeichnen und von der aus wir den Beweis wie oben zu Ende führen: \emph{Unter den 28 Doppeltangenten kommen immer mindestens vier reelle vor, die ein syzygetisches Quadrupel bilden.}

Ist außer den vier jetzt als existierend erkannten reellen Doppeltangenten eines syzygetischen Quadrupels mindestens noch eine reelle Doppeltangente vorhanden, so läßt sich zeigen, daß acht reelle Doppeltangenten existieren, die in einem Steinerschen Komplexe vier Paare bilden. Die vier zunächst festgestellten reellen Doppeltangenten des syzygetischen Quadrupels nennen wir \(x\), \(y\), \(v\), \(w\) und bilden das syzygetische Komplextripel:
\[x, y,\quad v, w,\quad \cdots,\tag{\(K_1\)}\]
\[x, v,\quad y, w,\quad \cdots,\tag{\(K_2\)}\]
\[x, w,\quad y, v,\quad \cdots.\tag{\(K_3\)}\]
Der Beweis der aufgestellten Behauptung soll indirekt geführt werden. Wir nehmen an, daß keiner der drei Komplexe \(K_1\), \(K_2\), \(K_3\) vier reelle \NFolio{FR2}{406}Tangentenpaare enthalte. Sie sollen also höchstens drei oder nur die beiden angegebenen reellen Paare enthalten, woraus sich ein Widerspruch herleiten läßt. Jedenfalls hat einer der drei Komplexe noch ein weiteres reelles Paar; denn sie enthalten zusammen alle 28 Doppeltangenten, und eine fünfte reelle Tangente sollte auftreten. Wir dürfen annehmen, daß \(K_1\) das dritte reelle Paar \(p\), \(q\) aufweist. Dann bleiben in \(K_1\) noch drei imaginäre Paare. Zwei unter ihnen können konjugiert imaginär sein; sicher aber tritt ein sich selbst konjugiertes Paar \(\varrho\), \(\overline{\varrho}\) auf, so daß wir \(K_1\) ausführlich:
\[x, y,\quad v, w,\quad p, q,\quad \varrho, \overline{\varrho},\quad \cdots\tag{\(K_1\)}\]
schreiben können. Ein beliebiges imaginäres Paar von \(K_2\) heiße \(\xi\), \(\eta\):
\[x, v,\quad y, w,\quad \xi, \eta,\quad \cdots.\tag{\(K_2\)}\]
Dann läßt sich zeigen, daß \(\xi\) und \(\eta\) nicht konjugiert sein können. Reihen wir nämlich den zu \(K_1\) syzygetischen und zu \(K_2\) azygetischen reellen Komplex:
\[x, p,\quad y, q,\quad \cdots\tag{\(K_4\)}\]
an, so kommt eine der Tangenten \(\xi\), \(\eta\), etwa \(\xi\), in \(K_4\) vor, die andere, \(\eta\) aber nicht. Würde aber \(\eta\) zu \(\xi\) konjugiert sein, so würde mit \(\xi\) auch \(\eta\) im \emph{reellen} Komplex \(K_4\) auftreten. Hiernach kann in \(K_2\) und, wie wir in derselben Art schließen, auch in \(K_3\) kein sich selbst konjugiertes imaginäres Paar auftreten. Die imaginären Paare in \(K_2\) und \(K_3\) sind also zu je zweien konjugiert, so daß sich in jedem dieser Komplexe nicht drei, sondern vier imaginäre Paare finden. Man hat demnach sechs reelle und 22 imaginäre Tangenten.

Das azygetische Komplexpaar \(K_2\), \(K_4\) schreiben wir ausführlicher:
\[x, v,\quad y, w,\quad \xi, \eta,\quad \overline{\xi}, \overline{\eta},\quad \cdots,\tag{\(K_2\)}\]
\[x, p,\quad y, q,\quad \xi, \zeta,\quad \overline{\xi}, \overline{\zeta},\quad \cdots,\tag{\(K_4\)}\]
wo \(\zeta\) nicht in \(K_2\) vorkommt, also auch nicht gleich \(\overline{\xi}\) sein kann und, als mit der imaginären Tangente \(\xi\) im reellen Komplex \(K_4\) gepaart, eine neue imaginäre Tangente darstellt. Der Komplex:
\[\xi, \overline{\xi},\quad \eta, \overline{\eta},\quad \zeta, \overline{\zeta},\quad \cdots\tag{\(K_5\)}\]
ist mit \(K_2\) und \(K_4\) syzygetisch und weist demnach keine der sechs reellen Doppeltangenten \(x\), \(y\), \(v\), \(w\), \(p\), \(q\) auf. \(K_5\) und die konjugierten Komplexe:
\[x, \xi,\quad v, \eta,\quad p, \zeta,\quad \cdots,\tag{\(K_6\)}\]
\[x, \overline{\xi},\quad v, \overline{\eta},\quad p, \overline{\zeta},\quad \cdots\tag{\(\overline{K}_6\)}\]
bilden ein azygetisches Tripel. Die drei reellen Doppeltangenten \(y\), \(w\), \(q\) treten in \(K_6\) und \(\overline{K}_6\) nicht auf; wir hätten sonst in \(x\), \(y\), \(p\), desgleichen in \(v\), \(w\), \(x\), endlich in \(p\), \(q\), \(x\) azygetische Tripel, was gegen \(K_1\) verstößt. Hiernach ist jeder der Komplexe \(K_6\), \(\overline{K}_6\) azygetisch zu \(K_1\), so daß von \NFolio{FR2}{407}dem in \(K_1\) auftretenden Paare \(\varrho\), \(\overline{\varrho}\) eine Tangente, etwa \(\varrho\), in \(K_6\) auftritt; die andere, \(\overline{\varrho}\), findet sich dann in \(\overline{K}_6\). Da reelle Tangenten nicht mehr zur Verfügung stehen, so ist \(\varrho\) in \(K_6\) mit einer imaginären von \(\varrho\)\Sic{123} verschiedenen Tangente gepaart, die durch \(\sigma\) bezeichnet werde. Man hat dann:
\[x, \xi,\quad v, \eta,\quad p, \zeta,\quad \varrho, \sigma,\quad \overline{\sigma}, \tau,\quad \cdots,\tag{\(K_6\)}\]
\[x, \overline{\xi},\quad v, \overline{\eta},\quad p, \overline{\zeta},\quad \overline{\varrho}, \overline{\sigma},\quad \sigma, \overline{\tau},\quad \cdots,\tag{\(\overline{K}_6\)}\]
wo \(\tau\) und \(\overline{\tau}\) konjugiert imaginäre Tangenten sind. Jetzt bleibt nur noch ein Paar imaginärer Tangenten \(\varkappa\), \(\lambda\) in \(K_6\) und das konjugierte Paar \(\overline{\varkappa}\), \(\overline{\lambda}\) in \(\overline{K}_6\). Damit aber tritt der Widerspruch zutage. Eine der beiden Tangenten \(\varkappa\), \(\lambda\), etwa die an die erste Stelle gesetzte Tangente \(\varkappa\), muß auch im Paare \(\overline{\varkappa}\), \(\overline{\lambda}\) auftreten. Da aber \(\varkappa\) nicht gleich \(\overline{\varkappa}\) ist, so würde \(\varkappa=\overline{\lambda}\) und also \(\lambda=\overline{\varkappa}\) folgen, d. h. es wäre \(K_6\) entgegen den Tatsachen reell. Damit haben wir folgenden zweiten Satz gewonnen: \emph{Kommt außer dem syzygetischen Quadrupel reeller Doppeltangenten noch mindestens eine fünfte reelle Doppeltangente vor, so treten mindestens acht reelle Doppeltangenten auf, die in einem Steinerschen Komplexe vier reelle Paare bilden.}

Wir gehen wieder einen Schritt weiter und prüfen, welche Folgerungen gezogen werden können, wenn in einem Komplex:
\[x_1, y_1,\quad x_2, y_2,\quad x_3, y_3,\quad x_4, y_4,\quad x_5, y_5,\quad \cdots\tag{\(K_1\)}\]
mindestens fünf reelle Paare \(x_\nu\), \(y_\nu\) enthalten sind. Es läßt sich beweisen, daß dann alle 28 Doppeltangenten reell sind. Tritt zunächst, abgesehen vielleicht vom letzten Paare des Komplexes \(K_1\), noch mindestens ein imaginäres Paar \(\xi\), \(\overline{\xi}\) auf, so ist der durch dieses Paar erklärte reelle Komplex \(K_2\) syzygetisch zu \(K_1\); denn keine Tangente des Paares \(\xi\), \(\overline{\xi}\) kommt in \(K_1\) vor. \(K_1\) und \(K_2\) haben demnach vier Tangenten, die sowohl in \(K_1\) wie in \(K_2\) zwei Paare bilden, gemeinsam. Hieran kann das letzte Paar von \(K_1\) nicht beteiligt sein, weil sonst im \emph{reellen} Komplex \(K_2\) imaginäre Doppeltangenten mit reellen gepaart wären. Wir denken die Bezeichnungen der Doppeltangenten \(x\), \(y\) so verteilt, daß \(K_2\) gegeben ist durch:
\[x_1, x_2,\quad y_1, y_2,\quad \xi, \overline{\xi}\cdots.\tag{\(K_2\)}\]
Man ergänze \(K_2\) durch die beiden einander konjugierten Komplexe:
\[x_1, \xi,\quad x_2, \overline{\xi},\quad \cdots,\tag{\(K_3\)}\]
\[x_1, \overline{\xi},\quad x_2, \xi,\quad \cdots\tag{\(\overline{K}_3\)}\]
zu einem syzygetischen Tripel. Außer den vier eben namhaft gemachten Tangenten \(x_1\), \(x_2\), \(\xi\), \(\overline{\xi}\) haben \(K_3\), \(\overline{K}_3\) keine Tangenten gemeinsam. Die 16 übrigen Doppeltangenten von \(K_3\) und \(\overline{K}_3\) sind also imaginär. Das ist aber nicht möglich, da \(K_3\) zu \(K_1\) azygetisch ist und also noch drei von den sechs reellen Tangenten \(x_3\), \(y_3\), \(x_4\), \(y_4\), \(x_5\), \(y_5\) enthalten muß. \NFolio{FR2}{408}Die Annahme der Existenz auch nur einer einzigen imaginären Tangente \(\xi\) außerhalb \(K_1\) ist demnach unhaltbar.

Es könnte nun aber noch \(K_1\) die Gestalt haben:
\[x_1, y_1,\quad x_2, y_2,\quad x_3, y_3,\quad x_4, y_4,\quad x_5, y_5,\quad \eta, \overline{\eta}.\tag{\(K_1\)}\]
Aber auch dies ist abzuweisen; denn der mit \(K_1\) syzygetische Komplex:
\[x_1, \eta,\quad y_1, \overline{\eta},\quad \cdots\tag{\(K_4\)}\]
könnte nicht reell sein und hätte doch vier reelle Paare, da nur noch reelle Doppeltangenten verfügbar sind. Es gilt also der dritte Satz: \emph{Kommen in einem Steinerschen Komplexe fünf Paare reeller Doppeltangenten vor, so sind alle 28 Doppeltangenten reell.}

Wir nehmen endlich an, daß mehr als acht, aber nicht alle Doppeltangenten reell seien. Dann können wir von folgendem syzygetischen Komplextripel ausgehen:
\[x_1, y_1,\quad x_2, y_2,\quad x_3, y_3,\quad x_4, y_4,\quad \cdots,\tag{\(K_1\)}\]
\[x_1, x_2,\quad y_1, y_2,\quad z_1, z_2,\quad \cdots,\quad \cdots,\tag{\(K_2\)}\]
\[x_1, y_2,\quad x_2, y_1,\quad \cdots,\quad \cdots,\quad \cdots.\tag{\(K_3\)}\]
Nach dem vorletzten Satze existiert nämlich ein Komplex \(K_1\), der dann noch zwei imaginäre Paare enthält, da nicht alle 28 Doppeltangenten reell sein sollen. Da das Tripel \(K_1\), \(K_2\), \(K_3\) alle 28 Tangenten enthält, so kommt die neunte reelle Tangente \(z_1\) in \(K_2\) oder \(K_3\), etwa in \(K_2\), vor und ist dort mit einer zehnten reellen Tangente \(z_2\) gepaart. Man bilde den mit \(K_2\) syzygetischen Komplex:
\[x_1, z_1,\quad x_2, z_2,\quad \cdots,\tag{\(K_4\)}\]
der mit \(K_1\) azygetisch ist, da zwar \(x_1\), aber nicht \(z_1\) in \(K_1\) vorkommt. \(K_4\) muß also aus den Paaren \(x_3\), \(y_3\) und \(x_4\), \(y_4\) von \(K_1\) je eine Doppeltangente enthalten, etwa \(x_3\) und \(x_4\), so daß wir zu schreiben haben:
\[x_1, z_1,\quad x_2, z_2,\quad x_3, z_3,\quad x_4, z_4,\quad \cdots.\tag{\(K_4\)}\]
Die beiden Doppeltangenten \(z_3\), \(z_4\) treten nicht in dem zu \(K_4\) azygetischen Komplex \(K_1\) auf. Sie kommen aber auch nicht in \(K_2\) vor, da \(K_2\) und \(K_4\) syzygetisch sind und schon die vier Tangenten \(x_1\), \(x_2\), \(z_1\), \(z_2\) gemein haben. Also kommen \(z_3\), \(z_4\) in \(K_3\) vor, wo sie indessen kein Paar bilden. Es wäre ja sonst \(x_1\), \(z_3\), \(z_4\), zuwider dem Komplex \(K_4\), ein syzygetisches Tripel. Somit hat \(K_3\) die Gestalt:
\[x_1, y_2,\quad x_2, y_1,\quad z_3, t_3,\quad z_4, t_4,\quad \cdots\tag{\(K_3\)}\]
mit zwei weiteren reellen Tangenten \(t_3\), \(t_4\). Die vier noch fehlenden aber sind gemäß der Voraussetzung imaginär.

Wiederholen wir jetzt diese Überlegung für das Tripel:
\[x_1, y_1,\quad x_2, y_2,\quad x_3, y_3,\quad x_4, y_4,\quad \cdots,\tag{\(K_1\)}\]
\[x_1, y_2,\quad x_2, y_1,\quad z_3, t_3,\quad \cdots,\quad \cdots,\tag{\(K_2'=K_3\)}\]
\[x_1, x_2,\quad y_1, y_2,\quad \cdots,\quad \cdots,\quad \cdots,\tag{\(K_3'=K_2\)}\] \NFolio{FR2}{409}so finden wir, daß auch \(K_2\) vier Paare reeller Doppeltangenten aufweist. Also haben wir als vierten Satz: \emph{Sind mehr als acht reelle Doppeltangenten vorhanden, ohne daß alle 28 reell sind, so hat man 16 reelle Doppeltangenten, die in den drei Komplexen eines syzygetischen Tripels je vier reelle Paare ausmachen.}

Hiermit sind alle Möglichkeiten erschöpft. Wir fassen die Ergebnisse nochmals zusammen: \emph{Betreffs der Realität der Doppeltangenten einer singularitätenfreien ebenen Kurve vierten Grades sind allein folgende vier Fälle möglich:}

I. \emph{Vier reelle Doppeltangenten eines syzygetischen Quadrupels.}

II. \emph{Acht reelle Doppeltangenten, die vier Paare eines Steinerschen Komplexes bilden.}

III. \emph{Sechzehn reelle Doppeltangenten, die in den drei Komplexen eines syzygetischen Tripels je vier reelle Paare bilden.}

IV. \emph{Alle 28 Doppeltangenten reell.}

\Head{\SecKey{3.2-s13}\HeadMark{3.2-h995}{§ 13. Existenzbeweis der vier Fälle reeller Doppeltangenten}§ 13. Existenzbeweis der vier Fälle reeller Doppeltangenten.}
Wir prüfen nunmehr, ob die vier eben als allein zulässig erkannten Fälle reeller Doppeltangenten auch wirklich auftreten. Die Betrachtung gründen wir auf den Satz (vgl. \Go{or-3.2-s7}{§ 7}, \Go{or-f-FR2-382}{S. 382} ff.), daß man für ein System von sieben gewählten Geraden der Ebene durch rationale Rechnungen eine Kurve vierten Grades zu berechnen imstande ist, für die jene sieben Geraden ein Aronholdsches Siebensystem von Doppeltangenten bilden. Unter den sieben Geraden können auch imaginäre vorkommen. Damit aber die Kurvengleichung reell ausfällt, haben wir zu fordern, daß mit jeder imaginären Geraden auch ihre konjugierte im System auftritt. Man hat demnach folgende vier Fälle zu unterscheiden.

I. Eine reelle Gerade und drei Paare konjugiert imaginärer Geraden.

II. Drei reelle Gerade und zwei Paare konjugiert imaginärer Geraden.

III. Fünf reelle Gerade und ein Paar konjugiert imaginärer Geraden.

IV. Sieben reelle Gerade.

Diese vier Fälle werden nun gerade genau zu den vier Fällen am Schlusse von \Go{or-3.2-s12}{§ 12} hinführen, womit der Existenzbeweis dieser Fälle geführt sein wird. Man erkennt dies sehr leicht, wenn man sich der Bezeichnung der Doppeltangenten durch sieben Ziffern bedient, wie wir sie \Go{or-f-FR2-376}{S. 376} einführten. Wir halten an der ersten Darstellungsweise fest, bei der die sieben Tangenten eines ersten Aronholdschen Siebensystems durch je eine Ziffer bezeichnet werden, die 21 übrigen Tangenten aber durch Ziffernpaare. Nur wird es zweckmäßig sein, daß wir durch die Wahl der Ziffern sogleich kennzeichnen, welcher von den vier soeben unterschiedenen Fällen vorliegt. Im Falle I bezeichnen wir also die sieben \NFolio{FR2}{410}Tangenten des gegebenen Siebensystems durch \(1\), \(2\), \(\overline{2}\), \(3\), \(\overline{3}\), \(4\), \(\overline{4}\), im Fall II durch \(1\), \(2\), \(3\), \(4\), \(\overline{4}\), \(5\), \(\overline{5}\) usw.

I. Es liege nun der erste Fall vor mit dem gegebenen reellen Aronholdschen Siebensystem:
\[1, 2, \overline{2}, 3, \overline{3}, 4, \overline{4}.\tag{\(A\)}\]
Wir bilden den Komplex \(K\) vom Typus \Go{or-eq-925-14}{(14)} \Go{or-f-FR2-381}{S. 381}:
\[1, [1, 2],\quad \overline{2}, [2, \overline{2}],\quad 3, [2, 3],\quad \overline{3}, [2, \overline{3}],\quad 4, [2, 4],\quad \overline{4}, [2, \overline{4}]\tag{\(K\)}\]
und behaupten, daß der ihm zugehörige konjugierte Komplex durch:
\[1, [1, \overline{2}],\quad 2, [\overline{2}, 2],\quad \overline{3}, [\overline{2}, \overline{3}],\quad 3, [\overline{2}, 3],\quad \overline{4}, [\overline{2}, \overline{4}],\quad 4, [\overline{2}, 4]\tag{\(\overline{K}\)}\]
gegeben ist. Erstlich nämlich haben wir hier einen Steinerschen Komplex, da wieder der Typus \Go{or-eq-925-14}{(14)} \Go{or-f-FR2-381}{S. 381} vorliegt. Der zu \(K\) konjugierte Komplex enthält in seinen sechs Paaren die Doppeltangenten \(1\), \(2\), \(\overline{3}\), \(3\), \(\overline{4}\), \(4\) und ist nach einem Satze von \Go{or-f-FR2-373}{S. 373} durch diese sechs von den sieben Tangenten des Aronholdschen Siebensystems \(A\) eindeutig bestimmt. Also ist \(\overline{K}\) der zu \(K\) konjugierte Komplex. Wäre \(\overline{K}=K\), also \(K\) reell, so wäre das Paar \(2\), \([\overline{2}, 2]\), das mit dem Paare \(\overline{2}\), \([2, \overline{2}]\) die Tangente \([2, \overline{2}]\) gemein hat, mit diesem Paare \(\overline{2}\), \([2, \overline{2}]\) identisch. Aber es gilt \(\overline{2}\neq 2\). Wir haben also zwei konjugiert imaginäre Komplexe \(K\), \(\overline{K}\) vor uns, die offenbar azygetisch sind. Gemeinsam sind den beiden Komplexen allein die sechs Doppeltangenten \(1\), \([2, \overline{2}]\), \(3\), \(\overline{3}\), \(4\), \(\overline{4}\). Die Tangenten \([1, 2]\) und \([1, \overline{2}]\) sind verschieden, und da sie einander in \(K\) und \(\overline{K}\) entsprechen, so sind sie konjugiert imaginär. Auch \([2, \overline{2}]\) und \([\overline{2}, 2]\) entsprechen einander in \(K\) und \(\overline{K}\), sind also konjugiert imaginär; da sie aber einander gleich sind, so ist \([2, \overline{2}]\) reell. \(\overline{K}\) liefert als zu \([2, 3]\) konjugiert \([\overline{2}, \overline{3}]\). Da aber \([2, 3]\) nicht in \(\overline{K}\) auftreten kann, so sind \([2, 3]\) und \([\overline{2}, \overline{3}]\) verschieden, so daß \([2, 3]\) imaginär ist. Ebenso findet man, daß die Doppeltangenten \([2, \overline{3}]\), \([2, 4]\), \(\cdots\) imaginär sind. Da offenbar die drei letzten Ziffernpaare in \(A\) gleichberechtigt sind, auch die beiden Ziffern \(\nu\), \(\overline{\nu}\) des einzelnen Paares ausgetauscht werden können, so ergibt sich der Satz: \emph{Im ersten Falle hat man die vier reellen Doppeltangenten:}
\[\EqKey{or-eq-1002-1}1,\quad [2, \overline{2}],\quad [3, \overline{3}],\quad [4, \overline{4}],\tag{1}\]
\emph{die 24 übrigen sind imaginär, womit der Fall I, \Go{or-3.2-s12}{§ 12} erreicht ist.} Daß wir in \Go{or-eq-1002-1}{(1)} ein syzygetisches Quadrupel gewonnen haben, zeigt der nach Vorschrift von \Go{or-eq-925-13}{(13)} \Go{or-f-FR2-381}{S. 381} gebildete Steinersche Komplex:
\[\begin{gathered} 1, [2, \overline{2}],\quad 2, [1, \overline{2}],\quad \overline{2}, [1, 2],\quad [3, \overline{3}], [4, \overline{4}], \\{} [3, 4], [\overline{3}, \overline{4}],\quad [3, \overline{4}], [\overline{3}, 4], \end{gathered}\]
in dem die reellen Doppeltangenten das erste und vierte Paar aufbauen.

II. Wir geben zweitens das Siebensystem:
\[1, 2, 3, 4, \overline{4}, 5, \overline{5}\tag{\(A\)}\] \NFolio{FR2}{411}mit drei reellen und zwei Paaren konjugiert imaginären Tangenten. Hier arbeitet man zweckmäßig mit den drei folgenden Komplexen:
\[2, [1, 2],\quad 3, [1, 3],\quad 4, [1, 4],\quad \overline{4}, [1, \overline{4}],\quad 5, [1, 5],\quad \overline{5}, [1, \overline{5}],\tag{\(K_1\)}\]
\[1, [1, 4],\quad 2, [2, 4],\quad 3, [3, 4],\quad \overline{4}, [4, \overline{4}],\quad 5, [4, 5],\quad \overline{5}, [4, \overline{5}],\tag{\(K_2\)}\]
\[1, [1, \overline{4}],\quad 2, [2, \overline{4}],\quad 3, [3, \overline{4}],\quad 4, [\overline{4}, 4],\quad \overline{5}, [\overline{4}, \overline{5}],\quad 5, [\overline{4}, 5],\tag{\(\overline{K}_2\)}\]
die dem Typus \Go{or-eq-925-14}{(14)} \Go{or-f-FR2-381}{S. 381} angehören. Der mit \(K_1\) konjugierte Komplex enthält die sechs Doppeltangenten \(2\), \(3\), \(\overline{4}\), \(4\), \(\overline{5}\), \(5\) des Siebensystems \(A\). Er ist nach dem Satze von \Go{or-f-FR2-373}{S. 373} hierdurch eindeutig bestimmt und demnach mit \(K_1\) identisch, so daß \(K_1\) reell ist. Es folgt hieraus, daß \([1, 2]\) und \([1, 3]\) reell sind, \([1, 4]\) und \([1, \overline{4}]\) aber konjugiert imaginär sein müssen, wie auch \([1, 5]\) und \([1, \overline{5}]\). Aus dem wiederholt genannten Satze von \Go{or-f-FR2-373}{S. 373} folgt weiter, daß \(K_2\) und \(\overline{K}_2\) konjugiert imaginär sein müssen. Wie oben ergibt sich, daß \([4, \overline{4}]\) reell ist, und daß \([4, 5]\) und \([\overline{4}, \overline{5}]\) konjugiert imaginär sind und ebenso \([4, \overline{5}]\) und \([\overline{4}, 5]\). Die Ziffern \(1\), \(2\), \(3\) sind gleichberechtigt, ebenso die Ziffernpaare \(4\), \(\overline{4}\) und \(5\), \(\overline{5}\). Wir notieren also das Ergebnis: \emph{Im zweiten Falle hat man acht reelle Doppeltangenten:}
\[\EqKey{or-eq-1003-2}1,\quad 2,\quad 3,\quad [2, 3],\quad [3, 1],\quad [1, 2],\quad [4, \overline{4}],\quad [5, \overline{5}]\tag{2}\]
\emph{und zwanzig imaginäre:}
\[\left\{\begin{aligned} &4,\quad 5,\quad [1, 4],\quad [1, 5],\quad [2, 4],\quad [2, 5],\quad [3, 4],\quad [3, 5],\quad [4, 5],\quad [4, \overline{5}], \\ &\overline{4},\quad \overline{5},\quad [1, \overline{4}],\quad [1, \overline{5}],\quad [2, \overline{4}],\quad [2, \overline{5}],\quad [3, \overline{4}],\quad [3, \overline{5}],\quad [\overline{4}, \overline{5}],\quad [\overline{4}, 5], \end{aligned}\right.\tag{3}\]
\emph{wobei je zwei konjugierte untereinander geordnet sind. Hiermit haben wir den Fall II von \Go{or-3.2-s12}{§ 12} erreicht.} Es muß also einen reellen Steinerschen Komplex geben, in dem die acht Tangenten \Go{or-eq-1003-2}{(2)} zu vier Paaren vereint auftreten. Dieser Komplex ist:
\[1, [2, 3],\quad 2, [3, 1],\quad 3, [1, 2],\quad [4, \overline{4}] [5, \overline{5}],\quad [4, 5], [\overline{4}, \overline{5}],\quad [4, \overline{5}], [\overline{4}, 5];\]
er gehört dem Typus \Go{or-eq-925-13}{(13)} \Go{or-f-FR2-381}{S. 381} an.

III. Im dritten Falle haben wir von dem Siebensystem:
\[1, 2, 3, 4, 5, 6, \overline{6}\tag{\(A\)}\]
mit fünf reellen Doppeltangenten und einem Paare konjugiert imaginärer auszugehen. Wir bilden die drei Komplexe des Typus \Go{or-eq-925-14}{(14)} \Go{or-f-FR2-381}{S. 381}:
\[2, [2, 1],\quad 3, [3, 1],\quad 4, [4, 1],\quad 5, [5, 1],\quad 6, [6, 1],\quad \overline{6}, [\overline{6}, 1],\tag{\(K_1\)}\]
\[1, [1, 6],\quad 2, [2, 6],\quad 3, [3, 6],\quad 4, [4, 6],\quad 5, [5, 6],\quad \overline{6}, [\overline{6}, 6],\tag{\(K_2\)}\]
\[1, [1, \overline{6}],\quad 2, [2, \overline{6}],\quad 3, [3, \overline{6}],\quad 4, [4, \overline{6}],\quad 5, [5, \overline{6}],\quad 6, [6, \overline{6}].\tag{\(\overline{K}_2\)}\]
Der zu \(K_1\) konjugierte Komplex enthält die sechs Doppeltangenten \(2\), \(3\), \(4\), \(5\), \(\overline{6}\), \(6\) des Aronholdschen Siebensystems \(A\) und ist demnach mit \(K_1\) identisch, d. h. \(K_1\) ist reell. Ebenso erkennt man, daß \(\overline{K}_2\) zu \(K_2\) konjugiert \NFolio{FR2}{412}ist. Auch die Fortsetzung der Überlegung gestaltet sich wie in den beiden voraufgehenden Fällen. Man gelangt zu dem Ergebnis: \emph{Im dritten Falle treten sechzehn reelle Doppeltangenten auf:}
\[\begin{gathered} 1,\quad 2,\quad 3,\quad 4,\quad 5 \\{} [1, 2],\quad [1, 3],\quad [1, 4],\quad [1, 5],\quad [2, 3],\quad [2, 4],\quad [2, 5],\quad [3, 4],\quad [3, 5],\quad [4, 5], \\{} [6, \overline{6}], \end{gathered}\]
\emph{während die übrigen zwölf Doppeltangenten zu Paaren konjugiert imaginär sind:}
\[\begin{gathered} 6,\quad [1, 6],\quad [2, 6],\quad [3, 6],\quad [4, 6],\quad [5, 6], \\ \overline{6},\quad [1, \overline{6}],\quad [2, \overline{6}],\quad [3, \overline{6}],\quad [4, \overline{6}],\quad [5, \overline{6}]. \end{gathered}\]
\emph{Damit ist der Fall III von \Go{or-3.2-s12}{§ 12} realisiert.} Hier muß ein syzygetisches Komplextripel nachweisbar sein, das in jedem Komplex vier reelle Paare und zwei imaginäre, einander konjugierte Tangentenpaare aufweist. Ein solches Tripel haben wir z. B. in:
\[\begin{gathered} 1, 2,\quad [1, 3], [2, 3],\quad [1, 4], [2, 4],\quad [1, 5], [2, 5],\quad [1, 6], [2, 6],\quad [1, \overline{6}], [2, \overline{6}], \\ 3, 4,\quad [1, 3], [1, 4],\quad [2, 3], [2, 4],\quad [5, 3], [5, 4],\quad [3, 6], [4, 6],\quad [3, \overline{6}], [4, \overline{6}], \\{} [1, 2], [3, 4],\quad [1, 3], [2, 4],\quad [1, 4], [2, 3],\quad 5, [6, \overline{6}],\quad 6, [5, \overline{6}],\quad \overline{6}, [5, 6]. \end{gathered}\]
Die beiden ersten Komplexe besitzen den Typus \Go{or-eq-925-14}{(14)} \Go{or-f-FR2-381}{S. 381}, während der dritte Komplex zum Typus \Go{or-eq-925-13}{(13)} \Go{or-f-FR2-381}{S. 381} gehört. Übrigens gewinnt man bei Permutation der Ziffern \(1\), \(2\), \(3\), \(4\), \(5\) immer wieder brauchbare syzygetische Tripel.

IV. Der letzte Fall erledigt sich unmittelbar. Wenn nämlich sieben \emph{reelle} Gerade als die sieben Doppeltangenten eines Aronholdschen Siebensystems gegeben sind, so sind alle 28 Doppeltangenten reell; denn sie berechnen sich aus jenen sieben nach \Go{or-f-FR2-382}{S. 382} ff. durch \emph{rationale} Rechnungen. \emph{Somit treten alle vier in \Go{or-3.2-s12}{§ 12} als möglich erkannten Fälle reeller Doppeltangenten der reellen ebenen Kurven vierten Grades auch wirklich auf.} In den vorstehenden Zeilen ist übrigens noch keineswegs bewiesen, daß bei jeder reellen Kurve vierten Grades ein reelles Aronholdsches Siebensystem existiert. Ob also bei \emph{jeder} reellen Kurve vierten Grades die reellen Doppeltangenten und die imaginären Paare in obiger Art aufgestellt werden können, soll nicht behauptet werden.

Endlich sei noch bemerkt, daß aus der Realität einer Doppeltangente noch nicht die Realität der beiden Berührungspunkte folgt. Diese hängen erneut von einer reellen quadratischen Gleichung ab, die dann eben reelle oder konjugiert komplexe Lösungen haben mag. In dieser Hinsicht ist die durch Nullsetzen der biquadratischen Form \Go{or-eq-503-5}{(5)} \Go{or-f-FR2-198}{S. 198} gegebene „Kleinsche Kurve vierten Grades“:
\[z_1^3z_2+z_2^3z_3+z_3^3z_1=0\tag{4}\] \NFolio{FR2}{413}lehrreich. Eine der vier zum mindesten reell ausfallenden Doppeltangenten sei durch:
\[a_1z_1+a_2z_2+a_3z_3=0\tag{5}\]
gegeben. Sie geht durch die sechs Substitutionen:
\[z_1'=\varepsilon^{3\nu}z_1,\quad z_2'=\varepsilon^{5\nu}z_2,\quad z_3'=\varepsilon^{6\nu}z_3,\quad \nu=1, 2, 3, \cdots, 6,\]
unter \(\varepsilon\) die primitive siebente Einheitswurzel \(e^{\frac{2i\pi}{7}}\) verstanden, in sechs paarweise konjugiert imaginäre Doppeltangenten:
\[a_1\varepsilon^{3\nu}z_1+a_2\varepsilon^{5\nu}z_2+a_3\varepsilon^{6\nu}z_3=0\tag{6}\]
über. Die Kleinsche Kurve hat also vier reelle und zwölf Paare konjugiert imaginärer Doppeltangenten. Die Gleichungen der reellen Wendetangenten\Sic{124} sind leicht angebbar. Man zeigt nämlich durch Ausrechnung das identische Bestehen der folgenden Gleichung:
\[\EqKey{or-eq-1006-7}\begin{gathered} -7(z_1^3z_2+z_2^3z_3+z_3^3z_1)= \\ (z_1+z_2+z_3)\cdot\prod\left((\varepsilon+\varepsilon^6-2)z_1+(\varepsilon^4+\varepsilon^3-2)z_2+(\varepsilon^2+\varepsilon^5-2)z_3\right) \\ +7\left(z_1^2+z_2^2+z_3^2+3(z_2z_3+z_3z_1+z_1z_2)\right)^2, \end{gathered}\tag{7}\]
wo sich das Produkt auf diejenigen drei Linearfaktoren bezieht, die aus dem angegebenen durch zyklische Permutation der \(z_1\), \(z_2\), \(z_3\) hervorgehen. Die vier Linearfaktoren im ersten Gliede der rechten Seite von \Go{or-eq-1006-7}{(7)} geben, gleich 0 gesetzt, die vier reellen Doppeltangenten. Die quadratische Form im letzten Gliede von \Go{or-eq-1006-7}{(7)} liefert den Kegelschnitt durch die acht Berührungspunkte der Doppeltangenten des reellen syzygetischen Quadrupels. Wie schon ein Blick auf \Go{or-fig-FR2_198.25}{Fig. 25} \Go{or-f-FR2-198}{S. 198} lehrt, hat die reelle Kleinsche Kurve nur drei Doppeltangenten mit reellen Berührungspunkten. Die vierte reelle Doppeltangente:
\[z_1+z_2+z_3=0,\]
die unendlich ferne Gerade der Ebene der \Go{or-fig-FR2_198.25}{Fig. 25}, hat die beiden konjugiert komplexen Berührungspunkte:
\[\left(1, e^{\frac{2i\pi}{3}}, e^{\frac{4i\pi}{3}}\right),\quad \left(1, e^{\frac{4i\pi}{3}}, e^{\frac{2i\pi}{3}}\right).\]

Die verschiedenen Gestalten der reellen Kurven vierten Grades sind ausführlich von \Sp{Zeuthen}\Fn{„Sur les différentes formes des courbes du quatrième ordre“, Math. Ann. Bd. 7 (1874).} untersucht worden. \Sp{Klein}\Fn{„Über den Verlauf der Abelschen Integrale bei den Kurven vierten Grades“ § 5, Math. Ann. Bd. 10 (1876) oder „Ges. Abh.“ II, 111.} hat einen unmittelbar anschaulichen Eingang in diesen Gegenstand gewonnen, indem er an eine Kurve vierten Grades anknüpft, die in zwei sich schneidende Ellipsen zerfällt, und auf diese den „Prozeß der Auflösung der Doppelpunkte“ anwendet. Nimmt man z. B. bei gewöhnlichen rechtwinkligen \NFolio{FR2}{414}Koordinaten \(x\), \(y\) den Ausgang von den beiden kongruenten, sich überkreuzenden Ellipsen:
\[\begin{aligned} \varphi&=b^2x^2+a^2y^2-1=0, \\ \psi&=a^2x^2+b^2y^2-1=0 \end{aligned}\]
und versteht unter \(\delta\) eine sehr kleine reelle Zahl, so liefert die Gleichung:
\[\varphi\cdot\psi-\delta=0,\]
je nachdem \(\delta\) positiv oder negativ ist, eine zweiteilige „Gürtelkurve“ oder eine „vierteilige Kurve“, wie sie in der \Go{or-fig-FR2_414.32}{Fig. 32} und der \Go{or-fig-FR2_414.33}{Fig. 33} dargestellt sind. Im ersten Falle hat man vier reelle Tangenten mit reellen Berührungspunkten. In der vierteiligen Kurve liegt der extreme Fall von 28 reellen Doppeltangenten vor. Betreffs der übrigen nach Kleinschen Verfahren gewinnbaren Kurvengestalten vgl. man die genannte Abhandlung.

\Figs{\OneFig{FR2_414.32}{32}}
\Figs{\OneFig{FR2_414.33}{33}}
\selectlanguage{german}\frenchspacing
\UnitStart{X}{INDEX}{Register}
\Source{Braunschweig: Vieweg, 1926, pp.~415--418}
\PaperTitle{\NFolio{FR2}{415}Register.}
\Center{[Ein Strich bedeutet die Wiederholung des Stichwortes. Die Zahlen geben die Seite an. Beim einzelnen Stichworte folgen die Angaben nach steigender Seitenzahl.]}
\Sp{Absolute Invariante} einer Gruppe 14.

\Sp{Ähnliche Substitutionen} 3.

\Sp{Ähnlichkeitssubstitution} 2.

\Sp{Äquianharmonischer Fall} bei ebenen Kurven dritten Grades 339.

\Sp{Äquivalenz} von Punkten bezüglich einer Gruppe 33, 47.

\Sp{Aronholdsche Invarianten} der ternären kubischen Form 342.

\Sp{Aronholdsche Sätze} über Erzeugung einer Kurve vierten Grades 382, 388.

\Sp{Aronholdsche Siebensysteme} von Doppeltangenten 373.

\Sp{Assoziatives Gesetz} bei Substitutionen 3.

\Sp{Azygetische Quadrupel} von Doppeltangenten 369.

\Sp{Azygetische Systeme} von Doppeltangenten 369.

\Sp{Azygetische Tripel} von Doppeltangenten 368. --- --- von Steinerschen Komplexen 373.

\Sp{Bahnlinie} einer Substitution 28.

\Sp{Bilinearformen}, Kleinsche --- 300, 302.

\Sp{Brill-Nötherscher Reziprozitätssatz} 262.

\Sp{Bringsche Gleichung} fünften Grades 116, 146. Transzendente Lösung der ---n --- 117. Galoisscher Körper der ---n --- 120.

\Sp{Bringsche Kurve} 121. Parameterdarstellung der ---n --- 126.

\Sp{Brioschische Resolvente} der allgemeinen Gleichung fünften Grades 152.

\Sp{Charakteristische Gleichung} einer Substitution 5.

\Sp{Determinante} einer Substitution 2.

\Sp{Diagonalfläche} von \Sp{Clebsch} 123.

\Sp{Diagonalgleichung} fünften Grades 63, 151.

\Sp{Diametralsymmetrie} 44.

\Sp{Diedergruppe} 37.

\Sp{Differentialgleichungen} zur Lösung des Formenproblems der Valentinergruppe 301.

\Sp{Diophantische Gleichung} für Polyedergruppen 34.

\Sp{Diskontinuitätsbereich} einer Gruppe 47. --- der Modulgruppe 81, 83.

\Sp{Doppeltangenten} der ebenen Kurven vierten Grades 357 ff., ihre Anzahl 363. Realität der --- 401 ff.

\Sp{Doppeltangentengleichung} 389.

\Sp{Drehungen der Kugel}, analytisch dargestellt 30.

\Sp{Dreiecksnetz} der Modulgruppe 80.

\Sp{Dualistische Umformungen} im Raume 325.

\Sp{Elliptische Substitution} 26.

\Sp{Erlaubte Abänderung} eines Diskontinuitätsbereiches 48.

\Sp{Erweiterung} der Polyedergruppen 45. --- der Modulgruppe 78. --- der Valentinergruppe 270.

\Sp{Faktorensystem} einer Gruppeninvariante 15.

\Sp{Fixpunkt} einer Substitution 5.

\Sp{Fläche dritten Grades}, Problem der 27 Geraden 400.

\Sp{Formenproblem} einer endlichen Gruppe 20. Algebraische Bedeutung der ---e 22. --- der Ikosaedergruppe 55. --- der Modulgruppe 89. --- der \Sp{Klein}- \NFolio{FR2}{416}schen Gruppe 211. --- der Valentinergruppe 295.

\Sp{Formensystem} der Ikosaedergruppe 55. --- der Kleinschen Gruppe 206, in oktaedrischen Koordinaten 208. --- der Valentinergruppe auf Grund invarianter Prozesse 280, durch Produktbildungen 284.

\Sp{Fundamentalpolygon} 47.

\Sp{Gleichung}, charakteristische für eine Substitution 5. ---, diophantische für die Polyedergruppen 34. Jacobische --- 71. Bringsche --- fünften Grades 116. Hermitesche --- fünften Grades 116. Allgemeine --- siebenten Grades mit einer Gruppe \(\mathfrak{G}_{168}\) 222. Allgemeine --- sechsten Grades 300.

\Sp{Gordanscher Satz} über den Affekt bei Gleichungen siebenten Grades 225.

\Sp{Größter zyklischer Teiler} einer Gruppe 33.

\Sp{Grundformen} der Ikosaedergruppe 53.

\Sp{Gruppe} linearer Substitutionen 12. Zyklische --- 36. Hamiltonsche --- 51. Reine --- 51. Kleinsche --- 188. --- der Tripelgleichung neunten Grades 355. --- der Doppeltangentengleichung 391.

\Sp{Gürtelkurve} vierten Grades 414.

\Sp{Hamiltonsche Gruppe} 51.

\Sp{Harmonische Perspektivität} 166.

\Sp{Harmonische Polare} bei einer ebenen Kurve dritten Grades 340.

\Sp{Harmonischer Fall} bei einer ebenen Kurve dritten Grades 291, 338.

\Sp{Hauptfläche} bei der allgemeinen Gleichung fünften Grades 139.

\Sp{Hauptfunktion} (Modulfunktion) fünfter Stufe 97.

\Sp{Hauptgleichung} fünften Grades 64, 139. Scharen von ---en fünften Grades reich\Sic{125} 145.

\Sp{Hauptkongruenzgruppe} \(n^{\text{ter}}\) Stufe in der Modulgruppe 91. --- fünfter Stufe in der Modulgruppe 93. --- siebenter Stufe in der Modulgruppe 182, zugehöriger Diskontinuitätsbereich 185.

\Sp{Hermitesche Gleichung} fünften Grades 116.

\Sp{Hermitesche Lösung} der Gleichung fünften Grades 147.

\Sp{Hessesche Gruppe} \(\mathfrak{G}_{216}\) 290, 337.

\Sp{Hessesche Normalgestalt} der ternären kubischen Form 335.

\Sp{Hessesche Kurve} der ebenen Kurve dritten Grades 333.

\Sp{Hyperbolische Substitution} 26.

\Sp{Hypergeometrische Differentialgleichung} bei der Modulgruppe 90.

\Sp{Identischer Konnex} 308.

\Sp{Identische Substitution} 3.

\Sp{Ikosaederformen} bei der Valentinergruppe 266, 272.

\Sp{Ikosaedergleichung} 56.

\Sp{Ikosaedergruppe} 41. Erzeugung und Normaldarstellung der --- 42. Zerlegung der --- 43. Ternäre Gestalt der --- 162.

\Sp{Ikosaederkegelschnitte} bei der Valentinergruppe 267.

\Sp{Ikosaedrische Koordinaten} bei der Valentinergruppe 263, 286. Symmetrische --- --- 289.

\Sp{Ikosaedrische Kugelteilung} 47.

\Sp{Integralmodul} \(k^2(\omega)\) als Hauptfunktion 105.

\Sp{Invarianten} einer Substitution 7. --- einer Gruppe linearer Substitutionen 14. Existenz der --- einer Gruppe 16. Bildungsgesetz der --- einer Gruppe 17. Existenz relativer --- 19. --- der Ikosaedergruppe 53. --- der Kleinschen Gruppe 204, 206, in oktaedrischen Koordinaten 208. --- sechsten Grades der Valentinergruppe 169\Sic{126}.

\Sp{Inverse Substitution} 4.

\Sp{Inversion} an einem Kreise 45.

\Sp{Inversionskreis} 45.

\Sp{Jacobische Gleichung} 71. --- --- sechsten Grades 169. --- --- achten Grades 222.

\Sp{Kanonische Koordinaten} bei der Valentinergruppe 291. --- --- bei der ebenen Kurve dritten Grades 291, 340.

\Sp{Kettenbruchentwicklung} der Substitutionen der Modulgruppe 83.

\Sp{Kleinsche Bilinearformen} 300, 302.

\Sp{Kleinsche Gruppe} 182, 188. Zyklische und andere Teiler der ---n --- 184. --- --- in oktaedrischen Koordinaten 189. Erzeugung der ---n --- 193. --- --- in Wendedreieckskoordinaten 199.

\Sp{Kleinsche Konnexe} 300.

\NFolio{FR2}{417}\Sp{Kleinsche Lösungen} der Gleichung fünften Grades 156, 159.

\Sp{Kommensurabele Gruppen} 102.

\Sp{Kommutative Substitutionen} 3.

\Sp{Kongruenzgruppen} fünfter Stufe in der Modulgruppe 94. --- siebenter Stufe in der Modulgruppe 182. --- dritter Stufe bei der Valentinergruppe 247. --- dritter Stufe bei Tripelgleichungen 353.

\Sp{Konnex}, Kleinsche ---e 300. Klasse und Ordnung eines ---es 308. Identischer --- 308.

\Sp{Kovarianten} bei Gruppen linearer Substitutionen 15. --- der ternären kubischen Form 330.

\Sp{Kreisverwandtschaft} 27.

\Sp{Kroneckersche Lösung} der Gleichung fünften Grades 170.

\Sp{Kroneckerscher Satz} über Resolventen mit einem Parameter 179.

\Sp{Kugeldrehungen}, analytisch dargestellt 30.

\Sp{Kugelteilung}, ikosaedrische 47.

\Sp{Linearformen}, konjugierte bei der Valentinergruppe 274.

\Sp{Linear-polymorphe Funktionen} gegebener Signatur 231.

\Sp{Linienkoordinaten}, ihre Einführung bei der Valentinergruppe 300. --- im Raume 323.

\Sp{Loxodromische Substitution} 26.

\Sp{Lürothscher Satz} 171.

\Sp{Matrix} einer Substitution 2.

\Sp{Modulargleichungen} der elliptischen Funktionen 328.

\Sp{Modulform} 84. ---en \(g_2\), \(g_3\), \(\Delta\) 87.

\Sp{Modulfunktion} 84. --- \(J(\omega)\) 85. ---en fünfter Stufe 97.

\Sp{Modulgleichung} 88.

\Sp{Modulgruppe} 76. Homogene --- 78. Erweiterte --- 78. Dreiecksnetz der --- 80. Diskontinuitätsbereich der --- 81. Erzeugung der --- 82. Formenproblem der --- 89.

\Sp{Multiplikative Substitution} 2, 11.

\Sp{Multiplikatoren} einer Substitution 2, 7.

\Sp{Niveaulinie} einer Substitution 28.

\Sp{Normalgestalt} einer Substitution 11.

\Sp{Normalkurve} der Formen \(\varphi\) bei der Valentinergruppe 259.

\Sp{Oktaederformen} bei der Kleinschen Gruppe 201. --- bei der Valentinergruppe 276.

\Sp{Oktaedergruppe} 39.

\Sp{Oktaederkegelschnitte} bei der Valentinergruppe 277.

\Sp{Oktaedrische Koordinaten} bei der Valentinergruppe 263.

\Sp{Parabolische Substitution} 26.

\Sp{Pentaederkoordinaten} im Raume 121.

\Sp{Perspektivität}, harmonische 166.

\Sp{Pol} einer Substitution 5.

\Sp{Polyedergruppen} 36, 41. Erweiterte --- 45. Homogene --- 50.

\Sp{Polymorphe Funktionen} gegebener Signatur 231.

\Sp{Produkt} zweier Substitutionen 3.

\Sp{Projektion}, stereographische 29.

\Sp{Quadrimodulare Substitution} 241.

\Sp{Quaternäre Kollineationsgruppe} bei der allgemeinen Gleichung siebenten Grades 326.

\Sp{Quaternionengruppe} 51.

\Sp{Relative Invariante} einer Gruppe 14.

\Sp{Resolvente} fünften Grades der Ikosaedergleichung 61, 63. --- sechsten Grades der Ikosaedergleichung 69, 70. --- sechsten Grades der Bringschen Gleichung 129. Hermitesche --- der Gleichung fünften Grades 147. Brioschische --- der Gleichung fünften Grades 152. Kroneckersche --- der Gleichung fünften Grades 170. ---n mit einem Parameter 177. Allgemeine und spezielle ---n siebenten Grades bei der Kleinschen Gruppe 211, 215, 217. ---n achten Grades bei der Kleinschen Gruppe 221. Spezielle --- sechsten Grades bei der Valentinergruppe 258, 298. Allgemeine --- sechsten Grades bei der Valentinergruppe 296.

\Sp{Reziprozitätssatz} von \Sp{Brill} und \Sp{Nöther} 262.

\Sp{Riemann-Rochscher Satz} 262.

\Sp{Sextaktische Punkte} auf der Kurve vierten Grades der Kleinschen Gruppe 195. --- --- erster und zweiter Art bei der Kurve sechsten Grades der Valentinergruppe 281.

\NFolio{FR2}{418}\Sp{Signatur} einer Ebene oder einer Riemannschen Fläche 231.

\Sp{Singuläre Koordinaten} bei der ebenen Kurve dritten Grades 336.

\Sp{Singuläre Substitution} 2.

\Sp{Spezialfunktionen} auf einer Riemannschen Fläche 262.

\Sp{Spezielle Teilungsgleichung} der \(\wp\)-Funktion für den dritten Teilungsgrad 347.

\Sp{Spiegelung} an einem Kreise 45.

\Sp{Stereographische Projektion} 29.

\Sp{Steinersche Komplexe} von Doppeltangenten 366.

\Sp{Substitution}, lineare homogene mit \(n\) Variablen 2. ---en, singuläre und nicht-singuläre 2. Multiplikative --- 2. Identische --- 3. Vertauschbare oder kommutative ---en 3. Ähnliche ---en 3. Inverse --- 4. Normalgestalt einer --- 11. Multiplikative --- 11. Homogene und nicht-homogene --- 25. Elliptische, parabolische, loxodromische ---en 26. ---en erster und zweiter Art 44.

\Sp{Symmetriegesetz} 85.

\Sp{Symmetriekreis} einer Spiegelung 45.

\Sp{Syzygetische Quadrupel} von Doppeltangenten 369.

\Sp{Syzygetisches Büschel} von Kurven dritten Grades 290, 336.

\Sp{Syzygetische Tripel} von Doppeltangenten 368. --- --- von Steinerschen Komplexen 373.

\Sp{Teilungsgleichungen} der elliptischen Funktionen 328.

\Sp{Ternäre kubische Formen} und ihre Kovarianten 330.

\Sp{Tetraedergleichung} 339.

\Sp{Tetraedergruppe} 38, 338. Formensystem der --- 339.

\Sp{Transformation} einer Substitution 6. --- durch reziproke Radien 45.

\Sp{Transformationsgleichungen} der elliptischen Funktionen 328.

\Sp{Transzendente Lösung} der Ikosaedergleichung und ihrer Resolventen 99.

\Sp{Transzendente Lösung} der Bringschen Gleichung 117. --- --- des Formenproblems der Kleinschen Gruppe 232, 234, 240. --- --- des Formenproblems der Valentinergruppe 311.

\Sp{Tripelgleichung} 349. Gruppe der --- neunten Grades 355. Reelle ---en neunten Grades 356.

\Sp{Uniformisierende Variable} der Ikosaedergleichung 98. --- --- bei der Kleinschen Gruppe 231. --- --- bei der Valentinergruppe 313. --- --- der ebenen Kurve dritten Grades 344.

\Sp{Unimodulare Substitution} 25.

\Sp{Valentinergruppe}, erste Erklärung 263. --- in oktaedrischen Koordinaten 265. Erzeugung der --- 267, 271. --- in ikosaedrischen Koordinaten 286.

\Sp{Vertauschbare Substitutionen} 3.

\Sp{Vierergruppe} 37.

\Sp{Vierteilige Kurve} vierten Grades 414.

\Sp{Vollschar} von Spezialfunktionen auf einer Riemannschen Fläche 262.

\Sp{Weierstrasssches Normalintegral} erster Gattung 345.

\Sp{Wendedreiecke} bei der Kurve vierten Grades der Kleinschen Gruppe 210.

\Sp{Wendedreieckskoordinaten} bei der Kleinschen Gruppe 197.

\Sp{Wendedreiseite} der ebenen Kurve dritten Grades 334.

\Sp{Wendelinien} der ebenen Kurve dritten Grades 334.

\Sp{Wendepunkte} der ebenen Kurve dritten Grades 334.

\Sp{Wimanscher Satz} 315.

\Sp{Wurzelfunktionen} auf einer Riemannschen Fläche mit \(p=1\) 261.

\Sp{Zusammensetzung} von Substitutionen 3. --- der Kugeldrehungen 32.

\Sp{Zwischenformen} bei der Valentinergruppe 300.

\Sp{Zyklische Gruppen} 36.

\Volume{III}{1}
\selectlanguage{german}\frenchspacing
\clearpage\AtKey{\Here-1}\BookStart{Dritter Band\\ Algebraische Zahlen}{III. Algebraische Zahlen (1928)}
\UnitStart{V}{PREFACE}{Vorwort}
\Source{Braunschweig: Vieweg, 1928, pp.~III--IV}
\PaperTitle{\NFolio{FR3}{III}Vorwort.}
Der zweite Band meines Algebrawerkes ist vornehmlich der Theorie der allgemeinen Gleichungen fünften und sechsten Grades gewidmet und bewegt sich demnach im Gebiete der algebraischen Forschungen von \Sp{Felix Klein}. Der vorliegende letzte Band gibt die besonderen Ausführungen über Gleichungen mit numerischen, und zwar rationalen Koeffizienten und führt demgemäß in die Zahlentheorie hinein. Es wird aber hier keineswegs ein umfassendes Lehrbuch der Zahlentheorie geboten; vielmehr handelt es sich nur um die algebraisch wichtigen und grundlegenden Teile der Zahlenlehre, und auch um diese nur in Umfang und Auswahl, wie dies geboten schien für eine erfolgreiche Behandlung des weiterhin noch näher zu bezeichnenden Zieles meiner Darstellung.

Getreu einer Bemerkung im Vorwort zum ersten Bande habe ich mich bei den zahlentheoretischen Entwicklungen an die Grundauffassungen von \Sp{Richard Dedekind} angeschlossen. Sehr wesentlich kamen mir hierbei die in den letzten Jahren erschienenen ausgezeichneten Arbeiten von Herrn \Sp{Öystein Ore} zu Hilfe. Nur eine ganz beiläufige Anleihe bei den Kroneckerschen Methoden habe ich bei den Relativbetrachtungen gemacht.

Ursprünglich habe ich wohl damit gerechnet, die beiden bekannten Sätze von \Sp{Leopold Kronecker} über Abelsche Körper relativ zum rationalen Körper und zu einem imaginär-quadratischen Körper, sowie die moderne Theorie des Klassenkörpers zur Darstellung zu bringen. Hiervon konnte ich jetzt zugunsten anderer Entwicklungen deshalb absehen, weil heute zwei überaus wertvolle Behandlungen dieses bis dahin schwer zugänglichen Gebietes vorliegen, einmal das zweibändige tiefdringende Werk von Herrn \Sp{Rudolf Fueter}, „Vorlesungen über die singulären Moduln und die komplexe Multiplikation der elliptischen Funktionen“ (Leipzig 1924 und 1927), sodann der ausgezeichnete „Bericht über neuere Untersuchungen und Probleme aus der Theorie der algebraischen Zahlkörper“, Teil I und I\(^{\text{a}}\) (Jahresbericht der Deutschen Mathematikervereinigung, Bd. 35, S. 1 und Bd. 36, S. 233), von Herrn \Sp{Helmut Hasse}.

\NFolio{FR3}{IV}So war der Boden geebnet, um ausführlicher auf diejenigen Gleichungen eingehen zu können, die zweifellos zu den interessantesten Beispielen für die in Bd. 1 entwickelte allgemeine Galoissche Gleichungstheorie gehören, ich meine die aus der Transformationstheorie der elliptischen Modulfunktionen entspringenden Klassengleichungen für die ganzzahligen binären quadratischen Formen negativer Diskriminante. Hier fand ich zugleich den Anlaß, auch im Titel des dritten Bandes \Sp{Heinrich Webers} Namen mitzunennen. Die in seinen Abhandlungen und im dritten Bande seines Algebrawerkes dargestellte allgemeine Galoissche Theorie der Klassengleichung gehört zu den tiefsten und schönsten Leistungen Webers, und ich konnte mich dem Gedankengange der Weberschen Theorie voll anschließen. Bei den weiteren Ausführungen und namentlich bei der Heranholung der Theorie der elliptischen Modulfunktionen bin ich freilich gänzlich andere Wege gegangen, wie sie mir durch meine eigenen früheren Untersuchungen vorgezeichnet waren.

Es ist jetzt genau 100 Jahre her, seit N. H. \Sp{Abel} mit dem Hellblick eines genialen Sehers die Gleichungen, die wir heute Klassengleichungen nennen, entdeckte und ihre algebraische Auflösbarkeit erkannte. Noch Jahrzehnte nach ihm blieben seine Angaben unverstanden; jetzt liegt eine reich entwickelte Theorie dieses schönen Gebietes der Algebra vor aller Augen.

\Sp{Bad Harzburg}, den 14. Oktober 1928.

\Right{Robert Fricke.}
\selectlanguage{german}\frenchspacing
\UnitStart{E}{INTRODUCTION}{Einleitung}
\Source{Braunschweig: Vieweg, 1928, p.~1}
\PaperTitle{\NFolio{FR3}{1}Einleitung.}
Eine erste Hauptaufgabe des vorliegenden Werkes, die Behandlung der Lehre von der Auflösung der algebraischen Gleichungen, ist durch die beiden ersten Bände erledigt. Der erste Band gab in seinem letzten Abschnitte die allgemeinen Grundsätze der \Sp{Galois}schen Theorie. Der zweite Band entwickelte die Ausführungen über Gleichungen niederen Grades, speziell der Grade 5 und 6. Dabei war das Ziel die Behandlung der „allgemeinen Gleichungen“ dieser Grade, so daß vielfach mit funktionentheoretischen Methoden zu arbeiten war. Diesen Gleichungen gegenüber führen die Gleichungen mit festen rationalen ganzen Koeffizienten in das Gebiet der \emph{Zahlentheorie}. Die Lehre von den Wurzeln einer solchen Gleichung und ihrer Tschirnhausresolventen, die teilweise bereits in \GoV{I}{or-f-FR1-354}{I, 354} ff.\Fn{\GoV{I}{or-f-FR1-354}{I, 354} bedeutet Band \GoV{I}{or-f-FR1-354}{I, S. 354}.} begründet ist, führt uns zur Lehre von den Körpern solcher Zahlen, die in bezug auf den rationalen Körper \(\mathfrak{R}\) algebraisch sind. Diese Theorie der „Körper algebraischer Zahlen“ ist durch die Arbeiten vornehmlich deutscher Zahlentheoretiker der letzten 50 Jahre sehr tief entwickelt. Die nachfolgende Behandlung des fraglichen Gegenstandes kehrt die algebraische Seite stark hervor. Ein tieferes Eingehen auf speziellere zahlentheoretische Fragen, insbesondere auf die „analytische Zahlentheorie“, die sich in Ansehung der Primzahl- und Primidealprobleme auch heute noch in lebhafter Entwicklung befindet, ist nicht beabsichtigt.

Der erste Abschnitt behandelt die allgemeine Theorie der algebraischen Zahlkörper unter Bevorzugung der Methoden und Schöpfungen \Sp{Dedekinds}\Fn{Es soll dabei in keiner Weise die große Bedeutung verkannt werden, die in der geschichtlichen Entwicklung der Theorie der Zahlkörper den Schöpfungen \Sp{Kroneckers} und im Anschluß an ihn den Untersuchungen \Sp{Hensels} zukommt. Nachdem aber heute durch die Untersuchungen von \Sp{Öystein Ore} dargetan ist, daß die ursprünglich von \Sp{Dedekind} angewandten Methoden, die sich auf die Theorie der höheren Kongruenzen gründen, auch in den tieferen Teilen der Idealtheorie brauchbar sind, dürfen diese Methoden den Vorrang vor den an sich der Arithmetik fremden Methoden von \Sp{Kronecker} für sich in Anspruch nehmen.}. Im zweiten Abschnitt schließen sich die Ausführungen über besondere Zahlkörper an. Die Kreiskörper und die quadratischen Körper, die in den beiden ersten Kapiteln behandelt werden sollen, liefern wichtige Beispiele \Sp{Galois}scher Zahlkörper. Gegenstand der weiteren Darstellung sind die bei der komplexen Multiplikation der elliptischen Funktionen auftretenden Klassengleichungen und Klassenkörper. Soweit es möglich ist, sollen die aus der Theorie der elliptischen Funktionen zu entlehnenden Sätze kurz bewiesen werden.

\selectlanguage{german}\frenchspacing
\clearpage\VolumeStart{1.1}{Erster Abschnitt. Allgemeine Theorie der Zahlkörper}
\UnitStart{1.1}{PART ONE, CHAPTER 1}{1.1. Algebraische Zahlen, Zahlkörper und Ideale}
\Source{Braunschweig: Vieweg, 1928, pp.~2--35}
\PaperTitle{\NFolio{FR3}{2}Erstes Kapitel.\NL Algebraische Zahlen, Zahlkörper und Ideale.}
\Head{\SecKey{1.1-s1}\HeadMark{1.1-h9}{§ 1. Algebraische Zahlen und algebraische Zahlkörper}§ 1. Algebraische Zahlen und algebraische Zahlkörper.}
Die zunächst zu nennenden grundlegenden Begriffe sind bereits in \GoV{I}{or-f-FR1-354}{I, 354} ff. erklärt. Man erinnere sich erstlich des von \Sp{Dedekind} eingeführten „Körperbegriffs“. Als einen „Zahlenkörper“ oder „Zahlkörper“ oder kurz „Körper“ \(\mathfrak{K}\) bezeichnen wir weiterhin jedes System von Zahlen, das folgende Eigenschaft besitzt: Sind \(a\) und \(b\) irgendwelche Zahlen des Systems, so sollen stets auch die Zahlen \((a+b)\), \((a-b)\), \(a\cdot b\) und, falls \(b\) nicht gleich 0 ist, \(\frac{a}{b}\) in dem System enthalten sein. Der hiernach zunächst noch zulässige Fall, daß das System allein aus der Zahl 0 besteht, soll ausgeschlossen sein. Da ein Körper \(\mathfrak{K}\) hiernach jedenfalls eine von 0 verschiedene Zahl \(a\) enthält, so ist in ihm auch die Zahl \(a:a=1\) enthalten, und also kommen in \(\mathfrak{K}\) überhaupt alle rationalen Zahlen vor. Diese letzteren Zahlen bilden für sich genommen einen Körper, der der „rationale Körper“ heißt und durch \(\mathfrak{R}\) bezeichnet wird. Sind alle Zahlen eines Körpers \(\mathfrak{K}'\) im Körper \(\mathfrak{K}\) enthalten, so heißt \(\mathfrak{K}'\) ein Teiler von \(\mathfrak{K}\). \emph{Der rationale Körper \(\mathfrak{R}\) ist somit ein Teiler jedes Zahlkörpers \(\mathfrak{K}\).}

Weiter heißt nach \GoV{I}{or-f-FR1-357}{I, 357} ff. eine Zahl \(\alpha\) „algebraisch in bezug auf einen Körper \(\mathfrak{K}\)“ oder „relativ zum Körper \(\mathfrak{K}\)“, wenn \(\alpha\) einer „Gleichung in \(\mathfrak{K}\)“ genügt:
\[\EqKey{or-eq-11-1}f(z)=z^n+a_1z^{n-1}+a_2z^{n-2}+\cdots+a_n=0,\tag{1}\]
d. h. einer Gleichung, deren Koeffizienten \(a_1\), \(a_2\), \(\cdots\), \(a_n\) in \(\mathfrak{K}\) enthalten sind. Ist \(\alpha\) nicht bereits in \(\mathfrak{K}\) enthalten, so entsteht durch Adjunktion von \(\alpha\) zu \(\mathfrak{K}\) ein „erweiterter Körper“ \(\mathfrak{K}'=(\mathfrak{K}, \alpha)\), in dem \(\mathfrak{K}\) als „echter Teiler“ enthalten ist. Nach \GoV{I}{or-f-FR1-164}{I, 164} genügt jede Zahl des erweiterten Körpers \(\mathfrak{K}'\) einer Tschirnhausresolvente der Gleichung \Go{or-eq-11-1}{(1)}, die selbst \NFolio{FR3}{3}wieder eine „Gleichung in \(\mathfrak{K}\)“ ist. Alle Zahlen von \(\mathfrak{K}'\) sind demnach algebraisch relativ zum Körper \(\mathfrak{K}\). Man sagt, \emph{der Körper \(\mathfrak{K}'\) sei algebraisch relativ zum Körper \(\mathfrak{K}\) oder in bezug auf \(\mathfrak{K}\).}

Ist \(\beta\) algebraisch relativ zu \((\mathfrak{K}, \alpha)\), so läßt sich nach \GoV{I}{or-f-FR1-363}{I, 363} der Körper \((\mathfrak{K}, \alpha, \beta)\) auch durch Adjunktion einer einzigen relativ zu \(\mathfrak{K}\) algebraischen Zahl \(\theta\) zum Körper \(\mathfrak{K}\) herstellen. \emph{Auch wenn man mehr als zwei Adjunktionen dieser Art nacheinander (oder auch gleichzeitig) zu \(\mathfrak{K}\) ausgeübt hat, wird stets ein relativ zu \(\mathfrak{K}\) algebraischer Körper gewonnen, der auch durch eine einzige Adjunktion aus \(\mathfrak{K}\) hergestellt werden kann.}

Es sei jetzt \(\mathfrak{K}\) insbesondere der rationale Körper \(\mathfrak{R}\). Man bezeichnet \(\alpha\) als eine „algebraische Zahl“ ohne weiteren Zusatz, wenn \(\alpha\) algebraisch relativ zum rationalen Körper \(\mathfrak{R}\) ist. Ebenso heißt in diesem Falle \(\mathfrak{K}=(\mathfrak{R}, \alpha)\) schlechthin ein „algebraischer Körper“. Jede in bezug auf einen algebraischen Körper algebraische Zahl ist dann auch im absoluten Sinne eine algebraische Zahl; und die Adjunktion irgend einer Anzahl algebraischer Zahlen zum rationalen Körper \(\mathfrak{R}\) liefert stets einen algebraischen Körper, den man auch durch Adjunktion einer einzigen algebraischen Zahl zu \(\mathfrak{R}\) herstellen kann.

\Head{\SecKey{1.1-s2}\HeadMark{1.1-h14}{§ 2. Konjugierte algebraische Zahlen und Zahlkörper}§ 2. Konjugierte algebraische Zahlen und Zahlkörper.}
Es werden jetzt zunächst die Folgerungen aus dem „Irreduzibilitätsbegriffe“ gezogen, der in \GoV{I}{or-f-FR1-356}{I, 356} begründet ist. Zugrundegelegt wird bis auf weiteres der rationale Körper \(\mathfrak{R}\), so daß von algebraischen Zahlen im absoluten Sinne die Rede ist. Auf \(\mathfrak{R}\) bezieht sich demnach auch immer die Irreduzibilität.

Ist die Gleichung in \(\mathfrak{R}\), deren Lösung die algebraische Zahl \(\alpha\) ist, reduzibel, so hat ihre linke Seite einen irreduzibelen Teiler, der für \(\alpha\) verschwindet. Dieser Teiler liefere die in \(\mathfrak{R}\) irreduzibele Gleichung:
\[\EqKey{or-eq-16-1}f(z)=z^n+a_1z^{n-1}+a_2z^{n-2}+\cdots+a_n=0,\tag{1}\]
der \(\alpha\) genügt. Da der Koeffizient des höchsten Gliedes in \Go{or-eq-16-1}{(1)} gleich 1 genommen wurde, folgt aus dem ersten Satze in \GoV{I}{or-f-FR1-357}{I, 357}: \emph{Eine algebraische Zahl \(\alpha\) genügt einer und nur einer irreduzibelen Gleichung \Go{or-eq-16-1}{(1)} in \(\mathfrak{R}\), deren Grad zugleich der „Grad“ der algebraischen Zahl \(\alpha\) und des algebraischen Körpers \(\mathfrak{K}=(\mathfrak{R}, \alpha)\) heißen soll.}

Für die Darstellung aller Zahlen des Körpers \(n^{\text{ten}}\) Grades \(\mathfrak{K}=(\mathfrak{R}, \alpha)\) sind die Sätze von \GoV{I}{or-f-FR1-358}{I, 358} ff. grundlegend. \emph{Jede Zahl \(\beta\) des Körpers \(n^{\text{ten}}\) Grades \(\mathfrak{K}=(\mathfrak{R}, \alpha)\) ist durch \(\alpha\) auf eine und nur eine Art in der Gestalt:}
\[\EqKey{or-eq-17-2}\beta=c_0+c_1\alpha+c_2\alpha^2+\cdots+c_{n-1}\alpha^{n-1}\tag{2}\]
\emph{mittels rationaler Zahlen \(c\) darstellbar, und jeder solche Ausdruck \Go{or-eq-17-2}{(2)} liefert eine Zahl von \(\mathfrak{K}\).}

Nicht nur durch \(\alpha\), sondern durch jede einzelne der \(n\) Wurzeln \(\alpha\), \(\alpha'\), \(\alpha''\), \(\cdots\), \(\alpha^{(n-1)}\) der irreduzibelen Gleichung \Go{or-eq-16-1}{(1)}, die voneinander und von \NFolio{FR3}{4}0 verschieden sind, ist diese Gleichung eindeutig bestimmt. Diese \(n\) Wurzeln \(\alpha\), \(\alpha'\), \(\alpha''\), \(\cdots\), \(\alpha^{(n-1)}\) heißen \(n\) „konjugierte“ algebraische Zahlen \(n^{\text{ten}}\) Grades, und ebenso heißen die \(n\) Körper \(\mathfrak{K}=(\mathfrak{R}, \alpha)\), \(\mathfrak{K}'=(\mathfrak{R}, \alpha')\), \(\cdots\), \(\mathfrak{K}^{(n-1)}=(\mathfrak{R}, \alpha^{(n-1)})\) „konjugierte“ algebraische Körper \(n^{\text{ten}}\) Grades. Ersetzen wir in \Go{or-eq-17-2}{(2)} rechts \(\alpha\) der Reihe nach durch die \(n\) konjugierten Zahlen \(\alpha\), \(\alpha'\), \(\alpha''\), \(\cdots\), \(\alpha^{(n-1)}\), so gewinnen wir \(n\) konjugierte algebraische Zahlen, die bzw. in den Körpern \(\mathfrak{K}\), \(\mathfrak{K}'\), \(\mathfrak{K}''\), \(\cdots\), \(\mathfrak{K}^{(n-1)}\) enthalten sind, und die die \(n\) Wurzeln einer Tschirnhausresolvente der Gleichung \Go{or-eq-16-1}{(1)} darstellen. Diese Resolvente \(n^{\text{ten}}\) Grades ist nach \GoV{I}{or-f-FR1-364}{I, 364} entweder irreduzibel, oder ihre linke Seite ist eine höhere als erste Potenz einer in \(\mathfrak{R}\) irreduzibelen Funktion. Im ersten Falle heißt \(\beta\) nach \GoV{I}{or-f-FR1-364}{I, 364} eine „primitive Zahl“ des Körpers \(\mathfrak{K}\), und dieser Körper kann auch als Körper \((\mathfrak{R}, \beta)\) durch Adjunktion von \(\beta\) zum rationalen Körper hergestellt werden. Im zweiten Falle ist \((\mathfrak{R}, \beta)\) ein „echter Teiler“ von \(\mathfrak{K}\), d. h. er erschöpft \(\mathfrak{K}\) noch nicht, und dann heißt \(\beta\) eine „imprimitive Zahl“ von \(\mathfrak{K}\).

Ordnen wir je \(n\) konjugierte Zahlen \(\beta\), \(\beta'\), \(\beta''\), \(\cdots\), \(\beta^{(n-1)}\) einander zu, so sind durch diese Zuordnung die \(n\) Zahlkörper \(\mathfrak{K}\), \(\mathfrak{K}'\), \(\cdots\), \(\mathfrak{K}^{(n-1)}\), wie man sagen kann, \emph{isomorph} aufeinander bezogen. Der Isomorphismus ist dadurch begründet, daß irgend eine zwischen Zahlen von \(\mathfrak{K}\) bestehende Gleichung eine richtige Gleichung bleibt, falls man alle Zahlen durch die ihnen konjugierten Zahlen eines der Körper \(\mathfrak{K}'\), \(\cdots\), \(\mathfrak{K}^{(n-1)}\) ersetzt. Es folgt diese Tatsache unmittelbar aus den Grundsätzen der \Sp{Galois}schen Theorie, insofern die Gruppe unserer „irreduzibelen“ Gleichung \Go{or-eq-16-1}{(1)} sicher transitiv ist (vgl. \GoV{I}{or-f-FR1-373}{I, 373}).

Aus der Verschiedenheit der \(n\) Wurzeln der Gleichung \Go{or-eq-16-1}{(1)} folgt keineswegs die Verschiedenheit der \(n\) konjugierten Zahlkörper \(\mathfrak{K}\), \(\mathfrak{K}'\), \(\cdots\), \(\mathfrak{K}^{(n-1)}\). Liegt der besondere Fall vor, daß alle Körper \(\mathfrak{K}'\), \(\mathfrak{K}''\), \(\cdots\), \(\mathfrak{K}^{(n-1)}\) mit \(\mathfrak{K}\) gleich sind, so heißt \(\mathfrak{K}\) nach \GoV{I}{or-f-FR1-366}{I, 366} ff. ein „\Sp{Galois}scher Zahlkörper“ oder „Normalkörper“. Den „kleinsten“ \Sp{Galois}schen Körper, in dem \(\mathfrak{K}\) als Teiler enthalten ist, gewinnt man in \((\mathfrak{R},\penalty300  \alpha,\penalty300  \alpha',\penalty300  \cdots,\penalty300  \alpha^{(n-1)})\) durch gleichzeitige Adjunktion aller \(n\) konjugierten Zahlen \(\alpha\), \(\alpha'\), \(\cdots\), \(\alpha^{(n-1)}\) zu \(\mathfrak{R}\)\Fn{Dieser Körper wird deshalb als „kleinster“ bezeichnet, weil er als Teiler in jedem \(\mathfrak{K}\) umfassenden \Sp{Galois}schen Körper enthalten ist.}. Beispiele \Sp{Galois}scher Körper werden im zweiten Abschnitt betrachtet werden; hierher gehören insbesondere alle „quadratischen Körper“ sowie alle „Kreiskörper“.

\Head{\SecKey{1.1-s3}\HeadMark{1.1-h21}{§ 3. Ganze algebraische Zahlen}§ 3. Ganze algebraische Zahlen.}
Eine algebraische Zahl \(\alpha\) heißt eine „ganze algebraische Zahl“ oder kurz eine „ganze Zahl“, falls sie einer reduzibelen oder irreduzibelen Gleichung in \(\mathfrak{R}\):
\[\EqKey{or-eq-22-1}f(z)=z^n+a_1z^{n-1}+a_2z^{n-2}+\cdots+a_n=0\tag{1}\] \NFolio{FR3}{5}mit „ganzen“ rationalen Zahlen \(a_1\), \(a_2\), \(\cdots\), \(a_n\) genügt\Fn{Die rationalen ganzen Zahlen werden bei den nächsten Entwicklungen stets durch den Zusatz „rational“ gekennzeichnet.}. Ist \(f(z)\) reduzibel, und ist die Funktion in \(\mathfrak{R}\):
\[\varphi(z)=z^{\nu}+b_1z^{\nu-1}+b_2z^{\nu-2}+\cdots+b_{\nu}\]
ein Teiler von \(f(z)\), so sind nach dem in \GoV{I}{or-f-FR1-6}{I, 6} aufgestellten Satze von \Sp{Gauß} auch die Koeffizienten \(b\) rationale ganze Zahlen. Auch die irreduzibele Gleichung in \(\mathfrak{R}\) mit dem höchsten Koeffizienten 1, der \(\alpha\) genügt, hat demnach rationale \emph{ganze} Koeffizienten. Hieraus folgt, \emph{daß eine ganze algebraische Zahl, die dem rationalen Körper angehört, eine rationale „ganze“ Zahl ist.} Sie genügt nämlich einer ganzzahligen Gleichung \Go{or-eq-22-1}{(1)}\Fn{Das heißt einer Gleichung \Go{or-eq-22-1}{(1)} mit \emph{ganzen} rationalen Zahlen \(a_1\), \(a_2\), \(\cdots\).} vom Grade 1 in \(\mathfrak{R}\).

Weiter ist einleuchtend, \emph{daß alle mit einer ganzen Zahl konjugierten Zahlen wieder ganz sind.} Bei der isomorphen Beziehung der konjugierten Körper \(\mathfrak{K}\), \(\mathfrak{K}'\), \(\cdots\) aufeinander sind also die ganzen Zahlen einander zugeordnet. \emph{Ist \(\alpha\) irgend eine algebraische Zahl, so gibt es eine rationale ganze positive Zahl \(c\) von der Art, daß \(c\alpha\) eine ganze Zahl ist.} Genügt nämlich \(\alpha\) der Gleichung \Go{or-eq-22-1}{(1)} mit rationalen Koeffizienten \(a\), und ist \(c\) der Hauptnenner dieser Brüche \(a_1\), \(a_2\), \(\cdots\), \(a_n\), so genügt \(c\alpha\) der ganzzahligen Gleichung in \(\mathfrak{R}\):
\[z^n+ca_1z^{n-1}+c^2a_2z^{n-2}+\cdots+c^na_n=0.\]

Hieran reihe sich der folgende Satz: \emph{Sind \(\alpha\) und \(\beta\) ganze Zahlen, so ist auch \((\alpha+\beta)\) und ebenso \(\alpha\cdot\beta\) eine ganze Zahl.} Es seien \(\alpha\), \(\alpha'\), \(\cdots\), \(\alpha^{(n-1)}\) und \(\beta\), \(\beta'\), \(\cdots\), \(\beta^{(m-1)}\) die mit \(\alpha\) bzw. \(\beta\) konjugierten Zahlen. Die symmetrischen Grundfunktionen der \(m\cdot n\) Summen:
\[\EqKey{or-eq-24-2}\alpha^{(i)}+\beta^{(k)},\quad i=0, 1, \cdots, (n-1);\quad k=0, 1, \cdots, (m-1)\tag{2}\]
sind ganze symmetrische Funktionen in jeder der beiden Reihen \(\alpha\), \(\alpha'\), \(\cdots\), \(\alpha^{(n-1)}\) und \(\beta\), \(\beta'\), \(\cdots\), \(\beta^{(m-1)}\) mit rationalen ganzen Zahlenkoeffizienten. Nach \GoV{I}{or-f-FR1-107}{I, 107} ist demnach jede symmetrische Grundfunktion der \(m\cdot n\) Summen \Go{or-eq-24-2}{(2)} eine rationale ganze Funktion der symmetrischen Grundfunktionen der \(\alpha\), \(\alpha'\), \(\cdots\), \(\alpha^{(n-1)}\) und derjenigen der \(\beta\), \(\beta'\), \(\cdots\), \(\beta^{(m-1)}\) mit rationalen ganzen Zahlenkoeffizienten. Da die symmetrischen Grundfunktionen der \(\alpha\) und auch die der \(\beta\) rationale ganze Zahlen sind, so genügt \((\alpha+\beta)\) einer ganzzahligen Gleichung in \(\mathfrak{R}\) mit dem höchsten Koeffizienten 1, so daß \((\alpha+\beta)\) eine ganze Zahl ist. Die gleiche Überlegung, auf die \(m\cdot n\) Produkte \(\alpha^{(i)}\cdot\beta^{(k)}\) angewandt, zeigt, daß auch \(\alpha\cdot\beta\) eine ganze Zahl ist. Durch Induktion gewinnt man weiter folgenden allgemeinen Satz: \emph{Jede ganze Funktion irgend welcher ganzer Zahlen \(\alpha\), \(\beta\), \(\gamma\), \(\cdots\) mit rationalen ganzen Zahlenkoeffizienten ist wieder eine ganze Zahl.}

Mit Hilfe dieses Satzes stellt man leicht die folgende Tatsache fest: \emph{Jede Wurzel einer algebraischen Gleichung:}
\[\varphi(z)=z^{\nu}+\alpha_1z^{\nu-1}+\alpha_2z^{\nu-2}+\cdots+\alpha_{\nu}=0\tag{3}\] \NFolio{FR3}{6}\emph{mit ganzzahligen Koeffizienten \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_{\nu}\) ist selbst eine ganze Zahl.} Der Körper \((\mathfrak{R},\penalty300  \alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_{\nu})\) sei vom \(n^{\text{ten}}\) Grade. Man bilde die \(n\) konjugierten Funktionen:
\[\begin{aligned} \varphi(z)&=z^{\nu}+\alpha_1z^{\nu-1}+\alpha_2z^{\nu-2}+\cdots+\alpha_{\nu}, \\ \varphi'(z)&=z^{\nu}+\alpha_1'z^{\nu-1}+\alpha_2'z^{\nu-2}+\cdots+\alpha_{\nu}', \\ \varphi''(z)&=z^{\nu}+\alpha_1''z^{\nu-1}+\alpha_2''z^{\nu-2}+\cdots+\alpha_{\nu}'', \\ \hdotsfor{2} \end{aligned}\]
Ihr Produkt ist eine Funktion \(\nu\cdot n^{\text{ten}}\) Grades in \(\mathfrak{R}\), deren Koeffizienten nach dem letzten Satze ganze Zahlen sind. Die Koeffizienten sind also rationale ganze Zahlen, woraus sich die Behauptung ergibt.

\Head{\SecKey{1.1-s4}\HeadMark{1.1-h26}{§ 4. Verallgemeinerung eines Satzes von Gauß}§ 4. Verallgemeinerung eines Satzes von Gauß.}
Eine ganze Zahl \(\alpha\) heißt durch eine gleichfalls ganze Zahl \(\beta\) teilbar, wenn es eine ganze Zahl \(\gamma\) von der Art gibt, daß \(\alpha=\beta\cdot\gamma\) ist. Man sagt, \(\beta\) gehe in \(\alpha\) auf, und nennt \(\beta\) einen „Teiler“ von \(\alpha\). Wir bedürfen der Verallgemeinerung des in \GoV{I}{or-f-FR1-5}{I, 5} ff. aufgestellten Satzes von \Sp{Gauß} auf beliebige ganze algebraische Zahlen. Die beiden Funktionen:
\[\left\{\begin{aligned} \varphi(z)&=\alpha_0z^{\mu}+\alpha_1z^{\mu-1}+\cdots+\alpha_{\mu}, \\ \psi(z)&=\beta_0z^{\nu}+\beta_1z^{\nu-1}+\cdots+\beta_{\nu} \end{aligned}\right.\tag{1}\]
sollen ganzzahlige Koeffizienten haben, von denen die beiden ersten, \(\alpha_0\) und \(\beta_0\), von 0 verschieden sind. Auch das Produkt:
\[f(z)=\varphi(z)\psi(z)=\gamma_0z^n+\gamma_1z^{n-1}+\gamma_2z^{n-2}+\cdots+\gamma_n\tag{2}\]
vom Grade \(n=\mu+\nu\) hat dann ganzzahlige Koeffizienten \(\gamma\), und es gilt \(\gamma_0\neq 0\). Der zu beweisende Satz lautet: \emph{Geht die ganze Zahl \(\delta\) in jeder der Zahlen \(\gamma_0\), \(\gamma_1\), \(\gamma_2\), \(\cdots\), \(\gamma_n\) auf, so ist auch jedes der \((\mu+1)(\nu+1)\) Produkte:}
\[\alpha_i\beta_k,\quad i=0, 1, 2, \cdots, \mu;\quad k=0, 1, 2, \cdots, \nu\tag{3}\]
\emph{durch \(\delta\) teilbar}\Fn{Man vgl. die Abhandlung von \Sp{Dedekind} „Über einen arithmetischen Satz von \Sp{Gauß}“, Mitteil. d. math. Ges. zu Prag von 1892.}.

Es soll zunächst gezeigt werden, daß die \((\nu+1)\) Produkte:
\[\alpha_0\beta_0,\quad \alpha_0\beta_1,\quad \alpha_0\beta_2,\quad \cdots,\quad \alpha_0\beta_{\nu}\tag{4}\]
durch \(\delta\) teilbar sind. Von \(\alpha_0\beta_0=\gamma_0\) trifft dies schon nach der Voraussetzung zu. Die \(\nu\) Wurzeln der Gleichung:
\[\alpha_0\psi(z)=\gamma_0z^{\nu}+\alpha_0\beta_1z^{\nu-1}+\alpha_0\beta_2z^{\nu-2}+\cdots+\alpha_0\beta_{\nu}=0\tag{5}\]
sollen \(z_1\), \(z_2\), \(\cdots\), \(z_{\nu}\) heißen. Dann gilt:
\[(-1)^k\frac{\alpha_0\beta_k}{\gamma_0}=s_k(z_1, z_2, \cdots, z_{\nu}),\tag{6}\]
wo rechts die \(k^{\text{te}}\) symmetrische Grundfunktion der \(z_1\), \(z_2\), \(\cdots\), \(z_{\nu}\) gemeint ist (vgl. \GoV{I}{or-f-FR1-100}{I, 100}). Irgend eine dieser \(\nu\) Grundfunktionen heiße jetzt kurz \(s\). \NFolio{FR3}{7}Sie bleibt als Funktion der \(n\) Wurzeln \(z_1\), \(\cdots\), \(z_{\nu}\), \(z_{\nu+1}\), \(\cdots\), \(z_n\) der Gleichung \(f(z)=0\) unverändert bei allen Permutationen der Wurzeln, die die \(\nu\) Wurzeln \(z_1\), \(z_2\), \(\cdots\), \(z_{\nu}\) nur unter sich permutieren und ebenfalls die \(\mu\) Wurzeln \(z_{\nu+1}\), \(\cdots\), \(z_n\). Diese Permutationen bilden einen Teiler der Ordnung \(\nu!\cdot(n-\nu)!\) und also des Index:
\[t=\frac{n!}{\nu!(n-\nu)!}=\binom{n}{\nu}\]
in der symmetrischen Gruppe \(\mathfrak{G}_{n!}\) der \(n\) Wurzeln \(z_1\), \(z_2\), \(\cdots\), \(z_n\). Nach \GoV{I}{or-f-FR1-378}{I, 378} ff. befriedigt demnach \(s\) eine Gleichung des Grades \(t\):
\[\EqKey{or-eq-28-7}s^t+\varepsilon_1s^{t-1}+\varepsilon_2s^{t-2}+\cdots+\varepsilon_t=0,\tag{7}\]
wo \(-\varepsilon_1\), \(\varepsilon_2\), \(-\varepsilon_3\), \(\varepsilon_4\), \(\cdots\) die symmetrischen Grundfunktionen der \(t\) Ausdrücke sind, in welche \(s(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_{\nu})\) durch die gesamten Permutationen der \(\mathfrak{G}_{n!}\) übergeht. Man wende nun den Hauptsatz über symmetrische Funktionen (vgl. \GoV{I}{or-f-FR1-107}{I, 107}) an und beachte, daß \(s\) und die übrigen Wurzeln von \Go{or-eq-28-7}{(7)} im einzelnen \(z\) höchstens vom Grade 1 sind. Es ist demnach \(\varepsilon_i\) eine ganze und rational-ganzzahlige symmetrische Funktion der \(z_1\), \(z_2\), \(\cdots\), \(z_n\), die im einzelnen \(z\) auf den Grad \(i\) ansteigt. Der genannte Hauptsatz zeigt, daß \(\varepsilon_i\) eine ganze und rational-ganzzahlige Funktion der symmetrischen Grundfunktionen der \(z_1\), \(z_2\), \(\cdots\), \(z_n\) und also der \(\frac{\gamma_1}{\gamma_0}\), \(\frac{\gamma_2}{\gamma_0}\), \(\cdots\), \(\frac{\gamma_n}{\gamma_0}\) ist, und zwar vom Grade \(i\) in diesen Argumenten.

In der mit \(\gamma_0^t\) multiplizierten Gleichung \Go{or-eq-28-7}{(7)}, die wir in der Gestalt:
\[(\gamma_0s)^t+(\gamma_0\varepsilon_1)(\gamma_0s)^{t-1}+(\gamma_0^2\varepsilon_2)(\gamma_0s)^{t-2}+\cdots+(\gamma_0^t\varepsilon_t)=0\tag{8}\]
als Gleichung \(t^{\text{ten}}\) Grades für \(\gamma_0s\) schreiben können, ist hiermit der Koeffizient \(\gamma_0^i\varepsilon_i\) eine ganze und rational-ganzzahlige homogene Funktion \(i^{\text{ten}}\) Grades der \(\gamma_0\), \(\gamma_1\), \(\gamma_2\), \(\cdots\), \(\gamma_n\). Der Voraussetzung zufolge ist somit der Koeffizient \(\gamma_0^i\varepsilon_i\) eine durch \(\delta^i\) teilbare Zahl. Die Gleichung:
\[\left(\frac{\gamma_0s}{\delta}\right)^t+\left(\frac{\gamma_0\varepsilon_1}{\delta}\right)\left(\frac{\gamma_0s}{\delta}\right)^{t-1}+\left(\frac{\gamma_0^2\varepsilon_2}{\delta^2}\right)\left(\frac{\gamma_0s}{\delta}\right)^{t-2}+\cdots+\left(\frac{\gamma_0^t\varepsilon_t}{\delta^t}\right)=0\tag{9}\]
des Grades \(t\) mit den Wurzeln \(\gamma_0s\cdot\delta^{-1}\) hat also ganzzahlige Koeffizienten, so daß nach dem letzten Satze von \Go{or-1.1-s3}{§ 3} die Wurzel \(\gamma_0s\cdot\delta^{-1}\) eine ganze Zahl und \(\gamma_0s\) eine durch \(\delta\) teilbare ganze Zahl ist. Schreiben wir genauer \(s_k\) statt \(s\), so folgt, daß:
\[(-1)^k\gamma_0s_k=\alpha_0\beta_k\]
eine durch \(\delta\) teilbare ganze Zahl ist, womit unsere erste Behauptung eingelöst ist.

Man kann jetzt in folgender Art induktiv weitergehen: Auch das Produkt von:
\[\varphi(z)-\alpha_0z^{\mu}=\alpha_1z^{\mu-1}+\alpha_2z^{\mu-2}+\cdots+\alpha_{\mu}\]
und \(\psi(z)\), d. h. die Funktion:
\[\left(\varphi(z)-\alpha_0z^{\mu}\right)\psi(z)=f(z)-z^{\mu}(\alpha_0\beta_0z^{\nu}+\alpha_0\beta_1z^{\nu-1}+\cdots+\alpha_0\beta_{\nu})\]
hat nach dem schon bewiesenen Teile unseres Satzes lauter durch \(\delta\) teilbare ganze Zahlen zu Koeffizienten. Ist \(\alpha_1\neq 0\), so findet man durch \NFolio{FR3}{8}Wiederholung der bisherigen Überlegung, daß \(\alpha_1\beta_0\), \(\alpha_1\beta_1\), \(\alpha_1\beta_2\), \(\cdots\), \(\alpha_1\beta_{\nu}\) durch \(\delta\) teilbare ganze Zahlen sind. Ist \(\alpha_1=0\), so ist dies selbstverständlich. Im letzteren Falle geht man sogleich zur Betrachtung von \(\alpha_2\beta_0\), \(\alpha_2\beta_1\), \(\alpha_2\beta_2\), \(\cdots\), \(\alpha_2\beta_{\nu}\) und gelangt in einleuchtender Art zum Abschluß des Beweises.

\Head{\SecKey{1.1-s5}\HeadMark{1.1-h31}{§ 5. Spur, Norm, Differente und Diskriminante einer Zahl}§ 5. Spur, Norm, Differente und Diskriminante einer Zahl.}
Es seien \(\mathfrak{K}\), \(\mathfrak{K}'\), \(\mathfrak{K}''\), \(\cdots\), \(\mathfrak{K}^{(n-1)}\) \(n\) konjugierte algebraische Zahlkörper \(n^{\text{ten}}\) Grades. Ein System konjugierter Zahlen dieser Körper sei \(\alpha\), \(\alpha'\), \(\alpha''\), \(\cdots\), \(\alpha^{(n-1)}\). Unter der „Spur“ \(S(\alpha)\) der Zahl \(\alpha\) versteht man die Summe der \(n\) konjugierten Zahlen:
\[S(\alpha)=\alpha+\alpha'+\alpha''+\cdots+\alpha^{(n-1)}.\tag{1}\]
Die Spur einer algebraischen Zahl ist eine rationale Zahl und insbesondere eine rationale ganze Zahl, wenn \(\alpha\) ganz ist. Es gilt die Regel:
\[S(\alpha\pm\beta)=S(\alpha)\pm S(\beta)\tag{2}\]
für irgend zwei Zahlen \(\alpha\), \(\beta\) aus \(\mathfrak{K}\), da mit \((\alpha\pm\beta)\) die Zahlen \((\alpha'\pm\beta')\) \((\alpha''+\beta''\Sic{1})\), \(\cdots\) konjugiert sind.

Unter der „Norm“ \(N(\alpha)\) der Zahl \(\alpha\) versteht man das Produkt der \(n\) konjugierten Zahlen:
\[N(\alpha)=\alpha\cdot\alpha'\cdot\alpha''\cdots\alpha^{(n-1)}.\tag{3}\]
Die Norm einer von 0 verschiedenen Zahl \(\alpha\) ist eine nicht-verschwindende rationale Zahl und insbesondere eine von 0 verschiedene ganze Zahl, wenn \(\alpha\) ganz ist. Für zwei Zahlen \(\alpha\), \(\beta\) aus \(\mathfrak{K}\) gilt die Regel:
\[\EqKey{or-eq-33-4}N(\alpha\cdot\beta)=N(\alpha)\cdot N(\beta),\tag{4}\]
da mit \(\alpha\beta\) die Zahlen \(\alpha'\beta'\), \(\alpha''\beta''\), \(\cdots\) konjugiert sind. Es ist einleuchtend, daß konjugierte Zahlen gleiche Spuren und ebenfalls gleiche Normen haben.

Als „Differente“ \(d(\alpha)\) einer Zahl \(\alpha\) aus \(\mathfrak{K}\) bezeichnet man das Produkt der \((n-1)\) Faktoren:
\[d(\alpha)=(\alpha-\alpha')(\alpha-\alpha'')(\alpha-\alpha''')\cdots(\alpha-\alpha^{(n-1)}),\tag{5}\]
die die Differenzen der Zahl \(\alpha\) und der \((n-1)\) mit \(\alpha\) konjugierten Zahlen \(\alpha'\), \(\alpha''\), \(\cdots\), \(\alpha^{(n-1)}\) sind. Ist \(\alpha\) die Wurzel der Gleichung in \(\mathfrak{R}\):
\[\EqKey{or-eq-34-6}f(z)=z^n+a_1z^{n-1}+a_2z^{n-2}+\cdots+a_n=0,\tag{6}\]
so gilt für die Differente:
\[\EqKey{or-eq-34-7}d(\alpha)=f'(\alpha),\tag{7}\]
so daß die Differente \(d(\alpha)\) eine Zahl aus \(\mathfrak{K}\) ist und insbesondere eine ganze Zahl, falls \(\alpha\) ganz ist. Die Differente ist stets und nur dann von 0 verschieden, wenn \(\alpha\) eine primitive Zahl des Körpers \(\mathfrak{K}\) ist. Die Differenten der \(n\) konjugierten Zahlen \(\alpha\), \(\alpha'\), \(\alpha''\), \(\cdots\), \(\alpha^{(n-1)}\) stellen wieder \(n\) konjugierte Zahlen \(d(\alpha)\), \(d(\alpha')\), \(d(\alpha'')\), \(\cdots\), \(d(\alpha^{(n-1)})\) dar.

\NFolio{FR3}{9}Das Quadrat der \(n\)-reihigen Determinante:
\[\begin{vmatrix} 1, & \alpha, & \alpha^2, & \cdots, & \alpha^{n-1} \\ 1, & \alpha', & \alpha'^2, & \cdots, & \alpha'^{n-1} \\ \hdotsfor{5} \\ 1, & \alpha^{(n-1)}, & \alpha^{(n-1)2}, & \cdots, & \alpha^{(n-1)n-1} \end{vmatrix}\tag{8}\]
und damit des Differenzenproduktes der \(n\) konjugierten Zahlen \(\alpha\), \(\alpha'\), \(\alpha''\), \(\cdots\) ist die Diskriminante der Gleichung \Go{or-eq-34-6}{(6)}. Sie heißt die „Diskriminante“ der algebraischen Zahl \(\alpha\) und wird durch \(D(\alpha)\) bezeichnet:
\[D(\alpha)=\prod_{i<k}(\alpha^{(i)}-\alpha^{(k)})^2,\quad i, k=0, 1, 2, \cdots, (n-1)\FnM{or1}.\tag{9}\]\FnT{or1}{\(\alpha^{(0)}\) ist natürlich die Zahl \(\alpha\).}
Zufolge \GoV{I}{or-eq-337-15}{(15)} in \GoV{I}{or-f-FR1-111}{I, 111} gilt für \(D(\alpha)\) die folgende Darstellung in den Differenten der Zahlen \(\alpha\), \(\alpha'\), \(\alpha''\), \(\cdots\), \(\alpha^{(n-1)}\):
\[D(\alpha)=(-1)^{1/2\,n(n-1)}d(\alpha)d(\alpha')d(\alpha'')\cdots d(\alpha^{(n-1)}).\tag{10}\]
Diese Gleichung kann mittels der Norm auch so geschrieben werden:
\[\EqKey{or-eq-35-11}D(\alpha)=(-1)^{1/2\,n(n-1)}N\left(d(\alpha)\right).\tag{11}\]
Die Diskriminante \(D(\alpha)\) ist eine rationale Zahl und insbesondere eine ganze Zahl, wenn \(\alpha\) ganz ist. Konjugierte Zahlen haben gleiche Diskriminanten. Die Diskriminante \(D(\alpha)\) verschwindet stets und nur dann, wenn \(\alpha\) eine imprimitive Zahl ist.

\Head{\SecKey{1.1-s6}\HeadMark{1.1-h36}{§ 6. Systeme linear-unabhängiger Zahlen von K}§ 6. Systeme linear-unabhängiger Zahlen von \(\mathfrak{K}\).}
Es seien \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) irgendwelche \(n\) Zahlen des Körpers \(n^{\text{ten}}\) Grades \(\mathfrak{K}\), und die mit \(\alpha_k\) konjugierten Zahlen mögen wieder \(\alpha_k\), \(\alpha_k'\), \(\alpha_k''\), \(\cdots\), \(\alpha_k^{(n-1)}\) heißen. Das Quadrat der \(n\)-reihigen Determinante:
\[\EqKey{or-eq-37-1}\begin{vmatrix} \alpha_1, & \alpha_2, & \cdots, & \alpha_n \\ \alpha_1', & \alpha_2', & \cdots, & \alpha_n' \\ \hdotsfor{4} \\ \alpha_1^{(n-1)}, & \alpha_2^{(n-1)}, & \cdots, & \alpha_n^{(n-1)} \end{vmatrix}\tag{1}\]
heißt die „Diskriminante“ des Systems \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) und wird durch \(D(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_n)\) bezeichnet. Die Diskriminante einer einzelnen Zahl im Sinne von \Go{or-1.1-s5}{§ 5} kann auch als Diskriminante \(D(1,\penalty300  \alpha,\penalty300  \alpha^2,\penalty300  \cdots,\penalty300  \alpha^{n-1})\) des Systems \(1\), \(\alpha\), \(\alpha^2\), \(\cdots\), \(\alpha^{n-1}\) erklärt werden.

Das System \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) heißt „in \(\mathfrak{R}\) linear-abhängig“, falls es \(n\) nicht durchweg verschwindende rationale Zahlen \(b_1\), \(b_2\), \(\cdots\), \(b_n\) gibt, für die:
\[\EqKey{or-eq-38-2}b_1\alpha_1+b_2\alpha_2+\cdots+b_n\alpha_n=0\tag{2}\]
eine zutreffende Gleichung ist; gibt es aber solche Zahlen \(b_1\), \(b_2\), \(\cdots\), \(b_n\) nicht, so heißen die Zahlen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) „in \(\mathfrak{R}\) linear-unabhängig“. Da aus \Go{or-eq-38-2}{(2)} die weiteren \((n-1)\) Gleichungen:
\[\begin{gathered} b_1\alpha_1'+b_2\alpha_2'+\cdots+b_n\alpha_n'=0, \\ \cdots\cdots\cdots, \\ b_1\alpha_1^{(n-1)}+b_2\alpha_2^{(n-1)}+\cdots+b_n\alpha_n^{(n-1)}=0 \end{gathered}\] \NFolio{FR3}{10}folgen, so ergibt sich aus \GoV{I}{or-f-FR1-70}{I, 70} ff. der Satz: \emph{Bilden die \(n\) Zahlen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) ein in \(\mathfrak{R}\) linear-abhängiges System, so verschwindet die Diskriminante \(D(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_n)\).}

Dieser Satz ist umkehrbar. Wir verstehen unter \(\alpha\) eine primitive Zahl von \(\mathfrak{K}\), in der die Zahlen des vorgelegten Systems sich in den Gestalten:
\[\EqKey{or-eq-39-3}\left\{\begin{aligned} \alpha_1&=c_{11}+c_{12}\alpha+c_{13}\alpha^2+\cdots+c_{1n}\alpha^{n-1}, \\ \alpha_2&=c_{21}+c_{22}\alpha+c_{23}\alpha^2+\cdots+c_{2n}\alpha^{n-1}, \\ \hdotsfor{2} \\ \alpha_n&=c_{n1}+c_{n2}\alpha+c_{n3}\alpha^2+\cdots+c_{nn}\alpha^{n-1} \end{aligned}\right.\tag{3}\]
mit Hilfe rationaler \(c_{ik}\) darstellen. Reihen wir die \((n-1)\) mit \Go{or-eq-39-3}{(3)} konjugierten Gleichungssysteme an, so ergibt sich aus dem Multiplikationsgesetz der Determinanten (vgl. \GoV{I}{or-f-FR1-61}{I, 61} ff.) die Gleichung:
\[\EqKey{or-eq-39-4}D(\alpha_1, \alpha_2, \cdots, \alpha_n)=|c_{ik}|^2\cdot D(\alpha),\tag{4}\]
wo \(|c_{ik}|\) die Determinante der \(n^2\) rationalen Zahlen \(c_{ik}\) ist. Da \(D(\alpha)\) eine von 0 verschiedene rationale Zahl ist, so gewinnt man den Satz: \emph{Die Diskriminante eines Systems von \(n\) Zahlen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) des Körpers \(\mathfrak{K}\) ist eine rationale Zahl, die, falls sie nicht verschwindet, mit der von 0 verschiedenen rationalen Zahl \(D(\alpha)\) gleiches Vorzeichen hat.}

Zufolge \Go{or-eq-39-4}{(4)} verschwindet \(D(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_n)\) nur dann, wenn \(|c_{ik}|=0\) ist. Trifft dies zu, so sind die \(n\) Systeme:
\[c_{i1}, c_{i2}, c_{i3}, \cdots, c_{in},\quad i=1, 2, \cdots, n.\tag{5}\]
zu je \(n\) Zahlen im Sinne von \GoV{I}{or-f-FR1-69}{I, 69} linear-abhängig. Dann gibt es ein System von \(n\) nicht durchweg verschwindenden Zahlen \(b_1\), \(b_2\), \(\cdots\), \(b_n\) der Art, daß die \(n\) Gleichungen:
\[\EqKey{or-eq-40-6}b_1c_{1k}+b_2c_{2k}+\cdots+b_nc_{nk}=0\quad k=1, 2, \cdots, n\tag{6}\]
zutreffen. Da sich die \(b\) aus Minoren der Determinante \(|c_{ik}|\) berechnen lassen, so sind sie rationale Zahlen. Für diese \(b\) folgt aus \Go{or-eq-40-6}{(6)} und \Go{or-eq-39-3}{(3)}:
\[b_1\alpha_1+b_2\alpha_2+\cdots+b_n\alpha_n=0,\]
so daß das System \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) in \(\mathfrak{R}\) linear-abhängig ist. Das Ergebnis kann auch so ausgedrückt werden: \emph{Ein System von \(n\) Zahlen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) aus \(\mathfrak{K}\) ist stets und nur dann in \(\mathfrak{R}\) linear-unabhängig, wenn die Diskriminante \(D(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_n)\) nicht verschwindet.}

Es ist klar, daß die Potenzen \(1\), \(\alpha\), \(\alpha^2\), \(\cdots\), \(\alpha^{n-1}\) einer primitiven Zahl \(\alpha\) ein in \(\mathfrak{R}\) linear-unabhängiges System bilden. Liefern die Gleichungen \Go{or-eq-39-3}{(3)} irgend ein linear-unabhängiges System \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) aus \(\mathfrak{K}\), so sind die Gleichungen \Go{or-eq-39-3}{(3)}, da \(|c_{ik}|\neq 0\) ist, nach \(1\), \(\alpha\), \(\alpha^2\), \(\cdots\), \(\alpha^{n-1}\) auflösbar und liefern für diese \(n\) Potenzen von \(\alpha\) lineare homogene Ausdrücke in den \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) mit rationalen Koeffizienten. Tragen wir diese Ausdrücke in die Darstellungen \Go{or-eq-17-2}{(2)} \Go{or-f-FR3-3}{S. 3} aller Zahlen von \(\mathfrak{K}\) in der primitiven Zahl \(\alpha\) ein, so gelangen wir zu folgendem wichtigen Satze: \emph{Hat das System der \(n\) Zahlen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) aus \(\mathfrak{K}\) nicht-verschwindende} \NFolio{FR3}{11}\emph{Diskriminante, so ist jede Zahl \(\alpha\) aus \(\mathfrak{K}\) in den \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) auf eine und nur eine Art mittels rationaler Zahlen \(c_1\), \(c_2\), \(\cdots\), \(c_n\) in der Gestalt:}
\[\alpha=c_1\alpha_1+c_2\alpha_2+\cdots\Sic{2} c_n\alpha_n\tag{7}\]
\emph{darstellbar.} Die eindeutige Bestimmtheit dieser Darstellung ergibt sich aus dem Umstande, daß die \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) ein in \(\mathfrak{R}\) linear-unabhängiges System bilden.

Wir fügen noch eine bemerkenswerte Darstellung der Diskriminante \(D(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_n)\) als Determinante von \(n^2\) rationalen Zahlen an. Multipliziert man die Determinante \Go{or-eq-37-1}{(1)} mit sich selbst nach dem in \GoV{I}{or-f-FR1-63}{I, 63} unter (8) an zweiter Stelle angegebenen Gesetz, so gelangt man zu folgender Darstellung der fraglichen Diskriminante:
\[\EqKey{or-eq-42-8}D(\alpha_1, \alpha_2, \cdots, \alpha_n)=\begin{vmatrix} S(\alpha_1\alpha_1), & S(\alpha_1\alpha_2), & S(\alpha_1\alpha_3), & \cdots, & S(\alpha_1\alpha_n) \\ S(\alpha_2\alpha_1), & S(\alpha_2\alpha_2), & S(\alpha_2\alpha_3), & \cdots, & S(\alpha_2\alpha_n) \\ \hdotsfor{5} \\ S(\alpha_n\alpha_1), & S(\alpha_n\alpha_2), & S(\alpha_n\alpha_3), & \cdots, & S(\alpha_n\alpha_n) \end{vmatrix}\tag{8}\]
durch die Spuren der Produkte der Zahlen \(\alpha\) zu zweien.

\Head{\SecKey{1.1-s7}\HeadMark{1.1-h43}{§ 7. Basis und Grundzahl eines Körpers K}§ 7. Basis und Grundzahl eines Körpers \(\mathfrak{K}\).}
Bilden die Zahlen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) von \(\mathfrak{K}\) ein in \(\mathfrak{R}\) linear-unabhängiges System, so gilt dasselbe von \(c_1\alpha_1\), \(c_2\alpha_2\), \(\cdots\), \(c_n\alpha_n\), wo die \(c\) irgendwelche rationale Zahlen sind. Man kann die \(c\) als ganze rationale Zahlen so wählen, daß die \(c_1\alpha_1\), \(c_2\alpha_2\), \(\cdots\), \(c_n\alpha_n\) ganze Zahlen werden (vgl. \Go{or-f-FR3-5}{S. 5}). Wir denken demnach sogleich das System \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) aus ganzen Zahlen zusammengesetzt. Alle diese Systeme haben als Diskriminanten \(D\) nicht-verschwindende, rationale ganze Zahlen von einem und demselben, nur vom Körper \(\mathfrak{K}\) abhängenden Vorzeichen. Unter diesen beim Körper \(\mathfrak{K}\) als Diskriminanten auftretenden rationalen ganzen Zahlen \(D\) gibt es eine absolut kleinste, die man als „Diskriminante“ oder „Grundzahl“ \(\mathbf{D}\) des Körpers \(\mathfrak{K}\) bezeichnet.

Ein in \(\mathfrak{R}\) linear-unabhängiges System ganzer Zahlen \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) mit absolut kleinster Diskriminante, das also die Grundzahl \(\mathbf{D}\) von \(\mathfrak{K}\) zur Diskriminante hat, wird eine „Basis“ des Körpers genannt. Im Ausdruck:
\[e_1\beta_1+e_2\beta_2+\cdots+e_n\beta_n\]
mit rationalen ganzen \(e_1\), \(e_2\), \(\cdots\), \(e_n\) hat man stets eine ganze Zahl von \(\mathfrak{K}\). Umgekehrt besteht der grundlegende Satz: \emph{Jede ganze Zahl \(\alpha\) von \(\mathfrak{K}\) ist auf eine und nur eine Art mittels einer Basis \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) in der Gestalt:}
\[\EqKey{or-eq-45-1}\alpha=e_1\beta_1+e_2\beta_2+\cdots+e_n\beta_n\tag{1}\]
\emph{mit „ganzen“ rationalen Zahlen \(e\) darstellbar.} Der Beweis wird indirekt geführt. Wir nehmen an, es gäbe in \(\mathfrak{K}\) eine ganze Zahl \(\alpha\), die in der Basis mit rationalen, nicht durchweg ganzen Zahlen darstellbar ist. Die rationalen Koeffizienten mögen den Hauptnenner \(h\) haben, der dann durch \NFolio{FR3}{12}mindestens eine (von 1 verschiedene) rationale Primzahl \(p\) teilbar ist und gleich \(ap\) sei. Die ganze Zahl \(a\alpha\) gestattet die Darstellung:
\[a\alpha=\frac{1}{p}(e_1\beta_1+e_2\beta_2+\cdots+e_n\beta_n),\]
wo die \(e\) rationale ganze Zahlen bedeuten, die nicht alle durch \(p\) teilbar sind. Wir denken die \(\beta\) so angeordnet, daß \(e_1\) teilerfremd gegen \(p\) ist. Dann gibt es eine rationale ganze Zahl \(b\), die die Kongruenz \(be_1\equiv 1 \pmod{p}\) befriedigt. Schreibt man \(be_1=ep+1\), so ist \(e\) rational und ganz. Man hat also auch in:
\[\beta_1'=ab\alpha-e\beta_1=\frac{1}{p}\beta_1+c_2\beta_2+\cdots+c_n\beta_n,\quad c_k=\frac{be_k}{p}\tag{2}\]
eine \emph{ganze} Zahl aus \(\mathfrak{K}\). Aus einfachen Determinantensätzen (vgl. \GoV{I}{or-f-FR1-54}{I, 54} ff.) ergibt sich jetzt:
\[D(\beta_1', \beta_2, \beta_3, \cdots, \beta_n)=\frac{1}{p^2}D(\beta_1, \beta_2, \beta_3, \cdots, \beta_n).\tag{3}\]
Hier liegt ein Widerspruch vor; denn die Basis \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) ist ein in \(\mathfrak{R}\) linear-unabhängiges System ganzer Zahlen mit absolut kleinster Diskriminante, so daß das System \(\beta_1'\), \(\beta_2\), \(\beta_3\), \(\cdots\), \(\beta_n\) nicht existieren kann. Die Behauptung ist damit eingelöst.

Leicht beweisbar sind folgende Sätze: \emph{Aus einer ersten Basis \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) gelangt man stets wieder zu einer Basis des Körpers \(\mathfrak{K}\) durch die Substitution:}
\[\EqKey{or-eq-46-4}\beta_i'=e_{i1}\beta_1+e_{i2}\beta_2+\cdots+e_{in}\beta_n,\quad i=1, 2, \cdots, n,\tag{4}\]
\emph{falls die \(e\) ganze rationale Zahlen der Determinante \(+1\) oder \(-1\) sind, \(|e_{ik}|=\pm 1\); und man erhält auf diese Weise auch jede Basis von \(\mathfrak{K}\). Ein System von ganzen Zahlen \(\beta_1'\), \(\beta_2'\), \(\cdots\), \(\beta_n'\) aus \(\mathfrak{K}\) ist jedenfalls dann eine Basis dieses Körpers, wenn die Diskriminante dieses Systems eine von quadratischen Teilern freie rationale ganze Zahl ist.} Es gilt nämlich, wenn wir die \(\beta_1'\), \(\beta_2'\), \(\cdots\), \(\beta_n'\) mittels der Basis \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) durch die Gleichungen \Go{or-eq-46-4}{(4)} darstellen, die Gleichung:
\[D(\beta_1', \beta_2', \cdots, \beta_n')=|e_{ik}|^2D(\beta_1, \beta_2, \cdots, \beta_n).\]

\Head{\SecKey{1.1-s8}\HeadMark{1.1-h47}{§ 8. Teilbarkeit der ganzen Zahlen eines Körpers}§ 8. Teilbarkeit der ganzen Zahlen eines Körpers.}
Eine ganze Zahl \(\eta\) des Körpers \(\mathfrak{K}\), deren reziproker Wert \(\eta'=\eta^{-1}\) gleichfalls eine ganze Zahl ist, heißt eine „Einheit“ des Körpers. Aus \(1=\eta\cdot\eta'\) ergibt sich nach \Go{or-eq-33-4}{(4)} \Go{or-f-FR3-8}{S. 8}:
\[1=N(\eta\cdot\eta')=N(\eta)\cdot N(\eta').\]
Da die beiden hier rechts stehenden Faktoren rational und ganz sind, so gilt:
\[\EqKey{or-eq-48-1}N(\eta)=N(\eta')=\pm 1.\tag{1}\]
Gilt andererseits für eine ganze Zahl \(\eta\) aus \(\mathfrak{K}\) die Gleichung \Go{or-eq-48-1}{(1)}, so genügt die Zahl \(\eta\) einer Gleichung mit rationalen ganzen Koeffizienten \(a\):
\[z^n+a_1z^{n-1}+a_2z^{n-2}+\cdots+a_{n-1}z\pm 1=0.\] \NFolio{FR3}{13}Also ist auch \(\eta'=\eta^{-1}\) eine ganze Zahl. \emph{Die Einheiten von \(\mathfrak{K}\) sind somit diejenigen ganzen Zahlen dieses Körpers, die die Norm \(+1\) oder \(-1\) haben.} Ist \(\alpha\) irgend eine ganze Zahl aus \(\mathfrak{K}\), und ist \(\eta\) eine Einheit dieses Körpers, so heißen die Zahlen \(\alpha\) und \(\eta\alpha\) „assoziiert“. Im rationalen Körper \(\mathfrak{R}\) gibt es nur die beiden Einheiten \(+1\) und \(-1\); hier sind die ganzen Zahlen immer zu Paaren \(+a\) und \(-a\) assoziiert.

Von zwei ganzen Zahlen \(\alpha\) und \(\beta\) aus \(\mathfrak{K}\) ist die erste durch die zweite teilbar, wenn es eine ganze Zahl \(\gamma\) derart gibt, daß \(\alpha=\beta\cdot\gamma\) ist. Die Zahl \(\beta\) heißt ein „Teiler“ von \(\alpha\), und man sagt, \(\beta\) gehe in \(\alpha\) auf. Aus \(\alpha=\eta'\cdot(\eta\alpha)\) geht hervor, daß in einer ganzen Zahl \(\alpha\) jede Einheit von \(\mathfrak{K}\) und auch jede mit \(\alpha\) assoziierte Zahl aufgeht. \emph{Ist von zwei ganzen Zahlen \(\alpha\), \(\beta\) aus \(\mathfrak{K}\) jede durch die andere teilbar, so sind diese Zahlen assoziiert.} Aus \(\alpha=\beta\cdot\gamma\) und \(\beta=\alpha\cdot\delta\) mit ganzzahligen \(\gamma\), \(\delta\) folgt nämlich \(\gamma\cdot\delta=1\), so daß \(\gamma\) und \(\delta\) Einheiten sind.

Man wird eine ganze Zahl \(\alpha\) aus \(\mathfrak{K}\) „unzerlegbar“ nennen, wenn sie nur die Einheiten \(\eta\) und die mit \(\alpha\) assoziierten Zahlen \(\eta\alpha\) als Teiler enthält. Im rationalen Körper \(\mathfrak{R}\) werden die unzerlegbaren Zahlen von den gesamten Primzahlen \(p\) gebildet. Von diesen rationalen Primzahlen gilt der Grundsatz: Ist das Produkt \(a\cdot b\) zweier ganzer Zahlen \(a\), \(b\) durch die Primzahl \(p\) teilbar, so ist mindestens einer der Faktoren durch \(p\) teilbar. Diese Eigenschaft begründet den Primzahlcharakter von \(p\), und aus ihr ergibt sich die Grundtatsache, daß jede rationale ganze Zahl im wesentlichen\Fn{Das heißt abgesehen davon, daß jeder unzerlegbare Faktor \(p\) durch seinen assoziierten \(-p\) ersetzt werden kann, und natürlich auch abgesehen von der Reihenfolge der Faktoren.} nur auf eine einzige Art in ein Produkt von unzerlegbaren ganzen Zahlen zerlegt werden kann. Dieser Satz ist grundlegend für den Aufbau der Arithmetik des rationalen Körpers.

Es war nun eine der folgenreichsten Entdeckungen im Gebiete der Arithmetik, daß in höheren Zahlkörpern \(\mathfrak{K}\) die unzerlegbaren ganzen Zahlen keineswegs stets den genannten Primzahlcharakter besitzen. Ein Satz von der im wesentlichen \emph{eindeutigen} Zerlegbarkeit einer ganzen Zahl eines solchen Körpers \(\mathfrak{K}\) in ein Produkt unzerlegbarer ganzer Zahlen besteht keineswegs mehr immer, womit eine der wichtigsten Stützen für die rationale Arithmetik bei jenen Körpern \(\mathfrak{K}\) verloren ging.

Diese Sachlage ist durch ein Beispiel verständlich zu machen. Wir adjungieren die der Gleichung \(z^2+5=0\) genügende ganze algebraische Zahl \(i\sqrt{5}\) zum rationalen Körper und legen also den Körper zweiten Grades \(\mathfrak{K}=(\mathfrak{R}, i\sqrt{5})\) vor. Es handelt sich um einen \Sp{Galois}schen Körper, da der mit \(\mathfrak{K}\) konjungierte\Sic{3} Körper \((\mathfrak{R}, -i\sqrt{5})\) mit \(\mathfrak{K}\) gleich ist. Die Zahlen von \(\mathfrak{K}\) haben die Gestalt \(a+bi\sqrt{5}\), wo \(a\) und \(b\) rationale Zahlen sind. Man hat insbesondere stets und nur dann eine ganze Zahl, wenn:
\[S(a+bi\sqrt{5})=2a,\quad N(a+bi\sqrt{5})=a^2+5b^2\tag{2}\]
ganze Zahlen sind. Ist \(a\) ganzzahlig, so muß auch \(b\) ganzzahlig sein. Ist \(a\) ein Bruch mit dem Nenner 2, so müßte auch \(b\) ein solcher sein; dann \NFolio{FR3}{14}aber wäre auch \(N(a+bi\sqrt{5})\) ein Bruch des Nenners 2, was auszuschließen ist. Hiernach haben wir nur dann eine ganze Zahl \((a+bi\sqrt{5})\), wenn \(a\) und \(b\) rationale ganze Zahlen sind. In \(1\), \(i\sqrt{5}\) haben wir eine Basis des vorgelegten Körpers, der die Grundzahl \(\mathbf{D}=-20\) besitzt.

Die dem Körper \(\mathfrak{K}\) angehörende Zahl 21 gestattet nun die beiden Zerlegungen:
\[\EqKey{or-eq-53-3}21=3\cdot 7,\quad 21=(1+2i\sqrt{5})(1-2i\sqrt{5})\tag{3}\]
in ganzzahlige Faktoren, die sich leicht als unzerlegbare ganze Zahlen von \(\mathfrak{K}\) erweisen. Gäbe es nämlich eine Zerlegung \(3=\beta\cdot\gamma\), wo weder \(N(\beta)\) noch \(N(\gamma)\) gleich 1 ist\Fn{Die Normen der Zahlen von \(\mathfrak{K}\) sind durchweg positiv.}, so würde sich aus:
\[9=N(3)=N(\beta)N(\gamma)\]
notwendig \(N(\beta)=3\) und \(N(\gamma)=3\) ergeben. Für die Normen der ganzen Zahlen von \(\mathfrak{K}\) gilt aber:
\[N(a+bi\sqrt{5})=a^2+5b^2\not\equiv 3 \pmod{4}.\]
Es gibt also in \(\mathfrak{K}\) keine ganze Zahl \(\beta\) der Norm 3. Dieselbe Überlegung zeigt die Unzerlegbarkeit der übrigen unter \Go{or-eq-53-3}{(3)} auftretenden Faktoren. Im Körper \(\mathfrak{K}\) hat die unzerlegbare Zahl 3 nicht mehr den Primzahlcharakter; sie geht in keiner der beiden Zahlen \((1\pm 2i\sqrt{5})\), wohl aber in ihrem Produkte auf\Fn{Man beachte wohl, daß die Darlegungen des Textes die Beschränkung auf \emph{rationale} Operationen mit den Zahlen des Körpers \(\mathfrak{K}\) als wesentliche Voraussetzung haben. Läßt man beliebige ganze Zahlen zu, so ist jede ganze Zahl unbeschränkt zerlegbar; denn es ist schon jede Wurzel einer ganzen Zahl wieder eine ganze Zahl. Für die weiteren Ausführungen merken wir die Zerlegung der Zahl 21 in das Produkt der vier ganzzahligen Faktoren an: \[\sqrt{2+i\sqrt{5}}\cdot\sqrt{2-i\sqrt{5}}\cdot\sqrt{-2-3i\sqrt{5}}\cdot\sqrt{-2+3i\sqrt{5}},\] von denen jedoch keiner dem quadratischen Körper angehört. Zu zweien zusammengefaßt liefern diese Faktoren in den Produkten: \[\begin{gathered} \sqrt{2+i\sqrt{5}}\cdot\sqrt{2-i\sqrt{5}}=3,\quad \sqrt{-2-3i\sqrt{5}}\cdot\sqrt{-2+3i\sqrt{5}}=7, \\ \sqrt{2+i\sqrt{5}}\cdot\sqrt{-2+3i\sqrt{5}}=1+2i\sqrt{5},\quad \sqrt{2-i\sqrt{5}}\cdot\sqrt{-2-3i\sqrt{5}}=1-2i\sqrt{5} \end{gathered}\] die in \(\mathfrak{K}\) als unzerlegbar erkannten Zahlen \(3\), \(7\), \(1\pm 2i\sqrt{5}\).}.

\Head{\SecKey{1.1-s9}\HeadMark{1.1-h54}{§ 9. Begriff eines Ideals}§ 9. Begriff eines Ideals.}
Der erste Versuch, den im rationalen Körper geltenden Satz von der eindeutigen Zerlegbarkeit der ganzen Zahlen in unzerlegbare ganzzahlige Faktoren für Zahlkörper höheren Grades zu retten, ist von \Sp{Kummer} im Gebiete der „Kreiskörper“ durch Schöpfung des Begriffs der „idealen Primzahlen“ erfolgreich unternommen\Fn{Vgl. die Abhandlung \Sp{Kummers} „Über die Zerlegung der aus Wurzeln der Einheit gebildeten komplexen Zahlen in ihre Primfaktoren“, Journ. f. Mathem. Bd. 35 (1847).}. Eine für alle \NFolio{FR3}{15}algebraischen Zahlkörper gültige Theorie hat R. \Sp{Dedekind} geschaffen und in immer wachsender Vollkommenheit in der zweiten, dritten und vierten Auflage von \Sp{Dirichlets} Vorlesungen\Fn{„Vorlesungen über Zahlentheorie“ von P. G. \Sp{Lejeune-Dirichlet}, herausgegeben und mit Zusätzen versehen von R. \Sp{Dedekind} (letztes Supplement), 2., 3. und 4. Aufl., Braunschweig, 1871, 1879, 1894.} zur Darstellung gebracht. Bald nach dem Erscheinen der vierten Auflage des eben genannten Werkes veröffentlichte A. \Sp{Hurwitz}\Fn{„Über die Theorie der Ideale“, Göttinger Nachr. 1894.} einen besonders kurzen Beweis des Hauptsatzes der \Sp{Dedekind}schen Idealtheorie. Der Gedankengang des \Sp{Hurwitz}schen Beweises ist \Sp{Dedekind} bereits im Jahre 1887 bekannt gewesen; \Sp{Dedekind} hat sich hierüber selbst ausgesprochen\Fn{„Über die Begründung der Idealtheorie“, Göttinger Nachr. 1895.} und die Gründe auseinandergesetzt, warum er seiner eigenen letzten Darstellung den Vorzug gibt. So verständlich dieser Standpunkt im Zusammenhang der Gesamtdarstellung \Sp{Dedekinds} erscheint, so darf nicht geleugnet werden, daß der von \Sp{Hurwitz} zuerst veröffentlichte Beweis des Hauptsatzes infolge seiner großen Kürze und Einfachheit für den Zweck eines einführenden Lehrbuches den Vorrang verdient. Dem entspricht auch die im vorliegenden Buche weiterhin gewählte Darstellung.

Man kann als den leitenden Grundgedanken \Sp{Dedekinds}, aus dem sich alle weiteren Folgen einfach und naturgemäß ergeben, den ansehen, daß er an die Stelle der einzelnen ganzen Zahl \(\alpha\) irgend eines vorgelegten Körpers \(\mathfrak{K}\) das System \(\mathfrak{a}\) aller durch \(\alpha\) teilbaren ganzen Zahlen dieses Körpers setzt. Von den Eigenschaften dieses Zahlsystems wird alsdann eine als wesentlich hervorgehoben und von \Sp{Dedekind} zur Erklärung des Grundbegriffs eines „Ideals“ benutzt: \emph{Als ein Ideal \(\mathfrak{a}\) des Körpers \(\mathfrak{K}\) wird jedes nicht nur aus der Zahl 0 bestehende System von ganzen Zahlen des Körpers \(\mathfrak{K}\) bezeichnet, das folgende Eigenschaft hat: Mit den Zahlen \(\alpha\) und \(\beta\) gehört auch jede Zahl \((\lambda\alpha+\mu\beta)\) dem System \(\mathfrak{a}\) an, wenn \(\lambda\) und \(\mu\) irgendwelche ganze Zahlen aus \(\mathfrak{K}\) sind}\Fn{Einzelne ganze Zahlen des Körpers \(\mathfrak{K}\) werden in der Regel durch kleine griechische Buchstaben bezeichnet, die Ideale von \(\mathfrak{K}\) aber durch kleine Frakturschrift.}.

Das System aller durch eine ganze Zahl \(\alpha\) aus \(\mathfrak{K}\) teilbaren ganzen Zahlen \(\lambda\alpha\) dieses Körpers bildet offenbar ein Ideal. Allgemeiner haben wir, wenn \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_m\) irgendwelche \(m\) gegebene ganze Zahlen von \(\mathfrak{K}\) sind, ein Ideal \(\mathfrak{a}\) in dem System aller Zahlen:
\[\lambda_1\alpha_1+\lambda_2\alpha_2+\cdots+\lambda_m\alpha_m,\tag{1}\]
wo die \(\lambda_1\), \(\lambda_2\), \(\cdots\), \(\lambda_m\) alle Kombinationen von \(m\) ganzen Zahlen aus \(\mathfrak{K}\) durchlaufen. Man bezeichnet dieses Ideal \(\mathfrak{a}\) durch das Klammersymbol \([\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_m]\) und schreibt:
\[\EqKey{or-eq-57-2}\mathfrak{a}=[\alpha_1, \alpha_2, \cdots, \alpha_m].\tag{2}\]
Es besteht der Satz: \emph{Man kann aus jedem Ideale \(\mathfrak{a}\) des Körpers \(n^{\text{ten}}\) Grades \(\mathfrak{K}\) eine Anzahl von \(m\leqq n\) Zahlen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_m\) derart entnehmen, daß das} \NFolio{FR3}{16}\emph{Ideal \(\mathfrak{a}=[\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_m]\) wird.} Ist nämlich \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) eine Basis von \(\mathfrak{K}\), und ist \(\alpha\) eine von 0 verschiedene Zahl aus \(\mathfrak{a}\), so hat man in:
\[\alpha_1=\alpha\beta_1,\quad \alpha_2=\alpha\beta_2,\quad \alpha_3=\alpha\beta_3,\quad \cdots,\quad \alpha_n=\alpha\beta_n\tag{3}\]
ein in \(\mathfrak{R}\) linear-unabhängiges System von Zahlen aus \(\mathfrak{a}\). Jede Zahl von \(\mathfrak{K}\), mithin von \(\mathfrak{a}\) ist (auf eine und nur eine Art) als lineare Form der \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) mit rationalen Koeffizienten darstellbar. Unter allen aus \(\mathfrak{a}\) zu entnehmenden in \(\mathfrak{R}\) linear-unabhängigen Systemen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) wählen wir eines aus, dessen Diskriminante, absolut genommen, eine möglichst kleine rationale ganze Zahl ist. Dieses System \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) nennen wir eine „Basis“ des Ideals \(\mathfrak{a}\). Es besteht der Satz: \emph{Jede Zahl \(\alpha\) von \(\mathfrak{a}\) ist durch die Basis \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) auf eine und nur eine Art in der Gestalt:}
\[\EqKey{or-eq-57-4}\alpha=e_1\alpha_1+e_2\alpha_2+\cdots+e_n\alpha_n\tag{4}\]
\emph{mittels rationaler „ganzer“ Zahlen \(e\) darstellbar, und jede solche lineare Form \Go{or-eq-57-4}{(4)} ist eine Zahl des Ideals \(\mathfrak{a}\).} Der zweite Teil des Satzes ist selbstverständlich. Der erste Teil wird durch wörtliche Wiederholung der Betrachtung von \Go{or-f-FR3-11}{S. 11} ff. bewiesen, die zu dem Satze über die Körperbasis führte. Man hat nur überall \(\mathfrak{K}\) durch das Ideal \(\mathfrak{a}\) zu ersetzen, die Körperbasis aber durch die Idealbasis \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\). Daß nun:
\[\mathfrak{a}=[\alpha_1, \alpha_2, \cdots, \alpha_n]\]
geschrieben werden kann, ist wieder selbstverständlich.

Es ist möglich, daß wir \(\mathfrak{a}\) bereits in der Gestalt \Go{or-eq-57-2}{(2)} mit \(m<n\) darstellen können. Ist sogar die Darstellung \(\mathfrak{a}=[\alpha]\) möglich, d. h. besteht \(\mathfrak{a}\) aus allen durch die ganze Zahl \(\alpha\) teilbaren ganzen Zahlen von \(\mathfrak{K}\), so heißt \(\mathfrak{a}\) ein „Hauptideal“; dieses ersetzt uns also die ganze Zahl \(\alpha\) aus \(\mathfrak{K}\). Es wird sich später zeigen, daß wir jedes andere Ideal von \(\mathfrak{K}\) bereits in der Gestalt \(\mathfrak{a}=[\alpha_1, \alpha_2]\) mit nur zwei geeignet aus \(\mathfrak{K}\) entnommenen Zahlen \(\alpha_1\), \(\alpha_2\) darstellen können. Das Hauptideal \([1]\) wird das „Einheitsideal“ genannt und durch \(\mathfrak{e}\) bezeichnet; es besteht aus allen ganzen Zahlen des Körpers \(\mathfrak{K}\).

\Head{\SecKey{1.1-s10}\HeadMark{1.1-h59}{§ 10. Multiplikation der Ideale}§ 10. Multiplikation der Ideale.}
Zwei Ideale von \(\mathfrak{K}\) heißen einander gleich, wenn jede Zahl des einen Ideals auch in dem anderen enthalten ist. Sollen also die beiden Ideale \([\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_p]\) und \([\alpha_1',\penalty300  \alpha_2',\penalty300  \cdots,\penalty300  \alpha_q']\) einander gleich sein, so muß es Darstellungen:
\[\alpha_i'=\lambda_{i1}\alpha_1+\lambda_{i2}\alpha_2+\cdots+\lambda_{ip}\alpha_p,\quad i=1, 2, \cdots, q\]
der \(\alpha_i'\) mit ganzen Zahlen \(\lambda\) von \(\mathfrak{K}\) geben, sowie auch Darstellungen:
\[\alpha_k=\mu_{k1}\alpha_1'+\mu_{k2}\alpha_2'+\cdots+\mu_{kq}\alpha_q',\quad k=1, 2, \cdots, p\]
der \(\alpha_k\) mit ganzen Zahlen \(\mu\) aus \(\mathfrak{K}\).

Unter dem „Produkt“ \(\mathfrak{a}\cdot\mathfrak{b}\) zweier Ideale \(\mathfrak{a}\), \(\mathfrak{b}\) versteht man das System aller Zahlen, die Produkte einer Zahl aus \(\mathfrak{a}\) und einer Zahl aus \(\mathfrak{b}\) oder irgendwelche Summen solcher Produkte sind. Es besteht der Satz: \NFolio{FR3}{17}\emph{Das Produkt zweier Ideale \(\mathfrak{a}\), \(\mathfrak{b}\) ist wieder ein Ideal von \(\mathfrak{K}\); und zwar hat man, wenn \(\mathfrak{a}\) und \(\mathfrak{b}\) durch:}
\[\mathfrak{a}=[\alpha_1, \alpha_2, \cdots, \alpha_p],\quad \mathfrak{b}=[\beta_1, \beta_2, \cdots, \beta_q]\tag{1}\]
\emph{gegeben sind, als Produkt \(\mathfrak{a}\mathfrak{b}\) das Ideal:}
\[\EqKey{or-eq-61-2}\mathfrak{a}\cdot\mathfrak{b}=[\alpha_1\beta_1, \alpha_1\beta_2, \cdots, \alpha_1\beta_q, \alpha_2\beta_1, \cdots, \alpha_p\beta_q].\tag{2}\]
Der Beweis ist aus der Erklärung des Produkts einleuchtend. Für Produkte von Idealen gelten das „kommutative“ und das „assoziative“ Gesetz\Fn{Wie unmittelbar aus \Go{or-eq-61-2}{(2)} folgt.}:
\[\mathfrak{a}\cdot\mathfrak{b}=\mathfrak{b}\cdot\mathfrak{a},\quad (\mathfrak{a}\cdot\mathfrak{b})\cdot\mathfrak{c}=\mathfrak{a}\cdot(\mathfrak{b}\cdot\mathfrak{c}).\tag{3}\]

Es besteht der folgende wichtige Satz: \emph{Ist \(\mathfrak{a}=[\alpha_0,\penalty300  \alpha_1,\penalty300  \cdots,\penalty300  \alpha_r]\) irgend ein Ideal aus \(\mathfrak{K}\), so gibt es in \(\mathfrak{K}\) ein zweites Ideal \(\mathfrak{b}\) von der Art, daß \(\mathfrak{a}\cdot\mathfrak{b}\) ein Hauptideal \([c]\) mit rationaler ganzer Zahl \(c\) wird.} Zum Beweise verstehe man unter \(\varphi(z)\) die Funktion:
\[\varphi(z)=\alpha_0z^r+\alpha_1z^{r-1}+\alpha_2z^{r-2}+\cdots+\alpha_r\tag{4}\]
und unter \(\psi(z)\) das Produkt der \((n-1)\) mit \(\varphi(z)\) konjugierten Funktionen:
\[\left\{\begin{aligned} &\alpha_0'z^r+\alpha_1'z^{r-1}+\alpha_2'z^{r-2}+\cdots+\alpha_r', \\ &\alpha_0''z^r+\alpha_1''z^{r-1}+\alpha_2''z^{r-2}+\cdots+\alpha_r'', \\ \hdotsfor{2} \end{aligned}\right.\tag{5}\]
Die Funktion \(\psi(z)\) ist vom Grade \(s=(n-1)r\):
\[\psi(z)=\beta_0z^s+\beta_1z^{s-1}+\beta_2z^{s-2}+\cdots+\beta_s\tag{6}\]
und hat ganze Zahlen \(\beta\) aus \(\mathfrak{K}\) zu Koeffizienten. Sie sind ganzzahlig, weil sie durch Multiplikation und Addition aus ganzen Zahlen \(\alpha_1'\), \(\cdots\) berechenbar sind. Sie sind in \(\mathfrak{K}\) enthalten, weil das Produkt:
\[f(z)=\varphi(z)\cdot\psi(z)=c_0z^m+c_1z^{m-1}+c_2z^{m-2}+\cdots+c_m\tag{7}\]
vom Grade \(m=n\cdot r\) rationale ganze Koeffizienten \(c_0\), \(c_1\), \(\cdots\) hat. Ist die rationale ganze positive Zahl \(c\) der größte gemeinschaftliche Teiler der \((m+1)\) Zahlen \(c_0\), \(c_1\), \(\cdots\), \(c_m\), so geht \(c\) nach dem verallgemeinerten \Sp{Gauß}schen Satze (vgl. \Go{or-f-FR3-6}{S. 6}) in allen \((r+1)(s+1)\) Produkten \(\alpha_i\beta_k\) auf. Setzen wir \([\beta_0,\penalty300  \beta_1,\penalty300  \cdots,\penalty300  \beta_s]=\mathfrak{b}\), so sind alle Zahlen des Ideals \(\mathfrak{a}\cdot\mathfrak{b}\) durch \(c\) teilbar und also im Ideal \([c]\) enthalten. In \(\mathfrak{a}\cdot\mathfrak{b}\) sind auch die Zahlen \(c_0\), \(c_1\), \(\cdots\), \(c_m\) und damit jede Zahl:
\[\EqKey{or-eq-62-8}e_0c_0+e_1c_1+\cdots\Sic{4} e_mc_m\tag{8}\]
mit rationalen ganzen Zahlen \(e\) enthalten. Man kann diese \(e\) derart bestimmen, daß die Zahl \Go{or-eq-62-8}{(8)} gleich dem größten gemeinschaftlichen Teiler \(c\) der Zahlen \(c_0\), \(c_1\), \(\cdots\), \(c_m\) wird\Fn{Diese Tatsache ist für \(m=1\) in den Bänden I und II bereits häufig benutzt. Die Richtigkeit des Satzes für beliebiges \(m\) folgt von hieraus leicht durch Induktion.}. Also ist auch \(c\) und damit jede Zahl des Ideals \([c]\) in \(\mathfrak{a}\cdot\mathfrak{b}\) enthalten, d. h. es ist bewiesen, daß \(\mathfrak{a}\cdot\mathfrak{b}=[c]\) ist.

Aus dem letzten Satze folgt weiter: \emph{Aus \(\mathfrak{a}\cdot\mathfrak{c}=\mathfrak{b}\cdot\mathfrak{c}\) ergibt sich \(\mathfrak{a}=\mathfrak{b}\); zwei Ideale \(\mathfrak{a}\) und \(\mathfrak{b}\) sind gleich, wenn sie mit einem Ideale \(\mathfrak{c}\)} \NFolio{FR3}{18}\emph{multipliziert gleiche Produkte \(\mathfrak{a}\cdot\mathfrak{c}\) und \(\mathfrak{b}\cdot\mathfrak{c}\) liefern.} Ist nämlich \(\mathfrak{c}\cdot\mathfrak{c}'=[c]\), wo \(c\) rational und ganz ist, so folgt aus \(\mathfrak{a}\cdot\mathfrak{c}=\mathfrak{b}\cdot\mathfrak{c}\) durch Multiplikation mit \(\mathfrak{c}'\) unter Benutzung des assoziativen Gesetzes:
\[\mathfrak{a}\cdot[c]=\mathfrak{b}\cdot[c].\]
Hieraus ist \(\mathfrak{a}=\mathfrak{b}\) eine einfache Folge.

\Head{\SecKey{1.1-s11}\HeadMark{1.1-h64}{§ 11. Teilbarkeit der Ideale}§ 11. Teilbarkeit der Ideale.}
Ist die Differenz zweier Zahlen \(\alpha\) und \(\alpha'\) aus \(\mathfrak{K}\) durch die gleichfalls in \(\mathfrak{K}\) enthaltene ganze Zahl \(\mu\) teilbar, so heißen \(\alpha\) und \(\alpha'\) bezüglich des Moduls \(\mu\) oder modulo \(\mu\) „kongruent“:
\[\alpha'\equiv\alpha \pmod{\mu}.\]
Alle modulo \(\mu\) kongruenten ganzen Zahlen von \(\mathfrak{K}\) werden in eine „Zahlklasse“ modulo \(\mu\) zusammengefaßt. Jede positive ganze rationale Zahl \(m\) ist in \(\mathfrak{K}\) enthalten. \emph{Die ganzen Zahlen des Körpers \(n^{\text{ten}}\) Grades \(\mathfrak{K}\) liefern modulo \(m\) insgesamt \(m^n\) verschiedene Zahlklassen.} Stellt man nämlich diese ganzen Zahlen nach \Go{or-eq-45-1}{(1)} \Go{or-f-FR3-11}{S. 11} in einer Körperbasis \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) dar, so sind die beiden Zahlen:
\[\alpha=e_1\beta_1+e_2\beta_2+\cdots+e_n\beta_n,\quad \alpha'=e_1'\beta_1+e_2'\beta_2+\cdots+e_n'\beta_n\]
stets und nur dann modulo \(m\) kongruent, wenn die \(n\) Kongruenzen \(e_i'\equiv e_i \pmod{m}\) gelten. Hieraus folgt leicht weiter: \emph{Es gibt in \(\mathfrak{K}\) nur eine beschränkte Anzahl von Idealen \(\mathfrak{a}\), die eine vorgeschriebene rationale ganze positive Zahl \(m\) enthalten.} Enthält nämlich ein solches Ideal \(\mathfrak{a}\) die Zahl \(\alpha\), so enthält es sogleich die ganze zu \(\alpha\) gehörende Zahlklasse \(\mkern-8mu\mon{m}\). Aus den \(m^n\) Zahlklassen lassen sich aber überhaupt nur endlich viele Kombinationen herstellen.

Betreffs der Teilbarkeit der Ideale gilt folgende Erklärung: \emph{Ein Ideal \(\mathfrak{a}\) von \(\mathfrak{K}\) ist durch ein Ideal \(\mathfrak{b}\) dieses Körpers „teilbar“, falls es ein Ideal \(\mathfrak{c}\) in \(\mathfrak{K}\) gibt, für das \(\mathfrak{a}=\mathfrak{b}\cdot\mathfrak{c}\) gilt.} Das Ideal \(\mathfrak{b}\) (und natürlich auch \(\mathfrak{c}\)) heißt ein „Teiler“ von \(\mathfrak{a}\), und man sagt, \(\mathfrak{b}\) „gehe in \(\mathfrak{a}\) auf“. \emph{Alle Zahlen von \(\mathfrak{a}\) sind in \(\mathfrak{b}\) enthalten}\Fn{Umgekehrt sind nur dann alle Zahlen von \(\mathfrak{b}\) in \(\mathfrak{a}\) enthalten, wenn \(\mathfrak{c}=\mathfrak{e}\) und \(\mathfrak{a}=\mathfrak{b}\) ist. Ein „echter“ Teiler \(\mathfrak{b}\) von \(\mathfrak{a}\) ist also als Zahlenmannigfaltigkeit umfassender als \(\mathfrak{a}\). Dies ist dem Teilerbegriff bei Körpern und Gruppen entgegengesetzt und bringt für den Anfang eine kleine Unbequemlichkeit bei den Überlegungen mit sich.}. Es besteht umgekehrt der äußerst einfache Satz: \emph{Sind alle Zahlen eines Ideals \(\mathfrak{a}\) in einem Ideale \(\mathfrak{b}\) enthalten, so ist \(\mathfrak{b}\) ein Teiler von \(\mathfrak{a}\).} Es sei nämlich \(\mathfrak{c}'\) ein Ideal, das ein Produkt \(\mathfrak{b}\cdot\mathfrak{c}'=[c]\) mit positivem rationalen \(c\) liefert. Da alle Zahlen von \(\mathfrak{a}\) in \(\mathfrak{b}\) enthalten sind, so sind alle Zahlen von \(\mathfrak{a}\cdot\mathfrak{c}'\) durch \(c\) teilbar. Man kann demnach \(\mathfrak{a}\cdot\mathfrak{c}'\) in der Gestalt \([c\gamma_1,\penalty300  c\gamma_2,\penalty300  \cdots,\penalty300  c\gamma_k]\) geben, wo die \(\gamma\) ganze Zahlen aus \(\mathfrak{K}\) sind. Erklären wir das Ideal \(\mathfrak{c}\) durch \([\gamma_1,\penalty300  \gamma_2,\penalty300  \cdots,\penalty300  \gamma_k]\), so ist \(\mathfrak{a}\cdot\mathfrak{c}'=[c]\cdot\mathfrak{c}\), und wir finden:
\[\mathfrak{a}\cdot\mathfrak{c}'=[c]\cdot\mathfrak{c}=(\mathfrak{b}\cdot\mathfrak{c}').\mathfrak{c}=(\mathfrak{b}\cdot\mathfrak{c})\cdot\mathfrak{c}'.\]
Der letzte Satz von \Go{or-1.1-s10}{§ 9}\Sic{5} liefert \(\mathfrak{a}=\mathfrak{b}\cdot\mathfrak{c}\), wie zu beweisen war.

\NFolio{FR3}{19}Sind \(\mathfrak{a}\) und \(\mathfrak{a}'\) irgend zwei Ideale von \(\mathfrak{K}\), gegeben durch:
\[\mathfrak{a}=[\alpha_1, \alpha_2, \cdots, \alpha_i],\quad \mathfrak{a}'=[\alpha_1', \alpha_2', \cdots, \alpha_k'],\tag{1}\]
so hat man das Ideal:
\[\EqKey{or-eq-67-2}\mathfrak{b}=[\alpha_1, \alpha_2, \cdots, \alpha_i, \alpha_1', \alpha_2', \cdots, \alpha_k']\tag{2}\]
als den „größten gemeinschaftlichen Teiler“ der Ideale \(\mathfrak{a}\) und \(\mathfrak{a}'\) zu bezeichnen. Zunächst ist offenbar \(\mathfrak{b}\) zugleich Teiler von \(\mathfrak{a}\) und \(\mathfrak{a}'\). Jedes Ideal aber, das sowohl in \(\mathfrak{a}\) als in \(\mathfrak{a}'\) aufgeht, enthält die Zahlen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_i\), \(\alpha_1'\), \(\cdots\), \(\alpha_k'\) und ist also Teiler von \(\mathfrak{b}\). Zwei Ideale \(\mathfrak{a}\) und \(\mathfrak{a}'\), deren größter gemeinschaftlicher Teiler das Einheitsideal \(\mathfrak{e}\) ist, heißen zueinander „teilerfremd“.

Einfache Folgerungen sind noch diese: \emph{Gilt von zwei Idealen \(\mathfrak{a}\) und \(\mathfrak{b}\) die Gleichung \(\mathfrak{a}\cdot\mathfrak{b}=\mathfrak{e}\), so ist \(\mathfrak{a}=\mathfrak{e}\) und \(\mathfrak{b}=\mathfrak{e}\).} Es enthält nämlich sowohl \(\mathfrak{a}\) als \(\mathfrak{b}\) alle Zahlen von \(\mathfrak{e}\), d. h. alle ganzen Zahlen von \(\mathfrak{K}\). \emph{Ein vorgelegtes Ideal \(\mathfrak{a}\) hat nur endlich viele Teiler.} Bestimmt man nämlich das Ideal \(\mathfrak{c}\) so, daß \(\mathfrak{a}\cdot\mathfrak{c}=(c)\Sic{6}\) gilt, wo \(c\) rational und ganz ist, so kommt \(c\) in \(\mathfrak{a}\), also in allen Teilern von \(\mathfrak{a}\) vor. Es gibt aber nur endlich viele Ideale in \(\mathfrak{K}\), die \(c\) enthalten. \emph{Gilt \(\mathfrak{a}=\mathfrak{b}\cdot\mathfrak{c}\), und ist \(\mathfrak{c}\) nicht das Einheitsideal, so hat \(\mathfrak{b}\) weniger Teiler als \(\mathfrak{a}\).} Jeder Teiler von \(\mathfrak{b}\) ist nämlich auch Teiler von \(\mathfrak{a}\). Aber nicht jeder Teiler von \(\mathfrak{a}\) ist auch Teiler von \(\mathfrak{b}\). So geht z. B. das Ideal \(\mathfrak{a}\) selbst zwar in \(\mathfrak{a}\), aber nicht in \(\mathfrak{b}\) auf. Würde nämlich \(\mathfrak{a}\) in \(\mathfrak{b}\) aufgehen, so gäbe es ein Ideal \(\mathfrak{d}\), für das \(\mathfrak{b}=\mathfrak{a}\cdot\mathfrak{d}\) gelten würde. Dann wäre:
\[\mathfrak{a}\cdot\mathfrak{e}=\mathfrak{a}=\mathfrak{b}\cdot\mathfrak{c}=\mathfrak{a}\cdot(\mathfrak{d}\cdot\mathfrak{c}),\quad \mathfrak{d}\cdot\mathfrak{c}=\mathfrak{e},\quad \mathfrak{c}=\mathfrak{e}\]
der Voraussetzung zuwider.

\Head{\SecKey{1.1-s12}\HeadMark{1.1-h69}{§ 12. Zerlegung eines Ideals in ein Produkt von Primidealen}§ 12. Zerlegung eines Ideals in ein Produkt von Primidealen.}
Jedes Ideal hat sich selbst und das Einheitsideal zu Teilern. Ein von \(\mathfrak{e}\) verschiedenes Ideal, das nur jene beiden Teiler hat, heißt ein „Primideal“ und möge durch \(\mathfrak{p}\) bezeichnet werden. \emph{Jedes von \(\mathfrak{e}\) verschiedene Ideal \(\mathfrak{a}\) ist durch mindestens ein Primideal \(\mathfrak{p}\) teilbar.} Es seien nämlich die von \(\mathfrak{e}\) verschiedenen Teiler von \(\mathfrak{a}\) die folgenden:
\[\EqKey{or-eq-70-1}\mathfrak{a}, \mathfrak{b}, \mathfrak{c}, \cdots;\tag{1}\]
ihre Anzahl ist mindestens gleich 1 und liegt unterhalb einer mit \(\mathfrak{a}\) fest gegebenen endlichen Schranke. Wir stellen auch für jedes Ideal \Go{or-eq-70-1}{(1)} die Anzahl der von \(\mathfrak{e}\) verschiedenen Teiler auf. Wir haben damit endlich viele Anzahlen, die alle mindestens gleich 1 sind und unter jener Schranke liegen. Unter diesen Teileranzahlen gibt es eine kleinste, die beim Teiler \(\mathfrak{b}\) vorliege. Ist die Teileranzahl von \(\mathfrak{b}\) größer als 1, so gibt es eine Zerlegung \(\mathfrak{b}=\mathfrak{b}'\cdot\mathfrak{b}''\), wo nach dem letzten Satze von \Go{or-1.1-s11}{§ 11} das Ideal \(\mathfrak{b}'\) weniger Teiler als \(\mathfrak{b}\) hat. Da aber \(\mathfrak{b}'\) auch Teiler von \(\mathfrak{a}\) ist und also in der Reihe \Go{or-eq-70-1}{(1)} auftritt, so gelangen wir zu einem Widerspruch gegen die Annahme, \(\mathfrak{b}\) sei ein Ideal der Reihe \Go{or-eq-70-1}{(1)} mit kleinster Teileranzahl. Also ist die Teileranzahl von \(\mathfrak{b}\) gleich 1, und \(\mathfrak{b}\) ist ein Primideal \(\mathfrak{p}\).

Grundlegend ist nun der folgende Satz: \emph{Geht das Primideal \(\mathfrak{p}\) in dem Produkt \(\mathfrak{a}\cdot\mathfrak{b}\) der beiden Ideale \(\mathfrak{a}\) und \(\mathfrak{b}\) auf, so geht \(\mathfrak{p}\) in mindestens} \NFolio{FR3}{20}\emph{einem der Faktoren \(\mathfrak{a}\), \(\mathfrak{b}\) auf.} Wir nehmen an, es gehe \(\mathfrak{p}\) nicht in \(\mathfrak{b}\) auf, und haben dann zu zeigen, daß \(\mathfrak{p}\) Teiler von \(\mathfrak{a}\) ist. Da:
\[\mathfrak{b}=[\beta_1,\ \beta_2,\ \cdots,\ \beta_r]\text{ und }\mathfrak{p}=[\gamma_1,\ \gamma_2,\ \cdots,\ \gamma_s]\]
teilerfremd sind, so gilt:
\[[\beta_1,\ \beta_2,\ \cdots,\ \beta_r,\quad \gamma_1,\ \gamma_2,\ \cdots,\ \gamma_s]=\mathfrak{e},\]
und die in \(\mathfrak{e}\) enthaltene Zahl \(1\) gestattet eine Darstellung:
\[1=\lambda_1\beta_1+\lambda_2\beta_2+\cdots+\lambda_r\beta_r+\mu_1\gamma_1+\mu_2\gamma_2+\cdots+\mu_s\gamma_s\]
mittels ganzer Zahlen \(\lambda\) und \(\mu\) von \(\mathfrak{K}\). Eine beliebige Zahl \(\alpha\) aus \(\mathfrak{a}\) können wir demnach als zweigliedrige Summe:
\[\alpha=\alpha(\lambda_1\beta_1+\lambda_2\beta_2+\cdots+\lambda_r\beta_r)+\alpha(\mu_1\gamma_1+\mu_2\gamma_2+\cdots+\mu_s\gamma_s)\]
schreiben. Das erste Glied ist in \(\mathfrak{p}\) enthalten, da \(\mathfrak{p}\) Teiler von \(\mathfrak{a}\cdot\mathfrak{b}\) ist. Das zweite Glied ist gleichfalls in \(\mathfrak{p}\) enthalten, da in der Klammer eine Zahl von \(\mathfrak{p}\) steht. Also ist jede Zahl \(\alpha\) von \(\mathfrak{a}\) in \(\mathfrak{p}\) enthalten, so daß \(\mathfrak{p}\) in \(\mathfrak{a}\) aufgeht.

Es folgt nun der „Hauptsatz“: \emph{Jedes von \(\mathfrak{e}\) verschiedene Ideal \(\mathfrak{a}\) von \(\mathfrak{K}\) ist als Produkt von endlich vielen Primidealen darstellbar:}
\[\EqKey{or-eq-72-2}\mathfrak{a}=\mathfrak{p}_1\cdot\mathfrak{p}_2\cdots\mathfrak{p}_m,\tag{2}\]
\emph{und zwar abgesehen von der Reihenfolge der Faktoren nur auf eine Art}\Fn{Etwaige gleiche Primideale in \Go{or-eq-72-2}{(2)} kann man zu Primidealpotenzen zusammenfassen. Das Einheitsideal \(\mathfrak{e}\) hat natürlich nur sich selbst zum Teiler, da \(\mathfrak{e}\) in keinem anderen Ideale von \(\mathfrak{K}\) enthalten ist.}. Ist \(\mathfrak{a}\) selbst ein Primideal, so ist der Satz selbstverständlich. Anderenfalls ist \(\mathfrak{a}\) nach dem vorletzten Satze durch ein Primideal \(\mathfrak{p}_1\) teilbar. Setzen wir \(\mathfrak{a}=\mathfrak{p}_1\cdot\mathfrak{b}\), so hat \(\mathfrak{b}\) weniger Teiler als \(\mathfrak{a}\). Ist \(\mathfrak{b}\) noch nicht ein Primideal, so gilt \(\mathfrak{b}=\mathfrak{p}_2\cdot\mathfrak{c}\), wo \(\mathfrak{c}\) wieder weniger Teiler als \(\mathfrak{b}\) hat. Da die Teileranzahl von \(\mathfrak{a}\) beschränkt ist, so kommt dieser Prozeß zum Abschluß und liefert eine Darstellung \Go{or-eq-72-2}{(2)} von \(\mathfrak{a}\). Es sei nun irgend eine Darstellung von \(\mathfrak{a}\) als Produkt von Primidealen:
\[\EqKey{or-eq-72-3}\mathfrak{a}=\mathfrak{p}_1'\cdot\mathfrak{p}_2'\cdots\mathfrak{p}_l'.\tag{3}\]
Es gelten dann folgende Schlüsse: Da \(\mathfrak{p}_1\) im Produkte \(\mathfrak{p}_1'\cdot(\mathfrak{p}_2'\cdot\mathfrak{p}_3'\cdots\mathfrak{p}_l')\) aufgeht, so ist entweder \(\mathfrak{p}_1=\mathfrak{p}_1'\), oder \(\mathfrak{p}_1\) geht in \(\mathfrak{p}_2'\cdot(\mathfrak{p}_3'\cdot\mathfrak{p}_4'\cdots\mathfrak{p}_l')\) auf. Im letzteren Falle ist entweder \(\mathfrak{p}_1=\mathfrak{p}_2'\), oder \(\mathfrak{p}_1\) geht in \(\mathfrak{p}_3'\cdot(\mathfrak{p}_4'\cdot\mathfrak{p}_5'\cdots\mathfrak{p}_l')\) auf. In dieser Weise fortfahrend findet man, daß \(\mathfrak{p}_1\) unter den Idealen \(\mathfrak{p}_1'\), \(\cdots\), \(\mathfrak{p}_l'\) auftreten muß. Wir denken die Faktoren in \Go{or-eq-72-3}{(3)} so geordnet, daß \(\mathfrak{p}_1'=\mathfrak{p}_1\) ist. Aus den beiden Gleichungen (vgl. den letzten Satz von \Go{or-1.1-s10}{§ 10}):
\[\mathfrak{b}=\mathfrak{p}_2\cdot\mathfrak{p}_3\cdots\mathfrak{p}_m,\quad \mathfrak{b}=\mathfrak{p}_2'\cdot\mathfrak{p}_3'\cdots\mathfrak{p}_l'\]
folgern wir entsprechend, daß \(\mathfrak{p}_2\) unter den Idealen \(\mathfrak{p}_2'\), \(\cdots\), \(\mathfrak{p}_l'\) vorkommt. Wir dürfen \(\mathfrak{p}_2'=\mathfrak{p}_2\) setzen. Durch Fortsetzung des Verfahrens findet man, daß notwendig \(l=m\) sein muß, und daß die Zerlegung \Go{or-eq-72-2}{(2)} von \(\mathfrak{a}\) in ein Produkt von Primidealen, von der Reihenfolge der Faktoren abgesehen, in der Tat nur auf eine Art vollzogen werden kann.

\NFolio{FR3}{21}In dem \Go{or-f-FR3-13}{S. 13} ff. betrachteten quadratischen Körper \(\mathfrak{K}=(\mathfrak{R},\ i\sqrt{5})\) gestattet das Hauptideal \([21]\) die beiden Zerlegungen:
\[\EqKey{or-eq-73-4}[21]=[3]\cdot[7],\quad [21]=[1+2i\sqrt{5}]\cdot[1-2i\sqrt{5}]\tag{4}\]
wieder in Produkte von Hauptidealen. Die letzteren sind noch keine Primideale. Wohl aber folgt aus späteren Sätzen sehr leicht, daß ihre größten gemeinschaftlichen Teiler:
\[\begin{aligned}\mathfrak{p}_1&=[3,\ 1+2i\sqrt{5}],\quad \mathfrak{p}_2=[3,\ 1-2i\sqrt{5}],\\ \mathfrak{p}_3&=[7,\ 1+2i\sqrt{5}],\quad \mathfrak{p}_4=[7,\ 1-2i\sqrt{5}]\end{aligned}\]
Primideale des Körpers \(\mathfrak{K}\) sind. Alle Zahlen des Produkts:
\[\mathfrak{p}_1\cdot\mathfrak{p}_2=[9,\ 3+6i\sqrt{5},\quad 3-6i\sqrt{5},\ 21]\]
sind durch \(3\) teilbar; und da \(3=21-2\cdot 9\) im Ideal \(\mathfrak{p}_1\cdot\mathfrak{p}_2\) enthalten ist, so ist \(\mathfrak{p}_1\cdot\mathfrak{p}_2=[3]\). Alle Zahlen des Produkts:
\[\mathfrak{p}_1\cdot\mathfrak{p}_3=[21,\ 7(1+2i\sqrt{5}),\ 3(1+2i\sqrt{5}),\ (1+2i\sqrt{5})^2]\]
sind durch \((1+2i\sqrt{5})\) teilbar; und da:
\[1+2i\sqrt{5}=7(1+2i\sqrt{5})-2\cdot 3(1+2i\sqrt{5})\]
im Ideal \(\mathfrak{p}_1\cdot\mathfrak{p}_3\) enthalten ist, so ist \(\mathfrak{p}_1\cdot\mathfrak{p}_3=[1+2i\sqrt{5}]\). Ebenso findet man:
\[\mathfrak{p}_2\cdot\mathfrak{p}_4=[1-2i\sqrt{5}],\quad \mathfrak{p}_3\cdot\mathfrak{p}_4=[7].\]
Die Zerlegung von \([21]\) in ein Produkt von Primidealen ist:
\[[21]=\mathfrak{p}_1\cdot\mathfrak{p}_2\cdot\mathfrak{p}_3\cdot\mathfrak{p}_4,\]
und man gelangt zu den beiden Zerlegungen \Go{or-eq-73-4}{(4)} durch die Zusammenfassungen:
\[[21]=(\mathfrak{p}_1\cdot\mathfrak{p}_2)\cdot(\mathfrak{p}_3\cdot\mathfrak{p}_4),\quad [21]=(\mathfrak{p}_1\cdot\mathfrak{p}_3)\cdot(\mathfrak{p}_2\cdot\mathfrak{p}_4).\]

\Head{\SecKey{1.1-s13}\HeadMark{1.1-h74}{§ 13. Folgerungen aus dem Hauptsatze}§ 13. Folgerungen aus dem Hauptsatze.}
Indem wir gleiche Primideale, die in der Faktorenzerlegung eines Ideals \(\mathfrak{a}\) auftreten, in Potenzen zusammenfassen, schreiben wir die Zerlegung von \(\mathfrak{a}\) in ein Produkt von Primidealen:
\[\EqKey{or-eq-75-1}\mathfrak{a}=\mathfrak{p}_1^{\nu_1}\cdot\mathfrak{p}_2^{\nu_2}\cdots\mathfrak{p}_m^{\nu_m},\tag{1}\]
wo also die Exponenten positive rationale ganze Zahlen sind. Der soeben bewiesene Hauptsatz über die Existenz und eindeutige Bestimmtheit dieser Zerlegung \Go{or-eq-75-1}{(1)} macht es möglich, die bei Divisionsfragen der rationalen Zahlentheorie bekannten Schlußweisen auf einen Zahlkörper \(n^{\text{ten}}\) Grades \(\mathfrak{K}\) zu übertragen. Wir können sofort die gesamten Teiler von \(\mathfrak{a}\) in der Gestalt:
\[\mathfrak{p}_1^{\tau_1}\cdot\mathfrak{p}_2^{\tau_2}\cdots\mathfrak{p}_m^{\tau_m}\tag{2}\]
angeben, wo die \(\tau\) irgendwelche den Intervallen \(0\leqq\tau_1\leqq\nu_1\), \(0\leqq\tau_2\leqq\nu_2\), \(\cdots\) angehörende Anzahlen sind. Der größte gemeinschaftliche \NFolio{FR3}{22}Teiler zweier Ideale \(\mathfrak{a}\) und \(\mathfrak{a}'\) ist das umfassendste Primidealprodukt, das in den beiden Zerlegungen \Go{or-eq-75-1}{(1)} von \(\mathfrak{a}\) und \(\mathfrak{a}'\) enthalten ist. Man bezeichnet diesen größten gemeinschaftlichen Teiler an Stelle von \Go{or-eq-67-2}{(2)} \Go{or-f-FR3-19}{S. 19} noch etwas kürzer durch \([\mathfrak{a},\ \mathfrak{a}']\). Auch den „größten gemeinschaftlichen Teiler“ einer beliebigen Anzahl von Idealen \(\mathfrak{a}\), \(\mathfrak{a}'\), \(\mathfrak{a}''\), \(\cdots\) können wir entsprechend aus den Primidealzerlegungen \Go{or-eq-75-1}{(1)} der \(\mathfrak{a}\), \(\mathfrak{a}'\), \(\mathfrak{a}''\), \(\cdots\) ableiten und bezeichnen diesen Teiler auch in der abgekürzten Gestalt \([\mathfrak{a},\penalty300 \ \mathfrak{a}',\penalty300 \ \mathfrak{a}'',\penalty300 \ \cdots]\). Ist dieser Teiler gleich \(\mathfrak{e}\), so heißen die Ideale \(\mathfrak{a}\), \(\mathfrak{a}'\), \(\mathfrak{a}''\), \(\cdots\) „teilerfremd“. Da in \(\mathfrak{e}\) auch die Zahl \(1\) auftritt, so kann man im Falle teilerfremder \(\mathfrak{a}\), \(\mathfrak{a}'\), \(\mathfrak{a}''\) \(\cdots\) aus jedem dieser Ideale eine Zahl \(\alpha\), \(\alpha'\), \(\alpha''\), \(\cdots\) in der Art entnehmen, daß die Gleichung gilt:
\[\alpha+\alpha'+\alpha''+\cdots=1.\tag{3}\]

Eine weitere wichtige Folgerung ist diese: \emph{Sind \(\mathfrak{a}\) und \(\mathfrak{b}\) irgend zwei Ideale aus \(\mathfrak{K}\), so kann man ein zu \(\mathfrak{b}\) teilerfremdes Ideal \(\mathfrak{c}\) in \(\mathfrak{K}\) angeben, das mit \(\mathfrak{a}\) multipliziert ein Hauptideal \(\mathfrak{a}\cdot\mathfrak{c}=[\alpha]\) liefert.} Zum Beweise verstehen wir unter \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\cdots\), \(\mathfrak{p}_m\) die verschiedenen im Produkte \(\mathfrak{a}\cdot\mathfrak{b}\) aufgehenden Primideale. Legen wir für \(\mathfrak{a}\) die Darstellung \Go{or-eq-75-1}{(1)} zugrunde, so sind dann freilich die Exponenten \(\nu\) „nicht-negative“ ganze Zahlen, da das einzelne \(\nu\) verschwindet, wenn das betreffende \(\mathfrak{p}\) in \(\mathfrak{b}\), aber nicht in \(\mathfrak{a}\) aufgeht. Wir erklären nun \(m\) Ideale \(\mathfrak{d}_1\), \(\mathfrak{d}_2\), \(\cdots\), \(\mathfrak{d}_m\) durch:
\[\EqKey{or-eq-76-4}\left\{\begin{aligned}\mathfrak{d}_1&=\mathfrak{p}_2^{\nu_2+1}\cdot\mathfrak{p}_3^{\nu_3+1}\cdots\mathfrak{p}_m^{\nu_m+1},\\ \mathfrak{d}_2&=\mathfrak{p}_1^{\nu_1+1}\cdot\mathfrak{p}_3^{\nu_3+1}\cdots\mathfrak{p}_m^{\nu_m+1},\\ \hdotsfor{2}\\ \mathfrak{d}_m&=\mathfrak{p}_1^{\nu_1+1}\cdot\mathfrak{p}_2^{\nu_2+1}\cdots\mathfrak{p}_{m-1}^{\nu_{m-1}+1}.\end{aligned}\right.\tag{4}\]
Da diese Ideale teilerfremd sind, so können wir ihnen die \(m\) Zahlen \(\delta_1\), \(\delta_2\), \(\cdots\), \(\delta_m\) derart entnehmen, daß:
\[\EqKey{or-eq-76-5}\delta_1+\delta_2+\cdots+\delta_m=1\tag{5}\]
gilt. Weiter entnehmen wir aus \(\mathfrak{p}_1^{\nu_1}\) eine Zahl \(\pi_1\), die nicht in \(\mathfrak{p}_1^{\nu_1+1}\), enthalten ist, und verstehen unter \(\pi_2\), \(\pi_3\), \(\cdots\), \(\pi_m\) entsprechend aus \(\mathfrak{p}_2^{\nu_2}\), \(\mathfrak{p}_3^{\nu_3}\), \(\cdots\), \(\mathfrak{p}_m^{\nu_m}\) gewählte Zahlen. Aus den Zahlen \(\delta\) und \(\pi\) bilden wir die ganze Zahl:
\[\alpha=\delta_1\pi_1+\delta_2\pi_2+\cdots+\delta_m\pi_m.\tag{6}\]
Die \((m-1)\) Zahlen \(\delta_2\), \(\delta_3\), \(\cdots\), \(\delta_m\) sind zufolge \Go{or-eq-76-4}{(4)} in \(\mathfrak{p}_1^{\nu_1+1}\), also auch in \(\mathfrak{p}_1\) enthalten. Da \(1\) dem Ideale \(\mathfrak{p}_1\) nicht angehört, so ist auch \(\delta_1\) nicht in \(\mathfrak{p}_1\) enthalten [vgl. \Go{or-eq-76-5}{(5)}]. Die Zahl \(\pi_1\) ist zwar in \(\mathfrak{p}_1^{\nu_1}\), aber nicht in \(\mathfrak{p}_1^{\nu_1+1}\) enthalten. Das Hauptideal \([\delta_1\pi_1]\) ist demnach auch nur durch \(\mathfrak{p}_1^{\nu_1}\), aber nicht durch \(\mathfrak{p}_1^{\nu_1+1}\) teilbar, so daß \(\delta_1\pi_1\) zwar in \(\mathfrak{p}_1^{\nu_1}\), aber nicht in \(\mathfrak{p}_1^{\nu_1+1}\) auftritt. Da die Zahlen \(\delta_2\pi_2\), \(\cdots\), \(\delta_m\pi_m\) in \(\mathfrak{p}_1^{\nu_1+1}\) und also in \(\mathfrak{p}_1^{\nu_1}\) enthalten sind, so ist \(\alpha\) in \(\mathfrak{p}_1^{\nu_1}\), aber nicht in \(\mathfrak{p}_1^{\nu_1+1}\) enthalten. Indem man diese Betrachtung auf die Primideale \(\mathfrak{p}_2\), \(\mathfrak{p}_3\), \(\cdots\), \(\mathfrak{p}_m\) entsprechend ausdehnt, ergibt sich, daß \([\alpha]\) durch \(\mathfrak{a}\) teilbar ist, daß aber keines der Primideale \NFolio{FR3}{23}\(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\cdots\), \(\mathfrak{p}_m\) in höherer Potenz in \([\alpha]\) aufgeht als in \(\mathfrak{a}\). Schreiben wir demnach \([\alpha]=\mathfrak{a}\cdot\mathfrak{c}\), so ist \(\mathfrak{c}\) durch keines der Primideale \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\cdots\), \(\mathfrak{p}_m\) teilbar, also ist \(\mathfrak{c}\) teilerfremd gegen \(\mathfrak{b}\), was zu beweisen war.

Denken wir, was stets möglich ist (vgl. \Go{or-f-FR3-17}{S. 17}), das Ideal \(\mathfrak{b}\) von vornherein so gewählt, daß auch \(\mathfrak{a}\cdot\mathfrak{b}=[\alpha']\) ein Hauptideal ist, so ist \(\mathfrak{a}\) der größte gemeinschaftliche Teiler der beiden Hauptideale \([\alpha]\) und \([\alpha']\), und wir gelangen zu dem wichtigen Satze: \emph{Jedes Ideal \(\mathfrak{a}\) von \(\mathfrak{K}\) läßt sich als größter gemeinschaftlicher Teiler von zwei Hauptidealen \([\alpha]\), \([\alpha']\) dieses Körpers darstellen, so daß \(\mathfrak{a}=[\alpha,\ \alpha']\) ist und also alle Zahlen von \(\mathfrak{a}\) in zweien unter ihnen, \(\alpha\) und \(\alpha'\), in der Gestalt \((\lambda\alpha+\lambda'\alpha')\) mit irgendwelchen ganzen Zahlen \(\lambda\), \(\lambda'\) aus \(\mathfrak{K}\) darstellbar sind.} Dieser Satz wurde bereits \Go{or-f-FR3-16}{S. 16} genannt.

\Head{\SecKey{1.1-s14}\HeadMark{1.1-h78}{§ 14. Basen eines Ideals}§ 14. Basen eines Ideals.}
Eine Basis eines Ideals \(\mathfrak{a}\) im Körper \(n^{\text{ten}}\) Grades \(\mathfrak{K}\) wurde von \(n\) Zahlen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) aus \(\mathfrak{a}\) einer absolut kleinsten nicht-verschwindenden Diskriminante \(D(\alpha_1,\penalty300 \ \alpha_2,\penalty300 \ \cdots,\penalty300 \ \alpha_n)\) gebildet. Durch diese Basis ist jede Zahl \(\alpha\) aus \(\mathfrak{a}\) in der Gestalt:
\[\EqKey{or-eq-79-1}\alpha=e_1\alpha_1+e_2\alpha_2+\cdots+e_n\alpha_n\tag{1}\]
mittels rationaler ganzer Zahlen \(e\) darstellbar, und zwar nur auf eine Art. Auch ist jeder Ausdruck \Go{or-eq-79-1}{(1)} mit rationalen ganzen \(e\) eine Zahl aus \(\mathfrak{a}\). \emph{Umgekehrt ist jedes System von \(n\) Zahlen \(\alpha_1'\), \(\alpha_2'\), \(\cdots\), \(\alpha_n'\) aus \(\mathfrak{a}\), in dem alle ganzen Zahlen von \(\mathfrak{a}\) linear und homogen mit rationalen ganzen Koeffizienten darstellbar sind, notwendig eine Basis von \(\mathfrak{a}\).} Es sind nämlich insbesondere auch die Zahlen der ersten Basis durch \(n\) Gleichungen:
\[\alpha_i=e_{i1}\alpha_1'+e_{i2}\alpha_2'+\cdots+e_{in}\alpha_n',\quad i=1,\ 2,\ \cdots,\ n\tag{2}\]
darstellbar. Hieraus folgt:
\[D(\alpha_1,\ \alpha_2,\ \cdots,\ \alpha_n)=|e_{ik}|^2\cdot D(\alpha_1',\ \alpha_2',\ \cdots,\ \alpha_n').\]
Da nun die beiden Faktoren rechts rationale ganze Zahlen sind und \(D(\alpha_1',\penalty300 \ \alpha_2',\penalty300 \ \cdots,\penalty300 \ \alpha_n')\) absolut nicht kleiner sein kann als \(D(\alpha_1,\penalty300 \ \alpha_2,\penalty300 \ \cdots,\penalty300 \ \alpha_n)\), so folgt:
\[|e_{ik}|=\pm 1,\quad D(\alpha_1',\ \alpha_2',\ \cdots,\ \alpha_n')=D(\alpha_1,\ \alpha_2,\ \cdots,\ \alpha_n).\]
Die Behauptung ist damit eingelöst, und wir erkennen, \emph{daß jede auf die \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) auszuübende lineare homogene Substitution mit rationalen ganzen Koeffizienten der Determinante \(+1\) oder \(-1\) wieder zu einer Basis von \(\mathfrak{a}\) führt.}

Es soll nun aus den Zahlen \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) einer Körperbasis eine besonders einfach gebaute Idealbasis hergestellt werden. Es gibt in \(\mathfrak{a}\) für jedes \(i=1\), \(2\), \(\cdots\), \(n\) Zahlen \(\alpha\) der Gestalt:
\[\EqKey{or-eq-80-3}\alpha=e_1\beta_1+e_2\beta_2+\cdots+e_i\beta_i\tag{3}\] \NFolio{FR3}{24}und zwar insbesondere auch solche mit \(e_i\neq 0\). Nach dem zweiten Satze von \Go{or-1.1-s10}{§ 10} (\Go{or-f-FR3-17}{S. 17}) kommen nämlich in \(\mathfrak{a}\) nicht-verschwindende rationale ganze Zahlen vor. Ist aber \(e_i\) eine solche Zahl, so findet sich auch \(e_i\beta_i\) in \(\mathfrak{a}\). Wir nennen nun für den einzelnen Index \(i\) das System aller Zahlen \Go{or-eq-80-3}{(3)}, die in \(\mathfrak{a}\) auftreten, \(\mathfrak{A}_i\). Die kleinste positive Zahl \(e_i\), die bei den Zahlen \Go{or-eq-80-3}{(3)} von \(\mathfrak{A}_i\) auftritt, heiße \(h_{ii}\). Sie finde sich z. B. bei der Zahl:
\[\alpha_i=h_{i1}\beta_1+h_{i2}\beta_2+\cdots+h_{ii}\beta_i\tag{4}\]
unseres Systems \(\mathfrak{A}_i\). Da sich die Zahlen von \(\mathfrak{A}_i\) bei Addition und Subtraktion reproduzieren, so ist in jeder Zahl von \(\mathfrak{A}_i\) der letzte Koeffizient \(e_i\) ein Vielfaches von \(h_{ii}\). Gäbe es nämlich in \(\mathfrak{A}_i\) eine Zahl \Go{or-eq-80-3}{(3)} mit \(e_i\not\equiv 0 \pmod{h_{ii}}\), so könnten wir aus ihr durch Zusatz oder Abzug eines Multiplums von \(\alpha_i\) eine Zahl \Go{or-eq-80-3}{(3)} von \(\mathfrak{A}_i\) mit \(0<e_i<h_{ii}\) herstellen, entgegen der Annahme über \(h_{ii}\). Da hiernach bei jeder Zahl \Go{or-eq-80-3}{(3)} aus \(\mathfrak{A}_i\) der Koeffizient \(e_i\) gleich einem Produkte \(c_ih_{ii}\) mit rationalem ganzen \(c_i\) ist, so gewinnen wir aus \(\alpha\) in der Differenz \((\alpha-c_i\alpha_i)\) eine in \(\mathfrak{A}_{i-1}\) enthaltene Zahl. War \(\alpha\) ohnehin schon in \(\mathfrak{A}_{i-1}\) enthalten, so ist hier \(c_i=0\) zu nehmen.

Ist nun \(\alpha\) irgend eine Zahl aus \(\mathfrak{a}=\mathfrak{A}_n\), so bilden wir aus ihr die in \(\mathfrak{A}_{n-1}\) enthaltene Differenz \((\alpha-c_n\alpha_n)\), aus ihr sodann weiter die in \(\mathfrak{A}_{n-2}\) enthaltene Differenz \((\alpha-c_n\alpha_n-c_{n-1}\alpha_{n-1})\) usw. Nach \((n-1)\) Schritten bleibt eine in \(\mathfrak{A}_1\) enthaltene Differenz, die die Gestalt \(c_1\alpha_1\) hat. Für die Zahl \(\alpha=0\) aus \(\mathfrak{a}\) sind natürlich alle Zahlen \(c\) gleich \(0\) zu nehmen. Wir gelangen zu dem Satze: \emph{Für jedes Ideal \(\mathfrak{a}\) von \(\mathfrak{K}\) kann man eine Basis \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) bilden, deren Zahlen sich in einer zuvor ausgewählten Körperbasis \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) so darstellen:}
\[\EqKey{or-eq-81-5}\left\{\begin{aligned}\alpha_1&=h_{11}\beta_1,\\ \alpha_2&=h_{21}\beta_1+h_{22}\beta_2,\\ \alpha_3&=h_{31}\beta_1+h_{32}\beta_2+h_{33}\beta_3,\\ \hdotsfor{2},\\ \alpha_n&=h_{n1}\beta_1+h_{n2}\beta_2+\cdots+h_{nn}\beta_n;\end{aligned}\right.\tag{5}\]
\emph{die \(h\) sind rationale ganze Zahlen, und insbesondere sind die \(h_{11}\), \(h_{22}\), \(\cdots\), \(h_{nn}\) positiv.} Eine solche Basis möge als eine „Normalbasis“ von \(\mathfrak{a}\) bezeichnet werden, wobei zu beachten ist, daß diese Benennung, da sie sich auf eine zuvor ausgewählte Körperbasis \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) stützt, keine absolute Bedeutung besitzt.

\Head{\SecKey{1.1-s15}\HeadMark{1.1-h82}{§ 15. Normen und Kongruenzen}§ 15. Normen und Kongruenzen.}
Bilden \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) eine Körperbasis und \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) eine Basis des Ideals \(\mathfrak{a}\), so ist die positiv genommene Wurzel:
\[\EqKey{or-eq-83-1}\sqrt{\frac{D(\alpha_1,\ \alpha_2,\ \cdots,\ \alpha_n)}{D(\beta_1,\ \beta_2,\ \cdots,\ \beta_n)}}\tag{1}\]
eine von der Auswahl der Basen unabhängige, für das Ideal \(\mathfrak{a}\) von \(\mathfrak{K}\) charakteristische rationale ganze positive Zahl, die die „Norm“ des \NFolio{FR3}{25}Ideals \(\mathfrak{a}\) genannt und durch \(N(\mathfrak{a})\) bezeichnet wird. Bei Gebrauch der Normalbasis \Go{or-eq-81-5}{(5)} \Go{or-f-FR3-24}{S. 24} hat man einfach:
\[N(\mathfrak{a})=h_{11}\cdot h_{22}\cdot h_{33}\cdots h_{nn}.\tag{2}\]
Für ein Hauptideal gilt der Satz: \emph{Die Norm eines Hauptideals \([\alpha]\) ist gleich der absolut genommenen Norm der Zahl \(\alpha\):}
\[\EqKey{or-eq-83-3}N([\alpha])=|N(\alpha)|.\tag{3}\]
Eine Basis von \([\alpha]\) hat man nämlich in den Zahlen \(\alpha\beta_1\), \(\alpha\beta_2\), \(\cdots\), \(\alpha\beta_n\). Für die nach \Go{or-f-FR3-10}{S. 10} aufzustellende Diskriminante dieses Zahlsystems findet man in der Tat:
\[D(\alpha\beta_1,\ \alpha\beta_2,\ \cdots,\ \alpha\beta_n)=(\alpha\cdot\alpha'\cdot\alpha''\cdots\alpha^{(n-1)})^2\cdot D(\beta_1,\ \beta_2,\ \cdots,\ \beta_n),\]
wo in der ersten Klammer rechts das Produkt der \(n\) konjugierten Zahlen \(\alpha\), \(\alpha'\), \(\cdots\), \(\alpha^{(n-1)}\), also die Norm \(N(\alpha)\) steht.

Um allgemein die Bedeutung von \(N(\mathfrak{a})\) darzulegen, geben wir folgende Erklärung: Zwei ganze Zahlen \(\beta\) und \(\gamma\) aus \(\mathfrak{K}\) heißen bezüglich des „Moduls“ \(\mathfrak{a}\) oder kurz „\(\mkern-8mu\mon{\mathfrak{a}}\) kongruent“, in Zeichen:
\[\EqKey{or-eq-84-4}\beta\equiv\gamma \pmod{\mathfrak{a}},\tag{4}\]
falls die Differenz \((\beta-\gamma)\) in \(\mathfrak{a}\) enthalten ist. Für ein Hauptideal \(\mathfrak{a}=[\alpha]\) läuft die Kongruenz \Go{or-eq-84-4}{(4)} natürlich auf die schon \Go{or-f-FR3-18}{S. 18} eingeführte Kongruenz \(\beta\equiv\gamma \pmod{\alpha}\) hinaus. Mit den Kongruenzen \Go{or-eq-84-4}{(4)} kann man genau so rechnen, wie mit den Kongruenzen der rationalen Zahlentheorie. Aus den \(\mkern-8mu\mon{\mathfrak{a}}\) gültigen Kongruenzen \(\beta\equiv\gamma\) und \(\beta'\equiv\gamma'\) folgert man z. B. leicht die Kongruenzen:
\[\beta\pm\beta'\equiv\gamma\pm\gamma',\quad \beta\beta'\equiv\gamma\gamma' \pmod{\mathfrak{a}}\]

Fassen wir alle \(\mkern-8mu\mon{\mathfrak{a}}\) kongruenten ganzen Zahlen von \(\mathfrak{K}\) in eine „Zahlklasse“ zusammen, so gilt der Satz: \emph{Es gibt \(\mkern-8mu\mon{\mathfrak{a}}\) im ganzen \(N(\mathfrak{a})\) verschiedene Zahlklassen.} Bei Benutzung der Normalbasis \Go{or-eq-81-5}{(5)} \Go{or-f-FR3-24}{S. 24} und der zugrunde liegenden Körperbasis \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) haben wir nämlich in den \(N(\mathfrak{a})\) Zahlen:
\[\EqKey{or-eq-85-5}\left\{\begin{gathered}e_1\beta_1+e_2\beta_2+\cdots+e_n\beta_n,\\ 0\leqq e_1<h_{11},\quad 0\leqq e_2<h_{22},\quad \cdots,\quad 0\leqq e_n<h_{nn}\end{gathered}\right.\tag{5}\]
ein volles System inkongruenter Zahlen \(\mkern-8mu\mon{\mathfrak{a}}\). Die Differenz zweier verschiedenen Zahlen \Go{or-eq-85-5}{(5)}:
\[\EqKey{or-eq-85-6}(e\Sic{7}-e_1')\beta_1+(e_2-e_2')\beta_2+\cdots+(e_n-e_n')\beta_n\tag{6}\]
hat nicht lauter verschwindende Koeffizienten. Der letzte nicht verschwindende Koeffizient \((e_i-e_i')\) kann aber nicht durch \(h_{ii}\) teilbar sein, so daß die Zahl \Go{or-eq-85-6}{(6)} nicht im System \(\mathfrak{A}_i\) (vgl. \Go{or-f-FR3-24}{S. 24}) und also auch nicht in \(\mathfrak{a}\) enthalten sein kann. Andererseits kann man jede ganze Zahl aus \(\mathfrak{K}\), indem man nach und nach geeignete Multipla \(c_n\alpha_n\), \(c_{n-1}\alpha_{n-1}\), \(\cdots\) der Zahlen der Normalbasis abzieht, auf eine der \(N(\mathfrak{a})\) Zahlen \Go{or-eq-85-5}{(5)} reduzieren, so daß jede ganze Zahl von \(\mathfrak{K}\) mit einer der Zahlen \Go{or-eq-85-5}{(5)} \(\mkern-8mu\mon{\mathfrak{a}}\) kongruent ist.

Ein „Repräsentantensystem“ \(\mkern-8mu\mon{\mathfrak{a}}\) für alle ganzen Zahlen von \(\mathfrak{K}\) werde durch die Zahlen \(\varkappa_1\), \(\varkappa_2\), \(\cdots\), \(\varkappa_N\) geliefert, wo \(N=N(\mathfrak{a})\) ist. \NFolio{FR3}{26}Dann sind auch keine zwei unter den \(n\Sic{8}\) Zahlen \(\varkappa_1+1\), \(\varkappa_2+1\), \(\cdots\), \(\varkappa_N+1\) \(\mkern-8mu\mon{\mathfrak{a}}\) kongruent, so daß auch diese letzten \(n\Sic{9}\) Zahlen ein Repräsentantensystem bilden. Daraus folgt:
\[(\varkappa_1+1)+(\varkappa_2+1)+\cdots+(\varkappa_N+1)\equiv\varkappa_1+\varkappa_2+\cdots+\varkappa_N \pmod{\mathfrak{a}}\]
und damit \(N(\mathfrak{a})\equiv 0 \pmod{\mathfrak{a}}\). Unter Benutzung des zweiten Satzes von \Go{or-1.1-s11}{§ 11} (\Go{or-f-FR3-18}{S. 18}) ergibt sich: \emph{Im Ideal \(\mathfrak{a}\) ist die positive ganze Zahl \(N(\mathfrak{a})\) enthalten, so daß es für gegebenen Wert der Norm \(N(\mathfrak{a})\) nur endlich viele Ideale \(\mathfrak{a}\) in \(\mathfrak{K}\) gibt.}

Es gilt die Regel:
\[\EqKey{or-eq-87-7}N(\mathfrak{a}\cdot\mathfrak{p})=N(\mathfrak{a})\cdot N(\mathfrak{p}),\tag{7}\]
wo \(\mathfrak{a}\) ein beliebiges Ideal und \(\mathfrak{p}\) ein Primideal aus \(\mathfrak{K}\) ist. Zum Beweise wählen wir aus \(\mathfrak{a}\) eine nicht in \(\mathfrak{a}\cdot\mathfrak{p}\) enthaltene Zahl \(\alpha\). Dann ist \([\alpha]=\mathfrak{a}\cdot\mathfrak{b}\), wo \(\mathfrak{b}\) teilerfremd gegen \(\mathfrak{p}\) ist. Repräsentantensysteme \(\mkern-8mu\mon{\mathfrak{a}}\) und \(\mkern-8mu\mon{\mathfrak{p}}\) seien:
\[\varkappa_1,\ \varkappa_2,\ \cdots,\ \varkappa_N,\quad \pi_1,\ \pi_2,\ \cdots,\ \pi_P,\]
wo \(N=N(\mathfrak{a})\) und \(P=N(\mathfrak{p})\) ist. Die Regel \Go{or-eq-87-7}{(7)} wird bewiesen sein, wenn wir zeigen können, daß in:
\[\EqKey{or-eq-87-8}\varkappa_l+\alpha\pi_m,\quad l=1,\ 2,\ \cdots,\ N,\quad m=1,\ 2,\ \cdots,\ P\tag{8}\]
ein Repräsentantensystem \(\mkern-8mu\mon{\mathfrak{a}\cdot\mathfrak{p}}\) vorliegt.

Wir zeigen erstlich, daß zwei verschiedene Zahlen \Go{or-eq-87-8}{(8)} \(\mkern-8mu\mon{\mathfrak{a}\cdot\mathfrak{p}}\) nicht kongruent sein können. Gilt aber:
\[\EqKey{or-eq-88-9}\varkappa_{l'}+\alpha\pi_{m'}\equiv\varkappa_l+\alpha\pi_m \pmod{\mathfrak{a}\cdot\mathfrak{p}},\tag{9}\]
so gilt diese Kongruenz auch \(\mkern-8mu\mon{\mathfrak{a}}\), und es folgt, da \(\alpha\) in \(\mathfrak{a}\) enthalten ist, \(\varkappa_{l'}\equiv\varkappa_l \pmod{\mathfrak{a}}\) und damit \(\varkappa_{l'}=\varkappa_l\). Aus \Go{or-eq-88-9}{(9)} folgt weiter:
\[\alpha(\pi_{m'}-\pi_m)\equiv 0, \pmod{\mathfrak{a}\cdot\mathfrak{p}},\]
so daß \(\mathfrak{a}\cdot\mathfrak{p}\) Teiler von:
\[[\alpha(\pi_{m'}-\pi_m)]=[\alpha]\cdot[\pi_{m'}-\pi_m]=\mathfrak{a}\cdot\mathfrak{b}\cdot[\pi_{m'}-\pi_m]\]
ist. Also geht \(\mathfrak{p}\) in \(\mathfrak{b}\cdot[\pi_{m'}-\pi_m]\) auf und, da \(\mathfrak{b}\) und \(\mathfrak{p}\) teilerfremd sind, auch in \([\pi_{m'}-\pi_m]\). Es folgt \(\pi_{m'}\equiv\pi_m \pmod{\mathfrak{p}}\), also \(\pi_{m'}=\pi_m\), wie gezeigt werden sollte.

Zweitens muß jede ganze Zahl \(\beta\) von \(\mathfrak{K}\) mit einer Zahl \Go{or-eq-87-8}{(8)} \(\mkern-8mu\mon{\mathfrak{a}\cdot\mathfrak{p}}\) kongruent sein. Gehört \(\beta\) \(\mkern-8mu\mon{\mathfrak{a}}\) in die Klasse von \(\varkappa_l\), so ist \(\beta=\varkappa_l+\alpha'\), wo \(\alpha'\) in \(\mathfrak{a}\) enthalten ist. Die im größten gemeinschaftlichen Teiler \(\mathfrak{a}\) von \(\mathfrak{a}\cdot\mathfrak{b}=[\alpha]\) und \(\mathfrak{a}\cdot\mathfrak{p}\) enthaltene Zahl \(\alpha'\) ist nach \Go{or-eq-67-2}{(2)} \Go{or-f-FR3-19}{S. 19} als Summe:
\[\alpha'=\delta\alpha+\gamma\]
einer Zahl \(\delta\alpha\) aus \([\alpha]\) und einer Zahl \(\gamma\) aus \(\mathfrak{a}\cdot\mathfrak{p}\) darstellbar. Gehört \(\delta\) \(\mkern-8mu\mon{\mathfrak{p}}\) zur Klasse von \(\pi_m\), so gilt \(\delta=\pi_m+\pi\), wo \(\pi\) in \(\mathfrak{p}\) enthalten ist. Man findet:
\[\alpha'=\alpha\pi_m+\alpha\pi+\gamma,\quad \beta=\varkappa_l+\alpha\pi_m+(\alpha\pi+\gamma)\]
und daraus, wie zu beweisen war, \(\beta\equiv\varkappa_l+\alpha\pi_m \pmod{\mathfrak{a}\cdot\mathfrak{p}}\), da \(\gamma\) und \(\alpha\pi\) in \(\mathfrak{a}\cdot\mathfrak{p}\) enthalten sind.

\NFolio{FR3}{27}Aus \Go{or-eq-87-7}{(7)} ergibt sich leicht durch vollständige Induktion der allgemeine Satz: \emph{Die Norm des Produkts irgend zweier Ideale \(\mathfrak{a}\) und \(\mathfrak{b}\) von \(\mathfrak{K}\) ist gleich dem Produkte der Normen von \(\mathfrak{a}\) und \(\mathfrak{b}\).}
\[\EqKey{or-eq-90-10}N(\mathfrak{a}\cdot\mathfrak{b})=N(\mathfrak{a})\cdot N(\mathfrak{b}).\tag{10}\]
Der Satz sei richtig, wenn \(\mathfrak{b}\) weniger als \(\nu\) Primidealteiler hat. Dann gilt er auch noch, wenn \(\mathfrak{b}\) \(\nu\) Primidealteiler hat. Im letzteren Falle schreibe man \(\mathfrak{b}=\mathfrak{p}\cdot\mathfrak{c}\), wo \(\mathfrak{p}\) einer dieser Teiler ist. Dann hat \(\mathfrak{c}\) nur \((\nu-1)\) Primidealteiler, und also hat man folgende Kette von Gleichungen:
\[\begin{gathered}N(\mathfrak{a}\cdot\mathfrak{b})=N\left(\mathfrak{a}\cdot(\mathfrak{p}\cdot\mathfrak{c})\right)=N\left((\mathfrak{a}\cdot\mathfrak{p})\cdot\mathfrak{c}\right)=N(\mathfrak{a}\cdot\mathfrak{p})\cdot N(\mathfrak{c})\\ =N(\mathfrak{a})\cdot N(\mathfrak{p})\cdot N(\mathfrak{c})=N(\mathfrak{a})\cdot N(\mathfrak{p}\cdot\mathfrak{c})=N(\mathfrak{a})\cdot N(\mathfrak{b}).\end{gathered}\]
Man hat nur noch zu beachten, daß der Satz für \(\nu=1\) in \Go{or-eq-87-7}{(7)} bewiesen ist.

\Head{\SecKey{1.1-s16}\HeadMark{1.1-h91}{§ 16. Aufstellung von Hilfssätzen}§ 16. Aufstellung von Hilfssätzen.}
Den Betrachtungen über Zerlegung einer rationalen Primzahl \(p\) in Primideale des Körpers \(\mathfrak{K}\) schicken wir zwei Hilfssätze voraus. \emph{Sind \(\gamma_1\), \(\gamma_2\), \(\cdots\), \(\gamma_n\) irgendwelche \(n\) ganze Zahlen von \(\mathfrak{K}\), und ist:}
\[\EqKey{or-eq-92-1}\alpha=c_1\gamma_2\Sic{10}+c_2\gamma_2+\cdots+c_n\gamma_n\tag{1}\]
\emph{mit \(n\) rationalen Brüchen \(c\) des Hauptnenners \(h\) eine ganze Zahl, so ist die Diskriminante \(D(\gamma_1,\penalty300 \ \gamma_2,\penalty300 \ \cdots,\penalty300 \ \gamma_n)\) durch \(h^2\) teilbar.} Verschwindet diese Diskriminante, so ist der Satz selbstverständlich. Verschwindet sie nicht, so stellen wir die \(\gamma\) in der Körperbasis \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) dar:
\[\gamma_i=e_{i1}\beta_1+e_{i2}\beta_2+\cdots+e_{in}\beta_n,\quad i=1,\ 2,\ \cdots,\ n.\]
Die Determinante \(e=|e_{ik}|\) ist jetzt von \(0\) verschieden und natürlich rational und ganz, und man hat:
\[D(\gamma_1,\ \gamma_2,\ \cdots,\ \gamma_n)=e^2.\mathbf{D},\tag{2}\]
wo \(\mathbf{D}\) die Grundzahl von \(\mathfrak{K}\) ist. Hiernach ist \(D(\gamma_1,\penalty300 \ \gamma_2,\penalty300 \ \cdots,\penalty300 \ \gamma_n)\) jedenfalls durch \(e^2\) teilbar. Wegen \(e\neq 0\) ist jede ganze Zahl von \(\mathfrak{K}\) linear und homogen in den \(\gamma_1\), \(\gamma_2\), \(\cdots\), \(\gamma_n\) darstellbar mit Koeffizienten, die, soweit sie nicht rationale ganze Zahlen sind, doch rationale Brüche mit einem in \(e\) aufgehenden Hauptnenner sind. Die in \Go{or-eq-92-1}{(1)} dargestellte ganze Zahl \(\alpha\) hat rationale Koeffizienten \(c\) des Hauptnenners \(h\). Also geht \(h\) in \(e\), \(h^2\) in \(e^2\) und damit in \(D(\gamma_1,\penalty300 \ \gamma_2,\penalty300 \ \cdots,\penalty300 \ \gamma_n)\) auf.

Sind \(\alpha\) und \(\beta\) irgendwelche ganze Zahlen, so gilt:
\[\EqKey{or-eq-93-3}(\alpha+\beta)^p\equiv\alpha^p+\beta^p \pmod{p}\tag{3}\]
für jede rationale Primzahl \(p\), da die Binomialkoeffizienten \(\binom{p}{1}\), \(\binom{p}{2}\), \(\cdots\), \(\binom{p}{p-1}\) Multipla von \(p\) sind\Fn{Die Kongruenz \Go{or-eq-93-3}{(3)} bezieht sich natürlich auf den Zahlkörper \((\mathfrak{R},\ \alpha,\ \beta)\).}. Man verallgemeinert die Regel \Go{or-eq-93-3}{(3)} leicht zu:
\[\EqKey{or-eq-93-4}(\alpha+\beta+\gamma+\cdots)^p\equiv\alpha^p+\beta^p+\gamma^p+\cdots \pmod{p},\tag{4}\] \NFolio{FR3}{28}wo \(\alpha\), \(\beta\), \(\gamma\), \(\cdots\) irgendwelche ganze Zahlen sind. Bilden wir diese Kongruenz speziell für \(n\) konjugierte ganze Zahlen \(\alpha\), \(\alpha'\), \(\alpha''\), \(\cdots\), \(\alpha^{(n-1)}\), deren erste unserem Körper \(\mathfrak{K}\) angehört, so ergibt sich für die Spuren von \(\alpha\) und \(\alpha^p\):
\[\left(S(\alpha)\right)^p\equiv S(\alpha^p) \pmod{p},\]
und man findet, da nach dem \Sp{Fermat}schen Satze der rationalen Zahlentheorie \(\left(S(\alpha)\right)^p\) \(\mkern-8mu\mon{p}\) mit \(S(\alpha)\) kongruent ist:
\[\EqKey{or-eq-93-5}S(\alpha)\equiv S(\alpha^p) \pmod{p}.\tag{5}\]

Die Diskriminante \(D(\alpha_1,\penalty300 \ \alpha_2,\penalty300 \ \cdots,\penalty300 \ \alpha_n)\) von irgendwelchen \(n\) ganzen Zahlen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) aus \(\mathfrak{K}\) läßt sich nach \Go{or-eq-42-8}{(8)} \Go{or-f-FR3-11}{S. 11} durch die Spuren der Produkte der \(\alpha\) zu zweien darstellen. Demnach gelangen wir auf Grund von \Go{or-eq-93-5}{(5)} zu dem zweiten Hilfssatz: \emph{Für irgend \(n\) ganze Zahlen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) von \(\mathfrak{K}\) gilt, unter \(p\) eine rationale Primzahl verstanden:}
\[\EqKey{or-eq-94-6}D(\alpha_1,\ \alpha_2,\ \cdots,\ \alpha_n)\equiv D(\alpha_1^p,\ \alpha_2^p,\ \cdots,\ \alpha_n^p) \pmod{p}.\tag{6}\]

\Head{\SecKey{1.1-s17}\HeadMark{1.1-h95}{§ 17. Zerlegung rationaler Primzahlen in Primideale}§ 17. Zerlegung rationaler Primzahlen in Primideale\Fn{Man sagt, eine ganze Zahl \(\alpha\) sei durch ein Ideal \(\mathfrak{a}\) teilbar, wenn \(\mathfrak{a}\) in dem Hauptideal \([\alpha]\) aufgeht. Im entsprechenden Sinne gebraucht man die Aussage, ein Ideal \(\mathfrak{a}\) sei durch eine ganze Zahl \(\alpha\) teilbar.}.}
Die kleinste positive rationale ganze Zahl, die in einem Ideale \(\mathfrak{a}\) von \(\mathfrak{K}\) auftritt, werde mit \(a\) bezeichnet. Dann sind die gesamten rationalen ganzen Zahlen, die in \(\mathfrak{a}\) auftreten, \(0\), \(\pm a\), \(\pm 2a\), \(\pm 3a\), \(\cdots\). Daß sich alle Multipla von \(a\) im Ideale \(\mathfrak{a}\) finden, ist einleuchtend. Fände sich aber noch mindestens eine weitere rationale ganze Zahl, so würde auch noch eine Zahl der Reihe \(1\), \(2\), \(\cdots\), \(a-1\) in \(\mathfrak{a}\) vorkommen, entgegen der Annahme über \(a\). Nach \Go{or-f-FR3-26}{S. 26} findet sich in \(\mathfrak{a}\) auch die Zahl \(N(\mathfrak{a})\). Da andererseits \(\mathfrak{a}\) in \([a]\) und also \(N(\mathfrak{a})\) in \(N([a])=a^n\) aufgeht, so folgt: \emph{Die Norm \(N(\mathfrak{a})\) des Ideals \(\mathfrak{a}\) ist ein in \(a^n\) aufgehendes Multiplum von \(a\), unter \(a\) die kleinste positive rationale ganze Zahl von \(\mathfrak{a}\) verstanden.}

Es gilt der Satz: \emph{Die kleinste positive rationale Zahl, die in einem Primideale \(\mathfrak{p}\) auftritt, ist eine rationale Primzahl \(p\).} Man nehme dem Satze zuwider an, die zu \(\mathfrak{p}\) gehörende Zahl \(a\) sei gleich \(a_1\cdot a_2\), wo \(a_1\) und \(a_2\) rational, ganz, positiv und \(>1\) sind. Da \(\mathfrak{p}\) in \([a]=[a_1]\cdot[a_2]\) aufgeht, so ist wenigstens eines der Ideale \([a_1]\), \([a_2]\), etwa \([a_1]\), durch \(\mathfrak{p}\) teilbar. Dann würde die Zahl \(a_1\) aus der Reihe \(2\), \(3\), \(4\), \(\cdots\), \(a-1\) entgegen der Annahme über \(a\) in \(\mathfrak{p}\) auftreten. Wir benutzen für das Primideal \(\mathfrak{p}\) als Bezeichnung der kleinsten positiven rationalen Zahl in \(\mathfrak{p}\) hinfort \(p\) statt \(a\) und notieren den Satz: \emph{Unter \(p\) die rationale Primzahl verstanden, die als kleinste positive rationale Zahl im Primideale \(\mathfrak{p}\) enthalten ist, hat man für \(N(\mathfrak{p})\) die Darstellung:}
\[\EqKey{or-eq-97-1}N(\mathfrak{p})=p^{\lambda},\tag{1}\]
\emph{wo \(\lambda\) eine Zahl aus der Reihe \(1\), \(2\), \(3\), \(\cdots\), \(n\) ist, die als „Grad“ des Primideals \(\mathfrak{p}\) bezeichnet wird.}

\NFolio{FR3}{29}Wir nennen \(\nu\) ganze Zahlen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_{\nu}\) aus \(\mathfrak{K}\) „\(\mkern-8mu\mon{\mathfrak{p}}\) in \(\mathfrak{R}\) linear-unabhängig“, falls die Kongruenz:
\[e_1\alpha_1+e_2\alpha_2+\cdots+e_{\nu}\alpha_{\nu}\equiv 0 \pmod{\mathfrak{p}}\]
in rationalen ganzen Zahlen \(e\) nur dadurch befriedigt werden kann, daß alle \(\nu\) Zahlen \(e\equiv 0 \pmod{p}\) genommen werden. Dann besteht der Satz: \emph{Unter den Zahlen \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) einer Körperbasis gibt es genau \(\lambda\) \(\mkern-8mu\mon{\mathfrak{p}}\) in \(\mathfrak{R}\) linear-unabhängige.} Wir denken die Zahlen \(\beta\) so angeordnet, daß \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_{\mu}\) \(\mkern-8mu\mon{\mathfrak{p}}\) in \(\mathfrak{R}\) linear-unabhängig sind, während der Zusatz einer weiteren Zahl \(\beta\) ein \(\mkern-8mu\mon{\mathfrak{p}}\) in \(\mathfrak{R}\) nicht mehr linear-unabhängiges System von \((\mu+1)\) Zahlen liefert. Da nicht alle Zahlen \(\beta\) in \(\mathfrak{p}\) enthalten sind, so ist \(1\leqq\mu\leqq n\), und man hat, wie leicht festgestellt wird, für jede der \((n-\mu)\) Zahlen \(\beta_{\mu+1}\), \(\beta_{\mu+2}\), \(\cdots\), \(\beta_n\) eine Kongruenz:
\[\beta_{\mu+i}\equiv e_{i1}\beta_1+e_{i2}\beta_2+\cdots+e_{i\mu}\beta_{\mu},\quad i=1,\ 2,\ \cdots,\ n-\mu\]
\(\mkern-8mu\mon{\mathfrak{p}}\) mit rationalen ganzen Zahlen \(e\). Daraus folgt für jede ganze Zahl \(\alpha\) aus \(\mathfrak{K}\), wie man leicht erkennt, eine Darstellung:
\[\alpha\equiv e_1\beta_1+e_2\beta_2+\cdots+e_{\mu}\beta_{\mu} \pmod{\mathfrak{p}}\]
mit rationalen ganzen \(\mkern-8mu\mon{p}\) eindeutig bestimmten Zahlen \(e\). Man gewinnt aber offenbar ein Repräsentantensystem für alle \(\mkern-8mu\mon{\mathfrak{p}}\) inkongruenten Zahlklassen, falls man hier die \(\mu\) Zahlen \(e\) auf das Intervall \(0\leqq e<p\) einschränkt. Also ist die Anzahl dieser Zahlklassen gleich \(p^{\mu}\), so daß \(\mu=\lambda\) sein muß. Daraus geht der zu beweisende Satz hervor.

Das Hauptideal \([p]\) zerfalle nun in das Produkt von \(m\) Primidealen:
\[\EqKey{or-eq-99-2}[p]=\mathfrak{p}_1\cdot\mathfrak{p}_2\cdots\mathfrak{p}_m,\tag{2}\]
unter denen das eben mit \(\mathfrak{p}\) bezeichnete auftritt. Jedes dieser \(m\) Primideale enthält \(p\) als kleinste positive rationale Zahl; denn es enthält \(p\), so daß die kleinste positive rationale ganze Zahl des Ideals in \(p\) aufgehen muß\Fn{Die Zahl \(1\) kommt nicht vor, da das Primideal nicht gleich \(\mathfrak{e}\) ist.}. Sind \(\lambda_1\), \(\lambda_2\), \(\cdots\), \(\lambda_m\) die Grade der \(m\) in \Go{or-eq-99-2}{(2)} rechts stehenden Primideale, so gilt:
\[p^n=N\left([p]\right)=p^{\lambda_1}\cdot p^{\lambda_2}\cdots p^{\lambda_m}.\]
Da die Grade \(\lambda\) mindestens gleich \(1\) sind, so folgt: \emph{Das zu einer rationalen Primzahl \(p\) gehörende Hauptideal \([p]\) zerfällt im Körper \(\mathfrak{K}\) in das Produkt von \(m\) Primidealen \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\cdots\), \(\mathfrak{p}_m\), wo die Anzahl \(m\) der Reihe \(1\), \(2\), \(\cdots\), \(n\) angehört; in jedem dieser Primideale ist \(p\) als kleinste positive rationale Zahl enthalten, und die Summe der Grade \(\lambda_1\), \(\lambda_2\), \(\cdots\), \(\lambda_m\) dieser Primideale ist gleich \(n\).}

Wir nehmen jetzt an, das Primideal \(\mathfrak{p}\) komme zweimal unter den Faktoren in \Go{or-eq-99-2}{(2)} rechts vor. Dann gilt \([p]=\mathfrak{a}\cdot\mathfrak{p}^2\), und das Ideal \(\mathfrak{a}\cdot\mathfrak{p}\) ist noch nicht durch \([p]\) teilbar. Folglich gibt es in \(\mathfrak{a}\cdot\mathfrak{p}\) eine nicht durch \(p\) teilbare Zahl \(\beta\). Da aber \((\mathfrak{a}\cdot\mathfrak{p})^2=\mathfrak{a}\cdot[p]\) durch \([p]\) teilbar ist, so ist \(\beta^2\) und also \(\beta^p\) durch \(p\) teilbar. Stellen wir \(\beta\) in einer Körperbasis \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) dar:
\[\beta=e_1\beta_1+e_2\beta_2+\cdots+e_n\beta_n,\] \NFolio{FR3}{30}so sind die rationalen ganzen Zahlen \(e\) nicht alle durch \(p\) teilbar. Mit Benutzung der Kongruenz \Go{or-eq-93-4}{(4)} \Go{or-f-FR3-27}{S. 27} und des \Sp{Fermat}schen Satzes folgt:
\[\beta^p\equiv e_1\beta_1^p+e_2\beta_2^p+\cdots+e_n\beta_n^p \pmod{p}\]
und also, da \(\beta^p\) durch \(p\) teilbar ist:
\[e_1\beta_1^p+e_2\beta_2^p+\cdots+e_n\beta_n^p\equiv 0 \pmod{p}.\]
Demnach liegt in:
\[\EqKey{or-eq-100-3}\alpha=\frac{e_1}{p}\beta_1^p+\frac{e_2}{p}\beta_2^p+\cdots+\frac{e_n}{p}\beta_n^p\tag{3}\]
eine \emph{ganze} Zahl mit nicht durchgängig ganzzahligen Koeffizienten vor, da nicht alle \(e\) durch \(p\) teilbar sind. Der Hauptnenner \(p\) der Koeffizienten in \Go{or-eq-100-3}{(3)} ist nach dem ersten Hilfssatz in \Go{or-1.1-s16}{§ 16} (\Go{or-f-FR3-27}{S. 27}) in zweiter Potenz als Faktor in \(D\left(\beta_1^p,\ \beta_2^p,\ \cdots,\ \beta_n^p\right)\) enthalten. Da aber nach \Go{or-eq-94-6}{(6)} \Go{or-f-FR3-28}{S. 28}
\[D\left(\beta_1^p,\ \beta_2^p,\ \cdots,\ \beta_n^p\right)\equiv D(\beta_1,\ \beta_2,\ \cdots,\ \beta_n) \pmod{p}\]
ist, so geht \(p\) in \(D(\beta_1,\penalty300 \ \beta_2,\penalty300 \ \cdots,\penalty300 \ \beta_n)\) und also in der Grundzahl \(\mathbf{D}\) des Körpers auf.

Wir gingen von der Annahme aus, daß \([p]\) durch das Quadrat \(\mathfrak{p}^2\) eines Primideals \(\mathfrak{p}\) teilbar sei, und haben gefunden, daß dann \(p\) in \(\mathbf{D}\) aufgeht. Wir notieren demnach den Satz: \emph{Geht die Primzahl \(p\) nicht in der Grundzahl \(\mathbf{D}\) des Körpers auf, so ist das Hauptideal \([p]\) im Körper \(\mathfrak{K}\) in ein Produkt von lauter „verschiedenen“ Primidealen zerfällbar.} Es ist dies der erste Teil eines grundlegenden Theorems von \Sp{Dedekind}\Fn{Vgl. die Abhandlung „Über die Diskriminanten endlicher Körper“, Göttinger Abhandl. von 1882.}, dessen zweiter weit schwieriger zu beweisender Teil aussagt, daß jede in der Grundzahl \(\mathbf{D}\) aufgehende rationale Primzahl \(p\) dann im Körper \(\mathfrak{K}\) auch wirklich ein durch mindestens ein Primidealquadrat teilbares Ideal \([p]\) liefert.

\Head{\SecKey{1.1-s18}\HeadMark{1.1-h102}{§ 18. Gegen ein Ideal a teilerfremde Zahlklassen}§ 18. Gegen ein Ideal \(\mathfrak{a}\) teilerfremde Zahlklassen.}
Unter dem größten gemeinschaftlichen Teiler \(\mathfrak{d}\) eines Ideals \(\mathfrak{a}\) und einer ganzen Zahl \(\beta\) aus \(\mathfrak{K}\) versteht man den größten gemeinschaftlichen Teiler der Ideale \(\mathfrak{a}\) und \([\beta]\); \(\mathfrak{d}\) wird unter Abkürzung der Formel \Go{or-eq-67-2}{(2)} \Go{or-f-FR3-19}{S. 19} durch \([\mathfrak{a},\ \beta]\) bezeichnet. Ist \(\beta'\equiv\beta \pmod{\mathfrak{a}}\), so ist \((\beta'-\beta)\) in \(\mathfrak{a}\) und also in \(\mathfrak{d}\) enthalten. Auch die Summe \(\beta'\) der Zahlen \(\beta\) und \((\beta'-\beta)\) ist in \(\mathfrak{d}\) enthalten, so daß \(\mathfrak{d}\) im größten gemeinschaftlichen Teiler \(\mathfrak{d}'=[\mathfrak{a},\ \beta']\) aufgeht. Da man, mit \(\beta'\) beginnend, auf dieselbe Art erkennt, daß \(\mathfrak{d}'\) in \(\mathfrak{d}\) aufgeht, so ist \(\mathfrak{d}'=\mathfrak{d}\). \emph{Alle Zahlen der einzelnen der \(N(\mathfrak{a})\) \(\mkern-8mu\mon{\mathfrak{a}}\) zu unterscheidenden Zahlklassen haben mit \(\mathfrak{a}\) denselben größten gemeinschaftlichen Teiler, der als der größte gemeinschaftliche Teiler \(\mathfrak{d}\) der Zahlklasse mit dem Ideal \(\mathfrak{a}\) zu bezeichnen ist.} Hat man \(\mathfrak{d}=\mathfrak{e}\), so heißt die Zahlklasse „teilerfremd“ gegen \(\mathfrak{a}\).

Die Anzahl aller gegen \(\mathfrak{a}\) teilerfremden Zahlklassen \(\mkern-8mu\mon{\mathfrak{a}}\) wird entsprechend einer in der rationalen Zahlentheorie üblichen Schreibweise \NFolio{FR3}{31}durch \(\varphi(\mathfrak{a})\) bezeichnet. Es besteht der Satz: \emph{Sind die Ideale \(\mathfrak{a}\) und \(\mathfrak{b}\) teilerfremd, so ist:}
\[\EqKey{or-eq-104-1}\varphi(\mathfrak{a}\cdot\mathfrak{b})=\varphi(\mathfrak{a})\cdot\varphi(\mathfrak{b}).\tag{1}\]
Zum Beweise verstehen wir unter \(\varkappa_1\), \(\varkappa_2\), \(\cdots\) ein Repräsentantensystem für die \(N(\mathfrak{a})\) Zahlklassen \(\mkern-8mu\mon{\mathfrak{a}}\) und entsprechend unter \(\lambda_1\), \(\lambda_2\), \(\cdots\) ein solches für die \(N(\mathfrak{b})\) Zahlklassen \(\mkern-8mu\mon{\mathfrak{b}}\). Da \(\mathfrak{a}\) und \(\mathfrak{b}\) teilerfremd sind, so können wir diesen Idealen zwei Zahlen \(\alpha\) und \(\beta\) derart entnehmen, daß \(\alpha+\beta=1\) ist. Dann ist:
\[\alpha\equiv 1 \pmod{\mathfrak{b}},\quad \beta\equiv 1 \pmod{\mathfrak{a}}.\tag{2}\]
Man bilde die \(N(\mathfrak{a})\cdot N(\mathfrak{b})\) Zahlen:
\[\EqKey{or-eq-104-3}\mu_{ik}=\beta\varkappa_i+\alpha\lambda_k,\quad i=1,\ 2,\ \cdots,\ N(\mathfrak{a}),\quad k=1,\ 2,\ \cdots,\ N(\mathfrak{b}).\tag{3}\]
Keine zwei dieser Zahlen sind \(\mkern-8mu\mon{\mathfrak{a}\cdot\mathfrak{b}}\) kongruent. Aus:
\[\beta\varkappa_{i'}+\alpha\lambda_{k'}\equiv\beta\varkappa_i+\alpha\lambda_k \pmod{\mathfrak{a}\cdot\mathfrak{b}}\]
folgt nämlich, da \(\alpha\equiv 0\), \(\beta\equiv 1 \pmod{\mathfrak{a}}\) ist, \(\varkappa_{i'}\equiv\varkappa_i \pmod{\mathfrak{a}}\) und also \(i'=i\). Ebenso ergibt sich \(k'=k\). Die Zahlen \Go{or-eq-104-3}{(3)} bilden also ein Repräsentantensystem der \(N(\mathfrak{a}\cdot\mathfrak{b})\) Zahlklassen \(\mkern-8mu\mon{\mathfrak{a}\cdot\mathfrak{b}}\). Soll nun \([\mu_{ik},\ \mathfrak{a}\cdot\mathfrak{b}]=\mathfrak{e}\) sein, so ist hierzu hinreichend und notwendig, daß \(\mu_{ik}\) teilerfremd gegen \(\mathfrak{a}\) und gegen \(\mathfrak{b}\) ist. Es ist aber:
\[[\mu_{ik},\ \mathfrak{a}]=[\beta\varkappa_i,\ \mathfrak{a}]=[\varkappa_i,\ \mathfrak{a}],\]
so daß \([\mu_{ik},\ \mathfrak{a}]=\mathfrak{e}\) stets und nur dann gilt, wenn \([\varkappa_i,\ \mathfrak{a}]=\mathfrak{e}\) ist, also \(\varkappa_i\) einer der \(\varphi(\mathfrak{a})\) gegen \(\mathfrak{a}\) teilerfremden Klassen \(\mkern-8mu\mon{\mathfrak{a}}\) angehört. Durch Ausdehnung dieser Betrachtung auf \(\mathfrak{b}\) wird die Regel \Go{or-eq-104-1}{(1)} ersichtlich.

Es möge nun ein beliebiges Ideal \(\mathfrak{a}\) von \(\mathfrak{K}\) die Zerlegung:
\[\mathfrak{a}=\mathfrak{p}_1^{\nu_1}\cdot\mathfrak{p}_2^{\nu_2}\cdots\mathfrak{p}_m^{\nu_m}\tag{4}\]
haben, wo \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\cdots\), \(\mathfrak{p}_m\) die verschiedenen in \(\mathfrak{a}\) aufgehenden Primideale sind. Dann gilt zufolge \Go{or-eq-104-1}{(1)}:
\[\EqKey{or-eq-105-5}\varphi(\mathfrak{a})=\varphi(\mathfrak{p}_1^{\nu_1})\cdot\varphi(\mathfrak{p}_2^{\nu_2})\cdots\varphi\left(\mathfrak{p}_m^{\nu_m}\right).\tag{5}\]
Um den einzelnen Faktor \(\varphi(\mathfrak{p}^{\nu})\) zu bestimmen, verstehen wir unter \(\sigma_1\), \(\sigma_2\), \(\sigma_3\), \(\cdots\) ein System von \(N(\mathfrak{p})\) \(\mkern-8mu\mon{\mathfrak{p}}\) inkongruenten Zahlen. Die durch \(\mathfrak{p}\) teilbaren Zahlen, die eine dieser \(N(\mathfrak{p})\) Klassen bilden, zerlegen wir aufs neue \(\mkern-8mu\mon{\mathfrak{p}^{\nu}}\) in Klassen, deren Anzahl wir durch das Symbol \((\mathfrak{p},\ \nu)\) bezeichnen, und die wir durch \(\tau_1\), \(\tau_2\), \(\tau_3\), \(\cdots\) repräsentieren. Von den \((\mathfrak{p},\ \nu)\cdot N(\mathfrak{p})\) Zahlen:
\[\EqKey{or-eq-105-6}\sigma_i+\tau_k,\quad i=1,\ 2,\ \cdots,\ N(\mathfrak{p}),\quad k=1,\ 2,\ \cdots,\ (\mathfrak{p},\ \nu)\tag{6}\]
sind keine zwei \(\mkern-8mu\mon{\mathfrak{p}^{\nu}}\) kongruent. Wäre nämlich:
\[\EqKey{or-eq-105-7}\sigma_{i'}+\tau_{k'}\equiv\sigma_i+\tau_k \pmod{\mathfrak{p}^{\nu}},\tag{7}\]
so ist, da alle \(\tau\equiv 0 \pmod{\mathfrak{p}}\) sind, \(\sigma_{i'}\equiv\sigma_i \pmod{\mathfrak{p}}\) und also \(\sigma_{i'}=\sigma_i\). Aus \Go{or-eq-105-7}{(7)} folgt dann \(\tau_{k'}\equiv\tau_k \pmod{\mathfrak{p}^{\nu}}\) und also \(\tau_{k'}=\tau_k\). Andererseits ist jede Zahl \(\alpha\) aus \(\mathfrak{K}\) \(\mkern-8mu\mon{\mathfrak{p}}\) mit einem gewissen \(\sigma_i\) kongruent, und die durch \(\mathfrak{p}\) teilbare Zahl \((\alpha-\sigma_i)\) ist \(\mkern-8mu\mon{\mathfrak{p}^{\nu}}\) mit einem gewissen \(\tau_k\) kongruent, woraus:
\[\alpha\equiv\sigma_i+\tau_k \pmod{\mathfrak{p}^{\nu}}\] \NFolio{FR3}{32}folgt. Die \((\mathfrak{p},\ \nu)\,N(\mathfrak{p})\) Zahlen \Go{or-eq-105-6}{(6)} bilden also ein Repräsentantensystem \(\mkern-8mu\mon{\mathfrak{p}^{\nu}}\), so daß:
\[N(\mathfrak{p}^{\nu})=(\mathfrak{p},\ \nu)\cdot N(\mathfrak{p})\]
gilt. Wenden wir auf die linke Seite die Regel \Go{or-eq-90-10}{(10)} \Go{or-f-FR3-27}{S. 27} an, so folgt:
\[\left(N(\mathfrak{p})\right)^{\nu}=(\mathfrak{p},\ \nu)\cdot N(\mathfrak{p}),\quad (\mathfrak{p},\ \nu)=\left(N(\mathfrak{p})\right)^{\nu-1}.\tag{8}\]

Alle \(N(\mathfrak{p}^{\nu})\) \(\mkern-8mu\mon{\mathfrak{p}^{\nu}}\) inkongruenten Klassen setzen sich zusammen aus den \(\varphi(\mathfrak{p}^{\nu})\) nicht durch \(\mathfrak{p}\) teilbaren Klassen und den \((\mathfrak{p},\ \nu)\) \(\mkern-8mu\mon{\mathfrak{p}^{\nu}}\) inkongruenten durch \(\mathfrak{p}\) teilbaren Klassen:
\[N(\mathfrak{p}^{\nu})=\left(N(\mathfrak{p})\right)^{\nu}=\varphi(\mathfrak{p}^{\nu})+\left(N(\mathfrak{p})\right)^{\nu-1}.\]
Hieraus ergibt sich:
\[\varphi(\mathfrak{p}^{\nu})=\left(N(\mathfrak{p})\right)^{\nu}-\left(N(\mathfrak{p})\right)^{\nu-1}=N(\mathfrak{p}^{\nu})\left(1-\frac{1}{N(\mathfrak{p})}\right).\tag{9}\]
Mit Benutzung der Formel \Go{or-eq-105-5}{(5)} gelangen wir zu dem allgemeinen Ergebnis: \emph{Sind \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\cdots\), \(\mathfrak{p}_m\) alle verschiedenen im Ideal \(\mathfrak{a}\) aufgehenden Primideale, so ist die Anzahl \(\varphi(\mathfrak{a})\) der inkongruenten gegen \(\mathfrak{a}\) teilerfremden Zahlklassen \(\mkern-8mu\mon{\mathfrak{a}}\) gegeben durch:}
\[\EqKey{or-eq-106-10}\varphi(\mathfrak{a})=N(\mathfrak{a})\cdot\prod_{i=1}^{m}\left(1-\frac{1}{N(\mathfrak{p}_i)}\right).\tag{10}\]

Nach \Go{or-eq-97-1}{(1)} \Go{or-f-FR3-28}{S. 28} findet man für die \(\nu^{\text{te}}\) Potenz eines Primideals \(\mathfrak{p}\) vom Grade \(\lambda\)\Fn{Man beachte, daß \(\varphi(1)=\varphi(\mathfrak{e})\) gleich \(1\) zu setzen ist, da alle ganzen Zahlen von \(\mathfrak{K}\) \(\mkern-8mu\mon{\mathfrak{e}}\) nur eine Zahlklasse bilden.}:
\[\begin{gathered}\varphi(1)+\varphi(\mathfrak{p})+\varphi(\mathfrak{p}^2)+\cdots+\varphi(\mathfrak{p}^{\nu})=1+(p^{\lambda}-1)+p^{\lambda}(p^{\lambda}-1)\\ +p^{2\lambda}(p^{\lambda}-1)+\cdots+p^{(\nu-1)\lambda}(p^{\lambda}-1)=p^{\nu\lambda}=N(\mathfrak{p}^{\nu}).\end{gathered}\]
Ist nun \(\mathfrak{a}\) ein beliebiges Ideal von \(\mathfrak{K}\) mit der Zerlegung:
\[\mathfrak{a}=\mathfrak{p}_1^{\nu_1}\cdot\mathfrak{p}_2^{\nu_2}\cdots\mathfrak{p}_m^{\nu_m},\]
so hat man die \(m\) Gleichungen:
\[\begin{aligned}\varphi(1)+\varphi(\mathfrak{p}_1)+\varphi(\mathfrak{p}_1^2)+\cdots+\varphi(\mathfrak{p}_1^{\nu_1})&=N(\mathfrak{p}_1^{\nu_1}),\\ \varphi(1)+\varphi(\mathfrak{p}_2)+\varphi(\mathfrak{p}_2^2)+\cdots+\varphi(\mathfrak{p}_2^{\nu_2})&=N(\mathfrak{p}_2^{\nu_2}),\\ \hdotsfor{2}\\ \varphi(1)+\varphi(\mathfrak{p}_m)+\varphi(\mathfrak{p}_m^2)+\cdots+\varphi\left(\mathfrak{p}_m^{\nu_m}\right)&=N\left(\mathfrak{p}_m^{\nu_m}\right).\end{aligned}\]
Multipliziert man diese \(m\) Gleichungen miteinander und benutzt wiederholt die obige Regel \Go{or-eq-104-1}{(1)}, so gelangt man rechts zu \(N(\mathfrak{a})\) und links zur Summe aller Anzahlen \(\varphi(t\Sic{11})\), wo:
\[\mathfrak{t}=\mathfrak{p}_1^{i_1}\cdot\mathfrak{p}_2^{i_2}\cdots\mathfrak{p}_m^{i_m}\]
ist und die \(i_1\), \(i_2\), \(\cdots\), \(i_m\) alle Kombinationen ganzzahliger Exponenten der Intervalle \(0\leqq i_1\leqq\nu_1\), \(0\leqq i_2\leqq\nu_2\), \(\cdots\), \(0\leqq i_m\leqq\nu_m\) durchlaufen. Es besteht also der Satz: \emph{Für ein beliebiges Ideal \(\mathfrak{a}\) von \(\mathfrak{K}\) gilt die Regel:}
\[\EqKey{or-eq-107-11}\sum\varphi(t\Sic{12})=N(\mathfrak{a}),\tag{11}\]
\emph{wo sich die Summe auf alle Idealteiler \(\mathfrak{t}\) von \(\mathfrak{a}\) bezieht.}

\NFolio{FR3}{33}\Head{\SecKey{1.1-s19}\HeadMark{1.1-h108}{§ 19. Kongruenzen bezüglich eines Moduls a}§ 19. Kongruenzen bezüglich eines Moduls \(\mathfrak{a}\).}
Über die Lösbarkeit einer Kongruenz ersten Grades bezüglich eines Moduls \(\mathfrak{a}\) gilt folgender Satz: \emph{Die Kongruenz ersten Grades:}
\[\EqKey{or-eq-109-1}\beta x\equiv\gamma \pmod{\mathfrak{a}},\tag{1}\]
\emph{in der \(\beta\) und \(\gamma\) ganze Zahlen aus \(\mathfrak{K}\) sind und \(\mathfrak{a}\) ein Ideal dieses Körpers bedeutet, ist stets und nur dann durch ganze Zahlen \(x\) aus \(\mathfrak{K}\) lösbar, wenn der größte gemeinschaftliche Teiler \(\mathfrak{d}=[\mathfrak{a},\ \beta]\) von \(\mathfrak{a}\) und \(\beta\) in der ganzen Zahl \(\gamma\), d. h. im Hauptideal \([\gamma]\), aufgeht; ist insbesondere \(\mathfrak{d}=\mathfrak{e}\), so ist die Lösung \(x\mon{\mathfrak{a}}\) eindeutig bestimmt.}

Ist erstlich \(\mathfrak{d}=\mathfrak{e}\), d. h. sind \([\beta]\) und \(\mathfrak{a}\) teilerfremd, und lassen wir \(x\) ein System von \(N(\mathfrak{a})\) \(\mkern-8mu\mon{\mathfrak{a}}\) inkongruenten ganzen Zahlen von \(\mathfrak{K}\) durchlaufen, so durchläuft auch \(\beta x\) ein solches System. Soll nämlich \(\beta x_1\equiv\beta x_2 \pmod{\mathfrak{a}}\) gelten, so geht \(\mathfrak{a}\) in \(\beta(x_1-x_2)\) und, da \([\beta]\) und \(\mathfrak{a}\) teilerfremd sind, auch in \((x_1-x_2)\) auf. Unter den \(N(\mathfrak{a})\) Produkten \(\beta x\) ist dann eines und nur eines \(\mkern-8mu\mon{\mathfrak{a}}\) mit \(\gamma\) kongruent.

Gilt \(\mathfrak{d}\neq\mathfrak{e}\), so ist der größte gemeinschaftliche Teiler \(\mathfrak{d}\) von \(\beta\) und \(\mathfrak{a}\) auch ein gemeinschaftlicher Teiler von \(\beta x\) und \(\mathfrak{a}\), also auch von \(\gamma\) und \(\mathfrak{a}\), so daß \(\mathfrak{d}=[\mathfrak{a},\ \beta]\) in \(\gamma\) aufgehen muß. Wir setzen dementsprechend \([\gamma]=\mathfrak{c}\cdot\mathfrak{d}\) und schreiben übrigens:
\[\mathfrak{a}=\mathfrak{d}\cdot\mathfrak{a}_0,\quad [\beta]=\mathfrak{d}\cdot\mathfrak{b}_0,\]
so daß \(\mathfrak{a}_0\) und \(\mathfrak{b}_0\) teilerfremde Ideale sind. Nach einem \Go{or-f-FR3-22}{S. 22} aufgestellten Satze gibt es nun ein gegen \(\mathfrak{a}\) teilerfremdes Ideal \(\mathfrak{c}_0\) von der Art, daß \(\mathfrak{b}_0\cdot\mathfrak{c}_0\) ein Hauptideal \([\alpha]\) ist. Das Ideal \([\beta]=\mathfrak{d}\cdot\mathfrak{b}_0\) geht in:
\[\mathfrak{d}\cdot\mathfrak{b}_0\cdot\mathfrak{c}_0\cdot\mathfrak{c}=(\mathfrak{b}_0\cdot\mathfrak{c}_0)\cdot(\mathfrak{c}\cdot\mathfrak{d})=[\alpha]\cdot[\gamma]\]
auf, d. h. die ganze Zahl \(\beta\) ist ein Teiler von \(\alpha\cdot\gamma\). Die Kongruenz:
\[\alpha x\equiv\frac{\alpha\gamma}{\beta} \pmod{\mathfrak{a}_0}\]
ist nach dem schon bewiesenen Teile unseres Satzes lösbar, da \(\mathfrak{b}_0\) und \(\mathfrak{c}_0\) und damit auch \(\mathfrak{b}_0\cdot\mathfrak{c}_0=[\alpha]\) teilerfremd gegen \(\mathfrak{a}_0\) sind. Ist \(x\) eine Lösung der letzten Kongruenz, so geht \(\mathfrak{a}_0\) in \(\left[\alpha x-\frac{\alpha\gamma}{\beta}\right]\), mithin \([\beta]\cdot\mathfrak{a}_0\) in \([\alpha\beta x-\alpha\gamma]\) auf. Also geht \(\mathfrak{d}\cdot\mathfrak{b}_0\cdot\mathfrak{a}_0=\mathfrak{a}\cdot\mathfrak{b}_0\) in:
\[[\alpha]\cdot[\beta x-\gamma]=\mathfrak{b}_0\cdot\mathfrak{c}_0\cdot[\beta x-\gamma]\]
auf und damit auch \(\mathfrak{a}\) in \(\mathfrak{c}_0\cdot[\beta x-\gamma]\). Da aber \(\mathfrak{a}\) und \(\mathfrak{c}_0\) teilerfremd sind, so geht \(\mathfrak{a}\) in \([\beta x-\gamma]\) auf, so daß wir in \(x\) eine Lösung der Kongruenz \Go{or-eq-109-1}{(1)} haben.

Ist der Modul ein Primideal \(\mathfrak{p}\), so ist folgender Satz leicht beweisbar: \emph{Eine Kongruenz beliebigen Grades \(l\):}
\[\EqKey{or-eq-112-2}x^l+\alpha_1x^{l-1}+\alpha_2x^{l-2}+\cdots+\alpha_l\equiv 0 \pmod{\mathfrak{p}}\tag{2}\]
\emph{bezüglich eines Primidealmoduls \(\mathfrak{p}\) mit ganzen Zahlen \(\alpha\) aus \(\mathfrak{K}\) hat höchstens \(l\) \(\mkern-8mu\mon{\mathfrak{p}}\) inkongruente Lösungen \(x\).} Der Beweis ergibt sich mittels des \NFolio{FR3}{34}Schlusses der vollständigen Induktion. Der Satz gilt für \(l=1\), wie soeben bewiesen ist. Er sei bereits bis zum Grade \((l-1)\) einschließlich bewiesen. Wir nennen die in \Go{or-eq-112-2}{(2)} links stehende ganze Funktion \(l^{\text{ten}}\) Grades \(f(x)\) und nehmen an, daß die Kongruenz \(f(x)\equiv 0 \pmod{\mathfrak{p}}\) eine Lösung \(x\equiv\alpha \pmod{\mathfrak{p}}\) habe. Man hat:
\[f(x)-f(\alpha)=(x-\alpha)\cdot f_1(x),\]
wo \(f_1(x)\) eine ganze Funktion \((l-1)^{\text{ten}}\) Grades mit ganzen Zahlen von \(\mathfrak{K}\) als Koeffizienten und dem höchsten Koeffizienten \(1\) ist. Da \(f(\alpha)\) durch \(\mathfrak{p}\) teilbar ist, so folgt:
\[f(x)\equiv(x-\alpha)\cdot f_1(x) \pmod{\mathfrak{p}}.\tag{3}\]
Ist \(\alpha'\) eine \(\mkern-8mu\mon{\mathfrak{p}}\) nicht mit \(\alpha\) kongruente Lösung von \Go{or-eq-112-2}{(2)}, so ist das Produkt \((\alpha'-\alpha)\cdot f_1(\alpha')\) durch \(\mathfrak{p}\) teilbar. Da aber \(\alpha'-\alpha\not\equiv 0 \pmod{\mathfrak{p}}\) gilt, so folgt \(f_1(\alpha')\equiv 0 \pmod{\mathfrak{p}}\). Die Zahl \(\alpha'\) kann also im Höchstfall \((l-1)\) Zahlklassen \(\mkern-8mu\mon{p}\Sic{13}\) angehören, womit unser Satz bewiesen ist.

Gilt \(\beta_1\equiv\beta_2\), \(\gamma_1\equiv\gamma_2 \pmod{\mathfrak{a}}\), so ist nach \Go{or-f-FR3-25}{S. 25} auch \(\beta_1\gamma_1\equiv\beta_2\gamma_2 \pmod{\mathfrak{a}}\). Für die \(N(\mathfrak{a})\) \(\mkern-8mu\mon{\mathfrak{a}}\) zu unterscheidenden Zahlklassen besteht also das Gesetz, daß das Produkt irgend zweier aus zwei vorgeschriebenen Klassen entnommenen Zahlen einer bestimmten dritten Klasse angehört. Diese letztere Klasse bezeichnen wir als das „Produkt“ der beiden ersteren Klassen. Da mit \(\beta\) und \(\gamma\) stets auch \(\beta\cdot\gamma\) teilerfremd gegen \(\mathfrak{a}\) ist, so reproduzieren sich insbesondere die \(\varphi(\mathfrak{a})\) zu \(\mathfrak{a}\) teilerfremden Zahlklassen gegenüber Multiplikation. Aus den in \GoV{I}{or-f-FR1-268}{I, 268} entwickelten Grundsätzen folgt leicht: \emph{Die \(\varphi(\mathfrak{a})\) gegen ein Ideal \(\mathfrak{a}\) teilerfremden Zahlklassen \(\mkern-8mu\mon{\mathfrak{a}}\) bilden gegenüber Multiplikation eine kommutative Gruppe \(\mathfrak{G}_{\varphi(\mathfrak{a})}\) der Ordnung \(\varphi(\mathfrak{a})\).} In der Tat sind die Gruppeneigenschaften I und II hier ohne weiteres erfüllt. Die Gruppeneigenschaft III folgert man leicht, wenn man von der Tatsache ausgeht, daß unter den \((\varphi^{(\mathfrak{a})}\Sic{14}+1)\) Zahlen \(1\), \(\beta\), \(\beta^2\), \(\cdots\), \(\beta^{\varphi(\mathfrak{a})}\) mindestens zwei einer und derselben Klasse angehören müssen. Im übrigen vergleiche man das erste in \GoV{I}{or-f-FR1-266}{I, 266} behandelte Gruppenbeispiel.

Das „Einheitselement“ der \(\mathfrak{G}_{\varphi(\mathfrak{a})}\) wird von der die Einheit \(1\) enthaltenden und also durch \(1\) repräsentierbaren Klasse geliefert. Die „Periode“ des einzelnen Elements ist der kleinste positive Exponent, zu dem eine dem Element entnommene Zahl \(\beta\) erhoben werden muß, um eine \(\mkern-8mu\mon{\mathfrak{a}}\) mit \(1\) kongruente Potenz zu liefern. Da diese Periode stets ein Teiler der Gruppenordnung \(\varphi(\mathfrak{a})\) ist, so ergibt sich als Verallgemeinerung des „\Sp{Fermat}schen Satzes“: \emph{Die \(\varphi(\mathfrak{a})^{\text{te}}\) Potenz irgend einer gegen \(\mathfrak{a}\) teilerfremden ganzen Zahl \(\beta\) des Körpers \(\mathfrak{K}\) ist \(\mkern-8mu\mon{\mathfrak{a}}\) mit \(1\) kongruent:}
\[\beta^{\varphi(\mathfrak{a})}\equiv 1 \pmod{\mathfrak{a}}.\tag{4}\]
So findet man z. B. für ein Primidealquadrat:
\[\beta^{p^{\lambda}(p^{\lambda}-1)}\equiv 1 \pmod{\mathfrak{p}^2},\tag{5}\] \NFolio{FR3}{35}wenn \(\lambda\) der Grad von \(\mathfrak{p}\) und \(p\) die zu \(\mathfrak{p}\) gehörende rationale Primzahl sind. Für ein Primideal selbst gilt:
\[\beta^{p^{\lambda}-1}\equiv 1 \pmod{\mathfrak{p}}.\tag{6}\]
Nimmt man in bekannter Art hier auch die \(\mkern-8mu\mon{\mathfrak{p}}\) durch \(0\) repräsentierte Zahlklasse mit hinein, so folgt als Verallgemeinerung des \Sp{Fermat}schen Satzes: \emph{Jede ganze Zahl \(\beta\) von \(\mathfrak{K}\) genügt bezüglich eines Primideals \(\mathfrak{p}\) von \(\mathfrak{K}\) der Kongruenz:}
\[\EqKey{or-eq-114-7}\beta^{p^{\lambda}}\equiv\beta \pmod{\mathfrak{p}},\tag{7}\]
\emph{unter \(\lambda\) den Grad von \(\mathfrak{p}\) verstanden.}

Ist im Falle eines Primideals \(\mathfrak{p}\) irgend ein ganzer rationaler Teiler der Gruppenordnung \(\varphi(\mathfrak{p})=p^{\lambda}-1\) durch \(t\) bezeichnet, so soll festgestellt werden, wie viele Elemente der \(\mathfrak{G}_{\varphi(\mathfrak{p})}\) genau die Periode \(t\) besitzen. Es handelt sich um die Anzahl inkongruenter ganzer Zahlen \(\beta\), die die Kongruenz:
\[\beta^t\equiv 1 \pmod{\mathfrak{p}}\]
befriedigen, ohne bereits einer solchen Kongruenz mit kleinerem positiven Exponenten zu genügen. Gibt es überhaupt eine solche Zahl \(\beta\), so befriedigen die \(t\) Zahlen \(\beta^0=1\), \(\beta\), \(\beta^2\), \(\cdots\), \(\beta^{t-1}\), die alsdann \(\mkern-8mu\mon{\mathfrak{p}}\) inkongruent ausfallen, durchweg die Kongruenz \(x^t\equiv 1 \pmod{\mathfrak{p}}\) und stellen also nach \Go{or-f-FR3-33}{S. 33} die gesamten inkongruenten Lösungen dieser Kongruenz dar. Alle von uns gesuchten Zahlen sind also in der Zahlenreihe:
\[\beta^s,\quad s=0,\ 1,\ 2,\ \cdots,\ t-1\]
enthalten. Sie werden aber stets und nur dann keinen Kongruenzen:
\[x^r\equiv 1 \pmod{\mathfrak{p}}\]
mit \(0<r<t\) genügen, wenn \(s\) teilerfremd gegen \(t\) ist. Bezeichnen wir demnach mit \(\varphi_{\mathfrak{R}}(t)\) das in der rationalen Zahlentheorie benutzte Zeichen \(\varphi(t)\), d. h. sind unter den Zahlen \(0\), \(1\), \(2\), \(\cdots\), \(t-1\) im ganzen \(\varphi_{\mathfrak{R}}(t)\) gegen \(t\) teilerfremde enthalten, so gewinnen wir, wenn überhaupt ein Gruppenelement die Periode \(t\) hat, insgesamt \(\varphi_{\mathfrak{R}}(t)\) Elemente dieser Periode. Ist demnach \(\varepsilon_t\) entweder gleich \(0\) oder gleich \(1\), so können wir sagen, daß es in der Gruppe \(\mathfrak{G}_{\varphi(\mathfrak{p})}\) genau \(\varepsilon_t\varphi_{\mathfrak{R}}(t)\) Elemente der Periode \(t\) gibt.

Man wolle nun diese Anzahl für alle Teiler \(t\) der Gruppenordnung \(\varphi(\mathfrak{p})=p^{\lambda}-1\) aufstellen, unter Einschluß von \(t=1\) und \(t=p^{\lambda}-1\). Die Summe aller dieser Anzahlen ist gleich der Gruppenordnung:
\[\sum_{t}\varepsilon_t\varphi_{\mathfrak{R}}(t)=p^{\lambda}-1.\]
Nun gilt aber nach dem der Regel \Go{or-eq-107-11}{(11)} \Go{or-f-FR3-32}{S. 32} entsprechenden Satze der rationalen Zahlentheorie:
\[\sum_{t}\varphi_{\mathfrak{R}}(t)=p^{\lambda}-1.\]
Es sind demnach alle Faktoren \(\varepsilon_t=1\). \emph{In der Gruppe \(\mathfrak{G}_{\varphi(\mathfrak{p})}\) haben für irgend einen Teiler \(t\) der Gruppenordnung \(\varphi(\mathfrak{p})\) genau \(\varphi_{\mathfrak{R}}(t)\) Elemente die Periode \(t\).} Besonders wichtig ist der spezielle Fall \(t=\varphi(\mathfrak{p})\). Es ergibt \NFolio{FR3}{36}sich der Satz: \emph{Im Falle eines Primideals \(\mathfrak{p}\) ist die Gruppe \(\mathfrak{G}_{\varphi(\mathfrak{p})}\) zyklisch, da sie \(\varphi_{\mathfrak{R}}(p^{\lambda}-1)\) Elemente enthält, deren Periode die Gruppenordnung \((p^{\lambda}-1)\) selbst ist.} Eine aus einer dieser \(\varphi_{\mathfrak{R}}(p^{\lambda}-1)\) Zahlklassen entnommene Zahl \(\gamma\) bezeichnen wir als eine „primitive Wurzel“ des Primideals \(\mathfrak{p}\). Sie befriedigt die Kongruenz:
\[x^{p^{\lambda}-1}\equiv 1 \pmod{\mathfrak{p}},\]
ohne einer gleichgebauten Kongruenz niedrigeren Grades zu genügen. Ihre Potenzen \(\gamma^0=1\), \(\gamma\), \(\gamma^2\), \(\cdots\), \(\gamma^{p^{\lambda}-2}\) sind durchweg inkongruent und können als Repräsentanten aller \(\varphi(\mathfrak{p})\) gegen \(\mathfrak{p}\) teilerfremden Zahlklassen benutzt werden.

Für den Teiler \(t=p-1\) von \(\varphi(\mathfrak{p})=p^{\lambda}-1\) bilden die Zahlen \(1\), \(2\), \(\cdots\), \(p-1\) ein System von \((p-1)\) \(\mkern-8mu\mon{\mathfrak{p}}\) inkongruenten Lösungen\Fn{Man erinnere sich, daß \(p\) die kleinste positive in \(\mathfrak{p}\) auftretende rationale ganze Zahl ist.} der Kongruenz \(x^{p-1}\equiv 1 \pmod{\mathfrak{p}}\). Unter ihnen liefern insbesondere die \(\varphi_{\mathfrak{R}}(p-1)\) „primitiven Wurzeln“ der rationalen Primzahl \(p\) im Sinne der rationalen Zahlentheorie diejenigen Zahlklassen \(\mkern-8mu\mon{\mathfrak{p}}\), die in der \(\mathfrak{G}_{\varphi(\mathfrak{p})}\) die Elemente der Periode \((p-1)\) ergeben. Nehmen wir zu den durch \(1\), \(2\), \(3\), \(\cdots\), \(p-1\) repräsentierbaren Zahlklassen noch die Klasse aller durch \(\mathfrak{p}\) teilbaren Zahlen hinzu, so ergibt sich der Satz: \emph{Alle und nur diejenigen ganzen Zahlen \(\beta\) aus \(\mathfrak{K}\), die der Kongruenz \(\beta^p\equiv\beta \pmod{\mathfrak{p}}\) genügen, sind \(\mkern-8mu\mon{\mathfrak{p}}\) mit rationalen ganzen Zahlen kongruent.}

\selectlanguage{german}\frenchspacing
\UnitStart{1.2}{PART ONE, CHAPTER 2}{1.2. Funktionenkongruenzen und Idealzerlegungen}
\Source{Braunschweig: Vieweg, 1928, pp.~36--78}
\PaperTitle{Zweites Kapitel.\NL Funktionenkongruenzen und Idealzerlegungen.}
\Head{\SecKey{1.2-s1}\HeadMark{1.2-h118}{§ 1. Reduktion und Zerlegung ganzer Funktionen mod p}§ 1. Reduktion und Zerlegung ganzer Funktionen \(\mkern-8mu\mon{p}\).}
Unter einer „Funktion“ der Variablen \(x\) wird in diesem Kapitel stets eine rationale ganze Funktion von \(x\) mit rationalen ganzen Zahlenkoeffizienten verstanden. Wir denken die Funktion nach fallenden Potenzen von \(x\) geordnet. Unter \(p\) wird eine beliebige, aber fest gewählte rationale Primzahl verstanden. Eine Funktion \(f(x)\) heißt \(\mkern-8mu\mon{p}\) mit \(0\) kongruent, \(f(x)\equiv 0 \pmod{p}\), wenn alle Koeffizienten von \(f(x)\) durch \(p\) teilbar, also \(\equiv 0 \pmod{p}\) sind. Zwei Funktionen \(f(x)\) und \(g(x)\) heißen \(\mkern-8mu\mon{p}\) kongruent, \(f(x)\equiv g(x) \pmod{p}\), wenn \(\left(f(x)-g(x)\right)\) mit \(0\) kongruent ist; anderenfalls werden sie \(\mkern-8mu\mon{p}\) inkongruent genannt. Als „Grad“ einer nicht mit \(0\) kongruenten Funktion \(f(x)\) wird der Exponent des höchsten Gliedes bezeichnet, dessen Koeffizient \(\not\equiv 0 \pmod{p}\) ist. Der Grad \(n\) ist eine nicht-negative rationale ganze Zahl; einer mit \(0\) kongruenten Funktion kommt kein Grad zu. Ist in einer Funktion \(n^{\text{ten}}\) Grades \(f(x)\) der Koeffizient \(a_0\) von \(x^n\) insbesondere \(\equiv 1 \pmod{p}\), so heißt \(f(x)\) \NFolio{FR3}{37}„primär“. Ist \(f(x)\) nicht primär, so geht diese Funktion durch Multiplikation mit der ganzen Zahl \(a_0^{-1}\) in eine primäre Funktion über\Fn{Ist \(a\not\equiv 0 \pmod{p}\), so wird unter \(a^{-1}\) diejenige Zahl \(x\) aus der Reihe \(1\), \(2\), \(3\), \(\cdots\), \(p-1\) verstanden, die der Kongruenz \(ax\equiv 1 \pmod{p}\) genügt.}. \emph{Es gibt \(\mkern-8mu\mon{p}\) im ganzen \((p-1)p^n\) inkongruente Funktionen \(n^{\text{ten}}\) Grades und insbesondere \(p^n\) inkongruente primäre Funktionen dieses Grades.} Jede Funktion \(n^{\text{ten}}\) Grades ist nämlich \(\mkern-8mu\mon{p}\) mit einer und nur einer Funktion:
\[\EqKey{or-eq-119-1}f(x)=a_0x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n\tag{1}\]
kongruent, wo die Koeffizienten ganze rationale Zahlen der Intervalle:
\[\EqKey{or-eq-119-2}1\leqq a_0<p,\quad 0\leqq a_i<p,\quad i=1,\ 2,\ \cdots,\ n\tag{2}\]
sind; nur bei den primären Funktionen ist außerdem \(a_0=1\).

Hat man eine Kongruenz \(\mkern-8mu\mon{p}\) zwischen Funktionen \(f(x)\), \(g(x)\), \(h(x)\), \(\cdots\) gefunden, deren beide Seiten ganze ganzzahlige\Fn{Natürlich ist gemeint, daß alle Koeffizienten „rationale“ ganze Zahlen sein sollen.} Ausdrücke der \(f(x)\), \(g(x)\), \(h(x)\), \(\cdots\) sind, so kann man in dieser Kongruenz ohne Beeinträchtigung ihrer Gültigkeit die einzelne Funktion an irgend einer Stelle durch eine mit ihr \(\mkern-8mu\mon{p}\) kongruente Funktion ersetzen. Auch ist es erlaubt, die Variable \(x\) durch eine beliebige Funktion von \(x\) zu ersetzen, ohne daß die Kongruenz ungültig wird. Die Differentiation einer solchen Kongruenz nach \(x\) führt wieder zu einer richtigen Kongruenz. Mehrere Kongruenzen dürfen addiert, subtrahiert und multipliziert werden. Auch die Division ist in folgendem Sinne statthaft: Gilt:
\[f_1(x)\cdot g_1(x)\equiv f_2(x)\cdot g_2(x) \pmod{p},\]
und ist überdies die Kongruenz \(f_1(x)\equiv f_2(x)\not\equiv 0 \pmod{p}\) richtig, so folgt \(g_1(x)\equiv g_2(x) \pmod{p}\). Man hat nämlich:
\[f_1(x)\cdot g_1(x)\equiv f_2(x)\cdot g_2(x)\equiv f_1(x)\cdot g_2(x),\quad f_1(x)\left(g_1(x)-g_2(x)\right)\equiv 0 \pmod{p}.\]
Nun geben zwei nicht mit \(0\) kongruente Funktionen der Grade \(m\) und \(n\) ein Produkt des Grades \((m+n)\). Soll demnach ein solches Produkt \(\equiv 0\) sein, also keinen Grad besitzen, so muß notwendig wenigstens ein Faktor \(\equiv 0\) sein. Da aber in unserem Falle \(f_1(x)\not\equiv 0\) ist, so folgt:
\[g_1(x)-g_2(x)\equiv 0,\quad g_1(x)\equiv g_2(x) \pmod{p}.\]

Ist eine nicht mit \(0\) kongruente Funktion \(F(x)\) \(\mkern-8mu\mon{p}\) mit dem Produkte der beiden Funktionen \(f_1(x)\) und \(f_2(x)\) kongruent:
\[F(x)\equiv f_1(x)\cdot f_2(x) \pmod{p},\tag{3}\]
so heißen die Funktionen \(f_1(x)\) und \(f_2(x)\) „Teiler \(\mkern-8mu\mon{p}\)“ oder, wenn der Zusatz „\(\mkern-8mu\mon{p}\)“ selbstverständlich ist, kurz „Teiler“ von \(F(x)\). Die Funktion \(F(x)\) heißt „\(\mkern-8mu\mon{p}\) teilbar“ durch \(f_1(x)\) und \(f_2(x)\), oder man sagt, die Funktionen \(f_1(x)\) und \(f_2(x)\) „gehen \(\mkern-8mu\mon{p}\) in \(F(x)\) auf“. Es ist klar, daß \(f_1(x)\) und \(f_2(x)\) nicht mit \(0\) kongruent sein können, und daß der Grad eines Teilers von \(F(x)\) den von \(F(x)\) nicht übertreffen kann. Jede Funktion \(F(x)\) ist durch die \((p-1)\) Funktionen \NFolio{FR3}{38}nullten Grades \(a\) teilbar, außerdem durch die \((p-1)\) Funktionen \(a\cdot F(x)\); denn es gilt:
\[F(x)\equiv a\cdot\left(a^{-1}F(x)\right)\equiv a^{-1}\cdot\left(aF(x)\right) \pmod{p}.\]
Eine nicht mit \(0\) kongruente Funktion, die keine anderen als diese Teiler hat, heißt eine „Primfunktion \(\mkern-8mu\mon{p}\)“ oder, wenn der Zusatz „\(\mkern-8mu\mon{p}\)“ selbstverständlich ist, kurz eine „Primfunktion“. Es ist klar, daß man sich bei der Aufsuchung der Teiler \(f(x)\) einer Funktion \(F(x)\) auf primäre Funktionen \(f(x)\) beschränken kann, und daß man übrigens auch nur primäre Funktionen \(F(x)\) als gegeben voraussetzen darf, da doch die Funktionen \(a\cdot F(x)\) alle Teiler mit \(F(x)\) gemein haben.

Es ist einleuchtend, daß eine im rationalen Körper \(\mathfrak{R}\) reduzibele Funktion \(F(x)\) \(\mkern-8mu\mon{p}\) keine Primfunktion sein kann\Fn{Man vergleiche den in \GoV{I}{or-f-FR1-6}{I, 6} aufgestellten Satz von \Sp{Gauß}.}. Umgekehrt braucht eine im rationalen Körper irreduzibele Funktion \(\mkern-8mu\mon{p}\) keineswegs eine Primfunktion zu sein, wie die einfachsten Beispiele zeigen:
\[\begin{aligned}x^2+1&\equiv(x+2)(x+3) \pmod{5},\\ x^2+x+1&\equiv(x+3)(x+5) \pmod{7},\\ x^3+2x^2+x-1&\equiv(x-1)(x^2+1) \pmod{3}.\end{aligned}\]
Für jeden Grad existieren Primfunktionen \(\mkern-8mu\mon{p}\), deren Anzahl unten angegeben werden wird.

Für zwei nicht mit \(0\) kongruente Funktionen \(f_1(x)\), \(f_2(x)\) kann man nach Vorschrift von \GoV{I}{or-f-FR1-13}{I, 13} den „Algorithmus des größten gemeinschaftlichen Teilers“ ausbilden. Bei der Division wird man die Funktionen stets entsprechend \Go{or-eq-119-1}{(1)} und \Go{or-eq-119-2}{(2)} \(\mkern-8mu\mon{p}\) reduzieren und wolle sich der Festsetzung über die Bedeutung der „ganzen“ Zahl \(a_0^{-1}\) erinnern. Der Grad von \(f_2(x)\) sei nicht größer als der von \(f_1(x)\). Man kann dann durch wiederholte Division und Reduktion \(\mkern-8mu\mon{p}\) die folgende Kette von Kongruenzen bilden:
\[\EqKey{or-eq-123-4}\left\{\begin{aligned}f_1(x)&\equiv q_1(x)f_2(x)+f_3(x),\\ f_2(x)&\equiv q_2(x)f_3(x)+f_4(x),\\ \hdotsfor{2}\\ f_{\nu-2}(x)&\equiv q_{\nu-2}(x)f_{\nu-1}(x)+f_{\nu}(x),\\ f_{\nu-1}(x)&\equiv q_{\nu-1}(x)f_{\nu}(x),\end{aligned}\right\} \pmod{p},\tag{4}\]
wo der Grad jeder Funktion \(f_2\), \(f_3\), \(\cdots\), \(f_{\nu}\) mindestens um eine Einheit kleiner ist als derjenige der voraufgehenden Funktion. Der Prozeß ist so weit zu führen, bis man in \(f_{\nu}(x)\) einen Teiler von \(f_{\nu-1}(x)\) erkennt. Dies wird spätestens erreicht, wenn der Grad von \(f_{\nu}(x)\) gleich \(0\) ist, in welchem Falle also \(f_{\nu}(x)\) mit einer der Zahlen \(1\), \(2\), \(\cdots\), \((p-1)\) kongruent ausfällt.

Ein gemeinsamer Teiler \(t(x)\) von \(f_1(x)\) und \(f_2(x)\) geht auch in \(q\Sic{15}\cdot f_2\) und \((f_1-q_1f_2)\), also auch in \(f_3\) auf. Zufolge \Go{or-eq-123-4}{(4)} geht dann \(t(x)\) auch in \(f_4(x)\), \(f_5(x)\), \(\cdots\), \(f_{\nu}(x)\) auf. Andererseits geht \(f_{\nu}\) in \(f_{\nu-1}\), also auch in \(f_{\nu-2}\) und zufolge der umgekehrt durchlaufenen Kette der Kongruenzen \Go{or-eq-123-4}{(4)} endlich auch in \(f_2\) und \(f_1\) auf, ist also ein gemeinsamer Teiler \NFolio{FR3}{39}von \(f_1\) und \(f_2\). Wir können \(f_{\nu}(x)\) mit einer ganzen Zahl \(a\) so multiplizieren, daß die durch:
\[a\cdot f_{\nu}(x)\equiv T(x) \pmod{p}\]
gegebene Funktion, deren Koeffizienten wir wieder auf ihre kleinsten, nicht-negativen Reste \(\mkern-8mu\mon{p}\) reduziert denken, primär wird. Das so bestimmte \(T(x)\) heißt der „größte gemeinschaftliche Teiler \(\mkern-8mu\mon{p}\)“ von \(f_1(x)\) und \(f_2(x)\). \emph{Zwei nicht mit \(0\) kongruente Funktionen \(f_1(x)\) und \(f_2(x)\) haben einen eindeutig bestimmten, gleichfalls nicht mit \(0\) kongruenten primären größten gemeinschaftlichen Teiler \(T(x)\) \(\mkern-8mu\mon{p}\), in dem jeder gemeinschaftliche Teiler \(t(x)\) von \(f_1(x)\) und \(f_2(x)\) \(\mkern-8mu\mon{p}\) aufgeht, und der mittels zweier Funktionen \(g_1(x)\) und \(g_2(x)\) in der Gestalt:}
\[\EqKey{or-eq-124-5}T(x)\equiv f_1(x)g_1(x)+f_2(x)g_2(x) \pmod{p}\tag{5}\]
\emph{darstellbar ist.} Die Kongruenz \Go{or-eq-124-5}{(5)} ergibt sich in üblicher Weise, indem man aus den Kongruenzen \Go{or-eq-123-4}{(4)} nach und nach \(f_3\), \(f_4\), \(\cdots\), \(f_{\nu-1}\) eliminiert\Fn{Vgl. die Gleichungen \GoV{I}{or-xq-14-3}{(3)} in \GoV{I}{or-f-FR1-14}{I, 14}.}. Ist insbesondere \(T(x)=1\), so heißen die Funktionen \(f_1(x)\) und \(f_2(x)\) „\(\mkern-8mu\mon{p}\) teilerfremd“. \emph{Sind \(f_1(x)\) und \(f_2(x)\) \(\mkern-8mu\mon{p}\) teilerfremde Funktionen, so kann man zwei Funktionen \(g_1(x)\) und \(g_2(x)\) derart angeben, daß die Kongruenz gilt:}
\[\EqKey{or-eq-124-6}f_1(x)g_1(x)+f_2(x)g_2(x)\equiv 1 \pmod{p}.\tag{6}\]

Ist \(P(x)\) eine Primfunktion und \(F(x)\) irgend eine nicht mit \(0\) kongruente Funktion, so geht entweder \(P\) in \(F\) auf, oder beide Funktionen sind \(\mkern-8mu\mon{p}\) teilerfremd. Es hat nämlich \(P\) nur die Teiler \(a\cdot P\) und \(a\). Zwei primäre Primfunktionen sind entweder gleich oder teilerfremd. Geht \(P\) in dem Produkte \(F\cdot G\) zweier nicht mit \(0\) kongruenten Funktionen \(\mkern-8mu\mon{p}\) auf, und geht \(P\) nicht in \(G\) auf, so ist \(F\) \(\mkern-8mu\mon{p}\) durch \(P\) teilbar. Da nämlich \(P\) und \(G\) teilerfremd sind, so gibt es zwei Funktionen \(g_1\) und \(g_2\) von der Art, daß:
\[P\cdot g_1+G\cdot g_2\equiv 1 \pmod{p}\]
gilt. Durch Multiplikation mit \(F\) folgt:
\[P\cdot(Fg_1)+(FG)\cdot g_2\equiv F \pmod{p},\]
und da \(P\) in den beiden Gliedern linker Hand aufgeht, so ist \(P\) auch Teiler von \(F\).

Eine beliebige nicht mit \(0\) kongruente Funktion \(F(x)\) ist in der Gestalt:
\[\EqKey{or-eq-126-7}F\equiv aP_1^{e_1}\cdot P_2^{e_2}\cdot P_3^{e_3}\cdots P_{\nu}^{e_{\nu}} \pmod{p}\tag{7}\]
als Produkt primärer Primfunktionen darstellbar, wo \(a\) der höchste, nicht durch \(p\) teilbare Koeffizient von \(F\) ist und der Grad \(n\) von \(F\) mit den Graden \(n_1\), \(n_2\), \(\cdots\), \(n_{\nu}\) der Primfunktionen durch die Beziehung:
\[\EqKey{or-eq-126-8}n=n_1e_1+n_2e_2+n_3e_3+\cdots+n_{\nu}e_{\nu}\tag{8}\]
verbunden ist. Ist \(F\) selbst eine Primfunktion, so ist dies selbstverständlich. Ist \(F\) reduzibel und \(\equiv F_1\cdot F_2 \pmod{p}\), so sind die Faktoren \(F_1\) und \(F_2\) entweder Primfunktionen oder weiter zerlegbar. Da bei jeder \NFolio{FR3}{40}weiteren Zerlegung die Grade der Faktoren verkleinert werden, so führt der Prozeß notwendig zu einer Darstellung \Go{or-eq-126-7}{(7)}. Gäbe es aber für \(F\) noch eine zweite Primfunktionenzerlegung:
\[F\equiv aQ_1^{d_1}\cdot Q_2^{d_2}\cdot Q_3^{d_3}\cdots Q_{\mu}^{d_{\mu}} \pmod{p},\tag{9}\]
so würde:
\[\EqKey{or-eq-126-10}P_1^{e_1}\cdot P_2^{e_2}\cdot P_3^{e_3}\cdots P_{\nu}^{e_{\nu}}\equiv Q_1^{d_1}\cdot Q_2^{d_2}\cdot Q_3^{d_3}\cdots Q_{\mu}^{d_{\mu}} \pmod{p}\tag{10}\]
folgen. Demnach muß \(P_1\) als Teiler der rechts stehenden Funktion entweder gleich \(Q_1\) sein oder in:
\[Q_1^{d_1-1}\cdot Q_2^{d_2}\cdot Q_3^{d_3}\cdots Q_{\mu}^{d_{\mu}}\]
aufgehen. Es ist einleuchtend, daß man durch Fortsetzung der Überlegung \(P_1\) unter den Funktionen \(Q\) antreffen muß. Man kann die betreffende Funktion \(Q\) auch vorannehmen, also durch \(Q_1\) bezeichnen, die dann gleich \(P_1\) ist; man findet:
\[P_1^{e_1-1}\cdot P_2^{e_2}\cdot P_3^{e_3}\cdots P_{\nu}^{e_{\nu}}\equiv P_1^{d_1-1}\cdot Q_2^{d_2}\cdot Q_3^{d_3}\cdots Q_{\mu}^{d_{\mu}} \pmod{p}.\]
Es ist wieder einleuchtend, daß man durch Fortführung der Betrachtung alle Faktoren in \Go{or-eq-126-10}{(10)} links auch rechts antreffen muß. Endlich kann nach Forthebung aller Faktoren links auch rechts nur noch \(1\) übrigbleiben; denn die primären Primfunktionen \(Q(x)\) sind mindestens vom ersten Grade, und ein Produkt von Primfunktionen kann demnach nicht kongruent \(1\) sein. Damit steht der folgende grundlegende Satz fest: \emph{Eine nicht mit \(0\) kongruente Funktion \(F(x)\) ist \(\mkern-8mu\mon{p}\) in der Gestalt \Go{or-eq-126-7}{(7)} als Produkt des höchsten Koeffizienten \(a\) und einer Anzahl von Potenzen primärer Primfunktionen darstellbar, und zwar abgesehen von der Anordnung der Faktoren nur auf eine einzige Art.}

Die gesamten primären Teiler von \(F\) kann man in der Gestalt:
\[P_1^{c_1}\cdot P_2^{c_2}\cdot P_3^{c_3}\cdots P_{\nu}^{c_{\nu}}\quad 0\leqq c_1\leqq e_1,\quad 0\leqq c_2\leqq e_2,\ \cdots\tag{11}\]
angeben; ihre Anzahl ist gleich \((e_1+1)(e_2+1)\cdots(e_{\nu}+1)\).

Die vorstehenden Darlegungen gestatten einen Vergleich mit den in der elementaren Zahlentheorie vorliegenden Verhältnissen. Sehen wir \(\mkern-8mu\mon{p}\) kongruente Funktionen als nicht verschieden an, so entspricht das System der verschiedenen Funktionen, deren Anzahl wegen des nicht beschränkten Grades unendlich groß ist, dem System der ganzen Zahlen. Insbesondere entsprechen dabei die \((p-1)\) Funktionen nullten Grades den beiden Einheiten \(+1\) und \(-1\) und die Primfunktionen den Primzahlen. Als primär würden bei diesem Vergleich die positiven Zahlen zu bezeichnen sein. Der Zerlegung einer ganzen Zahl in das Produkt einer Einheit und einer Anzahl von „primären“ Primzahlen steht dann hier die eindeutige Zerlegung einer Funktion \(F\) in der Gestalt \Go{or-eq-126-7}{(7)} gegenüber.

\Head{\SecKey{1.2-s2}\HeadMark{1.2-h129}{§ 2. Funktionenkongruenzen bezüglich eines Doppelmoduls}§ 2. Funktionenkongruenzen bezüglich eines Doppelmoduls.}
Die eben entwickelte Analogie wird jetzt weitergeführt durch Aufstellung der Frage, was den gewöhnlichen Zahlenkongruenzen der elementaren \NFolio{FR3}{41}Zahlentheorie im Gebiete des Systems unserer \(\mkern-8mu\mon{p}\) inkongruenten Funktionen \(f(x)\) entspricht. Dem Zahlmodul der Zahlentheorie entsprechend haben wir hier eine etwa durch \(M(x)\) zu bezeichnende Funktion als „Modul“ zu setzen. Zwei Funktionen \(f_1(x)\) und \(f_2(x)\) heißen dann \(\mkern-8mu\mon{M(x)}\) kongruent, wenn die Differenz \(\left(f_2(x)-f_1(x)\right)\) \(\mkern-8mu\mon{p}\) den Teiler \(M(x)\) hat; anderenfalls heißen sie \(\mkern-8mu\mon{M(x)}\) inkongruent. Im ersten Falle gibt es also eine Funktion \(g(x)\), die der Kongruenz:
\[\EqKey{or-eq-130-1}f_2(x)-f_1(x)\equiv g(x)M(x) \pmod{p}\tag{1}\]
genügt, oder es gibt zwei Funktionen \(g(x)\) und \(h(x)\), die die Gleichung erfüllen:
\[\EqKey{or-eq-130-2}f_2(x)-f_1(x)=g(x)M(x)+ph(x).\tag{2}\]
An Stelle von \Go{or-eq-130-1}{(1)} schreiben wir hinfort die Kongruenz in bezug auf den „Doppelmodul“ \(p\), \(M\):
\[f_1(x)\equiv f_2(x)\quad (\operatorname{modd} p,\ M),\tag{3}\]
die also keine andere Bedeutung hat als die Kongruenz \Go{or-eq-130-1}{(1)} oder die Gleichung \Go{or-eq-130-2}{(2)}.

Es ist einleuchtend, daß zwei \(\mkern-8mu\mon{p}\) kongruente Funktionen auch \(\operatorname{modd} p,\ M\) kongruent sind, da \(g(x)\) in \Go{or-eq-130-1}{(1)} \(\mkern-8mu\mon{p}\) mit \(0\) kongruent sein darf. Die neuen Kongruenzen beziehen sich also auf die verschiedenen „Klassen“ \(\mkern-8mu\mon{p}\) kongruenter Funktionen, die wir bei der Betrachtung am Schlusse von \Go{or-1.2-s1}{§ 1} den ganzen Zahlen analog setzten. Der Grad \(m\) des Moduls \(M(x)\) wird \(>0\) angenommen, da bezüglich einer Funktion nullten Grades je zwei Funktionen \(f_1(x)\), \(f_2(x)\) kongruent sind. Auch ist es bequem und beschränkt die Allgemeinheit der Betrachtung nicht, wenn wir \(M(x)\) als primär annehmen. Vermittelst der Division einer beliebigen Funktion \(f(x)\) durch \(M(x)\) kann man die Kongruenz herstellen:
\[f(x)\equiv q(x)M(x)+R(x) \pmod{p},\]
wo \(R(x)\) höchstens den Grad \((m-1)\) hat:
\[\EqKey{or-eq-131-4}R(x)\equiv a_1x^{m-1}+a_2x^{m-2}+\cdots+a_m \pmod{p}.\tag{4}\]
Die Koeffizienten \(a\) können wir hier auf das Intervall \(0\leqq a<p\) beschränkt denken, so daß \(p^m\) \(\mkern-8mu\mon{p}\) inkongruente Funktionen \Go{or-eq-131-4}{(4)} in Betracht kommen. Diese \(p^m\) Funktionen sind dann auch \(\mkern-8mu\mon{p,\ M}\)\Sic{16} inkongruent; denn die Differenz zweier verschiedenen unter ihnen ist eine Funktion mit einem Grade \(n\) des Intervalls \(0\leqq n<m\), und eine solche kann nicht durch die Funktion \(M(x)\) des Grades \(m\) teilbar sein. \emph{Demnach gibt es bezüglich des Doppelmoduls \(\operatorname{modd} p,\ M\) im ganzen \(p^m\) inkongruente Funktionen.}

Auch für die neuen Kongruenzen bleiben die elementaren Rechnungsregeln in Kraft, d. h. man kann zwei Kongruenzen addieren, subtrahieren und miteinander multiplizieren, ohne daß das Ergebnis falsch wird. Auch die Division ist in folgendem Sinne erlaubt. Bestehen die beiden Kongruenzen:
\[\EqKey{or-eq-132-5}f_1F_1\equiv f_2F_2,\quad f_1\equiv f_2\quad (\operatorname{modd} p,\ M),\tag{5}\] \NFolio{FR3}{42}und ist \(f_1\) (und damit \(f_2\)) teilerfremd gegen \(M\), so ist auch:
\[F_1\equiv F_2\quad (\operatorname{modd} p,\ M).\]
Aus der zweiten und ersten Kongruenz \Go{or-eq-132-5}{(5)} folgt nämlich:
\[f_1F_2\equiv f_2F_2\equiv f_1F_1,\quad f_1(F_1-F_2)\equiv 0\quad (\operatorname{modd} p,\ M).\]
Das Produkt \(f_1(F_1-F_2)\) hat also den Teiler \(M\). Da aber \(f_1\) gegen \(M\) teilerfremd ist, so ist nach \Go{or-1.2-s1}{§ 1} der zweite Faktor \((F_1-F_2)\) durch \(M\) teilbar, wie behauptet wurde. Allgemein kann man in einer Kongruenz, deren beide Seiten ganze ganzzahlige Ausdrücke zwischen irgendwelchen Funktionen sind, die einzelne dieser Funktionen an beliebiger Stelle der Kongruenz durch eine \(\operatorname{modd} p,\ M\) kongruente Funktion ersetzen, ohne daß die Kongruenz ihre Gültigkeit verliert.

Wir bilden eine „Kongruenz \(\nu^{\text{ten}}\) Grades mit einer Unbekannten“:
\[\EqKey{or-eq-133-6}f_0y^{\nu}+f_1y^{\nu-1}+f_2y^{\nu-2}+\cdots+f_{\nu}\equiv 0\quad (\operatorname{modd} p,\ M),\tag{6}\]
wo die \(f\) irgendwelche Funktionen sind, deren erste \(f_0\) nicht durch \(M\) teilbar sein soll, und nennen jede Funktion, die für \(y\) eingesetzt diese Kongruenz befriedigt, eine „Wurzel“ derselben. Jede mit einer ersten Wurzel \(\operatorname{modd} p,\ M\) kongruente Funktion ist wieder eine Wurzel, so daß man nur festzustellen braucht, welche Funktionen in einem System von \(p^m\) \(\operatorname{modd} p,\ M\) inkongruenten Funktionen die Kongruenz \Go{or-eq-133-6}{(6)} befriedigen.

Betreffs einer Kongruenz ersten Grades:
\[\EqKey{or-eq-134-7}f_0y+f_1\equiv 0\quad (\operatorname{modd} p,\ M)\tag{7}\]
gilt folgende Betrachtung. Ist \(f_0\) teilerfremd gegen \(M\), und durchläuft \(y\) ein System von \(p^m\) \(\operatorname{modd} p,\ M\) inkongruenten Funktionen, so bilden auch die \(p^m\) Produkte \(f_0y\) ein solches System, und also findet sich unter diesen Produkten eines und nur eines, das \(\equiv -f_1\quad (\operatorname{modd} p,\ M)\) ist. In diesem Falle hat also die Kongruenz \Go{or-eq-134-7}{(7)} eine und nur eine Lösung. Haben indessen \(f_0\) und \(M\) den größten gemeinsamen Teiler \(T\) eines Grades \(\tau>0\), so setze man:
\[f_0\equiv Tg_0,\quad M\equiv TM_0 \pmod{p}\]
und hat in \(g_0\) und \(M_0\) teilerfremde Funktionen. Soll die Kongruenz \Go{or-eq-134-7}{(7)} lösbar sein, so muß auch \(f_1\) den Teiler \(T\) haben. Setzen wir entsprechend \(f_1\equiv Tg_1 \pmod{p}\), so folgt aus \Go{or-eq-134-7}{(7)}:
\[\EqKey{or-eq-134-8}g_0y+g_1\equiv 0\quad (\operatorname{modd} p,\ M_0),\tag{8}\]
wie auch umgekehrt aus dieser Kongruenz rückwärts wieder die Kongruenz \Go{or-eq-134-7}{(7)} folgt. Nun hat die Kongruenz \Go{or-eq-134-8}{(8)} \(\operatorname{modd} p,\ M\Sic{17}\) eine und nur eine Lösung \(y_0\), aus der alle Lösungen \(\mkern-8mu\mon{p}\) in der Gestalt:
\[y\equiv y_0+hM_0 \pmod{p}\tag{9}\]
herstellbar sind, unter \(h\) eine beliebige Funktion verstanden. Wir haben die \(\operatorname{modd} p,\ M\) inkongruenten unter diesen Lösungen abzuzählen. Nun sind aber zwei unter diesen Lösungen:
\[y_1\equiv y_0+h_1M_0,\quad y_2\equiv y_0+h_2M_0\quad (\operatorname{modd} p,\ M)\] \NFolio{FR3}{43}stets und nur dann \(\operatorname{modd} p,\ M\) kongruent, wenn:
\[\begin{aligned}(h_1-h_2)M_0&\equiv 0\quad (\operatorname{modd} p,\ TM_0),\\ h_1-h_2&\equiv 0\quad (\operatorname{modd} p,\ T)\end{aligned}\]
zutrifft. Da wir \(\operatorname{modd} p,\ T\) im ganzen \(p^{\tau}\) inkongruente Funktionen \(h\) haben, so ist folgender Satz ersichtlich: \emph{Die Kongruenz ersten Grades \Go{or-eq-134-7}{(7)} hat \(\operatorname{modd} p,\ M\) eine und nur eine Lösung \(y\), wenn \(f_0\) teilerfremd gegen \(M\) ist. Haben \(f_0\) und \(M\) einen größten gemeinschaftlichen Teiler \(T\) vom Grade \(\tau\), so ist die Kongruenz \Go{or-eq-134-7}{(7)} nur lösbar, wenn \(T\) auch in \(f_1\) aufgeht; und es ist dann \(p^{\tau}\) die Anzahl \(\operatorname{modd} p,\ M\) inkongruenter Wurzeln.}

Es besteht der Satz: \emph{Sind \(M_1(x)\) und \(M_2(x)\) teilerfremd, so bilden die gemeinsamen Wurzeln der beiden Kongruenzen:}
\[\EqKey{or-eq-135-10}y\equiv f_1\quad (\operatorname{modd} p,\ M_1),\quad y\equiv f_2\quad (\operatorname{modd} p,\ M_2)\tag{10}\]
\emph{eine und nur eine Funktionsklasse \((\operatorname{modd} p,\ M_1\cdot M_2)\).} Die erste Kongruenz \Go{or-eq-135-10}{(10)} wird von allen \(\mkern-8mu\mon{p}\) durch:
\[y\equiv f_1+zM_1 \pmod{p}\tag{11}\]
gegebenen \(y\) befriedigt, wo \(z\) eine beliebige Funktion ist. Damit dieses \(y\) auch die zweite Kongruenz \Go{or-eq-135-10}{(10)} befriedigt, muß \(z\) der Kongruenz:
\[M_1z\equiv f_2-f_1\quad (\operatorname{modd} p,\ M_2)\]
genügen. Sie hat, da \(M_1\) teilerfremd gegen \(M_2\) ist, \(\operatorname{modd} p,\ M_2\) eine und nur eine Lösung \(g\), woraus sich für \(y\) die Kongruenzen:
\[\begin{aligned}y&\equiv f_1+gM_1+hM_1M_2 \pmod{p},\\ y&\equiv f_1+gM_1\quad (\operatorname{modd} p,\ M_1M_2)\end{aligned}\]
ergeben. Aus der letzten Kongruenz folgt der aufgestellte Satz.

Ist \(P(x)\) eine Primfunktion \(m^{\text{ten}}\) Grades, so besteht der Satz: \emph{Eine Kongruenz \(n^{\text{ten}}\) Grades:}
\[\EqKey{or-eq-136-12}f_0y^n+f_1y^{n-1}+f_2y^{n-2}+\cdots+f_n\equiv 0\quad (\operatorname{modd} p,\ P)\tag{12}\]
\emph{kann höchstens \(n\) \((\operatorname{modd} p,\ P)\) inkongruente Wurzeln haben.} Der Satz ist für \(n=1\) richtig. Hier liegt, da \(f_0\) nicht durch \(P\) teilbar ist, „eine“ Wurzel vor. Der Satz sei bereits bewiesen für alle Grade \(2\), \(3\), \(\cdots\), \(n-1\). Dann ist er auch für den Grad \(n\) richtig. Hätte nämlich die Kongruenz \Go{or-eq-136-12}{(12)} \(\operatorname{modd} p,\ P\) die \((n+1)\) inkongruenten Wurzeln \(y_1\), \(y_2\), \(\cdots\), \(y_{n+1}\), so knüpfen wir an die in \(y\) identisch bestehende Gleichung:
\[\EqKey{or-eq-136-13}\begin{gathered}(f_0y^n+f_1y^{n-1}+\cdots+f_n)-(f_0y_1^n+f_1y_1^{n-1}+\cdots+f_n)\\ =(y-y_1)(f_0y^{n-1}+g_1y^{n-2}+\cdots+g_{n-1}),\end{gathered}\tag{13}\]
wo auch die \(g_1\), \(\cdots\), \(g_{n-1}\) Funktionen von \(x\) sind. Da in \Go{or-eq-136-13}{(13)} links die zweite Klammer \(\equiv 0\quad (\operatorname{modd} p,\ P)\) ist, und auch die erste Klammer für \(y=y_2\), \(y_3\), \(\cdots\), \(y_{n+1}\) bezüglich des Doppelmoduls mit \(0\) kongruent ist, so ist auch:
\[(y-y_1)(f_0y^{n-1}+g_1y^{n-2}+\cdots+g_{n-1})\equiv 0\quad (\operatorname{modd} p,\ P)\] \NFolio{FR3}{44}für \(y=y_2\), \(y_3\), \(\cdots\), \(y_{n+1}\). Da \(P\) Primfunktion ist, so sind die \(n\) Funktionen \((y_2-y_1)\), \((y_3-y_1)\), \(\cdots\), \((y_{n+1}-y_1)\) teilerfremd gegen \(P\). Also hätte die Kongruenz \((n-1)^{\text{ten}}\) Grades:
\[f_0y^{n-1}+g_1y^{n-2}+\cdots+g_{n-1}\equiv 0\quad (\operatorname{modd} p,\ P)\]
\(n\) inkongruente Wurzeln \(y_2\), \(y_3\), \(\cdots\), \(y_{n+1}\), was nicht zutrifft. Damit ist der Schluß der vollständigen Induktion zum Beweise des Satzes vollzogen.

Als Zusatz ergibt sich: \emph{Hat die Kongruenz \Go{or-eq-136-12}{(12)} wirklich \(n\) inkongruente Wurzeln \(y_1\), \(y_2\), \(\cdots\), \(y_n\), so sind die Koeffizienten von:}
\[f_0y^n+f_1y^{n-1}+f_2y^{n-2}+\cdots+f_n\tag{14}\]
\emph{den entsprechenden Koeffizienten in der nach abfallenden Potenzen von \(y\) geordneten Funktion:}
\[f_0(y-y_1)(y-y_2)(y-y_3)\cdots(y-y_n)\tag{15}\]
\emph{von \(y\) bezüglich des Doppelmoduls \(p\), \(P\) kongruent.} Anderenfalls würde die Kongruenz:
\[f_0y^n+f_1y^{n-1}+\cdots+f_n-f_0\prod_{k=1}^{n}(y-y_k)\equiv 0\quad (\operatorname{modd} p,\ P),\]
die den Grad \(n\) nicht mehr erreicht, die \(n\) inkongruenten Wurzeln \(y_k\) haben.

\Head{\SecKey{1.2-s3}\HeadMark{1.2-h138}{§ 3. Anzahl der gegen den Modul M teilerfremden Funktionenklassen}§ 3. Anzahl der gegen den Modul \(M\) teilerfremden Funktionenklassen.}
Es sei \(t(x)\) irgend ein Teiler von \(M(x)\), und es werde \(M\equiv t\cdot M_0 \pmod{p}\) gesetzt. Aus \Go{or-eq-130-1}{(1)} \Go{or-f-FR3-41}{S. 41} folgt, daß, wenn eine Funktion \(f\) mit \(M\) den größten gemeinschaftlichen Teiler \(t\) hat, jede \(\operatorname{modd} p,\ M\) mit \(f\) kongruente Funktion gleichfalls mit \(M\) den größten gemeinschaftlichen Teiler \(t\) hat. Dieser Teiler ist also ein Attribut der Funktionenklasse. Entsprechend einer Bezeichnung aus den Elementen der Zahlentheorie versteht man unter \(\varphi(M)\) die Anzahl \(\operatorname{modd} p,\ M\) inkongruenter gegen \(M\) teilerfremder Funktionen, also mit anderen Worten die Anzahl der Funktionenklassen \(\operatorname{modd} p,\ M\), die mit \(M\) den größten gemeinschaftlichen Teiler \(t=1\) haben. Folgende Überlegung führt zur Bestimmung dieser Anzahl \(\varphi(M)\):

Es sei \(t\) ein beliebiger Teiler des Grades \(\tau\) von \(M\) und \(M\equiv t\cdot M_0 \pmod{p}\). Für zwei durch \(t\) teilbare Funktionen \(f_1t\) und \(f_2t\) gilt die Kongruenz:
\[f_1t\equiv f_2t\quad (\operatorname{modd} p,\ tM_0)\]
stets und nur dann, wenn:
\[f_1\equiv f_2\quad (\operatorname{modd} p,\ M_0)\]
ist. Nun gibt es \(\operatorname{modd} p,\ M_0\), da \(M_0\) den Grad \((m-\tau)\) hat, \(p^{m-\tau}\) inkongruente Funktionen. Also haben wir im ganzen \(p^{m-\tau}\) Funktionenklassen \(\operatorname{modd} p,\ M\), die mit \(M\) den Teiler \(t\) des Grades \(\tau\) gemein haben.

Insbesondere ist \(t\) der größte gemeinschaftliche Teiler von \(M\) und der zu \(f\cdot t\) gehörenden Funktionenklasse, wenn \(f\) teilerfremd gegen \(M_0\) ist. Die Anzahl der gegen \(M_0\) teilerfremden Funktionenklassen \((\operatorname{modd} p,\ M_0)\) \NFolio{FR3}{45}sollte aber durch \(\varphi(M_0)\) bezeichnet werden. \emph{Mithin gibt es \(\varphi(M_0)\) bezüglich des Doppelmoduls \(p\), \(M\) inkongruente Funktionenklassen, die mit \(M\) den größten gemeinschaftlichen Teiler \(t\) haben.} Durchläuft \(t\) alle primären Teiler von \(M\), so gilt dasselbe von \(M_0\), da wir \(M\) als primär annehmen durften. Jede der \(p^m\) \(\operatorname{modd} p,\ M\) inkongruenten Zahlklassen\Sic{18} hat einen bestimmten unter diesen Teilern mit \(M\) als größten gemeinschaftlichen Teiler. \emph{Es gilt somit die Regel:}
\[\EqKey{or-eq-141-1}\sum_{t}\varphi(t)=p^m,\tag{1}\]
\emph{wo sich die links stehende Summe auf alle primären Teiler von \(M\) bezieht.}

Ist insbesondere \(M\) die Potenz \(P^e\) einer primären Primfunktion \(P\) vom Grade \(n\), so ist \(m=e\cdot n\), und die gesamten primären Teiler von \(M\) sind\Fn{Man beachte, daß wir hier auch den Teiler \(1\) mitzurechnen haben, der \(\varphi(1)=1\) liefert. In der voraufgehenden Überlegung entspricht er dem Falle \(t=M\), \(M_0=1\) und liefert die eine \(\operatorname{modd} p,\ M\) mit \(0\) kongruente Funktionenklasse, d. h. das System der \(\mkern-8mu\mon{p}\) durch \(M\) teilbaren Funktionen.}:
\[1,\ P,\ P^2,\ P^3,\ \cdots,\ P^e.\]
Die Regel \Go{or-eq-141-1}{(1)} ergibt:
\[\varphi(1)+\varphi(P)+\varphi(P^2)+\cdots+\varphi(P^e)=p^{en}.\]
Da sie für jede Anzahl \(e\) gilt, so hat man weiter:
\[\varphi(1)+\varphi(P)+\varphi(P^2)+\cdots+\varphi(P^{e-1})=p^{(e-1)n}.\]
Durch Subtraktion dieser Gleichung von der voraufgehenden ergibt sich für den Fall, daß \(M\) die \(e^{\text{te}}\) Potenz einer Primfunktion \(n^{\text{ten}}\) Grades ist:
\[\EqKey{or-eq-142-2}\varphi(P^e)=p^{en}\left(1-\frac{1}{p^n}\right).\tag{2}\]

Sind \(M_1\) und \(M_2\) teilerfremd, so gehen wir auf die an die Kongruenzen \Go{or-eq-135-10}{(10)} \Go{or-f-FR3-43}{S. 43} angeschlossene Betrachtung zurück. Wir bilden uns die Kongruenzen:
\[\EqKey{or-eq-143-3}y\equiv f_1\quad (\operatorname{modd} p,\ M_1),\tag{3}\]
indem wir \(f_1\) ein System von \(\varphi(M_1)\) \(\operatorname{modd} p,\ M_1\) inkongruenten gegen \(M_1\) teilerfremden Funktionen durchlaufen lassen. Ebenso setzen wir die \(\varphi(M_2)\) Kongruenzen:
\[\EqKey{or-eq-143-4}y\equiv f_2\quad (\operatorname{modd} p,\ M_2)\tag{4}\]
an. Jedem der \(\varphi(M_1)\cdot\varphi(M_2)\) Paare von Kongruenzen \Go{or-eq-143-3}{(3)}, \Go{or-eq-143-4}{(4)} entspricht nach \Go{or-f-FR3-43}{S. 43} eindeutig eine Kongruenz:
\[\EqKey{or-eq-143-5}y\equiv F\quad (\operatorname{modd} p,\ M_1M_2),\tag{5}\]
in der \(F\) teilerfremd gegen \(M_1\cdot M_2\) ist; denn es gilt \(F\equiv f_1\quad (\operatorname{modd} p,\ M_1)\) und \(F\equiv f_2\quad (\operatorname{modd} p,\ M_2)\), so daß \(F\) gegen \(M_1\) und \(M_2\) teilerfremd ist. Bilden wir andererseits die \(\varphi(M_1M_2)\) Kongruenzen \Go{or-eq-143-5}{(5)}, indem wir \(F\) ein System \(\operatorname{modd} p,\ M_1\cdot M_2\) inkongruenter gegen \(M_1\cdot M_2\) teilerfremder Funktionen durchlaufen lassen, so entspricht auch umgekehrt jeder dieser \(\varphi(M_1M_2)\) Kongruenzen \Go{or-eq-143-5}{(5)} eindeutig ein Paar von Kongruenzen \Go{or-eq-143-3}{(3)}, \Go{or-eq-143-4}{(4)}, \NFolio{FR3}{46}in denen \(f_1\) teilerfremd gegen \(M_1\) und \(f_2\) teilerfremd gegen \(M_2\) ist. Damit haben wir für teilerfremde Funktionen \(M_1\), \(M_2\) die Regel gewonnen:
\[\EqKey{or-eq-143-6}\varphi(M_1M_2)=\varphi(M_1)\cdot\varphi(M_2).\tag{6}\]

Die Regeln \Go{or-eq-142-2}{(2)} und \Go{or-eq-143-6}{(6)} liefern nun unmittelbar folgendes Ergebnis: \emph{Ist die Primfunktionenzerlegung von \(M\) durch:}
\[M\equiv P_1^{e_1}P_2^{e_2}P_3^{e_3}\cdots P_{\nu}^{e_{\nu}} \pmod{p}\tag{7}\]
\emph{gegeben, so ist die Anzahl \(\varphi(M)\) der \(\operatorname{modd} p,\ M\) inkongruenten, gegen \(M\) teilerfremden Funktionenklassen durch:}
\[\EqKey{or-eq-144-8}\varphi(M)=p^m\left(1-\frac{1}{p^{n_1}}\right)\left(1-\frac{1}{p^{n_2}}\right)\cdots\left(1-\frac{1}{p^{n_{\nu}}}\right)\tag{8}\]
\emph{dergestalt\Sic{19}, wo \(m\) der Grad von \(M\) und \(n_1\), \(n_2\), \(\cdots\), \(n_{\nu}\) die der Gleichung \Go{or-eq-126-8}{(8)} \Go{or-f-FR3-39}{S. 39} genügenden Grade von \(P_1\), \(P_2\), \(\cdots\), \(P_{\nu}\) sind.}

Man kann die Regel \Go{or-eq-144-8}{(8)} auch aus \Go{or-eq-141-1}{(1)} auf Grund eines bekannten und vielfach verwendeten arithmetischen Satzes ableiten, der zunächst aufgestellt werden soll. Ist \(m\) eine ganze Zahl \(>1\), und sind \(p_1\), \(p_2\), \(\cdots\), \(p_{\nu}\) die verschiedenen in \(m\) aufgehenden Primzahlen, so bilden wir folgende \((\nu+1)\) Zeilen \(Z_0\), \(Z_1\), \(\cdots\), \(Z_{\nu}\) von Teilern der Zahl \(m\):
\[\begin{array}{lccccc}(Z_0)&&&m,&&\\ (Z_1)&\frac{m}{p_1},&\frac{m}{p_2},&\frac{m}{p_3},&\cdots,&\frac{m}{p_{\nu}},\\[7pt] (Z_2)&\frac{m}{p_1p_2},&\frac{m}{p_1p_3},&\frac{m}{p_1p_4},&\cdots,&\frac{m}{p_{\nu-1}p_{\nu}},\\[7pt] (Z_3)&\frac{m}{p_1p_2p_3},&\frac{m}{p_1p_2p_4},&&\cdots,&\frac{m}{p_{\nu-2}p_{\nu-1}p_{\nu}},\\[7pt] \hdotsfor{6},\\ (Z_{\nu})&&&\frac{m}{p_1p_2\cdots p_{\nu}}.&&\end{array}\]
Die Zeile \(Z_k\) entspricht den \(\binom{\nu}{k}\) Kombinationen der Primzahlen \(p_1\), \(p_2\), \(\cdots\), \(p_{\nu}\) zu je \(k\) und enthält also \(\binom{\nu}{k}\) Teiler von \(m\). Die in den Zeilen \(Z_0\), \(Z_2\), \(Z_4\), \(\cdots\) stehenden Teiler von \(m\) fassen wir zu einem Teilersystem \(\Sigma_0\) zusammen, ebenso die in den Zeilen \(Z_1\), \(Z_3\), \(Z_5\), \(\cdots\) stehenden Zahlen zum Teilersystem \(\Sigma_1\). Beide Systeme enthalten gleich viele Teiler; denn es ist bekanntlich:
\[1+\binom{\nu}{2}+\binom{\nu}{4}+\cdots=\binom{\nu}{1}+\binom{\nu}{3}+\binom{\nu}{5}+\cdots\]

Es besteht die Tatsache: \emph{Jede in \(m\) aufgehende Zahl \(t\) ist als Teiler in ebenso vielen Zahlen des Systems \(\Sigma_0\) wie des Systems \(\Sigma_1\) enthalten, abgesehen allein vom Teiler \(t=m\), der nur in einer Zahl von \(\Sigma_0\), nämlich in \(m\) selbst, als Teiler auftritt.} Ein von \(m\) selbst verschiedener Teiler \(t\) per\Sic{20} Zahl \(m\) enthalte nämlich \(\mu\) unter den Primzahlen \(p\), die wir an erster \NFolio{FR3}{47}Stelle anordnen und also \(p_1\), \(p_2\), \(\cdots\), \(p_{\mu}\) nennen, in geringerem Grade als \(m\)\Fn{Es gilt \(\mu>0\), da \(t<m\) sein sollte.}. Dann geht \(t\) in der einen Zahl der Zeile \(Z_0\) auf; ferner geht \(t\) auf in \(\binom{\mu}{1}\) Zahlen der Zeile \(Z_1\), in \(\binom{\mu}{2}\) Zahlen der Zeile \(Z_2\), \(\binom{\mu}{3}\) Zahlen der Zeile \(Z_3\) usw. Die Behauptung folgt nun einfach aus der Gleichung:
\[1+\binom{\mu}{2}+\binom{\mu}{4}+\cdots=\binom{\mu}{1}+\binom{\mu}{3}+\binom{\mu}{5}+\cdots.\]

Es sei nun \(\Phi(n)\) eine Funktion, die für jedes positive ganzzahlige Argument \(n\) einen bestimmten endlichen Wert hat, und es werde eine zweite Funktion \(\Psi(m)\) durch:
\[\EqKey{or-eq-147-9}\Psi(m)=\sum_{t}\Phi(t)\tag{9}\]
erklärt, wo sich die Summe auf die gesamten Teiler \(t\) von \(m\), unter Einschluß von \(1\) und \(m\), bezieht. Dann gilt der Satz: \emph{Es läßt sich umgekehrt die Funktion \(\Phi\) durch \(\Psi\) in der Gestalt:}
\[\EqKey{or-eq-147-10}\Phi(m)=\Psi(m)-\sum_{i}\Psi\left(\frac{m}{p_i}\right)+\sum_{i,\,k}\Psi\left(\frac{m}{p_ip_k}\right)-\sum_{i,\,k,\,l}\Psi\left(\frac{m}{p_ip_kp_l}\right)+\cdots\tag{10}\]
\emph{ausdrücken, wo sich die Summen auf die Zahlen der Zeilen \(Z_0\), \(Z_1\), \(Z_2\), \(\cdots\) als Argumente der \(\Psi\) beziehen.} Der Satz ist eine unmittelbare Folge des voraufgehenden. Drückt man nämlich alle in \Go{or-eq-147-10}{(10)} rechts stehenden Funktionen \(\Psi\) nach \Go{or-eq-147-9}{(9)} durch \(\Phi\) aus, so kommt \(\Phi(m)\) in \Go{or-eq-147-10}{(10)} rechts nur einmal vor, herrührend vom ersten Gliede \(\Psi(m)\). Für jeden anderen Teiler \(t\) von \(m\) aber tritt \(\Phi(t)\) nach dem vorausgehenden Satze ebenso oft mit positivem als mit negativen\Sic{21} Vorzeichen auf, so daß die Gleichung \Go{or-eq-147-10}{(10)} zur Identität \(\Phi(m)=\Phi(m)\) wird.

Der Beweis des Satzes \Go{or-eq-147-10}{(10)} beruht nur auf Betrachtungen der Kombinatorik. Er bleibt gültig, wenn wir \(m\) durch \(M\) ersetzen, unter \(P_1\), \(P_2\), \(\cdots\), \(P_{\nu}\) die verschiedenen in \(M\) aufgehenden primären Primfunktionen und unter \(t\) die gesamten Teiler von \(M\) verstehen; denn die Herstellung dieser Teiler aus den Primfunktionen \(P_1\), \(P_2\), \(\cdots\), \(P_{\nu}\) geschieht nach genau demselben Gesetz, wie die Herstellung aller Teile\Sic{22} \(t\) von \(m\) aus den Primfaktoren \(p_1\), \(p_2\), \(\cdots\), \(p_{\nu}\) dieser Zahl. Betrachten wir demnach die Gleichung \Go{or-eq-141-1}{(1)} als ein Beispiel für die allgemeine Gleichung \Go{or-eq-147-9}{(9)}, so folgt umgekehrt, wenn wir wieder unter \(m\) den Grad von \(M\) und unter \(n_1\), \(n_2\), \(\cdots\), \(n_{\nu}\) die Grade von \(P_1\), \(P_2\), \(\cdots\), \(P_{\nu}\) verstehen:
\[\varphi(M)=p^m-\sum_{i}p^{m-n_i}+\sum_{i,\,k}p^{m-n_i-n_k}-\sum_{i,\,k,\,l}p^{m-n_i-n_k-n_l}+\cdots.\tag{11}\]
Damit aber haben wir in entwickelter Gestalt die Gleichung \Go{or-eq-144-8}{(8)} wiedergewonnen.

\Head{\SecKey{1.2-s4}\HeadMark{1.2-h149}{§ 4. Verallgemeinerung des Fermatschen Satzes und verwandte Sätze}§ 4. Verallgemeinerung des Fermatschen Satzes und verwandte Sätze.}
Es mögen \(f_1\), \(f_2\), \(\cdots\), \(f_{\varphi}\) ein System von \(\varphi\) \(\operatorname{modd} p,\ M\) inkongruenten gegen \(M\) teilerfremden Funktionen bilden. Ist \(f\) eine einzelne dieser \NFolio{FR3}{48}Funktionen, so sind auch die \(\varphi\) Produkte \(f_1f\), \(f_2f\), \(\cdots\), \(f_{\varphi}f\) gegen \(M\) teilerfremd und \(\operatorname{modd} p,\ M\) inkongruent. Somit sind die Funktionen \(f_if\) den Funktionen \(f_k\) umkehrbar eindeutig als \(\operatorname{modd} p,\ M\) kongruent zugewiesen, so daß insbesondere das Produkt der Funktionen \(f_1\), \(f_2\), \(\cdots\), \(f_{\varphi}\) dem Produkte der \(f_1f\), \(f_2f\), \(\cdots\), \(f_{\varphi}f\) kongruent ist:
\[f^{\varphi}\cdot\prod_{i}f_i\equiv\prod_{i}f_i\quad (\operatorname{modd} p,\ M).\]
Da das Produkt der \(f_i\) teilerfremd gegen \(M\) ist, so folgt als Verallgemeinerung des \Sp{Fermat}schen Lehrsatzes: \emph{Jede gegen \(M\) teilerfremde Funktion \(f\) genügt der Kongruenz:}
\[f^{\varphi}\equiv 1\quad (\operatorname{modd} p,\ M).\tag{1}\]

Ist \(M\) eine Primfunktion \(P\) des Grades \(n\), so lautet diese Kongruenz:
\[\EqKey{or-eq-151-2}f^{p^n-1}\equiv 1\quad (\operatorname{modd} p,\ P).\tag{2}\]
Multipliziert man mit \(f\), so folgt:
\[\EqKey{or-eq-151-3}f^{p^n}\equiv f\quad (\operatorname{modd} p,\ P)\tag{3}\]
als eine Kongruenz, die auch für die \(\pmod{p}\) durch \(P\) teilbaren Funktionen \(f\) gilt. Umgekehrt folgt \Go{or-eq-151-2}{(2)} aus \Go{or-eq-151-3}{(3)} für alle nicht durch \(P\) teilbaren Funktionen. \emph{Ist \(P\) eine Primfunktion des Grades \(n\), so genügt jede Funktion \(f\) \(\operatorname{modd} p,\ P\) der Kongruenz \Go{or-eq-151-3}{(3)}.} Da es \(p^n\) \(\operatorname{modd} p,\ P\) inkongruente Funktionen gibt, so hat die Kongruenz:
\[y^{p^n}\equiv y\quad (\operatorname{modd} p,\ P)\tag{4}\]
die Höchstzahl inkongruenter Wurzeln, die sie ihrem Grade nach überhaupt haben kann (vgl. \Go{or-f-FR3-43}{S. 43}).

Man bilde jetzt die Reihe der Funktionen:
\[\EqKey{or-eq-152-5}f,\ f^p,\ f^{p^2},\ f^{p^3},\ f^{p^4},\ \cdots.\tag{5}\]
Es möge sich zeigen, daß:
\[\EqKey{or-eq-152-6}f^{p^i}\equiv f^{p^{i+k}}\quad (\operatorname{modd} p,\ P)\tag{6}\]
gilt. Erhebt man rechts und links zur \(p^{\text{ten}}\) Potenz, so folgt:
\[\EqKey{or-eq-152-7}f^{p^{i+1}}\equiv f^{p^{i+1+k}}\quad (\operatorname{modd} p,\ P).\tag{7}\]
Durch Erheben zur Potenz \(p^{n-1}\) folgt aus \Go{or-eq-152-6}{(6)}:
\[\left.\begin{aligned}f^{p^{n+i-1}}&\equiv f^{p^{n+i-1+k}}\\ \left(f^{p^n}\right)^{p^{i-1}}&\equiv\left(f^{p^n}\right)^{p^{i-1+k}}\end{aligned}\right\}\quad (\operatorname{modd} p,\ P)\]
und also mit Benutzung von \Go{or-eq-151-3}{(3)} weiter:
\[\EqKey{or-eq-152-8}f^{p^{i-1}}\equiv f^{p^{i-1+k}}\quad (\operatorname{modd} p,\ P).\tag{8}\]
Aus der Kongruenz \Go{or-eq-152-6}{(6)} sind also die Kongruenzen \Go{or-eq-152-7}{(7)} und \Go{or-eq-152-8}{(8)} einfache Folgen. Hieraus ergibt sich über die Reihe der Funktionen \Go{or-eq-152-5}{(5)} folgender Satz: \emph{Ist \(\tau\) die kleinste positive Zahl, für die:}
\[f^{p^{\tau}}\equiv f\quad (\operatorname{modd} p,\ P)\tag{9}\] \NFolio{FR3}{49}\emph{gilt, so sagen wir, die Funktion \(f\) gehöre zur Zahl \(\tau\). Es sind dann die Funktionen:}
\[\EqKey{or-eq-152-10}f,\ f^p,\ f^{p^2},\ \cdots,\ f^{p^{\tau-1}}\tag{10}\]
\emph{\(\operatorname{modd} p,\ P\) durchweg inkongruent, während die weiter folgenden Glieder der Reihe \Go{or-eq-152-5}{(5)} immer wieder mit den Funktionen \Go{or-eq-152-10}{(10)} in der gleichen Reihenfolge kongruent sind. Insbesondere sind mit \(f\) kongruent die Funktionen \(f^{p^{\tau}}\), \(f^{p^{2\tau}}\), \(f^{p^{3\tau}}\), \(f^{p^{4\tau}}\), \(\cdots\), so daß zufolge \Go{or-eq-151-3}{(3)} die Zahl \(\tau\) ein Teiler des Grades \(n\) der Primfunktion \(P\) ist.}

Nicht nur die Funktion \(f\), sondern auch die übrigen \((\tau-1)\) Funktionen \Go{or-eq-152-10}{(10)} gehören zur Zahl \(\tau\). Nennt man nämlich die \((i+1)^{\text{te}}\) Funktion der Reihe \Go{or-eq-152-10}{(10)} kurz \(f_i\), so folgt durch wiederholtes Erheben zur \(p^{\text{ten}}\) Potenz:
\[f_i\equiv f^{p^i},\quad f_i^p\equiv f^{p^{i+1}},\quad f_i^{p^2}\equiv f^{p^{i+2}},\ \cdots,\]
so daß die entsprechend \Go{or-eq-152-10}{(10)} aus \(f_i\) gebildete Reihe einfach eine zyklische Permutation der Reihe \Go{or-eq-152-10}{(10)} darstellt. Ist \(g\) eine in der Reihe \Go{or-eq-152-10}{(10)} nicht auftretende, gleichfalls zur Zahl \(\tau\) gehörende Funktion, so gehören auch die \(\tau\) inkongruenten Funktionen:
\[g,\ g^p,\ g^{p^2},\ \cdots,\ g^{p^{\tau-1}}\tag{11}\]
zur Zahl \(\tau\) und es ist keine dieser Funktionen mit einer der \(\tau\) Funktionen \Go{or-eq-152-10}{(10)} kongruent. Wäre nämlich:
\[g^{p^i}\equiv f^{p^k}\quad (\operatorname{modd} p,\ P),\]
so würde durch Erheben zur Potenz \(p^{n-i}\) folgen:
\[g^{p^n}\equiv g\equiv f^{p^{n+k-i}}\quad (\operatorname{modd} p,\ P),\]
so daß \(g\) in der Reihe \Go{or-eq-152-5}{(5)} und also entgegen der Annahme auch in der Reihe \Go{or-eq-152-10}{(10)} eine kongruente Funktion hätte. Wir notieren hiernach den Satz: \emph{Unter den \(p^n\) \(\operatorname{modd} p,\ P\) inkongruenten Funktionen finden sich für jeden Teiler \(\tau\) von \(n\) im ganzen \(\tau\cdot\psi(\tau)\) zu \(\tau\) gehörende Funktionen, unter \(\psi(\tau)\) eine gewisse von \(\tau\) abhängende nicht-negative ganze Zahl verstanden.} Die fragliche Anzahl ist nämlich ein Vielfaches von \(\tau\), das „Vielfache“ \(0\) einstweilen nicht ausgeschlossen.

Jede zur Zahl \(\tau\) gehörende Funktion \(f\) ist eine Wurzel der Kongruenz:
\[\EqKey{or-eq-154-12}y^{p^{\tau}}\equiv y\quad (\operatorname{modd} p,\ P),\tag{12}\]
und umgekehrt ist jede Wurzel dieser Kongruenz eine Funktion, die entweder zu \(\tau\) oder zu einem Divisor \(\delta\) von \(\tau\) gehört. Auch findet sich jede zu einem Divisor \(\delta\) von \(\tau\) gehörende Funktion unter den Wurzeln von \Go{or-eq-154-12}{(12)}. Es ist nun leicht zu sehen, daß diese Kongruenz \(p^{\tau}\) inkongruente Wurzeln hat. Da nämlich \(\tau\) in \(n\) und also \((p^{\tau}-1)\) in \((p^n-1)\) aufgeht, so geht die Funktion \((y^{p^{\tau}-1}-1)\) in \((y^{p^n-1}-1)\) und also auch \((y^{p^{\tau}}-y)\) in \((y^{p^n}-y)\) auf. Die Kongruenz:
\[y^{p^n}-y\equiv 0\quad (\operatorname{modd} p,\ P)\]
ist demnach reduzibel, und zwar zerlegbar in:
\[\EqKey{or-eq-154-13}y^{p^{\tau}}-y\equiv 0\quad (\operatorname{modd} p,\ P)\tag{13}\] \NFolio{FR3}{50}und eine zweite Kongruenz des Grades \((p^n-p^{\tau})\). Beide Kongruenzen zusammen haben \(p^n\) inkongruente Lösungen; und da bei keiner von beiden die Anzahl der inkongruenten Wurzeln den Grad übertreffen kann, so hat die Kongruenz \Go{or-eq-154-13}{(13)} in der Tat \(p^{\tau}\) inkongruente Lösungen. Nun gehören zur Zahl \(\delta\), die ja auch ein Teiler von \(n\) ist, nach unserer Bezeichnung \(\delta\psi(\delta)\) Funktionen. Man hat somit die Gleichung:
\[\EqKey{or-eq-154-14}\sum_{\delta}\delta\psi(\delta)=p^{\tau},\tag{14}\]
wo sich die Summe auf alle Teiler \(\delta\) von \(\tau\) bezieht.

Das allgemeine arithmetische Theorem \Go{or-eq-147-10}{(10)} \Go{or-f-FR3-47}{S. 47} gestattet uns, auf Grund von \Go{or-eq-154-14}{(14)} sofort auch \(\psi(\tau)\) zu bestimmen. Wir finden, wenn wir die Gleichung \Go{or-eq-154-14}{(14)} als ein Beispiel der allgemeinen Gleichung \Go{or-eq-147-9}{(9)} \Go{or-f-FR3-47}{S. 47} benutzen, für \(\psi(\tau)\) den Ausdruck:
\[\tau\psi(\tau)=p^{\tau}-\sum_{i}p^{\frac{\tau}{q_i}}+\sum_{i,\,k}p^{\frac{\tau}{q_iq_k}}-\sum_{i,\,k,\,l}p^{\frac{\tau}{q_iq_kq_l}}+\cdots,\tag{15}\]
wenn \(q_1\), \(q_2\), \(q_3\), \(\cdots\) die verschiedenen Primfaktoren der Zahl \(\tau\) sind.

Überraschend ist, daß die Zahl \(\psi(\tau)\) nur von \(\tau\) abhängt und sich als unabhängig erweist vom Grade \(n\) der hier zugrunde liegenden Primfunktion \(P\), sowie von dieser Primfunktion selbst. Dies wird durch die gleich folgende Entwicklung verständlich.

\Head{\SecKey{1.2-s5}\HeadMark{1.2-h157}{§ 5. Anzahl der Primfunktionen gegebenen Grades}§ 5. Anzahl der Primfunktionen gegebenen Grades.}
Wir betrachten die Funktion:
\[\EqKey{or-eq-158-1}x^{p^m}-x\tag{1}\]
für ein positives ganzzahliges \(m\) und denken sie \(\mkern-8mu\mon{p}\) in ihre primären Primfunktionen zerlegt:
\[\EqKey{or-eq-158-2}x^{p^m}-x\equiv P_1\cdot P_2\cdots P_{\nu} \pmod{p}.\tag{2}\]

Von den rechts stehenden Primfunktionen können keine zwei \(\mkern-8mu\mon{p}\) kongruent sein. Es wäre nämlich sonst die Funktion \Go{or-eq-158-1}{(1)} durch das Quadrat einer Primfunktion und also ihre Ableitung mindestens durch die erste Potenz dieser Primfunktion teilbar. Indessen ist die Ableitung der Funktion \Go{or-eq-158-1}{(1)} \(\mkern-8mu\mon{p}\) mit \(-1\), also mit einer Funktion nullten Grades kongruent und kann also durch keine Primfunktion teilbar sein.

Es findet sich in \Go{or-eq-158-2}{(2)} rechts jede Primfunktion \(P\), deren Grad \(t\) ein Teiler von \(m\) ist. Zufolge \Go{or-eq-151-3}{(3)}, \Go{or-f-FR3-48}{S. 48} gilt nämlich:
\[x\equiv x^{p^t}\quad (\operatorname{modd} p,\ P).\]
Erhebt man beiderseits wiederholt zur Potenz \(p^t\), so folgt:
\[x\equiv x^{p^t}\equiv x^{p^{2t}}\equiv x^{p^{3t}}\equiv\cdots\equiv x^{p^{at}}\quad (\operatorname{modd} p,\ P),\]
wo \(a\) eine beliebige ganze Zahl ist. Also gilt auch:
\[x^{p^m}\equiv x\quad (\operatorname{modd} p,\ P),\]
so daß die Funktion \Go{or-eq-158-1}{(1)} den Teiler \(P\) hat.

\NFolio{FR3}{51}Keine der Primfunktionen in \Go{or-eq-158-2}{(2)} rechts kann einen Grad haben, der größer als \(m\) ist. Ist nämlich \(f(x)\) eine beliebige Funktion, so folgt aus \Go{or-eq-93-4}{(4)}, \Go{or-f-FR3-27}{S. 27} und dem \Sp{Fermat}schen Satze:
\[\left(f(x)\right)^{p^a}\equiv f(x^{p^a}) \pmod{p}\]
für jede positive ganze Zahl \(a\). Ist nun \(P\) eine in der Funktion \Go{or-eq-158-1}{(1)} aufgehende Primfunktion, so folgt:
\[\left(f(x)\right)^{p^m}\equiv f(x^{p^m})\equiv f(x)\quad (\operatorname{modd} p,\ P).\]
Mithin sind alle \(\operatorname{modd} p,\ P\) inkongruenten Funktionen Wurzeln der Kongruenz:
\[y^{p^m}\equiv y\quad (\operatorname{modd} p,\ P).\]
Die Anzahl dieser Funktionen ist also nach \Go{or-f-FR3-43}{S. 43} nicht größer als der Grad \(p^m\) dieser Kongruenz, so daß der Grad von \(P\) nicht größer als \(m\) sein kann.

Der Grad \(t\) jedes Primteilers \(P\) von \Go{or-eq-158-1}{(1)} ist ein Teiler von \(m\). Man beachte nämlich, daß die „Funktion“ \(x\) \(\operatorname{modd} p,\ P\) zur Zahl \(1\Sic{23}\) gehört; denn es ist nach \Go{or-eq-151-3}{(3)}, \Go{or-f-FR3-48}{S. 48}:
\[\EqKey{or-eq-162-3}x^{p^t}\equiv x\quad (\operatorname{modd} p,\ P),\tag{3}\]
und andererseits kann nicht bereits für eine positive ganze Zahl \(\nu<t\) die Kongruenz:
\[x^{p^{\nu}}\equiv x\quad (\operatorname{modd} p,\ P)\]
gelten, da sonst entgegen der eben beendeten Überlegung der Grad \(t>\nu\) wäre. Da hiernach die Potenzen:
\[x,\ x^p,\ x^{p^2},\ x^{p^3},\ \cdots,\ x^{p^{t-1}}\]
durchweg \(\operatorname{modd} p,\ P\) inkongruent sind und erst die Kongruenz \Go{or-eq-162-3}{(3)} besteht, außerdem aber die Kongruenz:
\[x^{p^m}\equiv x\quad (\operatorname{modd} p,\ P),\]
so folgt vermöge der schon \Go{or-f-FR3-49}{S. 49} durchgeführten Betrachtung, daß \(m\) ein Vielfaches von \(t\) ist.

Unter Zusammenfassung aller Einzelergebnisse notieren wir den Satz: \emph{Die Funktion \Go{or-eq-158-1}{(1)} ist \(\mkern-8mu\mon{p}\) kongruent mit dem Produkt aller primären Primfunktionen, deren Grade \(t\) die Teiler der Zahl \(m\) sind.} So haben wir z. B. im niedersten Falle \(m=1\) die Kongruenz:
\[x^p-x\equiv x(x-1)(x-2)(x-3)\cdots\left(x-(p-1)\right) \pmod{p},\]
wo rechts das Produkt der \(p\) inkongruenten primären Primfunktionen ersten Grades steht\Fn{Man beachte, daß die Kongruenz \(x^p\equiv x \pmod{p}\) die Lösungen \(0\), \(1\), \(2\), \(\cdots\), \((p-1)\) hat.}.

Wird die Anzahl primärer Primfunktionen vom Grade \(t\) durch \(\chi(t)\) bezeichnet, so liefern diese Funktionen für die rechte Seite von \Go{or-eq-158-2}{(2)} einen Bestandteil des Grades \(t\chi(t)\). Der mit \(p^m\) gleiche Gesamtgrad des in \NFolio{FR3}{52}\Go{or-eq-158-2}{(2)} rechts stehenden Primfunktionenproduktes ist also die Summe aller Produkte \(t\chi(t)\), bezogen auf die gesamten Teiler \(t\) von \(m\):
\[\sum_{t}t\chi(t)=p^m.\tag{4}\]
Sind die verschiedenen Primteiler der Zahl \(m\) durch \(q_1\), \(q_2\), \(q_3\), \(\cdots\) gegeben, so ergibt sich hieraus nach dem Theorem von \Go{or-f-FR3-47}{S. 47} für die Anzahl \(\chi(m)\) umgekehrt die Gleichung:
\[\EqKey{or-eq-164-5}m\chi(m)=p^m-\sum_{i}p^{\frac{m}{q_i}}+\sum_{i,\,k}p^{\frac{m}{q_iq_k}}-\sum_{i,\,k,\,l}p^{\frac{m}{q_iq_kq_l}}+\cdots.\tag{5}\]
\emph{Die Anzahl \(\chi(m)\) der primären Primfunktionen \(m^{\text{ten}}\) Grades erweist sich demnach identisch mit der} \Go{or-f-FR3-49}{S. 49} ff. \emph{durch \(\psi(m)\) bezeichneten Anzahl.} Diese Identität kann auch leicht direkt aufgeklärt werden\Fn{Man vgl. darüber den Artikel 20 der Abhandlung von \Sp{Dedekind}, „Abriß einer Theorie der höheren Kongruenzen in bezug auf einen reellen Primzahlmodulus“, Journ. f. Math., Bd. 54 (1856), der die vorstehende Darstellung in den Hauptzügen gefolgt ist.}.

Für \(m=1\) ist \(\chi(1)=p\). Wäre für irgend ein \(m>1\) etwa \(\chi(m)=0\), so würde:
\[p^m-\sum_{i}p^{\frac{m}{q_i}}+\sum_{i,\,k}p^{\frac{m}{q_iq_k}}-\sum_{i,\,k,\,l}p^{\frac{m}{q_iq_kq_l}}+\cdots=0\]
sein. Daraus würde sich für das letzte Glied des links stehenden Aggregats, das eine Potenz von \(p\) ist, eine Darstellung als Vielfaches einer höheren Potenz von \(p\) ergeben, was ein Widerspruch ist. Also ist stets \(\chi(m)>0\). \emph{Für jeden Grad \(m\) gibt es eine von \(0\) verschiedene Anzahl \(\chi(m)\) von primären Primfunktionen \(\mkern-8mu\mon{p}\), die sich aus der Gleichung \Go{or-eq-164-5}{(5)} durch Division mit \(m\) berechnen läßt.}

\Head{\SecKey{1.2-s6}\HeadMark{1.2-h166}{§ 6. Zahlenkongruenzen und Funktionenkongruenzen}§ 6. Zahlenkongruenzen und Funktionenkongruenzen.}
Es sei \(\theta\) eine primitive ganze Zahl eines vorgelegten Zahlkörpers \(\mathfrak{K}\) vom \(n^{\text{ten}}\) Grade, die der Gleichung in \(\mathfrak{R}\) genüge:
\[\EqKey{or-eq-167-1}F(x)=x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n=0.\tag{1}\]
In einer Basis \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) von \(\mathfrak{K}\) mögen die Potenzen \(1\), \(\theta\), \(\theta^2\), \(\cdots\), \(\theta^{n-1}\) der ganzen Zahl \(\theta\) darstellbar sein durch:
\[\EqKey{or-eq-167-2}\theta^{i-1}=c_{i1}\beta_1+c_{i2}\beta_2+\cdots+c_{in}\beta_n,\quad i=1,\ 2,\ \cdots,\ n.\tag{2}\]
Die Diskriminante \(D(1,\penalty300 \ \theta,\penalty300 \ \theta^2,\penalty300 \ \cdots,\penalty300 \ \theta^{n-1})=D(\theta)\) ist gegeben durch:
\[\EqKey{or-eq-167-3}D(\theta)=J^2\cdot\mathbf{D},\tag{3}\]
wo \(\mathbf{D}\) die Grundzahl des Körpers \(\mathfrak{K}\) ist und \(J\) die von \(0\) verschiedene Determinante \(|c_{ik}|\) der \(n^2\) Koeffizienten \(c\) in \Go{or-eq-167-2}{(2)} bedeutet. Die rationale ganze Zahl \(J\), deren Absolutwert von der Auswahl der Basis unabhängig ist, heißt der „Index“ der Zahl \(\theta\). Das Vorzeichen von \(J\) kommt zunächst nicht in Betracht.

\NFolio{FR3}{53}Das System aller ganzen Zahlen \(\omega\) von \(\mathfrak{K}\), die mittels rationaler ganzer Zahlen \(b_0\), \(b_1\), \(b_2\), \(\cdots\), \(b_{n-1}\) in der Gestalt:
\[\EqKey{or-eq-168-4}\omega=b_0+b_1\theta+b_1\Sic{24}\theta^2+\cdots+b_{n-1}\theta^{n-1}\tag{4}\]
darstellbar sind, nennt \Sp{Dedekind}\Fn{Vgl. hier und weiterhin die Abhandlung \Sp{Dedekinds} „Über den Zusammenhang zwischen der Theorie der Ideale und der Theorie der höheren Kongruenzen“, Göttinger Abhandl. von 1878.} eine „Ordnung“ des Körpers \(\mathfrak{K}\); sie werde kurz durch \(\mathfrak{O}\) bezeichnet. In neuerer Zeit ist im Anschluß an \Sp{Hilbert}\Fn{Vgl. \Sp{Hilbert}, „Theorie der algebraischen Zahlkörper“, Kap. 9 in Bd. 4 des Jahresberichtes der Deutschen Mathematikervereinigung.} die Bezeichnung „Zahlring“ oder kurz „Ring“ statt Ordnung gebräuchlich geworden. Diese Benennung wird auch weiterhin benutzt\Fn{Die Bezeichnung \(\mathfrak{O}\) wird beibehalten, um Verwechslungen mit der Bezeichnung \(\mathfrak{R}\) des rationalen Körpers zu vermeiden.}. Ist der Index \(J=\pm 1\), so ist \(\mathfrak{O}\) natürlich mit dem Gesamtsystem \(\mathfrak{e}\) aller ganzer Zahlen von \(\mathfrak{K}\) gleich. Zur Darstellung der Zahlen \(\omega\) von \(\mathfrak{O}\) kann man auch beliebige Funktionen \(f(x)\) im bisherigen Sinne\Fn{D. h. ganze ganzzahlige Funktionen \(f(x)\) beliebigen Grades.} benutzen. Ergibt sich bei Division von \(f(x)\) durch \(F(x)\):
\[f(x)=q(x)F(x)+g(x),\tag{5}\]
wo \(g(x)\) vom \((n-1)^{\text{ten}}\) Grade ist, so hat man wegen \(F(\theta)=0\) einfach \(f(\theta)=g(\theta)\). Die Darstellung \Go{or-eq-168-4}{(4)} der einzelnen Zahl \(\omega\) durch eine ganze Funktion \(g\) des Grades \((n-1)\) ist eindeutig bestimmt.

Eine rationale Primzahl \(p\) wird als eine solche „erster“ oder „zweiter Art“ bezeichnet, je nachdem sie teilerfremd gegen den Index \(J\) ist oder in \(J\) aufgeht. Ist insbesondere \(J=1\), so ist jede Primzahl von der ersten Art. Die Darstellung der Zahl \Go{or-eq-168-4}{(4)} durch die Körperbasis sei:
\[\omega=d_1\beta_1+d_2\beta_2+\cdots+d_n\beta_n,\tag{6}\]
wo die ganzen Zahlen \(d\) gegeben sind durch:
\[\EqKey{or-eq-169-7}d_i=c_{1i}b_0+c_{2i}b_1+\cdots+c_{ni}b_{n-1},\quad i=1,\ 2,\ \cdots,\ n.\tag{7}\]

Es sei nun \(p\) zunächst eine Primzahl erster Art. Soll \(\omega\equiv 0 \pmod{p}\) gelten, so müssen die \(n\) Zahlen \(d_1\), \(d_2\), \(\cdots\), \(d_n\) durch \(p\) teilbar sein. Aus \Go{or-eq-169-7}{(7)} ergeben sich die \(n\) Produkte \(Jb_0\), \(Jb_1\), \(\cdots\), \(Jb_{n-1}\) als ganzzahlige lineare Ausdrücke in den Zahlen \(d_1\), \(d_2\), \(\cdots\), \(d_n\), so daß auch diese \(n\) Produkte \(\equiv 0 \pmod{p}\) sind. Da \(J\) nicht durch \(p\) teilbar ist, so geht \(p\) in jeder der Zahlen \(b_0\), \(b_1\), \(\cdots\), \(b_{n-1}\) auf. Man gelangt von hieraus leicht zu dem Satze: \emph{Eine Zahl \(\omega\) des Ringes \(\mathfrak{O}\) ist stets und nur dann durch eine Primzahl erster Art \(p\) teilbar, wenn alle Koeffizienten \(b\) in der Darstellung \Go{or-eq-168-4}{(4)} von \(\omega\) durch \(p\) teilbar sind, und also auch die ganze Zahl \(\omega/p\) dem Ringe \(\mathfrak{O}\) angehört.}

Zwei Zahlen \(\omega_1\) und \(\omega_2\) von \(\mathfrak{O}\) sind \(\mkern-8mu\mon{p}\) dann und nur dann einander kongruent, wenn ihre Differenz \((\omega_1-\omega_2)\) durch \(p\) teilbar ist, wenn also in ihren Darstellungen \Go{or-eq-168-4}{(4)} die Koeffizienten gleich hoher Potenzen \NFolio{FR3}{54}von \(\theta\) \(\mkern-8mu\mon{p}\) kongruent sind. Benutzen wir beliebige Funktionen \(f(x)\) zur Darstellung der Zahlen von \(\mathfrak{O}\), \emph{so wird die Kongruenz:}
\[f_1(\theta)\equiv f_2(\theta) \pmod{p}\]
\emph{stets und nur dann gelten, wenn die Funktionen \(f_1(x)\) und \(f_2(x)\) bezüglich des Doppelmoduls \(p\), \(F\) kongruent sind:}
\[\EqKey{or-eq-171-8}f_1(x)\equiv f_2(x)\quad (\operatorname{modd} p,\ F).\tag{8}\]
Da wir nun \(\operatorname{modd} p,\ F\) insgesamt \(p^n\) \(\mkern-8mu\mon{p}\) inkongruente Funktionen \(f(x)\) haben, so haben wir auch im ganzen \(p^n\) \(\mkern-8mu\mon{p}\) inkongruente Zahlen in der Ordnung \(\mathfrak{O}\). Nun bilden aber auch die gesamten ganzen Zahlen des Körpers \(\mathfrak{K}\) \(\mkern-8mu\mon{p}\) nur \(N(p)=p^n\) inkongruente Klassen: \emph{Jede dieser Klassen enthält demnach auch Zahlen des Ringes \(\mathfrak{O}\), so daß wir ein Repräsentantensystem von \(N(p)=p^n\) Zahlen für die \(\mkern-8mu\mon{p}\) inkongruenten Klassen der ganzen Zahlen des Körpers \(\mathfrak{K}\) ausschließlich aus Zahlen des Ringes \(\mathfrak{O}\) zusammensetzen können.}

Ist hingegen \(p\) eine Primzahl der zweiten Art, die also im Index \(J\) der Zahl \(\theta\) aufgeht, so lassen sich \(n\) nicht durchweg durch \(p\) teilbare Zahlen \(b_0\), \(b_1\), \(b_2\), \(\cdots\), \(b_{n-1}\) angeben, für die die in \Go{or-eq-169-7}{(7)} dargestellten Zahlen \(d_1\), \(d_2\), \(\cdots\), \(d_n\) alle durch \(p\) teilbar sind. Man kann nämlich die \(n\) Kongruenzen:
\[\left\{\begin{aligned}c_{11}y_1+c_{21}y_2+\cdots+c_{n1}y_n&\equiv 0,\\ c_{12}y_1+c_{22}y_2+\cdots+c_{n2}y_n&\equiv 0,\\ \hdotsfor{2}\\ c_{1n}y_1+c_{2n}y_2+\cdots+c_{nn}y_n&\equiv 0,\end{aligned}\right\} \pmod{p},\tag{9}\]
da ihre Determinante \(|c_{ki}|\equiv 0 \pmod{p}\) ist, durch ein System von Zahlen \(y_1\), \(y_2\), \(\cdots\), \(y_n\) befriedigen, die nicht alle durch \(p\) teilbar sind. Dieser Satz wird durch Übertragung der Betrachtung von \GoV{I}{or-f-FR1-79}{I, 79} ff. von Gleichungen auf Kongruenzen bewiesen. Bei einer Primzahl \(p\) der zweiten Art gibt es also auch durch \(p\) teilbare Zahlen \(\omega\) des Ringes \(\mathfrak{O}\), die nicht durchweg durch \(p\) teilbare Koeffizienten \(b_0\), \(b_1\), \(\cdots\), \(b_{n-1}\) haben. Jetzt ist demnach die Anzahl der \(\mkern-8mu\mon{p}\) inkongruenten Zahlen \Go{or-eq-168-4}{(4)} des Ringes \(\mathfrak{O}\) kleiner als \(p^n\). Die Folge ist, \emph{daß unter den \(p^n\) \(\mkern-8mu\mon{p}\) inkongruenten Zahlklassen des Körpers \(\mathfrak{K}\) auch solche vorkommen, die keine Zahlen des Ringes \(\mathfrak{O}\) enthalten.}

\Head{\SecKey{1.2-s7}\HeadMark{1.2-h173}{§ 7. Zerlegung einer Primzahl p erster Art in Primideale}§ 7. Zerlegung einer Primzahl \(p\) erster Art in Primideale.}
Es sei \(p\) eine beliebige im Index \(J\) der Zahl \(\theta\) nicht aufgehende rationale Primzahl Die Zerlegung der in \Go{or-eq-167-1}{(1)}, \Go{or-f-FR3-52}{S. 52} gegebenen Funktion \(F\) in primäre Primfunktionen \(\mkern-8mu\mon{p}\) sei:
\[\EqKey{or-eq-174-1}F\equiv P_1^{e_1}\cdot P_2^{e_2}\cdots P_{\nu}^{e_{\nu}} \pmod{p}.\tag{1}\]
Eine beliebige dieser \(\nu\) Primfunktionen sei \(P\), ihr Grad werde durch \(n\) bezeichnet\Fn{Hernach wird genauer \(P_i\) und \(n_i\) geschrieben; bei der nächsten Überlegung fasse man also \(n\) im Sinne des Textes und nicht als Körpergrad.}. Es sei \(\omega\) die in dem Ringe \(\mathfrak{O}\) enthaltene Zahl \(\omega=P(\theta)\), und es möge unter \(\mathfrak{p}\) das Ideal:
\[\mathfrak{p}=[\omega,\ p]\tag{2}\] \NFolio{FR3}{55}verstanden werden, das also der größte gemeinschaftliche Teiler der Hauptideale \([\omega]\) und \([p]\) ist. Es läßt sich dann zeigen, \emph{daß \(\mathfrak{p}\) ein Primideal \(n^{\text{ten}}\) Grades ist.}

Zum Beweis betrachten wir die durch \(\mathfrak{p}\) teilbaren Zahlen \(f(\theta)\) des Ringes \(\mathfrak{O}\):
\[\EqKey{or-eq-175-3}f(\theta)\equiv 0 \pmod{\mathfrak{p}}.\tag{3}\]
Diese Zahlenkongruenz erweist sich als genau gleichbedeutend mit der Funktionenkongruenz:
\[\EqKey{or-eq-175-4}f(x)\equiv 0\quad (\operatorname{modd} p,\ P).\tag{4}\]
Die Zahl \(f(\theta)\) ist nämlich als im Ideal \(\mathfrak{p}\) enthalten in der Gestalt:
\[\EqKey{or-eq-175-5}f(\theta)=\lambda\omega+\mu p=\lambda P(\theta)+\mu p\tag{5}\]
darstellbar, wo \(\lambda\) und \(\mu\) ganze Zahlen aus \(\mathfrak{K}\) sind. Nun ist in \(\mathfrak{O}\) eine \(\mkern-8mu\mon{p}\) mit \(\lambda\) kongruente Zahl \(g(\theta)\) enthalten, so daß aus \Go{or-eq-175-5}{(5)}:
\[f(\theta)\equiv g(\theta)P(\theta) \pmod{p}\]
folgt. Diese Kongruenz ist aber nach \Go{or-eq-171-8}{(8)}, \Go{or-f-FR3-54}{S. 54} gleichwertig mit:
\[f(x)\equiv g(x)P(x)\quad (\operatorname{modd} p,\ F),\]
und da \(F\) durch \(P\) teilbar ist, so ergibt sich die Kongruenz \Go{or-eq-175-4}{(4)}. Andererseits folgt aus \Go{or-eq-175-4}{(4)} unmittelbar die Tatsache, daß \(f(\theta)\) in der Gestalt \Go{or-eq-175-5}{(5)} darstellbar ist und also der Kongruenz \Go{or-eq-175-3}{(3)} genügt. Zwei Zahlen \(f_1(\theta)\) und \(f_2(\theta)\) sind hiernach \(\mkern-8mu\mon{\mathfrak{p}}\) stets und nur dann kongruent, wenn die Funktionen \(f_1(x)\) und \(f_2(x)\) \(\operatorname{modd} p,\ P\) kongruent sind. Da es \(p^n\) inkongruente Funktionen \(\operatorname{modd} p,\ P\) gibt, so haben wir im ganzen auch \(p^n\) \(\mkern-8mu\mon{\mathfrak{p}}\) inkongruente Zahlen \(f(\theta)\). Da es aber in jeder Zahlklasse \(\mkern-8mu\mon{p}\), also auch in jeder \(\mkern-8mu\mon{\mathfrak{p}}\) Zahlen des Ringes \(\mathfrak{O}\) gibt, so zerfallen die ganzen Zahlen von \(\mathfrak{K}\) \(\mkern-8mu\mon{\mathfrak{p}}\) in \(p^n\) inkongruente Klassen. Nach einem Satze von \Go{or-f-FR3-25}{S. 25} folgt: \emph{Die Norm \(N(\mathfrak{p})\) des Ideals \(\mathfrak{p}\) ist gleich \(p^n\):}
\[N(\mathfrak{p})=p^n.\tag{6}\]

Die Primidealeigenschaft von \(\mathfrak{p}\) geht aus der Tatsache hervor, daß das Produkt zweier Ideale \(\mathfrak{a}\) und \(\mathfrak{b}\) nur dann durch \(\mathfrak{p}\) teilbar sein kann, wenn mindestens einer der Faktoren \(\mathfrak{a}\), \(\mathfrak{b}\) durch \(\mathfrak{p}\) teilbar ist. Dies beweisen wir indirekt, indem wir annehmen, daß es zwei nicht durch \(\mathfrak{p}\) teilbare Ideale \(\mathfrak{a}\), \(\mathfrak{b}\) gäbe, deren Produkt \(\mathfrak{a}\cdot\mathfrak{b}\equiv 0 \pmod{\mathfrak{p}}\) ist. Nach einem Satze von \Go{or-f-FR3-22}{S. 22} können wir zwei gegen \(\mathfrak{p}\) teilerfremde Ideale \(\mathfrak{a}'\) und \(\mathfrak{b}'\) derart annehmen, daß die Produkte \(\mathfrak{a}\cdot\mathfrak{a}'\) und \(\mathfrak{b}\cdot\mathfrak{b}'\) Hauptideale sind:
\[\mathfrak{a}\cdot\mathfrak{a}'=[\alpha],\quad \mathfrak{b}\cdot\mathfrak{b}'=[\beta].\]
Dann geht \(\mathfrak{p}\) weder in \(\alpha\) noch in \(\beta\), aber in \(\alpha\beta\) auf. Entnehmen wir der Ordnung \(\mathfrak{O}\) zwei mit \(\alpha\) bzw. \(\beta\) \(\mkern-8mu\mon{p}\) kongruente Zahlen \(f(\theta)\) und \(g(\theta)\), so gelten die Kongruenzen:
\[f(\theta)\equiv\alpha\not\equiv 0,\quad g(\theta)\equiv\beta\not\equiv 0,\quad f(\theta)g(\theta)\equiv\alpha\beta\equiv 0 \pmod{\mathfrak{p}}.\]
Nach \Go{or-eq-171-8}{(8)}, \Go{or-f-FR3-54}{S. 54}\Sic{25} folgt:
\[f(x)\not\equiv 0,\quad g(x)\not\equiv 0,\quad f(x)\cdot g(x)\equiv 0\quad (\operatorname{modd} p,\ P).\]
Dies steht mit der Primfunktioneigenschaft von \(P\) im Widerspruch, \emph{so daß \(\mathfrak{p}\) in der Tat ein Primideal ist.}

\NFolio{FR3}{56}Wir schreiben nun entsprechend der Zerlegung \Go{or-eq-174-1}{(1)}:
\[F\equiv P^e\cdot Q \pmod{p},\tag{7}\]
wo also \(Q\) teilerfremd gegen \(P\) ist. Dann gilt infolge \Go{or-eq-175-3}{(3)} und \Go{or-eq-175-4}{(4)} für die Zahl \(\eta=Q(\theta)\) die Tatsache:
\[\EqKey{or-eq-177-8}\eta=Q(\theta)\not\equiv 0 \pmod{\mathfrak{p}}.\tag{8}\]
Da \(\mathfrak{p}\) der größte gemeinschaftliche Teiler von \([p]\) und \([\omega]=[P(\theta)]\) ist, so setzen wir:
\[\EqKey{or-eq-177-9}[p]=\mathfrak{p}\cdot\mathfrak{a},\quad [\omega]=\mathfrak{p}\cdot\mathfrak{b},\tag{9}\]
wo \(\mathfrak{a}\) und \(\mathfrak{b}\) teilerfremde Ideale sind\Fn{Sie haben natürlich nichts mit den vorhin durch \(\mathfrak{a}\) und \(\mathfrak{b}\) bezeichneten Idealen zu tun.}. Es läßt sich nun zeigen, daß \(\mathfrak{p}^{e-1}\) die höchste in \(\mathfrak{a}\) aufgehende Potenz von \(\mathfrak{p}\) ist. Zum Beweis beachte man, daß die Zahl:
\[\EqKey{or-eq-177-10}\zeta=\eta\cdot\omega^{e-1}=Q(\theta)P(\theta)^{e-1}\tag{10}\]
nicht durch \(p\) teilbar ist. Es würde ja sonst nach \Go{or-eq-171-8}{(8)}, \Go{or-f-FR3-54}{S. 54} die Kongruenz:
\[Q(x)P(x)^{e-1}\equiv 0\quad (\operatorname{modd} p,\ F)\]
folgen, die indessen nicht zutrifft. Jedoch ist die Zahl \(\zeta\) durch \(\mathfrak{p}^{e-1}\) teilbar, weil \(\omega\) durch \(\mathfrak{p}\) teilbar ist. Da aber:
\[Q(x)P(x)^e\equiv 0\quad (\operatorname{modd} p,\ F)\]
gilt, so ist nach \Go{or-eq-171-8}{(8)}, \Go{or-f-FR3-54}{S. 54} die Zahl \(\zeta\omega=\eta\omega^e\) durch \(p\) teilbar. Zufolge \Go{or-eq-177-9}{(9)} ist also \([\zeta]\mathfrak{p}\mathfrak{b}\) durch \(\mathfrak{p}\mathfrak{a}\), mithin auch \([\zeta]\mathfrak{b}\) durch \(\mathfrak{a}\) teilbar. Da aber \(\mathfrak{b}\) und \(\mathfrak{a}\) teilerfremd sind, so ist auch \([\zeta]\) durch \(\mathfrak{a}\) teilbar. Schreiben wir dementsprechend:
\[[\zeta]=\mathfrak{a}\cdot\mathfrak{c},\]
so ist \(\mathfrak{c}\) nicht durch \(\mathfrak{p}\) teilbar, weil sonst \([\zeta]\) durch \(\mathfrak{p}\cdot\mathfrak{a}=[p]\) teilbar wäre, was im Anschluß an \Go{or-eq-177-10}{(10)} bereits als nicht zutreffend erkannt wurde. Da aber die Teilbarkeit von \([\zeta]\) durch \(\mathfrak{p}^{e-1}\) schon festgestellt wurde, so ist \(\mathfrak{a}\) durch \(\mathfrak{p}^{e-1}\) teilbar. --- Wäre \(\mathfrak{a}\) sogar durch \(\mathfrak{p}^e\) teilbar, so würde dieses Ideal \(\mathfrak{a}\), da \(e\geqq 1\) gilt, sicher durch \(\mathfrak{p}\) teilbar sein. Also wäre \(\mathfrak{b}\) teilerfremd gegen \(\mathfrak{p}\) und folglich \(\omega\) nicht durch \(\mathfrak{p}^2\) teilbar. Da \(\eta\) nicht durch \(\mathfrak{p}\) teilbar ist [vgl. \Go{or-eq-177-8}{(8)}], so würde \(\mathfrak{p}^{e-1}\) die höchste in \(\zeta=\eta\cdot\omega^{e-1}\) aufgehende Potenz des Primideals \(\mathfrak{p}\) sein. Also kann das in \(\zeta\) aufgehende Ideal \(\mathfrak{a}\) nicht durch \(\mathfrak{p}^e\) teilbar sein. \emph{Damit steht fest, daß \(p\) durch die Potenz \(\mathfrak{p}^e\), aber nicht durch eine höhere Potenz des Primideals \(\mathfrak{p}\) teilbar ist.}

Wir kehren zur Zerlegung \Go{or-eq-174-1}{(1)} zurück und nennen die den Primfunktionen \(P_1\), \(P_2\), \(\cdots\), \(P_{\nu}\) der Grade \(n_1\), \(n_2\), \(\cdots\), \(n_{\nu}\) entsprechenden Primideale \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\cdots\), \(\mathfrak{p}_{\nu}\). Diese Primideale sind durchweg verschieden. Wäre nämlich \(\mathfrak{p}_i=\mathfrak{p}_k\), so wäre \(P_i(\theta)\equiv 0 \pmod{\mathfrak{p}_k}\), und also würde zufolge \Go{or-eq-175-3}{(3)} und \Go{or-eq-175-4}{(4)} auch:
\[P_i(x)\equiv 0\quad (\operatorname{modd} p,\ P_k)\]
sein, was indessen nicht zutrifft. Die Normen unserer Primideale sind:
\[N(\mathfrak{p}_1)=p^{n_1},\quad N(\mathfrak{p}_2)=p^{n_2},\ \cdots,\quad N(\mathfrak{p}_{\nu})=p^{n_{\nu}},\tag{11}\] \NFolio{FR3}{57}so daß ihre Grade durch \(n_1\), \(n_2\), \(\cdots\), \(n_{\nu}\) gegeben sind. Die höchsten in \(p\) aufgehenden Potenzen der Primideale sind \(\mathfrak{p}_1^{e_1}\), \(\mathfrak{p}_2^{e_2}\), \(\cdots\), \(\mathfrak{p}_{\nu}^{e_{\nu}}\). Nun kann aber \(p\) nicht auch noch durch ein weiteres Primideal \(\mathfrak{q}\) teilbar sein. Es ist nämlich:
\[P_1(\theta)^{e_1}P_2(\theta)^{e_2}\cdots P_{\nu}(\theta)^{e_{\nu}}\equiv 0 \pmod{p},\]
so daß ein in \(p\) aufgehendes Primideal \(\mathfrak{q}\) in einer der \(\nu\) ganzen Zahlen \(P_k(\theta)\), also auch im größten gemeinschaftlichen Teiler \(\mathfrak{p}_k\) von \([P_k(\theta)]\) und \([p]\) aufgehen würde. Dann aber müßte \(\mathfrak{q}\), als vom Einheitsideal \(\mathfrak{e}\) verschieden, mit \(\mathfrak{p}_k\) gleich sein.

Unter Zusammenfassung aller Einzelergebnisse folgt der Satz: \emph{Geht die rationale Primzahl \(p\) im Index \(J\) der Zahl \(\theta\) nicht auf, und ist die Zerlegung der primären Funktion \(F(x)\) in primäre Primfunktionen \(\mkern-8mu\mon{p}\) durch:}
\[F\equiv P_1^{e_1}\cdot P_2^{e_2}\cdots P_{\nu}^{e_{\nu}} \pmod{p}\]
\emph{gegeben, so zerfällt \([p]\) im Körper \(\mathfrak{K}\) in die \(\nu\) Primidealpotenzen:}
\[\EqKey{or-eq-179-12}[p]=\mathfrak{p}_1^{e_1}\cdot\mathfrak{p}_2^{e_2}\cdots\mathfrak{p}_{\nu}^{e_{\nu}},\tag{12}\]
\emph{wo das Primideal \(\mathfrak{p}_k\) der größte gemeinschaftliche Teiler von \([P_k(\theta)]\) und \([p]\) ist und der Grad \(n_k\) von \(\mathfrak{p}_k\) sich mit dem der Primfunktion \(P_k(x)\) gleich erweist.} Aus der Gleichheit der Normen der in \Go{or-eq-179-12}{(12)} rechts und links stehenden Ideale ergibt sich eine Bestätigung der schon \Go{or-f-FR3-39}{S. 39} unter \Go{or-eq-126-8}{(8)} angegebenen Formel:
\[n=n_1e_1+n_2e_2+\cdots+n_{\nu}e_{\nu}.\]

Dieser Satz würde einen befriedigenden und sehr einfachen Abschluß des Problems der Zerlegung der Ideale in Primideale herbeiführen\Fn{Es reicht, wie man leicht sieht, hin, nur die zu den rationalen Primzahlen \(p\) gehörenden Hauptideale \([p]\) in Primideale zu zerlegen.}, falls zu einer beliebig gegebenen Primzahl \(p\) stets eine ganze Zahl \(\theta\) des Körpers \(\mathfrak{K}\) hinzugesellt werden könnte, in deren Index \(J\) die Primzahl \(p\) nicht aufginge. Leider aber ist dies, wie \Sp{Dedekind} in der \Go{or-f-FR3-53}{S. 53} genannten Abhandlung gezeigt hat, keineswegs der Fall. Bereits im Gebiet der kubischen Körper gibt es Fälle, wo eine und dieselbe Primzahl \(p\) in den Indizes \(J\) \emph{aller} ganzen Zahlen \(\theta\) von \(\mathfrak{K}\) aufgeht.

Erst neuerdings ist es \Sp{Öystein Ore} gelungen, durch Aufnahme von Funktionenkongruenzen in bezug auf Primzahlpotenzen als Moduln die \Sp{Dedekind}schen Methoden so zu erweitern, daß eine ausnahmslos gültige Theorie der Zerlegung irgendwelcher Primzahlen in Primideale aufgebaut werden konnte\Fn{Die folgende Darstellung schließt sich speziell an die Abhandlung \Sp{Ore's} an: „Über den Zusammenhang zwischen den definierenden Gleichungen und der Idealtheorie in algebraischen Körpern“ (erste Mitteilung), Math. Ann. Bd. 96, S. 313 (1926).}. Um hierauf einzugehen, haben wir die Funktionenkongruenzen auf Primzahlpotenzmoduln auszudehnen.

\NFolio{FR3}{58}\Head{\SecKey{1.2-s8}\HeadMark{1.2-h182}{§ 8. Aufstellung eines Hilfssatzes}§ 8. Aufstellung eines Hilfssatzes.}
Sind durch:
\[\left\{\begin{aligned}f(x)&=a_0x^n+a_1x^{n-1}+\cdots+a_n,\\ g(x)&=b_0x^m+b_1x^{m-1}+\cdots+b_m\end{aligned}\right.\tag{1}\]
zwei Funktionen\Fn{Es sei daran erinnert, daß die Koeffizienten \(a\), \(b\) hier durchweg ganze rationale Zahlen sind.} gegeben, die gleich \(0\) gesetzt Gleichungen ohne gemeinsame Wurzeln liefern, so ist die nach \GoV{I}{or-f-FR1-113}{I, S. 113} zu erklärende und durch \(R(f,\ g)\) oder kurz \(R\) zu bezeichnende Resultante von \(f\) und \(g\) eine von \(0\) verschiedene rationale ganze Zahl. Die rationale Primzahl \(p\) sei beliebig, aber weiterhin fest gewählt. Die höchste in \(R\) aufgehende Potenz von \(p\) sei \(p^{\varrho}\). Wir schreiben:
\[\EqKey{or-eq-183-2}R=p^{\varrho}r,\tag{2}\]
so daß \(r\) eine nicht durch \(p\) teilbare ganze Zahl ist. Weiter sei:
\[F(x)=c_0x^{n+m-1}+c_1x^{n+m-2}+\cdots+c_{n+m-1}\tag{3}\]
eine beliebige Funktion, deren Grad \(<n+m\) sein soll. Endlich verstehen wir unter \(\nu\) eine beliebige ganze Zahl, die nur \(>\varrho\) sein möge.

Es soll untersucht werden, ob es möglich ist, zwei Funktionen:
\[\begin{aligned}f_1(x)&=\alpha_0x^{n-1}+\alpha_1x^{n-2}+\cdots+\alpha_{n-1},\\ g_1(x)&=\beta_0x^{m-1}+\beta_1x^{m-2}+\cdots+\beta_{m-1}\end{aligned}\tag{4}\]
mit Graden unterhalb \(n\) bzw. \(m\) in der Art auszuwählen, daß die Kongruenz:
\[\EqKey{or-eq-184-5}f(x)g_1(x)+g(x)f_1(x)\equiv p^{\varrho}F(x) \pmod{p^{\nu}}\tag{5}\]
besteht. Entwickelt man die linke Seite nach abfallenden Potenzen von \(x\) und setzt die auftretenden Koeffizienten den entsprechenden Koeffizienten rechts kongruent, so erhält man zur Erfüllung von \Go{or-eq-184-5}{(5)} für die Koeffizienten \(\alpha\), \(\beta\) folgendes System von \((n+m)\) linearen Kongruenzen:
\[\left\{\begin{aligned}&a_0\beta_0+b_0\alpha_0\equiv p^{\varrho}c_0,\\ &a_1\beta_0+a_0\beta_1+b_1\alpha_0+b_0\alpha_1\equiv p^{\varrho}c_1,\\ &a_2\beta_0+a_1\beta_1+a_0\beta_2+b_2\alpha_0+b_1\alpha_1+b_0\alpha_2\equiv p^{\varrho}c_2,\\ \hdotsfor{2}\\ &a_n\beta_{m-1}+b_m\alpha_{n-1}\equiv p^{\varrho}c_{n+m-1}.\end{aligned}\right\} \pmod{p^{\nu}}.\tag{6}\]

Die Determinante dieser \((m+n)\) linearen Kongruenzen für die Unbekannten \(\alpha\), \(\beta\) ist die Resultante \(R\) in ihrer bekannten Darstellung als \((m+n)\)-reihige Determinante. Durch Auflösung nach den \(\alpha\) und \(\beta\) gelangt man zu \((m+n)\) Kongruenzen:
\[\left.\begin{aligned}R\alpha_i&\equiv p^{\varrho}A_i\\ R\beta_k&\equiv p^{\varrho}B_k\end{aligned}\right\} \pmod{p^{\nu}}\quad \begin{aligned}i&=0,\ 1,\ 2,\ \cdots,\ n-1,\\ k&=0,\ 1,\ 2,\ \cdots,\ m-1.\end{aligned}\]
Wegen der Gleichung \Go{or-eq-183-2}{(2)} sind mit diesen Kongruenzen die folgenden gleichwertig:
\[r\alpha_i\equiv A_i,\quad r\beta_k\equiv B_k \pmod{p^{\nu-\varrho}}.\] \NFolio{FR3}{59}Da \(r\) durch \(p\) nicht teilbar ist, kann man eine ganze Zahl \(s\) so wählen, daß \(rs\equiv 1 \pmod{p^{\nu-\varrho}}\) gilt. Aus den letzten Kongruenzen finden sich demnach die gesuchten Koeffizienten \(\alpha\), \(\beta\) in der Gestalt:
\[\alpha_i\equiv sA_i,\quad \beta_k\equiv sB_k \pmod{p^{\nu-\varrho}}.\tag{7}\]
Wie man sieht, sind diese Koeffizienten \(\mkern-8mu\mon{p^{\nu-\varrho}}\) eindeutig bestimmt. Man gelangt also zu folgendem Hilfssatz: \emph{Ist \(p^{\varrho}\) die höchste in der Resultante \(R(f,\ g)\) aufgehende Potenz von \(p\), so gibt es zwei die Kongruenz \Go{or-eq-184-5}{(5)} befriedigende Funktionen \(f_1(x)\), \(g_1(x)\) mit Graden \(<n\) bzw. \(<m\), und zwar sind diese Funktionen \(f_1(x)\), \(g_1(x)\) \(\mkern-8mu\mon{p^{\nu-\varrho}}\) eindeutig bestimmt.}

\Head{\SecKey{1.2-s9}\HeadMark{1.2-h186}{§ 9. Faktorenzerlegung einer Funktion mod p\textasciicircum{}ν}§ 9. Faktorenzerlegung einer Funktion \(\mkern-8mu\mon{p^{\nu}}\).}
Ist der Koeffizient der höchsten Potenz von \(x\) in einer Funktion nicht durch \(p\) teilbar, so heißt die Funktion „reduziert“; ist er insbesondere \(=1\), so soll die Funktion „primär“ heißen. Man sagt von der Funktion \(f(x)\), sie habe die Funktion \(\varphi(x)\) als „\emph{Teiler} \(\mkern-8mu\mon{p^{\nu}}\)“, falls es eine Funktion \(\psi(x)\) von der Art gibt, daß:
\[f(x)\equiv\varphi(x)\psi(x) \pmod{p^{\nu}}\tag{1}\]
zutrifft. Irgend \emph{eine nicht mit \(0\) \(\mkern-8mu\mon{p}\) kongruente} Funktion \(f(x)\) setzen wir in die Gestalt:
\[\EqKey{or-eq-187-2}f(x)=a_0x^n+a_1x^{n-1}+\cdots+a_{n-k-1}x^{k+1}+a_{n-k}x^k+\cdots+a_n,\tag{2}\]
wobei \(a_{n-k}\) der erste nicht durch \(p\) teilbare Koeffizient sein soll. Es soll dann als „erster Satz von \Sp{Schönemann}\Fn{Man vgl. § 54 der grundlegenden Arbeit von \Sp{Schönemann} „Zur Theorie der höheren Kongruenzen“ im Journ. f. Math. Bd. 32}“ die folgende Tatsache bezeichnet werden: \emph{Es besteht für die in \Go{or-eq-187-2}{(2)} gegebene Funktion eine \(\mkern-8mu\mon{p^{\nu}}\) eindeutig bestimmte Zerlegung:}
\[\EqKey{or-eq-187-3}f(x)\equiv g(x)\left(A+ph(x)\right) \pmod{p^{\nu}},\tag{3}\]
\emph{wo \(g(x)\) eine primäre Funktion \(k^{\text{ten}}\) Grades, \(A\) eine durch \(p\) nicht teilbare Zahl und \(h(x)\) eine Funktion ist.} \Sp{Öystein Ore} hat diesen Satz sowie eine Reihe weiterer erst von ihm aufgestellter Sätze über höhere Kongruenzen nach dem Beweisverfahren der vollständigen Induktion bewiesen. Der Satz gilt jedenfalls für \(\nu=1\). Bestimmt man nämlich die ganzen Zahlen \(b_1\), \(b_2\), \(\cdots\), \(b_k\) aus den Kongruenzen:
\[b_ia_{n-k}\equiv a_{n-k+i} \pmod{p}\quad i=1,\ 2,\ \cdots,\ k\]
und schreibt:
\[x^k+b_1x^{k-1}+b_2x^{k-2}+\cdots+b_k=g^{(1)}(x),\]
so besteht die offenbar \(\pmod{p}\) eindeutig bestimmte Zerlegung:
\[f(x)\equiv g^{(1)}(x)\cdot a_{n-k} \pmod{p},\tag{4}\]
die die Gestalt \Go{or-eq-187-3}{(3)} hat. Man nehme an, daß auch die \(\mkern-8mu\mon{p^{\nu-1}}\) eindeutig bestimmte Zerlegung:
\[\EqKey{or-eq-187-5}f(x)\equiv g^{(\nu-1)}(x)\left(A_{\nu-1}+ph^{(\nu-1)}(x)\right) \pmod{p^{\nu-1}}\tag{5}\] \NFolio{FR3}{60}unserer Art gelte. Es ist dann erstlich auch für den nächsten Exponenten \(\nu\) das Bestehen einer Zerlegung:
\[\EqKey{or-eq-187-6}f(x)\equiv g^{(\nu)}(x)\left(A_{\nu}+ph^{(\nu)}(x)\right) \pmod{p^{\nu}}\tag{6}\]
zu zeigen. Da aus \Go{or-eq-187-6}{(6)}:
\[f(x)\equiv g^{(\nu)}(x)\left(A_{\nu}+ph^{(\nu)}(x)\right) \pmod{p^{\nu-1}}\]
folgt und die Zerlegung \Go{or-eq-187-5}{(5)} \(\mkern-8mu\mon{p^{\nu-1}}\) eindeutig ist, so würde:
\[\begin{aligned}g^{(\nu)}(x)&=g^{(\nu-1)}(x)+p^{\nu-1}G(x),\\ A_{\nu}+ph^{(\nu)}(x)&=A_{\nu-1}+ph^{(\nu-1)}(x)+p^{\nu-1}H(x)\end{aligned}\]
sein müssen, wo die Funktion \(G(x)\) höchstens vom Grade \((k-1)\) wäre. Damit \Go{or-eq-187-6}{(6)} erfüllt ist, müssen die Funktionen \(G(x)\) und \(H(x)\) der Bedingung:
\[f(x)\equiv\left(g^{(\nu-1)}(x)+p^{\nu-1}G(x)\right)\left(A_{\nu-1}+ph^{(\nu-1)}(x)+p^{\nu-1}H(x)\right) \pmod{p^{\nu}}\]
genügen. Da \(\nu\geqq 2\) und also \(2\nu-2\geqq\nu\) ist, so ist die an \(G\) und \(H\) zu stellende Forderung:
\[\begin{gathered}f(x)-g^{(\nu-1)}(x)\left(A_{\nu-1}+ph^{(\nu-1)}(x)\right)\\ \equiv p^{\nu-1}\left(g^{(\nu-1)}(x)H(x)+A_{\nu-1}G(x)\right) \pmod{p^{\nu}}.\end{gathered}\]
Im Anschluß an \Go{or-eq-187-5}{(5)} dürfen wir schreiben:
\[f(x)-g^{(\nu-1)}(x)\left(A_{\nu-1}+ph^{(\nu-1)}(x)\right)=p^{\nu-1}F(x),\]
so daß die Bedingung für \(G(x)\) und \(H(x)\) auf folgende auf den Modul \(p\) bezogene Kongruenz hinauskommt:
\[\EqKey{or-eq-187-7}g^{(\nu-1)}(x)H(x)+A_{\nu-1}G(x)\equiv F(x) \pmod{p}.\tag{7}\]
Diese Kongruenz kann in folgender Art erfüllt werden: Man dividiert \(F(x)\) durch die primäre Funktion \(g^{(\nu-1)}(x)\), was:
\[F(x)=Q(x)g^{(\nu-1)}(x)+R(x)\]
liefere mit einem Rest \(R(x)\), dessen Grad \(<k\) ist. Man wähle dann \(G(x)\) und \(H(x)\), und zwar \(G(x)\) mit einem Grade \(<k\), so daß:
\[A_{\nu-1}G(x)\equiv R(x),\quad H(x)\equiv Q(x) \pmod{p}\]
gilt, was keine Schwierigkeit hat, da \(A_{\nu-1}\) durch \(p\) nicht teilbar ist. Die Kongruenz \Go{or-eq-187-7}{(7)} ist damit erfüllt.

Es ist jetzt noch zu zeigen, daß die Zerlegung \Go{or-eq-187-6}{(6)} \(\mkern-8mu\mon{p^{\nu}}\) eindeutig bestimmt ist. Sind aber \(G_1(x)\) und \(H_1(x)\) irgendwelche Funktionen, die die Kongruenz \Go{or-eq-187-7}{(7)} erfüllen, so ist:
\[\EqKey{or-eq-188-8}g^{(\nu-1)}(x)\left(H_1(x)-H(x)\right)\equiv A_{\nu-1}\left(G(x)-G_1(x)\right) \pmod{p},\tag{8}\]
da aus \Go{or-eq-187-7}{(7)}:
\[g^{(\nu-1)}(x)H_1(x)+A_{\nu-1}G_1(x)\equiv g^{(\nu-1)}(x)H(x)+A_{\nu-1}G(x) \pmod{p}\]
folgt. Aus \Go{or-eq-188-8}{(8)} folgt, daß die Differenz \(\left(H_1(x)-H(x)\right)\) kein durch \(p\) nicht teilbares Glied enthalten kann; denn es würde sonst in \Go{or-eq-188-8}{(8)} links, aber nicht rechts, ein durch \(p\) nicht teilbares Glied mindestens \(k^{\text{ten}}\) Grades auftreten. Also folgt \(H_1(x)\equiv H(x) \pmod{p}\) und sodann aus \Go{or-eq-188-8}{(8)} wegen \(A_{\nu-1}\not\equiv 0 \pmod{p}\) weiter \(G_1(x)\equiv G(x) \pmod{p}\). Aus der Eindeutigkeit \NFolio{FR3}{61}von \(G(x)\) und \(H(x)\) \(\mkern-8mu\mon{p}\) und der Bestimmtheit der Zerlegung \Go{or-eq-187-5}{(5)} folgt aber die Eindeutigkeit von \(g^{(\nu)}(x)\) und \(\left(A_{\nu}+ph^{(\nu)}(x)\right)\) \(\mkern-8mu\mon{p^{\nu}}\).

Bei der Faktorenzerlegung der Funktionen kann man sich auf primäre Funktionen oder doch auf solche reduzierte Funktionen beschränken, die bezüglich des jeweils vorliegenden Moduls mit primären Funktionen kongruent sind. Es sei \(f(x)\) eine primäre Funktion, die \(\mkern-8mu\mon{p^{\nu}}\) die folgende Zerlegung in \(\lambda\) Faktoren gestatte:
\[\EqKey{or-eq-189-9}f(x)\equiv f_1(x)f_2(x)\cdots f_{\lambda}(x) \pmod{p^{\nu}}.\tag{9}\]
Von den Faktoren rechter Hand ist keiner \(\equiv 0 \pmod{p}\), weil sonst auch \(f(x)\equiv 0 \pmod{p}\) sein würde, was dem Begriff einer primären Funktion widerspräche. Aber die Faktoren in \Go{or-eq-189-9}{(9)} rechts brauchen keineswegs reduziert zu sein.

Entsprechend dem ersten Satze von \Sp{Schönemann} ziehen wir nun die Zerlegungen heran:
\[\EqKey{or-eq-190-10}f_i(x)\equiv g_i(x)\left(A_i+ph_i(x)\right) \pmod{p^{\nu}},\quad i=1,\ 2,\ \cdots,\ \lambda,\tag{10}\]
wo \(g_i(x)\) primär und \(A_i\not\equiv 0 \pmod{p}\) ist. Setzt man:
\[\EqKey{or-eq-190-11}\left\{\begin{gathered}g_1(x)g_2(x)\cdots g_{\lambda}(x)=G(x),\\ \left(A_1+ph_1(x)\right)\left(A_2+ph_2(x)\right)\cdots\left(A_{\lambda}+ph_{\lambda}(x)\right)=A+pH(x),\end{gathered}\right.\tag{11}\]
so ist auch \(G(x)\) primär und \(A\not\equiv 0 \pmod{p}\). Aus \Go{or-eq-189-9}{(9)} ergibt sich:
\[\EqKey{or-eq-190-12}f(x)\equiv G(x)\left(A+pH(x)\right) \pmod{p^{\nu}}.\tag{12}\]

Aus \Go{or-eq-190-12}{(12)} folgt insbesondere \(f(x)\equiv AG(x) \pmod{p}\). Da \(f(x)\) und \(G(x)\) primäre Funktionen sind, so folgt aus dieser Kongruenz, daß diese beiden Funktionen von gleichem Grade sind, und daß \(A\equiv 1 \pmod{p}\) gilt. Kämen in \(pH(x)\) Glieder in \(x\) vor, die \(\not\equiv 0 \pmod{p^{\nu}}\) wären, so würden in \Go{or-eq-190-12}{(12)} rechts Glieder in \(x\) auftreten, die im Grade die auf der linken Seite dieser identischen Kongruenz stehende Funktion überträfen. Es reduziert sich \(\mkern-8mu\mon{p^{\nu}}\) demnach \(pH(x)\) auf \(0\) und also \(\left(A+pH(x)\right)\) auf eine konstante Zahl, und insbesondere gilt:
\[\EqKey{or-eq-191-13}A+pH(x)\equiv 1 \pmod{p^{\nu}},\tag{13}\]
da \(f(x)\) und \(G(x)\) primär sind. Wir haben damit den wichtigen Satz gewonnen: \emph{Gibt es für die primäre Funktion \(f(x)\) überhaupt irgend eine Zerlegung \Go{or-eq-189-9}{(9)}, so gibt es auch eine ihr zugehörige Zerlegung:}
\[\EqKey{or-eq-191-14}f(x)\equiv g_1(x)g_2(x)\cdots g_{\lambda}(x) \pmod{p^{\nu}}\tag{14}\]
\emph{in durchweg primäre Faktoren \(g_i(x)\).}

Aus \Go{or-eq-191-13}{(13)} und \Go{or-eq-190-11}{(11)} folgt noch:
\[\EqKey{or-eq-192-15}\left(A_1+ph_1(x)\right)\left(A_2+ph_2(x)\right)\cdots\left(A_{\lambda}+ph_{\lambda}(x)\right)\equiv 1 \pmod{p^{\nu}}.\tag{15}\]
Faktoren der hier links stehenden Art nennt \Sp{Öystein Ore} „\emph{Einheitsteiler}“ und stellt über solche Teiler folgenden Satz auf: \emph{Geht eine Funktion der Gestalt \(\left(A+pH(x)\right)\) mit \(A\not\equiv 0 \pmod{p}\) in irgend einer primären Funktion \(f(x)\) \(\mkern-8mu\mon{p^{\nu}}\) auf, so gibt es eine zweite Funktion \(\left(B+pK(x)\right)\), die mit \(\left(A+pH(x)\right)\) multipliziert ein \(\mkern-8mu\mon{p^{\nu}}\) mit \(1\) kongruentes Produkt liefert:}
\[\EqKey{or-eq-192-16}\left(A+pH(x)\right)\left(B+pK(x)\right)\equiv 1 \pmod{p^{\nu}}.\tag{16}\] \NFolio{FR3}{62}Man wende nämlich auf die hier gemeinte Funktion \(f(x)\) die mit \Go{or-eq-189-9}{(9)} beginnende Entwicklung für \(\lambda=2\) an, indem man an die Zerlegung:
\[f(x)\equiv\left(A+pH(x)\right)\cdot f'(x) \pmod{p^{\nu}}\]
anknüpft. Entsprechend \Go{or-eq-190-10}{(10)} gelte für \(f'(x)\):
\[f'(x)\equiv g'(x)\left(B+pK(x)\right) \pmod{p^{\nu}};\]
dann folgt \Go{or-eq-192-16}{(16)} aus \Go{or-eq-192-15}{(15)}. Jede in einer primären (oder auch nur reduzierten) Funktion aufgehende Funktion \(\left(A+pH(x)\right)\) ist also ein Einheitsteiler\Fn{Es gibt solche Teiler für jeden Modul \(p^{\nu}\) mit \(\nu>1\). Ein Beispiel ist \((1+p^{\mu}x^m)\), wo \(2\mu\geqq\nu\) sei; es gilt nämlich \((1+p^{\mu}x^m)(1-p^{\mu}x^m)\equiv 1 \pmod{p^{\nu}}\).}. Reduzierte Einheitsteiler sind offenbar nur die durch \(p\) nicht teilbaren ganzen Zahlen. Der einzige primäre Einheitsteiler ist die Einheit \(1\).

Indem wir uns auch weiter statt der etwas allgemeiner gebauten reduzierten Funktionen auf die Zerlegung primärer Funktionen beschränken, benutzen wir den durch \Go{or-eq-191-14}{(14)} zum Ausdruck kommenden Satz. Dieser Satz erlaubt uns, daß wir uns auf Zerlegungen in primäre Faktoren beschränken. Wir nennen eine primäre Funktion \(\mkern-8mu\mon{p^{\nu}}\) „irreduzibel“, falls sie außer sich selbst und \(1\) keinen primären Teiler \(\mkern-8mu\mon{p^{\nu}}\) besitzt; anderenfalls heißt sie „reduzibel“. Hat man eine reduzibele Funktion \(f(x)\) in das Produkt zweier oder mehrerer von \(1\) und \(f(x)\) verschiedener Faktoren \(\mkern-8mu\mon{p^{\nu}}\) zerlegt, die wie \(f(x)\) selbst primär sind, so sind die Grade der Faktoren kleiner als der Grad von \(f(x)\). Hieraus kann man leicht den folgenden Satz entnehmen: \emph{Jede primäre Funktion \(f(x)\) ist \(\mkern-8mu\mon{p^{\nu}}\) in das Produkt endlich vieler irreduzibeler primärer Faktoren zerlegbar}\Fn{Übrigens ist, falls \(\nu>1\) ist, diese Zerlegung von \(f(x)\) in irreduzibele Faktoren im allgemeinen nicht mehr eindeutig bestimmt.}.

\Head{\SecKey{1.2-s10}\HeadMark{1.2-h194}{§ 10. Zusammenhang der Zerlegungen mod p\textasciicircum{}ν für verschiedene ν}§ 10. Zusammenhang der Zerlegungen \(\mkern-8mu\mon{p^{\nu}}\) für verschiedene \(\nu\).}
Es sei eine primäre Funktion \(f(x)\) vorgelegt, deren mit \(D(f)\) zu bezeichnende Diskriminante von \(0\) verschieden vorausgesetzt wird. Die höchste in \(D(f)\) aufgehende Potenz der Primzahl \(p\) sei \(p^{\delta}\). Ferner seien \(\varepsilon\) und \(\nu\) zwei ganze rationale Zahlen, die der Bedingung:
\[\EqKey{or-eq-195-1}\nu>\varepsilon>\delta\tag{1}\]
genügen. Wir nehmen an, daß eine Zerlegung:
\[\EqKey{or-eq-195-2}f(x)\equiv f_1(x)f_2(x) \pmod{p^{\varepsilon}}\tag{2}\]
von \(f(x)\) in primäre Faktoren vorgelegt sei, und daß die durch \(R(f_1,\ f_2)\) zu bezeichnende Resultante der beiden Funktionen \(f_1(x)\), \(f_2(x)\) die Primzahl \(p\) in der höhsten\Sic{26} Potenz \(p^{\varrho}\) als Faktor enthalte.

Aus den Darstellungen der Diskriminante und der Resultante in den Gleichungswurzeln (vgl. \GoV{I}{or-f-FR1-108}{I, 108} und 113) ergibt sich:
\[D(f_1\cdot f_2)=D(f_1)D(f_2)\left(R(f_1,\ f_2)\right)^2.\tag{3}\]
Zufolge \Go{or-eq-195-2}{(2)} besteht also die Kongruenz:
\[\EqKey{or-eq-196-4}D(f)\equiv D(f_1)D(f_2)\left(R(f_1,\ f_2)\right)^2 \pmod{p^{\varepsilon}}.\tag{4}\] \NFolio{FR3}{63}Da \(D(f)\), vermehrt um ein Multiplum von \(p^{\varepsilon}\), wegen \Go{or-eq-195-1}{(1)} auch nur \(p^{\delta}\) als höchste Potenz von \(p\) enthält, die in \Go{or-eq-196-4}{(4)} rechts stehende Zahl aber sicher durch \(p^{2\varrho}\) teilbar ist, so gilt die Ungleichung:
\[\EqKey{or-eq-196-5}\delta\geqq 2\varrho.\tag{5}\]
Es besteht nun der folgende Satz: \emph{Aus der Annahme einer Zerlegung \Go{or-eq-195-2}{(2)} folgt für jeden Exponenten \(\nu>\varepsilon\) auch das Bestehen einer Zerlegung:}
\[\EqKey{or-eq-196-6}f(x)\equiv f_1^{(\nu)}(x)f_2^{(\nu)}(x) \pmod{p^{\nu}}\tag{6}\]
\emph{von \(f(x)\) in primäre Faktoren, die die Kongruenzen befriedigen:}
\[\EqKey{or-eq-196-7}f_1^{(\nu)}(x)\equiv f_1(x),\quad f_2^{(\nu)}(x)\equiv f_2(x) \pmod{p^{\varepsilon-\varrho}}.\tag{7}\]

Den Beweis führen wir mit \Sp{Ore} durch vollständige Induktion. Für \(\nu=\varepsilon\) ist die Behauptung mit der Voraussetzung identisch. Es wird angenommen, daß der Satz für den beliebigen Exponenten \(\nu-1\geqq\varepsilon\) richtig sei. Es besteht also eine Zerlegung:
\[\EqKey{or-eq-197-8}f(x)\equiv f_1^{(\nu-1)}(x)f_2^{(\nu-1)}(x) \pmod{p^{\nu-1}}\tag{8}\]
bei Gültigkeit der Kongruenzen:
\[\EqKey{or-eq-197-9}f_1^{(\nu-1)}(x)\equiv f_1(x),\quad f_2^{(\nu-1)}(x)\equiv f_2(x) \pmod{p^{\varepsilon-\varrho}}.\tag{9}\]
Dann läßt sich die Richtigkeit des Satzes auch noch für den folgenden Exponenten \(\nu\) beweisen, womit der Schluß der vollständigen Induktion bündig ist.

Zunächst folgern wir aus den Kongruenzen \Go{or-eq-197-9}{(9)} für die Resultanten:
\[\EqKey{or-eq-198-10}R(f_1^{(\nu-1)},\ f_2^{(\nu-1)})\equiv R(f_1,\ f_2) \pmod{p^{\varepsilon-\varrho}}.\tag{10}\]
Da zufolge \Go{or-eq-195-1}{(1)} und \Go{or-eq-196-5}{(5)} die Ungleichungen:
\[\varepsilon-\varrho>\delta-\varrho\geqq\varrho\]
gelten und \(p^{\varrho}\) die höchste in \(R(f_1,\ f_2)\) aufgehende Potenz von \(p\) ist, so ist \(p^{\varrho}\) zufolge \Go{or-eq-198-10}{(10)} auch die höchste in \(R(f_1^{(\nu-1)},\ f_2^{(\nu-1)})\) aufgehende Potenz der Primzahl \(p\). Wir versuchen nun die Zerlegung \Go{or-eq-196-6}{(6)} durch zwei Funktionen:
\[\EqKey{or-eq-198-11}\left\{\begin{aligned}f_1^{(\nu)}(x)&=f_1^{(\nu-1)}(x)+p^{\nu-1-\varrho}g_1(x),\\ f_2^{(\nu)}(x)&=f_2^{(\nu-1)}(x)+p^{\nu-1-\varrho}g_2(x)\end{aligned}\right.\tag{11}\]
herzustellen, wo die Grade der noch zu bestimmenden Zusatzfunktionen \(g_1(x)\), \(g_2(x)\) kleiner als diejenigen von \(f_1^{(\nu-1)}(x)\) bzw. \(f_2^{(\nu-1)}(x)\) sein sollen. Da \(\nu-1\geqq\varepsilon\) ist, so bestehen wegen \Go{or-eq-197-9}{(9)} für die in \Go{or-eq-198-11}{(11)} erklärten Funktionen \(f_1^{(\nu)}(x)\) und \(f_2^{(\nu)}(x)\) jedenfalls die behaupteten Kongruenzen \Go{or-eq-196-7}{(7)}. Trägt man aber die Ausdrücke \Go{or-eq-198-11}{(11)} für die \(f_1^{(\nu)}(x)\), \(f_2^{(\nu)}(x)\) in \Go{or-eq-196-6}{(6)} ein und benutzt die aus \Go{or-eq-195-1}{(1)} und \Go{or-eq-196-5}{(5)} folgenden Ungleichungen:
\[\nu\geqq\varepsilon+1\geqq\delta+2\geqq 2\varrho+2,\quad 2\nu-2\varrho-2\geqq\nu,\]
so ergibt sich die noch zu erfüllende Bedingung in der Gestalt:
\[\EqKey{or-eq-198-12}\begin{aligned}f(x)\equiv f_1^{(\nu-1)}(x)f_2^{(\nu-1)}(x)&+p^{\nu-1-\varrho}(g_1(x)f_2^{(\nu-1)}(x)\\ &+g_2(x)f_1^{(\nu-1)}(x)) \pmod{p^{\nu}}.\end{aligned}\tag{12}\]
Nun folgt aus \Go{or-eq-197-8}{(8)}:
\[f(x)-f_1^{(\nu-1)}(x)f_2^{(\nu-1)}(x)=p^{\nu-1}F(x),\] \NFolio{FR3}{64}wo der Grad der Funktion \(F(x)\) kleiner als der gemeinsame Grad von \(f(x)\) und vom Produkte \(f_1^{(\nu-1)}(x)\cdot f_2^{(\nu-1)}(x)\) ist. Die noch zu erfüllende Kongruenz \Go{or-eq-198-12}{(12)} nimmt damit die Gestalt an:
\[\EqKey{or-eq-198-13}g_1(x)f_2^{(\nu-1)}(x)+g_2(x)f_1^{(\nu-1)}(x)\equiv p^{\varrho}F(x) \pmod{p^{\varrho+1}}.\tag{13}\]
Hier sind alle Vorbedingungen des Hilfssatzes von \Go{or-1.2-s8}{§ 8} erfüllt, so daß zwei die Bedingung \Go{or-eq-198-13}{(13)} befriedigende Funktionen \(g_1(x)\) und \(g_2(x)\) existieren, deren Grade kleiner als die von \(f_1^{(\nu-1)}(x)\) bzw. \(f_2^{(\nu-1)}(x)\) sind. Damit ist der aufgestellte Satz bewiesen.

Der Satz soll jetzt von Zerlegungen in zwei Faktoren auf solche in beliebig viele Faktoren erweitert werden. Wir behalten \(\delta\), \(\varepsilon\) und \(\nu\) in der bisherigen Bedeutung bei und nehmen an, daß eine Zerlegung von \(f(x)\) in \(\lambda\) primäre Faktoren:
\[\EqKey{or-eq-199-14}f(x)\equiv f_1(x)f_2(x)\cdots f_{\lambda}(x) \pmod{p^{\varepsilon}}\tag{14}\]
bekannt gegeben sei. Die Diskriminante \(D(f_i)\) sei durch die höchste Potenz \(p^{\delta_i}\) der Primzahl \(p\) teilbar, die Resultante \(R(f_i, f_k)\) aber durch die höchste Potenz \(p^{\varrho_{ik}}\). Für die Diskriminante des in \Go{or-eq-199-14}{(14)} rechts stehenden Produktes gilt das Bildungsgesetz:
\[\EqKey{or-eq-199-15}D(f_1f_2\cdots f_{\lambda})=\prod_{i}D(f_i)\cdot\prod_{i<k}\left(R(f_i, f_k)\right)^{2},\quad i, k=1, 2, \ldots, \lambda.\tag{15}\]
Da \(\varepsilon>\delta\) ist, so ist \(p^{\delta}\) zufolge \Go{or-eq-199-14}{(14)} auch die höchste in \(D(f_1f_2\cdots f_{\lambda})\) aufgehende Potenz von \(p\). Zufolge \Go{or-eq-199-15}{(15)} gilt also die Gleichung:
\[\EqKey{or-eq-199-16}\delta=\sum_{i}\delta_i+2\sum_{i<k}\varrho_{ik},\quad i, k=1, 2, \ldots, \lambda.\tag{16}\]
Zur Abkürzung werde:
\[\EqKey{or-eq-199-17}\sum_{i<k}\varrho_{ik}=\varrho\tag{17}\]
gesetzt, so daß an Stelle von \Go{or-eq-199-16}{(16)} die kürzere Gleichung tritt:
\[\EqKey{or-eq-199-18}\delta=\sum_{i=1}^{\lambda}\delta_i+2\varrho.\tag{18}\]
Die zu beweisende Verallgemeinerung des letzten Theorems lautet dann so: \emph{Gilt die Zerlegung} \Go{or-eq-199-14}{(14)} \emph{von \(f(x)\), so besteht auch für jeden Exponenten \(\nu\) eine zugehörige Zerlegung in primäre Faktoren:}
\[\EqKey{or-eq-199-19}f(x)\equiv f_1^{(\nu)}(x)f_2^{(\nu)}(x)\cdots f_{\lambda}^{(\nu)}(x) \pmod{p^{\nu}},\tag{19}\]
\emph{wo die Kongruenzen gelten:}
\[\EqKey{or-eq-199-20}f_i^{(\nu)}(x)\equiv f_i(x) \pmod{p^{\varepsilon-\varrho}},\quad i=1, 2, \ldots, \lambda.\tag{20}\]

Der Beweis wird wieder durch vollständige Induktion geführt. Der Satz ist richtig für \(\lambda=2\). Er gelte auch für die Anzahl \((\lambda-1)\) von Faktoren. Man setze abkürzend:
\[f_2(x)f_3(x)\cdots f_{\lambda}(x)=\overline{f}_2(x),\tag{21}\]
so daß nach \Go{or-eq-199-14}{(14)}:
\[f(x)\equiv f_1(x)\cdot\overline{f}_2(x) \pmod{p^{\varepsilon}}\tag{22}\] \NFolio{FR3}{65}ist. Nach dem schon bewiesenen Satze folgt das Bestehen einer Zerlegung:
\[\EqKey{or-eq-200-23}f(x)\equiv f_1^{(\nu)}(x)\cdot\overline{f}_2^{(\nu)}(x) \pmod{p^{\nu}},\tag{23}\]
wobei die beiden Kongruenzen gelten:
\[\EqKey{or-eq-200-24}f_1^{(\nu)}(x)\equiv f_1(x),\quad \overline{f}_2^{(\nu)}(x)\equiv\overline{f}_2(x) \pmod{p^{\varepsilon-\varrho_{12}-\varrho_{13}-\cdots-\varrho_{1\lambda}}},\tag{24}\]
da \(p\) in der höchsten Potenz des Exponenten \(\varrho_{12}+\varrho_{13}+\cdots+\varrho_{1\lambda}\) in der Resultante \(R(f_1, f_2f_3\cdots f_{\lambda})\) aufgeht. Wir setzen zur Abkürzung:
\[\EqKey{or-eq-200-25}\varepsilon-\varrho_{12}-\varrho_{13}-\cdots-\varrho_{1\lambda}=\overline{\varepsilon},\tag{25}\]
so daß die letzte Kongruenz \Go{or-eq-200-24}{(24)} ausführlich so lautet:
\[\EqKey{or-eq-200-26}\overline{f}_2^{(\nu)}(x)\equiv f_2(x)f_3(x)\cdots f_{\lambda}(x) \pmod{p^{\overline{\varepsilon}}}.\tag{26}\]
Der Exponent \(\overline{\delta}\) der höchsten in \(D(f_2f_3\cdots f_{\lambda})\) aufgehenden Potenz von \(p\) ist:
\[\overline{\delta}=\sum_{i}\delta_i+2\sum_{i<k}\varrho_{ik},\quad i, k=2, 3, \ldots, \lambda,\tag{27}\]
so daß zufolge \Go{or-eq-199-16}{(16)} gilt:
\[\overline{\varepsilon}>\delta-\varrho_{12}-\varrho_{13}-\cdots-\varrho_{1\lambda}\geqq\delta_1+\overline{\delta}\geqq\overline{\delta}.\tag{28}\]
Also ist \(p^{\overline{\delta}}\) auch die höchste in \(\overline{f}_2^{(\nu)}(x)\Sic{27}\) aufgehende Potenz von \(p\). Da unser Satz für \((\lambda-1)\) Faktoren als richtig gilt, so folgt aus \Go{or-eq-200-26}{(26)} wegen \(\overline{\varepsilon}>\overline{\delta}\) eine Zerlegung:
\[\EqKey{or-eq-200-29}\overline{f}_2^{(\nu)}(x)\equiv f_2^{(\nu)}(x)f_3^{(\nu)}(x)\cdots f_{\lambda}^{(\nu)}(x) \pmod{p^{\nu}},\tag{29}\]
wo für die einzelnen Faktoren rechter Hand die Kongruenzen gelten:
\[\EqKey{or-eq-200-30}f_i^{(\nu)}(x)\equiv f_i(x) \pmod{p^{\overline{\varepsilon}-\overline{\varrho}}},\quad i=2, 3, \ldots, \lambda,\tag{30}\]
unter \(\overline{\varrho}\) die folgende ganze Zahl verstanden:
\[\EqKey{or-eq-200-31}\overline{\varrho}=\sum_{i<k}\varrho_{ik},\quad i, k=2, 3, \ldots, \lambda.\tag{31}\]
Nun folgt aus \Go{or-eq-199-17}{(17)}, \Go{or-eq-200-25}{(25)} und \Go{or-eq-200-31}{(31)}:
\[\overline{\varepsilon}-\overline{\varrho}=\varepsilon-\varrho,\quad \overline{\varepsilon}=\varepsilon-\varrho_{12}-\varrho_{13}-\cdots-\varrho_{1\lambda}\geqq\varepsilon-\varrho.\]
Aus \Go{or-eq-200-24}{(24)} und \Go{or-eq-200-30}{(30)} ergeben sich somit die Kongruenzen \Go{or-eq-199-20}{(20)}, während die Kongruenz \Go{or-eq-199-19}{(19)} unmittelbar aus \Go{or-eq-200-23}{(23)} und \Go{or-eq-200-29}{(29)} hervorgeht. Hiermit ist der Satz auch für Zerlegungen in eine beliebige Anzahl primärer Faktoren vollständig bewiesen.

\Head{\SecKey{1.2-s11}\HeadMark{1.2-h201}{§ 11. Zweiter Satz von Schönemann}§ 11. Zweiter Satz von Schönemann\Fn{Man vgl. § 59 der S. 59 genannten Arbeit von \Sp{Schönemann}.}.}
Der folgende Satz ist an der soeben angegebenen Stelle von \Sp{Schönemann} aufgestellt und bewiesen: \emph{Besteht für die primäre Funktion \(f(x)\) eine Zerlegung:}
\[\EqKey{or-eq-202-1}f(x)\equiv f_1(x)f_2(x) \pmod{p}\tag{1}\] \NFolio{FR3}{66}\emph{in zwei primäre Faktoren \(f_1(x)\) und \(f_2(x)\), die} \(\mkern-8mu\mon{p}\) \emph{gegeneinander teilerfremd sind, so gilt für jede Potenz \(p^{\nu}\) eine Zerlegung in primäre Faktoren:}
\[\EqKey{or-eq-202-2}f(x)\equiv f_1^{(\nu)}(x)f_2^{(\nu)}(x) \pmod{p^{\nu}},\tag{2}\]
\emph{wobei die Kongruenzen bestehen:}
\[\EqKey{or-eq-202-3}f_1^{(\nu)}(x)\equiv f_1(x),\quad f_2^{(\nu)}(x)\equiv f_2(x) \pmod{p}.\tag{3}\]

Wir beweisen den Satz mittels der \Sp{Ore}schen Methoden, die auf dem Gebrauche der Schlußweise der vollständigen Induktion beruhen. Wir nehmen \(\nu\geqq 2\) an und setzen voraus, daß der Satz für den Exponenten \((\nu-1)\) gilt, was für \(\nu=2\) wirklich zutrifft. Es folgt also aus \Go{or-eq-202-1}{(1)} das Bestehen einer Zerlegung in primäre Faktoren:
\[\EqKey{or-eq-203-4}f(x)\equiv f_1^{(\nu-1)}(x)f_2^{(\nu-1)}(x) \pmod{p^{\nu-1}},\tag{4}\]
wobei die Kongruenzen zutreffen:
\[\EqKey{or-eq-203-5}f_1^{(\nu-1)}(x)\equiv f_1(x),\quad f_2^{(\nu-1)}(x)\equiv f_2(x) \pmod{p}.\tag{5}\]
Zur Befriedigung der Kongruenz \Go{or-eq-202-2}{(2)} schreiben wir:
\[\EqKey{or-eq-203-6}\left\{\begin{aligned} f_1^{(\nu)}(x)&=f_1^{(\nu-1)}(x)+p^{\nu-1}g_1(x),\\ f_2^{(\nu)}(x)&=f_2^{(\nu-1)}(x)+p^{\nu-1}g_2(x), \end{aligned}\right.\tag{6}\]
wobei die Grade der Zusatzfunktionen \(g_1(x)\), \(g_2(x)\) kleiner als die von \(f_1^{(\nu-1)}(x)\) bzw. \(f_2^{(\nu-1)}(x)\) sein müssen. Da \(\nu\geqq 2\) gilt, so ist zur Erfüllung von \Go{or-eq-202-2}{(2)} die folgende Kongruenz hinreichend und notwendig:
\[\EqKey{or-eq-203-7}\left\{\begin{aligned} f(x)\equiv{}&f_1^{(\nu-1)}(x)f_2^{(\nu-1)}(x)+p^{\nu-1}\bigl(g_1(x)f_2^{(\nu-1)}(x)\\ &+g_2(x)f_1^{(\nu-1)}(x)\bigr) \pmod{p^{\nu}}. \end{aligned}\right.\tag{7}\]
Man setzt im Anschluß an \Go{or-eq-203-4}{(2\Sic{28})}:
\[f(x)-f_1^{(\nu-1)}(x)f_2^{(\nu-1)}(x)=p^{\nu-1}F(x),\]
wo der Grad der Funktion \(F(x)\) kleiner als die Summe der Grade von \(f_1^{(\nu-1)}(x)\) und \(f_2^{(\nu-1)}(x)\) ist. Die Kongruenz \Go{or-eq-203-7}{(7)} ist dann gleichwertig mit der folgenden Kongruenz:
\[g_1(x)f_2^{(\nu-1)}(x)+g_2(x)f_1^{(\nu-1)}(x)\equiv F(x) \pmod{p}\]
und also wegen \Go{or-eq-203-5}{(3\Sic{29})} auch mit der Kongruenz:
\[\EqKey{or-eq-203-8}g_1(x)f_2(x)+g_2(x)f_1(x)\equiv F(x) \pmod{p}.\tag{8}\]
Da \(f_1(x)\) und \(f_2(x)\mon{p}\) teilerfremd sind, so kann man zwei Funktionen \(g_1(x)\) und \(g_2(x)\) angeben, die die Kongruenz \Go{or-eq-203-8}{(8)} erfüllen (vgl. \Go{or-f-FR3-39}{S. 39}). Mit ihnen sind dann auch:
\[g_1'(x)=g_1(x)-h(x)f_1(x),\quad g_2'(x)=g_2(x)+h(x)f_2(x)\]
Lösungen der Kongruenz \Go{or-eq-203-8}{(8)}. Man kann hier die Funktion \(h(x)\) so bestimmen, daß der Grad von \(g_1'(x)\) kleiner als der von \(f_1(x)\) wird. Dann ist der Grad von \(g_2(x)\Sic{30}\) wegen \Go{or-eq-203-8}{(8)} kleiner als der von \(f_2(x)\). Wir denken demnach \(g_1(x)\) und \(g_2(x)\) von vornherein so bestimmt, daß ihre Grade \NFolio{FR3}{67}unter denen von \(f_1(x)\) bzw. \(f_2(x)\) liegen. Die Kongruenzen \Go{or-eq-202-3}{(3)} folgen unmittelbar aus \Go{or-eq-203-5}{(5)} und \Go{or-eq-203-6}{(6)}\Fn{Genügen auch \(\overline{g}_1(x)\) und \(\overline{g}_2(x)\) den Bedingungen unseres Satzes, so folgt aus der Kongruenz \Go{or-eq-203-8}{(8)} und der entsprechenden Kongruenz für die Funktionen \(\overline{g}_1(x)\) und \(\overline{g}_2(x)\) die Kongruenz: \[\left(g_1(x)-\overline{g}_1(x)\right)f_2(x)\equiv\left(\overline{g}_2(x)-g_2(x)\right)f_1(x) \pmod{p}.\] Da \(f_1(x)\) und \(f_2(x)\) teilerfremd \(\mkern-8mu\mon{p}\) sind, so hat \(\left(g_1(x)-\overline{g}_1(x)\right)\mon{p}\) den Teiler \(f_1(x)\) und ist deshalb \(\equiv 0 \pmod{p}\), da der Grad dieser Differenz kleiner als der von \(f_1(x)\) ist. Es folgt \(\overline{g}_1(x)\equiv g_1(x)\), \(\overline{g}_2(x)\equiv g_2(x) \pmod{p}\), woraus sich die Folgerung ziehen läßt, daß die Darstellung \Go{or-eq-202-2}{(2)} von \(f(x)\) in einer und nur einer Art möglich ist. Diese Tatsache wird von \Sp{Schönemann} besonders hervorgehoben.}.

Obschon sich die Ausführungen bei \Sp{Schönemann} nur auf Zerlegungen in zwei Faktoren beziehen, wollen wir doch die Verallgemeinerung des vorstehenden Theorems auf den Fall von beliebig vielen Faktoren als „zweiten Satz von \Sp{Schönemann}“ bezeichnen: \emph{Besteht für die primäre Funktion \(f(x)\) eine Zerlegung:}
\[f(x)\equiv f_1(x)f_2(x)\cdots f_{\lambda}(x) \pmod{p}\tag{9}\]
\emph{in primäre Faktoren, von denen je zwei teilerfremd} \(\mkern-8mu\mon{p}\) \emph{sind, so gilt für jede Potenz \(p^{\nu}\) eine Zerlegung:}
\[\EqKey{or-eq-204-10}f(x)\equiv f_1^{(\nu)}(x)f_2^{(\nu)}(x)\cdots f_{\lambda}^{(\nu)}(x) \pmod{p^{\nu}},\tag{10}\]
\emph{wobei die Kongruenzen in Kraft sind:}
\[\EqKey{or-eq-204-11}f_i^{(\nu)}(x)\equiv f_i(x) \pmod{p},\quad i=1, 2, \ldots, \lambda.\tag{11}\]

Der Beweis gelingt wieder leicht durch den Schluß der vollständigen Induktion. Der Satz ist für \(\lambda=2\) bewiesen. Er gelte auch für \((\lambda-1)\) Faktoren; dann ist zu zeigen, daß er auch noch für \(\lambda\) Faktoren gilt. Man setze:
\[f_2(x)f_3(x)\cdots f_{\lambda}(x)=\overline{f}_2(x),\tag{12}\]
so daß die Zerlegung besteht:
\[f(x)\equiv f_1(x)\overline{f}_2(x) \pmod{p},\tag{13}\]
wo die beiden Faktoren rechts \(\mkern-8mu\mon{p}\) teilerfremd sind. Nach dem schon bewiesenen Satze folgt eine Zerlegung:
\[\EqKey{or-eq-205-14}f(x)\equiv f_1^{(\nu)}(x)\overline{f}_2^{(\nu)}(x) \pmod{p^{\nu}}\tag{14}\]
bei Gültigkeit der Kongruenzen:
\[f_1^{(\nu)}(x)\equiv f_1(x),\quad \overline{f}_2^{(\nu)}(x)\equiv\overline{f}_2(x)\equiv f_2(x)f_3(x)\cdots f_{\lambda}(x) \pmod{p}.\tag{15}\]
Aus der letzten Kongruenz folgt der Annahme gemäß eine Zerlegung:
\[\EqKey{or-eq-205-16}\overline{f}_2^{(\nu)}(x)\equiv f_2^{(\nu)}(x)f_3^{(\nu)}(x)\cdots f_{\lambda}^{(\nu)}(x) \pmod{p^{\nu}},\tag{16}\]
wo die Kongruenzen gelten:
\[f_i^{(\nu)}(x)\equiv f_i(x) \pmod{p},\quad i=2, 3, \ldots, \lambda.\]
Aus \Go{or-eq-205-14}{(14)} und \Go{or-eq-205-16}{(16)} ergibt sich die Behauptung \Go{or-eq-204-10}{(10)}; auch die Kongruenzen \Go{or-eq-204-11}{(11)} sind gewonnen, so daß der Satz in der Tat auch noch für \(\lambda\) Faktoren und damit allgemein gilt.

\NFolio{FR3}{68}\Head{\SecKey{1.2-s12}\HeadMark{1.2-h206}{§ 12. Folgerungen aus den Zerlegungssätzen mod p\textasciicircum{}ν}§ 12. Folgerungen aus den Zerlegungssätzen \(\mkern-8mu\mon{p^{\nu}}\).}
Aus dem zweiten \Sp{Schönemann}schen Satze ergibt sich leicht, \emph{daß eine} \(\mkern-8mu\mon{p^{\nu}}\) \emph{irreduzibele Funktion \(f(x)\)} \(\mkern-8mu\mon{p}\) \emph{mit einer Primfunktion oder der Potenz einer Primfunktion kongruent sein muß.} Hat nämlich \(f(x)\mon{p}\) zwei verschiedene Primfunktionen \(f_1(x)\) und \(f_2(x)\) als Teiler, die also von höherem als nullten Grade sind, so hat \(f(x)\mon{p^{\nu}}\) die zugehörigen Teiler \(f_1^{(\nu)}(x)\) und \(f_2^{(\nu)}(x)\), die wegen der Kongruenzen \Go{or-eq-202-3}{(3)} \Go{or-f-FR3-66}{S. 66} gleichfalls nicht vom nullten Grade sind. Also wäre \(f(x)\mon{p^{\nu}}\) nicht irreduzibel.

Es sei nun eine Zerlegung der primären Funktionen\Sic{31} \(f(x)\mon{p^{\delta+1}}\) in irreduzibele primäre Faktoren:
\[\EqKey{or-eq-208-1}f(x)\equiv f_1(x)f_2(x)\cdots f_{\lambda}(x) \pmod{p^{\delta+1}}\tag{1}\]
vorgelegt, wo \(\delta\) im früheren Sinne (vgl. \Go{or-f-FR3-62}{S. 62}) gebraucht ist. \emph{Diese Faktoren sind dann alle voneinander verschieden.} Wären nämlich mindestens zwei Faktoren einander gleich, so würde die Diskriminante \(D(f_1f_2\cdots f_{\lambda})\) verschwinden und also \(D(f)\) zufolge \Go{or-eq-208-1}{(1)} mindestens durch \(p^{\delta+1}\) teilbar sein, während doch \(p^{\delta}\) die höchste in \(D(f)\) aufgehende Potenz von \(p\) ist.

Nun entspricht der Zerlegung \Go{or-eq-208-1}{(1)} für jede ganze Zahl \(\nu>\delta+1\) eine Zerlegung:
\[f(x)\equiv f_1^{(\nu)}(x)f_2^{(\nu)}(x)\cdots f_{\lambda}^{(\nu)}(x) \pmod{p^{\nu}},\tag{2}\]
wobei die Kongruenzen gelten:
\[\EqKey{or-eq-209-3}f_i^{(\nu)}(x)\equiv f_i(x) \pmod{p^{\delta-\varrho+1}},\quad i=1, 2, \ldots, \lambda,\tag{3}\]
unter \(\varrho\) die für die Zerlegung \Go{or-eq-208-1}{(1)} berechnete Anzahl \Go{or-eq-199-17}{(17)} \Go{or-f-FR3-64}{S. 64} verstanden. Es läßt sich zeigen, \emph{daß die Funktionen \(f_i^{(\nu)}(x)\) auch} \(\mkern-8mu\mon{p^{\nu}}\) \emph{irreduzibel sind.} Nach \Go{or-eq-199-16}{(16)} und \Go{or-eq-199-17}{(17)} \Go{or-f-FR3-64}{S. 64} gilt nämlich für jeden Index \(i\):
\[\delta_i\leqq\delta-\varrho,\]
so daß nach \Go{or-eq-209-3}{(3)} auch die Kongruenz besteht:
\[f_i^{(\nu)}(x)\equiv f_i(x) \pmod{p^{\delta_i+1}}.\tag{4}\]
Nun muß \(f_i(x)\) bei der Bedeutung von \(\delta_i\) notwendig \(\mkern-8mu\mon{p^{\delta_i+1}}\) irreduzibel sein. Wäre nämlich \(f_i(x)\mon{p^{\delta_i+1}}\) mit dem Produkte von mindestens zwei Funktionen kongruent, so würde nach dem Satze von \Go{or-f-FR3-64}{S. 64} die Funktion \(f_i(x)\mon{p^{\delta+1}}\) wegen \(\delta\geqq\delta_i\) entsprechend mit dem Produkt von mindestens zwei Funktionen kongruent sein, während wir doch annahmen, daß \(f_i(x)\mon{p^{\delta+1}}\) irreduzibel sein sollte. Ist aber \(f_i(x)\) und damit \(f_i^{(\nu)}(x)\mon{p^{\delta_i+1}}\) irreduzibel, so ist \(f_i^{(\nu)}(x)\) wegen \(\nu>\delta_i+1\) auch \(\mkern-8mu\mon{p^{\nu}}\) irreduzibel, wie behauptet wurde.

Wir notieren demnach als Ergebnis: \emph{Hat man die primäre Funktion \(f(x)\), in deren Diskriminante \(D(f)\) die Primzahl \(p\) in der höchsten Potenz \(p^{\delta}\) enthalten ist,} \(\mkern-8mu\mon{p^{\delta+1}}\) \emph{in die irreduzibelen (notwendig alle voneinander verschiedenen) Faktoren:}
\[\EqKey{or-eq-210-5}f(x)\equiv f_1(x)f_2(x)\cdots f_{\lambda}(x) \pmod{p^{\delta+1}}\tag{5}\] \NFolio{FR3}{69}\emph{zerlegt, so besteht für alle \(\nu>\delta+1\) eine entsprechende Zerlegung:}
\[\EqKey{or-eq-210-6}f(x)\equiv f_1^{(\nu)}(x)f_2^{(\nu)}(x)\cdots f_{\lambda}^{(\nu)}(x) \pmod{p^{\nu}},\tag{6}\]
\emph{wo die Kongruenzen gelten:}
\[\EqKey{or-eq-210-7}f_i^{(\nu)}(x)\equiv f_i(x) \pmod{p^{\delta-\varrho+1}},\quad i=1, 2, \ldots, \lambda\tag{7}\]
\emph{und die \(f_i^{(\nu)}(x)\) gleichfalls} \(\mkern-8mu\mon{p^{\nu}}\) \emph{irreduzibel sind, während \(\varrho\) die in} \Go{or-eq-199-17}{(17)} \Go{or-f-FR3-64}{S. 64} \emph{erklärte Anzahl ist.}

Da \(\delta_i\leqq\delta-\varrho\) ist, so enthält zufolge \Go{or-eq-210-7}{(7)} auch \(D(f_i^{(\nu)})\) die Primzahl \(p\) in der höchsten Potenz \(p^{\delta_i}\) als Faktor. Da ferner aus \Go{or-eq-199-16}{(16)} und \Go{or-eq-199-17}{(17)} \Go{or-f-FR3-64}{S. 64} die Ungleichung \(\varrho_{ik}\leqq\delta-\varrho\) folgt, so gilt
\[f_i^{(\nu)}(x)\equiv f_i(x),\quad f_k^{(\nu)}(x)\equiv f_k(x) \pmod{p^{\varrho_{ik}+1}}.\]
Danach geht \(p^{\varrho_{ik}}\) auch in der Resultante \(R(f_i^{(\nu)}, f_k^{(\nu)})\) als höchste Potenz der Primzahl \(p\) auf. \emph{Die zunächst für die Zerlegung} \Go{or-eq-210-5}{(5)} \emph{erklärten Zahlen \(\delta_i\) und \(\varrho_{ik}\) behalten demgemäß für alle auf die Exponenten \(\nu>\delta+1\) bezogenen Zerlegungen} \Go{or-eq-210-6}{(6)} \emph{der Funktion \(f(x)\) unverändert ihre Werte bei.}

\Head{\SecKey{1.2-s13}\HeadMark{1.2-h212}{§ 13. Aufstellung von Hilfssätzen}§ 13. Aufstellung von Hilfssätzen.}
Durch Nullsetzen der im rationalen Körper irreduzibelen „Funktion“:
\[\EqKey{or-eq-213-1}f(x)=x^{n}+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n\tag{1}\]
entsteht eine Gleichung \(n^{\text{ten}}\) Grades, die die ganze algebraische Zahl \(\theta\) zu einer ihrer Wurzeln habe. Die rationalen Funktionen von \(\theta\) mit rationalen Zahlenkoeffizienten bilden einen mit \(\mathfrak{K}\) zu bezeichnenden Körper \(n^{\text{ten}}\) Grades, für den in \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_n\) eine Basis vorliege. Die Potenzen der Zahl \(\theta\) stellen sich mittels der Gleichungen \Go{or-eq-167-2}{(2)} \Go{or-f-FR3-52}{S. 52} in der Basis dar. Der Zahlwert der Determinante \(J=|c_{ik}|\) der hierbei auftretenden ganzzahligen Koeffizienten \(c\) heißt der Index von \(\theta\). Zwischen der Diskriminante \(D(f)\) der Funktion \Go{or-eq-213-1}{(1)} und der Grundzahl \(\mathbf{D}\) von \(\mathfrak{K}\) besteht nach \Go{or-eq-167-3}{(3)} \Go{or-f-FR3-52}{S. 52} die Gleichung:
\[\EqKey{or-eq-213-2}D(f)=J^{2}\cdot\mathbf{D}.\tag{2}\]
Die Basiszahlen \(\beta\) ihrerseits stellen sich in den Potenzen der ganzen Zahl \(\theta\) durch \(n\) Gleichungen:
\[J\beta_k=e_{k0}+e_{k1}\theta+e_{k2}\theta^{2}+\cdots+e_{k,n-1}\theta^{n-1},\quad k=1, 2, \ldots, n\tag{3}\]
mit rationalen ganzen Koeffizienten dar. Die mittels irgendwelcher „Funktionen“ \(F(x)\) in der Gestalt \(F(\theta)\) darstellbaren ganzen algebraischen Zahlen von \(\mathfrak{K}\) bilden einen in diesem Körper enthaltenen „Zahlring“ \(\mathfrak{O}\) (vgl. \Go{or-f-FR3-53}{S. 53}).

Die höchste im Index \(J\) aufgehende Potenz der Primzahl \(p\) sei \(p^{\iota}\). Setzt man also:
\[\EqKey{or-eq-214-4}J=p^{\iota}\cdot j,\tag{4}\]
so ist die ganze Zahl \(j\) nicht durch \(p\) teilbar. Es sei \(\nu>\iota\) als rationale ganze Zahl beliebig gewählt. Da:
\[p^{\iota}\beta_k\equiv j^{-1}(p^{\iota}j\beta_k)\equiv j^{-1}(J\beta_k) \pmod{p^{\nu}}\tag{5}\] \NFolio{FR3}{70}gilt, so gibt es eine mit \(p^{\iota}\beta_k\mon{p^{\nu}}\) kongruente Zahl im Ringe \(\mathfrak{O}\). Da ferner \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_n\) eine Basis von \(\mathfrak{K}\) bilden, so folgt: \emph{Ist \(\alpha\) eine beliebige ganze Zahl von \(\mathfrak{K}\), so gibt es im Zahlring \(\mathfrak{O}\) eine mit dem Produkte \(p^{\iota}\alpha\)} \(\mkern-8mu\mon{p^{\nu}}\) \emph{kongruente Zahl, wo \(p^{\iota}\) die höchste im Index \(J\) aufgehende Potenz von \(p\) ist und der Exponent \(\nu>\iota\), übrigens aber beliebig gewählt ist}\Fn{Für \(\nu\leqq\iota\) ist dieser Satz selbstverständlich.}.

Eine beliebige Ringzahl \(\omega\) ist darstellbar in der Gestalt:
\[\EqKey{or-eq-215-6}\omega=F(\theta)=b_0+b_1\theta+b_2\theta^{2}+\cdots+b_{n-1}\theta^{n-1},\tag{6}\]
wo \(F(x)\) eine Funktion\Fn{Im bisherigen Sinne, d. h. eine ganze und rational-ganzzahlige Funktion.} \((n-1)^{\text{ten}}\) Grades ist. Es soll eine Bedingung dafür aufgestellt werden, daß die Ringzahl \(F(\theta)\) im Körper \(\mathfrak{K}\) durch \(p^{\nu}\) teilbar ist. Man trägt in \Go{or-eq-215-6}{(6)} für die Potenzen von \(\theta\) ihre Ausdrücke \Go{or-eq-167-2}{(2)} \Go{or-f-FR3-52}{S. 52} in der Basis ein. Soll \(F(\theta)\equiv 0 \pmod{p^{\nu}}\) sein, so müssen die \(n\) Kongruenzen bestehen:
\[\left.\begin{array}{l} b_0c_{11}+b_1c_{21}+\cdots+b_{n-1}c_{n1}\equiv 0\\ \hdotsfor{1}\\ b_0c_{1n}+b_1c_{2n}+\cdots+b_{n-1}c_{nn}\equiv 0 \end{array}\right\} \pmod{p^{\nu}}.\]
Da \(J\) die Determinante dieses Systems ist, so folgt:
\[J\cdot b_k\equiv 0 \pmod{p^{\nu}},\quad k=0, 1, 2, \ldots, n-1\]
und also wegen \Go{or-eq-214-4}{(4)} weiter:
\[\EqKey{or-eq-215-7}b_k\equiv 0 \pmod{p^{\nu-\iota}},\quad k=0, 1, 2, \ldots, n-1.\tag{7}\]
Wir notieren demnach den Satz: \emph{Die Ringzahl \(F(\theta)\) kann nur dann in \(\mathfrak{K}\) durch \(p^{\nu}\) teilbar sein, wenn die Kongruenzen} \Go{or-eq-215-7}{(7)} \emph{bestehen und also die Funktion \(F(x)\) die Bedingung:}
\[\EqKey{or-eq-215-8}F(x)\equiv 0 \pmod{p^{\nu-\iota}}\tag{8}\]
\emph{befriedigt.} Hieraus folgt weiter: \emph{Zwei Ringzahlen \(F_1(\theta)\) und \(F_2(\theta)\) können nur dann die Kongruenz:}
\[F_1(\theta)\equiv F_2(\theta) \pmod{p^{\nu}}\tag{9}\]
\emph{befriedigen, wenn für die Funktionen \(F_1(x)\) und \(F_2(x)\) die Bedingung erfüllt ist:}
\[F_1(x)\equiv F_2(x) \pmod{p^{\nu-\iota}}.\tag{10}\]

\Head{\SecKey{1.2-s14}\HeadMark{1.2-h216}{§ 14. Irreduzibele Teiler von f(x) und Idealteiler von p}§ 14. Irreduzibele Teiler von \(f(x)\) und Idealteiler von \(p\).}
Die in \Go{or-eq-213-1}{(1)} \Go{or-1.2-s13}{§ 13} gegebene Funktion \(f(x)\) werde nun \(\mkern-8mu\mon{p^{\nu}}\) in irreduzibele primäre Faktoren:
\[\EqKey{or-eq-217-1}f(x)\equiv f_1(x)f_2(x)\cdots f_{\lambda}(x) \pmod{p^{\nu}}\tag{1}\]
zerlegt, und zwar sei der Exponent \(\nu>\delta\), übrigens beliebig gewählt, wo \(p^{\delta}\) die höchste in der Diskriminante \(D(f)\) aufgehende Potenz von \(p\) ist. Die Faktoren in \Go{or-eq-217-1}{(1)} rechts mögen die Grade \(n_1\), \(n_2\), \(\ldots\), \(n_{\lambda}\) haben, so daß:
\[\EqKey{or-eq-217-2}n_1+n_2+\cdots+n_{\lambda}=n\tag{2}\]
gilt. Die Faktoren \(f_k(x)\) sind durchweg verschieden, sie haben nicht verschwindende Diskriminanten \(D(f_k)\), und für keine zwei von ihnen verschwindet die Resultante \(R(f_k, f_l)\), da sonst nach \Go{or-eq-199-15}{(15)} \Go{or-f-FR3-64}{S. 64} und der \NFolio{FR3}{71}Kongruenz \Go{or-eq-217-1}{(1)} die Diskriminante \(D(f)\) wegen \(\nu>\delta\) durch eine höhere Potenz der Primzahl \(p\) als \(p^{\delta}\) teilbar wäre. Es sei \(D(f_k)\) durch die höchste Potenz \(p^{\delta_k}\) von \(p\) teilbar; ebenso gehe \(p^{\varrho_{kl}}\) als höchste Potenz von \(p\) in \(R(f_k, f_l)\) auf. Dann besteht zufolge \Go{or-eq-199-16}{(16)} \Go{or-f-FR3-64}{S. 64} die Gleichung:
\[\delta=\sum_{k}\delta_k+2\sum_{k<l}\varrho_{kl},\quad k, l=1, 2, \ldots, \lambda.\tag{3}\]
Da \(R(f_k, f_l)\) nicht verschwindet, kann man nach dem Hilfssatz in \Go{or-1.2-s8}{§ 8} (\Go{or-f-FR3-59}{S. 59}) zwei Funktionen \(g_{kl}(x)\) und \(h_{kl}(x)\) mit Graden \(<n_l\) bzw. \(<n_k\) angeben, die die Kongruenz:
\[\EqKey{or-eq-217-4}g_{kl}(x)f_k(x)+h_{kl}(x)f_l(x)\equiv p^{\varrho_{kl}} \pmod{p^{\nu}}\tag{4}\]
befriedigen. Man hat die \Go{or-f-FR3-58}{S. 58} mit \(F(x)\) bezeichnete Funktion einfach gleich 1 zu nehmen.

Zufolge \Go{or-eq-217-1}{(1)} besteht die Kongruenz:
\[\EqKey{or-eq-218-5}f_1(\theta)f_2(\theta)\cdots f_{\lambda}(\theta)\equiv 0 \pmod{p^{\nu}}.\tag{5}\]
Hieraus geht hervor, daß die Ringzahlen \(f_k(\theta)\) mit \(p\) Primideale als Teiler gemein haben. Ist \(\mathfrak{p}\) irgend eines der in \(p\) aufgehenden Primideale, so möge \(\mathfrak{p}^{\gamma_k}\) die höchste in der Ringzahl \(f_k(\theta)\) aufgehende Potenz dieses Primideals \(\mathfrak{p}\) sein. Der Exponent \(\gamma_k\) möge die „charakteristische Zahl“ des Primideals \(\mathfrak{p}\) in bezug auf die Ringzahl \(f_k(\theta)\) heißen. Von den charakteristischen Zahlen \(\gamma_1\), \(\gamma_2\), \(\ldots\), \(\gamma_{\lambda}\) des Primideals \(\mathfrak{p}\) sei keine größer als \(\gamma_m\). Aus \Go{or-eq-217-4}{(4)} folgt:
\[\EqKey{or-eq-218-6}g_{kl}(\theta)f_k(\theta)+h_{kl}(\theta)f_l(\theta)\equiv p^{\varrho_{kl}} \pmod{p^{\nu}}.\tag{6}\]
Es sei \(\mathfrak{p}^{e}\) die höchste in \(p\) aufgehende Potenz von \(\mathfrak{p}\); dann sind \(\mathfrak{p}^{e\varrho_{kl}}\) und \(\mathfrak{p}^{e\nu}\) die höchsten in \(p^{\varrho_{kl}}\) bzw. \(p^{\nu}\) aufgehenden Potenzen des Primideals \(\mathfrak{p}\). Da nun \(e\varrho_{kl}<e\nu\) ist, so enthält die in \Go{or-eq-218-6}{(6)} links stehende Ringzahl \(\mathfrak{p}^{e\varrho_{kl}}\) als höchste Potenz von \(\mathfrak{p}\). Somit kann \(\mathfrak{p}\) nicht zugleich in den beiden Ringzahlen \(f_k(\theta)\) und \(f_l(\theta)\) in höherer als \((e\varrho^{kl}\Sic{32})^{\text{ter}}\) Potenz enthalten sein. Hier sind \(k\) und \(l\) irgend zwei verschiedene unter den \(\lambda\) Indizes. Nehmen wir insbesondere \(l=m\) mit der größten charakteristischen Zahl \(\gamma_m\), so folgt:
\[\EqKey{or-eq-218-7}\gamma_k\leqq e\varrho_{km},\quad k\neq m,\tag{7}\]
da sonst \(\gamma_k\) und \(\gamma_m\geqq\gamma_k\) größer als \(e\varrho_{km}\) wären. Aus \Go{or-eq-218-5}{(5)} ergibt sich für die Summe der \(\lambda\) charakteristischen Zahlen des Primidealteilers \(\mathfrak{p}\) von \(p\):
\[\gamma_1+\gamma_2+\cdots+\gamma_{\lambda}\geqq e\nu.\]
Zufolge \Go{or-eq-218-7}{(7)} gewinnt man weiter:
\[\begin{aligned} &\gamma_m+e(\varrho_{1m}+\varrho_{2m}+\cdots+\varrho_{m-1,m}+\varrho_{m,m+1}+\cdots+\varrho_{m,\lambda})\geqq e\nu,\\ &\gamma_m\geqq e(\nu-\varrho_{1m}-\cdots-\varrho_{m-1,m}-\varrho_{m,m+1}-\cdots-\varrho_{m,\lambda}). \end{aligned}\]
Bei Benutzung der in \Go{or-eq-199-17}{(17)} \Go{or-f-FR3-64}{S. 64} eingeführten Zahl \(\varrho\) folgt \emph{die für die größte charakteristische Zahl \(\gamma_m\) des Primideals \(\mathfrak{p}\) bestehende untere Schranke:}
\[\EqKey{or-eq-218-8}\gamma_m\geqq e(\nu-\varrho).\tag{8}\]
Nun folgt aus der Gleichung \Go{or-eq-199-18}{(18)} \Go{or-f-FR3-64}{S. 64} für \(\delta\) und der Bedingung \(\nu>\delta\):
\[\nu-\varrho>\delta-\varrho=\sum_{k}\delta_k+\varrho\geqq\varrho_{km},\]
\[\EqKey{or-eq-218-9}\gamma_m\geqq e(\nu-\varrho)>e\varrho_{km},\tag{9}\] \NFolio{FR3}{72}so daß \(\gamma_m\) oberhalb jeder Schranke \Go{or-eq-218-7}{(7)} liegt. Damit steht folgende Tatsache fest: \emph{Unter den charakteristischen Zahlen \(\gamma_1\), \(\gamma_2\), \(\ldots\), \(\gamma_{\lambda}\) des einzelnen in \(p\) aufgehenden Primideals \(\mathfrak{p}\) gibt es eine einzige größte \(\gamma_m\), für welche die untere Schranke} \Go{or-eq-218-8}{(8)} \emph{besteht, während für die \((\lambda-1)\) übrigen charakteristischen Zahlen \(\gamma\) in} \Go{or-eq-218-7}{(7)} \emph{obere Schranken gewonnen sind, die von \(\nu\) unabhängig sind}\Fn{Man erinnere sich, daß nach dem Schlußsatz von \Go{or-1.2-s12}{§ 12} (\Go{or-f-FR3-69}{S. 69}) die Anzahlen \(\varrho_{kl}\) für alle Exponenten \(\nu>\delta\) ihre Werte unverändert beibehalten.}. \emph{Damit ist der Primidealteiler \(\mathfrak{p}\) von \(p\) eindeutig dem bestimmten irreduzibelen Teiler \(f_m(x)\) in der Zerlegung} \Go{or-eq-217-1}{(1)} \emph{als zugehörig zugeordnet.}

Es läßt sich weiter beweisen, \emph{daß auch umgekehrt zu jedem irreduzibelen Faktor \(f_k(x)\) mindestens ein in \(p\) aufgehendes Primideal \(\mathfrak{p}\) gehört}\Fn{Ist \(\lambda=1\) und also \(f(x)\) selbst irreduzibel, so ist dies selbstverständlich.}. Um diesen Satz indirekt zu beweisen, nehmen wir an, es gäbe zum irreduzibelen Faktor \(f_k(x)\) keinen Primidealteiler von \(p\). Man bilde die Ringzahl \(f_k(\theta)\) und verstehe unter \(\mathfrak{p}\) einen beliebigen Primidealteiler von \(p\), der in der höchsten Potenz \(\mathfrak{p}^{e}\) in \(p\) aufgehe. Gehört \(\mathfrak{p}\) zum Faktor \(f_m(x)\), der annahmegemäß von \(f_k(x)\) verschieden ist, so gilt für die charakteristische Zahl \(\gamma_k\) die Schranke \(\gamma_k\leqq e\varrho_{km}\). Da nun \(f_k(\theta)\) durch die höchste Potenz \(\mathfrak{p}^{\gamma_k}\) und das Produkt alle\Sic{33} \(\lambda\) Ringzahlen \(f_1(\theta)\), \(f_2(\theta)\), \(\ldots\), \(f_{\lambda}(\theta)\) nach \Go{or-eq-218-5}{(5)} durch \(\mathfrak{p}^{e\nu}\) teilbar ist, so gewinnt man bei Fortlassung des Faktors \(f_k(\theta)\) die Kongruenz:
\[f_1(\theta)\cdots f_{k-1}(\theta)f_{k+1}(\theta)\cdots f_{\lambda}(\theta)\equiv 0 \pmod{\mathfrak{p}^{e(\nu-\varrho_{km})}}\]
also auch:
\[f_1(\theta)\cdots f_{k-1}(\theta)f_{k+1}(\theta)\cdots f_{\lambda}(\theta)\equiv 0 \pmod{\mathfrak{p}^{e(\nu-\varrho)}}.\]
Nun gilt diese Kongruenz für jeden Primidealteiler \(\mathfrak{p}\) von \(p\), so daß wir die Folgerung ziehen:
\[f_1(\theta)\cdots f_{k-1}(\theta)f_{k+1}(\theta)\cdots f_{\lambda}(\theta)\equiv 0 \pmod{p^{\nu-\varrho}}.\]
Nach dem zweiten Hilfssatz von \Go{or-1.2-s13}{§ 13} (\Go{or-f-FR3-70}{S. 70}) geht hieraus folgende Funktionenkongruenz hervor:
\[\EqKey{or-eq-219-10}f_1(x)\cdots f_{k-1}(x)f_{k+1}(x)\cdots f_{\lambda}(x)\equiv 0 \pmod{p^{\nu-\varrho-\iota}},\tag{10}\]
wo die Anzahl \(\iota\) die \Go{or-f-FR3-69}{S. 69} angegebene Bedeutung hat. Nun sind aber die Faktoren in \Go{or-eq-219-10}{(10)} links primäre Funktionen. Der höchste Koeffizient in dem entwickelten Produkte \Go{or-eq-219-10}{(10)} ist also gleich 1; der Exponent von \(p\) im Modul kann also nicht \(>0\) sein:
\[\EqKey{or-eq-219-11}\nu-\varrho-\iota\leqq 0,\quad \nu\leqq\varrho+\iota.\tag{11}\]
Indessen folgt aus \Go{or-eq-199-18}{(18)} \Go{or-f-FR3-64}{S. 64} und \Go{or-eq-213-2}{(2)} \Go{or-f-FR3-69}{S. 69}:
\[2\varrho\leqq\delta,\quad 2\iota\leqq\delta,\]
woraus mit Benutzung von \Go{or-eq-219-11}{(11)}:
\[\nu\leqq\varrho+\iota\leqq\delta\]
folgt. Dies steht im Widerspruch zu der gültigen Ungleichung \(\nu>\delta\), und also ist die Annahme, es gäbe zum Faktor \(f_k(x)\) keinen Teiler \(\mathfrak{p}\), nicht zu halten.

\NFolio{FR3}{73}Es sei jetzt \(\mu>\nu\) irgend ein den bisherigen Exponenten \(\nu\) übertreffender Exponent. Nach dem Satze von \Go{or-1.2-s10}{§ 10} (\Go{or-f-FR3-64}{S. 64}) existiert dann eine Zerlegung:
\[\EqKey{or-eq-220-12}f(x)\equiv f_1^{(\mu)}(x)f_2^{(\mu)}(x)\cdots f_{\lambda}^{(\mu)}(x) \pmod{p^{\mu}},\tag{12}\]
wobei die Kongruenzen:
\[\EqKey{or-eq-220-13}f_i^{(\mu)}(x)\equiv f_i(x) \pmod{p^{\nu-\varrho}}\tag{13}\]
gelten. Die Anzahlen \(\delta_i\) und \(\varrho_{ik}\) behalten nach dem Schlußsatz von \Go{or-1.2-s12}{§ 12} (\Go{or-f-FR3-69}{S. 69}) für die primären Funktionen \(f_1^{(\mu)}(x)\), \(\ldots\), \(f_{\lambda}^{(\mu)}(x)\) genau die Werte bei, die bei den \(f_1(x)\), \(\ldots\), \(f_{\lambda}(x)\) vorlagen.

Aus \Go{or-eq-220-13}{(13)} folgt:
\[\EqKey{or-eq-221-14}f_i^{(\mu)}(\theta)\equiv f_i(\theta) \pmod{\mathfrak{p}^{e(\nu-\varrho)}},\tag{14}\]
wenn \(\mathfrak{p}\) wieder ein beliebiger der Primidealteiler von \(p\) ist, von dem \(\mathfrak{p}^{e}\) als höchste Potenz in \(p\) aufgeht. Gehört \(\mathfrak{p}\) zu \(f_k(x)\), und ist \(i\neq k\), so geht \(\mathfrak{p}^{\gamma_i}\) als höchste Potenz von \(\mathfrak{p}\) in der Ringzahl \(f_i(\theta)\) auf, wo für \(\gamma_i\) die Schranke \(\gamma_i\leqq e\varrho_{ik}\) gilt. Da nun [vgl. \Go{or-eq-218-9}{(9)}]:
\[\gamma_i\leqq e\varrho_{ik}<e(\nu-\varrho)\]
ist, so folgt aus \Go{or-eq-221-14}{(14)}, daß \(\mathfrak{p}^{\gamma_i}\) auch in der Ringzahl \(f_i^{(\mu)}(\theta)\) als höchste Potenz von \(\mathfrak{p}\) aufgeht. Dagegen besteht, da \(\mathfrak{p}\) zu \(f_k(x)\) gehören sollte, für die größte charakteristische Zahl \(\gamma_k\) von \(\mathfrak{p}\) entsprechend \Go{or-eq-218-8}{(8)} die untere Schranke:
\[\gamma_k\geqq e(\mu-\varrho),\]
da die oben für den Exponenten \(\nu\) und die Zerlegung \Go{or-eq-217-1}{(1)} gegebenen Ausführungen sich auf den Exponenten \(\mu\) und die Zerlegung \Go{or-eq-220-12}{(12)} übertragen\Fn{Der Exponent \(\nu\) hatte nur die Ungleichung \(\nu>\delta\) zu befriedigen.}. \emph{Bei Benutzung der Zerlegung} \Go{or-eq-220-12}{(12)} \emph{gehört der einzelne Primteiler \(\mathfrak{p}\) von \(p\) zur Funktion \(f_k^{(\mu)}(x)\), falls er vordem zur Funktion \(f_k(x)\) gehörte. Die charakteristischen Zahlen \(\gamma_1\), \(\gamma_2\), \(\ldots\), \(\gamma_{k-1}\), \(\gamma_{k+1}\), \(\ldots\), \(\gamma_{\lambda}\) von \(\mathfrak{p}\) haben für die Zerlegung} \Go{or-eq-220-12}{(12)} \emph{die gleichen Werte wie für die Zerlegung} \Go{or-eq-217-1}{(1)}, \emph{während die größte charakteristische Zahl \(\gamma_k\) von \(\mathfrak{p}\) und \(\mu\) abhängig ist und mit \(\mu\) unbegrenzt wächst.}

\Head{\SecKey{1.2-s15}\HeadMark{1.2-h222}{§ 15. Teilbarkeit von Ringzahlen durch Primidealpotenzen}§ 15. Teilbarkeit von Ringzahlen durch Primidealpotenzen.}
Es sei wieder \(\mathfrak{p}\) ein beliebiger Primidealteiler von \(p\) und \(\mathfrak{p}^{e}\) die höchste in \(p\) aufgehende Potenz von \(\mathfrak{p}\). Ist \(\varkappa\) eine beliebige rationale ganze positive Zahl, so gibt es sicher Funktionen \(G(x)\), die die beiden Bedingungen erfüllen:
\[\EqKey{or-eq-223-1}G(x)\not\equiv 0 \pmod{p},\quad G(\theta)\equiv 0 \pmod{\mathfrak{p}^{e\varkappa}}.\tag{1}\]
Ist nämlich \(f_i(x)\) der zu \(\mathfrak{p}\) gehörende Faktor der Zerlegung \Go{or-eq-208-1}{(1)} \Go{or-f-FR3-68}{S. 68}, so ist die primäre Funktion \(f_i^{(\mu)}(x)\), die also nicht kongruent \(0\mon{p}\) ist, durch die \(e(\mu-\varrho)^{\text{te}}\) Potenz von \(\mathfrak{p}\) teilbar; sie erfüllt somit, wenn man \(\mu\geqq\varkappa+\varrho\) wählt, die an \(G(x)\) gestellten Forderungen \Go{or-eq-223-1}{(1)}. Für das einzelne \(\varkappa\) wählen wir unter allen die Bedingungen \Go{or-eq-223-1}{(1)} erfüllenden Funktionen \NFolio{FR3}{74}eine solche von kleinstem Grade, der dann sicher \(\leqq n_i\) ist, unter \(n_i\) den Grad von \(f_i(x)\) und also von \(f_i^{(\mu)}(x)\) verstanden. Ist die ausgewählte Funktion \(G(x)\) nicht primär, so können wir sie durch eine die gleichen Bedingungen erfüllende primäre Funktion \(F(x)\) ersetzen. Da nämlich \(G(x)\not\equiv 0 \pmod{p}\) gilt, so kann man nach dem ersten Satze von \Sp{Schönemann}:
\[\EqKey{or-eq-223-2}G(x)\equiv F(x)\left(A+pH(x)\right) \pmod{p^{\varkappa}}\tag{2}\]
ansetzen, wo \(F(x)\) primär ist und der Grad von \(F(x)\) den von \(G(x)\) nicht übertrifft. Aus \Go{or-eq-223-1}{(1)} und \Go{or-eq-223-2}{(2)} folgt:
\[G(\theta)\equiv F(\theta)\left(A+pH(\theta)\right)\equiv 0 \pmod{\mathfrak{p}^{e\varkappa}}.\]
Da \(A\not\equiv 0 \pmod{p}\) ist, so ist auch \(A+pH(\theta)\not\equiv 0 \pmod{\mathfrak{p}}\). Also ist \(F(\theta)\) durch \(\mathfrak{p}^{e\varkappa}\) teilbar, so daß \(F(x)\) als Ersatz der zunächst gewählten Funktion \(G(x)\) dienen kann.

Die gewonnene Funktion schreiben wir genauer \(F_{\varkappa}(x)\) und nennen ihren Grad \(m_{\varkappa}\). Dann gilt für alle Grade \(m_{\varkappa}\) die Schranke:
\[\EqKey{or-eq-224-3}m_{\varkappa}\leqq n_i.\quad \varkappa=1, 2, 3, \ldots\tag{3}\]
Für zwei Indizes \(\varkappa\) und \(\varkappa'>\varkappa\) gilt \(m_{\varkappa}\leqq m_{\varkappa'}\). Wäre nämlich \(m_{\varkappa'}<m_{\varkappa}\), so würde \(F_{\varkappa'}(x)\) die Forderungen \Go{or-eq-223-1}{(1)} befriedigen und \(F_{\varkappa}(x)\) hätte nicht den Minimalgrad für den Index \(\varkappa\). Die \(m_1\), \(m_2\), \(m_3\), \(\ldots\) bilden also eine Reihe nicht abnehmender Zahlen. Da für alle die Schranke \Go{or-eq-224-3}{(3)} besteht, so ist folgender Satz einleuchtend: \emph{Es existiert ein bestimmter kleinster endlicher Index \(\varkappa_0\), von dem ab für alle weiteren Indizes \(\varkappa\) die Gleichheit der Grade \(m_{\varkappa}\) besteht:}
\[m_{\varkappa}=m_{\varkappa_0},\quad \varkappa\geqq\varkappa_0.\tag{4}\]

Für diese gesamten einander gleichen Grade besteht die Schranke \Go{or-eq-224-3}{(3)}. Wir fragen, ob dabei vielleicht das Gleichheitszeichen gültig ist:
\[m_{\varkappa}=m_{\varkappa_0}=n_i,\quad \varkappa\geqq\varkappa_0.\]
Um hierüber zu entscheiden, wählen wir zwei Indizes \(\varkappa\) und \(\mu\) in Übereinstimmung mit:
\[\EqKey{or-eq-225-5}\varkappa>\varkappa_0,\quad \mu\geqq\varkappa+\varrho,\tag{5}\]
so daß \(F_{\varkappa}(x)\) den Grad \(m_{\varkappa_0}\) hat und die beiden Ringzahlen \(F_{\varkappa}(\theta)\) und \(f_i^{(\mu)}(\theta)\) durch \(\mathfrak{p}^{e\varkappa}\) teilbar sind. Man dividiere sodann \(f_i^{(\mu)}(x)\) durch die primäre Funktion \(F_{\varkappa}(x)\), deren Grad \(\leqq n_i\) ist:
\[\EqKey{or-eq-225-6}f_i^{(\mu)}(x)=Q(x)F_{\varkappa}(x)+R(x).\tag{6}\]
Durch Eintragen von \(\theta\) für \(x\) in \Go{or-eq-225-6}{(6)} findet man, daß auch die Ringzahl \(R(\theta)\) durch \(\mathfrak{p}^{e\varkappa}\) teilbar ist. Da hiernach \(R(x)\) die zweite für \(G(x)\) aufgestellte Bedingung \Go{or-eq-223-1}{(1)} erfüllt, der Grad von \(R(x)\) aber \(<m_{\varkappa_0}\) ist, so kann die erste Bedingung \Go{or-eq-223-1}{(1)} nicht für \(R(x)\) erfüllt sein, d. h. man hat \(R(x)\equiv 0 \pmod{p}\). Entsprechend setzen wir:
\[\EqKey{or-eq-225-7}R(x)=p^{\sigma}R_1(x),\quad R_1(x)\not\equiv 0 \pmod{p},\tag{7}\]
wo \(\sigma\) eine positive ganze Zahl ist. Da \(R(\theta)\) durch \(\mathfrak{p}^{e\varkappa}\) teilbar ist und \(\mathfrak{p}^{e\sigma}\) die höchste in \(p^{\sigma}\) aufgehende Potenz von \(\mathfrak{p}\) ist, so ist die Ringzahl \(R_1(\theta)\) \NFolio{FR3}{75}durch \(\mathfrak{p}^{e(\varkappa-\sigma)}\) teilbar. Also ist, weil der Grad von \(R_1(x)\) kleiner als \(m_{\varkappa_0}\) ist, der Exponent \(e(\varkappa-\sigma)\) notwendig kleiner als \(e\varkappa_0\):
\[e(\varkappa-\sigma)<e\varkappa_0,\quad \sigma>\varkappa-\varkappa_0.\tag{8}\]
Wählt man demnach \(\varkappa\) so groß, daß \(\varkappa-\varkappa_0\geqq\delta+1\) und also \(\sigma>\delta+1\) gilt, so folgt aus \Go{or-eq-225-6}{(6)} und \Go{or-eq-225-7}{(7)}:
\[f_i^{(\mu)}(x)\equiv Q(x)F_{\varkappa}(x) \pmod{p^{\delta+1}}.\tag{9}\]
Nun ist aber \(f_i^{(\mu)}(x)\) irreduzibel \(\mkern-8mu\mon{p^{\delta+1}}\) (vgl. \Go{or-f-FR3-68}{S. 68} ff.), und weiter sind \(f_i^{(\mu)}(x)\) und \(F_{\varkappa}(x)\) primär. Mithin ist \(Q(x)\equiv 1 \pmod{p^{\delta+1}}\) und damit \(F_{\varkappa}(x)\) von gleichem Grade wie \(f_i^{(\mu)}(x)\): \emph{Die von \(\varkappa_0\) an vorliegenden Gradzahlen \(m_{\varkappa}\) sind alle einander gleich und gleich dem Grade \(n_i\) der zu \(\mathfrak{p}\) gehörenden irreduzibelen Funktion \(f_i(x)\).} Hiernach ist die Funktion \(Q(x)\) identisch gleich 1, so daß sich aus \Go{or-eq-225-6}{(6)} und \Go{or-eq-225-7}{(7)}:
\[f_i^{(\mu)}(x)=F_{\varkappa}(x)+p^{\sigma}R_1(x)\]
ergibt. Da \(\sigma>\varkappa-\varkappa_0\) ist, so folgt:
\[F_{\varkappa}(x)\equiv f_i^{(\mu)}(x) \pmod{p^{\varkappa-\varkappa_0}}.\tag{10}\]

Soll jetzt eine beliebige Ringzahl \(F(\theta)\) durch \(\mathfrak{p}^{e\varkappa}\) mit \(\varkappa>\varkappa_0\) teilbar sein, so wähle man wieder ein \(\mu\) entsprechend der Bedingung \Go{or-eq-225-5}{(5)}. Man dividiere die Funktion \(F(x)\), die einen Grad \(\geqq n_i\) hat, durch \(f_i^{(\mu)}(x)\) und erhält ein Ergebnis der Gestalt:
\[F(x)=Q(x)f_i^{(\mu)}(x)+R(x).\tag{11}\]
Genau wie oben schließt man, daß die Ringzahl \(R(\theta)\) durch \(\mathfrak{p}^{e\varkappa}\) teilbar ist, und daß die Kongruenz:
\[R(x)\equiv 0 \pmod{p^{\varkappa-\varkappa_0}}\]
besteht. Man hat daher folgendes wichtige Ergebnis: \emph{Soll die Ringzahl \(F(\theta)\) durch \(\mathfrak{p}^{e\varkappa}\) teilbar sein, wo \(\varkappa>\varkappa_0\) ist, so besteht die Funktionenkongruenz mit Doppelmodul}\Fn{Die Kongruenzen \(\operatorname{modd} p^{\varkappa-\varkappa_0}\), \(f_i^{(\mu)}(x)\) erklärt man genau wie die Funktionenkongruenzen in bezug auf den Doppelmodul \(p\), \(f(x)\). Wie \Go{or-f-FR3-41}{S. 41} beweist man, daß es \(\operatorname{modd} p^{\varkappa-\varkappa_0}\), \(f_i^{(\mu)}(x)\) im ganzen \(p^{n_i(\varkappa-\varkappa_0)}\) inkongruente Funktionen gibt, unter \(n_i\) wie bisher den Grad von \(f_i^{(\mu)}(x)\) verstanden.}:
\[F(x)\equiv 0 \quad \left(\operatorname{modd} p^{\varkappa-\varkappa_0}, f_i^{(\mu)}(x)\right),\tag{12}\]
\emph{und entsprechend folgt aus dem Bestehen der Kongruenz:}
\[F(\theta)\equiv G(\theta) \pmod{\mathfrak{p}^{e\varkappa}}\tag{13}\]
\emph{für zwei Ringzahlen \(F(\theta)\) und \(G(\theta)\) die Funktionenkongruenz:}
\[F(x)\equiv G(x) \quad \left(\operatorname{modd} p^{\varkappa-\varkappa_0}, f_i^{(\mu)}(x)\right).\tag{14}\]

\Head{\SecKey{1.2-s16}\HeadMark{1.2-h227}{§ 16. Zerlegung einer beliebigen Primzahl in Primideale}§ 16. Zerlegung einer beliebigen Primzahl in Primideale.}
Mit Hilfe seiner vorstehend entwickelten Sätze ist es \Sp{Öystein Ore} gelungen, das Problem der Zerlegung einer \emph{beliebigen} Primzahl \(p\) in Primideale des Körpers \(\mathfrak{K}\) allgemein zu behandeln.

\NFolio{FR3}{76}Die Anzahl \(\operatorname{modd} p^{\varkappa-\varkappa_0}\), \(f_i^{(\mu)}(x)\) inkongruenter Funktionen \(F(x)\) ist \(p^{n_i(\varkappa-\varkappa_0)}\). Da zwei bezüglich dieses Doppelmoduls inkongruente Funktionen \(F(x)\) und \(G(x)\) nach dem Schlußsatz von \Go{or-1.2-s15}{§ 15} sicher \(\mkern-8mu\mon{\mathfrak{p}^{e\varkappa}}\) inkongruente Ringzahlen \(F(\theta)\), \(G(\theta)\) liefern, so gibt es \(\mkern-8mu\mon{\mathfrak{p}^{e\varkappa}}\) mindestens \(p^{n_i(\varkappa-\varkappa_0)}\) inkongruente Ringzahlen. Bezeichnen wir aber den Grad des Primideals \(\mathfrak{p}\) mit \(g\) (\Go{or-f-FR3-28}{S. 28} ff. mit \(\lambda\) bezeichnet), so haben wir überhaupt nur:
\[N(\mathfrak{p}^{e\varkappa})=p^{eg\varkappa}\tag{1}\]
\(\mkern-8mu\mon{\mathfrak{p}^{e\varkappa}}\) inkongruente ganze Zahlen in \(\mathfrak{K}\). Es besteht demnach die Ungleichung:
\[\EqKey{or-eq-229-2}p^{n_i(\varkappa-\varkappa_0)}\leqq p^{eg\varkappa}.\tag{2}\]

Jede ganze Zahl \(\omega\) von \(\mathfrak{K}\) liefert, mit dem Index \(J\) multipliziert, als Produkt eine Ringzahl \(F(\theta)\) (vgl. \Go{or-f-FR3-69}{S. 69}):
\[\EqKey{or-eq-230-3}J\omega=F(\theta).\tag{3}\]
Man verstehe unter \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_N\) ein System \(\mkern-8mu\mon{\mathfrak{p}^{e\varkappa}}\) inkongruenter ganzer Zahlen von \(\mathfrak{K}\) und bilde aus ihnen nach \Go{or-eq-230-3}{(3)} die Ringzahlen \(F_1(\theta)\), \(F_2(\theta)\), \(\ldots\), \(F_N(\theta)\). Dann sind die \(N\) Funktionen:
\[\EqKey{or-eq-230-4}F_1(x), F_2(x), \ldots, F_N(x)\tag{4}\]
sicher inkongruent bezüglich des Doppelmoduls:
\[\EqKey{or-eq-230-5}\left(\operatorname{modd} p^{\iota+\varkappa}, f_i^{(\mu)}(x)\right),\quad \mu>\iota+\varkappa+\varrho\FnM{or2}.\tag{5}\]\FnT{or2}{Die Anzahl \(\iota\) hat die S. 69 gegebene Bedeutung.}
Würde nämlich für zwei unter den Funktionen \Go{or-eq-230-4}{(4)} die Kongruenz:
\[F_k(x)\equiv F_l(x) \quad \left(\operatorname{modd} p^{\iota+\varkappa}, f_i^{(\mu)}(x)\right)\]
gelten, so bestände eine Gleichung:
\[F_k(x)-F_l(x)=Q(x)f_i^{(\mu)}(x)+p^{\iota+\varkappa}R(x).\]
Die rechte Seite liefert für \(x=\theta\) eine durch \(\mathfrak{p}^{e(\iota+\varkappa)}\) teilbare Ringzahl, so daß sich:
\[J(\omega_k-\omega_l)=p^{\iota}j(\omega_k-\omega_l)\equiv 0 \pmod{\mathfrak{p}^{e(\iota+\varkappa)}}\]
ergeben würde. Nun ist \(\mathfrak{p}^{e\iota}\) als höchste Potenz von \(\mathfrak{p}\) in \(p^{\iota}\) enthalten, und \(j\) ist teilerfremd zu \(p\), also durch \(\mathfrak{p}\) nicht teilbar. Es würde sich demnach:
\[\omega_k\equiv\omega_l \pmod{\mathfrak{p}^{e\varkappa}}\]
ergeben, entgegen der Auswahl der \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_N\). Die \(N\) Funktionen \Go{or-eq-230-4}{(4)} sind somit bezüglich des Doppelmoduls \Go{or-eq-230-5}{(5)} inkongruent, und also ist \(N\) nicht größer als die Anzahl \(p^{n_i(\iota+\varkappa)}\) aller bezüglich dieses Doppelmoduls inkongruenter Funktionen:
\[\EqKey{or-eq-230-6}p^{eg\varkappa}\leqq p^{n_i(\iota+\varkappa)}.\tag{6}\]

Unter Zusammenfassung der Ungleichungen \Go{or-eq-229-2}{(2)} und \Go{or-eq-230-6}{(6)} finden wir:
\[n_i(\varkappa-\varkappa_0)\leqq eg\varkappa\leqq n_i(\varkappa+\iota)\]
und also nach Division durch \(\varkappa\):
\[\EqKey{or-eq-231-7}n_i\left(1-\frac{\varkappa_0}{\varkappa}\right)\leqq eg\leqq n_i\left(1+\frac{\iota}{\varkappa}\right).\tag{7}\] \NFolio{FR3}{77}Hier sind \(n_i\), \(e\), \(g\), \(\varkappa_0\) feste ganze Zahlen, während \(\varkappa\) eine beliebig groß wählbare ganze Zahl ist. Die beiden in \Go{or-eq-231-7}{(7)} eingeklammerten Werte können also durch hinreichend groß gewähltes \(\varkappa\) beliebig nahe an 1 herangebracht werden, wobei die untere und obere Schranke für \(eg\) sich der Zahl \(n_i\) beliebig annähern. Da \(eg\) ganzzahlig ist, so gelangen wir zu dem wichtigen Ergebnis:
\[\EqKey{or-eq-231-8}eg=n_i.\tag{8}\]
\emph{Für das einzelne in \(p\) aufgehende Primideal \(\mathfrak{p}\), das in der höchsten Potenz \(\mathfrak{p}^{e}\) in \(p\) als Teiler enthalten ist, gilt die Gleichung} \Go{or-eq-231-8}{(8)}, \emph{wenn \(g\) den Grad des Primideals bezeichnet und \(n_i\) der Grad des dem Primideal \(\mathfrak{p}\) zugeordneten irreduzibelen Faktors \(f_i(x)\) der Zerlegung} \Go{or-eq-217-1}{(1)} \Go{or-f-FR3-70}{S. 70} \emph{ist.}

Hieraus geht fast unmittelbar die folgende Tatsache hervor: \emph{Für jede der \(\lambda\) irreduzibelen Funktionen \(f_i(x)\) in der Zerlegung} \Go{or-eq-217-1}{(1)} \Go{or-f-FR3-70}{S. 70} \emph{gibt es nur einen einzigen zugehörigen Primidealteiler \(\mathfrak{p}_i\) der Primzahl \(p\).} Nach \Go{or-f-FR3-72}{S. 72} gibt es zum einzelnen Faktor \(f_i(x)\) mindestens ein Primideal \(\mathfrak{p}_i\) von \(p\). Wir stellen uns ein System von \(\lambda\) Primidealen \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\), \(\mathfrak{p}_{\lambda}\) für die \(\lambda\) irreduzibelen Funktionen \(f_1(x)\), \(f_2(x)\), \(\ldots\), \(f_{\lambda}(x)\) zusammen. Der Grad von \(\mathfrak{p}_i\) sei \(g_i\), und es gehe \(\mathfrak{p}_i^{e_i}\) als höchste Potenz von \(\mathfrak{p}_i\) in \(p\) auf, so daß die \(\lambda\) Gleichungen gelten:
\[e_ig_i=n_i,\quad i=1, 2, \ldots, \lambda.\tag{9}\]
Das Ideal:
\[\mathfrak{a}=\mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2}\cdots\mathfrak{p}_{\lambda}^{e_{\lambda}}\tag{10}\]
ist ein Teiler von \(p\). Aus:
\[N(\mathfrak{p}_i^{e_i})=p^{e_ig_i}=p^{n_i},\quad i=1, 2, \ldots, \lambda\]
folgt aber mit Benutzung von \Go{or-eq-217-2}{(2)} \Go{or-f-FR3-70}{S. 70}:
\[N(\mathfrak{a})=p^{n_1+n_2+\cdots+n_{\lambda}}=p^{n}=N(p).\]
Demnach ist \(\mathfrak{a}=[p]\), womit die Behauptung bewiesen ist.

Zugleich haben wir folgenden Hauptsatz gewonnen: \emph{Es sei die linke Seite \(f(x)\) der den algebraischen Zahlkörper \(n^{\text{ten}}\) Grades \(\mathfrak{K}\) erklärenden Gleichung} \(\mkern-8mu\mon{p^{\nu}}\) \emph{in die \(\lambda\) irreduzibelen primären Faktoren:}
\[\EqKey{or-eq-233-11}f(x)\equiv f_1(x)f_2(x)\cdots f_{\lambda}(x) \pmod{p^{\nu}}\tag{11}\]
\emph{zerfällbar, wo der Exponent \(\nu\geqq\delta+1\) gewählt ist und \(p^{\delta}\) die höchste in der Diskriminante \(D(f)\) aufgehende Potenz der Primzahl \(p\) ist. Dann hat die Primzahl \(p\) oder genauer das Hauptideal \([p]\) im Körper \(\mathfrak{K}\) entsprechend die Primidealzerlegung:}
\[[p]=\mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2}\cdots\mathfrak{p}_{\lambda}^{e_{\lambda}},\tag{12}\]
und es gelten die Gleichungen:
\[N(\mathfrak{p}_i^{e_i})=p^{e_ig_i},=p^{n_i},\quad i=1, 2, \ldots, \lambda\tag{13}\]
\emph{wo \(g_1\), \(g_2\), \(\ldots\), \(g_{\lambda}\) die Grade der Primideale \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\), \(\mathfrak{p}_{\lambda}\) sind und \(n_1\), \(n_2\), \(\ldots\), \(n_{\lambda}\) die Grade der irreduzibelen Funktionen \(f_1(x)\), \(f_2(x)\), \(\ldots\), \(f_{\lambda}(x)\) in \(x\) bedeuten.}

\NFolio{FR3}{78}\Head{\SecKey{1.2-s17}\HeadMark{1.2-h234}{§ 17. Ergänzung eines früheren Satzes}§ 17. Ergänzung eines früheren Satzes.}
Der \Go{or-f-FR3-75}{S. 75} aufgestellte Satz über Teilbarkeit von Ringzahlen durch Primidealpotenzen soll hier noch eine Ergänzung erfahren. Die charakteristische Zahl von \(\mathfrak{p}_i\) in bezug auf \(f_k(x)\) möge durch \(\gamma_{ik}\) bezeichnet werden. Dann gilt nach \Go{or-f-FR3-71}{S. 71}:
\[\gamma_{ik}\leqq e_i\varrho_{ik},\quad i\neq k,\tag{1}\]
während andererseits:
\[\EqKey{or-eq-235-2}f_k(\theta)\equiv 0 \pmod{\mathfrak{p}_k^{e_k(\nu-\varrho)}}\tag{2}\]
zutrifft, wo die Anzahlen \(\varrho_{ik}\) die \Go{or-f-FR3-64}{S. 64} angegebene Bedeutung haben und \(\varrho\) durch die Gleichung \Go{or-eq-199-17}{(17)} daselbst gegeben ist.

In dem \Go{or-f-FR3-75}{S. 75} angegebenen Satze über die Teilbarkeit einer Ringzahl \(F(\theta)\) mit \(F(x)\not\equiv 0 \pmod{p}\) durch eine Potenz \(\mathfrak{p}_i^{e_i\varkappa}\), deren Exponent ein Vielfaches von \(e_i\) ist, tritt noch eine Zahl \(\varkappa_0\) auf, die jetzt näher bestimmt werden soll. Wir verstehen zunächst unter \(G(x)\) eine beliebige Funktion mit einem Grade \(<n_i\) und fragen, wann \(G(\theta)\) durch \(\mathfrak{p}_i^{e_i\varkappa}\) teilbar sein kann. Indem wir den in \Go{or-eq-233-11}{(11)} \Go{or-f-FR3-77}{S. 77} vorliegenden Exponenten \(\nu\) der Bedingung:
\[\EqKey{or-eq-236-3}\nu\geqq\varkappa+\varrho\tag{3}\]
entsprechend gewählt denken, bilden wir die Ringzahl:
\[\EqKey{or-eq-236-4}f_1(\theta)\cdots f_{i-1}(\theta)G(\theta)f_{i+1}(\theta)\cdots f_{\lambda}(\theta),\tag{4}\]
wobei der Grad der entsprechenden Funktion in \(x\) sicher \(<n\) ist. Wegen des Faktors \(G(\theta)\) ist der Annahme nach diese Zahl durch \(\mathfrak{p}_i^{e_i\varkappa}\) teilbar. Da andererseits für jedes \(k\neq i\) die Zahl \(f_k(\theta)\) zufolge \Go{or-eq-235-2}{(2)} und \Go{or-eq-236-3}{(3)} durch \(\mathfrak{p}_k^{e_k\varkappa}\) teilbar ist, so erweist sich die Ringzahl \Go{or-eq-236-4}{(4)} teilbar durch \(p^{\varkappa}\), und also gilt nach \Go{or-eq-215-8}{(8)} \Go{or-f-FR3-70}{S. 70}:
\[\EqKey{or-eq-236-5}f_1(x)\cdots f_{i-1}(x)G(x)f_{i+1}(x)\cdots f_{\lambda}(x)\equiv 0 \pmod{p^{\varkappa-\iota}},\tag{5}\]
wenn \(p^{\iota}\) die höchste im Index \(J\) aufgehende Potenz der Primzahl \(p\) ist. Da der Grad der in \Go{or-eq-236-5}{(5)} links stehenden Funktion \(<n\) ist und alle \(f_k(x)\) primär sind, so ist diese Kongruenz nur möglich, wenn:
\[\EqKey{or-eq-236-6}G(x)\equiv 0 \pmod{p^{\varkappa-\iota}}\tag{6}\]
zutrifft, also alle Koeffizienten von \(G(x)\) durch \(p^{\varkappa-\iota}\) teilbar sind.

Soll nun die oben gedachte Ringzahl \(F(\theta)\) mit einer Funktion \(F(x)\not\equiv 0 \pmod{p}\) irgend eines Grades \(<n\) durch \(\mathfrak{p}_i^{e_i\varkappa}\) teilbar sein, so dividiere man \(F(x)\) durch die Funktion \(n_i^{\text{ten}}\) Grades \(f_i(x)\) und erhält:
\[F(x)=Q(x)f_i(x)+G(x)\]
mit einem Reste \(G(x)\) eines Grades \(<n_i\). Da zufolge \Go{or-eq-235-2}{(2)} und \Go{or-eq-236-3}{(3)} auch \(f_i(\theta)\) durch \(\mathfrak{p}_i^{e_i\varkappa}\) teilbar ist, so gilt dasselbe von \(G(\theta)\), und also folgt die Kongruenz \Go{or-eq-236-6}{(6)}. Alle Koeffizienten von \(G(x)\) sind demnach durch \(p^{\varkappa-\iota}\) teilbar, und man gelangt zu dem Satze: \emph{Soll die Ringzahl \(F(\theta)\) mit \(F(x)\not\equiv 0 \pmod{p}\) durch \(\mathfrak{p}_i^{e_i\varkappa}\) teilbar sein, so muß die Funktionenkongruenz:}
\[F(x)\equiv 0 \quad (\operatorname{modd} p^{\varkappa-\iota}, f_i(x)\Sic{34}\tag{7}\]
\emph{gültig sein.} Hiermit ist die Ergänzung des Satzes von \Go{or-f-FR3-75}{S. 75} gewonnen.

\selectlanguage{german}\frenchspacing
\UnitStart{1.3}{PART ONE, CHAPTER 3}{1.3. Differenten und Diskriminanten der Zahlkörper}
\Source{Braunschweig: Vieweg, 1928, pp.~79--120}
\PaperTitle{\NFolio{FR3}{79}Drittes Kapitel.\NL Differenten und Diskriminanten der Zahlkörper.}
\Head{\SecKey{1.3-s1}\HeadMark{1.3-h238}{§ 1. Gebrochene Ideale}§ 1. Gebrochene Ideale.}
Beim Beweise von grundlegenden Sätzen über Differenten macht man zweckmäßig von einem etwas allgemeiner gefaßten Idealbegriff Gebrauch. Die Verallgemeinerung besteht darin, daß man bei der Bildung der Ideale irgendwelche Zahlen des zugrunde liegenden Körpers \(n^{\text{ten}}\) Grades \(\mathfrak{K}\), also auch \emph{gebrochene} Zahlen zuläßt. \emph{Als ein Ideal \(\mathfrak{a}\) des Körpers \(\mathfrak{K}\) wird jedes nicht nur aus der Zahl \(0\) bestehende System von Zahlen aus \(\mathfrak{K}\) bezeichnet, welches folgende Eigenschaften hat:}

I. \emph{Mit den Zahlen \(\alpha\) und \(\beta\) gehört auch jede Zahl \((\lambda\alpha+\mu\beta)\) dem System an, wenn \(\lambda\) und \(\mu\) irgendwelche ganze Zahlen aus \(\mathfrak{K}\) sind.}

II. \emph{Man kann eine von \(0\) verschiedene ganze Zahl \(\gamma\) aus \(\mathfrak{K}\) von der Art angeben, daß das Produkt \(\gamma\alpha\) für jede Zahl \(\alpha\) aus \(\mathfrak{a}\) ganzzahlig ist.}

Besteht \(\mathfrak{a}\) nur aus ganzen Zahlen, so haben wir ein „ganzes Ideal“, also ein Ideal im bisherigen Sinne, bei dem die Eigenschaft II selbstverständlich ist. Treten in \(\mathfrak{a}\) auch gebrochene Zahlen auf, so haben wir ein „gebrochenes Ideal“.

Sind \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_m\) irgendwelche \(m\) Zahlen aus \(\mathfrak{K}\), die nicht alle verschwinden, so bildet das System aller Zahlen:
\[\EqKey{or-eq-243-1}\gamma_1\alpha_1+\gamma_2\alpha_2+\cdots+\gamma_m\alpha_m\tag{1}\]
mit irgendwelchen ganzen Zahlen \(\gamma_1\), \(\gamma_2\), \(\ldots\), \(\gamma_m\) aus \(\mathfrak{K}\) stets ein Ideal, das wir symbolisch durch \([\alpha_1,\penalty300  \alpha_2,\penalty300  \ldots,\penalty300  \alpha_m]\) bezeichnen. Es ist nämlich die Eigenschaft I am System der Zahlen \Go{or-eq-243-1}{(1)} offenbar erfüllt. Wegen der Eigenschaft II beachte man, daß es nach \Go{or-f-FR3-5}{S. 5} für jede der \(m\) Zahlen \(\alpha_i\) eine rationale ganze Zahl \(c_i\) von der Art gibt, daß \(c_i\alpha_i\) ganz ist. Ist \(c\) das kleinste gemeinschaftliche Vielfache der \(m\) Zahlen \(c_i\), so ist das Produkt von \(c\) mit jeder Zahl \Go{or-eq-243-1}{(1)} ganzzahlig.

Ist \(\gamma\) irgend eine ganze Zahl, die für unser Ideal \(\mathfrak{a}\) die Eigenschaft II erfüllt, so ist das mit \(\gamma\cdot\mathfrak{a}\) zu bezeichnende System aller Produkte von \(\gamma\) mit den Zahlen von \(\mathfrak{a}\) ein ganzes Ideal. Hat man in \(\beta_1\), \(\beta_2\), \(\cdots\) \(\beta_n\) eine Basis dieses Ideals \(\gamma\cdot\mathfrak{a}\), so ist zufolge der Bedeutung einer Basis (\Go{or-f-FR3-16}{S. 16}) von \(\gamma\cdot\mathfrak{a}\) jede Zahl des Ideals \(\mathfrak{a}\) in einer und nur einer Art mittels rationaler ganzer Zahlen \(e\) in der Gestalt:
\[e_1\frac{\beta_1}{\gamma}+e_2\frac{\beta_2}{\gamma}+\cdots+e_n\frac{\beta_n}{\gamma}\tag{2}\]
darstellbar, und andererseits gehört jeder solche Ausdruck dem Ideal \(\mathfrak{a}\) an. Wir haben demnach im System der \(n\) Zahlen \(\frac{\beta_1}{\gamma}\), \(\frac{\beta_2}{\gamma}\), \(\ldots\), \(\frac{\beta_n}{\gamma}\) eine „Basis“ des Ideals \(\mathfrak{a}\).

\NFolio{FR3}{80}Produkte von Idealen erklären wir genau wie \Go{or-f-FR3-17}{S. 17} bei den ganzen Idealen. Es ist also z. B. das Produkt der beiden Ideale:
\[[\alpha_1, \alpha_2, \ldots, \alpha_l],\quad [\alpha_1', \alpha_2', \cdots \alpha_m']\tag{3}\]
das durch:
\[[\alpha_1\alpha_1', \alpha_1\alpha_2', \ldots, \alpha_1\alpha_m', \alpha_2\alpha_1', \alpha_2\alpha_2', \ldots, \alpha_l\alpha_m']\tag{4}\]
erklärte Ideal. Für diese Produkte gelten wieder das kommutative und das assoziative Gesetz. Die Herstellung des ganzen Ideals \(\gamma.\mathfrak{a}\) läuft dann auf die Multiplikation von \(\mathfrak{a}\) mit dem Hauptideal \([\gamma]\) hinaus. Wir notieren unter Heranziehung eines Satzes von \Go{or-f-FR3-17}{S. 17} das Ergebnis: \emph{Ist \(\mathfrak{a}\) ein beliebiges Ideal, so können wir stets Ideale \(\mathfrak{c}\) und \(\mathfrak{b}\) der Art angeben, daß \(\mathfrak{a}\cdot\mathfrak{c}\) ein ganzes Ideal und \(\mathfrak{a}\cdot\mathfrak{b}\) ein ganzes Hauptideal ist.}

Die Gleichheit zweier Ideale kommt, wie bei den ganzen Idealen, darauf hinaus, daß jede Zahl des einen Ideals auch in dem anderen enthalten ist. Es besteht der Satz: \emph{Gilt zwischen drei Idealen \(\mathfrak{a}\), \(\mathfrak{i}\) und \(\mathfrak{j}\) die Gleichung \(\mathfrak{a}\cdot\mathfrak{i}=\mathfrak{a}\cdot\mathfrak{j}\), so ist auch \(\mathfrak{i}=\mathfrak{j}\).} Ist nämlich \(\mathfrak{a}'\) ein solches Ideal, daß \(\mathfrak{a}\cdot\mathfrak{a}'=[\alpha]\) ein Hauptideal ist, so folgt durch Multiplikation der Gleichung \(\mathfrak{a}\cdot\mathfrak{i}=\mathfrak{a}\cdot\mathfrak{j}\) mit \(\mathfrak{a}'\) weiter \(\alpha\cdot\mathfrak{i}=\alpha\cdot\mathfrak{j}\) und damit \(\mathfrak{i}=\mathfrak{j}\).

Unter dem Quotienten \(\frac{\mathfrak{a}}{\beta}\) eines Ideals \(\mathfrak{a}\) und einer von 0 verschiedenen Zahl \(\beta\) von \(\mathfrak{K}\) hat man das eindeutig bestimmte Ideal zu verstehen, dessen Zahlen durch Division aller Zahlen von \(\mathfrak{a}\) mit der Zahl \(\beta\) entstehen. \emph{Sind \(\mathfrak{a}\) und \(\mathfrak{b}\) beliebige Ideale, so gibt es stets ein und nur ein Ideal \(\mathfrak{c}\), das der Gleichung genügt:}
\[\EqKey{or-eq-247-5}\mathfrak{a}=\mathfrak{b}\cdot\mathfrak{c}.\tag{5}\]
Wählt man nämlich \(\mathfrak{b}'\) so, daß \(\mathfrak{b}\cdot\mathfrak{b}'=[\beta]\) ein Hauptideal wird, so genügt das Ideal \(\mathfrak{c}=\frac{\mathfrak{a}\cdot\mathfrak{b}'}{\beta}\) der Gleichung \Go{or-eq-247-5}{(5)}. Man hat:
\[\beta\cdot\mathfrak{c}=\mathfrak{a}\cdot\mathfrak{b}',\quad \beta\cdot\mathfrak{b}\cdot\mathfrak{c}=\mathfrak{a}\cdot(\mathfrak{b}\cdot\mathfrak{b}')=\beta\cdot\mathfrak{a},\]
woraus die Gleichung \Go{or-eq-247-5}{(5)} folgt. Würde aber auch das Ideal \(\mathfrak{c}'\) der Gleichung \Go{or-eq-247-5}{(5)} genügen, so wäre \(\mathfrak{b}\cdot\mathfrak{c}=\mathfrak{b}\cdot\mathfrak{c}'\), also \(\mathfrak{c}=\mathfrak{c}'\). Man nennt dieses eindeutig bestimmte Ideal \(\mathfrak{c}\) den „Quotienten“ \(\frac{\mathfrak{a}}{\mathfrak{b}}\) der beiden Ideale \(\mathfrak{a}\) und \(\mathfrak{b}\). Insbesondere gilt, wenn \(\mathfrak{a}\) ein beliebiges Ideal ist und \(\mathfrak{e}\) wie früher das Einheitsideal bedeutet, wegen \(\mathfrak{a}=\mathfrak{a}\cdot\mathfrak{e}\):
\[\frac{\mathfrak{a}}{\mathfrak{e}}=\mathfrak{a},\quad \frac{\mathfrak{a}}{\mathfrak{a}}=\mathfrak{e}.\tag{6}\]
Von den beiden Gleichungen:
\[\EqKey{or-eq-247-7}\frac{\mathfrak{a}}{\mathfrak{b}}=\frac{\mathfrak{a}'}{\mathfrak{b}'},\quad \mathfrak{a}\cdot\mathfrak{b}'=\mathfrak{a}'\cdot\mathfrak{b}\tag{7}\]
ist jede eine Folge der anderen. Nennen wir nämlich den durch die erste Gleichung gegebenen Idealquotienten \(\mathfrak{c}\), so gilt \(\mathfrak{a}=\mathfrak{b}\cdot\mathfrak{c}\), \(\mathfrak{b}'\cdot\mathfrak{c}=\mathfrak{a}'\) und also \((\mathfrak{a}\cdot\mathfrak{b}')\cdot\mathfrak{c}=(\mathfrak{a}'\cdot\mathfrak{b})\cdot\mathfrak{c}\). Auf Grund des vorletzten Satzes folgt die zweite Gleichung \Go{or-eq-247-7}{(7)}. Erklärt man andererseits \(\mathfrak{c}\) durch die Gleichung \NFolio{FR3}{81}\(\mathfrak{a}=\mathfrak{b}\cdot\mathfrak{c}\) und setzt in die zweite Gleichung \Go{or-eq-247-7}{(7)} für \(\mathfrak{a}\) das Produkt \(\mathfrak{b}\cdot\mathfrak{c}\) ein, so folgt \((\mathfrak{b}'\cdot\mathfrak{c})\cdot\mathfrak{b}=\mathfrak{a}'\cdot\mathfrak{b}\), so daß auch \(\mathfrak{a}'=\mathfrak{b}'\cdot\mathfrak{c}\) ist. Die beiden Gleichungen \(\mathfrak{a}=\mathfrak{b}\cdot\mathfrak{c}\), \(\mathfrak{a}'=\mathfrak{b}'\cdot\mathfrak{c}\) liefern dann die erste Gleichung \Go{or-eq-247-7}{(7)}.

Gelten die beiden Gleichungen:
\[\EqKey{or-eq-248-8}\frac{\mathfrak{a}_1}{\mathfrak{b}_1}=\frac{\mathfrak{a}_1'}{\mathfrak{b}_1'},\quad \frac{\mathfrak{a}_2}{\mathfrak{b}_2}=\frac{\mathfrak{a}_2'}{\mathfrak{b}_2'},\tag{8}\]
so kann man aus ihnen durch Multiplikation die Folge ziehen:
\[\EqKey{or-eq-248-9}\frac{\mathfrak{a}_1\cdot\mathfrak{a}_2}{\mathfrak{b}_1\cdot\mathfrak{b}_2}=\frac{\mathfrak{a}_1'\cdot\mathfrak{a}_2'}{\mathfrak{b}_1'\cdot\mathfrak{b}_2'}.\tag{9}\]
Aus \Go{or-eq-248-8}{(8)} folgert man nämlich \(\mathfrak{a}_1\cdot\mathfrak{b}_1'=\mathfrak{a}_1'\cdot\mathfrak{b}_1\), \(\mathfrak{a}_2\cdot\mathfrak{b}_2'=\mathfrak{a}_2'\cdot\mathfrak{b}_2\), woraus man durch Multiplikation nach dem kommutativen und dem assoziativen Gesetze \((\mathfrak{a}_1\cdot\mathfrak{a}_2)\cdot(\mathfrak{b}_1'\cdot\mathfrak{b}_2')=(\mathfrak{a}_1'\cdot\mathfrak{a}_2')\cdot(\mathfrak{b}_1\cdot\mathfrak{b}_2)\) und damit \Go{or-eq-248-9}{(9)} erhält. Für irgend drei Ideale \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) folgt aus \(\mathfrak{a}\cdot(\mathfrak{b}\cdot\mathfrak{c})=(\mathfrak{a}.\mathfrak{c})\cdot\mathfrak{b}\) die Gleichung:
\[\EqKey{or-eq-248-10}\frac{\mathfrak{a}\cdot\mathfrak{c}}{\mathfrak{b}\cdot\mathfrak{c}}=\frac{\mathfrak{a}}{\mathfrak{b}}.\tag{10}\]
Da man jedes Ideal als Quotienten eines ganzen Ideals und einer ganzen Zahl oder (was auf dasselbe hinausläuft) als Quotienten eines ganzen Ideals und eines ganzen Hauptideals darstellen kann, so folgt auf Grund von \Go{or-eq-248-10}{(10)} aus den Zerlegungssätzen der ganzen Ideale im ersten Kapitel der Satz: \emph{Man kann jedes Ideal als Quotienten zweier ganzer gegeneinander teilerfremder Ideale darstellen.} Diese Darstellung ist eindeutig bestimmt. Insbesondere läßt sich jedes gebrochene Hauptideal \([\omega]\) oder, wie man auch kurz sagt, jede gebrochene Zahl \(\omega\) aus \(\mathfrak{K}\)\Fn{Natürlich auch jede ganze Zahl \(\omega\).} als Quotient:
\[\omega=\frac{\mathfrak{a}}{\mathfrak{b}}\tag{11}\]
zweier teilerfremden Ideale \(\mathfrak{a}\) und \(\mathfrak{b}\) darstellen, die wir als „Zähler-“ bzw. „Nennerideal“ von \(\omega\) bezeichnen.

Man sagt, das Ideal \(\mathfrak{b}\) „gehe in dem Ideale \(\mathfrak{a}\) auf“ oder „\(\mathfrak{a}\) sei durch \(\mathfrak{b}\) teilbar“, wenn der Quotient \(\frac{\mathfrak{a}}{\mathfrak{b}}\) ein ganzes Ideal ist. Sind \(\mathfrak{a}\) und \(\mathfrak{b}\) ganz, so ergibt sich der frühere Teilbarkeitsbegriff wieder. Ist das Hauptideal \([\omega]\) durch ein Ideal \(\mathfrak{a}\) teilbar, so besteht eine Gleichung \([\omega]=\mathfrak{a}\cdot\mathfrak{c}\) mit ganzem Ideal \(\mathfrak{c}\). Da alle Zahlen von \(\mathfrak{a}\cdot\mathfrak{c}\) in \(\mathfrak{a}\) enthalten sind, so findet sich auch \(\omega\) in \(\mathfrak{a}\). Ist andererseits die Körperzahl \(\omega\) in einem Ideal \(\mathfrak{a}\) enthalten, und ist \(\gamma\) eine solche ganze Zahl von \(\mathfrak{K}\), daß \(\gamma\cdot\mathfrak{a}\) ein ganzes Ideal ist, so ist auch \(\gamma\omega\) eine ganze im Ideal \(\gamma\cdot\mathfrak{a}\) auftretende Zahl. Nach \Go{or-f-FR3-18}{S. 18} besteht also eine Gleichung \(\gamma\cdot[\omega]=\gamma\cdot\mathfrak{a}\cdot\mathfrak{c}\) mit ganzem \(\mathfrak{c}\). Da hieraus \([\omega]=\mathfrak{a}\cdot\mathfrak{c}\) folgt, so ist \([\omega]\) durch \(\mathfrak{a}\) teilbar. \emph{Die Körperzahl \(\omega\) kommt dann und nur dann im Ideal \(\mathfrak{a}\) vor, wenn das Hauptideal \([\omega]\) durch \(\mathfrak{a}\) teilbar ist.} Allgemein gilt wieder der Satz, \emph{daß \(\mathfrak{a}\) dann und nur dann durch \(\mathfrak{b}\) teilbar ist, wenn alle Zahlen von \(\mathfrak{a}\) in \(\mathfrak{b}\) enthalten sind.} Hiernach kommt die Zahl 1 stets und nur in einem solchen Ideale \NFolio{FR3}{82}vor, das einer Gleichung \(\mathfrak{e}=\mathfrak{a}\cdot\mathfrak{c}\) mit ganzem Ideale \(\mathfrak{c}\) genügt, d. h. in einem Ideale \(\mathfrak{a}=\frac{\mathfrak{e}}{\mathfrak{c}}\), das man als „das Reziproke eines ganzen Ideals“ bezeichnet.

Der reziproke Wert einer ganzen Zahl \(\eta\) sei im Reziproken des ganzen Ideals \(\mathfrak{c}\) enthalten. Dann gibt es ein ganzes Ideal \(\mathfrak{g}\) von der Art, daß:
\[\left[\frac{1}{\eta}\right]=\frac{\mathfrak{e}}{\mathfrak{c}}\cdot\mathfrak{g}=\frac{\mathfrak{g}}{\mathfrak{c}}\]
ist. Durch Multiplikation mit \(\eta\) folgt:
\[\EqKey{or-eq-250-12}\mathfrak{e}=\eta\cdot\frac{\mathfrak{g}}{\mathfrak{c}}=\frac{\eta\cdot\mathfrak{g}}{\mathfrak{c}},\quad \mathfrak{c}=\eta\cdot\mathfrak{g}=[\eta]\cdot\mathfrak{g}.\tag{12}\]
\emph{Ist der reziproke Wert der ganzen Zahl \(\eta\) im Reziproken des ganzen Ideals \(\mathfrak{c}\) enthalten, so ist \(\mathfrak{c}\) durch das Hauptideal \([\eta]\) teilbar.}

Um die „Norm“ eines beliebigen Ideals \(\mathfrak{a}\) von \(\mathfrak{K}\) zu erklären, stellen wir \(\mathfrak{a}\) als Quotienten zweier ganzer Ideale \(\mathfrak{b}\) und \(\mathfrak{c}\) dar, für die wir die Normen \Go{or-f-FR3-24}{S. 24} ff. definiert haben, und bestimmen, daß:
\[N(\mathfrak{a})=\frac{N(\mathfrak{b})}{N(\mathfrak{c})},\quad \left(\mathfrak{a}=\frac{\mathfrak{b}}{\mathfrak{c}}\right)\tag{13}\]
sein soll. Man wird dabei zweckmäßig \(\mathfrak{b}\) und \(\mathfrak{c}\) als teilerfremde Ideale annehmen. Ist ein zweites Ideal \(\mathfrak{a}'\) der Quotient der ganzen Ideale \(\mathfrak{b}'\) und \(\mathfrak{c}'\), so folgt:
\[N(\mathfrak{a}\cdot\mathfrak{a}')=N\left(\frac{\mathfrak{b}\cdot\mathfrak{b}'}{\mathfrak{c}\cdot\mathfrak{c}'}\right)=\frac{N(\mathfrak{b}\cdot\mathfrak{b}')}{N(\mathfrak{c}\cdot\mathfrak{c}')}=\frac{N(\mathfrak{b})\cdot N(\mathfrak{b}')}{N(\mathfrak{c})\cdot N(\mathfrak{c}')},\]
woraus sich auch für die gebrochenen Ideale die Regel:
\[N(\mathfrak{a}\cdot\mathfrak{a}')=N(\mathfrak{a}).N(\mathfrak{a}')\tag{14}\]
ergibt.

Es sei wieder für ein beliebiges Ideal \(\mathfrak{a}\) die ganze Zahl \(\gamma\) so gewählt, daß \(\gamma\cdot\mathfrak{a}=\mathfrak{b}\) ein ganzes Ideal ist. Haben wir dann in \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_n\) eine Basis von \(\mathfrak{b}\), so bilden die Zahlen:
\[\alpha_1=\frac{\beta_1}{\gamma},\quad \alpha_2=\frac{\beta_2}{\gamma},\quad \ldots,\quad \alpha_n=\frac{\beta_n}{\gamma}\]
eine Basis von \(\mathfrak{a}\). Die Gleichung für die Diskriminanten:
\[\left(N(\gamma)\right)^{2}\cdot D(\alpha_1, \alpha_2, \ldots, \alpha_n)=D(\beta_1, \beta_2, \ldots, \beta_n),\tag{15}\]
die aus ihren Determinanten (vgl. \Go{or-f-FR3-9}{S. 9}) unmittelbar folgt, liefert bei Benutzung von \(N(\gamma)\cdot N(\mathfrak{a})=N(\mathfrak{b})\) die Beziehung:
\[\EqKey{or-eq-252-16}\left(N(\mathfrak{b})\right)^{2}\cdot D(\alpha_1, \alpha_2, \ldots, \alpha_n)=\left(N(\mathfrak{a})\right)^{2}\cdot D(\beta_1, \beta_2, \ldots, \beta_n).\tag{16}\]
Nach der in \Go{or-eq-83-1}{(1)} \Go{or-f-FR3-24}{S. 24} gegebenen Erklärung der Norm eines ganzen Ideals ist aber:
\[\EqKey{or-eq-252-17}\left(N(\mathfrak{b})\right)^{2}\cdot\mathbf{D}=D(\beta_1, \beta_2, \ldots, \beta_n),\tag{17}\] \NFolio{FR3}{83}wo \(\mathbf{D}\) die Grundzahl von \(\mathfrak{K}\) ist. Aus \Go{or-eq-252-16}{(16)} und \Go{or-eq-252-17}{(17)} ergibt sich der Satz: \emph{Die Norm eines beliebigen Ideals \(\mathfrak{a}\) von \(\mathfrak{K}\) berechnet sich aus einer Basis \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) von \(\mathfrak{a}\) und der Grundzahl \(\mathbf{D}\) des Körpers in der Gestalt:}
\[N(\mathfrak{a})=\frac{\sqrt{|D(\alpha_1, \alpha_2, \ldots, \alpha_n)|}}{\sqrt{|\mathbf{D}|}}.\tag{18}\]

\Head{\SecKey{1.3-s2}\HeadMark{1.3-h253}{§ 2. Differente des Zahlkörpers K}§ 2. Differente des Zahlkörpers \(\mathfrak{K}\).}
Für ein beliebiges Ideal \(\mathfrak{a}\) von \(\mathfrak{K}\) sei wie soeben in \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) eine Basis vorgelegt. Ist \(\gamma\) irgend eine Zahl aus \(\mathfrak{K}\), so haben die Spuren der \(n\) Zahlen \(\gamma\alpha_1\), \(\gamma\alpha_2\), \(\ldots\), \(\gamma\alpha_n\):
\[\EqKey{or-eq-254-1}S(\gamma\alpha_k)=\gamma\alpha_k+\gamma'\alpha_k'+\gamma''\alpha_k''+\cdots+\gamma^{(n-1)}\alpha_k^{(n-1)}=c_k\FnM{or3},\tag{1}\]\FnT{or3}{Zur Unterscheidung der konjugierten Zahlen benutzen wir obere Indizes.}
rationale Zahlwerte \(c_1\), \(c_2\), \(\ldots\), \(c_n\). Löst man diese \(n\) Gleichungen der nichtverschwindenden Determinante \(|\alpha_k^{(i)}|\) nach \(\gamma\) auf, so ergibt sich:
\[\EqKey{or-eq-254-2}\gamma=\frac{c_1A_1+c_2A_2+\cdots+c_nA_n}{|\alpha_k^{(i)}|},\tag{2}\]
wo die \(A_1\), \(A_2\), \(\ldots\), \(A_n\) die zu den Elementen der ersten Spalte der Determinante \(|\alpha_k^{(i)}|\) gehörenden Minoren sind. Die \(n\) Quotienten:
\[\EqKey{or-eq-254-3}\frac{A_1}{|\alpha_k^{(i)}|},\quad \frac{A_2}{|\alpha_k^{(i)}|},\quad \ldots,\quad \frac{A_n}{|\alpha_k^{(i)}|}\tag{3}\]
sind Zahlen des Körpers \(\mathfrak{K}\) (vgl. \GoV{I}{or-f-FR1-373}{I, 373} ff.), die mit der Basis \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) fest gegeben sind. Man kann demnach eine von 0 verschiedene ganze Zahl \(\eta\) aus \(\mathfrak{K}\) derart auswählen, daß die Zahlen \Go{or-eq-254-3}{(3)} mit \(\eta\) multipliziert lauter ganzzahlige Produkte liefern. Sind in \Go{or-eq-254-2}{(2)} die Koeffizienten \(c_1\), \(c_2\), \(\ldots\), \(c_n\) rationale ganze Zahlen, so fällt auch \(\eta\gamma\) ganzzahlig aus.

Wir fordern jetzt von der Zahl \(\gamma\), daß die Spur \(S(\gamma\alpha)\) für jede Zahl \(\alpha\) aus \(\mathfrak{a}\) ganzzahlig werde. Da die \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) eine Basis von \(\mathfrak{a}\) bilden, so ist hierfür hinreichend und notwendig, daß die \(n\) Spuren \(S(\gamma\alpha_k)=c_k\) ganzzahlig ausfallen. Die jetzt noch zugelassenen \(\gamma\) liefern also mit \(\eta\) multipliziert ganzzahlige Produkte \(\eta\gamma\). Es besteht der Satz: \emph{Die gesamten Zahlen \(\gamma\), die für alle Zahlen \(\alpha\) aus \(\mathfrak{a}\) ganzzahlige Spuren \(S(\gamma\alpha)\) liefern, bilden ein von \(\mathfrak{a}\) abhängendes Ideal, das mit \(\mathfrak{i}_{\mathfrak{a}}\) bezeichnet werden möge.} Sind nämlich \(\gamma_1\) und \(\gamma_2\) irgend zwei dieser Zahlen, so gilt:
\[S\left((\lambda\gamma_1+\mu\gamma_2)\alpha\right)=S\left(\gamma_1(\lambda\alpha)\right)+S\left(\gamma_2(\mu\alpha)\right).\]
Da \(\lambda\alpha\) und \(\mu\alpha\) in \(\mathfrak{a}\) enthalten sind, so sind die beiden Spuren rechts und also ihre Summe ganzzahlig. Überdies sind, wie schon bemerkt, alle \(\eta\gamma\) ganzzahlig.

Insbesondere ist das zum Einheitsideal \(\mathfrak{e}\) gehörende Ideal \(\mathfrak{i}_{\mathfrak{e}}\) der Inbegriff aller derjenigen Zahlen \(\delta\) aus \(\mathfrak{K}\), deren einzelne für jede ganze Zahl \(\varepsilon\) aus \(\mathfrak{K}\) eine ganzzahlige Spur \(S(\delta\varepsilon)\) liefert. Von grundlegender \NFolio{FR3}{84}Bedeutung ist nun die Tatsache, daß für irgend ein Ideal \(\mathfrak{a}\) von \(\mathfrak{K}\) das Produkt \(\mathfrak{a}\cdot\mathfrak{i}_{\mathfrak{a}}\) von \(\mathfrak{a}\) unabhängig und also gleich \(\mathfrak{e}\cdot\mathfrak{i}_{\mathfrak{e}}=\mathfrak{i}_{\mathfrak{e}}\) ist. Wir zeigen zunächst, daß das Produkt einer beliebigen Zahl \(\gamma\) aus \(\mathfrak{i}_{\mathfrak{a}}\) und irgend einer Zahl aus \(\mathfrak{a}\) in \(\mathfrak{i}_{\mathfrak{e}}\) enthalten ist. Es reicht hin, zu beweisen, daß die \(n\) Zahlen \(\gamma\alpha_1\), \(\gamma\alpha_2\) \(\cdots\), \(\gamma\alpha_n\) sich in \(\mathfrak{i}_{\mathfrak{e}}\) finden. Ist aber \(\varepsilon\) irgend eine ganze Zahl aus \(\mathfrak{K}\), so sind auch die \(n\) Zahlen \(\alpha_k\varepsilon\) in \(\mathfrak{a}\) enthalten, so daß die Spuren \(S\left(\gamma(\alpha_k\varepsilon)\right)=S\left((\gamma\alpha_k)\varepsilon\right)\) alle ganz sind. Bei der letzten Schreibweise dieser Spuren besagt dies, daß die \(n\) Zahlen \(\gamma\alpha_k\) in \(\mathfrak{i}_{\mathfrak{e}}\) enthalten sind, was zu zeigen war. Andererseits ist zu zeigen, daß jede Zahl \(\delta\) aus \(\mathfrak{i}_{\mathfrak{e}}\) in \(\mathfrak{a}\cdot\mathfrak{i}_{\mathfrak{a}}\) enthalten ist. Wir verstehen unter \(\eta_1\), \(\eta_2\), \(\ldots\), \(\eta_n\) eine Basis des zu \(\mathfrak{a}\) reziproken Ideals \(\frac{\mathfrak{e}}{\mathfrak{a}}\). Dann sind für irgend eine Zahl \(\alpha\) aus \(\mathfrak{a}\) die \(n\) Produkte \(\alpha\eta_1\), \(\alpha\eta_2\), \(\ldots\), \(\alpha\eta_n\) ganz, so daß für jedes \(\delta\) aus \(\mathfrak{i}_{\mathfrak{e}}\) die Spuren \(S\left(\delta(\alpha\eta_k)\right)=S\left((\delta\eta_k)\alpha\right)\) ganz sind. Also gehören die Produkte \(\delta\eta_k\) und damit die Produkte von \(\delta\) mit allen Zahlen von \(\frac{\mathfrak{e}}{\mathfrak{a}}\) dem Ideale \(\mathfrak{i}_{\mathfrak{a}}\) an. Hieraus folgt, daß \(\delta\), d. h. jede Zahl von \(\mathfrak{i}_{\mathfrak{e}}\), in \(\mathfrak{a}\cdot\mathfrak{i}_{\mathfrak{a}}\) enthalten ist. Es ist also wirklich \(\mathfrak{a}\cdot\mathfrak{i}_{\mathfrak{a}}=\mathfrak{i}_{\mathfrak{e}}\). Man beachte noch, daß im Ideal \(\mathfrak{i}_{\mathfrak{e}}\) die Zahl 1 enthalten ist. Dieses allein von \(\mathfrak{K}\) abhängende Ideal \(\mathfrak{i}_{\mathfrak{e}}\) ist also nach \Go{or-f-FR3-81}{S. 81} ff. das Reziproke eines \emph{ganzen} Ideals \(\mathfrak{d}\), das gleichfalls von \(\mathfrak{K}\) allein abhängt und nach \Sp{Dedekind} als das „Grundideal“, nach \Sp{Hilbert} als die „Differente“ des Körpers bezeichnet wird:
\[\EqKey{or-eq-256-4}\mathfrak{i}_{\mathfrak{e}}=\frac{\mathfrak{e}}{\mathfrak{d}}.\tag{4}\]
Wir notieren den Satz: \emph{Das Produkt eines beliebigen Ideals \(\mathfrak{a}\) und des zugehörigen Ideals \(\mathfrak{i}_{\mathfrak{a}}\) ist unabhängig von \(\mathfrak{a}\), und zwar gilt die Gleichung:}
\[\mathfrak{a}.\mathfrak{i}_{\mathfrak{a}}=\mathfrak{i}_{\mathfrak{e}},\tag{5}\]
\emph{so daß man für \(\mathfrak{i}_{\mathfrak{a}}\) die Darstellung:}
\[\EqKey{or-eq-256-6}\mathfrak{i}_{\mathfrak{a}}=\frac{\mathfrak{e}}{\mathfrak{a}\cdot\mathfrak{d}}\tag{6}\]
\emph{gewinnt, unter \(\mathfrak{d}\) die Differente des Körpers \(\mathfrak{K}\) verstanden.}

Wir erklären jetzt \(n\) Zahlen \(\gamma_1\), \(\gamma_2\), \(\ldots\), \(\gamma_n\), indem wir für die einzelne \(\gamma_i\) von ihnen die \(n\) Gleichungen vorschreiben:
\[\EqKey{or-eq-257-7}\begin{gathered} \gamma_i\alpha_k+\gamma_i'\alpha_k'+\cdots+\gamma_i^{(n-1)}\alpha_k^{(n-1)}=e_{ik},\\ e_{ii}=1,\quad e_{ik}=0,\quad k\neq i. \end{gathered}\tag{7}\]
Die Zahl \(\gamma_i\) gehört, wie aus ihrer Gestalt als Determinantenquotient\Fn{Es handelt sich einfach um die \(n\) unter \Go{or-eq-254-3}{(3)} angegebenen Determinantenquotienten.} hervorgeht, nach den Sätzen über symmetrische Funktionen von \((n-1)\) Wurzeln einer Gleichung \(n^{\text{ten}}\) Grades oder auch nach den Sätzen von \GoV{I}{or-f-FR1-378}{I, 378} ff. dem Körper \(\mathfrak{K}\) an. Weiter sind zufolge \Go{or-eq-257-7}{(7)} die \(n\) Zahlen \(\gamma_i\) im Ideal \(\mathfrak{i}_{\mathfrak{a}}\) enthalten. Nun mögen zu einer beliebigen Zahl \(\gamma\) aus \(\mathfrak{i}_{\mathfrak{a}}\) vermöge \Go{or-eq-254-1}{(1)} die rationalen ganzen Zahlen \(c_1\), \(c_2\), \(\ldots\), \(c_n\) gehören. Dann ist einfach:
\[\gamma=c_1\gamma_1+c_2\gamma_2+\cdots+c_n\gamma_n\tag{8}\] \NFolio{FR3}{85}eine Darstellung von \(\gamma\), die wir schon unter \Go{or-eq-254-2}{(2)} herstellten. Damit ist folgender Satz bewiesen: \emph{Bilden die \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) eine Basis von \(\mathfrak{a}\), so liefern die aus den \(n\) Gleichungssystemen} \Go{or-eq-257-7}{(7)} \emph{zu berechnenden Zahlen \(\gamma_1\), \(\gamma_2\), \(\ldots\), \(\gamma_n\) eine Basis des zugehörigen Ideals \(\mathfrak{i}_{\mathfrak{a}}\).}

Löst man die \(n\) Systeme \Go{or-eq-257-7}{(7)} nach allen \(n\) Systemen von konjugierten Zahlen \(\gamma_i\), \(\gamma_i'\), \(\ldots\), \(\gamma_i^{(n-1)}\) auf und wendet die Regel \GoV{I}{or-eq-216-3}{(3)} in \GoV{I}{or-f-FR1-66}{I, 66} an, so folgt, wenn man die Gleichung \Go{or-eq-252-17}{(17)} \Go{or-f-FR3-82}{S. 82} hinzunimmt, für die Diskriminante der eben gewonnenen Basis:
\[\EqKey{or-eq-258-9}|D(\gamma_1, \gamma_2, \ldots, \gamma_n)\Sic{35}=\frac{1}{|D(\alpha_1, \alpha_2, \ldots, \alpha_n)|}=\frac{1}{|\mathbf{D}|\left(N(\mathfrak{a})\right)^{2}}.\tag{9}\]
Andererseits folgt bei Anwendung der Regel \Go{or-eq-252-17}{(17)} \Go{or-f-FR3-82}{S. 82} auf das Ideal \(\mathfrak{i}_{\mathfrak{a}}\) mit Benutzung von \Go{or-eq-256-6}{(6)}:
\[\EqKey{or-eq-258-10}|D(\gamma_1, \gamma_2, \ldots, \gamma_n)|=|\mathbf{D}|\left(N(\mathfrak{i}_{\mathfrak{a}})\right)^{2}=\frac{|\mathbf{D}|}{\left(N(\mathfrak{a})N(\mathfrak{d})\right)^{2}}.\tag{10}\]
Der Vergleich der Formeln \Go{or-eq-258-9}{(9)} und \Go{or-eq-258-10}{(10)} liefert den Satz: \emph{Die Norm der Körperdifferente \(\mathfrak{d}\) ist gleich dem Absolutwerte der Grundzahl \(\mathbf{D}\):}
\[\EqKey{or-eq-258-11}N(\mathfrak{d})=|\mathbf{D}|.\tag{11}\]

\Head{\SecKey{1.3-s3}\HeadMark{1.3-h259}{§ 3. Zahldifferenten und Körperdifferente}§ 3. Zahldifferenten und Körperdifferente.}
Es sei \(\theta\) eine primitive ganze Zahl von \(\mathfrak{K}\), die der ganzzahligen Gleichung:
\[f(x)=a_0x^{n}+a_1x^{n-1}+\cdots+a_n=0\tag{1}\]
genügt\Fn{Der höchste Koeffizient ist zur Vereinfachung weiterer Formeln mit \(a_0\) bezeichnet, sei aber gleich 1.}. Die Differente der Zahl \(\theta\) ist nach \Go{or-eq-34-7}{(7)} \Go{or-f-FR3-8}{S. 8} durch:
\[\EqKey{or-eq-260-2}d(\theta)=f'(\theta)\tag{2}\]
gegeben; sie gehört dem durch \(\theta\) festgelegten Zahlringe \(\mathfrak{O}\) an (vgl. \Go{or-f-FR3-53}{S. 53}). Wir wollen jetzt allgemein mit \(\eta\) die Zahlen des Ideals \(\mathfrak{i}_{\mathfrak{e}}\) bezeichnen. Man kann auch sagen, die Zahlen \(\eta\) sollen diejenigen Körperzahlen sein, für die die Produkte \(\eta\cdot\mathfrak{d}\) ganze Ideale sind. Ist nämlich \(\eta\cdot\mathfrak{d}=\mathfrak{g}\) ein ganzes Ideal, so gilt:
\[[\eta]\cdot\mathfrak{d}=\mathfrak{i}_{\mathfrak{e}}\cdot\mathfrak{d}\cdot\mathfrak{g},\]
da \(\mathfrak{i}_{\mathfrak{e}}\cdot\mathfrak{d}=\mathfrak{e}\) ist. Mithin folgt \(\eta=\mathfrak{i}_{\mathfrak{e}}\cdot\mathfrak{g}\), so daß \(\eta\) in \(\mathfrak{i}_{\mathfrak{e}}\) enthalten ist. Ist andererseits \(\eta\) in \(\mathfrak{i}_{\mathfrak{e}}\) enthalten, so ist das Produkt \(\eta\cdot\mathfrak{d}\) ganz, da \(\mathfrak{i}_{\mathfrak{e}}\cdot\mathfrak{d}=\mathfrak{e}\) gilt.

Es besteht nun der wichtige Satz: \emph{Jede Körperzahl \(\eta\), für welche \(\eta\cdot\mathfrak{d}\) ganz ist, liefert, mit der Zahldifferente \(d(\theta)\) multipliziert, als Produkt eine Ringzahl:}
\[\EqKey{or-eq-261-3}\eta\cdot d(\theta)=F(\theta).\tag{3}\]
Zum Beweise bilden wir die ganze Funktion \((n-1)^{\text{ten}}\) Grades:
\[\EqKey{or-eq-261-4}F(x)=\eta\frac{f(x)}{x-\theta}+\eta'\frac{f(x)}{x-\theta'}+\cdots+\eta^{(n-1)}\frac{f(x)}{x-\theta^{(n-1)}},\tag{4}\] \NFolio{FR3}{86}die in geordneter Gestalt jedenfalls rationale Koeffizienten hat. Nun gilt aber:
\[\frac{f(x)}{x-\theta}=\frac{f(x)-f(\theta)}{x-\theta}=\sum_{i=1}^{n}a_{i-1}(x^{n-i}+x^{n-i-1}\theta+\cdots+\theta^{n-i}),\]
wo man der Reihe nach für \(\theta\) alle \(n\) konjugierten Zahlen \(\theta\), \(\theta'\), \(\ldots\), \(\theta^{(n-1)}\) schreiben wolle. Bei Eintragung in \Go{or-eq-261-4}{(4)} und Umordnung der Summationsfolge findet man weiter für \(F(x)\):
\[F(x)=\sum_{i=1}^{n}a_{i-1}\left(x^{n-i}S(\eta)+x^{n-i-1}S(\eta\theta)+\cdots+S(\eta\theta^{n-i})\right).\tag{5}\]
Nun gehört \(\eta\) dem Ideal \(\mathfrak{i}_{\mathfrak{e}}\) an. Alle hier auftretenden Spuren sind also rationale \Sp{ganze} Zahlen, da die Potenzen von \(\theta\) ganze Zahlen sind. Also hat \(F(x)\) in geordneter Gestalt durchweg ganzzahlige Koeffizienten. Setzt man endlich \(x=\theta\) in \Go{or-eq-261-4}{(4)} ein, so folgt wegen \Go{or-eq-260-2}{(2)} die zu beweisende Gleichung \Go{or-eq-261-3}{(3)}.

Da \(\eta\) hierbei eine beliebige Zahl aus \(\mathfrak{i}_{\mathfrak{e}}\) sein darf, so besteht das Ideal \(d(\theta)\cdot\mathfrak{i}_{\mathfrak{e}}\) durchweg aus Ringzahlen. Dieses mit dem Ringe \(\mathfrak{O}\) eindeutig bestimmte und in ihm enthaltene Ideal trägt den Namen „Führer“ des Ringes \(\mathfrak{O}\) und wird mit \(\mathfrak{f}\) bezeichnet. Mit Benutzung von \Go{or-eq-256-4}{(4)}, \Go{or-f-FR3-84}{S. 84} findet man den Satz: \emph{Die Differente \(d(\theta)\) der ganzen Zahl \(\theta\) ist darstellbar als Produkt der Körperdifferente \(\mathfrak{d}\) und des Führers \(\mathfrak{f}\) des Zahlringes \(\mathfrak{O}\):}
\[\EqKey{or-eq-262-6}d(\theta)=f'(\theta)=\mathfrak{d}\cdot\mathfrak{f}.\tag{6}\]

Für beliebige Ringzahl:
\[G(\theta)=c_0+c_1\theta+c_2\theta^{2}+\cdots+c_{n-1}\theta^{n-1}\tag{7}\]
gilt die Gleichung:
\[S\left(\frac{G(\theta)}{f'(\theta)}\right)=c_{n-1},\tag{8}\]
so daß diese Spur ganzzahlig ist. Aus den Gleichungen \GoV{I}{or-eq-113-10}{(10)} und \GoV{I}{or-xq-33-11}{(11)} in \GoV{I}{or-f-FR1-33}{I, 33} folgt nämlich, daß die Summe:
\[\frac{\theta^{k}}{f'(\theta)}+\frac{\theta'^{k}}{f'(\theta')}+\cdots+\frac{\theta^{(n-1)k}}{f'(\theta^{(n-1)})}\]
den Wert 0 oder 1 hat, je nachdem \(k\) eine der Zahlen 0, 1, 2, \(\ldots\), \(n-2\) ist oder gleich \((n-1)\) genommen wird. Es ist jetzt möglich, den folgenden Satz zu zeigen: \emph{Der Führer \(\mathfrak{f}\) des Ringes \(\mathfrak{O}\) ist der größte gemeinschaftliche Teiler aller Ideale \(\mathfrak{a}\) des Körpers \(\mathfrak{K}\), die nur aus Zahlen des Ringes \(\mathfrak{O}\) bestehen.} Da \(\mathfrak{f}\) selbst zu diesen Idealen gehört, so haben wir nur zu zeigen, daß \(\mathfrak{f}\) in jedem Ideale \(\mathfrak{a}\) der fraglichen Art aufgeht. Da jede Zahl \(\alpha\) von \(\mathfrak{a}\) dem Ringe angehört, so ist die Spur \(S\left(\frac{\alpha}{f'(\theta)}\right)\) ganz. Also ist \(\frac{1}{f'(\theta)}\) im Ideal \(\mathfrak{i}_{\mathfrak{a}}=\frac{\mathfrak{e}}{\mathfrak{a}\cdot\mathfrak{d}}\) enthalten. Aus dem an \Go{or-eq-250-12}{(12)}, \Go{or-f-FR3-82}{S. 82} angeschlossenen Satze ergibt sich somit, daß \(\mathfrak{a}\cdot\mathfrak{d}\) durch das Hauptideal \NFolio{FR3}{87}\([f'(\theta)]=\mathfrak{d}\cdot\mathfrak{f}\) teilbar ist. Es besteht also mit einem ganzen Ideal \(\mathfrak{g}\) die Gleichung:
\[\mathfrak{a}\cdot\mathfrak{d}=f'(\theta)\cdot\mathfrak{g}=\mathfrak{f}\cdot\mathfrak{g}\cdot\mathfrak{d},\]
aus der, wie bewiesen werden sollte, \(\mathfrak{a}=\mathfrak{f}\cdot\mathfrak{g}\) folgt.

Zur Ableitung eines wichtigen Satzes über die Zahldifferenten \(d(\theta)\) und die Körperdifferente \(\mathfrak{d}\) verstehen wir unter \(\theta\) jetzt insbesondere eine primitive Wurzel eines beliebigen aus \(\mathfrak{K}\) ausgewählten Primideals \(\mathfrak{p}\) im Sinne von \Go{or-f-FR3-36}{S. 36}; dann ist sicher:
\[\EqKey{or-eq-264-9}\zeta=\theta^{N(\mathfrak{p})}-\theta\equiv 0 \pmod{\mathfrak{p}},\tag{9}\]
und die Zahlen 0, \(\theta\), \(\theta^{2}\), \(\ldots\), \(\theta^{N(\mathfrak{p})-1}\) bilden ein Repräsentantensystem für die \(N(\mathfrak{p})\mon{\mathfrak{p}}\) zu unterscheidenden Zahlklassen. Ohne Änderung der Kongruenz \Go{or-eq-264-9}{(9)} und der Eigenschaft von \(\theta\) als primitive Wurzel von \(\mathfrak{p}\) mag man die Zahl \(\theta\) noch um eine durch \(\mathfrak{p}\) teilbare Zahl vermehren. Wir machen von diesem Umstand Gebrauch, wenn \(\zeta\) etwa auch durch \(\mathfrak{p}^{2}\) teilbar sein sollte. Dann benutzen wir statt \(\theta\) die Zahl \(\theta'=\theta+\beta\), wo \(\beta\) eine durch \(\mathfrak{p}\), aber nicht durch \(\mathfrak{p}^{2}\) teilbare Zahl ist\Fn{Nach dem Satze von \Go{or-f-FR3-22}{S. 22} gibt es solche ganze Zahlen \(\beta\) in \(\mathfrak{K}\).}. Nun gilt, da \(N(\mathfrak{p})\) durch \(\mathfrak{p}\) und also \(N(\mathfrak{p})\beta\), \(\beta^{2}\), \(\beta^{3}\), \(\ldots\) durch \(\mathfrak{p}^{2}\) teilbar sind:
\[\theta'^{N(\mathfrak{p})}-\theta'=(\theta+\beta)^{N(\mathfrak{p})}-(\theta+\beta)\equiv(\theta^{N(\mathfrak{p})}-\theta)-\beta\equiv-\beta\not\equiv 0 \pmod{\mathfrak{p}^{2}}.\]
Man kann demnach \(\theta\) so auswählen, daß:
\[\EqKey{or-eq-264-10}\zeta=\theta^{N(\mathfrak{p})}-\theta\not\equiv 0 \pmod{\mathfrak{p}^{2}}\tag{10}\]
gilt. Jetzt darf \(\theta\) auch noch \(\mkern-8mu\mon{\mathfrak{p}^{2}}\) geändert werden. Ist \(p\) die zu \(\mathfrak{p}\) gehörende rationale Primzahl und ist \(\mathfrak{p}^{e}\) die höchste in \(p\) aufgehende Potenz von \(\mathfrak{p}\), so sei \(p=\mathfrak{p}^{e}\cdot\mathfrak{a}\), wo \(\mathfrak{a}\) ein durch \(\mathfrak{p}\) nicht teilbares Ideal ist. Wir verstehen unter \(\gamma\) eine durch \(\mathfrak{p}^{2}\) teilbare, aber gegen \(\mathfrak{a}\) teilerfremde Zahl (vgl. \Go{or-f-FR3-22}{S. 22}) und können dann nach S 33 eine ganze Zahl \(\xi\) entsprechend der Kongruenz:
\[\theta'=\theta+\gamma\xi\equiv 0 \pmod{\mathfrak{a}}\tag{11}\]
bestimmen, da \(\gamma\) teilerfremd gegen \(\mathfrak{a}\) ist. Wir können also eine die Bedingungen \Go{or-eq-264-9}{(9)} und \Go{or-eq-264-10}{(10)} erfüllende primitive Wurzel \(\theta\) des Primideals \(\mathfrak{p}\) auswählen, die die Bedingung \(\theta\equiv 0 \pmod{\mathfrak{a}}\) erfüllt. Auch diese Zahl \(\theta\) mag, ohne ihre aufgezählten Eigenschaften zu stören, noch um eine Zahl des Ideals \(\mathfrak{a}\cdot\mathfrak{p}^{2}\) geändert werden. Wir dürfen also, wenn \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_n\) eine Basis dieses Ideals ist, \(\theta\) durch:
\[\theta'=\theta+e_1\beta_1+e_2\beta_2+\cdots+e_n\beta_n\]
ersetzen, wo die \(e\) irgendwelche rationale ganze Zahlen sind. Wie man leicht aus den Sätzen von \GoV{I}{or-f-FR1-96}{I, 96} schließt, ist es endlich möglich, diese Zahlen \(e\) so zu wählen, daß die \(n\) konjugierten Zahlen:
\[\theta^{(k)}+e_1\beta_1^{(k)}+e_2\beta_2^{(k)}+\cdots+e_n\beta_n^{(k)},\quad k=0, 1, \ldots, n-1\]
durchweg verschieden sind\Fn{Man beachte nur, daß keine zwei unter den \(n\) Zahlenreihen \(\beta_1^{(k)}\), \(\beta_2^{(k)}\), \(\ldots\), \(\beta_n^{(k)}\) identisch sind.}. Man kann demnach \(\theta\) als eine primitive durch \(\mathfrak{a}\) teilbare Zahl von \(\mathfrak{K}\) und zugleich als primitive Wurzel von \(\mathfrak{p}\) so wählen, daß neben der Kongruenz \Go{or-eq-264-9}{(9)} die Bedingung \Go{or-eq-264-10}{(10)} erfüllt ist.

\NFolio{FR3}{88}Wir verstehen jetzt unter \(l\) eine nicht-negative ganz rationale Zahl und bilden \(\left(N(\mathfrak{p})\right)^{l+1}\) ganze Zahlen von \(\mathfrak{K}\):
\[\EqKey{or-eq-265-12}\gamma_0+\gamma_1\zeta+\gamma_2\zeta^{2}+\cdots+\gamma_l\zeta^{l},\tag{12}\]
indem wir die \(\gamma\) unabhängig voneinander je das volle Restsystem von \(N(\mathfrak{p})\mon{\mathfrak{p}}\) inkongruenten Zahlen 0, \(\theta\), \(\theta^{2}\), \(\ldots\), \(\theta^{N(\mathfrak{p})-1}\) durchlaufen lassen. Keine zwei dieser Zahlen sind \(\mkern-8mu\mon{\mathfrak{p}^{l+1}}\) kongruent. Soll nämlich:
\[\gamma_0'+\gamma_1'\zeta+\cdots+\gamma_l'\zeta^{l}\equiv\gamma_0+\gamma_1\zeta+\cdots+\gamma_l\zeta^{l} \quad \mon\Sic{36}{\mathfrak{p}^{l+1}})\]
zutreffen, so besteht diese Kongruenz auch \(\mkern-8mu\mon{\mathfrak{p}}\), woraus wegen \Go{or-eq-264-9}{(9)} die Kongruenz \(\gamma_0'\equiv\gamma_0 \pmod{\mathfrak{p}}\) und also die Gleichung \(\gamma_0'=\gamma_0\) folgt. Dann gilt weiter, da \(\zeta\) nicht durch \(\mathfrak{p}^{2}\) teilbar ist:
\[\gamma_1'+\gamma_2'\zeta+\cdots+\gamma_l'\zeta^{l-1}\equiv\gamma_1+\gamma_2\zeta+\cdots+\gamma_l\zeta^{l-1} \pmod{\mathfrak{p}^{l}}.\]
Ist also \(l>0\), so ergibt sich in derselben Art \(\gamma_1'=\gamma_1\) usw., woraus die behauptete Inkongruenz der \(\left(N(\mathfrak{p})\right)^{l+1}\) Zahlen \Go{or-eq-265-12}{(12)} \(\mkern-8mu\mon{\mathfrak{p}^{l+1}}\) hervorgeht. Da sowohl \(\zeta\) als alle \(\gamma\) Ringzahlen sind, so merken wir, indem wir \(l+1=k\) schreiben, den Satz an: \emph{Für jeden positiven Exponenten \(k\) kann man die \(N(\mathfrak{p}^{k})\mon{\mathfrak{p}^{k}}\) zu unterscheidenden Klassen ganzer Zahlen des Körpers \(\mathfrak{K}\) durchweg durch Zahlen des Ringes \(\mathfrak{O}\) repräsentieren.}

Nach diesen Feststellungen läßt sich zeigen, \emph{daß der Führer \(\mathfrak{f}\) des eben genannten Zahlringes \(\mathfrak{O}\) nicht durch das willkürlich gewählte Primideal \(\mathfrak{p}\) teilbar ist.} Zu diesem Zwecke schreiben wir:
\[N\left(d(\theta)\right)=N(\mathfrak{d}\cdot\mathfrak{f})=p^{h}\cdot a,\tag{13}\]
wo \(p^{h}\) die höchste in dieser Norm aufgehende Potenz der zum Primideal \(\mathfrak{p}\) gehörenden rationalen Primzahl \(p\) ist und also \(a\) eine durch \(p\) nicht teilbare rationale ganze Zahl bedeutet. Ist \(h=0\), so ist bereits bewiesen, daß \(\mathfrak{f}\) nicht durch \(\mathfrak{p}\) teilbar ist. Ist \(h>0\), so ziehen wir die Potenz \(\mathfrak{p}^{eh}\) heran, wo \(e\) durch die oben schon aufgestellte Gleichung:
\[p=\mathfrak{p}^{e}\cdot\mathfrak{a}\tag{14}\]
gegeben ist. Nun gibt es, wie wir wissen, zu jeder ganzen Zahl \(\omega\) von \(\mathfrak{K}\mon{\mathfrak{p}^{eh}}\) eine kongruente Ringzahl \(F(\theta)\), so daß die ganze Zahl:
\[\EqKey{or-eq-266-15}\varphi=\omega-F(\theta)\equiv 0 \pmod{\mathfrak{p}^{eh}}\tag{15}\]
ist. Aus dieser Zahl \(\varphi\) bilden wir die ganze Zahl \(a\varphi\theta^{h}\) und behaupten, daß sie durch die Differente \(d(\theta)=f'(\theta)=\mathfrak{d}\cdot\mathfrak{f}\) teilbar ist. Man hat nämlich:
\[a\varphi\theta^{h}=\varphi\theta^{h}\frac{N\left(d(\theta)\right)}{p^{h}}=d(\theta)\cdot\frac{N\left(d(\theta)\right)}{d(\theta)}\cdot\frac{\varphi}{\mathfrak{p}^{eh}}\cdot\frac{\theta^{h}}{\mathfrak{a}^{h}},\]
wo der zweite Faktor rechts eine ganze Zahl ist und die beiden letzten Faktoren zufolge \Go{or-eq-266-15}{(15)} und \(\theta\equiv 0 \pmod{\mathfrak{a}}\) ganze Ideale sind. Wir schreiben also:
\[a\varphi\theta^{h}=d(\theta)\cdot\eta,\]
unter \(\eta\) eine ganze Zahl verstanden. Demnach ist \(\eta\cdot\mathfrak{d}\) ein ganzes Ideal, so daß nach dem ersten Satze dieses Paragraphen in \(\eta\cdot d(\theta)\) und also in \(a\varphi\theta^{h}\) eine Ringzahl \(G(\theta)\) gewonnen ist:
\[a\varphi\theta^{h}=G(\theta).\tag{16}\] \NFolio{FR3}{89}Für das Produkt von \(a\theta^{h}\) mit der \emph{beliebigen} ganzen Zahl \(\omega\) aus \(\mathfrak{K}\) finden wir nun wegen \Go{or-eq-266-15}{(15)}:
\[a\theta^{h}\omega=a\theta^{h}\left(\varphi+F(\theta)\right)=a\theta^{h}F(\theta)+G(\theta).\]
Demnach besteht das Hauptideal \([a\theta^{h}]\) ausschließlich aus Ringzahlen, so daß nach dem dritten Satze dieses Paragraphen der Führer \(\mathfrak{f}\) in \([a\theta^{h}]\) aufgeht. Hätte somit \(\mathfrak{f}\) den Idealteiler \(\mathfrak{p}\), so würde auch \(a\theta^{h}\) durch \(\mathfrak{p}\) teilbar sein. Aber \(a\) ist teilerfremd gegen \(p\) und also nicht durch \(\mathfrak{p}\) teilbar, und \(\theta\) ist als primitive Wurzel von \(\mathfrak{p}\) gleichfalls nicht durch \(\mathfrak{p}\) teilbar. Somit ist \(\mathfrak{f}\) nicht durch \(\mathfrak{p}\) teilbar. Damit ist bewiesen, \emph{daß es in \(\mathfrak{K}\) einen Zahlring \(\mathfrak{O}\) gibt, dessen Führer \(\mathfrak{f}\) durch das beliebig ausgewählte Primideal \(\mathfrak{p}\) nicht teilbar ist.}

Diese Tatsache führt zu dem sehr bemerkenswerten Ergebnis, \emph{daß die Körperdifferente \(\mathfrak{d}\) nicht nur ein gemeinsamer Teiler, sondern genau der größte gemeinschaftliche Teiler aller Zahldifferenten \(d(\theta)\) unseres Körpers \(\mathfrak{K}\) ist.} Hätte dieser größte gemeinsame Teiler nämlich außer \(\mathfrak{d}\) noch mindestens einen Idealteiler \(\mathfrak{p}\), so würde \(\mathfrak{p}\) zufolge \Go{or-eq-262-6}{(6)} in allen Führern \(\mathfrak{f}\) von \(\mathfrak{K}\) aufgehen. Wir haben aber ein \(\mathfrak{f}\) nachgewiesen, daß\Sic{37} nicht durch \(\mathfrak{p}\) teilbar ist. Dies Ergebnis steht im Gegensatz zu den Verhältnissen bei der Grundzahl \(\mathbf{D}\) des Körpers \(\mathfrak{K}\) und den Diskriminanten \(D(\theta)\) seiner ganzen Zahlen \(\theta\). Hier besteht, wie schon \Go{or-f-FR3-57}{S. 57} gesagt wurde, die von \Sp{Dedekind} aufgedeckte und beklagte Tatsache, daß \(\mathbf{D}\) \emph{nicht} der größte gemeinschaftliche Teiler aller \(D(\theta)\) ist.

Wir notieren noch den Satz: \emph{Die Norm des Führers \(\mathfrak{f}\) ist gleich dem Quadrat des Index \(J\):}
\[N(\mathfrak{f})=J^{2}.\tag{17}\]
Nach \Go{or-eq-35-11}{(11)}, \Go{or-f-FR3-9}{S. 9} und \Go{or-eq-167-3}{(3)}, \Go{or-f-FR3-52}{S. 52} gilt nämlich:
\[|N\left(d(\theta)\right)|=|D(\theta)|=J^{2}\cdot\mathbf{D}\Sic{38}\]
und also wegen \Go{or-eq-262-6}{(6)}, \Go{or-f-FR3-86}{S. 86} und \Go{or-eq-258-11}{(11)}, \Go{or-f-FR3-85}{S. 85}:
\[N(\mathfrak{d}\cdot\mathfrak{f})=|\mathbf{D}|N(\mathfrak{f})=|\mathbf{D}|\cdot J^{2}.\]

\Head{\SecKey{1.3-s4}\HeadMark{1.3-h269}{§ 4. Partialführer für Primzahlen und Primideale}§ 4. Partialführer für Primzahlen und Primideale.}
Wir legen wie am Anfang von \Go{or-1.3-s3}{§ 3} einen beliebigen Zahlring \(\mathfrak{O}\) vor. Die Körperzahl \(\varphi\) möge die Eigenschaft haben, daß jedes Produkt \(\varphi\alpha\) von \(\varphi\) und einer beliebigen ganzen Zahl \(\alpha\) von \(\mathfrak{K}\) eine Ringzahl ist:
\[\EqKey{or-eq-270-1}\varphi\alpha=F(\theta).\tag{1}\]
Alle Zahlen \(\varphi\) dieser Art bilden ein Ideal, das nur aus Ringzahlen besteht. Die letztere Tatsache ist einleuchtend; denn die Gleichung \Go{or-eq-270-1}{(1)} muß auch für \(\alpha=1\) gelten, woraus sich \(\varphi\) als Ringzahl ergibt. Sind weiter \(\varphi_1\) und \(\varphi_2\) zwei Zahlen unserer Art, so gehört auch \((\lambda\varphi_1+\mu\varphi_2)\) zu ihnen, wo \(\lambda\) und \(\mu\) irgend zwei ganze Zahlen aus \(\mathfrak{K}\) sind. Es sind nämlich für jedes \(\alpha\) die Zahlen \(\varphi_1\cdot(\lambda\alpha)\) und \(\varphi_2\cdot(\mu\alpha)\) Ringzahlen, so daß dem Ringe \(\mathfrak{O}\) auch \((\lambda\varphi_1+\mu\varphi_2)\alpha\) angehört. Das fragliche Ideal als nur aus Ringzahlen bestehend, hat den Führer \(\mathfrak{f}\) von \(\mathfrak{O}\) als Teiler. \NFolio{FR3}{90}Andererseits gibt jede Zahl von \(\mathfrak{f}\) mit beliebigem ganzen \(\alpha\) multipliziert wieder eine Zahl von \(\mathfrak{f}\), also eine Ringzahl, so daß jede Zahl von \(\mathfrak{f}\) eine Zahl \(\varphi\) unserer Art ist. Das fragliche Ideal ist also gleich \(\mathfrak{f}\). \emph{Der Führer des Ringes \(\mathfrak{O}\) stellt den Inbegriff aller Zahlen \(\varphi\) dar, deren einzelne für jede ganze Zahl \(\alpha\) von \(\mathfrak{K}\) im Produkt \(\varphi\alpha\) eine Ringzahl liefert.}

Mit \Sp{Öystein Ore} vollziehen wir nun eine sehr wichtige Verallgemeinerung des Führerbegriffs. Es sei \(p\) eine rationale Primzahl und \(\nu\) eine positive ganze Zahl. An Stelle der Gleichung \Go{or-eq-270-1}{(1)} lassen wir die Kongruenz:
\[\EqKey{or-eq-271-2}\varphi\alpha\equiv F(\theta) \pmod{p^{\nu}}\tag{2}\]
treten. Es soll also jetzt \(\varphi\) eine Körperzahl von der Art sein, daß das Produkt \(\varphi\alpha\) von \(\varphi\) mit jeder ganzen Zahl \(\alpha\) von \(\mathfrak{K}\mon{p^{\nu}}\) mit einer Ringzahl kongruent ist. Indem man \(\alpha=1\) setzt, sieht man, daß \(\varphi\) selbst eine ganze Zahl ist. Wie oben beweist man, daß alle Zahlen \(\varphi\) dieser Art wieder ein Ideal bilden, das durch \(\mathfrak{f}_p^{(\nu)}\) bezeichnet werde. Da jede Zahl auf\Sic{39} \(\mathfrak{f}\) selbstverständlich der Bedingung \Go{or-eq-271-2}{(2)} genügt, \emph{so ist \(\mathfrak{f}_p^{(\nu)}\) ein Teiler von \(\mathfrak{f}\).}

Es sei insbesondere \(\nu=\iota\), wo \(p^{\iota}\), wie \Go{or-f-FR3-69}{S. 69}, die höchste im Index \(J\) der Zahl \(\theta\) aufgehende Potenz von \(p\) ist. Ist \(\varphi\) irgend eine Zahl von \(\mathfrak{f}_p^{(\iota)}\), so ist jedes Produkt \(\varphi\alpha\mon{p^{\iota}}\) mit einer Ringzahl \(F(\theta)\) kongruent, so daß man eine Gleichung:
\[\EqKey{or-eq-272-3}\varphi\alpha=F(\theta)+p^{\iota}\eta\tag{3}\]
mit ganzzahligem \(\eta\) hat. Nach dem ersten Satze von \Go{or-f-FR3-70}{S. 70} ist \(p^{\iota}\eta\mon{p^{\nu}}\) für jedes \(\nu>\iota\) mit einer Ringzahl \(G(\theta)\) kongruent. Also folgt aus \Go{or-eq-272-3}{(3)} für jede Zahl \(\varphi\) von \(\mathfrak{f}_p^{(\iota)}\) und jedes \(\alpha\) eine Kongruenz:
\[\varphi\alpha\equiv F(\theta)+G(\theta) \pmod{p^{\nu}},\]
d. h. jede Zahl \(\varphi\) von \(\mathfrak{f}_p^{(\iota)}\) gehört auch \(\mathfrak{f}_p^{(\nu)}\) an. Da umgekehrt selbstverständlich jede Zahl von \(\mathfrak{f}_p^{(\nu)}\) mit \(\nu>\iota\) auch in \(\mathfrak{f}_p^{(\iota)}\) enthalten ist, so folgt die Gleichheit aller Ideale \(\mathfrak{f}_p^{(\iota)}\), \(\mathfrak{f}_p^{(\iota+1)}\), \(\mathfrak{f}_p^{(\iota+2)}\), \(\ldots\). Wir bezeichnen diese einander gleichen Ideale mit \(\mathfrak{f}_p\) und nennen \(\mathfrak{f}_p\) den „zur Primzahl \(p\) gehörigen Partialführer des Ringes \(\mathfrak{O}\)“. \emph{Der Partialführer \(\mathfrak{f}_p\) besteht aus allen Körperzahlen \(\varphi\), deren einzelne in jedem Produkt \(\varphi\alpha\) mit ganzer Körperzahl \(\alpha\) ein} \(\mkern-8mu\mon{p^{\nu}}\) \emph{\((\nu\geqq\iota)\) mit einer Ringzahl kongruentes Produkt liefert:}
\[\EqKey{or-eq-272-4}\varphi\alpha\equiv F(\theta) \pmod{p^{\nu}},\quad \nu\geqq\iota.\tag{4}\]

Wie wir wissen, ist \(p^{\iota}\alpha\) mit beliebigem ganzen \(\alpha\mon{p^{\nu}}\) einer Ringzahl kongruent. Somit ist \(\mathfrak{f}_p\) ein Teiler von \(p^{\iota}\) und hat daher nur solche Primidealteiler, die in \(p\) aufgehen. Geht \(p\) nicht im Index \(J\) auf, so ist \(\iota=0\) und \(p^{\iota}=1\), so daß \(\mathfrak{f}_p=\mathfrak{e}\) ist. \emph{Der Partialführer \(\mathfrak{f}_p\) kann nur dann vom Einheitsideal \(\mathfrak{e}\) verschieden sein, wenn \(p\) ein Indexteiler ist.}

Sind \(p_1\) und \(p_2\) zwei verschiedene primzahlige Indexteiler, so sind die beiden Partialführer \(\mathfrak{f}_{p_1}\) und \(\mathfrak{f}_{p_2}\) teilerfremd, denn sie sind ihrerseits Teiler von \(p_1^{\iota_1}\) und \(p_2^{\iota_2}\). Da aber jedes Ideal \(\mathfrak{f}_p\) im Führer \(\mathfrak{f}\) von \(\mathfrak{O}\) aufgeht, \NFolio{FR3}{91}so ist \(\mathfrak{f}\) teilbar durch das Produkt \(\Pi\mathfrak{f}_p\) aller zu den verschiedenen primzahligen Indexteilern \(p_1\), \(p_2\), \(\ldots\) gehörenden Partialführer \(\mathfrak{f}_{p_1}\), \(\mathfrak{f}_{p_2}\), \(\ldots\). Ist andererseits \(\varphi\) eine beliebige Zahl des Ideals \(\Pi\mathfrak{f}_p\), so gilt zunächst, da \(\varphi\) auch in \(\mathfrak{f}_{p_1}\) enthalten ist, für eine beliebige ganze Körperzahl \(\alpha\) eine Kongruenz:
\[\varphi\alpha\equiv F_{p_1}(\theta) \pmod{p_1^{\iota_1}}\]
mit einer Ringzahl \(F_{p_1}(\theta)\) und deshalb eine Gleichung:
\[\varphi\alpha=F_{p_1}(\theta)+p_1^{\iota_1}\eta_1\]
mit einer ganzen Zahl \(\eta_1\). Da \(\varphi\alpha\) auch \(\mkern-8mu\mon{p_2^{\iota_2}}\) mit einer Ringzahl kongruent ist, so gilt dasselbe von \(p_1^{\iota_1}\eta_1\) und (da \(p_1^{\iota_1}\) und \(p_2^{\iota_2}\) teilerfremd sind) auch von \(\eta_1\). Man leitet hieraus das Bestehen einer Gleichung:
\[\varphi\alpha=F_{p_1,p_2}(\theta)+p_1^{\iota_1}p_2^{\iota_2}\cdot\eta_2\]
mit einer Ringzahl im ersten Gliede und einer ganzen Zahl \(\eta_2\) im zweiten ab. Durch Fortsetzung des Verfahrens findet man schließlich eine entsprechende Gleichung:
\[\varphi\alpha=F_{p_1,p_2,\ldots}(\theta)+p_1^{\iota_1}p_2^{\iota_2}\cdots\eta_1\Sic{40},\]
die sich auf alle verschiedenen primzahligen Indexteiler bezieht. Das letzte Glied ist also gleich \(J\eta\) und damit selbst eine Ringzahl \(G(\theta)\). Die Gleichung:
\[\varphi\alpha=F_{p_1,p_2,\ldots}(\theta)+G(\theta)\]
lehrt, daß jede Zahl \(\varphi\) des Ideals \(\Pi\mathfrak{f}_p\) auch im Führer \(\mathfrak{f}\) enthalten ist. Damit ist der Satz gewonnen: \emph{Der Führer \(\mathfrak{f}\) des Ringes \(\mathfrak{O}\) ist gleich dem Produkt aller Partialführer, die den verschiedenen primzahligen Teilern des Index \(J\) angehören:}
\[\EqKey{or-eq-274-5}\mathfrak{f}=\mathfrak{f}_{p_1}\cdot\mathfrak{f}_{p_2}\cdot\mathfrak{f}_{p_3}\cdots.\tag{5}\]

Es sei weiter \(\mathfrak{p}\) ein Primidealteiler von \(p\), der in der höchsten Potenz \(\mathfrak{p}^{e}\) in \(p\) aufgehe. Wir setzen \(p=\mathfrak{p}^{e}\cdot\mathfrak{q}\), so daß \(\mathfrak{q}\) nicht durch \(\mathfrak{p}\) teilbar ist. Alle Körperzahlen \(\varphi\), für die bei beliebigen ganzen Zahlen \(\alpha\) aus \(\mathfrak{K}\) Kongruenzen:
\[\varphi\alpha\equiv F(\theta) \pmod{\mathfrak{p}^{\nu}}\tag{6}\]
mit Ringzahlen \(F(\theta)\) bestehen, bilden wieder ein ganzes Ideal \(\mathfrak{f}_{\mathfrak{p}}^{(\nu)}\), was man wie oben beweist. Hier sind von \(\nu=e\iota\) ab alle Ideale \(\mathfrak{f}_{\mathfrak{p}}^{(\nu)}\) einander gleich:
\[\EqKey{or-eq-275-7}\mathfrak{f}_{\mathfrak{p}}^{(\nu)}=\mathfrak{f}_{\mathfrak{p}}^{(e\iota)},\quad \nu\geqq e\iota.\tag{7}\]
Um dies zu zeigen, wählen wir eine ganze Zahl \(\beta\) so, daß sie durch \(\mathfrak{p}^{\nu}\) teilbar, aber gegen \(\mathfrak{q}\) teilerfremd ist, was nach dem Satze von \Go{or-f-FR3-22}{S. 22} möglich ist. Wir können dann noch\Sic{41} \Go{or-f-FR3-33}{S. 33} eine ganze Zahl \(\xi\) so bestimmen, daß:
\[\omega=1+\beta\xi\equiv 0 \pmod{\mathfrak{q}^{\iota}}\]
zutrifft und also die ganze Zahl \(\omega\) den beiden Bedingungen genügt:
\[\EqKey{or-eq-275-8}\omega\equiv 1 \pmod{\mathfrak{p}^{\nu}},\quad \omega\equiv 0 \pmod{\mathfrak{q}^{\iota}}.\tag{8}\]
Ist nun \(\varphi\) eine Zahl aus \(\mathfrak{f}_{\mathfrak{p}}^{(e\iota)}\), so besteht eine Gleichung:
\[\varphi\alpha=F(\theta)+\zeta,\tag{9}\] \NFolio{FR3}{92}wo \(\zeta\) eine durch \(\mathfrak{p}^{e\iota}\) teilbare ganze Zahl ist. Multiplizieren wir mit \(\omega\), so ist \(\omega\zeta\) wegen der zweiten Kongruenz \Go{or-eq-275-8}{(8)} eine durch \(p^{\iota}\) teilbare ganze Zahl, also eine Zahl \(p^{\iota}\eta\) mit ganzem \(\eta\). Wegen der ersten Kongruenz \Go{or-eq-275-8}{(8)} aber folgt:
\[\varphi\alpha\equiv F(\theta)+p^{\iota}\eta \pmod{\mathfrak{p}^{\nu}}.\tag{10}\]
Nun ist \(p^{\iota}\eta\mon{\mathfrak{p}^{\nu}}\) mit einer Ringzahl kongruent. Mithin gehört jede Zahl \(\varphi\) von \(\mathfrak{f}_{\mathfrak{p}}^{(e\iota)}\) auch dem Ideal \(\mathfrak{f}_{\mathfrak{p}}^{(\nu)}\) an. Daß umgekehrt alle Zahlen von \(\mathfrak{f}_{\mathfrak{p}}^{(\nu)}\) für \(\nu>e\iota\) auch dem Ideal \(\mathfrak{f}_{\mathfrak{p}}^{(e\iota)}\) angehören, ist wieder selbstverständlich. Damit ist die Gleichung \Go{or-eq-275-7}{(7)} bewiesen.

Wir bezeichnen die einander gleichen Ideale \(\mathfrak{f}_{\mathfrak{p}}^{(e\iota)}\), \(\mathfrak{f}_{\mathfrak{p}}^{(e\iota+1)}\), \(\ldots\) kurz durch \(\mathfrak{f}_{\mathfrak{p}}\) und nennen \(\mathfrak{f}_{\mathfrak{p}}\) „den zum Primideal \(\mathfrak{p}\) gehörenden Partialführer des Ringes \(\mathfrak{O}\)“. \emph{Für eine beliebige Zahl \(\varphi\) von \(\mathfrak{f}_{\mathfrak{p}}\) besteht also bei jedem ganzen \(\alpha\) eine Kongruenz:}
\[\EqKey{or-eq-276-11}\varphi\alpha\equiv F(\theta) \pmod{\mathfrak{p}^{\nu}},\quad \nu\geqq e\iota,\tag{11}\]
\emph{wie groß auch der Exponent \(\nu\) gewählt sein mag, und der Partialführer \(\mathfrak{f}_{\mathfrak{p}}\) stellt den Inbegriff aller Körperzahlen \(\varphi\) dieser Art dar.}

Ist \(p\) die zu \(\mathfrak{p}\) gehörende Primzahl, so erkennt man zufolge \Go{or-eq-272-4}{(4)} in \(\mathfrak{f}_{\mathfrak{p}}\) sofort einen Teiler von \(\mathfrak{f}_p\). \emph{Der Partialführer \(\mathfrak{f}_{\mathfrak{p}}\) kann also nur dann vom Einheitsideal verschieden sein, wenn \(\mathfrak{p}\) ein Indexteiler ist.}

Ist \(\psi\) eine beliebige Zahl von \(\mathfrak{p}^{e\iota}\) und \(\alpha\) eine beliebige ganze Körperzahl, so gilt:
\[\psi\alpha\equiv 0 \pmod{\mathfrak{p}^{e\iota}}.\tag{12}\]
Gebrauchen wir \(\beta\) in derselben Bedeutung wie vorhin, so können wir eine ganze Zahl \(\xi\) in der Art wählen, daß die Kongruenzen:
\[\left\{\begin{aligned} \psi\alpha+\beta\xi\equiv\psi\alpha&\equiv 0 \pmod{\mathfrak{p}^{e\iota}},\\ \psi\alpha+\beta\xi&\equiv 0 \pmod{\mathfrak{q}^{\iota}} \end{aligned}\right.\tag{13}\]
gelten. Dann ist \((\psi\alpha+\beta\xi)\) durch \(p^{\iota}\) teilbar, mithin \(\psi\alpha+\beta\xi=p^{\iota}\eta\) mit ganzem \(\eta\) und also nach dem Modul \(p^{\nu}\) mit einer Ringzahl \(G(\theta)\) kongruent:
\[\psi\alpha\equiv\psi\alpha+\beta\xi\equiv G(\theta) \pmod{\mathfrak{p}^{\nu}}.\]
Hiernach gehört jede Zahl von \(\mathfrak{p}^{e\iota}\) dem Ideal \(\mathfrak{f}_{\mathfrak{p}}\) an, \emph{so daß der Partialführer \(\mathfrak{f}_{\mathfrak{p}}\) ein Teiler von \(\mathfrak{p}^{e\iota}\) und also eine Potenz von \(\mathfrak{p}\) ist.} Wir bringen das Ergebnis durch die Gleichung:
\[\EqKey{or-eq-278-14}\mathfrak{f}_{\mathfrak{p}}=\mathfrak{p}^{\tau},\quad \tau\leqq e\iota\tag{14}\]
zum Ausdruck.

\Head{\SecKey{1.3-s5}\HeadMark{1.3-h279}{§ 5. Restbasen für Primidealpotenzen und deren Produkte}§ 5. Restbasen für Primidealpotenzen und deren Produkte.}
Der weiteren Verwendung der eben gewonnenen Erkenntnisse ist eine Zwischenbetrachtung vorauszusenden. Es sei \(\mathfrak{p}\) ein Primidealteiler \(g^{\text{ten}}\) Grades der rationalen Primzahl \(p\); ferner seien \(r\geqq 0\) und \(s>0\) rationale ganze Zahlen. Ein Repräsentantensystem für die \(\mkern-8mu\mon{\mathfrak{p}^{r}}\) inkongruenten Klassen ganzer Zahlen von \(\mathfrak{K}\) sei in \(\varrho_1\), \(\varrho_2\), \(\ldots\), \(\varrho_{(r)}\) gegeben, so daß:
\[(r)=N(\mathfrak{p}^{r})=p^{gr}\] \NFolio{FR3}{93}ist. Ferner sei \(\sigma_1\), \(\sigma_2\), \(\ldots\), \(\sigma_{(s)}\) ein Repräsentantensystem aller \(\mkern-8mu\mon{\mathfrak{p}^{r+s}}\) inkongruenten Klassen der Zahlen des Ideals \(\mathfrak{p}^{r}\). Für eine vorgelegte ganze Zahl \(\alpha\) von \(\mathfrak{K}\) gilt:
\[\alpha=\varrho_i+\beta,\tag{1}\]
wo \(\varrho_i\) einen bestimmten unter den Repräsentanten \(\varrho\) bedeutet und \(\beta\) eine Zahl aus \(\mathfrak{p}^{r}\) ist. Für \(\beta\) gilt eine Gleichung:
\[\beta=\sigma_k+\gamma,\tag{2}\]
unter \(\sigma_k\) einen bestimmten unter den Repräsentanten \(\sigma\) und unter \(\gamma\) eine Zahl aus \(\mathfrak{p}^{r+s}\) verstanden. Für \(\alpha\) folgt:
\[\alpha=\varrho_i+\sigma_k+\gamma\equiv\varrho_i+\sigma_k \pmod{\mathfrak{p}^{r+s}}.\tag{3}\]
Soll die Kongruenz:
\[\varrho_i+\sigma_k\equiv\varrho_l+\sigma_m \pmod{\mathfrak{p}^{r+s}}\]
gelten, so folgt, da alle Zahlen \(\sigma\equiv 0 \pmod{\mathfrak{p}^{r}}\) sind, \(\varrho_i\equiv\varrho_l \pmod{\mathfrak{p}^{r}}\), also \(\varrho_i=\varrho_l\) und \(\sigma_k\equiv\sigma_m \pmod{\mathfrak{p}^{r+s}}\). Die letzte Kongruenz zeigt, daß auch \(\sigma_k=\sigma_m\) ist. Die \((r)\cdot(s)\) Summen \((\varrho_i+\sigma_k)\) je einer Zahl \(\varrho\) und einer Zahl \(\sigma\) bilden ein volles Restsystem \(\mkern-8mu\mon{\mathfrak{p}^{r+s}}\). Man hat also:
\[(r)\cdot(s)=p^{gr}\cdot(s)=p^{g(r+s)},\quad (s)=p^{gs},\]
\emph{so daß die Zahlen des Ideals \(\mathfrak{p}^{r}\)} \(\mkern-8mu\mon{\mathfrak{p}^{r+s}}\) \emph{in \(N(\mathfrak{p}^{s})=p^{gs}\) inkongruente Klassen zerfallen.}

Es sei \(\beta_1\) eine nicht durch \(\mathfrak{p}^{r+1}\) teilbare Zahl von \(\mathfrak{p}^{r}\). Dann sind die \(p\) Zahlen:
\[\EqKey{or-eq-281-4}c_1\beta_1,\quad c_1=0, 1, 2, \ldots, p-1\tag{4}\]
\(\mkern-8mu\mon{\mathfrak{p}^{r+1}}\) inkongruent. Wären nämlich zwei von ihnen kongruent, so würde man eine Zahl \(c_i\beta_1\), wo \(c_i\) der Reihe 1, 2, \(\ldots\), \(p-1\) angehört, nachweisen, die durch \(\mathfrak{p}^{r+1}\) teilbar ist. Dann wäre \(c_i\) durch \(\mathfrak{p}\) und also \(p\) teilbar, was aber nicht der Fall ist. Andererseits ist aber, da \(\beta_1\) durch \(\mathfrak{p}^{r}\) teilbar ist, jedes Produkt einer rationalen ganzen Zahl mit \(\beta_1\mon{\mathfrak{p}^{r+1}}\) mit einer Zahl \Go{or-eq-281-4}{(4)} kongruent. Ist \(g>1\), so erschöpfen die \(p\) Zahlen \Go{or-eq-281-4}{(4)} noch nicht alle Klassen \(\mkern-8mu\mon{p^{r+1}}\Sic{42}\) des Ideals \(\mathfrak{p}^{r}\). Es gibt also eine weitere Zahl \(\beta_2\) in \(\mathfrak{p}^{r}\), die mit keiner Zahl \Go{or-eq-281-4}{(4)} und also auch nicht mit \(0\mon{\mathfrak{p}^{r+1}}\) kongruent ist. Dann sind die \(p^{2}\) Zahlen:
\[\EqKey{or-eq-281-5}c_1\beta_1+c_2\beta_2,\quad c_1, c_2=0, 1, 2, \ldots, p-1\tag{5}\]
\(\mkern-8mu\mon{\mathfrak{p}^{r+1}}\) durchweg inkongruent. Wäre nämlich:
\[c_1'\beta_1+c_2'\beta_2\equiv c_1\beta_1+c_2\beta_2 \pmod{\mathfrak{p}^{r+1}},\]
so würde:
\[\EqKey{or-eq-281-6}(c_2'-c_2)\beta_2\equiv(c_1-c_1')\beta_1 \pmod{\mathfrak{p}^{r+1}}\tag{6}\]
folgen. Wäre \(c_2'\neq c_2\), so wäre \((c_2'-c_2)\) nicht durch \(p\) teilbar, und dann gäbe es eine ganze rationale Zahl \(a\), die der Kongruenz:
\[a(c_2'-c_2)\equiv 1 \pmod{p}\]
genügt. Durch Multiplikation mit der durch \(\mathfrak{p}^{r}\) teilbaren Zahl \(\beta_2\) folgt:
\[a(c_2'-c_2)\beta_2\equiv\beta_2\equiv a(c_1-c_1')\beta_1 \pmod{\mathfrak{p}^{r+1}}.\]
Es wäre also \(\beta_2\) mit dem Produkt einer rationalen ganzen Zahl mit \(\beta_1\) kongruent, also auch mit einer der \(p\) Zahlen \Go{or-eq-281-4}{(4)} \(\mkern-8mu\mon{\mathfrak{p}^{r+1}}\) kongruent \NFolio{FR3}{94}entgegen der Annahme über \(\beta_2\). Also ist \(c_2'=c_2\) und dann wegen \Go{or-eq-281-6}{(6)} auch \(c_1'=c_1\), so daß die \(p^{2}\) Zahlen \Go{or-eq-281-5}{(5)} in der Tat \(\mkern-8mu\mon{\mathfrak{p}^{r+1}}\) durchweg inkongruent sind. Ist \(g>2\), so gibt es eine weitere Zahl \(\beta_3\) in \(\mathfrak{p}^{r}\), die \(\mkern-8mu\mon{\mathfrak{p}^{r+1}}\) mit keiner Zahl \Go{or-eq-281-5}{(5)} und also auch nicht mit 0 kongruent ist. Man findet durch Wiederholung der eben vollzogenen Überlegung, daß die \(p^{3}\) Zahlen:
\[c_1\beta_1+c_2\beta_2+c_3\beta_3,\quad c_1, c_2, c_3=0, 1, 2, \ldots, p-1\]
\(\mkern-8mu\mon{\mathfrak{p}^{r+1}}\) durchweg inkongruent sind. In dieser Weise fortfahrend stellen wir uns ein System von \(g\) Zahlen \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_g\) des Ideals \(\mathfrak{p}^{r}\) von der Art her, daß alle \(p^{g}\) Zahlen des Ideals \(\mathfrak{p}^{r}\):
\[\EqKey{or-eq-281-7}c_1\beta_1+c_2\beta_2+\cdots+c_g\beta_g,\quad c_1, c_2, \ldots, c_g=0, 1, 2, \ldots, p-1\tag{7}\]
\(\mkern-8mu\mon{\mathfrak{p}^{r+1}}\) inkongruent sind und also ein Repräsentantensystem für die Zahlen von \(\mathfrak{p}^{r}\mon{\mathfrak{p}^{r+1}}\) bilden. Wir nennen dies System \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_g\) eine „Restbasis für das Ideal \(\mathfrak{p}^{r}\mon{\mathfrak{p}^{r+1}}\)“\Fn{\Sp{Öystein Ore} sagt „Fundamentalsystem“ statt „Restbasis“.}. Man hat also den Satz:

\emph{Für jede Zahl \(\alpha\) des Ideals \(\mathfrak{p}^{r}\) besteht in der Restbasis \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_g\) von \(\mathfrak{p}^{r}\mon{\mathfrak{p}^{r+1}}\) eine Kongruenz:}
\[\EqKey{or-eq-282-8}\alpha\equiv c_1\beta_1+c_2\beta_2+\cdots+c_g\beta_g \pmod{\mathfrak{p}^{r+1}},\tag{8}\]
\emph{wo die \(c\) bestimmte rationale ganze Zahlen der Reihe 0, 1, 2, \(\ldots\), \(p-1\) sind, oder, wie man auch sagen kann, wo die \(c\)} \(\mkern-8mu\mon{p}\) \emph{eindeutig bestimmt sind}\Fn{Abänderung von \(c\mon{p}\) ändert \(c\beta\mon{\mathfrak{p}^{r+1}}\).}.

Unmittelbar einleuchtend ist folgender Satz: \emph{Irgend \(g\) Zahlen \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_g\) aus \(\mathfrak{p}^{r}\) bilden eine Restbasis für \(\mathfrak{p}^{r}\)} \(\mkern-8mu\mon{\mathfrak{p}^{r+1}}\), \emph{wenn die Kongruenz:}
\[c_1\beta_1+c_2\beta_2+\cdots+c_g\beta_g\equiv 0 \pmod{\mathfrak{p}^{r+1}}\tag{9}\]
\emph{nur dadurch in rationalen ganzen Zahlen \(c\) erfüllbar ist, daß man alle \(c\equiv 0 \pmod{p}\) nimmt.} Es sind dann eben die mit diesen \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_g\) gebildeten \(p^{g}\) Zahlen \Go{or-eq-281-7}{(7)} durchweg \(\mkern-8mu\mon{\mathfrak{p}^{r+1}}\) inkongruent, so daß für jedes \(\alpha\) aus \(\mathfrak{p}^{r}\) eine Kongruenz \Go{or-eq-282-8}{(8)} gilt. Eine einfache Folge ist ferner: \emph{Ist \(\gamma\) eine durch die höchste Potenz \(\mathfrak{p}^{t}\) des Primideals \(\mathfrak{p}\) teilbare ganze Zahl, so bilden die \(g\) Zahlen \(\beta_1\gamma\), \(\beta_2\gamma\), \(\ldots\), \(\beta_g\gamma\) eine Restbasis für \(\mathfrak{p}^{r+t}\)} \(\mkern-8mu\mon{\mathfrak{p}^{r+t+1}}\), \emph{wenn \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_g\) eine Restbasis für \(\mathfrak{p}^{r}\)} \(\mkern-8mu\mon{\mathfrak{p}^{r+1}}\) \emph{darstellen.} Die \(g\) Zahlen \(\beta_1\gamma\), \(\beta_2\gamma\), \(\ldots\), \(\beta_g\gamma\) gehören nämlich sämtlich dem Ideal \(\mathfrak{p}^{r+t}\) an. Soll aber die Kongruenz:
\[c_1\beta_1\gamma+c_2\beta_2\gamma+\cdots+c_g\beta_g\gamma\equiv 0 \pmod{\mathfrak{p}^{r+t+1}}\]
bestehen, so folgt, da \(\gamma\) die höchste Potenz \(\mathfrak{p}^{t}\) als Faktor hat:
\[c_1\beta_1+c_2\beta_2+\cdots+c_g\beta_g\equiv 0 \pmod{\mathfrak{p}^{r+1}};\]
also müssen alle \(c\equiv 0 \pmod{p}\) sein.

Der Begriff der Restbasis wird jetzt noch etwas erweitert. Es sei \(\mathfrak{p}^{e}\) die höchste in \(p\) aufgehende Potenz des Primideals \(\mathfrak{p}\): \emph{Ein System von \(eg\) Zahlen \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_{eg}\) aus \(\mathfrak{p}^{r}\) soll eine Restbasis für \(\mathfrak{p}^{r}\)} \(\mkern-8mu\mon{\mathfrak{p}^{r+e}}\) \emph{heißen, wenn die Kongruenz:}
\[\EqKey{or-eq-284-10}c_1\beta_1+c_2\beta_2+\cdots+c_{eg}\beta_{eg}\equiv 0 \pmod{\mathfrak{p}^{r+e}}\tag{10}\] \NFolio{FR3}{95}\emph{in rationalen ganzen Zahlen \(c\) nur so erfüllbar ist, daß alle \(c\equiv 0 \pmod{p}\) sind}\Fn{Man beachte sogleich, daß eine Abänderung eines \(c\mon{p}\) die Abänderung von \(c\beta\mon{\mathfrak{p}^{r+e}}\) zur Folge hat.}. Es ist leicht, eine solche Basis zu bilden. Wir wählen nämlich die \(e\) Basen:
\[\left\{\begin{array}{rlll} \beta_1, \beta_2, \ldots, \beta_g & \text{für} & \mathfrak{p}^{r} & \pmod{\mathfrak{p}^{r+1}},\\ \beta_{g+1}, \beta_{g+2}, \ldots, \beta_{2g} & \text{für} & \mathfrak{p}^{r+1} & \pmod{\mathfrak{p}^{r+2}},\\ \hdotsfor{4},\\ \beta_{(e-1)g+1}, \ldots, \beta_{eg} & \text{für} & \mathfrak{p}^{r+e-1} & \pmod{\mathfrak{p}^{r+e}}. \end{array}\right.\tag{11}\]
Dann haben wir in \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_{eg}\) eine Restbasis für \(\mathfrak{p}^{r}\mon{\mathfrak{p}^{r+e}}\). Soll nämlich für diese \(\beta\) die Kongruenz \Go{or-eq-284-10}{(10)} gelten, so gilt auch, da \(e\geqq 1\) ist:
\[\EqKey{or-eq-284-12}c_1\beta_1+c_2\beta_2+\cdots+c_g\beta_g\equiv 0 \pmod{\mathfrak{p}^{r+1}},\tag{12}\]
so daß die \(g\) Zahlen \(c_1\), \(c_2\), \(\ldots\), \(c_g\) durch \(p\) teilbar sind. Die in \Go{or-eq-284-12}{(12)} links stehende Summe ist dann sogar durch \(\mathfrak{p}^{r+e}\) teilbar, so daß wir die \(g\) ersten Glieder in \Go{or-eq-284-10}{(10)} fortlassen können. Aus der so gekürzten Kongruenz \Go{or-eq-284-10}{(10)} folgt dann:
\[\EqKey{or-eq-284-13}c_{g+1}\beta_{g+1}+\cdots+c_{2g}\beta_{2g}\equiv 0 \pmod{\mathfrak{p}^{r+2}},\tag{13}\]
so daß auch alle Zahlen \(c_{g+1}\), \(\ldots\), \(c_{2g}\) durch \(p\) teilbar sind und also die Kongruenz \Go{or-eq-284-13}{(13)} auch \(\mkern-8mu\mon{\mathfrak{p}^{r+e}}\) besteht. Durch Fortsetzung der Betrachtung sieht man, daß in \Go{or-eq-284-10}{(10)} alle \(c\) durch \(p\) teilbar sein müssen. Es folgt nun unmittelbar weiter, daß für irgend eine solche Restbasis \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_{eg}\) die \(p^{eg}\) Zahlen:
\[c_1\beta_1+c_2\beta_2+\cdots+c_{eg}\beta_{eg},\quad c_1, c_2, \ldots, c_{eg}=0, 1, 2, \ldots, p-1\tag{14}\]
durchweg \(\mkern-8mu\mon{\mathfrak{p}^{r+e}}\) inkongruent sind und also ein volles Restsystem für \(\mathfrak{p}^{r}\mon{\mathfrak{p}^{r+e}}\) bilden: \emph{Für jede Zahl \(\alpha\) des Ideals \(\mathfrak{p}^{r}\) besteht in einer Restbasis \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_{eg}\) für \(\mathfrak{p}^{r}\mon{\mathfrak{p}^{r+e}}\) eine Kongruenz:}
\[\EqKey{or-eq-284-15}\alpha\equiv c_1\beta_1+c_2\beta_2+\cdots+c_{eg}\beta_{eg} \pmod{\mathfrak{p}^{r+e}},\tag{15}\]
\emph{wo die \(c\) bestimmte Zahlen des Systems 0, 1, 2, \(\ldots\), \(p-1\) sind oder, wie man auch sagen kann, \(\mkern-8mu\mon{p}\) eindeutig bestimmt sind.}

Da \(p\) durch die höchste Potenz \(\mathfrak{p}^{e}\) des Primideals \(\mathfrak{p}\) teilbar ist, so folgt als Zusatz: \emph{Bilden die \(eg\) Zahlen \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_{eg}\) eine Restbasis für \(\mathfrak{p}^{r}\)} \(\mkern-8mu\mon{\mathfrak{p}^{r+e}}\), \emph{so hat man in \(\beta_1p^{t}\), \(\beta_2p^{t}\), \(\ldots\), \(\beta_{eg}p^{t}\) eine Restbasis für das Ideal \(\mathfrak{p}^{r+te}\)} \(\mkern-8mu\mon{\mathfrak{p}^{r+(t+1)e}}\). Der Beweis ist genau so wie oben bei dem entsprechenden Satze über die damalige Restbasis \(\beta_1\gamma\), \(\beta_2\gamma\), \(\ldots\), \(\beta_g\gamma\).

Hieran schließt sich noch folgender Satz: \emph{In der Restbasis \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_{eg}\) für \(\mathfrak{p}^{r}\)} \(\mkern-8mu\mon{\mathfrak{p}^{r+e}}\) \emph{genügt jede Zahl \(\alpha\) des Ideals \(\mathfrak{p}^{r}\) in bezug auf den Modul \(\mathfrak{p}^{\nu}\) mit beliebig großem Exponenten \(\nu\) einer Kongruenz:}
\[\EqKey{or-eq-286-16}\alpha\equiv C_1\beta_1+C_2\beta_2+\cdots+C_{eg}\beta_{eg} \pmod{\mathfrak{p}^{\nu}}\tag{16}\]
\emph{mit rationalen ganzen Zahlen \(C\).} Zufolge \Go{or-eq-284-15}{(15)} hat man für \(\alpha\) zunächst eine Gleichung:
\[\EqKey{or-eq-286-17}\alpha=c_1\beta_1+c_2\beta_2+\cdots+c_{eg}\beta_{eg}+\alpha_1,\tag{17}\]
wo die \(c\) hier und weiterhin rationale ganze Zahlen sind und \(\alpha_1\) dem \NFolio{FR3}{96}Ideal \(\mathfrak{p}^{r+e}\) angehört. Für dieses Ideal aber haben wir in \(p\beta_1\), \(p\beta_2\), \(\ldots\), \(p\beta_{eg}\) eine Restbasis \(\mkern-8mu\mon{\mathfrak{p}^{r+2e}}\), so daß für \(\alpha_1\) eine Gleichung:
\[\alpha_1=c_1'p\beta_1+c_2'p\beta_2+\cdots+c_{eg}'p\beta_{eg}+\alpha_2\]
besteht mit einer Zahl \(\alpha_2\) aus \(\mathfrak{p}^{r+2e}\). Zur Darstellung dieser Zahl \(\alpha_2\) ziehen wir die Restbasis \(p^{2}\beta_1\), \(p^{2}\beta_2\), \(\ldots\), \(p^{2}\beta_{eg}\) für \(\mathfrak{p}^{r+2e}\mon{\mathfrak{p}^{r+3e}}\) heran und fahren so fort, bis wir zur Gleichung:
\[\alpha_t=c_1^{(t)}p^{t}\beta_1+c_2^{(t)}p^{t}\beta_2+\cdots+c_{eg}^{(t)}p^{t}\beta_{eg}+\alpha_{t+1}\]
mit einer Zahl \(\alpha_{t+1}\) des Ideals \(\mathfrak{p}^{r+(t+1)e}\) gelangen. Deshalb führt die Addition aller dieser Gleichungen von \Go{or-eq-286-17}{(17)} ab zur Kongruenz:
\[\alpha\equiv C_1\beta_1+C_2\beta_2+\cdots+C_{eg}\beta_{eg} \pmod{\mathfrak{p}^{r+(t+1)e}},\]
wo die ganzzahligen rationalen Koeffizienten \(C\) gegeben sind durch:
\[C_k=c_k+c_k'p+c_k''p^{2}+\cdots+c_k^{(t)}p^{t},\quad k=1, 2, \ldots, eg.\]
Man hat jetzt nur noch \(t\) so groß zu wählen, daß \(r+(t+1)e\geqq\nu\) ist, und hat damit die Kongruenz \Go{or-eq-286-16}{(16)} gewonnen.

Die vorstehenden Entwicklungen dehnen wir noch auf den Fall von Produkten der Potenzen verschiedener Primidealteiler von \(p\) aus. Die Zerlegung der Primzahl \(p\) im Körper \(\mathfrak{K}\) sei:
\[p=\mathfrak{p}_1^{e_1}\cdot\mathfrak{p}_2^{e_2}\cdots\mathfrak{p}_{\lambda}^{e_{\lambda}},\tag{18}\]
wobei, wenn \(g_k\) der Grad von \(\mathfrak{p}_k\) ist, die Gleichungen gelten:
\[N(\mathfrak{p}_k)=p^{g_k},\quad N(p)=p^{n},\quad n=\sum_{k=1}^{n}\Sic{43}e_kg_k,\tag{19}\]
unter \(n\) den Körpergrad verstanden. Ein Ideal \(\mathfrak{a}\) sei durch:
\[\mathfrak{a}=\mathfrak{p}_1^{r_1}\cdot\mathfrak{p}_2^{r_2}\cdots\mathfrak{p}_{\lambda}^{r_{\lambda}}\tag{20}\]
gegeben, wo die \(r\) beliebige nicht negative rationale ganze Zahlen sind. Bei jedem der \(\lambda\) Indizes \(k\) bilden wir eine Restbasis \(\beta_1^{(k)}\), \(\beta_2^{(k)}\), \(\ldots\), \(\beta_{e_kg_k}^{(k)}\) für das Ideal \(\mathfrak{p}_k^{r_k}\mon{\mathfrak{p}_k^{r_k+e_k}}\). Wir verstehen unter \(\gamma_k\) eine Zahl, die nicht durch \(\mathfrak{p}_k\), aber durch alle \((\lambda-1)\) übrigen Potenzen \(\mathfrak{p}_i^{r_i+e_i}\) teilbar ist. Alle \(n\) Zahlen:
\[\EqKey{or-eq-287-21}\gamma_k\beta_1^{(k)}, \gamma_k\beta_2^{(k)}, \ldots, \gamma_k\beta_{e_kg_k}^{(k)},\quad k=1, 2, \ldots, \lambda\tag{21}\]
gehören alsdann dem Ideal \(\mathfrak{a}\) an. \emph{Soll nun eine Kongruenz:}
\[\EqKey{or-eq-287-22}\sum_{k=1}^{\lambda}\left(c_1^{(k)}\gamma_k\beta_1^{(k)}+c_2^{(k)}\gamma_k\beta_2^{(k)}+\cdots+c_{e_kg_k}^{(k)}\gamma_k\beta_{e_kg_k}^{(k)}\right)\equiv 0 \pmod{p\cdot\mathfrak{a}}\tag{22}\]
\emph{mit rationalen ganzen Zahlen \(c\) bestehen, so ist dies nur in der Weise möglich, daß alle \(c\) durch \(p\) teilbar sind.} Da nämlich \(p\cdot\mathfrak{a}\) durch \(\mathfrak{p}_i^{r_i+e_i}\) für jeden Index \(i\) teilbar ist, so besteht die Kongruenz \Go{or-eq-287-22}{(22)} auch \(\mkern-8mu\mon{\mathfrak{p}_i^{r_i+e_i}}\). Zufolge der Auswahl der Zahlen \(\gamma\) kürzt sich die für diesen Modul genommene Kongruenz \Go{or-eq-287-22}{(22)} nach Forthebung des gegen den Modul teilerfremden Faktors \(\gamma_i\) auf:
\[c_1^{(i)}\beta_1^{(i)}+c_2^{(i)}\beta_2^{(i)}+\cdots+c_{e_ig_i}^{(i)}\beta_{e_ig_i}^{(i)}\equiv 0 \pmod{\mathfrak{p}_i^{r_i+e_i}}.\] \NFolio{FR3}{97}Nach den schon entwickelten Sätzen sind also die Zahlen \(c_1^{(i)}\), \(c_2^{(i)}\), \(\ldots\), \(c_{e_ig_i}^{(i)}\) für alle Indizes \(i=1,\penalty300  2,\penalty300  \ldots,\penalty300  \lambda\) tatsächlich durch \(p\) teilbar.

Wir wollen jetzt jedes System von \(n\) Zahlen \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_n\) des Ideals \(\mathfrak{a}\) als eine „Restbasis für \(\mathfrak{a}\mon{p\cdot\mathfrak{a}}\)“ bezeichnen, wenn die Kongruenz:
\[c_1\beta_1+c_2\beta_2+\cdots+c_n\beta_n\equiv 0 \pmod{p\cdot\mathfrak{a}}\]
in rationalen ganzen Zahlen \(c\) nur dadurch erfüllbar ist, daß alle \(c\) durch \(p\) teilbar sind. Solche Systeme von \(n\) Zahlen gibt es in \(\mathfrak{a}\); denn wir haben unter \Go{or-eq-287-21}{(21)} eines nachgewiesen Man schließt dann sofort wieder auf die Tatsache, daß von den \(p^{n}\) Zahlen:
\[c_1\beta_1+c_2\beta_2+\cdots+c_n\beta_n,\quad c_1, c_2, \ldots, c_n=0, 1, 2, \ldots, (p-1)\tag{23}\]
des Ideals \(\mathfrak{a}\) keine zwei \(\mkern-8mu\mon{p\cdot\mathfrak{a}}\) kongruent sind, und daß diese Zahlen somit als Repräsentanten für die \(N(p)=p^{n}\) inkongruenten Klassen verwendbar sind, in die die Zahlen von \(\mathfrak{a}\mon{p\cdot\mathfrak{a}}\) zerfallen. Es besteht demnach der Satz: \emph{Für jede Zahl \(\alpha\) von \(\mathfrak{a}\) gilt in einer Restbasis \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_n\) dieses Ideals} \(\mkern-8mu\mon{p\cdot\mathfrak{a}}\) \emph{eine Kongruenz:}
\[\EqKey{or-eq-288-24}\alpha\equiv c_1\beta_1+c_2\beta_2+\cdots+c_n\beta_n, \pmod{p\cdot\mathfrak{a}}\tag{24}\]
\emph{mit rationalen ganzen Koeffizienten \(c\), die} \(\mkern-8mu\mon{p}\) \emph{bestimmt sind.}

Wie oben können wir hieran noch folgenden Satz schließen: \emph{Ist in \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_n\) eine Restbasis für das Ideal \(\mathfrak{a}\)} \(\mkern-8mu\mon{p\cdot\mathfrak{a}}\) \emph{vorgelegt, so besteht für jede Zahl \(\alpha\) aus \(\mathfrak{a}\) bezüglich des Moduls \(p^{\nu}\) mit beliebig hohem Exponenten \(\nu\) eine Kongruenz:}
\[\EqKey{or-eq-289-25}\alpha\equiv C_1\beta_1+C_2\beta_2+\cdots+C_n\beta_n \pmod{p^{\nu}}\tag{25}\]
\emph{mit rationalen ganzen Koeffizienten \(C\).} Es folgt nämlich für \(\alpha\) zunächst aus \Go{or-eq-288-24}{(24)} eine Gleichung:
\[\EqKey{or-eq-289-26}\alpha=c_1\beta_1+c_2\beta_2+\cdots+c_n\beta_n+p\alpha_1,\tag{26}\]
wo hier und weiterhin die \(c\) rationale ganze Zahlen bedeuten und \(\alpha_1\) eine Zahl aus \(\mathfrak{a}\) ist. Wir haben demnach für diese Zahl \(\alpha_1\) eine Gleichung:
\[\alpha_1=c_1'\beta_1+c_2'\beta_2+\cdots+c_n'\beta_n+p\alpha_2,\]
wo auch \(\alpha_2\) in \(\mathfrak{a}\) enthalten ist. Wir stellen auch \(\alpha_2\) entsprechend dar und fahren so fort bis zu einer Gleichung:
\[\alpha_t=c_1^{(t)}\beta_1+c_2^{(t)}\beta_2+\cdots+c_n^{(t)}\beta_n+p\alpha_{t+1}.\]
Zu \Go{or-eq-289-26}{(26)} addieren wir alle die folgenden Gleichungen, nachdem wir sie bzw. mit \(p\), \(p^{2}\), \(\ldots\), \(p^{t}\) multipliziert haben. Gebrauchen wir die Bezeichnung \(C_k\) in demselben Sinne wie \Go{or-f-FR3-95}{S. 95} ff., so folgt:
\[\alpha=C_1\beta_1+C_2\beta_2+\cdots+C_n\beta_n+p^{t+1}\alpha_{t+1}\]
und damit, sofern wir nur \(t\geqq\nu-1\) wählen, das Bestehen einer Kongruenz \Go{or-eq-289-25}{(25)}.

\Head{\SecKey{1.3-s6}\HeadMark{1.3-h290}{§ 6. Primidealzerlegung des Partialführers f\_p}§ 6. Primidealzerlegung des Partialführers \(\mathfrak{f}_p\).}
Wir gehen jetzt auf die Zerlegung \Go{or-eq-217-1}{(1)} \Go{or-f-FR3-70}{S. 70} und die sich daselbst anschließenden Entwicklungen zurück und denken den Exponenten \(\nu\) von \(p\) für die nachfolgenden Zwecke stets ausreichend hoch gewählt. Bei \NFolio{FR3}{98}den \Go{or-f-FR3-71}{S. 71} eingeführten „charakteristischen Zahlen \(\gamma\)“ müssen wir hier zur Unterscheidung Doppelindizes anbringen, und zwar bezeichnen wir die charakteristischen Zahlen von \(\mathfrak{p}_k\) in bezug auf die Ringzahlen \(f_1(\theta)\), \(f_2(\theta)\), \(\ldots\), \(f_{\lambda}(\theta)\) mit \(\gamma_{k1}\), \(\gamma_{k2}\), \(\ldots\), \(\gamma_{k\lambda}\). Man erinnere sich, daß \(\gamma_{kk}\) mit \(\nu\) unbegrenzt wächst, während für die Zahlen \(\gamma_{ik}\) mit \(i\neq k\) von \(\nu\) unabhängige obere Schranken bestehen. Schreibt man:
\[\EqKey{or-eq-291-1}\gamma_{k1}+\gamma_{k2}+\cdots+\gamma_{k,k-1}+\gamma_{k,k+1}+\cdots+\gamma_{k\lambda}=\gamma_k,\tag{1}\]
so ist die Ringzahl:
\[G_k(\theta)=f_1(\theta)f_2(\theta)\cdots f_{k-1}(\theta)f_{k+1}(\theta)\cdots f_{\lambda}(\theta)\tag{2}\]
durch die höchste Potenz \(\mathfrak{p}_k^{\gamma_k}\) des Primideals \(\mathfrak{p}_k\) teilbar. Dagegen geht jeder andere Primidealteiler \(\mathfrak{p}_i\) von \(p\) in \(G_k(\theta)\) in einer Potenz auf, deren Exponent wegen der mitwirkenden charakteristischen Zahl \(\gamma_{ii}\) durch hinreichend hoch gewähltes \(\nu\) beliebig groß gemacht werden kann.

Alle Zahlen des Partialführers \(\mathfrak{f}_{\mathfrak{p}_k}=\mathfrak{p}_k^{\tau_k}\) sind nach \Go{or-f-FR3-92}{S. 92} \(\mkern-8mu\mon{\mathfrak{p}_k^{\nu}}\) mit Ringzahlen kongruent, wobei auch hier \(\nu\) ein beliebig hoher Exponent ist\Fn{Zur Unterscheidung bezeichnen wir das bisherige \(\nu\) als „den Exponenten \(\nu\) in \Go{or-eq-217-1}{(1)} \Go{or-f-FR3-70}{S. 70}“.}. Insbesondere sind also in jeder Zahlklasse von \(\mathfrak{f}_{\mathfrak{p}_k}\mon{\mathfrak{p}_k^{\tau_k+\iota_k}}\Sic{44}\) Ringzahlen vorhanden, und wir können demnach auch eine Restbasis für \(\mathfrak{f}_{\mathfrak{p}_k}=\mathfrak{p}_k^{\tau_k}\mon{\mathfrak{p}_k^{\tau_k+e_k}}\) aus lauter Ringzahlen:
\[F_1^{(k)}(\theta), F_2^{(k)}(\theta), \ldots, F_{n_k}^{(k)}(\theta),\quad n_k=e_kg_k\tag{3}\]
aufbauen. Wir bilden jetzt die \(n\) Ringzahlen:
\[\EqKey{or-eq-292-4}G_k(\theta)F_1^{(k)}(\theta), G_k(\theta)F_2^{(k)}(\theta), \ldots, G_k(\theta)F_{n_k}^{(k)}(\theta),\quad k=1, 2, \ldots, \lambda\tag{4}\]
und behaupten, daß sie eine Restbasis für das Ideal:
\[\EqKey{or-eq-292-5}\mathfrak{a}=\mathfrak{p}_1^{\gamma_1+\tau_1}\cdot\mathfrak{p}_2^{\gamma_2+\tau_2}\cdots\mathfrak{p}_{\lambda}^{\gamma_{\lambda}+\tau_{\lambda}}\tag{5}\]
\(\mkern-8mu\mon{p\cdot\mathfrak{a}}\) bilden. Soll nämlich die Kongruenz:
\[\sum_{k=1}^{\lambda}\left(c_1^{(k)}G_k(\theta)F_1^{(k)}(\theta)+\cdots+c_{n_k}^{(k)}G_k(\theta)F_{n_k}^{(k)}(\theta)\right)\equiv 0 \pmod{p\cdot\mathfrak{a}}\]
mit rationalen ganzen \(c\) bestehen, so gilt sie auch \(\mkern-8mu\mon{\mathfrak{p}_k^{e_k+\gamma_k+\tau_k}}\). Wurde nun der Exponent \(\nu\) in \Go{or-eq-217-1}{(1)} \Go{or-f-FR3-70}{S. 70} schon so groß gewählt, daß alle Zahlen \(G_1(\theta)\), \(\ldots\), \(G_{k-1}(\theta)\), \(G_{k+1}(\theta)\), \(\ldots\), \(G_{\lambda}(\theta)\) durch \(\mathfrak{p}_k^{e_k+\gamma_k+\tau_k}\) teilbar sind, so folgt:
\[\left(c_1^{(k)}F_1^{(k)}(\theta)+\cdots+c_{n_k}^{(k)}F_{n_k}^{(k)}(\theta)\right)G_k(\theta)\equiv 0 \pmod{\mathfrak{p}_k^{e_k+\gamma_k+\tau_k}}.\]
In \(G_k(\theta)\) aber geht \(\mathfrak{p}_k^{\gamma_k}\) als höchste Potenz auf. Es ist somit:
\[c_1^{(k)}F_1^{(k)}(\theta)+\cdots+c_{n_k}^{(k)}F_{n_k}^{(k)}(\theta)\equiv 0 \pmod{\mathfrak{p}_k^{\tau_k+e_k}},\]
so daß in der Tat die sämtlichen Zahlen \(c\equiv 0 \pmod{p}\) sein müssen.

Ist jetzt \(\varphi\) eine beliebige Zahl aus \(\mathfrak{a}\), und bedeutet \(\alpha\) irgend eine ganze Körperzahl, so gehört auch \(\varphi\alpha\) dem Ideal \(\mathfrak{a}\) an und gestattet nach dem Schlußsatz von \Go{or-1.3-s5}{§ 5} eine Kongruenz:
\[\varphi\alpha\equiv\sum_{k=1}^{\lambda}\left(C_1^{(k)}G_k(\theta)F_1^{(k)}(\theta)+\cdots+C_{n_k}^{(k)}G_k(\theta)F_{n_k}^{(k)}(\theta)\right) \pmod{p^{\nu}}\] \NFolio{FR3}{99}in der Restbasis \Go{or-eq-292-4}{(4)} mit rationalen ganzen \(C\) und beliebig hohem Exponenten \(\nu\). Somit ist \(\varphi\alpha\mon{p^{\nu}}\) einer Ringzahl kongruent. Nach dem an \Go{or-eq-276-11}{(11)} \Go{or-f-FR3-90}{S. 92}\Sic{45} angeschlossenen Satze gehört also jede Zahl \(\varphi\) von \(\mathfrak{a}\) dem Partialführer \(\mathfrak{f}_p\) an, \emph{so daß der Partialführer \(\mathfrak{f}_p\) ein Teiler des in} \Go{or-eq-292-5}{(5)} \emph{gebildeten Ideals \(\mathfrak{a}\) ist.}

Umständlicher ist der Nachweis, daß sogar \(\mathfrak{f}_p=\mathfrak{a}\) ist. Dies ist einleuchtend, sobald nachgewiesen ist, daß vom einzelnen Primideal \(\mathfrak{p}_k\) sicher die Potenz \(\mathfrak{p}_k^{\gamma_k+\tau_k}\) in \(\mathfrak{f}_p\) aufgeht. Da \(e_k\geqq 1\) ist, so gehört eine durch die höchste Potenz \(\mathfrak{p}_k^{e_k+\tau_k-1}\) von \(\mathfrak{p}_k\) teilbare Zahl sicher dem Ideal \(\mathfrak{f}_{\mathfrak{p}_k}=\mathfrak{p}_k^{\tau_k}\) an und ist nach \Go{or-eq-276-11}{(11)} \Go{or-f-FR3-92}{S. 92} \(\mkern-8mu\mon{\mathfrak{p}_k^{\nu}}\) mit beliebig hoch gewähltem \(\nu\) einer Ringzahl \(F_1(\theta)\) kongruent, die dann auch \(\mathfrak{p}_k^{e_k+\tau_k-1}\) als höchste Potenz von \(\mathfrak{p}_k\) enthält\Fn{Sofern \(\nu\) groß genug gewählt ist.}. Teilt man \(F_1(x)\) durch die Funktion \(n_k^{\text{ten}}\) Grades \(f_k(x)\), so ergebe sich:
\[F_1(x)=Q(x)f_k(x)+F(x),\]
wo \(F(x)\) einen Grad \(<n_k\) hat. Da durch ausreichend hoch gewählten Exponenten \(\nu\) in \Go{or-eq-217-1}{(1)} \Go{or-f-FR3-70}{S. 70} die Zahl \(f_k(\theta)\) durch eine höhere Potenz von \(\mathfrak{p}_k\) als \(\mathfrak{p}_k^{e_k+\tau_k-1}\) teilbar wird, so liefert auch die Funktion \(F(x)\) mit einem Grade \(<n_k\) eine Ringzahl \(F(\theta)\), die durch die höchste Potenz \(\mathfrak{p}_k^{e_k+\tau_k-1}\) von \(\mathfrak{p}_k\) teilbar ist. Wir dürfen überdies \(F(\theta)\) so gewählt denken, daß \(F(x)\not\equiv 0 \pmod{p}\) gilt. Ist nämlich \(\psi\) irgend eine durch die höchste Potenz \(\mathfrak{p}_k^{\tau_k-1}\) teilbare ganze Zahl, so ist bei beliebigem durch \(\mathfrak{p}_k\) nicht teilbaren ganzen \(\alpha\) auch \(\psi\cdot\alpha\) durch \(\mathfrak{p}_k^{\tau_k-1}\) und also \(p\psi\alpha\) durch \(\mathfrak{p}_k^{e_k+\tau_k-1}\) teilbar, wobei es sich beide Male um die höchste als Teiler auftretende Potenz von \(\mathfrak{p}_k\) handelt. Wendet man dann auf die Zahl \(p\psi\alpha\) die unmittelbar voraufgehende Überlegung an, und gelangt man dabei für jedes \(\psi\) und alle \(\alpha\) zu einer Funktion \(F(x)\), die \(\equiv 0 \pmod{p}\) ist, so setze man \(F(x)=pF_2(x)\) und erhält nach Fortlassung von \(p\) und entsprechender Reduktion des Moduls um \(\mathfrak{p}_k^{e_k}\) eine Kongruenz:
\[\EqKey{or-eq-294-6}\psi\alpha\equiv F_2(\theta) \pmod{\mathfrak{p}_k^{\nu-e_k}}\tag{6}\]
mit beliebig hoch wählbarem \(\nu\)\Fn{Man hat nur Sorge zu tragen, daß bei Wiederholung obiger Entwicklung auch \(f_k(\theta)\) durch \(\mathfrak{p}_k^{\nu}\) teilbar ist.}. Hiernach würde jede Zahl \(\psi\) dem Partialführer \(\mathfrak{f}_{\mathfrak{p}_k}\) angehören\Fn{Man beachte, daß für ein durch \(\mathfrak{p}_k\) teilbares \(\alpha\) eine Kongruenz \Go{or-eq-294-6}{(6)} mit Ringzahl \(F_2(\theta)\) stets besteht.}, so daß \(\mathfrak{f}_{\mathfrak{p}_k}\) nur gleich \(\mathfrak{p}_k^{\tau_k-1}\) wäre, was aber nicht der Fall ist. \emph{Wir dürfen demnach die Funktion \(F(x)\) eines Grades \(<n_k\) so gewählt denken, daß \(F(\theta)\) durch die höchste Potenz \(\mathfrak{p}_k^{e_k+\tau_k-1}\) von \(\mathfrak{p}_k\) teilbar ist und \(F(x)\not\equiv 0 \pmod{p}\) gilt.}

Man bilde nun das Produkt \(G_k(\theta)F(\theta)\). Den Exponenten \(\nu\) in \Go{or-eq-217-1}{(1)} \Go{or-f-FR3-70}{S. 70} nehme man so groß an, daß der erste Faktor \(G_k(\theta)\) für jeden Index \(i\neq k\) durch \(\mathfrak{p}_i^{e_i+\gamma_i+\tau_i}\) teilbar ist. Das Primideal \(\mathfrak{p}_k\) aber ist in \NFolio{FR3}{100}\(G_k(\theta)F(\theta)\) in der höchsten Potenz \(\mathfrak{p}_k^{\gamma_k+e_k+\tau_k-1}\) als Faktor enthalten. Man hat demnach in:
\[\eta=\frac{1}{p}G_k(\theta)F(\theta)\tag{7}\]
eine ganze Zahl des Ideals \(\frac{\mathfrak{a}}{\mathfrak{p}_k}\), die nicht im Ideal \(\mathfrak{a}\) enthalten ist. Dabei ist \(k\) ein beliebig gewählter unter den \(\lambda\) Indizes 1, 2, \(\ldots\), \(\lambda\). Wir gelangen zum Schluß, indem wir zeigen, daß \(\eta\) nicht in \(\mathfrak{f}_p\) enthalten sein kann. Wäre nämlich \(\eta\) in \(\mathfrak{f}_p\) enthalten, so würde eine Kongruenz:
\[\eta=\frac{1}{p}G_k(\theta)F(\theta)\equiv F_3(\theta) \pmod{p^{\nu}}\]
mit einer Ringzahl \(F_3(\theta)\) und beliebig hohem \(\nu\) bestehen, wobei man den Grad von \(F_3(x)\) kleiner als \(n\) annehmen darf. Es würde folgen:
\[G_k(\theta)F(\theta)\equiv pF_3(\theta) \pmod{p^{\nu+1}},\]
und man hätte nach \Go{or-f-FR3-70}{S. 70} (Schlußsatz von \Go{or-1.2-s13}{§ 13}) die identische Kongruenz:
\[G_k(x)F(x)\equiv pF_3(x) \pmod{p^{\nu+1-\iota}},\]
wo in der Tat auch links das ausgerechnete Produkt einen Grad \(<n\) hat. Diese Kongruenz kann aber nicht bestehen, da \(G_k(x)\) primär ist und \(F(x)\not\equiv 0 \pmod{p}\) gilt. Die in \(\frac{\mathfrak{a}}{\mathfrak{p}_k}\) enthaltene Zahl \(\eta\) kann also für keinen Index \(k\) in \(\mathfrak{f}_p\) vorkommen, so daß \(\mathfrak{f}_p\) nicht schon durch eines der \(\lambda\) Ideale \(\frac{\mathfrak{a}}{\mathfrak{p}_k}\) teilbar sein\Sic{46} kann. Es entsteht demnach der Satz: \emph{Der Partialführer \(\mathfrak{f}_p\) besitzt die Primidealzerlegung:}
\[\EqKey{or-eq-295-8}f_p\Sic{47}=\mathfrak{p}_1^{\gamma_1+\tau_1}\cdot\mathfrak{p}_2^{\gamma_2+\tau_2}\cdots\mathfrak{p}_{\lambda}^{\gamma_{\lambda}+\tau_{\lambda}}\tag{8}\]
\emph{und damit auch die Zerlegung:}
\[\EqKey{or-eq-295-9}\mathfrak{f}_p=\mathfrak{f}_{\mathfrak{p}_1}\cdot\mathfrak{f}_{\mathfrak{p}_2}\cdots\mathfrak{f}_{\mathfrak{p}_{\lambda}}\cdot\mathfrak{p}_1^{\gamma_1}\cdot\mathfrak{p}_2^{\gamma_2}\cdots\mathfrak{p}_{\lambda}^{\gamma_{\lambda}},\tag{9}\]
\emph{wo \(\mathfrak{f}_{\mathfrak{p}}\) die zu den verschiedenen Primteilern \(\mathfrak{p}\) von \(p\) gehörenden Partialführer des Ringes \(\mathfrak{O}\) sind und die Exponenten \(\gamma\) sich nach dem Gesetz} \Go{or-eq-291-1}{(1)} \emph{aus den charakteristischen Zahlen \(\gamma_{ik}\) berechnen.}

\Head{\SecKey{1.3-s7}\HeadMark{1.3-h296}{§ 7. Merkmal eines ständigen Indexteilers p}§ 7. Merkmal eines ständigen Indexteilers \(p\).}
Es sei wieder \(\mathfrak{p}\) irgend einer der \(\lambda\) Primidealteiler von \(p\), und \(g\) bedeute den Grad von \(\mathfrak{p}\). Nach \Go{or-eq-114-7}{(7)} \Go{or-f-FR3-35}{S. 35} genügt jede ganze Zahl \(\theta\) von \(\mathfrak{K}\) der Kongruenz:
\[\EqKey{or-eq-297-1}x^{p^{g}}-x\equiv 0 \pmod{\mathfrak{p}}.\tag{1}\]
Die in \Go{or-eq-297-1}{(1)} links stehende Funktion ist zufolge \Go{or-f-FR3-51}{S. 51} nach dem Modul \(p\) kongruent mit dem Produkt aller primären Primfunktionen \(\mkern-8mu\mon{p}\), deren Grade in \(g\) aufgehen. Es sei \(P(x)\) eine nach \Go{or-f-FR3-52}{S. 52} sicher existierende primäre Primfunktion des Grades \(g\) selbst. Es gilt dann:
\[x^{p^{g}}-x\equiv P(x)Q(x) \pmod{p},\tag{2}\] \NFolio{FR3}{101}unter \(Q(x)\) das Produkt der übrigen primären Primfunktionen \(\mkern-8mu\mon{p}\) verstanden, deren Grade in \(g\) aufgehen. Für jede ganze Körperzahl \(\theta\) folgt:
\[\theta^{p^{g}}-\theta\equiv P(\theta)Q(\theta)\equiv 0\Sic{48} \pmod{p}\]
und also, da \(\mathfrak{p}\) in \(p\) aufgeht:
\[P(\theta)Q(\theta)\equiv 0 \pmod{\mathfrak{p}}.\tag{3}\]
Nun haben nach dem zweiten Satze von \Go{or-f-FR3-33}{S. 33} die Kongruenzen:
\[\EqKey{or-eq-297-4}P(x)\equiv 0,\quad Q(x)\equiv 0 \pmod{\mathfrak{p}}\tag{4}\]
höchstens \(g\) bzw. \((p^{g}-g)\) inkongruente Lösungen, und da sie zusammen \(p^{g}\mon{\mathfrak{p}}\) inkongruente Lösungen haben, so kommt beiden Kongruenzen \Go{or-eq-297-4}{(4)} die Höchstzahl inkongruenter Lösungen zu.

Unter den \(g\) Lösungen der ersten Kongruenz \Go{or-eq-297-4}{(4)} wählen wir eine, \(\theta\), aus, die wir dann noch um eine durch \(\mathfrak{p}\) teilbare Zahl ändern dürfen. Hiervon machen wir Gebrauch, falls etwa \(P(\theta)\) auch durch \(\mathfrak{p}^{2}\) teilbar sein sollte. In diesem Falle verstehen wir unter \(\eta\) eine durch \(\mathfrak{p}\), aber nicht durch \(\mathfrak{p}^{2}\) teilbare Zahl und setzen \(\theta'=\theta+\eta\). Man hat:
\[P(\theta')=P(\theta+\eta)=P(\theta)+\eta P'(\theta)+\eta^{2}P''(\theta)+\cdots,\]
wo \(P'(x)\), \(P''(x)\), \(\ldots\) Funktionen (d. h rationale ganze ganzzahlige Funktionen) von \(x\) sind. Im fraglichen Falle folgt:
\[\EqKey{or-eq-298-5}P(\theta')\equiv\eta P'(\theta) \pmod{\mathfrak{p}^{2}}.\tag{5}\]
Man kann nun leicht folgenden Zwischensatz zeigen: \emph{Ist \(F(x)\) eine beliebige Funktion, und gilt für irgend eine Lösung \(\theta\) der ersten Kongruenz} \Go{or-eq-297-4}{(4)} \emph{die Kongruenz:}
\[\EqKey{or-eq-298-6}F(\theta)\equiv 0 \pmod{\mathfrak{p}},\tag{6}\]
\emph{so ist diese genau gleichbedeutend mit der Funktionenkongruenz:}
\[\EqKey{or-eq-298-7}F(x)\equiv 0 \quad (\operatorname{modd} p, P).\FnM{or4}\tag{7}\]\FnT{or4}{Der Satz kam für Primzahlen \(p\) „erster“ Art schon S. 54 zur Benutzung.}
Aus \Go{or-eq-298-7}{(7)} folgt nämlich \Go{or-eq-298-6}{(6)} unmittelbar, da \(P(\theta)\equiv 0 \pmod{\mathfrak{p}}\) gilt und \(p\) durch \(\mathfrak{p}\) teilbar ist. Gilt aber \Go{or-eq-298-6}{(6)} und würde \(F(x)\) nicht \(\mkern-8mu\mon{p}\) durch die Primfunktion \(P(x)\) teilbar sein, so wären \(F(x)\) und \(P(x)\) teilerfremd, und wir könnten nach \Go{or-f-FR3-39}{S. 39} zwei Funktionen \(g(x)\) und \(h(x)\) in Übereinstimmung mit:
\[g(x)F(x)+h(x)P(x)\equiv 1 \pmod{p}\]
wählen. Hieraus würde \(g(\theta)F(\theta)\equiv 1 \pmod{\mathfrak{p}}\) folgen, was der Annahme \Go{or-eq-298-6}{(6)} widerspricht. Aus dem damit bewiesenen Zwischensatz folgt, daß \(P'(\theta)\not\equiv 0 \pmod{\mathfrak{p}}\) ist; denn der Grad von \(P'(x)\) ist \(<g\), und also gilt \(P'(x)\not\equiv 0\) \((\operatorname{modd} p, P)\). Aus \Go{or-eq-298-5}{(5)} folgt \(P(\theta')\not\equiv 0 \pmod{\mathfrak{p}^{2}}\). Man kann demnach die Zahl \(\theta\) gleich so gewählt denken, daß \(P(\theta)\) zwar durch \(\mathfrak{p}\), aber nicht durch \(\mathfrak{p}^{2}\) teilbar ist.

Wir dürfen weiter \(\theta\) so gewählt annehmen, daß \(P(\theta)\) durch keinen weiteren Primidealteiler von \(p\) teilbar ist. Ist nämlich \(\mathfrak{q}\) das Produkt \NFolio{FR3}{102}dieser weiteren Primteiler, so können wir eine durch \(\mathfrak{p}^{2}\) teilbare Zahl \(\zeta\) so wählen, daß \(\theta'=\theta+\zeta\) einer beliebig vorgeschriebenen Klasse \(\mkern-8mu\mon{\mathfrak{q}}\) angehört (vgl. \Go{or-f-FR3-26}{S. 26} und den ersten Satz in \Go{or-1.1-s19}{§ 19}, \Go{or-f-FR3-33}{S. 33}). Also kann \(\theta'\), wenn \(\mathfrak{p}'\) irgend eines der in \(\mathfrak{q}\) zusammengefaßten Primideale ist, \(\mkern-8mu\mon{\mathfrak{p}'}\) in eine beliebige Klasse gebracht werden. Unter den \(p^{g'}\) Klassen \(\mkern-8mu\mon{\mathfrak{p}'}\) gibt es aber sicher solche, für welche \(P(\theta')\) nicht durch \(\mathfrak{p}'\) teilbar ist\Fn{Wäre nämlich \(P(x)\equiv 0 \pmod{\mathfrak{p}'}\) für alle \(p^{g'}\) Reste \(\mkern-8mu\mon{\mathfrak{p}'}\) erfüllt, so wäre \(g\geqq p^{g'}\), und wir hätten eine Gleichung: \[P(x)=Q(x)(x^{p^{g'}}-x)+R(x)\] mit „Funktionen“ \(Q(x)\) und \(R(x)\). Es würde auch \(R(x)\equiv 0 \pmod{\mathfrak{p}'}\) für alle \(p^{g'}\) Reste \(\mkern-8mu\mon{\mathfrak{p}'}\) zutreffen, so daß \(R(x)\) wegen seines Grades \(\mkern-8mu\mon{\mathfrak{p}'}\) und also auch \(\mkern-8mu\mon{p}\) identisch verschwindet. Dann aber wäre \(P(x)\mon{p}\) reduzibel.}. Man kann demnach die ganze Zahl \(\theta\) so wählen, daß \(P(\theta)\) durch \(\mathfrak{p}\), aber weder durch \(\mathfrak{p}^{2}\) noch durch einen weiteren Primidealteiler von \(p\) teilbar ist. Daß wir dabei schließlich \(\theta\) als primitive Zahl des Körpers \(\mathfrak{K}\) gewählt denken können, geht aus der Betrachtung von \Go{or-f-FR3-87}{S. 87} ff. hervor.

Wir verstehen nunmehr unter \(f(x)=0\) die irreduzibele Gleichung \(n^{\text{ten}}\) Grades, der die ganze Zahl \(\theta\) genügt. Dann gilt zufolge \Go{or-eq-298-6}{(6)} und \Go{or-eq-298-7}{(7)} für die primäre Funktion \(f(x)\) die Kongruenz:
\[\EqKey{or-eq-300-8}f(x)\equiv P(x)^{e}\cdot G(x) \pmod{p},\tag{8}\]
wo der Exponent \(e\geqq 1\) ist und so groß angenommen werden soll, daß die Funktion \(G(x)\mon{p}\) nicht durch \(P(x)\) teilbar ist. Nach dem zweiten Satze von \Sp{Schönemann} (\Go{or-f-FR3-65}{S. 65} ff.) folgt für jede Potenz \(p^{\nu}\), deren Exponenten \(\nu\) wir zur Verwendbarkeit des Hauptsatzes von \Go{or-f-FR3-77}{S. 77} sogleich größer als die daselbst erklärte Anzahl \(\delta\) wählen, eine Zerlegung von \(f(x)\):
\[\EqKey{or-eq-300-9}f(x)\equiv P^{(\nu)}(x)\cdot G^{(\nu)}(x) \pmod{p^{\nu}}\tag{9}\]
mit den Bedingungen:
\[\EqKey{or-eq-300-10}P^{(\nu)}(x)\equiv P(x)^{e},\quad G^{(\nu)}(x)\equiv G(x) \pmod{p}.\tag{10}\]

Das bisher mit \(\mathfrak{p}\) bezeichnete Primideal werde jetzt genauer \(\mathfrak{p}_k\) genannt und sei unter den Primidealteilern von \(p\) beliebig ausgewählt. Aus der Zerlegung \Go{or-eq-300-9}{(9)} von \(f(x)\) können wir durch weitere Zerlegung der beiden rechts stehenden Funktionen in \(\mkern-8mu\mon{p^{\nu}}\) irreduzibele Faktoren eine Darstellung von \(f(x)\) in der Gestalt \Go{or-eq-233-11}{(11)} \Go{or-f-FR3-77}{S. 77}:
\[\EqKey{or-eq-301-11}f(x)\equiv f_1(x)\cdot f_2(x)\cdots f_{\lambda}(x) \pmod{p^{\nu}}\tag{11}\]
herstellen. Dabei muß jeder einzelne Faktor \(f_i(x)\) mit \(i\neq k\) notwendig aus \(G^{(\nu)}(x)\) hervorgehen; denn \(P^{(\nu)}(\theta)\) ist zufolge \Go{or-eq-300-10}{(10)} ebensowenig wie \(P(\theta)\) durch \(\mathfrak{p}_i\) teilbar. Für \(P^{(\nu)}(x)\) bleibt allein der irreduzibele Faktor \(f_k(x)\) übrig, und in der Tat ist ja \(P^{(\nu)}(\theta)\) durch \(\mathfrak{p}_k\) teilbar. \emph{Somit ist \(P^{(\nu)}(x)\)} \(\mkern-8mu\mon{p^{\nu}}\) \emph{irreduzibel und liefert den zum Primideal \(\mathfrak{p}_k\) gehörenden Faktor \(f_k(x)\) in der Zerlegung} \Go{or-eq-301-11}{(11)} \emph{von \(f(x)\).}

Hieraus folgt weiter, daß der Grad \(eg_k\) von \(P^{(\nu)}(x)\) gleich dem Grade \(n_k=e_kg_k\) von \(f_k(x)\) ist. \emph{Der Exponent \(e\) in} \Go{or-eq-300-8}{(8)} \emph{ist gleich dem Exponenten \(e_k\) der höchsten in \(p\) aufgehenden Potenz \(\mathfrak{p}_k^{e_k}\) des Primideals \(\mathfrak{p}_k\).} \NFolio{FR3}{103}Zufolge \Go{or-eq-300-10}{(10)} hat man für den zum Primideal \(\mathfrak{p}_k\) gehörenden Faktor \(f_k(x)\) der Zerlegung \Go{or-eq-301-11}{(11)} die Darstellung:
\[\EqKey{or-eq-302-12}f_k(x)=P(x)^{e_k}+pM(x),\tag{12}\]
wo \(M(x)\) eine „Funktion“ ist. Da sowohl \(P(\theta)^{e_k}\) wie auch \(p\) das Primideal \(\mathfrak{p}_k\) in der höchsten Potenz \(\mathfrak{p}_k^{e_k}\) enthalten, während \(f_k(\theta)\) bei ausreichend hoch gewähltem \(\nu\) durch eine beliebig hoch vorgeschriebene Potenz von \(\mathfrak{p}_k\) teilbar ist, so ist \(M(\theta)\) nicht durch \(\mathfrak{p}_k\) teilbar und also \(M(x)\not\equiv 0\) \((\operatorname{modd} p, P)\). Unter Zusammenfassung aller Ergebnisse notieren wir den Satz: \emph{Man kann eine primitive ganze Zahl \(\theta\) mit der Gleichung \(f(x)=0\) aus \(\mathfrak{K}\) so auswählen, daß in der Zerlegung} \Go{or-eq-301-11}{(11)} \emph{von \(f(x)\) in primäre irreduzibele Faktoren} \(\mkern-8mu\mon{p^{\nu}}\) \emph{der zu dem ausgewählten Primideal \(\mathfrak{p}_k\) gehörende Faktor \(f_k(x)\) die Gestalt} \Go{or-eq-302-12}{(12)} \emph{hat, wobei \(P(x)\) irgend eine Primfunktion} \(\mkern-8mu\mon{p}\) \emph{des Grades \(g_k\) ist, \(M(x)\)} \(\mkern-8mu\mon{p}\) \emph{nicht durch \(P(x)\) teilbar ist und auch die übrigen irreduzibelen Faktoren \(f_i(x)\)} \(\mkern-8mu\mon{p}\) \emph{nicht durch \(P(x)\) teilbar sind.} Man wolle sich nur erinnern, daß das Produkt dieser \((\lambda-1)\) übrigen Faktoren \(f_i(x)\mon{p^{\nu}}\) mit \(G^{(\nu)}(x)\) kongruent ist, und daß \(G^{(\nu)}(x)\mon{p}\) mit der durch \(P(x)\) nicht teilbaren Funktion \(G(x)\) kongruent ist. Übrigens merke man noch an, daß das Primideal \(\mathfrak{p}_k\) als größter gemeinschaftlicher Teiler von \(p\) und \(P(\theta)\) in der Gestalt:
\[\mathfrak{p}_k=[p, P(\theta)]\tag{13}\]
geschrieben werden kann\Fn{Zum Verständnis dieser Entwicklungen diene noch folgende Bemerkung: Das hier gewählte \(\theta\) genügt entgegen dem im letzten Teile des Paragraphen gewählten \(\theta_k\) auch schon bezüglich der von \(\mathfrak{p}_k\) verschiedenen Primidealteiler von \(p\) gewissen Bedingungen. Die Folge ist hier, daß die \(\mkern-8mu\mon{p^{\nu}}\) irreduzibelen Faktoren \(f_i(x)\) mit \(i\neq k\) der Bedingung \(f_i(x)\not\equiv 0\) \((\operatorname{modd} p, P)\) genügen. Diese \(f_i(x)\) sind nach dem ersten Satze von \Go{or-f-FR3-68}{S. 68} \(\mkern-8mu\mon{p}\) mit Potenzen von Primfunktionen kongruent. Bei den letzteren Primfunktionen kann der Grad \(g\) von \(P(x)\) sehr wohl nochmals auftreten. Es müssen also für den Grad \(g\) mindestens zwei primäre Primfunktionen existieren, was auch leicht aus den Entwicklungen von \Go{or-f-FR3-50}{S. 50} ff. hervorgeht.}.

Man bilde jetzt die \(n_k=e_kg_k\) ganzen Zahlen:
\[\EqKey{or-eq-303-14}\theta^{l}P(\theta)^{m},\quad l=0, 1, 2, \ldots, (g_k-1);\quad m=0, 1, 2, \ldots, (e_k-1).\tag{14}\]
Soll die Kongruenz:
\[\EqKey{or-eq-303-15}\sum_{l, m}c_{lm}\theta^{l}P(\theta)^{m}\equiv 0 \pmod{\mathfrak{p}_k^{e_k}}\tag{15}\]
mit rationalen ganzen Koeffizienten \(c\) gelten, so müssen alle \(c\) durch \(p\) teilbar sein. Da nämlich \(P(\theta)\) durch \(\mathfrak{p}_k\) teilbar ist, so folgt aus \Go{or-eq-303-15}{(15)}:
\[\sum_{l}c_{l0}\theta^{l}\equiv 0 \pmod{\mathfrak{p}_k}.\]
Nach \Go{or-eq-298-6}{(6)} und \Go{or-eq-298-7}{(7)} ist also:
\[\sum_{l}c_{l0}x^{l}\equiv 0 \quad (\operatorname{modd} p, P),\] \NFolio{FR3}{104}und da der Grad der hier links stehenden Funktion \(<g_k\) ist, so ist sie \(\equiv 0 \pmod{p}\), d. h. die \(g_k\) Zahlen \(c_{lo}\) sind durch \(p\) teilbar. Dann folgt weiter, da \(P(\theta)\) nicht durch \(\mathfrak{p}_k^2\) teilbar ist, aus \Go{or-eq-303-15}{(15)}:
\[\sum_{l>o,\,m}\Sic{49} c_{lm}\theta^l P(\theta)^{m-1}\equiv 0 \quad \mon\Sic{50}{\mathfrak{p}_k^{e_k-1}}),\]
woraus man für \(e_k>1\) in derselben Art die \(g_k\) Zahlen \(c_{l1}\) durch \(p\) teilbar findet. Durch Fortsetzung der gleichen Überlegung findet man, daß in der Tat alle \(c\) in \Go{or-eq-303-15}{(15)} durch \(p\) teilbar sind. Die \(n_k\) Zahlen \Go{or-eq-303-14}{(14)} bilden hiernach eine Restbasis für \(\mathfrak{e}\mon{\mathfrak{p}_k^{e_k}}\). Nach dem Satze \Go{or-eq-286-16}{(16)} \Go{or-f-FR3-95}{S. 95} ist somit jede ganze Körperzahl \(\alpha\mon{\mathfrak{p}_k^{\nu}}\) mit beliebig hohem \(\nu\) in der Gestalt:
\[\alpha\equiv\sum_{l,\,m} C_{lm}\theta^l P(\theta)^m \pmod{\mathfrak{p}^{\nu}}\Sic{51}\tag{16}\]
mit rationalen ganzen \(C\) darstellbar, d. h. jede ganze Körperzahl \(\alpha\) ist \(\mkern-8mu\mon{\mathfrak{p}^{\nu}}\Sic{52}\) mit einer Zahl des zu \(\theta\) gehörenden Zahlringes \(\mathfrak{O}\) kongruent. \emph{Der zum Primideal \(\mathfrak{p}_k\) gehörende Partialführer \(\mathfrak{f}_{\mathfrak{p}_k}\) des Ringes \(\mathfrak{O}\) enthält demnach die Zahl \(1\) und ist also das Einheitsideal \(\mathfrak{e}\).}

Ist \(e_k=1\), so erreichen wir den vorstehenden Satz auch dann, wenn wir unter Beibehaltung aller übrigen Bestimmungen gestatten, \emph{daß \(P(\theta)\) auch durch \(\mathfrak{p}^2\Sic{53}\) teilbar sein darf.} Durch Wiederholung der obigen Überlegung gelangt man im Falle \(e_k=1\) zur Gleichung:
\[f_k(x)=P(x)+pM(x)\tag{17}\]
für den \(\mkern-8mu\mon{p^{\nu}}\) irreduzibelen Faktor \(f_k(x)\) der Zerlegung \Go{or-eq-301-11}{(11)}. \emph{Jetzt kann dann auch die Kongruenz \(M(x)\equiv 0\ (\operatorname{modd} p, P)\) zutreffen.} Der Beweis, \emph{daß der Partialführer \(\mathfrak{f}_{\mathfrak{p}_k}=\mathfrak{e}\) ist}, gründet sich auf die Tatsache, daß man jetzt bereits in \(1\), \(\theta\), \(\theta^2\), \(\cdots\), \(\theta^{g_k-1}\) eine Restbasis für \(\mathfrak{e}\) in bezug auf den Modul \(\mathfrak{p}_k^{e_k}=\mathfrak{p}_k\) hat.

Das gewonnene Ergebnis ist umkehrbar: \emph{Ist für irgend eine primitive ganze Zahl \(\theta\) aus \(\mathfrak{K}\) mit der Gleichung \(f(x)=0\) der Partialführer \(\mathfrak{f}_{\mathfrak{p}_k}\) des zu \(\theta\) gehörenden Ringes \(\mathfrak{O}\) für das Primideal \(\mathfrak{p}_k\) dem Einheitsideal \(\mathfrak{e}\) gleich, so läßt sich der zu \(\mathfrak{p}_k\) gehörende irreduzibele Faktor \(f_k(x)\) in der Zerlegung von \(f(x)\mon{p^{\nu}}\) in der Gestalt \Go{or-eq-302-12}{(12)} darstellen, wobei jedoch nur im Falle \(e_k>1\) notwendig die Bedingungen:}
\[\EqKey{or-eq-305-18}P(\theta)\equiv 0 \pmod{\mathfrak{p}_k},\quad P(\theta)\not\equiv 0 \pmod{\mathfrak{p}_k^2}\tag{18}\]
\emph{und für \(M(x)\) die Bedingung:}
\[\EqKey{or-eq-305-19}M(x)\not\equiv 0\quad (\operatorname{modd} p, P)\tag{19}\]
\emph{gelten.} Nach dem ersten Satze von \Go{or-1.2-s12}{§ 12} (\Go{or-f-FR3-68}{S. 68}) ist \(f_k(x)\) als \(\mkern-8mu\mon{p^{\nu}}\) irreduzibel bezüglich des Moduls \(p\) mit der Potenz einer Primfunktion \(P(x)\) kongruent:
\[\EqKey{or-eq-305-20}f_k(x)\equiv P(x)^e \pmod{p}.\tag{20}\]
Da \(f_k(\theta)\) durch \(\mathfrak{p}_k\) teilbar ist, so genügt \(\theta\) der Kongruenz:
\[P(\theta)\equiv 0 \pmod{\mathfrak{p}_k},\] \NFolio{FR3}{105}befriedigt jedoch [vgl. \Go{or-eq-298-6}{(6)} und \Go{or-eq-298-7}{(7)}] keine Kongruenz niedrigeren Grades. Man hat demnach, wenn \(g\) der Grad von \(P(x)\) ist, \(\mkern-8mu\mon{\mathfrak{p}_k}\) genau \(p^g\) inkongruente Ringzahlen. Da aber wegen \(\mathfrak{f}_{\mathfrak{p}_k}=\mathfrak{e}\) jede ganze Körperzahl \(\mkern-8mu\mon{\mathfrak{p}_k}\) mit einer Ringzahl kongruent ist, so gilt \(p^g=p^{g_k}\) und also \(g=g_k\). Mithin ist, da der Grad von \(f_k(x)\) durch \(n_k=e_kg_k\) gegeben ist, zufolge \Go{or-eq-305-20}{(20)} notwendig \(eg_k=e_kg_k\), also \(e=e_k\). Wir gelangen somit zur Darstellung \Go{or-eq-302-12}{(12)} für \(f_k(x)\) zurück. Ist nun insbesondere \(e_k>1\), so ziehe man irgend eine durch \(\mathfrak{p}_k\), aber nicht durch \(\mathfrak{p}_k^2\) teilbare Körperzahl \(\alpha\) heran. Sie ist, da \(\mathfrak{f}_{\mathfrak{p}_k}=\mathfrak{e}\) gilt, \(\mkern-8mu\mon{\mathfrak{p}_k^{\nu}}\) bei beliebig hohem \(\nu\) mit einer Ringzahl \(G(\theta)\) kongruent. Für \(G(x)\) folgt dann wegen \(G(\theta)\equiv 0 \pmod{\mathfrak{p}_k}\) aus \Go{or-eq-298-6}{(6)} und \Go{or-eq-298-7}{(7)}:
\[G(x)\equiv 0\quad (\operatorname{modd} p, P)\]
und damit
\[G(\theta)=P(\theta)Q(\theta)+pR(\theta),\]
wo \(Q(x)\) und \(R(x)\) „Funktionen sind. Da \(p\) durch \(\mathfrak{p}_k^{e_k}\) teilbar ist, aber der Annahme gemäß \(G(\theta)\not\equiv 0 \pmod{\mathfrak{p}_k^2}\) gilt, so kann für \(e_k>1\) auch \(P(\theta)\) nicht durch \(\mathfrak{p}_k^2\) teilbar sein. Es folgen also die Bedingungen \Go{or-eq-305-18}{(18)} und dann wie oben die Bedingung \Go{or-eq-305-19}{(19)}.

Man gelangt hier unter Rückgang auf das am Anfang des Paragraphen gewählte \(\theta\) auch leicht zu einem neuen Beweise eines schon \Go{or-f-FR3-89}{S. 89} aufgestellten Satzes. Da \(P(\theta)\) durch keines der Primideale \(\mathfrak{p}_i\) mit \(i\neq k\) teilbar ist, so sind die \((\lambda-1)\) charakteristischen Zahlen \(\gamma_{k1}\), \(\gamma_{k2}\), \(\cdots\), \(\gamma_{k,k-1}\), \(\gamma_{k,k+1}\), \(\cdots\), \(\gamma_{k\lambda}\) durchweg gleich \(0\), also verschwindet auch ihre in \Go{or-eq-291-1}{(1)}, \Go{or-f-FR3-98}{S. 98} aufgestellte Summe \(\gamma_k\):
\[\EqKey{or-eq-306-21}\gamma_k=0.\tag{21}\]
Hieraus und aus \(\mathfrak{f}_{\mathfrak{p}_k}=\mathfrak{e}\) folgt auf Grund von \Go{or-eq-295-8}{(8)} und \Go{or-eq-295-9}{(9)}, \Go{or-f-FR3-100}{S. 100}, daß \(\mathfrak{f}_p\) nicht durch \(\mathfrak{p}_k\) teilbar ist. Dabei ist \(\mathfrak{p}_k\) ein beliebiger Primidealteiler der anfänglich gleichfalls nach Belieben ausgewählten rationalen Primzahl \(p\). Da nun zufolge \Go{or-eq-295-8}{(8)} \Go{or-f-FR3-100}{S. 100} das Primideal \(\mathfrak{p}_k\), sofern es überhaupt Indexteiler ist, nur in dem einen zugehörigen Faktor in \Go{or-eq-274-5}{(5)} \Go{or-f-FR3-91}{S. 91} rechts als Faktor auftreten kann, so finden wir, \emph{daß es für ein beliebiges Primideal \(\mathfrak{p}\) stets einen Zahlring \(\mathfrak{O}\) gibt, in dessen Führer \(\mathfrak{p}\) nicht aufgeht.} Hieraus folgerten wir bereits \Go{or-f-FR3-89}{S. 89} den wichtigen Satz, \emph{daß die Körperdifferente \(\mathfrak{d}\) der größte gemeinschaftliche Teiler aller Zahldifferenten \(d(\theta)\) des Körpers ist.}

Wir wählen jetzt für alle \(\lambda\) verschiedenen in \(p\) aufgehenden Primideale \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\cdots\), \(\mathfrak{p}_{\lambda}\) Primfunktionen \(P_1(x)\), \(P_2(x)\), \(\cdots\), \(P_{\lambda}(x)\), deren Grade \(g_1\), \(g_2\), \(\cdots\), \(g_{\lambda}\) mit denen der Primideale bzw. übereinstimmen\Fn{Die Primfunktionen \(P_1(x)\), \(P_2(x)\), \(\cdots\), \(P_{\lambda}(x)\) brauchen zunächst nicht durchweg voneinander verschieden zu sein, so daß ihrer Auswahl, da für jeden Grad Primfunktionen zur Verfügung stehen, keine Schwierigkeit entgegensteht.}. Zufolge der vorausgehenden Entwicklung können wir \(\lambda\) ganze Zahlen \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_{\lambda}\) aus \(\mathfrak{K}\) so herausgreifen, daß jede Zahl \(P_k(\theta_k)\) durch \(\mathfrak{p}_k\) teilbar ist, und \NFolio{FR3}{106}daß, wenigstens wenn \(e_k>1\) zutrifft, \(P_k(\theta_k)\not\equiv 0 \pmod{\mathfrak{p}_k^2}\) gilt. Da je zwei von den \(\lambda\) Idealen \(\mathfrak{p}_1^2\), \(\mathfrak{p}_2^2\), \(\cdots\), \(\mathfrak{p}_{\lambda}^2\) teilerfremd sind, so gibt es zufolge einer schon öfter durchgeführten Überlegung eine ganze Zahl \(\theta\), die den \(\lambda\) Kongruenzen:
\[\theta\equiv\theta_k \pmod{\mathfrak{p}_k^2},\quad k=1, 2, \cdots, \lambda\]
genügt. Diese Zahl \(\theta\) befriedigt dann zugleich alle \(\lambda\) Kongruenzen:
\[\EqKey{or-eq-307-22}P_k(\theta)\equiv 0 \pmod{\mathfrak{p}_k},\quad k=1, 2, \cdots, \lambda\tag{22}\]
sowie die weiteren Bedingungen:
\[\EqKey{or-eq-307-23}P_k(\theta)\not\equiv 0 \pmod{\mathfrak{p}_k^2},\tag{23}\]
so oft \(e_k>1\) ist. Auch dürfen wir \(\theta\) als eine primitive ganze Zahl von \(\mathfrak{K}\) gewählt denken.

Es sei nun \(f(x)=0\) die irreduzibele Gleichung \(n^{\text{ten}}\) Grades, der \(\theta\) genügt. Für hinreichend hoch gewählten Exponenten \(\nu\) kann man dann eine Zerlegung \Go{or-eq-301-11}{(11)} von \(f(x)\mon{p^{\nu}}\) in \(\lambda\) irreduzibele Faktoren \(f_1(x)\), \(f_2(x)\), \(\cdots\), \(f_{\lambda}(x)\) herstellen, die den \(\lambda\) Primidealen \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\cdots\), \(\mathfrak{p}_{\lambda}\) auf Grund des Hauptsatzes von \Go{or-f-FR3-77}{S. 77} zugeordnet sind. Wegen \Go{or-eq-307-22}{(22)} ist auf Grund von \Go{or-eq-298-6}{(6)} und \Go{or-eq-298-7}{(7)} die Funktion \(f_k(x)\) für jeden Index \(k\mon{p}\) durch die Primfunktion \(P_k(x)\) teilbar. Ist \(P_k(x)^e\) die höchste Potenz dieser Primfunktion, die in \(f_k(x)\mon{p}\) aufgeht, so gilt:
\[\EqKey{or-eq-308-24}f_k(x)\equiv P_k(x)^e G(x) \pmod{p},\tag{24}\]
wo \(G(x)\not\equiv 0\ (\operatorname{modd} p, P\Sic{54})\) ist. Hat man \(e_k=1\), so hat die Funktion \(f_k(x)\) den Grad \(n_k=g_k\), und dann ist in \Go{or-eq-308-24}{(24)}, da \(P_k(x)\) bereits den Grad \(g_k\) hat, notwendig \(e=1\) und \(G(x)\equiv 1 \pmod{p}\). Ist \(e_k>1\), so gilt die Bedingung \Go{or-eq-307-23}{(23)}. Da aus \Go{or-eq-308-24}{(24)}:
\[f_k(\theta)\equiv P_k(\theta)^e G(\theta) \pmod{\mathfrak{p}_k^{e_k}}\]
folgt, \(G(\theta)\not\equiv 0 \pmod{\mathfrak{p}_k}\) ist und \(P_k(\theta)^e\) durch \(\mathfrak{p}_k^e\) als höchste Potenz von \(\mathfrak{p}_k\) teilbar ist, während \(f_k(\theta)\) bei ausreichend groß gewähltem \(\nu\) sicher durch \(\mathfrak{p}_k^{e_k}\) teilbar ist, so ist notwendig \(e\geqq e_k\). Aus der Betrachtung der Grade der in \Go{or-eq-308-24}{(24)} links und rechts stehenden Funktionen ergibt sich \(e=e_k\), \(G(x)\equiv 1 \pmod{p}\) und also:
\[\EqKey{or-eq-308-25}f_k(x)\equiv P_k(x)^{e_k} \pmod{p},\quad f_k(x)=P_k(x)^{e_k}+pM_k(x).\tag{25}\]
Bei ausreichend großem \(\nu\) wird \(f_k(\theta)\) durch eine beliebig hoch gewählte Potenz von \(\mathfrak{p}_k\) teilbar; sie sei jedenfalls höher als die \(e_k^{\text{te}}\) Potenz. Dann kann \(pM_k(\theta)\) auch nur durch \(\mathfrak{p}_k^{e_k}\) teilbar sein, wenn \(e_k>1\) zutrifft. Es ist nun \(M_k(\theta)\not\equiv 0 \pmod{\mathfrak{p}_k}\), so daß die in \Go{or-eq-308-25}{(25)} eingeführte Funktion \(M_k(x)\mon{p}\) nicht durch \(P_k(x)\) teilbar ist. Man hat also als Ergebnis den Satz: \emph{Die Zerlegung \Go{or-eq-301-11}{(11)} der linken Seite \(f(x)\) der Gleichung für die ausgewählte primitive Zahl \(\theta\) von \(\mathfrak{K}\) läßt sich in die Gestalt kleiden:}
\[\EqKey{or-eq-308-26}f(x)\equiv\prod_{k=1}^{\lambda}\left(P_k(x)^{e_k}+pM_k(x)\right) \pmod{p^{\nu}},\tag{26}\] \NFolio{FR3}{107}\emph{wo die \(P_1(x)\), \(P_2(x)\), \(\cdots\), \(P_{\lambda}(x)\) die anfänglich willkürlich gewählten Primfunktionen \(\mkern-8mu\mon{p}\) der Grade \(g_1\), \(g_2\), \(\cdots\), \(g_{\lambda}\) sind und für die Funktionen \(M_k(x)\) in allen Fällen \(e_k>1\) die Bedingungen:}
\[M_k(x)\not\equiv 0\quad (\operatorname{modd} p, P_k)\tag{27}\]
\emph{zutreffen.}

Man zeigt nun genau wie oben [Formeln \Go{or-eq-303-14}{(14)} ff.], daß wir für jeden Index \(k\) in den \(n_k\) Zahlen:
\[\EqKey{or-eq-309-28}\theta^l P_k(\theta)^m,\quad l=0, 1, \cdots, (g_k-1);\quad m=0, 1, \cdots, (e_k-1)\tag{28}\]
eine Restbasis für \(\mathfrak{e}\mon{\mathfrak{p}_k^{e_k}}\) besitzen. Für \(e_k>1\) ist die Bedingung \Go{or-eq-307-23}{(23)} wesentlich. Für \(e_k=1\) haben wir schon in \(1\), \(\theta\), \(\theta^2\), \(\cdots\), \(\theta^{g_k-1}\) eine Restbasis, da man auf Grund von \Go{or-eq-298-6}{(6)} und \Go{or-eq-298-7}{(7)} sofort zeigt, daß:
\[c_0+c_1\theta+c_2\theta^2+\cdots+c_{g_k-1}\theta^{g_k-1}\equiv 0 \pmod{\mathfrak{p}_k}\]
in rationalen ganzen \(c\) nur besteht, wenn:
\[c_0+c_1x+c_2x^2+\cdots+c_{g_k-1}x^{g_k-1}\equiv 0\quad (\operatorname{modd} p, P_k)\]
gilt, wenn also (da \(P_k\) den Grad \(g_k\) hat) alle \(c\) durch \(p\) teilbar sind. Es folgt genau wie oben, daß für jeden Index \(k\) alle ganzen Zahlen von \(\mathfrak{K}\mon{\mathfrak{p}_k^{\nu}}\) bei beliebig hohem \(\nu\) mit Ringzahlen aus \(\mathfrak{O}(\theta)\)\Fn{Der Deutlichkeit halber schreiben wir \(J(\theta)\) als Index der Zahl \(\theta\) und \(\mathfrak{O}(\theta)\) als den zu \(\theta\) gehörenden Zahlring.} kongruent sind. Es besteht somit der Satz: \emph{In dem von uns hergestellten Zahlringe \(\mathfrak{O}(\theta)\) sind die Partialführer \(\mathfrak{f}_{\mathfrak{p}_1}\), \(\mathfrak{f}_{\mathfrak{p}_2}\), \(\cdots\), \(\mathfrak{f}_{\mathfrak{p}_{\lambda}}\) durchweg mit dem Einheitsideal \(\mathfrak{e}\) gleich.}

Man gelangt von hieraus unmittelbar zu der \Sp{Dedekind}schen Theorie über den Zusammenhang der höheren Kongruenzen mit den Primidealzerlegungen der rationalen Primzahlen zurück, die im vorigen Kapitel wenigstens teilweise dargestellt wurde. Die damals gegebenen Entwicklungen bezogen sich auf den Fall, daß \(p\) im Index \(J(\theta)\) nicht aufgeht. Es wurde \Go{or-f-FR3-57}{S. 57} über die Schwierigkeit berichtet, daß bereits bei kubischen Körpern \(\mathfrak{K}\) der Fall vorkommen kann, daß eine Primzahl \(p\) Teiler der Indizes \(J(\theta)\) \emph{aller} ganzer Zahlen von \(\mathfrak{K}\) ist. Solche Primzahlen \(p\) wollen wir jetzt „ständige Indexteiler“ nennen; für sie hatte \Sp{Dedekind} die Primidealzerlegung auf Grund der Theorie der höheren Kongruenzen nicht zu leisten vermocht.

Wir können jetzt unmittelbar auch den zweiten Teil der \Go{or-f-FR3-53}{S. 53} genannten \Sp{Dedekind}schen Arbeit erledigen, der ein Merkmal für einen ständigen Indexteiler \(p\) entwickelt. Ist \(p\) nicht ständiger Indexteiler, so wählen wir ein \(\theta\) von der Art, daß \(J(\theta)\) nicht durch \(p\) teilbar ist. Dann gilt der \Sp{Dedekind}sche Satz von \Go{or-f-FR3-57}{S. 57}, aus dem wegen der Verschiedenheit der Primfunktionen \(P_1\), \(P_2\), \(\cdots\), \(P_{\nu}\) jenes Satzes unmittelbar hervorgeht, \emph{daß die etwa durch \(A_g\) zu bezeichnende Anzahl der verschiedenen Primidealteiler des Grades \(g\) der Primzahl \(p\), die nicht „ständiger Indexteiler“} \NFolio{FR3}{108}\emph{ist, für keinen Grad \(g\) größer ist, als die Anzahl \(\chi(g)\) der verschiedenen Primfunktionen \(\mkern-8mu\mon{p}\) des Grades \(g\):}
\[\EqKey{or-eq-311-29}A_g\leqq\chi(g),\quad g=1, 2, \cdots, n\text{\FnM{or5}}.\tag{29}\]\par\nobreak \FnT{or5}{Die Anzahl \(\chi(g)\) ist unter \text{\Go{or-eq-164-5}{(5)}} S. 52 angegeben. Der Grad \(g\) eines Primideals des Körpers \(\mathfrak{K}\) ist natürlich nie \(>n\).}

Dieser Satz ist nun umkehrbar. Wir nehmen an, daß für eine vorgelegte Primzahl die Bedingungen \Go{or-eq-311-29}{(29)} durchweg zutreffen. Dann können wir die vorstehenden zur Zerlegung \Go{or-eq-308-26}{(26)} führenden Maßregeln so treffen, daß die \(\lambda\) Primfunktionen \(P_k(x)\) \emph{durchweg verschieden} sind. Hieraus zieht man die Folgerung, daß die gesamten charakteristischen Zahlen \(\gamma_{ik}\) verschwinden. Es besteht nämlich die Bedingung:
\[f_i(\theta)=P_i(\theta)^{e_i}+pM_i(\theta)\equiv P_i(\theta)^{e_i}\not\equiv 0 \pmod{\mathfrak{p}_k},\]
da wegen der Verschiedenheit der \(\lambda\) Primfunktionen:
\[P_i(x)\not\equiv 0\quad (\operatorname{modd} p, P_k)\]
gilt. Es verschwinden demnach auch alle auf Grund von \Go{or-eq-291-1}{(1)} \Go{or-f-FR3-98}{S. 98} zu berechnenden Zahlen \(\gamma_k\). Da wir nun bereits feststellten, daß alle Partialführer \(\mathfrak{f}_{\mathfrak{p}_1}\), \(\mathfrak{f}_{\mathfrak{p}_2}\), \(\cdots\), \(\mathfrak{f}_{\mathfrak{p}_{\lambda}}\) mit dem Einheitsideale \(\mathfrak{e}\) gleich sind, so erweist sich nach \Go{or-eq-295-9}{(9)} \Go{or-f-FR3-100}{S. 100} auch \(\mathfrak{f}_p=\mathfrak{e}\), so daß jede ganze Zahl von \(\mathfrak{K}\) mit einer Zahl des Ringes \(\mathfrak{O}(\theta)\mon{p}\) kongruent ist. Nach den Ausführungen von \Go{or-f-FR3-53}{S. 53} ff. geht somit \(p\) nicht in \(J(\theta)\) auf und ist also nicht ständiger Indexteiler.

Trifft hingegen für ein vorgelegtes \(p\) die Ungleichung \(A_g>\chi(g)\) auch nur bei einem einzigen Grade \(g\) zu, so ist kein \(\theta\) auffindbar, bei dem \(J(\theta)\) nicht durch \(p\) teilbar wäre. Sonst würden wir ja sofort auf das Erfülltsein aller Bedingungen \Go{or-eq-311-29}{(29)} schließen. Die ständigen Indexteiler \(p\) sind also durch folgenden Satz charakterisiert: \emph{Eine Primzahl \(p\) ist für unseren Zahlkörper \(\mathfrak{K}\) stets und nur dann ständiger Indexteiler, wenn für irgend einen der Grade \(g=1,\penalty300  2,\penalty300  \cdots,\penalty300  n\) die Anzahl \(A_g\) der verschiedenen Primidealteiler von \(p\) größer ist als die Anzahl \(\chi(g)\) der verschiedenen Primfunktionen \(\mkern-8mu\mon{p}\) des Grades \(g\).}

Die primären Primfunktionen ersten Grades \(\mkern-8mu\mon{p}\) sind:
\[x, x+1, x+2, \cdots, x+(p-1);\]
ihre Anzahl ist gleich \(p\). Soll die Anzahl \(A_1\) verschiedener Primidealteiler ersten Grades von \(p\) größer als \(p\) sein, so muß, da die Anzahl \(\lambda\) aller verschiedenen Primidealteiler von \(p\) überhaupt nicht größer als der Körpergrad \(n\) ist, die Bedingung \(n\geqq p+1\) erfüllt sein. Nimmt man den niedersten Fall \(p=2\), so muß der Körpergrad mindestens gleich \(3\) sein, wenn die Primzahl \(2\) ständiger Indexteiler sein soll.

Ein schon von \Sp{Dedekind} angegebenes Beispiel läßt sich nach den \Sp{Ore}schen Sätzen sehr leicht behandeln. Der kubische Körper \(\mathfrak{K}\) sei durch die irreduzibele Gleichung:
\[f(x)=x^3-x^2-2x-8=0\tag{30}\] \NFolio{FR3}{109}gegeben; \(\theta\) sei eine Wurzel. Man bilde die Differente \(d(\theta)\) sowie die Produkte \(\theta\cdot d(\theta)\) und \(\theta^2\cdot d(\theta)\). Mit Benutzung der Gleichung:
\[\EqKey{or-eq-315-31}\theta^3=\theta^2+2\theta+8\tag{31}\]
findet man:
\[\begin{aligned} d(\theta)&=3\theta^2-2\theta-2,\\ \theta d(\theta)&=\theta^2+4\theta+24,\\ \theta^2 d(\theta)&=5\theta^2+26\theta+8, \end{aligned}\]
so daß \(d=d(\theta)\) der kubischen Gleichung genügt:
\[\begin{vmatrix} 3, & -2, & -2-d \\ 1, & 4-d, & 24 \\ 5-d, & 26, & 8 \end{vmatrix}=0.\]
Aus \Go{or-eq-35-11}{(11)} \Go{or-f-FR3-9}{S. 9} folgt für die Norm der Differente \(d(\theta)\) und damit für die Diskriminante \(D(\theta)\):
\[D(\theta)=-N\left(d(\theta)\right)=\begin{vmatrix} 3, & -2, & -2 \\ 1, & 4, & 24 \\ 5, & 26, & 8 \end{vmatrix}=-2^2.503.\]
Da \(503\) Primzahl ist, hat man zunächst zu entscheiden, ob die Grundzahl \(\mathbf{D}\) des Körpers gleich \(-503\) oder \(-2012\) ist. Zu diesem Zwecke bilde man die Zahl:
\[\eta=\frac{1}{2}\theta^2-\frac{1}{2}\theta-1\]
und findet mit Hilfe von \Go{or-eq-315-31}{(31)}:
\[\EqKey{or-eq-315-32}\theta^2=2+\theta+2\eta,\quad \eta^2=-2+2\theta-\eta,\quad \theta\eta=4.\tag{32}\]
Aus den beiden letzten Gleichungen folgt:
\[\eta^3+\eta^2+2\eta-8=0,\]
so daß auch \(\eta\) eine ganze Körperzahl ist. Aus den Gleichungen:
\[\begin{aligned} 1&=1\cdot 1+0\cdot\theta+0\cdot\eta,\\ \theta&=0\cdot 1+1\cdot\theta+0\cdot\eta,\\ \theta^2&=2.1+1.\theta+2\cdot\eta \end{aligned}\]
ergibt sich weiter:
\[\begin{gathered} D(\theta)=D(1, \theta, \theta^2)=\begin{vmatrix} 1, & 0, & 0 \\ 0, & 1, & 0 \\ 2, & 1, & 2 \end{vmatrix}^2\cdot D(1, \theta, \eta),\\ -4\cdot 503=4\cdot D(1, \theta, \eta). \end{gathered}\]
Somit ist die Grundzahl \(D\Sic{55}=-503\), und man hat in \(1\), \(\theta\), \(\eta\) eine Körperbasis, während der Index \(J(\theta)\) gleich \(2\) ist.

Da nun \(2^2\) die höchste in \(D(\theta)\) aufgehende Potenz von \(2\) ist, so hat man nach dem Hauptsatz von \Go{or-f-FR3-77}{S. 77} eine Zerlegung von \(f(x)\mon{8}\) in irreduzibele Faktoren vorzunehmen. Sie ist geleistet in:
\[f(x)\equiv x(x+1)(x+6) \pmod{8}\]
Mithin ist \(2\) das Produkt von drei Primidealen ersten Grades, so daß \(2\) in der Tat ständiger Indexteiler ist. Man bestätigt auch sofort durch direkte Rechnung, daß jede ganze Körperzahl:
\[\omega=e_1+e_2\theta+e_3\eta\] \NFolio{FR3}{110}geraden Index hat. Aus \Go{or-eq-315-32}{(28\Sic{56})} folgt nämlich \(\theta^2\equiv\theta\), \(\eta^2\equiv\eta \pmod{2}\) und also \(\omega^2\equiv\omega \pmod{2}\). Es ist also \(D(\omega)\equiv 0 \pmod{2}\), die Grundzahl aber ist ungerade. Die drei Primidealteiler von \(2\) sind:
\[\mathfrak{p}_1=[2, \theta, \eta],\quad \mathfrak{p}_2=[2, 1+\theta, \eta],\quad \mathfrak{p}_3=[2, \theta, 1+\eta],\]
sie sind in der Tat alle drei Teiler von \(2\), und man erkennt sie sofort als durchweg verschieden.

\Head{\SecKey{1.3-s8}\HeadMark{1.3-h317}{§ 8. Abbildungskörper der Primideale p\_k}§ 8. Abbildungskörper der Primideale \(\mathfrak{p}_k\).}
Von der im Anfang des vorigen Paragraphen ausgewählten primitiven ganzen Zahl \(\theta\) macht \Sp{Öystein Ore} einen überaus wichtigen Gebrauch zur Erklärung eines neuen Zahlkörpers, den er den „Abbildungskörper des Primideals \(\mathfrak{p}_k\)“ nennt. Einige Hilfsbetrachtungen sind hierbei vorauszuschicken.

Der einzelne Faktor \(f_k(x)\) in der \(\mkern-8mu\mon{\mathrm{p}^{\nu}}\Sic{57}\) genommenen Zerlegung der linken Seite \(f(x)\) der Gleichung für \(\theta\) hat nach \Go{or-eq-302-12}{(12)} \Go{or-f-FR3-103}{S. 103} die Gestalt:
\[\EqKey{or-eq-319-1}f_k(x)=P_k(x)^{e_k}+pM_k(x),\tag{1}\]
wo über die Bestandteile der rechten Seite dieser Gleichung die oben gemachten näheren Angaben gelten. Da der Partialführer \(\mathfrak{f}_{\mathfrak{p}_k}=\mathfrak{e}\) ist und die charakteristischen Zahlen \(\gamma_{k1}\), \(\gamma_{k2}\), \(\cdots\), \(\gamma_{k,k-1}\), \(\gamma_{k,k+1}\), \(\cdots\), \(\gamma_{k\lambda}\) durchweg verschwinden, so ist wegen \(f(\theta)=0\) notwendig die Kongruenz erfüllt:
\[\EqKey{or-eq-319-2}f_k(\theta)\equiv 0 \pmod{\mathfrak{p}_k^{\nu e_k}}.\tag{2}\]
Wegen \(\mathfrak{f}_{\mathfrak{p}_k}=\mathfrak{e}\) ist jede ganze Körperzahl \(\alpha\mon{\mathfrak{p}_k^{\nu e_k}}\) mit einer Zahl \(G(\theta)\) des Ringes \(\mathfrak{O}(\theta)\) kongruent:
\[\EqKey{or-eq-319-3}\alpha\equiv G(\theta) \pmod{\mathfrak{p}_k^{\nu e_k}}.\tag{3}\]
Der Grad der ganzen Funktion \(G(x)\) kann wegen \Go{or-eq-319-2}{(2)} kleiner als der Grad \(n_k\) von \(f_k(x)\) angenommen werden. Die so gedachte Funktion \(G(x)\) ist dann \(\mkern-8mu\mon{p^{\nu}}\) für \(\alpha\) eindeutig bestimmt, da wir \(\mkern-8mu\mon{\mathfrak{p}_k^{\nu e_k}}\) im ganzen \(p^{\nu n_k}\) Klassen ganzer Zahlen in \(\mathfrak{K}\) haben.

Es ist nun zunächst über die Gestalt der Funktion \(G(x)\) eine Angabe zu machen, falls \(\alpha\) durch die höchste Potenz \(\mathfrak{p}_k^m\) von \(\mathfrak{p}_k\) mit \(m<\nu e_k\) teilbar ist. Bei Division von \(m\) durch \(e_k\) möge sich ergeben:
\[\EqKey{or-eq-320-4}m=qe_k+r,\quad q<\nu,\quad r<e_k.\tag{4}\]
Aus der Kongruenz:
\[G(\theta)\equiv 0 \pmod{\mathfrak{p}_k^{qe_k}}\]
folgt für \(q\geqq 1\) aus \Go{or-eq-298-6}{(6)} und \Go{or-eq-298-7}{(7)} \Go{or-f-FR3-101}{S. 101}:
\[G(x)\equiv 0\quad (\operatorname{modd} p, P_k).\]
Wäre nun \(G(x)\not\equiv 0 \pmod{p}\), so würde eine Darstellung:
\[G(x)=P_k(x)^e H(x)+pG_1(x)\]
mit einer Funktion \(H(x)\) folgen, die \(\mkern-8mu\mon{p}\) nicht durch \(P_k\) teilbar ist, und für die demnach \(H(\theta)\not\equiv 0 \pmod{\mathfrak{p}_k}\) gelten muß. Nun ist aber wegen des Grades von \(G(x)\) notwendig \(e<e_k\). Ist demnach \(e_k=1\), so \NFolio{FR3}{111}folgt \(e=0\); und dann wäre \(G(\theta)\) ebensowenig wie \(H(\theta)\) durch \(\mathfrak{p}_k\) teilbar. Ist aber \(e_k>1\), so ist \(P_k(\theta)\) zwar durch \(\mathfrak{p}_k\), aber nicht durch \(\mathfrak{p}_k^2\) teilbar, und demnach könnte jetzt \(G(\theta)\) nicht durch \(\mathfrak{p}_k^{e_k}\) teilbar sein. Somit ist, falls \(q\geqq 1\) ist, \(G(x)\equiv 0 \pmod{p}\), so daß man \(G(x)=pG_1(x)\) setzen kann. Ist \(q\geqq 2\), so ist \(G_1(\theta)\) noch durch \(\mathfrak{p}_k^{e_k}\) teilbar, so daß man an \(G_1(x)\) die gleiche Betrachtung knüpfen kann. Indem man in derselben Art fortfährt, ergibt sich \(G(x)\equiv 0 \pmod{p^q}\).

Ist nun \(r=0\), so setzen wir \(G(x)=p^q Q(x)\) und finden, da \(Q(\theta)\) nicht durch \(\mathfrak{p}_k\) teilbar ist, \(Q(x)\not\equiv 0\ (\operatorname{modd} p, P_k)\). Ist \(r>0\), was \(e_k>1\) voraussetzt, so ist \(p^{-q}G(x\Sic{58})\) durch \(\mathfrak{p}_k^r\) teilbar, und da in diesem Falle \(P_k(\theta)\) nicht durch \(\mathfrak{p}_k^2\) teilbar ist, so gewinnt man leicht die Kongruenz:
\[p^{-q}G(x)\equiv P_k(x)^r Q(x) \pmod{p}.\]
wo:
\[\EqKey{or-eq-321-5}Q(x)\not\equiv 0\quad (\operatorname{modd} p, P_k)\tag{5}\]
gilt. In jedem Falle (auch für \(r=0\)) findet man das Ergebnis: \emph{Ist \(\alpha\) und damit \(G(\theta)\) durch die höchste Potenz \(\mathfrak{p}_k^m\) mit \(m<\nu e_k\) des Primideals \(\mathfrak{p}_k\) teilbar, so gestattet \(G(x)\) die Darstellung:}
\[\EqKey{or-eq-321-6}G(x)\equiv p^q P_k(x)^r Q(x) \pmod{p^{q+1}},\tag{6}\]
\emph{wobei für \(Q(x)\) die Bedingung \Go{or-eq-321-5}{(5)} gilt und die Anzahlen \(q\) und \(r\) aus \Go{or-eq-320-4}{(4)} hervorgehen.} Umgekehrt ist ohne weiteres einleuchtend, daß unter den Bedingungen \Go{or-eq-321-6}{(6)} und \Go{or-eq-321-5}{(5)} die Zahl \(G(\theta)\) durch die höchste Potenz \(\mathfrak{p}_k^m\) des Primideals \(\mathfrak{p}_k\) teilbar ist.

Ist \(\alpha\) insbesondere eine primitive ganze Zahl aus \(\mathfrak{K}\), so genüge \(\alpha\) der in \(\mathfrak{R}\) irreduzibelen Gleichung \(n^{\text{ten}}\) Grades:
\[F(x)=0.\]
In der Zerlegung von \(F(x)\mon{p^{\nu}}\) gehöre zum Primideal \(\mathfrak{p}_k\) der irreduzibele Faktor \(F_k(x)\) des Grades \(n_k\). Wir wenden auf \(\alpha\) und \(F(x)\) die im vorigen Kapitel für \(\theta\) und \(f(x)\) gegebenen Entwicklungen an. Es sei also z. B. \(p^{\delta}\) die höchste in der Diskriminante \(D(F)\) aufgehende Potenz unserer Primzahl \(p\), und \(p^{\iota}\) gehe als höchste Potenz der Primzahl \(p\) im Index \(J\) der Zahl \(\alpha\) auf.

Über den Faktor \(F_k(x)\) kann man dann folgende Ausführungen machen: Wir schreiben die Kongruenz \Go{or-eq-319-3}{(3)} für \(\alpha\) explizite und reihen die \((n_k-1)\) entsprechenden Kongruenzen für \(\theta\alpha\), \(\theta^2\alpha\), \(\cdots\), \(\theta^{n_k-1}\alpha\) an, die aus der ersten Kongruenz vermittelst der Kongruenz \Go{or-eq-319-2}{(2)} berechnet werden können:
\[\EqKey{or-eq-323-7}\left\{\begin{array}{rl} \alpha & \equiv a_{11}+a_{12}\theta+\cdots+a_{1,n_k}\theta^{n_k-1}, \\ \theta\alpha & \equiv a_{21}+a_{22}\theta+\cdots+a_{2,n_k}\theta^{n_k-1}, \\ \hdotsfor{2} \\ \theta^{n_k-1}\alpha & \equiv a_{n_k,1}+\cdots+a_{n_k,n_k}\theta^{n_k-1} \end{array}\right\} \pmod{\mathfrak{p}_k^{\nu e_k}}.\tag{7}\] \NFolio{FR3}{112}Erklären wir nun die primäre Funktion \(n_k^{\text{ten}}\) Grades \(\Phi_k(x)\) durch:
\[\EqKey{or-eq-323-8}\begin{vmatrix} a_{11}-x, & a_{12}, & \cdots, & a_{1,n_k} \\ a_{21}, & a_{22}-x, & \cdots, & a_{2,n_k} \\ \hdotsfor{4} \\ a_{n_k,1} & & \cdots, & a_{n_k,n_k}-x \end{vmatrix}=(-1)^{n_k}\Phi_k(x),\tag{8}\]
so folgt aus \Go{or-eq-323-7}{(7)} die Kongruenz:
\[\Phi_k(\alpha)\equiv 0 \pmod{\mathfrak{p}_k^{\nu e_k}},\]
und also gewinnen wir, da \(\iota<\delta\) ist, nach dem Satze von \Go{or-f-FR3-78}{S. 78} die Funktionenkongruenz:
\[\EqKey{or-eq-323-9}F_k(x)\equiv\Phi_k(x) \pmod{p^{\nu-\delta}}.\tag{9}\]
Wird \(\nu>2\delta\) gewählt, so ist hieraus deutlich, daß die Diskriminanten \(D(F_k)\) und \(D(\Phi_k)\) durch die gleiche höchste Potenz von \(p\) teilbar sind, da der Exponent dieser Potenz jedenfalls nicht größer als \(\delta\) ist.

Der \(\mkern-8mu\mon{p^{\nu}}\) irreduzibele Faktor \(f_k(x)\) ist eine im rationalen Körper \(\mathfrak{R}\) irreduzibele Funktion \(n_k^{\text{ten}}\) Grades. Wir setzen diese Funktion für sich gleich \(0\):
\[\EqKey{or-eq-324-10}f_k(x)=0,\tag{10}\]
wählen nach Belieben eine Wurzel \(\overline{\theta}\) dieser Gleichung und adjungieren sie zum rationalen Körper. Den so entstehenden Körper \(n_k^{\text{ten}}\) Grades nennen wir mit \Sp{Öystein Ore} den „Abbildungskörper des Primideals \(\mathfrak{p}_k\)“ und bezeichnen ihn durch \(\mathfrak{A}_k\)\Fn{Auch \Sp{Dedekind} macht beim Beweise seines Diskriminantensatzes (vgl. \Go{or-f-FR3-119}{S. 119}) einen wesentlichen Gebrauch von einem Zahlkörper, den er durch Nullsetzen einer einzelnen der Primfunktionen \(P_1(x)\), \(P_2(x)\), \(\cdots\), \(P_{\lambda}(x)\) erklärt. Ebenso arbeitet \Sp{Hensel} in seiner Abhandlung „Über die Entwicklung der algebraischen Zahlen in Potenzreihen“, Math. Ann. Bd. 55, 1901, mit „Abbildungskörpern“.}. Die Zahlen und Ideale des Abbildungskörpers \(\mathfrak{A}_k\) mögen durch Überstreichung gekennzeichnet sein, ebenso die auf diesen Körper bezogenen Normen, Indizes usw.

Die besondere Einfachheit des Abbildungskörpers \(\mathfrak{A}_k\) ist dadurch begründet, daß \(f_k(x)\) bereits selbst \(\mkern-8mu\mon{p^{\nu}}\) irreduzibel ist. Also folgt nach dem Hauptsatz von \Go{or-f-FR3-77}{S. 77}, daß die rationale Primzahl \(p\) im Abbildungskörper \(\mathfrak{A}_k\) die Potenz eines Primideals \(\overline{\mathfrak{p}}_k\) ist. Nach dem ersten Satze von \Go{or-1.2-s12}{§ 12}, \Go{or-f-FR3-68}{S. 68}, ist die \(\mkern-8mu\mon{p^{\nu}}\) irreduzibele Funktion \(f_k(x)\) nach dem Modul \(p\) mit der Potenz einer bestimmten Primfunktion kongruent. Diese ist zufolge \Go{or-eq-319-1}{(1)} unsere Primfunktion \(P_k(x)\) des Grades \(g_k\), der mit \(e_k\) und \(n_k\) durch die Gleichung:
\[e_kg_k=n_k\tag{11}\]
verbunden ist. Wegen \(f_k(\overline{\theta})=0\) gilt die Kongruenz:
\[P_k(\overline{\theta})\equiv 0 \pmod{\overline{\mathfrak{p}}_k},\tag{12}\]
und zwar folgt aus \Go{or-eq-298-6}{(6)} und \Go{or-eq-298-7}{(7)} \Go{or-f-FR3-101}{S. 101}, daß \(\overline{\theta}\mon{\overline{\mathfrak{p}}_k}\) keiner Kongruenz niedrigeren Grades genügt. Hieraus geht hervor, daß es im ganzen \(p^{g_k}\mon{\overline{\mathfrak{p}}_k}\) inkongruente Zahlen im Ringe \(\mathfrak{O}(\overline{\theta})\) gibt. Ist \(e_k=1\), so \NFolio{FR3}{113}ist \(g_k=n_k\), und man hat auch \(\mkern-8mu\mon{p}\) nur \(p^{g_k}=p^{n_k}\) inkongruente ganze Körperzahlen in \(\mathfrak{A}_k\). Die Folge ist, daß jetzt \([p]\) selbst das Primideal \(\overline{\mathfrak{p}}_k\) ist, und daß der Führer \(\overline{\mathfrak{f}}_{\mathfrak{p}}\Sic{59}=\overline{\mathfrak{e}}\) ist. Hat man \(e_k>1\), so folgern wir aus der dann gültigen Bedingung:
\[M_k(x)\not\equiv 0\quad (\operatorname{modd} p, P_k),\]
daß \(M_k(\overline{\theta})\not\equiv 0 \pmod{\overline{\mathfrak{p}}_k}\) ist. Wegen \Go{or-eq-324-10}{(2)}\Sic{60} entnehmen wir aus \Go{or-eq-319-1}{(1)}, falls \(P_k(\overline{\theta})\) durch die höchste Potenz \(\overline{\mathfrak{p}}_k^{\varkappa}\) teilbar ist, daß notwendig:
\[[p]=\overline{\mathfrak{p}}_k^{\varkappa e_k}\]
gilt. Nun wissen wir bereits aus der Anzahl der \(\mkern-8mu\mon{\overline{\mathfrak{p}}_k}\) inkongruenten Ringzahlen, daß \(\overline{N}(\overline{\mathfrak{p}}_k)\geqq p^{g_k}\) ist. Es folgt damit:
\[\overline{N}([p])\geqq p^{\varkappa e_kg_k}=p^{\varkappa n_k}.\]
Indessen ist die Norm von \([p]\) in \(\mathfrak{A}_k\) gleich \(p^{n_k}\). Wir haben demnach
\[\varkappa=1,\quad [p]=\overline{\mathfrak{p}}_k^{e_k},\quad \overline{N}(\overline{\mathfrak{p}}_k)=p^{g_k},\quad \overline{\mathfrak{f}}_{\overline{\mathfrak{p}}_k}=\overline{\mathfrak{e}}.\tag{13}\]
\emph{Im \(k^{\text{ten}}\) Abbildungskörper \(\mathfrak{A}_k\) ist die rationale Primzahl \(p\) die \(e_k^{\text{te}}\) Potenz eines Primideals \(\overline{\mathfrak{p}}_k\) vom Grade \(g_k\), und die Partialführer \(\overline{\mathfrak{f}}_{\overline{\mathfrak{p}}_k}\) und \(\overline{\mathfrak{f}}_p\) sind dem Einheitsideale \(\overline{\mathfrak{e}}\) gleich.} Die Angabe über \(\overline{\mathfrak{f}}_p\) folgt aus \Go{or-eq-295-9}{(9)} \Go{or-f-FR3-100}{S. 100} oder auch durch Wiederholung der Entwicklung von \Go{or-f-FR3-103}{S. 103} ff.

Auf dem letzteren Wege finden wir für jede ganze Zahl \(\overline{\alpha}\) aus \(\mathfrak{A}_k\) eine Darstellung:
\[\EqKey{or-eq-326-14}\overline{\alpha}\equiv G(\overline{\theta}) \pmod{\overline{\mathfrak{p}}_k^{\nu e_k}},\tag{14}\]
wo der Grad der Funktion \(G(x)\) höchstens gleich \((n_k-1)\) ist. Da man:
\[\overline{N}(\overline{\mathfrak{p}}_k^{\nu e_k})=p^{\nu n_k}\]
\(\mkern-8mu\mon{\overline{\mathfrak{p}}_k^{\nu e_k}}\) inkongruente Zahlklassen in \(\mathfrak{A}_k\) hat, so erweist sich für die einzelne Zahl \(\overline{\alpha}\) die in \Go{or-eq-326-14}{(14)} rechts benutzte Funktion \(G(x)\) als \(\mkern-8mu\mon{p^{\nu}}\) eindeutig bestimmt.

Wir führen nun zwischen dem ursprünglichen Körper \(\mathfrak{K}\) und dem \(k^{\text{ten}}\) Abbildungskörper \(\mathfrak{A}_k\) eine Beziehung ein, \emph{indem wir zwei ganze Zahlen \(\alpha\) und \(\overline{\alpha}\) dieser beiden Körper einander zuordnen, wenn in ihren Kongruenzen \Go{or-eq-319-3}{(3)} und \Go{or-eq-326-14}{(14)} rechts eine und dieselbe Funktion \(G(x)\), natürlich \(\mkern-8mu\mon{p^{\nu}}\) genommen, auftritt.} Die Zuordnung bezieht sich also auf die \emph{Zahlklassen} unserer Körper \(\mkern-8mu\mon{\mathfrak{p}_k^{\nu e_k}}\) bzw. \(\mkern-8mu\mon{\overline{\mathfrak{p}}_k^{\nu e_k}}\), diese Zahlklassen entsprechen einander umkehrbar eindeutig.

Den an \Go{or-eq-321-5}{(5)} und \Go{or-eq-321-6}{(6)} angeschlossenen Satz über die Gestalt der Funktion \(G(x)\) beweist man auch für den Abbildungskörper \(\mathfrak{A}_k\) genau so wie jenen Satz: \emph{Ist \(\overline{\mathfrak{p}}_k^m\) mit \(m<\nu e_k\) die höchste in \(\overline{\alpha}\) aufgehende Potenz des Primideals \(\overline{\mathfrak{p}}_k\), und benutzt man zur Erklärung der Anzahlen \(q\) und \(r\) wieder die Gleichung \Go{or-eq-320-4}{(4)}, so hat \(G(x)\) die Gestalt:}
\[G(x)\equiv p^q P_k(x)^r Q(x) \pmod{p^{q+1}},\tag{15}\]
\emph{und es ist:}
\[Q(x)\not\equiv 0\quad (\operatorname{modd} p, P_k),\tag{16}\]
\emph{wie auch umgekehrt aus dieser Darstellung von \(G(x)\) folgt, daß \(\overline{\alpha}\) durch die höchste Potenz \(\overline{\mathfrak{p}}_k^m\) des Primideals \(\overline{\mathfrak{p}}_k\) teilbar ist.}

\NFolio{FR3}{114}Hieraus ergibt sich als unmittelbare Folge: \emph{Ist eine ganze Zahl \(\alpha\) aus \(\mathfrak{K}\) durch die höchste Potenz \(\mathfrak{p}_k^m\) mit \(m<\nu e_k\) teilbar, so ist jede entsprechende Zahl \(\overline{\alpha}\) des \(k^{\text{ten}}\) Abbildungskörpers \(\mathfrak{A}_k\) durch \(\overline{\mathfrak{p}}_k^m\) als höchste Potenz des Primideals \(\overline{\mathfrak{p}}_k\) teilbar. Besteht zwischen zwei ganzen Zahlen \(\alpha_1\) und \(\alpha_2\) aus \(\mathfrak{K}\) die Kongruenz:}
\[\alpha_1\equiv\alpha_2 \pmod{\mathfrak{p}_k^m},\quad m<\nu e_k,\tag{17}\]
\emph{so gilt zwischen ihnen zugeordneten Zahlen \(\overline{\alpha}_1\) und \(\overline{\alpha}_2\) von \(\mathfrak{A}_k\) die Kongruenz:}
\[\overline{\alpha}_1\equiv\overline{\alpha}_2 \pmod{\overline{\mathfrak{p}}_k^m}\tag{18}\]
\emph{und umgekehrt.} Man hat nur zu beachten, daß der Zahl \((\alpha_1-\alpha_2)\) von \(\mathfrak{K}\) die Zahl \((\overline{\alpha}_1-\overline{\alpha}_2)\) des Abbildungskörpers \(\mathfrak{A}_k\) entspricht. Selbstverständlich ist, daß die Klasse der \(\mkern-8mu\mon{\mathfrak{p}_k^{\nu e_k}}\) mit \(0\) kongruenten Zahlen \(\alpha\) und die Klasse der \(\mkern-8mu\mon{\overline{\mathfrak{p}}_k^{\nu e_k}}\) mit \(0\) kongruenten Zahlen \(\overline{\alpha}\) des Abbildungskörpers \(\mathfrak{A}_k\) einander zugeordnet sind.

Entsprechen wie soeben den Zahlen \(\alpha_1\), \(\alpha_2\) die Zahlen \(\overline{\alpha}_1\), \(\overline{\alpha}_2\) von \(\mathfrak{A}_k\), so wird auch \((\alpha_1+\alpha_2)\) der Zahl \((\alpha_1+\alpha_2)\Sic{61}\) entsprechen. Es sind aber auch die beiden Produkte \(\alpha_1\cdot\alpha_2\) und \(\overline{\alpha}_1\cdot\overline{\alpha}_2\) einander zugeordnet, weil bei den Gradreduktionen der Funktionen \(G\) bzw. ihrer Produkte für \(\theta\) und \(\overline{\theta}\) von gleichgebauten Kongruenzen:
\[f_k(\theta)\equiv 0 \pmod{\mathfrak{p}_k^{\nu e_k}},\quad f_k(\overline{\theta})\equiv 0 \pmod{\overline{\mathfrak{p}}_k^{\nu e_k}}\]
Gebrauch zu machen ist. Durch Induktion findet man weiter: \emph{Entsprechen einander \(\alpha\) und \(\overline{\alpha}\), so sind auch \(H(\alpha)\) und \(H(\overline{\alpha})\) zugeordnete Zahlen, wenn \(H(x)\) irgend eine Funktion ist.}

Der Partialführer \(\mathfrak{f}_{\mathfrak{p}_k}\) des Ringes \(\mathfrak{O}(\alpha)\) setzt sich aus den ganzen Zahlen \(\varphi\) von \(\mathfrak{K}\) zusammen, die für jedes ganze \(\omega\) aus \(\mathfrak{K}\mon{\mathfrak{p}_k^{\nu e_k}}\) mit Ringzahlen \(H(\alpha)\) kongruente Produkte liefern:
\[\EqKey{or-eq-331-19}\varphi\cdot\omega-H(\alpha)\equiv 0 \pmod{\mathfrak{p}_k^{\nu e_k}}.\tag{19}\]
Sind \(\overline{\varphi}\), \(\overline{\omega}\), \(\overline{\alpha}\) die zugeordneten Zahlen von \(\mathfrak{A}_k\), so entspricht der in \Go{or-eq-331-19}{(19)} links stehenden Zahl im Abbildungskörper die Zahl \(\overline{\varphi}\cdot\overline{\omega}-H(\overline{\alpha})\), für die dann:
\[\overline{\varphi}\cdot\overline{\omega}-H(\overline{\alpha})\equiv 0 \pmod{\overline{\mathfrak{p}}_k^{\nu e_k}}\]
gilt. Umgekehrt folgt aus dieser Kongruenz auch wieder die Kongruenz \Go{or-eq-331-19}{(19)}. Die den Zahlen \(\varphi\) entsprechenden Zahlen \(\overline{\varphi}\) des Abbildungskörpers bilden also den Partialführer \(\overline{\mathfrak{f}}_{\overline{\mathfrak{p}}_k}\) des Ringes \(\mathfrak{O}(\overline{\alpha})\) in \(\mathfrak{A}_k\). Nun war nach \Go{or-eq-278-14}{(14)} \Go{or-f-FR3-92}{S. 92} der Partialführer \(\mathfrak{f}_{\mathfrak{p}_k}=\mathfrak{p}_k^{\tau_k}\). Da \(\overline{\mathfrak{f}}_{\overline{\mathfrak{p}}_k}\) durch dieselbe höchste Potenz von \(\overline{\mathfrak{p}}_k\) teilbar ist, so ergibt sich der Satz: \emph{Der Partialführer \(\overline{\mathfrak{f}}_{\overline{\mathfrak{p}}_k}\) eines Zahlringes \(\mathfrak{O}(\overline{\alpha})\) in \(\mathfrak{A}_k\) ist durch:}
\[\overline{\mathfrak{f}}_{\overline{\mathfrak{p}}_k}=\overline{\mathfrak{p}}_k^{\tau_k}\tag{20}\]
\emph{gegeben, falls in \(\mathfrak{K}\) der Partialführer \(\mathfrak{f}_{\mathfrak{p}_k}\) des entsprechenden Ringes \(\mathfrak{O}(\alpha)\) gleich \(\mathfrak{p}_k^{\tau_k}\) ist.}

\NFolio{FR3}{115}\Head{\SecKey{1.3-s9}\HeadMark{1.3-h332}{§ 9. Differente und Grundzahl eines Zahlkörpers}§ 9. Differente und Grundzahl eines Zahlkörpers.}
Aus den letzten Sätzen gelingt es \Sp{Öystein Ore}, wichtige Rückschlüsse zu ziehen auf die Differente \(\mathfrak{d}\) und die Grundzahl \(\mathbf{D}\) des Zahlkörpers \(\mathfrak{K}\). Der Grundgedanke ist dabei der, daß beim Abbildungskörper über die Beziehung der Differente und der Grundzahl zur rationalen Primzahl \(p\) verhältnismäßig leicht Angaben gemacht werden können, weil der Abbildungskörper durch eine Gleichung erklärt ist, deren linke Seite \(\mkern-8mu\mon{p^{\nu}}\) irreduzibel ist\Fn{Man kann sagen, daß die der Faktorenanzahl \(\lambda\) bei \(\mathfrak{K}\) entsprechende Anzahl beim Abbildungskörper \(\overline{\lambda}=1\) sei.}. Durch die begründete Beziehung des Abbildungskörpers \(\mathfrak{A}_k\) zum Körper \(\mathfrak{K}\) gelangt man dann zu Angaben über \(\mathfrak{d}\) und \(\mathbf{D}\) bei \(\mathfrak{K}\) selbst.

Der Führer \(\overline{\mathfrak{f}}_{\overline{\mathfrak{p}}_k}\) des Ringes \(\mathfrak{O}(\overline{\theta})\) ist gleich \(\overline{\mathfrak{e}}\). Man gehe auf die Gleichung \Go{or-eq-295-9}{(9)} \Go{or-f-FR3-100}{S. 100} zurück. Da \(\overline{\lambda}=1\) ist und also eine von \(0\) verschiedene Zahl \(\gamma\) hier nicht auftritt, so folgt auch \(\overline{\mathfrak{f}}_p=\overline{\mathfrak{e}}\). Aus \Go{or-eq-274-5}{(5)} \Go{or-f-FR3-91}{S. 91} und \Go{or-eq-262-6}{(6)} \Go{or-f-FR3-86}{S. 86} ergibt sich, daß das Primideal \(\overline{\mathfrak{p}}_k\) in gleich hoher Potenz in der Körperdifferente \(\overline{\mathfrak{d}}_k\) wie in der Zahldifferente \(f_k'(\overline{\theta})\) aufgeht. In \(\mathfrak{K}\) ist der Partialführer \(\mathfrak{f}_{\mathfrak{p}_k}\) des Ringes \(\mathfrak{O}(\theta)\) dem Einheitsideale \(\mathfrak{e}\) gleich. Außerdem war \(\theta\) so gewählt, daß \(\gamma_k=0\) ist [vgl. \Go{or-eq-306-21}{(21)} \Go{or-f-FR3-105}{S. 105}]. Demnach ist der Partialführer \(\mathfrak{f}_p\) des Ringes \(\mathfrak{O}(\theta)\) nicht durch \(\mathfrak{p}_k\) teilbar, so daß auch hier der Führer \(\mathfrak{f}\) des Ringes \(\mathfrak{O}(\theta)\) nicht durch \(\mathfrak{p}_k\) teilbar ist. Also geht \(\mathfrak{p}_k\) in gleich hoher Potenz in der Körperdifferente \(\mathfrak{d}\) wie in der Zahldifferente \(f'(\theta)\) auf.

Nun gewinnt man durch Differentiation der Kongruenz \Go{or-eq-301-11}{(11)} \Go{or-f-FR3-102}{S. 102} wieder eine richtige Kongruenz. Trägt man in die letztere für \(x\) die Zahl \(\theta\) ein, so werden \((\lambda-1)\) Glieder der rechten Seite bei ausreichend hoch gewähltem \(\nu\) wegen des Faktors \(f_k(\theta)\) durch eine höhere Potenz von \(\mathfrak{p}_k\) teilbar als \(\mathfrak{d}\). Das eine Glied aber, das den Faktor \(f_k'(\theta)\) enthält, ist, da die charakteristischen Zahlen \(\gamma_{k1}\), \(\gamma_{k2}\), \(\cdots\), \(\gamma_{k,k-1}\), \(\gamma_{k,k+1}\), \(\cdots\), \(\gamma_{k\lambda}\) verschwinden, durch die gleiche höchste Potenz von \(\mathfrak{p}_k\) teilbar wie \(f_k'(\theta)\). Mithin handelt es sich hierbei um die höchste auch in \(f'(\theta)\) und also in \(\mathfrak{d}\) aufgehende Potenz unseres Primideals \(\mathfrak{p}_k\). Nach dem Satze des vorigen Paragraphen enthalten aber die beiden zugeordneten Zahlen \(f_k'(\overline{\theta})\) und \(f_k'(\theta)\) dieselben höchsten Potenzen von \(\overline{\mathfrak{p}}_k\) bzw. \(\mathfrak{p}_k\). Wir gewinnen somit den Satz: \emph{Ist die Differente \(\overline{\mathfrak{d}}_k\) des Abbildungskörpers \(\mathfrak{A}_k\) durch die höchste Potenz \(\overline{\mathfrak{p}}_k^{h_k}\) des Primideals \(\overline{\mathfrak{p}}_k\) teilbar, so geht die gleiche Potenz \(\mathfrak{p}_k^{h_k}\)} des \emph{Primideals \(\mathfrak{p}_k\) als höchste in der Körperdifferente \(\mathfrak{d}\) von \(\mathfrak{K}\) auf.}

Indem wir jetzt \(\lambda\) Abbildungskörper \(\mathfrak{A}_1\), \(\mathfrak{A}_2\), \(\cdots\), \(\mathfrak{A}_{\lambda}\) gebildet denken, beziehen wir dieses Resultat auf alle \(\lambda\) Indizes \(k=1,\penalty300  2,\penalty300  \cdots,\penalty300  \lambda\). Dann enthält die Körperdifferente \(\mathfrak{d}\) den Faktor:
\[\mathfrak{p}_1^{h_1}\cdot\mathfrak{p}_2^{h_2}\cdots\mathfrak{p}_{\lambda}^{h_{\lambda}},\tag{1}\] \NFolio{FR3}{116}ist aber durch keinen Primidealteiler von \(p\) in höherer Potenz teilbar. Da \(N(\mathfrak{d})=\mathbf{D}\Sic{62}\) ist, so folgt das Ergebnis: \emph{Die Grundzahl \(\mathbf{D}\) des Körpers \(\mathfrak{K}\) enthält die Primzahl \(p\) in der höchsten Potenz:}
\[\EqKey{or-eq-336-2}p^{g_1h_1+g_2h_2+\cdots+g_{\lambda}h_{\lambda}},\tag{2}\]
\emph{falls \(\overline{\mathfrak{p}}_k^{h_k}\) die höchste Potenz von \(\overline{\mathfrak{p}}_k\) ist, die in der Differente \(\overline{\mathfrak{d}}_k\) und damit in der Zahldifferente \(f_k'(\overline{\theta})\) aufgeht.} Für den \(k^{\text{ten}}\) Abbildungskörper \(\mathfrak{A}_k\) findet man, da \(\overline{\mathfrak{p}}_k^{h_k}\) als höchste Potenz des Primideals \(\overline{\mathfrak{p}}_k\) in der Differente \(\overline{\mathfrak{d}}_k\) aufgeht: \emph{Die Primzahl \(p\) geht in der höchsten Potenz:}
\[\EqKey{or-eq-336-3}p^{g_kh_k}\tag{3}\]
\emph{in der Grundzahl \(\overline{\mathbf{D}}_k\) des Abbildungskörpers \(\mathfrak{A}_k\) auf.}

Die Führer von Ringen \(\mathfrak{O}(\alpha)\) mögen durch Hinzufügung der Zahlen \(\alpha\) kenntlich gemacht werden. Dann gelte entsprechend der für \(\overline{\lambda}=1\) gebildeten Gleichung \Go{or-eq-295-9}{(9)} \Go{or-f-FR3-100}{S. 100} zunächst für einen Ring \(\mathfrak{O}(\overline{\alpha})\) des Abbildungskörpers \(\mathfrak{A}_k\):
\[\EqKey{or-eq-337-4}\overline{\mathfrak{f}}_p(\overline{\alpha})=\overline{\mathfrak{f}}_{\overline{\mathfrak{p}}_k}(\overline{\alpha})=\overline{\mathfrak{p}}_k^{\tau_k}.\tag{4}\]
Der Führer \(\mathfrak{f}_p(\alpha)\) für den entsprechenden Ring \(\mathfrak{O}(\alpha)\) des Körpers \(\mathfrak{K}\) ist nach dem Schlußsatze von \Go{or-1.3-s8}{§ 8} und der Gleichung \Go{or-eq-295-8}{(8)} \Go{or-f-FR3-100}{S. 100} durch \(\mathfrak{p}_k^{\gamma_k+\tau_k}\) als höchste Potenz dieses Primideals \(\mathfrak{p}_k\) teilbar. Nach \Go{or-eq-274-5}{(5)} \Go{or-f-FR3-91}{S. 91} hat der Führer \(\overline{\mathfrak{f}}(\overline{\alpha})\) des Ringes \(\mathfrak{O}(\overline{\alpha})\) die höchste Potenz \(\overline{\mathfrak{p}}_k^{\tau_k}\) von \(\overline{\mathfrak{p}}_k\) als Teiler; andere Primidealteiler als \(\overline{\mathfrak{p}}_k\) hat aber \(p\) in \(\mathfrak{A}_k\) nicht. Der Führer \(\mathfrak{f}(\alpha)\) hat sicher den Teiler \(\mathfrak{p}_k^{\tau_k}\); es mögen aber auch noch eine höhere Potenz von \(\mathfrak{p}_k\) und Potenzen anderer Primidealteiler von \(p\) in \(\mathfrak{K}\) als Teiler von \(\mathfrak{f}(\alpha)\) auftreten. Ist nun \(\overline{F}_k(x)=0\) die im rationalen Körper irreduzibele Gleichung, der \(\overline{\alpha}\) genügt, so hat man nach \Go{or-eq-262-6}{(6)} \Go{or-f-FR3-86}{S. 86} die Gleichungen:
\[F'(\alpha)=\mathbf{D}\Sic{63}\cdot\mathfrak{f}(\alpha),\quad \overline{F}_k'(\overline{\alpha})=\overline{\mathbf{D}}_k\Sic{64}\cdot\overline{\mathfrak{f}}(\overline{\alpha}).\tag{5}\]
Mit Rücksicht auf \Go{or-eq-336-2}{(2)} und \Go{or-eq-336-3}{(3)} ziehen wir die Folgerung: \emph{Sind \(p^{\delta}\) und \(p^{\overline{\delta}_k}\) die höchsten Potenzen der Primzahl \(p\), die in den Diskriminanten \(D(F)\) bzw. \(D(\overline{F}_k)\) aufgehen, so ist sicher:}
\[\EqKey{or-eq-337-6}\overline{\delta}_k\leqq\delta.\tag{6}\]
Man hat sich nur der für die Diskriminante einer Funktion erklärenden Gleichung zu erinnern:
\[D(F)=(-1)^{1/2\,n(n-1)}N\left(F'(\alpha)\right).\]

Betreffs der Funktion \(\overline{F}_k(x)\) gelten folgende Ausführungen: Da den Zahlen \(x\Sic{65}\), \(\theta\alpha\), \(\cdots\), \(\theta^{n_k-1}\alpha\) von \(\mathfrak{K}\) die Zahlen \(\overline{\alpha}\), \(\overline{\theta}\overline{\alpha}\), \(\cdots\), \(\overline{\theta}^{n_k-1}\overline{\alpha}\) von \(\mathfrak{A}_k\) entsprechen, so gelten für diese Zahlen die Kongruenzen \Go{or-eq-323-7}{(7)}, \Go{or-f-FR3-111}{S. 111} bei Ersatz von \(\alpha\), \(\theta\) und \(\mathfrak{p}_k\) durch \(\overline{\alpha}\), \(\overline{\theta}\) und \(\overline{\mathfrak{p}}_k\). Daraus folgt das Bestehen der Kongruenz:
\[\Phi_k(\overline{\alpha})\equiv 0 \pmod{\overline{\mathfrak{p}}_k^{\nu e_k}},\tag{7}\]
unter \(\Phi^k\Sic{66}(x)\) die in \Go{or-eq-323-8}{(8)} \Go{or-f-FR3-112}{S. 112} erklärte Funktion verstanden. Hieraus schließen wir, wie damals aus\Sic{67} \Go{or-eq-323-9}{(9)} \Go{or-f-FR3-112}{S. 112}, jetzt auf das Bestehen der Funktionenkongruenz:
\[\overline{F}_k(x)\equiv\Phi_k(x) \pmod{p^{\nu-\overline{\delta}_k}}.\] \NFolio{FR3}{117}Wegen \Go{or-eq-337-6}{(6)} gilt diese Kongruenz auch \(\mkern-8mu\mon{p^{\nu-\delta}}\), und wir finden mit Benutzung von \Go{or-eq-323-9}{(9)} \Go{or-f-FR3-112}{S. 112} für die beiden Funktionen \(F_k(x)\) und \(\overline{F}_k(x)\) die Gültigkeit der Kongruenz:
\[\EqKey{or-eq-338-8}\overline{F}_k(x)\equiv F_k(x) \pmod{p^{\nu-\delta}}.\tag{8}\]
Halten wir an der schon \Go{or-f-FR3-112}{S. 112} gegebenen Festsetzung \(\nu>2\delta\) fest, so werden die Diskriminanten \(D(F_k)\) und \(D(\overline{F}_k)\) durch die gleiche höchste Potenz von \(p\) teilbar sein.

Wir bezeichnen nun wie \Go{or-f-FR3-70}{S. 70} ff. die höchste\Sic{68} in den Diskriminanten \(D(F_k)\) und Resultanten \(R(F_k, F_l)\) aufgehenden Potenzen von \(p\) durch \(p^{\delta_k}\) und \(p^{\varrho_{kl}}\) und schreiben zur Abkürzung \(g_kh_k=d_k\). Im Index \(\overline{J}(\overline{\alpha})\) der Zahl \(\overline{\alpha}\) von \(\mathfrak{A}_k\) möge \(p^{\overline{\iota}_k}\) als höchste Potenz von \(p\) aufgehen. Dann hat man nach dem eben gewonnenen Ergebnis und der Gleichung \Go{or-eq-213-2}{(2)}, \Go{or-f-FR3-69}{S. 69} zunächst die Beziehung:
\[\EqKey{or-eq-339-9}\delta_k=2\overline{\iota}_k+d_k.\tag{9}\]
Beziehen wir auch die Ausführungen über die charakteristischen Zahlen \(\gamma\) auf die Zahl \(\alpha\) und die Funktion \(F(\alpha\Sic{69})\), so ist nach unseren früheren Bezeichnungen \(\mathfrak{p}_k^{\gamma_{kl}}\) als höchste Potenz von \(\mathfrak{p}\Sic{70}\) in der Zahl \(F_l(\alpha)\) als Teiler enthalten. Die Zahl \(F_l(\overline{\alpha})\) in \(\mathfrak{A}_k\) ist somit durch \(\overline{\mathfrak{p}}_k^{\gamma_{kl}}\) als höchste Potenz von \(\overline{\mathfrak{p}}_k\) teilbar, und wir finden, daß \(p^{g_k\gamma_{kl}}\) als höchste Potenz von \(p\) in \(R(F_k, F_l)\) und also wegen \Go{or-eq-338-8}{(8)} auch in \(R(\overline{F}_k, F_l)\) enthalten ist; aus dem Begriff der Resultante der beiden Funktionen \(\overline{F}_k(x)\) und \(F_l(x)\) ergibt sich:
\[R(\overline{F}_k, F_l)=\pm\overline{N}\left(F_l(\overline{\alpha})\right).\]
Mithin sind die beiden höchsten Potenzen \(p^{g_k\gamma_{kl}}\) und \(p^{\varrho_{kl}}\) einander gleich. Es ergibt sich der Satz: \emph{Zwischen den zu den Resultanten gehörenden Exponenten \(\varrho_{kl}\) und den charakteristischen Zahlen \(\gamma\) bestehen die Beziehungen:}
\[\EqKey{or-eq-339-10}\varrho_{kl}=g_k\gamma_{kl},\quad \varrho_{kl}=g_l\gamma_{lk}.\tag{10}\]
Wegen der zweiten Gleichung beachte man nur, daß \(\varrho_{lk}=\varrho_{kl}\) gilt.

Aus \Go{or-eq-213-2}{(2)} \Go{or-f-FR3-69}{S. 69} und \Go{or-eq-262-6}{(6)} \Go{or-f-FR3-86}{S. 86} ergibt sich:
\[\EqKey{or-eq-340-11}N\left(F'(\alpha)\right)=J^2\cdot\mathbf{D},\quad N(\mathfrak{f})=J^2.\tag{11}\]
Die Norm des Führers \(\mathfrak{f}\) ist aber zufolge \Go{or-eq-274-5}{(5)}, \Go{or-f-FR3-91}{S. 91} und \Go{or-eq-295-8}{(8)}, \Go{or-f-FR3-100}{S. 100} durch die höchste Potenz:
\[p^{\sum\limits_{k} g_k\gamma_k+\sum\limits_{k} g_k\tau_k}\]
der Primzahl \(p\) teilbar. Tragen wir für \(\gamma_k\) seinen Ausdruck \Go{or-eq-291-1}{(1)}, \Go{or-f-FR3-98}{S. 98} ein und erinnern uns, daß \(p^{\iota}\) die höchste in \(J\) aufgehende Potenz von \(p\) ist, so folgt:
\[2\iota=\sum_{k\neq l} g_k\gamma_{kl}+\sum_{k} g_k\tau_k.\]
Für das einzelne Glied der ersten Summe kann man nach \Go{or-eq-339-10}{(10)} die Anzahl \(\varrho_{kl}\) schreiben. Andererseits ist zufolge \Go{or-eq-337-4}{(4)} und der zweiten Gleichung \Go{or-eq-340-11}{(11)} \(p^{g_k\tau_k}\) die höchste im Quadrat des Index \(\overline{J}(\overline{\alpha})\) der Zahl \(\overline{\alpha}\) \NFolio{FR3}{118}von \(\mathfrak{A}_k\) aufgehende Potenz von \(p\), für die wir nach \Go{or-eq-339-9}{(9)} bereits die Bezeichnung \(p^{2\overline{\iota}_k}\) haben. Somit ist:
\[2\iota=\sum_{k\neq l}\varrho_{kl}+2\sum_{k}\overline{\iota}_k,\]
und wir notieren den Satz: \emph{Der Exponent \(\iota\) der höchsten im Index \(J\) der Zahl \(\alpha\) aufgehende\Sic{71} Potenz von \(p\) ist gegeben durch:}
\[\iota=\sum_{k<l}\varrho_{kl}+\sum_{k}\overline{\iota}_k,\tag{12}\]
\emph{wo \(p^{\varrho_{kl}}\) die höchste in der Resultante \(R(F_k, F_l)\) aufgehende Potenz von \(p\) ist und \(p^{\overline{\iota}_k}\) die gleiche Bedeutung für den Index der der Zahl \(\alpha\) im \(k^{\text{ten}}\) Abbildungskörper \(\mathfrak{A}_k\) entsprechenden Zahl \(\overline{\alpha}\) hat.}

Benutzen wir für die erste Summe die in \Go{or-eq-199-17}{(17)}, \Go{or-f-FR3-64}{S. 64} eingeführte Abkürzung \(\varrho\), so ist:
\[\iota=\varrho+\sum_{k}\overline{\iota}_k,\tag{13}\]
woraus wir noch die Ungleichung entnehmen:
\[\iota\geqq\varrho.\tag{14}\]

Um zu dem \Sp{Dedekind}schen Satze über die Körperdiskriminante zu gelangen, kehren wir zu der \Go{or-f-FR3-103}{S. 103} ausgewählten primitiven ganzen Zahl \(\theta\) von \(\mathfrak{K}\) zurück, die der Gleichung \(n^{\text{ten}}\) Grades \(f(x)=0\) genügte. Der zum Primideal \(\mathfrak{p}_k\) gehörende \(\mkern-8mu\mon{p^{\nu}}\) irreduzibele Faktor \(f_k(x)\) von \(f(x)\) hatte die Gestalt:
\[\EqKey{or-eq-342-15}f_k(x)=P_k(x)^{e_k}+pM_k(x),\tag{15}\]
wo \(P_k(x)\) und \(M_k(x)\) die \Go{or-f-FR3-104}{S. 104} ff. angegebene Bedeutung haben. Die übrigen Faktoren \(f_i(x)\) in der Zerlegung von \(f(x)\mon{p^{\nu}}\) waren \(\mkern-8mu\mon{p}\) nicht durch \(P_k(x)\) teilbar. Setzen wir also:
\[\EqKey{or-eq-342-16}f(x)\equiv f_k(x)h_k(x) \pmod{p^{\nu}},\tag{16}\]
so gilt \(h_k(x)\not\equiv 0\ (\operatorname{modd} p, P_k)\). Da der Partialführer \(\mathfrak{f}_{\mathfrak{p}_k}=\mathfrak{e}\) und die Anzahl \(\gamma_k=0\) ist (vgl. \Go{or-f-FR3-105}{S. 105}), so sind der Partialführer \(\mathfrak{f}_p\) und der Führer \(\mathfrak{f}\) des Ringes \(\mathfrak{O}(\theta)\) nicht durch \(\mathfrak{p}_k\) teilbar. Aus \Go{or-eq-262-6}{(6)} \Go{or-f-FR3-86}{S. 86} folgt, daß \(\mathfrak{p}_k\) in der Körperdifferente \(\mathfrak{d}\) in derselben höchsten Potenz als Teiler enthalten ist, wie in der Zahldifferente \(f'(\theta)\). Aus \Go{or-eq-342-16}{(16)} aber ergibt sich:
\[f'(\theta)\equiv f_k'(\theta)h_k(\theta)+f_k(\theta)h_k'(\theta) \pmod{p^{\nu}}.\]
Zufolge der Auswahl von \(\theta\) gilt:
\[h_k(\theta)\not\equiv 0 \pmod{\mathfrak{p}_k},\quad f_k(\theta)\equiv 0 \pmod{\mathfrak{p}_k^{\nu e_k}}.\]
Demnach enthält \(f_k'(\theta)\) dieselbe höchste Potenz von \(\mathfrak{p}_k\) wie \(f'(\theta)\) und die Körperdifferente \(\mathfrak{d}\).

Nun ergibt sich aber aus \Go{or-eq-342-15}{(15)}:
\[f_k'(\theta)=e_kP_k(\theta)^{e_k-1}P_k'(\theta)+pM_k'(\theta),\]
wo \(P_k'(x)\) und \(M_k'(x)\) die Ableitungen von \(P_k(x)\) und \(M_k(x)\) sind. Somit ist \(P_k'(\theta)\) jedenfalls nicht durch \(\mathfrak{p}_k\) teilbar. Für \(e_k=1\) geht hiernach \(\mathfrak{p}_k\) nicht in der Körperdifferente \(\mathfrak{d}\) auf. Ist \(e_k>1\), so ist \(P_k(\theta)\) zwar \NFolio{FR3}{119}durch \(\mathfrak{p}_k\), aber nicht durch \(\mathfrak{p}_k^2\) teilbar. Unter Zusammenfassung haben wir das grundlegende Ergebnis gewonnen: \emph{Enthält die rationale Primzahl \(p\) einen Primidealteiler \(\mathfrak{p}_k\), und ist \(\mathfrak{p}_k^{e_k}\) die höchste Potenz von \(\mathfrak{p}_k\), die in \(p\) aufgeht, so ist die Körperdifferente \(\mathfrak{d}\) durch die höchste Potenz:}
\[\mathfrak{p}_k^{e_k-1+s_k}\tag{17}\]
\emph{von \(\mathfrak{p}_k\) teilbar, wo die Anzahl \(s_k\), die die „Supplementzahl“ des Primideals \(\mathfrak{p}_k\) heißt, stets gleich \(0\) ist, wenn \(e_k\) nicht durch \(p\) teilbar ist, während im Falle eines durch \(p\) teilbaren \(e_k\) stets die Bedingung \(s_k\geqq 1\) gilt.}

Gehen wir zur Norm der Differente \(\mathfrak{d}\) und also zur Grundzahl des Körpers \(\mathbf{D}\) weiter, so ergibt sich der „Satz von \Sp{Dedekind}“\Fn{Vgl. die grundlegende Arbeit „Über die Diskriminanten endlicher Körper“. Göttinger Abhandl. Bd. 29 (1882).}: \emph{Die Grundzahl \(\mathbf{D}\) des Körpers \(\mathfrak{K}\) ist durch die höchste Potenz:}
\[p^{\sum\limits_{k=1}^{\lambda} g_k(e_k-1+s_k)}\tag{18}\]
\emph{der rationalen Primzahl \(p\) teilbar, so daß sich die Grundzahl des Körpers aus Potenzen aller und nur derjenigen Primzahlen \(p\) zusammensetzt, die in \(\mathfrak{K}\) durch mindestens ein Primidealquadrat teilbar sind.}

Zur Berechnung der Supplementzahl \(s_k\) schlägt \Sp{Öystein Ore} folgenden Weg ein: Man dividiere \(f_k'(x)\) durch \(P_k(x)^{e_k-1}\) und erhält eine Darstellung von \(f_k'(x)\) in der Gestalt:
\[f_k'(x)=Q_{e_k-1}(x)P_k(x)^{e_k-1}+R_{e_k-1}(x),\]
wo der Grad des Quotienten \(<g_k\) und der des Restes kleiner als der Grad des Divisors ist. Man dividiere demnächst den Rest durch die höchste Potenz von \(P_k(x)\), deren Grad in \(x\) den des Restes nicht übertrifft. Durch Fortsetzung dieses Prozesses gelangt man zu einer Darstellung:
\[f_k'(x)=Q_{e_k-1}(x)P_k(x)^{e_k-1}+Q_{e_k-2}(x)P_k(x)^{e_k-2}+\cdots+Q_0(x),\]
wo die Quotienten, abgesehen vom ersten, auch identisch verschwinden können, mit ihren Graden aber stets unter \(g_k\) bleiben. Wir nehmen aus den Koeffizienten des einzelnen, nicht identisch verschwindenden Quotienten noch die höchste, sie gemeinsam teilende Potenz von \(p\) heraus. So gelangen wir zu einer eindeutig bestimmten Darstellung von \(f_k'(x)\) in der Gestalt:
\[\EqKey{or-eq-345-19}f_k'(x)=\sum_{\mu=0}^{e_k-1}p^{a_{\mu}}T_{\mu}(x)P_k(x)^{\mu},\tag{19}\]
wo die Funktionen \(T_k\Sic{72}(x)\) nicht alle identisch verschwinden, im Grade unter \(g_k\) bleiben und, soweit sie nicht identisch verschwinden, der Bedingung \(T_{\mu}(x)\not\equiv 0 \pmod{p}\) genügen Da hier nur der Fall \(e_k>1\) in Frage kommt, ist:
\[p^{a_{\mu}}T_{\mu}(\theta)P_k(\theta)^{\mu}\]
durch die höchste Potenz:
\[\EqKey{or-eq-345-20}\mathfrak{p}_k^{a_{\mu}e_k+\mu}\tag{20}\] \NFolio{FR3}{120}des Primideals \(\mathfrak{p}_k\) teilbar. Keine zwei Exponenten \((a_{\mu}e_k+\mu)\) sind einander gleich, da sie alle \(\mkern-8mu\mon{e_k}\) inkongruent sind. Ist der kleinste unter den Exponenten in \Go{or-eq-345-20}{(20)}, die von den nicht identisch verschwindenden Gliedern in \Go{or-eq-345-19}{(19)} rechts geliefert werden, gleich \(\sigma_k\), so geht \(\mathfrak{p}_k^{\sigma_k}\) als höchste Potenz von \(\mathfrak{p}_k\) in \(f_k'(\theta)\) und also in der Differente \(\mathfrak{d}\) auf, so daß:
\[e_k-1+s_k=\sigma_k\]
ist. Es folgt also der Satz: \emph{Die Supplementzahl \(s_k\) des Primideals \(\mathfrak{p}_k\) ist gegeben durch:}
\[\EqKey{or-eq-345-21}s_k=\sigma_k-e_k+1.\tag{21}\]

\Sp{Dedekind} hat am Schlusse seiner vorhin genannten Arbeit folgende Vermutung ausgesprochen: \emph{Ist \(p^{t_k}\) die höchste in \(e_k\) aufgehende Potenz der Primzahl \(p\), so gilt für die Supplementzahl \(s_k\) des Primideals \(\mathfrak{p}_k\) die Bedingung:}
\[\EqKey{or-eq-346-22}s_k\leqq t_ke_k.\tag{22}\]
Das Zutreffen dieser Vermutung ist zuerst von \Sp{Hensel} in der \Go{or-f-FR3-112}{S. 112} genannten Arbeit bewiesen. Vereinfachte Beweise gaben neuerdings M. \Sp{Bauer}\Fn{„Über die Differente eines algebraischen Körpers“, Math. Ann. Bd. 83 (1921); „Verschiedene Bemerkungen über die Differente und die Diskriminante eines algebraischen Körpers“, Math. Zeitschr. Bd. 16 (1923).} und Ö. \Sp{Ore}\Fn{„Bemerkungen zur Theorie der Differente“, Math. Zeitschr. Bd. 25 (1926); „Über die Bedeutung der Fundamentalgleichung in der Theorie der algebraischen Zahlkörper“, Math. Ann. Bd. 95 (1925). Vgl. auch die öfter genannte Arbeit in Bd. 96 der Math. Ann. S. 347.}. Der Beweis von \Sp{Ore} geht so vor:

Ist \(a\) der kleinste Exponent \(a_{\mu}\) in \Go{or-eq-345-19}{(19)}, der bei den nicht identisch verschwindenden Gliedern auftritt, so gilt zunächst:
\[f_k'(x)\equiv 0 \pmod{p^a}\]
identisch, und andererseits haben wir:
\[\sigma_k=ae_k+\mu,\quad \mu=0, 1, 2, \cdots, e_k-1,\]
wo \(\mu\) eine Zahl aus der angegebenen Reihe ist. Wäre nun:
\[\EqKey{or-eq-347-23}s_k>t_ke_k,\tag{23}\]
so würde aus \Go{or-eq-345-21}{(21)}:
\[\sigma_k=ae_k+\mu>t_ke_k+(e_k-1),\quad a\geqq t_k+1\]
folgen, so daß man die identische Kongruenz hätte:
\[f_k'(x)=e_kP_k(x)^{e_k-1}P_k'(x)+pM_k'(x)\equiv 0 \pmod{p^{t_k+1}}.\]
Schreiben wir \(e_k=p^{t_k}\cdot c\), so ist \(c\) eine durch \(p\) nicht teilbare ganze rationale Zahl, und man findet weiter als identische Kongruenz:
\[\EqKey{or-eq-347-24}M_k'(x)\equiv -cp^{t_k-1}P_k(x)^{cp^{t_k}-1}P_k'(x) \pmod{p^{t_k}}.\tag{24}\]

Wir verstehen jetzt unter \(\vartheta\) eine beliebige Wurzel der im rationalen Körper \(\mathfrak{R}\) irreduziblen Gleichung \(g_k^{\text{ten}}\) Grades \(P_k(x)=0\) und bilden den Körper \((\mathfrak{R}, \vartheta)\), dem \(\vartheta\) als ganze Zahl angehört. In den Entwicklungen:
\[\begin{aligned} P_k(x)&=P_k'(\vartheta)(x-\vartheta)+\frac{1}{2}P_k''(\vartheta)(x-\vartheta)^2+\cdots,\\ P_k'(x)&=P_k'(\vartheta)+P_k''(\vartheta)(x-\vartheta)+\cdots \end{aligned}\] \NFolio{FR3}{121}von \(P_k(x)\) und \(P_k'(x)\) nach ansteigenden Potenzen von \((x-\vartheta)\) sind die Koeffizienten gleichfalls ganze Zahlen von \((\mathfrak{R}, \vartheta)\); und dasselbe gilt von der Entwicklung der rechten Seite der Kongruenz \Go{or-eq-347-24}{(24)}:
\[\EqKey{or-eq-348-25}M_k'(x)\equiv -cp^{t_k-1}P_k'(\vartheta)^{cp^{t_k}}(x-\vartheta)^{cp^{t_k}-1}+\cdots \pmod{p^{t_k}}\tag{25}\]
nach ansteigenden Potenzen von \((x-\vartheta)\). Diese Kongruenz kann aber unmöglich bestehen, woraus dann die Unhaltbarkeit der Annahme \Go{or-eq-347-23}{(23)} folgt. Da nämlich \(P_k(x)\) und \(P_k'(x)\mon{p}\) teilerfremde Funktionen sind, so gibt es nach \Go{or-eq-124-6}{(6)}, \Go{or-f-FR3-39}{S. 39} zwei „Funktionen“ \(G(x)\) und \(H(x)\), die die Kongruenz befriedigen:
\[G(x)P_k'(x)+H(x)P_k(x)\equiv 1 \pmod{p}.\]
Hieraus ergibt sich:
\[G(\vartheta)P_k'(\vartheta)\equiv 1 \pmod{p},\]
so daß \(P_k'(\vartheta)\) und \(p\) teilerfremde ganze Zahlen von \((\mathfrak{R}, \vartheta)\) sind. Der Koeffizient des Anfangsgliedes in \Go{or-eq-348-25}{(25)} rechts ist also zwar durch \(p^{t_k-1}\), aber nicht durch \(p^{t_k}\) teilbar. Nun ist aber in der Entwicklung der „Funktion“ \(M_k(x)\) nach Potenzen von \((x-\vartheta)\) der Koeffizient der Potenz des Exponenten \(cp^{t_k}\) eine ganze Zahl von \((\mathfrak{R}, \vartheta)\); und also ist in der Entwicklung von \(M_k'(x)\) der Koeffizient der Potenz des Exponenten \(cp^{t_k-1}\Sic{73}\) eine durch \(p^{t_k}\) teilbare ganze Zahl von \((\mathfrak{R}, \vartheta)\). Die Kongruenz \Go{or-eq-348-25}{(25)} ist also in der Tat unmöglich und damit der \Sp{Dedekind-Hensel}sche Satz \Go{or-eq-346-22}{(22)} bewiesen.

\selectlanguage{german}\frenchspacing
\UnitStart{1.4}{PART ONE, CHAPTER 4}{1.4. Theorie der Einheiten und Äquivalenz der Ideale}
\Source{Braunschweig: Vieweg, 1928, pp.~121--155}
\PaperTitle{Viertes Kapitel.\NL Theorie der Einheiten und Äquivalenz der Ideale.}
\Head{\SecKey{1.4-s1}\HeadMark{1.4-h349}{§ 1. Satz von Minkowski}§ 1. Satz von Minkowski.}
Eine wesentliche Bereicherung hat die Theorie der Zahlkörper durch eine von \Sp{Minkowski} ausgebildete Methode erfahren, die aus geometrischen Anschauungen entsprungen ist und sich auch in ihrer allgemeinen Gestalt einer geometrischen Sprechweise bedient\Fn{Wegen der ausführlichen Begründung dieser Methode wird auf das Werk von \Sp{Minkowski} „Geometrie der Zahlen“ (Leipzig 1896) verwiesen. Vgl. auch das aus Göttinger Vorlesungen hervorgegangene Werk \Sp{Minkowskis} „Diophantische Approximationen“ (Leipzig 1907).}. Diese Methode soll hier benutzt werden, um einen Satz über lineare homogene Formen von veränderlichen Größen zu beweisen, der im Keim bei \Sp{Dirichlet} auftritt, aber in seiner verallgemeinerten und präzisierten Gestalt erst von \Sp{Minkowski} aufgestellt wurde und deshalb als der „Satz von \Sp{Minkowski}“ bezeichnet wird. Er soll hier sogleich in einer Gestalt angegeben werden, die bei den folgenden Verwendungen besonders zweckmäßig ist.

\NFolio{FR3}{122}Es seien \(n\) lineare Formen:
\[F_k(x_1, x_2, \cdots, x_n)=a_{k1}x_1+a_{k2}x_2+\cdots+a_{kn}x_n,\quad k=1, 2, \cdots, n\tag{1}\]
mit reellen Koeffizienten \(a_{kl}\) gegeben. Die Formen seien im Sinne von \GoV{I}{or-f-FR1-71}{I, 71} linear-unabhängig, so daß ihre Determinante \(D=|a_{kl}|\) einen von \(0\) verschiedenen reellen Wert hat. Es seien ferner \(b_1\), \(b_2\), \(\cdots\), \(b_n\) irgendwelche \(n\) reelle positive Größen, deren Produkt jedoch nicht kleiner als der Absolutbetrag von \(D\) sein soll:
\[\EqKey{or-eq-351-2}b_1\cdot b_2, \cdots, b_n\Sic{74}\geqq|D|.\tag{2}\]
Der Satz von \Sp{Minkowski} stellt dann folgende Tatsache fest: \emph{Es gibt unter der Bedingung \Go{or-eq-351-2}{(2)} stets \(n\) rationale ganze, nicht durchweg verschwindende Zahlen \(x_1\), \(x_2\), \(\cdots\) \(x_n\), für welche die \(n\) Bedingungen erfüllt sind:}
\[\EqKey{or-eq-351-3}|F_k(x_1, x_2, \cdots, x_n)|\leqq b_k,\quad k=1, 2, \cdots, n.\tag{3}\]

Um dies zu beweisen, gehen wir von der Annahme aus, daß es keine Lösung der Bedingungen \Go{or-eq-351-3}{(3)} in rationalen ganzen, nicht durchweg verschwindenden Zahlen \(x_1\), \(x_2\), \(\cdots\), \(x_n\) gibt, und ziehen hieraus die Folgerung, daß dann notwendig:
\[b_1\cdot b_2\cdots b_n<|D|\tag{4}\]
ist. Umgekehrt ist dann beim Bestehen der Bedingung \Go{or-eq-351-2}{(2)} die Existenz einer solchen Lösung der Bedingungen \Go{or-eq-351-3}{(3)} sichergestellt.

Die Eigenart des mit elementaren Mitteln arbeitenden Beweises wird in allen seinen Teilen bereits im niedersten Falle \(n=2\) deutlich\Fn{Der Fall \(n=1\) ist trivial.}. Hier ist der Satz zu zeigen: Gibt es keine zwei nicht zugleich verschwindende ganze Zahlen \(x_1\), \(x_2\), für die:
\[\EqKey{or-eq-353-5}|F_1(x_1, x_2)|\leqq b_1,\quad |F_2(x_1, x_2)|\leqq b_2\tag{5}\]
gilt, so ist:
\[b_1\cdot b_2<|D|.\tag{6}\]
Wir deuten die Variablen \(x_1\), \(x_2\) als rechtwinklige Koordinaten in der Ebene. Alle Punkte, deren Koordinaten rationale ganze Zahlen \(x_1=g_1\), \(x_2=g_2\) sind, bilden dann ein „Punktgitter“ in der Ebene; der einzelne dieser Punkte, symbolisch durch \((g_1, g_2)\) bezeichnet, heißt ein „Gitterpunkt“. Alle Punkte, deren Koordinaten \(x_1\), \(x_2\) die Bedingungen:
\[\EqKey{or-eq-353-7}\left\{\begin{aligned} -\frac{1}{2}b_1&\leqq F_1(x_1-g_1, x_2-g_2)\leqq+\frac{1}{2}b_1,\\ -\frac{1}{2}b_2&\leqq F_2(x_1-g_1, x_2-g_2)\leqq+\frac{1}{2}b_2 \end{aligned}\right.\tag{7}\]
erfüllen, bilden ein Parallelogramm \(\Pi_{g_1,g_2}\) mit dem Mittelpunkt \((g_1, g_2)\). Für den Inhalt \(J\) dieses Parallelogramms liefern die Elementarsätze der analytischen Geometrie:
\[\EqKey{or-eq-353-8}J=\frac{b_1\cdot b_2}{|D|}.\tag{8}\] \NFolio{FR3}{123}Der Annahme gemäß können zwei verschiedene Parallelogramme \(\Pi_{g_1,g_2}\) und \(\Pi_{g_1',g_2'}\) keinen Punkt gemein haben. Beständen nämlich neben \Go{or-eq-353-7}{(7)} für \(x_1\), \(x_2\) auch die Bedingungen:
\[\begin{aligned} -\frac{1}{2}b_1&\leqq-F_1(x_1-g_1', x_2-g_2')\leqq+\frac{1}{2}b_1,\\ -\frac{1}{2}b_2&\leqq-F_2(x_1-g_1', x_2-g_2')\leqq+\frac{1}{2}b_2, \end{aligned}\]
so würde durch ihre Addition zu \Go{or-eq-353-7}{(7)}:
\[|F_1(g_1'-g_1, g_2'-g_2)|\leqq b_1,\quad |F_2(g_1'-g_1, g_2'-g_2)|\leqq b_2\]
folgen, und wir hätten zwei nicht zugleich verschwindende rationale ganze Zahlen \(x_1=g_1'-g_1\), \(x_2=g_2'-g_2\), die die Bedingungen \Go{or-eq-353-5}{(5)} erfüllen.

Wir verstehen nun unter \(c\) den absolut größten Wert, der bei den Koordinaten der Punkte von \(\Pi_{0,0}\) vorkommt. Es gehört also \(\Pi_{0,0}\) ganz dem Quadrate \(|x_1|\leqq c\), \(|x_2|\leqq c\) an. Ist \(A\) irgend eine positive rationale ganze Zahl, so bilden die \((2A+1)^2\) Gitterpunkte mit \(|g_1|\leqq A\), \(|g_2|\leqq A\) ein quadratisch angeordnetes Schema von Gitterpunkten mit dem Mittelpunkte \((0, 0)\). Die zu ihnen gehörenden Parallelogramme \(\Pi_{g_1,g_2}\) haben einen Gesamtinhalt \((2A+1)^2\cdot J\), und sie gehören vollständig dem durch \(|x_1|\leqq A+c\), \(|x_2|\leqq A+c\) gegebenen Quadrat des Inhaltes \((2A+2c)^2\) an. Da aber keine zwei jener \((2A+1)^2\) Parallelogramme einen Punkt gemeinsam haben, so ist ihr Gesamtinhalt \((2A+1)^2\cdot J\) kleiner als \((2A+2c)^2\):
\[\begin{gathered} (2A+1)^2\cdot J<(2A+2c)^2,\\ \left(1+\frac{1}{2A}\right)^2\cdot J<\left(1+\frac{c}{A}\right)^2. \end{gathered}\]
Für \(\lim A=\infty\) folgt hieraus:
\[J\leqq 1.\]
Das Gleichheitszeichen ist unzulässig. Unsere Annahme war nämlich, daß das Parallelogramm aller die Bedingung \Go{or-eq-353-5}{(5)} erfüllenden Punkte, das den Gitterpunkt \((0, 0)\) zum Mittelpunkt hat, weder im Innern noch auf dem Rande einen weiteren Gitterpunkt aufweist. Weitere Gitterpunkte finden sich also erst in von \(0\) verschiedenen Entfernungen von jenem Parallelogramm. Man kann demnach etwa \(b_1\) um einen von \(0\) verschiedenen, hinreichend kleinen Betrag so vergrößern, daß auch das vergrößerte Parallelogramm des Inhaltes \(J'>J\) noch frei von weiteren Gitterpunkten ist. Dann ist auch \(J'\leqq 1\), woraus:
\[J<1,\quad b_1b_2<|D|\tag{9}\]
und damit der \Sp{Minkowski}sche Satz für \(n=2\) folgt.

Der allgemeine Beweis ist die genaue Übertragung dieser Überlegung auf den Fall von \(n\) Veränderlichen \(x_1\), \(x_2\), \(\cdots\), \(x_n\), wobei die geometrische Sprechweise nur die formale und vielbenutzte Bedeutung hat, analytische Maßregeln kurz kennzeichnen zu können. Wir fassen die \(x_1\), \(x_2\), \(\cdots\), \(x_n\) als Koordinaten der Punkte in einem Raume \(\mathbf{R}_n\) von \(n\) Dimensionen. Die Punkte ganzzahliger Koordinaten \(x_1=g_1\), \(x_2=g_2\), \(\cdots\), \(x_n=g_n\) \NFolio{FR3}{124}bilden in ihrer Gesamtheit ein „Punktgitter“ im \(R_n\Sic{75}\); der einzelne „Gitterpunkt“ wird symbolisch durch \((g_1,\penalty300  g_2,\penalty300  \cdots,\penalty300  g_n)\) bezeichnet. Alle Punkte, deren Koordinaten \(x_1\), \(x_2\), \(\cdots\), \(x_n\) die \(n\) Bedingungen:
\[-\frac{1}{2}b_k\leqq F_k(x_1-g_1, x_2-g_2, \cdots, x_n-g_n)\leqq+\frac{1}{2}b_k,\quad k=1, 2, \cdots, n\tag{10}\]
befriedigen, bilden ein „Parallelotop“ \(\Pi_{g_1,g_2,\ldots,g_n}\) im \(\mathbf{R}_n\), das den Gitterpunkt \((g_1,\penalty300  g_2,\penalty300  \cdots,\penalty300  g_n)\) zum Mittelpunkt hat. Schreiben wir zur Abkürzung \(F_k(x-g)\) für \(F_k(x_1-g_1,\penalty300  x_2-g_2,\penalty300  \cdots,\penalty300  x_n-g_n)\), so wird der Rauminhalt \(J\) des Parallelotops \(\Pi_{g_1,g_2,\ldots,g_n}\) erklärt als Zahlwert des \(n\)-fachen bestimmten Integrals:
\[J=\underset{|F_k(x-g)|\leqq 1/2\,b_k.}{\int\int\cdots\int} dx_1\cdot dx_2\cdots dx_n.\]
Zur Berechnung transformiert man dies Integral auf die neuen Variablen:
\[y_k=a_{k1}(x_1-g_1)+a_{k2}(x_2-g_2)+\cdots+a_{kn}(x_n-g_n),\quad k=1, 2, \cdots, n.\]
Beim transformierten „Raumelement“ tritt die Funktionaldeterminante der \(y\) in bezug auf die \(x\), also in unserem Falle die Determinante \(D\) auf, und man findet\Fn{Allgemein ist die Theorie dieser Transformation von \Sp{Jacobi} entwickelt in der Abhandlung „De determinantibus functionalibus“, Journ. f. Math. Bd. 22 (1841) oder „Gesammelte Werke“, Bd. 3. Für \(n=2\) und \(n=3\) wird die Transformation der mehrfachen Integrale meist schon in den einführenden Büchern über Differential- und Integralrechnung erörtert. Die Ausdehnung auf beliebiges \(n\) mittels des Schlusses der vollständigen Induktion findet man z. B. in dem bekannten „Lehrbuch der Differential- und Integralrechnung“ von \Sp{Serret-Harnack} (Leipzig 1885), Bd. 2, erste Hälfte, S. 329 ff.}:
\[\EqKey{or-eq-355-11}J=\frac{1}{|D|}\underset{|y_k|\leqq 1/2\,b_k.}{\int\int\cdots\int} dy_1\cdot dy_2\cdots dy_n\tag{11}\]
Das Integral \Go{or-eq-355-11}{(11)} ist sofort zu berechnen und liefert als Verallgemeinerung der Formel \Go{or-eq-353-8}{(8)}:
\[J=\frac{b_1\cdot b_2\cdots b_n}{|D|}.\tag{12}\]

Gehen wir nun wieder von der Annahme aus, daß keine Lösung der Bedingungen \Go{or-eq-351-3}{(3)} in rationalen ganzen, nicht durchweg verschwindenden Zahlen \(x_1\), \(x_2\), \(\cdots\), \(x_n\) existiere, so folgt daraus, daß keine zwei verschiedene Parallelotope \(\Pi_{g_1,g_2,\ldots,g_n}\) und \(\Pi_{g_1',g_2',\ldots,g_n'}\) einen Punkt gemein haben. Den analytischen Sinn dieser Aussage wird man sofort erkennen und ihre Richtigkeit genau wie oben im Falle \(n=2\) beweisen.

Auch der Rest der Betrachtung für \(n=2\) überträgt sich sofort auf beliebiges \(n\). An Stelle der Parallelogramme \(\Pi_{g_1,g_2}\) treten die Parallelotope \(\Pi_{g_1,g_2,\ldots,g_n}\), \(c\) ist der absolut größte Wert, der bei einer Koordinate des Parallelotops \(\Pi_{0,0,\ldots,0}\) auftritt, und \(A\) ist wieder eine beliebige rationale ganze positive Zahl. Den Bedingungen:
\[|g_k|\leqq A,\quad k=1, 2, \cdots, n\] \NFolio{FR3}{125}entsprechen jetzt \((2A+1)^n\) Gitterpunkte, und die zugehörigen Parallelotope haben den Gesamtinhalt \((2A+1)^n\cdot J\). Den durch:
\[|x_k|\leqq A+c,\quad k=1, 2, \cdots, n\]
bestimmten Teil des \(\mathfrak{R}_n\Sic{76}\) nennen wir unter Übertragung einer auf \(n=3\) bezogenen Bezeichnung einen „Würfel“; als seinen Inhalt liefert der Integralansatz \((2A+2c)^n\). Da die \((2A+1)^n\) Parallelotope, von denen keine zwei einen Punkt gemeinsam haben, diesem Würfel angehören, ohne ihn vollständig auszufüllen, gilt\Fn{Natürlich handelt es sich nur um die analytische Tatsache, daß das \(n\)-fache Integral für den links stehenden Inhalt einen kleineren Zahlwert hat, als das für den rechts stehenden Inhalt.}:
\[(2A+1)^n\cdot J<(2A+2c)^n.\]
Der Abschluß des Beweises vollzieht sich genau wie im Falle \(n=2\).

Wir nehmen jetzt an, daß \(n\) linear-unabhängige Formen gegeben seien, von denen \(r\) reelle Koeffizienten haben, während \(2s\) Formen paarweise konjugiert komplex gebaut sein mögen Die von \(0\) verschiedene Determinante sei gleich \(D\). Die reellen Formen seien etwa an erster Stelle angeordnet und also durch \(F_1\), \(F_2\), \(\cdots\), \(F_r\) bezeichnet, und weiter sei:
\[F_{r+l}\text{ zu }F_{r+s+l},\quad l=1, 2, \cdots, s\]
konjugiert komplex. Die \(n\) reellen positiven Größen \(b_1\), \(b_2\), \(\cdots\), \(b_n\) seien so gewählt, daß \(b_{r+l}=b_{r+s+l}\) für \(l=1,\penalty300  2,\penalty300  \cdots,\penalty300  s\) zutrifft. Es besteht dann der Satz: \emph{Erfüllen die reellen positiven Größen \(b\) die Bedingung:}
\[\EqKey{or-eq-358-13}b_1\cdot b_2\cdots b_n\geqq|D|,\tag{13}\]
\emph{so gibt es ein System rationaler ganzer, nicht durchweg verschwindender Zahlen \(x_1\), \(x_2\), \(\cdots\), \(x_n\) von der Art, daß die Bedingungen:}
\[\EqKey{or-eq-358-14}|F_k(x_1, x_2, \cdots, x_n)|\leqq b_k,\quad k=1, 2, \cdots, n\tag{14}\]
\emph{zutreffen.}

Zum Beweis erklären wir ein System reeller Formen \(F_1'\), \(F_2'\), \(\cdots\), \(F_n'\) durch die Festsetzungen:
\[\begin{gathered} F_k'=F_k,\quad k=1, 2, \cdots, r,\\ \left.\begin{aligned} 2F_{r+l}'&=F_{r+l}+F_{r+s+l},\\ 2iF_{r+s+l}'&=F_{r+l}-F_{r+s+l}, \end{aligned}\right\}\quad l=1, 2, \cdots, s \end{gathered}\]
und ordnen ihnen die folgenden reellen positiven Größen \(b'\) zu:
\[\begin{aligned} b_k'&=b_k,\\ b_{r+l}'&=b_{r+s+l}'=\frac{b_{r+l}}{\sqrt{2}}=\frac{b_{r+s+l}}{\sqrt{2}}. \end{aligned}\]
Die Determinante \(D'\) dieses reellen Formensystems hängt mit \(D\) durch die Gleichung zusammen:
\[|D'|=2^{-s}|D|.\]
Aus diesen Gleichungen und der Bedingung \Go{or-eq-358-13}{(13)} folgt:
\[\begin{gathered} b_1'\cdot b_2'\cdots b_n'=2^{-s}\cdot b_1\cdot b_2\cdots b_n\geqq 2^{-s}|D|=|D'|,\\ b_1'\cdot b_2'\cdots b_n'\geqq|D'|. \end{gathered}\] \NFolio{FR3}{126}Also gibt es ein System nicht durchweg verschwindender, rationaler ganzer Zahlen \(x_1\), \(x_2\), \(\cdots\), \(x_n\), für das die Bedingungen erfüllt sind:
\[\EqKey{or-eq-359-15}|F_k'(x_1, x_2, \cdots, x_n)|\leqq b_k',\quad k=1, 2, \cdots, n.\tag{15}\]
Nun gilt aber:
\[\begin{gathered} |F_{r+l}(x_1, x_2, \cdots, x_n)|^2=\left(F_{r+l}'(x_1, x_2, \cdots, x_n)\right)^2+\left(F_{r+s+l}'(x_1, x_2, \cdots, x_n)\right)^2\\ \leqq(b_{r+l}')^2+(b_{r+s+l}')^2=(b_{r+l})^2,\\ |F_{r+l}(x_1, x_2, \cdots, x_n)|\leqq b_{r+l} \end{gathered}\]
für \(l=1,\penalty300  2,\penalty300  \cdots,\penalty300  s\), woraus sich unmittelbar auch:
\[|F_{r+s+l}(x_1, x_2, \cdots, x_n)|\leqq b_{r+s+l}\]
ergibt. Da die ersten \(r\) Bedingungen \Go{or-eq-359-15}{(15)} und \Go{or-eq-359-15}{(14)}\Sic{77} ohne weiteres folgen, so ist der Beweis des Satzes geliefert.

\Head{\SecKey{1.4-s2}\HeadMark{1.4-h360}{§ 2. Äquivalenz und Klasseneinteilung der Ideale}§ 2. Äquivalenz und Klasseneinteilung der Ideale.}
Unter einem Ideal des zugrunde liegenden Körpers \(\mathfrak{K}\) verstehen wir ein ganzes oder gebrochenes Ideal im Sinne von \Go{or-f-FR3-79}{S. 79} ff. Über diese Ideale geben wir folgende grundlegende Erklärung: \emph{Ein Ideal \(\mathfrak{a}\) von \(\mathfrak{K}\) soll mit einem Ideal \(\mathfrak{b}\) dieses Körpers „äquivalent“ heißen, in Zeichen \(\mathfrak{a}\sim\mathfrak{b}\), wenn ihr Quotient ein Hauptideal von \(\mathfrak{K}\) ist:}
\[\frac{\mathfrak{a}}{\mathfrak{b}}=[\omega].\tag{1}\]

Nach den Regeln von \Go{or-f-FR3-80}{S. 80} ff. hat man:
\[\frac{\mathfrak{a}}{\mathfrak{a}}=\mathfrak{e}=[1],\quad \frac{\mathfrak{b}}{\mathfrak{a}}=\left[\frac{1}{\omega}\right],\]
so daß aus \(\mathfrak{a}\sim\mathfrak{b}\) stets auch \(\mathfrak{b}\sim\mathfrak{a}\) folgt und übrigens \(\mathfrak{a}\sim\mathfrak{a}\) gilt. Ist \(\mathfrak{a}\sim\mathfrak{b}\), und ist \(\mathfrak{c}\) irgend ein Ideal von \(\mathfrak{K}\), so folgt aus \Go{or-eq-248-10}{(10)} \Go{or-f-FR3-81}{S. 81}, daß auch \(\mathfrak{a}\cdot\mathfrak{c}\sim\mathfrak{b}\cdot\mathfrak{c}\) gilt, wie auch umgekehrt aus der letzten Äquivalenz wieder \(\mathfrak{a}\sim\mathfrak{b}\) folgt. Hieraus ergibt sich weiter: Bestehen die Äquivalenzen:
\[\EqKey{or-eq-362-2}\mathfrak{a}\sim\mathfrak{b},\quad \mathfrak{a}'\sim\mathfrak{b}',\tag{2}\]
so gilt auch:
\[\EqKey{or-eq-362-3}\mathfrak{a}\cdot\mathfrak{a}'\sim\mathfrak{b}\cdot\mathfrak{b}'.\tag{3}\]

Alle miteinander äquivalenten Ideale von \(\mathfrak{K}\) werden in eine „Idealklasse“ vereinigt, die wir mit \(\mathbf{K}\) bezeichnen. Jedes mit \(\mathfrak{e}=[1]\) äquivalente Ideal ist ein Hauptideal, und alle Hauptideale sind einander äquivalent; sie bilden die „Hauptklasse“, die mit \(\mathbf{K}_0\) bezeichnet wird. Sind \(\mathbf{K}\) und \(\mathbf{K}'\) irgend zwei Klassen, denen bzw. die Ideale \(\mathfrak{a}\) und \(\mathfrak{a}'\) willkürlich entnommen sind, so gehört \(\mathfrak{a}\cdot\mathfrak{a}'\) zufolge \Go{or-eq-362-2}{(2)} und \Go{or-eq-362-3}{(3)} stets einer bestimmten, allein von \(\mathbf{K}\) und \(\mathbf{K}'\) abhängenden Klasse \(\mathbf{K}''\) an, die wir symbolisch als Produkt \(\mathbf{K}''=\mathbf{K}\cdot\mathbf{K}'\) schreiben, und von der wir sagen, sie gehe durch „Komposition“ aus \(\mathbf{K}\) und \(\mathbf{K}'\) hervor. Aus dem kommutativen Gesetze für die Idealprodukte folgt, daß auch für die bei \NFolio{FR3}{127}der Komposition der Idealklassen auftretenden symbolischen Produkte das kommutative Gesetz gilt:
\[\mathbf{K}\cdot\mathbf{K}'=\mathbf{K}'\cdot\mathbf{K}.\tag{4}\]
Da \(\mathfrak{a}\cdot\mathfrak{e}=\mathfrak{a}\) ist, so spielt bei der Komposition der Idealklassen die Hauptklasse \(\mathbf{K}_0\) die Rolle der Einheit:
\[\EqKey{or-eq-363-5}\mathbf{K}\cdot\mathbf{K}_0=\mathbf{K}_0\cdot\mathbf{K}=\mathbf{K}.\tag{5}\]

Da es für jedes \(\mathfrak{a}\) ein Ideal \(\mathfrak{a}'\) von der Art gibt, daß \(\mathfrak{a}\cdot\mathfrak{a}'\) ein Hauptideal ist, so gibt es für jede Klasse \(\mathbf{K}\) eine Idealklasse \(\mathbf{K}'\) von der Art, daß \(\mathbf{K}\cdot\mathbf{K}'=\mathbf{K}_0\) die Hauptklasse ist. Wir nennen \(\mathbf{K}'\) zu \(\mathbf{K}\) „invers“ und bezeichnen \(\mathbf{K}'\) kurz durch \(\mathbf{K}^{-1}\). Natürlich ist \(\mathbf{K}\) auch zu \(\mathbf{K}'\) invers. Dabei ist für jede Klasse \(\mathbf{K}\) die inverse Klasse eindeutig bestimmt. Ist nämlich auch \(\mathfrak{a}\cdot\mathfrak{a}''\) ein Hauptideal, so gilt \(\mathfrak{a}\cdot\mathfrak{a}'\sim\mathfrak{a}\cdot\mathfrak{a}''\) und also \(\mathfrak{a}'\sim\mathfrak{a}''\). Hieraus folgt weiter, daß in einer Gleichung \(\mathbf{K}\cdot\mathbf{K}'=\mathbf{K}''\) nicht nur \(\mathbf{K}''\) eindeutig durch \(\mathbf{K}\) und \(\mathbf{K}'\) bestimmt ist (was schon feststeht), sondern es ist überhaupt jede der drei Klassen \(\mathbf{K}\), \(\mathbf{K}'\), \(\mathbf{K}''\) durch die beiden anderen eindeutig bestimmt. Man findet nämlich, da sich auch das assoziative Gesetz von Idealprodukten auf Klassenprodukte überträgt, aus \(\mathbf{K}\cdot\mathbf{K}'=\mathbf{K}''\) und \Go{or-eq-363-5}{(5)} sofort:
\[\mathbf{K}\cdot\mathbf{K}'\cdot\mathbf{K}'^{-1}=\mathbf{K}\cdot\mathbf{K}_0=\mathbf{K}=\mathbf{K}''\cdot\mathbf{K}'^{-1}.\]

Da jedes Ideal durch Multiplikation mit einem geeigneten Hauptideale als Produkt ein ganzes Ideal liefert, so finden sich in jeder Idealklasse \(\mathbf{K}\) ganze Ideale. Weiter aber besteht die grundlegende Tatsache: \emph{In jeder Idealklasse \(\mathbf{K}\) ist ein ganzes Ideal nachweisbar, dessen Norm \(\leqq\sqrt{|\mathbf{D}|}\) ist, unter \(\mathbf{D}\) die Körpergrundzahl verstanden.} Der Beweis ergibt sich leicht aus dem \Sp{Minkowski}schen Satze. Es sei nämlich \(\mathfrak{b}\) ein ganzes Ideal der Klasse \(\mathbf{K}^{-1}\), und in \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) sei eine Basis von \(\mathfrak{b}\) gegeben. Die Zahlen \(\gamma\) von \(\mathfrak{b}\) sind in der Gestalt:
\[\gamma=\beta_1x_1+\beta_2x_2+\cdots+\beta_nx_n\]
mit Hilfe ganzer rationaler \(x\) darstellbar. Die \(n\) mit dem einzelnen \(\gamma\) konjugierten Zahlen sind durch:
\[\EqKey{or-eq-365-6}\gamma^{(k)}=\beta_1^{(k)}x_1+\beta_2^{(k)}x_2+\cdots+\beta_n^{(k)}x_n,\quad k=1, 2, \cdots, n\tag{6}\]
gegeben, wo unter \(\gamma^{(1)}\), \(\beta_1^{(1)}\), \(\beta_2^{(1)}\), \(\cdots\) die Zahlen \(\gamma\), \(\beta_1\), \(\beta_2\), \(\cdots\) verstanden sind. In \Go{or-eq-365-6}{(6)} rechts hat man \(n\) lineare Formen einer nicht verschwindenden Determinante \(D\), wobei zu jeder etwaigen komplexen Form sich auch die konjugiert komplexe findet. Es sind also alle Vorbedingungen des \Sp{Minkowski}schen Satzes erfüllt, falls wir die Zahlen \(b_k\) alle einander gleich nehmen und durch:
\[b_k=|\sqrt[n]{D}|,\quad k=1, 2, \cdots, n\]
erklären. Demnach gibt es eine von \(0\) verschiedene ganze Zahl \(\gamma\) im Ideale \(\mathfrak{b}\), für die:
\[|\gamma^{(k)}|\leqq|\sqrt[n]{D}|,\quad k=1, 2, \cdots, n\]
und damit:
\[|N(\gamma)|\leqq|D|=N(\mathfrak{b})\cdot|\sqrt{\mathbf{D}}|\] \NFolio{FR3}{128}gilt\Fn{Man vergleiche die \Go{or-f-FR3-24}{S. 24} gegebene Erklärung der Norm eines Ideals und beachte, daß erst das Quadrat der Determinante \(D\) des Textes die Diskriminante der Basis \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) ist.}. Da \(\mathfrak{b}\) ein Teiler des Hauptideals \([\gamma]\) ist, so kann man \([\gamma]=\mathfrak{a}\cdot\mathfrak{b}\) setzen und hat in \(\mathfrak{a}\) ein ganzes Ideal der Klasse \(\mathbf{K}\). Dann aber ist:
\[|N(\gamma)|=N(\mathfrak{a})\cdot N(\mathfrak{b}),\]
und wir finden, da \(N(\mathfrak{b})\) reell und positiv ist, die Ungleichung:
\[\EqKey{or-eq-365-7}N(\mathfrak{a})\leqq|\sqrt{\mathbf{D}}|,\tag{7}\]
womit der Satz bewiesen ist.

Da \(N(\mathfrak{a})\) ganz rational und positiv ist, kommen in \(\mathfrak{K}\) nur endlich viele Zahlwerte \(N(\mathfrak{a})\) vor, die \(\leqq|\sqrt{\mathbf{D}}|\) sind; und da jeder dieser ganzzahligen Werte nur endlich viele Idealteiler hat\Fn{Man vergleiche auch den Satz von \Go{or-f-FR3-26}{S. 26}.}, so haben wir in \(\mathfrak{K}\) nur endlich viele Ideale \(\mathfrak{a}\), die der Bedingung \Go{or-eq-365-7}{(7)} genügen. Mindestens eines von ihnen findet sich in jeder Idealklasse; und da das einzelne Ideal nur einer Klasse angehört, so steht folgende Tatsache fest: \emph{Die gesamten Ideale des Körpers \(\mathfrak{K}\) bilden nur eine „endliche“ Anzahl von Idealklassen.} Bezeichnen wir die Anzahl der Idealklassen des Körpers \(\mathfrak{K}\) durch \(h\), so geht aus den voraufgehenden Entwicklungen weiter der Satz hervor: \emph{Die \(h\) Idealklassen \(\mathbf{K}_0\), \(\mathbf{K}_1\), \(\mathbf{K}_2\), \(\cdots\), \(\mathbf{K}_{h-1}\) des Körpers \(\mathfrak{K}\) bilden gegenüber Komposition eine \Sp{Abel}sche Gruppe \(\mathfrak{G}_h\) der Ordnung \(h\), in der das Einheitselement von der Hauptklasse \(\mathbf{K}_0\) geliefert wird.}

Die \(h^{\text{te}}\) Potenz jeder Idealklasse \(\mathbf{K}\) von \(\mathfrak{K}\) ist hiernach die Hauptklasse, woraus sich unmittelbar der wichtige Satz ergibt: \emph{Die \(h^{\text{te}}\) Potenz jedes Ideals \(\mathfrak{a}\) von \(\mathfrak{K}\) ist ein Hauptideal \([\omega]\) dieses Körpers:}
\[\EqKey{or-eq-367-8}\mathfrak{a}^h=[\omega].\tag{8}\]
Mit \(\omega\) ist auch die \(h^{\text{te}}\) Wurzel \(\omega_0=\sqrt[h]{\omega}\) eine algebraische Zahl. Gehört diese Zahl \(\omega_0\) auch dem Körper \(\mathfrak{K}\) an, so ist \([\omega_0]\) ein Hauptideal des Körpers. Aus \Go{or-eq-367-8}{(8)} aber folgt:
\[\mathfrak{a}^h=[\omega_0]^h,\quad \mathfrak{a}=[\omega_0],\]
so daß in diesem Falle \(\mathfrak{a}\) selbst ein Hauptideal ist. Gehört demnach \(\mathfrak{a}\) nicht der Hauptklasse \(\mathbf{K}_0\) an, so ist \(\omega_0\) nicht in \(\mathfrak{K}\) enthalten. In jedem Falle aber gilt der Satz: \emph{Das Ideal \(\mathfrak{a}\) von \(\mathfrak{K}\) besteht aus allen denjenigen Körperzahlen, die durch die dem Körper angehörende oder nicht angehörende Zahl \(\omega_0\) teilbar sind.} Dabei heißt eine Körperzahl \(\alpha\) durch \(\omega_0\) teilbar, falls der Quotient \(\frac{\alpha}{\omega_0}\) eine \emph{ganze} algebraische Zahl ist. Zunächst ist einleuchtend, daß jede Zahl \(\alpha\) aus \(\mathfrak{a}\) in diesem Sinne durch \(\omega_0\) teilbar ist. Es ist nämlich der Quotient \(\frac{\alpha^h}{\omega}\) eine \emph{ganze} Körperzahl und also \(\frac{\alpha}{\omega_0}\) eine ganze algebraische Zahl. Ist andererseits die beliebige Körperzahl \(\alpha\) durch \(\omega_0\) teilbar, so ist \(\frac{\alpha}{\omega_0}\) eine ganze algebraische Zahl und also \(\frac{\alpha^h}{\omega}\) eine \NFolio{FR3}{129}ganze Körperzahl. Demnach ist \(\alpha^h\) durch \([\omega]=\mathfrak{a}^h\) teilbar, woraus nach dem Hauptsatze von \Go{or-f-FR3-20}{S. 20} die Teilbarkeit von \(\alpha\) durch \(\mathfrak{a}\) folgt; \(\alpha\) ist also in \(\mathfrak{a}\) enthalten. \Sp{Dedekind} nennt eine solche Zahl \(\omega_0\), wenn sie dem Körper nicht angehört, eine „ideale Zahl“ von \(\mathfrak{K}\) im Gegensatz zu den Körperzahlen selbst, den „realen Zahlen“ von \(\mathfrak{K}\). \emph{Jedes ganze oder gebrochene Ideal von \(\mathfrak{K}\) besteht dann aus den gesamten Körperzahlen, die durch eine reale oder ideale Zahl von \(\mathfrak{K}\) teilbar sind.}

\Head{\SecKey{1.4-s3}\HeadMark{1.4-h368}{§ 3. Angaben über die Grundzahl D eines Körpers}§ 3. Angaben über die Grundzahl \(\mathbf{D}\) eines Körpers.}
\Sp{Minkowski} hat mittels seiner Methoden sehr leicht wichtige Feststellungen über die Grundzahl \(\mathbf{D}\) eines Zahlkörpers \(n^{\text{ten}}\) Grades machen können. Er hat zu diesem Zwecke zunächst den in \Go{or-1.4-s1}{§ 1} aufgestellten Satz einer Verschärfung unterzogen. Indem wir an den Bezeichnungen von \Go{or-1.4-s1}{§ 1} festhalten, verstehen wir unter \(\vartheta\) eine reelle positive Größe und leiten aus den in \Go{or-1.4-s1}{§ 1} benutzten positiven Größen \(b_1\), \(b_2\), \(\cdots\), \(b_n\) neue Größen \(b_1'\), \(b_2'\), \(\cdots\), \(b_n'\) durch die Festsetzungen ab:
\[\left\{\begin{aligned} b_k'&=\frac{b_k}{1+\vartheta}<b_k,\quad k=1, 2, \cdots, (n-1),\\ b_n'&=(1+\vartheta)^{n-1}b_n. \end{aligned}\right.\tag{1}\]
Dann gilt auch:
\[b_1'\cdot b_2'\cdots b_n'\geqq|D|,\]
und wir schließen auf die Existenz mindestens eines Systems nicht durchweg verschwindender rationaler ganzer Zahlen \(x_1\), \(x_2\), \(\cdots\), \(x_n\), für das:
\[\EqKey{or-eq-369-2}\left\{\begin{aligned} |F_k(x_1, \cdots, x_n)|&<b_k,\quad k=1, 2, \cdots, (n-1);\\ |F_n(x_1, \cdots, x_n)|&\leqq(1+\vartheta)^{n-1}b_n \end{aligned}\right.\tag{2}\]
zutrifft. Es gibt nur endlich viele solche Systeme ganzer Zahlen \(x_1\), \(x_2\), \(\cdots\), \(x_n\), die die Bedingungen \Go{or-eq-369-2}{(2)} erfüllen. Es enthält nämlich, geometrisch gesprochen, das bei variablen \(x\) durch \Go{or-eq-369-2}{(2)} dargestellte Polytop nur endlich viele Gitterpunkte. Auch beachte man sogleich, daß ein brauchbares System ganzer Zahlen \(x_1\), \(x_2\), \(\cdots\), \(x_n\), das bei einer Zahl \(\vartheta'<\vartheta\) auftritt, auch bei \(\vartheta\) vorkommt. Wir suchen uns unter den endlich vielen Systemen ganzer, nicht durchweg verschwindender \(x\), die \Go{or-eq-369-2}{(2)} befriedigen, ein solches aus, bei dem \(|F_n(x_1,\penalty300  x_2,\penalty300  \cdots,\penalty300  x_n)|\) minimal ausfällt. Für dieses System ist notwendig:
\[|F_n(x_1, x_2, \cdots, x_n)|\leqq b_n.\tag{3}\]
Würde nämlich für den fraglichen kleinsten Absolutwert von \(F_n\):
\[\EqKey{or-eq-369-4}|F_n(x_1, x_2, \cdots, x_n)|=(1+\eta)b_n,\quad \eta>0\tag{4}\]
gelten, so wähle man eine neue Zahl \(\vartheta'\) so, daß \((1+\vartheta')^{n-1}<1+\eta\) ist. Wir würden ein System nicht durchweg verschwindender ganzer Zahlen \(x_1'\), \(x_2'\), \(\cdots\), \(x_n'\) haben, für das:
\[\begin{aligned} |F_k(x_1', x_2', \cdots, x_n')|&<b_k,\quad k=1, 2, \cdots, (n-1),\\ |F_n(x_1', x_2', \cdots, x_n')|&\leqq(1+\vartheta')^{n-1}b_n<(1+\eta)b_n \end{aligned}\] \NFolio{FR3}{130}gelten würde. Dies ist aber nicht möglich, da das System \(x_1'\), \(x_2'\), \(\cdots\), \(x_n'\) auch die Bedingungen \Go{or-eq-369-2}{(2)} befriedigt und also \(|F_n(x_1', \cdots, x_n')|\) nicht kleiner als der Minimalwert \Go{or-eq-369-4}{(4)} sein kann. Hiermit ist folgende Verschärfung des \Sp{Minkowski}schen Satzes gewonnen: \emph{Befriedigen die reellen positiven Größen \(b_1\), \(b_2\), \(\cdots\), \(b_n\) die Bedingungen:}
\[b_1\cdot b_2\cdots b_n\geqq|D|,\tag{5}\]
\emph{so existiert mindestens ein System nicht durchweg verschwindender rationaler ganzer Zahlen \(x_1\), \(x_2\), \(\cdots\), \(x_n\), für das die Bedingungen:}
\[\left\{\begin{aligned} |F_k(x_1, x_2, \cdots, x_n)|&<b_k,\quad k=1, 2, \cdots, (n-1)\\ |F_n(x_1, x_2, \cdots, x_n)|&\leqq b_n \end{aligned}\right.\tag{6}\]
\emph{erfüllt sind.}

Für \(n=1\) ist die neue Fassung des \Sp{Minkowski}schen Satzes mit der in \Go{or-1.4-s1}{§ 1} gleichbedeutend und gibt nur eine triviale Aussage. Wir setzen demnach jetzt \(n>1\) voraus, sehen also vom rationalen Körper ab. Legt man die schärfere Fassung des Satzes der an \Go{or-eq-365-6}{(6)} \Go{or-f-FR3-127}{S. 127} angeschlossenen Rechnung zugrunde, so folgt an Stelle der Bedingung \Go{or-eq-365-7}{(7)} \Go{or-f-FR3-128}{S. 128} genauer die Ungleichung:
\[N(\mathfrak{a})<|\mathbf{D}|\Sic{78}.\tag{7}\]
Da \(N(\mathfrak{a})\) eine positive rationale ganze Zahl, also mindestens gleich \(1\) ist (nämlich für \(\mathfrak{a}=\mathfrak{e}\)), so gilt:
\[|\mathbf{D}|>1.\tag{8}\]
Es folgt als wichtiges Ergebnis: \emph{Abgesehen vom rationalen Körper \(\mathfrak{R}\), dessen Grundzahl \(\mathbf{D}=1\) ist, hat jeder Körper eine Grundzahl \(\mathbf{D}\), die absolut genommen \(>1\) ist.} Dieses Theorem ist lange als richtig vermutet, aber es ist erst \Sp{Minkowski} gelungen, den Beweis für diese Richtigkeit zu erbringen. Bei der weiteren Durchbildung seiner Methoden hat \Sp{Minkowski} sogar die sehr bemerkenswerte Ungleichung:
\[|\mathbf{D}|>\left(\frac{\pi}{4}\right)^{2s}\frac{e^{2n-\frac{1}{6n}}}{2\pi n}\tag{9}\]
zeigen können, wo \(s\) wie \Go{or-f-FR3-125}{S. 125} die Anzahl der Paare konjugiert komplexer unter den \(n\) konjugierten algebraischen Körpern bedeutet\Fn{Vgl. \Sp{Minkowski}, „Diophantische Approximationen. Eine Einführung in die Zahlentheorie“, Leipzig (1907), S. 130.}. Hieraus geht hervor, daß bei jedem \(n\) für \(\mathbf{D}\) eine untere Schranke besteht, die mit \(n\) unbegrenzt wächst. Man findet z. B. für \(n=2\):
\[\mathbf{D}\geqq 4\text{ oder }\mathbf{D}\leqq -3,\]
ebenso für \(n=3\):
\[\mathbf{D}\geqq 21\text{ oder }\mathbf{D}\leqq -13.\]

Leicht beweisbar ist folgender Satz: \emph{Ein vorgegebener Wert \(|\mathbf{D}|\) für die Grundzahl kann nur bei endlich vielen Körpern \(n^{\text{ten}}\) Grades vorkommen.} \NFolio{FR3}{131}Man gebe nämlich den Körpergrad \(n\) und den Absolutwert \(|\mathbf{D}|\). Für einen zugehörigen Körper \(\mathfrak{K}\) sei \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) eine Basis. In:
\[\EqKey{or-eq-371-10}\gamma^{(k)}=\beta_1^{(k)}x_1+\beta_2^{(k)}x_2+\cdots+\beta_n^{(k)}x_n,\quad k=1, 2, \cdots, n\tag{10}\]
sei ein System konjugierter ganzer Zahlen aus \(\mathfrak{K}\) und den mit \(\mathfrak{K}\) konjugierten Körpern gebildet. Wir setzen:
\[b_k=1,\quad k=1, 2, \cdots, (n-1);\quad b_n=|D|,\]
wo \(D\) die Determinante der Basis und also \(D^2=\mathbf{D}\) ist. Dann ist die Bedingung:
\[b_1\cdot b_2\cdots b_n\geqq|D|\]
unter Gültigkeit des Gleichheitszeichens erfüllt. Man kann also ein System nicht durchweg verschwindender rationaler ganzer Zahlen \(x_1\), \(x_2\), \(\cdots\), \(x_n\) in \Go{or-eq-371-10}{(10)} so auswählen, daß:
\[\EqKey{or-eq-371-11}|\gamma^{(k)}|<1,\quad k=1, 2, \cdots, (n-1),\quad |\gamma^{(n)}|\leqq|D|=|\sqrt{\mathbf{D}}|\tag{11}\]
wird. Von diesen \(n\) konjugierten ganzen Zahlen \(\gamma\) verschwindet keine. Ihr Produkt ist also eine von \(0\) verschiedene rationale ganze Zahl. Da die \((n-1)\) ersten Zahlen \(\gamma\) zufolge \Go{or-eq-371-11}{(11)} absolut \(<1\) sind, so gilt notwendig \(|\gamma^{(n)}|>1\). Es ist hiernach \(\gamma^{(n)}\) von den \((n-1)\) übrigen Zahlen \(\gamma\) verschieden, so daß \(\gamma^{(1)}=\gamma\) eine primitive Zahl von \(\mathfrak{K}\) ist. Der Körper \(\mathfrak{K}\) kann durch die in \(\mathfrak{R}\) irreduzibele Gleichung \(n^{\text{ten}}\) Grades für \(\gamma\) erklärt werden. Nun folgen aber aus \Go{or-eq-371-11}{(11)} obere Schranken für die Absolutwerte der symmetrischen Grundfunktionen der \(n\) Zahlen \(\gamma\). Da diese symmetrischen Grundfunktionen rationale ganze Zahlwerte haben, so stehen für \(\gamma\) nur endlich viele Gleichungen \(n^{\text{ten}}\) Grades zur Verfügung. Hieraus folgt der angegebene Satz.

\Head{\SecKey{1.4-s4}\HeadMark{1.4-h372}{§ 4. Hilfssätze zur Einheitentheorie}§ 4. Hilfssätze zur Einheitentheorie.}
Nach \Go{or-f-FR3-12}{S. 12} heißt eine ganze Zahl \(\zeta\) des Körpers \(n^{\text{ten}}\) Grades \(\mathfrak{K}\), deren Norm \(N(\zeta)=\pm 1\) ist, eine „Einheit“ des Körpers. Eine solche Zahl hat die Eigenschaft, daß auch ihr reziproker Wert \(\zeta'=\zeta^{-1}\) eine ganze Zahl von \(\mathfrak{K}\), und zwar natürlich wieder eine Einheit ist. Zugleich ist die Eigenschaft, daß mit \(\zeta\) auch \(\zeta^{-1}\) ganzzahlig ist, für eine Einheit charakteristisch. Es ist eine der größten Leistungen \Sp{Dirichlets} in der Zahlentheorie, daß er über den Zusammenhang aller einem Körper angehörenden Einheiten ein im nächsten Paragraphen aufzustellendes abschließendes Theorem entdeckt hat\Fn{Man erzählt, daß \Sp{Dirichlet} nach langem Bemühen bei seiner Italienreise in Rom, während er in der Sixtinischen Kapelle die Ostermusik anhörte, den Hauptgedanken seiner Theorie erfaßt habe.}. Einige Hilfsbetrachtungen sind hier zunächst vorauszusenden.

Wir verstehen wieder unter \(\gamma\) eine ganze Zahl von \(\mathfrak{K}\) und bezeichnen wie \Go{or-f-FR3-127}{S. 127} mit \(\gamma^{(1)}=\gamma\), \(\gamma^{(2)}\), \(\cdots\), \(\gamma^{(n)}\) die \(n\) mit \(\gamma\) konjugierten Zahlen. Ist \(C\) eine fest gewählte reelle positive Größe, und sollen die \(n\) Bedingungen:
\[|\gamma^{(k)}|\leqq C,\quad k=1, 2, \cdots, n\tag{1}\] \NFolio{FR3}{132}zugleich bestehen, so findet man durch Wiederholung der Betrachtung am Schlusse von \Go{or-1.4-s3}{§ 3}, daß es nur endlich viele Gleichungen gibt (vielleicht auch gar keine), denen \(\gamma\) genügen kann. Es folgt der Satz: \emph{Es gibt in \(\mathfrak{K}\) nur eine endliche Anzahl (oder keine) ganzer Zahlen \(\gamma\) der Art, daß die Beträge der \(n\) konjugierten Zahlen \(\gamma^{(k)}\) zugleich die reelle positive Größe \(C\) nicht übersteigen.} Hieraus läßt sich sehr leicht der weitere Satz folgern: \emph{Eine ganze Zahl \(\gamma\) aus \(\mathfrak{K}\) von der Art, daß alle \(n\) Beträge \(|\gamma^{(k)}|\) gleich \(1\) sind:}
\[\EqKey{or-eq-374-2}|\gamma^{(k)}|=1\tag{2}\]
\emph{ist eine „Einheitswurzel“.} Es sind nämlich die unendlich vielen Potenzen:
\[\EqKey{or-eq-374-3}\gamma, \gamma^2, \gamma^3, \cdots\tag{3}\]
lauter Zahlen aus \(\mathfrak{K}\), deren jede mit ihren gesamten konjugierten Zahlen zufolge \Go{or-eq-374-2}{(2)} den absoluten Betrag \(1\) hat. Also sind nach dem ersten Satze unter den Zahlen \Go{or-eq-374-3}{(3)} nur endlich viele verschieden. Ist aber etwa \(\gamma^l=\gamma^{l+m}\) mit \(m>0\), so folgt, da \(\gamma\) nicht verschwindet, \(\gamma^m=1\), so daß \(\gamma\) tatsächlich eine Einheitswurzel ist.

Einheitswurzeln sollen weiterhin immer durch \(\varepsilon\) bezeichnet werden. Die Anzahl aller in \(\mathfrak{K}\) auftretenden Einheitswurzeln ist zufolge des ersten Satzes wieder endlich und werde durch \(m\) bezeichnet. Das Produkt und ebenso der Quotient zweier in \(\mathfrak{K}\) vorkommenden Einheitswurzeln stellen wieder in \(\mathfrak{K}\) auftretende Einheitswurzeln dar. Es ergibt sich der Satz: \emph{Die gesamten \(m\) in \(\mathfrak{K}\) auftretenden Einheitswurzeln bilden eine endliche \Sp{Abel}sche Gruppe \(\mathfrak{G}_m\) der Ordnung \(m\) von zyklischer Struktur, die also aus allen \(m^{\text{ten}}\) Einheitswurzeln besteht}\Fn{In den „Vorlesungen über die Theorie der algebraischen Zahlen“ von E. \Sp{Hecke} (Leipzig 1923) ist allgemein ein ausgedehnter Gebrauch von der Theorie der endlichen und unendlichen \Sp{Abel}schen Gruppen gemacht, was sich namentlich auch bei der Behandlung der \Sp{Dirichlet}schen Einheitentheorie als sehr nützlich erweist. Die vorliegende Behandlung der \Sp{Dirichlet}schen Theorie folgt, ohne die unendlichen \Sp{Abel}schen Gruppen heranzuziehen, im wesentlichen dem Gedankengange der \Sp{Hecke}schen Darstellung.}. Die Gruppeneigenschaft ist aus den definierenden Sätzen über Gruppen (vgl. \GoV{I}{or-f-FR1-268}{I, 268}) unmittelbar erkennbar, ebenso der kommutative Charakter der Gruppe. Die beiden Einheiten \(\pm 1\) kommen in jedem Falle vor; \(+1\) ist das Einheitselement der Gruppe. Jedes Element \(\varepsilon\) der Gruppe genügt der Gleichung \(\varepsilon^m=1\) und stellt also eine \(m^{\text{te}}\) Einheitswurzel dar. Da wir \(m\) Elemente in der Gruppe haben, so besteht sie aus allen \(m^{\text{ten}}\) Einheitswurzeln.

Die primitiven \(m^{\text{ten}}\) Einheitswurzeln befriedigen nach \GoV{I}{or-f-FR1-401}{I, 401} eine in \(\mathfrak{R}\) irreduzibele Gleichung \(\varphi(m)^{\text{ten}}\) Grades, wo \(\varphi(m)\) das so bezeichnete Symbol der elementaren Zahlentheorie ist [vgl. \GoV{I}{or-eq-722-3}{(3)} in \GoV{I}{or-f-FR1-265}{I, 265}]. Es muß demgemäß \(\varphi(m)\) ein Divisor des Körpergrades \(n\) sein. Ist insbesondere \(\varphi(m)=n\), so ist eine primitive \(m^{\text{te}}\) Einheitswurzel zugleich eine primitive Körperzahl, und \(\mathfrak{K}\) heißt dann der „Kreisteilungskörper“ oder kurz der „Kreiskörper“ des \(m^{\text{ten}}\) Teilungsgrades. \emph{Außer den stets auftretenden Einheitswurzeln \(\pm 1\) können weitere nur dann vorkommen, wenn unter den} \NFolio{FR3}{133}\emph{konjugierten Körpern \(\mathfrak{K}^{(1)}\), \(\mathfrak{K}^{(2)}\), \(\cdots\), \(\mathfrak{K}^{(n)}\) kein reeller auftritt.} Mit einer nicht reellen Einheitswurzel ist nämlich stets nur eine ebensolche konjugiert. Eine nicht reelle Einheitswurzel kann aber in einem reellen Körper nicht auftreten.

Weit tiefer liegen die Sätze über diejenigen Einheiten von \(\mathfrak{K}\), die nicht Einheitswurzeln sind. Im einzelnen der Körper \(\mathfrak{K}^{(1)}=\mathfrak{K}\), \(\mathfrak{K}^{(2)}\), \(\cdots\), \(\mathfrak{K}^{(n)}\) sind natürlich die Einheiten stets den Einheiten jedes der anderen Körper konjugiert, so daß es genügen würde, die Theorie im ersten Körper \(\mathfrak{K}\) zu entwickeln. Haben wir in \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\nu}\) irgendwelche \(\nu\) Einheiten von \(\mathfrak{K}\), so gewinnen wir durch den Ansatz:
\[\zeta=\eta_1^{a_1}\cdot\eta_2^{a_2}\cdots\eta_{\nu}^{a_{\nu}},\tag{4}\]
wo die \(a\) irgendwelche \(\nu\) rationale ganze Zahlen sind, stets wieder eine Einheit des Körpers. Dafür, daß alle so zu gewinnenden Einheiten voneinander verschieden sind, ist hinreichend und notwendig, daß eine Gleichung:
\[\EqKey{or-eq-377-5}\eta_1^{b_1}\cdot\eta_2^{b_2}\cdots\eta_{\nu}^{b_{\nu}}=1\tag{5}\]
mit rationalen ganzen \(b\) nur dann zutrifft, wenn alle \(b\) gleich \(0\) sind. Ist dies der Fall, so heißen die \(\nu\) Einheiten \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\nu}\) „voneinander unabhängig“. Gibt es indessen eine Gleichung \Go{or-eq-377-5}{(5)} mit nicht durchweg verschwindenden rationalen ganzen \(b\), so heißen die \(\nu\) Einheiten \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\nu}\) „voneinander abhängig“. Es ist klar, daß die Einheiten \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\nu}\) nur dann voneinander unabhängig sein können, wenn unter ihnen keine Einheitswurzel vorkommt\Fn{Besser wird man bei der Betrachtung des Textes überhaupt den Fall ausschließen, daß unter den \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\nu}\) Einheitswurzeln vorkommen. Doch ist dies zunächst nicht erforderlich.}. Andererseits ist einleuchtend, daß für \(\nu=1\), falls \(\eta_1\) nicht eine Einheitswurzel ist, sicher der Fall der Unabhängigkeit vorliegt; denn die Potenzen \(\cdots\), \(\eta_1^{-2}\), \(\eta_1^{-1}\), \(\eta_1^0=1\), \(\eta_1\), \(\eta_1^2\), \(\cdots\) sind alle voneinander verschieden.

Man kann die Bedingung der Unabhängigkeit der \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\nu}\) voneinander in einer etwas anderen, für die Folge zweckmäßigeren Gestalt formulieren. Aus \Go{or-eq-377-5}{(5)} folgt bei Übergang zu den Absolutbeträgen und den konjugierten Körpern:
\[|\eta_1^{(k)}|^{b_1}\cdot|\eta_2^{(k)}|^{b_2}\cdots|\eta_{\nu}^{(k)}|^{b_{\nu}}=1,\quad k=1, 2, \cdots, n\tag{6}\]
und also auch:
\[\EqKey{or-eq-378-7}b_1\cdot\ln|\eta_1^{(k)}|+b_2\cdot\ln|\eta_2^{(k)}|+\cdots+b_{\nu}\cdot\ln|\eta_{\nu}^{(k)}|=0,\quad k=1, 2, \cdots, n,\tag{7}\]
wo wir unter \(\ln\) den reellen Wert des natürlichen Logarithmus verstehen. Es besteht dann der Satz: \emph{Die \(\nu\) Einheiten \(\eta_1\), \(\eta_2\), \(\cdots\) \(\eta_{\nu}\) sind stets und nur dann voneinander unabhängig, wenn die \(n\) Gleichungen \Go{or-eq-378-7}{(7)} in rationalen ganzen Zahlen \(b_1\), \(b_2\), \(\cdots\), \(b_{\nu}\), die nicht durchweg gleich \(0\) sind, nicht erfüllbar sind.} Man zeigt nämlich sofort, daß umgekehrt die \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\nu}\) voneinander abhängig sind, wenn \(\nu\) nicht durchweg verschwindende ganze rationale \(b_1\), \(b_2\), \(\cdots\), \(b_{\nu}\) die Gleichungen \Go{or-eq-378-7}{(7)} befriedigen, und umgekehrt. \NFolio{FR3}{134}Daß im Falle der Abhängigkeit ein solches Lösungssystem existiert, ist aus den voraufgehenden Entwicklungen einleuchtend. Gibt es aber ein solches Lösungssystem von \Go{or-eq-378-7}{(7)}, so folgt für dieses umgekehrt:
\[|(\eta_1^{(k)})^{b_1}\cdot(\eta_2^{(k)})^{b_2}\cdots(\eta_{\nu}^{(k)})^{b_{\nu}}|=1,\quad k=1, 2, \cdots, n.\]
Nach dem zweiten und dritten Satze ist somit \(\eta_1^{b_1}\cdot\eta_2^{b_2}\cdots\eta_{\nu}^{b_{\nu}}\) eine Einheitswurzel \(m^{\text{ten}}\) Grades, und also gilt in der Tat:
\[\eta_1^{mb_1}\cdot\eta_2^{mb_2}\cdots\eta_{\nu}^{mb_{\nu}}=1,\]
woraus die Abhängigkeit der \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\nu}\) voneinander hervorgeht.

Über die Lösbarkeit der Gleichungen \Go{or-eq-378-7}{(7)} in rationalen ganzen Zahlen \(b\) gelten nun folgende weiteren Ausführungen: Erstlich ist es nicht nötig, alle \(n\) Gleichungen \Go{or-eq-378-7}{(7)} beizubehalten; mit einer gewissen Anzahl dieser Gleichungen werden die übrigen von selbst erfüllt sein. Es mögen nämlich unter den \(n\) konjugierten Körpern \(r\) reelle und \(s\) Paare konjugiert komplexer Körper vorkommen, so daß \(r+2s=n\) ist. Die \(r\) reellen Körper seien \(\mathfrak{K}^{(1)}=\mathfrak{K}\), \(\mathfrak{K}^{(2)}\), \(\cdots\), \(\mathfrak{K}^{(r)}\), und weiter seien \(\mathfrak{K}^{(r+1)}\) und \(\mathfrak{K}^{(r+s+1)}\) konjugiert komplex, ebenso \(\mathfrak{K}^{(r+2)}\) und \(\mathfrak{K}^{(r+s+2)}\) usw. Dann gilt offenbar:
\[\EqKey{or-eq-379-8}|\eta_1^{(r+l)}|=|\eta_1^{(r+s+l)}|, \cdots, |\eta_{\nu}^{(r+l)}|=|\eta_{\nu}^{(r+s+l)}|,\quad l=1, 2, \cdots, s,\tag{8}\]
so daß die letzten \(s\) Gleichungen \Go{or-eq-378-7}{(7)} als mit den voraufgehenden \(s\) Gleichungen bzw. identisch einfach fortbleiben können. Weiter aber ist auch die \((r+s)^{\text{te}}\) Gleichung \Go{or-eq-378-7}{(7)} noch entbehrlich. Man hat nämlich wegen der Gleichungen \Go{or-eq-379-8}{(8)}
\[|\eta_i^{(1)}\cdot\eta_i^{(2)}\cdots\eta_i^{(n)}|=|\eta_i^{(1)}\cdots\eta_i^{(r)}|\cdot|\eta_i^{(r+1)}\cdots\eta_i^{(r+s)}|^2=1,\quad i=1, 2, \cdots, \nu,\]
woraus sich ergibt:
\[\begin{aligned} 2\ln|\eta_i^{(r+s)}|=&-\left(\ln|\eta_i^{(1)}|+\cdots+\ln|\eta_i^{(r)}|\right)\\ &-2\left(\ln|\eta_i^{(r+1)}|+\cdots+\ln|\eta_i^{(r+s-1)}|\right). \end{aligned}\]
Mit den \((r+s-1)\) ersten Gleichungen \Go{or-eq-378-7}{(7)} ist also die \((r+s)^{\text{te}}\) von selbst erfüllt. Schreiben wir zur Abkürzung:
\[r+s-1=t,\tag{9}\]
so folgt: \emph{Die \(\nu\) Einheiten \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\nu}\) sind stets und nur dann voneinander abhängig, wenn es \(\nu\) rationale ganze, nicht durchweg verschwindende Zahlen \(b_1\), \(b_2\), \(\cdots\), \(b_{\nu}\) gibt, die die \(t\) Gleichungen befriedigen:}
\[\EqKey{or-eq-379-10}b_1\cdot\ln|\eta_1^{(k)}|+b_2\cdot\ln|\eta_2^{(k)}|+\cdots+b_{\nu}\cdot\ln|\eta_{\nu}^{(k)}|=0,\quad k=1, 2, \cdots, t.\tag{10}\]

Weiterhin nehmen wir an, daß Einheitswurzeln unter den \(\nu\) Einheiten \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\nu}\) nicht auftreten. Dann läßt sich folgender Satz zeigen: \emph{Gibt es überhaupt eine Lösung der Gleichungen \Go{or-eq-379-10}{(10)} in reellen, nicht durchweg verschwindenden \(b_1\), \(b_2\), \(\cdots\), \(b_{\nu}\), so gibt es auch eine solche Lösung mit rationalen ganzen \(b_1\), \(b_2\), \(\cdots\), \(b_{\nu}\).} Zwei Lösungen, deren eine aus der anderen hervorgeht, indem man alle \(b\) mit einem gemeinsamen, von \(0\) verschiedenen Faktor versieht, sollen als nicht verschieden gelten. Gibt es nur eine Lösung, so stellen wir fest, ob und wie viele von den am Ende stehenden \(b_{\nu}\), \(b_{\nu-1}\), \(\cdots\) verschwinden; \(b_{\mu+1}\) sei der letzte nicht verschwindende \NFolio{FR3}{135}Wert. Sind mehrere Lösungen vorhanden, so suchen wir uns diejenige aus, bei der möglichst viele am Ende stehende \(b_{\nu}\), \(b_{\nu-1}\), \(\cdots\) verschwinden, und nehmen wieder an, daß \(b_{\mu+1}\) der letzte nicht verschwindende Wert ist. In beiden Fällen ist dann \(\mu\) eine der Zahlen \(1\), \(2\). \(3\), \(\cdots\), \(\nu-1\)\Fn{Verschwinden alle Zahlen \(b\) von \(b_2\) ab, so ist auch \(b_1=0\), da \(\eta_1\) keine Einheitswurzel ist.}, und es hat das Gleichungssystem:
\[\EqKey{or-eq-380-11}b_1'\cdot\ln|\eta_1^{(k)}|+b_2'\cdot\ln|\eta_2^{(k)}|+\cdots+b_{\mu}'\cdot\ln|\eta_{\mu}^{(k)}|=0,\quad k=1, 2, \cdots, n,\tag{11}\]
als einzige Lösung \(b_1'=0\), \(b_2'=0\), \(\cdots\), \(b_{\mu}'=0\). Da \(b_{\mu+1}\) in \Go{or-eq-379-10}{(10)} von \(0\) verschieden ist, können wir die ausgewählten Gleichungen \Go{or-eq-379-10}{(10)} durch \(b_{\mu+1}\) teilen und finden bei Benutzung der Abkürzungen:
\[-\frac{b_1}{b_{\mu+1}}=c_1,\quad -\frac{b_2}{b_{\mu+1}}=c_2,\quad \cdots,\quad -\frac{b_{\mu}}{b_{\mu+1}}=c_{\mu}\]
für die \((\mu+1)^{\text{te}}\) Einheit folgende Gleichungen
\[\EqKey{or-eq-380-12}\begin{gathered} \ln|\eta_{\mu+1}^{(k)}|=c_1\cdot\ln|\eta_1^{(k)}|+c_2\cdot\ln|\eta_2^{(k)}|+\cdots+c_{\mu}\cdot\ln|\eta_{\mu}^{(k)}|,\\ k=1, 2, \cdots, n. \end{gathered}\tag{12}\]

Wir bilden nun die folgende unendliche Reihe von Einheiten
\[\EqKey{or-eq-381-13}\zeta_l=\eta_{\mu+1}^l\cdot\eta_1^{m_1}\cdot\eta_2^{m_2}\cdots\eta_{\mu}^{m_{\mu}},\quad l=1, 2, 3, \cdots,\tag{13}\]
wobei wir für jedes \(l\) die Exponenten \(m\) als rationale ganze Zahlen so bestimmen, daß die Bedingungen:
\[\EqKey{or-eq-381-14}|lc_1+m_1|\leqq\frac{1}{2},\quad |lc_2+m_2|\leqq\frac{1}{2},\quad \cdots,\quad |lc_{\mu}+m_{\mu}|\leqq\frac{1}{2}\tag{14}\]
erfüllt sind. Da aus \Go{or-eq-380-12}{(12)} und \Go{or-eq-381-13}{(13)}:
\[\EqKey{or-eq-381-15}|\zeta_l^{(k)}|=|\eta_1^{(k)}|^{lc_1+m_1}\cdot|\eta_2^{(k)}|^{lc_2+m_2}\cdots|\eta_{\mu}^{(k)}|^{lc_{\mu}+m_{\mu}}\tag{15}\]
folgt, so läßt sich wegen \Go{or-eq-381-14}{(14)} eine bestimmte endliche Zahl \(C\) in der Art angeben, daß für alle \(l\):
\[|\zeta_l^{(k)}|<C,\quad k=1, 2, \cdots, n\]
gilt. Aus dem ersten Satze folgt also, daß in der Reihe \Go{or-eq-381-13}{(13)} nur endlich viele verschiedene Einheiten enthalten sind. Ist aber z. B.:
\[\zeta_l=\zeta_{l'},\quad l'>l,\]
so ergibt sich aus \Go{or-eq-381-15}{(15)}:
\[\left((l'-l)c_1+(m_1'-m_1)\right)\cdot\ln|\eta_1^{(k)}|+\cdots+\left((l'-l)c_{\mu}+(m_{\mu}'-m_{\mu})\right)\cdot\ln|\eta_{\mu}^{(k)}|=0.\]
Also folgt aus der an \Go{or-eq-380-11}{(11)} angeschlossenen Aussage:
\[(l'-l)c_1+(m_1'-m_1)=0,\quad \cdots,\quad (l'-l)c_{\mu}+(m_{\mu}'-m_{\mu})=0,\]
so daß sich wegen \(l'>l\) für die \(c\) in der Tat rationale Werte berechnen. Damit ist die letzte Behauptung bewiesen.

Nun läßt sich für jedes System \Go{or-eq-379-10}{(10)} nach \GoV{I}{or-f-FR1-80}{I, 80} stets dann eine Lösung in reellen, nicht durchweg verschwindenden \(b_1\), \(b_2\), \(\cdots\), \(b_{\nu}\) angeben, wenn \(\nu>t\) ist. Es folgt somit der Satz \emph{Ein System unabhängiger Einheiten des Körpers \(\mathfrak{K}\) kann sich im Höchstfall aus \(t\) Einheiten zusammensetzen, so daß \((t+1)\) Einheiten stets voneinander abhängig sind.}

\NFolio{FR3}{136}Wie bisher nehmen wir an, daß es möglich ist, aus \(\mathfrak{K}\) ein System von \(\mu\) unabhängigen Einheiten \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\mu}\) herauszugreifen, daß es indessen kein System von \((\mu+1)\) unabhängigen Einheiten in \(\mathfrak{K}\) gibt. Dann ist \(0\leqq\mu\leqq t\), wobei der Fall \(\mu=0\) als erledigt bei Seite bleiben kann; denn hier würden alle Einheiten von \(\mathfrak{K}\) Einheitswurzeln sein, und es würden die oben bereits endgültig beschriebenen Verhältnisse vorliegen. Ist nun \(\zeta\) irgend eine Einheit von \(\mathfrak{K}\), so schließen wir aus den bisherigen Entwicklungen auf eine Darstellung von \(\zeta\) in der Gestalt:
\[\EqKey{or-eq-383-16}\zeta=\varepsilon\cdot\eta_1^{c_1}\cdot\eta_2^{c_2}\cdots\eta_{\mu}^{c_{\mu}},\tag{16}\]
wo die \(c\) rationale, für \(\zeta\) eindeutig bestimmte Zahlen sind und \(\varepsilon\) eine Einheitswurzel bedeutet. Dann gilt der Satz: \emph{Es ist eine rationale ganze positive, nur von den \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\mu}\) abhängende Zahl \(N\) von der Art angebbar, daß unabhängig von \(\zeta\) die Produkte:}
\[Nc_1=e_1,\quad Nc_2=e_2,\quad \cdots,\quad Nc_{\mu}=e_{\mu}\tag{17}\]
\emph{rationale „ganze“ Zahlen sind.}

Um dies zu beweisen, schreiben wir die rationale Zahl \(c_1\) in der Gestalt \(c_1=\frac{p}{q}\) als Quotient zweier teilerfremder ganzer Zahlen, von denen \(q>0\) ist. Man bilde die \(q\) Einheiten \(\zeta^0=1\), \(\zeta\), \(\zeta^2\), \(\cdots\), \(\zeta^{q-1}\), in deren Darstellungen \Go{or-eq-383-16}{(16)} die Exponenten \(c_1\) die Werte \(0\), \(\frac{p}{q}\), \(\frac{2p}{q}\), \(\cdots\), \(\frac{(q-1)p}{q}\) haben. Wegen teilerfremder \(p\), \(q\) stellen die Zahlen \(0\), \(p\), \(2p\), \(\cdots\), \((q-1)p\) ein Restsystem \(\mkern-8mu\mon{q}\) dar. Jeder der Einheiten \(1\), \(\zeta\), \(\zeta^2\), \(\cdots\), \(\zeta^{q-1}\) setzen wir als Faktor eine Einheit:
\[\eta_1^{m_1}\cdot\eta_2^{m_2}\cdots\eta_{\mu}^{m_{\mu}}\]
hinzu, wo wir die rationalen ganzen Zahlen \(m\) so wählen, daß in der Darstellung \Go{or-eq-383-16}{(16)} jedes der \(q\) Produkte alle Exponenten \(c\) dem Intervall \(0\leqq c<1\) angehören. Dann sind insbesondere die Exponenten bei \(\eta_1\), von der Reihenfolge abgesehen, die Zahlen \(0\), \(\frac{1}{q}\), \(\frac{2}{q}\), \(\cdots\), \(\frac{q-1}{q}\), woraus hervorgeht, daß die \(q\) Produkte lauter verschiedene Einheiten darstellen (wegen der Unabhängigkeit der \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\mu}\)). Zufolge \(0\leqq c<1\) besteht für den Absolutwert eines jeden unserer \(q\) Produkte und die Absolutwerte der mit dem Produkt konjugierten Zahlen eine allein von den \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\mu}\) abhängende endliche obere Schranke. Also gehören nach dem ersten Satze die \(q\) Produkte einer gewissen endlichen Anzahl ganzer Körperzahlen an, einer Anzahl, die durch \(\mathfrak{K}\) und die \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\mu}\) gleichfalls fest bestimmt ist. Die Zahl \(q\) darf diese Anzahl nicht überschreiten. Da sich diese Betrachtung auf die Nenner von \(c_2\), \(c_3\), \(\cdots\), \(c_{\mu}\) sofort überträgt, so existiert die im Satze behauptete endliche ganze Zahl \(N\) als gemeinsames Vielfache aller endlich vielen auftretenden Nennerzahlen \(q\).

Es steht nun fest, daß jede Einheit \(\zeta\) von \(\mathfrak{K}\) in der Gestalt:
\[\zeta=\varepsilon\cdot\eta_1^{\frac{e_1}{N}}\cdot\eta_2^{\frac{e_2}{N}}\cdots\eta_{\mu}^{\frac{e_{\mu}}{N}}\] \NFolio{FR3}{137}mit einer Einheitswurzel \(\varepsilon\) und rationalen ganzen \(e_1\), \(e_2\), \(\cdots\), \(e_{\mu}\) darstellbar ist. Aus:
\[\varepsilon^N=\zeta^N\cdot\eta_1^{-e_1}\cdot\eta_2^{-e_2}\cdots\eta_{\mu}^{-e_{\mu}}\]
folgt, daß \(\varepsilon^N\) eine Einheitswurzel in \(\mathfrak{K}\), also nach der obigen Bezeichnung eine solche \(m^{\text{ten}}\) Grades ist. Man hat deshalb genauer:
\[\EqKey{or-eq-385-18}\zeta=e^{\frac{2i\pi e_0}{mN}}\cdot\eta_1^{\frac{e_1}{N}}\cdot\eta_2^{\frac{e_2}{N}}\cdots\eta_{\mu}^{\frac{e_{\mu}}{N}},\tag{18}\]
wo auch \(e_0\) eine rationale ganze Zahl ist.

Man überlege nun, welche Zahlen \(e_1\) hier wirklich auftreten können. Es handelt sich um ein System von Zahlen der Art, daß die Summe und auch die Differenz zweier von ihnen immer wieder im System enthalten ist\Fn{Produkte und Quotienten von Einheiten sind immer wieder Einheiten.}. Ein solches System stellt die Vielfachen der kleinsten positiven Zahl des Systems dar. Letztere heiße \(\nu_1\) und ist höchstens gleich \(N\). Eine Einheit, in der \(\nu_1\) wirklich auftritt, sei:
\[\EqKey{or-eq-386-19}\eta_1'=\varepsilon_1\cdot\eta_1^{\frac{\nu_1}{N}}\cdot\eta_2^{\frac{e_{12}}{N}}\cdots\eta_{\mu}^{\frac{e_{1\mu}}{N}}.\tag{19}\]
Gilt dann für die beliebig vorgelegte Einheit \(\zeta\) die Gleichung \(e_1=\nu_1\cdot e_1'\), so folgt:
\[\EqKey{or-eq-386-20}\zeta\cdot\eta_1'^{-e_1'}=e^{\frac{2i\pi e_0}{mN}}\cdot\eta_2^{\frac{e_2}{N}}\cdot\eta_3^{\frac{e_3}{N}}\cdots\eta_{\mu}^{\frac{e_{\mu}}{N}},\tag{20}\]
wo die \(e_0\), \(e_2\), \(e_3\), \(\cdots\), \(e_{\mu}\) wieder ganze Zahlen sind, aber natürlich nicht die gleichen wie in \Go{or-eq-385-18}{(18)}. Alle Einheiten von \(\mathfrak{K}\), die die Gestalt der rechten Seite von \Go{or-eq-386-20}{(20)} haben, reproduzieren sich wieder gegenüber Multiplikation und Division. Alle hierbei auftretenden Zahlen \(e_2\) reproduzieren sich also gegenüber Addition und Subtraktion. Sie sind somit wieder gerade genau alle Vielfachen einer kleinsten positiven unter ihnen, die \(\nu_2\) heiße und höchstens gleich \(N\) ist. Eine Einheit mit \(\nu_2\) sei:
\[\EqKey{or-eq-386-21}\eta_2'=\varepsilon_2\cdot\eta_2^{\frac{\nu_2}{N}}\cdot\eta_3^{\frac{e_{23}}{N}}\cdots\eta_{\mu}^{\frac{e_{2\mu}}{N}}.\tag{21}\]
Ist dann die in \Go{or-eq-386-20}{(20)} auftretende Zahl \(e_2=\nu_2\cdot e_2'\), so finden wir für die Einheit \(\zeta\):
\[\zeta\cdot\eta_1'^{-e_1'}\cdot\eta_2'^{-e_2'}=e^{\frac{2i\pi e_0}{mN}}\cdot\eta_3^{\frac{e_3}{N}}\cdots\eta_{\mu}^{\frac{e_{\mu}}{N}}.\]
Die Betrachtung wird entsprechend fortgesetzt und führt zu \(\mu\) Einheiten \(\eta_1'\), \(\eta_2'\), \(\eta_3'\), \(\cdots\), \(\eta_{\mu}'\), die mit \(\zeta\) durch:
\[\zeta\cdot\eta_1'^{-e_1'}\cdot\eta_2'^{-e_2'}\cdots\eta_{\mu}'^{-e_{\mu}'}=e^{\frac{2i\pi e}{mN}}\tag{22}\]
verbunden sind, wo \(e\) eine rationale ganze Zahl ist. Jetzt steht hier rechts und links eine Einheitswurzel aus \(\mathfrak{K}\), also eine Potenz der primitiven Einheitswurzel \(m^{\text{ten}}\) Grades:
\[\varepsilon=e^{\frac{2i\pi}{m}}.\tag{23}\] \NFolio{FR3}{138}Nehmen wir noch hinzu, was aus \Go{or-eq-386-19}{(19)}, \Go{or-eq-386-21}{(21)} und den weiter sich anreihenden Gleichungen für \(\eta_3'\), \(\eta_4'\), \(\cdots\), \(\eta_{\mu}'\) leicht hervorgeht, daß die \(\eta_1'\), \(\eta_2'\), \(\cdots\), \(\eta_{\mu}'\) voneinander unabhängig sind, so ergibt sich bei Fortlassung der oberen Indizes folgender grundlegende Satz: \emph{Ist \(\mu\) die Höchstzahl voneinander unabhängiger Einheiten in \(\mathfrak{K}\) (wo also \(0\leqq\mu\leqq t\) ist), so kann man insbesondere ein System solcher Einheiten \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\mu}\) derart wählen, daß jede Einheit \(\zeta\) von \(\mathfrak{K}\) auf eine und nur eine Art in der Gestalt:}
\[\EqKey{or-eq-386-24}\zeta=\varepsilon^{e_0}\cdot\eta_1^{e_1}\cdot\eta_2^{e_2}\cdots\eta_{\mu}^{e_{\mu}}\tag{24}\]
\emph{mit Hilfe ganzer rationaler \(e_0\), \(e_1\), \(\cdots\), \(e_{\mu}\) darstellbar ist, während umgekehrt für jedes System ganzer rationaler \(e_0\), \(e_1\), \(\cdots\), \(e_{\mu}\) in \Go{or-eq-386-24}{(24)} eine Einheit von \(\mathfrak{K}\) vorliegt.} Übrigens wolle man beachten, daß dieser Satz auch noch in dem zunächst ausgeschlossenen Falle \(\mu=0\) gültig ist.

\Head{\SecKey{1.4-s5}\HeadMark{1.4-h387}{§ 5. Satz von Dirichlet}§ 5. Satz von Dirichlet.}
Die \Sp{Dirichlet}sche Einheitentheorie wird zum Abschluß gebracht durch den Nachweis der Tatsache, daß die Höchstzahl unabhängiger Einheiten in einem Körper \(\mathfrak{K}\) stets die obere Schranke \(t\) wirklich erreicht. Der Fall \(t=0\) trifft nur zu, wenn \(r+s=1\) ist. Dann ist entweder \(r=1\), \(s=0\), was den rationalen Körper liefert, oder es ist \(r=0\), \(s=1\), man hat es also mit einem imaginären quadratischen Körper zu tun. Ist \(t=0\), so treten nur \(m\) Einheiten im Körper auf, nämlich die \(m\) Wurzeln \(m^{\text{ten}}\) Grades der Einheit. Die beiden Einheiten \(\pm 1\) kommen immer vor. Soll es noch weitere Einheiten geben, so muß \(\varphi(m)\) im Körpergrad aufgehen, und da \(m\) immer gerade ist, so hat man nur die beiden Fälle \(m=4\) und \(m=6\). Wir merken demnach den Satz an: \emph{Im imaginären Körper \((\mathfrak{R}, i)\) gibt es die vier Einheiten \(\pm 1\), \(\pm i\) und im imaginären Körper \((\mathfrak{R}, i\sqrt{3})\) die sechs Einheiten:}
\[\pm 1,\quad \frac{1\pm i\sqrt{3}}{2},\quad \frac{-1\pm i\sqrt{3}}{2};\]
\emph{alle übrigen imaginären Körper zweiten Grades haben auch nur die zwei Einheiten \(\pm 1\).}

Wir schließen jetzt den rationalen und die imaginären quadratischen Körper aus, so daß \(t>0\) ist. Wir halten an der Anordnung der \(n\) konjugierten Körper wie in \Go{or-1.4-s4}{§ 4} fest und verstehen unter \(\eta^{(1)}=\eta\), \(\eta^{(2)}\), \(\cdots\), \(\eta^{(t)}\) die mit einer Einheit \(\eta\) von \(\mathfrak{K}\) in den ersten \(t\) Körpern konjugierten Einheiten. Die Existenz von Einheiten \(\eta\) in \(\mathfrak{K}\), die nicht Einheitswurzeln sind, geht alsdann aus folgendem Satze hervor: \emph{Sind \(c_1\), \(c_2\), \(\cdots\), \(c_t\) irgendwelche reelle nicht zugleich verschwindende Größen, so kann man eine Einheit \(\eta\) in \(\mathfrak{K}\) angeben, für die der symbolisch durch \(L(\eta)\) zu bezeichnende Ausdruck:}
\[\EqKey{or-eq-389-1}L(\eta)=c_1\cdot\ln|\eta^{(1)}|+c_2\cdot\ln|\eta^{(2)}|+\cdots+c_t\cdot\ln|\eta^{(t)}|\tag{1}\]
\emph{von \(0\) verschieden ist:}
\[\EqKey{or-eq-389-2}L(\eta)\neq 0.\tag{2}\] \NFolio{FR3}{139}Man kann diesen wesentlichen Satz der \Sp{Dirichlet}schen Einheitentheorie in folgender Art auf den Satz von \Sp{Minkowski} gründen:

Wir wählen \(n\) reelle positive Größen:
\[b_1, b_2, \cdots, b_r, b_{r+1}=b_{r+s+1}, b_{r+2}=b_{r+s+2}, \cdots, b_{r+s}=b_{r+2s},\]
die die Bedingung befriedigen:
\[\EqKey{or-eq-390-3}b_1\cdot b_2\cdots b_n=|\sqrt{\mathbf{D}}|,\tag{3}\]
unter \(\mathbf{D}\) die Grundzahl von \(\mathfrak{K}\) verstanden. Dann kann man nach dem \Sp{Minkowski}schen Satze in einer Körperbasis \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) (deren Determinante die Quadratwurzel der Grundzahl ist) mit nicht durchweg verschwindenden \(x_1\), \(x_2\), \(\cdots\), \(x_n\) eine ganze Körperzahl:
\[\gamma=\beta_1x_1+\beta_2x_2+\cdots+\beta_nx_n\]
so herstellen, daß für \(\gamma^{(1)}=\gamma\), \(\gamma^{(2)}\), \(\cdots\), \(\gamma^{(n)}\) die Bedingungen gelten:
\[\EqKey{or-eq-390-4}|\gamma^{(1)}|\leqq b_1, |\gamma^{(2)}|\leqq b_2, \cdots, |\gamma^{(n)}|\leqq b_n.\tag{4}\]
Wegen \Go{or-eq-390-3}{(3)} folgt hieraus:
\[\EqKey{or-eq-390-5}1\leqq|N(\gamma)|\leqq|\sqrt{\mathbf{D}}|.\tag{5}\]
Aus \Go{or-eq-390-5}{(5)} und \Go{or-eq-390-4}{(4)} ergibt sich weiter:
\[\EqKey{or-eq-390-6}|\gamma^{(k)}|\geqq\frac{1}{|\gamma^{(1)}|\cdots|\gamma^{(k-1)}|\cdot|\gamma^{(k+1)}|\cdots|\gamma^{(n)}|}\geqq\frac{b_k}{b_1b_2\cdots b_n}=\frac{b_k}{|\sqrt{\mathbf{D}}|}.\tag{6}\]
Der Gleichung \Go{or-eq-389-1}{(1)} entsprechend setzen wir:
\[L(\gamma)=c_1\cdot\ln|\gamma^{(1)}|+c_2\cdot\ln|\gamma^{(2)}|+\cdots+c_t\cdot\ln|\gamma^{(t)}|.\tag{7}\]
Dann gilt:
\[\begin{gathered} \left|L(\gamma)-\sum_{k=1}^{t}c_k\cdot\ln b_k\right|=\left|\sum_{k=1}^{t}c_k(\ln b_k-\ln|\gamma^{(k)}|)\right|\\ =\left|\sum_{k=1}^{t}c_k\cdot\ln\frac{b_k}{|\gamma^{(k)}|}\right|\leqq\ln|\sqrt{\mathbf{D}}|\cdot\sum_{k=1}^{t}|c_k|; \end{gathered}\]
denn man hat zufolge \Go{or-eq-390-4}{(4)} und \Go{or-eq-390-6}{(6)}:
\[1\leqq\frac{b_k}{|\gamma^{(k)}|}\leqq|\sqrt{\mathbf{D}}|.\]
Setzen wir abkürzend:
\[1+\ln|\sqrt{\mathbf{D}}|\cdot\sum_{k=1}^{t}|c_k|=C,\tag{8}\]
so ist \(C\) eine reelle positive, nur von \(\mathfrak{K}\) und den anfänglich vorgelegten \(c_1\), \(c_2\), \(\cdots\) abhängende Zahl, und man hat die Ungleichung:
\[\EqKey{or-eq-390-9}\left|L(\gamma)-\sum_{k=1}^{t}c_k\cdot\ln b_k\right|<C.\tag{9}\]
Man beachte wohl, daß unter den Größen \(b\) die \(t=r+s-1\) ersten, die allein in \Go{or-eq-390-9}{(9)} auftreten, als reelle positive Größen gänzlich willkürlich wählbar sind. Die übrigen \((n-t)\) Größen \(b\) sind dann durch die obigen Festsetzungen und die Gleichung \Go{or-eq-390-3}{(3)} aus den \(t\) ersten eindeutig bestimmt. Wir merken demnach als Zwischenergebnis an: \emph{Für jedes willkürlich gewählte \NFolio{FR3}{140}System reeller positiver Größen \(b_1\), \(b_2\), \(\cdots\), \(b_t\) gibt es eine ganze Zahl \(\gamma\) in \(\mathfrak{K}\), für welche die Bedingung \Go{or-eq-390-5}{(5)} und die Ungleichung \Go{or-eq-390-9}{(9)} erfüllt sind.}

Man denke jetzt eine unendliche Folge von Systemen:
\[b_1^{(\nu)}, b_2^{(\nu)}, \cdots, b_t^{(\nu)},\quad \nu=1, 2, \cdots\]
derart gewählt, daß:
\[\sum_{k=1}^{t}c_k\cdot\ln b_k^{(\nu)}=2\nu C,\quad \nu=1, 2, \cdots\]
ist. Hierdurch ist, wie man beachten wolle, in jedem Falle die Wahl etwa der \((t-1)\) ersten \(b^{(\nu)}\) ganz frei gelassen, während \(b_t^{(\nu)}\) durch die voraufgehenden \(b^{(\nu)}\) bestimmt ist. Die im Sinne von \Go{or-eq-390-9}{(9)} zum \(\nu^{\text{ten}}\) System gehörende ganze Zahl \(\gamma\) heiße \(\gamma_{\nu}\); man hat dann zufolge \Go{or-eq-390-9}{(9)} und \Go{or-eq-390-5}{(5)}:
\[|L(\gamma_{\nu})-2\nu C|<C,\quad |N(\gamma_{\nu})|\leqq|\sqrt{\mathbf{D}}|,\]
wofür man auch schreiben kann:
\[\EqKey{or-eq-391-10}(2\nu-1)C<L(\gamma_{\nu})<(2\nu+1)C,\quad |N(\gamma_{\nu})|\leqq|\sqrt{\mathbf{D}}|.\tag{10}\]

Aus der ersten Bedingung folgt:
\[L(\gamma_1)<L(\gamma_2)<L(\gamma_3)<\cdots,\]
so daß die Zahlen \(\gamma_1\), \(\gamma_2\), \(\gamma_3\), \(\cdots\) durchweg verschieden sind. Zufolge der zweiten Bedingung \Go{or-eq-391-10}{(10)} gilt für die Norm des Hauptideals \([\gamma_{\nu}]\):
\[N([\gamma_{\nu}])\leqq|\sqrt{\mathbf{D}}|,\]
so daß zufolge eines Satzes von \Go{or-f-FR3-26}{S. 26} unter den unendlich vielen Hauptidealen nur endlich viele verschiedene sind. Gilt etwa \([\gamma_{\nu'}]=[\gamma_{\nu}]\) mit \(\nu'\neq\nu\), so sind die beiden Zahlen \(\gamma_{\nu}\) und \(\gamma_{\nu'}\) assoziiert, so daß \(\gamma_{\nu'}=\eta\cdot\gamma_{\nu}\) ist, unter \(\eta\) eine Einheit verstanden. Hieraus folgt:
\[L(\gamma_{\nu})\neq L(\gamma_{\nu'})=L(\eta\cdot\gamma_{\nu})=L(\eta)+L(\gamma_{\nu})\]
und also \(L(\eta)\neq 0\). Damit ist der aufgestellte Satz bewiesen.

Der \Sp{Dirichlet}sche Einheitensatz ist nun leicht zu gewinnen. Wir wählen \(c_1=1\), \(c_2=0\), \(c_3=0\), \(\cdots\) und schließen auf die Existenz einer ersten Einheit \(\eta_1\), für die:
\[\ln|\eta_1^{(1)}|\neq 0\]
gilt; \(\eta_1\) ist also keine Einheitswurzel. Wir nehmen weiter:
\[c_1=\ln|\eta_1^{(2)}|,\quad c_2=-\ln|\eta_1^{(1)}|,\]
wo also \(c_2\neq 0\) ist, und sind der Existenz zweier Einheiten \(\eta_1\), \(\eta_2\) sicher, für die:
\[\EqKey{or-eq-393-11}\begin{vmatrix} \ln|\eta_1^{(1)}|, & \ln|\eta_1^{(2)}| \\ \ln|\eta_2^{(1)}|, & \ln|\eta_2^{(2)}| \end{vmatrix}\neq 0\tag{11}\]
gilt. Wir setzen sodann die \(c_1\), \(c_2\), \(c_3\) gleich den mit richtigen Zeichen versehenen zweireihigen Determinanten der Matrix:
\[\begin{array}{lll} \ln|\eta_1^{(1)}|, & \ln|\eta_1^{(2)}|, & \ln|\eta_1^{(3)}| \\ \ln|\eta_2^{(1)}|, & \ln|\eta_2^{(2)}|, & \ln|\eta_2^{(3)}|, \end{array}\] \NFolio{FR3}{141}\(c_3\) insbesondere gleich der von \(0\) verschiedenen Determinante \Go{or-eq-393-11}{(11)}. Es folgt die Existenz von drei Einheiten \(\eta_1\), \(\eta_2\), \(\eta_3\) mit:
\[\begin{vmatrix} \ln|\eta_1^{(1)}|, & \ln|\eta_1^{(2)}|, & \ln|\eta_1^{(3)}| \\ \ln|\eta_2^{(1)}|, & \ln|\eta_2^{(2)}|, & \ln|\eta_2^{(3)}| \\ \ln|\eta_3^{(1)}|, & \ln|\eta_3^{(2)}|, & \ln|\eta_3^{(3)}| \end{vmatrix}\neq 0.\]
Dieser Prozeß ist fortsetzbar, solange der Satz \Go{or-eq-389-2}{(2)} anwendbar ist. Es ergibt sich also die Existenz von \(t\) Einheiten \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_t\), für die:
\[\EqKey{or-eq-393-12}\begin{vmatrix} \ln|\eta_1^{(1)}|, & \ln|\eta_1^{(2)}|, & \cdots, & \ln|\eta_1^{(t)}| \\ \ln|\eta_2^{(1)}|, & \ln|\eta_2^{(2)}|, & \cdots, & \ln|\eta_2^{(t)}| \\ \hdotsfor{4} \\ \ln|\eta_t^{(1)}|, & \ln|\eta_t^{(2)}|, & \cdots, & \ln|\eta_t^{(t)}| \end{vmatrix}\neq 0\tag{12}\]
ist. Wegen \Go{or-eq-393-12}{(12)} ist keine der Einheiten \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_t\) eine Einheitswurzel, und es gibt kein System nicht durchweg verschwindender Größen \(a_1\), \(a_2\), \(\cdots\), \(a_t\), für das die Gleichungen:
\[a_1\cdot\ln|\eta_1^{(k)}|+a_2\cdot\ln|\eta_2^{(k)}|+\cdots+a_t\cdot\ln|\eta_t^{(k)}|=0,\quad k=1, 2, \cdots, t\]
gelten. Die Höchstzahl von einander unabhängiger Einheiten ist demnach in der Tat gleich \(t\), und es besteht der „\Sp{Dirichlet}sche Satz“: \emph{Sind unter den \(n\) konjugierten Körpern \(\mathfrak{K}^{(1)}=\mathfrak{K}\), \(\mathfrak{K}^{(2)}\), \(\cdots\), \(\mathfrak{K}^{(n)}\) im ganzen \(r\) reelle und \(2s\) imaginäre enthalten, so läßt sich in \(r+s-1=t\) geeignet gewählten unabhängigen Einheiten \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_t\) und der primitiven \(m^{\text{ten}}\) Einheitswurzel \(\varepsilon=e^{\frac{2i\pi}{m}}\) jede Einheit \(\zeta\) des Körpers \(\mathfrak{K}\) auf eine und nur eine Art in der Gestalt:}
\[\EqKey{or-eq-393-13}\zeta=\varepsilon^{e_0}\cdot\eta_1^{e_1}\cdot\eta_2^{e_2}\cdots\eta_t^{e_t}\tag{13}\]
\emph{darstellen, wo die \(e_1\), \(e_2\), \(\cdots\), \(e_t\) alle Systeme rationaler ganzer Zahlen und \(e_0\) die Reihe \(1\), \(2\), \(3\)\Sic{79}, \(\cdots\), \((m-1)\) durchlaufen.}

Man sagt, die dem \Sp{Dirichlet}schen Satze zugrunde liegenden Einheiten \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_t\) bilden ein „System von Grundeinheiten“ des Körpers \(\mathfrak{K}\). Um weitere Rechnungen zu kürzen, nehmen wir in die Elemente der \((t-r)\) letzten, den imaginären Körpern \(\mathfrak{K}^{(r+1)}\), \(\cdots\), \(\mathfrak{K}^{(t)}\) entsprechenden Zeilen der in \Go{or-eq-393-12}{(12)} links stehenden Determinante je den Faktor \(2\) auf. Wir setzen also, indem wir die Zahlen \(h\) in der Bedeutung:
\[\EqKey{or-eq-394-14}h_1=1, h_2=1, \cdots, h_r=1, h_{r+1}=2, \cdots, h_t=2\tag{14}\]
gebrauchen:
\[\EqKey{or-eq-394-15}\begin{vmatrix} h_1\cdot\ln|\eta_1^{(1)}|, & \cdots, & h_1\cdot\ln|\eta_1^{(t)}| \\ \hdotsfor{3} \\ h_t\cdot\ln|\eta_t^{(1)}|, & \cdots, & h_t\cdot\ln|\eta_t^{(t)}| \end{vmatrix}=\pm R\tag{15}\]
und bestimmen das Vorzeichen so, daß \(R\) positiv wird. Der reelle positive Wert \(R\) heißt dann der „Regulator“ des Systems. Haben wir in \(\overline{\eta}_1\), \(\overline{\eta}_2\), \(\cdots\), \(\overline{\eta}_t\) ein zweites System von Grundeinheiten mit dem Regulator \(\overline{R}\), so gelten \(t\) Gleichungen:
\[\EqKey{or-eq-394-16}\overline{\eta}_k=\varepsilon_k\cdot\eta_1^{e_{k1}}\cdot\eta_2^{e_{k2}}\cdots\eta_t^{e_{kt}},\quad k=1, 2, \cdots, t\tag{16}\] \NFolio{FR3}{142}mit Einheitswurzeln \(\varepsilon\) und rationalen ganzen Zahlen \(e\). Es folgt:
\[\ln|\overline{\eta}_k^{(l)}|=e_{k1}\cdot\ln|\eta_1^{(l)}|+\cdots+e_{kt}\cdot\ln|\eta_t^{(l)}|,\quad k, l=1, 2, \cdots, t\]
und daraus nach dem Multiplikationsgesetze der Determinanten:
\[\pm\overline{R}=\pm E\cdot R,\quad E=|e_{kl}|.\]
Da man umgekehrt auch die \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_t\) entsprechend den Gleichungen \Go{or-eq-394-16}{(15)}\Sic{80} in den \(\overline{\eta}_1\), \(\overline{\eta}_2\), \(\cdots\), \(\overline{\eta}_t\) darstellen kann, so gilt \(E=\pm 1\), und man findet \(\overline{R}=R\), da wir die Regulatoren positiv nehmen wollten. Alle den Systemen von Grundeinheiten zugehörigen Regulatoren haben somit den gleichen Wert \(R\), so daß man von einem „Regulator des Körpers \(\mathfrak{K}\)“ zu sprechen hat, der ähnlich wie die Grundzahl eine dem Körper eigentümliche positive reelle Größe ist.

\Head{\SecKey{1.4-s6}\HeadMark{1.4-h395}{§ 6. Dirichlet-Dedekindsche Grenzformel}§ 6. Dirichlet-Dedekindsche Grenzformel.}
Ende der dreißiger Jahre des vorigen Jahrhunderts hat \Sp{Dirichlet} in seiner bahnbrechenden Untersuchung „Recherches sur diverses applications de l'analyse infinitésimale à la théorie des nombres“\Fn{Journ. f. Math., Bd. 19 ff. und \Sp{Dirichlets} Werke, Bd. 1, S. 411.} eine mit analytischen Mitteln arbeitende Methode zahlentheoretischer Forschung geschaffen, die sich als höchst fruchtbar erwies und auch noch die neueste Entwicklung der „analytischen Zahlentheorie“ beherrscht. Wie er in den ersten Zeilen der genannten Abhandlung sagt, wurde er zu seinen Methoden bei Gelegenheit seiner bekannten Untersuchung über die arithmetische Reihe geführt. Die Methoden erwiesen sich aber nicht nur für das entsprechende allgemeine Problem der Idealtheorie, die „Frequenz der Primideale“ betreffend, sondern zugleich für das „Problem der Klassenanzahl“ als grundlegend. \Sp{Dirichlets} eigene Untersuchungen beziehen sich nach der neueren Terminologie nur erst auf quadratische Zahlkörper. Ihre Verallgemeinerung auf beliebige algebraische Zahlkörper verdankt man \Sp{Dedekind}\Fn{Erste Andeutung in § 167 der zweiten Auflage von \Sp{Dirichlet-Dedekinds} „Vorlesungen über Zahlentheorie“ (1871).}. Eine erste grundlegende Tatsache kleidet sich in die Gestalt einer „Grenzformel“, die hier nach \Sp{Dirichlet} und \Sp{Dedekind} benannt werden soll. Sie betrifft die „Frequenz“ der Ideale in einer einzelnen der \(h\) Idealklassen \(\mathbf{K}\) unseres Zahlkörpers \(n^{\text{ten}}\) Grades \(\mathfrak{K}\). Es sei also \(\mathbf{K}\) eine beliebige unter diesen \(h\) Klassen, und \(w\) sei eine reelle positive Größe. Wir bezeichnen mit \(A_w\) die Anzahl aller ganzen Ideale \(\mathfrak{a}\) der Klasse \(\mathbf{K}\), deren Normen \(N(\mathfrak{a})\leqq w\) sind. Die \Sp{Dirichlet-Dedekind}sche Grenzformel wird dann die Tatsache zum Ausdruck bringen, \emph{daß der Quotient von \(A_w\) und \(w\) für \(\lim w=\infty\) eine endliche und von der Auswahl der Klasse \(\mathbf{K}\) unabhängige Grenze:}
\[\lim\frac{A_w}{w}\tag{1}\]
\emph{besitzt.}

\NFolio{FR3}{143}Wir verstehen unter \(\mathfrak{b}\) ein beliebiges, aber fest gewähltes ganzes Ideal der in der Gruppe \(\mathfrak{G}_h\) der Idealklassen zu \(\mathbf{K}\) inversen Klasse, die durch \(\mathbf{K}^{-1}\) bezeichnet wird. Ist alsdann \(\mathfrak{a}\) irgend ein ganzes Ideal aus \(\mathbf{K}\), so ist:
\[\mathfrak{a}\cdot\mathfrak{b}=[\alpha]\]
ein durch \(\mathfrak{b}\) teilbares Hauptideal. Da \(N(\mathfrak{a})\leqq w\) sein soll, so folgt:
\[\EqKey{or-eq-397-2}|N(\alpha)|\leqq w\cdot N(\mathfrak{b}).\tag{2}\]
Statt \(\alpha\) kann in den beiden letzten Gleichungen jede mit \(\alpha\) assoziierte Zahl \(\alpha\cdot\zeta\) treten, wo also \(\zeta\) irgend eine Einheit von \(\mathfrak{K}\) ist. Umgekehrt aber liefern zwei nicht assoziierte ganze Zahlen \(\alpha\) und \(\alpha'\), die beide durch \(\mathfrak{b}\) teilbar sind, in den Quotienten:
\[\frac{[\alpha]}{\mathfrak{b}}=\mathfrak{a},\quad \frac{[\alpha']}{\mathfrak{b}}=\mathfrak{a}'\]
stets auch zwei verschiedene ganze Ideale \(\mathfrak{a}\) und \(\mathfrak{a}'\) der Klasse \(\mathbf{K}\), deren Normen \(\leqq w\) sind. \emph{Demnach ist \(A_w\) gleich der Anzahl nicht-assoziierter ganzer Körperzahlen \(\alpha\), die durch \(\mathfrak{b}\) teilbar sind und der Bedingung \Go{or-eq-397-2}{(2)} genügen.}

Das nächste Ziel muß hiernach sein, aus einem System assoziierter ganzer Körperzahlen [vgl. \Go{or-eq-393-13}{(13)}, \Go{or-f-FR3-141}{S. 141}]:
\[\EqKey{or-eq-398-3}\overline{\alpha}=\alpha\cdot\zeta=\alpha\cdot\varepsilon^{e_0}\cdot\eta_1^{e_1}\cdot\eta_2^{e_2}\cdots\eta_t^{e_t}\tag{3}\]
jedesmal eine einzelne herauszusuchen. Ist zunächst \(\alpha\) irgend eine nichtverschwindende ganze Körperzahl, so sind auch die konjugierten Zahlen \(\alpha^{(1)}=\alpha\), \(\alpha^{(2)}\), \(\alpha^{(3)}\), \(\cdots\) alle von \(0\) verschieden. Die \(t\) linearen Gleichungen für \(c_1\), \(c_2\), \(\cdots\), \(c_t\):
\[\EqKey{or-eq-398-4}\ln\left|\frac{\alpha^{(k)}}{\sqrt[n]{N(\alpha)}}\right|=c_1\cdot\ln|\eta_1^{(k)}|+c_2\cdot\ln|\eta_2^{(k)}|+\cdots+c_t\cdot\ln|\eta_t^{(k)}|,\quad k=1, 2, \cdots, t,\tag{4}\]
deren Determinante bis auf den Faktor \(\pm 2^{t-r}\) gleich dem Regulator \(R\) ist, liefern demnach ein bestimmtes System reeller Zahlen \(c_1\), \(c_2\), \(\cdots\), \(c_t\) als Lösung. Diese \(c_1\), \(c_2\), \(\cdots\), \(c_t\) sollen die „Exponenten“ der Körperzahl \(\alpha\) heißen. Haben die \(h_1\), \(h_2\), \(\cdots\), \(h_t\) die Bedeutung \Go{or-eq-394-14}{(14)}, \Go{or-f-FR3-141}{S. 141}, und ist auch \(h_{t+1}=2\), so hat man die Gleichungen:
\[\EqKey{or-eq-398-5}\left\{\begin{gathered} h_1\cdot\ln\left|\frac{\alpha^{(1)}}{\sqrt[n]{N(\alpha)}}\right|+h_2\cdot\ln\left|\frac{\alpha^{(2)}}{\sqrt[n]{N(\alpha)}}\right|+\cdots+h_{t+1}\cdot\ln\left|\frac{\alpha^{(t+1)}}{\sqrt[n]{N(\alpha)}}\right|=0,\\ h_1\cdot\ln|\eta_i^{(1)}|+h_2\cdot\ln|\eta_i^{(2)}|+\cdots+h_{t+1}\cdot\ln|\eta_i^{(t+1)}|=0,\\ i=1, 2, \cdots, t. \end{gathered}\right.\tag{5}\]
Somit gilt die Gleichung \Go{or-eq-398-4}{(4)} auch für \(k=t+1\) und damit auch für den Rest der Indizes \(k=t+2\), \(t+3\), \(\cdots\), \(n\). Für die mit \(\alpha\) assoziierte Zahl \(\overline{\alpha}\) folgt aus \Go{or-eq-398-3}{(3)}:
\[\ln\left|\frac{\overline{\alpha}^{(k)}}{\sqrt[n]{N(\overline{\alpha})}}\right|=(c_1+e_1)\ln|\eta_1^{(k)}|+(c_2+e_2)\ln|\eta_2^{(k)}|+\cdots+(c_t+e_t)\ln|\eta_t^{(k)}|,\] \NFolio{FR3}{144}so daß die Exponenten von \(\overline{\alpha}\) durch:
\[\overline{c}_1=c_1+e_1,\quad \overline{c}_2=c_2+e_2,\quad \cdots,\quad \overline{c}_t=c_t+e_t\]
gegeben sind. Fordert man, daß diese Exponenten dem Intervalle \(0\leqq\overline{c}_k<1\) angehören, so sind die \(e_1\), \(e_2\), \(\cdots\), \(e_t\) eindeutig bestimmt, und nur \(e_0\) bleibt noch als eine der Zahlen \(0\), \(1\), \(2\), \(\cdots\), \((m-1)\) willkürlich wählbar, \(m\) im Sinne von \Go{or-f-FR3-141}{S. 141} gebraucht. \emph{In jedem System assoziierter, nicht-verschwindender ganzer Körperzahlen gibt es genau \(m\) Zahlen, deren Exponenten die Bedingungen befriedigen:}
\[\EqKey{or-eq-398-6}0\leqq c_1<1,\quad 0\leqq c_2<1,\quad \cdots,\quad 0\leqq c_t<1.\tag{6}\]
Über die Anzahl \(A_w\) aller ganzer Ideale der Klasse \(\mathbf{K}\), deren Normen \(\leqq w\) sind, gilt hiernach folgende Aussage: \emph{Das Produkt \(m\cdot A_w\) ist gleich der Anzahl aller durch \(\mathfrak{b}\) teilbarer, nicht-verschwindender ganzer Körperzahlen \(\alpha\), deren Normen absolut \(\leqq w\cdot N(\mathfrak{b})\) sind:}
\[\EqKey{or-eq-398-7}0<|N(\alpha)|=|\alpha^{(1)}\alpha^{(2)}\cdots\alpha^{(n)}|\leqq w\cdot N(\mathfrak{b}),\tag{7}\]
\emph{und deren Exponenten die Gleichungen:}
\[\EqKey{or-eq-398-8}\begin{gathered}\ln\left|\frac{\alpha^{(k)}}{\sqrt[n]{N(\alpha)}}\right|=c_1\cdot\ln|\eta_1^{(k)}|+c_2\cdot\ln|\eta_2^{(k)}|+\cdots+c_t\cdot\ln|\eta_t^{(k)}|,\\ k=1,2,\cdots,n\end{gathered}\tag{8}\]
\emph{und die Bedingungen \Go{or-eq-398-6}{(6)} befriedigen.}

Um die Bedingung zum Ausdruck zu bringen, daß \(\alpha\) durch \(\mathfrak{b}\) teilbar sein soll, wählen wir eine Basis \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) für \(\mathfrak{b}\) und haben eine Darstellung von \(\alpha\) in der Gestalt:
\[\EqKey{or-eq-399-9}\alpha=\beta_1x_1+\beta_2x_2+\cdots+\beta_nx_n\tag{9}\]
durch rationale ganze, nicht durchweg verschwindende \(x_1\), \(x_2\), \(\cdots\), \(x_n\), zu fordern. \emph{Das Produkt \(m\cdot A_w\) ist gleich der Anzahl aller Systeme rationaler ganzer, nicht durchweg verschwindender \(x_1\), \(x_2\), \(\cdots\), \(x_n\), die den Bedingungen \Go{or-eq-398-7}{(7)}, \Go{or-eq-398-8}{(8)} und \Go{or-eq-398-6}{(6)} genügen.}

Die mit den \(\beta\) konjugierten Zahlen werden wieder durch \(\beta^{(1)}=\beta\), \(\beta^{2}\Sic{81}\), \(\cdots\), \(\beta^{(n)}\) bezeichnet, so daß aus \Go{or-eq-399-9}{(9)}:
\[\EqKey{or-eq-400-10}\alpha^{(k)}=\beta_1^{(k)}x_1+\beta_2^{(k)}x_2+\cdots+\beta_n^{(k)}x_n\tag{10}\]
folgt. Andererseits ergibt sich für diese Zahlen aus \Go{or-eq-398-8}{(8)}:
\[|\alpha^{(k)}|=|\sqrt[n]{N(\alpha)}|\cdot e^{c_1\cdot\ln|\eta_1^{(k)}|+\cdots+c_t\cdot\ln|\eta_t^{(k)}|},\quad k=1,2,\cdots,n.\tag{11}\]
Unter den \(n\cdot t\) Logarithmen in den Exponenten möge der größte Absolutwert \(M\) auftreten; dann folgt wegen \Go{or-eq-398-6}{(6)} und \Go{or-eq-398-7}{(7)}:
\[\EqKey{or-eq-400-12}|\alpha^{(k)}|\leqq e^{t\cdot M}\cdot\sqrt[n]{w\cdot N(\mathfrak{b})},\quad k=1,2,\cdots,n.\tag{12}\]

Die folgende, an sich rein analytische Überlegung wird in der Darstellung sehr erleichtert, wenn wir uns der schon \Go{or-f-FR3-123}{S. 123} ff. benutzten geometrischen Sprechweise bedienen, indem wir die beliebig reell variabel gedachten \(x_1\), \(x_2\), \(\cdots\), \(x_n\) als rechtwinklige Koordinaten in einem Raume \(\mathbf{R}_n\) von \(n\) Dimensionen deuten. In diesem Raume liefern dann \NFolio{FR3}{145}wieder die Punkte rationaler ganzer Koordinaten \(x_1\), \(x_2\), \(\cdots\), \(x_n\) die Gitterpunkte; ihnen entsprechen vermöge \Go{or-eq-399-9}{(9)} eindeutig alle durch \(\mathfrak{b}\) teilbaren ganzen Körperzahlen \(\alpha\). Durch die \(n\) Gleichungen mit variablen \(x\):
\[\beta_1^{(k)}x_1+\beta_2^{(k)}x_2+\cdots+\beta_n^{(k)}x_n=0\tag{13}\]
werden \(n\) Räume \((n-1)^{\text{ter}}\) Dimension \(\mathbf{R}_{n-1}^{(1)}\), \(\mathbf{R}_{n-1}^{(2)}\), \(\cdots\), \(\mathbf{R}_{n-1}^{(n)}\) dargestellt, deren einzelner außer dem Nullpunkte keinen Gitterpunkt enthält; denn wir haben in den \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) eine „Basis“ von \(\mathfrak{b}\).

Wir verallgemeinern jetzt die an die Gleichungen \Go{or-eq-398-4}{(4)} angeschlossene Rechnung in der Art, daß wir für irgend einen endlichen Punkt des \(\mathbf{R}_n\), der jedoch keinem der Räume \(\mathbf{R}_{n-1}^{(1)}\), \(\cdots\), \(\mathbf{R}_{n-1}^{(n)}\) angehören soll, nach \Go{or-eq-400-10}{(10)} ein System von \(n\) nicht verschwindenden Zahlen \(\alpha^{(k)}\) berechnen. Die ersten \(r\) Zahlen \(\alpha^{(k)}\) sind reell, die übrigen \(2s\) zu Paaren konjugiert komplex. Die Gleichungen \Go{or-eq-398-4}{(4)}, in denen \(N(\alpha)\) das Produkt der \(n\) Zahlen \(\alpha^{(k)}\) ist, haben ein bestimmtes Lösungssystem von \(n\Sic{82}\) endlichen reellen Zahlen \(c_1\), \(c_2\), \(\cdots\), \(c_n\Sic{83}\). Mit diesen \(c_1\), \(c_2\), \(\cdots\), \(c_n\Sic{84}\) bestehen dann, da die Relationen \Go{or-eq-398-5}{(5)} in Kraft sind, die Gleichungen \Go{or-eq-398-4}{(4)} auch für \(k=t+1\), \(t+2\), \(\cdots\), \(n\).

Indem wir soeben jedem endlichen, nicht einem der \(\mathbf{R}_{n-1}^{(k)}\) angehörenden Raumpunkt \(x_1\), \(x_2\), \(\cdots\), \(x_n\) ein bestimmtes endliches Wertsystem \(c_1\), \(c_2\), \(\cdots\), \(c_n\Sic{85}\) zuordneten, wollen wir uns jetzt auf diejenigen Raumpunkte beschränken, die die Ungleichungen \Go{or-eq-398-7}{(7)} befriedigen, und deren \(c_1\), \(c_2\), \(\cdots\), \(c_n\Sic{86}\) den Intervallen \Go{or-eq-398-6}{(6)} angehören. Sie bilden einen im Endlichen liegenden Bereich \(\mathbf{B}_w'\) des Raumes; denn es bestehen für alle diese Punkte die Ungleichungen:
\[|\beta_1^{(k)}x_1+\beta_2^{(k)}x_2+\cdots+\beta_n^{(k)}x_n|\leqq e^{tM}\sqrt[n]{w\cdot N(\mathfrak{b})},\quad k=1,2,\cdots,n.\tag{14}\]
Man kann dann die letzte Aussage über die Anzahl \(A_w\) kurz dahin aussprechen, \emph{daß \(m\cdot A_w\) die Anzahl aller Gitterpunkte im Bereich \(\mathbf{B}_w'\) ist.} Der Bereich \(\mathbf{B}_w'\) wird dadurch zu einem im Endlichen gelegenen abgeschlossenen Bereich \(\mathbf{B}_w\) ausgestaltet, daß man ihm diejenigen seiner Randpunkte hinzufügt, in denen mindestens eine der Zahlen \(\alpha^{(k)}\) verschwindet (Punkte der Räume \(\mathbf{R}_{n-1}\)). Dabei kommt als einziger Gitterpunkt noch der Nullpunkt hinzu, \emph{so daß \((1+m\cdot A_w)\) die Anzahl der Gitterpunkte im abgeschlossenen Bereich \(\mathbf{B}_w\) ist.}

Wir nehmen jetzt die Transformation der Koordinaten:
\[x_k=\overline{x}_k\cdot\sqrt[n]{w},\quad k=1,2,\cdots,n\tag{15}\]
mit reell und positiv genommener Wurzel vor und deuten \(\overline{x}_1\), \(\overline{x}_2\), \(\cdots\), \(\overline{x}_n\) als Koordinaten eines zweiten Raumes \(\overline{\mathbf{R}}_n\), der umkehrbar eindeutig auf den Raum \(\mathbf{R}_n\) bezogen ist. Den Gitterpunkten im \(\mathbf{R}_n\) entsprechen die Punkte des \(\overline{\mathbf{R}}_n\), deren Koordinaten die Systeme der durch \(\sqrt[n]{w}\) geteilten ganzen rationalen \(\overline{x}_1\), \(\overline{x}_2\), \(\cdots\), \(\overline{x}_n\)\Sic{87} sind. Diese Punkte mögen, da hernach \(\lim w=\infty\) vorgeschrieben werden soll, die „Mikrogitterpunkte“ des \(\overline{\mathbf{R}}_n\) heißen.

\NFolio{FR3}{146}Dem Bereich \(\mathbf{B}_w\) entspreche im Raume \(\overline{\mathbf{R}}_n\) der Bereich \(\mathbf{B}\Sic{88}\). Um diesen direkt zu beschreiben, setzen wir:
\[\alpha^{(k)}=\overline{\alpha}^{(k)}\cdot\sqrt[n]{w}\]
und haben dann für die \(\overline{\alpha}^{(k)}\) auch die Erklärung:
\[\EqKey{or-eq-405-16}\overline{\alpha}^{(k)}=\beta_1^{(k)}\overline{x}_1+\beta_2^{(k)}\overline{x}_2+\cdots+\beta_n^{(k)}\overline{x}_n,\quad k=1,2,\cdots,n.\tag{16}\]
Aus \Go{or-eq-398-7}{(7)} folgt:
\[\EqKey{or-eq-405-17}0<|\overline{\alpha}^{(1)}\cdot\overline{\alpha}^{(2)}\cdots\overline{\alpha}^{(n)}|\leqq N(\mathfrak{b})\tag{17}\]
und ebenso aus \Go{or-eq-398-8}{(8)}:
\[\EqKey{or-eq-405-18}\begin{gathered}\ln\left|\frac{\overline{\alpha}^{(k)}}{\sqrt[n]{N(\overline{\alpha})}}\right|=c_1\cdot\ln|\eta_1^{(k)}|+c_2\cdot\ln|\eta_2^{(k)}|+\cdots+c_t\cdot\ln|\eta_t^{(k)}|,\\ k=1,2,\cdots,n,\end{gathered}\tag{18}\]
während die \(c\) auf die Intervalle \Go{or-eq-398-6}{(6)} beschränkt sind. Zum Abschluß des Bereiches kommen dann noch diejenigen Randpunkte hinzu, in denen mindestens eine der Zahlen \(\overline{\alpha}^{(k)}\) verschwindet. Auch für diese Punkte gilt der Bedingung \Go{or-eq-400-12}{(12)} entsprechend:
\[|\overline{\alpha}^{(k)}|\leqq e^{tM}\sqrt[n]{N(\mathfrak{b})},\quad k=1,2,\cdots,n.\tag{19}\]
Die Anzahl der Mikrogitterpunkte in \(\mathbf{B}\) ist gleich \((1+m\cdot A_w)\). Man beachte, daß bei der Erklärung von \(\mathbf{B}\) die Zahl \(w\) nicht mehr auftritt.

Wir legen jetzt im \(\overline{\mathbf{R}}_n\) parallel zu den „Koordinatenebenen“ \(n\) Systeme von „Parallelebenen“ durch die Mikrogitterpunkte und stellen dadurch eine reguläre Einteilung des \(\overline{\mathbf{R}}_n\) in „Würfel“ her, deren einzelner das „Volumen“ \(\frac{1}{w}\) hat. Dann ist der Grenzwert:
\[\lim_{w=\infty}\left[(1+m\cdot A_w)\cdot\frac{1}{w}\right]=\lim_{w=\infty}\left(\frac{mA_w}{w}\right)\]
das über \(\overline{\mathbf{B}}\) genommene Raumintegral, welches das „Volumen“ \(V\) dieses Bereiches definiert. Zur Auswertung des Raumintegrals verwandeln wir dieses in ein \(n\)-faches Integral:
\[\EqKey{or-eq-406-20}V=\lim_{w=\infty}\left(\frac{mA_w}{w}\right)=\iint\limits_{(\overline{\mathbf{B}})}\cdots\int d\overline{x}_1\,d\overline{x}_2\cdots d\overline{x}_n\tag{20}\]
und können das letztere leicht berechnen, indem wir wiederholt neue Integrationsvariable einführen, die dem Integrationsbereiche angepaßt sind.

Zunächst führen wir an Stelle der \(\overline{x}_k\) die \(\overline{\alpha}^{(k)}\) als Variable ein und schreiben, um sie als veränderlich zu charakterisieren und auf ihre Realitätsverhältnisse Rücksicht zu nehmen:
\[\EqKey{or-eq-407-21}\begin{gathered}\overline{\alpha}^{(1)}=z_1,\cdots,\overline{\alpha}^{(r)}=z^{r}\Sic{89},\overline{\alpha}^{(r+1)}=z_{r+1}+iz_{r+s+1},\cdots,\\ \overline{\alpha}^{(r+s)}=z_{r+s}+iz_{r+2s},\end{gathered}\tag{21}\]
wo \(r+2s=n\) ist. Der Absolutwert der Funktionaldeterminante der \(\overline{\alpha}\) in bezug auf die \(\overline{x}\) findet sich aus \Go{or-eq-405-16}{(16)}:
\[\left|\frac{\partial(\overline{\alpha}^{(1)},\overline{\alpha}^{(2)},\cdots,\overline{\alpha}^{(n)}}{\partial(\overline{x}_1,\overline{x}_2,\cdots,\overline{x}_n)}\Sic{90}\right|=N(\mathfrak{b})\cdot|\sqrt{\mathbf{D}}|,\] \NFolio{FR3}{147}wo wir für die Funktionalteterminante\Sic{91} die übliche symbolische Bezeichnung gebrauchten. Aus \Go{or-eq-407-21}{(21)} folgt weiter:
\[\left|\frac{\partial(z_1,z_2,\cdots,z_n)}{\partial(\overline{x}_1,\overline{x}_2,\cdots,\overline{x}_n)}\right|=2^{-s}N(\mathfrak{b})\cdot|\sqrt{\mathbf{D}}|.\]
Dieser Wert ist konstant, und also finden wir aus \Go{or-eq-406-20}{(20)}:
\[V=\frac{2^{s}}{N(\mathfrak{b})\sqrt{|\mathbf{D}|}}\iint\cdots\int dz_1.dz_2\cdots dz_n,\tag{22}\]
wo die Integralgrenzen durch \Go{or-eq-405-17}{(17)} sowie \Go{or-eq-405-18}{(18)} und \Go{or-eq-398-6}{(6)} gegeben sind. Wir brauchen dabei nicht an der Voraussetzung durchgehends von \(0\) verschiedener \(\overline{\alpha}^{(k)}\) festzuhalten, sondern nehmen die Randpunkte des Bereiches \(\mathbf{B}\), in denen mindestens ein \(\overline{\alpha}^{(k)}\) verschwindet, hinzu. Sie liefern keinen Beitrag zum \(n\)-fachen Integral. Doch kann man auch hernach diese Randpunkte in die Integralgrenzen mit aufnehmen, wenn die Integrationsvariablen hierfür geeignet umgeformt sind.

An Stelle der \(2s\) letzten Variablen \(z\), die von den komplexen \(\overline{\alpha}^{(k)}\) herrühren, benutzt man zweckmäßig Polarkoordinaten, indem man:
\[\overline{\alpha}^{(r+\varkappa)}=z_{r+\varkappa}+iz_{r+s+\varkappa}=\varrho_{\varkappa}\cdot e^{\vartheta_{\varkappa}i},\quad \varkappa=1,2,\cdots,s\]
schreibt; man hat also:
\[z_{r+\varkappa}=\varrho_{\varkappa}\cos\vartheta_{\varkappa},\quad z_{r+s+\varkappa}=\varrho_{\varkappa}\sin\vartheta_{\varkappa},\quad \varrho_{\varkappa}\geqq 0,\quad 0\leqq\vartheta_{\varkappa}<2\pi.\]
Die Funktionaldeterminante der \(z_1\), \(z_2\cdots\), \(z_n\) in bezug auf die Variablen \(z_1\), \(\cdots\), \(z_r\), \(\varrho_1\), \(\cdots\), \(\varrho_s\), \(\vartheta_1\), \(\cdots\), \(\vartheta_s\) formt man nach elementaren Determinantenregeln leicht um und findet
\[\frac{\partial(z_1,z_2,z_3,\cdots,z_n)}{\partial(z_1,\cdots,z_r,\varrho_1,\cdots,\varrho_s,\vartheta_1,\cdots,\vartheta_s)}=\varrho_1\cdot\varrho_2\cdots\varrho_s.\]
Sie ist nicht mehr konstant, muß also unter dem Integralzeichen verbleiben. Man findet für \(V\):
\[V=\frac{2^{s}}{N(\mathfrak{b})|\sqrt{\mathbf{D}}|}\iint\cdots\int\varrho_1\cdot\varrho_2\cdots\varrho_s\cdot dz_1\cdots dz_r\cdot d\varrho_1\cdots d\varrho_s\cdot d\vartheta_1\cdots d\vartheta_s.\]
Der Integrationsbereich ist charakterisiert durch:
\[\EqKey{or-eq-408-23}0<|z_1\cdot z_2\cdots z_r\cdot\varrho_1^{2}\cdot\varrho_2^{2}\cdots\varrho_s^{2}|\leqq N(\mathfrak{b})\tag{23}\]
entsprechend der Bedingung \Go{or-eq-405-17}{(17)}, durch:
\[\EqKey{or-eq-408-24}\left\{\begin{aligned}\ln|z_k|&=\frac{1}{n}\ln|z_1\cdots z_r\cdot\varrho_1^{2}\cdots\varrho_s^{2}|+\sum_{\lambda=1}^{t}c_{\lambda}\cdot\ln|\eta_{\lambda}^{(k)}|,\quad k=1,2,\cdots,r,\\ \ln|\varrho_{\varkappa}|&=\frac{1}{n}\ln|z_1\cdots z_r\cdot\varrho_1^{2}\cdots\varrho_s^{2}|+\sum_{\lambda=1}^{t}c_{\lambda}\cdot\ln|\eta_{\lambda}^{(r+\varkappa)}|,\quad \varkappa=1,2,\cdots,s,\end{aligned}\right.\tag{24}\]
entsprechend den Gleichungen \Go{or-eq-405-18}{(18)}, sowie durch die Bedingungen \Go{or-eq-398-6}{(6)}. Diese Bedingungen sind von den \(\vartheta\) unabhängig, so daß die \(s\) Integrationen in bezug auf die \(\vartheta\) zwischen den Grenzen \(0\) und \(2\pi\) sofort ausführbar sind. Man findet:
\[\EqKey{or-eq-408-25}V=\frac{2^{2s}\pi^{s}}{N(\mathfrak{b})|\sqrt{\mathbf{D}}|}\iint\cdots\int\varrho_1\cdot\varrho_2\cdots\varrho_s\cdot dz_1\cdots dz_r\cdot d\varrho_1\cdots d\varrho_s.\tag{25}\]

\NFolio{FR3}{148}Zur Abkürzung führe man weiter als neue Veränderliche:
\[y_1=z_1,\cdots,y_r=z_r,y_{r+1}=\varrho_1^{2},y_{r+2}=\varrho_2^{2},\cdots,y_{r+s}=y_{t+1}=\varrho_s^{2}\]
ein, wobei dann einfach:
\[2\varrho_1d\varrho_1=dy_{r+1},\cdots,2\varrho_sd\varrho_s=dy_{t+1}\]
wird. Die Unbequemlichkeit, daß sich die Integration bei den \(y_1\), \(\cdots\), \(y_r\) auf positive und negative Werte, bei den \(y_{r+1}\), \(\cdots\), \(y_t\Sic{92}\) aber nur auf positive bezieht, können wir bei der Bauart des Differentials unter \Go{or-eq-408-25}{(25)} und dem Umstande, daß in den Bedingungen \Go{or-eq-408-23}{(23)} und \Go{or-eq-408-24}{(24)} für den Integrationsbereich nur die Absolutwerte der \(z_1\), \(\cdots\), \(z_r\) vorkommen, dadurch aufheben, daß wir auch für die \(y_1\), \(\cdots\), \(y_r\) nur positive Werte zulassen und dafür das Integral mit \(2^{r}\) multiplizieren. Wir finden:
\[\EqKey{or-eq-409-26}V=\frac{2^{r+s}\pi^{s}}{N(\mathfrak{b})|\sqrt{\mathbf{D}}|}\iint\cdots\int dy_1\,dy_2\cdots dy_{t+1}.\tag{26}\]
Die Bedingungen für den Integrationsbereich sind die Ungleichungen:
\[\EqKey{or-eq-409-27}0<y_1\cdot y_2\cdots y_{t+1}\leqq N(\mathfrak{b}),\quad y_1>0,y_2>0,\cdots,y_{t+1}>0,\tag{27}\]
die Gleichungen:
\[\ln y_k=\frac{h_k}{n}\ln(y_1\cdot y_2\cdots y_{t+1})+\sum_{\lambda=1}^{t}c_{\lambda}h_k\ln|\eta_{\lambda}^{(k)}|,\quad k=1,2,\cdots,t+1\tag{28}\]
und die Ungleichungen \Go{or-eq-398-6}{(6)}, wobei \(h_1\), \(\cdots\), \(h_t\) die Bedeutung \Go{or-eq-394-14}{(14)} \Go{or-f-FR3-141}{S. 141} haben und auch \(h_{t+1}=2\) ist (wie auch \Go{or-f-FR3-143}{S. 143}).

Wir kommen zum Schluß, indem wir jetzt endlich als \((t+1)\) neue Integrationsvariable das Produkt:
\[\EqKey{or-eq-410-29}\xi=y_1\cdot y_2\cdots y_{t+1}\tag{29}\]
und die \(t\) Größen \(c_1\), \(c_2\), \(\cdots\), \(c_t\) einführen. Man hat:
\[\ln y_k=\frac{h_k}{n}\ln\xi+\sum_{\lambda=1}^{t}c_{\lambda}(h_k\ln|\eta_{\lambda}^{(k)}|),\quad k=1,2,\cdots,t+1\tag{30}\]
und findet bei Benutzung einiger elementarer Determinantensätze sowie der zweiten Gleichung \Go{or-eq-398-5}{(5)} \Go{or-f-FR3-143}{S. 143}:
\[\frac{\partial(y_1,y_2,\cdots,y_{t+1})}{\partial(\xi,c_1,\cdots,c_t)}=\frac{y_1\cdot y_2\cdots y_{t+1}}{\xi}\cdot\begin{vmatrix}h_1\ln|\eta_1^{(1)}|, & \cdots, & h_1\ln|\eta_t^{(1)}| \\ h_2\ln|\eta_1^{(2)}|, & \cdots, & h_2\ln|\eta_t^{(2)}| \\ \hdotsfor{3} \\ h_t\ln|\eta_1^{(t)}|, & \cdots, & h_t\ln|\eta_t^{(t)}|\end{vmatrix},\]
so daß der Absolutwert dieser Funktionaldeterminante wegen \Go{or-eq-410-29}{(29)} dem Regulator \(R\) des Körpers gleich ist. Damit folgt aus \Go{or-eq-409-26}{(26)}, \Go{or-eq-409-27}{(27)} und \Go{or-eq-398-6}{(6)}:
\[\begin{gathered}V=\frac{2^{r+s}\pi^{s}R}{N(\mathfrak{b})|\sqrt{\mathbf{D}}|}\int\limits_{0}^{N(\mathfrak{b})}d\xi\iint\cdots\int\limits_{0\leqq c_k<1}dc_1\cdot dc_2\cdots dc_t\\ V=\frac{2^{r+s}\cdot\pi^{s}\cdot R}{|\sqrt{\mathbf{D}}|}.\end{gathered}\] \NFolio{FR3}{149}Hiermit ist die „\Sp{Dirichlet-Dedekind}sche Grenzformel“ gewonnen: \emph{Ist \(A_w\) die Anzahl derjenigen ganzen Ideale \(\mathfrak{a}\) in einer einzelnen der \(h\) Idealklassen von \(\mathfrak{K}\), deren Normen \(N(\mathfrak{a})\leqq w\) sind, so besteht unabhängig davon, um welche Idealklasse es sich handelt, die Gleichung:}
\[\EqKey{or-eq-410-31}\lim_{w=\infty}\left(\frac{A_w}{w}\right)=\frac{2^{r+s}\cdot\pi^{s}\cdot R}{m\cdot|\sqrt{\mathbf{D}}|}.\tag{31}\]
Aus dieser wichtigen Formel geht insbesondere hervor, daß die Anzahlen \(A_w\) für irgend zwei verschiedene unter den \(h\) Idealklassen \(\mathbf{K}\) einen Quotienten liefern, der für \(\lim\Sic{93}=\infty\) die Grenze \(1\) hat.

\Head{\SecKey{1.4-s7}\HeadMark{1.4-h411}{§ 7. Problem der Klassenanzahl und ζ-Funktion von Dedekind}§ 7. Problem der Klassenanzahl und \(\zeta\)-Funktion von Dedekind.}
Den soeben in \Go{or-eq-410-31}{(31)} gewonnenen Grenzwert bezeichnen wir kurz durch \(g\):
\[\EqKey{or-eq-412-1}g=\frac{2^{r+s}\cdot\pi^{s}\cdot R}{m\cdot|\sqrt{\mathbf{D}}|}\tag{1}\]
und unterscheiden die in den \(h\) Idealklassen \(\mathbf{K}_0\), \(\mathbf{K}_1\), \(\cdots\), \(\mathbf{K}_{h-1}\) auftretenden Anzahlen \(A_w\) jetzt durch die Bezeichnungen \(A_w^{(0)}\), \(A_w^{(1)}\), \(\cdots\), \(A_w^{(h-1)}\). Schreiben wir dann:
\[A_w^{(0)}+A_w^{(1)}+\cdots+A_w^{(h-1)}=A(w),\]
so ist \(A(w)\) die Anzahl aller ganzen Ideale \(\mathfrak{a}\) des Körpers \(\mathfrak{K}\), deren Normen \(N(\mathfrak{a})\leqq w\) sind. Das Hauptergebnis von \Go{or-1.4-s6}{§ 6} aber liefert uns sofort \emph{für die Anzahl \(h\) der Idealklassen des Körpers \(\mathfrak{K}\) die Grenzformel:}
\[\EqKey{or-eq-412-2}\lim_{w=\infty}\left(\frac{A(w)}{w}\right)=g\cdot h.\tag{2}\]

Eine neue grundlegende Wendung tritt nun in der Überlegung dadurch ein, daß man den links stehenden Grenzwert noch in anderer Weise, die mit den Entwicklungen der voraufgehenden Kapitel in engem Zusammenhang steht, ausdrücken kann. Hieraus wird sich dann ein Ansatz zur Bestimmung der Anzahl \(h\) der Idealklassen des Körpers \(\mathfrak{K}\) entwickeln lassen.

Wir bezeichnen mit \(F(m)\) die Anzahl der ganzen Ideale \(\mathfrak{a}\) von \(\mathfrak{K}\), deren Norm \(N(\mathfrak{a})=m\) ist, unter \(m\) irgend eine rationale ganze positive Zahl verstanden\Fn{Es bedarf kaum des Hinweises, daß die in der Formel \Go{or-eq-412-1}{(1)} auftretende Zahl \(m\) ihre besondere von \Go{or-f-FR3-132}{S. 132} her bekannte Bedeutung hat.}. Dann ist, wenn auch \(w\) eine solche Zahl ist:
\[A(w)=\sum_{m=1}^{w}F(m).\tag{3}\]
Für die Anzahl \(F(m)\) aber gilt die Regel: \emph{Ist \(m=m_1\cdot m_2\), und sind \(m_1\) und \(m_2\) teilerfremde positive ganze Zahlen, so ist:}
\[\EqKey{or-eq-414-4}F(m)=F(m_1\cdot m_2)=F(m_1)\cdot F(m_2).\tag{4}\]
Ein Ideal \(\mathfrak{a}\) der Norm \(m\) kann nämlich stets in einer und nur einer Art als Produkt zweier Ideale \(\mathfrak{a}_1\) und \(\mathfrak{a}_2\) der teilerfremden Normen \(m_1\) bzw. \(m_2\) \NFolio{FR3}{150}dargestellt werden. Eine in \(\mathfrak{a}\) aufgehende Primidealpotenz geht in \(m\), also entweder nur in \(m_1\) oder nur in \(m_2\) auf. Bilden wir die größten gemeinschaftlichen Teiler:
\[\mathfrak{a}_1=[\mathfrak{a},m_1],\quad \mathfrak{a}_2=[\mathfrak{a},m_2],\]
so ist \(\mathfrak{a}_1\) das Produkt derjenigen Primidealpotenzen von \(\mathfrak{a}\), die in \(m_1\) aufgehen, und \(\mathfrak{a}_2\) das Produkt der übrigen, die dann in \(m_2\) aufgehen. Man hat \(\mathfrak{a}=\mathfrak{a}_1\cdot\mathfrak{a}_2\), und es ist notwendig \(N(\mathfrak{a}_1)=m_1\) und \(N(\mathfrak{a}_2)=m_2\), da:
\[N(\mathfrak{a}_1)\cdot N(\mathfrak{a}_2)=N(\mathfrak{a})=m=m_1\cdot m_2\]
ist und \(N(\mathfrak{a}_1)\) als in \(N(m_1)\) aufgehend teilerfremd gegen \(m_2\), sowie \(N(\mathfrak{a}_2)\) teilerfremd gegen \(m_1\) ist. Bei jeder neuen Zerlegung \(\mathfrak{a}=\mathfrak{a}_1'\cdot\mathfrak{a}_2'\)\Fn{Der Fall \(\mathfrak{a}_1'=\mathfrak{a}_2\), \(\mathfrak{a}_2'=\mathfrak{a}_1\) gilt nicht als neu.} kann nicht \(N(\mathfrak{a}_1')=m_1\) und \(N(\mathfrak{a}_2')=m_2\) sein, da \(\mathfrak{a}_1'\) mindestens einen Primidealfaktor, der in \(m_1\), \emph{und} einen, der in \(m_2\) aufgeht, haben wird. Auf der anderen Seite ist einleuchtend, daß irgend zwei Ideale \(\mathfrak{a}_1\) und \(\mathfrak{a}_2\) der Normen \(m_1\) bzw. \(m_2\) ein Produkt \(\mathfrak{a}\) der Norm \(m\) liefern. Damit ist die Gleichung \Go{or-eq-414-4}{(4)} sichergestellt.

Hat man als Zerlegung von \(m\) in rationale Primfaktoren:
\[m=p_1^{\nu_1}\cdot p_2^{\nu_2}\cdots,\]
so ist zufolge \Go{or-eq-414-4}{(4)} die Idealanzahl \(F(m)\) dargestellt durch:
\[F(m)=F(p_1^{\nu_1})\cdot F(p_2^{\nu_2})\cdots\tag{5}\]
Für die Berechnung von \(F(p^{\nu})\) sind nun neue Hilfsmittel zu entwickeln.

Wir verstehen unter \(s\) eine reelle Größe, die \(\geqq 1\) sein soll, und setzen:
\[S_k=1+\frac{1}{2^{s}}+\frac{1}{3^{s}}+\cdots+\frac{1}{k^{s}}\]
mit reell und positiv genommenen Nennern. Da man:
\[\int\limits_{n}^{n+1}\frac{dx}{x^{s}}<\frac{1}{n^{s}}<\int\limits_{n-1}^{n}\frac{dx}{x^{s}}\tag{6}\]
hat, so folgt:
\[\int\limits_{1}^{k+1}\frac{dx}{x^{s}}<S_k<1+\int\limits_{1}^{k}\frac{dx}{x^{s}}.\]
Ist zunächst \(s>1\), so gilt:
\[\int\frac{dx}{x^{s}}=\frac{-1}{(s-1)x^{s-1}},\quad \int\limits_{1}^{\infty}\frac{dx}{x^{s}}=\frac{1}{s-1},\]
und man findet:
\[\EqKey{or-eq-416-7}\begin{gathered}\frac{1}{s-1}<\lim_{k=\infty}S_k<1+\frac{1}{s-1},\\ 1<(s-1)\cdot\lim_{k=\infty}S_k<s.\end{gathered}\tag{7}\] \NFolio{FR3}{151}Hiernach konvergiert die unendliche Reihe:
\[\zeta(s)=1+\frac{1}{2^{s}}+\frac{1}{3^{s}}+\frac{1}{4^{s}}+\cdots\tag{8}\]
für \(s>1\) und, da sie aus stetigen positiven und mit wachsendem \(s\) abnehmenden Gliedern besteht, so ist die Reihensumme \(\zeta(s)\) in jedem Intervall, dessen untere Schranke \(>1\) ist, eine stetige Funktion von \(s\). Für ein gegen die Grenze \(1\) abnehmendes \(s\) wird \(\lim\zeta(s)=\infty\), und zwar zufolge \Go{or-eq-416-7}{(7)} in der Art, daß:
\[\EqKey{or-eq-416-9}\lim_{s=1}\left((s-1)\zeta(s)\right)=1\tag{9}\]
ist. Das gewonnene \(\zeta(s)\) ist die „\Sp{Riemann}sche \(\zeta\)-Funktion“\Fn{Vgl. \Sp{Riemanns} Abhandlung „Über die Anzahl der Primzahlen unter einer gegebenen Größe“. Berl. Monatsber. vom Nov. 1859 oder Riemanns Werke (erste Auflage), S. 136.}, die in der analytischen Zahlentheorie eine bekannte grundlegende Rolle spielt.

Wir setzen nun etwas allgemeiner die Reihe:
\[\EqKey{or-eq-417-10}a_1+\frac{a_2}{2^{s}}+\frac{a_3}{3^{s}}+\frac{a_4}{4^{s}}+\cdots\tag{10}\]
an, die als eine „\Sp{Dirichlet}sche Reihe“ bezeichnet wird. Ihre Koeffizienten \(a_1\), \(a_2\), \(\cdots\) werden in den unten zur Geltung kommenden Fällen rationale ganze Zahlen sein. Wir setzen:
\[S(k)=a_1+a_2+\cdots+a_k\]
und nehmen an, daß es eine reelle positive Zahl \(\sigma\) von der Art gibt, daß für alle \(k\):
\[\EqKey{or-eq-417-11}\left|\frac{S(k)}{k^{\sigma}}\right|<C,\quad k=1,2,3,\cdots\tag{11}\]
gilt, unter \(C\) eine endliche positive, von \(k\) unabhängige Konstante verstanden. Dann läßt sich die Konvergenz der \Sp{Dirichlet}schen Reihe \Go{or-eq-417-10}{(10)} für \(s>\sigma\) zeigen.

Zunächst findet man:
\[\begin{gathered}\sum_{n=l}^{l+k}\frac{a_n}{n^{s}}=\sum_{n=l}^{l+k}\frac{S(n)-S(n-1)}{n^{s}}\\ =\frac{S(l+k)}{(l+k)^{s}}-\frac{S(l-1)}{l^{s}}+\sum_{n=l}^{l+k-1}S(n)\left(\frac{1}{n^{s}}-\frac{1}{(n+1)^{s}}\right).\end{gathered}\]
Hieraus folgt mit Benutzung von \Go{or-eq-417-11}{(11)}:
\[\left|\sum_{n=l}^{l+k}\frac{a_n}{n^{s}}\right|<\frac{C}{(l+k)^{s-\sigma}}+\frac{C}{l^{s-\sigma}}\left(\frac{l-1}{l}\right)^{\sigma}+\sum_{n=l}^{l+k-1}|S(n)|\left(\frac{1}{n^{s}}-\frac{1}{(n+1)^{s}}\right)\] \NFolio{FR3}{152}oder, da \(s>\sigma>0\) gilt, wieder mit Benutzung von \Go{or-eq-417-11}{(11)} und der Gleichung:
\[\EqKey{or-eq-418-12}\frac{1}{n^{s}}-\frac{1}{(n+1)^{s}}=s\int\limits_{n}^{n+1}\frac{dx}{x^{s+1}}\tag{12}\]
\[\left|\sum_{n=l}^{l+k}\frac{a_n}{n_s}\Sic{94}\right|<\frac{2C}{l^{s-\sigma}}+Cs\sum_{n=l}^{l+k-1}\int\limits_{n}^{n+1}\left(\frac{n}{x}\right)^{\sigma}\frac{dx}{x^{s-\sigma+1}}.\]
Im Intervall des einzelnen Integrals gilt \(0<\frac{n}{x}<1\). Da \(\sigma>0\) ist, wird das Integral vergrößert, wenn \(\frac{n}{x}\) durch \(1\) ersetzt wird:
\[\left|\sum_{n=l}^{l+k}\frac{a_n}{n_s}\Sic{95}\right|<\frac{2C}{l^{s-\sigma}}+Cs\int\limits_{l}^{l+k}\frac{dx}{x^{s-\sigma+1}}<\frac{C}{l^{s-\sigma}}\left(2+\frac{s}{s-\sigma}\right).\]
Der rechts stehende Ausdruck ist von \(k\) unabhängig und enthält \(l\) in einer Potenz mit positivem Exponenten im Nenner. Ist die reelle Veränderliche \(s\) auf ein Intervall eingeschränkt, dessen untere Schranke \(>\sigma\) ist, so folgt die gleichmäßige Konvergenz der Reihe \Go{or-eq-417-10}{(10)}, \emph{so daß sie in diesem Intervall eine endliche und stetige Funktion von \(s\) darstellt.}

Man nehme nun an, daß eine endliche Grenze:
\[\EqKey{or-eq-419-13}\lim_{n=\infty}\frac{S(n)}{n}=a\tag{13}\]
existiert. Dann liefert nach dem eben bewiesenen Satze die \Sp{Dirichlet}sche Reihe:
\[\EqKey{or-eq-419-14}\varphi(s)=a_1+\frac{a_2}{2^{s}}+\frac{a_3}{3^{s}}+\frac{a_4}{4^{s}}+\cdots\tag{14}\]
in jedem endlichen Intervalle, dessen untere Schranke \(>1\) ist, eine endliche stetige Funktion \(\varphi(s)\). Es soll festgestellt werden, ob sich die Grenzformel \Go{or-eq-416-9}{(9)} auf diese Funktion verallgemeinern läßt.

Im Anschluß an \Go{or-eq-419-13}{(13)} schreibe man:
\[S(n)=a\cdot n+n\cdot b_n,\quad \lim_{n=\infty}b_n=0,\]
so daß sich, wie angedeutet, die Größen \(b_n\) für \(\lim n=\infty\) der Grenze \(0\) nähern. Man hat unter Heranziehung der \(\zeta\)-Funktion für \(s>1\):
\[\begin{gathered}\varphi(s)-a\zeta(s)=\sum_{n=1}^{\infty}\frac{S(n)-S(n-1)-a}{n^{s}}=\sum_{n=1}^{\infty}\frac{nb_n-(n-1)b_{n-1}}{n^{s}},\\ \varphi(s)-a\zeta(s)=\sum_{n=1}^{\infty}nb_n\left(\frac{1}{n^{s}}-\frac{1}{(n+1)^{s}}\right),\end{gathered}\]
also mit Benutzung von \Go{or-eq-418-12}{(12)}:
\[\varphi(s)-a\zeta(s)=s\sum_{n=1}^{\infty}nb_n\int\limits_{n}^{n+1}\frac{dx}{x^{s+1}}=s\sum_{n=1}^{\infty}b_n\int\limits_{n}^{n+1}\frac{n}{x}\frac{dx}{x^{s}}.\] \NFolio{FR3}{153}Da im Innern jedes Integrationsintervalles \(x>n\) ist, so folgt:
\[\EqKey{or-eq-420-15}|\varphi(s)-a\zeta(s)|<s\sum_{n=1}^{\infty}|b_n|\int\limits_{n}^{n+1}\frac{dx}{x^{s}}.\tag{15}\]

Man kann nun wegen \(\lim b_n=0\) eine bestimmte endliche Zahl \(B\) angeben, die größer als jede Zahl \(b_n\) ist. Wählt man \(\delta\) reell und positiv beliebig klein, so ist wieder wegen \(\lim b_n=0\) ein Index \(n=N\) angebbar, von dem ab die Beträge \(|b_n|<\delta\) sind. Dann folgt aus \Go{or-eq-420-15}{(15)}:
\[\begin{gathered}|(s-1)\varphi(s)-a(s-1)\zeta(s)|<s(s-1)B\sum_{n=1}^{N-1}\int\limits_{n}^{n+1}\frac{dx}{x}\\ +\delta s(s-1)\sum_{n=N}^{\infty}\int\limits_{n}^{n+1}\frac{dx}{x^{s}},\\ |(s-1)\varphi(s)-a(s-1)\zeta(s)|<s(s-1)B\ln N+\delta s(s-1)\int\limits_{N}^{\infty}\frac{dx}{x^{s}}.\end{gathered}\]
Für ein gegen \(1\) abnehmendes \(s\) hat man:
\[\lim_{s=1}\left((s-1)\int\limits_{N}^{\infty}\frac{dx}{x^{s}}\right)=1,\]
so daß die letzte Ungleichung für den gleichen Grenzübergang:
\[\lim_{s=1}|(s-1)\varphi(s)-a(s-1)\zeta(s)|\leqq\delta\]
liefert. Nun war aber \(\delta\) beliebig klein wählbar; es ist also:
\[\lim_{s=1}|(s-1)\varphi(s)-a(s-1)\zeta(s)|=0,\]
und man findet mit Benutzung der Formel \Go{or-eq-416-9}{(9)} den Satz \emph{Gilt die Grenzformel \Go{or-eq-419-13}{(13)} mit einer bestimmten endlichen Zahl \(a\), so ist die Summe der \Sp{Dirichlet}schen Reihe \Go{or-eq-419-14}{(14)} eine für \(s>1\) stetige Funktion, die für ein gegen \(1\) abnehmendes Argument die Grenzformel liefert:}
\[\EqKey{or-eq-421-16}\lim_{s=1}\left((s-1)\varphi(s)\right)=a.\tag{16}\]

Wir setzen jetzt \(a_m=F(m)\), unter \(F(m)\) wie oben die Anzahl der ganzen Ideale \(\mathfrak{a}\) mit der Norm \(N(\mathfrak{a})=m\) im Körper \(\mathfrak{K}\) verstanden. Dann ist \(S(m)=A(m)\) die Anzahl ganzer Ideale \(\mathfrak{a}\) in \(\mathfrak{K}\) mit Normen \(N(\mathfrak{a})\leqq m\), und aus \Go{or-eq-412-2}{(2)} folgt:
\[\lim_{m=\infty}\left(\frac{S(m)}{m}\right)=\lim_{m=\infty}\left(\frac{A(m)}{m}\right)=g\cdot h.\]
Demnach ist die \Sp{Dirichlet}sche Reihe:
\[\zeta(s,\mathfrak{K})=\sum_{m=1}^{\infty}\frac{F(m)}{m^{s}}\tag{17}\] \NFolio{FR3}{154}für \(s>1\) konvergent und stellt daselbst eine eindeutige stetige Funktion dar, die die „\Sp{Dedekind}sche \(\zeta\)-Funktion“ genannt wird. Für den rationalen Körper kommt sie auf die \Sp{Riemann}sche \(\zeta\)-Funktion zurück, für quadratische Körper ist sie von \Sp{Dirichlet} eingeführt, für beliebige algebraische Körper aber von \Sp{Dedekind}\Fn{Vgl. die zweite Note \Go{or-f-FR3-142}{S. 142}.}. Man kann diese Funktion offenbar auch durch:
\[\EqKey{or-eq-422-18}\zeta(s,\mathfrak{K})=\sum_{\mathfrak{a}}\frac{1}{N(\mathfrak{a})^{s}}\tag{18}\]
darstellen, wo sich die Summe auf alle ganzen Ideale \(\mathfrak{a}\) von \(\mathfrak{K}\) bezieht. Grundlegend ist nun die aus \Go{or-eq-421-16}{(16)} entspringende Folgerung: \emph{Läßt man die reelle Variable \(s\) gegen \(1\) abnehmen, so liefert die \Sp{Dedekind}sche \(\zeta\)-Funktion die Grenzformel:}
\[\EqKey{or-eq-422-19}\lim_{s=1}\left((s-1)\zeta(s,\mathfrak{K})\right)=g\cdot h,\tag{19}\]
\emph{wo \(h\) die Anzahl der Idealklassen des Körpers \(\mathfrak{K}\) ist und \(g\) die in} \Go{or-eq-412-1}{(1)} an\emph{gegebene Bedeutung hat.}

Die Gleichung liefert einen Ansatz zur Bestimmung der Klassenanzahl \(h\), falls es möglich ist, die \(\zeta\)-Funktion noch auf anderem Wege zugänglich zu machen. Hierzu dient eine Darstellung von \(\zeta(s,\mathfrak{K})\) durch ein unendliches Produkt. Wir bemerken zunächst, daß das Produkt:
\[\EqKey{or-eq-423-20}\prod_{\mathfrak{p}}\frac{1}{1-N(\mathfrak{p})^{-s}},\tag{20}\]
das sich auf alle Primideale des Körpers \(\mathfrak{K}\) beziehen soll, für \(s>1\) unbedingt konvergent ist. Dies folgt nach den Grundsätzen über Konvergenz von Produkten aus der Konvergenz der nur aus positiven Gliedern bestehenden Reihe:
\[\sum_{\mathfrak{p}}\frac{1}{N(\mathfrak{p})^{s}},\]
die ja ein Bestandteil der gleichfalls aus nur positiven Gliedern bestehenden konvergenten Reihe \Go{or-eq-422-18}{(18)} ist. Man kann nun den einzelnen Faktor von \Go{or-eq-423-20}{(20)} in die konvergente Reihe aus nur positiven Gliedern:
\[\frac{1}{1-N(\mathfrak{p})^{-s}}=1+\frac{1}{N(\mathfrak{p})^{s}}+\frac{1}{N(\mathfrak{p}^{2})^{s}}+\frac{1}{N(\mathfrak{p}^{3})^{s}}+\cdots\]
entwickeln, da \(\left(N(\mathfrak{p})\right)^{\nu}=N(\mathfrak{p}^{\nu})\) ist. Multipliziert man die Faktoren des aus \Go{or-eq-423-20}{(20)} entstehenden konvergenten Produktes:
\[\EqKey{or-eq-423-21}\prod_{\mathfrak{p}}\left(1+\frac{1}{N(\mathfrak{p})^{s}}+\frac{1}{N(\mathfrak{p}^{2})^{s}}+\frac{1}{N(\mathfrak{p}^{3})^{s}}+\cdots\right)\tag{21}\]
miteinander aus, so erhält man lauter durch Additionszeichen verbundene Glieder der Gestalt:
\[\EqKey{or-eq-423-22}\frac{1}{N(\mathfrak{p}_1^{e_1}\cdot\mathfrak{p}_2^{e_2}\cdots\mathfrak{p}_{\lambda}^{e_{\lambda}})^{s}},\tag{22}\] \NFolio{FR3}{155}und zwar kommen hier alle „Anzahlen“ \(\lambda\) und für jede Anzahl \(\lambda\) alle Systeme nicht-negativer rationaler ganzer Exponenten \(e\) vor. Auch tritt das einzelne Glied \Go{or-eq-423-22}{(22)} nur ein einziges Mal auf. Nach dem Hauptsatze der Idealtheorie liefern diese Produkte \(\mathfrak{p}_1^{e_1}\cdot\mathfrak{p}_2^{e_2}\cdots\mathfrak{p}_{\lambda}^{e_{\lambda}}\) gerade genau alle Ideale \(\mathfrak{a}\) von \(\mathfrak{K}\) und jedes nur einmal. Wir gewinnen also genau alle Glieder der Reihe \Go{or-eq-422-18}{(18)} wieder. Da nun diese Reihe absolut und demnach unbedingt konvergent ist, \emph{so haben wir in \Go{or-eq-423-21}{(21)} und also auch im Produkte \Go{or-eq-423-20}{(20)} eine Darstellung der \Sp{Dedekind}schen \(\zeta\)-Funktion gewonnen:}
\[\EqKey{or-eq-423-23}\zeta(s,\mathfrak{K})=\prod_{\mathfrak{p}}\frac{1}{1-N(\mathfrak{p})^{-s}}\tag{23}\]
\emph{und können somit die Grenzformel \Go{or-eq-422-19}{(19)} auch in die Gestalt kleiden:}
\[\lim_{s=1}\left((s-1)\prod_{\mathfrak{p}}\frac{1}{1-N(\mathfrak{p})^{-s}}\right)=g\cdot h.\tag{24}\]

\Head{\SecKey{1.4-s8}\HeadMark{1.4-h424}{§ 8. Folgerungen über Primideale ersten Grades in K}§ 8. Folgerungen über Primideale ersten Grades in \(\mathfrak{K}\).}
Die in \Go{or-1.4-s7}{§ 7} entwickelten Grenzformeln bilden die Grundlage für wichtige Entwicklungen der „analytischen Zahlentheorie“, von denen später einige zur Darstellung gelangen sollen\Fn{In größerem Umfange gehören diese Entwicklungen nicht in ein Lehrbuch der „Algebra“. Es wird daher auf die neuere Literatur über analytische Zahlentheorie verwiesen, z. B. auf die folgenden Lehrbücher: P. \Sp{Bachmann}, „Die analytische Zahlentheorie“ (Leipzig 1894), E. \Sp{Landau}, „Einführung in die elementare und analytische Theorie der algebraischen Zahlen und der Ideale“ (Leipzig 1918) sowie E. \Sp{Hecke}, „Vorlesungen über die Theorie der algebraischen Zahlen“ (Leipzig 1923).}. Um eine erste Anwendung der gewonnenen Resultate zu entwickeln, verstehen wir unter \(n\) fortan wieder den Körpergrad. Die rationale Primzahl \(p\) bzw. ihr Hauptideal \([p]\) habe die Primidealzerlegung:
\[p=\mathfrak{p}_1^{e_1}\cdot\mathfrak{p}_2^{e_2}\cdots\mathfrak{p}_{\lambda}^{e_{\lambda}},\tag{1}\]
wobei die Gleichung gilt:
\[e_1g_1+e_2g_2+\cdots+e_{\lambda}g_{\lambda}=n,\tag{2}\]
unter \(g_1\), \(g_2\), \(\cdots\), \(g_{\lambda}\) die Grade der \(\lambda\) Primideale verstanden. Dann ist:
\[N(\mathfrak{p}_1)=p^{g_1},N(\mathfrak{p}_2)=p^{g_2},\cdots,N(\mathfrak{p}_{\lambda})=p^{g_{\lambda}},\]
so daß die \(\lambda\) in \(p\) aufgehenden Primideale von \(\mathfrak{K}\) zum Produkte \Go{or-eq-423-20}{(20)} \Go{or-f-FR3-154}{S. 154} den Faktor:
\[\frac{1}{(1-p^{-sg_1})(1-p^{-sg_2})\cdots(1-p^{-sg_{\lambda}})}\]
liefern. Demgemäß gestattet jenes Produkt und damit die \(\zeta\)-Funktion die Darstellung:
\[\EqKey{or-eq-425-3}\zeta(s,\mathfrak{K})=\prod_{p}\frac{1}{(1-p^{-sg_1})(1-p^{-sg_2})\cdots(1-p^{-sg_{\lambda}})},\tag{3}\]
wo sich das neue Produkt auf die gesamten rationalen Primzahlen \(p\) bezieht.

\NFolio{FR3}{156}Man kann hieraus den wichtigen Schluß ziehen, \emph{daß es im Körper \(\mathfrak{K}\) unendlich viele Primideale ersten Grades gibt.} Wäre nämlich deren Anzahl endlich, so lasse man bei Bildung des Produkts \Go{or-eq-425-3}{(3)} diejenigen endlich vielen Primzahlen \(p\) fort, deren einzelne durch mindestens ein Primideal ersten Grades teilbar ist. Die ausgelassenen Faktoren liefern, da ihre Anzahl endlich ist, auch für \(s=1\) ein endliches Produkt. Das von \Go{or-eq-425-3}{(3)} übrig bleibende unendliche Produkt, das wir \(\Pi'\) nennen, muß demnach, wie \(\zeta(s,\mathfrak{K})\) selbst, für ein gegen \(1\) abnehmendes \(s\) unendlich werden.

Dies läßt sich jedoch leicht als nicht zutreffend erkennen, woraus dann die Behauptung folgen würde. Man beachte nämlich, daß bei allen Faktoren von \(\Pi'\) der Grad \(g_k\geqq 2\) ist, woraus für \(s\geqq 1\):
\[\frac{1}{1-p^{-sg_k}}\leqq\frac{1}{1-p^{-2s}}\]
folgt. Da die Faktoren alle \(>1\) sind und das beim einzelnen \(p\) eintretende \(\lambda<n\) ist, so folgt:
\[\frac{1}{(1-p^{-sg_1})(1-p^{-sg_2})\cdots(1-p^{-sg_{\lambda}})}<\left(\frac{1}{1-p^{-2s}}\right)^{n}.\]
Hiernach gilt für das gekürzte Produkt:
\[\prod\nolimits'<\prod_{p}\left(\frac{1}{1-p^{-2s}}\right)^{n},\]
wo wir rechts auch noch die eben ausgeschlossenen \(p\) (die ja durchweg Faktoren \(>1\) liefern) zusetzen wollen. Das rechts stehende Produkt ist für \(s>\frac{1}{2}\) (also auch für \(s=1\)) absolut konvergent und liefert die \(n^{\text{te}}\) Potenz der \(\zeta\)-Funktion des rationalen Körpers, d. h. der \Sp{Riemann}schen \(\zeta\)-Funktion mit dem Argumente \(2s\). Da \(\zeta(2)\) endlich ist, so ist \(\lim\limits_{s=1}\Pi'\) nicht unendlich, womit der Satz bewiesen ist.

\selectlanguage{german}\frenchspacing
\UnitStart{1.5}{PART ONE, CHAPTER 5}{1.5. Relativbetrachtungen und Galoissche Körper}
\Source{Braunschweig: Vieweg, 1928, pp.~156--189}
\PaperTitle{Fünftes Kapitel.\NL Relativbetrachtungen und Galoissche Körper.}
\Head{\SecKey{1.5-s1}\HeadMark{1.5-h428}{§ 1. Ideale und Formen}§ 1. Ideale und Formen.}
Es sei ein Körper \(m^{\text{ten}}\) Grades \(\mathfrak{k}\) und in ihm ein ganzes Ideal:
\[\EqKey{or-eq-429-1}\mathfrak{a}=[\alpha_1,\alpha_2,\cdots,\alpha_r]_{\mathfrak{k}}\tag{1}\]
als größter gemeinschaftlicher Teiler der ganzen Zahlen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_r\) aus \(\mathfrak{k}\) vorgelegt, wobei rechts der Körper \(\mathfrak{k}\), dem \(\mathfrak{a}\) angehört, als Index zugefügt ist. Es sei ferner \(\mathfrak{k}\) ein „echter Teiler“ (vgl. \Go{or-f-FR3-2}{S. 2}) des algebraischen Körpers \(\mathfrak{K}\), was man durch \(\mathfrak{k}<\mathfrak{K}\) oder \(\mathfrak{K}>\mathfrak{k}\) ausdrückt; und zwar sei \(\mathfrak{K}\) vom \(n^{\text{ten}}\) Grade in bezug auf \(\mathfrak{k}\) oder relativ zu \(\mathfrak{k}\). Dann liegen die in \NFolio{FR3}{157}\GoV{I}{or-f-FR1-357}{I, 357} ff. besprochenen Verhältnisse vor, und es ist \(\mathfrak{K}\) im absoluten Sinne, d. h. relativ zum rationalen Körper ein algebraischer Körper des Grades \(m\cdot n\).

Da die ganzen Zahlen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_r\) auch in \(\mathfrak{K}\) enthalten sind, so kann man im Körper \(\mathfrak{K}\) das Ideal:
\[\EqKey{or-eq-430-2}\mathfrak{A}=[\alpha_1,\alpha_2,\cdots,\alpha_r]_{\mathfrak{K}}\tag{2}\]
bilden. Ein solches Ideal von \(\mathfrak{K}\) ist zum Unterschied von anderen Idealen dieses Körpers dadurch charakterisiert, daß es der größte gemeinschaftliche Teiler in \(\mathfrak{K}\) solcher ganzer Zahlen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_r\) ist, die auch schon im Teiler \(\mathfrak{k}\) von \(\mathfrak{K}\) enthalten sind. Das Ideal kann auch als größter gemeinschaftlicher Teiler in \(\mathfrak{K}\) aller Zahlen von \(\mathfrak{a}\) erklärt werden, die ja sämtlich in \(\mathfrak{K}\) enthalten sind. Hieraus ist leicht ersichtlich, daß \(\mathfrak{A}\) dem Ideal \(\mathfrak{a}\) von \(\mathfrak{k}\) eindeutig, mithin unabhängig von der besonderen Darstellung \Go{or-eq-429-1}{(1)} durch die Zahlen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_r\) zugeordnet ist\Fn{Ist \(\mathfrak{a}=[\alpha_1',\penalty300 \alpha_2',\penalty300 \cdots,\penalty300 \alpha_{r'}']\) eine zweite Darstellung von \(\mathfrak{a}\), so geht jedes der beiden Ideale \(\mathfrak{A}\) und \(\mathfrak{A}'=[\alpha_1',\penalty300 \alpha_2',\penalty300 \cdots,\penalty300 \alpha_{r'}']_{\mathfrak{K}}\) im anderen auf, so daß \(\mathfrak{A}=\mathfrak{A}'\) ist.}. Es ist hiernach statthaft, das Ideal \(\mathfrak{A}\) kurz durch das Symbol:
\[\mathfrak{A}=[\mathfrak{a}]_{\mathfrak{K}}\tag{3}\]
zu bezeichnen. Wir sagen, das Ideal \(\mathfrak{A}\) von \(\mathfrak{K}\) „stamme aus \(\mathfrak{k}\)“ und \(\mathfrak{a}\) sei der „Stamm“ von \(\mathfrak{A}\) in \(\mathfrak{k}\). Nach \Sp{Hilbert}\Fn{„Die Theorie der algebraischen Zahlkörper“, § 14. Jahresbericht der Deutschen Mathem. Vereinig., Bd. 4.} und \Sp{Hecke}\Fn{„Vorlesungen über die Theorie der algebraischen Zahlen“, § 38 (Leipzig 1923).} heißen \(\mathfrak{a}\) und \(\mathfrak{A}\) geradezu einander gleich, was deshalb statthaft ist, weil die Gleichheit von Idealen verschiedener Körper noch nicht erklärt ist\Fn{H. \Sp{Grell} nennt \(\mathfrak{A}\) das „Erweiterungsideal“ von \(\mathfrak{a}\) und umgekehrt \(\mathfrak{a}\) das „Verengungsideal“ von \(\mathfrak{A}\); vgl. Math. Ann , Bd. 97, S. 505.}.

Schließt man noch weitere Körper \(\mathfrak{K}'\), \(\mathfrak{K}''\), \(\cdots\), an und ist \(\mathfrak{k}<\mathfrak{K}<\mathfrak{K}'<\mathfrak{K}''<\cdots\), so kann man an \(\mathfrak{a}\) und \(\mathfrak{A}\) die weiteren Ideale \(\mathfrak{A}'\), \(\mathfrak{A}''\), \(\cdots\) ketten, indem man:
\[\mathfrak{A}'=[\alpha_1,\alpha_2,\cdots,\alpha_r]_{\mathfrak{K}'}=[\mathfrak{a}]_{\mathfrak{K}'},\cdots\]
setzt. Um eine gemeinsame Ausdrucksform für alle diese Ideale zu gewinnen, setzt man mit variablen oder „unbestimmten“ Größen \(u_1\), \(u_2\), \(\cdots\), \(u_r\) im Anschluß an die Darstellung \Go{or-eq-429-1}{(1)} die „Form“ an:
\[F=\alpha_1u_1+\alpha_2u_2+\cdots+\alpha_ru_r.\tag{4}\]
Dann wird der gesamte Wertinhalt der Form \(F\), falls man die Unbestimmten \(u_1\), \(u_2\), \(\cdots\), \(u_r\) auf die ganzen Zahlen eines der Körper \(\mathfrak{k}\), \(\mathfrak{K}\), \(\mathfrak{K}'\), \(\cdots\) beschränkt, bzw. von den Zahlen des Ideals \(\mathfrak{a}\), \(\mathfrak{A}\), \(\mathfrak{A}'\), \(\cdots\) geliefert. Das betreffende Ideal heißt nach \Sp{Hilbert} (vgl a. a. O., § 6) der „Inhalt“ der Form im zugehörigen Körper.

Ganz allgemein bezeichnen wir nach \Sp{Kronecker} eine ganze rationale Funktion \(F\) von beliebig vielen Veränderlichen oder „Unbestimmten“ \(u\), \(v\), \(w\), \(\cdots\), deren Koeffizienten ganze Zahlen eines algebraischen Körpers \(\mathfrak{K}\) \NFolio{FR3}{158}sind, als eine „Form“ des Körpers \(\mathfrak{K}\)\Fn{\Sp{Kronecker} macht bei seinem Aufbau der Zahlentheorie von diesen Formen einen ausgedehnten Gebrauch; vgl. seine Abhandlung „Grundzüge einer arithmetischen Theorie der algebraischen Größen“, Journ. f. Mathem., Bd. 92 (1882). Über die Erklärung des verwandten von \Sp{Dedekind} und \Sp{Weber} eingeführten Begriffs „Funktional“ vgl. man H. \Sp{Weber}, „Lehrbuch der Algebra“, kleine Ausgabe (Braunschweig 1912), S. 436.}. Der Gebrauch dieser Formen, der im übrigen bei der vorliegenden Darstellung vermieden ist, empfiehlt sich hier deshalb, weil einige weiterhin zu benutzende Sätze mittels der Formen sehr leicht beweisbar sind.

Man ordne die eben zuletzt gedachte Form nach abfallenden Potenzen von \(u\), dabei insbesondere die Glieder mit gleicher Potenz von \(u\) nach abfallenden Potenzen von \(v\), die Glieder mit gleichem Potenzprodukt von \(u\) und \(v\) nach abfallenden Potenzen von \(w\) usw. Sind \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_r\) die Koeffizienten der so geordneten Form \(F\), so wird der Form \(F\) das Ideal \(\mathfrak{a}=[\alpha_1,\penalty300 \alpha_2,\penalty300 \cdots,\penalty300 \alpha_r]\) von \(\mathfrak{K}\) eindeutig zugeordnet; \(\mathfrak{a}\) wird nach \Sp{Hilbert} wieder der „Inhalt“ der Form \(F\) genannt.

Es besteht der weiterhin zu benutzende Satz: \emph{Der Inhalt des Produktes zweier Formen ist gleich dem Produkt der Inhalte der beiden Formen.} Es sei \(G\) eine zweite Form mit dem Inhalt \(\mathfrak{b}=[\beta_1,\penalty300 \beta_2,\penalty300 \cdots,\penalty300 \beta_s]\). Man setze das Produkt \(F\cdot G\) in die geordnete Gestalt und finde als Inhalt des Produktes das Ideal \(\mathfrak{c}=[\gamma_1,\penalty300 \gamma_2,\penalty300 \cdots,\penalty300 \gamma_t]\). Dann ist ohne weiteres klar, daß alle Zahlen \(\gamma\) und damit alle Zahlen von \(\mathfrak{c}\) im Ideal \(\mathfrak{a}\cdot\mathfrak{b}\) enthalten sind; also ist \(\mathfrak{a}.\mathfrak{b}\) ein Teiler von \(\mathfrak{c}\). Es sei nun \(\mathfrak{p}\) irgend ein in \(\mathfrak{c}\) aufgehendes Primideal. Ferner sei \(\mathfrak{p}^{a}\) die höchste in \(\mathfrak{a}\) und \(\mathfrak{p}^{b}\) die höchste in \(\mathfrak{b}\) aufgehende Potenz von \(\mathfrak{p}\), wo \(a\) und \(b\) zwei nicht-negative ganze rationale Zahlen sind. Jede Zahl von \(\mathfrak{a}\) ist mindestens durch \(\mathfrak{p}^{a}\) teilbar, jede von \(\mathfrak{b}\) mindestens durch \(\mathfrak{p}^{b}\) und jede von \(\mathfrak{c}\) mindestens durch \(\mathfrak{p}^{a+b}\). Es gibt aber, da \(\mathfrak{p}^{a}\) die höchste in \(\mathfrak{a}\) aufgehende Potenz von \(\mathfrak{p}\) ist, in \(F\) ein erstes Glied \(\alpha u^{g}v^{h}\cdots\), dessen Koeffizient \(\alpha\) genau durch \(\mathfrak{p}^{a}\), d. h. durch keine höhere Potenz von \(\mathfrak{p}\) teilbar ist; und ebenso gibt es in \(G\) ein erstes Glied \(\beta u^{g'}v^{h'}\cdots\), das genau durch \(\mathfrak{p}^{b}\) teilbar ist. Dann ist einleuchtend, daß im geordneten Produkt \(F\cdot G\) das Glied \(\gamma u^{g+g'}\cdot v^{h+h}\Sic{96}\cdots\) einen genau durch \(\mathfrak{p}^{a+b}\), d. h. durch keine höhere Potenz von \(\mathfrak{p}\) teilbaren Koeffizienten hat. Hiernach geht zwar \(\mathfrak{p}^{a+b}\), aber keine höhere Potenz von \(\mathfrak{p}\) in \(\mathfrak{c}\) auf, so daß die Behauptung \(\mathfrak{c}=\mathfrak{a}\cdot\mathfrak{b}\) tatsächlich eingelöst ist.

Durch Induktion kann man den Satz auf Produkte irgend einer endlichen Anzahl von Formen ausdehnen. \emph{Sind \(F\), \(G\), \(H\), \(\cdots\) irgendwelche Formen des Körpers \(\mathfrak{K}\) in endlicher Anzahl, so ist der Inhalt des Produktes \(F\cdot G\cdot H\cdots\) gleich dem Produkt der Inhalte der einzelnen Faktoren im Körper \(\mathfrak{K}\).}

\Head{\SecKey{1.5-s2}\HeadMark{1.5-h436}{§ 2. Relativ konjugierte Zahlen, Partialspuren, Partialnormen usw}§ 2. Relativ konjugierte Zahlen, Partialspuren, Partialnormen usw.}
Man gehe auf die Voraussetzungen aus dem Anfang des vorigen Paragraphen zurück, wo zwei algebraische Zahlkörper \(\mathfrak{k}\) und \(\mathfrak{K}\) vorgelegt \NFolio{FR3}{159}waren, die mit dem rationalen Körper \(\mathfrak{R}\) in der Beziehung \(\mathfrak{R}<\mathfrak{k}<\mathfrak{K}\) standen. Im Sinne von \GoV{I}{or-f-FR1-365}{I, 365} ist \(\mathfrak{K}\) als imprimitiv zu bezeichnen; denn es existiert ein echter Teiler \(\mathfrak{k}\) von \(\mathfrak{K}\), und der rationale Körper \(\mathfrak{R}\) ist wieder ein echter Teiler von \(\mathfrak{k}\). Ist \(\vartheta\) eine primitive Zahl von \(\mathfrak{k}\), die dann in \(\mathfrak{K}\) als „imprimitive“ Zahl enthalten ist, so genügt \(\vartheta\) einer irreduzibelen Gleichung \(m^{\text{ten}}\) Grades in \(\mathfrak{R}\). Eine primitive Zahl \(\theta\) von \(\mathfrak{K}\) aber genügt, wenn fortan mit \(n\) der Grad des Körpers \(\mathfrak{K}\) in bezug auf \(\mathfrak{k}\) bezeichnet wird, einer in \(\mathfrak{k}\) irreduzibelen Gleichung \(n^{\text{ten}}\) Grades:
\[\EqKey{or-eq-437-1}f(z,\vartheta)=0\tag{1}\]
mit Koeffizienten aus \(\mathfrak{k}\), deren höchster gleich \(1\) angenommen werden kann. In bezug auf den rationalen Körper \(\mathfrak{R}\) hat \(\mathfrak{K}\) den Grad \(m\cdot n\), und es ist z. B. die in \(\mathfrak{R}\) irreduzibele Gleichung \(m\cdot n^{\text{ten}}\) Grades für \(\theta\) aus \Go{or-eq-437-1}{(1)} mittels des Produktes:
\[F(z)=f(z,\vartheta^{(1)})\cdot f(z,\vartheta^{(2)})\cdots f(z,\vartheta^{(m)})=0\tag{2}\]
herstellbar, wo \(\vartheta^{(1)}=\vartheta\), \(\vartheta^{(2)}\), \(\cdots\), \(\vartheta^{(m)}\) die mit \(\vartheta\) konjugierten Zahlen sind.

Von den \(m\cdot n\) mit \(\theta\) konjugierten Zahlen genügen \(n\) der Gleichung \Go{or-eq-437-1}{(1)}, die an die erste Stelle gesetzt werden mögen und also durch \(\theta^{(1)}=\theta\), \(\theta^{(2)}\), \(\cdots\), \(\theta^{(n)}\) bezeichnet werden. Sie bilden im Sinne von Sinne\Sic{97} I, 363 ein System von \(n\) konjugierten bezüglich \(\mathfrak{k}\) algebraischen Zahlen; sie werden jetzt als die bezüglich des Körpers \(\mathfrak{k}\) mit \(\theta\) konjugierten Zahlen oder, wenn die Nennung von \(\mathfrak{k}\) unnötig erscheint, als die mit \(\theta\) „relativ konjugierten“ Zahlen bezeichnet. Weiter nennt man:
\[\EqKey{or-eq-438-3}\left\{\begin{aligned}S_{\mathfrak{k}}(\theta)&=\theta^{(1)}+\theta^{(2)}+\cdots+\theta^{(n)},\\ N_{\mathfrak{k}}(\theta)&=\theta^{(1)}\cdot\theta^{(2)}\cdots\theta^{(n)}\end{aligned}\right.\tag{3}\]
die „Partialspur“ und die „Partialnorm“ von \(\theta\) in bezug auf \(\mathfrak{k}\), wobei die Bezugnahme auf \(\mathfrak{k}\), wenn sie sich von selbst versteht, auch fortbleiben kann\Fn{Man sagt auch „Relativspur“ und „Relativnorm“.}. \(S_{\mathfrak{k}}(\theta)\) und \(N_{\mathfrak{k}}(\theta)\) sind Zahlen aus \(\mathfrak{k}\), die auf der linken Seite der Gleichung \Go{or-eq-437-1}{(1)} im zweiten und letzten Gliede als Koeffizienten auftreten. Es seien die Bezeichnungen \(S\) und \(N\) ohne Index für die Spur und Norm im Körper \(\mathfrak{K}\) wie bisher auf den rationalen Körper bezogen, und \(\mathsf{S}\) und \(\mathsf{N}\) mögen dieselbe Bedeutung im Körper \(\mathfrak{k}\) haben. Dann gelten die Gleichungen:
\[\EqKey{or-eq-438-4}S(\theta)=\mathsf{S}\left(S_{\mathfrak{k}}(\theta)\right),\quad N(\theta)=\mathsf{N}\left(N_{\mathfrak{k}}(\theta)\right).\tag{4}\]

Die „Partialdifferenten“ der relativ-konjugierten Zahlen \(\theta^{(1)}\), \(\theta^{(2)}\), \(\cdots\), \(\theta^{(n)}\) in bezug auf \(\mathfrak{k}\) sind zu erklären durch:
\[\EqKey{or-eq-439-5}\left\{\begin{aligned}d_{\mathfrak{k}}(\theta^{(i)})&=f'(\theta^{(i)},\vartheta)\\ &=(\theta^{(i)}-\theta^{(1)})\cdots(\theta^{(i)}-\theta^{(i-1)})(\theta^{(i)}-\theta^{(i+1)})\cdots(\theta^{(i)}-\theta^{(n)})\end{aligned}\right.\tag{5}\]
für \(i=1\), \(2\), \(\cdots\), \(n\); sie sind Zahlen der einzelnen mit \(\mathfrak{K}\) relativ-konjugierten Körper \(\mathfrak{K}^{(1)}=\mathfrak{K}\), \(\mathfrak{K}^{(2)}\), \(\cdots\), \(\mathfrak{K}^{(n)}\) Das mit richtigem Zeichen versehene Produkt der \(n\) Differenten \Go{or-eq-439-5}{(5)} ist die Diskriminante der Gleichung \NFolio{FR3}{160}\Go{or-eq-437-1}{(1)}, die wir als „Partialdiskriminante“ \(D_{\mathfrak{k}}(\theta)\) jeder der relativ-konjugierten Zahlen \(\theta^{(1)}\), \(\theta^{(2)}\), \(\cdots\), \(\theta^{(n)}\) in bezug auf \(\mathfrak{k}\) zu bezeichnen haben:
\[D_{\mathfrak{k}}(\theta)=(-1)^{1/2\,n(n-1)}d_{\mathfrak{k}}(\theta^{(1)})\cdot d_{\mathfrak{k}}(\theta^{(2)})\cdots d_{\mathfrak{k}}(\theta^{(n)}).\tag{6}\]
Man kann dieser Gleichung auch die Gestalt verleihen:
\[D_{\mathfrak{k}}(\theta)=(-1)^{1/2\,n(n-1)}N_{\mathfrak{k}}\left(d_{\mathfrak{k}}(\theta)\right).\tag{7}\]

Entsprechend einer Bezeichnungsweise der Gruppentheorie (vgl. \GoV{I}{or-f-FR1-275}{I, 275}) verstehen wir unter dem „Durchschnitt“ \(\mathfrak{D}\) zweier Systeme von Zahlen den Inbegriff derjenigen Zahlen, die in beiden Systemen zugleich enthalten sind, und übertragen diese Benennung vorkommenden Falles auch auf mehr als zwei gegebene Systeme. Wie in \Go{or-1.5-s1}{§ 1} sei jetzt \(\mathfrak{A}\) wieder ein aus \(\mathfrak{k}\) stammendes Ideal von \(\mathfrak{K}\), und \(\mathfrak{a}\) sei der Stamm von \(\mathfrak{A}\) in \(\mathfrak{k}\). Dann gilt der Satz: \emph{Der Stamm \(\mathfrak{a}\) von \(\mathfrak{A}\) ist der Durchschnitt \(\mathfrak{D}(\mathfrak{A},\mathfrak{k})\) des Ideals \(\mathfrak{A}\) und des Körpers \(\mathfrak{k}\).} Einleuchtend ist zunächst, daß jede Zahl von \(\mathfrak{a}\) dem Durchschnitt \(\mathfrak{D}(\mathfrak{A},\mathfrak{k})\) angehört. Irgend eine Zahl \(\beta\) aus \(\mathfrak{A}\) ist darstellbar in der Gestalt:
\[\EqKey{or-eq-440-8}\beta=\Lambda_1\alpha_1+\Lambda_2\alpha_2+\cdots+\Lambda_r\alpha_r,\tag{8}\]
wo die \(\Lambda\) beliebige ganze Zahlen aus \(\mathfrak{K}\) sind. Gilt dann die Annahme, daß \(\beta\) in \(\mathfrak{k}\) enthalten ist, so haben wir zu zeigen, daß \(\beta\) auch schon dem Ideal \(\mathfrak{a}\) angehört. Da sowohl \(\beta\) als auch die Zahlen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_r\) je nur mit sich selbst relativ-konjugiert sind, so ergeben sich aus \Go{or-eq-440-8}{(8)} die \(n\) Gleichungen:
\[\beta=\Lambda_1^{(i)}\alpha_1+\Lambda_2^{(i)}\alpha_2+\cdots+\Lambda_r^{(i)}\alpha_r,\quad i=1,2,\cdots,n,\]
wo wir die relativ-konjugierten Zahlen \(\Lambda\) wieder durch obere Indizes unterscheiden. Hieraus folgt weiter:
\[\beta^{n}=\prod_{i=1}^{n}(\Lambda_1^{(i)}\alpha_1+\Lambda_2^{(i)}\alpha_2+\cdots+\Lambda_r^{(i)}\alpha_r).\]
Multipliziert man rechts aus und ordnet nach Potenzprodukten der \(\alpha\), so ist der einzelne Koeffizient zufolge seines symmetrischen Aufbaues eine nur mit sich selbst relativ-konjugierte ganze Zahl aus \(\mathfrak{K}\) und damit eine ganze Zahl des Teilers \(\mathfrak{k}\) von \(\mathfrak{K}\) (vgl. \GoV{I}{or-f-FR1-357}{I, 357} ff). Die Folge ist, daß \(\beta^{n}\) dem Ideal \(\mathfrak{a}^{n}\) angehört, also durch \(\mathfrak{a}^{n}\) teilbar ist. Mithin ist die in \(\mathfrak{k}\) enthaltene Zahl \(\beta\) durch \(\mathfrak{a}\) teilbar, also in \(\mathfrak{a}\) enthalten, wie zu beweisen war.

Wir entnehmen hieraus noch folgenden etwas allgemeiner gefaßten Satz: \emph{Besteht zwischen irgendwelchen ganzen algebraischen Zahlen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_r\) und einer ganzen Zahl \(\beta\) des Körpers \(\mathfrak{k}=(\mathfrak{R},\penalty300 \alpha_1,\penalty300 \alpha_2,\penalty300 \cdots,\penalty300 \alpha_r)\) eine Gleichung \Go{or-eq-440-8}{(8)} mit irgendwelchen ganzen algebraischen Zahlen \(\Lambda\), so besteht auch bereits eine Gleichung:}
\[\beta=\lambda_1\alpha_1+\lambda_2\alpha_2+\cdots+\lambda_r\alpha_r,\tag{9}\]
\emph{wo die \(\lambda\) ganze Zahlen aus \(\mathfrak{k}\) sind.} Man hat einfach \(\mathfrak{K}=(\mathfrak{k},\penalty300 \Lambda_1,\penalty300 \Lambda_2,\penalty300 \cdots,\penalty300 \Lambda_r)\) zu setzen und kommt damit auf die betrachteten Verhältnisse zurück.

\NFolio{FR3}{161}Ist \(\mathfrak{A}'\) ein nicht aus \(\mathfrak{k}\) stammendes Ideal von \(\mathfrak{K}\), so ist auch jetzt der Durchschnitt \(\mathfrak{D}(\mathfrak{A}',\mathfrak{k})\) ein Ideal \(\mathfrak{a}\) von \(\mathfrak{k}\); denn man stellt am Zahlensystem \(\mathfrak{D}(\mathfrak{A}',\mathfrak{k})\) sofort die wesentlichen Kennzeichen eines Ideals von \(\mathfrak{k}\) fest. Alle Zahlen des zum Stamm \(\mathfrak{a}\) gehörenden Ideals \(\mathfrak{A}\) von \(\mathfrak{K}\) sind in \(\mathfrak{A}'\) enthalten; indessen ist jetzt \(\mathfrak{A}'\) ein „echter“ Teiler des aus \(\mathfrak{k}\) stammenden Ideals \(\mathfrak{A}\). Ist z. B. der Körper \(\mathfrak{k}=\mathfrak{R}\), und ist \(p\) eine rationale Primzahl, die in \(\mathfrak{K}\) in das Produkt mehrerer Primideale zerfällt, so sei \(\mathfrak{p}\) eines von ihnen. Es ist dann \(\mathfrak{D}(\mathfrak{p},\mathfrak{R})=[p]_{\mathfrak{R}}\), und das aus \(\mathfrak{R}\) stammende Ideal \([p]_{\mathfrak{K}}\) von \(\mathfrak{K}\) enthält \(\mathfrak{p}\) als echten Teiler.

Als eine einfache Folge der beiden Darstellungen \Go{or-eq-429-1}{(1)} und \Go{or-eq-430-2}{(2)} \Go{or-1.5-s1}{§ 1} der Ideale \(\mathfrak{a}\) und \(\mathfrak{A}\) und der Produktregel notieren wir noch den Satz: \emph{Sind \(\mathfrak{A}\) und \(\mathfrak{B}\) zwei aus \(\mathfrak{k}\) stammende Ideale von \(\mathfrak{K}\) mit den Stämmen \(\mathfrak{a}\) und \(\mathfrak{b}\) in \(\mathfrak{k}\), so ist auch \(\mathfrak{A}\cdot\mathfrak{B}\) ein aus \(\mathfrak{k}\) stammendes Ideal, das in \(\mathfrak{k}\) den Stamm \(\mathfrak{a}\cdot\mathfrak{b}\) hat.}

Es sei jetzt \(\mathfrak{A}\) irgend ein Ideal von \(\mathfrak{K}\), gleichgültig ob dasselbe aus \(\mathfrak{k}\) stammt oder nicht. Um die „Partialnorm“ \(N_{\mathfrak{k}}(\mathfrak{A})\) von \(\mathfrak{A}\) zu erklären, bedürfen wir folgender Überlegung: Die \(n\) relativ-konjugierten Körper:
\[\mathfrak{K}^{(1)}=(\mathfrak{k},\theta^{(1)}),\quad \mathfrak{K}^{(2)}=(\mathfrak{k},\theta^{(2)}),\quad \cdots,\quad \mathfrak{K}^{(n)}=(\mathfrak{k},\theta^{(n)})\tag{10}\]
sind als Teiler in dem etwa durch \(\overline{\mathfrak{K}}\) zu bezeichnenden Körper:
\[\overline{\mathfrak{K}}=(\mathfrak{k},\theta^{(1)},\theta^{(2)},\cdots,\theta^{(n)})\tag{11}\]
enthalten. Diesen nur mit sich selbst relativ-konjugierten Körper bezeichnen wir im Anschluß an \GoV{I}{or-f-FR1-366}{I, 366} ff. als einen in bezug auf \(\mathfrak{k}\) „relativ-\Sp{Galois}schen Körper“. Wir erklären nun \(\mathfrak{A}^{(1)}=\mathfrak{A}\) durch:
\[\mathfrak{A}^{(1)}=[\mathsf{A}_1^{(1)},\mathsf{A}_2^{(1)},\cdots,\mathsf{A}_r^{(1)}]_{\mathfrak{K}^{(1)}},\tag{12}\]
wo also die \(\mathsf{A}^{(1)}\) ganze Zahlen aus \(\mathfrak{K}^{(1)}\) sind. Es ist dann einleuchtend, daß die zu den Zahlen von \(\mathfrak{A}^{(1)}\) relativ-konjugierten Zahlen des Körpers \(\mathfrak{K}^{(i)}\) wieder ein Ideal dieses letzteren Körpers bilden, so daß wir \(n\) konjugierte Ideale gewinnen:
\[\mathfrak{A}^{(i)}=[\mathsf{A}_1^{(i)},\mathsf{A}_2^{(i)},\cdots,\mathsf{A}_r^{(i)}]_{\mathfrak{K}^{(i)}},\quad i=1,2,\cdots,n.\tag{13}\]
Die zu diesen Idealen als Stämmen gehörenden Ideale des relativ-\Sp{Galois}schen Körpers \(\overline{\mathfrak{K}}\) mögen \(\overline{\mathfrak{A}}^{(1)}\), \(\overline{\mathfrak{A}}^{(2)}\), \(\cdots\), \(\overline{\mathfrak{A}}^{(n)}\) genannt werden; auch sie sind einander relativ-konjugiert. Das Produkt dieser \(n\) in \(\overline{\mathfrak{K}}\) enthaltenen Ideale:
\[\EqKey{or-eq-444-14}\overline{\mathfrak{A}}^{(1)}\cdot\overline{\mathfrak{A}}^{(2)}\cdots\overline{\mathfrak{A}}^{(n)}\tag{14}\]
liefert ein Ideal, das nach dem Satze von \Go{or-1.5-s1}{§ 1} der Inhalt in \(\overline{\mathfrak{K}}\) der Form \(n^{\text{ten}}\) Grades:
\[\prod_{i=1}^{n}(\mathsf{A}_1^{(i)}u_1+\mathsf{A}_2^{(i)}u_2+\cdots+\mathsf{A}_r^{(i)}u_r)\]
ist. Ordnet man diese Form, so erhält sie Koeffizienten, deren einzelner wegen des symmetrischen Aufbaus nur mit sich selbst relativ-konjugiert und also eine ganze Zahl aus \(\mathfrak{k}\) ist. \emph{Das Ideal \Go{or-eq-444-14}{(14)} stammt demnach aus \(\mathfrak{k}\),} \NFolio{FR3}{162}\emph{und der in \(\mathfrak{k}\) enthaltene Stamm desselben soll als „Partialnorm“ \(N_{\mathfrak{k}}(\mathfrak{A})\) des Ideals \(\mathfrak{A}\) von \(\mathfrak{K}\) in bezug auf \(\mathfrak{k}\) benannt werden:}
\[\EqKey{or-eq-444-15}N_{\mathfrak{k}}(\mathfrak{A})=\mathfrak{D}(\overline{\mathfrak{A}}^{(1)}\cdot\overline{\mathfrak{A}}^{(2)}\cdots\overline{\mathfrak{A}}^{(n)},\mathfrak{k}).\tag{15}\]
Die relativ-konjugierten Ideale \(\mathfrak{A}^{(1)}\), \(\mathfrak{A}^{(2)}\), \(\cdots\), \(\mathfrak{A}^{(n)}\) haben natürlich eine und dieselbe Partialnorm.

Sind \(\mathfrak{A}\) und \(\mathfrak{B}\) zwei beliebige Ideale aus \(\mathfrak{K}\), so gilt für die relativ-konjugierten Ideale des Produktes \((\mathfrak{A}\cdot\mathfrak{B})\) die Regel:
\[(\mathfrak{A}\cdot\mathfrak{B})^{(i)}=\mathfrak{A}^{(i)}\cdot\mathfrak{B}^{(i)},\tag{16}\]
die sich auch überträgt auf die zugehörigen Ideale des \Sp{Galois}schen Körpers \(\overline{\mathfrak{K}}\):
\[(\overline{\mathfrak{A}}\cdot\overline{\mathfrak{B}})^{(i)}=\overline{\mathfrak{A}}^{(i)}\cdot\overline{\mathfrak{B}}^{(i)}.\]
Es gilt demnach auch für die Produkte die Formel:
\[\prod_{i=1}^{n}(\overline{\mathfrak{A}}\cdot\overline{\mathfrak{B}})^{(i)}=\prod_{i=1}^{n}\overline{\mathfrak{A}}^{(i)}\cdot\prod_{i=1}^{n}\overline{\mathfrak{B}}^{(i)}.\]
Durch Übergang zu den Stämmen in \(\mathfrak{k}\) der hier verbundenen Ideale folgt der Satz: \emph{Für die Partialnormen irgend zweier Ideale \(\mathfrak{A}\), \(\mathfrak{B}\) von \(\mathfrak{K}\) gilt die Regel:}
\[\EqKey{or-eq-445-17}N_{\mathfrak{k}}(\mathfrak{A}\cdot\mathfrak{B})=N_{\mathfrak{k}}(\mathfrak{A})\cdot N_{\mathfrak{k}}(\mathfrak{B}).\tag{17}\]

Aus der Erklärung der Partialnorm \(N_{\mathfrak{k}}(\mathfrak{A})\) eines Ideals \(\mathfrak{A}\) von \(\mathfrak{K}\) geht, falls \(\mathfrak{A}\) ein Hauptideal ist, wieder die in \Go{or-eq-438-3}{(3)} gegebene Erklärung der Partialnorm \(N_{\mathfrak{k}}(\mathsf{A})\) einer Zahl \(\mathsf{A}\) von \(\mathfrak{K}\) hervor. Andererseits ist, falls \(\mathfrak{k}\) insbesondere der rationale Körper \(\mathfrak{R}\) ist, die „Partialnorm \(N_{\mathfrak{R}}(\mathfrak{A})\) gleich der früher in anderer Art erklärten Norm \(N(\mathfrak{A})\) des Ideals \(\mathfrak{A}\) (vgl. \Go{or-f-FR3-24}{S. 24} ff.). Es ist nämlich nach der jetzigen Erklärung \(N_{\mathfrak{R}}(\mathfrak{A})\) ein ganzes Hauptideal von \(\mathfrak{R}\) und damit eine ganze rationale positive Zahl \(a'\). Andererseits setzen wir im früheren Sinne \(N(\mathfrak{A})=a\), wo auch \(a\) ganz rational und positiv ist. Die Gleichheit von \(a'\) und \(a\) ergibt sich dann leicht durch folgende Überlegung: Ist \(h\) die Anzahl der Idealklassen von \(\mathfrak{K}\), so ist \(\mathfrak{A}^{h}\) ein Hauptideal \([\mathsf{A}]\) von \(\mathfrak{K}\) (vgl. \Go{or-f-FR3-128}{S. 128}). Aus \Go{or-eq-445-17}{(17)} folgt:
\[N_{\mathfrak{R}}(\mathfrak{A}^{h})=\left(N_{\mathfrak{R}}(\mathfrak{A})\right)^{h}=a'^{h}.\]
Weiter aber gilt:
\[N_{\mathfrak{R}}(\mathfrak{A}^{h})=N_{\mathfrak{R}}([\mathsf{A}])=|N_{\mathfrak{R}}(\mathsf{A})|=|N(\mathsf{A})|=N(\mathfrak{A}^{h})=(N(\mathfrak{A}))^{h}=a^{h},\]
wobei für diese Gleichung ein Satz von \Go{or-f-FR3-25}{S. 25} zur Verwendung kommt. Aus \(a'^{h}=a^{h}\) folgt \(a'=a\) und damit, wie behauptet, \(N_{\mathfrak{R}}(\mathfrak{A})=N(\mathfrak{A})\).

Wir notieren schließlich noch als Verallgemeinerung der zweiten Gleichung \Go{or-eq-438-4}{(4)} den Satz: \emph{Sind wieder \(N\) und \(\mathsf{N}\) die Normen in bezug auf den rationalen Körper in den Zahlkörpern \(\mathfrak{K}\) bzw. \(\mathfrak{k}\), so gilt für jedes Ideal \(\mathfrak{A}\) von \(\mathfrak{K}\) die Regel:}
\[\EqKey{or-eq-447-18}N(\mathfrak{A})=\mathsf{N}\left(N_{\mathfrak{k}}(\mathfrak{A})\right).\tag{18}\]
Aus der Regel \Go{or-eq-438-4}{(4)} für die Zahlen von \(\mathfrak{K}\) ergibt sich zunächst die Formel \Go{or-eq-447-18}{(18)} für Hauptideale von \(\mathfrak{K}\). Ist also \(h\) wieder die Anzahl der \NFolio{FR3}{163}Idealklassen in \(\mathfrak{K}\), und ist \(\mathfrak{A}\) ein beliebiges Ideal dieses Körpers, so hat man die Gleichung:
\[N(\mathfrak{A}^{h})=\mathsf{N}\left(N_{\mathfrak{k}}(\mathfrak{A}^{h})\right).\]
Bei wiederholter Benutzung der Regel \Go{or-eq-445-17}{(17)} folgt die allgemeine Gültigkeit der Formel \Go{or-eq-447-18}{(18)}.

\Head{\SecKey{1.5-s3}\HeadMark{1.5-h448}{§ 3. Zerlegung eines Primideals von k im Körper K}§ 3. Zerlegung eines Primideals von \(\mathfrak{k}\) im Körper \(\mathfrak{K}\).}
Es seien \(\mathfrak{A}\) und \(\mathfrak{B}\) zwei aus \(\mathfrak{k}\) stammende Ideale mit den Stämmen \(\mathfrak{a}\) und \(\mathfrak{b}\). Dann ist auch der größte gemeinschaftliche Teiler von \(\mathfrak{A}\) und \(\mathfrak{B}\) in \(\mathfrak{K}\), den wir zweckmäßig durch \([\mathfrak{A},\mathfrak{B}]_{\mathfrak{K}}\) bezeichnen, ein aus \(\mathfrak{k}\) stammendes Ideal, das als Stamm den größten gemeinschaftlichen Teiler \([\mathfrak{a},\mathfrak{b}]_{\mathfrak{k}}\) von \(\mathfrak{a}\) und \(\mathfrak{b}\) hat. Man gebe nämlich \(\mathfrak{a}\) und \(\mathfrak{b}\) in den Gestalten:
\[\begin{aligned}\mathfrak{a}&=[\alpha_1,\alpha_2,\cdots,\alpha_r]_{\mathfrak{k}},\\ \mathfrak{b}&=[\beta_1,\beta_2,\cdots,\beta_s]_{\mathfrak{k}}.\end{aligned}\]
Dann ist der größte gemeinschaftliche Teiler von \(\mathfrak{a}\) und \(\mathfrak{b}\) gegeben durch.
\[\EqKey{or-eq-449-1}[\mathfrak{a},\mathfrak{b}]_{\mathfrak{k}}=[\alpha_1,\alpha_2,\cdots,\alpha_r,\beta_1,\beta_2,\cdots,\beta_s]_{\mathfrak{k}}.\tag{1}\]
Andererseits hat man die drei Gleichungen:
\[\begin{aligned}\mathfrak{A}&=[\alpha_1,\alpha_2,\cdots,\alpha_r]_{\mathfrak{K}},\\ \mathfrak{B}&=[\beta_1,\beta_2,\cdots,\beta_s]_{\mathfrak{K}},\end{aligned}\]
\[\EqKey{or-eq-449-2}[\mathfrak{A},\mathfrak{B}]_{\mathfrak{K}}=[\alpha_1,\alpha_2,\cdots,\alpha_r,\beta_1,\beta_2,\cdots,\beta_s]_{\mathfrak{K}}.\tag{2}\]
Aus \Go{or-eq-449-1}{(1)} und \Go{or-eq-449-2}{(2)} ergibt sich die Behauptung.

Eine einfache Folge ist der Satz: \emph{Sind \(\mathfrak{a}\) und \(\mathfrak{b}\) zwei teilerfremde Ideale von \(\mathfrak{k}\), so sind auch die zu \(\mathfrak{a}\) und \(\mathfrak{b}\) als Stämmen gehörenden Ideale \(\mathfrak{A}=[\mathfrak{a}]_{\mathfrak{K}}\) und \(\mathfrak{B}=[\mathfrak{b}]_{\mathfrak{K}}\) von \(\mathfrak{K}\) teilerfremd.} Der Voraussetzung nach ist nämlich:
\[[\mathfrak{a},\mathfrak{b}]_{\mathfrak{k}}=\mathfrak{e}=[1]_{\mathfrak{k}}\]
das Einheitsideal von \(\mathfrak{k}\). Zu ihm als Stamm gehört aber das Einheitsideal von \(\mathfrak{K}\):
\[[1]_{\mathfrak{K}}=\mathfrak{E}=[\mathfrak{A},\mathfrak{B}]_{\mathfrak{K}},\]
woraus der Satz folgt.

Man sagt, ein Ideal \(\mathfrak{C}\) von \(\mathfrak{K}\) gehe in einem Ideale \(\mathfrak{a}\) von \(\mathfrak{k}\) auf, falls \(\mathfrak{C}\) in dem zum Stamme \(\mathfrak{a}\) gehörenden Ideale \([\mathfrak{a}]_{\mathfrak{K}}\) von \(\mathfrak{K}\) aufgeht. Dann gilt der Satz: \emph{Ein Primideal \(\mathfrak{P}\) von \(\mathfrak{K}\) geht in einem und nur in einem Primideal von \(\mathfrak{k}\) auf.} Zunächst geht \(\mathfrak{P}\) nach \Go{or-f-FR3-161}{S. 161} im Ideale \([\mathfrak{D}(\mathfrak{P},\mathfrak{k})]_{\mathfrak{K}}\) von \(\mathfrak{K}\) auf. Zerlegen wir das Ideal \(\mathfrak{D}(\mathfrak{P},\mathfrak{k})\) in \(\mathfrak{k}\) in seine Primidealpotenzen:
\[\EqKey{or-eq-451-3}\mathfrak{D}(\mathfrak{P},\mathfrak{k})=\mathfrak{p}_1^{e_1}\cdot\mathfrak{p}_2^{e_2}\cdots\mathfrak{p}_{\lambda}^{e_{\lambda}},\tag{3}\]
so gilt nach \Go{or-f-FR3-161}{S. 161}:
\[\EqKey{or-eq-451-4}[\mathfrak{D}(\mathfrak{P},\mathfrak{k})]_{\mathfrak{K}}=[\mathfrak{p}_1]_{\mathfrak{K}}^{e_1}\cdot[\mathfrak{p}_2]_{\mathfrak{K}}^{e_2}\cdots[\mathfrak{p}_{\lambda}]_{\mathfrak{K}}^{e_{\lambda}},\tag{4}\]
wo je zwei unter den \(\lambda\) rechts stehenden Faktoren teilerfremd sind. \(\mathfrak{P}\) geht im Produkt \Go{or-eq-451-4}{(4)} auf, kann aber als von \(\mathfrak{E}\) verschieden nur in einem der \(\lambda\) Faktoren aufgehen und ist zu den übrigen Faktoren teilerfremd. \NFolio{FR3}{164}Geht \(\mathfrak{P}\) aber im Faktor \([\mathfrak{p}]_{\mathfrak{K}}^{e}\) auf, und ist hierbei \(e>1\), so geht \(\mathfrak{P}\) als Primideal in einem der beiden Faktoren des Produktes:
\[[\mathfrak{p}]_{\mathfrak{K}}^{e-1}\cdot[\mathfrak{p}]_{\mathfrak{K}}\]
auf. Man folgert nötigenfalls durch Wiederholung dieser Zerlegung leicht, daß \(\mathfrak{P}\) in \([\mathfrak{p}]_{\mathfrak{K}}\) und also nach unserer Sprechweise in \(\mathfrak{p}\) aufgeht. Daß aber \(\mathfrak{P}\) in keinem gegen \(\mathfrak{p}\) teilerfremden Ideale \(\mathfrak{a}\) von \(\mathfrak{k}\) aufgehen kann, ist einleuchtend. Man hat nämlich \([\mathfrak{a},\mathfrak{p}]_{\mathfrak{k}}=\mathfrak{e}\), \([\mathfrak{a},\mathfrak{p}]_{\mathfrak{K}}=\mathfrak{E}\), und \(\mathfrak{P}\) geht nicht in \(\mathfrak{E}\) auf.

Ein Primideal \(\mathfrak{p}\) von \(\mathfrak{k}\) liefert in \(\mathfrak{K}\) das Ideal \([\mathfrak{p}]_{\mathfrak{K}}\), dessen Zerlegung in Primidealpotenzen von \(\mathfrak{K}\) durch:
\[[\mathfrak{p}]_{\mathfrak{K}}=\mathfrak{P}_1^{e_1}\cdot\mathfrak{P}_2^{e_2}\cdots\mathfrak{P}_{\nu}^{e_{\nu}}\tag{5}\]
gegeben sei, unter den \(\nu\) Exponenten \(e\) wieder rationale ganze positive Zahlen verstanden. Da \([\mathfrak{p}]_{\mathfrak{K}}\) nur mit sich selbst relativ-konjugiert ist, hat man:
\[N_{\mathfrak{k}}([\mathfrak{p}]_{\mathfrak{K}})=\mathfrak{p}^{n}\]
und also:
\[N_{\mathfrak{k}}(\mathfrak{P}_1)^{e_1}\cdot N_{\mathfrak{k}}(\mathfrak{P}_2)^{e_2}\cdots N_{\mathfrak{k}}(\mathfrak{P}_{\nu})^{e_{\nu}}=\mathfrak{p}^{n}.\]
Die links stehenden Normen sind Ideale von \(\mathfrak{k}\), die von \(\mathfrak{e}\) verschieden sind\Fn{Wäre \(N_{\mathfrak{k}}(\mathfrak{P})=\mathfrak{e}\), so wäre zufolge \Go{or-eq-447-18}{(18)} \Go{or-f-FR3-162}{S. 162} notwendig \(N(\mathfrak{P})=1\).}. Es ergibt sich somit der Satz: \emph{Die Partialnorm eines Primideals \(\mathfrak{P}\) von \(\mathfrak{K}\) ist gleich einer Potenz:}
\[\EqKey{or-eq-452-6}N_{\mathfrak{k}}(\mathfrak{P})=\mathfrak{p}^{g},\quad 1\leqq g\leqq n\tag{6}\]
\emph{des eindeutig bestimmten Primideals \(\mathfrak{p}\) von \(\mathfrak{k}\), in dem \(\mathfrak{P}\) aufgeht. Der dem angegebenen Intervall angehörende rationale ganze Exponent \(g\) heißt der „Relativgrad“ des Primideals \(\mathfrak{P}\) in bezug auf \(\mathfrak{k}\). Da man}
\[\EqKey{or-eq-452-7}e_1g_1+e_2g_2+\cdots+e_{\nu}g_{\nu}=n,\quad \nu\leqq n\tag{7}\]
\emph{hat, so ist die Anzahl \(\nu\) der verschiedenen Primidealpotenzen, in die \([\mathfrak{p}]_{\mathfrak{K}}\) im Körper \(\mathfrak{K}\) zerfällt, nicht größer als \(n\).}

Man kann die Formel \Go{or-eq-451-3}{(3)} jetzt durch den Satz präzisieren: \emph{Der Durchschnitt des Primideals \(\mathfrak{P}\) von \(\mathfrak{K}\) mit dem Körper \(\mathfrak{k}\) ist das Primideal \(\mathfrak{p}\) von \(\mathfrak{K}\Sic{98}\), in dem \(\mathfrak{P}\) aufgeht:}
\[\EqKey{or-eq-453-8}\mathfrak{D}(\mathfrak{P},\mathfrak{k})=\mathfrak{p}.\tag{8}\]
Es geht nämlich \(\mathfrak{P}\) als eines der Ideale \(\mathfrak{P}_1\), \(\mathfrak{P}_2\), \(\cdots\), \(\mathfrak{P}_{\nu}\) in \([\mathfrak{p}]_{\mathfrak{K}}\) auf. Also sind alle Zahlen von \([\mathfrak{p}]_{\mathfrak{K}}\) und eben deshalb auch alle Zahlen von \(\mathfrak{p}\) in \(\mathfrak{P}\) enthalten. Da die Zahlen von \(\mathfrak{p}\) auch in \(\mathfrak{k}\) enthalten sind, so gehören sie auch alle dem Durchschnitt \(\mathfrak{D}(\mathfrak{P},\mathfrak{k})\) an. Somit ist \(\mathfrak{p}\) durch das Ideal \(\mathfrak{D}(\mathfrak{P},\mathfrak{k})\) teilbar. Da aber \(\mathfrak{p}\) nur die beiden Teiler \(\mathfrak{e}\) und \(\mathfrak{p}\) hat, \(\mathfrak{D}(\mathfrak{P},\mathfrak{k})\) aber von \(\mathfrak{e}\) verschieden ist, so folgt tatsächlich die Gleichung \Go{or-eq-453-8}{(8)}. Wie man sieht, kommen wir hier für \(\mathfrak{k}=\mathfrak{R}\) überall auf die früheren Sätze zurück.

Wir fügen endlich noch folgenden Satz an: \emph{Falls der Relativgrad des Primideals \(\mathfrak{P}\) in bezug auf \(\mathfrak{k}\) gleich \(1\) ist, finden sich in allen \(N(\mathfrak{P})\mon{\mathfrak{P}}\)} \NFolio{FR3}{165}\emph{inkongruenten Zahlklassen des Körpers \(\mathfrak{K}\) Zahlen aus \(\mathfrak{k}\).} Es folgt nämlich aus der Gleichung \Go{or-eq-452-6}{(6)} mit Benutzung der Regel \Go{or-eq-447-18}{(18)}, \Go{or-f-FR3-162}{S. 162}:
\[\EqKey{or-eq-454-9}N(\mathfrak{P})=\mathsf{N}(\mathfrak{p})^{g}.\tag{9}\]
Für \(g=1\) ist also die Anzahl \(\mkern-8mu\mon{\mathfrak{P}}\) inkongruenter ganzer Zahlen von \(\mathfrak{K}\) genau so groß wie die Anzahl \(\mkern-8mu\mon{\mathfrak{p}}\) inkongruenter ganzer Zahlen von \(\mathfrak{k}\) (vgl. \Go{or-f-FR3-25}{S. 25}). Wir stellen nun ein System von \(\mathsf{N}(\mathfrak{p})\mon{\mathfrak{p}}\) inkongruenten Zahlen von \(\mathfrak{k}\) auf und fragen, ob zwei unter ihnen \(\alpha_1\) und \(\alpha_2\) \(\mkern-8mu\mon{\mathfrak{P}}\) kongruent sein können. Dann wäre ihre Differenz \((\alpha_1-\alpha_2)\) durch \(\mathfrak{P}\) teilbar. Damit wäre auch der größte gemeinschaftliche Teiler der beiden Ideale \([\alpha_1-\alpha_2]\) und \(\mathfrak{p}\) durch \(\mathfrak{P}\) teilbar. Dieser Teiler wäre also sicher nicht das Einheitsideal und müßte demnach gleich \(\mathfrak{p}\) sein. Dann aber wäre \(\alpha_1\equiv\alpha_2 \pmod{\mathfrak{p}}\), entgegen der Annahme, daß \(\alpha_1\) und \(\alpha_2\) zwei verschiedenen Restklassen \(\mkern-8mu\mon{\mathfrak{p}}\) angehören. Jene \(\mathsf{N}(\mathfrak{p})=N(\mathfrak{P})\) Zahlen sind also auch \(\mkern-8mu\mon{\mathfrak{P}}\) inkongruent und können die \(N(\mathfrak{P})\) Restklassen von \(\mathfrak{K}\) repräsentieren.

\Head{\SecKey{1.5-s4}\HeadMark{1.5-h455}{§ 4. Partialdifferente und Partialdiskriminante von K in bezug auf k}§ 4. Partialdifferente und Partialdiskriminante von \(\mathfrak{K}\) in bezug auf \(\mathfrak{k}\).}
Es werden jetzt auch wieder gebrochene Ideale zugelassen, deren Erklärung und deren Rechnungsregeln \Go{or-f-FR3-79}{S. 79} ff. gegeben wurden. Dann besteht wieder wie \Go{or-f-FR3-83}{S. 83} der Satz: \emph{Ist \(\mathfrak{A}\) irgend ein ganzes oder gebrochenes Ideal von \(\mathfrak{K}\), so bilden alle Zahlen \(\mathsf{\Gamma}\) dieses Körpers, die die Bedingung befriedigen, daß für jede Zahl \(\mathsf{A}\) von \(\mathfrak{A}\) die Partialspur \(S_{\mathfrak{k}}(\mathsf{\Gamma}\cdot\mathsf{A})\) ganzzahlig wird, ein mit \(\mathfrak{A}\) eindeutig bestimmtes, durch \(\mathfrak{J}_{\mathfrak{A}}^{(\mathfrak{k})}\) zu bezeichnendes Ideal des Körpers \(\mathfrak{K}\).} Der Beweis wird durch Wiederholung der Überlegung von \Go{or-f-FR3-83}{S. 83} ff. geführt, wobei an Stelle der damaligen rationalen ganzen Zahlen \(c_k\) jetzt ganze Zahlen \(c_k\) des Körpers \(\mathfrak{k}\) treten.

Es besteht auch der zweite Satz: \emph{Das Ideal \(\mathfrak{A}\cdot\mathfrak{J}_{\mathfrak{A}}^{(\mathfrak{k})}\) ist ein von der Auswahl des Ideals \(\mathfrak{A}\) unabhängiges, mithin dem Teiler \(\mathfrak{k}\) von \(\mathfrak{K}\) eindeutig zugeordnetes Ideal von \(\mathfrak{K}\), so daß insbesondere:}
\[\EqKey{or-eq-457-1}\mathfrak{A}\cdot\mathfrak{J}_{\mathfrak{A}}^{(\mathfrak{k})}=\mathfrak{E}\cdot\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}=\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\tag{1}\]
\emph{gilt, unter \(\mathfrak{E}\) das Einheitsideal von \(\mathfrak{K}\) verstanden.} Auch der Beweis dieses Satzes wird wie der des entsprechenden Satzes von \Go{or-f-FR3-84}{S. 84} für \(\mathfrak{k}=\mathfrak{R}\) geführt, was hier kurz ausgeführt werden soll. Wir zeigen erstlich, daß jede Zahl von \(\mathfrak{A}\cdot\mathfrak{J}_{\mathfrak{A}}^{(\mathfrak{k})}\) in \(\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\) enthalten ist. Bedeutet nämlich \(\mathsf{\Gamma}\) eine beliebige Zahl aus \(\mathfrak{J}_{\mathfrak{A}}^{(\mathfrak{k})}\) und \(\mathsf{A}\) irgend eine Zahl aus \(\mathfrak{A}\), während \(\mathsf{H}\) eine beliebige ganze Zahl von \(\mathfrak{K}\) ist, so gehört auch \(\mathsf{A}\cdot\mathsf{H}\) zu \(\mathfrak{A}\), also ist:
\[S_{\mathfrak{k}}\left(\mathsf{\Gamma}\cdot(\mathsf{A}\cdot\mathsf{H})\right)=S_{\mathfrak{k}}\left((\mathsf{\Gamma}\cdot\mathsf{A})\cdot\mathsf{H}\right)\]
ganz. Jede Zahl \(\mathsf{\Gamma}\cdot\mathsf{A}\), also auch jede Summe solcher Zahlen und damit jede Zahl des Ideals \(\mathfrak{A}\cdot\mathfrak{J}_{\mathfrak{A}}^{(\mathfrak{k})}\) ist somit in \(\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\) enthalten. Es ist aber auch jede Zahl von \(\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\) in \(\mathfrak{A}\cdot\mathfrak{J}_{\mathfrak{A}}^{(\mathfrak{k})}\) enthalten. Es sei nämlich \(\mathsf{B}\) irgend eine Zahl des zu \(\mathfrak{A}\) reziproken Ideals \(\mathfrak{B}=\frac{\mathfrak{E}}{\mathfrak{A}}\). Ist dann \(\mathsf{A}\) eine beliebige \NFolio{FR3}{166}Zahl von \(\mathfrak{A}\), so ist \(\mathsf{A}\cdot\mathsf{B}\) ganz. Bedeutet demnach \(\mathsf{\Delta}\) irgend eine Zahl aus \(\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\), so ist:
\[S_{\mathfrak{k}}\left(\mathsf{\Delta}\cdot(\mathsf{A}\cdot\mathsf{B})\right)=S_{\mathfrak{k}}\left((\mathsf{\Delta}\cdot\mathsf{B})\cdot\mathsf{A}\right)\]
ganz. Also gehören das Produkt jeder Zahl \(\mathsf{\Delta}\) aus \(\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\) und jeder Zahl \(\mathsf{B}\) aus \(\mathfrak{B}\), mithin auch alle Zahlen von \(\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\cdot\mathfrak{B}\) dem Ideal \(\mathfrak{J}_{\mathfrak{A}}^{(\mathfrak{k})}\) an. Damit sind auch alle Zahlen von:
\[\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\cdot\mathfrak{B}\cdot\mathfrak{A}=\mathfrak{E}\cdot\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}=\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\]
in \(\mathfrak{A}\cdot\mathfrak{J}_{\mathfrak{A}}^{(\mathfrak{k})}\) enthalten, womit der Satz bewiesen ist.

Das Ideal \(\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\) enthält insbesondere die Einheit \(1\) und ist somit nach \Go{or-f-FR3-81}{S. 81} ff. das Reziproke eines ganzen Ideals. Letzteres möge durch \(\mathfrak{D}_{\mathfrak{k}}\) bezeichnet und als „Partialdifferente“ des Körpers \(\mathfrak{K}\) in bezug auf \(\mathfrak{k}\) benannt werden. Wir notieren den Satz. \emph{Das zu \(\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\) reziproke Ideal:}
\[\EqKey{or-eq-458-2}\mathfrak{D}_{\mathfrak{k}}=\frac{\mathfrak{E}}{\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}}\tag{2}\]
\emph{ist ein dem Körper \(\mathfrak{K}\) in bezug auf \(\mathfrak{k}\) eigentümliches ganzes Ideal, das die „Partialdifferente“ des Körpers \(\mathfrak{K}\) in bezug auf \(\mathfrak{k}\) heißt. Aus \Go{or-eq-457-1}{(1)} und \Go{or-eq-458-2}{(2)} ergibt sich für jedes Ideal \(\mathfrak{A}\) von \(\mathfrak{K}\) als Darstellung des zugehörigen Ideals \(\mathfrak{J}_{\mathfrak{A}}^{(\mathfrak{k})}\) in \(\mathfrak{A}\) und der Partialdifferente:}
\[\mathfrak{J}_{\mathfrak{A}}^{(\mathfrak{k})}=\frac{\mathfrak{E}}{\mathfrak{A}\cdot\mathfrak{D}_{\mathfrak{k}}}.\tag{3}\]

Die Bedeutung der Partialdifferente \(\mathfrak{D}_{\mathfrak{k}}\) wird durch folgenden Satz gekennzeichnet: \emph{Sind \(\mathfrak{D}\) und \(\mathfrak{d}\) die Körperdifferenten von \(\mathfrak{K}\) und \(\mathfrak{k}\) im ursprünglichen Sinne, d. h. in bezug auf den rationalen Körper \(\mathfrak{R}\), so gilt die Gleichung:}
\[\EqKey{or-eq-459-4}\mathfrak{D}=\mathfrak{D}_{\mathfrak{k}}\cdot[\mathfrak{d}]_{\mathfrak{K}}.\tag{4}\]
Zum Beweis verstehen wir unter \(\mathfrak{H}\) das zu \(\mathfrak{D}_{\mathfrak{k}}\cdot[\mathfrak{d}]_{\mathfrak{K}}\) reziproke Ideal und unter \(\mathsf{\Phi}\) eine beliebige Zahl aus \(\mathfrak{H}\). Dann gilt:
\[\mathfrak{H}\cdot\mathfrak{D}_{\mathfrak{k}}\cdot[\mathfrak{d}]_{\mathfrak{K}}=\mathfrak{E},\quad \mathfrak{H}\cdot[\mathfrak{d}]_{\mathfrak{K}}=\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}.\]
Ist demnach \(\delta\) eine beliebige Zahl aus \(\mathfrak{d}\), die also auch in \([\mathfrak{d}]_{\mathfrak{K}}\) auftritt, so ist \(\mathsf{\Phi}\cdot\delta\) in \(\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\) enthalten. Es ist also für jede ganze Zahl \(\mathsf{A}\) aus \(\mathfrak{K}\) die Partialspur:
\[S_{\mathfrak{k}}(\mathsf{\Phi}\cdot\delta\cdot\mathsf{A})=\delta\cdot S_{\mathfrak{k}}(\mathsf{\Phi}\cdot\mathsf{A})\]
ganz. Somit ist \(\mathfrak{d}\cdot S_{\mathfrak{k}}(\mathsf{\Phi}\cdot\mathsf{A})\) ein ganzes Ideal von \(\mathfrak{k}\), das durch \(\mathfrak{a}\) bezeichnet werden möge:
\[\mathfrak{a}=\mathfrak{d}\cdot S_{\mathfrak{k}}(\mathsf{\Phi}\cdot\mathsf{A}).\]
Wir gebrauchen nun die Bezeichnung \(\mathfrak{i}_{\mathfrak{e}}\) und entsprechend \(\mathfrak{J}_{\mathfrak{E}}\) im Sinne von \Go{or-f-FR3-84}{S. 84}. Durch Multiplikation der letzten Gleichung mit \(\mathfrak{i}_{\mathfrak{e}}\) folgt:
\[[S_{\mathfrak{k}}(\mathsf{\Phi}\cdot\mathsf{A})]_{\mathfrak{k}}=\mathfrak{a}\cdot\mathfrak{i}_{\mathfrak{e}}.\]
Also ist die Zahl \(S_{\mathfrak{k}}(\mathsf{\Phi}\cdot\mathsf{A})\) in \(\mathfrak{i}_{\mathfrak{e}}\) enthalten, so daß insbesondere:
\[\mathsf{S}\left(S_{\mathfrak{k}}(\mathsf{\Phi}\cdot\mathsf{A})\right)=S(\mathsf{\Phi}\cdot\mathsf{A})\] \NFolio{FR3}{167}ganz ist. Da \(\mathsf{A}\) eine beliebige ganze Zahl aus \(\mathfrak{K}\) ist, so ist \(\mathsf{\Phi}\) und also \(\mathfrak{H}\) in \(\mathfrak{J}_{\mathfrak{E}}=\frac{\mathfrak{E}}{\mathfrak{D}}\) enthalten. Es gilt demnach, unter \(\mathfrak{G}\) ein ganzes Ideal von \(\mathfrak{K}\) verstanden, eine Gleichung:
\[\mathfrak{H}=\mathfrak{J}_{\mathfrak{E}}\cdot\mathfrak{G},\]
woraus durch Multiplikation mit \(\mathfrak{D}\cdot\mathfrak{D}_{\mathfrak{k}}\cdot[\mathfrak{d}]_{\mathfrak{K}}\) die Gleichung:
\[\EqKey{or-eq-459-5}\mathfrak{D}=\mathfrak{G}\cdot\mathfrak{D}_{\mathfrak{k}}\cdot[\mathfrak{d}]_{\mathfrak{K}}\tag{5}\]
folgt. --- Andererseits sei \(\mathsf{\Psi}\) eine Zahl aus \(\mathfrak{J}_{\mathfrak{E}}=\frac{\mathfrak{E}}{\mathfrak{D}}\). Dann ist für jedes Paar ganzer Zahlen \(\mathsf{A}\) und \(\alpha\) aus \(\mathfrak{K}\) bzw. \(\mathfrak{k}\):
\[S(\mathsf{\Psi}\mathsf{A}\alpha)=\mathsf{S}\left(S_{\mathfrak{k}}(\mathsf{\Psi}\mathsf{A}\alpha)\right)=\mathsf{S}\left(\alpha S_{\mathfrak{k}}(\mathsf{\Psi}\mathsf{A})\right)\]
ganz. Also ist \(S_{\mathfrak{k}}(\mathsf{\Psi}\mathsf{A})\) in \(\mathfrak{i}_{\mathfrak{e}}=\frac{\mathfrak{e}}{\mathfrak{d}}\) enthalten, und mithin ist:
\[\mathfrak{d}\cdot S_{\mathfrak{k}}(\mathsf{\Psi}\mathsf{A})\]
ein ganzes Ideal von \(\mathfrak{k}\). Für jede Zahl \(\delta\) aus \(\mathfrak{d}\) ist somit \(S_{\mathfrak{k}}(\delta\mathsf{\Psi}\mathsf{A})\) ganz, d. h. es ist \(\delta\mathsf{\Psi}\) in \(\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\) enthalten. Also ist jede Zahl des Systems \(\mathfrak{d}\cdot\mathfrak{J}_{\mathfrak{E}}\), mithin auch jede Zahl des Ideals \([\mathfrak{d}]_{\mathfrak{K}}\cdot\mathfrak{J}_{\mathfrak{E}}\) in \(\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\) enthalten; und man hat, unter \(\mathfrak{G}'\) wieder ein ganzes Ideal von \(\mathfrak{K}\) verstanden, eine Gleichung:
\[[\mathfrak{d}]_{\mathfrak{K}}\cdot\mathfrak{J}_{\mathfrak{E}}=\mathfrak{G}'\cdot\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}.\]
Durch Multiplikation mit \(\mathfrak{D}\cdot\mathfrak{D}_{\mathfrak{k}}\) folgt:
\[\EqKey{or-eq-459-6}\mathfrak{D}_{\mathfrak{k}}\cdot[\mathfrak{d}]_{\mathfrak{K}}=\mathfrak{G}'\cdot\mathfrak{D}.\tag{6}\]
Der Vergleich von \Go{or-eq-459-5}{(5)} und \Go{or-eq-459-6}{(6)} ergibt die Richtigkeit der Gleichung \Go{or-eq-459-4}{(4)}.

Auch die Entwicklungen von \Go{or-f-FR3-85}{S. 85} ff. sind übertragbar auf die vorliegenden Verhältnisse. Wir wählen die \Go{or-f-FR3-159}{S. 159} eingeführte, zur Erklärung des Körpers \(\mathfrak{K}\) dienende Zahl \(\theta\) insbesondere als ganze Zahl. Ist dann \(f(z)=0\) die in \(\mathfrak{k}\) irreduzible Gleichung \(n^{\text{ten}}\) Grades mit dem höchsten Koeffizienten \(1\), der \(\theta\) genügt, so besteht der Satz: \emph{Die Partialdifferente \(d_{\mathfrak{k}}(\theta)=f'(\theta)\) jeder ganzen Zahl \(\theta\) von \(\mathfrak{K}\) ist durch die Partialdifferente \(\mathfrak{D}_{\mathfrak{k}}\) des Körpers \(\mathfrak{K}\) teilbar.} Der Beweis wird durch Übertragung der Rechnung von \Go{or-f-FR3-86}{S. 86} auf die vorliegenden Verhältnisse geführt. Alle ganzen Zahlen der Gestalt:
\[F(\theta)=\alpha_0+\alpha_1\theta+\alpha_2\theta^{2}+\cdots+\alpha_{n-1}\theta^{n-1}\tag{7}\]
mit irgendwelchen ganzen Zahlen \(\alpha\) aus \(\mathfrak{k}\) bilden den zu \(\theta\) gehörenden „Partialring“ \(\mathfrak{O}_{\mathfrak{k}}(\theta)\) des Körpers \(\mathfrak{K}\). Die Wiederholung der Rechnung von \Go{or-f-FR3-86}{S. 86} zeigt alsdann, daß das Produkt irgend einer Zahl des Ideals \(\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\) und der Zahldifferente \(d_{\mathfrak{k}}(\theta)=f'(\theta)\) sich als eine Zahl des Ringes \(\mathfrak{O}_{\mathfrak{k}}(\theta)\) darstellen läßt, mithin eine ganze Zahl liefert. Also ist das Produkt \(f'(\theta)\cdot\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\) ein ganzes Ideal. Andererseits bilden alle Zahlen von \(\mathfrak{K}\), die mit \(\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\) multipliziert ganze Ideale liefern, das Ideal \(\mathfrak{D}_{\mathfrak{k}}\). Mithin ist \NFolio{FR3}{168}\(f'(\theta)=d_{\mathfrak{k}}(\theta)\) tatsächlich in \(\mathfrak{D}_{\mathfrak{k}}\) enthalten, wie gezeigt werden sollte\Fn{Auch kann man den Satz beweisen, daß \(\mathfrak{D}_{\mathfrak{k}}\) genau der größte gemeinsame Teiler aller Zahldifferenten \(d_{\mathfrak{k}}(\theta)\) ist (vgl. \Go{or-f-FR3-89}{S. 89}).}. Es besteht demnach eine Gleichung:
\[[d_{\mathfrak{k}}(\theta)]_{\mathfrak{K}}=\mathfrak{F}\cdot\mathfrak{D}_{\mathfrak{k}},\tag{8}\]
wo \(\mathfrak{F}\) ein ganzes Ideal von \(\mathfrak{K}\) ist, das als der „Führer“ des Ringes \(\mathfrak{O}_{\mathfrak{k}}(\theta)\) bezeichnet wird.

Man bilde für das in \Go{or-eq-459-4}{(4)} rechts und links stehende Ideal die Norm \(N\) und entwickle die Norm des rechts stehenden Produktes nach der Regel \Go{or-eq-447-18}{(18)}, \Go{or-f-FR3-162}{S. 162}, in der \(\mathsf{N}\) die Norm für Ideale des Körpers \(\mathfrak{k}\) ist. Man findet mit Benutzung einer bekannten Regel:
\[N(\mathfrak{D})=\mathsf{N}\left(N_{\mathfrak{k}}(\mathfrak{D}_{\mathfrak{k}})\cdot N_{\mathfrak{k}}([\mathfrak{d}]_{\mathfrak{K}})\right)=\mathsf{N}\left(N_{\mathfrak{k}}(\mathfrak{D}_{\mathfrak{k}})\right)\cdot\mathsf{N}\left(N_{\mathfrak{k}}([\mathfrak{d}]_{\mathfrak{K}})\right).\]
Zur Berechnung der Partialnorm \(N_{\mathfrak{k}}([\mathfrak{d}]_{\mathfrak{K}})\) beachte man, daß \(\mathfrak{d}\) ein Ideal in \(\mathfrak{k}\) ist, und daß demzufolge das im relativ-Galoisschen Körper \(\overline{\mathfrak{K}}\) (vgl. \Go{or-f-FR3-161}{S. 161}) gelegene Ideal \([\mathfrak{d}]_{\overline{\mathfrak{K}}}\) mit seinen relativ-konjugierten Idealen gleich ist. Demnach hat man:
\[N_{\mathfrak{k}}([\mathfrak{d}]_{\mathfrak{K}})=\mathfrak{d}^{n},\]
und die letzte Gleichung ergibt:
\[N(\mathfrak{D})=\mathsf{N}\left(N_{\mathfrak{k}}(\mathfrak{D}_{\mathfrak{k}})\right)\cdot\left(\mathsf{N}(\mathfrak{d})\right)^{n}.\]
Nach \Go{or-eq-258-11}{(11)} \Go{or-f-FR3-85}{S. 85} sind die Normen \(N(\mathfrak{D})\) und \(\mathsf{N}(\mathfrak{d})\) gleich den Absolutwerten der Diskriminanten oder Grundzahlen \(\mathbf{D}\) bzw. \(\mathbf{d}\) der Körper \(\mathfrak{K}\) und \(\mathfrak{k}\). Im Anschluß hieran wird die Partialnorm \(N_{\mathfrak{k}}(\mathfrak{D}_{\mathfrak{k}})\) der Partialdifferente \(\mathfrak{D}_{\mathfrak{k}}\) als „Partialdiskriminante“ des Körpers \(\mathfrak{K}\) in bezug auf \(\mathfrak{k}\) benannt und durch \(\mathbf{D}_{\mathfrak{k}}\) bezeichnet:
\[N_{\mathfrak{k}}(\mathfrak{D}_{\mathfrak{k}})=\mathbf{D}_{\mathfrak{k}}.\tag{9}\]
Es gilt dann der Satz: \emph{Die Partialdiskriminante \(\mathbf{D}_{\mathfrak{k}}\) von \(\mathfrak{K}\) in bezug auf \(\mathfrak{k}\) ist ein Ideal in \(\mathfrak{k}\), dessen Norm mit den Grundzahlen \(\mathbf{D}\) und \(\mathbf{d}\) dieser beiden Körper durch die Gleichung:}
\[\EqKey{or-eq-461-10}|\mathbf{D}|=\mathsf{N}(\mathbf{D}_{\mathfrak{k}})\cdot|\mathbf{d}^{n}|\tag{10}\]
\emph{verbunden ist.}

Wir schließen die Relativbetrachtungen mit folgendem, ein bekanntes früheres Theorem verallgemeinernden Satze: \emph{Wenn ein Primideal \(\mathfrak{P}\) von \(\mathfrak{K}\) im zugehörigen Primideal \(\mathfrak{p}\) von \(\mathfrak{k}\) in höherer als erster Potenz aufgeht, so ist \(\mathfrak{P}\) ein Teiler der Partialdifferente \(\mathfrak{D}_{\mathfrak{k}}\) des Körpers \(\mathfrak{K}\).} Zum Beweise nehmen wir also eine Gleichung:
\[[\mathfrak{p}]_{\mathfrak{K}}=\mathfrak{P}^{e}\cdot\mathfrak{A},\quad e>1\tag{11}\]
mit einem gegen \(\mathfrak{P}\) teilerfremden Ideal \(\mathfrak{A}\) an. Für eine beliebige ganze Zahl \(\mathsf{A}\) aus \(\mathfrak{K}\) gilt nach \Go{or-eq-93-4}{(4)}, \Go{or-f-FR3-27}{S. 27}:
\[S_{\mathfrak{k}}(\mathsf{A})^{p}\equiv S_{\mathfrak{k}}(\mathsf{A}^{p}) \pmod{p},\]
mithin auch:
\[S_{\mathfrak{k}}(\mathsf{A})^{p}\equiv S_{\mathfrak{k}}(\mathsf{A}^{p}) \pmod{\mathfrak{p}},\] \NFolio{FR3}{169}wenn \(p\) die zum Primideal \(\mathfrak{p}\) gehörige rationale Primzahl ist. Nun sei insbesondere \(\mathsf{A}\) eine beliebige Zahl des Ideals \(\mathfrak{P}^{e-1}\cdot\mathfrak{A}\). Dann ist \(\mathsf{A}^{p}\), da \(e\geqq 2\) ist, in \([\mathfrak{p}]_{\mathfrak{K}}\) enthalten, und also findet sich \(S_{\mathfrak{k}}(\mathsf{A}^{p})\) in \(\mathfrak{p}\). Es ist also \(S_{\mathfrak{k}}(\mathsf{A})^{p}\), mithin die Zahl \(S_{\mathfrak{k}}(\mathsf{A})\) von \(\mathfrak{k}\) durch das Primideal \(\mathfrak{p}\) teilbar:
\[\EqKey{or-eq-462-12}S_{\mathfrak{k}}(\mathsf{A})\equiv 0 \pmod{\mathfrak{p}}.\tag{12}\]
Man bilde nun mit einem nicht durch \(\mathfrak{p}\) teilbaren Ideal \(\mathfrak{a}\) von \(\mathfrak{k}\) das gebrochene Ideal \(\frac{\mathfrak{a}}{\mathfrak{p}}\) und verstehe unter \(\omega\) eine beliebige Zahl dieses Ideals. Dann ist \(\omega\cdot\mathfrak{p}\) ein ganzes Ideal von \(\mathfrak{k}\), und also ist zufolge \Go{or-eq-462-12}{(12)} das Produkt:
\[\omega\cdot S_{\mathfrak{k}}(\mathsf{A})=S_{\mathfrak{k}}(\omega\cdot\mathsf{A})\]
eine ganze Zahl von \(\mathfrak{k}\), so daß \(\omega\cdot\mathsf{A}\) in \(\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\) enthalten ist. Da \(\omega\) beliebig aus \(\frac{\mathfrak{a}}{\mathfrak{p}}\) und \(\mathsf{A}\) beliebig aus \(\mathfrak{P}^{e-1}\cdot\mathfrak{A}\) entnommen waren, so sind auch alle Zahlen des Produktes\Fn{Man überträgt ohne Schwierigkeit die Betrachtungen von \Go{or-f-FR3-160}{S. 160} ff. auf gebrochene Ideale und zeigt insbesondere die Gleichheit von \(\left[\frac{\mathfrak{a}}{\mathfrak{p}}\right]_{\mathfrak{K}}\) und \(\frac{[\mathfrak{a}]_{\mathfrak{K}}}{[\mathfrak{p}]_{\mathfrak{K}}}\).} von \(\left[\frac{\mathfrak{a}}{\mathfrak{p}}\right]_{\mathfrak{K}}\) und \(\mathfrak{P}^{e-1}\cdot\mathfrak{A}\), d. h. des Ideals:
\[\left[\frac{\mathfrak{a}}{\mathfrak{p}}\right]_{\mathfrak{K}}\cdot\mathfrak{P}^{e-1}\cdot\mathfrak{A}=\frac{[\mathfrak{a}]_{\mathfrak{K}}}{\mathfrak{P}^{e}\cdot\mathfrak{A}}\cdot\mathfrak{P}^{e-1}\cdot\mathfrak{A}=\frac{[\mathfrak{a}]_{\mathfrak{K}}}{\mathfrak{P}},\]
in \(\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\) enthalten. Es gibt somit in \(\mathfrak{K}\) ein ganzes Ideal \(\mathfrak{H}\) von der Art, daß:
\[\frac{[\mathfrak{a}]_{\mathfrak{K}}}{\mathfrak{P}}=\mathfrak{H}\cdot\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\]
ist. Durch Multiplikation mit \(\mathfrak{P}\cdot\mathfrak{D}_{\mathfrak{k}}\) folgt:
\[[\mathfrak{a}]_{\mathfrak{K}}\cdot\mathfrak{D}_{\mathfrak{k}}=\mathfrak{H}\cdot\mathfrak{P},\]
und da \([\mathfrak{a}]_{\mathfrak{K}}\) teilerfremd zu \(\mathfrak{P}\) ist, so ist, wie zu zeigen war, \(\mathfrak{P}\) ein Teiler der Partialdifferente \(\mathfrak{D}_{\mathfrak{k}}\).

\Head{\SecKey{1.5-s5}\HeadMark{1.5-h463}{§ 5. Grundlegende Angaben über Galoissche Körper}§ 5. Grundlegende Angaben über Galoissche Körper.}
Die Theorie der „\Sp{Galois}schen Körper“ oder „Normalkörper“ (vgl. \GoV{I}{or-f-FR1-366}{I, 366}) ist durch \Sp{Dedekind}\Fn{„Zur Theorie der Ideale.“ Göttinger Nachr. von 1894, S. 272.} und unabhängig von ihm durch \Sp{Hilbert}\Fn{„Grundzüge einer Theorie des \Sp{Galois}schen Zahlkörpers.“ Göttinger Nachr. von 1894, S. 224.} entwickelt. Einige Ausführungen über einen in bezug auf den rationalen Körper \(\mathfrak{R}\) \Sp{Galois}schen Zahlkörper sollen hier zumeist im Anschluß an die Theorie \Sp{Hilberts} gegeben werden.

Ein Körper \(n^{\text{ten}}\) Grades \(\mathfrak{K}=(\mathfrak{R},\theta)\) heißt in bezug auf \(\mathfrak{R}\) ein „\Sp{Galois}scher Körper“, wenn er mit seinen \(n\) konjugierten Körpern gleich ist. Nach \GoV{I}{or-f-FR1-369}{I, 369} ff. gestattet ein solcher Körper \(n^{\text{ten}}\) Grades \(n\) Transformationen in sich, die eine Gruppe \(\mathfrak{G}_n\), die „Gruppe des \Sp{Galois}schen Körpers“, bilden. Die „Ordnung“ der Gruppe ist gleich dem Grade \(n\) des \NFolio{FR3}{170}Körpers; die „Elemente“ der \(\mathfrak{G}_n\) bezeichnen wir wie in \GoV{I}{or-f-FR1-270}{I, 270} ff. durch die Symbole \(S\), \(T\), \(U\), \(\cdots\), \(Z\). Das einzelne Element und damit die einzelne Transformation von \(\mathfrak{K}\) in sich ist dadurch festgelegt, daß sie die primitive Zahl \(\theta\), die wir zur Erklärung des Körpers benutzten, in eine bestimmte unter den \(n\) mit \(\theta\) konjugierten Zahlen überführt\Fn{Die \(\mathfrak{G}_n\) kann somit als Gruppe rationaler Transformationen von \(\theta\) oder auch als „Permutationsgruppe“ der \(n\) konjugierten Zahlen \(\theta^{(0)}=\theta\), \(\theta^{(1)}\), \(\theta^{(2)}\), \(\cdots\), \(\theta^{(n-1)}\) dargestellt werden.}. Es liegt nahe, daß man auch für die arithmetische Theorie des \Sp{Galois}schen Körpers \(\mathfrak{K}\) in der Gruppe \(\mathfrak{G}_n\) ein wertvolles Hilfsmittel hat.

Zunächst ist einleuchtend, daß die Teiler der Gruppe \(\mathfrak{G}_n\) und die Teiler des Körpers \(\mathfrak{K}\) einander zugeordnet werden können; wir wollen sie als „Gruppenteiler“ und „Körperteiler“ unterscheiden. Es sei \(\mathfrak{G}_{\mu}\) ein beliebiger Gruppenteiler der Ordnung \(\mu\) und also des Index \(m=\frac{n}{\mu}\). Nach \GoV{I}{or-f-FR1-378}{I, 378} kann man dann in \(\mathfrak{K}\) eine zu \(\mathfrak{G}_{\mu}\) gehörende Zahl \(\eta\) angeben, die bei allen Transformationen der \(\mathfrak{G}_{\mu}\) und nur bei diesen in sich übergeführt wird. Dabei ist \(\eta\) die Lösung einer Gleichung \(m^{\text{ten}}\) Grades mit rationalen Koeffizienten, und wir haben in \(\mathfrak{k}=(\mathfrak{R},\eta)\) den zum Gruppenteiler \(\mathfrak{G}_{\mu}\) gehörenden Körperteiler. So oft \(\mu>1\) ist, hat man in \(\eta\) eine imprimitive Zahl von \(\mathfrak{K}\), und dann ist \(\mathfrak{k}\) ein echter Teiler von \(\mathfrak{K}\). Ist andererseits \(\mathfrak{k}\) irgend ein Teiler von \(\mathfrak{K}\), und ist \(m\) der Grad von \(\mathfrak{k}\), so ist \(\mu=\frac{n}{m}\) eine rationale ganze Zahl, und es ist \(\mu\) der Grad von \(\mathfrak{K}\) in bezug auf \(\mathfrak{k}\). Ist \(\eta\) eine primitive Zahl von \(\mathfrak{k}\), so sind die \(n=m\cdot\mu\) in \(\mathfrak{K}\) mit \(\eta\) konjugierten Zahlen zu je \(\mu\) einander gleich, und insbesondere bilden die \(\mu\) Transformationen der \(\mathfrak{G}_n\), die \(\eta\) in sich überführen, einen Teiler \(\mathfrak{G}_{\mu}\), der als Gruppenteiler dem Körperteiler \(\mathfrak{k}\) zugeordnet ist.

Für einen beliebigen Körper \(\mathfrak{K}\) gilt folgende Betrachtung: Jede rationale Beziehung zwischen Zahlen von \(\mathfrak{K}\) bleibt richtig, falls man alle in ihr auftretenden Zahlen durch die entsprechenden Zahlen eines mit \(\mathfrak{K}\) konjugierten Körpers \(\mathfrak{K}'\) ersetzt. Hieraus folgt leicht, daß einem Ideal \(\mathfrak{a}\) von \(\mathfrak{K}\) stets wieder ein Ideal \(\mathfrak{a}'\) von \(\mathfrak{K}'\) entspricht, falls man jede Zahl in \(\mathfrak{a}\) durch ihre konjugierte in \(\mathfrak{K}'\) ersetzt. Sind weiter die Zahlen eines Ideals \(\mathfrak{b}\) in \(\mathfrak{a}\) enthalten, also \(\mathfrak{b}\) durch \(\mathfrak{a}\) teilbar, so ist auch das entsprechende Ideal \(\mathfrak{b}'\) in \(\mathfrak{K}'\) durch \(\mathfrak{a}'\) teilbar. Zu einem Primideal von \(\mathfrak{K}\) ist demnach wieder ein Primideal von \(\mathfrak{K}'\) konjugiert. Schon aus der ersten Erklärung der Norm folgt, daß zwei konjugierte Ideale \(\mathfrak{a}\) und \(\mathfrak{a}'\) stets gleiche Normen haben; denn die Einteilung aller ganzen Zahlen von \(\mathfrak{K}\) in \(N(\mathfrak{a})\) inkongruente Zahlklassen \(\mkern-8mu\mon{\mathfrak{a}}\) überträgt sich auf die entsprechende Klasseneinteilung der ganzen Zahlen von \(\mathfrak{K}'\mon{\mathfrak{a}'}\).

Wir gehen zurück auf unseren \Sp{Galois}schen Körper \(\mathfrak{K}\) und verstehen unter \(\mathfrak{A}\) ein beliebiges Ideal von \(\mathfrak{K}\). Die Angaben über die Norm \(N(\mathfrak{A})\) folgen dann auch sofort aus den Sätzen von \Go{or-f-FR3-161}{S. 161} ff., indem wir \(N(\mathfrak{A})\) \NFolio{FR3}{171}als „Partialnorm“ von \(\mathfrak{A}\) in bezug auf den rationalen Körper \(\mathfrak{R}\) auffassen. Alle \(n\) konjugierten Ideale \(\mathfrak{A}^{(1)}=\mathfrak{A}\), \(\mathfrak{A}^{(2)}\), \(\cdots\), \(\mathfrak{A}^{(n)}\) sind dann in \(\mathfrak{K}\) enthalten, und ihr Produkt:
\[\EqKey{or-eq-468-1}N_{\mathfrak{R}}(\mathfrak{A})=\mathfrak{A}^{(1)}\cdot\mathfrak{A}^{(2)}\cdots\mathfrak{A}^{(n)}\tag{1}\]
ist ein aus \(\mathfrak{R}\) stammendes Ideal von \(\mathfrak{K}\) und also ein Hauptideal \([N(\mathfrak{A})]\) mit rationaler ganzer, positiv annehmbarer Zahl \(N(\mathfrak{A})\). Hier ist dann die Gleichheit der Normen konjugierter Ideale selbstverständlich.

Es sei nun insbesondere \(\mathfrak{P}\) ein Primideal des \Sp{Galois}schen Körpers \(\mathfrak{K}\). Unter den \(n\) mit \(\mathfrak{P}\) konjugierten Idealen \(\mathfrak{P}^{(1)}=\mathfrak{P}\), \(\mathfrak{P}^{(2)}\), \(\cdots\), \(\mathfrak{P}^{(n)}\) mögen im ganzen \(\varkappa\) mit \(\mathfrak{P}\) gleich sein. Dann ist einleuchtend, daß diejenigen \(\varkappa\) Transformationen der Gruppe \(\mathfrak{G}_n\), die \(\mathfrak{P}\) in sich überführen, einen Teiler \(\mathfrak{G}_{\varkappa}\) der Ordnung \(\varkappa\) der \(\mathfrak{G}_n\) liefern. Dieser Teiler \(\mathfrak{G}_{\varkappa}\) heißt nach \Sp{Hilbert} die „Zerlegungsgruppe“ des Primideals \(\mathfrak{P}\), und ihre Transformationen seien durch \(Z_0\), \(Z_1\), \(\cdots\), \(Z_{\varkappa-1}\) bezeichnet: der Index des Teilers \(\mathfrak{G}_{\varkappa}\) werde wieder \(m=\frac{n}{\varkappa}\) genannt. Aus der Spaltung von \(\mathfrak{G}_n\) in \(m\) dem Teiler \(\mathfrak{G}_{\varkappa}\) entsprechenden Nebengruppen geht hervor, daß die \(n\) Primideale \(\mathfrak{P}^{(1)}\), \(\mathfrak{P}^{(2)}\), \(\cdots\), \(\mathfrak{P}^{(n)}\) zu je \(\varkappa\) einander gleich sind, und daß also nur \(m\) verschiedene unter ihnen auftreten, die wir an die erste Stelle reihen und also \(\mathfrak{P}^{(1)}\), \(\mathfrak{P}^{(2)}\), \(\cdots\), \(\mathfrak{P}^{(m)}\) nennen. Die Gleichung \Go{or-eq-468-1}{(1)} lautet dann speziell für \(\mathfrak{P}\), falls der Grad dieses Primideals gleich \(g\) ist und \(p\) die zu \(\mathfrak{P}\) gehörende rationale Primzahl ist:
\[[p^{g}]=(\mathfrak{P}^{(1)}\cdot\mathfrak{P}^{(2)}\cdots\mathfrak{P}^{(m)})^{\varkappa}.\tag{2}\]

Hieraus geht hervor, daß \(\varkappa\) durch \(g\) teilbar ist. Schreiben wir:
\[\EqKey{or-eq-470-3}\varkappa=g\cdot\lambda',\tag{3}\]
so ist \(\lambda'\) rational und ganz, und wir finden als Zerlegung des Hauptideals \([p]\) oder kurz der Primzahl \(p\) im \Sp{Galois}schen Körper:
\[p=(\mathfrak{P}^{(1)}\cdot\mathfrak{P}^{(2)}\cdots\mathfrak{P}^{(m)})^{\lambda'},\tag{4}\]
so daß jedes der \(m\) verschiedenen Primideale \(\mathfrak{P}\) in gleich hoher Potenz in \(p\) aufgeht\Fn{Der Exponent \(\lambda'\) ist nur dann \(>1\), wenn \(p\) in der Körperdiskriminante aufgeht (vgl. \Go{or-f-FR3-119}{S. 119}).}.

Ein zweiter zum Primideal \(\mathfrak{P}\) gehörender Gruppenteiler wird auf folgende Art erklärt: Alle Transformationen \(T\) von \(\mathfrak{G}_n\), die eine beliebige ganze Zahl \(\mathsf{A}\) von \(\mathfrak{K}\) stets in eine \(\mkern-8mu\mon{\mathfrak{P}}\) mit \(\mathsf{A}\) kongruente Zahl \(T(\mathsf{A})\) transformieren:
\[T(\mathsf{A})\equiv\mathsf{A} \pmod{\mathfrak{P}},\tag{5}\]
bilden offenbar für sich eine Gruppe. Ist \(\lambda\) deren Ordnung, so gelangen wir zu einem Teiler \(\mathfrak{G}_{\lambda}\) von \(\mathfrak{G}_n\), der nach \Sp{Hilbert} die „Trägheitsgruppe“ des Primideals \(\mathfrak{P}\) genannt wird. Die Elemente der Trägheitsgruppe \(\mathfrak{G}_{\lambda}\) mögen durch \(T_0\), \(T_1\), \(\cdots\), \(T_{\lambda-1}\) bezeichnet werden.

\NFolio{FR3}{172}Die zu den Gruppenteilern \(\mathfrak{G}_{\varkappa}\) und \(\mathfrak{G}_{\lambda}\) gehörenden Körperteiler werden der „Zerlegungskörper“ und der „Trägheitskörper“ des Primideals \(\mathfrak{P}\) genannt; ihre Grade sind \(\frac{n}{\varkappa}\) bzw. \(\frac{n}{\lambda}\).

\Head{\SecKey{1.5-s6}\HeadMark{1.5-h473}{§ 6. Trägheitsgruppe als Normalteiler der Zerlegungsgruppe}§ 6. Trägheitsgruppe als Normalteiler der Zerlegungsgruppe.}
Um die Beziehungen der Trägheitsgruppe \(\mathfrak{G}_{\lambda}\) zur Zerlegungsgruppe \(\mathfrak{G}_{\varkappa}\) eines Primideals \(\mathfrak{P}\) unseres \Sp{Galois}schen Körpers \(\mathfrak{K}\) aufzuklären, verstehen wir unter \(\gamma\) eine „primitive Wurzel“ des Primideals \(\mathfrak{P}\) von \(\mathfrak{K}\) im Sinne von \Go{or-f-FR3-36}{S. 36}. Die ganze Zahl \(\gamma\) genügt somit der Kongruenz:
\[\EqKey{or-eq-474-1}\gamma^{p^{g}-1}\equiv 1 \pmod{\mathfrak{P}},\tag{1}\]
\(g\) und \(p\) im Sinne von \Go{or-1.5-s5}{§ 5} gebraucht; die \((p^{g}-1)\) Zahlen \(\gamma^{0}=1\), \(\gamma\), \(\gamma^{2}\), \(\cdots\), \(\gamma^{p^{g}-2}\) sind durchweg inkongruent \(\mkern-8mu\mon{\mathfrak{P}}\) und können als Repräsentanten aller \(\varphi(\mathfrak{P})=p^{g}-1\) gegen \(\mathfrak{P}\) teilerfremder Zahlklassen benutzt werden. Statt einer zunächst gewählten Zahl \(\gamma\) kann man auch jede \(\mkern-8mu\mon{\mathfrak{P}}\) mit \(\gamma\) kongruente Zahl als primitive Wurzel wählen. Wir dürfen und wollen demnach \(\gamma\) von vornherein so wählen, daß diese ganze Zahl durch alle \((m-1)\) von \(\mathfrak{P}\) verschiedenen Primidealteiler der rationalen Primzahl \(p\) teilbar ist.

Es ist nun zunächst leicht zu zeigen, \emph{daß die Trägheitsgruppe \(\mathfrak{G}_{\lambda}\) ein Teiler der Zerlegungsgruppe \(\mathfrak{G}_{\varkappa}\) ist.} Es sei nämlich \(T\) irgend eine Transformation aus \(\mathfrak{G}_{\lambda}\) und \(\mathsf{B}\) eine beliebige Zahl aus \(\mathfrak{P}\). Da mit \(T\) auch \(T^{-1}\) in \(\mathfrak{G}_{\lambda}\) enthalten ist, so gilt nach der Erklärung der Trägheitsgruppe:
\[\mathsf{B}'=T^{-1}(\mathsf{B})\equiv\mathsf{B}\equiv 0 \pmod{\mathfrak{P}},\]
so daß auch \(\mathsf{B}'\) in \(\mathfrak{P}\) enthalten ist. Demnach ist \(\mathsf{B}=T(\mathsf{B}')\) in \(T(\mathfrak{P})=\mathfrak{P}'\) enthalten; und da \(\mathsf{B}\) eine beliebige Zahl aus \(\mathfrak{P}\) war, so ist \(\mathfrak{P}\) in \(\mathfrak{P}'\) enthalten. Man hat also, da \(\mathfrak{P}\) Primideal und \(\mathfrak{P}'\) vom Einheitsideal verschieden ist, \(\mathfrak{P}=\mathfrak{P}'\), so daß die beliebig aus \(\mathfrak{G}_{\lambda}\) entnommene Transformation \(T\) die Gleichung \(T(\mathfrak{P})=\mathfrak{P}\) erfüllt und also, wie zu zeigen war, in \(\mathfrak{G}_{\varkappa}\) enthalten ist.

Die oben ausgewählte primitive Wurzel \(\gamma\) von \(\mathfrak{P}\) genüge nun als ganze Zahl von \(\mathfrak{K}\) der ganzzahligen Gleichung \(n^{\text{ten}}\) Grades \(f(z)=0\) mit dem höchsten Koeffizienten \(1\), deren gesamte Wurzeln die \(n\) mit \(\gamma\) konjugierten Zahlen \(\gamma\), \(\gamma'\), \(\gamma''\), \(\cdots\), \(\gamma^{(n-1)}\) sind. Man hat also:
\[\EqKey{or-eq-476-2}f(z)=(z-\gamma)(z-\gamma')(z-\gamma'')\cdots(z-\gamma^{(n-1)}).\tag{2}\]
Die ganze Zahl \(\gamma\) genügt demnach auch der Kongruenz \(n^{\text{ten}}\) Grades:
\[f(z)\equiv 0 \pmod{\mathfrak{P}}\]
mit rationalen ganzen Koeffizienten. Erheben wir zur \(p^{\text{ten}}\) Potenz und wenden wir den \Sp{Fermat}schen Lehrsatz der rationalen Zahlentheorie an, so folgt wie \Go{or-f-FR3-27}{S. 27} ff., daß \(\gamma\) auch der Kongruenz:
\[f(z^{p})\equiv 0 \pmod{\mathfrak{P}}\]
genügt, die ausführlich geschrieben zufolge \Go{or-eq-476-2}{(2)} das Ergebnis liefert:
\[(\gamma^{p}-\gamma)(\gamma^{p}-\gamma')(\gamma^{p}-\gamma'')\cdots(\gamma^{p}-\gamma^{(n-1)})\equiv 0 \pmod{\mathfrak{P}}.\tag{3}\] \NFolio{FR3}{173}Hier steht links ein Produkt von \(n\) ganzen Zahlen aus \(\mathfrak{K}\). Da \(\mathfrak{P}\) Primideal ist, so ist mindestens einer der \(n\) Faktoren durch \(\mathfrak{P}\) teilbar. \emph{Es gibt demnach mindestens eine Transformation \(S\) in der Gruppe \(\mathfrak{G}_n\) von der Art, daß \(S(\gamma)\mon{\mathfrak{P}}\) mit \(\gamma^{p}\) kongruent ist:}
\[\EqKey{or-eq-476-4}S(\gamma)\equiv\gamma^{p} \pmod{\mathfrak{P}}.\tag{4}\]

Die Transformation \(S\) gehört der Zerlegungsgruppe \(\mathfrak{G}_{\varkappa}\) an. Wäre dies nämlich nicht der Fall, so wäre auch \(S^{-1}\) nicht in \(\mathfrak{G}_{\varkappa}\) enthalten, und dann wäre \(S^{-1}(\mathfrak{P})\) ein mit \(\mathfrak{P}\) konjugiertes, aber von \(\mathfrak{P}\) verschiedenes Ideal, so daß die Primitivwurzel \(\gamma\) von \(\mathfrak{P}\) zufolge ihrer Auswahl durch \(S^{-1}(\mathfrak{P})\) teilbar wäre. Dann aber wäre \(S(\gamma)\) und damit zufolge \Go{or-eq-476-4}{(4)} auch \(\gamma^{p}\), also \(\gamma\) selbst durch \(\mathfrak{P}\) teilbar, was nicht zutrifft. Mithin ist \(S\) eine Transformation \(Z\) der \(\mathfrak{G}_{\varkappa}\), und wir schreiben an Stelle von \Go{or-eq-476-4}{(4)}:
\[\EqKey{or-eq-477-5}Z(\gamma)\equiv\gamma^{p} \pmod{\mathfrak{P}}.\tag{5}\]
Übt man auf die in \(\mathfrak{P}\) enthaltene Zahl \(\left(Z(\gamma)-\gamma^{p}\right)\) ein zweites Mal die Transformation \(Z\) aus, so entsteht wieder eine Zahl aus \(\mathfrak{P}\). Es ergibt sich:
\[Z^{2}(\gamma)\equiv Z(\gamma^{p})\equiv\left(Z(\gamma)\right)^{p}\equiv(\gamma^{p})^{p}\equiv\gamma^{p^{2}} \pmod{\mathfrak{P}},\]
und durch Wiederholung der gleichen Maßregel gelangt man allgemein zu den Kongruenzen:
\[\EqKey{or-eq-477-6}Z^{\nu}(\gamma)\equiv\gamma^{p^{\nu}} \pmod{\mathfrak{P}},\quad \nu=1,2,3,\cdots,g.\tag{6}\]
Aus der letzten dieser Kongruenzen folgt wegen \Go{or-eq-474-1}{(1)}:
\[\EqKey{or-eq-477-7}Z^{g}(\gamma)\equiv\gamma \pmod{\mathfrak{P}}.\tag{7}\]

Da \(\gamma\) primitive Wurzel von \(\mathfrak{P}\) ist, so läßt sich jede nicht durch \(\mathfrak{P}\) teilbare ganze Zahl \(\mathsf{A}\) aus \(\mathfrak{K}\) in der Gestalt:
\[\mathsf{A}=\gamma^{l}+\mathsf{B}\]
darstellen, wo \(l\) eine rationale ganze, nicht-negative Zahl ist und \(\mathsf{B}\) eine Zahl aus \(\mathfrak{P}\) bedeutet. Mit Benutzung von \Go{or-eq-477-7}{(7)} folgt:
\[Z^{g}(\mathsf{A})=Z^{g}(\gamma^{l})+Z^{g}(\mathsf{B})\equiv\gamma^{l}+\mathsf{B}\equiv\mathsf{A} \pmod{\mathfrak{P}}.\]
Da hier \(\mathsf{A}\) sogar eine beliebige Zahl aus \(\mathfrak{K}\) sein darf, so steht folgender Satz fest: \emph{Die Potenz \(Z^{g}\) der Transformation \(Z\) ist eine Transformation \(T\) der Trägheitsgruppe \(\mathfrak{G}_{\lambda}\), während die voraufgehenden Potenzen \(Z\), \(Z^{2}\), \(\cdots\), \(Z^{g-1}\) noch nicht der Gruppe \(\mathfrak{G}_{\lambda}\) angehören.} Der zweite Teil des Satzes folgt aus dem Umstand, daß die rechten Seiten von \Go{or-eq-477-6}{(6)} für \(\nu=1\), \(2\), \(3\), \(\cdots\), \(g-1\) nicht mit \(\gamma\mon{\mathfrak{P}}\) kongruent sind.

Da eine beliebige Transformation \(T\) der Trägheitsgruppe auch in der Zerlegungsgruppe enthalten ist, so folgt aus \Go{or-eq-477-5}{(5)} und aus der Bedeutung der Trägheitsgruppe:
\[T\cdot Z(\gamma)\equiv T(\gamma^{p})\equiv\gamma^{p} \pmod{\mathfrak{P}}.\]
Hieraus ergibt sich, da auch \(Z^{-1}\) in der Zerlegungsgruppe enthalten ist, mit nochmaliger Verwendung von \Go{or-eq-477-5}{(5)}:
\[Z^{-1}\cdot T\cdot Z(\gamma)\equiv Z^{-1}(\gamma^{p})\equiv\gamma \pmod{\mathfrak{P}},\]
also auch für jede Potenz von \(\gamma\):
\[Z^{-1}\cdot T\cdot Z(\gamma^{l})\equiv\gamma^{l} \pmod{\mathfrak{P}}.\] \NFolio{FR3}{174}Eine beliebige durch \(\mathfrak{P}\) nicht teilbare ganze Zahl \(\mathsf{A}\) von \(\mathfrak{K}\) ist \(\mkern-8mu\mon{\mathfrak{P}}\) mit einer Potenz \(\gamma^{l}\) kongruent. Aus der letzten Kongruenz folgt somit:
\[\EqKey{or-eq-479-8}Z^{-1}\cdot T\cdot Z(\mathsf{A})\equiv\mathsf{A} \pmod{\mathfrak{P}},\tag{8}\]
eine Kongruenz, die auch für alle durch \(\mathfrak{P}\) teilbaren Zahlen, mithin für alle ganzen Zahlen von \(\mathfrak{K}\) gilt. Damit ist folgender Satz gewonnen: \emph{Mit \(T\) gehört auch stets \(Z^{-1}\cdot T\cdot Z\) der Trägheitsgruppe \(\mathfrak{G}_{\lambda}\) an, unter \(Z\) die besondere in \Go{or-eq-477-5}{(5)} auftretende Transformation der Zerlegungsgruppe verstanden.}

Über die primitive Wurzel \(\gamma\) von \(\mathfrak{P}\) gilt folgende Zwischenbetrachtung: Es ist zunächst \(\gamma\) Wurzel der Kongruenz:
\[x^{p^{g}-1}-1\equiv 0 \pmod{\mathfrak{P}},\]
die indessen reduzibel ist. Es sei:
\[\EqKey{or-eq-480-9}F(x)\equiv 0 \pmod{\mathfrak{P}}\tag{9}\]
eine Kongruenz niedersten Grades mit rationalen ganzen Koeffizienten und dem höchsten Koeffizienten \(1\), der \(\gamma\) genügt. Durch Erheben zur \(p^{\text{ten}}\) Potenz findet man in bekannter Weise, daß der Kongruenz \Go{or-eq-480-9}{(9)} die \(g\) Potenzen:
\[\gamma,\gamma^{p},\gamma^{p^{2}},\gamma^{p^{3}},\cdots,\gamma^{p^{g-1}}\]
genügen, die \(\mkern-8mu\mon{\mathfrak{P}}\) durchgängig inkongruent sind. Der Grad \(g'\) der Kongruenz \Go{or-eq-480-9}{(9)} ist somit nach einem Satze von \Go{or-f-FR3-33}{S. 33} mindestens gleich \(g\). Jede durch \(\mathfrak{P}\) nicht teilbare ganze Zahl \(\mathsf{A}\) von \(\mathfrak{K}\) ist \(\mkern-8mu\mon{\mathfrak{P}}\) mit einer Potenz von \(\gamma\) kongruent. Man kann demnach für \(\mathsf{A}\) nötigenfalls durch einmalige oder wiederholte Anwendung der Kongruenz \(F(\gamma)\equiv 0 \pmod{\mathfrak{P}}\), in der das höchste Glied \(\gamma^{g'}\) den Koeffizienten \(1\) hat, eine Kongruenz:
\[\EqKey{or-eq-480-10}\mathsf{A}\equiv a_0+a_1\gamma+a_2\gamma^{2}+\cdots+a_{g'-1}\gamma^{g'-1}\quad (\text{mod. }\mathfrak{P})\tag{10}\]
angeben, in der die Koeffizienten \(a\) rationale ganze Zahlen sind. Wir können diese Darstellung auch auf die durch \(\mathfrak{P}\) teilbaren Zahlen, mithin auf alle ganzen Zahlen \(\mathsf{A}\) von \(\mathfrak{K}\) beziehen. Ist nämlich \(\mathsf{A}\equiv 0 \pmod{\mathfrak{P}}\), so verschwinden alle \(a\). Wir denken in \Go{or-eq-480-10}{(10)} die \(a\) natürlich \(\mkern-8mu\mon{p}\) auf ihre kleinsten nicht-negativen Reste reduziert. Dann ist aber die Darstellung \Go{or-eq-480-10}{(10)} der einzelnen Zahl \(\mathsf{A}\) auch eindeutig bestimmt. Wäre nämlich auch:
\[\mathsf{A}\equiv a_0'+a_1'\gamma+a_2'\gamma^{2}+\cdots+a_{g'-1}'\gamma^{g'-1} \pmod{\mathfrak{P}}\]
eine mit \Go{or-eq-480-10}{(10)} nicht identisch kongruente Darstellung von \(\mathsf{A}\), so hätten wir eine nicht identische Kongruenz:
\[(a_0-a_0')+(a_1-a_1')\gamma+\cdots+(a_{g'-1}-a_{g'-1}')\gamma^{g'-1}\equiv 0 \pmod{\mathfrak{P}}\]
eines Grades \(<g'\) für \(\gamma\), was nicht zutrifft. Lassen wir in \Go{or-eq-480-10}{(10)} rechts die \(a\) unabhängig voneinander Restsysteme \(\mkern-8mu\mon{p}\) durchlaufen, so erhalten wir \(p^{g'}\) inkongruente Zahlen \(\mathsf{A}\). Also ist \(g'\) höchstens gleich \(g\). Damit ist \(g'=g\) erkannt: \emph{Die Kongruenz niedersten Grades \Go{or-eq-480-9}{(9)} mit rationalen ganzen Koeffizienten, der \(\gamma\) genügt, hat den Grad \(g\); sie hat die \(g\) inkongruenten Wurzeln:}
\[\EqKey{or-eq-480-11}\gamma,\gamma^{p},\gamma^{p^{2}},\cdots,\gamma^{p^{g-1}}.\tag{11}\]

\NFolio{FR3}{175}Es sei jetzt \(Z'\) eine beliebige Transformation der Zerlegungsgruppe \(\mathfrak{G}_{\varkappa}\). Da die Zahl \(F(\gamma)\) in \(\mathfrak{P}\) enthalten ist, so gilt dasselbe von der Zahl \(Z'\left(F(\gamma)\right)\). Nun ist aber:
\[Z'\left(F(\gamma)\right)=F\left(Z'(\gamma)\right);\]
denn die Koeffizienten der Funktion \(F(x)\) sind rational und werden alle durch \(Z'\) in sich transformiert. Es gilt demgemäß die Kongruenz:
\[F\left(Z'(\gamma)\right)\equiv 0 \pmod{\mathfrak{P}},\]
so daß \(Z'(\gamma)\) mit einer der Lösungen \Go{or-eq-480-11}{(11)} der Kongruenz \Go{or-eq-480-9}{(9)} \(\mkern-8mu\mon{\mathfrak{P}}\) kongruent ist. Man hat also für ein beliebiges \(Z'\) aus \(\mathfrak{G}_{\varkappa}\):
\[Z'(\gamma)\equiv\gamma^{p^{\nu}} \pmod{\mathfrak{P}},\tag{12}\]
wo \(\nu\) eine der Zahlen \(0\), \(1\), \(2\), \(\cdots\), \(g-1\) ist. Wegen \Go{or-eq-477-6}{(6)} folgt weiter:
\[Z'(\gamma)\equiv Z^{\nu}(\gamma) \pmod{\mathfrak{P}}\]
und also, da \(\mathfrak{P}\) durch \(Z^{-1}\) in sich transformiert wird:
\[Z^{-\nu}\cdot Z'(\gamma)\equiv\gamma \pmod{\mathfrak{P}},\]
mithin auch für jede Potenz \(\gamma^{l}\) von \(\gamma\):
\[Z^{-\nu}\cdot Z'(\gamma^{l})\equiv\gamma^{l} \pmod{\mathfrak{P}},\]
sowie endlich, wenn \(\mathsf{B}\) eine beliebige Zahl aus \(\mathfrak{P}\) ist:
\[Z^{-\nu}\cdot Z'(\gamma^{l}+\mathsf{B})\equiv\gamma^{l}+\mathsf{B} \pmod{\mathfrak{P}}.\]
Nun ist aber jede durch \(\mathfrak{P}\) nicht teilbare ganze Zahl \(\mathsf{A}\) aus \(\mathfrak{K}\) in der Gestalt \((\gamma^{l}+\mathsf{B})\) darstellbar. Für jede solche Zahl \(\mathsf{A}\) gilt also:
\[Z^{-\nu}\cdot Z'(\mathsf{A})\equiv\mathsf{A} \pmod{\mathfrak{P}},\tag{13}\]
und daß diese Kongruenz auch für alle Zahlen \(\mathsf{A}\) aus \(\mathfrak{P}\), mithin überhaupt für alle ganze\Sic{99} Zahlen von \(\mathfrak{K}\) gilt, ist aus der Bedeutung der Zerlegungsgruppe \(\mathfrak{G}_{\varkappa}\) evident. Hiernach ist \(Z^{-\nu}\cdot Z'\) eine Transformation \(T\) der Trägheitsgruppe \(\mathfrak{G}_{\lambda}\). Für jede Transformation \(Z'\) von \(\mathfrak{G}_{\varkappa}\) gibt es also einen Exponenten \(\nu\) aus der Reihe \(\nu=0\), \(1\), \(2\), \(\cdots\), \((g-1)\) von der Art, daß die Gleichung:
\[Z'=Z^{\nu}\cdot T\]
gilt. Andererseits haben keine zwei der \(g\) Nebengruppen:
\[\mathfrak{G}_{\lambda},Z\cdot\mathfrak{G}_{\lambda},Z^{2}\cdot\mathfrak{G}_{\lambda},\cdots,Z^{g-1}\cdot\mathfrak{G}_{\lambda}\tag{14}\]
zufolge \Go{or-eq-477-6}{(6)} eine Transformation gemein. Sie erschöpfen die Zerlegungsgruppe gerade vollständig. Es ergibt sich unter Hinzunahme der schon festgestellten aus \Go{or-eq-479-8}{(8)} folgenden Tatsache \(Z^{-1}\cdot\mathfrak{G}_{\lambda}\cdot Z=\mathfrak{G}_{\lambda}\) der Satz: \emph{Die Trägheitsgruppe \(\mathfrak{G}_{\lambda}\) ist ein „Normalteiler“ des Index \(g\) der Zerlegungsgruppe \(\mathfrak{G}_{\varkappa}\) des Primideals \(\mathfrak{P}\), und die Quotientengruppe oder das Komplement \(\mathfrak{G}_{\varkappa}/\mathfrak{G}_{\lambda}\)} (vgl. \GoV{I}{or-f-FR1-276}{I, 276}) \emph{ist eine „zyklische Gruppe“ der Ordnung \(g\).} Übrigens folgt aus:
\[\EqKey{or-eq-481-15}\varkappa=g\cdot\lambda,\tag{15}\]
daß die in \Go{or-eq-470-3}{(3)} \Go{or-f-FR3-171}{S. 171} eingeführte Zahl \(\lambda'\) mit \(\lambda\) gleich ist; die Zerlegung der rationalen Primzahl \(p\) im \Sp{Galois}schen Körper \(\mathfrak{K}\) ist also:
\[\EqKey{or-eq-481-16}p=(\mathfrak{P}^{(1)}\cdot\mathfrak{P}^{(2)}\cdots\mathfrak{P}^{(m)})^{\lambda},\tag{16}\] \NFolio{FR3}{176}wo die \(m=\frac{n}{\varkappa}\) verschiedenen Primideale \(\mathfrak{P}\) solche des Grades \(g\) sind und \(\lambda=\frac{\varkappa}{g}\) die Ordnung der Trägheitsgruppe bedeutet\Fn{Ist \(p\) nicht Diskriminantenteiler, so ist immer bereits \(\lambda=1\), so daß schon die Trägheitsgruppe mit der \(\mathfrak{G}_1\) gleich ist.}.

\Head{\SecKey{1.5-s7}\HeadMark{1.5-h482}{§ 7. Teiler von p im Zerlegungskörper}§ 7. Teiler von \(p\) im Zerlegungskörper.}
Ist \(\mathfrak{k}\) der Zerlegungskörper des Primideals \(\mathfrak{P}\) von \(\mathfrak{K}\), so hat \(\mathfrak{K}\) in bezug auf \(\mathfrak{k}\) den Grad \(\varkappa\), und die mit \(\mathfrak{P}\) relativ-konjugierten Ideale von \(\mathfrak{K}\) sind alle gleich \(\mathfrak{P}\). Die Partialnorm \(N_{\mathfrak{k}}(\mathfrak{P})\) ist nach \Go{or-eq-444-15}{(15)} \Go{or-f-FR3-162}{S. 162} durch:
\[N_{\mathfrak{k}}(\mathfrak{P})=\mathfrak{D}(\mathfrak{P}^{\varkappa},\mathfrak{k})\tag{1}\]
gegeben; \(\mathfrak{P}^{\varkappa}\) ist ein aus \(\mathfrak{k}\) stammendes Ideal von \(\mathfrak{K}\), dessen Stamm das Ideal \(N_{\mathfrak{k}}(\mathfrak{P})\) ist. Nach \Go{or-eq-453-8}{(8)} \Go{or-f-FR3-164}{S. 164} ist der Durchschnitt:
\[\EqKey{or-eq-483-2}\mathfrak{D}(\mathfrak{P},\mathfrak{k})=\mathfrak{p}\tag{2}\]
das zu \(\mathfrak{P}\) gehörende Primideal von \(\mathfrak{k}\). Da alle Zahlen von \(\mathfrak{D}(\mathfrak{P}^{\varkappa},\mathfrak{k})\) in \(\mathfrak{D}(\mathfrak{P},\mathfrak{k})=\mathfrak{p}\) enthalten sind, so gehören auch alle Zahlen von \(\mathfrak{P}^{\varkappa}\) dem Ideale \([\mathfrak{p}]_{\mathfrak{K}}\) an, d. h. es ist \(\mathfrak{P}^{\varkappa}\) durch \([\mathfrak{p}]_{\mathfrak{K}}\) teilbar. Da nun jeder Teiler in \(\mathfrak{K}\) der Primidealpotenz \(\mathfrak{P}^{\varkappa}\) wieder eine Potenz \(\mathfrak{P}^{e}\) mit \(e\leqq\varkappa\) ist, so gilt:
\[\EqKey{or-eq-483-3}[\mathfrak{p}]_{\mathfrak{K}}=\mathfrak{P}^{e},\quad e\leqq\varkappa.\tag{3}\]

Ist \(g'\) der Relativgrad von \(\mathfrak{P}\) in bezug auf \(\mathfrak{k}\) und \(g''\) der Grad von \(\mathfrak{p}\) als Primideal von \(\mathfrak{k}\), so folgen aus \Go{or-eq-452-7}{(7)} \Go{or-f-FR3-164}{S. 164} und \Go{or-eq-454-9}{(9)} \Go{or-f-FR3-165}{S. 165} die Gleichungen:
\[\EqKey{or-eq-484-4}eg'=\varkappa,\quad g'\cdot g''=g.\tag{4}\]

Zur Berechnung von \(e\), \(g'\) und \(g''\) stelle man folgende Überlegung an: Ist \(Z\) die in \Go{or-eq-477-5}{(5)} \Go{or-f-FR3-173}{S. 173} so bezeichnete Transformation der Zerlegungsgruppe \(\mathfrak{G}_{\varkappa}\), so soll festgestellt werden, wie viele \(\mkern-8mu\mon{\mathfrak{P}}\) inkongruente und durch \(\mathfrak{P}\) nicht teilbare ganze Zahlen \(\mathsf{A}\) von \(\mathfrak{K}\) die Kongruenz \(Z(\mathsf{A})\equiv\mathsf{A} \pmod{\mathfrak{P}}\) befriedigen. Jedes solche \(\mathsf{A}\) kann man \(\mkern-8mu\mon{\mathfrak{P}}\) mit einer Potenz der primitiven Wurzel \(\gamma\) von \(\mathfrak{P}\) kongruent setzen:
\[\EqKey{or-eq-485-5}\mathsf{A}\equiv\gamma^{h} \pmod{\mathfrak{P}},\quad h=0,1,2,\cdots,p^{g}-2.\tag{5}\]
Da zufolge \Go{or-eq-477-5}{(5)} \Go{or-f-FR3-173}{S. 173}:
\[Z(\mathsf{A})\equiv Z(\gamma^{h})\equiv\left(Z(\gamma)\right)^{h}\equiv\gamma^{ph} \pmod{\mathfrak{P}}\]
ist, so handelt es sich um die Frage, wie viele unter den Zahlen \(h\) der in \Go{or-eq-485-5}{(5)} angegebenen Reihe der Kongruenz:
\[ph\equiv h,\quad (p-1)h\equiv 0 \pmod{p^{g}-1}\]
genügen. Es sind diejenigen Zahlen \(h\), die durch \((1+p+p^{2}+\cdots+p^{g-1})\) teilbar sind, und das sind genau \((p-1)\). Ein solches System \(\mkern-8mu\mon{\mathfrak{P}}\) inkongruenter Zahlen \(\mathsf{A}\) wird von den \((p-1)\) rationalen ganzen Zahlen \NFolio{FR3}{177}\(1\), \(2\), \(3\), \(\cdots\), \((p-1)\) geliefert. Die durch \(\mathfrak{P}\) nicht teilbaren Zahlen \(\mathsf{A}\) von \(\mathfrak{K}\), die der Kongruenz \(Z(\mathsf{A})\equiv\mathsf{A} \pmod{\mathfrak{P}}\) genügen, sind diejenigen ganzen Zahlen des Körpers \(\mathfrak{K}\), die den \((p-1)\) durch die ganzen rationalen Zahlen \(1\), \(2\), \(\cdots\), \((p-1)\) repräsentierbaren Zahlklassen \(\mkern-8mu\mon{\mathfrak{P}}\) angehören.

Nun genügt aber jede ganze Zahl \(\alpha\) des Zerlegungskörpers \(\mathfrak{k}\) selbstverständlich der Kongruenz \(Z(\alpha)\equiv\alpha \pmod{\mathfrak{P}}\). Wir können hier auch die durch \(\mathfrak{P}\) und also durch \(\mathfrak{p}\) teilbaren Zahlen \(\alpha\) hinzunehmen und damit den Satz aussprechen, daß jede ganze Zahl \(\alpha\) des Zerlegungskörpers \(\mathfrak{k}\) \(\mkern-8mu\mon{\mathfrak{P}}\) mit einer rationalen ganzen Zahl \(a\) aus der Reihe \(0\), \(1\), \(2\), \(\cdots\), \(p-1\) kongruent ist. Da aus \(\alpha-a\equiv 0 \pmod{\mathfrak{P}}\) sofort \(\alpha\equiv a \pmod{\mathfrak{p}}\) folgt, so ist jede ganze Zahl \(\alpha\) aus \(\mathfrak{k}\mon{\mathfrak{p}}\) mit einer rationalen ganzen Zahl \(a=0\), \(1\), \(2\), \(\cdots\), \((p-1)\) kongruent. Man hat somit im ganzen \(p\mon{\mathfrak{p}}\) inkongruente Zahlklassen in \(\mathfrak{k}\), so daß \(\mathfrak{p}\) ein Primideal „ersten“ Grades von \(\mathfrak{k}\) ist und also \(g''=1\) gilt.

Die Gleichungen \Go{or-eq-484-4}{(4)} \Go{or-f-FR3-176}{S. 176} und \Go{or-eq-481-15}{(15)} \Go{or-f-FR3-175}{S. 175} ergeben nun:
\[g''=1,\quad g'=g,\quad e=\lambda,\tag{6}\]
wo \(\lambda\) die Ordnung der Trägheitsgruppe des Primideals \(\mathfrak{P}\) ist Die Gleichung \Go{or-eq-483-3}{(3)} lautet genauer:
\[\EqKey{or-eq-487-7}[\mathfrak{p}]_{\mathfrak{K}}=\mathfrak{P}^{\lambda}.\tag{7}\]
Setzen wir das im vorigen Paragraphen mit \(\mathfrak{P}^{(1)}\) bezeichnete Ideal gleich \(\mathfrak{P}\) und schreiben:
\[\mathfrak{P}^{(2)}\cdot\mathfrak{P}^{(3)}\cdots\mathfrak{P}^{(m)}=\mathfrak{Q},\tag{8}\]
so ist \(\mathfrak{Q}\) ein durch \(\mathfrak{P}^{(1)}\) nicht teilbares Ideal von \(\mathfrak{K}\). Aus \Go{or-eq-481-16}{(16)} \Go{or-f-FR3-175}{S. 175} aber folgt:
\[[p]_{\mathfrak{K}}=[\mathfrak{p}]_{\mathfrak{K}}\cdot\mathfrak{Q}^{\lambda}.\tag{9}\]
Hieraus ergibt sich, daß auch \(\mathfrak{Q}^{\lambda}\) ein aus dem Verzweigungskörper\Sic{100} \(\mathfrak{k}\) stammendes Ideal ist, dessen Stamm \(\mathfrak{q}\) in \(\mathfrak{k}\) durch \(\mathfrak{p}\) nicht teilbar ist. Wir haben:
\[[\mathfrak{q}]_{\mathfrak{K}}=\mathfrak{Q}^{\lambda}\tag{10}\]
und notieren den Satz: \emph{Ist \(\lambda\) die Ordnung der Trägheitsgruppe des Primideals \(\mathfrak{P}\) von \(\mathfrak{K}\), so ist \(\mathfrak{P}^{\lambda}\) ein aus dem Zerlegungskörper \(\mathfrak{k}\) stammendes Ideal, dessen Stamm \(\mathfrak{p}\) ein Primideal ersten Grades in \(\mathfrak{k}\) ist. Die rationale Primzahl \(p\) gestattet in \(\mathfrak{k}\) die Zerlegung:}
\[[p]_{\mathfrak{k}}=\mathfrak{p}\cdot\mathfrak{q},\tag{11}\]
\emph{wo \(\mathfrak{q}\) ein durch \(\mathfrak{p}\) nicht teilbares Ideal von \(\mathfrak{k}\) ist.}

Der Name „Zerlegungskörper“ rechtfertigt sich insofern, als sich bereits in diesem Körper \(\mathfrak{k}\) von \(p\) das Primideal ersten Grades \(\mathfrak{p}\) abspaltet, dem alsdann weiter im \Sp{Galois}schen Körper \(\mathfrak{K}\) die Primidealpotenz \(\mathfrak{P}^{\lambda}\) entstammt, die höchste Potenz von \(\mathfrak{P}\), die als Faktor von \(p\) im Körper \(\mathfrak{K}\) auftritt. Um das Verhalten von \(\mathfrak{p}\) im Trägheitskörper festzustellen, sind noch weitere Gruppenteiler und entsprechende Körperteiler zu betrachten.

\NFolio{FR3}{178}\Head{\SecKey{1.5-s8}\HeadMark{1.5-h489}{§ 8. Verzweigungsgruppe eines Primideals P}§ 8. Verzweigungsgruppe eines Primideals \(\mathfrak{P}\).}
Es sei \(\mathsf{A}\) eine durch \(\mathfrak{P}\), aber nicht durch \(\mathfrak{P}^{2}\) teilbare ganze Zahl des \Sp{Galois}schen Körpers \(\mathfrak{K}\). Die \(N(\mathfrak{P}^{2})=p^{2g}\) inkongruenten Zahlklassen von \(\mathfrak{K}\mon{\mathfrak{P}^{2}}\) können repräsentiert werden durch die Zahlen:
\[0,\gamma^{a}\mathsf{A},\gamma^{b},\gamma^{a}\mathsf{A}+\gamma^{b},\quad a,b=0,1,2,\cdots,p^{g}-2.\]
Insbesondere werden die \((p^{g}-1)\) Klassen der durch \(\mathfrak{P}\), aber nicht durch \(\mathfrak{P}^{2}\) teilbaren Zahlen \(\mkern-8mu\mon{\mathfrak{P}^{2}}\) durch \(\gamma^{a}\mathsf{A}\) repräsentiert. Nun ist, wenn \(T\) eine beliebige Transformation der Trägheitsgruppe \(\mathfrak{G}_{\lambda}\) ist, die Zahl \(T(\mathsf{A})\), die \(\mkern-8mu\mon{\mathfrak{P}}\) mit \(\mathsf{A}\) kongruent ist, sicher durch \(\mathfrak{P}\) teilbar. Da aber durch \(T\), sowie auch durch \(T^{-1}\) das Ideal \(\mathfrak{P}^{2}\) in sich transformiert wird, so ist die Zahl \(T(\mathsf{A})\) zwar durch \(\mathfrak{P}\), aber nicht durch \(\mathfrak{P}^{2}\) teilbar. Die \(\lambda\) Transformationen \(T_0=1\), \(T_1\), \(T_2\), \(\cdots\), \(T_{\lambda-1}\) der Trägheitsgruppe \(\mathfrak{G}_{\lambda}\) liefern demnach die Kongruenzen:
\[\EqKey{or-eq-490-1}\begin{gathered}T_0(\mathsf{A})\equiv\mathsf{A},\quad T_1(\mathsf{A})\equiv\gamma^{a_1}\mathsf{A},\quad T_2(\mathsf{A})\equiv\gamma^{a_2}\mathsf{A},\cdots\\ \cdots,T_{\lambda-1}(\mathsf{A})\equiv\gamma^{a_{\lambda-1}}\mathsf{A} \pmod{\mathfrak{P}^{2}}.\end{gathered}\tag{1}\]

Üben wir erst \(T_i\) und dann \(T_k\) aus, so folgt:
\[T_k\cdot T_i(\mathsf{A})\equiv T_k(\gamma)^{a_i}\cdot T_k(\mathsf{A}) \pmod{\mathfrak{P}^{2}}.\]
Es ist aber \(T_k(\gamma)^{a_i}\mon{\mathfrak{P}}\) mit \(\gamma^{a_i}\) kongruent, und also gilt, da \(T_k(\mathsf{A})\) durch \(\mathfrak{P}\) teilbar ist:
\[\EqKey{or-eq-491-2}\begin{gathered}T_k(\gamma)^{a_i}\cdot T_k(\mathsf{A})\equiv\gamma^{a_i}\cdot T_k(\mathsf{A})\equiv\gamma^{a_i+a_k}\mathsf{A}\\ T_k\cdot T_i(\mathsf{A})\equiv\gamma^{a_i+a_k}\mathsf{A} \pmod{\mathfrak{P}^{2}}.\end{gathered}\tag{2}\]
Die Exponenten \(a\) in \Go{or-eq-490-1}{(1)} denken wir \(\mkern-8mu\mon{(p^{g}-1)}\) auf ihre kleinsten nicht-negativen Reste reduziert. Es möge im ganzen bei \(\mu\) Transformationen \(T\), die wir \(V_0=1\), \(V_1\), \(V_2\), \(\cdots\), \(V_{\mu-1}\) nennen, der Exponent \(a=0\) vorliegen. Dann bilden zufolge \Go{or-eq-491-2}{(2)} diese \(\mu\) Transformationen einen Teiler \(\mathfrak{G}_{\mu}\) der Trägheitsgruppe \(\mathfrak{G}_{\lambda}\). Dieser Teiler \(\mathfrak{G}_{\mu}\) heißt die „Verzweigungsgruppe“ des Primideals \(\mathfrak{P}\), und der zugehörige Körper \(\mathfrak{k}_v\) wird der „Verzweigungskörper“ des Primideals \(\mathfrak{P}\) genannt; sein Grad ist \(\frac{n}{\mu}\). Zur besseren Unterscheidung sollen der Zerlegungskörper und der Trägheitskörper fortan \(\mathfrak{k}_z\) und \(\mathfrak{k}_t\) genannt werden; es gilt dann:
\[\mathfrak{R}<\mathfrak{k}_z<\mathfrak{k}_t<\mathfrak{k}_v<\mathfrak{K}.\]

Wir verstehen unter \(a\) den kleinsten, von \(0\) verschiedenen in \Go{or-eq-490-1}{(1)} vorkommenden Exponenten von \(\gamma\) und unter \(T\) eine zugehörige Transformation. Es treten dann auch die Exponenten \(2a\), \(3a\), \(\cdots\) auf, nämlich z. B. bei \(T^{2}\), \(T^{3}\), \(\cdots\) Da nun die Exponenten \(\mkern-8mu\mon{(p^{g}-1)}\) reduzierbar sind, und da \(a\) der kleinste positive ist, so ist notwendig \(a\) ein Teiler von \((p^{g}-1)\). Schreiben wir also:
\[p^{g}-1=a\cdot h,\tag{3}\]
so ist \(h\) eine ganze positive Zahl, und es treten in \Go{or-eq-490-1}{(1)} insgesamt die \(h\) Exponenten \(0\), \(a\), \(2a\), \(\cdots\), \((h-1)a\) auf. Ferner ist einleuchtend, daß die Nebengruppe \(T\cdot\mathfrak{G}_{\mu}\) alle Transformationen mit dem Exponenten \(a\) \NFolio{FR3}{179}liefert, ebenso \(T^{2}\cdot\mathfrak{G}_{\mu}\) alle Transformationen mit dem Exponenten \(a^{2}\Sic{101}\), usw. Nehmen wir noch hinzu, daß die Transformation \(T^{-1}\cdot V\cdot T\) für jedes \(V\) zufolge \Go{or-eq-491-2}{(2)} den Exponenten \(0\) hat, also in \(\mathfrak{G}_{\mu}\) enthalten ist, so ist folgender Satz gewonnen: \emph{Die Verzweigungsgruppe \(\mathfrak{G}_{\mu}\) des Primideals \(\mathfrak{P}\) ist ein Normalteiler des Index \(h\) der Trägheitsgruppe \(\mathfrak{G}_{\lambda}\) von \(\mathfrak{P}\); der Index \(h\) ist ein Teiler von \((p^{g}-1)\), und man hat:}
\[\lambda=h\cdot\mu.\tag{4}\]

Zur Bestimmung der Ordnung \(\mu\) der Verzweigungsgruppe dient die folgende Betrachtung: Wir bilden die \((\mu-1)\) ganzen Zahlen \(V_1(\mathsf{A})-\mathsf{A}\), \(V_2(\mathsf{A})-\mathsf{A}\), \(\cdots\), \(V_{\mu-1}(\mathsf{A})-\mathsf{A}\) und nennen \(\mathfrak{P}^{r}\) die höchste Potenz des Primideals, die in einer dieser \((\mu-1)\) Zahlen aufgeht, eine Festsetzung, die wir sogleich verwerten werden. Durchläuft \(\mathsf{B}\) ein System von \(N(\mathfrak{P})\mon{\mathfrak{P}}\) inkongruenten ganzen Zahlen und ebenso \(\mathsf{\Gamma}\) ein System von \(N(\mathfrak{P}^{\nu})\mon{\mathfrak{P}^{\nu}}\) inkongruenten ganzen Zahlen von \(\mathfrak{K}\), unter \(\nu\) irgend einen Exponenten verstanden, so sind die \(N(\mathfrak{P}^{\nu+1})\) Zahlen \((\mathsf{\Gamma}+\mathsf{A}^{\nu}\mathsf{B})\mon{\mathfrak{P}^{\nu+1}}\) durchweg inkongruent und liefern also ein Repräsentantensystem für die \(\mkern-8mu\mon{\mathfrak{P}^{\nu+1}}\) zu unterscheidenden Klassen ganzer Zahlen von \(\mathfrak{K}\). Soll nämlich:
\[\EqKey{or-eq-493-5}\mathsf{\Gamma}'+\mathsf{A}^{\nu}\mathsf{B}'\equiv\mathsf{\Gamma}+\mathsf{A}^{\nu}\mathsf{B} \pmod{\mathfrak{P}^{\nu+1}}\tag{5}\]
gelten, so folgt, da \(\mathsf{A}^{\nu}\) durch \(\mathfrak{P}^{\nu}\) teilbar ist, \(\mathsf{\Gamma}'\equiv\mathsf{\Gamma} \pmod{\mathfrak{P}^{\nu}}\) und also \(\mathsf{\Gamma}'=\mathsf{\Gamma}\). Dann folgt weiter aus \Go{or-eq-493-5}{(5)}:
\[\mathsf{A}^{\nu}\mathsf{B}'\equiv\mathsf{A}^{\nu}\mathsf{B},\quad \mathsf{A}^{\nu}(\mathsf{B}'-\mathsf{B})\equiv 0 \pmod{\mathfrak{P}^{\nu+1}}\]
und also, da \(\mathsf{A}^{\nu}\) nur durch \(\mathfrak{P}^{\nu}\), aber nicht durch \(\mathfrak{P}^{\nu+1}\) teilbar ist:
\[\mathsf{B}'-\mathsf{B}\equiv 0,\quad \mathsf{B}'\equiv\mathsf{B} \pmod{\mathfrak{P}},\]
mithin auch \(\mathsf{B}'=\mathsf{B}\). Soll \((\mathsf{\Gamma}+\mathsf{A}^{\nu}\mathsf{B})\) durch \(\mathfrak{P}^{\nu}\) teilbar sein, so ist hierzu notwendig und hinreichend, daß \(\mathsf{\Gamma}=0\) ist. Unter den \(N(\mathfrak{P}^{\nu+1})\mon{\mathfrak{P}^{\nu+1}}\) inkongruenten Zahlen sind also im ganzen \(N(\mathfrak{P})\) Zahlen durch \(\mathfrak{P}^{\nu}\) teilbar, nämlich die Zahlen \(\mathsf{A}^{\nu}\mathsf{B}\).

Es sei jetzt eine Transformation der Verzweigungsgruppe \(\mathfrak{G}_{\mu}\) in \(V\) vorgelegt. Dann ist \(\left(V(\mathsf{A})-\mathsf{A}\right)\) durch \(\mathfrak{P}^{2}\) teilbar, also \(\mkern-8mu\mon{\mathfrak{P}^{3}}\) mit einer Zahl \(\mathsf{A}^{2}\mathsf{B}\) kongruent:
\[V(\mathsf{A})\equiv\mathsf{A}+\mathsf{A}^{2}\mathsf{B} \pmod{\mathfrak{P}^{3}}\]
Da \(\mathfrak{P}^{3}\) durch \(V\) in sich transformiert wird, so folgt durch nochmalige Anwendung von \(V\):
\[\begin{gathered}V^{2}(\mathsf{A})\equiv V(\mathsf{A})+V(\mathsf{A})^{2}\cdot V(\mathsf{B})\\ \equiv\mathsf{A}+\mathsf{A}^{2}\mathsf{B}+(\mathsf{A}+\mathsf{A}^{2}\mathsf{B})^{2}(V(\mathsf{B})-\mathsf{B}+\mathsf{B}) \pmod{\mathfrak{P}^{3}}.\end{gathered}\]
Nun gilt weiter:
\[(\mathsf{A}+\mathsf{A}^{2}\mathsf{B})^{2}\equiv\mathsf{A}^{2} \pmod{\mathfrak{P}^{3}},\quad V(\mathsf{B})-\mathsf{B}\equiv 0 \pmod{\mathfrak{P}},\]
so daß wir, da \(\mathsf{A}^{2}\) durch \(\mathfrak{P}^{2}\) teilbar ist, finden:
\[V^{2}(\mathsf{A})\equiv\mathsf{A}+2\mathsf{A}^{2}\mathsf{B} \pmod{\mathfrak{P}^{3}}.\] \NFolio{FR3}{180}Durch Wiederholung derselben Überlegung ergibt sich:
\[V^{3}(\mathsf{A})\equiv\mathsf{A}+3\mathsf{A}^{2}\mathsf{B},\quad V^{4}(\mathsf{A})\equiv\mathsf{A}+4\mathsf{A}^{2}\mathsf{B},\quad \cdots \pmod{\mathfrak{P}^{3}},\]
sowie endlich, da \(p\) durch \(\mathfrak{P}\) teilbar ist:
\[V^{p}(\mathsf{A})\equiv\mathsf{A} \pmod{\mathfrak{P}^{3}}.\]

Wir setzen hiernach aufs neue an:
\[V^{p}(\mathsf{A})\equiv\mathsf{A}+\mathsf{A}^{3}\mathsf{B} \pmod{\mathfrak{P}^{4}},\]
wo \(\mathsf{B}\) wieder eine ganze Zahl aus \(\mathfrak{K}\) ist. Jetzt wird die Transformation \(V^{p}\) wiederholt ausgeübt und ergibt in entsprechender Rechnung:
\[V^{2p}(\mathsf{A})\equiv\mathsf{A}+2\mathsf{A}^{3}\mathsf{B},\quad V^{3p}(\mathsf{A})\equiv\mathsf{A}+3\mathsf{A}^{3}\mathsf{B},\quad \cdots \pmod{\mathfrak{P}^{4}},\]
sowie endlich:
\[V^{p^{2}}(\mathsf{A})\equiv\mathsf{A} \pmod{\mathfrak{P}^{4}}.\]
Hieran schließen sich, genau so zu beweisen, die Kongruenzen:
\[V^{p^{3}}(\mathsf{A})\equiv\mathsf{A} \pmod{\mathfrak{P}^{5}},\quad V^{p^{4}}(\mathsf{A})\equiv\mathsf{A} \pmod{\mathfrak{P}^{6}},\quad \cdots.\]
Wir gehen bis zur Kongruenz:
\[V^{p^{r}}(\mathsf{A})\equiv\mathsf{A} \pmod{\mathfrak{P}^{r+2}}.\tag{6}\]
Hieraus folgt bei der oben festgesetzten Bedeutung der\Sic{102} Exponenten \(r\), daß \(V^{p^{r}}\) die identische Transformation ist. Jede Transformation \(V\) der \(\mathfrak{G}_{\mu}\) hat demnach als Periode eine Potenz von \(p\). Nach dem ersten \Sp{Sylow}schen Satze (vgl. \GoV{I}{or-f-FR1-291}{I, 291}) ergibt sich, daß in der Ordnung \(\mu\) der Verzweigungsgruppe keine andere Primzahl wie \(p\) aufgehen kann. Wir notieren den Satz: \emph{Die Ordnung \(\mu\) der Verzweigungsgruppe \(\mathfrak{G}_{\mu}\) des Primideals \(\mathfrak{P}\) ist eine Potenz \(p^{m}\) der Primzahl \(p\); insgesamt findet man also für die Ordnungen \(\varkappa\), \(\lambda\), \(\mu\) unserer Gruppen \(\mathfrak{G}_{\varkappa}\), \(\mathfrak{G}_{\lambda}\) und \(\mathfrak{G}_{\mu}\):}
\[\varkappa=ghp^{m},\quad \lambda=hp^{m},\quad \mu=p^{m},\tag{7}\]
\emph{wo \(h\) ein Teiler von \((p^{g}-1)\) und \(g\) der Grad des Primideals \(\mathfrak{P}\) ist.}

\Head{\SecKey{1.5-s9}\HeadMark{1.5-h496}{§ 9. Weiteres über den Trägheitskörper und den Verzweigungskörper}§ 9. Weiteres über den Trägheitskörper und den Verzweigungskörper.}
Die \(\mu\) ganzen Zahlen \(V_0(\gamma)=\gamma\), \(V_1(\gamma)\), \(\cdots\), \(V_{\mu-1}(\gamma)\) werden bei Ausübung einer Transformation \(V\) der Verzweigungsgruppe \(\mathfrak{G}_{\mu}\) unter sich permutiert. Ihr Produkt und demnach auch die ganze Zahl:
\[\eta=\left(\prod_{i=0}^{\mu-1}V_i(\gamma)\right)^{p^{m(g-1)}}\tag{1}\]
ist demnach im Verzweigungskörper \(\mathfrak{k}_v\) enthalten. Da die Verzweigungsgruppe ein Teiler der Trägheitsgruppe ist, so gelten die Kongruenzen:
\[V_i(\gamma)\equiv\gamma \pmod{\mathfrak{P}},\quad i=0,1,2,\cdots,\mu-1,\]
aus denen:
\[\left.\begin{aligned}\prod_{i=0}^{\mu-1}V_i(\gamma)&\equiv\gamma^{\mu}=\gamma^{p^{m}}\\ \eta&\equiv(\gamma^{p^{m}})^{p^{m(g-1)}}\equiv\gamma^{p^{mg}}\equiv\gamma\end{aligned}\right\} \pmod{\mathfrak{P}}\tag{2}\]
hervorgeht.

\NFolio{FR3}{181}Ist \(T^{l}\) eine beliebige Potenz der \Go{or-f-FR3-178}{S. 178} mit \(T\) bezeichneten Transformation der \(\mathfrak{G}_{\lambda}\), so gehört auch die Zahl \(T^{l}(\eta)\) dem Verzweigungskörper an; denn man hat für jedes \(V\):
\[V\left(T^{l}(\eta)\right)=T^{l}\cdot\left(T^{-l}\cdot V\cdot T^{l}(\eta)\right)=T^{l}(\eta),\]
da \(\mathfrak{G}_{\mu}\) Normalteiler von \(\mathfrak{G}_{\lambda}\) ist und also \(T^{-l}\cdot V\cdot T^{l}\) der \(\mathfrak{G}_{\mu}\) angehört. Demnach gehört auch die Zahl:
\[\EqKey{or-eq-498-3}\eta+T(\eta)+T^{2}(\eta)+\cdots+T^{h-1}(\eta)\tag{3}\]
dem Körper \(\mathfrak{k}_v\) an. Da aber \(T^{h}\) der \(\mathfrak{G}_{\mu}\) angehört, so wird die Zahl \Go{or-eq-498-3}{(3)} auch durch \(T\), mithin durch alle Transformationen der Trägheitsgruppe in sich übergeführt. Verstehen wir unter \(h'\) eine ganze rationale der Kongruenz \(h\cdot h'\equiv 1 \pmod{p}\) genügende Zahl\Fn{Man beachte, daß \(h\) als Teiler von \((p^{g}-1)\) nicht durch \(p\) teilbar ist.}, so ist bewiesen, daß auch die Zahl:
\[\EqKey{or-eq-498-4}\gamma'=h'\left(\eta+T(\eta)+T^{2}(\eta)+\cdots+T^{h-1}(\eta)\right)\tag{4}\]
dem Trägheitskörper \(\mathfrak{k}_t\) angehört. Da:
\[T^{l}(\eta)\equiv T(\eta)\equiv\gamma \pmod{\mathfrak{P}}\]
gilt, so ergibt sich aus \Go{or-eq-498-4}{(4)} sofort weiter:
\[\gamma'\equiv h'\cdot h\cdot\gamma\equiv\gamma \pmod{\mathfrak{P}}.\tag{5}\]
Man kann demnach auch die in \(\mathfrak{k}_t\) enthaltene Zahl \(\gamma'\) als Primitivwurzel von \(\mathfrak{P}\) gebrauchen.

Mit \(\gamma'\) gehört auch jede Potenz von \(\gamma'\) dem Trägheitskörper an, außerdem natürlich die Zahl \(0\). Es folgt der Satz: \emph{Bereits im Trägheitskörper \(\mathfrak{k}_t\) finden sich \(p^{g}\mon{\mathfrak{P}}\) inkongruente ganze Zahlen, und also läßt sich jede ganze Zahl von \(\mathfrak{K}\mon{\mathfrak{P}}\) mit einer ganzen Zahl des Trägheitskörpers \(\mathfrak{k}_t\) kongruent setzen.}

Wir gehen zurück auf das in \Go{or-eq-483-2}{(2)}. \Go{or-f-FR3-176}{S. 176} eingeführte zu \(\mathfrak{P}\) gehörende Primideal:
\[\mathfrak{p}=\mathfrak{D}(\mathfrak{P},\mathfrak{k}_z)\tag{6}\]
des Körpers \(\mathfrak{k}_z\). Nach \Go{or-eq-487-7}{(7)}, \Go{or-f-FR3-177}{S. 177} ist \(\mathfrak{p}\) der Stamm des dem Körper \(\mathfrak{K}\) angehörenden Ideals:
\[[\mathfrak{p}]_{\mathfrak{K}}=\mathfrak{P}^{\lambda}\tag{7}\]
und also ist das dem Körper \(\mathfrak{k}_t\) angehörende Ideal des Stammes \(\mathfrak{p}\) durch
\[[\mathfrak{p}]_{\mathfrak{k}_t}=\mathfrak{D}(\mathfrak{P}^{\lambda},\mathfrak{k}_t)\tag{8}\]
gegeben. Andererseits hat man in:
\[\mathfrak{p}'=\mathfrak{D}(\mathfrak{P},\mathfrak{k}_t)\tag{9}\]
ein Primideal von \(\mathfrak{k}_t\), das offenbar ein Teiler von \([\mathfrak{p}]_{\mathfrak{k}_t}\) ist.

Wenn wir bei den Normen \(N\) durch einen oberen Index anzeigen, zu welchem Körper sie gehören sollen, so folgt zunächst aus dem eben bewiesenen Satze, daß:
\[\EqKey{or-eq-501-10}N^{(t)}(\mathfrak{p}')=p^{g}\tag{10}\] \NFolio{FR3}{182}ist; denn zwei \(\mkern-8mu\mon{\mathfrak{P}}\) kongruente (inkongruente) Zahlen von \(\mathfrak{k}_t\) sind eben auch \(\mkern-8mu\mon{\mathfrak{p}'}\) kongruent (inkongruent). Andererseits ist \(g\) der Relativgrad von \(\mathfrak{k}_t\) in bezug auf \(\mathfrak{k}_z\), und je \(g\) „relativ-konjugierte“ Zahlen von \(\mathfrak{k}_t\) werden aus einer durch die \Go{or-f-FR3-173}{S. 173} mit \(1\), \(Z\), \(Z^{2}\), \(\cdots\), \(Z^{g-1}\) bezeichneten Transformationen hergestellt. Diese Transformationen führen \(\mathfrak{P}\) und \(\mathfrak{k}_z\), also auch \(\mathfrak{p}\) in sich über, so daß:
\[N_{\mathfrak{k}_z}^{(t)}([\mathfrak{p}]_{\mathfrak{k}_t})=\mathfrak{p}^{g}\]
gilt und aus \Go{or-eq-447-18}{(18)}, \Go{or-f-FR3-162}{S. 162}:
\[N^{(t)}([\mathfrak{p}]_{\mathfrak{k}_t})=N^{(z)}\left(N_{\mathfrak{k}_z}^{(t)}([\mathfrak{p}]_{\mathfrak{k}_t})\right)=\left(N^{(z)}(\mathfrak{p})\right)^{g}\]
folgt. In \(\mathfrak{k}_z\) aber ist \(\mathfrak{p}\) ein Primideal ersten Grades, so daß man:
\[N^{(t)}([\mathfrak{p}]_{\mathfrak{k}_t})=p^{g}\tag{11}\]
hat. Der Vergleich mit \Go{or-eq-501-10}{(10)} zeigt, daß der Teiler \(\mathfrak{p}'\) von \([\mathfrak{p}]_{\mathfrak{k}_t}\) mit diesem Ideal selbst gleich ist. Damit steht folgender Satz fest: \emph{Das zum Stamm \(\mathfrak{p}\) gehörende Ideal \([\mathfrak{p}]_{\mathfrak{k}_t}\) ist mit dem Primideal \(\mathfrak{p}'\) gleich; es bleibt also \(\mathfrak{p}\) beim Fortgang zum Trägheitskörper ein Primideal, wird aber in diesem Körper ein solches vom Grade \(g\).} Während sich im Zerlegungskörper \(\mathfrak{k}_z\) die Primzahl \(p\) bereits insoweit zerlegte, daß sich das der höchsten in \(p\) aufgehenden Potenz \(\mathfrak{P}^{\lambda}\) von \(\mathfrak{P}\) entsprechende Ideal \(\mathfrak{p}\) als Primideal abspaltete, findet also beim Fortgang zum Trägheitskörper \(\mathfrak{k}_t\) noch keine weitere Spaltung von \(\mathfrak{p}\) bzw. \([\mathfrak{p}]_{\mathfrak{k}_t}\) statt. Der Sinn der Benennungen der Körper \(\mathfrak{k}_z\) und \(\mathfrak{k}_t\) wird dadurch verständlich.

Bei der Erklärung der Verzweigungsgruppe haben wir von einer speziellen Zahl \(\mathsf{A}\) Gebrauch gemacht, so daß die Abhängigkeit dieser Gruppe \(\mathfrak{G}_{\mu}\) von der Auswahl der Zahl \(\mathsf{A}\) von vornherein nicht ausgeschlossen scheint. Es ist jetzt möglich, die Erklärung der \(\mathfrak{G}_{\mu}\) von dieser Einseitigkeit frei zu machen. Es sei \(\mathsf{\Delta}\) eine beliebige ganze Zahl von \(\mathfrak{K}\), die \(\mkern-8mu\mon{\mathfrak{P}}\) mit der Zahl \(\delta\) des Trägheitskörpers kongruent sei. Dann ist \((\mathsf{\Delta}-\delta)\) durch \(\mathfrak{P}\) teilbar und also nach \Go{or-f-FR3-179}{S. 179} mit einem Produkt \(\mathsf{A}\mathsf{B}\) kongruent \(\mkern-8mu\mon{\mathfrak{P}^{2}}\), wo \(\mathsf{A}\) die daselbst so bezeichnete Zahl ist und \(\mathsf{B}\) eine geeignet gewählte ganze Zahl von \(\mathfrak{K}\) bedeutet. Aus:
\[\mathsf{\Delta}-\delta\equiv\mathsf{A}\mathsf{B} \pmod{\mathfrak{P}^{2}}\]
folgt für ein beliebiges \(V\), da \(\mathfrak{k}_t<\mathfrak{k}_v\) ist:
\[V(\mathsf{\Delta})-V(\delta)\equiv V(\mathsf{\Delta})-\delta\equiv V(\mathsf{A})\left(V(\mathsf{B})-\mathsf{B}+\mathsf{B}\right) \pmod{\mathfrak{P}^{2}};\]
denn \(V\) transformiert \(\mathfrak{P}^{2}\) in sich. Weiter ergibt sich, da \(V(\mathsf{A})\equiv\mathsf{A} \pmod{\mathfrak{P}^{2}}\) gilt und sowohl \(\mathsf{A}\) als \(\left(V(\mathsf{B})-\mathsf{B}\right)\) durch \(\mathfrak{P}\) teilbar sind:
\[\EqKey{or-eq-502-12}\begin{gathered}V(\mathsf{\Delta})-\delta\equiv\mathsf{A}\left(V(\mathsf{B})-\mathsf{B}\right)+\mathsf{A}\mathsf{B}\equiv\mathsf{A}\mathsf{B}\equiv\mathsf{\Delta}-\delta\\ V(\mathsf{\Delta})\equiv\mathsf{\Delta} \pmod{\mathfrak{P}^{2}},\end{gathered}\tag{12}\]
so daß jede Transformation der \(\mathfrak{G}_{\mu}\) jede ganze Zahl \(\mathsf{\Delta}\) von \(\mathfrak{K}\) in eine \(\mkern-8mu\mon{\mathfrak{P}^{2}}\) mit \(\mathsf{\Delta}\) kongruente Zahl überführt. Soll andererseits die Transformation \(S\) der \Sp{Galois}schen Gruppe \(\mathfrak{G}_n\) jede Zahl \(\mathsf{\Delta}\) in eine \(\mkern-8mu\mon{\mathfrak{P}^{2}}\) mit \(\mathsf{\Delta}\) kongruente Zahl überführen, so muß dasselbe \(\mkern-8mu\mon{\mathfrak{P}}\) gelten, so daß \(S\) der Trägheitsgruppe \(\mathfrak{G}_{\lambda}\) angehört. Da aber auch \(S(\mathsf{A})\equiv\mathsf{A} \pmod{\mathfrak{P}^{2}}\) \NFolio{FR3}{183}gelten soll, so ist \(S\) in der \(\mathfrak{G}_{\mu}\) enthalten. \emph{Die Verzweigungsgruppe \(\mathfrak{G}_{\mu}\) besteht aus allen und nur denjenigen Transformationen \(V\) der \(\mathfrak{G}_n\), die für jedes ganze \(\mathsf{\Delta}\) aus \(\mathfrak{K}\) die Kongruenz \Go{or-eq-502-12}{(12)} befriedigen}

Es ist nun auch leicht zu entscheiden, ob das von \(\mathfrak{p}'\) entstammende Ideal \([\mathfrak{p}']_v\Sic{103}\) in \(\mathfrak{k}_v\) zerlegbar ist. Da man:
\[[\mathfrak{p}']_{\mathfrak{K}}=\mathfrak{P}^{\lambda}\tag{13}\]
hat, so ist zu entscheiden, welches die niederste Potenz \(\mathfrak{P}^{\mu'}\) von \(\mathfrak{P}\) ist, die ein aus \(\mathfrak{k}_v\) stammendes Ideal darstellt. Wir haben dann, wenn der Durchschnitt von \(\mathfrak{P}\) und \(\mathfrak{k}_v\) als Primideal von \(\mathfrak{k}_v\) mit \(\mathfrak{p}_v\) bezeichnet wird:
\[\mathfrak{D}(\mathfrak{P},\mathfrak{k}_v)=\mathfrak{p}_v,\tag{14}\]
die nachfolgende Gleichung:
\[[\mathfrak{p}_v]_{\mathfrak{K}}=\mathfrak{P}^{\mu'},\quad \mu'\leqq\lambda.\tag{15}\]
Nun folgert man aus dem ersten Satze dieses Paragraphen wieder wie oben (vgl. \Go{or-eq-501-10}{(10)}):
\[\EqKey{or-eq-503-16}N^{(v)}(\mathfrak{p}_v)=p^{g}.\tag{16}\]
Der Körper \(\mathfrak{k}_v\) hat in bezug auf \(\mathfrak{k}_t\) den Relativgrad \(h\). Mithin gilt:
\[N_{\mathfrak{k}_t}^{(v)}([\mathfrak{p}']_{\mathfrak{k}_v})=\mathfrak{p}'^{h},\tag{17}\]
da \(\mathfrak{p}'\) nur mit sich selbst relativ konjugiert ist. Weiter findet man nach \Go{or-eq-447-18}{(18)} \Go{or-f-FR3-162}{S. 162} und der obigen Gleichung \Go{or-eq-501-10}{(10)}:
\[N^{(v)}([\mathfrak{p}']_{\mathfrak{k}_v})=N^{(t)}\left(N_{\mathfrak{k}_t}^{(v)}([\mathfrak{p}']_{\mathfrak{k}_v})\right)=N^{(t)}(\mathfrak{p}'^{h})=p^{gh}\]
Der Vergleich mit \Go{or-eq-503-16}{(16)} ergibt:
\[[\mathfrak{p}']_{\mathfrak{k}_v}=\mathfrak{p}_v^{h}\tag{18}\]
Also gilt der Satz: \emph{Das zum Stamme \(\mathfrak{p}'\) gehörende Ideal \([\mathfrak{p}']_{\mathfrak{k}_v}\) des Verzweigungskörpers \(\mathfrak{k}_v\) ist die \(h^{\text{te}}\) Potenz des Primideals \(\mathfrak{p}_v\). Es ist \(h\mu'=\lambda\) und also \(\mu'=\mu\), so daß das zum Stamme \(\mathfrak{p}_v\) gehörende Ideal \([\mathfrak{p}_v]_{\mathfrak{K}}\) nur noch die \(\mu^{\text{te}}\) Potenz des Primideals \(\mathfrak{P}\) ist:}
\[[\mathfrak{p}_v]_{\mathfrak{K}}=\mathfrak{P}^{\mu}.\tag{19}\]
Der Fortgang von \(\mathfrak{k}_t\) zu \(\mathfrak{k}_v\) spaltet demnach \(\mathfrak{p}'\) in \(h\) gleiche Primfaktoren von \(\mathfrak{k}_v\), woraus der Sinn der Benennung „Verzweigungskörper“ verständlich wird.

\Head{\SecKey{1.5-s10}\HeadMark{1.5-h504}{§ 10. Zerlegung der Verzweigungsgruppe des Primideals P}§ 10. Zerlegung der Verzweigungsgruppe des Primideals \(\mathfrak{P}\).}
Es ist möglich, daß alle Transformationen \(V\) der \(\mathfrak{G}_{\mu}\) auch noch für jede ganze Zahl \(\mathsf{\Delta}\) von \(\mathfrak{K}\) die Kongruenz \(V(\mathsf{\Delta})\equiv\mathsf{\Delta} \pmod{\mathfrak{P}^{3}}\) befriedigen. Wir nehmen an, daß entsprechende Kongruenzen sogar noch bis zum Modul \(\mathfrak{P}^{\nu}\) bestehen, daß indessen \(\mkern-8mu\mon{\mathfrak{P}^{\nu+1}}\) nicht mehr für jedes \(V\) und alle \(\mathsf{\Delta}\) die Kongruenz von \(V(\mathsf{\Delta})\) mit \(\mathsf{\Delta}\) zutrifft. Dann können wir nach \Go{or-f-FR3-179}{S. 179} für jede Transformation \(V_i\) der \(\mathfrak{G}_{\mu}\) eine Kongruenz:
\[\EqKey{or-eq-505-1}V_i(\mathsf{A})\equiv\mathsf{A}+\mathsf{A}^{\nu}\mathsf{B}_i \pmod{\mathfrak{P}^{\nu+1}},\quad i=0,1,2,\cdots,\mu-1\tag{1}\] \NFolio{FR3}{184}aufstellen, wo \(\mathsf{A}\) die in \Go{or-1.5-s8}{§ 8} eingeführte Zahl ist und \(\mathsf{B}_i\) einen bestimmten unter den \(N(\mathfrak{P})=p^{g}\) Resten \(\mkern-8mu\mon{\mathfrak{P}}\) darstellt. Da \(\nu>2\) ist, findet man dann leicht:
\[\EqKey{or-eq-505-2}V_k\cdot V_i(\mathsf{A})\equiv\mathsf{A}+\mathsf{A}^{\nu}(\mathsf{B}_i+\mathsf{B}_k) \pmod{\mathfrak{P}^{\nu+1}}.\tag{2}\]

Es mögen nun in den \(\mu\) Kongruenzen \Go{or-eq-505-1}{(1)} im ganzen \(r\) verschiedene Zahlen \(\mathsf{B}_i\) vorkommen, unter denen natürlich \(\mathsf{B}_0=0\) auftritt; dann ist jedenfalls \(r<p^{g}\Sic{104}\). Wir suchen uns \(r\) Transformationen aus, die gerade genau die \(r\) verschiedenen Zahlen \(\mathsf{B}\) liefern, und nennen sie \(V_0=1\), \(V_1\), \(V_2\), \(\cdots\), \(V_{r-1}\). Andererseits mögen im ganzen \(\mu'\) Transformationen \(V_i\), die wir \(V_0'=V_0=1\), \(V_1'\), \(V_2'\), \(\cdots\), \(V_{\mu'-1}'\) nennen, die Zahlen \(\mathsf{B}_i=0\) liefern. Diese \(\mu'\) Transformationen bilden dann zufolge \Go{or-eq-505-2}{(2)} einen Teiler \(\mathfrak{G}_{\mu'}\) von \(\mathfrak{G}_{\mu}\), der als „zweite Verzweigungsgruppe“ des Primideals benannt werden soll\Fn{Bei \Sp{Hilbert} „einmal überstrichene Verzweigungsgruppe“ genannt.}. Die Ordnung \(\mu'\) ist als Teiler von \(\mu\) wieder eine Potenz von \(p\):
\[\mu'=p^{m'}.\tag{3}\]

Aus \Go{or-eq-505-1}{(1)} und \Go{or-eq-505-2}{(2)} ergibt sich leicht:
\[\EqKey{or-eq-507-4}V_i^{-1}(\mathsf{A})\equiv\mathsf{A}-\mathsf{A}^{\nu}\mathsf{B}_i \pmod{\mathfrak{P}^{\nu+1}}.\tag{4}\]
Ist \(V_i\) insbesondere eine der \(r\) Transformationen \(V_0\), \(V_1\), \(\cdots\) \(V_{r-1}\), so sind in der Nebengruppe \(V_i\mathfrak{G}_{\mu'}\), die \(\mathfrak{G}_{\mu'}\) selbst eingeschlossen, genau alle diejenigen Transformationen der \(\mathfrak{G}_{\mu}\) zusammengefaßt, die in \Go{or-eq-505-1}{(1)} die Zahl \(\mathsf{B}_i\) liefern, wie aus \Go{or-eq-505-2}{(2)} und \Go{or-eq-507-4}{(4)} ohne Mühe gefolgert wird. Somit gilt für den Index \(r\) des Teilers \(\mathfrak{G}_{\mu'}\) von \(\mathfrak{G}_{\mu}\):
\[r\mu'=rp^{m'}=\mu=p^{m},\quad r=p^{m-m'}.\tag{5}\]
Endlich folgt, wenn \(V\) und \(V'\) beliebige Transformationen von \(\mathfrak{G}_{\mu}\) und \(\mathfrak{G}_{\mu'}\) sind, aus \Go{or-eq-505-2}{(2)} und \Go{or-eq-507-4}{(4)}:
\[V^{-1}\cdot V'\cdot V(\mathsf{A})\equiv\mathsf{A} \pmod{\mathfrak{P}^{\nu+1}}.\]
Wir notieren als Ergebnis: \emph{Die zweite Verzweigungsgruppe \(\mathfrak{G}_{\mu'}\) ist ein invarianter Teiler der „ersten“ Verzweigungsgruppe \(\mathfrak{G}_{\mu}\) von der Ordnung \(\mu'=p^{m'}\) und also vom Index \(p^{m-m'}\); dabei gilt:}
\[m-m'\leqq g.\tag{6}\]

Irgend eine ganze Zahl \(\mathsf{\Delta}\) von \(\mathfrak{K}\) ist nach \Go{or-f-FR3-181}{S. 181} \(\mkern-8mu\mon{\mathfrak{P}}\) einer ganzen Zahl \(\delta_0\) des Trägheitskörpers \(\mathfrak{k}_t\) kongruent. Man kann somit nach \Go{or-f-FR3-179}{S. 179}:
\[\mathsf{\Delta}\equiv\delta_0+\mathsf{A}\mathsf{\Delta}_1 \pmod{\mathfrak{P}^{2}}\]
setzen, wo \(\mathsf{\Delta}_1\) wieder eine ganze Zahl von \(\mathfrak{K}\) ist. Ist \(\mathsf{\Delta}_1\mon{\mathfrak{P}}\) mit der Zahl \(\delta_1\) aus \(\mathfrak{k}_t\) kongruent, so folgt weiter:
\[\mathsf{\Delta}\equiv\delta_0+\delta_1\mathsf{\Delta}\Sic{105} \pmod{\mathfrak{P}^{2}}.\]
Dann aber können wir erneut nach \Go{or-f-FR3-179}{S. 179} ansetzen:
\[\mathsf{\Delta}\equiv\delta_0+\delta_1\mathsf{A}+\mathsf{A}^{2}\mathsf{\Delta}_2 \pmod{\mathfrak{P}^{3}}.\]
In gleicher Weise fortfahrend gelangen wir für jede ganze Zahl \(\mathsf{\Delta}\) aus \(\mathfrak{K}\) zu einer Kongruenz:
\[\mathsf{\Delta}\equiv\delta_0+\delta_1\mathsf{A}+\delta_2\mathsf{A}^{2}+\cdots+\delta_{\nu}\mathsf{A}^{\nu} \pmod{\mathfrak{P}^{\nu+1}},\tag{7}\] \NFolio{FR3}{185}wo die \(\delta_0\), \(\delta_1\), \(\cdots\), \(\delta_{\nu}\) ganze Zahlen des Trägheitskörpers \(\mathfrak{k}_t\) sind. Bezeichnen wir mit \(\mathfrak{k}_{v'}\) den „zweiten Verzweigungskörper“ des Primideals \(\mathfrak{P}\), d. h. den zum Gruppenteiler \(\mathfrak{G}_{\mu'}\) gehörenden Körperteiler, so ist natürlich \(\mathfrak{k}_t<\mathfrak{k}_{v'}\), so daß jede Zahl \(\delta\) durch die Transformationen \(V'\) von \(\mathfrak{G}_{\mu'}\) in sich übergeführt wird. Da dasselbe von \(\mathsf{A}\) gilt, so folgt für irgend ein ganzes \(\mathsf{\Delta}\) aus \(\mathfrak{K}\) und jedes \(V'\) der \(\mathfrak{G}_{\mu'}\):
\[\EqKey{or-eq-508-8}V'(\mathsf{\Delta})\equiv\mathsf{\Delta} \pmod{\mathfrak{P}^{\nu+1}}.\tag{8}\]
Da \(S(\mathsf{A})\) nur dann \(\mkern-8mu\mon{\mathfrak{P}^{\nu+1}}\) mit \(\mathsf{A}\) kongruent ist, wenn \(S\) in \(\mathfrak{G}_{\mu'}\) enthalten ist, so ergibt sich: \emph{Man kann die zweite Verzweigungsgruppe des Primideals \(\mathfrak{P}\) auch als den Inbegriff aller Transformationen \(V'\) der \(\mathfrak{G}_n\) erklären, die für jedes ganze \(\mathsf{\Delta}\) von \(\mathfrak{K}\) die Kongruenz} \Go{or-eq-508-8}{(8)} \emph{erfüllen.}

Hieran schließt sich die Übertragung der am Schlusse von \Go{or-1.5-s9}{§ 9} durchgeführten Überlegung. Es sei \(\mathfrak{P}^{\overline{\mu}}\) die niederste Potenz von \(\mathfrak{P}\), die ein aus \(\mathfrak{k}_{v'}\) stammendes Ideal von \(\mathfrak{K}\) ist. Dann gilt für das Primideal:
\[\mathfrak{p}_{v'}=\mathfrak{D}(\mathfrak{P},\mathfrak{k}_{v'})\tag{9}\]
des zweiten Verzweigungskörpers \(\mathfrak{k}_{v'}\) die Gleichung:
\[[\mathfrak{p}_{v'}]_{\mathfrak{K}}=\mathfrak{P}^{\overline{\mu}},\quad \overline{\mu}\leqq\mu.\tag{10}\]
Der zweite Satz von \Go{or-1.5-s9}{§ 9} liefert wieder:
\[\EqKey{or-eq-509-11}N^{(v')}(\mathfrak{p}_{v'})=p^{g}.\tag{11}\]
Der zweite Verzweigungskörper \(\mathfrak{k}_{v'}\) hat in bezug auf den ersten \(\mathfrak{k}_v\) den Grad \(r=p^{m-m'}\); also gilt:
\[N_{\mathfrak{k}_v}^{(v')}([\mathfrak{p}_v]_{\mathfrak{k}_{v'}})=\mathfrak{p}_v^{r},\]
da \(\mathfrak{p}_v\) nur mit sich selbst relativ-konjugiert ist. Weiter findet man wie oben:
\[N^{(v')}([\mathfrak{p}_v]_{\mathfrak{k}_{v'}})=N^{(v)}(\mathfrak{p}_v^{r})=p^{rg}.\]
Der Vergleich mit \Go{or-eq-509-11}{(11)} liefert jetzt:
\[[\mathfrak{p}_v]_{\mathfrak{k}_{v'}}=\mathfrak{p}_{v'}^{r},\tag{12}\]
sowie weiter:
\[\overline{\mu}=\mu',\quad [\mathfrak{p}_{v'}]_{\mathfrak{K}}=\mathfrak{P}^{\mu'}.\tag{13}\]
Es besteht der Satz: \emph{Beim Fortgang zum zweiten Verzweigungskörper \(\mathfrak{k}_{v'}\) spaltet sich \(\mathfrak{p}_v\) in \(r=p^{m-m'}\) gleiche Primidealfaktoren \(\mathfrak{p}_{v'}\), und es ist \(\mathfrak{p}_{v'}\) in \(\mathfrak{k}_{v'}\) der Stamm des aus dem zweiten Verzweigungskörper \(\mathfrak{k}_{v'}\) stammenden Ideals \(\mathfrak{P}^{\mu'}\) von \(\mathfrak{K}\).}

Die vorstehende Betrachtung ist so angelegt, daß man die Fortsetzung sofort überblickt. Wir nehmen an, daß für jedes \(V'\) und alle ganzen \(\mathsf{\Delta}\) von \(\mathfrak{K}\) die Kongruenzen:
\[V'(\mathsf{\Delta})\equiv\mathsf{\Delta} \pmod{\mathfrak{P}^{\nu'}},\quad \nu'>\nu\]
gelten, daß sie aber nicht mehr alle für den Exponenten \((\nu'+1)\) zutreffen. Man erklärt dann eine „dritte Verzweigungsgruppe“ \(\mathfrak{G}_{\mu''}\) und einen „dritten Verzweigungskörper“ \(\mathfrak{k}_{v''}\) entsprechend wie eben \(\mathfrak{G}_{\mu'}\) und \(\mathfrak{k}_{v'}\) und fährt in derselben Weise fort, bis man zu der nur aus der identischen \NFolio{FR3}{186}Transformation 1 bestehenden Verzweigungsgruppe \(\mathfrak{G}_1\) gelangt. In jedem weiteren Verzweigungskörper findet dann eine neue Spaltung des im vorigen Körper erreichten Primideals in eine Primidealpotenz des neuen Körpers statt, und man gelangt am Ende zum Primideal \(\mathfrak{P}\) selbst. Die schrittweise vollzogene Abspaltung von Primidealfaktoren der rationalen Primzahl \(p\) bis zum letzten Faktor \(\mathfrak{P}\) ist damit vollständig dargelegt.

Ist \(p\) zwar Diskriminantenteiler, also \(\lambda>1\), ist jedoch der Körpergrad \(n\) und damit die Gruppenordnung von \(\mathfrak{G}_n\) nicht durch \(p\) teilbar, so ist zwar noch nicht die Trägheitsgruppe, aber bereits die erste Verzweigungsgruppe die \(\mathfrak{G}_1\) und damit schon \(\mathfrak{k}_v=\mathfrak{K}\) sowie \(\mathfrak{p}_v=\mathfrak{P}\). Ist darüber hinaus auch noch \((p^{g}-1)\) teilerfremd gegen \(n\), so ist sicher schon \(\lambda=1\), also die Trägheitsgruppe die \(\mathfrak{G}_1\) und der Trägheitskörper \(\mathfrak{k}_t=\mathfrak{K}\). Das Primideal \(\mathfrak{P}\) des Grades \(g\) stammt dann aus dem Verzweigungskörper\Sic{106} \(\mathfrak{k}_z\) und hat hier als Stamm das Primideal \(\mathfrak{p}\) des Grades 1. Es bleibt \(\mathfrak{p}\) beim Fortgang zum Körper \(\mathfrak{K}\) Primideal, wird aber in \(\mathfrak{K}\) ein solches vom Grade \(g\).

Für die Behandlung des Körpers \(\mathfrak{K}\) im Sinne der \Sp{Galois}schen Theorie ergeben sich aus den vorstehenden Darlegungen bemerkenswerte Folgerungen (vgl. insbesondere die Entwicklungen in \GoV{I}{or-f-FR1-411}{I, 411} ff.). In der Reihe \(\mathfrak{G}_{\varkappa}\), \(\mathfrak{G}_{\lambda}\), \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\mu'}\), \(\cdots\), \(\mathfrak{G}_1\) ist jede Gruppe ein Normalteiler der voraufgehenden, und die Komplemente oder Quotientengruppen \(\mathfrak{G}_{\varkappa}/\mathfrak{G}_{\lambda}\), \(\mathfrak{G}_{\lambda}/\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\mu}/\mathfrak{G}_{\mu'}\), \(\cdots\) sind durchweg kommutativ. Hat man also den Körper \(\mathfrak{k}_z\) zum rationalen Körper adjungiert, so erfordert der Übergang zu den weiteren Körpern \(\mathfrak{k}_t\), \(\mathfrak{k}_v\), \(\mathfrak{k}_{v'}\), \(\cdots\), \(\mathfrak{K}\) jedesmal die Lösung einer \Sp{Abel}schen, mithin metazyklischen und also durch Wurzelziehungen lösbaren Gleichung. Durch solche Prozesse erreicht man also vom Körper \(\mathfrak{k}_z\) aus schließlich auch den Körper \(\mathfrak{K}\) selbst.

\Head{\SecKey{1.5-s11}\HeadMark{1.5-h513}{§ 11. Primideale in einem Teiler des Galoisschen Körpers K}§ 11. Primideale in einem Teiler des Galoisschen Körpers \(\mathfrak{K}\).}
Ist die Primidealzerlegung der rationalen Primzahl \(p\) im \Sp{Galois}schen Körper \(\mathfrak{K}\)\Fn{Der Index der Zerlegungsgruppe \(\mathfrak{G}_{\varkappa}\) ist mit \(l\) an Stelle der oben (\Go{or-f-FR3-171}{S. 171}) benutzten Schreibweise \(m\) bezeichnet, da \(m\) jetzt in anderer Bedeutung gebraucht wird.}:
\[\EqKey{or-eq-514-1}[p]_{\mathfrak{K}}=(\mathfrak{P}^{(1)}\cdot\mathfrak{P}^{(2)}\cdots\mathfrak{P}^{(l)})^{\lambda}\tag{1}\]
bekannt, so kann man nach \Sp{Dedekind}\Fn{Vgl. die Note „Zur Theorie der Ideale“, Gött. Nachr. von 1894, S. 272.} die Zerlegung von \(p\) in jedem beliebigen Teiler \(\mathfrak{k}\) von \(\mathfrak{K}\) durch gruppentheoretische Betrachtungen feststellen. Für die gesuchte Zerlegung von \(p\) in \(\mathfrak{k}\) benutzen wir die Bezeichnung:
\[[p]_{\mathfrak{k}}=\mathfrak{p}_1^{a_1}\cdot\mathfrak{p}_2^{a_2}\cdots\mathfrak{p}_{\tau}^{a_{\tau}},\tag{2}\]
aus der sich weiter:
\[[p]_{\mathfrak{K}}=[\mathfrak{p}_1]_{\mathfrak{K}}^{a_1}\cdot[\mathfrak{p}_2]_{\mathfrak{K}}^{a_2}\cdots[\mathfrak{p}_{\tau}]_{\mathfrak{K}}^{a_{\tau}}\tag{3}\] \NFolio{FR3}{187}ergibt. Es mögen nun \(\varrho_1\) unter den in \Go{or-eq-514-1}{(1)} rechts stehenden Primidealen \(\mathfrak{P}\), die wir insbesondere \(\mathfrak{P}_{11}\), \(\mathfrak{P}_{12}\), \(\cdots\), \(\mathfrak{P}_{1,\varrho_1}\) nennen, in \(\mathfrak{p}_1\) aufgehen, weiter die \(\varrho_2\) Primideale \(\mathfrak{P}_{21}\), \(\mathfrak{P}_{22}\), \(\cdots\), \(\mathfrak{P}_{2,\varrho_2}\) in \(\mathfrak{p}_2\) usw. Dann ist anzusetzen:
\[\EqKey{or-eq-514-4}[\mathfrak{p}_i]_{\mathfrak{K}}=(\mathfrak{P}_{i1}\cdot\mathfrak{P}_{i2}\cdots\mathfrak{P}_{i,\varrho_i})^{\lambda_i},\quad a_i\cdot\lambda_i=\lambda,\quad i=1,2,\cdots,\tau,\tag{4}\]
und man hat:
\[\EqKey{or-eq-514-5}\varrho_1+\varrho_2+\cdots+\varrho_{\tau}=l.\tag{5}\]

Es sei nun \(\mathfrak{G}_{\nu}\) der zu \(\mathfrak{k}\) gehörende Gruppenteiler. Wir führen eine Zerlegung der Gesamtgruppe \(\mathfrak{G}_n\) in bezug auf das Gruppenpaar \(\mathfrak{G}_{\varkappa}\), \(\mathfrak{G}_{\nu}\) durch\Fn{Die folgende Betrachtung kann entsprechend für irgend ein Teilerpaar von \(\mathfrak{G}_n\) (an Stelle der \(\mathfrak{G}_{\varkappa}\), \(\mathfrak{G}_{\nu}\)) durchgeführt werden.}. Ist \(S\) eine beliebige Transformation der \(\mathfrak{G}_n\), so bilde man die \(\varkappa\cdot\nu\) Transformationen:
\[\EqKey{or-eq-515-6}U_k\cdot S\cdot Z_i,\quad i=0,1,\cdots,\varkappa-1,\quad k=0,1,\cdots,\nu-1\tag{6}\]
für alle Transformationspaare \(Z_i\), \(U_k\) aus \(\mathfrak{G}_{\varkappa}\) bzw. \(\mathfrak{G}_{\nu}\). Es soll festgestellt werden, wie viele verschiedene Transformationen im Ansatze \Go{or-eq-515-6}{(6)} vorkommen. Soll aber:
\[\EqKey{or-eq-515-7}U'\cdot S\cdot Z'=U\cdot S\cdot Z\tag{7}\]
gelten, so folgt:
\[S\cdot(Z\cdot Z'^{-1})\cdot S^{-1}=U^{-1}\cdot U'=W.\tag{8}\]
Die damit gewonnene Transformation \(W\) gehört, wie man sieht, dem Durchschnitt:
\[\EqKey{or-eq-515-9}\mathfrak{G}_{\sigma}=\mathfrak{D}(S\cdot\mathfrak{G}_{\varkappa}\cdot S^{-1},\mathfrak{G}_{\nu})\tag{9}\]
der beiden Gruppen \(S\cdot\mathfrak{G}_{\varkappa}\cdot S^{-1}\) und \(\mathfrak{G}_{\nu}\) an. Stellen wir andererseits mittels der \(\sigma\) Transformationen \(W\) dieses Durchschnitts \(\mathfrak{G}_{\sigma}\) aus einem Paare \(U\), \(Z\) die \(\sigma\) Paare:
\[U'=U\cdot W,\quad Z'=S^{-1}\cdot W^{-1}\cdot S\cdot Z\tag{10}\]
her, so gilt auch umgekehrt stets die Gleichung \Go{or-eq-515-7}{(7)}. Die \(\varkappa\cdot\nu\) Transformationen \Go{or-eq-515-6}{(6)} sind demnach zu je \(\sigma\) einander gleich und stellen im ganzen \(\frac{\varkappa\cdot\nu}{\sigma}\) verschiedene Transformationen dar. Ist die Zerlegung der Gruppe \(\mathfrak{G}_{\nu}\) in bezug auf die \(\mathfrak{G}_{\sigma}\) gegeben durch:
\[\mathfrak{G}_{\nu}=\mathfrak{G}_{\sigma}+U_1\cdot\mathfrak{G}_{\sigma}+U_2\cdot\mathfrak{G}_{\sigma}+\cdots+U_{\varrho-1}\cdot\mathfrak{G}_{\sigma},\tag{11}\]
unter \(\varrho=\frac{\nu}{\sigma}\) den Index des Teilers \(\mathfrak{G}_{\sigma}\) von \(\mathfrak{G}_{\nu}\) verstanden, so sind die \(\varkappa\cdot\varrho\) verschiedenen Transformationen \Go{or-eq-515-6}{(6)} darstellbar durch:
\[U_k\cdot S\cdot Z_i,\quad k=0,1,2,\cdots,\varrho-1,\quad i=0,1,2,\cdots,\varkappa-1.\tag{12}\]
Der Komplex dieser \(\varkappa\cdot\varrho\) Transformationen möge durch das Symbol \(\mathfrak{G}_{\nu}\cdot S\cdot\mathfrak{G}_{\varkappa}\) bezeichnet werden.

Man bilde nun die zu zwei Transformationen \(S\) und \(S'\) gehörenden Komplexe \(\mathfrak{G}_{\nu}\cdot S\cdot\mathfrak{G}_{\varkappa}\) und \(\mathfrak{G}_{\nu}\cdot S'\cdot\mathfrak{G}_{\varkappa}\) und zeigt ohne Mühe, daß sie entweder \NFolio{FR3}{188}keine Transformation gemein haben oder gänzlich zusammenfallen. Durch eine Überlegung, wie sie bei der Zerlegung einer Gruppe in Nebengruppen bezüglich eines Teilers ausgeübt wurde, gelangt man leicht zu einer Zerlegung der Gesamtgruppe \(\mathfrak{G}_n\) bezüglich des Teilerpaares \(\mathfrak{G}_{\nu}\), \(\mathfrak{G}_{\varkappa}\) in \(\tau\) Komplexe:
\[\EqKey{or-eq-516-13}\mathfrak{G}_n=\mathfrak{G}_{\nu}\cdot S_1\cdot\mathfrak{G}_{\varkappa}+\mathfrak{G}_{\nu}\cdot S_2\cdot\mathfrak{G}_{\varkappa}+\cdots+\mathfrak{G}_{\nu}\cdot S_{\tau}\cdot\mathfrak{G}_{\varkappa},\tag{13}\]
die einzeln aus \(\varkappa\varrho_1\), \(\varkappa\varrho_2\), \(\cdots\), \(\varkappa\varrho_{\tau}\) Transformationen bestehen\Fn{Die hier eingeführten Zahlen \(\varrho_1\), \(\varrho_2\), \(\cdots\), \(\varrho_{\tau}\) werden sich mit den in \Go{or-eq-514-4}{(4)} und \Go{or-eq-514-5}{(5)} eingeführten \(\varrho\) als gleich erweisen.}. Dabei sind \(S_1\), \(S_2\), \(\cdots\), \(S_{\tau}\) geeignet gewählte \(\tau\) Transformationen der \(\mathfrak{G}_n\)\Fn{Man darf \(S_1\) mit der identischen Transformation gleichnehmen.}; der Durchschnitt:
\[\mathfrak{G}_{\sigma_i}=\mathfrak{D}(S_i\cdot\mathfrak{G}_{\varkappa}\cdot S_i^{-1},\mathfrak{G}_{\nu})\tag{14}\]
habe die Ordnung \(\sigma_i\) und als Teiler der \(\mathfrak{G}_{\nu}\) den Index \(\varrho_i=\frac{\nu}{\sigma_i}\). Man hat dann:
\[n=\varkappa(\varrho_1+\varrho_2+\cdots+\varrho_{\tau})=\varkappa\cdot l.\tag{15}\]

Wir nehmen nun \(\mathfrak{P}=\mathfrak{P}^{(1)}\) und verstehen unter \(\mathfrak{G}_{\varkappa}\) die Verzweigungsgruppe\Sic{107} von \(\mathfrak{P}\). Ein beliebiges mit \(\mathfrak{P}\) in \(\mathfrak{K}\) konjugiertes Ideal ist \(S(\mathfrak{P})\). In bezug auf \(\mathfrak{k}\) hat \(\mathfrak{K}\) den Grad \(\nu\), und die \(\nu\) mit \(S(\mathfrak{P})\) relativ-konjugierten Ideale sind \(U\cdot S(\mathfrak{P})\), wo \(U\) die \(\mathfrak{G}_{\nu}\) durchläuft. Sollen zwei dieser \(\nu\) Ideale \(U\left(S(\mathfrak{P})\right)\) und \(U'\left(S(\mathfrak{P})\right)\) einander gleich sein:
\[\EqKey{or-eq-517-16}U\left(S(\mathfrak{P})\right)=U'\left(S(\mathfrak{P})\right),\tag{16}\]
so folgt:
\[\mathfrak{P}=S^{-1}\cdot U^{-1}\cdot U'\cdot S(\mathfrak{P}),\]
so daß die rechts stehende Transformation als ein \(Z\) der \(\mathfrak{G}_{\varkappa}\) angehört. Es folgt offenbar:
\[\EqKey{or-eq-517-17}U'=U\cdot(S\cdot Z\cdot S^{-1})=U\cdot W,\tag{17}\]
wo \(W\) im Durchschnitt \Go{or-eq-515-9}{(9)} enthalten ist. Umgekehrt folgt auch stets die Gleichung \Go{or-eq-517-16}{(16)}, falls \(U\) und \(U'\) mittels einer der \(\sigma\) Transformationen \(W\) durch die Gleichung \Go{or-eq-517-17}{(17)} verbunden sind. Wir erhalten den folgenden Satz: \emph{Die Zerlegung der Gesamtgruppe \(\mathfrak{G}_n\) in die \(\tau\) Komplexe} \Go{or-eq-516-13}{(13)} \emph{gibt uns Aufschluß darüber, wie sich die \(n\) konjugierten Ideale \(S(\mathfrak{P})\) in Systeme bezüglich \(\mathfrak{k}\) relativ-konjugierter Ideale zusammenordnen; wir haben \(\tau\) solche Systeme zu \(\varrho_1\), \(\varrho_2\), \(\cdots\), \(\varrho_{\tau}\) voneinander verschiedener Ideale, für die wir die schon vorbereiteten Bezeichnungen:}
\[\EqKey{or-eq-517-18}\mathfrak{P}_{i1},\mathfrak{P}_{i2},\cdots,\mathfrak{P}_{i,\varrho_i},\quad i=1,2,\cdots,\tau\tag{18}\]
\emph{wieder aufnehmen.} Damit sind alle \(l=\varrho_1+\varrho_2+\cdots+\varrho_{\tau}\) verschiedenen, anfänglich durch \(\mathfrak{P}^{(1)}\), \(\mathfrak{P}^{(2)}\), \(\cdots\), \(\mathfrak{P}^{(l)}\) bezeichneten Ideale erschöpft. Zum Beweise beachte man nur, daß nach \Go{or-f-FR3-161}{S. 161} ff. das Produkt der \(\nu\) mit \(\mathfrak{P}_{i1}\) relativ-konjugierten Ideale ein aus \(\mathfrak{k}\) stammendes Ideal ist, dessen Stamm \NFolio{FR3}{189}die Partialnorm \(N_{\mathfrak{k}}(\mathfrak{P}_{i1})\) von \(\mathfrak{P}_{i1}\), \(\mathfrak{P}_{i2}\), \(\cdots\) in bezug auf \(\mathfrak{k}\) und damit die Potenz \(\mathfrak{p}_i^{g_i}\) desjenigen Primideals \(\mathfrak{p}_i\) von \(\mathfrak{k}\) ist, in dem die Ideale \Go{or-eq-517-18}{(18)} aufgehen [vgl. auch \Go{or-eq-452-6}{(6)} \Go{or-f-FR3-164}{S. 164}]. Man hat also:
\[[\mathfrak{p}_i^{g_i}]_{\mathfrak{K}}=(\mathfrak{P}_{i1}\cdot\mathfrak{P}_{i2}\cdots\mathfrak{P}_{i,\varrho_i})^{\sigma_i},\quad i=1,2,\cdots,\tau,\tag{19}\]
unter \(g_i\) den Relativgrad der Primideale \Go{or-eq-517-18}{(18)} in bezug auf \(\mathfrak{k}\) verstanden. Der Vergleich mit \Go{or-eq-514-4}{(4)} lehrt, daß die letzthin bei der gruppentheoretischen Betrachtung eingeführten Zahlen \(\varrho_1\), \(\varrho_2\), \(\cdots\), \(\varrho_{\tau}\) tatsächlich mit den in \Go{or-eq-514-4}{(4)} vorliegenden \(\varrho\) gleich sind, und wir finden weiter für die Exponenten \(\lambda_i\) in \Go{or-eq-514-4}{(4)} die Gleichungen\Fn{Wie \Sp{Dedekind} a. a. O. feststellt, ist \(\lambda_i\) die Ordnung des Durchschnittes \(\mathfrak{G}_{\lambda_i}=\mathfrak{D}(S_i\cdot\mathfrak{G}_{\lambda}\cdot S_i^{-1},\mathfrak{G}_{\nu})\), unter \(\mathfrak{G}_{\lambda}\) die Trägheitsgruppe von \(\mathfrak{P}\) verstanden.}:
\[g_i\cdot\lambda_i=\sigma_i.\tag{20}\]
Ist \(g_i'\) der Grad des Primideals \(\mathfrak{p}_i\) von \(\mathfrak{k}\), so hat man:
\[\mathsf{N}(\mathfrak{p}_i)=p^{g_i'},\quad N_{\mathfrak{k}}(\mathfrak{P}_{i1})=\mathfrak{p}_i^{g_i}.\tag{21}\]
Aus \Go{or-eq-447-18}{(18)} \Go{or-f-FR3-162}{S. 162} folgt dann:
\[p^{g}=N(\mathfrak{P}_{i1})=\mathsf{N}\left(N_{\mathfrak{k}}(\mathfrak{P}_{i1})\right)=\mathsf{N}(\mathfrak{p}_i^{g_i})=p^{g_i\cdot g_i'},\]
woraus sich ergibt:
\[g_i\cdot g_i'=g,\quad i=1,2,\cdots,\tau\text{\FnM{or6}}.\tag{22}\]\par\nobreak \FnT{or6}{Ausführungen über die Differenten und die Diskriminanten der Teiler eines \Sp{Galois}schen Körpers gibt \Sp{Hilbert} in § 46 seines Berichtes über die Theorie der algebraischen Zahlkörper. Man vgl. Bd. 4 des Jahresberichtes der Deutschen Mathem. Vereinigung, S. 259 ff.}

\selectlanguage{german}\frenchspacing
\clearpage\VolumeStart{2.1}{Zweiter Abschnitt. Ausführungen über besondere Zahlkörper}
\UnitStart{2.1}{PART TWO, CHAPTER 1}{2.1. Kreiskörper}
\Source{Braunschweig: Vieweg, 1928, pp.~190--231}
\PaperTitle{\NFolio{FR3}{190}Erstes Kapitel.\NL Kreiskörper.}
\Head{\SecKey{2.1-s1}\HeadMark{2.1-h518}{§ 1. Kreiskörper der Einheitswurzeln von Primzahlgrad q}§ 1. Kreiskörper der Einheitswurzeln von Primzahlgrad \(q\).}
Die klassischen Beispiele, die man von jeher zur Erläuterung der allgemeinen Körpertheorie benutzt hat, sind die quadratischen Körper und die Kreiskörper. Wir beginnen mit den letzteren und haben auf die vorbereitenden Entwicklungen in \GoV{I}{or-f-FR1-399}{I, 399} bis 410 zurückzugehen. Unter dem „Kreiskörper der Einheitswurzeln \(m^{\text{ten}}\) Grades“ verstehen wir nach \GoV{I}{or-f-FR1-401}{I, 401} denjenigen \Sp{Galois}schen Körper \(\mathfrak{K}\) des Grades \(n=\varphi(m)\), der durch Adjunktion der \(\varphi(m)\) primitiven \(m^{\text{ten}}\) Einheitswurzeln zum rationalen Körper \(\mathfrak{R}\) entsteht. Da jede dieser \(\varphi(m)\) Einheitswurzeln sich als Potenz jeder anderen darstellen läßt, so genügt auch bereits die Adjunktion einer unter ihnen. z. B. der Einheitswurzel:
\[\EqKey{or-eq-519-1}\varepsilon=e^{\frac{2i\pi}{m}}.\tag{1}\]
Die Zahl \(\varepsilon\) ist Wurzel der irreduzibelen Kreisteilungsgleichung vom Grade \(\varphi(m)\), sie ist eine ganze Zahl und sogar eine „Einheit“ des Kreiskörpers \(\mathfrak{K}=(\mathfrak{R},\varepsilon)\).

Es sei nun zunächst \(m=q\) eine ungerade Primzahl. Die irreduzibele Kreisteilungsgleichung hat dann den Grad \(n=q-1\) und die Gestalt:
\[\EqKey{or-eq-520-2}f(x)=x^{q-1}+x^{q-2}+\cdots+x+1=0.\tag{2}\]
Ihre Lösungen sind \(\varepsilon\), \(\varepsilon^{2}\), \(\cdots\), \(\varepsilon^{q-1}\), und wir folgern aus der Linearfaktorenzerlegung von \(f(x)\):
\[x^{q-1}+x^{q-2}+\cdots+x+1=(x-\varepsilon)(x-\varepsilon^{2})\cdots(x-\varepsilon^{q-1})\]
für \(x=1\) die folgende Zerlegung der Primzahl \(q\) im Körper:
\[\EqKey{or-eq-520-3}q=(1-\varepsilon)(1-\varepsilon^{2})(1-\varepsilon^{3})\cdots(1-\varepsilon^{q-1})\tag{3}\]
in \((q-1)\) Faktoren. \emph{Diese \((q-1)\) Faktoren sind assoziierte ganze Zahlen von \(\mathfrak{K}\).} Man hat nämlich, falls \(l\) eine der Zahlen 2, 3, \(\cdots\), \(q-1\) ist \NFolio{FR3}{191}und \(l'\) diejenige Zahl aus dieser Reihe bedeutet, die der Kongruenz \(l\cdot l'\equiv 1 \pmod{q}\) genügt:
\[\begin{aligned}\frac{1-\varepsilon^{l}}{1-\varepsilon}&=1+\varepsilon+\varepsilon^{2}+\cdots+\varepsilon^{l-1},\\ \frac{1-\varepsilon}{1-\varepsilon^{l}}&=\frac{1-\varepsilon^{l\cdot l'}}{1-\varepsilon^{l}}=1+\varepsilon^{l}+\varepsilon^{2l}+\cdots+\varepsilon^{(l'-1)l},\end{aligned}\]
so daß hier links beide Male ganze Zahlen, also Einheiten von \(\mathfrak{K}\) stehen. Bezeichnen wir die erste dieser Einheiten durch:
\[\eta_l=\frac{1-\varepsilon^{l}}{1-\varepsilon},\quad l=2,3,\cdots,q-1,\tag{4}\]
so ergibt sich:
\[1-\varepsilon^{l}=\eta_l(1-\varepsilon),\quad q=\eta_2\cdot\eta_3\cdots\eta_{q-1}\cdot(1-\varepsilon)^{q-1}.\tag{5}\]
Auf Grund der Sätze über Zerlegung rationaler Primzahlen in Körpern \(n^{\text{ten}}\) Grades folgt: \emph{Die rationale Primzahl \(q\) bzw. das Hauptideal \([q]\) im Kreiskörper der Einheitswurzeln \(q^{\text{ten}}\) Grades ist die \((q-1)^{\text{te}}\) Potenz eines Primideals ersten Grades:}
\[[q]=\mathfrak{q}^{q-1},\quad \mathfrak{q}=[1-\varepsilon],\quad N(\mathfrak{q})=q.\tag{6}\]

Die Diskriminante \(D\) der Kreisteilungsgleichung, also auch des Zahlsystems 1, \(\varepsilon\), \(\varepsilon^{2}\), \(\cdots\), \(\varepsilon^{q-2}\) ist nach \GoV{I}{or-xq-408-3}{(3)} in \GoV{I}{or-f-FR1-408}{I, 408} durch:
\[D=(-1)^{\frac{q-1}{2}}q^{q-2}\tag{7}\]
gegeben. Setzen wir \(1-\varepsilon=\theta\), so geht aus 1, \(\varepsilon\), \(\varepsilon^{2}\), \(\cdots\), \(\varepsilon^{q-2}\) das System 1, \(\theta\), \(\theta^{2}\), \(\cdots\), \(\theta^{q-2}\) durch eine ganzzahlige Substitution der Determinante \(\pm 1\) hervor, so daß auch:
\[D(1,\theta,\theta^{2},\cdots,\theta^{q-2})=(-1)^{\frac{q-1}{2}}q^{q-2}\tag{8}\]
ist. Jede ganze Zahl \(\alpha\) aus \(\mathfrak{K}\) ist sicher in der Gestalt:
\[\EqKey{or-eq-521-9}\alpha=\frac{a_0+a_1\theta+a_2\theta^{2}+\cdots+a_{q-2}\theta^{q-2}}{q^{r}}\tag{9}\]
mittels rationaler ganzer \(a\) darstellbar, wo der Exponent \(r\) dem Intervall \(0\leqq r\leqq q-2\) angehört. Wir nehmen \(r\) so klein als möglich und setzen voraus, es gäbe eine ganze \(\alpha\) in \(\mathfrak{K}\) mit \(r>0\), bei der also nicht alle \(a\) durch \(q\) teilbar sind. Der erste nicht durch \(q\) teilbare Koeffizient sei \(a_s\); dann gilt, da \(q^{r}\alpha\) durch \(q\) teilbar ist:
\[a_s\theta^{s}+a_{s+1}\theta^{s+1}+\cdots+a_{q-2}\theta^{q-2}\equiv 0 \pmod{q}.\]
Hieraus folgt, da \(s+1\leqq q-1\) ist und also \(q\) durch \(\mathfrak{q}^{s+1}=[\theta]^{s+1}\) teilbar ist:
\[a_s\theta^{s}\equiv 0 \pmod{\mathfrak{q}^{s+1}}.\]
Also ist \(a_s\) durch \(\mathfrak{q}\), mithin als rationale ganze Zahl durch \(q\) teilbar, was unserer Annahme \(r>0\) widerspricht. Damit ergibt sich der Satz: \emph{Die Zahlen 1, \(\theta\), \(\theta^{2}\), \(\cdots\), \(\theta^{q-2}\) und also auch die Zahlen 1, \(\varepsilon\), \(\varepsilon^{2}\), \(\cdots\), \(\varepsilon^{q-2}\)} \NFolio{FR3}{192}\emph{bilden eine Basis des Kreiskörpers \(\mathfrak{K}\) der Einheitswurzeln \(q^{\text{ten}}\) Grades, so daß die Grundzahl dieses Körpers gegeben ist durch:}
\[\mathbf{D}=(-1)^{\frac{q-1}{2}}q^{q-2}.\tag{10}\]

Ist \(p\) eine von \(q\) verschiedene rationale Primzahl, so ist \([p]\), da \(p\) nicht in der Grundzahl aufgeht, in das Produkt von \(\lambda\) verschiedenen konjugierten Primidealen des Grades \(g'\) im Kreiskörper \(\mathfrak{K}\) zerfällbar\Fn{Vgl. insbesondere die Sätze von \Go{or-f-FR3-171}{S. 171} ff. über Zerlegung der Primzahlen in \Sp{Galois}schen Körpern.}:
\[[p]=\mathfrak{p}_1\cdot\mathfrak{p}_2\cdots\mathfrak{p}_{\lambda},\quad \lambda\cdot g'=q-1,\tag{11}\]
wo das Produkt \(\lambda\cdot g'\) den Körpergrad \((q-1)\) ergibt. Zur Bestimmung von \(g'\) dient folgende Betrachtung: Soll für eines der in \(p\) aufgehenden Primideale \(\mathfrak{p}\) mit zwei nicht-negativen rationalen ganzen Zahlen \(t\) und \(u>t\) die Kongruenz:
\[\EqKey{or-eq-522-12}\varepsilon^{t}\equiv\varepsilon^{u},\quad \varepsilon^{t}(1-\varepsilon^{u-t})\equiv 0 \pmod{\mathfrak{p}}\tag{12}\]
bestehen, so ist notwendig \(u\equiv t \pmod{q}\). Wäre nämlich \(u\not\equiv t \pmod{q}\), so wäre die Zahl auf der linken Seite der zweiten Kongruenz \Go{or-eq-522-12}{(12)} mit \(\theta=1-\varepsilon\) assoziiert und könnte deshalb nicht durch \(\mathfrak{p}\) teilbar sein, da \(\mathfrak{p}\) von \(\mathfrak{q}\) verschieden ist. Nun besteht nach \Go{or-eq-114-7}{(7)} \Go{or-f-FR3-35}{S. 35} die Kongruenz:
\[\varepsilon^{p^{g'}}\equiv\varepsilon \pmod{\mathfrak{p}},\]
woraus wir nach vorstehender Bemerkung auf die weitere Kongruenz:
\[p^{g'}\equiv 1 \pmod{q}\tag{13}\]
zu schließen haben. Verstehen wir demnach unter \(g\) die kleinste positive rationale ganze Zahl, die der Kongruenz:
\[\EqKey{or-eq-522-14}p^{g}\equiv 1 \pmod{q}\tag{14}\]
genügt, so ist sicher \(g'\geqq g\). Auf der anderen Seite knüpfe man an eine beliebige ganze Zahl:
\[\alpha=a_0+a_1\varepsilon+a_2\varepsilon^{2}+\cdots+a_{q-2}\varepsilon^{q-2}\]
aus \(\mathfrak{K}\) an und folgere durch wiederholtes Erheben zur \(p^{\text{ten}}\) Potenz unter Verwendung des \Sp{Fermat}schen Lehrsatzes der rationalen Zahlentheorie:
\[\left.\begin{array}{l}\alpha^{p}\equiv a_0+a_1\varepsilon^{p}+a_2\varepsilon^{2p}+\cdots+a_{q-2}\varepsilon^{(q-2)p},\\ \alpha^{p^{2}}\equiv a_0+a_1\varepsilon^{p^{2}}+a_2\varepsilon^{2p^{2}}+\cdots+a_{q-2}\varepsilon^{(q-2)p^{2}},\\ \hdotsfor{1}\\ \alpha^{p^{g}}\equiv a_0+a_1\varepsilon^{p^{g}}+a_2\varepsilon^{2p^{g}}+\cdots+a_{q-2}\varepsilon^{(q-2)p^{g}},\end{array}\right\} \pmod{\mathfrak{p}}.\]
Die letzte Kongruenz liefert zufolge \Go{or-eq-522-14}{(14)}:
\[\alpha^{p^{g}}\equiv a_0+a_1\varepsilon+a_2\varepsilon^{2}+\cdots+a_{q-2}\varepsilon^{q-2} \pmod{\mathfrak{p}},\]
so daß jede ganze Zahl \(\alpha\) von \(\mathfrak{K}\) die Kongruenz:
\[\alpha^{p^{g}}\equiv\alpha \pmod{\mathfrak{p}}\] \NFolio{FR3}{193}erfüllt. Nach einem Satze von \Go{or-f-FR3-33}{S. 33} ist demnach die Anzahl \(p^{g'}\mon{\mathfrak{p}}\) inkongruenter ganzer Zahlen von \(\mathfrak{K}\) notwendig \(\leqq p^{g}\) und also \(g'\leqq g\). Es steht demnach \(g'=g\) fest, und wir gelangen zu dem Ergebnis: \emph{Zur Zerlegung einer beliebigen von \(q\) verschiedenen Primzahl \(p\) im Kreiskörper \(\mathfrak{K}\) der Einheitswurzeln \(q^{\text{ten}}\) Grades suche man den kleinsten positiven Exponenten \(g\), der die Kongruenz} \Go{or-eq-522-14}{(14)} \emph{erfüllt, und berechne \(\lambda\) aus \(\lambda\cdot g=q-1\). Es ist dann \([p]\) in \(\mathfrak{K}\) zerfällbar in das Produkt von \(\lambda\) verschiedenen konjugierten Primidealen \(g^{\text{ten}}\) Grades:}
\[[p]=\mathfrak{p}_1\cdot\mathfrak{p}_2\cdots\mathfrak{p}_{\lambda},\quad \lambda\cdot g=q-1.\tag{15}\]

Da man in 1, \(\varepsilon\), \(\varepsilon^{2}\), \(\cdots\), \(\varepsilon^{q-2}\) eine Körperbasis hat, so tritt im Kreiskörper der Einheitswurzeln \(q^{\text{ten}}\) Grades die S 57 besprochene Schwierigkeit noch nicht auf. Um also die Primidealzerlegung einer von \(q\) verschiedenen rationalen Primzahl \(p\) durchzuführen, hat man die in \Go{or-eq-520-2}{(2)} gegebene Funktion \(f(x)\mon{p}\) in die \(\lambda\) verschiedenen primären Primfunktionen zu zerlegen. Die Primidealfaktoren ergeben sich dann auf Grund des Satzes von \Go{or-f-FR3-57}{S. 57}.

Als Beispiel betrachten wir den zu \(q=5\) gehörenden biquadratischen Körper \(\mathfrak{K}\) und setzen also:
\[\EqKey{or-eq-524-16}f(x)=x^{4}+x^{3}+x^{2}+x+1.\tag{16}\]
Man stellt hier leicht folgendes Ergebnis fest: Ist \(p\equiv 1 \pmod{5}\), so ist \([p]\) im Körper \(\mathfrak{K}\) ein Produkt von vier Primidealen ersten Grades; gilt \(p\equiv 2\) oder \(3 \pmod{5}\), so ist \([p]\) ein Primideal vierten Grades; ist endlich \(p\equiv 4 \pmod{5}\), so zerfällt \([p]\) in das Produkt zweier Primideale zweiten Grades. So hat man \(\mkern-8mu\mon{11}\) für die Funktion \Go{or-eq-524-16}{(16)} folgende Zerlegung in das Produkt von vier linearen Primfunktionen:
\[f(x)\equiv(x+2)(x-3)(x-4)(x-5) \pmod{11}.\]
Die vier zugehörigen Primideale (vgl. \Go{or-f-FR3-57}{S. 57}):
\[\mathfrak{p}_1=[\varepsilon+2,11],\quad \mathfrak{p}_2=[\varepsilon-3,11],\quad \mathfrak{p}_3=[\varepsilon-4,11],\quad \mathfrak{p}_4=[\varepsilon-5,11]\]
sind, da \(N(\varepsilon+2)=11\) ist, Hauptideale; man stellt leicht fest, daß:
\[\mathfrak{p}_1=[\varepsilon+2],\quad \mathfrak{p}_2=[\varepsilon^{2}+2],\quad \mathfrak{p}_3=[\varepsilon^{3}+2],\quad \mathfrak{p}_4=[\varepsilon^{4}+2]\]
gilt. Ferner gilt \(\mkern-8mu\mon{19}\) die Zerlegung in zwei Primfunktionen zweiten Grades:
\[f(x)\equiv(x^{2}-4x+1)(x^{2}+5x+1) \pmod{19}.\]
Auch hier sind die beiden Primideale zweiten Grades:
\[\mathfrak{p}_1=[\varepsilon^{2}-4\varepsilon+1,19],\quad \mathfrak{p}_2=[\varepsilon^{2}+5\varepsilon+1,19]\]
Hauptideale, da bereits \(N(\varepsilon^{2}-4\varepsilon+1)=19^{2}\) ist. Man stellt die beiden Ideale zweckmäßig in der Gestalt:
\[\mathfrak{p}_1=[\varepsilon+\varepsilon^{-1}-4],\quad \mathfrak{p}_2=[\varepsilon^{2}+\varepsilon^{-2}-4]\]
dar; sie stammen aus dem in \(\mathfrak{K}\) enthaltenen quadratischen Körper \(\mathfrak{k}=(\mathfrak{R},\varepsilon+\varepsilon^{-1})\). Es handelt sich hier um den reellen quadratischen Körper \(\mathfrak{k}=(\mathfrak{R},\sqrt{5})\) und um die Zerlegung der rationalen Primzahl \(-19\) in die beiden konjugierten Primzahlen \((1\pm 2\sqrt{5})\) des Körpers \(\mathfrak{k}\), die auch in \(\mathfrak{K}\) Primzahlen bleiben.

\NFolio{FR3}{194}\Head{\SecKey{2.1-s2}\HeadMark{2.1-h525}{§ 2. Kreiskörper der Einheitswurzeln von Primzahlpotenzgrad q\textasciicircum{}ν}§ 2. Kreiskörper der Einheitswurzeln von Primzahlpotenzgrad \(q^{\nu}\).}
Der Grad \(m\) der in \Go{or-eq-519-1}{(1)} \Go{or-f-FR3-190}{S. 190} gegebenen Einheitswurzel \(\varepsilon\) sei jetzt die Potenz \(q^{\nu}\) der rationalen Primzahl \(q\), die nun auch gleich 2 sein darf, mit einem Exponenten \(\nu>1\). Es genügt \(\varepsilon\) nach \GoV{I}{or-f-FR1-401}{I, 401} der irreduzibelen Gleichung:
\[\EqKey{or-eq-526-1}f(x)=x^{(q-1)q^{\nu-1}}+x^{(q-2)q^{\nu-1}}+x^{(q-3)q^{\nu-1}}+\cdots+x^{q^{\nu-1}}+1=0\tag{1}\]
des Grades \(\varphi(q^{\nu})=(q-1)q^{\nu-1}\), deren Wurzeln die Potenzen \(\varepsilon^{l}\) sind, wo \(l\) ein System von \(\varphi(q^{\nu})\mon{q^{\nu}}\) inkongruenten, durch \(q\) nicht teilbaren rationalen ganzen Zahlen durchläuft. Sie liefern die gesamten „primitiven“ Einheitswurzeln des Grades \(q^{\nu}\).

Man setze wieder in die Linearfaktorenzerlegung:
\[f(x)=\prod_{l}(x-\varepsilon^{l})\]
den Wert \(x=1\) ein und findet:
\[q=\prod_{l}(1-\varepsilon^{l}).\tag{2}\]
Genau wie \Go{or-f-FR3-191}{S. 191} stellt man in den \((q-1)q^{\nu-1}\) Zahlen:
\[\eta_l=\frac{1-\varepsilon^{l}}{1-\varepsilon}\tag{3}\]
Einheiten des Körpers \(\mathfrak{K}\) fest, von denen die erste \(\eta_1=1\) ist. Es folgt:
\[q=(1-\varepsilon)^{(q-1)q^{\nu-1}}\cdot\prod_{l}\eta_l.\tag{4}\]
Setzen wir wie oben \(1-\varepsilon=\theta\), so folgt: \emph{Die rationale Primzahl \(q\) bzw. das Hauptideal \([q]\) im Kreiskörper der Einheitswurzeln \(q^{\nu\text{ten}}\) Grades ist die \(\varphi(q^{\nu})^{\text{te}}\) Potenz eines Primideals ersten Grades:}
\[\EqKey{or-eq-527-5}[q]=\mathfrak{q}^{(q-1)q^{\nu-1}},\quad \mathfrak{q}=[1-\varepsilon]=[\theta],\quad N(\mathfrak{q})=q.\tag{5}\]

Zur Bestimmung der Diskriminante der Gleichung \Go{or-eq-526-1}{(1)} knüpfen wir an \GoV{I}{or-eq-1146-12}{(12)} in \GoV{I}{or-f-FR1-401}{I, 401}:
\[x^{q^{\nu}}-1=(x^{q^{\nu-1}}-1)f(x)\]
an und finden durch Differentiation und Einsetzung von \(\varepsilon\) für \(x\):
\[\begin{aligned}q^{\nu}x^{q^{\nu}-1}&=(x^{q^{\nu-1}}-1)f'(x)+q^{\nu-1}x^{q^{\nu-1}-1}f(x),\\ q^{\nu}\cdot\varepsilon^{-1}&=(\varepsilon^{q^{\nu-1}}-1)f'(\varepsilon).\end{aligned}\]
Die Differente \(d(\varepsilon)\) ist somit gegeben durch:
\[\EqKey{or-eq-528-6}d(\varepsilon)=f'(\varepsilon)=-\frac{q^{\nu}\varepsilon^{-1}}{1-\varepsilon^{q^{\nu-1}}}.\tag{6}\]
Die Diskriminante \(D(\varepsilon)\) der Kreisteilungsgleichung \Go{or-eq-526-1}{(1)} berechnet sich nach Formel \Go{or-eq-35-11}{(11)} \Go{or-f-FR3-9}{S. 9}:
\[D(\varepsilon)=(-1)^{1/2\varphi(\varphi-1)}N\left(d(\varepsilon)\right),\]
wo \(\varphi\) abkürzend für \(\varphi(q^{\nu})\) gesetzt ist. Nach \Go{or-eq-526-1}{(1)} ist \(N(\varepsilon^{-1})=1\). Setzen wir weiter zur Abkürzung:
\[\varepsilon^{q^{\nu-1}}=e^{\frac{2i\pi}{q}}=\varepsilon_0,\] \NFolio{FR3}{195}so folgt:
\[N\left(1-\varepsilon^{q^{\nu-1}}\right)=\prod_{l}\left(1-\varepsilon^{lq^{\nu-1}}\right)=\left(\prod_{l=1}^{q-1}(1-\varepsilon_0^{l})\right)^{q^{\nu-1}},\]
und wir finden mit Benutzung von \Go{or-eq-520-3}{(3)}, \Go{or-f-FR3-190}{S. 190} für diese Norm:
\[N\left(1-\varepsilon^{q^{\nu-1}}\right)=q^{q^{\nu-1}}.\]
Die Formel \Go{or-eq-528-6}{(6)} liefert daraufhin:
\[D(\varepsilon)=(-1)^{1/2\varphi(\varphi+1)}q^{q^{\nu-1}(\nu(q-1)-1)}.\tag{7}\]
Die nähere Bestimmung des Vorzeichens ist leicht. Man gelangt zu dem Satze: \emph{Die Diskriminante der Kreisteilungsgleichung} \Go{or-eq-526-1}{(1)} \emph{für den Teilungsgrad \(m=q^{\nu}\) ist:}
\[\EqKey{or-eq-528-8}D=\pm q^{q^{\nu-1}(\nu(q-1)-1)},\tag{8}\]
\emph{wo das untere Zeichen für \(m=4\) und für \(q\equiv 3 \pmod{4}\), sonst aber das obere Zeichen gilt.}

Da die Zahlensysteme 1.\Sic{108} \(\varepsilon\), \(\varepsilon^{2}\), \(\cdots\), \(\varepsilon^{\varphi-1}\) und 1, \(\theta\), \(\theta^{2}\), \(\cdots\), \(\theta^{\varphi-1}\) wieder durch eine ganzzahlige lineare Substitution der Determinante \(\pm 1\) zusammenhängen, so ist auch die Diskriminante des letzteren Zahlensystems durch \Go{or-eq-528-8}{(8)} gegeben. Indem man für die ganzen Zahlen \(\alpha\) von \(\mathfrak{K}\) den Ansatz \Go{or-eq-521-9}{(9)}, \Go{or-f-FR3-191}{S. 191} macht, zeigt man durch einfache Übertragung der Betrachtung von \Go{or-f-FR3-191}{S. 191} ff., daß auch jetzt die Zahlen 1, \(\theta\), \(\theta^{2}\), \(\cdots\), \(\theta^{\varphi-1}\) eine Körperbasis bilden. Damit steht folgender Satz fest: \emph{Die Zahlen:}
\[1,\varepsilon,\varepsilon^{2},\cdots,\varepsilon^{\varphi-1}=\varepsilon^{(q-1)q^{\nu-1}-1}\tag{9}\]
\emph{bilden eine Basis des Kreiskörpers \(\mathfrak{K}\) der Einheitswurzeln vom Grade \(q^{\nu}\), und also ist die Grundzahl \(\mathbf{D}\) dieses Körpers gleich der in} \Go{or-eq-528-8}{(8)} \emph{berechneten Diskriminante.}

Auch die Zerlegung jeder von \(q\) verschiedenen rationalen Primzahl \(p\) bzw. des Hauptideals \([p]\) im Kreiskörper \(\mathfrak{K}\) erledigt sich ebenso leicht wie im Falle des vorigen Paragraphen. Da \(p\) nicht in \(\mathbf{D}\) aufgeht, so hat man jedenfalls den Ansatz:
\[[p]=\mathfrak{p}_1\cdot\mathfrak{p}_2\cdots\mathfrak{p}_{\lambda},\quad \lambda\cdot g'=(q-1)q^{\nu-1},\]
wo \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\cdots\), \(\mathfrak{p}_{\lambda}\) lauter verschiedene Primideale des Grades \(g'\) sind. Es gilt dann nach \Go{or-eq-114-7}{(7)}, \Go{or-f-FR3-35}{S. 35}:
\[\varepsilon^{p^{g'}}\equiv\varepsilon \pmod{\mathfrak{p}},\]
wo \(\mathfrak{p}\) eines jener \(\lambda\) Primideale ist. Soll nun überhaupt die Kongruenz:
\[\varepsilon^{t}\equiv\varepsilon^{u},\quad \varepsilon^{t}(1-\varepsilon^{u-t})\equiv 0 \pmod{\mathfrak{p}}\]
bestehen, so ist notwendig \(u\equiv t \pmod{q^{\nu}}\). Anderenfalls ist nämlich \((1-\varepsilon^{u-t})\) eine ganze Zahl, deren Norm eine Potenz von \(q\) ist, und die eben deshalb nicht im Ideal \(\mathfrak{p}\) enthalten sein kann. Man hat also jedenfalls:
\[p^{g'}\equiv 1 \pmod{q^{\nu}}.\]
Es sei nun wieder \(g\) die kleinste rationale ganze positive Zahl, für die:
\[\EqKey{or-eq-530-10}p^{g}\equiv 1 \pmod{q^{\nu}}\tag{10}\] \NFolio{FR3}{196}gilt. Dann zeigt man genau so wie \Go{or-f-FR3-192}{S. 192}, daß für jede ganze Zahl \(\alpha\) von \(\mathfrak{K}\) die Kongruenz:
\[\alpha^{p^{g}}\equiv\alpha \pmod{\mathfrak{p}}\]
besteht. Der Schluß auf \(g'=g\) vollzieht sich wie oben: \emph{Eine von \(q\) verschiedene rationale Primzahl \(p\) bzw. das Hauptideal \([p]\) zerlegt sich im Körper \(\mathfrak{K}\) der Einheitswurzeln des Grades \(q^{\nu}\) in \(\lambda\) voneinander verschiedene konjugierte Primideale:}
\[\EqKey{or-eq-530-11}[p]=\mathfrak{p}_1\cdot\mathfrak{p}_2\cdots\mathfrak{p}_{\lambda},\quad \lambda\cdot g=(q-1)q^{\nu-1}\tag{11}\]
\emph{des Grades \(g\), wo \(g\) die kleinste rationale ganze positive, der Kongruenz} \Go{or-eq-530-10}{(10)} \emph{genügende Zahl ist und \(\lambda\) aus der zweiten Gleichung} \Go{or-eq-530-11}{(11)} \emph{zu bestimmen ist.}

\Head{\SecKey{2.1-s3}\HeadMark{2.1-h531}{§ 3. Kreiskörper der Einheitswurzeln beliebigen Grades m}§ 3. Kreiskörper der Einheitswurzeln beliebigen Grades \(m\).}
Es sei jetzt \(m\) eine beliebige rationale ganze positive Zahl, deren Primfaktorenzerlegung im rationalen Körper durch:
\[m=q_1^{\nu_1}\cdot q_2^{\nu_2}\cdots\tag{1}\]
gegeben sei. Der zugehörige Kreiskörper ist \(\mathfrak{K}=(\mathfrak{R},\varepsilon)\), wo die primitive \(m^{\text{te}}\) Einheitswurzel \(\varepsilon\) durch \Go{or-eq-519-1}{(1)}, \Go{or-f-FR3-190}{S. 190} gegeben sei. Der Grad dieses Körpers \(\mathfrak{K}\) ist:
\[\varphi(m)=(q_1-1)q_1^{\nu_1-1}\cdot(q_2-1)q_2^{\nu_2-1}\cdots,\tag{2}\]
und die zugehörige irreduzibele Kreisteilungsgleichung für den \(m^{\text{ten}}\) Teilungsgrad schreiben wir nach \GoV{I}{or-eq-1146-10}{(10)} in \GoV{I}{or-f-FR1-401}{I, 401}:
\[\EqKey{or-eq-532-3}f(x)=x^{\varphi}+a_1x^{\varphi-1}+\cdots+a_{\varphi-1}x+1=0.\tag{3}\]

Bei der Verallgemeinerung der bisherigen Sätze auf den vorliegenden Grad \(m\) haben wir den Schluß der vollständigen Induktion zu verwenden. Wir nehmen an, daß \(m_1\) und \(m_2\) zwei teilerfremde Teilungsgrade sind und nennen die beiden zugehörigen Kreiskörper:
\[\mathfrak{K}_1=(\mathfrak{R},\varepsilon_1),\quad \mathfrak{K}_2=(\mathfrak{R},\varepsilon_2),\]
wo \(\varepsilon_1\) und \(\varepsilon_2\) die den irreduzibelen Kreisteilungsgleichungen:
\[f_1(x)=0,\quad f_2(x)=0\tag{4}\]
der Grade \(\varphi_1=\varphi(m_1)\) und \(\varphi_2=\varphi(m_2)\) genügenden primitiven Einheitswurzeln:
\[\varepsilon_1=e^{\frac{2i\pi}{m_1}},\quad \varepsilon_2=e^{\frac{2i\pi}{m_2}}\tag{5}\]
der Grade \(m_1\) und \(m_2\) sind. Es möge bereits feststehen, daß die Grundzahlen \(\mathbf{D}_1\) und \(\mathbf{D}_2\) der Körper \(\mathfrak{K}_1\) und \(\mathfrak{K}_2\) Potenzprodukte der in \(m_1\) bzw. \(m_2\) aufgehenden rationalen Primzahlen sind, sowie daß man in:
\[1,\varepsilon_1,\varepsilon_1^{2},\cdots,\varepsilon_1^{\varphi_1-1}\text{ und }1,\varepsilon_2,\varepsilon_2^{2},\cdots,\varepsilon_2^{\varphi_2-1}\tag{6}\]
Basen der beiden Körper \(\mathfrak{K}_1\) und \(\mathfrak{K}_2\) hat.

Adjungiert man zu \(\mathfrak{K}_1\) die Zahl \(\varepsilon_2\), so entsteht, da \(m_1\) und \(m_2\) teilerfremd sind, der Kreiskörper \(\mathfrak{K}=(\mathfrak{K}_1,\varepsilon_2)\) der Einheitswurzeln des Grades \(m=m_1\cdot m_2\). Der Grad dieses Körpers \(\mathfrak{K}\) ist:
\[\varphi=\varphi(m)=\varphi(m_1)\cdot\varphi(m_2)=\varphi_1\cdot\varphi_2.\] \NFolio{FR3}{197}Durchläuft \(l_1\) ein System von \(\varphi_1\mon{m_1}\) inkongruenten, gegen \(m_1\) teilerfremden ganzen Zahlen und \(l_2\) desgleichen für \(m_2\), so stellen die \(\varphi\) Zahlen \((l_1m_2+l_2m_1)\) ein System von \(\varphi\mon{m}\) inkongruenten, gegen \(m\) teilerfremden Zahlen dar. Insbesondere können wir die \(l\) so wählen, daß \((l_1m_2+l_2m_1)\) mit \(1\mon{m}\) kongruent und also:
\[\EqKey{or-eq-534-7}\varepsilon_1^{l_1}\cdot\varepsilon_2^{l_2}=e^{\frac{2i\pi}{m}}=\varepsilon\tag{7}\]
wird. Der Körper \(\mathfrak{K}\) hat nun in bezug auf \(\mathfrak{K}_1\) den Grad \(\varphi_2\)\Fn{Nach \GoV{I}{or-f-FR1-407}{I, 407} ist die Gleichung \(f_2(x)=0\) auch in \(\mathfrak{K}_1\) irreduzibel.}. Die mit der primitiven Zahl \(\varepsilon\) von \(\mathfrak{K}\) bezüglich \(\mathfrak{K}_1\) relativ-konjugierten Zahlen sind:
\[\EqKey{or-eq-534-8}\theta=\varepsilon_1^{l_1}\cdot\varepsilon_2,\quad \theta'=\varepsilon_1^{l_1}\cdot\varepsilon_2',\quad \cdots,\quad \theta^{(\varphi_2-1)}=\varepsilon_1^{l_1}\cdot\varepsilon_2^{(\varphi_2-1)},\tag{8}\]
wo die zweiten Faktoren rechts die primitiven Einheitswurzeln \(m_2{}^{\text{ten}}\) Grades, also die Zahlen \(\varepsilon_2^{l_2}\) sind und \(l_1\) den besonderen in \Go{or-eq-534-7}{(7)} vorliegenden Exponenten bedeutet. Für die Partialdifferente von \(\theta\) folgt:
\[d_{\mathfrak{K}_1}(\theta)=\varepsilon_1^{l_1(\varphi_2-1)}d(\varepsilon_2),\]
wo \(d(\varepsilon_2)\) die Differente von \(\varepsilon_2\) in \(\mathfrak{K}_2\) ist. Die Partialdifferente \(\mathfrak{D}_{\mathfrak{K}_1}\) von \(\mathfrak{K}\) in bezug auf \(\mathfrak{K}_1\) geht demnach in der Körperdifferente von \(\mathfrak{K}_2\) auf und eben deshalb die Partialdiskriminante \(\mathbf{D}_{\mathfrak{K}_1}\) von \(\mathfrak{K}\) in bezug auf \(\mathfrak{K}_1\) in der Grundzahl \(\mathbf{D}_2\). Gebrauchen wir \(\mathsf{N}\) als Normbezeichnung in \(\mathfrak{K}_1\), so geht, da \(\mathfrak{K}_1\) den Grad \(\varphi_1\) hat, \(\mathsf{N}(\mathbf{D}_{\mathfrak{K}_1})\) in \(\mathbf{D}_2^{\varphi_1}\) auf. Die Regel \Go{or-eq-461-10}{(10)}, \Go{or-f-FR3-168}{S. 168} ergibt für die Grundzahl \(\mathbf{D}\) von \(\mathfrak{K}\):
\[|\mathbf{D}|=|\mathbf{D}_1^{\varphi_2}|\cdot\mathsf{N}(\mathbf{D}_{\mathfrak{K}_1}).\]
Der zweite Faktor geht in \(\mathbf{D}_2^{\varphi_1}\) auf, und voraussetzungsgemäß sind \(\mathbf{D}_1\) und \(\mathbf{D}_2\) teilerfremd. Da man die Betrachtung auch an \(\mathfrak{K}=(\mathfrak{K}_2,\varepsilon_1)\) anknüpfen kann, so ist folgender Satz bewiesen: \emph{Die Grundzahl \(\mathbf{D}\) des aus \(\mathfrak{K}_1\) und \(\mathfrak{K}_2\) zusammengesetzten Körpers \(\mathfrak{K}\) ist durch:}
\[|\mathbf{D}|=|\mathbf{D}_1^{\varphi_2}\cdot\mathbf{D}_2^{\varphi_1}|\tag{9}\]
\emph{bis auf das Vorzeichen gegeben und stellt demnach wieder ein Potenzprodukt der in \(m\) aufgehenden rationalen Primzahlen dar.}

Aus der vorstehenden Überlegung geht zugleich hervor, daß die Zahldifferente \(d_{\mathfrak{K}_1}(\theta)\) mit der Partialdifferente \(\mathfrak{D}_{\mathfrak{K}_1}\) von \(\mathfrak{K}\) in bezug auf \(\mathfrak{K}_1\) gleich ist. Nach \Go{or-f-FR3-167}{S. 167} ff. gehören demnach dem Ringe \(\mathfrak{O}_{\mathfrak{K}_1}(\theta)\) alle ganzen Zahlen von \(\mathfrak{K}\) an. Bei der Erklärung \Go{or-eq-534-8}{(8)} von \(\theta\) ist somit jede ganze Zahl von \(\mathfrak{K}\) in der Gestalt:
\[\alpha_0+\alpha_1\varepsilon+\alpha_2\varepsilon^{2}\Sic{109}+\cdots+\alpha_{\varphi_2-1}\varepsilon_2^{\varphi_2-1}\]
mittels ganzer Zahlen \(\alpha\) von \(\mathfrak{K}_1\) darstellbar. Da für \(\mathfrak{K}_1\) eine Körperbasis in 1, \(\varepsilon_1\), \(\varepsilon_1^{2}\), \(\cdots\), \(\varepsilon_1^{\varphi_1-1}\) vorliegt, so ist jede ganze Zahl von \(\mathfrak{K}\) mittels rationaler „ganzer“ Zahlen \(a_{ik}\) in der Gestalt:
\[\sum_{i,k}a_{ik}\varepsilon_1^{i}\varepsilon_2^{k},\quad i=0,1,\cdots,\varphi_1-1,\quad k=0,1,\cdots,\varphi_2-1\tag{10}\]
darstellbar. Jedes der \(\varphi\) Produkte \(\varepsilon_1^{i}\varepsilon_2^{k}\) ist eine (primitive oder imprimitive) \(m^{\text{te}}\) Einheitswurzel und als solche eine Potenz von \(\varepsilon\). Jede \NFolio{FR3}{198}solche Potenz mit einem Exponenten \(\geqq\varphi\) ist mittels der Kreisteilungsgleichung für den Teilungsgrad \(m\) linear mit rationalen ganzen Koeffizienten durch 1, \(\varepsilon\), \(\varepsilon^{2}\), \(\cdots\), \(\varepsilon^{\varphi-1}\) ausdrückbar. Damit ist bewiesen, \emph{daß auch für den Körper \(\mathfrak{K}\) in 1, \(\varepsilon\), \(\varepsilon^{2}\), \(\cdots\), \(\varepsilon^{\varphi-1}\) eine Basis vorliegt.}

Hiermit ist der Grund gelegt, um die Sätze über Grundzahl und Basis eines Kreiskörpers im Falle einer Primzahlpotenz \(m=q^{\nu}\) auf einen beliebigen Grad \(m\) induktiv zu verallgemeinern. Es besteht der Satz: \emph{Der Kreiskörper \(\mathfrak{K}\) der Einheitswurzeln beliebigen Grades \(m\) hat eine Grundzahl, die sich als Potenzprodukt der in \(m\) aufgehenden rationalen Primzahlen darstellt; eine Körperbasis ist in jedem Falle durch:}
\[1,\varepsilon,\varepsilon^{2},\cdots,\varepsilon^{\varphi(m)-1},\quad \varepsilon=e^{\frac{2i\pi}{m}}\tag{11}\]
\emph{gegeben.} Die \Go{or-f-FR3-57}{S. 57} besprochene Schwierigkeit bei der Primidealzerlegung der rationalen Primzahlen in \(\mathfrak{K}\) tritt also bei Kreiskörpern überhaupt noch nicht auf.

Als Grad einer Potenz \(\varepsilon^{l}\) von \(\varepsilon\) möge derjenige gemeint sein, den \(\varepsilon^{l}\) als primitive Einheitswurzel hat. Dann ergibt sich aus dem letzten Satze von \GoV{I}{or-f-FR1-402}{I, 402} die Folgerung: \emph{Die ganze Zahl \((1-\varepsilon^{l})\) von \(\mathfrak{K}\) ist eine Einheit dieses Körpers, falls der Grad von \(\varepsilon^{l}\) mindestens zwei verschiedene rationale Primteiler hat; dagegen ist \((1-\varepsilon^{l})\) ein Teiler von \(q\), falls der Grad von \(\varepsilon^{l}\) die Potenz einer einzelnen in \(m\) aufgehenden Primzahl \(q\) ist.} Ist \(\mathfrak{p}\) irgend ein in \(m\) nicht aufgehendes Primideal von \(\mathfrak{K}\), so besteht die Kongruenz:
\[\varepsilon^{t}\equiv\varepsilon^{u},\quad \varepsilon^{t}(1-\varepsilon^{u-t})\equiv 0 \pmod{\mathfrak{p}}\]
stets und nur dann, wenn \(u\equiv t \pmod{m}\) gilt. Anderenfalls ist nämlich \((1-\varepsilon^{u-t})\) entweder eine Einheit oder gegen \(\mathfrak{p}\) teilerfremd.

Die Zerlegung einer in \(m\) nicht aufgehenden Primzahl \(p\) erledigt sich nun mit Hilfe des letzten Satzes im Körper \(\mathfrak{K}\) unmittelbar durch die entsprechenden in \Go{or-2.1-s1}{§ 1} und \Go{or-2.1-s2}{2} gegebenen Überlegungen. Wir merken sogleich den Satz an: \emph{Im Kreiskörper \(\mathfrak{K}\) der Einheitswurzeln beliebigen Grades \(m\) zerfällt die in \(m\) nicht aufgehende rationale Primzahl \(p\) bzw. das Hauptideal \([p]\) in \(\lambda\) verschiedene Primideale \(g^{\text{ten}}\) Grades:}
\[\EqKey{or-eq-538-12}[p]=\mathfrak{p}_1\cdot\mathfrak{p}_2\cdots\mathfrak{p}_{\lambda},\quad \lambda\cdot g=\varphi(m),\tag{12}\]
\emph{wo \(g\) die kleinste positive der Kongruenz:}
\[\EqKey{or-eq-538-13}p^{g}\equiv 1 \pmod{m}\tag{13}\]
\emph{genügende rationale ganze Zahl ist und \(\lambda\) aus der zweiten Gleichung} \Go{or-eq-538-12}{(12)} \emph{berechnet wird.}

Es sei zweitens \(q\) eine in \(m\) aufgehende rationale Primzahl, und zwar sei \(m=q^{\nu}\cdot m_0\), wo \(m_0\) nicht durch \(q\) teilbar sei. Es sei \(\mathfrak{K}_1\) der Kreiskörper der Einheitswurzeln des Grades \(q^{\nu}\) und \(\mathfrak{K}_2\) derjenige der Einheitswurzeln des Grades \(m_0\). Die Zerlegung von \(q\) in \(\mathfrak{K}_1\) ist nach \Go{or-f-FR3-194}{S. 194} gegeben durch:
\[\EqKey{or-eq-539-14}[q]_{\mathfrak{K}_1}=\mathfrak{q}^{(q-1)q^{\nu-1}},\quad \mathfrak{q}=[1-\varepsilon^{m_0}],\quad N^{(\mathfrak{K}_1)}(\mathfrak{q})=q.\tag{14}\] \NFolio{FR3}{199}Andererseits ergibt sich als Zerlegung von \(q\) in \(\mathfrak{K}_2\) nach \Go{or-eq-538-12}{(12)} und \Go{or-eq-538-13}{(13)}:
\[\EqKey{or-eq-539-15}[q]_{\mathfrak{K}_2}=\mathfrak{p}_1\cdot\mathfrak{p}_2\cdots\mathfrak{p}_{\lambda},\quad \lambda\cdot g=\varphi(m_0),\quad q^{g}\equiv 1 \pmod{m_0},\tag{15}\]
wo der Grad \(g\) der \(\lambda\) verschiedenen konjugierten Primideale \(\mathfrak{p}\) der kleinste der beigefügten Kongruenz genügende positive Exponent ist.

Da \(\mathfrak{q}\) nicht in der Partialdiskriminante von \(\mathfrak{K}\) in bezug auf \(\mathfrak{K}_1\) aufgeht, so zerfällt in \(\mathfrak{K}\) dieses Ideal nach einem Satze von \Go{or-f-FR3-168}{S. 168} in lauter verschiedene Primideale:
\[[\mathfrak{q}]_{\mathfrak{K}}=\mathfrak{q}_1\cdot\mathfrak{q}_2\cdots\mathfrak{q}_{\mu},\]
so daß wegen \Go{or-eq-539-14}{(14)} als Zerlegung von \(q\) in \(\mathfrak{K}\) folgt:
\[[q]_{\mathfrak{K}}=(\mathfrak{q}_1\cdot\mathfrak{q}_2\cdots\mathfrak{q}_{\mu})^{(q-1)q^{\nu-1}}.\tag{16}\]
Zu dieser Zerlegung müssen wir aber auch von \Go{or-eq-539-15}{(15)} aus gelangen, so daß das einzelne der \(\lambda\) Ideale \(\mathfrak{p}\) in die \(\varphi(q^{\nu})^{\text{te}}\) Potenz eines Produktes von etwa je \(\varkappa\) verschiedenen Primidealen \(\mathfrak{q}\) von \(\mathfrak{K}\) zerfällt:
\[[\mathfrak{p}_1]_{\mathfrak{K}}=(\mathfrak{q}_1\cdot\mathfrak{q}_2\cdots\mathfrak{q}_{\varkappa})^{\varphi(q^{\nu})},\quad [\mathfrak{p}_2]_{\mathfrak{K}}=(\mathfrak{q}_{\varkappa+1}\cdots\mathfrak{q}_{2\varkappa})^{\varphi(q^{\nu})},\cdots,\]
wobei \(\varkappa\lambda=\mu\) sein muß. Der Relativgrad des einzelnen dieser Ideale \(\mathfrak{q}\) in bezug auf \(\mathfrak{K}_2\) sei \(g'\):
\[N_{\mathfrak{K}_2}(\mathfrak{q})=\mathfrak{p}^{g'}.\]
Für \(q\) als Zahl von \(\mathfrak{K}\) gilt aber:
\[\EqKey{or-eq-540-17}N^{(\mathfrak{K})}(q)=q^{\varphi(q^{\nu})\cdot\varphi(m_0)}.\tag{17}\]
Schalten wir zwischen \(\mathfrak{R}\) und \(\mathfrak{K}\) den Teiler \(\mathfrak{K}_2\) von \(\mathfrak{K}\) ein, so gilt nach \Go{or-eq-447-18}{(18)} \Go{or-f-FR3-162}{S. 162} und den voraufgehenden Gleichungen, falls die Bezeichnung \(\mathsf{N}\) für die Normen in \(\mathfrak{K}_2\) benutzt wird:
\[\begin{aligned}N^{(\mathfrak{K})}(q)&=\mathsf{N}\left(N_{\mathfrak{K}_2}(\mathfrak{q}_1\cdot\mathfrak{q}_2\cdots\mathfrak{q}_{\varkappa\lambda})^{\varphi(q^{\nu})}\right),\\ N^{(\mathfrak{K})}(q)&=\mathsf{N}(\mathfrak{p}^{g'\varkappa\lambda\varphi(q^{\nu})})=q^{gg'\varkappa\lambda\varphi(q^{\nu})}.\end{aligned}\]
Der Vergleich mit \Go{or-eq-540-17}{(17)} liefert:
\[\varphi(q^{\nu})\cdot\varphi(m_0)=\lambda g\varphi(q^{\nu})=gg'\varkappa\lambda\varphi(q^{\nu})\]
und damit \(g'\varkappa=1\), also \(g'=1\), \(\varkappa=1\). Man gelangt zu dem Satze: \emph{Ist \(m=q^{\nu}\cdot m_0\) und \(m_0\) nicht durch \(q\) teilbar, so ist \([q]\) im Kreiskörper \(\mathfrak{K}\) der \(m^{\text{ten}}\) Einheitswurzeln die \(\varphi(q^{\nu})^{\text{te}}\) Potenz eines Produktes von \(\lambda\) konjugierten Primidealen des Grades \(g\):}
\[\EqKey{or-eq-540-18}[q]=(\mathfrak{q}_1\cdot\mathfrak{q}_2\cdots\mathfrak{q}_{\lambda})^{(q-1)q^{\nu-1}},\quad \lambda g=\varphi(m_0),\quad q^{g}\equiv 1 \pmod{m_0},\tag{18}\]
\emph{wo \(g\) der kleinste positive, der beigefügten Kongruenz genügende Exponent ist und \(\lambda\) aus der zweiten Gleichung} \Go{or-eq-540-18}{(18)} \emph{berechnet wird.}

\Head{\SecKey{2.1-s4}\HeadMark{2.1-h541}{§ 4. Einheiten in Kreiskörpern}§ 4. Einheiten in Kreiskörpern.}
Nach einem Satze von \Go{or-f-FR3-198}{S. 198} ist im Kreiskörper \(\mathfrak{K}\) der \(m^{\text{ten}}\) Einheitswurzeln \((1-\varepsilon^{l})\) eine Einheit, wenn der Grad von \(\varepsilon^{l}\) (stets als primitive Einheitswurzel gedacht) durch mindestens zwei verschiedene rationale \NFolio{FR3}{200}Primzahlen teilbar ist. Ist dagegen der Grad von \(\varepsilon^{l}\) eine Potenz der Primzahl \(q\), so ist nach \Go{or-f-FR3-194}{S. 194} erst:
\[\frac{1-\varepsilon^{ll'}}{1-\varepsilon^{l}}\tag{1}\]
eine Einheit, unter \(l'\) eine durch \(q\) nicht teilbare rationale ganze Zahl verstanden.

Um den \Sp{Dirichlet}schen Einheitensatz (\Go{or-f-FR3-141}{S. 141}) anwenden zu können, ist festzustellen, ob neben den Einheitswurzeln 1, \(\varepsilon\), \(\varepsilon^{2}\), \(\cdots\), \(\varepsilon^{m-1}\), zu denen bei ungeradem \(m\) auch noch \(-1\), \(-\varepsilon\), \(-\varepsilon^{2}\), \(\cdots\), \(-\varepsilon^{m-1}\) treten\Fn{Bei geradem \(m\) ist \(\varepsilon^{l+\frac{1}{2}m}=-\varepsilon^{l}\).}, noch andere Einheitswurzeln in \(\mathfrak{K}\) auftreten können. Nach \Go{or-f-FR3-132}{S. 132} bestehen die gesamten in \(\mathfrak{K}\) auftretenden Einheitswurzeln aus allen (primitiven und imprimitiven) Einheitswurzeln eines gewissen Grades \(m'\), der natürlich ein Vielfaches \(\mu m\) von \(m\) sein muß. Da die primitiven Einheitswurzeln des Grades \(\mu m\) Lösungen einer in \(\mathfrak{R}\) irreduzibelen Gleichung \(\varphi(\mu m)^{\text{ten}}\) Grades sind, so darf \(\varphi(\mu m)\) den Körpergrad \(\varphi(m)\) nicht übertreffen:
\[\varphi(\mu m)\leqq\varphi(m).\]
Diese Bedingung ist nicht erfüllt, falls \(\mu\) und \(m\) mindestens einen Primteiler gemein haben. Sind sie aber teilerfremd, so folgt \(\varphi(\mu)\leqq 1\), also \(\mu=1\) oder, jedoch nur im Falle eines ungeraden \(m\), auch \(\mu=2\). Im letzteren Falle kommen wir damit zu den Einheitswurzeln \(-1\), \(-\varepsilon\), \(-\varepsilon^{2}\), \(\cdots\). \emph{Im Kreiskörper \(\mathfrak{K}\) der Einheitswurzeln \(m^{\text{ten}}\) Grades treten an Einheitswurzeln im Falle eines ungeraden \(m\) einzig \(\pm 1\), \(\pm\varepsilon\), \(\pm\varepsilon^{2}\), \(\cdots\), \(\pm\varepsilon^{m-1}\) auf, im Falle eines geraden \(m\) aber allein die \(m\) Einheitswurzeln 1, \(\varepsilon\), \(\varepsilon^{2}\), \(\cdots\), \(\varepsilon^{m-1}\).}

Die Anzahlen \(r\) und \(s\) des \Sp{Dirichlet}schen Satzes von \Go{or-f-FR3-141}{S. 141} sind für den Kreiskörper \(\mathfrak{K}\) durch \(r=0\), \(s=\frac{1}{2}\varphi(m)\) gegeben\Fn{\(\varphi(m)\) ist stets gerade, da \(m>2\) gilt.}. Wir haben also ein System von \(t=\frac{1}{2}\varphi(m)-1\) Grundeinheiten \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_t\), in denen alle Einheiten des Körpers \(\mathfrak{K}\) mit Hilfe der Einheitswurzel \(\varepsilon\) in der Gestalt:
\[\pm\varepsilon^{e_0}\cdot\eta_1^{e_1}\cdot\eta_2^{e_2}\cdots\eta_t^{e_t}\tag{2}\]
mittels rationaler ganzer Zahlen \(e\) darstellbar sind\Fn{Das Doppelzeichen kann im Falle eines geraden \(m\) auch fortfallen. Im Falle eines ungeraden \(m\) ist \(\varepsilon\) in Formel \Go{or-eq-393-13}{(13)} \Go{or-f-FR3-141}{S. 141} die Einheitswurzel \(2m^{\text{ten}}\) Grades \(e^{\frac{\pi i}{m}}\).}.

Es sind jetzt zunächst einige Bemerkungen über den umfassendsten in \(\mathfrak{K}\) enthaltenen „reellen“ Teilkörper einzuschalten. Zur Abkürzung setzen wir:
\[\theta^{(0)}=1,\quad \theta^{(l)}=\varepsilon^{l}+\varepsilon^{-l},\quad l=1,2,3,\cdots\tag{3}\]
und insbesondere:
\[\theta=\theta^{(1)}=\varepsilon+\varepsilon^{-1}=2\cos\frac{2\pi}{m},\tag{4}\] \NFolio{FR3}{201}womit wir lauter ganze Zahlen des fraglichen reellen Körpers erklärt haben. Man findet:
\[\begin{aligned}\theta^{l}&=\theta^{(l)}+\binom{l}{1}\theta^{(l-2)}+\binom{l}{2}\theta^{(l-4)}+\cdots+\binom{l}{\frac{1}{2}l}\theta^{(0)},\\ \theta^{l}&=\theta^{(l)}+\binom{l}{1}\theta^{(l-2)}+\binom{l}{2}\theta^{(l-4)}+\cdots+\binom{l}{\frac{1}{2}(l-1)}\theta^{(1)},\end{aligned}\]
je nachdem \(l\) gerade oder ungerade ist, und hieraus induktiv:
\[\theta^{(2)}=\theta^{2}-2,\quad \theta^{(3)}=\theta^{3}-3\theta,\quad \theta^{(4)}=\theta^{4}-4\theta^{2}+2,\cdots\]
sowie allgemein:
\[\EqKey{or-eq-545-5}\theta^{(l)}=\theta^{l}+a_{l1}\theta^{l-2}+a_{l2}\theta^{l-4}+\cdots,\tag{5}\]
wo die \(a\) rationale ganze Zahlen sind. Aus der Kreisteilungsgleichung \Go{or-eq-532-3}{(3)} \Go{or-f-FR3-196}{S. 196}, die eine reziproke Gleichung ist, folgt:
\[\theta^{\left(\frac{1}{2}\varphi\right)}+a_1\theta^{\left(\frac{1}{2}\varphi-1\right)}+a_2\theta^{\left(\frac{1}{2}\varphi-2\right)}+\cdots=0.\]
Benutzen wir die Formeln \Go{or-eq-545-5}{(5)}, so ergibt sich, daß \(\theta\) die Lösung einer Gleichung:
\[\EqKey{or-eq-545-6}x^{\frac{1}{2}\varphi}+b_1x^{\frac{1}{2}\varphi-1}+b_2x^{\frac{1}{2}\varphi-2}+\cdots+b_{\frac{1}{2}\varphi}=0\tag{6}\]
des Grades \(\frac{1}{2}\varphi\) mit rationalen ganzen Koeffizienten \(b\) ist. Hiernach hat der reelle in \(\mathfrak{K}\) enthaltene Körper:
\[\EqKey{or-eq-545-7}\mathfrak{k}=(\mathfrak{R},\theta)=(\mathfrak{R},\varepsilon+\varepsilon^{-1})\tag{7}\]
höchstens den Grad \(\frac{1}{2}\varphi\). Er hat aber auch mindestens diesen Grad. Es sind nämlich in \(\mathfrak{k}\) zufolge \Go{or-eq-545-5}{(5)} die \(\frac{1}{2}\varphi\) ganzen Zahlen:
\[\EqKey{or-eq-545-8}\begin{gathered}\theta^{(0)}=1,\quad \theta^{(1)}=\varepsilon+\varepsilon^{-1},\quad \theta^{(2)}=\varepsilon^{2}+\varepsilon^{-2},\cdots,\\ \theta^{\left(\frac{1}{2}\varphi-1\right)}=\varepsilon^{\frac{1}{2}\varphi-1}+\varepsilon^{-\frac{1}{2}\varphi+1}\end{gathered}\tag{8}\]
enthalten, die in \(\mathfrak{R}\) linear-unabhängig sind. Eine Relation:
\[c_0\theta^{\left(\frac{1}{2}\varphi-1\right)}+c_1\theta^{\left(\frac{1}{2}\varphi-2\right)}+\cdots+c_{\frac{1}{2}\varphi-2}\theta^{(1)}+c_{\frac{1}{2}\varphi-1}=0\]
mit rationalen, nicht durchweg verschwindenden \(c\) würde nämlich zu der unmöglichen Gleichung:
\[c_0\varepsilon^{\varphi-2}+c_1\varepsilon^{\varphi-3}+\cdots+c_1\varepsilon+c_0=0\]
führen. \emph{Der in} \Go{or-eq-545-7}{(7)} \emph{erklärte reelle Körper \(\mathfrak{k}\) hat den Grad \(\frac{1}{2}\varphi\); er ist der umfassendste reelle Teiler von \(\mathfrak{K}\).} Soll nämlich die Zahl:
\[\alpha=d_0+d_1\varepsilon+d_2\varepsilon^{2}+\cdots+d_{\varphi-1}\varepsilon^{\varphi-1}\]
reell sein, so ist sie ihrer konjugiert komplexen Zahl gleich. Hieraus folgt eine Darstellung:
\[\alpha=d_0+\frac{1}{2}d_1\theta^{(1)}+\frac{1}{2}d_2\theta^{(2)}+\cdots+\frac{1}{2}d_{\varphi-1}\theta^{(\varphi-1)},\]
so daß \(\alpha\) zufolge \Go{or-eq-545-5}{(5)} in \(\mathfrak{k}\) enthalten ist.

Da die Zahlen \Go{or-eq-545-8}{(8)} linear-unabhängig in \(\mathfrak{R}\) sind, so ist jede Zahl von \(\mathfrak{k}\), insbesondere jede ganze Zahl \(\gamma\) dieses Körpers in der Gestalt:
\[\gamma=e_0\theta^{(0)}+e_1\theta^{(1)}+e_2\theta^{(2)}+\cdots+e_{\frac{1}{2}\varphi-1}\theta^{\left(\frac{1}{2}\varphi-1\right)}\] \NFolio{FR3}{202}mit Hilfe rationaler \(e\) darstellbar. Da mit \(\gamma\) auch:
\[\begin{gathered}\gamma\cdot\varepsilon^{\frac{1}{2}\varphi-1}=e_{\frac{1}{2}\varphi-1}+e_{\frac{1}{2}\varphi-2}\varepsilon+\cdots+e_1\varepsilon^{\frac{1}{2}\varphi-2}+e_0\varepsilon^{\frac{1}{2}\varphi-1}\\ +\cdots+e_{\frac{1}{2}\varphi-1}\varepsilon^{\varphi-2}\end{gathered}\]
ganz ist und die Zahlen 1, \(\varepsilon\), \(\varepsilon^{2}\), \(\cdots\), \(\varepsilon^{\varphi-1}\) eine Basis von \(\mathfrak{K}\) bilden, so folgt: \emph{Die \(\frac{1}{2}\varphi\) ganzen Zahlen} \Go{or-eq-545-8}{(8)} \emph{bilden eine Basis des umfassendsten reellen Teilers \(\mathfrak{k}\) des Kreiskörpers \(\mathfrak{K}\).}

Es sei jetzt \(\eta(\varepsilon)\) eine beliebige Einheit von \(\mathfrak{K}\). Dann ist auch \(\eta(\varepsilon^{-1})\) und damit auch der Quotient:
\[\EqKey{or-eq-547-9}\frac{\eta(\varepsilon)}{\eta(\varepsilon^{-1})}\tag{9}\]
eine Einheit von \(\mathfrak{K}\). Die zur letzteren konjugierten Einheiten sind:
\[\frac{\eta(\varepsilon^{l})}{\eta(\varepsilon^{-l})},\]
wo \(l\) ein System von \(\varphi(m)\mon{m}\) inkongruenten, gegen \(m\) teilerfremden Zahlen durchläuft. Alle diese Einheiten sind Zahlen des absoluten Betrages 1. Nach einem Satze von \Go{or-f-FR3-132}{S. 132} ist somit der Quotient \Go{or-eq-547-9}{(9)} eine Einheitswurzel von \(\mathfrak{K}\), also gleich \(\pm\varepsilon^{h}\) oder gleich \(\varepsilon^{h}\) mit rationalem ganzen \(h\), je nachdem \(m\) ungerade oder gerade ist. Da bei ungeradem \(m\) stets \(\varepsilon^{h+m}=\varepsilon^{h}\) ist und von den beiden Exponenten \(h\) und \((h+m)\) stets einer gerade ist, so können wir für die beliebig vorgelegte Einheit \(\eta(\varepsilon)\) von \(\mathfrak{K}\) die Gleichung ansetzen:
\[\EqKey{or-eq-547-10}\eta(\varepsilon)=\pm\varepsilon^{2h}\eta(\varepsilon^{-1}),\quad \eta(\varepsilon)=\varepsilon^{h}\eta(\varepsilon^{-1}),\tag{10}\]
je nachdem \(m\) ungerade oder gerade ist.

Ist erstlich \(m\) ungerade, so setzen wir:
\[\varepsilon^{-h}\eta(\varepsilon)=\zeta(\varepsilon),\quad \varepsilon^{h}\eta(\varepsilon^{-1})=\zeta(\varepsilon^{-1})\tag{11}\]
und finden aus \Go{or-eq-547-10}{(10)}:
\[\zeta(\varepsilon^{-1})=\pm\zeta(\varepsilon).\]
Gilt das untere Zeichen, so ist \(\zeta(\varepsilon)\) rein imaginär, und also ist:
\[\zeta'=-i\zeta(\varepsilon)\tag{12}\]
eine freilich nicht mehr in \(\mathfrak{K}\) enthaltene reelle Einheit, in der sich \(\eta(\varepsilon)\) in der Gestalt:
\[\eta(\varepsilon)=i\varepsilon^{h}\zeta'\tag{13}\]
darstellen läßt. Es läßt sich nun aber wenigstens stets dann, wenn \(m\) Potenz einer ungeraden Primzahl \(q\) ist, zeigen, daß das obere Zeichen gilt und also bereits \(\zeta(\varepsilon)\) reell ist. Sollte nämlich im Falle \(m=q^{\nu}\) das untere Zeichen gelten, so folgern wir, da \(\varepsilon\equiv 1 \pmod{1-\varepsilon}\) zutrifft, aus \Go{or-eq-547-10}{(10)}:
\[\eta(\varepsilon)\equiv\eta(1)\equiv-\eta(1)\equiv-\eta(\varepsilon),\quad 2\eta(\varepsilon)\equiv 0 \pmod{1-\varepsilon}.\]
Nun ist nach \Go{or-eq-527-5}{(5)} \Go{or-f-FR3-194}{S. 194} das Primideal \([1-\varepsilon]\) Teiler von \(q\) und also weder 2 noch die Einheit \(\eta(\varepsilon)\), also auch nicht das Produkt \(2\eta(\varepsilon)\) durch \((1-\varepsilon)\) teilbar. Die Annahme des unteren Zeichens ist also unhaltbar. \emph{Ist \(m\) die Potenz einer ungeraden Primzahl, so ist jede Einheit von \(\mathfrak{K}\) als} \NFolio{FR3}{203}\emph{Produkt einer Potenz von \(\varepsilon\) und einer reellen Einheit von \(\mathfrak{K}\), die also bereits im Körper \(\mathfrak{k}\) enthalten ist, darstellbar. Auch bei den übrigen ungeraden \(m\) ist jede Einheit von \(\mathfrak{K}\) als Produkt einer Einheitswurzel und einer reellen Einheit darstellbar; aber die Einheitswurzel kann vielleicht erst eine solche des Grades \(4m\) sein, so daß auch die reelle Einheit dann nicht mehr in \(\mathfrak{k}\) enthalten ist.}

Ist zweitens \(m\) gerade, so gilt die zweite Gleichung \Go{or-eq-547-10}{(10)}. Es folgt, wenn wir:
\[\varepsilon^{-\frac{1}{2}h}\eta(\varepsilon)=\zeta(\varepsilon),\quad \varepsilon^{\frac{1}{2}h}\eta(\varepsilon^{-1})=\zeta(\varepsilon^{-1})\]
setzen, für die Einheit \(\zeta\) die Gleichung:
\[\zeta(\varepsilon^{-1})=\zeta(\varepsilon),\tag{14}\]
so daß \(\zeta(\varepsilon)\) reell ist. Ist insbesondere \(m\) eine Potenz \(2^{\nu}\) von 2, so kann man zeigen, daß \(h\) gerade ist. Nehmen wir nämlich dem entgegen an, daß \(h\) ungerade sei, so gilt folgende Betrachtung: Wir stellen \(\eta(\varepsilon)\) ausführlich in der Gestalt dar:
\[\eta(\varepsilon)=\sum_{k=0}^{\varphi-1}e_k\varepsilon^{k}\]
und haben wegen der zweiten Gleichung \Go{or-eq-547-10}{(10)}:
\[\sum_{k=0}^{\varphi-1}e_k\varepsilon^{k}=\sum_{k'=0}^{\varphi-1}e_{k'}\varepsilon^{h-k'}.\]
Es gilt \(\varphi=\frac{1}{2}m=2^{\nu-1}\), und so oft:
\[k+k'\equiv h \pmod{\varphi}\]
ist, hat man \(e_k=e_{k'}\) oder \(e_k=-e_{k'}\). Durch diese Kongruenz werden die Indizes \(k\) und \(k'\) zu Paaren einander zugeordnet, und zwar (da \(h\) ungerade und \(\varphi\) gerade ist) stets ein gerades \(k\) mit einem ungeraden \(k'\) und umgekehrt, so daß kein \(k\) sich selbst entspricht. Man kann demnach \(\eta(\varepsilon)\) als ein Aggregat von Gliedern:
\[\EqKey{or-eq-549-15}e_k(\varepsilon^{k}\pm\varepsilon^{k'})\tag{15}\]
darstellen. Nun gilt aber:
\[\varepsilon^{k}\pm\varepsilon^{k'}=\varepsilon^{k}(1\pm\varepsilon^{h-2k})=\varepsilon^{k}(1\mp\varepsilon^{\varphi+h-2k}),\]
wo die Exponenten in den Klammern beide Male ungerade sind\Fn{Nur in den beiden letzten Seiten dieser Gleichung entsprechen einander die oberen sowie die unteren Zeichen.}. Demnach ist jedes Glied in \Go{or-eq-549-15}{(15)} und also auch die Einheit \(\eta(\varepsilon)\) durch den Primidealfaktor \([1-\varepsilon]\) von 2 teilbar, was mit der Eigenschaft von \(\eta(\varepsilon)\) als „Einheit“ unvereinbar ist. Somit ist \(h\) gerade, und wir haben den Satz: \emph{Ist \(m\) eine Potenz von 2, so ist jede Einheit von \(\mathfrak{K}\) als Produkt einer Potenz von \(\varepsilon\) und einer reellen Einheit von \(\mathfrak{K}\), die also auch schon in \(\mathfrak{k}\) enthalten ist, darstellbar. Ist \(m\) gerade, aber nicht Potenz von 2, so ist jede Einheit von \(\mathfrak{K}\) als Produkt einer reellen Einheit und einer Einheitswurzel darstellbar, die den Grad \(m\) oder auch den Grad \(2m\) haben} \NFolio{FR3}{204}\emph{kann; im letzteren Falle ist natürlich die reelle Einheit noch nicht in \(\mathfrak{K}\) enthalten.}

Unter Rückgang auf den \Sp{Dirichlet}schen Einheitensatz können wir leicht zu folgendem Ergebnis gelangen: \emph{Ist \(m\) Primzahlpotenz, so ist ein System von \(t\) Grundeinheiten des größten reellen Teilers \(\mathfrak{k}\) von \(\mathfrak{K}\) immer auch zugleich ein System von Grundeinheiten für den Kreiskörper \(\mathfrak{K}\) selbst.}

An den am Anfang des Paragraphen genannten Einheiten sind diese Angaben leicht zu bestätigen. Man kann aus diesen Einheiten durch Zusatz multiplikativer Einheitswurzeln stets reelle Einheiten herstellen. Ist nämlich \(m=q^{\nu}\) eine Primzahlpotenz, so hat man die Einheiten:
\[\eta=\frac{1-\varepsilon^{l}}{1-\varepsilon}=1+\varepsilon+\varepsilon^{2}+\cdots+\varepsilon^{l-1},\]
wo \(l\) nicht durch \(q\) teilbar sein soll. Für ungerades \(l\) schreiben wir:
\[\eta=\varepsilon^{\frac{l-1}{2}}\zeta,\quad \zeta=1+(\varepsilon+\varepsilon^{-1})+(\varepsilon^{2}+\varepsilon^{-2})+\cdots+\left(\varepsilon^{\frac{l-1}{2}}+\varepsilon^{-\frac{l-1}{2}}\right),\]
wo also \(\zeta\) in der Tat reell ist. Ist \(l\) gerade und also \(m\) ungerade, so setzen wir:
\[\eta=\varepsilon^{\frac{m+l-1}{2}}\zeta,\quad \zeta=\varepsilon^{\frac{m-l+1}{2}}+\varepsilon^{\frac{m-l+3}{2}}+\cdots+\varepsilon^{\frac{m+l-1}{2}},\]
wo \(\zeta\) wieder reell ist. Hat \(m\) mindestens zwei verschiedene rationale Primteiler, so ist \(\eta=1-\varepsilon^{l}\) mit einem zu \(m\) teilerfremden \(l\) eine Einheit, für die man die Darstellung findet:
\[\eta=i\varepsilon^{\frac{1}{2}l}\zeta,\quad \zeta=i\left(\varepsilon^{\frac{1}{2}l}-\varepsilon^{-\frac{1}{2}l}\right).\]
Daß im Falle eines Primzahlgrades \(m=q\) in:
\[\varepsilon+\varepsilon^{-1},\varepsilon^{2}+\varepsilon^{-2},\cdots,\varepsilon^{\frac{q-1}{2}}+\varepsilon^{-\frac{q-1}{2}}\]
\(\frac{1}{2}(q-1)\) konjugierte Einheiten vorliegen, folgt auch leicht direkt aus der Gleichung:
\[(\varepsilon+\varepsilon^{-1})(\varepsilon^{2}+\varepsilon^{-2})\cdots\left(\varepsilon^{\frac{q-1}{2}}+\varepsilon^{-\frac{q-1}{2}}\right)=(-1)^{\frac{q^{2}-1}{8}},\]
die man ohne Mühe durch Bestimmung des Absolutgliedes der Gleichung \Go{or-eq-545-6}{(6)} beweist. Aus vorstehender Relation erweisen sich diese Einheiten in Übereinstimmung mit dem \Sp{Dirichlet}schen Satze als voneinander abhängig.

\Head{\SecKey{2.1-s5}\HeadMark{2.1-h552}{§ 5. Algebraischer Charakter der Kreiskörper}§ 5. Algebraischer Charakter der Kreiskörper.}
Der Kreiskörper \(\mathfrak{K}=(\mathfrak{R},\varepsilon)\) der Einheitswurzeln \(m^{\text{ten}}\) Grades ist ein \Sp{Galois}scher Körper des Grades \(\varphi(m)\), und die Gruppe \(\mathfrak{G}_{\varphi}\) dieses Körpers wird geliefert von den \(\varphi(m)\) Substitutionen \(\varepsilon'=\varepsilon^{l}\), wo \(l\) die \(\varphi(m)\) gegen \(m\) teilerfremden Reste \(\mkern-8mu\mon{m}\) durchläuft. Diese Gruppe ist eine \Sp{Abel}sche oder kommutative Gruppe. Ein \Sp{Galois}scher Körper mit kommutativer Gruppe wird als ein „\Sp{Abel}scher Körper“ bezeichnet. Ist die Gruppe des \Sp{Abel}schen Körpers insbesondere zyklisch, so heißt der \NFolio{FR3}{205}Körper auch ein „zyklischer“. Im Anschluß an \GoV{I}{or-f-FR1-418}{I, 418} notieren wir den Satz: \emph{Der Kreiskörper \(\mathfrak{K}\) der Einheitswurzeln \(m^{\text{ten}}\) Grades ist stets ein Abelscher Körper; er ist insbesondere zyklisch stets und nur dann, wenn \(m\) Potenz einer ungeraden Primzahl oder das Doppelte einer solchen, oder wenn \(m\) gleich 4 ist}\Fn{Der Fall \(m=2\) kommt hier nicht in Betracht.}.

Ist \(m=2^{\nu}\) mit \(\nu>2\), so bilden nach \GoV{I}{or-f-FR1-327}{I, 327} die \(\varphi(m)=2^{\nu-1}\) Zahlen:
\[5,5^{2},5^{3},\cdots,5^{2^{\nu-2}}\equiv 1\text{ und }-5,-5^{2},-5^{3},\cdots,-5^{2^{\nu-2}}\equiv-1\]
ein System von \(\varphi(m)\mon{m}\) inkongruenten gegen \(m\) teilerfremden Zahlen. Die Gruppe \(\mathfrak{G}_{\varphi}\), die jetzt nicht mehr zyklisch ist, hat aber nach \GoV{I}{or-f-FR1-327}{I, 327} einen zyklischen Teiler \(\mathfrak{G}_{\frac{1}{2}\varphi}\) der Ordnung \(\frac{1}{2}\varphi=2^{\nu-2}\). Ihr gehört der umfassendste reelle Teiler \((\mathfrak{R},\varepsilon+\varepsilon^{-1})\) des Grades \(\frac{1}{2}\varphi\) von \(\mathfrak{K}\) zu, der also jetzt zyklisch ist. \emph{Durch Zusammensetzung dieses zyklischen Teilers mit dem quadratischen, und also gleichfalls zyklischen Körper \((\mathfrak{R},i)\) entsteht der zu \(m=2^{\nu}\) gehörende Gesamtkörper \(\mathfrak{K}\).}

Allgemein sei die Zerlegung von \(m\) in rationale Primfaktoren durch:
\[m=2^{\nu}\cdot p_1^{\nu_1}\cdot p_2^{\nu_2}\cdots p_{\varkappa}^{\nu_{\varkappa}}\]
gegeben, wo \(\nu\) eine nicht-negative und \(\nu_1\), \(\nu_2\), \(\cdots\), \(\nu_{\varkappa}\) positive ganze rationale Zahlen sind. Dann ergibt sich aus \GoV{I}{or-f-FR1-418}{I, 418} der Satz: \emph{Ist \(\nu=0\) oder 1, so kann man den Kreiskörper \(\mathfrak{K}\) der Einheitswurzeln \(m^{\text{ten}}\) Grades durch Zusammensetzung herstellen aus den zu \(p_1^{\nu_1}\), \(p_2^{\nu_2}\), \(\cdots\) gehörenden \(\varkappa\) Kreiskörpern der Grade \(\varphi(p_1^{\nu_1})\), \(\varphi(p_2^{\nu_2})\), \(\cdots\), die alle zyklisch sind. Ist \(\nu=2\), so tritt zu diesen zusammensetzenden Körpern noch \((\mathfrak{R},i)\), sowie für \(\nu>2\) neben \((\mathfrak{R},i)\) noch der reelle Körper:}
\[\left(\mathfrak{R},e^{\frac{\pi i}{2^{\nu-1}}}+e^{-\frac{\pi i}{2^{\nu-1}}}\right).\]
Auch diese letzteren Körper sind, wie bemerkt, zyklisch.

Nach \GoV{I}{or-f-FR1-321}{I, 321} ist jeder Teiler einer \Sp{Abel}schen Gruppe ein Normalteiler, und das zugehörige Komplement (die Quotientengruppe) ist wieder eine \Sp{Abel}sche Gruppe. Insbesondere ist jeder Teiler einer zyklischen Gruppe wieder ein zyklischer Normalteiler und auch das Komplement ist zyklisch. Da jeder Gruppenteiler einer \Sp{Abel}schen Gruppe normal ist, so ist jeder Körperteiler \(\mathfrak{k}\) eines \Sp{Abel}schen Körpers \(\mathfrak{K}\) wieder ein \Sp{Galois}scher Körper und insbesondere ein \Sp{Abel}scher, da das Gruppenkomplement kommutativ ist. Insbesondere ist jeder Teiler eines zyklischen Körpers wieder zyklisch. Der Grad des Körperteilers ist gleich dem Index des Gruppenteilers. \emph{Hiernach ist jeder Teiler des Kreiskörper\Sic{110} \(\mathfrak{K}\) der Einheitswurzeln \(m^{\text{ten}}\) Grades ein Abelscher Körper und insbesondere sicher ein zyklischer in den oben charakterisierten Fällen zyklischer Körper \(\mathfrak{K}\).}

Die Herstellung eines beliebigen Kreiskörpers \(\mathfrak{K}\) durch Zusammensetzung aus zyklischen Körpern kann man auch in folgender Art vollziehen: Nach \GoV{I}{or-f-FR1-314}{I, 314} kann man eine \Sp{Abel}sche Gruppe \(\mathfrak{G}_{\varphi}\) mittels einer \NFolio{FR3}{206}„Basis“ \(S_1\), \(S_2\), \(\cdots\), \(S_k\) erzeugen, wobei die Perioden der \(k\) erzeugenden Gruppenelemente \(S\) durchweg Primzahlpotenzen \(q_1^{\mu_1}\), \(q_2^{\mu_2}\), \(\cdots\), \(q_k^{\mu_k}\) sind und
\[q_1^{\mu_1}\cdot q_2^{\mu_2}\cdots q_k^{\mu_k}=\varphi\]
ist\Fn{Die Primzahlen \(q_1\), \(q_2\), \(\cdots\), \(q_k\) brauchen keineswegs durchweg verschieden zu sein.}. Es sei \(\mathfrak{G}_{\varphi}\) die Gruppe des \Sp{Abel}schen Körpers \(\mathfrak{K}\) vom Grade \(\varphi\). Die \((k-1)\) Gruppenelemente \(S_1\), \(S_2\), \(\cdots\), \(S_{i-1}\), \(S_{i+1}\), \(\cdots\), \(S_k\) erzeugen einen Normalteiler des Index \(q_i^{\mu_i}\), als dessen Komplement die aus \(S_i\) zu erzeugende zyklische Gruppe der Ordnung \(q_i^{\mu_i}\) gelten kann. Diesem Gruppenteiler entspricht als Körperteiler ein zyklischer Körper des Grades \(q_i^{\mu_i}\), dem \(\theta_i\) als primitive Zahl angehören möge. Der Gruppenbasis entsprechend bilden wir in dieser Weise im ganzen \(k\) zyklische Körper \((\mathfrak{R},\theta_1)\), \((\mathfrak{R},\theta_2)\), \(\cdots\), \((\mathfrak{R},\theta_k)\) der Grade \(q_1^{\mu_1}\), \(q_2^{\mu_2}\), \(\cdots\), \(q_k^{\mu_k}\). Nach bekannten Sätzen (vgl. \GoV{I}{or-f-FR1-96}{I, 96} und 360 ff.) kann man dann mit rationalen Zahlen \(a\) in der Gestalt:
\[a_1\theta_1+a_2\theta_2+\cdots+a_k\theta_k\]
eine primitive Zahl des Gesamtkörpers \(\mathfrak{K}\) herstellen. Es folgt: \emph{Der Abelsche Körper \(\mathfrak{K}\) kann durch Zusammensetzung aus \(k\) zyklischen Körper\Sic{111} der Primzahlpotenzgrade \(q_1^{\mu_1}\), \(q_2^{\mu_2}\), \(\cdots\), \(q_k^{\mu_k}\) hergestellt werden.}

Der Begriff des Kreiskörpers wird jetzt in der Art erweitert, daß auch jeder Teiler eines im bisherigen Sinne gemeinten Kreiskörpers fortan als „Kreiskörper“ bezeichnet wird. Wir können dann zunächst sagen, \emph{daß durch Zusammensetzung irgend zweier Kreiskörper \(\mathfrak{K}_1\) und \(\mathfrak{K}_2\) stets wieder ein Kreiskörper entsteht.} Sind nämlich \(\mathfrak{K}_1\) und \(\mathfrak{K}_2\) als Teiler in den Kreiskörpern der Einheitswurzeln der Grade \(m_1\) und \(m_2\) (im bisherigen Sinne verstanden) enthalten, so findet sich der aus \(\mathfrak{K}_1\) und \(\mathfrak{K}_2\) zusammengesetzte Körper jedenfalls im Kreiskörper der Einheitswurzeln des Grades \(m_1\cdot m_2\). Eine selbstverständliche Folge der bisherigen Betrachtung ist der Satz: \emph{Jeder Kreiskörper im erweiterten Sinne ist ein Abelscher Körper.} \Sp{Kronecker}\Fn{„Über die algebraisch auflösbaren Gleichungen“, Berl. Ber. von 1852\Sic{112}. „Über \Sp{Abel}sche Gleichungen“, Berl. Ber. von 1877.} hat die Behauptung aufgestellt, \emph{daß auch umgekehrt jeder im absoluten Sinne, d. h. bezüglich des rationalen Körpers Abelsche Körper ein Kreiskörper sei}\Fn{Im Sinne der Gleichungstheorie kann man auch sagen: Die im rationalen Körper \Sp{Abel}schen Gleichungen werden gerade genau durch die Kreisteilungsgleichungen und ihre rationalen Resolventen erschöpft.}. Den ersten Beweis dieser \Sp{Kronecker}schen Behauptung erbrachte H. \Sp{Weber}\Fn{„Theorie der \Sp{Abel}schen Zahlkörper“, Acta mathem. Bde. 8 und 9 (1886 und 1887).} unter Anwendung transzendenter Hilfsmittel; ein rein algebraischer bzw. arithmethischer\Sic{113} Beweis gelang \Sp{Hilbert}\Fn{„Ein neuer Beweis des \Sp{Kronecker}schen Fundamentalsatzes über \Sp{Abel}sche Zahlkörper“, Götting. Nachr. von 1896.}. Die neuere Fortentwicklung des Gegenstandes verdankt \NFolio{FR3}{207}man den Arbeiten von \Sp{Furtwängler} und \Sp{Takagi} über die allgemeine Theorie der relativ-\Sp{Abel}schen Körper und der Klassenkörper\Fn{Über diese Gegenstände und die in Betracht kommende Literatur wird verwiesen auf H. \Sp{Hasse} „Bericht über neuere Untersuchungen und Probleme aus der Theorie der algebraischen Zahlkörper“, Jahresber. d. D. Mathem. Vereinig. von 1926 und 1927.}.

Im Falle einer ungeraden Primzahl \(m=p\) sind die gesamten zugehörigen Kreiskörper und für jeden eine Körperbasis sofort angebbar, da wir auf die in \GoV{I}{or-f-FR1-418}{I, 418} ff. gegebenen Entwicklungen zurückkommen. Verstehen wir unter \(w\) eine „primitive Kongruenzwurzel“ \(\mkern-8mu\mon{p}\) (vgl. die Note in \GoV{I}{or-f-FR1-418}{I, 418}), so bilden die Zahlen \(w^{0}=1\), \(w\), \(w^{2}\), \(\cdots\), \(w^{p-2}\) ein System von \((p-1)\) gegen \(p\) teilerfremden \(\mkern-8mu\mon{p}\) inkongruenten Zahlen. Die \((p-1)\) primitiven \(p^{\text{ten}}\) Einheitswurzeln sind:
\[\EqKey{or-eq-559-1}\varepsilon,\varepsilon^{w},\varepsilon^{w^{2}},\cdots,\varepsilon^{w^{p-2}},\tag{1}\]
die sich in dieser Anordnung zyklisch permutieren, falls wir die erzeugende Transformation \(S(\varepsilon)=\varepsilon^{w}\) der in diesem Falle zyklischen Gruppe \(\mathfrak{G}_{p-1}\) des zugehörigen Kreiskörpers \(\mathfrak{K}\) ausüben.

Ein beliebiger Gruppenteiler \(\mathfrak{G}_{\mu}\) hat eine in \((p-1)\) aufgehende Ordnung \(\mu\). Setzt man \(p-1=\mu t\), so ist \(t\) der Index des Teilers \(\mathfrak{G}_{\mu}\). Ist \(S^{\nu}\) eine Transformation der \(\mathfrak{G}_{\mu}\), so ist \(S^{\mu\cdot\nu}=1\) und also \(\mu\cdot\nu\) durch \(p-1=\mu t\) teilbar. Mithin ist \(t\) Divisor von \(\nu\). Alle Transformationen der \(\mathfrak{G}_{\mu}\) finden sich also in der Reihe:
\[\EqKey{or-eq-560-2}S_0=S^{0}=1,S^{t},S^{2t},\cdots,S^{(\mu-1)t},\tag{2}\]
und da dies gerade \(\mu\) Transformationen sind, die auch wirklich einen Teiler bilden, so hat man für jeden Divisor \(\mu\) von \((p-1)\) einen und nur einen Gruppenteiler \(\mathfrak{G}_{\mu}\), bestehend aus den Transformationen \Go{or-eq-560-2}{(2)}.

An Stelle von 1, \(\varepsilon\), \(\varepsilon^{2}\), \(\cdots\), \(\varepsilon^{p-2}\) kann man auch die \((p-1)\) Zahlen \Go{or-eq-559-1}{(1)} als Basis von \(\mathfrak{K}\) benutzen, da 1 gleich der negativ genommenen Summe der \((p-1)\) konjugierten Zahlen \Go{or-eq-559-1}{(1)} ist. Jede ganze Zahl \(\alpha\) aus \(\mathfrak{K}\) ist somit in der Gestalt:
\[\alpha=b_0\varepsilon+b_1\varepsilon^{w}+b_2\varepsilon^{w^{2}}+\cdots+b_{p-2}\varepsilon^{w^{p-2}}\tag{3}\]
mittels rationaler ganzer Zahlen \(b\) darstellbar. Soll diese Zahl dem zum Gruppenteiler \(\mathfrak{G}_{\mu}\) gehörenden Körperteiler \(\mathfrak{k}\) des Grades \(t\) angehören, so muß sie durch die Transformationen \Go{or-eq-560-2}{(2)} in sich übergeführt werden, woraus sich für die Zahlen \(b\) die Gleichungen ergeben:
\[b_k=b_{k+t}=b_{k+2t}=b_{k+3t}=\cdots=b_{k+(\mu-1)t},\quad k=0,1,2,\cdots,t-1.\]
Führen wir demnach die \(t\) in \GoV{I}{or-f-FR1-419}{I, 419} unter (9) erklärten \(\mu\)-gliedrigen „Perioden“ der Einheitswurzeln \(p^{\text{ten}}\) Grades:
\[\EqKey{or-eq-561-4}\left\{\begin{aligned}\theta_0&=\varepsilon+\varepsilon^{w^{t}}+\varepsilon^{w^{2t}}+\cdots+\varepsilon^{w^{(\mu-1)t}},\\ \theta_1&=\varepsilon^{w}+\varepsilon^{w^{t+1}}+\varepsilon^{w^{2t+1}}+\cdots+\varepsilon^{w^{(\mu-1)t+1}},\\ \hdotsfor{2}\\ \theta_{t-1}&=\varepsilon^{w^{t-1}}+\varepsilon^{w^{2t-1}}+\varepsilon^{w^{3t-1}}+\cdots+\varepsilon^{w^{\mu t-1}}\end{aligned}\right.\tag{4}\] \NFolio{FR3}{208}wieder ein, so ist jede ganze Zahl \(\alpha\) von \(\mathfrak{k}\) mittels rationaler ganzer \(a\) in der Gestalt:
\[\alpha=a_0\theta_0+a_1\theta_1+a_2\theta_2+\cdots+a_{t-1}\theta_{t-1}\tag{5}\]
darstellbar. Wir notieren den Satz: \emph{Für jeden Divisor \(t\) von \((p-1)\) gibt es einen und nur einen Körperteiler \(\mathfrak{k}\) des Grades \(t\) von \(\mathfrak{K}\), der die \(t\) konjugierten Zahlen} \Go{or-eq-561-4}{(4)}, \emph{also die \(\mu\)-gliedrigen Perioden der Einheitswurzeln \(p^{\text{ten}}\) Grades zu einer Basis hat.}

Der in jedem Falle auftretende Divisor \(t=\frac{1}{2}(p-1)\) liefert den schon \Go{or-f-FR3-201}{S. 201} betrachteten umfassendsten reellen Körperteiler \(\mathfrak{k}\) mit der Basis:
\[\EqKey{or-eq-562-6}\varepsilon+\varepsilon^{-1},\quad \varepsilon^{2}+\varepsilon^{-2},\quad \cdots,\quad \varepsilon^{\frac{1}{2}(p-1)}+\varepsilon^{-\frac{1}{2}(p-1)},\tag{6}\]
deren Zahlen die Wurzeln der ganzzahligen Gleichung sind:
\[\left\{\begin{aligned}&x^{t}+x^{t-1}-(t-1)x^{t-2}-(t-2)x^{t-3}+\frac{(t-2)(t-3)}{1\cdot 2}x^{t-4}\\ &\quad+\frac{(t-3)(t-4)}{1\cdot 2}x^{t-5}-\frac{(t-3)(t-4)(t-5)}{1\cdot 2\cdot 3}x^{t-6}-\cdots=0.\end{aligned}\right.\tag{7}\]
Schreibt man für die hier links stehende Funktion ankürzend\Sic{114} \(F(x)\), so hat man als Beziehung zur Funktion:
\[f(x)=x^{p-1}+x^{p-2}+\cdots+x+1\tag{8}\]
die Gleichung:
\[f(x)=x^{\frac{1}{2}(p-1)}\cdot F\left(x+\frac{1}{x}\right),\]
aus der man für:
\[\varepsilon=e^{\frac{2i\pi}{p}},\quad \theta=\varepsilon+\varepsilon^{-1}\]
ohne Mühe folgert:
\[\EqKey{or-eq-562-9}f'(\varepsilon)=\varepsilon^{\frac{1}{2}(p-1)}(1-\varepsilon^{-2})\cdot F'(\theta).\tag{9}\]
Beziehen sich die Normen \(N\) und \(\mathsf{N}\) auf die Körper \(\mathfrak{K}\) und \(\mathfrak{k}\), so gilt zunächst, da \(\mathfrak{k}\) reell ist und also positive Grundzahl \(\mathbf{d}\) hat:
\[\mathbf{d}=|\mathsf{N}\left(F'(\theta)\right)|.\tag{10}\]
Da \(\theta\) durch \(S^{\frac{1}{2}(p-1)}\) in sich transformiert wird, hat man weiter:
\[N\left(F'(\theta)\right)=\mathsf{N}\left(F'(\theta)\right)^{2}=\mathbf{d}^{2}.\]
Aus \Go{or-eq-562-9}{(9)} folgt aber mit Benutzung von \Go{or-eq-520-3}{(3)} \Go{or-f-FR3-190}{S. 190} für die Grundzahl \(\mathbf{D}\) von \(\mathfrak{K}\):
\[(-1)^{\frac{1}{2}(p-1)}p^{p-2}=\mathbf{D}=N\left(f'(\varepsilon)\right)=N(1-\varepsilon^{-2})N\left(F'(\theta)\right)=p\cdot N\left(F'(\theta)\right),\]
woraus man die positive Zahl \(\mathbf{d}\) berechnet. Wir notieren den Satz: \emph{Der umfassendste reelle Teiler \(\mathfrak{k}\) von \(\mathfrak{K}\) hat den Grad \(\frac{1}{2}(p-1)\), die Basis} \Go{or-eq-562-6}{(6)} \emph{und die Grundzahl:}
\[\mathbf{d}=p^{\frac{1}{2}(p-3)}.\tag{11}\]

\NFolio{FR3}{209}Weiter tritt bei jedem \(p\) der Divisor \(\frac{1}{2}(p-1)\) von \((p-1)\) auf, der einen quadratischen Kreiskörper \(\mathfrak{k}\) der Basis:
\[\left\{\begin{aligned}\theta_0&=\varepsilon+\varepsilon^{w^{2}}+\varepsilon^{w^{4}}+\cdots+\varepsilon^{w^{p-3}},\\ \theta_1&=\varepsilon^{w}+\varepsilon^{w^{3}}+\varepsilon^{w^{5}}+\cdots+\varepsilon^{w^{p-2}}\end{aligned}\right.\tag{12}\]
liefert. Die näheren Angaben sind bereits in \GoV{I}{or-f-FR1-424}{I, 424} ff. entwickelt. Man hat als Ergebnis: \emph{Ist \(p\equiv 1 \pmod{4}\), so ist der quadratische Kreiskörper durch die Gleichung:}
\[x^{2}+x-\frac{1}{4}(p-1)=0\tag{13}\]
\emph{erklärbar; \(\mathfrak{k}\) ist reell, hat die Basis:}
\[\theta_0=\frac{-1+\sqrt{p}}{2},\quad \theta_1=\frac{-1-\sqrt{p}}{2}\tag{14}\]
\emph{und die Grundzahl:}
\[\mathbf{d}=p.\tag{15}\]
\emph{Ist hingegen \(p\equiv 3 \pmod{4}\), so ist der nunmehr nicht reelle quadratische Kreiskörper durch die Gleichung:}
\[x^{2}+x+\frac{1}{4}(p+1)=0\tag{16}\]
\emph{erklärbar, er hat die Basis:}
\[\theta_0=\frac{-1+i\sqrt{p}}{2},\quad \theta_1=\frac{-1-i\sqrt{p}}{2}\tag{17}\]
\emph{und die Grundzahl:}
\[\mathbf{d}=-p,\tag{18}\]
\emph{wobei \(\sqrt{p}\) stets positiv zu nehmen ist.}

\Head{\SecKey{2.1-s6}\HeadMark{2.1-h564}{§ 6. Primideale ersten Grades im Kreiskörper K\_m}§ 6. Primideale ersten Grades im Kreiskörper \(\mathfrak{K}_m\).}
Wir kehren zu dem in \Go{or-2.1-s3}{§ 3} betrachteten Kreiskörper \(\mathfrak{K}_m\) der Einheitswurzeln eines beliebigen Grades \(m\) zurück. Nach einem \Go{or-f-FR3-198}{S. 198} ausgesprochenen Satze ist eine in \(m\) nicht aufgehende rationale Primzahl \(p\) in \(\mathfrak{K}_m\) stets und nur dann in ein Produkt von \(\varphi(m)\) verschiedenen Primidealen ersten Grades zerfällbar, wenn \(p\equiv 1 \pmod{m}\) zutrifft. Wir nehmen das Bestehen dieser Kongruenz an, schreiben:
\[p-1=m.m'\tag{1}\]
und bezeichnen die Primidealzerlegung von \(p\) in \(\mathfrak{K}\) durch:
\[\EqKey{or-eq-565-2}[p]=\prod_{l}\mathfrak{p}_l,\tag{2}\]
wo der Index \(l\) die \(\varphi(m)\) gegen \(m\) teilerfremden Zahlen der Reihe 1, 2, \(\cdots\), \(m-1\) durchlaufen soll.

Da das einzelne dieser Primideale \(\mathfrak{p}\) vom ersten Grade ist, so ist jede ganze Zahl von \(\mathfrak{K}_m\mon{\mathfrak{p}}\) mit einer ganzen rationalen Zahl kongruent. Insbesondere gelte:
\[\varepsilon\equiv a \pmod{\mathfrak{p}},\]
wo \(a\) rational und ganz ist. Durch Erheben zur \(m^{\text{ten}}\) Potenz folgt:
\[a^{m}\equiv\varepsilon^{m}=1 \pmod{\mathfrak{p}},\quad a^{m}\equiv 1 \pmod{p}.\] \NFolio{FR3}{210}Da \(a\not\equiv 0 \pmod{p}\) ist, dürfen wir \(a\equiv w^{h} \pmod{p}\) setzen, unter \(w\) die schon in \Go{or-2.1-s5}{§ 5} benutzte primitive Kongruenzwurzel \(\mkern-8mu\mon{p}\) verstanden. Dann ist:
\[w^{hm}\equiv 1 \pmod{p},\quad hm\equiv 0 \pmod{p-1},\]
also \(h\) ein Vielfaches von \(m'=\frac{p-1}{m}\). Wir schreiben:
\[\EqKey{or-eq-566-3}\varepsilon\equiv w^{-l\frac{p-1}{m}} \pmod{\mathfrak{p}},\tag{3}\]
unter \(l\) eine rationale ganze Zahl aus der Reihe 1, 2, 3, \(\cdots\), \(m-1\) verstanden. Diese Zahl \(l\) ist notwendig teilerfremd gegen \(m\). Wäre dies nämlich nicht der Fall, so wäre bereits eine der Potenzen \(\varepsilon\), \(\varepsilon^{2}\), \(\cdots\), \(\varepsilon^{m-1}\mon{\mathfrak{p}}\) mit 1 kongruent, was nicht zutrifft\Fn{Die Zahlen \(1-\varepsilon\), \(1-\varepsilon^{2}\), \(\cdots\), \(1-\varepsilon^{m-1}\) gehen, soweit sie nicht überhaupt Einheiten (und also durch \(p\) nicht teilbar) sind, in \(m\) auf (vgl. \Go{or-f-FR3-194}{S. 194}), sind also nicht durch \(\mathfrak{p}\) teilbar.}. Man übe nun diejenige Transformation der Gruppe \(\mathfrak{G}_{\varphi(m)}\) des Körpers \(\mathfrak{K}_m\) aus, bei der \(\varepsilon\) in \(\varepsilon^{l}\) übergeht. Wird hierbei \(\mathfrak{p}\) in das konjugierte Primideal \(\mathfrak{p}'\) transformiert, so folgt aus \Go{or-eq-566-3}{(3)}:
\[\varepsilon^{l}\equiv w^{-l\frac{p-1}{m}} \pmod{\mathfrak{p}'}.\]
Wir erheben zur Potenz des aus \(l\cdot l'\equiv 1 \pmod{m}\) zu berechnenden Exponenten \(l'\) und nennen das Primideal \(\mathfrak{p}'\) fortan \(\mathfrak{p}_1\)\Fn{Über die Verteilung der Bezeichnungen \(\mathfrak{p}_l\) auf die \(\varphi(m)\) konjugierten Ideale \(\mathfrak{p}\), ist noch nichts festgesetzt.}. Dann gilt:
\[\varepsilon\equiv w^{-\frac{p-1}{m}} \pmod{\mathfrak{p}_1}.\]
Die Transformation der \(\mathfrak{G}_{\varphi(m)}\), die \(\varepsilon\) in \(\varepsilon^{l}\) überführt, möge nun \(\mathfrak{p}_1\) in das mit \(\mathfrak{p}_l\) zu bezeichnende Primideal überführen. Dann gilt für alle \(\varphi(m)\) Indizes \(l\) die Kongruenz:
\[\EqKey{or-eq-566-4}\varepsilon\equiv w^{-l'\frac{p-1}{m}} \pmod{\mathfrak{p}_l},\quad l\cdot l'\equiv 1 \pmod{m}.\tag{4}\]

Man gehe nun auf das Theorem von \Go{or-f-FR3-57}{S. 57} zurück. Nach diesem zerfällt die linke Seite \(f(x)\) der Kreisteilungsgleichung des Grades \(\varphi(m)\), der die primitiven Einheitswurzeln \(m^{\text{ten}}\) Grades genügen, \(\mkern-8mu\mon{p}\) in \(\varphi(m)\) lineare primäre Primfunktionen. Das fragliche Theorem ergibt den Satz: \emph{Gilt für die rationale Primzahl \(p\) die Kongruenz \(p\equiv 1 \pmod{m}\), so zerfällt die linke Seite \(f(x)\) der Kreisteilungsgleichung \(\varphi(m)^{\text{ten}}\) Grades \(\mkern-8mu\mon{p}\) in das Produkt der \(\varphi(m)\) primären linearen Primfunktionen:}
\[f(x)\equiv\prod_{l'}(x-w^{-l'm'}) \pmod{p},\quad m\cdot m'=p-1.\tag{5}\]
\emph{Entsprechend zerfällt die Primzahl \(p\) bzw. das Hauptideal \([p]\) im Kreiskörper \(\mathfrak{K}_m\) in ein Produkt\Sic{115} \(\varphi(m)\) verschiedenen Primidealen ersten Grades \(\mathfrak{p}_l\), die wir als größte gemeinschaftliche Teiler:}
\[\begin{gathered}\mathfrak{p}_l=[p,\varepsilon-w^{-l'm'}],\\ l\cdot l'\equiv 1 \pmod{m},\quad m\cdot m'=p-1\end{gathered}\tag{6}\]
\emph{der Zahlen \(p\) und \((\varepsilon-w^{-l'm'})\) erklären können.}

\NFolio{FR3}{211}\Head{\SecKey{2.1-s7}\HeadMark{2.1-h568}{§ 7. Lagrangesche Solventen und Primideale ersten Grades von K\_m}§ 7. Lagrangesche Solventen und Primideale ersten Grades von \(\mathfrak{K}_m\).}
Die letzten Entwicklungen stehen im Zusammenhang mit den Rechnungen, die in \GoV{I}{or-f-FR1-429}{I, 429} ff. über die „\Sp{Lagrange}schen Solventen“ des Kreiskörpers \(\mathfrak{K}_p\) der Einheitswurzeln \(p^{\text{ten}}\) Grades angestellt sind. Wir verstehen jetzt unter \(\gamma\) eine primitive \(p^{\text{te}}\) Einheitswurzel\Fn{Die Bezeichnungen haben hier gegenüber \GoV{I}{or-f-FR1-429}{I, 429} ff. mehrfach modifiziert werden müssen, um Anschluß an die bisherigen Bezeichnungen zu gewinnen.} und unter \(\alpha\) eine primitive Einheitswurzel des Grades \((p-1)\); \(w\) hat die bisherige Bedeutung einer primitiven Kongruenzwurzel \(\mkern-8mu\mon{p}\), und ebenso behalten \(\varepsilon\), \(m\) und \(m'\) ihre bisherige Bedeutung.

Die \((p-1)\) zu \(\mathfrak{K}_p\) gehörenden \Sp{Lagrange}schen Solventen sind dann nach \GoV{I}{or-f-FR1-429}{I, 429} durch:
\[\EqKey{or-eq-570-1}(\alpha^{\mu},\gamma)=\sum_{\varkappa=0}^{p-2}\alpha^{\mu\varkappa}\gamma^{w^{\varkappa}},\quad \mu=0,1,2,\cdots,p-2\tag{1}\]
gegeben und können, wenn wir wieder:
\[w^{\varkappa}\equiv k \pmod{p}\]
schreiben, nach \GoV{I}{or-xq-429-4}{(4)} in \GoV{I}{or-f-FR1-429}{I, 429} auch durch:
\[(\alpha^{\mu},\gamma)=\sum_{k=1}^{p-1}\alpha^{\mu\operatorname{ind}k}\gamma^{k}\tag{2}\]
dargestellt werden. Diese \((p-1)\) Solventen sind ganze Zahlen des Kreiskörpers \(\mathfrak{K}_{p(p-1)}\) der Einheitswurzeln \(p(p-1)^{\text{ten}}\) Grades. Doch kann die einzelne unter ihnen auch bereits in einem echten Teiler dieses Körpers auftreten. Ist insbesondere \(\mu\) ein Vielfaches von \(m'\), so setze man\Fn{Um mit den bisherigen Formeln genau in Übereinstimmung zu bleiben, denken wir \(\alpha=e^{\frac{2i\pi}{p-1}}\) gewählt.}:
\[\mu=m'\cdot\nu,\quad \alpha^{m'}=\varepsilon,\quad \alpha^{\mu}=\varepsilon^{\nu}\tag{3}\]
und hat in \(\varepsilon\) die bisher benutzte primitive Einheitswurzel \(m^{\text{ten}}\) Grades. Die Solvente \Go{or-eq-570-1}{(1)} zieht sich in den \(m\)-gliedrigen durch \((\varepsilon^{\nu},\theta)\) zu bezeichnenden Ausdruck:
\[\EqKey{or-eq-570-4}(\alpha^{m'\nu},\gamma)=(\varepsilon^{\nu},\theta)=\theta_0+\varepsilon^{\nu}\theta_1+\varepsilon^{2\nu}\theta_2+\cdots+\varepsilon^{(m'-1)\nu}\theta_{m'-1}\Sic{116}\tag{4}\]
für \(\nu=0\), 1, 2, \(\cdots\), \(m-1\) zusammen, wo die \(\theta\) wie \Go{or-f-FR3-207}{S. 207} ff. die \(m\)\Sic{117}-gliedrigen Perioden in \(\mathfrak{K}_p\) sind. Diese ganzen Zahlen \((\varepsilon^{\nu},\theta)\) sind bereits in demjenigen Kreiskörper enthalten, der durch Zusammensetzung aus \(\mathfrak{K}_m\) mit dem zum Divisor \(m'\) von \((p-1)\) gehörenden Teiler \(\mathfrak{k}\) von \(\mathfrak{K}_p\) entsteht. Die Solvente mit \(\mu=0\), nämlich \((\alpha^{0},\gamma)=(1,\gamma)=-1\), gehört sogar schon dem rationalen Körper an.

Wir erinnern nun an einige in \GoV{I}{or-f-FR1-429}{I, 429} ff. aufgestellte Gleichungen für die Solventen. Ist \(\mu\not\equiv 0 \pmod{p-1}\), so gilt nach \GoV{I}{or-eq-1221-7}{(7)} in \GoV{I}{or-f-FR1-430}{I, 430}:
\[(\alpha^{\mu},\gamma)\cdot(\alpha^{-\mu},\gamma)=(-1)^{\mu}p\tag{5}\] \NFolio{FR3}{212}und insbesondere, wenn \(m'\nu\not\equiv 0 \pmod{p-1}\), also \(\nu\not\equiv 0 \pmod{m}\) ist (vgl. \GoV{I}{or-eq-1227-15}{(15)} in \GoV{I}{or-f-FR1-432}{I, 432}):
\[\EqKey{or-eq-571-6}(\varepsilon^{\nu},\theta)\cdot(\varepsilon^{-\nu},\theta)=(-1)^{m'\nu}p.\tag{6}\]
Hier liegen Zerlegungen von \(p\) je in zwei ganzzahlige Faktoren allerdings noch nicht im Körper \(\mathfrak{K}_m\) vor.

In den genannten Entwicklungen des ersten Bandes treten weiter die Ausdrücke auf:
\[\EqKey{or-eq-572-7}\psi_{\mu,\nu}(\alpha)=\sum_{k=1}^{p-2}\alpha^{\nu\operatorname{ind}k-(\mu+\nu)\operatorname{ind}(k+1)}.\tag{7}\]
Sie gehören stets dem Körper \(\mathfrak{K}_{p-1}\) an, insbesondere aber bereits dem Körper \(\mathfrak{K}_m\), falls \(\mu\) und \(\nu\) zugleich durch \(m'\) teilbar sind. Setzen wir speziell:
\[\mu=\sigma m',\quad \nu=m',\]
so erhalten wir (vgl. \GoV{I}{or-eq-1227-16}{(16)} und \GoV{I}{or-eq-1227-19}{(19)} in \GoV{I}{or-f-FR1-432}{I, 432}) die durch das Symbol \(\psi_{\sigma}(\varepsilon)\) mit einfachem Index zu bezeichnende ganze Zahl von \(\mathfrak{K}_m\):
\[\EqKey{or-eq-572-8}\psi_{\sigma m',m'}(\alpha)=\psi_{\sigma}(\varepsilon)=\sum_{k=1}^{p-2}\varepsilon^{\operatorname{ind}k-(\sigma+1)\operatorname{ind}(k+1)},\quad \sigma=1,2,3,\cdots,m-2\text{\FnM{or7}}.\tag{8}\]\FnT{or7}{Die Zahl \(m\) ist stets \(>2\).}
Gilt \(\mu\not\equiv 0\), \(\nu\not\equiv 0\), \(\mu+\nu\not\equiv 0 \pmod{p-1}\), so besteht nach \GoV{I}{or-eq-1225-12}{(12)} in \GoV{I}{or-f-FR1-431}{I, 431} die Regel:
\[\psi_{\mu\nu}(\alpha)\cdot\psi_{\mu\nu}(\alpha^{-1})=p\tag{9}\]
und also insbesondere:
\[\EqKey{or-eq-572-10}\psi_{\sigma}(\varepsilon)\cdot\psi_{\sigma}(\varepsilon^{-1})=p,\tag{10}\]
da \(\sigma\not\equiv 0\), \(\sigma\not\equiv 0 \pmod{p-1}\Sic{118}\) angenommen wurde. In \Go{or-eq-572-10}{(10)} liegt eine Zerlegung von \(p\) in zwei ganzzahlige Faktoren des Körpers \(\mathfrak{K}_m\) vor.

Die Gleichung \GoV{I}{or-eq-1236-2}{(2)} in \GoV{I}{or-f-FR1-436}{I, 436} liefert weiter für die in \Go{or-eq-570-4}{(4)} erklärte Solvente \((\varepsilon,\theta)\) die Regel:
\[(\varepsilon,\theta)^{\tau}=\psi_1(\varepsilon)\psi_2(\varepsilon)\cdots\psi_{\tau-1}(\varepsilon)\cdot(\varepsilon^{\tau},\theta),\quad \tau=2,3,\cdots,m-1.\tag{11}\]
Setzt man \(\tau=m-1\) und fügt rechts und links den Faktor \((\varepsilon,\theta)\) hinzu, so ergibt sich mit Benutzung der aus \Go{or-eq-571-6}{(6)} folgenden Gleichung:
\[(\varepsilon^{m-1},\theta)\cdot(\varepsilon,\theta)=(\varepsilon,\theta)\cdot(\varepsilon^{-1},\theta)=(-1)^{m'}p=(-1)^{\frac{p-1}{m}}\cdot p\]
als Zerlegung der \(m^{\text{ten}}\) Potenz der Solvente \((\varepsilon,\theta)\):
\[\EqKey{or-eq-573-12}(\varepsilon,\theta)^{m}=(-1)^{\frac{p-1}{m}}p\cdot\psi_1(\varepsilon)\psi_2(\varepsilon)\cdots\psi_{m-2}(\varepsilon).\tag{12}\]
Die \(m^{\text{te}}\) Potenz der Solvente \((\varepsilon,\theta)\) ist hiernach im Kreiskörper \(\mathfrak{K}_m\) enthalten.

Die \(\varphi(m)\) Primidealteiler von \(p\) im Körper \(\mathfrak{K}_m\) sind alle verschieden. Zufolge \Go{or-eq-572-10}{(10)} ist jede der ganzen Zahlen \(\psi_1(\varepsilon)\), \(\psi_2(\varepsilon)\), \(\cdots\), \(\psi_{m-2}(\varepsilon)\) von \(\mathfrak{K}_m\) bzw. jedes der Hauptideale \([\psi_1(\varepsilon)]\), \([\psi_2(\varepsilon)]\), \(\cdots\), \([\psi_{m-2}(\varepsilon)]\) in \(\mathfrak{K}_m\) ein Teilprodukt des in \Go{or-eq-565-2}{(2)} \Go{or-f-FR3-209}{S. 209} rechts stehenden Produktes. Es soll festgestellt werden, durch welche Primideale \(\mathfrak{p}_l\) das einzelne Hauptideal \([\psi_{\sigma}(\varepsilon)]\) teilbar ist.

\NFolio{FR3}{213}Zu diesem Zwecke verstehen wir unter \(\mu\) und \(\nu\) zwei Zahlen aus der Reihe 1, 2, 3, \(\cdots\), \(p-2\), für die \(\mu+\nu\not\equiv 0 \pmod{p-1}\) gilt, und erklären entsprechend der Gleichung \Go{or-eq-572-7}{(7)} den Ausdruck \(\psi_{\mu,\nu}(w)\) für die primitive Kongruenzwurzel \(w\mon{p}\) durch:
\[\EqKey{or-eq-575-13}\psi_{\mu,\nu}(w)=\sum_{k=1}^{p-2}w^{\nu\operatorname{ind}k+\lambda\operatorname{ind}(k+1)},\tag{13}\]
wo \(\lambda\) folgende Bedeutung hat:
\[\left\{\begin{aligned}\lambda&=p-1-\mu-\nu\quad\text{ für }\mu+\nu<p-1,\\ \lambda&=2p-2-\mu-\nu\quad\text{ für }\mu+\nu>p-1.\end{aligned}\right.\tag{14}\]
Da:
\[w^{\nu\operatorname{ind}k}\equiv k^{\nu},\quad w^{\lambda\operatorname{ind}(k+1)}\equiv(k+1)^{\lambda} \pmod{p}\]
gilt, so findet man:
\[\psi_{\mu\nu}(w)\equiv\sum_{k=1}^{p-1}k^{\nu}(k+1)^{\lambda} \pmod{p}\text{\FnM{or8}}.\]\FnT{or8}{Die Summe durfte bis \(k=p-1\) ausgedehnt werden, da für diesen Wert \(k\) das Summenglied \(\mkern-8mu\mon{p}\) mit 0 kongruent ist.}
Durch binomische Entwicklung von \((k+1)^{\lambda}\) folgt:
\[\psi_{\mu\nu}(w)\equiv\sum_{k=1}^{p-1}\left[k^{\nu}\sum_{h=0}^{\lambda}\binom{\lambda}{h}k^{h}\right] \pmod{p},\]
sowie durch Umkehrung der Summationsfolge:
\[\psi_{\mu\nu}(w)\equiv\sum_{h=0}^{\lambda}\left[\binom{\lambda}{h}\sum_{k=1}^{p-1}k^{h+\nu}\right] \pmod{p}.\]
Wir erhalten alle vorgeschriebenen \(k\), wenn wir:
\[k\equiv w^{s} \pmod{p},\quad s=0,1,2,\cdots,p-2\]
setzen, und gewinnen somit weiter:
\[\EqKey{or-eq-575-15}\psi_{\mu\nu}(w)\equiv\sum_{h=0}^{\lambda}\left[\binom{\lambda}{h}\sum_{s=0}^{p-2}w^{s(h+\nu)}\right] \pmod{p}.\tag{15}\]
Die innere Summe ist eine geometrische Reihe, für die die Kongruenz:
\[(w^{h+\nu}-1)\sum_{s=0}^{p-2}w^{s(h+\nu)}=w^{(p-1)(h+\nu)}-1\equiv 0 \pmod{p}\]
gilt. Man schließt auf das Bestehen der Kongruenz:
\[\sum_{s=0}^{p-2}w^{s(h+\nu)}\equiv 0\text{ oder }\equiv p-1\equiv-1 \pmod{p},\]
je nachdem \(h+\nu\not\equiv 0\) oder \(\equiv 0 \pmod{p-1}\) ist. Ist \(\mu+\nu<p-1\), so hat man bei Herstellung der Summe \Go{or-eq-575-15}{(15)}:
\[h+\nu=\nu,\nu+1,\nu+2,\cdots,p-1-\mu\] \NFolio{FR3}{214}zu nehmen. Von diesen Zahlen ist keine durch \((p-1)\) teilbar, so daß:
\[\EqKey{or-eq-575-16}\psi_{\mu\nu}(w)\equiv 0 \pmod{p}\quad\text{ für }\mu+\nu<p-1\tag{16}\]
gilt. Ist hingegen \(\mu+\nu>p-1\), so hat man:
\[h+\nu=\nu,\nu+1,\nu+2,\cdots,2p-2-\mu\]
zu nehmen. Unter diesen Zahlen ist eine, nämlich die für \(h=p-1-\nu\) durch \((p-1)\) teilbar. Man findet:
\[\EqKey{or-eq-575-17}\psi_{\mu\nu}(w)\equiv-\frac{(2p-2-\mu-\nu)!}{(p-1-\mu)!(p-1-\nu)!}\quad\text{ für }\mu+\nu>p-1,\tag{17}\]
wo der rechts stehende Binominalkoeffizient\Sic{119} nicht durch \(p\) teilbar ist.

Nun hat man zufolge \Go{or-eq-566-4}{(4)} \Go{or-f-FR3-210}{S. 210} und \Go{or-eq-572-8}{(8)}:
\[\psi_{\sigma}(\varepsilon)\equiv\psi_{\sigma}(w^{-lm'})\equiv\sum_{k=1}^{p-2}w^{-lm'\left(\operatorname{ind}k-(\sigma+1)\operatorname{ind}(k+1)\right)} \pmod{\mathfrak{p}_{l'}},\]
also nach \Go{or-eq-575-13}{(13)}:
\[\psi_{\sigma}(\varepsilon)\equiv\psi_{\mu\nu}(w) \pmod{\mathfrak{p}_{l'}},\]
wo \(\mu\) und \(\nu\) als kleinste positive, den Kongruenzen:
\[\mu\equiv-lm'\sigma,\quad \nu\equiv-lm' \pmod{p-1}\]
genügende Zahlen zu wählen sind. Wäre \(\mu\equiv 0 \pmod{p-1}\), so wäre \(l\sigma\equiv 0 \pmod{m}\); es wäre also, da \(l\) teilerfremd gegen \(m\) ist, \(\sigma\equiv 0 \pmod{m}\). Indessen ist \(\sigma\) auf die Zahlen 1, 2, 3, \(\cdots\), \(m-2\) eingeschränkt. Es ist also \(\mu\) und deshalb auch \(\nu\) nicht durch \((p-1)\) teilbar, so daß \(\mu\) und \(\nu\) Zahlen der Reihe 1, 2, \(\cdots\), \(p-2\) sind.

Aus \Go{or-eq-575-16}{(16)} und \Go{or-eq-575-17}{(17)} folgt, daß:
\[\psi_{\sigma}(\varepsilon)\equiv 0\text{ oder }\not\equiv 0 \pmod{\mathfrak{p}_{l'}}\tag{18}\]
gilt, je nachdem \(\mu+\nu<p-1\) oder \(>p-1\) ist. Die Zahl \(l\) ist eine der \(\varphi(m)\) in der Reihe 1, 2, \(\cdots\), \(m-1\) enthaltenen gegen \(m\) teilerfremden Zahlen. Man hat:
\[\nu=m'(m-l).\]
Ist \(-l\sigma\equiv r \pmod{m}\), wo \(r\) der Reihe 1, 2, \(\cdots\), \(m-1\) angehört, so ist:
\[\mu=m'r\]
zu setzen. Man hat somit:
\[\mu+\nu=m'(m-l+r)<p-1\text{ oder }>p-1=m\cdot m',\]
je nachdem \(r<l\) oder \(r>l\) zutrifft\Fn{Der Fall \(r=l\) tritt nicht ein, da \(\sigma\) auf die Werte 1, 2, \(\cdots\), \(m-2\) eingeschränkt ist.}. Als Ergebnis notieren wir: \emph{Die einzelne der \((m-2)\) ganzen Zahlen \(\psi_1(\varepsilon)\), \(\psi_2(\varepsilon)\), \(\cdots\), \(\psi_{m-2}(\varepsilon)\) ist im Kreiskörper \(\mathfrak{K}_m\) in lauter verschiedene Primideale ersten Grades aus der Reihe der \(\varphi(m)\) Primidealfaktoren \(\mathfrak{p}_l\) von \(p\) zerlegbar, und zwar enthält \(\psi_{\sigma}(\varepsilon)\) den Faktor \(\mathfrak{p}_{l'}\) stets und nur dann, wenn die aus:}
\[l\cdot l'\equiv 1,\quad r\equiv-l\sigma \pmod{m}\tag{19}\]
\emph{zu berechnende kleinste positive Zahl \(r<l\) ist.}

Man bilde nun für die \((m-2)\) in Betracht kommenden Produkte:
\[-l\sigma=-l,-2l,-3l,\cdots,-(m-2)l\] \NFolio{FR3}{215}die \((m-2)\) Zahlen \(r\). Da \(l\) teilerfremd gegen \(m\) ist, so sind keine zwei dieser Zahlen \(r\mon{m}\) kongruent. Auch tritt weder \(r=0\) noch \(r=l\) auf, wieder weil \(l\) teilerfremd gegen \(m\) ist. Die Zahlen \(r\) sind also bis auf die Reihenfolge einfach gleich:
\[r=1,2,\cdots,l-1,l+1,\cdots,m-1.\]
Es sind demnach gerade \((l-1)\) unter den Zahlen \(r\) kleiner als \(l\). Bei den zugehörigen \(\psi_{\sigma}(\varepsilon)\) und nur bei diesen tritt also \(\mathfrak{p}_{l'}\) je in erster Potenz auf. Gehen wir auf die Formel \Go{or-eq-573-12}{(12)} zurück und beachten, daß der Faktor \(\mathfrak{p}_{l'}\) in erster Potenz auch noch in \(p\) auftritt, so ergibt sich der Satz: \emph{Die \(m^{\text{te}}\) Potenz der Lagrangeschen Solvente \((\varepsilon,\theta)\) ist eine ganze Zahl des Kreiskörpers \(\mathfrak{K}_m\), die in diesem Körper in ein Potenzprodukt von Primidealen \(\mathfrak{p}_{l'}\) zerfällt; und zwar hat man genau die Zerlegung:}
\[\EqKey{or-eq-578-20}(\varepsilon,\theta)^{m}=\prod_{l'}\mathfrak{p}_{l'}^{l},\quad l\cdot l'\equiv 1 \pmod{m},\tag{20}\]
\emph{wo \(l'\) die gegen \(m\) teilerfremden Zahlen der Reihe 1, 2, 3, \(\cdots\), \(m-1\) durchläuft und der Exponent \(l\) von \(\mathfrak{p}_{l'}\) als Zahl der gleichen Reihe aus der Kongruenz} \Go{or-eq-578-20}{(20)} \emph{zu bestimmen ist}\Fn{Dieser Satz ist von \Sp{Kummer} aufgestellt; vgl. dessen Arbeit „Theorie der idealen Primfaktoren der komplexen Zahlen usw.“ Abhandlungen der Berliner Akad. von 1856.}.

\Head{\SecKey{2.1-s8}\HeadMark{2.1-h579}{§ 8. Anzahl der Idealklassen im Kreiskörper K\_q}§ 8. Anzahl der Idealklassen im Kreiskörper \(\mathfrak{K}_q\).}
Die \Go{or-f-FR3-149}{S. 149} ff. entworfenen allgemeinen Ansätze über die Bestimmung der Anzahl der Idealklassen mittels transzendenter Methoden sollen jetzt im Falle des Kreiskörpers \(\mathfrak{K}\) der Einheitswurzeln eines Primzahlgrades \(q\) zur weiteren Durchführung gebracht werden. Dieses Problem hat nach Angabe \Sp{Kummers} in anderer Einkleidung bereits \Sp{Dirichlet} gelöst, ohne darüber etwas veröffentlicht zu haben. Die erste Veröffentlichung über unseren Gegenstand rührt von \Sp{Kummer} her\Fn{„Über die Klassenanzahl der aus den \(n^{\text{ten}}\) Einheitswurzeln gebildeten komplexen Zahlen“, Berichte d. Berl. Akad. von 1861.}, dessen Ergebnis hier zur Darstellung kommen soll. Verallgemeinerungen finden sich in einer zweiten Abhandlung von \Sp{Kummer}\Fn{„Über die Klassenanzahl der aus zusammengesetzten Einheitswurzeln gebildeten idealen komplexen Zahlen“, Berichte d. Berl. Akad. von 1863.} und bei \Sp{Weber}\Fn{„Theorie der \Sp{Abel}schen Körper“, Acta mathem., Bd. 8 u. 9 (1886/87).}, der diese Entwicklungen für seinen \Go{or-f-FR3-206}{S. 206} genannten Beweis der \Sp{Kronecker}schen Behauptung über die \Sp{Abel}schen Körper gebrauchte.

Es sei nun also \(q\) eine ungerade rationale Primzahl und \(\mathfrak{K}\) der Kreiskörpen\Sic{120} der \(q^{\text{ten}}\) Einheitswurzeln. Die Grundzahl \(\mathbf{D}\) von \(\mathfrak{K}\) (vgl. \Go{or-f-FR3-192}{S. 192}) und die Anzahl \(m\) der in \(\mathfrak{K}\) enthaltenen Einheitswurzeln (vgl. \Go{or-f-FR3-200}{S. 200}) sind:
\[\mathbf{D}=(-1)^{\frac{q-1}{2}}q^{q-2},\quad m=2q.\] \NFolio{FR3}{216}Die in der Formel \Go{or-eq-412-1}{(1)} \Go{or-f-FR3-149}{S. 149} für den Grenzwert \(g\) auftretenden Zahlen \(r\) und \(s\) haben die Werte 0 und \(\frac{1}{2}(q-1)\), so daß dieser Grenzwert gegeben ist durch:
\[\EqKey{or-eq-581-1}g=\frac{(2\pi)^{\frac{q-1}{2}}R}{2q^{\frac{q-1}{2}}\sqrt{q}},\tag{1}\]
wo \(R\) der Regulator von \(\mathfrak{K}\) ist.

Nach \Go{or-eq-422-19}{(19)} \Go{or-f-FR3-154}{S. 154} besteht nun, wenn \(h\) die Anzahl der Idealklassen in \(\mathfrak{K}\) ist, die Gleichung:
\[\EqKey{or-eq-582-2}\lim\left((s-1)\zeta(s,\mathfrak{K})\right)=g\cdot h,\tag{2}\]
wo \(\zeta(s,\mathfrak{K})\) die \Sp{Dirichlet-Dedekind}sche \(\zeta\)-Funktion des Kreiskörpers \(\mathfrak{K}\) ist und \(s\) als reelle Größe abnehmend die Grenze 1 erreichen soll. Die Funktion \(\zeta(s,\mathfrak{K})\) ist nach \Go{or-eq-423-23}{(23)} \Go{or-f-FR3-155}{S. 155} gegeben durch:
\[\zeta(s,\mathfrak{K})=\prod_{\mathfrak{p}}\frac{1}{1-N(\mathfrak{p})^{-s}},\tag{3}\]
wo sich das Produkt auf alle Primideale des Kreiskörpers \(\mathfrak{K}\) bezieht. Nach \Go{or-f-FR3-191}{S. 191} ff. haben wir in \(\mathfrak{K}\) zunächst ein Primideal ersten Grades \(\mathfrak{q}\) der Norm \(q\) und sodann jeder von \(q\) verschiedenen rationalen Primzahl \(p\) entsprechend \(\lambda\) Primideale \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\cdots\), \(\mathfrak{p}_{\lambda}\) des Grades \(g\)\Fn{Es wird kaum zu Verwechslungen Anlaß geben, daß \(g\) in der vorliegenden Entwicklung in zweierlei Bedeutung gebraucht ist.}, wo \(\lambda g=q-1\) gilt und \(g\) der kleinste positive Exponent ist, für den \(p^{g}\equiv 1 \pmod{q}\) zutrifft. Man hat somit:
\[\EqKey{or-eq-582-4}\zeta(s,\mathfrak{K})=\frac{1}{1-q^{-s}}\prod_{p}\frac{1}{(1-p^{-sg})^{\lambda}},\tag{4}\]
wo sich das Produkt auf alle von \(q\) verschiedenen rationalen Primzahlen \(p\) bezieht.

Zur Berechnung des Produktes \Go{or-eq-582-4}{(4)} verstehen wir unter \(w\) eine primitive Kongruenzwurzel von \(q\), die (einer späteren Schlußfolgerung halber) zugleich eine solche von \(q^{2}\) sein soll. Dann folgt aus \Go{or-eq-522-14}{(14)} \Go{or-f-FR3-192}{S. 192}:
\[g\cdot\operatorname{ind}p\equiv 0 \pmod{q-1},\quad \operatorname{ind}p=\lambda\nu,\]
wo \(\nu\) rational und ganz ist. Dabei ist \(\nu\) teilerfremd gegen \((q-1)\), weil sonst bereits für einen echten Teiler \(g'\) von \(g\) die Kongruenzen:
\[g'\cdot\operatorname{ind}p\equiv 0 \pmod{q-1},\quad p^{g'}\equiv 1 \pmod{q}\]
bestehen würden. Hiernach wird, falls \(\alpha\) die gesamten \((q-1)\) Einheitswurzeln \((q-1)^{\text{ten}}\) Grades durchläuft, \(\alpha^{\operatorname{ind}p}\) im ganzen \(\lambda\) Male die gesamten \(g\) Einheitswurzeln \(g^{\text{ten}}\) Grades durchlaufen. Man hat demnach bei variablem \(x\):
\[\prod_{\alpha}(x-\alpha^{\operatorname{ind}p})=(x^{g}-1)^{\lambda},\] \NFolio{FR3}{217}wo sich das Produkt auf alle \((q-1)\) Einheitswurzeln \(\alpha\) des Grades \((q-1)\) bezieht. Setzt man \(x=p^{s}\), so folgt:
\[(1-p^{-sg})^{\lambda}=\prod_{\alpha}(1-\alpha^{\operatorname{ind}p}p^{-s}).\]
Die \(\zeta\)-Funktion des Kreiskörpers \(\mathfrak{K}\) kann somit durch das für \(s>1\) konvergente Produkt:
\[\zeta(s,\mathfrak{K})=\frac{1}{1-q^{-s}}\cdot\prod_{\alpha,p}\frac{1}{1-\alpha^{\operatorname{ind}p}p^{-s}}\tag{5}\]
dargestellt werden; \(\alpha\) durchläuft alle \((q-1)\) Einheitswurzeln \((q-1)^{\text{ten}}\) Grades und \(p\) alle von \(q\) verschiedenen rationalen Primzahlen.

Das für die einzelne Wurzel \(\alpha\) und alle \(p\) gebildete Produkt heiße \(P(\alpha)\):
\[P(\alpha)=\prod_{p}\frac{1}{1-\alpha^{\operatorname{ind}p}p^{-s}}.\tag{6}\]
Die \(\zeta\)-Funktion selbst ist dann durch das endliche Produkt gegeben:
\[\zeta(s,\mathfrak{K})=\frac{1}{1-q^{-s}}\cdot\prod_{\alpha}P(\alpha).\tag{7}\]
Nun ist \((1-q^{-s})^{-1}\cdot P(1)\) die \Sp{Riemann}sche \(\zeta\)-Funktion, so daß nach \Go{or-eq-416-9}{(9)} \Go{or-f-FR3-151}{S. 151}:
\[\EqKey{or-eq-584-8}\lim_{s=1}\left((s-1)\cdot(1-q^{-s})^{-1}P(1)\right)=1\tag{8}\]
gilt. Die übrigen \(P(\alpha)\) bleiben auch für \(\lim s=1\) endlich und stetig. Man hat nämlich (vgl. die Entwicklungen von \Go{or-f-FR3-151}{S. 151} ff.):
\[\EqKey{or-eq-584-9}P(\alpha)=\prod_{p}\frac{1}{1-\alpha^{\operatorname{ind}p}.p^{-s}}=\sum_{k}\alpha^{\operatorname{ind}k}\cdot k^{-s},\tag{9}\]
wo sich die Summe auf alle durch \(q\) nicht teilbaren rationalen ganzen positiven Zahlen \(k\) bezieht. Da die Summe von je \(q\) aufeinander folgenden Koeffizienten dieser Reihe gleich 0 ist, so konvergiert nach \Go{or-f-FR3-151}{S. 151} das Produkt \Go{or-eq-584-9}{(9)} für \(s=1\), und wir haben einen bestimmten endlichen Grenzwert von \(P(\alpha)\) für \(\lim s=1\). Nennen wir diesen Grenzwert \(P_0(\alpha)\), so haben wir zufolge \Go{or-eq-582-2}{(2)} und \Go{or-eq-584-8}{(8)}:
\[\EqKey{or-eq-584-10}gh=\prod_{\alpha\neq 1}P_0(\alpha).\tag{10}\]
Wir notieren hiernach sogleich, daß die \((q-2)\) Werte \(P_0(\alpha)\) durchweg von 0 verschieden sind, und daß ihr Produkt reell, rational, ganz und positiv ist.

Zur Berechnung von:
\[P_0(\alpha)=\sum_{k}\alpha^{\operatorname{ind}k}\cdot k^{-1}\tag{11}\]
setzen wir:
\[k^{-1}=\int\limits_{0}^{1}x^{k-1}dx\] \NFolio{FR3}{218}und finden:
\[P_0(\alpha)=\sum_{k}\alpha^{\operatorname{ind}k}\int\limits_{0}^{1}x^{k-1}dx=\sum_{k}\int\limits_{0}^{1}\alpha^{\operatorname{ind}k}x^{k}\frac{dx}{x}.\tag{12}\]
Da alle \(\mkern-8mu\mon{q}\) kongruenten \(k\) gleiche Indizes haben und \(k\) alle nicht durch \(q\) teilbaren rationalen ganzen positiven Zahlen durchläuft, so können wir die letzte Gleichung so entwickeln:
\[P_0(\alpha)=\sum_{k=1}^{q-1}\sum_{l=0}^{\infty}\int\limits_{0}^{1}\alpha^{\operatorname{ind}k}x^{k+lq}\frac{dx}{x}=\sum_{k=1}^{q-1}\int\limits_{0}^{1}\frac{\alpha^{\operatorname{ind}k}x^{k}}{x(1-x^{q})}dx.\]
Unter Wiedereinführung des Symbols \((\alpha,x)\) im Sinne:
\[\EqKey{or-eq-585-13}(\alpha,x)=\sum_{k=1}^{q-1}\alpha^{\operatorname{ind}k}x^{k}\tag{13}\]
ergibt sich für \(P_0(\alpha)\):
\[\EqKey{or-eq-585-14}P_0(\alpha)=\int\limits_{0}^{1}\frac{(\alpha,x)}{x(1-x^{q})}dx.\tag{14}\]
Nun ist \((\alpha,x)\) sowohl durch \(x\) als \((x-1)\) teilbar. Der Ausdruck unter dem Integralzeichen gestattet also eine Partialbruchzerlegung mit den \((q-1)\) Nennern \(x-\varepsilon\), \(x-\varepsilon^{2}\), \(\cdots\), \(x-\varepsilon^{q-1}\), wo \(\varepsilon=e^{\frac{2i\pi}{q}}\) ist. Durch Bestimmung der Partialzähler nach bekannter Regel ergibt sich:
\[\frac{(\alpha,x)}{x(1-x^{q})}=-\frac{1}{q}\sum_{k=1}^{q-1}\frac{(\alpha,\varepsilon^{k})}{x-\varepsilon^{k}}.\]

Alle Ausdrücke \((\alpha,\varepsilon^{k})\) lassen sich leicht auf \((\alpha,\varepsilon)\) zurückführen. Aus \Go{or-eq-585-13}{(13)} folgt nämlich für irgend ein \(k'\) aus der Reihe 1, 2, \(\cdots\), \(q-1\):
\[\alpha^{\operatorname{ind}k'}(\alpha,\varepsilon^{k'})=\sum_{k=1}^{q-1}\alpha^{\operatorname{ind}(kk')}\varepsilon^{kk'}=(\alpha,\varepsilon),\]
da mit \(k\) auch \(k\cdot k'\) ein System von \((q-1)\mon{q}\) inkongruenten, durch \(q\) nicht teilbaren Zahlen durchläuft. Wir haben somit:
\[(\alpha,\varepsilon^{k})=\alpha^{-\operatorname{ind}k}(\alpha,\varepsilon),\quad \frac{(\alpha,x)}{x(1-x^{q})}=-\frac{(\alpha,\varepsilon)}{q}\sum_{k=1}^{q-1}\frac{\alpha^{-\operatorname{ind}k}}{x-\varepsilon^{k}}.\]
Trägt man die Partialbruchzerlegung in das Integral \Go{or-eq-585-14}{(14)} ein, so liefert die Integration:
\[\EqKey{or-eq-586-15}P_0(\alpha)=-\frac{(\alpha,\varepsilon)}{q}\sum_{k=1}^{q-1}\alpha^{-\operatorname{ind}k}\log(1-\varepsilon^{-k}),\tag{15}\]
wobei der einzelne Logarithmus dadurch eindeutig bestimmt ist, daß sein imaginärer Bestandteil zwischen \(-\frac{\pi i}{2}\) und \(+\frac{\pi i}{2}\) gelegen ist.

\NFolio{FR3}{219}Ist unter \(Q(\alpha)\) die Summe:
\[Q(\alpha)=-\sum_{k=1}^{q-1}\alpha^{-\operatorname{ind}k}\log(1-\varepsilon^{-k})\tag{16}\]
verstanden, so wird nach \Go{or-eq-584-10}{(10)} und \Go{or-eq-586-15}{(15)} die Gleichung gelten:
\[\EqKey{or-eq-587-17}gh=q^{-q+2}\prod_{\alpha\neq 1}(\alpha,\varepsilon)\cdot\prod_{\alpha\neq 1}Q(\alpha).\tag{17}\]
Die Auswertung des ersten der rechts stehenden Produkte ist leicht. Wir setzen:
\[\frac{q-1}{2}=r,\quad \alpha_0=e^{\frac{2i\pi}{q-1}}.\]
Dann ist das erste Produkt so entwickelbar:
\[\prod_{\alpha\neq 1}(\alpha,\varepsilon)=(-1,\varepsilon)\prod_{\nu=1}^{r-1}(\alpha_0^{\nu},\varepsilon)(\alpha_0^{-\nu},\varepsilon).\]
Nun gilt aber nach \GoV{I}{or-xq-427-12}{(12)} in \GoV{I}{or-f-FR1-427}{I, 427} und \GoV{I}{or-eq-1221-7}{(7)} in \GoV{I}{or-f-FR1-430}{I, 430}:
\[(-1,\varepsilon)=i^{r^{2}}\cdot\sqrt{q},\quad (\alpha_0^{\nu},\varepsilon)(\alpha_0^{-\nu},\varepsilon)=(-1)^{\nu}q,\]
so daß man erhält:
\[\prod_{\alpha\neq 1}(\alpha,\varepsilon)=(-1)^{\frac{1}{2}r(r-1)}i^{r^{2}}q^{r-1}\sqrt{q}=i^{r}q^{r-1}\sqrt{q}.\]
Aus \Go{or-eq-587-17}{(17)} folgt:
\[\EqKey{or-eq-587-18}gh=i^{r}q^{-r}\sqrt{q}\prod_{\alpha\neq 1}Q(\alpha).\tag{18}\]

Weit schwieriger ist die Berechnung des noch bleibenden Produktes. Den Ausdruck \(Q(\alpha)\) kann man auch so darstellen:
\[\EqKey{or-eq-588-19}Q(\alpha)=-\sum_{\varkappa=0}^{q-2}\alpha^{-\varkappa}\log(1-\varepsilon^{-w^{\varkappa}}).\tag{19}\]
Bei Bildung des Produktes \Go{or-eq-587-18}{(18)} unterscheiden wir, ob \(\alpha^{r}=-1\) oder \(=+1\) ist, und bezeichnen das Produkt der ersteren Faktoren durch \(\Pi'\), das der anderen durch \(\Pi''\). Es sei also erstlich:
\[\EqKey{or-eq-588-20}\alpha^{r}=-1.\tag{20}\]
Da \(w^{r}\equiv-1 \pmod{q}\) ist, so hat man in diesem Falle, wie leicht zu sehen ist, für \(2Q(\alpha)\) die Darstellung:
\[2Q(\alpha)=\sum_{\varkappa=0}^{q-2}\alpha^{-\varkappa}\log\left(\frac{1-\varepsilon^{w^{\varkappa}}}{1-\varepsilon^{-w^{\varkappa}}}\right)=\sum_{\varkappa=0}^{q-2}\alpha^{-\varkappa}\log(-\varepsilon^{w^{\varkappa}}),\]
wo der einzelne Logarithmus einen zwischen \(-\pi i\) und \(+\pi i\) gelegenen imaginären Bestandteil hat. Nun ist aber:
\[-\varepsilon^{w^{\varkappa}}=-e^{\frac{2i\pi w^{\varkappa}}{q}}=e^{\pi i\left(\frac{2w^{\varkappa}}{q}-1\right)}.\] \NFolio{FR3}{220}Setzt man also wieder \(w^{\varkappa}\equiv k \pmod{q}\), wo \(k\) eine Zahl der Reihe 1, 2, \(\cdots\), \(q-1\) ist, so ist:
\[\log(-\varepsilon^{w^{\varkappa}})=\pi i\left(\frac{2k}{q}-1\right)\]
zu setzen, und wir finden:
\[2Q(\alpha)=\pi i\sum_{k=1}^{q-1}\alpha^{-\operatorname{ind}k}\left(\frac{2k}{q}-1\right).\]
Nun ist aber:
\[\sum_{k=1}^{q-1}\alpha^{-\operatorname{ind}k}=0,\]
so daß man die noch etwas einfachere Darstellung von \(Q(\alpha)\) findet:
\[Q(\alpha)=\frac{\pi i}{q}\sum_{k=1}^{q-1}k\cdot\alpha^{-\operatorname{ind}k}.\tag{21}\]

Wir schreiben für die mit negativem Zeichen versehene rechts auftretende Summe abkürzend das Symbol \(\chi(\alpha)\) und haben dann:
\[\EqKey{or-eq-589-22}Q(\alpha)=-\frac{\pi i}{q}\chi(\alpha),\quad \chi(\alpha)=-\sum_{k=1}^{q-1}k\cdot\alpha^{-\operatorname{ind}k}.\tag{22}\]
Das zu bildende Produkt ist:
\[\EqKey{or-eq-589-23}\prod'_{\alpha}Q(\alpha)=\left(-\frac{\pi i}{q}\right)^{r}\prod'_{\alpha}\chi(\alpha),\tag{23}\]
wo das rechts stehende Produkt als rationale ganze ganzzahlige symmetrische Funktion der \(r\) Wurzeln \(\alpha\) der Gleichung \Go{or-eq-588-20}{(20)} eine rationale ganze Zahl ist. Diese Zahl ist stets positiv. Bei geradem \(r\), also für \(q\equiv 1 \pmod{4}\), ist dies einleuchtend, weil die Gleichung \Go{or-eq-588-20}{(20)} dann nur Paare konjugiert komplexer Lösungen hat. Ist hingegen \(r\) ungerade, so kommt als einzige reelle Lösung \(\alpha=-1\) zur Geltung. Dann müßte, damit die fragliche rationale ganze Zahl positiv wird:
\[\EqKey{or-eq-589-24}\chi(-1)=-\sum_{k=1}^{q-1}(-1)^{\operatorname{ind}k}\cdot k=-\sum_{k=1}^{q-1}\left(\frac{k}{q}\right)k>0\tag{24}\]
gelten, wo \(\left(\frac{k}{q}\right)\) das \Sp{Legendre}sche Zeichen ist. Diese Ungleichung \Go{or-eq-589-24}{(24)} findet man in der Tat bei der Bestimmung der Anzahl der Idealklassen in quadratischen Körpern\Fn{Vgl. unten oder „Vorlesungen über Zahlentheorie“ von \Sp{Dirichlet-Dedekind}, § 104, S. 264 der vierten Auflage. Übrigens ist das positive Vorzeichen von \(\chi(-1)\) und damit der fraglichen rationalen ganzen Zahl für den vorliegenden Zweck nicht von wesentlichem Belang.}.

Von grundsätzlicher Bedeutung ist nun, daß der ganzzahlige Wert des Produktes in \Go{or-eq-589-23}{(23)} rechts durch eine gleich anzugebende Potenz von \(2q\) teilbar ist. Man folgert aus \Go{or-eq-589-22}{(22)}:
\[w\chi(\alpha)=-\alpha\sum_{k=1}^{q-1}(kw)\alpha^{-\operatorname{ind}k-1}=-\alpha\sum_{k=1}^{q-1}(kw)\alpha^{-\operatorname{ind}(kw)}.\] \NFolio{FR3}{221}Da nun mit \(k\) auch \((kw)\) ein System \(\mkern-8mu\mon{q}\) inkongruenter durch \(q\) nicht teilbarer Zahlen durchläuft, so folgt:
\[w\chi(\alpha)\equiv\alpha\chi(\alpha),\quad (w-\alpha)\chi(\alpha)\equiv 0 \pmod{q}\]
und damit weiter:
\[\prod'_{\alpha}(w-\alpha)\cdot\prod'_{\alpha}\chi(\alpha)=(w^{r}+1)\prod'_{\alpha}\chi(\alpha)\equiv 0 \pmod{q^{r}}.\]
Da unserer Festsetzung nach \(w\) eine primitive Kongruenzwurzel von \(q^{2}\) ist, so ist:
\[w^{q-1}\not\equiv 1,\quad w^{q-1}-1=(w^{r}+1)(w^{r}-1)\not\equiv 0 \pmod{q^{2}}.\]
Es ist also die durch \(q\) teilbare Zahl \((w^{r}+1)\) nicht durch \(q^{2}\) teilbar. Somit folgt:
\[\EqKey{or-eq-590-25}\prod'_{\alpha}\chi(\alpha)\equiv 0 \pmod{q^{r-1}}.\tag{25}\]

Außerdem ist unser Produkt durch die gleich hohe Potenz von 2 teilbar. Ist nämlich \([w^{\varkappa}]\) der kleinste positive Rest von \(w^{\varkappa}\mon{q}\), so können wir \(-\chi(\alpha)\) auch in die Gestalt:
\[-\chi(\alpha)=\sum_{\varkappa=0}^{q-2}\alpha^{-\varkappa}[w^{\varkappa}]=\sum_{\varkappa=0}^{r-1}(\alpha^{-\varkappa}[w^{\varkappa}]+\alpha^{-\varkappa-r}[w^{\varkappa+r}])\]
setzen. Da:
\[\alpha^{-r}=-1,\quad [w^{\varkappa+r}]=[-w^{\varkappa}]=q-[w^{\varkappa}]\]
ist, so folgt:
\[\begin{gathered}\chi(\alpha)=\sum_{\varkappa=0}^{r-1}(q-2[w^{\varkappa}])\alpha^{-\varkappa}=\frac{2\alpha q}{\alpha-1}-2\sum_{\varkappa=0}^{r-1}[w^{\varkappa}]\alpha^{-\varkappa}.\\ (1-\alpha)\chi(\alpha)=-2\left(\alpha q+(1-\alpha)\sum_{\varkappa=0}^{r-1}[w^{\varkappa}]\alpha^{-\varkappa}\right).\end{gathered}\]
In der Klammer rechts steht eine rationale ganze ganzzahlige Funktion der Lösung \(\alpha\) von \Go{or-eq-588-20}{(20)}. Setzen wir für \(\alpha\) alle \(r\) Lösungen von \Go{or-eq-588-20}{(20)} ein, so ist das Produkt aller \(r\) Klammerausdrücke eine rationale ganze Zahl. Da überdies:
\[\prod'_{\alpha}(x-\alpha)=x^{r}+1,\quad \prod'_{\alpha}(1-\alpha)=2\]
gilt, so findet man:
\[\prod'_{\alpha}\chi(\alpha)\equiv 0 \pmod{2^{r-1}}.\]
Da \(q\) eine ungerade Primzahl ist, so fassen wir dies Ergebnis mit \Go{or-eq-590-25}{(24)}\Sic{121} zusammen zu:
\[\prod'_{\alpha}\chi(\alpha)\equiv 0 \pmod{(2q)^{r-1}}.\]
Man kann das Gesamtergebnis auch in die Gestalt kleiden:
\[\EqKey{or-eq-591-26}\prod'_{\alpha}\chi(\alpha)=(2q)^{r-1}\cdot A,\tag{26}\] \NFolio{FR3}{222}wo \(A\) eine \emph{rationale ganze positive Zahl} ist, zu deren Berechnung die vorstehenden Entwicklungen einen Weg angeben. Die Gleichungen \Go{or-eq-587-18}{(18)}, \Go{or-eq-589-22}{(22)} und \Go{or-eq-591-26}{(26)} ziehen wir zusammen in das bisherige Hauptergebnis:
\[\EqKey{or-eq-591-27}gh=\frac{(2\pi)^{r}}{2q^{r}\cdot\sqrt{q}}\cdot A\cdot\prod''_{\alpha\neq 1}Q(\alpha).\tag{27}\]

Das hier noch verbleibende Produkt bezieht sich auf alle von 1 verschiedenen Lösungen der ersten, also alle Lösungen der zweiten Gleichung:
\[\EqKey{or-eq-592-28}\alpha^{r}=1,\quad \alpha^{r-1}+\alpha^{r-2}+\cdots+\alpha+1=0.\tag{28}\]
Aus \Go{or-eq-588-19}{(19)} folgt:
\[Q(\alpha)=-\sum_{\varkappa=0}^{r-1}\left(\alpha^{-\varkappa}\log(1-\varepsilon^{-w^{\varkappa}})+\alpha^{-\varkappa-r}\log(1-\varepsilon^{-w^{\varkappa+r}})\right),\]
also mit Rücksicht auf \(\alpha^{r}=1\), \(w^{r}\equiv-1 \pmod{q}\):
\[Q(\alpha)=-\sum_{\varkappa=0}^{r-1}\alpha^{-\varkappa}\log\left((1-\varepsilon^{w^{\varkappa}})(1-\varepsilon^{-w^{\varkappa}})\right).\]
In der vorletzten Gleichung liegen die imaginären Bestandteile der Logarithmen zwischen \(-\frac{\pi i}{2}\) und \(+\frac{\pi i}{2}\), in der letzten also zwischen \(-\pi i\) und \(+\pi i\). Da hier die Argumente der Logarithmen reell und positiv sind, so haben einfach die reellen Werte der Logarithmen zu gelten. Die \(Q(\alpha)\) sind also [mit Rücksicht auf \Go{or-eq-592-28}{(28)}] rationale ganze Funktionen von \(\alpha\) mit reellen Koeffizienten. Das Produkt \(\prod''_{\alpha\neq 1}Q(\alpha)\) ist hiernach eine reelle Zahl, und zwar ist diese Zahl wieder positiv. Dies ist für ungerades \(r\), d. h. für \(q\equiv 3 \pmod{4}\) wieder einleuchtend, da sich dann das Produkt auf \(\frac{1}{2}(r-1)\) Paare konjugiert komplexer \(\alpha\) bezieht. Für \(q\equiv 1 \pmod{4}\), also für gerades \(r\), kommt als einzige reelle Lösung \(\alpha=-1\) zur Geltung. Man hat aber für \(\alpha=-1\):
\[Q(-1)=-\sum_{\varkappa=0}^{r-1}(-1)^{\varkappa}\log\left(2\sin\frac{\pi w^{\varkappa}}{q}\right)^{2}\]
oder, da gegenwärtig \(r\) und also die Gliederanzahl gerade ist:
\[Q(-1)=-\sum_{\varkappa=0}^{r-1}(-1)^{\varkappa}\log\left(\sin\frac{\pi w^{\varkappa}}{q}\right)^{2}.\]
Da man leicht:
\[(-1)^{\varkappa+r}\log\left(\sin\frac{\pi w^{\varkappa+r}}{q}\right)^{2}=(-1)^{\varkappa}\log\left(\sin\frac{\pi w^{\varkappa}}{q}\right)^{2}\]
zeigt, so kann man \(Q(-1)\) auch so darstellen:
\[Q(-1)=-\frac{1}{2}\sum_{\varkappa=0}^{q-2}(-1)^{\varkappa}\log\left(\sin\frac{\pi w^{\varkappa}}{q}\right)^{2}\]
oder bei Wiedereinführung des Summationsbuchstaben \(k\):
\[Q(-1)=-\frac{1}{2}\sum_{k=1}^{q-1}(-1)^{\operatorname{ind}k}\log\left(\sin\frac{k\pi}{q}\right)^{2}.\] \NFolio{FR3}{223}Da die sämtlichen hier auftretenden Sinus positiv sind, so kann man bei Gebrauch des \Sp{Legendre}schen Zeichens auch schreiben:
\[Q(-1)=-\sum_{k=1}^{q-1}\left(\frac{k}{q}\right)\log\sin\frac{k\pi}{q}.\tag{29}\]
Dieser Ausdruck \(Q(-1)\) erweist sich bei der Bestimmung der Anzahl der Idealklassen in quadratischen Körpern als positiv\Fn{Vgl. z. B. die „Vorlesungen über Zahlentheorie“ von \Sp{Dirichlet-Dedekind}, S. 266 der vierten Auflage.}. Übrigens ist diese ganze Vorzeichenfrage für den vorliegenden Zweck nicht von wesentlicher Bedeutung; auch würde das positive Zeichen der fraglichen Zahl nach dem Bisherigen aus Gleichung \Go{or-eq-591-27}{(27)} selbstverständlich sein.

Da man \(Q(\alpha)\), wie leicht zu sehen ist, auch in der Gestalt:
\[Q(\alpha)=-\sum_{\varkappa=0}^{r-1}\alpha^{-\varkappa-1}\log\left((1-\varepsilon^{w^{\varkappa+1}})(1-\varepsilon^{-w^{\varkappa+1}})\right)\]
schreiben kann, so folgert man:
\[\EqKey{or-eq-593-30}\left\{\begin{aligned}(1-\alpha)Q(\alpha)&=\sum_{\varkappa=0}^{r-1}\alpha^{-\varkappa}\log(\eta_{\varkappa}^{2}),\\ \eta_{\varkappa}&=+\sqrt{\frac{(1-\varepsilon^{w^{\varkappa+1}})(1-\varepsilon^{-w^{\varkappa+1}})}{(1-\varepsilon^{w^{\varkappa}})(1-\varepsilon^{-w^{\varkappa}})}}.\end{aligned}\right.\tag{30}\]
Hier haben wir in \(\eta_0\), \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{r-1}\) bei positiv genommenen Wurzeln \(r\) reelle positive Einheiten unseres Kreiskörpers \(\mathfrak{K}\)\Fn{Man beachte, daß die Einheiten \(\eta_{\varkappa}\) auch die Darstellung: \[\eta_{\varkappa}=\frac{1-\varepsilon^{w^{\varkappa+1}}}{1-\varepsilon^{w^{\varkappa}}}\Sic{122}\cdot\varepsilon^{-\frac{1}{2}w^{\varkappa}(w-1)}\] gestatten und demzufolge in der Tat im Kreiskörper \(\mathfrak{K}\) enthalten sind.}. Nach dem Einheitensatze (\Go{or-f-FR3-141}{S. 141}) können sie nicht voneinander unabhängig sein; in der Tat besteht zwischen ihnen die Beziehung:
\[\EqKey{or-eq-593-31}\eta_0\cdot\eta_1\cdot\eta_2\cdots\eta_{r-1}=1.\tag{31}\]
Wegen der zweiten Gleichung \Go{or-eq-592-28}{(28)} können wir statt \Go{or-eq-593-30}{(30)} auch schreiben:
\[(1-\alpha)Q(\alpha)=\sum_{\varkappa=0}^{r-1}\alpha^{-\varkappa}(1+2\log\eta_{\varkappa}).\tag{32}\]
Mit Benutzung der aus \Go{or-eq-592-28}{(28)} folgenden Gleichung:
\[\prod''_{\alpha\neq 1}(1-\alpha)=r\]
findet man bei Bildung des Produktes \(\Pi''\) zunächst:
\[r\prod''_{\alpha\neq 1}Q(\alpha)=\prod''_{\alpha\neq 1}\sum_{\varkappa=0}^{r-1}\alpha^{-\varkappa}(1+2\log\eta_{\varkappa}),\]
und daraus folgt durch Multiplikation mit der leicht ersichtlichen Gleichung:
\[r=\sum_{\varkappa=0}^{r-1}(1+2\log\eta_{\varkappa})\] \NFolio{FR3}{224}die Produktformel:
\[\EqKey{or-eq-593-33}r^{2}\prod''_{\alpha\neq 1}Q(\alpha)=\prod''_{\alpha}\sum_{\varkappa=0}^{r-1}\alpha^{-\varkappa}(1+2\log\eta_{\varkappa}),\tag{33}\]
wo sich das rechts stehende Produkt auf alle Wurzeln \(\alpha\) der ersten Gleichung \Go{or-eq-592-28}{(28)}, also auch auf die links ausgeschlossene Wurzel \(\alpha=1\) bezieht.

Man kann dies Produkt durch folgende Betrachtung in eine Determinante überführen: Zur Abkürzung setzen wir \(1+2\log\eta_{\varkappa}=a_{\varkappa}\) und bezeichnen den einzelnen Faktor des Produktes als Funktion von \(\alpha\) symbolisch durch \(f(\alpha)\):
\[\EqKey{or-eq-594-34}f(\alpha)=a_0+a_1\alpha^{-1}+a_2\alpha^{-2}+\cdots+a_{r-1}\alpha^{-(r-1)},\quad a_{\varkappa}=1+2\log\eta_{\varkappa}\tag{34}\]
Die \(f(\alpha)\) für die \(r\) Wurzeln \(\alpha\) der ersten Gleichung \Go{or-eq-592-28}{(28)} sind \(r\) bestimmte Werte, die notwendig durchweg von \(0\) verschieden sind, wie aus \Go{or-eq-593-33}{(33)} und \Go{or-eq-591-27}{(27)} hervorgeht. Bildet man die Gleichung \(r^{\text{ten}}\) Grades, der diese \(r\) Werte \(f(\alpha)\) genügen, so hat diese Gleichung zufolge \Go{or-eq-594-34}{(34)} und \Go{or-eq-592-28}{(28)} ganze ganzzahlige rationale Funktionen der \(a_0\), \(a_1\), \(a_2\), \(\cdots\), \(a_{r-1}\) zu Koeffizienten. Man kann diese Gleichung leicht in Determinantenform ansetzen. Es besteht nämlich für jede der \(r\) Wurzeln \(\alpha\) das System der \(r\) Gleichungen:
\[\begin{array}{r} \left(a_0-f(\alpha)\right)+a_1\alpha^{-1}+a_2\alpha^{-2}+\cdots+a_{r-1}\alpha^{-(r-1)}=0, \\ a_{r-1}+\left(a_0-f(\alpha)\right)\alpha^{-1}+a_1\alpha^{-2}+\cdots+a_{r-2}\alpha^{-(r-1)}=0, \\ \hdotsfor{1}, \\ a_1+a_2\alpha^{-1}+a_3\alpha^{-2}+\cdots+\left(a_0-f(\alpha)\right)\alpha^{-(r-1)}=0, \end{array}\]
woraus man durch Elimination der Potenzen von \(\alpha\) als Determinantenform der Gleichung \(\alpha^{\text{ten}}\Sic{123}\) Grades für die \(f(\alpha)\) ableitet:
\[\begin{vmatrix} a_0-f(\alpha), & a_1, & a_2, & \cdots, & a_{r-1} \\ a_{r-1}, & a_0-f(\alpha), & a_1, & \cdots, & a_{r-2} \\ \hdotsfor{5} \\ a_1, & a_2, & a_3, & \cdots, & a_0-f(\alpha) \end{vmatrix}=0.\]
Entwickelt man diese Gleichung nach abfallenden Potenzen von \(f(\alpha)\), so wird \(\prod\limits''_{\alpha}f(\alpha)\) direkt vom Absolutgliede gegeben:
\[\prod''_{\alpha}f(\alpha)=\begin{vmatrix} a_0, & a_1, & a_2, & \cdots, & a_{r-1} \\ a_{r-1}, & a_0, & a_1, & \cdots, & a_{r-2} \\ \hdotsfor{5} \\ a_1, & a_2, & a_3, & \cdots, & a_0 \end{vmatrix},\]
woraus bei besserer Anordnung der Zeilen hervorgeht:
\[\prod''_{\alpha}f(\alpha)=(-1)^{\frac{1}{2}(r-1)(r-2)}\begin{vmatrix} a_0, & a_1, & a_2, & \cdots, & a_{r-1} \\ a_1, & a_2, & a_3, & \cdots, & a_0 \\ a_2, & a_3, & a_4, & \cdots, & a_1 \\ \hdotsfor{5} \\ a_{r-1}, & a_0, & a_1, & \cdots, & a_{r-2} \end{vmatrix}.\] \NFolio{FR3}{225}Die Gleichung \Go{or-eq-593-33}{(33)} nimmt damit folgende Gestalt an:
\[r^{2}\cdot\prod''_{\alpha\neq 1}Q(\alpha)=(-1)^{\frac{1}{2}(r-1)(r-2)}\begin{vmatrix} 1+2\log\eta_0, & 1+2\log\eta_1, & \cdots, & 1+2\log\eta_{r-1} \\ 1+2\log\eta_1, & 1+2\log\eta_2, & \cdots, & 1+2\log\eta_0 \\ 1+2\log\eta_2, & 1+2\log\eta_3, & \cdots, & 1+2\log\eta_1 \\ \hdotsfor{4} \\ 1+2\log\eta_{r-1}, & 1+2\log\eta_0, & \cdots, & 1+2\log\eta_{r-2} \end{vmatrix}.\]
Addiert man alle voraufgehenden Spalten zur letzten, so erhält, da zufolge \Go{or-eq-593-31}{(31)}:
\[\log\eta_0+\log\eta_1+\cdots+\log\eta_{r-1}=0\]
ist, die letzte Spalte überall das Element \(r\), das forthebbar wird. Dann folgt durch Abzug der letzten Spalte von allen voraufgehenden:
\[r\cdot\prod''_{\alpha\neq 1}Q(\alpha)=(-1)^{\frac{1}{2}(r-1)(r-2)}\begin{vmatrix} 2\log\eta_0, & 2\log\eta_1, & \cdots, & 2\log\eta_{r-2}, & 1 \\ 2\log\eta_1, & 2\log\eta_2, & \cdots, & 2\log\eta_{r-1}, & 1 \\ \hdotsfor{5} \\ 2\log\eta_{r-1}, & 2\log\eta_0, & \cdots, & 2\log\eta_{r-3}, & 1 \end{vmatrix}.\]
Jetzt werden alle voraufgehenden Zeilen zur letzten addiert, die dabei an letzter Stelle das Element \(r\), sonst überall \(0\) enthält. Durch nochmaliges Fortheben von \(r\) folgt:
\[\EqKey{or-eq-594-35}\prod''_{\alpha\neq 1}Q(\alpha)=(-1)^{\frac{1}{2}(r-1)(r-2)}\begin{vmatrix} 2\log\eta_0, & 2\log\eta_1, & \cdots, & 2\log\eta_{r-2} \\ 2\log\eta_1, & 2\log\eta_2, & \cdots, & 2\log\eta_{r-1} \\ \hdotsfor{4} \\ 2\log\eta_{r-2}, & 2\log\eta_{r-1}, & \cdots, & 2\log\eta_{r-4} \end{vmatrix}.\tag{35}\]

Hier gewinnt unsere Überlegung Anschluß an die Entwicklungen der \Sp{Dirichlet}schen Einheitentheorie (vgl. S 140 ff.). Die damals mit \(t\) bezeichnete Anzahl ist für den Kreiskörper \(\mathfrak{K}\) oder auch für den umfassendsten reellen Teiler von \(\mathfrak{K}\) gleich \((r-1)\). Die hier vorliegenden Einheiten \(\eta_0\), \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{r-1}\) sind reell und positiv, so daß wir das einzelne \(\eta_{\varkappa}\) in \Go{or-eq-594-35}{(35)} durch \(|\eta_{\varkappa}|\) ersetzen können. Die erzeugende Transformation der zyklischen Gruppe von \(\mathfrak{K}\) permutiert die \(\eta_0\), \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{r-1}\) zyklisch. Die in \Go{or-eq-594-35}{(35)} rechts stehende Determinante ordnet sich somit als \(t\)-reihige Determinante der Kette der \Go{or-f-FR3-140}{S. 140} ff. betrachteten Determinanten ein. Da diese \(t\)-reihige Determinante nicht verschwindet, so ist jetzt bewiesen (was bisher noch nicht feststand), \emph{daß \(\eta_0\), \(\eta_1\), \(\cdots\), \(\eta_{r-2}\) ein System unabhängiger Einheiten des Kreiskörpers \(\mathfrak{K}\) bilden.}

Ob wir aber in \(\eta_0\), \(\eta_1\), \(\cdots\), \(\eta_{r-2}\) zugleich ein „System von Grundeinheiten“ des Körpers \(\mathfrak{K}\) haben, ist keineswegs entschieden. Man kann demnach auf Grund der Entwicklungen von \Go{or-f-FR3-141}{S. 141} aus der Gleichung \Go{or-eq-594-35}{(35)} nur folgende Darstellung des \(Q(\alpha)\)-Produktes entnehmen:
\[\prod''_{\alpha\neq 1}Q(\alpha)=R\cdot B,\tag{36}\]
wo \(R\) der Körperregulator ist und \(B\) eine ganze rationale positive Zahl bedeutet, die man berechnen kann, sobald man ein System von Grundeinheiten und die Darstellungen der \(\eta_0\), \(\eta_1\), \(\cdots\), \(\eta_{r-1}\) in ihnen besitzt. \NFolio{FR3}{226}Den nunmehr berechneten Wert des \(Q(\alpha)\)-Produktes trage man in \Go{or-eq-591-27}{(27)} ein und erhält:
\[gh=\frac{(2\pi)^{r}R}{2q^{r}\cdot\sqrt{q}}\cdot AB.\tag{37}\]
Hebt man durch die Gleichung \Go{or-eq-581-1}{(1)}, so gelangt man zum Schlußergebnis:
\[h=A\cdot B,\tag{38}\]
\emph{nach dem die Anzahl \(h\) der Idealklassen im Kreiskörper \(\mathfrak{K}\) der \(q^{\text{ten}}\) Einheitswurzeln gleich dem Produkt der beiden ganzen rationalen positiven Zahlen \(A\), \(B\) ist, die im Laufe der voraufgehenden Rechnungen näher erklärt sind.}

\Head{\SecKey{2.1-s9}\HeadMark{2.1-h597}{§ 9. Legendresches Zeichen und Reziprozitätsgesetz}§ 9. Legendresches Zeichen und Reziprozitätsgesetz.}
Aus den Entwicklungen der Kreisteilung hat \Sp{Eisenstein}\Fn{„Neuer und elementarer Beweis des \Sp{Legendre}schen Reziprozitätsgesetzes“, Journ. f. Math., Bd. 27, S. 322.} einen einfachen Beweis des Reziprozitätsgesetzes der quadratischen Reste abgeleitet, der hier dargestellt werden soll, da wir dieses Gesetz bald zu benutzen haben. Wir setzen:
\[\varepsilon=e^{\frac{2i\pi}{m}},\]
wo \(m\) rational, ganz, positiv und ungerade sei. Ferner sei \(l\) rational, ganz und gegen \(m\) teilerfremd. Dann gilt in \(Z\) identisch:
\[\prod_{\nu=0}^{m-1}(\varepsilon^{l\nu}Z-\varepsilon^{-l\nu})=Z^{m}-1,\]
da mit \(\nu\) auch \(-2l\nu\) ein Restsystem \(\mkern-8mu\mon{m}\) durchläuft. Setzt man für \(Z\) zuerst \(-e^{2xi}\), sodann \(+e^{2xi}\) ein, so gelangt man nach kurzer Umrechnung zu den bekannten Formeln:
\[2^{m-1}\prod_{\nu=0}^{m-1}\cos\left(x+\frac{2\nu l\pi}{m}\right)=\cos mx,\tag{1}\]
\[\EqKey{or-eq-598-2}(-1)^{\frac{m-1}{2}}\cdot 2^{m-1}\prod_{\nu=1}^{m-1}\sin\left(x+\frac{2\nu l\pi}{m}\right)=\frac{\sin mx}{\sin x}.\tag{2}\]
Hieraus folgt für \(\lim x=0\):
\[2^{m-1}\prod_{\nu=1}^{m-1}\cos\frac{2\nu l\pi}{m}=1,\quad 2^{m-1}\prod_{\nu=1}^{m-1}\sin\frac{2\nu l\pi}{m}=(-1)^{\frac{m-1}{2}}m.\]
Im ersten Produkt sind je die beiden Faktoren für \(\nu\) und \(\nu'=m-\nu\) für einander gleich, im zweiten einander entgegengesetzt. Man findet durch Quadratwurzelziehen:
\[\EqKey{or-eq-598-3}2^{\frac{m-1}{2}}\prod_{\nu=1}^{\frac{1}{2}(m-1)}\cos\frac{2\nu l\pi}{m}=\pm 1,\quad 2^{\frac{m-1}{2}}\prod_{\nu=1}^{\frac{1}{2}(m-1)}\sin\frac{2\nu l\pi}{m}=\pm\sqrt{m}.\tag{3}\]

Zur Bestimmung des ersten Vorzeichens tragen wir für die Kosinus ihre Ausdrücke in \(\varepsilon^{l}\) ein und erhalten eine in \(\varepsilon^{l}\) rationale Gleichung mit \NFolio{FR3}{227}rationalen Koeffizienten. Sie bleibt unverändert bestehen, falls wir die primitive \(m^{\text{te}}\) Einheitswurzel \(\varepsilon^{l}\) durch \(\varepsilon\) ersetzen. Das Vorzeichen in der ersten Gleichung \Go{or-eq-598-3}{(3)} ist hiernach von \(l\) unabhängig, und man darf zu seiner Bestimmung \(l=1\) nehmen. Die Anzahl der negativen Faktoren im ersten Produkt \Go{or-eq-598-3}{(3)} ist dann genau gleich der Anzahl der ganzen Zahlen \(\nu\) des Intervalles:
\[\frac{m}{4}<\nu<\frac{m}{2};\]
denn hier und nur hier gehören die Argumente der Kosinus dem Intervall zwischen \(\frac{\pi}{2}\) und \(\pi\) an. Das Vorzeichen auf der rechten Seite der ersten Gleichung \Go{or-eq-598-3}{(3)} ist somit:
\[(-1)^{E\left(\frac{m}{2}\right)-E\left(\frac{m}{4}\right)},\]
wenn wie üblich \(E(x)\) die größte rationale ganze Zahl ist, die die reelle Größe \(x\) nicht übertrifft. Man unterscheide, welchen Rest \(m\mon{8}\) läßt, und hat folgende vier Fälle:
\[\begin{aligned} & m=8h+1 & & E\left(\frac{m}{2}\right)=4h, & & E\left(\frac{m}{4}\right)=2h, \\ & m=8h+3, & & E\left(\frac{m}{2}\right)=4h+1, & & E\left(\frac{m}{4}\right)=2h, \\ & m=8h+5, & & E\left(\frac{m}{2}\right)=4h+2, & & E\left(\frac{m}{4}\right)=2h+1, \\ & m=8h+7, & & E\left(\frac{m}{2}\right)=4h+3, & & E\left(\frac{m}{4}\right)=2h+1. \end{aligned}\]
Im ersten und letzten Falle hat man das Vorzeichen \(+\), im zweiten und dritten aber \(-\):
\[\EqKey{or-eq-599-4}2^{\frac{m-1}{2}}\prod_{\nu=1}^{\frac{1}{2}(m-1)}\cos\frac{2\nu l\pi}{m}=(-1)^{\frac{m^{2}-1}{8}}.\tag{4}\]

Ersetzt man in der zweiten Gleichung \Go{or-eq-598-3}{(3)} die Sinus durch ihre Ausdrücke in \(\varepsilon^{l}\), so tritt in der Gleichung neben dieser Einheitswurzel \(m^{\text{ten}}\) Grades noch die quadratische Irrationalität:
\[i^{\frac{m-1}{2}}\sqrt{m}\]
auf, die beim Ersatz von \(\varepsilon^{l}\) durch eine andere primitive Einheitswurzel \(m^{\text{ten}}\) Grades entweder unverändert bleibt oder Zeichenwechsel erfährt. Hier wird also das zu bestimmende Vorzeichen nicht nur von \(m\), sondern auch von \(l\) abhängen; wir bezeichnen es durch das Symbol \(\left(\frac{l}{m}\right)\) und haben den Ansatz:
\[\EqKey{or-eq-600-5}2^{\frac{m-1}{2}}\prod_{\nu=1}^{\frac{1}{2}(m-1)}\sin\frac{2\nu l\pi}{m}=\left(\frac{l}{m}\right)\sqrt{m}\tag{5}\]
mit positiv zu nehmender Quadratwurzel.

\NFolio{FR3}{228}Zweierlei ist hier sofort auszusagen. Erstlich wenn \(l=1\) ist, so sind alle Sinus in \Go{or-eq-600-5}{(5)} positiv, so daß stets:
\[\left(\frac{1}{m}\right)=+1\tag{6}\]
ist. Zweitens wenn \(m=p\) eine ungerade Primzahl ist, \emph{so ist \(\left(\frac{l}{p}\right)\) das Legendresche Zeichen aus der Theorie der quadratischen Reste.} Das Verhalten der fraglichen quadratischen Irrationalität:
\[i^{\frac{p-1}{2}}\sqrt{p}=(-1)^{\frac{1}{8}(p-1)(p-3)}\cdot i^{\left(\frac{p-1}{2}\right)^{2}}\sqrt{p}\]
ist dann nämlich aus der Theorie der \Sp{Gauß}schen Summen bekannt, und die Gleichung \GoV{I}{or-xq-427-12}{(12)} in \GoV{I}{or-f-FR1-427}{I, 427} ergibt unmittelbar die behauptete Bedeutung von \(\left(\frac{l}{p}\right)\) mit Rücksicht darauf, daß \(\left(\frac{1}{p}\right)=+1\) ist.

Wir kehren zu einem beliebigen ungeraden positiven \(m\) zurück und lesen aus \Go{or-eq-600-5}{(5)} unmittelbar folgende arithmetische Erklärung von \(\left(\frac{l}{m}\right)\) ab: \emph{Das Symbol \(\left(\frac{l}{m}\right)\) hat den Wert \(+1\) oder \(-1\), je nachdem bei der Reduktion der Zahlen:}
\[l,\quad 2l,\quad 3l,\quad \cdots,\quad \tfrac{1}{2}(m-1)l\]
\(\mkern-8mu\mon{m}\) \emph{auf die absolut kleinsten Reste eine gerade oder eine ungerade Anzahl negativer Reste auftritt.} Weiter notieren wir über unser Symbol folgende Regeln:
\[\EqKey{or-eq-602-7}\left(\frac{l'}{m}\right)=\left(\frac{l}{m}\right),\quad \text{falls}\quad l'\equiv l \pmod{m},\tag{7}\]
\[\EqKey{or-eq-602-8}\left(\frac{-l}{m}\right)=(-1)^{\frac{m-1}{2}}\left(\frac{l}{m}\right),\quad \left(\frac{-1}{m}\right)=(-1)^{\frac{m-1}{2}},\tag{8}\]
\[\EqKey{or-eq-602-9}\left(\frac{2l}{m}\right)=(-1)^{\frac{m^{2}-1}{8}}\left(\frac{l}{m}\right),\quad \left(\frac{2}{m}\right)=(-1)^{\frac{m^{2}-1}{8}}.\tag{9}\]
Die Regeln \Go{or-eq-602-7}{(7)} und \Go{or-eq-602-8}{(8)} folgen unmittelbar aus \Go{or-eq-600-5}{(5)}. Zum Beweis von \Go{or-eq-602-9}{(9)} beachte man, daß mit \(l\) auch \(2l\) teilerfremd gegen \(m\) ist. Man setze \(2l\) statt \(l\) in \Go{or-eq-600-5}{(8)}\Sic{124} ein und entwickle den einzelnen Faktor:
\[\sin\frac{2\nu(2l)\pi}{m}=2\sin\frac{2\nu l\pi}{m}\cos\frac{2\nu l\pi}{m},\]
worauf die Gleichung \Go{or-eq-599-4}{(4)} zu benutzen ist. Die zweite Gleichung \Go{or-eq-602-9}{(9)} folgt aus der ersten für \(l=1\).

\NFolio{FR3}{229}Es sei jetzt auch \(l'\) positiv, ungerade und teilerfremd gegen \(m\). Zufolge \Go{or-eq-598-2}{(2)} gilt:
\[\begin{aligned} \frac{\sin l'x}{\sin x} & =(-1)^{\frac{l'-1}{2}}\cdot 2^{l'-1}\prod_{\mu=1}^{l'-1}\sin\left(x+\frac{2\mu\pi}{l'}\right) \\ & =(-1)^{\frac{l'-1}{2}}\cdot 2^{l'-1}\prod_{\mu=1}^{\frac{1}{2}(l'-1)}\sin\left(x+\frac{2\mu\pi}{l'}\right)\sin\left(x-\frac{2\mu\pi}{l'}\right) \\ & =(-1)^{\frac{l'-1}{2}}\cdot 2^{l'-1}\prod_{\mu=1}^{\frac{1}{2}(l'-1)}\left(\sin^{2}x-\sin^{2}\frac{2\mu\pi}{l'}\right). \end{aligned}\]
Man trage hier für \(x\) den Wert \(\frac{2\nu l\pi}{m}\) ein und findet:
\[\frac{\sin\frac{2\nu ll'\pi}{m}}{\sin\frac{2\nu l\pi}{m}}=(-1)^{\frac{l'-1}{2}}\cdot 2^{l'-1}\cdot\prod_{\mu=1}^{\frac{1}{2}(l'-1)}\left(\sin^{2}\frac{2\nu l\pi}{m}-\sin^{2}\frac{2\mu\pi}{l'}\right).\]
Läßt man \(\nu\) wie oben alle Zahlen \(1\), \(2\), \(3\), \(\cdots\), \(\frac{1}{2}(m-1)\) durchlaufen und multipliziert die entspringenden Gleichungen, so ergibt sich, falls man rechts die Multiplikationsfolge austauscht und links die Produkte der Zähler und Nenner einzeln nach \Go{or-eq-600-5}{(5)} darstellt:
\[\EqKey{or-eq-603-10}\left\{\begin{aligned} & \frac{\left(\frac{ll'}{m}\right)}{\left(\frac{l}{m}\right)}=(-1)^{\frac{l'-1}{2}\cdot\frac{m-1}{2}} \\ & \cdot 2^{\frac{(l'-1)(m-1)}{2}}\prod_{\mu=1}^{\frac{1}{2}(l'-1)}\prod_{\nu=1}^{\frac{1}{2}(m-1)}\left(\sin^{2}\frac{2\nu l\pi}{m}-\sin^{2}\frac{2\mu\pi}{l'}\right). \end{aligned}\right.\tag{10}\]
Im inneren Produkte kann man \(\nu l\mon{m}\) auf den absolut kleinsten Rest reduzieren. Keine zwei der Zahlen \(\nu l\), \(\nu'l\) geben dabei gleiche oder entgegengesetzte Reste, letzteres deshalb nicht, weil keine zwei in Betracht kommende \(\nu\), \(\nu'\) eine durch \(m\) teilbare Summe haben. Da Zeichenwechsel des absolut kleinsten Restes wegen des Sinus\emph{quadrates} erlaubt ist, so kann man im inneren Produkte an Stelle von:
\[\nu l=l,\ 2l,\ 3l,\ \cdots,\ \tfrac{1}{2}(m-1)l\]
auch die Zahlen:
\[\nu'=1,\ 2,\ 3,\ \cdots,\ \tfrac{1}{2}(m-1)\]
treten lassen. Der in der letzten Gleichung rechts stehende Ausdruck ist demnach unabhängig von \(l\), und also bleibt der links stehende Quotient unverändert, wenn man ein beliebiges \(l\) durch \(1\) ersetzt. Es gilt somit die Gleichung:
\[\frac{\left(\frac{ll'}{m}\right)}{\left(\frac{l}{m}\right)}=\frac{\left(\frac{l'}{m}\right)}{\left(\frac{1}{m}\right)}=\left(\frac{l'}{m}\right),\] \NFolio{FR3}{230}woraus die Regel hervorgeht:
\[\EqKey{or-eq-603-11}\left(\frac{ll'}{m}\right)=\left(\frac{l}{m}\right)\cdot\left(\frac{l'}{m}\right).\tag{11}\]

Aus der Gültigkeit dieser Regel für positive ungerade \(l\), \(l'\), die teilerfremd gegen \(m\) sind, ergibt sich auf Grund von \Go{or-eq-602-8}{(8)} und \Go{or-eq-602-9}{(9)} sofort ihre Richtigkeit für beliebige gegen \(m\) teilerfremde \(l\), \(l'\). Ist z. B. die Zahl \(l\) negativ, so folgert man aus \Go{or-eq-603-11}{(11)} und \Go{or-eq-602-8}{(8)}:
\[\left(\frac{-l\cdot l'}{m}\right)=\left(\frac{-l}{m}\right)\cdot\left(\frac{l'}{m}\right)=(-1)^{\frac{m-1}{2}}\left(\frac{l\cdot l'}{m}\right)=(-1)^{\frac{m-1}{2}}\left(\frac{l}{m}\right)\cdot\left(\frac{l'}{m}\right),\]
so daß \Go{or-eq-603-11}{(11)} auch für negatives \(l\) und positives \(l'\) gilt. Andererseits hat man, wenn \(l\), \(l'\) ungerade und \(\varkappa\), \(\varkappa'\) zwei nicht-negative rationale ganze Zahlen sind, bei wiederholter Anwendung von \Go{or-eq-602-9}{(9)}:
\[\begin{aligned} \left(\frac{2^{\varkappa}l\cdot 2^{\varkappa'}l'}{m}\right) & =(-1)^{(\varkappa+\varkappa')\frac{m^{2}-1}{8}}\left(\frac{ll'}{m}\right)=(-1)^{(\varkappa+\varkappa')\frac{m^{2}-1}{8}}\left(\frac{l}{m}\right)\left(\frac{l'}{m}\right) \\ & =(-1)^{\varkappa\frac{m^{2}-1}{8}}\left(\frac{l}{m}\right)\cdot(-1)^{\varkappa'\frac{m^{2}-1}{8}}\left(\frac{l'}{m}\right)=\left(\frac{2^{\varkappa}l}{m}\right)\left(\frac{2^{\varkappa'}l'}{m}\right), \end{aligned}\]
womit die allgemeine Gültigkeit von \Go{or-eq-603-11}{(11)} erkannt ist.

Aus (10\Sic{125} folgt, wenn man \(l=1\) setzt und bei \(l'\) den oberen Index fortläßt:
\[\left(\frac{l}{m}\right)=(-1)^{\frac{l-1}{2}\frac{m-1}{2}}\cdot 2^{\frac{(l-1)(m-1)}{2}}\prod_{\mu=1}^{\frac{1}{2}(l-1)}\prod_{\nu=1}^{\frac{1}{2}(m-1)}\left(\sin^{2}\frac{2\nu\pi}{m}-\sin^{2}\frac{2\mu\pi}{l}\right),\]
wo \(l\) und \(m\) positiv, ungerade und gegeneinander teilerfremd sind. Indem man \(l\) und \(m\) austauscht und zugleich die Bezeichnungen \(\mu\) und \(\nu\) auswechselt, ergibt sich:
\[\left(\frac{m}{l}\right)=(-1)^{\frac{m-1}{2}\cdot\frac{l-1}{2}}\cdot 2^{\frac{(m-1)(l-1)}{2}}\prod_{\nu=1}^{\frac{1}{2}(m-1)}\prod_{\mu=1}^{\frac{1}{2}(l-1)}\left(\sin^{2}\frac{2\mu\pi}{l}-\sin^{2}\frac{2\nu\pi}{m}\right).\]
Die rechten Seiten der beiden letzten Gleichungen stimmen genau überein, abgesehen davon, daß die Multiplikationsreihenfolge ausgetauscht ist (was gleichgültig ist) und daß die \(\frac{1}{2}(l-1)\cdot\frac{1}{2}(m-1)\) Faktoren des einen Doppelproduktes erst nach Zeichenwechsel die Faktoren des anderen Produktes ergeben. Es gilt demnach das Gesetz:
\[\left(\frac{m}{l}\right)=(-1)^{\frac{l-1}{2}\cdot\frac{m-1}{2}}\left(\frac{l}{m}\right),\]
wofür man auch schreiben kann:
\[\EqKey{or-eq-605-12}\left(\frac{l}{m}\right)\left(\frac{m}{l}\right)=(-1)^{\frac{l-1}{2}\cdot\frac{m-1}{2}}.\tag{12}\]
\emph{In dieser für positive, ungerade und gegeneinander teilerfremde \(l\), \(m\) geltenden Gleichung haben wir das Reziprozitätsgesetz der quadratischen Reste in seiner allgemeinsten Gestalt gewonnen.}

\NFolio{FR3}{231}Um dies einzusehen, ist noch ein weiteres Gesetz für unser Symbol abzuleiten. Es seien \(l\), \(m\) und \(m'\) positiv und ungerade, und es sei \(l\) teilerfremd gegen \(m\cdot m'\). Dann folgt aus \Go{or-eq-605-12}{(12)} und \Go{or-eq-603-11}{(11)}:
\[\begin{aligned} & \left(\frac{l}{m}\right)\cdot\left(\frac{l}{m'}\right)=(-1)^{\frac{l-1}{2}\cdot\frac{m+m'-2}{2}}\left(\frac{m}{l}\right)\cdot\left(\frac{m'}{l}\right) \\ & =(-1)^{\frac{l-1}{2}\cdot\frac{m+m'-2}{2}}\left(\frac{mm'}{l}\right)=(-1)^{\frac{l-1}{2}\cdot\frac{mm'+m+m'-3}{2}}\left(\frac{l}{mm'}\right) \\ & =(-1)^{\frac{l-1}{2}\cdot\frac{(m+1)(m'+1)-4}{2}}\left(\frac{l}{mm'}\right). \end{aligned}\]
Da der zweite Faktor im letzten Exponenten von \((-1)\) stets gerade ist, so folgt für drei positive, ungerade Zahlen \(l\), \(m\), \(m'\), von denen \(l\) teilerfremd gegen \(m\cdot m'\) ist, das Gesetz:
\[\EqKey{or-eq-606-13}\left(\frac{l}{m}\right)\cdot\left(\frac{l}{m'}\right)=\left(\frac{l}{mm'}\right).\tag{13}\]
Mit Rücksicht auf die für zwei ungerade \(m\), \(m'\) gültigen Kongruenzen:
\[\left.\begin{aligned} \frac{m-1}{2}+\frac{m'-1}{2} & \equiv\frac{mm'-1}{2} \\ \frac{m^{2}-1}{8}+\frac{m'^{2}-1}{8} & \equiv\frac{(mm')^{2}-1}{8} \end{aligned}\right\} \pmod{2}\]
erkennt man auf Grund von \Go{or-eq-602-8}{(8)} und \Go{or-eq-602-9}{(9)}, daß die Regel \Go{or-eq-606-13}{(13)} auch für negative und für gerade \(l\), und damit für alle gegen \(m\cdot m'\) teilerfremde \(l\) gilt.

Ist die Zerlegung von \(m\) in gleiche oder verschiedene Primfaktoren durch \(m=p_1\cdot p_2\cdot p_3\cdots\) gegeben, so findet man aus \Go{or-eq-606-13}{(13)} für jede gegen \(m\) teilerfremde ganze rationale Zahl \(l\):
\[\EqKey{or-eq-607-14}\left(\frac{l}{m}\right)=\left(\frac{l}{p_1}\right)\left(\frac{l}{p_2}\right)\left(\frac{l}{p_3}\right)\cdots\tag{14}\]
Da die Faktoren rechter Hand \Sp{Legendre}sche Zeichen sind, so hat man allgemein im Symbol \(\left(\frac{l}{m}\right)\) die von \Sp{Jacobi} eingeführte Verallgemeinerung des \Sp{Legendre}schen Zeichens\Fn{Vgl. \Sp{Dirichlet-Dedekind}, „Vorlesungen über Zahlentheorie“, § 46, S. 104 der vierten Auflage.}. Wir bezeichnen fortan das Symbol \(\left(\frac{l}{m}\right)\) für irgend eine ungerade positive Zahl \(m\) und ein beliebiges gegen \(m\) teilerfremdes \(l\) als „\Sp{Legendre}sches Zeichen“ und haben in der Tat, wie behauptet, in \Go{or-eq-605-12}{(12)} das Reziprozitätsgesetz in seiner verallgemeinerten Gestalt vor uns.

\selectlanguage{german}\frenchspacing
\UnitStart{2.2}{PART TWO, CHAPTER 2}{2.2. Quadratische Zahlkörper}
\Source{Braunschweig: Vieweg, 1928, pp.~232--260}
\PaperTitle{\NFolio{FR3}{232}Zweites Kapitel.\NL Quadratische Zahlkörper.}
\Head{\SecKey{2.2-s1}\HeadMark{2.2-h608}{§ 1. Grundzahlen, Basen, Einheiten und Primideale eines quadratischen Körpers}§ 1. Grundzahlen, Basen, Einheiten und Primideale eines quadratischen Körpers.}
Ein Körper zweiten Grades oder quadratischer Körper \(\mathfrak{K}\) wird durch eine im rationalen Körper \(\mathfrak{R}\) irreduzibele ganzzahlige Gleichung:
\[\EqKey{or-eq-609-1}a_0x^{2}+a_1x+a_2=0\tag{1}\]
festgelegt. Sondern wir von der Diskriminante \((a_1^{2}-4a_0a_2)\) dieser Gleichung das in ihr enthaltene größte Quadrat einer rationalen ganzen Zahl ab, so bleibe der positive oder negative Faktor \(d\) über, der [wegen der Irreduzibilität von \Go{or-eq-609-1}{(1)}] absolut \(>1\) ist und durch kein Quadrat einer Primzahl teilbar ist. Nach dem Modul \(4\) ist demnach \(d\) mit einer der Zahlen \(1\), \(2\) oder \(3\) kongruent. Die Zahlen von \(\mathfrak{K}\) sind in der Gestalt:
\[\EqKey{or-eq-609-2}\alpha=c_0+c_1\sqrt{d}\tag{2}\]
gegeben, wo \(c_0\) und \(c_1\) alle möglichen rationalen Zahlen sind. Da mit \Go{or-eq-609-2}{(2)} stets auch die konjugierte Zahl:
\[\overline{\alpha}=c_0-c_1\sqrt{d}\tag{3}\]
dem Körper \(\mathfrak{K}\) angehört, \emph{so ist jeder quadratische Körper ein Galoisscher Körper.}

Soll \(\alpha\) ganz sein, so ist auch \(\overline{\alpha}\) ganz, und folglich hat man in:
\[\EqKey{or-eq-610-4}\alpha+\overline{\alpha}=2c_0,\quad (\alpha-\overline{\alpha})^{2}=(2c_1)^{2}d\tag{4}\]
rationale ganze Zahlen. Nicht nur \(2c_0=e_0\), sondern auch \(2c_1=e_1\) muß rational und ganz sein, da ein Primteiler eines etwaigen Nenners von \(2c_1\) durch den quadratfreien Faktor \(d\) in \Go{or-eq-610-4}{(4)} rechts nicht forthebbar wäre. Man hat dann weiter:
\[e_0^{2}-de_1^{2}=4\alpha\overline{\alpha}\equiv 0 \pmod{4}.\]
Hieraus folgert man leicht, daß in den beiden Fällen \(d\equiv 2\) und \(d\equiv 3 \pmod{4}\) die beiden ganzen Zahlen \(e_0\) und \(e_1\) zugleich gerade, also schon \(c_0\) und \(c_1\) ganz sein müssen, während für \(d\equiv 1 \pmod{4}\) die Kongruenz \(e_0\equiv e_1 \pmod{2}\) für die ganzen Zahlen \(e\) die einzige Bedingung für die Ganzzahligkeit von \(\alpha\) ist. Im letzteren Falle können wir die ganze Zahl \(\alpha\) in die Gestalt:
\[\alpha=\frac{e_0-e_1}{2}+e_1\frac{1+\sqrt{d}}{2}=e_0'+e_1\frac{1+\sqrt{d}}{2}\]
setzen, wo auch \(e_0'\) rational und ganz ist. Wir gelangen zu dem Satze: \emph{Eine Basis des quadratischen Körpers \(\mathfrak{K}\) hat man für den Fall \(d\equiv 1 \pmod{4}\) in den Zahlen \(1\), \(\frac{1+\sqrt{d}}{2}\), für die beiden Fälle \(d\equiv 2\) und} \NFolio{FR3}{233}\emph{\(d\equiv 3 \pmod{4}\) aber in \(1\), \(\sqrt{d}\), so daß die Grundzahl oder Diskriminante \(\mathbf{D}\) von \(\mathfrak{K}\) gegeben ist durch:}
\[\left\{\begin{aligned} & \mathbf{D}=d & & \text{\emph{für}}\quad d\equiv 1 & & \pmod{4}, \\ & \mathbf{D}=4d & & \text{\emph{für}}\quad d\equiv 2\text{ \emph{oder} }3 & & \pmod{4}. \end{aligned}\right.\tag{5}\]

Übrigens ist in jedem Falle:
\[\EqKey{or-eq-611-6}\beta=\frac{\mathbf{D}+\sqrt{\mathbf{D}}}{2}\tag{6}\]
eine ganze Zahl von \(\mathfrak{K}\); denn man hat:
\[\EqKey{or-eq-611-7}\beta=\frac{d-1}{2}+\frac{1+\sqrt{d}}{2}\quad\text{oder}\quad\beta=2d+\sqrt{d},\tag{7}\]
je nachdem der Fall \(d\equiv 1 \pmod{4}\) vorliegt oder eine der Kongruenzen \(d\equiv 2\) oder \(3 \pmod{4}\) gilt. Aus \Go{or-eq-611-7}{(7)} folgt dann: \emph{In jedem Falle hat man in den beiden Zahlen \(1\), \(\beta\) eine Basis des quadratischen Körpers \(\mathfrak{K}\) der Grundzahl \(\mathbf{D}\).}

Bei diesen Ansätzen liefert jedes quadratfreie \(d\) einen bestimmten quadratischen Körper \(\mathfrak{K}\). Wir haben also folgenden Satz: \emph{Körperdiskriminanten sind alle von \(0\) und \(1\) verschiedenen rationalen ganzen Zahlen \(\mathbf{D}\), die entweder \(\equiv 1 \pmod{4}\) oder \(\equiv 8\) oder \(12 \pmod{16}\) sind, wenn im ersten Falle \(\mathbf{D}\) selbst, im zweiten und dritten aber \(\frac{1}{4}\mathbf{D}\) durch kein Quadrat einer rationalen Primzahl teilbar ist.} Hiermit sind alle quadratischen Körper erschöpft.

Über die Einheiten in einem imaginären quadratischen Körper ist \Go{or-f-FR3-138}{S. 138} folgender Satz bewiesen: \emph{Im imaginären Körper \((\mathfrak{R}, i)\) hat man im ganzen die vier Einheiten \(\pm 1\), \(\pm i\) und im Körper \((\mathfrak{R}, i\sqrt{3})\) im ganzen die sechs Einheiten:}
\[\pm 1,\quad \frac{-1\pm i\sqrt{3}}{2},\quad \frac{1\pm i\sqrt{3}}{2}.\]
\emph{Jeder der übrigen imaginären quadratischen Körper hat nur die zwei Einheiten \(\pm 1\)} Weiter folgt aus dem \Sp{Dirichlet}schen Satze von \Go{or-f-FR3-141}{S. 141}, \emph{daß es in einem reellen quadratischen Körper \(\mathfrak{K}\) stets eine und nur eine Grundeinheit \(\eta\) gibt, in der die gesamten Einheiten \(\zeta\) des Körpers \(\mathfrak{K}\) in der Gestalt:}
\[\zeta=\pm\eta^{e},\quad e=0,\ \pm 1,\ \pm 2,\ \pm 3,\ \cdots\tag{8}\]
\emph{darstellbar sind.} In den niedersten Fällen sind diese positiv und \(>1\) gewählten Einheiten \(\eta\):
\[\begin{gathered} 1+\sqrt{2},\quad 2+\sqrt{3},\quad \frac{1+\sqrt{5}}{2},\quad 5+2\sqrt{6},\quad 8+3\sqrt{7},\quad 3+\sqrt{10}, \\ 10+3\sqrt{11},\quad \frac{3+\sqrt{13}}{2},\quad 15+4\sqrt{14},\quad 4+\sqrt{15},\quad 4+\sqrt{17}, \\ 170+39\sqrt{19},\quad \frac{5+\sqrt{21}}{2},\quad 197+42\sqrt{22},\quad 24+5\sqrt{23},\quad 5+\sqrt{26}, \\ \frac{5+\sqrt{29}}{2},\quad 11+2\sqrt{30},\ \cdots \end{gathered}\] \NFolio{FR3}{234}Auf eine Methode zur Gewinnung der Grundeinheiten kommen wir später zurück.

Die Sätze über Zerlegung einer rationalen Primzahl \(p\) bzw. ihres Hauptideals \([p]\) im quadratischen Körper \(\mathfrak{K}\) der Grundzahl \(\mathbf{D}\) können auch ohne ausführliche Benutzung der oben entwickelten allgemeinen Theoreme (vgl. \Go{or-f-FR3-77}{S. 77} und 171) leicht direkt abgeleitet werden. Das Hauptideal \([p]\) ist in \(\mathfrak{K}\) entweder selbst ein Primideal zweiten Grades, oder es zerfällt in das Produkt zweier Primideale ersten Grades, die auch einander gleich sein können. Wir nehmen zunächst an, daß der Zerfall von \([p]\) in zwei Primideale ersten Grades vorliege:
\[\EqKey{or-eq-614-9}[p]=\mathfrak{p}_1\cdot\mathfrak{p}_2.\tag{9}\]
Da \(N(\mathfrak{p}_1)=p\) ist, so gibt es in \(\mathfrak{K}\mon{\mathfrak{p}_1}\) im ganzen \(p\) inkongruente Klassen ganzer Zahlen, die durch \(0\), \(1\), \(2\), \(\cdots\), \(p-1\) repräsentierbar sind. Die in \Go{or-eq-611-6}{(6)} gegebene Zahl \(\beta\) sei \(\mkern-8mu\mon{\mathfrak{p}_1}\) mit der Zahl \(b\) der Reihe \(0\), \(1\), \(2\), \(\cdots\), \(p-1\) kongruent. Setzt man dann \(\mathbf{D}-2b=a\), so gilt:
\[\frac{a+\sqrt{\mathbf{D}}}{2}\equiv 0 \pmod{\mathfrak{p}_1}.\]
Hieraus folgt für das mit \(\mathfrak{p}_1\) konjugierte Ideal \(\mathfrak{p}_2\):
\[\frac{a-\sqrt{\mathbf{D}}}{2}\equiv 0 \pmod{\mathfrak{p}_2},\]
und man findet durch Multiplikation dieser Kongruenzen wegen \Go{or-eq-614-9}{(9)}:
\[\EqKey{or-eq-614-10}\mathbf{D}\equiv a^{2} \pmod{4p}.\tag{10}\]
Im Falle des Bestehens der Zerlegung \Go{or-eq-614-9}{(9)} ist mithin die Grundzahl \(\mathbf{D}\mon{4p}\) mit einem Quadrate \(a^{2}\) kongruent, \emph{d. h. \(\mathbf{D}\) ist quadratischer Rest von \(4p\).}

Gibt es andererseits eine rationale ganze Zahl \(a\), die der Kongruenz \Go{or-eq-614-10}{(10)} genügt, so gilt jedenfalls \(a\equiv\mathbf{D} \pmod{2}\), und man hat in:
\[\EqKey{or-eq-615-11}\gamma_1,\ \gamma_2=\frac{a\mp\mathbf{D}}{2}\pm\beta=\frac{a\pm\sqrt{\mathbf{D}}}{2}\tag{11}\]
zwei konjugierte ganze Zahlen aus \(\mathfrak{K}\), deren Produkt zufolge \Go{or-eq-614-10}{(10)} durch \(p\) teilbar ist. Einzeln sind diese Zahlen noch nicht durch \(p\) teilbar. Da nämlich \(1\), \(\beta\) eine Basis von \(\mathfrak{K}\) ist, so ist eine ganze Zahl \((e_0+e_1\beta)\) von \(\mathfrak{K}\) nur dann durch \(p\) teilbar, wenn \(e_0\) und \(e_1\) durch \(p\) teilbar sind, was in \Go{or-eq-615-11}{(11)} nicht vorliegt. Es folgt, daß \([p]\) nicht Primideal sein kann, \emph{so daß wir aus der Gültigkeit der Kongruenz \Go{or-eq-614-10}{(10)} auf die Zerlegung \Go{or-eq-614-9}{(9)} zurückschließen.}

Sind insbesondere die beiden Ideale \(\mathfrak{p}_1\) und \(\mathfrak{p}_2\) einander gleich, hat man also die Gleichung:
\[[p]=\mathfrak{p}^{2},\tag{12}\] \NFolio{FR3}{235}so sind die beiden Zahlen \(\gamma_1\) und \(\gamma_2\), damit aber auch ihre Differenz \(\gamma_1-\gamma_2=\sqrt{\mathbf{D}}\) durch \(\mathfrak{p}\) teilbar. \emph{Mithin ist \(\mathbf{D}\) durch \(\mathfrak{p}^{2}\) und also durch \(p\) teilbar.} Gilt andererseits die Kongruenz:
\[\EqKey{or-eq-616-13}\mathbf{D}\equiv 0 \pmod{p},\tag{13}\]
so ist die Kongruenz \Go{or-eq-614-10}{(10)} durch eine rationale ganze Zahl \(a\) erfüllbar; man hat nämlich folgende Lösungen \(a\):
\[\begin{aligned} & \text{für }p\neq 2, & & D\Sic{126}\equiv 1 & & \pmod{4} & & a=p, \\ & \text{für }p\neq 2, & & D\Sic{127}\equiv 0 & & \pmod{4} & & a=0, \\ & \text{für }p=2, & & D\Sic{128}\equiv 0 & & \pmod{8} & & a=0, \\ & \text{für }p=2, & & D\Sic{129}\equiv 4 & & \pmod{8} & & a=2, \end{aligned}\]
wobei in jedem Falle \(a\) durch \(p\) teilbar ist. Es besteht also eine Zerlegung \Go{or-eq-614-9}{(9)}. Da das Produkt der beiden konjugierten ganzen Zahlen \(\gamma_1\), \(\gamma_2\) durch \(p\) teilbar ist, so ist \(\gamma_1\) durch mindestens eines der Primideale \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), etwa durch \(\mathfrak{p}_1\) teilbar. Man hat dann:
\[\gamma_1\equiv 0 \pmod{\mathfrak{p}_1},\quad \gamma_2\equiv 0 \pmod{\mathfrak{p}_2}.\]
Da nun \(a\) durch \(p\) und also durch \(\mathfrak{p}_2\) teilbar ist, so ist auch \(a-\gamma_2=\gamma_1\) durch \(\mathfrak{p}_2\) teilbar. Hieraus folgt, daß \(\mathfrak{p}_1=\mathfrak{p}_2\) sein muß. Wäre dies nämlich nicht der Fall, so wäre \(\gamma_1\), als durch \(\mathfrak{p}_1\) und \(\mathfrak{p}_2\) teilbar, auch \(\equiv 0 \pmod{p}\). Dies widerspricht aber der Darstellung \Go{or-eq-615-11}{(11)} von \(\gamma_1\) mit Rücksicht darauf, daß \(1\), \(\beta\) eine Körperbasis ist. \emph{Im Falle der Kongruenz \Go{or-eq-616-13}{(13)} ist demnach \([p]\) im Körper \(\mathfrak{K}\) das Quadrat eines Primideals \(\mathfrak{p}\).}

Man kann die Ergebnisse leicht zusammenfassen, wenn man sich der folgenden Erweiterung des \Sp{Legendre}schen Zeichens bedient: Ist \(\mathbf{D}\) irgend eine Körpergrundzahl, so verstehen wir unter dem Symbol \((\mathbf{D}, p)\) die Zahl \(0\), falls \(\mathbf{D}\) durch die Primzahl \(p\) teilbar ist. Ist \(\mathbf{D}\) nicht durch \(p\) teilbar, so soll für eine ungerade Primzahl \(p\) das Symbol \((\mathbf{D}, p)\) mit dem \Sp{Legendre}schen Zeichen \(\left(\frac{\mathbf{D}}{p}\right)\) identisch sein, und es soll \((\mathbf{D}, 2)=+1\) oder \(=-1\) sein, je nachdem \(\mathbf{D}\) quadratischer Rest oder Nichtrest von \(8\) ist. Dann gilt folgender zusammenfassende Satz: \emph{Die rationale Primzahl \(p\) bzw. das Hauptideal \([p]\) ist im quadratischen Körper \(\mathfrak{K}\) das Quadrat eines Primideals \(\mathfrak{p}\) ersten Grades, falls \((\mathbf{D}, p)=0\) ist; dagegen zerfällt \([p]\) in das Produkt zweier verschiedenen Primideale \(\mathfrak{p}_1\), \(\mathfrak{p}_2\) ersten Grades oder ist selbst ein Primideal zweiten Grades, je nachdem \((\mathbf{D}, p)=+1\) oder \(=-1\) ist.} Man hat nur zu beachten, daß bei einer ungeraden Primzahl \(p\) im Falle \((\mathbf{D}, p)=+1\) die Kongruenz:
\[x^{2}\equiv\mathbf{D} \pmod{p}\]
stets durch eine \(\mkern-8mu\mon{2}\) mit \(\mathbf{D}\) kongruente Zahl lösbar ist, die alsdann, da \(\mathbf{D}\equiv 0\) oder \(\equiv 1 \pmod{4}\) ist, eine Lösung \(a\) der Kongruenz \Go{or-eq-614-10}{(10)} liefert.

\NFolio{FR3}{236}\Head{\SecKey{2.2-s2}\HeadMark{2.2-h618}{§ 2. Das erweiterte Symbol (D, m)}§ 2. Das erweiterte Symbol \((D, m)\).}
Für die Berechnung der Anzahl der Idealklassen in einem quadratischen Körper \(\mathfrak{K}\) sind noch verschiedene Vorbereitungen zu treffen. Die Zahl \(\mathbf{D}\) im bisherigen Sinne wird hinfort nur als „Körpergrundzahl“ bezeichnet. Die Benennung „Diskriminante“ soll in weiterem Sinne gebraucht werden, insofern jede von \(0\) verschiedene rationale ganze Zahl \(D\), die einer der Kongruenzen:
\[\EqKey{or-eq-619-1}D\equiv 0\quad\text{oder}\quad D\equiv 1 \pmod{4}\tag{1}\]
genügt, als eine „Diskriminante“ bezeichnet werden soll\Fn{Die Diskriminante einer ganzzahligen Gleichung \Go{or-eq-609-1}{(1)} \Go{or-f-FR3-232}{S. 232} genügt stets einer der Kongruenzen \Go{or-eq-619-1}{(1)}. \Sp{Kronecker} bezeichnet diese ganzen Zahlen \(D\) als „Zahlen von Diskriminantenform“. Eine Verwechselung mit dem sonstigen Begriff „Diskriminante“ wird nicht zu befürchten sein.}. Ist \(D\) ein reines Quadrat, das stets einer der Kongruenzen \Go{or-eq-619-1}{(1)} genügt, so spricht man von einer uneigentlichen Diskriminante zum Unterschiede von den eigentlichen Diskriminanten \(D\), die keine Quadratzahlen sind.

Ein Produkt von irgendwelchen Diskriminanten ist offenbar stets wieder eine Diskriminante. Wir sondern aus \(D\) das größte Quadrat \(B^{2}\) einer ungeraden Zahl \(B\) und ebenfalls die höchste in \(D\) aufgehende Potenz \(4^{\nu}\) von \(4\) aus und mögen erhalten:
\[D=B^{2}\cdot 4^{\nu}\cdot C.\]
Dann haben wir zu unterscheiden, ob \(C\mon{4}\) mit \(1\), \(2\) oder \(3\) kongruent ist. Wir setzen in diesen drei Fällen:
\[\begin{aligned} & C\equiv 1 & & \pmod{4}, & 2^{\nu}B & =A, & C & =\mathbf{D}, \\ & C\equiv 2 & & \pmod{4}, & 2^{\nu-1}B & =A, & 4C & =\mathbf{D}, \\ & C\equiv 3 & & \pmod{4}, & 2^{\nu-1}B & =A, & 4C & =\mathbf{D} \end{aligned}\]
und haben für jede Diskriminante \(D\) eine eindeutig bestimmte Zerlegung:
\[\EqKey{or-eq-620-2}D=A^{2}\cdot\mathbf{D}\tag{2}\]
in einen quadratischen Faktor \(A^{2}\) und eine Diskriminante \(\mathbf{D}\), die nicht durch das Quadrat einer ungeraden Primzahl teilbar ist und einer der Kongruenzen:
\[\mathbf{D}\equiv 1 \pmod{4},\quad \mathbf{D}\equiv 8,\quad \mathbf{D}\equiv 12 \pmod{16}\tag{3}\]
genügt. Eine Diskriminante \(D\) der letzteren Beschaffenheit heißt eine „Stammdiskriminante“. Man kann auch sagen: \emph{Eine Diskriminante wird stets als eine „Stammdiskriminante“ bezeichnet, wenn aus ihr kein Quadrat derart abspaltbar ist, daß der übrigbleibende Faktor noch eine Diskriminante ist.} Jede Diskriminante \(D\) ist auf eine und nur eine Art als Produkt einer Quadratzahl \(A^{2}\) und einer Stammdiskriminante \(\mathbf{D}\) darstellbar; \(\mathbf{D}\) heißt der „Stamm“ von \(D\). Die gesamten eigentlichen (d. h. von \(1\) verschiedenen) Stammdiskriminanten liefern gerade alle Körpergrundzahlen\Fn{Es war demnach statthaft, für die Stammdiskriminanten dieselbe Bezeichnung zu gebrauchen, wie für die Körpergrundzahlen.}.

\NFolio{FR3}{237}Eine eigentliche Diskriminante, die nicht in mindestens zwei Faktoren zerlegbar ist, die selbst eigentliche Diskriminanten sind, heißt eine „Primdiskriminante“. Man erkennt leicht, daß es nur folgende Primdiskriminanten gibt:
\[\EqKey{or-eq-621-4}(-1)^{\frac{p-1}{2}}p,\quad -4,\quad +8,\quad -8,\tag{4}\]
unter \(p\) eine beliebige positive ungerade Primzahl verstanden. Auch folgender Satz ist leicht beweisbar: \emph{Jede Stammdiskriminante ist auf eine und nur eine Art in ein Produkt von Primdiskriminanten zerlegbar, von denen je zwei teilerfremd sind.}

Wir erweitern nun das am Schlusse von \Go{or-2.2-s1}{§ 1} eingeführte Symbol \((\mathbf{D}, p)\), indem wir an Stelle von \(\mathbf{D}\) eine beliebige Diskriminante \(D\) und an Stelle von \(p\) eine beliebige ganze Zahl \(m\) treten lassen. Die über \((\mathbf{D}, p)\) gegebenen Festsetzungen bleiben in Kraft, wenn wir betreffs \((D, m)\) folgende Bestimmungen abgeben:
\[\EqKey{or-eq-622-5}(D, 0)=0,\quad (D, 1)=1,\quad (D, -1)=\operatorname{sg}(D),\quad (D, p)=0,\tag{5}\]
falls \(p\) Primteiler von \(D\) ist, und wo \(\operatorname{sg}(D)\) das Vorzeichen (signum) von \(D\) ist. Für die nicht in \(D\) aufgehenden positiven Primzahlen \(m\) setzen wir fest:
\[\EqKey{or-eq-622-6}(D, p)=\left(\frac{D}{p}\right),\quad (D, 2)=(-1)^{\frac{D^{2}-1}{8}},\tag{6}\]
wo in der ersten Gleichung rechts das \Sp{Legendre}sche Zeichen gemeint ist und in der zweiten Gleichung \(D\), als durch \(2\) nicht teilbar, ungerade ist. Eine beliebige von \(0\) verschiedene Zahl \(m\) habe die Darstellung:
\[m=\pm p_1\cdot p_2\cdot p_3\cdots,\]
wo \(p_1\), \(p_2\), \(p_3\), \(\cdots\) die gleichen oder verschiedenen in \(m\) aufgehenden positiven Primzahlen sind. Dann soll gelten:
\[\EqKey{or-eq-622-7}(D, m)=(D, \pm 1)\cdot(D, p_1)\cdot(D, p_2)\cdot(D, p_3)\cdots\tag{7}\]
Das Symbol \((D, m)\) ist jetzt für jede Diskriminante \(D\) und jede ganze Zahl \(m\) eindeutig bestimmt. Es hat stets einen der drei Werte \(0\), \(+1\), \(-1\), und zwar den Wert \(0\) stets und nur dann, wenn \(D\) und \(m\) nicht teilerfremd sind.

Die jetzt abzuleitenden Eigenschaften des Symbols \((D, m)\) ergeben sich teils leicht aus den vorstehenden Erklärungen, teils sind sie einfache Folgen des Reziprozitätsgesetzes (vgl. \Go{or-f-FR3-230}{S. 230}). Aus \Go{or-eq-622-7}{(7)} ergibt sich für irgend zwei Zahlen \(m\), \(m'\):
\[\EqKey{or-eq-623-8}(D, m)\cdot(D, m')=(D, mm'),\tag{8}\]
ebenso aus \Go{or-eq-622-5}{(5)} ff., falls \(a\) eine beliebige gegen \(m\) teilerfremde rationale ganze Zahl ist:
\[(a^{2}D, m)=(D, m).\tag{9}\] \NFolio{FR3}{238}Für eine positive ungerade Primzahl \(p\) haben wir entsprechend den „Ergänzungssätzen“ \Go{or-eq-602-8}{(8)} und \Go{or-eq-602-9}{(9)} \Go{or-f-FR3-228}{S. 228} zum Reziprozitätsgesetz:
\[\EqKey{or-eq-623-10}\left\{\begin{aligned} \left((-1)^{\frac{p-1}{2}}p, -1\right) & =(-1)^{\frac{p-1}{2}}=\left(\frac{-1}{p}\right), \\ \left((-1)^{\frac{p-1}{2}}p, 2\right) & =(-1)^{\frac{p^{2}-1}{8}}=\left(\frac{2}{p}\right). \end{aligned}\right.\tag{10}\]
Sind \(p\) und \(q\) zwei verschiedene positive ungerade Primzahlen, so folgt aus \Go{or-eq-622-6}{(6)} bei Benutzung des ersten Ergänzungssatzes:
\[\left((-1)^{\frac{p-1}{2}}p, q\right)=\left(\frac{(-1)^{\frac{p-1}{2}}p}{q}\right)=(-1)^{\frac{p-1}{2}\frac{q-1}{2}}\left(\frac{p}{q}\right).\]
Auf Grund des Reziprozitätsgesetzes folgt weiter:
\[\EqKey{or-eq-623-11}\left((-1)^{\frac{p-1}{2}}p, q\right)=\left(\frac{q}{p}\right),\tag{11}\]
eine Formel, die die Gleichungen \Go{or-eq-623-10}{(10)} für \(q=-1\) und \(q=2\) einschließt. Auf Grund von \Go{or-eq-622-7}{(7)} folgert man aus \Go{or-eq-623-10}{(10)} und \Go{or-eq-623-11}{(11)} sowie aus einer bekannten Eigenschaft des \Sp{Legendre}schen Zeichens den Satz: \emph{Für jede positive ungerade Primzahl \(p\) und jede durch \(p\) nicht teilbare rationale ganze Zahl \(m\) gilt die Regel:}
\[\EqKey{or-eq-623-12}\left((-1)^{\frac{p-1}{2}}p, m\right)=\left(\frac{m}{p}\right).\tag{12}\]
Für die übrigen drei Primdiskriminanten \Go{or-eq-621-4}{(4)} und ein beliebiges ungerades \(m\) gelten die Gleichungen:
\[\EqKey{or-eq-623-13}\left\{\begin{gathered} (-4, m)=(-1)^{\frac{m-1}{2}},\quad (8, m)=(-1)^{\frac{m^{2}-1}{2}}\Sic{130}, \\ (-8, m)=(-1)^{\frac{m-1}{2}+\frac{m^{2}-1}{8}}, \end{gathered}\right.\tag{13}\]
die man auf Grund einfacher zahlentheoretischer Betrachtungen zeigt. Für irgend zwei Diskriminanten \(D\), \(D'\) und ein beliebiges \(m\) kann man jetzt das Gesetz zeigen:
\[\EqKey{or-eq-623-14}(D\cdot D', m)=(D, m)\cdot(D', m).\tag{14}\]
Dies ist sicher richtig, wenn mindestens eine der Diskriminanten \(D\), \(D'\) nicht teilerfremd gegen \(m\) ist, weil dann nämlich beide Seiten der Gleichungen \Go{or-eq-623-14}{(14)} gleich \(0\) sind. Es seien also weiter \(m\) und \(D\cdot D'\) teilerfremd. Dann folgt \Go{or-eq-623-14}{(14)} für \(m=1\) und \(m=-1\) sofort aus der zweiten und dritten Gleichung \Go{or-eq-622-5}{(5)}, sowie für \(m=2\) aus der zweiten Gleichung \Go{or-eq-622-6}{(6)}, da für zwei ungerade Zahlen \(D\), \(D'\) die Kongruenz:
\[\frac{(D\cdot D')^{2}-1}{8}\equiv\frac{D^{2}-1}{8}+\frac{D'^{2}-1}{8} \pmod{2}\]
gilt. Ist \(m\) eine positive Primzahl, so folgt \Go{or-eq-623-14}{(14)} aus der ersten Gleichung \Go{or-eq-622-6}{(6)} und einer bekannten Eigenschaft des \Sp{Legendre}schen Zeichens. \NFolio{FR3}{239}Von hieraus schließt man auf die allgemeine Gültigkeit der Gleichung \Go{or-eq-623-14}{(14)} auf Grund der Erklärung \Go{or-eq-622-7}{(7)} von \((D, m)\) bei zusammengesetztem \(m\).

Als einen alle besonderen Fälle erschöpfend umfassenden \emph{Ausdruck des Reziprozitätsgesetzes für unser Symbol} haben wir:
\[\EqKey{or-eq-624-15}(D, D')=(-1)^{\frac{\operatorname{sg}(D)-1}{2}\cdot\frac{\operatorname{sg}(D')-1}{2}}(D', D),\tag{15}\]
\emph{wo also das rechts stehende Vorzeichen nur dann negativ ist, wenn beide Diskriminanten \(D\), \(D'\) negativ sind.} Der Beweis dieser grundlegenden Gleichung wird durch vollständige Induktion geführt. Die Gleichung \Go{or-eq-624-15}{(15)} bestehe für die beiden Paare \(D_1\), \(D'\) und \(D_2\), \(D'\); dann gilt sie auch für das Paar \(D_1D_2\), \(D'\). Man beweist dies, indem man die beiden als bestehend angenommenen Gleichungen miteinander multipliziert, rechts und links die Relation \Go{or-eq-623-14}{(14)} anwendet und die offenbar richtige Kongruenz:
\[\EqKey{or-eq-624-16}\frac{\operatorname{sg}(D_1)+\operatorname{sg}(D_2)-2}{2}\equiv\frac{\operatorname{sg}(D_1D_2)-1}{2} \pmod{2}\tag{16}\]
benutzt. Genau so folgt die Gültigkeit von \Go{or-eq-624-15}{(15)} für das Paar \(D\), \(D_1'\cdot D_2'\), wenn sie für die beiden Paare \(D\), \(D_1'\) und \(D\), \(D_2'\) gilt. Der Satz \Go{or-eq-624-15}{(15)} gilt demnach allgemein, wenn er für jede Kombination zweier Primdiskriminanten \(D\), \(D'\) gilt.

Um dies zu prüfen, setzen wir zuerst:
\[D=(-1)^{\frac{p-1}{2}}p,\quad D'=(-1)^{\frac{q-1}{2}}q,\]
wo \(p\) und \(q\) zwei positive ungerade Primzahlen sind. Es folgt:
\[(D, D')=\left(D, (-1)^{\frac{q-1}{2}}q\right)=\left(D, (-1)^{\frac{q-1}{2}}\right)(D, q)=(-1)^{\frac{p-1}{2}\frac{q-1}{2}}\left(\frac{D}{q}\right).\]
Da man nun:
\[\left(\frac{D}{q}\right)=\left(\frac{(-1)^{\frac{p-1}{2}}p}{q}\right)=(-1)^{\frac{p-1}{2}\frac{q-1}{2}}\left(\frac{p}{q}\right)\]
hat, so ergibt sich bei Benutzung des Reziprozitätssatzes die erste der beiden Gleichungen:
\[(D, D')=\left(\frac{p}{q}\right)=(-1)^{\frac{p-1}{2}\frac{q-1}{2}}\left(\frac{q}{p}\right),\quad (D', D)=\left(\frac{q}{p}\right),\]
während die zweite aus der ersten bei Austausch von \(D\) und \(D'\) folgt. Es ergibt sich:
\[(D, D')=(-1)^{\frac{p-1}{2}\frac{q-1}{2}}(D', D)\]
und damit die Gleichung \Go{or-eq-624-15}{(15)}, da \(p\equiv\operatorname{sg}(D)\), \(q\equiv\operatorname{sg}(D') \pmod{4}\) gilt.

Da aus dem Bestehen der Gleichung \Go{or-eq-624-15}{(15)} auch ihre Gültigkeit für das Paar \(D'\), \(D\) folgt, so haben wir nur noch die drei Fälle \(D'=-4\), \NFolio{FR3}{240}\(+8\) und \(-8\) zu prüfen, während in jedem Falle \(D\) seine Bedeutung behält. Für \(D'=-4\) hat man:
\[\begin{aligned} & (D, D')=(D, -4)=(D, -1)=\operatorname{sg}(D)=(-1)^{\frac{\operatorname{sg}(D)-1}{2}}, \\ & (D', D)=\left(-4, (-1)^{\frac{p-1}{2}}\right)(-4, p)=(-1)^{\frac{p-1}{2}}\left(\frac{-1}{p}\right)=+1, \end{aligned}\]
woraus sich \Go{or-eq-624-15}{(15)} ergibt. Im Falle \(D'=8\) hat man:
\[\begin{aligned} & (D, 8)=(D, 2)=(-1)^{\frac{p^{2}-1}{8}}, \\ & (8, D)=(8, p)=\left(\frac{2}{p}\right)=(-1)^{\frac{p^{2}-1}{8}} \end{aligned}\]
und damit ist \Go{or-eq-624-15}{(15)} wieder erreicht. Im Falle \(D'=-8\) endlich gelten die Gleichungen:
\[\begin{aligned} & (D, -8)=\left((-1)^{\frac{p-1}{2}}p, -1\right)\left((-1)^{\frac{p-1}{2}}p, 2\right)=(-1)^{\frac{p-1}{2}+\frac{p^{2}-1}{8}}, \\ & (-8, D)=\left(-8, (-1)^{\frac{p-1}{2}}\right)(-8, p)=(-1)^{\frac{p-1}{2}}\left(\frac{-2}{p}\right)=(-1)^{\frac{p^{2}-1}{8}}, \end{aligned}\]
die gleichfalls leicht zu \Go{or-eq-624-15}{(15)} zurückführen. Damit ist diese Gleichung in allen Fällen als richtig erkannt. Es ist hier übrigens gelegentlich von der für jedes gegen \(D\) teilerfremde \(m\) gültigen Gleichung:
\[(D, m^{2}m')=(D, m')\tag{17}\]
Gebrauch gemacht, die aus \Go{or-eq-622-7}{(7)} folgt.

Eine besonders wichtige Eigenschaft unseres Symbols wird durch die Gleichung gegeben:
\[\EqKey{or-eq-627-18}(D, m)=(D, m'),\quad\text{falls}\quad m\equiv m' \pmod{D}\tag{18}\]
ist. Dies ist einleuchtend, wenn \(m\) und damit \(m'\) gegen \(D\) nicht teilerfremd sind. Im übrigen gilt der Satz \Go{or-eq-627-18}{(18)} wegen \Go{or-eq-623-14}{(14)} allgemein, wenn er für alle Primdiskriminanten \(D\) richtig ist. Für diese folgt er aber aus \Go{or-eq-623-12}{(12)} bzw. \Go{or-eq-623-13}{(13)}.

Speziell folgt aus \Go{or-eq-627-18}{(18)} für Diskriminanten:
\[(D, D_1)=(D, D_2),\quad\text{falls}\quad D_1\equiv D_2 \pmod{D}\]
ist. Nach dem Reziprozitätssatz \Go{or-eq-624-15}{(15)} und der Kongruenz \Go{or-eq-624-16}{(16)} ergibt sich hieraus:
\[\EqKey{or-eq-628-19}(D_1, D)=(-1)^{\frac{\operatorname{sg}(D)-1}{2}\cdot\frac{\operatorname{sg}(D_1D_2)-1}{2}}(D_2, D),\text{ falls }D_1\equiv D_2 \pmod{D}\tag{19}\]
ist. Man nehme hier \(D_1\) und \(D_2\) ungerade und setze \(D=4m\), unter \(m\) eine beliebige ganze Zahl verstanden. Da \((D, 4m)=(D, m)\) ist, so folgt:
\[\EqKey{or-eq-628-20}(D_1, m)=(-1)^{\frac{\operatorname{sg}(m)-1}{2}\cdot\frac{\operatorname{sg}(D_1D_2)-1}{2}}(D_2, m),\text{ falls }D_1\equiv D_2 \pmod{4m}\tag{20}\]
ist. Dies gilt aber auch für gerade \(D_1\), \(D_2\) und damit allgemein. Ist nämlich dann auch \(m\) gerade, so heißt die Gleichung \Go{or-eq-628-20}{(12)}\Sic{131} einfach \(0=0\). Ist aber \(m\equiv 1 \pmod{4}\), so folgt \Go{or-eq-628-20}{(20)} aus \Go{or-eq-628-19}{(19)} für \(D=m\). Man wolle berücksichtigen, daß bei ungeradem \(m\) und durch \(4\) teilbaren \(D_1\), \(D_2\) aus \NFolio{FR3}{241}\(D_1\equiv D_2 \pmod{4}\Sic{132}\) stets die Kongruenz \Go{or-eq-628-20}{(20)} folgt. Endlich hat man für \(m\equiv 3 \pmod{4}\) in \Go{or-eq-628-19}{(19)} zunächst \(D=-m\) einzutragen und zweimal die Regel:
\[(D, -m)=(D, -1)(D, m)=(-1)^{\frac{\operatorname{sg}(D)-1}{2}}(D, m)\]
anzuwenden. Man findet:
\[(-1)^{\frac{\operatorname{sg}(D_1)-1}{2}}(D_1, m)=(-1)^{\frac{\operatorname{sg}(-m)-1}{2}\cdot\frac{\operatorname{sg}(D_1D_2)-1}{2}+\frac{\operatorname{sg}(D_2)-1}{2}}(D_2, m),\]
was man mit Hilfe von \Go{or-eq-624-16}{(16)} umrechnet auf:
\[(D_1, m)=(-1)^{\frac{\operatorname{sg}(-m)+1}{2}\cdot\frac{\operatorname{sg}(D_1D_2)-1}{2}}(D_2, m).\]
Dies führt wegen \(\operatorname{sg}(-m)+1\equiv\operatorname{sg}(m)-1 \pmod{4}\) sofort zur Gleichung \Go{or-eq-628-20}{(20)} zurück, die damit allgemein bewiesen ist.

Indem man abwechselnd die Regeln \Go{or-eq-627-18}{(18)} und \Go{or-eq-628-20}{(20)} anwendet, kann man ein Rekursionsverfahren zur Berechnung unseres Symbols ausbilden. Um z. B. den Wert \((97, 55)\) zu berechnen, wendet man zunächst \Go{or-eq-627-18}{(18)} an:
\[55\equiv -42 \pmod{97},\quad (97, 55)=(97, -42).\]
Sodann folgert man aus \Go{or-eq-628-20}{(20)}:
\[97\equiv -71 \pmod{4\cdot 42},\quad (97, -42)=-(-71, -42).\]
Durch Fortsetzung des Verfahrens findet man:
\[\begin{aligned} (97, 55) & =(97, -42)=-(-71, -42)=-(-71, 29) \\ & =-(45, 29)=-(45, -16)=(-19, -16) \\ & =(-19, 3)=(5, 3)=(5, -2)=-(-3, -2) \\ & =-(-3, 1)=-1. \end{aligned}\]
Man bestätigt das Ergebnis leicht durch:
\[\begin{gathered} (97, 55)=(97, 5)(97, 11) \\ =\left(\frac{97}{5}\right)\left(\frac{97}{11}\right)=\left(\frac{2}{5}\right)\left(\frac{9}{11}\right)=-1. \end{gathered}\]

Für die Berechnung der Anzahl der Idealklassen in einem quadratischen Körper haben wir noch eine letzte Eigenschaft unseres Symbols zu nennen. Zunächst überzeuge man sich von der Tatsache, \emph{daß man für jede eigentliche, also nicht rein quadratische Diskriminante \(D\) eine Zahl \(l\) so wählen kann, daß \((D, l)=-1\) ist.} Ist nämlich \(\mathbf{D}\) der Stamm von \(D\), so hat man, wenn \(l\) teilerfremd gegen \(D\) ist, zufolge \Go{or-eq-620-2}{(2)}
\[(D, l)=(\mathbf{D}, l).\]
Nun ist, da \(D\) kein reines Quadrat ist, \(\mathbf{D}\) entweder selbst eine Primdiskriminante oder ein Produkt von mehreren solchen. Wir setzen, unter \(P\) eine Primdiskriminante verstanden, \(\mathbf{D}=P\cdot D'\), wo \(D'\) teilerfremd gegen \(P\) ist. Man wähle \(l_0\) so, daß \((P, l_0)=-1\) wird, was nach \Go{or-eq-623-12}{(12)} und \Go{or-eq-623-13}{(13)} keine Schwierigkeit hat. Dann berechne man \(l\) derart, daß:
\[l\equiv l_0 \pmod{P},\quad l\equiv 1 \pmod{D'}\] \NFolio{FR3}{242}ist, und daß \(l\) auch durch keine der etwa noch in \(D\), aber nicht in \(P\) und \(D'\) aufgehenden Primzahlen teilbar ist. Dann ist in der Tat:
\[(D, l)=(\mathbf{D}, l)=(P, l)(D', l)=(P. l_0)(D', 1)=-1.\]

Wir bilden nun die Summe:
\[S=\sum_{m}(D, m)\]
für eine eigentliche Diskriminante \(D\), bezogen auf ein System von \(|D|\mon{D}\) inkongruenten Zahlen \(m\). Dann folgt, wenn man mit der Gleichung \(-1=(D, l)\) multipliziert und rechts von der Relation \Go{or-eq-623-8}{(8)} Gebrauch macht:
\[-S=\sum_{m}(D, l)(D, m)=\sum_{m}(D, lm).\]
Da \(l\) teilerfremd gegen \(D\) ist, so durchläuft mit \(m\) auch \(lm\) ein System von \(|D|\mon{D}\) inkongruenten Zahlen. Wegen \Go{or-eq-627-18}{(18)} ist also die Summe in der letzten Gleichung rechts wieder gleich \(S\), so daß \(S=0\) folgt. \emph{Ist \(D\) eine eigentliche Diskriminante, so gilt stets:}
\[\EqKey{or-eq-631-21}\sum_{m}(D, m)=0,\tag{21}\]
\emph{wo sich die Summe auf ein System \(\mkern-8mu\mon{D}\) inkongruenter Zahlen \(m\) bezieht; im System dieser \(|D|\) Zahlen \(m\) finden sich also genau so viele Zahlen, für die \((D, m)=-1\) ist, wie Zahlen, für die \((D, m)=+1\) gilt.}

\Head{\SecKey{2.2-s3}\HeadMark{2.2-h632}{§ 3. Ausführungen über Gaußsche Summen}§ 3. Ausführungen über Gaußsche Summen.}
Ist \(p\) eine positive ungerade Primzahl und \(a\) eine nicht durch \(p\) teilbare rationale ganze Zahl, so hat man nach \GoV{I}{or-xq-427-12}{(12)} in \GoV{I}{or-f-FR1-427}{I, 427}:
\[\sum_{l=0}^{p-1}e^{\frac{2a\pi i}{p}l^{2}}=\left(\frac{a}{p}\right)i^{\left(\frac{p-1}{2}\right)^{2}}\sqrt{p},\]
wo links eine sogenannte \Sp{Gauß}sche Summe steht, rechts der erste Faktor das \Sp{Legendre}sche Zeichen ist und \(\sqrt{p}\) positiv zu nehmen ist. Die Formel nimmt durch Abzug der Gleichung:
\[\sum_{k=0}^{p-1}e^{\frac{2a\pi i}{p}k}=0\]
die ein wenig abgeänderte Gestalt an:
\[\sum_{k=1}^{p-1}\left(\frac{k}{p}\right)e^{\frac{2a\pi i}{p}k}=\left(\frac{a}{p}\right)i^{\left(\frac{p-1}{2}\right)^{2}}\sqrt{p}.\]
Man setze hier:
\[(-1)^{\frac{p-1}{2}}p=D,\quad \left(\frac{k}{p}\right)=(D, k),\quad \left(\frac{a}{p}\right)=(D, a)\]
und findet:
\[\EqKey{or-eq-633-1}\sum_{k=0}^{|D|-1}(D, k)e^{\frac{2a\pi i}{|D|}k}=(D, a)i^{\frac{1-\operatorname{sg}(D)}{2}}\sqrt{|D|},\tag{1}\] \NFolio{FR3}{243}wo man rechts den Exponenten von \(i\) leicht bestätigt und links auch \(k=0\) zulassen kann, da \((D, 0)=0\) ist. Zufolge \Go{or-eq-631-21}{(21)} \Go{or-2.2-s2}{§ 2} gilt diese Gleichung auch für ein durch \(p\) teilbares \(a\), also für alle rationalen ganzen Zahlen \(a\).

Die Gleichung \Go{or-eq-633-1}{(1)} ist zunächst für alle ungeraden Primdiskriminanten \(D\) bewiesen. Man überzeugt sich aber leicht vermöge der Einzeldurchrechnung, daß sie unverändert auch für die drei geraden Primdiskriminanten \(D=-4\), \(+8\) und \(-8\) richtig ist. \emph{Sie gilt demnach für alle Primdiskriminanten.}

Die Gleichung \Go{or-eq-633-1}{(1)} sei nun für die beiden zueinander teilerfremden Diskriminanten \(D'\) und \(D''\) richtig. Man hat also:
\[\EqKey{or-eq-635-2}\left\{\begin{aligned} & \sum_{k'}(D', k')e^{\frac{2a\pi i}{|D'|}k'}=(D', a)i^{\frac{1-\operatorname{sg}(D')}{2}}\sqrt{|D'|}, \\ & \sum_{k''}(D'', k'')e^{\frac{2a\pi i}{|D''|}k''}=(D'', a)i^{\frac{1-\operatorname{sg}(D'')}{2}}\sqrt{|D''|}, \end{aligned}\right.\tag{2}\]
wobei die Summationsbuchstaben volle Restsysteme \(\mkern-8mu\mon{D'}\) bzw. \(D''\) zu durchlaufen haben. Man multipliziere die Gleichungen \Go{or-eq-635-2}{(2)} miteinander, setze \(D'D''=D\) und wende rechts die Regel \Go{or-eq-623-14}{(14)}, \Go{or-f-FR3-238}{S. 238} an:
\[\sum_{k', k''}(D', k')(D'', k'')e^{\frac{2a\pi i}{|D|}(k'|D''|+k''|D'|)}=(D, a)i^{\frac{1-\operatorname{sg}(D')}{2}+\frac{1-\operatorname{sg}(D'')}{2}}\sqrt{|D|}.\]
Schreibt man nun:
\[k'|D''|+k''|D'|=k,\]
so durchläuft, da \(D'\) und \(D''\) als teilerfremd vorausgesetzt wurden, \(k\) gerade genau ein volles Restsystem \(\mkern-8mu\mon{|D|}\). Weiter gilt:
\[(D', k)=(D', k'|D''|)=(D', k')(D', |D''|)=(D', k')(D'', D'),\]
da man leicht:
\[(D', |D''|)=\left(D', \operatorname{sg}(D'')\right)(D', D'')=(-1)^{\frac{\operatorname{sg}(D')-1}{2}\cdot\frac{\operatorname{sg}(D'')-1}{2}}(D', D'')=(D'', D')\]
bestätigt. Man hat also:
\[(D', k')=(D', k)(D'', D'),\quad (D'', k'')=(D'', k)(D', D''),\]
wobei die zweite Gleichung aus der ersten durch Austausch von \(D'\), \(k'\) mit \(D''\), \(k''\) folgt. Es gilt somit:
\[(D', k')(D'', k'')=(D, k)(-1)^{\frac{\operatorname{sg}(D')-1}{2}\cdot\frac{\operatorname{sg}(D'')-1}{2}}.\]
Das Ergebnis der Multiplikation der beiden Gleichungen \Go{or-eq-635-2}{(2)} ist hiernach, da man überdies noch leicht die Gleichung:
\[(-1)^{\frac{\operatorname{sg}(D')-1}{2}\cdot\frac{\operatorname{sg}(D'')-1}{2}}=i^{\frac{1-\operatorname{sg}(D')}{2}+\frac{1-\operatorname{sg}(D'')}{2}-\frac{1-\operatorname{sg}(D'D'')}{2}}\]
feststellt, einfach wieder die Gleichung \Go{or-eq-633-1}{(1)} für das Produkt \(D\) der beiden Diskriminanten \(D'\), \(D''\).

Man erinnere sich nun, daß eine Stammdiskriminante stets als ein Produkt von Primdiskriminanten darstellbar ist, von denen je zwei teilerfremd \NFolio{FR3}{244}sind. Damit ist folgender Satz bewiesen: \emph{Die Relation \Go{or-eq-633-1}{(1)}, in der die rechts stehende Wurzel positiv zu nehmen ist und \(a\) eine beliebige ganze rationale Zahl bedeutet, ist für jede Stammdiskriminante \(D\) gültig.}

\Head{\SecKey{2.2-s4}\HeadMark{2.2-h637}{§ 4. Anzahl der Idealklassen in einem quadratischen Körper}§ 4. Anzahl der Idealklassen in einem quadratischen Körper.}
Es sollen jetzt die Formeln \Go{or-eq-422-19}{(19)} und \Go{or-eq-423-20}{(20)}, \Go{or-f-FR3-154}{S. 154} zur Bestimmung der Anzahl \(h\) der Idealklassen eines quadratischen Körpers \(\mathfrak{K}\) weiter entwickelt werden. Der in \Go{or-eq-412-1}{(1)}, \Go{or-f-FR3-149}{S. 149} gegebene Grenzwert \(g\) stellt sich verschieden dar, je nachdem \(\mathbf{D}\) negativ oder positiv ist. Der erste Fall eines imaginären quadratischen Körpers ist deshalb besonders einfach, weil hier außer Einheitswurzeln überhaupt keine Einheiten auftreten, also die in der Einheitentheorie (\Go{or-f-FR3-131}{S. 131} ff.) mit \(t\) bezeichnete Anzahl gleich \(0\) ist. Aus den Entwicklungen von \Go{or-f-FR3-142}{S. 142} ff. ergibt sich:
\[\EqKey{or-eq-638-1}g=\frac{2\pi}{m\sqrt{-\mathbf{D}}},\quad \mathbf{D}<0,\tag{1}\]
wo die Anzahl \(m\) der in \(\mathfrak{K}\) auftretenden Einheitswurzeln gleich \(6\), \(4\) oder \(2\) ist, je nachdem \(-\mathbf{D}=3\), \(4\) oder \(>4\) ist. Ist hingegen \(\mathfrak{K}\) reell, so hat man \emph{eine} Grundeinheit \(\eta\), die positiv und \(>1\) gewählt werden kann (vgl. \Go{or-f-FR3-233}{S. 233}). Dann ist nach \Go{or-f-FR3-141}{S. 141} der Regulator \(R=\log\eta\), wo der natürliche Logarithmus reell zu wählen ist. Da übrigens für \(\mathbf{D}>0\) die Anzahl \(m\) der in \(\mathfrak{K}\) auftretenden Einheitswurzeln stets gleich \(2\) ist, so folgt:
\[\EqKey{or-eq-638-2}g=\frac{2\log\eta}{\sqrt{\mathbf{D}}},\quad \mathbf{D}>0.\tag{2}\]

In der Produktdarstellung \Go{or-eq-423-23}{(23)}, \Go{or-f-FR3-155}{S. 155} der Funktion \(\zeta(s, \mathfrak{K})\) des Körpers \(\mathfrak{K}\) kann man den bzw. die beiden auf die einzelne rationale Primzahl \(p\) bezogenen Faktoren mit Hilfe des Symbols \((D\Sic{133}, p)\) so schreiben:
\[\frac{1}{1-p^{-s}}\cdot\frac{1}{1-(\mathbf{D}, p)p^{-s}}.\]
Man findet demnach:
\[\zeta(s, \mathfrak{K})=\zeta(s)\cdot\prod_{p}\frac{1}{1-(\mathbf{D}, p)p^{-s}},\tag{3}\]
wo der erste Faktor rechts die \Sp{Riemann}sche \(\zeta\)-Funktion ist und sich das Produkt auf alle rationalen positiven Primzahlen \(p\) bezieht. Da:
\[\lim_{s=1}\left((s-1)\zeta(s)\right)=1\]
gilt, wenn \(s\) als reelle Variable gegen \(1\) abnimmt, so ergibt sich aus \Go{or-eq-422-19}{(19)}, \Go{or-f-FR3-154}{S. 154} für die Anzahl \(h\) der Idealklassen in \(\mathfrak{K}\):
\[gh=\lim_{s=1}\prod_{p}\frac{1}{1-(\mathbf{D}, p)p^{-s}}.\tag{4}\]

\NFolio{FR3}{245}Man verwandle das Produkt nach \Go{or-f-FR3-152}{S. 152} ff. in eine \Sp{Dirichlet}sche Reihe, wobei sich die Erweiterung unseres Symbols \((\mathbf{D}, p)\) auf \((\mathbf{D}, m)\) mit positiven rationalen ganzen \(m\) einstellt. Man gewinnt:
\[gh=\lim_{s=1}\sum_{m=1}^{\infty}\frac{(\mathbf{D}, m)}{m}\Sic{134}.\]
Aber für diese \Sp{Dirichlet}sche Reihe liegt nach \Go{or-f-FR3-151}{S. 151} ff. zufolge der Konvergenzbedingung \Go{or-eq-631-21}{(21)}, \Go{or-f-FR3-242}{S. 242} der Punkt \(s=1\) im Innern des Konvergenzintervalls. Wir finden demnach die grundlegende Gleichung:
\[\EqKey{or-eq-640-5}gh=\sum_{m=1}^{\infty}\frac{(\mathbf{D}, m)}{m}.\tag{5}\]

Unsere Aufgabe ist nun, die hier rechts stehende Summe auszuwerten. Zu diesem Zwecke setzen wir nach \Go{or-eq-633-1}{(1)}, \Go{or-f-FR3-242}{S. 242}:
\[(\mathbf{D}, m)=i^{\frac{\operatorname{sg}(\mathbf{D})-1}{2}}\frac{1}{\sqrt{|\mathbf{D}|}}\sum_{k=1}^{|\mathbf{D}|-1}(\mathbf{D}, k)e^{\frac{2m\pi i}{|\mathbf{D}|}k}\]
in \Go{or-eq-640-5}{(5)} ein und finden, wenn wir die Summationsfolge austauschen:
\[gh=i^{\frac{\operatorname{sg}(\mathbf{D})-1}{2}}\frac{1}{\sqrt{|\mathbf{D}|}}\sum_{k}\left((\mathbf{D}, k)\sum_{m}\frac{1}{m}e^{\frac{2k\pi i}{|\mathbf{D}|}m}\right).\]
Nun ist die linke Seite dieser Gleichung reell. Es verschwindet also rechts der imaginäre Bestandteil, so daß wir im Falle \(\mathbf{D}<0\) nur die Sinusglieder, für \(\mathbf{D}>0\) nur die Kosinusglieder der Exponentialfunktionen zu berücksichtigen haben. Wir erhalten:
\[\EqKey{or-eq-641-6}gh\sqrt{-\mathbf{D}}=\sum_{k}\left((\mathbf{D}, k)\sum_{m}\frac{1}{m}\sin m\frac{2k\pi}{|\mathbf{D}|}\right),\quad \mathbf{D}<0,\tag{6}\]
\[\EqKey{or-eq-641-7}gh\sqrt{\mathbf{D}}=\sum_{k}\left((\mathbf{D}, k)\sum_{m}\frac{1}{m}\cos m\frac{2k\pi}{\mathbf{D}}\right),\quad \mathbf{D}>0.\tag{7}\]
Wir behandeln beide Fälle gesondert und beginnen mit den imaginären Körpern.

I. \(\mathbf{D}<0\). Der Wert der inneren Summe in \Go{or-eq-641-6}{(6)} ist sofort angebbar. Aus den Elementen der Theorie der \Sp{Fourier}schen Reihen ist die Gleichung:
\[\sum_{m=1}^{\infty}(-1)^{m-1}\frac{\sin mx}{m}=\frac{1}{2}x,\quad -\pi<x<+\pi\]
wohlbekannt. Dem für \(x\) angegebenen Intervalle gehören alle Werte:
\[x=\frac{2k\pi}{|\mathbf{D}|}-\pi,\quad k=1,\ 2,\ 3,\ \cdots,\ |\mathbf{D}|-1\]
an. Man findet also unmittelbar:
\[\sum_{m}\frac{1}{m}\sin m\frac{2k\pi}{|\mathbf{D}|}=\frac{\pi}{2}-\frac{k\cdot\pi}{|\mathbf{D}|}.\] \NFolio{FR3}{246}Trägt man diesen Wert der Summe in \Go{or-eq-641-6}{(6)} ein, schreibt für \(g\) den Ausdruck in \Go{or-eq-638-1}{(1)} rechts und berücksichtigt, daß \(\sum\limits_{k}(\mathbf{D}, k)\) nach \Go{or-eq-631-21}{(21)}, \Go{or-f-FR3-242}{S. 242} verschwindet, so folgt für die Klassenanzahl:
\[\EqKey{or-eq-642-8}h=\frac{m}{2\mathbf{D}}\sum_{k=1}^{|\mathbf{D}|-1}k(\mathbf{D}, k).\tag{8}\]
Dies ist zunächst in den beiden niedersten Fällen unmittelbar zu bestätigen. Schreiben wir ausführlicher \(h(\mathbf{D})\) für \(h\), so hat man aus \Go{or-eq-642-8}{(8)}:
\[\begin{aligned} & h(-3)=\frac{6}{2(-3)}\left((-3, 1)+2(-3, 2)\right)=-(1-2)=1, \\ & h(-4)=\frac{4}{2(-4)}\left((-4, 1)+3(-4, 3)\right)=-\frac{1}{2}(1-3)=1, \end{aligned}\]
und in der Tat sind in diesen beiden Körpern alle Ideale Hauptideale, so daß beide Male die Klassenanzahl gleich \(1\) ist. Schließen wir diese beiden Fälle aus, so ist stets \(m=2\) und also:
\[\EqKey{or-eq-642-9}h=\frac{1}{\mathbf{D}}\sum_{k=1}^{|\mathbf{D}|-1}k(\mathbf{D}, k),\quad \mathbf{D}<-4.\tag{9}\]

Auch diese bereits höchst einfache Formel ist noch einer weiteren Vereinfachung fähig. Man kann \emph{erstlich im Falle eines ungeraden \(\mathbf{D}\)}, wenn \(l\) die ganzen Zahlen des Intervalls:
\[\EqKey{or-eq-643-10}0<l<\tfrac{1}{2}|\mathbf{D}|\tag{10}\]
durchläuft, die Summe \Go{or-eq-642-9}{(9)} in folgenden zwei Arten in zwei Summen zerlegen:
\[\begin{aligned} & h\mathbf{D}=\sum_{l}l(\mathbf{D}, l)+\sum_{l}(|\mathbf{D}|-l)(\mathbf{D}, -\mathbf{D}-l), \\ & h\mathbf{D}=\sum_{l}2l(\mathbf{D}, 2l)+\sum_{l}(|\mathbf{D}|-2l)(\mathbf{D}, -\mathbf{D}-2l). \end{aligned}\]
Nach \Go{or-2.2-s2}{§ 2} hat man nun die Gleichungen:
\[\begin{aligned} & (\mathbf{D}, -\mathbf{D}-l) & & =(\mathbf{D}, -l) & & =-(\mathbf{D}, l), \\ & (\mathbf{D}, -\mathbf{D}-2l) & & =(\mathbf{D}, -2l) & & =-(\mathbf{D}, 2l)=-(\mathbf{D}, 2)(\mathbf{D}, l), \end{aligned}\]
so daß die beiden vorstehenden Gleichungen, wenn man die zweite noch mit \((\mathbf{D}, 2)\) multipliziert, übergehen in:
\[\begin{aligned} & h\mathbf{D}=2\sum_{l}l(\mathbf{D}, l)+\mathbf{D}\sum_{l}(\mathbf{D}, l), \\ & h\mathbf{D}(\mathbf{D}, 2)=4\sum_{l}l(\mathbf{D}, l)+\mathbf{D}\sum_{l}(\mathbf{D}, l). \end{aligned}\]
Durch Abzug der zweiten Gleichung von der mit \(2\) multiplizierten ersten ergibt sich nach Forthebung von \(\mathbf{D}\):
\[\left(2-(\mathbf{D}, 2)\right)h=\sum_{l}(\mathbf{D}, l),\quad 0<l<\tfrac{1}{2}|\mathbf{D}|.\tag{11}\]

Man findet \emph{zweitens im Falle eines geraden \(\mathbf{D}\)}, da in \Go{or-eq-642-9}{(9)} das Summenglied mit \(k=\frac{1}{2}|\mathbf{D}|\) verschwindet, unter Einhaltung der Vorschrift \Go{or-eq-643-10}{(10)} die folgende Spaltung der Summe \Go{or-eq-642-9}{(9)}:
\[\EqKey{or-eq-644-12}h\mathbf{D}=\sum_{l}l(\mathbf{D}, l)+\sum_{l}(\tfrac{1}{2}|\mathbf{D}|+l)(\mathbf{D}, \tfrac{1}{2}|\mathbf{D}|+l).\tag{12}\] \NFolio{FR3}{247}Nun gilt aber bei geradem \(\mathbf{D}\) stets:
\[\EqKey{or-eq-644-13}(\mathbf{D}, \tfrac{1}{2}|\mathbf{D}|+l)=-(\mathbf{D}, l).\tag{13}\]
Um dies zu beweisen, nehmen wir zunächst an, daß die Stammdiskriminante \(\mathbf{D}=-4\mathbf{D}'\) sei, wo \(\mathbf{D}'\) eine ungerade Stammdiskriminante ist. Die Regeln von \Go{or-2.2-s2}{§ 2} ergeben:
\[\begin{gathered} (\mathbf{D}, \tfrac{1}{2}|\mathbf{D}|+l)=(-4, 2\mathbf{D}'+l)(\mathbf{D}', 2\mathbf{D}'+l)=-(-1)^{\frac{l-1}{2}}(\mathbf{D}', l) \\ =-(-4, l)(\mathbf{D}', l) \end{gathered}\]
und damit die zu beweisende Formel \Go{or-eq-644-13}{(13)}. Ist \(\mathbf{D}=8\mathbf{D}'\), wo \(\mathbf{D}'\) wieder eine ungerade Stammdiskriminante ist, so hat man folgende Gleichungen:
\[(\mathbf{D}, \tfrac{1}{2}|\mathbf{D}|+l)=(8, \tfrac{1}{2}|\mathbf{D}|+l)(\mathbf{D}', l)=(8, \tfrac{1}{2}|\mathbf{D}|+l)(8, l)\cdot(8, l)(\mathbf{D}', l).\]
Das Produkt der beiden ersten Faktoren rechts ist \(-1\), und die beiden letzten liefern \((\mathbf{D}, l)\), so daß man zu \Go{or-eq-644-13}{(13)} zurückkommt. Ebenso leicht erledigt sich der letzte Fall \(\mathbf{D}=-8\mathbf{D}'\). Mit Hilfe von \Go{or-eq-644-13}{(13)} folgt aus \Go{or-eq-644-12}{(12)}:
\[h\mathbf{D}=\sum_{l}l(\mathbf{D}, l)+\sum_{l}(\tfrac{1}{2}\mathbf{D}-l)(\mathbf{D}, l),\]
eine Gleichung, die sich nach Vereinfachung und Forthebung von \(\mathbf{D}\) zusammenzieht auf:
\[h=\tfrac{1}{2}\sum_{l}(\mathbf{D}, l),\quad 0<l<\tfrac{1}{2}|\mathbf{D}|.\tag{14}\]

Aber selbst der Faktor \(\frac{1}{2}\) kann hier durch Weiterentwicklung noch entfernt werden. Man beachte nämlich, daß das Summenglied für \(l=\frac{1}{4}|\mathbf{D}|\) stets verschwindet, da dieses \(l\) nicht teilerfremd gegen \(\mathbf{D}\) ist\Fn{Für \(\mathbf{D}=-4\mathbf{D}'\) ist der Fall \(\mathbf{D}'=1\) oben vorweggenommen und also jetzt ausgeschlossen.}. Wir haben also:
\[h=\tfrac{1}{2}\sum_{m}\left((\mathbf{D}, m)+(\mathbf{D}, \tfrac{1}{2}|\mathbf{D}|-m)\right),\quad 0<m<\tfrac{1}{4}|\mathbf{D}|.\]
Nun folgt aus \Go{or-eq-644-13}{(13)}:
\[(\mathbf{D}, \tfrac{1}{2}|\mathbf{D}|-m)=-(\mathbf{D}, -m)=(\mathbf{D}, m),\]
womit sich die rechte Seite der Gleichung für \(h\) auf die einfache Summe der Symbole \((\mathbf{D}, m)\) zusammenzieht.

Unter Zusammenfassung der Ergebnisse sind wir zu folgendem Satze gelangt: \emph{Die Anzahl \(h\) der Idealklassen in einem imaginären quadratischen Körper ist bei ungerader Grundzahl \(\mathbf{D}\) gegeben durch:}
\[h=\sum_{l}(\mathbf{D}, l)\quad\text{\emph{oder}}\quad =\tfrac{1}{3}\sum_{l}(\mathbf{D}, l),\quad 0<l<\tfrac{1}{2}|\mathbf{D}|,\tag{15}\]
\emph{je nachdem \(D\Sic{135}\equiv 1\) oder \(\equiv 5 \pmod{8}\) gilt; bei geradem \(\mathbf{D}\) hat man noch einfacher:}
\[h=\sum_{m}(\mathbf{D}, m),\quad 0<m<\tfrac{1}{4}|\mathbf{D}|.\tag{16}\]
Die erstaunliche Einfachheit dieser Formeln, die zu den schönsten Ergebnissen der \Sp{Dirichlet}schen Forschungen gehören, hat den Versuch nahegelegt, einen direkten Zusammenhang rein arithmetischer Art zwischen \NFolio{FR3}{248}den Klassenanzahlen \(h\) und den Symbolen \((\mathbf{D}, m)\) zu erkennen. Dies ist indessen noch nicht gelungen. Bis \(\mathbf{D}=-35\) hat man sechs quadratische Körper mit der Klassenanzahl \(h=1\), nämlich diejenigen der Grundzahlen \(-3\), \(-4\), \(-7\), \(-8\), \(-11\), \(-19\); für die übrigen findet man:
\[\begin{gathered} h(-15)=2,\quad h(-20)=2,\quad h(-23)=3,\quad h(-24)=2, \\ h(-31)=3,\quad h(-35)=2. \end{gathered}\]

II. \(\mathbf{D}>0\). Zur Auswertung der inneren Summe in \Go{or-eq-641-7}{(7)} knüpft man an die für \(r<1\) sicher geltenden Gleichungen:
\[-\log(1-re^{\pm\vartheta i})=re^{\pm\vartheta i}+\tfrac{1}{2}r^{2}e^{\pm 2\vartheta i}+\tfrac{1}{3}r^{3}e^{\pm 3\vartheta i}+\cdots,\]
durch deren Addition man findet:
\[-\tfrac{1}{2}\log(1-2r\cos\vartheta+r^{2})=r\cos\vartheta+r^{2}\frac{\cos 2\vartheta}{2}+r^{3}\frac{\cos 3\vartheta}{3}+\cdots.\]
Nun hat bereits \Sp{Abel} in Abschnitt V, a seiner bekannten Abhandlung über die Binomialreihe den Beweis geführt, daß die vorstehende Gleichung auch für \(r=1\) gültig bleibt\Fn{Nur dann, wenn \(\vartheta\) ein Multiplum von \(2\pi\) ist, divergiert die rechts stehende Reihe für \(r=1\). Entsprechend hat links der Logarithmus das Argument \(0\).}. Wir finden also:
\[\EqKey{or-eq-647-17}-\log\left(2\sin\frac{\vartheta}{2}\right)=\cos\vartheta+\frac{\cos 2\vartheta}{2}+\frac{\cos 3\vartheta}{3}+\cdots,\tag{17}\]
wobei für Winkel \(\vartheta\) des Intervalls \(0<\vartheta<2\pi\), wie solche allein in \Go{or-eq-641-7}{(7)} in Betracht kommen, der Logarithmus reell zu nehmen ist.

Mittels der Gleichung \Go{or-eq-647-17}{(17)} ergibt \Go{or-eq-641-7}{(7)}, wenn wir den Wert \Go{or-eq-638-2}{(2)} für \(g\) eintragen:
\[h=-\frac{1}{2\log\eta}\sum_{k}(\mathbf{D}, k)\log\left(2\sin\frac{k\pi}{\mathbf{D}}\right),\]
oder wenn wir noch die Gleichung \Go{or-eq-631-21}{(21)}, \Go{or-f-FR3-242}{S. 242} benutzen:
\[h=-\frac{1}{2\log\eta}\sum_{k}(\mathbf{D}, k)\log\sin\frac{k\pi}{\mathbf{D}}.\]
Wir bezeichnen nun die Zahlen \(k\) mit \(a\) oder \(b\), je nachdem \((\mathbf{D}, k)=+1\) bzw. \(=-1\) ist, und dürfen die \(k\), die nicht teilerfremd gegen \(\mathbf{D}\) sind, fortlassen. Dann folgt als Schlußergebnis: \emph{Die Anzahl \(h\) der Idealklassen im reellen quadratischen Körper der Grundzahl \(\mathbf{D}\) ist gegeben durch:}
\[h=\frac{1}{2\log\eta}\log\frac{\prod\limits_{b}\sin\frac{b\pi}{\mathbf{D}}}{\prod\limits_{a}\sin\frac{a\pi}{\mathbf{D}}}.\tag{18}\]
Hiernach gilt die sehr interessante Gleichung:
\[\EqKey{or-eq-648-19}\sqrt{\frac{\prod\limits_{b}\sin\frac{b\pi}{\mathbf{D}}}{\prod\limits_{a}\sin\frac{a\pi}{\mathbf{D}}}}=\eta^{h}.\tag{19}\] \NFolio{FR3}{249}Es steht also hier links stets eine Einheit des Körpers \(\mathfrak{K}\). Zur Bestimmung von \(h\) verfährt man so, daß man sich diese Einheit aus den Formeln der Kreisteilung zunächst als ganze Zahl von \(\mathfrak{K}=\left(\mathfrak{R}, \sqrt{\mathbf{D}}\right)\) berechnet und sodann die höchste Wurzel \(h\) dieser Einheit bestimmt, die noch dem Körper \(\mathfrak{K}\) angehört. \emph{Der Wurzelgrad \(h\) ist die Klassenanzahl, und wir haben damit zugleich eine Methode gefunden, die Grundeinheit \(\eta\) zu bestimmen.} Als Beispiel betrachten wir \(D\Sic{136}=13\), wo die Formeln der Kreisteilung in \GoV{I}{or-f-FR1-422}{I, 422} ff. bereits vorbereitet sind. Man findet hier:
\[2^{6}\prod_{a}\sin\frac{a\pi}{13}=\frac{13-3\sqrt{13}}{2},\quad 2^{6}\prod_{b}\sin\frac{b\pi}{13}=\frac{13+3\sqrt{13}}{2}.\]
Die Gleichung \Go{or-eq-648-19}{(19)} ergibt somit:
\[\eta^{2h}=\frac{13+3\sqrt{13}}{13-3\sqrt{13}}=\left(\frac{3+\sqrt{13}}{2}\right)^{2},\quad \eta^{h}=\frac{3+\sqrt{13}}{2}.\]
Keine Wurzel der rechts stehenden Zahl gehört dem Körper \(\mathfrak{K}\) an; also ist \(h=1\), und wir kommen damit in der Tat zu der schon \Go{or-f-FR3-233}{S. 233} angegebenen Grundeinheit von \(\mathfrak{K}\) zurück. Für \(\mathbf{D}=17\) hat man:
\[2^{8}\prod_{a}\sin\frac{a\pi}{17}=17-4\sqrt{17},\quad 2^{8}\prod_{b}\sin\frac{b\pi}{17}=17+4\sqrt{17}.\]
Auch hier ist \(h=1\), und man findet \(\eta=4+\sqrt{17}\) in Übereinstimmung mit \Go{or-f-FR3-233}{S. 233}.

\Head{\SecKey{2.2-s5}\HeadMark{2.2-h649}{§ 5. Zahlringe und Ringideale in einem quadratischen Körper}§ 5. Zahlringe und Ringideale in einem quadratischen Körper.}
Eine beliebige ganze Zahl \(\theta\) des Körpers \(\mathfrak{K}\) der Grundzahl \(\mathbf{D}\) habe in der Basis \(1\), \(\beta\) von \(\mathfrak{K}\) die Darstellung:
\[\theta=m+n\beta,\quad \beta=\frac{\mathbf{D}+\sqrt{\mathbf{D}}}{2}.\]
Der zu \(\theta\) gehörende Zahlring besteht nach \Go{or-f-FR3-53}{S. 53} aus allen ganzen Zahlen \((e_0+e_1\theta)\), wo \(e_0\) und \(e_1\) irgendwelche ganze rationale Zahlen sind. Die Zahlen dieses Ringes \(\mathfrak{O}\) sind gegeben durch:
\[\EqKey{or-eq-650-1}\omega=e_0+e_1(m+n\beta)=e_0+me_1+e_1\frac{n\mathbf{D}+\sqrt{n^{2}\mathbf{D}}}{2}.\tag{1}\]
Wesentlich ist, wie man sieht, hier nur der absolute Betrag der ganzen Zahl \(n\). Wir dürfen uns auf positive \(n\) beschränken und erhalten jeder rationalen ganzen positiven Zahl \(n\) entsprechend einen bestimmten Ring, den wir durch \(\mathfrak{O}_{n}\) bezeichnen und den \(n^{\text{ten}}\) Ring des Körpers \(\mathfrak{K}\) nennen\Fn{Bei quadratischen Körpern ist statt „Ring“ auch die Benennung „Zweig“ gebräuchlich.}. Dabei setzen wir weiterhin \(n>1\) voraus, da wir im „ersten Ring“ \(\mathfrak{O}_1\) nur wieder das System \(\mathfrak{e}\) aller ganzer Körperzahlen vor uns haben.

Die ganze Zahl:
\[D=n^{2}\mathbf{D}\tag{2}\] \NFolio{FR3}{250}heißt die „Diskriminante“ des \(n^{\text{ten}}\) Ringes \(\mathfrak{O}_{n}\). Nach \Go{or-f-FR3-236}{S. 236} ff. gelangen wir hier also zu den gesamten Diskriminanten \(D\) des gemeinsamen Stammes \(\mathbf{D}\), so daß nunmehr alle eigentlichen Diskriminanten bei den Ringen unserer Körper zweiten Grades (die „ersten“ Ringe eingeschlossen) zur Geltung kommen. Aus \Go{or-eq-650-1}{(1)} folgert man leicht den Satz: \emph{Eine „Basis“ des \(n^{\text{ten}}\) Ringes \(\mathfrak{O}_{n}\) wird mittels der Ringdiskriminante \(D\) durch die beiden Zahlen:}
\[\EqKey{or-eq-651-3}1,\ \frac{1+\sqrt{D}}{2}\quad\text{\emph{oder}}\quad 1,\ \frac{1}{2}\sqrt{D}\tag{3}\]
\emph{geliefert, je nachdem \(D\equiv 1\) oder \(\equiv 0 \pmod{4}\) gilt.} Dies ist natürlich so zu verstehen, daß jede Ringzahl \(\omega\) auf eine und nur eine Art in der Gestalt:
\[\EqKey{or-eq-651-4}\omega=e_0+e_1\frac{1+\sqrt{D}}{2}\quad\text{bzw.}\quad \omega=e_0+e_1\frac{\sqrt{D}}{2}\tag{4}\]
mittels rationaler ganzer \(e\) darstellbar ist, und daß alle Zahlen \Go{or-eq-651-4}{(4)} in \(\mathfrak{O}_{n}\) enthalten sind. Da nach \Go{or-f-FR3-86}{S. 86} der Führer \(\mathfrak{f}_{n}\) des Ringes \(\mathfrak{O}_{n}\) der größte gemeinsame Teiler aller Ideale von \(\mathfrak{K}\) ist, die je nur aus Ringzahlen bestehen, so findet man, \emph{daß der Führer \(\mathfrak{f}_{n}\) des \(n^{\text{ten}}\) Ringes \(\mathfrak{O}_{n}\) von \(\mathfrak{K}\) einfach das Hauptideal \([n]\) ist.}

Um den Begriff eines „Ringideals“ im \(n^{\text{ten}}\) Ringe \(\mathfrak{O}_{n}\) festzulegen, gehen wir von einem beliebigen gegen den Führer \([n]\) teilerfremden Ideal \(\mathfrak{a}\) von \(\mathfrak{K}\) aus und bilden den mit \(\mathfrak{a}_{n}\) zu bezeichnenden Durchschnitt:
\[\EqKey{or-eq-652-5}\mathfrak{a}_{n}=\mathfrak{D}(\mathfrak{a}, \mathfrak{O}_{n}),\tag{5}\]
bestehend aus allen in \(\mathfrak{a}\) enthaltenen Ringzahlen. Der Durchschnitt \(\mathfrak{e}_{n}\) des Einheitsideals \(\mathfrak{e}\) mit dem Ringe \(\mathfrak{O}_{n}\) ist natürlich der gesamte Ring \(\mathfrak{O}_{n}\) selbst, so daß wir statt \(\mathfrak{O}_{n}\) fortan auch die Bezeichnung \(\mathfrak{e}_{n}\) gebrauchen dürfen. Dem Durchschnitt \Go{or-eq-652-5}{(5)} kommen folgende Eigenschaften zu:

I. \emph{Gehören die Zahlen \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_{k}\) dem System \(\mathfrak{a}_{n}\) an, und sind \(\omega_1\), \(\omega_2\), \(\cdots\), \(\omega_{k}\) beliebige Ringzahlen, so ist auch die Zahl:}
\[\EqKey{or-eq-653-6}\omega_1\alpha_1+\omega_2\alpha_2+\cdots+\omega_{k}\alpha_{k}\tag{6}\]
\emph{in \(\mathfrak{a}_{n}\) enthalten.}

II. \emph{\(\mathfrak{a}_{n}\) ist teilerfremd gegen \([n]\), was besagen soll, daß jede Ringzahl \(\omega\) als Summe einer Zahl \(\alpha\) aus \(\mathfrak{a}_{n}\) und einer Zahl \(n\gamma\) aus \([n]\) darstellbar ist.}

Da sich nämlich die Ringzahlen bei Addition, Subtraktion und Multiplikation reproduzieren, so ist die Zahl \Go{or-eq-653-6}{(6)} in \(\mathfrak{O}_{n}\) enthalten. Sie ist aber auch in \(\mathfrak{a}\) und mithin in \(\mathfrak{a}_{n}\) enthalten. Wegen der Eigenschaft II beachte man, daß jede ganze Zahl von \(\mathfrak{K}\), also auch jede Ringzahl \(\omega\) als Summe einer Zahl \(\alpha\) von \(\mathfrak{a}\) und einer Zahl \(n\gamma\) von \([n]\) darstellbar ist, da \(\mathfrak{a}\) teilerfremd gegen \([n]\) ist. Aus \(\omega=\alpha+n\gamma\) folgt aber \(\alpha=\omega-n\gamma\), so daß \(\alpha\) in \(\mathfrak{e}_{n}\), mithin in \(\mathfrak{a}_{n}\) enthalten ist.

Jedes System \(\mathfrak{a}_{n}\) von Ringzahlen, das die Eigenschaften I und II hat, soll als ein „Ringideal“ oder genauer als ein „Ringideal in \(\mathfrak{O}_{n}\)“ bezeichnet werden. Diesen Ringidealen gegenüber mögen die Ideale von \(\mathfrak{K}\) \NFolio{FR3}{251}als „Stammideale“ benannt werden. \emph{Der Durchschnitt \(\mathfrak{a}_{n}=\mathfrak{D}(\mathfrak{a}, \mathfrak{O}_{n})\) eines gegen \([n]\) teilerfremden Stammideals \(\mathfrak{a}\) mit dem \(n^{\text{ten}}\) Ringe \(\mathfrak{O}_{n}\) ist ein Ringideal \(\mathfrak{a}\Sic{137}\) dieses Ringes; das Ideal \(\mathfrak{a}\) heiße auch der „Stamm“ dieses Ringideals.} Aus der Eigenschaft II folgt übrigens, daß ein Ringideal nicht nur aus der Zahl \(0\) bestehen kann; denn sonst würde die Ringzahl \(1\) nicht als Summe zweier aus \(\mathfrak{a}_{n}\) und \([n]\) entnommenen Zahlen darstellbar sein.

Haben wir soeben in \Go{or-eq-652-5}{(5)} jedem gegen \([n]\) teilerfremden Stammideale \(\mathfrak{a}\) eindeutig ein Ringideal \(\mathfrak{a}_{n}\) zugeordnet, so kann man auch umgekehrt jedem Ringideale \(\mathfrak{a}_{n}\) eindeutig ein gegen \([n]\) teilerfremdes Stammideal zuordnen. Sind nämlich \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_{k}\) irgendwelche Zahlen eines beliebigen Ringideals \(\mathfrak{a}_{n}\) und \(\gamma_1\), \(\gamma_2\), \(\cdots\), \(\gamma_{k}\) beliebige ganze Körperzahlen, so bilde man das Aggregat:
\[\EqKey{or-eq-657-7}\gamma_1\alpha_1+\gamma_2\alpha_2+\cdots+\gamma_{k}\alpha_{k}.\tag{7}\]
Das System aller so herstellbaren Körperzahlen nennen wir das „Produkt“ \(\mathfrak{e}\cdot\mathfrak{a}_{n}\) des Einheitsideals \(\mathfrak{e}\) und des Ringideals \(\mathfrak{a}_{n}\). Dann gilt der Satz: \emph{Das Produkt \(\mathfrak{e}\cdot\mathfrak{a}_{n}\) des Einheitsideals \(\mathfrak{e}\) mit dem Ringideale \(\mathfrak{a}_{n}\) ist ein gegen \([n]\) teilerfremdes Stammideal \(\mathfrak{a}\).} Die Eigenschaften eines Ideals \(\mathfrak{a}\) weist man am Produkte \(\mathfrak{e}\cdot\mathfrak{a}_{n}\) sofort nach. Da übrigens die Ringzahl \(1\) in der Gestalt \(1=\alpha+n\gamma\) als Summe einer Zahl \(n\gamma\) von \([n]\) und einer in \(\mathfrak{a}_{n}\), mithin in \(\mathfrak{a}\) enthaltenen Zahl \(\alpha\) darstellbar ist, so sind \(\mathfrak{a}\) und \([n]\) tatsächlich teilerfremd.

Die beiden besprochenen Operationen, nämlich die Bildung des Durchschnitts eines gegen \([n]\) teilerfremden Stammideals mit \(\mathfrak{e}_{n}\) und die Multiplikation eines Ringideals mit \(\mathfrak{e}\), sind einander invers. Wir zeigen zunächst den Satz: \emph{Ist \(\mathfrak{a}\) irgend ein gegen \([n]\) teilerfremdes Stammideal, und setzt man:}
\[\mathfrak{D}(\mathfrak{a}, \mathfrak{e}_{n})=\mathfrak{a}_{n},\quad \mathfrak{e}\cdot\mathfrak{a}_{n}=\mathfrak{a}',\tag{8}\]
\emph{so sind die Ideale \(\mathfrak{a}\) und \(\mathfrak{a}'\) einander gleich.} Erstlich sind alle Zahlen von \(\mathfrak{a}_{n}\) in \(\mathfrak{a}\) enthalten, also auch alle Zahlen von \(\mathfrak{e}\cdot\mathfrak{a}_{n}=\mathfrak{a}'\). Andererseits gilt für die Ringzahl \(1\) eine Gleichung:
\[1=\alpha_{n}+n\gamma,\]
wo \(\alpha_{n}\) in \(\mathfrak{a}_{n}\) enthalten ist und \(\gamma\) eine ganze Körperzahl bedeutet. Für eine beliebige Zahl \(\alpha\) aus \(\mathfrak{a}\) folgt:
\[\alpha=\alpha\alpha_{n}+n\gamma\cdot\alpha.\]
Die Zahl \(\alpha\alpha_{n}\) ist in \(\mathfrak{e}\cdot\mathfrak{a}_{n}=\mathfrak{a}'\) enthalten; die zweite Zahl \(n\gamma\alpha\) ist eine in \(\mathfrak{a}\) auftretende Ringzahl, die also in \(\mathfrak{a}_{n}\) und damit gleichfalls in \(\mathfrak{a}'\) vorkommt. Demnach ist auch \(\alpha\) und also jede Zahl von \(\mathfrak{a}\) in \(\mathfrak{a}'\) enthalten. Es ist also tatsächlich \(\mathfrak{a}=\mathfrak{a}'\).

Hierzu tritt noch der Satz: \emph{Ist \(\mathfrak{a}_{n}\) irgend ein Ringideal, und setzt man:}
\[\mathfrak{e}\cdot\mathfrak{a}_{n}=\mathfrak{a},\quad \mathfrak{D}(\mathfrak{a}, \mathfrak{e}_{n})=\mathfrak{a}_{n}',\tag{9}\]
\emph{so sind die Ringideale \(\mathfrak{a}_{n}\) und \(\mathfrak{a}_{n}'\) einander gleich.} Alle Zahlen von \(\mathfrak{a}_{n}\) sind in \(\mathfrak{a}\) enthaltene Ringzahlen und finden sich deshalb im Durchschnitt \(\mathfrak{a}_{n}'\). \NFolio{FR3}{252}Andererseits läßt sich eine beliebige Zahl \(\alpha_{n}'\) von \(\mathfrak{a}_{n}'\) zufolge der Eigenschaft II von \(\mathfrak{a}_{n}\) in der Gestalt:
\[\alpha_{n}'=\alpha_{n}+n\gamma\]
darstellen, wo \(\alpha_{n}\) in \(\mathfrak{a}_{n}\) enthalten ist und \(\gamma\) eine ganze Körperzahl bedeutet. Mit \(\alpha_{n}\) und \(\alpha_{n}'\) ist auch \(\alpha_{n}'-\alpha_{n}=n\gamma\) in \(\mathfrak{a}\) enthalten, also, da \(\mathfrak{a}\) und \([n]\) teilerfremd sind, auch \(\gamma\). Hiernach ist \(n\gamma\) im Zahlensystem \([n]\cdot\mathfrak{a}=[n]\cdot\mathfrak{e}\cdot\mathfrak{a}_{n}\) enthalten. Dieses besteht aus den Produkten aller Zahlen von \([n]\) mit allen Zahlen von \(\mathfrak{a}_{n}\) und aus den Summen solcher Produkte. Nach der Eigenschaft I von \(\mathfrak{a}_{n}\) sind die Zahlen dieses Systems, also auch \(n\gamma\), in \(\mathfrak{a}_{n}\) enthalten. Mit \(\alpha_{n}\) und \(n\gamma\) ist auch \(\alpha_{n}'\), d. h. jede Zahl von \(\mathfrak{a}_{n}'\), in \(\mathfrak{a}_{n}\) enthalten, so daß \(\mathfrak{a}_{n}'=\mathfrak{a}_{n}\) folgt.

Aus den aufgestellten Sätzen folgt das wichtige Ergebnis: \emph{Zwischen den gegen \([n]\) teilerfremden Stammidealen \(\mathfrak{a}\) des quadratischen Körpers \(\mathfrak{K}\) und den Ringidealen \(\mathfrak{a}_{n}\) des \(n^{\text{ten}}\) Ringes \(\mathfrak{O}_{n}\) von \(\mathfrak{K}\) besteht eine umkehrbar eindeutige Zuordnung.}

\Head{\SecKey{2.2-s6}\HeadMark{2.2-h661}{§ 6. Zahlstrahlen in einem quadratischen Körper}§ 6. Zahlstrahlen in einem quadratischen Körper.}
Zur weiteren Behandlung der Ringideale ist eine Zwischenbetrachtung über Zahlstrahlen im Körper \(\mathfrak{K}\) einzuschalten. Wir verstehen unter einem „Zahlstrahl“ oder kurz „Strahl“ des quadratischen Körpers \(\mathfrak{K}\) ein System von Körperzahlen von der Art, daß mit zwei dem System angehörenden Zahlen \(\alpha\) und \(\beta\) stets auch sowohl das Produkt \(\alpha\cdot\beta\) wie auch der Quotient \(\frac{\alpha}{\beta}\) im System auftreten\Fn{\Sp{Weber} benutzt statt „Strahl“ die Benennung „Gruppe“ mit der Begründung, daß die Zahlen eines Strahles insofern eine Gruppe bilden, als sie sich eben bei Multiplikation reproduzieren. Es wird hier die von R. \Sp{Fueter} in seiner „Synthetischen Zahlentheorie“ (Leipzig und Berlin, 1917) benutzte Bezeichnung „Strahl“ bevorzugt, da die Bezeichnung „Gruppe“ zu wenig charakteristisch ist.}. Alle gegen \([n]\) teilerfremden ganzen Zahlen von \(\mathfrak{K}\) und alle Quotienten dieser Zahlen zusammengenommen bilden einen solchen Strahl, der mit \(\mathfrak{S}^{(n)}\) oder (falls \(n\) nicht hinzugesetzt zu werden braucht) mit \(\mathfrak{S}\) bezeichnet wird. Ebenso bilden alle gegen \(n\) teilerfremden Zahlen des \(n^{\text{ten}}\) Ringes zusammen mit allen Quotienten dieser Zahlen einen mit \(\mathfrak{\longs}^{(n)}\) oder kurz \(\mathfrak{\longs}\) zu bezeichnenden Strahl, dessen Zahlen in \(\mathfrak{S}\) enthalten sind.

Da jede Zahl von \(\mathfrak{O}_{n}\mon{n}\) mit einer rationalen ganzen Zahl kongruent ist und übrigens alle rationalen ganzen Zahlen in \(\mathfrak{O}_{n}\) enthalten sind, so zerfallen die ganzen Zahlen von \(\mathfrak{\longs}\mon{n}\) in \(\varphi(n)\) Zahlklassen, unter \(\varphi(n)\) das in der rationalen Zahlentheorie gebrauchte Symbol für die Anzahl \(\mkern-8mu\mon{n}\) inkongruenter, gegen \(n\) teilerfremder rationaler ganzer Zahlen verstanden. Eine gebrochene Zahl \(\mu\) von \(\mathfrak{\longs}\) gestatte die beiden Darstellungen:
\[\EqKey{or-eq-663-1}\mu=\frac{\alpha}{\beta},\quad \mu=\frac{\alpha'}{\beta'}\tag{1}\] \NFolio{FR3}{253}als Quotient ganzer gegen \(n\) teilerfremder Zahlen von \(\mathfrak{\longs}\). Es sei:
\[\alpha\equiv a,\quad \beta\equiv b,\quad \alpha'\equiv a',\quad \beta'\equiv b' \pmod{n},\]
wo \(a\), \(b\), \(a'\), \(b'\) gegen \(n\) teilerfremde Zahlen der Reihe \(1\), \(2\), \(3\), \(\cdots\), \(n-1\) sind. Ist mit \(b^{-1}\), wie üblich, diejenige Zahl dieser Reihe gemeint, die der Kongruenz \(bx\equiv 1 \pmod{n}\) genügt, so teilen wir \(\mu\) der Klasse von \(a\cdot b^{-1}\) zu. \emph{Jede Zahl \(\mu\) gehört dann in eine und nur eine der \(\varphi(n)\) Zahlklassen.} Legt man nämlich die zweite Darstellung \Go{or-eq-663-1}{(1)} von \(\mu\) zugrunde, so gehört \(\mu\) in die Klasse von \(a'\cdot b'^{-1}\). Aus \(\alpha\beta'=\alpha'\beta\) folgt aber:
\[ab'\equiv a'b,\quad a\cdot b^{-1}\equiv a'\cdot b'^{-1} \pmod{n}.\]

Man zeigt ohne Mühe den Satz: Zwei Kongruenzen:
\[\EqKey{or-eq-664-2}\mu_1\equiv\mu_1',\quad \mu_2\equiv\mu_2' \pmod{n}\tag{2}\]
für Zahlen von \(\mathfrak{\longs}\) kann man miteinander multiplizieren und durcheinander dividieren, ohne daß unrichtige Ergebnisse entstehen. Die \(\varphi(n)\) gegen \(n\) teilerfremden Zahlen der Reihe \(1\), \(2\), \(3\), \(\cdots\), \(n-1\) mögen durch \(r_1=1\), \(r_2\), \(r_3\), \(\cdots\), \(r_{\varphi}\) bezeichnet werden. Der Strahl \(\mathfrak{\longs}\) zerfalle in die \(\varphi(n)\) Klassen \(\mathfrak{s}_1\), \(\mathfrak{s}_2\), \(\mathfrak{s}_3\), \(\cdots\), \(\mathfrak{s}_{\varphi}\), die durch die vorstehenden Reste \(r\) repräsentiert werden. Dann ist folgender Satz leicht ersichtlich: \emph{Das System \(\mathfrak{s}_1\) bildet für sich einen Strahl, dessen Zahlen mit \(r_{k}\) multipliziert im Produkte \(r_{k}\cdot\mathfrak{s}_1\) gerade alle Zahlen des Systems \(\mathfrak{s}_{k}\) liefern, so daß man \(\mathfrak{\longs}\) symbolisch als Summe:}
\[\EqKey{or-eq-664-3}\mathfrak{\longs}=\mathfrak{s}_1+r_2\cdot\mathfrak{s}_1+r_3\cdot\mathfrak{s}_1+\cdots+r_{\varphi}\cdot\mathfrak{s}_1\tag{3}\]
\emph{schreiben kann}\Fn{Bei der \Sp{Weber}schen Bezeichnungsweise ist \(\mathfrak{s}_1\) ein „Teiler“ der Gruppe \(\mathfrak{\longs}\), und man hat in \Go{or-eq-664-3}{(3)} die Zerlegung von \(\mathfrak{\longs}\) in „Nebengruppen“, entsprechend dem Teiler \(\mathfrak{s}_1\) vom „Index“ \(\varphi\).}.

Diese Betrachtungen übertragen sich leicht auf den Strahl \(\mathfrak{S}\). Die Anzahl der \(\mkern-8mu\mon{n}\) inkongruenten und gegen \(n\) teilerfremden Klassen ganzer Körperzahlen ist in \Go{or-eq-106-10}{(10)}, \Go{or-f-FR3-32}{S. 32} berechnet. Wir nennen diese Anzahl jetzt \(\psi(n)\), zum Unterschiede von \(\varphi(n)\), und finden, wenn wir wieder die rationalen Primfaktoren \(p\) von \(n\) in die drei Arten, je nachdem \((\mathbf{D}, p)=0\), \(+1\) oder \(-1\) ist, einteilen:
\[\psi(n)=\varphi(n)\cdot n\prod_{p}\left(1-\frac{(\mathbf{D}, p)}{p}\right).\tag{4}\]
Führen wir neben \(\varphi\) und \(\psi\) ein drittes Symbol \(\chi(n)\) in der Bedeutung:
\[\EqKey{or-eq-665-5}\chi(n)=n\prod_{p}\left(1-\frac{(\mathbf{D}, p)}{p}\right)\tag{5}\]
ein, so ist einfach \(\psi(n)=\varphi(n)\cdot\chi(n)\). Ist \(\beta\) teilerfremd gegen \([n]\), so ist die Kongruenz \(\beta\xi\equiv 1 \pmod{n}\) wieder nur durch die Zahlen einer der \(\psi(n)\) Klassen zu befriedigen. Wir können wieder sagen, auch diese Kongruenz habe eine und nur eine Lösung \(\beta^{-1}\). \emph{Daraufhin verteilen sich entsprechend wie oben alle Zahlen von \(\mathfrak{S}\)} in \emph{\(\psi(n)\) Zahlklassen.} Auch ist leicht ersichtlicht\Sic{138}, daß man in dem erweiterten Gebiet zwei Kongruenzen \Go{or-eq-664-2}{(2)} \NFolio{FR3}{254}für Zahlen \(\mu\) von \(\mathfrak{S}\) miteinander multiplizieren und durcheinander teilen darf, ohne daß das Ergebnis falsch wird.

Es ist nun leicht zu sehen, daß die durch \(1\) repräsentierte Zahlklasse von \(\mathfrak{S}\) gerade genau wieder den Strahl \(\mathfrak{s}_1\) liefert. Die in \Go{or-eq-663-1}{(1)} gegebene Zahl \(\mu\) gehöre nämlich dieser Zahlklasse an. Da mit \(\beta\) auch die konjugierte Zahl \(\overline{\beta}\) teilerfremd gegen \([n]\) ist, so hat man in \(\beta\overline{\beta}=b\) eine rationale ganze gegen \(n\) teilerfremde Zahl. Aus:
\[\mu=\frac{\alpha}{\beta}=\frac{\alpha\overline{\beta}}{b}\equiv 1,\quad \alpha\overline{\beta}\equiv b \pmod{n}\]
folgt, daß nicht nur \(b\) (als rationale ganze Zahl), sondern auch \(\alpha\overline{\beta}\) eine Ringzahl ist, so daß \(\mu\) in der Tat dem Strahle \(\mathfrak{s}_1\) angehört. Umgekehrt gehört selbstverständlich jede Zahl von \(\mathfrak{s}_1\) der durch \(1\) repräsentierten Zahlklasse von \(\mathfrak{S}\) an. Repräsentieren wir die \(\psi(n)\mon{n}\) inkongruenten und gegen \(n\) teilerfremden Zahlklassen durch die \(\psi(n)\) ganzen Körperzahlen \(\varrho_1=1\), \(\varrho_2\), \(\varrho_3\), \(\cdots\), \(\varrho_{\psi}\), so gewinnen wir wieder durch Multiplikation von \(\varrho_{k}\) mit allen Zahlen von \(\mathfrak{s}_1\) die gesamten Zahlen einer einzelnen Klasse \(\mathfrak{s}_{k}\) von \(\mathfrak{S}\). Der ganze Strahl ist also symbolisch als Summe aller \(\psi(n)\) Klassen:
\[\EqKey{or-eq-666-6}\mathfrak{S}=\mathfrak{s}_1+\varrho_2\cdot\mathfrak{s}_1+\varrho_3\cdot\mathfrak{s}_1+\cdots+\varrho_{\psi}\mathfrak{s}_1\tag{6}\]
darstellbar.

Im System der Reste \(\varrho\) setzen wir an den Anfang die \(\varphi(n)\) rationalen Reste \(\varrho\Sic{139}=r_1=1\), \(\varrho_2=r_2\), \(\varrho_3=r_3\), \(\cdots\), \(\varrho_{\varphi}=r_{\varphi}\). Den nächsten Repräsentanten \(\varrho_{\varphi+1}\) nennen wir \(\sigma_2\) und dürfen die nächsten \((\varphi-1)\) in der Gestalt der Produkte \(\varrho_{\varphi+2}=\sigma_2r_2\), \(\varrho_{\varphi+3}=\sigma_2r_3\), \(\cdots\), \(\varrho_{2\varphi}=\sigma_2r_{\varphi}\) schreiben; denn diese \(\varphi\) Produkte sind untereinander und gegen die voraufgehenden inkongruent. Wir schreiben weiter \(\varrho_{2\varphi+1}=\sigma_3\), bilden die Produkte \(\sigma_3r_2\), \(\sigma_3r_3\), \(\cdots\), \(\sigma_3r_{\varphi}\) und fahren in gleicher Weise fort. Die \(\psi(n)\) Repräsentanten \(\varrho\) können wir also als die Produkte:
\[\sigma_{i}r_{k},\quad i=1,\ 2,\ 3,\ \cdots,\ \chi,\quad r\Sic{140}=1,\ 2,\ 3,\ \cdots,\ \varphi\]
ansetzen\Fn{Die \(\psi\) Repräsentanten \(\varrho\) bilden, \(\mkern-8mu\mon{n}\) genommen, gegenüber Multiplikation eine Gruppe der Ordnung \(\psi\) mit dem aus \(\varrho_1=r_1=1\), \(\varrho_2=r_2\), \(\cdots\), \(\varrho_{\varphi}=r_{\varphi}\) bestehenden Teiler der Ordnung \(\varphi\). Im Texte handelt es sich einfach um die Zerlegung der Gesamtgruppe in \(\chi\) Nebengruppen diesem Teiler der Ordnung \(\varphi\) entsprechend.}. Die Zerlegung \Go{or-eq-666-6}{(6)} des Strahles \(\mathfrak{S}\) läßt sich hiernach so schreiben:
\[\begin{aligned} \mathfrak{S}=(\mathfrak{s}_1+r_2\cdot\mathfrak{s}_1+\cdots+r_{\varphi}\cdot\mathfrak{s}_1) & +\sigma_2(\mathfrak{s}_1+r_2\cdot\mathfrak{s}_1+\cdots+r_{\varphi}\cdot\mathfrak{s}_1) \\ & +\cdots+\sigma_{\chi}(\mathfrak{s}_1+r_2\cdot\mathfrak{s}_1+\cdots+r_{\varphi}\cdot\mathfrak{s}_1). \end{aligned}\]
Die einzelne Klammer stellt den Strahl \(\mathfrak{\longs}\) dar, so daß wir das Ergebnis gewinnen: \emph{Der Strahl \(\mathfrak{S}=\mathfrak{S}^{(n)}\) läßt sich in die Summe:}
\[\EqKey{or-eq-667-7}\mathfrak{S}=\mathfrak{\longs}+\sigma_2\cdot\mathfrak{\longs}+\sigma_3\cdot\mathfrak{\longs}+\cdots+\sigma_{\chi}\cdot\mathfrak{\longs}\tag{7}\]
\emph{zerlegen, wo \(\mathfrak{\longs}=\mathfrak{\longs}^{(n)}\) der vom Ringe \(\mathfrak{O}_{n}\) gelieferte Strahl ist und \(\chi(n)\) die durch \Go{or-eq-665-5}{(5)} dargestellte Anzahl ist.}

\NFolio{FR3}{255}Ist \(\sigma'\) irgend eine Zahl des Systems \(\sigma\cdot\mathfrak{\longs}\), so sind die Zahlensysteme \(\sigma\cdot\mathfrak{\longs}\) und \(\sigma'\cdot\mathfrak{\longs}\) insofern einander gleich, als alle Zahlen des einen Systems auch im anderen enthalten sind. Man kann demnach in \Go{or-eq-667-7}{(7)} jede Zahl \(\sigma\) durch eine beliebige Zahl des zugehörigen Systems \(\sigma\cdot\mathfrak{\longs}\) ersetzen. Es sei nun \(\eta\) die positiv und \(>1\) gewählte Grundeinheit, falls \(\mathbf{D}>0\) ist; und es sei \(\eta=-1\), \(i\) oder \(\frac{1+i\sqrt{3}}{2}\), falls \(\mathbf{D}\) bzw. \(<-4\), \(=-4\) oder \(=-3\) zutrifft. Wir verstehen unter \(\nu(n)\) oder kurz \(\nu\) den kleinsten positiven Exponenten, für den \(\eta^{\nu}\) dem Ringe \(\mathfrak{O}_{n}\) und damit dem Strahle \(\mathfrak{\longs}=\mathfrak{\longs}^{(n)}\) angehört\Fn{Als Einheit ist \(\eta\) stets teilerfremd gegen \(n\).}. Für \(D\Sic{141}<-4\) ist \(\nu(n)\) stets gleich \(1\); für \(D\Sic{142}=-4\) hat man, da \(n>1\) gilt, stets \(\nu(n)=2\) und für \(\mathbf{D}=-3\) endlich \(\nu(n)=3\). Für positive Grundzahl stellen wir zunächst nur fest, daß \(\nu(n)\) jedenfalls stets ein Teiler von \(\chi(n)\) ist, was natürlich auch bei negativer Grundzahl zutrifft\Fn{Zwei den Systemen \(\sigma_{i}\cdot\mathfrak{\longs}\) und \(\sigma_{k}\cdot\mathfrak{\longs}\) entnommene Zahlen geben, miteinander multipliziert, stets eine Zahl eines bestimmten dritten Systems \(\sigma_{l}\cdot\mathfrak{\longs}\). Die \(\chi(n)\) Systeme bilden, wie man sagen kann, gegenüber Multiplikation eine offenbar kommutative Gruppe \(\mathfrak{G}_{\chi}\). Die „Periode“ jedes Elementes dieser Gruppe ist also ein Teiler von \(\chi(n)\).}. Sobald man die Grundeinheit des Körpers kennt, kann man die Zahl \(\nu(n)\) für jedes \(n\) durch direkte Rechnung bestimmen. So ist z. B. im Körper \(\left(\mathfrak{R}, \sqrt{7}\right)\) der Grundzahl \(D=-28\Sic{143}\) die Grundeinheit \(\eta=8+3\sqrt{7}\). Hier hat man für einige niedere Werte \(n\) folgende zugehörige Werte \(\chi(n)\) und \(\nu(n)\):
\[\begin{array}{c||c|c|c|c|c|c|c|c|c|c|c} \hline\hline n & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 \\ \hline\hline \chi(n) & 2 & 2 & 4 & 6 & 4 & 7 & 8 & 6 & 12 & 12 & 8 \\ \nu(n) & 2 & 1 & 2 & 3 & 2 & 7 & 2 & 3 & 6 & 6 & 2 \end{array}\]
\[\begin{array}{c||c|c|c|c|c|c|c|c|c|c|c} \hline\hline n & 13 & 14 & 15 & 16 & 17 & 18 & 24 & 32 & 48 & 64 & 96 \\ \hline\hline \chi(n) & 14 & 14 & 12 & 16 & 18 & 12 & 16 & 32 & 32 & 64 & 64 \\ \nu(n) & 7 & 14 & 3 & 2 & 3 & 6 & 2 & 4 & 2 & 8 & 4 \end{array}\]

Keine zwei unter den Zahlen \(\eta^{0}=1\), \(\eta\), \(\eta^{2}\), \(\cdots\), \(\eta^{\nu-1}\) finden sich in einem und demselben System \(\sigma\cdot\mathfrak{\longs}\), da der Quotient zweier verschiedenen unter den Potenzen \(1\), \(\eta\), \(\eta^{2}\), \(\cdots\), \(\eta^{\nu-1}\) nicht in \(\mathfrak{\longs}\) enthalten ist. Wir denken die \(\nu\) Systeme \(\sigma\cdot\mathfrak{\longs}\), in denen diese Potenzen von \(\eta\) enthalten sind, in \Go{or-eq-667-7}{(7)} an erster Stelle angeordnet und dürfen diese Systeme dann auch so darstellen:
\[\mathfrak{\longs},\quad \eta\cdot\mathfrak{\longs},\quad \eta^{2}\cdot\mathfrak{\longs},\quad \cdots,\quad \eta^{\nu-1}\cdot\mathfrak{\longs}.\]
Für \(\sigma_{\nu+1}\) gebrauchen wir die neue Bezeichnung \(\tau_2\) und bemerken, daß von den Zahlen \(\tau_2\), \(\tau_2\eta\), \(\tau_2\eta^{2}\), \(\cdots\), \(\tau_2\eta^{\nu-1}\) keine den ersten \(\nu\) Systemen \(\mathfrak{\longs}\), \(\eta\cdot\mathfrak{\longs}\), \(\eta^{2}\cdot\mathfrak{\longs}\), \(\cdots\), \(\eta^{\nu-1}\cdot\mathfrak{\longs}\) angehört und keine zwei in einem und demselben \NFolio{FR3}{256}System \(\sigma\cdot\mathfrak{\longs}\) enthalten sind. Wir dürfen demnach an zweiter Stelle die Systeme \(\tau_2\cdot\mathfrak{\longs}\), \(\tau_2\eta\cdot\mathfrak{\longs}\), \(\tau_2\eta^{2}\mathfrak{\longs}\), \(\cdots\), \(\tau_2\eta^{\nu-1}\mathfrak{\longs}\) anordnen. In derselben Weise fortfahrend können wir der Gleichung \Go{or-eq-667-7}{(7)} die Gestalt verleihen:
\[\left\{\begin{gathered} \mathfrak{S}=(\mathfrak{\longs}+\eta\cdot\mathfrak{\longs}+\cdots+\eta^{\nu-1}\mathfrak{\longs}) \\ +\tau_2(\mathfrak{\longs}+\eta\cdot\mathfrak{\longs}+\cdots+\eta^{\nu-1}\cdot\mathfrak{\longs})+\cdots+\tau_{\lambda\chi}(\mathfrak{\longs}+\eta\cdot\mathfrak{\longs}+\cdots+\eta^{\nu-1}\cdot\mathfrak{\longs}), \end{gathered}\right.\tag{8}\]
wo statt \(1/\nu\) abkürzend \(\lambda\) geschrieben ist. Nun bildet das rechts in den Klammern stehende Zahlsystem wieder einen Zahlstrahl, den wir mit \(\mathfrak{t}\) bezeichnen wollen. Wir können somit den Satz notieren: \emph{Der Strahl \(\mathfrak{S}\) läßt sich entsprechend dem Strahle \(\mathfrak{t}\) in die \(\lambda\chi\)-gliedrige Summe zerlegen:}
\[\mathfrak{S}=\mathfrak{t}+\tau_2\cdot\mathfrak{t}+\tau_3\cdot\mathfrak{t}+\cdots+\tau_{\lambda\chi}\cdot\mathfrak{t},\tag{9}\]
\emph{wo \(\lambda\) der reziproke Wert des niedersten positiven Exponenten \(\nu\) ist, für den \(\eta^{\nu}\) dem Ringe \(\mathfrak{O}_{n}\) angehört, und also insbesondere bei imaginären Körpern \(\mathfrak{K}\) im allgemeinen \(\lambda=1\), für \(\mathbf{D}=-4\) aber \(\lambda=\frac{1}{2}\) und für \(\mathbf{D}=-3\) endlich \(\lambda=\frac{1}{3}\) ist.}

\Head{\SecKey{2.2-s7}\HeadMark{2.2-h670}{§ 7. Zerlegung der Idealklassen im nten Ringe}§ 7. Zerlegung der Idealklassen im \(n^{\text{ten}}\) Ringe.}
Die nachfolgenden Betrachtungen beziehen wir auf ganze Ideale des Körpers \(\mathfrak{K}\). Zwei solche Ideale \(\mathfrak{a}\) und \(\mathfrak{b}\) sind nach \Go{or-f-FR3-126}{S. 126} dann und nur dann einander äquivalent \((\mathfrak{a}\sim\mathfrak{b})\), wenn es eine Körperzahl \(\mu\) von der Art gibt, daß die Zahlen von \(\mathfrak{a}\), mit \(\mu\) multipliziert, gerade genau alle Zahlen von \(\mathfrak{b}\) ergeben, was wir durch die Gleichung \(\mathfrak{b}=\mu\cdot\mathfrak{a}\) zum Ausdruck bringen. Äquivalente Ideale faßten wir in eine „Idealklasse“ \(\mathbf{K}\) zusammen, und die endliche Anzahl der Idealklassen in unserem Körper \(\mathfrak{K}\) der Grundzahl \(\mathbf{D}\) bezeichneten wir durch \(h(\mathbf{D})\). Wie bisher sei \(n\) eine rationale ganze Zahl \(>1\). In jeder Idealklasse \(\mathbf{K}\) kommen gegen \(n\) teilerfremde Ideale vor. Ist nämlich \(\mathfrak{c}\) irgend ein Ideal der zu \(\mathbf{K}\) inversen Klasse \(\mathbf{K}^{-1}\) (vgl. \Go{or-f-FR3-127}{S. 127}), so können wir nach einem \Go{or-f-FR3-22}{S. 22} ausgesprochenen Satze ein gegen \(n\) teilerfremdes Ideal \(\mathfrak{a}\) angeben, das in \(\mathfrak{a}\cdot\mathfrak{c}\) ein Hauptideal liefert. Dies Ideal \(\mathfrak{a}\) ist aber in der Klasse \(\mathbf{K}\) enthalten.

\emph{Ist \(\mathfrak{a}\sim\mathfrak{b}\), so ist die Körperzahl \(\mu\) in der Gleichung \(\mathfrak{b}=\mu\cdot\mathfrak{a}\) bis auf eine multiplikative Einheit \(\varepsilon\) eindeutig bestimmt.} Gelten nämlich die Gleichungen \(\mathfrak{b}=\mu\cdot\mathfrak{a}\) und \(\mathfrak{b}=\mu'\cdot\mathfrak{a}\), und sind \(\mu\) und \(\mu'\) als Quotienten ganzer Zahlen von \(\mathfrak{K}\) so darstellbar:
\[\EqKey{or-eq-672-1}\mu=\frac{\alpha}{\beta},\quad \mu'=\frac{\alpha'}{\beta'},\tag{1}\]
so ergeben sich die Gleichungen:
\[\EqKey{or-eq-672-2}\left\{\begin{aligned}{} [\beta]\cdot\mathfrak{b} & =[\alpha]\cdot\mathfrak{a}, & [\beta']\cdot\mathfrak{b} & =[\alpha']\cdot\mathfrak{a}, \\{} [\beta\beta']\cdot\mathfrak{b} & =[\alpha\beta']\cdot\mathfrak{a}, & [\beta\beta']\cdot\mathfrak{b} & =[\alpha'\beta]\cdot\alpha\Sic{144}, \end{aligned}\right.\tag{2}\]
aus denen \([\alpha\beta']=[\alpha'\beta]\), \(\alpha'\beta=\varepsilon\cdot\alpha\beta'\) mit einer Einheit \(\varepsilon\) folgt. Daraus ergibt sich die Behauptung über \(\mu\).

Aus \Go{or-eq-672-2}{(20)}\Sic{145} folgt weiter der Satz: \emph{Ist eines der beiden äquivalenten Ideale \(\mathfrak{a}\) und \(\mathfrak{b}=\mu\cdot\mathfrak{a}\) teilerfremd gegen \(n\), und gehört \(\mu\) dem Strahle \(\mathfrak{S}^{(n)}\) an, so ist auch das andere Ideal teilerfremd gegen \(n\).} Es sei z. B. \(\mathfrak{a}\) teilerfremd \NFolio{FR3}{257}gegen \(n\). Da man \(\mu\) in der Gestalt \Go{or-eq-672-1}{(1)} mit einem gegen \(n\) teilerfremden \(\alpha\) darstellen kann, so ist \([\alpha]\cdot\mathfrak{a}\) teilerfremd gegen \(n\), also zufolge \Go{or-eq-672-2}{(2)} auch \([\beta]\cdot\mathfrak{b}\), also auch \(\mathfrak{b}\). Hieran schließt sich der Satz: \emph{Sind die beiden äquivalenten Ideale \(\mathfrak{a}\) und \(\mathfrak{b}=\mu\cdot\mathfrak{a}\) teilerfremd gegen \(n\), so gehört \(\mu\) dem Strahle \(\mathfrak{S}^{(n)}\) an.} Ist nämlich \(\mathbf{K}\) die Klasse von \(\mathfrak{a}\) und \(\mathfrak{b}\), und ist \(\mathfrak{c}\) ein gegen \(n\) teilerfremdes Ideal der zu \(\mathbf{K}\) inversen Klasse \(\mathbf{K}^{-1}\), so folgt:
\[\mathfrak{b}\cdot\mathfrak{c}=\mu\cdot\mathfrak{a}\cdot\mathfrak{c}.\]
Nun sind \(\mathfrak{b}\cdot\mathfrak{c}\) und \(\mathfrak{a}\cdot\mathfrak{c}\) gegen \(n\) teilerfremde Hauptideale:
\[\mathfrak{b}\cdot\mathfrak{c}=[\alpha],\quad \mathfrak{a}\cdot\mathfrak{c}=[\beta]\]
und also \(\alpha\) und \(\beta\) gegen \(n\) teilerfremde ganze Zahlen. Aus:
\[[\alpha]=\mu\cdot[\beta],\quad [\alpha]=[\mu\cdot\beta]\]
folgt aber \(\mu\beta=\varepsilon\cdot\alpha\), wo \(\varepsilon\) eine Einheit ist. Also gehört \(\mu\) dem Strahle \(\mathfrak{S}^{(n)}\) an.

Zwei aus der einzelnen der \(h(\mathbf{D})\) Klassen \(\mathbf{K}\) entnommene gegen \(n\) teilerfremde Ideale \(\mathfrak{a}\) und \(\mathfrak{b}=\mu\cdot\mathfrak{a}\) sollen stets und nur dann „im Ringe \(\mathfrak{O}_{n}\) äquivalent“ heißen, wenn der Faktor \(\mu\) dem Strahle \(\mathfrak{t}\) angehört, also mit einer Zahl des Strahles \(\mathfrak{\longs}\) assoziiert ist. Die Körperzahlen \(\tau_1=1\), \(\tau_2\), \(\tau_3\), \(\cdots\), \(\tau_{\lambda\chi}\) sind, wie aus \Go{or-2.2-s6}{§ 6} hervorgeht, \emph{ganze} Zahlen. Also haben wir in:
\[\EqKey{or-eq-674-3}\mathfrak{a}_1=\mathfrak{a},\quad \mathfrak{a}_2=\tau_2\cdot\mathfrak{a},\quad \mathfrak{a}_3=\tau_3\cdot\mathfrak{a},\quad \cdots,\quad \mathfrak{a}_{\lambda\chi}=\tau_{\lambda\chi}\cdot\mathfrak{a}\tag{3}\]
ein System von \(\lambda(n)\chi(n)\) Idealen der Klasse \(\mathbf{K}\), \emph{von denen indessen keine zwei im Ringe \(\mathfrak{O}_{n}\) äquivalent sind.} Sind nämlich \(i\) und \(k\) zwei verschiedene Indizes, so gilt:
\[\mathfrak{a}_{i}=\frac{\tau_{i}}{\tau_{k}}\cdot\mathfrak{a}\Sic{146},\]
wo der Multiplikator von \(\mathfrak{a}\Sic{147}\) rechts eben nicht dem Strahle \(\mathfrak{t}\) angehört. Der Multiplikator \(\mu\) in \(\mathfrak{b}=\mu\cdot\mathfrak{a}\) gehört einem und nur einem bestimmten unter den Systemen \(\tau_1\cdot\mathfrak{t}=\mathfrak{t}\), \(\tau_2\cdot\mathfrak{t}\), \(\cdots\), \(\tau_{\lambda\chi}\cdot\mathfrak{t}\) an. Also ist das gegen \(n\) teilerfremde Ideal \(\mathfrak{b}\) der Klasse \(\mathbf{K}\) stets mit einem und nur einem unter den \(\lambda\chi\) Idealen \Go{or-eq-674-3}{(3)} „im Ringe \(\mathfrak{O}_{n}\) äquivalent“.

Fassen wir demnach alle im Ringe \(\mathfrak{O}_{n}\) äquivalenten Ideale von \(\mathfrak{K}\) in eine „Unterklasse“ zusammen, so spaltet sich die einzelne Idealklasse \(\mathbf{K}\) in \(\lambda\chi\) solche Unterklassen. Wir notieren den Satz: \emph{Die gesamten ganzen Ideale des Körpers \(\mathfrak{K}\) bilden dem \(n^{\text{ten}}\) Ringe entsprechend:}
\[\EqKey{or-eq-675-4}h(D)=h(\mathbf{D})\cdot\lambda(n)\cdot n\prod_{p}\left(1-\frac{(\mathbf{D}, p)}{p}\right)\tag{4}\]
\emph{„Unterklassen“, wo \(D=n^{2}\mathbf{D}\) die Ringdiskriminante bedeutet und \(\lambda(n)\) der reziproke Wert des kleinsten positiven Exponenten \(\nu\) ist, für welchen \(\eta^{\nu}\) dem Strahle \(\mathfrak{\longs}^{(n)}\) und damit dem Ringe \(\mathfrak{O}_{n}\) angehört.}

\Head{\SecKey{2.2-s8}\HeadMark{2.2-h676}{§ 8. Multiplikation und Äquivalenz der Ringideale}§ 8. Multiplikation und Äquivalenz der Ringideale.}
Als „Produkt“ \(\mathfrak{a}_{n}\cdot\mathfrak{b}_{n}\) zweier Ringideale \(\mathfrak{a}_{n}\) und \(\mathfrak{b}_{n}\) des \(n^{\text{ten}}\) Ringes \(\mathfrak{O}_{n}\) erklären wir in sachlicher Art das System aller Zahlen, \emph{die entweder} \NFolio{FR3}{258}\emph{Produkte einer Zahl aus \(\mathfrak{a}_{n}\) und einer aus \(\mathfrak{b}_{n}\) oder Summen solcher Produkte sind}\Fn{Man beachte, daß in dieser sachlichen Art auch die Multiplikation der Stammideale erklärt werden kann.}. Ein solches Produkt besitzt wieder die Eigenschaften I und II (vgl. \Go{or-f-FR3-250}{S. 250}) eines Ringideals. Die Eigenschaft I stellt man am Endprodukt \(\mathfrak{a}_{n}\cdot\mathfrak{b}_{n}\) ohne weiteres fest. Um die Eigenschaft II am Produkt \(\mathfrak{a}_{n}\cdot\mathfrak{b}_{n}\) nachzuweisen, beachte man, daß man eine beliebige Ringzahl \(\omega\) eben wegen der Eigenschaft II von \(\mathfrak{a}_{n}\) als Summe einer Zahl \(\alpha\) aus \(\mathfrak{a}_{n}\) und einer Zahl \(n\cdot\gamma\) aus \([n]\) darstellen kann. Aus demselben Grunde läßt sich die Ringzahl \(1\) als Summe einer Zahl \(\beta\) aus \(\mathfrak{b}_{n}\) und einer Zahl \(n\cdot\gamma'\) aus \([n]\) schreiben:
\[\omega=\alpha+n\gamma,\quad 1=\beta+n\gamma'.\tag{1}\]
Durch Multiplikation beider Gleichungen folgt:
\[\omega=\alpha\beta+n\delta,\quad \delta=\alpha\gamma'+\beta\gamma+n\gamma\gamma',\tag{2}\]
so daß die beliebige Ringzahl \(\omega\) in der Tat wieder als Summe einer Zahl \(\alpha\beta\) aus \(\mathfrak{a}_{n}\cdot\mathfrak{b}_{n}\) und einer Zahl \(n\cdot\delta\) von \([n]\) darstellbar ist. \emph{Das Produkt zweier Ringideale \(\mathfrak{a}_{n}\) und \(\mathfrak{b}_{n}\) ist demnach wieder ein Ringideal \(\mathfrak{c}_{n}=\mathfrak{a}_{n}\cdot\mathfrak{b}_{n}\).} Daß bei der Multiplikation der Ringideale wieder das kommutative sowie auch das assoziative Gesetz gilt, folgt unmittelbar aus dem Umstand, daß diese Gesetze für die Multiplikation der Zahlen gelten.

Über die Beziehung der Multiplikation der Ringideale zu derjenigen der Stammideale besteht folgender Satz: \emph{Sind \(\mathfrak{a}=\mathfrak{e}\cdot\mathfrak{a}_{n}\) und \(\mathfrak{b}=\mathfrak{e}\cdot\mathfrak{b}_{n}\) die zu den Ringidealen \(\mathfrak{a}_{n}\) und \(\mathfrak{b}_{n}\) gehörenden Stammideale, so gehört zum Ringideal \(\mathfrak{c}_{n}=\mathfrak{a}_{n}\cdot\mathfrak{b}_{n}\) als Stammideal \(\mathfrak{e}\cdot\mathfrak{c}_{n}\) das Produkt \(\mathfrak{c}\) der beiden Stammideale \(\mathfrak{a}\) und \(\mathfrak{b}\).} Zunächst ist offenbar jede Zahl von \(\mathfrak{c}_{n}\), mithin auch von \(\mathfrak{e}\cdot\mathfrak{c}_{n}\) in \(\mathfrak{c}=\mathfrak{a}\cdot\mathfrak{b}\) enthalten. Andererseits ist zufolge der Gestalt \Go{or-eq-657-7}{(7)}, \Go{or-f-FR3-251}{S. 251} der Zahlen von \(\mathfrak{a}=\mathfrak{e}\cdot\mathfrak{a}_{n}\) und der entsprechenden Gestalt der Zahlen von \(\mathfrak{b}=\mathfrak{e}\cdot\mathfrak{b}_{n}\) jede Zahl von \(\mathfrak{a}\cdot\mathfrak{b}=\mathfrak{c}\) eine Summe von Gliedern, deren einzelnes ein Produkt einer ganzen Körperzahl, einer Zahl aus \(\mathfrak{a}_{n}\) und einer aus \(\mathfrak{b}_{n}\) ist, so daß auch jede Zahl von \(\mathfrak{c}\) in \(\mathfrak{e}\cdot(\mathfrak{a}_{n}\cdot\mathfrak{b}_{n})=\mathfrak{e}\cdot\mathfrak{c}_{n}\) enthalten ist. Da die gegen \(n\) teilerfremden Stammideale und die Ringideale des \(n^{\text{ten}}\) Ringes einander eindeutig entsprechen, so gilt auch die Umkehrung des vorstehenden Satzes: \emph{Sind \(\mathfrak{a}\) und \(\mathfrak{b}\) irgendwelche gegen \(n\) teilerfremde Stammideale, denen in \(\mathfrak{O}_{n}\) die Ringideale \(\mathfrak{a}_{n}=\mathfrak{D}(\mathfrak{a}, \mathfrak{e}_{n})\) und \(\mathfrak{b}_{n}=\mathfrak{D}(\mathfrak{b}, \mathfrak{e}_{n})\) entsprechen, so gehört dem gleichfalls gegen \(n\) teilerfremden Stammideal \(\mathfrak{c}=\mathfrak{a}\cdot\mathfrak{b}\) als Ringideal \(\mathfrak{c}_{n}=\mathfrak{D}(\mathfrak{c}, \mathfrak{e}_{n})\) das Produkt \(\mathfrak{a}_{n}\cdot\mathfrak{b}_{n}\) von \(\mathfrak{a}_{n}\) und \(\mathfrak{b}_{n}\) zu.}

Bei der Erklärung der Äquivalenz der Ringideale hat man als Multiplikatoren \(\mu\) allein Zahlen des Strahles \(\mathfrak{\longs}^{(n)}\) zuzulassen, da im Produkt von \(\mu\) mit einem Ringideal doch nur wieder Ringzahlen auftreten sollen: \emph{Zwei Ringideale \(\mathfrak{a}_{n}\) und \(\mathfrak{b}_{n}\) des \(n^{\text{ten}}\) Ringes \(\mathfrak{O}_{n}\) sollen einander äquivalent heißen, wenn es im Strahle \(\mathfrak{\longs}^{(n)}\) eine Zahl \(\mu\) von der Art gibt, daß die Zahlen von \(\mathfrak{a}_{n}\), mit \(\mu\) multipliziert, gerade genau alle Zahlen von \(\mathfrak{b}_{n}\) liefern.} Wir \NFolio{FR3}{259}drücken diese Bedingung wieder durch \(\mathfrak{b}_{n}=\mu\cdot\mathfrak{a}_{n}\) aus. Natürlich ist das Verhältnis der Äquivalenz ein gegenseitiges, da mit \(\mu\) auch \(\mu^{-1}\) in \(\mathfrak{\longs}^{(n)}\) enthalten ist. Als symbolische Bezeichnung für die Äquivalenz von \(\mathfrak{a}_{n}\) und \(\mathfrak{b}_{n}\) benutzen wir wie bisher die Formel \(\mathfrak{a}_{n}\sim\mathfrak{b}_{n}\). Aus dem Umstand, daß sich die Zahlen des Strahles \(\mathfrak{\longs}^{(n)}\) auch bei Division reproduzieren, folgert man leicht, \emph{daß zwei Ringideale, die mit einem dritten äquivalent sind, auch miteinander äquivalent sind.} Alle miteinander äquivalenten Ringideale fügen wir zu einer „Ringidealklasse“ des \(n^{\text{ten}}\) Ringes zusammen, die wir durch \(\mathbf{K}^{(n)}\) oder (falls der obere Index entbehrlich ist) durch \(\mathbf{K}\) bezeichnen. Die gesamten Zahlen des \(n^{\text{ten}}\) Ringes bilden das „Einheitsideal des \(n^{\text{ten}}\) Ringes“ \(\mathfrak{e}_{n}\). Die mit \(\mathfrak{e}_{n}\) äquivalenten Ringideale bilden die „Hauptklasse des \(n^{\text{ten}}\) Ringes“ und werden die „Hauptideale des \(n^{\text{ten}}\) Ringes“ genannt.

Es besteht nun der wichtige Satz: \emph{Die beiden Ringideale \(\mathfrak{a}_{n}\) und \(\mathfrak{b}_{n}\) sind stets und nur dann äquivalent, wenn die zugehörigen Stammideale \(\mathfrak{a}=\mathfrak{e}\cdot\mathfrak{a}_{n}\) und \(\mathfrak{b}=\mathfrak{e}\cdot\mathfrak{b}_{n}\) „im Ringe \(\mathfrak{O}_{n}\) äquivalent“ sind.} Trifft nämlich diese Bedingung zu, so gibt es (da das Produkt von \(\mathfrak{a}\) mit einer Einheit \(\varepsilon\) wieder gleich \(\mathfrak{a}\) ist) eine Zahl \(\mu\) des Strahles \(\mathfrak{\longs}^{(n)}\), für die \(\mathfrak{b}=\mu\cdot\mathfrak{a}\) gilt. Für \(\mu\) haben wir eine Darstellung \(\mu=\frac{\alpha}{\beta}\) mit gegen \(n\) teilerfremden Ringzahlen \(\alpha\), \(\beta\). Mit \(\beta\) ist auch die konjugierte Zahl \(\overline{\beta}\) teilerfremd gegen \(n\), so daß \(\beta\cdot\overline{\beta}\) eine gegen \(n\) teilerfremde rationale ganze Zahl ist. Jede Zahl des Systems:
\[\mu\cdot\mathfrak{a}_{n}=\frac{\alpha}{\beta}\cdot\mathfrak{a}_{n}=\frac{\alpha\overline{\beta}}{\beta\overline{\beta}}\cdot\mathfrak{a}_{n}\tag{3}\]
ist im Ideal \(\mathfrak{b}\) enthalten, also ganz. Jede dieser Zahlen liefert, mit der gegen \(n\) teilerfremden Zahl \(\beta\overline{\beta}\) multipliziert, eine Zahl von \(\alpha\overline{\beta}\cdot\mathfrak{a}_{n}\), also eine Ringzahl, und gehört demgemäß selbst bereits dem \(n^{\text{ten}}\) Ringe an\Fn{Gebrauchen wir für den Augenblick \(\beta\) im Sinne von \Go{or-eq-611-6}{(6)}, \Go{or-f-FR3-233}{S. 233}, so sind die Ringzahlen in der Gestalt \((e_0+e_1n\beta)\) mit beliebigen rationalen ganzen \(e\) gegeben. Soll eine solche Zahl, durch eine gegen \(n\) teilerfremde rationale ganze Zahl \(b\) geteilt, als Quotient eine \emph{ganze} Körperzahl liefern, so sind schon \(e_0\) und \(e_1\) durch \(b\) teilbar, woraus die letzte Behauptung hervorgeht.}. Da außerdem alle Zahlen von \(\mu\cdot\mathfrak{a}_{n}\) in \(\mathfrak{b}\) enthalten sind, so finden sich alle im Durchschnitt \(\mathfrak{b}_{n}=\mathfrak{D}(\mathfrak{b}, \mathfrak{e}_{n})\). Genau in derselben Art zeigt man, daß jede Zahl von \(\mu^{-1}\cdot\mathfrak{b}_{n}\) in \(\mathfrak{a}_{n}\) enthalten ist, also jede Zahl von \(\mathfrak{b}_{n}\) in \(\mu\cdot\mathfrak{a}_{n}\). Mithin gilt tatsächlich \(\mathfrak{b}_{n}=\mu\cdot\mathfrak{a}_{n}\). Umgekehrt folgt aus \(\mathfrak{b}_{n}=\mu\cdot\mathfrak{a}_{n}\) unmittelbar:
\[\mathfrak{e}\cdot\mathfrak{b}_{n}=\mathfrak{e}\cdot(\mu\cdot\mathfrak{a}_{n})=\mu\cdot(\mathfrak{e}\cdot\mathfrak{a}_{n}),\tag{4}\]
so daß aus der Äquivalenz \(\mathfrak{a}_{n}\sim\mathfrak{b}_{n}\) die „Äquivalenz im Ringe \(\mathfrak{O}_{n}\)“ für die Stammideale \(\mathfrak{a}\) und \(\mathfrak{b}\) folgt. Damit ist der aufgestellte Satz bewiesen. Aus diesem Satze und dem eindeutigen Entsprechen der Ringideale und der gegen \(n\) teilerfremden Stammideale ergibt sich wegen \Go{or-eq-675-4}{(4)}, \Go{or-f-FR3-257}{S. 257} der \NFolio{FR3}{260}weitere Satz: \emph{Die Anzahl \(h(D)\) der Ringidealklassen im \(n^{\text{ten}}\) Ringe des Körpers \(\mathfrak{K}\) ist gegeben durch:}
\[\EqKey{or-eq-680-5}h(D)=h(\mathbf{D})\cdot\lambda(n)\cdot n\prod_{p}\left(1-\frac{(\mathbf{D}, p)}{p}\right),\tag{5}\]
\emph{wo \(h(\mathbf{D})\) die Klassenanzahl der Stammideale in \(\mathfrak{K}\) ist und die übrigen Faktoren in \Go{or-eq-680-5}{(5)} rechts} \Go{or-f-FR3-253}{S. 253} ff. \emph{erklärt sind.}

Betreffs der Komposition der Ringidealklassen gestalten sich die Verhältnisse entsprechend wie bei den Klassen der Stammideale des Körpers \(\mathfrak{K}\) (vgl. \Go{or-f-FR3-128}{S. 128}). Wir haben zunächst den grundlegenden Satz: \emph{Gelten die Äquivalenzen \(\mathfrak{a}_{n}\sim\mathfrak{b}_{n}\) und \(\mathfrak{a}_{n}'\sim\mathfrak{b}_{n}'\), d. h. sind \(\mathfrak{a}_{n}\) und \(\mathfrak{b}_{n}'\Sic{148}\) äquivalent und ebenso \(\mathfrak{a}_{n}'\) und \(\mathfrak{b}_{n}'\), so gilt auch \(\mathfrak{a}_{n}\cdot\mathfrak{a}_{n}'\sim\mathfrak{b}_{n}\cdot\mathfrak{b}_{n}'\), d. h. es sind auch die Produkte \(\mathfrak{a}_{n}\cdot\mathfrak{a}_{n}'\) und \(\mathfrak{b}_{n}\cdot\mathfrak{b}_{n}'\) äquivalent.} Zufolge der Voraussetzung gelten nämlich zwei Gleichungen \(\mathfrak{b}_{n}=\mu\cdot\mathfrak{a}_{n}\) und \(\mathfrak{b}_{n}'=\mu'\cdot\mathfrak{a}_{n}'\) mit Zahlen \(\mu\) und \(\mu'\) des Strahles \(\mathfrak{\longs}^{(n)}\). Durch Multiplikation folgt leicht:
\[\mathfrak{b}_{n}\cdot\mathfrak{b}_{n}'=(\mu\cdot\mathfrak{a}_{n})\cdot(\mu'\cdot\mathfrak{a}_{n}')=(\mu\cdot\mu')\cdot(\mathfrak{a}_{n}\cdot\mathfrak{a}_{n}').\tag{6}\]
Da mit \(\mu\) und \(\mu'\) auch \(\mu\cdot\mu'\) dem Strahle \(\mathfrak{\longs}\) angehört, so sind auch \(\mathfrak{a}_{n}\cdot\mathfrak{a}_{n}'\) und \(\mathfrak{b}_{n}\cdot\mathfrak{b}_{n}'\) äquivalent. Durch Multiplikation eines beliebigen Ringideals aus einer ersten Klasse \(\mathbf{K}_1\) mit irgend einem aus einer zweiten Klasse \(\mathbf{K}_2\) ergibt sich also stets ein Ringideal einer bestimmten allein von \(\mathbf{K}_1\) und \(\mathbf{K}_2\) abhängigen dritten Klasse \(\mathbf{K}_3\), die man in diesem Sinne wieder als das „Produkt“ \(\mathbf{K}_1\cdot\mathbf{K}_2\) der beiden ersten Klassen bezeichnet. Man kann also wieder von einer „Komposition“ oder „Multiplikation“ der Klassen sprechen, und dabei gelten für diese Multiplikation das kommutative und das assoziative Gesetz, da diese Gesetze für die Produkte der Ideale gelten. Da \(\mathfrak{e}_{n}\cdot\mathfrak{a}_{n}=\mathfrak{a}_{n}\) ist, so spielt bei der Multiplikation der Ringidealklassen die Hauptklasse wieder die Rolle der Einheit.

Man zeigt weiter leicht, \emph{daß es zu jeder Ringklasse eine „inverse“ Klasse gibt, die mit jener multipliziert die Hauptklasse des \(n^{\text{ten}}\) Ringes als Produkt liefert.} Ist nämlich \(\mathfrak{a}_{n}\) irgend ein Ringideal und \(\mathfrak{a}=\mathfrak{e}\cdot\mathfrak{a}_{n}\) das zugehörige gegen \(n\) teilerfremde Stammideal, so gibt es ein gleichfalls gegen \(n\) teilerfremdes Stammideal \(\mathfrak{b}'\) von der Art, daß \(\mathfrak{a}\cdot\mathfrak{b}'=[\gamma]\) ein Hauptideal des Stammes ist. Die gegen \(n\) teilerfremde Zahl \(\gamma\) gehört einer der \(\psi(n)\) Klassen gegen \(n\) teilerfremder ganzer Zahlen von \(\mathfrak{K}\) an. Nach \Go{or-f-FR3-254}{S. 254} können wir eine ganze Körperzahl \(\delta\) so wählen, daß \(\mu=\gamma\cdot\delta\) in das damals mit \(\mathfrak{s}_1\) bezeichnete Zahlsystem hineingehört und sich damit zugleich im Strahle \(\mathfrak{\longs}^{(n)}\) findet. Multipliziert man \(\mathfrak{a}\cdot\mathfrak{b}'=[\gamma]\) mit \(\delta\) und setzt \(\delta\cdot\mathfrak{b}'=\mathfrak{b}\), so folgt \(\mathfrak{a}\cdot\mathfrak{b}=[\mu]\). Für die entsprechenden Ringideale gilt:
\[\mathfrak{a}_{n}\cdot\mathfrak{b}_{n}=[\mu]_{n},\tag{7}\]
wo das rechts stehende Ideal aus allen durch \(\mu\) teilbaren Ringzahlen besteht. Da \(\mu\) teilerfremd gegen \(n\) ist, so besteht dieses Ideal nach der letzten Fußnote einfach aus allen Zahlen des Systems \(\mu\cdot\mathfrak{e}_{n}\), ist also ein Hauptideal des \(n^{\text{ten}}\) Ringes. Für jedes Ringideal \(\mathfrak{a}_{n}\) gibt es also ein \NFolio{FR3}{261}Ringideal \(\mathfrak{b}_{n}\) von der Art, daß \(\mathfrak{a}_{n}\cdot\mathfrak{b}_{n}\) ein Hauptideal des \(n^{\text{ten}}\) Ringes ist. Damit ist die letzte Behauptung eingelöst.

Es steht nun folgende Tatsache fest: \emph{Die \(h(D)\) Ringidealklassen im \(n^{\text{ten}}\) Ringe des Körpers \(\mathfrak{K}\) der Grundzahl \(\mathbf{D}\) bilden gegenüber Komposition eine kommutative Gruppe \(\mathfrak{G}_{h(D)}\) der Ordnung \(h(D)\), die die „Kompositionsgruppe“ der Ringidealklassen heißen möge.} Man hat nur zu beachten, daß die Gruppeneigenschaft III in \GoV{I}{or-f-FR1-268}{I, 268} eine einfache Folge des Umstandes ist, daß zu jeder Klasse eine inverse Klasse existiert. Die Hauptklasse der Stammideale zerlegten wir \Go{or-f-FR3-256}{S. 256} ff. in \(\lambda(n)\chi(n)=\nu^{-1}\cdot\chi\) „Unterklassen“. \emph{Die diesen Unterklassen entsprechenden \(\lambda\cdot\chi\) Ringidealklassen bilden einen Normalteiler \(\mathfrak{G}_{\lambda\chi}\) der Gruppe \(\mathfrak{G}_{h(D)}\), dessen komplementäre Gruppe mit der „Kompositionsgruppe der Stammideale“ \(\mathfrak{G}_{h(\mathbf{D})}\) isomorph ist.} Dies folgt einfach aus der oben festgestellten Tatsache, daß die Multiplikation der Ringideale genau derjenigen der entsprechenden Stammideale parallel geht. Zwischen den beiden Gruppen \(\mathfrak{G}_{h(\mathbf{D})}\) und \(\mathfrak{G}_{h(D)}\) besteht also \(1\)-\(\lambda\chi\)-deutiger Isomorphismus.

\selectlanguage{german}\frenchspacing
\UnitStart{2.3}{PART TWO, CHAPTER 3}{2.3. Quadratische Formen}
\Source{Braunschweig: Vieweg, 1928, pp.~261--291}
\PaperTitle{Drittes Kapitel.\NL Quadratische Formen.}
\Head{\SecKey{2.3-s1}\HeadMark{2.3-h684}{§ 1. Idealbasen und ihre geometrische Deutung}§ 1. Idealbasen und ihre geometrische Deutung.}
Es sei der quadratische Körper der Grundzahl \(\mathbf{D}\) vorgelegt. Unter \(n\) verstehen wir jetzt eine rationale ganze positive Zahl unter Einschluß der Zahl \(n=1\), so daß wir die gesamten ganzen Körperzahlen auch als „ersten Ring“ \(\mathfrak{O}_1\) zusammenfassen, der dann auch als „Einheitsideal“ \(\mathfrak{e}_1=\mathfrak{e}\) von \(\mathfrak{K}\) bezeichnet werden darf Wir betrachten einen einzelnen Ring \(\mathfrak{O}_{n}\) und bezeichnen die Ringdiskriminante wieder mit \(D\), wo also \(D=n^{2}\cdot\mathbf{D}\) gilt. Es sei \(\mathfrak{a}\) ein beliebiges Ideal des \(n^{\text{ten}}\) Ringes. Dann notieren wir zunächst den Satz: \emph{Das Ideal \(\mathfrak{a}\) hat in dem Sinne eine „Basis“ \(\omega_1\), \(\omega_2\), daß jede Zahl \(\alpha\) von \(\mathfrak{a}\) auf eine und nur eine Art in der Gestalt:}
\[\EqKey{or-eq-685-1}\alpha=e_1\omega_1+e_2\omega_2\tag{1}\]
\emph{mit Hilfe rationaler ganzer \(e_1\), \(e_2\) darstellbar ist, und daß umgekehrt jede solche Zahl \Go{or-eq-685-1}{(1)} in \(\mathfrak{a}\) enthalten ist.} Dies ist für die Ideale des ersten Ringes \(\mathfrak{O}_1\), also für die Stammideale, bereits von den allgemeinen Sätzen über Idealbasen (vgl. \Go{or-f-FR3-23}{S. 23} ff.) her selbstverständlich. Aber auch für \(n>1\) ist der Satz durch Übertragung der früheren Überlegung sofort beweisbar. Die Existenz einer „Ringbasis“ ist S. 250 festgestellt. Wie \Go{or-f-FR3-16}{S. 16} folgt daraus die Existenz zweier im rationalen Körper linear-unabhängiger Zahlen des Ideals \(\mathfrak{a}\). Ein solches Zahlenpaar \(\omega_1\), \(\omega_2\) von \(\mathfrak{a}\) mit absolut kleinster (nicht-verschwindender) Diskriminante ergibt dann eine Idealbasis.

\NFolio{FR3}{262}Wie \Go{or-f-FR3-12}{S. 12} folgt weiter: \emph{Sind \(\omega_1\), \(\omega_2\) und \(\omega_1'\), \(\omega_2'\) zwei Basen des Ideals \(\mathfrak{a}\), so bestehen die Gleichungen:}
\[\EqKey{or-eq-686-2}\omega_1'=\alpha\omega_1+\beta\omega_2,\quad \omega_2'=\gamma\omega_1+\delta\omega_2\tag{2}\]
\emph{mit rationalen ganzen Zahlen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) der Determinante \(\pm 1\), und jedes aus einem ersten \(\omega_1\), \(\omega_2\) auf diese Weise erreichbare Paar \(\omega_1'\), \(\omega_2'\) bildet wieder eine Idealbasis.} Die Substitutionen \Go{or-eq-686-2}{(2)} der Determinante \(+1\) bilden nach \GoV{II}{or-f-FR2-78}{II, 78} die „homogene Modulgruppe“ \(\mathfrak{G}\); es handelt sich hier also einfach \emph{um die durch die Substitutionen \Go{or-eq-686-2}{(2)} der Determinante \(-1\) erweiterte homogene Modulgruppe}, in der die ursprüngliche Gruppe \(\mathfrak{G}\) ein Normalteiler des Index \(2\) ist.

Es liege nun zunächst ein \emph{imaginärer} quadratischer Körper \(\mathfrak{K}\) vor, also ein solcher mit \(\mathbf{D}<0\). Der Quotient der beiden Zahlen \(\omega_1\), \(\omega_2\) einer Basis von \(\mathfrak{a}\), den wir mit \(\omega\) bezeichnen:
\[\omega=\frac{\omega_1}{\omega_2}\tag{3}\]
und einen „Basisquotienten“ des Ideals \(\mathfrak{a}\) nennen wollen, ist dann eine \emph{komplexe} Zahl. Man kann nötigenfalls durch Zeichenwechsel von \(\omega_1\) erreichen, daß \(\omega\) eine komplexe Zahl mit \emph{positivem} imaginären Bestandteil ist. Wenn es erwünscht ist, nennen wir eine so gewählte Basis eine „positive“ und das zugehörige \(\omega\) einen „positiven Basisquotienten“. Zur geometrischen Deutung von \(\omega\) ziehen wir die „positive \(\omega\)-Halbebene“ und das diese bedeckende Netz der Dreieckspaare der Modulgruppe \(\mathfrak{G}\) heran, wie es in \GoV{II}{or-f-FR2-79}{II, 79} entwickelt ist. \emph{Im Falle \(\mathbf{D}<0\) bilden die gesamten positiven Basisquotienten \(\omega\) eines dem \(n^{\text{ten}}\) Ringe angehörenden Ideals \(\mathfrak{a}\) gerade genau ein System bezüglich der Modulgruppe \(\mathfrak{G}\) äquivalenter Punkte im Netze der Dreieckspaare der \(\omega\)-Halbebene.} Ist \(\mathfrak{b}\) ein beliebiges mit \(\mathfrak{a}\) äquivalentes Ideal, also \(\mathfrak{b}=\mu\cdot\mathfrak{a}\), unter \(\mu\) eine Zahl des Strahles \(\mathfrak{\longs}^{(n)}\) verstanden, so hat man in \(\mu\omega_1\), \(\mu\omega_2\) eine Basis von \(\mathfrak{b}\). Das Ideal \(\mathfrak{b}\) hat demgemäß dasselbe System der Basisquotienten \(\omega\), \emph{so daß das eben genannte System bezüglich der Modulgruppe \(\mathfrak{G}\) äquivalenter Punkte in der \(\omega\)-Halbebene der ganzen Idealklasse \(\mathbf{K}\) von \(\mathfrak{a}\) angehört.}

Ist zweitens \(\mathfrak{K}\) \emph{reell}, also \(\mathbf{D}>0\), so sind \(\omega_1\), \(\omega_2\) und damit der Basisquotient \(\omega\) reell. Auch die mit \(\omega\) konjugierte Zahl \(\overline{\omega}\) ist reell und von \(\omega\) verschieden, da \(\omega_1\), \(\omega_2\) im rationalen Körper linear-unabhängig sind. Dem Basisquotienten \(\omega\) ordnen wir jetzt den die reellen Punkte \(\omega\) und \(\overline{\omega}\) verbindenden, zur reellen \(\omega\)-Achse senkrechten Halbkreis der positiven Halbebene zu, den wir mit einem von \(\overline{\omega}\) nach \(\omega\) weisenden Pfeile versehen. Der Basis \(-\omega_1\), \(\omega_2\) von \(\mathfrak{a}\) gehört dann ein Halbkreis zu, der, seine Pfeilrichtung eingeschlossen, durch die in \GoV{II}{or-f-FR2-80}{II, 80} mit \(\overline{U}\) bezeichnete Spiegelung der \(\omega\)-Halbebene an der imaginären Achse aus dem ersten Halbkreis hervorgeht. Zur Basis \(\overline{\omega}_1\), \(\overline{\omega}_2\) des mit \(\mathfrak{a}\) konjugierten Ideals \(\overline{\mathfrak{a}}\) gehört dann wieder jener erste Halbkreis; er hat nun aber die entgegengesetzte Pfeilrichtung. Der Übergang zu einem mit \(\mathfrak{a}\) äquivalenten Ideale \(\mathfrak{b}\) regelt sich wie oben. Wir notieren sogleich den \NFolio{FR3}{263}Satz: \emph{In einem reellen quadratischen Körper \(\mathfrak{K}\) gehört der einzelnen Idealklasse des \(n^{\text{ten}}\) Ringes ein gewisses System gerichteter Halbkreise zu, die alle bezüglich der durch Spiegelungen erweiterten Modulgruppe \(\overline{\mathfrak{G}}\)} (vgl. \GoV{II}{or-f-FR2-78}{II, 78}) \emph{äquivalent sind; die Änderung der Pfeilrichtung auf den Halbkreisen bedeutet den Übergang von der Klasse \(\mathbf{K}\) zur konjugierten Klasse \(\overline{\mathbf{K}}\).}

Die reellen quadratischen Körper werden weiterhin nur noch beiläufig betrachtet, während die Körper negativer Grundzahlen wegen ihrer wichtigen durch die vorstehenden Betrachtungen begründeten Beziehung zu den elliptischen Funktionen in den Vordergrund treten.

\Head{\SecKey{2.3-s2}\HeadMark{2.3-h690}{§ 2. Einführung der quadratischen Formen}§ 2. Einführung der quadratischen Formen.}
Die Idealtheorie in quadratischen Körpern steht in enger Beziehung zur arithmetischen Theorie der \emph{ganzzahligen binären quadratischen Formen.} Eine solche Form ist durch einen Ausdruck der Gestalt:
\[\EqKey{or-eq-691-1}ax^{2}+bxy+cy^{2}\tag{1}\]
gegeben, in dem \(a\), \(b\), \(c\) rationale ganze Zahlen und \(x\), \(y\) unbestimmte Größen sind, die man gelegentlich als komplexe Variable, vielleicht gelegentlich auch als ganze rationale Zahlen ansieht. Als abkürzende Bezeichnung der Form \Go{or-eq-691-1}{(1)} benutzen wir \((a, b, c)\).

Die größte positive rationale ganze Zahl \(t\), die in \(a\), \(b\) und \(c\) zugleich aufgeht, heißt der „Teiler“ der Form \((a, b, c)\). Ist \(t=1\), so nennen wir \((a, b, c)\) eine „ursprüngliche Form“. Ist \(t>1\), so setze man:
\[a=t\cdot a_0,\quad b=t\cdot b_0,\quad c=t\cdot c_0\]
und hat in \((a_0, b_0, c_0)\) eine ursprüngliche Form. Die Form \((a, b, c)\) heißt jetzt aus \((a_0, b_0, c_0)\) „abgeleitet“ und wird kurz als eine „abgeleitete Form“ bezeichnet.

Die „Diskriminante“ der Form \((a, b, c)\) ist durch:
\[D=b^{2}-4ac\tag{2}\]
gegeben. Sie stellt eine \(\mkern-8mu\mon{4}\) mit \(0\) oder \(1\) kongruente Zahl dar, die durch das Quadrat \(t^{2}\) des Teilers der Form teilbar ist. Die Form \((a, b, c)\) ist im rationalen Körper stets und nur dann reduzibel, wenn \(D\) eine Quadratzahl und damit positiv ist. Dieser Fall ist weiterhin ohne wesentliche Bedeutung. Gilt \(D<0\), so verschwindet keine der Zahlen \(a\) und \(c\), und diese Zahlen haben gleiches Vorzeichen. Je nachdem dieses Vorzeichen \(+\) oder \(-\) ist, heißt die Form eine „positive“ oder „negative“. Für reelle und nicht zugleich verschwindende Veränderliche \(x\), \(y\) nimmt eine positive Form \Go{or-eq-691-1}{(1)} nur positive Zahlwerte an, eine negative nur negative Zahlwerte. Eine Form negativer Diskriminante \(D\) heißt demnach auch eine „definite Form“, eine solche mit \(D>0\) demgegenüber eine „indefinite“. Eine negative Form wird einfach durch Zeichenwechsel der drei Zahlen \(a\), \(b\), \(c\) in eine positive verwandelt: wir werden uns weiterhin auf die Betrachtung positiver Formen beschränken dürfen.

\NFolio{FR3}{264}In die Form \Go{or-eq-691-1}{(1)} mögen an Stelle der \(x\), \(y\) neue Variable \(x'\), \(y'\) eingeführt werden, die mit den \(x\), \(y\) durch die lineare Substitution:
\[\EqKey{or-eq-694-3}x'=\alpha x+\beta y,\quad y'=\gamma x+\delta y,\quad \alpha\delta-\beta\gamma=1\tag{3}\]
mit rationalen ganzen Koeffizienten \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) der Determinante \(+1\) zusammenhängen. Wir setzen:
\[ax^{2}+bxy+cy^{2}=a'x'^{2}+b'x'y'+c'y'^{2}\]
und haben die Gleichungen:
\[\EqKey{or-eq-694-4}\left\{\begin{aligned} a&=\alpha^{2}a'+\alpha\gamma b'+\gamma^{2}c', \\ b&=2\alpha\beta a'+(\alpha\delta+\beta\gamma)b'+2\gamma\delta c', \\ c&=\beta^{2}a'+\beta\delta b'+\delta^{2}c', \end{aligned}\right.\tag{4}\]
aus denen umgekehrt als Darstellungen der neuen Koeffizienten \(a'\), \(b'\), \(c'\) in den alten:
\[\EqKey{or-eq-694-5}\left\{\begin{aligned} a'&=\delta^{2}a-\gamma\delta b+\gamma^{2}c, \\ b'&=-2\beta\delta a+(\alpha\delta+\beta\gamma)b-2\alpha\gamma c, \\ c'&=\beta^{2}a-\alpha\beta b+\alpha^{2}c \end{aligned}\right.\tag{5}\]
folgen. Die Substitutionen \Go{or-eq-694-3}{(3)} bilden in ihrer Gesamtheit wieder die „homogene Modulgruppe“ \(\mathfrak{G}\), wobei die Bezeichnung der Variablen (hier \(x\), \(y\) statt \(\omega_1\), \(\omega_2\)) nicht von Belang ist. Die einzelne Substitution \Go{or-eq-694-3}{(3)} bezeichnen wir wie in \GoV{II}{or-f-FR2-77}{II, 77} ff. symbolisch durch \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\). Die zu dieser Substitution „inverse“ ist dann \(\begin{pmatrix} \delta, & -\beta \\ -\gamma, & \alpha \end{pmatrix}\); sie führt die transformierte Form \((a', b', c')\) in die ursprüngliche \((a, b, c)\) zurück.

Jede vermittelst einer Substitution \Go{or-eq-694-3}{(3)} aus \((a, b, c)\) hervorgehende Form \((a', b', c')\) heißt mit \((a, b, c)\) „äquivalent“. Aus der Gruppeneigenschaft der Substitutionen \Go{or-eq-694-3}{(3)} folgt dann, daß das Verhältnis der Äquivalenz ein gegenseitiges ist, sowie daß zwei Formen, die einer dritten äquivalent sind, auch untereinander äquivalent sind. Wenn wir demnach alle mit einer gegebenen Form \((a, b, c)\) äquivalenten Formen in eine „Klasse von Formen“ \(\mathfrak{F}\) vereinigen, so sind je zwei Formen der Klasse \(\mathfrak{F}\) miteinander äquivalent.

Aus \Go{or-eq-694-5}{(5)} ergibt sich bei Benutzung der dritten Gleichung \Go{or-eq-694-3}{(3)}:
\[b'^{2}-4a'c'=b^{2}-4ac.\]
\emph{Äquivalente Formen haben demnach stets gleiche Diskriminante \(D\).} Der größte gemeinschaftliche Teiler \(t\) von \(a\), \(b\), \(c\) geht zufolge \Go{or-eq-694-5}{(5)} auch im Teiler \(t'\) der äquivalenten Form \((a', b', c')\) auf. Da somit auch der Teiler \(t'\) von \((a', b', c')\) im Teiler der mit \((a', b', c')\) äquivalenten Form \((a, b, c)\) aufgeht, so folgt der Satz: \emph{Alle Formen der einzelnen Formklasse \(\mathfrak{F}\) haben den Teiler \(t\) gemein, so daß \(t\) und \(D\) Attribute der Formklasse \(\mathfrak{F}\) sind.} Aus der ersten Gleichung \Go{or-eq-694-5}{(5)} folgt durch Multiplikation mit \(4a\):
\[4aa'=(2\delta a-\gamma b)^{2}-D\gamma^{2},\] \NFolio{FR3}{265}wo \(D\) die Diskriminante der Form ist. Für \(D<0\) folgt \(aa'>0\) und damit der Satz: \emph{Zwei äquivalente Formen negativer Diskriminante sind immer zugleich positiv oder zugleich negativ, so daß die einzelne Formklasse \(\mathfrak{F}\) entweder nur positive oder nur negative Formen enthält.}

Um im Falle einer \emph{negativen} Diskriminante \(D\) für die fortan als \emph{positiv} vorausgesetzte Form \((a, b, c)\) eine geometrische Deutung zu gewinnen, betrachten wir \(x\) und \(y\) als komplexe Variable, setzen \(\frac{x}{y}=\omega\) und bestimmen den Nullpunkt \(\omega\) der ganzen Funktion \((a\omega^{2}+b\omega+c)\):
\[\EqKey{or-eq-697-6}\omega=\frac{-b+i\sqrt{|D|}}{2a}\tag{6}\]
mit positiv genommener Quadratwurzel. Indem wir die Form \((a, b, c)\) durch den der positiven \(\omega\)-Halbebene angehörenden durch \Go{or-eq-697-6}{(6)} gegebenen Punkt \(\omega\) geometrisch deuten, werden zunächst alle aus einer vorgelegten ursprünglichen Form abgeleiteten Formen durch den gleichen Punkt \(\omega\) gedeutet. Da man indessen, unter \(\overline{\omega}\) die zu \(\omega\) konjugierte Zahl verstanden, aus \Go{or-eq-697-6}{(6)} leicht:
\[a=i\sqrt{|D|}\frac{1}{\omega-\overline{\omega}},\quad b=-i\sqrt{|D|}\frac{\omega+\overline{\omega}}{\omega-\overline{\omega}},\quad c=i\sqrt{|D|}\frac{\omega\overline{\omega}}{\omega-\overline{\omega}}\tag{7}\]
ableitet, \emph{so ist durch den Punkt \(\omega\) und die Diskriminante \(D\) die Form \((a, b, c)\) eindeutig bestimmt.} Insbesondere gehört dem Punkte \Go{or-eq-697-6}{(6)} eine und nur eine ursprüngliche Form \((a, b, c)\) zu. Einleuchtend ist, daß zu \emph{jedem} Punkte \Go{or-eq-697-6}{(6)} mit rationalen ganzen die Bedingungen:
\[a>0,\quad D<0,\quad D\equiv b^{2} \pmod{4a}\tag{8}\]
befriedigenden Zahlen \(a\), \(b\), \(D\) eine ursprüngliche und die aus ihr abgeleiteten Formen gehören. Grundlegung\Sic{149} für die Weiterentwicklung ist der Satz: \emph{Wird die Form \((a, b, c)\) durch den Punkt \(\omega\) gedeutet, so wird die aus \((a, b, c)\) durch die Substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) entstehende äquivalente Form \((a', b', c')\) durch den Punkt:}
\[\EqKey{or-eq-697-9}\omega'=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\tag{9}\]
\emph{gedeutet.} Die Rechnung zeigt nämlich leicht, daß \(\omega'\) die Gleichung:
\[a'\omega'^{2}+b'\omega'+c'=0\]
befriedigt. Der einzelnen Formklasse bei \(D<0\) gehört in dieser Art ein bestimmtes System bezüglich der Modulgruppe äquivalenter Punkte der \(\omega\)-Halbebene zu.

Ist zweitens die Diskriminante \(D\) der Form \((a, b, c)\) \emph{positiv}, so sind die beiden Wurzeln der Gleichung \(a\omega^{2}+b\omega+c=0\) reell und verschieden. Wir schreiben:
\[\EqKey{or-eq-698-10}\omega=\frac{-b+\sqrt{D}}{2a},\quad \overline{\omega}=\frac{-b-\sqrt{D}}{2a}\tag{10}\] \NFolio{FR3}{266}bei positiv genommener Quadratwurzel und nennen \(\omega\) die „erste“ und \(\overline{\omega}\) die „zweite“ Wurzel der Form \((a, b, c)\). Wir schreiben die komplexe Variable \(\omega=\xi+i\eta\) und deuten die Form \((a, b, c)\) durch den die beiden Punkte \Go{or-eq-698-10}{(10)} verbindenden Halbkreis:
\[\EqKey{or-eq-698-11}a(\xi^{2}+\eta^{2})+b\xi+c=0\tag{11}\]
der positiven \(\omega\)-Halbebene, dem wir einen von der zweiten Wurzel \Go{or-eq-698-10}{(10)} zur ersten hinweisenden Pfeil hinzusetzen. Alle aus einer ursprünglichen Form abgeleiteten Formen haben denselben gerichteten Halbkreis\Fn{Der Formteiler \(t\) ist gemäß der obigen Erklärung positiv.}. \emph{Indessen ist durch den gerichteten Halbkreis und die Diskriminante \(D\) die Form \((a, b, c)\) eindeutig bestimmt.} Man findet nämlich:
\[a=\sqrt{D}\frac{1}{\omega-\overline{\omega}},\quad b=-\sqrt{D}\frac{\omega+\overline{\omega}}{\omega-\overline{\omega}},\quad c=\sqrt{D}\frac{\omega\overline{\omega}}{\omega-\overline{\omega}},\tag{12}\]
wo, wie bemerkt, \(\sqrt{D}\) positiv zu nehmen ist und durch die Pfeilrichtung festgestellt wird, welcher Halbkreisendpunkt \(\omega\) ist. Insbesondere gehört zum gerichteten Halbkreis nur eine einzige ursprüngliche Form. Umgekehrt gehört zu jedem gerichteten Halbkreis der \(\omega\)-Halbebene mit ganzzahliger Gleichung einer nicht rein quadratischen Diskriminante eindeutig ein System irreduzibeler Formen, die aus einer einzigen unter ihnen auftretenden ursprünglichen Form ableitbar sind. Durch Rechnung zeigt man leicht: \emph{Wird die Form \((a, b, c)\) positiver Diskriminante durch die Substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) in die äquivalente Form \((a', b', c')\) übergeführt, so geht der gerichtete Halbkreis von \((a, b, c)\) durch die Substitution \Go{or-eq-697-9}{(9)} der Gruppe \(\mathfrak{G}\) in den gerichteten Halbkreis der äquivalenten Form über.} Der einzelnen Formklasse gehört also ein System gerichteter Halbkreise an, die bezüglich der Modulgruppe \(\mathfrak{G}\) miteinander äquivalent sind.

\Head{\SecKey{2.3-s3}\HeadMark{2.3-h699}{§ 3. Reduktionstheorie der quadratischen Formen für D<0}§ 3. Reduktionstheorie der quadratischen Formen für \(D<0\).}
Bei der weiteren Entwicklung der Theorie der binären quadratischen Formen stellt sich die Frage ein, ob zwei vorgelegte Formen gleicher Diskriminante \(D\) und gleichen Teilers \(t\) äquivalent sind oder nicht. Im Falle der Äquivalenz schließt sich die weitere Frage an, wie man eine Substitution anzugeben vermag, die die eine Form in die andere überführt. Die Lösung dieser Fragen bahnt man in der Weise an, daß man aus der einzelnen Formklasse \(\mathfrak{F}\) eine geeignete Form als „Repräsentanten“ der Klasse herausgreift und sodann untersucht, wie man eine beliebige Form der Klasse in die repräsentierende Form der Klasse überführen kann.

Ist erstlich die Diskriminante \(D\) \emph{negativ}, so ist folgende Erklärung grundlegend: \emph{Eine Form \((a, b, c)\) mit \(D<0\) heißt „reduziert“, falls ihr Punkt \(\omega\) dem} „DB“\Fn{„DB“ bedeutet wie in II „Diskontinuitätsbereich“.} \emph{der Modulgruppe \(\mathfrak{G}\) angehört.} Dieser Bereich ist in \GoV{II}{or-f-FR2-83}{II, 83} näher beschrieben und in \Go{or-fig-FR3_267.1}{Fig. 1} (\Go{or-f-FR3-267}{S. 267}) reproduziert. Unter \(\varrho\) ist \NFolio{FR3}{267}die dritte Wurzel der Einheit \(\frac{-1+i\sqrt{3}}{2}\) verstanden; nur der stark markierte Rand des den Bereich bildenden Dreieckspaares gilt als dem Bereiche angehörig. Wir lesen aus der Figur ab: Die Punkte \(\omega\) des fraglichen Bereiches sind durch die Bedingungen:
\[-1\leqq\omega+\overline{\omega}<+1,\quad \omega\overline{\omega}>1\tag{1}\]
charakterisiert, abgesehen von den unteren Randpunkten \(\omega\), für die:
\[-1\leqq\omega+\overline{\omega}\leqq 0,\quad \omega\overline{\omega}=1\tag{2}\]
charakteristisch ist. Tragen wir für \(\omega\) den Wert \Go{or-eq-697-6}{(6)} \Go{or-f-FR3-265}{S. 265} ein, so ergibt sich der Satz: \emph{Im Falle \(D<0\) heißt eine positive Form \((a, b, c)\) stets und nur dann „reduziert“, wenn entweder:}
\[\EqKey{or-eq-701-3}-a<b\leqq a<c\text{ \emph{oder} }0\leqq b\leqq a=c\tag{3}\]
\emph{zutrifft.}

Aus dem Begriffe des „DB“ (vgl \GoV{II}{or-f-FR2-47}{II, 47}) folgt, daß dieser Bereich für jeden Innenpunkt der \(\omega\)-Halbebene einen und nur einen äquivalenten Punkt aufweist. Aus den Darlegungen von \Go{or-2.3-s2}{§ 2} folgt also: \emph{In jeder Klasse \(\mathfrak{F}\) positiver Formen einer negativen Diskriminante \(D\) ist eine und nur eine reduzierte Form enthalten, durch die wir fortan die Klasse repräsentieren wollen.}

\Figs{\OneFig{FR3_267.1}{1}}
Die Aufgabe, eine Substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) anzugeben, die eine vorgelegte Form \((a, b, c)\) in die reduzierte Form ihrer Klasse überführt, wird durch die Entwicklungen in \GoV{II}{or-f-FR2-83}{II, 83} über die Erzeugung der Modulgruppe \(\mathfrak{G}\) aus den daselbst mit \(S\) und \(T\) bezeichneten Substitutionen erledigt. Es handelt sich einfach um die Gewinnung einer Substitution, die einen beliebigen Innenpunkt \(\omega\) der Halbebene in den „DB“ zurückverlegt. Man wendet zunächst eine solche Potenz \(S^{m}\) von \(S\) an, daß der Punkt \(S^{m}(\omega)=\xi+i\eta\) der Bedingung:
\[-1\leqq 2\xi<+1\]
genügt. Gehört der so gewonnene Punkt noch nicht dem „DB“ (vgl. \Go{or-fig-FR3_267.1}{Fig. 1}) an, so ist weiter die Substitution \(T\) auszuüben; und gelangt man auch dann noch nicht zum „DB“, so ist wieder eine geeignete Potenz von \(S\) auszuüben usw. Der Prozeß führt nach endlich vielen Schritten zur Kenntnis einer gewünschten Substitution. Aus der Natur des Dreiecksnetzes unserer Gruppe \(\mathfrak{G}\) ergibt sich sofort weiter: \emph{Eine positive Form negativer Diskriminante \(D\) wird durch eine und nur eine Substitution in die zugehörige reduzierte Form übergeführt, es sei denn, daß die reduzierte Form die Gestalt \((a, a, a)\) mit \(D=-3a^{2}\) oder die Gestalt \((a, 0, a)\) mit \(D=-4a^{2}\) hat, wo dem genannten Zwecke immer drei bzw. zwei Substitutionen entsprechen.} Die reduzierte Form \((a, a, a)\) wird durch die drei Substitutionen \(U\), \(U^{2}\), \(U^{3}=1\) in sich transformiert, die reduzierte \NFolio{FR3}{268}Form \((a, 0, a)\) durch die zwei Substitutionen \(T\), \(T^{2}=1\), \(T\) und \(U\) in der Bedeutung \GoV{II}{or-eq-220-7}{(7)} in \GoV{II}{or-f-FR2-82}{II, 82} gebraucht.

Aus den Reduktionsbedingungen \Go{or-eq-701-3}{(3)} und der Erklärung von \(D\) folgt:
\[\EqKey{or-eq-705-4}b^{2}\leqq ac,\quad 4ac=b^{2}+|D|,\quad 3b^{2}\leqq|D|\tag{4}\]
als für jede reduzierte Form gültig. Für eine solche Form sind bei gegebenem \(D\) nur endlich viele Zahlen \(b\) brauchbar und beim einzelnen \(b\) zufolge der zweiten Bedingung \Go{or-eq-705-4}{(4)} nur endlich viele Paare \(a\), \(c\). Es steht hiernach nichts mehr im Wege, für gegebenes negatives \(D\) eine Tabelle aller reduzierten Formen aufzustellen. Wir haben den Satz: \emph{Für gegebenes negatives \(D\) gibt es nur eine endliche Anzahl von zugehörigen Klassen \(\mathfrak{F}\) positiver Formen, insbesondere nur eine endliche Anzahl von Klassen positiver ursprünglicher Formen.}

Zwei Formen negativer Diskriminante \((a, b, c)\) und \((a, -b, c)\), die sich allein durch das Vorzeichen des zweiten Koeffizienten unterscheiden, heißen einander „entgegengesetzt“. Sind beide Formen nicht äquivalent, so übertragen wir die Bezeichnung „entgegengesetzt“ auf ihre Klassen. Zufolge \Go{or-eq-697-6}{(6)} \Go{or-f-FR3-265}{S. 265} liegen die Punkte \(\omega\) zweier entgegengesetzten Formen symmetrisch bezüglich der imaginären \(\omega\)-Achse. Liegt der Punkt \(\omega\) der Form \((a, b, c)\) auf einem Symmetriekreise des Dreiecksnetzes der Gruppe \(\mathfrak{G}\), so heißt die Form „ambig“ (oder auch „zweiseitig“). Da mit einem Punkte \(\omega\) alle äquivalenten Punkte auf Symmetriekreisen liegen, so ist jede mit einer ambigen Form äquivalente Form selbst wieder ambig, wo wir dann von einer „ambigen Formklasse“ sprechen dürfen. Aus der Natur des Dreiecksnetzes der Gruppe \(\mathfrak{G}\) geht leicht der Satz hervor: \emph{Eine Form \((a, b, c)\) ist stets und nur dann mit ihrer entgegengesetzten Form \((a, -b, c)\) äquivalent, wenn sie ambig ist.} Für die reduzierten Formen ist dies unmittelbar anschaulich. Hiernach setzen sich die gesamten Formklassen \(\mathfrak{F}\) gegebener negativer Diskriminante \(D\) aus den ambigen Formklassen und den Paaren entgegengesetzter nicht-ambiger Klassen zusammen.

Je nachdem \(D\equiv 0\) oder \(\equiv 1 \pmod{4}\) gilt, hat man in:
\[\EqKey{or-eq-707-5}(1, 0, -\tfrac{1}{4}D)\text{ oder }\left(1, 1, \tfrac{1}{4}(1-D)\right)\tag{5}\]
eine reduzierte Form dieser Determinante\Sic{150} \(D\). Die Form \Go{or-eq-707-5}{(5)} ist stets ambig, da ihr Punkt:
\[\omega=\frac{i\sqrt{|D|}}{2}\text{ bzw. }\omega=\frac{-1+i\sqrt{|D|}}{2}\tag{6}\]
auf der imaginären \(\omega\)-Achse bzw. auf dem linken Rande des Bereiches der \Go{or-fig-FR3_267.1}{Fig. 1} liegt. Die Form \Go{or-eq-707-5}{(5)} nennt man die „Hauptform“ und ihre Klasse die „Hauptklasse“ der negativen Diskriminante \(D\). Diese Hauptklasse \(\mathfrak{F}\) existiert also in jedem Falle \(D\).

\Head{\SecKey{2.3-s4}\HeadMark{2.3-h708}{§ 4. Reduktionstheorie der quadratischen Formen für D>0}§ 4. Reduktionstheorie der quadratischen Formen für \(D>0\).}
Im Falle einer \emph{positiven} Diskriminante \(D\) ist folgende Erklärung an die Spitze zu stellen: \emph{Eine Form \((a, b, c)\) positiver Diskriminante \(D\) heißt} \NFolio{FR3}{269}\emph{„reduziert“, falls ihr gerichteter Halbkreis durch das Innere des} „DB“ \emph{der Modulgruppe \(\mathfrak{G}\) hindurchzieht.} Indem wir die Form sogleich als irreduzibel, also \(D\) als nicht-quadratisch annehmen, sind \(a\) und \(c\) von 0 verschieden. Die Reduktionsbedingung läuft dann darauf hinaus, daß von den beiden Punkten \(\omega=\frac{\mp 1+i\sqrt{3}}{2}\) (Eckpunkten des „DB“ der Gruppe \(\mathfrak{G}\)) mindestens einer innerhalb der Peripherie des Kreises \Go{or-eq-698-11}{(11)} \Go{or-f-FR3-266}{S. 266} liegt. Hieraus folgt: \emph{Eine irreduzibele Form \((a, b, c)\) positiver Diskriminante \(D\) heißt reduziert, falls mindestens eine der beiden Ungleichungen gilt:}
\[\EqKey{or-eq-709-1}a(2a\pm b+2c)<0.\tag{1}\]

Aus der Natur des Dreiecksnetzes der \(\omega\)-Halbebene\Fn{Vgl. \GoV{II}{or-f-FR2-79}{II, 79} ff. oder auch R. \Sp{Fricke}, Die elliptischen Funktionen und ihre Anwendungen (Leipzig, 1916 ff.) I, 285 ff. Dieses Werk wird fortan mit „E. F.“ unter Angabe von Band- und Seitenzahl zitiert.} folgt, daß der Halbkreis der irreduzibelen Form \((a, b, c)\), da er in den beiden irrationalen Punkten \(\frac{-b\pm\sqrt{D}}{2a}\) der reellen Achse endigt, durch unendlich viele Dreieckspaare des Netzes der \(\omega\)-Halbebene hindurchzieht\Fn{Zum Unterschied von dem Halbkreis einer reduzibelen Form mit \(D>0\), der in zwei rationalen Punkten der reellen \(\omega\)-Achse und also Fixpunkten parabolischer Substitutionen der Gruppe \(\mathfrak{G}\) endigt und nur durch endlich viele Dreieckspaare des Netzes hindurchzieht.} Es folgt: \emph{Jede irreduzibele Form \((a, b, c)\) mit \(D>0\) kann durch unendlich viele Substitutionen \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) in eine reduzierte Form transformiert werden.}

Aus \Go{or-eq-709-1}{(1)} und der Erklärung von \(D\) folgt:
\[3a^{2}+(a\pm b)^{2}<D.\tag{2}\]
Hierdurch sind bei gegebenem \(D\) die rationalen ganzen Zahlen \(a\) und \(b\) und damit auch \(c\) auf endlich viele Werte beschränkt, \emph{so daß es bei einem nicht-quadratischen positiven \(D\) nur endlich viele reduzierte Formen und damit zugleich nur endlich viele zugehörige Formklassen \(\mathfrak{F}\) gibt.} Dieser Satz im Verein mit dem voraufgehenden führt zu dem wichtigen Ergebnis: \emph{Jede irreduzibele Form \((a, b, c)\) positiver Diskriminante \(D\) wird durch unendlich viele Substitutionen \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) in sich transformiert; diese Substitutionen sind hyperbolisch} (vgl. \GoV{II}{or-f-FR2-26}{II, 26}), \emph{haben den Halbkreis der Form zur Bahnlinie und dessen Endpunkte \(\frac{-b\pm\sqrt{D}}{2a}\) zu Fixpunkten, und sie bilden in ihrer Gesamtheit einen zyklischen Teiler der Modulgruppe \(\mathfrak{G}\).} Umgekehrt liefert jeder solcher zyklische Teiler von hyperbolischem Charakter in \(\mathfrak{G}\) vermöge seiner zur reellen \(\omega\)-Achse senkrechten Bahnlinie, wenn wir noch \(D\) in geeigneter Weise geben und der Bahnlinie eine bestimmte Pfeilrichtung erteilen, eindeutig eine zugehörige Form.

\NFolio{FR3}{270}Um für eine Form \((a, b, c)\) unserer Art die zugehörigen Substitutionen \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) des zyklischen Teilers zu bestimmen, hat man zu fordern, daß die beiden Gleichungen:
\[a\omega^{2}+b\omega+c=0,\quad \gamma\omega^{2}+(\delta-\alpha)\omega-\beta=0\]
gleiche Wurzeln haben. Es müssen also die drei Gleichungen:
\[\EqKey{or-eq-712-3}\sigma\gamma=av,\quad \sigma(\delta-\alpha)=bv,\quad \sigma\beta=-cv\tag{3}\]
gelten, in denen \(\sigma\) und \(v\) als teilerfremde ganze rationale Zahlen angesehen werden dürfen und \(\sigma>0\) angenommen sein mag. Irgend eine abgeleitete Form und die ihr zugehörige ursprüngliche Form verhalten sich nun bei unserer Frage gleich. Wir setzen demnach \((a, b, c)\) als ursprünglich voraus, wo dann notwendig \(\sigma=1\) ist. An Stelle von \Go{or-eq-712-3}{(3)} treten die Gleichungen:
\[\gamma=av,\quad \delta-\alpha=bv,\quad \beta=-cv.\tag{4}\]
Setzt man zur Abkürzung die ganze Zahl \(\delta+\alpha=u\), so ergibt sich:
\[\EqKey{or-eq-712-5}2\alpha=u-bv,\quad \beta=-cv,\quad \gamma=av,\quad 2\delta=u+bv,\tag{5}\]
und die Gleichung \(\alpha\delta-\beta\gamma=1\) führt für die beiden ganzen Zahlen \(u\) und \(v\) zu der Gleichung:
\[\EqKey{or-eq-712-6}u^{2}-Dv^{2}=4,\tag{6}\]
die man als die „\Sp{Pell}sche Gleichung“ für die Diskriminante \(D\) bezeichnet. \emph{Jede ganzzahlige Lösung der Pellschen Gleichung} \Go{or-eq-712-6}{(6)} \emph{liefert durch} \Go{or-eq-712-5}{(5)} \emph{eine gesuchte Substitution, und wir gelangen auf diese Art zu den gesamten Substitutionen des zyklischen Teilers.} Man hat nur noch festzustellen, daß \(\alpha\) und \(\delta\) in jedem Falle ganze Zahlen sind. Ist nämlich \(b\) gerade, so ist auch \(D\) und damit \(u\) gerade. Ist aber \(b\) und damit \(D\) ungerade, so gilt \(u\equiv v \pmod{2}\).

In der aus \Go{or-eq-712-6}{(6)} folgenden Gleichung:
\[\frac{u+v\sqrt{D}}{2}\cdot\frac{u-v\sqrt{D}}{2}=1\tag{7}\]
haben wir links als Faktoren zwei ganze Zahlen, und zwar \emph{Einheiten} desjenigen quadratischen Körpers \(\mathfrak{K}\), dessen Grundzahl \(\mathbf{D}\) der Stamm von \(D\) ist. Wir gelangen zu den Sätzen der Einheitentheorie zurück. Nicht nur die Existenz der Einheiten ist hier aufs neue sichergestellt, sondern auch ein Satz über die Herstellung aller Einheiten positiver Norm aus einer Grundeinheit entspricht der Herstellung aller Substitutionen des zyklischen Teilers von \(\mathfrak{G}\) aus einer erzeugenden Substitution. Die Lösung der \Sp{Pell}schen Gleichung in kleinsten positiven Zahlen liefert unter der einschränkenden Bedingung, daß nur Einheiten der Norm \(+1\) zugelassen werden\Fn{Hat die Grundeinheit \(\eta\) die Norm \(-1\) (worüber unten weitere Angaben folgen), so ist das Quadrat von \(\eta\) die Grundeinheit im Sinne des Textes.}, bei einer Stammdiskriminante die \NFolio{FR3}{271}Grundeinheit des Körpers, bei einer Ringdiskriminante aber die niederste Potenz von \(\eta\), die im Ringe enthalten ist, und die als die „Grundeinheit des Ringes“ bezeichnet werden kann. Auch ist ein Weg gebahnt zur wirklichen Berechnung dieser Grundeinheit, wie aus den nachfolgenden Entwicklungen über „Ketten reduzierter Formen“ folgen wird.

Der Kreis einer reduzierten Form \((a, b, c)\) werde durch die Dreieckspaare der \(\omega\)-Halbebene in die Kreissegmente \(\cdots\), \(s_{-2}\), \(s_{-1}\), \(s_0\), \(s_1\), \(s_2\), \(s_3\), \(\cdots\) zerschnitten, die in dieser Anordnung in der dem Halbkreise erteilten Pfeilrichtung aufeinanderfolgen, und von denen \(s_0\) dem „DB“ der Gruppe \(\mathfrak{G}\) angehöre. Unter diesen Segmenten sind nur endlich viele bezüglich \(\mathfrak{G}\) inäquivalent. In der Reihe der Segmente \(s_0\), \(s_1\), \(s_2\), \(\cdots\) sei \(s_{\nu}\) das erste mit einem voraufgehenden äquivalente. Dann ist notwendig \(s_{\nu}\) mit \(s_0\) äquivalent, und es sind ganz allgemein zwei Segmente \(s_i\) und \(s_{i+\nu}\) äquivalent. Man hat im ganzen nur \(\nu\) bezüglich \(\mathfrak{G}\) inäquivalente Segmente, und man kann als ein System inäquivalenter Segmente \(s_0\), \(s_1\), \(s_2\), \(\cdots\), \(s_{\nu-1}\) wählen. Als erzeugende Substitution des zur Form \((a, b, c)\) gehörenden zyklischen Teilers von \(\mathfrak{G}\) kann man die Substitution benutzen, welche das Segment \(s_0\) in \(s_{\nu}\) transformiert. Sie hat die Gestalt:
\[\EqKey{or-eq-714-8}\omega'=\frac{\frac{u-bv}{2}\omega-cv}{av\omega+\frac{u+bv}{2}},\tag{8}\]
wo \(u\) und \(v\) die kleinsten positiven Zahlen sind, die der \Sp{Pell}schen Gleichung \Go{or-eq-712-6}{(6)} genügen\Fn{Man beachte, daß durch die Substitution \Go{or-eq-714-8}{(8)} der Mittelpunkt \(-\frac{b}{2a}\) zwischen den beiden reellen Punkten \(\frac{-b\pm\sqrt{D}}{2a}\) nach dem Punkte \(-\frac{b}{2a}+\frac{Dv}{2au}\) und also gegen den Punkt \(\frac{-b+\sqrt{D}}{2a}\) hin, d. h. in der Pfeilrichtung unseres Halbkreises verschoben ist.}. Um diese Substitution aus den in \GoV{II}{or-f-FR2-82}{II, 82} mit \(S\) und \(T\) bezeichneten erzeugenden Substitutionen der Gruppe \(\mathfrak{G}\) herzuleiten, verfährt man so:

Der Übergang von \(s_0\) zu \(s_1\) kann auf folgende fünf Arten geschehen\Fn{Die sich leicht mittels der beiden Zahlwerte \(a(2a\pm b+2c)\) charakterisieren lassen.}: über einen Innenpunkt des linken geraden Randes vom „DB“ oder des rechten geraden Randes oder des unteren kreisförmigen Randes oder über die Ecke \(\omega=\varrho\) oder endlich die Ecke \(\omega=-\varrho^{2}\). Je nachdem wird das Segment \(s_1\) bzw. durch die folgende Substitution:
\[\EqKey{or-eq-715-9}\left\{\begin{aligned} &S=\begin{pmatrix} 1, & 1 \\ 0, & 1 \end{pmatrix},\quad S^{-1}=\begin{pmatrix} 1, & -1 \\ 0, & 1 \end{pmatrix},\quad T=\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix}, \\ &S\cdot T\cdot S=\begin{pmatrix} 1, & 0 \\ 1, & 1 \end{pmatrix},\quad T\cdot S\cdot T=\begin{pmatrix} 1, & 0 \\ -1, & 1 \end{pmatrix} \end{aligned}\right.\tag{9}\] \NFolio{FR3}{272}in ein Segment \(s_1'\) des „DB“ transformiert. Wir nennen die zur Verwendung kommende Substitution \(V_1\) und transformieren durch sie den ganzen Halbkreis, der dann auf \(s_1'\) folgend die mit \(s_2\), \(s_3\), \(\cdots\) äquivalenten Segmente \(s_2'\), \(s_3'\), \(\cdots\) trägt. Zum Halbkreis gehört als mit \((a, b, c)\) äquivalente und gleichfalls reduzierte Form bzw. den Substitutionen \Go{or-eq-715-9}{(9)} entsprechend:
\[\left\{\begin{aligned} &(a, -2a+b, a-b+c),\quad (a, 2a+b, a+b+c),\quad (c, -b, a), \\ &(a-b+c, b-2c, c),\quad (a+b+c, b+2c, c). \end{aligned}\right.\tag{10}\]
Demnächst verfahre man mit dem Segment \(s_2'=V_1(s_2)\) genau wie eben mit \(s_1\), d. h. man transformiere \(s_2'\) durch die richtige unter den Substitutionen \Go{or-eq-715-9}{(9)}, die wir \(V_2\) nennen, auf das äquivalente Segment:
\[s_2''=V_2(s_2')=V_2\cdot V_1(s_2)\tag{11}\]
im „DB“ der Gruppe \(\mathfrak{G}\). Der zu \(s_2''\) gehörige gerichtete Halbkreis liefert eine dritte mit \((a, b, c)\) äquivalente reduzierte Form \((a'', b'', c'')\), die durch die Substitution \(V_2\) aus der zweiten reduzierten Form berechnet wird. In der gleichen Weise fährt man fort, bis man das Segment:
\[\EqKey{or-eq-715-12}s_{\nu}^{(\nu)}=V_{\nu}\cdot V_{\nu-1}\cdots V_2\cdot V_1(s_{\nu})\tag{12}\]
des „DB“ gewinnt, das mit \(s_0\) identisch ist und zur ersten reduzierten Form zurückführt. Die gesuchte erzeugende Substitution \Go{or-eq-714-8}{(8)} ist dann zu \(V_{\nu}\cdot V_{\nu-1}\cdots V_2\cdot V_1\) invers.

Als Beispiel diene der Fall \(D=76=4\cdot 19\). Wir gehen von der bereits reduzierten Form \((1, 0, -19)\) aus und haben den zugehörigen Halbkreis zunächst nach rechts hin zu verfolgen. Die Rechnung zeigt, daß die ringförmig geschlossene Kette der reduzierten Formen aus den folgenden 19 Gliedern besteht:
\[\begin{gathered} (1, 0, -19),\quad (1, 2, -18),\quad (1, 4, -15),\quad (1, 6, -10), \\ (1, 8, -3),\quad (-3, -8, 1),\quad (-3, -2, 6),\quad (-3, 4, 5), \\ (-2, -6, 5),\quad (-2, -2, 9),\quad (-2, 2, 9),\quad (-2, 6, 5), \\ (-3, -4, 5),\quad (-3, 2, 6),\quad (-3, 8, 1),\quad (1, -8, -3), \\ (1, -6, -10),\quad (1, -4, -15),\quad (1, -2, -18). \end{gathered}\]
Die folgenden 19 Substitutionen \(V_1\), \(V_2\), \(\cdots\) transformieren diese Formen jeweils in die folgende:
\[\begin{gathered} S^{-1},\quad S^{-1},\quad S^{-1},\quad S^{-1},\quad T,\quad S,\quad S,\quad S\cdot T\cdot S,\quad S,\quad S,\quad S, \\ S\cdot TS,\quad S,\quad S,\quad T,\quad S^{-1},\quad S^{-1},\quad S^{-1},\quad S^{-1}; \end{gathered}\]
die letzte führt \((1, -2, -18)\) wieder in die erste Form \((1, 0, -19)\) über. Das Produkt \Go{or-eq-715-12}{(12)} dieser Substitutionen muß die zur Substitution \Go{or-eq-714-8}{(8)} des vorliegenden Falles inverse Substitution sein:
\[\begin{pmatrix} \frac{1}{2}u, & -19v \\[7pt] -v, & \frac{1}{2}u \end{pmatrix}=S^{-4}\cdot T\cdot S^{3}\cdot T\cdot S^{5}\cdot T\cdot S^{3}\cdot T\cdot S^{-4}=\begin{pmatrix} 170, & -741 \\ -39, & 170 \end{pmatrix}.\]
Die Lösung der \Sp{Pell}schen Gleichung \(u^{2}-4\cdot 19v^{2}=4\) in kleinsten positiven Zahlen ist somit:
\[u=340,\quad v=39.\] \NFolio{FR3}{273}Als Grundeinheit \(\eta\) des quadratischen Körpers der Grundzahl 76 finden wir:
\[\eta=170+39\sqrt{19},\]
was mit den Angaben von \Go{or-f-FR3-233}{S. 233} übereinstimmt.

Hat man für die Diskriminante \(D\) alle Ketten reduzierter Formen aufgestellt, so ist über die Äquivalenz irgend zweier vorgelegten Formen dieser Diskriminante wie im Falle \(D<0\) zu entscheiden. Man hat aus den erzeugenden Substitutionen \(S\) und \(T\) zwei Substitutionen herzustellen, die die Halbkreise der gegebenen Formen in Halbkreise überführen, die den „DB“ der Gruppe \(\mathfrak{G}\) durchziehen. Die beiden zugehörigen reduzierten Formen müssen der gleichen Kette angehören, wenn die vorgelegten Formen äquivalent sein sollen. Im Falle der Äquivalenz ist auch die Methode der Gewinnung einer Substitution, die die erste Form in die zweite überführt, leicht ersichtlich.

Ein besonderer Fall liegt vor, wenn der Halbkreis der Form durch einen und damit gleich durch unendlich viele Fixpunkte elliptischer Substitutionen der Periode 2 hindurchläuft, die in \(\mathfrak{G}\) enthalten sind. Da die Ausübung einer dieser Substitutionen den Halbkreis in sich, jedoch unter Änderung der Pfeilrichtung transformiert, \emph{so ist in diesem Falle \((a, b, c)\) mit der Form \((-a, -b, -c)\) äquivalent.} In der Formklasse ist dann eine reduzierte Form der Gestalt \((a, b, -a)\) enthalten, deren Halbkreis insbesondere durch den Fixpunkt \(\omega=i\) der Substitution \(T\) hindurchläuft.

Ein zweiter besonderer Fall liegt vor, wenn der Halbkreis der Form senkrecht gegen einen und damit sogleich gegen unendlich viele Symmetriekreise des Dreiecksnetzes der \(\omega\)-Halbebene verläuft. Man hat alsdann eine mit \((a, b, c)\) äquivalente reduzierte Form, deren Halbkreis eine der drei Seiten der schraffierten Hälfte des „DB“ senkrecht kreuzt. Je nachdem diese Seite die imaginäre \(\omega\)-Achse oder die linke gerade Seite oder der untere Randkreis jenes Dreiecks ist, hat die reduzierte Form bzw. die Gestalt:
\[\EqKey{or-eq-719-13}(a, 0, c),\quad (a, a, c),\quad (a, b, a).\tag{13}\]
Nennen wir wieder die Form \((a, -b, c)\) zur Form \((a, b, c)\) „entgegengesetzt“, so erweist sich jede der drei Formen als mit ihrer entgegengesetzten Form äquivalent. Die erste Form \Go{or-eq-719-13}{(13)} ist sogar mit ihrer entgegengesetzten Form identisch; die zweite und dritte Form \Go{or-eq-719-13}{(13)} werden bzw. durch die Substitutionen \(S\) und \(T\) in ihre entgegengesetzten Formen transformiert. Geht andererseits die Form \((a, b, c)\) durch die Substitution \(V\) in ihre entgegengesetzte Form \((a, -b, c)\) über [deren Halbkreis das Spiegelbild des Halbkreises von \((a, b, c)\) an der imaginären Achse mit umgerichteten\Sic{151} Pfeil ist], so transformiert die Substitution \(\overline{U}\cdot V\), unter \(\overline{U}\) die Spiegelung an der imaginären Achse verstanden, den Halbkreis der Form \((a, b, c)\) bei Umlegung des Pfeiles in sich. Diese Substitution \(\overline{U}\cdot V\) ist also eine Spiegelung, so daß der Halbkreis von \((a, b, c)\) wieder senkrecht zu einem und damit zu unendlich vielen Symmetriekreisen unseres Netzes der \(\omega\)-Halbebene verläuft. Eine Form \((a, b, c)\), deren Halbkreis zu einer \NFolio{FR3}{274}Schar von Symmetriekreisen des Dreiecksnetzes der \(\omega\)-Halbebene senkrecht verläuft, soll nun als „ambig“ (oder auch „zweiseitig“) bezeichnet werden, eine Bezeichnung, die wir auch auf die Formklasse \(\mathfrak{F}\) übertragen. Dann gilt wie bei negativen Diskriminanten der Satz: \emph{Eine Form \((a, b, c)\) ist stets und nur dann mit ihrer entgegengesetzten Form äquivalent, wenn sie ambig ist.} In der Kette der reduzierten Formen einer ambigen Klasse findet sich zur einzelnen Form demnach stets die entgegengesetzte Form.

Die beiden genannten besonderen Fälle können auch zugleich eintreten, wie z. B. bei der Form \((1, 0, -13)\), die wir entsprechend der Ausdrucksweise bei den negativen Diskriminanten als die „Hauptform“ der Diskriminante \(D=52\) bezeichnen. Hier besteht die Reduziertenkette aus 22 Formen, und es treten in dieser Kette mit \((a, b, c)\) stets auch die Formen \((a, -b, c)\), \((-a, b, -c)\), \((-a, -b, -c)\) auf. Ist \((a, b, c)\) die \(\nu^{\text{te}}\) Form der Kette, so ist allemal \((-a, b, -c)\) die \((\nu+11)^{\text{te}}\) Form. Insbesondere wird die Form \((1, 0, -13)\) durch die Substitution:
\[S^{4}\cdot T\cdot S^{2}\cdot T\cdot S^{-1}\cdot T\cdot S\cdot T\cdot S^{-3}=\begin{pmatrix} 18, & -65 \\ 5, & -18 \end{pmatrix}\tag{14}\]
in \((-1, 0, 13)\) transformiert. Sie ist elliptisch von der Periode 2 und entspricht der Grundeinheit des Ringes \(\left(18+5\sqrt{13}\right)\) \emph{mit der Norm} \(-1\); diese Einheit ist die dritte Potenz der \Go{or-f-FR3-233}{S. 233} angegebenen Körper-Grundeinheit \(\frac{3+\sqrt{13}}{2}\), die hier gleichfalls die Norm \(-1\) hat.

Allgemein gilt folgender Satz: \emph{Existiert bei der Ringdiskriminante\Fn{Die Stammdiskriminanten (Diskriminanten der ersten Ringe) eingeschlossen.} \(D\) eine Einheit negativer Norm, so ist in der Hauptklasse \(\mathfrak{F}\) der Diskriminante \(D\) oder \(4D\) mit jeder Form \((a, b, c)\) auch die Form \((-a, -b, -c)\) enthalten.} Die fragliche Einheit \(\frac{u+v\sqrt{D}}{2}\) liefert eine Lösung der Gleichung:
\[u^{2}-Dv^{2}=-4\tag{15}\]
in positiven ganzen Zahlen \(u\), \(v\). Wir denken insbesondere die Lösung in kleinsten positiven ganzen Zahlen \(u\), \(v\) herausgegriffen. Ist \(D\equiv 0 \pmod{4}\), so ist \(u\) gerade, und man hat in:
\[\begin{pmatrix} \frac{u}{2}, & -\frac{D}{4}v \\[7pt] v, & -\frac{u}{2} \end{pmatrix}\]
eine elliptische Substitution der Gruppe \(\mathfrak{G}\), die die Hauptform \(\left(1, 0, -\frac{D}{4}\right)\) der Diskriminante \(D\) in \(\left(-1, 0, \frac{D}{4}\right)\) überführt. Ist \(D\equiv 1 \pmod{4}\), so können erstens \(u\) und \(v\) gerade sein. Dann hat man in:
\[\begin{pmatrix} \frac{u}{2}, & -D\frac{v}{2} \\[7pt] \frac{v}{2}, & -\frac{u}{2} \end{pmatrix}\] \NFolio{FR3}{275}eine Substitution der Periode 2 aus \(\mathfrak{G}\), die die Hauptform der Diskriminante \(4D\), nämlich \((1, 0, -D)\), in \((-1, 0, D)\) transformiert. Sind hingegen \(u\) und \(v\) ungerade, was \(D\equiv 5 \pmod{8}\) zur Voraussetzung hat, so bilde man zunächst die dritte Potenz der ausgewählten Einheit:
\[\begin{gathered} \left(\frac{u+v\sqrt{D}}{2}\right)^{3}=u'+v'\sqrt{D}, \\ 8u'=u(u^{2}+3Dv^{2}),\quad 8v'=v(3u^{2}+Dv^{2}) \end{gathered}\]
und hat in \(u'\), \(v'\) das Paar kleinster positiver ganzer Zahlen, die die Gleichung:
\[u'^{2}-Dv'^{2}=-1\]
befriedigen. Jetzt führt die in \(\mathfrak{G}\) enthaltene elliptische Substitution:
\[\begin{pmatrix} u', & -Dv' \\ v', & -u' \end{pmatrix}\]
die Hauptform \((1, 0, -D)\) der Diskriminante \(4D\) in \((-1, 0, D)\) über. Der letzte Fall liegt beim obigen Beispiel \(D=13\) vor.

\Head{\SecKey{2.3-s5}\HeadMark{2.3-h722}{§ 5. Ausführungen über ursprüngliche Ideale}§ 5. Ausführungen über ursprüngliche Ideale.}
Die größte rationale ganze positive Zahl \(d\), durch die alle Zahlen eines Stammideals \(\mathfrak{a}\) teilbar sind, heiße der „Divisor“ von \(\mathfrak{a}\). Das Ideal \(\mathfrak{a}\) heiße „ursprünglich“ oder „abgeleitet“, je nachdem \(d=1\) oder \(>1\) ist. Die Zahlen von \(\mathfrak{a}\) geben, durch \(d\) geteilt, ein Zahlensystem \(\mathfrak{a}^{(0)}\), an dem man sofort die Eigenschaften eines Ideals feststellt. Dabei gilt offenbar die Gleichung:
\[\EqKey{or-eq-723-1}\mathfrak{a}=[d]\cdot\mathfrak{a}^{(0)},\tag{1}\]
und man hat in \(\mathfrak{a}^{(0)}\) ein ursprüngliches Ideal. Ist \(\mathfrak{a}\) zu \(n\) teilerfremd, so ist auch \([d]\) und damit \(d\) teilerfremd gegen \(n\). In diesem Falle sind zufolge \Go{or-eq-723-1}{(1)} die Ideale \(\mathfrak{a}\) und \(\mathfrak{a}^{(0)}\) „äquivalent im Ringe \(\mathfrak{O}_n\)“, da \(d\) als rationale gegen \(n\) teilerfremde Zahl dem Strahle \(\mathfrak{\longs}^{(n)}\) angehört. Die zu \(\mathfrak{a}\) und \(\mathfrak{a}^{(0)}\) gehörigen Ringideale \(\mathfrak{a}_n\) und \(\mathfrak{a}_n^{(0)}\) sind somit schlechthin äquivalent. Hieraus geht hervor, \emph{daß man in jeder Ringklasse ein Ideal auswählen kann, dessen zugehöriges Stammideal ursprünglich ist.}

Nach \Go{or-f-FR3-26}{S. 26} ist in einem Ideal \(\mathfrak{a}\) die rationale ganze positive Zahl \(N(\mathfrak{a})\) enthalten. Insbesondere besteht für die ursprünglichen Ideale der Satz: \emph{Ist das Ideal \(\mathfrak{a}\) ursprünglich, so ist \(N(\mathfrak{a})\) als kleinste rationale positive Zahl in \(\mathfrak{a}\) enthalten.} Bezeichnen wir nämlich einstweilen die kleinste rationale positive Zahl von \(\mathfrak{a}\) durch \(a\), so sind alle in \(\mathfrak{a}\) auftretenden rationalen (ganzen) Zahlen einfach die Vielfachen von \(a\). Insbesondere ist also auch \(N(\mathfrak{a})\) ein Vielfaches von \(a\), so daß wir \(N(\mathfrak{a})=a\cdot a'\) zu setzen haben, wo auch \(a'\) eine rationale ganze positive Zahl ist. Nach \Go{or-eq-468-1}{(1)} \Go{or-f-FR3-171}{S. 171} folgt:
\[\EqKey{or-eq-724-2}\mathfrak{a}\cdot\overline{\mathfrak{a}}=[N(\mathfrak{a})]=[a]\cdot[a'].\tag{2}\]
Da nun \(a\) in \(\mathfrak{a}\) auftritt, so ist \(\mathfrak{a}\) ein Teiler von \([a]\), so daß wir \([a]=\mathfrak{a}\cdot\mathfrak{b}\) und, da \([a]\) sich selbst konjugiert ist, auch \([a]=\overline{\mathfrak{a}}\cdot\overline{\mathfrak{b}}\) setzen können. Hieraus und aus \Go{or-eq-724-2}{(2)} folgt:
\[\mathfrak{a}=[a']\cdot\overline{\mathfrak{b}}.\] \NFolio{FR3}{276}Die rationale ganze positive Zahl \(a'\) geht also im Divisor \(d=1\) des „ursprünglichen“ Ideals \(\mathfrak{a}\) auf, so daß \(a'=1\) folgt. Damit ergibt sich aus \Go{or-eq-724-2}{(2)} die Behauptung \(a=N(\mathfrak{a})\).

Hieran schließt sich der folgende Satz: \emph{Ist \(\mathfrak{a}\) ein ursprüngliches Ideal, so ist jede ganze Körperzahl} \(\mkern-8mu\mon{\mathfrak{a}}\) \emph{mit einer rationalen ganzen Zahl kongruent.} Die \(N(\mathfrak{a})\) rationalen ganzen Zahlen 0, 1, 2, \(\cdots\), \(N(\mathfrak{a})-1\) sind nämlich zufolge des letzten Satzes \(\mkern-8mu\mon{\mathfrak{a}}\) durchweg inkongruent, können also als Repräsentanten aller \(N(\mathfrak{a})\) \(\mkern-8mu\mon{\mathfrak{a}}\) inkongruenten Klassen ganzer Körperzahlen gewählt werden.

Es sei jetzt \(\mathfrak{a}_n\) ein Ringideal, dessen Stammideal ursprünglich ist. Nach \Go{or-eq-651-3}{(3)} \Go{or-f-FR3-250}{S. 250} haben wir eine Ringbasis in den beiden Zahlen 1, \(\theta\), wo \(\theta\) die Bedeutung:
\[\theta=\frac{1+i\sqrt{|D|}}{2}\text{ oder }\theta=\frac{i\sqrt{|D|}}{2}\tag{3}\]
hat, je nachdem die Ringdiskriminante \(D\equiv 1\) oder \(\equiv 0 \pmod{4}\) ist. Die ganze Körperzahl \(\theta\) gehöre \(\mkern-8mu\mon{\mathfrak{a}}\) in die durch \(m\) repräsentierte Klasse, wo \(m\) eine bestimmte Zahl aus der Reihe 0, 1, 2, \(\cdots\), \(N(\mathfrak{a})-1\) ist. Setzt man \(b=2m-1\) oder \(=2m\), je nachdem \(D\equiv 1\) oder \(\equiv 0 \pmod{4}\) gilt, so ist \(b\equiv D \pmod{2}\). Wir haben dann die Kongruenz:
\[\EqKey{or-eq-726-4}\theta-m=\frac{-b+i\sqrt{|D|}}{2}\equiv 0 \pmod{\mathfrak{a}},\tag{4}\]
so daß die Zahl \(\frac{-b+i\sqrt{|D|}}{2}\) in \(\mathfrak{a}\) auftritt. Statt 1, \(\theta\) kann man auch 1, \(\theta-m\) als Ringbasis benutzen, so daß wir die gesamten Ringzahlen in der Gestalt:
\[\EqKey{or-eq-726-5}e_0+e_1\frac{-b+i\sqrt{|D|}}{2}\tag{5}\]
gewinnen, wo \(e_0\), \(e_1\) alle Paare rationaler ganzer Zahlen durchlaufen.

Nun ist das Ringideal \(\mathfrak{a}_n\) der Durchschnitt \(\mathfrak{D}(\mathfrak{a}, \mathfrak{e}_n)\). Soll aber die Ringzahl \Go{or-eq-726-5}{(5)} in \(\mathfrak{a}_n\) auftreten, also \(\equiv 0 \pmod{\mathfrak{a}}\) sein, so ist wegen \Go{or-eq-726-4}{(4)} hierfür hinreichend und notwendig, daß \(e_0\equiv 0 \pmod{\mathfrak{a}}\), also \(e_0\) ein Vielfaches \(e_2a\) der Zahl \(a=N(\mathfrak{a})\) ist. Wir erhalten also gerade genau alle Zahlen von \(\mathfrak{a}_n\) in der Gestalt:
\[\EqKey{or-eq-727-6}e_1\frac{-b+i\sqrt{|D|}}{2}+e_2a,\quad a=N(\mathfrak{a})\tag{6}\]
mit irgendwelchen rationalen ganzen \(e_1\), \(e_2\), \emph{so daß wir in:}
\[\EqKey{or-eq-727-7}\omega_1=\frac{-b+i\sqrt{|D|}}{2},\quad \omega_2=a\tag{7}\]
\emph{eine Basis des Ringideals \(\mathfrak{a}_n\) erhalten.} Da übrigens mit \(\omega_1\) auch \(N(\omega_1)\) in \(\mathfrak{a}\) enthalten ist, so stellt diese Norm ein Vielfaches von \(a\) dar; wir finden:
\[\EqKey{or-eq-727-8}N(\omega_1)=N\left(\frac{-b+i\sqrt{|D|}}{2}\right)=\frac{b^{2}-D}{4}=ac,\tag{8}\]
wo \(c\) eine rationale ganze und offenbar positive Zahl ist.

\NFolio{FR3}{277}\Head{\SecKey{2.3-s6}\HeadMark{2.3-h728}{§ 6. Beziehung zwischen den Ringidealen und den quadratischen Formen für D<0}§ 6. Beziehung zwischen den Ringidealen und den quadratischen Formen für \(D<0\).}
Es sei zunächst \(\mathfrak{a}_n\) ein beliebiges Ringideal im \(n^{\text{ten}}\) Ringe \(\mathfrak{O}_n\) des quadratischen Körpers \(\mathfrak{K}\) der \emph{negativen} Grundzahl \(\mathbf{D}\) (den Fall \(n=1\) nicht ausgeschlossen), und \(\mathfrak{a}\) sei das zugehörige Stammideal. Eine positive Basis für \(\mathfrak{a}_n\) liege in \(\omega_1\), \(\omega_2\) vor, so daß der gesamte Zahlenvorrat von \(\mathfrak{a}_n\) in der Gestalt \((e_1\omega_1+e_2\omega_2)\) gewonnen wird, wo \(e_1\), \(e_2\) alle möglichen Paare rationaler ganzer Zahlen sind. Um die Unbestimmtheit von \(e_1\) und \(e_2\) zu kennzeichnen, schreiben wir \(e_2=x\), \(e_1=-y\), \emph{so daß alle Zahlen von \(\mathfrak{a}_n\) in der Linearform \((x\omega_2-y\omega_1)\) mit unbestimmten ganzen rationalen Zahlen \(x\), \(y\) enthalten sind.}

Sind \(\overline{\omega}_1\), \(\overline{\omega}_2\) die zu \(\omega_1\), \(\omega_2\) konjugierten Zahlen, so ist die Norm der unbestimmten Zahl \((x\omega_2-y\omega_1)\) von \(\mathfrak{a}_n\) durch:
\[\EqKey{or-eq-730-1}N(x\omega_2-y\omega_1)=\omega_2\overline{\omega}_2x^{2}-(\omega_1\overline{\omega}_2+\omega_2\overline{\omega}_1)xy+\omega_1\overline{\omega}_1y^{2}\tag{1}\]
gegeben. Die Koeffizienten der rechts stehenden in \(x\) und \(y\) quadratischen Form sind rationale ganze Zahlen, die dem Hauptideal [vgl. \Go{or-eq-468-1}{(1)} \Go{or-f-FR3-171}{S. 171}]:
\[\mathfrak{a}\cdot\overline{\mathfrak{a}}=[N(\mathfrak{a})]\tag{2}\]
angehören, also durch die rationale ganze Zahl \(N(\mathfrak{a})\) teilbar sind. Schreiben wir zur Abkürzung:
\[\EqKey{or-eq-730-3}\begin{gathered} \omega_2\overline{\omega}_2=a\cdot N(\mathfrak{a}),\quad -(\omega_1\overline{\omega}_2+\omega_2\overline{\omega}_1)=b\cdot N(\mathfrak{a}), \\ \omega_1\overline{\omega}_1=c\cdot N(\mathfrak{a}), \end{gathered}\tag{3}\]
so sind auch \(a\), \(b\), \(c\) rationale ganze Zahlen, und es sind insbesondere \(a\) und \(c\) positiv. Die Gleichung \Go{or-eq-730-1}{(1)} aber nimmt die Gestalt an:
\[\EqKey{or-eq-730-4}N(x\omega_2-y\omega_1)=N(\mathfrak{a})(ax^{2}+bxy+cy^{2}).\tag{4}\]

Die Ringdiskriminante \(n^{2}\cdot\mathbf{D}\) sei wie früher durch \(D\) bezeichnet, während die Diskriminante der in \Go{or-eq-730-4}{(4)} auftretenden quadratischen Form \((a, b, c)\) einstweilen \(D'=b^{2}-4ac\) heiße. In der Ringbasis:
\[1, n\beta=n\frac{\mathbf{D}+\sqrt{\mathbf{D}}}{2}\tag{5}\]
[unter \(\beta\) die in \Go{or-eq-611-6}{(6)} \Go{or-f-FR3-233}{S. 233} erklärte Zahl verstanden] mögen sich \(\omega_1\), \(\omega_2\) so darstellen:
\[\EqKey{or-eq-731-6}\omega_1=e_{11}+e_{12}n\beta,\quad \omega_2=e_{21}+e_{22}n\beta.\tag{6}\]
Die Gleichung:
\[(\omega_1\overline{\omega}_2+\omega_2\overline{\omega}_1)^{2}-4\omega_2\overline{\omega}_2\cdot\omega_1\overline{\omega}_1=(\omega_1\overline{\omega}_2-\omega_2\overline{\omega}_1)^{2}\]
ergibt dann für die Diskriminante \(D'\) der Form \((a, b, c)\):
\[\EqKey{or-eq-731-7}N(\mathfrak{a})^{2}D'=(\omega_1\overline{\omega}_2-\omega_2\overline{\omega}_1)^{2}=(e_{11}e_{22}-e_{12}e_{21})^{2}\cdot D,\tag{7}\]
so daß \((a, b, c)\) jedenfalls eine \emph{negative} Diskriminante \(D'\) hat.

Aus einer ersten positiven Basis \(\omega_1\), \(\omega_2\) von \(\mathfrak{a}_n\) gewinnt man alle übrigen in der Gestalt:
\[\omega_1'=\alpha\omega_1+\beta\omega_2,\quad \omega_2'=\gamma\omega_1+\delta\omega_2\tag{8}\]
durch Ausübung aller Substitutionen der homogenen Modulgruppe \(\mathfrak{G}\). Liefert die Basis \(\omega_1'\), \(\omega_2'\) entsprechend der Gleichung \Go{or-eq-730-4}{(4)} die Form \NFolio{FR3}{278}\((a', b', c')\), so führen die Gleichungen \Go{or-eq-730-3}{(3)} zu den Beziehungen \Go{or-eq-694-5}{(5)} \Go{or-f-FR3-264}{S. 264} zwischen \((a, b, c)\) und \((a', b', c')\). \emph{Den unendlich vielen positiven Basen des Ideals \(\mathfrak{a}_n\) sind die gesamten Formen der durch \((a, b, c)\) repräsentierbaren Formklasse \(\mathfrak{F}\) zugeordnet, so daß dem Ideal \(\mathfrak{a}_n\) die Formklasse \(\mathfrak{F}\) entspricht.} Zwei Basen \(\omega_1\), \(\omega_2\) und \(-\omega_1\), \(-\omega_2\) liefern natürlich immer die gleiche Form.

Es sei:
\[\mathfrak{a}_n'=\mu\cdot\mathfrak{a}_n=\frac{\alpha}{\beta}\cdot\mathfrak{a}_n\tag{9}\]
irgend ein mit \(\mathfrak{a}_n\) äquivalentes Ideal des \(n^{\text{ten}}\) Ringes, wo also jetzt \(\alpha\) und \(\beta\) gegen \(n\) teilerfremde Ringzahlen sind. Für die zugehörigen Stammideale gilt dann nach \Go{or-f-FR3-258}{S. 258} ff.:
\[\mathfrak{a}'=\mu.\mathfrak{a},\quad [\beta]\cdot\mathfrak{a}'=[\alpha]\cdot\mathfrak{a}.\]
Nach den Regeln \Go{or-eq-83-3}{(3)} \Go{or-f-FR3-25}{S. 25} und \Go{or-eq-90-10}{(10)} \Go{or-f-FR3-27}{S. 27} folgt:
\[N(\beta)N(\mathfrak{a}')=N(\alpha)N(\mathfrak{a}),\quad N(\mathfrak{a}')=N(\mu)\cdot N(\mathfrak{a}).\tag{10}\]
Eine Basis von \(\mathfrak{a}_n'\) haben wir in den Zahlen:
\[\omega_1'=\mu\omega_1,\quad \omega_2'=\mu\omega_2.\tag{11}\]
Für die dem Ideal \(\mathfrak{a}_n'\) zugehörige quadratische Form \((a', b', c')\) hat man entsprechend \Go{or-eq-730-3}{(3)}:
\[\begin{gathered} \omega_2'\cdot\overline{\omega}_2'=a'N(\mathfrak{a}'),\quad -(\omega_1'\overline{\omega}_2'+\omega_2'\overline{\omega}_1')=b'N(\mathfrak{a}'), \cdots, \\ \mu\overline{\mu}\cdot\omega_2\overline{\omega}_2=a'N(\mu)N(\mathfrak{a}),\quad -\mu\overline{\mu}(\omega_1\overline{\omega}_2+\omega_2\overline{\omega}_1)=b'N(\mu)N'\Sic{152}(\mathfrak{a}), \cdots, \end{gathered}\]
so daß der Vergleich mit \Go{or-eq-730-3}{(3)} wegen \(N(\mu)=\mu\overline{\mu}>0\) zu \(a'=a\), \(b'=b\), \(c'=c\) führt: \emph{Zwei äquivalente Ideal\Sic{153} \(\mathfrak{a}_n\) und \(\mathfrak{a}_n'\) ergeben die gleiche Formklasse, so daß die letztere der Idealklasse \(\mathbf{K}\) zugeordnet erscheint.}

Um die Diskriminante \(D'\) der Formklasse \(\mathfrak{F}\) zu bestimmen, dürfen wir der Idealklasse \(\mathbf{K}\) ein beliebiges Ideal \(\mathfrak{a}_n\) entnehmen. Wir wählen ein solches, dessen Stammideal \(\mathfrak{a}\) „ursprünglich“ ist. Für \(\mathfrak{a}_n\) haben wir nach \Go{or-eq-727-7}{(7)} \Go{or-2.3-s5}{§ 5} eine Basis:
\[\EqKey{or-eq-734-12}\omega_1=\frac{-b+i\sqrt{|D|}}{2},\quad \omega_2=a,\tag{12}\]
wo \(a\) und \(b\) zunächst in neuer Bedeutung gebraucht sind. Nach \Go{or-eq-727-6}{(6)} \Go{or-2.3-s5}{§ 5} gilt nämlich \(a=N(\mathfrak{a})\), und \(b\) ist die in \Go{or-2.3-s5}{§ 5} so bezeichnete zuerst in \Go{or-eq-726-4}{(4)} auftretende Zahl. Die Gleichungen \Go{or-eq-730-3}{(3)} liefern mit Hilfe von \Go{or-eq-727-8}{(8)} \Go{or-2.3-s5}{§ 5} unmittelbar:
\[\begin{gathered} \omega_2\overline{\omega}_2=a\cdot a=aN(\mathfrak{a}),\quad -(\omega_1\overline{\omega}_2+\omega_2\overline{\omega}_1)=a\cdot b=bN(\mathfrak{a}), \\ \omega_1\overline{\omega}_1=a\cdot c=cN(\mathfrak{a}), \end{gathered}\]
\emph{so daß die zur Basis} \Go{or-eq-734-12}{(12)} \emph{gehörende Form einfach \((a, b, c)\) ist und die Ringdiskriminante \(D\) zur Diskriminante hat.}

Endlich erkennt man leicht, daß die eben gewonnene Form \((a, b, c)\) „ursprünglich“ ist, also den „Teiler“ \(t=1\) hat. Sollte nämlich eine ungerade Primzahl \(p\) zugleich in \(a\), \(b\) und \(c\) aufgehen, so wäre \(p^{2}\) Teiler von:
\[\EqKey{or-eq-735-13}b^{2}-4ac=D=n^{2}.\mathbf{D}\tag{13}\] \NFolio{FR3}{279}und also \(p\) Teiler von \(n\), da \(\mathbf{D}\) durch kein Quadrat einer ungeraden Primzahl \(p\) teilbar ist. Es hätten somit \(a\) und \(n\) den gemeinsamen Faktor \(p\). Dies ist unmöglich, da \(\mathfrak{a}\), mithin \(\overline{\mathfrak{a}}\) und also auch \(\mathfrak{a}\cdot\overline{\mathfrak{a}}=[a]\) teilerfremd gegen \(n\) sind. Sollten aber \(a\), \(b\), \(c\) zugleich gerade sein, so ist \(n\) (als teilerfremd gegen \(a\)) notwendig ungerade, und also gilt \(n^{2}\equiv 1 \pmod{8}\). Da \(\mathbf{D}\) nach \Go{or-f-FR3-233}{S. 233} \(\mkern-8mu\mon{16}\) entweder mit 8 oder 12 kongruent ist, so gilt bzw. auch:
\[D\equiv 8\text{ oder }\equiv 12 \pmod{16}.\]
Dies steht im Widerspruch zu der aus \Go{or-eq-735-13}{(13)} für gerade \(a\), \(b\), \(c\) folgenden Kongruenz:
\[D=b^{2}-4ac\equiv b^{2} \pmod{16};\]
denn das Quadrat einer geraden Zahl ist \(\mkern-8mu\mon{16}\) nur mit 0 oder 4 kongruent. Es ist also tatsächlich \(t=1\).

Die bisherigen Ergebnisse fassen wir in den folgenden Satz zusammen: \emph{Jeder Idealklasse \(\mathbf{K}\) im \(n^{\text{ten}}\) Ringe \(\mathfrak{O}_n\) des quadratischen Körpers \(\mathfrak{K}\) der negativen Grundzahl \(\mathbf{D}\) entspricht eindeutig eine Klasse \(\mathfrak{F}\) ursprünglicher positiver quadratischer Formen, deren negative Diskriminante \(D=n^{2}\mathbf{D}\) ist, und zwar werden die gesamten Formen der Klasse aus einem beliebigen Ideal \(\mathfrak{a}_n\) von \(\mathbf{K}\) auf Grund der Gleichung:}
\[ax^{2}+bxy+cy^{2}=\frac{N(x\omega_2-y\omega_1)}{N(\mathfrak{e}\cdot\mathfrak{a}_n)}\tag{14}\]
\emph{gewonnen, wo \(x\), \(y\) unbestimmte Größen sind und für \(\omega_1\), \(\omega_2\) alle positiven Basen von \(\mathfrak{a}_n\) einzusetzen sind.} Aus \Go{or-eq-731-7}{(7)} folgt wegen \(D'=D\) noch die Tatsache, daß die Norm des Stammideals \(\mathfrak{a}\) gleich dem Absolutwerte der Determinante der vier Koeffizienten \(e\) in \Go{or-eq-731-6}{(6)} ist.

Der Umkehrung des gewonnenen Ergebnisses schicken wir folgenden Satz voraus: \emph{In jeder Klasse \(\mathfrak{F}\) ursprünglicher Formen ist eine Form \((a', b', c')\Sic{154}\) mit einem gegen \(n\) teilerfremden \(a\) nachweisbar.} Man gehe nämlich von einer beliebigen Form \((a', b', c')\) der Klasse aus und verstehe unter \(p_1\), \(p_2\), \(\cdots\), \(p_{\nu}\) die verschiedenen in \(n\) aufgehenden Primzahlen. Zwei gegeneinander teilerfremde rationale ganze Zahlen \(\alpha\), \(\gamma\) sollen dann erklärt werden durch:
\[\alpha=p_1^{\lambda_1}\cdot p_2^{\lambda_2}\cdots p_{\nu}^{\lambda_{\nu}},\quad \gamma=p_1^{\mu_1}\cdot p_2^{\mu_2}\cdots p_{\nu}^{\mu_{\nu}}\]
mit folgender Bedeutung der Exponenten:
\[\left.\begin{aligned} &\lambda_k=0,\quad \mu_k=1\text{ für }a'\not\equiv 0 \\ &\lambda_k=1,\quad \mu_k=0\text{ für }a'\equiv 0,\quad c'\not\equiv 0 \\ &\lambda_k=0,\quad \mu_k=0\text{ für }a'\equiv 0,\quad c'\equiv 0 \end{aligned}\right\} \pmod{p_k},\quad k=1, 2, \cdots, \nu.\]
Da \(\alpha\) und \(\gamma\) teilerfremd sind, kann man zwei weitere rationale ganze Zahlen \(\beta\) und \(\delta\) angeben, die die Gleichung \(\alpha\delta-\beta\gamma=1\) befriedigen und damit eine Substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) der Gruppe \(\mathfrak{G}\) liefern Diese Substitution vermittele die Äquivalenz von \((a', b', c')\) und \((a, b, c)\), so daß nach \Go{or-eq-694-4}{(4)} \Go{or-f-FR3-264}{S. 264} insbesondere:
\[a=\alpha^{2}a'+\alpha\gamma b'+\gamma^{2}c'\] \NFolio{FR3}{280}gilt. Man stellt, was zu beweisen war, sofort fest, daß \(a\) in keinem der unterschiedenen Fälle durch einen Primfaktor \(p_k\) von \(n\) teilbar ist. Im dritten Falle (\(a'\) und \(c'\) durch \(p_k\) teilbar) wolle man nur beachten, daß dann der mittlere Koeffizient \(b'\) der „ursprünglichen“ Form \((a', b', c')\) eben nicht durch \(p_k\) teilbar ist.

Um die Umkehrbarkeit des über die Klassen \(\mathbf{K}\) und \(\mathfrak{F}\) ausgesprochenen Satzes zu zeigen, ist zu beweisen, daß erstens \emph{jede} Klasse \(\mathfrak{F}\) ursprünglicher Formen der Diskriminante \(D\) von einer geeigneten Idealklasse geliefert wird, und zweitens, daß \(\mathfrak{F}\) auch nur von \emph{einer} Idealklasse \(\mathbf{K}\) aus erhalten wird. Der beliebig vorgelegten Klasse \(\mathfrak{F}\) ursprünglicher Formen der Diskriminante \(D\) entnehmen wir eine Form \((a, b, c)\) mit einem gegen \(n\) teilerfremden ersten Koeffizienten \(a\) und bilden das Paar der Ringzahlen:
\[\EqKey{or-eq-738-15}\omega_1=\frac{-b+i\sqrt{|D|}}{2},\quad \omega_2=a,\tag{15}\]
aus denen wir mit beliebigen ganzen rationalen \(e\) das Zahlensystem:
\[\EqKey{or-eq-738-16}e_1\frac{-b+i\sqrt{|D|}}{2}+e_2a=e_1\omega_1+e_2\omega_2\tag{16}\]
herstellen. Diese Ringzahlen \Go{or-eq-738-16}{(16)} bilden in ihrer Gesamtheit ein Ringideal \(\mathfrak{a}_n\). Da man 1, \(\omega_1\) als Ringbasis benutzen kann, so reicht es zum Nachweise der Eigenschaft I, \Go{or-f-FR3-250}{S. 250} wegen \(\omega_2=a\) hin, zu zeigen, daß \(\omega_1^{2}\) eine Zahl des Systems \Go{or-eq-738-16}{(16)} ist. Man hat aber in der Tat:
\[\omega_1^{2}=-ac-b\frac{-b+i\sqrt{|D|}}{2}=-b\omega_1-c\omega_2.\]
Zum Beweise der Eigenschaft II, \Go{or-f-FR3-250}{S. 250} haben wir die Darstellbarkeit jeder Ringzahl als Summe einer Zahl \Go{or-eq-738-16}{(16)} und einer durch \(n\) teilbaren ganzen Körperzahl zu zeigen. Es genügt, dies für die Basiszahlen 1, \(\omega_1\) nachzuweisen, und da es für \(\omega_1\) selbstverständlich ist, so haben wir nur die Möglichkeit der Gleichung:
\[1=e_1\omega_1+e_2\omega_2+n\gamma\]
mit ganzer Körperzahl \(\gamma\) zu zeigen. Man nehme \(e_1=0\), \(e_2\equiv a^{-1} \pmod{n}\) und findet ein zugehöriges rationales ganzes \(\gamma\). Für die Basis \Go{or-eq-738-15}{(15)} des Ideals \Go{or-eq-738-16}{(16)} findet man nun nach \Go{or-eq-730-3}{(3)}:
\[\omega_2\overline{\omega}_2=a^{2},\quad -(\omega_1\overline{\omega}_2+\omega_2\overline{\omega}_1)=ab,\quad \omega_1\overline{\omega}_1=ac,\]
und da die zugehörige quadratische Form ursprünglich sein muß, so ist sie in der Tat \((a, b, c)\), womit der Nachweis der ersten Behauptung geleistet ist.

Endlich ist noch zu zeigen, daß die Formklasse \(\mathfrak{F}\) auch nur von \emph{einer} Idealklasse geliefert wird. Wir behalten die zuletzt benutzte Form \((a, b, c)\) von \(\mathfrak{F}\) bei und nehmen an, daß sie von der Basis \(\omega_1'\), \(\omega_2'\) irgend eines Ringideals \(\mathfrak{a}_n'\) auf Grund des Ansatzes \Go{or-eq-730-3}{(3)} geliefert werde. Da der positive Basisquotient durch die Form eindeutig bestimmt ist, haben wir den Ansatz:
\[\frac{\omega_1'}{\omega_2'}=\frac{-b+i\sqrt{|D|}}{2a}=\frac{\omega_1}{\omega_2},\] \NFolio{FR3}{281}wobei \(\omega_1\), \(\omega_2\) die Bedeutung \Go{or-eq-738-15}{(15)} haben sollen. Wir finden also \(\omega_1'=\mu\omega_1\), \(\omega_2'=\mu\omega_2\) mit einem Proportionalitätsfaktor \(\mu\), für den die Darstellung:
\[\mu=\frac{\omega_1'}{\omega_1}=\frac{\omega_2'}{\omega_2}=\frac{\omega_2'}{a}\tag{17}\]
folgt. Hier ist \(a\) eine gegen \(n\) teilerfremde Ringzahl, und auch \(\omega_2'\) ist eine Ringzahl. Wir fragen, ob \([\omega_2']\) und \([n]\) einen Primidealfaktor \(\mathfrak{p}\) gemein haben können. Da:
\[[a]\cdot[\omega_1']=[\omega_2']\cdot[\omega_1]\]
gilt und \(a\) teilerfremd gegen \(n\) ist, so müßte \(\mathfrak{p}\) in \([\omega_1']\) aufgehen. Mit \(\omega_1'\) und \(\omega_2'\) würde dann auch jede Zahl von \(\mathfrak{a}'=\mathfrak{e}\cdot\mathfrak{a}_n'\) durch \(\mathfrak{p}\) teilbar sein, also wäre das zum Ringideal \(\mathfrak{a}_n'\) gehörende Stammideal \(\mathfrak{a}'\) nicht teilerfremd gegen \(n\). Da indessen \(\mathfrak{a}'\) teilerfremd gegen \(n\) ist, so gilt dasselbe von \(\omega_2'\), und also ist \(\mu\) eine Zahl des Strahles \(\mathfrak{\longs}^{(n)}\). Dann aber folgt aus \(\mathfrak{a}_n'=\mu\cdot\mathfrak{a}_n\) die Äquivalenz \(\mathfrak{a}_n'\sim\mathfrak{a}_n\), also unsere Behauptung.

Hiermit steht folgender Satz fest: \emph{Die gesamten Idealklassen \(\mathbf{K}\) im \(n^{\text{ten}}\) Ringe des quadratischen Körpers der negativen Grundzahl \(\mathbf{D}\) und die gesamten Klassen \(\mathfrak{F}\) ursprünglicher positiver quadratischer Formen der Ringdiskriminante \(D=n^{2}\mathbf{D}\) sind umkehrbar eindeutig einander zugeordnet, so daß insbesondere die Zahl dieser Formklassen die in} \Go{or-eq-680-5}{(5)} \Go{or-f-FR3-260}{S. 260} \emph{berechnete Anzahl \(h(D)\) ist.} Hierbei ist, wie wiederholt sein mag, der Fall \(n=1\) eingeschlossen. Benutzen wir für die Hauptklasse \(\mathbf{K}\) das Einheitsideal \(\mathfrak{e}_n\) mit der Basis:
\[\frac{-1+\sqrt{D}}{2}, 1\text{ bzw. }\frac{\sqrt{D}}{2}, 1,\]
so liefert diese Basis nach \Go{or-eq-730-3}{(3)} die Form \(\left(1, 1, \frac{1-D}{4}\right)\) bzw. \(\left(1, 0, \frac{-D}{4}\right)\) und damit nach \Go{or-eq-707-5}{(5)} \Go{or-f-FR3-268}{S. 268} die „Hauptform“. Es schließt sich der Satz an: \emph{Der Hauptklasse \(\mathbf{K}_0\) der Ringideale entspricht die Hauptklasse \(\mathfrak{F}_0\) der Formen.}

\Head{\SecKey{2.3-s7}\HeadMark{2.3-h741}{§ 7. Komposition der quadratischen Formen bei D<0}§ 7. Komposition der quadratischen Formen bei \(D<0\).}
Die Entwicklungen am Schlusse des vorigen Kapitels gipfelten in der Gewinnung der „Kompositionsgruppe“ \(\mathfrak{G}_{h(D)}\) der Ringidealklassen im \(n^{\text{ten}}\) Ringe eines quadratischen Körpers \(\mathfrak{K}\) (vgl. \Go{or-f-FR3-261}{S. 261}). Indem wir \(\mathfrak{K}\) auch weiter als imaginär voraussetzen, wollen wir darlegen, welche Operation der Komposition der Idealklassen und damit der Multiplikation der Ideale bei unseren Formklassen \(\mathfrak{F}\) und Formen \((a, b, c)\) entspricht. Wir gelangen zur Lehre von der „Komposition der quadratischen Formen“, die von \Sp{Gauß} in Art. 234 der „Disquisitiones arithmeticae“ begründet wurde und von \Sp{Dirichlet} wesentlich vereinfacht worden ist\Fn{Vgl. das Supplement X der „Vorlesungen über Zahlentheorie“ von \Sp{Dirichlet-Dedekind} (3. oder 4. Aufl.).}.

Um die Komposition zweier Formen \((a, b, c)\), \((a', b', c')\) der Diskriminante \(D\) zu vollziehen, sind zwei ihnen entsprechende Ringideale \(\mathfrak{a}_n\) \NFolio{FR3}{282}und \(\mathfrak{a}_n'\) auszuwählen und für diese Ideale zwei Basen \(\omega_1\), \(\omega_2\) und \(\omega_1'\), \(\omega_2'\) zugrunde zu legen. Die Zahlen dieser Ideale sind dann durch \((x\omega_2-y\omega_1)\) bzw. \((x'\omega_2'-y'\omega_1')\) mit unbestimmten ganzen rationalen Zahlen \(x\), \(y\), \(x'\), \(y'\) gegeben. Das Produkt zweier solchen Zahlen von \(\mathfrak{a}_n\) und \(\mathfrak{a}_n'\) ist dann immer eine Zahl des Produktes \(\mathfrak{a}_n''=\mathfrak{a}_n\cdot\mathfrak{a}_n'\) jener beiden Ideale. Legt man also für \(\mathfrak{a}_n''\) eine Basis \(\omega_1''\), \(\omega_2''\) zugrunde, so gibt es für irgend vier ganze \(x\), \(y\), \(x'\), \(y'\) stets zwei bestimmte ganze Zahlen \(x''\), \(y''\), die die Gleichung:
\[\EqKey{or-eq-743-1}(x\omega_2-y\omega_1)(x'\omega_2'-y'\omega_1')=x''\omega_2''-y''\omega_1''\tag{1}\]
befriedigen.

Um aus \Go{or-eq-743-1}{(1)} die Grundgleichungen der Formenkomposition zu entwickeln, folgern wir zunächst für die konjugierten Zahlen \(\overline{\omega}_1\), \(\overline{\omega}_2\), \(\cdots\)
\[\EqKey{or-eq-744-2}(x\overline{\omega}_2-y\overline{\omega}_1)(x'\overline{\omega}_2'-y'\overline{\omega}_1')=x''\overline{\omega}_2''-y''\overline{\omega}_1''.\tag{2}\]
Das zu \(\mathfrak{a}_n''=\mathfrak{a}_n\cdot\mathfrak{a}_n'\) gehörende Stammideal \(\mathfrak{a}''\) ist das Produkt \(\mathfrak{a}\cdot\mathfrak{a}'\) der Stammideale \(\mathfrak{a}\) und \(\mathfrak{a}'\), die zu \(\mathfrak{a}_n\) und \(\mathfrak{a}_n'\) gehören (vgl. \Go{or-f-FR3-258}{S. 258}). Somit gilt die Gleichung:
\[\EqKey{or-eq-744-3}N(\mathfrak{a})\cdot N(\mathfrak{a}')=N(\mathfrak{a}'').\tag{3}\]
Nennen wir die der Basis \(\omega_1''\), \(\omega_2''\) zugehörige quadratische Form \((a'', b'', c'')\), so folgt durch Multiplikation der Gleichungen \Go{or-eq-743-1}{(1)} und \Go{or-eq-744-2}{(2)} mit Benutzung von \Go{or-eq-744-3}{(3)} auf Grund der Regel \Go{or-eq-730-4}{(4)} \Go{or-f-FR3-277}{S. 277}:
\[\EqKey{or-eq-744-4}(ax^{2}+bxy+cy^{2})(a'x'^{2}+b'x'y'+c'y'^{2})=a''x''^{2}+b''x''y''+c''y''^{2}.\tag{4}\]
Fassen wir \Go{or-eq-743-1}{(1)} und \Go{or-eq-744-2}{(2)} als lineare Gleichungen für \(x''\), \(y''\) auf, so ist die Determinante von 0 verschieden\Fn{Die Diskriminante der Basis \(\omega_1''\), \(\omega_2''\) verschwindet nicht.}. Die Auflösung nach \(x''\), \(y''\) ergibt:
\[\EqKey{or-eq-744-5}\left\{\begin{aligned} x''&=\alpha_1xx'+\alpha_2xy'+\alpha_3x'y+\alpha_4yy', \\ y''&=\beta_1xx'+\beta_2xy'+\beta_3x'y+\beta_4yy' \end{aligned}\right.\tag{5}\]
mit rationalen ganzen Koeffizienten \(\alpha\), \(\beta\)\Fn{Multipliziert man das Produkt in \Go{or-eq-743-1}{(1)} links aus und stellt die vier Produkte \(\omega_2\omega_2'\), \(\omega_2\omega_1'\), \(\omega_1\omega_2'\), \(\omega_1\omega_1'\) als Zahlen von \(\mathfrak{a}_n\cdot\mathfrak{a}_n'\) in der Basis \(\omega_1''\), \(\omega_2''\) dar, so gelangt man durch Vergleich mit der rechten Seite von \Go{or-eq-743-1}{(1)} direkt zu den Gleichungen \Go{or-eq-744-5}{(5)} und erkennt damit die \(\alpha\), \(\beta\) in \Go{or-eq-744-5}{(5)} als ganz.}. Man sagt nun, die Form \((a'', b'', c'')\) entstehe durch „Komposition“ der beiden Formen \((a, b, c)\) und \((a', b', c')\). Gemäß \Go{or-eq-744-4}{(4)} hat man den Satz: \emph{Die „komponierte Form“ \((a'', b'', c'')\) geht durch die „bilineare“ (d. h. in jedem der beiden Variablenpaare \(x\), \(y\) und \(x'\), \(y'\) lineare) Substitution} \Go{or-eq-744-5}{(5)} \emph{in das Produkt der beiden „komponierenden Formen“ \((a, b, c)\) und \((a', b', c')\) über.}

Wie bei den Idealklassen bezeichnen wir die Klasse \(\mathfrak{F}''\) der komponierten Form \((a'', b'', c'')\) symbolisch durch das Produkt \(\mathfrak{F}\cdot\mathfrak{F}'\) der beiden Klassen \(\mathfrak{F}\) und \(\mathfrak{F}'\) von \((a, b, c)\) und \((a', b', c')\). Die Bestimmung der Klasse \(\mathfrak{F}''\) für zwei gegebene Klassen \(\mathfrak{F}\) und \(\mathfrak{F}'\) wird nun nach \Sp{Dirichlet} in folgender Art besonders leicht durchführbar: Wir wählen zunächst aus \(\mathfrak{F}\) und \(\mathfrak{F}'\) zwei Formen \((a, b_1, c_1)\) und \((a', b_1', c_1')\), in denen \(a\) \NFolio{FR3}{283}teilerfremd gegen \(n\) und \(a'\) teilerfremd gegen \(a\cdot n\) ist (Satz von \Go{or-f-FR3-279}{S. 279}). Wir gehen dann vermöge zweier Substitutionen \(\begin{pmatrix} 1, & \beta \\ 0, & 1 \end{pmatrix}\) und \(\begin{pmatrix} 1, & \beta' \\ 0, & 1 \end{pmatrix}\) zu den äquivalenten Formen:
\[(a, b_1-2\beta a, c_1-\beta b_1+\beta^{2}a),\quad (a', b_1'-2\beta'a', c_1'-\beta'b_1'+\beta'^{2}a').\]
Man kann nun die ganzen Zahlen \(\beta\) und \(\beta'\) so bestimmen, daß:
\[\EqKey{or-eq-745-6}\beta a-\beta'a'=\frac{b_1-b_1'}{2},\quad b_1-2\beta a=b_1'-2\beta'a'\tag{6}\]
gilt. Es ist nämlich wegen der gleichen Diskriminante der Klassen \(\mathfrak{F}\) und \(\mathfrak{F}'\) notwendig \(b_1'\equiv b_1 \pmod{2}\), so daß in der ersten Gleichung \Go{or-eq-745-6}{(6)} rechts eine ganze Zahl steht; und zweitens sind \(a\) und \(a'\) teilerfremd, so daß die erste Gleichung \Go{or-eq-745-6}{(6)} in ganzen Zahlen \(\beta\), \(\beta'\) lösbar ist. Die beiden neuen Formen unserer Klassen \(\mathfrak{F}\), \(\mathfrak{F}'\) haben jetzt gleichen mittleren Koeffizienten \(b\), so daß wir sie in der Gestalt \((a, b, c)\) und \((a', b, c')\) anschreiben können. Da sie außerdem gleiche Diskriminante \(D\) haben, so ist \(ac=a'c'\). Nun sind aber \(a\) und \(a'\) teilerfremd. Mithin ist \(c'\) durch \(a\) teilbar, so daß wir \(c'=a\cdot c_0\) setzen können, unter \(c_0\) wieder eine rationale ganze Zahl verstanden. Daraus folgt dann endlich noch \(c=a'\cdot c_0\). Wir notieren als Zwischenergebnis: \emph{Den beiden vorgelegten Klassen \(\mathfrak{F}\), \(\mathfrak{F}'\) ursprünglicher Formen der negativen Diskriminante \(D\) können wir insbesondere die beiden Formen:}
\[\EqKey{or-eq-745-7}(a, b, a'c_0),\quad (a', b, ac_0)\tag{7}\]
\emph{entnehmen, wo \(a\) teilerfremd gegen \(n\), \(a'\) teilerfremd gegen \(a\cdot n\) und \(c_0\) rational und ganz ist.}

Nach \Go{or-eq-738-15}{(15)} \Go{or-f-FR3-280}{S. 280} bilden wir aus den Formeln \Go{or-eq-745-7}{(7)} als Ideale \(\mathfrak{a}_n\) und \(\mathfrak{a}_n'\) in den zu \(\mathfrak{F}\) und \(\mathfrak{F}'\) gehörenden Klassen \(\mathbf{K}\) und \(\mathbf{K}'\) diejenigen der Zahlen:
\[\EqKey{or-eq-746-8}ax+\frac{b-i\sqrt{|D|}}{2}y,\quad a'x'+\frac{b-i\sqrt{|D|}}{2}y'\tag{8}\]
mit unbestimmten rationalen ganzen \(x\), \(y\), \(x'\), \(y'\). Die Multiplikation der beiden Linearformen \Go{or-eq-746-8}{(8)} liefert:
\[\begin{gathered} \left(ax+\frac{b-i\sqrt{|D|}}{2}y\right)\left(a'x'+\frac{b-i\sqrt{|D|}}{2}y'\right) \\ =(xx'-c_0yy')aa'+(axy'+a'x'y+byy')\frac{b-i\sqrt{|D|}}{2}. \end{gathered}\]
Nach der Erklärung des Produktes \(\mathfrak{a}_n\cdot\mathfrak{a}_n'=\mathfrak{a}_n''\) (vgl. \Go{or-f-FR3-258}{S. 258}) ist also jede Zahl von \(\mathfrak{a}_n''\) in der Gestalt:
\[\EqKey{or-eq-746-9}aa'x''+\frac{b-i\sqrt{|D|}}{2}y''\tag{9}\]
mit rationalen ganzen \(x''\), \(y''\) darstellbar. Insbesondere gehören dem Produkt \(\mathfrak{a}_n\cdot\mathfrak{a}_n'\) die Zahlen \(a\cdot a'\), sowie \(a\cdot\frac{b-i\sqrt{|D|}}{2}\) und \(a'\cdot\frac{b-i\sqrt{|D|}}{2}\), \NFolio{FR3}{284}mithin (wegen teilerfremder \(a\), \(a'\)) auch \(\frac{b-i\sqrt{|D|}}{2}\) an. Es ist also umgekehrt auch jede mit rationalen ganzen \(x''\), \(y''\) gebildete Zahl \Go{or-eq-746-9}{(9)} in \(\mathfrak{a}_n''\) enthalten, so daß man eine Basis dieses Ideals in:
\[\omega_1''=\frac{-b+i\sqrt{|D|}}{2},\quad \omega_2''=a\cdot a'\tag{10}\]
besitzt. Die zu dieser Basis gehörende quadratische Form ist:
\[(aa')^{-1}.N(x''\omega_2''-y''\omega_1'')=aa'x''^{2}+bx''y''+c_0y''^{2},\tag{11}\]
die durch die bilineare Substitution:
\[\EqKey{or-eq-746-12}x''=xx'-c_0yy',\quad y''=axy'+a'x'y+byy'\tag{12}\]
in das Produkt der beiden für \(x\), \(y\) bzw. \(x'\), \(y'\) gebildeten gegebenen Formen \Go{or-eq-745-7}{(7)} übergeht. Damit ist folgender sehr einfache Satz gewonnen: \emph{Entnimmt man den beiden gegebenen Formklassen \(\mathfrak{F}\), \(\mathfrak{F}'\) zwei Formen} \Go{or-eq-745-7}{(7)} \emph{mit gegeneinander und gegen \(n\) teilerfremden \(a\), \(a'\), so ist die durch Komposition von \(\mathfrak{F}\) und \(\mathfrak{F}'\) entstehende Klasse \(\mathfrak{F}''=\mathfrak{F}\cdot\mathfrak{F}'\) diejenige der Form:}
\[(aa', b, c_0),\tag{13}\]
\emph{die sich vermöge der bilinearen Substitution} \Go{or-eq-746-12}{(12)} \emph{bei Komposition der Formen} \Go{or-eq-745-7}{(7)} \emph{ergibt.}

Nennen wir die zu zwei entgegengesetzten Formen \((a, b, c)\) und \((a, -b, c)\) gehörenden Formklassen stets gleichfalls einander „entgegengesetzt“, so ist eine Klasse \(\mathfrak{F}\) nach \Go{or-f-FR3-268}{S. 268} stets und nur dann sich selbst entgegengesetzt, wenn sie „ambig“ ist. Aus zwei entgegengesetzten Klassen \(\mathfrak{F}\) und \(\mathfrak{F}'\) (die auch gleich sein dürfen) entnehmen wir zwei Formen \((a, b, c)\) und \((a, -b, c)\) mit gegen \(n\) teilerfremden \(a\). Nach \Go{or-eq-738-15}{(15)} \Go{or-f-FR3-280}{S. 280} haben wir in den beiden zugehörigen Idealklassen \(\mathbf{K}\) und \(\mathbf{K}'\) bzw. die Ideale \(\mathfrak{a}\Sic{155}\) und \(\mathfrak{a}_n'\) der Basen:
\[\omega_1=\frac{-b+i\sqrt{|D|}}{2}, \omega_2=a\text{ und }\omega_1=-\frac{b+i\sqrt{|D|}}{2}, \omega_2=a.\tag{14}\]
Die Ideale \(\mathfrak{a}_n\) und \(\mathfrak{a}_n'\) sind also \emph{konjugiert}, so daß ihr Produkt \(\mathfrak{a}_n\cdot\mathfrak{a}_n'=[N(\mathfrak{a})]\) ein \emph{Hauptideal} ist.

Man kann dies auch in folgender Art beweisen: Dem Produkt \(\mathfrak{a}_n\cdot\mathfrak{a}_n'\) gehören die drei Zahlen an:
\[\begin{gathered} a\cdot a,\quad a\frac{b+i\sqrt{|D|}}{2}+a\frac{b-i\sqrt{|D|}}{2}=a\cdot b, \\ \frac{b+i\sqrt{|D|}}{2}\cdot\frac{b-i\sqrt{|D|}}{2}=a\cdot c, \end{gathered}\]
damit aber auch, da \(a\), \(b\) und \(c\) keinen gemeinschaftlichen Teiler haben, die Zahl \(a\). Mit \(a\) und \(a\cdot\frac{-b+i\sqrt{|D|}}{2}\) gehören auch alle Zahlen:
\[\EqKey{or-eq-748-15}a\left(e_1\frac{-b+i\sqrt{|D|}}{2}+e_2\right)\tag{15}\] \NFolio{FR3}{285}dem Produkt \(\mathfrak{a}_n\cdot\mathfrak{a}_n'\) an. Nach der Erklärung des Produktes \(\mathfrak{a}_n\cdot\mathfrak{a}_n'\) (vgl. \Go{or-f-FR3-258}{S. 258}) besteht dieses aus allen Zahlen:
\[\begin{gathered} \left(ax+\frac{b-i\sqrt{|D|}}{2}y\right)\left(ax'+\frac{b+i\sqrt{|D|}}{2}y'\right) \\ =a\left[(axx'+bxy'+cyy')+(xy'-x'y)\frac{-b+i\sqrt{|D|}}{2}\right] \end{gathered}\]
und allen Summen dieser Zahlen. Jede Zahl von \(\mathfrak{a}_n\cdot\mathfrak{a}_n'\) ist also im System \Go{or-eq-748-15}{(15)} enthalten, so daß wir, da 1, \(\frac{-b+i\sqrt{|D|}}{2}\) eine Ringbasis ist, in \(\mathfrak{a}_n\cdot\mathfrak{a}_n'\) das Hauptideal \([a]\) erkennen. Wir notieren den Satz: \emph{Zwei entgegengesetzte Formklassen \(\mathfrak{F}\) und \(\mathfrak{F}'\) geben, miteinander komponiert, stets die „Hauptklasse“ \(\mathfrak{F}_0\), so daß wir \(\mathfrak{F}'\) als Element der Kompositionsgruppe \(\mathfrak{G}_h\) auch durch \(\mathfrak{F}^{-1}\) bezeichnen dürfen.} Da in der Gleichung \(\mathfrak{F}\cdot\mathfrak{F}'=\mathfrak{F}_0\) (unter \(\mathfrak{F}_0\) die Hauptklasse verstanden) jeder der Faktoren links durch den anderen eindeutig bestimmt ist, \emph{so gibt eine Formklasse \(\mathfrak{F}\), mit sich selbst komponiert, stets und nur dann die Hauptklasse, wenn sie ambig ist.}

\Head{\SecKey{2.3-s8}\HeadMark{2.3-h749}{§ 8. Einteilung der Formklassen in Geschlechter bei D<0}§ 8. Einteilung der Formklassen in Geschlechter bei \(\mathbf{D}<0\).}
Eine rationale ganze Zahl \(m\) heißt durch eine Form \((a, b, c)\) negativer Diskriminante \(D\) „darstellbar“, falls es zwei rationale ganze Zahlen \(x\), \(y\) gibt, die der Gleichung:
\[\EqKey{or-eq-750-1}m=ax^{2}+bxy+cy^{2}\tag{1}\]
genügen. Aus dem Prozeß der Transformation [vgl. \Go{or-eq-694-3}{(3)} ff. \Go{or-f-FR3-264}{S. 264}] ist einleuchtend, \emph{daß eine Zahl \(m\) durch alle Formen einer Klasse darstellbar ist, wenn sie durch eine einzige Form dieser Klasse dargestellt werden kann.} Wir dürfen also die Ausdrucksweise gebrauchen, \(m\) sei „durch eine Klasse \(\mathfrak{F}\) darstellbar“.

Jede als erster Koeffizient bei einer Form der Klasse \(\mathfrak{F}\) auftretende Zahl ist durch \(\mathfrak{F}\) darstellbar, nämlich indem man in der betreffenden Form \(x=1\), \(y=0\) nimmt. Arbeiten wir weiterhin nur mit „ursprünglichen“ Formen, so läßt sich nach \Go{or-f-FR3-279}{S. 279} in \(\mathfrak{F}\) eine Form angeben, die einen gegen eine beliebig gewählte Zahl teilerfremden ersten Koeffizienten hat. Hieraus folgt der Satz: \emph{Es gibt eine und damit sogleich unbegrenzt viele durch eine vorgelegte Klasse \(\mathfrak{F}\) ursprünglicher Formen darstellbare Zahlen \(m\), die sämtlich gegen eine beliebig gewählte rationale ganze Zahl teilerfremd sind.} Ist nämlich \(m\) eine erste solche Zahl, die gegen die beliebig gewählte Zahl \(\nu\) teilerfremd ist, so kann man (wieder nach dem Satze von \Go{or-f-FR3-279}{S. 279}) weiter eine durch \(\mathfrak{F}\) darstellbare Zahl \(m'\) angeben, die teilerfremd gegen \(\nu\cdot m\) ist, dann eine Zahl \(m''\), die teilerfremd gegen \(\nu\cdot mm'\) ist usw.

Da aus \Go{or-eq-750-1}{(1)} die Gleichung:
\[m=ax^{2}-bx(-y)+c(-y)^{2}\] \NFolio{FR3}{286}folgt, \emph{so ist eine Zahl \(m\), die durch die Formklasse \(\mathfrak{F}\) darstellbar ist, stets auch durch die entgegengesetzte Klasse \(\mathfrak{F}^{-1}\) darstellbar.} Weiter fließt aus der Gleichung \Go{or-eq-744-4}{(4)} \Go{or-f-FR3-282}{S. 282} unmittelbar der Satz: \emph{Sind die Zahlen \(m\) und \(m'\) durch die ursprünglichen Klassen \(\mathfrak{F}\) bzw. \(\mathfrak{F}'\) darstellbar, so ist ihr Produkt \(m\cdot m'=m''\) durch die aus ihrer Komposition entstehende Klasse \(\mathfrak{F}\cdot\mathfrak{F}'=\mathfrak{F}''\) darstellbar.}

Es seien jetzt \(m\) und \(m'\) irgend zwei durch eine Klasse \(\mathfrak{F}\) ursprünglicher positiver Formen der Diskriminante \(D\) darstellbare Zahlen. Dann ist \(m'\) auch durch \(\mathfrak{F}^{-1}\) und also \(m\cdot m'\) durch die Hauptklasse \(\mathfrak{F}\cdot\mathfrak{F}^{-1}=\mathfrak{F}_0\) der negativen Diskriminante \(D\) darstellbar. Wir repräsentieren die Hauptklasse \(\mathfrak{F}_0\) durch die Form:
\[\left(1, 1, \frac{1-D}{4}\right)\text{ oder }\left(1, 0, -\frac{D}{4}\right),\]
je nachdem \(D\equiv 1\) oder \(\equiv 0 \pmod{4}\) gilt. Es gibt demgemäß zwei rationale ganze Zahlen \(x\), \(y\), die die Darstellung:
\[\EqKey{or-eq-753-2}4mm'=(2x+y)^{2}-Dy^{2}\text{ bzw. }mm'=x^{2}-\tfrac{1}{4}Dy^{2}\tag{2}\]
des Produktes \(m\cdot m'\) leisten.

Die Diskriminante \(D\) habe den ungeraden (positiven) Primteiler \(p\). Aus \Go{or-eq-753-2}{(2)} folgt:
\[4mm'\equiv(2x+y)^{2}\text{ bzw. }mm'\equiv x^{2} \pmod{p},\]
so daß \(m\cdot m'\mon{p}\) einem Quadrat kongruent ist. Hieraus ergibt sich der Satz: \emph{Alle gegen den ungeraden Primteiler \(p\) der Diskriminante \(D\) teilerfremden durch die Klasse \(\mathfrak{F}\) darstellbaren Zahlen \(m\), \(m'\), \(m''\), \(\cdots\) haben gleichen quadratischen Charakter in bezug auf \(p\); sie sind also entweder durchweg quadratische Reste oder Nichtreste von \(p\), so daß wir bei Gebrauch des \Sp{Legendre}schen Zeichens haben:}
\[\left(\frac{m}{p}\right)=\left(\frac{m'}{p}\right)=\left(\frac{m''}{p}\right)=\cdots\tag{3}\]

Der gemeinsame Wert \(+1\) oder \(-1\) dieser \Sp{Legendre}schen Zeichen, der durch die Formklasse \(\mathfrak{F}\) und den Primteiler \(p\) der Diskriminante \(D\) eindeutig bestimmt ist, wird ein „Charakter“ der Klasse \(\mathfrak{F}\) genannt und soll durch \(\chi\) bezeichnet werden. Die einzelne Formklasse \(\mathfrak{F}\) erhält demnach zunächst genau so viele, einzeln mit \(+1\) oder \(-1\) gleiche Charaktere \(\chi\), wie \(D\) ungleiche ungerade Primteiler \(p\) hat. Sind die beiden gegen \(p\) teilerfremden Zahlen \(m\) und \(m'\) durch die Klassen \(\mathfrak{F}\) und \(\mathfrak{F}'\) darstellbar, so wurde oben gezeigt, daß die gleichfalls gegen \(p\) teilerfremde Zahl \(m\cdot m'\) durch die Klasse \(\mathfrak{F}\cdot\mathfrak{F}'\) darstellbar ist. Als Charakter dieser komponierten Klasse \(\mathfrak{F}''=\mathfrak{F}\cdot\mathfrak{F}'\) in bezug auf \(p\) hat man:
\[\left(\frac{m\cdot m'}{p}\right)=\left(\frac{m}{p}\right)\cdot\left(\frac{m'}{p}\right).\]
Es gilt somit der folgende Satz: \emph{Sind \(\chi\) und \(\chi'\) die Charaktere der beiden Formklassen \(\mathfrak{F}\) und \(\mathfrak{F}'\) in bezug auf den ungeraden Primteiler \(p\) der Diskriminante \NFolio{FR3}{287}\(D\), so hat die Klasse \(\mathfrak{F}''=\mathfrak{F}\cdot\mathfrak{F}'\) den Charakter \(\chi''=\chi\cdot\chi'\), so daß sich die Charaktere gegenüber der Klassenkomposition multiplizieren.} Diese Tatsache wird die Grundlage wichtiger gruppentheoretischer Folgerungen werden.

Ist \(D\) gerade, jedoch \(\not\equiv 4 \pmod{16}\), so kann man noch einen bzw. zwei weitere Charaktere der einzelnen Formklasse \(\mathfrak{F}\) erklären. Wir unterscheiden, welchen Rest \(D\mon{32}\) läßt, und haben also die beiden Reste 4 und 20 auszuschließen. In den übrigen Fällen sind die Charaktere in folgender Art zu erklären:
\[\EqKey{or-eq-756-4}\left\{\begin{aligned} &D\equiv 0 \pmod{32},\quad \left\{\begin{aligned} \chi&=(-1)^{\frac{m-1}{2}}=\left(\frac{-1}{m}\right), \\ \chi'&=(-1)^{\frac{m^{2}-1}{8}}=\left(\frac{2}{m}\right), \end{aligned}\right. \\ &D\equiv 8 \pmod{32},\quad \chi=(-1)^{\frac{m^{2}-1}{8}}=\left(\frac{2}{m}\right), \\ &D\equiv 12, 16\text{ oder }28 \pmod{32},\quad \chi=(-1)^{\frac{m-1}{2}}=\left(\frac{-1}{m}\right), \\ &D\equiv 24 \pmod{32},\quad \chi=(-1)^{\frac{m-1}{2}+\frac{m^{2}-1}{8}}=\left(\frac{-2}{m}\right), \end{aligned}\right.\tag{4}\]
wobei \(m\) jedesmal als ungerade gilt. Wir haben zunächst zu zeigen, \emph{daß hierdurch in jedem Falle ein Charakter der „Klasse“ erklärt ist,} d. h. daß der einzelne Charakter für zwei durch die Klasse darstellbare Zahlen \(m\) und \(m'\) stets den gleichen Wert (\(+1\) oder \(-1\)) hat. Gilt der erste oder der dritte Fall \Go{or-eq-756-4}{(4)}, so ist \(\frac{1}{4}D\equiv 0\) oder \(\equiv 3 \pmod{4}\), so daß aus der zweiten Gleichung \Go{or-eq-753-2}{(2)}:
\[m\cdot m'\equiv x^{2}\text{ oder }\equiv x^{2}+y^{2} \pmod{4}\]
folgt. Da \(m\) und \(m'\) ungerade sind, so ist im ersten Falle \(x\) ungerade und im zweiten Falle eine der Zahlen \(x\), \(y\) ungerade, während die andere gerade ist. Es ergibt sich \(m\cdot m'\equiv 1 \pmod{4}\) und damit, wie zu beweisen war [vgl. \Go{or-eq-606-13}{(13)} \Go{or-f-FR3-231}{S. 231}]:
\[1=\left(\frac{-1}{m\cdot m'}\right)=\left(\frac{-1}{m}\right)\cdot\left(\frac{-1}{m'}\right),\quad \left(\frac{-1}{m}\right)=\left(\frac{-1}{m'}\right).\]
Liegt der erste oder zweite Fall \Go{or-eq-756-4}{(4)} vor, so ist \(\frac{1}{4}D\equiv 0\) oder \(\equiv 2 \pmod{8}\). Aus der zweiten Gleichung \Go{or-eq-753-2}{(2)} folgt:
\[m\cdot m'\equiv x^{2}\text{ oder }\equiv x^{2}-2y^{2} \pmod{8},\]
also \(m\cdot m'\equiv\pm 1 \pmod{8}\), woraus man \(\left(\frac{2}{m}\right)\) als Charakter erkennt. Ebenso leicht stellt man im letzten Falle \Go{or-eq-756-4}{(4)} die Gültigkeit einer der beiden Kongruenzen \(m\cdot m'\equiv 1\) oder \(\equiv 3 \pmod{8}\) fest, womit in diesem Falle die Charaktereigenschaft von \(\left(\frac{-2}{m}\right)\) bewiesen ist. \emph{Daß sich auch} \NFolio{FR3}{288}\emph{die zuletzt erklärten Charaktere gegenüber Komposition der Klassen multiplizieren,} folgt einfach aus \Go{or-eq-606-13}{(13)} \Go{or-f-FR3-231}{S. 231}.

Wir denken die gesamten für die einzelne Klasse \(\mathfrak{F}\) erklärten Charaktere in irgend eine Anordnung gebracht\Fn{Es sollen etwa zunächst die zu den ungeraden Primteilern \(p\) von \(D\) gehörenden Charaktere nach steigender Größe der \(p\) angeordnet werden. Sodann mögen die beiden Charaktere \Go{or-eq-756-4}{(4)} in der Reihe \(\chi\), \(\chi'\) bzw. der eine Charakter \Go{or-eq-756-4}{(4)} hinzugesetzt werden.} und nennen diese Zusammenstellung den „Totalcharakter“ der Klasse \(\mathfrak{F}\). Dann gilt der Satz: \emph{Der Totalcharakter der Klasse \(\mathfrak{F}\) besteht aus \(\lambda\) Einzelcharakteren, wo \(\lambda\) für \(D\equiv 0 \pmod{32}\) um eine Einheit größer als die Anzahl verschiedener Primteiler von \(D\) ist, für \(D\equiv 4 \pmod{16}\) um eine Einheit kleiner und in allen übrigen Fällen gleich dieser Anzahl ist.} Da die Zahl 1 durch die Hauptklasse darstellbar ist, \emph{so besteht der Totalcharakter der Hauptklasse \(\mathfrak{F}_0\) aus lauter Einzelcharakteren \(+1\).} Im übrigen folgt aus den bisherigen Angaben der Satz: \emph{Geben die beiden Klassen \(\mathfrak{F}\) und \(\mathfrak{F}'\) komponiert die Klasse \(\mathfrak{F}''=\mathfrak{F}\cdot\mathfrak{F}'\), so erhält man den Totalcharakter von \(\mathfrak{F}''\), indem man die einander entsprechenden Einzelcharaktere von \(\mathfrak{F}\) und \(\mathfrak{F}'\) miteinander multipliziert und die Produkte in die gewählte Anordnung bringt.} Symbolisch bezeichnen wir etwa den Totalcharakter einer Klasse \(\mathfrak{F}\) durch \(\boldsymbol{X}\) und ausführlicher durch:
\[\EqKey{or-eq-757-5}\boldsymbol{X}=(\chi_1, \chi_2, \cdots, \chi_{\lambda}).\tag{5}\]
Ist dann der Charakter von \(\mathfrak{F}'\) durch \(\boldsymbol{X}'=(\chi_1', \chi_2', \cdots)\) gegeben, so mag der Charakter \(\boldsymbol{X}''\) von \(\mathfrak{F}''=\mathfrak{F}\cdot\mathfrak{F}'\) symbolisch als Produkt \(\boldsymbol{X}\cdot\boldsymbol{X}'\) der Totalcharaktere von \(\mathfrak{F}\) und \(\mathfrak{F}'\) geschrieben werden, wobei zufolge des eben ausgesprochenen Satzes dies Produkt durch:
\[\EqKey{or-eq-757-6}\boldsymbol{X}\boldsymbol{X}'=(\chi_1\cdot\chi_1', \chi_2\cdot\chi_2', \cdots, \chi_{\lambda}\cdot\chi_{\lambda}')\tag{6}\]
erklärt ist.

Hieran schließen sich wichtige gruppentheoretische Ausführungen. Wir wollen zunächst \emph{jede} Zusammenstellung \Go{or-eq-757-5}{(5)} von \(\lambda\) Zahlen \(\chi\), die einzeln gleich \(+1\) oder \(-1\) sind, als einen „Totalcharakter“ und die \(\chi_1\), \(\chi_2\), \(\cdots\), \(\chi_{\lambda}\) als „Einzelcharaktere“ bezeichnen, gleichgültig, ob der einzelne dieser Totalcharaktere bei einer Klasse \(\mathfrak{F}\) der Diskriminante \(D\) auftritt oder nicht. Erklären wir das Produkt zweier Totalcharaktere durch \Go{or-eq-757-6}{(6)}, so ist folgender Satz einleuchtend: \emph{Die gesamten \(2^{\lambda}\) kombinatorisch möglichen Totalcharaktere bilden gegenüber Multiplikation eine kommutative Gruppe der Ordnung \(2^{\lambda}\), in der das Einheitselement vom Totalcharakter \(\boldsymbol{X}_0=(+1,\penalty300  +1,\penalty300  \cdots,\penalty300  +1)\) gebildet wird.} Jeder Teiler dieser Gruppe hat eine Ordnung \(2^{\nu}\), wo \(\nu\leqq\lambda\) ist. Die bei der Diskriminante \(D\) wirklich auftretenden Totalcharaktere bilden für sich eine Gruppe; denn treten die Charaktere \(\boldsymbol{X}\) und \(\boldsymbol{X}'\) auf, nämlich bei den Klassen \(\mathfrak{F}\) und \(\mathfrak{F}'\), so tritt auch \(\boldsymbol{X}\cdot\boldsymbol{X}'\) auf, nämlich bei der Klasse \(\mathfrak{F}\cdot\mathfrak{F}'\). \emph{Die Anzahl der bei den Formklassen der Diskriminante \(D\) wirklich auftretenden Totalcharaktere ist eine Potenz \(2^{\nu}\) von 2 mit \(\nu\leqq\lambda\); diese Charaktere bilden gegenüber Multiplikation für sich eine Gruppe \(\mathfrak{G}_{2^{\nu}}\).}

\NFolio{FR3}{289}Hieran schließt sich die Erklärung eines „Geschlechtes“ \(G\) von Formklassen: \emph{Alle diejenigen unter den \(h(D)\) Formklassen \(\mathfrak{F}\), die gleichen Totalcharakter besitzen, fassen wir in ein „Geschlecht“ \(G\) von Formklassen zusammen, wobei insbesondere dasjenige Geschlecht, dem die Hauptklasse \(\mathfrak{F}_0\) angehört, als „Hauptgeschlecht“ \(G_0\) bezeichnet wird.} Da zwei Formklassen des Hauptgeschlechtes bei Komposition wieder eine Klasse des Totalcharakters \(\boldsymbol{X}_0=(+1,\penalty300  +1,\penalty300  \cdots,\penalty300  +1)\) liefern, so gelangt man zu dem Ergebnis: \emph{Die Formklassen des Hauptgeschlechtes \(G_0\) bilden in der kommutativen Kompositionsgruppe \(\mathfrak{G}_{h(D)}\) einen Normalteiler, dessen Komplement mit der Gruppe \(\mathfrak{G}_{2^{\nu}}\) der bei \(D\) wirklich auftretenden Totalcharaktere isomorph ist, und der also den Index \(2^{\nu}\) und die Ordnung \(2^{-\nu}h(D)\) hat.} Komponiert man die Klassen des Hauptgeschlechtes mit irgend einer der \(h(D)\) Klassen \(\mathfrak{F}\), so bilden die Produkte durchweg Klassen des zu \(\mathfrak{F}\) gehörenden Geschlechtes \(G\) und erschöpfen, wie man leicht zeigt, in der Tat dieses Geschlecht \(G\). Es folgt insbesondere noch, \emph{daß \(2^{\nu}\) Teiler der Klassenanzahl \(h(D)\) ist, und daß alle \(2^{\nu}\) Geschlechter gleich viele Klassen enthalten nämlich \(2^{-\nu}h(D)\).}

Es läßt sich nun aus dem Reziprozitätssatze der quadratischen Reste die Folgerung ziehen, \emph{daß die Anzahl \(2^{\nu}\) der Geschlechter \(G\) nicht größer als \(2^{\lambda-1}\) sein kann.} Wir entnehmen einer vorgelegten Klasse eine Form \((k, l, m)\) mit einem gegen \(2D\) teilerfremden \(m\)\Fn{Vgl. den zweiten Satz von \Go{or-f-FR3-279}{S. 279} und beachte, daß \((m, -l, k)\) mit der Form \((k, l, m)\) äquivalent ist.}. Der dritte Koeffizient \(m\) der Form ist durch die Klasse darstellbar und kann demnach zur Bestimmung der \(\lambda\) Charaktere \(\chi_1\), \(\chi_2\), \(\cdots\), \(\chi_{\lambda}\) der Klasse \(\mathfrak{F}\) benutzt werden. Da \((k, l, m)\) die Diskriminante \(D\) hat, findet man:
\[D=l^{2}-4km,\quad D\equiv l^{2} \pmod{m}.\]
Mit \(D\) ist auch \(l\) durch keinen Primteiler von \(m\) teilbar. Aus der vorstehenden Kongruenz folgt also bei Benutzung des von \Sp{Jacobi} verallgemeinerten \Sp{Legendre}schen Zeichens (vgl. \Go{or-f-FR3-231}{S. 231}):
\[\EqKey{or-eq-760-7}\left(\frac{D}{m}\right)=1.\tag{7}\]
Wir setzen nun:
\[\EqKey{or-eq-760-8}D=-P\cdot Q^{2},\tag{8}\]
wo \(Q\Sic{156}\) das größte in \(D\) aufgehende Quadrat einer rationalen ganzen Zahl bedeutet und also \(P\) eine positive, aus lauter verschiedenen Primfaktoren zusammengesetzte rationale ganze Zahl ist. Auf Grund der Regeln \Go{or-eq-602-8}{(8)} und \Go{or-eq-603-11}{(11)} \Go{or-f-FR3-228}{S. 228} ff. findet man aus \Go{or-eq-760-7}{(7)} und \Go{or-eq-760-8}{(8)}:
\[\left(\frac{D}{m}\right)=\left(\frac{-P\cdot Q^{2}}{m}\right)=(-1)^{\frac{m-1}{2}}\left(\frac{P}{m}\right)=1,\quad \left(\frac{P}{m}\right)=(-1)^{\frac{m-1}{2}}.\]

\NFolio{FR3}{290}Ist jetzt erstlich \(P\) \emph{ungerade}, so wende man auf die linke Seite der letzten Gleichung das Reziprozitätsgesetz \Go{or-eq-605-12}{(12)} \Go{or-f-FR3-230}{S. 230} an und findet:
\[(-1)^{\frac{m-1}{2}\cdot\frac{P+1}{2}}\left(\frac{m}{P}\right)=\left(\frac{-1}{m}\right)^{\frac{P+1}{2}}\left(\frac{m}{P}\right)=+1.\]
Ist \(P\neq 1\), so seien \(p\), \(p'\), \(\cdots\) die Primteiler von \(P\). Mit Benutzung der Regel \Go{or-eq-607-14}{(14)} \Go{or-f-FR3-231}{S. 231} wandelt man die letzte Gleichung um in:
\[\EqKey{or-eq-761-9}\left(\frac{-1}{m}\right)^{\frac{P+1}{2}}\prod\left(\frac{m}{p}\right)=+1,\tag{9}\]
wo das Produkt sich auf die Primteiler von \(P\) bezieht oder (nämlich im Falle \(P=1\)) durch 1 zu ersetzen ist. Ist nun \(P\equiv 3 \pmod{4}\), also \(P\neq 1\), so ist der erste Faktor in \Go{or-eq-761-9}{(9)} links gleich 1, und das Produkt setzt sich aus einer Anzahl (mindestens einem) von Charakteren \(\chi\) zusammen. Wir gelangen also zu einer Relation:
\[\EqKey{or-eq-761-10}\chi\cdot\chi'\cdot\chi''\cdots=+1,\tag{10}\]
wo links mindestens ein Charakter, aber jedenfalls lauter verschiedene Charaktere stehen. Um welche Charaktere es sich dabei handelt, hängt nur von \(P\), also von \(D\) ab, aber nicht von der vorgelegten Klasse \(\mathfrak{F}\). Die Relation \Go{or-eq-761-10}{(10)} besteht also für die entsprechenden Einzelcharaktere in den verschiedenen wirklich auftretenden Totalcharakteren. Es ist somit \emph{ein} System entsprechender Einzelcharaktere entweder bestimmt [nämlich wenn in \Go{or-eq-761-10}{(10)} links nur ein Faktor steht und also alle Einzelcharaktere des Systems gleich \(+1\) sind] oder \emph{ein} solches System ist durch die übrigen eindeutig bestimmt. In jedem Falle bleiben von den \(2^{\lambda}\) kombinatorisch möglichen Systemen \((\chi_1,\penalty300  \chi_2,\penalty300  \cdots,\penalty300  \chi_{\lambda})\) nur noch die Hälfte, nämlich \(2^{\lambda-1}\) Systeme für die wirklich auftretenden Totalcharaktere übrig, so daß für \(P\equiv 3 \pmod{4}\) unsere Behauptung über die Anzahl der Geschlechter bewiesen ist.

Da sich die letzte Betrachtung in allen übrigen Fällen wörtlich wiederholt, so brauchen wir die Überlegung jeweils nur bis zur Aufweisung einer Relation \Go{or-eq-761-10}{(10)} mit mindestens einem linksseitigen Faktor zu führen. Ist \(P\equiv 1 \pmod{4}\), so folgt aus \Go{or-eq-760-8}{(8)}, da \(D\not\equiv 3 \pmod{4}\) gilt, \(Q\equiv 0 \pmod{2}\). Es folgt \(Q^{2}\equiv 0\) oder \(\equiv 4 \pmod{16}\), also \(D\equiv 0\) oder \(\equiv 12 \pmod{16}\). Nach \Go{or-eq-756-4}{(4)} \Go{or-f-FR3-287}{S. 287} ist beide Male \(\left(\frac{-1}{m}\right)\) ein Charakter, und wir gewinnen aus \Go{or-eq-761-9}{(9)}, mag \(P=1\) oder \(>1\) sein, eine gewünschte Relation \Go{or-eq-761-10}{(10)}.

Es bleibt noch der Fall, daß \(P\) \emph{gerade}, also das Doppelte \(2P'\) einer ungeraden, aus lauter verschiedenen positiven Primzahlen zusammengesetzten Zahl \(P'\) ist. Wir haben die Gleichungen:
\[D=-2P'\cdot Q^{2},\quad \left(\frac{2P'}{m}\right)=(-1)^{\frac{m-1}{2}}\tag{11}\] \NFolio{FR3}{291}und ziehen aus der zweiten mittels des Reziprozitätssatzes \Go{or-eq-605-12}{(12)} \Go{or-f-FR3-230}{S. 230} die Folgerung:
\[\EqKey{or-eq-763-12}(-1)^{\frac{m-1}{2}\cdot\frac{P'+1}{2}+\frac{m^{2}-1}{8}}\left(\frac{m}{P'}\right)=+1.\tag{12}\]
Aus \(D\equiv 0 \pmod{4}\) folgt \(Q\equiv 0 \pmod{2}\), also \(2Q^{2}\equiv 0\) oder \(\equiv 8 \pmod{32}\). Ist \(2Q^{2}\equiv 0 \pmod{32}\), so haben wir in \Go{or-eq-763-12}{(12)} eine der beiden Gleichungen:
\[\left(\frac{-1}{m}\right)\left(\frac{2}{m}\right)\left(\frac{m}{P'}\right)=+1,\quad \left(\frac{2}{m}\right)\left(\frac{m}{P'}\right)=+1,\]
also in jedem Falle eine erwünschte Relation \Go{or-eq-761-10}{(10)}. Ist \(2Q^{2}\equiv 8 \pmod{32}\), so folgt \(D\equiv-8P' \pmod{32}\). Ist jetzt \(P'\equiv 1 \pmod{4}\), also \(D\equiv 24 \pmod{32}\), so folgt aus \Go{or-eq-763-12}{(12)}:
\[\left(\frac{-2}{m}\right)\left(\frac{m}{P'}\right)=+1.\]
Ist aber \(P'\equiv 3 \pmod{4}\), also \(D\equiv 8 \pmod{32}\), so folgt aus \Go{or-eq-763-12}{(12)}
\[\left(\frac{2}{m}\right)\left(\frac{m}{P'}\right)=+1.\]
In beiden Fällen hat man wieder eine Relation \Go{or-eq-761-10}{(10)} nachgewiesen, so daß nunmehr unsere Behauptung, die Anzahl der Geschlechter sei \(\leqq 2^{\lambda-1}\), endgültig bewiesen ist.

Die Idee der Einteilung der \(h(D)\) Formklassen \(\mathfrak{F}\) in Geschlechter \(G\), hat \Sp{Gauß} in Art. 229 ff. der „Disquisitiones arithmeticae“ entwickelt. Er hat auch bereits das wichtige Theorem aufgestellt und bewiesen, \emph{daß die Anzahl der Geschlechter der eben bestimmten oberen Grenze \(2^{\lambda-1}\) genau gleich ist.} Der von ihm mit arithmetischen Mitteln geführte Nachweis dieses Satzes ist sehr ausgedehnt. Die von \Sp{Dirichlet} eingeführten analytischen Hilfsmittel, die oben zur Bestimmung der Klassenanzahl \(h(D)\) benutzt wurden, gestatten einen weit kürzeren Beweis, wie er in den neueren Büchern über Zahlentheorie gewöhnlich bevorzugt wird\Fn{Vgl. z. B. \Sp{Dirichlet-Dedekind} „Vorlesungen über Zahlentheorie“ § 124 der \(3^{\text{ten}}\) oder \(4^{\text{ten}}\) Auflage.}. Wie \Sp{Dedekind} a. a. O. § 125 andeutet, läßt sich dieser Satz aber ganz kurz aus dem bekannten \Sp{Dirichlet}schen Theorem über das Auftreten von Primzahlen in arithmetischen Reihen ableiten. Der Gedankengang dieses Beweises ist der folgende:

Man kann \(\lambda\) Charaktere \(\chi_1\), \(\chi_2\), \(\cdots\), \(\chi_{\lambda}\) bei gegebenem \(D\) in obiger Weise für jede gegen \(2D\) teilerfremde, positive, rationale ganze Zahl \(m\) erklären. Wählt man einen Totalcharakter \(\boldsymbol{X}\) unter den \(2^{\lambda}\) kombinatorisch möglichen nach Willkür aus, so gibt es Zahlen \(m\), die genau den gewählten Charakter besitzen; denn \(m\) ist durch die Auswahl von \(\boldsymbol{X}\) nur bezüglich des einzelnen ungeraden Primteilers \(p\) von \(D\) als Zahlmoduls und vielleicht auch \(\mkern-8mu\mon{8}\) eingeschränkt, aber diesen einzelnen Moduln entsprechend stets vorschriftsgemäß wählbar. Mit \(m\) haben alle Zahlen der arithmetischen \NFolio{FR3}{292}Reihe \(m\), \(m+2D\), \(m+4D\), \(m+6D\), \(\cdots\) denselben Totalcharakter \(\boldsymbol{X}\), wobei man beachte, daß bei geradem \(D\) diese Zahlen auch \(\mkern-8mu\mon{8}\) kongruent sind. Da Anfangsglied und Differenz dieser arithmetischen Reihe teilerfremd sind, so kommen in ihr nach dem genannten \Sp{Dirichlet}schen Satze (unendlich viele) Primzahlen vor. Wir denken demnach ein primzahliges \(m\) mit dem vorgeschriebenen Charakter \(\boldsymbol{X}\) gewählt.

Es handele sich jetzt um einen \emph{beliebigen} derjenigen \(2^{\lambda-1}\) Charaktere \(\boldsymbol{X}\), die der Relation \Go{or-eq-761-10}{(10)} genügen. Man wird sich dann ohne Mühe überzeugen, daß man aus der Relation \Go{or-eq-761-10}{(10)} in allen eben unterschiedenen Fällen umgekehrt wieder die Gleichung:
\[\left(\frac{D}{m}\right)=+1\]
abzuleiten imstande ist. Da \(m\) primzahlig und teilerfremd gegen \(D\) ist, hat man in dieser Gleichung links mit dem ursprünglichen \Sp{Legendre}schen Zeichen zu tun, d. h. \(D\) ist quadratischer Rest von \(m\). Also gibt es eine ganze rationale Zahl \(l\), die der Kongruenz:
\[l^{2}\equiv D \pmod{m}\]
genügt. Wir wollen dabei, da \(m\) ungerade ist, \(l\) noch so wählen, daß:
\[l\equiv D \pmod{2}\]
gilt, so daß man, mag \(D\equiv 0\) oder \(\equiv 1 \pmod{4}\) zutreffen:
\[l^{2}-D\equiv 0 \pmod{4},\text{ also }l^{2}-D\equiv 0 \pmod{4m}\]
findet. Schreiben wir entsprechend:
\[l^{2}-D=4km\]
mit rationalem ganzen \(k\), so ist \((k, l, m)\) eine (wegen teilerfremder \(D\), \(m\)) ursprüngliche positive Form der Diskriminante \(D\), und die durch diese Form darstellbare Zahl \(m\) hat den vorgeschriebenen Charakter \(\boldsymbol{X}\). Damit ist der Nachweis des letzten Theorems geführt.

\selectlanguage{german}\frenchspacing
\UnitStart{2.4}{PART TWO, CHAPTER 4}{2.4. Klasseninvarianten und Klassengleichungen}
\Source{Braunschweig: Vieweg, 1928, pp.~292--389}
\PaperTitle{Viertes Kapitel.\NL Klasseninvarianten und Klassengleichungen.}
\Head{\SecKey{2.4-s1}\HeadMark{2.4-h767}{§ 1. Hauptkongruenzgruppe der Stufe s}§ 1. Hauptkongruenzgruppe der Stufe \(s\).}
Das Auftreten der Modulgruppe in der Theorie der quadratischen Körper und der quadratischen Formen deutet auf einen Zusammenhang dieser Theorie mit den elliptischen Funktionen hin. Die Entwicklung dieses Zusammenhanges wird gewöhnlich an die „komplexe Multiplikation“ der doppeltperiodischen Funktionen geknüpft; indessen ist dieser Gegenstand von sekundärer Bedeutung. Die eigentliche Grundlage jenes Zusammenhanges ist vielmehr arithmetischer Natur und wird von gewissen durch Kongruenzen charakterisierbaren Teilern der Modulgruppe und \NFolio{FR3}{293}ihren „DB“ geliefert. Wir gehen zunächst auf den Begriff der „Hauptkongruenzgruppe \(s^{\text{ter}}\) Stufe“ zurück, der bereits in \GoV{II}{or-f-FR2-91}{II, 91} angedeutet wurde, hier aber wegen seiner grundsätzlichen Bedeutung ausführlicher zu entwickeln ist.

Man nehme die Modulgruppe \(\mathfrak{G}\) zunächst in der homogenen Gestalt (vgl. \GoV{II}{or-f-FR2-78}{II, 78}) gegeben an und verstehe unter \(U\), \(V\), \(W\), \(\cdots\) Substitutionen aus \(\mathfrak{G}\), unter \(S\) und \(T\) insbesondere die in \GoV{II}{or-f-FR2-82}{II, 82} gegebenen erzeugenden Substitutionen von \(\mathfrak{G}\). Zwei Substitutionen:
\[V=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix},\quad V'=\begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix}\]
von \(\mathfrak{G}\) heißen bezüglich der rationalen ganzen positiven Zahl \(s\) oder kurz \(\mkern-8mu\mon{s}\) kongruent, falls:
\[\alpha'\equiv\alpha,\quad \beta'\equiv\beta,\quad \gamma'\equiv\gamma,\quad \delta'\equiv\delta \pmod{s}\tag{1}\]
zutrifft, vier Kongruenzen, die wir kurz in \(V'\equiv V \pmod{s}\) zusammenziehen. Ist \(V\) insbesondere mit der identischen Substitution (die in \(\mathfrak{G}\) die Rolle der Einheit spielt und durch 1 bezeichnet wird) kongruent, so schreiben wir \(V\equiv 1 \pmod{s}\). Aus dem Gesetz der Zusammensetzung zweier Substitutionen (vgl. \GoV{II}{or-f-FR2-77}{II, 77}) liest man leicht die beiden Sätze ab: Ist von zwei Substitutionen \(V\), \(V'\) die eine mit 1 kongruent, so ist \(V\cdot V'\) mit der anderen kongruent. Sind die beiden Substitutionen \(V\) und \(V'\) \(\mkern-8mu\mon{s}\) kongruent, so ist \(V'\cdot V^{-1}\) mit 1 kongruent.

Hieraus ergibt sich die grundlegende Folgerung: \emph{Alle Substitutionen von \(\mathfrak{G}\), die} \(\mkern-8mu\mon{s}\) \emph{mit 1 kongruent sind, bilden einen als „Hauptkongruenzgruppe \(s^{\text{ter}}\) Stufe“ zu benennenden und durch \(\mathfrak{H}_{(s)}\) zu bezeichnenden Normalteiler von endlichem Index, dessen einzelne Nebengruppe aus allen Substitutionen besteht, die mit einer unter ihnen} \(\mkern-8mu\mon{s}\) \emph{kongruent sind.} Sind nämlich beide Substitutionen \(V\), \(V'\) \(\mkern-8mu\mon{s}\) mit 1 kongruent, so ist \(V\cdot V'\) mit jeder von ihnen also auch mit 1 kongruent, woraus die Existenz der Gruppe \(\mathfrak{H}_{(s)}\) hervorgeht. Gilt andererseits \(V\equiv 1 \pmod{s}\), und ist \(U\) irgend eine Substitution von \(\mathfrak{G}\), so ist auch \(U\cdot V\cdot U^{-1}\equiv 1\), da \(U\cdot V\equiv U\) und also nach dem zweiten Satze \((U\cdot V)\cdot U^{-1}=U\cdot V\cdot U^{-1}\equiv 1\) folgt. Also ist \(\mathfrak{H}_{(s)}\) ein Normalteiler. Zerlegen wir aber, dem Teiler \(\mathfrak{H}_{(s)}\) entsprechend, die Gruppe \(\mathfrak{G}\) in die Nebengruppen:
\[\EqKey{or-eq-770-2}\mathfrak{G}=\mathfrak{H}_{(s)}+\mathfrak{H}_{(s)}\cdot U_1+\mathfrak{H}_{(s)}\cdot U_2+\cdots,\tag{2}\]
so sind alle Substitutionen von \(\mathfrak{H}_{(s)}\cdot U_k\) nach dem ersten Satze mit \(U_k\) kongruent. Und ist endlich \(W\equiv U_k\), so ist \(W\cdot U_k^{-1}=V\equiv 1\), mithin ist \(W=V\cdot U_k\) in \(\mathfrak{H}_{(s)}\cdot U_k\) enthalten. Der Index von \(\mathfrak{H}_{(s)}\) aber ist endlich, da es jedenfalls nur endlich viele \(\mkern-8mu\mon{s}\) inkongruente Substitutionen in \(\mathfrak{G}\) gibt.

Die einzelne Nebengruppe \(\mathfrak{H}_{(s)}\cdot U_k\) in \Go{or-eq-770-2}{(2)} rechts können wir durch die Zusammenstellung \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) der vier kleinsten, nicht-negativen Reste \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) darstellen, welche die Substitutionen von \(\mathfrak{H}_{(s)}\cdot U_k\) liefern. An die Stelle der Gleichung \(\alpha\delta-\beta\gamma=1\) tritt dann die Kongruenz:
\[\EqKey{or-eq-771-3}\alpha\delta-\beta\gamma\equiv 1 \pmod{s}.\tag{3}\] \NFolio{FR3}{294}Alle von \(\mathfrak{G}\) gelieferten \(\mkern-8mu\mon{s}\) inkongruenten Zahlsysteme \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) sind dann die Elemente der zum Normalteiler \(\mathfrak{H}_{(s)}\) gehörenden komplementären Gruppe und setzen sich nach demselben Gesetz zusammen, wie die Substitutionen der Gruppe \(\mathfrak{G}\) selbst, wobei nur jedesmal nach der Zusammensetzung die entspringenden vier Zahlen \(\mkern-8mu\mon{s}\) wieder auf ihre kleinsten, nicht-negativen Reste zu reduzieren sind. Wir wollen zunächst abzählen, wie viele \(\mkern-8mu\mon{s}\) inkongruente Lösungen der Kongruenz \Go{or-eq-771-3}{(3)} in ganzen Zahlen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) überhaupt existieren, womit alsdann für den Index unseres Normalteilers \(\mathfrak{H}_{(s)}\) eine obere Schranke gewonnen ist.

Bei der einzelnen Lösung der Kongruenz \Go{or-eq-771-3}{(3)} sind \(\alpha\), \(\beta\) zwei Zahlen, deren größter gemeinschaftlicher Teiler \(\tau\) teilerfremd gegen \(s\) ist. Wir sagen in diesem Sinne, \(\alpha\), \(\beta\) bilden ein „gegen \(s\) teilerfremdes Restpaar“. Die Anzahl \(\mkern-8mu\mon{s}\) inkongruenter Restpaare dieser Art sei durch \(\chi(s)\) bezeichnet. Zur Bestimmung von \(\chi(s)\) beweisen wir erstlich den Satz: Zerfällt \(s\) in das Produkt \(s_1\cdot s_2\) zweier teilerfremder Faktoren \(s_1\) und \(s_2\), so gilt:
\[\EqKey{or-eq-772-4}\chi(s)=\chi(s_1\cdot s_2)=\chi(s_1)\cdot\chi(s_2).\tag{4}\]
Zunächst liefert jedes Paar \(\alpha\), \(\beta\) eindeutig zwei Paare \(\alpha_1\), \(\beta_1\) und \(\alpha_2\), \(\beta_2\) aus den Reihen der \(\chi(s_1)\) bzw. \(\chi(s_2)\) zu \(s_1\) und \(s_2\) gehörenden Paare, indem man \(\alpha\), \(\beta\) \(\mkern-8mu\mon{s_1}\) bzw. \(\mkern-8mu\mon{s_2}\) auf die kleinsten, nicht-negativen Reste reduziert. Man hat nämlich z. B. für das Paar \(\alpha_1\), \(\beta_1\):
\[\EqKey{or-eq-772-5}\alpha=\alpha_1+a_1s_1,\quad \beta=\beta_1+b_1s_1\tag{5}\]
mit ganzen Zahlen \(a_1\), \(b_1\), woraus hervorgeht, daß ein Teiler \(\tau>1\) von \(\alpha_1\), \(\beta_1\) und \(s_1\) auch Teiler von \(\alpha\), \(\beta\) und \(s=s_1\cdot s_2\) wäre. Umgekehrt liefern irgend zwei gegen \(s_1\) bzw. \(s_2\) teilerfremde Restpaare \(\alpha_1\), \(\beta_1\) und \(\alpha_2\), \(\beta_2\) eindeutig ein Restpaar \(\alpha\), \(\beta\) für \(s\). Gehen wir nämlich von \(\alpha_1\), \(\beta_1\) aus und setzen die Gleichungen \Go{or-eq-772-5}{(5)} an, so lassen sich, da \(s_1\) teilerfremd gegen \(s_2\) ist, in der Tat zwei, aber auch nur zwei Zahlen \(a_1\), \(b_1\) aus der Reihe 0, 1, 2, \(\cdots\), \(s_2-1\) entnehmen, die der Forderung \(\alpha\equiv\alpha_2\), \(\beta\equiv\beta_2 \pmod{s_2}\) genügen und Zahlen \(\alpha\), \(\beta\) der Reihe 0, 1, 2, \(\cdots\), \(s-1\) ergeben. Das Paar \(\alpha\), \(\beta\) ist auch sicher gegen \(s\) teilerfremd, da es sowohl gegen \(s_1\) als \(s_2\) teilerfremd ist. Damit ist die Regel \Go{or-eq-772-4}{(4)} bewiesen.

Ist \(s=p^{\nu}\) eine Primzahlpotenz, so bleibt, falls \(\alpha\) einer der \((p^{\nu}-p^{\nu-1})\) nicht durch \(p\) teilbaren Reste ist, \(\beta\) unter allen \(p^{\nu}\) Resten frei wählbar. Ist aber \(\alpha\) einer der \(p^{\nu-1}\) durch \(p\) teilbaren Reste, so ist \(\beta\) auf die \((p^{\nu}-p^{\nu-1})\) nicht durch \(p\) teilbaren Reste beschränkt. Man findet also:
\[\chi(p^{\nu})=p^{\nu}(p^{\nu}-p^{\nu-1})+p^{\nu-1}(p^{\nu}-p^{\nu-1})=p^{2\nu}\left(1-\frac{1}{p^{2}}\right).\tag{6}\]
Auf Grund der Regel \Go{or-eq-772-4}{(4)} ergibt sich nun sofort: Ist die Zerlegung von \(s\) in Potenzen verschiedener Primzahlen durch:
\[\EqKey{or-eq-773-7}s=p_1^{\nu_1}\cdot p_2^{\nu_2}\cdot p_3^{\nu_3}\cdots\tag{7}\] \NFolio{FR3}{295}gegeben, so ist die Anzahl \(\chi(s)\) \(\mkern-8mu\mon{s}\) inkongruenter, gegen \(s\) teilerfremder Restpaare \(\alpha\), \(\beta\) gegeben durch:
\[\EqKey{or-eq-773-8}\chi(s)=s^{2}\left(1-\frac{1}{p_1^{2}}\right)\left(1-\frac{1}{p_2^{2}}\right)\left(1-\frac{1}{p_3^{2}}\right)\cdots\tag{8}\]

Für das einzelne Paar \(\alpha\), \(\beta\) soll jetzt die Anzahl \(\mkern-8mu\mon{s}\) inkongruenter Lösungen von \Go{or-eq-771-3}{(3)} in ganzen Zahlen \(\gamma\), \(\delta\) bestimmt werden. Ist \(t\) der größte gemeinsame Teiler von \(\alpha\) und \(s\), so hat \(\gamma\) der Kongruenz:
\[\beta\gamma\equiv-1,\quad \gamma\equiv-\beta^{-1} \pmod{t}\]
zu genügen (\(\beta\) ist teilerfremd gegen \(t\)). Ist \(\gamma_0\) die kleinste positive Lösung, so haben wir im ganzen die \(s_0\) \(\mkern-8mu\mon{s}\) inkongruenten Lösungen \(\gamma_0\), \(\gamma_0+t\), \(\gamma_0+2t\), \(\cdots\), \(\gamma_0+(s_0-1)t\), wo die Anzahl \(s_0\) aus \(s=s_0\cdot t\) zu berechnen ist. Beim einzelnen \(\gamma\) hat man dann noch \(\delta\) aus:
\[\frac{\alpha}{t}\cdot\delta\equiv\frac{1+\beta\gamma}{t} \pmod{s_0}\]
zu berechnen. Da der Faktor von \(\delta\) teilerfremd zum Modul \(s_0\) ist, so hat man eine kleinste, nicht-negative Lösung \(\delta_0\), aus der man die gesamten \(\mkern-8mu\mon{s}\) inkongruenten Lösungen \(\delta_0\), \(\delta_0+s_0\), \(\delta_0+2s_0\), \(\cdots\), \(\delta_0+(t-1)s_0\) berechnet. Es handelt sich um \(t\) Lösungen, so daß wir zum Zahlenpaar \(\alpha\), \(\beta\) im ganzen \(s_0\cdot t=s\) Lösungen der Kongruenz \Go{or-eq-771-3}{(3)} erhalten. Aus \Go{or-eq-773-8}{(8)} folgt weiter: \emph{Die Kongruenz} \Go{or-eq-771-3}{(3)} \emph{hat im ganzen:}
\[s\chi(s)=s^{3}\left(1-\frac{1}{p_1^{2}}\right)\left(1-\frac{1}{p_2^{2}}\right)\left(1-\frac{1}{p_3^{2}}\right)\cdots\tag{9}\]
\(\mkern-8mu\mon{s}\) \emph{inkongruente Lösungen in ganzen Zahlen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\).} Damit ist die obere Schranke für den Index der Hauptkongruenzgruppe \(s^{\text{ter}}\) Stufe \(\mathfrak{H}_{(s)}\) gewonnen.

Es sei jetzt \(\alpha_0\), \(\beta_0\), \(\gamma_0\), \(\delta_0\) eine beliebige der \(s\cdot\chi(s)\) Lösungen der Kongruenz \Go{or-eq-771-3}{(3)}. Wir fragen, ob sich in der Modulgruppe eine Substitution findet, deren vier Koeffizienten \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) \(\mkern-8mu\mon{s}\) reduziert eben jene vier Zahlen \(\alpha_0\), \(\beta_0\), \(\gamma_0\), \(\delta_0\) liefern. Zunächst können wir leicht zwei teilerfremde Zahlen \(\alpha\), \(\beta\) angeben, die die Bedingungen:
\[\EqKey{or-eq-775-10}\alpha\equiv\alpha_0,\quad \beta\equiv\beta_0 \pmod{s}\tag{10}\]
erfüllen. Wir setzen \(\beta=\beta_0\) und bezeichnen mit \(\beta_0'\) das Produkt derjenigen Primteiler von \(\beta=\beta_0\), die nicht in \(s\) aufgehen. Dann kann man eine ganze Zahl \(a\) angeben, die der Kongruenz:
\[as\equiv 1-\alpha_0 \pmod{\beta_0'}\]
genügt. Man setze \(\alpha=\alpha_0+as\) und hat \(\alpha\equiv 1 \pmod{\beta_0'}\), so daß keiner der Primteiler, die im Produkt \(\beta_0'\) zusammengefaßt sind, in \(\alpha\) aufgeht. Haben also \(\alpha\) und \(\beta\) einen Primteiler gemein, so handelt es sich um einen Primteiler von \(\beta\), der auch in \(s\) aufgeht. Dieser Teiler von \(s\) wäre dann aber auch Teiler von \(\alpha_0\) und \(\beta_0\) gegen die Voraussetzung.

Den beiden \Go{or-eq-775-10}{(10)} befriedigenden teilerfremden Zahlen \(\alpha\), \(\beta\) gesellen wir jetzt zwei Zahlen \(\gamma'\), \(\delta'\) zu, die mit jenen die Gleichung \(\alpha\delta'-\beta\gamma'=1\) \NFolio{FR3}{296}befriedigen. Der Gleichung \(\alpha\delta-\beta\gamma=1\) genügt dann überhaupt jedes Paar:
\[\EqKey{or-eq-776-11}\gamma=\gamma'+\nu\alpha,\quad \delta=\delta'+\nu\beta,\quad \nu=0, \pm 1, \pm 2, \pm 3, \cdots\tag{11}\]
Da \(\alpha\), \(\beta\) teilerfremd sind, so hat man in \Go{or-eq-776-11}{(11)} genau \(s\) \(\mkern-8mu\mon{s}\) inkongruente Paare \(\gamma\), \(\delta\) vor sich, die man z. B. für \(\nu=0,\penalty300  1,\penalty300  2,\penalty300  \cdots,\penalty300  s-1\) gewinnt. Diese \(s\) Zahlenpaare \(\gamma\), \(\delta\) geben \(\mkern-8mu\mon{s}\) auf ihre kleinsten, nicht-negativen Reste reduziert genau \(s\) inkongruente Lösungspaare \(\gamma_0\), \(\delta_0\) der für unsere hier vorliegenden \(\alpha_0\), \(\beta_0\) angesetzten Kongruenz \Go{or-eq-771-3}{(3)}. Mehr Lösungspaare gibt es überhaupt nicht, so daß eines unserer Quadrupel \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\mkern-8mu\mon{s}\) reduziert, die vorgelegten \(\alpha_0\), \(\beta_0\), \(\gamma_0\), \(\delta_0\) wirklich liefert. \emph{Für alle \(s\chi(s)\) inkongruenten Lösungen der Kongruenz} \Go{or-eq-771-3}{(3)} \emph{gibt es somit kongruente Substitutionen in der Gruppe \(\mathfrak{G}\), so daß der Index der Hauptkongruenzgruppe \(s^{\text{ter}}\) Stufe genau gleich \(s\chi(s)\) ist und als Komplement dieses Normalteilers \(\mathfrak{H}_{(s)}\) der Gruppe \(\mathfrak{G}\) einfach „die} \(\mkern-8mu\mon{s}\) \emph{reduzierte Modulgruppe“ gelten kann, die wir durch \(\mathfrak{G}_{s\chi(s)}\) bezeichnen wollen.}

Für die nicht-homogene Modulgruppe gelten die vorstehenden Ausführungen unter geringfügigen Abänderungen sogleich mit. Da hier ein gleichzeitiger Zeichenwechsel der vier Koeffizienten ohne Änderung der Substitution statthaft ist, so heißen zwei nicht-homogene Substitutionen \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) und \(\begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix}\) \(\mkern-8mu\mon{s}\) kongruent, wenn die Kongruenzen:
\[\alpha'\equiv\pm\alpha,\quad \beta'\equiv\pm\beta,\quad \gamma'\equiv\pm\gamma,\quad \delta'\equiv\pm\delta \pmod{s}\tag{12}\]
entweder nur für die oberen oder nur für die unteren Zeichen gelten. Im Falle \(s=2\) sind zwar zwei solche Substitutionen auch im bisherigen Sinne, d. h. als nicht-homogene\Sic{157} Substitutionen, kongruent. Für alle Stufen \(s>2\) aber ergeben immer zwei \(\mkern-8mu\mon{s}\) inkongruente homogene Substitutionen die gleiche nicht-homogene Substitution. Wir notieren demnach den Satz: \emph{In der nicht-homogenen Modulgruppe \(\mathfrak{G}\) bilden die} \(\mkern-8mu\mon{s}\) \emph{mit 1 kongruenten Substitutionen einen Normalteiler des Index \(\frac{1}{2}s\chi(s)\), dessen Komplement „die} \(\mkern-8mu\mon{s}\) \emph{reduzierte nicht-homogene Modulgruppe“ \(\mathfrak{G}_{\frac{1}{2}s\chi(s)}\) der Ordnung \(\frac{1}{2}s\chi(s)\) ist. Eine Ausnahme findet nur für \(s=2\) statt, wo Index und Ordnung des Komplements gleich \(s\chi(s)\), also gleich 6, sind.}

\Head{\SecKey{2.4-s2}\HeadMark{2.4-h778}{§ 2. Transformationsgruppen und Transformationspolygone}§ 2. Transformationsgruppen und Transformationspolygone.}
Wir denken die nicht-homogene Modulgruppe, mit der wir allein weiterhin arbeiten, entsprechend der Hauptkongruenzgruppe \(s^{\text{ter}}\) Stufe in die \(\frac{1}{2}s\chi(s)\) Nebengruppen:
\[\mathfrak{G}=\mathfrak{H}_{(s)}+\mathfrak{H}_{(s)}\cdot U_1+\mathfrak{H}_{(s)}\cdot U_2+\cdots\tag{1}\]
zerlegt. Jeder Teiler von \(\mathfrak{G}\), der \(\mathfrak{H}_{(s)}\) enthält, besteht aus einer gewissen Anzahl von Nebengruppen \(\mathfrak{H}_{(s)}\), \(\mathfrak{H}_{(s)}\cdot U_i\), \(\mathfrak{H}_{(s)}\cdot U_k\), \(\cdots\), unter denen \(\mathfrak{H}_{(s)}\) selbst voransteht. Jeder solche Teiler ist demnach „arithmetisch“ erklärbar, insofern er alle Substitutionen von \(\mathfrak{G}\) umfaßt, die mit einer der Substitutionen 1, \(U_i\), \(U_k\), \(\cdots\), \(\mkern-8mu\mon{s}\) kongruent sind, und heißt in diesem \NFolio{FR3}{297}Sinne eine „Kongruenzgruppe \(s^{\text{ter}}\) Stufe“\Fn{Man kann diese Erklärung in der Weise verschärfen, daß man eine Kongruenzgruppe als „eigentlich zur \(s^{\text{ten}}\) Stufe gehörig“ bezeichnet, wenn sie nicht bereits durch Kongruenzen bezüglich eines niederen Moduls erklärbar ist.}. Es ist einleuchtend, daß die Substitutionen 1, \(U_i\), \(U_k\), \(\cdots\), deren Anzahl \(\mu\) sei, \(\mkern-8mu\mon{s}\) reduziert für sich einen Teiler \(\mathfrak{G}_{\mu}\) in der endlichen Gruppe \(\mathfrak{G}_{\frac{1}{2}s\chi(s)}\) bilden, die wir als Komplement des Normalteilers \(\mathfrak{H}_{(s)}\) einführten und auch als die \(\mkern-8mu\mon{s}\) reduzierte Modulgruppe erklären konnten. Aus der Ordnung \(\mu\) dieses Teilers aber berechnet sich leicht der Index der fraglichen Kongruenzgruppe als Teilers von \(\mathfrak{G}\) zu \(\frac{1}{2}s\chi(s)\cdot\mu^{-1}\). Weiter sieht man, daß auch umgekehrt jedem Teiler \(\mathfrak{G}_{\mu}\) von \(\mathfrak{G}_{\frac{1}{2}s\chi(s)}\) eine Kongruenzgruppe \(s^{\text{ter}}\) Stufe des Index \(\frac{1}{2}s\chi(s)\cdot\mu^{-1}\) in \(\mathfrak{G}\) entspricht, bestehend aus allen Substitutionen von \(\mathfrak{G}\), die \(\mkern-8mu\mon{s}\) mit denen von \(\mathfrak{G}_{\mu}\) kongruent sind. Die Aufsuchung aller Kongruenzgruppen ist also im Grunde geleistet, wenn man die endliche Gruppe \(\mathfrak{G}_{\frac{1}{2}s\chi(s)}\) in alle ihre Teiler zerlegt hat.

Eine besondere Art von Kongruenzgruppen \(s^{\text{ter}}\) Stufe tritt bei den „Transformationen \(s^{\text{ten}}\) Grades“ der in \GoV{II}{or-f-FR2-84}{II, 84} als Invariante der Modulgruppe eingeführten Modulfunktion \(J(\omega)\) auf. Unter diesen (gleich allgemeiner zu betrachtenden) Transformationen \(s^{\text{ten}}\) Grades bezeichnet man insbesondere als „erste Haupttransformation“ den Ersatz von \(\omega\) durch \(s\cdot\omega\). Führen wir diesen Ersatz aus, so gelangen wir zur „transformierten Invariante“:
\[\EqKey{or-eq-780-2}J'(\omega)=J(s\omega).\tag{2}\]
Damit eine Substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) der Gruppe \(\mathfrak{G}\) diese transformierte Funktion in sich überführt:
\[J\left(s\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)=J\left(\frac{\alpha(s\omega)+\beta s}{\gamma\cdot s^{-1}(s\omega)+\delta}\right)=J(s\omega)\]
ist nach den Grundeigenschaften von \(J(\omega)\) (vgl. \GoV{II}{or-f-FR2-85}{II, 85}) hinreichend und notwendig, daß \(\gamma\equiv 0 \pmod{s}\) zutrifft. \emph{Die durch die erste Haupttransformation \(s^{\text{ten}}\) Grades gewonnene Funktion} \Go{or-eq-780-2}{(2)} \emph{ist eine Invariante der durch:}
\[\EqKey{or-eq-780-3}\gamma\equiv 0 \pmod{s}\tag{3}\]
\emph{erklärten Kongruenzgruppe \(s^{\text{ter}}\) Stufe, die demnach eine „Transformationsgruppe \(s^{\text{ter}}\) Stufe“ heißen soll: \(J(s\omega)\) heißt entsprechend eine „Modulfunktion \(s^{\text{ter}}\) Stufe“.} Der zu dieser Kongruenzgruppe gehörende Teiler \(\mathfrak{G}_{\mu}\) umfaßt die Substitutionen der Gestalt:
\[V\equiv\begin{pmatrix} \alpha, & \beta \\ 0, & \alpha^{-1} \end{pmatrix} \pmod{s},\tag{4}\]
wo \(\alpha\) ein beliebiger der gegen \(s\) teilerfremden \(\varphi(s)\) Reste ist und \(\beta\) irgend einer der \(s\) inkongruenten Reste sein darf. Da je zwei Paare \(\alpha\), \(\beta\) und \(-\alpha\), \(-\beta\) dasselbe \(V\) liefern, so ist die Ordnung \(\mu\) des Teilers für \(s>2\) gleich \(\frac{1}{2}s\varphi(s)\), für \(s=2\) aber selbst gleich 2. Es folgt der \NFolio{FR3}{298}Satz: \emph{Die durch} \Go{or-eq-780-3}{(3)} \emph{erklärte Kongruenzgruppe \(s^{\text{ter}}\) Stufe hat als Teiler der Gesamtgruppe in allen Fällen den Index \(\psi(s)\), wo \(\psi(s)\) als Quotient der in} \Go{or-eq-773-8}{(8)} \Go{or-f-FR3-295}{S. 295} \emph{gegebenen Anzahl \(\chi(s)\) und der Anzahl \(\varphi(s)\) der gegen \(s\) teilerfremden Reste aus der Faktorenzerlegung} \Go{or-eq-773-7}{(7)} \Go{or-f-FR3-294}{S. 294} \emph{von \(s\) nach der Regel:}
\[\psi(s)=s\left(1+\frac{1}{p_1}\right)\left(1+\frac{1}{p_2}\right)\left(1+\frac{1}{p_3}\right)\cdots\tag{5}\]
\emph{zu berechnen ist.}

Auch alle mit der fraglichen Kongruenzgruppe \(s^{\text{ter}}\) Stufe konjugierten Teiler der Modulgruppe \(\mathfrak{G}\) sollen „Transformationsgruppen \(s^{\text{ter}}\) Stufe“ heißen. Wir nennen zunächst die durch die Forderung:
\[\beta\equiv 0 \pmod{s}\tag{6}\]
erklärte Kongruenzgruppe, zu der als Invariante die Funktion:
\[J'(\omega)=J\left(\frac{\omega}{s}\right)\tag{7}\]
gehört. Man sagt, diese Funktion gehe aus \(J(\omega)\) durch die „zweite Haupttransformation \(s^{\text{ten}}\) Grades“ hervor.

Die durch die Kongruenz \Go{or-eq-780-3}{(3)} erklärte Transformationsgruppe möge durch \(\mathfrak{T}\) bezeichnet werden. Wir denken um den „DB“ der Gesamtgruppe \(\mathfrak{G}\) einen „DB“ für den Teiler \(\mathfrak{T}\) des Index \(\psi(s)\) eingegrenzt, der sich aus \(\psi(s)\) Dreieckspaaren der \(\omega\)-Halbebene aufbaut und als ein Kreisbogenpolygon kurz das „Transformationspolygon \(s^{\text{ter}}\) Stufe“ genannt und mit \(\mathbf{T}\) bezeichnet werden soll. Die \(\psi(s)\) Dreieckspaare von \(\mathbf{T}\) mögen aus dem „DB“ von \(\mathfrak{G}\) durch die \(\psi(s)\) Substitutionen 1, \(U_1\), \(U_2\), \(\cdots\), \(U_{\psi-1}\) hervorgehen. Jedes Dreieckspaar der Halbebene ist dann bezüglich \(\mathfrak{T}\) mit einem und nur einem jener \(\psi(s)\) Paare äquivalent; wir gelangen zur Zerlegung von \(\mathfrak{G}\) in \(\mathfrak{T}\) und die zugehörigen Nebengruppen:
\[\mathfrak{G}=\mathfrak{T}+\mathfrak{T}\cdot U_1+\mathfrak{T}\cdot U_2+\cdots+\mathfrak{T}\cdot U_{\psi-1}.\tag{8}\]
Alle Substitutionen der einzelnen Nebengruppe transformieren \(\mathfrak{T}\) in einen und denselben konjugierten Teiler. Man gelangt zu dem Satze: \emph{Man erhält bereits alle mit \(\mathfrak{T}\) konjugierten Teiler von \(\mathfrak{G}\) in der Reihe:}
\[\EqKey{or-eq-782-9}\mathfrak{T},\quad U_1^{-1}\cdot\mathfrak{T}\cdot U_1,\quad U_2^{-1}\cdot\mathfrak{T}\cdot U_2, \cdots, U_{\psi-1}^{-1}\cdot\mathfrak{T}\cdot U_{\psi-1};\tag{9}\]
\emph{diesen Teilern gehören als Invarianten die \(\psi(s)\) Funktionen:}
\[\EqKey{or-eq-782-10}J(s\omega),\quad J\left(sU_1(\omega)\right),\quad J\left(sU_2(\omega)\right), \cdots, J\left(sU_{\psi-1}(\omega)\right)\tag{10}\]
\emph{an.} Keine zwei dieser Funktionen \(J\left(sU_i(\omega)\right)\) und \(J\left(sU_k(\omega)\right)\) mit \(i\neq k\) sind identisch, da \(U_k\cdot U_i^{-1}\) nicht dem Teiler \(\mathfrak{T}\) angehört. Daraus folgt aber noch nicht, daß die \(\psi(s)\) konjugierten Teiler \Go{or-eq-782-9}{(9)} durchweg verschieden sind\Fn{Jedoch zeigt man dies sehr leicht, wenn \(s\) weder durch 4 noch durch 9 teilbar ist.}.

Der genaueren Untersuchung des Transformationspolygons \(\mathbf{T}\) sind folgende Ausführungen vorauszuschicken: Man nennt allgemein den Übergang von \(\omega\) zu:
\[\EqKey{or-eq-783-11}\omega'=\frac{a\omega+b}{c\omega+d},\quad ad-bc=s\tag{11}\] \NFolio{FR3}{299}eine „Transformation \(s^{\text{ten}}\) Grades“, wenn \(a\), \(b\), \(c\), \(d\) vier ganze rationale Zahlen der Determinante \(s\) sind. Haben die vier ganzen Zahlen \(a\), \(b\), \(c\), \(d\) keinen gemeinsamen Teiler, so spricht man von einer „eigentlichen“ Transformation \(s^{\text{ten}}\) Grades. Liegt ein größter gemeinsamer Teiler \(t>1\) vor, so handelt es sich um eine „uneigentliche“ Transformation \(s^{\text{ten}}\) Grades, die dann im eigentlichen Sinne zum Grade \(\frac{s}{t^{2}}\) gehört.

Durch Ausübung der Transformation \(s^{\text{ten}}\) Grades \Go{or-eq-783-11}{(11)} geht \(J(\omega)\) in die „transformierte Funktion“:
\[J(\omega')=J'(\omega)=J\left(\frac{a\omega+b}{c\omega+d}\right)\tag{12}\]
über. Aus der Grundeigenschaft von \(J(\omega)\) als Invariante von \(\mathfrak{G}\) aber folgt, daß mit der Transformation \Go{or-eq-783-11}{(11)} die gesamten Transformationen:
\[\EqKey{or-eq-784-13}\frac{a'\omega+b'}{c'\omega+d'}=V\left(\frac{a\omega+b}{c\omega+d}\right)=\frac{(\alpha a+\beta c)\omega+(\alpha b+\beta d)}{(\gamma a+\delta c)\omega+(\gamma b+\delta d)},\tag{13}\]
wo \(V\) die Gruppe \(\mathfrak{G}\) durchläuft, eine und dieselbe transformierte Funktion \(J'(\omega)\) liefern. Unter diesen unendlich vielen Transformationen, die übrigens den eben mit \(t\) bezeichneten Teiler gemein haben, wollen wir eine als den „Repräsentanten“ aller auswählen. Wir bezeichnen den positiv genommenen größten gemeinsamen Teiler von \(a\) und \(c\) durch \(a''\) und berechnen eine weitere positive ganze Zahl \(d''\) aus:
\[a''.d''=s,\tag{14}\]
da \(a''\) zufolge der zweiten Gleichung \Go{or-eq-783-11}{(11)} in \(s\) aufgeht. Für die Substitution \(V\) schreiben wir:
\[\gamma=-\frac{c}{a''},\quad \delta=\frac{a}{a''}\]
vor, so daß wir in \(\gamma\) und \(\delta\) zwei teilerfremde ganze Zahlen haben. Eine erste zugehörige Substitution \(V\) habe \(\alpha_0\) und \(\beta_0\) zum ersten und zweiten Koeffizienten. Für alle weiteren \(V\) mit diesen \(\gamma\), \(\delta\) haben wir dann:
\[\alpha=\alpha_0+\nu\gamma,\quad \beta=\beta_0+\nu\delta,\quad \nu=0, \pm 1, \pm 2, \pm 3, \cdots\]
Für die Transformation \Go{or-eq-784-13}{(13)} folgt:
\[a'=a'',\quad b'=(\alpha_0b+\beta_0d)+\nu d'',\quad c'=0,\quad d'=d''.\]
Nun ist endlich \(\nu\) in einer und nur einer Art so zu bestimmen, daß \(0\leqq b'<d''\) zutrifft. Das Ergebnis kleiden wir in die Gestalt: \emph{Man gewinnt bereits alle durch (eigentliche und uneigentliche) Transformation \(s^{\text{ten}}\) Grades herstellbare Funktionen \(J'(\omega)\), wenn man sich auf die folgenden Funktionen beschränkt:}
\[\EqKey{or-eq-784-15}J\left(\frac{a\omega+b}{d}\right),\quad a\cdot d=s,\quad 0\leqq b<d,\tag{15}\]
\emph{wo alle Zerlegungen von \(s\) in zwei positive rationale ganze Zahlen \(a\), \(d\) zuzulassen sind und bei jeder Zerlegung \(b\) die Zahlen 0, 1, 2, \(\cdots\), \(d-1\) zu durchlaufen hat.}

\NFolio{FR3}{300}Wie man sieht, ist die Anzahl der Funktionen \Go{or-eq-784-15}{(15)} gleich der „Teilersumme“ von \(s\), die durch das Symbol \(\Phi(s)\) bezeichnet werden soll. Diese \(\Phi(s)\) Funktionen \Go{or-eq-784-15}{(15)} sind nun in der Tat auch durchweg verschieden. Soll nämlich für zwei Funktionen der Gestalt \Go{or-eq-784-15}{(15)} eine Gleichung:
\[\frac{a'\omega+b'}{d'}=V\left(\frac{a\omega+b}{d}\right)=\frac{\alpha a\omega+(\alpha b+\beta d)}{\gamma a\omega+(\gamma b+\delta d)}\]
in \(\omega\) identisch gelten, so folgt leicht \(V=1\), \(a'=a\), \(b'=b\), \(d'=d\). \emph{Fügt man alle Transformationen \(s^{\text{ten}}\) Grades, die die gleiche transformierte Funktion \(J'(\omega)\) liefern, in eine Klasse zusammen, so gibt es nur \(\Phi(s)\) verschiedene Klassen, die durch die \(\Phi(s)\) Transformationen:}
\[\EqKey{or-eq-785-16}\omega'=\frac{a\omega+b}{d},\quad ad=s,\quad 0\leqq b<d\tag{16}\]
\emph{repräsentierbar sind.}

Eine eigentliche Transformation \(s^{\text{ten}}\) Grades liegt vor, wenn \(a\), \(b\), \(d\) teilerfremd sind. Jeder der \(\psi(s)\) verschiedenen in \Go{or-eq-782-10}{(10)} vorliegenden eigentlichen Transformationen \(s^{\text{ten}}\) Grades \(s\cdot U_k\)\Fn{Schon der dritte und vierte Koeffizient von \(s\cdot U_k\) sind teilerfremd.} entspricht demnach eindeutig eine Transformation \Go{or-eq-785-16}{(16)} mit teilerfremden \(a\), \(b\), \(d\). \emph{Umgekehrt ist aber auch jede durch eigentliche Transformation \(s^{\text{ten}}\) Grades gewinnbare Funktion} \Go{or-eq-784-15}{(15)} \emph{mit einer bestimmten unter den \(\psi(s)\) Funktionen} \Go{or-eq-782-10}{(10)} \emph{identisch.} Daß die einzelne Funktion \Go{or-eq-784-15}{(15)} mit teilerfremden \(a\), \(b\), \(d\) höchstens mit einer Funktion \Go{or-eq-782-10}{(10)} identisch sein kann, ist deshalb einleuchtend, weil die \(\psi(s)\) Funktionen \Go{or-eq-782-10}{(10)} durchweg verschieden sind. Daß sie aber auch wirklich mit einer identisch ist, folgt aus der Existenz zweier Substitutionen \(V\), \(V'\) der Gruppe \(\mathfrak{G}\), die die Gleichung:
\[\EqKey{or-eq-786-17}V\left(\frac{a\omega+b}{d}\right)=sV'(\omega)\tag{17}\]
identisch befriedigen. Von dieser Existenz überzeugt man sich so: Wir schreiben die Gleichung \Go{or-eq-786-17}{(17)}, die für \(V\) und \(V'\) zu lösen ist, explizite:
\[V\left(\frac{a\omega+b}{d}\right)=\frac{\alpha a\omega+(\alpha b+\beta d)}{\gamma a\omega+(\gamma b+\delta d)}=\frac{s\alpha'\omega+s\beta'}{\gamma'\omega+\delta'}.\]
Es hat also zunächst zu gelten:
\[\EqKey{or-eq-786-18}\alpha a\equiv 0,\quad \alpha b+\beta d\equiv 0 \pmod{s}.\tag{18}\]
Ist \(\tau\) der größte gemeinsame Teiler von \(a\) und \(b\), so kann man Paare von ganzen Zahlen \(c'\) und \(d'\) angeben, die die Gleichung:
\[\EqKey{or-eq-786-19}ad'-bc'=\tau\tag{19}\]
befriedigen. Ist \(c_0'\) und \(d_0'\) eines dieser Paare, so gewinnt man alle in der Gestalt:
\[c'=c_0'+\nu\frac{a}{\tau},\quad d'=d_0'+\nu\frac{b}{\tau},\quad \nu=0, \pm 1, \pm 2, \cdots\] \NFolio{FR3}{301}Man kann \(\nu\) so wählen, daß \(c'\) teilerfremd gegen \(\tau\) wird. Es ist nämlich überhaupt jedes \(c'\) als Lösung von \Go{or-eq-786-19}{(19)} sicher teilerfremd gegen diejenigen Primteiler von \(\tau\), die auch in \(\frac{a}{\tau}\) aufgehen. Lassen wir sie fort, so bleibe von \(\tau\) nur noch der Faktor \(\tau_0\), der dann teilerfremd gegen \(\frac{a}{\tau}\) ist. Dann aber können wir \(\nu\) so bestimmen, daß z. B. die Kongruenz:
\[c'=c_0\Sic{158}+\nu\frac{a}{\tau}\equiv 1 \pmod{\tau_0}\]
gilt, da (wie eben festgestellt) der Faktor \(\frac{a}{\tau}\) von \(\nu\) teilerfremd zum Modul \(\tau_0\) ist. Dieses \(c'\) ist dann auch zu \(\tau_0\), also zu \(\tau\) teilerfremd. Man setze nun:
\[\alpha=c'd,\quad \beta=\tau=ad'-bc',\]
womit zwei teilerfremde \(\alpha\), \(\beta\) gewonnen sind; denn auch \(d\) ist teilerfremd gegen \(\tau\), da wir eine eigentliche Transformation \(s^{\text{ten}}\) Grades wählten. Diese beiden Zahlen genügen nun tatsächlich der Forderung \Go{or-eq-786-18}{(18)}. Wir gesellen ihnen irgend zwei die Bedingung \(\alpha\delta-\beta\gamma=1\) befriedigende rationale ganze \(\gamma\), \(\delta\) zu und schreiben entsprechend den erfüllten Bedingungen \Go{or-eq-786-18}{(18)}:
\[\alpha a=s\alpha',\quad \alpha b+\beta d=s\beta',\quad \gamma a=\gamma',\quad \gamma b+\delta d=\delta'.\]
Dann ist auch \(\alpha'\delta'-\beta'\gamma'=1\), und die Gleichung \Go{or-eq-786-17}{(17)} ist verwirklicht.

Es besteht hiernach der Satz: \emph{Unter allen \(\Phi(s)\) eigentlichen und uneigentlichen Transformationen \(s^{\text{ten}}\) Grades gehören genau \(\psi(s)\) Transformationen eigentlich diesem Grade \(s\) an.} Ist \(t^{2}\) irgend ein quadratischer Teiler von \(s\), so gilt die entsprechende Aussage für die Transformationen des Grades \(\frac{s}{t^{2}}\), die als uneigentliche auch zum Grade \(s\) gehören. Da andererseits jede Transformation \(s^{\text{ten}}\) Grades als eigentliche zu einem Grade \(\frac{s}{t^{2}}\) gehört, ergibt sich für die Gesamtzahl \(\Phi(s)\), also für die Teilersumme von \(s\), die Darstellung:
\[\EqKey{or-eq-787-20}\Phi(s)=\sum_{t}\psi\left(\frac{s}{t^{2}}\right),\tag{20}\]
wo sich die Summe auf alle quadratischen Teiler \(t^{2}\) von \(s\) bezieht\Fn{Ist \(s\) rein quadratisch, so ist auch \(t=\sqrt{s}\) zuzulassen, wobei \(\psi(1)=1\) zu setzen ist. Übrigens ist die Relation \Go{or-eq-787-20}{(20)} leicht direkt zu zeigen. Man beachte, daß, wenn die Zerlegung von \(s\) in Primzahlpotenzen durch \(s=p_1^{\nu_1}\cdot p_2^{\nu_2}\cdots\) gegeben ist, für die Teilersumme die Darstellung gilt: \[\Phi(s)=(1+p_1+p_1^{2}+\cdots+p_1^{\nu_1})(1+p_2+p_2^{2}+\cdots+p_2^{\nu_2})\cdots,\] während durch: \[(p_1^{\nu_1-1}+p_1^{\nu_1})(p_2^{\nu_2-1}+p_2^{\nu_2})\cdots=\psi(s)\] die Summe aller derjenigen Teiler von \(s\) gegeben ist, die nicht bereits in einer der Zahlen \(\frac{s}{t^{2}}\) mit \(t>1\) aufgehen.}.

\NFolio{FR3}{302}Es ist jetzt möglich, das Geschlecht \(p\) des Transformationspolygons \(\mathbf{T}\) zu berechnen. Diese wichtige dem Polygon eigentümliche Zahl erklären wir so: Das Polygon \(\mathbf{T}\), dessen Randpunkte zu Paaren bezüglich der Gruppe \(\mathfrak{T}\) äquivalent sind, wird durch die Funktion \(J(\omega)\) auf eine \(\psi(s)\)-blättrige geschlossene \Sp{Riemann}sche Fläche über der \(J\)-Ebene abgebildet, falls wir einander entsprechende Randpunkte von \(\mathbf{T}\) beim Abbild verschmelzen. Das Geschlecht \(p\) dieser Fläche werde auch als Geschlecht des Polygons \(\mathbf{T}\) bezeichnet. Aus der Abbildung eines Dreieckspaares auf die \(J\)-Ebene (vgl. \GoV{II}{or-f-FR2-84}{II, 84} ff.) folgt, daß die Fläche nur an den drei Stellen \(J=0\), 1 und \(\infty\) verzweigt sein kann. Das Geschlecht \(p\) aber berechnet man nach der bekannten Formel \GoV{II}{or-eq-292-5}{(5)} in \GoV{II}{or-f-FR2-112}{II, 112}, der wir hier die Gestalt verleihen:
\[\EqKey{or-eq-788-21}p(s)=-\psi(s)+1+\sum\frac{\varkappa-1}{2},\tag{21}\]
wo sich die Summe auf alle Verzweigungspunkte bezieht und \(\varkappa\) die Anzahl der im einzelnen zusammenhängenden Blätter ist. Der Bestimmung der Anzahlen \(\varkappa\) dient folgende Betrachtung:

Ein einzelnes Blatt der Fläche gehöre zum Dreieckspaare von \(\mathbf{T}\), das durch die Substitution \(U(\omega)\) aus dem „DB“ von \(\mathfrak{G}\) hervorgeht. Dieses Blatt gehört alsdann zur Transformation \(s\cdot U(\omega)\). Umlaufen wir von hieraus den Verzweigungspunkt \(J=\infty\) wiederholt, so reihen sich die Blätter der Transformationen:
\[s\cdot U(\omega+1),\quad s\cdot U(\omega+2),\quad s\cdot U(\omega+3), \cdots\]
an. Ist \(s\cdot U(\omega+\varkappa)\) die erste Transformation dieser Reihe, die in die Klasse von \(s\cdot U(\omega)\) gehört, so sind hier gerade \(\varkappa\) Blätter miteinander verzweigt. Zur Berechnung der für \(J=\infty\) eintretenden Anzahlen \(\varkappa\) benutzt man besser die Repräsentanten \Go{or-eq-785-16}{(16)}. Welches ist also die kleinste positive Zahl \(\varkappa\), für die eine Gleichung:
\[\frac{a(\omega+\varkappa)+b}{d}=V\left(\frac{a\omega+b}{d}\right)=\frac{\alpha a\omega+(\alpha b+\beta d)}{\gamma a\omega+(\gamma b+\delta d)}\]
in \(\omega\) identisch befriedigende Substitution \(V\) in \(\mathfrak{G}\) existiert? Es folgt:
\[\gamma=0,\quad \alpha=\delta=1,\quad a\varkappa=\beta d.\]
Haben \(a\) und \(d\) den größten gemeinsamen Teiler \(\tau\), so gelangen wir zum kleinsten \(\varkappa\) für:
\[\beta=\frac{a}{\tau},\quad \varkappa=\frac{d}{\tau}.\]
Der Verzweigungspunkt ist also \(\frac{d}{\tau}\)-blättrig. Um beim einzelnen \(d\) alle eigentlichen Transformationen \(s^{\text{ten}}\) Grades \Go{or-eq-785-16}{(16)} zu sammeln, haben wir \(a=\frac{s}{d}\) zu setzen und für \(b\) alle gegen \(\tau\) teilerfremden ganzen Zahlen des Intervalls \(0\leqq b<d\) zuzulassen, also im ganzen \(\frac{d}{\tau}\varphi(\tau)\) Zahlen \(b\). \NFolio{FR3}{303}Diese \(\frac{d}{\tau}\varphi(\tau)\) Repräsentanten \Go{or-eq-785-16}{(16)} liefern ebenso viele Blätter der Fläche, die zu je \(\frac{d}{\tau}\) miteinander verzweigt sind und also \(\varphi(\tau)\) Verzweigungspunkte zu je \(\frac{d}{\tau}\) Blättern ergeben. Man erschöpft alle \(\psi(s)\) Blätter, wenn man \(d\) aller\Sic{159} Teiler von \(s\), unter Einschluß von 1 und \(s\) durchlaufen läßt. Es stellt sich hiernach die Gleichung ein:
\[\EqKey{or-eq-789-22}\psi(s)=\sum_{d}\frac{d}{\tau}\varphi(\tau),\tag{22}\]
wo sich die Summe auf alle Teiler \(d\) von \(s\) bezieht und \(\tau\) den größten gemeinsamen Faktor von \(d\) und \(a=s\cdot d^{-1}\) darstellt\Fn{Die Regel \Go{or-eq-789-22}{(22)} ist auch leicht direkt beweisbar. Man bewährt sie zunächst für Primzahlpotenzen \(s=p^{\nu}\) und sodann auf Grund der für teilerfremde \(s_1\), \(s_2\) geltenden Gesetze: \[\varphi(s_1\cdot s_2)=\varphi(s_1)\cdot\varphi(s_2),\quad \psi(s_1\cdot s_2)=\psi(s_1)\cdot\psi(s_2)\] induktiv für beliebige \(s\).}.

Bei \(J=1\) verlaufen die Blätter entweder isoliert oder sie hängen zu Paaren zusammen. Den Umlauf um diese Stelle aber vermittelt die Substitution \(\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix}\) von \(\mathfrak{G}\). Das zum einzelnen Repräsentanten \Go{or-eq-785-16}{(16)} gehörende Blatt verläuft also dann und nur dann isoliert, falls eine Substitution \(V\) der Gruppe \(\mathfrak{G}\) entnommen werden kann, für die:
\[\EqKey{or-eq-790-23}\frac{b\omega-a}{d\omega}=V\left(\frac{a\omega+b}{d}\right)=\frac{\alpha a\omega+(\alpha b+\beta d)}{\gamma a\omega+(\gamma b+\delta d)}\tag{23}\]
in \(\omega\) identisch gilt. Wir folgern:
\[\EqKey{or-eq-790-24}\alpha a=b,\quad \alpha b+\beta d=-a,\quad \gamma a=d,\quad \gamma b+\delta d=0.\tag{24}\]
Wäre \(\alpha=0\), so wäre \(b=0\), \(\delta=0\), \(\gamma=1\), \(a=d=\sqrt{s}\), und wir hätten keine eigentliche Transformation \(s^{\text{ten}}\) Grades. Also ist \(\alpha\neq 0\) und wegen der dritten Gleichung \Go{or-eq-790-24}{(24)} auch \(\gamma\neq 0\). Da hiernach \(a\) in \(b\) und \(d\) zugleich aufgeht, so ist \(a=1\), \(d=s\), und man hat:
\[\alpha=b,\quad \gamma=s,\quad \delta=-b,\quad -s\beta=b^{2}+1.\]
Es muß also \(b\) die Kongruenz:
\[b^{2}\equiv-1 \pmod{s}\tag{25}\]
befriedigen. Hat diese \(\lambda(s)\) inkongruente Lösungen, so finden wir genau \(\lambda(s)\) Repräsentanten \Go{or-eq-785-16}{(16)}, für die eine \Go{or-eq-790-23}{(23)} befriedigende Substitution \(V\) existiert. Also laufen \(\lambda(s)\) Blätter bei \(J=1\) isoliert, und die übrigen liefern \(\frac{1}{2}(\psi-\lambda)\) zweiblättrige Verzweigungspunkte.

Bei \(J=0\) verlaufen die Blätter entweder isoliert, oder sie sind zu dreien verzweigt. Da der Umlauf um diese Stelle durch die Substitution \(\begin{pmatrix} 1, & 1 \\ -1, & 0 \end{pmatrix}\) vermittelt wird, so ist das zur Transformation \Go{or-eq-785-16}{(16)} \NFolio{FR3}{304}gehörende Blatt isoliert, falls es in der Gruppe \(\mathfrak{G}\) eine Substitution \(V\) gibt, die die Gleichung:
\[\frac{(a-b)\omega+a}{-d\omega}=V\left(\frac{a\omega+b}{d}\right)=\frac{\alpha a\omega+(\alpha b+\beta d)}{\gamma a\omega+(\gamma b+\delta d)}\tag{26}\]
in \(\omega\) identisch befriedigt. Man folgert jetzt:
\[\EqKey{or-eq-791-27}\alpha a=a-b,\quad \alpha b+\beta d=a,\quad \gamma a=-d,\quad \gamma b+\delta d=0.\tag{27}\]
Wäre \(\delta=0\), so würde folgen \(\gamma=-1\), \(a=d=\sqrt{s}\), \(b=0\), was ausgeschlossen ist. Es folgt:
\[\gamma\neq 0,\quad \delta\neq 0,\quad \gamma a=-d,\quad b=a(1-\alpha).\]
Also geht \(a\) in \(b\) und \(d\) auf, so daß wir wieder \(a=1\), \(d=s\) finden. Die Gleichungen \Go{or-eq-791-27}{(27)} rechnen sich um auf:
\[\alpha=1-b,\quad \gamma=-s,\quad \delta=b,\quad s\beta=b^{2}-b+1.\]
Wie oben erkennen wir den Satz: \emph{Hat die Kongruenz:}
\[b^{2}-b+1\equiv 0 \pmod{s}\tag{28}\]
\emph{im ganzen \(\mu(s)\mon{s}\) inkongruente Lösungen, so verlaufen bei \(J=0\) auf der \(\psi\)-blättrigen Riemannschen Fläche \(\mu(s)\) Blätter isoliert, während die übrigen \(\frac{1}{3}(\psi-\mu)\) dreiblättrige Verzweigungspunkte liefern.}

Für die Zahl \(p(s)\) ergibt sich aus \Go{or-eq-788-21}{(21)}:
\[\begin{aligned} p(s)=-\psi(s)+1&+\frac{1}{4}\left(\psi(s)-\lambda(s)\right)+\frac{1}{3}\left(\psi(s)-\mu(s)\right)\\ &+\frac{1}{2}\sum_{d}\left(\frac{d}{\tau}-1\right)\varphi(\tau),\end{aligned}\]
wo die Summe dieselbe Bedeutung wie in \Go{or-eq-789-22}{(22)} hat. Auf Grund dieser Relation \Go{or-eq-789-22}{(22)} läßt sich die rechte Seite der letzten Gleichung erheblich vereinfachen. Man gelangt zu dem Satze: \emph{Das Geschlecht \(p(s)\) des Transformationspolygons \(\mathbf{T}\) der \(s^{\text{ten}}\) Stufe ist gegeben durch:}
\[\EqKey{or-eq-792-29}p(s)=1+\frac{1}{12}\psi(s)-\frac{1}{4}\lambda(s)-\frac{1}{3}\mu(s)-\frac{1}{2}\sum_{d}\varphi(\tau).\tag{29}\]
Für die Werte \(s\) bis \(s=72\) entnehme man die zugehörigen \(p\) aus der Tabelle:
\[\begin{aligned} p&=0,\quad s=2, 3, 4, 5, 6, 7, 8, 9, 10, 12, 13, 16, 18, 25.\\ p&=1,\quad s=11, 14, 15, 17, 19, 20, 21, 24, 27. 32, 36, 49.\\ p&=2,\quad s=22, 23, 26, 28, 29, 31, 37, 50.\\ p&=3,\quad s=30, 33, 34, 35, 39, 40, 41, 43, 45, 48, 64.\\ p&=4,\quad s=38, 44, 47, 53, 54, 61.\\ p&=5,\quad s=42, 46, 51, 52, 55, 56, 57, 59, 63, 65, 67, 72.\\ p&=6,\quad s=58, 71.\\ p&=7,\quad s=60, 62, 68, 69.\\ p&=9,\quad s=66, 70.\end{aligned}\]

\NFolio{FR3}{305}\Head{\SecKey{2.4-s3}\HeadMark{2.4-h793}{§ 3. Klassengruppen und Klassenpolygone}§ 3. Klassengruppen und Klassenpolygone.}
Der Zusammenhang der vorstehenden Entwicklungen mit der Theorie der quadratischen Formen kommt erst bei einer gewissen Erweiterung der Transformationsgruppen zur Geltung. Wir verstehen unter \(\mathfrak{T}\) und \(\mathfrak{T}'\) die bei der \(s^{\text{ten}}\) Stufe durch \(\gamma\equiv 0 \pmod{s}\) bzw. \(\beta\equiv 0 \pmod{s}\) erklärten Transformationsgruppen und unter \(\mathbf{T}\) und \(\mathbf{T}'\) die zugehörigen Transformationspolygone. Beide Gruppen und ebenso ihre Polygone werden durch die Substitution \(T=\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix}\) ineinander transformiert. Die Substitutionen von \(\mathfrak{T}\) mögen durch \(V\), die von \(\mathfrak{T}'\) durch \(V'\) bezeichnet werden. Unter \(W\) und \(W'\) verstehen wir die folgenden, \emph{nicht} in der Modulgruppe \(\mathfrak{G}\) enthaltenen elliptischen Substitutionen der Periode 2:
\[\EqKey{or-eq-794-1}\omega'=W(\omega)=\frac{-1}{s\omega},\quad \omega'=W'(\omega)=-\frac{s}{\omega}.\tag{1}\]
Es besteht die grundlegende Tatsache: \emph{Die Transformationsgruppen \(\mathfrak{T}\) und \(\mathfrak{T}'\) und damit auch ihre Polygone \(\mathbf{T}\) und \(\mathbf{T}'\) werden durch die Substitutionen \(W\) bzw. \(W'\) in sich transformiert}\Fn{Die Transformierbarkeit von \(\mathbf{T}'\) durch \(W'\) in sich wurde von \Sp{Klein} bereits bei seinen ersten Untersuchungen über Modulargleichungen funktionentheoretisch ausgewertet. Man vgl. \Sp{Klein}, Math. Ann. Bd. 14, S. 142 oder „Werke“ III, 45.}:
\[\EqKey{or-eq-794-2}W\cdot\mathfrak{T}\cdot W^{-1}=\mathfrak{T},\quad W'\cdot\mathfrak{T}'\cdot W'^{-1}=\mathfrak{T}'.\tag{2}\]
Eine Substitution \(V=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) wird nämlich durch \(W\) in:
\[W\cdot V\cdot W^{-1}=\begin{pmatrix} \delta, & -\gamma s^{-1} \\ -\beta s, & \alpha \end{pmatrix}\]
transformiert, die wegen \(\gamma\equiv 0 \pmod{s}\) ganzzahlig ist und einen durch \(s\) teilbaren dritten Koeffizienten besitzt. Genau so zeigt man die zweite Gleichung \Go{or-eq-794-2}{(2)}.

Da zufolge \Go{or-eq-794-2}{(2)} die Gruppe \(\mathfrak{T}\) mit \(W\) und die Gruppe \(\mathfrak{T}'\) mit \(W'\) vertauschbar sind:
\[W\cdot\mathfrak{T}=\mathfrak{T}\cdot W,\quad W'\cdot\mathfrak{T}'=\mathfrak{T}'\cdot W',\]
so folgt weiter der Satz: \emph{Die Gruppen \(\mathfrak{T}\) und \(\mathfrak{T}'\) sind durch Zusatz von \(W\) bzw. \(W'\) erweiterungsfähig zu Gruppen:}
\[\mathfrak{T}+\mathfrak{T}\cdot W=\mathfrak{C},\quad \mathfrak{T}'+\mathfrak{T}'\cdot W'=\mathfrak{C}',\tag{3}\]
\emph{in denen die urspünglichen\Sic{160} Gruppen Normalteiler des Index \(2\) sind.} Diese Gruppen sollen wegen ihrer gleich hervortretenden Beziehung zu gewissen Klassen quadratischer Formen „Klassengruppen“ \(s^{\text{ter}}\) Stufe genannt und durch \(\mathfrak{C}\) und \(\mathfrak{C}'\) bezeichnet werden\Fn{Die Bezeichnung \(\mathfrak{K}\), \(\mathfrak{K}'\) ist, als anderweit verbraucht, gemieden.}. Ihre „DB“ mögen „Klassenpolygone“ \(s^{\text{ter}}\) Stufe heißen und durch \(\mathbf{C}\) und \(\mathbf{C}'\) bezeichnet werden.

Unsere Gruppen sind noch einer zweiten Erweiterung fähig. Ist \(\overline{U}\) die in \GoV{II}{or-f-FR2-80}{II, 80} eingeführte Substitution:
\[\omega'=\overline{U}(\omega)=-\overline{\omega},\tag{4}\] \NFolio{FR3}{306}die die \(\omega\)-Halbebene an der imaginären Achse spiegelt, so zeigt man für jede Substitution mit reellen Koeffizienten \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) sofort:
\[\overline{U}\cdot\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\cdot\overline{U}^{-1}=\begin{pmatrix} \alpha, & -\beta \\ -\gamma, & \delta \end{pmatrix}\cdot\]
Aus der arithmetischen Bauart unserer Gruppen folgt somit: \emph{Die Gruppen \(\mathfrak{T}\), \(\mathfrak{T}'\), \(\mathfrak{C}\), \(\mathfrak{C}'\) sind durch Zusatz von \(\overline{U}\) erweiterungsfähig zu Gruppen:}
\[\overline{\mathfrak{T}}=\mathfrak{T}+\mathfrak{T}\cdot\overline{U},\quad \overline{\mathfrak{T}}'=\mathfrak{T}'+\mathfrak{T}'\cdot\overline{U},\quad \overline{\mathfrak{C}}=\mathfrak{C}+\mathfrak{C}\cdot\overline{U},\quad \overline{\mathfrak{C}}'=\mathfrak{C}'+\mathfrak{C}'\cdot\overline{U},\tag{5}\]
\emph{in denen jeweils die ursprünglichen Gruppen Normalteiler des Index \(2\) sind}\Fn{Vgl. die in \GoV{II}{or-f-FR2-78}{II, 78} ff. ausführlich besprochene Erweiterung der Modulgruppe \(\mathfrak{G}\) durch Zusatz von \(\overline{U}\).}. Man gelangt von \(\mathfrak{T}\) zur umfassendsten Gruppe \(\overline{\mathfrak{C}}\) auch durch Zusatz der beiden „Spiegelungen“:
\[\EqKey{or-eq-796-6}\omega'=\overline{U}(\omega)=-\overline{\omega},\quad \omega'=\overline{W}(\omega)=W\cdot\overline{U}(\omega)=\frac{1}{s\overline{\omega}},\tag{6}\]
und ebenso ergibt der Zusatz von:
\[\EqKey{or-eq-796-7}\omega'=\overline{U}(\omega)=-\overline{\omega},\quad \omega'=\overline{W}'(\omega)=W'\cdot\overline{U}(\omega)=\frac{s}{\overline{\omega}}\tag{7}\]
zur Gruppe \(\mathfrak{T}'\) die umfassendste Gruppe \(\overline{\mathfrak{C}}'\). Die Spiegelungen \(\overline{W}\) und \(\overline{W}'\) haben die Kreise um \(\omega=0\) mit den Radien \(\frac{1}{\sqrt{s}}\) bzw. \(\sqrt{s}\) zu Symmetriekreisen. Die Substitutionen \(W\) und \(W'\) stellen sich in den Spiegelungen \Go{or-eq-796-6}{(6)} und \Go{or-eq-796-7}{(7)} als Produkt dar:
\[\left\{\begin{aligned} W&=\overline{W}\cdot\overline{U},\\ W'&=\overline{W}'\cdot\overline{U}.\end{aligned}\right.\tag{8}\]

\Figs{\OneFig{FR3_306.2}{2}}
Diese Angaben sind für die Gestalt des Klassenpolygons wichtig. Zur Erläuterung ist in \Go{or-fig-FR3_306.2}{Fig. 2} das aus 12 Dreieckspaaren bestehende Transformationspolygon \(\mathbf{T}\) für \(s=6\) gezeichnet; es handelt sich um das Dreiecksnetz mit der Vertikalschraffierung. Man hat ein Kreisbogensechseck mit den Spitzen \(\omega=0\), \(\pm\frac{1}{3}\), \(\pm\frac{1}{2}\), \(i\infty\) vor sich, und es sind je zwei bezüglich der imaginären \(\omega\)-Achse einander symmetrische Seiten des Sechsecks einander zugeordnet, \NFolio{FR3}{307}d. h. bezüglich der Gruppe \(\mathfrak{T}\) äquivalent, wobei die in \(\mathfrak{T}\) enthaltenen Substitutionen:
\[\omega'=\omega+1,\quad \omega'=\frac{\omega}{6\omega+1},\quad \omega'=\frac{5\omega+2}{12\omega+5}\tag{9}\]
(und natürlich ihre inversen) diese Äquivalenz vermitteln. Dieses Polygon \(\mathbf{T}\) geht nun in der Tat sowohl durch \(\overline{U}\), als auch durch die Spiegelung \(\overline{W}\), deren Symmetriekreis des Radius \(\frac{1}{\sqrt{6}}\) um \(\omega=0\) in \(\mathbf{T}\) stark ausgezogen ist, (die Zuordnung der Seiten eingeschlossen) in sich selbst über. Dabei wird aber nur durch die erste (auch in \(\overline{\mathfrak{G}}\) enthaltene) Spiegelung \(\overline{U}\) das Netz der 24 Kreisbogendreiecke von \(\mathbf{T}\) in sich übergeführt, nicht aber durch \(\overline{W}\); denn diese Operation gehört ja nicht der Modulgruppe \(\overline{\mathfrak{G}}\) an. Wir gelangen vielmehr zu einem Dreiecksnetze, das zwar mit dem ursprünglichen ähnlich ist, aber im Verhältnis \(6:1\) verkleinert erscheint.

Diese Angaben haben allgemeine Bedeutung: \emph{Tragen wir bei beliebigem \(s\) in das Polygon \(\mathbf{T}\) mit einander zugeordneten Randkurven das nach dem Verhältnis \(s:1\) verkleinert gezeichnete Netz der für die Variable:}
\[\EqKey{or-eq-799-10}\Omega=s\omega\tag{10}\]
\emph{gebildeten Modulgruppe ein, so erhalten wir aus \(\mathbf{T}\) in der \(\Omega\)-Halbebene unter Beibehaltung der Seitenzuordnung das der zweiten Haupttransformation entsprechende Polygon \(\mathbf{T}'\).} Diese Tatsache ist arithmetisch unmittelbar einleuchtend. Eine beliebige Substitution aus \(\mathfrak{G}\) mit einem durch \(s\) teilbaren \(\gamma\):
\[\omega'=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\tag{11}\]
geht in:
\[\Omega'=\frac{\alpha\Omega+\beta s}{\gamma s^{-1}\cdot\Omega+\delta}\]
für die neue Variable \(\Omega\) über, wo wir eine Substitution der für \(\Omega\) gebildete\Sic{161} Gruppe \(\mathfrak{G}\) mit durch \(s\) teilbarem „zweiten“ Koeffizienten haben. Auch überzeugt man sich durch Umkehrung der Rechnung, daß wir für \(\Omega\) zur gesamten Gruppe \(\mathfrak{T}'\) gelangen.

\Figs{\OneFig{FR3_307.3}{3}}
Man hat übrigens keineswegs zu erwarten, daß das aus einer Anzahl unzerstückter Dreiecke der \(\omega\)-Halbebene gebildete Polygon \(\mathbf{T}\) bei der Transformation \Go{or-eq-799-10}{(10)} (die auch durch die Spiegelung \(\overline{W}\) oder die Transformation \(W\) \NFolio{FR3}{308}ersetzt werden darf) das Polygon \(\mathbf{T}'\) der \(\Omega\)-Halbebene wieder mit lauter unzerstückten Dreiecken liefert, wie im Falle \(s=6\). Man mache sich dies an \Go{or-fig-FR3_307.3}{Fig. 3} (\Go{or-f-FR3-307}{S. 307}) klar, die den Fall \(s=7\) veranschaulicht. Das mit der Vertikalschraffierung versehene Polygon \(\mathbf{T}\) liefert nach der Transformation auch in der unmittelbar herauskommenden Gestalt einen „DB“ der auf \(\Omega\) bezogenen Gruppe \(\mathfrak{T}'\). Aber man muß erst noch, wie man in der Figur nachsehen wolle, rechts und links unten an diesem „DB“ der \(\Omega\)-Halbebene je eine „erlaubte Abänderung“ (vgl. \GoV{II}{or-f-FR2-48}{II, 48}) vornehmen, um \(\mathbf{T}'\) wieder aus \(\psi(7)=8\) unzerstückten Dreieckspaaren der Halbebene aufzubauen.

Diese geometrischen Verhältnisse erleichtern die wirkliche Zeichnung unserer Polygone in niederen Fällen \(s\) sehr wesentlich, wie unten an einem Beispiel gezeigt werden soll. Zunächst ist die Beziehung zu den quadratischen Formen näher darzulegen. Wir arbeiten mit den zur zweiten Haupttransformation gehörenden Polygonen \(\mathbf{T}'\) und \(\mathbf{C}'\), deren Gestalten am leichtesten anschaulich gemacht werden können. Da \(\mathfrak{T}'\) mit \(\overline{U}\) und \(\overline{W}'\) vertauschbar ist, so läßt sich \(\mathbf{T}'\) so zeichnen, daß dieser Bereich sich selbst symmetrisch ist sowohl bezüglich der imaginären \(\omega\)-Achse, als auch in bezug auf den Kreis des Radius \(\sqrt{s}\) um den Nullpunkt \(\omega=0\). \(\mathbf{T}'\) wird dann durch diese beiden Symmetrielinien in vier bezüglich \(\mathfrak{C}'\Sic{162}\) äquivalente Quadranten zerlegt, von denen wir etwa den links von der imaginären Achse und außerhalb des fraglichen Kreises gelegenen zum „DB“ von \(\overline{\mathfrak{C}}'\) wählen. Im Falle \(s=7\) ist dieser „DB“ nach \Go{or-fig-FR3_307.3}{Fig. 3} ein Kreisbogenviereck der Winkel \(0\), \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{2}\). Dem „DB“ der Gruppe \(\overline{\mathfrak{C}}'\) fügen wir sein Spiegelbild bezüglich der imaginären Achse an und erhalten so einen „DB“ der Gruppe \(\mathfrak{C}'\), den wir hinfort als Klassenpolygon \(\mathbf{C}'\) benutzen wollen.

Die Substitutionen der Nebengruppe \(\mathfrak{T}'\cdot W'\) sind:
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\cdot\begin{pmatrix} 0, & -s \\ 1, & 0 \end{pmatrix}=\begin{pmatrix} \beta, & -\alpha s \\ \delta, & -\gamma s \end{pmatrix},\tag{12}\]
wenn der erste Faktor links alle Substitutionen von \(\mathfrak{T}'\), d. h. alle Substitutionen von \(\mathfrak{G}\) mit \(\beta\equiv 0 \pmod{s}\) durchläuft. Schreiben wir die Substitutionen von \(\mathfrak{T}'\cdot W'\) wieder in der Gestalt \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\), so sind sie arithmetisch dadurch erklärt, daß \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) rationale ganze, den Bedingungen:
\[\EqKey{or-eq-803-13}\alpha\delta-\beta\gamma=s,\quad \alpha\equiv 0,\quad \beta\equiv 0,\quad \delta\equiv 0 \pmod{s}\tag{13}\]
genügende Zahlen sind. In der Tat ist auch jede solche Substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) in \(\mathfrak{T}'\cdot W'\) enthalten; denn man erkennt in:
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\cdot\begin{pmatrix} 0, & -s \\ 1, & 0 \end{pmatrix}=\begin{pmatrix} \beta s^{-1}, & -\alpha \\ \delta s^{-1}, & -\gamma \end{pmatrix}\]
sofort eine Substitution aus \(\mathfrak{T}'\).

Wir fragen, welche elliptischen und parabolischen Substitutionen in \(\mathfrak{T}'\cdot W'\) auftreten. Da die zweite Potenz jeder Substitution von \(\mathfrak{T}'\cdot W'\) in \(\mathfrak{T}'\) auftritt, so können bei den elliptischen Substitutionen nur die Perioden 2, \NFolio{FR3}{309}4 und 6 vorkommen. Es muß nämlich jede Periode gerade sein (da eine ungerade Potenz jeder Substitution von \(\mathfrak{T}'\cdot W'\) wieder in \(\mathfrak{T}'\cdot W'\) enthalten ist und in dieser Nebengruppe die Substitution 1 nicht auftritt); und in \(\mathfrak{G}\) sind nur die Perioden 2 und 3 (sowie 1 bei der identischen Substitution) vertreten.

Indem wir die Periode 2 zurückstellen, suchen wir erstlich die elliptischen Substitutionen der Periode 4 in \(\mathfrak{T}'\cdot W'\). Die zweite Potenz einer solchen Substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) hat als Summe des ersten und vierten Koeffizienten („Invariante“ der Substitution, vgl. \GoV{II}{or-f-FR2-7}{II, 7}) den Wert 0:
\[\alpha^{2}+2\beta\gamma+\delta^{2}=(\alpha+\delta)^{2}-2(\alpha\delta-\beta\gamma)=(\alpha+\delta)^{2}-2s=0.\]
Da \(\alpha+\delta\) zufolge \Go{or-eq-803-13}{(13)} durch \(s\) teilbar ist, \emph{so können elliptische Substitutionen der Periode \(4\) in \(\mathfrak{T}'\cdot W'\) nur bei \(s=2\) auftreten.} Das Polygon \(\mathbf{C}'\) dieses Falles ist in \Go{or-fig-FR3_309.4}{Fig. 4} dargestellt, wo sich die angegebenen Zahlwerte \(0\), \(\pm 1\) auf \(\omega\) beziehen und die Eckpunkte \(e_1\), \(e_2\), \(e_2'\) bei \(\omega=i\sqrt{2}\), \(-1+i\), \(1+i\) gelegen sind; \(\mathbf{C}'\Sic{163}\) ist ein Kreisbogendreieck der Winkel \(\frac{\pi}{2}\), \(\frac{\pi}{4}\), \(0\). Es treten tatsächlich Substitutionen der Periode 4 auf, z. B. die Substitution:
\[\omega'=\frac{2\omega+2}{-\omega},\]
deren Quadrat die Substitution \(\begin{pmatrix} 1, & 2 \\ -1, & -1 \end{pmatrix}\) von \(\mathfrak{T}'\) ist.

\Figs{\OneFig{FR3_309.4}{4}}
Soll \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) die Periode 6 haben, so muß die zweite Potenz dieser Substitution als Summe des ersten und vierten Koeffizienten \(\pm s\) haben\Fn{Diese zweite Potenz hat, unimodular geschrieben, die Invariante \(\pm 1\).}:
\[\alpha^{2}+2\beta\gamma+\delta^{2}=(\alpha+\delta)^{2}-2s=\pm s,\quad (\alpha+\delta)^{2}=(2\pm 1)s.\]
Da \(s=1\) nicht in Betracht kommt, bleibt nur das obere Zeichen und damit \(s=3\) möglich. \emph{Elliptische Substitutionen der Periode \(6\) können nur bei \(s=3\) auftreten.} Für \(s=3\) ist \(\mathbf{C}'\) durch \Go{or-fig-FR3_309.5}{Fig. 5} gegeben, wo die Eckpunkte \(e_1\), \(e_2\), \(e_2'\) bzw. bei:
\[\omega=i\sqrt{3},\quad \frac{-3+i\sqrt{3}}{2},\quad \frac{3+i\sqrt{3}}{2}\]
gelegen sind; \(\mathbf{C}'\Sic{164}\) ist ein Kreisbogendreieck der Winkel \(\frac{\pi}{2}\), \(\frac{\pi}{6}\), \(0\). Es finden sich tatsächlich Substitutionen der Periode 6, z. B.:
\[\omega'=\frac{3\omega+3}{-\omega},\]
deren Quadrat die in \(\mathfrak{T}'\) auftretende Substitution \(\begin{pmatrix} 2, & 3 \\ -1, & -1 \end{pmatrix}\) ist.

\Figs{\OneFig{FR3_309.5}{5}}
\NFolio{FR3}{310}Eine parabolische Substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) von \(\mathfrak{T}'\cdot W'\) muß der Gleichung:
\[(\delta-\alpha)^{2}+4\beta\gamma=(\alpha+\delta)^{2}-4s=0\]
genügen. Da \(s=1\) nicht und \(s=2\) nicht mehr (vgl. \Go{or-fig-FR3_309.4}{Fig. 4}) in Betracht kommt, so bleibt nur \(s=4\). \emph{Parabolische Substitutionen können in der Nebengruppe \(\mathfrak{T}'\cdot W'\) nur bei \(s=4\) auftreten.} Das Polygon \(\mathbf{C}'\) dieses Falles ist in \Go{or-fig-FR3_310.6}{Fig. 6} gezeichnet: \(\mathbf{C}'\Sic{165}\) ist ein Kreisbogendreieck der Winkel \(\frac{\pi}{2}\), \(0\), \(0\). Die Nebengruppe enthält parabolische Substitutionen, z. B. die Substitution:
\[\omega'=\frac{4\omega+4}{-\omega},\]
deren Quadrat die der Gruppe \(\mathfrak{T}'\) angehörende Substitution \(\begin{pmatrix} 3, & 4 \\ -1, & -1 \end{pmatrix}\) ist.

Zu neuen und grundlegenden Ergebnissen gelangen wir bei der Frage nach den in der Nebengruppe \(\mathfrak{T}'\cdot W'\) auftretenden elliptischen Substitutionen der Periode 2. Für eine solche Substitution ist \(\alpha+\delta=0\), also \(\delta=-\alpha\) charakteristisch. Für ihren der positiven \(\omega\)-Halbebene angehörenden Fixpunkt \(\omega\) hat man:
\[\left\{\begin{aligned} &\gamma\omega^{2}-2\alpha\omega-\beta=0,\\ &\alpha^{2}+\beta\gamma=-s,\\ &\alpha\equiv 0,\quad \beta\equiv 0 \pmod{s}.\end{aligned}\right.\tag{14}\]
Die ganze Zahl \(\gamma\) ist teilerfremd zu \(\alpha\) und also auch zu \(s\), und sie darf, da ein gleichzeitiger Zeichenwechsel der Koeffizienten der Substitution vollzogen werden kann, als positiv vorausgesetzt werden. Man hat also in:
\[\EqKey{or-eq-810-15}(\gamma,\,-2\alpha,\,-\beta)=(a, b, c),\quad \frac{1}{2}b\equiv 0,\quad c\equiv 0 \pmod{s}\tag{15}\]
eine positive quadratische Form der Diskriminante \(D=-4s\), die entweder ursprünglich ist oder den Teiler \(t=2\) hat, nämlich wenn \(\beta\) und \(\gamma\) zugleich gerade sind. Im letzteren Falle ist \(\alpha\) als teilerfremd zu \(\gamma\) ungerade, so daß dieser Fall nur für \(s\equiv 3 \pmod{4}\) eintreten kann. Wir notieren den Satz: \emph{Ist \(s\equiv 0\), \(1\) oder \(2 \pmod{4}\), so liefert jede elliptische Substitution der Periode \(2\) in \(\mathfrak{T}'\cdot W'\) eine ursprüngliche Form \Go{or-eq-810-15}{(15)} der Diskriminante \(D=-4s\); ist \(s\equiv 3 \pmod{4}\), so liefert jede elliptische Substitution der Periode \(2\) in \(\mathfrak{T}'\cdot W'\) entweder auch eine ursprüngliche Form \Go{or-eq-810-15}{(15)} mit \(D=-4s\) oder eine Form \Go{or-eq-810-15}{(15)} des Teilers \(t=2\), die nach Forthebung dieses Teilers eine ursprüngliche Form:}
\[\left(\frac{1}{2}\gamma,\,-\alpha,\,-\frac{1}{2}\beta\right)=(a, b, c),\quad b\equiv 0,\quad c\equiv 0 \pmod{s},\tag{16}\]
\emph{der Diskriminante \(D=-s\) ergibt.}

\Figs{\OneFig{FR3_310.6}{6}}
Einleuchtend ist, \emph{daß auch umgekehrt jede quadratische Form unserer Arten eine elliptische Substitution der Periode \(2\) für die Nebengruppe liefert.} \NFolio{FR3}{311}Hat man nämlich erstens eine ursprüngliche Form der Diskriminante \(D=-4s\):
\[\EqKey{or-eq-812-17}(a, b, c),\quad b\equiv 0 \pmod{2s},\quad c\equiv 0 \pmod{s},\tag{17}\]
deren Koeffizienten \(b\), \(c\) die beigefügten Kongruenzen erfüllen, so entspricht ihr in \(\mathfrak{T}'\cdot W'\) die Substitution:
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}=\begin{pmatrix} -\frac{1}{2}b, & -c \\[7pt] a, & \frac{1}{2}b \end{pmatrix}.\]
Und ist weiter im Falle \(s\equiv 3 \pmod{4}\) eine ursprüngliche Form der Diskriminante \(D=-s\):
\[\EqKey{or-eq-812-18}(a, b, c),\quad b\equiv 0,\quad c\equiv 0 \pmod{s}\tag{18}\]
vorgelegt, deren Koeffizienten wieder die angegebenen Kongruenzen befriedigen, so liefert diese die Substitution:
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}=\begin{pmatrix} -b, & -2c \\ 2a, & b \end{pmatrix}\]
für die Nebengruppe \(\mathfrak{T}'\cdot W'\).

Hieran schließt sich der weitere Satz: \emph{In jeder Klasse ursprünglicher positiver Formen der Diskriminante \(D=-4s\) und im Falle \(s\equiv 3 \pmod{4}\) auch in jeder solchen Klasse mit \(D=-s\) ist eine Form \Go{or-eq-812-17}{(17)} bzw. \Go{or-eq-812-18}{(18)} nachweisbar.} Man wähle zunächst aus der Klasse eine Form \((a, b_0, c_0)\) mit einem gegen \(s\) teilerfremden \(a\). Mittels einer Substitution \(\begin{pmatrix} 1, & \beta \\ 0, & 1 \end{pmatrix}\) gelangt man zur äquivalenten Form:
\[(a, b, c)=(a,\,-2\beta a+b_0,\quad \beta^{2}a-\beta b_0+c_0).\tag{19}\]
Ist \(D=-4s\), so sind die mittleren Koeffizienten der Formen gerade, und man hat:
\[\frac{1}{2}b=\frac{1}{2}b_0-\beta a.\]
Da \(a\) teilerfremd gegen \(s\) ist, so kann man \(\beta\) so wählen, daß \(\frac{1}{2}b\) durch \(s\) teilbar ist, also \(b\equiv 0 \pmod{2s}\) gilt. Die Bedingung \(c\equiv 0 \pmod{s}\) ergibt sich, weil \(a\) teilerfremd gegen \(s\) ist, aus \(b^{2}-4ac=-4s\). Hat man aber \(D=-s\) [und also \(s\equiv 3 \pmod{4}\)], so ist \(2a\) teilerfremd gegen \(s\), und also kann man \(\beta\) so bestimmen, daß:
\[b=b_0-2a\beta\equiv 0 \pmod{s}\]
zutrifft. Die weitere Kongruenz \(c\equiv 0 \pmod{s}\) ist dann wieder eine Folge von \(b^{2}-4ac=-s\) wegen teiferfremder\Sic{166} \(4a\), \(s\). Damit ist die letzte Behauptung eingelöst.

Aus der einzelnen Klasse \(\mathfrak{F}\) ursprünglicher positiver Formen mit \(D=-4s\) bzw. \(D=-s\) mögen jetzt zwei Formen entnommen sein, deren Koeffizienten die Kongruenzen \Go{or-eq-812-17}{(17)} bzw. \Go{or-eq-812-18}{(18)} erfüllen. Die Formen seien \((a, b, c)\) und \((a', b', c')\), und es mag die eine durch die Substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) von \(\mathfrak{G}\) in die andere übergehen. Dann gilt nach \Go{or-eq-694-5}{(5)} \Go{or-f-FR3-264}{S. 264} für \(b'\) und \(c'\):
\[\begin{aligned} b'&=-2\beta\delta a+(\alpha\delta+\beta\gamma)b-2\alpha\gamma c,\\ c'&=\beta^{2}a-\alpha\beta b+\alpha^{2}c.\end{aligned}\] \NFolio{FR3}{312}Wegen der für beide Formen bestehenden Kongruenzen \Go{or-eq-812-17}{(17)} bzw. \Go{or-eq-812-18}{(18)} folgert man, mag \(D=-4s\) oder \(D=-s\equiv 1 \pmod{4}\) zutreffen:
\[\beta\delta a\equiv 0,\quad \beta^{2}a\equiv 0 \pmod{s}.\]
Da nun \(\beta\) und \(\delta\) teilerfremd sind, ebenso \(a\) und \(s\), so ergibt sich \(\beta\equiv 0 \pmod{s}\). \emph{Zwei beliebige Formen der Klasse \(\mathfrak{F}\), die für \(\mathfrak{T}'\cdot W'\) elliptische Substitutionen der Periode \(2\) liefern, sind bezüglich der Gruppe \(\mathfrak{T}'\) äquivalent.} Auch die Umkehrung ist einleuchtend: \emph{Liefert die Form \((a, b, c)\) aus \(\mathfrak{F}\) eine elliptische Substitution der Periode \(2\) für \(\mathfrak{T}'\cdot W'\), und ist \((a', b', c')\) mit \((a, b, c)\) bezüglich \(\mathfrak{T}'\) äquivalent, so ergibt auch \((a', b', c')\) eine elliptische Substitution der Periode \(2\) für die Nebengruppe \(\mathfrak{T}'\cdot W'\).}

Hiernach liefert jede Klasse \(\mathfrak{F}\) im „DB“ der Gruppe \(\mathfrak{T}'\), d. h. im Transformationspolygon \(\mathbf{T}'\) einen und nur einen Nullpunkt für eine Form der Klasse. Auf dem Rande des Klassenpolygons \(\mathbf{C}'\) ist dieser Punkt ein \emph{Eckpunkt.} Es gehört ihm zwar der Eckenwinkel \(\pi\) zu; aber der Charakter als Eckpunkt kommt dadurch zu Recht, daß die beiden von dem Punkte ausziehenden Polygonseiten aufeinander bezogen sind, nämlich eben durch die elliptische Substitution der Periode 2. Nehmen wir noch die obigen Angaben über die drei niedersten Fälle \(s=2\), \(3\) und \(4\) hinzu, so ergibt sich folgender Satz, der die Benennung „Klassenpolygon“ rechtfertigt: \emph{Das Klassenpolygon \(\mathbf{C}'\) hat genau \(h(-4s)\) bzw. \(h(-s)+h(-4s)\) gegenüber \(\mathbf{T}'\) neue Ecken, die Fixpunkte elliptischer Substitutionen sind, unter \(h(-4s)\) und \(h(-s)\) unsere oben bestimmten Klassenanzahlen verstanden}\Fn{Der allgemeinen Theorie der „DB“ entsprechend (vgl. \Sp{Fricke} und \Sp{Klein}, „Vorlesungen über die Theorie der automorphen Funktionen“, I, 110 ff.) kann die einzelne solche Ecke am Rande von \(\mathbf{C}'\) auch in einen „Zyklus“ von Ecken auseinandergelegt sein, wo dann die Summe der Winkel des Zyklus gleich \(\pi\) ist.}\emph{; in den Fällen \(s=2\), \(3\) und \(4\) ist je eine Ecke, die aber schon an \(\mathbf{T}'\) auftrat, Fixpunkt einer erst in \(\mathfrak{T}'\cdot W'\) hinzukommenden elliptischen bzw. parabolischen Substitution.}

Man kann jetzt sehr leicht das Geschlecht des Klassenpolygons \(\mathbf{C}'\) \(s^{\text{ter}}\) Stufe bestimmen. Irgend eine Funktion der Klassengruppe \(\mathfrak{C}'\) sei durch \(z(\omega)\) bezeichnet\Fn{Über die Bildung derartiger Funktionen folgen unten weitere Angaben.}. Sie bildet das Klassenpolygon auf eine \(m\)-blättrige \Sp{Riemann}sche Fläche \(\mathbf{F}\) über der \(z\)-Ebene ab. Hängen im einzelnen Verzweigungspunkte dieser Fläche \(\varkappa\) Blätter zusammen, so ist nach \GoV{II}{or-eq-292-5}{(5)} in \GoV{II}{or-f-FR2-112}{II, 112}:
\[\EqKey{or-eq-816-20}p_k(s)=-m+1+\sum\frac{\varkappa-1}{2},\tag{20}\]
wo sich die Summe auf die gesamten Verzweigungspunkte bezieht. Das Transformationspolygon \(\mathbf{T}'\) wird durch \(z(\omega)\) auf eine \(2m\)-blättrige Fläche abgebildet, die durch doppelte Überlagerung der eben mit \(\mathbf{F}\) bezeichneten Fläche entsteht. Dabei hängen, wenn wir von den Fällen \(s=2\), \(3\) und \(4\) [wo \(p_k\) zufolge der \Go{or-fig-FR3_309.4}{Figuren 4} ff. \Go{or-f-FR3-309}{S. 309} ff. übereinstimmend gleich 0 ist] abgesehen\Sic{167}, die beiden Exemplare von \(\mathbf{F}\) in \(h(-4s)\) bzw. \([h(-4s)+h(-s)]\) \NFolio{FR3}{313}zweiblättrigen Verzweigungspunkten zusammen, die von den eben betrachteten Ecken des Klassenpolygons herrühren. Für das jetzt genauer durch \(p_t(s)\) zu bezeichnende Geschlecht des Transformationspolygons \(s^{\text{ter}}\) Stufe folgt:
\[\begin{aligned} p_t(s)&=-2m+1+2\sum\frac{\varkappa-1}{2}+\frac{1}{2}h(-4s)\text{ für }s\not\equiv 3 \pmod{4},\\ p_t(s)&=-2m+1+2\sum\frac{\varkappa-1}{2}+\frac{1}{2}h(-4s)\\ &\quad+\frac{1}{2}h(-s)\text{ für }s\equiv 3 \pmod{4},\end{aligned}\]
wo die Summe die gleiche Bedeutung wie in \Go{or-eq-816-20}{(20)} hat. Man findet das Ergebnis: \emph{Das Geschlecht \(p_k(s)\) des Klassenpolygons \(s^{\text{ter}}\) Stufe ist gegeben durch:}
\[\left\{\begin{aligned} p_k(s)&=\frac{1}{2}p_t(s)+\frac{1}{2}-\frac{1}{4}h(-4s)&&\text{für }s\not\equiv 3\\ p_k(s)&=\frac{1}{2}p_t(s)+\frac{1}{2}-\frac{1}{4}h(-4s)-\frac{1}{4}h(-s)&&\text{für }s\equiv 3\end{aligned}\right\} \pmod{4},\tag{21}\]
\emph{wo \(p_t(s)\) das in \Go{or-eq-792-29}{(29)} \Go{or-f-FR3-304}{S. 304} berechnete und daselbst \(p(s)\) genannte Geschlecht des Transformationspolygons \(s^{\text{ter}}\) Stufe ist.} Übrigens merken wir noch die Regeln an:
\[\EqKey{or-eq-816-22}\left\{\begin{aligned} h(-4s)&=3h(-s)&&\text{für }s\equiv 3\\ h(-4s)&=h(-s)&&\text{für }s\equiv 7\end{aligned}\right\} \pmod{8},\tag{22}\]
wo jedoch im niedersten Falle \(s=3\) (der übrigens gegenwärtig als ausgeschlossen gilt) \(h(-12)=h(-3)\) ist\Fn{Die Regeln \Go{or-eq-816-22}{(22)} folgen leicht aus \Go{or-eq-680-5}{(5)} \Go{or-f-FR3-260}{S. 260}, wenn man \(h(-2^{2}\cdot s)\) und \(h(-s)\) nach dieser Gleichung ansetzt und die erste Gleichung durch die zweite teilt. Vgl. das Nähere unten zu Anfang von \Go{or-2.4-s12}{§ 12}.}. Wir haben dann für die \(\mkern-8mu\mon{4}\) mit 3 kongruenten \(s\) außer \(s=3\) selbst:
\[\left\{\begin{aligned} p_k(s)&=\frac{1}{2}p_t(s)+\frac{1}{2}-\frac{1}{2}h(-s)&&\text{für }s\equiv 7\\ p_k(s)&=\frac{1}{2}p_t(s)+\frac{1}{2}-h(-s)&&\text{für }s\equiv 3\end{aligned}\right\} \pmod{8}.\tag{23}\]
Von den 71 Stufen \(s\), für die \Go{or-f-FR3-304}{S. 304} die Geschlechtszahlen \(p\) angegeben sind, haben die folgenden 36\Sic{168} das Geschlecht \(p_k=0\):
\[\begin{aligned} s=2, 3, 4, \cdots, &21, 23, 24, 25, 26, 27, 29, 31, 32, 35, 36,\\ &39, 41, 47, 49, 50, 71\Sic{169}.\end{aligned}\]

Auch zu den Formen \emph{positiver} Diskriminanten besteht eine bemerkenswerte Beziehung. Eine „Spiegelung“ in der erweiterten Gruppe \(\overline{\mathfrak{C}}'\), die nicht bereits in der Gruppe \(\overline{\mathfrak{T}}'\) enthalten ist, hat die Gestalt:
\[\omega'=\frac{\alpha\overline{\omega}-\beta}{\gamma\overline{\omega}-\alpha},\quad \alpha^{2}-\beta\gamma=s,\quad \alpha\equiv\beta\equiv 0 \pmod{s}.\tag{24}\]
Ihr Symmetriekreis ist durch:
\[\EqKey{or-eq-817-25}\gamma(\xi^{2}+\eta^{2})-2\alpha\xi+\beta=0,\quad (\omega=\xi+i\eta)\tag{25}\]
gegeben. Zu diesem Kreise gehören die beiden Formen:
\[\EqKey{or-eq-817-26}(a, b, c)=(\pm\gamma,\,\mp 2\alpha,\,\pm\beta),\quad b\equiv 0 \pmod{2s},\quad c\equiv 0 \pmod{s}\tag{26}\] \NFolio{FR3}{314}der \emph{positiven} Diskriminante \(D=4s\), die äquivalent oder nicht äquivalent sein können (vgl. \Go{or-f-FR3-273}{S. 273}). Die Formen \Go{or-eq-817-26}{(26)} sind ursprünglich oder sie haben den Teiler 2; doch kann der letzte Fall nur bei \(s\equiv 1 \pmod{4}\) eintreten und liegt vor, wenn \(\beta\) und \(\gamma\) zugleich gerade sind. Dann aber sind die Formen:
\[\EqKey{or-eq-817-27}(a, b, c)=\left(\pm\frac{1}{2}\gamma,\,\mp\alpha,\,\pm\frac{1}{2}\beta\right),\quad b\equiv 0,\quad c\equiv 0 \pmod{s}\tag{27}\]
der Diskriminante \(D=s\), die auch zum Kreise \Go{or-eq-817-25}{(25)} gehören, ursprünglich. Übrigens muß man jetzt auch die reinquadratischen \(D\) und damit die „reduzibelen“ quadratischen Formen zulassen.

Wieder gilt der Satz: \emph{In jeder Klasse ursprünglicher Formen mit \(D=4s\) oder \([\)jedoch nur im Falle \(s\equiv 1 \pmod{4}]\) mit \(D=s\) gibt es Formen, deren zweite und dritte Koeffizienten die Kongruenzen \Go{or-eq-817-26}{(26)} bzw. \Go{or-eq-817-27}{(27)} erfüllen.} Dies zeigt man genau so wie oben bei \(D<0\). Auch gelangt man gleichfalls wie oben zu dem Satze: \emph{Zwei äquivalente ursprüngliche} \emph{Formen mit \(D=4s\) bzw. \(D=s\), deren zweite und dritte Koeffizienten die Kongruenzen \Go{or-eq-817-26}{(26)} bzw. \Go{or-eq-817-27}{(27)} erfüllen, sind einander bezüglich der Gruppe \(\mathfrak{T}'\) äquivalent.} Die geometrischen Folgerungen über die am Rande des Polygons \(\overline{\mathbf{C}}'\) gegenüber dem Polygon \(\overline{\mathbf{T}}'\) neu auftretenden Symmetriekreise sind aber nicht so einfach auszusprechen, wie die analogen Sätze bei \(D<0\), da jetzt immer mehrere Fallunterscheidungen nötig sind.

\Figs{\OneFig{FR3_314.7}{7}}
Als Beispiel diene die \(11^{\text{te}}\) Stufe. Das Transformationspolygon \(\mathbf{T}'\) besteht aus \(\psi(11)=12\) je zur Hälfte schraffierten Dreieckspaaren, wie sie \Go{or-fig-FR3_314.7}{Fig. 7} gibt. Der linke gerade Rand geht durch die Substitution \(\omega'=\omega+11\) in den rechten über. Die Zuordnung der mit den Nummern 1 bis 10 versehenen unteren Randkurven wird gleich angegeben. Das Klassenpolygon \(\overline{\mathbf{C}}'\) (der Verabredung gemäß links oben in der Figur gelegen) ist als Kreisbogensechseck anzusehen, da der mit \(e_3\) bezeichnete Punkt als „Ecke“ (freilich des Winkels \(\pi\)) mitzuzählen hat. Vier von den Seiten des Polygons \(\overline{\mathbf{C}}'\), die in der Figur stark ausgezogen \NFolio{FR3}{315}sind, liefern Symmetriekreise von Spiegelungen der Gruppe \(\overline{\mathfrak{C}}'\). Diese Spiegelungen sind in leicht erkennbarer Zuordnung zu den Seiten durch:
\[\EqKey{or-eq-820-28}\left\{\begin{aligned} \overline{U}_1(\omega)&=-\overline{\omega},&\quad \overline{U}_2(\omega)&=-\overline{\omega}-11,\\ \overline{U}_3(\omega)&=\frac{11\overline{\omega}+55}{-2\overline{\omega}-11},&\quad \overline{U}_4(\omega)&=\frac{11}{\overline{\omega}}\end{aligned}\right.\tag{28}\]
gegeben. Die beiden letzten sind noch nicht in der Transformationsgruppe \(\overline{\mathfrak{T}}'\) enthalten; die Gleichungen ihrer Symmetriekreise sind:
\[\EqKey{or-eq-820-29}2(\xi^{2}+\eta^{2})+22\xi+55=0,\quad \xi^{2}+\eta^{2}-11=0.\tag{29}\]
Der Punkt \(e_3\) ist Fixpunkt einer erst in der Klassengruppe auftretenden elliptischen Substitution der Periode 2; Fixpunkt und Substitution sind gegeben durch:
\[\EqKey{or-eq-820-30}\omega=\frac{-11+i\sqrt{11}}{3},\quad V_3(\omega)=\frac{11\omega+44}{-3\omega-11}.\tag{30}\]
Diese Substitution im Verein mit den vier Spiegelungen \Go{or-eq-820-28}{(28)} stellen ein System von Substitutionen dar, aus denen die Gruppe \(\overline{\mathfrak{C}}'\) erzeugbar ist.

Fügt man dem Polygon \(\overline{\mathbf{C}}'\) sein Spiegelbild an der imaginären \(\omega\)-Achse, wie in \Go{or-fig-FR3_314.7}{Fig. 7} geschehen ist, an, so gewinnt man das Klassenpolygon \(\mathbf{C}'\). Die Zuordnung der Seiten ist folgende: Die linke gerade Seite geht durch die parabolische Substitution \(V_0=\overline{U}_1\cdot\overline{U}_2\) in die rechte über. Je die beiden in den Punkten \(e_1\), \(e_3\), \(e_3'\) zusammenstoßenden Seiten sind durch die elliptischen Substitutionen der Periode zwei \(V_1=\overline{U}_1\cdot\overline{U}_4\), \(V_3\) und \(V_4=\overline{U}_1\cdot V_3\cdot\overline{U}_1\) aufeinander bezogen. Endlich geht die in \(e_2\) beginnende, durch die erste Gleichung \Go{or-eq-820-29}{(29)} gegebene Seite durch die hyperbolische Substitution \(V_2=\overline{U}_1\cdot\overline{U}_3\) in ihr Spiegelbild bezüglich der imaginären Achse über. Man findet für diese fünf erzeugenden Substitutionen der Klassengruppe \(\mathfrak{C}'\) aus \Go{or-eq-820-28}{(28)} und \Go{or-eq-820-30}{(30)}:
\[\left\{\begin{gathered} V_0(\omega)=\overline{U}_1\cdot\overline{U}_2(\omega)=\omega+11,\quad V_1(\omega)=\overline{U}_1\cdot\overline{U}_4(\omega)=\frac{-11}{\omega},\\ V_3(\omega)=\frac{11\omega+44}{-3\omega-11},\quad V_4(\omega)=\overline{U}_1\cdot V_3\cdot\overline{U}_1(\omega)=\frac{11\omega-44}{3\omega-11},\\ V_2(\omega)=\overline{U}_1\cdot\overline{U}_3(\omega)=\frac{11\omega+55}{2\omega+11}.\end{gathered}\right.\tag{31}\]

Indem man auf \(\mathbf{C}'\) die Substitution \(V_1\) ausübt und den entstehenden, am zweiten Kreise \Go{or-eq-820-29}{(29)} angelagerten Bereich dem Polygon \(\mathbf{C}'\) anfügt, entsteht das Transformationspolygon \(\mathbf{T}'\). Dasselbe hat allerdings zunächst die Gestalt eines Kreisbogenzehnecks, kann indessen leicht durch „erlaubte Abänderung“ (vgl. \GoV{II}{or-f-FR2-48}{II, 48}) in das schon in \Go{or-fig-FR3_314.7}{Fig. 7} aus unzerstückten Dreieckspaaren zusammengesetzte Polygon \(\mathbf{T}'\) verwandelt werden\Fn{Zum Zehneck \(\mathbf{T}'\) gelangt man, wenn man entsprechend wie in \Go{or-fig-FR3_307.3}{Fig. 3} (\Go{or-f-FR3-307}{S. 307}) bei \(s=7\) hier über das Dreiecksnetz das nach elffachem Maßstab gezeichnete lagert.}. Es \NFolio{FR3}{316}genüge, wenn wir hier die Zuordnung der zehn numerierten Randkurven des Polygons \(\mathbf{T}'\) der \Go{or-fig-FR3_314.7}{Fig. 7} tabellarisch zusammenstellen:
\[\begin{aligned} 1&\rightarrow 4,&\quad V_1\cdot V_2(\omega)&=\frac{2\omega+11}{-\omega-5},\\ 2&\rightarrow 8,&\quad V_1\cdot V_3(\omega)&=\frac{3\omega+11}{\omega+4},\\ 3&\rightarrow 9,&\quad V_4\cdot V_1(\omega)&=\frac{4\omega+11}{\omega+3},\\ 5&\rightarrow 6,&\quad V_1\cdot V_0\Sic{170}\cdot V_1(\omega)&=\frac{\omega}{\omega+1},\\ 7&\rightarrow 10,&\quad V_2\cdot V_1(\omega)&=\frac{5\omega-11}{\omega-2}.\end{aligned}\]

Die Nullpunkte der die Formklassen der Diskriminanten \(-44\) und \(-11\) repräsentierenden Formen sind nun die Punkte \(e_2\), \(e_1\), \(e_3\), \(e_3'\)\Fn{\(e_2\) bildet mit \(e_2'\) einen „Zyklus“; vgl. die erste Note \Go{or-f-FR3-312}{S. 312}.}, gelegen bzw. bei:
\[\EqKey{or-eq-823-32}\omega=\frac{-11+i\sqrt{11}}{2},\quad i\sqrt{11},\quad \frac{-11+i\sqrt{11}}{3},\quad \frac{11+i\sqrt{11}}{3}.\tag{32}\]
Da \(h(-44)=3h(-11)\) ist, so ist \(h(-11)=1\), \(h(-44)=3\). Der erste Punkt liefert die Hauptklasse (einzige Klasse) für \(D=-11\) und als repräsentierende Form \((1, 11, 33)\). Der Wert \(\omega=i\sqrt{11}\) ergibt die Hauptklasse bei \(D=-44\) mit der repräsentierenden Form \((1, 0, 11)\), den letzten beiden Werten \Go{or-eq-823-32}{(32)} entsprechen zwei entgegengesetzte Klassen mit \(D=-44\), repräsentiert durch \((3, \pm 22, 44)\). Diese Formen darf man als „bezüglich der Transformationsgruppe reduziert“ bezeichnen. Nur \((1, 0, 11)\) ist auch im früheren Sinne (\Go{or-f-FR3-267}{S. 267}) reduziert. In diesem Sinne reduziert sind für die drei übrigen Klassen die Hauptform \((1, 1, 3)\) für \(D=11\Sic{171}\) und die entgegengesetzten Formen \((3, \pm 2, 4)\) für \(D=-44\). Bei Gebrauch des Zeichens \(\sim\) für die Äquivalenz stellt man aber sofort fest, daß:
\[\begin{gathered} (1, 11, 33)\sim(1, 1, 3),\quad (3, -22, 44)\sim(3, 2, 4),\\ (3, 22, 44)\sim(3, -2, 4)\end{gathered}\]
gilt.

Für die positive Diskriminante \(D=44\) haben wir zunächst drei bezüglich \(\mathfrak{T}'\) reduzierte Formen \((2, 22, 55)\), \((1, 0, -11)\), \((2, -22, 55)\), die den beiden Kreisen \Go{or-eq-820-29}{(29)} und dem Spiegelbild des ersteren an der imaginären Achse entsprechen. Dazu treten dann gleich noch die drei weiteren Formen \((-2, -22, -55)\), \((-1, 0, 11)\), \((-2, 22, -55)\), die mit jenen im vorliegenden Falle nicht äquivalent sind. Aber die drei Kreise gehören zu einem Zyklus zusammen; denn der zweite geht in den dritten durch die Substitution \(V_4\cdot V_1\) über, dieser in den ersten durch \NFolio{FR3}{317}\(\begin{pmatrix} 1, & -11 \\ 0, & 1 \end{pmatrix}\). Also ist die Klassenanzahl \(h(44)=2\), und man hat die beiden \emph{dreigliedrigen} Ketten der bezüglich \(\mathfrak{T}'\) reduzierten Formen:
\[\begin{aligned} &(1, 0, -11),&\quad &(-2, 22, -55),&\quad &(-2, -22, -55),\\ &(-1, 0, 11),&\quad &(2, -22, 55)&\quad &(2, 22, 55).\end{aligned}\]
Legt man die gesamte Modulgruppe \(\mathfrak{G}\) der Reduktionstheorie zugrunde, so treten im vorliegenden Falle elfgliedrige Ketten reduzierter Formen auf\Fn{Man vgl. „E. F.“ II, 371 ff., wo die Klassenpolygone für die Stufen \(s=2\), \(3\), \(4\), \(5\), \(6\), \(7\), \(8\), \(9\), \(10\), \(11\), \(12\), \(13\), \(14\), \(15\), \(16\), \(17\), \(18\), \(19\), \(21\), \(23\), \(25\), \(26\), \(27\), \(29\), \(31\), \(32\), \(35\), \(49\) behandelt sind.}.

\Head{\SecKey{2.4-s4}\HeadMark{2.4-h825}{§ 4. Irreduzibele Transformationsgleichungen}§ 4. Irreduzibele Transformationsgleichungen.}
In \GoV{II}{or-f-FR2-84}{II, 84} ff. ist die „Invariante“ \(J(\omega)\) der Modulgruppe \(\mathfrak{G}\) erklärt, die im „DB“ dieser Gruppe jeden komplexen Wert einmal und nur einmal annimmt und damit diesen „DB“ auf die einfach bedeckte \(J\)-Ebene abbildet. In den Ecken \(\varrho\), \(i\) und \(i\infty\) des „DB“ nimmt \(J(\omega)\) speziell die Werte \(0\), \(1\) und \(\infty\) an. Wir wollen übrigens hinfort mit \Sp{Weber} die Invariante insofern ein wenig abändern, daß wir statt mit \(J(\omega)\) mit der Funktion \(j(\omega)=12^{3}J(\omega)\) arbeiten. Die auch bereits in \GoV{II}{or-f-FR2-89}{II, 89} eingeführte Invariante \(j(\omega)\) besitzt den wichtigen Vorzug, daß sie in der \Sp{Jacobi}schen Entwicklungsgröße \(q=e^{\pi i\omega}\) die Reihenentwicklung:
\[\EqKey{or-eq-826-1}j(\omega)=q^{-2}+744+196\,884q^{2}+21\,493\,760q^{4}+\cdots\tag{1}\]
mit durchweg ganzzahligen Koeffizienten und dem Anfangskoeffizienten 1 hat.

Versehen wir uns zunächst nach \Go{or-f-FR3-267}{S. 267} für die \(h(D)\) Klassen ursprünglicher Formen der Diskriminante \(D\) mit einem System reduzierter Formen \((a, b, c)\) und denken für die Nullpunkte \(\omega=\frac{-b+i\sqrt{|D|}}{2a}\) die \(h(D)\) Werte:
\[j\left(\frac{-b+i\sqrt{|D|}}{2a}\right)\tag{2}\]
hergestellt, so heißen diese Werte die „Klasseninvarianten“ der Diskriminante \(D\). Die algebraische Gleichung des Grades \(h(D)\):
\[\prod\left[x-j\left(\frac{-b+i\sqrt{|D|}}{2a}\right)\right]=0,\tag{3}\]
der diese Klasseninvarianten genügen, heißt entsprechend die „Klassengleichung“ und der durch sie festgelegten, unten näher zu erklärenden\Sic{172} Zahlkörper der „Klassenkörper“ der negativen Diskriminante \(D\). Die Untersuchung der Klassengleichung und des Klassenkörpers ist das Ziel der folgenden Entwicklung.

Da \(j(\omega)\) Invariante der gesamten Gruppe \(\mathfrak{G}\) ist, so kann man statt der reduzierten Formen im Sinne von \Go{or-f-FR3-267}{S. 267} nach dem vorigen Paragraphen der einzelnen Klasse \(\mathfrak{F}\) die bezüglich der Transformationsgruppe \(\mathfrak{T}'\) reduzierte Form \((a, b, c)\) entnehmen und für sie die Klasseninvariante \NFolio{FR3}{318}herstellen. Ist \(D\equiv 0 \pmod{4}\), so hat man \(s=-\frac{1}{4}D\) zu setzen und für \(s\not\equiv 3 \pmod{4}\) mit allen \(h(-4s)\) Punkten des Transformationspolygons \(\mathbf{T}'\) zu arbeiten, die am Klassenpolygon \(\mathbf{C}'\) neue elliptische Ecken werden, für \(s\equiv 3 \pmod{4}\) aber natürlich nur mit denen unter diesen Punkten, die Nullpunkte ursprünglicher Formen der Diskriminante \(-4s\) sind\Fn{Die besonderen Verhältnisse der drei leicht zugänglichen Stufen \(s=2\), \(3\) und \(4\) werden im Texte nicht immer wieder genannt.}. Ist \(D\equiv 1 \pmod{4}\), so arbeitet man mit der Stufe \(s=-D\) und hat nun selbstverständlich nur diejenigen unter den fraglichen Punkten zuzulassen, die ursprüngliche Formen der Diskriminante \(-s\) liefern.

Das Transformationspolygon eröffnet uns den Zugang zur Klassengleichung. Aber allerdings gewinnen wir sie nicht sofort, sondern erst nach verschiedenen Vorentwicklungen. Es ist dies dadurch begründet, daß die Funktion \(j(\omega)\) im Transformationspolygon \(\mathbf{T}'\) die Wertigkeit \(\psi(s)\) hat, also sehr hochwertig ist. Einen weit kürzeren Zugang zum Klassenkörper gewinnt man beim Arbeiten mit den Funktionen niederster Wertigkeit im Polygon \(\mathbf{T}'\). Hier liegt aber eine Schwierigkeit anderer Art vor. Zwar gibt die Theorie der Modulfunktionen, wie unten noch weiter anzudeuten ist, zahlreiche Ansätze zur Bildung niedrigwertiger Funktionen. Aber von diesen Funktionen aus gelangt man bei \emph{beliebigem} \(D\) nicht mit gleicher Leichtigkeit zur Aufstellung allgemeiner Theoreme, wie beim Arbeiten mit \(j(\omega)\). Wir halten demnach zunächst an der Invariante \(j(\omega)\) fest.

Die Funktionen:
\[\EqKey{or-eq-830-4}j(\omega),\quad j'(\omega)=j\left(\frac{\omega}{s}\right)\tag{4}\]
stellen ein Funktionenpaar der Transformationsgruppe \(\mathfrak{T}'\) in dem Sinne dar, daß sie zugleich invariant sind bei den Substitutionen von \(\mathfrak{T}'\) und nur bei diesen. Jede der beiden Funktionen \Go{or-eq-830-4}{(4)} ist im Transformationspolygon \(\psi(s)\)-wertig. Die Funktionen \Go{or-eq-830-4}{(4)} hängen demnach in einer irreduzibelen algebraischen Relation:
\[\EqKey{or-eq-830-5}F_s(j', j)=0\tag{5}\]
zusammen, in der jede Funktion auf den Grad \(\psi(s)\) ansteigt. Da \(j'\) nur mit \(j\) unendlich werden kann (nämlich in den parabolischen Spitzen des Polygons \(\mathbf{T}'\)), so ist \(j'\) eine \emph{ganze} algebraische Funktion von \(j\), und also hat die Gleichung \Go{or-eq-830-5}{(5)} entwickelt die Gestalt:
\[\EqKey{or-eq-830-6}j'^{\psi}+G_1(j)j'^{\psi-1}+G_2(j)j'^{\psi-2}+\cdots+G_{\psi}(j)=0,\tag{6}\]
wo die \(G(j)\) \emph{ganze} rationale Funktionen höchstens \(\psi^{\text{ten}}\) Grades von \(j\) sind. Diese Gleichung heißt die „Transformationsgleichung“, genauer die „irreduzibele Transformationsgleichung“ von \(j(\omega)\) für den \(s^{\text{ten}}\) Transformationsgrad. Sie ist im „Funktionenkörper“ \((\mathfrak{R}, j)\) irreduzibel und bleibt irreduzibel, wenn man zu diesem Körper irgendwelche \emph{numerische} Irrationalitäten adjungiert.

\NFolio{FR3}{319}Durch die in \Go{or-eq-794-1}{(1)} \Go{or-f-FR3-305}{S. 305} eingeführte Substitution \(W'\) wird \(\mathbf{T}'\) in der Art in sich transformiert, daß \(j\) und \(j'\) ausgetauscht werden. Die Relation zwischen \(j'\) und \(j\) kann demnach auch \(F_s(j, j')=0\) geschrieben werden. Da sie irreduzibel ist, muß \(F_s(j, j')\) abgesehen von einem konstanten Faktor mit \(F_s(j', j)\) identisch sein. Dieser Faktor kann nur gleich \(+1\) oder \(-1\) sein, wie man durch Wiederholung des Austausches erkennt. Wäre aber identisch:
\[F_s(j, j')=-F_s(j', j),\]
so wäre die Transformationsgleichung durch \(j'=j\) erfüllt, hätte also den rationalen Faktor \((j'-j)\) und wäre damit reduzibel. Wir notieren als Zwischensatz: \emph{Die linke Seite der Transformationsgleichung \Go{or-eq-830-5}{(5)} ist in \(j'\) und \(j\) symmetrisch, so daß wir sie in die Gestalt setzen können:}
\[\EqKey{or-eq-831-7}j'^{\psi}+j^{\psi}+\sum_{k,\,l}a_{kl}j'^{k}j^{l}=0,\quad k, l<\psi,\quad a_{lk}=a_{kl}.\tag{7}\]

Zur Bestimmung der Koeffizienten \(a_{kl}\) bieten sich zwei Wege. Zunächst besteht die Tatsache, daß die Gleichung \Go{or-eq-831-7}{(7)} in \(q\) identisch erfüllt ist, wenn wir für \(j\) und \(j'\) ihre Potenzreihen \Go{or-eq-826-1}{(1)} und:
\[j'=q^{-\frac{2}{s}}+744+196\,884q^{\frac{2}{s}}+21\,493\,760q^{\frac{4}{s}}+\cdots\]
eintragen. Ordnet man nach ansteigenden Potenzen von \(q^{\frac{2}{s}}\) um und setzt jeden Koeffizienten für sich gleich 0, so entstehen lineare Gleichungen für die unbekannten Koeffizienten, in denen die von den beiden ersten Gliedern in \Go{or-eq-831-7}{(7)} herrührenden Bestandteile die Absolutglieder liefern. \emph{Jedes} Lösungssystem \(a_{kl}\) dieser Gleichungen gibt eine gültige algebraische Relation \Go{or-eq-831-7}{(7)} zwischen \(j'(\omega)\) und \(j(\omega)\). Da diese Relation (wegen der Irreduzibilität) einzig ist, so hat man ein und nur ein Lösungssystem \(a_{kl}\). Da ferner die Gleichungen für die \(a_{kl}\) durchweg ganze rationale Koeffizienten haben, so sind die \(a_{kl}\) \emph{rationale} Zahlen.

Hierneben tritt folgender zweite Weg zur Bestimmung der Koeffizienten der Transformationsgleichung: Durch Ausübung der Substitution \(V\) der Gruppe \(\mathfrak{G}\) auf \(\omega\) in \Go{or-eq-830-5}{(5)} folgt:
\[F_s\left[j\left(\frac{1}{s}\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right),\quad j(\omega)\right]=0.\]
Die \(\psi(s)\) Lösungen \(j'\) der Gleichung \Go{or-eq-830-5}{(5)} sind die \(\psi(s)\) verschiedenen bei den eigentlichen Transformationen \(s^{\text{ten}}\) Grades auftretenden transformierten Invarianten, die wir bei Gebrauch der Repräsentanten \Go{or-eq-785-16}{(16)} \Go{or-f-FR3-300}{S. 300} auch in der Gestalt:
\[\EqKey{or-eq-833-8}j\left(\frac{a\omega+b}{d}\right),\quad ad=s,\quad 0\leqq b<d\tag{8}\]
mit teilerfremden \(a\), \(b\), \(d\) ansetzen können. Die Funktionen \(G(j)\) in \Go{or-eq-830-6}{(6)} sind (nötigenfalls vom Vorzeichen abgesehen) die symmetrischen Grundfunktionen \NFolio{FR3}{320}der \(\psi\) Größen \Go{or-eq-833-8}{(8)}. Tragen wir aber für diese Größen \Go{or-eq-833-8}{(8)} ihre Potenzreihen:
\[\EqKey{or-eq-833-9}j\left(\frac{a\omega+b}{d}\right)=e^{-\frac{2i\pi b}{d}}q^{-\frac{2a}{d}}+744+196\,884e^{\frac{2i\pi b}{d}}q^{\frac{2a}{d}}+\cdots\tag{9}\]
ein, so erhalten wir für die symmetrischen Grundfunktionen und damit für die \(G(j)\), wenn wir nach ansteigenden Potenzen von \(q\) ordnen, Potenzreihen, deren Koeffizienten sich ganz und ganzzahlig aus Einheitswurzeln aufbauen, und in denen selbstverständlich keine gebrochenen Potenzen von \(q^{2}\) mehr auftreten können.

Nun ist bereits bekannt, daß das einzelne \(G(j)\) eine Darstellung:
\[\EqKey{or-eq-834-10}G(j)=c_0j^{m}+c_1j^{m-1}+c_2j^{m-2}+\cdots+c_m\tag{10}\]
mit rationalen Zahlen \(c\) besitzt. Nach Eintragen der Potenzentwicklung \Go{or-eq-826-1}{(1)} für \(j\) folgt als Koeffizient vom Anfangsglied mit der Potenz \(q^{-2m}\) in der Reihe für \(G(j)\) einfach \(c_0\). Da aber dieser Koeffizient eine \emph{ganze} algebraische Zahl ist, so ist er \emph{ganz} und rational. Daraufhin hat auch \(\left(G(j)-c_0j^{m}\right)\) eine Potenzreihe mit \emph{ganzen} algebraischen Koeffizienten. Durch mehrfache Wiederholung dieses Schlußverfahrens finden wir, daß auch \(c_1\), \(c_2\), \(\cdots\), \(c_m\) rational und ganz sind. Wir notieren den Satz: \emph{Die Transformationsgleichung \Go{or-eq-831-7}{(7)} hat durchweg rationale ganze Koeffizienten \(a_{kl}\).}

Insbesondere in \(G_1(j)\) wird das Anfangsglied der Entwicklung von der Funktion \(j(s\omega)\) geliefert und lautet \(-q^{-2s}\). Die Darstellung \Go{or-eq-834-10}{(10)} von \(G_1(j)\) beginnt demnach mit \(-j^{s}\). Ist \(s\) Primzahl, so ist \(\psi-1=s\) und das Glied \(-j'^{\psi-1}j^{s}=-j'^{s}j^{s}\) ist sich selbst symmetrisch. Ist aber \(s\) zusammengesetzt, so ist \(\psi-1>s\), und dann steht dem Gliede \(-j'^{\psi-1}j^{s}\) das davon verschiedene Glied \(-j'^{s}j^{\psi-1}\) gegenüber. \emph{Bei primzahligem Transformationsgrad \(s\) tritt das Glied \(-j'^{s}j^{s}\) in der Transformationsgleichung auf, bei zusammengesetztem \(s\) aber finden sich die beiden Glieder \(-j'^{\psi-1}j^{s}\) und \(-j'^{s}j^{\psi-1}\).}

Da wir mit eigentlicher Transformation \(s^{\text{ten}}\) Grades zu tun haben, so tritt bei den \(\psi(s)\) Reihen \Go{or-eq-833-9}{(9)} die einzelne Anfangspotenz \(q^{-\frac{2a}{d}}\) im ganzen \(\varphi(\tau)\frac{d}{\tau}\) Male auf, wenn \(\tau\) der größte gemeinsame Teiler von \(a\) und \(d\) ist. Das Produkt der \(\psi(s)\) Funktionen \Go{or-eq-833-9}{(9)} hat also als Anfangsglied:
\[\pm q^{-2\sum\frac{a}{\tau}\varphi(\tau)},\]
wo sich die Summe auf alle Teiler \(a\) von \(s\) bezieht. Dies Anfangsglied ist aber, wie schon bekannt ist, \(\pm q^{-2\psi(s)}\), da das Anfangsglied in der Darstellung \Go{or-eq-834-10}{(10)} von \(G_{\psi}(j)\) eben \(\pm j^{\psi}\) ist\Fn{Nur für \(s=2\) gilt das untere Zeichen, da sonst \(\psi(s)\) stets gerade ist.}. Es folgt:
\[\psi(s)=\sum_{a}\frac{a}{\tau}\varphi(\tau),\]
womit wir die Gleichung \Go{or-eq-789-22}{(22)} \Go{or-f-FR3-303}{S. 303} wiedergewonnen haben.

\NFolio{FR3}{321}Die wirkliche Herstellung der Transformationsgleichungen hat sich als so umständlich erwiesen, daß man die Rechnungen nur in den beiden niedersten Fällen \(s=2\) und \(s=3\) hat bewältigen können. Für \(s=2\) hat man die Gleichung:
\[\left\{\begin{aligned} &j'^{3}+j^{3}-j'^{2}j^{2}+2^{4}\cdot 3\cdot 31j'j(j'+j)-2^{4}\cdot 3^{4}\cdot 5^{3}(j'^{2}+j^{2})\\ &\quad+3^{4}\cdot 5^{3}\cdot 4027j'j+2^{8}\cdot 3^{7}\cdot 5^{6}(j'+j)-2^{12}\cdot 3^{9}\cdot 5^{9}=0\end{aligned}\right.\tag{11}\]
und für den Transformationsgrad \(s=3\):
\[\left\{\begin{aligned} &j'(j'+2^{15}\cdot 3\cdot 5^{3})^{3}+j(j+2^{15}\cdot 3\cdot 5^{3})^{3}-j'^{3}j^{3}+2^{3}\cdot 3^{2}\cdot 31j'^{2}j^{2}(j'+j)\\ &\quad-2^{2}\cdot 3^{3}\cdot 9907j'j(j'^{2}+j^{2})+2\cdot 3^{4}\cdot 13\cdot 193\cdot 6367j'^{2}j^{2}\\ &\quad+2^{16}\cdot 3^{5}\cdot 5^{3}\cdot 17\cdot 263j'j(j'+j)-2^{31}\cdot 5^{6}\cdot 22\,973j'j=0,\end{aligned}\right.\tag{12}\]
wobei die Koeffizienten stets in ihre Primfaktoren zerlegt sind. Die letzte Gleichung ist von \Sp{Stephen Smith} berechnet und in den „Proceedings“ der London Mathematical Society von 1878 (S. 242) und 1879 (S. 87) mitgeteilt. Es ist klar, daß man von der Berechnung weiterer Transformationsgleichungen auf diesem Wege und in dieser Gestalt absehen muß. Für die Schaffung von Ersatzmitteln sind die Arbeiten von F. \Sp{Klein} über Modulfunktionen bahnbrechend gewesen\Fn{Man vgl. etwa „E. F.“ II, 367 ff.}.

Mit Rücksicht auf eine spätere Anwendung soll der Fall eines Primzahlgrades \(s=p\) noch ein wenig weiter verfolgt werden. Da wir in diesem Falle bereits das Glied \(-j'^{p}j^{p}\) in der Transformationsgleichung nachgewiesen haben, so können wir diese Gleichung in die Gestalt setzen:
\[\EqKey{or-eq-838-13}(j'^{p}-j)(j^{p}-j')=\sum_{k,\,l}a_{kl}j'^{k}j^{l},\quad 0\leqq k, l\leqq p,\tag{13}\]
wo rechts \(a_{pp}=0\) ist und übrigens \(a_{kl}=a_{lk}\) gilt. Es soll gezeigt werden, daß alle ganzen Zahlen \(a_{kl}\) durch \(p\) teilbar sind.

Man setze insbesondere \(j'=j(p\omega)\) und trage in \Go{or-eq-838-13}{(13)} die Reihen:
\[\begin{aligned} j&=q^{-2}(1+a_1q^{2}+a_2q^{4}+\cdots),\\ j'&=q^{-2p}(1+a_1q^{2p}+a_2q^{4p}+\cdots)\end{aligned}\]
(mit ganzzahligen \(a_1\), \(a_2\), \(\cdots\)) ein, worauf die Gleichung \Go{or-eq-838-13}{(13)} in \(q\) identisch erfüllt ist. Wegen des \Sp{Fermat}schen Lehrsatzes gilt:
\[j^{p}\equiv q^{-2p}(1+a_1q^{2p}+a_2q^{4p}+\cdots) \pmod{p},\]
was bedeuten soll, daß \(j^{p}\) abgesehen von Gliedern, die durch \(p\) teilbare Koeffizienten haben, die rechts stehende Reihenentwicklung besitzt. Es folgt:
\[(j'^{p}-j)(j^{p}-j')=pq^{-2p^{2}-2p+2}(b_0+b_1q^{2}+\cdots)\tag{14}\]
mit ganzzahligen \(b\), so daß die Reihe für die linke Seite von \Go{or-eq-838-13}{(13)} lauter durch \(p\) teilbare Koeffizienten hat. Weiter gilt:
\[j'^{k}j^{l}=q^{-2(kp+l)}(1+c_1q^{2}+c_2q^{4}+\cdots)\tag{15}\]
mit ganzzahligen \(c\) und dem Anfangskoeffizienten 1.

\NFolio{FR3}{322}Die ersten \((p-1)\) Exponenten:
\[-2p^{2}-2p+2+2m,\quad m=0, 1, 2, \cdots, p-2\]
werden je nur von \emph{einem} Gliede in \Go{or-eq-838-13}{(13)} rechts geliefert. Soll nämlich:
\[kp+l=p^{2}+p-m-1\]
sein, so folgt wegen \(0\leqq l\leqq p\) eindeutig:
\[l=p-m-1,\quad k=p,\quad m=0, 1, 2, \cdots, p-2.\]
Die Koeffizientenvergleichung ergibt damit der Reihe nach durch \(p\) teilbare \(a_{p,\,p-1}\), \(a_{p,\,p-2}\), \(\cdots\), \(a_{p1}\). Der nächste Exponent \(-2p^{2}\) wird von genau \emph{zwei} Gliedern in \Go{or-eq-838-13}{(13)} rechts, nämlich denen mit \(a_{p0}\) und \(a_{p-1,\,p}\) geliefert. Da \(a_{p-1,\,p}=a_{p,\,p-1}\) durch \(p\) teilbar ist, so liefert der nächste Schritt der Koeffizientenvergleichung ein durch \(p\) teilbares \(a_{p0}\). Zugleich sind auch alle \(a_{0p}\), \(a_{1p}\), \(\cdots\), \(a_{p-1,\,p}\) als Multipla von \(p\) erkannt. Es bleiben nur noch Glieder mit \(l<p\). Auch sie werden bei weiterer Koeffizientenvergleichung alle als Multipla von \(p\) erkannt sein, wenn wir zeigen können, daß keine zwei dieser Glieder Reihen mit dem gleichen Anfangsexponenten von \(q\) liefern. Dies ist aber selbstverständlich, da aus \(k'p+l'=kp+l\) wegen \(0\leqq l<p\) sofort \(l'=l\), \(k'=k\) folgt. Wir merken also als Satz an: \emph{Für Primzahltransformation \(s=p\) läßt sich die Transformationsgleichung in die Gestalt setzen:}
\[\EqKey{or-eq-840-16}(j'^{p}-j)(j^{p}-j')=p\sum_{k,\,l}b_{kl}j'^{k}j^{l}\tag{16}\]
\emph{mit rationalen ganzen Zahlen \(b_{kl}\), die den Bedingungen \(b_{kl}=b_{lk}\), \(b_{pp}=0\) genügen.}

\Head{\SecKey{2.4-s5}\HeadMark{2.4-h841}{§ 5. Übergang zur Klassengleichung}§ 5. Übergang zur Klassengleichung.}
Durch die Transformation \(W'\) des Polygons \(\mathbf{T}'\) in sich werden die beiden Funktionen \(j'(\omega)\) und \(j(\omega)\) ausgetauscht. Die bei dieser Transformation sich selbst entsprechenden Punkte des Polygons sind die \(h(-4s)\) bzw. \(\left(h(-4s)+h(-s)\right)\) Nullpunkte der repräsentierenden Formen der ursprünglichen Klassen \(\mathfrak{F}\) für die Diskriminante \(D=-4s\) oder die beiden Diskriminanten \(D=-4s\) und \(D=-s\)\Fn{Von den Graden \(s=2\), \(3\) und \(4\), wo die Verhältnisse ganz einfach liegen, wird wieder abgesehen.}. Für jeden dieser Punkte gilt demnach die Gleichung \(j'(\omega)=j(\omega)\). Diese \(h(-4s)\) oder \(\left(h(-4s)+h(-s)\right)\) Werte \(j(\omega)\) sind aber die „Klasseninvarianten“ für die Diskriminante \(D=-4s\) oder die beiden Diskriminanten \(D=-4s\) und \(D=-s\). Wir merken den Satz an: \emph{Die Klasseninvarianten der Diskriminante \(D=-4s\) bzw. [im Falle \(s\equiv 3 \pmod{4}\)] diejenigen der Diskriminanten \(D=-4s\) und \(D=-s\) sind Lösungen der algebraischen Gleichung mit rationalen Koeffizienten:}
\[\EqKey{or-eq-842-1}F_s(j, j)=0,\tag{1}\]
\emph{die aus der zum Grade \(s\) gehörenden irreduzibelen Transformationsgleichung hervorgeht, indem man \(j'=j\) setzt.} Die „Klassengleichung“ für \NFolio{FR3}{323}\(D=-4s\) bzw. die beiden Klassengleichungen für \(D=-4s\) und \(D=-s\) sind demnach Bestandteile der Gleichung \Go{or-eq-842-1}{(1)}, aus der wir sie durch Fortnahme überflüssiger Faktoren heraussondern müssen.

Wir bestimmen zunächst den Grad der Gleichung \Go{or-eq-842-1}{(1)} und den Koeffizienten des höchsten Gliedes bei Anordnung nach abfallenden Potenzen von \(j\). Zu diesem Zwecke betrachten wir die linke Seite der Gleichung \Go{or-eq-842-1}{(1)} in Abhängigkeit von \(\omega\) als Modulfunktion erster Stufe und benutzen die Linearfaktorenzerlegung der Transformationsgleichung:
\[\EqKey{or-eq-843-2}F_s\left(j(\omega), j(\omega)\right)=\prod\left[j(\omega)-j\left(\frac{a\omega+b}{d}\right)\right],\tag{2}\]
wo sich das Produkt auf die \(\psi(s)\) Repräsentanten für eigentliche Transformation \(s^{\text{ten}}\) Grades bezieht. Das Anfangsglied der Entwicklung des einzelnen Faktors nach Potenzen von \(q\) hat die erste, zweite oder dritte der nachfolgenden Gestalten:
\[\EqKey{or-eq-843-3}q^{-2},\quad -e^{-\frac{2i\pi b}{d}}q^{-\frac{2a}{d}},\quad \left(1-e^{-\frac{2i\pi b}{\sqrt{s}}}\right)q^{-2},\tag{3}\]
je nachdem \(a<d\), \(a>d\) oder \(a=d=\sqrt{s}\) gilt, wobei der letzte Fall natürlich nur bei rein quadratischen \(s\) auftritt. Für die Feststellung des Exponenten von \(q^{-2}\) im Anfangsgliede der Entwicklung von \Go{or-eq-843-2}{(2)} gilt demnach folgende Abzählung, bei der wir, wie \Go{or-f-FR3-320}{S. 320}, den größten gemeinschaftlichen Teiler von \(a\) und \(d\) mit \(\tau\) bezeichnen: Der einzelne Repräsentant mit \(a<d\) liefert für diesen Exponenten eine Einheit. Da \(b\) bei der einzelnen Zerlegung \(s=a\cdot d\) die \(\frac{d}{\tau}\varphi(\tau)\) gegen \(\tau\) teilerfremden Reste \(\mkern-8mu\mon{d}\) durchläuft, so liefert diese Zerlegung \(s=a\cdot d\) im ganzen \(\frac{d}{\tau}\varphi(\tau)\) Einheiten für den fraglichen Exponenten. Für \(a>d\) hat man das zweite Anfangsglied \Go{or-eq-843-3}{(3)}, und da wieder \(\frac{d}{\tau}\varphi(\tau)\) Zahlen \(b\) zuzulassen sind, so haben wir bei der einzelnen Zerlegung \(s=a\cdot d\) jetzt \(\frac{a}{\tau}\varphi(\tau)\) Einheiten für den gesuchten Exponenten, in Summa also bisher:
\[\EqKey{or-eq-843-4}\sum_{a<\sqrt{s}}\frac{d}{\tau}\varphi(\tau)+\sum_{a>\sqrt{s}}\frac{a}{\tau}\varphi(\tau)\tag{4}\]
Einheiten. Dazu kommen im Falle eines rein quadratischen \(s\), vom dritten Anfangsgliede \Go{or-eq-843-3}{(3)} herrührend, noch \(\varphi(\sqrt{s})\) Einheiten. Für die Beziehung zwischen der Reihenentwicklung nach Potenzen von \(q\) und den Koeffizienten des Ausdrucks \Go{or-eq-843-2}{(2)} als einer rationalen ganzen Funktion von \(j\) sind die bereits im vorigen Paragraphen benutzten Überlegungen maßgeblich. Beachten wir, daß die beiden Summen in \Go{or-eq-843-4}{(4)} einander gleich sind, und verstehen wir unter dem Symbol \(\varphi(\sqrt{s})\) den Wert 0, \NFolio{FR3}{324}falls \(s\) kein Quadrat ist, so ergibt sich der Satz: \emph{Der Grad der geordneten Gleichung \Go{or-eq-842-1}{(1)} in \(j\) ist:}
\[\EqKey{or-eq-843-5}2\sum_{a>\sqrt{s}}\frac{a}{\tau}\varphi(\tau)+\varphi(\sqrt{s}),\tag{5}\]
\emph{wo sich die Summe auf alle Teiler \(a>\sqrt{s}\) von \(s\) bezieht und \(\tau\) den größten gemeinsamen Teiler von \(a\) und \(s\cdot a^{-1}\) bedeutet.}

Der Koeffizient des Anfangsgliedes der Reihenentwicklung ist zufolge \Go{or-eq-843-3}{(3)}, falls \(s\) nicht rein quadratisch ist, eine Einheitswurzel, und da er rational ist, so ist er gleich \(\pm 1\). Ist \(s\) zwar rein quadratisch, aber durch mindestens zwei verschiedene Primzahlen teilbar, so ist der Klammerfaktor im dritten Ausdruck \Go{or-eq-843-3}{(3)} eine Einheit (vgl. \Go{or-f-FR3-198}{S. 198}), und also findet man wieder \(\pm 1\) für den Anfangskoeffizienten. Ist aber \(s\) eine gerade Potenz einer einzelnen Primzahl \(p\), so ergeben die \(\varphi(\sqrt{s})\) Repräsentanten mit \(a=d=\sqrt{s}\) nach \GoV{I}{or-f-FR1-402}{I, 402} den Anfangskoeffizienten \(p\). In diesem Falle gilt für den einzelnen Linearfaktor \Go{or-eq-843-2}{(2)} die Entwicklung:
\[\left\{\begin{aligned} j(\omega)-j\left(\frac{\sqrt{s}\omega+b}{\sqrt{s}}\right)=&-\varepsilon^{-b}(1-\varepsilon^{b})q^{-2}+196\,884(1-\varepsilon^{b})q^{2}\\ &+21\,493\,760(1-\varepsilon^{2b})q^{4}+\cdots,\quad \varepsilon=e^{\frac{2i\pi}{\sqrt{s}}}.\end{aligned}\right.\tag{6}\]
Der Faktor \((1-\varepsilon^{b})\) läßt sich aus der rechten Seite absondern, und in der Klammer bleiben Entwicklungskoeffizienten, die Produkte von rationalen ganzen Zahlen und Kreiseinheiten sind (vgl. \Go{or-f-FR3-200}{S. 200} ff.). Aus der Reihenentwicklung des Produktes \Go{or-eq-843-2}{(2)} ist somit \(p\) als Faktor heraushebbar, worauf in der Klammer Entwicklungskoeffizienten verbleiben, die ganze algebraische Zahlen, also hier notwendig ganze rationale Zahlen sind. \emph{Die nach abfallenden Potenzen von \(j\) geordnete ganze Funktion \(F_s(j, j)\) hat als Anfangskoeffizienten \(\pm 1\), falls \(s\) nicht eine gerade Potenz einer einzelnen Primzahl \(p\) ist. Liegt jedoch dieser Fall vor, so ist der Anfangskoeffizient gleich \(\pm p\); doch ist dann \(p\) gemeinsamer Teiler aller Koeffizienten.}

Teilen wir die Gleichung \Go{or-eq-842-1}{(1)} je nachdem durch \(\pm 1\) oder \(\pm p\), so entstehe die wieder nach abfallenden Potenzen von \(j\) geordnete Gleichung:
\[\EqKey{or-eq-845-7}G_s(j)=0,\tag{7}\]
die wir als die „zum Transformationsgrade \(s\) gehörende Klassengleichung“ bezeichnen. Sie hat den in \Go{or-eq-843-5}{(5)} berechneten Grad und den Anfangskoeffizienten 1, übrigens rationale ganze Koeffizienten. Unter ihren Wurzeln finden sich die Klasseninvarianten der Diskriminante \(D=-4s\) oder der beiden Diskriminanten \(D=-4s\) und \(D=-s\). Nach der Erklärung der ganzen algebraischen Zahlen (vgl. \Go{or-f-FR3-4}{S. 4}) folgt als wichtiges Ergebnis: \emph{Alle Klasseninvarianten sind „ganze“ algebraische Zahlen.}

Das nächste Ziel ist, aus der Gleichung \Go{or-eq-845-7}{(7)} durch Forthebung aller fremden Faktoren eine Gleichung herzustellen, die die Klasseninvarianten \NFolio{FR3}{325}der Diskriminante \(D=-4s\) oder der beiden Diskriminanten \(D=-4s\) und \(D=-s\) zu einfachen Wurzeln hat. Wir dürfen hierbei die beiden Fälle \(s=1\) und \(s=3\) ausschließen. Im ersten Falle kommt nur die Klasseninvariante \(j(i)=12^{3}\) der einzigen reduzierten Form \((1, 0, 1)\) für \(D=-4\) in Betracht. Bei \(s=3\) hat man die beiden reduzierten Formen \((1, 0, 3)\) und \((1, 1, 1)\) mit \(D=-12\) und \(D=-3\). Die Klasseninvariante \(j(\varrho)\) ist gleich Null, während wir aus später zu entwickelnden Methoden leicht die Klasseninvariante \(j(i\sqrt{3})=2^{4}\cdot 3^{3}\cdot 5^{3}\) berechnen können. Sollten sich aber in einem der übrigen Fälle \(s=2\), \(4\), \(5\), \(6\), \(\cdots\) vielleicht auch wieder die Invarianten \(j=0\) oder \(j=12^{3}\) in irgendwelchen Vielfachheiten einfinden, so können wir aus \(G_s(j)\) die betreffenden Potenzen der linearen Faktoren \(j\) oder \((j-12^{3})\) einfach fortheben. Wir achten also nur noch auf diejenigen Wurzeln der Gleichung \Go{or-eq-845-7}{(7)}, die von \(0\) und \(12^{3}\) verschieden sind; d. h. wir suchen die Nullpunkte der Funktion \(G_s\left(j(\omega)\right)\) oder der Funktion \(F_s\left(j(\omega), j(\omega)\right)\), die im „DB“ der Gruppe \(\mathfrak{G}\), aber nicht in einer Ecke desselben liegen\Fn{Der Punkt \(\omega=i\) gilt auch als „Ecke“ (allerdings mit dem Winkel \(\pi\)). Die Spitze \(\omega=i\infty\) kommt nicht in Betracht, da hier \(G_s\left(j(\omega)\right)\) unendlich wird.}. In einem solchen Nullpunkte \(\omega_0\) ist aber die Abbildung der \(\omega\)-Halbebene auf die \(j\)-Ebene winkeltreu, so daß ein Nullpunkt \(\omega_0\) von der \(\nu^{\text{ten}}\) Ordnung der Funktion dann auch eine \(\nu\)-fache Wurzel der Gleichung \Go{or-eq-845-7}{(7)} liefert.

Ist nun \(\omega_0\) ein solcher Nullpunkt der Funktion \Go{or-eq-843-2}{(2)} im „DB“ der Gruppe \(\mathfrak{G}\), so muß für \(\omega_0\) mindestens einer der Faktoren in \Go{or-eq-843-2}{(2)} rechts verschwinden:
\[j(\omega_0)-j\left(\frac{a\omega_0+b}{d}\right)=0.\tag{8}\]
Hierfür aber ist hinreichend und notwendig, daß es eine Substitution \(V\) in \(\mathfrak{G}\) gibt, für die:
\[\omega_0=V\left(\frac{a\omega_0+b}{d}\right)=\frac{a'\omega_0+b'}{c'\omega_0+d'},\quad a'd'-b'c'=s,\tag{9}\]
gilt. Hier sind \(a'\), \(b'\), \(c'\), \(d'\) ganze Zahlen ohne gemeinsamen Teiler, so daß \(\begin{pmatrix} a', & b' \\ c', & d' \end{pmatrix}\) eine eigentliche Transformation \(s^{\text{ten}}\) Grades ist. Umgekehrt ist jeder solchen Transformation eindeutig ein „Repräsentant“ \(\begin{pmatrix} a, & b \\ 0, & d \end{pmatrix}\) zugeordnet (vgl. \Go{or-f-FR3-300}{S. 300} ff.), so daß \emph{jede} Transformation dieser Art, die einen im „DB“ von \(\mathfrak{G}\) gelegenen Fixpunkt \(\omega_0\) hat, einen Nullpunkt für den betreffenden Faktor \Go{or-eq-843-2}{(2)} liefert.

Es soll sogleich die Ordnung des Nullpunktes für den zugehörigen Faktor in \Go{or-eq-843-2}{(2)} rechts festgestellt werden. Die eigentliche Transformation \(s^{\text{ten}}\) Grades bezeichnen wir durch \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\), indem wir die oberen \NFolio{FR3}{326}Indizes fortlassen\Fn{Die lineare Substitution \(\omega'=\frac{a\omega+b}{c\omega+d}\) mit den beiden zur reellen \(\omega\)-Achse symmetrisch liegenden Fixpunkten \(\omega_0\) und \(\overline{\omega}_0\) gestattet die Normaldarstellung: \[\frac{\omega'-\omega_0}{\omega'-\overline{\omega}_0}=\mu\frac{\omega-\omega_0}{\omega-\overline{\omega}_0},\quad \mu=\left(\frac{a+d-i\sqrt{4s-(a+d)^{2}}}{2\sqrt{s}}\right)^{2}\neq 1,\] wo \(\mu\) der stets von 1 verschiedene „Multiplikator“ der Substitution ist.}. Dann gilt die Entwicklung nach Potenzen von \((\omega-\omega_0)\):
\[\frac{a\omega+b}{c\omega+d}=\omega_0+\mu(\omega-\omega_0)+\cdots,\quad \mu\neq 1.\]
Andererseits gilt für \(j(\omega)\) die Entwicklung:
\[j(\omega)=j(\omega_0)+a_1(\omega-\omega_0)+a_2(\omega-\omega_0)^{2}+\cdots,\quad a_1\neq 0,\]
wo die Ungleichung \(a_1\neq 0\) aus der Winkeltreue der Abbildung im Punkte \(\omega_0\) folgt. Hieraus ergibt sich weiter:
\[j(\omega)-j\left(\frac{a\omega+b}{c\omega+d}\right)=a_1(1-\mu)(\omega-\omega_0)+\cdots,\]
so daß der Nullpunkt \(\omega_0\) für den einzelnen Faktor in \Go{or-eq-843-2}{(2)} rechts die erste Ordnung hat. Wir gehen nun auf die Einteilung aller eigentlichen Transformationen \(s^{\text{ten}}\) Grades in \(\psi(s)\) „Klassen“ zurück (vgl. \Go{or-f-FR3-300}{S. 300} ff.) und nennen zwei Transformationen „äquivalent“ oder „inäquivalent“, je nachdem sie der gleichen Klasse angehören oder nicht. Dann gilt der Satz: \emph{Jede eigentliche Transformation \(s^{\text{ten}}\) Grades \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) mit einem Fixpunkte \(\omega_0\) im} „DB“ \emph{von \(\mathfrak{G}\) liefert eine Wurzel \(j(\omega_0)\) der Gleichung \Go{or-eq-845-7}{(7)}. Diese Wurzel ist eine \(\nu\)-fache, falls \(\omega_0\) Fixpunkt von im ganzen \(\nu\) „inäquivalenten“ Transformationen bezeichneter Art ist. Man gelangt so zu allen von \(0\) und \(12^{3}\) verschiedenen Wurzeln von \Go{or-eq-845-7}{(7)}.}

Der Fixpunkt einer einzelnen dieser Transformationen \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) ist die im „DB“ der Gruppe \(\mathfrak{G}\) gelegene Wurzel der Gleichung:
\[c\omega^{2}+(d-a)\omega-b=0.\tag{10}\]
Da \(c\neq 0\) ist und ein Zeichenwechsel der vier Koeffizienten \(a\), \(b\), \(c\), \(d\) ohne Änderung der Transformation vorgenommen werden kann, so soll stets \(c>0\) angenommen werden. Dann ist \((c, d-a, -b)\) eine positive quadratische Form, die reduziert ist, da ihr Nullpunkt dem „DB“ von \(\mathfrak{G}\) angehört. Wir bezeichnen den Teiler dieser Form mit \(\lambda\) und setzen:
\[\EqKey{or-eq-849-11}c=\lambda A,\quad d-a=\lambda B,\quad -b=\lambda C,\tag{11}\]
sowie weiter:
\[\EqKey{or-eq-849-12}a+d=\varkappa.\tag{12}\]
Man hat alsdann in \((A, B, C)\) eine reduzierte positive ursprüngliche Form, für deren Diskriminante \(D\) man aus dem Grade \(s\) der Transformation die Beziehung abliest:
\[\EqKey{or-eq-849-13}\varkappa^{2}-4s=\lambda^{2}D.\tag{13}\] \NFolio{FR3}{327}Da \(D\) negativ ist, können wir hieraus für \(4s\) die Darstellung:
\[\EqKey{or-eq-849-14}4s=\varkappa^{2}+|D|\lambda^{2}\tag{14}\]
ableiten. Dann findet man umgekehrt durch Rückgang zur Transformation als deren Koeffizienten:
\[\EqKey{or-eq-849-15}a=\frac{\varkappa-\lambda B}{2},\quad d=\frac{\varkappa+\lambda B}{2},\quad b=-\lambda C,\quad c=\lambda A.\tag{15}\]
Die beiden rationalen ganzen Zahlen \(\varkappa\), \(\lambda\) befriedigen die Bedingung:
\[\EqKey{or-eq-849-16}|\varkappa|<2\sqrt{s},\quad \lambda>0.\tag{16}\]
Ihr größter gemeinschaftlicher Teiler geht zufolge \Go{or-eq-849-15}{(15)} in \(2a\), \(2d\), \(b\), \(c\) auf. Da \(a\), \(b\), \(c\), \(d\) ohne gemeinschaftlichen Teiler \(>1\) sind, so sind \(\varkappa\) und \(\lambda\) entweder teilerfremd, oder sie haben den größten gemeinschaftlichen Teiler 2. Übrigens beachte man, daß, wenn man von zwei Gleichungen \Go{or-eq-849-11}{(11)} und \Go{or-eq-849-12}{(12)} mit einer ursprünglichen Form \((A, B, C)\) ausgeht, der größte gemeinsame Teiler von \(a\), \(b\), \(c\), \(d\) stets zugleich in \(\varkappa\) und \(\lambda\) aufgeht.

Auf Grund dieser Angaben kann man alle Formen \((A, B, C)\) ausfindig machen, welche Wurzeln der Gleichung \Go{or-eq-845-7}{(7)}, abgesehen von den beiden speziellen \(j=0\) und \(j=12^{3}\), liefern. Man wähle eine beliebige Darstellung von \(4s\) in der Gestalt \Go{or-eq-849-14}{(14)} durch ganze Zahlen \(\varkappa\), \(\lambda\), \(D\), die den Bedingungen \Go{or-eq-849-16}{(16)} entsprechen, und von denen \(\varkappa\) und \(\lambda\) entweder teilerfremd sind oder den größten gemeinschaftlichen Teiler 2 haben, während die zufolge \Go{or-eq-849-16}{(16)} und \Go{or-eq-849-13}{(13)} negative ganze Zahl \(D\mon{4}\) mit 0 oder 1 kongruent ist und von \(-3\) und \(-4\) verschieden sein soll. Für die Diskriminante \(D\) sei dann \((A, B, C)\) eine beliebige der zugehörigen reduzierten ursprünglichen positiven Formen. Dann ist \(B\equiv D \pmod{2}\), so daß aus \Go{or-eq-849-14}{(14)}:
\[\varkappa\mp\lambda B\equiv 0 \pmod{2}\]
folgt und aus \Go{or-eq-849-15}{(15)} ein System ganzer Zahlen \(a\), \(b\), \(c\), \(d\) mit der Determinante \(ad-bc=s\) hervorgeht.

Sind nun \(\varkappa\) und \(\lambda\) teilerfremd, so gilt dasselbe von \(a\), \(b\), \(c\), \(d\), so daß wir in \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) eine eigentliche Transformation \(s^{\text{ten}}\) Grades mit Fixpunkt im „DB“ der Gruppe \(\mathfrak{G}\) finden. Haben indessen \(\varkappa\) und \(\lambda\) den größten gemeinsamen Teiler 2, so folgert man wegen \(B\equiv D \pmod{2}\) aus \Go{or-eq-849-14}{(14)} und \Go{or-eq-849-15}{(15)} sofort:
\[a\equiv d\equiv s,\quad b\equiv c\equiv 0 \pmod{2}.\]
Die Transformation ist also eigentlich oder uneigentlich vom Grade \(s\), je nachdem \(s\) ungerade oder gerade ist. Im letzteren Falle haben wir also nur diejenigen Darstellungen \Go{or-eq-849-14}{(14)} von \(4s\) zuzulassen, bei denen \(\varkappa\) und \(\lambda\) nicht zugleich gerade sind.

Für eine einzelne Wurzel \(j(\omega_0)\) der Gleichung \Go{or-eq-845-7}{(7)} sind der Punkt \(\omega_0\) des „DB“ der Gruppe \(\mathfrak{G}\), damit aber auch die ursprüngliche positive Form \((A, B, C)\) und ihre Diskriminante \(D\) eindeutig bestimmt. Haben \NFolio{FR3}{328}wir dann eine erste Darstellung von \(4s\) mit diesem \(D\) in der Gestalt \Go{or-eq-849-14}{(14)} durch die Zahlen \(\varkappa\), \(\lambda\), so reiht sich, falls \(\varkappa\neq 0\) ist, daran die zweite Darstellung durch die Zahlen \(-\varkappa\), \(\lambda\). Die beiden zugehörigen, aus \Go{or-eq-849-15}{(15)} herzustellenden Transformationen \(s^{\text{ten}}\) Grades gehören nur dann der gleichen Klasse an, wenn es eine Substitution \(V\) in \(\mathfrak{G}\) gibt, die mit den beiden Transformationen durch die Gleichung:
\[\EqKey{or-eq-852-17}\begin{pmatrix} \frac{\varkappa-\lambda B}{2}, & -\lambda C \\[7pt] \lambda A, & \frac{\varkappa+\lambda B}{2} \end{pmatrix}=V\cdot\begin{pmatrix} \frac{-\varkappa-\lambda B}{2}, & -\lambda C \\[7pt] \lambda A, & \frac{-\varkappa+\lambda B}{2} \end{pmatrix}\tag{17}\]
verbunden ist. Die beiden Transformationen sind, als \(\omega\)-Substitutionen aufgefaßt, einander invers. Es muß also die links stehende Substitution, mit sich selbst kombiniert, nach Forthebung des Faktors \(s\) aus allen vier Koeffizienten die Substitution \(V\) ergeben. Daraus folgen die Kongruenzen:
\[\begin{aligned} \varkappa^{2}+D\lambda^{2}\pm 2\varkappa\lambda B&\equiv 0 \pmod{4s},\\ \varkappa\lambda A\equiv 0,\quad \varkappa\lambda C&\equiv 0 \pmod{s}.\end{aligned}\]
Durch Subtraktion der beiden ersten voneinander folgt, daß auch \(\varkappa\lambda B\) durch \(s\) teilbar ist. Man hat also, da \((A, B, C)\) ursprünglich ist, ein durch \(s\) teilbares Produkt \(\varkappa\lambda\) und findet mit Benutzung von \Go{or-eq-849-13}{(13)}:
\[\begin{aligned} \varkappa^{2}+D\lambda^{2}\equiv 2\varkappa^{2}&\equiv 0 \pmod{2s}\\ \varkappa^{2}\equiv 0,\quad \varkappa\lambda&\equiv 0 \pmod{s}.\end{aligned}\]
Ist \(s\) gerade, so sind \(\varkappa\) und \(\lambda\) teilerfremd, so daß \(\varkappa\equiv 0 \pmod{s}\) folgt. Ist \(s\) ungerade, so folgt, da \(\varkappa\) und \(\lambda\) den größten gemeinschaftlichen Teiler 2 haben können, zunächst \(2\varkappa\equiv 0 \pmod{s}\), dann aber auch \(\varkappa\equiv 0 \pmod{s}\), da \(s\) ungerade ist. Somit ist \(\varkappa^{2}\) ein Multiplum \(es^{2}\) von \(s^{2}\), und man findet aus \Go{or-eq-849-16}{(16)}:
\[es^{2}<4s,\quad es<4.\]
Da der Fall \(\varkappa=0\), in dem die beiden Transformationen in \Go{or-eq-852-17}{(17)} rechts und links identisch sind und \(V=1\) gilt, nicht in Betracht kommt, so ist \(e\geqq 1\) und also \(s<4\). Die Fälle \(s=1\), \(2\) und \(3\) aber gelten als ausgeschlossen. Demnach ist die Gleichung \Go{or-eq-852-17}{(17)} bei \(\varkappa\neq 0\) unmöglich, \emph{so daß für \(\varkappa\neq 0\) die beiden Darstellungen \Go{or-eq-849-14}{(14)} mit \(\varkappa\), \(\lambda\) und \(-\varkappa\), \(\lambda\) eine „Doppelwurzel“ \(j(\omega_0)\) der Gleichung \Go{or-eq-845-7}{(7)} liefern.}

Es liege jetzt für das gleiche \(D\) eine dritte Darstellung von \(4s\) in der Gestalt \Go{or-eq-849-14}{(14)} vermöge zweier Zahlen \(\varkappa'\), \(\lambda'\) mit \(\varkappa'\neq 0\) vor, damit zugleich auch noch eine vierte mit \(-\varkappa'\), \(\lambda'\). Von den beiden zugehörigen, einander inversen Transformationen \(s^{\text{ten}}\) Grades gilt alsdann folgendes: Entweder ist eine der beiden neuen Transformationen mit einer der in \Go{or-eq-852-17}{(17)} auftretenden äquivalent und dann die andere mit der zweiten Transformation \Go{or-eq-852-17}{(17)}, oder diese Äquivalenzen treffen nicht zu. Im ersten Falle erhalten wir keine weitere Wurzel \(j(\omega_0)\) für \Go{or-eq-845-7}{(7)}, im zweiten Falle ist \(j(\omega_0)\) mindestens eine vierfache Wurzel. \emph{Unserem Ansatz entspringen} \NFolio{FR3}{329}\emph{somit aus allen Darstellungen \Go{or-eq-849-14}{(14)} von \(4s\) mit \(\varkappa\neq 0\) Wurzeln der Gleichung \Go{or-eq-845-7}{(7)} in „gerader“ Vielfachheit.}

Für \(\varkappa=0\) haben wir bei jedem \(s\) die Darstellung \Go{or-eq-849-14}{(14)} von \(4s\) durch \(\lambda=1\), \(D=-4s\). Hier liefert, eben weil \(\varkappa=0\) ist, jede reduzierte Form \((A, B, C)\), also jede Klasse ursprünglicher Formen mit \(D=-4s\) eine einfache Lösung \(j(\omega_0)\) von \Go{or-eq-845-7}{(7)}. Außerdem ist aber bei \(\varkappa=0\) noch \(\lambda=2\) für ungerades \(s\) zulässig. Hier kommen aber, da \(D=-s\equiv 1 \pmod{4}\) gilt, nur diejenigen Grade \(s\) in Betracht, die der Kongruenz \(s\equiv 3 \pmod{4}\) genügen. Auch jetzt liefert jede Klasse ursprünglicher Formen mit \(D=-s\) zunächst wegen \(\varkappa=0\) eine einfache Wurzel für die Gleichung \Go{or-eq-845-7}{(7)}. Der Extremwert \(D=-4s\) kommt nur bei \(\varkappa=0\) vor. Der Wert \(D=-s\) kommt aber darüber hinaus stets und nur dann noch zweimal vor, wenn \(s\) ein dreifaches Quadrat ist; man hat hier die Darstellung \Go{or-eq-849-14}{(14)} von \(4s\) durch:
\[\varkappa=\pm\sqrt{3s},\quad \lambda=1,\quad D=-s.\]
In diesem Falle (natürlich bei ungeradem \(s\)) liefert jede ursprüngliche Formklasse eine dreifache Wurzel. Zusammenfassend hat man das Ergebnis: \emph{Ist \(s\not\equiv 3 \pmod{4}\), so hat die Gleichung \Go{or-eq-845-7}{(7)} als einfache Wurzeln gerade genau alle \(h(-4s)\) Klasseninvarianten der Diskriminante \(D=-4s\), und alle übrigen Wurzeln treten in gerader Vielfachheit auf; ist \(s\equiv 3 \pmod{4}\), aber nicht ein dreifaches Quadrat, so hat \Go{or-eq-845-7}{(7)} als einfache Wurzeln gerade genau alle \(h(-4s)+h(-s)\) Klasseninvarianten für die Diskriminanten \(D=-4s\) und \(D=-s\), und alle übrigen Wurzeln treten in gerader Vielfachheit auf; ist endlich \(s\) ein ungerades dreifaches Quadrat, so hat die Gleichung \Go{or-eq-845-7}{(7)} als einfache Wurzeln genau alle \(h(-4s)\) Klasseninvarianten mit \(D=-4s\), als dreifache Wurzeln genau alle \(h(-s)\) Klasseninvarianten für \(D=-s\), während alle übrigen Wurzeln in gerader Vielfachheit auftreten.} Von etwaigen Lösungen \(0\) und \(12^{3}\) ist hier stets abgesehen.

Man kann nun aus der Gleichung \Go{or-eq-845-7}{(7)} durch ausschließlich \emph{rationale} Rechnungen eine Gleichung für das System der Lösungen jener Gleichung von vorgeschriebener Vielfachheit herstellen. Es läßt sich demnach, falls \(s\not\equiv 3 \pmod{4}\) ist, insbesondere aus \Go{or-eq-845-7}{(7)} durch rationale Rechnungen eine Gleichung des Grades \(h(-4s)\) für die Klasseninvarianten der Diskriminante \(D=-4s\) herleiten. Ebenso kann man für \(s\equiv 3 \pmod{4}\), falls \(s\) ein dreifaches Quadrat ist, aus \Go{or-eq-845-7}{(7)} auf rationalem Wege zwei Gleichungen der Grade \(h(-4s)\) und \(h(-s)\) für die Klasseninvarianten bei \(D=-4s\) und \(D=-s\) gewinnen. Nur findet man auf diesem Wege, falls \(s\equiv 3 \pmod{4}\) gilt, aber \(s\) kein dreifaches Quadrat ist, erst eine Gleichung des Grades \(\left(h(-4s)+h(-s)\right)\), der die Klasseninvarianten der beiden Diskriminanten \(D=-4s\) und \(D=-s\) zugleich genügen. Aber auch die weitere rationale Zerlegung dieser Gleichung in zwei Gleichungen der Grade \(h(-4s)\) und \(h(-s)\) ist durchführbar. Man setze nämlich \(s'=\frac{1}{4}(s+1)\) und zeigt ohne Mühe, daß die Gleichung \(G_{s'}(j)=0\) die Klasseninvarianten mit \(D=-s\) zu \NFolio{FR3}{330}Doppelwurzeln hat, daß aber die Klasseninvarianten mit \(D=-4s\) ihr nicht genügen. Die rational berechenbare Gleichung für die gemeinsamen Lösungen von \(G_{s'}(j)=0\) mit der eben genannten Gleichung des Grades \(h(-4s)+h(-s)\) ist also vom Grade \(h(-s)\) und liefert die Klasseninvarianten für \(D=-s\).

Man beachte endlich, daß durch die vorstehenden Betrachtungen alle negativen Diskriminanten \(D\), abgesehen von den schon erledigten Fällen \(D=-3\) und \(D=-4\), gedeckt sind, sowie daß alle Klasseninvarianten ganze algebraische Zahlen sind. Wir sind also zu dem grundlegenden Ergebnis gelangt, das übrigens auch für \(D=-3\) und \(D=-4\) gilt: \emph{Die \(h(D)\) Klasseninvarianten der ursprünglichen positiven Formen der beliebigen negativen Diskriminante \(D\) sind die Lösungen einer fortan durch:}
\[H_D(j)=0\tag{18}\]
\emph{zu bezeichnenden Gleichung des Grades \(h(D)\) mit rationalen ganzen Koeffizienten und dem höchsten Koeffizienten \(1\), die weiterhin die „Klassengleichung der Diskriminante \(D\)“ heißen soll.}

\Head{\SecKey{2.4-s6}\HeadMark{2.4-h857}{§ 6. Auswahl besonderer Repräsentanten der Formklassen}§ 6. Auswahl besonderer Repräsentanten der Formklassen.}
\Sp{Abel} behauptete bereits im Zusammenhang mit der von ihm entdeckten „komplexen Multiplikation“ der elliptischen Funktionen (vgl. \Go{or-f-FR3-292}{S. 292}), daß die hier als „Klassengleichungen“ bezeichneten Gleichungen stets „algebraisch lösbar“ seien\Fn{Im Verlaufe der aus dem Jahre 1828 stammenden Abhandlung „Solution d'un problème général concernant la transformation des fonctions elliptiques“. Neue Ausgabe der gesammelten Werke \Sp{Abels}, Bd. I, S. 425.}. Dieses lange unverstandene Theorem ist erst gegen Ende der fünfziger Jahre des vorigen Jahrhunderts von \Sp{Kronecker} aufgegriffen und mannigfach bereichert, ohne daß indessen \Sp{Kronecker} die Beweise seiner Angaben erschöpfend veröffentlicht hätte\Fn{„Über elliptische Funktionen, für welche komplexe Multiplikation stattfindet“ und „Über die komplexe Multiplikation der elliptischen Funktionen“, Berl. Berichte von 1857 und 1862.}. Es sind dann um die Mitte der achtziger Jahre etwa gleichzeitig G. \Sp{Pick}\Fn{„Über die komplexe Multiplikation der elliptischen Funktionen“ I und II. Math. Annalen, Bd. 25 und 26.} und H. \Sp{Weber}\Fn{Späterhin ausführlich dargestellt in seinen Lehrbüchern der Algebra und der elliptischen Funktionen; vgl. auch die Abhandlung „Zur Theorie der elliptischen Funktionen“, Acta mathem., Bd. 6, S. 329.} an die algebraische Theorie der Klassengleichung herangegangen und haben die Behauptungen von \Sp{Abel} und \Sp{Kronecker} zum Nachweis gebracht. Die Klassengleichungen gestalteten sich solcherweise zu den interessantesten Objekten algebraischer Forschung im vorigen Jahrhundert. Um die Aufstellung der \Sp{Galois}schen Gruppe der einzelnen Klassengleichung zu leisten, gehen wir auf die Kompositionsgruppe \(\mathfrak{G}_{h(D)}\) der negativen Diskriminante \(D\) zurück, über die zunächst einige weitere Angaben folgen.

\NFolio{FR3}{331}Es sei \((a, b, c)\) irgend eine ursprüngliche positive Form der negativen Diskriminante \(D\), in der der erste Koeffizient \(a>1\) und teilerfremd gegen \(n\Sic{173}\) sei. Ein beliebiger Primteiler von \(a\) sei \(p\). Wir setzen:
\[\EqKey{or-eq-859-1}a=pa_0,\quad b^{2}-4pa_0c=D\tag{1}\]
und bilden die beiden Formen der Diskriminante \(D\):
\[\EqKey{or-eq-859-2}(p, b, a_0c),\quad (a_0, b, pc),\tag{2}\]
die gleichfalls positiv und ursprünglich sind. Es kann nämlich zufolge der zweiten Gleichung \Go{or-eq-859-1}{(1)} kein Primteiler von \(a\) in \(b\) aufgehen, da \(a\) teilerfremd gegen \(D\) angenommen wurde. Den Formen \Go{or-eq-859-2}{(2)} gehören die durch die Linearformen:
\[px+\frac{b-i\sqrt{|D|}}{2}y,\quad a_0x'+\frac{b-i\sqrt{|D|}}{2}y'\tag{3}\]
mit rationalen ganzen \(x\), \(y\), \(x'\), \(y'\) gegebenen Ringideale \(\mathfrak{a}_n\) und \(\mathfrak{a}_n'\) zu, deren Produkt \(\mathfrak{a}_n\cdot\mathfrak{a}_n'\) aus allen Zahlen:
\[\EqKey{or-eq-859-4}(xx'-cyy')a+(pxy'+a_0x'y+byy')\frac{b-i\sqrt{|D|}}{2}\tag{4}\]
besteht. Im Produkt \(\mathfrak{a}_n\cdot\mathfrak{a}_n'\) sind insbesondere die Zahlen:
\[a,\quad -cy'a+(a_0x'+by')\frac{b-i\sqrt{|D|}}{2},\]
also auch
\[(a_0x'+by')\frac{b-i\sqrt{|D|}}{2}\]
enthalten. Da \(a_0\) und \(b\) teilerfremd sind, kann man \(x'\), \(y'\) so wählen, daß \(a_0x'+by'=1\) wird. Also sind alle Zahlen des Ideals \(\left[a, \frac{b-i\sqrt{|D|}}{2}\right]\) in \(\mathfrak{a}_n\cdot\mathfrak{a}_n'\) enthalten, und da offenbar umgekehrt alle Zahlen \Go{or-eq-859-4}{(4)} von \(\mathfrak{a}_n\cdot\mathfrak{a}_n'\) in jenem Ideal auftreten, so folgt:
\[\mathfrak{a}_n\cdot\mathfrak{a}_n'=\left[a, \frac{b-i\sqrt{|D|}}{2}\right].\]
Zur vorliegenden Basis des rechts stehenden Ideals gehört aber wieder die anfänglich gewählte Form. Man hat demnach den Satz: \emph{Ist \(a\) teilerfremd gegen \(D\) und \(p\) ein Primteiler von \(a\), so läßt sich die Form \((a, b, c)\) durch Komposition der beiden Formen \((p, b, a_0c)\) und \((a_0, b, pc)\) herstellen, wo \(a=pa_0\) ist.} Wir drücken dies durch die Gleichung:
\[\EqKey{or-eq-859-5}(a, b, c)=(p, b, a_0c)\cdot(a_0, b, pc)\tag{5}\]
aus, wobei man beachten wolle, daß in Gleichungen dieser Art jede Form durch eine beliebige äquivalente Form ersetzt werden kann\Fn{Eine Idealbasis kann durch eine beliebige Substitution der homogenen Modulgruppe transformiert werden, ohne als Basis unbrauchbar zu werden.}.

Ist \(p'\) ein Primteiler von \(a_0\), so kann man, falls nicht \(a_0=p'\) ist, den zweiten Faktor in \Go{or-eq-859-5}{(5)} rechts entsprechend wieder durch Komposition \NFolio{FR3}{332}zweier Formen herstellen, deren erste \(p'\) zum ersten Koeffizienten hat. In derselben Weise fortfahrend, gelangt man zu dem Satze: \emph{Ist die Zerlegung des ersten gegen \(D\) teilerfremden Koeffizienten \(a\) der Form \((a, b, c)\) in gleiche oder ungleiche Primfaktoren durch \(a=p_1\cdot p_2\cdot p_3\cdots\) gegeben, so kann man entsprechend der Gleichung:}
\[\EqKey{or-eq-860-6}(a, b, c)=\left(p_1, b, \frac{ac}{p_1}\right)\cdot\left(p_2, b, \frac{ac}{p_2}\right)\cdot\left(p_3, b, \frac{ac}{p_3}\right)\cdots\tag{6}\]
\emph{die Form \((a, b, c)\) durch Komposition von Formen mit den ersten Koeffizienten \(p_1\), \(p_2\), \(p_3\), \(\cdots\) und übereinstimmenden zweiten Koeffizienten \(b\) herstellen, wobei die Anzahl der Komponenten gleich der Anzahl der Primteiler von \(a\) ist.}

Wie schon bemerkt, darf in Kompositionsformeln die einzelne Form durch eine beliebige mit ihr äquivalente Form ersetzt werden. Es soll insbesondere gezeigt werden, \emph{daß die einzelne Komponente in \Go{or-eq-860-6}{(6)} durch eine äquivalente Form ersetzbar ist mit dem gleichen ersten Koeffizienten \(p\), einem gleichfalls durch \(p\) nicht teilbaren zweiten Koeffizienten und einem durch eine „beliebig hohe“ Potenz von \(p\) teilbaren dritten Koeffizienten.} Die Form \((p, b, c_0p^{\nu-1})\) mit \(\nu\geqq 1\) geht nämlich durch die Substitution \(\begin{pmatrix} 1, & \beta p^{\nu-1} \\ 0, & 1 \end{pmatrix}\) in die äquivalente:
\[\left(p, b+2\beta p^{\nu},\quad p^{\nu-1}(c_0+\beta b+\beta^{2}p^{\nu})\right)\]
über. Da \(b\) nicht durch \(p\) teilbar ist, so kann man \(\beta\) entsprechend der Bedingung \(c_0+\beta b\equiv 0 \pmod{p}\) auswählen, worauf die äquivalente Form die Gestalt \((p, b', c_0'p^{\nu})\) mit einem gleichfalls nicht durch \(p\) teilbaren \(b'\) gewinnt. Die Behauptung folgt bei wiederholter Anwendung dieses Verfahrens. Da für jede Form eine äquivalente Form \((a, b, c)\) mit einem gegen \(D\) teilerfremden \(a\) angebbar ist, so notieren wir den Satz: \emph{Jede Formklasse \(\mathfrak{F}\) ist durch eine Form \((a, b, c)\) repräsentierbar, die komponierbar ist aus einer Anzahl von Formen \((p, b, c_0p^{\nu})\) mit Primzahlen \(p\), die nicht in \(D\) aufgehen, und beliebig hohen Exponenten \(\nu\)}\Fn{Die durch \(p\) nicht teilbaren mittleren Koeffizienten \(b\) der Komponenten sollen natürlich keineswegs mit dem zweiten Koeffizienten von \((a, b, c)\) stets gleich sein.}.

Die Formen von der Gestalt der eben betrachteten Komponenten sind sehr leicht mit sich selbst zusammensetzbar. Wir schreiben eine einzelne Form in der Gestalt \((p, b, c_0p^{\varkappa-1})\) mit beliebig hoch gewähltem Exponenten \((\varkappa-1)\). Dann folgt aus \Go{or-eq-860-6}{(6)} für jede Anzahl \(\nu\leqq\varkappa\):
\[\EqKey{or-eq-862-7}(p^{\nu}, b, c_0p^{\varkappa-\nu})=(p, b, c_0p^{\varkappa-1})^{\nu},\tag{7}\]
wenn wir das Ergebnis \(\nu\)-maliger Komposition der Form \((p, b, c_0p^{\varkappa-1})\) mit sich selbst symbolisch als \(\nu^{\text{te}}\) Potenz von \((p, b, c_0p^{\varkappa-1})\) schreiben. Die zu \((p, b, c_0p^{\varkappa-1})\) gehörende Formklasse habe nun als Element der Kompositionsgruppe \(\mathfrak{G}_{h(D)}\) die Periode \(\nu\). Dann ist \(\nu\) der niederste Exponent, für den die Form \Go{or-eq-862-7}{(7)} der Hauptklasse angehört, also mit einer der Formen \((1, 0, -\frac{1}{4}D)\) oder \(\left(1, 1, \frac{1}{4}(1-D)\right)\) äquivalent ist, je nachdem \NFolio{FR3}{333}\(D\equiv 0\) oder \(\equiv 1 \pmod{4}\) ist. Wird diese Äquivalenz durch die Substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) vermittelt, so gilt nach \Go{or-eq-694-4}{(4)} \Go{or-f-FR3-264}{S. 264} die Gleichung:
\[\EqKey{or-eq-862-8}p^{\nu}=\alpha^{2}-\frac{1}{4}D\gamma^{2}\quad\text{ bzw. }\quad p^{\nu}=\alpha^{2}+\alpha\gamma+\frac{1}{4}(1-D)\gamma^{2},\tag{8}\]
wo \(\alpha\) und \(\gamma\) teilerfremd sind.

Wir betrachten jetzt zunächst unabhängig von der bisherigen Entwicklung die Gleichungen \Go{or-eq-862-8}{(8)} und ziehen sie in einen Ausdruck zusammen. Zu diesem Zwecke schreiben wir die Gleichungen um in:
\[4p^{\nu}=(2\alpha)^{2}-D\gamma^{2}\quad\text{ bzw. }\quad 4p^{\nu}=(2\alpha+\gamma)^{2}-D\gamma^{2}\]
und führen zwei ganze Zahlen \(x\) und \(y\) durch die Festsetzungen:
\[\EqKey{or-eq-863-9}x=2\alpha,\quad y=\gamma\quad\text{ oder }\quad x=2\alpha+\gamma,\quad y=\gamma\tag{9}\]
ein. Dann hat man nur noch die eine Gleichung:
\[\EqKey{or-eq-863-10}4p^{\nu}=x^{2}-Dy^{2},\tag{10}\]
\emph{wo die ganzen Zahlen \(x\), \(y\) entweder teilerfremd sind oder den größten gemeinsamen Teiler \(2\) haben, letzteres jedoch nur, wenn \(\gamma\) gerade, also \(\alpha\) und damit \(p\) ungerade sind.} Ist \(\nu\) der kleinste positive Exponent, für den \(4p^{\nu}\) eine Darstellung \Go{or-eq-863-10}{(10)} in derartigen Zahlen \(x\), \(y\) gestattet, so sagen wir, die Primzahl \(p\) „gehöre zum Exponenten \(\nu\)“. Umgekehrt berechnen sich dann auch immer aus \Go{or-eq-863-9}{(9)} zwei zugehörige ganze Zahlen \(\alpha\), \(\gamma\), die teilerfremd sind. Ist nämlich \(D\equiv 0 \pmod{4}\), so ist \(x\) notwendig gerade, und die beiden ersten Gleichungen \Go{or-eq-863-9}{(9)} liefern \emph{ganze} \(\alpha\), \(\gamma\). Wären sie aber zugleich gerade, so wären auch \(x\) und \(y\) gerade, also \(p\) ungerade, was der für \(\alpha\), \(\gamma\) bestehenden ersten Gleichung \Go{or-eq-862-8}{(8)} widerspricht. Ist zweitens \(D\equiv 1 \pmod{4}\), so ist \(x\equiv y \pmod{2}\) wegen \Go{or-eq-863-10}{(10)}, und die aus den letzten Gleichungen \Go{or-eq-863-9}{(9)} folgenden \(\alpha\), \(\gamma\) sind ganz. Wären sie (und damit auch \(x\) und \(y\)) zugleich gerade, so wäre \(p\) ungerade. Dann aber fände man aus \Go{or-eq-863-10}{(10)}:
\[1\equiv p^{\nu}=\left(\frac{x}{2}\right)^{2}-D\left(\frac{y}{2}\right)^{2}\equiv\frac{x-y}{2}=\alpha \pmod{2},\]
was der Annahme eines geraden \(\alpha\) widerspricht.

Es sei nun \(p\) irgend eine bei den Formen unserer Diskriminante \(D\) als erster Koeffizient mögliche Primzahl, die dann zu einem in \(h(D)\) aufgehenden Exponenten \(\nu\) gehört. Wir wählen die Zahlen \(x\), \(y\) in \Go{or-eq-863-10}{(10)} etwa positiv, berechnen \(\alpha\), \(\gamma\) und bestimmen irgend eine zugehörige Substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) der Gruppe \(\mathfrak{G}\). Diese Substitution transformiert die Hauptform in eine mit ihr äquivalente Form \((p^{\nu}, b', c_0')\), deren mittlerer durch \(p\) nicht teilbarer Koeffizient der Kongruenz:
\[b'^{2}\equiv D \pmod{4p^{\nu}}\tag{11}\]
genügt. Wendet man jetzt noch irgend eine Substitution \(\begin{pmatrix} 1, & \beta \\ 0, & 1 \end{pmatrix}\) an, so erscheint eine äquivalente Form mit dem gleichen ersten Koeffizienten \(p^{\nu}\), einem \(\mkern-8mu\mon{2p^{\nu}}\) beliebig geänderten mittleren und einem entsprechend \NFolio{FR3}{334}geänderten dritten Koeffizienten. \emph{Jede so zu erreichende Form \((p^{\nu}, b, c_0)\) kann dann als Ergebnis \(\nu\)-maliger Komposition der Form \((p, b, c_0p^{\nu-1})\) mit sich selbst hergestellt werden, und die durch die letztere Form repräsentierte Klasse \(\mathfrak{F}\) hat als Element der Kompositionsgruppe \(\mathfrak{G}_{h(D)}\) die Periode \(\nu\).}

Ist, wie eben \(\mathfrak{F}\), die Klasse von \((p, b', c_0'p^{\nu-1})\) und \(\mathfrak{F}'\) irgend eine Klasse, so repräsentieren wir die letztere durch eine Form \((a, b'', c'')\) mit einem durch \(p\) nicht teilbaren \(a\). Wir durften oben \(b'\) noch beliebig \(\mkern-8mu\mon{2p^{\nu}}\) ändern und können entsprechend \(b''\) bei gleichem \(a\), ohne aus \(\mathfrak{F}'\) herauszugehen, beliebig \(\mkern-8mu\mon{2a}\) (bei zugehöriger Änderung von \(c''\)) abändern. Hiervon machen wir Gebrauch, indem wir eine Zahl \(b\) aus
\[b\equiv b' \pmod{2p^{\nu}},\quad b\equiv b'' \pmod{2a}\]
bestimmen. Eine solche Zahl ist angebbar, obgleich die Moduln den größten gemeinsamen Teiler 2 haben. Ist nämlich \(a\) ungerade, so ersetze man den zweiten Modul \(2a\) zunächst durch \(a\), der dann teilerfremd zum ersten Modul ist. Man bestimme eine Zahl \(b\), für die die erste der vorstehenden Kongruenzen und \(b\equiv b'' \pmod{a}\) gilt. Da stets \(b\equiv b'' \pmod{2}\) gilt, so besteht auch die Kongruenz \(b\equiv b'' \pmod{2a}\). Ist \(a\) gerade, so ist \(p\) ungerade, und man operiert dann entsprechend mit der ersten Kongruenz. Es ist hiernach möglich, die beiden Klassen \(\mathfrak{F}\) und \(\mathfrak{F}'\) durch zwei Formen:
\[(p, b, c_0p^{\nu-1}),\quad (a, b, c)=(a, b, c_1p^{\nu})\tag{12}\]
mit gleichen mittleren Koeffizienten \(b\) und einem durch \(p\) nicht teilbaren \(a\) zu repräsentieren. Hier ist \(c\) durch \(p^{\nu}\) teilbar und durfte deshalb gleich \(c_1p^{\nu}\) gesetzt werden.

Das Element \(\mathfrak{F}\) der Gruppe \(\mathfrak{G}_{h(D)}\) erzeugt einen \emph{zyklischen Teiler \(\mathfrak{G}_{\nu}\) der Ordnung \(\nu\)} dieser Gruppe, bestehend aus den Klassen \(\mathfrak{F}\), \(\mathfrak{F}^{2}\), \(\cdots\), \(\mathfrak{F}^{\nu}=\mathfrak{F}_0\), die durch die Formen:
\[(p, b, c_0p^{\nu-1}),\quad (p^{2}, b, c_0p^{\nu-2}), \cdots, (p^{\nu}, b, c_0)\tag{13}\]
repräsentiert werden. Die Hauptklasse \(\mathfrak{F}^{\nu}=\mathfrak{F}_0\) kann auch durch \(\mathfrak{F}^{0}\) bezeichnet werden und läßt sich durch \((1, b, c_0p^{\nu})\) repräsentieren, wenn man nicht die Hauptform bevorzugen will. Auf Grund der Kompositionsbetrachtungen am Anfang des Paragraphen ergibt sich dann der Satz: \emph{Die zu der beliebigen Klasse \(\mathfrak{F}'\) gehörende Nebengruppe \(\mathfrak{G}_{\nu}\cdot\mathfrak{F}'\) besteht aus den \(\nu\) Klassen \(\mathfrak{F}'\), \(\mathfrak{F}\cdot\mathfrak{F}'\), \(\mathfrak{F}^{2}\cdot\mathfrak{F}'\), \(\cdots\), \(\mathfrak{F}^{\nu-1}\cdot\mathfrak{F}'\), die repräsentiert werden durch die Formen:}
\[(a, b, c_1p^{\nu}),\quad (pa, b, c_1p^{\nu-1}), \cdots, (p^{\nu-1}a, b, c_1p).\tag{14}\]
Die zu den Elementen der Nebengruppe gehörenden Klasseninvarianten aber sind:
\[j(\omega),\quad j\left(\frac{\omega}{p}\right),\quad j\left(\frac{\omega}{p^{2}}\right),\quad \cdots,\quad j\left(\frac{\omega}{p^{\nu-1}}\right),\quad \omega=\frac{-b+i\sqrt{|D|}}{2a},\tag{15}\]
wo \(\omega\) die zuletzt angegebene Bedeutung hat.

\NFolio{FR3}{335}\Head{\SecKey{2.4-s7}\HeadMark{2.4-h867}{§ 7. Diskriminante der Transformationsgleichung bei Primzahlgrad}§ 7. Diskriminante der Transformationsgleichung bei Primzahlgrad.}
Zur Aufstellung von Beziehungen zwischen den Klasseninvarianten gleicher Diskriminante benutzt man Angaben über die Diskriminante der irreduziblen Transformationsgleichung:
\[\EqKey{or-eq-868-1}F_p(j', j)=0\tag{1}\]
für primzahligen Transformationsgrad \(p\). Diese Gleichung \((p+1)^{\text{ten}}\) Grades für \(j'\) hat die Wurzeln:
\[\EqKey{or-eq-868-2}j'=j(p\omega),\quad j\left(\frac{\omega}{p}\right),\quad j\left(\frac{\omega+1}{p}\right),\quad \cdots,\quad j\left(\frac{\omega+p-1}{p}\right).\tag{2}\]
Die Diskriminante der Gleichung \Go{or-eq-868-1}{(1)} ist eine rationale ganze ganzzahlige Funktion \(\Delta_p(j)\) von \(j\) und damit eine Modulform erster Stufe, die im „DB“ von \(\mathfrak{G}\) nur in der Spitze \(\omega=i\infty\) einen Pol und im Innern des „DB“ eine dem Grade in \(j\) entsprechende Anzahl von Nullpunkten aufweist. Da im einzelnen Nullpunkte \(\omega\) zwei unter den Wurzeln \Go{or-eq-868-2}{(2)} gleich, also ihre Argumente bezüglich \(\mathfrak{G}\) äquivalent ausfallen, so handelt es sich dabei um besondere Werte \(\omega\), die Lösungen ganzzahliger quadratischer Gleichungen negativer Diskriminanten sind. Bei einem solchen \(\omega\) ist dann das zweite Argument \(j(\omega)\) in \Go{or-eq-868-1}{(1)} eine Klasseninvariante. Es soll festgestellt werden, welche Klasseninvarianten in dieser Art von den Wurzeln der Gleichung \(\Delta_p(j)=0\) geliefert werden.

Zunächst ist zu bemerken, \emph{daß die Klasseninvarianten \(j=0\) und \(12^{3}\), den Diskriminanten \(D=-3\) und \(-4\) entsprechend, stets zu den Wurzeln von \(\Delta_p(j)=0\) gehören.} Benutzt man nämlich als zugehörige \(\omega\) die Werte \(\varrho\) und \(i\), so sind die drei ersten Wurzeln \Go{or-eq-868-2}{(2)} bzw. die beiden ersten einander gleich. So hat man z. B. bei Benutzung der Substitution \(\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix}\):
\[j\left(\frac{\varrho+1}{p}\right)=j\left(\frac{-1}{p\varrho}\right)=j(p\varrho).\]
Wir fragen demnach, welche Klasseninvarianten mit \(D<-4\) von den übrigen Wurzeln der Gleichung \(\Delta_p(j)=0\) geliefert werden.

Die \((p+1)\) Lösungen \Go{or-eq-868-2}{(2)} der Gleichung \Go{or-eq-868-1}{(1)} sind „konjugierte“ Modulfunktionen \(p^{\text{ter}}\) Stufe; denn sie lassen sich nach \Go{or-eq-782-10}{(10)} \Go{or-f-FR3-298}{S. 298} alle in der Gestalt:
\[\EqKey{or-eq-870-3}j(p\omega),\quad j\left(pU_1(\omega)\right),\quad j\left(pU_2(\omega)\right),\quad \cdots,\quad j\left(pU_p(\omega)\right)\tag{3}\]
darstellen, unter \(U_1\), \(U_2\), \(\cdots\), \(U_p\) geeignet gewählte Substitutionen aus \(\mathfrak{G}\) verstanden. Sind nun für den besonderen Wert \(\omega\) irgend zwei unserer \((p+1)\) Funktionen, etwa \(j\left(pU_i(\omega)\right)\) und \(j\left(pU_k(\omega)\right)\) gleich\Fn{Die identische Substitution sei hierbei durch \(U_0\) bezeichnet.}, so sind für den mit \(\omega\) äquivalenten Wert \(\omega'=U_i(\omega)\), mit dem wir an Stelle von \(\omega\) ebensogut arbeiten können, die Funktion \(j(p\omega')\) und eine der letzten \NFolio{FR3}{336}\(p\) Funktionen \Go{or-eq-870-3}{(3)} oder \Go{or-eq-868-2}{(2)}, etwa \(j\left(\frac{\omega'+l}{p}\right)\), einander gleich. Aber an Stelle von \(\omega'\) können wir auch mit dem äquivalenten Werte \(\omega''=\omega'+l\) arbeiten, und für diesen werden dann die beiden ersten Funktionen \Go{or-eq-868-2}{(2)} einander gleich. Bei der Art unserer Fragestellung schränken wir demnach die Allgemeinheit der Betrachtung nicht ein, falls wir nur noch die Gleichheit der beiden ersten Wurzeln \Go{or-eq-868-2}{(2)} verfolgen. Schon dieser Ansatz führt zu allen von \(0\) und \(12^{3}\) verschiedenen Wurzeln der Gleichung \(\Delta_p(j)=0\).

Die Gleichheit der beiden ersten Wurzeln \Go{or-eq-868-2}{(2)} für \(\omega\) findet aber stets und nur dann statt, wenn eine Substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) in \(\mathfrak{G}\) so bestimmt werden kann, daß die Gleichung:
\[\EqKey{or-eq-871-4}\frac{\omega}{p}=\frac{\alpha p\omega+\beta}{\gamma p\omega+\delta},\quad \gamma p\omega^{2}+(\delta-\alpha p^{2})\omega-\beta p=0\tag{4}\]
für dieses \(\omega\) zutrifft. Da \(\gamma\) offenbar von 0 verschieden sein muß, so dürfen wir auch \(\gamma>0\) annehmen. Ist also das der Gleichung \Go{or-eq-871-4}{(4)} genügende \(\omega\) der Nullpunkt der ursprünglichen positiven Form \((a, b, c)\) der Diskriminante \(D\), so haben wir, unter \(\tau\) eine positive ganze Zahl verstanden, den Ansatz:
\[\EqKey{or-eq-871-5}\gamma p=\tau a,\quad \delta-\alpha p^{2}=\tau b,\quad -\beta p=\tau c,\quad D=b^{2}-4ac.\tag{5}\]
Die hieraus folgenden Ausdrücke von \(\beta\), \(\gamma\), \(\delta\) trage man in \(\alpha\delta-\beta\gamma=1\) ein und findet so für \(\alpha\) die quadratische Gleichung:
\[\alpha^{2}p^{2}+\alpha\tau b+\frac{ac\tau^{2}-p^{2}}{p^{2}}=0.\tag{6}\]
Die Diskriminante dieser Gleichung für \(\alpha\) ist eine ganze Zahl. Sie muß aber ein ganzes \emph{Quadrat} \(\sigma^{2}\) sein, da \(\alpha\) eine \emph{rationale} ganze Zahl sein soll. Man gelangt zur Gleichung:
\[\EqKey{or-eq-871-7}4p^{2}=\sigma^{2}-D\tau^{2}.\tag{7}\]

Wäre nun \(\tau\) durch \(p\) teilbar, so würde auch \(\sigma\equiv 0 \pmod{p}\) gelten, und wir würden zu den schon erledigten Fällen \(D=-3\) und \(D=-4\) zurückgelangen. Also ist \(\tau\) nicht durch \(p\) teilbar. Dann aber müssen wegen \Go{or-eq-871-5}{(5)} die Koeffizienten \(a\) und \(c\) durch \(p\) teilbar sein, und mithin folgt weiter:
\[b\not\equiv 0,\quad D\not\equiv 0,\quad \sigma\not\equiv 0 \pmod{p},\tag{8}\]
da \((a, b, c)\) ursprünglich ist. Für die quadratische Form schreiben wir hiernach genauer \((pa_0, b, pc_0)\), die Gleichungen \Go{or-eq-871-5}{(5)} nehmen die Gestalt an:
\[\EqKey{or-eq-872-9}\beta=-\tau c_0,\quad \gamma=\tau a_0,\quad \delta=\alpha p^{2}+\tau b,\quad D=b^{2}-4p^{2}a_0c_0,\tag{9}\]
und für \(\alpha\) folgt die quadratische Gleichung:
\[\EqKey{or-eq-872-10}\alpha^{2}p^{2}+\alpha\tau b+(a_0c_0\tau^{2}-1)=0,\tag{10}\]
deren beide Lösungen diese sind:
\[\alpha=\frac{-\tau b\pm\sigma}{2p^{2}}.\tag{11}\]

\NFolio{FR3}{337}Es ist jetzt möglich, die gestellte Frage zu beantworten. \emph{Für die gesuchten Klasseninvarianten kommen nur negative Diskriminanten \(D\) des Intervalls:}
\[\EqKey{or-eq-873-12}-4>D>-4p^{2}\tag{12}\]
\emph{in Frage, die nicht durch \(p\) teilbar sind und mindestens eine Lösung der Gleichung \Go{or-eq-871-7}{(7)} in ganzen, durch \(p\) nicht teilbaren Zahlen \(\sigma\), \(\tau\) zulassen, von denen \(\tau>0\) ist.} Es muß also jedenfalls, wenn \(p\) ungerade ist, \(D\) quadratischer Rest von \(p\) sein, und wenn \(p=2\) ist, muß \(D\equiv 1 \pmod{8}\) gelten. Die beiden Zahlen \(\sigma\) und \(\tau\) sind zufolge \Go{or-eq-871-7}{(7)} teilerfremd, oder sie haben den größten gemeinsamen Teiler 2, letzteres jedoch nur, wenn \(p\) ungerade ist, da \(\sigma\) und \(\tau\) nicht durch \(p\) teilbar sind.

Es sei nun ein zulässiges \(D\) und ein Zahlenpaar \(\sigma\), \(\tau\) vorgelegt. Dann ist zunächst leicht zu zeigen, \emph{daß jede der \(h(D)\) zugehörigen Klassen \(\mathfrak{F}\) durch eine Form \((pa_0, b, pc_0)\) repräsentierbar ist.} Dies ist einleuchtend, falls \(p=2\) ist. Dann ist nämlich \(D\equiv 1 \pmod{8}\), so daß für jede Form \(4ac\) durch 8, also \(ac\) durch 2 teilbar ist. Da \(a\) und \(c\) durch die Substitution \(T\) aus \(\mathfrak{G}\) vertauscht werden, so dürfen wir \(a\) als gerade voraussetzen. Sollte \(c\) ungerade sein, so hat die äquivalente Form \((a, 2a+b, a+b+c)\) geraden dritten Koeffizienten. Ist \(p\) ungerade, so wählen wir aus \(\mathfrak{F}\) eine Form \((a', b', c')\) mit einem durch \(p\) nicht teilbaren \(a'\) und bestimmen eine Substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\), deren \(\alpha\), \(\gamma\) die Kongruenzen:
\[2\alpha a'+\gamma b'\equiv\tau,\quad \gamma\equiv\sigma \pmod{p}\]
erfüllen\Fn{Da \(2a'\) nicht durch \(p\) teilbar ist, so kann man zunächst diese Kongruenzen durch ein „gegen \(p\) teilerfremdes Restpaar“ (vgl. \Go{or-f-FR3-294}{S. 294}, schon \(\sigma\) ist nicht durch \(p\) teilbar) \(\alpha\), \(\gamma\) lösen und dann \(\alpha\), \(\gamma\) nötigenfalls \(\mkern-8mu\mon{p}\) noch derart abändern, daß zwei teilerfremde \(\alpha\), \(\gamma\) vorliegen (vgl. \Go{or-f-FR3-295}{S. 295}).}. Für den nach der ersten Gleichung \Go{or-eq-694-4}{(4)} \Go{or-f-FR3-264}{S. 264} zu berechnenden ersten Koeffizienten der transformierten Form ergibt sich:
\[4a'a=(2\alpha a'+\gamma b')^{2}-D\gamma^{2}\equiv\tau^{2}-D\sigma^{2}\equiv 0 \pmod{p},\]
also \(a\equiv 0 \pmod{p}\). Sollte jetzt \(c\not\equiv 0 \pmod{p}\) sein, so können wir nach \Go{or-f-FR3-331}{S. 331} ff. zu einer äquivalenten Form mit dem gleichen \(a\) und einem durch \(p\) teilbaren \(c\) gelangen.

Da \(a\) und \(c\) durch \(p\) teilbar sind, so gilt \(D\equiv b^{2} \pmod{4p^{2}}\) und also zufolge \Go{or-eq-871-7}{(7)}:
\[(\sigma+b\tau)(\sigma-b\tau)\equiv 0 \pmod{4p^{2}}.\tag{13}\]
Ist erstlich \(p\) ungerade, so können hier nicht beide Faktoren links durch \(p\) teilbar sein, weil ihre Summe \(2\sigma\not\equiv 0 \pmod{p}\) ist. Also ist der eine Faktor nicht durch \(p\), dann aber der andere durch \(p^{2}\) teilbar. Wir bestimmen das Vorzeichen von \(\sigma\) so, daß \(\sigma+b\tau\equiv 0 \pmod{p^{2}}\) gilt. Es gilt aber auch \(\sigma+b\tau\equiv 0 \pmod{2}\), da bei ungeraden \(D\) und \(b\) aus \Go{or-eq-871-7}{(7)} \NFolio{FR3}{338}sich \(\sigma\equiv\tau \pmod{2}\) ergibt, bei geraden \(D\) und \(b\) aber \(\sigma\equiv 0 \pmod{2}\) folgt. Also hat man:
\[\EqKey{or-eq-875-14}\alpha=-\frac{\sigma+b\tau}{2p^{2}}\tag{14}\]
zu setzen, um ein ganzzahliges \(\alpha\) zu erhalten. Ist aber \(p=2\) und also:
\[D\equiv 1 \pmod{8},\quad b\equiv\sigma\equiv 1 \pmod{2},\quad D\equiv b^{2} \pmod{16},\]
so folgt aus \Go{or-eq-871-7}{(7)}:
\[(\sigma+b\tau)(\sigma-b\tau)\equiv 0 \pmod{16}.\]
Es können aber nicht beide Faktoren links durch 4 teilbar sein, da ihre Summe das Doppelte einer ungeraden Zahl \(\sigma\) ist. Mithin ist ein Faktor durch 2 und dann notwendig der andere durch 8 teilbar. Wir wählen das Vorzeichen von \(\sigma\) so, daß \((\sigma+b\tau)\) durch 8 teilbar ist, und finden dann aus \Go{or-eq-875-14}{(14)} wieder ein einziges zugehöriges \emph{ganzes \(\alpha\).}

Aus \Go{or-eq-872-9}{(9)} ergeben sich weiter \(\beta\), \(\gamma\) und \(\delta\) als ganze Zahlen, die wegen \Go{or-eq-872-10}{(10)} mit \(\alpha\) die Gleichung \(\alpha\delta-\beta\gamma=1\) erfüllen. Die Invariante unserer Klasse \(\mathfrak{F}\) ist also tatsächlich eine Wurzel der Gleichung \(\Delta_p(j)=0\). Die Frage nach dem Auftreten mehrfacher Wurzeln der Transformationsgleichung \Go{or-eq-868-1}{(1)} ist damit vollständig aufgeklärt: \emph{Die durch Nullsetzen der Diskriminante dieser Gleichung entstehende Gleichung \(\Delta_p(j)=0\) hat neben den stets auftretenden Lösungen \(j=0\) und \(j=12^{3}\) jede Klasseninvariante einer durch \(p\) nicht teilbaren, dem Intervall \Go{or-eq-873-12}{(12)} angehörenden Diskriminante \(D\), für die eine Lösung der Gleichung \Go{or-eq-871-7}{(7)} in ganzen, durch \(p\) nicht teilbaren Zahlen \(\sigma\), \(\tau\) existiert, zur Wurzel, und damit sind zugleich alle Wurzeln von \(\Delta_p(j)=0\) erschöpft.}

Die Gleichung \Go{or-eq-871-7}{(7)} ordnet sich der Gleichung \Go{or-eq-863-10}{(10)} \Go{or-f-FR3-333}{S. 333} unter. Wenn daselbst \(\nu\) der kleinste positive Exponent ist, für den eine Lösung der Gleichung \Go{or-eq-863-10}{(10)} \Go{or-f-FR3-333}{S. 333} in ganzen Zahlen \(x\), \(y\) existiert, die teilerfremd sind oder (jedoch nur bei ungeradem \(p\)) den größten gemeinsamen Teiler 2 haben, so sagen wir, „\(p\) gehöre bezüglich \(D\) zum Exponenten \(\nu\)“. Gibt es bereits für \(\nu=1\) eine Lösung \(x\), \(y\), so hat man stets auch für \(\nu=2\) die Lösung:
\[\sigma=x^{2}-2p,\quad \tau=xy.\]
Wir können demnach die Diskriminanten, deren Klasseninvarianten die Wurzeln von \(\Delta_p(j)=0\) sind, auch dahin charakterisieren, \emph{daß es sich um die durch \(p\) nicht teilbaren \(D\) des Intervalls \Go{or-eq-873-12}{(12)} handelt, bezüglich deren die Primzahl \(p\) zu einem der Exponenten \(1\) oder \(2\) gehört.}

Man kann das Ergebnis noch etwas anders aussprechen. Mit \((pa_0, b, pc_0)\) hat auch die Form \((p, b, pa_0c_0)\) die Diskriminante \(D\). Ist \(\mathfrak{F}\) die Klasse dieser letzteren Form und \((a', b', c')\) eine beliebige Form von \(\mathfrak{F}\), so gibt es nach \Go{or-eq-694-4}{(4)} \Go{or-f-FR3-264}{S. 264} zwei teilerfremde ganze Zahlen \(\alpha\), \(\gamma\), die die Gleichung:
\[p=a'\alpha^{2}+b'\alpha\gamma+c'\gamma^{2}\] \NFolio{FR3}{339}befriedigen. Nach \Go{or-f-FR3-285}{S. 285} ist also die Zahl \(p\) „durch die Formklasse \(\mathfrak{F}\) darstellbar“\Fn{Und zwar „eigentlich darstellbar“, insofern \(\alpha\) und \(\gamma\) teilerfremd sind. Bei Darstellung einer Primzahl ist dies selbstverständlich.}. Da nun \(p\) bezüglich \(D\) zum Exponenten 1 oder 2 gehört, so ist \(\mathfrak{F}\) nach \Go{or-f-FR3-332}{S. 332} ff. entweder die Hauptklasse oder ergibt, mit sich selbst komponiert, die Hauptklasse, wo dann \(\mathfrak{F}\) nach \Go{or-f-FR3-285}{S. 285} \emph{ambig} ist. Liegt aber einer dieser beiden Fälle vor, so gelangen wir nach \Go{or-f-FR3-332}{S. 332} ff. auch umgekehrt zu einer brauchbaren Lösung unserer jetzigen Gleichung \Go{or-eq-871-7}{(7)}. Wir können demnach dem Ergebnis auch die Gestalt geben, \emph{daß es sich um die durch \(p\) nicht teilbaren \(D\) des Intervalls \Go{or-eq-873-12}{(12)} von der Art handelt, daß \(p\) durch die Hauptklasse oder eine der ambigen Klassen der Diskriminante \(D\) darstellbar ist.}

\Head{\SecKey{2.4-s8}\HeadMark{2.4-h879}{§ 8. Angaben über Multiplikatorgleichungen}§ 8. Angaben über Multiplikatorgleichungen.}
Um die Aufstellung von Beziehungen zwischen den Klasseninvarianten gleicher Diskriminante nicht unterbrechen zu müssen, werden hier einige Angaben über Multiplikatorgleichungen erster Stufe vorausgesandt. \Sp{Jacobi} fand, daß der bei Transformation \(s^{\text{ten}}\) Grades des elliptischen Integrals erster Gattung auftretende „Multiplikator“ einer Gleichung \(\psi(s)^{\text{ten}}\) Grades genügt, die nach ihm „Multiplikatorgleichung“ heißt und mit der Transformationsgleichung für den Integralmodul (der \Sp{Jacobi}schen Modulargleichung) nahe verwandt erscheint. In der \Sp{Klein}schen Theorie der Modulfunktionen ist der Begriff sachgemäß dahin verallgemeinert, daß man jede Transformationsgleichung für eine Modul\emph{form} als eine „Multiplikatorgleichung“ bezeichnet. Wir haben in \Go{or-2.4-s9}{§ 9} einen wichtigen Gebrauch von den Multiplikatorgleichungen für die in \GoV{II}{or-f-FR2-89}{II, 89} unter (16) gegebene Modulform erster Stufe \(\Delta(\omega_1, \omega_2)\) zu machen\Fn{Es ist hier steile Schrift benutzt, um eine Verwechslung mit der Diskriminante \(\Delta_p(j)\) der Transformationsgleichung für \(j(\omega)\) zu vermeiden. In der algebraischen Theorie ist \(\Delta\) nach \GoV{II}{or-eq-234-12}{(12)} in \GoV{II}{or-f-FR2-88}{II, 88} die „Diskriminante“ des Ausdrucks dritten Grades unter dem Wurzelzeichen des \Sp{Weierstraß}schen Normalintegrals erster Gattung. \(\Delta\) ist also bei nicht-ausartendem elliptischen Gebilde stets von 0 verschieden. Auch die Produktdarstellung \GoV{II}{or-xq-89-16}{(16)} in \GoV{II}{or-f-FR2-89}{II, 89} zeigt, daß \(\Delta\) im Innern der \(\omega\)-Halbebene nie verschwindet.}.

Der Transformationsgrad sei wieder eine Primzahl \(p\). Zur Aufstellung der Multiplikatorgleichung für diesen Grad bilden wir die allein vom Periodenquotienten \(\omega\) abhängende Funktion:
\[\EqKey{or-eq-881-1}M(\omega)=\frac{\Delta\left(\frac{\omega_1}{p}, \omega_2\right)}{\Delta(\omega_1, \omega_2)}.\tag{1}\]
Man zeigt sofort, daß es sich hier um eine Invariante der Transformationsgruppe \(\mathfrak{T}'\) handelt. Die Funktion \Go{or-eq-881-1}{(1)} ist demnach eine unter \((p+1)\) bezüglich \(\mathfrak{G}\) konjugierten Funktionen. Zu einer sachgemäßen Unterscheidung \NFolio{FR3}{340}dieser Funktionen gebraucht man in der Transformationstheorie untere Indizes \(\infty\), \(0\), \(1\), \(2\), \(\cdots\), \(p-1\), indem man schreibt:
\[\EqKey{or-eq-881-2}M_{\infty}(\omega)=\frac{\Delta\left(\omega_1, \frac{\omega_2}{p}\right)}{\Delta(\omega_1, \omega_2)},\quad M_l(\omega)=\frac{\Delta\left(\frac{\omega_1+l\omega_2}{p}, \omega_2\right)}{\Delta(\omega_1, \omega_2)},\quad l=0, 1, \cdots, p-1.\tag{2}\]
Wir übertragen die Bezeichnung auf die in \Go{or-eq-833-8}{(8)} \Go{or-f-FR3-319}{S. 319} gegebenen \((p+1)\) Wurzeln der Transformationsgleichung für \(j(\omega)\), die wir demnach kurz \(j_{\infty}(\omega)\),\Sic{174} \(j_1(\omega)\), \(j_2(\omega)\), \(\cdots\), \(j_{p-1}(\omega)\) nennen. Dabei ist insbesondere \(M_0(\omega)\) die in \Go{or-eq-881-1}{(1)} gegebene Funktion \(M(\omega)\).

Aus \GoV{II}{or-eq-235-17}{(17)} in \GoV{II}{or-f-FR2-89}{II, 89} berechnen sich für die Funktionen \Go{or-eq-881-2}{(2)} die Reihenentwicklungen:
\[\EqKey{or-eq-882-3}\left\{\begin{aligned} M_{\infty}&=p^{12}\cdot q^{2(p-1)}(1+24q^{2}+\cdots),\\ M_l&=\varepsilon^{-(p-1)}\Sic{175}q^{-\frac{2}{p}(p-1)}(1-24\varepsilon^{l}q^{\frac{2}{p}}+\cdots),\end{aligned}\right.\tag{3}\]
wo \(\varepsilon\) die primitive \(p^{\text{te}}\) Einheitswurzel \(e^{\frac{2i\pi}{p}}\) ist und, abgesehen von Einheitswurzeln, die Koeffizienten rationale ganze Zahlen sind. Die symmetrischen Grundfunktionen dieser \((p+1)\) Funktionen \Go{or-eq-882-3}{(3)} sind Modulfunktionen erster Stufe, die nur in der Spitze \(\omega=i\infty\) des „DB“ von \(\mathfrak{G}\) unendlich werden, also rationale ganze Funktionen von \(j(\omega)\) sind. Die Reihenentwicklungen dieser Funktionen nach \(q^{2}\) haben durchweg rationale \emph{ganze} Zahlenkoeffizienten, so daß sie sich auf Grund der schon \Go{or-f-FR3-320}{S. 320} ausgeübten Schlußweise als ganze ganzzahlige Funktionen von \(j\) darstellen. \emph{Die \((p+1)\) Funktionen \Go{or-eq-881-2}{(2)} sind hiernach die Lösungen einer Gleichung:}
\[\EqKey{or-eq-882-4}M^{p+1}+G_0(j)M^{p}+G_1(j)M^{p-1}+\cdots+G_p(j)=0,\tag{4}\]
\emph{deren Koeffizienten ganze ganzzahlige Funktionen von \(j\) sind.} Zufolge der Eigenschaft der Modulform \(\Delta(\omega_1, \omega_2)\), im „Innern“ der \(\omega\)-Halbebene nicht zu verschwinden, kann das Produkt der Funktionen \Go{or-eq-882-3}{(3)} und damit die ganze Funktion \(G_p(j)\) für endliche Werte \(j\) nicht verschwinden. Sie ist demnach eine Konstante. Als Anfangsglied der Reihenentwicklung des Produktes der \((p+1)\) Funktionen \Go{or-eq-882-3}{(3)} findet man aber \(p^{12}\). Wir notieren demnach als Zusatz: \emph{Das Absolutglied der Gleichung \Go{or-eq-882-4}{(4)} ist mit der Konstanten \(p^{12}\) identisch.}

Die Gleichung \Go{or-eq-882-4}{(4)} ist die zu benutzende „Multiplikatorgleichung“. Man kann sie auch als eine Transformationsgleichung für die Modulform \(\Delta(\omega_1, \omega_2)\) bezeichnen, und sie ist, wie man leicht sieht, eine „Tschirnhausresolvente“ (vgl. \GoV{I}{or-f-FR1-164}{I, 164}) der Transformationsgleichung \(F_p(j', j)=0\). Man hat nämlich die \((p+1)\) Gleichungen:
\[\EqKey{or-eq-883-5}M_{\infty}j_{\infty}^{k}+M_0j_0^{k}+M_1j_1^{k}+\cdots+M_{p-1}j_{p-1}^{k}=f_k(j),\quad k=0, 1, 2, \cdots, p,\tag{5}\]
wo rechts wieder ganze ganzzahlige Funktionen von \(j\) stehen. Die links stehenden symmetrischen Ausdrücke in je \((p+1)\) konjugierten Funktionen \(p^{\text{ter}}\) Stufe sind Modulfunktionen erster Stufe, die sich in bekannter Überlegung als ganz und ganzzahlig in \(j\) erweisen. Das Quadrat der Determinante \NFolio{FR3}{341}dieser \((p+1)\) linearen Gleichungen \Go{or-eq-883-5}{(5)} für die \(M\) ist (vgl. \GoV{I}{or-f-FR1-108}{I, 108}) die Diskriminante \(\Delta_p(j)\) der Transformationsgleichung für \(j\). Auf Grund bekannter Sätze über symmetrische Funktionen findet man durch Auflösung der Gleichungen \Go{or-eq-883-5}{(5)} nach \(M_{\infty}\) für diese Funktion eine Darstellung:
\[\Delta_p(j)\cdot M_{\infty}=g_0(j)+g_1(j)j_{\infty}+g_2(j)j_{\infty}^{2}+\cdots+g_p(j)j_{\infty}^{p},\tag{6}\]
wo die \(g\) wieder ganze ganzzahlige Funktionen von \(j\) sind. Übt man hier auf \(\omega\) die Substitution \(\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix}\) aus und auf die entstehende Gleichung sodann wiederholt die Substitution \(\begin{pmatrix} 1, & 1 \\ 0, & 1 \end{pmatrix}\), so ergeben sich für die übrigen Funktionen \(M\) die entsprechenden Gleichungen:
\[\Delta_p(j)\cdot M_l=g_0(j)+g_1(j)j_l+g_2(j)j_l^{2}+\cdots+g_p(j)j_l^{p},\quad l=0, 1, 2, \cdots, p-1.\tag{7}\]
Damit stellt sich in der Tat die Multiplikatorgleichung \Go{or-eq-882-4}{(4)} als Resolvente der Transformationsgleichung dar.

Insbesondere notieren wir für die Funktion \Go{or-eq-881-1}{(1)} eine Darstellung:
\[\EqKey{or-eq-884-8}M(\omega)=\frac{\Delta\left(\frac{\omega_1}{p}, \omega_2\right)}{\Delta(\omega_1, \omega_2)}=R\left[j(\omega), j\left(\frac{\omega}{p}\right)\right]\tag{8}\]
\emph{als rationale Funktion von \(j(\omega)\) und \(j\left(\frac{\omega}{p}\right)\) mit rationalen Zahlenkoeffizienten.} Setzt man für \(\omega\) einen speziellen Wert, für den \(j(\omega)\) eine Klasseninvariante ist, so ist, wie man sogleich beachten wolle, \(M(\omega)\) als Lösung einer Gleichung \Go{or-eq-882-4}{(4)} mit ganzen algebraischen Koeffizienten selbst eine \emph{ganze} algebraische Zahl. Die Darstellung \Go{or-eq-884-8}{(8)} könnte hierbei freilich dadurch illusorisch werden, daß \(j(\omega)\) eine der Wurzeln von \(\Delta_p(j)=0\) ist und damit die rechte Seite von \Go{or-eq-884-8}{(8)} in der Gestalt \(\frac{0}{0}\) erscheint. Bei Gebrauch der Gleichung \Go{or-eq-884-8}{(8)} erfordert diese Möglichkeit stets noch eine besondere Prüfung.

\Head{\SecKey{2.4-s9}\HeadMark{2.4-h885}{§ 9. Beziehungen zwischen den Klasseninvarianten der Diskriminante D}§ 9. Beziehungen zwischen den Klasseninvarianten der Diskriminante \(D\).}
Es werden jetzt die Entwicklungen in \Go{or-2.4-s6}{§ 6} fortgesetzt. Daselbst war \(p\) irgend eine in \(D\) nicht aufgehende Primzahl, von der \(D\) quadratischer Rest ist. Die Form \((p, b, c_0p^{\nu-1})\) gehörte der mit \(\mathfrak{F}\) bezeichneten Formklasse an. Eine beliebige Formklasse unter den \(h(D)\) zur Diskriminante \(D\) gehörenden Klassen war \(\mathfrak{F}'\) genannt, sie war repräsentiert durch die Form \((a, b, c_1p^{\nu})\) mit dem auch schon bei der Form \((p, b, c_0p^{\nu-1})\) der Klasse \(\mathfrak{F}\) vorliegenden (durch \(p\) nicht teilbaren) zweiten Koeffizienten \(b\) und einem durch \(p\) gleichfalls nicht teilbaren \(a\). Zur Abkürzung bezeichnen wir die Klasseninvariante durch Anfügung des Klassensymbols \(\mathfrak{F}\) als Index an \(j\). Wir haben also als Klasseninvariante für \(\mathfrak{F}'\):
\[\EqKey{or-eq-886-1}j_{\mathfrak{F}'}=j(\omega),\quad \omega=\frac{-b+i\sqrt{|D|}}{2a},\tag{1}\] \NFolio{FR3}{342}und zufolge \Go{or-f-FR3-334}{S. 334} ist die Invariante der Klasse \(\mathfrak{F}\cdot\mathfrak{F}'\):
\[j_{\mathfrak{F}\cdot\mathfrak{F}'}=j\left(\frac{\omega}{p}\right),\quad \omega=\frac{-b+i\sqrt{|D|}}{2a}.\tag{2}\]

Es hängen nun für jedes \(\omega\), also auch für den speziellen hier vorliegenden Wert \(\omega\), die beiden Invarianten \(j'=j\left(\frac{\omega}{p}\right)\) und \(j=j(\omega)\) durch die Transformationsgleichung \Go{or-eq-868-1}{(1)} \Go{or-f-FR3-335}{S. 335} zusammen. \emph{Eine der Wurzeln der Gleichung \((p+1)^{\text{ten}}\) Grades:}
\[\EqKey{or-eq-887-3}F_p(j, j_{\mathfrak{F}'})=0\tag{3}\]
\emph{ist demnach die Klasseninvariante \(j=j_{\mathfrak{F}\cdot\mathfrak{F}'}\), und diese Klasseninvariante erweist sich somit als gemeinsame Wurzel der Gleichung \Go{or-eq-887-3}{(3)} und der zur Diskriminante \(D\) gehörenden Klassengleichung:}
\[\EqKey{or-eq-887-4}H_D(j)=0.\tag{4}\]
Haben nun die Gleichungen \Go{or-eq-887-3}{(3)} und \Go{or-eq-887-4}{(4)} noch weitere Wurzeln gemeinsam? Alle \((p+1)\) Wurzeln von \Go{or-eq-887-3}{(3)} sind:
\[j(p\omega),\quad j\left(\frac{\omega+l}{p}\right),\quad \omega=\frac{-b+i\sqrt{|D|}}{2a},\quad l=0, 1, 2, \cdots, p-1.\tag{5}\]
Kommen also hierunter außer für \(l=0\) noch andere Klasseninvarianten der Diskriminante \(D\) vor?

Erstlich ist \(\omega'=p\omega\) Wurzel von:
\[a\omega'^{2}+bp\omega'+c_1p^{\nu+2}=0.\]
Da \((a, bp, c_1p^{\nu+2})\) ursprünglich ist und die Diskriminante \(p^{2}\cdot D\) hat, so gehört \(j(p\omega)\) nicht zu den Wurzeln von \Go{or-eq-887-4}{(4)}. Zweitens ist \(\omega'=\frac{\omega+l}{p}\) mit \(l>0\) Wurzel der quadratischen Gleichung:
\[ap^{2}\omega'^{2}+p(b-2al)\omega'+l(al-b)+c_1p^{\nu}=0,\]
also Nullpunkt der quadratischen Form \(\left(ap^{2}, p(b-2al), l(al-b)+c_1p^{\nu}\right)\) der Diskriminante \(p^{2}\cdot D\). Diese Form kann nur den Teiler \(p\) haben und hat diesen Teiler wirklich (außer für \(l=0\)) für:
\[\EqKey{or-eq-888-6}al-b\equiv 0,\quad l\equiv a^{-1}b \pmod{p}.\tag{6}\]
\emph{Also genügen den Gleichungen \Go{or-eq-887-3}{(3)} und \Go{or-eq-887-4}{(4)} gemeinsam allein die Klasseninvariante \(j_{\mathfrak{F}\cdot\mathfrak{F}'}\) und die zur Form:}
\[\EqKey{or-eq-888-7}(ap, b', c'),\quad b'=b-2al\tag{7}\]
\emph{gehörende Invariante.} Der zweite Koeffizient \(b'\) genügt den Kongruenzen:
\[\EqKey{or-eq-888-8}b'\equiv b \pmod{2a},\quad b'\equiv -b \pmod{2p}\FnM{or9}.\tag{8}\]\FnT{or9}{Aus \text{\Go{or-eq-888-6}{(6)}} folgt die zweite Kongruenz allerdings erst für den Modul \(p\). Indessen gilt auch \(b'\equiv b \pmod{2}\), so daß bei ungeradem \(p\) diese Kongruenz \text{\Go{or-eq-888-8}{(8)}} auch \(\mkern-8mu\mon{2p}\) gilt. Ist aber \(p=2\), so sind \(D\), \(a\) und \(b\) ungerade, \(l=1\), und zufolge \text{\Go{or-eq-888-7}{(7)}} gilt \(b'\not\equiv b \pmod{4}\), also \(b'\equiv b\Sic{176} \pmod{4}\).}
Nach \Go{or-f-FR3-331}{S. 331} ff. entsteht nun \((ap, b', c')\) durch Komposition von \((p, b', ac')\) und \((a, b', c'p)\), und zufolge \Go{or-eq-888-8}{(8)} ist \((p, b', ac')\) mit \((p, -b, c_0p^{\nu-1})\) äquivalent \NFolio{FR3}{343}und \((a, b', c'p)\) mit \((a, b, c_1p^{\nu})\). Die Klasse der Form \Go{or-eq-888-7}{(7)} entsteht also durch Komposition der zu \(\mathfrak{F}\) entgegengesetzten Klasse \(\mathfrak{F}^{-1}\) mit \(\mathfrak{F}'\). Es ist aber \(\mathfrak{F}^{-1}\) mit \(\mathfrak{F}\) stets und nur dann gleich, wenn diese Klasse ambig ist. Man hat also den Satz: \emph{Ist die Klasse \(\mathfrak{F}\) ambig, so haben die Gleichungen \Go{or-eq-887-3}{(3)} und \Go{or-eq-887-4}{(4)} als einzige gemeinsame Wurzel die Invariante \(j_{\mathfrak{F}\cdot\mathfrak{F}'}\) der Klasse \(\mathfrak{F}\cdot\mathfrak{F}'\); ist \(\mathfrak{F}\) nicht ambig, so haben die Gleichungen \Go{or-eq-887-3}{(3)} und \Go{or-eq-887-4}{(4)} genau zwei Wurzeln gemein, nämlich die Invarianten \(j_{\mathfrak{F}\cdot\mathfrak{F}'}\) und \(j_{\mathfrak{F}^{-1}\cdot\mathfrak{F}'}\) der beiden Klassen \(\mathfrak{F}\cdot\mathfrak{F}'\) und \(\mathfrak{F}^{-1}\cdot\mathfrak{F}'\).}

Die Gleichung für die gemeinsame Wurzel bzw. die beiden gemeinsamen Wurzeln ist aus den Gleichungen \Go{or-eq-887-3}{(3)} und \Go{or-eq-887-4}{(4)} durch rationale Rechnungen zu gewinnen. Beachtet man noch, daß die numerischen Koeffizienten in \Go{or-eq-887-3}{(3)} unabhängig von der Auswahl der Klasse \(\mathfrak{F}'\) sind, so ergibt sich der weitere Satz: \emph{Ist \(\mathfrak{F}\) ambig, so ist die Klasseninvariante \(j_{\mathfrak{F}\cdot\mathfrak{F}'}\) eine rationale Funktion:}
\[\EqKey{or-eq-889-9}j_{\mathfrak{F}\cdot\mathfrak{F}'}=R_{\mathfrak{F}}(j_{\mathfrak{F}'})\tag{9}\]
\emph{mit rationalen Koeffizienten, deren Aufbau unabhängig von \(\mathfrak{F}'\) ist; ist \(\mathfrak{F}\) nicht ambig, so hat man für die Summe der Invarianten von \(\mathfrak{F}\cdot\mathfrak{F}'\) und \(\mathfrak{F}^{-1}\cdot\mathfrak{F}'\) eine rationale Darstellung:}
\[\EqKey{or-eq-889-10}j_{\mathfrak{F}\cdot\mathfrak{F}'}+j_{\mathfrak{F}^{-1}\cdot\mathfrak{F}'}=R_{\mathfrak{F}}(j_{\mathfrak{F}'})\tag{10}\]
\emph{mit rationalen Koeffizienten, wobei wieder der Aufbau von \(R_{\mathfrak{F}}\) unabhängig von der Auswahl der Klasse \(\mathfrak{F}'\) ist.}

Zufolge des letzten Umstandes bleibt die Formel \Go{or-eq-889-9}{(9)} bzw. \Go{or-eq-889-10}{(10)} richtig, falls wir in ihr an Stelle von \(\mathfrak{F}'\) irgend eine andere der \(h(D)\) Formklassen treten lassen, z. B. die Klasse \(\mathfrak{F}^{\varkappa}\cdot\mathfrak{F}'\). Man hat also:
\[\EqKey{or-eq-890-11}j_{\mathfrak{F}^{\varkappa+1}\cdot\mathfrak{F}'}=R_{\mathfrak{F}}(j_{\mathfrak{F}^{\varkappa}\cdot\mathfrak{F}'}),\tag{11}\]
falls \(\mathfrak{F}\) ambig ist, und:
\[\EqKey{or-eq-890-12}j_{\mathfrak{F}^{\varkappa+1}\cdot\mathfrak{F}'}+j_{\mathfrak{F}^{\varkappa-1}\cdot\mathfrak{F}'}=R_{\mathfrak{F}}(j_{\mathfrak{F}^{\varkappa}\cdot\mathfrak{F}'}),\tag{12}\]
falls \(\mathfrak{F}\) nicht ambig ist. Im ersten Falle hat man zufolge \Go{or-eq-889-9}{(9)} und der für \(\varkappa=1\) genommenen Formel \Go{or-eq-890-11}{(11)}:
\[\EqKey{or-eq-890-13}j_{\mathfrak{F}\cdot\mathfrak{F}'}=R_{\mathfrak{F}}(j_{\mathfrak{F}'}),\quad j_{\mathfrak{F}'}=R_{\mathfrak{F}}(j_{\mathfrak{F}\cdot\mathfrak{F}'}).\tag{13}\]
\emph{Ist \(\mathfrak{F}\) ambig, so ist jede der zu den beiden verschiedenen}\Fn{Der Fall, daß \(\mathfrak{F}\) die Hauptklasse ist, gilt als ausgeschlossen, da die Gleichungen \Go{or-eq-890-13}{(13)} dann identische sind.} \emph{Klassen \(\mathfrak{F}'\) und \(\mathfrak{F}\cdot\mathfrak{F}'\) gehörenden Invarianten in der anderen durch die gleiche rationale Funktion darstellbar.} Ist \(\mathfrak{F}\) nicht ambig, so gehört \(p\) in bezug auf \(D\) zu einem Exponenten \(\nu>2\). In der Reihe der Formklassen:
\[\EqKey{or-eq-890-14}\cdots,\quad \mathfrak{F}^{-2}\cdot\mathfrak{F}',\quad \mathfrak{F}^{-1}\cdot\mathfrak{F}',\quad \mathfrak{F}',\quad \mathfrak{F}\cdot\mathfrak{F}',\quad \mathfrak{F}^{2}\cdot\mathfrak{F}',\quad \cdots\tag{14}\]
sind \(\nu\) aufeinander folgende verschieden, während sie sich übrigens periodisch wiederholen. Man hat zufolge \Go{or-eq-890-12}{(12)} die Gleichungen:
\[\begin{array}{rcl} j_{\mathfrak{F}^{2}\cdot\mathfrak{F}'}&=&-j_{\mathfrak{F}'}+R_{\mathfrak{F}}(j_{\mathfrak{F}\cdot\mathfrak{F}'}),\\ j_{\mathfrak{F}^{3}\cdot\mathfrak{F}'}&=&-j_{\mathfrak{F}\cdot\mathfrak{F}'}+R_{\mathfrak{F}}(j_{\mathfrak{F}^{2}\cdot\mathfrak{F}'}),\\ \hdotsfor{3} \end{array}\] \NFolio{FR3}{344}und gelangt leicht zu dem Satze: \emph{Ist \(\mathfrak{F}\) nicht ambig, so ist jede zu einer Formklasse} \Go{or-eq-890-14}{(14)} \emph{gehörige Klasseninvariante rational in zwei aufeinander folgenden unter ihnen, z. B. in \(j_{\mathfrak{F}'}\) und \(j_{\mathfrak{F}\cdot\mathfrak{F}'}\) ausdrückbar:}
\[\EqKey{or-eq-890-15}j_{\mathfrak{F}^{\varkappa}\cdot\mathfrak{F}'}=R_{\mathfrak{F}}^{(\varkappa)}(j_{\mathfrak{F}'},j_{\mathfrak{F}\cdot\mathfrak{F}'}),\tag{15}\]
\emph{wobei die Bauart der rechts stehenden Funktion allein von der Formklasse \(\mathfrak{F}\) und dem Exponenten \(\varkappa\) abhängt.}

Ist auch weiter \(\mathfrak{F}\) nicht ambig, so hatten die beiden Gleichungen \Go{or-eq-887-3}{(3)} und \Go{or-eq-887-4}{(4)} das Lösungenpaar \(j_{\mathfrak{F}\cdot\mathfrak{F}'}\) und \(j_{\mathfrak{F}^{-1}\cdot\mathfrak{F}'}\) gemein, so daß wir nach Adjunktion von \(j_{\mathfrak{F}'}\) zum rationalen Körper eine „Gleichung im Körper \((\mathfrak{R},j_{\mathfrak{F}'})\)“ für die beiden Wurzeln \(j_{\mathfrak{F}\cdot\mathfrak{F}'}\) und \(j_{\mathfrak{F}^{-1}\cdot\mathfrak{F}'}\) herstellen können. Auch ist diese Gleichung in ihrer Bauart wieder allein durch die Klasse \(\mathfrak{F}\) bedingt, aber unabhängig von \(\mathfrak{F}'\). Es ist jetzt die Frage, welche quadratische Irrationalität weiter zu adjungieren ist, um die beiden Wurzeln dieser Gleichung einzeln zu gewinnen.

Man verstehe unter \(\omega\) den in \Go{or-eq-886-1}{(1)} gegebenen Wert und setze nacheinander \(\omega\), \(\frac{\omega}{p}\), \(\frac{\omega}{p^{2}}\), \(\cdots\), \(\frac{\omega}{p^{\nu-1}}\) in die Schlußgleichung \Go{or-eq-884-8}{(8)} von \Go{or-2.4-s8}{§ 8} ein. Es ergeben sich die \(\nu\) Gleichungen:
\[\EqKey{or-eq-892-16}\left\{\begin{aligned} M(\omega)&=R(j_{\mathfrak{F}'},j_{\mathfrak{F}\cdot\mathfrak{F}'}), \\ M\left(\frac{\omega}{p}\right)&=R(j_{\mathfrak{F}\cdot\mathfrak{F}'},j_{\mathfrak{F}^{2}\cdot\mathfrak{F}'}), \\ M\left(\frac{\omega}{p^{2}}\right)&=R(j_{\mathfrak{F}^{2}\cdot\mathfrak{F}'},j_{\mathfrak{F}^{3}\cdot\mathfrak{F}'}), \\ \hdotsfor{2} \\ M\left(\frac{\omega}{p^{\nu-1}}\right)&=R(j_{\mathfrak{F}^{\nu-1}\cdot\mathfrak{F}'},j_{\mathfrak{F}^{\nu}\cdot\mathfrak{F}'}), \end{aligned}\right.\tag{16}\]
in denen links nach \Go{or-2.4-s8}{§ 8} (am Ende) lauter ganze algebraische Zahlen stehen\Fn{Man hat hierbei zu beachten, daß \(p\) bezüglich \(D\) weder zum Exponenten 1 noch 2 gehört. Nach den Ergebnissen von \Go{or-f-FR3-338}{S. 338} werden deshalb die Gleichungen \Go{or-eq-892-16}{(16)} nicht etwa dadurch illusorisch, daß ihre rechten Seiten unter der Gestalt \(\frac{0}{0}\) erscheinen.}. Nun sind nach \Go{or-eq-890-15}{(15)} alle rechts in den Argumenten von \(R\) auftretenden Klasseninvarianten in \(j_{\mathfrak{F}'}\), \(j_{\mathfrak{F}\cdot\mathfrak{F}'}\) rational. Das Produkt der Gleichungen \Go{or-eq-892-16}{(16)} ergibt demnach:
\[\EqKey{or-eq-892-17}M(\omega)M\left(\frac{\omega}{p}\right)M\left(\frac{\omega}{p^{2}}\right)\cdots M\left(\frac{\omega}{p^{\nu-1}}\right)=\Phi_{\mathfrak{F}}(j_{\mathfrak{F}'},j_{\mathfrak{F}\cdot\mathfrak{F}'}),\tag{17}\]
wo rechts eine rationale Funktion mit rationalen Zahlenkoeffizienten steht und die Bauart dieser Funktion allein von \(\mathfrak{F}\), aber nicht von \(\mathfrak{F}'\) abhängig ist.

\NFolio{FR3}{345}Es ist nun möglich, die linke Seite der Gleichung \Go{or-eq-892-17}{(17)} zu berechnen. Wir spalten nach \Go{or-eq-881-1}{(1)} \Go{or-f-FR3-339}{S. 339} jeden Faktor \(M\) in Zähler und Nenner:
\[\begin{gathered} M(\omega)=\frac{\Delta\left(\frac{\omega_1}{p},\omega_2\right)}{\Delta(\omega_1,\omega_2)},\quad M\left(\frac{\omega}{p}\right)=\frac{\Delta\left(\frac{\omega_1}{p^{2}},\omega_2\right)}{\Delta\left(\frac{\omega_1}{p},\omega_2\right)},\cdots \\ \cdots,M\left(\frac{\omega}{p^{\nu-1}}\right)=\frac{\Delta\left(\frac{\omega_1}{p^{\nu}},\omega_2\right)}{\Delta\left(\frac{\omega_1}{p^{\nu-1}},\omega_2\right)}. \end{gathered}\]
Die Gleichung \Go{or-eq-892-17}{(17)} kürzt sich damit zu:
\[\EqKey{or-eq-893-18}\frac{\Delta\left(\frac{\omega_1}{p^{\nu}},\omega_2\right)}{\Delta(\omega_1,\omega_2)}=\Phi_{\mathfrak{F}}(j_{\mathfrak{F}'},j_{\mathfrak{F}\cdot\mathfrak{F}'}).\tag{18}\]
Bei dem besonderen hier vorliegenden Werte \(\omega\) ist \(\nu\) der kleinste positive Exponent, für den \(\frac{\omega}{p^{\nu}}\) bezüglich der Modulgruppe \(\mathfrak{G}\) mit \(\omega\) äquivalent ist:
\[\EqKey{or-eq-893-19}\frac{\omega}{p^{\nu}}=\frac{\alpha\omega+\beta}{\gamma\omega+\delta},\quad \alpha\delta-\beta\gamma=1.\tag{19}\]
Es ergibt sich für \(\omega\) die Gleichung:
\[\gamma\omega^{2}+(\delta-\alpha p^{\nu})\omega-\beta p^{\nu}=0,\]
in der wir \(\gamma\) als positiv voraussetzen dürfen. Da aber \(\omega\) der Nullpunkt der ursprünglichen positiven Form \((a,b,c_1p^{\nu})\) ist, so gibt es eine ganze positive Zahl \(y\) derart, daß die drei Gleichungen:
\[\EqKey{or-eq-893-20}\gamma=ay,\quad \delta-\alpha p^{\nu}=by,\quad \beta=-c_1y\tag{20}\]
zutreffen. Erklären wir eine weitere ganze Zahl \(x\) durch:
\[x=\delta+\alpha p^{\nu},\tag{21}\]
so berechnen wir für die Substitutionskoeffizienten \(\alpha\), \(\beta\), \(\gamma\), \(\delta\):
\[\EqKey{or-eq-893-22}\alpha=\frac{x-by}{2p^{\nu}},\quad \beta=-c_1y,\quad \gamma=ay,\quad \delta=\frac{x+by}{2},\tag{22}\]
und die zweite Gleichung \Go{or-eq-893-19}{(19)} führt uns zu:
\[\EqKey{or-eq-893-23}x^{2}-Dy^{2}=4p^{\nu},\tag{23}\]
also zur Gleichung \Go{or-eq-863-10}{(10)} \Go{or-f-FR3-333}{S. 333} zurück.

Wir spalten nun die Gleichung \Go{or-eq-893-19}{(19)} unter Aufnahme eines Proportionalitätsfaktors \(\sigma\) in die beiden Gleichungen:
\[\EqKey{or-eq-894-24}\sigma\frac{\omega_1}{p^{\nu}}=\alpha\omega_1+\beta\omega_2,\quad \sigma\omega_2=\gamma\omega_1+\delta\omega_2.\tag{24}\]
Da \(\Delta\) eine Modulform \((-12)^{\text{ter}}\) Dimension und übrigens eine solche der \emph{ersten} Stufe ist, so hat man mit Benutzung von \Go{or-eq-894-24}{(24)}:
\[\Delta\left(\frac{\omega_1}{p^{\nu}},\omega_2\right)=\sigma^{12}\Delta(\alpha\omega_1+\beta\omega_2,\gamma\omega_1+\delta\omega_2)=\sigma^{12}\Delta(\omega_1,\omega_2).\] \NFolio{FR3}{346}Der in \Go{or-eq-893-18}{(18)} links stehende Quotient ist demnach der \(12^{\text{ten}}\) Potenz des Faktors \(\sigma\) gleich:
\[\Phi_{\mathfrak{F}}(j_{\mathfrak{F}'},j_{\mathfrak{F}\cdot\mathfrak{F}'})=\sigma^{12}.\tag{25}\]
Nun folgt aber aus der zweiten Gleichung \Go{or-eq-894-24}{(24)} und den Werten \Go{or-eq-893-22}{(22)} von \(\gamma\) und \(\delta\), sowie dem in \Go{or-eq-886-1}{(1)} gegebenen \(\omega\):
\[\sigma=\gamma\omega+\delta=ay\frac{-b+i\sqrt{|D|}}{2a}+\frac{x+by}{2}=\frac{x+y\sqrt{D}}{2}.\]
Die Gleichung \Go{or-eq-893-18}{(18)} nimmt damit die Gestalt an:
\[\EqKey{or-eq-894-26}\Phi_{\mathfrak{F}}(j_{\mathfrak{F}'},j_{\mathfrak{F}\cdot\mathfrak{F}'})=\left(\frac{x+y\sqrt{D}}{2}\right)^{12},\tag{26}\]
wo \(\sqrt{D}\) positiv imaginär zu nehmen ist.

In der Gleichung \Go{or-eq-889-10}{(10)} ist \(\mathfrak{F}'\) eine beliebige Klasse. Die Bauart der Funktion \(R_{\mathfrak{F}}\) hängt von \(\mathfrak{F}\) ab. Doch ist aus der Symmetrie der linken Seite von \Go{or-eq-889-10}{(10)} in \(\mathfrak{F}\) und \(\mathfrak{F}^{-1}\) einleuchtend, daß die Funktion \(R_{\mathfrak{F}}\) ihren Aufbau behält, falls man statt \(\mathfrak{F}\) die entgegengesetzte Klasse \(\mathfrak{F}^{-1}\) zugrunde legt. Die gleiche Bemerkung gilt demnach auch von der rechten Seite der Gleichung \Go{or-eq-890-15}{(15)} und von der Funktion in \Go{or-eq-894-26}{(26)} links. Wenn wir also, was zunächst geschehen soll, an \(\mathfrak{F}\) festhalten oder doch \(\mathfrak{F}\) nur durch \(\mathfrak{F}^{-1}\) ersetzen, kann der Index \(\mathfrak{F}\) bei der Funktion \(\Phi_{\mathfrak{F}}\) fortbleiben und die Gleichung \Go{or-eq-894-26}{(26)} in der Gestalt:
\[\EqKey{or-eq-895-27}\Phi(j_{\mathfrak{F}'},j_{\mathfrak{F}\cdot\mathfrak{F}'})=\left(\frac{x+y\sqrt{D}}{2}\right)^{12}\tag{27}\]
gesetzt werden.

Über die beiden ganzen Zahlen \(x\), \(y\), die aus \Go{or-eq-893-20}{(20)} ff. hervorgehen und die Gleichung \Go{or-eq-893-23}{(23)} erfüllen, gelten folgende Ausführungen: Ist \(p\) ungerade, so können \(x\) und \(y\) höchstens den gemeinsamen Teiler 2 haben\Fn{Es ist \(\nu\) der kleinste Exponent, für den eine Lösung der Gleichung \Go{or-eq-893-23}{(23)} in ganzen Zahlen möglich ist.}. Da \(p\) in \(D\) nicht aufgeht, so ist keine der Zahlen \(x\), \(y\) durch \(p\) teilbar. Ist \(p=2\), also \(D\equiv 1 \pmod{4}\), so sind aus dem gleichen Grunde \(x\), \(y\) ungerade und teilerfremd. Da die Primzahl \(p\) in \(D\) nicht aufgeht und \(D\) quadratischer Rest von \(p\) ist, so zerfällt \([p]\) im quadratischen Körper \((\mathfrak{R},\sqrt{D})\) in das Produkt zweier verschiedener Primideale ersten Grades \(\mathfrak{p}_1\), \(\mathfrak{p}_2\):
\[[p]=\mathfrak{p}_1\cdot\mathfrak{p}_2.\]
Nun hat man nach \Go{or-eq-893-23}{(23)}, wenn \(D\equiv 0 \pmod{4}\), mithin \(x\equiv 0 \pmod{2}\) gilt:
\[\mathfrak{p}_1^{\nu}\cdot\mathfrak{p}_2^{\nu}=\left[\frac{x}{2}+y\sqrt{\frac{D}{4}}\right]\cdot\left[\frac{-x}{2}+y\sqrt{\frac{D}{4}}\right],\tag{28}\]
sowie, falls \(D\equiv 1 \pmod{4}\) und also \(x\equiv y \pmod{2}\) zutrifft:
\[\mathfrak{p}_1^{\nu}\cdot\mathfrak{p}_2^{\nu}=\left[\frac{x+y\sqrt{D}}{2}\right]\cdot\left[\frac{-x+y\sqrt{D}}{2}\right],\tag{29}\] \NFolio{FR3}{347}wo rechts beide Male teilerfremde Ideale stehen, da \(x\) nicht durch \(p\) teilbar ist. Nimmt man daher \(y\) wie bisher positiv, so folgt bei richtiger Bestimmung des Vorzeichens von \(x\) die Gleichung:
\[\EqKey{or-eq-896-30}\mathfrak{p}_1^{\nu}=\left[\frac{x}{2}+y\sqrt{\frac{D}{4}}\right]\text{ bzw. }=\left[\frac{x+y\sqrt{D}}{2}\right].\tag{30}\]

Man nehme nun an, daß man in \(x'\), \(y'\) irgend eine Lösung der Gleichung \Go{or-eq-893-23}{(23)} mit positivem \(y'\) hat. Dann gelangt man bei richtiger Vorzeichenwahl von \(x'\) wieder zur Darstellung \Go{or-eq-896-30}{(30)} von \(\mathfrak{p}_1^{\nu}\) jetzt mit \(x'\) \(y'\). Es gilt also:
\[\EqKey{or-eq-897-31}\left[\frac{x'}{2}+y'\sqrt{\frac{D}{4}}\right]=\left[\frac{x}{2}+y\sqrt{\frac{D}{4}}\right],\quad D\equiv 0 \pmod{4},\tag{31}\]
\[\EqKey{or-eq-897-32}\left[\frac{x'+y'\sqrt{D}}{2}\right]=\left[\frac{x+y\sqrt{D}}{2}\right],\quad D\equiv 1 \pmod{4},\tag{32}\]
d. h. die hier links und rechts eingeklammerten Zahlen sind beide Male assoziiert.

Ist erstlich der Stamm von \(D\) weder gleich \(-3\) noch gleich \(-4\), so gibt es im Körper \((\mathfrak{R},\sqrt{D})\) nur die beiden Einheiten \(+1\) und \(-1\). Man hat also wegen \(y>0\), \(y'>0\) notwendig \(x'=x\), \(y'=y\). Die Gleichung \Go{or-eq-893-23}{(23)} hat, wenn \(y>0\) sein soll, nur die beiden Lösungen \(x\), \(y\) und \(-x\), \(y\). Das in \Go{or-eq-895-27}{(27)} vorliegende Vorzeichen von \(x\) bestimmt sich nach der ersten Gleichung \Go{or-eq-893-22}{(22)} aus der Kongruenz:
\[x\equiv by \pmod{p}.\tag{33}\]
Der Rest von \(b\mon{p}\) hängt aber nach den Transformationsrechnungen von \Go{or-f-FR3-333}{S. 333} ff. allein von der Klasse \(\mathfrak{F}\), nicht von \(\mathfrak{F}'\) ab. Es bleibt demnach \(x\) in \Go{or-eq-895-27}{(27)} unverändert, wenn wir unter Festhaltung von \(\mathfrak{F}\) die Klasse \(\mathfrak{F}'\) durch irgend eine andere, z. B. durch \(\mathfrak{F}'^{-1}\) ersetzen:
\[\Phi(j_{\mathfrak{F}'^{-1}},j_{\mathfrak{F}\cdot\mathfrak{F}'^{-1}})=\left(\frac{x+y\sqrt{D}}{2}\right)^{12}.\]
Entgegengesetzte Klassen haben konjugiert komplexe Klasseninvarianten\Fn{Man erinnere sich der Deutung der Formen durch ihre Nullpunkte \(\omega\).}. Da \(\Phi\) rationale, also reelle Koeffizienten hat, folgt aus der letzten Gleichung mittels des Ersatzes aller darin vorkommenden Zahlen durch ihre konjugiert komplexen Zahlen:
\[\EqKey{or-eq-898-34}\Phi(j_{\mathfrak{F}'},j_{\mathfrak{F}^{-1}\cdot\mathfrak{F}'})=\left(\frac{x-y\sqrt{D}}{2}\right)^{12}.\tag{34}\]
\emph{Die rechte Seite dieser Gleichung ist von der in} \Go{or-eq-895-27}{(27)} \emph{rechts stehenden Zahl verschieden.} Es kann nämlich die nicht rationale, dem Körper \((\mathfrak{R},\sqrt{D})\) angehörende Zahl:
\[\frac{x+y\sqrt{D}}{x-y\sqrt{D}}=\frac{(x+y\sqrt{D})^{2}}{4p^{\nu}}\] \NFolio{FR3}{348}keine zwölfte Einheitswurzel sein, da der Stamm der Diskriminante \(D\) zunächst als von \(-3\) und \(-4\) verschieden angenommen wurde.

Es sei zweitens \(D=-4n^{2}\) mit \(n>1\) und einem durch die nunmehr ungerade Zahl \(p\) nicht teilbaren \(n\). Aus \Go{or-eq-897-31}{(31)} folgt:
\[\frac{x'}{2}+ny'i=i^{\lambda}\left(\frac{x}{2}+nyi\right).\]
Der Einheitsfaktor rechts kann nicht gleich \(-1\) sein, da \(y>0\), \(y'>0\) gilt. Sollte er gleich \(\pm i\) sein, so würde:
\[x'=\mp 2ny,\quad x=\pm 2ny'\]
folgen. Dies ist unmöglich, da aus \(x\equiv 0 \pmod{2n}\) wegen \Go{or-eq-893-23}{(23)} ein durch \(p\) teilbares \(n\) folgen würde. Also bleibt nur der Einheitsfaktor \(+1\), woraus wir \(x'=x\), \(y'=y\) sowie als Folgerung die Gleichung \Go{or-eq-898-34}{(34)} entnehmen. \emph{Auch hier sind die rechten Seiten der Gleichungen} \Go{or-eq-895-27}{(27)} \emph{und} \Go{or-eq-898-34}{(34)} \emph{verschieden.} Sollte nämlich die Gleichung:
\[\frac{x}{2}+nyi=e^{\frac{\pi i\lambda}{6}}\left(\frac{x}{2}-nyi\right)\]
gelten, so könnte der Einheitsfaktor rechts nur eine vierte Einheitswurzel sein. Dabei ist \(\pm 1\) abzuweisen, da keine der Zahlen \(x\), \(y\) verschwindet. Für \(\pm i\) als Faktor würde aber \(x=\pm 2ny\), also \(x\equiv 0 \pmod{2n}\) folgen, was gleichfalls unzulässig ist.

Ist drittens \(D=-3n^{2}\), \(p\neq 3\) mit einem durch \(p\) nicht teilbaren \(n>1\), so folgt unter Zusammenfassung der Fälle \Go{or-eq-897-31}{(31)} und \Go{or-eq-897-32}{(32)}:
\[\frac{x'+ny'\sqrt{-3}}{2}=\pm\varrho^{\lambda}\frac{x+ny\sqrt{-3}}{2},\quad \varrho=\frac{-1+i\sqrt{3}}{2}\]
oder, etwas anders geschrieben:
\[\frac{x'+ny'}{2}+ny'\varrho=\pm\varrho^{\lambda}\left(\frac{x+ny}{2}+ny\varrho\right).\]
Der Einheitsfaktor \(-1\) ist wegen \(y>0\), \(y'>0\) unbrauchbar. Für die vier komplexen Einheitsfaktoren folgert man leicht die vier Gleichungen:
\[x=ny\pm 2ny',\quad x=-ny\pm 2ny',\]
also \(x\equiv 0 \pmod{n}\), so daß wegen \Go{or-eq-893-23}{(23)} nur \(n=2\) bleibt, ein Fall, der nicht weiter verfolgt zu werden braucht\Fn{Man hat \(h(-12)=1\) und \(j(i\sqrt{3})=54000\) als Klasseninvariante, womit für \(D=-12\) die ganze Theorie der Klassengleichung erledigt ist.}. Wieder ist nur der Einheitsfaktor 1 möglich, womit auch in diesem Falle die Gleichung \Go{or-eq-898-34}{(34)} sichergestellt ist. \emph{Wieder sind die rechten Seiten der Gleichungen} \Go{or-eq-895-27}{(27)} \emph{und} \Go{or-eq-898-34}{(34)} \emph{verschieden.} Man zeigt nämlich leicht, daß keine der zwölf Gleichungen:
\[x+nyi\sqrt{3}=e^{\frac{\pi i\lambda}{6}}(x-nyi\sqrt{3}),\quad \lambda=0,1,2,\cdots,11\]
mit von 0 verschiedenen \(x\), \(y\) und einem durch \(n\) nicht teilbarem\Sic{177} \(x\) bestehen kann.

\NFolio{FR3}{349}Es ist jetzt möglich, die Frage zu beantworten, welche Quadratwurzel zu adjungieren ist, um im Falle einer nicht ambigen Klasse \(\mathfrak{F}\) die quadratische Gleichung im Körper \((\mathfrak{R},j_{\mathfrak{F}'})\) für die beiden Klasseninvarianten \(j_{\mathfrak{F}\cdot\mathfrak{F}'}\) und \(j_{\mathfrak{F}^{-1}\cdot\mathfrak{F}'}\) zu lösen. Adjungieren wir nämlich \(\sqrt{D}\), so haben wir neben jener quadratischen Gleichung in \Go{or-eq-895-27}{(27)} eine zweite Gleichung im Körper \((\mathfrak{R},\sqrt{D},j_{\mathfrak{F}'})\) für \(j_{\mathfrak{F}\cdot\mathfrak{F}'}\), die [wegen der Verschiedenheit der rechten Seiten von \Go{or-eq-895-27}{(27)} und \Go{or-eq-898-34}{(34)}] nur die Lösung \(j_{\mathfrak{F}\cdot\mathfrak{F}'}\) mit der quadratischen Gleichung gemein hat. Rechnet man die zwölften Potenzen in \Go{or-eq-895-27}{(27)} und \Go{or-eq-898-34}{(34)} aus, so folgt:
\[\Phi(j_{\mathfrak{F}'},j_{\mathfrak{F}^{\pm 1}\cdot\mathfrak{F}'})=\frac{X\pm Y\sqrt{D}}{2}\]
mit rationalen ganzen \(X\), \(Y\), von denen \(Y\neq 0\) ist. Hieraus folgt:
\[\sqrt{D}=\frac{1}{Y}(\Phi(j_{\mathfrak{F}'},j_{\mathfrak{F}\cdot\mathfrak{F}'})-\Phi(j_{\mathfrak{F}'},j_{\mathfrak{F}^{-1}\cdot\mathfrak{F}'})),\tag{35}\]
\emph{so daß \(\sqrt{D}\), da \(\Phi\) rationale Koeffizienten hat, eine „natürliche Irrationalität“ der Klassengleichung ist} (vgl. \GoV{I}{or-f-FR1-380}{I, 380})\Fn{Hier gilt als Voraussetzung, daß überhaupt nicht-ambige Klassen auftreten. Kommen nur ambige Klassen vor, so ist der \Sp{Galois}sche Körper der Klassengleichung reell, so daß \(\sqrt{D}\) in ihm nicht auftritt.}. Als Hauptergebnis aber notieren wir den Satz: \emph{Ist \(\mathfrak{F}'\) eine beliebige Klasse, während \(\mathfrak{F}\) die bisher so bezeichnete Klasse bedeutet, so ist nach Adjunktion der Quadratwurzel der Diskriminante \(\sqrt{D}\) zum rationalen Körper die Klasseninvariante \(j_{\mathfrak{F}\cdot\mathfrak{F}'}\) aus \(j_{\mathfrak{F}'}\) rational berechenbar:}
\[\EqKey{or-eq-901-36}j_{\mathfrak{F}\cdot\mathfrak{F}'}=R_{\mathfrak{F}}(j_{\mathfrak{F}'},\sqrt{D}),\tag{36}\]
\emph{wobei die Funktion \(R_{\mathfrak{F}}\) unabhängig von \(\mathfrak{F}'\) aufgebaut ist, also in ihrer Bauart allein durch \(\mathfrak{F}\) bedingt erscheint. Der Übergang zu \(j_{\mathfrak{F}^{-1}\cdot\mathfrak{F}'}\) geschieht einfach durch Zeichenwechsel von \(\sqrt{D}\), ohne daß sonst die Gestalt von \(R_{\mathfrak{F}}\) eine Änderung erfährt:}
\[j_{\mathfrak{F}^{-1}\cdot\mathfrak{F}'}=R_{\mathfrak{F}}(j_{\mathfrak{F}'},-\sqrt{D}).\tag{37}\]
Wird (der Kürze halber) die Funktion \(R_{\mathfrak{F}}\) gelegentlich ohne das zweite Argument \(\sqrt{D}\) geschrieben, so ist doch immer zu beachten, daß \(R_{\mathfrak{F}}\) eine „Funktion im Körper \((\mathfrak{R},\sqrt{D})\)“ bedeutet. Die Gleichung \Go{or-eq-889-9}{(9)} für eine ambige Klasse \(\mathfrak{F}\) ordnet sich als Spezialfall unter \Go{or-eq-901-36}{(36)}.

Die Gleichung \Go{or-eq-901-36}{(36)} ist nun insofern noch zu verallgemeinern, daß sie nicht nur für die besondere hier vorliegende Klasse \(\mathfrak{F}\), sondern für jede beliebige unter den \(h(D)\) Klassen \(\mathfrak{F}\) gilt. Zu diesem Zwecke schreiben wir \(p_1\), \(\mathfrak{F}_1\) statt der bisherigen Bezeichnungen \(p\), \(\mathfrak{F}\) und verstehen unter \(p_2\), \(\mathfrak{F}_2\) gleichfalls eine Primzahl und zugehörige Klasse. Dann gelten die Gleichungen:
\[\EqKey{or-eq-902-38}j_{\mathfrak{F}_1\cdot\mathfrak{F}'}=R_{\mathfrak{F}_1}(j_{\mathfrak{F}'}),\quad j_{\mathfrak{F}_2\cdot\mathfrak{F}'}=R_{\mathfrak{F}_2}(j_{\mathfrak{F}'}).\tag{38}\]
Da \(\mathfrak{F}'\) frei wählbar ist, kann man in die erste dieser Gleichungen für \(\mathfrak{F}'\) auch \(\mathfrak{F}_2\cdot\mathfrak{F}'\) eintragen und erhält:
\[j_{\mathfrak{F}_1\cdot\mathfrak{F}_2\cdot\mathfrak{F}'}=R_{\mathfrak{F}_1}(R_{\mathfrak{F}_2}(j_{\mathfrak{F}'})).\] \NFolio{FR3}{350}Man kann hierfür unter Aufnahme des Arguments \(\sqrt{D}\) auch schreiben:
\[j_{\mathfrak{F}_1\cdot\mathfrak{F}_2\cdot\mathfrak{F}'}=R_{\mathfrak{F}_1\cdot\mathfrak{F}_2}(j_{\mathfrak{F}'},\sqrt{D}).\tag{39}\]
Wieder ist \(\mathfrak{F}'\) willkürlich, und die Bauart von \(R\) ist unabhängig von \(\mathfrak{F}'\), also allein durch die Klasse \(\mathfrak{F}_1\cdot\mathfrak{F}_2\) bedingt. Die Gleichungen \Go{or-eq-902-38}{(38)} bleiben richtig, falls man in den Ausdrücken der Funktionen rechts bei \(\sqrt{D}\) überall Zeichenwechsel vornimmt und links \(\mathfrak{F}_1\) und \(\mathfrak{F}_2\) durch die entgegengesetzten Klassen \(\mathfrak{F}_1^{-1}\) und \(\mathfrak{F}_2^{-1}\) ersetzt:
\[j_{(\mathfrak{F}_1\cdot\mathfrak{F}_2)^{-1}\cdot\mathfrak{F}'}=R_{\mathfrak{F}_1\cdot\mathfrak{F}_2}(j_{\mathfrak{F}'},-\sqrt{D}).\tag{40}\]
Ist auch \(p_3\) eine Primzahl und \(\mathfrak{F}_3\) eine zugehörige Klasse, so folgen genau so die Gleichungen:
\[\begin{aligned} j_{\mathfrak{F}_1\cdot\mathfrak{F}_2\cdot\mathfrak{F}_3\cdot\mathfrak{F}'}&=R_{\mathfrak{F}_1\cdot\mathfrak{F}_2\cdot\mathfrak{F}_3}(j_{\mathfrak{F}'},\sqrt{D}), \\ j_{(\mathfrak{F}_1\cdot\mathfrak{F}_2\cdot\mathfrak{F}_3)^{-1}\cdot\mathfrak{F}'}&=R_{\mathfrak{F}_1\cdot\mathfrak{F}_2\cdot\mathfrak{F}_3}(j_{\mathfrak{F}'},-\sqrt{D}), \end{aligned}\]
von denen entsprechende Bemerkungen gelten. Auch ist die Betrachtung in derselben Art fortsetzbar.

Nun aber läßt sich nach \Go{or-f-FR3-332}{S. 332} jede Formklasse \(\mathfrak{F}\) als symbolisches Produkt einer Anzahl von Formklassen \(\mathfrak{F}_1\), \(\mathfrak{F}_2\), \(\mathfrak{F}_3\), \(\cdots\) unserer Art herstellen. \emph{Es gelten demnach für zwei beliebige Formklassen \(\mathfrak{F}'\) und \(\mathfrak{F}\) die Gleichungen:}
\[\EqKey{or-eq-903-41}\left\{\begin{aligned} j_{\mathfrak{F}\cdot\mathfrak{F}'}&=R_{\mathfrak{F}}(j_{\mathfrak{F}'},\sqrt{D}), \\ j_{\mathfrak{F}^{-1}\cdot\mathfrak{F}'}&=R_{\mathfrak{F}}(j_{\mathfrak{F}'},-\sqrt{D}), \end{aligned}\right.\tag{41}\]
\emph{wo die Gestalt von \(R_{\mathfrak{F}}\) nur durch \(\mathfrak{F}\) bedingt ist und natürlich \(R_{\mathfrak{F}^{-1}}\) dieselbe Bauart hat wie \(R_{\mathfrak{F}}\).} Setzen wir in der zweiten Gleichung \Go{or-eq-903-41}{(41)} statt \(\mathfrak{F}'\) die Klasse \(\mathfrak{F}\cdot\mathfrak{F}'\) ein, so folgt:
\[\EqKey{or-eq-903-42}j_{\mathfrak{F}'}=R_{\mathfrak{F}}(j_{\mathfrak{F}\cdot\mathfrak{F}'},-\sqrt{D})\tag{42}\]
als Umkehrung der ersten Gleichung \Go{or-eq-903-41}{(41)}.

Schreibt man jetzt für \(\mathfrak{F}\) der Reihe nach alle \(h(D)\) verschiedenen Klassen \(\mathfrak{F}_0\), \(\mathfrak{F}_1\), \(\mathfrak{F}_2\), \(\cdots\), \(\mathfrak{F}_{h-1}\), so folgen \(h(D)\) Gleichungen:
\[j_{\mathfrak{F}_k\cdot\mathfrak{F}'}=R_{\mathfrak{F}_k}(j_{\mathfrak{F}'}),\quad k=0,1,2,\cdots,h-1,\tag{43}\]
wo rechts „Funktionen in \((\mathfrak{R},\sqrt{D})\)“ stehen, von denen zwei zu entgegengesetzten Klassen \(\mathfrak{F}_k\) gehörende sich nur durch das Vorzeichen von \(\sqrt{D}\) unterscheiden. Mit \(\mathfrak{F}_k\) durchläuft auch \(\mathfrak{F}_k\cdot\mathfrak{F}'\) alle \(h(D)\) Klassen. Es folgt der Satz: \emph{Adjungiert man zum quadratischen Körper \((\mathfrak{R},\sqrt{D})\) eine einzelne beliebige der \(h(D)\) Klasseninvarianten, so sind alle \(h(D)\) Klasseninvarianten „rational bekannt“} (vgl. \GoV{I}{or-f-FR1-368}{I, 368}).

\Head{\SecKey{2.4-s10}\HeadMark{2.4-h905}{§ 10. Irreduzibilität der Klassengleichung im quadratischen Körper}§ 10. Irreduzibilität der Klassengleichung im quadratischen Körper.}
Auf Grund der Ergebnisse in \Go{or-2.4-s9}{§ 9} erkennt man nach dem Theorem in \GoV{I}{or-f-FR1-368}{I, 368} (Mitte) in der Klassengleichung \(H_D(j)=0\), als einer „Gleichung im quadratischen Körper \((\mathfrak{R},\sqrt{D})\)“, eine \emph{Normalgleichung}, falls diese Gleichung im Körper \((\mathfrak{R},\sqrt{D})\), d. h. nach Adjunktion von \(\sqrt{D}\), irreduzibel \NFolio{FR3}{351}ist. Diese Irreduzibilität ist nun in der Tat nach einem Gedankengange von \Sp{Weber} ziemlich leicht zu beweisen, falls man die Sätze über Primidealzerlegung der rationalen Primzahlen \(p\) im Klassenkörper besitzt. Wir dürfen und wollen uns auf Primzahlen \(p\) beschränken, die in der etwa mit \(\Delta\) zu bezeichnenden Diskriminante der Klassengleichung nicht aufgehen\Fn{Die Verwendbarkeit des Satzes von \Go{or-f-FR3-334}{S. 334} über Herstellung einer beliebigen Klasse \(\mathfrak{F}\) aus Klassen, die durch Formen \((p,b,c_0p^{\nu})\) repräsentierbar sind, erleidet hierdurch keine Einbuße. Man kann nämlich die damals \((a,b,c)\) genannte Form aus \(\mathfrak{F}\) stets so aussuchen, daß \(a\) teilerfremd gegen \(\Delta\) ist.}. Da \(\Delta\) durch die Grundzahl des fortan durch \(\mathfrak{K}\) zu bezeichnenden Klassenkörpers teilbar ist, so geht \(p\) auch in dieser Grundzahl nicht auf. \emph{Es ist also \(p\)} nach einem Satze von \Sp{Dedekind} \emph{im Klassenkörper ein Produkt von lauter verschiedenen Primidealen.} Da \(\sqrt{D}\) natürliche Irrationalität der Klassengleichung ist, und also \((\mathfrak{R},\sqrt{D})\) einen Teiler von \(\mathfrak{K}\) darstellt, so kann \(p\) auch in \((\mathfrak{R},\sqrt{D})\) durch kein Primidealquadrat teilbar sein. Es kann also \(p\) nicht in der Grundzahl \(\mathbf{D}\) des quadratischen Körpers aufgehen\Fn{Durch Fortsetzung der Überlegung findet man leicht, daß \(\mathbf{D}\) im Falle \(\mathbf{D}\equiv 1 \pmod{4}\) und \(\frac{1}{2}\mathbf{D}\) im Falle \(\mathbf{D}\equiv 0 \pmod{4}\) Teiler der Grundzahl des Klassenkörpers ist.}. Darüber hinaus nehmen wir an, daß \(p\) auch in \(2D\) nicht aufgehe\Fn{Auch hierdurch wird die Verwendbarkeit des Satzes von \Go{or-f-FR3-334}{S. 334} nicht beschränkt.}.

Da \(\mathfrak{K}\) aus dem quadratischen Körper in der Gestalt \((\mathfrak{R},\sqrt{D},j_{\mathfrak{F}})\) durch Adjunktion irgend einer von den \(h(D)\) Klasseninvarianten \(j_{\mathfrak{F}}\) gewonnen wird und in \(\mathfrak{K}\) alle diese Klasseninvarianten enthalten sind, so ist nach \GoV{I}{or-f-FR1-366}{I, 366} der Klassenkörper \(\mathfrak{K}\) ein \Sp{Galois}scher oder \emph{Normalkörper}, in dem jede der \(h(D)\) Klasseninvarianten eine \emph{primitive Zahl}\Fn{Die Primitivität setzt, falls nicht alle Klassen ambig sind, die Adjunktion von \(\sqrt{D}\) voraus; vgl. unten \Go{or-2.4-s11}{§ 11}.} ist (vgl. \GoV{I}{or-f-FR1-363}{I, 363} ff.). Ist \(n\) der Grad des Klassenkörpers \(\mathfrak{K}\) in bezug auf den Körper \((\mathfrak{R},\sqrt{D})\), so ist der Grad \(n\leqq h(D)\), und er geht in \(h(D)\) auf. Ist \(n=h\), so ist die Klassengleichung im quadratischen Körper irreduzibel; gilt \(n<h\), so zerfällt die Klassengleichung in \((\mathfrak{R},\sqrt{D})\) und liefert \(h\cdot n^{-1}\) in diesem Körper irreduzibele Gleichungen \(n^{\text{ten}}\) Grades\Fn{Sie könnte in diesem Falle auch schon in \(\mathfrak{R}\) reduzibel sein.}.

Um hierüber zu entscheiden, wollen wir die Gestalt der rationalen Funktion \(R\) in \Go{or-2.4-s9}{§ 9} etwas weiter durchbilden. Ist \(j\) irgend eine unserer \(h\) Klasseninvarianten, so ist nach bekannten Sätzen jede ganze Zahl \(\zeta\) von \(\mathfrak{K}\) und damit jede Klasseninvariante in der Gestalt:
\[\zeta=\beta_0+\beta_1j+\beta_2j^{2}+\cdots+\beta_{n-1}j^{n-1}\]
mit Zahlen \(\beta\) aus \((\mathfrak{R},\sqrt{D})\) darstellbar. Benutzt man für die Herstellung der rechten Seite dieser Gleichung eine früher vielfach angewandte Überlegung \NFolio{FR3}{352}\Fn{Man erinnere sich der Herstellung z. B. der Gleichung \GoV{I}{or-xq-362-10}{(10)} in \GoV{I}{or-f-FR1-362}{I, 362} oder auch der Gleichung \GoV{I}{or-xq-365-11}{(11)} in \GoV{I}{or-f-FR1-365}{I, 365}.}, so ist einleuchtend, daß bei \emph{ganzem} \(\zeta\) die Produkte der \(\beta\) mit der Diskriminante \(\Delta\) der Klassengleichung \emph{ganze} Zahlen \(\gamma\) von \((\mathfrak{R},\sqrt{D})\) liefern. Wir schreiben demnach an Stelle der letzten Gleichung:
\[\EqKey{or-eq-908-1}\Delta\cdot\zeta=\gamma_0+\gamma_1j+\gamma_2j^{2}+\cdots+\gamma_{n-1}j^{n-1},\tag{1}\]
wo die \(\gamma\) \emph{ganze} Zahlen des quadratischen Körpers sind. Da \(n\) der Grad von \(\mathfrak{K}\) in bezug auf \((\mathfrak{R},\sqrt{D})\) und \(j\) eine primitive Zahl von \(\mathfrak{K}\) ist, so ist die Darstellung von \(\zeta\) in der Gestalt \Go{or-eq-908-1}{(1)} nur in einer Art möglich. Hieraus folgt, \emph{daß, wenn \(\zeta\) die ganze Zahl \(\alpha\) aus \((\mathfrak{R},\sqrt{D})\) zum Teiler hat, alle Zahlen \(\gamma\) durch \(\alpha\) teilbar sind.} Es ist dann nämlich \(\zeta\cdot\alpha^{-1}\) als \emph{ganze} Zahl in der Gestalt \Go{or-eq-908-1}{(1)} darstellbar. Die Gleichung \Go{or-eq-908-1}{(1)} möge abgekürzt:
\[\EqKey{or-eq-908-2}\Delta\cdot\zeta=g(j,\sqrt{\mathbf{D}})\tag{2}\]
geschrieben werden, wo also rechts eine ganze Funktion \((n-1)^{\text{ten}}\) Grades von \(j\) mit ganzen Zahlen aus \((\mathfrak{R},\sqrt{\mathbf{D}})\) als Koeffizienten steht. Wir haben dann die Möglichkeit, mit der kurzen Bezeichnung \(g(j,-\sqrt{\mathbf{D}})\) die Funktion zu belegen, die aus \Go{or-eq-908-2}{(2)} bei Ersatz aller Koeffizienten \(\gamma\) durch ihre konjugierten Zahlen hervorgeht.

Die Beziehung zwischen \(D\) und \(\mathbf{D}\) hat nach \Go{or-eq-620-2}{(2)} \Go{or-f-FR3-236}{S. 236} die Gestalt \(D=A^{2}\cdot\mathbf{D}\) mit rationalem ganzen \(A\). Ist \(p\) eine beliebige ungerade in \(D\) nicht aufgehende Primzahl, so ist nach \Go{or-eq-622-6}{(6)} \Go{or-f-FR3-237}{S. 237} das Symbol \((D,p)\) einfach das \Sp{Legendre}sche Zeichen \(\left(\frac{D}{p}\right)\). Man hat also:
\[(D,p)\equiv D^{\frac{p-1}{2}},\quad (\sqrt{D})^{p}\equiv(D,p)\sqrt{D} \pmod{p},\]
mithin weiter\Fn{Die Quadratwurzeln sollen stets positiv imaginär genommen werden. Die Überlegung macht hier und weiterhin wiederholt vom \Sp{Fermat}schen Satze der rationalen Zahlentheorie Gebrauch, sowie von der Tatsache, daß alle von 1 verschiedenen Polynomialkoeffizienten der \(p^{\text{ten}}\) Potenz Vielfache von \(p\) sind.}:
\[(\sqrt{\mathbf{D}})^{p}\equiv(D,p)\sqrt{\mathbf{D}} \pmod{p}.\]
Hieraus ergibt sich, da \(p\) ungerade ist, leicht für jede ganze Zahl \(\gamma\) des quadratischen Körpers:
\[\EqKey{or-eq-909-3}\left\{\begin{aligned} \gamma^{p}&\equiv\gamma \pmod{p}\quad\text{für }(D,p)=+1, \\ \gamma^{p}&\equiv\overline{\gamma} \pmod{p}\quad\text{für }(D,p)=-1, \end{aligned}\right.\tag{3}\]
wo \(\overline{\gamma}\) die zu \(\gamma\) konjugierte Zahl ist. Für unsere Funktionen \Go{or-eq-908-2}{(2)} aber folgt sofort weiter:
\[\EqKey{or-eq-909-4}\left\{\begin{aligned} g(j,\sqrt{\mathbf{D}})^{p}&\equiv g(j^{p},\sqrt{\mathbf{D}}) \pmod{p}\quad\text{für }(D,p)=+1, \\ g(j,\sqrt{\mathbf{D}})^{p}&\equiv g(j^{p},-\sqrt{\mathbf{D}}) \pmod{p}\quad\text{für }(D,p)=-1. \end{aligned}\right.\tag{4}\]

Ist \(\mathfrak{p}\) ein in \(p\) aufgehendes Primideal des Klassenkörpers \(\mathfrak{K}\) vom Grade \(e\), so gilt für die Norm von \(\mathfrak{p}\):
\[N(\mathfrak{p})=p^{e}.\] \NFolio{FR3}{353}Nach \Go{or-eq-114-7}{(7)} \Go{or-f-FR3-35}{S. 35} besteht für jede ganze Zahl \(\zeta\) des Klassenkörpers \(\mathfrak{K}\) die Kongruenz:
\[\zeta^{N(\mathfrak{p})}\equiv\zeta \pmod{\mathfrak{p}}.\]
Aus der Existenz der „primitiven Wurzeln“ des Primideals \(\mathfrak{p}\) (vgl. \Go{or-f-FR3-36}{S. 36}) folgt andererseits, daß, falls \(p^{e}\) die niederste Potenz mit positivem Exponenten \(e\) ist, für die die Kongruenz:
\[\zeta^{p^{e}}\equiv\zeta \pmod{\mathfrak{p}}\tag{5}\]
bei \emph{allen} ganzen Zahlen \(\zeta\) von \(\mathfrak{K}\) gilt, der Exponent auch den Grad \(e\) von \(\mathfrak{p}\) wirklich liefert.

Die linke Seite der Klassengleichung hat die Linearfaktorenzerlegung:
\[\EqKey{or-eq-911-6}H_D(x)=(x-j_{\mathfrak{F}_0})(x-j_{\mathfrak{F}_1})(x-j_{\mathfrak{F}_2})\cdots\tag{6}\]
Da \(H_D\) ganze rationale Koeffizienten hat, findet man (vgl. die letzte Note):
\[H_D(x)^{p}\equiv H_D(x^{p}) \pmod{p}.\]
Trägt man für \(x\) die beliebig gewählte Invariante \(j_{\mathfrak{F}_k}\) ein, so verschwindet die linke Seite, und man findet für den Primidealteiler \(\mathfrak{p}\) von \(p\) mit Benutzung von \Go{or-eq-911-6}{(6)}:
\[H_D(j_{\mathfrak{F}_k}^{p})=(j_{\mathfrak{F}_k}^{p}-j_{\mathfrak{F}_0})(j_{\mathfrak{F}_k}^{p}-j_{\mathfrak{F}_1})\cdots\equiv 0 \pmod{\mathfrak{p}}.\]
Somit ist mindestens einer der Faktoren rechts durch \(\mathfrak{p}\) teilbar. \emph{Für jeden Primidealteiler \(\mathfrak{p}\) von \(p\) und jede Klasse \(\mathfrak{F}_k\) gibt es eine Klasse \(\mathfrak{F}_l\), und zwar auch nur eine, für die:}
\[\EqKey{or-eq-911-7}j_{\mathfrak{F}_k}^{p}\equiv j_{\mathfrak{F}_l} \pmod{\mathfrak{p}}\tag{7}\]
\emph{zutrifft.} Gäbe es nämlich noch eine zweite solche Klasse \(\mathfrak{F}_{l'}\), so wäre:
\[j_{\mathfrak{F}_{l'}}-j_{\mathfrak{F}_l}\equiv 0 \pmod{\mathfrak{p}},\]
und damit wäre die Diskriminante \(\Delta\) der Klassengleichung durch \(p\) teilbar, was wir ausgeschlossen haben.

Ist nun zunächst \((D,p)=-1\), so besteht für die im Körper \(\mathfrak{K}\) enthaltene Zahl \(\sqrt{D}\) die Kongruenz:
\[(\sqrt{D})^{p}\equiv-\sqrt{D} \pmod{\mathfrak{p}},\]
so daß der Grad von \(\mathfrak{p}\) größer als 1 ist. Für die beiden in \Go{or-eq-911-7}{(7)} verbundenen Klassen haben wir eine Gleichung:
\[\EqKey{or-eq-912-8}\Delta j_{\mathfrak{F}_l}=g(j_{\mathfrak{F}_k},\sqrt{\mathbf{D}}),\tag{8}\]
aus der auf Grund der ersten Gleichung \Go{or-eq-903-41}{(41)} und der Gleichung \Go{or-eq-903-42}{(42)} \Go{or-f-FR3-350}{S. 350} folgt:
\[\Delta j_{\mathfrak{F}_k}=g(j_{\mathfrak{F}_l},-\sqrt{\mathbf{D}}).\tag{9}\]
Durch Erheben von \Go{or-eq-912-8}{(8)} zur \(p^{\text{ten}}\) Potenz [vgl. die letzte Note und die Kongruenzen \Go{or-eq-909-4}{(4)} und \Go{or-eq-911-7}{(7)}] folgt weiter:
\[\Delta j_{\mathfrak{F}_l}^{p}\equiv g(j_{\mathfrak{F}_k}^{p},-\sqrt{\mathbf{D}})\equiv g(j_{\mathfrak{F}_l},-\sqrt{\mathbf{D}})=\Delta j_{\mathfrak{F}_k} \pmod{\mathfrak{p}}.\] \NFolio{FR3}{354}Da aber \(\Delta\) nicht durch \(\mathfrak{p}\) teilbar ist, so tritt neben \Go{or-eq-911-7}{(7)} die Kongruenz:
\[j_{\mathfrak{F}_l}^{p}\equiv j_{\mathfrak{F}_k} \pmod{\mathfrak{p}}.\]
Erhebt man also \Go{or-eq-911-7}{(7)} nochmals zur \(p^{\text{ten}}\) Potenz, so ergibt sich für die beliebig gewählte Invariante \(j_{\mathfrak{F}_k}\):
\[j_{\mathfrak{F}_k}^{p^{2}}\equiv j_{\mathfrak{F}_k} \pmod{\mathfrak{p}}.\]
Nun ist jede ganze Zahl \(\zeta\) von \(\mathfrak{K}\) durch \(j=j_{\mathfrak{F}_k}\) in der Gestalt \Go{or-eq-908-1}{(1)} darstellbar. Da aber für jedes \(\gamma\) zufolge \Go{or-eq-909-3}{(3)} die Kongruenz:
\[\gamma^{p^{2}}\equiv\gamma \pmod{\mathfrak{p}}\]
selbstverständlich ist, so folgt für jedes ganze \(\zeta\) aus \(\mathfrak{K}\):
\[\zeta^{p^{2}}\equiv\zeta \pmod{\mathfrak{p}}.\]
\emph{Jede in \(D\) und \(\Delta\) nicht aufgehende ungerade rationale Primzahl \(p\), von der \(D\) quadratischer Nichtrest ist, zerfällt im Klassenkörper \(\mathfrak{K}\) in ein Produkt von lauter verschiedenen Primidealen „zweiten“ Grades.}

Es sei jetzt zweitens \((D,p)=+1\), also \(D\) quadratischer Rest von \(p\). Dann gibt es zwei entgegengesetzte oder (im ambigen Falle) gleiche Formklassen \(\mathfrak{F}\), \(\mathfrak{F}^{-1}\), die \(p\) darstellen. Ist \(\mathfrak{F}'\) eine beliebige Klasse, so wurde am Anfang von \Go{or-2.4-s9}{§ 9} (\Go{or-f-FR3-341}{S. 341} ff.) gezeigt, daß:
\[j'=j_{\mathfrak{F}'},\quad j=j_{\mathfrak{F}\cdot\mathfrak{F}'}\]
zwei die bei Transformation \(p^{\text{ten}}\) Grades eintretende Transformationsgleichung befriedigende Zahlen sind. Aus der Gestalt \Go{or-eq-840-16}{(16)} \Go{or-f-FR3-322}{S. 322} dieser Gleichung folgt somit die Kongruenz:
\[\EqKey{or-eq-913-10}(j_{\mathfrak{F}'}^{p}-j_{\mathfrak{F}\cdot\mathfrak{F}'})(j_{\mathfrak{F}\cdot\mathfrak{F}'}^{p}-j_{\mathfrak{F}'})\equiv 0 \pmod{p}.\tag{10}\]
Ist nun \(\mathfrak{p}\) irgend ein Primideal von \(p\) in \(\mathfrak{K}\), so ist mindestens einer der Faktoren in \Go{or-eq-913-10}{(10)} links durch \(\mathfrak{p}\) teilbar. Ist dies nicht der erste Faktor, so gilt:
\[j_{\mathfrak{F}\cdot\mathfrak{F}'}^{p}-j_{\mathfrak{F}'}\equiv 0 \pmod{\mathfrak{p}}.\]
Trägt man hier \(\mathfrak{F}^{-1}\cdot\mathfrak{F}'\) statt \(\mathfrak{F}'\) ein, so folgt:
\[j_{\mathfrak{F}'}^{p}-j_{\mathfrak{F}^{-1}\cdot\mathfrak{F}'}\equiv 0 \pmod{\mathfrak{p}}.\]
Man darf demnach, indem man die Bezeichnungen \(\mathfrak{F}\) und \(\mathfrak{F}^{-1}\) auf die beiden \(p\) darstellenden Klassen richtig verteilt, stets das Bestehen der Kongruenz:
\[\EqKey{or-eq-913-11}j_{\mathfrak{F}'}^{p}\equiv j_{\mathfrak{F}\cdot\mathfrak{F}'} \pmod{\mathfrak{p}}\tag{11}\]
als gesichert annehmen.

Vor Verwendung dieser Kongruenz mögen ein paar Bemerkungen über sie Platz finden. Ist sie nur erst für eine einzelne Klasse \(\mathfrak{F}'\) bewiesen, so gilt sie für jede Klasse \(\mathfrak{F}''\):
\[\EqKey{or-eq-914-12}j_{\mathfrak{F}''}^{p}\equiv j_{\mathfrak{F}\cdot\mathfrak{F}''} \pmod{\mathfrak{p}}.\tag{12}\]
Nach \Go{or-2.4-s9}{§ 9} hat man nämlich zwei Gleichungen:
\[\Delta\cdot j_{\mathfrak{F}''}=g(j_{\mathfrak{F}'},\sqrt{\mathbf{D}}),\quad \Delta\cdot j_{\mathfrak{F}\cdot\mathfrak{F}''}=g(j_{\mathfrak{F}\cdot\mathfrak{F}'},\sqrt{\mathbf{D}})\] \NFolio{FR3}{355}mit dem gleichen \(g\). Erhebt man die erste dieser Gleichungen zur \(p^{\text{ten}}\) Potenz und benutzt die zweite, sowie die erste Kongruenz \Go{or-eq-909-4}{(4)} und die Kongruenz \Go{or-eq-913-11}{(11)}, so folgt:
\[\Delta j_{\mathfrak{F}''}^{p}\equiv g(j_{\mathfrak{F}'}^{p},\sqrt{\mathbf{D}})\equiv g(j_{\mathfrak{F}\cdot\mathfrak{F}'},\sqrt{\mathbf{D}})=\Delta j_{\mathfrak{F}\cdot\mathfrak{F}''} \pmod{\mathfrak{p}},\]
woraus \Go{or-eq-914-12}{(12)} hervorgeht.

Es besteht weiter der Satz: Ist der erste Faktor \Go{or-eq-913-10}{(10)} nicht durch \(\mathfrak{p}\) teilbar, so ist er durch das zu \(\mathfrak{p}\) konjugierte Ideal \(\overline{\mathfrak{p}}\) teilbar. Jetzt ist nämlich:
\[j_{\mathfrak{F}\cdot\mathfrak{F}'}^{p}\equiv j_{\mathfrak{F}'} \pmod{\mathfrak{p}},\]
und man zeigt wie vorstehend leicht die Gültigkeit dieser Kongruenz für alle Klassen \(\mathfrak{F}'\), wenn sie überhaupt für eine besteht. Wir setzen an Stelle von \(\mathfrak{F}'\) die Klasse \(\mathfrak{F}^{-1}\cdot\mathfrak{F}'^{-1}\) und finden:
\[j_{\mathfrak{F}'^{-1}}^{p}\equiv j_{\mathfrak{F}^{-1}\cdot\mathfrak{F}'^{-1}} \pmod{\mathfrak{p}}.\]
Beim Zeichenwechsel der imaginären Bestandteile aller Zahlen folgt aber:
\[j_{\mathfrak{F}'}^{p}\equiv j_{\mathfrak{F}\cdot\mathfrak{F}'} \pmod{\overline{\mathfrak{p}}},\]
wie behauptet wurde. Da es sich hier nur erst um die Feststellung des Grades der Primideale handelt, so kann man, wenn man will, an Stelle von \(\mathfrak{p}\) auch mit \(\overline{\mathfrak{p}}\) arbeiten.

Wir kehren zur Kongruenz \Go{or-eq-913-11}{(11)} zurück, die für alle \(\mathfrak{F}'\) gilt, und finden durch nochmaliges Erheben zur \(p^{\text{ten}}\) Potenz wegen \Go{or-eq-913-11}{(11)}:
\[j_{\mathfrak{F}'}^{p^{2}}\equiv j_{\mathfrak{F}\cdot\mathfrak{F}'}^{p}\equiv j_{\mathfrak{F}^{2}\cdot\mathfrak{F}'} \pmod{\mathfrak{p}}.\]
Bei wiederholter Anwendung der gleichen Überlegung folgt allgemein
\[j_{\mathfrak{F}'}^{p^{\lambda}}\equiv j_{\mathfrak{F}^{\lambda}\cdot\mathfrak{F}'} \pmod{\mathfrak{p}},\quad \lambda=1,2,3,\cdots.\tag{13}\]
Gehört \(p\) bezüglich \(D\) zum Exponenten \(\nu\), so ist \(\mathfrak{F}^{\nu}\) die Hauptklasse, und also gilt:
\[j_{\mathfrak{F}'}^{p^{\nu}}\equiv j_{\mathfrak{F}'} \pmod{\mathfrak{p}}.\tag{14}\]
Für alle \(\lambda<\nu\) aber gilt:
\[j_{\mathfrak{F}'}^{p^{\lambda}}\equiv j_{\mathfrak{F}^{\lambda}\cdot\mathfrak{F}'}\not\equiv j_{\mathfrak{F}'} \pmod{\mathfrak{p}},\]
da \(\mathfrak{F}^{\lambda}\cdot\mathfrak{F}'\) und \(\mathfrak{F}'\) verschiedene Klassen sind und aus \(j_{\mathfrak{F}^{\lambda}\cdot\mathfrak{F}'}\equiv j_{\mathfrak{F}'} \pmod{\mathfrak{p}}\) ein durch \(p\) teilbares \(\Delta\) folgen würde. Da \(j_{\mathfrak{F}'}\) eine primitive Zahl von \(\mathfrak{K}\) ist, ergibt sich wie oben für alle ganzen Zahlen \(\zeta\) des Klassenkörpers:
\[\zeta^{p^{\nu}}\equiv\zeta \pmod{\mathfrak{p}},\]
ohne daß diese Kongruenz für einen Exponenten \(\lambda<\nu\) durchweg gilt. Damit ist das Ergebnis ersichtlich: \emph{Eine in \(D\) und \(\Delta\) nicht aufgehende Primzahl \(p\) zerfällt, falls \(D\) quadratischer Rest von \(p\) ist, im Klassenkörper \(\mathfrak{K}\) in ein Produkt von lauter voneinander verschiedenen Primidealen, deren Grad \(e\) gleich dem Exponenten \(\nu\) ist, zu dem \(p\) bezüglich \(D\) gehört.}

Die gewonnenen Ergebnisse sind ausreichend, um die Frage der Reduzibilität der Klassengleichung im quadratischen Körper zu beantworten. Wir gehen von der Möglichkeit einer Zerlegung:
\[\EqKey{or-eq-917-15}H_D(x)=H(x)\cdot H'(x)\tag{15}\] \NFolio{FR3}{356}in das Produkt zweier „Funktionen im quadratischen Körper“ \(H\), \(H'\) aus, deren Grade \(<h(D)\) sind. Es sei \(j_{\mathfrak{F}}\) eine der Wurzeln des ersten Faktors und \(j_{\mathfrak{F}'}\) eine solche von \(H'(x)=0\). Wenden wir auf \(\mathfrak{F}'\cdot\mathfrak{F}^{-1}\) die Sätze von \Go{or-f-FR3-332}{S. 332} an, so ergibt sich eine Gleichung:
\[\mathfrak{F}'=\mathfrak{F}\cdot\mathfrak{F}_1\cdot\mathfrak{F}_2\cdot\mathfrak{F}_3\cdots\mathfrak{F}_m\]
mit \(m\) Klassen \(\mathfrak{F}_1\), \(\mathfrak{F}_2\), \(\cdots\), \(\mathfrak{F}_m\), die in \(D\) und \(\Delta\) nicht aufgehende Primzahlen \(p_1\), \(p_2\), \(\cdots\), \(p_m\) darstellen. Dann lassen sich in diesen Primzahlen bzw. aufgehende Primideale \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\cdots\), \(\mathfrak{p}_m\) angeben, für die zufolge \Go{or-eq-913-11}{(11)} die Kongruenzen gelten:
\[\begin{aligned} j_{\mathfrak{F}}^{p_1}&\equiv j_{\mathfrak{F}_1\cdot\mathfrak{F}}, \pmod{\mathfrak{p}_1}, \\ j_{\mathfrak{F}_1\cdot\mathfrak{F}}^{p_2}&\equiv j_{\mathfrak{F}_1\cdot\mathfrak{F}_2\cdot\mathfrak{F}} \pmod{\mathfrak{p}_2}, \\ j_{\mathfrak{F}_1\cdot\mathfrak{F}_2\cdot\mathfrak{F}}^{p_3}&\equiv j_{\mathfrak{F}_1\cdot\mathfrak{F}_2\cdot\mathfrak{F}_3\cdot\mathfrak{F}} \pmod{\mathfrak{p}_3}, \\ \hdotsfor{2} \\ j_{\mathfrak{F}_1\cdot\mathfrak{F}_2\cdots\mathfrak{F}_{m-1}\cdot\mathfrak{F}}^{p_m}&\equiv j_{\mathfrak{F}'} \pmod{\mathfrak{p}_m}. \end{aligned}\]
In der ersten Kongruenz steht links die zu \(H\) gehörende Formklasse \(\mathfrak{F}\), in der letzten rechts die zu \(H'\) gehörende Klasse \(\mathfrak{F}'\). Es tritt also mindestens bei einer dieser Kongruenzen von links nach rechts ein Übergang von \(H\) zu \(H'\) auf. Diese Kongruenz schreiben wir kurz:
\[\EqKey{or-eq-917-16}j_{\mathfrak{F}''}^{p}\equiv j_{\mathfrak{F}'''} \pmod{\mathfrak{p}}\tag{16}\]
und haben also die Gleichungen:
\[H(j_{\mathfrak{F}''})=0,\quad H'(j_{\mathfrak{F}'''})=0.\tag{17}\]
Erheben wir die erste zur \(p^{\text{ten}}\) Potenz, so folgt wegen \((D,p)=+1\) und \Go{or-eq-917-16}{(16)}:
\[H(j_{\mathfrak{F}''})^{p}\equiv H(j_{\mathfrak{F}''}^{p})\equiv H(j_{\mathfrak{F}'''})\equiv 0 \pmod{\mathfrak{p}}.\]
Zerlegt man also die Funktion \(H(x)\), unter deren Wurzeln \(\mathfrak{F}'''\) nicht auftritt, in ihre Linearfaktoren und setzt hernach \(x=j_{\mathfrak{F}'''}\), so ist mindestens einer der Faktoren durch \(\mathfrak{p}\) teilbar. Dies ist eine unhaltbare Folgerung, da \(p\) nicht in der Diskriminante \(\Delta\) aufgeht, also die Differenz zweier verschiedenen Klasseninvarianten nicht durch \(\mathfrak{p}\) teilbar ist. Damit ist die Annahme \Go{or-eq-917-15}{(15)} gleichfalls unhaltbar geworden und der grundlegende Satz gewonnen: \emph{Die Klassengleichung \(H_D(x)=0\) ist im quadratischen Körper \((\mathfrak{R},\sqrt{D})\), d. h. auch nach Adjunktion von \(\sqrt{D}\) zum rationalen Körper irreduzibel.}

\Head{\SecKey{2.4-s11}\HeadMark{2.4-h918}{§ 11. Algebraischer Charakter der Klassengleichung}§ 11. Algebraischer Charakter der Klassengleichung.}
Wie bisher seien \(\mathfrak{F}_0\), \(\mathfrak{F}_1\), \(\cdots\), \(\mathfrak{F}_{h-1}\) die \(h(D)\) Formklassen der Diskriminante \(D\), wobei \(\mathfrak{F}_0\) insbesondere die Hauptklasse ist; \(\mathfrak{F}_k\) und \(\mathfrak{F}_l\) seien zwei beliebige unter ihnen. Dann besteht nach \Go{or-2.4-s9}{§ 9} eine Gleichung:
\[\EqKey{or-eq-919-1}j_{\mathfrak{F}_k\cdot\mathfrak{F}_l}=R_{\mathfrak{F}_k}(j_{\mathfrak{F}_l}),\tag{1}\]
wo \(R_{\mathfrak{F}_k}\) eine nur von \(\mathfrak{F}_k\) abhängige „Funktion im quadratischen Körper \((\mathfrak{R},\sqrt{D})\)“ ist, die jedoch, falls \(\mathfrak{F}_k\) ambig ist, bereits eine „Funktion im rationalen Körper \(\mathfrak{R}\)“ ist.

\Figs{\OneFig{FR3_357.8}{8}}
\NFolio{FR3}{357}Bei der besonderen Stellung, welche die ambigen Klassen hier einnehmen, sind zunächst einige Angaben über diese einzuschalten. Es besteht vor allen Dingen der Satz: \emph{Die Anzahl der ambigen Klassen ist gleich der Anzahl der Geschlechter, also gleich \(2^{\lambda-1}\), wo \(\lambda\) für \(D\equiv 0 \pmod{32}\) um eine Einheit größer als die Anzahl verschiedener Primteiler von \(D\) ist, für \(D\equiv 4 \pmod{16}\) um eine Einheit kleiner und in allen übrigen Fällen gleich dieser Anzahl ist} (vgl. \Go{or-f-FR3-288}{S. 288}). Um die Anzahl der ambigen Klassen festzustellen, haben wir abzuzählen, wie viele ursprüngliche positive Formen der Diskriminante \(D\) ihre Nullpunkte auf dem in \Go{or-fig-FR3_357.8}{Fig. 8} stark ausgezogenen Rande des „DB“ der erweiterten Modulgruppe finden. Das Bogenstück \(AB\) kann auch durch das äquivalente \(BC\) ersetzt werden. Legen wir sogar die vollen Halbgeraden \(EA\infty\) und \(DCB\infty\) zugrunde, so müssen wir die Anzahl der Formen, da je zwei äquivalent sind\Fn{\(D=-4\) (Punkte \(A\) und \(C\)) bleibt als elementar ausgeschlossen.}, hernach durch 2 teilen. Wir haben dann zwei Typen von Formen:
\[\begin{array}{rlll} \text{I.} & \text{Gerade }EA\infty, & (a,0,c), & -4ac=D, \\ \text{II.} & \text{Gerade }DCB\infty, & (a,a,c), & a(a-4c)=D, \end{array}\]
wo \(a\) und \(c\) positiv und teilerfremd sein müssen. Für \(D\) schreiben wir:
\[D=-2^{\varkappa_0}\cdot p_1^{\varkappa_1}\cdot p_2^{\varkappa_2}\cdots\tag{2}\]
als Primfaktorenzerlegung, wo \(\varkappa_0\) auch gleich 0 sein kann, während die übrigen Exponenten \(\varkappa>0\) sind; \(\lambda'\) sei die Anzahl verschiedener Primteiler von \(D\).

Ist nun erstlich \(D\) ungerade, so kommt nur der Typus II in Betracht:
\[a(4c-a)=p_1^{\varkappa_1}\cdot p_2^{\varkappa_2}\cdots\]
Die Zahlen \(a\) und \(c\) werden stets und nur dann positiv und teilerfremd, wenn man die volle Potenz \(p^{\varkappa}\) des einzelnen Primteilers \(p\) entweder dem ersten Faktor \(a\) oder dem zweiten \((4c-a)\) zuerteilt, was für jeden Primfaktor \(p\) zwei, also im ganzen \(2^{\lambda'}=2^{\lambda}\) Möglichkeiten gibt. Da dies die doppelte Anzahl der ambigen Klassen ist, so ist für ungerades \(D\) unser Satz richtig.

Bei geradem \(D\) erledigt sich der Typus I:
\[a\cdot c=2^{\varkappa_0-2}\cdot p_1^{\varkappa_1}\cdot p_2^{\varkappa_2}\cdots\]
sehr leicht. Im niedersten Falle \(\varkappa_0=2\), also \(D\equiv 4 \pmod{8}\), hat man nur die \((\lambda'-1)\) Potenzen \(p^{\varkappa}\) auf \(a\) und \(c\) zu verteilen, für \(D\equiv 0 \pmod{8}\) hat auch noch eine Potenz von 2 an der Verteilung teilzunehmen. Der Typus I liefert \(2^{\lambda'-2}\) oder \(2^{\lambda'-1}\) Klassen, je nachdem \(D\equiv 4\) oder \(\equiv 0 \pmod{8}\) gilt.

Bei geradem \(D\) und dem Typus II:
\[\EqKey{or-eq-924-3}a(4c-a)=2^{\varkappa_0}\cdot p_1^{\varkappa_1}\cdot p_2^{\varkappa_2}\cdots\tag{3}\] \NFolio{FR3}{358}nehmen wir erstlich den niedersten Fall \(\varkappa_0=2\). Dann ist \(a\) das Doppelte einer ungeraden Zahl \(a'\), und wir haben:
\[\EqKey{or-eq-924-4}a'(2c-a')=p_1^{\varkappa_1}\cdot p_2^{\varkappa_2}\cdots=-\frac{1}{4}D.\tag{4}\]
Da \(2a'\equiv 2\), \(a'^{2}\equiv 1 \pmod{4}\) gilt, so findet man:
\[2c\equiv 1-\frac{1}{4}D \pmod{4},\]
so daß, da \(c\) ungerade werden muß, nur \(D\equiv 12 \pmod{16}\), aber nicht \(\mathrm{D}\equiv 4 \pmod{16}\) zulässig ist. Im ersten Falle leitet man aus \Go{or-eq-924-4}{(4)} sofort \(2^{\lambda'-2}\) Klassen ab. Unter Hinzunahme des Typus I findet man \(2^{\lambda'-2}\) Klassen für \(D\equiv 4\) und \(2^{\lambda'-1}\) Klassen für \(D\equiv 12 \pmod{16}\). In beiden Fällen ist der Satz bestätig\Sic{178}.

Der Fall \(\varkappa_0=3\) kommt nicht in Betracht, da \(a\) durch 4 und also das Produkt in \Go{or-eq-924-3}{(3)} links durch 16 teilbar sein müßte. Der Typus I liefert auch bereits die dem Satze entsprechende Zahl \(2^{\lambda-1}\) von Klassen. Auch \(\varkappa_0=4\) ist unzulässig, da \(a\) das Vierfache einer ungeraden Zahl sein müßte, dann aber die linke Seite von \Go{or-eq-924-3}{(3)} wegen des ungeraden \(c\) durch 32 teilbar wird. Der Typus I liefert auch hier bereits die dem Satze entsprechende volle Zahl \(2^{\lambda-1}\) der ambigen Klassen. Es bleibt also nur noch \(\varkappa_0\geqq 5\), also eine durch 32 teilbare Diskriminante. Jedenfalls ist \(a\) durch 4 teilbar. Wir schreiben \(a=4a'\) und haben:
\[a'(c-a')=2^{\varkappa_0-4}\cdot p_1^{\varkappa_1}\cdot p_2^{\varkappa_2}\cdots.\]
Auch die Potenz von 2 nimmt an der Verteilung teil. Es ergibt sich aber, mögen wir sie auf den ersten oder zweiten Faktor links legen, stets ein ungerades \(c\). Man findet \(2^{\lambda'-1}\) Klassen, also unter Hinzunahme des Typus I im ganzen \(2^{\lambda'}\) Klassen. Da jetzt \(\lambda=\lambda'+1\) ist, so ist der Satz auch in diesem Falle erwiesen.

Für die Struktur der Kompositionsgruppe \(\mathfrak{G}_{h(D)}\) ergeben sich hieraus einige wichtige Folgerungen. Wir bezeichnen mit \(h_0\) die Anzahl der Klassen im einzelnen der \(2^{\lambda-1}\) Geschlechter, so daß:
\[2^{\lambda-1}\cdot h_0=h,\quad h_0=h\cdot 2^{-(\lambda-1)}\tag{5}\]
gilt. Durch Komposition einer Klasse \(\mathfrak{F}\) mit sich selbst ergibt sich die Klasse \(\mathfrak{F}^{2}\), von der man sagt, sie entstehe aus \(\mathfrak{F}\) durch „Duplikation“. Soll die gleiche Klasse \(\mathfrak{F}^{2}\) auch aus \(\mathfrak{F}'\) durch Duplikation entstehen, so muß:
\[\mathfrak{F}'^{2}=\mathfrak{F}^{2},\quad \mathfrak{F}'^{2}\cdot\mathfrak{F}^{-2}=(\mathfrak{F}'\cdot\mathfrak{F}^{-1})^{2}=\mathfrak{F}_0=1\]
sein, so daß \(\mathfrak{F}'\cdot\mathfrak{F}^{-1}\) eine etwa durch \(\mathfrak{A}\) zu bezeichnende ambige Klasse sein muß. Es folgt also \(\mathfrak{F}'=\mathfrak{A}\cdot\mathfrak{F}\); und andererseits findet man durch Komposition einer beliebigen ambigen Klasse \(\mathfrak{A}\) mit \(\mathfrak{F}\) in \(\mathfrak{A}\cdot\mathfrak{F}\) eine Klasse, die durch Duplikation \(\mathfrak{F}^{2}\) liefert: \emph{Eine durch Duplikation entstehende Klasse wird immer genau von \(2^{\lambda-1}\) verschiedenen Klassen als deren zweite Potenz geliefert; diese \(2^{\lambda-1}\) Klassen entstehen aus einer unter ihnen durch Komposition mit den \(2^{\lambda-1}\) ambigen Klassen.}

Hiernach gibt es genau \(h_0\) durch Duplikation entstehende Klassen. Da nun alle diese Klassen den Totalcharakter \((+1,\penalty300 +1,\penalty300 \cdots,\penalty300 +1)\) \NFolio{FR3}{359}haben, also dem Hauptgeschlecht angehören, und da andererseits das Hauptgeschlecht gerade aus \(h_0\) Klassen besteht, so folgt: \emph{Jede Klasse des Hauptgeschlechts entsteht durch Duplikation, und die Klassen dieses Geschlechts erschöpfen alle durch Duplikation entstehenden Klassen.}

Sollen alle Klassen ambig sein, so muß \(h_0=1\) sein. Dieser Fall liegt also stets und nur dann vor, wenn im einzelnen Geschlecht nur \emph{eine} Klasse enthalten ist. \Sp{Gauß} fand bei seinen höchst ausgedehnten Rechnungen 65 Determinanten \(D\), bei denen alle Formklassen ambig sind, und er spricht es als wahrscheinlich aus, daß es weitere solche Determinanten nicht gibt\Fn{Vgl. Art. 303 der „Disquisitiones arithmeticae“. \Sp{Gauß} legt Formen der Gestalt \((ax^{2}+2bxy+cy^{2})\) zugrunde und nennt \(D=b^{2}-ac\) die „Determinante“ der Form. Die fraglichen 65 Werte \(D\) sind, vom Zeichen abgesehen: 1, 2, 3, 4, 5, 6, 7, 8, 9, 10, 12, 13, 15, 16, 18, 21, 22, 24, 25, 28, 30, 33, 37, 40, 42, 45, 48, 57, 58, 60, 70, 72, 78, 85, 88, 93, 102, 105, 112, 120, 130, 133, 165, 168, 177, 190, 210, 232, 240, 253, 273, 280, 312, 330, 345, 357, 385, 408, 462, 520, 760, 840, 1320, 1365, 1848.}. Man hat hiernach den Fall, daß \emph{alle} in \Go{or-eq-919-1}{(1)} auftretenden Funktionen \(R_{\mathfrak{F}_0}\), \(R_{\mathfrak{F}_1}\), \(\cdots\), \(R_{\mathfrak{F}_{h-1}}\) bereits solche „im rationalen Körper“ sind, als einen nur bei einer beschränkten Anzahl von Diskriminanten \(D\) vorliegenden besonderen Fall anzusehen.

Nachdem die Irreduzibilität der Klassengleichung im quadratischen Körper \((\mathfrak{R},\sqrt{D})\) und also im rationalen Körper festgestellt ist, wird nunmehr das Theorem über Normalgleichungen aus \GoV{I}{or-f-FR1-368}{I, 368} verwendbar, wobei der damals mit \(\mathfrak{K}\) bezeichnete Körper der quadratische Körper \((\mathfrak{R},\sqrt{D})\) und im besonderen Falle \(h_0=1\) der rationale Körper \(\mathfrak{R}\) ist. Es folgt: \emph{Die Klassengleichung \(H_D(j)=0\) ist als Gleichung im quadratischen Körper und für \(h_0=1\) als Gleichung im rationalen Körper eine „Normalgleichung“, deren \Sp{Galois}sche Gruppe eine \(\mathfrak{G}_h\) der Ordnung \(h\) ist.}

Diese \Sp{Galois}sche Gruppe \(\mathfrak{G}_h\) ergibt sich als Permutationsgruppe der \(h\) Wurzeln nach den allgemeinen Regeln von \GoV{I}{or-f-FR1-372}{I, 372} ff. Sie ist einfach transitiv, und die Permutation \(S_k\), die \(\mathfrak{F}_0\) in \(\mathfrak{F}_k\) überführt, wird von der Funktion \Go{or-eq-919-1}{(1)} geliefert; man hat also:
\[\EqKey{or-eq-930-6}S_k=\begin{pmatrix} j_{\mathfrak{F}_0}, & j_{\mathfrak{F}_1}, & j_{\mathfrak{F}_2}, & \cdots, & j_{\mathfrak{F}_{h-1}} \\ j_{\mathfrak{F}_k}, & j_{\mathfrak{F}_k\cdot\mathfrak{F}_1}, & j_{\mathfrak{F}_k\cdot\mathfrak{F}_2}, & \cdots, & j_{\mathfrak{F}_k\cdot\mathfrak{F}_{h-1}} \end{pmatrix}.\tag{6}\]
Die \(h\) Permutationen \(S_0\), \(S_1\), \(\cdots\), \(S_{h-1}\) sind den \(h\) Klassen \(\mathfrak{F}_0\), \(\mathfrak{F}_1\), \(\cdots\), \(\mathfrak{F}_{h-1}\) umkehrbar eindeutig zugeordnet. Dabei ist, falls \(\mathfrak{F}_k\) und \(\mathfrak{F}_l\) irgend zwei Klassen und \(S_k\) und \(S_l\) die ihnen zugeordneten Permutationen sind, der Klasse \(\mathfrak{F}_l\cdot\mathfrak{F}_k\) auch wieder die Permutation \(S_l\cdot S_k\) zugeordnet. Es folgt der Satz: \emph{Die Galoissche Gruppe \(\mathfrak{G}_h\) der Klassengleichung als einer Gleichung im quadratischen Körper bzw. im besonderen Falle im rationalen Körper ist isomorph mit der Kompositionsgruppe der Klassen; und also ist sie wie diese Gruppe eine kommutative oder Abelsche Gruppe.} Nach \GoV{I}{or-f-FR1-410}{I, 410} ff. folgt hieraus unmittelbar weiter: \emph{Die Klassengleichung ist als Gleichung im quadratischen Körper bzw. für \(h_0=1\) im rationalen Körper eine} \NFolio{FR3}{360}\emph{Abelsche Gleichung und als solche stets algebraisch lösbar.} Die \Sp{Abel}sche Behauptung ist damit bestätigt.

Der \Sp{Galois}sche Körper der Klassengleichung ist vom Grade \(2h\) oder \(h\), je nachdem nicht alle Klassen ambig sind oder der besondere Fall von lauter ambigen Klassen vorliegt. Im letzteren Falle handelt es sich um einen \emph{reellen} Körper, der also \(\sqrt{D}\) nicht erhält\Sic{179}; im ersten Falle ist \(\sqrt{D}\) eine natürliche Irrationalität der Klassengleichung, und ihr \Sp{Galois}scher Körper enthält den quadratischen Körper \((\mathfrak{R},\sqrt{D})\) als Teiler. Soll der Klassenkörper \(\mathfrak{K}\) in allen Fällen den quadratischen Körper enthalten, \emph{so ist er nur erst für \(h_0>1\) der Galoissche Körper der Klassengleichung, während er für \(h_0=1\) aus diesem Galoisschen Körper erst durch Adjunktion von \(\sqrt{D}\) hervorgeht.} Der Klassenkörper \(\mathfrak{K}\) hat dann \emph{in jedem Falle den Grad \(2h\)}; aber die einzelne Klasseninvariante ist dann nie eine primitive Zahl von \(\mathfrak{K}\), so daß die Klassengleichung selbst erst eine „Partialresolvente“ ihrer \Sp{Galois}schen Gleichung ist.

In dieser Art ist der Klassenkörper in \Go{or-2.4-s10}{§ 10} zugrunde gelegt. Aus den dortigen Angaben über die Grade der Primideale folgt dann der Satz: \emph{Eine rationale\Sic{180} weder in \(2D\) noch in der Diskriminante \(\Delta\) der Klassengleichung aufgehende rationale Primzahl \(p\) zerfällt, wenn \(D\) quadratischer Nichtrest von \(p\) ist, im Klassenkörper \(\mathfrak{K}\) in \(h\) verschiedene Primideale zweiten Grades; ist aber \(D\) quadratischer Rest von \(p\), so zerfällt \(p\) in \(\frac{2h}{\nu}\) verschiedene Primideale \(\nu^{\text{ten}}\) Grades, falls \(p\) bezüglich \(D\) zum Exponenten \(\nu\) gehört.}

Die auf den Fall \(h_0>1\) bezogenen Rechnungen von \Go{or-f-FR3-344}{S. 344} ff. gestatten hier noch folgende weitere Entwicklung: Nach \Go{or-eq-892-17}{(17)} und \Go{or-eq-895-27}{(27)} daselbst gilt:
\[M(\omega)M\left(\frac{\omega}{p}\right)M\left(\frac{\omega}{p^{2}}\right)\cdots M\left(\frac{\omega}{p^{\nu-1}}\right)=\left(\frac{x+y\sqrt{D}}{2}\right)^{12},\tag{7}\]
wo \(\omega\) der in \Go{or-eq-886-1}{(1)} \Go{or-f-FR3-341}{S. 341} angegebene Wert ist. Links steht hier ein Produkt von \(\nu\) ganzen algebraischen Zahlen, die zufolge \Go{or-eq-892-16}{(16)} \Go{or-f-FR3-344}{S. 344} dem Klassenkörper angehören. Man hat weiter:
\[\EqKey{or-eq-933-8}p^{\nu}=\frac{x+y\sqrt{D}}{2}\cdot\frac{x-y\sqrt{D}}{2},\tag{8}\]
wo rechts zwei ganze Zahlen von \(\mathfrak{K}\) stehen, die keinen Primteiler gemein haben. Ein solcher Teiler müßte nämlich auch in \(p\), \(x\) und \(y\sqrt{D}\), mithin, da \(p\) nicht in \(D\) aufgeht, in \(p\), \(x\) und \(y\) aufgehen. Aber \(x\) und \(y\) haben höchstens den Teiler 2 gemein, der nicht in \(p\) aufgeht. Ein in \(p\) aufgehendes Primideal \(\mathfrak{p}\) geht demnach entweder nur im ersten Faktor \Go{or-eq-933-8}{(8)} rechts oder nur im zweiten auf und ist somit nie sich selbst konjugiert imaginär. Setzen wir \(\frac{h}{\nu}=r\), so sind \(r\) Primidealfaktoren \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\cdots\) \(\mathfrak{p}_r\) von \(p\) Teiler des ersten Faktors \Go{or-eq-933-8}{(8)} und die ihnen konjugiert imaginären \NFolio{FR3}{361}Ideale \(\overline{\mathfrak{p}}_1\), \(\overline{\mathfrak{p}}_2\), \(\cdots\), \(\overline{\mathfrak{p}}_r\) Teiler des zweiten Faktors \Go{or-eq-933-8}{(8)}. Wir haben also die Gleichungen:
\[\EqKey{or-eq-933-9}\frac{x+y\sqrt{D}}{2}=(\mathfrak{p}_1\cdot\mathfrak{p}_2\cdot\mathfrak{p}_3\cdots\mathfrak{p}_r)^{\nu},\tag{9}\]
\[\EqKey{or-eq-933-10}M(\omega)M\left(\frac{\omega}{p}\right)M\left(\frac{\omega}{p^{2}}\right)\cdots M\left(\frac{\omega}{p^{\nu-1}}\right)=(\mathfrak{p}_1\cdot\mathfrak{p}_2\cdots\mathfrak{p}_r)^{12\nu}.\tag{10}\]

Der einzelne der \(\nu\) links stehenden Faktoren \(M\left(\frac{\omega}{p^{\varkappa}}\right)\) ist, wie bemerkt, eine ganze Zahl von \(\mathfrak{K}\) und genügt nach \Go{or-f-FR3-340}{S. 340} einer Gleichung:
\[M^{p+1}+G_0\left[j\left(\frac{\omega}{p^{\varkappa}}\right)\right]M^{p}+\cdots+p^{12}=0,\]
deren sämtliche Wurzeln ganze algebraische Zahlen sind. Man findet:
\[\EqKey{or-eq-934-11}M\left(\frac{\omega}{p^{\varkappa}}\right)\cdot A_{\varkappa}=p^{12},\quad \varkappa=0,1,2,\cdots,\nu-1,\tag{11}\]
wo die \(A_{\varkappa}\) gleichfalls ganze Zahlen aus \(\mathfrak{K}\) sind. In keinem der \(\nu\) Faktoren \(M\) in \Go{or-eq-933-10}{(10)} geht eines der Primideale \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\cdots\), \(\mathfrak{p}_r\) zufolge \Go{or-eq-934-11}{(11)} in höherer als zwölfter Potenz auf, muß aber zufolge \Go{or-eq-933-10}{(10)} auch genau in der zwölften Potenz aufgehen. Es ergibt sich der Satz: \emph{Die zu den \(\nu\) Faktoren \(M\) in} \Go{or-eq-933-10}{(10)} \emph{gehörenden Hauptideale sind alle einander gleich:}
\[\left[M\left(\frac{\omega}{p^{\varkappa}}\right)\right]=(\mathfrak{p}_1\cdot\mathfrak{p}_2\cdot\mathfrak{p}_3\cdots\mathfrak{p}_r)^{12},\quad \varkappa=0,1,2,\cdots,\nu-1;\tag{12}\]
\emph{diese Faktoren selbst sind also assoziierte Zahlen des Klassenkörpers.} Schreiben wir dementsprechend:
\[\EqKey{or-eq-934-13}M(\omega)=\varepsilon_1'M\left(\frac{\omega}{p}\right)=\varepsilon_2'M\left(\frac{\omega}{p^{2}}\right)=\cdots=\varepsilon_{\nu-1}'M\left(\frac{\omega}{p^{\nu-1}}\right),\tag{13}\]
so sind die \(\varepsilon'\) Einheiten des Klassenkörpers.

Ist nun \(\nu=1\), so ist zufolge \Go{or-eq-933-9}{(9)} bereits \(\mathfrak{p}_1\cdot\mathfrak{p}_2\cdots\mathfrak{p}_r\) eine Zahl in \(\mathfrak{K}\), d. h. ein \emph{Hauptideal}. Wir folgern dann, daß sich \(\nu\) Einheiten \(\varepsilon_{\varkappa}\), deren zwölfte Potenzen sicher in \(\mathfrak{K}\) enthalten sind, derart bestimmen lassen, daß auch noch die Produkte dieser \(\varepsilon_{\varkappa}\) mit den zwölften Wurzeln der Faktoren in \Go{or-eq-933-10}{(10)} links:
\[\EqKey{or-eq-935-14}\varepsilon_{\varkappa}\sqrt[12]{M\left(\frac{\omega}{p^{\varkappa}}\right)}=\mathfrak{p}_1\cdot\mathfrak{p}_2\cdots\mathfrak{p}_r,\quad \varkappa=0,1,2,\cdots,\nu-1\tag{14}\]
in \(\mathfrak{K}\) wirklich auftretende Zahlen sind. Der gleiche Schluß läßt sich aber auch allgemein ziehen, wobei wir nur den Fall der Primzahl \(p=3\) ausschließen müssen\Fn{Dieser Fall ist leicht direkt aus den Formeln der Transformation dritten Grades der elliptischen Funktionen zugänglich.}. Es besteht nämlich der wichtige Satz, daß bei allen gegen 6 teilerfremden \emph{quadratischen} Transformationsgraden \(n\) für die \(24^{\text{ste}}\) Wurzel der Diskriminante \(\Delta(\omega_1,\omega_2)\) eine Transformationsgleichung \NFolio{FR3}{362}\(\psi(n)^{\text{ten}}\) Grades existiert\Fn{Dieser Satz ist in „E. F.“ II, 339 genannt. Der Beweis folgt aus den Formeln (4) und (5) ebenda II, 299, in denen die \(8^{\text{te}}\) und die \(12^{\text{te}}\) Wurzel eines gewissen Diskriminantenquotienten durch die \(\wp\)- und \(\wp'\)-Teilwerte dargestellt sind. Vgl. übrigens unten den Anfang von \Go{or-2.4-s13}{§ 13}.}. Für den Transformationsgrad \(p^{2}\) ergibt sich daraus eine Gleichung:
\[\sqrt[24]{\frac{\Delta\left(\frac{\omega_1}{p^{2}},\omega_2\right)}{\Delta(\omega_1,\omega_2)}}=R\left[j(\omega),j\left(\frac{\omega}{p^{2}}\right)\right]\tag{15}\]
mit variablen \(\omega_1\), \(\omega_2\), wo \(R\) eine rationale Funktion mit rationalen Zahlenkoeffizienten ist\Fn{Auch die \(24^{\text{ste}}\) Wurzel aus \(\Delta(\omega_1,\omega_2)\) hat ganzzahlige Entwicklungskoeffizienten: \[\sqrt[24]{\Delta}=\sqrt{\frac{2\pi}{\omega_2}}q^{\frac{1}{12}}(1-q^{2}-q^{4}+q^{10}+q^{14}-\cdots)\]}. Setzt man hier für \(\omega\) der Reihe nach \(\omega\), \(\frac{\omega}{p}\), \(\frac{\omega}{p^{2}}\), \(\cdots\), \(\frac{\omega}{p^{\nu-2}}\) ein, wo nun \(\omega\) wieder der Wert \Go{or-eq-886-1}{(1)} \Go{or-f-FR3-341}{S. 341} sein soll, so ergeben sich für die \(24^{\text{sten}}\) Wurzeln:
\[\sqrt[24]{M(\omega)M\left(\frac{\omega}{p}\right)},\quad \sqrt[24]{M\left(\frac{\omega}{p}\right)M\left(\frac{\omega}{p^{2}}\right)},\quad \cdots,\quad \sqrt[24]{M\left(\frac{\omega}{p^{\nu-2}}\right)M\left(\frac{\omega}{p^{\nu-1}}\right)}\tag{16}\]
Zahlen, also \emph{ganze} Zahlen aus \(\mathfrak{K}\). Wegen \Go{or-eq-934-13}{(13)} gelangen wir auch jetzt zu \(\nu\) assoziierten Produkten (14, links), die in \(\mathfrak{K}\) wirklich auftretende Zahlen sind. Ist endlich die Zerlegung von \(p\) in zwei Primideale ersten Grades des quadratischen Körpers durch \(p=\mathfrak{P}\cdot\overline{\mathfrak{P}}\) gegeben, so folgt aus \Go{or-eq-933-8}{(8)}, da die beiden Faktoren rechts teilerfremd sind:
\[\left[\frac{x+y\sqrt{D}}{2}\right]=\mathfrak{P}^{\nu},\quad \left[\frac{x-y\sqrt{D}}{2}\right]=\overline{\mathfrak{P}}^{\nu}.\tag{17}\]
Als Ergebnis notieren wir: \emph{Die Primideale \(\mathfrak{P}\) und \(\overline{\mathfrak{P}}\) von \(p\) im quadratischen Körper sind im Klassenkörper Hauptideale und zerfallen daselbst je in \(r=\frac{h}{\nu}\) verschiedene Primideale:}
\[\mathfrak{P}=\mathfrak{p}_1\cdot\mathfrak{p}_2\cdots\mathfrak{p}_r,\quad \overline{\mathfrak{P}}=\overline{\mathfrak{p}}_1\cdot\overline{\mathfrak{p}}_2\cdots\overline{\mathfrak{p}}_r.\tag{18}\]

Für die Klassengleichung als Gleichung im rationalen Körper \(\mathfrak{R}\) ist nur erst im besonderen Falle \(h_0=1\) die \(\mathfrak{G}_h\) die \Sp{Galois}sche Gruppe. Ist \(h_0>1\), so ist ja zuvor die quadratische Gleichung \(x^{2}=D\) zu lösen (die in diesem Falle eine Partialresolvente der Klassengleichung ist), und erst dann reduziert sich die \Sp{Galois}sche Gruppe, die zunächst eine \(\mathfrak{G}_{2h}\) der Ordnung \(2h\) ist, auf die \(\mathfrak{G}_h\). Im Falle \(h_0>1\) ist der Klassenkörper mit dem \Sp{Galois}schen Körper der Klassengleichung identisch. Er besitzt als imaginär die Transformation \(\overline{S}_0\) der Periode 2 in sich, bei der jede Zahl des Körpers in ihre konjugiert imaginäre übergeht. \emph{Diese} \NFolio{FR3}{363}\emph{Transformation \(\overline{S}_0\) liefert die gleichfalls \(\overline{S}_0\) zu nennende Permutation der \(h\) Klasseninvarianten, bei der die Invarianten entgegengesetzter Klassen ausgetauscht werden und die der ambigen Klassen sich selbst entsprechen, und aus der die volle Galoissche Gruppe in der Gestalt:}
\[\mathfrak{G}_{2h}=\mathfrak{G}_h+\overline{S}_0\cdot\mathfrak{G}_h\tag{19}\]
\emph{hergestellt wird.} Die Gruppe \(\mathfrak{G}_h\) ist zwar ein Normalteiler von \(\mathfrak{G}_{2h}\), aber \(\overline{S}_0\) ist nicht mit jeder Permutation von \(\mathfrak{G}_h\) vertauschbar, vielmehr besteht die Regel:
\[\EqKey{or-eq-936-20}\overline{S}_0\cdot S_k=S_k^{-1}\cdot\overline{S}_0.\tag{20}\]
Man stellt nämlich sofort fest, daß die Permutation \Go{or-eq-930-6}{(6)} durch \(\overline{S}_0\) in die Permutation, die \(j_{\mathfrak{F}_l}\) in \(j_{\mathfrak{F}_k^{-1}\cdot\mathfrak{F}_l}\) überführt, also in \(S_k^{-1}\) transformiert wird, \emph{so daß \(\overline{S}_0\) nur mit den Permutationen der Periode 2, die den ambigen Klassen entsprechen, vertauschbar ist.} Die Gesamtgruppe \(\mathfrak{G}_{2h}\) ist also \emph{nicht kommutativ.}

Bezeichnen wir im Falle \(h_0>1\) die Permutationen der \(\mathfrak{G}_{2h}\) durch \(S_0\), \(S_1\), \(S_2\), \(\cdots\), \(S_{2h-1}\), so haben wir in:
\[S_k^{-1}\cdot S_l^{-1}\cdot S_k\cdot S_l=T\tag{21}\]
nach \GoV{I}{or-f-FR1-289}{I, 289} den „Kommutator“ der Gruppenelemente \(S_k\), \(S_l\). Nehmen wir den Begriff der „Kommutatorgruppe“ nach \GoV{I}{or-f-FR1-290}{I, 290} auf, so ergibt sich der Satz: \emph{Die Kommutatorgruppe der \(\mathfrak{G}_{2h}\) ist der Normalteiler \(\mathfrak{G}_{h_0}\) des Index \(2^{\lambda-1}\Sic{181}\), der von den \(h_0\) Klassen des Hauptgeschlechtes geliefert wird.} Gehören nämlich beide Permutationen \(S_k\), \(S_l\) bereits der \(\mathfrak{G}_h\) an, so ist \(T=1\). Dagegen finden wir, \(S_k\), \(S_l\) im gleichen Sinne genommen, auf Grund von \Go{or-eq-936-20}{(20)}:
\[\begin{aligned} S_k^{-1}\cdot(\overline{S}_0S_l)^{-1}\cdot S_k\cdot(\overline{S}_0\cdot S_l)&=S_k^{-2}, \\ (\overline{S}_0S_k)^{-1}\cdot S_l^{-1}\cdot(\overline{S}_0S_k)\cdot S_l&=S_l^{2}, \\ (\overline{S}_0S_k)^{-1}\cdot(\overline{S}_0S_l)^{-1}\cdot(\overline{S}_0S_k)\cdot(\overline{S}_0S_l)&=S_k^{-2}\cdot S_l^{2}. \end{aligned}\]
Da die Klassen des Hauptgeschlechtes die gesamten durch Duplikation entstehenden Klassen sind, so erschöpfen die Kommutatoren gerade genau alle Elemente dieses Teilers \(\mathfrak{G}_{h_0}\). Nach dem Theorem über die Kommutatorgruppe in \GoV{I}{or-f-FR1-290}{I, 290} (unten) folgt somit der Satz: \emph{Die vom Hauptgeschlecht gelieferte Gruppe \(\mathfrak{G}_{h_0}\) stellt den Normalteiler niederster Ordnung der Gesamtgruppe \(\mathfrak{G}_{2h}\) dar, dessen Komplement noch kommutativ ist.}

Man wende nun die in \GoV{I}{or-f-FR1-383}{I, 383} ff. entwickelten Grundsätze der \Sp{Galois}schen Theorie auf die Auflösung der Klassengleichung \(H_D(j)=0\) an. Im besonderen Falle \(h_0=1\), wo alle Klassen ambig und also alle Klasseninvarianten reell sind, folgt der Satz: \emph{Im Falle von lauter ambigen Klassen ist die Klassengleichung durch Berechnung von \((\lambda-1)\) reellen Quadratwurzeln vollständig auflösbar.} Ist \(h_0>1\), so ist zunächst als eine erste Quadratwurzel \(\sqrt{D}\) zu berechnen und zu adjungieren, worauf die Klassengleichung eine Normalgleichung mit der Gruppe \(\mathfrak{G}_h\) wird. Bei Zerlegung dieser \(\mathfrak{G}_h\) wird man dann in der Indexreihe weiter \NFolio{FR3}{364}\((\lambda-1)\) Glieder 2 anordnen, um zunächst bis zur Gruppe \(\mathfrak{G}_{h_0}\) des Hauptgeschlechtes herabzusteigen. Ist der Lösungsprozeß bis zu dieser Stelle gefördert, so zerfällt die Klassengleichung in \(2^{\lambda-1}\) konjugierte Gleichungen \(h_0^{\text{ten}}\) Grades, deren einzelne die Klasseninvarianten des einzelnen Geschlechtes liefert. Da mit der Klasse \(\mathfrak{F}\) auch die Klasse \(\mathfrak{F}^{-1}\) demselben Geschlecht angehört und entgegengesetzte Klassen konjugiert imaginäre Invarianten haben, so hat die einzelne der \(2^{\lambda-1}\) Gleichungen, in die \(H_D(j)=0\) zerfallen ist, mit jeder Wurzel \(j_{\mathfrak{F}}\) auch die konjugiert imaginäre Zahl \(j_{\mathfrak{F}^{-1}}\) zur Wurzel, so daß die \(2^{\lambda-1}\) Teilgleichungen wieder reelle Koeffizienten besitzen. Es ergibt sich der Satz: \emph{Im Falle \(h_0>1\), ist die Klassengleichung nach Berechnung von \(2^{\lambda}\Sic{182}\) Quadratwurzeln, von denen die erste \(\sqrt{D}\) ist und alle übrigen reell sind, in \(2^{\lambda-1}\) reelle Gleichungen \(h_0^{\text{ten}}\) Grades zerfällbar, deren einzelne die Klasseninvarianten des einzelnen Geschlechtes liefert.} Dem weiteren Auflösungsprozeß legt man dann die zum Hauptgeschlecht gehörende Teilgleichung \(h_0^{\text{ten}}\) Grades zugrunde, die eine Normalgleichung mit der kommutativen Gruppe \(\mathfrak{G}_{h_0}\) in dem jetzt erreichten Körper ist. Indessen soll die nähere Bestimmung der \((\lambda-1)\) reellen Quadratwurzeln das Hauptziel der nächsten Entwicklung sein.

\Head{\SecKey{2.4-s12}\HeadMark{2.4-h939}{§ 12. Beziehungen zwischen den Klasseninvarianten stammverwandter Diskriminanten}§ 12. Beziehungen zwischen den Klasseninvarianten stammverwandter Diskriminanten.}
Es sei \(p\) irgend eine rationale Primzahl und \(D\) eine beliebige negative Diskriminante. Die beiden Diskriminanten \(D\) und \(D'=p^{2}D\) haben den gleichen Stamm \(\mathbf{D}\) und sollen deshalb „stammverwandt“ heißen. Ist \(D\) gleich dem Stamme selbst, so gilt nach \Go{or-eq-675-4}{(4)} \Go{or-f-FR3-257}{S. 257} für die Klassenanzahlen \(h(D')\) und \(h(D)\) die Beziehung:
\[\EqKey{or-eq-940-1}h(D')=\lambda(p-(D,p))h(D),\tag{1}\]
wo nach \Go{or-f-FR3-256}{S. 256} der Faktor \(\lambda\) im allgemeinen gleich 1 ist und nur für \(D=-3\) den Wert \(\frac{1}{3}\) und für \(D=-4\) den Wert \(\frac{1}{2}\) hat. Ist \(D\) nicht Stammdiskriminante, so setzen wir wie früher \(D=n^{2}\mathbf{D}\), \(D'=(np)^{2}\mathbf{D}\) und wollen mit \(q\) die verschiedenen Primteiler von \(n\) bezeichnen. Dann haben wir nach der eben genannten Regel \Go{or-eq-675-4}{(4)} \Go{or-f-FR3-257}{S. 257}:
\[\begin{aligned} h(D)&=h(\mathbf{D})\lambda n\prod_q\left(1-\frac{(\mathbf{D},q)}{q}\right), \\ h(D')&=h(\mathbf{D})\lambda np\left(1-\frac{(D,p)}{p}\right)\prod_q\left(1-\frac{(\mathbf{D},q)}{q}\right), \end{aligned}\]
wo \(\lambda\) in beiden Gleichungen übereinstimmend gleich \(\frac{1}{3}\), \(\frac{1}{2}\) oder 1 ist, je nachdem \(D\Sic{183}=-3\), \(-4\) oder \(<-4\) ist. In der zweiten Gleichung ist dem auch schon in der ersten Gleichung auftretenden Produkt, wie geschehen, noch der Faktor \(\left(1-\frac{(D,p)}{p}\right)\) hinzuzufügen, der, falls \(p\) auch schon unter den Primzahlen \(q\) auftritt, gleich 1 ist, da dann \(p\) in \(D\) aufgeht und also \((D,p)=0\) gilt. Die Division der letzten Gleichung \NFolio{FR3}{365}durch die vorletzte ergibt den Satz: \emph{Die Klasseninvarianten\Sic{184} \(h(D)\) und \(h(D')\) der beiden stammverwandten Diskriminanten \(D\) und \(D'=p^{2}D\) sind durch die Gleichung} \Go{or-eq-940-1}{(1)} \emph{verbunden, wo \(\lambda\) im allgemeinen gleich 1 ist und nur für \(D=-3\) und \(D=-4\) die Werte \(\frac{1}{3}\) bzw. \(\frac{1}{2}\) hat.}

Wir setzen nun:
\[j_{\mathfrak{F}'}=j(\omega'),\quad a'\omega'^{2}+b'\omega'+c'=0,\quad D'=b'^{2}-4a'c',\tag{2}\]
wo \(\mathfrak{F}'\) irgend eine der \(h(D')\) Klassen der Diskriminante \(D'\) ist und \(\omega'\) den Nullpunkt der Form \((a',b',c')\) bedeutet, die wir der Klasse \(\mathfrak{F}'\) so entnehmen, daß \(a'\) nicht durch \(p\) teilbar ist. Die Transformationsgleichung für den Grad \(p\) schreiben wir der größeren Deutlichkeit halber mit den Argumenten \(v\) und \(u\):
\[\EqKey{or-eq-941-3}F_p(v,u)=0.\tag{3}\]
Für \(u=j(\omega')\) sind die \((p+1)\) Wurzeln \(v\) dieser Gleichung durch:
\[\EqKey{or-eq-941-4}v=j(p\omega'),\quad j\left(\frac{\omega'+l}{p}\right),\quad l=0,1,2,\cdots,p-1\tag{4}\]
gegeben. Die Argumente dieser Invarianten sind die Nullpunkte der \((p+1)\) quadratischen Formen:
\[\EqKey{or-eq-941-5}(a',pb',p^{2}c'),\quad (p^{2}a',p(b'-2a'l),a'l^{2}-b'l+c'),\quad l=0,1,\cdots,p-1.\tag{5}\]
Unter diesen Formen, die alle die Diskriminante \(p^{2}D'=p^{4}D\) haben, ist die erste stets ursprünglich, da \((a',b',c')\) ursprünglich ist und \(a'\) nicht durch \(p\) teilbar ist. Eine der übrigen \(p\) Formen \Go{or-eq-941-5}{(5)} ist, wie man leicht feststellt, entweder gleichfalls ursprünglich, oder sie hat den Teiler \(p\) oder \(p^{2}\). Wir fragen insbesondere, wann der Teiler \(p^{2}\) vorliegt und also nach Fortheben desselben eine ursprüngliche Form der Diskriminante \(D\) gewonnen wird.

Ist erstlich \(p\) ungerade, so hat man eine und nur eine Form \Go{or-eq-941-5}{(5)} des Teilers \(p^{2}\), nämlich die für:
\[l\equiv b'(2a')^{-1} \pmod{p}.\tag{6}\]
Die beiden ersten Koeffizienten sind dann durch \(p^{2}\) teilbar, der dritte aber auch wegen der Diskriminante \(p^{4}D\) und des durch \(p\) nicht teilbaren Produktes \(4a'\). Ist \(p=2\), so sind \(D'=4D\) und damit \(b'\) gerade, so daß die beiden ersten Koeffizienten der zweiten Form \Go{or-eq-941-5}{(5)} stets durch 4 teilbar sind. Berechnet man für \(p=2\) die Diskriminante \(p^{4}D=16D\) der Form und teilt durch 16, so folgt:
\[\left(\frac{b'}{2}-a'l\right)^{2}-a'(a'l^{2}-b'l+c')=D.\]
Der dritte Koeffizient wird demnach stets und nur dann auch noch durch 4 teilbar sein, wenn:
\[\frac{b'}{2}-a'l\equiv D,\quad l\equiv\frac{b'}{2}-D \pmod{2}\tag{7}\]
zutrifft\Fn{Man beachte, daß \(D\equiv 0\) oder \(\equiv 1 \pmod{4}\) ist.}. \emph{Unter den \((p+1)\) Wurzeln} \Go{or-eq-941-4}{(4)} \emph{der für \(u=j(\omega')\) gebildeten Gleichung} \Go{or-eq-941-3}{(3)} \emph{kommt, dem eindeutig bestimmten Werte \(l\) entsprechend, eine} \NFolio{FR3}{366}\emph{und nur eine Klasseninvariante \(j_{\mathfrak{F}}\) der Diskriminante \(D\) vor, die sich demnach als einzige gemeinsame Wurzel der beiden Gleichungen:}
\[\EqKey{or-eq-942-8}F_p(v,j_{\mathfrak{F}'})=0,\quad H_D(v)=0\tag{8}\]
\emph{als rationale Funktion mit rationalen Koeffizienten in \(j_{\mathfrak{F}'}\) berechnen läßt.}

Wir gelangen auf diese Weise aber auch zu jeder Klasseninvariante \(j_{\mathfrak{F}}\) der Diskriminante \(D\). In \(\mathfrak{F}\) wähle man nämlich eine repräsentierende Form \((a,b,c)\) mit einem nicht durch \(p\) teilbaren \(a\). Die Form:
\[(a',b',c')=(a,pb,p^{2}c)\]
ist dann ursprünglich und hat die Diskriminante \(D'=p^{2}D\). Die Anwendung der voraufgehenden Betrachtung auf diese Form \((a',b',c')\) und ihre Invariante \(j_{\mathfrak{F}'}\) führt uns zur Form \((a,b,c)\) und damit zu \(j_{\mathfrak{F}}\) zurück. \emph{Zu jeder Invariante \(j_{\mathfrak{F}'}\) von \(D'\) gibt es eine eindeutig bestimmte Invariante \(j_{\mathfrak{F}}\) von \(D\), die in \(j_{\mathfrak{F}'}\) rational mit rationalen Koeffizienten darstellbar ist, und umgekehrt gibt es zu jeder Invariante \(j_{\mathfrak{F}}\) mindestens eine Invariante \(j_{\mathfrak{F}'}\), durch die \(j_{\mathfrak{F}}\) in fraglicher Gestalt darstellbar ist.}

Wir haben weiter festzustellen, welches die Anzahl der Klasseninvarianten \(j_{\mathfrak{F}'}\) der Diskriminante \(D'\) ist, denen in vorstehender Art eine vorgeschriebene Klasseninvariante \(j_{\mathfrak{F}}\) von \(D\) entspricht. Es handelt sich also um die Feststellung der gemeinsamen Wurzeln \(u\) der Gleichungen:
\[\EqKey{or-eq-944-9}F_p(j_{\mathfrak{F}},u)=0,\quad H_{D'}(u)=0\tag{9}\]
und insbesondere der Anzahl dieser Wurzeln. Wir repräsentieren \(\mathfrak{F}\) durch die eben schon benutzte Form \((a,b,c)\) mit dem Nullpunkte \(\omega\) und einem durch \(p\) nicht teilbaren \(a\). Dann sind die \((p+1)\) Wurzeln der ersten Gleichung \Go{or-eq-944-9}{(9)}:
\[j(p\omega),\quad j\left(\frac{\omega+l}{p}\right),\quad l=0,1,2,\cdots,p-1.\tag{10}\]
Die Argumente dieser Invarianten sind die Nullpunkte der \((p+1)\) quadratischen Formen:
\[\EqKey{or-eq-944-11}(a,pb,p^{2}c),\quad (p^{2}a,p(b-2al),al^{2}-bl+c),\quad l=0,1,2,\cdots,p-1,\tag{11}\]
die durchweg die Diskriminante \(D'=p^{2}D\) haben. Es handelt sich jetzt um die Frage, wie viele von diesen Formen ursprünglich und inäquivalent sind. Die erste Form ist sicher ursprüglich\Sic{185}, da \((a,b,c)\) ursprünglich ist und \(a\) nicht den Teiler \(p\) hat. Aus demselben Grunde kann die zweite Form \Go{or-eq-944-11}{(11)} nur \(p\) oder \(p^{2}\) als Teiler haben. Sie wird demnach stets und nur dann eine abgeleitete Form sein, wenn \(l\) die Kongruenz befriedigt:
\[\EqKey{or-eq-944-12}al^{2}-bl+c\equiv 0 \pmod{p}.\tag{12}\]

Diese Kongruenz \Go{or-eq-944-12}{(12)} kann man nun zunächst im Falle eines ungeraden \(p\) in die gleichwertige Gestalt setzen:
\[(2al-b)^{2}\equiv D \pmod{p}.\]
Sie hat also, wenn \(p\) in \(D\) aufgeht, eine einzige Lösung \(l\). Ist dies nicht der Fall, so hat sie überhaupt keine Lösung oder zwei Lösungen \(l\), je nachdem \(D\) quadratischer Nichtrest oder Rest von \(p\) ist. Unter Zusammenfassung aller drei Fälle finden wir somit \((1+(D,p))\) Lösungen \(l\). \NFolio{FR3}{367}Für \(p=2\) müssen wir bei Abzählung der inkongruenten Lösungen \(l\) der Kongruenz \Go{or-eq-944-12}{(12)} drei Fälle unterscheiden. Ist erstlich \(D\equiv 0 \pmod{4}\), also \(b\) gerade, so hat man nur eine Lösung \(l\equiv c \pmod{2}\). Ist \(D\equiv 1 \pmod{8}\), also \(b\equiv 1\), \(c\equiv 0 \pmod{2}\), so lautet die Kongruenz \Go{or-eq-944-12}{(12)} genauer:
\[l^{2}-l=l(l-1)\equiv 0 \pmod{2}\]
und hat zwei inkongruente Lösungen \(l\equiv 0\) und \(l\equiv 1\). Ist \(D\equiv 5 \pmod{8}\), also \(b\equiv 1\), \(c\equiv 1 \pmod{2}\), so nimmt \Go{or-eq-944-12}{(12)} die Gestalt an:
\[l^{2}-l+1\equiv 0 \pmod{2},\]
und also liegt keine Lösung vor. Unter Zusammenfassung finden wir also wieder \((1+(D,2))\) Lösungen. \emph{Es sind demnach unter den Formen} \Go{or-eq-944-11}{(11)} \emph{in allen Fällen \((1+(D,p))\) abgeleitete, mithin \((p-(D,p))\) ursprüngliche Formen enthalten.}

Jetzt ist weiter zu untersuchen, ob unter diesen \((p-(D,p))\) ursprünglichen Formen \Go{or-eq-944-11}{(11)} der Diskriminante \(D\Sic{186}\) äquivalente auftreten oder nicht. Wir prüfen zunächst, ob die erste Form \Go{or-eq-944-11}{(11)} mit der zu \(l\) gehörenden Form des zweiten Typus \Go{or-eq-944-11}{(11)} äquivalent sein kann. Dann muß [unter \(\omega\) wie bisher den Nullpunkt von \((a,b,c)\) verstanden] \(\frac{\omega+l}{p}\) bezüglich der Modulgruppe \(\mathfrak{G}\) mit \(p\omega\) äquivalent sein:
\[\frac{\omega+l}{p}=\frac{\alpha p\omega+\beta}{\gamma p\omega+\delta},\quad \gamma p\omega^{2}+(\delta+pl\gamma-p^{2}\alpha)\omega+(\delta l-\beta p)=0,\]
wo offenbar \(\gamma\neq 0\Sic{187}\) nicht gleich 0 sein darf, also \(\gamma>0\) angenommen werden kann. Die positive Form:
\[(\gamma p,\delta+pl\gamma-p^{2}\alpha,\delta l-\beta p)\]
muß demnach aus \((a,b,c)\) abgeleitet sein, so daß ihr Teiler (da \(a\) nicht durch \(p\) teilbar ist) den Faktor \(p\) hat. Also muß \(\delta\) den Teiler \(p\) haben. Schreibt man demnach \(\delta=p\delta_0\), so gilt der Ansatz:
\[\gamma=ya,\quad \delta_0+l\gamma-p\alpha=yb,\quad \delta_0l-\beta=yc\]
mit einer positiven ganzen Zahl \(y\). Erklären wir eine zweite ganze Zahl \(x\) durch:
\[\delta_0-l\gamma+p\alpha=x,\]
so ergibt sich:
\[x+yb=2\delta_0,\quad -x+yb=2(l\gamma-p\alpha),\]
so daß wir aus \(\alpha\delta_0p-\beta\gamma=1\) die Folgerung ziehen:
\[x^{2}-Dy^{2}=4.\]
Es bleiben, da \(y>0\) ist, nur noch die beiden Möglichkeiten \(D=-3\) und \(D=-4\). Für \(D=-3\) setze man \((a,\penalty300 b,\penalty300 c)=(1,\penalty300 1,\penalty300 1)\) und gelangt leicht zu den beiden Lösungen:
\[\begin{array}{lllllll} x=1, & y=1, & \gamma=1, & \delta=p, & l=0, & \alpha=0, & \beta=-1, \\ x=-1, & y=1, & \gamma=1, & \delta=0, & l=1, & \alpha=0, & \beta=-1. \end{array}\] \NFolio{FR3}{368}In der Tat bestehen auch für den Nullpunkt \(\frac{-1+i\sqrt{3}}{2}\) der Form \((1,1,1)\) die beiden Gleichungen:
\[\frac{\omega}{p}=\frac{-1}{p\omega+p},\quad \frac{\omega+1}{p}=\frac{-1}{p\omega}.\]
Für \(D=-4\) setzen wir \((a,\penalty300 b,\penalty300 c)=(1,\penalty300 0,\penalty300 1)\) und finden nur die eine Lösung:
\[x=0,\quad y=1,\quad \gamma=1,\quad \delta=0,\quad l=0,\quad \alpha=0,\quad \beta=-1.\]
Für den Nullpunkt \(\omega=i\) der Form \((1,0,1)\) gilt auch wirklich:
\[\frac{\omega}{p}=\frac{-1}{p\omega}.\]
\emph{Die erste Form} \Go{or-eq-944-11}{(11)} \emph{ist für \(D=-3\) mit zwei weiteren Formen} \Go{or-eq-944-11}{(11)} \emph{äquivalent, für \(D=-4\) mit einer solchen, aber für \(D<-4\) mit keiner.}

Letzten Endes haben wir die Äquivalenz zweier zu verschiedenen \(l\), \(l'\) gehörenden Formen des zweiten Typus \Go{or-eq-944-11}{(11)} zu prüfen. Man hat anzuknüpfen an den Ansatz:
\[\frac{\omega+l}{p}=\frac{\alpha(\omega+l')+p\beta}{\gamma(\omega+l')+p\delta}\]
und gewinnt für den Nullpunkt \(\omega\) der Form \((a,b,c)\) als zweite Gleichung:
\[\gamma\omega^{2}+(\gamma(l+l')+p(\delta-\alpha))\omega+(\gamma ll'+p(l\delta-l'\alpha)-p^{2}\beta)=0.\]
Da \(\gamma>0\) genommen werden darf, so folgen die Gleichungen:
\[\EqKey{or-eq-947-13}\left\{\begin{gathered} \gamma=ya,\quad \gamma(l+l')+p(\delta-\alpha)=yb, \\ \gamma ll'+p(l\delta-l'\alpha)-p^{2}\beta=yc \end{gathered}\right.\tag{13}\]
mit positivem ganzzahligen \(y\). Erklärt man die ganze Zahl \(x\) durch:
\[\gamma(l'-l)+p(\delta+\alpha)=x,\]
so gilt weiter:
\[x+by=2(\gamma l'+p\delta),\quad -x+by=2(\gamma l-p\alpha),\]
und man findet durch Multiplikation dieser Gleichungen mit Benutzung der voraufgehenden:
\[\EqKey{or-eq-947-14}x^{2}-Dy^{2}=4p^{2}.\tag{14}\]
Aus \Go{or-eq-947-13}{(13)} folgen die Kongruenzen:
\[\EqKey{or-eq-947-15}ay\equiv\gamma,\quad by\equiv\gamma(l+l'),\quad cy\equiv\gamma ll' \pmod{p}\tag{15}\]
und aus ihnen weiter für \(D\) die Kongruenz:
\[Dy^{2}\equiv\gamma^{2}((l+l')^{2}-4ll')\equiv\gamma^{2}(l-l')^{2} \pmod{p}.\]
Ist \(\gamma\not\equiv 0 \pmod{p}\), so sind weder \(D\) noch \(y\) durch \(p\) teilbar, da ja auch \(l'\not\equiv l \pmod{p}\) gilt. Dann aber folgt aus \Go{or-eq-947-15}{(15)}:
\[a(l+l')\equiv b,\quad all'\equiv c \pmod{p},\]
so daß wir in den allein zulässigen \(l\), \(l'\) die Lösungen der Kongruenz \Go{or-eq-944-12}{(12)} haben. Diese aber liefern abgeleitete Formen \Go{or-eq-944-11}{(11)}, und solche kommen hier für uns gar nicht in Betracht. Also muß notwendig \(\gamma\equiv 0 \pmod{p}\) \NFolio{FR3}{369}gelten, woraus wegen \Go{or-eq-947-15}{(15)} und \Go{or-eq-947-14}{(14)} auch \(y\equiv 0\), \(x\equiv 0 \pmod{p}\) sich ergibt. Schreiben wir \(x=px_0\), \(y=py_0\), so folgt aus \Go{or-eq-947-14}{(14)}:
\[x_0^{2}-Dy_0^{2}=4,\]
so daß wir wegen \(y_0>0\) wieder auf \(D=-3\) und \(D=-4\) beschränkt werden. Wir benutzen für \(D=-3\) wieder die Form \((a,\penalty300 b,\penalty300 c)=(1,\penalty300 1,\penalty300 1)\) und haben nach Ausschluß der beiden schon erledigten Werte \(l=0\) und \(l=1\) jetzt zunächst \(l\) unter den Werten 2, 3, \(\cdots\), \(p-1\) zu wählen, wobei jedoch wieder die etwaigen Lösungen der aus \Go{or-eq-944-12}{(12)} folgenden Kongruenz:
\[\EqKey{or-eq-947-16}l^{2}-l+1\equiv 0 \pmod{p}\tag{16}\]
auszuschließen sind. Dann ergeben sich zwei Lösungen, die wir durch die Bezeichnungen \(l'\) und \(l''\) unterscheiden:
\[\begin{array}{llllll} x_0=1, & y_0=1, & \gamma=p, & \alpha=l, & l'\equiv 1-l^{-1} \pmod{p}, & \delta=1-l', \\ x_0=-1, & y_0=1, & \gamma=p, & \alpha=l-1, & l''\equiv(1-l)^{-1} \pmod{p}, & \delta=-l'\Sic{188}, \end{array}\]
wobei sich \(\beta\) beide Male ganzzahlig berechnet Auch die Zahlen \(l'\) und \(l''\) sind weder mit 0 noch mit \(1 \pmod{p}\) kongruent, und keine zwei unter den drei Zahlen \(l\), \(l'\), \(l''\) sind kongruent, da \(l\) nicht Lösung der Kongruenz \Go{or-eq-947-16}{(16)} ist. Endlich benutzen wir im Falle \(D=-4\) wieder die Form \((a,\penalty300 b,\penalty300 c)=(1,\penalty300 0,\penalty300 1)\) und finden als einzige Lösung:
\[\begin{gathered} x_0=0,\quad y_0=1,\quad \gamma=p,\quad \alpha=l,\quad l'\equiv-l^{-1},\quad \delta=-l', \\ \beta p=-ll'-1\equiv 0 \pmod{p}, \end{gathered}\]
die man leicht wieder im einzelnen interpretiert. Hiernach gilt allgemein der Satz: \emph{Die ursprünglichen Formen} \Go{or-eq-944-11}{(11)}, \emph{deren Anzahl bereits zu \((p-(D,p))\) festgestellt wurde, sind füx\Sic{189} \(D=-3\) zu je dreien, für \(D=-4\) zu je zweien äquivalent, während sie für \(D<-4\) durchweg inäquivalent sind.}

Wir sind damit zu der Bedeutung des Faktors \(\lambda\) in der Gleichung \Go{or-eq-940-1}{(1)} zurückgeführt und können jetzt die Entwicklung am Anfang des vorliegenden Paragraphen durch folgenden Satz ergänzen: \emph{Die \(h(D')\) Klasseninvarianten \(j_{\mathfrak{F}'}\) der Diskriminante \(D'\) ordnen sich in \(h(D)\) Systeme zu je \(\lambda(p-(D,p))\) Invarianten zusammen, die den \(h(D)\) Invarianten \(j_{\mathfrak{F}}\) der Diskriminante \(D\) in der Art eindeutig entsprechen, daß das einzelne \(j_{\mathfrak{F}}\) rational mit rationalen Koeffizienten in jeder der \(\lambda(p-(D,p))\) Invarianten \(j_{\mathfrak{F}'}\) des entsprechenden Systems darstellbar ist.}

Ist insbesondere \(D\) ungerade und \(p=2\), so lautet die Gleichung \Go{or-eq-940-1}{(1)}:
\[h(4D)=\lambda\left(2-(-1)^{\frac{D^{2}-1}{8}}\right)h(D).\]
Für \(D=-3\) und in allen Fällen \(D\equiv 1 \pmod{8}\) hat man also \(h(4D)=h(D)\), während für \(D\equiv 5 \pmod{8}\), abgesehen vom Falle \(D=-3\), die Gleichung \(h(4D)=3h(D)\) gilt. Nach dem vorstehenden Satze ist die einzelne Invariante \(j_{\mathfrak{F}}\) in der zugeordneten Invariante \(j_{\mathfrak{F}'}\) bzw. in jeder der drei zugeordneten Klasseninvarianten \(j_{\mathfrak{F}'}\) rational mit rationalen Koeffizienten darstellbar. Lassen wir den Fall \NFolio{FR3}{370}\(D=-3\), wo in einfachster Weise \(h(-3)=h(-12)=1\) gilt, bei Seite, so folgt aus den Graden der Klassenkörper der Satz: \emph{Bei ungeradem \(D<-3\) ist der Klassenkörper \(\mathfrak{K}_{4D}\) der Diskriminante \(4D\) gleich dem Körper \(\mathfrak{K}_D\) der Diskriminante \(D\), falls \(D\equiv 1 \pmod{8}\) gilt; ist aber \(D\equiv 5 \pmod{8}\), so ist \(\mathfrak{K}_D\) ein echter Teiler des Klassenkörpers \(\mathfrak{K}_{4D}\) der Diskriminante \(4D\).}

Nach \Go{or-f-FR3-289}{S. 289} ff. ist die Anzahl der Geschlechter bei der Diskriminante \(4D\), da \(D\) ungerade und \(4D\equiv 4 \pmod{16}\) gilt, genau so groß wie bei der Diskriminante \(D\). Repräsentieren wir die einzelne Klasse der Diskriminante \(D\) wie oben durch \((a,b,c)\), so sind im Falle \(D\equiv 5 \pmod{8}\) die drei zugeordneten Klassen der Diskriminante \(4D\) nach \Go{or-eq-944-11}{(11)} durch die drei Formen:
\[(a,2b,4c),\quad (4a,2b,c),\quad (4a,-4a+2b,a-b+c)\]
repräsentierbar. Nach \Go{or-f-FR3-287}{S. 287} ff. sind die Totalcharaktere dieser drei Formen gleich und gleich dem Totalcharakter von \((a,b,c)\). Die \(2^{\lambda-1}\) Geschlechter\Fn{Es bedarf kaum des Hinweises, daß \(\lambda\) hier in anderer Bedeutung als in \Go{or-eq-940-1}{(1)} gebraucht ist.} bei \(D'=4D\) sind den \(2^{\lambda-1}\) Geschlechtern bei \(D\) eindeutig zugeordnet, wobei die zu \(\mathfrak{F}\) gehörenden drei Klassen \(\mathfrak{F}'\) dem Geschlecht angehören, das demjenigen von \(\mathfrak{F}\) entspricht. Die Anzahl der Klassen im einzelnen Geschlecht bei \(4\mathrm{D}\) ist natürlich das Dreifache der Anzahl der Klassen im einzelnen Geschlecht bei \(D\).

Während im Falle \(D\equiv 1 \pmod{8}\) jede der Klassengleichungen \(H_D(j)=0\) und \(H_{4D}(j)=0\) eine „Totalresolvente“ (vgl. \GoV{I}{or-f-FR1-382}{I, 382}) der anderen ist und also in algebraischer Hinsicht jede dieser Gleichungen durch die andere, z. B. \(H_D(j)=0\) durch \(H_{4D}(j)=0\), ersetzbar ist, hat man für \(D\equiv 5 \pmod{8}\) in \(H_D(j)=0\) nur erst eine „Partialresolvente“ von \(H_{4D}(j)=0\). \emph{Aber auch im Falle \(D\equiv 5 \pmod{8}\) ergibt sich aus der Zerfällbarkeit der Gleichung \(H_{4D}(j)=0\) in \(2^{\lambda-1}\) Gleichungen nach Adjunktion der nötigen Quadratwurzeln die Zerfällbarkeit von \(H_D(j)=0\) in ebensoviele Gleichungen nach diesen Adjunktionen.} Für die eine gemeinsame Wurzel \(j_{\mathfrak{F}}\) der Gleichungen \Go{or-eq-942-8}{(8)} folgt nämlich die oft genannte Darstellung:
\[j_{\mathfrak{F}}=R(j_{\mathfrak{F}'}).\tag{17}\]
Durchläuft hier \(j_{\mathfrak{F}'}\) die gesamten Invarianten eines einzelnen Geschlechts, so durchläuft \(j_{\mathfrak{F}}\) die Invarianten des zugeordneten Geschlechts (wobei das einzelne \(j_{\mathfrak{F}}\) immer von drei \(j_{\mathfrak{F}'}\) geliefert wird). Die symmetrischen Funktionen dieser \(j_{\mathfrak{F}}\) gehören dann eben auch dem Körper an, in dem die Koeffizienten der zum Geschlecht der \(j_{\mathfrak{F}'}\) gehörenden Teilgleichung enthalten sind. Zufolge dieser Sachlage dürfen wir uns bei der näheren Untersuchung der Zerfällung der Klassengleichung entsprechend den Geschlechtern auf \emph{gerade} Diskriminanten beschränken. Die zu adjungierenden Quadratwurzeln sind im Falle eines ungeraden \(D\) immer genau dieselben wie im Falle \(4D\).

\NFolio{FR3}{371}\Head{\SecKey{2.4-s13}\HeadMark{2.4-h952}{§ 13. Zerfällung der Klassengleichung entsprechend den Geschlechtern}§ 13. Zerfällung der Klassengleichung entsprechend den Geschlechtern.}
Die bereits am Ende des vorletzten Paragraphen festgestellte Zerfällbarkeit der Klassengleichung entsprechend den Geschlechtern hat \Sp{Weber} am Ende seiner großen Arbeit von 1884 „Zur Theorie der elliptischen Funktionen“\Fn{Acta mathem., Bd. 6, S. 329 ff.} näher durchgeführt. Die folgende Darstellung schließt sich im Gedankengang \Sp{Weber} an; durch Gebrauch von Modul\emph{formen} mögen einige Vereinfachungen erzielt sein.

In der Transformationstheorie der elliptischen Funktionen gelangt man zu den einfachsten sogenannten „Multiplikatorgleichungen“, wenn man nicht (wie oben in \Go{or-2.4-s8}{§ 8}, \Go{or-f-FR3-339}{S. 339} ff.) die Modulform \(\Delta(\omega_1,\omega_2)\), sondern gewisse ihrer Wurzeln, nämlich:
\[\sqrt[8]{\Delta(\omega_1,\omega_2)},\quad \sqrt[12]{\Delta(\omega_1,\omega_2)},\quad \sqrt[24]{\Delta(\omega_1,\omega_2)}\]
der Transformation \(s^{\text{ten}}\) Grades unterwirft. Es beruht dies, um bei der für uns allein weiterhin in Betracht kommenden achten Wurzel aus \(\Delta\) stehen zu bleiben, auf der Beziehung dieser Wurzel zu den sogenannten „Teilwerten“ \(\wp_{\lambda\mu}'\) der \Sp{Weierstraß}schen \(\wp'\)-Funktion\Fn{Man hat in: \[\wp_{\lambda\mu}'=\wp'\left(\frac{\lambda\omega_1+\mu\omega_2}{s}\middle|\omega_1,\omega_2\right)\] für alle Restpaare \(\lambda\), \(\mu\mon{s}\) wichtige ganze Modulformen \(s^{\text{ter}}\) Stufe, über deren Theorie man in „E. F.“ II, 244 das Nähere entwickelt findet.}. Für jeden \emph{ungeraden} Transformationsgrad \(s\) findet man in „E. F.“ II, 299 die folgende Gleichung bewiesen:
\[\prod_{\mu=1}^{\frac{s-1}{2}}\wp_{0\mu}'\cdot\sqrt[8]{\frac{\Delta\left(\omega_1,\frac{\omega_2}{s}\right)}{\Delta(\omega_1,\omega_2)^{s}}}=(-1)^{\frac{s-1}{2}}.\]
Somit ist die links stehende achte Wurzel eine eindeutige Modulform \(s^{\text{ter}}\) Stufe (wie das \(\wp'\)-Produkt), deren Verhalten gegenüber der Gruppe \(\mathfrak{G}\) aus dem ohne besondere Mühe festzustellenden Verhalten des \(\wp'\)-Produktes unmittelbar folgt. Die Rechnung ist in „E. F.“ II, 301 ff. durchgeführt und zeigt, daß die fragliche achte Wurzel bei Ausübung einer die Kongruenz \(\gamma\equiv 0 \pmod{s}\) befriedigenden Substitution der homogenen Gruppe \(\mathfrak{G}\) in sich selbst, multipliziert mit dem \Sp{Legendre-Jacobi}schen Zeichen \(\left(\frac{\delta}{s}\right)\) übergeht. Ist \(s\) eine \emph{ungerade Quadratzahl}, so ist \(\left(\frac{\delta}{s}\right)=1\), und man hat \(s\equiv 1 \pmod{8}\). Mit der fraglichen achten Wurzel bleibt somit\Fn{Man erinnere sich wegen des Nenners \(s\sqrt{s}\), daß \(\Delta\) homogen von der Dimension \(-12\) in \(\omega_1\), \(\omega_2\) ist}:
\[\EqKey{or-eq-954-1}\frac{\Delta(\omega_1,\omega_2)^{\frac{s-1}{8}}}{s\sqrt{s}}\sqrt[8]{\frac{\Delta\left(\omega_1,\frac{\omega_2}{s}\right)}{\Delta(\omega_1,\omega_2)^{s}}}=\sqrt[8]{\frac{\Delta(s\omega_1,\omega_2)}{\Delta(\omega_1,\omega_2)}}\tag{1}\] \NFolio{FR3}{372}als eine nur noch vom Quotienten \(\omega=\omega_1:\omega_2\) allein abhängende Funktion bei allen Substitutionen mit \(\gamma\equiv 0 \pmod{s}\) unverändert, so daß wir hier eine zur Transformationsgruppe \(\mathfrak{T}\) der \(s^{\text{ten}}\) Stufe gehörende Modulfunktion haben.

Die \(\psi(s)\) mit \Go{or-eq-954-1}{(1)} konjugierten Funktionen haben wir den Repräsentanten für eigentliche Transformation \(s^{\text{ten}}\) Grades entsprechend:
\[\sqrt{\frac{\Delta(a\omega_1+8b\omega_2,d\omega_2)}{\Delta(\omega_1,\omega_2)}}\Sic{190},\quad ad=s,\quad 0\leqq b<d\tag{2}\]
zu schreiben, \(a\), \(b\) und \(d\) in bekannter Bedeutung gebraucht\Fn{Da \(s\) ungerade ist, kann statt des früheren Koeffizienten \(b\) hier \(8b\) geschrieben werden. Man gelangt so zu einem „Repräsentantensystem \(8^{\text{ter}}\) Stufe“, das bei der Transformation einer Modulfunktion \(8^{\text{ter}}\) Stufe zu verwenden ist. Man vgl. hierzu „E. F.“ II, S. 529 ff.}. Diese \(\psi(s)\) konjugierten Modulfunktionen \(s^{\text{ter}}\) Stufe sind im Innern der Halbebene überall endlich und von 0 verschieden, so daß sie die Lösungen einer Gleichung \(\psi(s)^{\text{ten}}\) Grades sind mit dem höchsten Koeffizienten 1, einem mit einer Konstanten identischen Absolutgliede und übrigens mit rationalen ganzen Funktionen von \(j(\omega)\) als Koeffizienten\Fn{Vgl. die Angaben über Multiplikatorgleichungen \Go{or-f-FR3-339}{S. 339} ff.; auch die im Texte betrachtete Gleichung wird als „Multiplikatorgleichung“ bezeichnet.}.

Die Funktion \Go{or-eq-954-1}{(1)} als eine solche des Transformationspolygons \(\mathbf{T}\) ist rational in den beiden Funktionen \(v=j(s\omega)\), \(u=j(\omega)\) darstellbar, die ihrerseits durch die irreduzibele Transformationsgleichung \(F_s(v,u)=0\) des \(\psi(s)^{\text{ten}}\) Grades verknüpft sind. Für diese rationale Darstellung sind die in \GoV{I}{or-f-FR1-362}{I, 362} und 365 benutzten Rechnungen zu verwenden. Ist \(F_s'(v,u)\) die nach \(v\) genommene Ableitung der linken Seite der Transformationsgleichung \(F_s(v,u)=0\), so gelangt man bei jeder \emph{ungeraden Quadratzahl \(s\)} für die ganze algebraische Funktion \Go{or-eq-954-1}{(1)} von \(j(\omega)\) zu einer Darstellung:
\[\EqKey{or-eq-956-3}\sqrt[8]{\frac{\Delta(s\omega_1,\omega_2)}{\Delta(\omega_1,\omega_2)}}=\frac{G(j(s\omega),j(\omega))}{F_s'(j(s\omega),j(\omega))},\tag{3}\]
wo der Zähler rechts vom Grade \((\psi(s)-1)\) in \(j(s\omega)\) ist mit Koeffizienten, die rationale ganze Funktionen von \(j(\omega)\) sind. Letztere sind wegen der Irreduzibilität der Transformationsgleichung eindeutig bestimmt. Die numerischen Koeffizienten im Zähler von \Go{or-eq-956-3}{(3)} rechts bestimmt man mittels der Reihen nach Potenzen von \(q^{2}\), wobei für die linke Seite die Reihe:
\[\sqrt[8]{\frac{\Delta(s\omega_1,\omega_2)}{\Delta(\omega_1,\omega_2)}}=q^{2\frac{s-1}{8}}(1+3q^{2}+9q^{4}+22q^{6}+\cdots)\]
mit ganzzahligen Koeffizienten gilt und der Nenner in \Go{or-eq-956-3}{(3)} rechts nach links hinaufzumultiplizieren ist. Nach den \Go{or-f-FR3-319}{S. 319} entwickelten Grundsätzen findet man, daß die numerischen Koeffizienten in \Go{or-eq-956-3}{(3)} rechts rational \NFolio{FR3}{373}sind. Übrigens ordnet sich die Gleichung \Go{or-eq-956-3}{(3)} als erste in das System der \(\psi(s)\) konjugierten Gleichungen ein:
\[\EqKey{or-eq-956-4}\sqrt[8]{\frac{\Delta(a\omega_1+8b\omega_2,d\omega_2)}{\Delta(\omega_1,\omega_2)}}=\frac{G\left[j\left(\frac{a\omega+8b}{d}\right),j(\omega)\right]}{F_s'\left[j\left(\frac{a\omega+8b}{d}\right),j(\omega)\right]}.\tag{4}\]

Während bisher \(j(\omega)\) beliebig variabel war, soll fortan für \(j(\omega)\) irgend eine Klasseninvariante \(j_{\mathfrak{F}}\) der Diskriminante \(D\) gesetzt werden. Wir schreiben zu diesem Zwecke:
\[j_{\mathfrak{F}}=j(\omega),\quad \omega=\frac{-B+i\sqrt{|D|}}{2A},\tag{5}\]
wo \(\omega\) der Nullpunkt der ursprünglichen positiven Form \((A,B,C)\) der Diskriminante \(D=B^{2}-4AC\) ist, die wir der Klasse \(\mathfrak{F}\) in der Art entnehmen können, daß \(A\) teilerfremd gegen \(2sD\) ist. Es wird alsdann die folgende Frage gestellt: \emph{Wie viele und welche unter den \(\psi(s)\) Zahlen:}
\[\EqKey{or-eq-957-6}j\left(\frac{a\omega+8b}{d}\right),\quad \omega=\frac{-B+i\sqrt{|D|}}{2A},\tag{6}\]
\emph{also unter den \(\psi(s)\) Wurzeln der Gleichung \(F_s(v,j_{\mathfrak{F}})=0\) sind gleich \(j_{\mathfrak{F}}\)?}

Die Zahl \Go{or-eq-957-6}{(6)} wird stets und nur dann gleich \(j(\omega)\) sein, wenn es eine Substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) in \(\mathfrak{G}\) gibt, die:
\[\frac{a\omega+8b}{d}=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\]
erfüllt. Da \(\gamma\) offenbar nicht gleich 0 sein darf\Fn{Man beachte, daß für \(a=d=\sqrt{s}\) die Auswahl \(b=0\) ausgeschlossen ist, da sie keine eigentliche Transformation \(s^{\text{ten}}\) Grades liefern würde.}, so wolle man \(\gamma>0\) wählen. Da die Gleichung:
\[a\gamma\omega^{2}+(a\delta+8b\gamma-d\alpha)\omega+(8b\delta-d\beta)=0\]
wieder den Nullpunkt \(\omega\) der positiven ursprünglichen Form \((A,B,C)\) liefern muß, so müssen die drei Gleichungen bestehen:
\[\EqKey{or-eq-958-7}a\gamma=Ay,\quad a\delta+8b\gamma-d\alpha=By,\quad 8b\delta-d\beta=Cy,\tag{7}\]
wo \(y\) eine positive ganze Zahl ist. Erklärt man eine zweite ganze Zahl \(x\) durch:
\[-a\delta+8b\gamma-d\alpha=x,\tag{8}\]
so findet man:
\[\EqKey{or-eq-958-9}8b\gamma-d\alpha=\frac{By+x}{2},\quad a\delta=\frac{By-x}{2}.\tag{9}\]
Aus \Go{or-eq-958-7}{(7)} und \Go{or-eq-958-9}{(9)} folgt:
\[4ACy^{2}=32ab\gamma\delta-4s\beta\gamma,\quad B^{2}y^{2}-x^{2}=32ab\gamma\delta-4s\alpha\delta\]
und weiter durch Subtraktion der zweiten Gleichung von der ersten mit Benutzung von \(\alpha\delta-\beta\gamma=1\):
\[\EqKey{or-eq-958-10}x^{2}-Dy^{2}=4s.\tag{10}\]

\NFolio{FR3}{374}Die ungerade in \(s\) aufgehende, mithin gegen \(A\) teilerfremde Zahl \(a\) geht zufolge der ersten Gleichung \Go{or-eq-958-7}{(7)} in \(y\) auf, also nach der zweiten Gleichung \Go{or-eq-958-9}{(9)} auch in \(x\). Zufolge \Go{or-eq-958-10}{(10)} ist \(s=ad\) somit durch \(a^{2}\), mithin \(d\) durch \(a\) teilbar. Nach der letzten Gleichung \Go{or-eq-958-7}{(7)} und der ersten Gleichung \Go{or-eq-958-9}{(9)} sind auch \(8b\delta\) und \(8b\gamma\) durch die ungerade Zahl \(a\) teilbar, also wegen teilerfremder \(\gamma\), \(\delta\) auch \(b\). Da wir nur mit eigentlichen Transformationen \(s^{\text{ten}}\) Grades zu arbeiten haben, so ist notwendig \(a=1\), \(d=s\), während \(b\) noch zu bestimmen ist.

Durch Eintragung der Werte \(a=1\), \(d=s\) in \Go{or-eq-958-7}{(7)} ff. berechnet man für die Substitutionskoeffizienten \(\alpha\), \(\beta\), \(\gamma\), \(\delta\):
\[\EqKey{or-eq-960-11}\left\{\begin{aligned} \alpha&=\frac{1}{s}\left(8bAy-\frac{By+x}{2}\right),\quad \delta=\frac{By-x}{2}, \\ \beta&=\frac{1}{s}\left(-Cy+8b\frac{By-x}{2}\right),\quad \gamma=Ay. \end{aligned}\right.\tag{11}\]
Aus den Gleichungen für \(\gamma\) und \(\delta\) folgt, daß \(x\) und \(y\) keinen ungeraden Teiler gemein haben dürfen, da ein solcher auch \(\gamma\) und \(\delta\) zugleich teilen würde. Auch dürfen \(x\) und \(y\) nicht zugleich durch 4 teilbar sein, weil sonst \(\gamma\) und \(\delta\) zugleich gerade wären. Der größte gemeinsame Teiler 2 aber darf bei \(x\) und \(y\) vorliegen. Es ist dann \(\gamma\) gerade, und man folgert aus \Go{or-eq-958-10}{(10)} wegen des ungeraden \(s\):
\[s=\left(\frac{x}{2}\right)^{2}-B^{2}\left(\frac{y}{2}\right)^{2}+4AC\left(\frac{y}{2}\right)^{2}\equiv\frac{x-By}{2}\equiv 1 \pmod{2},\]
so daß \(\delta\) ungerade ausfällt. Im übrigen beachte man, daß in allen Fällen aus \Go{or-eq-958-10}{(10)} die Kongruenz \(x\equiv By \pmod{2}\) folgt. Damit \(\alpha\) ganzzahlig wird, muß \(b\) der Kongruenz:
\[\EqKey{or-eq-960-12}8bAy\equiv\frac{By+x}{2} \pmod{s}\tag{12}\]
genügen. Da \(8Ay\) teilerfremd gegen \(s\) ist\Fn{Ein gemeinsamer Teiler von \(y\) mit der ungeraden Zahl \(s\) würde auch \(x\) teilen [vgl. \Go{or-eq-958-10}{(10)}].}, so hat man in bezug auf den Modul \(s=d\) eine und nur eine brauchbare Zahl \(b\). Durch Multiplikation der letzten Kongruenz mit \(\frac{1}{2}(By-x)\) folgt wegen \Go{or-eq-958-10}{(10)} und der Gleichung \(B^{2}-4AC=D\):
\[8bAy\frac{By-x}{2}\equiv ACy^{2} \pmod{s},\]
so daß, da \(Ay\) teilerfremd gegen \(s\) ist, endlich auch \(\beta\) ganzzahlig ausfällt. Durch die berechneten ganzen Zahlen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) wird dann wegen \Go{or-eq-958-10}{(10)} die Bedingung \(\alpha\delta-\beta\gamma=1\) befriedigt. Wir notieren den Satz: \emph{Jeder Lösung von} \Go{or-eq-958-10}{(10)} \emph{in ganzen Zahlen \(x\) und \(y>0\) entspricht eindeutig ein und nur ein Repräsentant, nämlich der mit \(a=1\), \(d=s\) und dem aus} \Go{or-eq-960-12}{(12)} \emph{zu berechnenden \(b\), für welchen die Zahl} \Go{or-eq-957-6}{(6)} \emph{gleich der Klasseninvariante \(j_{\mathfrak{F}}\) ist.}

\NFolio{FR3}{375}Man kann weiter beweisen, \emph{daß, wenn man die Fälle \(D=-3\) und \(D=-4\) als elementar ausschließt}\Fn{Beide Male ist ja \(h(D)=1\).}, \emph{zwei verschiedene Lösungen \(x\), \(y\) und \(x'\), \(y'\) bezeichneter Art der Gleichung} \Go{or-eq-958-10}{(10)} \emph{stets auch zwei verschiedene Repräsentanten liefern.} Mit \(b\) ist zunächst die Substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) bestimmt, da es keine zwei verschiedene Substitutionen gibt, für die:
\[\frac{\omega+8b}{s}=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}=\frac{\alpha'\omega+\beta'}{\gamma'\omega+\delta'}\]
zutrifft. Es müßte ja sonst \(\omega\) Fixpunkt einer von 1 verschiedenen Substitution der Modulgruppe \(\mathfrak{G}\) sein, also mit \(\frac{-1+i\sqrt{3}}{2}\) oder \(i\) äquivalent ausfallen, was auf \(D=-3\) bzw. \(D=-4\) führen würde. Mit \(\gamma\), \(\delta\) sind dann aber auch \(x\) und \(y\) aus \Go{or-eq-960-11}{(11)} eindeutig durch \(b\) bestimmt. So gelangt man zu dem Satze: \emph{Trägt man in die Transformationsgleichung \(F_s(v,u)=0\) für \(u\) eine beliebige Klasseninvariante \(j_{\mathfrak{F}}\) der Diskriminante \(D\) ein, so ist die Anzahl der mit \(j_{\mathfrak{F}}\) gleichen Lösungen der Gleichung genau so groß, wie die Anzahl der Lösungen der Gleichung} \Go{or-eq-958-10}{(10)} \emph{in ganzen Zahlen \(x\) und \(y>0\), die höchstens den Teiler 2 gemein haben.}

Die Anzahl dieser Lösungen nennen wir \(\nu\) und ordnen unter den Wurzeln \(v_1\), \(v_2\), \(\cdots\), \(v_{\psi}\) der Transformationsgleichung \(F_s(v,u)=0\) diejenigen \(\nu\), die für unser besonderes \(\omega\) mit \(u\) gleich werden, an erster Stelle an. Für dieses \(\omega\) sind dann also \(v_1\), \(v_2\), \(\cdots\), \(v_{\nu}\) einander gleich und gleich \(u=j_{\mathfrak{F}}\), während keine der weiteren \((\psi-\nu)\) Wurzeln \(v_{\nu+1}\), \(\cdots\), \(v_{\psi}\) mit \(u\) gleich ist. Da eine Verwechslung mit den Funktionen \(M\) in \Go{or-2.4-s8}{§ 8} (\Go{or-f-FR3-339}{S. 339} ff.) kaum zu befürchten ist, so verstehen wir unter \(M_1\), \(M_2\), \(\cdots\), \(M_{\psi}\) die den \(\psi(s)\) eigentlichen Transformationen \(s^{\text{ten}}\) Grades entsprechenden achten Wurzeln \Go{or-eq-956-4}{(4)}, wobei die Anordnung der \(M\) derjenigen der \(v_1\), \(v_2\), \(\cdots\), \(v_{\psi}\) entsprechen soll. Ist \(\nu=1\), so folgt aus \Go{or-eq-956-4}{(4)} für das besondere \(\omega\):
\[\EqKey{or-eq-962-13}M_1=\frac{G(v,u)}{F_s'(v,u)}\tag{13}\]
mit nicht verschwindendem Nenner, da \(v_1\) \emph{einfache} Wurzel der Transformationsgleichung ist. \emph{In diesem Falle findet sich also für \(M_1\) eine rationale Darstellung in \(v_1=u=j_{\mathfrak{F}}\) mit rationalen Zahlenkoeffizienten.}

Diese Darstellung gelingt aber nur im Falle \(\nu=1\), da für \(\nu>1\) der Nenner in \Go{or-eq-962-13}{(13)} verschwindet und also (weil alle \(M\) für unser besonderes \(\omega\) endlich und von 0 verschieden sind) dann auch der Zähler verschwinden muß. Jedoch läßt sich in diesem Falle beweisen, \emph{daß die symmetrischen Grundfunktionen der \(\nu\) ersten Werte \(M_1\), \(M_2\), \(\cdots\), \(M_{\nu}\) rational mit rationalen Zahlenkoeffizienten in \(u=j_{\mathfrak{F}}\) darstellbar sind.} Man hat zu diesem Zwecke folgende Überlegung anzustellen: Man bilde nach \GoV{I}{or-f-FR1-96}{I, 96} und 378 ff. eine rationale ganze ganzzahlige symmetrische Funktion:
\[\EqKey{or-eq-963-14}\zeta=\zeta(v_1,v_2,\cdots,v_{\nu})\tag{14}\] \NFolio{FR3}{376}der ersten \(\nu\) Wurzeln \(v_1\), \(v_2\), \(\cdots\), \(v_{\nu}\), die (für das besondere \(\omega\) gedacht) ihren Wert stets ändert, wenn man die gesamten \(v_1\), \(v_2\), \(\cdots\), \(v_{\psi}\) einer Permutation unterwirft, die die \(\nu\) ersten \(v\) \emph{nicht} unter sich umstellt. Diese Funktion bleibt bei allen \(\nu!(\psi-\nu)!\) Permutationen unverändert, die die \(v_1\), \(v_2\), \(\cdots\), \(v_{\nu}\), sowie die \(v_{\nu+1}\), \(\cdots\), \(v_{\psi}\) nur unter sich umstellen. In \(\zeta\) hat man eine „\(\tau\)-wertige Funktion“, wo:
\[\tau=\frac{\psi!}{\nu!(\psi-\nu)!}=\binom{\psi}{\nu}\]
ist, und die \(\tau\) Werte \(\zeta_1=\zeta\), \(\zeta_2\), \(\zeta_3\), \(\cdots\), \(\zeta_{\tau}\) sind die Wurzeln einer Gleichung \(\Psi(z,u)=0\) des Grades \(\tau\) in \(z\), deren Koeffizienten ganze ganzzahlige Funktionen von \(u\) sind. Dabei ist für die erste Wurzel \(\zeta\) sicher \(\Psi'(\zeta,u)\neq 0\), unter \(\Psi'\) die nach \(z\) genommene Ableitung von \(\Psi(z,u)\) verstanden. Wir bezeichnen jetzt mit \(S\) eine beliebige der symmetrischen Grundfunktionen der \(\nu\) ersten \(M_1\), \(M_2\), \(\cdots\), \(M_{\nu}\). Gegenüber allen \(\psi!\) Permutationen hat man dann gleichfalls \(\tau\) Werte \(S_1=S\), \(S_2\), \(S_3\), \(\cdots\), \(S_{\tau}\), die den \(\zeta_1\), \(\zeta_2\), \(\cdots\), \(\zeta_{\tau}\) eindeutig zugeordnet sind. In bekannter Weise (vgl. \GoV{I}{or-f-FR1-362}{I, 362}) setzen wir die Gleichung:
\[\Psi(z,u)\cdot\sum_{k=1}^{\tau}\frac{S_k}{z-\zeta_k}=X(z,u)\]
an, wo rechts eine ganze ganzzahlige Funktion von \(z\) und \(u\) steht. Daraus folgt für \(\lim z=\zeta\):
\[S=\frac{X(\zeta,u)}{\Psi'(\zeta,u)},\tag{15}\]
womit die Behauptung bewiesen ist; denn der Nenner verschwindet nicht, und \(\zeta\) ist zufolge \Go{or-eq-963-14}{(14)} selbst ganz und ganzzahlig in \(v_1=v_2=\cdots=v_{\nu}=u=j_{\mathfrak{F}}\).

Der damit bewiesene Satz gestattet, die beiden Fälle \(\nu=1\) und \(\nu>1\) zusammenzufassen. In beiden Fällen erkennen wir für unser besonderes \(\omega\) in \(M_1\), \(M_2\), \(\cdots\), \(M_{\nu}\) die Wurzeln einer Gleichung \(\nu^{\text{ten}}\) Grades:
\[\EqKey{or-eq-964-16}\Phi(M,u)=0,\tag{16}\]
die in \(u\) rational mit rationalen Zahlenkoeffizienten gebaut ist. Man kann durch Zusatz eines Faktors auch erreichen, daß \(\Phi\) in \(u\) ganz und ganzzahlig aufgebaut ist. Berücksichtigen wir ferner, daß \(u\) der Klassengleichung:
\[H_D(u)=0\tag{17}\]
genügt, so können wir \(\Phi(M,u)\) auch durch den größten gemeinsamen Teiler ersetzen, den diese Funktion von \(u\) mit \(H_D(u)\) besitzt. Wir verstehen unter \Go{or-eq-964-16}{(16)} fortan die so zu gewinnende Gleichung zwischen \(M\) und \(u\), die alsdann einen Bestandteil der Klassengleichung darstellt.

Es ist nun möglich, die Werte \(M\) direkt zu berechnen. Indem wir \(\sqrt{s}\) positiv nehmen und \(\sqrt{s\omega_2}=\sqrt{s}\sqrt{\omega_2}\) setzen, haben wir zunächst:
\[\EqKey{or-eq-965-18}\sqrt{s}M=\frac{\sqrt{s\omega_2}\sqrt[8]{\Delta(\omega_1+8b\omega_2,s\omega_2)}}{\sqrt{\omega_2}\sqrt[8]{\Delta(\omega_1,\omega_2)}},\tag{18}\] \NFolio{FR3}{377}wobei man beachte, daß \(\sqrt{s}\) rational ist. Dem in \Go{or-eq-957-6}{(6)} gegebenen Werte entsprechend schreiben wir:
\[\omega_1=-B+i\sqrt{|D|},\quad \omega_2=2A\tag{19}\]
mit positiv genommener Quadratwurzel. Dann gilt für die der einzelnen Lösung der Gleichung \Go{or-eq-958-10}{(10)} entsprechenden \(b\), \(\alpha\), \(\beta\), \(\gamma\), \(\delta\):
\[\frac{\omega_1+8b\omega_2}{s\omega_2}=\frac{\alpha\omega_1+\beta\omega_2}{\gamma\omega_1+\delta\omega_2},\]
woraus man unter Aufnahme eines Proportionalitätsfaktors \(\mu\) die beiden Gleichungen entnimmt:
\[\EqKey{or-eq-965-20}\omega_1+8b\omega_2=\mu(\alpha\omega_1+\beta\omega_2),\quad s\omega_2=\mu(\gamma\omega_1+\delta\omega_2).\tag{20}\]
Da \(\sqrt{\omega_2}\sqrt[8]{\Delta}\) eine eindeutige Modulform \((-1)^{\text{ter}}\) Dimension ist, so folgt aus \Go{or-eq-965-18}{(18)} und \Go{or-eq-965-20}{(20)}:
\[\EqKey{or-eq-965-21}\mu\sqrt{s}M=\frac{\sqrt{\gamma\omega_1+\delta\omega_2}\sqrt[8]{\Delta(\alpha\omega_1+\beta\omega_1,\gamma\omega_1+\delta\omega_2)}}{\sqrt{\omega_2}\sqrt[8]{\Delta(\omega_1,\omega_2)}}\Sic{191}.\tag{21}\]

Das Verhalten der eindeutigen Funktion \(\sqrt{\omega_2}\sqrt[8]{\Delta}\) gegenüber den Substitutionen der homogenen Modulgruppe ist seit langem bekannt. Es handelt sich dabei um die Bestimmung der bei der linearen Transformation der \(\vartheta_1\)-Funktion auftretenden achten Einheitswurzel, die unter Zuhilfenahme des \Sp{Legendre-Jacobi}schen Zeichens darstellbar ist\Fn{Man findet alle Einzelheiten dieser Theorie in „E. F.“ I, 483 ff. entwickelt.}. Besonders leicht drückt sich diese Einheitswurzel aus, wenn \(\beta\equiv\gamma\equiv 0 \pmod{2}\) gilt\Fn{Man vgl. die Formel in „E. F.“ I, 490 (unten) und berücksichtige, daß die hier im Texte vorliegende Zahl \(\gamma\) positiv ist, was für den Übergang vom Symbol \((\gamma,\delta)\) zum \Sp{Legendre-Jacobi}schen Zeichen \(\left(\frac{\gamma}{\delta}\right)\) von Bedeutung ist.}. Durch Vermittlung der Transformation \(\omega'=\frac{-1}{\omega}\) stellt man dann auch ohne besondere Mühe das Verhalten der \(\vartheta_1\)-Funktion bei einer Transformation mit \(\alpha\equiv\delta\equiv 0 \pmod{2}\) fest. Auf diese beiden Fälle aber kann man sich beschränken, wenn man nur die quadratische Form stets in geeigneter Weise aus ihrer Klasse \(\mathfrak{F}\) auswählt.

In letzterer Hinsicht beachte man, daß wir nach den Ausführungen von \Go{or-f-FR3-370}{S. 370} überhaupt nur noch gerade Diskriminanten \(D\) zuzulassen brauchen, da sich im Falle eines ungeraden \(D\) die für \(D'=4D\) aufzustellenden Sätze über die Zerfällung der Klassengleichung sofort auf den Fall \(D\) übertragen. Für \(D\equiv 0 \pmod{4}\) sind \(B\) und \(x\) gerade. Ist \(y\) gerade, so gilt zufolge \Go{or-eq-960-11}{(11)} die Kongruenz \(\beta\equiv\gamma\Sic{192} \pmod{2}\). Hat man aber mit einer Lösung der Gleichung \Go{or-eq-958-10}{(10)} mit ungeradem \(y\) zu tun, so wähle man die Form \((A,B,C)\) so, daß \(\frac{B}{2}\equiv\frac{x}{2} \pmod{2}\) gilt, woraus dann \NFolio{FR3}{378}\(\alpha\equiv\delta\equiv 0 \pmod{2}\) folgt\Fn{Von den beiden äquivalenten quadratischen Formen \((A,B,C)\) und \((A,2A+B,A+B+C)\) genügt stets eine der gestellten Forderung.}. Im ersten Falle \(y\equiv 0 \pmod{2}\) kommt für die Berechnung des Quotienten in \Go{or-eq-965-21}{(21)} rechts die genannte Formel für die Transformation der \(\vartheta_1\)-Funktion in „E. F.“ I, 490 (unten) unmittelbar zur Benutzung. Im Falle \(y\equiv 1 \pmod{2}\) hat man aus dieser Formel die entsprechende Formel für die lineare Transformation der \(\vartheta_1\)-Funktion durch Vermittlung der ersten Formel (4) in „E. F.“ I, 482 abzuleiten. Man findet in den beiden unterschiedenen Fällen für den in \Go{or-eq-965-21}{(21)} rechts stehenden Quotienten und also für \(\mu\sqrt{s}M\) die Werte:
\[\EqKey{or-eq-967-22}\left\{\begin{aligned} \mu\sqrt{s}M&=\left(\frac{\gamma}{\delta}\right)i^{-\frac{\delta-1}{2}}e^{\frac{\pi i}{4}(\alpha\beta-\gamma\delta)}\sqrt{\gamma\omega+\delta}, \\ \mu\sqrt{s}M&=-\left(\frac{\delta}{\gamma}\right)i^{\frac{\gamma+1}{2}}e^{-\frac{\pi i}{4}(\alpha\beta-\gamma\delta+1)}\sqrt{\gamma\omega+\delta}, \end{aligned}\right.\tag{22}\]
je nachdem \(y\equiv 0\) bzw. \(\equiv 1 \pmod{2}\) ist. Hierbei ist die rechts stehende Quadratwurzel so zu ziehen, daß sie einen \emph{positiven} reellen Bestandteil hat. Trägt man für \(\gamma\), \(\delta\) und \(\omega\) ihre Werte \Go{or-eq-960-11}{(11)} und \Go{or-eq-957-6}{(6)} ein, so folgt wegen \Go{or-eq-965-20}{(20)}:
\[\gamma\omega+\delta=\frac{-x+y\sqrt{D}}{2},\quad s=\mu(\gamma\omega+\delta)=\mu\frac{-x+y\sqrt{D}}{2}.\]
Aus \Go{or-eq-967-22}{(22)} ergibt sich damit durch Multiplikation mit \((\gamma\omega+\delta)\) in den beiden unterschiedenen Fällen \(y\equiv 0\) und \(y\equiv 1 \pmod{2}\) bzw.:
\[\EqKey{or-eq-967-23}\left\{\begin{aligned} s\sqrt{s}M&=\left(\frac{\gamma}{\delta}\right)i^{-\frac{\delta-1}{2}}e^{\frac{\pi i}{4}(\alpha\beta-\gamma\delta)}\frac{-x+y\sqrt{D}}{2}\sqrt{\frac{-x+y\sqrt{D}}{2}}, \\ s\sqrt{s}M&=-\left(\frac{\delta}{\gamma}\right)i^{\frac{\gamma+1}{2}}e^{-\frac{\pi i}{4}(\alpha\beta-\gamma\delta+1)}\frac{-x+y\sqrt{D}}{2}\sqrt{\frac{-x+y\sqrt{D}}{2}}, \end{aligned}\right.\tag{23}\]
wo entsprechend der Festsetzung über \(\sqrt{\gamma\omega+\delta}\) die als letzter Faktor auftretende Quadratwurzel so zu nehmen ist, daß sie \emph{positiven} reellen Bestandteil erhält.

Mit Rücksicht auf die weitere Entwicklung ist die Frage zu behandeln, ob unter den \(\nu\) Werten \(M\) zwei zu verschiedenen Lösungen \(x\), \(y\) und \(x'\), \(y'\) der Gleichung \Go{or-eq-958-10}{(10)} gehörende \(M\), \(M'\) bis auf eine multiplikative achte Einheitswurzel gleich sein können. Dann müßten die beiden Werte \((-x+y\sqrt{D})\) und \((-x'+y'\sqrt{D})\) bis auf einen Faktor \(\eta\), der eine \(12^{\text{te}}\) Einheitswurzel ist, einander gleich sein:
\[\EqKey{or-eq-968-24}-x'+y'\sqrt{D}=\eta(-x+y\sqrt{D}),\quad \eta^{12}=1.\tag{24}\]

Da alle \(y\) positiv sind und die Lösungen \(x\), \(y\) und \(x'\), \(y'\) verschieden sein sollen, so ist weder \(\eta=-1\) noch \(\eta=+1\) brauchbar. Da ferner \(\eta\) zufolge \Go{or-eq-968-24}{(24)} einem biquadratischen Zahlkörper nicht angehören kann, so ist man auf folgende sechs Möglichkeiten beschränkt:
\[\eta=\frac{-1\pm i\sqrt{3}}{2},\quad \eta=\frac{1\pm i\sqrt{3}}{2},\quad \eta=\pm i.\] \NFolio{FR3}{379}Da für diese \(\eta\) stets \(y'\neq\eta y\) gilt, so gehört \(\sqrt{D}\) dem Körper \((\mathfrak{R},\eta)\) an. Man hat demnach für die ersten vier \(\eta\) die Diskriminante \(D=-3n^{2}\) zu setzen, bei den beiden letzten \(\eta\) aber nur \(D=-4n^{2}\) zuzulassen, unter \(n\) eine ganze positive Zahl verstanden.

Im Falle \(D=-3n^{2}\) liefert der Ansatz \Go{or-eq-968-24}{(24)}:
\[\begin{aligned} -2x'&=x\mp 3ny,\quad 2ny'=\mp x-ny,\quad \left(\eta=\frac{-1\pm i\sqrt{3}}{2}\right), \\ -2x'&=-x\mp 3ny,\quad 2ny'=\mp x+ny,\quad \left(\eta=\frac{1\pm i\sqrt{3}}{2}\right). \end{aligned}\]
In beiden Fällen zieht man durch geeignete Verbindung beider Gleichungen die Folgerung:
\[\mp n(xy'-x'y)=2s.\]
Wäre nun \(D\) und also \(n\) gerade, so wären zufolge \Go{or-eq-958-10}{(10)} auch \(x\) und \(x'\) gerade, so daß die linke Seite der letzten Gleichung durch 4 teilbar wäre. Das widerspricht der rechten Seite, die das Doppelte einer ungeraden Zahl ist. Also ist \(D\) ungerade, so daß wir diesen Fall überhaupt nicht weiter zu verfolgen brauchen.

Es bleibt nur noch die Möglichkeit \(\eta=\pm i\), \(D=-4n^{2}\), wo der Ansatz \Go{or-eq-968-24}{(24)} zu:
\[x'=\pm 2ny,\quad 2ny'=\mp x\]
hinführt. Mit Hilfe von \Go{or-eq-958-10}{(10)} beweist man die Gleichung:
\[s=n^{2}(y^{2}+y'^{2})=\left(\frac{x}{2}\right)^{2}+\left(\frac{x'}{2}\right)^{2}\]
und zieht die Folgerungen:
\[n\equiv 1,\quad \frac{x'}{2}\not\equiv\frac{x}{2},\quad y'\not\equiv y,\quad \frac{x}{2}\equiv y',\quad \frac{x'}{2}\equiv y \pmod{2}.\]
Die beiden Lösungen \(x\), \(y\) und \(x'\), \(y'\) bedingen sich gegenseitig. Sie liefern \(M'^{8}=M^{8}\); dabei findet man aus den Gleichungen \Go{or-eq-967-23}{(23)}, daß auch noch die beiden vierten Potenzen \(M'^{4}\) und \(M^{4}\) gleich sind\Fn{Dies Ergebnis meiner Rechnung steht im Widerspruch zu den Angaben von \Sp{Weber}, dem Schöpfer der im Texte entwickelten Theorie. Hierbei ist zu bemerken, daß in der ersten Darstellung \Sp{Webers} (Acta mathem. Bd. 6, S. 408 ff.) ein Irrtum untergelaufen ist, den \Sp{Weber} späterhin selbst bemerkt hat. Aber auch in der letzten Darstellung \Sp{Webers} (vgl. seine Algebra, 2. Aufl., Bd. 3, S 511) liegt ein Versehen vor. Wenn ich die Bezeichnungen und Formeln des vorliegenden Textes benutze, so zieht \Sp{Weber} durch eine irrtümliche Benutzung der Gleichung \Go{or-eq-958-10}{(10)} die Folgerung, daß beide Zahlen \(y\) und \(y'\) gerade seien und benutzt zur Berechnung von \(M^{4}\) und \(M'^{4}\) nur die erste Gleichung \Go{or-eq-967-23}{(23)}. Dies ist nicht richtig; denn wegen des ungeraden \(s\) hat man \(y'\not\equiv y \pmod{2}\). Um das im Texte sogleich aufzustellende \Sp{Weber}sche Theorem weiterhin benutzen zu können, schließe ich demnach den Fall, daß \(n\) ein Teiler von \(\sqrt{s}\) ist und \(\frac{s}{n^{2}}\) als Summe zweier Quadrate dargestellt werden kann, von der weiteren Betrachtung aus.}. Sehen wir von diesem Falle ab, so haben niemals zwei unter den \(\nu\) Werten \(M\) gleiche \NFolio{FR3}{380}achte Potenz, also auch niemals gleiche vierte Potenz. Es folgt das von \Sp{Weber} aufgestellte Theorem: \emph{Ist \(D\) gerade und \(M\) durch} \Go{or-eq-967-23}{(23)} \emph{erklärt, so hat der Bestandteil der Klassengleichung:}
\[\Phi(M,u)=0\tag{25}\]
\emph{mit keiner der drei Gleichungen:}
\[\Phi(-M,u)=0,\quad \Phi(iM,u)=0,\quad \Phi(-iM,u)=0\tag{26}\]
\emph{eine Wurzel \(u\) gemeinsam. Hierbei ist jedoch der Fall, daß \(-D\) das Vierfache eines ungeraden Quadrates \(n^{2}\) ist und \(n\) in \(\sqrt{s}\) aufgeht, auszuschließen.}

Wir setzen nun die beliebig vorgelegte gerade Diskriminante \(D\) in die Gestalt:
\[D=-4lm,\tag{27}\]
wo \(m\) ein ungerader positiver Teiler von \(D\) sein soll. der selbst durch kein Quadrat einer Primzahl teilbar ist. Dann ist:
\[x=-2(4l-m),\quad y=4\]
eine Lösung der Gleichung \Go{or-eq-958-10}{(10)}, für die wir die vorstehenden Rechnungen spezialisieren wollen\Fn{Um die Tragweite des Ausnahmefalles zu prüfen, schreiben wir: \[D=-4n^{2},\quad n=p_1^{k_1}\cdot p_2^{k_2}\cdot p_3^{k_3}\cdots,\] unter \(p_1\), \(p_2\), \(p_3\), \(\cdots\) voneinander verschiedene ungerade Primzahlen verstanden. Da \(m\) durch kein Quadrat einer dieser Zahlen \(p\) teilbar sein soll, so ist \(l\) stets durch \(n\) teilbar. Der Ausnahmefall liegt also vor, falls auch \(m\) durch \(n\) teilbar ist. Es müssen demnach alle Exponenten \(k\) gleich 1 sein, und außerdem muß \(m=p_1\cdot p_2\cdot p_3\cdots\) gelten. Der Ansatz: \[D=-4p_1^{2}\cdot p_2^{2}\cdot p_3^{2}\cdots,\quad l=m=p_1\cdot p_2\cdot p_3\cdots\] ist also auszuschließen, während in allen übrigen Fällen die Ausführungen des Textes gültig sind.}. Aus \Go{or-eq-960-11}{(11)} ergibt sich:
\[\begin{gathered} \delta=\frac{By-x}{2}=2B+4l-m, \\ \delta m=-D+2Bm-m^{2}=4AC-(B-m)^{2}, \\ \gamma=4A. \end{gathered}\]
Weiter findet man:
\[\begin{gathered} \frac{-x+y\sqrt{D}}{2}=4l-m+4i\sqrt{lm}=(2\sqrt{l}+i\sqrt{m})^{2}, \\ \sqrt{\frac{-x+y\sqrt{D}}{2}}=2\sqrt{l}+i\sqrt{m} \end{gathered}\]
mit positiv zu nehmenden Wurzeln aus \(l\) und \(m\). Für das Symbol \(\left(\frac{\gamma}{\delta}\right)\) folgt zunächst:
\[\left(\frac{\gamma}{\delta}\right)=\left(\frac{4A}{\delta}\right)=\left(\frac{A}{\delta}\right).\] \NFolio{FR3}{381}Da \(A=\frac{1}{4}\gamma\) gegen \(\delta\), sowie gegen \(D\), mithin auch gegen \(m\) teilerfremd ist, während \(\delta m\equiv-(B-m)^{2}\) modulo \(A\) gilt, so folgt:
\[\left(\frac{\delta m}{A}\right)=\left(\frac{-(B-m)^{2}}{A}\right)=\left(\frac{-1}{A}\right).\]
Nun ist aber \((B-m)\) ungerade, so daß \(\delta m\equiv-1 \pmod{4}\) zutrifft. Zufolge des Reziprozitätsgesetzes ergibt sich also:
\[\left(\frac{\delta m}{A}\right)=\left(\frac{-1}{A}\right)\left(\frac{A}{\delta m}\right),\]
so daß wir die Folgerung ziehen:
\[\EqKey{or-eq-972-28}\left(\frac{A}{\delta m}\right)=1,\quad \left(\frac{A}{\delta}\right)=\left(\frac{A}{m}\right),\quad \left(\frac{\gamma}{\delta}\right)=\left(\frac{A}{m}\right).\tag{28}\]
Zur weiteren Berechnung der Einheitswurzel in \Go{or-eq-967-23}{(23)} rechts knüpfen wir an die Kongruenzen [vgl. \Go{or-eq-960-11}{(11)}]:
\[\beta\equiv 4C,\quad \gamma\equiv 4 \pmod{8},\quad \alpha\equiv\delta\equiv 1 \pmod{2},\]
aus denen sich sofort:
\[\EqKey{or-eq-972-29}e^{\frac{\pi i}{4}(\alpha\beta-\gamma\delta)}=(-1)^{C-1}\tag{29}\]
ergibt. Endlich hat man:
\[\frac{\delta-1}{2}=B+2l-\frac{m+1}{2}.\]
Da nun aus der Gleichung:
\[AC=\left(\frac{B}{2}\right)^{2}+lm\]
die Kongruenzen:
\[C\equiv\frac{B}{2}+l \pmod{2},\quad B+2l\equiv 2C \pmod{4}\]
folgen, so gilt:
\[\begin{gathered} \frac{\delta-1}{2}\equiv 2C-\frac{m+1}{2} \pmod{4}, \\ i^{-\frac{\delta-1}{2}}=(-1)^{C}\cdot i^{\frac{m+1}{2}}. \end{gathered}\]
Unter Zusammenfassung dieser Gleichung mit den Ergebnissen \Go{or-eq-972-29}{(29)} und \Go{or-eq-972-28}{(28)} bestimmt sich \(M\) zu:
\[(4l+m)^{3}M=-\left(\frac{A}{m}\right)i^{\frac{m+1}{2}}(2\sqrt{l}+i\sqrt{m})^{3},\]
wofür wir auch schreiben können:
\[\EqKey{or-eq-972-30}(4l+m)^{3}M=-\left(\frac{A}{m}\right)(2i^{-\frac{m+1}{2}}\sqrt{l}+i^{-\frac{m-1}{2}}\sqrt{m})^{3}.\tag{30}\]

Das Auftreten des Nenners \((4l+m)^{3}\) im Ausdruck von \(M\) ist, da er rational ist, ohne wesentliche Bedeutung. Wollen wir lieber mit einer \NFolio{FR3}{382}\emph{ganzen} algebraischen Zahl arbeiten, so multiplizieren wir die Gleichung \Go{or-eq-964-16}{(16)} mit \((4l+m)^{3\nu}\) und schreiben statt \((4l+m)^{3}M\) sogleich selbst wieder \(M\). Übrigens denken wir die so gewonnene Funktion mit ganzzahligen Koeffizienten ohne einen allen gemeinsamen Teiler geschrieben. Setzen wir noch:
\[\EqKey{or-eq-973-31}\mathbf{M}=-(2i^{-\frac{m+1}{2}}\sqrt{l}+i^{-\frac{m-1}{2}}\sqrt{m})^{3},\tag{31}\]
so sind wir zu folgendem Ergebnis gelangt: \emph{Die einzelne Klasseninvariante \(u=j_{\mathfrak{F}}\) der Diskriminante \(D\) genügt entweder der ersten oder der zweiten der beiden folgenden Gleichungen:}
\[\Phi(\mathbf{M},u)=0,\quad \Phi(-\mathbf{M},u)=0,\tag{32}\]
\emph{je nachdem \(\left(\frac{A}{m}\right)\) gleich \(+1\) oder gleich \(-1\) ist. Diese beiden Gleichungen haben nach dem letzten Theorem keine Wurzel gemein.} Hiernach hängt der Wert des Symbols \(\left(\frac{A}{m}\right)\) nur von der Klasse ab, und wir erkennen in ihm einen „Charakter“ der Klasse.

Die Invarianten ambiger Klassen sind reell und diejenigen entgegengesetzter Klassen konjugiert komplex. Da aber entgegengesetzte Klassen immer demselben Geschlecht angehören, so hat die Gleichung \(\Phi(\mathbf{M},u)=0\) mit einer Wurzel \(u\) auch stets die zu \(u\) konjugiert komplexe Wurzel. Diese Gleichung hat notwendig reelle Koeffizienten, und ihre linke Seite läßt sich, unter \(\overline{\mathbf{M}}\) den zu \(\mathbf{M}\) konjugierten Wert verstanden, in der Gestalt schreiben:
\[\Phi(\mathbf{M},u)=\frac{1}{2}(\Phi(\mathbf{M},u)+\Phi(\overline{\mathbf{M}},u)).\]
Nun kommt zufolge \Go{or-eq-973-31}{(31)} im Ausdruck von \(\mathbf{M}\) die imaginäre Einheit \(i\) nur in Verbindung mit \(\sqrt{l}\) oder nur in Verbindung mit \(\sqrt{m}\) vor, je nachdem \(m\equiv 1\) oder \(\equiv 3 \pmod{4}\) gilt. Im ersten Falle wird demnach \(\sqrt{l}\) aus dem Ausdruck von \(\Phi(\mathbf{M},u)\) herausfallen und im zweiten Falle ebenso \(\sqrt{m}\). Man hat somit:
\[\left\{\begin{aligned} \Phi(\mathbf{M},u)&=\Psi(\sqrt{m},u)\quad\text{für }m\equiv 1 \pmod{4}, \\ \Phi(\mathbf{M},u)&=\Psi(\sqrt{l},u)\quad\text{für }m\equiv 3 \pmod{4}, \end{aligned}\right.\tag{33}\]
wo \(\Psi\) beide Male eine ganze ganzzahlige Funktion ihrer beiden Argumente ist. Hieraus geht weiter hervor:
\[\left\{\begin{aligned} \Phi(-\mathbf{M},u)&=\Psi(-\sqrt{m},u)\quad\text{für }m\equiv 1 \pmod{4}, \\ \Phi(-\mathbf{M},u)&=\Psi(-\sqrt{l},u)\quad\text{für }m\equiv 3 \pmod{4}. \end{aligned}\right.\tag{34}\]

Die Gleichung \(\Phi(\mathbf{M},u)=0\) kommt als Bestandteil der Klassengleichung stets zur Geltung; ihr genügt z. B. die Invariante der Hauptklasse. Dagegen kommt \(\Phi(-\mathbf{M},u)=0\) als Bestandteil der Klassengleichung \NFolio{FR3}{383}immer nur dann in Betracht, wenn es überhaupt Klassen mit dem Charakter \(\left(\frac{A}{m}\right)=-1\) gibt. \emph{Tritt der Charakter \(\left(\frac{A}{m}\right)=-1\) auf, so findet eine Zerlegung aller \(h(D)\) Klassen entsprechend dem Charakter \(\left(\frac{A}{m}\right)\) in zwei Systeme zu je \(\frac{1}{2}h(D)\) Klassen statt; und dann tritt auch wirklich eine Zerfällung der linken Seite der Klassengleichung nach Adjunktion der reellen Quadratwurzel \(\sqrt{m}\) bzw. \(\sqrt{l}\) in zwei reelle Faktoren auf:}
\[\left\{\begin{aligned} H_D(u)&=\Psi(\sqrt{m},u)\cdot\Psi(-\sqrt{m},u),\quad m\equiv 1 \pmod{4}, \\ H_D(u)&=\Psi(\sqrt{l},u)\cdot\Psi(-\sqrt{l},u),\quad m\equiv 3 \pmod{4}, \end{aligned}\right.\tag{35}\]
\emph{die von gleichem Grade sind, also den Grad \(\frac{1}{2}h(D)\) haben.} Wegen der Irreduzibilität der Klassengleichung ist diese Zerfällung nicht möglich, wenn \(m\equiv 3 \pmod{4}\) gilt und zugleich \(l\) ein Quadrat, unter Einschluß von \(l=1\), ist. Wir schließen, daß dann \emph{alle} Klassen den Charakter \(\left(\frac{A}{m}\right)=+1\) haben, und daß \(\Psi(\sqrt{l},u)\) mit \(H_D(u)\) identisch ist. Dies bestätigt man sofort auch unmittelbar. Es ist nämlich für jeden gegen \(D\) teilerfremden ersten Koeffizienten \(A\) einer Form:
\[\left(\frac{D}{A}\right)=+1.\]
Setzt man \(D=-4lm\) mit quadratischem \(l\), so folgt:
\[1=\left(\frac{-4lm}{A}\right)=\left(\frac{-m}{A}\right)=(-1)^{\frac{A-1}{2}}\left(\frac{m}{A}\right).\]
Nach dem Reziprozitätsgesetz aber hat man:
\[\left(\frac{m}{A}\right)=(-1)^{\frac{A-1}{2}\cdot\frac{m-1}{2}}\left(\frac{A}{m}\right),\]
so daß die voraufgehende Gleichung:
\[\left(\frac{A}{m}\right)=(-1)^{\frac{A-1}{2}\cdot\frac{m+1}{2}}\]
liefert. Für \(m\equiv 3 \pmod{4}\) sind also wirklich alle Charaktere \(\left(\frac{A}{m}\right)=+1\).

Der Zerfällungsprozeß der Klassengleichung ist fortsetzbar. Es liege bisher nach Adjunktion einer ersten Quadratwurzel eine wirkliche Zerfällung vor, die wir unter Zusammenfassung der beiden unterschiedenen Fälle:
\[\EqKey{or-eq-976-36}H_D(u)=\Phi(\mathbf{M},u)\cdot\Phi(-\mathbf{M},u)\tag{36}\]
schreiben. Ist dann \(D=-4l'm'\) eine zweite Zerlegung unserer Art der Diskriminante, so möge dieser die wirkliche Zerfällung:
\[H_D(u)=\Phi'(\mathbf{M}',u)\cdot\Phi'(-\mathbf{M}',u)\] \NFolio{FR3}{384}zugehören, wobei wir annehmen, daß die jetzt adjungierte reelle Quadratwurzel nicht die in der Zerlegung \Go{or-eq-976-36}{(36)} sei. Indem man die gemeinschaftlichen Faktoren der Funktionen \(\Phi'\) mit den Funktionen \(\Phi\) ausrechnet, gelangt man nach Adjunktion von zwei reellen Quadratwurzeln zu einer Zerlegung:
\[H_D(u)=\Psi_1(u)\cdot\Psi_2(u)\cdot\Psi_3(u).\Psi_4(u)\]
in vier reelle Faktoren. In derselben Art gelangt man nach Adjunktion von drei reellen Quadratwurzeln zu einer Zerlegung in acht Faktoren usw.

Die vorstehenden Ansätze sind nun den bei der Geschlechtereinteilung der Formen vorliegenden Verhältnissen anzupassen. Nach \Go{or-f-FR3-285}{S. 285} ff. hat man insgesamt \(2^{\lambda-1}\Sic{193}\) unabhängige Einzelcharaktere, wo \(\lambda\) für \(D\equiv 0 \pmod{32}\) um eine Einheit größer als die Anzahl verschiedener Primteiler von \(D\) ist, für \(D\equiv 4 \pmod{16}\) um eine Einheit kleiner und in allen übrigen Fällen gleich dieser Anzahl ist. In jedem Falle müssen wir \((\lambda-1)\) verschiedene reelle Quadratwurzeln adjungieren, um alle Geschlechter zu isolieren, d. h. die Zerfällung der Klassengleichung in die entsprechenden \(2^{\lambda-1}\) Teilgleichungen zu vollziehen.

Ist erstlich \(D\equiv 4 \pmod{16}\) und damit \(lm\equiv 3 \pmod{4}\), so reicht unser Ansatz in der entwickelten Gestalt unmittelbar aus. Der Radikand der zu adjungierenden Quadratwurzel \(\sqrt{m}\) bzw. \(\sqrt{l}\) ist hier in jedem Falle \(\equiv 1 \pmod{4}\). Unter den \(\lambda\) verschiedenen ungeraden Primteilern von \(D\) seien \(p_1\), \(p_2\), \(\cdots\), \(p_{\varrho}\) \(\mkern-8mu\mon{4}\) mit \(1\) und \(q_1\), \(q_2\), \(\cdots\), \(q_{\sigma}\) \(\mkern-8mu\mon{4}\) mit \(3\) kongruent. Die zu adjungierenden Wurzeln sind dann:
\[\sqrt{p_1},\sqrt{p_2},\cdots,\sqrt{p_{\varrho}},\quad \sqrt{q_1q_2},\sqrt{q_1q_3},\cdots,\sqrt{q_1q_{\sigma}}\]
bzw. im Falle \(\sigma=1\) die ersten \(\varrho\) dieser Wurzeln\Fn{\(\sigma=0\) ist wegen \(lm\equiv 3 \pmod{4}\) unmöglich.}. Wir haben damit in der Tat gerade die erforderliche Anzahl von \((\lambda-1)\) verschiedenen Quadratwurzeln erreicht.

Trifft einer der vier Fälle:
\[D\equiv 12 \pmod{16},\quad D\equiv 8\text{ oder }\equiv 24 \pmod{32},\quad D\equiv 48 \pmod{64}\]
zu, so hat man neben Einzelcharakteren der Gestalt \(\left(\frac{A}{p}\right)\) je noch einen weiteren Einzelcharakter, nämlich bzw.:
\[\left(\frac{-1}{A}\right),\quad \left(\frac{2}{A}\right),\quad \left(\frac{-2}{A}\right),\quad \left(\frac{-1}{A}\right).\]
Indessen ist dieser Charakter zufolge der Relation \Go{or-eq-761-10}{(10)} \Go{or-f-FR3-290}{S. 290} in jedem Falle durch die Charaktere der Gestalt \(\left(\frac{A}{p}\right)\) ausdrückbar. Die vorstehenden Ansätze reichen zur vollständigen Trennung der Geschlechter aus, indem sie in jedem Falle \((\lambda-1)\) reelle Quadratwurzeln zur Adjunktion liefern. Dabei gilt, falls wir die verschiedenen ungeraden Primzahlen von \(D\) wie soeben \(p_1\), \(p_2\), \(\cdots\), \(p_{\varrho}\), \(q_1\), \(q_2\), \(\cdots\), \(q_{\sigma}\) nennen, in allen vier \NFolio{FR3}{385}Fällen \(\lambda=\varrho+\sigma+1\). Man stellt alsdann ohne Mühe fest, daß die \((\lambda-1)\) zu adjungierenden Quadratwurzeln die folgenden sind:
\[\begin{array}{lll}\sqrt{p_1},\sqrt{p_2},\cdots,\quad \sqrt{q_1},\sqrt{q_2},\cdots, & D\equiv 12 & \pmod{16},\\ \sqrt{2},\sqrt{p_1},\sqrt{p_2},\cdots,\quad \sqrt{q_1q_2},\sqrt{q_1q_3},\cdots, & D\equiv 8 & \pmod{32},\\ \sqrt{p_1},\sqrt{p_2},\cdots,\quad \sqrt{2q_1},\sqrt{2q_2},\cdots, & D\equiv 24 & \pmod{32},\\ \sqrt{p_1},\sqrt{p_2},\cdots,\quad \sqrt{q_1},\sqrt{q_2},\cdots, & D\equiv 48 & \pmod{64}.\end{array}\]
Im ersten Falle ist \(-\frac{1}{4}D=lm\equiv 1 \pmod{4}\). Nimmt man \(m\) gleich einem \(p\), so verbleibt \(\sqrt{p}\) in der Teilgleichung. Für das einzelne \(q\) aber verstehe man unter \(t^2\) das größte in der positiven ganzen Zahl \(-\frac{D}{4q}\) aufgehende Quadrat und vollziehe die Zerlegung:
\[-\frac{1}{4}D=(qt^2)\cdot m.\]
Dann ist \(m\) durch kein Quadrat teilbar und \(\equiv 3 \pmod{4}\), so daß \(\sqrt{q}\) in der Teilgleichung als Irrationalität verbleibt\Fn{Dies ist der einzige Fall, wo die in den Noten von \Go{or-f-FR3-379}{S. 379} ff. besprochene Ausnahme aktuell wird, nämlich wenn \(-\frac{1}{4}D\) Quadrat einer ungeraden Primzahl ist. Um auch in diesem Falle zum Ziele zu kommen, gehe man auf die unten zu behandelnde Diskriminante \(D'=4D\) zurück und wende die Sätze von \Go{or-f-FR3-369}{S. 369} ff. an.}. Im zweiten Falle hat man \(-\frac{1}{8}D\equiv 3 \pmod{4}\). Die Wurzeln \(\sqrt{p_1}\), \(\sqrt{p_2}\), \(\cdots\) weist man sofort wieder nach. Man nehme weiter \(t^2\) als größtes in der ungeraden Zahl \(-\frac{1}{8}D\) enthaltenes Quadrat und wähle die Zerlegung:
\[-\frac{1}{4}D=(2t^2)\cdot m,\]
wo alsdann \(m\) nur aus verschiedenen ungeraden Primteilern besteht und \(\equiv 3 \pmod{4}\) ist. Damit ist \(\sqrt{2}\) nachgewiesen. Ist \(\sigma=1\), so ist jetzt die Anzahl \(\lambda-1=\varrho+1\) der erforderlichen Quadratwurzeln erreicht. Ist \(\sigma>1\), so sei \(q\) einer der Faktoren \(q_2\), \(q_3\), \(\cdots\). Man nehme \(t^2\) als größtes in der ungeraden Zahl \(-\frac{D}{8q_1q}\) enthaltenes Quadrat. Dann führt die Zerlegung:
\[-\frac{1}{4}D=(2q_1qt^2)\cdot m\]
zu \(\sqrt{2q_1q}\) oder, da \(\sqrt{2}\) bereits adjungiert ist, zu \(\sqrt{q_1q}\) als neu zu adjungierender Quadratwurzel. Ebenso leicht erledigen sich die beiden letzten Fälle.

Ist \(D\equiv 16 \pmod{64}\), so hat man \(\lambda-1=\varrho+\sigma\) Quadratwurzeln zur vollständigen Trennung der Geschlechter zu adjungieren. Der bisherige Ansatz ergibt zwar sofort die \(\varrho\) Quadratwurzeln \(\sqrt{p_1}\), \(\sqrt{p_2}\), \(\cdots\), \(\sqrt{p_{\varrho}}\). Aber es ist gegenwärtig \(\sigma>0\); und weiter ergibt unser Ansatz durch eine etwas umständlichere Betrachtung nur erst die \((\sigma-1)\) Quadratwurzeln \(\sqrt{q_1q_2}\), \(\sqrt{q_1q_3}\), \(\cdots\), \(\sqrt{q_1q_{\sigma}}\). Es fehlt also noch eine Quadratwurzel, \NFolio{FR3}{386}und das hat die Folge, daß diejenigen Geschlechter, die sich nur im Charakter \(\left(\frac{-1}{A}\right)\) unterscheiden, noch nicht getrennt sind.

Um diese letzte Trennung zu vollziehen, ist ein neuer Ansatz zu bilden. Man löse die Gleichung \Go{or-eq-958-10}{(10)} durch:
\[x=-2(l-m),\quad y=2,\quad D=-4lm,\quad \sqrt{s}=l+m\]
mit ungeradem und durch kein Quadrat teilbaren \(m\) und also geradem \(l\). Man findet:
\[\begin{aligned}\delta&=\frac{By-x}{2}=B+l-m,\\ \delta m&=AC-\left(\frac{B}{2}-m\right)^{2},\\ \gamma&=2A.\end{aligned}\]
Hieraus ergibt sich weiter:
\[\begin{aligned}\frac{-x+y\sqrt{D}}{2}&=l-m+2\sqrt{-lm},\\ \sqrt{\frac{-x+y\sqrt{D}}{2}}&=\sqrt{l}+i\sqrt{m}\end{aligned}\]
mit positiv zu nehmenden Wurzeln aus \(l\) und \(m\). Wir denken die Form \((A, B, C)\) aus ihrer Klasse \(\mathfrak{F}\) so gewählt, daß \(B\) durch \(8\) teilbar ist\Fn{Dies hat keine Schwierigkeit. Mit \((A, B, C)\) ist nämlich die Form \((A, 2\beta A+B, A\beta^2+B\beta+C)\) äquivalent. Da \(A\) ungerade und \(B\) gerade ist, so kann man \(\beta\) entsprechend der Kongruenz \(2\beta A+B\equiv 0 \pmod{8}\) bestimmen.}. Man findet dann, da \(B^2\) und \(D=B^2-4AC\) durch \(16\) teilbar sind, mit Rücksicht auf \Go{or-eq-960-11}{(11)}:
\[C\equiv 0 \pmod{4},\quad \beta\equiv 0 \pmod{8}\]
und bestätigt auf Grund der vorstehenden Gleichungen leicht die Angaben:
\[\delta\equiv l-m,\quad \delta m\equiv C-1,\quad C\equiv lm\equiv l \pmod{8},\quad l\equiv 0 \pmod{4}.\]
Damit bestimmt sich die achte Einheitswurzel auf der rechten Seite der Gleichung \Go{or-eq-967-23}{(23)}, abgesehen vom \Sp{Legendre-Jacobi}schen Zeichen, nach einer kurzen Zwischenrechnung zu:
\[i^{-\frac{\delta-1}{2}}e^{\frac{\pi i}{4}(\alpha\beta-\gamma\delta)}=(-1)^{\frac{C}{4}}(-1)^{\frac{A+1}{2}}\cdot i^{-\frac{m-1}{2}}.\]
Für das \Sp{Legendre-Jacobi}sche Zeichen gilt:
\[\left(\frac{\gamma}{\delta}\right)=\left(\frac{2}{\delta}\right)\left(\frac{A}{\delta}\right)=\left(\frac{2}{\delta m}\right)\left(\frac{2}{m}\right)\left(\frac{A}{\delta m}\right)\left(\frac{A}{m}\right).\]
Aus \(\delta m\equiv C-1 \pmod{8}\) und dem Reziprozitätsgesetz folgt weiter:
\[\left(\frac{2}{\delta m}\right)=(-1)^{\frac{C}{4}},\quad \left(\frac{A}{\delta m}\right)=(-1)^{\frac{A-1}{2}}\left(\frac{\delta m}{A}\right)=+1,\] \NFolio{FR3}{387}da \(\delta m\mon{A}\) mit einem negativ genommenen Quadrat kongruent ist. Unter Zusammenfassung gewinnt man für die erste Gleichung \Go{or-eq-967-23}{(23)}:
\[\EqKey{or-eq-981-37}(l+m)^3M=-\left(\frac{2}{m}\right)\left(\frac{A}{m}\right)\left(\frac{-1}{A}\right)\left(i^{\frac{m-1}{2}}\sqrt{l}+i^{\frac{m+1}{2}}\sqrt{m}\right)^3.\tag{37}\]

Man beachte wohl, daß jetzt die imaginäre Einheit entgegen den Verhältnissen von \Go{or-f-FR3-382}{S. 382} ff. nur in Verbindung mit \(\sqrt{m}\) oder nur in Verbindung mit \(\sqrt{l}\) auftritt, je nachdem \(m\equiv 1\) oder \(\equiv 3 \pmod{4}\) gilt. Die Folge ist, daß, wenn wir:
\[-\frac{D}{16q}=t^2\cdot m,\quad D=-4(2^2t^2q)\cdot m\]
setzen und also \(m\equiv 1 \pmod{4}\) haben, nunmehr \(\sqrt{q}\) in der Teilgleichung verbleibt. Damit haben wir im vorliegenden Falle \(D\equiv 16 \pmod{64}\) in:
\[\sqrt{p_1},\sqrt{p_2},\cdots,\quad \sqrt{q_1},\sqrt{q_2},\cdots\]
die \(\lambda-1=\varrho+\sigma\) Quadratwurzeln gewonnen, die zur Isolierung aller Geschlechter hinreichen.

Es bleibt endlich noch der Fall \(D\equiv 0 \pmod{32}\), wo wir unterscheiden müssen, ob die höchste in \(D\) aufgehende Potenz von \(2\) ungeraden oder geraden Exponenten hat. Im ersten Falle:
\[D=-4(2^{\tau}\cdot l)\cdot m,\quad l\equiv 1,\quad \tau\equiv 1 \pmod{2}\tag{38}\]
reichen die bisherigen Ansätze aus. Wir nehmen \(m\) gleich einem \(p\) oder einem \(q\) und wenden je nachdem Formel \Go{or-eq-972-30}{(30)} oder \Go{or-eq-981-37}{(37)} an. So werden alle Wurzeln \(\sqrt{p}\), \(\sqrt{q}\) nachgewiesen. Wir setzen weiter:
\[D=-4\left(2\cdot 4^{\frac{\tau-1}{2}}\cdot t^2\right)\cdot m,\]
wobei \(t\) so groß gewählt wird, daß \(m\) nur aus verschiedenen ungeraden Primzahlen besteht. Je nachdem \(m\equiv 1\) oder \(\equiv 3 \pmod{4}\) gilt, wendet man die Gleichung \Go{or-eq-981-37}{(37)} oder \Go{or-eq-972-30}{(30)} an und findet \(\sqrt{2}\) als zu adjungierende Quadratwurzel. Jetzt gilt \(\lambda-1=\varrho+\sigma+1\), und die vollständige Trennung der Geschlechter gelingt durch Adjunktion der Quadratwurzeln:
\[\sqrt{2},\sqrt{p_1},\sqrt{p_2},\cdots,\quad \sqrt{q_1},\sqrt{q_2},\cdots\FnM{or10}.\]\par\nobreak \FnT{or10}{Hier fehlt bei \Sp{Weber} \(\sqrt{2}\). Diese Wurzel ist aber unentbehrlich, da mit \(\varrho+\sigma=\lambda-2\) Quadratwurzeln allein die vollständige Trennung der Geschlechter noch nicht vollziehbar ist.}

Es bleibt der letzte Fall, daß \(D\) durch \(32\) teilbar ist und die Zahl \(2\) in höchster gerader Potenz in \(D\) aufgeht. Wir können hier zwar sofort wieder die \((\lambda-2)\) Quadratwurzeln \(\sqrt{p}\), \(\sqrt{q}\) nachweisen. Aber es gelingt vermöge der beiden bisherigen Ansätze noch nicht, die Quadratwurzel \(\sqrt{2}\) zu fassen. Um dies zu erreichen, haben wir noch einen dritten Ansatz auszubilden. Wir setzen:
\[D=-4(2^{\tau}l)m,\quad l\equiv 1,\quad \tau\equiv 0 \pmod{2},\] \NFolio{FR3}{388}wo \(\tau\geqq 4\) und wie stets \(m\) ungerade und durch kein Quadrat \(>1\) teilbar ist. Der neue Ansatz soll sich auf die Lösung:
\[x=-(2^{\tau-1}l-2m),\quad y=1,\quad \sqrt{s}=2^{\tau-2}l+m\]
der Gleichung \Go{or-eq-958-10}{(10)} gründen. Man findet jetzt:
\[\frac{-x+y\sqrt{D}}{2}=\left(2^{\frac{\tau-2}{2}}\sqrt{l}+i\sqrt{m}\right)^2,\]
hat die quadratische Form so zu wählen, daß (vgl. \Go{or-f-FR3-377}{S. 377} ff.):
\[\frac{B}{2}\equiv\frac{x}{2}\equiv m\equiv 1 \pmod{2}\]
gilt und hat sich zur Berechnung von \(M\) der zweiten Gleichung \Go{or-eq-967-23}{(23)} zu bedienen. Da \(B\) das Doppelte einer ungeraden Zahl ist und \(\frac{1}{4}D\) durch \(8\) teilbar ist, so folgt jetzt:
\[AC\equiv 1,\quad A\equiv C \pmod{8}.\]
Aus \Go{or-eq-960-11}{(11)} ergibt sich:
\[\begin{aligned}\alpha&\equiv-\frac{B}{2}-\frac{x}{2},&\quad \beta&\equiv-C\equiv-A \pmod{8},\\ \gamma&=A,&\quad \delta&=\frac{B}{2}-\frac{x}{2}.\end{aligned}\]
Man findet also, da \(x\equiv 2m \pmod{8}\) gilt:
\[i^{\frac{\gamma+1}{2}}e^{-\frac{\pi i}{4}(\alpha\beta-\gamma\delta+1)}=\frac{1-i}{\sqrt{2}}i^{\frac{A+1}{2}-Am}.\]
Für die Berechnung des \Sp{Legendre-Jacobi}schen Zeichens stellen wir ähnlich wie bei den beiden früheren Ansätzen zunächst die Gleichung:
\[4\delta m=AC-\left(2m-\frac{B}{2}\right)^2\]
fest, mit deren Hilfe sich:
\[\left(\frac{\delta}{\gamma}\right)=\left(\frac{\delta}{A}\right)=\left(\frac{4\delta m}{A}\right)\left(\frac{m}{A}\right)=\left(\frac{-1}{A}\right)\left(\frac{m}{A}\right)\]
ergibt. Wandelt man die Gestalt des letzten Faktors noch mittels des Reziprozitätsgesetzes um, so folgt:
\[\left(\frac{\delta}{\gamma}\right)=(-1)^{\frac{A-1}{2}\cdot\frac{m+1}{2}}\left(\frac{A}{m}\right).\]
Wir kommen bereits zum Ziele, wenn wir \(m=1\) wählen. Benutzen wir wie oben für \(s\sqrt{s}\cdot M\) die neue Bezeichnung \(\mathbf{M}\), so findet sich:
\[\EqKey{or-eq-984-39}\mathbf{M}=\frac{1+i}{\sqrt{2}}i^{\frac{A-1}{2}}\left(1-2^{\frac{\tau-2}{2}}i\sqrt{l}\right)^3.\tag{39}\]

\NFolio{FR3}{389}Es handelt sich hier um die Isolierung der Geschlechter entsprechend den Charakteren \(\left(\frac{-1}{A}\right)\) und \(\left(\frac{2}{A}\right)\). Dabei ist zu bemerken, daß, wenn \(l\) und damit \(-D\) ein reines Quadrat ist, stets:
\[\left(\frac{D}{A}\right)=\left(\frac{-1}{A}\right)=+1\]
gilt. Dann hat man also nur die beiden Kombinationen \(\left(\frac{2}{A}\right)=\pm 1\), während anderenfalls alle vier Zeichenkombinationen \(\left(\frac{-1}{A}\right)=\pm 1\), \(\left(\frac{2}{A}\right)=\pm 1\) in Betracht kommen. Liegt der letztere Fall zunächst vor, so unterscheiden wir, ob \(A\equiv 1\), \(3\), \(5\) oder \(7 \pmod{8}\) zutrifft. Wir schreiben insbesondere an Stelle von \Go{or-eq-984-39}{(39)} in diesen vier Fällen:
\[\begin{aligned}\mathbf{M}_1&=\frac{1+i}{\sqrt{2}}\left(1-2^{\frac{\tau-2}{2}}i\sqrt{l}\right)^3,&\quad A&\equiv 1,\\ \mathbf{M}_2&=\frac{-1+i}{\sqrt{2}}\left(1-2^{\frac{\tau-2}{2}}i\sqrt{l}\right)^3,&\quad A&\equiv 3,\\ \mathbf{M}_3&=\frac{-1-i}{\sqrt{2}}\left(1-2^{\frac{\tau-2}{2}}i\sqrt{l}\right)^3,&\quad A&\equiv 5,\\ \mathbf{M}_4&=\frac{1-i}{\sqrt{2}}\left(1-2^{\frac{\tau-2}{2}}i\sqrt{l}\right)^3,&\quad A&\equiv 7.\end{aligned}\]
Als Irrationalitäten treten \(\sqrt{2}\), \(i\), \(\sqrt{l}\) auf. Durch folgende Zeichenwechsel dieser Irrationalitäten gehen diese vier Zahlen \(\mathbf{M}\) aus der ersten hervor:
\[\begin{array}{lrrr}\mathbf{M}_1, & \sqrt{2}, & i, & \sqrt{l},\\ \mathbf{M}_2, & -\sqrt{2}, & -i, & -\sqrt{l},\\ \mathbf{M}_3, & -\sqrt{2}, & i, & \sqrt{l},\\ \mathbf{M}_4, & \sqrt{2}, & -i, & -\sqrt{l};\end{array}\]
und weiter bemerke man die Beziehungen:
\[\mathbf{M}_2=i\mathbf{M}_1,\quad \mathbf{M}_3=-\mathbf{M}_1,\quad \mathbf{M}_4=-i\mathbf{M}_1.\]

Da \(A=1\) stets, z. B. in der Hauptklasse, auftritt, so ist \(\Phi(\mathbf{M}_1, u)\) Teiler der ganzen ganzzahligen Funktion \(H_D(u)\). Durch beliebige Zeichenwechsel der in \(\Phi(\mathbf{M}_1, u)\) \emph{wirklich auftretenden} Irrationalitäten gewinnt man immer wieder einen Teiler. Also hat man die drei weiteren Teiler \(\Phi(i\mathbf{M}_1, u)\), \(\Phi(-\mathbf{M}_1, u)\), \(\Phi(-i\mathbf{M}_1, u)\), die nach \Go{or-f-FR3-380}{S. 380} untereinander und gegen \(\Phi(\mathbf{M}_1, u)\) teilerfremd sind. Hiernach ist die Zerlegung:
\[H_D(u)=\Phi(\mathbf{M}, u)\cdot\Phi(i\mathbf{M}, u)\cdot\Phi(-\mathbf{M}, u)\cdot\Phi(-i\mathbf{M}, u)\] \NFolio{FR3}{390}nach Adjunktion von \(\sqrt{2}\) gelungen, und die entsprechenden vier Systeme von Formklassen haben je die gleiche Anzahl von \(\frac{1}{4}h(D)\) Klassen.

Aber auch der besondere Fall eines rein quadratischen \(l\) erledigt sich sofort. Jetzt treten nur die beiden Irrationalitäten \(\sqrt{2}\) und \(i\) auf, und wir erzielen durch Adjunktion von \(\sqrt{2}\) die noch erforderliche Spaltung:
\[H_D(u)=\Phi(\mathbf{M}_1, u)\cdot\Phi(-\mathbf{M}_1, u).\]
Zur vollständigen Isolierung der Geschlechter sind somit auch für \(D\equiv 0 \pmod{32}\) die Quadratwurzeln:
\[\sqrt{2},\sqrt{p_1},\sqrt{p_2},\cdots,\quad \sqrt{q_1},\sqrt{q_2},\cdots\]
zu adjungieren.

\selectlanguage{german}\frenchspacing
\UnitStart{2.5}{PART TWO, CHAPTER 5}{2.5. Numerische Berechnung der Klasseninvarianten}
\Source{Braunschweig: Vieweg, 1928, pp.~390--502}
\PaperTitle{Fünftes Kapitel.\NL Numerische Berechnung der Klasseninvarianten.}
\Head{\SecKey{2.5-s1}\HeadMark{2.5-h988}{§ 1. Ansätze zur numerischen Berechnung der Klasseninvarianten}§ 1. Ansätze zur numerischen Berechnung der Klasseninvarianten.}
Bei der Erläuterung der vorstehend entwickelten allgemeinen Theorie der Klassengleichung an besonderen Beispielen \(D\) ist es nicht möglich, an die Klassengleichung \(H_D(j)=0\) selbst anzuknüpfen. Man hätte nämlich zur Aufstellung dieser Gleichungen auf Grund der \Go{or-f-FR3-322}{S. 322} ff. entwickelten Grundsätze an die Transformationsgleichungen \(F_s(j', j)=0\) anzuknüpfen, in ihnen \(j'=j\) zu setzen und aus den so entspringenden Gleichungen die in ihnen enthaltenen Klassengleichungen auszusondern. Aber es gelang für \(s>3\) überhaupt nicht mehr, die Klassengleichungen\Sic{194} wirklich herzustellen, so daß die Gewinnung der Klassengleichungen auf diesem Wege unmöglich erscheint.

\Sp{Weber} ist bei seinen sehr ausgedehnten Untersuchungen über numerische Einzelberechnung von Klasseninvarianten dieser Schwierigkeit dadurch aus dem Wege gegangen, daß er statt der Transformationsgleichungen für die Modulfunktion \emph{erster} Stufe \(j(\omega)\) solche Gleichungen \emph{höherer} Stufen zugrunde legte, wobei er freilich nur die in der älteren Literatur bekannten Transformationsgleichungen benutzt. Er hatte als solche zur Verfügung die „\Sp{Jacobi}schen Modulargleichungen“, die „\Sp{Schläfli}schen Modulargleichungen“, die „Modulargleichungen in irrationaler Gestalt“, auch die besonderen von \Sp{Galois} entdeckten Resolventen \(s^{\text{ten}}\) Grades bei den Transformationsgraden \(s=5\), \(7\) und \(11\)\Fn{Man vergleiche über alle diese Gleichungen „E. F.“ II, 482 ff.}. Sein Ziel war dabei vornehmlich, für die \(65\) Werte \(D\), bei denen nur ambige Klassen vorkommen (vgl. \Go{or-f-FR3-359}{S. 359}), mit der numerischen Berechnung der Klasseninvarianten wirklich zu Ende zu kommen, was ihm auch gelungen ist.

Hierbei mag zunächst bemerkt werden, daß die Berechnung der Klasseninvarianten auch für solche Diskriminanten, bei denen nicht mehr alle \NFolio{FR3}{391}Klassen ambig sind, ihr besonderes Interesse hat, insofern man dabei von solchen Radikalen Kenntnis gewinnt, die sich nicht mehr nach den allgemeinen Sätzen von \Go{or-f-FR3-384}{S. 384} ff. von vornherein bestimmen lassen. Andererseits ist es nicht zweifelhaft, daß \Sp{Weber} seinen eben genannten Weg auch wohl deshalb ging, weil ihm die Transformationsgleichungen der älteren Theorie geläufiger waren, als die erst seit Ende der siebziger Jahre durch \Sp{Klein} entwickelte Theorie der Modulfunktionen\Fn{Bezeichnend ist in dieser Hinsicht, daß \Sp{Weber} die von \Sp{Klein} geschaffene Theorie der besonderen Resolvente elften Grades bei \(s=11\) nicht benutzt.}. Die Schwierigkeit mit \(F_s(j', j)=0\) liegt, wie schon gelegentlich angedeutet ist, nicht an der ersten Stufe der Funktion \(j(\omega)\), sondern an der hohen Wertigkeit von \(j(\omega)\) im Transformationspolygon. Die erste Stufe bietet nicht nur theoretisch die einfachsten Verhältnisse dar, sondern ist auch numerisch nicht minder gut zugänglich, als die Funktionen höherer Stufen, falls man sich nur entschließt, allemal mit den Funktionen niederster Wertigkeit der Transformations- und Klassenpolygone zu arbeiten\Fn{Auch L. \Sp{Kiepert} hatte begonnen, seine ausgedehnten Untersuchungen über Transformationsgleichungen erster Stufe für die Berechnung der Klasseninvarianten nutzbar zu machen. Vgl. dessen Abhandlung „Über die komplexe Multiplikation der elliptischen Funktionen“, Math. Ann. Bd. 39, S. 145 (1891).}. Indem man aber, wie es hier geschehen soll, bei der ersten Stufe verbleibt, gewinnt die Darstellung an Gleichmäßigkeit und Einfachheit.

Bei jedem Transformationsgrade \(s\) hat man zur Berechnung zugehöriger Klasseninvarianten zwei Ansätze, die hier nur erst in allgemeinen Umrissen skizziert werden sollen. Ist das Geschlecht des Transformationspolygons \(\mathbf{T}\) gleich \(0\), so kann man eine \emph{einwertige} Funktion dieses Polygons, die mit \(\tau(\omega)\) bezeichnet werden soll, auswählen. Hat zwar nicht \(\mathbf{T}\), aber das Klassenpolygon \(\mathbf{C}\) noch das Geschlecht \(0\), so wählen wir \(\tau(\omega)\) als einwertige Funktion dieses letzteren Polygons. In diesem Falle ist \(\mathbf{T}\) elliptisch oder hyperelliptisch. Man hat dann mittels einer Quadratwurzel einer geeigneten ganzen Funktion von \(\tau(\omega)\) eine zweite Funktion \(\sigma(\omega)\) des Transformationspolygons \(\mathbf{T}\) zu erklären, so daß alle Funktionen von \(\mathbf{T}\) rational in \(\tau(\omega)\) und \(\sigma(\omega)\) darstellbar sind. Hat auch \(\mathbf{C}\) nicht mehr das Geschlecht \(0\), so hat man zwei möglichst niedrigwertige Funktionen \(\tau(\omega)\) und \(\sigma(\omega)\) von \(\mathbf{T}\) zu bilden, in denen alle Funktionen von \(\mathbf{T}\) rational darstellbar sind. Zu diesen Funktionen von \(\mathbf{T}\) gehören auch \(j(\omega)\) und \(j'(\omega)=j\left(\frac{\omega}{s}\right)\)\Fn{Wir arbeiten meist mit der durch \(\beta\equiv 0 \pmod{s}\) erklärten Transformationsgruppe \(\mathfrak{T}\), so daß die Polygone \(\mathbf{T}\) und \(\mathbf{C}\) diejenigen sind, die oben (\Go{or-f-FR3-298}{S. 298} ff.) mit \(\mathbf{T}'\) und \(\mathbf{C}'\) bezeichnet wurden.}. Man hat also zwei Gleichungen:
\[\EqKey{or-eq-992-1}j(\omega)=R(\tau),\quad j'(\omega)=R'(\tau),\tag{1}\]
falls das Geschlecht von \(\mathbf{T}\) gleich \(0\) ist, sowie, wenn dies nicht der Fall ist, zwei Gleichungen:
\[\EqKey{or-eq-992-2}j(\omega)=R(\tau, \sigma),\quad j'(\omega)=R'(\tau, \sigma).\tag{2}\] \NFolio{FR3}{392}Berechnet man nun die Werte von \(\tau\) bzw. von \(\tau\) und \(\sigma\) in denjenigen Ecken des Klassenpolygons \(\mathbf{C}\), die gegenüber \(\mathbf{T}\) als neu hinzukommen, so hat man in den aus \Go{or-eq-992-1}{(1)} bzw. \Go{or-eq-992-2}{(2)} zu berechnenden zugehörigen Werten von \(j\) nach \Go{or-f-FR3-311}{S. 311} ff. die Klasseninvarianten für \(D=-4s\) oder für \(D=-4s\) und \(D=-s\), je nachdem \(s\equiv 0\), \(1\), \(2\) oder \(s\equiv 3 \pmod{4}\) gilt.

Der zweite Ansatz zur Berechnung der Klasseninvarianten gründet sich auf die in \Go{or-2.4-s5}{§ 5} des vorigen Kapitels (\Go{or-f-FR3-322}{S. 322} ff.) entwickelte Theorie\Fn{Vgl. insbesondere den abschließenden Satz \Go{or-f-FR3-329}{S. 329}.}. Indem wir die der Gleichung:
\[R(\tau)-R'(\tau)=0\text{ oder }R(\tau, \sigma)-R'(\tau, \sigma)=0\tag{3}\]
entsprechenden Werte \(\tau\) bzw. Wertsysteme \(\tau\), \(\sigma\) aufsuchen und in \Go{or-eq-992-1}{(1)} bzw. \Go{or-eq-992-2}{(2)} eintragen, gewinnen wir nicht nur die Invarianten für \(D=-4s\) oder für \(D=-4s\) und \(D=-s\) wieder, sondern es ergeben sich zugleich die Invarianten für eine Reihe weiterer Diskriminanten:
\[D=-(4s-\varkappa^2),\quad \varkappa=1, 2, 3, \ldots,\tag{4}\]
soweit sie von der eigentlichen Transformation \(s^{\text{ten}}\) Grades erreichbar sind.

Diese Ansätze sollen nun in einer Reihe von Beispielen durchgeführt werden. Vom einzelnen \(s\) aus gewinnt man dabei immer die Invarianten für eine größere Reihe von Diskriminanten \(D\), die wir als zum Grade \(s\) gehörig bezeichnen. Das einzelne \(D\) gehört dabei immer zu mehreren \(s\), so daß zu Kontrollrechnungen vielfach Gelegenheit geboten sein wird. Interessant ist, daß man in niederen Fällen ohne jede Inanspruchnahme weiterer analytischer Hilfsmittel zum Ziele kommt, nämlich allein auf Grund geometrischer und algebraischer Erwägungen, die sich auf die Gestalten der Polygone gründen\Fn{Die Methode rührt von \Sp{Klein} her und ist zum ersten Male angewandt in der Arbeit „Über die Transformation der elliptischen Funktionen und die Auflösung der Gleichungen fünften Grades“, Math. Ann. Bd. 14 (1878).}. Darüber hinaus aber stehen für die weiteren Grade \(s\), die man nicht mehr allein durch die eben genannten Methoden zu bezwingen imstande ist, zahlreiche analytische Bildungsgesetze geeigneter Modulformen zur Verfügung.

\Head{\SecKey{2.5-s2}\HeadMark{2.5-h995}{§ 2. Invarianten bei Graden s mit dem Geschlechte 0 von T}§ 2. Invarianten bei Graden \(s\) mit dem Geschlechte 0 von \(\mathbf{T}\).}
Nach \Go{or-f-FR3-304}{S. 304} hat man im ganzen vierzehn Transformationsgrade \(s\), bei denen das Geschlecht des Polygons \(\mathbf{T}\) gleich \(0\) ist. Da die Klasseninvarianten \(0\) und \(12^3\) für \(D=-3\) und \(D=-4\) von vornherein bekannt sind, so sind die nächsten Fälle \(D=-7\) und \(D=-8\). Da beide Male \(h=1\) ist, so hat man je eine Klasseninvariante:
\[j\left(\frac{-1+i\sqrt{7}}{2}\right),\quad j(i\sqrt{2}),\]
die rationale ganze Zahlen sind; und zwar ist die erste negativ und die zweite positiv. Ihre Berechnung wird durch den Grad \(2\) erledigt.

\Figs{\OneFig{FR3_393.9}{9}}
\NFolio{FR3}{393}I. \Sp{Transformationsgrad} \(s=2\). Das Klassenpolygon ist in \Go{or-fig-FR3_309.4}{Fig. 4} (\Go{or-f-FR3-309}{S. 309}) dargestellt. Das Polygon \(\mathbf{T}\) hat die in \Go{or-fig-FR3_393.9}{Fig. 9} abgebildete Gestalt, wobei die vom Netze der Klassenpolygone herrührenden Kreisbogen stark ausgezogen sind. Der Punkt \(e_1\) liegt bei \(\omega=i\sqrt{2}\), und die beiden Werte \(\omega=\mp 1+i\) liefern die in der Figur mit \(e_2\) und \(e_2'\) bezeichneten Ecken. Die beiden von \(\omega=0\) nach \(e_2\) und \(e_2'\) laufenden Kreisquadranten sind aufeinander bezogen, ebenso die beiden geraden Ränder. Da die einwertige Funktion \(\tau(\omega)\) bis auf eine beliebige lineare Transformation gegeben ist, so wählt man eine spezielle Funktion \(\tau(\omega)\) dadurch aus, daß man an drei Stellen von \(\mathbf{T}\) den Wert \(\tau\) vorschreibt. Wir setzen zu diesem Zwecke:
\[\tau(i\infty)=0,\quad \tau(0)=\infty,\quad \tau(i\sqrt{2})=1.\]
Bei Ausübung der Substitution \(W\) (vgl. \Go{or-f-FR3-305}{S. 305}) geht \(\mathbf{T}\) in sich über, also die Funktion \(\tau(\omega)\) in eine lineare Funktion ihrer selbst:
\[\tau\left(W(\omega)\right)=\tau\left(\frac{-2}{\omega}\right)=\frac{A\tau(\omega)+B}{C\tau(\omega)+D}.\]
Nun hat \(W\) den Fixpunkt \(\omega=i\sqrt{2}\) und tauscht die beiden Punkte \(\omega=i\infty\) und \(\omega=0\) aus; also hat man:
\[\tau\left(\frac{-2}{\omega}\right)=\frac{1}{\tau(\omega)}.\]
Weiter findet man, da die beiden aufeinander bezogenen Randpunkte \(e_2\) und \(e_2'\) gleichfalls durch \(W\) ausgetauscht werden:
\[\tau(1+i)=\tau(-1+i)=-1.\]
Schreiben wir weiter:
\[\tau(i)=a,\quad \tau\left(\frac{-1+i\sqrt{3}}{2}\right)=\tau\left(\frac{1+i\sqrt{3}}{2}\right)=-b,\]
so sind \(a\) und \(b\) positive reelle Größen \(>1\).

An Stelle von \(j(\omega)\) arbeitet man zunächst zweckmäßiger mit:
\[J(\omega)=\frac{1}{12^3}j(\omega).\]
Es ist nun \(J(\omega)\) eine rationale Funktion dritten Grades von \(\tau(\omega)\), deren Werteverteilung man aus der Anordnung der sechs Kreisbogendreiecke in \Go{or-fig-FR3_393.9}{Fig. 9} abliest. Wir stellen folgendes fest: Die drei Nullpunkte von \(J\) liegen bei \(\tau=-b\) vereint; von den drei Punkten \(J=1\) liegt einer bei \(\tau=-1\), während die beiden anderen bei \(\tau=a\) zusammenfallen; von den drei Punkten \(\infty\) liegt einer bei \(\tau=\infty\), während zwei bei \(\tau=0\) zusammenfallen. Also gelten die Ansätze:
\[\EqKey{or-eq-999-1}J=\frac{(\tau+b)^3}{c\tau^2},\quad J-1=\frac{(\tau+1)(\tau-a)^2}{c\tau^2}.\tag{1}\] \NFolio{FR3}{394}Zur Bestimmung von \(a\), \(b\) und \(c\) differenzieren wir nach \(\tau\):
\[c\tau^3\frac{dJ}{d\tau}=(\tau+b)^2(\tau-2b)=(\tau-a)(\tau^2+a\tau+2a).\]
Da diese Gleichung in \(\tau\) identisch besteht, so folgert man als gleichfalls identisch gültig:
\[\tau-a=\tau-2b,\quad \tau^2+a\tau+2a=(\tau+b)^2.\]
Es folgt \(a=8\), \(b=4\), und die Eintragung \(\tau=-1\), \(J=1\) in die erste Gleichung \Go{or-eq-999-1}{(1)} liefert \(c=27\). Das Ergebnis faßt man in der Proportion zusammen:
\[\EqKey{or-eq-999-2}J:(J-1):1=(\tau+4)^3:(\tau+1)(\tau-8)^2:27\tau^2.\tag{2}\]

Die beiden Ansätze von \Go{or-2.5-s1}{§ 1} können nun sofort angewandt werden. Wir setzen zunächst \(\tau=1\), \(\omega=i\sqrt{2}\) ein und gewinnen \emph{die Klasseninvariante für \(D=-8\)}:
\[j(i\sqrt{2})=12^3J(i\sqrt{2})=2^6\cdot 5^3=8000.\tag{3}\]

Beim zweiten Ansatz haben wir die beiden Funktionen:
\[\EqKey{or-eq-1001-4}27J(\omega)=\frac{(\tau+4)^3}{\tau^2},\quad 27J\left(\frac{\omega}{2}\right)=\frac{(4\tau+1)^3}{\tau}\tag{4}\]
gleich zu setzen und gewinnen für \(\tau\) die Gleichung:
\[\sqrt[3]{\tau}(4\tau+1)=\tau+4.\]
Der entspringende Wert:
\[\tau=\left(\frac{1+3i\sqrt{7}}{8}\right)^3\]
wird zweckmäßig in die zweite Gleichung \Go{or-eq-1001-4}{(4)} eingesetzt und liefert \emph{die Klasseninvariante für \(D=-7\)}:
\[\EqKey{or-eq-1001-5}j\left(\frac{-1+i\sqrt{7}}{2}\right)=-3^3\cdot 5^3=-3375.\tag{5}\]

II. \Sp{Transformationsgrad} \(s=3\). Der Grad \(s=3\) liefert vermöge unserer beiden Ansätze die beiden Klasseninvarianten:
\[j\left(\frac{-1+i\sqrt{11}}{2}\right),\quad j(i\sqrt{3}),\]
die als einzige zu den Diskriminanten \(D=-11\) und \(D=-12\) gehören. Sie sind wieder rationale ganze Zahlen, und zwar ist die erste negativ und die zweite positiv. Das Polygon \(\mathbf{T}\) ist in \Go{or-fig-FR3_394.10}{Fig. 10} gegeben, wo wieder die stark ausgezogenen Kreise dem Netze der Klassenpolygone (vgl. \Go{or-fig-FR3_309.5}{Fig. 5}, \Go{or-f-FR3-309}{S. 309}) angehören. Der Punkt \(e_1\) liegt bei \(\omega=i\sqrt{3}\), während die beiden Werte \(\omega=\frac{\pm 3+i\sqrt{3}}{2}\) die Ecken \(e_2\) und \(e_2'\) liefern.

\Figs{\OneFig{FR3_394.10}{10}}
\NFolio{FR3}{395}Eine zugehörige einwertige Funktion \(\tau(\omega)\) erklären wir eindeutig durch die Festsetzungen:
\[\tau(i\infty)=0,\quad \tau(0)=\infty,\quad \tau(i\sqrt{3})=1.\]
Dann folgt (vgl. \Go{or-fig-FR3_394.10}{Fig. 10}):
\[\tau\left(\frac{-3}{\omega}\right)=\frac{1}{\tau(\omega)},\quad \tau\left(\frac{\pm 3+i\sqrt{3}}{2}\right)=-1,\]
da \(\tau=-1\) der zweite Fixpunkt der Substitution \(\tau'=\frac{1}{\tau}\) ist. Die drei Zahlen \(a\), \(b\), \(c\) mögen die Bedeutung haben:
\[\begin{gathered}a=-\tau\left(\frac{\pm 1+i\sqrt{3}}{2}\right),\\ b=-\tau(i)-\tau(\pm 1+i),\quad c=\tau(i)\cdot\tau(\pm 1+i),\end{gathered}\]
d. h. in den beiden zugeordneten Randpunkten \(\frac{\pm 1+i\sqrt{3}}{2}\) habe \(\tau(\omega)\) den Wert \(-a\), und die beiden Zahlwerte \(\tau(i)\), \(\tau(\pm 1+i)\) seien die Lösungen der quadratischen Gleichung \((\tau^2+b\tau+c)=0\).

Hier ist \(J(\omega)\) eine rationale Funktion vierten Grades von \(\tau(\omega)\), über deren Werteverteilung man aus der Anordnung der acht Dreiecke in \Go{or-fig-FR3_394.10}{Fig. 10} folgendes abliest: Von den vier Stellen \(J=0\) liegt eine bei \(\tau=-1\), und drei fallen bei \(\tau=-a\) zusammen; die vier Stellen \(J=1\) liegen zu Paaren in den Nullpunkten von \((\tau^2+b\tau+c)\); von den vier Stellen \(J=\infty\) liegen drei bei \(\tau=0\) und eine bei \(\tau=\infty\). Dem entsprechen die beiden Ansätze:
\[\EqKey{or-eq-1005-6}J=\frac{(\tau+1)(\tau+a)^3}{e\tau^3},\quad J-1=\frac{(\tau^2+b\tau+c)^2}{e\tau^3}.\tag{6}\]
Durch Differentiation nach \(\tau\) gelangt man zu der identischen Gleichung:
\[e\tau^4\frac{dJ}{d\tau}=(\tau+a)^2(\tau^2-2a\tau-3a)=(\tau^2+b\tau+c)(\tau^2-b\tau-3c).\]
Sie spaltet sich, da \((\tau+a)\) in \((\tau^2+b\tau+c)\) nicht aufgeht, in die beiden Gleichungen:
\[(\tau+a)^2=\tau^2-b\tau-3c,\quad \tau^2+b\tau+c=\tau^2-2a\tau-3a.\]
Man findet durch Koeffizientenvergleichung:
\[2a=-b,\quad a^2=-3c,\quad 3a=-c,\]
woraus sich \(a=9\), \(b=-18\), \(c=-27\) ergibt. Endlich bestimmt man \(e\), indem man in die zweite Gleichung \Go{or-eq-1005-6}{(6)} einträgt \(\tau=-1\), \(J=0\); es findet sich \(e=64\) und damit das Ergebnis:
\[\EqKey{or-eq-1005-7}J:(J-1):1=(\tau+1)(\tau+9)^3:(\tau^2-18\tau-27)^2:64\tau^3.\tag{7}\]

Zur Berechnung \emph{der Klasseninvariante für \(D=-12\)} trägt man \(\omega=i\sqrt{3}\), \(\tau=1\) ein und findet:
\[\EqKey{or-eq-1006-8}j(i\sqrt{3})=12^3J(i\sqrt{3})=2^4\cdot 3^3\cdot 5^3=54000.\tag{8}\] \NFolio{FR3}{396}Beim zweiten Ansatz hat man die beiden Ausdrücke:
\[\begin{aligned}64\left(J(\omega)-1\right)&=\frac{(\tau^2-18\tau-27)^2}{\tau^3},\\ 64\left[J\left(\frac{\omega}{3}\right)-1\right]&=\frac{(27\tau^2+18\tau-1)^2}{\tau}\end{aligned}\]
einander gleich zu setzen. Die hieraus hervorgehende Gleichung:
\[27\tau^3+17\tau^2+17\tau+27=0\]
liefert mit ihrer Wurzel:
\[\tau=\frac{5+8i\sqrt{11}}{3^3},\quad \tau+1=-\left(\frac{1+i\sqrt{11}}{3}\right)^3\]
durch Eintragung in \Go{or-eq-1005-7}{(7)} \emph{die Klasseninvariante für \(D=-11\)}:
\[\EqKey{or-eq-1006-9}j\left(\frac{-1+i\sqrt{11}}{2}\right)=12^3J\left(\frac{-1+i\sqrt{11}}{2}\right)=-2^{15}=-32768.\tag{9}\]

III. \Sp{Transformationsgrad} \(s=4\). Hier kommen als neu hinzu die drei Klasseninvarianten:
\[j\left(\frac{-1+i\sqrt{15}}{2}\right),\quad j\left(\frac{-1+i\sqrt{15}}{4}\right),\quad j(2i),\]
von denen die ersten beiden zur Diskriminante \(D=-15\) und die dritte zur Diskriminante \(D=-16\) gehören. Das wie üblich ausgestattete Transformationspolygon ist in \Go{or-fig-FR3_396.11}{Fig. 11} gegeben, wo die beiden unteren Halbkreise aufeinander bezogen sind und ebenso die beiden geraden Seiten. Der Punkt \(e_1\) gibt \(\omega=2i\), während \(e_2\) und \(e_2'\) die Werte \(\omega=\mp 1+i\) liefern. Zusammengesetzte Transformationsgrade sind immer viel leichter zu behandeln als primzahlige, weil man sich auf die Teilergrade stützen kann. Man fixiere eine einwertige Funktion \(\tau(\omega)\) durch die Bestimmungen:
\[\tau(i\infty)=0,\quad \tau(0)=\infty,\quad \tau(2i)=\frac{1}{2},\]
wobei man beachte, daß \(\tau(2i)\) den einen Fixpunkt der Substitution \(W\) liefert (vgl. \Go{or-fig-FR3_396.11}{Fig. 11}). Für die Substitution \(W\) und den anderen Fixpunkt findet man dann:
\[\tau\left(\frac{-4}{\omega}\right)=\frac{1}{4\tau(\omega)},\quad \tau(\pm 2)=-\frac{1}{2}.\]

\Figs{\OneFig{FR3_396.11}{11}}
Nun ist die bei \(s=2\) benutzte Funktion \(\tau\), die zur Unterscheidung jetzt \(\tau_2\) genannt werde, im Polygon \(\mathbf{T}\) zweiwertig, also eine rationale Funktion zweiten Grades von \(\tau\). Ihre beiden Nullpunkte (\(\omega=i\infty\)) \NFolio{FR3}{397}liegen bei \(\tau=0\) vereint, während die beiden Pole (\(\omega=0\) und \(\omega=\pm 2\)) sich bei \(\tau=\infty\) und \(\tau=-\frac{1}{2}\) finden. Somit gilt der Ansatz:
\[\tau_2=\frac{c\tau^2}{2\tau+1},\]
wo der Koeffizient \(c\) noch zu bestimmen ist. Einem endlichen Werte \(\tau_2\) entsprechen im allgemeinen zwei verschiedene Werte \(\tau\). Nur für \(\tau_2=-1\), den beiden aufeinander bezogenen Randpunkten \(e_2\) und \(e_2'\) von \(\mathbf{T}\) entsprechend, werden die beiden zugehörigen Werte \(\tau\) einander gleich, so daß die Gleichung \(c\tau^2+2\tau+1=0\) zusammenfallende Wurzeln hat. Somit ist \(c=1\), so daß die Darstellung gilt:
\[\tau_2=\frac{\tau^2}{2\tau+1}.\]
Trägt man aber diesen Ausdruck von \(\tau_2\) in die zwischen \(J\) und \(\tau_2\) bestehende Gleichung \Go{or-eq-999-2}{(2)} ein, so folgt für \(J\) als rationale Funktion sechsten Grades von \(\tau\):
\[\EqKey{or-eq-1009-10}J:(J-1):1=(\tau^2+8\tau+4)^3:(\tau^3-15\tau^2-24\tau-8)^2:27\tau^4(2\tau+1).\tag{10}\]

Setzt man in diese Gleichung \(\omega=2i\), \(\tau=\frac{1}{2}\) ein, so ergibt sich \emph{die Klasseninvariante für \(D=-16\)}:
\[j(2i)=12^3J(2i)=2^3\cdot 3^3\cdot 11^3.\tag{11}\]
Beim zweiten Ansatz hat man sich zunächst vermittelst der Transformation \(W\) den Ausdruck von \(J\left(\frac{\omega}{4}\right)\) in \(\tau\) zu berechnen und diesen mit dem Ausdruck von \(J(\omega)\) in \(\tau\) gleich zu setzen. Man gelangt so zu der Gleichung:
\[(64\tau^3+32\tau^2+\tau)^3=8(\tau^2+8\tau+4)^3,\]
die stark reduzibel ist, da sie die Klasseninvarianten der vier Diskriminanten \(-16\), \(-15\), \(-12\) und \(-7\) liefert. Wir spalten erstlich die beiden Gleichungen:
\[\EqKey{or-eq-1010-12}\left\{\begin{aligned}64\tau^3+32\tau^2+\tau&=2(\tau^2+8\tau+4),\\ 64\tau^3+32\tau^2+\tau&=2\varrho(\tau^2+8\tau+4)\end{aligned}\right.\tag{12}\]
ab, unter \(\varrho\) eine der beiden komplexen dritten Einheitswurzeln verstanden. Aus der ersten Gleichung \Go{or-eq-1010-12}{(12)} muß sich, der Diskriminante \(-16\) entsprechend, der Linearfaktor \((2\tau-1)\) abspalten; in der Tat findet man:
\[(2\tau-1)(32\tau^2+31\tau+8)=0.\]
Die beiden komplexen Wurzeln sind:
\[\tau=\frac{-31\pm 3i\sqrt{7}}{64}=\frac{1}{32}\left(\frac{1\mp i\sqrt{7}}{2}\right)^8,\]
die zu der bereits bekannten Klasseninvariante \Go{or-eq-1001-5}{(5)} für \(D=-7\) zurückführen. Auch aus der zweiten Gleichung \Go{or-eq-1010-12}{(12)}:
\[64\tau^3+(32-2\varrho)\tau^2+(1-16\varrho)\tau-8\varrho=0\]
wird sich ohne neue Adjunktionen der zu \(D=-12\) gehörende Linearfaktor abspalten lassen, und in der Tat hat man folgende Zerlegung:
\[(2\tau-\varrho^2)(32\tau^2-17\varrho\tau+8\varrho^2)=0.\] \NFolio{FR3}{398}Der Linearfaktor führt zu der schon bekannten Klasseninvariante für \(D=-12\) zurück. Die beiden noch fehlenden Wurzeln:
\[\tau=\frac{17\pm 7i\sqrt{15}}{64}\varrho=\frac{1}{32}\left(\frac{1\mp i\sqrt{15}}{2}\right)^4\varrho\]
liefern \emph{die beiden Klasseninvarianten für \(D=-15\)}:
\[\EqKey{or-eq-1010-13}\left\{\begin{aligned}j\left(\frac{-1+i\sqrt{15}}{2}\right)&=-3^3\cdot 5\sqrt{5}\left(\frac{1+\sqrt{5}}{2}\right)^2(4+\sqrt{5})^3,\\ j\left(\frac{-1+i\sqrt{15}}{4}\right)&=+3^3\cdot 5\sqrt{5}\left(\frac{1-\sqrt{5}}{2}\right)^2(4-\sqrt{5})^3.\end{aligned}\right.\tag{13}\]
Wie es sein muß, sind beide reell, die erste negativ und die zweite positiv. Die Klassengleichung selbst lautet:
\[j^2+3^3\cdot 5^2\cdot 283j-3^6\cdot 5^3\cdot 11^3=0.\]

\Figs{\OneFig{FR3_398.12}{12}}
IV. \Sp{Transformationsgrad} \(s=5\). Hier ist das Klassenpolygon \(\overline{\mathbf{C}}\) ein Viereck mit drei rechten Winkeln und einem Winkel \(0\). Das Transformationspolygon \(\mathbf{T}\) wird, wie \Go{or-fig-FR3_398.12}{Fig. 12} zeigt, von vier um \(\omega=i\) herumgelagerten Vierecken dieser Art gebildet. Die beiden Ecken \(e_3\) und \(e_3'\) im Netze der Klassenpolygone, gelegen bei \(\omega=\mp 2+i\), sind Fixpunkte elliptischer Substitutionen, die auch schon in der Transformationsgruppe enthalten sind. Die beiden Ecken \(e_4\) und \(e_5\), gelegen bei \(\omega=i\sqrt{5}\) und \(\omega=\frac{5+i\sqrt{5}}{2}\), liefern die beiden Klassen der Diskriminante \(D=-20\).

Eine Funktion \(\tau(\omega)\) des Transformationspolygons \(\mathbf{T}\) wählt man hier am zweckmäßigsten so, daß:
\[\tau(i\infty)=\infty,\quad \tau(0)=0\]
ist, und daß \(\tau(\omega)\) auf der reellen\Sic{195} \(\omega\)-Achse reell und positiv wird. Diese Funktion ist dann freilich nur erst bis auf einen reellen positiven Faktor bestimmt, über den wir in folgender Art verfügen können: Jedenfalls wird \(\tau(\omega)\) auf den beiden von \(\omega=0\) ausziehenden Randkreisen, die einander zugeordnet sind, reell und negativ. Nehmen wir an, daß die beiden Werte, die \(\tau(\omega)\) in den Punkten \(e_1(e_1')\) und \(e_2(e_2')\) annimmt, die Lösungen der quadratischen Gleichung \(\tau^2+\alpha\tau+a=0\) sind, so sind \(\alpha\) und \(a\) reell und positiv. Durch Aufnahme eines reellen positiven Faktors in \(\tau\) kann man dann erreichen, daß \(\alpha=10\) wird. Nehmen wir weiter an, daß die beiden Werte \(\tau(\pm 2+i)\) (vgl. \Go{or-fig-FR3_398.12}{Fig. 12}) die Wurzeln der Gleichung \(\tau^2+b\tau+c=0\) sind, und die beiden Werte \(\tau(i)\) und \NFolio{FR3}{399}\(\tau(\pm 1+i)\) diejenigen der Gleichung \(\tau^2+d\tau+e=0\), so gelangen wir in üblicher Weise zu den Ansätzen:
\[J=\frac{(\tau^2+10\tau+a)^3}{f\tau},\quad J-1=\frac{(\tau^2+b\tau+c)(\tau^2+d\tau+e)^2}{f\tau}.\]
Man hat nur noch zu beachten, daß von den sechs Stellen \(J=\infty\) fünf bei \(\tau=\infty\) zusammenfallen, während die sechste bei \(\tau=0\) liegt.

Aus diesen beiden Ansätzen für \(J\) ergibt sich durch Differentiation nach \(\tau\) die identische Gleichung:
\[\begin{gathered}\frac{1}{5}f\tau^2\frac{dJ}{d\tau}=(\tau^2+10\tau+a)^2\left(\tau^2+4\tau-\frac{a}{5}\right)\\ =(\tau^2+d\tau+e)\left(\tau^4+\frac{4b+3d}{5}\tau^3+\frac{3c+2bd+e}{5}\tau^2+\frac{cd}{5}\tau-\frac{ce}{5}\right).\end{gathered}\]
Da die beiden Faktoren \((\tau^2+10\tau+a)\) und \((\tau^2+d\tau+e)\) keinen Linearfaktor gemein haben, so ist der erste Faktor links mit dem zweiten Faktor rechts identisch und der zweite Faktor links mit dem ersten Faktor rechts. Die Koeffizientenvergleichung ergibt die sechs Gleichungen:
\[\begin{gathered}d=4,\quad 5e=-a,\quad ce=-5a^2,\quad cd=100a,\quad 4b+3d=100,\\ 3c+2bd+e=500+10a.\end{gathered}\]
Die ersten fünf Gleichungen liefern \(b=22\), \(c=25a\), \(d=4\), \(e=-\frac{1}{5}a\), womit aus der letzten Gleichung \(a=5\) folgt. Durch Lösung der Gleichung \(\tau^2+22\tau+125=0\) gewinnt man:
\[\tau(\mp 2+i)=-11\pm 2i.\]
Da diese beiden Werte durch die Transformation \(W\) von \(\mathbf{T}\) in sich ausgetauscht werden, so hat man
\[\tau\left(\frac{-5}{\omega}\right)=\frac{125}{\tau(\omega)}.\]
Endlich müssen \(\tau=-11+2i\) und \(J=1\) zusammengehörige Werte sein, woraus man als Wert des letzten unbekannten Koeffizienten \(f=12^3\) erhält. Die Darstellung von \(J\) als rationale Funktion von \(\tau\) ist:
\[\EqKey{or-eq-1014-14}\begin{aligned}J:(J-1):1&=(\tau^2+10\tau+5)^3\\ &:(\tau^2+22\tau+125)(\tau^2+4\tau-1)^2:12^3\tau.\end{aligned}\tag{14}\]

Durch Eintragung der beiden Werte:
\[\tau(i\sqrt{5})=5\sqrt{5},\quad \tau\left(\frac{\mp 5+i\sqrt{5}}{2}\right)=-5\sqrt{5}\]
ergeben sich \emph{die beiden Klasseninvarianten für \(D=-20\)}:
\[j(i\sqrt{5}),\quad j\left(\frac{-1+i\sqrt{5}}{2}\right)=\pm 2^6\cdot 5\sqrt{5}\left(\frac{1\pm\sqrt{5}}{2}\right)^3(3\pm 2\sqrt{5})^3.\tag{15}\]

\NFolio{FR3}{400}Bei Durchführung des zweiten Ansatzes arbeitet man am besten mit dem Ausdruck von \((J-1)\) in \(\tau\). Man hat (unter Hinzunahme der Substitution \(W\)) die Gleichungen zu lösen:
\[\begin{gathered}\frac{(\tau^2+22\tau+125)(\tau^2+4\tau-1)^2}{\tau}=\frac{(\tau'^2+22\tau'+125)(\tau'^2+4\tau'-1)^2}{\tau'},\\ \tau\tau'=125,\end{gathered}\]
die für \(\tau\) allein zu:
\[\tau^4(\tau^2+4\tau-1)^2(\tau^2+22\tau+125)=(\tau^2-500\tau-15625)^2(\tau^2+22\tau+125)\]
führen. Die beiden letzten Faktoren dürfen fortbleiben, da sie (vgl. \Go{or-fig-FR3_398.12}{Fig. 12}) zu \(D=-4\) zurückführen. Es verbleiben die beiden biquadratischen Gleichungen:
\[\tau^2(\tau^2+4\tau-1)\pm(\tau^2-500\tau-15625)=0,\]
die sich so spalten:
\[\begin{array}{lrl}D=-20, & \tau^2-125=0, & \tau=\pm 5\sqrt{5},\\ D=-19, & \tau^2-14\tau+125=0, & \tau=7\pm 2i\sqrt{19},\\ D=-16, & \tau^2+4\tau+125=0, & \tau=-2\pm 11i,\\ D=-11, & \tau^2+18\tau+125=0, & \tau=-9\pm 2i\sqrt{11}.\end{array}\]
Als neu kommt hier hinzu \emph{die Klasseninvariante für \(D=-19\)}:
\[\EqKey{or-eq-1016-16}j\left(\frac{-1+i\sqrt{19}}{2}\right)=-2^{15}\cdot 3^3;\tag{16}\]
die übrigen Werte \(\tau\) liefern nur Bestätigungen bereits bekannter Ergebnisse.

V. \Sp{Transformationsgrad} \(s=6\). Dieser Grad soll hier nur erst zur Berechnung der beiden Klasseninvarianten \(j(i\sqrt{6})\) und \(j\left(i\frac{\sqrt{6}}{2}\right)\) benutzt werden, die zur Diskriminante \(D=-24\) gehören. Die Diskriminante \(D=-23\) ist leichter vom Grade \(s=23\) aus zugänglich. Das Transformationspolygon ist bereits in \Go{or-fig-FR3_306.2}{Fig. 2} (\Go{or-f-FR3-306}{S. 306}) gegeben, wobei das Dreiecksnetz mit der Horizontalschraffierung gilt; die unteren Spitzen liegen bei \(\omega=0\), \(\pm 2\) und \(\pm 3\). Die Ecken des Klassenpolygons bei \(\omega=i\sqrt{6}\) und \(\omega=\frac{\mp 12+i\sqrt{6}}{5}\) liefern die beiden Klassen für \(D=-24\).

Die Funktion \(\tau(\omega)\) des Polygons \(\mathbf{T}\) soll hier durch die Festsetzungen:
\[\tau(i\infty)=0,\quad \tau(0)=\infty,\quad \tau(\pm 3)=-4\]
bestimmt werden. Diese Funktion ist dann auf der imaginären Achse reell und positiv, auf der gesamten Berandung von \(\mathbf{T}\) reell und negativ. Setzt man also \(\tau(\pm 2)=-a\), so ist \(a\) reell und positiv. Die bei \(s=3\) benutzte Funktion \(\tau\) soll zur Unterscheidung \(\tau_3\) genannt werden. \Go{or-fig-FR3_306.2}{Fig. 2} belehrt uns darüber, daß von den drei Stellen mit \(\tau_3=\infty\) eine bei \(\tau=\infty\) (\(\omega=0\)) liegt, während die beiden anderen bei \(\tau=-4\) \NFolio{FR3}{401}(\(\omega=\pm 3\)) zusammenfallen. Von den drei Nullpunkten liegen zwei bei \(\tau=0\) (\(\omega=i\infty\)), während sich die\Sic{196} dritte bei \(\tau=-a\) (\(\omega=\pm 2\)) findet. Es gilt also der Ansatz:
\[\tau_3=\frac{\tau^2(\tau+a)}{b(\tau+4)^2}.\]
Die drei Stellen mit \(\tau_3=-1\) fallen bei \(\omega=\frac{\mp 3+i\sqrt{3}}{2}\) zusammen. Die Gleichung:
\[\tau^2(\tau+a)+b(\tau+4)^2=0\]
hat also eine dreifache Wurzel. Hieraus bestimmt sich sofort \(a=\frac{9}{2}\), \(b=\frac{27}{2}\). Der Ausdruck von \(\tau_3\) in \(\tau\) ist also:
\[\EqKey{or-eq-1018-17}\tau_3=\frac{\tau^2(2\tau+9)}{27(\tau+4)^2}.\tag{17}\]
Die Substitution \(\omega'=\frac{-6}{\omega}\) transformiert \(\tau\) in \(\tau'=c\cdot\tau^{-1}\), wo \(c\) leicht bestimmbar ist. Es werden nämlich die Punkte \(\omega=\mp 2\) und \(\omega=\pm 3\) durch diese Substitution \(W\) ausgetauscht, so daß auch die beiden Werte \(\tau=-4\) und \(\tau=-\frac{9}{2}\) getauscht werden. Somit ist \(c=18\):
\[\tau'=\frac{18}{\tau},\]
und man findet mit Benutzung von \Go{or-eq-1018-17}{(17)}:
\[\begin{aligned}\tau(i\sqrt{6})&=3\sqrt{2},&\quad \tau\left(\frac{\mp 12+i\sqrt{6}}{5}\right)&=-3\sqrt{2},\\ \tau_3(i\sqrt{6})&=3-2\sqrt{2},&\quad \tau_3\left(\frac{\mp 12+i\sqrt{6}}{5}\right)&=\tau_3\left(\frac{i\sqrt{6}}{2}\right)=3+2\sqrt{2}.\end{aligned}\]
Die Eintragung dieser Werte von \(\tau_3\) in \Go{or-eq-1005-7}{(7)} ergibt \emph{die beiden Klasseninvarianten für \(D=-24\)}:
\[\left\{\begin{aligned}j(i\sqrt{6})&=2^6\cdot 3^3(1+\sqrt{2})^2(5+2\sqrt{2})^3,\\ j\left(\frac{i\sqrt{6}}{2}\right)&=2^6\cdot 3^3(1-\sqrt{2})^2(5-2\sqrt{2})^3.\end{aligned}\right.\tag{18}\]

VI. \Sp{Transformationsgrad} \(s=7\). Das Polygon \(\mathbf{T}\) dieses Falles ist bereits in \Go{or-fig-FR3_307.3}{Fig. 3} (\Go{or-f-FR3-307}{S. 307}) angegeben, wo wieder die horizontal schraffierten Dreiecke gelten. Das Klassenpolygon \(\mathbf{C}\) ist ein Kreisbogenviereck der Winkel \(\frac{\pi}{2}\), \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(0\). Die Ecken \(\omega=i\sqrt{7}\) und \(\omega=\frac{\mp 7+i\sqrt{7}}{2}\) liefern die beiden Klassen für \(D=-28\) und \(D=-7\). Die Ecken \(\omega=\frac{\mp 5+i\sqrt{3}}{2}\) sind Fixpunkte auch schon in der Transformationsgruppe \(\mathfrak{T}\) enthaltener Substitutionen, so daß je die beiden von diesen Ecken ausziehenden Polygonseiten aufeinander bezogen \NFolio{FR3}{402}sind. Ebenso sind die beiden von \(\omega=0\) ausziehenden Seiten einander zugeordnet.

Für eine zu \(\mathbf{T}\) gehörende Funktion \(\tau(\omega)\) schreiben wir \(\tau(i\infty)=\infty\) und \(\tau(0)=0\) vor; auch möge sie auf der imaginären \(\omega\)-Achse reell und positiv sein. Sie ist dann bis auf einen reellen positiven Faktor bestimmt. Über letzteren verfügen wir ähnlich wie bei \(s=5\). Jedenfalls sind die Werte \(\tau\left(\frac{\mp 1+i\sqrt{3}}{2}\right)\) und \(\tau\left(\frac{\mp 3+i\sqrt{3}}{2}\right)\) reell und negativ. Der fragliche Faktor wird bestimmt sein, wenn wir vorschreiben, daß diese beiden Werte die Wurzeln der Gleichung:
\[\tau^2+5\tau+c=0\]
sind. Weiter seien die beiden Werte \(\tau\left(\frac{\mp 5+i\sqrt{3}}{2}\right)\) die Wurzeln von:
\[\tau^2+a\tau+b=0,\]
und endlich seien die vier Werte:
\[\tau(i),\quad \tau(\mp 1+i),\quad \tau(-3+i)=\tau(-2+i),\quad \tau(3+i)=\tau(2+i)\]
die Wurzeln der biquadratischen Gleichung:
\[\tau^4+d\tau^3+e\tau^2+f\tau+g=0.\]

Hier ist \(J\) eine rationale Funktion achten Grades von \(\tau\). Von den acht Stellen mit \(J=\infty\) fallen sieben bei \(\tau=\infty\) zusammen, während eine bei \(\tau=0\) liegt. \Go{or-fig-FR3_307.3}{Fig. 3} liefert demnach die beiden Ansätze:
\[\begin{aligned}J&=\frac{(\tau^2+a\tau+b)(\tau^2+5\tau+c)^3}{h\tau},\\ J-1&=\frac{(\tau^4+d\tau^3+e\tau^2+f\tau+g)^2}{h\tau}.\end{aligned}\]
Man berechne aus beiden Formeln \(\frac{dJ}{d\tau}\) und setze die Ergebnisse gleich. So folgt die identische Gleichung:
\[\begin{gathered}(\tau^2+5\tau+c)^2(7\tau^4+(6a+20)\tau^3+(15a+5b+c)\tau^2+10b\tau-bc)\\ =(\tau^4+d\tau^3+e\tau^2+f\tau+g)(7\tau^4+5d\tau^3+3e\tau^2+f\tau-g).\end{gathered}\]
Da die beiden ersten Faktoren links und rechts keinen Linearfaktor gemein haben können, so ist der siebenfache erste Faktor links mit dem zweiten Faktor rechts identisch und der siebenfache erste Faktor rechts mit dem zweiten Faktor links. Dies ergibt für die noch unbekannten Koeffizienten die Gleichungen:
\[\begin{array}{rrrr}5d=70, & 3e=175+14c, & f=70c, & g=-7c^2,\\ 6a+20=7d, & 15a+5b+c=7e, & 10b=7f, & bc=-7g,\end{array}\]
die folgende Werte dieser Koeffizienten ergeben:
\[a=13,\quad b=49,\quad c=1,\quad d=14,\quad e=63,\quad f=70,\quad g=-7.\]
Den letzten unbekannten Koeffizienten \(h\) bestimmt man leicht aus der gleichfalls identischen Gleichung:
\[h\tau=(\tau^2+a\tau+b)(\tau^2+5\tau+c)^3-(\tau^4+d\tau^3+e\tau^2+f\tau+g)^2\] \NFolio{FR3}{403}mit Benutzung der Werte \(a\), \(b\), \(\cdots\) zu \(h=1728\). Die Darstellung von \(J\) als rationale Funktion achten Grades von \(\tau\) ist also:
\[\EqKey{or-eq-1021-19}\begin{aligned}J:(J-1):1&=(\tau^2+13\tau+49)(\tau^2+5\tau+1)^3\\ &:(\tau^4+14\tau^3+63\tau^2+70\tau-7)^3\Sic{197}:1728\tau.\end{aligned}\tag{19}\]
Für die Wirkung der Transformation \(W\) auf \(\tau\) haben wir wieder den Ansatz \(\tau'=c\cdot\tau^{-1}\). Da die beiden der Gleichung \(\tau^2+13\tau+49=0\) genügenden Werte \(\tau\) durch \(W\) ausgetauscht werden, so ist \(c=49\):
\[\tau\left(\frac{-4}{\omega}\Sic{198}\right)=\frac{49}{\tau(\omega)}.\]

Zur Berechnung der beiden Invarianten \(j(i\sqrt{7})\) und \(j\left(\frac{-1+i\sqrt{7}}{2}\right)\) hat man demnach \(\tau=\pm 7\) in \Go{or-eq-1021-19}{(19)} einzutragen und erhält als \emph{Klasseninvarianten für \(D=-28\)} und \(D=-7\):
\[j(i\sqrt{7})=3^3\cdot 5^3\cdot 17^3,\quad j\left(\frac{-1+i\sqrt{7}}{2}\right)=-3^3\cdot 5^3,\tag{20}\]
womit sich das Ergebnis \Go{or-eq-1001-5}{(5)} bestätigt.

Auch der zweite Ansatz ist hier leicht durchführbar. Wir bilden die auf \(\tau\) umgerechnete Gleichung \(j(\omega)-j\left(\frac{-7}{\omega}\right)=0\) und lassen den zu \(D=-3\) führenden Faktor \((\tau^2+13\tau+49)\) fort. Wir erhalten:
\[\tau^6(\tau^2+5\tau+1)^3=(\tau^2+5\cdot 7^2\tau+7^4)^3\]
und hieraus, unter \(\varrho\) eine der beiden komplexen dritten Einheitswurzeln verstanden:
\[\begin{aligned}\tau^2(\tau^2+5\tau+1)&=\tau^2+5\cdot 7^2\tau+7^4,\\ \tau^2(\tau^2+5\tau+1)&=\varrho(\tau^2+5\cdot 7^2\tau+7^4).\end{aligned}\]
Die erste Gleichung hat die Lösungen:
\[\tau=\pm 7,\quad \tau=\frac{-5\pm 3i\sqrt{19}}{2}\]
und führt zu den schon erledigten Diskriminanten \(D=-28\) und \(D=-19\). Die zweite Gleichung:
\[\tau^4+5\tau^3+(1-\varrho)\tau^2-5\cdot 7^2\varrho\tau-7^4\varrho=0\]
führt zu den Diskriminanten \(D=-27\), \(-24\) und \(-12\) und ist entsprechend ohne neue Adjunktionen in die drei Gleichungen spaltbar:
\[\tau=8+5\varrho,\quad \tau=-3+5\varrho,\quad \tau^2-10\varrho^2\tau+49\varrho=0.\]
Die dritte Gleichung, bei deren Lösung sich als neue Irrationalität \(\sqrt{2}\) einfindet, ergibt die Klasseninvarianten für \(D=-24\). Der zweite Wert \(\tau\) liefert \(j=2^4\cdot 3^3\cdot 5^3\), den wir unter \Go{or-eq-1006-8}{(8)} als Klasseninvariante für \(D=-12\) erkannten. Also bleibt für \(D=-27\) nur der erste Wert; er ergibt als \emph{Klasseninvariante für \(D=-27\)}:
\[\EqKey{or-eq-1023-21}j\left(\frac{-1+3i\sqrt{3}}{2}\right)=-2^{15}\cdot 3\cdot 5^3.\tag{21}\]

\Figs{\OneFig{FR3_404.13}{13}}
\NFolio{FR3}{404}VII. \Sp{Transformationsgrad} \(s=9\). Das Transformationspolygon für \(s=9\) ist in \Go{or-fig-FR3_404.13}{Fig. 13} dargestellt. Es zerfällt in vier Klassenpolygone \(\overline{\mathbf{C}}\), die Kreisbogenvierecke mit zwei rechten Winkeln und zwei Winkeln \(0\) sind. Je die beiden von \(\omega=i\infty\), \(0\), \(+3\) und \(-3\) ausziehenden Randkreise sind einander zugeordnet. Der Punkt \(\omega=3i\) und die beiden zusammengehörigen Ecken \(\frac{\mp 9+3i}{2}\) (letztere in der Figur durch \(e\) bezeichnet) liefern die beiden Klassen mit \(D=-36\). Die schraffierten Dreiecke sind Abbilder der positiven \(\tau_3\)-Halbebene, die freien solche der negativen \(\tau_3\)-Halbebene. Eines der drei Abbilder der positiven \(\tau_3\)-Halbebene und eines der negativen \(\tau_3\)-Halbebene erscheinen durch die Klassenteilung zerstückt.

Die Klasseninvarianten \(j(3i)\), \(j\left(\frac{-1+3i}{2}\right)\) sind hier sehr leicht berechenbar. Wie man aus der Figur abliest\Fn{Man vergleiche \Go{or-fig-FR3_404.13}{Fig. 13} mit \Go{or-fig-FR3_394.10}{Fig. 10} (\Go{or-f-FR3-394}{S. 394}).}, liefert \(\mathbf{T}\) über der \(\tau_3\)-Ebene eine \Sp{Riemann}sche Fläche mit drei Blättern und zwei dreiblättrigen Verzweigungspunkten, die bei:
\[\tau_3(i\infty)=0\text{ und }\tau_3\left(\frac{\mp 3+i\sqrt{3}}{2}\right)=-1\]
gelegen sind; letztere Stelle entspricht den beiden mit \(a\) und \(b\) bezeichneten, aufeinander bezogenen Randpunkten von \(\mathbf{T}\). Eine geeignete Funktion \(\tau(\omega)\) für dies Polygon hat man also in:
\[\tau=-1+\sqrt[3]{\frac{\tau_3+1}{\tau_3}},\quad \tau_3=\frac{1}{\tau(\tau^2+3\tau+3)}\]
mit der Vorschrift, daß die Kubikwurzel auf der imaginären \(\omega\)-Achse reell genommen werden soll. Aus der Werteverteilung von \(\tau_3\) (vgl. \Go{or-f-FR3-395}{S. 395}) liest man für diese Funktion \(\tau(\omega)\) ab:
\[\begin{gathered}\tau(i\infty)=\infty,\quad \tau(0)=0,\\ \tau(-3)=-1+\varrho=\frac{-3+i\sqrt{3}}{2},\quad \tau(+3)=-1+\varrho^2=\frac{-3-i\sqrt{3}}{2}.\end{gathered}\]
Da die beiden letzten Werte durch die Transformation \(W\) ausgetauscht werden, so hat diese die Gestalt:
\[\tau\left(\frac{-9}{\omega}\right)=\frac{3}{\tau(\omega)}.\]
Daraus berechnet man sofort:
\[\tau(3i)=\sqrt{3},\quad \tau\left(\frac{-9+3i}{2}\right)=-\sqrt{3},\] \NFolio{FR3}{405}sowie für \(\tau_3(\omega)\):
\[\tau_3(3i)=\frac{1}{9+6\sqrt{3}},\quad \tau_3\left(\frac{-9+3i}{2}\right)=\frac{1}{9-6\sqrt{3}}.\]
Die Eintragung dieser beiden Werte in \Go{or-eq-1005-7}{(7)} führt zu den \emph{beiden Klasseninvarianten für \(D=-36\)}:
\[j(3i),\quad j\left(\frac{-1+3i}{2}\right)=\pm 2^4\cdot 3\sqrt{3}(1\pm\sqrt{3})^4(1\pm 2\sqrt{3})^3(2\pm 3\sqrt{3})^3.\tag{22}\]

VIII. \Sp{Transformationsgrad} \(s=10\). Dieser Grad ist nicht mehr ganz so einfach wie die voraufgehenden, dafür aber methodisch bemerkenswert und ergebnisreich. Eine etwas ausführlichere Behandlung mag demnach am Platze sein.

1. \emph{Beschreibung des Polygons.} Das aus \(18\) Dreieckspaaren bestehende Transformationspolygon \(\mathbf{T}\) ist in \Go{or-fig-FR3_405.14}{Fig. 14} dargestellt. Es ist, abgesehen von den beiden geraden Seiten, von sechs Halbkreisen begrenzt, die die reelle \(\omega\)-Achse in den Punkten \(0\), \(\pm 2\), \(\pm 4\), \(\pm 5\) erreichen. Es besteht wie immer aus vier Klassenpolygonen \(\overline{\mathbf{C}}\), die einzeln Kreisbogenfünfecke mit drei rechten Winkeln und zwei Winkeln \(0\) sind. Bei Herstellung von \(\mathbf{T}\) aus vier vollständigen Polygonen \(\overline{\mathbf{C}}\) ist, wie man sieht, an zwei Stellen eine Zerstückung der Dreiecke des zunächst genannten aus \(18\) vollen Dreieckspaaren bestehenden Polygons \(\mathbf{T}\) zu vollziehen.

\Figs{\OneFig{FR3_405.14}{14}}
Die Seiten und Ecken des links oben liegenden Klassenpolygons bezeichnen wir wie in \Go{or-fig-FR3_405.14}{Fig. 14} durch \(s_1\), \(s_2\), \(\cdots\), \(e_1\), \(e_2\), \(\cdots\) Die Seiten liefern folgende fünf erzeugende Spiegelungen der erweiterten Klassengruppe:
\[\begin{gathered}(\overline{S}_1),\quad \omega'=-\overline{\omega};\quad (\overline{S}_2),\quad \omega'=\frac{10}{\overline{\omega}};\quad (\overline{S}_3),\quad \omega'=\frac{10\overline{\omega}+30}{-3\overline{\omega}-10};\\ (\overline{S}_4),\quad \omega'=\frac{9\overline{\omega}+40}{-2\overline{\omega}-9};\quad (\overline{S}_5),\quad \omega'=-\overline{\omega}+10\Sic{199}.\end{gathered}\]
Die Spiegelungen \(\overline{S}_2\) und \(\overline{S}_3\), deren Symmetriekreise durch:
\[(s_2),\quad \xi^2+\eta^2=10;\quad (s_3),\quad 3(\xi^2+\eta^2)+20\xi+30=0\] \NFolio{FR3}{406}gegeben sind, sind zum Unterschied von den drei anderen noch nicht in der erweiterten Modulgruppe enthalten. Die Ecken \(e_1\), \(e_2\), \(\cdots\) sind an folgenden Stellen \(\omega\) gelegen:
\[\begin{gathered}(e_1),\quad \omega=i\sqrt{10};\quad (e_2),\quad \omega=-3+i;\quad (e_3),\quad \omega=\frac{-30+i\sqrt{10}}{7};\\ (e_4),\quad \omega=-5;\quad (e_5),\quad \omega=i\infty.\end{gathered}\]
Die Ecken \(e_1\) und \(e_3\) gehören noch nicht zur Modulgruppe; sie liefern die repräsentierenden Formen \((1, 0, 10)\) und \((7, 60, 130)\) für die beiden Formklassen der Diskriminante \(D=-40\). Die letzte Form ist mit der reduzierten Form \((2, 0, 5)\) äquivalent.

Auch die Zuordnung der Randkurven des Polygons \(\mathbf{T}\) ist sofort angebbar, wobei man zweckmäßig zur ursprünglichen Gestalt von \(\mathbf{T}\) mit den \(18\) unzerteilten Dreieckspaaren zurückgeht. Man hat zunächst die beiden parabolischen Substitutionen:
\[(\overline{S}_5\cdot\overline{S}_1),\quad \omega'=\omega+10;\quad (\overline{S}_2\cdot\overline{S}_5\cdot\overline{S}_1\cdot\overline{S}_2),\quad \omega'=\frac{\omega}{\omega+1},\]
die je die beiden von den Ecken \(\omega=i\infty\) und \(\omega=0\) ausziehenden Seiten aufeinander beziehen. Es folgen die beiden elliptischen Substitutionen der Periode \(2\):
\[(\overline{S}_2\cdot\overline{S}_3),\quad \omega'=\frac{3\omega+10}{-\omega-3};\quad (\overline{S}_1\cdot\overline{S}_2\cdot\overline{S}_3\cdot\overline{S}_1),\quad \omega'=\frac{3\omega-10}{\omega-3},\]
deren Fixpunkte \((\mp 3+i)\) von den Ecken \(e_2\) und \(e_2'\) geliefert werden. Endlich bleibt noch die hyperbolische Substitution:
\[(\overline{S}_1\cdot\overline{S}_4),\quad \omega'=\frac{9\omega+40}{2\omega+9},\]
die die Seite \(s_4\) in die symmetrische Seite \(s_4'\) überführt.

Die letzteren Angaben sind grundlegend für die folgende algebraische Untersuchung. Man beachte vor allem, daß die vier Ecken bei \(\omega=\pm 2\) und \(\omega=\pm 4\) in einem Eckenzyklus zusammenhängen, an dem \emph{fünf} Dreieckspaare beteiligt sind. Ebenso bilden die beiden Ecken bei \(\omega=\pm 5\) einen Zyklus mit \emph{zwei} Dreieckspaaren. Aus diesen Verhältnissen schließt man auf die Ordnungen des Verschwindens und Unendlichwerdens der bei \(s=2\) und \(s=5\) benutzten Funktionen \(\tau_2(\omega)\) und \(\tau_5(\omega)\) in den Polygonspitzen.

2. \emph{Konstruktion der Funktion \(\tau(\omega)\).} Die Funktion \(\tau(\omega)\) des Grades \(s=10\) werde durch die Festsetzungen:
\[\tau(i\infty)=\infty,\quad \tau(0)=0,\quad \tau(i\sqrt{10})=\sqrt{5}\]
mit positiv genommener Wurzel eindeutig erklärt. Die zum Grade \(10\) gehörende Substitution \(W\) hat dann die Gestalt:
\[\tau\left(\frac{-10}{\omega}\right)=\frac{5}{\tau(\omega)},\]
und es ist, falls man:
\[\tau(\pm 2)=\tau(\pm 4)=-a,\quad \tau(\pm 5)=\frac{-5}{a}\] \NFolio{FR3}{407}schreibt, \(a\) eine reelle positive Zahl. Die beiden oben eingeführten zu \(s=2\) und \(s=5\) gehörenden Funktionen \(\tau_2(\omega)\) und \(\tau_5(\omega)\) gehören auch zur Transformationsgruppe des Grades \(10\) und sind also rationale Funktionen von \(\tau(\omega)\), und zwar die erste vom sechsten und die zweite vom dritten Grade. Durch Einlagerung der in den \Go{or-fig-FR3_393.9}{Fig. 9} (\Go{or-f-FR3-393}{S. 393}) und 12 (\Go{or-f-FR3-398}{S. 398}) dargestellten Polygone für \(s=2\) und \(s=5\) in \Go{or-fig-FR3_405.14}{Fig. 14} stellt man leicht folgendes fest: Fünf Nullpunkte von \(\tau_2\) liegen bei \(\tau=\infty\), einer bei \(\tau=-\frac{5}{a}\), während fünf Pole bei \(\tau=-a\) und einer bei \(\tau=0\) liegt. Zwei Nullpunkte von \(\tau_5\) fallen bei \(\tau=-\frac{5}{a}\) zusammen, einer liegt bei \(\tau=0\); endlich liegen zwei Pole bei \(\tau=\infty\) und einer bei \(\tau=-a\). Man hat also die beiden Ansätze:
\[\EqKey{or-eq-1033-23}\tau_2(\omega)=\frac{b(a\tau+5)}{\tau(\tau+a)^5},\quad \tau_5(\omega)=\frac{c\tau(a\tau+5)^2}{\tau+a}.\tag{23}\]

Um die unbekannten Zahlen \(a\), \(b\), \(c\) auf möglichst kurzem Wege zu bestimmen, machen wir wiederholt von der Substitution \(W\) und den entsprechenden, durch \(W_2\) und \(W_5\) zu bezeichnenden Substitutionen der Grade \(2\) und \(5\) Gebrauch, deren Wirkung oben zu:
\[\tau_2\left(\frac{-2}{\omega}\right)=\frac{1}{\tau_2(\omega)},\quad \tau_5\left(\frac{-5}{\omega}\right)=\frac{125}{\tau_5(\omega)}\]
festgestellt wurde. Weiter wird eine Annäherungsrechnung für \(\lim J=\infty\) durchgeführt, wobei die Formeln \Go{or-eq-999-2}{(2)} und \Go{or-eq-1014-14}{(14)} zugrunde zu legen sind. Indem man den Punkt \(\omega=i\infty\) approximiert, ist es noch einfacher, sich der Entwicklungsgröße \(q\) zu bedienen, wobei man sich zu erinnern hat, daß das Anfangsglied der Entwicklung von \(J\) gegeben ist durch:
\[J=12^{-3}q^{-2}.\]

Zunächst findet man aus \Go{or-eq-1033-23}{(23)} durch Ausübung der Transformation \(W\):
\[\tau_2\left(\frac{-10}{\omega}\right)=\frac{b\tau^5(\tau+a)}{(a\tau+5)^5},\quad \tau_5\left(\frac{-10}{\omega}\right)=\frac{125c(\tau+a)^2}{\tau^2(a\tau+5)}\tag{24}\]
und hieraus durch Vermittlung von \(W_2\) und \(W_5\):
\[\EqKey{or-eq-1035-25}\frac{1}{\tau_2\left(\frac{\omega}{5}\right)}=\frac{b\tau^5(\tau+a)}{(a\tau+5)^5},\quad \tau_5\left(\frac{\omega}{2}\right)=\frac{\tau^2(a\tau+5)}{c(\tau+a)^2}.\tag{25}\]
Das Produkt der beiden zweiten Gleichungen \Go{or-eq-1033-23}{(23)} und \Go{or-eq-1035-25}{(25)} liefert:
\[\tau_5(\omega)\tau_5\left(\frac{\omega}{2}\right)=\left(\frac{\tau(a\tau+5)}{\tau+a}\right)^3.\]
Aus \Go{or-eq-1014-14}{(14)} und der eben gewonnenen Gleichung folgt für \(\lim q=0\), \(\lim\tau=\infty\):
\[\EqKey{or-eq-1035-26}\tau_5(\omega)=q^{-\frac{2}{5}},\quad \tau_5\left(\frac{\omega}{2}\right)=q^{-\frac{1}{5}},\quad a\tau=q^{-\frac{1}{5}}.\tag{26}\] \NFolio{FR3}{408}Also ergibt die zweite Gleichung \Go{or-eq-1033-23}{(23)}:
\[\tau_5(\omega)=q^{-\frac{2}{5}}=c(a\tau)^2=cq^{-\frac{2}{5}},\quad c=1.\]
Weiter folgt aus den beiden ersten Gleichungen \Go{or-eq-1033-23}{(23)} und \Go{or-eq-1035-25}{(25)}:
\[\frac{1}{\tau_2(\omega)\tau_2\left(\frac{\omega}{5}\right)}=\left(\frac{\tau(\tau+a)}{a\tau+5}\right)^6.\]
Aus dieser Gleichung und aus \Go{or-eq-999-2}{(2)} aber findet man für \(\lim q=0\):
\[\frac{1}{\tau_2(\omega)}=\frac{1}{4^3}q^{-1},\quad \frac{1}{\tau_2\left(\frac{\omega}{5}\right)}=\frac{1}{4^3}q^{-\frac{1}{5}},\quad \frac{1}{4^6}q^{-\frac{6}{5}}=\left(\frac{\tau}{a}\right)^6.\]
Bei Benutzung der letzten Gleichung \Go{or-eq-1035-26}{(26)} ergibt sich \(a^{12}=2^{12}\), also \(a=2\), da \(a\) reell und positiv ist. Mit Benutzung dieses Ergebnisses folgt endlich aus \Go{or-eq-1033-23}{(23)} und der letzten Gleichung \Go{or-eq-1035-26}{(26)} für \(\lim q=0\):
\[2b=\tau_2(\omega)\tau(\omega)^5=2^6q\cdot\frac{1}{2^5}q^{-1},\quad b=1.\]
Die Darstellung der Funktionen \(\tau_2\) und \(\tau_5\) in dem \(\tau(\omega)\) des Grades \(10\) ist:
\[\tau_2(\omega)=\frac{2\tau+5}{\tau(\tau+2)^5},\quad \tau_5(\omega)=\frac{\tau(2\tau+5)^2}{\tau+2},\tag{27}\]
und man findet durch Eintragung des Ausdrucks von \(\tau_2\) in \Go{or-eq-999-2}{(2)} die folgende Darstellung von \(J(\omega)\) als rationale Funktion \(18^{\text{ten}}\) Grades von \(\tau(\omega)\):
\[\EqKey{or-eq-1035-28}27J=\frac{\left(4\tau(\tau+2)^5+2\tau+5\right)^3}{\tau(2\tau+5)^2(\tau+2)^5}.\tag{28}\]

3. \emph{Berechnung der Klasseninvarianten.} Zur Ausübung des ersten Ansatzes hat man \(\tau=\pm\sqrt{5}\) einzutragen und erhält die \emph{beiden Klasseninvarianten der Diskriminante \(D=-40\)}:
\[\left\{\begin{aligned}j(i\sqrt{10})&=2^6\cdot 3^3\cdot 5\sqrt{5}(+2+\sqrt{5})^2(+4+3\sqrt{5})^3,\\ j\left(\frac{1}{2}i\sqrt{10}\right)&=2^6\cdot 3^3\cdot 5\sqrt{5}(-2+\sqrt{5})^2(-4+3\sqrt{5})^3.\end{aligned}\right.\tag{29}\]
Entsprechend der allgemeinen Theorie ist zur Trennung der beiden Geschlechter die Adjunktion von \(\sqrt{5}\) erforderlich.

Der zweite Ansatz führt mit Rücksicht auf die Gestalt der Transformation \(W\) von \Go{or-eq-1035-28}{(28)} aus zur Gleichung:
\[\begin{gathered}\tau^9(8\tau^7+100\tau^6+520\tau^5+1440\tau^4+2240\tau^3+1860\tau^2+660\tau+25)^3\\ =(\tau^7+132\tau^6+1860\tau^5+11200\tau^5\Sic{200}+36000\tau^3+65000\tau^2\\ +62500\tau+25000)^3.\end{gathered}\]
Diese Gleichung zerfällt zunächst durch Ziehen der Kubikwurzel in die beiden Gleichungen zehnten Grades:
\[\begin{gathered}8\tau^{10}+100\tau^9+520\tau^8+1439\tau^7+2108\tau^6-10540\tau^4\\ -35975\tau^3-65000\tau^2-62500\tau-25000=0,\\ 8\tau^{10}+100\tau^9+520\tau^8+(1440-\varrho)\tau^7+(2240-132\varrho)\tau^6\\ +(1860-1860\varrho)\tau^5+(660-11200\varrho)\tau^4+(25-36000\varrho)\tau^3\\ -65000\varrho\tau^2-62500\varrho\tau+25000\Sic{201}\varrho=0,\end{gathered}\] \NFolio{FR3}{409}wo in der zweiten Gleichung \(\varrho\) eine komplexe dritte Wurzel der Einheit ist. Diese Gleichungen sind entsprechend den Diskriminanten:
\[D=-40,\quad -39,\quad -36,\quad -31,\quad -24,\quad -15,\quad -4\]
weiter reduzibel. Zur Auffindung der Teilgleichungen benutzt man zweckmäßig zunächst den \(\tau_2\) entsprechenden Ansatz:
\[\tau_2(\omega)-\tau_2\left(\frac{-10}{\omega}\right)=\frac{2\tau+5}{\tau(\tau+2)^5}-\frac{\tau^5(\tau+2)}{(2\tau+5)^5}=0,\]
woraus man nach kurzer Zwischenrechnung die sechs Gleichungen gewinnt:
\[\begin{array}{rr}\tau^2=5, & \tau^2+4\tau+5=0,\\ \tau^2+2(1-\varrho)\tau-5\varrho=0, & \tau^2+2(2+\varrho)\tau+5(1+\varrho)=0,\\ \tau^2+2(1+\varrho)\tau+5\varrho=0, & \tau^2-2\varrho\tau-5(1+\varrho)=0.\end{array}\]
Ein weiterer Ansatz wird von \(\tau_5\) geliefert:
\[\tau_5(\omega)-\tau_5\left(\frac{-10}{\omega}\right)=\frac{\tau(2\tau+5)^2}{\tau+2}-\frac{125(\tau+2)^2}{\tau^2(2\tau+5)},\]
woraus die Teilgleichungen hervorgehen:
\[\tau^2=5,\quad 2\tau^2+5(1-\varrho)\tau-10\varrho=0,\quad 2\tau^2+5(2+\varrho)\tau+10(1+\varrho)=0.\]
Die beiden reellen Teilgleichungen zweiten Grades sind Bestandteile der reellen Gleichung zehnten Grades und führen zu den Diskriminanten \(D=-40\) und \(-4\). Nach ihrer Fortnahme verbleibt die Gleichung sechsten Grades:
\[8\tau^6+68\tau^5+248\tau^4+607\tau^3+1240\tau^2+1700\tau+1000=0.\]
Diese Gleichung gestattet die Transformation \(W\) in sich und führt demnach zu einer kubischen Gleichung für die zum Klassenpolygon gehörende einwertige Funktion \(v(\omega)\), die man am zweckmäßigsten durch:
\[\EqKey{or-eq-1037-30}v=2\left(\tau+\frac{5}{\tau}\right),\quad 2\tau^2-v\tau+10=0\tag{30}\]
erklärt. Diese kubische Gleichung ist:
\[v^3+17v^2+64v-73=0,\]
die zu den drei Klasseninvarianten der Diskriminante \(D=-31\) hinführt. Indessen sehen wir hier von weiteren Rechnungen ab, da diese Diskriminante unten leichter zugänglich sein wird.

Die zweite Gleichung zehnten Grades zerfällt ohne neue Adjunktionen in drei quadratische und eine biquadratische Gleichung. Die drei quadratischen Gleichungen führen zu den Diskriminanten \(D=-36\), \(-24\) und \(-15\):
\[\begin{array}{lrl}D=-36, & \tau^2+2(1+\varrho)\tau+5\varrho=0, & \tau=(1\pm 2i)\varrho^2,\\ D=-24, & \tau^2+2(1-\varrho)\tau-5\varrho=0, & \tau=(\pm\sqrt{2}-i\sqrt{3})\varrho^2,\\ D=-15, & 2\tau^2+5(1-\varrho^2)\tau-10\varrho^2=0, & \tau=\frac{\pm\sqrt{5}+5i\sqrt{3}}{4}\varrho.\end{array}\]
Die Eintragung dieser Werte \(\tau\) in \Go{or-eq-1035-28}{(28)} bestätigt die obigen Angaben über die Klasseninvarianten dieser drei Diskriminanten.

\NFolio{FR3}{410}Es verbleibt allein der Fall \(D=-39\), wo man zwei Geschlechter und vier Klassen hat, die durch die reduzierten Formen:
\[(1, 1, 10),\quad (3, 3, 4),\quad (2, 1, 5).\quad (2, -1, 5)\]
repräsentierbar sind. Nur die beiden ersten sind ambig und zum Hauptgeschlecht gehörig, während die beiden letzten entgegengesetzt sind. Von den vier Klasseninvarianten:
\[j\left(\frac{-1+i\sqrt{39}}{2}\right),\quad j\left(\frac{-3+i\sqrt{39}}{6}\right),\quad j\left(\frac{\mp 1+i\sqrt{39}}{4}\right)\]
sind also die beiden ersten reell und negativ, während die beiden letzten konjugiert komplex sind. Zu ihrer Berechnung hat man zunächst aus der Gleichung zehnten Grades den noch nicht behandelten Bestandteil:
\[\EqKey{or-eq-1039-31}4\tau^4+(14-10\varrho)\tau^3-(23+46\varrho)\tau^2-(120+50\varrho)\tau-100=0.\tag{31}\]
Die komplexe dritte Einheitswurzel \(\varrho\) ist hinderlich. Um sie tunlichst lange zu meiden, multipliziere man \Go{or-eq-1039-31}{(31)} mit der konjugierten Gleichung, wodurch man zunächst eine Gleichung achten Grades:
\[\begin{gathered}16\tau^8+152\tau^7+436\tau^6-70\tau^5-2073\tau^4\\ -350\tau^3+10900\tau^2+19000\tau+10000=0\end{gathered}\]
erhält. Diese Gleichung liefert, auf die in \Go{or-eq-1037-30}{(30)} eingeführte Größe \(v\) umgerechnet, die folgende biquadratische Gleichung für \(v\):
\[\EqKey{or-eq-1039-32}v^4+19v^3+29v^2-1175v-5633=0.\tag{32}\]
Man hat hier eine besonders einfache \emph{Resolvente der Klassengleichung für \(D=-39\)} vor sich. Sie muß entsprechend den beiden Geschlechtern nach Adjunktion von \(\sqrt{13}\) (vgl. \Go{or-f-FR3-384}{S. 384}) in zwei quadratische Gleichungen zerfallen, die man in der Tat sofort in der Gestalt:
\[v^2+\frac{19\mp 5\sqrt{13}}{2}v+10\mp 21\sqrt{13}=0\]
feststellt. Die erste Gleichung hat die reellen Wurzeln:
\[v=-\frac{19-5\sqrt{13}}{4}\pm\frac{7+2\sqrt{13}}{2}\sqrt{\frac{-1+\sqrt{13}}{2}}\]
und die zweite die beiden konjugiert komplexen:
\[v=-\frac{19+5\sqrt{13}}{4}\pm i\frac{7-2\sqrt{13}}{2}\sqrt{\frac{1+\sqrt{13}}{2}}.\]

Zur Berechnung der Klasseninvarianten selbst ist natürlich der Gebrauch der komplexen dritten Einheitswurzel unvermeidlich. Nach Adjunktion der zur Trennung der Geschlechter erforderlichen Irrationalität \(\sqrt{13}\) sowie der Quadratwurzel der Diskriminante \(\sqrt{-39}\) ist \(\varrho\) rational bekannt. Man geht so vor, daß man zunächst aus \Go{or-eq-1039-31}{(31)} und \Go{or-eq-1037-30}{(30)} die Gleichungen:
\[\begin{gathered}4\left(\tau^2-\frac{25}{\tau^2}\right)+19\left(\tau-\frac{5}{\tau}\right)-5(1+2\varrho)\left(\tau+\frac{5}{\tau}\right)-23(1+2\varrho)=0,\\ \left(\tau-\frac{5}{\tau}\right)(2v+19)-(1+2\varrho)\left(\frac{5}{2}v+32\Sic{202}\right)=0\end{gathered}\] \NFolio{FR3}{411}folgert. Durch nochmalige Verwendung der Gleichung \Go{or-eq-1037-30}{(30)} ergibt sich für \(\tau\) folgender eindeutige Ausdruck in \(\varrho\) und \(v\):
\[4\tau=v+(1+2\varrho)\frac{5v+46}{2v+19}.\]
Den vier Werten \(v\) entsprechen ebenso viele Werte \(\tau\), deren Eintragung in \Go{or-eq-1035-28}{(28)} die Klasseninvarianten liefert. In den Ausdrücken der beiden reellen Klasseninvarianten tritt natürlich \(\varrho\) nicht mehr auf, so daß \(\sqrt{\frac{-1+\sqrt{13}}{2}}\) als einzige Irrationalität übrigbleibt.

Der Klassenkörper \(\mathfrak{K}\) für \(D=-39\) ist vom Grade \(8\), und er ist, da nicht alle Klassen ambig sind, zugleich der \Sp{Galois}sche Körper der Klassengleichung. Man kann \(\mathfrak{K}\) erklären durch:
\[\mathfrak{K}=\left(\mathfrak{R}, \sqrt{\frac{-1+\sqrt{13}}{2}}, \sqrt{\frac{-1-\sqrt{13}}{2}}\right).\]
Das Produkt der beiden adjungierten Irrationalitäten ist dann \(i\sqrt{3}\), und die Differenz ihrer Quadrate ist gleich \(\sqrt{13}\), womit sich zugleich die Wurzel der Diskriminante als natürliche Irrationalität der Klassengleichung ergibt. Soll \(\mathfrak{K}\) schrittweise über seine reellen Teiler hergestellt werden, so kann man auch schreiben:
\[\mathfrak{K}=\left(\mathfrak{R}, \sqrt{13}, \sqrt{\frac{-1+\sqrt{13}}{2}}, i\sqrt{3}\right).\]

IX. \Sp{Transformationsgrad} \(s=13\). Der höchste Primzahlgrad, der ein Transformationspolygon \(\mathbf{T}\) des Geschlechtes \(0\) hat, ist \(s=13\); \(\mathbf{T}\) hat die in \Go{or-fig-FR3_411.15}{Fig. 15} dargestellte Gestalt und besteht aus \(14\) Dreiecks- paaren. Das Klassenpolygon ist wieder durch starkes Ausziehen des Randes hervorgehoben; es besteht aus zwei Kreisbogenfünfecken mit drei rechten Winkeln, einem Winkel \(\frac{\pi}{3}\) und einem Winkel \(0\). Alle Seiten des einzelnen Fünfecks sind Symmetriekreise von Spiegelungen der erweiterten \NFolio{FR3}{412}Klassengruppe \(\overline{\mathfrak{C}}\). Abgesehen von den beiden in der Figur mit \(s_1\) und \(s_5\) bezeichneten geraden Seiten handelt es sich um die drei Kreise und Spiegelungen:
\[\begin{array}{lrl}(s_2) & \xi^2+\eta^2-13=0, & \omega'=\frac{13}{\overline{\omega}},\\[7pt] (s_3) & 3(\xi^2+\eta^2)+26\xi+52=0, & \omega'=\frac{13\overline{\omega}+52}{-3\overline{\omega}-13},\\[7pt] (s_4) & \xi^2+\eta^2+13\xi+39=0, & \omega'=\frac{13\overline{\omega}+78}{-2\overline{\omega}-13}.\end{array}\]
Die mit \(e_1\) und \(e_4\) bezeichneten Ecken liegen bei \(\omega=i\sqrt{13}\) und \(\omega=\frac{-13+i\sqrt{13}}{2}\) und liefern repräsentierende Formen \((1, 0, 13)\) und \((2, 2, 7)\) für die beiden Formklassen mit \(D=-52\). Die Ecken \(e_2\) und \(e_3\) sind Fixpunkte der in der Gruppe \(\mathfrak{T}\) enthaltenen Substitutionen:
\[\omega'=\frac{4\omega+13}{-\omega-3},\quad \omega'=\frac{5\omega+26}{-\omega-5},\]
die die von den Ecken auslaufenden Seiten von \(\mathbf{T}\) in der durch die Pfeile angedeuteten Weise zusammenordnen. Es gehören ferner die mit den Nummern 1 und 2 bezeichneten Seiten von \(\mathbf{T}\) zusammen und die Seiten 3 und 4; die betreffenden Substitutionen sind:
\[2\to 1,\quad \omega'=\frac{6\omega+13}{-\omega-2};\quad 3\to 4,\quad \omega'=\frac{6\omega-13}{\omega-2}.\]
Im übrigen wird man \Go{or-fig-FR3_411.15}{Fig. 15} leicht verstehen.

\Figs{\OneFig{FR3_411.15}{15}}
Die einwertige Funktion \(\tau(\omega)\) fixieren wir durch die Festsetzungen:
\[\tau(i\infty)=\infty,\quad \tau(0)=0,\quad \tau(i\sqrt{13})=\sqrt{13}.\]
Dann entsprechen den beiden Substitutionen \(W\) und \(\overline{W}\) die Transformationen:
\[\tau'=\frac{13}{\tau},\quad \tau'=\frac{13}{\overline{\tau}},\]
wo \(\overline{\tau}\) zu \(\tau\) konjugiert komplex ist. Die drei Kreissegmente \(s_2\), \(s_3\), \(s_4\) und ihre Spiegelbilder an der imaginären Achse liefern in der \(\tau\)-Ebene den Kreis des Radius \(\sqrt{13}\) um den Nullpunkt \(\tau=0\). Die Folge ist, daß das Produkt der beiden Werte \(\tau\left(\frac{\mp 7+i\sqrt{3}}{2}\right)\), wie auch das Produkt der Werte \(\tau(\mp 5+i)\) gleich \(13\) ist. Diese beiden Wertepaare mögen die Lösungen der reellen quadratischen Gleichungen:
\[\tau^2+\alpha\tau+13=0,\quad \tau^2+a\tau+13=0\] \NFolio{FR3}{413}sein. Die \Go{or-fig-FR3_411.15}{Fig. 15} hat uns auf diese Weise für die Darstellung von \(J\) als rationale Funktion vierzehnten Grades von \(\tau\) zu den Ansätzen geführt:
\[\begin{aligned}J&=\frac{(\tau^2+\alpha\tau+13)(\tau^4+\beta\tau^3+\gamma\tau^2+\delta\tau+\varepsilon)^3}{h\tau},\\ J-1&=\frac{(\tau^2+a\tau+13)(\tau^6+b\tau^5+c\tau^4+d\tau^3+e\tau^2+f\tau+g)^2}{h\tau}.\end{aligned}\]

Die Berechnung der \(13\) unbekannten Koeffizienten gelingt durch die bisher zur Verwendung gekommene Methode. Zunächst gewinnt man für die \(12\) in den Zählern stehenden Koeffizienten \(14\) Gleichungen, aus denen sich unmittelbar \(\varepsilon=1\) und \(g=-1\) ergeben. Die übrigen Koeffizienten erfordern allerdings etwas mehr Rechenaufwand. Diese Rechnung ist zuerst auf Veranlassung von \Sp{Klein} durch J. \Sp{Gierster} durchgeführt\Fn{Vgl. die Angaben bei \Sp{Klein} in den Mathem. Annalen, Bd. 14, S. 143.}. Eine Bestätigung der \Sp{Gierster}schen Rechnung durch Anwendung analytischer Hilfsmittel, die unten besprochen werden sollen, findet man in „E. F.“ II, 424 ff. Die Darstellung von \(J\) als rationale Funktion von \(\tau\) ist:
\[\EqKey{or-eq-1045-33}\begin{aligned}J:(J-1):1&=(\tau^2+5\tau+13)(\tau^4+7\tau^3+20\tau^2+19\tau+1)^3\\ &:(\tau^2+6\tau+13)(\tau^6+10\tau^5+46\tau^4+108\tau^3\\ &\quad +122\tau^2+38\tau-1)^2\\ &:1728\tau.\end{aligned}\tag{33}\]

Durch Eintragung der beiden Werte \(\tau=\pm\sqrt{13}\) gewinnt man nun zunächst \emph{die beiden Klasseninvarianten für \(D=-52\)}:
\[j(i\sqrt{13}),\quad j\left(\frac{-1+i\sqrt{13}}{2}\right)=2^6\cdot 3^3\cdot 5^3\left(\frac{3\pm\sqrt{13}}{2}\right)^3(6\pm\sqrt{13})^3.\tag{34}\]

Den zweiten Ansatz zur Berechnung der Klasseninvarianten knüpft man zweckmäßig an die Gleichung:
\[\left(j(\omega)-12^3\right)-\left[j\left(\frac{-13}{\omega}\right)-12^3\right]=0.\]
Man gewinnt aus \Go{or-eq-1045-33}{(33)} nach Fortnahme des nicht in Betracht kommenden Faktors \((\tau^2+6\tau+13)\) die beiden Gleichungen:
\[\begin{gathered}\tau^{12}+10\tau^{11}+46\tau^{10}+108\tau^9+122\tau^8+38\tau^7-\tau^6\\ =\pm(\tau^6-38\cdot 13\tau^5-122\cdot 13^2\tau^4-108\cdot 13^3\tau^3-46\cdot 13^4\tau^2-10\cdot 13^5\tau-13^6),\end{gathered}\]
die leicht weiter zu behandeln sind. Teilt man durch \(\tau^6\) und nimmt die Gleichung mit dem unteren Zeichen voran, so folgt:
\[\begin{gathered}\left(\tau^6-\frac{13^6}{\tau^6}\right)+10\left(\tau^5-\frac{13^5}{\tau^5}\right)+46\left(\tau^4-\frac{13^4}{\tau^4}\right)+108\left(\tau^3-\frac{13^3}{\tau^3}\right)+122\left(\tau^2-\frac{13^2}{\tau^2}\right)\\ +38\left(\tau-\frac{13}{\tau}\right)=0,\\ \left(\tau^6+\frac{13^6}{\tau^6}\right)+10\left(\tau^5+\frac{13^5}{\tau^5}\right)+46\left(\tau^4+\frac{13^4}{\tau^4}\right)+108\left(\tau^3+\frac{13^3}{\tau^3}\right)+122\left(\tau^2+\frac{13^2}{\tau^2}\right)\\ +38\left(\tau+\frac{13}{\tau}\right)-2=0.\end{gathered}\] \NFolio{FR3}{414}Wir dürfen im ersten Falle von den Lösungen \(\tau=\pm\sqrt{13}\), die zu \(D=-52\) zurückführen, absehen. Erklärt man dann eine zum Klassenpolygon gehörende Funktion \(v(\omega)\) durch:
\[v=\tau+\frac{13}{\tau},\quad \tau^2-v\tau+13=0,\]
so gelangt man zu den beiden Gleichungen fünften und sechsten Grades für \(v\):
\[\begin{gathered}v^5+10v^4-6v^3-282v^2-567v+324=0,\\ v^6+10v^5-32v^4-542v^3-749v^2+4276v+7980=0.\end{gathered}\]
Diese Gleichungen müssen den Diskriminanten \(D=-51\), \(-48\), \(-43\), \(-36\), \(\cdots\) entsprechend im rationalen Körper reduzibel sein. In der Tat stellt man folgende Zerlegungen fest:
\[\begin{gathered}(v+4)(v^2-27)(v^2+6v-3)=0,\\ (v-3)(v+2)(v+5)(v+7)(v^2-v-38)=0.\end{gathered}\]
Man löse alle Teilgleichungen, berechne die zugehörigen \(\tau\) und ordnet diese Werte \(\tau\) auf Grund der auftretenden numerischen Irrationalitäten leicht den Diskriminanten \(D=-51\), \(-48\), \(-43\), \(\cdots\) zu. Abgesehen von Bestätigungen früherer Rechnungen kommen hier neu hinzu die drei Fälle:
\[\begin{array}{lrl}D=-43, & v=3, & \tau=\frac{3\pm i\sqrt{43}}{2},\\[7pt] D=-48, & v^2-27=0, & \tau=\frac{\pm 3\sqrt{3}+5i}{2},\quad \tau=\frac{\pm 3\sqrt{3}-5i}{2},\\[7pt] D=-51, & v^2-v-38=0, & \tau=\frac{-1\pm i\sqrt{51}}{2}\cdot\frac{-1+i\sqrt{3}}{2},\\[7pt] & & \tau=\frac{-1\pm i\sqrt{51}}{2}\cdot\frac{-1-i\sqrt{3}}{2}.\end{array}\]
Hieraus ergeben sich als \emph{die fünf Klasseninvarianten für die Diskriminanten \(D=-43\), \(-48\) und \(-51\)}:
\[\EqKey{or-eq-1047-35}\left\{\begin{aligned}&D=-43,\quad j\left(\frac{-1+i\sqrt{43}}{2}\right)=-2^{18}\cdot 3^3\cdot 5^3,\\ &D=-48,\quad\left\{\begin{aligned}j(2i\sqrt{3})&=3^4\cdot 5^3\cdot\sqrt{3}(2+\sqrt{3})^5(+4+3\sqrt{3})^3(-1+\sqrt{3})^4,\\ j\left(\frac{2i\sqrt{3}}{3}\right)&=3^4\cdot 5^3\cdot\sqrt{3}(2-\sqrt{3})^5(-4+3\sqrt{3})^3(+1+\sqrt{3})^4,\end{aligned}\right.\\ &D=-51,\quad\left\{\begin{aligned}j\left(\frac{-1+i\sqrt{51}}{2}\right)&=-2^{14}\cdot 3^3(4+\sqrt{17})\Sic{203}\left(\frac{1+\sqrt{17}}{2}\right)^2\frac{3+\sqrt{17}}{2},\\ j\left(\frac{-3+i\sqrt{51}}{6}\right)&=-2^{14}\cdot 3^3(-4+\sqrt{17})\Sic{204}\left(\frac{1-\sqrt{17}}{2}\right)^2\frac{-3+\sqrt{17}}{2}.\end{aligned}\right.\end{aligned}\right.\tag{35}\]

X. \Sp{Transformationsgrad} \(s=25\). Der höchste Grad, bei dem das Geschlecht des Transformationspolygons \(\mathbf{T}\) gleich \(0\) ist, ist \(s=25\). \NFolio{FR3}{415}Dieses Polygon \(\mathbf{T}\) ist in \Go{or-fig-FR3_415.16}{Fig. 16} dargestellt. Der Einfachheit halber gibt die Figur nur die linke Hälfte des Polygons, der man also ihr Spiegelbild bezüglich der imaginären \(\omega\)-Achse noch anzufügen hat. Den mit Nummern 1, 2, \(\cdots\) bezeichneten Seiten mögen rechts als symmetrisch die Seiten \(1'\), \(2'\), \(\cdots\) entsprechen \(\mathbf{T}\) setzt sich aus fünf Transformationspolygonen des Grades \(s=5\) zusammen (vgl. \Go{or-fig-FR3_398.12}{Fig. 12}, \Go{or-f-FR3-398}{S. 398}); die schraffierten Kreisbogenvierecke sind Abbilder der positiven \(\tau_5\)-Halbebene.

\Figs{\OneFig{FR3_415.16}{16}}
Das in der Figur in üblicher Weise hervorgehobene Klassenpolygon \(\overline{\mathbf{C}}\) ist ein Kreisbogensechseck mit drei Winkeln \(0\) und drei rechten Winkeln. Die drei Winkel \(0\) liegen in den Spitzen \(\omega=i\infty\), \(\omega=-10\) und \(\omega=-5\). Von den drei anderen Ecken liegen \(e_1\) und \(e_2\) bei \(\omega=5i\) und \(\omega=\frac{-25+5i}{2}\); sie liefern die repräsentierenden Formen \((1, 0, 25)\) und \((2, 50, 325)\) für die beiden Klassen der Diskriminante \(D=-100\). Die letzte Ecke \(e_3\) liegt bei \(\omega=-7+i\) und stellt den Fixpunkt der auch schon in der Transformationsgruppe \(\mathfrak{T}\) enthaltenen Substitution:
\[\omega'=\frac{7\omega+50}{-\omega-7}\]
dar. Die Seiten des Klassenpolygons \(\overline{\mathbf{C}}\) sind, abgesehen von den beiden Geraden, in der Figur durch \(s_1\), \(s_2\), \(s_3\), \(s_4\) bezeichnet; ihre Gleichungen und die zugehörigen Spiegelungen sind gegeben durch:
\[\begin{array}{lrl}(s_1), & \xi^2+\eta^2=25, & \overline{V}_1(\omega)=\frac{25}{\overline{\omega}},\\[7pt] (s_2), & \xi^2+\eta^2+25\xi+150=0, & \overline{V}_2(\omega)=\frac{25\overline{\omega}+300}{-2\overline{\omega}-25},\\[7pt] (s_3), & 3(\xi^2+\eta^2)+50\xi+200=0, & \overline{V}_3(\omega)=\frac{25\overline{\omega}+200}{-3\overline{\omega}-25},\\[7pt] (s_4), & 2(\xi^2+\eta^2)+25\xi+75=0, & \overline{V}_4(\omega)=\frac{25\overline{\omega}+150}{-4\overline{\omega}+25}\Sic{205}.\end{array}\]

Die Zusammenordnung der Randkurven von \(\mathbf{T}\) ist in der Figur zum Teil durch Pfeile angedeutet. Neben den elliptischen Substitutionen der Fixpunkte \((\mp 7+i)\) und der parabolischen Substitution \(\omega'=\omega+25\) \NFolio{FR3}{416}kommen noch fünf parabolische Substitutionen der Fixpunkte \(-10\), \(-5\), \(0\), \(5\), \(10\) in Betracht. Die ersten drei sind gegeben durch:
\[\overline{V}_2\left(\overline{V}_3(\omega)\right)=\frac{11\omega+100}{-\omega-9},\quad \overline{V}_4\left(\overline{V}_1(\omega)\right)=\frac{6\omega+25}{-\omega-4},\quad \omega'=\frac{\omega}{\omega+1}.\]
Die mit Nummern bezeichneten Seiten gehören in folgender Art zusammen:
\[\begin{aligned}1&\to 4,\quad \omega'=\frac{2\omega+25}{-\omega-12};&\quad 2&\to 3,\quad \omega'=\frac{3\omega+25}{-\omega-8};\\ 1'&\to 4',\quad \omega'=\frac{2\omega-25}{\omega-12};&\quad 2'&\to 3',\quad \omega'=\frac{3\omega-25}{\omega-8}.\end{aligned}\]

Grundlegend ist nun die Tatsache, daß das Klassenpolygon einer nochmaligen Erweiterung fähig ist. In der Tat wird das Sechseck \(\overline{\mathbf{C}}\) durch die elliptische Substitution der Periode \(3\):
\[\EqKey{or-eq-1052-36}\omega'=\frac{10\omega+75}{-\omega-5}\tag{36}\]
mit dem in der Figur markierten Fixpunkt \(\omega=\frac{-15+5i\sqrt{3}}{2}\) in sich transformiert; die Ecken \(e_1\), \(e_2\), \(e_3\) und ebenso die Spitzen \(i\infty\), \(-10\), \(-5\) werden dabei zyklisch permutiert\Fn{Derartige nochmalige Erweiterungen der Klassengruppe finden sich allgemein bei den zusammengesetzten Graden und werden weiterhin vielfach benutzt. Das in \Go{or-fig-FR3_405.14}{Fig. 14} dargestellte Klassenpolygon für \(s=10\) ist durch eine Spiegelung erweiterungsfähig, deren Symmetriekreis und Gestalt durch: \[\xi^2+\eta^2+10\xi+20=0.\quad \omega'=\frac{5\overline{\omega}+20}{-\overline{\omega}-5}\] gegeben sind. Entsprechendes stellt man leicht an den Klassenpolygonen für \(s=6\) und \(s=4\) fest. Nach einer persönlichen Mitteilung hat sich E. \Sp{Bessel-Hagen} mit dieser Erweiterung der Klassengruppen bei zusammengesetzten Graden \(s\) allgemein beschäftigt.}.

Man führe nun eine Funktion \(\tau(\omega)\) des Transformationspolygons durch die Festsetzungen ein:
\[\begin{gathered}\tau(i\infty)=\infty,\quad \tau(0)=0,\\ \tau\left(\frac{-25}{\omega}\right)=\frac{5}{\tau(\omega)},\quad \tau(5i)=\sqrt{5},\quad \tau\left(\frac{-25+5i}{2}\right)=-\sqrt{5}.\end{gathered}\]
Im Anschluß hieran wird eine Funktion \(v(\omega)\) des Klassenpolygons durch:
\[\EqKey{or-eq-1053-37}v(\omega)=\tau(\omega)+\frac{5}{\tau(\omega)},\quad \tau^2-v\tau+5=0\tag{37}\]
erklärt, für die man dann die Eckenwerte hat:
\[v(5i)=2\sqrt{5},\quad v\left(\frac{-25+5i}{2}\right)=-2\sqrt{5},\quad v(i\infty)=\infty.\]
Diese Funktion erfährt nun gegenüber \Go{or-eq-1052-36}{(36)} selbst eine elliptische Substitution der Periode \(3\). Würden wir \(v\) independent einführen, jedoch \NFolio{FR3}{417}nur so, daß das zur Linken der imaginären \(\omega\)-Achse gelegene Klassenpolygon \(\overline{\mathbf{C}}\) ein Abbild der positiven \(v\)-Halbebene ist, und daß \(v(i\infty)=\infty\) ist, so könnte man \(v\) dadurch fixieren, daß man entsprechend \Go{or-eq-1052-36}{(36)} für \(v\) eine beliebig wählbare elliptische Substitution der Periode \(3\) vorschreibt. Um aber das in \Go{or-eq-1053-37}{(37)} bereits gewählte \(v\) zu erreichen, hat man die \(v\)-Substitution so zu bestimmen, daß sie den Wert \(v=2\sqrt{5}\) in \(-2\sqrt{5}\) überführt. Dies findet in einfachster Weise statt, falls man für die \(v\)-Substitution die Fixpunkte \(v=\frac{-5\pm i\sqrt{15}}{2}\) und damit die Gestalt:
\[\EqKey{or-eq-1053-38}v'=\frac{(5+\sqrt{5})v+20}{-2v-(5-\sqrt{5})}\tag{38}\]
vorschreibt\Fn{Die im Texte angegebenen Bedingungen für die \(v\)-Substitution lassen allerdings noch einen Koeffizienten dieser Substitution unbestimmt. Daß es sich aber um die Substitution \Go{or-eq-1053-38}{(38)} bei dem in \Go{or-eq-1053-37}{(37)} ausgewählten \(v\) handelt, zeigt die weitere Rechnung, die zu richtigen Formeln der Transformation fünften Grades zurückführt.}.

Hieraus ergibt sich folgende weitere Werteverteilung:
\[v(-10)=-\frac{5+\sqrt{5}}{2},\quad v(-5)=-\frac{5-\sqrt{5}}{2},\quad v(-7+i)=-2.\]
Die vier Werte von \(\tau\) in den Polygonspitzen \(\pm 5\), \(\pm 10\) sind hiernach die Wurzeln der Gleichung:
\[\left(\tau+\frac{5}{\tau}+\frac{5+\sqrt{5}}{2}\right)\left(\tau+\frac{5}{\tau}+\frac{5-\sqrt{5}}{2}\right)=0,\]
oder umgerechnet:
\[\tau^4+5\tau^3+15\tau^2+25\tau+25=0.\]

Die bei \(s=5\) benutzte Funktion \(\tau_5(\omega)\) ist eine ganze Funktion fünften Grades von \(\tau\), die neben \(\tau=0\) die vier Wurzeln der vorstehenden Gleichung zu Nullpunkten hat. Also gilt der Ansatz:
\[\tau_5(\omega)=c\tau(\tau^4+5\tau^3+15\tau^2+25\tau+25),\]
wo \(c\) eine reelle positive Konstante ist. Zur Bestimmung von \(c\) wendet man die Substitution \(\omega'=\frac{-25}{\omega}\) an und benutzt das \Go{or-f-FR3-399}{S. 399} festgestellte Verhalten von \(\tau_5\) gegenüber der Substitution \(\omega'=\frac{-5}{\omega}\). Es ergibt sich:
\[\frac{1}{\tau_5\left(\frac{\omega}{5}\right)}=\frac{c}{\tau^5}(\tau^4+5\tau^3+15\tau^2+25\tau+25),\]
wo bei Nichtangabe eines Arguments stets \(\omega\) als solches zu lesen ist. Für \(\lim\omega=i\infty\) hat man angenähert:
\[\tau_5(\omega)=c\tau(\omega)^5,\quad \tau_5\left(\frac{\omega}{5}\right)=\frac{\tau(\omega)}{c},\] \NFolio{FR3}{418}woraus sich ergibt:
\[\tau_5(\omega)=c^6\tau_5\left(\frac{\omega}{5}\right)^5.\]
Zufolge \Go{or-eq-1014-14}{(14)} \Go{or-f-FR3-399}{S. 399} aber gilt weiter angenähert:
\[\tau_5(\omega)=q^{-\frac{2}{5}},\text{ also }c^6=1,\quad c=1.\]
Die Darstellung der bei \(s=5\) benutzten Funktion \(\tau_5\) im jetzigen \(\tau\) ist:
\[\EqKey{or-eq-1055-39}\tau_5(\omega)=\tau(\tau^4+5\tau^3+15\tau^2+25\tau+25).\tag{39}\]

Da man für \(\omega=-7+i\):
\[v(-7+i)=2\Sic{206},\quad \tau=-1+2i\]
hat, so berechnet man weiter:
\[\tau_5(-7+i)=\tau^3\left(v+\frac{5+\sqrt{5}}{2}\right)\left(v+\frac{5-\sqrt{5}}{2}\right)=-11+2i.\]
Da dieser Wert zufolge \Go{or-eq-1014-14}{(14)} \Go{or-f-FR3-399}{S. 399} zutrifft, so bestätigt sich damit die Substitution \Go{or-eq-1053-38}{(38)}. Indem man endlich den Ausdruck von \(\tau_5\) in \(\tau\) in die Gleichung \Go{or-eq-1014-14}{(14)} \Go{or-f-FR3-399}{S. 399} einträgt, gewinnt man als Ausdruck von \(J\) in der zu \(s=25\) gehörenden Funktion \(\tau\):
\[\begin{aligned}J:(J-1):1&=(\tau^{10}+10\tau^9+55\tau^8+200\tau^7+525\tau^6+1010\tau^5\\ &\quad +1425\tau^4+1400\tau^3+875\tau^2+250\tau+5)^3\\ &:(\tau^2+2\tau+5)(\tau^4+4\tau^3+9\tau^2+10\tau+5)^2(\tau^{10}\\ &\quad +10\tau^9+55\tau^8+200\tau^7+525\tau^6+1004\tau^5\\ &\quad +1395\tau^4+1310\tau^3+725\tau^2+100\tau-1)^2\\ &:1728\tau(\tau^4+5\tau^3+15\tau^2+25\tau+25).\end{aligned}\tag{40}\]

Bei der Berechnung der Klasseninvarianten des Grades \(s=25\) bedienen wir uns der Vermittlung der Funktion \(\tau_5\), deren Ausdruck in \(\tau\) durch \Go{or-eq-1055-39}{(39)} gegeben ist und in der sich \(j\) in der Gestalt:
\[\EqKey{or-eq-1057-41}j=\frac{(\tau_5^2+10\tau_5+5)^3}{\tau_5}\tag{41}\]
darstellt. Die Invarianten \(j(5i)\) und \(j\left(\frac{-1+5i}{2}\right)\) werden vom ersten Ansatz geliefert, indem man \(\tau=\pm\sqrt{5}\) setzt. Man findet:
\[\tau_5=125(2+\sqrt{5})=5^3\left(\frac{1+\sqrt{5}}{2}\right)^3\]
und gewinnt \emph{die beiden Klasseninvarianten für \(D=-100\)}:
\[j(5i),\quad j\left(\frac{-1+5i}{2}\right)=2^6\cdot 3^3\left(\frac{1\pm\sqrt{5}}{2}\right)^{12}(4\pm\sqrt{5})^3(8\mp\sqrt{5})^3(3\pm 4\sqrt{5})^3.\tag{42}\] \NFolio{FR3}{419}Weit ergiebiger ist wieder der zweite Ansatz \(j(\omega)-j\left(\frac{-25}{\omega}\right)=0\), der für \(\tau\) die Gleichung \(54^{\text{sten}}\) Grades liefert:
\[\begin{aligned}&(\tau^{18}+10\tau^{17}+55\tau^{16}+200\tau^{15}+525\tau^{14}+1010\tau^{13}+1425\tau^{12}+1400\tau^{11}\\ &\quad +875\tau^{10}+250\tau^9+5\tau^8)^3=(\tau^{10}+250\tau^9+5\cdot 875\tau^8+5^2\cdot 1400\tau^7\\ &\quad +5^3\cdot 1425\tau^6+5^4\cdot 1010\tau^5+5^5\cdot 525\tau^4+5^6\cdot 200\tau^3+5^7\cdot 55\tau^2\\ &\quad +5^8\cdot 10\tau+5^9)^3.\end{aligned}\]
Durch Ausziehen der Kubikwurzeln rechts und links gelangt man zu drei Gleichungen \(18^{\text{ten}}\) Grades, von denen sich die mit reellen Koeffizienten leicht weiter behandeln läßt. Sie nimmt nach Division durch \(\tau^9\) die folgende Gestalt an:
\[\begin{gathered}\left(\tau^9-\frac{5^9}{\tau^9}\right)+10\left(\tau^8-\frac{5^8}{\tau^8}\right)+55\left(\tau^7-\frac{5^7}{\tau^7}\right)+200\left(\tau^6-\frac{5^6}{\tau^6}\right)+525\left(\tau^5-\frac{5^5}{\tau^5}\right)\\ +1010\left(\tau^4-\frac{5^4}{\tau^4}\right)+1425\left(\tau^3-\frac{5^3}{\tau^3}\right)+1400\left(\tau^2-\frac{5^2}{\tau^2}\right)+875\left(\tau-\frac{5}{\tau}\right)=0.\end{gathered}\]
Der Bestandteil \(\tau^2-5=0\) dieser Gleichung kommt nicht mehr in Betracht, da er zur Diskriminante \(D=-100\) zurückführt. Der andere Bestandteil nimmt nach Einführung von \(v\) auf Grund von \Go{or-eq-1053-37}{(37)} die Gestalt an:
\[v^8+10v^7+20v^6-100v^5-475v^4-490v^3+550v^2+1300v+624=0.\]
Die linke Seite dieser Gleichung ist im rationalen Körper in sechs Faktoren zerlegbar:
\[(v+1)(v+2)(v+3)(v+4)(v^2-2)(v^2-13)=0.\]
Die den einzelnen Wurzeln \(v\) entsprechenden Werte \(\tau\) und \(\tau_5\) sind:
\[\begin{array}{llll}\text{1.} & v=-1, & \tau=\frac{-1\pm i\sqrt{19}}{2}, & \tau_5=7\mp 2i\sqrt{19}=\tau^3,\\[7pt] \text{2.} & v=-2, & \tau=-1\pm 2i, & \tau_5=-11\pm 2i=-\tau^3,\\ \text{3.} & v=-3, & \tau=\frac{-3\pm i\sqrt{11}}{2}, & \tau_5=-9\mp 2i\sqrt{11}=-\tau^3,\\[7pt] \text{4.} & v=-4, & \tau=-2\pm i, & \tau_5=-2\pm 11i=\tau^3,\\ \text{5.} & v=\sqrt{2}, & \tau=\frac{1\pm 3i}{\sqrt{2}}, & \tau_5=-(7+5\sqrt{2})\frac{13\pm 9i}{\sqrt{2}}\\[7pt] & & & \quad =(1+\sqrt{2})^3\tau^3,\\ \text{6.} & v=\sqrt{13}, & \tau=\frac{\sqrt{13}\pm i\sqrt{7}}{2}, & \tau_5=(18+5\sqrt{13})(\sqrt{13}+4i\sqrt{7})\Sic{207}\\[7pt] & & & \quad =\left(\frac{3+\sqrt{13}}{2}\right)^3\tau^3.\end{array}\] \NFolio{FR3}{420}Die Werte von \(\tau_5\) ergeben, in \Go{or-eq-1057-41}{(41)} eingesetzt, \emph{die Klasseninvarianten für \(D=-19\), \(-4\), \(-11\), \(-16\), \(-64\), \(-91\)}\Fn{Es darf nicht überraschen, daß sich hier die Diskriminanten \(D=-4\), \(-11\) und \(-16\) einfinden. Es sind z. B. die Formen der Diskriminante \(-11\), mit \(3\) multipliziert, (abgeleitete) Formen der Diskriminante \(-99\).}:
\[\begin{array}{ll}\text{1.} & v=-1,\quad D=-19,\quad j\left(\frac{-1+i\sqrt{19}}{2}\right)=-2^{15}\cdot 3^3,\\[7pt] \text{2.} & v=-2,\quad D=-4,\quad j(i)=2^6\cdot 3^3,\\ \text{3.} & v=-3,\quad D=-11,\quad j\left(\frac{-1+i\sqrt{11}}{2}\right)=-2^{15},\\[7pt] \text{4.} & v=-4,\quad D=-16,\quad j(2i)=2^3\cdot 3^3\cdot 11^3,\\ \text{5.} & v=\sqrt{2},\quad j(4i)=2\sqrt{2}\cdot 3^3(1+\sqrt{2})^9(7+\sqrt{2})^3(3+4\sqrt{2})^3,\\ & D=-64,\quad j\left(\frac{-1+2i}{2}\right)=-2\sqrt{2}\cdot 3^3(1-\sqrt{2})^9(7-\sqrt{2})^3(3-4\sqrt{2})^3,\\[7pt] \text{6.} & v=\sqrt{13},\quad j\left(\frac{-1+i\sqrt{91}}{2}\right)=-2^{15}\cdot 3^3\left(\frac{3+\sqrt{13}}{2}\right)^6(10+3\sqrt{13})^3,\\[7pt] & D=-91,\quad j\left(\frac{-3+i\sqrt{91}}{10}\right)=2^{15}\cdot 3^3\left(\frac{3-\sqrt{13}}{2}\right)^6(-10+3\sqrt{13})^3.\end{array}\]
Neu sind die Diskriminanten \(D=-11\), \(-64\) und \(-91\); zwei von ihnen werden unten bestätigt. Die beiden Gleichungen \(18^{\text{ten}}\) Grades mit komplexen Koeffizienten führen zu den beiden Fällen \(D=-96\) und \(-84\), wo beide Male \(h=4\) ist. Indessen sind diese Diskriminanten auf anderem Wege leichter zugänglich.

XI. \Sp{Transformationsgrade} \(s=8\), \(12\), \(16\) \Sp{und} \(18\). Diese vier letzten Transformationsgrade, bei denen das Geschlecht der Transformationspolygone noch gleich \(0\) ist, sind leicht und nach gleichen Grundsätzen zu behandeln, indem man auf die Teilergrade zurückgreift.

\Figs{\OneFig{FR3_420.17}{17}}
1. \(s=8\). Das Transformationspolygon \(\mathbf{T}\) hat die in \Go{or-fig-FR3_420.17}{Fig. 17} angegebene Gestalt. Die vier unteren Halbkreise bezeichnen wir durch \((-4, -2)\), \((-2, 0)\), \(\cdots\); sie gehören durch folgende Substitutionen der Gruppe zusammen:
\[\begin{aligned}(-2, 0)&\to(0, 2),\quad \omega'=\frac{\omega}{\omega+1};\\ (-4, -2)&\to(2, 4),\quad \omega'=\frac{3\omega+8}{\omega+3}.\end{aligned}\]
Das Klassenpolygon \(\overline{\mathbf{C}}\) ist, wie die Figur zeigt, ein Kreisbogenviereck mit zwei Winkeln \(0\) und zwei rechten Winkeln. Die eine kreisförmige Seite ist der Symmetriekreis der Spiegelung \(\overline{W}\); für die andere ist die \NFolio{FR3}{421}Gleichung und die Spiegelung, die schon der Gruppe \(\overline{\mathfrak{T}}\) angehört, gegeben durch:
\[\xi^2+\eta^2+6\xi+8=0,\quad \omega'=\frac{3\overline{\omega}+8}{-\overline{\omega}-3}.\]
Die Ecken \(e_1\) und \(e_2\), gelegen bei \(\omega=2i\sqrt{2}\) und \(\omega=\frac{-8+2i\sqrt{2}}{3}\), liefern die repräsentierenden Formen \((1, 0, 8)\) und \((3, 16, 24)\) für die beiden Formklassen der Diskriminante \(D=-32\); die zweite Form ist mit der reduzierten \((3, 2, 3)\) äquivalent. Die Gruppe \(\overline{\mathfrak{C}}\) läßt sich noch zweimal durch Spiegelungen erweitern, deren Symmetriekreise in der Figur punktiert angedeutet sind. Der „DB“ der so zu gewinnenden erweiterten Gruppe ist ein Kreisbogendreieck der Winkel \(\frac{\pi}{2}\), \(\frac{\pi}{4}\), \(0\)\Fn{Dieser Umstand läßt sich algebraisch auswerten, was zwar hier ohne Bedeutung ist, aber entsprechend bei höheren Transformationsgraden wesentlich wird.}.

Die beiden schraffierten Bereiche sind Bilder der negativen \(\tau_4\)-Halbebene. Der Gesamtbereich \(\mathbf{T}\) wird durch \(\tau_4(\omega)\) auf eine zweiblättrige \Sp{Riemann}sche Fläche über der \(\tau_4\)-Ebene abgebildet, die entsprechend den beiden Stellen \(\omega=i\infty\) und \(\omega=\pm 2\) bei \(\tau_4=0\) und \(\tau_4=-\frac{1}{2}\) verzweigt ist. Demnach kann man:
\[\EqKey{or-eq-1061-43}\tau(\omega)=2\left(-1+\sqrt{\frac{2\tau_4+1}{2\tau_4}}\right)\tag{43}\]
als einwertige Funktion von \(\mathbf{T}\) benutzen, wobei auf der imaginären \(\omega\)-Achse die Wurzel positiv genommen werden soll Für diese Funktion \(\tau(\omega)\) berechnet man sofort folgende Spitzenwerte:
\[\tau(i\infty)=\infty,\quad \tau(0)=0,\quad \tau(\pm 2)=-2,\quad \tau(\pm 4)=-4.\]
Da durch die Substitution \(W\) die Werte \(\tau=0\) und \(\tau=\infty\) ausgetauscht werden und ebenso die Werte \(-2\) und \(-4\), so bestimmt man damit sofort die Transformation \(W\) sowie die Eckenwerte in \(e_1\) und \(e_2\):
\[\tau'=\frac{8}{\tau},\quad \tau(2i\sqrt{2})=2\sqrt{2},\quad \tau\left(\frac{-8+2i\sqrt{2}}{3}\right)=-2\sqrt{2}.\]

Aus \Go{or-eq-1061-43}{(43)} und den letzten Ergebnissen folgt:
\[\tau_4=\frac{2}{\tau(\tau+4)},\quad \tau_4(2i\sqrt{2})=\frac{-1+\sqrt{2}}{4},\quad \tau_4\left(\frac{-8+2i\sqrt{2}}{3}\right)=\frac{-1-\sqrt{2}}{4}.\]
Die Eintragung dieser Werte von \(\tau_4\) in \Go{or-eq-1009-10}{(10)} liefert \emph{die beiden Klasseninvarianten für \(D=-32\)}:
\[j(2i\sqrt{2}),\quad j\left(\frac{-1+2i\sqrt{2}}{3}\right)=2^3\cdot 5^3(1\pm\sqrt{2})^6(5\pm\sqrt{2})^3.\tag{44}\]

\NFolio{FR3}{422}2. \(s=12\). Das zu diesem Grade gehörende Polygon \(\mathbf{T}\) ist in \Go{or-fig-FR3_422.18}{Fig. 18}\Fn{Der Einfachheit halber wird hier und weiterhin nur die linke Hälfte der Polygone gezeichnet.} gegeben, dessen acht untere halbkreisförmige Randkurven in folgender Art aufeinander bezogen sind:
\[\begin{aligned}(-2, 0)&\to(0, 2),\quad \omega'=\frac{\omega}{\omega+1};&\quad (-3, -2)&\to(2, 3),\quad \omega'=\frac{5\omega+12}{2\omega+5},\\ (-4, -3)&\to(3, 4),\quad \omega'=\frac{7\omega+24}{2\omega+7};&\quad (-6, -4)&\to(4, 6),\quad \omega'=\frac{5\omega+24}{\omega+5}.\end{aligned}\]
Das Klassenpolygon \(\overline{\mathbf{C}}\) ist ein Kreisbogenfünfeck mit zwei rechten Winkeln und drei Winkeln \(0\). Neben den geraden Seiten und dem Symmetriekreise der Spiegelung \(\overline{W}\) hat man als Seiten die Symmetriekreise mit den Spiegelungen:
\[\begin{gathered}\xi^2+\eta^2+7\xi+12=0,\\ \omega'=\frac{7\overline{\omega}+24}{-2\overline{\omega}-7},\\ \xi^2+\eta^2+10\xi+24=0,\\ \omega'=\frac{5\overline{\omega}+24}{-\overline{\omega}-5}.\end{gathered}\]
Diese beiden Spiegelungen sind bereits in der Transformationsgruppe \(\overline{\mathfrak{T}}\) enthalten. Die in der Figur mit \(e_1\) und \(e_2\) bezeichneten Ecken liegen bei:
\[\omega=2i\sqrt{3}\text{ und }\omega=\frac{-24+2i\sqrt{3}}{7}\]
und liefern die repräsentierenden Formen \((1, 0, 12)\) und \((7, 48, 84)\) für die beiden Klassen mit \(D=-48\); die zweite Form ist äquivalent mit der reduzierten \((3, 0, 4)\). Auch dieses Polygon \(\overline{\mathbf{C}}\) ist noch zweimal durch Spiegelungen symmetrisch teilbar (wie in der Figur angedeutet ist); die erweiternden Spiegelungen und zugehörigen Symmetriekreise sind:
\[\begin{aligned}\omega'&=\frac{4\overline{\omega}+12}{-\overline{\omega}-4},&\quad \xi^2+\eta^2+8\xi+12&=0,\\ \omega'&=\frac{6\overline{\omega}+12}{-\overline{\omega}-6},&\quad \xi^2+\eta^2+12\xi+12&=0.\end{aligned}\]
Die umfassendste so entstehende Gruppe, in der die Gruppe \(\mathfrak{T}\) ein Teiler des Index \(16\) ist, hat als „DB“ ein Kreisbogenviereck mit drei rechten Winkeln und einem Winkel \(0\).

\Figs{\OneFig{FR3_422.18}{18}}
Die beiden schraffierten Bereiche sind Bilder der negativen \(\tau_6\)-Halbebene. Das ganze Polygon \(\mathbf{T}\) wird durch \(\tau_6(\omega)\) auf eine zweiblättrige \NFolio{FR3}{423}\Sp{Riemann}sche Fläche über der \(\tau_6\)-Ebene abgebildet, die den Punkten \(\omega=i\infty\) und \(\omega=\pm 3\) entsprechend bei \(\tau_6=0\) und \(\tau_6=-4\) verzweigt ist. Hiernach kann man im Falle \(s=12\) als einwertige Funktion:
\[\EqKey{or-eq-1065-45}\tau(\omega)=3\left(-1+\sqrt{\frac{\tau_6+4}{\tau_6}}\right)\tag{45}\]
benutzen, wo die Quadratwurzel auf der imaginären \(\omega\)-Achse positiv genommen werden soll. Aus \(\tau_6(\pm 3)=-4\), \(\tau_6(\pm 2)=\tau_6(\pm 4)=-\frac{9}{2}\), \(\tau_6(\pm 6)=\infty\) folgt für die Funktion \Go{or-eq-1065-45}{(45)} bei richtiger Bestimmung des Vorzeichens der Quadratwurzel die Werteverteilung
\[\begin{gathered}\tau(i\infty)=\infty,\quad \tau(0)=0,\quad \tau(\pm 2)=-2,\quad \tau(\pm 3)=-3,\\ \tau(\pm 4)=-4,\quad \tau(\pm 6)=-6.\end{gathered}\]
Daraus bestimmt sich sofort wieder die Gestalt der Transformation \(W\), die ihrerseits dann auch die Eckenwerte in \(e_1\) und \(e_2\) liefert:
\[\tau'=\frac{12}{\tau},\quad \tau(2i\sqrt{3})=2\sqrt{3},\quad \tau\left(\frac{-24+2i\sqrt{3}}{7}\right)=-2\sqrt{3}.\]

Jetzt ziehe man weiter den aus \Go{or-eq-1065-45}{(45)} folgenden Ausdruck von \(\tau_6\) in \(\tau\) und die Beziehung \Go{or-eq-1018-17}{(17)} zwischen \(\tau_3\) und \(\tau_6\) heran:
\[\tau_6=\frac{36}{\tau(\tau+6)},\quad \tau_3=\frac{\tau_6^2(2\tau_6+9)}{27(\tau_6+4)^2}.\]
Man findet für \(\tau_6\) und \(\tau_3\) in der Ecke \(e_1\) die Werte:
\[\tau_6(2i\sqrt{3})=\frac{3}{1+\sqrt{3}},\quad \tau_3(2i\sqrt{3})=26-15\sqrt{3}.\]
Durch Eintragung dieses Wertes \(\tau_3\) in \Go{or-eq-1005-7}{(7)} gelangt man zu \emph{den beiden Klasseninvarianten für \(D=-48\)}:
\[j(2i\sqrt{3}),\quad j\left(\frac{2}{3}i\sqrt{3}\right)=3^4\cdot 5^3(2\pm\sqrt{3})^4(3\pm\sqrt{3})(5\pm\sqrt{3})^3.\tag{46}\]
Man rechnet die unter \Go{or-eq-1047-35}{(35)} gegebenen Gestalten dieser Klasseninvarianten leicht in die hier vorliegenden um.

\Figs{\OneFig{FR3_423.19}{19}}
3. \(s=16\). \Go{or-fig-FR3_423.19}{Fig. 19} stellt die linke Hälfte des Polygons \(\mathbf{T}\) dieses Grades dar. Die acht unteren Halbkreise sind durch die folgenden Substitutionen der Transformationsgruppe des Grades \(16\) aufeinander bezogen:
\[\begin{aligned}(-2, 0)&\to(0, 2)\quad \omega'=\frac{\omega}{\omega+1};&\quad (-8, -6)&\to(6, 8),\quad \omega'=\frac{7\omega+48}{\omega+7},\\ (-6, -4)&\to(-4, -2),\quad \omega'=\frac{3\omega+16}{-\omega-5};&\quad (2, 4)&\to(4, 6),\quad \omega'=\frac{5\omega-16}{\omega-3}.\end{aligned}\] \NFolio{FR3}{424}Das Polygon \(\overline{\mathbf{C}}\) ist ein Kreisbogenfünfeck mit zwei rechten Winkeln und drei Winkeln \(0\); die beiden in der Ecke \(e_2\) zusammenstoßenden Seiten haben als Gleichungen und Spiegelungen:
\[\begin{aligned}3(\xi^2+\eta^2)+32\xi+80&=0,&\quad \omega'&=\frac{16\overline{\omega}+80}{-3\overline{\omega}-16},\\ \xi^2+\eta^2+14\xi+48&=0,&\quad \omega'&=\frac{7\overline{\omega}+48}{-\overline{\omega}-7}.\end{aligned}\]
Die letzte Spiegelung ist auch schon in der Gruppe \(\overline{\mathfrak{T}}\) enthalten. Die Ecken \(e_1\) und \(e_2\) liegen bei \(\omega=4i\) und \(\omega=\frac{-32+4i}{5}\) und liefern die repräsentierenden Formen \((1, 0, 16)\), \((5, 64, 208)\) für die beiden Klassen bei \(D=-64\); die letztere Form ist mit der reduzierten \((4, 4, 5)\) äquivalent. Die Klassengruppe \(\overline{\mathfrak{C}}\) ist noch dreimal durch Spiegelungen erweiterungsfähig, wobei das Polygon \(\overline{\mathbf{C}}\) eine Unterteilung in acht Kreisbogendreiecke der Winkel \(\frac{\pi}{2}\), \(\frac{\pi}{4}\), \(0\) erfährt (vgl. \Go{or-fig-FR3_423.19}{Fig. 19}).

Für die Funktion \(\tau_8(\omega)\) notieren wir zunächst die folgende aus den Formeln des Grades \(8\) entspringende Werteverteilung:
\[\begin{gathered}\tau_8(i\infty)=\infty,\quad \tau_8(0)=\tau_8(\pm 8)=0,\quad \tau_8(\pm 2)=\tau_8(\pm 6)=-2,\\ \tau_8(\pm 4)=-4.\end{gathered}\]
Die beiden schraffierten Bereiche von \(\mathbf{T}\) sind Bilder der positiven \(\tau_8\)-Halbebene. Durch die Funktion \(\tau_8(\omega)\) wird das Polygon \(\mathbf{T}\) wieder auf eine zweiblättrige \Sp{Riemann}sche Fläche abgebildet, deren beide Verzweigungspunkte von der Spitze \(\omega=i\infty\) und dem Eckenzyklus \(\omega=\pm 2\), \(\omega=\pm 6\) herrühren, also in der \(\tau_8\)-Ebene bei \(\infty\) und \(-2\) liegen. Als einwertige Funktion \(\tau(\omega)\) für \(\mathbf{T}\) kann man demnach:
\[\EqKey{or-eq-1069-47}\tau(\omega)=-2+\sqrt{2\tau_8+4}\tag{47}\]
benutzen mit der Vorschrift, daß die Wurzel auf der imaginären Achse positiv genommen werden soll. Aus der angegebenen Werteverteilung von \(\tau_8\) folgen dann die Spitzenwerte für \(\tau(\omega)\):
\[\begin{gathered}\tau(i\infty)=\infty,\quad \tau(0)=0,\quad \tau(\pm 2)=\tau(\pm 6)=-2,\\ \tau(\pm 8)=-4,\quad \tau(-4)=2(-1+i),\quad \tau(4)=2(-1-i).\end{gathered}\]

Da durch die Transformation \(W\) die Werte \(0\) und \(\infty\) ausgetauscht werden und ebenso die Werte \(-2\) und \(-4\), so ergibt sich die Gestalt der Transformation \(W\) für \(\tau(\omega)\) und die Werte dieser Funktion in den Ecken \(e_1\) und \(e_2\):
\[\tau'=\frac{8}{\tau},\quad \tau(4i)=2\sqrt{2},\quad \tau\left(\frac{-32+4i}{5}\right)=-2\sqrt{2}.\]
Nun gilt:
\[\tau_8=\frac{1}{2}\tau(\tau+4),\quad \tau_4=\frac{2}{\tau_8(\tau_8+4)},\] \NFolio{FR3}{425}woraus sich weiter:
\[\tau_8(4i)=4(1+\sqrt{2}),\quad \tau_4(4i)=\frac{3-2\sqrt{2}}{8\sqrt{2}}\]
berechnet. Die Eintragung des letzteren Wertes in \Go{or-eq-1009-10}{(10)} ergibt \emph{die Klasseninvarianten für \(D=-64\)}:
\[j(4i),\quad j\left(\frac{-1+2i}{2}\right)=\pm 2\sqrt{2}\cdot 3^3(1\pm\sqrt{2})^9(29\pm 31\sqrt{2})^3,\tag{48}\]
womit sich die Angaben von \Go{or-f-FR3-420}{S. 420} bestätigen.

4. \(s=18\). Das in \Go{or-fig-FR3_425.20}{Fig. 20} dargestellte Transformationspolygon\Fn{Die Figur gibt wieder nur die zur Linken der imaginären \(\omega\)-Achse gelegene Hälfte des Polygons \(\mathbf{T}\).} ist ein Vierzehneck, dessen untere Halbkreise in folgender Art aufeinander bezogen sind:
\[\begin{aligned}(-2, 0)&\to(0, 2),\quad \omega'=\frac{\omega}{\omega+1};&\quad (-8, -6)&\to(-6, -4),\quad \omega'=\frac{5\omega+36}{-\omega-7},\\ (4, 6)&\to(6, 8),\quad \omega'=\frac{7\omega-36}{\omega-5};&\quad (-4, -3)&\to(-3, -2),\quad \omega'=\frac{5\omega+18}{-2\omega-7},\\ (2, 3)&\to(3, 4).\quad \omega'=\frac{7\omega-18}{2\omega-5};&\quad (-9, -8)&\to(8, 9),\quad \omega'=\frac{17\omega+144}{2\omega+17}.\end{aligned}\]
Das Klassenpolygon \(\overline{\mathbf{C}}\) ist hier nicht mehr allein durch Symmetriekreise von Spiegelungen der Gruppe \(\overline{\mathfrak{C}}\) eingrenzbar. Dies Polygon bietet sich zunächst in der Gestalt des Siebenecks der Ecken \(i\infty\), \(e_1\), \(a\), \(-6\), \(b\), \(e_2\), \(-9\) dar\Fn{Der Eckpunkt \(e_2\), auf dem Halbkreise \((-9, -8)\) gelegen, ist in der Figur nicht notiert.}. Hier sind dann freilich nicht nur die beiden geraden Strecken, sondern auch die drei Seiten \((e_1, a)\), \((b, e_2)\) und \((e_2, -9)\) Segmente von Symmetriekreisen der Gruppe \(\overline{\mathfrak{C}}\), deren Gleichungen und Spiegelungen die folgenden sind:
\[\begin{aligned}\xi^2+\eta^2-18&=0,&\quad \omega'&=\frac{18}{\overline{\omega}},\\ 7(\xi^2+\eta^2)+108\xi+414&=0,&\quad \omega'&=\frac{54\overline{\omega}+414}{-7\overline{\omega}-54},\\ \xi^2+\eta^2+17\xi+72&=0,&\quad \omega'&=\frac{17\overline{\omega}+144}{-2\overline{\omega}-17}.\end{aligned}\]
Die dritte Spiegelung ist auch bereits in der Transformationsgruppe \(\overline{\mathfrak{T}}\) enthalten. Die beiden letzten Seiten aber, die in der Spitze \(-6\) zusammenstoßen, \NFolio{FR3}{426}sind aufeinander bezogen, und zwar durch die zweite der vorhin angegebenen parabolischen Substitutionen. Die Ecken \(e_1\) und \(e_2\) liegen bei \(\omega=3i\sqrt{2}\) und \(\omega=\frac{-90+3i\sqrt{2}}{11}\) und liefern die repräsentierenden Formen \((1, 0, 18)\) und \((11, 180, 738)\) der beiden Klassen mit \(D=-72\). Die letzte Klasse hat als reduzierte Form \((2, 0, 9)\). Man kann dem Polygon die symmetrische Gestalt des Siebenecks \(i\infty\), \(e_1\), \(e_3\), \(-6\), \(e_4\), \(e_2\), \(-9\) geben, wo \(e_3\) und \(e_4\) gelegen sind bei:
\[\omega=-4+i\sqrt{2}\text{ und }\omega=\frac{-22+i\sqrt{2}}{3}.\]
Aus dieser Gestalt von \(\overline{\mathbf{C}}\) erkennt man auch die Möglichkeit wiederholter Erweiterungen durch Spiegelungen. Die erste Erweiterung erzielt man durch die Spiegelung am Kreise \((-6, c)\):
\[\xi^2+\eta^2+18\xi+72=0,\quad \omega'=\frac{9\overline{\omega}+72}{-\overline{\omega}-9}.\]
Die erweiterte Gruppe hat als „DB“ das Kreisbogenfünfeck \(i\infty\), \(e_1\), \(e_3\), \(-6\), \(c\) mit drei rechten Winkeln und zwei Winkeln \(0\); sämtliche fünf Seiten sind jetzt wieder Symmetriekreise von Spiegelungen. Die zweite Erweiterung (vgl. stets \Go{or-fig-FR3_425.20}{Fig. 20}) geschieht durch:
\[\xi^2+\eta^2+12\xi+18=0,\quad \omega'=\frac{6\overline{\omega}+18}{-\overline{\omega}-6};\]
man gelangt zu einem Kreisbogenviereck mit zwei rechten Winkeln, einem Winkel \(\frac{\pi}{4}\) und einem Winkel \(0\). Eine letzte noch mögliche Erweiterung führt zum Kreisbogendreieck der Winkel \(\frac{\pi}{2}\), \(\frac{\pi}{4}\), \(0\).

\Figs{\OneFig{FR3_425.20}{20}}
Zur Berechnung der beiden Klasseninvarianten für \(D=-72\) notieren wir zunächst die aus den Formeln des Grades \(6\) folgende Werteverteilung der in \(\mathbf{T}\) dreiwertigen Funktion \(\tau_6(\omega)\):
\[\begin{gathered}\tau_6(i\infty)=0,\quad \tau_6(0)=\tau_6(\pm 6)=\infty,\quad \tau_6(\pm 3)=\tau_6(\pm 9)=-4,\\ \tau_6(\pm 2)=\tau_6(\pm 4)=\tau_6(\pm 8)=-\frac{9}{2}.\end{gathered}\]
Durch diese Funktion wird \(\mathbf{T}\) auf eine dreiblättrige \Sp{Riemann}sche Fläche über der \(\tau_6\)-Ebene abgebildet, die der Spitze \(\omega=i\infty\) und dem Spitzenzyklus \(\omega=\pm 2\), \(\pm 4\), \(\pm 8\) entsprechend zwei dreiblättrige Verzweigungspunkte bei \(\tau_6=0\) und \(\tau_6=-\frac{9}{2}\) hat. Eine einwertige Funktion \(\tau(\omega)\) für \(s=18\) hat man somit in:
\[\EqKey{or-eq-1073-49}\tau(\omega)=2\left(-1+\sqrt[3]{\frac{2\tau_6+9}{2\tau_6}}\right),\tag{49}\]
wo die Wurzel auf der imaginären \(\omega\)-Achse reell genommen werden soll. Für diese Funktion berechnet man folgende Spitzenwerte:
\[\begin{gathered}\tau(i\infty)=\infty,\quad \tau(0)=0,\quad \tau(\pm 2)=\tau(\pm 4)=\tau(\pm 8)=-2,\\ \tau(\pm 9)=-3,\quad \tau(\pm 3)=\frac{-3\mp i\sqrt{3}}{2},\quad \tau(\pm 6)=-3\mp i\sqrt{3}.\end{gathered}\] \NFolio{FR3}{427}Hieraus ergibt sich für die Transformation \(W\) und die Ecken \(e_1\) und \(e_2\):
\[\tau'=\frac{6}{\tau},\quad \tau(3i\sqrt{2})=\sqrt{6},\quad \tau\left(\frac{-90+3i\sqrt{2}}{11}\right)=-\sqrt{6}.\]

Aus \Go{or-eq-1073-49}{(49)} berechnet sich als Ausdruck von \(\tau_6\) in \(\tau\):
\[\tau_6=\frac{36}{\tau(\tau^2+6\tau+12)},\]
so daß \(\tau_6\) in den Ecken \(e_1\) und \(e_2\) die Werte hat:
\[\begin{aligned}\tau_6(3i\sqrt{2})&=\frac{\sqrt{2}}{\sqrt{2}+\sqrt{3}}=-2+\sqrt{6},\\ \tau_6\left(\frac{-90+3i\sqrt{2}}{11}\right)&=\frac{\sqrt{2}}{\sqrt{2}-\sqrt{3}}=-2-\sqrt{6}.\end{aligned}\]
Der Rückgang von \(\tau_6(\omega)\) zu \(\tau_3(\omega)\) geschieht durch die Gleichung \Go{or-eq-1018-17}{(17)} \Go{or-f-FR3-401}{S. 401}; es ergibt sich:
\[\tau_3(3i\sqrt{2})=\frac{(\sqrt{3}-\sqrt{2})^2}{27},\quad \tau_3\left(\frac{-90+3i\sqrt{2}}{11}\right)=\frac{(\sqrt{3}+\sqrt{2})^2}{27}.\]
Endlich führt die Eintragung dieser Werte in \Go{or-eq-1005-7}{(7)} \Go{or-f-FR3-395}{S. 395} zu \emph{den beiden Klasseninvarianten für \(D=-72\)}:
\[j(3i\sqrt{2}),\quad j\left(\frac{3i\sqrt{2}}{2}\right)=2^6\cdot 5^3(\sqrt{2}\pm\sqrt{3})^4(4\sqrt{2}\mp\sqrt{3})^3(8\sqrt{2}\pm 5\sqrt{3})^3.\tag{50}\]

\Head{\SecKey{2.5-s3}\HeadMark{2.5-h1075}{§ 3. Invarianten bei Graden s mit elliptischen Polygonen T}§ 3. Invarianten bei Graden \(s\) mit elliptischen Polygonen \(\mathbf{T}\).}
Unter den zwölf Graden \(s\), bei denen das Geschlecht des Transformationspolygons \(\mathbf{T}\) gleich \(1\) ist, sind die Primzahlfälle \(s=11\), \(17\) und \(19\) nicht mehr allein durch rein algebraische Betrachtungen zu bewältigen. Es sind hier vielmehr Bildungsgesetze und Betrachtungsweisen der Theorie der Modulformen heranzuziehen, wobei es freilich nicht angeht, hier die Begründungen ausführlich zu geben\Fn{Man findet alles ausführlich entwickelt und dargestellt in „E. F.“, II.}. Die Modulformen sind durchweg „ganz“, d. h. polfrei, so daß man in jedem Falle aus der Dimension der Form und dem Index der Transformationsgruppe auf die Anzahl der Nullpunkte der Form im „DB“ wird schließen können. Um den Modulformen die einfachsten Bildungsgesetze geben zu können, wird hier die durch \(\gamma\equiv 0 \pmod{s}\) erklärte Transformationsgruppe \(\mathfrak{T}\) benutzt, was freilich für die Handhabung der Polygone \(\mathbf{T}\) eine kleine Umbequemlichkeit\Sic{208} zur Folge hat.

Unter Bezugnahme auf „E. F.“ II, 326 ff. werden zunächst folgende Sätze mitgeteilt: Ist \(s\equiv 3 \pmod{4}\) und bedeutet \((a, b, c)\) irgend eine ursprüngliche positive quadratische Form der Diskriminante \(D=-s\), so stellt die Reihe:
\[\EqKey{or-eq-1077-1}\varphi(\omega_1, \omega_2)=\frac{2\pi}{\omega_2}\sum_{\mu, \nu}q^{2(a\mu^2+b\mu\nu+c\nu^2)},\quad \mu, \nu=0, \pm 1, \pm 2, \pm 3, \cdots,\tag{1}\] \NFolio{FR3}{428}bezogen auf alle Paare ganzer Zahlen \(\mu\), \(\nu\), eine ganze Modulform dar, die gegenüber einer Substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) mit \(\gamma\equiv 0 \pmod{s}\) das Verhalten:
\[\EqKey{or-eq-1077-2}\varphi(\alpha\omega_1+\beta\omega_2,\ \gamma\omega_1+\delta\omega_2)=\left(\frac{\alpha}{s}\right)\varphi(\omega_1,\ \omega_2)\tag{2}\]
zeigt, unter \(\left(\frac{\alpha}{s}\right)\) das \Sp{Legendre-Jacobi}sche Zeichen verstanden. Da sich die Summation auf alle Paare ganzer Zahlen \(\mu\), \(\nu\) bezieht, so liefern äquivalente Formen \((a, b, c)\), ebenso entgegengesetzte Formen stets dasselbe \(\varphi(\omega_1, \omega_2)\). Die Anzahl verschiedener Formen \(\varphi(\omega_1, \omega_2)\) ist also höchstens gleich der Anzahl ambiger Formklassen, vermehrt um die halbe Anzahl nicht-ambiger Klassen bei \(D=-s\). Bei Anordnung der Reihe \Go{or-eq-1077-1}{(1)} nach ansteigenden Potenzen von \(q^{2}\) wird der Koeffizient von \(q^{2m}\) eine nicht-negative ganze Zahl, die angibt, wie oft \(m\) in der Form \((a, b, c)\) darstellbar ist.

Ist \(s\equiv 3 \pmod{8}\) und bedeutet \((a, b, c)\) irgend eine ursprüngliche positive quadratische Form der Diskriminante \(D=-s\), so hat man den Ansatz:
\[\EqKey{or-eq-1078-3}\psi(\omega_1, \omega_2)=\frac{2\pi}{\omega_2}\sum_{\mu,\,\nu}(-1)^{\nu}q^{a\mu^{2}+b\mu\nu+c\nu^{2}},\quad \mu\equiv 1 \pmod{2},\tag{3}\]
bezogen auf alle ungeraden ganzen Zahlen \(\mu\) und alle ganzen Zahlen \(\nu\). Hier ist, falls die Reihe nicht identisch verschwindet, das Produkt:
\[\psi(\omega_1, \omega_2)\cdot\sqrt{\Delta}(\omega_1, \omega_2)\]
eine ganze Modulform \(s^{\text{ter}}\) Stufe mit dem Verhalten \Go{or-eq-1077-2}{(2)}. Es schließen sich hier (und entsprechend an den folgenden dritten Satz) ähnliche Bemerkungen an wie an die Form \Go{or-eq-1077-1}{(1)}.

Ist \(s\equiv 1 \pmod{4}\) und bedeutet \((a, b, c)\) eine beliebige, jedoch mit geradem \(c\) gewählte ursprüngliche positive quadratische Form der Diskriminante \(D=-4s\), so bilde man den Ausdruck:
\[\EqKey{or-eq-1079-4}\chi(\omega_1, \omega_2)=\frac{2\pi}{\omega_2}\sum_{\mu,\,\nu}(-1)^{\nu}q^{\frac{1}{2}(a\mu^{2}+b\mu\nu+c\nu^{2})},\quad \mu\equiv 1 \pmod{2},\tag{4}\]
bezogen auf alle ungeraden ganzen Zahlen \(\mu\) und alle ganzen Zahlen \(\nu\). Falls die Reihe nicht identisch verschwindet, ist:
\[\chi(\omega_1, \omega_2)\cdot(\sqrt[4]{\Delta})^{3}\text{ oder }\chi(\omega_1, \omega_2)\cdot\sqrt[4]{\Delta},\]
je nachdem \(a\equiv 1\) oder \(\equiv 3 \pmod{4}\) zutrifft, eine ganze Modulform \(s^{\text{ter}}\) Stufe mit dem Verhalten \Go{or-eq-1077-2}{(2)}. Man beachte, daß wegen der Kongruenzen:
\[\left(\frac{b}{2}\right)^{2}-ac=-s\equiv 3 \pmod{4},\quad c\equiv 0 \pmod{2}\]
die Zahl \(a\) stets ungerade ist.

I. \Sp{Transformationsgrad} \(s=11\). Die Polygone dieses Grades sind bereits \Go{or-f-FR3-314}{S. 314} ff. analysiert; das Klassenpolygon ist in \Go{or-fig-FR3_429.21}{Fig. 21} reproduziert \NFolio{FR3}{429}\Fn{Weiterhin werden in den Figuren meist nur die Polygone \(\overline{\mathbf{C}}\) angegeben, an welche dann zur Gewinnung der Polygone \(\mathbf{C}\) ihre Spiegelbilder längs der imaginären \(\omega\)-Achse anzufügen sind. Dabei sollen den Seiten \(s_1\), \(s_2\), \(\cdots\) und den Ecken \(e_1\), \(e_2\), \(\cdots\) rechter Hand die symmetrischen Seiten \(s_1'\), \(s_2'\), \(\cdots\) und Ecken \(e_1'\), \(e_2'\), \(\cdots\) entsprechen.}. Beziehen wir dieses Polygon jetzt auf die durch \(\gamma\equiv 0 \pmod{11}\) erklärte Gruppe, so sind die Seiten \(s_1\) und \(s_2\) Symmetriekreise, deren Gleichungen und Spiegelungen durch:
\[\begin{aligned} &11(\xi^{2}+\eta^{2})=1, && \omega'=\frac{1}{11\omega}\Sic{209} \\ &22(\xi^{2}+\eta^{2})+22\xi+5=0, && \omega'=\frac{11\omega+5}{-22\omega-11}\Sic{210} \end{aligned}\]
gegeben sind. Die Ecken \(e_1\), \(e_2\) und \(e_3\) liegen bzw. bei:
\[\omega=\frac{i}{\sqrt{11}},\quad \omega=\frac{-\sqrt{11}+i}{2\sqrt{11}},\quad \omega=\frac{-\sqrt{11}+i}{3\sqrt{11}}.\]
Die Ecke \(e_2\) gehört am Polygon \(\mathbf{C}\) mit der symmetrischen Ecke \(e_2'\) zu einem Zyklus zusammen. Die Ecken \(e_3\) und \(e_3'\) sind die Fixpunkte der schon in \(\mathfrak{C}\) auftretenden elliptischen Substitutionen:
\[\omega'=\frac{11\omega+4}{-33\omega-11},\quad \omega'=\frac{11\omega-4}{33\omega-11}.\]
Der Punkt \(e_2\) liefert \((11, 11, 3)\) als repräsentierende Form der einen Klasse der Diskriminante \(D=-11\); man führt die Form leicht in die reduzierte Form \((1, 1, 3)\) über. Die Punkte \(e_1\), \(e_3\) und \(e_3'\) ergeben für die drei Klassen mit \(D=-44\) die Formen \((11, 0, 1)\), \((33, \pm 22, 4)\), die mit den reduzierten Formen \((1, 0, 11)\), \((3, \pm 2, 4)\) äquivalent sind.

\Figs{\OneFig{FR3_429.21}{21}}
Man hat nun in die Ansätze \Go{or-eq-1077-1}{(1)} und \Go{or-eq-1078-3}{(3)} die reduzierte Form \((1, 1, 3)\) der Diskriminante \(-11\) einzutragen und gewinnt, wenn man im zweiten Falle vom gemeinsamen Faktor 2 aller Koeffizienten absieht, zwei durch \(y(\omega_1, \omega_2)\) und \(z(\omega_1, \omega_2)\) zu bezeichnende Modulformen:
\[\begin{aligned} y(\omega_1, \omega_2)&=\frac{2\pi}{\omega_2}(1+2q^{2}+4q^{6}+2q^{8}+4q^{10}+\cdots), \\ z(\omega_1, \omega_2)&=\frac{2\pi}{\omega_2}(q-q^{3}-q^{5}+q^{11}+q^{15}-q^{23}-\cdots). \end{aligned}\]
Die zweite wird erst durch Behaften mit dem Faktor \(\sqrt{\Delta}\) zu einer Modulform unserer Transformationsgruppe. Beide Formen \(y\) und \(z\) sind \NFolio{FR3}{430}gegenüber den Substitutionen der Gruppe \(\mathfrak{T}\) bis auf das Vorzeichen invariant.

Die algebraischen Erwägungen werden von den beiden folgenden Grundsätzen beherrscht: Eine ganze Modulform der Dimension \(-\delta\) einer Gruppe \(\mathfrak{G}\) des Index \(\nu\) (als Teiler der gesamten Modulgruppe), die gegenüber den Substitutionen von \(\mathfrak{G}\) bis auf multiplikative Einheitswurzeln invariant ist, hat im „DB“ von \(\mathfrak{G}\) Nullpunkte in der Gesamtordnung \(\frac{1}{12}\delta\nu\). Wegen der Eindeutigkeit der Modulformen können Nullpunkte gebrochener Ordnung nur in den elliptischen oder parabolischen Ecken des „DB“ auftreten.

Auf diesen Grundlagen gestaltet sich die algebraische Theorie der Transformation elften Grades so: Die Substitution \(W\) hat bei der jetzigen Auswahl der Gruppe \(\mathfrak{T}\) nicht-homogen, sowie homogen und unimodular geschrieben die Gestalt:
\[\omega'=\frac{-1}{11\omega};\quad \omega_1'=\frac{i\omega_2}{\sqrt{11}},\quad \omega_2'=-i\sqrt{11}\omega_1.\]
Die mittels des homogenen \(W\) transformierten Formen \(y\) und \(z\) seien durch \(y'\) und \(z'\) bezeichnet. Dabei nehmen die Formen \(y'\) und \(z'\sqrt{\Delta}\) bei einer beliebigen homogenen Substitution mit \(\gamma\equiv 0 \pmod{11}\) den Faktor \(\left(\frac{\delta}{11}\right)\) an, der aber gleich \(\left(\frac{\alpha}{11}\right)\) ist. Da die Dimension unserer Formen \(-1\) und der Index \(\nu\) von \(\mathfrak{T}\) gleich 12 ist, so ist die Gesamtordnung des Verschwindens sowohl bei \(y\) und \(y'\) wie bei \(z\) und \(z'\) im Polygon \(\mathbf{T}\) gleich 1. Mithin müssen die Quotienten \(\frac{y'}{y}\) und \(\frac{z'}{z}\), die gegenüber den Substitutionen von \(\mathfrak{T}\) invariant sind, mit Konstanten identisch sein; denn anderenfalls würden sie \emph{ein}wertige Funktionen des zum Geschlechte \(p=1\) gehörenden Polygons \(\mathbf{T}\) sein, während doch die niederste hier auftretende Wertigkeit 2 ist. Also reproduzieren sich beide Formen gegenüber dem homogenen \(W\) bis auf konstante Faktoren. Diese Faktoren können nun gleich \(+1\) oder \(-1\) sein, da \(W\) die Periode 2 hat. Wäre der Faktor gleich \(-1\), so würde die Form im Fixpunkte \(\frac{i}{\sqrt{11}}\) von \(W\) verschwinden. Das ist bei \(y\) unmöglich, weil die Reihenentwicklung nur positive Koeffizienten hat, und bei \(z\), weil zufolge der Reihe ein Nullpunkt der Ordnung \(\frac{1}{2}\) in der Spitze \(\omega=i\infty\) liegt und der übrigbleibende Nullpunkt der Ordnung \(\frac{1}{2}\) \(\Big(\)wegen des konstanten Quotienten \(\frac{z'}{z}\Big)\) sich notwendig in der Spitze \(\omega=0\) findet. Hiernach hat man als Wirkung von \(W\):
\[y\left(\frac{i\omega_2}{\sqrt{11}},\ -i\sqrt{11}\omega_1\right)=y(\omega_1, \omega_2),\quad z\left(\frac{i\omega_2}{\sqrt{11}},\ -i\sqrt{11}\omega_1\right)=z(\omega_1, \omega_2).\]

\NFolio{FR3}{431}Die Form \(z\) verschwindet, wie bereits feststeht, je in der Ordnung \(\frac{1}{2}\) in den beiden Spitzen \(i\infty\) und 0 und hat also keine weiteren Nullpunkte in \(\mathbf{T}\). Die Form \(y\) verschwindet, wie gleichfalls schon feststeht, weder bei \(i\infty\) noch im Punkte \(e_1\) (vgl. \Go{or-fig-FR3_429.21}{Fig. 21}). Läge im Innern dieses Klassenpolygons \(\mathbf{C}\) ein Nullpunkt \(\omega\) von \(y\), der dann notwendig mindestens die Ordnung 1 hätte, so würde in dem gleichfalls in \(\mathbf{T}\) liegenden Punkte \(W(\omega)\) ein weiterer Nullpunkt mindestens erster Ordnung auftreten, was eine Gesamtordnung des Verschwindens \(\geqq 2\) liefern würde. Läge auf dem unteren Rande von \(\mathbf{C}\), abgesehen von der Ecke \(e_2\), ein Nullpunkt von \(y\), der in \(\mathbf{T}\) gemessen mindestens die Ordnung 1 hätte, so würde in dem bezüglich der imaginären Achse symmetrischen Punkte (wegen der Realität der Entwicklungskoeffizienten) sofort ein zweiter Nullpunkt gleicher Ordnung nachgewiesen. Auch kein endlicher von \(e_2\) und \(e_2'\) verschiedener Punkt \(\omega\) auf einer geraden Seite von \(\mathbf{C}\) kann Nullpunkt von \(y\) sein, da er in \(\mathbf{C}\) mindestens die Ordnung 1 hätte und in \(W(\omega)\) sofort ein zweiter Nullpunkt der gleichen Ordnung für \(y\) im Polygon \(\mathbf{T}\) nachgewiesen würde. Also verschwindet \(y(\omega_1, \omega_2)\) allein im Eckenzyklus \(e_2\), \(e_2'\), und zwar von der Ordnung \(\frac{1}{2}\) im Polygon \(\mathbf{C}\) und von der Ordnung 1 im Polygon \(\mathbf{T}\).

Diese Überlegung hat uns zu folgendem Ergebnis geführt: \emph{Aus den gegenüber allen Substitutionen der homogen und unimodular geschriebenen Klassengruppe \(\mathfrak{C}\) invarianten Quadraten der beiden Formen \(y(\omega_1, \omega_2)\) und \(z(\omega_1, \omega_2)\) kann man die Schar von Modulformen \((-2)^{\text{ter}}\) Dimension:}
\[\varkappa y(\omega_1, \omega_2)^{2}+\lambda z(\omega_1, \omega_2)^{2}\]
\emph{der Klassengruppe \(\mathfrak{C}\) herstellen, deren einer Nullpunkt erster Ordnung im Polygon \(\mathbf{C}\) beweglich ist und durch zweckmäßige Auswahl der Parameter \(\varkappa\), \(\lambda\) an jede gewünschte Stelle gebracht werden kann.} In dieser Form hat man die „Primform“ gewonnen, mittels der \emph{jede} ganze Modulform von \(\mathfrak{C}\) als „Primformprodukt“ darstellbar ist.

Wir gehen nun auf die Modulformen erster Stufe \(g_2\), \(g_3\) und \(\Delta\) zurück, deren Reihenentwicklungen in \GoV{II}{or-f-FR2-88}{II, 88} ff. gegeben sind. Durch Transformation mittels des homogenen \(W\) mögen sie in \(g_2'\), \(g_3'\) und \(\Delta'\) übergehen. Dann hat man zunächst in \((g_2'+g_2)\) und \((g_2'-g_2)\Sic{211}\) zwei Modulformen \((-4)^{\text{ter}}\) und \((-8)^{\text{ter}}\) Dimension von \(\mathfrak{C}\), die also als Produkte von zwei bzw. vier Primformen darstellbar sind. Man gelangt zu den Ansätzen:
\[\begin{aligned} g_2'+g_2&=ay^{4}+by^{2}z^{2}+cz^{4}, \\ (g_2'-g_2)^{2}&=a'y^{8}+b'y^{6}z^{2}+c'y^{4}z^{4}+d'y^{2}z^{6}+e'z^{8}. \end{aligned}\]
Diese Relationen gelten in \(\omega\) identisch. Trägt man aber rechts und links die Reihen nach \(q^{2}\) ein, so müssen bei Anordnung nach ansteigenden Potenzen von \(q^{2}\) die Reihen rechts und links identisch werden. Hieraus entspringen lineare Gleichungen zur Bestimmung der Koeffizienten \(a\), \(b\), \NFolio{FR3}{432}\(c\), \(a'\), \(b'\), \(\cdots\). Wenige Anfangsglieder genügen zur Gewinnung der folgenden Darstellungen\Fn{Man wird bei Rechnungen dieser Art immer rechts und links noch einige weitere Reihenglieder ausrechnen und die Gleichheit entsprechender Koeffizienten feststellen, wodurch man Bestätigungen der Ergebnisse erhält.}.
\[\begin{aligned} 6(g_2'+g_2)&=61y^{4}-2^{4}\cdot 23y^{2}z^{2}+2^{5}\cdot 11z^{4}, \\ (g_2'-g_2)^{2}&=100y^{2}(y^{6}-2^{2}\cdot 5y^{4}z^{2}+2^{3}\cdot 7y^{2}z^{4}-2^{2}\cdot 11z^{6}). \end{aligned}\]

In dem Ausdruck:
\[f_2(\omega_1, \omega_2)=y\sqrt{y^{6}-2^{2}\cdot 5y^{4}z^{2}+2^{3}\cdot 7y^{2}z^{4}-2^{2}\cdot 11z^{6}}\]
mit der Reihenentwicklung:
\[f_2(\omega_1, \omega_2)=\left(\frac{2\pi}{\omega_2}\right)^{4}(1-2q^{2}-18q^{4}-56q^{6}-146q^{8}-252q^{10}-\cdots)\]
haben wir nunmehr eine Modulform \((-4)^{\text{ter}}\) Dimension der Gruppe \(\mathfrak{T}\) gewonnen, die gegenüber \(W\) Zeichenwechsel erfährt und deren vier einfache Nullpunkte auf dem Transformationspolygon von den Punkten \(e_1\), \(e_3\), \(e_3'\) und dem Eckenzyklus \(e_2\), \(e_2'\) des Klassenpolygons \(\mathbf{C}\) geliefert werden. Es sind die Punkte, die die repräsentierenden Formen für \(D=-11\) und \(-44\) liefern. Zugleich haben wir in \(f_2\) die Verzweigungsform der zweiblätterigen \Sp{Riemann}schen Fläche erhalten, auf die das Transformationspolygon \(\mathbf{T}\) des Geschlechtes 1 sogleich abgebildet werden soll. Als Darstellung von \(g_2\) und \(g_2'\) in \(y\), \(z\) und \(f_2\) erhält man:
\[12g_2,\ 12g_2'=61y^{4}-2^{4}\cdot 23y^{2}z^{2}+2^{5}\cdot 11z^{4}\mp 2^{2}\cdot 3\cdot 5\cdot f_2,\]
wo das obere Zeichen \(g_2\) liefert.

Hieran schließen sich, nach derselben Methode berechnet, folgende Darstellungen von \(g_3\) und \(g_3'\):
\[\begin{aligned} 216g_3,\ 216g_3'=&-5\cdot 7\cdot 19y^{6}+2^{4}\cdot 3\cdot 7\cdot 23y^{4}z^{2}-2^{6}\cdot 3\cdot 7\cdot 11y^{2}z^{4} \\ &+2^{3}\cdot 7\cdot 11^{2}z^{6}\pm 2\cdot 3^{2}(37y^{2}-2^{3}\cdot 11z^{2})f_2. \end{aligned}\]
Um entsprechende Formeln für \(\Delta\) und \(\Delta'\) zu gewinnen, verfährt man am zweckmäßigsten so: Das Produkt \(\Delta'\cdot\Delta\) ist eine ganze Modulform von \(\mathfrak{C}\) mit einem Nullpunkt zwölfter Ordnung in der Spitze \(\omega=i\infty\). Also ist dies Produkt bis auf einen konstanten Faktor einfach gleich \(z^{24}\). Man gelangt zu der Gleichung:
\[\sqrt[24]{\Delta'\cdot\Delta}=\sqrt[4]{11}z,\]
indem man zur Bestimmung des Faktors beiderseits das erste Glied der Reihe heranzieht. Hiernach verhalten sich \(\sqrt{\Delta'}\) und \(\sqrt{\Delta}\) bei den Substitutionen von \(\mathfrak{T}\) gleich; denn sie sind bis auf das Vorzeichen invariant, und ihr Produkt ist invariant. Somit sind \((\sqrt{\Delta'}\pm\sqrt{\Delta})^{2}\) zwei Formen von \(\mathfrak{C}\) und als solche durch homogene ganze Funktionen sechsten Grades in \(y^{2}\) und \(z^{2}\) darstellbar. Insbesondere ist:
\[(\sqrt{\Delta'}-\sqrt{\Delta})^{2}=\Delta'+\Delta-2\sqrt{\Delta'\Delta}\] \NFolio{FR3}{433}eine solche Funktion sechsten Grades mit rationalen Zahlenkoeffizienten, die in der Ecke \(e_1\) von \(\mathbf{C}\) verschwindet, also mit der im rationalen Körper „irreduzibelen“ Funktion:
\[y^{-2}\cdot f_2^{2}=y^{6}-2^{2}\cdot 5y^{4}z^{2}+2^{3}\cdot 7y^{2}z^{4}-2^{2}\cdot 11z^{6}\]
sicher einen Faktor gemein hat. Demnach ist diese Funktion überhaupt Teiler von \((\sqrt{\Delta'}-\sqrt{\Delta})^{2}\). Da man außerdem noch einen Nullpunkt in der Spitze \(i\infty\) nachweist, so ist:
\[\frac{y^{2}(\sqrt{\Delta'}-\sqrt{\Delta})^{2}}{z^{2}\cdot f_2^{2}}\]
eine ganze Modulform, deren Quadratwurzel gegenüber \(W\) invariant ist. Somit folgt der Ansatz:
\[y(\sqrt{\Delta'}-\sqrt{\Delta})=z(ay^{2}+bz^{2})\cdot f_2.\]
Zur Bestimmung von \(a\) und \(b\) genügen zwei Reihenglieder; man findet:
\[y(\sqrt{\Delta'}-\sqrt{\Delta})=-z(y^{2}-11z^{2})\cdot f_2.\]
Zur Prüfung des Ergebnisses kann der Umstand dienen, daß sich \((\sqrt{\Delta'}+\sqrt{\Delta})\) in \(y\) und \(z\) allein (also ohne Adjunktion von \(f_2\)) darstellen lassen muß. Dies bestätigt sich; man findet:
\[\sqrt{\Delta'}+\sqrt{\Delta}=yz(y^{4}-3\cdot 7y^{2}z^{2}+2^{3}\cdot 11z^{4}).\]
Für \(\sqrt{\Delta}\) und \(\sqrt{\Delta'}\) selbst gelangt man zu den Darstellungen:
\[2y\sqrt{\Delta},\ 2y\sqrt{\Delta'}=z\big(y^{2}(y^{4}-3\cdot 7y^{2}z^{2}+2^{3}\cdot 11z^{4})\pm(y^{2}-11z^{2})f_2\big).\]

Für das elliptische Gebilde, das durch das Transformationspolygon \(\mathbf{T}\) des Geschlechtes 1 erklärt ist, legen wir nun eine einwertige Funktion \(\tau(\omega)\) des Klassenpolygons \(\mathbf{C}\) zugrunde und eine vierwertige Funktion \(\sigma(\omega)\) von \(\mathbf{T}\), die als Quadratwurzel einer ganzen Funktion vierten Grades von \(\tau\) zu erklären ist. Wir haben zu setzen:
\[\tau(\omega)=\left(\frac{y(\omega_1, \omega_2)}{z(\omega_1, \omega_2)}\right)^{2},\quad \sigma(\omega)=\frac{f_2(\omega_1, \omega_2)}{z(\omega_1, \omega_2)^{4}}.\]
Dann besteht die Relation:
\[\EqKey{or-eq-1090-5}\sigma=\sqrt{\tau(\tau^{3}-20\tau^{2}+56\tau-44)},\tag{5}\]
die als algebraische Erklärung des elliptischen Gebildes dient. Aus den Formeln für \(g_2\), \(g_3\) und \(\Delta\) ergibt sich dann für \(J\) als Funktion des Gebildes die Darstellung:
\[\EqKey{or-eq-1090-6}\left\{\begin{aligned} J:(J-1):1=\ &\tau(61\tau^{2}-2^{4}\cdot 23\tau+2^{5}\cdot 11-2^{2}\cdot 3\cdot 5\sigma)^{3} \\ &:\tau\big(5\cdot 7\cdot 19\tau^{3}-2^{4}\cdot 3\cdot 7\cdot 23\tau^{2}+2^{6}\cdot 3\cdot 7\cdot 11\tau \\ &\quad-2^{3}\cdot 7\cdot 11^{2}-2\cdot 3^{2}\sigma(37\tau-2^{3}\cdot 11)\big)^{2} \\ &:2^{4}\cdot 3^{3}\big(\tau(\tau^{2}-3\cdot 7\tau+2^{3}\cdot 11)+\sigma(\tau-11)\big)^{2}. \end{aligned}\right.\tag{6}\]

Zur Berechnung der Klasseninvariante für \(D=-11\) hat man für gleichzeitig verschwindende \(\sigma\), \(\tau\) entsprechend \Go{or-eq-1090-5}{(5)} und \Go{or-eq-1090-6}{(6)} zu setzen:
\[\sigma^{2}=-44\tau,\quad j=\frac{4\tau\cdot 2^{15}\cdot 11^{3}}{(-11\sigma)^{2}}=-\frac{4\tau\cdot 2^{15}\cdot 11^{3}}{11^{2}\cdot 44\tau}=-2^{15},\] \NFolio{FR3}{434}womit die Formel \Go{or-eq-1006-9}{(9)} \Go{or-f-FR3-396}{S. 396} bestätigt wird. Zur Berechnung der drei Klasseninvarianten für \(D=-44\):
\[j(i\sqrt{11}),\quad j\left(\frac{-1+i\sqrt{11}}{3}\right),\quad j\left(\frac{1+i\sqrt{11}}{3}\right)\]
löst man \emph{die rationale Resolvente der Klassengleichung für \(D=-44\)}:
\[\EqKey{or-eq-1091-7}\tau^{3}-20\tau^{2}+56\tau-44=0\tag{7}\]
und hat ihre Wurzeln, da \(\sigma=0\) ist, entsprechend \Go{or-eq-1090-6}{(6)} in:
\[j=\frac{4(61\tau^{2}-368\tau+352)^{3}}{\tau(\tau^{2}-21\tau+88)^{2}}\]
einzutragen. Die kubische Gleichung \Go{or-eq-1091-7}{(7)} muß nach Adjunktion von \(\sqrt{-44}=2i\sqrt{11}\) zyklisch werden. Das bestätigt sich sofort, da die nach \GoV{I}{or-eq-1133-2}{(2)} in \GoV{I}{or-f-FR1-396}{I, 396} zu berechnende Diskriminante dieser Gleichung gleich \(-4^{2}\cdot 11^{3}\) ist. Die a. a. O. unter (6) angegebene zyklische Resolvente lautet hier:
\[Z^{3}-232Z-44i\sqrt{11}=0,\]
die nach den dortigen Angaben weiter zu behandeln ist. Die Endformeln sind etwas umständlich.

Der zweite Ansatz zur Berechnung der zu \(s=11\) gehörenden Klasseninvarianten kann zwar nur noch zur Kontrolle früherer Ergebnisse dienen, soll aber der Methode halber besprochen werden. Man knüpft an die Gleichung:
\[\big(J(\omega)-1\big)-\big(J[W(\omega)]-1\big)=0,\]
die auf Grund von \Go{or-eq-1090-6}{(6)} bei Benutzung der Abkürzungen:
\[\begin{aligned} \varphi(\tau)&=5\cdot 19\tau^{3}-2^{4}\cdot 3\cdot 23\tau^{2}+2^{6}\cdot 3\cdot 11\tau-2^{3}.11^{2}, \\ \psi(\tau)&=\tau^{2}-3\cdot 7\tau+2^{3}\cdot 11 \end{aligned}\]
nach Fortlassung überflüssiger Faktoren zu den beiden folgenden Gleichungen hinführt:
\[\frac{7\varphi(\tau)-18\sigma(37\tau-88)}{\tau\psi(\tau)+\sigma(\tau-11)}=\pm\frac{7\varphi(\tau)+18\sigma(37\tau-88)}{\tau\psi(\tau)-\sigma(\tau-11)}.\]
Die sich einstellende Gleichung \(\sigma=0\), zu \(D=-11\) und \(-44\) zurückführend, lassen wir fort. Dann bleiben die beiden Gleichungen:
\[\begin{aligned} 18\tau\psi(\tau)(37\tau-88)+7\varphi(\tau)(\tau-11)&=0, \\ 7\tau\varphi(\tau)\psi(\tau)+18\sigma^{2}(\tau-11)(37\tau-88)&=0. \end{aligned}\]
Den Faktor \(\sigma^{2}\) ersetzt man durch seinen Ausdruck in \(\tau\). Bei Entwicklung der Gleichungen fällt beide Male der Faktor \(11^{3}\) heraus, und man gelangt zu:
\[\begin{aligned} \tau^{4}-23\tau^{3}+144\tau^{2}-232\tau+56&=0, \\ \tau^{5}-33\tau^{4}+352\tau^{3}-1408\tau^{2}+2112\tau-1024&=0. \end{aligned}\]
Hierin müssen die ursprünglichen und abgeleiteten Formklassen für \(D=-43\), \(-40\), \(-35\), \(-28\), \(-19\), \(-8\) oder die ursprünglichen \NFolio{FR3}{435}Klassen für \(D=-43\), \(-40\), \(-35\), \(-28\), \(-19\), \(-8\), \(-7\) enthalten sein. In der Tat sind beide Gleichungen in folgender Art reduzibel:
\[\begin{aligned} (\tau-2)(\tau-7)(\tau^{2}-14\tau+4)&=0, \\ (\tau-1)(\tau-4)(\tau-16)(\tau^{2}-12\tau+16)&=0. \end{aligned}\]
Die Lösungen verteilen sich entsprechend den auftretenden Irrationalitäten auf die sieben genannten Diskriminanten:
\[\begin{array}{lll} D=-43, & \tau=16, & \sigma=\pm 8i\sqrt{43}, \\ D=-40, & \tau=7\pm 3\sqrt{5}, & \sigma=\pm i\sqrt{2}(2\pm\sqrt{5})(11\pm\sqrt{5}), \\ D=-35, & \tau=6\pm 2\sqrt{5}, & \sigma=\pm i\sqrt{7}(3\pm\sqrt{5})\Sic{212}, \\ D=-28, & \tau=7, & \sigma=\pm 17i\sqrt{7}, \\ D=-19, & \tau=4, & \sigma=\pm 4i\sqrt{19}, \\ D=-8, & \tau=2, & \sigma=\pm 2i\sqrt{2}, \\ D=-7, & \tau=1, & \sigma=\pm i\sqrt{7}. \end{array}\]
Die Eintragung der gefundenen Werte in \Go{or-eq-1090-6}{(6)} bestätigt in jedem Falle die früher schon berechneten Werte der Klasseninvarianten.

II. \Sp{Transformationsgrad} \(s=17\). Das Klassenpolygon \(\mathbf{C}\) dieses Grades ist in \Go{or-fig-FR3_435.22}{Fig. 22} dargestellt. Es hat zunächst fünf Symmetriekreise von Spiegelungen der Gruppe \(\overline{\mathfrak{C}}\) zu Seiten, nämlich, abgesehen von den beiden Geraden und dem Kreise \(s_1\) der Spiegelung \(\overline{W}\), die Kreise \(s_2\) und \(s_3\) mit den Gleichungen und Spiegelungen:
\[\begin{aligned} &(s_2),\quad 17(\xi^{2}+\eta^{2})+17\xi+4=0, && \omega'=\frac{-17\overline{\omega}-8}{34\overline{\omega}+17}, \\ &(s_3),\quad 34(\xi^{2}+\eta^{2})+17\xi+2=0, && \omega'=\frac{-17\overline{\omega}-4}{68\overline{\omega}+17}. \end{aligned}\]
Die beiden in \(e_3\) zusammenstoßenden Seiten, die den Kreis der Gleichung:
\[17(\xi^{2}+\eta^{2})+12\xi+2=0\] \NFolio{FR3}{436}zusammensetzen, sind aufeinander bezogen durch die elliptische Substitution der Periode 2:
\[\omega'=\frac{-17\omega-6}{51\omega+17},\]
deren Fixpunkt \(e_3\) sogleich angegeben werden wird. Von den Ecken gehört \(e_4\), bei \(\omega=\frac{-4+i}{17}\) gelegen, zur elliptischen Substitution:
\[\omega'=\frac{-4\omega-1}{17\omega+4},\]
die bereits in der Gruppe \(\mathfrak{T}\) enthalten ist. Die Ecken \(e_1\), \(e_2\), \(e_3\) und \(e_3'\), gelegen bei:
\[\omega=\frac{i}{\sqrt{17}},\quad \frac{-\sqrt{17}+i}{2\sqrt{17}},\quad \frac{-\sqrt{17}+i}{3\sqrt{17}},\quad \frac{\sqrt{17}+i}{3\sqrt{17}},\]
liefern die repräsentierenden Formen \((17, 0, 1)\), \((34, 34, 9)\), \((51, \pm 34, 6)\) für die vier Klassen mit \(D=-68\). Sie sind bzw. äquivalent mit den reduzierten Formen \((1, 0, 17)\), \((2, 2, 9)\), \((3, \mp 2, 6)\), deren beide ersten ambig sind.

\Figs{\OneFig{FR3_435.22}{22}}
Zur Bildung der Reihen \Go{or-eq-1079-4}{(4)} hat man, da \(c\) gerade sein muß, die Formen \((1, 2, 18)\), \((9, 2, 2)\), \((3, 2, 6)\) zugrunde zu legen. Die zweite Reihe verschwindet identisch. Die erste und dritte Reihe liefern folgende Modulformen:
\[\begin{aligned} y(\omega_1, \omega_2)&=\frac{2\pi}{\omega_2}q^{\frac{1}{2}}(1+q^{4}-q^{8}-2q^{10}+q^{12}-2q^{16}+q^{24}+\cdots), \\ z(\omega_1, \omega_2)&=\frac{2\pi}{\omega_2}q^{\frac{3}{2}}(1-q^{2}-q^{4}+q^{10}+q^{14}-q^{24}-\cdots). \end{aligned}\]
Die Produkte \(y(\sqrt[4]{\Delta})^{3}\) und \(z\sqrt[4]{\Delta}\) nehmen gegenüber einer Substitution der (homogenen) Gruppe \(\mathfrak{T}\) den Faktor \(\left(\frac{\alpha}{17}\right)\) an.

Da der Index der Transformationsgruppe \(\nu=18\) ist, so hat jede der Formen \(y\) und \(z\) in \(\mathbf{T}\) Nullpunkte in der Gesamtordnung \(\frac{3}{2}\). Die Form \(z\) hat in der Spitze \(\omega=i\infty\) einen Nullpunkt der Ordnung \(\frac{3}{4}\), so daß die Ordnung \(\frac{3}{4}\) übrigbleibt. Hieraus geht leicht hervor, daß \(z\) gegenüber der homogenen Substitution \(W\):
\[\omega'\Sic{213}=\frac{i\omega_2}{\sqrt{17}},\quad \omega_2'=-i\sqrt{17}\omega_1\]
invariant ist, und daß wie bei \(s=11\) die Beziehung besteht:
\[\sqrt[24]{\Delta'\cdot\Delta}=\sqrt[4]{17}z.\]
Die Form \(y\) hat zunächst einen Nullpunkt der Ordnung \(\frac{1}{4}\) in der Spitze \(\omega=i\infty\). Da weiter ein Nullpunkt gebrochener Ordnung des Nenners 4 nur noch in der Spitze \(\omega=0\) auftreten kann, so liegt hier ein Nullpunkt der Ordnung \(\frac{1}{4}\) oder \(\frac{3}{4}\). Letzteres ist unmöglich, da dann nur noch \NFolio{FR3}{437}ein Nullpunkt der Ordnung \(\frac{1}{2}\) auftreten würde, der nur in \emph{einem} der beiden Punkte \(e_4\), \(e_4'\) liegen müßte (einzige Fixpunkte elliptischer Substitutionen der Periode 2 am Rande von \(\mathbf{T}\)). Aber wegen der Symmetrie in bezug auf die imaginäre Achse müßte \(y\) auch im anderen dieser beiden Punkte verschwinden, was nicht angeht. Also liegt auch bei \(\omega=0\) ein Nullpunkt der Ordnung \(\frac{1}{4}\). Der Rest wird von zwei Nullpunkten der Ordnung \(\frac{1}{2}\) in \(e_4\) und \(e_4'\) geliefert, wie man leicht erkennt, da man anderenfalls eine \emph{ein}wertige Funktion von \(\mathbf{T}\) konstruieren könnte. Da hiernach \(y\) im Punkte \(e_1\) nicht verschwindet, so steht auch die Invarianz von \(y\) gegenüber \(W\) fest.

Eine einwertige Funktion \(\tau(\omega)\) des Klassenpolygons \(\mathbf{C}\) hat man in:
\[\tau(\omega)=\left(\frac{y(\omega_1, \omega_2)}{z(\omega_1, \omega_2)}\right)^{2}=q^{-2}(1+2q^{2}+7q^{4}+12q^{6}+\cdots)\]
mit dem Pol bei \(\omega=i\infty\) und dem Nullpunkte im Eckenzyklus \(e_4\), \(e_4'\). Wie bei \(s=11\) hat man dann wieder in:
\[\varkappa y(\omega_1, \omega_2)^{2}+\lambda z(\omega_1, \omega_2)^{2}\]
die Primform des Klassenpolygons, durch deren Produkte die übrigen ganzen Formen von \(\mathbf{C}\) darstellbar sind. Das Transformationspolygon \(\mathbf{T}\) wird durch \(\tau(\omega)\) auf eine zweiblätterige \Sp{Riemann}sche Fläche mit vier Verzweigungspunkten abgebildet, deren Verzweigungsform nach folgender auch weiterhin anzuwendender Methode gefunden wird. Wir verstehen unter \((\omega, d\omega)\) den Differentialausdruck:
\[(\omega, d\omega)=\omega_1\cdot d\omega_2-\omega_2\cdot d\omega_1=-\omega_2^{2}\cdot d\omega,\]
der gegenüber der unimodular geschriebenen (homogenen) Gruppe \(\mathfrak{T}\) invariant ist und gegenüber \(W\) Zeichenwechsel erfährt. Man hat alsdann in:
\[\frac{d\tau(\omega)}{(\omega, d\omega)}=-\frac{1}{\omega_2^{2}}\frac{d\tau(\omega)}{d\omega}\]
eine Modulform der Gruppe \(\mathfrak{T}\), die bei Ausübung von \(W\) Zeichenwechsel erleidet. Diese Modulform ist im Innern der \(\omega\)-Halbebene überall endlich, und sie verschwindet nur an den Stellen, wo die Winkeltreue der Abbildung der \(\omega\)-Halbebene auf die \(\tau\)-Ebene unterbrochen ist. Also hat sie in \(\mathbf{C}\) gemessen fünf Nullpunkte der Ordnung \(\frac{1}{2}\) in den Ecken \(e_1\), \(e_3\), \(e_3'\) und den beiden Eckenzyklen \(e_2\), \(e_2'\) und \(e_4\), \(e_4'\). Den letzten Nullpunkt, der für die gesuchte Verzweigungsform nicht in Betracht kommt, heben wir durch Division mit \(y\) fort. Um bei \(\omega=i\infty\) ein möglichst einfaches Verhalten zu erzielen, setzen wir noch den Faktor \(-2\pi iz^{3}\) hinzu und gelangen zur Modulform \((-4)^{\text{ter}}\) Dimension:
\[v(\omega_1, \omega_2)=\left(\frac{2\pi}{\omega_2}\right)^{4}q^{2}(1-3q^{2}-8q^{4}+q^{6}+6q^{8}+24q^{10}-28q^{12}+21q^{14}+\cdots).\]
Diese Form hat dann, abgesehen von einem Nullpunkt erster Ordnung in der Spitze \(i\infty\), in \(\mathbf{C}\) gemessen, gerade genau an jenen vier Stellen Nullpunkte der Ordnung \(\frac{1}{2}\), die die Verzweigungspunkte liefern. Das Quadrat von \(v\) ist nun als viergliedriges Primformprodukt, mithin als homogene \NFolio{FR3}{438}Funktion vierten Grades von \(y^{2}\) und \(z^{2}\) darstellbar, und die dabei auftretenden Koeffizienten bestimmt man wie üblich aus den Reihen. Man gelangt zur Darstellung:
\[v^{2}=y^{8}-6y^{6}z^{2}-27y^{4}z^{4}-28y^{2}z^{6}-16z^{8},\]
womit die gesuchte Verzweigungsform gewonnen ist. Als zweite Funktion \(\sigma(\omega)\) des Transformationspolygons \(\mathbf{T}\) reiht sich damit an \(\tau(\omega)\) an:
\[\EqKey{or-eq-1097-8}\sigma(\omega)=\frac{v(\omega_1, \omega_2)}{z(\omega_1, \omega_2)^{4}},\quad \sigma=\sqrt{\tau^{4}-6\tau^{3}-27\tau^{2}-28\tau-16};\tag{8}\]
durch die letzte Gleichung ist das dem Polygon \(\mathbf{T}\) entsprechende elliptische Gebilde algebraisch erklärbar.

Die Darstellung von \(J(\omega)\) oder \(j(\omega)\) als rationale Funktion von \(\tau\) und \(\sigma\) gewinnt man nach derselben Methode wie bei \(s=11\). Es findet sich:
\[\EqKey{or-eq-1098-9}j=\frac{4\big(5(29\tau^{3}-2\cdot 17\tau^{2}-103\tau-2^{2}\cdot 3^{2})-2^{3}\cdot 3\cdot\sigma(2\cdot 3\tau+1)\big)^{3}}{\big(\tau^{4}-2\cdot 7\tau^{3}+41\tau^{2}+2^{2}\cdot 13\tau-2\cdot 47+\sigma(\tau^{2}-11\tau+2\cdot 13)\big)^{2}}.\tag{9}\]

Der zweite Ansatz zur Berechnung von Klasseninvarianten würde hier als neu die Diskriminanten \(-67\) (mit \(h=1\)) und \(-59\) (mit \(h=3\)) liefern, die indessen auf anderem Wege leichter zugänglich sind. Es haftet hier demnach das Interesse allein am ersten Ansatze und damit an der Diskriminante \(D=-68\), bei der die Klassenanzahl \(h=4\) ist. Als besonders einfache \emph{Resolvente der Klassengleichung für \(D=-68\)} entnehmen wir aus \Go{or-eq-1097-8}{(8)}:
\[\EqKey{or-eq-1099-10}\tau^{4}-6\tau^{3}-27\tau^{2}-28\tau-16=0.\tag{10}\]
Diese Gleichung muß, da wir zwei Geschlechter haben, nach Adjunktion von \(\sqrt{17}\) reduzibel werden und in zwei im Körper \((\mathfrak{R}, \sqrt{17})\) irreduzibele quadratische Gleichungen zerfallen. In der Tat sind diese beiden Gleichungen:
\[\tau^{2}-(3\pm\sqrt{17})\tau-\frac{19\pm 5\sqrt{17}}{2}=0.\]
Die vier Lösungen \(\tau\) sind:
\[\tau=\frac{3+\sqrt{17}}{2}\pm 2\sqrt{4+\sqrt{17}},\quad \tau=\frac{3-\sqrt{17}}{2}\pm 2i\sqrt{-4+\sqrt{17}}.\]
Der Klassenkörper der Diskriminante \(-68\) ist vom achten Grade und erklärbar als \(\big(\mathfrak{R}, \sqrt{4+\sqrt{17}},\allowbreak i\sqrt{-4+\sqrt{17}}\big)\) oder \(\big(\mathfrak{R}, i, \sqrt{4+\sqrt{17}}\big)\). Die Quadratwurzel der Diskriminante \(\sqrt{-68}\) ist, wie es sein muß, im Klassenkörper, d. h. im \Sp{Galois}schen Körper der Gleichung \Go{or-eq-1099-10}{(10)} enthalten (nicht alle Klassen sind ambig). Die Klasseninvarianten selbst gewinnt \NFolio{FR3}{439}man aus \Go{or-eq-1098-9}{(9)}, indem man \(\sigma=0\) setzt und nacheinander die vier berechneten Wurzeln \(\tau\) einträgt:
\[\begin{aligned} j(i\sqrt{17}),\ j\left(\frac{-1+i\sqrt{17}}{2}\right)&=125\big[(4+\sqrt{17})(23+11\sqrt{17}) \\ &\quad\pm(7+2\sqrt{17})(9+\sqrt{17})\sqrt{4+\sqrt{17}}\big]^{3}, \\ j\left(\frac{\mp 1+i\sqrt{17}}{3}\right)&=125\big[(4-\sqrt{17})(23-11\sqrt{17}) \\ &\quad\pm i(7-2\sqrt{17})(9-\sqrt{17})\sqrt{-4+\sqrt{17}}\big]^{3}. \end{aligned}\]

III. \Sp{Transformationsgrad} \(s=19\). Die Verhältnisse gestalten sich ähnlich wie bei den Graden 11 und 17. Es genüge, wegen der Seiten \(s_2\) und \(s_3\) von \(\overline{\mathbf{C}}\) (vgl. \Go{or-fig-FR3_439.23}{Fig. 23}) die Formeln zu notieren:
\[\begin{aligned} &38(\xi^{2}+\eta^{2})+38\xi+9=0, && \omega'=\frac{-19\overline{\omega}-9}{38\overline{\omega}+19}, \\ &57(\xi^{2}+\eta^{2})+38\xi+6=0, && \omega'=\frac{-19\overline{\omega}-6}{57\overline{\omega}+19}. \end{aligned}\]
Die Ecke \(e_2\), bei \(\omega=\frac{-\sqrt{19}+i}{2\sqrt{19}}\) gelegen, liefert die repräsentierende Form \((19, 19, 5)\) für die eine bei \(D=-19\) auftretende Klasse, die mit der reduzierten Form \((1, 1, 5)\) äquivalent ist. Die Ecken \(e_1\), \(e_3\) und \(e_3'\), letztere bei \(\omega=\frac{\mp\sqrt{19}+i}{4\sqrt{19}}\) gelegen, ergeben für \(D=-76\) die repräsentierenden Formen \((19, 0, 1)\), \((76, \pm 38, 5)\) der drei Formklassen; sie sind bzw. mit den reduzierten Formen \((1, 0, 19)\), \((4, \mp 2, 5)\) äquivalent. Die Ecken \(e_2\) und \(e_3\) sind Fixpunkte der elliptischen Substitutionen der Periode 2:
\[\omega'=\frac{-19\omega-10}{38\omega+19},\quad \omega'=\frac{-19\omega-5}{76\omega+19},\]
die erst in der Klassengruppe auftreten und uns deshalb mit quadratischen Formen versahen. Der Eckpunkt \(e_4\), bei \(\omega=\frac{-15+i\sqrt{3}}{38}\) gelegen, ist Fixpunkt der elliptischen Substitution der Periode 3:
\[\omega'=\frac{-7\omega-3}{19\omega+8},\] \NFolio{FR3}{440}die bereits in der Transformationsgruppe enthalten ist. Am Klassenpolygon gehören \(e_4\) und \(e_4'\) zu einem Zyklus zusammen, während am Polygon \(\mathbf{T}\) diese Punkte zwei getrennte Ecken bilden.

\Figs{\OneFig{FR3_439.23}{23}}
Man setze nun die beiden Reihen \Go{or-eq-1077-1}{(1)} und \Go{or-eq-1078-3}{(3)} \Go{or-f-FR3-427}{S. 427} ff. für die reduzierte Form \((1, 1, 5)\) der Diskriminante \(-19\) an. Sie liefern uns die beiden Modulformen:
\[\begin{aligned} y(\omega_1, \omega_2)&=\frac{2\pi}{\omega_2}(1+2q^{2}+2q^{8}+4q^{10}+4q^{14}+2q^{18}+\cdots), \\ z(\omega_1, \omega_2)&=\frac{2\pi}{\omega_2}(q-q^{5}-q^{7}+q^{9}-q^{11}-q^{17}+q^{19}+\cdots). \end{aligned}\]
Gegenüber einer Substitution der Transformationsgruppe sind \(y\) und \(z\cdot\sqrt{\Delta}\) invariant bis auf den Faktor \(\left(\frac{\alpha}{19}\right)\). Jede der beiden Formen hat in \(\mathbf{T}\) Nullpunkte der Gesamtordnung \(\frac{5}{3}\). Für Nullpunkte gebrochener Ordnungen kommen nur die beiden parabolischen Spitzen \(\omega=i\infty\) und \(\omega=0\) und die beiden elliptischen Ecken \(e_4\) und \(e_4'\) in Frage. Die Form \(y\) verschwindet zufolge ihrer Reihe, die ausschließlich positive Koeffizienten hat, weder bei \(i\infty\) noch bei 0. Da bei \(e_4\) und \(e_4'\) wegen der symmetrischen Lage, wenn überhaupt, Nullpunkte gleicher Ordnung vorliegen und eine ganzzahlige Ordnung als Rest bleiben muß, so liegt in jeder dieser Ecken ein Nullpunkt der Ordnung \(\frac{1}{3}\). Es bleibt nur noch ein Nullpunkt erster Ordnung über, der (wegen der Unmöglichkeit einer einwertigen Funktion auf \(\mathbf{T}\)) nur an einer der Stellen \(e_1\), \(e_2\) liegen kann. Aber in \(e_1\) ist \(y\) wegen der positiven Reihenkoeffizienten von 0 verschieden; also verschwindet \(y\) in \(e_2\), womit alle Nullpunkte erschöpft sind. Die Form \(z\) verschwindet bei \(i\infty\) in der Ordnung \(\frac{1}{2}\). Ein weiterer Nullpunkt liegt in der Spitze 0 von \(\mathbf{T}\). Hier verschwindet nämlich \(z\sqrt{\Delta}\) wegen der Invarianz gegenüber \(\omega'=\frac{\omega}{19\omega+1}\) in ganzzahliger Ordnung\Fn{\(\sqrt{\Delta}\) verschwindet in gebrochener Ordnung des Nenners 2.}, also \(z\) in der Ordnung \(\frac{1}{2}\), da die Ordnung \(\frac{3}{2}\) nicht mehr disponibel ist. Der Rest \(\frac{2}{3}\) verteilt sich auf zwei Nullpunkte der Ordnung \(\frac{1}{3}\) in \(e_4\) und \(e_4'\).

Aus der Lage der Nullpunkte und dem Nichtverschwinden von \(y\) und \(z\) in \(e_1\) folgt nun wieder die Invarianz von \(y\) und \(z\) gegenüber der Substitution \(W\):
\[\omega_1'=\frac{i\omega_2}{\sqrt{19}},\quad \omega_2'=-i\sqrt{19}\omega_1.\]
Man konstruiert demnach wieder in:
\[\varkappa y(\omega_1, \omega_2)^{2}+\lambda z(\omega_1, \omega_2)^{2}\]
eine Schar von Primformen für das Klassenpolygon \(\mathbf{C}\) mit einem einzigen beweglichen Nullpunkt erster Ordnung. Man darf aber bei den nachfolgenden Überlegungen nicht außer acht lassen, daß alle diese Formen \NFolio{FR3}{441}einen festen Nullpunkt der Ordnung \(\frac{2}{3}\) im Eckenzyklus \(e_4\), \(e_4'\) von \(\mathbf{C}\) gemein haben.

Im Quotienten von \(y^{2}\) und \(z^{2}\) heben sich diese Nullpunkte auf, so daß wir wieder in:
\[\tau(\omega)=\left(\frac{y(\omega_1, \omega_2)}{z(\omega_1, \omega_2)}\right)^{2}=q^{-2}(1+4q^{2}+6q^{4}+\cdots)\]
eine einwertige Funktion des Klassenpolygons haben mit dem Pole in der Spitze \(i\infty\) und dem Nullpunkt in der Ecke \(e_2\).

Die Gleichung vierten Grades in \(\tau\) für die Verzweigungspunkte der zweiblättrigen \Sp{Riemann}sche\Sic{214} Fläche über der \(\tau\)-Ebene, die dem Polygon \(\mathbf{T}\) entspricht, stellt man wie bei \(s=17\) her. Zunächst hat man in:
\[\frac{d\tau(\omega)}{(\omega, d\omega)}=-\frac{1}{\omega_2^{2}}\frac{d\tau(\omega)}{d\omega}\]
eine Modulform \((-2)^{\text{ter}}\) Dimension, die gegenüber \(W\) Zeichenwechsel erfährt, und für die man in der Spitze \(i\infty\), mithin auch in der Spitze \(\omega=0\), aus der Reihenentwicklung einen Pol erster Ordnung feststellt, während sie weitere Pole nicht besitzt. Also ist:
\[z(\omega_1, \omega_2)^{2}\frac{d\tau(\omega)}{(\omega, d\omega)}\]
eine bei \(i\infty\) und 0 nicht verschwindende ganze Modulform \((-4)^{\text{ter}}\) Dimension, die gegenüber \(W\) Zeichenwechsel erfährt und deren Nullpunkte in der Gesamtordnung \(\frac{20}{3}\) (in \(\mathbf{T}\)) leicht feststellbar sind. Bezieht man die Ordnungen der Nullpunkte auf das Klassenpolygon, so muß die Gesamtordnung \(\frac{10}{3}\) herauskommen. Nun liefert \(z^{2}\) nur einen im Eckenzyklus \(e_4\), \(e_4'\) gelegenen Nullpunkt der Ordnung \(\frac{2}{3}\). Die Ableitung \(\frac{d\tau}{d\omega}\) aber liefert Nullpunkte überall da, wo die Winkeltreue der durch \(\tau(\omega)\) vermittelten Abbildung unterbrochen ist. Man hat also Nullpunkte je der Ordnung \(\frac{1}{2}\) (in \(\mathbf{C}\)) in den Ecken \(e_1\), \(e_3\), \(e_3'\) und in dem Zyklus \(e_2\), \(e_2'\) und einen weiteren Nullpunkt der Ordnung \(\frac{2}{3}\) im Zyklus \(e_4\), \(e_4'\). Hiernach hat der Ausdruck:
\[v(\omega_1, \omega_2)=-2i\pi\frac{z^{2}}{y}\frac{d\tau}{(\omega, d\omega)},\]
für den man die Reihenentwicklung:
\[v(\omega_1, \omega_2)=\left(\frac{2\pi}{\omega_2}\right)^{3}(1-2q^{2}-4q^{4}-14q^{6}-22q^{8}-48q^{10}-\cdots)\]
findet, Nullpunkte je der Ordnung \(\frac{1}{2}\) in den Ecken \(e_1\), \(e_3\), \(e_3'\) von \(\mathbf{C}\) und einen solchen der Ordnung 1 im Zyklus \(e_4\), \(e_4'\).

Das Quadrat der Form \(v\) ist nun als dreigliedriges Produkt von Primformen des Klassenpolygons, mithin als homogene Funktion dritten Grades von \(y^{2}\) und \(z^{2}\) darstellbar. Die Reihen liefern leicht als Ausdruck von \(v^{2}\) in \(y^{2}\) und \(z^{2}\):
\[v^{2}=y^{6}-2^{4}y^{4}z^{2}+2^{6}y^{2}z^{4}-2^{2}\cdot 19z^{6}.\] \NFolio{FR3}{442}Erklären wir endlich \(\sigma(\omega)\) durch:
\[\sigma(\omega)=\frac{vy}{z^{4}}=-\frac{2i\pi}{z^{2}}\frac{d\tau}{(\omega, d\omega)},\]
so haben wir in \(\tau(\omega)\) und \(\sigma(\omega)\) zwei durch die Relation:
\[\EqKey{or-eq-1106-11}\sigma=\sqrt{\tau(\tau^{3}-16\tau^{2}+64\tau-76)}\tag{11}\]
verbundene Funktionen von \(\mathfrak{T}\), durch die alle Funktionen dieser Gruppe rational darstellbar sind.

Die Gewinnung des Ausdrucks für \(J(\omega)\) oder \(j(\omega)\) geschieht nach der bei \(s=11\) befolgten Methode. Die Rechnung ist nur dadurch ein wenig erschwert, daß man ständig auf den festen Nullpunkt der Primformen im Eckenzyklus \(e_4\), \(e_4'\) Rücksicht nehmen muß\Fn{Ausführliche Darlegung in „E. F.“ II, 412 ff.}. Die Darstellung kleiden wir sogleich in die weiterhin zweckmäßigste Gestalt:
\[\EqKey{or-eq-1107-12}\frac{\sqrt[3]{j}}{4\tau\sqrt[3]{\tau-1}}=\frac{181\tau^{3}-3\cdot 503\tau^{2}+2^{4}\cdot 211\tau-2^{5}\cdot 3\cdot 19-2^{2}\cdot 3\cdot 5\sigma(3\tau-5)}{(\tau^{2}-8\tau+\sigma)^{2}}.\tag{12}\]

Um hieraus die Klasseninvariante für \(D=-19\) abzuleiten, hat man \(\sigma\) und \(\tau\) entsprechend \Go{or-eq-1106-11}{(11)} unter Einhaltung der Beziehung \(\sigma^{2}=-76\tau\) unendlich klein werden zu lassen. Es ergibt sich aus \Go{or-eq-1107-12}{(12)}:
\[\frac{\sqrt[3]{j}}{-4\tau}=\frac{-2^{5}\cdot 3\cdot 19}{-76\tau},\quad \sqrt[3]{j}\left(\frac{-1+i\sqrt{19}}{2}\right)=-2^{5}\cdot 3,\]
womit die Formel \Go{or-eq-1016-16}{(16)} \Go{or-f-FR3-400}{S. 400} bestätigt ist. Als einfachste \emph{Resolvente der Klassengleichung für \(D=-76\)} entnimmt man aus \Go{or-eq-1106-11}{(11)}:
\[\tau^{3}-16\tau^{2}+64\tau-76=0.\]
Die Diskriminante dieser kubischen Gleichung berechnet sich zu \(4i\sqrt{19}\), so daß sie, wie es sein muß, im quadratischen Körper \((\mathfrak{R}, \sqrt{-76})\) zyklisch wird. Die Lösungen \(\tau\) sind:
\[\begin{gathered} \tau=\frac{1}{3}\big(16+e^{\frac{2i\pi\nu}{3}}\sqrt[3]{514+6\sqrt{57}}+e^{-\frac{2i\pi\nu}{3}}\sqrt[3]{514-6\sqrt{57}}\big), \\ \nu=0, 1, 2. \end{gathered}\]
Durch Eintragung dieser Werte neben \(\sigma=0\) in \Go{or-eq-1107-12}{(12)} gelangt man zu den Klasseninvarianten \(j(i\sqrt{19})\), \(j\left(\frac{\mp 1+i\sqrt{19}}{4}\right)\).

Beim zweiten Ansatz zur Berechnung von Klasseninvarianten für \(s=19\) benutzen wir die Abkürzung:
\[\Phi(\tau)=181\tau^{3}-1509\tau^{2}+3376\tau-1824\]
und haben dann die drei aus \Go{or-eq-1107-12}{(12)} entspringenden Gleichungen:
\[e^{\frac{2i\pi\nu}{3}}\frac{\Phi(\tau)-60\sigma(3\tau-5)}{(\tau^{2}-8\tau+\sigma)^{2}}=e^{-\frac{2i\pi\nu}{3}}\frac{\Phi(\tau)+60\sigma(3\tau-5)}{(\tau^{2}-8\tau-\sigma)^{2}}\]
mit \(\nu=0\), 1, 2. In Betracht kommen ursprüngliche und abgeleitete Formen für \(D=-76\), \(-75\), \(-72\), \(-67\), \(-60\), \(-51\), \(-40\), \(-27\), \NFolio{FR3}{443}\(-12\). Beschränken wir uns auf ursprüngliche Formen, so treten noch die Diskriminanten \(-19\), \(-15\), \(-8\), \(-3\) hinzu. Die gegen 3 teilerfremden Diskriminanten, auf die wir uns beschränken wollen, sind \(-76\), \(-67\), \(-40\), \(-19\), \(-8\). Sie werden von der vorstehenden Gleichung mit \(\nu=0\) geliefert werden. Sehen wir noch von den Lösungen \(\sigma=0\), \(\tau=0\), mithin von den schon erledigten Diskriminanten \(D=-76\) und \(-19\) ab, so bleibt für die Diskriminanten \(D=-67\), \(-40\), \(-8\) die Gleichung:
\[(\tau-8)\Phi(\tau)+60(3\tau-5)(\tau^{3}-16\tau^{2}+64\tau-38)=0.\]
Nach Ordnung lassen sich alle Koeffizienten durch \(19^{2}\) teilen; es bleibt die Gleichung:
\[\tau^{4}-17\tau^{3}+88\tau^{2}-152\tau+72=0.\]
Die linke Seite dieser Gleichung muß im rationalen Körper den genannten drei Diskriminanten entsprechend in drei Faktoren spaltbar sein. Diese Spaltung ist gegeben durch:
\[(\tau-2)(\tau-9)(\tau^{2}-6\tau+4)=0.\]
Die Ergebnisse der weiteren Rechnung stellen wir sogleich zusammen:
\[\begin{aligned} &D=-8,\quad \tau=2,\quad \sigma=2i\sqrt{2},\quad j(i\sqrt{2})=2^{6}\cdot 5^{3}, \\ &D=-67,\quad \tau=9,\quad \sigma=3i\sqrt{67},\quad j\left(\frac{-1+i\sqrt{67}}{2}\right)=-2^{15}\cdot 3^{3}\cdot 5^{3}\cdot 11^{3}, \\ &\begin{aligned} &D=-40,\quad \tau=3\pm\sqrt{5}, \\ &\sigma=3i\sqrt{2}(1\pm\sqrt{5}), \end{aligned}\quad j=2^{6}\cdot 3^{3}\cdot 5\sqrt{5}(\pm 2+\sqrt{5})^{3}(\mp 4+3\sqrt{5})^{3}\Sic{215}. \end{aligned}\]

IV. \Sp{Transformationsgrade} \(s=14\), 15 \Sp{und} 21. Diese Grade sind weit leichter zugänglich als die eben behandelten. Man kann ihre algebraische Theorie nach übereinstimmender Methode allein unter Benutzung der Modulform \(\Delta\) bewältigen\Fn{Wir benutzen hier wieder die durch \(\beta\equiv 0 \pmod{s}\) erklärten Transformationsgruppen.}.

1. \(s=14\). \Go{or-fig-FR3_444.24}{Fig. 24} (\Go{or-f-FR3-444}{S. 444}) stellt das Klassenpolygon \(\overline{\mathbf{C}}\) dar. Für die Seiten \(s_2\) und \(s_3\), die sich links und rechts an den Eckpunkt \(e_2\) anschließen, sind die Gleichungen und Spiegelungen durch:
\[\begin{aligned} &(s_2) & \xi^{2}+\eta^{2}+13\xi+42&=0, & \omega'&=\frac{-13\overline{\omega}-84}{2\overline{\omega}+13}, \\ &(s_3) & 5(\xi^{2}+\eta^{2})+56\xi+154&=0, & \omega'&=\frac{-28\overline{\omega}-154}{5\overline{\omega}+28} \end{aligned}\]
gegeben; die erste Spiegelung ist auch schon in der Transformationsgruppe \(\overline{\mathfrak{T}}\) enthalten. Die Ecken \(e_2\) und \(e_3\), Fixpunkte elliptischer Substitutionen der Periode 2 in \(\mathfrak{C}\), liegen bei:
\[\omega=\frac{-56+i\sqrt{14}}{9},\quad \omega=\frac{-14+i\sqrt{14}}{3}.\]
Die Punkte \(e_1\), \(e_2\), \(e_3\), \(e_3'\) liefern die repräsentierenden Formen:
\[(1, 0, 14),\quad (9, 112, 350),\quad (3, 28, 70),\quad (3, -28, 70)\] \NFolio{FR3}{444}für die vier Klassen mit \(D=-56\); die letzten drei Formen sind mit den reduzierten \((2, 0, 7)\), \((3, \mp 2, 5)\) äquivalent. Die Gruppe \(\overline{\mathfrak{C}}\) ist erweiterungsfähig durch die Spiegelung am Kreise \(e_3\), \(e_4\), gegeben durch:
\[\xi^{2}+\eta^{2}+14\xi+42=0,\quad \omega'=\frac{-7\overline{\omega}-42}{\overline{\omega}+7}.\]
Die erweiterte Gruppe hat als „DB“ ein Kreisbogenfünfeck mit vier rechten Winkeln und einem Winkel 0. Die Gleichung des die Ecken \(e_3\) und \(e_5\) verbindenden Kreisbogens ist:
\[\xi^{2}+\eta^{2}+8\xi+14=0,\]
und die Ecken \(e_1\), \(e_4\), \(e_3\), \(e_5\) liegen bzw. bei:
\[\omega=i\sqrt{14},\quad -7+i\sqrt{7},\quad \frac{-14+i\sqrt{14}}{3},\quad \frac{-7+i\sqrt{7}}{2}.\]
Die Seiten des Fünfecks sind wieder ausschließlich Symmetriekreise von Spiegelungen der erweiterten Gruppe.

\Figs{\OneFig{FR3_444.24}{24}}
Bei der algebraischen Behandlung des \(14^{\text{ten}}\) Grades sowie auch weiterhin bedienen wir uns der Abkürzung:
\[\Delta_s=\Delta_s(\omega_1, \omega_2)=\Delta\left(\frac{\omega_1}{s},\ \omega_2\right)\]
und notieren für die Reihe der sechsten Wurzel aus \(\Delta\) ein paar Anfangsglieder [vgl. \GoV{II}{or-eq-235-17}{(17)} in \GoV{II}{or-f-FR2-89}{II, 89}]:
\[\sqrt[6]{\Delta}(\omega_1, \omega_2)=\left(\frac{2\pi}{\omega_2}\right)^{2}q^{\frac{1}{3}}(1-4q^{2}+2q^{4}+\cdots).\]
Neben der Substitution \(W\) benutzen wir die zum Eckpunkt \(e_4\) gehörende Substitution der erweiterten Gruppe, die \(V\) heiße. Wir schreiben \(V\) und \(W\) homogen, aber nicht unimodular\Fn{Man beachte, daß \(V\) die auf \((\omega+7)\) transformierte Substitution \(W\) des Grades \(s=7\) ist.}:
\[\begin{aligned} &(V) && \omega_1'=7\omega_1+56\omega_2, && \omega_2'=-\omega_1-7\omega_2, \\ &(W) && \omega_1'=14\omega_2, && \omega_2'=-\omega_1. \end{aligned}\] \NFolio{FR3}{445}Es kommen hier die vier Formen \(\Delta_1=\Delta\), \(\Delta_2\), \(\Delta_7\), \(\Delta_{14}\) in Betracht. Aus dem Umstand, daß \(\Delta\) Modulform erster Stufe ist, stellt man als Wirkung der homogenen \(V\), \(W\) leicht fest:
\[\begin{aligned} &(V) && \Delta_1'=7^{-12}\Delta_7,\quad \Delta_7'=\Delta_1,\quad \Delta_2'=7^{-12}\Delta_{14},\quad \Delta_{14}'=\Delta_2, \\ &(W) && \Delta_1'=14^{-12}\Delta_{14},\quad \Delta_{14}'=\Delta_1,\quad \Delta_7'=2^{-12}\Delta_2,\quad \Delta_2'=7^{-12}\Delta_7. \end{aligned}\]

Alle vier Formen gehören zur vorliegenden Transformationsgruppe Der Quotient von \(\Delta_2\Delta_7\) und \(\Delta_1\Delta_{14}\) ist gegenüber \(W\) invariant, also eine Funktion des Polygons \(\mathbf{C}\). Aus dem Anfangsgliede der Reihe folgt ein Pol sechster Ordnung in der Spitze \(i\infty\), so daß sich in dem einzig noch verfügbaren Spitzenzyklus \(\omega=\pm 7\) ein Nullpunkt der gleichen Ordnung findet. Also ist jener Quotient die sechste Potenz einer einwertigen Funktion \(\tau(\omega)\) der Klassengruppe, und man findet für diese Funktion:
\[\tau(\omega)=\sqrt[6]{\frac{\Delta_2\Delta_7}{\Delta_1\Delta_{14}}}=q^{-\frac{1}{7}}(1+4q^{\frac{1}{7}}+10q^{\frac{2}{7}}+\cdots)\]
Aus dem Verhalten der \(\Delta\) gegenüber \(V\) und der Tatsache, daß \(\tau(\omega)\) im Punkte \(e_4\) reell ist, folgt als Wirkung von \(V\) auf \(\tau\):
\[\tau\big(V(\omega)\big)=\frac{1}{\tau(\omega)},\]
so daß man in \(\left(\tau+\frac{1}{\tau}\right)\) eine einwertige Funktion der durch Erweiterung von \(\mathfrak{C}\) entstehenden Gruppe hat.

Die beim Grade 7 (\Go{or-f-FR3-401}{S. 401} ff.) benutzte Funktion \(\tau_7\) ist, wie man leicht erkennt, in der Gestalt
\[\tau_7(\omega)=\sqrt[6]{\frac{\Delta_7}{\Delta_1}}=q^{-\frac{2}{7}}(1-4q^{\frac{2}{7}}+2q^{\frac{4}{7}}+\cdots)\]
darstellbar. Aus der Wirkung von \(V\) und \(W\) auf die \(\Delta\) folgt:
\[\begin{gathered} \tau_7\big(W(\omega)\big)=\tau_7\left(\frac{-14}{\omega}\right)=\frac{49}{\tau_7\left(\frac{\omega}{2}\right)},\quad \tau_7\left(\frac{\omega}{2}\right)=\sqrt[6]{\frac{\Delta_{14}}{\Delta_2}},\quad \tau(\omega)=\frac{\tau_7(\omega)}{\tau_7\left(\frac{\omega}{2}\right)}, \\ \tau_7\big(V(\omega)\big)=\frac{49}{\tau_7(\omega)},\quad \tau_7\big(\tfrac{1}{2}V(\omega)\big)=\frac{49}{\tau_7\left(\frac{\omega}{2}\right)},\quad \tau_7\left(\frac{-14}{V(\omega)}\right)=\tau_7\left(\frac{\omega}{2}\right). \end{gathered}\]
Zum Klassenpolygon gehört die Funktion:
\[\tau_7(\omega)+\tau_7\left(\frac{-14}{\omega}\right)=\tau_7(\omega)+\frac{49}{\tau_7\left(\frac{\omega}{2}\right)}.\]
Man stellt sofort fest, daß sie gegenüber \(V\) das Verhalten zeigt:
\[\tau_7\big(V(\omega)\big)+\frac{49}{\tau_7\big(\frac{1}{2}V(\omega)\big)}=\frac{1}{\tau(\omega)}\left(\tau_7(\omega)+\frac{49}{\tau_7\left(\frac{\omega}{2}\right)}\right).\] \NFolio{FR3}{446}Hieraus liest man ab, daß diese Funktion einen Pol zweiter Ordnung in der Spitze \(i\infty\) (also bei \(\tau=\infty\)) und einen Pol erster Ordnung im Spitzenzyklus \(\omega=\pm 7\) (also bei \(\tau=0\)) hat. Somit ist ihr Produkt mit \(\tau\) eine ganze Funktion dritten Grades von \(\tau\), die wegen der eben festgestellten Wirkung von \(V\) die Gestalt haben muß:
\[\tau(\omega)\left(\tau_7(\omega)+\frac{49}{\tau_7\left(\frac{\omega}{2}\right)}\right)=a\tau^{3}+b\tau^{2}+b\tau+a.\]

Zur Bestimmung von \(a\) und \(b\) genügt es, in:
\[\tau_7=a\tau^{2}+b\tau+b+\cdots\]
die Reihen einzutragen, was:
\[q^{-\frac{2}{7}}-4+\cdots=aq^{-\frac{2}{7}}+(8a+b)q^{-\frac{1}{7}}+(36a+5b)+\cdots\]
und damit \(a=1\), \(8a+b=0\), \(36a+5b=-4\) liefert. Also ist \(a=1\), \(b=-8\), und die dritte Gleichung bestätigt die ganze Überlegung. Eine zweite Bestätigung erhält man, wenn man aus:
\[\tau_7(\omega)+\frac{49}{\tau_7\left(\frac{\omega}{2}\right)}=\tau^{2}-8\tau-8+\frac{1}{\tau},\quad \frac{1}{\tau_7\left(\frac{\omega}{2}\right)}=\frac{\tau(\omega)}{\tau_7(\omega)}\]
den Ausdruck für \(\tau_7(\omega)\) in \(\tau(\omega)\) berechnet. Es stellt sich dabei unter dem Quadratwurzelzeichen zunächst eine ganze Funktion sechsten Grades in \(\tau\) ein. Diese muß in das Quadrat eines linearen Ausdrucks und eine irreduzibele Funktion vierten Grades zerfallen. Die Rechnung bestätigt dies und ergibt:
\[\tau_7=\frac{\tau^{3}-8\tau^{2}-8\tau+1\pm(\tau-1)\sqrt{\tau^{4}-14\tau^{3}+19\tau^{2}-14\tau+1}}{2\tau}.\]

Hiernach steht fest, daß wir in:
\[\tau(\omega),\quad \sigma(\omega)=\sqrt{\tau^{4}-14\tau^{3}+19\tau^{2}-14\tau+1}\tag{13}\]
ein Funktionssystem für das Polygon \(\mathbf{T}\) des Geschlechtes 1 haben. Die Wurzel soll so ausgezogen werden, daß \(q^{-\frac{2}{7}}\) das Anfangsglied für \(\sigma\) wird. Dann hat man zu setzen:
\[\tau_7=\frac{(\tau+1)(\tau^{2}-9\tau+1)+(\tau-1)\sigma}{2\tau}\tag{14}\]
und gewinnt durch Eintragung dieses Ausdrucks in die aus \Go{or-eq-1021-19}{(19)} \Go{or-f-FR3-403}{S. 403} folgende Gleichung:
\[\EqKey{or-eq-1117-15}j=\left(\tau_7+13+\frac{49}{\tau_7}\right)(\tau_7^{2}+5\tau_7+1)^{3}\tag{15}\]
die Darstellung von \(j(\omega)\) durch \(\sigma\) und \(\tau\).

Der zweite Ansatz zur Berechnung der Klasseninvarianten würde hier zu den beiden primzahligen Diskriminanten \(D=-31\) und \(-47\) hinführen. Da indessen Resolventen der zugehörigen Klassengleichungen von den Graden \(s=31\) und 47 aus in einfacherer Gestalt gewonnen werden, so gehen wir hier nur auf den ersten Ansatz ein. Dieser liefert \NFolio{FR3}{447}uns als besonders einfache Resolvente der Klassengleichung für \(D=-56\) die biquadratische Gleichung:
\[\tau^{4}-14\tau^{3}+19\tau^{2}-14\tau+1=0.\tag{16}\]
Da man für \(D=-56\) zwei Geschlechter hat, so muß nach den Angaben von \Go{or-f-FR3-385}{S. 385} diese Gleichung nach Adjunktion von \(\sqrt{2}\) in zwei quadratische Gleichungen zerfallen. Dies bestätigt sich sofort; die beiden quadratischen Gleichungen sind:
\[\tau^{2}-(7\pm 4\sqrt{2})\tau+1=0.\]
Die biquadratische Gleichung hat die beiden reellen Lösungen:
\[\tau=\tfrac{1}{2}\big((7+4\sqrt{2})\pm(5+3\sqrt{2})\sqrt{-1+2\sqrt{2}}\big)\]
und die beiden komplexen:
\[\tau=\tfrac{1}{2}\big((7-4\sqrt{2})\pm(5-3\sqrt{2})i\sqrt{1+2\sqrt{2}}\big).\]
Die zugehörigen Werte \(\tau_7\) sind:
\[\begin{aligned} \tau_7&=\tfrac{7}{2}\big((1+2\sqrt{2})\pm(1+\sqrt{2})\sqrt{-1+2\sqrt{2}}\big), \\ \tau_7&=\tfrac{7}{2}\big((1-2\sqrt{2})\pm(1-\sqrt{2})\cdot i\sqrt{1+2\sqrt{2}}\big). \end{aligned}\]
Die Eintragung dieser Werte in \Go{or-eq-1117-15}{(15)} liefert die Klasseninvarianten:
\[j(i\sqrt{14}),\quad j\left(\frac{i\sqrt{14}}{2}\right),\quad j\left(\frac{\mp 1+i\sqrt{14}}{3}\right)\]
selbst. Der Klassenkörper, der den achten Grad hat, ist:
\[\big(\mathfrak{R},\ \sqrt{-1+2\sqrt{2}},\quad i\sqrt{1+2\sqrt{2}}\big).\]
Er enthält \(i\sqrt{7}\) als Produkt der beiden adjungierten Irrationalitäten und hiermit, wie es sein muß, auch \(\sqrt{-56}\), da \(\sqrt{2}\) im Körper auftritt.

\Figs{\OneFig{FR3_447.25}{25}}
2. \(s=15\). Das in \Go{or-fig-FR3_447.25}{Fig. 25} dargestellte Klassenpolygon ist ausschließlich von Symmetriekreisen begrenzt und hat vier rechte Winkel und zwei Winkel 0. Die Seiten \(s_3\) und \(s_4\), erstere die Punkte \(\omega=-5\) und \(e_3\) verbindend, sind gegeben durch:
\[\begin{aligned} &(s_3) & \xi^{2}+\eta^{2}+11\xi+30&=0, & \omega'&=\frac{11\overline{\omega}+60}{-2\overline{\omega}-11}, \\ &(s_4) & \xi^{2}+\eta^{2}+8\xi+15&=0, & \omega'&=\frac{4\overline{\omega}+15}{-\overline{\omega}-4} \end{aligned}\] \NFolio{FR3}{448}und treten auch schon am Transformationspolygon \(\mathbf{T}\) auf, während die Seiten \(s_1\) und \(s_2\), letztere gegeben durch:
\[(s_2)\quad 2(\xi^{2}+\eta^{2})+30\xi+105=0,\quad \omega'=\frac{15\overline{\omega}+105}{-2\overline{\omega}-15},\]
am Klassenpolygon neu auftreten. Die Ecken \(e_2\) und \(e_4\), gelegen bei:
\[(e_2),\quad \omega=\frac{-15+i\sqrt{15}}{2};\quad (e_4),\quad \omega=\frac{-15+i\sqrt{15}}{4},\]
liefern für die beiden Klassen mit \(D=-15\) die repräsentierenden Formen \((1, 15, 60)\) und \((2, 15, 30)\), die mit \((1, 1, 4)\) und \((2, 1, 2)\) äquivalent sind. Die Ecken \(e_1\) und \(e_3\), bei:
\[(e_1),\quad \omega=i\sqrt{15};\quad (e_3),\quad \omega=\frac{-45+i\sqrt{15}}{8}\]
gelegen, ergeben für die beiden Klassen mit \(D=-60\) die Formen \((1, 0, 15)\), \((8, 90, 255)\), deren letztere mit der reduzierten Form \((3, 0, 5)\) äquivalent ist. Die Gruppe \(\overline{\mathfrak{C}}\) ist erweiterungsfähig durch die auf \((\omega+5)\) transformierte Substitution \(W\) des Grades \(s=5\):
\[\omega'=\frac{5\omega+30}{-\omega-5},\]
die den in der Figur mit \(e_5\) bezeichneten Fixpunkt \(\omega=-5+i\sqrt{5}\) hat. Einen „DB“ der erweiterten Gruppe schneidet man durch den punktierten Kreis ab, der zu \(s_1\) und \(s_2\) orthogonal läuft und die Gleichung:
\[\xi^{2}+\eta^{2}+9\xi+15=0\]
hat. Hier handelt es sich aber nicht um einen Symmetriekreis der erweiterten Gruppe.

Die eben angegebene Substitution mit dem Fixpunkt \(e_5\) nennen wir wieder \(V\) und schreiben hier die homogenen \(V\), \(W\) zweckmäßig mit der Determinante \(-1\):
\[\begin{aligned} &(V) && \omega'\Sic{216}=\frac{5\omega_1+30\omega_2}{i\sqrt{5}}, && \omega_2'=\frac{-\omega_1-5\omega_2}{i\sqrt{5}}, \\ &(W) && \omega_1'=i\sqrt{15}\omega_2, && \omega_2'=\frac{\omega_1}{i\sqrt{15}}. \end{aligned}\]
Diese Substitutionen haben dann auch in der homogenen Gestalt die Periode 2. Gegenüber diesen Substitutionen verhalten sich die für \(s=15\) in Betracht kommenden Modulformen \(\Delta_1\), \(\Delta_3\), \(\Delta_5\), \(\Delta_{15}\) so:
\[\begin{aligned} &(V) && \Delta_1'=5^{-6}\Delta_5, && \Delta_3'=5^{-6}\Delta_{15}, && \Delta_5'=5^{6}\Delta_1, && \Delta_{15}'=5^{6}\Delta_3, \\ &(W) && \Delta_1'=15^{-6}\Delta_{15}, && \Delta_3'=3^{6}\cdot 5^{-6}\Delta_5, && \Delta_5'=3^{-6}\cdot 5^{6}\Delta_3, && \Delta_{15}'=15^{6}\Delta_1. \end{aligned}\]

Der Quotient der beiden Produkte \(\Delta_3\Delta_5\) und \(\Delta_1\Delta_{15}\) ist eine Funktion der Gruppe \(\mathfrak{T}\) und ist gegenüber \(W\) invariant, also eine Funktion der Klassengruppe. Dieser Quotient ist, abgesehen von der Spitze \(i\infty\) und dem Spitzenzyklus \(\omega=\pm 5\) von \(\mathbf{C}\), überall endlich und von 0 verschieden. Das erste Glied der Reihe zeigt, daß er in der Spitze \(i\infty\) einen Pol achter Ordnung hat; und also hat er im Spitzenzyklus einen \NFolio{FR3}{449}Nullpunkt derselben Ordnung. Der fragliche Quotient ist somit die achte Potenz einer einwertigen Funktion \(\tau(\omega)\) von \(\mathbf{C}\), da dieses Polygon das Geschlecht 0 hat:
\[\tau(\omega)=\sqrt[8]{\frac{\Delta_3\Delta_5}{\Delta_1\Delta_{15}}}.\]
Der Nullpunkt von \(\tau\) liegt im Spitzenzyklus \(\omega=\pm 5\), der Pol in der Spitze \(i\omega\Sic{217}\). Längs der imaginären Achse sei \(\tau\) reell und positiv. Nach dem Symmetrieprinzip folgt, daß \(\tau(\omega)\) am Rande des Polygons \(\mathbf{C}\) überall reell ist; das in der Figur schraffierte Polygon \(\overline{\mathbf{C}}\) ist somit das Abbild der positiven \(\tau\)-Halbebene. Gegenüber \(V\) geht \(\tau^{8}\) in seinen reziproken Wert über. Man hat also:
\[\tau\big(V(\omega)\big)=\frac{e^{\frac{\pi i\nu}{4}}}{\tau(\omega)},\quad \tau(i\sqrt{15})\cdot\tau\left(\frac{-45+i\sqrt{15}}{8}\right)=e^{\frac{\pi i\nu}{4}},\]
wo die zweite Gleichung aus der ersten folgt, weil die Ecken \(e_1\) und \(e_3\) durch \(V\) vertauscht werden. Da in der letzten Gleichung die beiden Faktoren links reell und von verschiedenem Zeichen sind, so ist \(\nu=4\). Die Wirkung der Substitution \(V\) auf \(\tau(\omega)\) ist:
\[\tau\big(V(\omega)\big)=\frac{-1}{\tau(\omega)},\]
so daß \(\tau(\omega)\) in den beiden Punkten \(e_5\), \(e_5'\) die Werte \(\pm i\) annimmt.

Über die beiden Modulformen \((-1)^{\text{ter}}\) Dimension:
\[\begin{aligned} y(\omega_1, \omega_2)&=\sqrt[24]{\frac{\Delta_3^{2}\Delta_5^{2}}{\Delta_1\Delta_{15}}}=\frac{2\pi}{\omega_2}(1+q^{\frac{2}{15}}+2q^{\frac{4}{15}}+q^{\frac{}{15}}\Sic{218}+3q^{\frac{8}{15}}+\cdots), \\ z(\omega_1, \omega_2)&=\sqrt[24]{\frac{\Delta_1^{2}\Delta_{15}^{2}}{\Delta_3\Delta_5}}=\frac{2\pi}{\omega_2}q^{\frac{2}{15}}(1-2q^{\frac{2}{15}}-q^{\frac{4}{15}}+3q^{\frac{6}{15}}-q^{\frac{8}{15}}+\cdots) \end{aligned}\]
lassen sich folgende Schlüsse ziehen: Nullpunkte oder Pole können nur in der Spitze \(i\infty\) oder im Zyklus \(\pm 5\) auftreten. An der ersten Stelle ist \(y\) endlich und von 0 verschieden, während \(z\) einen Nullpunkt erster Ordnung hat. Da sich gegenüber \(V\) die \(y\), \(z\), abgesehen von multiplikativen Einheitswurzeln, austauschen, so ist umgekehrt \(z\) im Zyklus \(\pm 5\) endlich und von 0 verschieden, während \(y\) einen Nullpunkt erster Ordnung hat. Da der Quotient von \(y\) und \(z\) gleich \(\tau\) ist, so nehmen gegenüber einer Substitution der Klassengruppe \(y\) und \(z\) ein und denselben Faktor an. Man hat hiernach in:
\[\varkappa y(\omega_1, \omega_2)+\lambda z(\omega_1, \omega_2)\]
eine Schar von Primformen für das Klassenpolygon und findet insbesondere für \(\tau\):
\[\tau(\omega)=\frac{y(\omega_1, \omega_2)}{z(\omega_1, \omega_2)}=q^{-\frac{2}{15}}(1+3q^{\frac{2}{15}}+9q^{\frac{4}{15}}+\cdots).\]

\NFolio{FR3}{450}Für die beim Grade 5 benutzte Funktion \(\tau_5(\omega)\) gilt:
\[\tau_5(\omega)=\sqrt[4]{\frac{\Delta_5}{\Delta_1}},\quad \tau_5\big(V(\omega)\big)=\frac{125}{\tau_5(\omega)},\]
wo die vierte Wurzel auf der imaginären \(\omega\)-Achse reell und positiv zu nehmen ist. Die zweite Gleichung ergibt sich aus dem Verhalten von \(\Delta_1\) und \(\Delta_5\) gegenüber \(V\) mit Rücksicht auf den Umstand, daß \(\tau_5(-5+i\sqrt{5})\) reell ist; sie bestätigt das \Go{or-f-FR3-399}{S. 399} notierte Verhalten von \(\tau_5\) gegenüber der Substitution \(W\) bei \(s=5\). Weiter findet man:
\[\tau_5\big(W(\omega)\big)=125\sqrt[4]{\frac{\Delta_3}{\Delta_{15}}},\quad \tau_5(\omega)\tau_5\big(W(\omega)\big)=125\tau(\omega)^{2},\]
wo die vierte Wurzel auf der imaginären Achse wieder reell und positiv ist. Für die Summe:
\[\tau_5(\omega)+\tau_5\big(W(\omega)\big)=\tau_5(\omega)+\frac{125\tau(\omega)^{2}}{\tau_5(\omega)}\]
stellen wir sofort folgendes Verhalten gegenüber \(V\) fest:
\[\tau_5\big(V(\omega)\big)+\tau_5\big(WV(\omega)\big)=\frac{1}{\tau(\omega)^{2}}\Big(\tau_5(\omega)+\tau_5\big(W(\omega)\big)\Big).\]
Nun gehört diese Summe zur Gruppe \(\mathfrak{C}\), ist also rational in \(\tau\). Es folgt aus der vorstehenden Formel, daß sie bei \(\tau=\infty\) (Spitze \(i\infty\)) einen Pol dritter Ordnung und bei \(\tau=0\) (Spitzenzyklus \(\pm 5\)) einen solchen erster Ordnung hat, während sie sonst in \(\mathbf{C}\) endlich ist. Somit ist das Produkt dieser Funktion mit \(\tau\) eine ganze Funktion vierten Grades von \(\tau\), für die man wegen des Verhaltens gegenüber \(V\) den Ansatz hat:
\[\tau(\omega)\Big(\tau_5(\omega)+\tau_5\big(W(\omega)\big)\Big)=a\tau^{4}+b\tau^{3}+c\tau^{2}+b\tau-a.\]
Die ersten drei Reihenglieder liefern \(a\), \(b\), \(c\); man findet:
\[\tau(\omega)\Big(\tau_5(\omega)+\tau_5\big(W(\omega)\big)\Big)=\tau^{4}-9\tau^{3}-9\tau-1.\]

Bei der Berechnung von \(\tau_5(\omega)\) selbst ergibt sich zunächst die Quadratwurzel aus einem Ausdruck achten Grades in \(\tau\). Von diesem Ausdruck muß das Quadrat eines Ausdrucks zweiten Grades abspaltbar sein, da unter der Wurzel nur eine ganze Funktion vierten Grades verbleiben darf. Dies bestätigt sich. Man gelangt für die Transformationsgruppe zu dem Funktionssystem:
\[\tau(\omega),\quad \sigma(\omega)=\sqrt{\tau^{4}-10\tau^{3}-13\tau^{2}+10\tau+1},\]
wo \(\sigma(\omega)\) im Polygon \(\mathbf{C}\) auf der imaginären Achse positiv sein soll. Der Ausdruck für \(\tau_5(\omega)\) in \(\tau\) und \(\sigma\) ist dann:
\[\tau_5(\omega)=\frac{\tau^{4}-9\tau^{3}-9\tau-1+(\tau^{2}-4\tau-1)\sigma}{2\tau}.\tag{17}\]
Setzt man diesen Ausdruck von \(\tau_5\) in:
\[\EqKey{or-eq-1125-18}j=\frac{(\tau_5^{2}+10\tau_5+5)^{3}}{\tau_5}\tag{18}\]
ein, so gewinnt man die Darstellung von \(j\) durch \(\sigma\) und \(\tau\).

\NFolio{FR3}{451}Da man für \(D=-15\) und \(D=-60\) je zwei, und zwar ambige Klassen hat, so läßt sich die biquadratische Gleichung:
\[\tau^{4}-10\tau^{3}-13\tau^{2}+10\tau+1=0\]
im rationalen Körper in zwei quadratische Gleichungen spalten. Diese Gleichungen sind:
\[\tau^{2}+\tau-1=0,\quad \tau^{2}-11\tau-1=0;\]
sie sind die einfachsten \emph{Resolventen der Klassengleichungen für \(D=-15\)} und \(D=-60\). Der gemeinsame \Sp{Galois}sche Körper dieser Gleichungen ist \((\mathfrak{R}, \sqrt{5})\), aus dem, da alle Klassen ambig sind, der Klassenkörper erst durch Adjunktion von \(i\sqrt{3}\) hervorgeht. Die Rechnung liefert:
\[\begin{aligned} &D=-15, && \tau=\frac{-1\pm\sqrt{5}}{2}, && \tau_5=\pm 5\sqrt{5}\frac{1\mp\sqrt{5}}{2}, \\ &D=-60, && \tau=\left(\frac{1\pm\sqrt{5}}{2}\right)^{5}, && \tau_5=\pm 5\sqrt{5}\left(\frac{1\pm\sqrt{5}}{2}\right)^{5}. \end{aligned}\]
Durch Eintragung der beiden ersten Werte von \(\tau_5\) in \Go{or-eq-1125-18}{(18)} findet man die Angaben \Go{or-eq-1010-13}{(13)} \Go{or-f-FR3-398}{S. 398} für \(D=-15\) bestätigt. Trägt man die beiden letzten Werte ein, so erhält man \emph{die Klasseninvarianten für \(D=-60\)}:
\[j(i\sqrt{15}),\ j\left(\frac{i\sqrt{15}}{3}\right)=\pm 3^{3}\cdot 5\sqrt{5}\left(\frac{1+\sqrt{5}}{2}\Sic{219}\right)^{10}(2+3\Sic{220}\sqrt{5})^{3}(7+2\Sic{221}\sqrt{5})^{3}.\tag{19}\]

3. \(s=21\). Das in \Go{or-fig-FR3_452.26}{Fig. 26} (\Go{or-f-FR3-452}{S. 452}) dargestellte Klassenpolygon \(\overline{\mathbf{C}}\) des Grades 21 ist ein Kreisbogensiebeneck mit vier rechten Winkeln, einem Winkel \(\frac{\pi}{3}\) und zwei Winkeln 0. Die mit \(s_2\), \(s_3\), \(s_4\) und \(s_5\) bezeichneten Seiten\Fn{\(s_4\) verbindet die Punkte \(\omega=-7\) und \(e_4\).} haben folgende Gleichungen und Spiegelungen:
\[\begin{aligned} &(s_2) & \xi^{2}+\eta^{2}+21\xi+105&=0, & \omega'&=\frac{21\overline{\omega}+210}{-2\overline{\omega}-21}, \\ &(s_3) & \xi^{2}+\eta^{2}+16\xi+63&=0, & \omega'&=\frac{8\overline{\omega}+63}{-\overline{\omega}-8}, \\ &(s_4) & \xi^{2}+\eta^{2}+13\xi+42&=0, & \omega'&=\frac{13\overline{\omega}+84}{-2\overline{\omega}-13}, \\ &(s_5) & 4(\xi^{2}+\eta^{2})+42\xi+105&=0, & \omega'&=\frac{21\overline{\omega}+105}{-4\overline{\omega}-21}. \end{aligned}\]
Die zweite und dritte dieser vier Spiegelungen sind auch schon in der Gruppe \(\overline{\mathfrak{T}}\) enthalten. Die Ecken \(e_1\), \(e_2\), \(e_3\) und \(e_4\) liegen bzw. bei:
\[\omega=i\sqrt{21},\quad \frac{-21+i\sqrt{21}}{2},\quad \frac{-42+i\sqrt{21}}{5},\quad \frac{-63+i\sqrt{21}}{10}\]
und liefern für die vier Klassen mit \(D=-84\) die repräsentierenden Formen \((1, 0, 21)\), \((2, 42, 231)\), \((5, 84, 357)\), \((10, 126, 399)\), von denen \NFolio{FR3}{452}die letzten drei bzw. mit den reduzierten Formen \((2, 2, 11)\), \((5, 4, 5)\), \((3, 0, 7)\) äquivalent sind. Alle vier Klassen sind ambig, da die vier Punkte \(e\) auf Symmetriekreisen der Transformationsgruppe, also auf solchen der ursprünglichen Modulgruppe liegen. Der Punkt \(e_5\) ist Fixpunkt einer bereits in \(\mathfrak{T}\) auftretenden Substitution der Periode 3; die Lage des Punktes und die Substitution sind:
\[\omega=\frac{-9+i\sqrt{3}}{2},\quad \omega'=\frac{5\omega+21}{-\omega-4}.\]
Der von dieser Ecke \(e_5\) nach dem Punkte \(e_6\) ziehende, in der Figur punktierte Kreis ist ein Symmetriekreis von \(\overline{\mathbf{C}}\); Kreis und Spiegelung sind gegeben durch:
\[3(\xi^{2}+\eta^{2})+42\xi+126=0,\quad \omega'=\frac{21\overline{\omega}+126}{-3\overline{\omega}-21}.\]
Der „DB“ der erweiterten Gruppe ist ein Kreisbogenfünfeck mit drei rechten Winkeln, einem Winkel \(\frac{\pi}{6}\) und einem Winkel 0. In dieser erweiterten Gruppe ist die Substitution der Periode 2 des Fixpunktes \(e_6\) enthalten; der Punkt und die weiterhin durch \(V\) zu bezeichnende Substitution sind gegeben durch:
\[(e_6),\quad \omega=-9+i\sqrt{3};\quad (V),\quad \omega'=\frac{9\omega+84}{-\omega-9}.\]
Es handelt sich hier um die auf \((\omega+9)\) transformierte Substitution \(W\) des dritten Grades.

\Figs{\OneFig{FR3_452.26}{26}}
Zur algebraischen Behandlung des Grades 21 schreiben wir die Substitutionen \(V\) und \(W\) homogen mit der Determinante \(-1\):
\[\begin{aligned} &(V) & i\sqrt{3}\omega_1'&=9\omega_1+84\omega_2, & i\sqrt{3}\omega_2'&=-\omega_1-9\omega_2, \\ &(W) & \omega_1'&=i\sqrt{21}\omega_2, & \omega_2'&=\frac{\omega_1}{i\sqrt{21}}. \end{aligned}\] \NFolio{FR3}{453}Die Modulformen \(\Delta_1\), \(\Delta_3\), \(\Delta_7\), \(\Delta_{21}\) transformieren sich dann so:
\[\begin{aligned} &(V) && \Delta_1'=3^{-6}\Delta_3, && \Delta_3'=3^{6}\cdot\Delta_1, && \Delta_7'=3^{-6}\Delta_{21}, && \Delta_{21}'=3^{6}\Delta_7, \\ &(W) && \Delta_1'=21^{-6}\Delta_{21}, && \Delta_3'=3^{6}\cdot 7^{-6}\Delta_7, && \Delta_7'=3^{-6}\cdot 7^{6}\Delta_3, && \Delta_{21}'=21^{6}\Delta_1. \end{aligned}\]
Hieraus geht hervor, daß der Quotient der beiden Produkte \(\Delta_3\Delta_7\), \(\Delta_1\Delta_{21}\) gegenüber \(W\) invariant ist. Dieser Quotient kann in \(\mathbf{C}\) nur bei \(i\infty\) und im Spitzenzyklus \(\pm 7\) verschwinden oder unendlich werden. Da er an ersterer Stelle (wegen des Anfangsgliedes der Reihe) einen Pol \(12^{\text{ter}}\) Ordnung hat, so liegt im Zyklus \(\pm 7\) ein Nullpunkt der gleichen Ordnung. Hiernach ist der fragliche Quotient die \(12^{\text{te}}\) Potenz einer einwertigen Funktion \(\tau(\omega)\) der Gruppe \(\mathfrak{C}\), die wir genauer erklären durch:
\[\tau(\omega)=\sqrt[12]{\frac{\Delta_3\Delta_7}{\Delta_1\Delta_{21}}}=q^{-\frac{2}{21}}(1+2q^{\frac{2}{21}}+5q^{\frac{4}{21}}+8q^{\frac{6}{21}}+16q^{\frac{8}{21}}+26q^{\frac{10}{21}}+\cdots).\]
Gegenüber \(V\) geht \(\tau^{12}\) in seinen reziproken Wert über, also \(\tau\) selbst bis auf eine multiplikative zwölfte Einheitswurzel in \(\tau^{-1}\). Aber nach dem Symmetriegesetz ist \(\tau(\omega)\) längs des Randes vom Siebeneck \(\overline{\mathbf{C}}\) reell, und zwar im Punkte \(e_6\) negativ. Also wird auch \(\tau(\omega)\) durch \(V\) in seinen reziproken Wert übergeführt, und in \(e_6\) und \(e_5\) finden die Werte \(\tau=-1\) und \(+1\) statt:
\[\tau\big(V(\omega)\big)=\frac{1}{\tau(\omega)},\quad \tau(-9+i\sqrt{3})=-1,\quad \tau\left(\frac{-9+i\sqrt{3}}{2}\right)=+1.\]

Aus der Funktion:
\[\tau_7(\omega)=\sqrt[6]{\frac{\Delta_7}{\Delta_1}}=q^{-\frac{2}{7}}(1-4q^{\frac{2}{7}}+2q^{\frac{4}{7}}+8q^{\frac{6}{7}}-5q^{\frac{8}{7}}-\cdots)\]
stellt man die zur Klassengruppe gehörende Summe:
\[\tau_7(\omega)+\tau_7\big(W(\omega)\big)=\sqrt[6]{\frac{\Delta_7}{\Delta_1}}+49\sqrt[6]{\frac{\Delta_3}{\Delta_{21}}}\]
her. Man stellt sofort fest, daß diese Summe bei Ausübung von \(V\) das Verhalten zeigt:
\[(V)\quad \sqrt[6]{\frac{\Delta_7'}{\Delta_1'}}+49\sqrt[6]{\frac{\Delta_3'}{\Delta_{21}'}}=\frac{1}{\tau^{2}}\left(\sqrt[6]{\frac{\Delta_7}{\Delta_1}}+49\sqrt[6]{\frac{\Delta_3}{\Delta_{21}}}\right).\]
Hieraus folgt, daß die fragliche Summe in der Spitze \(i\infty\) von \(\mathbf{C}\) einen Pol dritter Ordnung und im Zyklus \(\pm 7\) einen solchen erster Ordnung hat. Demnach ist das Produkt jener Summe mit \(\tau(\omega)\) eine ganze Funktion vierten Grades von \(\tau\), für die man aus der eben notierten Wirkung von \(V\) den Ansatz abliest:
\[\tau(\omega)\Big(\tau_7(\omega)+\tau_7\big(W(\omega)\big)\Big)=a\tau^{4}+b\tau^{3}+c\tau^{2}+b\tau+a.\]
Drei Reihenglieder genügen zur Bestimmung von \(a\), \(b\), \(c\); man findet:
\[\tau(\omega)\Big(\tau_7(\omega)+\tau_7\big(W(\omega)\big)\Big)=\tau^{4}-6\tau^{3}-3\tau^{2}-6\tau+1.\]

\NFolio{FR3}{454}Dieses Ergebnis kann man dadurch prüfen, daß man unter Hinzunahme der Gleichung:
\[\tau_7(\omega)\tau_7\big(W(\omega)\big)=49\tau(\omega)^{2}\]
die Funktion \(\tau_7\) selbst berechnet. Dabei stellt sich unter der Quadratwurzel eine Funktion achten Grades ein, die im rationalen Körper in das Produkt einer irreduzibelen Funktion vierten Grades und des Quadrates einer Funktion zweiten Grades zerfallen muß. Die Quadratwurzel der irreduzibelen Funktion vierten Grades stellt die zweite Funktion \(\sigma(\omega)\) für \(\mathfrak{T}\) dar. Die Rechnung bestätigt dies. Man findet als Funktionssystem für \(\mathfrak{T}\):
\[\tau(\omega),\quad \sigma(\omega)=\sqrt{\tau^{4}-6\tau^{3}-17\tau^{2}-6\tau+1},\tag{20}\]
wo \(\sigma(\omega)\) im Polygon \(\mathbf{C}\) auf der imaginären Achse positiv sein soll. Für \(\tau_7\) findet man:
\[\tau_7(\omega)=\frac{\tau^{4}-6\tau^{3}-3\tau^{2}-6\tau+1+(\tau^{2}-3\tau+1)\sigma}{2\tau},\tag{21}\]
ein Ausdruck, der sich auch so schreiben läßt:
\[\tau_7(\omega)=\frac{(\tau^{2}-3\tau+1+\sigma)^{2}}{4\tau}.\tag{22}\]
Die Beziehung zwischen \(\tau_7\) und \(j\) ist schon in \Go{or-eq-1117-15}{(15)} \Go{or-f-FR3-446}{S. 446} notiert.

Für \emph{die Diskriminante \(D=-84\)} haben wir nun in:
\[\tau^{4}-6\tau^{3}-17\tau^{2}-6\tau+1=0\]
eine besonders einfache \emph{Resolvente der Klassengleichung}. Da hier jede der vier Formklassen ein besonderes Geschlecht bildet, so muß diese Gleichung sowohl nach Adjunktion von \(\sqrt{3}\) wie auch nach Adjunktion von \(\sqrt{7}\) in zwei quadratische Gleichungen zerfallen (vgl. die allgemeinen Sätze von \Go{or-f-FR3-385}{S. 385}). Dies bestätigt sich sofort; man hat die Zerlegungen:
\[\begin{aligned} &\big(\tau^{2}-(3+2\sqrt{3})\tau-(7+4\sqrt{3})\big)\big(\tau^{2}-(3-2\sqrt{3})\tau-(7-4\sqrt{3})\big)=0, \\ &\big(\tau^{2}-(3+2\sqrt{7})\tau+1\big)\big(\tau^{2}-(3-2\sqrt{7})\tau+1\big)=0. \end{aligned}\]
Die vier Wurzeln \(\tau\) selbst sind:
\[\begin{aligned} \tau(i\sqrt{21}),\ \tau\left(\frac{-63+i\sqrt{21}}{10}\right)&=\frac{1}{2}(3\pm 2\sqrt{3}+2\sqrt{7}\pm\sqrt{21}), \\ \tau\left(\frac{-42+i\sqrt{21}}{5}\right),\ \tau\left(\frac{-21+i\sqrt{21}}{2}\right)\Sic{222}&=\frac{1}{2}(3\pm 2\sqrt{3}-2\sqrt{7}\mp\sqrt{21}). \end{aligned}\]
Die zugehörigen Werte \(\tau_7\) berechnet man, da \(\tau\Sic{223}=0\) ist, aus:
\[\tau_7=\frac{1}{4}\tau\left(\tau+\frac{1}{\tau}-3\right)^{2};\]
man findet bzw. die Werte:
\[\begin{aligned} \tau_7&=\tfrac{1}{8}(3\pm 2\sqrt{3}+2\sqrt{7}\pm\sqrt{21})(3+4\sqrt{7})^{2}, \\ \tau_7&=\tfrac{1}{8}(3\pm 2\sqrt{3}-2\sqrt{7}\mp\sqrt{21})(3-4\sqrt{7})^{2}, \end{aligned}\]
deren Eintragung in \Go{or-eq-1117-15}{(15)} \Go{or-f-FR3-446}{S. 446} die Klasseninvarianten selbst ergibt.

\NFolio{FR3}{455}V. \Sp{Transformationsgrade} \(s=20\), 24, 32 \Sp{und} 36. Diese vier Grade sind leicht zugänglich und können nach gleichen Grundsätzen behandelt werden.

1. \(s=20\). Das Klassenpolygon \(\overline{\mathbf{C}}\) ist in \Go{or-fig-FR3_455.27}{Fig. 27} schraffiert; wie immer, entsteht durch Anhängung des Spiegelbildes längs der imaginären Achse das Polygon \(\mathbf{C}\). Auch die Ergänzung zum Transformationspolygon \(\mathbf{T}\) mit den Spitzen 0, \(\pm 2\), \(\pm 4\), \(\pm 5\), \(\cdots\) ist in der Figur angedeutet. Die Randkurven von \(\overline{\mathbf{C}}\) sind, soweit sie diesem Polygon angehören und Symmetriekreise sind, stark ausgezogen. Für die Seiten \(s_2\), \(s_3\) und \(s_4\) (letztere beide im Punkte \(\omega=-5\) zusammenstoßend) hat man die Gleichungen und Spiegelungen:
\[\begin{aligned} &(s_2),\quad \xi^{2}+\eta^{2}+18\xi+80=0, && \omega'=\frac{9\overline{\omega}+80}{-\overline{\omega}-9}, \\ &(s_3),\quad \xi^{2}+\eta^{2}+11\xi+30=0, && \omega'=\frac{11\overline{\omega}+60}{-2\overline{\omega}-11}, \\ &(s_4),\quad \xi^{2}+\eta^{2}+9\xi+20=0, && \omega'=\frac{9\overline{\omega}+40}{-2\overline{\omega}-9}. \end{aligned}\]
Alle drei gehören bereits der Transformationsgruppe an. Die Ecken \(e_1\), \(e_2\), \(e_2'\) und \(e_3\) liegen bzw. bei:
\[\omega=2i\sqrt{5},\quad \frac{\mp 20+2i\sqrt{5}}{3},\quad \frac{-40+2i\sqrt{5}}{9}.\]
Sie liefern für die vier Klassen mit \(D=-80\) die repräsentierenden Formen \((1, 0, 20)\), \((3, \pm 40, 140)\), \((9, 80, 180)\), von denen die letzten drei bzw. mit den reduzierten Formen \((3, \mp 2, 7)\), \((4, 0, 5)\) äquivalent sind; die erste und vierte Klasse sind ambig. Die in \(e_2\) zusammenstoßenden Polygonseiten bilden den zu \(s_2\) und \(s_3\) orthogonalen Kreis, der kein Symmetriekreis von \(\overline{\mathfrak{C}}\) ist, und dessen beide durch \(e_2\) getrennte Segmente durch eine Substitution der Periode 2 aufeinander bezogen sind. Die Gleichung des Kreises und die Substitution sind:
\[7(\xi^{2}+\eta^{2})+100\xi+340=0,\quad \omega'=\frac{20\omega+140}{-3\omega-20}.\]

\Figs{\OneFig{FR3_455.27}{27}}
\NFolio{FR3}{456}Die bei \(s=10\) benutzte Funktion \(\tau(\omega)\) heiße hier \(\tau_{10}(\omega)\) und gehe durch die jetzige Substitution \(W\) in \(\tau_{10}'(\omega)\) über. Man hat dann nach einer Formel von \Go{or-f-FR3-406}{S. 406}:
\[\tau_{10}'(\omega)=\tau_{10}\left(\frac{-20}{\omega}\right)=\frac{5}{\tau_{10}\left(\frac{\omega}{2}\right)}.\]
In \(\mathbf{T}\) sind \(\tau_{10}\) und \(\tau_{10}'\) zweiwertig, und sie werden durch \(W\) ausgetauscht. Es sind also \(\tau_{10}\) und \(\tau_{10}'\) durch eine in ihnen symmetrische Gleichung verbunden, die in beiden Größen vom zweiten Grade ist. Die beiden Pole von \(\tau_{10}\) fallen in der Spitze \(i\infty\) zusammen, wo \(\tau_{10}'=0\) gilt. Ordnet man also nach abfallenden Potenzen von \(\tau_{10}\), so ist der Koeffizient des ersten Gliedes \(\tau_{10}'^{2}\); also hat die Relation die Gestalt:
\[\tau_{10}^{2}\tau_{10}'^{2}+a\tau_{10}\tau_{10}'+b(\tau_{10}+\tau_{10}')+c=0.\]
Wir können hierfür auch schreiben:
\[\frac{25\tau_{10}(\omega)^{2}}{\tau_{10}\left(\frac{\omega}{2}\right)^{2}}+\frac{5a\tau_{10}(\omega)}{\tau_{10}\left(\frac{\omega}{2}\right)}+b\tau_{10}(\omega)+\frac{5b}{\tau_{10}\left(\frac{\omega}{2}\right)}+c=0.\]
Nach den Formeln der Transformation zehnten Grades hat man die Anfangsglieder:
\[\tau_{10}(\omega)=\frac{1}{2}q^{-\frac{1}{5}},\quad \frac{\tau_{10}(\omega)}{\tau_{10}\left(\frac{\omega}{2}\right)}=q^{-\frac{1}{10}}.\]
Die linke Seite der letzten Gleichung hat also das Anfangsglied:
\[\left(25+\frac{b}{2}\right)q^{-\frac{1}{5}};\]
und da dasselbe verschwinden muß (die Gleichung gilt in \(\omega\) identisch), so ist \(b=-50\). Man setze \(\omega=10\) und benutze die früher festgestellten Werte \(\tau_{10}(10)=0\), \(\tau_{10}(5)=-\frac{5}{2}\). Die Eintragung in die angesetzte Gleichung liefert \(c=2b=-100\). Man setze endlich \(\omega=4\) mit \(\tau_{10}(4)=\tau_{10}(2)=-2\) und hat:
\[25+5a-2b-\tfrac{5}{2}b+c=0,\quad a=-30.\]
Die zwischen \(\tau_{10}\) und \(\tau_{10}'\) bestehende Relation lautet:
\[\tau_{10}'^{2}\tau_{10}^{2}-30\tau_{10}'\tau_{10}-50(\tau_{10}'+\tau_{10})-100=0.\]

Bei einem hyperelliptischen Gebilde ist jede zweiwertige Funktion eine lineare Funktion jeder anderen, nicht jedoch bei einem elliptischen. Wir haben somit jetzt nach einer solchen zweiwertigen Funktion \(\tau(\omega)\) zu suchen, die gegenüber der Substitution \(W\) invariant ist, was von \(\tau_{10}\) und \(\tau_{10}'\) nicht gilt. Diesem Ziele genügt das Produkt von \(\tau_{10}\) und \(\tau_{10}'\); wir setzen:
\[\tau(\omega)=\tfrac{1}{5}\tau_{10}(\omega)\tau_{10}\left(\frac{-20}{\omega}\right)=\frac{\tau_{10}(\omega)}{\tau_{10}\left(\frac{\omega}{2}\right)}.\] \NFolio{FR3}{457}Aus den von \Go{or-f-FR3-406}{S. 406} ff. her bekannten Spitzenwerten von \(\tau_{10}(\omega)\) stellt man fest, daß \(\tau(\omega)\) in der Spitze \(i\infty\) und in den beiden Spitzenzyklen \(\mp 10\) und \(\mp 5\) des Klassenpolygons \(\mathbf{C}\) die Werte hat:
\[\tau(i\infty)=q^{-\frac{1}{10}},\quad \tau(\mp 10)=0,\quad \tau(\mp 5)=1.\]
Da der Pol die Ordnung 1 hat, so haben wir in \(\tau(\omega)\) eine einwertige Funktion von \(\mathfrak{C}\). Die Funktionen \(\tau_{10}\) und \(\tau_{10}'\) berechnen sich jetzt aus den beiden Gleichungen:
\[2(\tau_{10}+\tau_{10}')=\tau^{2}-6\tau-4,\quad \tau_{10}\cdot\tau_{10}'=5\tau.\]
Die dabei eintretende Quadratwurzel liefert uns \(\sigma(\omega)\); wir haben in:
\[\tau(\omega),\quad \sigma(\omega)=\sqrt{\tau^{4}-12\tau^{3}+28\tau^{2}-32\tau+16}\tag{23}\]
ein Funktionssystem der Gruppe \(\mathfrak{T}\), wobei in \(\mathbf{C}\) die Wurzel auf der imaginären Achse positiv zu nehmen ist. Alsdann ist die Darstellung von \(\tau_{10}(\omega)\) in \(\sigma\) und \(\tau\):
\[\tau_{10}(\omega)=\tfrac{1}{4}(\tau^{2}-6\tau-4+\sigma),\tag{24}\]
und die Eintragung dieses Ausdruckes in \Go{or-eq-1035-28}{(28)} \Go{or-f-FR3-408}{S. 408} ergibt die Darstellung von \(j(\omega)\) in \(\sigma\) und \(\tau\).

Als \emph{Resolvente der Klassengleichung für die Diskriminante \(D=-80\)} haben wir damit gewonnen:
\[\tau^{4}-12\tau^{3}+28\tau^{2}-32\tau+16=0.\]
Da wir zwei ambige Klassen und also zwei Geschlechter haben, so muß nach \Go{or-f-FR3-385}{S. 385} diese Gleichung nach Adjunktion von \(\sqrt{5}\) in zwei quadratische Gleichungen zerfällbar sein. Diese Gleichungen sind:
\[\tau^{2}-2(3\pm\sqrt{5})\tau+2(3\pm\sqrt{5})=0.\]
Die vier Lösungen \(\tau\) selbst und die zugehörigen \(\tau_{10}\) sind, auf die Klassen richtig verteilt:
\[\begin{aligned} &\omega=i\sqrt{20}, && \tau=3+\sqrt{5}+2\sqrt{2+\sqrt{5}}, && \tau_{10}=+\sqrt{5}(1+\sqrt{2+\sqrt{5}}), \\ &\omega=\frac{-40+2i\sqrt{5}}{9}, && \tau=3+\sqrt{5}-2\sqrt{2+\sqrt{5}}, && \tau_{10}=+\sqrt{5}(1-\sqrt{2+\sqrt{5}}), \\ &\omega=\frac{\mp 20+2i\sqrt{5}}{3}, && \tau=3-\sqrt{5}\pm 2i\sqrt{-2+\sqrt{5}}, && \tau_{10}=-\sqrt{5}(1\pm i\sqrt{-2+\sqrt{5}}). \end{aligned}\]
Die Eintragung der vier Werte von \(\tau_{10}\) in \Go{or-eq-1035-28}{(28)} \Go{or-f-FR3-408}{S. 408} liefert die Klasseninvarianten selbst. Der Klassenkörper achten Grades ist hier, da nicht alle Klassen ambig sind, der \Sp{Galois}sche Körper der Klassengleichung oder ihrer angegebenen Resolvente vierten Grades. Er kann erklärt werden als Körper \(\big(\mathfrak{R}, \sqrt{2+\sqrt{5}}, i\sqrt{-2+\sqrt{5}}\big)\) und enthält damit sowohl \(i\) als \(\sqrt{5}\), also wie es sein muß, auch \(\sqrt{-80}\).

2. \(s=24\). Hier treten vier durchweg ambige Klassen auf, und das Klassenpolygon \(\overline{\mathbf{C}}\) ist wieder ausschließlich durch Symmetriekreise begrenzt; es ist ein Achteck mit vier rechten Winkeln und vier Winkeln 0, \NFolio{FR3}{458}wie \Go{or-fig-FR3_458.28}{Fig. 28} zeigt. Auch hier ist wieder die Ergänzung zum Transformationspolygon angedeutet. Wegen der Seiten des Polygons \(\mathbf{C}\) mögen die Angaben genügen\Fn{Die in der Figur nicht bezeichnete Seite \(e_4\Sic{224}\) verbindet die Punkte \(\omega=-8\) und \(e_3\).}:
\[\begin{aligned} &(s_2), & \xi^{2}+\eta^{2}+22\xi+120&=0, & \omega'&=\frac{11\overline{\omega}+120}{-\overline{\omega}-11}, \\ &(s_3), & 5(\xi^{2}+\eta^{2})+96\xi+456&=0, & \omega'&=\frac{48\overline{\omega}+456}{-5\overline{\omega}-48}, \\ &(s_4), & \xi^{2}+\eta^{2}+17\xi+72&=0, & \omega'&=\frac{17\overline{\omega}+144}{-2\overline{\omega}-17}, \\ &(s_5), & \xi^{2}+\eta^{2}+14\xi+48&=0, & \omega'&=\frac{7\overline{\omega}+48}{-\overline{\omega}-7}, \\ &(s_6), & \xi^{2}+\eta^{2}+10\xi+24&=0, & \omega'&=\frac{5\overline{\omega}+24}{-\overline{\omega}-5}. \end{aligned}\]
Abgesehen von \(s_1\) und \(s_3\) sind alle Seiten bereits Symmetriekreise der Transformationsgruppe. Die Ecken \(e_1\), \(e_2\), \(e_3\) und \(e_4\), gelegen bei:
\[\omega=2i\sqrt{6},\quad \frac{-72+2i\sqrt{6}}{7},\quad \frac{-96+2i\sqrt{6}}{11},\quad \frac{-24+2i\sqrt{6}}{5},\]
liefern die repräsentierenden Formen \((1, 0, 24)\), \((7, 144, 744)\), \((11, 192, 840)\) und \((5, 48, 120)\) für die vier Klassen mit \(D=-96\). Die drei letzten Formen sind äquivalent mit den reduzierten \((4, 4, 7)\), \((3, 0, 8)\), \((5, 2, 5)\). Bemerkenswert ist, daß \(\overline{\mathfrak{C}}\) erweiterungsfähig ist durch die Substitution der Periode 2 des Fixpunktes \(e_5\); die Lage dieses Punktes und die Gestalt der Substitution sind:
\[\omega=-8+2i\sqrt{2},\quad \omega'=\frac{8\omega+72}{-\omega-8}.\]
Es handelt sich hier um die auf \((\omega+8)\) transformierte Substitution \(W\) des Grades \(s=8\).

\Figs{\OneFig{FR3_458.28}{28}}
Die Spitzenwerte der Funktion \(\tau_{12}(\omega)\) sind \Go{or-f-FR3-423}{S. 423} angegeben, und man findet dort die Wirkung der zu \(s=12\) gehörenden Substitution \(W\) \NFolio{FR3}{459}auf \(\tau_{12}\). Für die jetzige Transformationsgruppe hat man zwei zweiwertige Funktionen in:
\[\tau_{12}(\omega),\quad \tau_{12}'(\omega)=\tau_{12}\left(\frac{-24}{\omega}\right)=\frac{12}{\tau_{12}\left(\frac{\omega}{2}\right)}.\]
Für die Relation zwischen \(\tau_{12}(\omega)\) und \(\tau_{12}'(\omega)\) gilt genau derselbe Ansatz wie für \(\tau_{10}\) und \(\tau_{10}'\), der sich vermöge der letzten Gleichung umrechnet auf:
\[144\left(\frac{\tau_{12}(\omega)}{\tau_{12}\left(\frac{\omega}{2}\right)}\right)^{2}+12a\frac{\tau_{12}(\omega)}{\tau_{12}\left(\frac{\omega}{2}\right)}+b\tau_{12}(\omega)+\frac{12b}{\tau_{12}\left(\frac{\omega}{2}\right)}+c=0.\]
Hier genügt es, nacheinander \(\omega=-12\), \(-8\) und \(-6\) einzusetzen, um \(a\), \(b\) und \(c\) zu bestimmen. Man gelangt zu der Gleichung:
\[\tau_{12}'^{2}\tau_{12}^{2}-72\tau_{12}'\tau_{12}-144(\tau_{12}'+\tau_{12})-288=0.\]
Als geeignetste einwertige Funktion des Klassenpolygons hat man:
\[\tau(\omega)=\frac{1}{12}\tau_{12}(\omega)\tau_{12}\left(\frac{-24}{\omega}\right)=\frac{\tau_{12}(\omega)}{\tau_{12}\left(\frac{\omega}{2}\right)}.\]
Für diese Funktion stellt man sofort die Spitzenwerte:
\[\tau(i\infty)=q^{-\frac{1}{12}},\quad \tau(\mp 12)=0,\quad \tau(\mp 8)=1,\quad \tau(\mp 6)=2\]
fest und findet:
\[\tau\left(\frac{8\omega+72}{-\omega-8}\right)=\frac{\tau(\omega)-2}{\tau(\omega)-1},\quad \tau(\mp 8+2i\sqrt{2})=1\pm i,\]
da durch die hier ausgeübte Substitution die Werte \(\tau=\infty\) und \(\tau=1\) ausgetauscht werden, sowie die Werte \(\tau=0\) und \(\tau=2\).

Für die Berechnung von \(\tau_{12}'\) und \(\tau_{12}\) hat man nun die Gleichungen:
\[\tau_{12}'+\tau_{12}=\tau^{2}-6\tau-2,\quad \tau_{12}'\cdot\tau_{12}=12\tau.\]
Man gelangt zum Funktionssystem:
\[\tau(\omega),\quad \sigma(\omega)=\sqrt{\tau^{4}-12\tau^{3}+32\tau^{2}-24\tau+4}\tag{25}\]
der Transformationsgruppe mit der üblichen Festsetzung über das Vorzeichen der Quadratwurzel und erhält für \(\tau_{12}\) die Darstellung:
\[\tau_{12}(\omega)=\tfrac{1}{2}(\tau^{2}-6\tau-2+\sigma).\tag{26}\]
Durch Vermittlung der Gleichungen der Transformation zwölften Grades kann man dann auch zur Darstellung von \(j(\omega)\) in \(\sigma\) und \(\tau\) gelangen.

Als sehr einfache \emph{Resolvente der Klassengleichung für die Diskriminante \(D=-96\)} entnimmt man diesen Rechnungen:
\[\tau^{4}-12\tau^{3}+32\tau^{2}-24\tau+4=0.\]
Da jede der vier Klassen für sich ein Geschlecht bildet, so zerfällt diese Gleichung nach \Go{or-f-FR3-387}{S. 387} sowohl nach Adjunktion von \(\sqrt{2}\) in zwei quadratische Gleichungen, wie auch nach Adjunktion von \(\sqrt{3}\). Die beiden ersten Gleichungen sind:
\[\tau^{2}-2(3\pm\sqrt{2})\tau+2=0\] \NFolio{FR3}{460}und die beiden anderen:
\[\tau^{2}-2(3\pm\sqrt{3})\tau+2(2\pm\sqrt{3})=0.\]
Für die vier Lösungen findet man:
\[\begin{aligned} &\omega=2i\sqrt{6}, && \tau=3+\sqrt{2}+\sqrt{3}+\sqrt{6}, && \tau_{12}=+3\sqrt{2}+2\sqrt{3}+\sqrt{6}, \\ &\omega=\tfrac{2}{5}(-12+i\sqrt{6})\Sic{225}, && \tau=3-\sqrt{2}+\sqrt{3}-\sqrt{6}, && \tau_{12}=-3\sqrt{2}+2\sqrt{3}-\sqrt{6}. \\ &\omega=\tfrac{2}{11}(-48+i\sqrt{6})\Sic{226}, && \tau=3+\sqrt{2}-\sqrt{3}-\sqrt{6}, && \tau_{12}=3\sqrt{2}-2\sqrt{3}-\sqrt{6}, \\ &\omega=\tfrac{2}{7}(-36+i\sqrt{6})\Sic{227}, && \tau=3-\sqrt{2}-\sqrt{3}+\sqrt{6}, && \tau_{12}=-3\sqrt{2}-2\sqrt{3}+\sqrt{6}. \end{aligned}\]
Der \Sp{Galois}sche Körper der Klassengleichung ist hier der reelle biquadratische Körper \((\mathfrak{R}, \sqrt{2}, \sqrt{3})\), aus dem der Klassenkörper erst durch Adjunktion von \(i\) hervorgeht.

3. \(s=32\). Das in \Go{or-fig-FR3_460.29}{Fig. 29} abgebildete Klassenpolygon \(\overline{\mathbf{C}}\) wird von fünf Symmetriekreisen begrenzt, von denen \(s_2\) und \(s_3\), im Punkte \(e_2\) der Figur zusammenstoßend, mit ihren Spiegelungen durch:
\[\begin{aligned} &(s_2), & \xi^{2}+\eta^{2}+30\xi+224&=0, & \omega'&=\frac{15\overline{\omega}+224}{-\overline{\omega}-15}, \\ &(s_3), & 7(\xi^{2}+\eta^{2})+192\xi+1312&=0, & \omega'&=\frac{96\overline{\omega}+1312}{-7\overline{\omega}-96} \end{aligned}\]
gegeben sind. Die Ecken \(e_1\), \(e_2\), \(e_3\) und \(e_3'\), die bei:
\[\omega=4i\sqrt{2},\quad \frac{-128+4i\sqrt{2}}{9},\quad \frac{\mp 32+4i\sqrt{2}}{3}\]
gelegen sind, liefern für die vier Formklassen mit \(D=-128\) die repräsentierenden Formen \((1, 0, 32)\), \((9, 256, 1824)\), \((3, \pm 64, 352)\), von denen die letzten drei mit den reduzierten Formen \((4, 4, 9)\), \((3, \mp 2, 11)\) äquivalent sind. Die beiden letzten Klassen sind nicht ambig. Der \NFolio{FR3}{461}Punkt \(e_3\) teilt den von \(-8\) nach \(-12\) laufenden Halbkreis in zwei Segmente, die durch die Substitution der Periode 2:
\[\omega'=\frac{32\omega+352}{-3\omega-32}\]
aufeinander bezogen sind. Die beiden noch nicht genannten von \(-8\) und \(-12\) ausziehenden Polygonseiten sind die Kreise der Gleichungen:
\[\xi^{2}+\eta^{2}+12\xi+32=0,\quad 3(\xi^{2}+\eta^{2})+76\xi+480=0,\]
von denen der erste in den zweiten durch die hyperbolische Substitution:
\[\omega'=\frac{64\omega+416}{-5\omega-32}\]
übergeht. Die Gruppe ist noch viermal erweiterungsfähig und führt schließlich zur Gruppe des Kreisbogendreiecks der Winkel \(\frac{\pi}{2}\), \(\frac{\pi}{4}\), 0. Die zur Erweiterung dienenden Spiegelungen wird man sich leicht ausrechnen.

\Figs{\OneFig{FR3_460.29}{29}}
Über die Funktion \(\tau_{16}\) sind die näheren Angaben \Go{or-f-FR3-424}{S. 424} gemacht. Die algebraische Theorie des Grades 32 knüpfen wir an die beiden auf dem Transformationspolygon dieses Grades zweiwertigen Funktionen:
\[\tau_{16}(\omega),\quad \tau_{16}'(\omega)=\tau_{16}\left(\frac{-32}{\omega}\right)=\frac{8}{\tau_{16}\left(\frac{\omega}{2}\right)},\]
für deren algebraische Beziehung genau derselbe Ansatz wie in den beiden eben behandelten Fällen gilt. Hier genügt es, zur Berechnung der \(a\), \(b\), \(c\) die Werte \(\omega=-16\) und \(\omega=-8\) einzutragen. Man gelangt zu der Gleichung:
\[\tau_{16}'^{2}\tau_{16}^{2}-32\tau_{16}'\tau_{16}-64(\tau_{16}'+\tau_{16})-128=0.\]
Als einwertige Funktion der Klassengruppe nimmt man zweckmäßig den achten Teil des Produktes von \(\tau_{16}(\omega)\) und \(\tau_{16}'(\omega)\). Dann sind die Ausdrücke von \(\tau_{16}\) und \(\tau_{16}'\) in dieser einwertigen Funktion \(\tau(\omega)\) zu berechnen aus den beiden Gleichungen:
\[\tau_{16}'+\tau_{16}=\tau^{2}-4\tau-2,\quad \tau_{16}'\cdot\tau_{16}=8\tau.\]
Wir gelangen in üblicher Weise für die Transformationsgruppe zu den beiden Funktionen:
\[\tau(\omega),\quad \sigma(\omega)=\sqrt{\tau^{4}-8\tau^{3}+12\tau^{2}-16\tau+4},\tag{27}\]
wo die Quadratwurzel im Polygon \(\mathbf{C}\) auf der imaginären \(\omega\)-Achse wieder positiv zu nehmen ist. Für \(\tau_{16}\) berechnet sich dann:
\[\tau_{16}(\omega)=\tfrac{1}{2}(\tau^{2}-4\tau-2+\sigma).\tag{28}\]

Als \emph{Resolvente der Klassengleichung für die Diskriminante \(D=-128\)} entnehmen wir diesen Rechnungen:
\[\tau^{4}-8\tau^{3}+12\tau^{2}-16\tau+4=0.\]
Sie muß den beiden Geschlechtern entsprechend nach Adjunktion von \(\sqrt{2}\) in zwei quadratische Gleichungen zerfallen, für welche man in der Tat findet:
\[\tau^{2}-2(2\pm\sqrt{2})\tau+2=0.\] \NFolio{FR3}{462}Die vier Lösungen \(\tau\) sind diese:
\[\begin{aligned} \tau(4i\sqrt{2})&=2+\sqrt{2}+2\sqrt{1+\sqrt{2}}, \\ \tau\left(\frac{-128+4i\sqrt{2}}{9}\right)&=2+\sqrt{2}-2\sqrt{1+\sqrt{2}}, \\ \tau\left(\frac{\mp 32+4i\sqrt{2}}{3}\right)&=2-\sqrt{2}\pm 2i\sqrt{-1+\sqrt{2}}. \end{aligned}\]
Der Klassenkörper ist hier mit dem \Sp{Galois}schen Körper der Klassengleichung gleich; man kann ihn als Körper achten Grades \((\mathfrak{R}, \sqrt{1+\sqrt{2}}, i)\) erklären. Die den Werten \(\tau\) entsprechenden Werte \(\tau_{16}\) sind:
\[2\sqrt{2}\big(1\pm\sqrt{1+\sqrt{2}}\big),\quad -2\sqrt{2}\big(1\pm i\sqrt{-1+\sqrt{2}}\big).\]
Von ihnen gelangt man mittels der Formeln \Go{or-eq-1069-47}{(47)} \Go{or-f-FR3-424}{S. 424} und \Go{or-eq-1061-43}{(43)} \Go{or-f-FR3-421}{S. 421} zu den Klasseninvarianten selbst.

4. \(s=36\). Die Symmetriekreise \(s_2\), \(s_3\)\Fn{\(s_3\) ist das die Punkte \(\omega=-9\) und \(e_2\) der Figur verbindende Kreissegment.}, \(s_4\) des in \Go{or-fig-FR3_462.30}{Fig. 30} dar- gestellten Klassenpolygons \(\overline{\mathbf{C}}\) dieses Grades mit ihren Spiegelungen sind gegeben durch:
\[\begin{aligned} &(s_2), & \xi^{2}+\eta^{2}+34\xi+288&=0, & \omega'&=\frac{17\overline{\omega}+288}{-\overline{\omega}-17}, \\ &(s_3), & \xi^{2}+\eta^{2}+17\xi+72&=0, & \omega'&=\frac{17\overline{\omega}+144}{-2\overline{\omega}-17}, \\ &(s_4), & 5(\xi^{2}+\eta^{2})+72\xi+252&=0, & \omega'&=\frac{36\overline{\omega}+252}{-5\overline{\omega}-36}. \end{aligned}\]
Die beiden ersten gehören bereits zur Transformationsgruppe. Die Ecken \(e_1\), \(e_2\), \(e_3\), \(e_3'\), gelegen bei:
\[\omega=6i,\quad \frac{-108+6i}{13},\quad \frac{\mp 72+6i}{5},\] \NFolio{FR3}{463}geben als repräsentierende Formen der vier Klassen mit \(D=-144\) die Hauptform \((1, 0, 36)\) und die Formen \((13, 216, 900)\) und \((5, \pm 144, 1044)\), von denen die drei letzten bzw. mit den reduzierten Formen \((4, 0, 9)\) und \((5, \pm 4, 8)\) äquivalent sind. Der Punkt \(e_3\) liegt auf der Seite der Gleichung:
\[\xi^{2}+\eta^{2}+27\xi+180=0,\]
deren beide Segmente durch die Substitution:
\[\omega'=\frac{72\omega+1044}{-5\omega-72}\]
aufeinander bezogen sind. Die beiden noch fehlenden Seiten von \(\overline{\mathbf{C}}\) haben die Gleichungen:
\[\xi^{2}+\eta^{2}+31\xi+240=0,\quad \xi^{2}+\eta^{2}+21\xi+108=0.\]
Die erste geht in die zweite durch die hyperbolische Substitution über:
\[\omega'=\frac{72\omega+1116}{-7\omega-108}.\]

\Figs{\OneFig{FR3_462.30}{30}}
Die Durchführung der algebraischen Theorie gelingt in der bisherigen Weise. Die Spitzenwerte von \(\tau_{18}(\omega)\) findet man \Go{or-f-FR3-426}{S. 426}; auch ist dort das Verhalten dieser Funktion gegenüber der Substitution \(W\) des Grades 18 angegeben. Die Berechnung der unbekannten Koeffizienten \(a\), \(b\), \(c\) des Ansatzes gelingt durch die Eintragung der drei besonderen Werte \(\omega=-18\), \(-12\) und \(-6\). Man findet für \(\tau_{18}'(\omega)\) und \(\tau_{18}(\omega)\) die Beziehung:
\[\tau_{18}'^{2}\tau_{18}^{2}-24\tau_{18}'\tau_{18}-36(\tau_{18}'+\tau_{18})-72=0.\]
Als einwertige Funktion des Klassenpolygons gebraucht man hier zweckmäßig den sechsten Teil des Produktes \(\tau_{18}'\cdot\tau_{18}\). Dann sind \(\tau_{18}'\) und \(\tau_{18}\) aus den beiden Gleichungen zu berechnen:
\[\tau_{18}'+\tau_{18}=\tau^{2}-4\tau-2,\quad \tau_{18}'\cdot\tau_{18}=6\tau.\]
Man findet hierbei als Funktionssystem der Transformationsgruppe:
\[\tau(\omega),\quad \sigma(\omega)=\sqrt{\tau^{4}-8\tau^{3}+12\tau^{2}-8\tau+4}\tag{29}\]
mit der üblichen Bestimmung über das Vorzeichen der Wurzel. In \(\sigma(\omega)\) und \(\tau(\omega)\) stellt sich dann \(\tau_{18}(\omega)\) so dar:
\[\tau_{18}(\omega)=\tfrac{1}{2}(\tau^{2}-4\tau-2+\sigma).\tag{30}\]

Als \emph{Resolvente der Klassengleichung für die Diskriminante \(D=-144\)} hat man:
\[\tau^{4}-8\tau^{3}+12\tau^{2}-8\tau+4=0.\]
Da man zwei Geschlechter hat, so muß diese Gleichung zufolge der allgemeinen Sätze von \Go{or-f-FR3-387}{S. 387} nach Adjunktion von \(\sqrt{3}\) in zwei quadratische Gleichungen zerfällbar sein, als welche man auch sofort findet:
\[\tau^{2}-2(2\pm\sqrt{3})\tau+2(2\pm\sqrt{3})=0.\] \NFolio{FR3}{464}Die vier Lösungen \(\tau\) mit den zugehörigen Werten \(\tau_{18}\) sind, richtig verteilt:
\[\begin{aligned} &\omega=6i, && \tau=2+\sqrt{3}+\sqrt{3+2\sqrt{3}}, && \tau_{18}=\sqrt{3}\big(1+\sqrt{3+2\sqrt{3}}\big), \\ &\omega=\frac{-108+6i}{13}, && \tau=2+\sqrt{3}-\sqrt{3+2\sqrt{3}}, && \tau_{18}=\sqrt{3}\big(1-\sqrt{3+2\sqrt{3}}\big), \\ &\omega=\frac{\mp 72+6i}{5}, && \tau=2-\sqrt{3}\pm i\sqrt{-3+2\sqrt{3}}, && \tau_{18}=-\sqrt{3}\big(1\pm i\sqrt{-3+2\sqrt{3}}\big). \end{aligned}\]
Durch Vermittlung der Formeln der Transformationsgrade 18 und 6 kann man natürlich wieder die Klasseninvarianten selbst berechnen. Der Klassenkörper achten Grades kann als Körper \(\big(\mathfrak{R}, \sqrt{3+2\sqrt{3}}, i\big)\) erklärt werden.

VI. \Sp{Transformationsgrad} \(s=27\). \Go{or-fig-FR3_464.31}{Fig. 31} zeigt das Klassenpolygon dieses Grades. Der Kreis \(s_1\) hat den Radius \(3\sqrt{3}\) und \(s_2\) den Radius \(\frac{1}{2}3\sqrt{3}\); die beiden zugehörigen Spiegelungen sind:
\[\omega'=\frac{27}{\overline{\omega}},\quad \omega'=\frac{27\overline{\omega}+351}{-2\overline{\omega}-27}.\]
Die Eckpunkte \(e_1\), \(e_2\), \(e_3\) und \(e_3'\) liegen bzw. bei:
\[\omega=3i\sqrt{3},\quad \frac{-27+3i\sqrt{3}}{2},\quad \frac{\mp 27+3i\sqrt{3}}{4};\]
\(e_2\) liefert die repräsentierende Form \((1, 27, 189)\) für die eine Klasse mit \(D=-27\), die mit \((1, 1, 7)\) äquivalent ist; zu \(e_1\), \(e_3\) und \(e_3'\) gehören die Formen \((1, 0, 27)\), \((4, \pm 54, 189)\) der drei Klassen mit \(D=-108\), deren beide letzte die reduzierten Formen \((4, \mp 2, 7)\) haben. Die drei Eckpunkte \(\varepsilon_1\), \(\varepsilon_2\), \(\varepsilon_3\) liegen bzw. bei:
\[\omega=\frac{-54+3i\sqrt{39}}{11},\quad \frac{-14391+123i\sqrt{39}}{1312},\quad \frac{-297+3i\sqrt{39}}{41}.\]
Der die Ecken \(\varepsilon_1\) und \(\varepsilon_3\) verbindende Kreis, der durch \(e_3\) hindurchläuft, hat die Gleichung:
\[\xi^{2}+\eta^{2}+11\xi+27=0;\] \NFolio{FR3}{465}seine beiden durch \(e_3\) abgeteilten Segmente sind durch die elliptische Substitution:
\[\omega'=\frac{27\omega+189}{-4\omega-27}\]
der Periode 2 aufeinander bezogen. Von den beiden im Punkte \(\omega=-9\) zusammenstoßenden Seiten wird die linke in die rechte durch die parabolische Substitution:
\[\omega'=\frac{8\omega+31}{-\omega-10}\Sic{228}\]
übergeführt.

\Figs{\OneFig{FR3_464.31}{31}}
Die algebraische Theorie des \(27^{\text{sten}}\) Grades knüpfen wir an die \Go{or-f-FR3-404}{S. 404} aufgestellte Beziehung zwischen den beiden Funktionen \(\tau_3\) und \(\tau_9\)
\[\EqKey{or-eq-1154-31}\frac{1}{\tau_3(\omega)}=\tau_9(\omega)\big(\tau_9(\omega)^{2}+3\tau_9(\omega)+3\big)\tag{31}\]
und erinnern an das Verhalten dieser Funktionen gegenüber den Substitutionen \(W\) der Grade 3 und 9 (vgl. \Go{or-f-FR3-395}{S. 395} und 404). Verstehen wir unter \(\tau_9'(\omega)\) die aus \(\tau_9(\omega)\) durch die Substitution \(W\) des Grades 27 hervorgehende Funktion, so folgt, wenn wir auf \Go{or-eq-1154-31}{(31)} zunächst die Substitution \(W\) von \(s=9\) ausüben:
\[\tau_3\left(\frac{\omega}{3}\right)=\frac{9}{\tau_9(\omega)^{3}}\big(\tau_9(\omega)^{2}+3\tau_9(\omega)+3\big),\]
und also hieraus durch die Substitution \(W\) des Grades 27:
\[\frac{1}{\tau_3\left(\frac{\omega}{3}\right)}=\frac{9}{\tau_9'(\omega)^{3}}\big(\tau_9'(\omega)^{2}+3\tau_9'(\omega)+3\big).\]
Hiernach besteht zwischen \(\tau_9'(\omega)\) und \(\tau_9(\omega)\) die Beziehung:
\[\tau_9'^{3}\tau_9^{3}=81(\tau_9'^{2}+3\tau_9'+3)(\tau_9^{2}+3\tau_9+3).\]
Man rechnet diese Beziehung leicht in die Gestalt:
\[\left(\frac{\tau_9'(\tau_9+3)}{\tau_9'+3}\right)^{3}=9(\tau_9^{2}+3\tau_9+3)\]
um und findet demnach in:
\[v(\omega)=\frac{\tau_9'(\tau_9+3)}{\tau_9'+3}=\sqrt[3]{9(\tau_9^{2}+3\tau_9+3)}\]
eine Funktion der Transformationsgruppe, die mit \(\tau_9\) durch die Relation:
\[9(\tau_9^{2}+3\tau_9+3)=v^{3}\text{ oder }\big(6(\tau_9+\tfrac{3}{2})\big)^{2}=4v^{3}-27\]
verknüpft ist. Man erkennt in \(v(\omega)\) eine zweiwertige Funktion des Transformationspolygons, während \(\tau_9\) dreiwertig ist.

Diese Funktionen sind nun durch solche zu ersetzen, von denen eine gegenüber \(W\) invariant ist, während die andere Zeichenwechsel erfährt. Zu diesem Zwecke verstehen wir unter \(v'(\omega)\) die durch \(W\) aus \(v(\omega)\) hervorgehende Funktion:
\[v'(\omega)=\frac{\tau_9(\tau_9'+3)}{\tau_9+3}.\] \NFolio{FR3}{466}Dann hat man:
\[v'=\frac{3\tau_9}{\tau_9-v+3},\quad \tau_9'=\frac{3v}{\tau_9-v+3}\]
und gewinnt in:
\[\tau(\omega)=\frac{v-3}{\tau_9+3}\]
eine gegenüber \(W\) invariante Funktion. Durch Elimination von \(v\) findet man als Beziehung zwischen \(\tau_9\) und \(\tau\):
\[\tau_9^{3}\tau^{3}+9\tau_9^{2}(\tau^{3}+\tau^{2}-1)+27\tau_9(\tau^{3}+2\tau^{2}+\tau-1)+27(\tau^{3}+3\tau^{2}+3\tau)=0.\]
Diese Gleichung ist reduzibel, indem sie die Absonderung des Faktors \((\tau_9+3)\) gestattet; die verbleibende Relation lautet:
\[\tau_9^{2}\tau^{3}+3\tau_9(2\tau^{3}+3\tau^{2}-3)+9(\tau^{3}+3\tau^{2}+3\tau)=0.\]
Bei der Auflösung nach \(\tau_9\) stellt sich die Quadratwurzel einer ganzen Funktion vierten Grades von \(\tau\) ein, die wir hier als Funktion \(\sigma(\omega)\) einzuführen haben. Wir erhalten als Funktionssystem der Transformationsgruppe:
\[\tau(\omega),\quad \sigma(\omega)=\sqrt{\tau^{4}+4\tau^{3}+6\tau^{2}-3},\tag{32}\]
wobei \(\sigma(\omega)\) gegenüber \(W\) Zeichenwechsel erfährt. Für \(\tau_9\) aber findet man folgenden Ausdruck in \(\sigma\) und \(\tau\):
\[\tau_9(\omega)=\frac{-3(2\tau^{3}+3\tau^{2}-3)+3i\sqrt{3}\sigma}{2\tau^{3}}.\tag{33}\]

Die unter dem Wurzelzeichen stehende Funktion vierten Grades muß entsprechend der einen Klasse mit \(D=-27\) und den drei Klassen mit \(D=-108\) im rationalen Körper reduzibel sein, und in eine lineare Gleichung und eine irreduzibele Gleichung dritten Grades zerfallen. Diese Gleichungen sind:
\[\tau+1=0,\quad \tau^{3}+3\tau^{2}+3\tau-3=0.\]
Aus der ersten Gleichung berechnen wir unter Heranziehung der Formeln der Transformationen \(9^{\text{ten}}\) und \(3^{\text{ten}}\) Grades für \(D=-27\):
\[\tau=-1,\quad \tau_9=-3,\quad \tau_3=-\tfrac{1}{9},\quad j\left(\frac{-1+3i\sqrt{3}}{2}\right)=-2^{15}\cdot 3\cdot 5^{3},\]
womit sich die Formel \Go{or-eq-1023-21}{(21)} \Go{or-f-FR3-403}{S. 403} bestätigt. Die drei Wurzeln der kubischen Gleichung mit den zugehörigen Werten \(\tau_9\) sind:
\[\begin{aligned} &\omega=3i\sqrt{3}, && \tau=-1+\sqrt[3]{4}, && \tau_9=3(1+\sqrt[3]{2}+\sqrt[3]{4}), \\ &\omega=\frac{\mp 27+3i\sqrt{3}}{4}\Sic{229}, && \tau=-1+\sqrt[3]{4}\cdot\varrho^{\pm 1}, && \tau_9=3(1+\sqrt[3]{2}\varrho^{\mp 1}+\sqrt[3]{4}\varrho^{\pm 1}), \end{aligned}\]
wo \(\varrho=\frac{-1+i\sqrt{3}}{2}\) ist. Durch Vermittlung von \(\tau_3\) gelangt man von hieraus zu den Klasseninvarianten \(j(3i\sqrt{3})\), \(j\left(\frac{\pm 1+3i\sqrt{3}}{4}\right)\). Der \emph{Klassenkörper achten\Sic{230} Grades der Diskriminante \(D=-108\)} ist hiernach \((\mathfrak{R}, \sqrt[3]{2}, i\sqrt{3})\).

\NFolio{FR3}{467}VII. \Sp{Transformationsgrad} \(s=49\). \Go{or-fig-FR3_467.32}{Fig. 32} gibt das Klassenpolygon für den Grad \(s=49\). Die mit \(s_2\), \(s_3\)\Fn{\(s_3\) verbindet den Punkt \(\omega=-21\) mit der Ecke \(e_4\).}, \(s_4\), \(s_5\) und \(s_6\) bezeichneten Seiten haben als Gleichungen und Spiegelungen:
\[\begin{aligned} &(s_2), & \xi^{2}+\eta^{2}+49\xi+588&=0, & \omega'&=\frac{49\overline{\omega}+1176}{-2\overline{\omega}-49}, \\ &(s_3), & 5(\xi^{2}+\eta^{2})+196\xi+1911&=0, & \omega'&=\frac{98\overline{\omega}+1911}{-5\overline{\omega}-98}, \\ &(s_4), & 3(\xi^{2}+\eta^{2})+98\xi+784&=0, & \omega'&=\frac{49\overline{\omega}+784}{-3\overline{\omega}-49}, \\ &(s_5), & 2(\xi^{2}+\eta^{2})+49\xi+294&=0, & \omega'&=\frac{49\overline{\omega}+588}{-4\overline{\omega}-49}, \\ &(s_6), & 3(\xi^{2}+\eta^{2})+49\xi+196&=0, & \omega'&=\frac{49\overline{\omega}+392}{-6\overline{\omega}-49}. \end{aligned}\]
Die Ecken \(e_1\), \(e_2\), \(e_3\) und \(e_3'\) liegen bei:
\[\omega=7i,\quad \frac{-49+7i}{2},\quad \frac{-49+7i}{5},\quad \frac{49+7i}{5};\]
\(e_2\) und \(e_3\) sind die Fixpunkte der Substitutionen:
\[\omega'=\frac{49\omega+1225}{-2\omega-49},\quad \omega'=\frac{49\omega+490}{-5\omega-49},\]
die wie auch alle vorgenannten Spiegelungen erst in der Klassengruppe auftreten. Die vier Ecken \(e_1\), \(e_2\), \(e_3\) und \(e_3'\) liefern die repräsentierenden Formen \((1, 0, 49)\), \((2, 98, 1225)\), \((5, \pm 98, 490)\) für die vier Klassen der Diskriminante \(D=-196\), von denen die letzten drei mit den reduzierten Formen \((2, 2, 25)\), \((5, \mp 2, 10)\) äquivalent sind. Die zweite der elliptischen Substitutionen der Periode 2 ordnet die beiden Segmente des am Rande von \(\overline{\mathbf{C}}\) liegenden Kreises der Gleichung:
\[\xi^{2}+\eta^{2}+20\xi+98=0\] \NFolio{FR3}{468}einander zu. Endlich ist der Eckpunkt \(e_4\) der Fixpunkt einer schon in der Gruppe \(\mathfrak{T}\) auftretenden Substitution der Periode \(3\): der Eckpunkt und die Substitution sind:
\[\omega=\frac{-37+i\sqrt{3}}{2},\quad \omega'=\frac{18\omega+343}{-\omega-19}.\]

\Figs{\OneFig{FR3_467.32}{32}}
Die algebraische Theorie des Grades \(49\) knüpft man zweckmäßig an die Funktion \(\tau_7(\omega)\). Das Transformationspolygon \(\mathbf{T}\) setzt man aus sieben Polygonen des Falles \(s=7\) (vgl. \Go{or-fig-FR3_307.3}{Fig. 3}, \Go{or-f-FR3-307}{S. 307}) zusammen, die man nebeneinander reiht. Dabei hat \(\mathbf{T}\) neben der Spitze \(i\infty\) noch sieben weitere Spitzen bei \(\omega=0\), \(\pm 7\), \(\pm 14\), \(\pm 21\). Je die beiden von der einzelnen dieser Spitzen ausziehenden Polygonseiten sind aufeinander bezogen. Es handelt sich hierbei um die Substitutionen:
\[\omega'=\frac{(\nu-1)\omega+\nu^{2}}{-\omega-(\nu+1)},\quad \nu=0,\pm 7,\pm 14,\pm 21,\]
die sämtlich der Transformationsgruppe angehören. Man erinnere sich nun der Wirkung der Substitution \(W\) des Falles \(s=7\) auf \(\tau_7(\omega)\) (vgl. \Go{or-f-FR3-403}{S. 403}) und bilde neben \(\tau_7(\omega)\) die Funktion:
\[\tau_7'(\omega)=\tau_7\left(\frac{-49}{\omega}\right)=\frac{49}{\tau_7\left(\frac{\omega}{7}\right)}.\]
Die Funktion \(\tau_7(\omega)\) hat nach \Go{or-f-FR3-402}{S. 402} in der Spitze \(i\infty\) von \(\mathbf{T}\) einen Pol \(7^{\text{ter}}\) Ordnung und in den sieben unteren Spitzen je einen Nullpunkt erster Ordnung. Durch die jetzige Substitution \(W\) wird \(\mathbf{T}\) in sich transformiert, wobei die Spitzen \(i\infty\) und \(0\) ausgetauscht werden und sich die übrigen sechs Spitzen \(\pm 7\), \(\pm 14\), \(\pm 21\) in leicht angebbarer Weise permutieren. Wir finden somit, daß \(\tau_7'(\omega)\) in der Spitze \(i\infty\) einen Nullpunkt erster Ordnung, bei \(\omega=0\) einen Pol siebenter Ordnung und bei \(\omega=\pm 7\), \(\pm 14\), \(\pm 21\) je einen Nullpunkt erster Ordnung hat. Hieraus folgt, daß der Quotient von \(\tau_7(\omega)\) und \(\tau_7'(\omega)\) eine achtwertige Funktion auf \(\mathbf{T}\) ist mit einem Pole achter Ordnung in der Spitze \(i\infty\) und einem Nullpunkte der gleichen Ordnung bei \(\omega=0\). Die achte Wurzel dieses Quotienten ist nicht mehr eine Funktion des Polygons \(\mathbf{T}\). Sie wäre nämlich auf der zugehörigen \Sp{Riemann}schen Fläche des Geschlechts \(1\) \emph{ein}wertig. Indessen läßt sich zeigen, daß die vierte Wurzel jenes Quotienten eine eindeutige Funktion der Transformationsgruppe ist, und zwar haben wir in:
\[v(\omega)=\sqrt{7}\sqrt[4]{\frac{\tau_7(\omega)}{\tau_7'(\omega)}}=\sqrt[4]{\tau_7(\omega)\tau_7\left(\frac{\omega}{7}\right)}\]
eine zweiwertige Funktion von \(\mathbf{T}\) mit einem Pol zweiter Ordnung in der Spitze \(i\infty\) und einem Nullpunkt der gleichen Ordnung in der Spitze \(\omega=0\).

\NFolio{FR3}{469}Man stellt die Funktion \(\tau_7(\omega)\) sehr leicht in der Modulform \(\Delta(\omega_1,\omega_2)\) dar. Benutzt man \(\Delta_s(\omega_1,\omega_2)\) im Sinne von \Go{or-f-FR3-444}{S. 444}, so findet man mit Hilfe des Polygons \(\mathbf{T}\) für \(s=7\):
\[\tau_7(\omega)=\sqrt[6]{\frac{\Delta_7}{\Delta_1}}=q^{-\frac{2}{7}}(1-q^{\frac{2}{7}}-q^{\frac{4}{7}}+q^{\frac{10}{7}}+q^{\frac{14}{7}}-q^{\frac{24}{7}}-\cdots)^{4}.\]
Hieraus gewinnt man für \(v\) sofort die Reihe:
\[v(\omega)=\sqrt[24]{\frac{\Delta_{49}}{\Delta_1}}=q^{-\frac{4}{49}}(1-q^{\frac{2}{49}}-q^{\frac{4}{49}}+q^{\frac{10}{49}}+q^{\frac{16}{49}}\Sic{231}-\cdots).\]
Zwischen der zweiwertigen Funktion \(v(\omega)\) und der siebenwertigen \(\tau_7(\omega)\) besteht nun eine algebraische Relation vom zweiten Grade in \(\tau_7\) und vom siebenten in \(v\). Ordnet man nach abfallenden Potenzen von \(\tau_7\), so ist der Koeffizient von \(\tau_7^{2}\) gleich \(1\) zu nehmen, da die sieben Pole von \(\tau_7\) bei \(\omega=i\infty\), also bei \(v=\infty\) zusammenfallen. Man gelangt zu dem Ansatze:
\[\tau_7^{2}+f(v)\tau_7+g(v)=0.\]
Hier sind \(f\) und \(g\) ganze Funktionen höchstens siebenten Grades mit verschwindenden Absolutgliedern; denn die beiden Nullpunkte von \(v\) fallen bei \(\omega=0\), also \(\tau_7=0\) zusammen. Als Wirkung der Substitution \(W\) stellt man sofort fest:
\[\EqKey{or-eq-1160-34}\tau_7'=\frac{49\tau_7}{v^{4}},\quad v'=\frac{7}{v}.\tag{34}\]
Hieraus ergeben sich als Funktionalgleichungen für \(f\) und \(g\):
\[v^{4}f\left(\frac{7}{v}\right)=7^{2}f(v),\quad v^{8}g\left(\frac{7}{v}\right)=7^{4}g(v).\]
Demnach ist \(f(v)\) vom dritten Grade und \(g(v)\) vom siebenten, und man hat den genaueren Ansatz:
\[\tau_7^{2}+(\alpha v^{3}+\beta v^{2}+7\alpha v)\tau_7+(av^{7}+bv^{6}+cv^{5}+dv^{4}+7cv^{3}+7^{2}bv^{2}+7^{3}av)=0.\]
Die sechs unbekannten Koeffizienten bestimmen sich leicht mittels der angegebenen Reihen. Die zwischen \(\tau_7(\omega)\) und \(v(\omega)\) bestehende algebraische Gleichung ist:
\[\EqKey{or-eq-1160-35}\tau_7^{2}-7(v^{3}+5v^{2}+7v)\tau_7-(v^{7}+7v^{6}+3\cdot 7v^{5}+7^{2}v^{4}+3\cdot 7^{2}v^{3}+7^{3}v^{2}+7^{3}v)=0.\tag{35}\]

Man gelangt nun sehr leicht zu den einfachsten Funktionen des Transformationspolygons. Wegen \Go{or-eq-1160-34}{(34)} hat man in:
\[\overline{\tau}_7=\frac{\tau_7}{7v^{2}},\quad \overline{v}=\frac{1}{7}\left(v+\frac{7}{v}\right)\]
zwei Funktionen der Klassengruppe, deren erste dreiwertig mit einem Pole dritter Ordnung bei \(\omega=i\infty\), die zweite zweiwertig mit einem Pole zweiter Ordnung ebenda ist. Zufolge \Go{or-eq-1160-35}{(35)} ist die zwischen \(\overline{\tau}_7\) und \(\overline{v}\) bestehende Relation:
\[\overline{\tau}_7^{2}-(7\overline{v}+5)\overline{\tau}_7-(7\overline{v}^{3}+7\overline{v}^{2}-1)=0,\] \NFolio{FR3}{470}der man auch die Gestalt verleihen kann:
\[(\overline{\tau}_7+1)^{2}-7(\overline{\tau}_7+1)(\overline{v}+1)=7(\overline{v}-1)(\overline{v}+1)^{2}.\]
Erklären wir jetzt eine weitere Funktion \(\tau(\omega)\) des Klassenpolygons durch:
\[\tau(\omega)=\frac{\overline{\tau}_7+1}{\overline{v}+1},\]
so ergeben sich als Darstellungen von \(\overline{\tau}_7\) und \(\overline{v}\) durch \(\tau\):
\[7\overline{\tau}_7=\tau^{3}-7\tau^{2}+14\tau-7,\quad 7\overline{v}=\tau^{2}-7\tau+7.\]
Nun hat \(\tau(\omega)\) in der Spitze \(i\infty\) des Polygons \(\mathbf{C}\) einen Pol erster Ordnung und zufolge der letzten Gleichung kommt ein weiterer Pol in \(\mathbf{C}\) nicht vor. Wir haben also in \(\tau(\omega)\) eine einwertige Funktion des Klassenpolygons mit einem Pole in der Spitze \(i\infty\) erhalten, die durch das Anfangsglied \(q^{-\frac{2}{49}}\) näher erklärt ist.

Mit \(v\) hängt diese Funktion durch die Gleichung zusammen:
\[v^{2}-(\tau^{2}-7\tau+7)v+7=0.\]
Bei ihrer Lösung nach \(v\) stellt sich diejenige Quadratwurzel ein, die wir als zweite Funktion \(\sigma(\omega)\) neben \(\tau(\omega)\) für \(\mathbf{T}\) zu benutzen haben. Wir finden als Funktionssystem der Transformationsgruppe:
\[\tau(\omega),\quad \sigma(\omega)=\sqrt{\tau^{4}-14\tau^{3}+63\tau^{2}-98\tau+21}\tag{36}\]
mit der Bestimmung, daß in \(\mathbf{C}\) die Wurzel auf der imaginären Achse positiv zu nehmen ist. Für \(v\) und \(\tau_7\) ergeben sich die Darstellungen:
\[\begin{gathered} 2v(\omega)=\tau^{2}-7\tau+7+\sigma, \\ 4\tau_7(\omega)=(\tau^{3}-7\tau^{2}+14\tau-7)(\tau^{2}-7\tau+7+\sigma)^{2}. \end{gathered}\]

Wir entnehmen diesen Entwicklungen als \emph{Resolvente der Klassengleichung für die Diskriminante \(D=-196\)}:
\[\tau^{4}-14\tau^{3}+63\tau^{2}-98\tau+21=0.\]
Diese Gleichung muß, da wir für \(D=-196\) zwei Geschlechter haben, nach Adjunktion von \(\sqrt{7}\) reduzibel werden und in zwei quadratische Gleichungen zerfallen. Man gewinnt hierfür sofort:
\[\tau^{2}-7\tau+(7\pm 2\sqrt{7})=0.\]
Die vier Wurzeln \(\tau\) selbst sind:
\[\begin{aligned} \tau(7i)&=\tfrac{1}{2}\left(7+\sqrt{\sqrt{7}(8+3\sqrt{7})}\right), \\ \tau\left(\frac{-49+7i}{2}\right)&=\tfrac{1}{2}\left(7-\sqrt{\sqrt{7}(8+3\sqrt{7})}\right), \\ \tau\left(\frac{\mp 49+7i}{5}\right)&=\tfrac{1}{2}\left(7\pm i\sqrt{\sqrt{7}(8-3\sqrt{7})}\right). \end{aligned}\]
Es steht nichts im Wege, die vier zugehörigen \(\tau_7\) und dann vermöge \Go{or-eq-1021-19}{(19)} \Go{or-f-FR3-403}{S. 403} auch die Klasseninvarianten selbst zu berechnen. Der Klassenkörper ist der Körper achten Grades \(\left(\mathfrak{R},\sqrt{\sqrt{7}(8+3\sqrt{7})},i\right)\).

\NFolio{FR3}{471}\Head{\SecKey{2.5-s4}\HeadMark{2.5-h1164}{§ 4. Invarianten bei Graden s mit hyperelliptischen Polygonen T}§ 4. Invarianten bei Graden \(s\) mit hyperelliptischen Polygonen \(\mathbf{T}\).}
Die in \Go{or-2.5-s3}{§ 3} angewandte Methode zur Berechnung der Klassenkörper ist ohne weiteres auch dann anwendbar, wenn das Transformationspolygon ein hyperelliptisches Gebilde liefert. Dies ist jedenfalls immer dann der Fall, wenn das Geschlecht des Transformationspolygons \(>1\) und dasjenige des Klassenpolygons gleich \(0\) ist. Es sollen jetzt wenigstens einige dieser Fälle behandelt werden.

I. \Sp{Transformationsgrad} \(s=23\). Das Klassenpolygon \(\overline{\mathbf{C}}\) dieses Grades hat die in \Go{or-fig-FR3_471.33}{Fig. 33} wiedergegebene Gestalt. Von den Symmetrie- kreisen mögen zunächst für \(s_2\) und \(s_3\) die Gleichungen und Spiegelungen angegeben werden:
\[\begin{aligned} (s_2),\quad 2(\xi^{2}+\eta^{2})+46\xi+253&=0,\quad \omega'=\frac{23\overline{\omega}+253}{-2\overline{\omega}-23}, \\ (s_3),\quad 7(\xi^{2}+\eta^{2})+92\xi+299&=0,\quad \omega'=\frac{46\overline{\omega}+299}{-7\overline{\omega}-46}. \end{aligned}\]
Die Punkte \(e_2\), \(e_4\) und \(e_4'\), die bei:
\[\omega=\frac{-23+i\sqrt{23}}{2},\quad \frac{-23+i\sqrt{23}}{4},\quad \frac{23+i\sqrt{23}}{4}\]
liegen, ergeben für die drei Klassen der Diskriminante \(D=-23\) die repräsentierenden Formen \((1,23,138)\), \((2,\pm 23,69)\), die mit den reduzierten Formen \((1,1,6)\), \((2,\mp 1,3)\) äquivalent sind. Entsprechend ergeben die Punkte \(e_1\), \(e_3\) und \(e_3'\), gelegen bei:
\[\omega=i\sqrt{23},\quad \frac{-23+i\sqrt{23}}{3},\quad \frac{23+i\sqrt{23}}{3},\]
die repräsentierenden Formen \((1,0,23)\), \((3,\pm 46,184)\) für die drei Klassen mit \(D=-92\). Diese Klassen haben als reduzierte Formen \((1,0,23)\), \((3,\mp 2,8)\). Die durch \(e_3\) und \(e_4\) laufenden zu den Symmetriekreisen durchweg orthogonalen Randkreise von \(\mathbf{C}\) haben die Gleichungen:
\[\xi^{2}+\eta^{2}+17\xi+69=0,\quad \xi^{2}+\eta^{2}+10\xi+23=0.\] \NFolio{FR3}{472}Ihre Segmente, die durch \(e_3\) und \(e_4\) abgeteilt werden, sind durch die beiden elliptischen Substitutionen:
\[\omega'=\frac{23\omega+184}{-3\omega-23},\quad \omega'=\frac{23\omega+138}{-4\omega-23}\]
aufeinander bezogen.

\Figs{\OneFig{FR3_471.33}{33}}
Bei der algebraischen Behandlung des Grades \(23\) müssen wir uns des Ansatzes \Go{or-eq-1077-1}{(1)} \Go{or-f-FR3-427}{S. 427} bedienen. Es ist dabei ohne Bedeutung, daß sich dieser Ansatz auf die durch \(\gamma\equiv 0 \pmod{23}\) erklärte Transformationsgruppe bezieht\Fn{Die voraufgehenden Rechnungen sind der Bequemlichkeit halber an die zu \(\beta\equiv 0 \pmod{23}\) gehörende Gruppe \(\mathfrak{T}\) angeschlossen. Für diese würde man die nachfolgenden Reihen einfach dadurch umzuschreiben haben, daß man \(q^{\frac{1}{23}}\) an Stelle von \(q\) einsetzt. Für die algebraische Theorie ist es ohne Bedeutung, wenn man \(q\) als Entwicklungsgröße beibehält.}. Der genannte Ansatz liefert für die reduzierte Form \((1,1,6)\) und das Paar entgegengesetzter Formen \((2,\pm 1,3)\) die beiden Modulformen:
\[\begin{aligned} y(\omega_1,\omega_2)&=\frac{2\pi}{\omega_2}(1+2q^{2}+2q^{8}+4q^{12}+4q^{16}+2q^{18}+\cdots), \\ y'(\omega_1,\omega_2)&=\frac{2\pi}{\omega_2}(1+2q^{4}+2q^{6}+2q^{8}+2q^{12}+2q^{16}+2q^{18}+\cdots), \end{aligned}\]
die bei Ausübung einer Substitution der Transformationsgruppe den Faktor \(\left(\frac{\alpha}{23}\right)\) annehmen. Statt \(y'\) benutzen wir als zweite Modulform:
\[z(\omega_1,\omega_2)=\tfrac{1}{2}(y-y')=\frac{2\pi}{\omega_2}(q^{2}-q^{4}-q^{6}+q^{12}+q^{16}-q^{26}-\cdots),\]
die sich in der Modulform \(\Delta\) so darstellt:
\[z(\omega_1,\omega_2)=\sqrt[24]{\Delta(23\omega_1,\omega_2)\cdot\Delta(\omega_1,\omega_2)}.\]

Nach einer \Go{or-f-FR3-430}{S. 430} genannten Regel zählt man aus dem Index \(24\) der Gruppe \(\mathfrak{T}\) ab, daß \(y\) und \(z\) im Polygon \(\mathbf{T}\) Nullpunkte in der Gesamtordnung \(2\) haben, die für die beiden Modulformen nicht zusammenfallen. Ein Nullpunkt erster Ordnung von \(z\) liegt nämlich in der Spitze \(i\infty\), wo \(y\) von \(0\) verschieden ist. Somit ist der Quotient:
\[\begin{aligned} \tau(\omega)=\frac{y(\omega_1,\omega_2)}{z(\omega_1,\omega_2)}=q^{-2}(1&+3q^{2}+4q^{4}+7q^{6}+13q^{8}+19q^{10} \\ &+33q^{12}+47q^{14}+\cdots), \end{aligned}\]
da er auf \(\mathbf{T}\) nicht einwertig sein kann, eine zweiwertige Funktion dieses Polygons. Aber auf einer hyperelliptischen Fläche ist eine zweiwertige Funktion bis auf lineare Transformation eindeutig bestimmt und bleibt unverändert bei der Transformation \(W\) dieser Fläche in sich. Man hat also in \(\tau(\omega)\) eine einwertige Funktion des Klassenpolygons mit dem Pole \NFolio{FR3}{473}in der Spitze \(i\infty\). Die Substitution \(W\) hat man entsprechend der Erklärung der Transformationsgruppe durch \(\gamma\equiv 0 \pmod{23}\) in der Gestalt:
\[\omega_1'=\frac{-\omega_2}{i\sqrt{23}},\quad \omega_2'=-i\sqrt{23}\omega_1\tag{\(W\)}\]
zu schreiben. Die Wirkung auf \(z\) hat jedenfalls die Gestalt:
\[z\left(\frac{-\omega_2}{i\sqrt{23}},\quad -i\sqrt{23}\omega_1\right)=\pm z(\omega_1,\omega_2).\]
Trägt man dem Fixpunkt von \(W\) entsprechend \(\omega\Sic{232}=i\), \(\omega_2=\sqrt{23}\) ein und berücksichtigt, daß \(z\) in diesem Fixpunkte nicht verschwindet, so folgt die Gültigkeit des oberen Zeichens. Also sind \(z\) und damit auch \(y\) gegenüber \(W\) invariant.

Um nun die zweite Funktion \(\sigma(\omega)\) der Transformationsgruppe zu konstruieren, benutzen wir den wiederholt, zuerst \Go{or-f-FR3-437}{S. 437}, angewandten Differentiationsprozeß, wobei zu beachten ist, daß der homogene Differentialausdruck \((\omega,d\omega)\) gegenüber \(W\) Zeichenwechsel erfährt. Die Ableitung \(\frac{d\tau}{d\omega}\) hat auf dem Polygon \(\mathbf{T}\) sechs Nullpunkte erster Ordnung an den Stellen \(e_1\), \(e_2\), \(e_3\), \(e_3'\), \(e_4\), \(e_4'\) und zwei Pole erster Ordnung in den beiden Spitzen \(i\infty\) und \(0\). Die Pole hebt man durch Zusatz des Faktors \(z\) fort. Man hat also in:
\[v(\omega_1,\omega_2)=-2i\pi z\frac{d\tau}{(\omega,d\omega)}\]
eine gegenüber \(W\) Zeichenwechsel erfahrende ganze Modulform \((-3)^{\text{ter}}\) Dimension, die auf \(\mathbf{T}\) in den sechs genannten Punkten \(e\) Nullpunkte erster Ordnung hat. Auf dem Klassenpolygon ist demnach \(v^{2}\) eine Form \((-6)^{\text{ter}}\) Dimension, die in den sechs Ecken \(e\) Nullpunkte erster Ordnung hat. Also wird sich \(v^{2}\) als sechsgliedriges Primformprodukt darstellen, wenn wir wie früher:
\[\varkappa y(\omega_1,\omega_2)+\lambda z(\omega_1,\omega_2)\]
als Primform benutzen. Man kann auch sagen, daß \(v^{2}\) eine homogene Funktion sechsten Grades in \(y\) und \(z\) ist, die man zunächst mit unbestimmten Koeffizienten ansetzt. Zu deren Bestimmung schaffen wir uns die Reihenentwicklung:
\[v=\left(\frac{2\pi}{\omega_2}\right)^{3}(1-q^{2}-5q^{4}-10q^{6}-21q^{8}-22q^{10}-50q^{12}-44q^{14}-\cdots).\]
Man gelangt durch das übliche Verfahren zu der Darstellung:
\[v^{2}=y^{6}-2\cdot 7y^{5}z+3\cdot 19y^{4}z^{2}-2\cdot 53y^{3}z^{3}+2\cdot 3^{2}\cdot 5y^{2}z^{4}-2^{4}yz^{5}-19z^{6}.\]
Um ein Funktionssystem der Transformationsgruppe zu gewinnen, haben wir demnach der Funktion \(\tau(\omega)\) noch die Quadratwurzel:
\[\sigma(\omega)=\sqrt{\tau^{6}-14\tau^{5}+57\tau^{4}-106\tau^{3}+90\tau^{2}-16\tau-19}\]
zu adjungieren, die im Klassenpolygon auf der imaginären Achse wie üblich positiv genommen werden soll. Auch die Darstellung von \(J\) in \(\sigma\) und \(\tau\) findet keine Schwierigkeit (vgl. Formel (47) in „E. F.“ II, 418).

\NFolio{FR3}{474}Zur Bestätigung dieses Ergebnisses haben wir zunächst zu prüfen, ob sich die Gleichung sechsten Grades:
\[\tau^{6}-14\tau^{5}+57\tau^{4}-106\tau^{3}+90\tau^{2}-16\tau-19=0\]
im rationalen Körper in zwei kubische Gleichungen spalten läßt, die dann \emph{Resolventen der Klassengleichungen für \(D=-23\) und \(-92\)} darstellen. Dies trifft zu; man findet bei richtiger Verteilung:
\[\begin{aligned} D&=-23,&\quad \tau^{3}-3\tau^{2}+2\tau+1&=0, \\ D&=-92,&\quad \tau^{3}-11\tau^{2}+22\tau-19&=0. \end{aligned}\]
Daß die zweite Gleichung zur Diskriminante \(D=-92\) gehört, folgt daraus, daß nur sie (aber nicht die erste Gleichung) eine dem Fixpunkt von \(W\) entsprechende reelle \emph{positive} Lösung hat. Die erste Resolvente wird durch die Substitution \(\tau=x+1\) in die besonders einfache Gleichung:
\[\EqKey{or-eq-1171-1}x^{3}-x+1=0\tag{1}\]
übergeführt, als deren Diskriminante man sofort \(-23\) feststellt. Die drei Wurzeln dieser Gleichung sind:
\[x_\nu=\frac{1}{i\sqrt{3}}\left(\varrho^{\nu}\sqrt[3]{\frac{3i\sqrt{3}+i\sqrt{23}}{2}}+\varrho^{-\nu}\sqrt[3]{\frac{3i\sqrt{3}-i\sqrt{23}}{2}}\right),\quad \nu=0,1,2\FnM{or11},\]\FnT{or11}{Unter \(\varrho\) ist wieder die komplexe dritte Einheitswurzel \(\frac{-1+i\sqrt{3}}{2}\) verstanden.}
von denen die erste reell ist und zur ambigen Formklasse gehört. Da nur diese eine Klasse ambig ist, so ist der Klassenkörper der Diskriminante \(D=-23\) mit dem \Sp{Galois}schen Körper \((\mathfrak{R},x_0,x_1)\) der Gleichung \Go{or-eq-1171-1}{(1)} gleich.

Der Klassenkörper für \(D=-92\) ist gleich demjenigen der Diskriminante \(D=-23\) (vgl. \Go{or-f-FR3-370}{S. 370}). Es muß also die zweite kubische Gleichung für \(\tau\) eine Tschirnhausresolvente der ersten oder auch der Gleichung \Go{or-eq-1171-1}{(1)} sein. Das bestätigt sich auch leicht. Setzt man:
\[\tau=3-3x+x^{2},\]
so findet man mit Benutzung von \Go{or-eq-1171-1}{(1)}:
\[\tau^{2}=15-25x+16x^{2}.\quad \tau^{3}=118-209x+154x^{2}.\]
Das so erklärte \(\tau\) befriedigt also die kubische Gleichung:
\[\begin{vmatrix} 3-\tau, & -3, & 1 \\ 15-\tau^{2}, & -25, & 16 \\ 118-\tau^{3}, & -209, & 154 \end{vmatrix}=0,\]
die nach Entwicklung und Fortnahme des gemeinsamen Faktors \(23\) aller Glieder zur obigen Resolvente der Klassengleichung für \(D=-92\) zurückführt.

\NFolio{FR3}{475}II. \Sp{Transformationsgrad} \(s=26\). Das in \Go{or-fig-FR3_475.34}{Fig. 34} dargestellte Klassenpolygon dieses Grades hat anschließend an die Spitze \(\omega=-13\) zwei Symmetriekreise \(s_2\) und \(s_3\) der Gruppe \(\overline{\mathfrak{C}}\) zu Seiten, die als Gleichungen und Spiegelungen:
\[\begin{aligned} (s_2),\quad \xi^{2}+\eta^{2}+25\xi+156&=0,\quad \omega'=\frac{25\overline{\omega}+312}{-2\overline{\omega}-25}, \\ (s_3),\quad 11(\xi^{2}+\eta^{2})+260\xi+1534&=0,\quad \omega'=\frac{130\overline{\omega}+1534}{-11\overline{\omega}-130} \end{aligned}\]
haben\Fn{Die Bezeichnungen \(s_2\) und \(s_3\) und ebenso die Ecken \(e_2\) und \(\varepsilon_2\), die gleich genannt werden, sind in der Figur nicht notiert.}. Nur der erste Kreis gehört auch der Gruppe \(\overline{\mathfrak{T}}\) an. Die Ecken \(e_1\), \(e_2\)\Fn{Unter \(e_2\) ist die Ecke verstanden, in der die Seiten \(s_2\) und \(s_3\) zusammenstoßen.}, \(e_3\), \(e_3'\), \(e_4\), \(e_4'\), die bei:
\[\omega=i\sqrt{26},\quad \frac{-182+i\sqrt{26}}{15},\quad \frac{\mp 52+i\sqrt{26}}{5},\quad \frac{\mp 26+i\sqrt{26}}{3}\]
gelegen sind und Fixpunkte elliptischer Substitutionen von \(\mathfrak{C}\) darstellen, ergeben für die sechs Klassen der Diskriminante \(D=-104\) die repräsentierenden Formen:
\[(1,0,26),\quad (15,364,2210),\quad (5,\pm 104,546),\quad (3,\pm 52,234),\]
von denen die letzten fünf bzw. mit den reduzierten Formen:
\[(2,0,13),\quad (5,\pm 4,6),\quad (3,\mp 2,9)\]
äquivalent sind. Die Ecken \(\varepsilon_1\), \(\varepsilon_2\)\Fn{Unter \(\varepsilon_2\) ist der rechte Endpunkt der Seite \(s_3\) verstanden.}, \(\varepsilon_3\), \(\varepsilon_4\), \(\varepsilon_5\) liegen bei:
\[\omega=-5+i,\quad \frac{-57+i}{5},\quad \frac{-39+i\sqrt{39}}{4},\quad \frac{-117+i\sqrt{39}}{11},\quad \frac{-39+i\sqrt{39}}{5}.\] \NFolio{FR3}{476}Die beiden ersten sind die Fixpunkte der schon in \(\mathfrak{T}\) auftretenden Substitutionen:
\[\omega'=\frac{5\omega+26}{-\omega-5},\quad \omega'=\frac{57\omega+650}{-5\omega-57}.\]
Die drei letzten Ecken bilden einen Zyklus. Der die Punkte \(\varepsilon_4\), \(e_3\), \(\varepsilon_3\), \(e_4\), \(\varepsilon_5\) tragende Kreis hat die Gleichung:
\[\xi^{2}+\eta^{2}+18\xi+78=0.\]
An diesen Kreis schließen sich als Seiten von \(\overline{\mathbf{C}}\) die beiden Kreise der Gleichungen:
\[\xi^{2}+\eta^{2}+13\xi+39=0,\quad 3(\xi^{2}+\eta^{2})+65\xi+351=0\]
an, von denen der zweite in den ersten durch die hyperbolische Substitution:
\[\omega'=\frac{7\omega+78}{-\omega-11}\]
der Gruppe \(\mathfrak{T}\) übergeht. Der punktierte Kreis, der die Ecken \(\varepsilon_3\) und \(\varepsilon_6\), letztere gelegen bei \(\omega=-13+i\sqrt{13}\), verbindet, liefert die Erweiterung der Klassengruppe; denn er ist ein Symmetriekreis von \(\overline{\mathbf{C}}\). Die Gleichung dieses Kreises und die zugehörige Spiegelung sind:
\[\xi^{2}+\eta^{2}+26\xi+156=0,\quad \omega'=\frac{13\overline{\omega}+156}{-\overline{\omega}-13}.\]
Der Punkt \(\varepsilon_6\) ist Fixpunkt einer in der erweiterten Gruppe enthaltenen Substitution \(V\) der Periode \(2\), die wir zum Zwecke der weiteren Untersuchung hier gleich in der homogenen Gestalt angeben:
\[\omega_1'=i\sqrt{13}(\omega_1+14\omega_2),\quad \omega_2'=\frac{\omega_1}{i\sqrt{13}}-i\sqrt{13}\omega_2.\tag{\(V\)}\]
Es handelt sich um die auf \((\omega+13)\) transformierte Substitution \(W\) des Grades \(13\). Die Substitution \(W\) des vorliegenden Grades \(s=26\) mit dem Fixpunkt \(e_1\) schreiben wir wie üblich so:
\[\omega_1'=i\sqrt{26}\omega_2,\quad \omega_2'=\frac{\omega_1}{i\sqrt{26}}.\tag{\(W\)}\]

\Figs{\OneFig{FR3_475.34}{34}}
Bei der algebraischen Theorie des Grades \(26\) bedient man sich der Modulformen \(\Delta_s(\omega_1,\omega_2)\), die gegenüber der homogenen Substitution \(W\) das folgende Verhalten zeigen:
\[\left\{\begin{aligned} \Delta_1'&=26^{-6}\Delta_{26},&\quad \Delta_2'&=2^{6}\cdot 13^{-6}\Delta_{13}, \\ \Delta_{13}'&=2^{-6}\cdot 13^{6}\Delta_2,&\quad \Delta_{26}'&=26^{6}\Delta_1. \end{aligned}\right.\tag{\(W\)}\]
Aus ihnen bilde man die beiden Modulformen:
\[\begin{aligned} y(\omega_1,\omega_2)&=\sqrt[12]{\Delta_2\Delta_{13}}=\left(\frac{2\pi}{\omega_2}\right)^{2}q^{\frac{5}{52}}(1-2q^{\frac{4}{26}}-q^{\frac{8}{26}}+\cdots), \\ z(\omega_1,\omega_2)&=\sqrt[12]{\Delta_1\Delta_{26}}=\left(\frac{2\pi}{\omega_2}\right)^{2}q^{\frac{9}{52}}(1-2q^{\frac{2}{26}}-q^{\frac{4}{26}}+2q^{\frac{6}{26}}+q^{\frac{8}{26}}+\cdots). \end{aligned}\] \NFolio{FR3}{477}Der Quotient von \(y^{12}\) und \(z^{12}\) ist zufolge des Verhaltens gegenüber \(W\) eine Funktion des Klassenpolygons. Aus den Reihen folgt, daß diese Funktion in der Spitze \(i\infty\) einen Pol zwölfter Ordnung hat. Da \(\mathbf{C}\) außer dieser parabolischen Spitze nur noch den einen Spitzenzyklus \(\pm 13\) hat, so liegt in ihm ein Nullpunkt zwölfter Ordnung. Wegen des Geschlechts \(0\) von \(\mathbf{C}\) findet man in:
\[\tau(\omega)=\sqrt[12]{\frac{\Delta_2\Delta_{13}}{\Delta_1\Delta_{26}}}=q^{-\frac{2}{26}}(1+2q^{\frac{2}{26}}+3q^{\frac{4}{26}}+\cdots)\]
eine einwertige Funktion des Klassenpolygons mit dem Pole in der Spitze \(i\infty\) und dem Nullpunkte im Zyklus \(\pm 13\). Die beiden Modulformen \(y\) und \(z\) nehmen hiernach gegenüber einer Substitution von \(\mathfrak{T}\) die gleiche multiplikative zwölfte Einheitswurzel an; gegenüber \(W\) sind sie, wie man leicht feststellt, invariant. Man hat demnach in:
\[\varkappa y(\omega_1,\omega_2)+\lambda z(\omega_1,\omega_2)\]
eine Schar von Primformen des Klassenpolygons mit einem beweglichen Nullpunkte. Nach einer Regel von \Go{or-f-FR3-430}{S. 430} (oben) hat die Primform in \(\mathbf{C}\) Nullpunkte der Gesamtordnung \(\frac{7}{2}\). Nach Abzug des beweglichen Nullpunktes bleibt die Ordnung \(\frac{5}{2}\); und da zufolge der Reihen bei \(i\infty\) ein Nullpunkt der Ordnung \(\frac{5}{4}\) liegt, so bleibt ein Nullpunkt der gleichen Ordnung im Zyklus \(\pm 13\).

Bei Ausübung der homogenen Substitution \(V\) zeigen die \(\Delta_s\) folgendes Verhalten:
\[\Delta_1'=13^{-6}\Delta_{13},\quad \Delta_2'=13^{-6}\Delta_{26},\quad \Delta_{13}'=13^{6}\Delta_1,\quad \Delta_{26}'=13^{6}\Delta_2.\tag{\(V\)}\]
Es folgt, daß \(\tau^{12}\) gegenüber \(V\) in seinen reziproken Wert übergeht. Also wird \(\tau\) selbst durch \(V\) bis auf eine multiplikative zwölfte Einheitswurzel in \(\tau^{-1}\) transformiert. Da indessen \(\tau(\omega)\) im Fixpunkt \(\varepsilon_6\) von \(V\) reell, und zwar negativ ist, so findet man:
\[\tau\left(\frac{13\omega+182}{-\omega-13}\right)=\frac{1}{\tau(\omega)},\quad \tau(-13+i\sqrt{13})=-1.\]

Für \(\tau_{13}(\omega)\) beweist man leicht die Darstellung:
\[\tau_{13}(\omega)=\sqrt[12]{\frac{\Delta_{13}}{\Delta_1}}.\]
Durch \(W\) gehe \(\tau_{13}(\omega)\) in \(\tau_{13}'(\omega)\) über. Man stelle die Wirkung der homogenen Substitution \(V\) auf diese Funktion fest, die sich in den \(\Delta\)-Quotienten so schreiben läßt:
\[\sqrt[12]{\frac{\Delta_{13}'}{\Delta_1'}}=13\sqrt[12]{\frac{\Delta_1}{\Delta_{13}}},\quad 13\sqrt[12]{\frac{\Delta_2'}{\Delta_{26}'}}=\sqrt[12]{\frac{\Delta_{26}}{\Delta_2}}.\tag{\(V\)}\]
Hieraus folgt für die gegenüber \(W\) invariante Funktion:
\[\tau_{13}(\omega)+\tau_{13}'(\omega)=\sqrt[12]{\frac{\Delta_{13}}{\Delta_1}}+13\sqrt[12]{\frac{\Delta_2}{\Delta_{26}}}\] \NFolio{FR3}{478}folgendes Verhalten gegenüber \(V\):
\[\tau_{13}(V(\omega))+\tau_{13}'(V(\omega))=\sqrt[12]{\frac{\Delta_{26}}{\Delta_2}}+13\sqrt[12]{\frac{\Delta_1}{\Delta_{13}}},\]
woraus man sofort die Gleichung:
\[\tau_{13}(V(\omega))+\tau_{13}'(V(\omega))=\frac{1}{\tau(\omega)}(\tau_{13}(\omega)+\tau_{13}'(\omega))\]
abliest. Die Summe \((\tau_{13}(\omega)+\tau_{13}'(\omega))\) hat im Polygon \(\mathbf{C}\) Pole nur bei \(i\infty\) und im Zyklus \(\pm 13\). An ersterer Stelle liegt ein Pol zweiter Ordnung vor; und da die rechte Seite der letzten Gleichung ebenda einen Pol erster Ordnung hat, so liegt für \((\tau_{13}(\omega)+\tau_{13}'(\omega))\) im Zyklus \(\pm 13\) ein Pol erster Ordnung. Demnach ist diese Summe in \(\mathbf{C}\) dreiwertig, und \(\tau(\tau_{13}+\tau_{13}')\) ist eine ganze Funktion dritten Grades von \(\tau\), für die wegen des Verhaltens gegenüber \(V\) der Ansatz gilt:
\[\tau(\omega)(\tau_{13}(\omega)+\tau_{13}'(\omega))=a\tau^{3}+b\tau^{2}+b\tau+a.\]
Zur Bestimmung von \(a\) und \(b\) genügen zwei Reihenglieder; man findet \(a=1\), \(b=-4\). Wir notieren also die Gleichungen:
\[\tau_{13}+\tau_{13}'=\tau^{2}-4\tau-4+\frac{1}{\tau},\quad \tau_{13}\cdot\tau_{13}'=13\tau.\]

Bei der Berechnung von \(\tau_{13}\) findet man zunächst neben \(\tau(\omega)\) als zweite Funktion \(\sigma(\omega)\) des Transformationspolygons:
\[\sigma(\omega)=\sqrt{\tau^{6}-8\tau^{5}+8\tau^{4}-18\tau^{3}+8\tau^{2}-8\tau+1}\]
mit der üblichen Festsetzung über das Vorzeichen. In \(\sigma\) und \(\tau\) stellt sich dann \(\tau_{13}\) so dar:
\[\tau_{13}=\frac{\tau^{3}-4\tau^{2}-4\tau+1+\sigma}{2\tau},\]
und man erhält durch Eintragung dieses Ausdrucks von \(\tau_{13}\) in die Gleichung \Go{or-eq-1045-33}{(33)} \Go{or-f-FR3-413}{S. 413} auch die Darstellung von \(J\) in \(\sigma\) und \(\tau\).

Als \emph{Resolvente der Klassengleichung für \(D=-104\)} entnimmt man aus dieser Rechnung die Gleichung sechsten Grades:
\[\tau^{6}-8\tau^{5}+8\tau^{4}-18\tau^{3}+8\tau^{2}-8\tau+1=0.\tag{2}\]
Da sich die sechs Formklassen auf zwei Geschlechter verteilen, so muß diese Gleichung zufolge \Go{or-f-FR3-385}{S. 385} nach Adjunktion von \(\sqrt{13}\) in zwei kubische Gleichungen zerfallen. Für diese kubischen Gleichungen findet man:
\[\tau^{3}-(4\pm\sqrt{13})\tau^{2}+\frac{5\pm\sqrt{13}}{2}\tau-\frac{11\pm 3\sqrt{13}}{2}=0.\]
Für die nach \GoV{I}{or-eq-1134-7}{(7)} in \GoV{I}{or-f-FR1-397}{I, 397} zu berechnende zyklische Resolvente ergibt sich:
\[Z^{3}-\frac{43+13\sqrt{13}}{2}Z-8i\sqrt{2}\frac{11+3\sqrt{13}}{2}=0.\]
Hier stellt sich als zweite Irrationalität, wie es sein muß, \(i\sqrt{2}\) ein. Die endgültigen Ausdrücke der sechs Wurzeln sind etwas umständlich.

\NFolio{FR3}{479}III. \Sp{Transformationsgrad} \(s=29\). \Go{or-fig-FR3_479.35}{Fig. 35} gibt das Polygon \(\overline{\mathbf{C}}\) für diesen Grad. Die Symmetriekreise dieser Gruppe haben die Gleichungen und Spiegelungen:
\[\begin{aligned} (s_2),\quad \xi^{2}+\eta^{2}+29\xi+7\cdot 29&=0,\quad \omega'=\frac{29\overline{\omega}+14\cdot 29}{-2\overline{\omega}-29}, \\ (s_3),\quad 5(\xi^{2}+\eta^{2})+4\cdot 29\xi+23\cdot 29&=0,\quad \omega'=\frac{2\cdot 29\overline{\omega}+23\cdot 29}{-5\overline{\omega}-2\cdot 29}, \\ (s_4),\quad 4(\xi^{2}+\eta^{2})+2\cdot 29\xi+7\cdot 29&=0,\quad \omega'=\frac{29\overline{\omega}+7\cdot 29}{-4\overline{\omega}-29}. \end{aligned}\]
Die Ecken \(e_1\), \(e_2\), \(e_3\), \(e_3'\), \(e_4\), \(e_4'\)\Fn{\(e_3'\) und \(e_4'\) sind wie üblich die zu \(e_3\) und \(e_4\) bezüglich der imaginären \(\omega\)-Achse symmetrischen Punkte am Rande der anderen Hälfte des Klassenpolygons \(\mathbf{C}\).} liegen bei:
\[\omega=i\sqrt{29},\quad \frac{-29+i\sqrt{29}}{2},\quad \frac{\mp 29+i\sqrt{29}}{3},\quad \frac{\mp 29+i\sqrt{29}}{5};\]
sie liefern für die sechs Formklassen der Diskriminante \(D=-116\) die repräsentierenden Formen:
\[(1,0,29),\quad (2,2\cdot 29,15\cdot 29),\quad (3,\pm 2\cdot 29,10\cdot 29),\quad (5,\pm 2\cdot 29,6\cdot 29),\]
von denen die letzten fünf mit den reduzierten Formen:
\[(2,2,15),\quad (3,\mp 2,10),\quad (5,\mp 2,6)\]
äquivalent sind. Die Ecke \(\varepsilon\) liegt bei \(\omega=-12+i\) und ist der Fixpunkt der schon in der Transformationsgruppe auftretenden Substitution:
\[\omega'=\frac{12\omega+145}{-\omega-12}.\] \NFolio{FR3}{480}Endlich haben die beiden Kreise durch \(e_3\) und \(e_4\), die orthogonal zu \(s_3\), \(s_4\) und \(s_1\) verlaufen, die Gleichungen:
\[\xi^{2}+\eta^{2}+19\xi+3\cdot 29=0,\quad \xi^{2}+\eta^{2}+11\xi+29=0.\]
Sie zerfallen in je zwei Segmente, die durch die Substitutionen:
\[\omega'=\frac{29\omega+10\cdot 29}{-3\omega-29},\quad \omega'=\frac{29\omega+6\cdot 29}{-5\omega-29}\]
aufeinander bezogen sind.

\Figs{\OneFig{FR3_479.35}{35}}
Um die \Go{or-f-FR3-427}{S. 427} ff. erklärten Modulformen unmittelbar benutzen zu können, bedienen wir uns bei der algebraischen Behandlung des Grades \(29\) der durch \(\gamma\equiv 0 \pmod{29}\) erklärten Transformationsgruppe. Der Ansatz \Go{or-eq-1079-4}{(4)} \Go{or-f-FR3-428}{S. 428} ergibt für die Hauptklasse und die beiden entgegengesetzten\Sic{233} Formklassen mit \(D=-116\) die drei Modulformen:
\[\begin{aligned} y(\omega_1,\omega_2)&=\frac{2\pi}{\omega_2}q^{\frac{1}{2}}(1+q^{4}+q^{12}-q^{14}-2q^{16}-2q^{32}\Sic{234}+\cdots), \\ z_1(\omega_1,\omega_2)&=\frac{2\pi}{\omega_2}q^{\frac{5}{2}}(1-q^{2}-q^{4}+q^{10}+q^{14}-q^{24}-\cdots), \\ z_2(\omega_1,\omega_2)&=\frac{2\pi}{\omega_2}q^{\frac{3}{2}}(1-q^{4}-q^{6}+q^{12}-q^{14}+q^{18}-q^{20}-\cdots). \end{aligned}\]
Zur Stufe \(29\) gehören die Produkte \(y\sqrt[4]{\Delta^{3}}\), \(z_1\sqrt[4]{\Delta^{3}}\), \(z_2\sqrt[4]{\Delta}\); und zwar nehmen sie gegenüber einer Substitution mit \(\gamma\equiv 0 \pmod{29}\) den Faktor \(\left(\frac{\alpha}{29}\right)\) an. Die Form \(z_1\) stellt sich in der Modulform \(\Delta\) so dar:
\[z_1=\sqrt[24]{\Delta(29\omega_1,\omega_2)\Delta(\omega_1,\omega_2)}.\]

Das Transformationspolygon \(\mathbf{T}\) hat wegen des Primzahlgrades nur die beiden parabolischen Spitzen \(i\infty\) und \(0\). Jede der drei Formen \(y\), \(z_1\), \(z_2\) hat in \(\mathbf{T}\) Nullpunkte der Gesamtordnung \(\frac{5}{2}\). Da \(z_1\) zufolge der Reihe bei \(i\infty\) einen Nullpunkt der Ordnung \(\frac{5}{4}\) hat und nur in den Spitzen verschwinden kann, so liegt auch bei \(\omega=0\) ein Nullpunkt der Ordnung \(\frac{5}{4}\), woraus die Invarianz von \(z_1\) gegenüber der homogen geschriebenen Substitution \(W\) hervorgeht. Die Form \(y\) hat in der Spitze \(\omega=i\infty\) zufolge der Reihe einen Nullpunkt der Ordnung \(\frac{1}{4}\) und muß, da die Ordnung \(\frac{9}{4}\) restiert, in der anderen Spitze mindestens einen Nullpunkt der Ordnung \(\frac{1}{4}\) haben. Man erkennt hieraus sofort in:
\[\tau(\omega)=\frac{y}{z_1}=q^{-2}(1+q^{2}+3q^{4}+4q^{6}+\cdots)\]
eine zweiwertige Funktion von \(\mathbf{T}\), also eine einwertige Funktion des Klassenpolygons \(\mathbf{C}\) mit dem Pole in der Spitze \(i\infty\). Danach ist auch \(y\) gegenüber \(W\) invariant; und man gewinnt in:
\[\varkappa y(\omega_1,\omega_2)+\lambda z_1(\omega_1,\omega_2)\]
eine Schar von Primformen für \(\mathbf{C}\), die außer dem beweglichen Nullpunkte erster Ordnung einen festen Nullpunkt der Ordnung \(\frac{1}{4}\) bei \(i\infty\) haben.

\NFolio{FR3}{481}Die oben genannte schon in \(\mathfrak{T}\) auftretende Substitution des Fixpunktes \(\varepsilon\) rechne man auf die durch \(\gamma\equiv 0 \pmod{29}\) erklärte Gruppe um und schreibe sie homogen:
\[\omega_1'=-12\omega_1-5\omega_2,\quad \omega_2'=29\omega_1+12\omega_2.\]
Schreibt man das Produkt \(z_2\sqrt[4]{\Delta}\) kurz \(z_3\), so folgt, da \(\left(\frac{-12}{29}\right)=-1\) ist:
\[z_3(-12\omega_1-5\omega_2,29\omega_1+12\omega_2)=-z_3(\omega_1,\omega_2).\]
Hier trage man, dem Punkte \(\varepsilon\) entsprechend, \(\omega_1=-12+i\), \(\omega_2=29\) ein und findet:
\[z_3(-1-12i,29i)=-z_3(-12+i,29),\]
mithin, da \(z_3\) von der Dimension \(-4\) ist:
\[z_3(-12+i,29)=-z_3(-12+i,29).\]
Hieraus geht hervor, daß \(z_3\), also \(z_2\) im Punkte \(\varepsilon\), mithin auch im symmetrischen Punkte \(\varepsilon'\) verschwindet. Da nun bereits bei \(i\infty\) ein Nullpunkt der Ordnung \(\frac{3}{4}\) von \(z_2\) vorliegt, so ist für die beiden Stellen \(\varepsilon\), \(\varepsilon'\) nur noch je die Ordnung \(\frac{1}{2}\) zur Verfügung Der restierende Nullpunkt der Ordnung \(\frac{3}{4}\) liegt demnach bei \(\omega=0\), woraus die Invarianz auch von \(z_2\) gegenüber \(W\) folgt. Am Klassenpolygon bilden \(\varepsilon\) und \(\varepsilon'\) einen Zyklus, in dem \(z_2\) einen Nullpunkt der Ordnung \(\frac{1}{2}\), also \(z_2^{2}\) einen solchen der Ordnung \(1\) hat. Man erkennt im Quotienten von \(z_2^{2}\) und \(z_1\) diejenige unter den oben konstruierten Primformen, die in jenem Zyklus ihren Nullpunkt hat. Zwei Reihenglieder genügen zur Gewinnung der Gleichung:
\[z_2^{2}=z_1(y+z_1).\]

Zur Herstellung der Verzweigungsform der hyperelliptischen Fläche dient der oben wiederholt angewandte Differentiationsprozeß. Die Ableitung von \(\tau\) nach \(\omega\) ist zunächst zur Forthebung des Poles\Sic{235} im Zyklus \(\varepsilon\), \(\varepsilon'\) durch \(z_2\) zu teilen und sodann mit \(z_1^{2}\) zu multiplizieren, damit bei \(\omega=i\infty\) der erforderliche Nullpunkt vorliegt. Man gelangt zu der gegenüber \(W\) Zeichenwechsel erfahrenden Modulform:
\[v(\omega_1,\omega_2)=-2\pi i\frac{z_1^{2}}{z_2}\frac{d\tau}{(\omega,d\omega)},\]
deren Reihenentwicklung die folgende ist:
\[v=\left(\frac{2\pi}{\omega_2}\right)^{3}q^{\frac{3}{2}}(1-2q^{2}-3q^{4}-q^{6}-6q^{8}+2q^{10}-13q^{12}+21q^{14}+2q^{16}+\cdots).\]
Das Quadrat von \(v\) ist ein sechsgliedriges Primformprodukt oder eine homogene Funktion sechsten Grades von \(y\) und \(z=z_1\). Die Reihen liefern den Ausdruck dieser Funktion:
\[v^{2}=y^{6}-4y^{5}z-12y^{4}z^{2}+2y^{3}z^{3}+8y^{2}z^{4}+8yz^{5}-7z^{6},\]
und als zweite Funktion \(\sigma(\omega)\) des Transformationspolygons finden wir:
\[\sigma(\omega)=\sqrt{\tau^{6}-4\tau^{5}-12\tau^{4}+2\tau^{3}+8\tau^{2}+8\tau-7}.\]

\NFolio{FR3}{482}Diese Rechnungen haben uns zu folgender \emph{Resolvente der Klassengleichung für die Diskriminante \(D=-116\)} geführt:
\[\tau^{6}-4\tau^{5}-12\tau^{4}+2\tau^{3}+8\tau^{2}+8\tau-7=0.\tag{3}\]
Da die sechs Formklassen in zwei Geschlechter zerfallen, so muß diese Gleichung sechsten Grades nach Adjunktion von \(\sqrt{29}\) reduzibel werden und in zwei kubische Gleichungen zerfallen. Diese Gleichungen sind:
\[\tau^{3}-(2\pm\sqrt{29})\tau^{2}+\frac{13\pm\sqrt{29}}{2}\tau-\frac{1\pm\sqrt{29}}{2}=0.\]
Die Gleichungen müssen im imaginären quadratischen Körper \((\mathfrak{R},i\sqrt{29})\), also nach der weiteren Adjunktion von \(i\) zyklisch sein. Somit muß ihre Diskriminante eine negative Quadratzahl sein. Das bestätigt sich; denn diese Diskriminante findet sich zu \(-16\). Löst man die Gleichungen nach der Kardanischen Formel, so ergibt sich, daß der Klassenkörper der Diskriminante \(D=-116\) durch Adjunktion von:
\[i\sqrt{3}\sqrt[3]{65+6\sqrt{3}+14\sqrt{29}}\]
zum eben genannten quadratischen Körper gewonnen wird.

IV. \Sp{Transformationsgrad} \(s=31\). Das Polygon \(\overline{\mathbf{C}}\) ist in \Go{or-fig-FR3_483.36}{Fig. 36} dargestellt. Für die drei Seiten \(s_2\), \(s_3\), \(s_4\) gilt:
\[\begin{aligned} (s_2),\quad 2(\xi^{2}+\eta^{2})+2\cdot 31\xi+15\cdot 31&=0,\quad \omega'=\frac{31\overline{\omega}+15\cdot 31}{-2\overline{\omega}-31}, \\ (s_3),\quad 3(\xi^{2}+\eta^{2})+2\cdot 31\xi+10\cdot 31&=0,\quad \omega'=\frac{31\overline{\omega}+10\cdot 31}{-3\overline{\omega}-31}, \\ (s_4),\quad 5(\xi^{2}+\eta^{2})+2\cdot 31\xi+6\cdot 31&=0,\quad \omega'=\frac{31\overline{\omega}+6\cdot 31}{-5\overline{\omega}-31}. \end{aligned}\]
Die Ecken \(e_1\), \(e_2\), \(e_3\), \(e_3'\), \(e_4\), \(e_4'\) liegen bei:
\[\omega=i\sqrt{31},\quad \frac{-31+i\sqrt{31}}{2},\quad \frac{\mp 2\cdot 31+i\sqrt{31}}{5},\quad \frac{\mp 31+i\sqrt{31}}{4}.\]
Unter ihnen sind \(e_2\), \(e_3\), \(e_4\) die Fixpunkte der Substitutionen:
\[\omega'=\frac{31\omega+16\cdot 31}{-2\omega-31},\quad \omega'=\frac{2\cdot 31\omega+25\cdot 31}{-5\omega-2\cdot 31},\quad \omega'=\frac{31\omega+8\cdot 31}{-4\omega-31}.\]
Die Punkte \(e_2\), \(e_4\), \(e_4'\) liefern für die drei Klassen der Diskriminante \(-31\) die repräsentierenden Formen \((1,31,8\cdot 31)\), \((2,\pm 31,4\cdot 31)\), die bzw. mit den reduzierten Formen \((1,1,8)\), \((2,\mp 1,4)\) äquivalent sind. Entsprechend liefern die Punkte \(e_1\), \(e_3\), \(e_3'\) für \(D=-124\) die Formen \((1,0,31)\), \((5,\pm 4\cdot 31,25\cdot 31)\), von denen die beiden letzten mit den reduzierten Formen \((5,\pm 4,7)\) äquivalent sind. Die beiden durch \(e_3\) und \(e_4\) laufenden Seiten, die orthogonal zu \(s_2\), \(s_3\), \(s_4\) sind, haben die Gleichungen:
\[\xi^{2}+\eta^{2}+25\xi+5\cdot 31=0,\quad \xi^{2}+\eta^{2}+16\xi+2\cdot 31=0.\] \NFolio{FR3}{483}Endlich liegt der Punkt \(\varepsilon\) bei \(\omega=\frac{-11+i\sqrt{3}}{2}\) und ist Fixpunkt der schon in der Transformationsgruppe auftretenden Substitution:
\[\omega'=\frac{6\omega+31}{-\omega-5}.\]

Für die algebraische Behandlung lege man wieder die durch \(\gamma\equiv 0 \pmod{31}\) erklärte Transformationsgruppe zugrunde. Dann liefert die ambige Klasse und das Paar entgegengesetzter Klassen mit \(D=-31\) auf Grund des Ansatzes \Go{or-eq-1077-1}{(1)} \Go{or-f-FR3-427}{S. 427} die beiden Modulformen:
\[\begin{aligned} y(\omega_1,\omega_2)&=\frac{2\pi}{\omega_2}(1+2q^{2}+2q^{8}+4q^{16}+2q^{18}+\cdots), \\ y_1(\omega_1,\omega_2)&=\frac{2\pi}{\omega_2}(1+2q^{4}+2q^{8}+2q^{10}+2q^{14}+2q^{16}+\cdots), \end{aligned}\]
die übereinstimmend bei einer Substitution der Transformationsgruppe den Faktor \(\left(\frac{\alpha}{31}\right)\) annehmen. In der letzten Reihe fällt das Glied mit \(q^{18}\) aus. Statt \(y_1\) benutzen wir die Modulform:
\[z(\omega_1,\omega_2)=\tfrac{1}{2}(y-y_1)=\frac{2\pi}{\omega_2}(q^{2}-q^{4}-q^{10}-q^{14}+q^{16}+q^{18}+\cdots).\]
Nun haben \(y\) und \(z\) im Polygon \(\mathbf{T}\) Nullpunkte der Gesamtordnung \(\frac{8}{3}\). Da Nullpunkte mit Ordnungen des Nenners \(3\) hier nur in den beiden symmetrischen Ecken \(\varepsilon\), \(\varepsilon'\) auftreten können, so zählt man leicht ab, daß hier für \(y\) wie für \(z\) je Nullpunkte der Ordnung \(\frac{1}{3}\) vorliegen müssen. Dann bleiben für jede der Formen \(y\), \(z\) nur noch zwei Nullpunkte in \(\mathbf{T}\), so daß der Quotient:
\[\tau(\omega)=\frac{y}{z}=q^{-2}(1+3q^{2}+3q^{4}+\cdots)\] \NFolio{FR3}{484}beider Formen eine zweiwertige Funktion von \(\mathbf{T}\), mithin eine einwertige Funktion des Klassenpolygons liefert. Der Pol liegt in der Spitze \(i\infty\), mithin der zweite Pol in \(\mathbf{T}\) bei \(\omega=0\). Hiernach hat \(z\) zwei einfache Nullpunkte in den beiden Spitzen \(i\infty\) und \(0\) von \(\mathbf{T}\), woraus leicht auf die Invarianz von \(z\) gegenüber der homogen geschriebenen Substitution \(W\) geschlossen wird. Dann aber folgt sofort auch die Invarianz von \(y\), so daß wir:
\[\varkappa y(\omega_1,\omega_2)+\lambda z(\omega_1,\omega_2)\]
als Schar von Primformen des Klassenpolygons gewinnen.

\Figs{\OneFig{FR3_483.36}{36}}
Zur Herstellung der Verzweigungsform der hyperelliptischen Fläche dient wieder der Differentiationsprozeß. Wir haben in:
\[v(\omega_1,\omega_2)=-2i\pi z\frac{d\tau}{(\omega,d\omega)}\]
eine gegenüber \(W\) Zeichenwechsel erfahrende Modulform mit der Reihenentwicklung:
\[v=\left(\frac{2\pi}{\omega_2}\right)^{3}(1-q^{2}-5q^{4}-10q^{6}-21q^{8}-22q^{10}-50q^{12}-44q^{14}-85q^{16}-\cdots).\]
Das Quadrat dieser Form ist eine ganze Funktion sechsten Grades von \(y\) und \(z\), für welche die Reihen die Gestalt liefern:
\[v^{2}=y^{6}-14y^{5}z+61y^{4}z^{2}-106y^{3}z^{3}+66y^{2}z^{4}-8yz^{5}-3z^{6}.\]
Damit gewinnen wir neben \(\tau(\omega)\) als zweite Funktion \(\sigma(\omega)\) des Transformationspolygons:
\[\sigma(\omega)=\sqrt{\tau^{6}-14\tau^{5}+61\tau^{4}-106\tau^{3}+66\tau^{2}-8\tau-3}.\]

Die Gleichung sechsten Grades:
\[\tau^{6}-14\tau^{5}+61\tau^{4}-106\tau^{3}+66\tau^{2}-8\tau-3=0\]
muß nun im rationalen Körper reduzibel sein, und zwar in zwei kubische Gleichungen entsprechend den drei Klassen der Diskriminante \(-31\) und den drei Klassen mit \(D=-124\) zerfallen. In der Tat findet man folgende \emph{Resolventen der Klassengleichungen der Diskriminanten \(-31\) und \(-124\)}:
\[\begin{aligned} D&=-31,&\quad \tau^{3}-5\tau^{2}+6\tau+1&=0, \\ D&=-124,&\quad \tau^{3}-9\tau^{2}+10\tau-3&=0. \end{aligned}\]
Die Verteilung beider Gleichungen auf die genannten Diskriminanten ist richtig; denn die ambigen Klassen müssen für \(-31\) eine reelle negative und für \(-124\) eine reelle positive Lösung \(\tau\) liefern. Beide Klassenkörper sind gleich, so daß wieder jede der kubischen Gleichungen eine Tschirnhausresolvente der anderen sein muß. Dies ist auch sofort evident; denn setzt man in unseren Gleichungen:
\[\tau=\frac{-1}{x+2}\text{ bzw. }\tau=x+3\]
ein, so gelangt man zu einer und derselben einfachsten \emph{Resolvente der Klassengleichungen für \(D=-31\) und \(D=-124\)}:
\[x^{3}-17x-27=0.\tag{4}\] \NFolio{FR3}{485}Die Kardanische Formel liefert als Lösungen:
\[x=\varrho^{\nu}\sqrt[3]{\frac{81\sqrt{3}+\sqrt{31}}{6\sqrt{3}}}+\varrho^{-\nu}\sqrt[3]{\frac{81\sqrt{3}-\sqrt{31}}{6\sqrt{3}}},\quad \nu=0,1,2,\]
unter \(\varrho\) wie üblich die Einheitswurzel \(\frac{-1+i\sqrt{3}}{2}\) verstanden.

V. \Sp{Transformationsgrad} \(s=35\). Am Polygon \(\overline{\mathbf{C}}\) (vgl. \Go{or-fig-FR3_485.37}{Fig. 37}) sind die Symmetriekreise \(s_2\), \(s_3\)\Fn{\(s_3\) ist die Seite, die die Ecke \(e_2\) mit der Spitze \(-14\) verbindet.}, \(s_4\) zu geben durch:
\[\begin{aligned} (s_2),\quad 2(\xi^{2}+\eta^{2})+2\cdot 35\xi+17\cdot 35&=0,\quad \omega'=\frac{35\omega+17\cdot 35}{-2\overline{\omega}-35}\Sic{236}, \\ (s_3),\quad \xi^{2}+\eta^{2}+29\xi+6\cdot 35&=0,\quad \omega'=\frac{29\overline{\omega}+12\cdot 35}{-2\overline{\omega}-29}, \\ (s_4),\quad \xi^{2}+\eta^{2}+12\xi+35&=0,\quad \omega'=\frac{6\overline{\omega}+35}{-\overline{\omega}-6}. \end{aligned}\]
Die beiden letzten Spiegelungen gehören bereits der erweiterten Transformationsgruppe an. Die Ecken \(e_0\), \(e_1\), \(e_2\), \(e_3\), \(e_3'\), \(e_4\), \(e_4'\), \(e_5\) liegen bei:
\[\begin{gathered} \omega=i\sqrt{35},\quad \frac{-35+i\sqrt{35}}{2},\quad \frac{-5\cdot 35+i\sqrt{35}}{12},\quad \frac{\mp 35+i\sqrt{35}}{3}, \\ \frac{\mp 35+i\sqrt{35}}{4},\quad \frac{-35+i\sqrt{35}}{6}. \end{gathered}\]
Die Ecken \(e_1\) und \(e_5\) liefern für die beiden ambigen Klassen der Diskriminante \(D=-35\) die Formen \((1,35,9\cdot 35)\), \((3,35,3\cdot 35)\), die mit den reduzierten \((1,1,9)\), \((3,1,3)\) äquivalent sind. Die Ecken \(e_0\), \(e_2\), \(e_3\), \(e_3'\), \(e_4\), \(e_4'\) ergeben in dieser Reihenfolge die Formen:
\[(1,0,35),\quad (12,10\cdot 35,73\cdot 35),\quad (3,\pm 2\cdot 35,12\cdot 35),\quad (4,\pm 2\cdot 35,9\cdot 35)\] \NFolio{FR3}{486}für die sechs Klassen mit \(D=-140\). Die letzten fünf Klassen haben zu reduzierten Formen \((5,0,7)\), \((3,\mp 2,12)\), \((4,\mp 2,9)\). Die Gruppe \(\overline{\mathfrak{C}}\) ist einer nochmaligen Erweiterung durch die Substitution der Periode \(2\) mit dem in \Go{or-fig-FR3_485.37}{Fig. 37} durch \(\varepsilon\) bezeichneten Fixpunkt fähig, was freilich in der Figur nicht unmittelbar hervortritt, aber leicht beweisbar ist und auch aus der folgenden algebraischen Theorie hervorgeht. Die Lage des Punktes \(\varepsilon\) und die Substitution sind gegeben durch:
\[\omega=-10+i\sqrt{5},\quad \omega'=\frac{10\omega+105}{-\omega-10}.\]
Es handelt sich um die auf \((\omega+10)\) transformierte Substitution \(W\) des Grades \(5\), die weiterhin mit \(V\) bezeichnet werden soll. Am Polygon \(\mathbf{C}\) bilden die sechs Spitzen \(\pm 7\), \(\pm 10\), \(\pm 14\) einen einzigen Zyklus, so daß bei der algebraischen Theorie nur zwischen der Spitze \(i\infty\) und dem „Spitzenzyklus“ zu unterscheiden ist.

\Figs{\OneFig{FR3_485.37}{37}}
Man schreibe nun die Substitutionen \(V\) und \(W\) homogen in der Gestalt:
\[\begin{aligned} (V),\quad i\sqrt{5}\omega_1\Sic{237}&=10\omega_1+105\omega_2,&\quad i\sqrt{5}\omega_2\Sic{238}&=-\omega_1-10\omega_2, \\ (W),\quad \omega_1'&=i\sqrt{35}\omega_2,&\quad \omega_2'&=\frac{\omega_1}{i\sqrt{35}}. \end{aligned}\]
Dann findet man für die hier zu benutzenden Modulformen \(\Delta_s\):
\[\begin{aligned} (V)\quad \Delta_1'&=5^{-6}\Delta_5,&\quad \Delta_5'&=5^{6}\Delta_1,&\quad \Delta_7'&=5^{-6}\Delta_{35},&\quad \Delta_{35}'&=5^{6}\Delta_7, \\ (W)\quad \Delta_1'&=35^{-6}\Delta_{35},&\quad \Delta_5'&=5^{6}\cdot 7^{-6}\Delta_7,&\quad \Delta_7'&=5^{-6}\cdot 7^{6}\Delta_5,&\quad \Delta_{35}'&=35^{6}\Delta_1. \end{aligned}\]
Daraus geht hervor, daß der Quotient der beiden Produkte \(\Delta_5\Delta_7\), \(\Delta_1\Delta_{35}\) eine Funktion der Klassengruppe ist, die gegenüber \(V\) in ihren reziproken Wert übergeht. Da dieser Quotient zufolge der ersten Reihenglieder in der Spitze \(i\infty\) einen Pol \(24^{\text{ster}}\) Ordnung hat, so erhalten wir in:
\[\tau(\omega)=\sqrt[24]{\frac{\Delta_5\Delta_7}{\Delta_1\Delta_{35}}}=q^{-\frac{2}{35}}(1+q^{\frac{2}{35}}+2q^{\frac{4}{35}}+\cdots)\]
eine einwertige Funktion von \(\mathbf{C}\) mit dem Pol in der Spitze \(i\infty\) und dem Nullpunkt im Spitzenzyklus. Gegenüber \(V\) geht die Funktion \(\tau(\omega)\) bis auf eine multiplikative \(24^{\text{ste}}\) Einheitswurzel in ihren reziproken Wert über. Aber diese Einheitswurzel muß reell sein; denn es entsprechen einander durch \(V\) z. B. die beiden reellen Werte \(\tau(i\sqrt{35})\) und \(\tau\left(\frac{-5\cdot 35+i\sqrt{35}}{12}\right)\). Sie kann demnach nur gleich \(+1\) oder \(-1\) sein. Der Wert \(+1\) kommt aber nicht in Betracht, da \(\tau\) im Fixpunkt \(\varepsilon\) von \(V\) nicht reell ist. Wir finden somit:
\[\tau\left(\frac{10\omega+105}{-\omega-10}\right)=\frac{-1}{\tau(\omega)},\quad \tau(-10+i\sqrt{5})=+i.\]

Die Berechnung einer zweiten Funktion \(\sigma(\omega)\) gelingt durch die beim Grade \(21\) angewandte Methode. Die zum Grade \(7\) gehörende Funktion \NFolio{FR3}{487}\(\tau_7(\omega)\) gehe durch die jetzige Substitution \(W\) in \(\tau_7'(\omega)\) über. Man hat dann (vgl. \Go{or-f-FR3-444}{S. 444} ff.):
\[\tau_7(\omega)=\sqrt[6]{\frac{\Delta_7}{\Delta_1}},\quad \tau_7'(\omega)=49\sqrt[6]{\frac{\Delta_5}{\Delta_{35}}}=\frac{49}{\tau_7\left(\frac{\omega}{5}\right)}.\]
Die gegenüber \(W\) invariante Summe beider Funktionen hat in der Spitze \(i\infty\) einen Pol fünfter Ordnung. Gegenüber \(V\) stellt man sofort das Verhalten fest:
\[\tau_7(V(\omega))+\tau_7'(V(\omega))=\frac{1}{\tau(\omega)^{4}}(\tau_7(\omega)+\tau_7'(\omega)),\]
woraus man abliest, daß im Spitzenzyklus noch ein weiterer Pol erster Ordnung vorliegt. Somit ist das Produkt jener Summe mit \(\tau\) eine ganze Funktion sechsten Grades von \(\tau\), für die man aus dem Verhalten von \(\tau\) gegenüber \(V\) den Ansatz ableitet:
\[\tau(\omega)(\tau_7(\omega)+\tau_7'(\omega))=a\tau^{6}+b\tau^{5}+c\tau^{4}+d\tau^{3}-c\tau^{2}+b\tau-a.\]
Die vier ersten Reihenglieder genügen zur Bestimmung der Koeffizienten. Wir haben die Ergebnisse:
\[\tau_7(\omega)+\tau_7'(\omega)=\tau^{5}-5\tau^{4}+5\tau^{2}-5-\frac{1}{\tau},\quad \tau_7(\omega)\cdot\tau_7'(\omega)=49\tau^{4}.\]
Bei der Lösung nach \(\tau_7(\omega)\) stellt sich die Quadratwurzel aus der ganzen Funktion achten Grades von \(\tau\) ein, die wir als zweite Funktion \(\sigma(\omega)\) des Transformationspolygons zu benutzen haben:
\[\sigma(\omega)=\sqrt{\tau^{8}-4\tau^{7}-6\tau^{6}-4\tau^{5}-9\tau^{4}+4\tau^{3}-6\tau^{2}+4\tau+1}.\]

Die durch Nullsetzen des Radikanden entstehende Gleichung achten Grades muß im rationalen Körper reduzibel sein, und zwar in zwei Gleichungen zweiten und sechsten Grades für \(D=-35\) und \(D=-140\) zerfallen. Man gewinnt so als \emph{Resolventen der Klassengleichungen für \(-35\) und \(-140\)}:
\[\begin{aligned} D&=-35,&\quad \tau^{2}+\tau-1&=0, \\ D&=-140,&\quad \tau^{6}-5\tau^{5}-9\tau^{3}-5\tau-1&=0. \end{aligned}\]
Die sechs Klassen mit \(D=-140\) verteilen sich auf zwei Geschlechter. Nach \Go{or-f-FR3-384}{S. 384} muß demnach die letzte Gleichung nach Adjunktion von \(\sqrt{5}\) weiter reduzibel sein und in zwei kubische Gleichungen im quadratischen Körper \((\mathfrak{R},\sqrt{5})\) zerfallen. Diese Gleichungen lauten:
\[\tau^{3}-\frac{5\pm 3\sqrt{5}}{2}\tau^{2}+\frac{5\pm\sqrt{5}}{2}\tau-(2\pm\sqrt{5})=0.\]
Die Wurzel der Diskriminante dieser Gleichung muß als zweite Irrationalität \(i\sqrt{7}\) liefern und ist in der Tat gleich:
\[4(2\pm\sqrt{5})i\sqrt{7}.\] \NFolio{FR3}{488}Die zyklische Resolvente lautet:
\[Z^{3}-2(5\pm 3\sqrt{5})Z-4(2\pm\sqrt{5})i\sqrt{7}=0\]
und hat für das obere Zeichen als eine erste Lösung:
\[Z=\frac{\sqrt[3]{2(2+\sqrt{5})}}{i\sqrt{3}}\left(\sqrt[3]{3\sqrt{21}+8+5\sqrt{5}}+\sqrt[3]{3\sqrt{21}-8-5\sqrt{5}}\right).\]

VI. \Sp{Transformationsgrad} \(s=47\). Dem Polygon \(\overline{\mathbf{C}}\) gibt man zweckmäßig die Gestalt der \Go{or-fig-FR3_488.38}{Fig. 38}. Von den stark ausgezogenen Symmetriekreisen hat \(s_2\) die Gleichung:
\[2(\xi^{2}+\eta^{2})+2\cdot 47\xi+23\cdot 47=0.\]
Von den Ecken gehören \(e_2\), \(e_5\), \(e_5'\), \(e_6\), \(e_6'\)\Fn{Mit \(e_5'\), \(e_6'\) und der gleich zu nennenden Ecke \(e_4'\) sind wieder die zu \(e_5\), \(e_6\), \(e_4\) bezüglich der imaginären Achse symmetrischen Ecken an der anderen Hälfte des Polygons \(\mathbf{C}\) gemeint.}, gelegen bei:
\[\omega=\frac{-47+i\sqrt{47}}{2},\quad \frac{\mp 47+i\sqrt{47}}{4},\quad \frac{\mp 47+i\sqrt{47}}{6},\]
zu den fünf Klassen der Diskriminante \(-47\). Die zugehörigen Formen sind:
\[(1,47,12\cdot 47),\quad (2,\pm 47,6\cdot 47),\quad (3,\pm 47,4\cdot 47),\]
die bzw. mit den reduzierten Formen:
\[(1,1,12),\quad (2,\mp 1,6),\quad (3,\mp 1,4)\]
äquivalent sind. Zur Diskriminante \(D=-4\cdot 47\) gehören zunächst die Ecken \(e_1\), \(e_4\), \(e_4'\), die bei:
\[\omega=i\sqrt{47},\quad \frac{\mp 47+i\sqrt{47}}{3}\]
liegen. Sie liefern die Hauptform \((1,0,47)\) und die beiden entgegengesetzten Formen \((3,\pm 2\cdot 47,16\cdot 47)\), deren beide letzte mit \((3,\mp 2,16)\) äquivalent sind. Hieran reiht sich der Eckenzyklus \(e_3\), \(e_3'\), \(e_3''\), gelegen bei:
\[\omega=\frac{-3\cdot 47+i\sqrt{47}}{8},\quad \frac{-2\cdot 47+i\sqrt{47}}{7},\quad \frac{-2\cdot 47+i\sqrt{47}}{9},\] \NFolio{FR3}{489}mit den Formen:
\[(8,6\cdot 47,53\cdot 47),\quad (7,4\cdot 47,27\cdot 47),\quad (9,4\cdot 47,21\cdot 47),\]
die sämtlich mit der reduzierten Form \((7,6,8)\) äquivalent sind. Die noch fehlende zur letzten entgegengesetzte Klasse wird von dem bezüglich der imaginären \(\omega\)-Achse symmetrischen Eckenzyklus geliefert. Die durch die Punkte \(e_4\), \(e_5\), \(e_6\) hindurchlaufenden Polygonseiten haben die Gleichungen:
\[\begin{aligned} \xi^{2}+\eta^{2}+31\xi+5\cdot 47&=0, \\ \xi^{2}+\eta^{2}+24\xi+3\cdot 47&=0, \\ \xi^{2}+\eta^{2}+14\xi+47&=0. \end{aligned}\]
Je die beiden Segmente dieser Seiten sind aufeinander bezogen durch die Substitutionen:
\[\omega'=\frac{47\omega+16\cdot 47}{-3\omega-47},\quad \omega'=\frac{47\omega+12\cdot 47}{-4\omega-47},\quad \omega'=\frac{47\omega+8\cdot 47}{-6\omega-47}.\]
Die drei Ecken \(\varepsilon_1\), \(\varepsilon_2\), \(\varepsilon_3\) liegen bei:
\[\omega=\frac{-6\cdot 47+i\sqrt{2\cdot 47}}{14},\quad \frac{-3\cdot 47+i\sqrt{2\cdot 47}}{17},\quad \frac{-47+i\sqrt{2\cdot 47}}{7}.\]
Die Kreise \(\varepsilon_1\), \(e_3\) und \(e_3''\), \(\varepsilon_2\) haben die Gleichungen:
\[\begin{aligned} (\varepsilon_1,e_3),\quad 6(\xi^{2}+\eta^{2})+226\xi+45\cdot 47&=0, \\ (e_3'',\varepsilon_2),\quad 7(\xi^{2}+\eta^{2})+132\xi+13\cdot 47&=0. \end{aligned}\]
Der erste wird in den zweiten durch die hyperbolische Substitution übergeführt:
\[\omega'=\frac{47\omega+19\cdot 47}{-5\omega-2\cdot 47}.\]

\Figs{\OneFig{FR3_488.38}{38}}
Der algebraischen Theorie des Grades \(47\) legen wir zur Vermeidung von Reihen mit gebrochenen Exponenten die Gruppe zugrunde, die durch \(\gamma\equiv 0 \pmod{47}\) erklärt ist. Die ambige Klasse und die beiden Paare entgegengesetzter Klassen der Diskriminante \(D=-47\) liefern dann mittels des Ansatzes \Go{or-eq-1077-1}{(1)} \Go{or-f-FR3-427}{S. 427} drei Modulformen der Transformationsgruppe:
\[\begin{aligned} \varphi_1(\omega_1,\omega_2)&=\frac{2\pi}{\omega_2}(1+2q^{2}+2q^{8}+2q^{18}+2q^{24}+4q^{28}+\cdots), \\ \varphi_2(\omega_1,\omega_2)&=\frac{2\pi}{\omega_2}(1+2q^{4}+2q^{12}+2q^{14}+2q^{16}+2q^{18}+\cdots), \\ \varphi_3(\omega_1,\omega_2)&=\frac{2\pi}{\omega_2}(1+2q^{6}+2q^{8}+2q^{12}+2q^{16}+2q^{28}+\cdots), \end{aligned}\]
wo in der zweiten Reihe die Potenzen \(q^{19}\) bis \(q^{28}\) nicht auftreten. Diese Formen nehmen gegenüber einer Substitution der genannten Transformationsgruppe \NFolio{FR3}{490}übereinstimmend den Faktor \(\left(\frac{\alpha}{47}\right)\) an. An ihrer Stelle arbeiten wir lieber mit den drei folgenden Formen:
\[\begin{aligned} x(\omega_1,\omega_2)&=\tfrac{1}{2}(\varphi_1+\varphi_3), \\ y(\omega_1,\omega_2)&=\tfrac{1}{2}(\varphi_1-\varphi_3), \\ z(\omega_1,\omega_2)&=\tfrac{1}{2}(\varphi_2-\varphi_3), \end{aligned}\]
die folgende Reihenentwicklungen haben:
\[\begin{aligned} x(\omega_1,\omega_2)&=\frac{2\pi}{\omega_2}(1+q^{2}+q^{6}+2q^{8}+q^{12}+q^{16}+q^{18}+q^{24}+3q^{28}+\cdots), \\ y(\omega_1,\omega_2)&=\frac{2\pi}{\omega_2}(q^{2}-q^{6}-q^{12}-q^{16}+q^{18}+q^{24}+q^{28}+\cdots), \\ z(\omega_1,\omega_2)&=\frac{2\pi}{\omega_2}(q^{4}-q^{6}-q^{8}+q^{14}+q^{18}-q^{28}+\cdots). \end{aligned}\]

Diese drei Formen sind (zufolge der vorstehenden Reihen) voneinander linear-unabhängig. Die einzelne hat nach der Regel von \Go{or-f-FR3-430}{S. 430} Nullpunkte der Gesamtordnung \(4\) auf dem Transformationspolygon \(\mathbf{T}\). Setzt man \(x\), \(y\), \(z\) im Sinne der Theorie der algebraischen Funktionen von \Sp{Brill} und \Sp{Noether}\Fn{Man vgl. etwa die „Vorlesungen über die Theorie der elliptischen Modulfunktionen“ von \Sp{Klein} und \Sp{Fricke} I, 533 ff.} zu homogenen Koordinaten in der Ebene, so erscheint das Transformationspolygon \(\mathbf{T}\) auf eine Kurve vierten Grades in dieser Ebene abgebildet. Nun hat eine solche Kurve, wenn sie nicht ausartet, im Höchstfalle das Geschlecht \(p=3\), nämlich wenn sie singularitätenfrei ist. Aber \(\mathbf{T}\) hat \(p=4\), und also schließen wir, daß die Kurve vierten Grades ein doppelt überdeckter Kegelschnitt ist oder im Sinne der \Sp{Riemann}schen Theorie eine zweiblättrige Fläche, die, damit \(p=4\) wird, zehn Verzweigungspunkte hat. Dies entspricht dem hyperelliptischen Charakter von \(\mathbf{T}\). Der einfach genommene Kegelschnitt oder das einzelne Blatt der \Sp{Riemann}schen Fläche bildet das Klassenpolygon \(\mathbf{C}\) ab, das ja in der Tat \(p=0\) hat.

Auf die Existenz einer homogenen Relation zweiten Grades für \(x\), \(y\), \(z\) kann man auch in folgender Art schließen: Die fünf quadratischen Verbindungen \(y^{2}\), \(z^{2}\), \(xy\), \(yz\), \(zx\) verschwinden in der Spitze \(i\infty\), also auch in der zweiten Spitze \(0\) von \(\mathbf{T}\). Demnach gewinnt man in:
\[\int y^{2}\cdot(\omega,d\omega),\quad \int z^{2}\cdot(\omega,d\omega),\quad \cdots,\quad \int zx\cdot(\omega,d\omega)\]
fünf überall endliche Integrale der hyperelliptischen Fläche des Geschlechts \(p=4\). Es besteht also eine lineare Relation zwischen \(y^{2}\), \(z^{2}\), \(xy\), \(yz\), \(zx\). Aus den Reihen folgt sofort, daß diese Relation:
\[xz-y^{2}=0\]
lautet. Entwickelt man nämlich \((xz-y^{2})\) nach ansteigenden Potenzen von \(q\), so tritt keine Potenz mit einem Exponenten \(\leqq 16\) auf. Würde \NFolio{FR3}{491}\((xz-y^{2})\) nicht identisch verschwinden, so würde dieser Ausdruck eine ganze Modulform \((-2)^{\text{ter}}\) Dimension in \(\mathbf{T}\) darstellen, die Nullpunkte der Gesamtordnung \(8\) hätte, und in deren Reihe demnach sicher eine Anfangspotenz von \(q\) mit einem Exponenten \(\leqq 16\) auftreten müßte.

Zufolge dieser Ergebnisse hat man eine einwertige Funktion des Klassenpolygons in:
\[\tau(\omega)=\frac{x}{y}=\frac{y}{z}=q^{-2}(1+q^{2}+q^{4}+2q^{6}+3q^{8}+3q^{10}+\cdots)\]
mit dem Pol in der Spitze \(i\infty\). Zugleich gewinnt man in:
\[\varkappa y(\omega_1,\omega_2)+\lambda z(\omega_1,\omega_2)\]
eine Schar von Primformen mit einem festen Nullpunkt in der Spitze \(i\infty\) und einem beweglichen Nullpunkt erster Ordnung in \(\mathbf{C}\).

Die zweite Funktion \(\sigma(\omega)\) des Transformationspolygons gewinnt man, wie üblich, durch den Differentiationsprozeß. Man hat nämlich in:
\[-2\pi i\frac{d\tau}{(\omega,d\omega)}=\left(\frac{2\pi}{\omega_2}\right)^{2}q^{-2}(1-q^{4}-4q^{6}-9q^{8}-12q^{10}-\cdots)\]
eine nicht mehr ganze Modulform \((-2)^{\text{ter}}\) Dimension der Transformationsgruppe, die gegenüber \(W\) Zeichenwechsel erfährt und in der Spitze \(i\infty\) also auch in der Spitze \(\omega=0\) einen Pol erster Ordnung hat. Sie hat also in \(\mathbf{T}\) noch Nullpunkte der Gesamtordnung \(10\). Diese Nullpunkte liegen in den \(10\) Punkten \(e\), die die zehn Klassen für \(D=-47\) und \(-188\) liefern; denn das Klassenpolygon hat nur diese \(e\) zu elliptischen Ecken. Die Verzweigungsform \(v\) gewinnen wir durch Zusatz der dritten Potenz von \(z\):
\[v(\omega_1,\omega_2)=-2\pi iz^{3}\frac{d\tau}{(\omega,d\omega)}.\]
Da \(z\) einen Nullpunkt zweiter Ordnung in der Spitze \(i\infty\) von \(\mathbf{C}\) hat, aber an keiner anderen Stelle des Klassenpolygons verschwindet, so hat \(v\) in \(\mathbf{C}\) neben den zehn Nullpunkten der Ordnung \(\frac{1}{2}\) in den genannten zehn Ecken \(e\) nur noch einen Nullpunkt fünfter Ordnung bei \(i\infty\). Aus den Reihen für \(x\), \(y\), \(z\) findet man als Potenzreihe für \(v\):
\[\begin{aligned} v(\omega_1,\omega_2)=\left(\frac{2\pi}{\omega_2}\right)^{5}q^{10}(1&-3q^{2}-q^{4}+4q^{6}+3q^{8}+10q^{10}-16q^{12} \\ &-19q^{16}-q^{18}+30q^{20}-12q^{22}+\cdots). \end{aligned}\]
Der Nullpunkt in der Spitze \(i\infty\) ist nötig, da eine ganze homogene Funktion zehnten Grades von \(y\) und \(z\) daselbst einen festen Nullpunkt der Ordnung \(10\) hat. Als eine solche Funktion stellt sich nun \(v^{2}\) dar. Man findet in üblicher Art durch Benutzung der Reihen:
\[\begin{aligned} v^{2}=y^{10}&-6y^{9}z+11y^{8}z^{2}-24y^{7}z^{3}+19y^{6}z^{4}-16y^{5}z^{5}-13y^{4}z^{6} \\ &+30y^{3}z^{7}-38y^{2}z^{8}+28yz^{9}-11z^{10}. \end{aligned}\] \NFolio{FR3}{492}Die zweite Funktion \(\sigma(\omega)\) des Transformationspolygons ist nun der Quotient von \(v\) und \(z^{5}\):
\[\sigma=\sqrt{\tau^{10}-6\tau^{9}+11\tau^{8}-24\tau^{7}+19\tau^{6}-16\tau^{5}-13\tau^{4}+30\tau^{3}-38\tau^{2}+28\tau-11}.\]

Die durch Nullsetzen des Radikanden entspringende Gleichung zehnten Grades muß nun im rationalen Körper reduzibel sein und zwei Gleichungen fünften Grades liefern. In der Tat findet man auf diese Weise als \emph{Resolventen der Klassengleichung für die Diskriminanten \(D=-47\) und \(D=-188\)}:
\[\begin{aligned} D&=-47,&\quad \tau^{5}-\tau^{4}+\tau^{3}+\tau^{2}-2\tau+1&=0, \\ D&=-188,&\quad \tau^{5}-5\tau^{4}+5\tau^{3}-15\tau^{2}+6\tau-11&=0. \end{aligned}\]
Wegen der Verteilung der beiden Gleichungen auf die Diskriminanten beachte man, daß der ambigen Klasse bei \(D=-188\) eine reelle positive Wurzel \(\tau\) entsprechen muß.

Die beiden gewonnenen Gleichungen fünften Grades, von denen jede eine Tschirnhausresolvente der anderen ist, sind im quadratischen Körper \((\mathfrak{R},i\sqrt{47})\) zyklisch und haben eine mit der Kompositionsgruppe \(\mathfrak{G}_{5}\) isomorphe \Sp{Galois}sche Gruppe. Sind z. B. im Falle \(D=-47\) die Formklassen \(K_0\), \(K_1\), \(K_2\), \(K_3\), \(K_4\) bzw. die durch die reduzierten Formen:
\[(1,1,12),\quad (2,1,6),\quad (3,-1,4),\quad (3,1,4),\quad (2,-1,6)\]
repräsentierten, so zeigt man nach den Kompositionsregeln (vgl. \Go{or-f-FR3-281}{S. 281} ff.) leicht, daß allgemein \(K_\nu=K_1^{\nu}\) ist. Bringt man also die Wurzeln der ersten Gleichung fünften Grades in die Anordnung:
\[\begin{gathered} \tau_0=\tau\left(\frac{-47+i\sqrt{47}}{2}\right),\quad \tau_1=\tau\left(\frac{-47+i\sqrt{47}}{4}\right),\quad \tau_2=\tau\left(\frac{47+i\sqrt{47}}{6}\right), \\ \tau_3=\tau\left(\frac{-47+i\sqrt{47}}{6}\right),\quad \tau_4=\tau\left(\frac{47+i\sqrt{47}}{4}\right), \end{gathered}\]
so ist nach Adjunktion von \(i\sqrt{47}\) die Gruppe der Gleichung fünften Grades die aus der zyklischen Substitution \((\tau_0,\penalty300 \tau_1,\penalty300 \tau_2,\penalty300 \tau_3,\penalty300 \tau_4)\) zu erzeugende \(\mathfrak{G}_{5}\). Die Lösung der Gleichung ist daraufhin nach den Regeln von \GoV{I}{or-f-FR1-413}{I, 413} ff. vollziehbar. Versteht man unter \(\varepsilon\) die fünfte Einheitswurzel \(e^{\frac{2i\pi}{5}}\), so gehört die fünfte Potenz der \Sp{Lagrange}schen Solvente:
\[(\varepsilon,\tau)=\tau_0+\varepsilon^{-1}\tau_1+\varepsilon^{-2}\tau_2+\varepsilon^{-3}\tau_3+\varepsilon^{-4}\tau_4\]
dem Körper \((\mathfrak{R},i\sqrt{47},\varepsilon)\) an. Der Zusatz der Permutation \((\tau_1,\tau_4)\cdot(\tau_2,\tau_3)\) zur \(\mathfrak{G}_{5}\) liefert die \Sp{Galois}sche Gruppe \(\mathfrak{G}_{10}\) unserer Gleichung im rationalen Körper. Demnach gehören die beiden Ausdrücke:
\[(\varepsilon,\tau)^{5}+(\varepsilon^{-1},\tau)^{5},\quad (\varepsilon,\tau)^{5}\cdot(\varepsilon^{-1},\tau)^{5}\]
dem Körper \((\mathfrak{R},\varepsilon)\) an. Die wirkliche Darstellung im Körper \((\mathfrak{R},\varepsilon)\) gewinnt man, indem man vom einzelnen Ausdruck die zwölf nur formal \NFolio{FR3}{493}verschiedenen Gestalten herstellt, die gegenüber allen Permutationen der \(\tau\) eintreten, und den zwölften Teil ihrer Summe nimmt. Dieser ist symmetrisch in den \(\tau\), also als ganze Zahl des Kreiskörpers berechenbar. Man gelangt zu einer quadratischen Gleichung für \((\varepsilon,\tau)^{5}\) und \((\varepsilon^{-1},\tau)^{5}\), worauf der Fortgang der Rechnung ersichtlich ist.

Es gehören zu den hyperelliptischen Fällen noch die Transformationsgrade \(s=39\), \(41\), \(50\), \(71\). Der erste dieser Grade liefert für \(D=-39\) die bereits \Go{or-f-FR3-410}{S. 410} unter \Go{or-eq-1039-32}{(32)} angegebene und daselbst entsprechend den Geschlechtern zerlegte, sowie endgültig gelöste Resolvente der Klassengleichung. Die Grade \(41\) und \(50\) dürften kaum besondere Schwierigkeiten darbieten, sind aber noch nicht behandelt. Für \(s=71\) ist die Gleichung vierzehnten Grades bekannt:
\[\begin{gathered} \tau^{14}+4\tau^{13}-2\tau^{12}-38\tau^{11}-77\tau^{10}-26\tau^{9}+111\tau^{8}+148\tau^{7}+\tau^{6} \\ -122\tau^{5}-70\tau^{4}+30\tau^{3}+40\tau^{2}+4\tau-11=0, \end{gathered}\]
die sich im rationalen Körper in zwei Gleichungen siebenten Grades, die Resolventen der Klassengleichungen für \(D=-71\) und \(-284\), spalten lassen muß. Jedoch ist die Spaltung noch nicht gefunden\Fn{Vgl. das \Go{or-f-FR3-490}{S. 490} genannte Werk II, 470 ff.}.

\Head{\SecKey{2.5-s5}\HeadMark{2.5-h1207}{§ 5. Klasseninvarianten der Diskriminante D = − 120}§ 5. Klasseninvarianten der Diskriminante \(D=-120\).}
Die bisherigen Entwicklungen möchten den Anschein erwecken, als ob die hier angewandten Methoden zur Berechnung der Klassenkörper und der Klasseninvarianten nur anwendbar seien, wenn das Geschlecht des Klassenpolygons \(0\) ist. Daß dies keineswegs zutrifft, soll hier noch an einem letzten Beispiele, nämlich dem des Grades \(s=30\) und damit der Diskriminante \(D=-120\) gezeigt werden. Die Klassenanzahl ist hier gleich \(4\), alle Klassen sind ambig, und jede Klasse bildet für sich ein Geschlecht. Die biquadratische Klassengleichung hat hier also nur reelle Lösungen, und zwar sind diese nach den Sätzen über die Zerfällung entsprechend den Geschlechtern ganze Zahlen des Körpers \((\mathfrak{R},\sqrt{2},\sqrt{5})\). Aus diesem \Sp{Galois}schen Körper der Klassengleichung geht dann der Klassenkörper durch Adjunktion von \(i\sqrt{3}\) oder also der dritten Wurzeln der Einheit hervor.

1. \Sp{Klassenpolygon.} Das Polygon \(\overline{\mathbf{C}}\) des Grades \(s=30\) ist das in \Go{or-fig-FR3_494.39}{Fig. 39} (\Go{or-f-FR3-494}{S. 494}) dargestellte Zwölfeck mit vier Winkeln \(0\) und acht rechten Winkeln. Wie üblich sind die Seiten, zu denen Spiegelungen der Gruppe \(\overline{\mathfrak{C}}\) gehören, stark ausgezogen. Am unteren Rande von \(\overline{\mathbf{C}}\) folgen von links nach rechts die Spiegelkreise \(s_2\), \(s_3\), \(s_4\), \(\cdots\), \(s_8\), \(s_1\)\Fn{Soweit möglich, sind die Bezeichnungen der Seiten \(s\) und weiterhin der Ecken \(e\) in der Figur eingetragen.}, von denen der letzte \NFolio{FR3}{494}zur Spiegelung \(W\) gehört. Die sieben ersten haben folgende Gleichungen und Spiegelungen:
\[\begin{aligned} (s_2),\quad \xi^{2}+\eta^{2}+29\xi+7\cdot 30&=0,\quad \omega'=\frac{29\overline{\omega}+14\cdot 30}{-2\overline{\omega}-29}, \\ (s_3),\quad 13(\xi^{2}+\eta^{2})+12\cdot 30\xi+83\cdot 30&=0,\quad \omega'=\frac{6\cdot 30\overline{\omega}+83\cdot 30}{-13\overline{\omega}-6\cdot 30}, \\ (s_4),\quad 19(\xi^{2}+\eta^{2})+16\cdot 30\xi+101\cdot 30&=0,\quad \omega'=\frac{8\cdot 30\overline{\omega}+101\cdot 30}{-19\overline{\omega}-8\cdot 30}, \\ (s_5),\quad 2(\xi^{2}+\eta^{2})+49\xi+10\cdot 30&=0,\quad \omega'=\frac{49\overline{\omega}+20\cdot 30}{-4\overline{\omega}-49}, \\ (s_6),\quad \xi^{2}+\eta^{2}+22\xi+4\cdot 30&=0,\quad \omega'=\frac{11\overline{\omega}+4\cdot 30}{-\overline{\omega}-11}, \\ (s_7),\quad \xi^{2}+\eta^{2}+19\xi+3\cdot 30&=0,\quad \omega'=\frac{19\overline{\omega}+6\cdot 30}{-2\overline{\omega}-19}, \\ (s_8),\quad 7(\xi^{2}+\eta^{2})+4\cdot 30\xi+17\cdot 30&=0,\quad \omega'=\frac{2\cdot 30\overline{\omega}+17\cdot 30}{-7\overline{\omega}-2\cdot 30}. \end{aligned}\]
Die zu \(s_2\), \(s_5\), \(s_6\) und \(s_7\) gehörenden Spiegelungen sind bereits in der Transformationsgruppe \(\overline{\mathfrak{T}}\) enthalten.

\Figs{\OneFig{FR3_494.39}{39}}
Die Seiten \(s_2\) und \(s_3\) mögen den Punkt \(e_2\) als gemeinsame Ecke haben, ebenso die Seiten \(s_4\) und \(s_5\) die Ecke \(e_3\); die Ecken \(e_1\) und \(e_4\) sind in der Figur als solche bezeichnet. Die vier Punkte \(e_1\), \(e_2\), \(e_3\) und \(e_4\) liegen bzw. bei:
\[\omega=i\sqrt{30},\quad \frac{-8\cdot 30+i\sqrt{30}}{7}\Sic{239},\quad \frac{-12\cdot 30+i\sqrt{30}}{29},\quad \frac{-4\cdot 30+i\sqrt{30}}{13}\]
und liefern als repräsentierende Formen:
\[(1,0,30),\quad (17,16\cdot 30,113\cdot 30),\quad (29,24\cdot 30,149\cdot 30),\quad (13,8\cdot 30,37\cdot 30)\] \NFolio{FR3}{495}für die vier Klassen der Diskriminante \(D=-120\). Die drei letzten Formen sind mit den reduzierten Formen \((2,0,15)\), \((5,0,6)\), \((3,0,10)\) äquivalent.

Die zwischen \(s_3\) und \(s_4\) liegende Seite \(\sigma_1\) und die in der Figur mit \(\sigma_2\) bezeichnete Seite laufen durch die Punkte \(\varepsilon_1\) und \(\varepsilon_2\Sic{240}\), gelegen bei:
\[\omega=\frac{-7\cdot 15+i\sqrt{15}}{8},\quad \frac{-15+i\sqrt{15}}{2},\]
hindurch und haben die Gleichungen:
\[5(\xi^{2}+\eta^{2})+132\xi+29\cdot 30=0,\quad \xi^{2}+\eta^{2}+12\xi+30=0.\]
Die zweite geht in die erste durch folgende Substitution über:
\[\sigma_2\rightarrow\sigma_1,\quad \omega'=\frac{13\overline{\omega}+3\cdot 30}{-\overline{\omega}-7},\]
die bereits in \(\overline{\mathfrak{T}}\) enthalten ist und mit den zehn Spiegelungen ein System von erzeugenden Substitutionen für \(\overline{\mathfrak{C}}\) liefert.

Fügt man dem Polygon sein Spiegelbild längs der imaginären \(\omega\)-Achse an, so entsteht das Klassenpolygon \(\mathbf{C}\). Die zu \(\sigma_1\) und \(\sigma_2\) symmetrischen Seiten seien \(\sigma_1'\) und \(\sigma_2'\). Dann sind einander zugeordnet \(\sigma_2\) und \(\sigma_1'\), sowie \(\sigma_1\) und \(\sigma_2'\), und zwar durch die schon in \(\mathfrak{T}\) auftretenden hyperbolischen Substitutionen:
\[\sigma_2\rightarrow\sigma_1',\quad \omega'=\frac{13\omega+90}{\omega+7};\quad \sigma_1\rightarrow\sigma_2',\quad \omega'=\frac{7\omega+90}{\omega+13}.\]
Im übrigen ist jede Seite von \(\mathbf{C}\) ihrer bezüglich der imaginären \(\omega\)-Achse symmetrischen zugeordnet. Veranschaulicht man sich diese Zusammenordnung der Seiten von \(\mathbf{C}\), so werden der ringförmige Zusammenhang und damit das Geschlecht \(1\) dieses Polygons direkt evident.

2. \Sp{Erweiterung der Gruppe.} Die Gruppe \(\overline{\mathfrak{C}}\) ist noch zweimal der Erweiterung fähig. Das Polygon \(\overline{\mathbf{C}}\) hat nämlich jeden der beiden in der Figur mit \(\sigma_3\) und \(\sigma_4\) bezeichneten Kreise zu einem Symmetriekreise, wie an der Figur direkt evident ist und durch die weiter folgenden Angaben bestätigt wird. Man gelangt zu der umfassendsten hier erreichbaren erweiterten Gruppe, die mit \(\overline{\mathfrak{E}}\) bezeichnet sein möge. Ihr „DB“ ist das Kreisbogensechseck der Ecken \(i\infty\), \(e_1\), \(\varepsilon_2\), \(\varepsilon_3\), \(\varepsilon_4\), \(\varepsilon_5\) (vgl. \Go{or-fig-FR3_494.39}{Fig. 39}), das \(\overline{\mathbf{E}}\) genannt werden soll, und dessen sämtliche Seiten Spiegelkreise der Gruppe \(\overline{\mathfrak{E}}\) sind. Die Gleichungen und Spiegelungen von \(\sigma_2\), \(\sigma_3\) und \(\sigma_4\) sind:
\[\begin{aligned} (\sigma_2),\quad \xi^{2}+\eta^{2}+12\xi+30&=0,\quad \omega'=\frac{6\overline{\omega}+30}{-\overline{\omega}-6}, \\ (\sigma_3),\quad \xi^{2}+\eta^{2}+20\xi+3\cdot 30&=0,\quad \omega'=\frac{10\overline{\omega}+3\cdot 30}{-\overline{\omega}-10}, \\ (\sigma_4),\quad \xi^{2}+\eta^{2}+30\xi+7\cdot 30&=0,\quad \omega'=\frac{15\overline{\omega}+7\cdot 30}{-\overline{\omega}-15}. \end{aligned}\]
Es handelt sich hier um die auf \((\omega+6)\) bzw. \((\omega+10)\) und \((\omega+15)\) transformierten Spiegelungen \(\overline{W}\) der Grade \(6\), \(10\) und \(15\). Das Sechseck \NFolio{FR3}{496}hat, abgesehen vom Winkel \(0\) in der Spitze \(i\infty\), lauter rechte Winkel; die Ecken \(\varepsilon_2\), \(\varepsilon_3\), \(\varepsilon_4\), \(\varepsilon_5\) liegen bei:
\[\omega=-5+i\sqrt{5},\quad \frac{-15+i\sqrt{15}}{2},\quad -12+i\sqrt{6},\quad -15+i\sqrt{15}.\]
Die zu den Ecken \(\varepsilon_5\), \(\varepsilon_4\), \(\varepsilon_3\), \(\varepsilon_2\), \(e_1\) gehörenden Substitutionen der Periode \(2\) sollen \(S\), \(T\), \(U\), \(V\), \(W\) heißen; sie haben die Gestalten:
\[\begin{gathered} (S)\quad \omega'=\frac{15\omega+8\cdot 30}{-\omega-15},\quad (T)\quad \omega'=\frac{12\omega+5\cdot 30}{-\omega-12}, \\ (U)\quad \omega'=\frac{15\omega+4\cdot 30}{-2\omega-15},\quad (V)\quad \omega'=\frac{5\omega+30}{-\omega-5},\quad (W)\quad \omega'=\frac{30}{-\omega}. \end{gathered}\]
Die Substitutionen \(S\), \(T\), \(V\) sind die bzw. auf \((\omega+15)\), \((\omega+12)\) und \((\omega+5)\) transformierten Substitutionen \(W\) der Grade \(15\), \(6\) und \(5\).

Fügt man dem Polygon \(\overline{\mathbf{E}}\) sein Spiegelbild längs der imaginären \(\omega\)-Achse an, so entsteht der „DB“ einer Gruppe \(\mathfrak{E}\). An diesem durch \(\mathbf{E}\) zu bezeichnenden „DB“ sind dann je zwei einander symmetrische Seiten einander zugeordnet, \emph{so daß das Geschlecht \(0\) vorliegt}, was für die algebraische Theorie grundlegend ist.

\Figs{\OneFig{FR3_496.40}{40}}
Es sind endlich, als für die algebraischen Überlegungen wichtig, vier Teiler des Index \(2\) von \(\mathfrak{E}\) zu nennen, die durch \(\mathfrak{G}_{1}\), \(\mathfrak{G}_{2}\), \(\mathfrak{G}_{3}\) und \(\mathfrak{G}_{4}\) bezeichnet werden sollen, und die sämtlich die Gruppe \(\mathfrak{T}\) als Teiler des Index \(4\) enthalten, während die Klassengruppe nur in \(\mathfrak{G}_{3}\) und \(\mathfrak{G}_{4}\), nämlich als Teiler des Index \(2\) enthalten ist. Diese Gruppen charakterisieren wir durch ihre „DB“. Für \(\mathfrak{G}_{1}\) und \(\mathfrak{G}_{2}\) gilt \Go{or-fig-FR3_496.40}{Fig. 40} mit folgenden Zuordnungen der unteren Randkurven\Fn{Die Seite \(f\) ist die zwischen \(e\) und \(g\) liegende; ebenso liegt \(f'\) zwischen den Seiten \(e'\) und \(g'\).}:
\[\begin{aligned} &(\mathfrak{G}_{1})\quad a\leftrightarrow a',\quad b\leftrightarrow b',\quad c\leftrightarrow c',\quad d\leftrightarrow d',\quad e\leftrightarrow e',\quad f\leftrightarrow f',\quad g\leftrightarrow g', \\ &(\mathfrak{G}_{2})\quad a\leftrightarrow a',\quad b\leftrightarrow e,\quad b'\leftrightarrow e',\quad c\leftrightarrow d,\quad c'\leftrightarrow d',\quad f\leftrightarrow f',\quad g\leftrightarrow g'; \end{aligned}\]
ebenso gilt \Go{or-fig-FR3_497.41}{Fig. 41} gemeinsam für \(\mathfrak{G}_{3}\) und \(\mathfrak{G}_{4}\) mit folgender Zuordnung\Fn{Die Bezeichnungen \(d\) und \(d'\) konnten in der Figur nicht notiert werden.}:
\[\begin{aligned} &(\mathfrak{G}_{3})\quad a\leftrightarrow a',\quad b\leftrightarrow b',\quad c\leftrightarrow c',\quad d\leftrightarrow d',\quad e\leftrightarrow e',\quad f\leftrightarrow g,\quad f'\leftrightarrow g',\quad h\leftrightarrow h', \\ &(\mathfrak{G}_{4})\quad a\leftrightarrow b,\quad a'\leftrightarrow b',\quad c\leftrightarrow c',\quad d\leftrightarrow d',\quad e\leftrightarrow e',\quad f\leftrightarrow f',\quad g\leftrightarrow g',\quad h\leftrightarrow h'. \end{aligned}\] \NFolio{FR3}{497}\emph{Alle diese Polygone sind vom Geschlecht \(0\).} Die beiden ersten haben je zwei Spitzen, nämlich bei \(\omega=i\infty\) und \(\omega=0\); die beiden letzten haben neben der Spitze \(\omega=i\infty\) je noch den Spitzenzyklus \(\pm 10\). Von den fünf Substitutionen \(S\), \(T\), \(U\), \(V\), \(W\) fehlen in \(\mathfrak{G}_{1}\) die Substitutionen \(V\) und \(W\), in \(\mathfrak{G}_{2}\) aber \(T\) und \(W\), in \(\mathfrak{G}_{3}\) weiter \(T\) und \(V\), in \(\mathfrak{G}_{4}\) endlich \(S\) und \(U\). Es könnte auffallen, daß zwei weitere Gruppen, die entsprechend durch ihre „DB“ erklärbar sind, ausgeschlossen werden. Das hat seinen Grund darin, daß man hier nur mit Gruppen zu arbeiten hat, die die Transformationsgruppe \(\mathfrak{T}\) als Teiler enthalten. Nun ist aber \(S\cdot U\) eine Substitution von \(\mathfrak{T}\); es kommen also nur Gruppen in Betracht, die \(S\) und \(U\) zugleich enthalten oder zugleich nicht enthalten.

\Figs{\OneFig{FR3_497.41}{41}}
3. \Sp{Algebraische Grundlagen.} Die Substitutionen \(S\), \(T\), \(U\), \(V\), \(W\) schreiben wir homogen und von der Periode \(2\) so:
\[\begin{aligned} (S)\quad i\sqrt{15}\omega_1'&=15\omega_1+240\omega_2,&\quad i\sqrt{15}\omega_2'&=-\omega_1-15\omega_2, \\ (T)\quad i\sqrt{6}\omega_1'&=12\omega_1+150\omega_2,&\quad i\sqrt{6}\omega_2'&=-\omega_1-12\omega_2, \\ (U)\quad i\sqrt{15}\omega_1'&=15\omega_1+120\omega_2,&\quad i\sqrt{15}\omega_2'&=-2\omega_1-15\omega_2, \\ (V)\quad i\sqrt{5}\omega_1'&=5\omega_1+30\omega_2,&\quad i\sqrt{5}\omega_2'&=-\omega_1-5\omega_2, \\ (W)\quad i\sqrt{30}\omega_1'&=30\omega_2,&\quad i\sqrt{30}\omega_2'&=-\omega_1. \end{aligned}\]
Die acht hier in Betracht kommenden Modulformen \(\Delta_1\), \(\Delta_2\), \(\Delta_3\), \(\Delta_5\), \(\Delta_6\), \(\Delta_{10}\), \(\Delta_{15}\), \(\Delta_{30}\) permutieren sich, wie man leicht ausrechnet, bei den fünf Substitutionen \(S\), \(T\), \(\cdots\) bis auf konstante Faktoren. Diese Faktoren und die Permutationen stellen wir tabellarisch zusammen:
\[\begin{array}{c||c|c|c|c|c} \hline\hline & S & T & U & V & W \\ \hline\hline \Delta_1 & 15^{-6}\Delta_{15} & 6^{-6}\Delta_6 & 15^{-6}\Delta_{15} & 5^{-6}\Delta_5 & 30^{-6}\Delta_{30} \\ \Delta_2 & 15^{-6}\Delta_{30} & 2^{6}\cdot 3^{-6}\Delta_3 & 15^{-6}\Delta_{30} & 5^{-6}\Delta_{10} & 2^{6}\cdot 15^{-6}\Delta_{15} \\ \Delta_3 & 3^{6}\cdot 5^{-6}\Delta_5 & 2^{-6}\cdot 3^{6}\Delta_2 & 3^{6}\cdot 5^{-6}\Delta_5 & 5^{-6}\Delta_{15} & 3^{6}\cdot 10^{-6}\Delta_{10} \\ \Delta_5 & 3^{-6}\cdot 5^{6}\Delta_3 & 6^{-6}\Delta_{30} & 3^{-6}\cdot 5^{6}\Delta_3 & 5^{6}\Delta_1 & 5^{6}\cdot 6^{-6}\Delta_6 \\ \Delta_6 & 3^{6}\cdot 5^{-6}\Delta_{10} & 6^{6}\Delta_1 & 3^{6}\cdot 5^{-6}\Delta_{10} & 5^{-6}\Delta_{30} & 5^{-6}\cdot 6^{6}\Delta_5 \\ \Delta_{10} & 3^{-6}\cdot 5^{6}\Delta_6 & 2^{6}\cdot 3^{-6}\Delta_{15} & 3^{-6}\cdot 5^{6}\Delta_6 & 5^{6}\Delta_2 & 3^{-6}\cdot 10^{6}\Delta_3 \\ \Delta_{15} & 15^{6}\Delta_1 & 2^{-6}\cdot 3^{6}\Delta_{10} & 15^{6}\Delta_1 & 5^{6}\Delta_3 & 2^{-6}\cdot 15^{6}\Delta_2 \\ \Delta_{30} & 15^{6}\Delta_2 & 6^{6}\Delta_5 & 15^{6}\Delta_2 & 5^{6}\Delta_6 & 30^{6}\Delta_1 \end{array}\]
Die Wirkung von \(S\) und \(U\) ist, wie es sein muß, die gleiche.

\NFolio{FR3}{498}Zufolge dieser Tabelle kann man nun sofort für jede der vier Gruppen \(\mathfrak{G}_{1}\), \(\mathfrak{G}_{2}\), \(\mathfrak{G}_{3}\), \(\mathfrak{G}_{4}\) ein Paar von Modulformen bilden, nämlich aus folgenden Produkten der \(\Delta\):
\[\begin{aligned} (\mathfrak{G}_{1}),&\quad \Delta_1\Delta_6\Delta_{10}\Delta_{15},&\quad &\Delta_2\Delta_3\Delta_5\Delta_{30}, \\ (\mathfrak{G}_{2}),&\quad 2^{12}\Delta_1\Delta_3\Delta_5\Delta_{15},&\quad &2^{-12}\Delta_2\Delta_6\Delta_{10}\Delta_{30}, \\ (\mathfrak{G}_{3}),&\quad \Delta_1\Delta_2\Delta_{15}\Delta_{30},&\quad &\Delta_3\Delta_5\Delta_6\Delta_{10}, \\ (\mathfrak{G}_{4}),&\quad \Delta_1\Delta_5\Delta_6\Delta_{30},&\quad &\Delta_2\Delta_3\Delta_{10}\Delta_{15}. \end{aligned}\]
In der Tat bleiben die beiden Produkte von \(\mathfrak{G}_{1}\) bei \(S\), \(T\) und \(U\) invariant usw. Bei Ausübung jeder der nicht in der einzelnen \(\mathfrak{G}\) enthaltenen unter den Substitutionen \(S\), \(T\), \(U\), \(V\), \(W\) permutieren sich einfach die beiden Formen. Um dies Verhalten zu erreichen, sind bei \(\mathfrak{G}_{2}\) die Potenzen von \(2\) als Faktoren hinzugefügt. Jedes Polygon hat nur zwei Spitzen bzw. eine Spitze und einen Spitzenzyklus, und nur hier können die \(\Delta\)-Produkte verschwinden. Jedesmal ist demnach der Quotient der beiden Produkte die Potenz einer einwertigen Funktion der Gruppe \(\mathfrak{G}\). Nun hat \(\Delta_\nu\) im Polygon bei \(\omega=i\infty\) einen Nullpunkt der Ordnung \(30\cdot\nu^{-1}\). Eine leichte Abzählung führt für unsere vier Gruppen zu folgenden einwertigen Funktionen:
\[\begin{aligned} (\mathfrak{G}_{1}),\quad w(\omega)&=\sqrt[8]{\frac{\Delta_2\Delta_3\Delta_5\Delta_{30}}{\Delta_1\Delta_6\Delta_{10}\Delta_{15}}}, \\ (\mathfrak{G}_{2}),\quad x(\omega)&=\tfrac{1}{2}\sqrt[24]{\frac{\Delta_2\Delta_6\Delta_{10}\Delta_{30}}{\Delta_1\Delta_3\Delta_5\Delta_{15}}}, \\ (\mathfrak{G}_{3}),\quad y(\omega)&=\sqrt[24]{\frac{\Delta_3\Delta_5\Delta_6\Delta_{10}}{\Delta_1\Delta_2\Delta_{15}\Delta_{30}}}, \\ (\mathfrak{G}_{4}),\quad z(\omega)&=\sqrt[12]{\frac{\Delta_2\Delta_3\Delta_{10}\Delta_{15}}{\Delta_1\Delta_5\Delta_6\Delta_{30}}}. \end{aligned}\]
Der Pol liegt jedesmal in der Spitze \(i\infty\).

Die einzelne dieser Funktionen geht gegenüber den beiden nicht in ihrer Gruppe \(\mathfrak{G}\) auftretenden Substitutionen \(S\), \(T\) \(\cdots\), abgesehen von einer multiplikativen Einheitswurzel, in ihren reziproken Wert über. Diese Einheitswurzel ist in allen Fällen gleich \(1\), falls man, was geschehen soll, alle vier Funktionen auf der imaginären \(\omega\)-Achse reell und positiv nimmt. Dann ist z. B. bei \(w\) die fragliche Einheitswurzel gleich dem Quadrat des reellen positiven Wertes \(w(i\sqrt{30})\), also gleich \(1\). Ähnlich verfährt man in den übrigen Fällen; z. B. benutzt man bei \(\mathfrak{G}_{4}\), daß \(z\) in der Ecke \(\varepsilon_3\) reell ist. Nun folgt unmittelbar, daß man in:
\[w+\frac{1}{w},\quad x+\frac{1}{x},\quad y+\frac{1}{y},\quad z+\frac{1}{z}\]
vier einwertige Funktionen der Gruppe \(\mathfrak{E}\) hat, die übereinstimmend ihren Pol in der Spitze \(\omega=i\infty\) haben. Sie sind also alle ganze lineare Funktionen von einer unter ihnen, etwa der letzten, die wir mit \(\tau(\omega)\) \NFolio{FR3}{499}bezeichnen wollen. In jedem Falle genügen die beiden ersten Reihenglieder zur Bestimmung der numerischen Koeffizienten dieser linearen Funktionen\Fn{Natürlich wird man noch ein paar weitere Reihenglieder hinzunehmen, um eine Kontrolle der bisherigen Entwicklung auszuüben.}; man gelangt zu den Gleichungen:
\[y+\frac{1}{y}=\tau-1,\quad 2\left(x+\frac{1}{x}\right)=\tau-3,\quad w+\frac{1}{w}=\tau-5.\]

Zur Berechnung der \(w\), \(x\), \(y\), \(z\) aus der einwertigen Funktion \(\tau(\omega)\) der Gruppe \(\mathfrak{E}\) dienen demgemäß folgende vier quadratische Gleichungen
\[\begin{aligned} w^{2}-(\tau-5)w+1&=0,&\quad 2x^{2}-(\tau-3)x+2&=0, \\ y^{2}-(\tau-1)y+1&=0,&\quad z^{2}-\tau z+1&=0. \end{aligned}\]
Setzt man die Diskriminante der ersten Gleichung gleich \(0\), so entsteht eine quadratische Gleichung für \(\tau\), deren Wurzeln die beiden Werte von \(\tau\) in den Ecken \(e_1\) und \(\varepsilon_2\) sind; denn diese liefern die Verzweigungspunkte der die \(\tau\)-Ebene doppelt überlagernden \(w\)-Ebene. Durch entsprechende Behandlung auch der anderen drei Gleichungen gelangt man zu folgenden vier quadratischen Gleichungen, neben denen je die beiden Werte \(\omega\) angegeben sind, die den Wurzeln zugehören:
\[\begin{aligned} \tau^{2}-10\tau+21&=0,&\quad \omega&=i\sqrt{30},&\quad \omega&=-5+i\sqrt{5}, \\ \tau^{2}-6\tau-7&=0,&\quad \omega&=i\sqrt{30},&\quad \omega&=-12+i\sqrt{6}, \\ \tau^{2}-2\tau-3&=0,&\quad \omega&=-5+i\sqrt{5},&\quad \omega&=-12+i\sqrt{6}, \\ \tau^{2}-4&=0,&\quad \omega&=\frac{-15+i\sqrt{15}}{2},&\quad \omega&=-15+i\sqrt{15}. \end{aligned}\]
Wie es sein muß, haben je zwei unter den drei ersten Gleichungen eine gemeinsame Wurzel. Man gelangt zu folgenden Eckenwerten von \(\tau\):
\[\begin{gathered} \tau(i\sqrt{30})=7,\quad \tau(-5+i\sqrt{5})=3,\quad \tau\left(\frac{-15+i\sqrt{15}}{2}\right)=2, \\ \tau(-12+i\sqrt{6})=-1,\quad \tau(-15+i\sqrt{15})=-2. \end{gathered}\]
Durch Lösung der quadratischen Gleichungen für \(w\), \(x\), \(\cdots\) gelangt man auch zur Kenntnis der Eckenwerte dieser Funktionen. Die Ergebnisse mögen wieder tabellarisch zusammengestellt werden:
\[\begin{array}{c||c|c|c|c|c} \hline\hline \rule{0pt}{14pt}\omega & i\sqrt{30} & -5+i\sqrt{5} & \frac{-15+i\sqrt{15}}{2} & -12+i\sqrt{6} & -15+i\sqrt{15} \\[4pt] \hline\hline \rule{0pt}{14pt}w & 1 & -1 & \frac{-3-\sqrt{5}}{2} & -3-2\sqrt{2} & \frac{-7-3\sqrt{5}}{2} \\[7pt] x & 1 & i & \frac{-1+i\sqrt{15}}{4} & -1 & -2 \\[7pt] y & 3+2\sqrt{2} & 1 & \frac{1+i\sqrt{3}}{2} & -1 & \frac{-3-\sqrt{5}}{2} \\[7pt] z & \frac{7+3\sqrt{5}}{2} & \frac{3+\sqrt{5}}{2} & 1 & \frac{-1+i\sqrt{3}}{2} & -1 \end{array}\] \NFolio{FR3}{500}Es stellen sich hier bereits die für den Klassenkörper charakteristischen Irrationalitäten \(\sqrt{2}\), \(i\sqrt{3}\), \(\sqrt{5}\) ein. Übrigens sind diese Eckenwerte, abgesehen von \(x(-15+i\sqrt{15})\), durchweg Einheiten.

4. \Sp{Berechnung der Klasseninvarianten.} Nach diesen Vorbereitungen ist die Berechnung der Klasseninvarianten für die Diskriminante \(-120\) äußerst einfach. Wir ziehen die \Go{or-f-FR3-449}{S. 449} eingeführte Funktion \(\tau_{15}\) des Transformationsgrades \(15\) heran, die durch die jetzige Substitution \(W\) in \(\tau_{15}'\) übergehe. Man hat dann:
\[\tau_{15}(\omega)=\sqrt[8]{\frac{\Delta_3\Delta_5}{\Delta_1\Delta_{15}}},\quad \tau_{15}'(\omega)=\sqrt[8]{\frac{\Delta_6\Delta_{10}}{\Delta_2\Delta_{30}}},\]
wo die Wurzeln auf der imaginären \(\omega\)-Achse reell und positiv zu nehmen sind. Hieraus ergibt sich sofort:
\[\frac{\tau_{15}}{\tau_{15}'}=w(\omega),\quad \tau_{15}\cdot\tau_{15}'=y(\omega)^{3}\]
und damit weiter:
\[\tau_{15}(\omega)=\sqrt{y^{3}\cdot w},\]
wo wieder die Wurzel auf der imaginären Achse positiv sein soll.

Für \(\omega=i\sqrt{30}\) ergibt sich aus der letzten Tabelle:
\[\tau_{15}(i\sqrt{30})=(1+\sqrt{2})^{3}=7+5\sqrt{2}.\]
Hieraus ist demnächst die bei \(s=15\) benutzte Funktion \(\sigma_{15}\) zu berechnen, die man nach \Go{or-f-FR3-450}{S. 450} durch folgende Quadratwurzel erklären kann:
\[\sigma_{15}(\omega)=\tau_{15}\sqrt{\left(\tau_{15}+\frac{1}{\tau_{15}}\right)^{2}-10\left(\tau_{15}-\frac{1}{\tau_{15}}\right)-15}.\]
Es findet sich für \(\omega=i\sqrt{30}\) der Wert:
\[\sigma_{15}(i\sqrt{30})=3\sqrt{5}(7+5\sqrt{2})=3\sqrt{5}\tau_{15}(i\sqrt{30}).\]
Weiter gelangt man zur Funktion \(\tau_5\) des Grades \(s=5\) mittels der gleichfalls \Go{or-f-FR3-450}{S. 450} bewiesenen Gleichung:
\[2\tau_5(\omega)=\tau_{15}\left(\tau_{15}+\frac{1}{\tau_{15}}\right)\left(\tau_{15}-\frac{1}{\tau_{15}}-9\right)+\left(\tau_{15}-\frac{1}{\tau_{15}}-4\right)\sigma_{15}\]
und findet für \(\omega=i\sqrt{30}\) den Wert:
\[\tau_5(i\sqrt{30})=5\sqrt{5}(3+\sqrt{10})(1+\sqrt{2})^{3}.\]
Endlich steigt man zu \(j(\omega)\) selbst auf mittels der Gleichung:
\[j(\omega)=\tau_5^{2}\left(\tau_5+\frac{5}{\tau_5}+10\right)^{3}\]
und findet für \(\omega=i\sqrt{30}\):
\[\begin{gathered} j(i\sqrt{30})=2^{3}\cdot 3^{3}\cdot 5\sqrt{5}(1+\sqrt{2})^{6}(3+\sqrt{10})^{2} \\ \cdot(91+60\sqrt{2}+45\sqrt{5}+28\sqrt{10})^{3}. \end{gathered}\]

\NFolio{FR3}{501}Wir haben damit für \(j(i\sqrt{30})\), wie es sein muß, eine ganze Zahl des biquadratischen Körpers \((\mathfrak{R},\sqrt{2},\sqrt{5})\) erhalten. Die übrigen drei Klasseninvarianten der Diskriminante \(D=-120\) findet man von hieraus durch Zeichenwechsel von \(\sqrt{2}\) und \(\sqrt{5}\); jeder Zeichenkombination entspricht dann natürlich ein bestimmtes Vorzeichen von \(\sqrt{10}\). \emph{Die vier Klasseninvarianten der Diskriminante \(D=-120\) sind:}
\[\begin{aligned} j(i\sqrt{30})&=2^{3}\cdot 3^{3}\cdot 5\sqrt{5}(1+\sqrt{2})^{6}(3+\sqrt{10})^{2}(15(3\sqrt{5}+4\sqrt{2}) \\ &\quad+7(13+4\sqrt{10}))^{3}, \\ j\left(\frac{i\sqrt{30}}{2}\right)&=2^{3}\cdot 3^{3}\cdot 5\sqrt{5}(1+\sqrt{2})^{6}(3-\sqrt{10})^{2}(15(3\sqrt{5}-4\sqrt{2}) \\ &\quad-7(13-4\sqrt{10}))^{3}, \\ j\left(\frac{i\sqrt{30}}{3}\right)&=2^{3}\cdot 3^{3}\cdot 5\sqrt{5}(1-\sqrt{2})^{6}(3+\sqrt{10})^{2}(15(3\sqrt{5}+4\sqrt{2}) \\ &\quad-7(13+4\sqrt{10}))^{3}, \\ j\left(\frac{i\sqrt{30}}{5}\right)&=2^{3}\cdot 3^{3}\cdot 5\sqrt{5}(1-\sqrt{2})^{6}(3-\sqrt{10})^{2}(15(3\sqrt{5}-4\sqrt{2}) \\ &\quad+7(13-4\sqrt{10}))^{3}. \end{aligned}\]
Die Richtigkeit der Verteilung geht aus folgenden Näherungswerten der drei letzten Klasseninvarianten hervor:
\[\begin{gathered} j\left(\frac{i\sqrt{30}}{2}\right)=29673620,7\cdots, \\ j\left(\frac{i\sqrt{30}}{3}\right)=95724,64\cdots,\quad j\left(\frac{i\sqrt{30}}{5}\right)=1922,9035\cdots. \end{gathered}\]

\ShortRule
Nach der in \Go{or-2.5-s2}{§ 2} bis \Go{or-2.5-s5}{5} befolgten Methode lassen sich noch viele weitere Transformationsgrade behandeln. Bei den primzahligen \(s\) sind die Gestalten der Klassenpolygone verhältnismäßig leicht zu finden, während die analytische und algebraische Theorie, bei der man auf Modulformen der \Go{or-f-FR3-427}{S. 427} ff. genannten Art zurückgehen muß, schwieriger zugänglich ist. Bei den zusammengesetzten Graden \(s\) sind umgekehrt die Gestalten der Klassenpolygone schwerer in Erfahrung zu bringen, während bei der algebraischen Theorie durch die Möglichkeit des Rückganges auf die Teilergrade Erleichterungen vorliegen\Fn{Auf diesem Gebiete sind neuestens wesentliche Fortschritte gelungen, und zwar durch konsequente Benutzung der Erweiterung der Klassengruppen. Es hat sich gezeigt, daß diese Erweiterung in naher Beziehung steht zur Geschlechtereinteilung der quadratischen Formen. Zugleich gewinnt man erheblich weiter führende Mittel für die geometrische und funktionentheoretische Behandlung der einzelnen Transformationsgrade. Das Nähere habe ich für die Grade 42, 70 und 105 und für die zugehörigen Klasseninvarianten in den beiden Abhandlungen erörtert: „Über die Berechnung der Klasseninvarianten“ (zur Säkularfeier von \Sp{Abels} Entdeckung der komplexen Multiplikation) in den Acta mathem., Bd. 52, S. 257 und „Transformation der elliptischen Funktionen bei zusammengesetztem Grade“, die demnächst in den Mathem. Annalen erscheint.}.

\NFolio{FR3}{502}Es sei endlich noch bemerkt, daß man aus den Formeln der Transformation \(n^{\text{ten}}\) Grades eine Regel ableiten kann, mit der aus Klasseninvarianten der Diskriminante \(D\) solche der Diskriminante \(n^{2}D\) berechenbar sind. Man trage z. B. in die auf \(n=3\) bezüglichen Formeln von \Go{or-f-FR3-394}{S. 394} ff. für \(\sqrt[3]{\tau+1}\) abkürzend \(x\) ein und wird leicht folgende Regel beweisen: Ist \(\sqrt[3]{j(\omega)}\) auf der imaginären \(\omega\)-Achse reell gewählt, so gilt:
\[j\left(\frac{\omega}{3}\right)=27\frac{x^{3}(9x^{3}-8)^{3}}{x^{3}-1},\]
wo \(x\) die auf der genannten Achse gleichfalls reell gewählte Wurzel der biquadratischen Gleichung ist:
\[3x^{4}-\sqrt[3]{j(\omega)}x^{3}+24x+\sqrt[3]{j(\omega)}=0.\]
Man gehe z. B. auf die fünf oben berechneten rationalen Klasseninvarianten der Diskriminanten \(D=-16\), \(-19\), \(-28\), \(-43\), \(-67\) zurück und gewinnt für die fünf Diskriminanten \(-144\), \(-171\), \(\cdots\) als Resolventen der Klassengleichungen:
\[\begin{aligned} D&=-144,&\quad x^{4}-22x^{3}+8x+22&=0, \\ D&=-171,&\quad x^{4}+32x^{3}+8x-32&=0, \\ D&=-252,&\quad x^{4}-85x^{3}+8x+85&=0, \\ D&=-387,&\quad x^{4}+320x^{3}+8x-320&=0, \\ D&=-603,&\quad x^{4}+1760x^{3}+8x-1760&=0. \end{aligned}\]
Die Spaltungen entsprechend den Geschlechtern sind:
\[\begin{aligned} x^{2}-(11\pm 7\sqrt{3})x+(13\pm 7\sqrt{3})&=0, \\ x^{2}+2(8\pm\sqrt{57})x-2(7\pm\sqrt{57})&=0, \\ x^{2}-\frac{85\pm 19\sqrt{21}}{2}x+\frac{89\pm 19\sqrt{21}}{2}&=0, \\ x^{2}+2(80\pm 7\sqrt{129})x-2(79\pm 7\sqrt{129})&=0, \\ x^{2}+2(440\pm 31\sqrt{201})x-2(439\pm 31\sqrt{201})&=0. \end{aligned}\]
Bei Anwendung der Regel wolle man zunächst stets prüfen, zu welcher Diskriminante \(j\left(\frac{\omega}{3}\right)\) gehört, falls man für \(j(\omega)\) irgend eine Klasseninvariante einträgt.

\selectlanguage{german}\frenchspacing
\UnitStart{X}{INDEX}{Register}
\Source{Braunschweig: Vieweg, 1928, pp.~503--506}
\PaperTitle{\NFolio{FR3}{503}Register.}
\Center{[Ein Strich bedeutet die Wiederholung des Stichwortes. Die Zahlen geben die Seiten an. Beim einzelnen Stichworte folgen die Angaben nach steigender Seitenzahl.]}
\Sp{Abbildungskörper} eines Primideals 112.

\Sp{Abelsche Gruppe der Idealklassen} 128.

\Sp{Algebraisch.} ---er Körper 3. ---e Zahl 3.

\Sp{Analytische Bildungsgesetze} für ganze Modulformen 427 ff.

\Sp{Äquivalenz} der Ideale 126. --- der quadratischen Formen 264.

\Sp{Basis} eines Zahlkörpers 11. --- eines Ideals 16, 23.

\Sp{Basisquotient} \(\omega\) bei quadratischen Körpern 262.

\Sp{Bilineare Substitutionen} bei der Formenkomposition 282.

\Sp{Charaktere} der Formklassen 286. Einzel-{---}, Total-{---} 288.

\Sp{Charakteristische Zahlen} eines Primideals in bezug auf eine Ringzahl 71.

\Sp{Differente} einer algebraischen Zahl 8. --- eines Zahlkörpers 84, 115 ff., des Abbildungskörpers 116 ff.

\Sp{Differentiationsprozeß} zur Berechnung von Modulformen 437.

\Sp{Dirichletsche Reihen} 151.

\Sp{Dirichletscher Einheitensatz} 141.

\Sp{Diskriminante} einer algebraischen Zahl 9. --- eines Körpers 11. --- bei einem quadratischen Körper 236. --- einer quadratischen Form 263. --- der Transformationsgleichung 335. Stammverwandte ---n 364.

\Sp{Diskriminantensatz von Dedekind} 119.

\Sp{Doppelmodul} 41.

\Sp{Duplikation} einer Formklasse 358.

\Sp{Durchschnitt} zweier Zahlsysteme 160.

\Sp{Eckenzyklus} an einem Polygon 312.

\Sp{Einheiten} eines Körpers 12, 131 ff. Begriff eines Systems unabhängiger --- 133. --- in Kreiskörpern 200 ff. --- in reellen quadratischen Körpern 233.

\Sp{Einheitsideal} 16.

\Sp{Einheitsteiler} bei Funktionenkongruenzen \(\mkern-8mu\mon{p^{\nu}}\) 61.

\Sp{Einzelcharaktere} einer Formklasse 288.

\Sp{Endlichkeit der Idealklassenanzahl} 128.

\Sp{Erweiterung der Klassengruppe} 416.

\Sp{Erweiterungsideal} 157.

\Sp{Fermatscher Satz,} Verallgemeinerung auf algebraische Körper 34, bei Funktionenkongruenzen bezüglich Doppelmodul 48.

\Sp{Formen} eines Körpers 158. Quadratische --- 261 ff. Ursprüngliche, abgeleitete quadratische --- 263.

\Sp{Führer} eines Ringes 86, bei Relativbetrachtungen 168.

\Sp{Funktionenkongruenzen} nach Doppelmodul 41. Beziehung der --- zu den Zahlenkongruenzen 52 ff.

\Sp{Galoisscher Körper} 4. Relativ-{---} --- 161. Ausführliche Theorie --- --- 169 ff.

\Sp{Ganze algebraische Zahl} 4.

\Sp{Ganze Modulformen} 427, Anzahl ihrer Nullpunkte 430.

\Sp{Gaußsche Summen} 242.

\Sp{Gehörig.} Zum Exponenten \(\nu\) ---e Primzahl 333.

\Sp{Geschlecht} des Transformationspolygons 304, des Klassenpolygons 313.

\Sp{Geschlechter} der quadratischen Formen 289, Anzahl derselben 291.

\NFolio{FR3}{504}\Sp{Grad} einer algebraischen Zahl 3, eines algebraischen Zahlkörpers 3. --- eines Primideals 28.

\Sp{Grenzformel} von Dirichlet-Dedekind 149.

\Sp{Grundeinheiten} eines Körpers 141.

\Sp{Grundideal} 84.

\Sp{Grundzahl} eines Körpers 11, 116, des Abbildungskörpers 116.

\Sp{Gruppe} eines Galoisschen Körpers 169. Zerlegungs-{---} 171. Trägheits-{---} 171. Verzweigungs-{---} 178.

\Sp{Hauptform, Hauptklasse} bei quadratischen Formen 268.

\Sp{Hauptgeschlecht} bei quadratischen Formen 289.

\Sp{Hauptideal} 16.

\Sp{Hauptklasse der Ideale} 126.

\Sp{Hauptkongruenzgruppe} 293.

\Sp{Hauptsatz der Idealtheorie} 20.

\Sp{Haupttransformation} 297.

\Sp{Ideal.} Begriff eines ---s 15. Haupt-{---} 16. Einheits-{---} 16. Multiplikation der ---e 17. Teilerfremde ---e 19. Prim-{---} 19. Gebrochene ---e 79. Ursprüngliche, abgeleitete ---e in quadratischen Körpern 275.

\Sp{Ideale Zahlen} im Sinne Dedekinds 129.

\Sp{Idealklassen} 126, deren Komposition 126. Anzahl der --- in Kreiskörpern 215 ff., in quadratischen Körpern 244 ff. Zerlegung der --- im \(n^{\text{ten}}\) Ringe eines quadratischen Körpers 256 ff.

\Sp{Index} einer ganzen Körperzahl 52.

\Sp{Inhalt} einer Form 158.

\Sp{Irreduzibilität} bei Funktionen \(\mkern-8mu\mon{p^{\nu}}\) 62. --- der Klassengleichung 351 ff.

\Sp{Ketten} reduzierter quadratischer Formen 271.

\Sp{Klasseneinteilung} der Ideale 126. --- der quadratischen Formen 264.

\Sp{Klassengleichung} 317, 323 ff. --- der Diskriminante \(D\) 330, ihre algebraische Lösbarkeit 330, ihre Irreduzibilität 351 ff., ihr algebraischer Charakter 356 ff.

\Sp{Klassengruppe \(s^{\text{ter}}\) Stufe} 305.

\Sp{Klasseninvariante} 317, ihre Ganzzahligkeit 324. Beziehungen zwischen ---n desselben \(D\) 341 ff. ---n stammverwandter Diskriminanten 366 ff. Numerische Berechnung der ---n 390 ff.

\Sp{Klassenkörper} 317.

\Sp{Klassenpolygon \(s^{\text{ter}}\) Stufe} 305, seine Beziehung zu den Formklassen 311 ff., sein Geschlecht 313.

\Sp{Kommutator} zweier Permutationen 363. {---}-gruppe 363.

\Sp{Komplexe Multiplikation} 292.

\Sp{Komposition} der Idealklassen 126, der quadratischen Formen bei \(D<0\) 281 ff.

\Sp{Kompositionsgruppen} der Stammideale und der Ringideale 261. --- bei den quadratischen Formen 285.

\Sp{Kongruenzen} bezüglich eines Ideals 25, 33 ff. Funktionen-{---} 41.

\Sp{Konjugierte} algebraische Zahlen und Körper 4.

\Sp{Körper.} Begriff des ---s 2. Rationaler --- 2. Algebraischer --- 3. Zerlegungs-{---} 172. Trägheits-{---} 172. Verzweigungs-{---} 178.

\Sp{Körperdifferente} 84.

\Sp{Kreiskörper} 190 ff. --- der Einheitswurzeln von Primzahlgrad 190, von Primzahlpotenzgrad 194, von beliebigem Grade 196. Algebraischer Charakter der --- 205 ff. --- im erweiterten Sinne 206.

\Sp{Kroneckerscher Satz} über Abelsche Körper 206.

\Sp{Lagrangesche Solventen} bei Kreiskörpern 211.

\Sp{Legendresches Zeichen} 228, Jacobische Verallgemeinerung 231.

\Sp{Linear-unabhängige Zahlen} 9.

\Sp{Mikrogitterpunkte} 145.

\Sp{Minkowskischer Satz} 122 ff. --- --- über die Körperdiskriminante 130.

\Sp{Modulfunktion \(s^{\text{ter}}\) Stufe} 297.

\Sp{Modulgruppe} 262. ---, \(\mkern-8mu\mon{s}\) reduziert 296.

\Sp{Multiplikatorgleichungen} 339 ff.

\Sp{Normalkörper} 4.

\Sp{Norm} einer algebraischen Zahl 8. --- eines Ideals 24, eines Hauptideals 25.

\Sp{Ordnungen} in einem Körper 53.

\Sp{Partialdifferente} einer Zahl 159, eines Körpers 166.

\Sp{Partialdiskriminante} einer Zahl 160, eines Körpers 168.

\NFolio{FR3}{505}\Sp{Partialführer} für Primzahlen und Primideale 90 ff. Primidealzerlegung der --- 98 ff.

\Sp{Partialnorm} einer Zahl 159, eines Ideals 162.

\Sp{Partialspur} 159.

\Sp{Pellsche Gleichung} 270.

\Sp{Primäre} ganze Funktion \(n^{\text{ten}}\) Grades \(\mkern-8mu\mon{p}\) 39.

\Sp{Primdiskriminante} 237.

\Sp{Primform} 431.

\Sp{Primfunktionen} \(\mkern-8mu\mon{p}\) 38. {---}-Zerlegung einer Funktion \(\mkern-8mu\mon{p}\) 40. Anzahl der --- \(\mkern-8mu\mon{p}\) gegebenen Grades 52.

\Sp{Primideal} 19 ff. Existenz der ---e ersten Grades 156. ---e ersten Grades in Kreiskörpern 209 ff. ---e in quadratischen Körpern 235.

\Sp{Primitive Zahl} eines Körpers 4.

\Sp{Primzahlcharakter} 13.

\Sp{Primzahlen „erster“ und „zweiter“ Art} 53.

\Sp{Produkt von Idealen} 16.

\Sp{Punktgitter} in der Ebene 122, im Raume 124.

\Sp{Quadratische Formen} 261 ff. Ursprüngliche, abgeleitete --- --- 263. Definite, indefinite --- --- 263. Positive, negative --- --- 263 Geometrische Deutung der ---n --- 265. Entgegengesetzte --- --- 268. Ambige --- --- 268.

\Sp{Quadratische Zahlkörper,} allgemeine Theorie 232 ff.

\Sp{Rational.} ---er Körper 2.

\Sp{Reduzierte quadratische Formen} bei \(D<0\) 267, bei \(D>0\) 269. Bezüglich der Transformationsgruppe --- --- --- 316.

\Sp{Regulator} eines Zahlkörpers 142.

\Sp{Relativ konjugierte Zahlen} 159.

\Sp{Relativnorm} 159.

\Sp{Relativspur} 159.

\Sp{Repräsentanten} der Klassen quadratischer Formen 266. --- für Transformation \(s^{\text{ten}}\) Grades 299.

\Sp{Restbasen} für Primidealpotenzen 94, für beliebige Ideale 97.

\Sp{Restsymbol} \((D,m)\) 236 ff., dessen Berechnung 240.

\Sp{Restpaar.} Gegen \(s\) teilerfremdes --- 294.

\Sp{Reziprozitätsgesetz} der quadratischen Reste 230. --- für das Symbol \((D,m)\) 239.

\Sp{Ringe} in einem algebraischen Körper 53. --- im quadratischen Körper 249 ff.

\Sp{Ringideale} im quadratischen Körper 250, ihre Multiplikation und Äquivalenz 258 ff. Klassenanzahl der --- 260. --- im quadratischen Körper und quadratische Formen 277 ff.

\Sp{Ringzahlen,} ihre Teilbarkeit durch Primidealpotenzen 75.

\Sp{Schönemannscher Satz,} erster 59, zweiter 67.

\Sp{Spur} einer algebraischen Zahl 8.

\Sp{Stammdiskriminante} 236.

\Sp{Stamm} eines Ideals 157.

\Sp{Stammideale} im quadratischen Körper 251.

\Sp{Stammverwandte Diskriminanten} 364.

\Sp{Ständiger Indexteiler} 107.

\Sp{Strahlen} im quadratischen Körper 252.

\Sp{Supplementzahlen} der Primideale 119. Satz von Dedekind-Hensel über die --- 120.

\Sp{Teilbarkeit} der Ideale 18. --- gebrochener Ideale 80 ff.

\Sp{Teiler} einer ganzen algebraischen Zahl 13. --- eines Ideals 18. Größter gemeinschaftlicher --- von Idealen 19. Größter gemeinschaftlicher --- \(\mkern-8mu\mon{p}\) von Funktionen 39. --- einer quadratischen Form 263.

\Sp{Teilerfremde} Ideale 19. --- Zahlklassen gegen ein Ideal 30 ff. --- Funktionen \(\mkern-8mu\mon{p}\) 39. --- Funktionenklassen \(\mkern-8mu\mon{M}\) 44 ff.

\Sp{Totalcharakter} einer Formklasse 288.

\Sp{Trägheitsgruppe} eines Primideals 171.

\Sp{Trägheitskörper} 172.

\Sp{Transformationsgleichung,} irreduzibele für den \(s^{\text{ten}}\) Grad 318, für den \(2^{\text{ten}}\) und \(3^{\text{ten}}\) Grad 321. Diskriminante der --- 335. ---en für \(\Delta(\omega_1,\omega_2)\) 340. --- bei Primzahlgrad 322.

\Sp{Transformationsgruppe \(s^{\text{ter}}\) Stufe} 297.

\Sp{Transformationspolygone} vom Geschlechte \(0\) 392 ff. Elliptische --- 427 ff. Hyperelliptische --- 471 ff.

\NFolio{FR3}{506}\Sp{Transformationspolygon \(s^{\text{ter}}\) Stufe} 298, sein Geschlecht 304.

\Sp{Transformation \(s^{\text{ten}}\) Grades} der Modulfunktionen 297 ff., eigentliche und uneigentliche 299 ff. --- --- --- bei quadratischem \(s\) 372.

\Sp{Verengungsideal} 157.

\Sp{Verzweigungsgruppe} eines Primideals 178. Erste, zweite usw. --- 184.

\Sp{Verzweigungskörper} 178. Erster, zweiter usw. --- 185.

\Sp{Zahl.} Algebraische --- 3. Konjugierte algebraische ---en 4. Ganze algebraische --- 4.

\Sp{Zahlkörper.} Begriff des ---s 2. Rationaler --- 2. Algebraischer --- 3. Galoisscher --- 4.

\Sp{Zahlringe} in einem algebraischen Körper 53. --- in quadratischen Körpern 249 ff.

\Sp{Zahlstrahlen} im quadratischen Körper 252.

\Sp{Zerlegung} rationaler Primzahlen in Primideale 28 ff. --- ganzer Funktionen \(\mkern-8mu\mon{p}\) 37 ff. --- der Primzahlen erster Art in Primideale 57. --- einer Funktion bezüglich einer Primzahlpotenz 59 ff. --- beliebiger Primzahlen in Primidealpotenzen 77. --- der Idealklassen im \(n^{\text{ten}}\) Ringe eines quadratischen Körpers 256 ff. --- der Klassengleichung entsprechend den Geschlechtern 371 ff.

\Sp{Zerlegungsgruppe} eines Primideals 171.

\Sp{Zerlegungskörper} 172.

\Sp{Zetafunktion} von Riemann 151, von Dedekind 155.

\Sp{Zyklische Teiler} der Klassengruppe \(\mathfrak{G}_{h}\) 334.

\Sp{Zyklus von Ecken} an einem Polygon 312.

\clearpage

\endgroup
\begingroup\EnterLanguage{en}{or}{English}{Original}\EnModtrue
\bookmark[dest=Fricke-I.en-start,level=0]{English AI translation}
\Volume{I}{1}
\DefFig{FR1_051.unnumbered}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=.24pt] (2.468,26.822)--(2.468,26.683);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=.24pt] (2.468,22.678)--(2.468,22.305);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=.24pt] (2.468,21.979)--(2.468,21.840);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair] (5.914,24.447)--(12.666,17.928);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair] (16.345,24.447)--(22.911,17.975);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair] (25.705,24.401)--(32.736,17.975);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair] (16.252,13.132)--(22.911,6.799);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair] (25.845,13.039)--(32.597,7.218);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair] (36.555,13.225)--(42.795,6.845);\endgroup
\begingroup\color[HTML]{B25813}\draw[dots,line width=.42pt,dash pattern=on 1.08pt off 1.50pt] (22.771,24.401)--(16.298,17.975);\endgroup
\begingroup\color[HTML]{B25813}\draw[dots,line width=.42pt,dash pattern=on 1.08pt off 1.50pt] (32.131,24.308)--(25.751,17.975);\endgroup
\begingroup\color[HTML]{B25813}\draw[dots,line width=.42pt,dash pattern=on 1.08pt off 1.50pt] (42.888,24.401)--(36.555,17.975);\endgroup
\begingroup\color[HTML]{B25813}\draw[dots,line width=.42pt,dash pattern=on 1.08pt off 1.50pt] (12.200,13.132)--(5.821,6.752);\endgroup
\begingroup\color[HTML]{B25813}\draw[dots,line width=.42pt,dash pattern=on 1.08pt off 1.50pt] (22.818,13.411)--(16.298,6.799);\endgroup
\begingroup\color[HTML]{B25813}\draw[dots,line width=.42pt,dash pattern=on 1.08pt off 1.50pt] (32.131,13.132)--(25.751,6.752);\endgroup
\tikzset{every node/.append style={execute at begin node={\setbox0\hbox\bgroup},execute at end node={\egroup\rlap{\pdfliteral page{/Span << /ActualText () >> BDC 1 1 1 RG 0.78 w 1 J 1 j 1 Tr}\copy0\pdfliteral page{0 Tr 0 G EMC}}\box0}}}
\node at (6.566,26.264) {$a_{11},$};
\node at (15.926,26.264) {$a_{12},$};
\node at (24.867,26.264) {$a_{13}$};
\node at (33.994,26.264) {$a_{11},$};
\node at (43.586,26.264) {$a_{12}$};
\node at (6.566,15.134) {$a_{21},$};
\node at (15.926,15.134) {$a_{22},$};
\node at (24.867,15.134) {$a_{23}$};
\node at (33.994,15.134) {$a_{21},$};
\node at (43.586,15.134) {$a_{22}$};
\node at (6.566,4.051) {$a_{31},$};
\node at (15.926,4.051) {$a_{32},$};
\node at (24.867,4.051) {$a_{33}$};
\node at (33.994,4.051) {$a_{31},$};
\node at (43.866,4.051) {$a_{32},$};}
\DefFig{FR1_093.1}{%
\draw[hair] (27.368,26.596) circle (23.759);
\draw[hair] (19.173,38.220) circle (4.279);
\draw[hair] (34.275,37.403) circle (5.035);
\draw[hair] (37.245,22.641) circle (5.693);
\draw[hair] (17.094,25.200) circle (3.955);
\draw[hair] (25.040,10.369) circle (4.367);
\fill (19.173,38.220) circle (0.409);
\fill (34.275,37.403) circle (0.409);
\fill (37.245,22.641) circle (0.409);
\fill (17.094,25.200) circle (0.409);
\fill (25.040,10.369) circle (0.409);
\tikzset{every node/.append style={execute at begin node={\setbox0\hbox\bgroup},execute at end node={\egroup\rlap{\pdfliteral page{/Span << /ActualText () >> BDC 1 1 1 RG 0.78 w 1 J 1 j 1 Tr}\copy0\pdfliteral page{0 Tr 0 G EMC}}\box0}}}
\node at (47.522,43.739) {$\mathrm{K}$};
\node at (23.406,43.644) {$\mathrm{K}_1$};
\node at (21.570,37.984) {$\scriptstyle\alpha_1$};
\node at (41.753,39.672) {$\mathrm{K}_2$};
\node at (37.095,37.166) {$\scriptstyle\alpha_2$};
\node at (45.394,24.683) {$\mathrm{K}_3$};
\node at (40.433,22.404) {$\scriptstyle\alpha_3$};
\node at (23.548,25.723) {$\mathrm{K}_4$};
\node at (19.309,24.964) {$\scriptstyle\alpha_4$};
\node at (32.060,10.687) {$\mathrm{K}_5$};
\node at (27.485,10.133) {$\scriptstyle\alpha_5$};}
\DefFig{FR1_227.2}{%
\begingroup\color[HTML]{B25813}\draw[hair] (1.643,32.537)--(63.537,10.409);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=.42pt,-{Latex[length=2.68mm,width=1.74mm]}] (23.566,24.700)--(29.646,41.707);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=.36pt,-{Latex[length=2.02mm,width=1.27mm]}] (55.457,5.174) .. controls (48.460,6.248) and (41.478,10.127) .. (36.454,15.946) .. controls (34.341,18.393) and (29.347,22.632) .. (23.566,24.700) .. controls (17.515,26.863) and (9.419,26.959) .. (2.352,24.365);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,-{Latex[length=2.54mm,width=1.60mm]}] (35.635,20.384)--(64.723,20.085);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=.26pt,-{Latex[length=1.69mm,width=1.18mm]}] (41.014,20.329) arc (-0.59009:160.32719:5.3787);\endgroup
\tikzset{every node/.append style={execute at begin node={\setbox0\hbox\bgroup},execute at end node={\egroup\rlap{\pdfliteral page{/Span << /ActualText () >> BDC 1 1 1 RG 0.78 w 1 J 1 j 1 Tr}\copy0\pdfliteral page{0 Tr 0 G EMC}}\box0}}}
\node at (7.103,32.597) {$\mathrm{t}$};
\node at (31.186,39.793) {$\mathrm{n}$};
\node at (6.773,22.531) {$k_{\varphi}$};
\node at (22.766,22.437) {$\mathrm{P}$};
\node at (32.032,32.267) {$\varPhi_{+}$};
\node at (25.588,16.604) {$\varPhi_{-}$};
\node at (40.358,26.059) {$\alpha$};}
\DefFig{FR1_234.3}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=.36pt,-{Latex[length=2.79mm,width=1.94mm]}] (2.601,32.012)--(70.219,32.012);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=.36pt,-{Latex[length=2.79mm,width=1.94mm]}] (35.606,1.466)--(35.606,63.410);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (35.606,32.012) circle (20.380);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (56.667,43.797) arc (28.29679:84.52705:23.2729);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair] (56.667,43.797) .. controls (59.485,45.158) and (61.518,45.772) .. (64.923,46.765);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair] (38.395,55.931) .. controls (38.396,59.816) and (38.348,61.707) .. (37.403,65.065);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (56.667,43.797) .. controls (53.669,42.273) and (50.264,40.240) .. (46.954,37.214);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy,-{Latex[length=3.31mm,width=2.03mm]}] (38.395,55.931) .. controls (38.207,51.163) and (37.450,47.238) .. (36.126,43.692);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (14.983,44.263) arc (149.02840:206.77439:24.1640);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair] (14.983,44.263) .. controls (12.862,46.245) and (11.112,47.475) .. (9.504,49.933);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair] (14.129,20.942) .. controls (11.727,19.529) and (9.883,17.874) .. (7.849,16.030);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (14.983,44.263) .. controls (17.685,41.658) and (21.373,39.720) .. (25.723,38.490);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy,-{Latex[length=3.31mm,width=2.03mm]}] (14.129,20.942) .. controls (17.543,22.933) and (21.231,24.683) .. (25.345,25.771);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (34.045,7.845) arc (-93.50188:-30.89769:24.3744);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=.29pt,dash pattern=on 3.8pt off 2.45pt] (34.045,7.845) .. controls (33.998,6.194) and (33.998,4.019) .. (33.856,2.601);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair] (56.449,19.657) .. controls (59.911,18.489) and (61.944,17.685) .. (64.781,15.935);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (34.045,7.845) .. controls (34.045,11.821) and (34.282,15.935) .. (34.991,20.191);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy,-{Latex[length=3.31mm,width=2.03mm]}] (56.449,19.657) .. controls (52.203,21.278) and (48.704,22.981) .. (45.772,25.250);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy] (49.637,55.727) arc (59.95581:118.63805:27.9203);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair] (49.637,55.727) .. controls (50.501,57.452) and (51.116,59.296) .. (51.636,60.573);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair] (22.277,56.063) .. controls (20.947,57.830) and (20.144,58.350) .. (19.009,59.721);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy] (49.637,55.727) .. controls (47.096,50.501) and (45.110,46.292) .. (41.327,42.510);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy,-{Latex[length=3.31mm,width=2.03mm]}] (22.277,56.063) .. controls (25.723,51.919) and (27.426,47.049) .. (29.081,42.179);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy] (8.214,30.356) arc (-176.83517:-123.28207:27.5656);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair] (8.214,30.356) .. controls (6.053,30.074) and (4.445,29.743) .. (2.790,29.412);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair] (20.611,8.834) .. controls (19.765,7.566) and (18.441,6.053) .. (17.543,4.918);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy] (8.214,30.356) .. controls (13.760,30.925) and (18.772,31.019) .. (24.021,30.783);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy,-{Latex[length=3.31mm,width=2.03mm]}] (20.611,8.834) .. controls (24.163,12.862) and (26.953,17.117) .. (29.412,20.947);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy] (48.760,7.785) arc (-61.74319:-7.11920:27.5167);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair] (48.760,7.785) .. controls (49.224,6.478) and (49.602,4.492) .. (49.933,3.688);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair] (63.038,28.613) .. controls (64.734,28.513) and (67.003,28.182) .. (68.706,27.898);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy] (48.760,7.785) .. controls (46.907,13.240) and (44.732,17.117) .. (41.375,21.231);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy,-{Latex[length=3.31mm,width=2.03mm]}] (63.038,28.613) .. controls (57.452,29.553) and (52.629,29.884) .. (47.806,29.412);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (55.291,37.287) circle (0.468);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (50.017,46.423) circle (0.468);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (40.881,51.698) circle (0.468);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (30.331,51.698) circle (0.468);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (21.195,46.423) circle (0.468);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (15.920,37.287) circle (0.468);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (15.920,26.737) circle (0.468);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (21.195,17.601) circle (0.468);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (30.331,12.327) circle (0.468);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (40.881,12.327) circle (0.468);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (50.017,17.601) circle (0.468);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (55.291,26.737) circle (0.468);\endgroup
\tikzset{every node/.append style={execute at begin node={\setbox0\hbox\bgroup},execute at end node={\egroup\rlap{\pdfliteral page{/Span << /ActualText () >> BDC 1 1 1 RG 0.78 w 1 J 1 j 1 Tr}\copy0\pdfliteral page{0 Tr 0 G EMC}}\box0}}}
\node at (54.473,51.116) {$\varphi$};
\node at (9.930,38.916) {$\varphi$};
\node at (41.611,6.147) {$\varphi$};
\node at (42.841,61.140) {$\psi$};
\node at (10.166,15.793) {$\psi$};
\node at (60.525,14.942) {$\psi$};
\node at (52.345,36.552) {$\scriptstyle \vartheta_0$};
\node at (47.900,43.786) {$\scriptstyle 3\vartheta_0$};
\node at (40.996,48.562) {$\scriptstyle 5\vartheta_0$};
\node at (51.021,26.480) {$\scriptstyle 23\vartheta_0$};}
\DefFig{FR1_242.4}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=.48pt,-{Latex[length=2.61mm,width=1.71mm]}] (3.231,13.875)--(56.688,13.875);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=.42pt,-{Latex[length=2.61mm,width=1.71mm]}] (10.359,2.851)--(10.359,25.564);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dots,line width=.72pt,dash pattern=on 1.25pt off 3.02pt] (17.177,13.875)--(17.177,6.605);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dots,line width=.72pt,dash pattern=on 1.25pt off 3.02pt] (46.804,13.875)--(46.804,24.899);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=.38pt] (17.177,6.605)--(46.804,24.899);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=.38pt,-{Latex[length=2.57mm,width=1.66mm]}] (46.804,24.899)--(37.301,8.125);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=.5pt] (17.177,6.605) .. controls (22.550,7.389) and (35.709,10.882) .. (46.804,24.899);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (17.177,6.605) circle (0.428);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (46.804,24.899) circle (0.428);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (10.359,19.862) circle (0.314);\endgroup
\tikzset{every node/.append style={execute at begin node={\setbox0\hbox\bgroup},execute at end node={\egroup\rlap{\pdfliteral page{/Span << /ActualText () >> BDC 1 1 1 RG 0.78 w 1 J 1 j 1 Tr}\copy0\pdfliteral page{0 Tr 0 G EMC}}\box0}}}
\node at (58.446,13.685) {$\mathrm{X}$};
\node at (12.972,25.089) {$\mathrm{Y}$};
\node at (17.914,16.061) {$\beta$};
\node at (27.750,16.536) {$\beta_1$};
\node at (35.970,12.307) {$\alpha$};
\node at (42.100,11.547) {$\gamma_1$};
\node at (46.994,11.974) {$\gamma$};}

\selectlanguage{english}\frenchspacing
\clearpage\AtKey{\Here-1}\BookStart{Volume I\\ General Theory of Algebraic Equations}{I. General Theory of Algebraic Equations (1924)}
\UnitStart{V}{PREFACE}{Preface}
\Source{Braunschweig: Vieweg, 1924, pp.~III--IV}
\PaperTitle{\NFolio{FR1}{III}Preface.}
The brief sketch of \Sp{Galois}'s theory of equations that I attempted some four years ago in the introduction to the second volume of my book ``Die elliptischen Funktionen und ihre Anwendungen''\Qm{1}\Qt{1}{``The Elliptic Functions and Their Applications''} left me with the wish to give a full account of this admirable creation of the mathematics of the last century. My thoughts took firmer shape when, some 2 years ago, the publishers Friedr. Vieweg \& Sohn informed me that the well-known three-volume work by \Sp{Heinrich Weber}, ``Lehrbuch der Algebra''\Qm{2}\Qt{2}{``Textbook of Algebra''}, was out of print. Among the more recent textbooks of algebra I have always had a particular regard for this book, whose proofs I helped read when the first edition was in press, though I cannot deny that, from the standpoint of a ``textbook'' of algebra, it would have seemed wiser to me to follow \Sp{Dedekind}'s fundamental ideas more purely and more closely.

After considerable thought I drew up the plan for the present work, likewise to run to three volumes. In the first volume the reader will often notice the influence of \Sp{Weber}'s book. Though this will hardly be true to the same extent of the volumes to follow, in memory of \Sp{Heinrich Weber}, a person worthy of the greatest respect, and in gratitude for all that his book has taught me, I had no hesitation in including \Sp{Weber}'s name in the title of the present work.

The first volume, now complete, gives the foundations of the theory of algebraic equations, including \Sp{Galois}'s theory. It closes with a theory of ``algebraically solvable'' equations, which we treat with some degree of completeness, at least when the degree is a prime number. The second volume turns to the equations of lowest degree that can no longer be solved ``algebraically.'' Here we are concerned in particular with those \NFolio{FR1}{IV}equations whose groups can be represented by binary and ternary substitutions. We come to the field that \Sp{Klein}'s algebraic investigations have developed so richly and in so many directions. I should be going against my own tradition if I did not shape the arguments of the second volume to suit \Sp{Klein}'s geometric way of thinking. They will be no less faithful to \Sp{Dedekind}'s fundamental ideas for that. For the geometric methods are only a way of ``clothing'' algebraic investigations, a way that on the one hand has great heuristic value and on the other makes it very much easier for many readers to grasp the subject. The third volume is to treat the theory of algebraic numbers on the foundations laid by \Sp{Dedekind}. The account is to serve a special purpose, namely to give as self-contained a treatment as possible of the much disputed field of the class equations of the complex multiplication of elliptic functions.

I am much obliged to Miss Prof. Dr. E. \Sp{Noether} in Göttingen for a detailed communication by letter last November. To the interesting discussion in that letter I owe the note on the recent development of the theory of fields which I added on \Go{en-f-FR1-354}{page 354} in proof. My very special thanks are due also to the publishers and printers Friedr. Vieweg \& Sohn Akt.-Ges. for the exemplary way in which they have produced the book and for their most welcome readiness to meet my wishes in the course of its production.

\Sp{Braunschweig}, January 3, 1924.

\Right{\textbf{Robert Fricke.}}
\selectlanguage{english}\frenchspacing
\UnitStart{E}{INTRODUCTION}{Introduction}
\Source{Braunschweig: Vieweg, 1924, pp.~1--3}
\PaperTitle{\NFolio{FR1}{1}Introduction.}
As for the numbers we will use in the algebraic developments that follow, we assume a knowledge of the methods and theorems of elementary mathematics. Though we will make extensive use of geometric illustrations and arguments, we nevertheless take all the fundamental definitions as given in arithmetical form. Here we follow the well-known work of R. \Sp{Dedekind}, ``Stetigkeit und irrationale Zahlen''\Qm{3}\Qt{3}{``Continuity and Irrational Numbers''}\Fn{Braunschweig, 1872.}. Still, without any pretense to completeness, we may bring together a few reminders in this introduction.

The first concept that arithmetic creates is that of ``how many.'' It leads to the sequence of ``\emph{natural numbers}'' \(1\), \(2\), \(3\), \(4\), \(\cdots\), which extends without limit to the right. In this sequence each number is greater than every number to its left and less than every number to its right. In the system of natural numbers we can add and multiply without restriction, by which we mean that the result of the operation is again a natural number. But we can subtract only when the minuend is greater than the subtrahend. To make subtraction possible without restriction as well, we create the concept of the number \(0\) and of the numbers \(-1\), \(-2\), \(-3\), \(-4\), \(\cdots\). The sequence \(\cdots\), \(-4\), \(-3\), \(-2\), \(-1\), \(0\), \(1\), \(2\), \(3\), \(4\), \(\cdots\), extending without limit to the left and right, gives us the ``\emph{rational integers}.'' In this system the ``natural numbers'' are the ``\emph{positive}'' rational integers and, by contrast, \(\cdots\), \(-4\), \(-3\), \(-2\), \(-1\) the ``\emph{negative}'' ones. If we include the number \(0\), we call \(0\), \(1\), \(2\), \(3\), \(4\), \(\cdots\) the ``\emph{nonnegative}'' rational integers and \(\cdots\), \(-4\), \(-3\), \(-2\), \(-1\), \(0\) the ``\emph{nonpositive}'' ones. We use the terms ``greater'' and ``less'' in the relative sense, that is, taking account of the sign. Thus each number of the sequence \(\cdots\), \(-4\), \(-3\), \(-2\), \(-1\), \(0\), \(1\), \(2\), \(3\), \(4\), \(\cdots\) is greater than every number to its left and less than every number to its right.

We are familiar with the interpretation of the numbers in question by points on a straight line, which we imagine running parallel to the lines of the present text and call the ``\emph{number line}.'' Points are marked at equal intervals on the number line. From the ``\emph{origin},'' which corresponds to the number \(0\), \NFolio{FR1}{2}we have to the right the points representing the numbers \(1\), \(2\), \(3\), \(4\), \(\cdots\) and to the left those representing the numbers \(-1\), \(-2\), \(-3\), \(-4\), \(\cdots\).

In the system of rational integers we can divide only when the dividend is a multiple of the divisor. We then call the divisor a ``\emph{divisor}'' of the dividend. We assume the elementary theorems on prime numbers, on the decomposition of natural numbers into their prime divisors or prime factors, and on the greatest common divisor and least common multiple of several natural numbers.

If we are to divide without restriction, we must extend the domain of numbers once again. By admitting all positive and negative ``\emph{rational fractions}'' we arrive at the system of all ``\emph{rational numbers}.'' If the rational integer \(a\) is no multiple of the natural number \(b\), divide the segment from the origin of the number line to the point representing the number \(a\) into \(b\) equal parts and take the point of division nearest the origin to represent the rational number \(\frac{a}{b}\). The rational numbers can be ordered by size, and just as with the rational integers this order agrees with the positions of the points representing them on the number line and can be described as it was there. In the system of rational numbers the ``\emph{rational operations}'' (addition through division) can be performed without restriction, with the sole exception of division by the number \(0\). These operations have simple geometric interpretations in terms of the representative points on the number line.

For short we call the points representing the rational numbers the ``\emph{rational points}'' of the number line. These rational points cover the number line ``\emph{everywhere densely},'' that is, one cannot find an interval of nonvanishing length on the number line free of rational points. But it was noticed early on that simple geometric constructions give points on the number line that are not rational and are accordingly called ``\emph{irrational}.'' Closer study even shows that such irrational points are to be found in every interval of nonvanishing length on the number line.

In the work cited above \Sp{Dedekind} sketched a theory of irrational numbers distinguished above all by its precision. By a ``\emph{cut}'' in the system of rational numbers \Sp{Dedekind} understands a distribution of all rational numbers between two systems \(\mathfrak{A}\) and \(\mathfrak{B}\) such that every number \(\alpha\) of the first system is less than every number \(\beta\) of the second. To make such a cut we may first take a rational number \(c\) and regard all rational numbers that are \(> c\) as numbers \(\beta\) and all that are \(< c\) as numbers \(\alpha\), assigning \(c\) itself either to the system \(\mathfrak{A}\) or to the system \(\mathfrak{B}\). In general, to make a cut we need follow only this rule \NFolio{FR1}{3}in distributing all the rational numbers: A rational number less than a number \(\alpha\) already assigned goes to the system \(\mathfrak{A}\), and a rational number greater than a number \(\beta\) already assigned must go to the system \(\mathfrak{B}\), while for every rational number for which neither is the case the choice of system remains open. If now, for a particular cut, either the system \(\mathfrak{A}\) has a least upper bound \(c\) that belongs to the system itself or the system \(\mathfrak{B}\) has such a greatest lower bound, we are back at the definition of a cut by means of a rational number \(c\). A cut for which this is not so serves \Sp{Dedekind} as the definition of a particular irrational number. By extending the system of rational numbers to include all the irrational numbers to be defined in this way, we arrive at the ``\emph{system of real numbers}.''

All the real numbers, too, can be ordered by size. If we replace the rational numbers as well by their cuts, we must develop a method of calculating with cuts in place of calculating with numbers. It turns out that in this system we can always perform the rational operations (except for division by \(0\)) and also extract roots (except those of even degree of negative numbers).

Geometrically, all the points of the number line together represent the system of real numbers. We think of this line as a ``\emph{continuous}'' sequence of points. One of the main achievements of the work of \Sp{Dedekind} cited above is a purely conceptual definition of the corresponding \emph{continuity of the system of real numbers}. He extends the formation of cuts, so far confined to the rational numbers, to the system of all real numbers and shows that this leads to no further extension of the number system. According to \Sp{Dedekind} the system of real numbers is continuous in the sense that every cut possible in this system merely defines, once again, a number already contained in the system itself.

To extract roots of even degree of negative real numbers we need one last extension. In the familiar way we arrive at the ``\emph{system of complex numbers},'' which we write in the form \(a+ib\), where \(a\) and \(b\) are real numbers and \(i=\sqrt{-1}\) is the imaginary unit. We assume the concepts of the absolute value \(|a+ib|\), of pairs of complex conjugate numbers, etc., to be familiar. In the system of complex numbers we can perform the ``\emph{algebraic operations}'' (rational operations and extraction of roots) without restriction, with the sole exception of division by the number \(0\). For the geometric interpretation of complex numbers we use, as usual, the points of a plane, which we call the ``\emph{number plane}'' and in which the individual operations then have their visual interpretation.

\selectlanguage{english}\frenchspacing
\clearpage\VolumeStart{1.1}{Part One. Fundamental Developments}
\UnitStart{1.1}{PART ONE, CHAPTER 1}{1.1. Rational Functions}
\Source{Braunschweig: Vieweg, 1924, pp.~4--47}
\PaperTitle{\NFolio{FR1}{4}Chapter One.\NL Rational Functions.}
\Head{\SecKey{1.1-s1}\HeadMark{1.1-h16}{§ 1. Polynomials}§ 1. Polynomials.}
We usually arrange a polynomial, or rational integral function, of one variable in descending powers of the variable and write it in the following or some similar way:
\[\EqKey{en-eq-17-1}f(x)=a_0x^{n}+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_{n-1}x+a_n.\tag{1}\]
The \(a_0\), \(a_1\), \(a_2\), \(\cdots\), \(a_n\), the coefficients of the polynomial \(f(x)\), are constants belonging to the system of complex numbers. Depending on the subject of our inquiry, we may perhaps restrict them to the system of real numbers, to that of rational numbers or to that of integers. For the present we assume that the \(a_0\), \(a_1\), \(a_2\), \(\cdots\), \(a_n\) are arbitrary complex constants. We think of \(x\), too, as an unrestricted complex variable, without ruling out restrictions of any kind on \(x\) later on.

We take the coefficient \(a_0\) of the highest term to be different from \(0\). The natural number \(n\) gives the ``\emph{degree}'' of the function. It is convenient to admit the case \(n=0\) as well and to regard a constant \(a_0\) different from \(0\) as a polynomial ``\emph{of degree zero}.'' In this last case we can admit the further possibility \(a_0=0\) and would then come to the polynomial that ``\emph{vanishes identically},'' which stands by itself.

Adding two or more polynomials gives another polynomial, and so does subtracting two or multiplying two or more such functions. If we multiply the function \Go{en-eq-17-1}{(1)} of degree \(n\) by the function \(g(x)=b_0x^{m}+b_1x^{m-1}+\cdots\) of degree \(m\), the product has degree \((m+n)\):
\[f(x)\cdot g(x)=c_0x^{m+n}+c_1x^{m+n-1}+c_2x^{m+n-2}+\cdots+c_{m+n}\]
where the coefficients are given by
\[c_0=a_0b_0,\quad c_1=a_0b_1+a_1b_0,\quad c_2=a_0b_2+a_1b_1+a_2b_0,\quad \cdots.\]
In general we may write
\[\EqKey{en-eq-19-2}c_{\nu}=a_0b_{\nu}+a_1b_{\nu-1}+a_2b_{\nu-2}+\cdots+a_{\nu}b_0,\quad \nu=0,1,2,\cdots,m+n\tag{2}\]
\NFolio{FR1}{5}where we must put all the \(a\) with indices \(> n\) equal to \(0\), and likewise all the \(b\) with indices \(> m\). For products of two polynomials the ``commutative law'' \(f(x)\cdot g(x)=g(x)\cdot f(x)\) follows from \Go{en-eq-19-2}{(2)}. In general, it is easy to show that the elementary rules of algebra hold for calculations with polynomials \(f(x)\), \(g(x)\), \(h(x)\), \(\cdots\), for example:
\[f+g=g+f,\quad f\cdot g=g\cdot f,\quad (f\cdot g)\cdot h=f\cdot(g\cdot h),\quad (f+g)h=f\cdot h+g\cdot h.\]

We note one more theorem in particular: \emph{If the functions \(f(x)\), \(g(x)\), \(h(x)\), \(\cdots\) to be multiplied all have leading coefficient \(1\), the same holds for the product.} Please bear in mind that in equations of this kind between functions the ``equality'' of two functions means their ``identity.'' Thus we count two polynomials as equal only when, properly arranged, they have equal coefficients for equal powers of the variable.

The preceding considerations carry over easily to polynomials in several variables \(x\), \(y\), \(z\), \(\cdots\). Such functions have the form
\[\EqKey{en-eq-21-3}f(x,y,z,\cdots)=\sum_{\lambda,\mu,\nu,\cdots}a_{\lambda,\mu,\nu,\cdots}x^{\lambda}y^{\mu}z^{\nu}\cdots\tag{3}\]
where the sum extends over a number of combinations of nonnegative integers \(\lambda\), \(\mu\), \(\nu\), \(\cdots\) and the rest of the notation is easy to understand.

\Head{\SecKey{1.1-s2}\HeadMark{1.1-h22}{§ 2. Gauss’s Theorem and a Generalization}§ 2. Gauss's Theorem and a Generalization\Fn{Cf. ``Disquisitiones arithmeticae''\Qm{4}, Art. 42.}\Qt{4}{``Arithmetical Investigations''}.}
Let the two functions \(f(x)\) and \(g(x)\) that we have just multiplied together now have rational integers \(a_0\), \(a_1\), \(\cdots\) and \(b_0\), \(b_1\), \(\cdots\) as coefficients. We call such a function \emph{primitive} if the integer coefficients have no common divisor\Fn{That is, of course, no common divisor that is \(>1\).}, otherwise \emph{imprimitive}. We have the theorem: \emph{The product of two primitive functions is always itself a primitive function.}

It is clear from rule \Go{en-eq-19-2}{(2)} of \Go{en-1.1-s1}{§ 1} that the product of the two functions \(f(x)\) and \(g(x)\) again has integer coefficients \(c_0\), \(c_1\), \(c_2\), \(\cdots\) \(c_{m+n}\). Now if the product were imprimitive, there would have to be a prime number \(p\)\Fn{It is convenient to leave the number \(1\) out of the list of primes.} dividing all the coefficients \(c_0\), \(c_1\), \(\cdots\), \(c_{m+n}\). Since \(f(x)\) and \(g(x)\) are primitive, among the coefficients \(a_0\), \(a_1\), \(a_2\), \(\cdots\), \(a_n\) there is a first one, \(a_r\), that is not divisible by \(p\), and likewise among the \(b_0\), \(b_1\), \(b_2\), \(\cdots\), \(b_m\) a first one, \(b_s\), of which the same is true. We now arrange equation \Go{en-eq-19-2}{(2)} of \Go{en-1.1-s1}{§ 1} for \(\nu=r+s\) as follows:
\[\EqKey{en-eq-24-1}\begin{aligned}c_{r+s}=a_rb_s&+a_{r-1}b_{s+1}+a_{r-2}b_{s+2}+\cdots\\&+a_{r+1}b_{s-1}+a_{r+2}b_{s-2}+\cdots.\end{aligned}\tag{1}\]

\NFolio{FR1}{6}Then \(a_rb_s\) is not divisible by \(p\), while all the other terms on the right have the divisor \(p\), since \(p\) divides \(a_{r-1}\), \(a_{r-2}\), \(\cdots\) and \(b_{s-1}\), \(b_{s-2}\), \(\cdots\). Hence \(c_{r+s}\) is not divisible by \(p\), contrary to the assumption that the product is imprimitive. The theorem as stated is therefore correct.

We call the greatest common divisor of an imprimitive function the \emph{divisor of the function}. In keeping with this terminology we may describe primitive functions as those with divisor \(1\). Each of our functions can then be written as the product of its divisor and a primitive function. But we can cast our theorem in a somewhat more general form: \emph{The divisor of the product of two functions \(f(x)\) and \(g(x)\) equals the product of the divisors of \(f(x)\) and \(g(x)\).}

\Sp{Gauss} states the theorem as follows: \emph{If}
\[\left\{\begin{aligned}\varphi(x)&=x^{n}+\alpha_1x^{n-1}+\alpha_2x^{n-2}+\cdots+\alpha_n,\\ \psi(x)&=x^{m}+\beta_1x^{m-1}+\beta_2x^{m-2}+\cdots+\beta_m\end{aligned}\right.\tag{2}\]
\emph{are two functions with rational coefficients \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\beta_m\), then the product}
\[\varphi(x)\cdot\psi(x)=x^{m+n}+\gamma_1x^{m+n-1}+\gamma_2x^{m+n-2}+\cdots+\gamma_{m+n}\]
\emph{has integer coefficients \(\gamma_1\), \(\gamma_2\), \(\cdots\), \(\gamma_{m+n}\) throughout only if the \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\beta_m\) are all integers as well.} For suppose we have reduced the rational fractions \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\beta_m\) to lowest terms, and write \(a\) for the least common denominator of \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) and \(b\) for that of \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_m\). Then \(f(x)=a\varphi(x)\) and \(g(x)=b\psi(x)\) are primitive functions, and so the product \(f(x)\cdot g(x)=ab\varphi(x)\psi(x)\) is primitive too. If now the \(\gamma_1\), \(\gamma_2\), \(\cdots\), \(\gamma_{m+n}\) are all integers, then \(a\cdot b\) divides the divisor \(1\) of this product, so that \(a=1\) and \(b=1\). But this means that the \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\beta_m\) too are all integers.

The preceding considerations carry over to functions of several variables. We suppose a function of this kind, \Go{en-eq-21-3}{(3)} on \Go{en-f-FR1-5}{p. 5}, to be arranged at least to the extent that terms with the same combination \(\lambda\), \(\mu\), \(\nu\), \(\cdots\) have always been collected. If the coefficients \(a_{\lambda,\mu,\nu,\cdots}\) are all integers, we again call their greatest common divisor the \emph{divisor of the function}. We do not exclude the case of the divisor \(1\) and again call the function \emph{primitive} in this case, otherwise \emph{imprimitive}. If the product of two primitive functions is itself primitive, it is easy to deduce from this, as above, the somewhat more general theorem: \emph{When we multiply two polynomials \(f(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\), \(g(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\) in several variables, too, the divisor of the product equals the product of the divisors of the factors.}

The proof is by mathematical induction. Suppose the statements hold for functions of \(k\) variables. We can then prove them for two functions \(f\) and \(g\) of \((k+1)\) variables as well. We arrange these functions in descending powers of \(x\):
\[\begin{aligned}f(x,y,z,\cdots)&=a_0x^{n}+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n,\\ g(x,y,z,\cdots)&=b_0x^{m}+b_1x^{m-1}+b_2x^{m-2}+\cdots+b_m,\end{aligned}\]
\NFolio{FR1}{7}where the \(a_0\), \(a_1\), \(\cdots\), \(b_m\) are now functions of \(k\) variables \(y\), \(z\), \(\cdots\), for which the theorem already holds. We arrange the product \(f\cdot g\) in the same way, so that rule \Go{en-eq-24-1}{(1)} above applies to its coefficients. The rest of the argument runs exactly as before. The only change, easy enough to understand, is that we now ask whether a prime number \(p\) divides a function where before we asked whether it divides a number. In \Go{en-eq-24-1}{(1)} all the products \(a_{r-1}b_{s+1}\), \(a_{r-2}b_{s+2}\), \(\cdots\), \(a_{r+1}b_{s-1}\), \(\cdots\) will indeed be divisible by \(p\), but by hypothesis the divisor of \(a_rb_s\) does not contain the prime factor \(p\).

It is immediately clear that we can extend the last theorem to products of a finite number of functions \(f(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\), \(g(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\), \(h(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\), \(\cdots\) with integer coefficients. Let us mention one corollary in particular: \emph{The product of a number of polynomials \(f(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\), \(g(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\), \(\cdots\) with integer coefficients equals \(0\) only if one of the factors equals \(0\)}\Fn{Recall that the ``equality'' of functions means their ``identity.''}. For if the product equals \(0\), every prime number \(p\) divides it, which by our theorem is impossible if none of the factors equals \(0\).

\Head{\SecKey{1.1-s3}\HeadMark{1.1-h31}{§ 3. Dividing One Polynomial by Another}§ 3. Dividing One Polynomial by Another.}
We return to polynomials of one variable with arbitrary complex coefficients and take two functions
\[\EqKey{en-eq-32-1}\left\{\begin{aligned}f(x)&=a_0x^{m}+a_1x^{m-1}+a_2x^{m-2}+\cdots+a_m,\\ \varphi(x)&=b_0x^{n}+b_1x^{n-1}+b_2x^{n-2}+\cdots+b_n\end{aligned}\right.\tag{1}\]
of which we are to divide the first by the second. If the degree \(m\) of the dividend \(f(x)\) is no smaller than the degree \(n\) of the divisor \(\varphi(x)\), elementary mathematics teaches us a procedure modeled on the division of numbers in decimal notation. It leads to a quotient \(g(x)\) and a remainder \(h(x)\), and the result takes the form
\[\EqKey{en-eq-32-2}\frac{f(x)}{\varphi(x)}=g(x)+\frac{h(x)}{\varphi(x)},\quad f(x)=g(x)\cdot\varphi(x)+h(x).\tag{2}\]
The quotient \(g(x)\) is a polynomial of degree \((m-n)\):
\[\EqKey{en-eq-32-3}\left\{\begin{aligned}g(x)=\frac{a_0}{b_0}x^{m-n}&+\frac{a_1b_0-a_0b_1}{b_0^{2}}x^{m-n-1}\\&+\frac{a_2b_0^{2}-a_1b_0b_1+a_0(b_1^{2}-b_0b_2)}{b_0^{3}}x^{m-n-2}+\cdots,\end{aligned}\right.\tag{3}\]
and the remainder \(h(x)\) is a polynomial of degree \(< n\).

The coefficients of \(g(x)\) and \(h(x)\) follow by rational operations from the coefficients of the functions \Go{en-eq-32-1}{(1)}. Only powers of \(b_0\) occur in the denominators of the expressions in question, and the exponent is at most \((m-n+1)\). This highest exponent, however, \NFolio{FR1}{8}falls by as many units as there are terms that drop out of \Go{en-eq-32-3}{(3)} because their coefficients vanish. If \(b_0=1\), we can calculate the coefficients of \(g(x)\) and \(h(x)\) from those of the functions \Go{en-eq-32-1}{(1)} by addition, subtraction and multiplication alone.

If, for example, we divide the cubic polynomial
\[f(x)=a_0x^{3}+a_1x^{2}+a_2x+a_3\tag{4}\]
by its derivative
\[f'(x)=3a_0x^{2}+2a_1x+a_2\tag{5}\]
we find for the quotient and remainder
\[\EqKey{en-eq-34-6}g(x)=\frac{1}{3}x+\frac{a_1}{9a_0},\quad h(x)=\frac{6a_0a_2-2a_1^{2}}{9a_0}x+\frac{9a_0a_3-a_1a_2}{9a_0}.\tag{6}\]

\Head{\SecKey{1.1-s4}\HeadMark{1.1-h35}{§ 4. Division by a Linear Function}§ 4. Division by a Linear Function.}
Let us now divide the function \(f(x)\) given in \Go{en-eq-17-1}{(1)}, \Go{en-f-FR1-4}{p. 4}, by the function of the first degree or \emph{linear function} \((x-\alpha)\). The quotient \(g(x)\) has degree \((n-1)\) and the remainder \(h(x)\) degree \(0\), that is, it is a quantity \(c\) independent of \(x\). Thus we have
\[\EqKey{en-eq-36-1}f(x)=(x-\alpha)g(x)+c.\tag{1}\]
If we use the notation
\[g(x)=b_0x^{n-1}+b_1x^{n-2}+b_2x^{n-3}+\cdots+b_{n-1}\tag{2}\]
for \(g(x)\), we can expand the right side of equation \Go{en-eq-36-1}{(1)} and write it as follows:
\[\begin{aligned}f(x)=b_0x^{n}+(b_1-\alpha b_0)x^{n-1}&+(b_2-\alpha b_1)x^{n-2}+(b_3-\alpha b_2)x^{n-3}+\cdots\\&\cdots+(b_{n-1}-\alpha b_{n-2})x+(c-\alpha b_{n-1}).\end{aligned}\]
Comparison with expression \Go{en-eq-17-1}{(1)} on \Go{en-f-FR1-4}{p. 4} for \(f(x)\) gives
\[\EqKey{en-eq-36-3}\begin{gathered}b_0=a_0,\quad b_1-\alpha b_0=a_1,\quad b_2-\alpha b_1=a_2,\quad \cdots,\\ b_{n-1}-\alpha b_{n-2}=a_{n-1},\quad c-\alpha b_{n-1}=a_n,\end{gathered}\tag{3}\]
from which we find the following expressions for the coefficients of \(g(x)\) and for the remainder \(c\):
\[\EqKey{en-eq-36-4}\left\{\begin{aligned}b_0&=a_0,\quad b_1=a_0\alpha+a_1,\quad b_2=a_0\alpha^{2}+a_1\alpha+a_2,\quad \cdots,\\ b_{n-1}&=a_0\alpha^{n-1}+a_1\alpha^{n-2}+a_2\alpha^{n-3}+\cdots+a_{n-1},\\ c&=a_0\alpha^{n}+a_1\alpha^{n-1}+a_2\alpha^{n-2}+\cdots+a_{n-1}\alpha+a_n=f(\alpha).\end{aligned}\right.\tag{4}\]
In particular, then, \(c\) is the value of the function \(f(x)\) for \(x=\alpha\), so that from \Go{en-eq-36-1}{(1)} we conclude
\[\EqKey{en-eq-36-5}\frac{f(x)-f(\alpha)}{x-\alpha}=g(x).\tag{5}\]

\NFolio{FR1}{9}Now let \(a_0=1\) in particular. Following the right sides of the first \(n\) equations \Go{en-eq-36-4}{(4)}, we define the \(n\) functions
\[\EqKey{en-eq-37-6}\left\{\begin{aligned}f_0(x)&=1,\quad f_1(x)=x+a_1,\quad f_2(x)=x^{2}+a_1x+a_2,\\ f_3(x)&=x^{3}+a_1x^{2}+a_2x+a_3,\quad \cdots,\\ f_{n-1}(x)&=x^{n-1}+a_1x^{n-2}+a_2x^{n-3}+\cdots+a_{n-1},\end{aligned}\right.\tag{6}\]
which we will use later and which, in accordance with equations \Go{en-eq-36-3}{(3)}, satisfy the recurrence formula
\[f_{\nu}(x)-xf_{\nu-1}(x)=a_{\nu},\quad \nu=1,2,\cdots,n-1.\tag{7}\]
If we solve equations \Go{en-eq-37-6}{(6)} for the powers \(x^{0}=1\), \(x\), \(x^{2}\), \(\cdots\), \(x^{n-1}\) of \(x\) that occur on the right, we find for these powers the expressions
\[\EqKey{en-eq-37-8}\left\{\begin{aligned}1&=f_0,\quad x=f_1-a_1f_0,\quad x^{2}=f_2-a_1f_1+(a_1^{2}-a_2)f_0,\\ x^{3}&=f_3-a_1f_2+(a_1^{2}-a_2)f_1+(2a_1a_2-a_1^{3}-a_3)f_0,\quad \cdots,\end{aligned}\right.\tag{8}\]
which are linear and homogeneous in \(f_0(x)\), \(f_1(x)\), \(\cdots\), \(f_{n-1}(x)\), with coefficients that we can calculate from \(a_1\), \(a_2\), \(\cdots\), \(a_{n-1}\) by addition, subtraction and multiplication. For brevity we have left out the arguments \(x\) of the functions \(f_{\nu}(x)\) in \Go{en-eq-37-8}{(8)}. By \Go{en-eq-37-8}{(8)} we can write any polynomial \(h(x)\) of degree at most \((n-1)\) in the form
\[\EqKey{en-eq-37-9}h(x)=\beta_0f_0(x)+\beta_1f_1(x)+\cdots+\beta_{n-1}f_{n-1}(x)\tag{9}\]
where the \(\beta\) are linear in the coefficients of \(h(x)\) and can be calculated from the \(a\) by addition, subtraction and multiplication.

Let us add a few remarks on \emph{fractional rational functions}, or simply \emph{rational functions}. We can always write such a function \(R(x)\) as the quotient of two polynomials \(F(x)\) and \(f(x)\). For the function \(f(x)\) in the denominator we keep to the form \Go{en-eq-17-1}{(1)} on \Go{en-f-FR1-4}{p. 4} and may put \(a_0=1\) without loss of generality. If the degree \(m\) of the numerator \(F(x)\) of the function \(R(x)\) is less than the degree \(n\) of the denominator \(f(x)\), we call \(R(x)\) a \emph{proper fraction}, otherwise an \emph{improper fraction}. To an improper fraction \(R(x)\) we can apply the division procedure of \Go{en-1.1-s3}{§ 3}, which gives us the representation
\[R(x)=\frac{F(x)}{f(x)}=g(x)+\frac{h(x)}{f(x)}\tag{10}\]
where the quotient \(g(x)\) is a polynomial of degree \((m-n)\) and the remainder \(h(x)\) a polynomial of degree at most \((n-1)\). \emph{Thus we can always write an improper fraction \(R(x)\) as the sum of a polynomial and a proper fraction.}

Applying the representation \Go{en-eq-37-9}{(9)} to the function \(h(x)\), we find for \(F(x)\) the equation
\[F(x)=g(x)f(x)+\beta_0f_0(x)+\beta_1f_1(x)+\cdots+\beta_{n-1}f_{n-1}(x).\tag{11}\]
We recognize in this equation the generalization of equation \Go{en-eq-37-9}{(9)} to functions \(F(x)\) of arbitrary degree.

\NFolio{FR1}{10}\Head{\SecKey{1.1-s5}\HeadMark{1.1-h40}{§ 5. Divisibility of Polynomials}§ 5. Divisibility of Polynomials.}
We return to the functions \Go{en-eq-32-1}{(1)} on \Go{en-f-FR1-7}{p. 7} and to equation \Go{en-eq-32-2}{(2)} on the same page. The remainder \(h(x)\) has degree at most \((n-1)\), but it may also have any lower degree or be the function that vanishes identically (cf. \Go{en-f-FR1-4}{p. 4}). In this last case we say that \(f(x)\) is \emph{divisible by \(\varphi(x)\)} and call \(\varphi(x)\) \emph{a divisor of \(f(x)\)}. Thus by \Go{en-f-FR1-8}{p. 8} the function \(f(x)\) is divisible by \((x-\alpha)\) if \(f(\alpha)=0\). For example, the function \((x^{m}-1)\) is divisible by \((x-1)\). Indeed, we have the equation
\[\frac{x^{m}-1}{x-1}=x^{m-1}+x^{m-2}+\cdots+x+1.\tag{1}\]

Theorems similar to those on the divisibility of natural numbers hold for the divisibility of polynomials. We mention in particular the following theorems, which are easy to prove: \emph{If \(f(x)\) is divisible by \(\varphi(x)\) and \(\varphi(x)\) in turn by \(\psi(x)\), then \(f(x)\) is also divisible by \(\psi(x)\). If \(f(x)\) is divisible by \(\varphi(x)\) and \(F(x)\) is any polynomial, then \(F(x)\cdot f(x)\) is also divisible by \(\varphi(x)\). If each of the functions \(f_1(x)\), \(f_2(x)\) is divisible by \(\varphi(x)\), the same holds for \(f_1(x)\pm f_2(x)\). If each of the functions \(f_1(x)\), \(f_2(x)\), \(\cdots\) is divisible by \(\varphi(x)\) and \(F_1(x)\), \(F_2(x)\), \(\cdots\) are arbitrary functions, then \(\varphi(x)\) is also a divisor of}
\[F_1(x)\cdot f_1(x)+F_2(x)\cdot f_2(x)+\cdots.\tag{2}\]
The fourth theorem follows by induction from the second and third, both of which it also includes as special cases.

Further we have the theorem: \emph{Every function \(f(x)\) is divisible by itself and also by every function of degree zero, that is, by every constant different from \(0\).}

Finally we note one more theorem: \emph{If a function \(f(x)\) has a divisor \(\varphi(x)\) of the same degree, then \(f(x)\) and \(\varphi(x)\) are identical apart from a constant factor different from \(0\).} For in this case the quotient \(g(x)\) of \(f(x)\) by \(\varphi(x)\) is a function of degree zero, that is, a constant different from \(0\).

\Head{\SecKey{1.1-s6}\HeadMark{1.1-h45}{§ 6. The Greatest Common Divisor of Two Functions f(x) and φ(x)}§ 6. The Greatest Common Divisor of Two Functions \(f(x)\) and \(\varphi(x)\).}
Let \(f(x)\) and \(\varphi(x)\) again be two polynomials whose degrees \(m\) and \(n\) we will take from now on to be \(>0\) but otherwise arbitrary. With the aid of arbitrary polynomials \(F(x)\) and \(\Phi(x)\) we form the expression
\[\EqKey{en-eq-46-1}F(x)f(x)+\Phi(x)\varphi(x).\tag{1}\]
We collect all the polynomials we can form in this way from the given functions \(f(x)\) and \(\varphi(x)\) into a system of functions which we denote by \(\mathfrak{F}\). The system \(\mathfrak{F}\) has the following properties:

1. \emph{Adding or subtracting any two functions of \(\mathfrak{F}\) again gives a function of \(\mathfrak{F}\).}

\NFolio{FR1}{11}2. \emph{The product of an arbitrary polynomial and any function of \(\mathfrak{F}\) is always itself a function of \(\mathfrak{F}\).}

The function that vanishes identically occurs in \(\mathfrak{F}\), for example for \(F(x)=\varphi(x)\), \(\Phi(x)=-f(x)\). The functions \(f(x)\) and \(\varphi(x)\) of degrees \(m\) and \(n\) occur as well. If we write \(\nu\) for the ``minimum degree'' that occurs among the functions of \(\mathfrak{F}\) that do not vanish identically, then at any rate \(\nu\leqq m\) and \(\nu\leqq n\). We may take a function of minimum degree \(\nu\) in the form
\[\EqKey{en-eq-49-2}\chi(x)=x^{\nu}+c_1x^{\nu-1}+c_2x^{\nu-2}+\cdots+c_{\nu}\tag{2}\]
for we can multiply any such function by the reciprocal of its leading coefficient and it will still belong to the system \(\mathfrak{F}\). We have the theorem: \emph{The two given functions \(f(x)\) and \(\varphi(x)\) uniquely determine the function \Go{en-eq-49-2}{(2)} of minimum degree \(\nu\).} For suppose \(\nu>0\) and let \(x^{\nu}+c_1'x^{\nu-1}+\cdots+c_{\nu}'\) be any function of degree \(\nu\) in \(\mathfrak{F}\). Then by property 1 of the system \(\mathfrak{F}\) the difference
\[(c_1'-c_1)x^{\nu-1}+(c_2'-c_2)x^{\nu-2}+\cdots+(c_{\nu}'-c_{\nu})\]
between this function and the function \Go{en-eq-49-2}{(2)} also belongs to the system \(\mathfrak{F}\). But this difference falls short of the minimum degree \(\nu\) and so vanishes identically, that is, \(x^{\nu}+c_1'x^{\nu-1}+\cdots+c_{\nu}'\) equals \(\chi(x)\). For \(\nu=0\) the theorem is obvious.

We have the further theorem: \emph{The function \(\chi(x)\) is a common divisor of the functions \(f(x)\) and \(\varphi(x)\).} For \(\nu=0\) this is again obvious. But if \(\nu>0\), divide \(f(x)\) by \(\chi(x)\), which we can do since \(\nu\leqq m\), and we come to an equation
\[f(x)=g(x)\chi(x)+h(x),\quad h(x)=f(x)-g(x)\chi(x).\]
The last equation shows that the remainder \(h(x)\) belongs to the system \(\mathfrak{F}\). But \(h(x)\) falls short of the minimum degree \(\nu\), so this function equals \(0\), that is, \(f(x)\) does in fact have the divisor \(\chi(x)\). In the same way we prove that \(\varphi(x)\) is divisible by \(\chi(x)\).

By a theorem of \Go{en-1.1-s5}{§ 5} every common divisor of \(f(x)\) and \(\varphi(x)\) also divides every function of \(\mathfrak{F}\), hence the function \(\chi(x)\) as well. Thus a common divisor of \(f(x)\) and \(\varphi(x)\) either has degree \(<\nu\) or else (by the last theorem of \Go{en-1.1-s5}{§ 5}) equals \(\chi(x)\) apart from a constant factor. For this reason we call the function \(\chi(x)\) \emph{the greatest common divisor} of the two functions \(f(x)\) and \(\varphi(x)\).

Let us now make our terminology more precise: \emph{From now on we will speak of a greatest common divisor of the functions \(f(x)\) and \(\varphi(x)\) only in the case \(\nu>0\), while in the case \(\nu=0\) we will call the functions \(f(x)\) and \(\varphi(x)\) ``coprime'' or ``relatively prime.''} We then have the following theorems: \emph{If the functions \(f(x)\) and \(\varphi(x)\) are coprime, we can choose two polynomials \(F(x)\) and \(\Phi(x)\) so that the following equation holds:}
\[\EqKey{en-eq-52-3}F(x)f(x)+\Phi(x)\varphi(x)=1.\tag{3}\]
\NFolio{FR1}{12}\emph{But if the functions \(f(x)\) and \(\varphi(x)\) have the greatest common divisor \(\chi(x)\), we can determine the polynomials \(F(x)\) and \(\Phi(x)\) so that the following equation holds:}
\[\EqKey{en-eq-52-4}F(x)f(x)+\Phi(x)\varphi(x)=\chi(x).\tag{4}\]

From the first of these two theorems we can draw an important conclusion: \emph{If the product \(G(x)\varphi(x)\) of the polynomials \(G(x)\) and \(\varphi(x)\) is divisible by \(f(x)\) and \(\varphi(x)\) and \(f(x)\) are coprime, then \(G(x)\) has the divisor \(f(x)\).} For if we form an equation \Go{en-eq-52-3}{(3)} for \(f(x)\) and \(\varphi(x)\) and multiply by \(G(x)\), we find
\[\EqKey{en-eq-53-5}G(x)=G(x)F(x)\cdot f(x)+G(x)\varphi(x)\cdot\Phi(x).\tag{5}\]
Now \(f(x)\) and \(G(x)\varphi(x)\) have the divisor \(f(x)\), so by the theorems of \Go{en-1.1-s5}{§ 5}, \(f(x)\) also divides the expression on the right of \Go{en-eq-53-5}{(5)}, that is, it divides \(G(x)\).

We have the further theorems: \emph{The existence of an equation \Go{en-eq-52-3}{(3)} is characteristic of two coprime functions \(f(x)\) and \(\varphi(x)\). But if \(f(x)\) and \(\varphi(x)\) have the greatest common divisor \(\chi(x)\) and we put \(f(x)=\chi(x)\cdot f_1(x)\), \(\varphi(x)=\chi(x)\cdot\varphi_1(x)\) accordingly, then \(f_1(x)\) and \(\varphi_1(x)\) are coprime.} The first theorem follows from \Go{en-1.1-s5}{§ 5}, since a common divisor of \(f(x)\) and \(\varphi(x)\) would have to divide the ``function'' \(1\). The second follows from the first if we introduce into \Go{en-eq-52-4}{(4)} the functions we have just denoted by \(f_1(x)\) and \(\varphi_1(x)\).

The two functions \(F(x)\) and \(\Phi(x)\) in \Go{en-eq-52-3}{(3)}, and likewise in \Go{en-eq-52-4}{(4)}, are not uniquely determined. Clearly we may replace an initial pair \(F(x)\), \(\Phi(x)\) by the pair
\[\EqKey{en-eq-55-6}F_1(x)=F(x)+H(x)\varphi(x),\quad \Phi_1(x)=\Phi(x)-H(x)f(x)\tag{6}\]
where \(H(x)\) is a polynomial we may choose at will. If the degree \(M\) of \(\Phi(x)\) is no smaller than the degree \(m\) of \(f(x)\) and the leading terms of \(\Phi(x)\) and \(f(x)\) are \(A_0x^{M}\) and \(a_0x^{m}\), we choose in particular \(H(x)=\frac{A_0}{a_0}x^{M-m}\). The degree of the function \(\Phi_1(x)\) is then certainly at least one less than that of \(\Phi(x)\). By repeating this procedure we can bring the degree of the second function below \(m\). We now have the following theorem: \emph{Both for equation \Go{en-eq-52-3}{(3)} and for equation \Go{en-eq-52-4}{(4)} there exists a pair of functions \(F(x)\), \(\Phi(x)\) of degrees \(<n\) and \(<m\), respectively, and for equation \Go{en-eq-52-3}{(3)} this pair is uniquely determined.} Once our procedure has brought us to a function \(\Phi(x)\) of degree at most \((m-1)\), we see from
\[F(x)f(x)=1-\Phi(x)\varphi(x)\text{ or }=\chi(x)-\Phi(x)\varphi(x)\]
that the degree of \(F(x)\) is at most \((n-1)\). For the degree of \(\Phi(x)\varphi(x)\) is \(\leqq m+n-1\), and the same inequality holds for the degree of \(1\) and that of \(\chi(x)\). But if in the case of equation \Go{en-eq-52-3}{(3)} there were a second pair of functions \(F_1(x)\) and \(\Phi_1(x)\) whose degrees were likewise \NFolio{FR1}{13}\(<n\) and \(<m\), respectively, we should find by subtracting the corresponding equations \Go{en-eq-52-3}{(3)}
\[[F_1(x)-F(x)]\cdot f(x)=[\Phi(x)-\Phi_1(x)]\cdot\varphi(x).\]
Thus the product on the left has the divisor \(\varphi(x)\). But \(f(x)\) is coprime to \(\varphi(x)\), so by a theorem stated a little earlier \([F_1(x)-F(x)]\) has the divisor \(\varphi(x)\). Yet the degree \(n\) of \(\varphi(x)\) exceeds the degree of \([F_1(x)-F(x)]\). Thus \([F_1(x)-F(x)]\) is the function that vanishes identically, that is, \(F_1(x)=F(x)\) and hence also \(\Phi_1(x)=\Phi(x)\).

For two coprime functions \(f(x)\), \(\varphi(x)\) we return once more to equation \Go{en-eq-53-5}{(5)} for an arbitrary polynomial \(G(x)\). If for brevity we again write simply \(F(x)\) and \(\Phi(x)\) for the products \(G(x)F(x)\) and \(G(x)\Phi(x)\), we have
\[\EqKey{en-eq-56-7}G(x)=F(x)f(x)+\Phi(x)\varphi(x).\tag{7}\]
Here again we may replace the functions \(F(x)\) and \(\Phi(x)\) by any two functions \(F_1(x)\) and \(\Phi_1(x)\) given by \Go{en-eq-55-6}{(6)}. Thus once again we can arrive at a pair of functions \(F(x)\) and \(\Phi(x)\) of which the second, \(\Phi(x)\), has degree \(<m\). We can also show, much as above, that this pair \(F(x)\), \(\Phi(x)\) is uniquely determined: \emph{If \(f(x)\) and \(\varphi(x)\) are coprime functions, we can represent any polynomial \(G(x)\) in one and only one way in the form \Go{en-eq-56-7}{(7)} by means of two polynomials \(F(x)\) and \(\Phi(x)\) of which the second falls short of the degree \(m\) of \(f(x)\).}

\Head{\SecKey{1.1-s7}\HeadMark{1.1-h57}{§ 7. Calculating the Greatest Common Divisor of Two Functions}§ 7. Calculating the Greatest Common Divisor of Two Functions.}
To calculate the greatest common divisor \(\chi_{v}(x)\) of two given functions we use a procedure of successive divisions known as the \emph{algorithm of the greatest common divisor}. In this procedure the divisor and remainder of each division supply the dividend and divisor of the next. If the degrees \(m\) and \(n\) of \(f(x)\) and \(\varphi(x)\) satisfy the relation \(m\geqq n\), first divide \(f(x)\) by \(\varphi(x)\)\Fn{Otherwise begin by dividing \(\varphi(x)\) by \(f(x)\).}. We arrive at a chain of formulas of the following form:
\[\EqKey{en-eq-58-1}\left\{\begin{aligned}f(x)&=g(x)\varphi(x)+\varphi_1(x),\\ \varphi(x)&=g_1(x)\varphi_1(x)+\varphi_2(x),\\ \varphi_1(x)&=g_2(x)\varphi_2(x)+\varphi_3(x),\\ \hdotsfor{2}\end{aligned}\right..\tag{1}\]
The degree of \(\varphi_1(x)\) is at least one less than the degree \(n\) of \(\varphi(x)\), and the same holds for any two consecutive functions among \(\varphi_1(x)\), \(\varphi_2(x)\), \(\varphi_3(x)\), \(\cdots\). The procedure ends when we come to a remainder of degree zero, that is, a constant \NFolio{FR1}{14}different from \(0\), or to the function that vanishes identically, which happens after at most \(n\) divisions.

We see at once that all the functions \(\varphi_1(x)\), \(\varphi_2(x)\), \(\varphi_3(x)\), \(\cdots\) belong to the system of functions denoted by \(\mathfrak{F}\) in \Go{en-1.1-s6}{§ 6}. \emph{Thus if the last remainder is a constant different from \(0\), the functions \(f(x)\), \(\varphi(x)\) are coprime.} But if the last remainder is identically \(0\), or in other words the last division comes out exactly, we end the process \Go{en-eq-58-1}{(1)} with the equations
\[\EqKey{en-eq-59-2}\left\{\begin{aligned}\hdotsfor{2}\\ \varphi_{\mu-2}(x)&=g_{\mu-1}(x)\varphi_{\mu-1}(x)+\varphi_{\mu}(x),\\ \varphi_{\mu-1}(x)&=g_{\mu}(x)\varphi_{\mu}(x)\end{aligned}\right..\tag{2}\]
Here the next to last remainder \(\varphi_{\mu}(x)\), a function of degree different from \(0\), is by equations \Go{en-eq-59-2}{(2)} a common divisor of \(\varphi_{\mu-2}(x)\) and \(\varphi_{\mu-1}(x)\). But if a function is a common divisor of two consecutive functions \(\varphi_k(x)\) and \(\varphi_{k+1}(x)\), then by equation \((k+1)\) in the chain \Go{en-eq-58-1}{(1)} it also divides \(\varphi_{k-1}(x)\). Thus by \Go{en-eq-58-1}{(1)}, \(\varphi_{\mu}(x)\) divides \(f(x)\) and \(\varphi(x)\) as well. So now \(f(x)\) and \(\varphi(x)\) are not coprime but have a greatest common divisor \(\chi(x)\) of degree \(\nu>0\). Since \(\varphi_{\mu}(x)\) divides \(\chi(x)\), the degree of \(\varphi_{\mu}(x)\) is certainly \(\leqq\nu\). On the other hand, since \(\varphi_{\mu}(x)\) belongs to \(\mathfrak{F}\), the degree of \(\varphi_{\mu}(x)\) is certainly \(\geqq\nu\). Thus \(\varphi_{\mu}(x)\) also has degree \(\nu\) and, by the last theorem of \Go{en-1.1-s5}{§ 5} (\Go{en-f-FR1-10}{p. 10}), differs from \(\chi(x)\) only by a constant factor: \emph{If the last remainder is the function that vanishes identically, the next to last remainder multiplied by the reciprocal of its leading coefficient gives the greatest common divisor, denoted by \(\chi(x)\) in \Go{en-1.1-s6}{§ 6}, of the two given functions \(f(x)\) and \(\varphi(x)\).}

The coefficients of all the functions that occur in the system of formulas \Go{en-eq-58-1}{(1)} follow by \emph{rational} operations from the coefficients of \(f(x)\) and \(\varphi(x)\). From \Go{en-eq-58-1}{(1)} we find the following representations of the functions \(\varphi_1(x)\), \(\varphi_2(x)\), \(\varphi_3(x)\), \(\ldots\) in the form \Go{en-eq-46-1}{(1)} of \Go{en-1.1-s6}{§ 6} (\Go{en-f-FR1-10}{p. 10}) as functions of the system \(\mathfrak{F}\):
\[\EqKey{en-xq-14-3}\left\{\begin{aligned}\varphi_1&=f-g\cdot\varphi,\\ \varphi_2&=-g_1\cdot f+(1+gg_1)\cdot\varphi,\\ \varphi_3&=(1+g_1g_2)\cdot f-(g+g_2+gg_1g_2)\cdot\varphi,\\ \varphi_4&=-(g_1+g_3+g_1g_2g_3)\cdot f+(1+gg_1+gg_3+g_2g_3+gg_1g_2g_3)\cdot\varphi\\ \hdotsfor{2}\end{aligned}\right..\tag{3}\]
Only rational operations enter into the reduction of the degrees of the functions \(F(x)\) and \(\Phi(x)\) in \Go{en-1.1-s6}{§ 6}, too. We come to the theorem: \emph{The coefficients of the common divisor \(\chi(x)\) of \(f(x)\) and \(\varphi(x)\) are rational functions of those of \(f(x)\) and \(\varphi(x)\). Likewise we can calculate the coefficients of the functions \(F(x)\) and \(\Phi(x)\) of degrees \(<n\) and \(<m\) that occur in equation \Go{en-eq-52-3}{(3)} of \Go{en-1.1-s6}{§ 6} (\Go{en-f-FR1-11}{p. 11}) for two coprime} \NFolio{FR1}{15}\emph{functions \(f(x)\) and \(\varphi(x)\) by rational operations on the coefficients of \(f(x)\) and \(\varphi(x)\).}

In the representation \Go{en-eq-56-7}{(7)} of \Go{en-1.1-s6}{§ 6} (\Go{en-f-FR1-13}{p. 13}) of an arbitrary polynomial \(G(x)\) by two coprime functions \(f(x)\) and \(\varphi(x)\) the coefficients of \(G(x)\) also enter. Here we have the following theorem: \emph{If by means of two coprime functions \(f(x)\), \(\varphi(x)\) we represent an arbitrary polynomial \(G(x)\) in the form \Go{en-eq-56-7}{(7)} of \Go{en-1.1-s6}{§ 6} (\Go{en-f-FR1-13}{p. 13}) in such a way that the degree of \(\Phi(x)\) is less than the degree \(m\) of \(f(x)\), then the coefficients of \(F(x)\) and \(\Phi(x)\) are rational functions of those of \(f(x)\), \(\varphi(x)\) and \(G(x)\).}

\Head{\SecKey{1.1-s8}\HeadMark{1.1-h62}{§ 8. Resultant of Two Quadratic Functions and Discriminant of a Cubic Function}§ 8. Resultant of Two Quadratic Functions and Discriminant of a Cubic Function.}
As a first example we consider two quadratic functions
\[\EqKey{en-eq-63-1}f(x)=a_0x^{2}+a_1x+a_2,\quad \varphi(x)=b_0x^{2}+b_1x+b_2.\tag{1}\]
The first remainder, multiplied by \(-b_0\), gives
\[\EqKey{en-eq-63-2}(a_0b_1-a_1b_0)x+(a_0b_2-a_2b_0).\tag{2}\]
If \(a_0b_1-a_1b_0=0\), the algorithm is already at an end. If in addition \(a_0b_2-a_2b_0\neq 0\), the functions \Go{en-eq-63-1}{(1)} are coprime. But if \(a_0b_2-a_2b_0=0\) as well, we have
\[a_0:a_1:a_2=b_0:b_1:b_2\]
and the two functions \Go{en-eq-63-1}{(1)} are equal (i.e., identical) apart from a constant factor different from \(0\).

For \(a_0b_1-a_1b_0\neq 0\) the algorithm ends at the second step. We will first set up a condition for the second remainder to vanish and thus for \(f(x)\) and \(\varphi(x)\) to have the linear function \Go{en-eq-63-2}{(2)} as their greatest common divisor\Fn{though we have yet to give it the leading coefficient \(1\).}. In this case, if we introduce \(x'=\frac{1}{x}\) as a new variable, a little thought gives us from \Go{en-eq-63-2}{(2)} the greatest common divisor of the two functions \(a_2x'^{2}+a_1x'+a_0\), \(b_2x'^{2}+b_1x'+b_0\):
\[\EqKey{en-eq-64-3}(a_0b_2-a_2b_0)x'+(a_0b_1-a_1b_0).\tag{3}\]
But if we calculate the greatest common divisor of the two new quadratic functions by the algorithm, we find, in accordance with equation \Go{en-eq-63-2}{(2)}, after a change of sign,
\[(a_1b_2-a_2b_1)x'+(a_0b_2-a_2b_0).\]
Thus this function equals the function \Go{en-eq-64-3}{(3)} apart from a constant factor different from \(0\), that is, we have
\[(a_0b_2-a_2b_0)^{2}+(a_1b_0-a_0b_1)(a_1b_2-a_2b_1)=0\tag{4}\]
or, on expanding,
\[a_0^{2}b_2^{2}+a_2^{2}b_0^{2}-2a_0a_2b_0b_2-a_0a_1b_1b_2-a_1a_2b_0b_1+a_0a_2b_1^{2}+a_1^{2}b_0b_2=0.\tag{5}\]
\NFolio{FR1}{16}We call the expression on the left of these equations the \emph{resultant} of the two functions \Go{en-eq-63-1}{(1)}. If we denote it by \(R\) and continue the algorithm, a short calculation gives for the second remainder
\[\varphi_2=\frac{b_0}{(a_0b_1-a_1b_0)^{2}}\cdot R.\tag{6}\]
Add to this the fact that in the case \(a_0b_1-a_1b_0=0\), already disposed of above, the resultant is \(R=(a_0b_2-a_2b_0)^{2}\), and we conclude: \emph{If the resultant \(R\) of the two functions \Go{en-eq-63-1}{(1)} differs from \(0\), the functions are coprime. If \(R=0\), they have a greatest common divisor of the first or second degree.}

As a second example let us take the cubic function we considered at the end of \Go{en-1.1-s3}{§ 3} (\Go{en-f-FR1-8}{p. 8}) and its derivative:
\[\EqKey{en-eq-65-7}f(x)=a_0x^{3}+a_1x^{2}+a_2x+a_3,\quad \varphi(x)=3a_0x^{2}+2a_1x+a_2.\tag{7}\]
By equation \Go{en-eq-34-6}{(6)} there, the first remainder here is
\[\EqKey{en-eq-65-8}\varphi_1(x)=\frac{6a_0a_2-2a_1^{2}}{9a_0}x+\frac{9a_0a_3-a_1a_2}{9a_0}.\tag{8}\]
If now \(3a_0a_2-a_1^{2}=0\), the algorithm is already at an end. The two functions \Go{en-eq-65-7}{(7)} are then coprime if \(9a_0a_3-a_1a_2\neq 0\), but in the case \(9a_0a_3-a_1a_2=0\) they have \(\varphi(x)\) itself as greatest common divisor.

If \(3a_0a_2-a_1^{2}\neq 0\), we must go on to divide \(\varphi(x)\) by the linear function
\[\varphi_1(x)=\frac{2(3a_0a_2-a_1^{2})}{9a_0}(x-\alpha),\quad \alpha=\frac{a_1a_2-9a_0a_3}{2(3a_0a_2-a_1^{2})}\]
and this brings the algorithm to an end. By \Go{en-1.1-s4}{§ 4} (\Go{en-f-FR1-8}{p. 8}), apart from a constant factor different from \(0\) the remainder equals \(\varphi(\alpha)\). If \(\varphi(\alpha)\neq 0\), the functions \Go{en-eq-65-7}{(7)} are coprime. On the other hand, if \(\varphi(\alpha)=0\), they have the function \Go{en-eq-65-8}{(8)} as greatest common divisor. Multiplying this equation by \(4(3a_0a_2-a_1^{2})^{2}\) gives
\[\begin{aligned}3a_0(a_1a_2-9a_0a_3)^{2}&+4a_1(a_1a_2-9a_0a_3)(3a_0a_2-a_1^{2})\\&+4a_2(3a_0a_2-a_1^{2})^{2}=0.\end{aligned}\]
As we see, this equation characterizes the occurrence of a greatest common divisor of the functions \Go{en-eq-65-7}{(7)} even in the case already disposed of, where \((3a_0a_2-a_1^{2})\) vanishes. If we expand the left side of the last equation, we can cancel the factor \(-9a_0\), different from \(0\) and common to all the terms, and so find
\[a_1^{2}a_2^{2}+18a_0a_1a_2a_3-4a_0a_2^{3}-4a_1^{3}a_3-27a_0^{2}a_3^{2}=0.\tag{9}\]
We call the expression on the left in the coefficients \(a\) the \emph{discriminant} of the cubic function \(f(x)\). We have the theorem: \emph{If the discriminant of the function \(f(x)\) differs from \(0\), then \(f(x)\) is coprime to} \NFolio{FR1}{17}\emph{its derivative \(\varphi(x)\). If the discriminant vanishes, then \(f(x)\) and \(\varphi(x)=f'(x)\) have as greatest common factor either the linear function}
\[2(3a_0a_2-a_1^{2})x+(9a_0a_3-a_1a_2),\tag{10}\]
\emph{namely when \(3a_0a_2-a_1^{2}\neq 0\), or else the function \(\varphi(x)\) itself, namely when \(3a_0a_2-a_1^{2}=0\).}

\Head{\SecKey{1.1-s9}\HeadMark{1.1-h67}{§ 9. Product of n Linear Functions and Binomial Theorem}§ 9. Product of \(n\) Linear Functions and Binomial Theorem.}
The product of the \(n\) linear functions \((x-\alpha_1)\), \((x-\alpha_2)\), \((x-\alpha_3)\), \(\cdots\), \((x-\alpha_n)\) is a function of degree \(n\) with leading coefficient \(1\):
\[\EqKey{en-eq-68-1}(x-\alpha_1)(x-\alpha_2)\cdots(x-\alpha_n)=x^{n}+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n.\tag{1}\]
We calculate the coefficients \(a_1\), \(a_2\), \(\cdots\), \(a_n\) from \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) as follows:
\[\left\{\begin{aligned}-a_1&=\alpha_1+\alpha_2+\alpha_3+\cdots+\alpha_n,\\ +a_2&=\alpha_1\alpha_2+\alpha_1\alpha_3+\cdots+\alpha_1\alpha_n+\alpha_2\alpha_3+\alpha_2\alpha_4+\cdots+\alpha_{n-1}\alpha_n,\\ \hdotsfor{2}\\ (-1)^{n}a_n&=\alpha_1\alpha_2\alpha_3\cdots\alpha_n\end{aligned}\right.\tag{2}\]
or, using the summation sign,
\[\EqKey{en-eq-68-3}-a_1=\sum_{i=1}^{n}\alpha_i,\quad +a_2=\sum_{i,k}\alpha_i\alpha_k,\quad -a_3=\sum_{i,k,l}\alpha_i\alpha_k\alpha_l,\quad \cdots.\tag{3}\]
Thus \(-a_1\) is the sum of all the \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\). Further, \(+a_2\) is the sum of all the distinct products of the \(\alpha\) taken two different factors at a time, \(-a_3\) is the sum of all the distinct products of the \(\alpha\) taken three different factors at a time, and so on.

Let the symbol \(\binom{n}{\nu}\) stand for the number of distinct products of \(\nu\) factors each that we can form from \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\). First of all it is immediately clear that \(\binom{n}{1}=n\) and \(\binom{n}{n}=1\). Note further that if \(\nu\) is any one of the numbers \(1\), \(2\), \(\cdots\), \(n-1\), to each product of \(\nu\) factors \(\alpha\) there corresponds one and only one product of \((n-\nu)\) factors, and conversely, namely the product of the remaining \((n-\nu)\) numbers \(\alpha\). Thus for the numbers \(\binom{n}{\nu}\) we have the rule
\[\EqKey{en-eq-69-4}\binom{n}{\nu}=\binom{n}{n-\nu}\tag{4}\]
where \(\nu\) is any number in the sequence \(1\), \(2\), \(\cdots\), \(n-1\). To make rule \Go{en-eq-69-4}{(4)} hold for \(\nu=n\) too, we define the symbol \(\binom{n}{0}\), so far unused, to have the value \(1\).

If we have \((n+1)\) numbers \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_{n+1}\) and form the products of \(\nu\) factors, let us take first those products that do not contain the last factor \(\alpha_{n+1}\). These are the \(\binom{n}{\nu}\) products of \(\nu\) factors each \NFolio{FR1}{18}from the sequence \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\). The remaining products come from the \(\binom{n}{\nu-1}\) products of \((\nu-1)\) factors each from the sequence \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) by adjoining the factor \(\alpha_{n+1}\) to each. This gives us the following rule for our symbol for the number of products:
\[\EqKey{en-eq-70-5}\binom{n+1}{\nu}=\binom{n}{\nu}+\binom{n}{\nu-1}.\tag{5}\]

Rule \Go{en-eq-70-5}{(5)} allows us to calculate from the numbers \(\binom{n}{\nu}\) the numbers
\[\binom{n+1}{1},\quad \binom{n+1}{2},\quad \cdots,\quad \binom{n+1}{n}\]
while of course we already know that \(\binom{n+1}{0}=1\) and \(\binom{n+1}{n+1}=1\). Starting from the numbers \(\binom{1}{0}=1\), \(\binom{1}{1}=1\) we can thus calculate our symbols successively for \(n=2\), \(n=3\), \(n=4\), \(\cdots\). The rows of the triangular array below give the values of the \(\binom{n}{\nu}\) for the first seven numbers \(n\). In the first row we have added the value \(1\) of a new symbol \(\binom{0}{0}\) which we now define and which occurs in the formulas that follow:
\[\EqKey{en-eq-71-6}\begin{gathered}1\\ 1,\quad 1\\ 1,\quad 2,\quad 1\\ 1,\quad 3,\quad 3,\quad 1\\ 1,\quad 4,\quad 6,\quad 4,\quad 1\\ 1,\quad 5,\quad 10,\quad 10,\quad 5,\quad 1\\ 1,\quad 6,\quad 15,\quad 20,\quad 15,\quad 6,\quad 1\\ 1,\quad 7,\quad 21,\quad 35,\quad 35,\quad 21,\quad 7,\quad 1\\ \hdotsfor{1}\end{gathered}.\tag{6}\]

We call the product \(1\cdot 2\cdot 3\cdots k\) of the first \(k\) natural numbers the \emph{factorial of \(k\)} or, for short, ``\emph{\(k\) factorial}'' and denote it by \(k!\). We define the symbol \(k!\) for \(k=0\) as well by putting \(0!=1\). We then have the following theorem: \emph{We can write the number \(\binom{n}{\nu}\) in the apparently fractional form}
\[\EqKey{en-eq-72-7}\binom{n}{\nu}=\frac{n!}{\nu!(n-\nu)!}=\frac{n(n-1)(n-2)\cdots(n-\nu+1)}{1\cdot 2\cdot 3\cdots\nu}.\tag{7}\]
The second form, valid only for \(\nu>0\), follows at once from the first. For \(\nu=0\) and \(\nu=n\) the first form \Go{en-eq-72-7}{(7)} of \(\binom{n}{\nu}\) is obviously correct. Moreover, it is easy to verify rule \Go{en-eq-72-7}{(7)} for the \(\binom{n}{\nu}\) given in the array \Go{en-eq-71-6}{(6)}. Its general validity follows from \NFolio{FR1}{19}\Go{en-eq-70-5}{(5)} by mathematical induction. Suppose rule \Go{en-eq-72-7}{(7)} holds for some \(n\). Then for \(m=n+1\) we have from \Go{en-eq-70-5}{(5)}
\[\begin{aligned}\binom{m}{\nu}&=\frac{n!}{\nu!(n-\nu)!}+\frac{n!}{(\nu-1)!(n-\nu+1)!}\\&=\frac{n!}{(\nu-1)!(n-\nu)!}\left(\frac{1}{\nu}+\frac{1}{n-\nu+1}\right)=\frac{(n+1)\cdot n!}{\nu!(n+1-\nu)!}\\&=\frac{m!}{\nu!(m-\nu)!}.\end{aligned}\]
So rule \Go{en-eq-72-7}{(7)} does indeed hold in the next case \(m=n+1\) as well, and hence in general.

If in particular we put \(\alpha_1=\alpha_2=\alpha_3=\cdots=\alpha_n=-y\), it follows from \Go{en-eq-68-3}{(3)} that
\[a_{\nu}=\binom{n}{\nu}y^{\nu}\]
and \Go{en-eq-68-1}{(1)} gives us the \emph{binomial theorem}
\[(x+y)^{n}=x^{n}+\binom{n}{1}x^{n-1}y+\binom{n}{2}x^{n-2}y^{2}+\cdots+y^{n}\tag{8}\]
or, on expanding,
\[(x+y)^{n}=x^{n}+nx^{n-1}y+\frac{n(n-1)}{1\cdot 2}x^{n-2}y^{2}+\cdots+y^{n}.\tag{9}\]
By \Go{en-eq-72-7}{(7)} we can also write
\[\EqKey{en-eq-73-10}(x+y)^{n}=n!\sum_{\nu=0}^{n}\frac{x^{n-\nu}y^{\nu}}{(n-\nu)!\nu!}=n!\sum_{\mu,\nu}\frac{x^{\mu}y^{\nu}}{\mu!\nu!}\tag{10}\]
where the last sum extends over all decompositions \(n=\mu+\nu\) of \(n\) into two nonnegative integers \(\mu\), \(\nu\). From now on we will call the coefficient \(\binom{n}{\nu}\) \emph{the \(\nu\)th binomial coefficient of the \(n\)th power}.

We note a few more remarkable relations between binomial coefficients. From \Go{en-eq-70-5}{(5)} we have the chain of formulas
\[\begin{gathered}\binom{n+1}{\nu+1}=\binom{n}{\nu}+\binom{n}{\nu+1},\quad \binom{n}{\nu+1}=\binom{n-1}{\nu}+\binom{n-1}{\nu+1},\quad \binom{n-1}{\nu+1}=\binom{n-2}{\nu}+\binom{n-2}{\nu+1},\\ \cdots,\quad \binom{\nu+2}{\nu+1}=\binom{\nu+1}{\nu}+\binom{\nu+1}{\nu+1},\quad \binom{\nu+1}{\nu+1}=\binom{\nu}{\nu}.\end{gathered}\]
From this we conclude: \emph{The binomial coefficients satisfy the rule}
\[\EqKey{en-eq-74-11}\binom{n+1}{\nu+1}=\binom{n}{\nu}+\binom{n-1}{\nu}+\binom{n-2}{\nu}+\cdots+\binom{\nu+1}{\nu}+\binom{\nu}{\nu}.\tag{11}\]

Next, in
\[(y-1)^{n}=\binom{n}{0}y^{n}-\binom{n}{1}y^{n-1}+\binom{n}{2}y^{n-2}-\cdots+(-1)^{n}\binom{n}{n}\]
substitute the binomial \((x+1)\) for \(y\) and you find
\[x^{n}=\binom{n}{0}(x+1)^{n}-\binom{n}{1}(x+1)^{n-1}+\binom{n}{2}(x+1)^{n-2}-\cdots+(-1)^{n}\binom{n}{n}\]
\NFolio{FR1}{20}If we appeal once more to the binomial theorem and arrange the right side in descending powers of \(x\), the coefficient of \(x^{\nu}\) must vanish for all exponents \(\nu=0\), \(1\), \(2\), \(\cdots\), \(n-1\):
\[\binom{n}{0}\binom{n}{n-\nu}-\binom{n}{1}\binom{n-1}{n-1-\nu}+\binom{n}{2}\binom{n-2}{n-2-\nu}-\cdots+(-1)^{n-\nu}\binom{n}{n-\nu}\binom{\nu}{0}=0.\]
If we apply rule \Go{en-eq-69-4}{(4)} to all the binomial coefficients that occur here, reverse the order of the terms and multiply by \((-1)^{n-\nu}\), we have the theorem: \emph{For all the numbers \(\nu=0\), \(1\), \(2\), \(\cdots\), \(n-1\) the following rule holds:}
\[\EqKey{en-eq-75-12}\binom{n}{\nu}\binom{\nu}{\nu}-\binom{n}{\nu+1}\binom{\nu+1}{\nu}+\binom{n}{\nu+2}\binom{\nu+2}{\nu}-\cdots+(-1)^{n-\nu}\binom{n}{n}\binom{n}{\nu}=0.\tag{12}\]
Verify rules \Go{en-eq-74-11}{(11)} and \Go{en-eq-75-12}{(12)} on the array \Go{en-eq-71-6}{(6)}.

\Head{\SecKey{1.1-s10}\HeadMark{1.1-h76}{§ 10. Solution of a Problem of Interpolation}§ 10. Solution of a Problem of Interpolation.}
Equation \Go{en-eq-75-12}{(12)} just given finds a use in solving a problem in the calculus of interpolation: \emph{Find a polynomial \(f(x)=a_0x^{n}+a_1x^{n-1}+\cdots+a_n\) of degree \(n\) that for any \((n+1)\) distinct values \(\alpha_0\), \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) of \(x\) takes the prescribed values \(f(\alpha_0)\), \(f(\alpha_1)\), \(f(\alpha_2)\), \(\cdots\), \(f(\alpha_n)\).} We will see that there is one and only one such function \(f(x)\). By calculating the function \(f(x)\) we insert the values \(f(x)\) of the function for the remaining \(x\) between the prescribed \(f(\alpha_0)\), \(f(\alpha_1)\), \(\cdots\) or, as we say, ``interpolate'' them\Fn{Note that both the \(\alpha\) and the \(f(\alpha)\) are arbitrary complex numbers.}.

For the present we will treat the problem only for the case where \(\alpha_0=0\), \(\alpha_1=1\), \(\alpha_2=2\), \(\cdots\), \(\alpha_n=n\) and thus the given values of the function are \(f(0)\), \(f(1)\), \(f(2)\), \(\cdots\), \(f(n)\). To solve the problem we extend the symbol \(\binom{n}{\nu}\). Following \Go{en-eq-72-7}{(7)} on \Go{en-f-FR1-18}{p. 18}, with \(x\) variable we define for \(\nu=1\), \(2\), \(3\), \(\cdots\) the symbol \(\binom{x}{\nu}\) by
\[\EqKey{en-eq-78-1}\binom{x}{\nu}=\frac{x(x-1)(x-2)\cdots(x-\nu+1)}{1\cdot 2\cdot 3\cdots\nu}\tag{1}\]
while \(\binom{x}{0}\) is to be constantly \(=1\). Thus \(\binom{x}{\nu}\) is a polynomial of degree \(\nu\) in \(x\) which has the value \(0\) for \(x=0\), \(1\), \(2\), \(\cdots\), \(\nu-1\) and takes the integer value \(\binom{n}{\nu}\) for every natural number \(n\geqq\nu\).

From \Go{en-eq-78-1}{(1)} we can express \(x^{\nu}\) as the sum of \(\nu!\binom{x}{\nu}\) and a certain polynomial of degree \((\nu-1)\). In this expression we can similarly represent the next lower power \(x^{\nu-1}\) in terms of \(\binom{x}{\nu-1}\) and lower powers of \(x\). Continuing in this way and multiplying the constant term that finally remains by \(1=\binom{x}{0}\), we arrive at a representation of \(x^{\nu}\) in the form
\[x^{\nu}=\nu!\binom{x}{\nu}+c_1\binom{x}{\nu-1}+c_2\binom{x}{\nu-2}+\cdots+c_{\nu}\binom{x}{0}\tag{2}\]
\NFolio{FR1}{21}with coefficients \(c\) independent of \(x\). Thus we can also represent any polynomial \(f(x)\) of degree \(n\) by means of the first \((n+1)\) functions \(\binom{x}{\nu}\) in the form
\[\EqKey{en-eq-79-3}f(x)=b_0\binom{x}{0}+b_1\binom{x}{1}+b_2\binom{x}{2}+\cdots+b_n\binom{x}{n}\tag{3}\]
with constant coefficients \(b\).

Let us now calculate this form \Go{en-eq-79-3}{(3)} for the function \(f(x)\) we seek in our problem. Substituting \(x=0\), \(1\), \(2\), \(\cdots\), \(n\) in \Go{en-eq-79-3}{(3)} gives
\[\EqKey{en-eq-80-4}\left\{\begin{aligned}f(0)&=b_0\binom{0}{0},\\ f(1)&=b_0\binom{1}{0}+b_1\binom{1}{1},\\ f(2)&=b_0\binom{2}{0}+b_1\binom{2}{1}+b_2\binom{2}{2},\\ \hdotsfor{2}\\ f(n)&=b_0\binom{n}{0}+b_1\binom{n}{1}+b_2\binom{n}{2}+\cdots+b_n\binom{n}{n},\end{aligned}\right.\tag{4}\]
where the \((n+1)\) given values of the function stand on the left. Now multiply the first \((\mu+1)\) equations \Go{en-eq-80-4}{(4)} in turn by
\[\binom{\mu}{0},\quad -\binom{\mu}{1},\quad \binom{\mu}{2},\quad -\binom{\mu}{3},\quad \cdots,\quad (-1)^{\mu}\binom{\mu}{\mu}\]
then add and on the right collect the terms that have the same \(b\). We find \(b_0\), \(b_1\), \(b_2\), \(\cdots\), \(b_{\mu-1}\) multiplied by expressions in parentheses which are all equal to \(0\) by equation \Go{en-eq-75-12}{(12)} of \Go{en-1.1-s9}{§ 9} (\Go{en-f-FR1-20}{p. 20}) formed with \(\mu\) in place of \(n\):
\[\binom{\mu}{0}f(0)-\binom{\mu}{1}f(1)+\binom{\mu}{2}f(2)-\cdots+(-1)^{\mu}\binom{\mu}{\mu}f(\mu)=b_{\mu}(-1)^{\mu}\binom{\mu}{\mu}\binom{\mu}{\mu}.\]
If we also use relation \Go{en-eq-69-4}{(4)} of \Go{en-1.1-s9}{§ 9} (\Go{en-f-FR1-17}{p. 17}) to rearrange the left side, we arrive at the following solution of our interpolation problem: \emph{In the form \Go{en-eq-79-3}{(3)} the polynomial of degree \(n\) that we seek has the following coefficients:}
\[\EqKey{en-eq-80-5}b_{\mu}=\binom{\mu}{0}f(\mu)-\binom{\mu}{1}f(\mu-1)+\binom{\mu}{2}f(\mu-2)-\cdots+(-1)^{\mu}\binom{\mu}{\mu}f(0).\tag{5}\]

We come to the same result if we treat our problem with the aid of a few simple theorems of the ``calculus of differences.'' If \(f(x)\) is any polynomial of degree \(n\), then \(f(x+1)-f(x)\) is a polynomial of degree \((n-1)\) which we call the ``\emph{difference}'' of the function \(f(x)\) and denote by \(\Delta f(x)\):
\[\EqKey{en-eq-81-6}\Delta f(x)=f(x+1)-f(x)\tag{6}\]
so that \(\Delta\) is the symbol for taking this difference\Fn{In general one calls the expression \(\Delta f(x)=f(x+h)-f(x)\), where \(h\) is chosen at will, the ``difference'' of any function \(f(x)\).}. For the difference of a sum \(f(x)+g(x)+h(x)+\cdots\) of functions and for \NFolio{FR1}{22}that of a product of a constant \(c\) and a function \(f(x)\) we have the easily proved rules
\[\EqKey{en-eq-81-7}\Delta[f(x)+g(x)+h(x)+\cdots]=\Delta f(x)+\Delta g(x)+\Delta h(x)+\cdots\tag{7}\]
\[\EqKey{en-eq-81-8}\Delta[cf(x)]=c\cdot\Delta f(x)\tag{8}\]
which correspond to familiar basic rules of the ``differential calculus.'' Here too we have the theorem: The difference of a function of degree zero, i.e., of a constant, is \(0\). As examples we note
\[\EqKey{en-eq-81-9}\Delta\left[\binom{x}{\nu}\right]=\binom{x}{\nu-1},\quad \Delta\left[\binom{x}{0}\right]=0,\quad (\nu>0).\tag{9}\]
The first formula \Go{en-eq-81-9}{(9)}, which follows easily from \Go{en-eq-78-1}{(1)}, corresponds to rule \Go{en-eq-70-5}{(5)} of \Go{en-1.1-s9}{§ 9} (\Go{en-f-FR1-18}{p. 18}).

Taking the difference of the function \(\Delta f(x)\) leads to a function \(\Delta[\Delta f(x)]\) of degree \((n-2)\), which we denote for short by \(\Delta^{2}f(x)\) and call the ``\emph{difference of the second order}'' or ``\emph{second difference}'' of \(f(x)\). We define the differences of higher orders \(\Delta^{3}f(x)\), \(\Delta^{4}f(x)\), \(\cdots\) in the same way. Continuing the calculation from \Go{en-eq-81-6}{(6)} gives us the following expressions for these differences of higher orders:
\[\begin{aligned}\Delta^{2}f(x)&=f(x+2)-2f(x+1)+f(x),\\ \Delta^{3}f(x)&=f(x+3)-3f(x+2)+3f(x+1)-f(x),\\ \hdotsfor{2}\end{aligned}.\]
In general, using \Go{en-eq-70-5}{(5)} of \Go{en-1.1-s9}{§ 9} (\Go{en-f-FR1-18}{p. 18}), we easily show by mathematical induction that
\[\EqKey{en-eq-82-10}\begin{aligned}\Delta^{\mu}f(x)=f(x+\mu)-\binom{\mu}{1}f(x+\mu-1)&+\binom{\mu}{2}f(x+\mu-2)\\&-\cdots+(-1)^{\mu}f(x).\end{aligned}\tag{10}\]

We now go back to equation \Go{en-eq-79-3}{(3)} and apply the operation \(\Delta\) repeatedly, using rules \Go{en-eq-81-7}{(7)}, \Go{en-eq-81-8}{(8)} and \Go{en-eq-81-9}{(9)}:
\[\begin{aligned}f(x)&=b_0\binom{x}{0}+b_1\binom{x}{1}+b_2\binom{x}{2}+\cdots+b_n\binom{x}{n},\\ \Delta f(x)&=b_1\binom{x}{0}+b_2\binom{x}{1}+\cdots+b_n\binom{x}{n-1},\\ \Delta^{2}f(x)&=b_2\binom{x}{0}+\cdots+b_n\binom{x}{n-2},\\ \hdotsfor{2}\\ \Delta^{n-1}f(x)&=b_{n-1}\binom{x}{0}+b_n\binom{x}{1},\\ \Delta^{n}f(x)&=b_n\binom{x}{0}.\end{aligned}\]
If we put \(x=0\), we must substitute
\[\binom{0}{0}=1,\quad \binom{0}{1}=\binom{0}{2}=\cdots=\binom{0}{n}=0.\]
It follows that
\[b_0=f(0),\quad b_1=\Delta f(0),\quad b_2=\Delta^{2}f(0),\quad \cdots,\quad b_n=\Delta^{n}f(0)\tag{11}\]
which, as equation \Go{en-eq-82-10}{(10)} shows, brings us back to the result \Go{en-eq-80-5}{(5)}.

\NFolio{FR1}{23}Incidentally, the preceding discussion shows that we can solve our problem in only one way. For we can write any function \(f(x)\) of degree \(n\) that solves the problem in the form \Go{en-eq-79-3}{(3)}. Then, as either the first or the second method shows, the values \(f(0)\), \(f(1)\), \(\cdots\), \(f(n)\) necessarily determine the coefficients \(b_0\), \(b_1\), \(\cdots\), \(b_n\) uniquely in the form \Go{en-eq-80-5}{(5)}: \emph{There is one and only one polynomial \(f(x)\) of degree \(n\) which for \(x=0\), \(1\), \(2\), \(\cdots\) takes the \((n+1)\) arbitrarily prescribed values \(f(0)\), \(f(1)\), \(f(2)\), \(\cdots\), \(f(n)\).}

\Head{\SecKey{1.1-s11}\HeadMark{1.1-h85}{§ 11. Arithmetic Progressions of Higher Order}§ 11. Arithmetic Progressions of Higher Order.}
The last discussion has a remarkable application to the theory of arithmetic progressions of higher order. Let
\[\EqKey{en-eq-86-1}u_0,\quad u_1,\quad u_2,\quad u_3,\quad \cdots\tag{1}\]
be any sequence of infinitely many numbers. We take differences in this sequence just as in \Go{en-1.1-s10}{§ 10} we did in the sequence of functions \(f(x)\), \(f(x+1)\), \(f(x+2)\), \(\cdots\). The sequence of differences \(\Delta\), more precisely of differences of the first order \(\Delta^{(1)}\), belonging to the sequence \Go{en-eq-86-1}{(1)} is
\[\EqKey{en-eq-86-2}\Delta_0=u_1-u_0,\quad \Delta_1=u_2-u_1,\quad \Delta_2=u_3-u_2,\quad \cdots.\tag{2}\]
If we again take differences in this sequence, we get the sequence of \emph{differences of the second order} belonging to the sequence \Go{en-eq-86-1}{(1)}
\[\EqKey{en-eq-86-3}\Delta_0^{(2)}=\Delta_1-\Delta_0,\quad \Delta_1^{(2)}=\Delta_2-\Delta_1,\quad \Delta_2^{(2)}=\Delta_3-\Delta_2,\quad \cdots\tag{3}\]
and continuing in the same way we find a sequence of \emph{differences of order \(n\)}\Fn{Here we put the upper indices that indicate the orders in parentheses to avoid confusion with exponents of powers.} belonging to \Go{en-eq-86-1}{(1)}:
\[\left\{\begin{gathered}\Delta_0^{(n)}=\Delta_1^{(n-1)}-\Delta_0^{(n-1)},\quad \Delta_1^{(n)}=\Delta_2^{(n-1)}-\Delta_1^{(n-1)},\\ \Delta_2^{(n)}=\Delta_3^{(n-1)}-\Delta_2^{(n-1)},\quad \cdots.\end{gathered}\right.\tag{4}\]
As in \Go{en-1.1-s10}{§ 10}, by mathematical induction we easily find the following expression for the difference \(\Delta_{\nu}^{(n)}\) of order \(n\) in terms of the sequence \Go{en-eq-86-1}{(1)}:
\[\EqKey{en-eq-86-5}\Delta_{\nu}^{(n)}=u_{n+\nu}-\binom{n}{1}u_{n+\nu-1}+\binom{n}{2}u_{n+\nu-2}-\cdots+(-1)^{n}u_{\nu}.\tag{5}\]

We have just seen that any sequence \Go{en-eq-86-1}{(1)} uniquely determines the sequences \Go{en-eq-86-2}{(2)}, \Go{en-eq-86-3}{(3)}, etc., of differences of the first and higher orders. Conversely, it follows from
\[u_0+\Delta_0+\Delta_1+\Delta_2+\cdots+\Delta_{n-1}=u_n\]
that any given sequence \Go{en-eq-86-2}{(2)} of first differences together with a freely chosen \(u_0\) uniquely determines a sequence \Go{en-eq-86-1}{(1)}. Since in just the same way each sequence \(\Delta_0^{(k-1)}\), \(\Delta_1^{(k-1)}\), \(\Delta_2^{(k-1)}\), \(\cdots\) is determined by its initial term \(\Delta_0^{(k-1)}\) and the following sequence \(\Delta_0^{(k)}\), \(\Delta_1^{(k)}\), \(\Delta_2^{(k)}\), \(\cdots\), we have the theorem: \emph{An arbitrary choice of the sequence of differences of order \(n\)} \NFolio{FR1}{24}\emph{\(\Delta_0^{(n)}\), \(\Delta_1^{(n)}\), \(\Delta_2^{(n)}\), \(\cdots\) together with a likewise arbitrary choice of \(\Delta_0^{(n-1)}\), \(\Delta_0^{(n-2)}\), \(\cdots\) \(\Delta_0^{(2)}\), \(\Delta_0\), \(u_0\) always determines a unique corresponding sequence \(u_0\), \(u_1\), \(u_2\), \(\cdots\).} We can also calculate the sequence \Go{en-eq-86-1}{(1)} by first solving the equations
\[\left\{\begin{aligned}\Delta_0^{(1)}&=u_1-u_0,\\ \Delta_0^{(2)}&=u_2-2u_1+u_0,\\ \Delta_0^{(3)}&=u_3-3u_2+3u_1-u_0,\\ \hdotsfor{2}\\ \Delta_0^{(n-1)}&=u_{n-1}-\binom{n-1}{1}u_{n-2}+\cdots+(-1)^{n-1}u_0\end{aligned}\right.\tag{6}\]
for \(u_1\), \(u_2\), \(\cdots\), \(u_{n-1}\) and then finding \(u_n\), \(u_{n+1}\), \(\cdots\) by recurrence from the equations \Go{en-eq-86-5}{(5)} formed for \(\nu=0\), \(1\), \(2\), \(\cdots\). Since each of the two systems of numbers \(u_0\), \(u_1\), \(u_2\), \(\cdots\), \(u_{n-1}\) and \(u_0\), \(\Delta_0^{(1)}\), \(\Delta_0^{(2)}\), \(\cdots\), \(\Delta_0^{(n-1)}\) uniquely determines the other, we may also say: \emph{An arbitrary choice of the sequence of differences of order \(n\), \(\Delta_0^{(n)}\), \(\Delta_1^{(n)}\), \(\Delta_2^{(n)}\), \(\cdots\), together with a likewise arbitrary choice of the initial terms \(u_0\), \(u_1\), \(\cdots\), \(u_{n-1}\), uniquely determines the entire sequence \Go{en-eq-86-1}{(1)}.}

If the differences of the first order \Go{en-eq-86-2}{(2)} are all equal to one another and equal to the value \(\Delta\) different from \(0\), we call the sequence \Go{en-eq-86-1}{(1)} an ``\emph{arithmetic progression}'' with initial term \(u_0\) and difference \(\Delta\). In place of \(u_0\) and \(\Delta\) we can also give the progression by its first two terms \(u_0\), \(u_1\). This leads to the following general definition: \emph{We call the sequence \Go{en-eq-86-1}{(1)} an arithmetic progression of order \(n\) if the differences of order \(n\), \(\Delta_0^{(n)}\), \(\Delta_1^{(n)}\), \(\Delta_2^{(n)}\), \(\cdots\), all have one and the same value \(\Delta^{(n)}\) different from \(0\).} For an arithmetic progression of order at most \(n\) we then have the rule that all differences of order \((n+1)\) vanish.

By the last theorem, an arithmetic progression of order \(n\) is uniquely determined by its \(n\) initial terms \(u_0\), \(u_1\), \(\cdots\), \(u_{n-1}\) chosen at will and by the difference \(\Delta^{(n)}\), likewise chosen at will but different from \(0\). Since, for given \(u_0\), \(u_1\), \(\cdots\), \(u_{n-1}\), equation \Go{en-eq-86-5}{(5)} written for \(\nu=0\) shows that specifying \(u_n\) is equivalent to specifying \(\Delta_0^{(n)}\), we can also say: \emph{Given any \((n+1)\) initial terms \(u_0\), \(u_1\), \(\cdots\), \(u_n\) subject only to the condition}
\[\EqKey{en-eq-89-7}u_n-\binom{n}{1}u_{n-1}+\binom{n}{2}u_{n-2}-\cdots+(-1)^{n}u_0\neq 0\tag{7}\]
\emph{there is always one and only one arithmetic progression of order \(n\) with these initial terms}\Fn{Condition \Go{en-eq-89-7}{(7)} ensures that the progression is not already of some order \(<n\).}.

The preceding developments are closely connected with the calculations of \Go{en-1.1-s10}{§ 10}. Let us first recall that we can write any polynomial \(f(x)\) of degree \(n\) in one and only one way in the form \Go{en-eq-79-3}{(3)}, \NFolio{FR1}{25}\Go{en-f-FR1-21}{p. 21}, with \(b_n\) different from zero\Fn{If there were a second such representation with coefficients \(b_0'\), \(b_1'\), \(\cdots\), \(b_n'\), then on putting \(b_0'-b_0=c_0\), \(b_1'-b_1=c_1\), \(\cdots\) we should have in
\[c_0\binom{x}{0}+c_1\binom{x}{1}+\cdots+c_n\binom{x}{n}\]
a representation of the function that vanishes identically. If \(c_k\binom{x}{k}\) were the highest term actually present here, that is, the highest nonvanishing term, the function that vanishes identically would have leading coefficient \(\frac{c_k}{k!}\), which it does not.}. Recall further that the difference \(\Delta^{n}f(x)\) of order \(n\) of a polynomial of degree \(n\) is constant and different from \(0\), namely equal to \(b_n\). We now have the theorem: \emph{The values of any polynomial \(f(x)\) of degree \(n\) for \(x=0\), \(1\), \(2\), \(\cdots\) give an arithmetic progression of order \(n\):}
\[\EqKey{en-eq-90-8}u_0=f(0),\quad u_1=f(1),\quad u_2=f(2),\quad \cdots.\tag{8}\]
For by \Go{en-eq-86-5}{(5)} and equation \Go{en-eq-82-10}{(10)} of \Go{en-1.1-s10}{§ 10} (\Go{en-f-FR1-22}{p. 22}) we have in general for this sequence \Go{en-eq-90-8}{(8)}
\[\EqKey{en-eq-90-9}\Delta_{\nu}^{(\mu)}=\Delta^{\mu}f(\nu)\tag{9}\]
and so in particular \(\Delta_{\nu}^{(n)}=b_n\neq 0\). The theorem has a converse: \emph{For every arithmetic progression of order \(n\) there is a polynomial \(f(x)\) of degree \(n\) which generates the progression according to \Go{en-eq-90-8}{(8)} and which we will therefore call the ``generating function'' of the progression.} For any arithmetic progression of order \(n\) is uniquely determined by its initial terms \(u_0\), \(u_1\), \(u_2\), \(\cdots\), \(u_n\) subject to condition \Go{en-eq-89-7}{(7)}. By \Go{en-1.1-s10}{§ 10} there is one and only one polynomial of degree \(n\) for which \(f(0)\), \(f(1)\), \(f(2)\), \(\cdots\), \(f(n)\) have the given values \(u_0\), \(u_1\), \(u_2\), \(\cdots\), \(u_n\). The degree is actually \(n\) by \Go{en-eq-89-7}{(7)} and \Go{en-eq-80-5}{(5)} of \Go{en-1.1-s10}{§ 10} (\Go{en-f-FR1-21}{p. 21}). According to \Go{en-eq-90-8}{(8)} this function \(f(x)\) gives an arithmetic progression of order \(n\) which can be none other than the one before us, for it has the right initial terms \(u_0\), \(u_1\), \(u_2\), \(\cdots\), \(u_n\).

The value of the preceding discussion lies in the fact that it enables us to \emph{sum arithmetic progressions of higher order}. Let us be given an arithmetic progression \(u_0\), \(u_1\), \(u_2\), \(\cdots\) of order \(n\) with generating function \(f(x)\) given by equation \Go{en-eq-79-3}{(3)} of \Go{en-1.1-s10}{§ 10} (\Go{en-f-FR1-21}{p. 21}). We put
\[s_0=0,\quad s_m=u_0+u_1+u_2+\cdots+u_{m-1},\quad m>0\]
and have in \(s_0\), \(s_1\), \(s_2\), \(\cdots\) a sequence whose first differences form the given progression \(u_0\), \(u_1\), \(u_2\), \(\cdots\). Thus \(s_0\), \(s_1\), \(s_2\), \(\cdots\) is an arithmetic progression of order \((n+1)\), and since \(F(0)=s_0=0\) we write its generating function \(F(x)\) of degree \((n+1)\) in the form
\[F(x)=c_1\binom{x}{1}+c_2\binom{x}{2}+\cdots+c_{n+1}\binom{x}{n+1}.\]
The first difference of \(F(x)\), given by \Go{en-eq-81-9}{(9)} of \Go{en-1.1-s10}{§ 10} (\Go{en-f-FR1-22}{p. 22}) as
\[\Delta F(x)=c_1\binom{x}{0}+c_2\binom{x}{1}+\cdots+c_{n+1}\binom{x}{n},\]
\NFolio{FR1}{26}is the function of degree \(n\) that by rule \Go{en-eq-90-9}{(9)} gives for \(x=0\), \(1\), \(2\), \(\cdots\), \(n\) the first differences \(u_0\), \(u_1\), \(\cdots\), \(u_n\) of the sequence \(s_0\), \(s_1\), \(s_2\), \(\cdots\). Thus \(\Delta F(x)\) is our function \(f(x)\) with the representation \Go{en-eq-79-3}{(3)} of \Go{en-1.1-s10}{§ 10} (\Go{en-f-FR1-21}{p. 21}), and since there is only one possible representation of this kind we have \(c_1=b_0\), \(c_2=b_1\), \(\cdots\): \emph{The generating function \(F(x)\) of the sequence \(s_0\), \(s_1\), \(s_2\), \(\cdots\) is}
\[F(x)=b_0\binom{x}{1}+b_1\binom{x}{2}+b_2\binom{x}{3}+\cdots+b_n\binom{x}{n+1}\tag{10}\]
\emph{where by \Go{en-eq-80-5}{(5)} of \Go{en-1.1-s10}{§ 10} (\Go{en-f-FR1-21}{p. 21}) and \Go{en-eq-90-8}{(8)} the \(b_{\nu}\) are given by}
\[b_{\nu}=u_{\nu}-\binom{\nu}{1}u_{\nu-1}+\binom{\nu}{2}u_{\nu-2}-\cdots+(-1)^{\nu}u_0\tag{11}\]
\emph{the sum of the first \(m\) terms of the progression \(u_0\), \(u_1\), \(u_2\), \(\cdots\) is now given simply by}
\[u_0+u_1+u_2+\cdots+u_{m-1}=F(m).\]
As an example take \(f(x)=x^{3}\) and prove the equation
\[1^{3}+2^{3}+3^{3}+\cdots+m^{3}=\left[\frac{(m+1)m}{2}\right]^{2}\]
which says that the sum of the first \(m\) cubes is equal to the square of the \(m\)th triangular number.

\Head{\SecKey{1.1-s12}\HeadMark{1.1-h92}{§ 12. The Multinomial Theorem}§ 12. The Multinomial Theorem.}
The last form \Go{en-eq-73-10}{(10)} of the binomial theorem on \Go{en-f-FR1-19}{p. 19} has its counterpart in the following statement of the \emph{multinomial theorem:} The \(n\)th power of a polynomial \((x+y+z+\cdots)\) of arbitrarily many terms can be expanded in the form
\[\EqKey{en-eq-93-1}(x+y+z+\cdots)^{n}=n!\sum_{\lambda,\mu,\nu,\cdots}\frac{x^{\lambda}y^{\mu}z^{\nu}\cdots}{\lambda!\cdot\mu!\cdot\nu!\cdots}\tag{1}\]
where the sum extends over all decompositions
\[n=\lambda+\mu+\nu+\cdots\tag{2}\]
of the exponent \(n\) into nonnegative integers \(\lambda\), \(\mu\), \(\nu\), \(\cdots\). For sums of two terms we come back to the binomial theorem.

We prove equation \Go{en-eq-93-1}{(1)} by mathematical induction. Let the polynomial in \Go{en-eq-93-1}{(1)} have \(m\) terms. Suppose we have already proved theorem \Go{en-eq-93-1}{(1)} for all polynomials with fewer terms and thus for all powers of \((y+z+\cdots)\) as well. If we put this polynomial of \((m-1)\) terms equal to \(u\), we have by \Go{en-eq-73-10}{(10)} on \Go{en-f-FR1-19}{p. 19}
\[\EqKey{en-eq-94-3}(x+y+z+\cdots)^{n}=(x+u)^{n}=n!\sum_{\lambda,\varkappa}\frac{x^{\lambda}u^{\varkappa}}{\lambda!\cdot\varkappa!},\quad n=\lambda+\varkappa\tag{3}\]
where the sum extends over all decompositions \(n=\lambda+\varkappa\) of the exponent \(n\) into nonnegative integers \(\lambda\), \(\varkappa\). Now by hypothesis
\[\frac{u^{\varkappa}}{\varkappa!}=\sum_{\mu,\nu,\cdots}\frac{y^{\mu}\cdot z^{\nu}\cdots}{\mu!\cdot\nu!\cdots},\quad \varkappa=\mu+\nu+\cdots\]
\NFolio{FR1}{27}where the sum again extends over all decompositions of \(\varkappa\) into nonnegative integral summands \(\mu\), \(\nu\), \(\cdots\). Substituting these expressions for \(\frac{u^{\varkappa}}{\varkappa!}\) and \(\varkappa\) in equations \Go{en-eq-94-3}{(3)} proves the multinomial theorem for polynomials of \(m\) terms too, and hence in general.

We use the following symbol for the \emph{multinomial coefficients}:
\[\EqKey{en-eq-95-4}\binom{n}{\lambda,\mu,\nu,\cdots}=\frac{n!}{\lambda!\cdot\mu!\cdot\nu!\cdots}\tag{4}\]
by their very nature they are integers, so the fraction on the right of \Go{en-eq-95-4}{(4)} is only apparent\Fn{In keeping with equation \Go{en-eq-95-4}{(4)} we should write \(\binom{n}{\nu,n-\nu}\) for the binomial coefficients \(\binom{n}{\nu}\), but we retain the shortest notation \(\binom{n}{\nu}\).}. With this notation for the multinomial coefficients, equation \Go{en-eq-93-1}{(1)} takes the form
\[\EqKey{en-eq-95-5}(x+y+z+\cdots)^{n}=\sum_{\lambda,\mu,\nu,\cdots}\binom{n}{\lambda,\mu,\nu,\cdots}x^{\lambda}y^{\mu}z^{\nu}\cdots.\tag{5}\]
Rules \Go{en-eq-69-4}{(4)} and \Go{en-eq-70-5}{(5)} for binomial coefficients on \Go{en-f-FR1-17}{p. 17} ff. carry over easily to the coefficients \Go{en-eq-95-4}{(4)}. From the right side of \Go{en-eq-95-4}{(4)} any two multinomial coefficients with the same lower numbers \(\lambda\), \(\mu\), \(\nu\), \(\cdots\), merely in different order, are equal. But if we write out the multinomial theorem for the power \((n-1)\) according to \Go{en-eq-95-5}{(5)} and multiply once more by \((x+y+z+\cdots)\), expansion of the right side leads to the following rule:
\[\EqKey{en-eq-95-6}\binom{n}{\lambda,\mu,\nu,\cdots}=\binom{n-1}{\lambda-1,\mu,\nu,\cdots}+\binom{n-1}{\lambda,\mu-1,\nu,\cdots}+\binom{n-1}{\lambda,\mu,\nu-1,\cdots}+\cdots\tag{6}\]
where on the right we are to put equal to \(0\) all those terms, and only those, in which the number \(-1\) occurs among the lower numbers. Thus the right side of \Go{en-eq-95-6}{(6)} consists of a single term if and only if \((m-1)\) of the numbers \(\lambda\), \(\mu\), \(\nu\), \(\cdots\) are equal to \(0\) and hence one is equal to \(n\). In this case the multinomial coefficient on the left of \Go{en-eq-95-6}{(6)} has the value \(1\): \emph{On the right of \Go{en-eq-95-5}{(5)} only the terms with the powers \(x^{n}\), \(y^{n}\), \(z^{n}\), \(\cdots\) have coefficients \(1\). All the other coefficients are \(>1\).}

In particular we have the theorem: \emph{If the exponent \(n\) is a prime number, then apart from the coefficients \(1\) that occur with \(x^{n}\), \(y^{n}\), \(z^{n}\), \(\cdots\), all the other multinomial coefficients are integers divisible by \(n\).} For if all the numbers \(\lambda\), \(\mu\), \(\nu\), \(\cdots\) are less than \(n\), the prime factor \(n\) occurs in the numerator on the right of \Go{en-eq-95-4}{(4)} but not in the denominator.

\Head{\SecKey{1.1-s13}\HeadMark{1.1-h97}{§ 13. Theorems on the Derivatives of Polynomials}§ 13. Theorems on the Derivatives of Polynomials.}
Although we assume a knowledge of the differential calculus, we will nevertheless establish a few theorems on the derivatives of polynomials here by purely algebraic means. Our chief interest lies in the \NFolio{FR1}{28}method. In the polynomial of degree \(n\) we substitute for \(x\) the sum \((x+y)\) of two variables
\[f(x+y)=a_0(x+y)^{n}+a_1(x+y)^{n-1}+\cdots+a_{n-1}(x+y)+a_n\]
and expand each term on the right by the binomial theorem:
\[\EqKey{en-eq-98-1}f(x+y)=a_0\sum_{\nu=0}^{n}\binom{n}{\nu}x^{n-\nu}y^{\nu}+a_1\sum_{\nu=0}^{n-1}\binom{n-1}{\nu}x^{n-\nu-1}y^{\nu}+\cdots+a_n.\tag{1}\]
If we arrange the right side in ascending powers of the second variable \(y\), the coefficient of \(y^{\nu}\) is the following function of degree \((n-\nu)\) in \(x\):
\[\EqKey{en-eq-98-2}a_0\binom{n}{\nu}x^{n-\nu}+a_1\binom{n-1}{\nu}x^{n-\nu-1}+a_2\binom{n-2}{\nu}x^{n-\nu-2}+\cdots+a_{n-\nu}\binom{\nu}{\nu}.\tag{2}\]
The binomial coefficients that occur here all have the number \(\nu\) below. We denote the product of expression \Go{en-eq-98-2}{(2)} and the factorial of \(\nu\) by \(f^{(\nu)}(x)\):
\[\EqKey{en-eq-98-3}\left\{\begin{gathered}f^{(\nu)}(x)=a_0n(n-1)\cdots(n-\nu+1)x^{n-\nu}\\ +a_1(n-1)(n-2)\cdots(n-\nu)x^{n-\nu-1}+\cdots\\ +a_{n-\nu-1}(\nu+1)\nu(\nu-1)\cdots 2x+a_{n-\nu}\nu(\nu-1)\cdots 2\cdot 1\end{gathered}\right.\tag{3}\]
and call this function of degree \((n-\nu)\) the \emph{derived function} or \emph{derivative of order \(\nu\)} or, more briefly still, the \emph{\(\nu\)th derivative} of \(f(x)\). For the first three orders we use the shorter notation \(f'(x)\), \(f''(x)\), \(f'''(x)\). The derivative of order \(n\) is constant and equal to \(a_0\cdot n!\). By \Go{en-eq-98-2}{(2)} the term free of \(y\) on the rearranged right side of \Go{en-eq-98-1}{(1)} equals the function \(f(x)\) itself, which in a sense is its own zeroth derivative. Equation \Go{en-eq-98-1}{(1)} now reads, with its right side rearranged,
\[\EqKey{en-eq-98-4}f(x+y)=f(x)+f'(x)\frac{y}{1!}+f''(x)\frac{y^{2}}{2!}+f'''(x)\frac{y^{3}}{3!}+\cdots+f^{(n)}(x)\frac{y^{n}}{n!}.\tag{4}\]

In the differential calculus we calculate the derivatives of \(f(x)\) by repeated ``differentiation'' and also write them in the form
\[f'(x)=\frac{df(x)}{dx},\quad f''(x)=\frac{d^{2}f(x)}{dx^{2}},\quad \cdots,\quad f^{(n)}(x)=\frac{d^{n}f(x)}{dx^{n}}\]
as ``\emph{differential quotients}.'' Here, in accordance with equation \Go{en-eq-98-3}{(3)}, we take the passage from \(f(x)\) to \(f^{(\nu)}(x)\) in a purely algebraic sense as the replacement of each power \(x^{m}\) by the product
\[m(m-1)\cdots(m-\nu+1)x^{m-\nu}\]
with all powers for which \(m<\nu\) replaced by \(0\). This view also allows us to form derivatives of orders \(\nu>n\) of \(f(x)\), but these would all be equal to the polynomial that vanishes identically. To denote the passage from a polynomial to its \(\nu\)th derivative we use the \NFolio{FR1}{29}symbol \(D_{\nu}\) customary also in the differential calculus, with \(D\) as a short form of \(D_1\). Equation \Go{en-eq-98-4}{(4)}, which we may then also write in the form
\[f(x+y)=f(x)+D_1f(x)\frac{y}{1!}+D_2f(x)\frac{y^{2}}{2!}+\cdots+D_nf(x)\frac{y^{n}}{n!},\tag{5}\]
is ``\emph{Taylor's formula}'' of the differential calculus, and we will call it by that name here too.

For the derivatives of polynomials we have the law
\[\EqKey{en-eq-100-6}D_{\mu}\bigl(D_{\nu}f(x)\bigr)=D_{\mu+\nu}f(x)\tag{6}\]
that is, the \(\mu\)th derivative of the \(\nu\)th derivative \(f^{(\nu)}(x)\) equals the \((\mu+\nu)\)th derivative of the original function \(f(x)\). For replacing \(x^{m}\) first by \(m(m-1)\cdots(m-\nu+1)x^{m-\nu}\) and then \(x^{m-\nu}\) by the product \((m-\nu)(m-\nu-1)\cdots(m-\nu-\mu+1)x^{m-\nu-\mu}\) amounts to replacing \(x^{m}\) by \(m(m-1)\cdots\bigl(m-(\mu+\nu)+1\bigr)x^{m-(\mu+\nu)}\). The two familiar rules of the differential calculus
\[D_{\nu}[c\cdot f(x)]=c\cdot D_{\nu}f(x),\quad D_{\nu}[f(x)+g(x)]=D_{\nu}f(x)+D_{\nu}g(x)\tag{7}\]
where \(c\) in the first equation is a constant factor, follow even more directly from the meaning of \(D_{\nu}\).

For polynomials we can easily derive the product rules of the differential calculus by purely algebraic means as well. Let \(F(x)=f(x)g(x)\) be the product of two polynomials of degrees \(n\) and \(m\). If we multiply the two equations
\[\EqKey{en-eq-101-8}\left\{\begin{aligned}f(x+y)&=f(x)+\frac{f'(x)}{1!}y+\frac{f''(x)}{2!}y^{2}+\cdots+\frac{f^{(n)}(x)}{n!}y^{n},\\ g(x+y)&=g(x)+\frac{g'(x)}{1!}y+\frac{g''(x)}{2!}y^{2}+\cdots+\frac{g^{(m)}(x)}{m!}y^{m},\end{aligned}\right.\tag{8}\]
and arrange the product in ascending powers of \(y\), we come to Taylor's formula for \(F(x)=f(x)g(x)\). Here we find the coefficient \(\frac{1}{\nu!}D_{\nu}F(x)=\frac{1}{\nu!}D_{\nu}[f(x)g(x)]\) of the power \(y^{\nu}\) in the form [cf. \Go{en-eq-19-2}{(2)}, \Go{en-1.1-s1}{§ 1}, \Go{en-f-FR1-4}{p. 4}]
\[\begin{gathered}\frac{1}{\nu!}D_{\nu}[f(x)g(x)]=\frac{f^{(\nu)}(x)}{\nu!}g(x)+\frac{f^{(\nu-1)}(x)}{(\nu-1)!}\frac{g'(x)}{1!}\\ +\frac{f^{(\nu-2)}(x)}{(\nu-2)!}\frac{g''(x)}{2!}+\cdots+f(x)\frac{g^{(\nu)}(x)}{\nu!},\end{gathered}\]
where, in accordance with our convention above, all derivatives whose order exceeds the degree of the function \(f(x)\) or \(g(x)\) in question represent the function that vanishes identically. If we multiply the last equation by \(\nu!\) and drop the arguments \(x\) for brevity, we have the following rule for calculating the \(\nu\)th derivative of a product \(f(x)g(x)\):
\[\EqKey{en-eq-101-9}D_{\nu}(f\cdot g)=f^{(\nu)}g+\binom{\nu}{1}f^{(\nu-1)}g'+\binom{\nu}{2}f^{(\nu-2)}g''+\cdots+fg^{(\nu)}.\tag{9}\]

\NFolio{FR1}{30}Further, given a product \(F(x)=f(x)g(x)h(x)\cdots\varphi(x)\) of any number of functions, add to equations \Go{en-eq-101-8}{(8)} the corresponding ones for \(h(x+y)\), \(\cdots\), \(\varphi(x+y)\), multiply all these equations together and arrange the product in ascending powers of \(y\), finding at least the coefficient of the first power \(y\), which gives the first derivative of \(F(x)\). If we again omit the arguments \(x\) of the functions, we find: For a product \(f(x)g(x)h(x)\cdots\varphi(x)\) of any number of functions we calculate the derivative \(D(fgh\cdots\varphi)\) in the form
\[\EqKey{en-eq-102-10}D(fgh\cdots\varphi)=f'gh\cdots\varphi+fg'h\cdots\varphi+fgh'\cdots\varphi+\cdots+fgh\cdots\varphi'\tag{10}\]
where the number of terms on the right equals the number of factors \(f\), \(g\), \(h\), \(\cdots\) and in each term just one factor of the original product has been replaced by a derivative. The two formulas \Go{en-eq-101-9}{(9)} and \Go{en-eq-102-10}{(10)} have the rule \(D(fg)=f'g+fg'\) in common as their simplest special case. We can also write rule \Go{en-eq-102-10}{(10)} in the form
\[\frac{D(fgh\cdots\varphi)}{fgh\cdots\varphi}=\frac{f'}{f}+\frac{g'}{g}+\frac{h'}{h}+\cdots+\frac{\varphi'}{\varphi}.\tag{11}\]

The derivative of a linear function \((x-\alpha)\) is constant \(=1\). Thus if we apply rule \Go{en-eq-102-10}{(10)} to the product of \(n\) linear functions \(x-\alpha_1\), \(x-\alpha_2\), \(\cdots\), \(x-\alpha_n\), which we will at once denote again by \(f(x)\),
\[\EqKey{en-eq-103-12}f(x)=(x-\alpha_1)(x-\alpha_2)\cdots(x-\alpha_n)\tag{12}\]
we find
\[\EqKey{en-eq-103-13}\left\{\begin{gathered}f'(x)=(x-\alpha_2)(x-\alpha_3)\cdots(x-\alpha_n)+(x-\alpha_1)(x-\alpha_3)\cdots(x-\alpha_n)+\\ \cdots+(x-\alpha_1)(x-\alpha_2)\cdots(x-\alpha_{n-1}),\end{gathered}\right.\tag{13}\]
which we may also write
\[\EqKey{en-eq-103-14}f'(x)=\frac{f(x)}{x-\alpha_1}+\frac{f(x)}{x-\alpha_2}+\cdots+\frac{f(x)}{x-\alpha_n}.\tag{14}\]
Putting successively \(x=\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) in \Go{en-eq-103-13}{(13)} gives
\[\EqKey{en-eq-103-15}\left\{\begin{aligned}f'(\alpha_1)&=(\alpha_1-\alpha_2)(\alpha_1-\alpha_3)\cdots(\alpha_1-\alpha_n),\\ f'(\alpha_2)&=(\alpha_2-\alpha_1)(\alpha_2-\alpha_3)\cdots(\alpha_2-\alpha_n),\\ \hdotsfor{2}\\ f'(\alpha_n)&=(\alpha_n-\alpha_1)(\alpha_n-\alpha_2)\cdots(\alpha_n-\alpha_{n-1}).\end{aligned}\right.\tag{15}\]

One more remark on the notation for polynomials. It is often, though by no means always, useful to equip a polynomial of degree \(n\) with the binomial coefficients of the \(n\)th power. By this ``notation with binomial coefficients'' we mean that in place of our previous representation \Go{en-eq-17-1}{(1)} on \Go{en-f-FR1-4}{p. 4} of a polynomial \(f(x)\) we use the following:
\[\EqKey{en-eq-104-16}f(x)=a_0x^{n}+\binom{n}{1}a_1x^{n-1}+\binom{n}{2}a_2x^{n-2}+\cdots+\binom{n}{n-1}a_{n-1}x+a_n\tag{16}\]
or, on expanding,
\[f(x)=a_0x^{n}+\frac{n}{1}a_1x^{n-1}+\frac{n(n-1)}{1\cdot 2}a_2x^{n-2}+\cdots+a_n.\tag{17}\]
\NFolio{FR1}{31}We can see how this notation may sometimes be more convenient if, for example, we calculate the derivatives, for which we have the equations
\[\left\{\begin{aligned}\frac{1}{n}f'(x)&=a_0x^{n-1}+\binom{n-1}{1}a_1x^{n-2}+\binom{n-1}{2}a_2x^{n-3}+\cdots+a_{n-1},\\ \frac{1}{n(n-1)}f''(x)&=a_0x^{n-2}+\binom{n-2}{1}a_1x^{n-3}+\binom{n-2}{2}a_2x^{n-4}+\cdots+a_{n-2},\\ \hdotsfor{2}\end{aligned}\right.\tag{18}\]
where the right sides again follow the simple rule of formation of the right side of equation \Go{en-eq-104-16}{(16)} for the degrees \(n-1\), \(n-2\), \(\cdots\).

\Head{\SecKey{1.1-s14}\HeadMark{1.1-h105}{§ 14. Interpolation Formula and Partial Fractions}§ 14. Interpolation Formula and Partial Fractions.}
With a couple of immaterial changes in form, the interpolation problem stated at the beginning of \Go{en-1.1-s10}{§ 10} (\Go{en-f-FR1-20}{p. 20}) reads as follows: \emph{Find a polynomial \(\varphi(x)=b_0x^{n-1}+b_1x^{n-2}+\cdots+b_{n-1}\) of degree \((n-1)\) which for \(n\) arbitrarily chosen, mutually distinct values \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) of \(x\) takes the \(n\) arbitrarily prescribed values \(\varphi(\alpha_1)\), \(\varphi(\alpha_2)\), \(\cdots\), \(\varphi(\alpha_n)\).}

To solve this problem, let \(f(x)\) mean the function \(f(x)\) of degree \(n\) given by \Go{en-eq-103-12}{(12)} on \Go{en-f-FR1-30}{p. 30}, formed with the present \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\), and define \(n\) functions \(f_1(x)\), \(f_2(x)\), \(\cdots\), \(f_n(x)\) of degree \((n-1)\) by
\[\EqKey{en-eq-107-1}f_1(x)=\frac{f(x)}{x-\alpha_1},\quad f_2(x)=\frac{f(x)}{x-\alpha_2},\quad \cdots,\quad f_n(x)=\frac{f(x)}{x-\alpha_n}\tag{1}\]
or, on expanding,
\[\left\{\begin{aligned}f_1(x)&=(x-\alpha_2)(x-\alpha_3)\cdots(x-\alpha_n),\\ f_2(x)&=(x-\alpha_1)(x-\alpha_3)\cdots(x-\alpha_n),\\ \hdotsfor{2}\\ f_n(x)&=(x-\alpha_1)(x-\alpha_2)\cdots(x-\alpha_{n-1}).\end{aligned}\right.\tag{2}\]
By \Go{en-eq-102-10}{(10)} on \Go{en-f-FR1-30}{p. 30} we find for the derivative \(f'(x)\) the expression
\[f'(x)=f_1(x)+f_2(x)+\cdots+f_n(x)\tag{3}\]
and we have the rules
\[\EqKey{en-eq-107-4}f'(\alpha_{\nu})=f_{\nu}(\alpha_{\nu}),\quad f_{\mu}(\alpha_{\nu})=0,\quad \mu\gtrless\nu.\tag{4}\]

Since \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) are distinct, none of the \(n\) numbers \(f'(\alpha_1)\), \(f'(\alpha_2)\), \(\cdots\), \(f'(\alpha_n)\) equals \(0\). By \Go{en-eq-107-4}{(4)} we have in
\[\EqKey{en-eq-108-5}\varphi(x)=\varphi(\alpha_1)\frac{f_1(x)}{f'(\alpha_1)}+\varphi(\alpha_2)\frac{f_2(x)}{f'(\alpha_2)}+\cdots+\varphi(\alpha_n)\frac{f_n(x)}{f'(\alpha_n)}\tag{5}\]
a function \(\varphi(x)\) of the desired kind. We call this equation \emph{\Sp{Lagrange}'s interpolation formula.}

We now have the further theorem: \emph{There is only one function \(\varphi(x)\) that satisfies the conditions of our problem, namely the function \Go{en-eq-108-5}{(5)}.} At any rate \NFolio{FR1}{32}this theorem holds for \(n=2\) (and \(n=1\)), for the two equations \(b_0\alpha_1+b_1=\varphi(\alpha_1)\), \(b_0\alpha_2+b_1=\varphi(\alpha_2)\) have only the following solution for the coefficients \(b_0\) and \(b_1\):
\[b_0=\frac{\varphi(\alpha_1)-\varphi(\alpha_2)}{\alpha_1-\alpha_2},\quad b_1=\frac{\alpha_1\varphi(\alpha_2)-\alpha_2\varphi(\alpha_1)}{\alpha_1-\alpha_2}.\]
We assume that the assertion still holds up to and including the case \((n-1)\) and then show easily by mathematical induction that it holds for the case \(n\) too, and hence in general. For if \(\varphi(x)\) is now any function that satisfies the conditions of the problem stated at the beginning of this section, the function \([\varphi(x)f_1(\alpha_1)-\varphi(\alpha_1)f_1(x)]\) of degree \((n-1)\) vanishes for \(x=\alpha_1\) and thus by \Go{en-eq-36-5}{(5)} of \Go{en-1.1-s4}{§ 4}, \Go{en-f-FR1-8}{p. 8}, has the divisor \((x-\alpha_1)\). We put
\[\EqKey{en-eq-109-6}\varphi(x)-\varphi(\alpha_1)\frac{f_1(x)}{f_1(\alpha_1)}=(x-\alpha_1)\psi(x)\tag{6}\]
and have in \(\psi(x)\) a function of degree \((n-2)\) which for \(x=\alpha_2\), \(\alpha_3\), \(\cdots\), \(\alpha_n\) takes the following values:
\[\psi(\alpha_2)=\frac{\varphi(\alpha_2)}{\alpha_2-\alpha_1},\quad \psi(\alpha_3)=\frac{\varphi(\alpha_3)}{\alpha_3-\alpha_1},\cdots,\psi(\alpha_n)=\frac{\varphi(\alpha_n)}{\alpha_n-\alpha_1}.\]
By hypothesis these values uniquely determine the function \(\psi(x)\). Thus by \Go{en-eq-109-6}{(6)} they uniquely determine the function \(\varphi(x)\) as well.

The preceding argument calls for a supplementary remark. Up to now we have always assumed that a ``function of degree \((n-1)\)'' actually reaches this degree. Yet it is by no means out of the question that, when we arrange the function \(\varphi(x)\) given by \Go{en-eq-108-5}{(5)} in descending powers of \(x\), terms in \(x^{n-1}\), \(x^{n-2}\), \(\cdots\) may drop out because their coefficients vanish. We must therefore state the problem of interpolation more precisely \emph{by asking for a function \(\varphi(x)\) of degree \(<n\).} We will keep to this more precise statement from now on.

Let \(\varphi(x)\) now be any polynomial of degree \(<n\) that for \(n\) arbitrarily chosen but distinct values \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) of \(x\) has the values \(\varphi(\alpha_1)\), \(\varphi(\alpha_2)\), \(\cdots\), \(\varphi(\alpha_n)\). Then, as we have just seen, these \(n\) values \(\varphi(\alpha_1)\), \(\varphi(\alpha_2)\), \(\cdots\), \(\varphi(\alpha_n)\) alone uniquely determine \(\varphi(x)\), and we can write it in the form \Go{en-eq-108-5}{(5)}. Replacing the functions \(f_{\nu}(x)\) according to \Go{en-eq-107-1}{(1)} and dividing by \(f(x)\), we have the theorem: \emph{Every proper rational fraction (\Go{en-f-FR1-9}{p. 9}) whose denominator is the product \(f(x)\) of \(n\) distinct linear functions \((x-\alpha_{\nu})\) can be written in the form}
\[\EqKey{en-eq-111-7}\frac{\varphi(x)}{f(x)}=\frac{\varphi(\alpha_1)}{(x-\alpha_1)f'(\alpha_1)}+\frac{\varphi(\alpha_2)}{(x-\alpha_2)f'(\alpha_2)}+\cdots+\frac{\varphi(\alpha_n)}{(x-\alpha_n)f'(\alpha_n)}\tag{7}\]
\emph{as a sum of \(n\) so-called ``partial fractions,'' each with constant numerator and linear denominator.}

We can easily extend this representation \Go{en-eq-111-7}{(7)} to improper fractions as well. If the numerator \(\varphi(x)\) has degree \(m\geqq n\), \NFolio{FR1}{33}while the denominator is the same function \(f(x)\) as before, let the division of \(\varphi(x)\) by \(f(x)\) give as quotient the polynomial \(g(x)\) of degree \((m-n)\) and as remainder the function \(\varphi_1(x)\):
\[\EqKey{en-eq-112-8}\varphi(x)=g(x)f(x)+\varphi_1(x).\tag{8}\]
We then apply the representation \Go{en-eq-111-7}{(7)} to \(\varphi_1(x)\), but by \Go{en-eq-112-8}{(8)} itself we can replace the values \(\varphi_1(\alpha_\nu)\) by the equal values \(\varphi(\alpha_\nu)\): \emph{An improper fraction whose denominator is the product of \(n\) distinct linear functions \((x-\alpha_\nu)\) admits the decomposition into partial fractions}
\[\EqKey{en-eq-112-9}\frac{\varphi(x)}{f(x)}=g(x)+\frac{\varphi(\alpha_1)}{(x-\alpha_1)f'(\alpha_1)}+\frac{\varphi(\alpha_2)}{(x-\alpha_2)f'(\alpha_2)}+\cdots+\frac{\varphi(\alpha_n)}{(x-\alpha_n)f'(\alpha_n)}\tag{9}\]
\emph{where \(g(x)\) is the polynomial that occurs as quotient when we divide \(\varphi(x)\) by \(f(x)\).}

To establish a few remarkable relations, put \(\varphi(x)=x^{m+1}\), taking \(m\) to be one of the numbers \(0\), \(1\), \(2\), \(\cdots\), \(n-2\). The left side of the corresponding equation \Go{en-eq-111-7}{(7)} vanishes for \(x=0\) unless we have \(m=0\) and at the same time one of the numbers \(\alpha\), say \(\alpha_1\), equals \(0\). But for \(x=0\) equation \Go{en-eq-111-7}{(7)} gives the relation
\[\EqKey{en-eq-113-10}\frac{\alpha_1^{m}}{f'(\alpha_1)}+\frac{\alpha_2^{m}}{f'(\alpha_2)}+\cdots+\frac{\alpha_n^{m}}{f'(\alpha_n)}=0,\quad m=0,1,2,\cdots,n-2.\tag{10}\]
Relation \Go{en-eq-113-10}{(10)} holds even in the case just excluded. For when \(\varphi(x)=x\) and \(\alpha_1=0\), equation \Go{en-eq-111-7}{(7)} reads
\[\frac{x}{f(x)}=\frac{1}{f_1(x)}=\frac{\alpha_2}{(x-\alpha_2)f'(\alpha_2)}+\frac{\alpha_3}{(x-\alpha_3)f'(\alpha_3)}+\cdots+\frac{\alpha_n}{(x-\alpha_n)f'(\alpha_n)}.\]
From this we read off for \(x=0\)
\[\frac{1}{f_1(0)}=\frac{1}{f'(0)}=\frac{1}{f'(\alpha_1)}=-\frac{1}{f'(\alpha_2)}-\frac{1}{f'(\alpha_3)}-\cdots-\frac{1}{f'(\alpha_n)}.\]
If we substitute \(\varphi(x)=x^{n}\) in \Go{en-eq-112-8}{(8)}, we have \(g(x)=1\), and equation \Go{en-eq-112-9}{(9)} gives correspondingly
\[\EqKey{en-xq-33-11}\frac{\alpha_1^{n-1}}{f'(\alpha_1)}+\frac{\alpha_2^{n-1}}{f'(\alpha_2)}+\cdots+\frac{\alpha_n^{n-1}}{f'(\alpha_n)}=1.\tag{11}\]

For completeness let us carry out the decomposition into partial fractions here and now for the case where \(f(x)\) is a product of linear functions that are no longer all distinct. We may assume at once that the rational function is a proper fraction, since otherwise by the last theorem of \Go{en-1.1-s4}{§ 4}, \Go{en-f-FR1-9}{p. 9}, we can write it as the sum of a polynomial and a proper fraction with the same denominator \(f(x)\). We put
\[f(x)=(x-\alpha)^{\nu}f_1(x)\]
\NFolio{FR1}{34}where the function \(f_1(x)\) of degree \((n-\nu)\) no longer contains the divisor \((x-\alpha)\) and \(\nu\) is any natural number. We can then write
\[\varphi(x)-\frac{\varphi(\alpha)}{f_1(\alpha)}f_1(x)=(x-\alpha)\varphi_1(x)\]
since the function on the left, of degree at most \((n-1)\), vanishes for \(x=\alpha\) and thus has the divisor \((x-\alpha)\). The quotient \(\varphi_1(x)\) is a polynomial of degree at most \((n-2)\). From the last equation, on dividing by \((x-\alpha)^{\nu}f_1(x)\), we have
\[\EqKey{en-eq-114-12}\frac{\varphi(x)}{(x-\alpha)^{\nu}f_1(x)}=\frac{\varphi(\alpha)}{(x-\alpha)^{\nu}f_1(\alpha)}+\frac{\varphi_1(x)}{(x-\alpha)^{\nu-1}f_1(x)}\tag{12}\]
where the first term on the right is a first \emph{``partial fraction'' with constant numerator and a power of the linear function \((x-\alpha)\) in the denominator}, while the second term is a proper fraction with one factor \((x-\alpha)\) less in its denominator than in the denominator on the left. We can treat the second term by the same method and continue in the same way. \emph{Thus, when higher powers of linear functions occur in the denominator, we have the following form for the decomposition into partial fractions:}
\[\frac{\varphi(x)}{f(x)}=\frac{\varphi(\alpha)}{(x-\alpha)^{\nu}f_1(\alpha)}+\frac{\varphi_1(\alpha)}{(x-\alpha)^{\nu-1}f_1(\alpha)}+\cdots+\frac{\varphi_{\nu-1}(\alpha)}{(x-\alpha)f_1(\alpha)}+\frac{\varphi_{\nu}(x)}{f_1(x)}.\tag{13}\]
We then deal with the proper fraction in the last term in the same way for the other linear factors.

\Head{\SecKey{1.1-s15}\HeadMark{1.1-h115}{§ 15. Expansion of Fractional Rational Functions}§ 15. Expansion of Fractional Rational Functions.}
So far we have carried the division of an arbitrary function \(\varphi(x)\) of degree \(m\) by a function \(f(x)\) of degree \(n\) only to the point where we have a remainder of degree \(<n\). If we continue the process another \(\nu\) steps, the quotients show the powers \(x^{-1}\), \(x^{-2}\), \(\cdots\), \(x^{-\nu}\). At each step the highest term of the remainder drops out and a further term with a negative exponent of \(x\) appears. Thus after \(\nu\) steps we have a remainder which, multiplied by \(x^{\nu}\), gives a polynomial \(\psi(x)\) of degree at most \((n-1)\). We arrive at an expansion
\[\EqKey{en-eq-116-1}\begin{aligned}\frac{\varphi(x)}{f(x)}=c_{-m+n}x^{m-n}+c_{-m+n+1}x^{m-n-1}+\cdots+c_{-1}x+c_0\\+\frac{c_1}{x}+\cdots+\frac{c_\nu}{x^{\nu}}+\frac{\psi(x)}{x^{\nu}f(x)}\end{aligned}\tag{1}\]
of the fractional rational function on the left, where of course terms with nonnegative exponents occur only when the function on the left is an improper fraction.

We have the following theorem: \emph{The expansion} \Go{en-eq-116-1}{(1)} \emph{of the fraction on the left is uniquely determined once we specify the natural number \(\nu\) and require the last term to be the quotient} \NFolio{FR1}{35}\emph{of a proper rational fraction by the power \(x^{\nu}\).} For if we put
\[\EqKey{en-eq-117-2}\frac{\varphi(x)}{f(x)}=c'_{-m+n}x^{m-n}+c'_{-m+n+1}x^{m-n-1}+\cdots+\frac{c'_\nu}{x^{\nu}}+\frac{1}{x^{\nu}}R(x)\tag{2}\]
where \(R(x)\) is a proper fraction, we find first by multiplying \Go{en-eq-117-2}{(2)} by \(x^{\nu}f(x)\) that \(R(x)f(x)\) is a polynomial \(\chi(x)\). The degree of \(\chi(x)\) is \(<n\), since \(R(x)\) is a proper fraction. Now subtracting equations \Go{en-eq-116-1}{(1)} and \Go{en-eq-117-2}{(2)} from one another and multiplying by \(x^{\nu}\) gives
\[(c'_{-m+n}-c_{-m+n})x^{m-n+\nu}+\cdots+(c'_{\nu-1}-c_{\nu-1})x+(c'_\nu-c_\nu)=\frac{\psi(x)-\chi(x)}{f(x)}.\]
Thus the function \([\psi(x)-\chi(x)]\) has the divisor \(f(x)\). But since it falls short of the degree \(n\) of the denominator \(f(x)\), it vanishes identically. Thus we have
\[\chi(x)=\psi(x),\quad c'_{-m+n}=c_{-m+n},\quad\cdots,\quad c'_\nu=c_\nu.\]
This proves the theorem.

Now let
\[\EqKey{en-eq-118-3}\left\{\begin{aligned}&c_{-k}x^{k}+c_{-k+1}x^{k-1}+\cdots+c_0+\frac{c_1}{x}+\cdots+\frac{c_\nu}{x^{\nu}}+\frac{1}{x^{\nu}}R(x),\\&d_{-l}x^{l}+d_{-l+1}x^{l-1}+\cdots+d_0+\frac{d_1}{x}+\cdots+\frac{d_\mu}{x^{\mu}}+\frac{1}{x^{\mu}}S(x)\end{aligned}\right.\tag{3}\]
with proper fractions \(R(x)\), \(S(x)\) be expansions \Go{en-eq-116-1}{(1)} of any two fractions. If, say, \(\mu\geqq\nu\), put
\[\frac{1}{x^{\mu}}S(x)=\frac{1}{x^{\nu}}\cdot\frac{S(x)}{x^{\mu-\nu}},\quad\frac{d_{\nu+i}}{x^{\nu+i}}=\frac{1}{x^{\nu}}\cdot\frac{d_{\nu+i}}{x^{i}},\quad i=1,2,\cdots\]
and note that the sum of two or more proper fractions is always itself a proper fraction. We can then put the sum of the expressions \Go{en-eq-118-3}{(3)} in the form
\[\cdots+\frac{c_1+d_1}{x}+\cdots+\frac{c_\nu+d_\nu}{x^{\nu}}+\frac{1}{x^{\nu}}T(x)\]
where \(T(x)\) is again a proper fraction. The argument carries over easily to sums of more than two expressions \Go{en-eq-118-3}{(3)}. In view of the theorem above we conclude: \emph{Given expansions} \Go{en-eq-116-1}{(1)} \emph{of two or more fractions ending with the exponents \(\nu\), \(\mu\), \(\lambda\), \(\cdots\), by adding and collecting like powers of \(x\) we find the expansion} \Go{en-eq-116-1}{(1)} \emph{for the sum of the given functions as far as the least of the exponents \(\nu\), \(\mu\), \(\lambda\), \(\cdots\).}

As an example of an expansion \Go{en-eq-116-1}{(1)} take
\[\EqKey{en-eq-119-4}\frac{1}{x-\alpha}=\frac{1}{x}+\frac{\alpha}{x^{2}}+\frac{\alpha^{2}}{x^{3}}+\cdots+\frac{\alpha^{\nu-1}}{x^{\nu}}+\frac{1}{x^{\nu}}\frac{\alpha^{\nu}}{x-\alpha}.\tag{4}\]
\NFolio{FR1}{36}For the function given in \Go{en-eq-112-9}{(9)} of \Go{en-1.1-s14}{§ 14} (\Go{en-f-FR1-33}{p. 33}) we should thus have an expansion \Go{en-eq-116-1}{(1)} in which the coefficients \(c_1\), \(c_2\), \(\cdots\), \(c_\nu\) have the following values:
\[c_1=\sum_{i=1}^{n}\frac{\varphi(\alpha_i)}{f'(\alpha_i)},\quad c_2=\sum_{i=1}^{n}\frac{\alpha_i\varphi(\alpha_i)}{f'(\alpha_i)},\quad\cdots,\quad c_\nu=\sum_{i=1}^{n}\frac{\alpha_i^{\nu-1}\varphi(\alpha_i)}{f'(\alpha_i)}.\tag{5}\]
In particular, if \(\varphi(x)\) is the derivative \(f'(x)\) of \(f(x)\), then \(c_1\), \(c_2\), \(\cdots\) are the sums of powers of \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\):
\[c_1=n,\quad c_2=\sum_{i=1}^{n}\alpha_i,\quad c_3=\sum_{i=1}^{n}\alpha_i^{2},\quad\cdots,\quad c_\nu=\sum_{i=1}^{n}\alpha_i^{\nu-1}.\tag{6}\]

We can also state a theorem on the multiplication of two expressions \Go{en-eq-118-3}{(3)}, taking \(\mu\) and \(\nu\) to have been chosen to satisfy the conditions \(\mu>k\), \(\nu>l\). Suppose, say, that \(\mu-k\geqq\nu-l\). In multiplying out the expressions \Go{en-eq-118-3}{(3)} and arranging in descending powers of \(x\) we first write down the terms in the powers \(x^{k+l}\), \(x^{k+l-1}\), \(\cdots\), \(x^{-(\nu-l)}\), whose coefficients we calculate from the \(c\), \(d\) according to rule \Go{en-eq-19-2}{(2)} of \Go{en-1.1-s1}{§ 1} (\Go{en-f-FR1-4}{p. 4}). We can then write all remaining terms as products of \(x^{-(\nu-l)}\) and proper fractions. This gives us the theorem: \emph{If for two rational functions we are given in} \Go{en-eq-118-3}{(3)} \emph{expansions} \Go{en-eq-116-1}{(1)} \emph{with \(\mu>k\), \(\nu>l\), then under the assumption \(\mu-k\geqq\nu-l\) we have for the product of these functions the expansion}
\[e_{-k-l}x^{k+l}+e_{-k-l+1}x^{k+l-1}+\cdots+\frac{e_{\nu-l}}{x^{\nu-l}}+\frac{1}{x^{\nu-l}}U(x)\tag{7}\]
\emph{where we calculate the coefficients \(e\) from the \(c\), \(d\) by the formulas}
\[\begin{gathered}e_{-k-l+i}=c_{-k}d_{-l+i}+c_{-k+1}d_{-l+i-1}+\cdots+c_{-k+i}d_{-l},\\i=0,1,2,\cdots,\nu+k\end{gathered}\tag{8}\]
\emph{and \(U(x)\) is a proper fraction.}

\Head{\SecKey{1.1-s16}\HeadMark{1.1-h121}{§ 16. Notation for Polynomials in Several Variables}§ 16. Notation for Polynomials in Several Variables.}
In \Go{en-eq-21-3}{(3)} of \Go{en-1.1-s1}{§ 1} (\Go{en-f-FR1-5}{p. 5}) we used the notation
\[\EqKey{en-eq-122-1}f(x,y,z,\cdots)=\sum_{\lambda,\mu,\cdots}a_{\lambda,\mu,\nu,\cdots}x^{\lambda}y^{\mu}z^{\nu}\cdots\tag{1}\]
for a polynomial in \(m\) variables \(x\), \(y\), \(z\), \(\cdots\). Here we suppose all terms with the same sequence of exponents \(\lambda\), \(\mu\), \(\nu\), \(\cdots\) to have been collected into a single term. We call the sum \((\lambda+\mu+\nu+\cdots)\) the \emph{degree} of the term. If the highest degree on the right of \Go{en-eq-122-1}{(1)} is \(n\), we call \(f(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\) a \emph{function of degree \(n\)}. If all the systems of nonnegative integers \(\lambda\), \(\mu\), \(\nu\), \(\cdots\) that satisfy the condition
\[\EqKey{en-eq-122-2}\lambda+\mu+\nu+\cdots\leqq n\tag{2}\]
occur on the right of \Go{en-eq-122-1}{(1)} with coefficients \(a\) left undetermined, we speak of the ``general form'' of the polynomial of degree \(n\) in \(m\) variables.

\NFolio{FR1}{37}We denote the number of terms in such a function by the symbol \((m,n)\). First of all we have \((1,n)=n+1\) and \((m,1)=m+1\). For with \(m=1\) we have the polynomials \(f(x)\) of one variable considered so far, and with \(n=1\) a function of the first degree or linear function of \(m\) variables \(x\), \(y\), \(z\), \(\cdots\) which besides the terms in \(x\), \(y\), \(z\), \(\cdots\) has a constant term as well. If \(m>1\), \(n>1\), the numbers \((m,n)\) satisfy the rule
\[\EqKey{en-eq-123-3}(m,n)=(m,n-1)+(m-1,n).\tag{3}\]
For in the general form of a polynomial of degree \(n\) in \(m\) variables take out the factor \(x\) from all terms containing \(x\) to at least the first power. Inside the parentheses we then have a polynomial of degree \((n-1)\) in \(m\) variables with \((m,n-1)\) terms, while the rest is a function of degree \(n\) in the \((m-1)\) variables \(y\), \(z\), \(\cdots\) with \((m-1,n)\) terms. In general \((m,n)\) equals the following binomial coefficient
\[\EqKey{en-eq-123-4}(m,n)=\frac{(m+n)!}{m!\,n!}=\binom{m+n}{m}=\binom{m+n}{n}\tag{4}\]
as we can show by repeated use of mathematical induction. First, formula \Go{en-eq-123-4}{(4)} holds if either of the numbers \(m\), \(n\) equals \(1\). Second, rule \Go{en-eq-123-3}{(3)} holds for the numbers \((m,n)\) given in \Go{en-eq-123-4}{(4)}, since it reduces to the familiar rule \Go{en-eq-70-5}{(5)} of \Go{en-1.1-s9}{§ 9} (\Go{en-f-FR1-18}{p. 18}) for binomial coefficients. Now imagine the numbers \((1,n)\), \((2,n)\), \((3,n)\), \(\cdots\) written in a row and arrange the rows corresponding to the values \(n=1\), \(2\), \(3\), \(\cdots\) one below another. Suppose we have already proved rule \Go{en-eq-123-4}{(4)} for the first \((m-1)\) numbers \((1,n)\), \((2,n)\), \(\cdots\) \((m-1,n)\) of the \(n\)th row\Fn{For \(m=2\) this is always so, since \((1,n)=n+1\).} and also for all the preceding rows. Then for \((m,n)\) it follows from \Go{en-eq-123-3}{(3)} that
\[(m,n)=\frac{(m+n-1)!}{m!(n-1)!}+\frac{(m+n-1)!}{(m-1)!n!}=\frac{(m+n)!}{m!n!}\]
so the representation \Go{en-eq-123-4}{(4)} holds for \((m,n)\) too. The general validity of \Go{en-eq-123-4}{(4)} is now clear.

If only terms of degree \(n\) occur on the right of \Go{en-eq-122-1}{(1)}, we call the function \emph{homogeneous}, otherwise \emph{nonhomogeneous}. A homogeneous function is also called a \emph{form}. In the lowest cases \(m=2\), \(3\), \(4\) we speak of \emph{binary}, \emph{ternary} and \emph{quaternary forms}, and for the lowest degrees \(n=1\), \(2\), \(3\), \(4\) use the names \emph{linear}, \emph{quadratic}, \emph{cubic} and \emph{biquadratic forms}. For a form of degree \(n\) we replace condition \Go{en-eq-122-2}{(2)} by the equation
\[\EqKey{en-eq-124-5}\lambda+\mu+\nu+\cdots=n.\tag{5}\]
If all the systems of nonnegative integers \(\lambda\), \(\mu\), \(\nu\), \(\cdots\) that satisfy equation \Go{en-eq-124-5}{(5)} occur in the form \Go{en-eq-122-1}{(1)} with undetermined \(a\), we speak of the ``general form'' of the form of degree \(n\) in \(m\) variables.

\NFolio{FR1}{38}If in a nonhomogeneous function \Go{en-eq-122-1}{(1)} of degree \(n\) we substitute for the \(m\) variables \(x\), \(y\), \(z\), \(\cdots\), \(u\) the quotients
\[\EqKey{en-eq-125-6}x=\frac{x_1}{x_0},\quad y=\frac{x_2}{x_0},\quad z=\frac{x_3}{x_0},\quad\cdots,\quad u=\frac{x_m}{x_0}\tag{6}\]
and supply the factor \(x_0^{n}\), we have in
\[x_0^{n}\cdot f\left(\frac{x_1}{x_0},\frac{x_2}{x_0},\cdots,\frac{x_m}{x_0}\right)=\varphi(x_0,x_1,x_2,\cdots,x_m)\tag{7}\]
a form of degree \(n\) in \((m+1)\) variables. Conversely, if we take out and remove the factor \(x_0^{n}\) from any such form, we have a polynomial of degree \(n\) in the \(m\) variables \Go{en-eq-125-6}{(6)}. It follows: \emph{A form of degree \(n\) in \((m+1)\) variables has \((m,n)\) terms in its general form.}

If in the expression \Go{en-eq-122-1}{(1)} for a function of degree \(n\) in \(m\) variables we collect terms of like degree, the function appears as a sum of forms of degrees \(n\), \(n-1\), \(n-2\), \(\cdots\), \(1\) and a constant. We may regard the latter as a form of degree zero and accordingly put \((m,0)=1\) in agreement with \Go{en-eq-123-4}{(4)}\Fn{By \Go{en-f-FR1-18}{p. 18} we have \(0!=1\).}. This gives
\[(m,n)=(m-1,0)+(m-1,1)+(m-1,2)+\cdots+(m-1,n)\tag{8}\]
a rule that holds for \(m=1\) too if, again in agreement with \Go{en-eq-123-4}{(4)}, we put \((0,n)=1\). Written in terms of binomial coefficients it brings us back to rule \Go{en-eq-74-11}{(11)} of \Go{en-1.1-s9}{§ 9} (\Go{en-f-FR1-19}{p. 19})\Fn{We may mention in passing that in the sense of \Go{en-1.1-s11}{§ 11} (\Go{en-f-FR1-23}{p. 23} ff.) the numbers \((m,0)\), \((m,1)\), \((m,2)\), \(\cdots\) form an arithmetic progression of order \(m\) whose generating function is \(\binom{x+m}{m}\), where the last symbol in parentheses is defined by \Go{en-eq-78-1}{(1)} of \Go{en-1.1-s10}{§ 10} (\Go{en-f-FR1-20}{p. 20}).}.

As we explained on \Go{en-f-FR1-30}{p. 30} for the case \(m=1\), it may at times be convenient for arbitrary \(m\) as well to write the expression for the function \(f(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\) with the multinomial coefficients of the \(n\)th power. Depending on whether we have a homogeneous or a nonhomogeneous function \(f(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\), we must then insert on the right of \Go{en-eq-122-1}{(1)} after the summation sign the factor
\[\binom{n}{\lambda,\mu,\nu,\cdots}\text{ or }\binom{n}{n-\lambda-\mu-\nu-\cdots,\lambda,\mu,\nu,\cdots}\tag{9}\]
with \(m\) or \((m+1)\) lower numbers, respectively, defining the symbol in parentheses by \Go{en-eq-95-4}{(4)} of \Go{en-1.1-s12}{§ 12} (\Go{en-f-FR1-27}{p. 27}).

\Head{\SecKey{1.1-s17}\HeadMark{1.1-h128}{§ 17. Derivatives of Polynomials in Several Variables}§ 17. Derivatives of Polynomials in Several Variables.}
In \Go{en-eq-122-1}{(1)} of \Go{en-1.1-s16}{§ 16} (\Go{en-f-FR1-36}{p. 36}) substitute for \(x\), \(y\), \(z\), \(\cdots\) the binomials \((x+\xi)\), \((y+\eta)\), \((z+\zeta)\), \(\cdots\), where \(\xi\), \(\eta\), \(\zeta\), \(\cdots\) are \(m\) further variables:
\[\EqKey{en-eq-129-1}f(x+\xi,y+\eta,z+\zeta,\cdots)=\sum_{\lambda,\mu,\cdots}a_{\lambda,\mu,\nu,\cdots}(x+\xi)^{\lambda}(y+\eta)^{\mu}(z+\zeta)^{\nu}\cdots.\tag{1}\]
\NFolio{FR1}{39}If we regard this expression as a function of degree \(n\) in the \(m\) variables \(\xi\), \(\eta\), \(\zeta\), \(\cdots\) and arrange it in the form
\[\sum_{\alpha,\beta,\cdots}A_{\alpha,\beta,\gamma,\cdots}\xi^{\alpha}\eta^{\beta}\zeta^{\gamma}\cdots,\quad\alpha+\beta+\gamma+\cdots\leqq n\]
each coefficient \(A_{\alpha,\beta,\gamma,\cdots}\) is uniquely determined by the given function \(f(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\) and the system of numbers \(\alpha\), \(\beta\), \(\gamma\), \(\cdots\). We call the product of the natural number \(\alpha!\cdot\beta!\cdot\gamma!\cdots\) and the coefficient \(A_{\alpha,\beta,\gamma,\cdots}\) a \emph{derived function} or \emph{derivative} of the function \(f(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\) and denote it by \(D_{\alpha,\beta,\gamma,\cdots}f(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\):
\[\EqKey{en-eq-129-2}\alpha!\cdot\beta!\cdot\gamma!\cdots A_{\alpha,\beta,\gamma,\cdots}=D_{\alpha,\beta,\gamma,\cdots}f(x,y,z,\cdots)\tag{2}\]
the sum \((\alpha+\beta+\gamma+\cdots)\) is called the \emph{order} of the derivative. With this notation we have for \(f(x+\xi,y+\eta,\cdots)\) the representation
\[\EqKey{en-eq-129-3}f(x+\xi,y+\eta,\cdots)=\sum_{\alpha,\beta,\cdots}D_{\alpha,\beta,\cdots}f(x,y,\cdots)\frac{\xi^{\alpha}\eta^{\beta}\cdots}{\alpha!\beta!\cdots},\quad\alpha+\beta+\cdots\leqq n\tag{3}\]
where the sum extends over all systems of nonnegative integers \(\alpha\), \(\beta\), \(\cdots\) that satisfy the condition shown.

To find the expanded expression for the derivative \Go{en-eq-129-2}{(2)}, observe that the term after the summation sign in \Go{en-eq-129-1}{(1)} contributes to the coefficient \(A_{\alpha,\beta,\gamma,\cdots}\) of the individual product \(\xi^{\alpha}\eta^{\beta}\zeta^{\gamma}\cdots\) the expression
\[\EqKey{en-eq-130-4}\left\{\begin{aligned}&a_{\lambda,\mu,\nu,\cdots}\binom{\lambda}{\alpha}\binom{\mu}{\beta}\binom{\nu}{\gamma}\cdots x^{\lambda-\alpha}y^{\mu-\beta}z^{\nu-\gamma}\cdots\\&\quad=\frac{1}{\alpha!\cdot\beta!\cdots}a_{\lambda,\mu,\cdots}\lambda(\lambda-1)\cdots(\lambda-\alpha+1)\\&\quad\cdot\mu(\mu-1)\cdots(\mu-\beta+1)\cdots x^{\lambda-\alpha}y^{\mu-\beta}\cdots,\end{aligned}\right.\tag{4}\]
which equals \(0\) whenever at least one of the numbers \(\alpha\), \(\beta\), \(\gamma\), \(\cdots\) exceeds the corresponding number \(\lambda\), \(\mu\), \(\nu\), \(\cdots\). Thus the expanded expression for the derivative \Go{en-eq-129-2}{(2)} is
\[\EqKey{en-eq-130-5}\begin{aligned}D_{\alpha,\beta,\cdots}f(x,y,\cdots)=\sum_{\lambda,\mu,\cdots}&a_{\lambda,\mu,\cdots}\lambda(\lambda-1)\cdots(\lambda-\alpha+1)\\&\cdot\mu(\mu-1)\cdots(\mu-\beta+1)\cdots x^{\lambda-\alpha}y^{\mu-\beta}\cdots.\end{aligned}\tag{5}\]
So we get the derivative from the original function by simultaneously replacing \(x^{\lambda}\), \(y^{\mu}\), \(\cdots\) in the expression \Go{en-eq-122-1}{(1)} for \(f(x,y,\cdots)\) by
\[\lambda(\lambda-1)\cdots(\lambda-\alpha+1)x^{\lambda-\alpha},\quad\mu(\mu-1)\cdots(\mu-\beta+1)y^{\mu-\beta},\cdots\]
except that for every vanishing number \(\alpha\), \(\beta\), \(\cdots\) the corresponding power \(x^{\lambda}\), \(y^{\mu}\), \(\cdots\) must remain unchanged, in accordance with the left side of \Go{en-eq-130-4}{(4)}. In particular the derivative of order zero \(D_{0,0,\cdots}f\) equals the original function.

The terms of degree \(k\) on the right of \Go{en-eq-129-3}{(3)} have as coefficients the derivatives of order \(k=\alpha+\beta+\cdots\). From the counts of \Go{en-1.1-s16}{§ 16} \NFolio{FR1}{40}(\Go{en-f-FR1-37}{p. 37}) it thus follows: \emph{For a function of degree \(n\) in \(m\) variables there are \((m-1,k)=\binom{m+k-1}{k}\) different derivatives of order \(k\), which are functions of degree \((n-k)\).} We also write the \(m\) derivatives of the first order as follows:
\[D_{1,0,0,\cdots}f=f'_x,\quad D_{0,1,0,\cdots}f=f'_y,\cdots\tag{6}\]
where we have dropped the arguments for brevity. Similarly we write the \(\frac{1}{2}m(m+1)\) derivatives of the second order
\[D_{2,0,0,\cdots}f=f''_{xx},\cdots,\quad D_{1,1,0\cdots}f=f''_{xy},\cdots.\tag{7}\]
The \((m-1,n)\) derivatives of order \(n\) are constant. The coefficients on the right of \Go{en-eq-122-1}{(1)} that satisfy the condition \(\alpha+\beta+\gamma+\cdots=n\) give them in the form \(\alpha!\beta!\gamma!\cdots\cdot a_{\alpha,\beta,\gamma,\cdots}\). Keeping formula \Go{en-eq-130-5}{(5)}, one could define derivatives of orders \(k>n\) for the remaining systems of nonnegative integers \(\alpha\), \(\beta\), \(\gamma\), \(\cdots\) as well, but these would all equal \(0\).

For \(m=1\) the discussion just given takes us back to the developments of \Go{en-1.1-s13}{§ 13} (\Go{en-f-FR1-28}{p. 28} ff.). The rules \Go{en-eq-100-6}{(6)} ff. given there also hold here. First, for any of our derivatives \(D_{\alpha,\beta,\cdots}\), which we denote for short by \(D\), we have the rules
\[\left\{\begin{gathered}D[c\cdot f(x,y,\cdots)]=c\cdot Df(x,y,\cdots),\\D[f(x,y,\cdots)+g(x,y,\cdots)]=Df(x,y,\cdots)+Dg(x,y,\cdots).\end{gathered}\right.\tag{8}\]
Next, on taking derivatives repeatedly we find
\[D_{\alpha',\beta',\gamma',\cdots}[D_{\alpha,\beta,\gamma,\cdots}f(x,y,z,\cdots)]=D_{\alpha+\alpha',\beta+\beta',\gamma+\gamma',\cdots}f(x,y,z,\cdots).\tag{9}\]

The \(D_{\alpha,\beta,\cdots}f(x,\penalty300 y,\penalty300 \cdots)\) are the ``\emph{partial derivatives}'' or ``\emph{partial differential quotients}'' of the differential calculus and as such we write them, taking \(k\) to be the order, in the form
\[\EqKey{en-eq-133-10}D_{\alpha,\beta,\gamma,\cdots}f(x,y,z,\cdots)=\frac{\partial^{k}f(x,y,z,\cdots)}{\partial x^{\alpha}\partial y^{\beta}\partial z^{\gamma}\cdots}.\tag{10}\]
Equation \Go{en-eq-129-3}{(3)} gives ``\emph{Taylor's formula}'' of the differential calculus for our polynomials \(f(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\).

\Head{\SecKey{1.1-s18}\HeadMark{1.1-h134}{§ 18. Theorems on Homogeneous Functions}§ 18. Theorems on Homogeneous Functions.}
A homogeneous function or form \(\varphi(x_1,\penalty300 x_2,\penalty300 \cdots,\penalty300 x_m)\) of degree \(n\) in \(m\) variables consists entirely of terms of degree \(n\). Thus for such a form we have the rule
\[\EqKey{en-eq-135-1}\varphi(tx_1,tx_2,\cdots,tx_m)=t^{n}\varphi(x_1,x_2,\cdots,x_m)\tag{1}\]
where \(t\) is any number. If we substitute the binomials \(x_1+y_1\), \(x_2+y_2\), \(\cdots\) for \(x_1\), \(x_2\), \(\cdots\) in the expression for the form and expand in powers of the \(y\), then by Taylor's formula we have
\[\EqKey{en-eq-135-2}\varphi(x_1+y_1,x_2+y_2,\cdots)=\sum_{\alpha_1,\alpha_2\cdots}\frac{y_1^{\alpha_1}y_2^{\alpha_2}\cdots}{\alpha_1!\alpha_2!\cdots}D_{\alpha_1,\alpha_2,\cdots}\varphi(x_1,x_2,\cdots)\tag{2}\]
\NFolio{FR1}{41}where the sum extends over all systems of nonnegative integers \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_m\) that satisfy the condition
\[\alpha_1+\alpha_2+\cdots+\alpha_m\leqq n.\]
In particular put \(y_1=tx_1\), \(y_2=tx_2\), \(\cdots\) and use rule \Go{en-eq-135-1}{(1)} to find
\[(1+t)^{n}\varphi(x_1,x_2,\cdots)=\sum_{\alpha_1,\alpha_2,\cdots}\frac{(tx_1)^{\alpha_1}(tx_2)^{\alpha_2}\cdots}{\alpha_1!\alpha_2!\cdots}D_{\alpha_1,\alpha_2,\cdots}\varphi(x_1,x_2,\cdots).\]
If we arrange both sides in ascending powers of \(t\), we can easily write down the coefficient of an arbitrary power \(t^{\nu}\) on the left as well as on the right. Equating the two expressions for this coefficient gives the theorem named after \Sp{Euler}: \emph{For a homogeneous function \(\varphi(x_1,\penalty300 x_2,\penalty300 \cdots,\penalty300 x_m)\) of degree \(n\) we have the equation}
\[\EqKey{en-eq-135-3}\sum_{\alpha_1,\alpha_2,\cdots}\frac{x_1^{\alpha_1}x_2^{\alpha_2}\cdots}{\alpha_1!\alpha_2!\cdots}D_{\alpha_1,\alpha_2,\cdots}\varphi(x_1,x_2,\cdots)=\binom{n}{\nu}\varphi(x_1,x_2,\cdots)\tag{3}\]
\emph{where \(\nu\) is one of the numbers \(1\), \(2\), \(\cdots\), \(n\) and the sum extends over all systems of nonnegative integers \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_m\) for which the equation}
\[\EqKey{en-eq-135-4}\alpha_1+\alpha_2+\cdots+\alpha_m=\nu\tag{4}\]
\emph{holds.} For \(\nu=1\), omitting the arguments, we find the following expression of this ``Euler's theorem on homogeneous functions'':
\[\EqKey{en-eq-135-5}x_1\varphi'_{x_1}+x_2\varphi'_{x_2}+\cdots+x_m\varphi'_{x_m}=n\varphi.\tag{5}\]
We can apply the theorem in this simplest form to the forms \(\varphi'_{x_i}\) of degree \((n-1)\) and would thus pass from \Go{en-eq-135-5}{(5)} to the theorem for \(\nu=2\). We could also go on in this way by induction to \(\nu=3\), \(4\), \(\cdots\).

We call the sum of those terms on the right of \Go{en-eq-135-2}{(2)} for which equation \Go{en-eq-135-4}{(4)} holds \emph{the \(\nu\)th polar of the form \(\varphi\) for the system of values \(y_1\), \(y_2\), \(\cdots\), \(y_m\)} and shall denote it by \(\varphi_\nu(x_1,\penalty300 x_2,\penalty300 \cdots|y_1,\penalty300 y_2,\penalty300 \cdots)\):
\[\EqKey{en-eq-136-6}\varphi_\nu(x_1,x_2,\cdots|y_1,y_2,\cdots)=\sum_{\alpha_1,\alpha_2,\cdots}\frac{y_1^{\alpha_1}y_2^{\alpha_2}\cdots}{\alpha_1!\alpha_2!\cdots}D_{\alpha_1,\alpha_2,\cdots}\varphi(x_1,x_2,\cdots)\tag{6}\]
where the sum extends over all systems of nonnegative numbers \(\alpha_1\), \(\alpha_2\), \(\cdots\) that satisfy equation \Go{en-eq-135-4}{(4)}. This polar is a form of degree \(\nu\) in \(y_1\), \(y_2\), \(\cdots\) and one of degree \((n-\nu)\) in \(x_1\), \(x_2\), \(\cdots\). By \Go{en-eq-135-3}{(3)} we have the rule
\[\EqKey{en-eq-136-7}\varphi_\nu(x_1,x_2,\cdots|x_1,x_2,\cdots)=\binom{n}{\nu}\varphi(x_1,x_2,\cdots).\tag{7}\]
To avoid cumbersome notation we occasionally write \(\varphi_\nu(x|y)\) for the polar \Go{en-eq-136-6}{(6)} and \(\varphi(x)\) for the form \(\varphi(x_1,x_2,\cdots)\). Then we can write formula \Go{en-eq-135-2}{(2)}, for example, as follows:
\[\EqKey{en-eq-136-8}\varphi(x+y)=\varphi(x)+\varphi_1(x|y)+\varphi_2(x|y)+\cdots+\varphi_n(x|y).\tag{8}\]
\NFolio{FR1}{42}Here the single term \(\varphi_\nu(x|y)\) collects all the terms of the expansion of \(\varphi(x+y)\) that have degree \(\nu\) in \(y_1\), \(y_2\), \(\cdots\) and degree \((n-\nu)\) in \(x_1\), \(x_2\), \(\cdots\). Thus on the right of \Go{en-eq-136-8}{(8)} we have the expansion of \(\varphi(x+y)\) in ascending degrees in the \(y\). If we interchange the two systems of variables the left side stays the same. Hence
\[\varphi(x+y)=\varphi_n(y|x)+\varphi_{n-1}(y|x)+\cdots+\varphi_1(y|x)+\varphi(y)\]
also gives the expansion of \(\varphi(x+y)\) in ascending degrees in the \(y\). Comparison with \Go{en-eq-136-8}{(8)} gives the theorem: \emph{For the polars} \Go{en-eq-136-6}{(6)} \emph{we have the rules}
\[\EqKey{en-eq-136-9}\varphi_\nu(y_1,y_2,\cdots|x_1,x_2,\cdots)=\varphi_{n-\nu}(x_1,x_2,\cdots|y_1,y_2,\cdots)\tag{9}\]
\emph{where for \(\nu=n\) the \(\varphi_0(x|y)\) on the right equals \(\varphi(x)\) itself:}
\[\EqKey{en-xq-42-10}\varphi_n(y_1,y_2,\cdots|x_1,x_2,\cdots)=\varphi(x_1,x_2,\cdots).\tag{10}\]

Following \Go{en-f-FR1-38}{p. 38} we write a \emph{quadratic form} with multinomial coefficients:
\[\EqKey{en-eq-137-11}\varphi(x_1,x_2,\cdots)=a_{11}x_1^{2}+a_{22}x_2^{2}+\cdots+2a_{12}x_1x_2+2a_{13}x_1x_3+\cdots.\tag{11}\]
In the coefficients \(a_{ik}\) we will allow the indices to be interchanged\Fn{Only coefficients with \(i\leqq k\) occur in \Go{en-eq-137-11}{(11)}. Note, by the way, that the indices of the coefficients in \Go{en-eq-137-11}{(11)} follow a different convention from those in \Go{en-eq-122-1}{(1)} of \Go{en-1.1-s16}{§ 16} (\Go{en-f-FR1-36}{p. 36}).} without changing the value, so that \(a_{ki}=a_{ik}\). We can then write the derivatives of the first order as follows:
\[\left\{\begin{aligned}\varphi'_{x_1}&=2(a_{11}x_1+a_{12}x_2+\cdots+a_{1m}x_m),\\\varphi'_{x_2}&=2(a_{21}x_1+a_{22}x_2+\cdots+a_{2m}x_m),\\\hdotsfor{2}\\\varphi'_{x_m}&=2(a_{m1}x_1+a_{m2}x_2+\cdots+a_{mm}x_m).\end{aligned}\right.\tag{12}\]
For the first polar we find
\[\varphi_1(x_1,x_2,\cdots|y_1,y_2,\cdots)=2\sum_{i,k}a_{ik}y_ix_k\tag{13}\]
where \(i\) and \(k\) independently run through the numbers \(1\), \(2\), \(3\), \(\cdots\), \(m\). With the same meaning of the summation sign we can write, in accordance with equation \Go{en-eq-136-7}{(7)},
\[\varphi_1(x_1,x_2,\cdots|x_1,x_2,\cdots)=2\varphi(x_1,x_2,\cdots)=2\sum_{i,k}a_{ik}x_ix_k\]
which, since \(a_{ki}=a_{ik}\), brings us back to the representation \Go{en-eq-137-11}{(11)} of the form \(\varphi\). Please write down equation \Go{en-eq-136-8}{(8)} too for the quadratic form \Go{en-eq-137-11}{(11)} and verify it directly.

For a \emph{binary form} \(\varphi(x_1,x_2)\) of degree \(n\) the \(\nu\)th polar is
\[\EqKey{en-eq-138-14}\varphi_\nu(x_1,x_2|y_1,y_2)=\sum_{\alpha=0}^{\nu}\frac{y_1^{\alpha}y_2^{\nu-\alpha}}{\alpha!(\nu-\alpha)!}D_{\alpha,\nu-\alpha}\varphi(x_1,x_2)\tag{14}\]
\NFolio{FR1}{43}and Euler's theorem finds expression in
\[\sum_{\alpha=0}^{\nu}\frac{x_1^{\alpha}x_2^{\nu-\alpha}}{\alpha!(\nu-\alpha)!}D_{\alpha,\nu-\alpha}\varphi(x_1,x_2)=\binom{n}{\nu}\varphi(x_1,x_2).\tag{15}\]

\Head{\SecKey{1.1-s19}\HeadMark{1.1-h139}{§ 19. Reducibility and Irreducibility of the Functions f(x,y,⋯)}§ 19. Reducibility and Irreducibility of the Functions \(f(x,y,\cdots)\).}
The theorem stated at the end of \Go{en-1.1-s2}{§ 2} (\Go{en-f-FR1-7}{p. 7}) for functions with integer coefficients holds in general. \emph{A product of two or more polynomials in \(\mu\) variables \(x\), \(y\), \(z\), \(\cdots\) vanishes identically if and only if at least one of the factors does.} If the theorem holds for two factors, it follows by induction that it holds for any number of factors. Let \(f(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\) and \(g(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\), then, be two functions of \(\mu\) variables \(x\), \(y\), \(z\), \(\cdots\) neither of which vanishes identically. Their product must not vanish identically either. We know this for \(\mu=1\). Suppose it holds up to and including the case of \((\mu-1)\) variables. We can then show in the following way that the theorem holds in the next case of \(\mu\) variables as well. If we arrange \(f\) and \(g\) in descending powers of the variable \(x\), let the leading terms be
\[f=x^{m}A(y,z,\cdots)+\cdots,\quad g=x^{n}B(y,z,\cdots)+\cdots\]
where \(A\) and \(B\) are polynomials in the \((\mu-1)\) variables \(y\), \(z\), \(\cdots\) neither of which vanishes identically. The product \(f\cdot g\) arranged in descending powers of \(x\) gives
\[f\cdot g=x^{m+n}A(y,z,\cdots)\cdot B(y,z,\cdots)+\cdots\]
where by hypothesis the coefficient of the highest term does not vanish identically. Thus \(f\cdot g\) is not the function that vanishes identically.

Even more easily we find the theorem: \emph{The degree of the product of two (or any number of) polynomials equals the sum of the degrees of the factors.} Here again it is enough to give the proof for two factors \(f\) and \(g\). We now arrange \(f\) and \(g\) in homogeneous functions of descending degrees. Let the terms of highest degree in \(f\) and \(g\) form homogeneous functions of degrees \(m\) and \(n\), respectively. Since neither vanishes identically, by the first theorem they give a product that does not vanish identically and is a homogeneous function of degree \((m+n)\). But this function collects the terms of highest degree of the product \(f\cdot g\).

If a polynomial \(f(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\) of degree \(m\) in \(\mu\) variables \(x\), \(y\), \(z\), \(\cdots\) can be written as the product of two polynomials \(g(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\), \(h(x,\penalty300 y,\penalty300 z,\penalty300 \cdots)\), we call each of the functions \(g\), \(h\) a \emph{divisor} of \(f\) and say that \(f\) is divisible by \(g\) and by \(h\). The function \(f\) is divisible by every function of degree zero, i.e., by every constant \(c\) different from \(0\), and likewise by every product \(cf(x)\). It follows easily from the last theorem that any further divisor of \(f\) must have a degree \(n\) between \NFolio{FR1}{44}\(0\) and \(m\), \(0<n<m\). If the function \(f\) has no other divisors besides \(c\) and \(cf\), we call it \emph{irreducible} or \emph{incapable of factorization}, otherwise \emph{reducible} or \emph{capable of factorization}. Two functions \(f(x,y,\cdots)\) and \(\varphi(x,y,\cdots)\) with no common divisor of degree \(>0\) are called \emph{coprime} or \emph{coprime}.

In the case \(\mu=1\) the concept of a divisor of a function led to that of a common divisor of two functions, which in turn gave rise to a great many further conclusions (\Go{en-f-FR1-10}{p. 10} ff.). To carry these developments over to polynomials in \(\mu\) variables is not altogether simple. As the ``main theorem'' of these developments we state the following: \emph{If \(f(x,y,\cdots)\) and \(g(x,y,\cdots)\) are two polynomials in \(\mu\) variables \(x\), \(y\), \(\cdots\) whose product \(f\cdot g\) is divisible by the function \(\varphi(x,y,\cdots)\) and the functions \(f\) and \(\varphi\) are coprime, then \(g\) is divisible by \(\varphi\).} For \(\mu=1\) we stated this assertion, which corresponds to a familiar principle of arithmetic, in \Go{en-1.1-s6}{§ 6} (\Go{en-f-FR1-12}{p. 12}) with a slightly different choice of notation and proved it from equation \Go{en-eq-53-5}{(5)} there. The general proof of the main theorem is by mathematical induction. We assume that the main theorem holds up to the case of \(\mu\) variables and in the present section first draw a series of conclusions which on this assumption hold for functions of \(\mu\) (or fewer) variables. In \Go{en-1.1-s20}{§ 20} we will then carry out the induction to prove the main theorem in general.

Since an irreducible function \(\varphi(x,y,\cdots)\) has no divisor other than \(c\) and \(c\varphi\), any function \(f(x,y,\cdots)\) is either coprime to \(\varphi\) or divisible by \(\varphi\). Thus by the main theorem a product \(f\cdot g\) is divisible by an irreducible function \(\varphi\) only if at least one factor has the divisor \(\varphi\). By induction it follows further: \emph{A product \(f\cdot g\cdot h\cdots\) of a number of functions is divisible by an irreducible function \(\varphi\) only if at least one factor is divisible by \(\varphi\).}

Since a divisor other than \(c\) and \(cf\) of a reducible function \(f(x,y,\cdots)\) of degree \(m\) has a degree \(<m\) different from \(0\), we can decompose \(f\) into only finitely many irreducible factors of degrees different from \(0\). Let any two such decompositions be
\[\begin{gathered}f=\varphi_1\cdot\varphi_2\cdot\varphi_3\cdots,\\f=\psi_1\cdot\psi_2\cdot\psi_3\cdots.\end{gathered}\]

Since the product \(\psi_1\cdot\psi_2\cdots\) is divisible by the irreducible function \(\varphi_1\), by the last theorem at least one of the factors \(\psi\), say \(\psi_1\), is divisible by \(\varphi_1\). Thus, since \(\psi_1\) is itself irreducible, \(\psi_1=c_1\varphi_1\), where \(c_1\) is constant. Repeating this argument gives \(\psi_2=c_2\varphi_2\), \(\psi_3=c_3\varphi_3\), \(\cdots\) and with them the theorem: \emph{There is only one way to write a reducible function \(f\) as a product of irreducible functions, except that each factor may be multiplied} \NFolio{FR1}{45}\emph{by a constant}\Fn{The constant multipliers one may wish to introduce must of course have product \(1\).}. For an irreducible function \(f\) the theorem is obvious.

Let \(f=\varphi_1\cdot\varphi_2\cdot\varphi_3\cdots\) as before be the decomposition of \(f\) into irreducible factors. Then we have the theorem: \emph{Every divisor \(g\) of \(f\) is, apart from a constant factor, a product of functions \(\varphi\).} For if \(f=g\cdot h\) and we substitute for \(g\) and \(h\) their decompositions into irreducible factors, the decomposition of \(f\) must reappear.

We can now form, as in the case \(\mu=1\), the concept of the \emph{greatest common divisor} of two polynomials \(f_1(x,y,\cdots)\) and \(f_2(x,y,\cdots)\), which here again is uniquely determined apart from a constant factor: \emph{Two functions \(f_1\) and \(f_2\) whose decompositions into irreducible factors show no common factor}\Fn{Of course two factors that differ only by a constant factor count as essentially the same.} \emph{are coprime. If, however, they have common factors \(\varphi_a\), \(\varphi_b\), \(\cdots\), they are not coprime, and we call the product \(\varphi_a\varphi_b\cdots\) of the common factors their greatest common divisor.}

Finally, it is easy to show the theorem: \emph{If the functions \(f_1\) and \(f_2\) are coprime and the products \(f_1\cdot g\) and \(f_2\cdot g\) are both divisible by a function \(h\), then \(g\) necessarily has the divisor \(h\).} For a first irreducible factor \(\varphi_1\) of \(h\) cannot divide both the coprime functions \(f_1\) and \(f_2\) and must therefore by the main theorem divide \(g\). The two products \((\varphi_1^{-1}\cdot g)f_1\) and \((\varphi_1^{-1}\cdot g)f_2\) are then both divisible by \((\varphi_1^{-1}\cdot h)\), so that a second irreducible factor \(\varphi_2\) of \(h\) which is also a divisor of \((\varphi_1^{-1}\cdot h)\) must divide \((\varphi_1^{-1}\cdot g)\). Continuing the argument leads to the theorem stated.

\Head{\SecKey{1.1-s20}\HeadMark{1.1-h150}{§ 20. Proof of the Main Theorem on the Reducibility of Functions}§ 20. Proof of the Main Theorem on the Reducibility of Functions.}
To our previous \(\mu\) variables \(x\), \(y\), \(\cdots\) we now add a \((\mu+1)\)th variable \(t\). We arrange a polynomial in the \((\mu+1)\) variables \(x\), \(y\), \(\cdots\), \(t\) in descending powers of \(t\) and single out the last variable in writing it as follows:
\[\EqKey{en-eq-151-1}f(t)=a_0t^{m}+a_1t^{m-1}+\cdots+a_{m-1}t+a_m.\tag{1}\]
Thus the coefficients \(a_0\), \(a_1\), \(\cdots\), \(a_m\) are polynomials in the \(\mu\) variables \(x\), \(y\), \(\cdots\), for which by hypothesis we take the theorems of \Go{en-1.1-s19}{§ 19} to hold.

The following developments rest on our being able to carry over \Sp{Gauss}'s theorem stated in \Go{en-1.1-s2}{§ 2} (\Go{en-f-FR1-5}{p. 5} ff.) to functions of the kind \Go{en-eq-151-1}{(1)}. As is easy to see, a divisor of the function \(f\) that is free of \(t\) is a common divisor of the \((m+1)\) functions \(a_0\), \(a_1\), \(\cdots\), \(a_m\). Just as in \Go{en-1.1-s19}{§ 19} for two functions, we can at once define for more than two functions of \(\mu\) variables \(x\), \(y\), \(\cdots\) a greatest common \NFolio{FR1}{46}divisor, uniquely determined apart from a constant factor. For brevity we will call this divisor, the one we will chiefly use in what follows, \emph{the \(t\)-free divisor} of the function \(f\). If it has degree \(0\) we may put it equal to \(1\) and then call the function \(f(t)\) \emph{primitive}, otherwise \emph{imprimitive}. We then have the theorem: \emph{The product of two primitive functions \(f(t)\) and \(g(t)\) is always itself a primitive function, and more generally the \(t\)-free divisor of the product of any two functions equals the product of the corresponding divisors of the factors.} The proof follows that of \Go{en-1.1-s2}{§ 2} (\Go{en-f-FR1-5}{p. 5} ff.) word for word, except that the irreducible functions of the \(\mu\) variables \(x\), \(y\), \(\cdots\) take the place of the prime numbers.

A further point fundamental to the investigation that follows is that we also admit functions which are polynomials in \(t\) but fractional rational functions in the remaining \(\mu\) variables \(x\), \(y\), \(\cdots\). If we again give such a function the form \Go{en-eq-151-1}{(1)}, we can write each of the fractional rational functions \(a_0\), \(a_1\), \(\cdots\), \(a_m\) of \(x\), \(y\), \(\cdots\) as the quotient of two polynomials in \(x\), \(y\), \(\cdots\). We suppose the polynomials in the \(\mu\) variables \(x\), \(y\), \(\cdots\) in the numerator and denominator of each coefficient \(a\) to have been decomposed into their irreducible factors and all common factors canceled. We can then find a ``least common denominator'' for all the denominators of the quotients \(a_0\), \(a_1\), \(\cdots\), \(a_m\) and write the function as the quotient of a polynomial \Go{en-eq-151-1}{(1)} by this least common denominator, with the \(t\)-free divisor of the function in the numerator coprime to the least common denominator.

Now suppose we know a representation of a polynomial \(f(t)\) as the product of two functions \(g_1(t)\), \(g_2(t)\) which are polynomials in \(t\) but fractional rational functions in the other \(\mu\) variables. Let \(h_1\), \(h_2\) be the least common denominators of \(g_1\), \(g_2\). Then the numerators \(G_1(t)=h_1\cdot g_1\) and \(G_2(t)=h_2\cdot g_2\) are polynomials. From the given representation \(f=g_1\cdot g_2\) we have
\[h_1\cdot h_2\cdot f(t)=G_1(t)\cdot G_2(t).\]
Thus by the last theorem \(h_1\cdot h_2\), as a factor of the \(t\)-free divisor of the function on the left, divides the product of the \(t\)-free divisors of the functions \(G_1(t)\) and \(G_2(t)\). But \(h_1\) is coprime to the \(t\)-free divisor of \(G_1(t)\) and therefore divides that of \(G_2(t)\), and likewise \(h_2\) divides that of \(G_1(t)\): \emph{Given a decomposition of a polynomial \(f(t)=g_1(t)\cdot g_2(t)\) into two factors which are polynomials in \(t\) but only fractional rational functions in the other \(\mu\) variables, we can always rewrite this decomposition, by canceling the least common denominator of one factor against the numerator of the other, as a decomposition of \(f(t)\) into a product of two factors that are polynomials in all \((\mu+1)\) variables.}

We now adapt the arguments of \Go{en-1.1-s6}{§ 6} (\Go{en-f-FR1-10}{p. 10} ff.) to the present circumstances. Let \(f(t)\) and \(\varphi(t)\) be any two polynomials in the \((\mu+1)\) variables which, arranged in the form \Go{en-eq-151-1}{(1)}, have degrees \(m\) and \(n\) in \(t\). With any functions \(F(t)\) and \(\Phi(t)\) which are polynomials in \(t\) and may also be fractional rational functions in the remaining \(\mu\) variables \(x\), \(y\), \(\cdots\), we form the expression
\[\EqKey{en-eq-155-2}F(t)f(t)+\Phi(t)\varphi(t).\tag{2}\]
\NFolio{FR1}{47}We collect all such expressions \Go{en-eq-155-2}{(2)} that exist for the given pair of functions \(f(t)\), \(\varphi(t)\) into a system which we again denote by \(\mathfrak{F}\). Properties 1 and 2 stated on \Go{en-f-FR1-10}{p. 10} ff. hold for this system of functions \(\mathfrak{F}\), with the proviso that in property 2 the additional factor may be any function which is a polynomial in \(t\) and fractional rational in \(x\), \(y\), \(\cdots\). As in the place cited we conclude that there is in \(\mathfrak{F}\) one and only one function
\[\EqKey{en-eq-155-3}\chi(t)=t^{\nu}+c_1t^{\nu-1}+\cdots+c_\nu\tag{3}\]
of ``minimum degree'' \(\nu\) in \(t\) satisfying the conditions \(\nu\geqq 0\), \(\nu\leqq m\), \(\nu\leqq n\). The coefficients \(c\) are rational in the \(\mu\) variables \(x\), \(y\), \(\cdots\), and in particular in the case \(\nu=0\) we have \(\chi=c_0=1\).

Now suppose \(\nu>0\). Then by the further argument of \Go{en-f-FR1-11}{p. 11} the divisions of both \(f(t)\) and \(\varphi(t)\) by \(\chi(t)\) must come out without remainder. We arrive at two equations
\[f(t)=\chi(t)g(t),\quad\varphi(t)=\chi(t)h(t)\]
where the functions on the right are polynomials in \(t\) and rational in the remaining \(\mu\) variables \(x\), \(y\), \(\cdots\). Apply to these equations the theorem deduced from the generalized theorem of Gauss. If we multiply \(\chi(t)\) by the least common denominator of its coefficients \(c\), we get a \emph{primitive} function \(\chi_1(t)\) with coefficients that are polynomials in \(x\), \(y\), \(\cdots\) as well. Since \(\chi_1(t)\) thus has the \(t\)-free divisor \(1\), by that theorem \(g(t)\), \(h(t)\) are polynomials in \(x\), \(y\), \(\cdots\) as well, and the least common denominator of \(\chi(t)\) divides the \(t\)-free divisors of the functions \(g(t)\) and \(h(t)\). Thus \(f(t)\) and \(\varphi(t)\) have in the original sense a common divisor \(\chi_1(t)\) of degree \(\geqq\nu>0\), and we have the theorem: \emph{If the degree of the function} \Go{en-eq-155-3}{(3)} \emph{in \(t\) satisfies the inequality \(\nu>0\), then \(f\) and \(\varphi\) are not coprime.}

For two coprime functions \(f\) and \(\varphi\) we have therefore \(\nu=0\) and hence \(\chi=1\). In this case, then, we can find two functions \(F(t)\) and \(\Phi(t)\) for which
\[F(t)f(t)+\Phi(t)\varphi(t)=1.\]
If we multiply this equation by the least common denominator \(\psi(x,y,\cdots)\) of all the coefficients of \(F(t)\) and \(\Phi(t)\) and again use the names \(F\) and \(\Phi\) for the products of \(F(t)\) and \(\Phi(t)\) by \(\psi\), we have the important theorem: \emph{If \(f(x,\penalty300 y,\penalty300 \cdots,\penalty300 t)\) and \(\varphi(x,\penalty300 y,\penalty300 \cdots,\penalty300 t)\) are two coprime polynomials in the \((\mu+1)\) variables \(x\), \(y\), \(\cdots\), \(t\), there are two further polynomials \(F(x,\penalty300 y,\penalty300 \cdots,\penalty300 t)\) and \(\Phi(x,\penalty300 y,\penalty300 \cdots,\penalty300 t)\) in these \((\mu+1)\) variables for which}
\[\EqKey{en-eq-157-4}F\cdot f+\Phi\cdot\varphi=\psi(x,y,\cdots)\tag{4}\]
\emph{is a polynomial in the \(\mu\) variables \(x\), \(y\), \(\cdots\) and thus free of \(t\).}

We continue to assume that the functions \(f(x,\penalty300 y,\penalty300 \cdots,\penalty300 t)\) and \(\varphi(x,\penalty300 y,\penalty300 \cdots,\penalty300 t)\) are coprime. Further, let \(g(x,\penalty300 y,\penalty300 \cdots,\penalty300 t)\) be any polynomial in the \((\mu+1)\) variables for which the product \(f\cdot g\) is divisible by \(\varphi\). Then it follows from \Go{en-eq-157-4}{(4)} that
\[\psi\cdot g=F\cdot(fg)+(\Phi g)\cdot\varphi\]
\NFolio{FR1}{48}so that not only \(fg\) but also \(\psi g\) is divisible by \(\varphi\). Thus we have two equations
\[\EqKey{en-eq-158-5}f\cdot g=h\cdot\varphi,\quad\psi\cdot g=\omega\cdot\varphi\tag{5}\]
where \(h\) and \(\omega\) are polynomials in the \((\mu+1)\) variables \(x\), \(y\), \(\cdots\), \(t\). Multiplying the first equation \Go{en-eq-158-5}{(5)} by \(\psi\) and using the second, we find further
\[\EqKey{en-eq-158-6}f\cdot(\psi g)=(f\omega)\cdot\varphi=(h\psi)\cdot\varphi,\quad f\cdot\omega=h\cdot\psi.\tag{6}\]
Since \(f\) and \(\varphi\) are coprime, their two \(t\)-free divisors \(f_0\) and \(\varphi_0\) are likewise coprime functions of the \(\mu\) variables \(x\), \(y\), \(\cdots\). If \(\omega_0\) is the \(t\)-free divisor of \(\omega\), then by the second equations of \Go{en-eq-158-5}{(5)} and \Go{en-eq-158-6}{(6)} the \(t\)-free function \(\psi\) divides both \(\omega_0f_0\) and \(\omega_0\varphi_0\). But we have just seen that \(f_0\) and \(\varphi_0\) are coprime, so by the last theorem of \Go{en-1.1-s19}{§ 19} (\Go{en-f-FR1-45}{p. 45}) \(\psi\) will divide \(\omega_0\) and thus \(\omega\) as well. If we accordingly put \(\omega=\psi\cdot h_1\), then \(h_1\) is a polynomial in the \((\mu+1)\) variables \(x\), \(y\), \(\cdots\), \(t\). Substituting the product \(\psi\cdot h_1\) for \(\omega\) in the second equation of \Go{en-eq-158-5}{(5)} and canceling \(\psi\) gives the result \(g=h_1\cdot\varphi\), so that \(g\) is divisible by \(\varphi\): \emph{If \(f\) and \(\varphi\) are coprime functions of the \((\mu+1)\) variables \(x\), \(y\), \(\cdots\), \(t\) and \(g\) is a further function of these variables for which \(f\cdot g\) is divisible by \(\varphi\), then \(g\) is necessarily divisible by \(\varphi\).} With this we have indeed reached the main theorem for functions of \((\mu+1)\) variables. The induction is complete. Both the main theorem and all the further theorems of \Go{en-1.1-s19}{§§ 19} and \Go{en-1.1-s20}{20} hold for functions of arbitrarily many variables.

\selectlanguage{english}\frenchspacing
\UnitStart{1.2}{PART ONE, CHAPTER 2}{1.2. Matrices and Determinants}
\Source{Braunschweig: Vieweg, 1924, pp.~48--82}
\PaperTitle{Chapter Two.\NL Matrices and Determinants.}
\Head{\SecKey{1.2-s1}\HeadMark{1.2-h159}{§ 1. Arrangements of n Things}§ 1. Arrangements of \(n\) Things.}
Let us be given \(n\) things which we number with the first \(n\) natural numbers \(1\), \(2\), \(\cdots\), \(n\) and designate or represent by these numbers. We imagine the \(n\) things arranged in a row. As we know, this can be done in \(n!\) different ways, as one easily proves by mathematical induction. If we have before us in \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) a first one of these \(n!\) arrangements (so that the \(\alpha_1\), \(\alpha_2\), \(\cdots\) mean the numbers \(1\), \(2\), \(\cdots\) in just that arrangement) and if \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) is likewise any one of the \(n!\) arrangements, we call the passage from \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) to \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) a rearrangement or \emph{permutation} of the \(n\) things. We keep this name even when the second arrangement is the same as the first, that is, when \(\beta_1=\alpha_1\), \(\beta_2=\alpha_2\), \(\beta_3=\alpha_3\), \(\cdots\). In this case we speak of the \emph{identity permutation}.

\NFolio{FR1}{49}Next to the identity permutation the simplest permutations are those in which only two things change places. Such a permutation is called a \emph{transposition}. We have the theorem: \emph{Every permutation can be replaced or generated by a number of transpositions performed in succession.} Thus to rearrange \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) into \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) it is convenient to proceed as follows. If \(\alpha_1\neq\beta_1\), the number \(\beta_1\) occurs among the numbers \(\alpha_2\), \(\alpha_3\), \(\cdots\), \(\alpha_n\). In \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) we interchange it with \(\alpha_1\), so that \(\beta_1\) is already in the desired place. If \(\beta_2\) is still not in the second place, this number occupies a place farther on. We then interchange \(\beta_2\) with the number in the second place and go on in the same way. On this plan the identity permutation would be generated by \(0\) transpositions, so in the last theorem we should have to count the number \(0\) as a ``number'' too. For that matter, we might first perform on \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) any number of transpositions chosen at will and then pass to the arrangement \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) in the systematic way just described. \emph{Thus we can generate any given permutation from transpositions in infinitely many ways.}

Let us call the transposition of two neighboring things an \emph{inversion}. We have the theorem: \emph{Every transposition can be generated by an odd number of inversions.} Let the transposition interchange \(\alpha_i\) and \(\alpha_k\). If it is not itself an inversion, the number of things between \(\alpha_i\) and \(\alpha_k\) is \(\nu>0\). By \(\nu\) inversions with these things we move \(\alpha_i\) next to \(\alpha_k\), by a \((\nu+1)\)th inversion interchange \(\alpha_i\) with \(\alpha_k\) and then by \(\nu\) further inversions move \(\alpha_k\) in the opposite direction to the original place of \(\alpha_i\). This completes the transposition. We have generated it by \((2\nu+1)\) inversions.

From the arrangement \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) we pick out two things \(\alpha_i\), \(\alpha_k\) of which \(\alpha_i\) stands to the left of \(\alpha_k\). We say that the pair \(\alpha_i\), \(\alpha_k\) forms in the arrangement \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) an \emph{ascending pair} or a \emph{descending pair} according as in numerical value \(\alpha_i<\alpha_k\) or \(\alpha_i>\alpha_k\). Thus, for example, in the arrangement \(3\), \(5\), \(2\), \(1\), \(4\) of five things there are four ascending pairs and six descending pairs. The sum of the numbers of ascending and descending pairs of course equals the number \(\frac{1}{2}n(n-1)\) of pairs \(\alpha_i\), \(\alpha_k\). \emph{An inversion increases or decreases by one the number of descending pairs in an arrangement \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) and thus (by the last theorem) a transposition changes it by an odd number.} For interchanging \(\alpha_i\) and \(\alpha_{i+1}\) turns one ascending pair into a descending pair or conversely, while all the other ascending and descending pairs remain untouched.

We call an arrangement \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) \emph{even} or \emph{odd} according as the number of its descending pairs is even or odd. Imagine all the even arrangements written down and perform in each an inversion of the first two things. This gives just as many distinct odd arrangements. Thus the number of odd arrangements is no smaller than that of the even ones. Since \NFolio{FR1}{50}in the same way we can show that the number of even arrangements is no smaller than that of the odd ones, it follows: \emph{Of the \(n!\) arrangements half are even and half odd.}

Suppose we have generated the permutation that transforms the arrangement \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) into \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) in some one way from transpositions. It follows from the next to last theorem that the two arrangements \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) and \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) are of the same or different kinds according as the number of these transpositions is even or odd\Fn{We call two arrangements of the same kind if both are even or both odd, and of different kinds if one is even and the other odd.}. This gives the theorem: \emph{If we build up a permutation from transpositions in two different ways, the numbers of transpositions we use are either both even or both odd.}

We will now call the individual permutation itself \emph{even} or \emph{odd} according as we can generate it from an even or an odd number of transpositions. The following theorem is then clear: \emph{Of the \(n!\) permutations that carry the first arrangement \(1\), \(2\), \(\cdots\), \(n\) into all the arrangements, half are even and half odd.}

\Head{\SecKey{1.2-s2}\HeadMark{1.2-h167}{§ 2. The Concepts of Matrix and Determinant}§ 2. The Concepts of Matrix and Determinant.}
We call a system of \(m\cdot n\) numbers \(a_{ik}\) in a rectangular arrangement
\[\EqKey{en-eq-168-1}\begin{array}{llll}a_{11},&a_{12},&\cdots,&a_{1n}\\a_{21},&a_{22},&\cdots,&a_{2n}\\\hdotsfor{4}\\a_{m1},&a_{m2},&\cdots,&a_{mn}\end{array}\tag{1}\]
a \emph{matrix}, a name meant to convey that this array is the source of a whole series of expressions we will consider in what follows. We call the individual numbers \(a_{ik}\) the \emph{elements} of the matrix. The elements \(a_{i1}\), \(a_{i2}\), \(\cdots\), \(a_{in}\) form \emph{the \(i\)th row} of the matrix and the numbers \(a_{1k}\), \(a_{2k}\), \(\cdots\), \(a_{mk}\) \emph{the \(k\)th column}. Thus the first index \(i\) of the element \(a_{ik}\) indicates the position of the row in the matrix and the second index \(k\) that of the column\Fn{Whenever clarity requires it we will separate the lower indices by commas.}. We say that the first row and the first column \emph{occupy corresponding positions}, and likewise the second row and second column, etc.

If \(m=n\), we call the matrix \Go{en-eq-168-1}{(1)} \emph{square}. In this case we form the product of \(n\) elements of the matrix
\[\EqKey{en-eq-169-2}a_{1,\alpha_1}\cdot a_{2,\alpha_2}\cdot a_{3,\alpha_3}\cdots a_{n,\alpha_n}\tag{2}\]
where \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) is one of the \(n!\) arrangements of the numbers \(1\), \(2\), \(\cdots\), \(n\). The product \Go{en-eq-169-2}{(2)} has the property of \NFolio{FR1}{51}containing as a factor one element from each row and one from each column of the square matrix. And we can always put any product of this kind in the form \Go{en-eq-169-2}{(2)} by arranging the factors by ``row indices,'' that is, by the first indices. We give the product \Go{en-eq-169-2}{(2)} the sign \(+\) or \(-\) according as the arrangement \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) is even or odd. We call the sum \(D\) of all \(n!\) products \Go{en-eq-169-2}{(2)} signed in this way
\[\EqKey{en-eq-169-3}D=\sum\pm a_{1,\alpha_1}a_{2,\alpha_2}a_{3,\alpha_3}\cdots a_{n,\alpha_n}\tag{3}\]
the \emph{determinant} of the square matrix or of the \(n^{2}\) elements \(a_{ik}\). For this determinant we use the symbol
\[\EqKey{en-eq-169-4}D=\begin{vmatrix}a_{11},&a_{12},&\cdots,&a_{1n}\\a_{21},&a_{22},&\cdots,&a_{2n}\\\hdotsfor{4}\\a_{n1},&a_{n2},&\cdots,&a_{nn}\end{vmatrix}\tag{4}\]
or in short
\[D=|a_{ik}|\tag{5}\]
if the number \(n\) is clear from the context\Fn{From the argument at hand it will always be easy to avoid confusion with the usual notation for the absolute value \(|a|\) of a number \(a\).}. The number \(n\) is called the \emph{order} of the determinant. We also speak of the determinant \Go{en-eq-169-4}{(4)} as \emph{one of \(n\) rows}. The names just introduced for matrices carry over at once. The terms \emph{row index} and \emph{column index} too are immediately clear.

For the first three orders we find
\[\begin{aligned}&D=|a_{11}|=a_{11},\quad D=\begin{vmatrix}a_{11},&a_{12}\\a_{21},&a_{22}\end{vmatrix}=a_{11}a_{22}-a_{12}a_{21},\\&D=\begin{vmatrix}a_{11},&a_{12},&a_{13}\\a_{21},&a_{22},&a_{23}\\a_{31},&a_{32},&a_{33}\end{vmatrix}\begin{aligned}&=a_{11}a_{22}a_{33}+a_{12}a_{23}a_{31}+a_{13}a_{21}a_{32}-a_{13}a_{22}a_{31}\\&\quad-a_{11}a_{23}a_{32}-a_{12}a_{21}a_{33}.\end{aligned}\end{aligned}\]
A simple rule for calculating determinants of three rows may be read off from the diagram in which the first two columns are appended once more to the determinant. The elements joined by solid lines give the three positive terms of \(D\), those joined by dotted lines the three negative terms. We call the term \(a_{11}a_{22}a_{33}\cdots a_{nn}\) that occurs in the determinant \Go{en-eq-169-4}{(4)} its \emph{principal term}.

\Figs{\OneFig{FR1_051.unnumbered}{}}
\NFolio{FR1}{52}If we strike out \(\nu\) rows, say the \(i_1\)th, \(i_2\)th, \(\cdots\) and \(i_\nu\)th, from the square matrix of the determinant \Go{en-eq-169-4}{(4)} and likewise \(\nu\) columns, namely the \(k_1\)th, \(k_2\)th, \(\cdots\) and \(k_\nu\)th, and close up the gaps, we have a square matrix of \((n-\nu)\) rows. Its determinant is called a \emph{subdeterminant} of \((n-\nu)\) rows or, for short, a \emph{minor} of \((n-\nu)\) rows of the determinant \(D\). For the minor we use the notation \(D_{i_1,i_2,\cdots,i_\nu|k_1,k_2,\cdots,k_\nu}\). In the case \(\nu=1\) we also write \(D_{i,k}\) or \(D_{ik}\) in place of \(D_{i|k}\). If we retain the \(\nu\) rows we have just removed, striking out precisely the remaining \((n-\nu)\) instead, and do exactly the same with the columns, we get a minor of \(\nu\) rows which we call \emph{conjugate} to \(D_{i_1,i_2,\cdots,i_\nu|k_1,k_2,\cdots,k_\nu}\). Clearly each of the two minors is conjugate to the other. The minors of one row are the individual elements \(a_{ik}\). Conjugate to \(a_{ik}\) is the minor \(D_{ik}\) of \((n-1)\) rows. If the rows and columns struck out occupy corresponding positions, that is, if \(k_1=i_1\), \(k_2=i_2\), \(\cdots\), we call the minor a \emph{principal minor}. Conjugate minors are clearly always principal minors at the same time.

From the matrix \Go{en-eq-168-1}{(1)} we can form square matrices in a great many ways by removing rows and columns and closing up the gaps. We say that \emph{the matrix} \Go{en-eq-168-1}{(1)} \emph{contains} the determinant of such a matrix. We include here the extreme case when \(m=n\) and we strike out neither rows nor columns. If \Go{en-eq-168-1}{(1)} contains at least one nonvanishing determinant of \(r\) rows, while all determinants of order \(>r\) contained in \Go{en-eq-168-1}{(1)} equal \(0\), we call the number \(r\) the \emph{rank} of the matrix \Go{en-eq-168-1}{(1)}. By the \emph{rank \(r\) of a determinant} we mean that of its square matrix. We always have \(r>0\) unless all the elements vanish.

\Head{\SecKey{1.2-s3}\HeadMark{1.2-h174}{§ 3. Theorems on Determinants}§ 3. Theorems on Determinants.}
We may also arrange the factors of the term \(\pm a_{1,\alpha_1}a_{2,\alpha_2}\cdots a_{n,\alpha_n}\) of \(D\) by column indices and so arrive at
\[\EqKey{en-eq-175-1}\pm a_{1,\alpha_1}a_{2,\alpha_2}\cdots a_{n,\alpha_n}=\pm a_{\beta_1,1}a_{\beta_2,2}\cdots a_{\beta_n,n}.\tag{1}\]
The permutation of the factors needed for this takes the arrangement \(1\), \(2\), \(\cdots\), \(n\) of the row indices into \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) and the arrangement \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) of the column indices into \(1\), \(2\), \(\cdots\), \(n\). Since \(1\), \(2\), \(\cdots\), \(n\) is an even arrangement, it follows that the two arrangements \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) and \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) are both even or both odd according as the permutation performed is even or odd. In view of the meaning of the sign on the left of \Go{en-eq-175-1}{(1)} it follows that on the right of \Go{en-eq-175-1}{(1)} \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) is an even or odd arrangement according as the upper or lower sign holds there. Since two different arrangements \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) likewise give two different arrangements \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\), we conclude: \emph{In place of} \Go{en-eq-169-3}{(3)} \emph{of \Go{en-1.2-s2}{§ 2} we can also write the determinant \(D\) as follows:}
\[\EqKey{en-eq-175-2}D=\sum\pm a_{\beta_1,1}a_{\beta_2,2}\cdots a_{\beta_n,n}\tag{2}\]
\NFolio{FR1}{53}\emph{where the sum extends over all \(n!\) arrangements \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) and the upper or lower sign holds according as the arrangement \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) is even or odd.}

If on the right of \Go{en-eq-175-2}{(2)} we once more use \(\alpha\) in place of the letter \(\beta\), we have, apart from the order of the terms, the sum that comes from the sum \Go{en-eq-169-3}{(3)} on \Go{en-f-FR1-51}{p. 51} by interchanging the two lower indices of each element \(a\), that is, by replacing each number \(a_{ik}\) by the number \(a_{ki}\). Thus the determinant
\[\begin{vmatrix}a_{11},&a_{21},&\cdots,&a_{n1}\\a_{12},&a_{22},&\cdots,&a_{n2}\\\hdotsfor{4}\\a_{1n},&a_{2n},&\cdots,&a_{nn}\end{vmatrix}\]
has the same value \(D\) as the determinant \Go{en-eq-169-4}{(4)} of \Go{en-1.2-s2}{§ 2} (\Go{en-f-FR1-51}{p. 51}): \emph{The value of a determinant stays unchanged if we interchange its rows and columns without changing their order.}

In determinant \Go{en-eq-169-4}{(4)} of \Go{en-1.2-s2}{§ 2} interchange the \(i\)th row with the \(k\)th. On the right of \Go{en-eq-169-3}{(3)} in \Go{en-1.2-s2}{§ 2} we must then replace in each term the factors \(a_{i,\alpha_i}\) and \(a_{k,\alpha_k}\) by \(a_{k,\alpha_i}\) and \(a_{i,\alpha_k}\), respectively, or, what comes to the same thing for the value of the term, by \(a_{i,\alpha_k}\) and \(a_{k,\alpha_i}\). Thus in each arrangement \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) a transposition of \(\alpha_i\) and \(\alpha_k\) has taken place. Even after this transposition we have in the sum all \(n!\) different arrangements of the column indices, but the even arrangements have changed places with the odd ones, so that the even arrangements now supply the negative terms of the sum and the odd arrangements the positive ones. This gives the theorem: \emph{Transposing two rows changes the sign of a determinant.} By induction it follows further: \emph{If we perform a permutation of the rows of a determinant, its value \(D\) stays unchanged or changes sign according as the permutation is even or odd.} Starting from the representation \Go{en-eq-175-2}{(2)} of \(D\) we can carry out the corresponding argument for the columns as well: \emph{The preceding theorems also hold for permutations of the columns.}

We say that two rows of a determinant, say the \(i\)th and the \(k\)th, are equal if \(a_{i1}=a_{k1}\), \(a_{i2}=a_{k2}\), \(\cdots\), \(a_{in}=a_{kn}\) and define equality of two columns in the same way. Then we have the theorem: \emph{If in a determinant \(D\) two rows or two columns are equal, the determinant has the value \(0\).} For when we interchange the two equal rows (columns) the value \(D\) changes sign and yet on the other hand stays unchanged.

\Head{\SecKey{1.2-s4}\HeadMark{1.2-h179}{§ 4. A First Representation of a Determinant by Minors}§ 4. A First Representation of a Determinant by Minors.}
In the expansion \Go{en-eq-169-3}{(3)} of \Go{en-1.2-s2}{§ 2} (\Go{en-f-FR1-51}{p. 51}) of the determinant \(D\) of \(n\) rows, the element \(a_{11}\) occurs in the \((n-1)!\) terms that belong to the arrangements \(1\), \(\alpha_2\), \(\alpha_3\), \(\cdots\), \(\alpha_n\) of the column indices. The arrangement \(\alpha_2\), \(\alpha_3\), \(\cdots\), \(\alpha_n\) of the numbers \(2\), \(3\), \(\cdots\), \(n\) is always even \NFolio{FR1}{54}or odd together with \(1\), \(\alpha_2\), \(\alpha_3\), \(\cdots\), \(\alpha_n\). If we take the common factor \(a_{11}\) out of those \((n-1)!\) terms, what remains in parentheses is
\[\sum\pm a_{2,\alpha_2}a_{3,\alpha_3}\cdots a_{n,\alpha_n}=D_{11}\]
that is, the minor conjugate to the element or ``minor of one row'' \(a_{11}\).

To characterize in the same way the terms in the expansion \Go{en-eq-169-3}{(3)} of \Go{en-1.2-s2}{§ 2} of \(D\) that contain an arbitrary element \(a_{ik}\) as a factor, we use the theorems of \Go{en-1.2-s3}{§ 3}. We interchange the \(i\)th row successively with the \((i-1)\)th, \((i-2)\)th, etc., and finally with the first, the value of the determinant changing sign \((i-1)\) times and thus equaling \((-1)^{i-1}D\) at the end. Next we interchange the \(k\)th column successively with the \((k-1)\)th, the \((k-2)\)th, etc., and finally with the first, which changes the sign of the determinant \((k-1)\) more times and thus gives \((-1)^{i+k}D\) in the end. In this determinant \((-1)^{i+k}D\) the minor originally denoted by \(D_{ik}\) is conjugate to what is now the first element \(a_{ik}\). In view of the theorem already stated about the terms with \(a_{11}\) we conclude in general: \emph{If in the expansion} \Go{en-eq-169-3}{(3)} of \Go{en-1.2-s2}{§ 2} (\Go{en-f-FR1-51}{p. 51}) \emph{of the determinant \(D\) we take the factor \(a_{ik}\) out of all the terms containing the element \(a_{ik}\), what remains in parentheses is the minor \(D_{ik}\) with the sign \((-1)^{i+k}\).}

We will call this expression in parentheses \((-1)^{i+k}D_{ik}\) the \emph{cofactor} of the element \(a_{ik}\) or of the ``minor of one row'' \(a_{ik}\) and denote it by
\[\EqKey{en-eq-182-1}(-1)^{i+k}D_{ik}=A_{ik}\tag{1}\]
so the cofactor equals the conjugate minor or its negative according as \((i+k)\) is even or odd.

Each term of the representation \Go{en-eq-169-3}{(3)} of \Go{en-1.2-s2}{§ 2} of \(D\) contains one and only one element of the \(i\)th row, so we can write \(D\) as a homogeneous linear function of the elements \(a_{i1}\), \(a_{i2}\), \(\cdots\), \(a_{in}\) of the \(i\)th row. Likewise we can write \(D\) as a linear homogeneous function of the elements \(a_{1k}\), \(a_{2k}\), \(\cdots\), \(a_{nk}\) of the \(k\)th column. The theorem just stated tells us which coefficients occur in these expansions: \emph{We can expand the determinant \(D\) of \(n\) rows in terms of the elements of a row in the form}
\[\EqKey{en-eq-183-2}D=a_{i1}A_{i1}+a_{i2}A_{i2}+\cdots+a_{in}A_{in}\tag{2}\]
\emph{and in terms of the elements of a column in the form}
\[\EqKey{en-eq-183-3}D=a_{1k}A_{1k}+a_{2k}A_{2k}+\cdots+a_{nk}A_{nk}\tag{3}\]
\emph{where in general \(A_{ik}\) is the cofactor of the element \(a_{ik}\).} In \Go{en-1.2-s5}{§ 5} we will generalize this representation of \(D\) by means of minors of one and of \((n-1)\) rows.

An immediate consequence of this theorem is the following: \emph{If all the elements of a row (column) have a common factor, we may take it out of the row (column) and put it as a factor before the symbol \(|a_{ik}|\) for the determinant.} The following theorem too is obvious: \emph{If all the elements of a row (column) but one equal \(0\), the value of the determinant equals the product of this element and its cofactor.}

\NFolio{FR1}{55}If in a determinant we replace the elements of the \(i\)th row by the corresponding elements of another row, say the \(l\)th, this leaves the cofactors \(A_{i1}\), \(A_{i2}\), \(\cdots\), \(A_{in}\) untouched. But the new determinant has the value \(0\), since it has two equal rows. Thus we have the theorem: \emph{For any two distinct indices \(i\), \(l\) the equation}
\[\EqKey{en-eq-185-4}a_{l1}A_{i1}+a_{l2}A_{i2}+\cdots+a_{ln}A_{in}=0,\quad l\neq i\tag{4}\]
\emph{holds, and similarly we find}
\[\EqKey{en-eq-185-5}a_{1m}A_{1k}+a_{2m}A_{2k}+\cdots+a_{nm}A_{nk}=0,\quad m\neq k.\tag{5}\]

Multiplying equation \Go{en-eq-185-4}{(4)} by an arbitrary factor \(\sigma\) and adding it to equation \Go{en-eq-183-2}{(2)} gives
\[D=(a_{i1}+\sigma a_{l1})A_{i1}+(a_{i2}+\sigma a_{l2})A_{i2}+\cdots+(a_{in}+\sigma a_{ln})A_{in}\]
and similarly from \Go{en-eq-185-5}{(5)} and \Go{en-eq-183-3}{(3)} we have
\[D=(a_{1k}+\sigma a_{1m})A_{1k}+(a_{2k}+\sigma a_{2m})A_{2k}+\cdots+(a_{nk}+\sigma a_{nm})A_{nk}.\]
These equations give the theorem: \emph{The value of a determinant stays unchanged if to the elements of one row (column) we add the elements of another row (column) multiplied by any factor \(\sigma\).}

The preceding theorems sometimes make it easier to calculate the values of determinants. As an example we consider the determinant
\[\EqKey{en-eq-187-6}D=\begin{vmatrix}1,&a_1,&a_1^{2},&\cdots,&a_1^{n-1}\\1,&a_2,&a_2^{2},&\cdots,&a_2^{n-1}\\\hdotsfor{5}\\1,&a_n,&a_n^{2},&\cdots,&a_n^{n-1}\end{vmatrix}\tag{6}\]
whose rows are built up from the powers of \(n\) quantities \(a_1\), \(a_2\), \(\cdots\), \(a_n\). In the case \(n=2\) we have \(D=a_2-a_1\). For \(n=3\) we apply the theorems we have developed in the following way. Add the second column multiplied by \(-a_1\) to the third (to use this short way of speaking) and then the first column multiplied by \(-a_1\) to the second. It follows that
\[\begin{aligned}D&=\begin{vmatrix}1,&0,&0\\1,&a_2-a_1,&(a_2-a_1)a_2\\1,&a_3-a_1,&(a_3-a_1)a_3\end{vmatrix}=\begin{vmatrix}a_2-a_1,&(a_2-a_1)a_2\\a_3-a_1,&(a_3-a_1)a_3\end{vmatrix}\\&=(a_2-a_1)(a_3-a_1)\cdot\begin{vmatrix}1,&a_2\\1,&a_3\end{vmatrix}\end{aligned}\]
and so
\[\begin{vmatrix}1,&a_1,&a_1^{2}\\1,&a_2,&a_2^{2}\\1,&a_3,&a_3^{2}\end{vmatrix}=(a_2-a_1)(a_3-a_1)(a_3-a_2).\tag{7}\]
We call the expression on the right the \emph{product of differences} of the quantities \(a_1\), \(a_2\), \(a_3\). We form the difference of each pair of these quantities in such a way that \NFolio{FR1}{56}the number with the larger index is the minuend. Correspondingly, for every \(n\) we have
\[\EqKey{en-eq-187-8}\begin{vmatrix}1,&a_1,&a_1^{2},&\cdots,&a_1^{n-1}\\1,&a_2,&a_2^{2},&\cdots,&a_2^{n-1}\\\hdotsfor{5}\\1,&a_n,&a_n^{2},&\cdots,&a_n^{n-1}\end{vmatrix}\begin{array}{r}=(a_2-a_1)(a_3-a_1)\cdots(a_n-a_1)\\\cdot(a_3-a_2)\cdots(a_n-a_2)\\\hdotsfor{1}\\\cdot(a_n-a_{n-1}),\end{array}\tag{8}\]
\emph{where on the right stands the product of differences of the \(n\) numbers \(a_1\), \(a_2\), \(\cdots\), \(a_n\).} We prove equation \Go{en-eq-187-8}{(8)} by mathematical induction with the aid of the theorems above. Proceeding as in the case \(n=3\), that is, adding the \((n-1)\)th column multiplied by \(-a_1\) to the \(n\)th, then the \((n-2)\)th column multiplied by \(-a_1\) to the \((n-1)\)th and so on, we find for the determinant \Go{en-eq-187-6}{(6)}
\[\begin{aligned}D&=\begin{vmatrix}1,&0,&0,&\cdots,&0\\1,&a_2-a_1,&(a_2-a_1)a_2,&\cdots,&(a_2-a_1)a_2^{n-2}\\\hdotsfor{5}\\1,&a_n-a_1,&(a_n-a_1)a_n,&\cdots,&(a_n-a_1)a_n^{n-2}\end{vmatrix}\\&=(a_2-a_1)(a_3-a_1)\cdots(a_n-a_1)\begin{vmatrix}1,&a_2,&a_2^{2},&\cdots,&a_2^{n-2}\\1,&a_3,&a_3^{2},&\cdots,&a_3^{n-2}\\\hdotsfor{5}\\1,&a_n,&a_n^{2},&\cdots,&a_n^{n-2}\end{vmatrix}.\end{aligned}\]

Thus if rule \Go{en-eq-187-8}{(8)} holds in the case \((n-1)\), that is, for the last determinant on the right, it holds in the case \(n\) as well. This completes the induction.

We add a few more remarks in which we look on the \(n^{2}\) elements \(a_{ik}\) of the determinant \(D\) as \emph{independent variables}. The determinant \(D\) is then a \emph{homogeneous polynomial of degree \(n\)} in the \(n^{2}\) variables. For the partial derivatives of the first order of \(D\) we use the notation of the differential calculus introduced in \Go{en-eq-133-10}{(10)} on \Go{en-f-FR1-40}{p. 40}, since using the symbol \(D\) for derivatives might cause confusion here. From \Go{en-eq-183-2}{(2)} or \Go{en-eq-183-3}{(3)} we see at once: \emph{The first partial derivative of the determinant \(D\) with respect to the element \(a_{ik}\) is}
\[\EqKey{en-eq-189-9}\frac{\partial D}{\partial a_{ik}}=A_{ik}\tag{9}\]
\emph{where \(A_{ik}\) is the cofactor of \(a_{ik}\).} We can therefore also write equation \Go{en-eq-183-2}{(2)} as follows:
\[D=a_{i1}\frac{\partial D}{\partial a_{i1}}+a_{i2}\frac{\partial D}{\partial a_{i2}}+\cdots+a_{in}\frac{\partial D}{\partial a_{in}}.\tag{10}\]
If we form this equation for \(i=1\), \(2\), \(\cdots\), \(n\) and add all \(n\) equations, we find, in agreement with Euler's theorem \Go{en-eq-135-5}{(5)} on \Go{en-f-FR1-41}{p. 41},
\[nD=\sum_{i,k}a_{ik}\frac{\partial D}{\partial a_{ik}}\]
where the sum extends over all \(n^{2}\) elements \(a_{ik}\).

\NFolio{FR1}{57}Finally we mention the following theorem: \emph{The determinant \(D\) is an irreducible function of its \(n^{2}\) elements \(a_{ik}\).} For suppose we had a decomposition \(D=F\cdot G\) into the product of two polynomials in the \(a_{ik}\) and let the element \(a_{11}\) occur, say, in the factor \(F\). Then since \(D\) is linear in the elements of the first row, none at all of the elements \(a_{11}\), \(a_{12}\), \(\cdots\), \(a_{1n}\) can occur in \(G\). They must all occur in \(F\). But since \(D\) is also linear in the elements of the \(k\)th column, along with \(a_{1k}\) all the elements \(a_{1k}\), \(a_{2k}\), \(\cdots\), \(a_{nk}\) can occur only in \(F\). Thus \(G\) is free of the variables \(a_{ik}\) and so a constant, which proves the assertion.

\Head{\SecKey{1.2-s5}\HeadMark{1.2-h191}{§ 5. General Representation of a Determinant by Minors}§ 5. General Representation of a Determinant by Minors.}
In \Go{en-1.2-s2}{§ 2} (\Go{en-f-FR1-52}{p. 52}) we introduced the pairs of minors conjugate to each other. We formed the minor \(D_{i_1,i_2,\cdots,i_\nu|k_1,k_2,\cdots,k_\nu}\) of \((n-\nu)\) rows by striking out the \(i_1\)th, \(i_2\)th, \(\cdots\) and \(i_\nu\)th rows and the \(k_1\)th, \(k_2\)th, \(\cdots\) and \(k_\nu\)th columns and closing up what remained\Fn{We think of the numbers \(i_1\), \(i_2\), \(\cdots\), \(i_\nu\) and \(k_1\), \(k_2\), \(\cdots\), \(k_\nu\) as arranged in increasing order.}. The elements crossed out twice in this process give the conjugate minor, which has \(\nu\) rows and which we may denote by \(M_{i_1,i_2,\cdots,i_\nu|k_1,k_2,\cdots,k_\nu}\). The two conjugate principal minors \(M_{1,2,\cdots,\nu|1,2,\cdots,\nu}\) and \(D_{1,2,\cdots,\nu|1,2,\cdots,\nu}\), which we may call \(M\) and \(D\) for short, are given by
\[\EqKey{en-eq-192-1}\left\{\begin{aligned}M&=\sum\pm a_{1,\alpha_1}a_{2,\alpha_2}\cdots a_{\nu,\alpha_\nu},\\D&=\sum\pm a_{\nu+1,\alpha_{\nu+1}}a_{\nu+2,\alpha_{\nu+2}}\cdots a_{n,\alpha_n},\end{aligned}\right.\tag{1}\]
where the sums extend over the \(\nu!\) arrangements \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_\nu\) of the numbers \(1\), \(2\), \(\cdots\), \(\nu\) and the \((n-\nu)!\) arrangements \(\alpha_{\nu+1}\), \(\alpha_{\nu+2}\), \(\ldots\), \(\alpha_n\) of the numbers \(\nu+1\), \(\nu+2\), \(\cdots\), \(n\). Since each of the numbers \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_\nu\) is smaller than every one of the numbers \(\alpha_{\nu+1}\), \(\ldots\), \(\alpha_n\), when we combine two arrangements \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_\nu\) and \(\alpha_{\nu+1}\), \(\alpha_{\nu+2}\), \(\cdots\), \(\alpha_n\) into the arrangement \(\alpha_1\), \(\cdots\), \(\alpha_\nu\), \(\alpha_{\nu+1}\), \(\ldots\), \(\alpha_n\), no new ``descending pairs'' (cf. \Go{en-1.2-s1}{§ 1}, \Go{en-f-FR1-49}{p. 49}) appear beyond those already in the two constituent arrangements. Thus the combined arrangement is even or odd according as the two constituent arrangements are of the same or different kinds. Multiplying equations \Go{en-eq-192-1}{(1)} gives us for \(M\cdot D\) an aggregate of \(\nu!\cdot(n-\nu)!\) terms, all of which also occur in the expansion \Go{en-eq-169-3}{(3)} on \Go{en-f-FR1-51}{p. 51} of the determinant \(D\).

We return to our two conjugate minors \(M_{i_1,\cdots,i_\nu|k_1,\cdots,k_\nu}\) and \(D_{i_1,\cdots,i_\nu|k_1,\cdots,k_\nu}\) and propose to rearrange the rows and columns in the matrix of \(D\) so as to bring the minors just named into the places of the minors \Go{en-eq-192-1}{(1)}. For this purpose we interchange the \(i_1\)th row in turn with the \((i_1-1)\) preceding rows, bring \NFolio{FR1}{58}the \(i_2\)th row into the second place by \((i_2-2)\) further interchanges and so on. In the process the value of the determinant undergoes
\[(i_1-1)+(i_2-2)+\cdots+(i_\nu-\nu)=i_1+i_2+\cdots+i_\nu-\frac{1}{2}\nu(\nu+1)\]
changes of sign. If we now do the same with the columns, we arrive at the desired matrix. Its determinant, however, is
\[\EqKey{en-eq-193-2}(-1)^{i_1+i_2+\cdots+i_\nu+k_1+k_2+\cdots+k_\nu}D.\tag{2}\]

We now go back to the statement above about the aggregate \(M\cdot D\) and apply it to the matrix we have just found. We will attach the sign that occurs in \Go{en-eq-193-2}{(2)} to the minor \(D_{i_1,\cdots|k_1,\cdots}\) and, just as in \Go{en-1.2-s4}{§ 4} for \(\nu=1\), use the notation
\[\EqKey{en-eq-194-3}\begin{gathered}(-1)^{i_1+i_2+\cdots+i_\nu+k_1+k_2+\cdots+k_\nu}D_{i_1,i_2,\cdots,i_\nu|k_1,k_2,\cdots,k_\nu}\\=A_{i_1,i_2,\cdots,i_\nu|k_1,k_2,\cdots,k_\nu}.\end{gathered}\tag{3}\]
We will call the minor with the sign thus attached the \emph{cofactor} of the minor \(M_{i_1,i_2,\cdots,i_\nu|k_1,k_2,\cdots,k_\nu}\). We then have the theorem: \emph{If we multiply together the aggregates of \(\nu!\) and \((n-\nu)!\) terms that, in accordance with equations} \Go{en-eq-192-1}{(1)}, \emph{represent \(M_{i_1,\cdots|k_1,\cdots}\) and \(A_{i_1,\cdots|k_1,\cdots}\), we get an aggregate of \(\nu!\cdot(n-\nu)!\) different terms, all of which occur also in the expansion} \Go{en-eq-169-3}{(3)}, \Go{en-f-FR1-51}{p. 51}, \emph{of the determinant \(D\).}

Now pick out of the matrix of the determinant \(D\) the ``\emph{matrix of \(\nu\) rows}''
\[\EqKey{en-eq-195-4}\begin{array}{llll}a_{i_1,1},&a_{i_1,2},&\cdots,&a_{i_1,n}\\a_{i_2,1},&a_{i_2,2},&\cdots,&a_{i_2,n}\\\hdotsfor{4}\\a_{i_\nu,1},&a_{i_\nu,2},&\cdots,&a_{i_\nu,n}\end{array}\tag{4}\]
and imagine all the determinants of \(\nu\) rows contained in this matrix formed. As minors of \(D\) we denote them by \(M\), \(M'\), \(M''\), \(\cdots\). Let their cofactors be \(A\), \(A'\), \(A''\), \(\cdots\). Suppose the products \(M\cdot A\), \(M'\cdot A'\), \(M''\cdot A''\), \(\cdots\) expanded as above into aggregates of \(\nu!(n-\nu)!\) terms each. As we saw, all these terms occur with the right sign in \(D\) too. Conversely, any term of \(D\) comes from one and only one of the products \(M\cdot A\), \(M'\cdot A'\), \(\cdots\). For by rearranging its factors we can put any term of \(D\) in the form
\[\pm(a_{i_1,l_1}a_{i_2,l_2}\cdots a_{i_\nu,l_\nu})\cdot(a_{i_{\nu+1},l_{\nu+1}}\cdots a_{i_n,l_n}).\]
This term comes from that one of the products \(M\cdot A\), \(M'\cdot A'\), \(\cdots\), and from that one alone, whose \(M\) has the column indices \(l_1\), \(l_2\), \(\cdots\), \(l_\nu\). Thus the products \(M\cdot A\), \(M'\cdot A'\), \(\cdots\) account exactly for all \(n!\) terms of the expansion \Go{en-eq-169-3}{(3)} on \Go{en-f-FR1-51}{p. 51}. Hence, since each product supplies \(\nu!(n-\nu)!\) terms, the number of products \(M\cdot A\), \(M'\cdot A'\), \(\cdots\) is given by
\[\frac{n!}{\nu!(n-\nu)!}=\binom{n}{\nu}\]
\NFolio{FR1}{59}\Fn{It is easy to see this directly as well. We want the number of combinations of \(\nu\) distinct things each that we can pick out of \(n\) distinct things. This number is given by the binomial coefficient \(\binom{n}{\nu}\).}. The argument just given has led us to the following theorem named after \Sp{Laplace}: \emph{We can represent the value of the determinant \(D\) in the form of the sum of \(\binom{n}{\nu}\) terms}
\[\EqKey{en-eq-195-5}D=M\cdot A+M'\cdot A'+M''\cdot A''+\cdots\tag{5}\]
\emph{where \(M\), \(M'\), \(M''\), \(\cdots\) are the minors of \(\nu\) rows of \(D\) contained in the matrix} \Go{en-eq-195-4}{(4)} \emph{and \(A\), \(A'\), \(A''\), \(\cdots\) denote their cofactors.}

It is clear that we can make a corresponding expansion of \(D\) in terms of the minors of a ``\emph{matrix of \(\nu\) columns}.'' For \(\nu=1\) we recover equations \Go{en-eq-183-2}{(2)} and \Go{en-eq-183-3}{(3)} of \Go{en-1.2-s4}{§ 4} (\Go{en-f-FR1-54}{p. 54}).

\Head{\SecKey{1.2-s6}\HeadMark{1.2-h197}{§ 6. Bordered Determinants}§ 6. Bordered Determinants.}
We use the theorems developed in \Go{en-1.2-s4}{§§ 4} and \Go{en-1.2-s5}{5} to calculate determinants that arise by ``bordering'' the determinant \(|a_{ik}|\) of \(n\) rows considered so far. By the determinant \(D=|a_{ik}|\) \emph{bordered once} we mean the determinant of \((n+1)\) rows
\[D^{(1)}=\begin{vmatrix}a_{11},&a_{12},&\cdots,&a_{1n},&u_1\\a_{21},&a_{22},&\cdots,&a_{2n},&u_2\\\hdotsfor{5}\\a_{n1},&a_{n2},&\cdots,&a_{nn},&u_n\\v_1,&v_2,&\cdots,&v_n,&0\end{vmatrix}\tag{1}\]
in which we have appended to the determinant \(D\) an \((n+1)\)th column of elements \(u_1\), \(u_2\), \(\cdots\), \(u_n\), \(0\) and an \((n+1)\)th row of elements \(v_1\), \(v_2\), \(\cdots\), \(v_n\), \(0\). Correspondingly we introduce as the determinant \emph{bordered \(\nu\) times}
\[\EqKey{en-eq-198-2}D^{(\nu)}=\begin{vmatrix}a_{11},&\cdots,&a_{1n},&u_{11},&u_{12},&\cdots,&u_{1\nu}\\a_{21},&\cdots,&a_{2n},&u_{21},&u_{22},&\cdots,&u_{2\nu}\\\hdotsfor{7}\\a_{n1},&\cdots,&a_{nn},&u_{n1},&u_{n2},&\cdots,&u_{n\nu}\\v_{11},&\cdots,&v_{1n},&0,&0,&\cdots,&0\\\hdotsfor{7}\\v_{\nu1},&\cdots,&v_{\nu n},&0,&0,&\cdots,&0\end{vmatrix}.\tag{2}\]

By \Go{en-eq-183-2}{(2)} of \Go{en-1.2-s4}{§ 4} (\Go{en-f-FR1-54}{p. 54}) we can write \(D^{(1)}\) as a linear homogeneous function of \(v_1\), \(v_2\), \(\cdots\), \(v_n\). Here the factor multiplying \(v_k\) is the determinant, multiplied by \((-1)^{k+n+1}\), which we get from the determinant \(D\) of \(n\) rows by striking out the \(k\)th column and adding the last column containing the elements \(u_1\), \(u_2\), \(\cdots\), \(u_n\). By \Go{en-eq-183-3}{(3)} of \Go{en-1.2-s4}{§ 4} (\Go{en-f-FR1-54}{p. 54}) we can then write this determinant as a linear homogeneous function of \(u_1\), \(u_2\), \(\cdots\), \(u_n\), where \NFolio{FR1}{60}the factor multiplying \(u_i\) is the minor \(D_{ik}\) of \(D\) multiplied by \((-1)^{n+i}\). Since \((-1)^{i+k}D_{ik}=A_{ik}\) is the cofactor of \(a_{ik}\), we find as the \emph{representation of the determinant bordered once:}
\[D^{(1)}=-\sum_{i=1}^{n}\sum_{k=1}^{n}A_{ik}u_iv_k.\tag{3}\]

If \(\nu\) is any number satisfying the condition \(\nu<n\), we base our calculation of \(D^{(\nu)}\) on Laplace's theorem \Go{en-eq-195-5}{(5)} on \Go{en-f-FR1-59}{p. 59} and for this purpose first consider the matrix of \(\nu\) rows
\[\EqKey{en-eq-200-4}\begin{array}{llllllll}v_{11},&v_{12},&\cdots,&v_{1n},&0,&0,&\cdots,&0\\v_{21},&v_{22},&\cdots,&v_{2n},&0,&0,&\cdots,&0\\\hdotsfor{8}\\v_{\nu1},&v_{\nu2},&\cdots,&v_{\nu n},&0,&0,&\cdots,&0.\end{array}\tag{4}\]

A square matrix with nothing but zeros in one column gives a vanishing determinant. The determinants of \(\nu\) rows of the matrix \Go{en-eq-200-4}{(4)} that we need as minors of \(D^{(\nu)}\) in Laplace's theorem come from the first \(n\) columns of this matrix. Thus we have \(\binom{n}{\nu}\) such minors and we will denote the one given by the \(k_1\)th, \(k_2\)th, \(\cdots\) and \(k_\nu\)th columns by \(V_{k_1,k_2,\cdots,k_\nu}\). The minor conjugate to \(V_{k_1,k_2,\cdots,k_\nu}\) is a determinant of \(n\) rows that we get from the original determinant \(D\) by removing the \(k_1\)th, \(k_2\)th, \(\cdots\) and \(k_\nu\)th columns and adding \(\nu\) further columns made up of the numbers \(u\). If we include the sign
\[\EqKey{en-eq-201-5}(-1)^{k_1+k_2+\cdots+k_\nu+(n+1)+(n+2)+\cdots+(n+\nu)}\tag{5}\]
as a factor too, we have the cofactor of \(V_{k_1,k_2,\cdots,k_\nu}\) that occurs as the factor of \(V_{k_1,k_2,\cdots,k_\nu}\) in the expansion \Go{en-eq-195-5}{(5)} on \Go{en-f-FR1-59}{p. 59} of the bordered determinant \(D^{(\nu)}\).

Now expand the minor just described, conjugate to \(V_{k_1,k_2,\cdots,k_\nu}\), likewise by Laplace's theorem, taking as our basis the matrix of \(\nu\) columns
\[\EqKey{en-eq-202-6}\begin{array}{llll}u_{11},&u_{12},&\cdots,&u_{1\nu}\\u_{21},&u_{22},&\cdots,&u_{2\nu}\\\hdotsfor{4}\\u_{n1},&u_{n2},&\cdots,&u_{n\nu}.\end{array}\tag{6}\]
It gives \(\binom{n}{\nu}\) minors, each of which we denote according to its rows by \(U_{i_1,i_2,\cdots,i_\nu}\). But conjugate to \(U_{i_1,i_2,\cdots,i_\nu}\) is the minor denoted by \(D_{i_1,i_2,\cdots,i_\nu|k_1,k_2,\cdots,k_\nu}\) of the original determinant, and to form the cofactor we need only attach to this minor the factor
\[(-1)^{i_1+i_2+\cdots+i_\nu+n+(n-1)+(n-2)+\cdots+(n-\nu+1)}\tag{7}\]
which on multiplication by the sign \Go{en-eq-201-5}{(5)} gives
\[(-1)^{\nu}\cdot(-1)^{i_1+i_2+\cdots+i_\nu+k_1+k_2+\cdots+k_\nu}.\]

\NFolio{FR1}{61}Using \Go{en-eq-194-3}{(3)} of \Go{en-1.2-s5}{§ 5} (\Go{en-f-FR1-58}{p. 58}) and combining the two expansions by Laplace's theorem we have just carried out, we now find the theorem: \emph{If \(\nu<n\), we can represent the determinant \(D^{(\nu)}\) bordered \(\nu\) times as an aggregate of \(\binom{n}{\nu}^{2}\) terms}
\[D^{(\nu)}=(-1)^{\nu}\sum_{i_1,i_2,\cdots}\sum_{k_1,k_2,\cdots}A_{i_1,i_2,\cdots,i_\nu|k_1,k_2,\cdots,k_\nu}U_{i_1,i_2,\cdots,i_\nu}\cdot V_{k_1,k_2,\cdots,k_\nu}\tag{8}\]
\emph{where the \(U\) and \(V\) are the minors of \(\nu\) rows of the last \(\nu\) columns and rows, respectively, of \(D^{(\nu)}\), and the coefficients \(A\) are the determinants that in} \Go{en-1.2-s5}{§ 5} \emph{we denoted in this way.}

For \(\nu=n\) the matrix \Go{en-eq-200-4}{(4)} supplies just the one determinant, to be denoted by \(V\), of the \(n^{2}\) elements \(v\), while all the other determinants of \(n\) rows that come from it vanish. Conjugate to \(V\) in \(D^{(\nu)}\) is the determinant \(U\) of \(n\) rows of the matrix \Go{en-eq-202-6}{(6)}, and the sign \Go{en-eq-201-5}{(5)} gives simply \((-1)^{n}\). \emph{The determinant \(D^{(n)}\) bordered \(n\) times has the value, independent of the \(a_{ik}\),}
\[\EqKey{en-eq-204-9}D^{(n)}=(-1)^{n}U\cdot V\tag{9}\]
\emph{where \(U\) and \(V\) are the determinants \(|u_{ik}|\) and \(|v_{ik}|\) of \(n\) rows.}

For \(\nu>n\) all the determinants of \(\nu\) rows of the matrix \Go{en-eq-200-4}{(4)} vanish. \emph{The bordered determinant} \Go{en-eq-198-2}{(2)} \emph{vanishes as soon as \(\nu>n\) holds.}

\Head{\SecKey{1.2-s7}\HeadMark{1.2-h206}{§ 7. Multiplication of Matrices and of Determinants}§ 7. Multiplication of Matrices and of Determinants.}
Matrices are systems of numbers in a certain arrangement. We can think of these systems as a kind of \emph{complex quantity} and develop an algebra for them. We will develop a couple of theorems of such a ``matrix algebra'' here. We will take up further theorems in a different form later in the theory of ``linear substitutions.'' First we will deal with the multiplication of two square matrices
\[\EqKey{en-eq-207-1}\begin{array}{llll}a_{11},&a_{12},&\cdots,&a_{1n}\\a_{21},&a_{22},&\cdots,&a_{2n}\\\hdotsfor{4}\\a_{n1},&a_{n2},&\cdots,&a_{nn}\end{array}\quad\begin{array}{llll}b_{11},&b_{12},&\cdots,&b_{1n}\\b_{21},&b_{22},&\cdots,&b_{2n}\\\hdotsfor{4}\\b_{n1},&b_{n2},&\cdots,&b_{nn}\end{array}\tag{1}\]
of \(n^{2}\) elements each. We will denote these matrices for short by \(\mathfrak{a}\) and \(\mathfrak{b}\)\Fn{We will use Fraktur type to denote systems of finitely or infinitely many quantities, functions or other objects.}.

Now to define the product \(\mathfrak{a}\cdot\mathfrak{b}\) we multiply the \(n\) elements of the \(i\)th row of \(\mathfrak{a}\) each by the element in the corresponding position in the \(k\)th column of \(\mathfrak{b}\) and form the sum of the \(n\) products, which we call \(c_{ik}\):
\[\EqKey{en-eq-208-2}a_{i1}b_{1k}+a_{i2}b_{2k}+\cdots+a_{in}b_{nk}=c_{ik}.\tag{2}\]
\emph{By the product \(\mathfrak{a}\cdot\mathfrak{b}\) of the two matrices} \Go{en-eq-207-1}{(1)} \emph{we then understand the matrix}
\[\EqKey{en-eq-208-3}\begin{array}{llll}c_{11},&c_{12},&\cdots,&c_{1n}\\c_{21},&c_{22},&\cdots,&c_{2n}\\\hdotsfor{4}\\c_{n1},&c_{n2},&\cdots,&c_{nn}.\end{array}\tag{3}\]

\NFolio{FR1}{62}Accordingly \(\mathfrak{b}\cdot\mathfrak{a}\) is the matrix of the \(n^{2}\) elements \(c'_{ik}\) given by
\[c'_{ik}=b_{i1}a_{1k}+b_{i2}a_{2k}+\cdots+b_{in}a_{nk}.\tag{4}\]
Here in general \(c'_{ik}=c_{ik}\) holds only when \(a_{ik}=b_{ik}\). Thus if we call two matrices equal if and only if their elements in corresponding positions are equal, the products \(\mathfrak{a}\cdot\mathfrak{b}\) and \(\mathfrak{b}\cdot\mathfrak{a}\) of two unequal matrices are different: \emph{The commutative law of elementary algebra does not hold for products of matrices.}

Now let \(A\) and \(B\) denote the determinants of the matrices \(\mathfrak{a}\) and \(\mathfrak{b}\) and \(C\) that of the matrix \Go{en-eq-208-3}{(3)}. Then we have the theorem: \emph{The value of the determinant \(C\) of the product \(\mathfrak{a}\cdot\mathfrak{b}\) of the matrices \(\mathfrak{a}\) and \(\mathfrak{b}\) equals the product \(A\cdot B\) of the determinants \(A\) and \(B\) of the matrices \(\mathfrak{a}\) and \(\mathfrak{b}\).} For the proof form the determinant of \(n\) rows in which all the elements of the principal term (cf. \Go{en-f-FR1-51}{p. 51}) equal \(-1\) and all the other elements equal \(0\), and border this determinant \(n\) times with the elements of \(\mathfrak{a}\) and \(\mathfrak{b}\) as follows:
\[D^{(n)}=\begin{vmatrix}-1,&\cdots,&0,&b_{11},&\cdots,&b_{1n}\\\hdotsfor{6}\\0,&\cdots,&-1,&b_{n1},&\cdots,&b_{nn}\\a_{11},&\cdots,&a_{1n},&0,&\cdots,&0,\\\hdotsfor{6}\\a_{n1},&\cdots,&a_{nn},&0,&\cdots,&0\end{vmatrix}.\tag{5}\]
Then by \Go{en-eq-204-9}{(9)} of \Go{en-1.2-s6}{§ 6} (\Go{en-f-FR1-61}{p. 61}) we have
\[\EqKey{en-eq-210-6}D^{(n)}=(-1)^{n}A\cdot B.\tag{6}\]
Now by \Go{en-f-FR1-55}{p. 55} we can make a series of changes in the matrix of \(D^{(n)}\) without altering the value \(D^{(n)}\). We multiply the first \(n\) rows in turn by \(a_{i1}\), \(a_{i2}\), \(\cdots\), \(a_{in}\) and add them to the \((n+i)\)th row. In the altered matrix the \((n+i)\)th row then consists of the elements
\[0,\cdots,0,c_{i1},c_{i2},\cdots,c_{in}.\]
Carrying out this operation in turn for \(i=1\), \(2\), \(\cdots\), \(n\) gives us the representation
\[D^{(n)}=\begin{vmatrix}-1,&0,&\cdots,&0,&b_{11},&\cdots,&b_{1n}\\0,&-1,&\cdots,&0,&b_{21},&\cdots,&b_{2n}\\\hdotsfor{7}\\0,&0,&\cdots,&-1,&b_{n1},&\cdots,&b_{nn}\\0,&0,&\cdots,&0,&c_{11},&\cdots,&c_{1n}\\\hdotsfor{7}\\0,&0,&\cdots,&0,&c_{n1},&\cdots,&c_{nn}\end{vmatrix}\tag{7}\]
of \(D^{(n)}\). If by Laplace's theorem we expand this determinant in terms of the determinants of the matrix supplied by the last \(n\) rows, the sum \Go{en-eq-195-5}{(5)} of \Go{en-1.2-s5}{§ 5} (\Go{en-f-FR1-59}{p. 59}) that we have to use reduces to a single term:
\[D^{(n)}=(-1)^{n}\cdot C.\]
Comparison with \Go{en-eq-210-6}{(6)} gives the theorem \(C=A\cdot B\) we set out to prove.

\NFolio{FR1}{63}Thus the rule for multiplying matrices based on equation \Go{en-eq-208-2}{(2)} also gives a rule for multiplying two determinants of \(n\) rows. But while the rule for matrices is uniquely determined, \emph{for determinants we can define it in three other forms as well.} For by \Go{en-f-FR1-53}{p. 53} the value of a determinant stays unchanged if we interchange its rows and columns without changing their order. We can use this fact either for the determinant \(B\) or for \(A\) or for both \(A\) and \(B\) at once. We have the theorem: \emph{In place of \(|c_{ik}|\) we can also represent the product \(A\cdot B\) of the determinants \(A\), \(B\) belonging to the matrices} \Go{en-eq-207-1}{(1)} \emph{by any of the three determinants \(|c'_{ik}|\), \(|c''_{ik}|\) and \(|c'''_{ik}|\) of \(n\) rows whose elements are given by}
\[\EqKey{en-eq-211-8}\left\{\begin{aligned}c'_{ik}&=a_{i1}b_{k1}+a_{i2}b_{k2}+\cdots+a_{in}b_{kn},\\c''_{ik}&=a_{1i}b_{1k}+a_{2i}b_{2k}+\cdots+a_{ni}b_{nk},\\c'''_{ik}&=a_{1i}b_{k1}+a_{2i}b_{k2}+\cdots+a_{ni}b_{kn}.\end{aligned}\right.\tag{8}\]

For arbitrary numbers \(m\) and \(n\) we now take as the product of two matrices
\[\EqKey{en-eq-212-9}\begin{array}{llll}a_{11},&a_{12},&\cdots,&a_{1m}\\a_{21},&a_{22},&\cdots,&a_{2m}\\\hdotsfor{4}\\a_{n1},&a_{n2},&\cdots,&a_{nm}\end{array}\quad\begin{array}{llll}b_{11},&b_{12},&\cdots,&b_{1m}\\b_{21},&b_{22},&\cdots,&b_{2m}\\\hdotsfor{4}\\b_{n1},&b_{n2},&\cdots,&b_{nm}\end{array}\tag{9}\]
with the same number \(n\) of rows and the same number \(m\) of columns the square matrix of \(m\) rows
\[\EqKey{en-eq-212-10}\begin{array}{llll}c_{11},&c_{12},&\cdots,&c_{1m}\\c_{21},&c_{22},&\cdots,&c_{2m}\\\hdotsfor{4}\\c_{m1},&c_{m2},&\cdots,&c_{mm},\end{array}\tag{10}\]
where we define \(c_{ik}\) in accordance with the second equation \Go{en-eq-211-8}{(8)}\Fn{In framing rule \Go{en-eq-208-2}{(2)} for the product of two square matrices we had in mind the law of composition of linear substitutions that we will consider in vol. 2. If we were to interchange rows and columns in the first matrix \Go{en-eq-207-1}{(1)}, rule \Go{en-eq-208-2}{(2)} would come directly under the rule just given for multiplying the matrices \Go{en-eq-212-9}{(9)}, valid for arbitrary numbers \(m\), \(n\).}. To calculate the determinant of the matrix \Go{en-eq-212-10}{(10)}, which we will denote by \(C\), we start from the determinant of \((m+n)\) rows
\[\EqKey{en-eq-212-11}D=\begin{vmatrix}-1,&0,&\cdots,&0,&b_{11},&b_{12},&\cdots,&b_{1m}\\0,&-1,&\cdots,&0,&b_{21},&b_{22},&\cdots,&b_{2m}\\\hdotsfor{8}\\0,&0,&\cdots,&-1,&b_{n1},&b_{n2},&\cdots,&b_{nm}\\a_{11},&a_{21},&\cdots,&a_{n1},&0,&0,&\cdots,&0\\a_{12},&a_{22},&\cdots,&a_{n2},&0,&0,&\cdots,&0\\\hdotsfor{8}\\a_{1m},&a_{2m},&\cdots,&a_{nm},&0,&0,&\cdots,&0\end{vmatrix}.\tag{11}\]
\NFolio{FR1}{64}If we multiply the first \(n\) rows by \(a_{11}\), \(a_{21}\), \(\cdots\), \(a_{n1}\) in turn and add them to the \((n+1)\)th row, this row acquires the elements \(0\), \(\cdots\), \(0\), \(c_{11}\), \(c_{12}\), \(\cdots\), \(c_{1m}\). Making the corresponding changes in the rows that follow gives
\[D=\begin{vmatrix}-1,&0,&\cdots,&0,&b_{11},&b_{12},&\cdots,&b_{1m}\\0,&-1,&\cdots,&0,&b_{21},&b_{22},&\cdots,&b_{2m}\\\hdotsfor{8}\\0,&0,&\cdots,&-1,&b_{n1},&b_{n2},&\cdots,&b_{nm}\\0,&0,&\cdots,&0,&c_{11},&c_{12},&\cdots,&c_{1m}\\0,&0,&\cdots,&0,&c_{21},&c_{22},&\cdots,&c_{2m}\\\hdotsfor{8}\\0,&0,&\cdots,&0,&c_{m1},&c_{m2},&\cdots,&c_{mm}\end{vmatrix}=(-1)^{n}\begin{vmatrix}c_{11},&c_{12},&\cdots,&c_{1m}\\c_{21},&c_{22},&\cdots,&c_{2m}\\\hdotsfor{4}\\c_{m1},&c_{m2},&\cdots,&c_{mm}\end{vmatrix}.\tag{12}\]
Thus the determinant of the matrix \Go{en-eq-212-10}{(10)} equals \((-1)^{n}D\).

On the other hand, by Laplace's theorem \Go{en-eq-195-5}{(5)} on \Go{en-f-FR1-59}{p. 59} we can expand the determinant \Go{en-eq-212-11}{(11)} in terms of the determinants of the matrix
\[\begin{array}{llllllll}a_{11},&a_{21},&\cdots,&a_{n1},&0,&0,&\cdots,&0\\a_{12},&a_{22},&\cdots,&a_{n2},&0,&0,&\cdots,&0\\\hdotsfor{8}\\a_{1m},&a_{2m},&\cdots,&a_{nm},&0,&0,&\cdots,&0\end{array}.\tag{13}\]
If \(m>n\), each of these determinants vanishes, for it has at least one column consisting entirely of elements \(0\). \emph{For \(m>n\) the determinant of the matrix \Go{en-eq-212-10}{(10)} vanishes.} Since for \(m=n\) we recover \(C=A\cdot B\) at once from \Go{en-eq-212-11}{(11)}, there remains only the case \(m<n\), where we have to use the determinants of the matrix
\[\begin{array}{llll}a_{11},&a_{21},&\cdots,&a_{n1}\\a_{12},&a_{22},&\cdots,&a_{n2}\\\hdotsfor{4}\\a_{1m},&a_{2m},&\cdots,&a_{nm}\end{array}.\tag{14}\]
If from the sequence of \(n\) columns we strike out the \(i_1\)th, \(i_2\)th, \(\cdots\), \(i_{n-m}\)th, let the columns with indices \(k_1\), \(k_2\), \(\cdots\), \(k_m\) remain. After interchange of rows and columns these give the determinant
\[\EqKey{en-eq-213-15}\begin{vmatrix}a_{k_1,1},&a_{k_1,2},&\cdots,&a_{k_1,m}\\a_{k_2,1},&a_{k_2,2},&\cdots,&a_{k_2,m}\\\hdotsfor{4}\\a_{k_m,1},&a_{k_m,2},&\cdots,&a_{k_m,m}\end{vmatrix}.\tag{15}\]
As a minor of \Go{en-eq-212-11}{(11)} we must denote it by \(M_{n+1,n+2,\cdots,n+m|k_1,k_2,\cdots,k_m}\). By \Go{en-eq-194-3}{(3)} on \Go{en-f-FR1-58}{p. 58} its cofactor is
\[\EqKey{en-eq-213-16}(-1)^{mn+1/2\,m(m+1)+k_1+k_2+\cdots+k_m}D_{n+1,n+2,\cdots,n+m|k_1,k_2,\cdots,k_m}\tag{16}\]
\NFolio{FR1}{65}here the last factor is the determinant of \(n\) rows
\[\EqKey{en-eq-213-17}\begin{vmatrix}\cdots,&b_{11},&b_{12},&\cdots,&b_{1m}\\\cdots,&b_{21},&b_{22},&\cdots,&b_{2m}\\\hdotsfor{5}\\\cdots,&b_{n1},&b_{n2},&\cdots,&b_{nm}\end{vmatrix}\tag{17}\]
where in the first column only the \(i_1\)th row has an element different from \(0\), namely \(-1\), in the second column only the \(i_2\)th row shows the element \(-1\) different from \(0\), and so on up to the \((n-m)\)th column. Expand \Go{en-eq-213-17}{(17)} again by Laplace's theorem, this time using the matrix consisting of the first \((n-m)\) columns. It has only one determinant different from \(0\) at all, namely the one given by the rows with indices \(i_1\), \(i_2\), \(\cdots\), \(i_{n-m}\), and this has the value \((-1)^{n-m}\). Its cofactor is
\[\EqKey{en-eq-213-18}(-1)^{1/2\,(n-m)(n-m+1)+i_1+i_2+\cdots+i_{n-m}}\begin{vmatrix}b_{k_1,1},&b_{k_1,2},&\cdots,&b_{k_1,m}\\b_{k_2,1},&b_{k_2,2},&\cdots,&b_{k_2,m}\\\hdotsfor{4}\\b_{k_m,1},&b_{k_m,2},&\cdots,&b_{k_m,m}\end{vmatrix}\tag{18}\]
where we have come to the determinant of the second matrix \Go{en-eq-212-9}{(9)} that corresponds to determinant \Go{en-eq-213-15}{(15)}. Including \((-1)^{n-m}\) and the sign before \(D\) in \Go{en-eq-213-16}{(16)} gives, since
\[k_1+k_2+\cdots+k_m+i_1+i_2+\cdots+i_{n-m}=\frac{1}{2}n(n+1)\]
the cofactor of \Go{en-eq-213-15}{(15)} as the determinant of \(m\) rows given in \Go{en-eq-213-18}{(18)}, multiplied by \((-1)^{n}\). Now the determinant \(C\) of the matrix \Go{en-eq-212-10}{(10)} was equal to \((-1)^{n}D\), so from Laplace's theorem \Go{en-eq-195-5}{(5)} on \Go{en-f-FR1-59}{p. 59} we have the result: \emph{The determinant \(C\) of the product of the matrices} \Go{en-eq-212-9}{(9)} \emph{can in the case \(m<n\) be written as the sum of \(\binom{n}{m}\) terms}
\[\EqKey{en-eq-213-19}C=\sum A_{k_1,k_2,\cdots,k_m}B_{k_1,k_2,\cdots,k_m}\tag{19}\]
\emph{extending over all pairs of corresponding determinants of the two matrices, which we will denote by \(A_{k_1,k_2,\cdots,k_m}\) and \(B_{k_1,k_2,\cdots,k_m}\).}

\Head{\SecKey{1.2-s8}\HeadMark{1.2-h214}{§ 8. Reciprocal Determinants}§ 8. Reciprocal Determinants.}
If \(D=|a_{ik}|\) is a determinant of \(n\) rows and \(A_{ik}\) the cofactor of its element \(a_{ik}\), we call the determinant of \(n\) rows
\[\EqKey{en-eq-215-1}\Delta=\begin{vmatrix}A_{11},&A_{12},&\cdots,&A_{1n}\\A_{21},&A_{22},&\cdots,&A_{2n}\\\hdotsfor{4}\\A_{n1},&A_{n2},&\cdots,&A_{nn}\end{vmatrix}\tag{1}\]
\NFolio{FR1}{66}the \emph{reciprocal determinant} belonging to \(D\) or, for short, the \emph{reciprocal} of \(D\). If we form the product \(D\cdot\Delta\) by the first rule \Go{en-eq-211-8}{(8)} of \Go{en-1.2-s7}{§ 7}, formulas \Go{en-eq-183-2}{(2)} and \Go{en-eq-185-4}{(4)} of \Go{en-1.2-s4}{§ 4} (\Go{en-f-FR1-54}{p. 54} ff.) give
\[\EqKey{en-eq-215-2}D\cdot\Delta=\begin{vmatrix}D,&0,&\cdots,&0\\0,&D,&\cdots,&0\\\hdotsfor{4}\\0,&0,&\cdots,&D\end{vmatrix}=D^{n}.\tag{2}\]

If we regard the \(a_{ik}\) as \(n^{2}\) independent variables, \(D\) is an irreducible homogeneous polynomial of degree \(n\) in these variables, which does not vanish identically. Thus we can cancel the common factor \(D\) from the two functions \(D\cdot\Delta\) and \(D^{n}\), equal by \Go{en-eq-215-2}{(2)}, and we have the theorem: \emph{The reciprocal \(\Delta\) of a determinant \(D\) of \(n\) rows equals in value \(D^{n-1}\):}
\[\EqKey{en-eq-216-3}\Delta=D^{n-1}.\tag{3}\]

This theorem admits the following extension. We consider the principal minor \(\boldsymbol{M}_{1,2,\cdots,\nu|1,2,\cdots,\nu}\) of \(\nu\) rows of \(\Delta\) whose \(\nu^{2}\) elements stand at the top left of the matrix of \(\Delta\). This minor, which we will denote for short by \(\boldsymbol{M}\), can also be written as a determinant of \(n\) rows as follows:
\[\boldsymbol{M}=\begin{vmatrix}A_{11},&\cdots,&A_{1\nu},&A_{1,\nu+1},&\cdots,&A_{1n}\\\hdotsfor{6}\\A_{\nu1},&\cdots,&A_{\nu\nu},&A_{\nu,\nu+1},&\cdots,&A_{\nu n}\\0,&\cdots,&0,&1,&\cdots,&0\\\hdotsfor{6}\\0,&\cdots,&0,&0,&\cdots,&1\end{vmatrix}\]
where in each of the last \((n-\nu)\) rows only the element belonging to the principal term of the determinant differs from \(0\) and equals \(1\). If we now form the product \(D\cdot\boldsymbol{M}\) by the first rule \Go{en-eq-211-8}{(8)} of \Go{en-1.2-s7}{§ 7}, then using formulas \Go{en-eq-183-2}{(2)} and \Go{en-eq-185-4}{(4)} of \Go{en-1.2-s4}{§ 4} (\Go{en-f-FR1-54}{p. 54} ff.) we find
\[D\cdot\boldsymbol{M}=\begin{vmatrix}D,&0,&\cdots,&0,&a_{1,\nu+1},&\cdots,&a_{1n}\\0,&D,&\cdots,&0,&a_{2,\nu+1},&\cdots,&a_{2n}\\\hdotsfor{7}\\0,&0,&\cdots,&D,&a_{\nu,\nu+1},&\cdots,&a_{\nu n}\\0,&0,&\cdots,&0,&a_{\nu+1,\nu+1},&\cdots,&a_{\nu+1,n}\\\hdotsfor{7}\\0,&0,&\cdots,&0,&a_{n,\nu+1},&\cdots,&a_{nn}\end{vmatrix}.\]

Thus \(D\cdot\boldsymbol{M}\) equals the product of \(D^{\nu}\) and the cofactor \(A_{1,2,\cdots,\nu|1,2,\cdots,\nu}\) of the principal minor \(M_{1,2,\cdots,\nu|1,2,\cdots,\nu}\) of \(D\) corresponding to the principal minor \(\boldsymbol{M}\)\Fn{``Corresponding'' minors of two determinants of the same order are of course to come from rows and columns occupying corresponding positions.}. As above we again satisfy ourselves \NFolio{FR1}{67}that we can cancel the factor \(D\). We have the theorem: \emph{The principal minor of \(\nu\) rows at the top left of the reciprocal \(\Delta\) of \(D\) equals the product of the \((\nu-1)\)th power of \(D\) and the cofactor of the principal minor of \(D\) corresponding to that minor:}
\[\EqKey{en-eq-218-4}\boldsymbol{M}_{1,2,\cdots,\nu|1,2,\cdots,\nu}=D^{\nu-1}\cdot A_{1,2,\cdots,\nu|1,2,\cdots,\nu}.\tag{4}\]

It is easy to extend this theorem to arbitrary minors of \(\Delta\). For this purpose we first determine what effect interchanging the \(i\)th and \((i-1)\)th rows of \(D\) has on the reciprocal \(\Delta\). First, under this operation all those elements \(A\) of \(\Delta\) that belong to neither the \(i\)th nor the \((i-1)\)th row change sign. For the \(A\) are expressed in the elements \(a\) of \(D\) by determinants of \((n-1)\) rows in which two adjacent rows change places. Further, in each case the two minors \(D_{i-1,k}\) and \(D_{ik}\) change places. Now the elements \(A\) of \(\Delta\) come from the minors of \((n-1)\) rows of \(D\) by rule \Go{en-eq-182-1}{(1)} of \Go{en-1.2-s4}{§ 4} (\Go{en-f-FR1-54}{p. 54}). If we number the rows and columns of \(\Delta\) as usual from the top and from the left, each element \(A\) equals its minor of \(D\) or the negative of that minor according as the sum of the two numbers of \(A\) in the matrix of \(\Delta\) is even or odd. Now when we interchange the \(i\)th and \((i-1)\)th rows, this sum changes by one for each element of these rows. Carrying the argument over to the \(k\)th and \((k-1)\)th columns as well, we have the theorem: \emph{Interchanging two adjacent rows or columns of \(D\) brings about the corresponding interchange in the reciprocal \(\Delta\) and at the same time changes the signs of all \(n^{2}\) elements \(A\).}

Now let \(\boldsymbol{M}_{i_1,\cdots,i_\nu|k_1,\cdots,k_\nu}\) be any minor of \(\nu\) rows of \(\Delta\) and let \(M_{i_1,\cdots|k_1\cdots}\) be the corresponding minor of \(D\), \(D_{i_1,\cdots|k_1,\cdots}\) its conjugate minor and \(A_{i_1,\cdots|k_1,\cdots}\) its cofactor, which we calculate from the minor \(D_{i_1,\cdots|k_1,\cdots}\) by \Go{en-eq-194-3}{(3)} of \Go{en-1.2-s5}{§ 5} (\Go{en-f-FR1-58}{p. 58}). As in \Go{en-1.2-s5}{§ 5}, \Go{en-f-FR1-57}{p. 57} ff., by repeatedly interchanging two adjacent rows or columns of \(D\) at a time we now move the given minor \(M\) and with it \(\boldsymbol{M}\) to the top left of the matrices of \(D\) and \(\Delta\), respectively. We found the number of individual interchanges required for this in \Go{en-1.2-s5}{§ 5}. If for brevity we put \(i_1+\cdots+i_\nu+k_1+\cdots+k_\nu=s\), then by the last theorem \(\boldsymbol{M}\) goes over into \((-1)^{\nu s}\boldsymbol{M}\). Further, by \Go{en-eq-193-2}{(2)} of \Go{en-1.2-s5}{§ 5}, \(D\) goes over into \((-1)^{s}D\), while \(D_{i_1,\cdots|k_1,\cdots}\) stands at the bottom right of the altered matrix and by virtue of this new position equals the corresponding cofactor, that is, gives \((-1)^{s}A_{i_1,\cdots|k_1,\cdots}\) as cofactor. For these three quantities \((-1)^{\nu s}\boldsymbol{M}\), \((-1)^{s}D\), \((-1)^{s}A\) we have already proved equation \Go{en-eq-218-4}{(4)}:
\[(-1)^{\nu s}\boldsymbol{M}=[(-1)^{s}D]^{\nu-1}\cdot(-1)^{s}A.\]
Supplying the indices and dropping superfluous factors gives the theorem: \emph{Any minor of \(\nu\) rows of the reciprocal \(\Delta\) of \(D\) equals the product of the \((\nu-1)\)th power of \(D\) and the cofactor of the minor of \(D\) corresponding to the minor in question:}
\[\EqKey{en-eq-220-5}\boldsymbol{M}_{i_1,\cdots,i_\nu|k_1,\cdots,k_\nu}=D^{\nu-1}\cdot A_{i_1,\cdots,i_\nu|k_1,\cdots,k_\nu}.\tag{5}\]

\NFolio{FR1}{68}Let a minor \(\boldsymbol{M}\) of \((n-1)\) rows be formed by striking out the \(i\)th row and \(k\)th column of \(\Delta\). With the sign \((-1)^{i+k}\) attached, it gives the cofactor, which we may denote by \(\alpha_{ik}\), of the element \(A_{ik}\) of \(\Delta\). In this case the \(A\) on the right of \Go{en-eq-220-5}{(5)} is simply \((-1)^{i+k}a_{ik}\). As the special case \(\nu=n-1\) of theorem \Go{en-eq-220-5}{(5)} we have: \emph{The cofactor \(\alpha_{ik}\) of the individual element \(A_{ik}\) of \(\Delta\) equals the product of the \((n-2)\)th power of \(D\) and the corresponding element \(a_{ik}\) of \(D\):}
\[\EqKey{en-eq-221-6}\alpha_{ik}=D^{n-2}a_{ik}.\tag{6}\]

Further, as the special case \(\nu=2\) we find
\[\EqKey{en-eq-222-7}\begin{vmatrix}A_{ik},&A_{il}\\A_{mk},&A_{ml}\end{vmatrix}=(-1)^{i+k+l+m}D\cdot D_{i,m|k,l}\tag{7}\]
where \(i\), \(m\) are any two row indices and \(k\), \(l\) any two column indices, subject to the conditions \(i<m\), \(k<l\). We have one more result from \Go{en-eq-221-6}{(6)}: \emph{The reciprocal of \(\Delta\) again has the original elements \(a_{ik}\), but all multiplied by \(D^{n-2}\).}

\Head{\SecKey{1.2-s9}\HeadMark{1.2-h223}{§ 9. Sylvester’s Theorem}§ 9. Sylvester's Theorem.}
Let \(\nu<n\) and \(i>\nu\), \(k>\nu\). The principal minor of \(\nu\) rows at the top left of the matrix of \(D\), which we will call \(M^{(\nu)}\) for short,
\[M^{(\nu)}=\begin{vmatrix}a_{11},&a_{12},&\cdots,&a_{1\nu}\\\hdotsfor{4}\\a_{\nu1},&a_{\nu2},&\cdots,&a_{\nu\nu}\end{vmatrix}\tag{1}\]
gives, on bordering\Fn{The bordering differs from that in \Go{en-1.2-s6}{§ 6} (\Go{en-f-FR1-59}{p. 59} ff.) in that the last element of the bordered determinant need not equal \(0\).} with elements of the \(i\)th row and \(k\)th column, the determinant of \((\nu+1)\) rows that we will denote for short by \(b_{ik}\):
\[\EqKey{en-eq-224-2}b_{ik}=\begin{vmatrix}a_{11},&\cdots,&a_{1\nu},&a_{1k}\\\hdotsfor{4}\\a_{\nu1},&\cdots,&a_{\nu\nu},&a_{\nu k}\\a_{i1},&\cdots,&a_{i\nu},&a_{ik}\end{vmatrix},\quad i>\nu,\quad k>\nu.\tag{2}\]
A theorem named after \Sp{Sylvester} then says the following about the \(b_{ik}\): \emph{The determinant of \((n-\nu)\) rows}
\[B=\begin{vmatrix}b_{\nu+1,\nu+1},&\cdots,&b_{\nu+1,n}\\\hdotsfor{3}\\b_{n,\nu+1},&\cdots,&b_{nn}\end{vmatrix}\tag{3}\]
\emph{of the \((n-\nu)^{2}\) elements \(b_{ik}\) equals in value the product of \(D\) and the \((n-\nu-1)\)th power of the principal minor \(M^{(\nu)}\):}
\[\EqKey{en-eq-224-4}B=D\cdot(M^{(\nu)})^{n-\nu-1}.\tag{4}\]

\NFolio{FR1}{69}For the proof we start from the principal minor of \((n-\nu)\) rows at the bottom right of the matrix of \(\Delta\),
\[\EqKey{en-eq-225-5}\boldsymbol{M}=\begin{vmatrix}A_{\nu+1,\nu+1},&\cdots,&A_{\nu+1,n}\\\hdotsfor{3}\\A_{n,\nu+1},&\cdots,&A_{nn}\end{vmatrix}\tag{5}\]
whose value, by \Go{en-eq-220-5}{(5)} of \Go{en-1.2-s8}{§ 8}, is
\[\EqKey{en-eq-225-6}\boldsymbol{M}=D^{n-\nu-1}\cdot M^{(\nu)}.\tag{6}\]
If we strike out of \Go{en-eq-225-5}{(5)} the row of index \(i\) and column of index \(k\), there remains a minor of \((n-\nu-1)\) rows of \(\Delta\) which, again by theorem \Go{en-eq-220-5}{(5)} of \Go{en-1.2-s8}{§ 8}, has the value
\[(-1)^{i+k}D^{n-\nu-2}\cdot b_{ik}\tag{7}\]
with \(b_{ik}\) understood in the sense of definition \Go{en-eq-224-2}{(2)}. On the other hand this minor, multiplied by \((-1)^{i-\nu+k-\nu}=(-1)^{i+k}\), gives the cofactor of \(A_{ik}\) in the expansion of determinant \Go{en-eq-225-5}{(5)}. Thus this cofactor equals \(D^{n-\nu-2}b_{ik}\), so the reciprocal of \Go{en-eq-225-5}{(5)} has the value
\[\EqKey{en-eq-225-8}D^{(n-\nu-2)(n-\nu)}\cdot B.\tag{8}\]
But by \Go{en-eq-216-3}{(3)} of \Go{en-1.2-s8}{§ 8} this reciprocal has the value \(\boldsymbol{M}^{n-\nu-1}\) and so by \Go{en-eq-225-6}{(6)} equals
\[\EqKey{en-eq-225-9}D^{(n-\nu-1)^{2}}(M^{(\nu)})^{n-\nu-1}\tag{9}\]
so the two values \Go{en-eq-225-8}{(8)} and \Go{en-eq-225-9}{(9)} are equal:
\[D^{(n-\nu-2)(n-\nu)}\cdot B=D^{(n-\nu-2)(n-\nu)}\cdot D\cdot(M^{(\nu)})^{n-\nu-1}.\]
By the argument following equation \Go{en-eq-215-2}{(2)} on \Go{en-f-FR1-66}{p. 66} we may cancel the power of \(D\) common to both sides, leaving equation \Go{en-eq-224-4}{(4)}, which expresses \Sp{Sylvester}'s theorem.

\Head{\SecKey{1.2-s10}\HeadMark{1.2-h226}{§ 10. Theorems on Linear Dependence}§ 10. Theorems on Linear Dependence.}
We will call \(m\) systems of \(n\) numbers each
\[\EqKey{en-eq-227-1}a_{i1},a_{i2},\cdots,a_{in},\quad i=1,2,\cdots,m\tag{1}\]
\emph{linearly dependent on one another} or, for short, \emph{linearly dependent} if there are \(m\) numbers \(c_1\), \(c_2\), \(\cdots\), \(c_m\), not all zero, for which the \(n\) equations
\[\EqKey{en-eq-227-2}c_1a_{1k}+c_2a_{2k}+\cdots+c_ma_{mk}=0,\quad k=1,2,\cdots,n\tag{2}\]
hold. If there is no such system of numbers \(c_1\), \(c_2\), \(\cdots\), \(c_m\), we call the \(m\) systems \Go{en-eq-227-1}{(1)} \emph{linearly independent}. If the systems \Go{en-eq-227-1}{(1)} are linearly dependent and, say, \(c_l\neq 0\), then using the abbreviation
\[-\frac{c_i}{c_l}=d_i\]
we find from equations \Go{en-eq-227-2}{(2)} for \(k=1\), \(2\), \(\cdots\), \(n\)
\[\EqKey{en-eq-227-3}a_{lk}=d_1a_{1k}+\cdots+d_{l-1}a_{l-1,k}+d_{l+1}a_{l+1,k}+\cdots+d_ma_{mk}.\tag{3}\]
\NFolio{FR1}{70}We put these equations into words as follows: \emph{If the \(m\) systems} \Go{en-eq-227-1}{(1)} \emph{are linearly dependent, we can express at least one of these systems in terms of the rest.} We then call this one system \emph{dependent} on the rest.

The theorem is clear: \emph{If fewer than \(m\) of the \(m\) systems} \Go{en-eq-227-1}{(1)} \emph{are already linearly dependent, then all \(m\) systems are linearly dependent too.} For the additional systems we may put the numbers \(c\) in \Go{en-eq-227-2}{(2)} equal to \(0\). Further, the following theorem is obvious: \emph{The \(m\) systems} \Go{en-eq-227-1}{(1)} \emph{are linearly dependent if one system, say the \(h\)th, consists entirely of zeros.} We can then put all the \(c\) except \(c_h\) equal to \(0\) in \Go{en-eq-227-2}{(2)}.

From equations \Go{en-eq-227-3}{(3)} we easily deduce the theorem: \emph{If in the case \(m\leqq n\) the systems} \Go{en-eq-227-1}{(1)} \emph{are linearly dependent, the rank \(r\) of the matrix}
\[\EqKey{en-eq-229-4}\begin{array}{llll}a_{11},&a_{12},&\cdots,&a_{1n}\\a_{21},&a_{22},&\cdots,&a_{2n}\\\hdotsfor{4}\\a_{m1},&a_{m2},&\cdots,&a_{mn}\end{array}\tag{4}\]
\emph{is less than \(m\).} For if, say, \(c_l\neq 0\), equations \Go{en-eq-227-3}{(3)} hold for the elements of the \(l\)th row of any determinant of \(m\) rows taken from the matrix \Go{en-eq-229-4}{(4)}. Adding the other rows multiplied in turn by \(-d_1\), \(-d_2\), \(\cdots\) to the \(l\)th row gives nothing but zeros in the \(l\)th row of the new matrix without changing the value of the determinant.

Conversely we also have the theorem: \emph{In the case \(m\leqq n\), under the condition \(r<m\), the \(m\) systems} \Go{en-eq-227-1}{(1)} \emph{are linearly dependent.} If \(r=0\), then all \(a_{ik}=0\) and the assertion is obvious by a theorem stated above. For \(r>0\) there is at least one determinant of \(r\) rows in the matrix \Go{en-eq-229-4}{(4)} which is \(\neq 0\), while all determinants of \((r+1)\) rows vanish. We assume that
\[\EqKey{en-eq-230-5}\begin{vmatrix}a_{11},&a_{12},&\cdots,&a_{1r}\\a_{21},&a_{22},&\cdots,&a_{2r}\\\hdotsfor{4}\\a_{r1},&a_{r2},&\cdots,&a_{rr}\end{vmatrix}\neq 0\tag{5}\]
holds, as we can arrange by reordering the systems \Go{en-eq-227-1}{(1)} and by reordering the numbers in all these systems simultaneously\Fn{Such rearrangements are immaterial to our question of linear dependence.}. Since \(r<m\leqq n\) we can take from the matrix \Go{en-eq-229-4}{(4)} the \((n-r)\) determinants of order \((r+1)\)
\[\EqKey{en-eq-230-6}\begin{vmatrix}a_{11},&a_{12},&\cdots,&a_{1r},&a_{1k}\\a_{21},&a_{22},&\cdots,&a_{2r},&a_{2k}\\\hdotsfor{5}\\a_{r+1,1},&&\cdots,&a_{r+1,r},&a_{r+1,k}\end{vmatrix},\quad k=r+1,r+2,\cdots,n\tag{6}\]
which by hypothesis all vanish. By \(c_1\), \(c_2\), \(\cdots\), \(c_{r+1}\) we denote the cofactors, common to these determinants, of the elements in \NFolio{FR1}{71}the last column, where by \Go{en-eq-230-5}{(5)} we certainly have \(c_{r+1}\neq 0\). Then the \(n\) equations
\[c_1a_{1k}+c_2a_{2k}+\cdots+c_{r+1}a_{r+1,k}=0,\quad k=1,2,\cdots,n\]
hold for \(k=1\), \(2\), \(\cdots\), \(r\) by \Go{en-eq-185-5}{(5)} of \Go{en-1.2-s4}{§ 4} (\Go{en-f-FR1-55}{p. 55}) and for \(k=r+1\), \(\cdots\), \(n\) because the determinants \Go{en-eq-230-6}{(6)} vanish. Thus already the first \((r+1)\) systems \Go{en-eq-227-1}{(1)} and hence all \(m\) systems are linearly dependent.

We can sum up the last two theorems as follows: \emph{In the case \(m\leqq n\) the \(m\) systems} \Go{en-eq-227-1}{(1)} \emph{are linearly dependent if and only if the rank \(r\) of the corresponding matrix} \Go{en-eq-229-4}{(4)} \emph{is less than \(m\).} We can also state the theorem as follows: \emph{In the case \(m\leqq n\) the \(m\) systems} \Go{en-eq-227-1}{(1)} \emph{are linearly independent if and only if the rank of the matrix} \Go{en-eq-229-4}{(4)} \emph{equals \(m\).} Accordingly the maximum number of linearly independent systems that we can pick from the systems \Go{en-eq-227-1}{(1)} is no greater than the rank \(r\) of the matrix \Go{en-eq-229-4}{(4)}, since it cannot contain a submatrix\Fn{Here by a ``submatrix'' we mean a matrix consisting of a certain number of rows of \Go{en-eq-229-4}{(4)}.} of rank \(>r\). On the other hand, we can certainly pick \(r\) linearly independent systems \Go{en-eq-227-1}{(1)} as well, since \Go{en-eq-229-4}{(4)} contains a submatrix of \(r\) rows of rank \(r\).

We can reduce the case \(m>n\) to the one we have just considered. To each system \Go{en-eq-227-1}{(1)} we append \((m-n)\) more numbers \(a_{i,n+1}\), \(\cdots\), \(a_{i,m}\), all equal to \(0\). The matrix
\[\begin{array}{llll}a_{11},&a_{12},&\cdots,&a_{1m},\\\hdotsfor{4}\\a_{m1},&a_{m2},&\cdots,&a_{mm}\end{array}\]
has then, since it has at least one column consisting entirely of zeros, a rank \(r<m\), so by the last theorem the \(m\) systems
\[a_{i1},a_{i2},\cdots,a_{im},\quad i=1,2,\cdots,m\]
and hence the \(m\) systems \Go{en-eq-227-1}{(1)} as well are linearly dependent. Thus we have the theorem: \emph{For \(m>n\), \(m\) systems of \(n\) numbers each are always linearly dependent.}

The preceding considerations apply directly to the linear dependence or independence of polynomials. Let us first be given \(m\) linear homogeneous functions of \(n\) independent variables \(x_1\), \(x_2\), \(\cdots\), \(x_n\)
\[\EqKey{en-eq-233-7}f_i=a_{i1}x_1+a_{i2}x_2+\cdots+a_{in}x_n,\quad i=1,2,\cdots,m\tag{7}\]
which by putting \(x_n=1\) we can also turn into \(m\) linear nonhomogeneous functions of \((n-1)\) independent variables \(x_1\), \(x_2\), \(\cdots\), \(x_{n-1}\). We call these \(m\) functions \emph{linearly dependent} if there are \(m\) constants \(c_1\), \(c_2\), \(\cdots\), \(c_m\), not all zero, for which equation
\[\EqKey{en-eq-233-8}c_1f_1+c_2f_2+\cdots+c_mf_m=0\tag{8}\]
holds identically, that is, for which the expression on the left of \Go{en-eq-233-8}{(8)} is the ``function that vanishes identically.'' If there is no such system of constants \(c_1\), \(c_2\), \(\cdots\), \(c_m\), we call the \(m\) functions \Go{en-eq-233-7}{(7)} \emph{linearly independent}.

\NFolio{FR1}{72}It is clear that here we simply come back to the linear dependence or independence of the \(m\) systems of coefficients \(a_{i1}\), \(a_{i2}\), \(\cdots\). Let us therefore note the theorem: \emph{For \(m>n\) the functions} \Go{en-eq-233-7}{(7)} \emph{are always linearly dependent, but for \(m\leqq n\) if and only if the rank \(r\) of the corresponding matrix} \Go{en-eq-229-4}{(4)} \emph{is less than \(m\).} If we have linear dependence and, say, \(c_l\neq 0\), then in accordance with equations \Go{en-eq-227-3}{(3)} we can express the function \(f_l\) as a linear homogeneous function of the \((m-1)\) remaining functions:
\[f_l=d_1f_1+\cdots+d_{l-1}f_{l-1}+d_{l+1}f_{l+1}+\cdots+d_mf_m.\tag{9}\]
In this case we call the function \(f_l\) \emph{dependent} on the other functions.

For \(m\) polynomials of arbitrary degrees in any number of variables we can define linear dependence or independence in exactly the same way as for the functions \Go{en-eq-233-7}{(7)}. Think of the expressions for the functions in the variables as arranged according to one principle common to all the functions and we come back once more to the dependence or independence of the systems of coefficients.

We can now add an important point about the \(m\) systems \Go{en-eq-227-1}{(1)} that we considered first above. Let us then again have \(m\leqq n\) and let \(r\) be the rank of the matrix \Go{en-eq-229-4}{(4)}. We can make the arrangement in such a way that the first \(r\) systems are linearly independent. Further, let
\[\EqKey{en-eq-236-10}a'_{i1},a'_{i2},\cdots,a'_{in},\quad i=1,2,\cdots,s\tag{10}\]
be any \(s\) linearly independent systems \Go{en-eq-227-1}{(1)}, so that certainly \(s\leqq r\). Suppose, however, that \emph{every} addition of a further system \Go{en-eq-227-1}{(1)} gives \((s+1)\) linearly dependent systems. In the corresponding equation \Go{en-eq-227-2}{(2)} the coefficient \(c_{s+1}\) must then be different from \(0\), since otherwise the systems \Go{en-eq-236-10}{(10)} would be linearly dependent. Thus we can express any further system \(a'_{l1}\), \(a'_{l2}\), \(\cdots\), \(a'_{ln}\) in terms of the systems \Go{en-eq-236-10}{(10)} in the form
\[a'_{lk}=d_{l1}a'_{1k}+d_{l2}a'_{2k}+\cdots+d_{ls}a'_{sk},\quad l>s.\tag{11}\]
But in fact we can express all systems \Go{en-eq-227-1}{(1)} in this form. For \(l\leqq s\) we need only put \(d_{ll}=1\) and the remaining \(d\) equal to \(0\). In particular write for the first \(r\) systems \Go{en-eq-227-1}{(1)}
\[\left\{\begin{aligned}a_{1k}&=e_{11}a'_{1k}+e_{12}a'_{2k}+\cdots+e_{1s}a'_{sk},\\a_{2k}&=e_{21}a'_{1k}+e_{22}a'_{2k}+\cdots+e_{2s}a'_{sk},\\\hdotsfor{2}\\a_{rk}&=e_{r1}a'_{1k}+e_{r2}a'_{2k}+\cdots+e_{rs}a'_{sk},\end{aligned}\right.\quad k=1,2,\cdots,n.\tag{12}\]

Now if \(s<r\), then on regarding \(a'_{1k}\), \(\cdots\), \(a'_{sk}\) as \(s\) variables we should have here \(r\) linear functions \(a_{1k}\), \(\cdots\), \(a_{rk}\) of \(s<r\) variables, which are always linearly dependent. Thus we should have an identity
\[\EqKey{en-eq-237-13}c_1a_{1k}+c_2a_{2k}+\cdots+c_ra_{rk}=0\tag{13}\]
\NFolio{FR1}{73}with constant coefficients \(c\) that do not all vanish. Accordingly this equation would still hold if we put back for \(a_{1k}'\), \(\cdots\), \(a_{sk}'\) their original numerical values for any index \(k\), so that relation \Go{en-eq-237-13}{(13)} would hold for the first \(r\) systems \Go{en-eq-227-1}{(1)}. But this is impossible, since the first \(r\) systems \Go{en-eq-227-1}{(1)} are linearly independent. Thus we must reject the assumption \(s<r\): \emph{However we may choose the linearly independent systems \Go{en-eq-236-10}{(10)}, only when we have chosen \(r\) systems will every remaining system depend on those chosen, where \(r\) means the rank of the matrix \Go{en-eq-229-4}{(4)}.}

From this we have one more important theorem that continues the argument about the determinants \Go{en-eq-230-5}{(5)} and \Go{en-eq-230-6}{(6)}. We started from the assumption that the determinant \Go{en-eq-230-5}{(5)} of \(r\) rows was different from \(0\) but that every determinant of \((r+1)\) rows of the matrix \Go{en-eq-229-4}{(4)} having \Go{en-eq-230-5}{(5)} as a minor should vanish. Then all the systems after the first \(r\) (linearly independent) systems \Go{en-eq-227-1}{(1)} proved to depend on those first systems\Fn{What we said above about the \((r+1)\)th system \Go{en-eq-227-1}{(1)} in connection with determinant \Go{en-eq-230-6}{(6)} holds for all the systems that follow.}. Thus the number \(r\) here is the rank of the matrix \Go{en-eq-229-4}{(4)}, and we have the theorem: \emph{If the matrix \Go{en-eq-229-4}{(4)} contains a nonvanishing determinant of \(r\) rows, but all determinants of \((r+1)\) rows that contain that determinant of \(r\) rows as a minor vanish, then the rank of the matrix \Go{en-eq-229-4}{(4)} is \(r\), so that all determinants of \((r+1)\) or more rows contained in this matrix vanish.}

\Head{\SecKey{1.2-s11}\HeadMark{1.2-h239}{§ 11. Symmetric Matrices and Determinants}§ 11. Symmetric Matrices and Determinants.}
The square matrix
\[\EqKey{en-eq-240-1}\begin{matrix} a_{11}, & a_{12}, & \cdots, & a_{1n} \\ a_{21}, & a_{22}, & \cdots, & a_{2n} \\ \hdotsfor{4} \\ a_{n1}, & a_{n2}, & \cdots, & a_{nn} \end{matrix}\tag{1}\]
and the corresponding determinant \(D\) are called ``symmetric'' if \(a_{ki}=a_{ik}\), that is, if any two elements symmetrically placed with respect to one diagonal of the square \Go{en-eq-240-1}{(1)} are equal. By the theorem that a determinant does not change its value when we interchange rows and columns without changing their order (\Go{en-f-FR1-53}{p. 53}), it is easy to show that the reciprocal \Go{en-eq-215-1}{(1)}, \Go{en-f-FR1-65}{p. 65}, of \(D\) is likewise symmetric. Whatever permutation we apply to the rows of a symmetric matrix, we are sure to preserve symmetry if we subject the columns to the same permutation.

There are a few special theorems on the rank of a symmetric matrix that we will use later. First we have the theorem: \emph{If \(M^{(r)}\) is a principal minor of order \(r\) and is different from \(0\), but \NFolio{FR1}{74}all principal minors of orders \((r+1)\) and \((r+2)\) that contain \(M^{(r)}\), if any\Fn{If \(r=n\), then \(M^{(r)}\) is already \(D\) itself; for \(r=n-1\) there is only the one principal minor \(D\) of order \((r+1)\).}, vanish, then the rank of \(D\) is \(r\).} Since the theorem is obvious for \(r=n\) and \(r=n-1\), we assume \(r\leqq n-2\). By rearranging rows and columns, which leaves the rank unaltered, we bring \(M^{(r)}\) to the upper left corner of \(D\), so that
\[M^{(r)}=\begin{vmatrix} a_{11}, & a_{12}, & \cdots, & a_{1r} \\ a_{21}, & a_{22}, & \cdots, & a_{2r} \\ \hdotsfor{4} \\ a_{r1}, & a_{r2}, & \cdots, & a_{rr} \end{vmatrix}\neq 0.\tag{2}\]
By adding any two further rows and the columns in the same positions we arrive at the principal minor
\[\EqKey{en-eq-241-3}M^{(r+2)}=\begin{vmatrix} a_{11}, & \cdots, & a_{1r}, & a_{1i}, & a_{1k} \\ \hdotsfor{5} \\ a_{r1}, & \cdots, & a_{rr}, & a_{ri}, & a_{rk} \\ a_{i1}, & \cdots, & a_{ir}, & a_{ii}, & a_{ik} \\ a_{k1}, & \cdots, & a_{kr}, & a_{ki}, & a_{kk} \end{vmatrix}=0.\tag{3}\]
which vanishes by hypothesis. Let us now write down formula \Go{en-eq-222-7}{(7)}, \Go{en-f-FR1-68}{p. 68}, for this determinant. Let the cofactors of the four elements \(a_{ii}\), \(a_{ik}\), \(a_{ki}\), \(a_{kk}\) be \(A_{ii}\), \(A_{ik}\), \(A_{ki}\), \(A_{kk}\). Then \(A_{ii}=0\), \(A_{kk}=0\) by the hypothesis of the theorem we are to prove, and \(A_{ik}=A_{ki}\) by the symmetry of \(D\). Thus in view of \Go{en-eq-241-3}{(3)}, formula \Go{en-eq-222-7}{(7)}, \Go{en-f-FR1-68}{p. 68}, gives
\[\begin{vmatrix} A_{ii}, & A_{ik} \\ A_{ki}, & A_{kk} \end{vmatrix}=-A_{ik}^{2}=M^{(r+2)}\cdot M^{(r)}=0\]
so that not only \(A_{ii}\) but all the minors \(A_{ik}\) that contain \(M^{(r)}\) vanish. By the last theorem of \Go{en-1.2-s10}{§ 10} the matrix \Go{en-eq-240-1}{(1)}, and hence the determinant \(D\), does indeed have rank \(r\).

Next comes the following second theorem: \emph{If all the principal minors of orders \((\nu+1)\) and \((\nu+2)\) of the symmetric determinant \(D\) vanish, the rank \(r\) of \(D\) is no greater than \(\nu\).} We can prove this by mathematical induction. For \(\nu=0\) all the principal minors of order two are equal to \(0\):
\[a_{ii}a_{kk}-a_{ik}^{2}=0\]
and since all the principal minors \(a_{ii}\) of order one vanish as well, it follows that \(a_{ik}=0\), so that the rank is indeed \(0\). Now suppose the theorem holds up to and including \(\nu=i\), where \(i\) is one of the numbers \(0\), \(1\), \(2\), \(\cdots\), that is, suppose the rank of \(D\) is \(\leqq i\) if all the principal minors of order \((i+1)\) and all those of order \((i+2)\) vanish. Then the rank must also be \(\leqq(i+1)\) if all the principal minors of orders \((i+2)\) and \((i+3)\) vanish. For if all the principal minors of order \((i+1)\) are also equal to \(0\), the \NFolio{FR1}{75}rank is even \(\leqq i\), since we assumed our theorem true for \(\nu=i\). But if there is at least one nonvanishing principal minor of order \((i+1)\), then by the first theorem \(D\) has rank \(r\leqq i+1\). Induction thus establishes our theorem for \(\nu=0\), \(1\), \(2\), \(\cdots\), \(n-2\). But it is obvious that for \(D=0\) the rank satisfies \(r\leqq n-1\) and that in general \(r\leqq n\)\Fn{For \(\nu=n-1\) there is only the one principal minor \(D\) of order \((\nu+1)\); for \(\nu=n\) there are no principal minors of order \((\nu+1)\) or \((\nu+2)\).}. The theorem therefore holds in general.

The third theorem is very easy to prove: \emph{A symmetric determinant \(D\) of rank \(r\) has at least one nonvanishing principal minor \(M^{(r)}\) of order \(r\).} For all the principal minors \(M^{(r+1)}\) are then equal to \(0\). If all the principal minors of order \(r\) were also equal to \(0\), the preceding theorem would give a rank less than \(r\), contrary to hypothesis.

We now consider the principal minors \(M^{(1)}\), \(M^{(2)}\), \(M^{(3)}\), \(\cdots\) of orders one, two, three, etc., in the upper left corner of \(D\), and prefix to this sequence an initial term \(M^{(0)}\), which is simply to have the value \(1\) and is to count as a principal minor. We can then rearrange the determinant \(D\) of rank \(r\), if need be by reordering the rows and columns, so that the sequence of minors
\[\EqKey{en-eq-244-4}M^{(0)}, M^{(1)}, M^{(2)}, \cdots, M^{(r)}\tag{4}\]
in the new arrangement acquires a property that will be important later. Either all the elements \(a_{11}\), \(a_{22}\), \(a_{33}\), \(\cdots\), \(a_{nn}\) are equal to \(0\), or there is at least one element \(a_{ii}\) different from \(0\). In the latter case we move the \(i\)th row to the top and the \(i\)th column to the far left, putting each in first place, and in the new arrangement we have a nonvanishing principal minor \(M^{(1)}\). If the principal minors of order two containing \(M^{(1)}\) are not all equal to \(0\), let us suppose in particular that \(a_{11}a_{kk}-a_{1k}^{2}\neq 0\). We then move the \(k\)th row up to second place and the \(k\)th column to the left into second place, and in the new arrangement we have \(M^{(2)}\neq 0\).

Continuing in this way, form a sequence of nonvanishing principal minors
\[\EqKey{en-eq-245-5}M^{(0)}, M^{(1)}, M^{(2)}, \cdots, M^{(\nu)}\tag{5}\]
until all the principal minors of order \((\nu+1)\) containing \(M^{(\nu)}\) vanish. Here the number \(\nu\) satisfies \(0\leqq\nu\leqq r\), and in particular \(\nu=0\) if all of \(a_{11}\), \(a_{22}\), \(\cdots\), \(a_{nn}\) vanish from the outset. If, on the other hand, \(\nu=r\), we already have the desired sequence \Go{en-eq-244-4}{(4)} in \Go{en-eq-245-5}{(5)}. If \(\nu<r\), the case \(\nu=r-1\) cannot arise, for then the sequence \Go{en-eq-245-5}{(5)} could not yet have come to an end. Indeed, since all the principal minors of order \((r+1)\) vanish, if all the principal minors of order \(r\) containing \(M^{(r-1)}\) were equal to \(0\), the first theorem would give \(D\) the rank \((r-1)\), contrary to hypothesis. Finally, if \(\nu\leqq r-2\), there must be a nonvanishing principal minor of order \((\nu+2)\) containing \(M^{(\nu)}\), since otherwise the first theorem would again give \(D\) the rank \(\nu\) and hence \(<r\). In this case, after making any necessary rearrangement of rows and columns, we add two further terms \(M^{(\nu+1)}=0\) and \(M^{(\nu+2)}\neq 0\) to the \NFolio{FR1}{76}sequence \Go{en-eq-245-5}{(5)}.

We continue the process in the same way, inserting nonvanishing terms \(M^{(\nu+3)}\), \(\cdots\) as far as possible, or, where this proves impossible, inserting vanishing terms as well, each of which, however, lies between two nonvanishing terms. We will come to the end at a nonvanishing term \(M^{(\nu')}\) when all the principal minors of orders \((\nu'+1)\) and \((\nu'+2)\) containing \(M^{(\nu')}\) vanish. But then by the first theorem \(\nu'=r\). This proves the following theorem: \emph{By rearranging the rows of a symmetric determinant \(D\) of rank \(r\) and making the corresponding rearrangement of the columns, we can give it such a form that the sequence \Go{en-eq-244-4}{(4)} of principal minors in the upper left corner has nonvanishing terms \(M^{(0)}=1\) and \(M^{(r)}\), and any vanishing term of the sequence always lies between two nonvanishing terms.}

One last theorem concerns symmetric determinants whose elements \(a_{ik}\) are all \emph{real}. We wish to apply formula \Go{en-eq-222-7}{(7)}, \Go{en-f-FR1-68}{p. 68}, to the determinant \(M^{(\nu+1)}\) of order \((\nu+1)\), which is to take the place of the determinant \(D\) in that formula, while \(M^{(\nu-1)}\) is to replace the minor \(D_{i,m|k,l}\) used there. In the determinant \(M^{(\nu+1)}\) the cofactor of the element \(a_{\nu+1,\nu+1}\) is then the principal minor \(M^{(\nu)}\). Denote the cofactors of \(a_{\nu,\nu}\), \(a_{\nu,\nu+1}\) and \(a_{\nu+1,\nu}\) by \(A_{\nu,\nu}\), \(A_{\nu,\nu+1}\) and \(A_{\nu+1,\nu}\); by symmetry we have \(A_{\nu,\nu+1}=A_{\nu+1,\nu}\). Equation \Go{en-eq-222-7}{(7)}, \Go{en-f-FR1-68}{p. 68}, now gives
\[\begin{vmatrix} A_{\nu,\nu}, & A_{\nu,\nu+1} \\ A_{\nu+1,\nu}, & M^{(\nu)} \end{vmatrix}=A_{\nu,\nu}\cdot M^{(\nu)}-A_{\nu,\nu+1}^{2}=M^{(\nu-1)}\cdot M^{(\nu+1)}.\tag{6}\]
By hypothesis all the quantities that occur here are real. Hence if \(M^{(\nu)}\) vanishes, the product on the right, which in this case does not vanish, must be negative. Thus we have the following theorem: \emph{For a symmetric determinant \(D\) with real elements, the sequence \Go{en-eq-244-4}{(4)} of principal minors has the property that any vanishing term of the sequence always lies between two nonvanishing terms of ``opposite'' signs.}

\Head{\SecKey{1.2-s12}\HeadMark{1.2-h248}{§ 12. Solution of Linear Equations}§ 12. Solution of Linear Equations.}
A first important application of determinants is to the solution of linear equations. Suppose first that we are to solve \(n\) equations in \(n\) unknowns \(x_1\), \(x_2\), \(\cdots\), \(x_n\)
\[\EqKey{en-eq-249-1}\left\{\begin{aligned} & a_{11}x_1+a_{12}x_2+\cdots+a_{1n}x_n=b_1, \\ & a_{21}x_1+a_{22}x_2+\cdots+a_{2n}x_n=b_2, \\ & \hdotsfor{1} \\ & a_{n1}x_1+a_{n2}x_2+\cdots+a_{nn}x_n=b_n \end{aligned}\right.\tag{1}\]
\NFolio{FR1}{77}for these unknowns. We call the determinant \(D=|a_{ik}|\) of order \(n\) the \emph{determinant of the system of equations} \Go{en-eq-249-1}{(1)} and assume that \(D\neq 0\). Multiply the equations \Go{en-eq-249-1}{(1)} respectively by the cofactors \(A_{1k}\), \(A_{2k}\), \(\cdots\), \(A_{nk}\) of the elements in the \(k\)th column and then add them. By \Go{en-eq-183-3}{(3)} and \Go{en-eq-185-5}{(5)} of \Go{en-1.2-s4}{§ 4} (\Go{en-f-FR1-54}{pp. 54} ff.) we have
\[D\cdot x_k=b_1A_{1k}+b_2A_{2k}+\cdots+b_nA_{nk}.\tag{2}\]
On the right stands the value of the determinant of order \(n\) formed from \(D\) by replacing the \(k\)th column by the numbers \(b_1\), \(b_2\), \(\cdots\), \(b_n\) on the right in \Go{en-eq-249-1}{(1)}. If we denote this determinant by \(B_k\), we have the theorem named after \Sp{Cramer}: \emph{If the determinant \(D\) of the system of equations \Go{en-eq-249-1}{(1)} is different from \(0\), there is one and only one system of values satisfying these equations,}
\[x_1=\frac{B_1}{D},\quad x_2=\frac{B_2}{D},\quad \cdots,\quad x_n=\frac{B_n}{D}\tag{3}\]
\emph{where \(B_k\) is the determinant of order \(n\) formed from \(D\) by replacing the elements of the \(k\)th column by \(b_1\), \(b_2\), \(\cdots\), \(b_n\).}

From this simplest case we pass at once to our problem in its full generality. We are to solve \(m\) linear equations in \(n\) unknowns
\[\EqKey{en-eq-250-4}\left\{\begin{aligned} & a_{11}x_1+a_{12}x_2+\cdots+a_{1n}x_n=b_1, \\ & \hdotsfor{1} \\ & a_{m1}x_1+a_{m2}x_2+\cdots+a_{mn}x_n=b_m \end{aligned}\right.\tag{4}\]
for these unknowns, where \(m\) and \(n\) are arbitrary natural numbers. We introduce the matrices
\[\begin{matrix} a_{11}, & a_{12}, & \cdots, & a_{1n} \\ a_{21}, & a_{22}, & \cdots, & a_{2n} \\ \hdotsfor{4} \\ a_{m1}, & a_{m2}, & \cdots, & a_{mn} \end{matrix}\quad \begin{matrix} a_{11}, & a_{12}, & \cdots, & a_{1n}, & b_1 \\ a_{21}, & a_{22}, & \cdots, & a_{2n}, & b_2 \\ \hdotsfor{5} \\ a_{m1}, & a_{m2}, & \cdots, & a_{mn}, & b_m \end{matrix},\tag{5}\]
denote them by \(\mathfrak{a}\) and \(\mathfrak{b}\), and call \(\mathfrak{a}\) the \emph{matrix} and \(\mathfrak{b}\) the \emph{augmented matrix} of the system of equations \Go{en-eq-250-4}{(4)}. Since every determinant of \(\mathfrak{a}\) is also contained in \(\mathfrak{b}\), but conversely not every determinant of \(\mathfrak{b}\) belongs to the matrix \(\mathfrak{a}\), the rank of \(\mathfrak{b}\) is no less than that of \(\mathfrak{a}\).

First let us assume \emph{that the rank \(r\) of \(\mathfrak{b}\) is greater than that of \(\mathfrak{a}\).} Then the matrix \(\mathfrak{b}\) contains at least one nonvanishing determinant of order \(r\). We suppose the equations \Go{en-eq-250-4}{(4)} so arranged that the first \(r\) rows of \(\mathfrak{b}\) enter into this determinant. In particular, the last column of \(\mathfrak{b}\) must also enter into it, since the rank of \(\mathfrak{a}\) is less than \(r\). By the theorems of \Go{en-1.2-s10}{§ 10} (\Go{en-f-FR1-71}{p. 71}) the first \(r\) of the \(m\) functions
\[f_i=a_{i1}x_1+a_{i2}x_2+\cdots+a_{in}x_n\tag{6}\]
are now linearly dependent, while the first \(r\) of the functions
\[\EqKey{en-eq-251-7}g_i=a_{i1}x_1+a_{i2}x_2+\cdots+a_{in}x_n-b_i\tag{7}\]
are linearly independent.

\NFolio{FR1}{78}Under these circumstances there can be no system of values whatever satisfying the equations \Go{en-eq-250-4}{(4)}. For since the functions \(f_1\), \(f_2\), \(\cdots\), \(f_r\) are linearly dependent, there are \(r\) constants \(c_1\), \(c_2\), \(\cdots\), \(c_r\), not all zero, for which the equation
\[c_1f_1+c_2f_2+\cdots+c_rf_r=0\]
holds identically. If for brevity we write
\[-c_1b_1-c_2b_2-\cdots-c_rb_r=C,\]
it follows from \Go{en-eq-251-7}{(7)} that the following equation likewise holds identically:
\[\EqKey{en-eq-252-8}c_1g_1+c_2g_2+\cdots+c_rg_r=C.\tag{8}\]
The constant \(C\) cannot vanish, for otherwise the functions \(g_1\), \(g_2\), \(\cdots\), \(g_r\) too would be linearly dependent. Now if there were a system of values \(x_1\), \(x_2\), \(\cdots\), \(x_n\) satisfying the equations \Go{en-eq-250-4}{(4)}, all the functions \(g_1\), \(g_2\), \(\cdots\), \(g_r\) would vanish for these values \(x_1\), \(x_2\), \(\cdots\), \(x_n\), which by \Go{en-eq-252-8}{(8)} would give \(C=0\), contrary to the inequality \(C\neq 0\) already established. \emph{If the rank of the matrix \(\mathfrak{a}\) of the system of equations \Go{en-eq-250-4}{(4)} is less than the rank of the augmented matrix \(\mathfrak{b}\), there is no system of values satisfying the \(m\) equations \Go{en-eq-250-4}{(4)}; in this case the equations \Go{en-eq-250-4}{(4)} are called ``inconsistent.''}

Let us now assume \emph{that \(\mathfrak{a}\) and \(\mathfrak{b}\) have the same rank \(r\), which is \(>0\)}\Fn{For \(r=0\) we have the uninteresting case in which all the coefficients \(a\) and \(b\) in \Go{en-eq-250-4}{(4)} vanish. Then every system of numbers \(x_1\), \(x_2\), \(\cdots\), \(x_n\) satisfies the equations \Go{en-eq-250-4}{(4)}.}. We assume that
\[\EqKey{en-eq-253-9}\begin{vmatrix} a_{11}, & a_{12}, & \cdots, & a_{1r} \\ \hdotsfor{4} \\ a_{r1}, & a_{r2}, & \cdots, & a_{rr} \end{vmatrix}\neq 0,\tag{9}\]
which we can arrange, if necessary, by reordering the equations \Go{en-eq-250-4}{(4)} and reordering the column indices and the indices of the \(x\)'s. If \(r<m\), let \(i\) be one of the indices \(r+1\), \(r+2\), \(\cdots\), \(m\). Since \(g_1\), \(g_2\), \(\cdots\), \(g_r\), \(g_i\) are linearly dependent but \(g_1\), \(g_2\), \(\cdots\), \(g_r\) are linearly independent, there is an equation
\[c_1g_1+c_2g_2+\cdots+c_rg_r+c_ig_i=0\]
with \(c_i\neq 0\) that holds identically. Clearly we may put \(c_i=-1\), and we find the identity
\[g_i=c_1g_1+c_2g_2+\cdots+c_rg_r.\]
Every system of values satisfying the first \(r\) equations \Go{en-eq-250-4}{(4)} also satisfies all the others, so that we need only solve the first \(r\) equations \Go{en-eq-250-4}{(4)}.

If \(r=n\), then in view of \Go{en-eq-253-9}{(9)} it follows from Cramer's theorem that one and only one system of values satisfies these equations. If \(r<n\), we can choose the \((n-r)\) unknowns \(x_{r+1}\), \(\cdots\), \(x_n\) arbitrarily. Then \NFolio{FR1}{79}in view of \Go{en-eq-253-9}{(9)}, Cramer's theorem gives us one and only one corresponding system of values \(x_1\), \(x_2\), \(\cdots\), \(x_r\) from
\[\left\{\begin{aligned} & a_{11}x_1+\cdots+a_{1r}x_r=b_1-a_{1,r+1}x_{r+1}-\cdots-a_{1n}x_n, \\ & \hdotsfor{1} \\ & a_{r1}x_1+\cdots+a_{rr}x_r=b_r-a_{r,r+1}x_{r+1}-\cdots-a_{rn}x_n. \end{aligned}\right.\tag{10}\]
In stating the following theorem we make no use of the particular order we have just given the equations, etc.: \emph{If the matrix and the augmented matrix of the system of equations \Go{en-eq-250-4}{(4)} have the same rank \(r\), then for \(r=n\) one and only one system of values satisfies the equations; for \(r<n\) we may assign arbitrary values to \((n-r)\) suitably selected unknowns\Fn{On removing the corresponding columns from \(\mathfrak{a}\) we must be left with a matrix of rank \(r\).}, and once we have made this choice there is always a corresponding system of values of the remaining unknowns for which all the equations \Go{en-eq-250-4}{(4)} hold.}

\Head{\SecKey{1.2-s13}\HeadMark{1.2-h255}{§ 13. Solution of Homogeneous Linear Equations}§ 13. Solution of Homogeneous Linear Equations.}
For a system of \(m\) \emph{homogeneous} linear equations
\[\EqKey{en-eq-256-1}\left\{\begin{aligned} & a_{11}x_1+a_{12}x_2+\cdots+a_{1n}x_n=0, \\ & \hdotsfor{1} \\ & a_{m1}x_1+a_{m2}x_2+\cdots+a_{mn}x_n=0 \end{aligned}\right.\tag{1}\]
we will carry the theorems of \Go{en-1.2-s12}{§ 12} a little further. All the elements in the last column of the augmented matrix \(\mathfrak{b}\) now vanish, so that all the determinants contained in \(\mathfrak{b}\) but not in \(\mathfrak{a}\) vanish. The matrices \(\mathfrak{a}\) and \(\mathfrak{b}\) thus have the same rank \(r\), which we also call the \emph{rank of the system of equations}.

We suppose that we have arranged matters so that
\[\EqKey{en-eq-257-2}\begin{vmatrix} a_{11}, & a_{12}, & \cdots, & a_{1r} \\ a_{21}, & a_{22}, & \cdots, & a_{2r} \\ \hdotsfor{4} \\ a_{r1}, & a_{r2}, & \cdots, & a_{rr} \end{vmatrix}\neq 0.\tag{2}\]
We may then confine ourselves to the first \(r\) equations \Go{en-eq-256-1}{(1)}, since every system of values \(x_1\), \(x_2\), \(\cdots\), \(x_n\) satisfying these equations satisfies all the succeeding equations as well. Incidentally, it will simplify matters if from now on we speak of \emph{a solution} \((x_1,\penalty300  x_2,\penalty300  \cdots,\penalty300  x_n)\) of the equations \Go{en-eq-256-1}{(1)} instead of a ``system of values'' \(x_1\), \(x_2\), \(\cdots\), \(x_n\) satisfying them. The basis for solving our equations
\[\left\{\begin{aligned} & a_{11}x_1+a_{12}x_2+\cdots+a_{1n}x_n=0, \\ & \hdotsfor{1} \\ & a_{r1}x_1+a_{r2}x_2+\cdots+a_{rn}x_n=0 \end{aligned}\right.\tag{3}\]
\NFolio{FR1}{80}is now the last theorem of \Go{en-1.2-s12}{§ 12}. We record as our first theorem: \emph{If \(r=n\), the equations have one and only one solution, evidently given by \((0,\penalty300  0,\penalty300  \cdots,\penalty300  0)\).} This also follows directly from Cramer's theorem.

Secondly, if \(r=n-1\), we can choose \(x_n\) arbitrarily and then find \(x_1\), \(x_2\), \(\cdots\), \(x_{n-1}\) by multiplying \(x_n\) by certain quotients of determinants, with the determinant \Go{en-eq-257-2}{(2)} as denominator throughout. Thus the ratios of \(x_1\), \(x_2\), \(\cdots\), \(x_n\) are now uniquely determined. We arrive at the solutions in a more symmetric form by starting with the matrix
\[\EqKey{en-eq-258-4}\begin{matrix} a_{11}, & a_{12}, & \cdots, & a_{1n}, \\ a_{21}, & a_{22}, & \cdots, & a_{2n}, \\ \hdotsfor{4} \\ a_{n-1,1}, & a_{n-1,2}, & \cdots, & a_{n-1,n}. \end{matrix}\tag{4}\]
Add an arbitrary \(n\)th row, and in the corresponding determinant denote by \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) the cofactors of the elements in this \(n\)th row. Then by \Go{en-eq-185-4}{(4)} of \Go{en-1.2-s4}{§ 4} (\Go{en-f-FR1-55}{p. 55}) we have
\[a_{i1}\alpha_1+a_{i2}\alpha_2+\cdots+a_{in}\alpha_n=0,\quad i=1, 2, \cdots, n-1.\]
Hence we have the proportion
\[x_1:x_2:\cdots:x_n=\alpha_1:\alpha_2:\cdots:\alpha_n.\]
Here by \Go{en-eq-257-2}{(2)} we have the inequality \(\alpha_n\neq 0\). We thus record the theorem: \emph{If the rank \(r\) of our system of equations is \((n-1)\), the system has a simple infinity of solutions given by}
\[x_1=\sigma\alpha_1,\quad x_2=\sigma\alpha_2,\quad \cdots,\quad x_n=\sigma\alpha_n,\tag{5}\]
\emph{where \((-1)^{n+k}\alpha_k\) is the determinant of order \((n-1)\) formed from the matrix \Go{en-eq-258-4}{(4)} by striking out the \(k\)th column, and \(\sigma\) may be chosen arbitrarily.}

Finally, let the rank \(r\) be any number in the interval \(0<r<n\). We can then choose \(x_{r+1}\), \(x_{r+2}\), \(\cdots\), \(x_n\) arbitrarily, and for each choice we find the unique corresponding system \(x_1\), \(x_2\), \(\cdots\), \(x_r\) by solving the \(r\) equations
\[\EqKey{en-eq-259-6}\left\{\begin{aligned} & a_{11}x_1+\cdots+a_{1r}x_r=-a_{1,r+1}x_{r+1}-\cdots-a_{1n}x_n, \\ & \hdotsfor{1} \\ & a_{r1}x_1+\cdots+a_{rr}x_r=-a_{r,r+1}x_{r+1}-\cdots-a_{rn}x_n \end{aligned}\right..\tag{6}\]
We will have occasion to use the difference \((n-r)\) several times as an index, so for brevity we put
\[n-r=p.\]
We now write
\[x_{r+1}=\sigma_1\alpha,\quad x_{r+2}=\sigma_2\alpha,\quad \cdots,\quad x_n=\sigma_p\alpha\tag{7}\]
where \(\alpha\) stands for the value of the determinant \Go{en-eq-257-2}{(2)} and \(\sigma_1\), \(\sigma_2\), \(\cdots\), \(\sigma_p\) for arbitrary quantities, and calculate \(x_1\), \(x_2\), \(\cdots\), \(x_r\) from \Go{en-eq-259-6}{(6)} by Cramer's rule. For \(x_k\) we find the quotient of two \NFolio{FR1}{81}determinants of order \(r\). We can take the common factor \(\alpha\) out of the \(k\)th column of the determinant in the numerator and cancel it against the determinant in the denominator. We expand the remaining determinant by the elements of the \(k\)th column and thus arrive at the following theorem: \emph{If \(r\) is any number in the interval \(0<r<n\), all the solutions of the system of equations \Go{en-eq-256-1}{(1)} are given by}
\[\EqKey{en-eq-259-8}\left\{\begin{aligned} & x_1=\sigma_1\alpha_{11}+\sigma_2\alpha_{12}+\cdots+\sigma_p\alpha_{1p}, \\ & x_2=\sigma_1\alpha_{21}+\sigma_2\alpha_{22}+\cdots+\sigma_p\alpha_{2p}, \\ & \hdotsfor{1} \\ & x_r=\sigma_1\alpha_{r1}+\sigma_2\alpha_{r2}+\cdots+\sigma_p\alpha_{rp}, \\ & x_{r+1}=\sigma_1\alpha,\quad x_{r+2}=\sigma_2\alpha,\quad \cdots,\quad x_n=\sigma_p\alpha \end{aligned}\right..\tag{8}\]
\emph{Here \(\alpha\) denotes the determinant \Go{en-eq-257-2}{(2)}, which is different from \(0\), and the \(p\) numbers \(\sigma_1\), \(\sigma_2\), \(\cdots\), \(\sigma_p\) may be chosen arbitrarily; finally, \((-1)^{r+k+1}\cdot\alpha_{kl}\) is the determinant of order \(r\) in the matrix}
\[\begin{matrix} a_{11}, & a_{12}, & \cdots, & a_{1n}, \\ a_{21}, & a_{22}, & \cdots, & a_{2n}, \\ \hdotsfor{4} \\ a_{r1}, & a_{r2}, & \cdots, & a_{rn}, \end{matrix}\tag{9}\]
\emph{that contains the first \(r\) columns except for the \(k\)th, and of the last \(p\) columns only the \((r+l)\)th.}

Though the result is final, it lacks symmetry with respect to \(x_1\), \(x_2\), \(\cdots\), \(x_n\). The following consideration remedies this defect. We make \(p\) special choices of the numbers \(\sigma\) by setting just one number \(\sigma\) at a time equal to \(1\) and all the others equal to \(0\). In this way we get \(p\) solutions \((x_1',\penalty300  x_2',\penalty300  \cdots,\penalty300  x_n')\), \((x_1'',\penalty300  x_2'',\penalty300  \cdots,\penalty300  x_n'')\), \(\cdots\), \((x_1^{(p)},\penalty300  x_2^{(p)},\penalty300  \cdots,\penalty300  x_n^{(p)})\), or, written out in full,
\[\EqKey{en-eq-260-10}\begin{matrix} \alpha_{11}, & \alpha_{21}, & \cdots, & \alpha_{r1}, & \alpha, & 0, & \cdots, & 0, \\ \alpha_{12}, & \alpha_{22}, & \cdots, & \alpha_{r2}, & 0, & \alpha, & \cdots, & 0, \\ \hdotsfor{8} \\ \alpha_{1p}, & \alpha_{2p}, & \cdots, & \alpha_{rp}, & 0, & 0, & \cdots, & \alpha. \end{matrix}\tag{10}\]
Viewed as a matrix, this array has rank \(p\). The \(p\) systems of values \Go{en-eq-260-10}{(10)} are thus linearly independent, and for this reason we also call the \(p\) solutions \((x_1^{(\nu)},\penalty300  x_2^{(\nu)},\penalty300  \cdots,\penalty300  x_n^{(\nu)})\) linearly independent. \emph{In terms of this system of \(p\) linearly independent solutions \((x_1^{(\nu)},\penalty300  x_2^{(\nu)},\penalty300  \cdots,\penalty300  x_n^{(\nu)})\) we can, by \Go{en-eq-259-8}{(8)}, represent every solution \((x_1,\penalty300  x_2,\penalty300  \cdots,\penalty300  x_n)\) of our equations in the form}
\[\EqKey{en-eq-260-11}\left\{\begin{aligned} & x_1=\sigma_1x_1'+\sigma_2x_1''+\cdots+\sigma_px_1^{(p)}, \\ & x_2=\sigma_1x_2'+\sigma_2x_2''+\cdots+\sigma_px_2^{(p)}, \\ & \hdotsfor{1} \\ & x_n=\sigma_1x_n'+\sigma_2x_n''+\cdots+\sigma_px_n^{(p)} \end{aligned}\right.,\tag{11}\]
\emph{and conversely every system of arbitrarily chosen numbers \(\sigma_1\), \(\sigma_2\), \(\cdots\), \(\sigma_p\) in \Go{en-eq-260-11}{(11)} gives us a solution.}

\NFolio{FR1}{82}From here it is easy to pass to the general concept of \(p\) linearly independent solutions. We choose \(p\) systems of numbers
\[\sigma_1^{(\mu)}, \sigma_2^{(\mu)}, \cdots, \sigma_p^{(\mu)},\quad \mu=1, 2, \cdots, p\]
and for each construct a corresponding solution \((\xi_1^{(\mu)},\penalty300  \xi_2^{(\mu)},\penalty300  \cdots,\penalty300  \xi_n^{(\mu)})\) by means of the equations
\[\EqKey{en-eq-261-12}\left\{\begin{aligned} & \xi_1^{(\mu)}=\sigma_1^{(\mu)}x_1'+\sigma_2^{(\mu)}x_1''+\cdots+\sigma_p^{(\mu)}x_1^{(p)}, \\ & \xi_2^{(\mu)}=\sigma_1^{(\mu)}x_2'+\sigma_2^{(\mu)}x_2''+\cdots+\sigma_p^{(\mu)}x_2^{(p)}, \\ & \hdotsfor{1} \\ & \xi_n^{(\mu)}=\sigma_1^{(\mu)}x_n'+\sigma_2^{(\mu)}x_n''+\cdots+\sigma_p^{(\mu)}x_n^{(p)} \end{aligned}\right..\tag{12}\]
In the matrices \Go{en-eq-260-10}{(10)} and
\[\EqKey{en-eq-261-13}\begin{matrix} \xi_1', & \xi_2', & \cdots, & \xi_n', \\ \xi_1'', & \xi_2'', & \cdots, & \xi_n'', \\ \hdotsfor{4} \\ \xi_1^{(p)}, & \xi_2^{(p)}, & \cdots, & \xi_n^{(p)} \end{matrix}\tag{13}\]
we call two determinants of order \(p\) corresponding if they are formed from columns occupying the same positions in \Go{en-eq-260-10}{(10)} and \Go{en-eq-261-13}{(13)}. By the law of multiplication of determinants [original form \Go{en-eq-208-2}{(2)}, \Go{en-1.2-s7}{§ 7}, \Go{en-f-FR1-61}{p. 61}] it follows from \Go{en-eq-261-12}{(12)} that the value of a determinant of order \(p\) in the matrix \Go{en-eq-261-13}{(13)} is equal to the product of the determinant
\[S=\begin{vmatrix} \sigma_1', & \sigma_2', & \cdots, & \sigma_p', \\ \sigma_1'', & \sigma_2'', & \cdots, & \sigma_p'', \\ \hdotsfor{4} \\ \sigma_1^{(p)}, & \sigma_2^{(p)}, & \cdots, & \sigma_p^{(p)} \end{vmatrix}\tag{14}\]
and the corresponding determinant in the matrix \Go{en-eq-260-10}{(10)}. \emph{Thus the matrix \Go{en-eq-261-13}{(13)} has rank \(p\) if and only if the determinant \(S\neq 0\); in this and only this case \((\xi_1',\penalty300  \xi_2',\penalty300  \cdots,\penalty300  \xi_n')\), \((\xi_1'',\penalty300  \xi_2'',\penalty300  \cdots,\penalty300  \xi_n'')\), \(\cdots\), \((\xi_1^{(p)},\penalty300  \xi_2^{(p)},\penalty300  \cdots,\penalty300  \xi_n^{(p)})\) again form a system of linearly independent solutions of our equations \Go{en-eq-256-1}{(1)}.}

If now \(S\neq 0\), we can, by Cramer's theorem, solve the \(p\) equations
\[\left\{\begin{aligned} & \xi_{\lambda}'=\sigma_1'x_{\lambda}'+\sigma_2'x_{\lambda}''+\cdots+\sigma_p'x_{\lambda}^{(p)}, \\ & \xi_{\lambda}''=\sigma_1''x_{\lambda}'+\sigma_2''x_{\lambda}''+\cdots+\sigma_p''x_{\lambda}^{(p)}, \\ & \hdotsfor{1} \\ & \xi_{\lambda}^{(p)}=\sigma_1^{(p)}x_{\lambda}'+\sigma_2^{(p)}x_{\lambda}''+\cdots+\sigma_p^{(p)}x_{\lambda}^{(p)} \end{aligned}\right.\tag{15}\]
for the \(x\) and find the following expressions for the \(x\):
\[\EqKey{en-eq-262-16}\left\{\begin{aligned} & x_{\lambda}'=\tau_1'\xi_{\lambda}'+\tau_2'\xi_{\lambda}''+\cdots+\tau_p'\xi_{\lambda}^{(p)}, \\ & x_{\lambda}''=\tau_1''\xi_{\lambda}'+\tau_2''\xi_{\lambda}''+\cdots+\tau_p''\xi_{\lambda}^{(p)}, \\ & \hdotsfor{1} \\ & x_{\lambda}^{(p)}=\tau_1^{(p)}\xi_{\lambda}'+\tau_2^{(p)}\xi_{\lambda}''+\cdots+\tau_p^{(p)}\xi_{\lambda}^{(p)}, \end{aligned}\right.\tag{16}\]
\NFolio{FR1}{83}valid for \(\lambda=1\), \(2\), \(\cdots\), \(n\), where the \(\tau\) are independent of \(\lambda\). Thus for the individual solution \((x_1^{(\nu)},\penalty300  x_2^{(\nu)},\penalty300  \cdots,\penalty300  x_n^{(\nu)})\) we find the representation
\[\left\{\begin{aligned} & x_1^{(\nu)}=\tau_1^{(\nu)}\xi_1'+\tau_2^{(\nu)}\xi_1''+\cdots+\tau_p^{(\nu)}\xi_1^{(p)}, \\ & x_2^{(\nu)}=\tau_1^{(\nu)}\xi_2'+\tau_2^{(\nu)}\xi_2''+\cdots+\tau_p^{(\nu)}\xi_2^{(p)}, \\ & \hdotsfor{1} \\ & x_n^{(\nu)}=\tau_1^{(\nu)}\xi_n'+\tau_2^{(\nu)}\xi_n''+\cdots+\tau_p^{(\nu)}\xi_n^{(p)}, \end{aligned}\right.\tag{17}\]
which has the very same form as the representation \Go{en-eq-261-12}{(12)} of the solution \((\xi_1^{(\mu)},\penalty300  \xi_2^{(\mu)},\penalty300  \cdots,\penalty300  \xi_n^{(\mu)})\) in terms of the \(p\) linearly independent solutions \((x_1',\penalty300  x_2',\penalty300  \cdots,\penalty300  x_n')\), \(\cdots\), \((x_1^{(p)},\penalty300  x_2^{(p)},\penalty300  \cdots,\penalty300  x_n^{(p)})\).

Finally, if we substitute the expressions \Go{en-eq-262-16}{(16)} for \(x_{\lambda}'\), \(x_{\lambda}''\), \(\cdots\), \(x_{\lambda}^{(p)}\) in the representation \Go{en-eq-260-11}{(11)} of any solution \((x_1,\penalty300  x_2,\penalty300  \cdots,\penalty300  x_n)\) and use the abbreviations
\[\sigma_1\tau_{\varkappa}'+\sigma_2\tau_{\varkappa}''+\cdots+\sigma_p\tau_{\varkappa}^{(p)}=s_{\varkappa},\quad \varkappa=1, 2, \cdots, p,\]
we get the following representation of this solution:
\[\EqKey{en-eq-263-18}\left\{\begin{aligned} & x_1=s_1\xi_1'+s_2\xi_1''+\cdots+s_p\xi_1^{(p)}, \\ & x_2=s_1\xi_2'+s_2\xi_2''+\cdots+s_p\xi_2^{(p)}, \\ & \hdotsfor{1} \\ & x_n=s_1\xi_n'+s_2\xi_n''+\cdots+s_p\xi_n^{(p)}. \end{aligned}\right.\tag{18}\]
We have thus arrived at the following theorem: \emph{There are infinitely many systems of \(p\) linearly independent solutions \((\xi_1',\penalty300  \xi_2',\penalty300  \cdots,\penalty300  \xi_n')\), \((\xi_1'',\penalty300  \xi_2'',\penalty300  \cdots,\penalty300  \xi_n'')\), \(\cdots\), \((\xi_1^{(p)},\penalty300  \xi_2^{(p)},\penalty300  \cdots,\penalty300  \xi_n^{(p)})\) of the equations \Go{en-eq-256-1}{(1)} if \(p=n-r\) and the rank \(r\) of the system of equations \Go{en-eq-256-1}{(1)} lies in the interval \(0<r<n\). In terms of any one of these systems we can represent every solution \((x_1,\penalty300  x_2,\penalty300  \cdots,\penalty300  x_n)\) in the form \Go{en-eq-263-18}{(18)}, and conversely \Go{en-eq-263-18}{(18)} always gives us a solution when \(s_1\), \(s_2\), \(\cdots\), \(s_p\) are chosen arbitrarily.} The last part of the theorem, in accordance with which we also say that \emph{the equations \Go{en-eq-256-1}{(1)} have a \(p\)-fold infinity of solutions}, follows readily on substituting the expressions \Go{en-eq-263-18}{(18)} in \Go{en-eq-256-1}{(1)}, or again from the fact, easily proved, that the determinant \(|\tau_{\varkappa}^{(\nu)}|\) of order \(p\) does not vanish.

\selectlanguage{english}\frenchspacing
\UnitStart{1.3}{PART ONE, CHAPTER 3}{1.3. Analytic Developments on Polynomials}
\Source{Braunschweig: Vieweg, 1924, pp.~83--98}
\PaperTitle{Chapter Three.\NL Analytic Developments on Polynomials.}
\Head{\SecKey{1.3-s1}\HeadMark{1.3-h264}{§ 1. Statement of the Fundamental Theorem of Algebra and Its Consequences}§ 1. Statement of the Fundamental Theorem of Algebra and Its Consequences.}
Let us take a polynomial of degree \(n\)
\[\EqKey{en-eq-265-1}f(z)=a_0z^{n}+a_1z^{n-1}+a_2z^{n-2}+\cdots+a_{n-1}z+a_n,\tag{1}\]
whose argument we now denote by \(z\) so that when we come, as we soon shall, to split \(z\) into its real and imaginary parts, we can use the usual notation \(z=x+iy\). If the function \(f(z)\) has the value \(0\) for the argument \(z=\alpha\), we call \(\alpha\) a \emph{solution} or \emph{root} of the ``algebraic equation'' \(f(z)=0\) or again \NFolio{FR1}{84}a \emph{root} of the polynomial \(f(z)\). We can give the ``fundamental theorem of algebra'' the following first form: \emph{Every algebraic equation of degree \(n\) with \(n\geqq 1\) has at least one root \(\alpha\).} The proof of the fundamental theorem follows from analytic properties of the polynomials \(f(z)\), and it is these properties that we will discuss in the present chapter. For the moment, however, let us draw a few algebraic consequences from the fundamental theorem, assuming it to be true.

If \(\alpha_1\) is any number, then by \Go{en-f-FR1-8}{p. 8} division of \(f(z)\) by the linear function \((z-\alpha_1)\) gives as quotient a polynomial \(f_1(z)\) of degree \((n-1)\) with leading coefficient \(a_0\) and as remainder the value \(f(\alpha_1)\). Thus if \(\alpha_1\) is a root of \(f(z)\), we have \(f(\alpha_1)=0\), so that \(f(z)\) is divisible by \((z-\alpha_1)\) without remainder. We may therefore also put the first form of the fundamental theorem as follows: \emph{A polynomial \(f(z)\) of degree \(n\geqq 1\) can always be represented in the form}
\[f(z)=(z-\alpha_1)\cdot f_1(z),\tag{2}\]
\emph{where \(f_1(z)\) is a polynomial of degree \((n-1)\) with the same initial coefficient \(a_0\) as \(f(z)\).} It is immediately clear that \(\alpha_1\) is a root of \(f(z)\) if we have such a representation.

If we still have \(n-1\geqq 1\), the fundamental theorem allows us to represent the function \(f_1(z)\) in the form
\[f_1(z)=(z-\alpha_2)\cdot f_2(z)\tag{3}\]
where \(f_2(z)\) is a function of degree \((n-2)\) with leading coefficient \(a_0\). We can carry out this argument \(n\) times in all, arriving finally at an equation
\[f_{n-1}(z)=(z-\alpha_n)\cdot f_n(z)\]
where \(f_n(z)\) denotes a polynomial of degree zero with leading coefficient \(a_0\), that is, it is simply identical with \(a_0\). Multiply these \(n\) equations together and cancel from the result the factor common to both sides that does not vanish identically,
\[f_1(z)\cdot f_2(z)\cdot f_3(z)\cdots f_{n-1}(z).\]
In this way we arrive at the representation
\[\EqKey{en-eq-267-4}f(z)=a_0(z-\alpha_1)(z-\alpha_2)\cdots(z-\alpha_n)\tag{4}\]
of \(f(z)\), and thus at a further form of the fundamental theorem: \emph{Every polynomial of degree \(n>1\) is reducible and can be represented as a product of \(n\) linear factors with the leading coefficient \(a_0\) as a further factor.} The case \(n=1\) is elementary.

From \Go{en-eq-267-4}{(4)} we see that each of the numbers \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) is a root of the equation \(f(z)=0\). But if \(\beta\) is a number different from \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\), then \(f(\beta)\neq 0\), since \Go{en-eq-267-4}{(4)} expresses \(f(\beta)\) as a product of \((n+1)\) nonvanishing factors. We express this by saying \emph{that an algebraic equation of degree \(n\) has exactly \(n\) roots.} We can also give part of this theorem the \NFolio{FR1}{85}following form: \emph{A polynomial \(f(z)\) of degree at most \(n\) with at least \((n+1)\) distinct roots \(\alpha_0\), \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) is identically equal to \(0\).} Thus if we write \(f(z)\) in the form \Go{en-eq-265-1}{(1)} without insisting that \(a_0\neq 0\), we are to have
\[\begin{aligned} & a_0\alpha_0^{n}+a_1\alpha_0^{n-1}+a_2\alpha_0^{n-2}+\cdots+a_n=0, \\ & a_0\alpha_1^{n}+a_1\alpha_1^{n-1}+a_2\alpha_1^{n-2}+\cdots+a_n=0, \\ & \hdotsfor{1} \\ & a_0\alpha_n^{n}+a_1\alpha_n^{n-1}+a_2\alpha_n^{n-2}+\cdots+a_n=0 \end{aligned}.\]
Here we have \((n+1)\) homogeneous equations in the \((n+1)\) coefficients \(a_0\), \(a_1\), \(\cdots\), \(a_n\), which enter linearly. But since we have just assumed \(\alpha_0\), \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) to be distinct, the determinant of this system of equations is, by \Go{en-f-FR1-56}{p. 56}, different from \(0\). Hence by \Go{en-f-FR1-80}{p. 80} there is only the one solution \(a_0=0\), \(a_1=0\), \(\cdots\), \(a_n=0\), that is, the function \(f(z)\) vanishes identically.

In contrast to this last argument, in stating the next to last theorem we by no means meant that the \(n\) roots \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) of the equation \(f(z)=0\) of degree \(n\) with \(a_0\neq 0\) are all distinct. To make the possibility of equal roots apparent in the notation, let us call the ``distinct'' roots among the \(n\) roots \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_m\), so that their number satisfies \(m\leqq n\). Let the root \(\alpha_1\) occur \(\nu_1\) times in all, \(\alpha_2\) occur \(\nu_2\) times, and so on, and finally \(\alpha_m\) occur \(\nu_m\) times. \emph{We then write the decomposition of the polynomial \(f(z)\) of degree \(n\) into linear factors more precisely as}
\[\EqKey{en-eq-269-5}f(z)=a_0(z-\alpha_1)^{\nu_1}(z-\alpha_2)^{\nu_2}\cdots(z-\alpha_m)^{\nu_m}\tag{5}\]
\emph{where the exponents \(\nu_k\) are natural numbers in the interval \(1\leqq\nu_k\leqq n\) whose sum is \(n\):}
\[\nu_1+\nu_2+\nu_3+\cdots+\nu_m=n.\tag{6}\]
We call \(\alpha_1\) a root of multiplicity \(\nu_1\) of the equation \(f(z)=0\), \(\alpha_2\) a root of multiplicity \(\nu_2\), and so on.

By Taylor's formula \Go{en-eq-98-4}{(4)}, \Go{en-f-FR1-28}{p. 28}, we have the following representation of \(f(z)\):
\[\EqKey{en-eq-270-7}f(z)=f(\alpha)+f'(\alpha)\frac{z-\alpha}{1!}+f''(\alpha)\frac{(z-\alpha)^{2}}{2!}+\cdots+f^{(n)}(\alpha)\frac{(z-\alpha)^{n}}{n!}.\tag{7}\]
If \(\alpha\) is a root of multiplicity \(\nu\) of \(f(z)\), we have a representation
\[f(z)=(z-\alpha)^{\nu}\cdot f_1(z)\tag{8}\]
where \(f_1(z)\) is a polynomial of degree \((n-\nu)\) in \(z\) that does not vanish for \(z=\alpha\). If we expand \(f_1(z)\) too in powers of \((z-\alpha)\), the constant term \(a_0'\) is different from \(0\). Substituting the expansion in the last equation gives
\[f(z)=a_0'(z-\alpha)^{\nu}+a_1'(z-\alpha)^{\nu+1}+\cdots+a_{n-\nu}'(z-\alpha)^{n}.\]
Comparing this representation of \(f(z)\) with \Go{en-eq-270-7}{(7)}, we find: \emph{If \(z=\alpha\) is a root of multiplicity \(\nu\) of \(f(z)\), then for \(z=\alpha\)} \NFolio{FR1}{86}\emph{the derivatives \(f'(z)\), \(f''(z)\), \(\cdots\), \(f^{(\nu-1)}(z)\) also vanish, whereas \(f^{(\nu)}(\alpha)\neq 0\); conversely, if}
\[f(\alpha)=0,\quad f'(\alpha)=0,\quad \cdots,\quad f^{(\nu-1)}(\alpha)=0,\quad f^{(\nu)}(\alpha)\neq 0\]
\emph{then \(z=\alpha\) is a root of multiplicity \(\nu\) of \(f(z)\).} The converse follows readily from formula \Go{en-eq-270-7}{(7)}. Thus a simple root of the function \(f(z)\) cannot also be a root of the derivative \(f'(z)\). But a multiple root \(\alpha\) of \(f(z)\), say of multiplicity \(\nu\), is a root of multiplicity \((\nu-1)\) of the derivative \(f'(z)\).

In formulas \Go{en-eq-111-7}{(7)} ff., \Go{en-f-FR1-32}{pp. 32} ff., we carried out ``decompositions into partial fractions'' for rational functions whose denominators are products of linear functions, namely in formulas \Go{en-eq-111-7}{(7)} and \Go{en-eq-112-9}{(9)} there for the case in which the linear factors of the denominator are all distinct, and in formula \Go{en-eq-114-12}{(12)} for the case in which some of the linear factors are equal. Since by the fundamental theorem every polynomial \(f(z)\) can be represented as a product of linear functions in the form \Go{en-eq-267-4}{(4)} or \Go{en-eq-269-5}{(5)}, as the case may be, our earlier discussion of decomposition into partial fractions applies to every rational function.

\Head{\SecKey{1.3-s2}\HeadMark{1.3-h272}{§ 2. Continuity of Polynomials and Its Consequences}§ 2. Continuity of Polynomials and Its Consequences.}
For every value of \(z\) different from \(0\) we can put the polynomial \Go{en-eq-265-1}{(1)} of \Go{en-1.3-s1}{§ 1} with \(a_0\neq 0\) in the form
\[\EqKey{en-eq-273-1}f(z)=a_0z^{n}\left(1+\frac{a_1}{a_0z}+\frac{a_2}{a_0z^{2}}+\cdots+\frac{a_n}{a_0z^{n}}\right).\tag{1}\]
Our first aim is to deduce a theorem on the position of the roots of \(f(z)\) in the number plane. We will use the fact that the absolute value of the sum of two complex numbers is no less than the absolute value of the difference of their absolute values, and that the absolute value of the sum of any complex numbers is no greater than the sum of the absolute values of these numbers. We write
\[\left|\frac{a_1}{a_0}\right|+\left|\frac{a_2}{a_0}\right|+\cdots+\left|\frac{a_n}{a_0}\right|=A\FnM{en5}\]\FnT{en5}{There is no danger of confusing the absolute value \(|a|\) of a number \(a\) with a determinant \(|a_{ik}|\) of \(n^{2}\) elements.}and assume \(|z|>1\). Then we have
\[\left|\frac{a_1}{a_0z}+\frac{a_2}{a_0z^{2}}+\cdots+\frac{a_n}{a_0z^{n}}\right|<\frac{A}{|z|}.\]
We choose a positive real number \(R\) satisfying the conditions
\[\EqKey{en-eq-273-2}R>2A,\quad R>1\tag{2}\]
and impose on \(z\) the condition \(|z|\geqq R\). It follows that
\[\left|\frac{a_1}{a_0z}+\frac{a_2}{a_0z^{2}}+\cdots+\frac{a_n}{a_0z^{n}}\right|<\frac{A}{|z|}<\frac{R}{2|z|}\leqq\frac{1}{2}\]
\NFolio{FR1}{87}and hence further that
\[\EqKey{en-eq-273-3}\left|1+\frac{a_1}{a_0z}+\frac{a_2}{a_0z^{2}}+\cdots+\frac{a_n}{a_0z^{n}}\right|>\frac{1}{2}.\tag{3}\]
Thus by \Go{en-eq-273-1}{(1)}, \(f(z)\) cannot vanish on or outside the circumference of the circle drawn with radius \(R\) about the origin of the number plane. The interior of this circle together with the points of its circumference forms a region of the number plane that we denote by \(\mathbf{B}\)\Fn{From now on we will always distinguish regions by bold upright type.}. We then have the theorem: \emph{All the roots the function \(f(z)\) may have are represented by points in the region \(\mathbf{B}\) of the number plane.}

For any point \(z\) of the region \(\mathbf{B}\) we have
\[\EqKey{en-eq-274-4}|f(z)|\leqq|a_0|R^{n}+|a_1|R^{n-1}+\cdots+|a_n|\tag{4}\]
and for the derivatives
\[\EqKey{en-eq-274-5}|f^{(\nu)}(z)|\leqq n(n-1)\cdots(n-\nu+1)|a_0|R^{n-\nu}+\cdots+\nu(\nu-1)\cdots 2\cdot 1|a_{n-\nu}|\tag{5}\]
where \(\nu=1\), \(2\), \(\cdots\), \(n\). Choose a positive number \(M\) greater than the \((n+1)\) sums on the right in \Go{en-eq-274-4}{(4)} and \Go{en-eq-274-5}{(5)}. Then
\[\EqKey{en-eq-274-6}|f(z)|<M,\quad |f'(z)|<M,\quad |f''(z)|<M,\quad \cdots,\quad |f^{(n)}(z)|<M\tag{6}\]
for every point \(z\) of the region \(\mathbf{B}\).

Let \(z_0\) and \(z_1\) be two points of \(\mathbf{B}\) whose distance apart is \(<1\), so that \(|z_1-z_0|<1\). From Taylor's formula \Go{en-eq-98-4}{(4)}, \Go{en-f-FR1-28}{p. 28}, it follows that
\[\EqKey{en-eq-275-7}\left\{\begin{aligned} & f(z_1)-f(z_0)=(z_1-z_0)\left(f'(z_0)+f''(z_0)\frac{z_1-z_0}{2!}\right. \\ & \left.+f'''(z_0)\frac{(z_1-z_0)^{2}}{3!}+\cdots+f^{(n)}(z_0)\frac{(z_1-z_0)^{n-1}}{n!}\right). \end{aligned}\right.\tag{7}\]
But by \Go{en-eq-274-6}{(6)} and \(|z_1-z_0|<1\) we have
\[\left|f'(z_0)+f''(z_0)\frac{z_1-z_0}{2!}+\cdots+f^{(n)}(z_0)\frac{(z_1-z_0)^{n-1}}{n!}\right|<nM\]
so that \Go{en-eq-275-7}{(7)} gives
\[\EqKey{en-eq-275-8}|f(z_1)-f(z_0)|<nM\cdot|z_1-z_0|.\tag{8}\]
Hence: \emph{If \(\delta\) is a positive real number different from \(0\), chosen as small as we please, there is a positive number \(\varepsilon\) different from \(0\) such that for any two points \(z_0\), \(z_1\) of the region \(\mathbf{B}\) for which \(|z_1-z_0|<\varepsilon\), we always have \(|f(z_1)-f(z_0)|<\delta\) as well.} Indeed, by \Go{en-eq-275-8}{(8)} we need only choose \(\varepsilon\) so that \(\varepsilon<1\) and \(\varepsilon<\frac{\delta}{nM}\). The property of \(f(z)\) expressed in this theorem is called \emph{the ``uniform continuity'' of the function \(f(z)\) in the region \(\mathbf{B}\)}\Fn{One can show that the continuity of the functions \(f(z)\) as defined here agrees in essence with the concept of continuity defined on \Go{en-f-FR1-3}{p. 3} in \Sp{Dedekind}'s sense. For the present the definition we have given of the continuity of \(f(z)\) suffices for the discussion in the text.}.

\NFolio{FR1}{88}By \Go{en-eq-273-2}{(2)} we have
\[R^{n}>R>2A\geqq 2\left|\frac{a_n}{a_0}\right|,\quad \frac{1}{2}|a_0|R^{n}>|a_n|.\]
Further, for \(|z|=R\) we have by \Go{en-eq-273-1}{(1)} and \Go{en-eq-273-3}{(3)}
\[\EqKey{en-eq-276-9}|f(z)|>\frac{1}{2}|a_0|R^{n}>|a_n|=|f(0)|\tag{9}\]
\emph{so that everywhere along the boundary of \(\mathbf{B}\) the absolute value of \(f(z)\) is greater than the absolute value of \(f(0)\).}

Suppose we are given an infinite sequence of values \(z_1\), \(z_2\), \(z_3\), \(\cdots\) represented by points of the region \(\mathbf{B}\). If, as we will assume, the sequence \(z_1\), \(z_2\), \(z_3\), \(\cdots\) has a limit \(z=\lim\limits_{\nu=\infty}z_{\nu}\), the point representing this value \(z\) cannot lie outside \(\mathbf{B}\). We can express the existence of the limit \(z\) as follows. Once we have chosen a nonzero but arbitrarily small positive real number \(\varepsilon\), there is always a finite index \(m\) such that \(|z-z_{\nu}|<\varepsilon\) as soon as \(\nu>m\)\Fn{For the definition of limits and the rules for calculating with them, the reader may, if necessary, consult the author's ``Lehrbuch der Differential- und Integralrechnung und ihrer Anwendungen,''\Qm{5} 2nd and 3rd eds. (Leipzig 1921), vol. 1, pp. 4 ff.}\Qt{5}{``Textbook of Differential and Integral Calculus and Its Applications''}. Now form the function values \(f(z_1)\), \(f(z_2)\), \(f(z_3)\), \(\cdots\) and, on the other hand, calculate the value \(f(z)\) for \(z=\lim z_{\nu}\). If we require that \(|f(z)-f(z_{\nu})|<\delta\), where \(\delta\) is a nonzero but arbitrarily small positive real number, then by the uniform continuity of our function in \(\mathbf{B}\) there is a positive number \(\varepsilon\) such that our requirement is met as soon as \(|z-z_{\nu}|<\varepsilon\). But this inequality \(|z-z_{\nu}|<\varepsilon\) holds as soon as \(\nu\) exceeds a certain finite number \(m\). Thus we have the theorem: \emph{If the values \(z_1\), \(z_2\), \(z_3\), \(\cdots\) belonging to the region \(\mathbf{B}\) have a limit \(z=\lim z_{\nu}\), the function values \(f(z_1)\), \(f(z_2)\), \(f(z_3)\), \(\cdots\) also have a limit, equal to the function value \(f(z)\) for \(z=\lim z_{\nu}\).}

Let us also mention the following theorem: \emph{If \(z_1\), \(z_2\), \(z_3\), \(\cdots\) are infinitely many distinct values in the region \(\mathbf{B}\) and the corresponding function values \(f(z_1)\), \(f(z_2)\), \(f(z_3)\), \(\cdots\) have a limit \(\lim\limits_{\nu=\infty}f(z_{\nu})=w\), there is a point \(z\) in \(\mathbf{B}\) at which \(f(z)=w\).} As to the position of the points \(z_1\), \(z_2\), \(z_3\), \(\cdots\), consider the following. Put \(z=x+iy\) and draw in the \(z\)-plane the real axis \(y=0\) and the whole set of equally spaced lines \(y=\pm 1\), \(y=\pm 2\), \(y=\pm 3\), \(\cdots\) as far as they lie in the region \(\mathbf{B}\), and likewise the imaginary axis \(x=0\) and the lines \(x=\pm 1\), \(x=\pm 2\), \(x=\pm 3\), \(\cdots\). We see \(\mathbf{B}\) divided by this construction into a network of squares, though of course the squares along the boundary are cut up. To each square we assign its lower left vertex and the interior points of the two sides issuing from it, but no other boundary points. Then each point of \(\mathbf{B}\) belongs to one and only one square. Since a finite \NFolio{FR1}{89}number of squares suffices to cover \(\mathbf{B}\), there must be at least one square to which infinitely many of the points \(z_1\), \(z_2\), \(z_3\), \(\cdots\) belong. Let the vertex assigned to this square have the coordinates \(x=\xi_1\), \(y=\eta_1\). We divide this square into a hundred smaller squares by drawing the two sets of nine lines
\[y=\eta_1+\frac{1}{10},\quad y=\eta_1+\frac{2}{10},\quad \cdots,\quad y=\eta_1+\frac{9}{10},\quad x=\xi_1+\frac{1}{10},\quad \cdots,\quad x=\xi_1+\frac{9}{10}\]
and adopt the same convention as above for assigning the boundary points. At least one of these squares contains infinitely many of the points \(z_1\), \(z_2\), \(\cdots\). Let the lower left vertex of this square have the coordinates \(\xi_2\), \(\eta_2\). We again divide this square into a hundred smaller squares and find among them one with vertex \(\xi_3\), \(\eta_3\) that contains infinitely many of the points \(z_1\), \(z_2\), \(\cdots\), and so on. We arrive at a definite infinite sequence of pairs of numbers \((\xi_1, \eta_1)\), \((\xi_2, \eta_2)\), \((\xi_3, \eta_3)\), \(\cdots\), where for every index \(\nu\) and every natural number \(k\) we have
\[|\xi_{\nu}-\xi_{\nu+k}|<\left(\frac{1}{10}\right)^{\nu-1},\quad |\eta_{\nu}-\eta_{\nu+k}|<\left(\frac{1}{10}\right)^{\nu-1}.\]
Hence there are two limits \(\lim\xi_{\nu}=x\) and \(\lim\eta_{\nu}=y\), and thus a point \(z=x+iy\) with the following property. Once we have chosen a nonzero but arbitrarily small positive real number \(\varepsilon\), there are still infinitely many of the points \(z_1\), \(z_2\), \(\cdots\) inside the circle of radius \(\varepsilon\) about the point \(z\), and hence still infinitely many even after we remove a finite number of initial values from the sequence \(z_1\), \(z_2\), \(\cdots\). We need only choose \(\nu\) so large that
\[|z-(\xi_{\nu}+i\eta_{\nu})|<\frac{1}{2}\varepsilon,\quad \left(\frac{1}{10}\right)^{\nu-1}<\frac{\varepsilon}{2\sqrt{2}};\]
then the square with vertex \((\xi_{\nu}+i\eta_{\nu})\) is sure to lie entirely inside that circle. We now form a new sequence by striking out certain values from the sequence \(z_1\), \(z_2\), \(\cdots\) as follows. We choose \(\varepsilon_1=\frac{1}{2}\). Let \(z_{i_1}\) be the first of the values \(z_1\), \(z_2\), \(\cdots\) whose representative point lies in the circle of this radius about \(z\), and from now on call it \(z_1'\). Next put \(\varepsilon_2=\left(\frac{1}{2}\right)^{2}\), let \(z_{i_2}\) be the first value in the sequence \(z_{i_1+1}\), \(z_{i_1+2}\), \(\cdots\) whose representative point lies in the circle of radius \(\varepsilon_2\) about \(z\), and call it \(z_2'\). Thirdly, put \(\varepsilon_3=\left(\frac{1}{2}\right)^{3}\) and continue in the same way. The new sequence \(z_1'\), \(z_2'\), \(z_3'\), \(\cdots\) has the limit \(z\). By the preceding theorem the function values \(f(z_1')\), \(f(z_2')\), \(f(z_3')\), \(\cdots\) have a limit equal to the function value \(f(z)\). But since the sequence \(f(z_1')\), \(f(z_2')\), \(\cdots\) comes from \(f(z_1)\), \(f(z_2)\), \(\cdots\) by striking out certain values, the two sequences have the same limit, which proves the theorem.

\NFolio{FR1}{90}\Head{\SecKey{1.3-s3}\HeadMark{1.3-h279}{§ 3. Proof of the Fundamental Theorem of Algebra}§ 3. Proof of the Fundamental Theorem of Algebra\Fn{As early as the century before last, eminent mathematicians tried to prove the fundamental theorem of algebra. In 1797 \Sp{Gauss} criticized their arguments and found the first more rigorous proof, which he discussed in his dissertation ``Demonstratio nova theorematis omnem functionem algebraicam rationalem integram unius variabilis in factores reales primi vel secundi gradus resolvi posse''\Qm{6} (Helmstedt 1799). \Sp{Kronecker}'s theory of characteristics, which we will discuss below, is related to Gauss's line of thought. \Sp{Gauss} later found three other proofs of the fundamental theorem. A considerable number of further proofs were given in the last century. The proof given in the text rests on the continuity properties of polynomials.}\Qt{6}{``New proof of the theorem that every rational integral algebraic function of one variable can be resolved into real factors of the first or second degree''}.}
The absolute values \(|f(z)|\) of the function \(f(z)\) satisfy the inequality \(0\leqq|f(z)|<M\) in the region \(\mathbf{B}\). We have the theorem: \emph{The totality of values \(|f(z)|\) occurring in \(\mathbf{B}\) has a nonnegative greatest lower bound \(g\).} For let us make a cut dividing all the real numbers into two systems \(\mathfrak{A}\) and \(\mathfrak{B}\) as follows. Assign to the system \(\mathfrak{A}\) any real number that is neither equal to nor greater than any of the numbers \(|f(z)|\) in the region \(\mathbf{B}\). A real number that equals or exceeds one of the numbers \(|f(z)|\) is to belong to the system \(\mathfrak{B}\). Since one or the other holds for every real number, we have distributed all the real numbers between the two systems. At the same time every number \(\alpha\) of \(\mathfrak{A}\) is less than every number \(\beta\) of \(\mathfrak{B}\). The number \(M\) belongs to the system \(\mathfrak{B}\), but any negative number belongs to the system \(\mathfrak{A}\). By \Go{en-f-FR1-2}{pp. 2} ff. the cut defines a number \(g\) of the following kind. If \(\delta\) is a nonzero but arbitrarily small positive real number, there is no number \(\beta\) in the interval \(g-\delta<\beta<g\), and hence no \(|f(z)|\) that is \(<g\); on the other hand we can exhibit a \(\beta\) in the interval \(g<\beta<g+\delta\) and hence a \(|f(z)|\) in the interval \(g\leqq|f(z)|\leqq\beta<g+\delta\). Thus \(g\) is the greatest lower bound of the values \(|f(z)|\) in \(\mathbf{B}\). But if \(g<0\), the negative number \(\frac{1}{2}g\) would be a number \(\beta\), which it is not.

Next comes the following theorem: \emph{There is at least one point \(z\) in the region \(\mathbf{B}\) at which the value \(|f(z)|\) equals the greatest lower bound \(g\) just defined.} To prove this, put \(\delta_1=\frac{1}{2}\). We can then find a value \(|f(z_1)|\) occurring in \(\mathbf{B}\) that lies in the interval \(g\leqq|f(z_1)|<g+\delta_1\). If equality holds, the theorem is proved. If it does not, put
\[\frac{1}{2}[|f(z_1)|-g]=\delta_2.\]
Then \(\delta_2\) is a number in the interval \(0<\delta_2<\frac{1}{2}\delta_1=\left(\frac{1}{2}\right)^{2}\). There is now a value \(|f(z_2)|\) in \(\mathbf{B}\) in the interval \(g\leqq|f(z_2)|<g+\delta_2\). If equality holds, the proof of the theorem is complete. If, on the other hand, \(g<|f(z_2)|\), put
\[\frac{1}{2}[|f(z_2)|-g]=\delta_3.\]
\NFolio{FR1}{91}Then \(0<\delta_3<\frac{1}{2}\delta_2<\left(\frac{1}{2}\right)^{3}\), and we can continue the argument in the same way as before. Either equality holds in
\[g\leqq|f(z_{\nu})|<g+\delta_{\nu}\]
and the proof is complete, or we get an infinite sequence \(|f(z_1)|\), \(|f(z_2)|\), \(|f(z_3)|\), \(\cdots\) of values in the region \(\mathbf{B}\) decreasing monotonically to the limit \(g\). For by the meaning of \(\delta_{\nu}\) we have
\[|f(z_{\nu})|<g+\frac{1}{2}[|f(z_{\nu-1})|-g]=\frac{1}{2}[g+|f(z_{\nu-1})|]<|f(z_{\nu-1})|\]
and moreover \(\lim\delta_{\nu}=0\). Thus the values \(z_1\), \(z_2\), \(z_3\), \(\cdots\) belonging to the region \(\mathbf{B}\) are all distinct. By the argument of \Go{en-1.3-s2}{§ 2} we can strike out certain terms of the sequence \(z_1\), \(z_2\), \(z_3\), \(\cdots\) to form a new sequence \(z_1'\), \(z_2'\), \(z_3'\), \(\cdots\) with a limit \(z=\lim z_{\nu}'\) belonging to the region \(\mathbf{B}\). We then also have \(\lim|f(z_{\nu}')|=g\). By the next to last theorem of \Go{en-1.3-s2}{§ 2} (\Go{en-f-FR1-88}{p. 88}) the function values \(f(z_1')\), \(f(z_2')\), \(f(z_3')\), \(\cdots\) too have a limit, equal to the function value \(f(z)\) for \(z=\lim z_{\nu}'\). Thus the absolute values \(|f(z_{\nu}')|\) approach the limit \(|f(z)|\); and since on the other hand this limit equals \(g\), we have \(|f(z)|=g\), which proves the theorem.

Thus the greatest lower bound \(g\) is the smallest value that the absolute value \(|f(z)|\) takes in the region \(\mathbf{B}\). The absolute value \(|f(z)|\) therefore has a minimum \(g\) in the region \(\mathbf{B}\), attained at least at one point \(z\) of \(\mathbf{B}\) and perhaps at several. Since by \Go{en-eq-276-9}{(9)} of \Go{en-1.3-s2}{§ 2} (\Go{en-f-FR1-88}{p. 88}) the values \(|f(z)|\) on the boundary of \(\mathbf{B}\) are all greater than \(|f(0)|\), we have the theorem: \emph{A point \(z\) at which the absolute value \(|f(z)|\) reaches its minimum necessarily lies in the interior of \(\mathbf{B}\).}

Now let \(z_0\) be any finite value for which \(f(z_0)\neq 0\). We allow for the possibility that some of the derivatives \(f'(z)\), \(f''(z)\), \(\cdots\) vanish at \(z_0\). Let \(f^{(\nu)}(z)\) be the first of the derivatives that does not vanish at \(z_0\); there always is one, at the latest the last derivative, since \(f^{(n)}(z_0)=n!\,a_0\neq 0\). Taylor's formula \Go{en-eq-98-4}{(4)}, \Go{en-f-FR1-28}{p. 28}, gives
\[\EqKey{en-eq-283-1}\left\{\begin{aligned} & f(z)=f(z_0)+f^{(\nu)}(z_0)\frac{(z-z_0)^{\nu}}{\nu!}\left(1+\frac{f^{(\nu+1)}(z_0)}{f^{(\nu)}(z_0)}\frac{z-z_0}{\nu+1}+\frac{f^{(\nu+2)}(z_0)}{f^{(\nu)}(z_0)}\right. \\ & \left.\cdot\frac{(z-z_0)^{2}}{(\nu+1)(\nu+2)}+\cdots+\frac{f^{(n)}(z_0)}{f^{(\nu)}(z_0)}\frac{(z-z_0)^{n-\nu}}{(\nu+1)(\nu+2)\cdots n}\right). \end{aligned}\right.\tag{1}\]
Now let \(M'\) be a real number chosen so that
\[\left|\frac{\nu!f^{(\nu+k)}(z_0)}{(\nu+k)!f^{(\nu)}(z_0)}\right|<M',\quad k=1, 2, 3, \cdots, (n-\nu),\]
and impose on \(z\) the conditions
\[\EqKey{en-eq-283-2}|z-z_0|<1,\quad |z-z_0|<\frac{1}{2(n-\nu)M'}.\tag{2}\]
\NFolio{FR1}{92}Then the absolute value of the expression
\[F=\frac{f^{(\nu+1)}(z_0)}{f^{(\nu)}(z_0)}\frac{z-z_0}{\nu+1}+\cdots+\frac{f^{(n)}(z_0)}{f^{(\nu)}(z_0)}\frac{(z-z_0)^{n-\nu}}{(\nu+1)(\nu+2)\cdots n}\]
on the right in \Go{en-eq-283-1}{(1)} is less than \(\frac{1}{2}\). Thus for the absolute value \(r_0\) and the amplitude \(\vartheta_0\) of the expression \((1+F)\) in parentheses on the right in \Go{en-eq-283-1}{(1)} we have
\[\EqKey{en-eq-283-3}\frac{1}{2}<r_0<\frac{3}{2},\quad -\frac{\pi}{6}<\vartheta_0<+\frac{\pi}{6}.\tag{3}\]

We can now put equation \Go{en-eq-283-1}{(1)} in the form
\[\EqKey{en-eq-284-4}f(z)=f(z_0)+r_0e^{i\vartheta_0}\frac{f^{(\nu)}(z_0)}{\nu!}(z-z_0)^{\nu}\tag{4}\]
and supplement the conditions \Go{en-eq-283-2}{(2)} on \(z\) by the further requirement
\[|z-z_0|<\frac{2}{3}\nu!\frac{|f(z_0)|}{|f^{(\nu)}(z_0)|}.\tag{5}\]
Then the absolute value of the second summand on the right in \Go{en-eq-284-4}{(4)} is certainly less than the absolute value \(|f(z_0)|\) of the first. Further, if \(\vartheta\) and \(\eta\) are the amplitudes of \(f(z_0)\) and \(f^{(\nu)}(z_0)\), we take the amplitude of \((z-z_0)\) to be \(\frac{\vartheta-\eta+\pi}{\nu}\). The amplitude of the second summand on the right in \Go{en-eq-284-4}{(4)} then differs from \((\vartheta+\pi)\) by less than \(\frac{1}{6}\pi\); for it equals \((\pi+\vartheta+\vartheta_0)\), and \(\vartheta_0\) satisfies the second inequality \Go{en-eq-283-3}{(3)}. If we now picture the sum of the two complex numbers on the right in \Go{en-eq-284-4}{(4)} as the sum of their vectors, we see at once that \(|f(z)|<|f(z_0)|\). We thus have the theorem: \emph{If the function \(f(z)\) does not vanish at the arbitrarily chosen point \(z_0\), then in every circle about \(z_0\) with nonzero radius we can find a point \(z\) at which \(|f(z)|<|f(z_0)|\).} Just observe that we prescribed no lower bound for \(|z-z_0|\) different from \(0\) and that, on the other hand, for \(|z-z_0|>0\) the absolute value of the second term on the right in \Go{en-eq-284-4}{(4)} is always \(>0\).

The proof of the fundamental theorem of algebra is now immediately clear. There is at least one point \(z_0\) in the interior of \(\mathbf{B}\) at which \(|f(z)|\) reaches its minimum value \(|f(z_0)|=g\). If \(g>0\), we could find arbitrarily close to \(z_0\), and thus also in \(\mathbf{B}\), a point \(z\) at which \(|f(z)|<|f(z_0)|\) and hence \(<g\), so that \(g\) would not be the minimum of \(|f(z)|\) in \(\mathbf{B}\). Thus \(g=0\), which proves the fundamental theorem. This also establishes all the further conclusions we drew from the fundamental theorem in \Go{en-1.3-s1}{§ 1} (\Go{en-f-FR1-84}{pp. 84} ff.).

\Head{\SecKey{1.3-s4}\HeadMark{1.3-h286}{§ 4. Continuity of the Roots of an Equation}§ 4. Continuity of the Roots of an Equation.}
In what follows we take the equation of degree \(n\) in the form
\[\EqKey{en-eq-287-1}f(z)=z^{n}+a_1z^{n-1}+a_2z^{n-2}+\cdots+a_n=0\tag{1}\]
that is, with leading coefficient \(a_0=1\). If we change the coefficients \(a_1\), \(a_2\), \(\cdots\), \(a_n\), the roots of the equation \NFolio{FR1}{93}cannot remain unchanged. We will show that as the coefficients vary ``continuously,'' the \(n\) roots of the equation \Go{en-eq-287-1}{(1)} likewise vary ``continuously.'' We must first make this statement precise.

To this end we introduce the decomposition of \(f(z)\) into linear factors
\[\EqKey{en-eq-288-2}f(z)=(z-\alpha_1)^{\nu_1}(z-\alpha_2)^{\nu_2}\cdots(z-\alpha_m)^{\nu_m}\tag{2}\]
where \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_m\) are to be distinct and of course
\[\EqKey{en-eq-288-3}\nu_1+\nu_2+\cdots+\nu_m=n.\tag{3}\]
In the \(z\)-plane we mark the \(m\) points \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_m\). Of the \(\frac{1}{2}m(m-1)\) distances between these points let \(e\) be the least and \(E\) the greatest. About the \(m\) points \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_m\) draw circles \(K_1\), \(K_2\), \(\cdots\), \(K_m\) with radii \(\varrho_1\), \(\varrho_2\), \(\cdots\), \(\varrho_m\), which must in any case be \(<\frac{1}{2}e\) and \(<1\) but may otherwise be chosen as small as we please, provided they are different from \(0\) (see \Go{en-fig-FR1_093.1}{Fig. 1}). The circular disks, including their circumferences, form regions of the \(z\)-plane that we call \(\mathbf{K}_1\), \(\mathbf{K}_2\), \(\cdots\), \(\mathbf{K}_m\). Since \(\varrho<\frac{1}{2}e\), these regions do not overlap. Let the coefficients \(a_1\), \(a_2\), \(\cdots\), \(a_n\) be changed by the amounts \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_n\), so that the altered function is
\[g(z)=z^{n}+(a_1+\varepsilon_1)z^{n-1}+(a_2+\varepsilon_2)z^{n-2}+\cdots+(a_n+\varepsilon_n).\tag{4}\]
Let us use the notation
\[\EqKey{en-eq-288-5}g(z)=f(z)+\varphi(z),\quad \varphi(z)=\varepsilon_1z^{n-1}+\varepsilon_2z^{n-2}+\cdots+\varepsilon_n.\tag{5}\]

\Figs{\OneFig{FR1_093.1}{1}}
From the outset we prescribe the upper bound \(1\) for the absolute values \(|\varepsilon_1|\), \(|\varepsilon_2|\), \(\cdots\), \(|\varepsilon_n|\). Then by the argument of \Go{en-1.3-s2}{§ 2} (\Go{en-f-FR1-86}{pp. 86} ff.) we can draw a circle \(K\) about the origin of the \(z\)-plane with a radius \(R\) large enough to ensure that, however else we may choose \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_n\), all the roots of \(g(z)=0\), and thus also all of \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_m\), lie inside it. In any case we choose \(R\) to be \(>1\) and so large that all the regions \(\mathbf{K}_1\), \(\mathbf{K}_2\), \(\cdots\), \(\mathbf{K}_m\) too lie inside \(K\). Call the region bounded by \(K\), including the circumference, \(\mathbf{B}\); if we cut out of \(\mathbf{B}\) the interiors of the circles \(K_1\), \(K_2\), \(\cdots\), \(K_m\), call the remaining region \(\mathbf{B}'\).

We can then state the theorem on the continuity of the roots as follows: \emph{Choose the radii \(\varrho_1\), \(\varrho_2\), \(\cdots\), \(\varrho_m\) as small as we please, provided they are different from \(0\). Once we have chosen the \(\varrho\) we can give a positive real number \(\varepsilon\) different from \(0\) such that if \(|\varepsilon_1|<\varepsilon\), \(|\varepsilon_2|<\varepsilon\), \(\cdots\), \(|\varepsilon_n|<\varepsilon\), the equation \(g(z)=0\) still has \(\nu_1\) roots inside \(\mathbf{K}_1\), \(\nu_2\) inside \(\mathbf{K}_2\), \(\cdots\), \(\nu_m\) inside \(\mathbf{K}_m\).} Thus for sufficiently small \(|\varepsilon_1|\), \(|\varepsilon_2|\), \(\cdots\), \(|\varepsilon_n|\) the \(\nu_i\) roots of \(f(z)\) coinciding at \(\alpha_i\) \NFolio{FR1}{94}have become \(\nu_i\) roots of \(g(z)\) still lying in \(\mathbf{K}_i\).

To prove this, observe first that at every point \(z\) of \(\mathbf{B}'\) we have the inequalities \(|z-\alpha_1|\geqq\varrho_1\), \(|z-\alpha_2|\geqq\varrho_2\), \(\cdots\), \(|z-\alpha_m|\geqq\varrho_m\) and hence by \Go{en-eq-288-2}{(2)} the further inequality
\[\EqKey{en-eq-292-6}|f(z)|\geqq\varrho_1^{\nu_1}\varrho_2^{\nu_2}\cdots\varrho_m^{\nu_m}.\tag{6}\]
On the other hand, since \(R>1\), the second equation \Go{en-eq-288-5}{(5)} gives for every point \(z\) of \(\mathbf{B}\)
\[\EqKey{en-eq-292-7}|\varphi(z)|<\varepsilon nR^{n-1}\tag{7}\]
provided the absolute values \(|\varepsilon_1|\), \(|\varepsilon_2|\), \(\cdots\), \(|\varepsilon_n|\) are all \(<\varepsilon\), where for the moment \(\varepsilon\) is any positive real number. Thus if in particular we choose \(\varepsilon\) in the interval
\[\EqKey{en-eq-292-8}0<\varepsilon<\frac{\varrho_1^{\nu_1}\cdot\varrho_2^{\nu_2}\cdots\varrho_m^{\nu_m}}{nR^{n-1}}\tag{8}\]
we have for every point \(z\) of \(\mathbf{B}\) and hence also of \(\mathbf{B}'\)
\[\EqKey{en-eq-292-9}|\varphi(z)|<\varrho_1^{\nu_1}\cdot\varrho_2^{\nu_2}\cdots\varrho_m^{\nu_m}.\tag{9}\]
Consequently no root of \(g(z)\) can lie in the region \(\mathbf{B}'\), since for such a root we should have \(f(z)=-\varphi(z)\), hence \(|f(z)|=|\varphi(z)|\), which by \Go{en-eq-292-6}{(6)} and \Go{en-eq-292-9}{(9)} is impossible. Since no root of \(g(z)\) lies outside \(\mathbf{B}\) either, all \(n\) roots of the altered equation \(g(z)=0\) lie inside the regions \(\mathbf{K}_1\), \(\mathbf{K}_2\), \(\cdots\), \(\mathbf{K}_m\).

If \(m=1\), this already proves our theorem. For \(m>1\) we have still to show that exactly \(\nu_1\) roots of the equation \(g(z)=0\) lie in \(\mathbf{K}_1\), exactly \(\nu_2\) in \(\mathbf{K}_2\), etc. Let \(\alpha\) be any one of the \(m\) roots \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_m\) and \(\nu\) its multiplicity. We then write
\[\EqKey{en-eq-293-10}f(z)=(z-\alpha)^{\nu}\cdot f_1(z)\tag{10}\]
where \(f_1(z)\) is the product of the remaining factors \((z-\alpha')^{\nu'}\) on the right in \Go{en-eq-288-2}{(2)}. If we now restrict \(z\) to the interior and boundary of the circular region \(\mathbf{K}\) of radius \(\varrho\) about \(\alpha\), then for every root \(\alpha'\) different from \(\alpha\) we have the inequality \(|z-\alpha'|>\frac{1}{2}e\), which gives further for \(f_1(z)\)
\[|f_1(z)|>\left(\frac{1}{2}e\right)^{n-\nu}.\tag{11}\]

Now let \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_l\) be the distinct roots of \(g(z)=0\) belonging to the region \(\mathbf{K}\), and let their multiplicities be \(\mu_1\), \(\mu_2\), \(\cdots\), \(\mu_l\). We then write
\[g(z)=(z-\beta_1)^{\mu_1}(z-\beta_2)^{\mu_2}\cdots(z-\beta_l)^{\mu_l}\cdot g_1(z)\tag{12}\]
where \(g_1(z)\) is a polynomial whose degree is one of the numbers \(0\), \(1\), \(2\), \(\cdots\), \(n\). If the degree is \(0\), then \(g_1(z)\) is identically equal to \(1\); otherwise \NFolio{FR1}{95}all the roots of \(g_1(z)\) lie in the \((m-1)\) circles \(\mathbf{K}'\) other than \(\mathbf{K}\). Now for a point \(z\) of \(\mathbf{K}\), if \(\beta\) is any one of the roots \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_l\), we have \(|z-\beta|<2\varrho\). To estimate the absolute value \(|z-\gamma|\) for a root \(\gamma\) of \(g_1(z)\), if there is one, we make use of the greatest distance \(E\) between two of the points \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_m\). Since the \(\varrho\) are all \(<\frac{1}{2}e\), we certainly have \(|z-\gamma|<1+e+E\) for every point \(z\) of \(\mathbf{K}\). Thus, since \(g_1(z)\) is of degree at most \(n\), we have
\[|g_1(z)|<(1+e+E)^{n}\tag{13}\]
an inequality that also holds when \(g_1(z)\) has degree \(0\).

Now from \Go{en-eq-288-5}{(5)} we have
\[f(z)=g(z)-\varphi(z),\quad |f(z)|\leqq|g(z)|+|\varphi(z)|.\]
Thus if in particular we take \(z\) on the boundary of \(\mathbf{K}\), it follows from \Go{en-eq-293-10}{(10)} ff. that
\[\EqKey{en-eq-295-14}\varrho^{\nu}\left(\frac{1}{2}e\right)^{n-\nu}<(2\varrho)^{\mu_1+\mu_2+\cdots+\mu_l}\cdot(1+e+E)^{n}+|\varphi(z)|.\tag{14}\]
We now take the real number \(\varepsilon\) anywhere in the interval
\[0<\varepsilon<\frac{\varrho^{\nu}}{2nR^{n-1}}\left(\frac{1}{2}e\right)^{n-\nu}.\]
Then by \Go{en-eq-292-7}{(7)} we have in \(\mathbf{B}\)
\[|\varphi(z)|<\varepsilon nR^{n-1}<\frac{1}{2}\varrho^{\nu}\left(\frac{1}{2}e\right)^{n-\nu}\]
and hence by \Go{en-eq-295-14}{(14)}
\[\frac{1}{2}\varrho^{\nu}\left(\frac{1}{2}e\right)^{n-\nu}<2^{\mu_1+\mu_2+\cdots+\mu_l}\varrho^{\mu_1+\mu_2+\cdots+\mu_l}(1+e+E)^{n}\]
or, since \(\mu_1+\mu_2+\cdots+\mu_l\leqq n\),
\[\frac{1}{2}\varrho^{\nu}\left(\frac{1}{2}e\right)^{n-\nu}<2^{n}\cdot\varrho^{\mu_1+\mu_2+\cdots+\mu_l}(1+e+E)^{n}.\]
We can also write this inequality as follows:
\[\varrho^{-\nu+\mu_1+\mu_2+\cdots+\mu_l}>\frac{e^{n-\nu}}{2^{2n-\nu+1}(1+e+E)^{n}}.\]
Now if \(-\nu+\mu_1+\mu_2+\cdots+\mu_l\geqq 1\), we should have, since \(\varrho<1\), \(\varrho\geqq\varrho^{-\nu+\mu_1+\cdots+\mu_l}\) and hence
\[\EqKey{en-eq-295-15}\varrho>\frac{e^{n-\nu}}{2^{2n-\nu+1}(1+e+E)^{n}}.\tag{15}\]
But on the right we have a positive real number fully ``determined'' by \(f(z)\), that is, by the coefficients \(a_1\), \(a_2\), \(\cdots\), \(a_n\), whereas we can choose \(\varrho\) ``as small as we please.'' Thus if from the outset we choose \(\varrho\) smaller than the number on the right in \Go{en-eq-295-15}{(15)}, the assumption \(-\nu+\mu_1+\mu_2+\cdots+\mu_l\geqq 1\) leads to a contradiction. This establishes the \NFolio{FR1}{96}inequality
\[\mu_1+\mu_2+\cdots+\mu_l\leqq\nu.\tag{16}\]
Hence at most \(\nu_1\) roots of \(g(z)\) can have remained in the region \(\mathbf{K}_1\), at most \(\nu_2\) in \(\mathbf{K}_2\), etc. But if we impose on \(\varepsilon\), where necessary, the additional condition \Go{en-eq-292-8}{(8)}, there are no roots of the equation \(g(z)=0\) either in \(\mathbf{B}'\) or outside the circle \(K\), so all \(n\) roots must lie in the \(m\) regions \(\mathbf{K}_1\), \(\mathbf{K}_2\), \(\cdots\), \(\mathbf{K}_m\). Hence by \Go{en-eq-288-3}{(3)} there can be no fewer than \(\nu_1\) roots in \(\mathbf{K}_1\), no fewer than \(\nu_2\) in \(\mathbf{K}_2\), etc. This proves our theorem on the continuity of the roots.

\Head{\SecKey{1.3-s5}\HeadMark{1.3-h296}{§ 5. More on the Variation of the Roots}§ 5. More on the Variation of the Roots.}
Before we say a little more about the way the roots change as the coefficients of the equation vary, we must state a lemma that we will often use later and on occasion extend. Let \(f_1(x,\penalty300  y,\penalty300  z,\penalty300  \cdots)\), \(f_2(x,\penalty300  y,\penalty300  z,\penalty300  \cdots)\), \(\cdots\), \(f_m(x,\penalty300  y,\penalty300  z,\penalty300  \cdots)\) be any \(m\) polynomials in \(k\) variables \(x\), \(y\), \(z\), \(\cdots\), none of them identically zero. We then have the theorem: \emph{We can assign to the variables \(x\), \(y\), \(z\), \(\ldots\) such values that none of the functions \(f_1(x,\penalty300  y,\penalty300  z,\penalty300  \cdots)\), \(\cdots\) vanishes for these values; we can impose the further requirement that \(x\), \(y\), \(z\), \(\cdots\) be rational integers, or again that the absolute values \(|x|\), \(|y|\), \(|z|\), \(\cdots\) all be less than a positive real number \(\delta\) chosen as small as we please; in the latter case we can even choose \(x\), \(y\), \(z\), \(\cdots\) to be rational fractions.}

We prove this theorem by mathematical induction. To begin with, the theorem is clear in the case \(k=1\). For the \(m\) functions \(f_1(x)\), \(f_2(x)\), \(\cdots\), \(f_m(x)\), none of which vanishes identically, there are in all only finitely many values \(x\) for which at least one of the functions vanishes. If we exclude these values, we can still choose \(x\) in infinitely many ways, even as a rational integer or as a rational number in the interval \(0<x<\delta\) or as a number whose absolute value \(|x|\) lies in this interval. We now assume that the theorem holds for any number \(m\) of functions of \((k-1)\) variables, and wish to show that it holds for \(k\) variables as well. Call the \(k\)th variable \(t\). We arrange our \(m\) functions in descending powers of \(t\):
\[\EqKey{en-eq-298-1}f_i(x, y, z, \cdots)=A_0^{(i)}t^{n_i}+A_1^{(i)}t^{n_i-1}+\cdots+A_{n_i}^{(i)},\quad i=1, 2, \cdots, m.\tag{1}\]
The coefficients \(A\) are then polynomials in the \((k-1)\) variables \(x\), \(y\), \(\cdots\), and in none of the functions \Go{en-eq-298-1}{(1)} do all the coefficients \(A\) vanish identically, since otherwise the function \(f_i\) in question would itself vanish identically. By hypothesis we can now assign to the \((k-1)\) variables \(x\), \(y\), \(\cdots\) such numbers that all the \(A\) that do not vanish identically take values different from \(0\). We can at the same time meet the additional requirements on the choice of \(x\), \(y\), \(\cdots\). We then have in \Go{en-eq-298-1}{(1)} \(m\) functions of ``one'' variable \(t\), none of which vanishes identically. This brings us back to the case \(k=1\), already settled, and we can choose \(t\) as the theorem prescribes.

\NFolio{FR1}{97}For the present we will use the theorem only in the simplest case \(m=1\). Suppose that our equation \(f(z)=0\) of degree \(n\) has \(\alpha\) as a multiple root. Then \(\alpha\) is also a root of the equation \(f'(z)=0\) of degree \((n-1)\) (cf. \Go{en-f-FR1-85}{p. 85}). Thus the function \(f(z)\) and its derivative \(f'(z)\) have the common factor \((z-\alpha)\). We assume that \(f(z)\) is given in the form \Go{en-eq-287-1}{(1)} of \Go{en-1.3-s4}{§ 4} (\Go{en-f-FR1-92}{p. 92}), so that for \(f'(z)\) we have the representation
\[f'(z)=nz^{n-1}+(n-1)a_1z^{n-2}+(n-2)a_2z^{n-3}+\cdots+a_{n-1}.\]
If we calculate the greatest common divisor of \(f(z)\) and \(f'(z)\) as on \Go{en-f-FR1-13}{pp. 13} ff., then since \(f(z)\) and \(f'(z)\) are not coprime, the last remainder independent of \(z\) in the successive divisions must vanish. Conversely, if this remainder vanishes, \(f'(z)\) has at least one linear factor in common with \(f(z)\), so that by \Go{en-f-FR1-86}{p. 86} the equation \(f(z)=0\) has at least one multiple root. This remainder first appears as a rational function of \(a_1\), \(a_2\), \(\cdots\), \(a_n\) with numerical coefficients that are rational numbers depending only on the degree \(n\). We can write this rational function as the quotient of two polynomials in \(a_1\), \(a_2\), \(\cdots\), \(a_n\) without a common divisor (cf. \Go{en-f-FR1-44}{pp. 44} ff.) and, if need be, multiply numerator and denominator by a rational integer to make the numerical coefficients in both integers. The numerator, which we will denote by \(D(a_1,\penalty300  a_2,\penalty300  \cdots,\penalty300  a_n)\) and which gives the \emph{discriminant} of the equation \(f(z)=0\) or of the function \(f(z)\), soon to be examined in detail, is a polynomial in \(a_1\), \(a_2\), \(\cdots\), \(a_n\) with rational integers as coefficients. But the vanishing of the discriminant \(D\) is sufficient and necessary for \(f(z)=0\) to have a multiple root. Moreover, since there certainly are equations of degree \(n\) with distinct roots, \(D\) cannot vanish identically.

If we add to the coefficients \(a_1\), \(a_2\), \(\cdots\), \(a_n\) the amounts \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_n\), for the moment quite arbitrary, while we think of \(a_1\), \(a_2\), \(\cdots\), \(a_n\) as fixed, then for the reason just given \(D(a_1+\varepsilon_1,\penalty300  a_2+\varepsilon_2,\penalty300  \cdots,\penalty300  a_n+\varepsilon_n)\) becomes a function of \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_n\) that does not vanish identically. By the lemma we can therefore choose a system of numbers \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_n\) such that \(D(a_1+\varepsilon_1, \cdots, a_n+\varepsilon_n)\neq 0\) even under the restriction \(0<|\varepsilon_1|<\delta\), \(\cdots\), \(0<|\varepsilon_n|<\delta\). We now return to the assumption that \(\alpha\) is a multiple root, say of multiplicity \(\nu\), of the equation \(f(z)=0\). We can then supplement the discussion of the preceding section, retaining all its hypotheses and notation, by the following theorem: \emph{In particular we can choose the changes \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_n\) in the coefficients so that each root \(\alpha\) of multiplicity \(\nu\) of the original equation splits into \(\nu\) simple roots of the altered equation lying in the corresponding region \(\mathbf{K}\).}

Among the \(n\) roots of the equation
\[\EqKey{en-eq-301-2}a_0'z'^{n}+a_1'z'^{n-1}+\cdots+a_{n-\nu}'z'^{\nu}=0\tag{2}\]
\NFolio{FR1}{98}with \(a_0'\neq 0\), \(a_{n-\nu}'\neq 0\) and \(\nu>0\), we have \(z'=0\) as a root of multiplicity \(\nu\). We form the equation
\[\EqKey{en-eq-301-3}a_0'z'^{n}+a_1'z'^{n-1}+\cdots+a_{n-\nu}'z'^{\nu}+a_{n-\nu+1}'z'^{\nu-1}+\cdots+a_n'=0\tag{3}\]
which agrees with equation \Go{en-eq-301-2}{(2)} in the first \((n-\nu+1)\) coefficients but has altered coefficients \(a_{n-\nu+1}'\), \(\cdots\), \(a_n'\) in the last \(\nu\) terms. Of these at least the last, \(a_n'\), is to differ from \(0\). By the continuity theorem of \Go{en-1.3-s4}{§ 4} (\Go{en-f-FR1-93}{p. 93}) this last equation has \(\nu\) solutions \(z'\) whose absolute values \(|z'|\), though different from \(0\) because \(a_n'\neq 0\), are \(<\varrho\), where \(\varrho\) is a positive real number different from \(0\) but chosen as small as we please, provided the absolute values \(|a_{n-\nu+1}'|\), \(\cdots\), \(|a_n'|\) are all \(<\varepsilon\), where \(\varepsilon\) is a positive real number depending on \(\varrho\). If we again replace \(a_{n-\nu+1}'\), \(a_{n-\nu+2}'\), \(\cdots\), \(a_n'\) by \(0\), then in the sense of \Go{en-1.3-s4}{§ 4}, \Go{en-f-FR1-93}{pp. 93} ff., the \(\nu\) solutions in question of equation \Go{en-eq-301-3}{(3)} pass into the \(\nu\) equal roots \(0\) of equation \Go{en-eq-301-2}{(2)}, which of course we then recover.

We now wish to form an equation whose roots are the reciprocals of the roots of equation \Go{en-eq-301-3}{(3)}. For this purpose we substitute
\[z'=\frac{1}{z},\quad a_0'=a_n,\quad a_1'=a_{n-1},\quad \cdots,\quad a_n'=a_0\]
in \Go{en-eq-301-3}{(3)} and multiply the result by \(z^{n}\); the desired equation is then
\[\EqKey{en-eq-302-4}a_0z^{n}+a_1z^{n-1}+\cdots+a_{\nu-1}z^{n-\nu+1}+a_{\nu}z^{n-\nu}+\cdots+a_n=0.\tag{4}\]
This equation thus has \(\nu\) roots \(z\) whose absolute values \(|z|\) exceed the arbitrarily large positive real number \(\omega=\varrho^{-1}\), provided \(a_0\neq 0\) and \(|a_0|\), \(|a_1|\), \(\cdots\), \(|a_{\nu-1}|\) are less than \(\varepsilon\), where \(\varepsilon\) is a positive real number depending on \(\omega\). If we now replace \(a_0\), \(a_1\), \(\cdots\), \(a_{\nu-1}\) by \(0\), it accords with the way we understand the continuity theorem of \Go{en-1.3-s4}{§ 4}, \Go{en-f-FR1-93}{pp. 93} ff., to say \emph{that those \(\nu\) roots \(z\) of \Go{en-eq-302-4}{(4)}, since their reciprocals have become \(0\), have themselves become infinitely large and thus in the reduced equation}
\[a_{\nu}z^{n-\nu}+a_{\nu+1}z^{n-\nu-1}+\cdots+a_n=0\]
\emph{no longer come into consideration as roots.} The fact that in deriving this theorem we assumed \(a_n=a_0'\) to be different from \(0\) in no way restricts its validity. If, for instance, we should have in \Go{en-eq-302-4}{(4)}
\[a_n=0,\quad a_{n-1}=0,\quad \cdots,\quad a_{n-\mu+1}=0,\quad a_{n-\mu}\neq 0,\]
cancel the factor \(z^{\mu}\) from the equation and apply the argument to the resulting equation of degree \((n-\mu)\). The theorem holds without change in the form stated if in the end we restore the factor \(z^{\mu}\) to the equation.

\selectlanguage{english}\frenchspacing
\UnitStart{1.4}{PART ONE, CHAPTER 4}{1.4. Symmetric Functions and Elimination}
\Source{Braunschweig: Vieweg, 1924, pp.~99--123}
\PaperTitle{\NFolio{FR1}{99}Chapter Four.\NL Symmetric Functions and Elimination.}
\Head{\SecKey{1.4-s1}\HeadMark{1.4-h303}{§ 1. Definition and Classification of Symmetric Functions}§ 1. Definition and Classification of Symmetric Functions.}
A function of \(n\) indeterminate or variable quantities \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) is called a ``\emph{symmetric function}'' of the \(\alpha\) if under every permutation of \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) it remains equal to itself, that is, identical with itself\Fn{On the concept of ``equality'' of polynomials cf. \Go{en-f-FR1-5}{p. 5}.}. Since by \Go{en-f-FR1-49}{p. 49} every permutation of \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) can be produced by a number of successive ``transpositions,'' a function of \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) is symmetric if it remains equal to itself whenever we interchange any two of the quantities \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\).

We consider first symmetric polynomials
\[\EqKey{en-eq-305-1}f(\alpha_1, \alpha_2, \cdots, \alpha_n)=\sum_{\nu_1,\nu_2,\cdots}A_{\nu_1,\nu_2,\cdots\nu_n}\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n}.\tag{1}\]
Under the \(n!\) permutations the product \(\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n}\) occurring in any one term of this sum goes over into as many products \(\alpha_{i_1}^{\nu_1}\alpha_{i_2}^{\nu_2}\cdots\alpha_{i_n}^{\nu_n}\). We can again rearrange each of these products in order of increasing subscripts of the \(\alpha\) to give
\[\EqKey{en-eq-305-2}\alpha_1^{\nu_{k_1}}\alpha_2^{\nu_{k_2}}\cdots\alpha_n^{\nu_{k_n}}.\tag{2}\]
We get all \(n!\) products \Go{en-eq-305-2}{(2)} by applying all \(n!\) permutations to the exponents \(\nu_1\), \(\nu_2\), \(\cdots\), \(\nu_n\) in \(\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n}\).

If the exponents \(\nu_1\), \(\nu_2\), \(\cdots\), \(\nu_n\) are all distinct, no two of the \(n!\) systems of numbers \(\nu_{k_1}\), \(\nu_{k_2}\), \(\cdots\), \(\nu_{k_n}\) are identical when we take the order into account, and hence no two of the \(n!\) products \Go{en-eq-305-2}{(2)} are equal. On the other hand, the number of distinct products \Go{en-eq-305-2}{(2)} is reduced if \(\nu_1\), \(\nu_2\), \(\cdots\), \(\nu_n\) are not all distinct. If we should have \(\nu_1=\nu_2=\cdots=\nu_n\), all \(n!\) products \Go{en-eq-305-2}{(2)} even become equal.

Suppose now that for a given system of exponents \(\nu_1\), \(\nu_2\), \(\cdots\), \(\nu_n\) there are \(m\) distinct products \Go{en-eq-305-2}{(2)} in all, and imagine them written down, each just once. If we now apply any permutation of \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\), each of the \(m\) products, after the necessary rearrangement of its factors, again becomes one of them. No two distinct products can become the same one, for otherwise the inverse permutation would take one product into two distinct products. Thus every permutation of \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) permutes the \(m\) products themselves, and their sum, which we denote by \(S(\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n})\), is a symmetric function. For short we will call this symmetric function an ``\emph{\(S\)-function}.''

\NFolio{FR1}{100}Returning to the symmetric function \Go{en-eq-305-1}{(1)}, we see that with a term \(A_{\nu_1,\nu_2,\cdots,\nu_n}\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n}\) it always contains, with the same coefficient \(A\), all \(m\) terms that arise from it under the \(n!\) permutations according to the preceding argument. We can combine these terms in the form \(A_{\nu_1,\nu_2,\cdots,\nu_n}S(\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n})\) and arrive at the following theorem: \emph{Every symmetric polynomial \Go{en-eq-305-1}{(1)} is a sum of \(S\)-functions, each multiplied by a constant factor \(A\):}
\[\EqKey{en-eq-308-3}f(\alpha_1, \alpha_2, \cdots, \alpha_n)=\sum_{\nu_1,\nu_2,\cdots}A_{\nu_1,\nu_2,\cdots,\nu_n}S(\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n})\tag{3}\]
\emph{and conversely every such sum is a symmetric function.}

In the following argument we keep to the order once chosen for the variables \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\). In the expression for each \(S\)-function there is one and only one term whose exponents satisfy the condition \(\nu_1\geqq\nu_2\geqq\nu_3\geqq\cdots\geqq\nu_n\). Let us choose this term as the ``initial term'' in the expression for the \(S\)-function. We will ordinarily put it inside the parentheses in the symbol \(S(\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n})\) for the function\Fn{Two functions \(S(\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n})\) and \(S(\alpha_1^{\nu_{k_1}}\alpha_2^{\nu_{k_2}}\cdots\alpha_n^{\nu_{k_n}})\), where \(\nu_{k_1}\), \(\nu_{k_2}\), \(\cdots\), \(\nu_{k_n}\) come from \(\nu_1\), \(\nu_2\), \(\cdots\), \(\nu_n\) by permutation, are of course equal.}. Its initial term uniquely determines the \(S\)-function. Let us agree on a suitable order for all the \(S\)-functions as follows. If \(S(\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n})\) and \(S(\alpha_1^{\mu_1}\alpha_2^{\mu_2}\cdots\alpha_n^{\mu_n})\) are two different \(S\)-functions, the differences \(\mu_1-\nu_1\), \(\mu_2-\nu_2\), \(\cdots\), \(\mu_n-\nu_n\) are not all equal to \(0\). We say that the second \(S\)-function is of ``\emph{higher order}'' or ``\emph{lower order}'' than the first according as the first nonvanishing difference \((\mu_k-\nu_k)\) is positive or negative. As a symbol for the order of the \(S\)-function we can simply use the array of exponents \((\nu_1,\penalty300  \nu_2,\penalty300  \cdots,\penalty300  \nu_n)\).

The order \((0,\penalty300  0,\penalty300  \cdots,\penalty300  0)\) gives the \(S\)-function identically equal to \(1\), which, if we like, we may include in the count as the \(S\)-function of order zero. But of fundamental importance then are the \(S\)-functions of the first \(n\) orders that follow, \((1,\penalty300  0,\penalty300  0,\penalty300  \cdots,\penalty300  0)\), \((1,\penalty300  1,\penalty300  0,\penalty300  \cdots,\penalty300  0)\), \(\cdots\), \((1,\penalty300  1,\penalty300  \cdots,\penalty300  1,\penalty300  0)\), \((1,\penalty300  1,\penalty300  \cdots,\penalty300  1)\), for which we reserve the special notation \(s_1\), \(s_2\), \(\cdots\), \(s_n\) and which are given explicitly by
\[\EqKey{en-eq-310-4}\left\{\begin{aligned} & s_1=S(\alpha_1)=\alpha_1+\alpha_2+\cdots+\alpha_n, \\ & s_2=S(\alpha_1\alpha_2)=\alpha_1\alpha_2+\alpha_1\alpha_3+\cdots+\alpha_1\alpha_n+\alpha_2\alpha_3+\alpha_2\alpha_4+\cdots+\alpha_{n-1}\alpha_n, \\ & \hdotsfor{1} \\ & s_n=S(\alpha_1\alpha_2\cdots\alpha_n)=\alpha_1\alpha_2\cdots\alpha_n. \end{aligned}\right.\tag{4}\]
These \(n\) functions are called the ``\emph{elementary symmetric functions}.'' Thus the \(k\)th elementary symmetric function \(s_k\) is the sum of the \(\binom{n}{k}\) products of the \(\alpha\) taken \(k\) distinct factors at a time\Fn{Cf. the note on \Go{en-f-FR1-59}{p. 59}.}. The \((n+1)\)th and the \NFolio{FR1}{101}succeeding orders are given by \((2,\penalty300  0,\penalty300  0,\penalty300  \cdots,\penalty300  0)\), \((2,\penalty300  1,\penalty300  0,\penalty300  \cdots,\penalty300  0)\), \(\cdots\).

We can classify all symmetric polynomials by order as follows: \emph{We assign an arbitrary symmetric polynomial \(f(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_n)\) to the order \(l\) if in its expression \Go{en-eq-308-3}{(3)} the \(S\)-function of order \(l\) occurs with a coefficient different from \(0\) but no \(S\)-function of higher order occurs.} Thus \(f(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_n)\) is simply a linear function of the \(S\)-function up to the \(l\)th order.

\Head{\SecKey{1.4-s2}\HeadMark{1.4-h312}{§ 2. Power Sums and Elementary Symmetric Functions}§ 2. Power Sums and Elementary Symmetric Functions.}
The \(S\)-functions belonging to the orders \((1,\penalty300  0,\penalty300  0,\penalty300  \cdots,\penalty300  0)\), \((2,\penalty300  0,\penalty300  0,\penalty300  \cdots,\penalty300  0)\), \((3,\penalty300  0,\penalty300  0,\penalty300  \cdots,\penalty300  0)\), \(\cdots\) are called the ``\emph{power sums}'' of \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) and will be denoted by \(p_1\), \(p_2\), \(p_3\), \(\cdots\):
\[\EqKey{en-eq-313-1}p_k=\alpha_1^{k}+\alpha_2^{k}+\cdots+\alpha_n^{k},\quad k=1, 2, 3, \cdots.\tag{1}\]
If in keeping with this we also define a power sum \(p_0\), then \(p_0\) is constantly \(=n\). Further on we will extend the definition \Go{en-eq-313-1}{(1)} to the negative numbers \(k=-1\), \(-2\), \(\cdots\) as well.

The power sums are closely connected with the \(n\) elementary functions \(s_k\). To find this connection we introduce a variable \(x\) and form the product of the \(n\) linear factors \(x-\alpha_1\), \(x-\alpha_2\), \(\cdots\), \(x-\alpha_n\), which, as a polynomial of degree \(n\) in \(x\), we denote by \(f(x)\):
\[f(x)=(x-\alpha_1)(x-\alpha_2)\cdots(x-\alpha_n).\tag{2}\]
On multiplying out the right-hand side, let us say we get
\[\EqKey{en-eq-314-3}f(x)=x^{n}+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n.\tag{3}\]
Here \((-1)^{k}a_k\) is the sum of all the products of \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) taken \(k\) distinct factors at a time, that is, we have \((-1)^{k}a_k=s_k\) and hence the theorem: \emph{The coefficients \(-a_1\), \(a_2\), \(-a_3\), \(\cdots\) of the function \Go{en-eq-314-3}{(3)}, taken with alternating signs, are, as functions of the roots \(\alpha_1\), \(\alpha_2\), \(\cdots\) of this function, the \(n\) elementary symmetric functions:}
\[\EqKey{en-eq-314-4}a_1=-s_1,\quad a_2=s_2,\quad a_3=-s_3,\quad \cdots,\quad a_n=(-1)^{n}s_n.\tag{4}\]
From the fundamental theorem of algebra we can now draw the conclusion: \emph{Just as to each particular system of values \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) there corresponds a definite system of numbers \(s_1\), \(s_2\), \(\cdots\), \(s_n\), so conversely to each system of numbers \(s_1\), \(s_2\), \(\cdots\), \(s_n\) there corresponds a system of numbers \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) uniquely determined apart from their order.}

The relations between the \(n\) elementary functions and the power sums \(p_1\), \(p_2\), \(\cdots\) follow by this calculation. By \Go{en-eq-36-1}{(1)} ff., \Go{en-f-FR1-8}{p. 8}, dividing \(f(x)\) by \((x-\alpha_i)\) gives
\[\frac{f(x)}{x-\alpha_i}=x^{n-1}+b_{i1}x^{n-2}+b_{i2}x^{n-3}+\cdots+b_{i,n-1}\tag{5}\]
\NFolio{FR1}{102}where the \(b_{ik}\) have the following meaning:
\[\left\{\begin{aligned} & b_{i1}=\alpha_i+a_1,\quad b_{i2}=\alpha_i^{2}+a_1\alpha_i+a_2, \\ & b_{i3}=\alpha_i^{3}+a_1\alpha_i^{2}+a_2\alpha_i+a_3, \\ & \hdotsfor{1} \\ & b_{i,n-1}=\alpha_i^{n-1}+a_1\alpha_i^{n-2}+a_2\alpha_i^{n-3}+\cdots+a_{n-2}\alpha_i+a_{n-1}. \end{aligned}\right.\tag{6}\]
Introducing the power sums, we find from this
\[\EqKey{en-eq-315-7}\sum_{i=1}^{n}\frac{f(x)}{x-\alpha_i}=nx^{n-1}+c_1x^{n-2}+c_2x^{n-3}+\cdots+c_{n-1}\tag{7}\]
where the coefficients \(c\) have the following meaning:
\[\left\{\begin{aligned} & c_1=p_1+na_1, \\ & c_2=p_2+a_1p_1+na_2, \\ & c_3=p_3+a_1p_2+a_2p_1+na_3, \\ & \hdotsfor{1} \\ & c_{n-1}=p_{n-1}+a_1p_{n-2}+a_2p_{n-3}+\cdots+a_{n-2}p_1+na_{n-1}. \end{aligned}\right.\tag{8}\]
But by \Go{en-eq-103-14}{(14)}, \Go{en-f-FR1-30}{p. 30}, the sum on the left in \Go{en-eq-315-7}{(7)} equals the derivative \(f'(x)=nx^{n-1}+(n-1)a_1x^{n-2}+\cdots+a_{n-1}\). Equating the coefficients occurring here to the corresponding ones on the right in \Go{en-eq-315-7}{(7)} gives
\[\EqKey{en-eq-315-9}\left\{\begin{aligned} & p_1+a_1=0, \\ & p_2+a_1p_1+2a_2=0, \\ & p_3+a_1p_2+a_2p_1+3a_3=0, \\ & \hdotsfor{1} \\ & p_{n-1}+a_1p_{n-2}+a_2p_{n-3}+\cdots+a_{n-2}p_1+(n-1)a_{n-1}=0. \end{aligned}\right.\tag{9}\]
These equations go by the name of ``\emph{Newton's formulas}.'' We can continue the system of equations \Go{en-eq-315-9}{(9)}. If we form the equation
\[\alpha_i^{l}f(\alpha_i)=\alpha_i^{n+l}+a_1\alpha_i^{n+l-1}+a_2\alpha_i^{n+l-2}+\cdots+a_n\alpha_i^{l}=0,\quad l=0, 1, 2, \cdots\]
for \(i=1\), \(2\), \(\cdots\), \(n\), then on adding all \(n\) equations and introducing the power sums we find
\[\EqKey{en-eq-315-10}\left\{\begin{aligned} & p_n+a_1p_{n-1}+a_2p_{n-2}+\cdots+a_{n-1}p_1+na_n=0, \\ & p_{n+l}+a_1p_{n+l-1}+a_2p_{n+l-2}+\cdots+a_np_l=0,\quad l=1, 2, 3, \cdots. \end{aligned}\right.\tag{10}\]

If by means of \Go{en-eq-314-4}{(4)} we introduce the \(s_k\) into \Go{en-eq-315-9}{(9)} and \Go{en-eq-315-10}{(10)}, we find
\[\EqKey{en-eq-316-11}\left\{\begin{aligned} & p_1-s_1=0, \\ & p_2-s_1p_1+2s_2=0, \\ & p_3-s_1p_2+s_2p_1-3s_3=0, \\ & \hdotsfor{1} \\ & p_n-s_1p_{n-1}+s_2p_{n-2}-\cdots+(-1)^{n-1}s_{n-1}p_1+(-1)^{n}ns_n=0, \end{aligned}\right.\tag{11}\]
\NFolio{FR1}{103}and further
\[\EqKey{en-eq-316-12}\left\{\begin{aligned} & p_{n+l}-s_1p_{n+l-1}+s_2p_{n+l-2}-\cdots+(-1)^{n-1}s_{n-1}p_{l+1} \\ & \quad+(-1)^{n}s_np_l=0,\quad l=1, 2, 3, \cdots. \end{aligned}\right.\tag{12}\]
Solving the equations \Go{en-eq-316-11}{(11)} for \(s_1\), \(2!s_2\), \(3!s_3\), \(\cdots\), \(n!s_n\) gives
\[\EqKey{en-xq-103-13}\left\{\begin{aligned} & s_1=p_1,\quad 2!s_2=p_1^{2}-p_2, \\ & 3!s_3=p_1^{3}-3p_1p_2+2p_3, \\ & 4!s_4=p_1^{4}-6p_1^{2}p_2+8p_1p_3+3p_2^{2}-6p_4, \\ & \hdotsfor{1} \end{aligned}\right.\tag{13}\]
Thus we can represent \(k!s_k\) as a polynomial in \(p_1\), \(p_2\), \(\cdots\), \(p_k\) with integer coefficients\Fn{For short we call such a function an ``integral polynomial.''}. Since \(s_k\) is homogeneous of degree \(k\) in the variables \(\alpha\), the expression for \(k!s_k\) in terms of the \(p\) contains only terms that are likewise homogeneous of degree \(k\) in the \(\alpha\). Since \(p_i\) is homogeneous of degree \(i\), in each term of the expression for \(k!s_k\) the sum of the subscripts of the factors is equal to \(k\). This sum is called the ``\emph{weight}'' of the term or product of the \(p\) in question. If all the terms of a polynomial in the \(p\) have the same weight, the function is called ``\emph{isobaric}.'' Accordingly we record the theorem: \emph{The \(k\)th elementary function multiplied by \(k!\) can be represented in terms of the first \(k\) power sums \(p_1\), \(p_2\), \(\cdots\), \(p_k\) as an isobaric integral polynomial of weight \(k\).}

Solving the equations \Go{en-eq-316-11}{(11)} and \Go{en-eq-316-12}{(12)} for the \(p\) gives representations of the power sums in terms of the elementary functions \(s\):
\[\EqKey{en-eq-317-14}\left\{\begin{aligned} & p_1=s_1,\quad p_2=s_1^{2}-2s_2, \\ & p_3=s_1^{3}-3s_1s_2+3s_3, \\ & p_4=s_1^{4}-4s_1^{2}s_2+4s_1s_3+2s_2^{2}-4s_4, \\ & \hdotsfor{1} \end{aligned}\right.\tag{14}\]
Since the highest power sum in each of the equations \Go{en-eq-316-11}{(11)} and \Go{en-eq-316-12}{(12)} always has the coefficient \(1\), we have the theorem: \emph{The power sums \(p_1\), \(p_2\), \(\cdots\) can be represented as isobaric integral polynomials in the \(n\) elementary symmetric functions \(s_1\), \(s_2\), \(\cdots\), \(s_n\).}

The equation
\[x^{n}+\frac{a_{n-1}}{a_n}x^{n-1}+\frac{a_{n-2}}{a_n}x^{n-2}+\cdots+\frac{a_1}{a_n}x+\frac{1}{a_n}=0\]
has the reciprocals of \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) as roots. If we apply equations \Go{en-eq-315-9}{(9)} and \Go{en-eq-315-10}{(10)} to it, we get the following relations for the power sums \(p_{-1}\), \(p_{-2}\), \(p_{-3}\), \(\cdots\) mentioned above, which are fractional symmetric functions of \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\):
\[\left\{\begin{aligned} & a_np_{-1}+a_{n-1}=0,\quad a_np_{-2}+a_{n-1}p_{-1}+2a_{n-2}=0, \\ & a_np_{-3}+a_{n-1}p_{-2}+a_{n-2}p_{-1}+3a_{n-3}=0,\quad \cdots. \end{aligned}\right.\tag{15}\]
\NFolio{FR1}{104}From these relations we can also calculate representations of the power sums \(p_{-1}\), \(p_{-2}\), \(p_{-3}\), \(\cdots\) in terms of the elementary functions:
\[\left\{\begin{aligned} & p_{-1}=\frac{s_{n-1}}{s_n},\quad p_{-2}=\frac{s_{n-1}^{2}-2s_ns_{n-2}}{s_n^{2}}, \\ & p_{-3}=\frac{s_{n-1}^{3}-3s_ns_{n-1}s_{n-2}+3s_n^{2}s_{n-3}}{s_n^{3}},\quad \cdots. \end{aligned}\right.\tag{16}\]

\Head{\SecKey{1.4-s3}\HeadMark{1.4-h319}{§ 3. Fundamental Theorem on Symmetric Functions}§ 3. Fundamental Theorem on Symmetric Functions.}
The theorem on the representation of the power sums in terms of the \(n\) elementary functions is a special case of a more general theorem, which because of its fundamental importance is called the ``fundamental theorem'' of the theory of symmetric functions. It states \emph{that every symmetric polynomial \(f(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_n)\) without exception can be represented in terms of the \(n\) elementary functions as a polynomial whose structure we will describe more closely.} We can represent a function \(f\) of order \(l\) in the form \Go{en-eq-308-3}{(3)} of \Go{en-1.4-s1}{§ 1} (\Go{en-f-FR1-100}{p. 100}) by means of the \(S\)-functions of orders \(0\), \(1\), \(2\), \(\cdots\), \(l\). Since the \(S\)-function of order zero is equal to \(1\), those of orders \(1\), \(2\), \(\cdots\), \(n\) are the elementary functions and that of order \((n+1)\) is the power sum \(p_2\), the fundamental theorem certainly holds for all functions \(f(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_n)\) up to and including order \(l=n+1\). We will give the general proof by mathematical induction\Fn{The basic ideas of the following method of proof were given as early as the century before last by E. \Sp{Waring} in the ``Meditationes algebraicae''\Qm{7} and are also developed by \Sp{Gauss} in his second proof of the fundamental theorem of algebra; see Gauß' Werke, vol. 3, p. 31.}\Qt{7}{``Algebraic Meditations''}.

First, much as on \Go{en-f-FR1-100}{p. 100}, we will define the concept of an ``order'' \emph{for the individual terms of the representation} \Go{en-eq-305-1}{(1)}, \Go{en-f-FR1-99}{p. 99}, \emph{of \(f(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_n)\)}. Of two distinct terms
\[\EqKey{en-eq-321-1}A\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n},\quad A'\alpha_1^{\nu_1'}\alpha_2^{\nu_2'}\cdots\alpha_n^{\nu_n'}\tag{1}\]
we say the first is of higher or lower order than the second according as the first nonvanishing one of the differences \(\nu_1-\nu_1'\), \(\nu_2-\nu_2'\), \(\cdots\), \(\nu_n-\nu_n'\) is positive or negative. Here again we use \((\nu_1,\penalty300  \nu_2,\penalty300  \cdots,\penalty300  \nu_n)\) as the symbol for the order so defined, and by the inequality
\[(\nu_1, \nu_2, \cdots, \nu_n)>(\nu_1', \nu_2', \cdots, \nu_n')\]
we express the fact that the first term \Go{en-eq-321-1}{(1)} is of higher order than the second. If a first order is higher than a second and the second higher than a third, the first is also higher than the third. For if in each of the two sequences \(\nu_1-\nu_1'\), \(\nu_2-\nu_2'\), \(\cdots\), \(\nu_n-\nu_n'\) and \(\nu_1'-\nu_1''\), \(\nu_2'-\nu_2''\), \(\cdots\), \(\nu_n'-\nu_n''\) the first nonvanishing difference is positive, the same holds for the sequence \(\nu_1-\nu_1''\), \(\nu_2-\nu_2''\), \(\cdots\), \(\nu_n-\nu_n''\) whose terms come from adding corresponding terms of those two sequences. We can thus \NFolio{FR1}{105}arrange the terms of the sum \Go{en-eq-305-1}{(1)}, \Go{en-f-FR1-99}{p. 99}, in descending order, and we call the initial term in this arrangement the ``highest term'' of the function. For an \(S\)-function the initial term in the sense of \Go{en-f-FR1-100}{p. 100} is also the highest term. For any function \Go{en-eq-308-3}{(3)}, \Go{en-f-FR1-100}{p. 100}, the highest term is given by the initial term of the \(S\)-function of highest order on the right\Fn{In \Go{en-1.4-s1}{§ 1}, \Go{en-f-FR1-100}{p. 100}, we defined only orders \((\nu_1,\penalty300  \nu_2,\penalty300  \cdots,\penalty300  \nu_n)\) with \(\nu_1\geqq\nu_2\geqq\cdots\geqq\nu_n\), which we arranged in a sequence without reference to a function.}.

This leads to the lemma: \emph{The product of two symmetric functions with highest terms \(A\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n}\) and \(B\alpha_1^{\mu_1}\alpha_2^{\mu_2}\cdots\alpha_n^{\mu_n}\) is a symmetric function with highest term}
\[AB\alpha_1^{\mu_1+\nu_1}\alpha_2^{\mu_2+\nu_2}\cdots\alpha_n^{\mu_n+\nu_n}.\tag{2}\]
For if \(A'\alpha_1^{\nu_1'}\alpha_2^{\nu_2'}\cdots\alpha_n^{\nu_n'}\) and \(B'\alpha_1^{\mu_1'}\alpha_2^{\mu_2'}\cdots\alpha_n^{\mu_n'}\) are any two terms of these functions, at least one of which is not the highest term, then in one or both of the sequences \(\nu_1-\nu_1'\), \(\nu_2-\nu_2'\), \(\cdots\), \(\nu_n-\nu_n'\) and \(\mu_1-\mu_1'\), \(\mu_2-\mu_2'\), \(\cdots\), \(\mu_n-\mu_n'\) the first nonvanishing difference is positive. The same then holds for the sequence
\[\begin{aligned} & \mu_1+\nu_1-(\mu_1'+\nu_1')=(\mu_1-\mu_1')+(\nu_1-\nu_1'), \\ & \mu_2+\nu_2-(\mu_2'+\nu_2')=(\mu_2-\mu_2')+(\nu_2-\nu_2'),\quad \cdots. \end{aligned}\]
By induction we find that the lemma holds also for products of three or more symmetric functions.

We now return to the ``\(l\)th order of symmetric functions,'' which we suppose given by \((\nu_1,\penalty300  \nu_2,\penalty300  \cdots,\penalty300  \nu_n)\). Then
\[\nu_1\geqq\nu_2\geqq\cdots\geqq\nu_n\]
so that the differences
\[\nu_1-\nu_2,\quad \nu_2-\nu_3,\quad \nu_3-\nu_4,\quad \cdots,\quad \nu_{n-1}-\nu_n\]
are nonnegative integers. The product
\[\EqKey{en-eq-323-3}s_1^{\nu_1-\nu_2}s_2^{\nu_2-\nu_3}s_3^{\nu_3-\nu_4}\cdots s_{n-1}^{\nu_{n-1}-\nu_n}s_n^{\nu_n}\tag{3}\]
is thus a polynomial of degree \(\nu_1\) and weight \((\nu_1+\nu_2+\cdots+\nu_n)\) in the elementary functions. As such it is a symmetric function of \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) with highest term \(\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n}\) and with positive rational integers as coefficients in all the other terms. These last statements follow from the definition \Go{en-eq-310-4}{(4)}, \Go{en-f-FR1-100}{p. 100}, of the elementary functions, by which, in particular, \(\alpha_1\alpha_2\cdots\alpha_k\) is the highest term of \(s_k\). The lemma just stated, extended to any number of factors, then gives \(\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n}\) as the highest term of the function \Go{en-eq-323-3}{(3)}. That the other coefficients too in the expression \Go{en-eq-305-1}{(1)}, \Go{en-f-FR1-99}{p. 99}, for the function \Go{en-eq-323-3}{(3)} are positive rational integers follows from the fact that the multinomial coefficients are integers and have positive values. If for the moment we write down the \(S\)-functions of all orders from \(0\) to \(l\) as \NFolio{FR1}{106}\(S_0=1\), \(S_1=s_1\), \(\cdots\), \(S_n=s_n\), \(S_{n+1}\), \(\cdots\), \(S_l\), then the representation \Go{en-eq-308-3}{(3)}, \Go{en-f-FR1-100}{p. 100}, of our function \Go{en-eq-323-3}{(3)} above is
\[\EqKey{en-eq-323-4}\begin{aligned} s_1^{\nu_1-\nu_2}s_2^{\nu_2-\nu_3}\cdots s_{n-1}^{\nu_{n-1}-\nu_n}s_n^{\nu_n}= & S_l+\gamma_1S_{l-1}+\gamma_2S_{l-2}+\cdots \\ & +\gamma_{l-1}S_1+\gamma_lS_0, \end{aligned}\tag{4}\]
where the \(\gamma\) are nonnegative rational integers\Fn{All the terms that actually occur in the expression \Go{en-eq-305-1}{(1)}, \Go{en-f-FR1-99}{p. 99}, for our function \Go{en-eq-323-3}{(3)} have positive integers as coefficients. But it does not follow that all the terms whose order is less than that of the highest term actually occur.}. Here on the left we have a homogeneous function of \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) of degree \((\nu_1+\nu_2+\cdots+\nu_n)\). Thus only terms of this same degree in \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) will occur on the right. In particular, \(\gamma_l\) differs from \(0\) and is equal to \(1\) only for \(l=0\), and the same holds for \(\gamma_{l-1}\) only for \(l=1\). The number \(\gamma_{l-2}\) is equal to \(1\) for \(l=2\), but it can also differ from \(0\) for the order \(l=n+1\) given by \((2,\penalty300  0,\penalty300  0,\penalty300  \cdots,\penalty300  0)\). Indeed, we have \(s_1^{2}=p_2+2s_2\).

The equation
\[\EqKey{en-eq-324-5}\begin{aligned} S_l=s_1^{\nu_1-\nu_2}s_2^{\nu_2-\nu_3}\cdots s_{n-1}^{\nu_{n-1}-\nu_n}s_n^{\nu_n} & -\gamma_1S_{l-1}-\gamma_2S_{l-2}-\cdots \\ & -\gamma_{l-1}S_1-\gamma_lS_0 \end{aligned}\tag{5}\]
that follows from \Go{en-eq-323-4}{(4)} supplies the inductive step in the proof of the fundamental theorem. We have already seen that the \(S\)-functions up to order \(l=n+1\) are integral polynomials in the elementary functions. If all the \(S\)-functions up to order \((l-1)\) can be so represented, it follows from \Go{en-eq-324-5}{(5)} that \(S_l\) too is an integral polynomial in \(s_1\), \(s_2\), \(\cdots\), \(s_n\). Let us denote the degree \((\nu_1+\nu_2+\cdots+\nu_n)\) in \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) that we have just introduced by \(m\) for short and call \(m\) also the ``degree of the order \((\nu_1,\penalty300  \nu_2,\penalty300  \cdots,\penalty300  \nu_n)\).'' Then, as we have already pointed out, the only lower orders \(l-1\), \(l-2\), \(\cdots\) that can actually occur on the right in \Go{en-eq-324-5}{(5)} are those having the degree \(m\) of the order \((\nu_1,\penalty300  \nu_2,\penalty300  \cdots,\penalty300  \nu_n)\). To the \(S\)-functions in those terms that actually occur on the right in \Go{en-eq-324-5}{(5)} we can in turn apply the formula given in \Go{en-eq-324-5}{(5)} for \(S_l\), and by repeating the process we arrive at a representation of \(S_l\) in terms of the elementary functions. No subsequent term can cancel the initial term on the right in \Go{en-eq-324-5}{(5)}, for the sequence of exponents \(\nu_1-\nu_2\), \(\nu_2-\nu_3\), \(\cdots\), \(\nu_{n-1}-\nu_n\), \(\nu_n\) uniquely determines the order \((\nu_1,\penalty300  \nu_2,\penalty300  \cdots,\penalty300  \nu_n)\) of \(S_l\), and the order of the \(S\)-functions that follow on the right in \Go{en-eq-324-5}{(5)} is \(<l\). In these subsequent orders no exponent \(\nu\) occurs that is \(>\nu_1\). No term in the representation of \(S_l\) by \(s_1\), \(s_2\), \(\cdots\), \(s_n\) has a degree higher than \(\nu_1\) in these quantities. Thus we have the theorem: \emph{The function \(S(\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n})\) can be represented in the \(n\) elementary functions \(s_1\), \(s_2\), \(\cdots\), \(s_n\) as an integral polynomial of degree \(\nu_1\), isobaric of weight \(m=\nu_1+\nu_2+\cdots+\nu_n\) and containing in particular the term \(s_1^{\nu_1-\nu_2}s_2^{\nu_2-\nu_3}\cdots s_{n-1}^{\nu_{n-1}-\nu_n}s_n^{\nu_n}\).} The formulas \Go{en-eq-317-14}{(14)}, \Go{en-f-FR1-103}{p. 103}, for the power sums \(p_k=S(\alpha_1^{k})\) furnish examples.

\NFolio{FR1}{107}Let us also mention \emph{that there is only one way to represent any one \(S\)-function in terms of the elementary functions.} For if any \(S\)-function had two representations, we should have to conclude that there is a polynomial in \(s_1\), \(s_2\), \(\cdots\), \(s_n\) with nonvanishing coefficients that is always equal to \(0\). If we arrange this polynomial in descending powers of an \(s_k\) that actually occurs, then by setting the polynomial equal to zero we get an algebraic equation for this \(s_k\) whose coefficients are polynomials in the remaining \((n-1)\) quantities \(s\) and do not all vanish identically. By a theorem stated on \Go{en-f-FR1-96}{p. 96} we can choose values for these remaining \(s\) so that the coefficients in question take values different from \(0\). Then \(s_k\) could take only finitely many values. But this contradicts the theorem stated on \Go{en-f-FR1-101}{p. 101} that we can always choose \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) so that \(s_1\), \(s_2\), \(\cdots\), \(s_n\) are any \(n\) arbitrarily chosen numbers.

Equations \Go{en-eq-317-14}{(14)}, \Go{en-f-FR1-103}{p. 103}, have the remarkable property that as long as the index of the power sum is no greater than the number \(n\) of variables \(\alpha\), the integer coefficients on the right in the equation in question are independent of the number \(n\). Behind this lies the following general fact. Any one of our equations
\[\EqKey{en-eq-326-6}S(\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n})=\sum c_{\lambda_1,\lambda_2,\cdots,\lambda_n}s_1^{\lambda_1}s_2^{\lambda_2}\cdots s_n^{\lambda_n}\tag{6}\]
is an identity in \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\). If \(\nu_n>0\), then for \(\alpha_n=0\) both sides of \Go{en-eq-326-6}{(6)} vanish, the right-hand side because the factor \(s_n\) occurs in every term. If \(\nu_n=0\), then for \(\alpha_n=0\) the left-hand side gives the function \(S(\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_{n-1}^{\nu_{n-1}})\) of the \((n-1)\) variables \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_{n-1}\), which does not vanish identically, while \(s_1\), \(s_2\), \(\cdots\), \(s_{n-1}\) give the \((n-1)\) elementary functions of \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_{n-1}\) and \(s_n=0\). \emph{On the right all the terms that do not contain \(s_n\) survive with the same integer coefficients \(c\).}

Finally we have still to state the fundamental theorem for any symmetric polynomial \Go{en-eq-305-1}{(1)}, \Go{en-f-FR1-99}{p. 99}, going back to the form \Go{en-eq-308-3}{(3)}, \Go{en-f-FR1-100}{p. 100}, of this function \(f(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_n)\) and using the theorems we have meanwhile developed on the \(S\)-functions. We find: \emph{Every symmetric polynomial} \Go{en-eq-305-1}{(1)}, \Go{en-f-FR1-99}{p. 99}, \emph{can be represented as a polynomial in the \(n\) elementary functions \(s_1\), \(s_2\), \(\cdots\), \(s_n\). The degree of this representation in the \(s\) is the greatest exponent \(\nu\) of any \(\alpha\) on the right in} \Go{en-eq-305-1}{(1)}, \Go{en-f-FR1-99}{p. 99}. \emph{The greatest weight of any term of the representation is the degree of \(f(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_n)\) in the \(\alpha\), and the coefficients are homogeneous linear combinations of the original coefficients \(A\) with integer multipliers. If in particular \(f\) is homogeneous of degree \(m\) in the \(\alpha\), the representation in terms of the \(s\) is isobaric of weight \(m\).} If in particular the \(A\) are integers, the representation in the \(s\) also has integer coefficients. Our earlier considerations on \(S\)-functions in connection with the vanishing of \(\alpha_n\) carry over to the other symmetric functions \(f(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_n)\) as well.

\NFolio{FR1}{108}\Head{\SecKey{1.4-s4}\HeadMark{1.4-h328}{§ 4. Discriminant}§ 4. Discriminant.}
In \Go{en-eq-187-8}{(8)}, \Go{en-f-FR1-56}{p. 56}, substitute our \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) for \(a_1\), \(a_2\), \(\cdots\), \(a_n\) and change the sign of all \(1/2\,n(n-1)\) factors on the right. Then, if we denote the ``product of differences'' of \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) for short by \(P\)\Fn{On \Go{en-f-FR1-56}{p. 56} we called \((-1)^{1/2\,n(n-1)}P\) the ``product of differences.''},
\[\EqKey{en-eq-329-1}\begin{aligned} P=(\alpha_1-\alpha_2)(\alpha_1-\alpha_3)(\alpha_1-\alpha_4)\cdots(\alpha_1-\alpha_n) \\ \cdot(\alpha_2-\alpha_3)(\alpha_2-\alpha_4)\cdots(\alpha_2-\alpha_n) \\ \cdot(\alpha_3-\alpha_4)\cdots(\alpha_3-\alpha_n) \\ \hdotsfor{1} \\ \cdot(\alpha_{n-1}-\alpha_n) \end{aligned}\tag{1}\]
we get the following equation:
\[\EqKey{en-eq-329-2}\begin{vmatrix} 1, & \alpha_1, & \alpha_1^{2}, & \cdots, & \alpha_1^{n-1} \\ 1, & \alpha_2, & \alpha_2^{2}, & \cdots, & \alpha_2^{n-1} \\ \hdotsfor{5} \\ 1, & \alpha_n, & \alpha_n^{2}, & \cdots, & \alpha_n^{n-1} \end{vmatrix}=(-1)^{1/2\,n(n-1)}P.\tag{2}\]
By the theorems on \Go{en-f-FR1-53}{p. 53} on the behavior of a determinant when rows are interchanged, \(P\) remains unchanged under every even permutation of \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) and changes sign under every odd permutation. Thus the square \(P^{2}\) of the product of differences is a symmetric integral polynomial in \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\), homogeneous of degree \(n(n-1)\), whose order we readily find from equation \Go{en-eq-329-1}{(1)} to be \((2n-2,\penalty300  2n-4,\penalty300  \cdots,\penalty300  2,\penalty300  0)\).

The last theorem of \Go{en-1.4-s3}{§ 3} now gives us the following theorem: \emph{The square \(P^{2}\) of the product of differences can be represented as an integral polynomial of degree \((2n-2)\) in the \(n\) elementary functions \(s_1\), \(s_2\), \(\cdots\), \(s_n\), and indeed it is isobaric of weight \(n(n-1)\).} From \Go{en-eq-329-1}{(1)} we readily find \(\alpha_1^{2n-2}\alpha_2^{2n-4}\cdots\alpha_{n-1}^{2}\) as the ``highest term'' of \(P^{2}\). Thus the expression for \(P^{2}\) in the elementary functions certainly contains the term
\[s_1^{2}s_2^{2}\cdots s_{n-1}^{2}.\tag{3}\]
Now \(P^{2}\) vanishes if and only if at least two of the quantities \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) are equal. From this we can conclude \emph{that the expression for \(P^{2}\) in the \(s\) is an irreducible polynomial.} For if we decompose the expression for \(P^{2}\) in the \(s\) into its irreducible factors, at least one of them must be equal to \(0\) when \(\alpha_1=\alpha_2\). This factor, as a polynomial in the \(s\), is a ``symmetric'' polynomial in \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\), and as such let us call it \(G(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_n)\). This factor \(G(\alpha_1, \cdots)\) necessarily involves \(\alpha_1\), for it does not vanish identically but as a function of \(\alpha_1\) has the ``root'' \(\alpha_1=\alpha_2\) and hence is divisible without remainder by \((\alpha_1-\alpha_2)\). We can therefore write
\[G(\alpha_1, \alpha_2, \cdots, \alpha_n)=(\alpha_1-\alpha_2)H(\alpha_1, \alpha_2, \cdots, \alpha_n)\]
\NFolio{FR1}{109}where \(H\) too is a polynomial in the \(\alpha\). Interchanging \(\alpha_1\) and \(\alpha_2\) leaves \(G\) unchanged, so that \(H\) changes sign and thus must likewise be divisible by \((\alpha_1-\alpha_2)\). Hence on conversion to the \(\alpha\) the irreducible factor in question gives an expression \((\alpha_1-\alpha_2)^{2}F(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_n)\) where \(F\) is a polynomial in the \(\alpha\). As we have already observed, this expression is symmetric in the \(\alpha\). Thus besides \((\alpha_1-\alpha_2)^{2}\) it contains every factor \((\alpha_i-\alpha_k)^{2}\) arising from \((\alpha_1-\alpha_2)^{2}\) by one of the permutations; it therefore contains \(P^{2}\) as a factor and must consequently be identical with \(P^{2}\), which proves the asserted irreducibility of \(P^{2}\) as a function of \(s_1\), \(s_2\), \(\cdots\), \(s_n\).

Multiplying the determinant \Go{en-eq-329-2}{(2)} by itself according to the second rule \Go{en-eq-211-8}{(8)}, \Go{en-f-FR1-63}{p. 63}, we get an expression for \(P^{2}\) as a determinant of order \(n\) whose elements are the power sums:
\[\EqKey{en-eq-331-4}P^{2}=\begin{vmatrix} p_0, & p_1, & p_2, & \cdots, & p_{n-1}, \\ p_1, & p_2, & p_3, & \cdots, & p_n, \\ \hdotsfor{5} \\ p_{n-1}, & p_n, & p_{n+1}, & \cdots, & p_{2n-2}. \end{vmatrix}\tag{4}\]
Substituting the expressions \Go{en-eq-317-14}{(14)}, \Go{en-f-FR1-103}{p. 103}, for the power sums in terms of the elementary functions would lead to the representation
\[\EqKey{en-eq-331-5}P^{2}=s_1^{2}s_2^{2}\cdots s_{n-1}^{2}+\sum c_{\lambda_1,\lambda_2,\cdots,\lambda_n}s_1^{\lambda_1}s_2^{\lambda_2}\cdots s_n^{\lambda_n}\tag{5}\]
\[\EqKey{en-eq-331-6}\lambda_1+\lambda_2+\cdots+\lambda_n\leqq 2n-2,\quad \lambda_1+2\lambda_2+3\lambda_3+\cdots+n\lambda_n=n(n-1)\tag{6}\]
as an isobaric integral polynomial of degree \((2n-2)\) and weight \(n(n-1)\) in the \(s\).

In the lower cases we can easily give the expression \Go{en-eq-331-5}{(5)} for \(P^{2}\) in the \(s\) directly. We first have to list all systems of nonnegative integers \(\lambda_1\), \(\lambda_2\), \(\cdots\), \(\lambda_n\) satisfying the second condition \Go{en-eq-331-6}{(6)} with due regard for the first condition \Go{en-eq-331-6}{(6)}, omitting only the numbers \(\lambda_1=\lambda_2=\cdots=\lambda_{n-1}=2\), \(\lambda_n=0\) that give the first term on the right in \Go{en-eq-331-5}{(5)}. We then write down the form \Go{en-eq-331-5}{(5)} corresponding to the admissible systems. For \(n=2\) we get \(P^{2}=s_1^{2}+cs_2\). If in particular we put \(\alpha_1=\alpha_2=1\), we have \(P=0\), \(s_1=2\), \(s_2=1\), so that \(c=-4\) follows. Thus for \(n=2\) we have
\[P^{2}=s_1^{2}-4s_2.\tag{7}\]

For \(n=3\) we start with the form
\[\EqKey{en-eq-333-8}P^{2}=s_1^{2}s_2^{2}+c_0s_2^{3}+c_1s_1^{3}s_3+c_2s_1s_2s_3+c_3s_3^{2}.\tag{8}\]
In general for \(\alpha_n=0\) the determinant \Go{en-eq-329-2}{(2)} becomes the determinant of the immediately preceding case \((n-1)\) multiplied by \(\alpha_1\alpha_2\cdots\alpha_{n-1}\), while \(s_n=0\) and \(s_1\), \(s_2\), \(\cdots\), \(s_{n-1}\) give the elementary functions of the preceding case \((n-1)\). Thus for \(s_3=0\) the right-hand side of \Go{en-eq-333-8}{(8)} must take the form \(s_2^{2}(s_1^{2}-4s_2)\), so that \(c_0=-4\):
\[P^{2}=s_1^{2}s_2^{2}-4s_2^{3}+c_1s_1^{3}s_3+c_2s_1s_2s_3+c_3s_3^{2}.\tag{9}\]
\NFolio{FR1}{110}If we put \(\alpha_1=1\), \(\alpha_2=1\), \(\alpha_3=\alpha\), we have \(P=0\), \(s_1=\alpha+2\), \(s_2=2\alpha+1\), \(s_3=\alpha\). The equation
\[\begin{aligned} & c_1\alpha(\alpha+2)^{3}+c_2\alpha(\alpha+2)(2\alpha+1)+c_3\alpha^{2} \\ & \quad=4(2\alpha+1)^{3}-(\alpha+2)^{2}(2\alpha+1)^{2} \end{aligned}\]
must therefore hold identically in \(\alpha\). Expanding both sides in descending powers of \(\alpha\) and equating corresponding coefficients gives
\[c_1=-4,\quad 6c_1+2c_2=12,\quad 12c_1+5c_2+c_3=15,\quad 8c_1+2c_2=4.\]
From this we find \(c_1=-4\), \(c_2=18\), \(c_3=-27\) and hence as the representation of \(P^{2}\) in the case \(n=3\)
\[P^{2}=s_1^{2}s_2^{2}-4s_2^{3}-4s_1^{3}s_3+18s_1s_2s_3-27s_3^{2}.\tag{10}\]

In the case \(n=4\) the calculations are already somewhat laborious. Later we will find a shorter way of arriving at the expression for \(P^{2}\) that occurs here.

Now let \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) be the solutions of the equation of degree \(n\)
\[\EqKey{en-eq-335-11}f(x)=a_0x^{n}+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n=0.\tag{11}\]
Then by \Go{en-1.4-s2}{§ 2} we have for the elementary functions \(s_k=(-1)^{k}\frac{a_k}{a_0}\). If we substitute these values for \(s_k\) in the expression for \(P^{2}\) in the \(s\) and multiply by \(a_0^{2n-2}\) to clear the denominators, \emph{we get a homogeneous and isobaric integral polynomial in \(a_0\), \(a_1\), \(\cdots\), \(a_n\) of degree \((2n-2)\) and weight \(n(n-1)\), which we call the ``discriminant'' of the equation \Go{en-eq-335-11}{(11)} or of the function \(f(x)\) and denote by \(D\):}
\[\EqKey{en-eq-335-12}a_0^{2n-2}P^{2}=D.\tag{12}\]
Thus the discriminant of a quadratic equation is
\[\EqKey{en-eq-335-13}D=a_1^{2}-4a_0a_2\tag{13}\]
that of a cubic equation
\[\EqKey{en-eq-335-14}D=a_1^{2}a_2^{2}-4a_0a_2^{3}-4a_1^{3}a_3+18a_0a_1a_2a_3-27a_0^{2}a_3^{2}.\tag{14}\]

For every \(n\) the term \(a_1^{2}a_2^{2}\cdots a_{n-1}^{2}\) occurs in the expression for \(D\), so that we cannot extract from \(D\) as a factor any power of \(a_0\) with exponent different from \(0\). If we show the arguments and write \(D(a_0,\penalty300  a_1,\penalty300  \cdots,\penalty300  a_n)\) for the discriminant, then \(D\left(1, -s_1, s_2, \cdots, (-1)^{n}s_n\right)\) gives us back the expression for \(P^{2}\) in the elementary functions. Thus if \(D\) were reducible and could accordingly be represented as the product of two polynomials in the \(a\), which would themselves have to be homogeneous, one factor would be free of the quantities \(a_1\), \(a_2\), \(\cdots\), \(a_n\) and would thus be a power of \(a_0\), which is out of the question. We record the theorem: \emph{The discriminant is an irreducible function of \(a_0\), \(a_1\), \(\cdots\), \(a_n\) that vanishes if and only if equation \Go{en-eq-335-11}{(11)} has at least one root of multiplicity greater than one.}

\NFolio{FR1}{111}The last part of the theorem is also clear from the following representation of the discriminant
\[\EqKey{en-eq-337-15}D=(-1)^{1/2\,n(n-1)}a_0^{n-2}f'(\alpha_1)f'(\alpha_2)\cdots f'(\alpha_n)\tag{15}\]
which we readily derive from equations \Go{en-eq-103-15}{(15)}, \Go{en-f-FR1-30}{p. 30}, though to suit our present function \Go{en-eq-335-11}{(11)} we must supply the additional factor \(a_0\) on the right in each of those equations. The reader need only recall the theorem on \Go{en-f-FR1-85}{pp. 85} ff. that the derivative \(f'(x)\) vanishes at a root \(\alpha\) of \(f(x)\) if and only if it is a root of multiplicity at least two of the function \(f(x)\).

The equation \(a_nx^{n}+a_{n-1}x^{n-1}+\cdots+a_0=0\) has the reciprocals of the \(\alpha\) as roots. But if we show the arguments and write \(P(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_n)\) for the product of differences, we find from \Go{en-eq-329-2}{(2)} on taking the factor \(\alpha_i^{n-1}\) out of the \(i\)th row
\[s_n^{n-1}\cdot\begin{vmatrix} \frac{1}{\alpha_1^{n-1}}, & \cdots, & \frac{1}{\alpha_1}, & 1 \\[7pt] \hdotsfor{4} \\ \frac{1}{\alpha_n^{n-1}}, & \cdots, & \frac{1}{\alpha_n}, & 1 \end{vmatrix}=(-1)^{1/2\,n(n-1)}P(\alpha_1, \alpha_2, \cdots, \alpha_n).\]
Now a permutation of the columns either changes the sign of a determinant or leaves it unchanged. Thus from the last equation we find
\[a_n^{2n-2}P\left(\frac{1}{\alpha_1}, \frac{1}{\alpha_2}, \cdots, \frac{1}{\alpha_n}\right)^{2}=a_0^{2n-2}P(\alpha_1, \alpha_2, \cdots, \alpha_n)^{2}\]
a relation which in view of \Go{en-eq-335-12}{(12)} we can also write as follows:
\[D(a_n, a_{n-1}, \cdots, a_0)=D(a_0, a_1, \cdots, a_n).\tag{16}\]
\emph{The expression for the discriminant in \(a_0\), \(a_1\), \(\cdots\), \(a_n\) remains unchanged if we reverse the order of \(a_0\), \(a_1\), \(\cdots\), \(a_n\).} Equations \Go{en-eq-335-13}{(13)} and \Go{en-eq-335-14}{(14)} confirm this.

We can considerably sharpen the theorem that the vanishing of the discriminant characterizes the occurrence of at least one multiple root of equation \Go{en-eq-335-11}{(11)}. If there are \(r\) distinct roots \(\alpha_{l_1}\), \(\alpha_{l_2}\), \(\cdots\), \(\alpha_{l_r}\) of equation \Go{en-eq-335-11}{(11)} in all, the determinant \Go{en-eq-329-2}{(2)} has rank \(r\), since the determinant
\[\EqKey{en-eq-339-17}\begin{vmatrix} 1, & \alpha_{l_1}, & \alpha_{l_1}^{2}, & \cdots, & \alpha_{l_1}^{r-1} \\ 1, & \alpha_{l_2}, & \alpha_{l_2}^{2}, & \cdots, & \alpha_{l_2}^{r-1} \\ \hdotsfor{5} \\ 1, & \alpha_{l_r}, & \alpha_{l_r}^{2}, & \cdots, & \alpha_{l_r}^{r-1} \end{vmatrix}\tag{17}\]
is different from \(0\), while every minor of order \(>r\) of \Go{en-eq-329-2}{(2)} has at least two equal rows and therefore vanishes.

\NFolio{FR1}{112}We can, however, also determine the number of distinct roots of equation \Go{en-eq-335-11}{(11)} from the coefficients of this equation by means of the following theorem: \emph{The rank \(r\) of the determinant \Go{en-eq-331-4}{(4)} equals the number of distinct roots of the equation \Go{en-eq-335-11}{(11)}.} Any minor of order \(\nu\) of the determinant \Go{en-eq-331-4}{(4)} is
\[\EqKey{en-eq-340-18}\begin{vmatrix} p_{i_1+k_1}, & p_{i_2+k_1}, & \cdots, & p_{i_{\nu}+k_1} \\ p_{i_1+k_2}, & p_{i_2+k_2}, & \cdots, & p_{i_{\nu}+k_2} \\ \hdotsfor{4} \\ p_{i_1+k_{\nu}}, & p_{i_2+k_{\nu}}, & \cdots, & p_{i_{\nu}+k_{\nu}} \end{vmatrix}\tag{18}\]
where \(i_1\), \(i_2\), \(\cdots\), \(i_{\nu}\) is a system of \(\nu\) indices taken from the sequence \(0\), \(1\), \(2\), \(\cdots\), \(n-1\) without changing their order, and the same holds for \(k_1\), \(k_2\), \(\cdots\), \(k_{\nu}\). Now by \Go{en-f-FR1-63}{p. 63} what we have in \Go{en-eq-340-18}{(18)} is the determinant of the product of the two matrices
\[\EqKey{en-eq-340-19}\begin{matrix} \alpha_1^{i_1}, & \alpha_1^{i_2}, & \cdots, & \alpha_1^{i_{\nu}} \\ \alpha_2^{i_1}, & \alpha_2^{i_2}, & \cdots, & \alpha_2^{i_{\nu}} \\ \hdotsfor{4} \\ \alpha_n^{i_1}, & \alpha_n^{i_2}, & \cdots, & \alpha_n^{i_{\nu}} \end{matrix}\quad \begin{matrix} \alpha_1^{k_1}, & \alpha_1^{k_2}, & \cdots, & \alpha_1^{k_{\nu}} \\ \alpha_2^{k_1}, & \alpha_2^{k_2}, & \cdots, & \alpha_2^{k_{\nu}} \\ \hdotsfor{4} \\ \alpha_n^{k_1}, & \alpha_n^{k_2}, & \cdots, & \alpha_n^{k_{\nu}} \end{matrix}.\tag{19}\]
By rule \Go{en-eq-213-19}{(19)}, \Go{en-f-FR1-65}{p. 65}, we can represent this determinant as a sum \(\sum A^{(i)}A^{(k)}\) of \(\binom{n}{\nu}\) terms, taken over the pairs of corresponding determinants of the two matrices \Go{en-eq-340-19}{(19)}. But these latter determinants are minors of the determinant \Go{en-eq-329-2}{(2)}. Thus if \(\nu>r\) they all vanish, so that the rank of the determinant \Go{en-eq-331-4}{(4)} can be no greater than the number \(r\) of distinct roots of equation \Go{en-eq-335-11}{(11)}. On the other hand, the determinant of the product of the matrix
\[\EqKey{en-eq-340-20}\begin{matrix} 1, & \alpha_1, & \alpha_1^{2}, & \cdots, & \alpha_1^{r-1} \\ 1, & \alpha_2, & \alpha_2^{2}, & \cdots, & \alpha_2^{r-1} \\ \hdotsfor{5} \\ 1, & \alpha_n, & \alpha_n^{2}, & \cdots, & \alpha_n^{r-1} \end{matrix}\tag{20}\]
by itself is the minor of order \(r\)
\[\EqKey{en-eq-340-21}\begin{vmatrix} p_0, & p_1, & p_2, & \cdots, & p_{r-1} \\ p_1, & p_2, & p_3, & \cdots, & p_r \\ \hdotsfor{5} \\ p_{r-1}, & p_r, & p_{r+1}, & \cdots, & p_{2r-2} \end{vmatrix}\tag{21}\]
of the determinant \Go{en-eq-331-4}{(4)}, and by rule \Go{en-eq-213-19}{(19)}, \Go{en-f-FR1-65}{p. 65}, it is the sum of the squares of all \(\binom{n}{r}\) determinants of order \(r\) of the matrix \Go{en-eq-340-20}{(20)}. Among them we have the determinant \Go{en-eq-339-17}{(17)} itself. Thus the determinant \Go{en-eq-340-21}{(21)} is different from \(0\), and this proves the theorem on the rank of the determinant \Go{en-eq-331-4}{(4)}.

\NFolio{FR1}{113}\Head{\SecKey{1.4-s5}\HeadMark{1.4-h341}{§ 5. Resultant and Elimination}§ 5. Resultant and Elimination.}
Suppose we are given two functions
\[\EqKey{en-eq-342-1}\left\{\begin{aligned} f(x)&=a_0x^{n}+a_1x^{n-1}+\cdots+a_n,\\ g(x)&=b_0x^{m}+b_1x^{m-1}+\cdots+b_m \end{aligned}\right.\tag{1}\]
of degrees \(n\) and \(m\) with roots \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) and \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_m\), respectively. We assume that \(n\geqq m\). The product of all \(m\cdot n\) differences \((\alpha_i-\beta_k)\) multiplied by the factor \(a_0^{m}b_0^{n}\) is called the ``\emph{resultant}'' of the two functions \Go{en-eq-342-1}{(1)} or of the two equations \(f(x)=0\), \(g(x)=0\). We denote it by \(R\):
\[\EqKey{en-eq-342-2}R=a_0^{m}b_0^{n}\prod_{i,k}(\alpha_i-\beta_k).\tag{2}\]
Using the decompositions of the two functions \Go{en-eq-342-1}{(1)} into linear factors we can put it in either of the two forms
\[\EqKey{en-eq-342-3}R=a_0^{m}\prod_{i=1}^{n}g(\alpha_i)=(-1)^{mn}b_0^{n}\prod_{k=1}^{m}f(\beta_k),\tag{3}\]
which show it to be a symmetric polynomial in the \(\alpha_i\) with highest term \(a_0^{m}b_0^{n}\alpha_1^{m}\alpha_2^{m}\cdots\alpha_n^{m}\) and at the same time a symmetric polynomial in the \(\beta_k\) with highest term \((-1)^{mn}b_0^{n}a_0^{m}\beta_1^{n}\beta_2^{n}\cdots\beta_m^{n}\). Thus in view of the factor \(a_0^{m}b_0^{n}\) introduced on the right in \Go{en-eq-342-2}{(2)}, the discussion of \Go{en-1.4-s3}{§ 3}, \Go{en-f-FR1-104}{pp. 104} ff., gives us the theorem: \emph{The resultant of the two functions \Go{en-eq-342-1}{(1)} can be represented as an integral polynomial in the coefficients \(a\) and \(b\); it is homogeneous of degree \(m\) in \(a_0\), \(a_1\), \(\cdots\), \(a_n\) and at the same time of degree \(n\) in \(b_0\), \(b_1\), \(\cdots\), \(b_m\), and in particular it contains the two terms}
\[\EqKey{en-eq-342-4}R=a_n^{m}b_0^{n}+(-1)^{mn}a_0^{m}b_m^{n}+\cdots.\tag{4}\]
If we multiply the \((m+n)\) roots \(\alpha\), \(\beta\) by the common factor \(\sigma\), the product in \Go{en-eq-342-2}{(2)} acquires the factor \(\sigma^{mn}\). In view of the degree of the elementary functions in the roots it follows that \emph{the resultant \(R\) is isobaric of weight \(m\cdot n\) in the coefficients \(a\) and \(b\) taken together.} In passing, on comparing the first representation \Go{en-eq-342-3}{(3)} of \(R\) with equation \Go{en-eq-337-15}{(15)}, \Go{en-f-FR1-111}{p. 111}, for the discriminant \(D\) of \(f(x)\), we conclude \emph{that the following relation holds between the resultant \(R\) of \(f(x)\) and its derivative \(f'(x)\) and the discriminant \(D\) of the function \(f(x)\):}
\[R=(-1)^{1/2\,n(n-1)}a_0\cdot D.\tag{5}\]

From \Go{en-eq-342-2}{(2)} we have the theorem: \emph{The resultant \(R\) vanishes if and only if the two equations \(f(x)=0\) and \(g(x)=0\) have at least one root in common; thus the vanishing of the resultant \(R\) characterizes the case in which the two functions \Go{en-eq-342-1}{(1)} are not coprime.} By \Go{en-eq-342-4}{(4)} the resultant has neither \(a_0\) nor \(b_0\) as a factor. Now if \NFolio{FR1}{114}\(R\) were reducible, at least one of its irreducible factors would have to vanish if, for example, \(\alpha_1=\beta_1\). On reintroducing the \(\alpha\) and \(\beta\) we should find this factor divisible by \((\alpha_1-\beta_1)\), and thus, by symmetry, it would contain all the factors \((\alpha_i-\beta_k)\). \emph{The resultant is therefore an irreducible function of the \((m+n+2)\) arguments \(a\), \(b\).}

If we multiply equation \Go{en-eq-342-2}{(2)} by the equation
\[1=\left(\frac{a_n}{a_0}\right)^{m}\left(\frac{b_m}{b_0}\right)^{n}\frac{1}{(\alpha_1\alpha_2\cdots\alpha_n)^{m}(\beta_1\beta_2\cdots\beta_m)^{n}}\]
and change the sign of every factor in the product \(\Pi\), the result takes the form
\[R=(-1)^{mn}a_n^{m}b_m^{n}\prod_{i,k}\left(\frac{1}{\alpha_i}-\frac{1}{\beta_k}\right).\]
From this, as for the discriminant (\Go{en-f-FR1-111}{p. 111}), we have the theorem: \emph{Apart from the factor \((-1)^{mn}\), the expression for the resultant in terms of the \(a\) and \(b\) remains unchanged if we replace the index \(i\) of each argument \(a\) by \((n-i)\) and the index \(k\) of each \(b\) by \((m-k)\).} Take as an example the case \(n=3\), \(m=2\), where from either of the forms \Go{en-eq-342-3}{(3)} we readily find
\[\left\{\begin{aligned} R&=a_0^{2}b_2^{3}+a_3^{2}b_0^{3}-(a_0a_1b_2^{2}+a_3a_2b_0^{2})b_1+a_0a_3b_1(3b_0b_2-b_1^{2})\\ &\quad+(a_0a_2b_2+a_3a_1b_0)(b_1^{2}-2b_0b_2)+(a_1^{2}b_2+a_2^{2}b_0-a_1a_2b_1)b_0b_2 \end{aligned}\right.,\tag{6}\]
an expression that confirms the preceding statements.

Apply the division process of \Go{en-f-FR1-13}{pp. 13} ff. to the functions \(f(x)\) and \(g(x)\) until we come to a remainder independent of \(x\). This last remainder is a rational function \(F(a_i,b_k)\) of the coefficients \(a\) and \(b\) with rational numerical coefficients and vanishes if \(f(x)\) and \(g(x)\) are not coprime. It is easy to conclude from this \emph{that the last remainder \(F(a_i,b_k)\) must contain the resultant \(R\) as an irreducible factor.} Thus, for example, in the case \(m=2\), \(n=2\) we find
\[F(a_i,b_k)=\frac{b_0}{(a_0b_1-a_1b_0)^{2}}[(a_0b_2-a_2b_0)^{2}+(a_1b_0-a_0b_1)(a_1b_2-a_2b_1)]\]
where inside the square brackets we do indeed have the resultant of the two functions of degree two calculated earlier on \Go{en-f-FR1-15}{p. 15}.

In the original sense of the term one would think of the ``\emph{elimination}'' of \(x\) from the two equations \(f(x)=0\), \(g(x)=0\) as follows. From the first equation we calculate \(x\), say as the root \(\alpha_1\), and substitute this value \(\alpha_1\) for \(x\) in the second equation. To make the result \(g(\alpha_1)=0\) a polynomial in the coefficients \(a\) we multiply by
\[a_0^{m}g(\alpha_2)g(\alpha_3)\cdots g(\alpha_n)\]
thus arriving at the equation \(R=0\). Accordingly we say \emph{that the equation \(R=0\) formed by equating the resultant to zero is the result of eliminating \(x\) from the two equations \(f(x)=0\), \(g(x)=0\).}

\NFolio{FR1}{115}We arrive at a remarkable representation of the resultant by a determinant of order \(n\) in the following way. By \(f_0(x)\), \(f_1(x)\), \(\cdots\), \(f_n(x)\) we mean the \((n+1)\) functions
\[\EqKey{en-eq-347-7}f_k(x)=a_0x^{k}+a_1x^{k-1}+\cdots+a_k,\quad k=0,1,\cdots,n\tag{7}\]
and likewise by \(g_0(x)\), \(g_1(x)\), \(\cdots\), \(g_m(x)\) the \((m+1)\) functions
\[g_k(x)=b_0x^{k}+b_1x^{k-1}+\cdots+b_k,\quad k=0,1,\cdots,m\tag{8}\]
so that \(f_n(x)\) and \(g_m(x)\) are identical with \(f(x)\) and \(g(x)\). Then we have
\[\begin{aligned} f(x)&=x^{k}f_{n-k}(x)+a_{n-k+1}x^{k-1}+\cdots+a_{n-1}x+a_n,\\ g(x)&=x^{k}g_{m-k}(x)+b_{m-k+1}x^{k-1}+\cdots+b_{m-1}x+b_m. \end{aligned}\]
Thus for \(k=1,\penalty300 2,\penalty300 \cdots,\penalty300 m\) the expressions
\[\EqKey{en-eq-347-9}\begin{aligned} h_k(x)&=g(x)f_{n-k}(x)-f(x)g_{m-k}(x)\\ &=c_{1k}x^{n-1}+c_{2k}x^{n-2}+\cdots+c_{nk} \end{aligned}\tag{9}\]
give us \(m\) polynomials of degree \((n-1)\) whose coefficients \(c\) are homogeneous and bilinear in the two sets of quantities \(a_0\), \(a_1\), \(\cdots\), \(a_n\) and \(b_0\), \(b_1\), \(\cdots\), \(b_m\), with integer coefficients\Fn{That is, the \(c\) are homogeneous and linear both in the set of \(a\) and in the \(b\); the only nonzero coefficients occurring in the expressions for the \(c\) in terms of the \(a\) and \(b\) are \(+1\) or \(-1\).}. If we give the variable \(x\) the weight 1, the functions \(f_{n-k}(x)\) and \(g_{m-k}(x)\) become isobaric of weights \((n-k)\) and \((m-k)\) respectively, where we can include \(f(x)\) and \(g(x)\) as \(f_n(x)\) and \(g_m(x)\). The function \(h_k(x)\) becomes isobaric of weight \((m+n-k)\), and so each coefficient \(c_{ik}\) proves to be isobaric of weight \((m+i-k)\) in the \(a\) and \(b\).

If \(n>m\), we add \((n-m)\) further functions
\[h_k(x)=c_{1k}x^{n-1}+c_{2k}x^{n-2}+\cdots+c_{nk},\quad k=m+1,m+2,\cdots,n\tag{10}\]
which we define by
\[\EqKey{en-eq-348-11}h_{m+1}(x)=x^{n-m-1}g(x),\quad h_{m+2}(x)=x^{n-m-2}g(x),\cdots,h_n(x)=g(x).\tag{11}\]
Thus the coefficients \(c\) of these functions, so far as they do not vanish, are simply the coefficients \(b\) of \(g(x)\). Since these \(h_k(x)\) too have weight \((m+n-k)\) in \(a\), \(b\), \(x\), the theorem that the expression for \(c_{ik}\) in the \(a\), \(b\) is isobaric of weight \((m+i-k)\) holds generally for all \(n\) functions \(h_k(x)\).

By \Go{en-eq-347-9}{(9)} and \Go{en-eq-348-11}{(11)} the greatest common divisor of \(f(x)\) and \(g(x)\) is a common divisor of all \(n\) functions \(h_k(x)\). Conversely, from the equations
\[h_m(x)=g(x)f_{n-m}(x)-b_0f(x),\quad h_n(x)=g(x)\]
which hold for \(n>m\), it follows that
\[b_0f(x)=h_n(x)f_{n-m}(x)-h_m(x),\quad g(x)=h_n(x)\tag{12}\]
\NFolio{FR1}{116}so that the greatest common divisor of all the functions \(h_k(x)\) is also a common divisor of \(f(x)\) and \(g(x)\). But in the case \(n=m\) we readily verify the equations
\[\EqKey{en-eq-349-13}\left\{\begin{array}{lll} a_0g(x)&-\;b_0f(x)&=h_n(x),\\ a_1g(x)&-\;b_1f(x)&=h_{n-1}(x)-xh_n(x),\\ a_2g(x)&-\;b_2f(x)&=h_{n-2}(x)-xh_{n-1}(x),\\ \hdotsfor{3}\\ a_{n-1}g(x)&-\;b_{n-1}f(x)&=h_1(x)-xh_2(x),\\ a_ng(x)&-\;b_nf(x)&=-xh_1(x). \end{array}\right.\tag{13}\]
If the \(a\) are proportional to the \(b\), the functions \(f(x)\) and \(g(x)\) are identical apart from a factor independent of \(x\) and all the functions \(h\) vanish identically. Let us exclude this case for the present. Then, to take just one example, the function \(h_n(x)\) certainly does not vanish identically. Among the equations \Go{en-eq-349-13}{(13)} there are now at least two that we can solve together for \(f(x)\) and \(g(x)\). From these representations of \(f(x)\) and \(g(x)\) it then follows that here too the greatest common divisor of the \(n\) functions \(h(x)\) divides both \(f(x)\) and \(g(x)\). Thus we have the theorem: \emph{If for the present we exclude the case of two functions identical apart from a constant factor, the greatest common divisor of \(f(x)\) and \(g(x)\) is always also the greatest common divisor of the \(n\) functions \(h(x)\).}

If the functions \(f(x)\) and \(g(x)\) are not coprime, the \(n\) homogeneous linear equations in \(x^{n-1}\), \(x^{n-2}\), \(\cdots\), \(x\), \(x^{0}=1\)
\[c_{1k}x^{n-1}+c_{2k}x^{n-2}+c_{3k}x^{n-3}+\cdots+c_{nk}=0,\quad k=1,2,\cdots,n\tag{14}\]
are all satisfied by a system of quantities \(x^{n-1}\), \(x^{n-2}\), \(\cdots\), 1, not all zero. By \Go{en-f-FR1-80}{p. 80} the following determinant then vanishes:
\[\EqKey{en-eq-350-15}C=\begin{vmatrix} c_{11},&c_{21},&\cdots,&c_{n1}\\ c_{12},&c_{22},&\cdots,&c_{n2}\\ \hdotsfor{4}\\ c_{1n},&c_{2n},&\cdots,&c_{nn} \end{vmatrix}=\sum\pm c_{i_1,1}c_{i_2,2}\cdots c_{i_n,n}.\tag{15}\]
Now \(c_{i1}\), \(c_{i2}\), \(\cdots\), \(c_{im}\) are homogeneous and bilinear in the \(a\), \(b\), while \(c_{i,m+1}\), \(\cdots\), \(c_{in}\) are linear and homogeneous in the \(b\) alone; hence \(C\) is homogeneous of degree \(m\) in the \(a\) and homogeneous of degree \(n\) in the \(b\). The weight of \(c_{ik}\) in the \(a\), \(b\) was \((m+i-k)\). Thus the weight of each term of the sum \Go{en-eq-350-15}{(15)} is
\[\sum_{\nu=1}^{n}(m+i_{\nu}-\nu)=mn\]
where the value \(mn\) of the sum follows from the fact that \(i_1\), \(i_2\), \(\cdots\), \(i_n\) form a permutation of the numbers 1, 2, \(\cdots\), \(n\). Accordingly the determinant \(C\) has weight \(mn\) in the \(a\), \(b\). As a function of the \(a\), \(b\) the determinant \(C\) cannot vanish identically. For in that case it would vanish identically even if we put, for example,
\[a_1=a_2=\cdots=a_{n-1}=0,\quad b_1=b_2=\cdots=b_{m-1}=0.\]
\NFolio{FR1}{117}But for the particular functions \(f(x)\) and \(g(x)\) that result we find, if \(n>m\),
\[\begin{array}{lllll} c_{kk}&=a_0b_m,&c_{n-m+k,k}&=-a_nb_0&\text{for }\;k\leqq m,\\ c_{k-m,k}&=b_0,&c_{kk}&=b_m&\text{for }\;k>m, \end{array}\]
while all the other \(c\) vanish. In the case \(n=m\) only the \(n\) terms \(c_{kk}\) are different from 0\Fn{For the moment we are excluding the case in which \(f(x)\) and \(g(x)\) differ only by a constant factor.} and all are equal to \((a_0b_n-a_nb_0)\). If we actually write out these determinants, we find that the following terms do indeed occur in \(C\):
\[\EqKey{en-eq-350-16}C=a_0^{m}b_m^{n}+(-1)^{mn}a_n^{m}b_0^{n}+\cdots.\tag{16}\]
Thus the determinant \(C\) represents a function of the \(a\), \(b\) that does not vanish identically and agrees in degree and weight with the resultant \(R\). But since \(C\) vanishes if \(f(x)\) and \(g(x)\) have a root in common, on introducing the \(\alpha_i\), \(\beta_k\) we find by the familiar argument that \(C\) contains the resultant as a factor. Thus it is identical with \(R\) apart from a multiplicative constant. But this constant, as equations \Go{en-eq-342-4}{(4)} and \Go{en-eq-350-16}{(16)} show, equals \((-1)^{mn}\): \emph{We can represent the resultant \(R\) in the form \((-1)^{mn}C\) as a determinant of order \(n\)}\Fn{We should have found \(R=C\) directly if we had used the product \(\Pi(\beta_k-\alpha_i)\) in the definition \Go{en-eq-342-2}{(2)}.}.

In the following arguments we may in all cases use the determinant \(C\) directly as the resultant \(R\).

We can considerably sharpen the theorem that \(R\) vanishes if \(f(x)\) and \(g(x)\) are not coprime. For we have the theorem: \emph{The determinant \(R\) of order \(n\) has rank \(r\) if the functions \(f(x)\) and \(g(x)\) have a greatest common divisor \(\chi(x)\) of degree \((n-r)\).} To begin with, the theorem is obvious in the two extreme cases \(r=n\) and \(r=0\). In the first case \(f(x)\) and \(g(x)\) are coprime, and we do indeed have \(R\neq 0\). But if \(n-r=n\), then \(f(x)\) and \(g(x)\) are equal apart from a constant factor, and all the \(c_{ik}\) vanish, that is, the rank of the determinant \(R\) is 0. We therefore assume that we have a divisor \(\chi(x)\) of degree \((n-r)\) with \(r\) one of the numbers 1, 2, \(\cdots\), \(n-1\).

By \Go{en-f-FR1-79}{pp. 79} ff. we can always satisfy a system of homogeneous linear equations in \(\nu\) unknowns by a system of values of these unknowns, not all zero, if the number of equations is \(<\nu\). But if this number is equal to \(\nu\), we can do so if and only if the determinant of the system of equations vanishes. We can therefore give \((r+1)\) numbers \(\lambda_1\), \(\lambda_2\), \(\cdots\), \(\lambda_{r+1}\), not all zero, for which the \(r\) equations hold:
\[\EqKey{en-eq-353-17}\left\{\begin{array}{l} c_{11}\lambda_1+c_{12}\lambda_2+\cdots+c_{1,r+1}\lambda_{r+1}=0,\\ c_{21}\lambda_1+c_{22}\lambda_2+\cdots+c_{2,r+1}\lambda_{r+1}=0,\\ \hdotsfor{1}\\ c_{r1}\lambda_1+c_{r2}\lambda_2+\cdots+c_{r,r+1}\lambda_{r+1}=0. \end{array}\right.\tag{17}\]
\NFolio{FR1}{118}Thus the function
\[\lambda_1h_1(x)+\lambda_2h_2(x)+\cdots+\lambda_{r+1}h_{r+1}(x)\]
formed with these \(\lambda\) falls short of degree \((n-r)\) and hence, since it is divisible by the function \(\chi(x)\) of degree \((n-r)\), must vanish identically. Thus the \((n-r)\) further equations also hold:
\[\EqKey{en-eq-353-18}\left\{\begin{array}{llll} c_{r+1,1}\lambda_1&+\;c_{r+1,2}\lambda_2&+\cdots+c_{r+1,r+1}\lambda_{r+1}&=0,\\ \hdotsfor{4}\\ c_{n1}\lambda_1&+\;c_{n2}\lambda_2&+\cdots+c_{n,r+1}\lambda_{r+1}&=0. \end{array}\right.\tag{18}\]
Any \((r+1)\) of the equations \Go{en-eq-353-17}{(17)}, \Go{en-eq-353-18}{(18)} are thus satisfied by the \((r+1)\) numbers \(\lambda\), not all zero, so that the determinant of these \((r+1)\) equations vanishes. Hence all the determinants of order \((r+1)\) of the matrix
\[\begin{array}{llll} c_{11},&c_{21},&\cdots,&c_{n1}\\ c_{12},&c_{22},&\cdots,&c_{n2}\\ \hdotsfor{4}\\ c_{1,r+1},&c_{2,r+1},&\cdots,&c_{n,r+1} \end{array}\tag{19}\]
vanish. The same argument applies to every matrix consisting of any \((r+1)\) rows of the determinant \Go{en-eq-350-15}{(15)}. Thus the rank of the determinant \Go{en-eq-350-15}{(15)} is at most \(r\).

We now assume that the rank of the determinant \(C\) is equal to \(r\). Proceeding much as before, we can then give \((r+1)\) numbers \(\mu_n\), \(\mu_{n-1}\), \(\cdots\), \(\mu_{n-r}\), not all zero, for which
\[\EqKey{en-eq-354-20}\mu_nh_n(x)+\mu_{n-1}h_{n-1}(x)+\cdots+\mu_{n-r}h_{n-r}(x)\tag{20}\]
vanishes identically. For by the theorem following \Go{en-eq-259-8}{(8)}, \Go{en-f-FR1-81}{p. 81}, we can solve the \(n\) equations
\[\left\{\begin{array}{l} \mu_nc_{1n}+\mu_{n-1}c_{1,n-1}+\cdots+\mu_{n-r}c_{1,n-r}=0,\\ \mu_nc_{2n}+\mu_{n-1}c_{2,n-1}+\cdots+\mu_{n-r}c_{2,n-r}=0,\\ \hdotsfor{1}\\ \mu_nc_{nn}+\mu_{n-1}c_{n,n-1}+\cdots+\mu_{n-r}c_{n,n-r}=0 \end{array}\right.\tag{21}\]
with \((r+1)\) numbers \(\mu\) not all zero, since the rank of this system of equations is \(<r+1\). Now substitute in the identically vanishing function \Go{en-eq-354-20}{(20)} the expressions \Go{en-eq-348-11}{(11)} and \Go{en-eq-347-9}{(9)} for the \(h(x)\) in terms of \(f(x)\) and \(g(x)\) and collect the terms containing the factor \(f(x)\) and likewise the terms containing \(g(x)\). We arrive at an identity
\[\EqKey{en-eq-354-22}g(x)\varphi(x)=f(x)\psi(x).\tag{22}\]
Now at least one nonvanishing number \(\mu\) must occur with an index \(\leqq m\), from which it follows that \(n-r\leqq m\). For if there were no such number, only equations \Go{en-eq-348-11}{(11)} would enter into the formation of \NFolio{FR1}{119}\Go{en-eq-354-22}{(22)}. Then \(\psi(x)\) would vanish identically, and thus \(\varphi(x)\) too would have to vanish identically. But this is not the case, since \(\varphi(x)\) would be formed from the remaining numbers \(\mu\) in the form
\[\varphi(x)=\mu_n+\mu_{n-1}x+\mu_{n-2}x^{2}+\cdots.\]
Thus equations \Go{en-eq-347-9}{(9)} also come into play, and we have
\[\psi(x)=\mu_mg_0(x)+\mu_{m-1}g_1(x)+\cdots+\mu_{n-r}g_{m-n+r}(x)\]
where not all the \(\mu\) vanish. If \(\psi(x)\) vanished identically, the functions \(g_{m-n+r}(x)\), \(\cdots\), \(g_0(x)\) would be linearly dependent in the sense of \Go{en-f-FR1-72}{p. 72}, which is not the case, since the determinant of their coefficients equals \(b_0^{m-n+r+1}\) and thus differs from 0. Hence \(\psi(x)\) is a function of degree at most \((m-n+r)\) that does not vanish identically, and from \Go{en-eq-354-22}{(22)} we find that \(\varphi(x)\) is a function of degree at most \(r\) that does not vanish identically. Now \(g(x)\varphi(x)\) is divisible by \(f(x)\). Thus \(f(x)\) and \(g(x)\) have a common divisor of degree at least \((n-r)\). But even the greatest common divisor of \(f(x)\) and \(g(x)\) can be of no higher degree, since otherwise by the part of our theorem already proved the rank of \(C\) would be less than \(r\). This completes the proof of the theorem.

From the preceding discussion we get a representation of the greatest common divisor \(\chi(x)\) of \(f(x)\) and \(g(x)\), which is uniquely determined apart from a constant factor. At all events the matrix formed by the last \(r\) rows of \Go{en-eq-350-15}{(15)} has rank \(r\). For if it did not have rank \(r\), we could give \(r\) numbers \(\mu_n\), \(\mu_{n-1}\), \(\cdots\), \(\mu_{n-r+1}\), not all zero, for which the function
\[\mu_nh_n(x)+\mu_{n-1}h_{n-1}(x)+\cdots+\mu_{n-r+1}h_{n-r+1}(x)\]
vanishes identically. Then, as we can prove in exactly the same way as above, \(f(x)\) and \(g(x)\) would have a common divisor of degree at least \((n-r+1)\), whereas \(\chi(x)\) has degree \((n-r)\). It is also easy to show that the determinants of order \(r\) in the matrix in question
\[\EqKey{en-eq-355-23}\begin{array}{llll} c_{1,n-r+1},&c_{2,n-r+1},&\cdots,&c_{n,n-r+1},\\ \hdotsfor{4}\\ c_{1,n-1},&c_{2,n-1},&\cdots,&c_{n,n-1},\\ c_{1,n},&c_{2,n},&\cdots,&c_{n,n}, \end{array}\tag{23}\]
that consist of the first \((r-1)\) columns and any one of the following \((n-r+1)\) columns cannot all vanish. For we can give a system of \(r\) numbers \(\varkappa_1\), \(\varkappa_2\), \(\cdots\), \(\varkappa_r\), not all zero, satisfying the first \((r-1)\) equations of the following system:
\[\EqKey{en-eq-355-24}\varkappa_1c_{i,n-r+1}+\cdots+\varkappa_{r-1}c_{i,n-1}+\varkappa_rc_{i,n}=0,\quad i=1,2,\cdots,n.\tag{24}\]
Now if all those \((n-r+1)\) determinants vanished, these numbers \(\varkappa\) would satisfy the remaining equations \Go{en-eq-355-24}{(24)} as well; but then by \Go{en-f-FR1-80}{pp. 80} ff. the rank of the matrix \Go{en-eq-355-23}{(23)} would necessarily be \(<r\). \NFolio{FR1}{120}We now have the simple theorem: \emph{The determinant of order \(r\)}
\[\EqKey{en-eq-355-25}\chi(x)=\begin{vmatrix} c_{1,n-r+1},&c_{2,n-r+1},&\cdots,&c_{r-1,n-r+1},&h_{n-r+1}(x)\\ \hdotsfor{5}\\ c_{1,n-1},&c_{2,n-1},&\cdots,&c_{r-1,n-1},&h_{n-1}(x)\\ c_{1,n},&c_{2,n},&\cdots,&c_{r-1,n},&h_n(x) \end{vmatrix}\tag{25}\]
\emph{gives the greatest common divisor \(\chi(x)\) of \(f(x)\) and \(g(x)\).} For if we expand this determinant by the elements of the last column and then arrange in descending powers of \(x\), all the terms with the powers \(x^{n-1}\), \(x^{n-2}\), \(\cdots\), \(x^{n-r+1}\) drop out at once, since their coefficients are determinants with two equal columns each. But the succeeding terms do not all vanish, for their coefficients are the \((n-r+1)\) determinants of the matrix \Go{en-eq-355-23}{(23)} that we have just considered. Thus the determinant \Go{en-eq-355-25}{(25)} represents a function of degree at most \((n-r)\) that does not vanish identically. But since \(h_{n-r+1}(x)\), \(\cdots\), \(h_{n-1}(x)\), \(h_n(x)\) and hence also the determinant \Go{en-eq-355-25}{(25)} are divisible by \(\chi(x)\), the determinant itself is simply equal to \(\chi(x)\).

The first \((m-n+r)\) rows of the determinant \Go{en-eq-355-25}{(25)} are homogeneous and bilinear in the two sets of coefficients \(a\), \(b\), while the last \((n-m)\) rows no longer contain the \(a\) and are homogeneous and linear in the \(b\) alone. \emph{Thus the coefficients of \(\chi(x)\) are homogeneous of degree \((m-n+r)\) in \(a_0\), \(a_1\), \(\cdots\), \(a_n\) and homogeneous of degree \(r\) in \(b_0\), \(b_1\), \(\cdots\), \(b_m\). Moreover, these expressions have only integer numerical coefficients.} The weight of \(c_{ik}\) in the \(a\), \(b\) is \((m+i-k)\). Not only are the \(c_{ik}\) isobaric, but if we give the variable \(x\) the weight 1, the functions \(h_k(x)\) too become isobaric of weight
\[m+n-k=m+r-k+(n-r).\]
Thus the individual term of the determinant \Go{en-eq-355-25}{(25)}
\[\pm c_{1,n-r+k_1}c_{2,n-r+k_2}\cdots c_{r-1,n-r+k_{r-1}}h_{n-r+k_r}\]
has weight
\[n-r+\sum_{i=1}^{r}[m+i-(n-r+k_i)].\]
Since \(k_1\), \(k_2\), \(\cdots\), \(k_r\) are the numbers 1, 2, \(\cdots\), \(r\) in some order, this weight works out to
\[\EqKey{en-eq-356-26}n-r+rm-r(n-r).\tag{26}\]
\emph{Thus in \(a\), \(b\), \(x\) the function \(\chi(x)\) is isobaric of the weight given in \Go{en-eq-356-26}{(26)}.} If as above (\Go{en-f-FR1-11}{pp. 11} ff.) we call the degree \((n-r)\) of \(\chi(x)\) simply \(\nu\), we can combine the last two theorems as follows: \emph{The greatest common divisor of the functions \(f(x)\) and \(g(x)\) represented in \Go{en-eq-355-25}{(25)} is of degree \(\nu\) in \(x\), homogeneous of degree \((m-\nu)\) in the \(a\) and homogeneous} \NFolio{FR1}{121}\emph{of degree \((n-\nu)\) in the \(b\); but in the \(a\), \(b\), \(x\) the divisor \(\chi(x)\) is isobaric of weight \(\nu+(m-\nu)(n-\nu)\).} In the extreme case \(\nu=0\), \(\chi(x)\) gives the resultant \(C=(-1)^{mn}R\); in the other extreme case \(\nu=m\), for \(n>m\), the only case to consider here, we simply have \(\chi(x)=b_0^{n-m-1}g(x)\).

In particular, if \(\nu=1\) and hence \(r=n-1\), that is, if the functions \(f(x)\) and \(g(x)\) have a greatest common divisor of degree one, we calculate it in the form
\[\chi(x)=C_{n,1}x+C_{n-1,1}\tag{27}\]
where \(C_{n-1,1}\) and \(C_{n,1}\) are the minors of \(C\) belonging to the elements \(c_{n-1,1}\) and \(c_{n,1}\). The two equations \(f(x)=0\), \(g(x)=0\) then have
\[x=-\frac{C_{n-1,1}}{C_{n,1}}\tag{28}\]
as their only common solution.

\Head{\SecKey{1.4-s6}\HeadMark{1.4-h358}{§ 6. Elimination in Two Variables}§ 6. Elimination in Two Variables.}
Let us add one more application of the developments in \Go{en-1.4-s5}{§ 5}. A fuller treatment that takes the subject further belongs to projective geometry. Let two polynomials in two variables be given,
\[\EqKey{en-eq-359-1}f(x,y)=\sum_{i,k}a_{ik}x^{i}y^{k},\quad g(x,y)=\sum_{i,k}b_{ik}x^{i}y^{k}\tag{1}\]
whose degrees in the variables \(x\), \(y\) we denote by \(n\) and \(m\), respectively. We are concerned with the number of common solutions \(x\), \(y\) of the two equations \(f(x,y)=0\) and \(g(x,y)=0\) and with finding these solutions. If the two functions \(f(x,y)\) and \(g(x,y)\) have a common divisor (cf. \Go{en-f-FR1-45}{p. 45}), then each of the infinitely many pairs \(x\), \(y\) that make the divisor vanish\Fn{Even if the divisor depends on only one of the two variables, there are infinitely many such pairs \(x\), \(y\), since in this case the other variable can still be chosen freely.} is a solution of both equations \(f(x,y)=0\) and \(g(x,y)=0\). We will therefore leave out the common divisor, that is, we assume the functions \Go{en-eq-359-1}{(1)} are coprime. Then by \Go{en-f-FR1-47}{p. 47} there are two polynomials \(F(x,y)\), \(G(x,y)\) that together with the given functions \Go{en-eq-359-1}{(1)} satisfy an equation
\[F(x,y)f(x,y)+G(x,y)g(x,y)=\varphi(y)\tag{2}\]
identically, where \(\varphi(y)\) is a polynomial in \(y\) alone that does not vanish identically. Thus each common solution \(x\), \(y\) of the two equations \(f(x,y)=0\), \(g(x,y)=0\) contains a value of \(y\) that satisfies the equation \(\varphi(y)=0\). Similarly, the values of \(x\) in question satisfy an equation \(\psi(x)=0\) that is not an identity, \emph{so that under our assumption that \(f(x,y)\), \(g(x,y)\) are coprime, the two equations can in any case have only finitely many common solutions.}

\NFolio{FR1}{122}If we make a linear substitution
\[\EqKey{en-eq-360-3}x=\alpha x'+\beta y',\quad y=\gamma x'+\delta y',\quad \alpha\delta-\beta\gamma\neq 0\tag{3}\]
with nonvanishing determinant \((\alpha\delta-\beta\gamma)\), the functions \Go{en-eq-359-1}{(1)} go over into functions of \(x'\), \(y'\) that are again coprime. From the common solutions of the two corresponding equations we can simply use \Go{en-eq-360-3}{(3)} to calculate those of \(f(x,y)=0\) and \(g(x,y)=0\). The coefficients of \(x'^{n}\) and \(x'^{m}\) in the new functions are, respectively,
\[a'_{n,0}=\sum_{i,k}a_{ik}\alpha^{i}\gamma^{k},\quad b'_{m,0}=\sum_{i,k}b_{ik}\alpha^{i}\gamma^{k}\]
where the sums extend over the terms of highest degree, that is, of degrees \(n\) and \(m\), respectively, in the expressions \Go{en-eq-359-1}{(1)}. Since such terms actually occur, the right sides of the last two equations are polynomials in \(\alpha\) and \(\gamma\) that do not vanish identically. By a theorem on \Go{en-f-FR1-96}{p. 96} we can choose \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) so that none of \(a'_{n,0}\), \(b'_{m,0}\) and \(\alpha\delta-\beta\gamma\) vanishes. Under these circumstances we lose no generality in our argument if we assume from the outset that the expressions for the functions \Go{en-eq-359-1}{(1)} contain highest terms in \(x\) of the form \(a_0x^{n}\) and \(b_0x^{m}\) with nonzero constant coefficients.

If we arrange the functions \Go{en-eq-359-1}{(1)} in descending powers of \(x\), let them take the forms
\[\EqKey{en-eq-361-4}\left\{\begin{aligned} f(x,y)&=a_0x^{n}+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n,\\ g(x,y)&=b_0x^{m}+b_1x^{m-1}+b_2x^{m-2}+\cdots+b_m, \end{aligned}\right.\tag{4}\]
where \(a_0\), \(b_0\) are nonzero constants and \(a_i\), \(b_k\) are polynomials in \(y\) of degrees at most \(i\) and \(k\), respectively. The resultant \(R\) of the two functions \Go{en-eq-361-4}{(4)}, considered as functions of \(x\), has weight \(mn\) in \(a_i\), \(b_k\) and thus in this case is a polynomial in \(y\) of degree at most \(mn\). If the two equations \(f(x,y)=0\), \(g(x,y)=0\) both hold for a given pair of values \(x\), \(y\), eliminating \(x\) from them gives the equation \(R(y)=0\) for \(y\), of degree at most \(mn\). Conversely, if \(y\) is a value satisfying the equation \(R(y)=0\), substituting this value of \(y\) into \(f(x,y)=0\), \(g(x,y)=0\) gives two equations in \(x\) with at least one common root \(x\).

First, \(R(y)\) cannot vanish identically, for otherwise our two equations would have infinitely many solutions \(x\), \(y\). By reversing the order of the rows of the determinant given for \(R\) in \Go{en-eq-350-15}{(15)} on \Go{en-f-FR1-116}{p. 116}, we write the equation \(R(y)=0\) in the form
\[R=\begin{vmatrix} c_{1n},&c_{2n},&\cdots,&c_{nn}\\ c_{1,n-1},&c_{2,n-1},&\cdots,&c_{n,n-1}\\ \hdotsfor{4}\\ c_{11},&c_{21},&\cdots,&c_{n1} \end{vmatrix}=0.\tag{5}\]
\NFolio{FR1}{123}By \Go{en-f-FR1-117}{p. 117} the criterion for the two functions \(f(x,y_0)\) and \(g(x,y_0)\) to have a greatest common divisor of degree \(\nu=n-r\) at a given solution \(y_0\) of this equation is that the determinant \(R\) have rank \(r\) and, in particular, that the principal minor of \(r\) rows satisfy
\[\EqKey{en-eq-362-6}M=\begin{vmatrix} c_{1n},&c_{2n},&\cdots,&c_{rn}\\ c_{1,n-1},&c_{2,n-1},&\cdots,&c_{r,n-1}\\ \hdotsfor{4}\\ c_{1,n-r+1},&&\cdots,&c_{r,n-r+1} \end{vmatrix}\neq 0\tag{6}\]
when \(y_0\) is substituted for \(y\). Now follow \Go{en-eq-224-2}{(2)} on \Go{en-f-FR1-68}{p. 68} and border the minor \(M\) with the first \(r\) elements of the \((r+i)\)th row of \(R\) and the first \(r\) elements of the \((r+k)\)th column, putting \(c_{r+k,n-r-i+1}\) in the last position. This gives a determinant of \((r+1)\) rows, which we may denote by \(d_{ik}\). It vanishes at \(y_0\) and so as a function of \(y\) has the divisor \((y-y_0)\). We take the \((n-r)^{2}=\nu^{2}\) determinants \(d_{ik}\) of this kind as the entries of a new determinant of \(\nu\) rows,
\[D=\begin{vmatrix} d_{11},&d_{12},&\cdots,&d_{1\nu}\\ d_{21},&d_{22},&\cdots,&d_{2\nu}\\ \hdotsfor{4}\\ d_{\nu1},&d_{\nu2},&\cdots,&d_{\nu\nu} \end{vmatrix}\]
and by \Go{en-eq-224-4}{(4)} on \Go{en-f-FR1-68}{p. 68} express it in terms of the determinant \(R\) and the minor \(M\) as
\[D=R\cdot M^{\nu-1}.\]
Now by \Go{en-eq-362-6}{(6)} the function \(M\) of \(y\) does not have the factor \((y-y_0)\), while \(D\) contains this factor to at least the \(\nu\)th power. We therefore have the theorem: \emph{If for the roots \(y_0\) of the equation \(R(y)=0\) the two functions \(f(x,y_0)\), \(g(x,y_0)\) of \(x\) have a greatest common factor of degree \(\nu\), then \(y_0\) is a root of multiplicity at least \(\nu\) of the equation \(R(y)=0\).} Accordingly, if we count only the distinct solutions of the equations \(f(x,y)=0\), \(g(x,y)=0\), at most \(\nu\) have second coordinate \(y_0\). We get the maximum \(\nu\) when that common factor of degree \(\nu\) has all its roots distinct.

Now the degree of \(R(y)\) in \(y\) is at most \(mn\). Thus, in agreement with a general theorem of \Sp{Bézout}, we are led to conclude \emph{that the number of common solutions \(x\), \(y\) of the equations \(f(x,y)=0\), \(g(x,y)=0\) of degrees \(n\) and \(m\), respectively, is at most \(mn\).} Beyond this, we do not intend to treat the subject exhaustively here.

\selectlanguage{english}\frenchspacing
\UnitStart{1.5}{PART ONE, CHAPTER 5}{1.5. Linear Transformations}
\Source{Braunschweig: Vieweg, 1924, pp.~124--162}
\PaperTitle{\NFolio{FR1}{124}Chapter Five.\NL Linear Transformations.}
\Head{\SecKey{1.5-s1}\HeadMark{1.5-h364}{§ 1. Invariants of Binary Forms}§ 1. Invariants of Binary Forms.}
When we set out to solve an algebraic equation \(f(x)=0\) of degree \(n\) in one unknown, it is natural to try to simplify the problem by introducing in place of \(x\) a linear function
\[\EqKey{en-eq-365-1}x=\frac{\alpha x'+\beta}{\gamma x'+\delta},\quad \alpha\delta-\beta\gamma\neq 0\tag{1}\]
of a new unknown \(x'\), with nonvanishing determinant \(s=\alpha\delta-\beta\gamma\). The product of \(f(x)\) and \((\gamma x'+\delta)^{n}\) then becomes a polynomial in \(x'\) of degree at most \(n\),
\[(\gamma x'+\delta)^{n}f(x)=\varphi(x').\]
If \(\gamma\) is different from 0, we find
\[\varphi\left(-\frac{\delta}{\gamma}\right)=(-1)^{n}\frac{a_0s^{n}}{\gamma^{n}}\]
so \(x'=-\frac{\delta}{\gamma}\) is in any case no root of \(\varphi(x')\). From each root \(x_0'\) of the function \(\varphi(x')\), which may be easier to handle, we can then find a corresponding root \(x_0\) of \(f(x)\) by \Go{en-eq-365-1}{(1)}. The transformation of \(f(x)\) by such a \emph{linear substitution} \Go{en-eq-365-1}{(1)} applied to \(x\), or for short the ``\emph{linear transformation}'' of \(f(x)\), therefore matters for solving algebraic equations. We must accordingly acquaint ourselves with some principles of the ``algebra of linear transformations.''

To avoid repeatedly adding factors to clear any denominators that may arise, we use \emph{homogeneous variables}, replacing \(x\) by the quotient \(\frac{x}{y}\) of two variables. Multiplying \(f\left(\frac{x}{y}\right)\) by the additional factor \(y^{n}\) then gives a \emph{binary form of degree \(n\)},
\[\EqKey{en-eq-366-2}f(x,y)=a_0x^{n}+a_1x^{n-1}y+a_2x^{n-2}y^{2}+\cdots+a_ny^{n}\tag{2}\]
and to transform this form we must use in place of \Go{en-eq-365-1}{(1)} the \emph{homogeneous linear substitution}
\[\EqKey{en-eq-366-3}x=\alpha x'+\beta y',\quad y=\gamma x'+\delta y',\quad s=\alpha\delta-\beta\gamma\neq 0\tag{3}\]
with nonvanishing determinant of substitution \(s\).

\NFolio{FR1}{125}Let the transformed form
\[\EqKey{en-eq-367-4}f(x,y)=f(\alpha x'+\beta y',\quad\gamma x'+\delta y')=\varphi(x',y')\tag{4}\]
take, after we arrange its terms, the form
\[\varphi(x',y')=a_0'x'^{n}+a_1'x'^{n-1}y'+a_2'x'^{n-2}y'^{2}+\cdots+a_n'y'^{n}.\tag{5}\]
The following theorem is clear: \emph{The coefficients \(a_i'\) of the transformed form \(\varphi(x',y')\) are polynomials with integer coefficients in the original coefficients \(a_i\) and in \(\alpha\), \(\beta\), \(\gamma\), \(\delta\). They are homogeneous and linear in \(a_i\) and homogeneous of degree \(n\) in \(\alpha\), \(\beta\), \(\gamma\), \(\delta\).} We can readily describe the expressions for \(a_i'\) more precisely with the help of the partial derivatives of \(f(x,y)\). From \Go{en-eq-129-3}{(3)} on \Go{en-f-FR1-39}{p. 39} we find
\[f(\alpha x'+\beta y',\gamma x'+\delta y')=\sum_{\mu,\nu}\frac{\beta^{\mu}\delta^{\nu}y'^{\mu+\nu}}{\mu!\,\nu!}D_{\mu,\nu}f(\alpha x',\gamma x'),\quad \mu+\nu\leqq n.\]
Put \(\mu+\nu=i\) and note that the \(i\)th-order partial derivative \(D_{\mu,\nu}f(x,y)\) is homogeneous of degree \((n-i)\). We can therefore write
\[f(\alpha x'+\beta y',\gamma x'+\delta y')=\sum_{i=0}^{n}\left[x'^{n-i}y'^{i}\sum_{\nu=0}^{i}\frac{\beta^{i-\nu}\delta^{\nu}}{(i-\nu)!\,\nu!}D_{i-\nu,\nu}f(\alpha,\gamma)\right]\]
so that for the coefficient \(a_i'\) of the transformed form we get
\[a_i'=\sum_{\nu=0}^{i}\frac{\beta^{i-\nu}\delta^{\nu}}{(i-\nu)!\,\nu!}D_{i-\nu,\nu}f(\alpha,\gamma).\tag{6}\]
In particular we find
\[\EqKey{en-eq-367-7}a_0'=f(\alpha,\gamma),\quad a_1'=\beta D_{10}f(\alpha,\gamma)+\delta D_{01}f(\alpha,\gamma),\cdots.\tag{7}\]

To adapt the decomposition
\[f(x,y)=a_0(x-\alpha_1y)(x-\alpha_2y)\cdots(x-\alpha_ny)\]
of the form \Go{en-eq-366-2}{(2)} into linear factors to homogeneous notation, we also write each root as a quotient \(\alpha_i=\frac{x_i}{y_i}\) and call the pair \((x_i,y_i)\) a \emph{root} of the form \(f(x,y)\) or of the equation \(f(x,y)=0\). Here the two quantities \(x_i\), \(y_i\) in each root may be replaced by proportional quantities. The form then decomposes as
\[\EqKey{en-eq-368-8}f(x,y)=A(xy_1-yx_1)(xy_2-yx_2)\cdots(xy_n-yx_n)\tag{8}\]
with multiplier \(A\) given by
\[A=\frac{a_0}{y_1y_2\cdots y_n}.\tag{9}\]

For the roots \((x_i',y_i')\), by \Go{en-eq-366-3}{(3)} we have
\[\EqKey{en-eq-369-10}x_i=\alpha x_i'+\beta y_i',\quad y_i=\gamma x_i'+\delta y_i'.\tag{10}\]
\NFolio{FR1}{126}We call pairs of variables subjected to the same linear substitution ``\emph{cogredient}.'' Thus the \(n\) pairs \(x_i\), \(y_i\) are cogredient with one another and with the pair \(x\), \(y\). In accordance with equation \Go{en-eq-368-8}{(8)}, the decomposition of the transformed form \(\varphi(x',y')\) into factors is
\[\EqKey{en-eq-369-11}\varphi(x',y')=A'(x'y_1'-y'x_1')(x'y_2'-y'x_2')\cdots(x'y_n'-y'x_n')\tag{11}\]
with multiplier \(A'\) given by
\[A'=\frac{a_0'}{y_1'y_2'\cdots y_n'}.\tag{12}\]

By \Go{en-eq-366-3}{(3)} and \Go{en-eq-369-10}{(10)}, each transformed linear factor is related to the original by the equation
\[xy_i-yx_i=s(x'y_i'-y'x_i').\tag{13}\]
That is, the original factor equals the product of the transformed factor and the determinant of substitution \(s\). From \Go{en-eq-368-8}{(8)} and \Go{en-eq-369-11}{(11)} it follows that
\[A'f(x,y)=s^{n}A\varphi(x',y')\]
so by \Go{en-eq-367-4}{(4)} we get the relation \(A'=s^{n}A\), or in full
\[\EqKey{en-eq-370-14}s^{n}a_0y_1'y_2'\cdots y_n'=a_0'y_1y_2\cdots y_n.\tag{14}\]
It can also be derived easily from the first equation in \Go{en-eq-367-7}{(7)}.

For the two cogredient pairs of quantities \(x_i\), \(y_i\) and \(x_k\), \(y_k\) we have
\[\EqKey{en-eq-371-15}x_iy_k-y_ix_k=s(x_i'y_k'-y_i'x_k').\tag{15}\]
For the two-term expression \((x_iy_k-y_ix_k)\) it follows \emph{that the transformed expression is the product of the original expression and the power \((-1)\) of the determinant of substitution \(s\).} This gives a fundamental property of the discriminant \(D\) of the form \(f(x,y)\). First, for the product of differences \(P\) defined by \Go{en-eq-329-1}{(1)} on \Go{en-f-FR1-108}{p. 108} we have
\[(y_1y_2\cdots y_n)^{n-1}P=\prod_{i<k}(x_iy_k-y_ix_k)\]
where the product extends over all \(\frac{1}{2}n(n-1)\) two-term expressions with \(i<k\). If \(P'\) is the product of differences for the transformed form, again as defined by \Go{en-eq-329-1}{(1)} on \Go{en-f-FR1-108}{p. 108}, we likewise have
\[(y_1'y_2'\cdots y_n')^{n-1}P'=\prod_{i<k}(x_i'y_k'-y_i'x_k').\]
Dividing this equation by the preceding one gives, by \Go{en-eq-370-14}{(14)} and \Go{en-eq-371-15}{(15)},
\[\left(\frac{a_0'}{a_0s^{n}}\right)^{n-1}\frac{P'}{P}=s^{-1/2\,n(n-1)}.\]
If, following \Go{en-eq-335-12}{(12)} on \Go{en-f-FR1-110}{p. 110}, we introduce the discriminants of the original and the transformed forms,
\[D=D(a_0,a_1,\cdots,a_n),\quad D'=D(a_0',a_1',\cdots,a_n')\]
then we find
\[\EqKey{en-eq-371-16}D(a_0',a_1',\cdots,a_n')=s^{n(n-1)}D(a_0,a_1,\cdots,a_n)\tag{16}\]
\NFolio{FR1}{127}and thus have the theorem: \emph{The discriminant of the transformed form is equal to the discriminant of the original form multiplied by the \(n(n-1)\)th power of the determinant of substitution \(s\).}

If \(g(x,y)\) is a second form in the same variables \(x\), \(y\),
\[g(x,y)=b_0x^{m}+b_1x^{m-1}y+b_2x^{m-2}y^{2}+\cdots+b_my^{m}\tag{17}\]
let it go over into \(\psi(x',y')=b_0'x'^{m}+\cdots\) under substitution \Go{en-eq-366-3}{(3)}. In place of the roots of the function \(g(x,1)\) denoted by \(\beta_k\) on \Go{en-f-FR1-113}{p. 113} ff., we have to use \(m\) pairs of values \((\xi_k,\eta_k)\), putting \(\beta_k=\frac{\xi_k}{\eta_k}\). In accordance with equation \Go{en-eq-370-14}{(14)} we then have
\[\EqKey{en-eq-372-18}b_0s^{m}\eta_1'\eta_2'\cdots\eta_m'=b_0'\eta_1\eta_2\cdots\eta_m\tag{18}\]
for \(\eta_k\) and the transformed values \(\eta_k'\). But for any pair of indices \(i\), \(k\) we again have the relation
\[x_i\eta_k-y_i\xi_k=s(x_i'\eta_k'-y_i'\xi_k')\tag{19}\]
so, with \(i\) running through the indices 1, 2, \(\cdots\), \(n\) and \(k\) through 1, 2, \(\cdots\), \(m\), we have the equation
\[\EqKey{en-eq-372-20}\prod_{i,k}(x_i\eta_k-y_i\xi_k)=s^{mn}\prod_{i,k}(x_i'\eta_k'-y_i'\xi_k').\tag{20}\]
For the resultants defined according to \Go{en-eq-342-2}{(2)} on \Go{en-f-FR1-113}{p. 113},
\[R=R(a_0,a_1,\cdots|b_0,b_1,\cdots),\quad R'=R(a_0',a_1',\cdots|b_0',b_1',\cdots)\]
of the two original forms \(f(x,y)\), \(g(x,y)\) and of the two transformed forms \(\varphi(x',y')\), \(\psi(x',y')\), respectively, we then have the equations
\[\begin{aligned} (y_1y_2\cdots y_n)^{m}(\eta_1\eta_2\cdots\eta_m)^{n}R&=a_0^{m}b_0^{n}\prod_{i,k}(x_i\eta_k-y_i\xi_k),\\ (y_1'y_2'\cdots y_n')^{m}(\eta_1'\eta_2'\cdots\eta_m')^{n}R'&=a_0'^{m}b_0'^{n}\prod_{i,k}(x_i'\eta_k'-y_i'\xi_k'), \end{aligned}\]
from which by division, using \Go{en-eq-370-14}{(14)}, \Go{en-eq-372-18}{(18)} and \Go{en-eq-372-20}{(20)}, we find
\[\EqKey{en-eq-372-21}R(a_0',a_1',\cdots|b_0',b_1',\cdots)=s^{mn}R(a_0,a_1,\cdots|b_0,b_1,\cdots).\tag{21}\]
We therefore have the theorem: \emph{The resultant of the two transformed forms, or in short the ``transformed resultant,'' is equal to the original resultant multiplied by the \(mn\)th power of the determinant of substitution \(s\).}

This leads to the following definition: \emph{A function \(J(a_0,\penalty300 a_1,\penalty300 \cdots,\penalty300 a_n)\) of the coefficients of the binary form \(f(x,y)\) is called an ``invariant'' of this form if it satisfies the equation}
\[\EqKey{en-eq-373-22}J(a_0',a_1',\cdots,a_n')=s^{\lambda}J(a_0,a_1,\cdots,a_n)\tag{22}\]
\emph{that is, if the function evaluated on the coefficients of the transformed form agrees}\Fn{Recall that equality of two functions means identity.} \emph{with the original function multiplied by a} \NFolio{FR1}{128}\emph{power of the determinant of substitution \(s\). The exponent \(\lambda\) of \(s\) is called the weight of the invariant.} The discriminant \(D\) is a polynomial invariant of weight \(n(n-1)\). For \(n\geqq 4\), the expression
\[\frac{x_iy_k-y_ix_k}{x_iy_l-y_ix_l}:\frac{x_my_k-y_mx_k}{x_my_l-y_mx_l}=\frac{\alpha_i-\alpha_k}{\alpha_i-\alpha_l}:\frac{\alpha_m-\alpha_k}{\alpha_m-\alpha_l}\tag{23}\]
with any four distinct indices \(i\), \(k\), \(l\), \(m\), a so-called ``\emph{cross-ratio},'' gives one of the simplest ``\emph{irrational invariants}'' of weight 0. Invariants of weight 0 are also called ``\emph{absolute invariants}'' in general.

If we make the particular substitution \(x=\alpha x'\), \(y=\alpha y'\), \Go{en-eq-373-22}{(22)} gives
\[J(\alpha^{n}a_0,\alpha^{n}a_1,\cdots,\alpha^{n}a_n)=\alpha^{2\lambda}J(a_0,a_1,\cdots,a_n).\]
It follows that \emph{a polynomial invariant is homogeneous of degree \(\mu\) in \(a_0\), \(a_1\), \(\cdots\), \(a_n\), where}
\[\EqKey{en-eq-374-24}\mu n=2\lambda,\tag{24}\]
\emph{so that \(2\lambda\) is a positive integer and divisible by \(n\).} If we next make the substitution \(x=x'\), \(y=\delta y'\), then \Go{en-eq-373-22}{(22)} gives
\[J(a_0,\delta a_1,\delta^{2}a_2,\cdots,\delta^{n}a_n)=\delta^{\lambda}J(a_0,a_1,\cdots,a_n).\]
Thus we have the further theorem: \emph{A polynomial invariant is isobaric as a function of \(a_0\), \(a_1\), \(\cdots\), \(a_n\) and as such also has weight \(\lambda\), so that \(\lambda\) is a positive integer.} From \(x=y'\), \(y=x'\) it follows that
\[\EqKey{en-eq-374-25}J(a_n,a_{n-1},\cdots,a_0)=(-1)^{\lambda}J(a_0,a_1,\cdots,a_n).\tag{25}\]
\emph{A polynomial invariant remains unchanged or changes sign when we interchange \(a_i\) and \(a_{n-i}\), according as its weight is even or odd.} We reserve further theorems along these lines for later.

If we have two or more binary forms \(f(x,y)\), \(g(x,y)\), \(\cdots\) in the same variables \(x\), \(y\)\Fn{We can also start from forms \(f(x,y)\), \(g(\xi,\eta)\), \(\cdots\) in different pairs of variables, but then the pairs must be cogredient.}, we have the following definition: \emph{A function \(J(a_0,\penalty300 a_1,\penalty300 \cdots|b_0,\penalty300 b_1,\penalty300 \cdots)\) of the coefficients of the binary forms \(f(x,y)\), \(g(x,y)\), \(\cdots\) is called a ``simultaneous invariant'' of these forms if it satisfies the equation}
\[\EqKey{en-eq-375-26}J(a_0',a_1',\cdots|b_0',b_1',\cdots)=s^{\lambda}J(a_0,a_1,\cdots|b_0,b_1,\cdots)\tag{26}\]
\emph{that is, if the function evaluated on the coefficients of the transformed forms equals the original function multiplied by a power of the determinant of substitution \(s\). The exponent \(\lambda\) is called the weight of \(J\), and when \(\lambda=0\) we call \(J\) a ``simultaneous absolute invariant.''} The resultant \(R\) of the two forms \(f(x,y)\), \(g(x,y)\) is a simultaneous invariant of weight \(mn\).

In the case of a polynomial invariant, replace the original coefficients on the right of \Go{en-eq-375-26}{(26)} with their homogeneous linear expressions \NFolio{FR1}{129}in the transformed coefficients. Then each component of \(s^{\lambda}J\) that is homogeneous in each of the individual systems \(a_0,\penalty300 a_1,\penalty300 \cdots|b_0,\penalty300 b_1,\penalty300 \cdots\) goes over into a corresponding expression on the left of \Go{en-eq-375-26}{(26)}. Each such component is therefore itself an invariant. So for simultaneous polynomial invariants we lose no generality by assuming \emph{that they are homogeneous in the coefficients of each of the underlying forms.}

Let us for the moment denote the degrees of the underlying forms \(f(x,y)\), \(g(x,y)\), \(\cdots\) by \(n_1\), \(n_2\), \(\cdots\). Let a given polynomial invariant be homogeneous in the coefficients of the forms with degrees \(\mu_1\), \(\mu_2\), \(\cdots\). Then as above we have the theorem: \emph{The degrees \(n_1\), \(n_2\), \(\cdots\) of the forms, the degrees \(\mu_1\), \(\mu_2\), \(\cdots\) of the invariant and its weight \(\lambda\) satisfy the relation}
\[\mu_1n_1+\mu_2n_2+\cdots=2\lambda.\tag{27}\]
It is just as easy to see that \emph{a simultaneous polynomial invariant also has weight \(\lambda\) as a function of all the coefficients \(a_i\), \(b_k\), \(\cdots\) taken together, so \(\lambda\) is a positive integer.} The theorem corresponding to equation \Go{en-eq-374-25}{(25)} is also easy to establish.

\Head{\SecKey{1.5-s2}\HeadMark{1.5-h378}{§ 2. Covariants of Binary Forms}§ 2. Covariants of Binary Forms.}
The notion of an invariant admits an important generalization. Let a single binary form \(f(x,y)\) of degree \(n\) again be given to start with. We form a function \(K\) homogeneous of degree \(\nu\) in \(x\), \(y\), or else homogeneous of degrees \(\nu\), \(\nu'\), \(\cdots\) in several cogredient pairs of variables, \(x\) and \(y\), \(\xi\) and \(\eta\), \(\cdots\). In either case its coefficients are polynomials homogeneous of degree \(\mu\) in \(a_0\), \(a_1\), \(\cdots\), \(a_n\). \emph{We call such a function a ``polynomial covariant,'' or for short a ``covariant,'' of the form \(f(x,y)\) if it satisfies the equation}
\[\EqKey{en-eq-379-1}K(x',y'|\xi',\eta'|\cdots|a_0',a_1',\cdots,a_n')=s^{\lambda}K(x,y|\xi,\eta|\cdots|a_0,a_1,\cdots,a_n)\tag{1}\]
\emph{that is, if the function evaluated on the transformed pairs of variables and the coefficients of the transformed form \(\varphi(x'\,y')\) agrees up to the factor \(s^{\lambda}\) with the function evaluated on the original pairs and the coefficients of \(f(x,y)\).} We can at once extend this definition to ``\emph{simultaneous covariants}'' of several forms \(f(x,y)\), \(g(x,y)\), \(\cdots\). These must be polynomials homogeneous in the coefficients of each form and, as in \Go{en-eq-379-1}{(1)}, must satisfy the condition
\[\begin{aligned} &K(x',y'|\xi',\eta'|\cdots|a_0',a_1',\cdots|b_0',b_1',\cdots|\cdots)\\ &=s^{\lambda}K(x,y|\xi,\eta|\cdots|a_0,a_1,\cdots|b_0,b_1,\cdots|\cdots). \end{aligned}\tag{2}\]
The exponent \(\lambda\) is again called the \emph{weight} of the covariant.

Let the forms \(f(x,y)\), \(g(x,y)\), \(\cdots\) have degrees \(n_1\), \(n_2\), \(\cdots\), and let \(K\) have degrees \(\mu_1\), \(\mu_2\), \(\cdots\) in the coefficients of these forms and degrees \(\nu\), \(\nu'\), \(\cdots\) in the pairs of variables. Then, as on \Go{en-f-FR1-128}{p. 128}, \NFolio{FR1}{130}substituting \(x=\alpha x'\), \(y=\alpha y'\) shows \emph{that these degrees and the weight of the simultaneous covariant satisfy the relation}
\[\EqKey{en-eq-380-3}\mu_1n_1+\mu_2n_2+\cdots=2\lambda+\nu+\nu'+\cdots.\tag{3}\]
To draw a corresponding conclusion from the substitution \(x=x'\), \(y=\delta y'\), we give the first variable of each pair weight 0 and the second weight \(-1\). We then have the theorem: \emph{The weight \(\lambda\) of the simultaneous covariant is also its weight as a function of all its arguments taken together.} From the substitution \(x=y'\), \(y=x'\) we finally deduce
\[\EqKey{en-eq-380-4}\begin{aligned} K(y,x|\eta,\xi|\cdots|a_{n_1},a_{n_1-1},\cdots|b_{n_2},b_{n_2-1},\cdots|\cdots)&\\ =(-1)^{\lambda}K(x,y|\xi,\eta|\cdots|a_0,a_1,\cdots|b_0,b_1,\cdots|\cdots).& \end{aligned}.\tag{4}\]
The case of a single given form is always included here. The given forms are themselves covariants of weight 0. The invariants considered in \Go{en-1.5-s1}{§ 1} are likewise included when \(\nu=0\), \(\nu'=0\), \(\cdots\).

Important examples of covariants are the \emph{polars} of the form \(f(x,y)\), which we mentioned on \Go{en-f-FR1-41}{p. 41}. If as before \(x\), \(y\) and \(\xi\), \(\eta\) are cogredient and \(t\) is a new variable, the substitution takes \(x+t\xi\), \(y+t\eta\) into \(x'+t\xi'\), \(y'+t\eta'\), so from \Go{en-eq-367-4}{(4)} on \Go{en-f-FR1-125}{p. 125} we get
\[f(x+t\xi,y+t\eta)=\varphi(x'+t\xi',y'+t\eta').\]
Expanding both sides by Taylor's formula \Go{en-eq-129-3}{(3)} on \Go{en-f-FR1-39}{p. 39} gives
\[\sum_{\mu,\nu}t^{\mu+\nu}\frac{\xi^{\mu}\eta^{\nu}}{\mu!\,\nu!}D_{\mu,\nu}f(x,y)=\sum_{\mu,\nu}t^{\mu+\nu}\frac{\xi'^{\mu}\eta'^{\nu}}{\mu!\,\nu!}D_{\mu,\nu}\varphi(x',y'),\quad \mu+\nu\leqq n.\]
Arranging the two sides in descending powers of \(t\) and equating the two coefficients of \(t^{k}\) gives
\[\EqKey{en-eq-381-5}\sum_{\nu=0}^{k}\frac{\xi^{k-\nu}\eta^{\nu}}{(k-\nu)!\,\nu!}D_{k-\nu,\nu}f(x,y)=\sum_{\nu=0}^{k}\frac{\xi'^{k-\nu}\eta'^{\nu}}{(k-\nu)!\,\nu!}D_{k-\nu,\nu}\varphi(x'\,y').\tag{5}\]
The expression on the left is called \emph{the \(k\)th polar of the form \(f(x,y)\)}, with the proviso that we may include a numerical factor\Fn{Cf. \Go{en-f-FR1-41}{p. 41} and equation \Go{en-eq-138-14}{(14)} on \Go{en-f-FR1-42}{p. 42}.}. Equation \Go{en-eq-381-5}{(5)} then expresses the following theorem: \emph{The \(k\)th polar of the form \(f(x,y)\) of degree \(n\) is a covariant}
\[\EqKey{en-eq-381-6}K(x,y|\xi,\eta|a_0,a_1,\cdots,a_n)=\sum_{\nu=0}^{k}\frac{\xi^{k-\nu}\eta^{\nu}}{(k-\nu)!\,\nu!}D_{k-\nu,\nu}f(x,y)\tag{6}\]
\emph{of degree \((n-k)\) in \(x\), \(y\), of degree \(k\) in \(\xi\), \(\eta\), linear in \(a_0\), \(a_1\), \(\cdots\), \(a_n\), and finally of weight 0.} In the two extreme cases \(k=0\) and \(k=n\) we recover the forms \(f(x,y)\) and \(f(\xi,\eta)\).

\NFolio{FR1}{131}If we abbreviate the second-order partial derivatives of the forms \(f(x,y)\) and \(\varphi(x',y')\) with respect to their arguments by \(f''_{xx}\), \(f''_{xy}\), \(\cdots\), \(\varphi''_{y'y'}\), then from \Go{en-eq-381-5}{(5)} for \(k=2\) we get
\[\EqKey{en-eq-382-7}f''_{xx}\xi^{2}+2f''_{xy}\xi\eta+f''_{yy}\eta^{2}=\varphi''_{x'x'}\xi'^{2}+2\varphi''_{x'y'}\xi'\eta'+\varphi''_{y'y'}\eta'^{2}.\tag{7}\]
If we take the left side of this equation as a quadratic form in \(\xi\), \(\eta\), our linear substitution takes it into the form on the right in the transformed variables \(\xi'\), \(\eta'\). The discriminant \(D\) of the quadratic form on the left in \Go{en-eq-382-7}{(7)}, calculated according to \Go{en-eq-335-13}{(13)} on \Go{en-f-FR1-110}{p. 110}, is by the theorem following equation \Go{en-eq-371-16}{(16)} on \Go{en-f-FR1-126}{p. 126} an invariant of weight 2. It still contains \(x\), \(y\) and therefore gives us a covariant \(K(x,\penalty300 y|a_0,\penalty300 a_1,\penalty300 \cdots,\penalty300 a_n)\) of the form \(f(x,y)\) of weight 2. If we remove the factor \(-4\) that occurs in both terms of \(D\), we arrive at a form \(H(x,y)\) that we can write as a determinant of two rows,
\[\EqKey{en-eq-382-8}H(x,y)=\begin{vmatrix} \frac{\partial^{2}f}{\partial x^{2}},&\frac{\partial^{2}f}{\partial x\partial y}\\[7pt] \frac{\partial^{2}f}{\partial y\partial x},&\frac{\partial^{2}f}{\partial y^{2}} \end{vmatrix}\tag{8}\]
and that after \Sp{Hesse} we call the ``\emph{Hessian determinant}'' of the form \(f(x,y)\). We record the theorem: \emph{The Hessian determinant \(H(x,y)\) of a binary form of degree \(n\) is a covariant of degree \((2n-4)\) in \(x\), \(y\), of degree 2 in the coefficients \(a_0\), \(a_1\), \(\cdots\), \(a_n\), and of weight 2.}

If \(f'_x\), \(f'_y\), \(\varphi'_{x'}\), \(\varphi'_{y'}\) are the first-order partial derivatives of \(f(x,y)\) and \(\varphi(x',y')\) with respect to their arguments, then from \Go{en-eq-381-5}{(5)} for \(k=1\) we get
\[f'_x\xi+f'_y\eta=\varphi'_{x'}\xi'+\varphi'_{y'}\eta'.\tag{9}\]
Likewise for a second form \(g(x,y)\) and its transformed form \(\psi(x',y')\) we get
\[g'_x\xi+g'_y\eta=\psi'_{x'}\xi'+\psi'_{y'}\eta'.\tag{10}\]
We view the left sides of these two equations as linear forms in \(\xi\), \(\eta\) that go over into the forms on the right under substitution \Go{en-eq-366-3}{(3)} on \Go{en-f-FR1-124}{p. 124} applied to \(\xi\), \(\eta\). The resultant \((f'_xg'_y-f'_yg'_x)\) of the two forms is by \Go{en-eq-372-21}{(21)} on \Go{en-f-FR1-127}{p. 127} an invariant of weight 1. Thus as a function of \(x\), \(y\) we get in
\[\EqKey{en-eq-383-11}Q(x,y)=\begin{vmatrix} \frac{\partial f}{\partial x},&\frac{\partial f}{\partial y}\\[7pt] \frac{\partial g}{\partial x},&\frac{\partial g}{\partial y} \end{vmatrix}\tag{11}\]
a covariant of \(f(x,y)\), \(g(x,y)\) called the ``\emph{Jacobian}'' of the forms \(f(x,y)\), \(g(x,y)\). If the degrees of these forms are again \(n_1\) and \(n_2\), we arrive at the theorem: \emph{The Jacobian \(Q(x,y)\) of the two forms \(f(x,y)\) and \(g(x,y)\) is a simultaneous covariant} \NFolio{FR1}{132}\emph{of degree \((n_1+n_2-2)\) in \(x\), \(y\), of degree one in the coefficients \(a_i\) and also in \(b_k\), and of weight \(\lambda=1\).}

We have used a principle for forming covariants that we should state a little more generally. Suppose we have already formed a system of covariants \(K_1\), \(K_2\), \(\cdots\) of weights \(\lambda_1\), \(\lambda_2\), \(\cdots\) for a number of given forms \(f(x,y)\), \(g(x,y)\), \(\cdots\). Then on transforming by substitution \Go{en-eq-366-3}{(3)} on \Go{en-f-FR1-124}{p. 124} we have the equations written briefly as
\[K_1'=s^{\lambda_1}K_1,\quad K_2'=s^{\lambda_2}K_2,\cdots.\tag{12}\]
If we now form a simultaneous covariant \(K\) of weight \(\lambda\) for the forms \(K_1\), \(K_2\), \(\cdots\) in their turn, we must bear in mind that the coefficients of each transformed covariant \(K_i'\) are the corresponding expressions in the coefficients of \(f(x,y)\), \(g(x,y)\), \(\cdots\) with the additional common factor \(s^{\lambda_i}\). Thus if \(K\) is homogeneous in the coefficients of \(K_1\), \(K_2\), \(\cdots\) with degrees \(\mu_1\), \(\mu_2\), \(\cdots\), \emph{then \(K\) is again a covariant of the original forms \(f(x,y)\), \(g(x,y)\), \(\cdots\), but as such it has weight}
\[\lambda+\mu_1\lambda_1+\mu_2\lambda_2+\cdots.\tag{13}\]

\Head{\SecKey{1.5-s3}\HeadMark{1.5-h385}{§ 3. The Binary Cubic Form as an Example}§ 3. The Binary Cubic Form as an Example.}
The binary cubic form provides the first instructive example of the general treatment in the two preceding sections. To simplify the equations we will set up, we write such a form with binomial coefficients (cf. \Go{en-f-FR1-30}{p. 30}),
\[\EqKey{en-eq-386-1}f(x,y)=a_0x^{3}+3a_1x^{2}y+3a_2xy^{2}+a_3y^{3}\tag{1}\]
and whenever an integer occurs as a common factor of the terms in an invariant or covariant we are forming, we will simply drop it. What matters here is essentially just the expressions in the variables \(x\), \(y\) and the coefficients \(a_0\), \(a_1\), \(a_2\), \(a_3\).

For example, in forming the \emph{Hessian form \(H(x,y)\)} belonging to \Go{en-eq-386-1}{(1)}, we remove the factor 6 that occurs in every element of the Hessian determinant of two rows \Go{en-eq-382-8}{(8)} on \Go{en-f-FR1-131}{p. 131} and find
\[\EqKey{en-eq-387-2}H(x,y)=\begin{vmatrix} a_0x+a_1y,&a_1x+a_2y\\ a_1x+a_2y,&a_2x+a_3y \end{vmatrix}\tag{2}\]
or, written out,
\[\EqKey{en-eq-387-3}H(x,y)=b_0x^{2}+b_1xy+b_2y^{2}\tag{3}\]
with the coefficients \(b\) given by
\[\EqKey{en-eq-387-4}b_0=a_0a_2-a_1^{2},\quad b_1=a_0a_3-a_1a_2,\quad b_2=a_1a_3-a_2^{2}.\tag{4}\]
Thus \(b_0\), \(b_1\), \(b_2\) are the three determinants of two rows of the matrix
\[\begin{array}{lll} a_0,&a_1,&a_2\\ a_1,&a_2,&a_3 \end{array}\]
\NFolio{FR1}{133}and accordingly satisfy the two equations (cf. \Go{en-f-FR1-53}{p. 53})
\[\EqKey{en-eq-387-5}b_0a_2-b_1a_1+b_2a_0=0,\quad b_0a_3-b_1a_2+b_2a_1=0.\tag{5}\]

By \Go{en-1.5-s2}{§ 2} the discriminant \(D=b_1^{2}-4b_0b_2\) of the form \Go{en-eq-387-3}{(3)} is an invariant
\[\EqKey{en-eq-388-6}D=(a_0a_3-a_1a_2)^{2}-4(a_0a_2-a_1^{2})(a_1a_3-a_2^{2})\tag{6}\]
of the cubic form \Go{en-eq-386-1}{(1)}. When multiplied by \(-27\), it gives the discriminant of the cubic form \Go{en-eq-386-1}{(1)} as defined according to \Go{en-eq-335-14}{(14)} on \Go{en-f-FR1-110}{p. 110}\Fn{In checking this, bear in mind that the form \Go{en-eq-386-1}{(1)} is written with binomial coefficients.}. It is therefore legitimate to use the invariant \(D\) given in \Go{en-eq-388-6}{(6)} directly as the \emph{discriminant of the cubic form} \Go{en-eq-386-1}{(1)}. The fact that the forms \Go{en-eq-386-1}{(1)} and \Go{en-eq-387-2}{(2)} have the same discriminant gives the theorem: \emph{The Hessian form \(H(x,y)\) is the square of a linear form if and only if the cubic form \Go{en-eq-386-1}{(1)} has at least two equal linear factors.}

A further covariant, by \Go{en-1.5-s2}{§ 2}, is the \emph{Jacobian} of the two forms \Go{en-eq-386-1}{(1)} and \Go{en-eq-387-3}{(3)}, which on removing the factor 3 has the form
\[Q(x,y)=\begin{vmatrix} a_0x^{2}+2a_1xy+a_2y^{2},&2b_0x+b_1y\\ a_1x^{2}+2a_2xy+a_3y^{2},&b_1x+2b_2y \end{vmatrix}\tag{7}\]
or, written out,
\[\EqKey{en-eq-389-8}Q(x,y)=c_0x^{3}+3c_1x^{2}y+3c_2xy^{2}+c_3y^{3}\tag{8}\]
with coefficients given by
\[\left\{\begin{aligned} c_0&=a_0^{2}a_3-3a_0a_1a_2+2a_1^{3},\\ c_1&=a_0a_1a_3-2a_0a_2^{2}+a_1^{2}a_2,\\ c_2&=-a_0a_2a_3+2a_1^{2}a_3-a_1a_2^{2},\\ c_3&=-a_0a_3^{2}+3a_1a_2a_3-2a_2^{3}. \end{aligned}\right.\tag{9}\]

The rules of \Go{en-1.5-s2}{§ 2} make it easy to determine the weights of \(H\), \(D\), \(Q\). If the form \(f(x,y)\) goes over into the form \(f'(x',y')\) on transformation by a linear substitution \Go{en-eq-366-3}{(3)} on \Go{en-f-FR1-124}{p. 124} with determinant \(s\), then for \(H'\), \(D'\) and \(Q'\) belonging to \(f'\) we have the equations
\[\EqKey{en-eq-390-10}f'=f,\quad H'=s^{2}H,\quad Q'=s^{3}Q,\quad D'=s^{6}D.\tag{10}\]

If \(H(x,y)\) vanishes identically but \(f(x,y)\) does not, then the cubic equation \(f(x,1)=0\) has three equal roots, or \(f(x,y)\) is the cube of a linear form, as is easy to prove. If \(D\) vanishes without \(H(x,y)\) vanishing identically, then the equation \(f(x,1)=0\) has a double root that can be calculated by a process of rational division. Let us therefore assume \(D\neq 0\) from now on. If \(b_0=0\), \(b_2=0\), then certainly \(b_1\neq 0\), so that \Go{en-eq-387-5}{(5)} gives \(a_1=0\), \(a_2=0\). \emph{If the Hessian form has the form \(H(x,y)=b_1xy\), then} \NFolio{FR1}{134}\emph{the given cubic form has the form \(f(x,y)=a_0x^{3}+a_3y^{3}\) and by introducing the new variables}
\[x'=\sqrt[3]{a_0}x,\quad y'=\sqrt[3]{a_3}y\]
\emph{we can turn it into the particularly simple form}
\[\EqKey{en-eq-391-11}f'(x',y')=x'^{3}+y'^{3}\tag{11}\]
\emph{that we call the ``canonical form'' of the binary cubic form.}

We have the theorem \emph{that if \(D\neq 0\), the canonical form \Go{en-eq-391-11}{(11)} can always be reached by a linear substitution.} We need only prove this when at least one of the quantities \(b_0\), \(b_2\) is different from 0. We assume \(b_0\neq 0\), since otherwise interchanging \(x\) with \(y\) and \(a_i\) with \(a_{3-i}\) brings us to this case. Now we introduce the new variables \(x'\), \(y'\) by
\[\EqKey{en-eq-392-12}x'=\alpha\left(b_0x+\frac{b_1-\sqrt{D}}{2}y\right),\quad y'=\delta\left(b_0x+\frac{b_1+\sqrt{D}}{2}y\right)\tag{12}\]
where we choose the square root \(\sqrt{D}\) of the discriminant arbitrarily but fix it once chosen, and where the factors \(\alpha\), \(\delta\) can still be chosen. By \Go{en-eq-392-12}{(12)} we have
\[\EqKey{en-eq-392-13}x'y'=\alpha\delta b_0H(x,y)\tag{13}\]
so that \(b_0'=0\), \(b_2'=0\) for the Hessian covariant of the transformed form and hence \(f'(x',y')=a_0'x'^{3}+a_3'y'^{3}\) for the transformed form itself. Choosing the factors \(\alpha\), \(\delta\) appropriately then gives the canonical form \Go{en-eq-391-11}{(11)} at once.

We first use rules \Go{en-eq-387-2}{(2)} ff. to calculate the covariants of the canonical form \Go{en-eq-391-11}{(11)} and find
\[H'(x',y')=x'y',\quad D'=1,\quad Q'(x',y')=x'^{3}-y'^{3}.\tag{14}\]
Thus the rules \Go{en-eq-390-10}{(10)} give us the equations
\[\EqKey{en-eq-393-15}x'^{3}+y'^{3}=f,\quad x'^{3}-y'^{3}=s^{3}Q,\quad x'y'=s^{2}H,\quad 1=s^{6}D.\tag{15}\]
If we solve substitution \Go{en-eq-392-12}{(12)} for \(x\) and \(y\) to put it in the form \Go{en-eq-366-3}{(3)} on \Go{en-f-FR1-124}{p. 124}, we find the expression
\[\EqKey{en-eq-393-16}s=\frac{1}{\alpha\delta b_0\sqrt{D}}.\tag{16}\]
for the determinant \(s\). Comparing equation \Go{en-eq-392-13}{(13)} with the third equation \Go{en-eq-393-15}{(15)} further gives
\[\alpha\delta b_0=s^{2}=\frac{1}{\alpha^{2}\delta^{2}b_0^{2}D},\quad \alpha^{3}\delta^{3}b_0^{3}D=1\]
so that by cubing \Go{en-eq-393-16}{(16)} we find
\[s^{3}=\frac{1}{\alpha^{3}\delta^{3}b_0^{3}D\sqrt{D}}=\frac{1}{\sqrt{D}}\tag{17}\]
\NFolio{FR1}{135}where \(\sqrt{D}\) has the same meaning as in \Go{en-eq-393-16}{(16)} and \Go{en-eq-392-12}{(12)}. Now from \Go{en-eq-393-15}{(15)} we also get
\[2x'^{3}=f+\frac{Q}{\sqrt{D}},\quad 2y'^{3}=f-\frac{Q}{\sqrt{D}}.\tag{18}\]
If we multiply these equations and use the last two equations \Go{en-eq-393-15}{(15)} to express \(4x'^{3}y'^{3}\) in terms of \(H\) and \(D\), we find that \emph{the cubic form \(f(x,y)\), its two covariants \(H(x,y)\), \(Q(x,y)\) and its discriminant \(D\) satisfy the identity}
\[\EqKey{en-eq-393-19}4H^{3}-Df^{2}+Q^{2}=0.\tag{19}\]

From \Go{en-eq-392-12}{(12)} we get
\[x'^{3}\pm y'^{3}=(\alpha^{3}\pm\delta^{3})b_0^{3}x^{3}+\cdots\]
and since by \Go{en-eq-393-15}{(15)} the forms \(f(x,y)\) and \(s^{3}Q\) must occur on the right, respectively, we find
\[\alpha^{3}+\delta^{3}=\frac{a_0}{b_0^{3}},\quad \alpha^{3}-\delta^{3}=\frac{c_0}{b_0^{3}\sqrt{D}}.\]
For \(\alpha\) and \(\delta\) we thus find the expressions
\[\EqKey{en-eq-394-20}\alpha=\frac{1}{b_0}\sqrt[3]{\frac{c_0+a_0\sqrt{D}}{2\sqrt{D}}},\quad \delta=\frac{1}{b_0}\sqrt[3]{\frac{-c_0+a_0\sqrt{D}}{2\sqrt{D}}}\tag{20}\]
where the cube roots may be chosen at will. Indeed multiplying \(x'\) and \(y'\) by third roots of unity does not destroy the canonical form \Go{en-eq-391-11}{(11)} of the binary cubic form.

The preceding developments already contain, in essence, the solution of the cubic equation or, what comes to the same thing, the decomposition of the cubic form into linear factors. If \(\varepsilon\) is the complex third root of unity \(\frac{-1+i\sqrt{3}}{2}\), we have the decomposition of the canonical form
\[f'(x',y')=\prod_{k=0}^{2}(\varepsilon^{k}x'+\varepsilon^{-k}y').\tag{21}\]
Thus from \Go{en-eq-392-12}{(12)} we get the decomposition of the original form
\[f(x,y)=\prod_{k=0}^{2}\left[\varepsilon^{k}\alpha\left(b_0x+\frac{b_1-\sqrt{D}}{2}y\right)+\varepsilon^{-k}\delta\left(b_0x+\frac{b_1+\sqrt{D}}{2}y\right)\right]\tag{22}\]
where \(\alpha\) and \(\delta\) are given by \Go{en-eq-394-20}{(20)}\Fn{Specialize the formulas in the text to the form
\[f(x,y)=x^{3}+pxy^{2}+qy^{3}\]
Here we have \(a_0=1\), \(b_0=\frac{1}{3}p\), \(b_1=q\), \(c_0=q\), \(D=q^{2}+\frac{4}{27}p^{3}\).}.

By going back to the canonical form \Go{en-eq-391-11}{(11)}, we can prove one more theorem, which we will have occasion to use later, about how to express all covariants of \(f(x,y)\). Let \(K(x,\penalty300 y|a_0,\penalty300 a_1,\penalty300 \cdots)\) be any covariant \NFolio{FR1}{136}of degree \(\mu\) in \(a_0\), \(a_1\), \(\cdots\), of degree \(\nu\) in \(x\), \(y\), and of weight \(\lambda\). By \Go{en-eq-380-3}{(3)} on \Go{en-f-FR1-130}{p. 130} we then have
\[\EqKey{en-eq-396-23}3\mu=2\lambda+\nu.\tag{23}\]
For the corresponding covariant \(K'\) of the canonical form \Go{en-eq-391-11}{(11)} we then have
\[\EqKey{en-eq-396-24}K'=K'(x',y')=s^{\lambda}K(x,y|a_0,a_1,\cdots).\tag{24}\]
Since the form \Go{en-eq-391-11}{(11)} no longer has indeterminate coefficients \(a_0'\), \(a_1'\), \(\cdots\), the coefficients of \(K'\) are constant and equal to the corresponding constant coefficients in the expression for \(K\) in \(a_0\), \(a_1\), \(\cdots\). In particular, if \(K\) is a polynomial with integer coefficients in its arguments \(x\), \(y\), \(a_0\), \(a_1\), \(\cdots\), then \(K'\) is a polynomial with integer coefficients in \(x'\), \(y'\).

\(K'\) is unchanged under the substitution \(x'=\varepsilon x''\), \(y'=\varepsilon^{2}y''\), which takes \(f'\) into itself and has \(s=1\). From this it follows easily that \(K'\) can have only terms with \((x'y')^{l}x'^{3m}\) or \((x'y')^{l}y'^{3m}\). When \(x'\) and \(y'\) are interchanged, \(K'\) picks up the factor \((-1)^{\lambda}\) by \Go{en-eq-380-4}{(4)} on \Go{en-f-FR1-130}{p. 130}. Thus \(K'\) has only terms with
\[(x'y')^{l}(x'^{3m}\pm y'^{3m})\]
where the upper or lower sign applies according as \(\lambda\) is even or odd. Now \((x'^{3m}+y'^{3m})\) is a symmetric polynomial with integer coefficients in \(x'^{3}\), \(y'^{3}\), while \((x'^{3m}-y'^{3m})\) is the product of such a function and \((x'^{3}-y'^{3})\). By \Go{en-f-FR1-107}{p. 107} a symmetric polynomial in \(x'^{3}\), \(y'^{3}\) with integer coefficients can be expressed as a polynomial with integer coefficients in \((x'y')^{3}\) and \((x'^{3}+y'^{3})\). Thus for even \(\lambda\) we have the expression
\[K'=\sum_{l,m}A_{l,m}(x'y')^{l}(x'^{3}+y'^{3})^{m}\tag{25}\]
and for odd \(\lambda\) the expression
\[K'=(x'^{3}-y'^{3})\sum_{l,m}A_{l,m}(x'y')^{l}(x'^{3}+y'^{3})^{m}\tag{26}\]
where the \(A_{l,m}\) are constants independent of \(a_0\), \(a_1\), \(\cdots\) and in particular are integers if \(K\) is a polynomial with integer coefficients.

By equations \Go{en-eq-396-24}{(24)} and \Go{en-eq-393-15}{(15)} we now return to the original forms \(K\), \(f\), \(\cdots\) and express \(s\) in terms of \(D\). For even \(\lambda\) we find
\[\EqKey{en-eq-398-27}K=\sum_{l,m}A_{l,m}D^{\frac{\lambda-2l}{6}}H^{l}f^{m},\quad 2l+3m=\nu\tag{27}\]
while for odd \(\lambda\) we get
\[\EqKey{en-eq-398-28}K=Q\sum_{l,m}A_{l,m}D^{\frac{\lambda-2l-3}{6}}H^{l}f^{m},\quad 2l+3m=\nu-3\tag{28}\]
as the expression for \(K\). The exponents of \(D\) occurring here are necessarily integers. For even \(\lambda\) we write \(\lambda-2l=6k\) and since \(\lambda\) is even, \(3k\) is certainly an integer. Now \NFolio{FR1}{137}if we multiply the second equation \Go{en-eq-398-27}{(27)} by 2 and add it to \Go{en-eq-396-23}{(23)}, we get
\[3\mu+4l+6m=2\lambda+3\nu,\quad \mu-\nu+2m=\frac{2}{3}(\lambda-2l)=4k\]
so that \(4k\) and hence \(k\) is also an integer. We proceed in exactly the same way for the exponent \(k\) of the factor \(D^{k}\) in the sum \Go{en-eq-398-28}{(28)}.

Finally, it is easy to see that none of the exponents \(k\) of \(D\) can be negative. For if, say, \(k=-\varkappa\) actually occurred in the sum \Go{en-eq-398-28}{(28)} as the negative exponent greatest in absolute value, the equation
\[\EqKey{en-eq-399-29}K\cdot D^{\varkappa}=Q\sum_{l,m}A_{l,m}D^{k+\varkappa}H^{l}f^{m},\quad 2l+3m=\nu-3\tag{29}\]
would hold identically. Thus it would still have to hold, for example, if we put \(a_0=0\), \(a_1=1\), \(a_2=0\), \(a_3=0\), which would give
\[\EqKey{en-eq-399-30}D=0,\quad f=3x^{2}y,\quad H=-x^{2},\quad Q=2x^{3}.\tag{30}\]
The sum \Go{en-eq-399-29}{(29)} now has no negative powers of \(D\) left, but one or more terms are free of \(D\). If several terms without \(D\) occur, they cannot cancel in case \Go{en-eq-399-30}{(30)}, since they have different exponents of \(y\) and hence of \(x\). The left side of \Go{en-eq-399-29}{(29)}, however, is identically 0 because \(D=0\), so we have a contradiction. We have thus obtained the theorem: \emph{Every covariant of degree \(\nu\) in \(x\), \(y\) and weight \(\lambda\) can be expressed as a polynomial in \(D\), \(f\), \(H\) and \(Q\), for even \(\lambda\) in the form}
\[K=\sum_{l,m}A_{l,m}D^{k}H^{l}f^{m},\quad 2l+3m=\nu,\quad \lambda-2l=6k\tag{31}\]
\emph{and for odd \(\lambda\) in the form}
\[K=Q\sum_{l,m}A_{l,m}D^{k}H^{l}f^{m},\quad 2l+3m=\nu-3,\quad \lambda-2l-3=6k\tag{32}\]
\emph{where \(A_{l,m}\) are constants independent of \(a_0\), \(a_1\), \(\cdots\) and in particular are integers if \(K\) itself is a polynomial with integer coefficients.}

The case \(\nu=0\) includes the invariants. For them we thus have the special theorem: \emph{Every polynomial invariant of the cubic form \(f(x,y)\) is, up to a constant factor, a power of the discriminant \(D\).} Thus the resultant of \(f(x,y)\) and \(H(x,y)\), which is of degree eight in \(a_0\), \(a_1\), \(\cdots\), must equal the square of the discriminant up to a constant factor.

If \(D\) vanishes without \(H\) vanishing identically, then \(H\) is the square of a linear form, \(Q\) is its cube up to a constant factor, and \(f\) has \(H\) as a divisor. As a canonical form of the cubic form we can use \(f'(x',y')=3x'^{2}y'\) in this case [cf. equations \Go{en-eq-399-30}{(30)}]. If \(D=0\) and \(H\) vanishes identically, then \(Q\) also vanishes identically, and \(f(x,y)\) is the cube of a linear form.

\NFolio{FR1}{138}\Head{\SecKey{1.5-s4}\HeadMark{1.5-h402}{§ 4. Invariants of the Binary Biquadratic Form}§ 4. Invariants of the Binary Biquadratic Form.}
To find the invariants of a binary biquadratic form, which we again write with binomial coefficients,
\[\EqKey{en-eq-403-1}f(x,y)=a_0x^{4}+4a_1x^{3}y+6a_2x^{2}y^{2}+4a_3xy^{3}+a_4y^{4}\tag{1}\]
we start with the six expressions \((x_iy_k-y_ix_k)\) that we can form from its four roots if we disregard the sign. We can arrange these six expressions in three pairs so that all four indices 1, 2, 3, 4 occur in each pair. The two equations \Go{en-eq-370-14}{(14)} and \Go{en-eq-371-15}{(15)} on \Go{en-f-FR1-126}{p. 126} then give us, in
\[\EqKey{en-eq-403-2}\left\{\begin{aligned} j_1&=a_0\frac{(x_1y_2-x_2y_1)(x_3y_4-x_4y_3)}{y_1y_2y_3y_4}=a_0(\alpha_1-\alpha_2)(\alpha_3-\alpha_4),\\ j_2&=a_0\frac{(x_1y_3-x_3y_1)(x_4y_2-x_2y_4)}{y_1y_2y_3y_4}=a_0(\alpha_1-\alpha_3)(\alpha_4-\alpha_2),\\ j_3&=a_0\frac{(x_1y_4-x_4y_1)(x_2y_3-x_3y_2)}{y_1y_2y_3y_4}=a_0(\alpha_1-\alpha_4)(\alpha_2-\alpha_3) \end{aligned}\right.\tag{2}\]
\emph{three irrational invariants of weight 2 whose sum vanishes}
\[\EqKey{en-eq-403-3}j_1+j_2+j_3=0.\tag{3}\]

Under any transposition (cf. \Go{en-f-FR1-49}{p. 49}) of the roots \(\alpha\), the three invariants \Go{en-eq-403-2}{(2)} behave as follows. One of them changes sign each time, while the other two exchange places and change sign at the same time. Therefore, under all 24 permutations of the roots, the three squares \(j_1^{2}\), \(j_2^{2}\), \(j_3^{2}\) are only permuted among themselves, as are the six products
\[\EqKey{en-eq-404-4}j_1^{2}j_2,\quad -j_1^{2}j_3,\quad j_2^{2}j_3,\quad -j_2^{2}j_1,\quad j_3^{2}j_1,\quad -j_3^{2}j_2.\tag{4}\]
Neither the sum of the three squares \(j_1^{2}\), \(j_2^{2}\), \(j_3^{2}\) nor the sum of the six expressions \Go{en-eq-404-4}{(4)} vanishes identically. For using the notation of \Go{en-f-FR1-99}{p. 99} ff. we readily see that these sums, as symmetric polynomials in the roots, have highest terms
\[\begin{gathered} j_1^{2}+j_2^{2}+j_3^{2}=a_0^{2}[2S(\alpha_1^{2}\alpha_2^{2})+\cdots],\\ j_1^{2}(j_2-j_3)+j_2^{2}(j_3-j_1)+j_3^{2}(j_1-j_2)=a_0^{3}[2S(\alpha_1^{3}\alpha_2^{3})+\cdots] \end{gathered}.\]
We have thus found two polynomial invariants of degrees 2 and 3 in \(a_0\), \(a_1\), \(\cdots\) and of weights 4 and 6, in which the theorems of \Go{en-f-FR1-104}{p. 104} ff. let us identify in particular the terms \(72a_2^{2}\) and \(432a_2^{3}\)\Fn{Bear in mind that the form \Go{en-eq-403-1}{(1)} is written with binomial coefficients.}. To remove common integer factors from the expressions for these invariants, we write
\[\EqKey{en-eq-404-5}\left\{\begin{gathered} j_1^{2}+j_2^{2}+j_3^{2}=24g_2,\\ (j_1-j_2)(j_2-j_3)(j_3-j_1)=432g_3 \end{gathered}\right.\tag{5}\]
\NFolio{FR1}{139}as the definition of the invariants we will denote by \(g_2\) and \(g_3\). Their expressions then certainly contain the terms \(3a_2^{2}\) and \(-a_2^{3}\).

To find the complete expressions for the invariants \(g_2\), \(g_3\), we use the law expressed by equation \Go{en-eq-374-25}{(25)} on \Go{en-f-FR1-128}{p. 128} and deduce from the homogeneity, degree, and weight of \(g_2\), \(g_3\) the forms
\[\EqKey{en-eq-405-6}\left\{\begin{aligned} g_2&=3a_2^{2}+\alpha a_0a_4+\beta a_1a_3,\\ g_3&=-a_2^{3}+\gamma a_0a_2a_4+\delta a_1a_2a_3+\varepsilon(a_0a_3^{2}+a_1^{2}a_4), \end{aligned}\right.\tag{6}\]
where \(\alpha\), \(\beta\), \(\cdots\), \(\varepsilon\) are numerical coefficients still to be determined. To determine them we use the fact that each invariant is absolutely unchanged by the substitution \(x=x'+y'\), \(y=y'\) of determinant 1. In this case the transformed coefficients are given by
\[\begin{gathered} a_0'=a_0,\quad a_1'=a_0+a_1,\quad a_2'=a_0+2a_1+a_2,\quad a_3'=a_0+3a_1+3a_2+a_3,\\ a_4'=a_0+4a_1+6a_2+4a_3+a_4 \end{gathered}\]
so that we must have the two equations
\[g_k(a_0',a_1',\cdots,a_4')=g_k(a_0,a_1,\cdots,a_4).\]
We specialize these equations in turn to the three forms
\[f(x,y)=x^{4},\quad 4x^{3}y+6x^{2}y^{2}+y^{4},\quad x^{4}+6x^{2}y^{2}+y^{4}\]
and find the equations
\[\begin{aligned} g_k(1,1,\cdots,1)&=g_k(1,0,0,\cdots,0),\\ g_k(0,1,3,6,11)&=g_k(0,1,1,0,1),\\ g_k(1,1,2,4,8)&=g_k(1,0,1,0,1) \end{aligned}\]
or, explicitly using \Go{en-eq-405-6}{(6)},
\[\begin{gathered} 3+\alpha+\beta=0,\quad 27+6\beta=3,\quad 12+8\alpha+4\beta=3+\alpha,\\ -1+\gamma+\delta+2\varepsilon=0,\quad -27+18\delta+11\varepsilon=-1+\varepsilon,\\ -8+16\gamma+8\delta+24\varepsilon=-1+\gamma. \end{gathered}\]
Solving these equations gives \(\alpha=+1\), \(\beta=-4\), \(\gamma=1\), \(\delta=2\), \(\varepsilon=-1\). \emph{The binary biquadratic form \Go{en-eq-403-1}{(1)} has the two rational invariants of weights 4 and 6, respectively,}
\[\EqKey{en-eq-405-7}\left\{\begin{aligned} g_2&=a_0a_4-4a_1a_3+3a_2^{2},\\ g_3&=a_0a_2a_4+2a_1a_2a_3-a_2^{3}-a_0a_3^{2}-a_1^{2}a_4, \end{aligned}\right.\tag{7}\]
\emph{the latter of which can also be written as a determinant of three rows}\Fn{The invariance of the quantities \(g_2\), \(g_3\) was recognized in 1845 by \Sp{Cayley} and \Sp{Boole}. Cf. \Sp{Cayley}, ``Collected mathematical papers'' (Cambridge 1888), vol. 1, p. 80 ff.},
\[g_3=\begin{vmatrix} a_0,&a_1,&a_2\\ a_1,&a_2,&a_3\\ a_2,&a_3,&a_4 \end{vmatrix}.\tag{8}\]

\NFolio{FR1}{140}If the form \Go{en-eq-403-1}{(1)} is not precisely the square of a form of degree two, it has at least one simple root \((x_i,y_i)\). If \(y_i=0\), then the coefficient satisfies \(a_0=0\). If, however, \(y_i\neq 0\), the substitution of determinant 1
\[x=x_ix'-y_i^{-1}y',\quad y=y_ix'\]
takes us to a transformed form with root \((1,0)\) and hence with coefficient \(a_0'=0\). If we immediately drop the primes on the variables again, the form we have obtained is
\[4a_1'x^{3}y+6a_2'x^{2}y^{2}+4a_3'xy^{3}+a_4'y^{4}.\]
Here \(a_1'\neq 0\), since the root \((1,0)\) of the transformed form is simple. We next make the substitution of determinant 1
\[x=\frac{1}{\sqrt{a_1'}}x',\quad y=\sqrt{a_1'}y'\]
and arrive at a transformed form
\[4x^{3}y+6a_2''x^{2}y^{2}+4a_3''xy^{3}+a_4''y^{4}\]
in which we have again dropped the primes on the new variables. We make a third substitution of determinant 1,
\[x=x'-\frac{1}{2}a_2''y',\quad y=y'\]
which gives a transformed form in which the term with \(x^{2}y^{2}\) drops out too,
\[\EqKey{en-eq-406-9}4x^{3}y+4a_3'''xy^{3}+a_4'''y^{4}.\tag{9}\]
Since we have only made substitutions of determinant 1, the rational invariants of the form \Go{en-eq-406-9}{(9)}, calculated according to \Go{en-eq-405-7}{(7)}, still have the same values \(g_2\), \(g_3\) as for the original form \Go{en-eq-403-1}{(1)}. But if we put \(a_0'''=0\), \(a_1'''=1\), \(a_2'''=0\) into \Go{en-eq-405-7}{(7)}, we get \(g_2=-4a_3'''\), \(g_3=-a_4'''\). We have thus proved the theorem: \emph{If the binary biquadratic form \Go{en-eq-403-1}{(1)} is not the square of a form of degree two, we can transform it by substitutions of determinant 1 into the canonical form}
\[\EqKey{en-eq-406-10}f'(x,y)=4x^{3}y-g_2xy^{3}-g_3y^{4}\tag{10}\]
\emph{where \(g_2\) and \(g_3\) are the two rational invariants expressed in \Go{en-eq-405-7}{(7)}.}

Since only substitutions of determinant 1 were used in this transformation, an invariant polynomial in \(a_0\), \(a_1\), \(\cdots\), \(a_4\) for the form \Go{en-eq-403-1}{(1)} is expressed by the very same polynomial in the coefficients 0, 1, 0, \(-\frac{1}{4}g_2\), \(-g_3\) of the canonical form \Go{en-eq-406-10}{(10)}. Thus we have the theorem: \emph{A polynomial invariant \(J\) of the biquadratic form \Go{en-eq-403-1}{(1)} can always be represented in the form}
\[\EqKey{en-eq-407-11}J=\sum_{l,m}A_{l,m}g_2^{l}g_3^{m},\quad 4l+6m=\lambda\tag{11}\]
\NFolio{FR1}{141}\emph{as a polynomial in the invariants \(g_2\), \(g_3\).} Thus the weight \(\lambda\) is always even and \(\geqq 4\). By \Go{en-eq-374-24}{(24)} on \Go{en-f-FR1-128}{p. 128}, \(\lambda=2\mu\), where \(\mu\) is the degree of the invariant in \(a_0\), \(a_1\), \(\cdots\). For a given \(\lambda\), \(l\), \(m\) run through all pairs of nonnegative integers that satisfy the second equation \Go{en-eq-407-11}{(11)}. For the discriminant \(D\) of the form \Go{en-eq-403-1}{(1)} we have \(\lambda=12\) and hence \(2l+3m=6\). So we have the expression
\[D=A_{30}g_2^{3}+A_{02}g_3^{2}.\]
Now this discriminant is just that of the cubic form \(4x^{3}-g_2xy^{2}-g_3y^{3}\), which by \Go{en-eq-335-14}{(14)} on \Go{en-f-FR1-110}{p. 110} we calculate to be \(16(g_2^{3}-27g_3^{2})\). We drop the factor 16 and give the remainder the special notation \(\Delta\). \emph{The discriminant \(\Delta\) of the binary biquadratic form \Go{en-eq-403-1}{(1)} is expressed in terms of the two invariants \(g_2\) and \(g_3\) by}
\[\EqKey{en-eq-407-12}\Delta=g_2^{3}-27g_3^{2}.\tag{12}\]

The quotient of two invariants of equal weight \(\lambda\) is an ``absolute invariant.'' We introduce the quotient of \(g_2^{3}\) and \(\Delta\) as the simplest rational absolute invariant, for which we will henceforth reserve the symbol \(J\). Then by \Go{en-eq-407-12}{(12)} we have the theorem: \emph{The rational absolute invariant \(J\) of the binary biquadratic form \Go{en-eq-403-1}{(1)} is related to the invariants \(g_2\), \(g_3\) and the discriminant \(\Delta\) by the equations}
\[\EqKey{en-eq-408-13}J=\frac{g_2^{3}}{\Delta},\quad J-1=\frac{27g_3^{2}}{\Delta}\tag{13}\]
\emph{which we can also combine into the proportion}
\[\EqKey{en-eq-408-14}J:(J-1):1=g_2^{3}:27g_3^{2}:\Delta.\tag{14}\]

From the second equation \Go{en-eq-407-11}{(11)} it follows that \((2m-\lambda)\) is always divisible by 4 and \((l-\lambda)\) always by 3. Thus, using the congruence sign of elementary number theory, we have
\[m\equiv\frac{\lambda}{2}\pmod{2},\quad l\equiv\lambda\pmod{3}.\]
So if \(m_0\) and \(l_0\) are the least nonnegative residues of \(\frac{\lambda}{2}\mon{2}\) and \(\lambda\mon{3}\), respectively, then for every term of the expression \Go{en-eq-407-11}{(11)} the differences \((l-l_0)\) and \((m-m_0)\) are nonnegative integers divisible by 3 and 2, respectively. If we substitute, following \Go{en-eq-408-13}{(13)},
\[g_2=\sqrt[3]{\Delta J},\quad g_3=\frac{1}{3\sqrt{3}}\sqrt{\Delta(J-1)}\]
into \Go{en-eq-407-11}{(11)}, its right side takes the form
\[\EqKey{en-eq-409-15}\Delta^{\frac{\lambda}{12}}(\sqrt[3]{J})^{l_0}(\sqrt{J-1})^{m_0}\sum_{l,m}B_{l,m}J^{\frac{l-l_0}{3}}(J-1)^{\frac{m-m_0}{2}}\tag{15}\]
where we have put \(A_{l,m}=(3\sqrt{3})^{m}B_{l,m}\). The quotients of invariants of equal weight give the rational absolute invariants. From the \NFolio{FR1}{142}expression \Go{en-eq-409-15}{(15)} and the preceding argument we therefore have the theorem: \emph{A rational absolute invariant of the binary biquadratic form \Go{en-eq-403-1}{(1)} can be expressed as a rational function of the rational absolute invariant \(J\) given in \Go{en-eq-408-13}{(13)}.}

The six quotients, taken with a minus sign, of the three quantities \(j\) defined in \Go{en-eq-403-2}{(2)},
\[\EqKey{en-eq-410-16}-\frac{j_1}{j_2},\quad -\frac{j_2}{j_1},\quad -\frac{j_3}{j_2},\quad -\frac{j_2}{j_3},\quad -\frac{j_3}{j_1},\quad -\frac{j_1}{j_3}\tag{16}\]
are permuted among themselves by transpositions of the four roots \(\alpha_k\) and hence by all 24 permutations of \(\alpha_k\). Here we have the simplest \emph{irrational absolute invariants} of the biquadratic form \Go{en-eq-403-1}{(1)}. They are the six forms in which we can write the so-called ``\emph{cross-ratio}'' of the four roots \(\alpha_k\). For example, if we denote the first quotient \Go{en-eq-410-16}{(16)} as a cross-ratio by \(v\), we have by \Go{en-eq-403-2}{(2)}
\[v=\frac{\alpha_1-\alpha_2}{\alpha_1-\alpha_3}:\frac{\alpha_2-\alpha_4}{\alpha_3-\alpha_4}.\tag{17}\]
From the relation \Go{en-eq-403-3}{(3)} we have the theorem: \emph{The six forms \Go{en-eq-410-16}{(16)} of the cross-ratio can be expressed linearly in terms of the first of them, \(v\), as follows.}
\[\EqKey{en-eq-410-18}v,\quad \frac{1}{v},\quad 1-v,\quad \frac{1}{1-v},\quad \frac{v-1}{v},\quad \frac{v}{v-1}.\tag{18}\]

Squaring equation \Go{en-eq-403-3}{(3)} and using the first equation \Go{en-eq-404-5}{(5)} gives
\[j_1j_2+j_2j_3+j_3j_1=-12g_2.\]
Using the expressions \Go{en-eq-410-18}{(18)} for the quotients \Go{en-eq-410-16}{(16)}, we get from this
\[\EqKey{en-eq-411-19}j_2^{2}(v^{2}-v+1)=12g_2.\tag{19}\]
From the second equation \Go{en-eq-404-5}{(5)} we similarly deduce
\[\EqKey{en-eq-411-20}j_2^{3}(2v^{3}-3v^{2}-3v+2)=3\cdot 12^{2}g_3.\tag{20}\]
Using \Go{en-eq-407-12}{(12)}, we can further derive from \Go{en-eq-411-19}{(19)} and \Go{en-eq-411-20}{(20)} the equation
\[j_2^{6}27[v(1-v)]^{2}=4\cdot 12^{3}\Delta.\tag{21}\]
If we now introduce the rational invariant \(J\) by the proportion \Go{en-eq-408-14}{(14)}, the last three equations give the theorem: \emph{The irrational absolute invariant \(v\) and the rational absolute invariant \(J\) are related by the equation}
\[4(v^{2}-v+1)^{3}:(2v^{3}-3v^{2}-3v+2)^{2}:27v^{2}(1-v)^{2}=J:(J-1):1.\tag{22}\]
The roots of this equation of degree six for \(v\) are the six values \Go{en-eq-410-18}{(18)} of the cross-ratio of the roots \(\alpha_k\).

\NFolio{FR1}{143}Using the irrational invariants, we can produce a second canonical form of the biquadratic form as follows. We start from the decomposition of the form into linear factors,
\[f(x,y)=a_0(x-\alpha_1y)(x-\alpha_2y)(x-\alpha_3y)(x-\alpha_4y)\tag{23}\]
and introduce new variables \(x'\), \(y'\) by the substitution of determinant 1
\[\EqKey{en-eq-412-24}x\sqrt{\alpha_1-\alpha_4}=-\alpha_4x'+\alpha_1y',\quad y\sqrt{\alpha_1-\alpha_4}=-x'+y'\tag{24}\]
which gives the transformed form
\[a_0x'y'[(\alpha_2-\alpha_4)x'+(\alpha_1-\alpha_2)y'][(\alpha_3-\alpha_4)x'+(\alpha_1-\alpha_3)y'].\]
Next make the substitution of determinant 1
\[x'=\sqrt{\frac{\alpha_1-\alpha_2}{\alpha_2-\alpha_4}}x'',\quad y'=\sqrt{\frac{\alpha_2-\alpha_4}{\alpha_1-\alpha_2}}y''\tag{25}\]
to arrive at the new canonical form of the binary biquadratic form we set out to find. If we introduce the irrational invariants \Go{en-eq-403-2}{(2)} and drop the primes on the new variables, it reads
\[f'(x,y)=xy(x+y)(j_1x-j_2y).\]
\emph{In keeping with our use of the ``irrational'' invariants, we have three canonical forms of this second kind, all on the same footing,}
\[\EqKey{en-eq-412-26}\left\{\begin{aligned} &xy(x+y)(j_1x-j_2y),\\ &xy(x+y)(j_2x-j_3y),\\ &xy(x+y)(j_3x-j_1y), \end{aligned}\right.\tag{26}\]
the second and third of which we obtain by replacing the index 4 in substitution \Go{en-eq-412-24}{(24)} by 2 and 3, respectively.

If we introduce three quantities \(e_1\), \(e_2\), \(e_3\) by the equations
\[\EqKey{en-eq-413-27}12e_1=j_2-j_3,\quad 12e_2=j_3-j_1,\quad 12e_3=j_1-j_2\tag{27}\]
then conversely, using \Go{en-eq-403-3}{(3)}, we get
\[j_1=4(e_3-e_2),\quad j_2=4(e_1-e_3),\quad j_3=4(e_2-e_1).\tag{28}\]
From equations \Go{en-eq-413-27}{(27)}, \Go{en-eq-403-3}{(3)} and \Go{en-eq-404-5}{(5)} we readily deduce
\[\EqKey{en-eq-413-29}\left\{\begin{aligned} e_1+e_2+e_3&=0,\\ e_2e_3+e_3e_1+e_1e_2&=-\frac{1}{4}g_2,\\ e_1e_2e_3&=\frac{1}{4}g_3, \end{aligned}\right.\tag{29}\]
so \emph{the quantities \(e_1\), \(e_2\), \(e_3\) are the roots} \emph{of the cubic equation}
\[\EqKey{en-eq-413-30}4z^{3}-g_2z-g_3=0.\tag{30}\]
With the irrational invariants \(e_1\), \(e_2\), \(e_3\) introduced in this way, the canonical forms \Go{en-eq-412-26}{(26)} can also be written as
\[\left\{\begin{aligned} &4(e_1-e_3)x^{3}y+12e_1x^{2}y^{2}+4(e_1-e_2)xy^{3},\\ &4(e_2-e_1)x^{3}y+12e_2x^{2}y^{2}+4(e_2-e_3)xy^{3},\\ &4(e_3-e_2)x^{3}y+12e_3x^{2}y^{2}+4(e_3-e_1)xy^{3}. \end{aligned}\right.\tag{31}\]

\NFolio{FR1}{144}\Head{\SecKey{1.5-s5}\HeadMark{1.5-h414}{§ 5. Covariants of the Binary Biquadratic Form}§ 5. Covariants of the Binary Biquadratic Form.}
The Hessian determinant of the form \Go{en-eq-403-1}{(1)} on \Go{en-f-FR1-138}{p. 138} is again of degree four,
\[H(x,y)=b_0x^{4}+b_1x^{3}y+b_2x^{2}y^{2}+b_3xy^{3}+b_4y^{4}.\tag{1}\]
If we remove the common factor 144 that occurs in all the terms, we have
\[\EqKey{en-eq-415-2}\left\{\begin{aligned} &b_0=a_0a_2-a_1^{2},\quad b_1=2(a_0a_3-a_1a_2),\quad b_2=a_0a_4+2a_1a_3-3a_2^{2},\\ &b_3=2(a_1a_4-a_2a_3),\quad b_4=a_2a_4-a_3^{2}. \end{aligned}\right.\tag{2}\]
The Jacobian of \(f\) and \(H\) is a form of degree six,
\[Q(x,y)=c_0x^{6}+c_1x^{5}y+c_2x^{4}y^{2}+c_3x^{3}y^{3}+c_4x^{2}y^{4}+c_5xy^{5}+c_6y^{6}.\tag{3}\]
If we remove the factor 8 that occurs in every coefficient, the \(c\) are given by
\[\left\{\begin{aligned} c_0&=a_0^{2}a_3-3a_0a_1a_2+2a_1^{3},\\ c_1&=a_0^{2}a_4+2a_0a_1a_3-9a_0a_2^{2}+6a_1^{2}a_2,\\ c_2&=5(a_0a_1a_4-3a_0a_2a_3+2a_1^{2}a_3),\\ c_3&=10(a_1^{2}a_4-a_0a_3^{2}),\\ c_4&=5(-a_0a_3a_4+3a_1a_2a_4-2a_1a_3^{2}),\\ c_5&=-a_0a_4^{2}-2a_1a_3a_4+9a_2^{2}a_4-6a_2a_3^{2},\\ c_6&=-a_1a_4^{2}+3a_2a_3a_4-2a_3^{3}. \end{aligned}\right.\tag{4}\]
The form \(H\) has weight 2, while \(Q(x,y)\) has weight 3.

In every case the form \(f(x,y)\) can be transformed into a form with \(a_0'=0\). In particular, if \(f(x,y)\) is the fourth power of a linear form, the transformed form just described has the form \(a_4'y'^{4}\), so that the covariants \(H'\) and \(Q'\) vanish identically. Conversely, if the first coefficient \(a_0'\) of a form \(f'(x',y')\) vanishes and \(H'\) is identically 0, \Go{en-eq-415-2}{(2)} also gives \(a_1'=0\), \(a_2'=0\), \(a_3'=0\), so that \(f'=a_4'y'^{4}\). Thus \emph{if the form \(f(x,y)\) is the fourth power of a linear form, then the Hessian form \(H(x,y)\) and also \(Q(x,y)\) vanish identically, and conversely, if \(H(x,y)\) vanishes identically, then \(f(x,y)\) is the fourth power of a linear form.}

If \(f(x,y)\) is the square of a form of degree two, then there is a transformed form \(f'=6a_2'x'^{2}y'^{2}\). The corresponding Hessian form is \(H'=-3a_2'^{2}x'^{2}y'^{2}\) and thus equals \(f'\) up to a factor independent of the variables. Conversely, if \(H\) equals \(f\) up to a constant factor, pass to a transformed form \(f'\) with \(a_0'=0\) and draw the following conclusions from \Go{en-eq-415-2}{(2)}. In view of \(a_0'=0\), \(b_0'=0\), the first equation \Go{en-eq-415-2}{(2)} necessarily gives \(a_1'=0\) and hence \(b_1'=0\). The third equation \Go{en-eq-415-2}{(2)} takes the form \(b_2'=-3a_2'\cdot a_2'\) and shows that \(a_2'\neq 0\). For if \(a_2'=0\), it would readily follow from the last equations \Go{en-eq-415-2}{(2)} that \(b_3'=0\), \(a_3'=0\), \(b_4'=0\), \(a_4'=0\), \NFolio{FR1}{145}that is, \(f(x,y)\) would be identically 0. Thus we have \(H'=-3a_2'f'\) and in particular \(b_3'=-3a_2'\cdot a_3'\), \(b_4'=-3a_2'\cdot a_4'\). But the next to last equation \Go{en-eq-415-2}{(2)} gives \(b_3'=-2a_2'\cdot a_3'\), so that \(a_3'=0\), and then by the last equation \Go{en-eq-415-2}{(2)} we have \(b_4'=a_2'\cdot a_4'\). Thus finally \(a_4'=0\) as well. We therefore have the theorem: \emph{If \(f(x,y)\) is the square of a quadratic form, then \(H\) equals \(f\) up to a constant factor, and conversely whenever the latter holds \(f(x,y)\) is the square of a form of degree two.}

If a linear factor occurs three times in \(f\), we can transform \(f\) into the form \(f'=4a_1'x'^{3}y'\), whose Hessian form is \(H'=-a_1'^{2}x'^{4}\). Thus up to a constant factor \(H\) is the fourth power of the linear factor that occurs three times in \(f\). Conversely, if \(H\) is the fourth power of a linear form, we can make a transformation so that \(H'=b_0'x'^{4}\) and \(a_0'=0\). From \Go{en-eq-415-2}{(2)} we can then deduce \(a_1'\neq 0\), \(a_2'=a_3'=a_4'=0\). \emph{If \(f(x,y)\) contains the third power but not the fourth power of a linear form, the invariants \(g_2\), \(g_3\) vanish and \(H\) is the fourth power of that linear form up to a constant factor. Conversely, if \(H\) is the fourth power of a linear form, then the highest power of that form contained in \(f(x,y)\) is the third, and both invariants \(g_2\), \(g_3\) vanish.}

If \(f\) has a double linear factor and two simple ones, then \(f\) can be transformed into a form with \(a_0'=0\), \(a_1'=0\), \(a_2'\neq 0\). For the corresponding Hessian form we then have \(b_0'=0\), \(b_1'=0\), \(b_2'\neq 0\), so that \(H\) also contains the second power (and no higher power) of the same linear factor. The discriminant \(\Delta\) now vanishes, while \(g_2\) and \(g_3\) are both different from 0. Thus we have the theorem: \emph{If the form \(f(x,y)\) has a double root and two simple roots, then \(H(x,y)\) also has that first root with multiplicity exactly two, the discriminant \(\Delta\) vanishes, and \(g_2\) and \(g_3\) are different from 0.} The theorem has the following converse: \emph{If \(H(x,y)\) has one double root and two simple roots, then the same holds for \(f(x,y)\) and the two forms have the same double root.} The first two cases we have just discussed are now excluded (and so is the third), so \(f(x,y)\) certainly has at least one simple linear factor and the canonical form \Go{en-eq-406-10}{(10)} on \Go{en-f-FR1-140}{p. 140} is therefore available. The corresponding Hessian form is
\[\EqKey{en-eq-419-5}H'(x,y)=-x^{4}-\frac{1}{2}g_2x^{2}y^{2}-2g_3xy^{3}-\frac{1}{16}g_2^{2}y^{4}\tag{5}\]
whose invariants \(g_2'\), \(g_3'\) and discriminant \(\Delta'\) are calculated as
\[g_2'=\frac{1}{12}g_2^{2},\quad g_3'=-\frac{1}{216}g_2^{3}+\frac{1}{4}g_3^{2},\quad \Delta'=\frac{1}{16}g_3^{2}(g_2^{3}-27g_3^{2}).\tag{6}\]
By hypothesis \(\Delta'=0\), but \(g_3\neq 0\), since otherwise \Go{en-eq-419-5}{(5)} would make \(H\) the square of a form of degree two. Thus \(g_2^{3}-27g_3^{2}=0\), so that \(f(x,y)\) has at least a double root. But the root cannot be triple, since \(g_3\neq 0\). The forward theorem shows that the double root of \(H\) is also that of \(f\). It is also easy to prove the following converse: \emph{The form \(f(x,y)\) always} \NFolio{FR1}{146}\emph{has one double root and two simple roots if \(\Delta=0\), \(g_2\neq 0\) and if \(H\) differs from \(f\) by more than just a constant factor.}

To establish a relation among the covariants \(f\), \(H\), \(Q\) we start from the assumption \(\Delta\neq 0\). We can then transform \(f\) into a form with \(a_0'=0\), \(a_4'=0\), which, if we immediately call the variables \(x\), \(y\) again, takes the form
\[\EqKey{en-eq-420-7}f'(x,y)=4a_1'x^{3}y+6a_2'x^{2}y^{2}+4a_3'xy^{3}.\tag{7}\]
For the invariants we get
\[g_2=-4a_1'a_3'+3a_2'^{2},\quad g_3=2a_1'a_2'a_3'-a_2'^{3}\]
from which we easily deduce
\[4\left(\frac{a_2'}{2}\right)^{3}-\left(\frac{a_2'}{2}\right)g_2-g_3=0.\]
Thus \(\frac{1}{2}a_2'\) is one of the three roots \(e\) of equation \Go{en-eq-413-30}{(30)} on \Go{en-f-FR1-143}{p. 143}. The developments on \Go{en-f-FR1-143}{p. 143} concerning the second canonical form of the binary biquadratic form do in fact show that we can reach transformed forms of shape \Go{en-eq-420-7}{(7)} by substitutions of determinant 1 in three essentially different ways.

The Hessian form belonging to \Go{en-eq-420-7}{(7)} has the form
\[H'(x,y)=-a_1'^{2}x^{4}-2a_1'a_2'x^{3}y+(2a_1'a_3'-3a_2'^{2})x^{2}y^{2}-2a_2'a_3'xy^{3}-a_3'^{2}y^{4}\]
and the structure of the right side thus lets us write it as
\[H'(x,y)=-(a_1'x^{2}-a_3'y^{2})^{2}-\frac{1}{2}a_2'f'(x,y).\]
Substituting in turn the three possible values \(2e_1\), \(2e_2\), \(2e_3\) for \(a_2'\) and returning to the original forms, where the quantities \(e\) behave as invariants, gives the three equations
\[\EqKey{en-eq-421-8}\left\{\begin{aligned} e_1f(x,y)+H(x,y)&=-\varphi(x,y)^{2},\\ e_2f(x,y)+H(x,y)&=-\psi(x,y)^{2},\\ e_3f(x,y)+H(x,y)&=-\chi(x,y)^{2}. \end{aligned}\right.\tag{8}\]
\emph{The three combinations of the form \(f\) and its Hessian form on the left thus turn out to be the squares of three forms of degree two, which we call ``irrational'' covariants of \(f(x,y)\).}

From the definition of the Jacobian
\[8Q(x,y)=\begin{vmatrix} \frac{\partial f}{\partial x},&\frac{\partial f}{\partial y}\\[7pt] \frac{\partial H}{\partial x},&\frac{\partial H}{\partial y} \end{vmatrix}=\begin{vmatrix} \frac{\partial f}{\partial x},&\frac{\partial f}{\partial y}\\[7pt] \frac{\partial(ef+H)}{\partial x},&\frac{\partial(ef+H)}{\partial y} \end{vmatrix}\]
it follows that \(Q(x,y)\) has each of the three forms \(\varphi(x,y)\), \(\psi(x,y)\), \(\chi(x,y)\) as a divisor. Now any two of these forms are coprime. For if, say, \(\varphi(x,y)\) and \(\psi(x,y)\) had a common divisor, then since \(\Delta\neq 0\) and thus \(e_2\neq e_1\), the equation
\[(e_2-e_1)f(x,y)=\varphi(x,y)^{2}-\psi(x,y)^{2}\]
\NFolio{FR1}{147}would imply that this divisor occurs twice in \(f(x,y)\), which contradicts \(\Delta\neq 0\). Thus up to a constant factor \(Q(x,y)\) equals the product of the three forms \(\varphi\), \(\psi\), \(\chi\), and multiplying equations \Go{en-eq-421-8}{(8)} and using \Go{en-eq-413-29}{(29)} on \Go{en-f-FR1-143}{p. 143} gives
\[\EqKey{en-eq-422-9}4H^{3}-g_2Hf^{2}+g_3f^{3}=C\cdot Q^{2}\tag{9}\]
where \(C\) is a constant still to be determined. By \Go{en-eq-422-9}{(9)} this constant \(C\) is a rational invariant. To find its expression in \(g_2\), \(g_3\), we substitute the canonical form \Go{en-eq-406-10}{(10)} on \Go{en-f-FR1-140}{p. 140} for \(f\) and then have the highest terms
\[f(x,y)=0+\cdots,\quad H(x,y)=-x^{4}+\cdots,\quad Q(x,y)=2x^{6}+\cdots\]
so \(C=-1\). \emph{The binary biquadratic form \(f\) and its covariants \(H\) and \(Q\) satisfy the relation}
\[4H^{3}-g_2Hf^{2}+g_3f^{3}=-Q^{2}\tag{10}\]
\emph{which, being an identity, also holds in the case \(\Delta=0\) that we initially excluded.}

We can therefore supplement the theorems stated at the beginning of the section with information about the Jacobian \(Q\). For example, if \(f\) contains a linear factor to the third power and to no higher one, then \(g_2=0\), \(g_3=0\) and \(H\) contains this factor to the fourth power. Thus \(Q\) contains it to the sixth power.

The preceding calculations also give \(Q=2\varphi\psi\chi\). Now the Jacobian of the two forms on the left in the first two equations \Go{en-eq-421-8}{(8)} is \((e_1-e_2)Q\), while that of \(-\varphi^{2}\), \(-\psi^{2}\) is the Jacobian of \(\varphi\) and \(\psi\) multiplied by \(4\varphi\psi\). We arrive at the theorem: \emph{The Jacobian of any two of the forms \(\varphi\), \(\psi\), \(\chi\) leads to the third form}
\[\begin{vmatrix} \frac{\partial\varphi}{\partial x},&\frac{\partial\varphi}{\partial y}\\[7pt] \frac{\partial\psi}{\partial x},&\frac{\partial\psi}{\partial y} \end{vmatrix}=\frac{e_1-e_2}{2}\chi,\quad \begin{vmatrix} \frac{\partial\psi}{\partial x},&\frac{\partial\psi}{\partial y}\\[7pt] \frac{\partial\chi}{\partial x},&\frac{\partial\chi}{\partial y} \end{vmatrix}=\frac{e_2-e_3}{2}\varphi,\quad \begin{vmatrix} \frac{\partial\chi}{\partial x},&\frac{\partial\chi}{\partial y}\\[7pt] \frac{\partial\varphi}{\partial x},&\frac{\partial\varphi}{\partial y} \end{vmatrix}=\frac{e_3-e_1}{2}\psi.\tag{11}\]

The squares of the forms \(\varphi\), \(\psi\), \(\chi\) satisfy a cubic equation whose coefficients are rational covariants. From \Go{en-eq-421-8}{(8)} we readily find this equation in the form
\[4Z^{3}+12HZ^{2}+(12H^{2}-g_2f^{2})Z-Q^{2}=0.\tag{12}\]
For the discriminant
\[D=[(\varphi^{2}-\psi^{2})(\psi^{2}-\chi^{2})(\chi^{2}-\varphi^{2})]^{2}\]
of this equation, \Go{en-eq-421-8}{(8)} and the formulas on \Go{en-f-FR1-142}{p. 142} ff. give
\[D=\frac{1}{16}\Delta f^{6}.\tag{13}\]

\NFolio{FR1}{148}\Head{\SecKey{1.5-s6}\HeadMark{1.5-h426}{§ 6. Substitutions and Forms in Several Variables}§ 6. Substitutions and Forms in Several Variables.}
As we saw on \Go{en-f-FR1-61}{p. 61}, we can multiply the matrices \(\mathfrak{a}\) and \(\mathfrak{b}\) given in \Go{en-eq-207-1}{(1)} there, and their product \(\mathfrak{a}\cdot\mathfrak{b}\) is again a matrix of \(n^{2}\) elements. Here let us denote the elements of \(\mathfrak{a}\) and \(\mathfrak{b}\) by \(\alpha_{ik}\) and \(\beta_{ik}\), and call the product \(\mathfrak{a}\cdot\mathfrak{b}\) itself \(\mathfrak{a}'\) and its elements \(\alpha_{ik}'\). Then by \Go{en-eq-208-2}{(2)}, \Go{en-f-FR1-61}{p. 61},
\[\EqKey{en-eq-427-1}\alpha_{ik}'=\alpha_{i1}\beta_{1k}+\alpha_{i2}\beta_{2k}+\cdots+\alpha_{in}\beta_{nk}.\tag{1}\]

As we have already proved in the place cited, the commutative law does not hold for products of matrices, that is, the matrices \(\mathfrak{a}\cdot\mathfrak{b}\) and \(\mathfrak{b}\cdot\mathfrak{a}\) are in general different. On the other hand, it is easy to show \emph{that the associative law holds for products of square matrices of order \(n\):}
\[\EqKey{en-eq-428-2}(\mathfrak{a}\cdot\mathfrak{b})\cdot\mathfrak{c}=\mathfrak{a}\cdot(\mathfrak{b}\cdot\mathfrak{c}).\tag{2}\]
For if we denote the elements of the third matrix \(\mathfrak{c}\) by \(\gamma_{ik}\) and keep the notation \(\mathfrak{a}\cdot\mathfrak{b}=\mathfrak{a}'\) and \(\alpha_{ik}'\), then by \Go{en-eq-427-1}{(1)} the elements of \(\mathfrak{d}=\mathfrak{a}'\cdot\mathfrak{c}\), which we will denote by \(\delta_{il}\), are given by
\[\delta_{il}=\sum_{k=1}^{n}\alpha_{ik}'\gamma_{kl}\]
and so, using \Go{en-eq-427-1}{(1)}, we find
\[\delta_{il}=\sum_{k=1}^{n}(\alpha_{i1}\beta_{1k}+\alpha_{i2}\beta_{2k}+\cdots+\alpha_{in}\beta_{nk})\gamma_{kl}\]
or, rearranging the terms,
\[\delta_{il}=\alpha_{i1}\sum_{k=1}^{n}\beta_{1k}\gamma_{kl}+\alpha_{i2}\sum_{k=1}^{n}\beta_{2k}\gamma_{kl}+\cdots+\alpha_{in}\sum_{k=1}^{n}\beta_{nk}\gamma_{kl}.\]
Let us call the \(n\) sums that occur here simply \(\beta_{1l}'\), \(\beta_{2l}'\), \(\cdots\), \(\beta_{nl}'\). By \Go{en-eq-427-1}{(1)} they are the elements of the \(l\)th column of the product \(\mathfrak{b}'=\mathfrak{b}\cdot\mathfrak{c}\). In terms of these elements the last equation reads
\[\delta_{il}=\alpha_{i1}\beta_{1l}'+\alpha_{i2}\beta_{2l}'+\cdots+\alpha_{in}\beta_{nl}'\]
so that, again by \Go{en-eq-427-1}{(1)}, we also get the matrix \(\mathfrak{d}\) as the product \(\mathfrak{a}\cdot\mathfrak{b}'\) of \(\mathfrak{a}\) and \(\mathfrak{b}\cdot\mathfrak{c}\). Thus \(\mathfrak{a}'\cdot\mathfrak{c}=\mathfrak{a}\cdot\mathfrak{b}'\), which proves the associative law \Go{en-eq-428-2}{(2)}.

We will use these results in dealing with linear substitutions in \(n\) variables \(x_1\), \(x_2\), \(\cdots\), \(x_n\). Let a first substitution be
\[\EqKey{en-eq-429-3}\left\{\begin{array}{l} x_1=\alpha_{11}x_1'+\alpha_{12}x_2'+\cdots+\alpha_{1n}x_n',\\ x_2=\alpha_{21}x_1'+\alpha_{22}x_2'+\cdots+\alpha_{2n}x_n',\\ \hdotsfor{1}\\ x_n=\alpha_{n1}x_1'+\alpha_{n2}x_2'+\cdots+\alpha_{nn}x_n'; \end{array}\right.\tag{3}\]
\NFolio{FR1}{149}let \(S\) be its symbol. We call its matrix, that is, the matrix of its \(n^{2}\) coefficients \(\alpha_{ik}\), provisionally \(\mathfrak{a}\), and its determinant \(A\). We write the substitution \(S\) for short as
\[x_i=\sum_{k=1}^{n}\alpha_{ik}x_k'.\tag{4}\]
If we apply to the \(x_k'\) a second substitution \(S'\),
\[x_k'=\sum_{l=1}^{n}\beta_{kl}x_l''\]
with matrix \(\mathfrak{b}\) and determinant \(B\), the equations
\[\EqKey{en-eq-429-5}x_i=\sum_{k=1}^{n}\left(\alpha_{ik}\sum_{l=1}^{n}\beta_{kl}x_l''\right)=\sum_{l=1}^{n}\left(x_l''\sum_{k=1}^{n}\alpha_{ik}\beta_{kl}\right)=\sum_{l=1}^{n}\gamma_{il}x_l''\tag{5}\]
connect the original \(x_1\), \(x_2\), \(\cdots\), \(x_n\) with \(x_1''\), \(x_2''\), \(\cdots\), \(x_n''\). We denote the linear substitution that arises in this way by combining \(S\) and \(S'\) symbolically as the \emph{product \(S\cdot S'\)} of \(S\) and \(S'\). Equation \Go{en-eq-429-5}{(5)} then gives the theorem: \emph{The matrix \(\mathfrak{c}\) of the product \(S\cdot S'\) is equal to the product of the matrices \(\mathfrak{a}\) and \(\mathfrak{b}\) of the factors, and hence the determinant \(C=|\gamma_{il}|\) of \(S\cdot S'\) is equal to the product \(A\cdot B\) of the determinants of \(S\) and \(S'\).} Since its matrix uniquely determines each substitution, it follows from what we proved at the outset that \emph{for products of substitutions \(S\), \(S'\), \(\cdots\) the commutative law does not hold, but the associative law does:}
\[(S\cdot S')\cdot S''=S\cdot(S'\cdot S'').\tag{6}\]

If the determinant \(A\) of the substitution \Go{en-eq-429-3}{(3)} vanishes, then by \Go{en-f-FR1-71}{p. 71}, even when \(x_1'\), \(x_2'\), \(\cdots\), \(x_n'\) vary arbitrarily, there is at least one linear relation among \(x_1\), \(x_2\), \(\cdots\), \(x_n\) whose coefficients do not all vanish, and we call \(x_1\), \(x_2\), \(\cdots\), \(x_n\) ``linearly dependent.'' As we mean, however, to take \(x_1\), \(x_2\), \(\cdots\), \(x_n\) to be ``linearly independent'' from now on, let us admit in what follows only substitutions \(S\) whose determinants do not vanish. We call a substitution \(S\) whose determinant vanishes \emph{singular}. We will thus work from now on with \emph{nonsingular} substitutions. To bring our notation more into line with what we used for binary forms, we will again write \(s\) for the determinant of \(S\), and \(\mathfrak{s}\) for its matrix.

Of the forms in the independent variables \(x_1\), \(x_2\), \(\cdots\), \(x_n\) we will consider at first only those of the lowest degrees. Let a \emph{system of \(n\) linear forms} be given by
\[\EqKey{en-eq-431-7}\left\{\begin{array}{l} f_1(x_1,\cdots,x_n)=a_{11}x_1+a_{12}x_2+\cdots+a_{1n}x_n,\\ f_2(x_1,\cdots,x_n)=a_{21}x_1+a_{22}x_2+\cdots+a_{2n}x_n,\\ \hdotsfor{1}\\ f_n(x_1,\cdots,x_n)=a_{n1}x_1+a_{n2}x_2+\cdots+a_{nn}x_n \end{array}\right.\tag{7}\]
\NFolio{FR1}{150}We call the determinant \(D\) of the \(n^{2}\) coefficients and their matrix \(\mathfrak{d}\) \emph{the determinant} and \emph{the matrix of the system of forms} \Go{en-eq-431-7}{(7)}. Now transform the forms \Go{en-eq-431-7}{(7)} by the nonsingular substitution \Go{en-eq-429-3}{(3)}. For the coefficients of the transformed forms
\[\EqKey{en-eq-431-8}\varphi_i(x_1',\cdots,x_n')=a_{i1}'x_1'+a_{i2}'x_2'+\cdots+a_{in}'x_n',\quad i=1,2,\cdots,n\tag{8}\]
we find
\[\EqKey{en-eq-431-9}a_{ik}'=a_{i1}\alpha_{1k}+a_{i2}\alpha_{2k}+\cdots+a_{in}\alpha_{nk}.\tag{9}\]
Comparison with \Go{en-eq-427-1}{(1)} gives the theorem: \emph{We calculate the matrix \(\mathfrak{d}'\) and the determinant \(D'\) of the transformed forms \Go{en-eq-431-8}{(8)} from the original \(\mathfrak{d}\), \(D\) by the rules}
\[\EqKey{en-eq-431-10}\mathfrak{d}'=\mathfrak{d}\cdot\mathfrak{s},\quad D'=s\cdot D\tag{10}\]
\emph{so that \(D\) is an invariant of weight 1 of the system of forms \Go{en-eq-431-7}{(7)}.} Since \(D'\) vanishes if and only if \(D=0\), it follows from \Go{en-f-FR1-71}{p. 71} that \emph{the transformed forms \Go{en-eq-431-8}{(8)} are linearly dependent if and only if the original forms \Go{en-eq-431-7}{(7)} are.}

By a \emph{bilinear form} in two sets of \(n\) variables \(x_1\), \(x_2\), \(\cdots\), \(x_n\) and \(y_1\), \(y_2\), \(\cdots\), \(y_n\) we mean an expression
\[\EqKey{en-eq-432-11}f(x_1,\cdots,x_n|y_1,\cdots,y_n)=\sum_{i,k}a_{ik}y_ix_k\tag{11}\]
where the sum extends over all \(n^{2}\) combinations of indices \(i\), \(k\). This expression is homogeneous and linear in each of the two sets of variables. To get the bilinear form \Go{en-eq-432-11}{(11)} we can multiply the \(n\) forms \Go{en-eq-431-7}{(7)} by \(y_1\), \(y_2\), \(\cdots\), \(y_n\), respectively, and add. We call our determinant \(D=|a_{ik}|\) and its matrix \(\mathfrak{d}\) \emph{the determinant} and \emph{the matrix of the bilinear form} \Go{en-eq-432-11}{(11)}. Suppose we apply the nonsingular substitution \Go{en-eq-429-3}{(3)} at first to \(x_1\), \(x_2\), \(\cdots\), \(x_n\) alone, taking the form \Go{en-eq-432-11}{(11)} into
\[\EqKey{en-eq-432-12}\psi(x_1',\cdots,x_n'|y_1,\cdots,y_n)=\sum_{i,k}a_{ik}''y_ix_k'\tag{12}\]
where the \(a_{ik}''\) are the \(a_{ik}'\) calculated in \Go{en-eq-431-9}{(9)}. The determinant \(D''\) and the matrix \(\mathfrak{d}''\) of the form \Go{en-eq-432-12}{(12)} are thus the products \(s\cdot D\) and \(\mathfrak{d}\cdot\mathfrak{s}\) already calculated in \Go{en-eq-431-10}{(10)}. If \(y_1\), \(y_2\), \(\cdots\), \(y_n\) are cogredient with \(x_1\), \(x_2\), \(\cdots\), \(x_n\), so that we now apply the substitution
\[y_i=\alpha_{i1}y_1'+\alpha_{i2}y_2'+\cdots+\alpha_{in}y_n',\quad i=1,2,\cdots,n\]
to the \(y\) as well, the form \Go{en-eq-432-12}{(12)} goes over into
\[\EqKey{en-eq-432-13}\varphi(x_1',\cdots,x_n'|y_1',\cdots,y_n')=\sum_{i,k}a_{ik}'y_i'x_k'\tag{13}\]
where the \(a_{ik}'\) are given by
\[a_{ik}'=\alpha_{1i}a_{1k}''+\alpha_{2i}a_{2k}''+\cdots+\alpha_{ni}a_{nk}''\tag{14}\]
The matrix \(\mathfrak{d}'\) of the form \Go{en-eq-432-13}{(13)} is thus the product \(\mathfrak{s}'\cdot\mathfrak{d}''\) of the matrix \(\mathfrak{s}'\) that comes from \(\mathfrak{s}\) by interchanging rows and columns and the matrix \(\mathfrak{d}''=\mathfrak{d}\cdot\mathfrak{s}\) of the form \Go{en-eq-432-12}{(12)}.

\NFolio{FR1}{151}In accordance with the associative law, which gives
\[\mathfrak{d}'=\mathfrak{s}'\cdot(\mathfrak{d}\cdot\mathfrak{s})=(\mathfrak{s}'\cdot\mathfrak{d})\cdot\mathfrak{s}\tag{15}\]
we can also arrive at the form \Go{en-eq-432-13}{(13)} by applying the substitution \Go{en-eq-429-3}{(3)} first to the \(y\) and then to the \(x\), or again by applying the substitution \Go{en-eq-429-3}{(3)} to both sets of variables at once. If we bear in mind further that the matrices \(\mathfrak{s}\) and \(\mathfrak{s}'\) have the same determinant \(s\), we have the theorem: \emph{If the \(x\) and \(y\) in a bilinear form \Go{en-eq-432-11}{(11)}, as ``cogredient'' sets of variables, undergo a nonsingular substitution \Go{en-eq-429-3}{(3)} simultaneously, then \(\mathfrak{d}'\), \(D'\) for the transformed form \Go{en-eq-432-13}{(13)} are given by}
\[\EqKey{en-eq-433-16}\mathfrak{d}'=\mathfrak{s}'\cdot\mathfrak{d}\cdot\mathfrak{s},\quad D'=s^{2}\cdot D\tag{16}\]
\emph{so that the determinant \(D\) of the bilinear form is an invariant of weight 2.}

If, in particular, \(a_{ki}=a_{ik}\), we call the bilinear form \Go{en-eq-432-11}{(11)}, its determinant \(D\) and the matrix of the latter \emph{symmetric.} If in this case we also replace \(y_i\) by \(x_i\), we arrive at the \emph{quadratic form in \(n\) variables}
\[\EqKey{en-eq-434-17}f(x_1,x_2,\cdots,x_n)=\sum_{i,k}a_{ik}x_ix_k\tag{17}\]
or, explicitly,
\[\begin{aligned} f(x_1,\cdots,x_n)=a_{11}x_1^{2}+a_{22}x_2^{2}+\cdots+a_{nn}x_n^{2}+2a_{12}x_1x_2+\cdots&\\ \cdots+2a_{n-1,n}x_{n-1}x_n.& \end{aligned}\tag{18}\]
For \(\mathfrak{d}\) we keep the name \emph{matrix of the quadratic form}, while from now on we call \(D\) \emph{the discriminant of the quadratic form} \Go{en-eq-434-17}{(17)}. The last theorem gives us at once the following one: \emph{A nonsingular substitution \Go{en-eq-429-3}{(3)} transforms the form \Go{en-eq-434-17}{(17)} into}
\[\varphi(x_1',x_2',\cdots,x_n')=\sum_{i,k}a_{ik}'x_i'x_k'\tag{19}\]
\emph{where \(\mathfrak{d}'\) and \(D'\) for the transformed form are given by \Go{en-eq-433-16}{(16)}, so that \(D\) is an invariant of weight 2, and hence \(D'\) vanishes if and only if \(D\) vanishes.}

The notions of the \emph{Jacobian}, the \emph{Hessian determinant} and the \emph{polar} developed on \Go{en-f-FR1-131}{p. 131} extend readily to forms of arbitrary degrees in \(n\) variables \(x_1\), \(x_2\), \(\cdots\), \(x_n\). In keeping with equation \Go{en-eq-383-11}{(11)}, \Go{en-f-FR1-131}{p. 131}, the Jacobian \(Q\) of any \(n\) forms \(f_1\), \(f_2\), \(\cdots\), \(f_n\) is given by
\[Q(x_1,\cdots,x_n)=\begin{vmatrix} \frac{\partial f_1}{\partial x_1},&\frac{\partial f_1}{\partial x_2},&\cdots,&\frac{\partial f_1}{\partial x_n}\\[7pt] \frac{\partial f_2}{\partial x_1},&\frac{\partial f_2}{\partial x_2},&\cdots,&\frac{\partial f_2}{\partial x_n}\\[7pt] \hdotsfor{4}\\ \frac{\partial f_n}{\partial x_1},&\frac{\partial f_n}{\partial x_2},&\cdots,&\frac{\partial f_n}{\partial x_n} \end{vmatrix}\tag{20}\]
\NFolio{FR1}{152}while for the Hessian determinant \(H\) of any form \(f\) we have
\[\EqKey{en-xq-152-21}H(x_1,\cdots,x_n)=\begin{vmatrix} \frac{\partial^{2}f}{\partial x_1^{2}},&\frac{\partial^{2}f}{\partial x_1\partial x_2},&\cdots,&\frac{\partial^{2}f}{\partial x_1\partial x_n}\\[7pt] \frac{\partial^{2}f}{\partial x_2\partial x_1},&\frac{\partial^{2}f}{\partial x_2^{2}},&\cdots,&\frac{\partial^{2}f}{\partial x_2\partial x_n}\\[7pt] \hdotsfor{4}\\ \frac{\partial^{2}f}{\partial x_n\partial x_1},&\frac{\partial^{2}f}{\partial x_n\partial x_2},&\cdots,&\frac{\partial^{2}f}{\partial x_n^{2}} \end{vmatrix}\tag{21}\]
and we define the first polar by
\[y_1\frac{\partial f}{\partial x_1}+y_2\frac{\partial f}{\partial x_2}+\cdots+y_n\frac{\partial f}{\partial x_n}.\tag{22}\]

All these expressions retain their invariant character for arbitrary \(n\). In the cases that concern us here this is at once clear from what precedes. For the Jacobian of the \(n\) linear forms \Go{en-eq-431-7}{(7)} is simply their determinant \(D\), and likewise the Hessian determinant of a quadratic form is the discriminant of the form multiplied by \(2^{n}\). Finally, the first polar of a quadratic form is the corresponding symmetric bilinear form multiplied by 2.

\Head{\SecKey{1.5-s7}\HeadMark{1.5-h437}{§ 7. Rank of a Quadratic Form}§ 7. Rank of a Quadratic Form.}
If the substitution \(S\) given by equations \Go{en-eq-429-3}{(3)}, \Go{en-f-FR1-148}{p. 148}, is nonsingular, we can solve those equations for \(x_1'\), \(x_2'\), \(\cdots\), \(x_n'\) (cf. \Go{en-f-FR1-77}{p. 77}) and find
\[\EqKey{en-eq-438-1}x_k'=s^{-1}(\alpha_{1k}'x_1+\alpha_{2k}'x_2+\cdots+\alpha_{nk}'x_n),\quad k=1,2,\cdots,n\tag{1}\]
where the \(\alpha_{ik}'\) are the cofactors of the elements \(\alpha_{ik}\) of the determinant \(s\). We call this substitution \Go{en-eq-438-1}{(1)} the \emph{inverse} of \(S\) and shall denote it by \(S'\). By \Go{en-f-FR1-66}{p. 66} its determinant is \(s^{-1}\), so it too is nonsingular.

Now let a bilinear form \Go{en-eq-432-11}{(11)}, \Go{en-f-FR1-150}{p. 150}, be given with arbitrarily chosen coefficients \(a_{ik}\). We call the matrix \(\mathfrak{d}\) of these \(n^{2}\) elements \(a_{ik}\) singular or nonsingular according as its rank is \(r<n\) or \(=n\). The nonsingular substitution \(S\) applied to the \(x\) gives the transformed form \Go{en-eq-432-12}{(12)}, \Go{en-f-FR1-150}{p. 150}, with matrix \(\mathfrak{d}\cdot\mathfrak{s}\), whose elements we calculate by rule \Go{en-eq-431-9}{(9)}, \Go{en-f-FR1-150}{p. 150}. If we write down a determinant of order \((r+1)\) of this matrix \(\mathfrak{d}'=\mathfrak{d}\cdot\mathfrak{s}\), we see from the law \Go{en-eq-431-9}{(9)}, \Go{en-f-FR1-150}{p. 150}, that we can express this determinant linearly and homogeneously in the determinants of order \((r+1)\) of the matrix made up of the \((r+1)\) rows of \(\mathfrak{d}\) in question. But these last determinants are all equal to 0, since \(\mathfrak{d}\) has rank \(r\). Hence the rank \(r'\) of \(\mathfrak{d}'=\mathfrak{d}\cdot\mathfrak{s}\) is certainly \(\leqq r\). Now the nonsingular substitution \(S'\) found in \Go{en-eq-438-1}{(1)} transforms the form \Go{en-eq-432-12}{(12)}, \Go{en-f-FR1-150}{p. 150}, back into the original form \Go{en-eq-432-11}{(11)}, \Go{en-f-FR1-150}{p. 150}. Thus by the argument we have just given, the rank \(r\) of the \NFolio{FR1}{153}original form is \(\leqq r'\). We must therefore have \(r'=r\). Applying the substitution \(S\) to the \(y\), we find in the same way that the rank of the matrix \(\mathfrak{s}'\cdot\mathfrak{d}\) equals that of \(\mathfrak{d}\). \emph{If we multiply a matrix of order \(n\) and rank \(r\) by a nonsingular matrix of order \(n\), taking the factors in either order, the product again has rank \(r\).}

By the rank \(r\) of a bilinear or a quadratic form we will from now on mean the rank of the corresponding matrix \(\mathfrak{d}\). From the theorem just proved and the first equation \Go{en-eq-433-16}{(16)}, \Go{en-f-FR1-151}{p. 151}, we then have the theorem: \emph{The rank \(r\) of a bilinear or a quadratic form does not change when the form undergoes a nonsingular linear substitution, that is, the transformed form has the same rank as the original.}

The following argument brings out the significance of the rank \(r\) of a quadratic form. With the coefficients of the form we set up the \(n\) homogeneous linear equations
\[\EqKey{en-eq-441-2}\left\{\begin{aligned} &a_{11}x_1+a_{12}x_2+\cdots+a_{1n}x_n=0,\\ &a_{21}x_1+a_{22}x_2+\cdots+a_{2n}x_n=0,\\ &\hdotsfor{1}\\ &a_{n1}x_1+a_{n2}x_2+\cdots+a_{nn}x_n=0 \end{aligned}\right.\tag{2}\]
with a determinant of rank \(r\). By the theorems developed on \Go{en-f-FR1-80}{pp. 80} ff., this system of \(n\) homogeneous linear equations has \((n-r)\) linearly independent systems of solutions, which we will denote by
\[\EqKey{en-eq-441-3}\begin{matrix} \alpha_{1,r+1}, & \alpha_{2,r+1}, & \cdots, & \alpha_{n,r+1},\\ \hdotsfor{4}\\ \alpha_{1,n}, & \alpha_{2,n}, & \cdots, & \alpha_{nn} \end{matrix}\tag{3}\]
and in terms of which (though this need not concern us further here) we can express all systems of solutions of \Go{en-eq-441-2}{(2)} in the way indicated in the place cited, by means of \((n-r)\) arbitrarily chosen factors \(\sigma\). We thus have the \(n(n-r)\) equations
\[\EqKey{en-eq-441-4}a_{i1}\alpha_{1k}+a_{i2}\alpha_{2k}+\cdots+a_{in}\alpha_{nk}=0,\quad i=1,\cdots,n;\ k=r+1,\cdots,n\tag{4}\]
and the linear independence of the solutions \Go{en-eq-441-3}{(3)} amounts to saying that the matrix \Go{en-eq-441-3}{(3)} has rank \((n-r)\). But then we can easily put \(r\) rows at the head of this matrix in such a way that
\[\EqKey{en-eq-441-5}\begin{matrix} \alpha_{11}, & \alpha_{21}, & \cdots, & \alpha_{n1},\\ \alpha_{12}, & \alpha_{22}, & \cdots, & \alpha_{n2},\\ \hdotsfor{4}\\ \alpha_{1n}, & \alpha_{2n}, & \cdots, & \alpha_{nn} \end{matrix}\tag{5}\]
is a nonsingular square matrix\Fn{For example, by rearranging the unknowns in \Go{en-eq-441-2}{(2)} if necessary, we can make the last principal minor of order \((n-r)\) of the determinant belonging to the matrix \Go{en-eq-441-5}{(5)} different from \(0\). If we then put \(\alpha_{11}=\alpha_{22}=\cdots=\alpha_{rr}=1\) and set the remaining elements of the first \(r\) rows of \Go{en-eq-441-5}{(5)} equal to \(0\), we have a nonsingular matrix.}.

\NFolio{FR1}{154}Interchanging rows and columns, we now form the nonsingular substitution with matrix \(\mathfrak{s}\),
\[\EqKey{en-eq-442-6}x_i=\alpha_{i1}x_1'+\alpha_{i2}x_2'+\cdots+\alpha_{in}x_n',\quad i=1,2,\cdots,n\tag{6}\]
and turn first to the matrix of the \(a_{ik}''\), denoted on \Go{en-f-FR1-150}{p. 150} by \(\mathfrak{d}''=\mathfrak{d}\cdot\mathfrak{s}\), whose last \((n-r)\) columns, by equations \Go{en-eq-441-4}{(4)}, consist entirely of elements \(0\):
\[\EqKey{en-eq-442-7}\begin{matrix} a_{11}'', & \cdots, & a_{1r}'', & 0, & \cdots, & 0,\\ a_{21}'', & \cdots, & a_{2r}'', & 0, & \cdots, & 0,\\ \hdotsfor{6}\\ a_{n1}'', & \cdots, & a_{nr}'', & 0, & \cdots, & 0. \end{matrix}\tag{7}\]
Thus the product of the matrices \Go{en-eq-441-5}{(5)} and \Go{en-eq-442-7}{(7)}, which gives us the matrix \(\mathfrak{d}'=\mathfrak{s}'\cdot(\mathfrak{d}\cdot\mathfrak{s})\) of the transformed quadratic form, will also have nothing but elements \(0\) in its last \((n-r)\) columns. But the matrix of a quadratic form is symmetric, so that the last \((n-r)\) rows of the matrix \(\mathfrak{d}'\) likewise consist entirely of elements \(0\).

The form transformed by the substitution \Go{en-eq-442-6}{(6)} thus contains only the variables \(x_1'\), \(x_2'\), \(\cdots\), \(x_r'\). On the other hand, we certainly cannot transform the quadratic form of rank \(r\) into one in fewer than \(r\) variables. For otherwise the rank of the transformed form would be \(<r\), whereas we know that the rank is unaltered by a linear transformation. We have, then, the following theorem, which makes clear the significance of the rank of a quadratic form: \emph{A quadratic form \(f(x_1,\penalty300 x_2,\penalty300 \cdots,\penalty300 x_n)\) of rank \(r\) can be transformed by a nonsingular substitution into a form in \(r\) variables, but not into one in fewer than \(r\) variables.}

\Head{\SecKey{1.5-s8}\HeadMark{1.5-h444}{§ 8. Canonical Form of a Quadratic Form in n Variables}§ 8. Canonical Form of a Quadratic Form in \(n\) Variables.}
We have the following theorem: \emph{A quadratic form \(f(x_1,\penalty300 x_2,\penalty300 \cdots,\penalty300 x_n)\) of rank \(r\) can be transformed by a nonsingular substitution into a form consisting of just \(r\) square terms:}
\[\EqKey{en-eq-445-1}f=b_1x_1'^2+b_2x_2'^2+\cdots+b_rx_r'^2.\tag{1}\]

We make this passage in several transformations. In combining them into a single transformation we will then have occasion to use what we showed at the beginning of \Go{en-1.5-s6}{§ 6} (\Go{en-f-FR1-148}{p. 148}). In particular, we can combine several nonsingular substitutions applied in succession into a single nonsingular substitution. For the determinant of the composite substitution is equal to the product of the determinants of the substitutions that compose it.

First, following \Go{en-1.5-s7}{§ 7}, we will pass to a transformed form in just \(r\) variables \(x_1'\), \(x_2'\), \(\cdots\), \(x_r'\), from which the remaining variables \(x_{r+1}'\), \(\cdots\), \(x_n'\) have thus dropped out. Any further substitution that affects only \(x_1'\), \(x_2'\), \(\cdots\), \(x_r'\) can, incidentally, at once be \NFolio{FR1}{155}extended to a substitution in \(x_1'\), \(x_2'\), \(\cdots\), \(x_n'\) by adjoining the \((n-r)\) equations \(x_{r+1}'=x_{r+1}''\), \(\cdots\), \(x_n'=x_n''\).

Dropping the superscripts on the new variables and coefficients, we now write our form as
\[\EqKey{en-eq-448-2}f=a_{11}x_1^2+\cdots+a_{rr}x_r^2+2a_{12}x_1x_2+\cdots+2a_{r-1,r}x_{r-1}x_r\tag{2}\]
and prove the theorem just stated by mathematical induction. The theorem is true for \(r=1\), where each form already has the shape \(a_{11}x_1^2\). Suppose we have already proved it for forms in fewer than \(r\) variables. We must then show that it holds for forms in \(r\) variables as well.

Suppose first that the coefficients of the square terms in \Go{en-eq-448-2}{(2)} do not all vanish. We may then assume \(a_{11}\neq 0\), interchanging indices if necessary. The difference
\[f-\frac{1}{a_{11}}(a_{11}x_1+a_{12}x_2+\cdots+a_{1r}x_r)^2\tag{3}\]
is then a quadratic form \(\varphi(x_2,\cdots,x_r)\) involving only \(x_2\), \(x_3\), \(\cdots\), \(x_r\). We now transform by the nonsingular substitution
\[\begin{aligned} &x_1=a_{11}^{-1}(x_1'-a_{12}x_2'-a_{13}x_3'-\cdots-a_{1r}x_r'),\\ &x_2=x_2',\ x_3=x_3',\cdots,x_r=x_r', \end{aligned}\]
which gives
\[a_{11}x_1+a_{12}x_2+\cdots+a_{1r}x_r=x_1'\]
and find for the transformed form
\[f=a_{11}^{-1}x_1'^2+\varphi(x_2',x_3',\cdots,x_r').\tag{4}\]
Now by hypothesis we can transform the form \(\varphi\) into a sum of \((r-1)\) square terms by a further substitution changing only \(x_2'\), \(\cdots\), \(x_r'\). This proves the theorem in the present case.

If all the square terms in \Go{en-eq-448-2}{(2)} drop out, surely the remaining terms cannot all drop out too. For otherwise we should have \(r=0\) and the form would vanish identically, a case we may take as excluded. We may now assume \(a_{12}\neq 0\), interchanging indices if necessary. But then we recognize in
\[f-\frac{2}{a_{12}}(a_{12}x_2+a_{13}x_3+\cdots+a_{1r}x_r)(a_{21}x_1+a_{23}x_3+a_{24}x_4+\cdots+a_{2r}x_r)\]
where we take \(a_{21}=a_{12}\), a quadratic form \(\psi(x_3,\penalty300 x_4,\penalty300 \cdots,\penalty300 x_r)\) depending only on \(x_3\), \(\cdots\), \(x_r\). We now apply the nonsingular substitution
\[\begin{aligned} &x_1=a_{21}^{-1}(x_2'-a_{23}x_3'-a_{24}x_4'-\cdots-a_{2r}x_r'),\\ &x_2=a_{12}^{-1}(x_1'-a_{13}x_3'-a_{14}x_4'-\cdots-a_{1r}x_r'),\\ &x_3=x_3',\ x_4=x_4',\ \cdots,x_r=x_r' \end{aligned}\]
from which we \NFolio{FR1}{156}find
\[\begin{aligned} &a_{12}x_2+a_{13}x_3+\cdots+a_{1r}x_r=x_1',\\ &a_{21}x_1+a_{23}x_3+\cdots+a_{2r}x_r=x_2' \end{aligned}\]
The form \(f\) takes the transformed shape
\[f=2a_{12}^{-1}x_1'x_2'+\psi(x_3',x_4',\cdots,x_r')\]
so that by the further nonsingular substitution
\[x_1'=x_1''+x_2'',\quad x_2'=x_1''-x_2'',\quad x_3'=x_3'',\cdots,x_r'=x_r''\]
we arrive at the transformed form
\[f=2a_{12}^{-1}x_1''^2-2a_{12}^{-1}x_2''^2+\psi(x_3'',x_4'',\cdots,x_r'').\tag{5}\]
By hypothesis we can transform \(\psi\) into a sum of \((r-2)\) square terms by a nonsingular substitution changing only \(x_3''\), \(\cdots\), \(x_r''\). Our theorem is now proved in full generality.

If we now transform the form \Go{en-eq-445-1}{(1)} by the nonsingular substitution
\[\EqKey{en-eq-451-6}x_1'=\frac{1}{\sqrt{b_1}}x_1'',\quad x_2'=\frac{1}{\sqrt{b_2}}x_2'',\quad\cdots,\quad x_r'=\frac{1}{\sqrt{b_r}}x_r''\tag{6}\]
we arrive at the \emph{canonical form of a quadratic form of rank \(r\) in \(n\) variables,}
\[\EqKey{en-eq-451-7}f=x_1''^2+x_2''^2+\cdots+x_r''^2\tag{7}\]
which we can thus always reach by a nonsingular substitution.

With this form before us we can discuss the question of the \emph{reducibility of a quadratic form \(f(x_1,\penalty300 x_2,\penalty300 \cdots,\penalty300 x_n)\)}. Clearly we are dealing here with a property of the form that a linear transformation does not destroy. It is enough, then, to test the canonical form
\[f=x_1^2+x_2^2+\cdots+x_r^2\tag{8}\]
for reducibility. In the two lowest cases \(r=1\) and \(r=2\) the form is certainly reducible, for it splits into linear factors, \(x_1\cdot x_1\) and \((x_1+ix_2)(x_1-ix_2)\), respectively. For \(r\geqq 3\), if the form were reducible, we should have an equation
\[x_1^2+x_2^2+\cdots+x_r^2=(e_1x_1+e_2x_2+\cdots+e_rx_r)(e_1^{-1}x_1+e_2^{-1}x_2+\cdots+e_r^{-1}x_r)\]
with coefficients \(e\) different from \(0\). Since no terms in \(x_1x_2\), \(x_1x_3\) and \(x_2x_3\) occur on the left, \(e_1\), \(e_2\), \(e_3\) would have to satisfy the equations
\[e_1^2+e_2^2=0,\quad e_1^2+e_3^2=0,\quad e_2^2+e_3^2=0\]
which, however, admit no solutions \(e_1\), \(e_2\), \(e_3\) different from \(0\). Thus if we again exclude forms that vanish identically, we have the following theorem: \emph{A quadratic form \(f(x_1,\penalty300 x_2,\penalty300 \cdots,\penalty300 x_n)\) in \(n\) variables is reducible if and only if its rank \(r\) is equal to \(1\) or to \(2\).}

So far the variables and coefficients of \(f\) have been arbitrary complex quantities. An important extension of our argument comes into play if we now take the variables and coefficients of the form to be \emph{real} and accordingly transform it only by \emph{real} nonsingular \NFolio{FR1}{157}substitutions. In bringing the form into the shape \Go{en-eq-445-1}{(1)} we used only rational operations, so we stay in the real domain. The substitution \Go{en-eq-451-6}{(6)}, on the other hand, which led to the canonical form \Go{en-eq-451-7}{(7)}, is now real only if all the coefficients \(b\) in \Go{en-eq-445-1}{(1)} are positive. With real substitutions we cannot, then, always reach this canonical form \Go{en-eq-451-7}{(7)}, but must distinguish according as the coefficients \(b_1\), \(b_2\), \(\cdots\), \(b_r\), all different from \(0\), are positive or negative. Let \(\mu\) of them be \(>0\) and thus \(r-\mu\) negative. We imagine the \(\mu\) positive terms placed first\Fn{A permutation of the \(x\) is a nonsingular substitution.}. \emph{In place of \Go{en-eq-451-7}{(7)} we then have the canonical form}
\[\EqKey{en-eq-453-9}x_1^2+x_2^2+\cdots+x_{\mu}^2-x_{\mu+1}^2-\cdots-x_r^2\tag{9}\]
\emph{which we can reach by a ``real'' nonsingular substitution. Thus for real quadratic forms \(f(x_1,\penalty300 x_2,\penalty300 \cdots,\penalty300 x_n)\) of rank \(r\), if we use real substitutions alone, we have to distinguish \((r+1)\) different canonical forms corresponding to the possibilities \(\mu=0,\penalty300 1,\penalty300 2,\penalty300 \cdots,\penalty300 r\).}

For any one form \(f(x_1,\penalty300 x_2,\penalty300 \cdots,\penalty300 x_n)\) we can carry out the transformation to a canonical form \Go{en-eq-453-9}{(9)} in many different ways. Here we have the theorem known as the \emph{``law of inertia of quadratic forms''}: \emph{If we transform a quadratic form \(f(x_1,\penalty300 x_2,\penalty300 \cdots,\penalty300 x_n)\) of rank \(r\) with real coefficients into the canonical form \Go{en-eq-453-9}{(9)} by a real nonsingular substitution, then, however we carry out this transformation in other respects, the number \(\mu\) of positive squares that occur is a number fixed by the form \(f\)}\Fn{\Sp{Sylvester} published the law of inertia of quadratic forms in 1852 in the Phylosophical Magazine.}. Let the substitution \(S\) inverse to the substitution \(S'\),
\[x_i'=\alpha_{i1}x_1+\alpha_{i2}x_2+\cdots+\alpha_{in}x_n,\quad i=1,2,\cdots,n\]
transform the form \(f\) into
\[\EqKey{en-eq-454-10}x_1'^2+x_2'^2+\cdots+x_{\mu}'^2-x_{\mu+1}'^2-\cdots-x_r'^2\tag{10}\]
and let the substitution inverse to
\[x_i''=\beta_{i1}x_1+\beta_{i2}x_2+\cdots+\beta_{in}x_n,\quad i=1,2,\cdots,n\]
on the other hand transform it into
\[\EqKey{en-eq-454-11}x_1''^2+x_2''^2+\cdots+x_{\nu}''^2-x_{\nu+1}''^2-\cdots-x_r''^2.\tag{11}\]
If in \Go{en-eq-454-10}{(10)} and \Go{en-eq-454-11}{(11)} we imagine the \(x'\), \(x''\) replaced by their expressions in the original \(x_1\), \(x_2\), \(\cdots\), \(x_n\), the equation
\[\EqKey{en-eq-454-12}x_1'^2+\cdots+x_{\mu}'^2-x_{\mu+1}'^2-\cdots-x_r'^2=x_1''^2+\cdots+x_{\nu}''^2-x_{\nu+1}''^2-\cdots-x_r''^2\tag{12}\]
is an identity in \(x_1\), \(x_2\), \(\cdots\), \(x_n\). We now suppose that the numbers \(\mu\) and \(\nu\) are different and that, say, \(\mu<\nu\). \NFolio{FR1}{158}We can then argue as follows. The number \((\mu+n-\nu)\) of homogeneous linear equations
\[\EqKey{en-eq-454-13}\left\{\begin{aligned} &\alpha_{11}x_1&&+\alpha_{12}x_2&&+\cdots+\alpha_{1n}x_n&&=0,\\ &\hdotsfor{7}\\ &\alpha_{\mu 1}x_1&&+\alpha_{\mu 2}x_2&&+\cdots+\alpha_{\mu n}x_n&&=0,\\ &\beta_{\nu+1,1}x_1&&+\beta_{\nu+1,2}x_2&&+\cdots+\beta_{\nu+1,n}x_n&&=0,\\ &\hdotsfor{7}\\ &\beta_{n1}x_1&&+\beta_{n2}x_2&&+\cdots+\beta_{nn}x_n&&=0 \end{aligned}\right.\tag{13}\]
is smaller than the number \(n\) of unknowns. Thus by \Go{en-f-FR1-80}{pp. 80} ff. we can give a system of real solutions \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_n\) of equations \Go{en-eq-454-13}{(13)} that do not all vanish. If we now put
\[\begin{aligned} &\alpha_{i1}\varepsilon_1+\alpha_{i2}\varepsilon_2+\cdots+\alpha_{in}\varepsilon_n=\eta_i,\quad i=\mu+1,\cdots,r,\\ &\beta_{i1}\varepsilon_1+\beta_{i2}\varepsilon_2+\cdots+\beta_{in}\varepsilon_n=\zeta_i,\quad i=1,2,\cdots,\nu, \end{aligned}\]
and substitute \(x_1=\varepsilon_1\), \(x_2=\varepsilon_2\), \(\cdots\), \(x_n=\varepsilon_n\) in equation \Go{en-eq-454-12}{(12)}, we find
\[-\eta_{\mu+1}^2-\eta_{\mu+2}^2-\cdots-\eta_r^2=\zeta_1^2+\zeta_2^2+\cdots+\zeta_{\nu}^2.\]
Now the \(\eta\) and \(\zeta\) are all real, so the last equation shows that they all vanish. Thus the \(\varepsilon\) satisfy the \(n\) equations
\[\beta_{i1}\varepsilon_1+\beta_{i2}\varepsilon_2+\cdots+\beta_{in}\varepsilon_n=0,\quad i=1,2,\cdots,n\]
and since the \(\varepsilon\) are not all equal to \(0\), the determinant \(|\beta_{ik}|\) vanishes. But this contradicts the fact that a nonsingular substitution gave us the form \Go{en-eq-454-11}{(11)}. We must therefore reject the assumption \(\mu\neq\nu\).

A real quadratic form thus has \emph{two} integers invariant under real linear transformations, the rank \(r\) and the number \(\mu\) of positive squares in the corresponding canonical forms. In the two extreme cases \(\mu=r\) and \(\mu=0\) a corresponding canonical form contains only positive or only negative squares, respectively. We then say the quadratic form is \emph{definite}, and we distinguish \emph{positive} and \emph{negative definite forms} according as \(\mu=r\) or \(\mu=0\). For real values of the variables a definite form always takes values of just one sign. Outside these extreme cases, when the canonical form has both positive and negative squares, we call the form \(f(x_1,\penalty300 x_2,\penalty300 \cdots,\penalty300 x_n)\) \emph{indefinite.}

\Head{\SecKey{1.5-s9}\HeadMark{1.5-h456}{§ 9. More on the Canonical Form of a Real Quadratic Form}§ 9. More on the Canonical Form of a Real Quadratic Form.}
Our last results are closely connected with the discussion on \Go{en-f-FR1-75}{pp. 75} ff. of the sequences of principal minors of a symmetric determinant. Again let the quadratic form \(f(x_1,\penalty300 x_2,\penalty300 \cdots,\penalty300 x_n)\) have real coefficients, and let its discriminant, the symmetric determinant
\[\EqKey{en-eq-457-1}D=\begin{vmatrix} a_{11}, & a_{12}, & \cdots, & a_{1n}\\ a_{21}, & a_{22}, & \cdots, & a_{2n}\\ \hdotsfor{4}\\ a_{n1}, & a_{n2}, & \cdots, & a_{nn} \end{vmatrix}\tag{1}\]
\NFolio{FR1}{159}have rank \(r\). We imagine the terms of the form rearranged if necessary and the indices changed accordingly, so that the determinant of order \((n-r)\) at the extreme right of the matrix \Go{en-eq-441-3}{(3)}, \Go{en-f-FR1-153}{p. 153}, does not vanish. Following the note on \Go{en-f-FR1-153}{p. 153}, we then apply the nonsingular substitution \Go{en-eq-442-6}{(6)}, \Go{en-f-FR1-154}{p. 154}, in the special form
\[\EqKey{en-eq-457-2}\left\{\begin{aligned} &x_1&&=x_1'+\alpha_{1,r+1}x_{r+1}'&&+\cdots+\alpha_{1n}x_n',\\ &x_2&&=x_2'+\alpha_{2,r+1}x_{r+1}'&&+\cdots+\alpha_{2n}x_n',\\ &\hdotsfor{5}\\ &x_r&&=x_r'+\alpha_{r,r+1}x_{r+1}'&&+\cdots+\alpha_{rn}x_n',\\ &x_{r+1}&&=\phantom{x_r'+{}}\alpha_{r+1,r+1}x_{r+1}'&&+\cdots+\alpha_{r+1,n}x_n',\\ &\hdotsfor{5}\\ &x_n&&=\phantom{x_r'+{}}\alpha_{n,r+1}x_{r+1}'&&+\cdots+\alpha_{nn}x_n' \end{aligned}\right.\tag{2}\]
and by \Go{en-f-FR1-154}{p. 154} arrive at a transformed form containing only the variables \(x_1'\), \(x_2'\), \(\cdots\), \(x_r'\). All the other terms thus drop out because their coefficients vanish. But thanks to the special way in which we have built up the substitution \Go{en-eq-457-2}{(2)}, \emph{all terms in the transformed form that involve only \(x_1'\), \(x_2'\), \(\cdots\), \(x_r'\) again have their original coefficients:}
\[\EqKey{en-eq-457-3}\begin{gathered} f(x_1,x_2,\cdots,x_n)=f(x_1',x_2',\cdots,x_r',x_{r+1}',\cdots,x_n')=\sum_{i,k}a_{ik}x_i'x_k',\\ i,k=1,2,\cdots,r. \end{gathered}\tag{3}\]
Since the form no longer contains the variables \(x_{r+1}'\), \(\cdots\), \(x_n'\), we call it simply \(f(x_1',\penalty300 x_2',\penalty300 \cdots,\penalty300 x_r')\). Its discriminant, which by \Go{en-f-FR1-153}{p. 153} again has rank \(r\), is the principal minor of order \(r\),
\[\EqKey{en-eq-457-4}M^{(r)}=\begin{vmatrix} a_{11}, & a_{12}, & \cdots, & a_{1r}\\ a_{21}, & a_{22}, & \cdots, & a_{2r}\\ \hdotsfor{4}\\ a_{r1}, & a_{r2}, & \cdots, & a_{rr} \end{vmatrix}\tag{4}\]
of the symmetric determinant \Go{en-eq-457-1}{(1)}. Thus \(M^{(r)}\neq 0\).

By rearranging the remaining variables once more if necessary and making the corresponding interchange of rows and columns in the determinant \Go{en-eq-457-4}{(4)}, we can now construct for the determinant \Go{en-eq-457-4}{(4)} a sequence of principal minors
\[\EqKey{en-eq-458-5}M^{(0)},\ M^{(1)},\ M^{(2)},\ \cdots,\ M^{(r)}\tag{5}\]
with the special properties listed on \Go{en-f-FR1-76}{p. 76}. Thus in the first place \(M^{(0)}=1\), \(M^{(r)}\neq 0\). But if an intermediate term \(M^{(\nu)}\) of the sequence \Go{en-eq-458-5}{(5)} should vanish, then \(M^{(\nu-1)}\) and \(M^{(\nu+1)}\) differ from \(0\) and have opposite signs. Moreover, all the principal minors of \Go{en-eq-457-4}{(4)} of order \(\nu\) that contain \(M^{(\nu-1)}\) then vanish.

Now suppose first that \(M^{(r-1)}\neq 0\). From the transformed form \Go{en-eq-457-3}{(3)} we construct the quadratic form
\[\EqKey{en-eq-459-6}f_1=f(x_1',x_2',\cdots,x_r')-\lambda x_r'^2\tag{6}\]
\NFolio{FR1}{160}with discriminant
\[\EqKey{en-eq-459-7}\begin{vmatrix} a_{11}, & a_{12}, & \cdots, & a_{1r}\\ a_{21}, & a_{22}, & \cdots, & a_{2r}\\ \hdotsfor{4}\\ a_{r1}, & a_{r2}, & \cdots, & a_{rr}-\lambda \end{vmatrix}=M^{(r)}-\lambda M^{(r-1)}\tag{7}\]
If we set this determinant equal to zero to find \(\lambda\), namely
\[\lambda=\frac{M^{(r)}}{M^{(r-1)}}\tag{8}\]
the form \(f_1\) acquires rank \((r-1)\). To transform it into a form in \((r-1)\) variables we must proceed as on \Go{en-f-FR1-153}{pp. 153} ff. and find a system of solutions corresponding to the system \Go{en-eq-441-3}{(3)}, \Go{en-f-FR1-153}{p. 153}. We have such a system in the cofactors
\[A_{r,1},\ A_{r,2},\ \cdots,\ A_{rr}=M^{(r-1)}\neq 0\]
of the elements of the last row of \Go{en-eq-459-7}{(7)} or \Go{en-eq-457-4}{(4)}. The nonsingular substitution modeled on \Go{en-eq-457-2}{(2)}\Fn{If we wish to think of this and the following substitutions as substitutions in \(n\) variables, we must leave unchanged all variables that do not occur.},
\[x_1'=x_1''+A_{r1}x_r'',\cdots,x_{r-1}'=x_{r-1}''+A_{r,r-1}x_r'',\ x_r'=A_{rr}x_r''\tag{9}\]
then transforms \(f_1\) into the quadratic form in the \((r-1)\) variables \(x_1''\), \(x_2''\), \(\cdots\), \(x_{r-1}''\),
\[\sum_{i,k}a_{i,k}x_i''x_k'',\quad i,k=1,2,\cdots,r-1\tag{10}\]
\emph{again with the original coefficients} as far as they still enter. But for the given form \(f\) we have from \Go{en-eq-459-6}{(6)} the representation
\[\EqKey{en-eq-459-11}f=\sum_{i,k}a_{ik}x_i''x_k''+\lambda A_{rr}^2x_r''^2,\quad i,k=1,2,\cdots,r-1.\tag{11}\]

In the second place, we may have \(M^{(r-1)}=0\). But then \(M^{(r-2)}\neq 0\), \(M^{(r)}\) and \(M^{(r-2)}\) have opposite signs, and besides \(M^{(r-1)}\) the other principal minor \(A_{r-1,r-1}\) of order \((r-1)\) of the determinant \Go{en-eq-457-4}{(4)} containing \(M^{(r-2)}\) also vanishes. In place of \Go{en-eq-459-6}{(6)} let us now construct the form
\[\EqKey{en-eq-460-12}f_2=f(x_1',x_2',\cdots,x_r')-2\lambda x_{r-1}'x_r'\tag{12}\]
with discriminant
\[\EqKey{en-eq-460-13}\begin{gathered} \begin{vmatrix} a_{11}, & \cdots, & a_{1,r-1}, & a_{1r}\\ \hdotsfor{4}\\ a_{r-1,1}, & \cdots, & a_{r-1,r-1}, & a_{r-1,r}-\lambda\\ a_{r1}, & \cdots, & a_{r,r-1}-\lambda, & a_{rr} \end{vmatrix}\\ =M^{(r)}-\lambda A_{r-1,r}-\lambda A_{r,r-1}-\lambda^2M^{(r-2)}, \end{gathered}\tag{13}\]
\NFolio{FR1}{161}where, as usual, \(A_{ik}\) stands for the cofactor of the element \(a_{ik}\) in the determinant \Go{en-eq-457-4}{(4)}. Since by symmetry \(A_{r-1,r}=A_{r,r-1}\), the rank of the form \Go{en-eq-460-12}{(12)} will be less than \(r\) if we substitute for \(\lambda\) a solution of the quadratic equation
\[\EqKey{en-eq-460-14}M^{(r)}-2\lambda A_{r-1,r}-\lambda^2M^{(r-2)}=0\tag{14}\]
But by theorem \Go{en-eq-222-7}{(7)}, \Go{en-f-FR1-68}{p. 68}, which we have already used several times on \Go{en-f-FR1-74}{pp. 74} ff., we have for the determinant \Go{en-eq-457-4}{(4)} the equation
\[A_{r-1,r-1}\cdot M^{(r-1)}-A_{r-1,r}^2=M^{(r-2)}M^{(r)}\]
and hence, since the first term vanishes,
\[\EqKey{en-eq-460-15}A_{r-1,r}^2+M^{(r-2)}M^{(r)}=0.\tag{15}\]
Thus the quadratic equation \Go{en-eq-460-14}{(14)} has only the one solution
\[\lambda=\frac{M^{(r)}}{A_{r-1,r}}\tag{16}\]
where by \Go{en-eq-460-15}{(15)} the denominator differs from \(0\).

If we now substitute this value \(\lambda\) in \Go{en-eq-460-13}{(13)}, the rank of this determinant becomes \(<r\). But it is \(\geqq r-2\), since \(M^{(r-2)}\neq 0\). Now the two principal minors of order \((r-1)\) of the determinant \Go{en-eq-460-13}{(13)} containing \(M^{(r-2)}\) are identical with the corresponding principal minors \(A_{r-1,r-1}\) and \(A_{rr}=M^{(r-1)}\) of the determinant \Go{en-eq-457-4}{(4)}. By hypothesis, however, these vanish. Since the only minor of order \(r\), namely the determinant \Go{en-eq-460-13}{(13)} itself, also vanishes, we have by the first theorem in \Go{en-1.2-s11}{§ 11}, \Go{en-f-FR1-73}{pp. 73} ff., \emph{that the rank of the determinant \Go{en-eq-460-13}{(13)}, and hence that of the quadratic form \Go{en-eq-460-12}{(12)}, is \((r-2)\).}

To transform the form \Go{en-eq-460-12}{(12)} into one in \((r-2)\) variables we must find, as in \Go{en-eq-441-3}{(3)}, \Go{en-f-FR1-153}{p. 153}, two linearly independent solutions of the \(r\) homogeneous linear equations belonging to the determinant \Go{en-eq-460-13}{(13)}. We solve the first \((r-2)\) of these equations,
\[\begin{aligned} &a_{11}x_1&&+a_{12}x_2&&+\cdots+a_{1r}x_r&&=0,\\ &\hdotsfor{7}\\ &a_{r-2,1}x_1&&+a_{r-2,2}x_2&&+\cdots+a_{r-2,r}x_r&&=0, \end{aligned}\]
by first putting \(x_r=0\) and then taking the determinants of order \((r-2)\), with the proper signs, of the matrix
\[\begin{matrix} a_{11}, & a_{12}, & \cdots, & a_{1,r-1}\\ \hdotsfor{4}\\ a_{r-2,1}, & a_{r-2,2}, & \cdots, & a_{r-2,r-1}, \end{matrix}\]
the last of which equals \(M^{(r-2)}\). In this way we get a first system of solutions
\[B_1,\ B_2,\ \cdots,\ B_{r-2},\ B_{r-1}=M^{(r-2)},\ 0.\]
\NFolio{FR1}{162}Taking \(x_{r-1}=0\), we find by the same method a second system of solutions
\[C_1,\ C_2,\ \cdots,\ C_{r-2},\ 0,\ C_r=M^{(r-2)}.\]
The two systems are obviously linearly independent and give us the nonsingular substitution
\[\begin{aligned} &x_1'&&=x_1''&&+B_1x_{r-1}''&&+C_1x_r'',\\ &\hdotsfor{7}\\ &x_{r-2}'&&=x_{r-2}''&&+B_{r-2}x_{r-1}''&&+C_{r-2}x_r'',\\ &x_{r-1}'&&=&&\phantom{{}+{}}M^{(r-2)}x_{r-1}'',&&\\ &x_r'&&=&&&&\phantom{{}+{}}M^{(r-2)}x_r''. \end{aligned}\]
for transforming the form. The transformed form has the shape
\[\sum_{i,k}a_{ik}x_i''x_k'',\quad i,k=1,2,\cdots,r-2\]
\emph{again with the original coefficients} as far as they still occur, and for the original form we get the representation
\[\EqKey{en-eq-462-17}f=\sum_{i,k}a_{ik}x_i''x_k''+2\lambda(M^{(r-2)})^2x_{r-1}''x_r''.\tag{17}\]

Finally apply the nonsingular substitution
\[x_{r-1}''=x_{r-1}'''-x_r''',\quad x_r''=x_{r-1}'''+x_r'''\]
which changes only \(x_{r-1}''\), \(x_r''\), and we get in place of \Go{en-eq-462-17}{(17)}
\[\EqKey{en-eq-463-18}f=\sum_{i,k}a_{ik}x_i''x_k''+2\lambda(M^{(r-2)})^2(x_{r-1}'''^2-x_r'''^2),\quad i,k=1,2,\cdots,r-2.\tag{18}\]

In \Go{en-eq-459-11}{(11)} and \Go{en-eq-463-18}{(18)} we have recurrence formulas for decomposing the form \(f\) into a sum of square terms. In each case the first term on the right leaves us with a form in \((r-1)\) or \((r-2)\) variables with nonvanishing discriminant \(M^{(r-1)}\) or \(M^{(r-2)}\), respectively. The coefficients we still have are the original ones, so that the rest of the sequence of minors \Go{en-eq-458-5}{(5)} is preserved. Now the last square term in \Go{en-eq-459-11}{(11)} has a positive or a negative sign according as \(M^{(r-1)}\) and \(M^{(r)}\) have the same or opposite signs. In the latter case we say there is a \emph{``variation of sign''} at the last two terms in \Go{en-eq-458-5}{(5)}. If \(M^{(r-1)}=0\), we always have \emph{one} variation of sign in \(M^{(r-2)}\), \(M^{(r-1)}\), \(M^{(r)}\), whether we pass over \(M^{(r-1)}\) or count this term as positive or as negative. Correspondingly, on the right of \Go{en-eq-463-18}{(18)} we have \emph{one} negative square. The reader should verify that thanks to the addition of the initial term \(M^{(0)}=1\) to the sequence \Go{en-eq-458-5}{(5)}, the law that emerges here holds right down to the last step of the decomposition. Thus we \NFolio{FR1}{163}have the important theorem: \emph{The number of negative square terms in the canonical form} \Go{en-eq-453-9}{(9)}, \Go{en-f-FR1-157}{p. 157}, \emph{of a real quadratic form of rank \(r\) equals the number of variations of sign in the corresponding sequence \Go{en-eq-458-5}{(5)} of principal minors}\Fn{Given two bilinear forms \(f\) and \(g\),
\[f=\sum_{i,k}a_{ik}y_ix_k,\quad g=\sum_{i,k}b_{ik}y_ix_k\]
we can use two indeterminate quantities \(\lambda\) and \(\mu\) to construct from them a pencil of forms \((\lambda f+\mu g)\). There is a highly developed theory of such pencils of forms and likewise of pencils of quadratic forms. At the center of this theory stands the notion of the elementary divisors of the corresponding determinant
\[D(\lambda,\mu)=|\lambda a_{ik}+\mu b_{ik}|\]
which is a binary form of degree \(n\) in \(\lambda\) and \(\mu\). Let \(D_m(\lambda,\mu)\) be the greatest common divisor of all the minors of order \(m\) of \(D\), which are forms of degree \(m\) in \(\lambda\) and \(\mu\). It is determined up to a factor independent of \(\lambda\) and \(\mu\). We then see at once that each form \(D_m(\lambda,\mu)\) has the next form \(D_{m-1}(\lambda,\mu)\) as a divisor. Accordingly, if we put
\[D=D_n=D_{n-1}\cdot E_1,\quad D_{n-1}=D_{n-2}\cdot E_2,\cdots,\quad D_2=D_1\cdot E_{n-1}=E_{n-1}\]
bearing in mind that \(D_n=D\) by definition and that we may put \(D_1=1\) (provided we exclude two forms \(f\), \(g\) differing only by a constant factor), then multiplying these \((n-1)\) equations gives
\[D=E_1\cdot E_2\cdots E_{n-1}\]
as a factorization of \(D\). The factors on the right are the elementary divisors of the determinant \(D(\lambda,\mu)\). They are irrational invariants under linear transformation of the \(y_i\) and the \(x_k\), and we may apply different substitutions to these two sets of variables. For the very extensive theory of these elementary divisors see the monograph by \Sp{Muth}, ``Theorie und Anwendung der Elementarteiler''\Qm{8} (Leipzig 1899), and the introductory account by \Sp{Kowalewski}, ``Einführung in die Determinantentheorie'' (Leipzig 1909), p. 253.}\Qt{8}{``Theory and Application of Elementary Divisors''}.

\selectlanguage{english}\frenchspacing
\UnitStart{1.6}{PART ONE, CHAPTER 6}{1.6. Transformations of Higher Degree}
\Source{Braunschweig: Vieweg, 1924, pp.~163--185}
\PaperTitle{Chapter Six.\NL Transformations of Higher Degree.}
\Head{\SecKey{1.6-s1}\HeadMark{1.6-h465}{§ 1. Setting Up the Tschirnhaus Transformation}§ 1. Setting Up the Tschirnhaus Transformation.}
At the beginning of the preceding chapter we asked how far we could simplify the treatment of an algebraic equation of degree \(n\),
\[\EqKey{en-eq-466-1}f(x)=a_0x^n+a_1x^{n-1}+\cdots+a_{n-1}x+a_n=0\tag{1}\]
by introducing in place of the unknown \(x\) a linear function of it as a new unknown \(x'\). We now extend this problem by asking what simplifications we can bring about by introducing an arbitrary \NFolio{FR1}{164}rational function of \(x\) as a new unknown. We call the new unknown \(y\) and write its expression in \(x\) as
\[\EqKey{en-eq-466-2}y=\frac{\chi(x)}{\psi(x)}\tag{2}\]
where \(\chi(x)\) and \(\psi(x)\) are coprime polynomials in \(x\). To the \(n\) roots \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) of equation \Go{en-eq-466-1}{(1)} correspond the \(n\) values
\[\EqKey{en-eq-466-3}\beta_i=\frac{\chi(\alpha_i)}{\psi(\alpha_i)},\quad i=1,2,\cdots,n\tag{3}\]
of the new unknown. For these values all to be finite we must assume that \(\psi(x)\) and \(f(x)\) are coprime. Take the equation of degree \(n\) whose roots are the \(n\) quantities \Go{en-eq-466-3}{(3)},
\[(y-\beta_1)(y-\beta_2)\cdots(y-\beta_n)=0\]
and imagine the left side multiplied out, putting the equation in the form
\[\EqKey{en-eq-466-4}g(y)=y^n+b_1y^{n-1}+\cdots+b_n=0\tag{4}\]
Here we have equation \Go{en-eq-466-1}{(1)} transformed to the unknown \(y\).

We can simplify the form of this setup considerably without restricting its generality. Since \(f(x)\) and \(\psi(x)\) are coprime, by the last theorem in Chap. I, \Go{en-1.1-s6}{§ 6} (\Go{en-f-FR1-13}{p. 13}), we can use two further polynomials \(h(x)\) and \(\varphi(x)\), the latter of degree less than the degree \(n\) of \(f(x)\), to represent the function \(\chi(x)\) in the form
\[\chi(x)=h(x)f(x)+\varphi(x)\psi(x).\]
If we now put
\[\varphi(x)=c_0+c_1x+c_2x^2+\cdots+c_{n-1}x^{n-1}\tag{5}\]
then, since \(f(\alpha_i)=0\), equation \Go{en-eq-466-3}{(3)} gives for the roots \(\beta_i\) of the transformed equation \Go{en-eq-466-4}{(4)}
\[\EqKey{en-eq-467-6}\beta_i=\varphi(\alpha_i)=c_0+c_1\alpha_i+\cdots+c_{n-1}\alpha_i^{n-1}.\tag{6}\]
\emph{Thus we lose no generality if, instead of using \Go{en-eq-466-2}{(2)}, we define the new unknown \(y\) to which we wish to transform equation \Go{en-eq-466-1}{(1)} straightaway as a polynomial of degree \((n-1)\) in \(x\):}
\[\EqKey{en-eq-467-7}y=c_0+c_1x+\cdots+c_{n-1}x^{n-1}.\tag{7}\]

By this means \Sp{Tschirnhaus} tried to transform an arbitrary equation of degree \(n\) into a ``\emph{pure equation}'' of that degree, that is, into an equation \(y^n+b_n=0\) in which the coefficients \(b_1\), \(b_2\), \(\cdots\), \(b_{n-1}\) vanish\Fn{Cf. the Acta eruditorum for 1683, p. 204.}.

Though this attempt was bound to fail, the method later became so important that we call the passage \Go{en-eq-467-7}{(7)} from \(x\) to \(y\) a ``\emph{Tschirnhaus transformation}'' and the equation \Go{en-eq-466-4}{(4)} we are to arrive at a ``\emph{Tschirnhaus resolvent}'' of equation \Go{en-eq-466-1}{(1)}. The name ``resolvent'' means here that equation \Go{en-eq-466-4}{(4)} leads to the solution of equation \Go{en-eq-466-1}{(1)}, as we will explain more fully below.

\NFolio{FR1}{165}To establish a few theorems on the coefficients \(b\) of the resolvent \Go{en-eq-466-4}{(4)} we can use the fundamental theorem on symmetric functions or, more simply still, the fact that equation \Go{en-eq-466-4}{(4)} comes from eliminating \(x\) between \Go{en-eq-466-1}{(1)} and the equation
\[\EqKey{en-eq-470-8}c_{n-1}x^{n-1}+c_{n-2}x^{n-2}+\cdots+c_1x+(c_0-y)=0\tag{8}\]
and that we therefore get it, apart perhaps from a constant factor, by setting the resultant of these two equations equal to zero. By \Go{en-eq-342-4}{(4)}, \Go{en-f-FR1-113}{p. 113}, this resultant \(R\) has the form
\[R=a_n^{n-1}c_{n-1}^n+a_0^{n-1}(c_0-y)^n+\cdots\]
where the terms left unwritten are of degree less than \(n\) in \((c_0-y)\), and what we said on \Go{en-f-FR1-113}{p. 113} about the degree of \(R\) in the coefficients of \Go{en-eq-466-1}{(1)} and \Go{en-eq-470-8}{(8)} applies as well. If we arrange the terms in descending powers of \(y\), we thus have
\[R=(-1)^na_0^{n-1}(y^n+b_1y^{n-1}+\cdots+b_{n-1}y+b_n)\tag{9}\]
But as to the structure of the Tschirnhaus resolvent we have the theorem: \emph{The product \(a_0^{n-1}\cdot b_i\) is a rational integral expression in \(a_0\), \(a_1\), \(\cdots\), \(a_n\) and \(c_0\), \(c_1\), \(\cdots\), \(c_{n-1}\) with integer numerical coefficients, and this expression is homogeneous of degree \((n-1)\) in the \(a\) and homogeneous of degree \(i\) in the \(c\).}

By \Go{en-eq-467-6}{(6)}, to each root \(\alpha_i\) of \Go{en-eq-466-1}{(1)} there corresponds a unique root \(\beta_i\) of the resolvent \Go{en-eq-466-4}{(4)}. Conversely, to any one root \(\beta_k\) of \Go{en-eq-466-4}{(4)}, since \(R\) vanishes for this root, there corresponds at least one common solution \(\alpha\) of \Go{en-eq-466-1}{(1)} and \Go{en-eq-470-8}{(8)}. But if the number \(\nu\) of these common solutions \(\alpha\) is greater than \(1\), they give the same value \(\beta_k\) by \Go{en-eq-467-6}{(6)}, so that the resolvent \Go{en-eq-466-4}{(4)} then has \(\beta_k\) as a root of multiplicity \(\nu\). The corresponding \(\nu\) roots \(\alpha\) then give one and the same value \(\beta_k\), while the remaining roots \(\alpha\) give other values \(\beta\). Hence the theorem: \emph{If the Tschirnhaus resolvent \Go{en-eq-466-4}{(4)} has \(n\) distinct roots, then to each individual root \(\beta_i\) there corresponds ``one'' common solution of \Go{en-eq-466-1}{(1)} and \Go{en-eq-470-8}{(8)}. As such we can calculate it, after substituting \(y=\beta_i\) in \Go{en-eq-470-8}{(8)}, from \(\beta_i\) and the coefficients \(a\) and \(c\) by a rational process of division. But if \(\beta_i\) is a multiple root of \Go{en-eq-466-4}{(4)}, of multiplicity \(\nu\) say, then equation \Go{en-eq-466-1}{(1)} and equation \Go{en-eq-470-8}{(8)} formed for \(y=\beta_i\) have a greatest common divisor of degree \(\nu\), which we can again find by a rational process of division.} To calculate the roots \(\alpha\) belonging to \(\beta_i\), however, we should still have to solve an equation of degree \(\nu\).

\Head{\SecKey{1.6-s2}\HeadMark{1.6-h472}{§ 2. Hermite’s Form of the Tschirnhaus Transformation}§ 2. Hermite's Form of the Tschirnhaus Transformation.}
The first aim of the Tschirnhaus transformation is to choose the coefficients \(c\) so as to arrive at a resolvent in which as many terms as possible drop out through the vanishing of the coefficients \(b_1\), \(b_2\), \(\cdots\). Now it is very easy to make \(b_1\) vanish, for instance simply by introducing the new unknown
\[\EqKey{en-eq-473-1}y=\frac{a_1}{na_0}+x\tag{1}\]
\NFolio{FR1}{166}But the requirement \(b_1=0\), \(b_2=0\) already leads to rather involved considerations. Before we go into them, we still have a few general remarks to add on the coefficients of the Tschirnhaus resolvent.

The coefficient \(b_i\) was a homogeneous polynomial of degree \(i\) in the \(c\), while in the \(a\) it was rational with denominator \(a_0^{n-1}\) and a homogeneous numerator of degree \((n-1)\). \Sp{Hermite}\Fn{Cf. his paper ``Sur quelques théorèmes d'algèbre et la résolution de l'équation du quatrième degré''\Qm{9}, Paris Comptes rendus for 1858 (I), p. 961, or Oeuvres de Ch. Hermite (Paris 1908), vol. II, p. 30.}\Qt{9}{``On some theorems of algebra and the solution of the equation of the fourth degree''} observed that we can simplify the structure of \(b_i\) considerably if in place of the \(n\) quantities \(c_0\), \(c_1\), \(\cdots\), \(c_{n-1}\) we introduce as many quantities \(t_{n-1}\), \(t_{n-2}\), \(\cdots\), \(t_0\) by the linear substitution
\[\left\{\begin{aligned} c_{n-1}&=a_0t_0,\\ c_{n-2}&=a_1t_0+a_0t_1,\\ c_{n-3}&=a_2t_0+a_1t_1+a_0t_2,\\ \hdotsfor{2}\\ c_0&=a_{n-1}t_0+a_{n-2}t_1+\cdots+a_0t_{n-1} \end{aligned}\right.\tag{2}\]
with determinant \(a_0^n\). We will see \emph{that \(b_i\) then becomes a homogeneous polynomial of degree \(i\) both in the \(t\) and in the \(a\). Moreover, if we carry out the transformation from the outset so that \(b_1\) vanishes, \(b_i\) will be an invariant under certain linear transformations still to be specified.}

On introducing the \(t\), the Tschirnhaus transformation \Go{en-eq-467-7}{(7)}, \Go{en-f-FR1-164}{p. 164}, takes the form
\[\EqKey{en-eq-475-3}y=t_{n-1}f_0(x)+t_{n-2}f_1(x)+\cdots+t_0f_{n-1}(x)\tag{3}\]
where \(f_0(x)\), \(f_1(x)\), \(\cdots\), \(f_{n-1}(x)\) are the following polynomials in \(x\)\Fn{We used these functions on \Go{en-f-FR1-115}{p. 115} in setting up the resultant and also on \Go{en-f-FR1-9}{p. 9}. In the latter place we already showed that we can express every polynomial of degree \((n-1)\) in \(x\) as a homogeneous linear function of \(f_0(x)\), \(f_1(x)\), \(\cdots\), \(f_{n-1}(x)\).}:
\[\EqKey{en-eq-475-4}\left\{\begin{aligned} &f_0(x)=a_0,\ f_1(x)=a_0x+a_1,\ f_2(x)=a_0x^2+a_1x+a_2,\ \cdots\\ &\cdots,\ f_{n-1}(x)=a_0x^{n-1}+a_1x^{n-2}+\cdots+a_{n-1} \end{aligned}\right.\tag{4}\]
We can at once develop our method a step further so that we always arrive at a resolvent in which the term in \(y^{n-1}\) drops out. From formulas \Go{en-eq-315-9}{(9)}, \Go{en-f-FR1-102}{p. 102}, we take
\[\begin{aligned} &\sum_{i=1}^{n}f_0(\alpha_i)=na_0,&&\sum_{i=1}^{n}f_1(\alpha_i)=(n-1)a_1,\\ &\sum_{i=1}^{n}f_2(\alpha_i)=(n-2)a_2,\ \cdots,&&\sum_{i=1}^{n}f_{n-1}(\alpha_i)=a_{n-1}, \end{aligned}\]
where the sums extend over the \(n\) roots of the equation \(f(x)=0\)\Fn{It will hardly stand in our way that on \Go{en-f-FR1-102}{p. 102} we took \(a_0=1\) for the leading coefficient.}. From this we infer for the coefficient \(b_1\)
\[\EqKey{en-eq-475-5}-b_1=\sum_{i=1}^{n}\beta_i=t_{n-1}na_0+t_{n-2}(n-1)a_1+\cdots+t_0a_{n-1}\tag{5}\]
\NFolio{FR1}{167}which, incidentally, agrees with our assertion above about the structure of the \(b\). But if in the resolvent \Go{en-eq-466-4}{(4)}, \Go{en-f-FR1-164}{p. 164}, we introduce the new unknown \(y'=y+\frac{1}{n}b_1\) in place of \(y\), we find the transformed resolvent free of the term in \(y'^{n-1}\). Accordingly, if we subtract equation \Go{en-eq-475-5}{(5)} multiplied by \(\frac{1}{n}\) from equation \Go{en-eq-475-3}{(3)}, the term in \(t_{n-1}\) drops out, and in the subsequent terms we meet the functions
\[\EqKey{en-eq-475-6}\left\{\begin{aligned} &F_0(x)=f_1(x)-\frac{n-1}{n}a_1=a_0x+\frac{1}{n}a_1,\\ &F_1(x)=f_2(x)-\frac{n-2}{n}a_2=a_0x^2+a_1x+\frac{2}{n}a_2,\\ &\hdotsfor{1}\\ &F_{n-2}(x)=f_{n-1}(x)-\frac{1}{n}a_{n-1}\\ &\phantom{F_{n-2}(x)}=a_0x^{n-1}+a_1x^{n-2}+\cdots+a_{n-2}x+\frac{n-1}{n}a_{n-1}. \end{aligned}\right.\tag{6}\]
Dropping the superscript on the new unknown \(y'\) again at once, we have the theorem: \emph{The Tschirnhaus transformation}
\[\EqKey{en-eq-475-7}y=t_{n-2}F_0(x)+t_{n-3}F_1(x)+\cdots+t_0F_{n-2}(x)\tag{7}\]
\emph{always leads, whatever the values of the coefficients \(t\) may be, to a resolvent in which the term in \(y^{n-1}\) drops out.}

To establish further theorems on the transformation \Go{en-eq-475-7}{(7)} it is convenient to write it symbolically. If \(t\) is a variable and \(x\) denotes one of the roots \(\alpha\) of the equation \(f(t)=0\), then by Chap. I, \Go{en-1.1-s4}{§ 4} (\Go{en-f-FR1-8}{p. 8}),
\[\frac{f(t)}{t-x}=t^{n-1}f_0(x)+t^{n-2}f_1(x)+\cdots+tf_{n-2}(x)+f_{n-1}(x).\tag{8}\]
Subtracting the derivative \(f'(t)\) multiplied by \(\frac{1}{n}\), we have
\[\EqKey{en-eq-476-9}\frac{f(t)}{t-x}-\frac{1}{n}f'(t)=t^{n-2}F_0(x)+t^{n-3}F_1(x)+\cdots+tF_{n-3}(x)+F_{n-2}(x).\tag{9}\]
We denote the expression on the left here briefly by \(F(t,x)\),
\[\frac{f(t)}{t-x}-\frac{1}{n}f'(t)=F(t,x)\tag{10}\]
and can then state the theorem: \emph{The Tschirnhaus transformation \Go{en-eq-475-7}{(7)} can be written symbolically as}
\[\EqKey{en-eq-476-11}y=F(t,x)\tag{11}\]
\emph{where \(x\) is any one of the roots of the equation \(f(x)=0\), and on the right, after expanding in descending powers of \(t\), we are to replace the powers \(t^{n-2}\), \(t^{n-3}\), \(\cdots\), \(t^0\) by the coefficients \(t_{n-2}\), \(t_{n-3}\), \(\cdots\), \(t_0\) that occur in \Go{en-eq-475-7}{(7)}.}

Let us now investigate first the invariant character of the transformation \Go{en-eq-476-11}{(11)} or \Go{en-eq-475-7}{(7)}. Apply to the argument \(t\) of the function \(f(t)\) and \NFolio{FR1}{168}thus at the same time to the root \(x\) of the equation \(f(t)=0\) a linear substitution with nonvanishing determinant \(s\),
\[\EqKey{en-eq-477-12}t=\frac{\alpha t'+\beta}{\gamma t'+\delta},\quad x=\frac{\alpha x'+\beta}{\gamma x'+\delta},\quad \alpha\delta-\beta\gamma=s.\tag{12}\]
In place of the function \(f(t)\) we must then take as the transformed function the product
\[\EqKey{en-eq-477-13}(\gamma t'+\delta)^nf(t)=\varphi(t')=a_0't'^n+a_1't'^{n-1}+\cdots+a_n'\tag{13}\]
Differentiating this equation with respect to \(t'\) gives
\[\EqKey{en-eq-477-14}\gamma n(\gamma t'+\delta)^{n-1}f(t)+s(\gamma t'+\delta)^{n-2}f'(t)=\varphi'(t')\tag{14}\]
while \Go{en-eq-477-12}{(12)} gives at once
\[\EqKey{en-eq-477-15}(\gamma t'+\delta)(\gamma x'+\delta)\cdot(t-x)=s(t'-x').\tag{15}\]
From \Go{en-eq-477-13}{(13)} and \Go{en-eq-477-15}{(15)} we find
\[s(\gamma t'+\delta)^{n-2}\frac{f(t)}{t-x}=\frac{\gamma x'+\delta}{\gamma t'+\delta}\cdot\frac{\varphi(t')}{t'-x'}\]
while with the aid of \Go{en-eq-477-13}{(13)} we can easily rewrite equation \Go{en-eq-477-14}{(14)} as
\[s(\gamma t'+\delta)^{n-2}\frac{1}{n}f'(t)=-\frac{\gamma(t'-x')}{\gamma t'+\delta}\frac{\varphi(t')}{t'-x'}+\frac{1}{n}\varphi'(t').\]
Subtracting this equation from the preceding one, we find
\[s(\gamma t'+\delta)^{n-2}\left(\frac{f(t)}{t-x}-\frac{1}{n}f'(t)\right)=\frac{\varphi(t')}{t'-x'}-\frac{1}{n}\varphi'(t').\tag{16}\]

Let us denote the expression on the right here by \(\Phi(t',x')\). It is built up from the transformed \(t'\), \(x'\) and the coefficients \(a_0'\), \(a_1'\), \(\cdots\), \(a_n'\) of the transformed function \(\varphi(t')\) in just the same way as \(F(t,x)\) from \(t\), \(x\) and the coefficients \(a_0\), \(a_1\), \(\cdots\), \(a_n\) of the original function \(f(t)\). \emph{Thus, alongside equation \Go{en-eq-477-13}{(13)}, we have for the effect of the transformation \Go{en-eq-477-12}{(12)} on the expression \(F(t,x)\)}
\[\EqKey{en-eq-478-17}s(\gamma t'+\delta)^{n-2}F(t,x)=\Phi(t',x').\tag{17}\]

Let the expansion of \(\Phi(t',x')\) in descending powers of \(t'\) be
\[\Phi(t',x')=t'^{n-2}\Phi_0(x')+t'^{n-3}\Phi_1(x')+\cdots+t'\Phi_{n-3}(x')+\Phi_{n-2}(x')\tag{18}\]
the \((n-1)\) functions \(\Phi_0(x')\), \(\Phi_1(x')\), \(\cdots\), \(\Phi_{n-2}(x')\) then have precisely the same structure in \(x'\), \(a_0'\), \(a_1'\), \(\cdots\), \(a_n'\) as \(F_0(x)\), \(F_1(x)\), \(\cdots\), \(F_{n-2}(x)\) in \(x\), \(a_0\), \(a_1\), \(\cdots\), \(a_n\). But equation \Go{en-eq-478-17}{(17)} reads in full
\[\EqKey{en-eq-479-19}\begin{aligned} &s[(\alpha t'+\beta)^{n-2}F_0(x)+(\alpha t'+\beta)^{n-3}(\gamma t'+\delta)F_1(x)+\cdots\\ &\quad\cdots+(\gamma t'+\delta)^{n-2}F_{n-2}(x)]\\ &\quad=t'^{n-2}\Phi_0(x')+t'^{n-3}\Phi_1(x')+\cdots+\Phi_{n-2}(x'). \end{aligned}\tag{19}\]
If we expand the left side in descending powers of \(t'\) and \NFolio{FR1}{169}equate the coefficients of like powers of \(t'\) on the two sides, \emph{we get for each function \(\Phi_k(x')\), formed for a solution \(x'\) of the equation \(\varphi(x')=0\), a homogeneous linear expression in \(F_0(x)\), \(F_1(x)\), \(\cdots\), \(F_{n-2}(x)\), formed for the corresponding root \(x\) of the equation \(f(x)=0\).}

We return to the Tschirnhaus transformation \Go{en-eq-475-7}{(7)} and write \(G(t_k,x)\) for the right side of this equation,
\[G(t_k,x)=t_{n-2}F_0(x)+t_{n-3}F_1(x)+\cdots+t_0F_{n-2}(x)\tag{20}\]
so that the transformation is given by
\[\EqKey{en-eq-480-21}y=G(t_k,x).\tag{21}\]
For the equation \(\varphi(x')=0\) as transformed by the linear substitution \Go{en-eq-477-12}{(12)} we write the corresponding transformation
\[\EqKey{en-eq-480-22}y'=\Psi(t_k',x')\tag{22}\]
where the right side, written out, has the form
\[\Psi(t_k',x')=t_{n-2}'\Phi_0(x')+t_{n-3}'\Phi_1(x')+\cdots+t_0'\Phi_{n-2}(x').\tag{23}\]

Now we get \(G(t_k,x)\) from \(F(t,x)\) by replacing the powers \(t^k\) in the expression for \(F(t,x)\) by the quantities \(t_k\), and in the same way we get \(\Psi(t_k',x')\) from \(\Phi(t',x')\) by putting \(t_k'\) in place of \(t'^k\). Equation \Go{en-eq-479-19}{(19)} was an identity in \(t'\). It therefore still holds if, after raising the expressions on the left to the powers indicated, we replace the powers \(t'^k\) by the quantities \(t_k'\). \emph{We thus arrive at the equation}
\[\EqKey{en-eq-481-24}\Psi(t_k',x')=s^{n-1}G(t_k,x)\tag{24}\]
\emph{if we prescribe the following relation between the \(t_k\) and the \(t_k'\). We require}
\[\EqKey{en-eq-481-25}\begin{gathered} s^{n-2}t_{n-2}=(\alpha t'+\beta)^{n-2},\quad s^{n-2}t_{n-3}=(\alpha t'+\beta)^{n-3}(\gamma t'+\delta),\\ \cdots,\ s^{n-2}t_0=(\gamma t'+\delta)^{n-2} \end{gathered}\tag{25}\]
\emph{with the stipulation that after expanding the right sides of these equations in descending powers of \(t'\) we are to replace the powers \(t'^k\) by the quantities \(t_k'\).}

Since we must here replace \(t'^0=1\) by \(t_0'\), the \(t_k\) are homogeneous linear functions of the \(t_k'\) with coefficients built up from \(\alpha\), \(\beta\), \(\gamma\), \(\delta\). We are thus dealing with a linear substitution in \(t_{n-2}\), \(t_{n-3}\), \(\cdots\), \(t_0\) uniquely determined by the substitution \Go{en-eq-477-12}{(12)}. We say \emph{the \((n-1)\) quantities \(t_k\) transform ``cogrediently'' with \(x\), or that they are ``cogredient'' with \(x\)}\Fn{In place of \(x\) we introduce below ``homogeneous variables'' \(\xi_1\), \(\xi_2\), with which the \(t_k\) are then cogredient. We have included the factors \(s^{n-2}\) on the left of equations \Go{en-eq-481-25}{(25)} to give the final result as simple a form as possible.}. We then have the theorem: \emph{If we apply a substitution \Go{en-eq-477-12}{(12)} to \(x\), and the \(t_k\), as quantities cogredient with \(x\), undergo the substitution represented symbolically by \Go{en-eq-481-25}{(25)}, then in accordance with equation \Go{en-eq-481-24}{(24)} the right side of the Tschirnhaus transformation \Go{en-eq-480-21}{(21)} multiplied by \(s^{n-1}\) goes over directly into that of the transformation \Go{en-eq-480-22}{(22)}.}

\NFolio{FR1}{170}Equations \Go{en-eq-481-25}{(25)} now lead us further to the following important consideration. We combine the expressions on the right with the binomial coefficients of the \((n-2)\)th power as follows:
\[\begin{aligned} &(\gamma t'+\delta)^{n-2}x^{n-2}-\binom{n-2}{1}(\gamma t'+\delta)^{n-3}(\alpha t'+\beta)x^{n-3}\\ &\quad+\binom{n-2}{2}(\gamma t'+\delta)^{n-4}(\alpha t'+\beta)^2x^{n-4}-\cdots+(-1)^n(\alpha t'+\beta)^{n-2}\\ &\quad=\left((\gamma t'+\delta)x-(\alpha t'+\beta)\right)^{n-2}. \end{aligned}\]
We can rewrite the right side of this equation as follows:
\[\begin{aligned} &\left((\gamma t'+\delta)x-(\alpha t'+\beta)\right)^{n-2}=\left((\gamma x-\alpha)t'+(\delta x-\beta)\right)^{n-2}\\ &\quad=(\alpha-\gamma x)^{n-2}(x'-t')^{n-2}=\frac{s^{n-2}}{(\gamma x'+\delta)^{n-2}}(x'-t')^{n-2}. \end{aligned}\]
Thus we have the equation
\[\begin{aligned} &(\gamma x'+\delta)^{n-2}\Bigl((\gamma t'+\delta)^{n-2}x^{n-2}-\binom{n-2}{1}(\gamma t'+\delta)^{n-3}(\alpha t'+\beta)x^{n-3}+\\ &\quad\cdots+(-1)^n(\alpha t'+\beta)^{n-2}\Bigr)=s^{n-2}\Bigl(x'^{n-2}-\binom{n-2}{1}x'^{n-3}t'\\ &\quad+\binom{n-2}{2}x'^{n-4}t'^2-\cdots+(-1)^nt'^{n-2}\Bigr). \end{aligned}\]
This equation holds identically in \(t'\). If then we imagine the left side too arranged in powers of \(t'\), the equation will still hold if we replace \(t'^k\) by \(t_k'\). In keeping with the meaning of the symbolic equations \Go{en-eq-481-25}{(25)}, we can write what we now have on the left most simply in terms of the original \(t_k\). Canceling the factor \(s^{n-2}\) common to the two sides, we find
\[\EqKey{en-eq-483-26}\begin{aligned} &(\gamma x'+\delta)^{n-2}\left(t_0x^{n-2}-\binom{n-2}{1}t_1x^{n-3}+\binom{n-2}{2}t_2x^{n-4}-\cdots+(-1)^nt_{n-2}\right)\\ &\quad=t_0'x'^{n-2}-\binom{n-2}{1}t_1'x'^{n-3}+\binom{n-2}{2}t_2'x'^{n-4}-\cdots+(-1)^nt_{n-2}'. \end{aligned}\tag{26}\]
If we denote the function of degree \((n-2)\) in \(x\) in parentheses on the left by \(h(x)\),
\[h(x)=t_0x^{n-2}-\binom{n-2}{1}t_1x^{n-3}+\binom{n-2}{2}t_2x^{n-4}-\cdots+(-1)^nt_{n-2}\tag{27}\]
then on the right of equation \Go{en-eq-483-26}{(26)} we have the corresponding function \(\chi(x')\) for the transformed \(x'\), \(t_k'\). \emph{Thus if \(x\) undergoes the substitution \Go{en-eq-477-12}{(12)} and \(t_{n-2}\), \(t_{n-3}\), \(\cdots\), \(t_0\) transform cogrediently with \(x\), the function \(h(x)\) behaves as follows:}
\[(\gamma x'+\delta)^{n-2}h(x)=\chi(x').\tag{28}\]

This equation and equation \Go{en-eq-477-13}{(13)} rewritten in terms of \(x\) and \(x'\) take a still simpler form if we put \(x=\frac{\xi_1}{\xi_2}\) and use \(\xi_1\), \(\xi_2\) as ``\emph{homogeneous variables}.'' We rewrite the substitution \Go{en-eq-477-12}{(12)} in the homogeneous form
\[\EqKey{en-eq-484-29}\xi_1=\alpha\xi_1'+\beta\xi_2',\quad \xi_2=\gamma\xi_1'+\delta\xi_2'\tag{29}\]
\NFolio{FR1}{171}while in place of the functions \(f(x)\), etc., used so far we introduce the \emph{forms}
\[\left\{\begin{aligned} \xi_2^n\cdot f(x)&=f(\xi_1,\xi_2),&\xi_2'^n\varphi(x')&=\varphi(\xi_1',\xi_2'),\\ \xi_2^{n-2}\cdot h(x)&=h(\xi_1,\xi_2),&\xi_2'^{n-2}\cdot\chi(x')&=\chi(\xi_1',\xi_2') \end{aligned}\right.\tag{30}\]
of degrees \(n\) and \((n-2)\), respectively. The linear substitution in the \(t_k\) is already in homogeneous form. \emph{Under the linear substitutions \Go{en-eq-484-29}{(29)} and \Go{en-eq-481-25}{(25)} the forms \(f\) and \(h\) then behave as follows:}
\[f(\xi_1,\xi_2)=\varphi(\xi_1',\xi_2'),\quad h(\xi_1,\xi_2)=\chi(\xi_1',\xi_2').\tag{31}\]

Now the roots \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) and \(\beta_1'\), \(\beta_2'\), \(\cdots\), \(\beta_n'\) of the two Tschirnhaus resolvents belonging to \(f(x)=0\) and \(\varphi(x')=0\), each with its second term missing, are
\[\beta_i=G(t_k,\alpha_i),\quad \beta_i'=\Psi(t_k',\alpha_i')\quad i=1,2,\cdots,n.\]
\emph{By \Go{en-eq-481-24}{(24)} these roots obey the simple law}
\[\beta_i'=s^{n-1}\beta_i.\tag{32}\]
Thus a homogeneous symmetric polynomial of degree \(m\) in the \(\beta\) has the property that when formed for the transformed \(\beta_i'\) it equals the function formed for the original \(\beta_i\) multiplied by the power \(s^{m(n-1)}\) of the determinant of the substitution. Such a symmetric function is rational in the coefficients \(a_i\) of the form \(f\) and a homogeneous polynomial of degree \(m\) in the coefficients \(t_k\) of \(h(x)\). It is therefore a \emph{simultaneous invariant \(J(a_i,t_k)\)} of weight \(m(n-1)\) of the two forms \(f(\xi_1,\xi_2)\) and \(h(\xi_1,\xi_2)\), since it satisfies the equation
\[J(a_i',t_k')=s^{m(n-1)}J(a_i,t_k).\tag{33}\]
In particular we have the theorem: \emph{The coefficients \(b_i\) of the Tschirnhaus resolvent with second term missing are simultaneous invariants of the forms \(f(\xi_1,\xi_2)\) and \(h(\xi_1,\xi_2)\), and \(b_i\) has weight \(i(n-1)\).}

A homogeneous symmetric polynomial \(g(\beta_1,\penalty300 \beta_2,\penalty300 \cdots,\penalty300 \beta_n)\) of degree \(m\) was a homogeneous polynomial of degree \(m\) in the \(t_k\) and, insofar as the \(a_i\) supply the coefficients of the functions \(F_0(x)\), \(F_1(x)\), \(\cdots\), it is likewise homogeneous of degree \(m\) in these \(a_i\). Further, on account of the second arguments \(\alpha_i\) in the expressions \(\beta_i=G(t_k,\alpha_i)\), \(g(\beta_1,\cdots,\beta_n)\) is a rational integral function of the \(n\) quotients \(\frac{a_1}{a_0}\), \(\frac{a_2}{a_0}\), \(\cdots\), \(\frac{a_n}{a_0}\). Suppose that after we collect terms on the right of
\[g(\beta_1,\beta_2,\cdots,\beta_n)=J(a_i,t_k)\tag{34}\]
the power \(a_0^{\nu}\) remains as a common denominator that we cannot cancel. Then if we put \(a_0=0\) and leave \(a_1\), \(a_2\), \(\cdots\), \(a_n\) and the \(t_k\) arbitrary, the product \(a_0^{\nu}\cdot g(\beta_1,\cdots,\beta_n)\) will become an expression in these \(a_i\), \(t_k\) that does not vanish identically.

Now in the case \(a_0=0\) just considered, by \Go{en-f-FR1-98}{p. 98} one of the roots \(\alpha_i\) becomes infinite, while the others remain finite. But to that root \(\infty\) there corresponds all the same a \emph{finite} root \(\beta\). For equation \Go{en-eq-476-9}{(9)}, an identity in \(t\), \NFolio{FR1}{172}shows that for \(x=\infty\) the functions \(F_0(x)\), \(F_1(x)\), \(\cdots\), \(F_{n-2}(x)\) reduce to the finite values
\[-\frac{n-1}{n}a_1,\quad -\frac{n-2}{n}a_2,\quad\cdots,\quad -\frac{1}{n}a_{n-1}\]
of the coefficients of \(-\frac{1}{n}f'(t)\) belonging to the powers \(t^{n-2}\), \(t^{n-3}\), \(\cdots\). Thus to the root \(x=\infty\) there corresponds the root
\[\beta=-\frac{1}{n}\left((n-1)a_1t_{n-2}+(n-2)a_2t_{n-3}+\cdots+a_{n-1}t_0\right).\]
which stays finite. Since \(g(\beta_1,\cdots,\beta_n)\) accordingly stays finite and \(a_0^{\nu}\cdot g(\beta_1,\cdots,\beta_n)\) proves to be different from \(0\), we must have \(\nu=0\). Thus we have the following theorem: \emph{Every homogeneous symmetric polynomial \(g(\beta_1,\penalty300 \beta_2,\penalty300 \cdots,\penalty300 \beta_n)\) is a rational ``integral'' simultaneous invariant of the forms \(f(\xi_1,\xi_2)\) and \(h(\xi_1,\xi_2)\). As such it is homogeneous of degree \(m\) both in the \(a_i\) and in the \(t_k\) and of weight \(m(n-1)\), if \(m\) is the degree of \(g(\beta_1,\penalty300 \beta_2,\penalty300 \cdots,\penalty300 \beta_n)\).}

As in \Go{en-eq-329-1}{(1)}, \Go{en-f-FR1-108}{p. 108}, we write \(P\) for the product of the differences of the \(n\) roots \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\), and write \(Q\) for the corresponding expression in the roots \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) of the Tschirnhaus resolvent with vanishing second term. For the difference of two roots \(\beta_k\), \(\beta_l\) we find
\[\beta_k-\beta_l=\sum_{i=0}^{n-2}t_i\left(F_{n-i-2}(\alpha_k)-F_{n-i-2}(\alpha_l)\right)=(\alpha_k-\alpha_l)\sum_{i=0}^{n-2}t_iH_i(\alpha_k,\alpha_l)\]
where \(H_i(\alpha_k,\alpha_l)\) is a symmetric polynomial of degree \((n-i-2)\) in \(\alpha_k\), \(\alpha_l\) whose coefficients are homogeneous linear expressions in \(a_0\), \(a_1\), \(\cdots\), \(a_{n-2}\) with integer numerical coefficients. For \(i=0\) the powers \(\alpha_k^{n-2}\) and \(\alpha_l^{n-2}\) actually occur. Accordingly, for the products of differences \(P\) and \(Q\) we find
\[\EqKey{en-eq-488-35}Q=P\cdot\prod_{k,l}\left(\sum_{i=0}^{n-2}t_iH_i(\alpha_k,\alpha_l)\right)\tag{35}\]
where on the right the product multiplying \(P\) consists of \(\frac{1}{2}n(n-1)\) factors linear in the \(t_i\). The product is unchanged by any permutation of \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\). As a symmetric function of the \(\alpha\) the product is rational and integral of degree \((n-2)\) in the quotients \(\frac{a_1}{a_0}\), \(\frac{a_2}{a_0}\), \(\cdots\), \(\frac{a_n}{a_0}\), with coefficients built up to degree \(\frac{1}{2}n(n-1)\) in the \(t_i\) and to the same degree in the \(a_i\), and otherwise from rational integers.

Now \(a_0^{2n-2}P^2\) is the discriminant \(D\) of the equation \(f(x)=0\), and likewise \(Q^2\) is the discriminant \(\Delta\) of the Tschirnhaus resolvent. Accordingly, if we put
\[\EqKey{en-eq-489-36}a_0^{-(n-1)}\prod_{k,l}\left(\sum_{i=0}^{n-2}t_iH_i(\alpha_k,\alpha_l)\right)=T\tag{36}\]
we have the equation
\[\EqKey{en-eq-489-37}\Delta=D\cdot T^2.\tag{37}\]
\NFolio{FR1}{173}\(\Delta\) is a simultaneous invariant of the forms \(f\) and \(h\), a homogeneous polynomial of degree \(n(n-1)\) both in the \(t_i\) and in the \(a_k\), of weight \(n(n-1)^2\). \(D\) is an invariant of \(f\), a homogeneous polynomial of degree \((2n-2)\) in the \(a_k\), of weight \(n(n-1)\). By \Go{en-f-FR1-110}{p. 110}, \(D\) is irreducible and so in particular cannot have as a factor a power \(a_0^{\nu}\) of \(a_0\) with \(\nu>0\). It thus follows from \Go{en-eq-489-37}{(37)} that once we collect terms in \(T(a_k,t_i)\) no power of \(a_0\) can remain as a denominator. We have the theorem: \emph{The expression \(T\) in \Go{en-eq-489-37}{(37)} is a simultaneous invariant of the forms \(f\) and \(h\), a homogeneous polynomial of degree \(\frac{1}{2}n(n-1)\) in the \(t_i\) and of degree \(\frac{1}{2}(n-1)(n-2)\) in the \(a_k\), of weight \(\frac{1}{2}n(n-1)(n-2)\). As a form in \(t_0\), \(t_1\), \(\cdots\), \(t_{n-2}\), \(T\) is reducible, for by \Go{en-eq-489-36}{(36)} we can express it as a product of \(\frac{1}{2}n(n-1)\) linear forms.}

By the last theorem of \Go{en-1.6-s1}{§ 1} (\Go{en-f-FR1-165}{p. 165}), when \(\Delta\neq 0\) we can express each solution \(\alpha_i\) as a rational function \(R(\beta_i)\) whose coefficients we can calculate rationally from \(a_0\), \(a_1\), \(\cdots\), \(a_n\) and the coefficients \(c_0\), \(c_1\), \(\cdots\), \(c_{n-1}\) of the Tschirnhaus transformation. But in particular we can write this rational function as a polynomial of degree \((n-1)\), as we find by repeating an argument on \Go{en-f-FR1-164}{p. 164}. Thus there is a polynomial
\[x=e_0+e_1y+e_2y^2+\cdots+e_{n-1}y^{n-1}\tag{38}\]
which for \(y=\beta_i\) gives the corresponding root \(x=\alpha_i\). We can also calculate the coefficients \(e_0\), \(e_1\), \(\cdots\), \(e_{n-1}\) that occur here directly from the \(n\) equations
\[\left\{\begin{aligned} &e_0+e_1\beta_1+e_2\beta_1^2+\cdots+e_{n-1}\beta_1^{n-1}=\alpha_1,\\ &e_0+e_1\beta_2+e_2\beta_2^2+\cdots+e_{n-1}\beta_2^{n-1}=\alpha_2,\\ &\hdotsfor{1}\\ &e_0+e_1\beta_n+e_2\beta_n^2+\cdots+e_{n-1}\beta_n^{n-1}=\alpha_n \end{aligned}\right.\tag{39}\]
linear in these coefficients, and in this way make a few further statements about them. Each coefficient \(e_{k-1}\) is the quotient of two determinants. The determinant in the denominator equals \(\pm T\sqrt{D}\), while that in the numerator comes from the one in the denominator on replacing the elements of the \(k\)th column by the \(\alpha_i\) (cf. \Go{en-f-FR1-77}{p. 77}). If in the determinant in the numerator we express the \(\beta_i\) in the form \(G(t_k,\alpha_i)\) in terms of the \(\alpha_i\), we see that this determinant vanishes whenever two roots \(\alpha\) coincide. Since, moreover, it changes sign under an odd permutation of \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\), it contains \(\sqrt{D}\) as a factor, and the other factor is a symmetric function of \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\). Thus we arrive at the theorem: \emph{The products \(e_0T\), \(e_1T\), \(\cdots\), \(e_{n-1}T\) are polynomials in \(t_0\), \(t_1\), \(\cdots\), \(t_{n-2}\) and rational functions of \(a_0\), \(a_1\), \(\cdots\), \(a_n\), where, however, only powers of \(a_0\) can occur in the denominators.} That such powers actually do occur follows from the fact that for \(a_0=0\) at least one \(\alpha\) becomes infinite while the \(\beta\) stay finite.

\NFolio{FR1}{174}\Head{\SecKey{1.6-s3}\HeadMark{1.6-h491}{§ 3. The Cubic Equation as an Example}§ 3. The Cubic Equation as an Example.}
Let us illustrate the general discussion of the preceding section by the example of the cubic equation
\[\EqKey{en-eq-492-1}a_0x^3+a_1x^2+a_2x+a_3=0\tag{1}\]
Here the transformation reads
\[\EqKey{en-eq-492-2}y=t_1\left(a_0x+\frac{1}{3}a_1\right)+t_0\left(a_0x^2+a_1x+\frac{2}{3}a_2\right)\tag{2}\]
and the resolvent has the form
\[y^3+b_2y+b_3=0.\tag{3}\]
The coefficient \(b_i\) is an integral simultaneous invariant of the two forms
\[f(\xi_1,\xi_2)=a_0\xi_1^3+a_1\xi_1^2\xi_2+a_2\xi_1\xi_2^2+a_3\xi_2^3,\quad h(\xi_1,\xi_2)=t_0\xi_1-t_1\xi_2\tag{4}\]
of the same degree \(i\) in the \(a\) and in the \(t\) and of weight \(2i\). Thus if we put \(b_i=K_i(a_k,t_1,t_0)\) and apply the substitution
\[\xi_1=\alpha\xi_1'+\beta\xi_2',\quad \xi_2=\gamma\xi_1'+\delta\xi_2'\tag{5}\]
which entails for the cogredient \(t_1\), \(t_0\) the substitution
\[\EqKey{en-eq-492-6}st_1=\alpha t_1'+\beta t_0',\quad st_0=\gamma t_1'+\delta t_0'\tag{6}\]
we have the equation
\[K_i(a_k',t_1',t_0')=s^{2i}K_i(a_k,t_1,t_0)\]
or, since \(K\) is homogeneous of degree \(i\) in the \(t\),
\[K_i(a_k',t_1',t_0')=s^iK_i(a_k,st_1,st_0).\]

Now by \Go{en-eq-492-6}{(6)} the \(st_1\), \(st_0\) transform into \(t_1'\), \(t_0'\) in just the same way as \(\xi_1\), \(\xi_2\) into \(\xi_1'\), \(\xi_2'\). If in the last equation we write \(\xi_1\), \(\xi_2\) for \(st_1\), \(st_0\), we must replace \(t_1'\), \(t_0'\) by \(\xi_1'\), \(\xi_2'\). Thus we have
\[K_i(a_k',\xi_1',\xi_2')=s^iK_i(a_k,\xi_1,\xi_2)\]
so that \(K_i(a_k,\xi_1,\xi_2)\) is a rational integral covariant of the binary cubic form \(f(\xi_1,\xi_2)\). \emph{Thus there are two rational integral covariants of \(f\), of degrees two and three both in the \(a\) and in the \(t\), of weights \(2\) and \(3\), respectively, which give us the coefficients \(b_2\) and \(b_3\) directly when we replace \(\xi_1\), \(\xi_2\) by \(t_1\), \(t_0\).}

But by the theorem on \Go{en-f-FR1-137}{p. 137}, apart from numerical factors there are just two covariants of this kind, namely the Hessian determinant \(H(\xi_1,\xi_2)\) and the Jacobian \(Q(\xi_1,\xi_2)\). Thus we find
\[b_2=cH(t_1,t_0),\quad b_3=c'Q(t_1,t_0)\tag{7}\]
where \(c\) and \(c'\) are independent of \(a\) and \(t\). To determine these constants we may therefore substitute any special values we please for the \(a\) and \(t\). If, for instance, we put \(a_0=1\), \(a_1=0\), \(t_1=1\), \(t_0=0\), then \NFolio{FR1}{175}\(y=x\) and hence \(b_2=a_2\), \(b_3=a_3\). Using formulas \Go{en-eq-387-3}{(3)} ff., \Go{en-f-FR1-132}{p. 132}\Fn{Do not overlook the fact that in the place cited we wrote the form \(f(\xi_1,\xi_2)\) with binomial coefficients.}, we then find
\[a_2=cH(1,0)=c\frac{a_2}{3},\quad a_3=c'Q(1,0)=c'a_3\]
so that \(c=3\), \(c'=1\). \emph{Thus the Tschirnhaus resolvent of the cubic equation \Go{en-eq-492-1}{(1)} is}
\[\EqKey{en-eq-494-8}y^3+3H(t_1,t_0)y+Q(t_1,t_0)=0\tag{8}\]
\emph{where for the explicit expressions for \(H\) and \(Q\) we are to consult formulas} \Go{en-eq-387-3}{(3)} ff., \emph{\Go{en-f-FR1-132}{p. 132}.}

By \Go{en-eq-335-14}{(14)}, \Go{en-f-FR1-110}{p. 110}\Fn{This formula applies when we write \(f\) without binomial coefficients.}, the discriminant \(\Delta\) of equation \Go{en-eq-494-8}{(8)} is
\[\EqKey{en-eq-495-9}\Delta=-27(4H^3+Q^2).\tag{9}\]
Comparing formula \Go{en-eq-335-14}{(14)}, \Go{en-f-FR1-110}{p. 110}, for \(D\) with the expression for \(D\) used in \Go{en-eq-388-6}{(6)}, \Go{en-f-FR1-133}{p. 133}, we see that in this latter form of the discriminant the factor \(-27\) has been left out. Accordingly, if we use formula \Go{en-eq-335-14}{(14)}, \Go{en-f-FR1-110}{p. 110}, for the discriminant \(D\) of \(f\), as the developments of the preceding section require, we must replace relation \Go{en-eq-393-19}{(19)}, \Go{en-f-FR1-135}{p. 135}, by
\[4H^3+\frac{1}{27}D\cdot f^2+Q^2=0.\]
Equation \Go{en-eq-495-9}{(9)} thus takes the form
\[\Delta=D\cdot f^2\tag{10}\]
which agrees with the general rule \Go{en-eq-489-37}{(37)}, \Go{en-f-FR1-172}{p. 172}, and gives us the simple representation
\[T=f(t_1,t_0)\tag{11}\]
for the simultaneous invariant \(T\).

To calculate the roots \(\alpha\) of equation \Go{en-eq-492-1}{(1)} from the roots \(\beta\) of the Tschirnhaus resolvent \Go{en-eq-494-8}{(8)} we start with three equations
\[\EqKey{en-eq-496-12}\left\{\begin{aligned} \alpha_1&=e_0+e_1\beta_1+e_2\beta_1^2,\\ \alpha_2&=e_0+e_1\beta_2+e_2\beta_2^2,\\ \alpha_3&=e_0+e_1\beta_3+e_2\beta_3^2, \end{aligned}\right.\tag{12}\]
to whose coefficients \(e\) the general remarks at the close of the preceding section apply. By \Go{en-eq-329-2}{(2)}, \Go{en-f-FR1-108}{p. 108}, the determinant of this system of equations in the \(e\) is the negative of the product of differences of the \(\beta\), which we denoted by \(Q\) on \Go{en-f-FR1-172}{p. 172}\Fn{There is no danger of confusion with the Jacobian \(Q\), since we use the product of differences \(Q\) here only in passing.}. From \Go{en-eq-496-12}{(12)} we have at once
\[-Q\cdot e_2=\begin{vmatrix} 1, & \beta_1, & \alpha_1\\ 1, & \beta_2, & \alpha_2\\ 1, & \beta_3, & \alpha_3 \end{vmatrix}\]
\NFolio{FR1}{176}or, if in accordance with \Go{en-eq-492-2}{(2)} we substitute
\[\beta_i=\frac{1}{3}(a_1t_1+2a_2t_0)+(t_1a_0+t_0a_1)\alpha_i+t_0a_0\alpha_i^2\]
and apply an elementary theorem on determinants,
\[-Q\cdot e_2=\begin{vmatrix} 1, & t_0a_0\alpha_1^2, & \alpha_1\\ 1, & t_0a_0\alpha_2^2, & \alpha_2\\ 1, & t_0a_0\alpha_3^2, & \alpha_3 \end{vmatrix}=t_0a_0P\]
where \(P\) denotes the product of differences of the \(\alpha\). Now by \Go{en-eq-488-35}{(35)} and \Go{en-eq-489-36}{(36)}, \Go{en-f-FR1-172}{p. 172}, we have between \(P\) and \(Q\) the relation
\[Q=a_0^2TP=a_0^2f(t_1,t_0)\cdot P.\]
Thus the coefficient \(e_2\) is given by
\[e_2=-\frac{t_0}{a_0T}=-\frac{t_0}{a_0f(t_1,t_0)}.\tag{13}\]
Since the sum of the three \(\beta\) vanishes, by \Go{en-eq-317-14}{(14)}, \Go{en-f-FR1-103}{p. 103}, the sum of the squares of the \(\beta\) is equal to \(-2b_2=-6H(t_1,t_0)\). Adding the three equations \Go{en-eq-496-12}{(12)}, we thus find
\[-\frac{a_1}{a_0}=3e_0-6e_2H=3e_0+\frac{6t_0H}{a_0T}.\]
This gives us for \(e_0\) the expression
\[e_0=\frac{-a_1T-6t_0H}{3a_0T}=\frac{-a_1f-6t_0H}{3a_0f(t_1,t_0)}.\tag{14}\]
From \Go{en-eq-492-2}{(2)} we have
\[\beta_2-\beta_3=(t_1a_0+t_0a_1)(\alpha_2-\alpha_3)+t_0a_0(\alpha_2^2-\alpha_3^2)\]
from which a short calculation gives
\[\beta_2-\beta_3=a_0(\alpha_2-\alpha_3)(t_1-t_0\alpha_1).\]
From \Go{en-eq-496-12}{(12)} we find in much the same way
\[(\alpha_2-\alpha_3)=(\beta_2-\beta_3)(e_1-e_2\beta_1).\]
Multiplying the last two equations, we find further
\[1=a_0(t_1-t_0\alpha_1)(e_1-e_2\beta_1)\]
and, if we multiply by \((t_1-t_0\alpha_2)(t_1-t_0\alpha_3)\),
\[t_1^2-t_0t_1(\alpha_2+\alpha_3)+t_0^2\alpha_2\alpha_3=f(t_1,t_0)(e_1-e_2\beta_1).\]
Following the same course, we find
\[\begin{aligned} &t_1^2-t_0t_1(\alpha_3+\alpha_1)+t_0^2\alpha_3\alpha_1=f(t_1,t_0)(e_1-e_2\beta_2),\\ &t_1^2-t_0t_1(\alpha_1+\alpha_2)+t_0^2\alpha_1\alpha_2=f(t_1,t_0)(e_1-e_2\beta_3). \end{aligned}\]
\NFolio{FR1}{177}Adding the last three equations and multiplying by \(a_0\), we have
\[3a_0t_1^2+2a_1t_1t_0+a_2t_0^2=3a_0f(t_1,t_0)\cdot e_1\]
from which we can calculate \(e_1\). \emph{Thus we can express each root \(x\) of the original cubic equation \Go{en-eq-492-1}{(1)} in terms of the corresponding root \(y\) of the Tschirnhaus resolvent in the following form:}
\[\EqKey{en-eq-496-15}3a_0f(t_1,t_0)x=-(a_1f+6t_0H)+(3a_0t_1^2+2a_1t_1t_0+a_2t_0^2)y-3t_0y^2\tag{15}\]
\emph{where on the right \(t_1\), \(t_0\) are the arguments of \(f\) and \(H\).} If we put \(t_1=t\), \(t_0=1\) and write only the first argument \(t\) for \(f\) and \(H\), we can condense equation \Go{en-eq-496-15}{(15)} into the form
\[\EqKey{en-eq-496-16}(3a_0x+a_1)f(t)=-6t_0H(t)+f'(t)y-3y^2.\tag{16}\]

It is now easy to derive \Sp{Cardano}'s formula for solving the cubic equation
\[x^3+px+q=0\tag{17}\]
We have to substitute \(a_0=1\), \(a_1=0\), \(a_2=p\), \(a_3=q\) and find first for the discriminant \(D\), by \Go{en-eq-335-14}{(14)}, \Go{en-f-FR1-110}{p. 110},
\[\EqKey{en-eq-497-18}D=-4p^3-27q^2,\quad \sqrt{-D}=3\sqrt{3}w,\quad w=\sqrt{q^2+\frac{4}{27}p^3}\tag{18}\]
where we choose either of the two values of the square root \(w\) and keep to it. Now take for \(t\) the one root
\[\EqKey{en-eq-497-19}t=\frac{3}{2p}(-q+w)\tag{19}\]
of the quadratic equation \(H(t)=0\). By \Go{en-eq-496-16}{(16)} and \Go{en-eq-494-8}{(8)} we then have
\[\EqKey{en-eq-497-20}3xf(t)=f'(t)y-3y^2,\quad y^3+Q(t)=0.\tag{20}\]
Substituting the value \Go{en-eq-497-19}{(19)} of \(t\) gives for \(f(t)\) and \(f'(t)\)
\[f(t)=\frac{27}{2p^3}(-q+w)w^2,\quad f'(t)=\frac{27}{2p^2}(-q+w)w.\tag{21}\]
For \(Q(t)\) we first get, from the equation
\[D\cdot f^2+27Q^2=0\]
which holds since \(H(t)=0\), the result \(Q=\pm wf\). To determine the sign we turn to the expression \Go{en-eq-389-8}{(8)}, \Go{en-f-FR1-133}{p. 133}, for \(Q\) and find
\[Q=-\left(\frac{3w}{p}\right)^3\frac{-q+w}{2}.\tag{22}\]
Thus the three roots of the Tschirnhaus resolvent are
\[\EqKey{en-eq-497-23}y=\frac{3w}{p}\sqrt[3]{\frac{-q+w}{2}}\tag{23}\]
where the cube root has three values.

If we now put further
\[\EqKey{en-eq-498-24}\sqrt[3]{\frac{-q+w}{2}}\cdot\sqrt[3]{\frac{-q-w}{2}}=-\frac{p}{3}\tag{24}\]
\NFolio{FR1}{178}the first cube root uniquely determines the cube root in the second factor. From \Go{en-eq-497-23}{(23)} we then have
\[-\frac{w}{y}=\sqrt[3]{\frac{-q-w}{2}}\]
from which, multiplying by \(y^3=-Q\) and dividing by \(w\), we find
\[-y^2=\frac{27w^2}{p^3}\frac{-q+w}{2}\sqrt[3]{\frac{-q-w}{2}}.\]
Substituting the expressions we have calculated for \(f(t)\), \(f'(t)\), \(y\) and \(y^2\) in \Go{en-eq-497-20}{(20)} and canceling superfluous factors gives \emph{Cardano's formula}
\[\EqKey{en-eq-498-25}x=\sqrt[3]{\frac{1}{2}(-q+w)}+\sqrt[3]{\frac{1}{2}(-q-w)},\quad w=\sqrt{q^2+\frac{4}{27}p^3}\tag{25}\]
\emph{where rule \Go{en-eq-498-24}{(24)} ties the two cube roots to one another.}

\Head{\SecKey{1.6-s4}\HeadMark{1.6-h499}{§ 4. A Determinant for the Tschirnhaus Resolvent}§ 4. A Determinant for the Tschirnhaus Resolvent.}
We can represent the resolvent corresponding to the Tschirnhaus transformation
\[\EqKey{en-eq-500-1}y=t_{n-1}f_0(x)+t_{n-2}f_1(x)+\cdots+t_0f_{n-1}(x)\tag{1}\]
in the form of a determinant of order \(n\). For this purpose we start from the equations
\[\EqKey{en-eq-500-2}\left\{\begin{aligned} &xf_0(x)&&=f_1(x)&&-a_1,\\ &xf_1(x)&&=f_2(x)&&-a_2,\\ &\hdotsfor{5}\\ &xf_{n-2}(x)&&=f_{n-1}(x)&&-a_{n-1},\\ &xf_{n-1}(x)&&=&&-a_n, \end{aligned}\right.\tag{2}\]
where by \(x\) we mean one of the roots \(\alpha\) of the equation \(f(x)=0\). Alongside the \(n\) quantities \(t_0\), \(t_1\), \(\cdots\), \(t_{n-1}\) we further introduce for the time being quantities \(t_n\), \(t_{n+1}\), \(t_{n+2}\), \(\cdots\), for which we prescribe the definitions
\[\EqKey{en-eq-500-3}\left\{\begin{aligned} &a_0t_n&&+a_1t_{n-1}&&+a_2t_{n-2}&&+\cdots+a_nt_0=0,\\ &a_0t_{n+1}&&+a_1t_n&&+a_2t_{n-1}&&+\cdots+a_nt_1=0,\\ &a_0t_{n+2}&&+a_1t_{n+1}&&+a_2t_n&&+\cdots+a_nt_2=0,\\ &\hdotsfor{7} \end{aligned}\right.\tag{3}\]

Now take for \(i\) any one of the numbers \(1\), \(2\), \(\cdots\), \(n-1\), multiply equations \Go{en-eq-500-2}{(2)} by \(t_{n+i-2}\), \(t_{n+i-3}\), \(\cdots\), \(t_{i-1}\) and then add. Using one of equations \Go{en-eq-500-3}{(3)} and also the equation \(a_0=f_0(x)\), we have
\[\begin{aligned} &x\left(t_{n+i-2}f_0(x)+t_{n+i-3}f_1(x)+\cdots+t_{i-1}f_{n-1}(x)\right)\\ &\quad=t_{n+i-1}f_0(x)+t_{n+i-2}f_1(x)+\cdots+t_if_{n-1}(x). \end{aligned}\]
\NFolio{FR1}{179}Here we have a recurrence formula for calculating the expression on the right. Putting \(i=1,\penalty300 2,\penalty300 \cdots,\penalty300 n-1\) in turn and including equation \Go{en-eq-500-1}{(1)}, we find
\[\left\{\begin{aligned} &y&&=t_{n-1}&&f_0(x)+t_{n-2}&&f_1(x)+\cdots+t_0&&f_{n-1}(x),\\ &xy&&=t_n&&f_0(x)+t_{n-1}&&f_1(x)+\cdots+t_1&&f_{n-1}(x),\\ &x^2y&&=t_{n+1}&&f_0(x)+t_n&&f_1(x)+\cdots+t_2&&f_{n-1}(x),\\ &\hdotsfor{9}\\ &x^iy&&=t_{n+i-1}&&f_0(x)+t_{n+i-2}&&f_1(x)+\cdots+t_i&&f_{n-1}(x),\\ &\hdotsfor{9}\\ &x^{n-1}y&&=t_{2n-2}&&f_0(x)+t_{2n-3}&&f_1(x)+\cdots+t_{n-1}&&f_{n-1}(x). \end{aligned}\right.\tag{4}\]
If we multiply the first \((i+1)\) equations by \(a_i\), \(a_{i-1}\), \(a_{i-2}\), \(\cdots\), \(a_0\), respectively, and then add them, we get \(yf_i(x)\) on the left by \Go{en-eq-347-7}{(7)}, \Go{en-f-FR1-115}{p. 115}. On the right we introduce the abbreviations
\[\EqKey{en-eq-501-5}\left\{\begin{aligned} &a_0t_{n+i-1}&&+a_1t_{n+i-2}&&+\cdots+a_{i-1}t_n&&+a_it_{n-1}&&=c_{i0},\\ &a_0t_{n+i-2}&&+a_1t_{n+i-3}&&+\cdots+a_{i-1}t_{n-1}&&+a_it_{n-2}&&=c_{i1},\\ &\hdotsfor{9}\\ &a_0t_i&&+a_1t_{i-1}&&+\cdots+a_{i-1}t_1&&+a_it_0&&=c_{i,n-1}. \end{aligned}\right.\tag{5}\]
We then find the following equation, valid for each root \(x\) of the equation \(f(x)=0\) and the corresponding root \(y\) of the Tschirnhaus resolvent:
\[\EqKey{en-eq-501-6}yf_i(x)=c_{i0}f_0(x)+c_{i1}f_1(x)+\cdots+c_{i,n-1}f_{n-1}(x),\quad i=0,1,\cdots,n-1.\tag{6}\]

If \(i>0\), the quantities \(t_n\), \(t_{n+1}\), \(\cdots\), which we meant to introduce only temporarily, enter into the construction of the coefficients \(c_{i0}\), \(c_{i1}\), \(\cdots\), \(c_{i,i-1}\) as well. In fact we can get rid of them again by means of relations \Go{en-eq-500-3}{(3)}, replacing the first \(i\) equations \Go{en-eq-501-5}{(5)} by
\[\EqKey{en-eq-502-7}\left\{\begin{aligned} &c_{i0}&&=-a_{i+1}t_{n-2}&&-a_{i+2}t_{n-3}&&-\cdots-a_nt_{i-1},\\ &c_{i1}&&=-a_{i+1}t_{n-3}&&-a_{i+2}t_{n-4}&&-\cdots-a_nt_{i-2},\\ &\hdotsfor{7}\\ &c_{i,i-1}&&=-a_{i+1}t_{n-i-1}&&-a_{i+2}t_{n-i-2}&&-\cdots-a_nt_0. \end{aligned}\right.\tag{7}\]
By \Go{en-eq-501-6}{(6)}, for every solution \(x=\alpha\) of the equation \(f(x)=0\) the \(n\) homogeneous linear equations in \(f_0(x)\), \(f_1(x)\), \(\cdots\), \(f_{n-1}(x)\),
\[\begin{aligned} &(c_{00}-y)f_0(x)+c_{01}f_1(x)&&+\cdots+c_{0,n-1}f_{n-1}(x)&&=0,\\ &c_{10}f_0(x)+(c_{11}-y)f_1(x)&&+\cdots+c_{1,n-1}f_{n-1}(x)&&=0,\\ &\hdotsfor{5}\\ &c_{n-1,0}f_0(x)+c_{n-1,1}f_1(x)&&+\cdots+(c_{n-1,n-1}-y)f_{n-1}(x)&&=0 \end{aligned}\]
hold if \(y\) is the corresponding solution \(\beta\) of the resolvent. Eliminating \(f_0(x)\), \(f_1(x)\), \(\cdots\), \(f_{n-1}(x)\) thus gives
\[\begin{vmatrix} c_{00}-y, & c_{01}, & \cdots, & c_{0,n-1}\\ c_{10}, & c_{11}-y, & \cdots, & c_{1,n-1}\\ \hdotsfor{4}\\ c_{n-1,0}, & c_{n-1,1}, & \cdots, & c_{n-1,n-1}-y \end{vmatrix}=0\tag{8}\]
\NFolio{FR1}{180}as an equation of degree \(n\) in \(y\) satisfied by the \(n\) roots \(\beta\) of the resolvent. \emph{Here, then, we have the Tschirnhaus resolvent belonging to the transformation \Go{en-eq-500-1}{(1)} in its final form.}

\Head{\SecKey{1.6-s5}\HeadMark{1.6-h503}{§ 5. Third Term of the Tschirnhaus Resolvent}§ 5. Third Term of the Tschirnhaus Resolvent.}
The transformation
\[\EqKey{en-eq-504-1}y=t_{n-2}F_0(x)+t_{n-3}F_1(x)+\cdots+t_0F_{n-2}(x)\tag{1}\]
gave us a resolvent with the second term missing,
\[\EqKey{en-eq-504-2}y^n+b_2y^{n-2}+b_3y^{n-3}+\cdots+b_n=0.\tag{2}\]
By \Go{en-f-FR1-166}{p. 166} the coefficient \(b_2\) of the third term is a quadratic form in the \((n-1)\) quantities \(t_0\), \(t_1\), \(\cdots\), \(t_{n-2}\) whose coefficients are homogeneous polynomials of degree two in \(a_0\), \(a_1\), \(\cdots\), \(a_n\). Since \(b_1=0\), by the second equation \Go{en-eq-317-14}{(14)}, \Go{en-f-FR1-103}{p. 103}, \(-2b_2\) equals the sum of the squares of the roots \(\beta\) of the resolvent \Go{en-eq-504-2}{(2)}. Thus we have
\[\EqKey{en-eq-504-3}-2b_2=\sum_{l=1}^{n}\left(t_0F_{n-2}(\alpha_l)+t_1F_{n-3}(\alpha_l)+\cdots+t_{n-2}F_0(\alpha_l)\right)^2.\tag{3}\]
Following \Sp{Sylvester}\Fn{Cf. his paper ``On a theory of the syzygetic relations of two rational integral functions etc.'', Philosoph. transactions (London), vol. 143.}, we call the quadratic form on the right here, that is, the form \(b_2\) just mentioned multiplied by \(-2\), the ``\emph{Bézoutiant}'' of the equation \(f(x)=0\) or of the binary form \(f(\xi_1,\xi_2)\), in honor of \Sp{Bézout}, and shall denote it by
\[\EqKey{en-eq-504-4}B(t_0,t_1,\cdots,t_{n-2})=\sum_{i,k}B_{ik}t_it_k,\quad i,k=0,1,2,\cdots,n-2\tag{4}\]
Then \(B_{ik}=B_{ki}\), and by \Go{en-eq-504-3}{(3)} we have
\[\EqKey{en-eq-504-5}B_{ik}=\sum_{l=1}^{n}F_{n-i-2}(\alpha_l)F_{n-k-2}(\alpha_l).\tag{5}\]

From \Go{en-eq-504-5}{(5)} we have first a simple theorem on the discriminant \(\Delta=|B_{ik}|\) of the quadratic form \Go{en-eq-504-4}{(4)}. For if we multiply the determinant of order \(n\),
\[\EqKey{en-eq-505-6}d=\begin{vmatrix} 1, & F_0(\alpha_1), & F_1(\alpha_1), & \cdots, & F_{n-2}(\alpha_1)\\ 1, & F_0(\alpha_2), & F_1(\alpha_2), & \cdots, & F_{n-2}(\alpha_2)\\ \hdotsfor{5}\\ 1, & F_0(\alpha_n), & F_1(\alpha_n), & \cdots, & F_{n-2}(\alpha_n) \end{vmatrix}\tag{6}\]
by itself according to the second rule \Go{en-eq-211-8}{(8)}, \Go{en-f-FR1-63}{p. 63}, and bear in mind the equations
\[\sum_{l=1}^{n}F_i(\alpha_l)=0,\quad i=0,1,\cdots,n-2\]
which hold by \Go{en-f-FR1-166}{pp. 166} ff., \NFolio{FR1}{181}we find
\[d^2=\begin{vmatrix} n, & 0, & 0, & \cdots, & 0\\ 0, & B_{n-2,n-2}, & B_{n-2,n-3}, & \cdots, & B_{n-2,0}\\ 0, & B_{n-3,n-2}, & B_{n-3,n-3}, & \cdots, & B_{n-3,0}\\ \hdotsfor{5}\\ 0, & B_{0,n-2}, & B_{0,n-3}, & \cdots, & B_{00} \end{vmatrix}=n\Delta.\]
But if we substitute for the functions \(F\) their explicit expressions \Go{en-eq-475-6}{(6)}, \Go{en-f-FR1-167}{p. 167}, and apply a few simple theorems on determinants, the determinant \Go{en-eq-505-6}{(6)} takes the form
\[d=a_0^{n-1}\begin{vmatrix} 1, & \alpha_1, & \alpha_1^2, & \cdots, & \alpha_1^{n-1}\\ 1, & \alpha_2, & \alpha_2^2, & \cdots, & \alpha_2^{n-1}\\ \hdotsfor{5}\\ 1, & \alpha_n, & \alpha_n^2, & \cdots, & \alpha_n^{n-1} \end{vmatrix}.\]
Hence \(d^2\) equals the discriminant of the form \(f(\xi_1,\xi_2)\), so we have the following theorem: \emph{The discriminant of the Bézoutiant \(B(t_0,\penalty300 t_1,\penalty300 \cdots,\penalty300 t_{n-2})\), multiplied by \(n\), is identical with the discriminant \(D\) of the form \(f(\xi_1,\xi_2)\):}
\[\EqKey{en-xq-181-7}n\Delta=D.\tag{7}\]

To calculate the expressions for the \(B_{ik}\) in terms of \(a_0\), \(a_1\), \(\cdots\), \(a_n\) we must substitute for the functions \(F\) in \Go{en-eq-504-5}{(5)} their expressions \Go{en-eq-475-6}{(6)}, \Go{en-f-FR1-167}{p. 167}, and express in terms of the coefficients \(a_0\), \(a_1\), \(\cdots\), \(a_n\) the power sums of the \(\alpha\) that occur when we expand the right side of \Go{en-eq-504-5}{(5)}. For \(n=3\) we find in this way
\[B(t_0,t_1)=-2\left(\left(a_1a_3-\frac{1}{3}a_2^2\right)t_0^2+\left(3a_0a_3-\frac{1}{3}a_1a_2\right)t_0t_1+\left(a_0a_2-\frac{1}{3}a_1^2\right)t_1^2\right).\]
Comparison with \Go{en-eq-387-3}{(3)} and \Go{en-eq-387-4}{(4)}, \Go{en-f-FR1-132}{p. 132}, shows that what we have here in parentheses is \(3\) times the Hessian form \(H(t_1,t_0)\) of the form \(f(\xi_1,\xi_2)\) written \emph{without} binomial coefficients, so we find \(b_2=3H(t_1,t_0)\) in agreement with \Go{en-eq-494-8}{(8)}, \Go{en-f-FR1-175}{p. 175}.

In these calculations powers of \(a_0\) appear at first in the denominator, though of course they cancel again in the final result. What we developed in the preceding section gives us another way to calculate the \(B_{ik}\) in which we avoid these denominators and even arrive at a closed expression for the Bézoutiant. Go back to the relations on \Go{en-f-FR1-167}{p. 167} between the functions \(f_0(x)\), \(f_1(x)\), \(\cdots\) and the functions \(F_0(x)\), \(F_1(x)\), \(\cdots\). By introducing an \(n\)th quantity \(t_{n-1}\), which we may choose freely and which will drop out again later, we can then write the root \(y\) of the Tschirnhaus resolvent \Go{en-eq-504-2}{(2)} defined in \Go{en-eq-504-1}{(1)} as follows:
\[\EqKey{en-eq-507-8}y=t_{n-1}f_0(x)+t_{n-2}f_1(x)+\cdots+t_0f_{n-1}(x)-\frac{1}{n}\varphi(t)\tag{8}\]
where \(\varphi(t)\) is short for the expression
\[\varphi(t)=na_0t_{n-1}+(n-1)a_1t_{n-2}+(n-2)a_2t_{n-3}+\cdots+a_{n-1}t_0.\tag{9}\]
\NFolio{FR1}{182}Apart from the last term we have on the right of \Go{en-eq-507-8}{(8)} precisely the expression for the root \(y\) of the resolvent considered in the preceding section. Thus formula \Go{en-eq-501-6}{(6)} of that section shows that the equation
\[\left(y+\frac{1}{n}\varphi(t)\right)f_i(x)=c_{i0}f_0(x)+c_{i1}f_1(x)+\cdots+c_{i,n-1}f_{n-1}(x)\]
holds for our present \(y\). Multiply this equation by \(t_{n-i-1}\) and sum over \(i=0,\penalty300 1,\penalty300 \cdots,\penalty300 n-1\). Using equation \Go{en-eq-507-8}{(8)} once more, we then find
\[\begin{aligned} \left(y+\frac{1}{n}\varphi(t)\right)^2=f_0(x)\sum_{i=0}^{n-1}c_{i0}t_{n-i-1}+f_1(x)&\sum_{i=0}^{n-1}c_{i1}t_{n-i-1}+\cdots\\ {}+f_{n-1}(x)&\sum_{i=0}^{n-1}c_{i,n-1}t_{n-i-1}. \end{aligned}\]
Now write down this equation in turn for each of the \(n\) roots \(x=\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) and the corresponding \(y=\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) and add all \(n\) equations. Here we must bear in mind that by \Go{en-f-FR1-166}{p. 166} we have
\[\sum_{l=1}^{n}f_k(\alpha_l)=(n-k)a_k,\quad k=0,1,\cdots,n-1\]
and further that the sum of the \(\beta\) vanishes. Since the sum of the squares of the \(\beta\) is the Bézoutiant \(B\) we are to represent, we have
\[\EqKey{en-eq-507-10}\begin{aligned} B+\frac{1}{n}\varphi(t)^2=\sum_{i=0}^{n-1}\bigl(na_0c_{i0}&+(n-1)a_1c_{i1}+\cdots\\ &+a_{n-1}c_{i,n-1}\bigr)t_{n-i-1}. \end{aligned}\tag{10}\]

The terms involving \(t_{n-1}\) cancel on the two sides of this equation. We can thus put \(t_{n-1}\) equal to \(0\) at once, of course both in equation \Go{en-eq-507-10}{(10)} and in equations \Go{en-eq-501-5}{(5)} and \Go{en-eq-502-7}{(7)}, \Go{en-f-FR1-179}{p. 179}. But of these equations the first \(i\) equations \Go{en-eq-501-5}{(5)} do not enter, since equations \Go{en-eq-502-7}{(7)} have taken their place. Of the rest, only the equation for \(c_{ii}\) still contains the quantity \(t_{n-1}\). We must therefore omit the first term in this equation. For completeness we repeat the equations \Go{en-eq-501-5}{(5)}, \Go{en-f-FR1-179}{p. 179}, that we will use:
\[\EqKey{en-eq-508-11}\left\{\begin{aligned} &c_{ii}&&=\phantom{a_0t_{n-2}+{}}a_1t_{n-2}&&+\cdots+a_it_{n-i-1},\\ &c_{i,i+1}&&=a_0t_{n-2}+a_1t_{n-3}&&+\cdots+a_it_{n-i-2},\\ &\hdotsfor{5}\\ &c_{i,n-1}&&=a_0t_i+a_1t_{i-1}&&+\cdots+a_it_0. \end{aligned}\right.\tag{11}\]

We have thus reached the following result: \emph{The Bézoutiant of the binary form \(f(\xi_1,\xi_2)\) of degree \(n\) is given in its final form by}
\[\begin{aligned} B(t_0,\cdots,t_{n-2})=&\sum_{i=1}^{n-1}\left(na_0c_{i0}+(n-1)a_1c_{i1}+\cdots+a_{n-1}c_{i,n-1}\right)t_{n-i-1}\\ &-\frac{1}{n}[(n-1)a_1t_{n-2}+(n-2)a_2t_{n-3}+\cdots+a_{n-1}t_0]^2, \end{aligned}\tag{12}\]
\NFolio{FR1}{183}\emph{where equations \Go{en-eq-508-11}{(11)} and \Go{en-eq-502-7}{(7)}}, \Go{en-f-FR1-179}{p. 179}, \emph{give the \(c_{ik}\).} For \(n=3\) we readily confirm the expression \(B(t_0,t_1)\) given above. In the next case \(n=4\) we find
\[\EqKey{en-eq-509-13}\begin{aligned} &4B(t_0,t_1,t_2)=(3a_3^2-8a_2a_4)t_0^2+4(a_2^2-2a_1a_3-4a_0a_4)t_1^2\\ &+(3a_1^2-8a_0a_2)t_2^2+4(a_1a_2-6a_0a_3)t_1t_2+2(a_1a_3-16a_0a_4)t_2t_0\\ &+4(a_2a_3-6a_1a_4)t_0t_1. \end{aligned}\tag{13}\]

\Head{\SecKey{1.6-s6}\HeadMark{1.6-h510}{§ 6. Solution of the Biquadratic Equation and a Concluding Remark}§ 6. Solution of the Biquadratic Equation and a Concluding Remark.}
\Sp{Tschirnhaus} originally intended to use the transformation
\[\EqKey{en-eq-511-1}y=c_0+c_1x+c_2x^2+\cdots+c_{n-1}x^{n-1}\tag{1}\]
to arrive at a \emph{pure} equation of degree \(n\), that is, at a resolvent of the form \(y^n+b_n=0\). This resolvent was then to be solved by extracting an \(n\)th root, and the solution of the original equation of degree \(n\) would thus have been reduced to that of equation \Go{en-eq-511-1}{(1)}, of degree \((n-1)\) in \(x\). In the case \(n=4\) we have to make the following calculation to get the pure equation of the fourth degree. For the three ``homogeneous'' unknowns \(t_2\), \(t_1\), \(t_0\) we must prescribe the two equations
\[\EqKey{en-eq-511-2}B(t_0,t_1,t_2)=0,\quad b_3(t_0,t_1,t_2)=0\tag{2}\]
the first of which we have only to copy from formula \Go{en-eq-509-13}{(13)} of the preceding section, while the second takes a rather long calculation.

But quite apart from this inconvenience we must bear in mind that the second equation \Go{en-eq-511-2}{(2)} is homogeneous of degree three in the \(t\). By the last theorem of the fourth chapter (\Go{en-f-FR1-123}{p. 123}) we must therefore expect \emph{six} systems of solutions \(t_0\), \(t_1\), \(t_2\), so that to carry out Tschirnhaus's plan we have to solve a harder algebraic problem than the biquadratic equation itself sets us. Only with cubic equations did we arrive by a similar route at a problem of the second degree. As early as \(n=4\) the plan of Tschirnhaus proves to be a false trail.

The fruitful idea for solving equations of higher degree lies in another direction. Reserving all further details for later, let us sketch it briefly here in connection with the methods familiar from elementary mathematics for solving cubic and biquadratic equations.

As we know, the substitution \Go{en-eq-473-1}{(1)}, \Go{en-f-FR1-165}{p. 165}, always gives us quite easily an equation with the second term missing. We may thus put \(a_0=1\), \(a_1=0\) from the outset and write the cubic equation, as we did on \Go{en-f-FR1-177}{p. 177}, in the form
\[\EqKey{en-eq-514-3}x^3+px+q=0.\tag{3}\]
\NFolio{FR1}{184}We now put \(x=u+v\), thus making the unknown equal to the sum of \emph{two} new unknowns \(u\), \(v\), for which we may therefore prescribe \emph{one} further condition at will. Equation \Go{en-eq-514-3}{(3)} takes the form
\[(u^3+v^3+q)+(3uv+p)x=0.\]
What we choose as the further condition is the first of the two equations
\[3uv+p=0,\quad u^3+v^3=-q\]
which then lead easily in the familiar way to Cardano's formula \Go{en-eq-498-25}{(25)}, \Go{en-f-FR1-178}{p. 178}.

We proceed similarly with the biquadratic equation
\[\EqKey{en-eq-515-4}x^4+px^2+qx+r=0.\tag{4}\]
Here we put
\[2x=u+v+w\tag{5}\]
and may impose \emph{two} further conditions on the \emph{three} new unknowns \(u\), \(v\), \(w\). For short put
\[u^2+v^2+w^2=s,\quad v^2w^2+w^2u^2+u^2v^2=t\tag{6}\]
Then we have the equations
\[\begin{gathered} 4x^2=s+2(vw+wu+uv),\\ 16x^4=s^2+4s(vw+wu+uv)+4t+8uvw(u+v+w), \end{gathered}\]
so that on introducing the factor \(16\) the equation \Go{en-eq-515-4}{(4)} we are to solve takes the following form:
\[\begin{aligned} s^2+4t+4ps+16r&+8(uvw+q)(u+v+w)\\ &+4(s+2p)(vw+wu+uv)=0. \end{aligned}\]

Now let the two conditions we are still free to choose be
\[\EqKey{en-eq-516-7}s+2p=0,\quad uvw+q=0\tag{7}\]
so that to satisfy \Go{en-eq-515-4}{(4)} we must have, thirdly,
\[\EqKey{en-eq-516-8}s^2+4t+4ps+16r=0\tag{8}\]
Substituting \(s=-2p\) in \Go{en-eq-516-8}{(8)} puts this equation in the form
\[t=p^2-4r\]
Thus \(u^2\), \(v^2\), \(w^2\) must satisfy the three conditions
\[u^2+v^2+w^2=-2p,\quad v^2w^2+w^2u^2+u^2v^2=p^2-4r,\quad u^2v^2w^2=q^2\]
to which for \(u\), \(v\), \(w\) themselves we must still add the second equation \Go{en-eq-516-7}{(7)}.

By the last three equations, \(u^2\), \(v^2\), \(w^2\) are the three roots of the equation of the third degree
\[\EqKey{en-eq-517-9}y^3+2py^2+(p^2-4r)y-q^2=0.\tag{9}\]
\emph{This equation, whose coefficients we can calculate rationally from those of equation \Go{en-eq-515-4}{(4)}, is called a cubic ``resolvent'' of the biquadratic equation \Go{en-eq-515-4}{(4)}.} Solving equation \Go{en-eq-517-9}{(9)} gives us the values \NFolio{FR1}{185}\(u^2\), \(v^2\), \(w^2\). From them we get \(u\), \(v\), \(w\) themselves by extracting three more square roots. \emph{Here, however, we may choose only two of these square roots at will. By the second equation \Go{en-eq-516-7}{(7)} the other two then uniquely determine the third.}

By the last theorem we find in all four usable sets of values \(u\), \(v\), \(w\), which we can form from a first set as follows:
\[u,v,w;\quad u,-v,-w;\quad -u,v,-w;\quad -u,-v,w.\]
\emph{From}
\[\EqKey{en-eq-518-10}\begin{aligned} 2\alpha_1&=u+v+w,&2\alpha_2&=u-v-w,\\ 2\alpha_3&=-u+v-w,&2\alpha_4&=-u-v+w \end{aligned}\tag{10}\]
\emph{we can now calculate the solutions \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\alpha_4\) of equation \Go{en-eq-515-4}{(4)} quite simply.}

Let us now compare the resolvent \Go{en-eq-517-9}{(9)} of the biquadratic equation with any Tschirnhaus resolvent of the same equation. In a Tschirnhaus resolvent the new unknown \(y\) is a rational function
\[\EqKey{en-eq-519-11}y=c_0+c_1\alpha_1+c_2\alpha_1^2+c_3\alpha_1^3\tag{11}\]
of a \emph{single} root of the given equation, while in the resolvent \Go{en-eq-517-9}{(9)} the new unknown is the function
\[\EqKey{en-eq-519-12}y=(\alpha_1+\alpha_2)^2\tag{12}\]
of \emph{two} roots of the original equation. This extension of our method, \emph{that we introduce a rational function of several roots of a given equation as a new unknown and form the corresponding resolvent and use it to solve the given equation}, is of fundamental importance.

To bring out this importance a little more fully in the case before us of biquadratic equations, consider how the two expressions \Go{en-eq-519-11}{(11)} and \Go{en-eq-519-12}{(12)} behave under the \(24\) permutations of the four roots \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\alpha_4\). The expression \Go{en-eq-519-11}{(11)} takes four distinct values, the roots of the Tschirnhaus resolvent. Of sums of the four roots taken two at a time we can form six to begin with. But since the sum of all four roots is \(0\), these sums differ in pairs only in sign. Thus under the \(24\) permutations of the four roots the expression \Go{en-eq-519-12}{(12)} takes in all only \emph{three} values, precisely the roots of the cubic resolvent \Go{en-eq-517-9}{(9)}. We have already explained above how this cubic resolvent leads to the solution of the biquadratic equation. These considerations lead up to \emph{Galois's theory of equations}, to which we will return in the part after next.

\selectlanguage{english}\frenchspacing
\clearpage\VolumeStart{2.1}{Part Two. Particular Theorems on Real Equations}
\UnitStart{2.1}{PART TWO, CHAPTER 1}{2.1. Reality of the Roots of Real Equations and Bounds for Them}
\Source{Braunschweig: Vieweg, 1924, pp.~186--209}
\PaperTitle{\NFolio{FR1}{186}Chapter One.\NL Reality of the Roots of Real Equations and Bounds for Them.}
\Head{\SecKey{2.1-s1}\HeadMark{2.1-h521}{§ 1. Reality of the Roots of Equations of Degrees 2, 3 and 4}§ 1. Reality of the Roots of Equations of Degrees 2, 3 and 4.}
In the present part we consider equations with \emph{real} coefficients,
\[\EqKey{en-eq-522-1}f(x)=a_0x^n+a_1x^{n-1}+\cdots+a_n=0\tag{1}\]
If such an equation has a complex number \(\alpha=\alpha'+i\alpha''\) as a root of multiplicity \(\nu\), we have an identity in \(x\),
\[f(x)=(x-\alpha'-i\alpha'')^{\nu}\cdot f_{\nu}(x)\]
where \(f_{\nu}(x)\) is a polynomial of degree \((n-\nu)\). This equation remains true when we replace all the quantities in it by their conjugates. If we take \(x\) real, this means simply replacing \(\alpha\) by the conjugate number \(\overline{\alpha}=\alpha'-i\alpha''\) and \(f_{\nu}(x)\) by the conjugate function \(\overline{f}_{\nu}(x)\):
\[f(x)=(x-\alpha'+i\alpha'')^{\nu}\cdot\overline{f}_{\nu}(x).\]
Thus the function is divisible by at least the \(\nu\)th power of the expression \((x-\overline{\alpha})\) conjugate to \((x-\alpha)\). Reversing this argument shows that no higher power of \((x-\overline{\alpha})\) can divide \(f(x)\) either. Thus we have the theorem: \emph{If the ``real'' equation \Go{en-eq-522-1}{(1)} has the complex root \(\alpha\) of multiplicity \(\nu\), it also has the corresponding conjugate number \(\overline{\alpha}\) as a root of multiplicity exactly \(\nu\).}

By \Go{en-f-FR1-86}{p. 86} every linear factor of multiplicity \(\nu\) of \(f(x)\) is a linear factor of multiplicity \((\nu-1)\) of the derivative \(f'(x)\). Thus if we divide \(f(x)\) by the greatest common factor of \(f(x)\) and \(f'(x)\), which by \Go{en-f-FR1-13}{pp. 13} ff. we can determine by rational operations, the quotient is a polynomial, again with real coefficients, that has the distinct solutions of \(f(x)\) as simple roots only. From now on, then, we consider only real equations with simple roots or (cf. \Go{en-f-FR1-110}{p. 110}) \emph{real equations with nonvanishing discriminants \(D\).}

\NFolio{FR1}{187}The discriminant \(D\) is the product of the positive factor \(a_0^{2n-2}\) and the square of the product of differences \(P\) of the \(n\) roots \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\). But a factor \((\alpha_i-\alpha_k)^2\) of \(P^2\) is real and positive if both roots \(\alpha_i\), \(\alpha_k\) are real. If \(\alpha_i\) is real and \(\alpha_k\) complex, we combine the factor \((\alpha_i-\alpha_k)^2\) with its conjugate \((\alpha_i-\overline{\alpha}_k)^2\), which also occurs, to give the product \(\left((\alpha_i-\alpha_k)(\alpha_i-\overline{\alpha}_k)\right)^2\), again real and positive. If \(\alpha_i\) and \(\alpha_k\) are both complex but not conjugate to each other, we arrive in the same way at real positive parts \(\left((\alpha_i-\alpha_k)(\overline{\alpha}_i-\overline{\alpha}_k)\right)^2\) of \(P^2\). Only the case where \(\alpha_i\) is complex and \(\alpha_k\) its conjugate root leads to a real negative factor \((\alpha_i-\alpha_k)^2\) of \(P^2\). This consideration leads to the theorem: \emph{A real equation with only simple roots has an even or an odd number of pairs of complex solutions according as the discriminant \(D\) is positive or negative.} In particular, if all the roots are real, \(D>0\).

Thus a real quadratic equation has two complex solutions when its discriminant is negative and two distinct real solutions for \(D>0\). In the latter case let us give a rule for the signs of the roots \(\alpha_1\), \(\alpha_2\) that follows readily from the relation between the roots and the coefficients. Put, say, \(a_0=1\). We then have
\[\EqKey{en-eq-525-2}a_1=-\alpha_1-\alpha_2,\quad a_2=\alpha_1\alpha_2.\tag{2}\]
As usual, we understand by \(\operatorname{sgn}(a)\) the sign or ``signum'' of the nonvanishing real number \(a\) and call the array of signs
\[\EqKey{en-eq-525-3}\left(\operatorname{sgn}(a_0),\quad\operatorname{sgn}(a_1),\quad\cdots,\quad\operatorname{sgn}(a_n)\right)\tag{3}\]
of the coefficients \(a_0\), \(a_1\), \(\cdots\), \(a_n\) the ``signature'' of the real equation \Go{en-eq-522-1}{(1)}. Taking \(a_0=1\) or at any rate \(a_0>0\), we always have \(\operatorname{sgn}(a_0)=+1\). Whenever one of the remaining coefficients vanishes, we simply leave out the corresponding term in the array \Go{en-eq-525-3}{(3)}. If now both roots \(\alpha_1\), \(\alpha_2\) have the same sign, \Go{en-eq-525-2}{(2)} gives for the signature of the equation \((+,\pm,+)\), where in the second place we take the upper or the lower sign according as the roots are both \(<0\) or both \(>0\). But if the two roots differ in sign, we have one of the signatures \((+,\pm,-)\) or \((+,-)\), the latter if \(a_1=0\). If one of the roots equals \(0\), we have the signature \((+,+)\) if the other root is negative and \((+,-)\) if it is positive. Finally, if both roots equal \(0\), the signature is \((+)\). In the signature \Go{en-eq-525-3}{(3)} we speak of a ``\emph{variation}'' or a ``\emph{permanence}'' according as two successive signs of the sequence \Go{en-eq-525-3}{(3)} are opposite or alike. The preceding discussion then gives us the theorem: \emph{In a real quadratic equation with all its roots real the number of positive roots equals the number of variations in its signature.}

For equations of the third degree we arrive first at the theorem: \emph{A real cubic equation has three real roots or one real} \NFolio{FR1}{188}\emph{root and a pair of complex roots according as the discriminant is positive or negative.} In the first case \(D>0\) the square root \(w\) in Cardano's formula, given in \Go{en-eq-497-18}{(18)}, \Go{en-f-FR1-177}{p. 177}, is imaginary. Thus although all three roots are real, we can calculate them by Cardano's formula only by using complex numbers. This is the so-called ``casus irreducibilis'' of cubic equations, to which we will return when the occasion arises.

As above we have here the further theorem: \emph{In a real cubic equation with all its roots real the number of positive roots equals the number of variations in the signature of the equation.} For if we introduce a signature
\[\left(\operatorname{sgn}(\alpha_1),\quad\operatorname{sgn}(\alpha_2),\quad\operatorname{sgn}(\alpha_3)\right)\tag{4}\]
for the system of roots as well, the root signature \((-,-,-)\) corresponds uniquely to the signature \((+,\penalty300 +,\penalty300 +,\penalty300 +)\) of the equation and conversely. In fact in this case \(f(x)\) is greater than \(0\) for all nonnegative \(x\), so that all three roots, which, we recall, were to be real, are negative. Likewise the signatures \((+,+,+)\) and \((+,\penalty300 -,\penalty300 +,\penalty300 -)\) correspond uniquely to each other. In both cases our theorem holds. If two roots are negative and one positive, we have a signature \((+,\penalty300 \pm,\penalty300 \pm,\penalty300 -)\), with \((+,\penalty300 -,\penalty300 +,\penalty300 -)\) excluded as already dealt with, hence one of the three signatures
\[(+,+,+,-),\quad(+,+,-,-),\quad(+,-,-,-).\]
Similarly, if we have two positive roots and one negative, we arrive at the signatures
\[(+,+,-,+),\quad(+,-,+,+),\quad(+,-,-,+).\]
Our theorem is confirmed in all these cases. If, finally, one of the roots equals \(0\), we are back at the theorem stated for quadratic equations.

For equations of the fourth degree the only definitive theorem we can state so far is the following: \emph{A real biquadratic equation with negative discriminant has two distinct real roots and a pair of complex roots.} If, however, \(D>0\), there remain the two possibilities of four real roots or two pairs of complex roots. To distinguish these two cases we assume the biquadratic equation in the form
\[\EqKey{en-eq-528-5}x^4+px^2+qx+r=0\tag{5}\]
which we can reach from the general form by a real substitution [cf. \Go{en-eq-473-1}{(1)}, \Go{en-f-FR1-165}{p. 165}]. Now from \Go{en-eq-317-14}{(14)}, \Go{en-f-FR1-103}{p. 103}, we have for the power sums \(p_2\) and \(p_4\) of the roots of \Go{en-eq-528-5}{(5)}
\[p_2=-2p,\quad 4p_4-p_2^2=4(p^2-4r).\]
\NFolio{FR1}{189}Substituting the roots \(\alpha\) in \(p_4\) and \(p_2\), we readily verify
\[4p_4-p_2^2=(\alpha_1^2-\alpha_2^2)^2+(\alpha_1^2-\alpha_3^2)^2+\cdots+(\alpha_3^2-\alpha_4^2)^2\]
so that for four distinct real roots \(p_2\) and \((4p_4-p_2^2)\) are positive and we thus have the inequalities
\[\EqKey{en-eq-528-6}D>0,\quad p<0,\quad p^2-4r>0\tag{6}\]
The converse holds. By \Go{en-eq-518-10}{(10)}, \Go{en-f-FR1-185}{p. 185}, we can write the product of differences \(P\) of the roots of equation \Go{en-eq-528-5}{(5)} in the form
\[P=(u^2-v^2)(u^2-w^2)(v^2-w^2)\]
But since \(u^2\), \(v^2\), \(w^2\) are the roots of the cubic resolvent \Go{en-eq-517-9}{(9)}, \Go{en-f-FR1-184}{p. 184}, of equation \Go{en-eq-528-5}{(5)}, this resolvent has the same discriminant \(D\) as the biquadratic equation \Go{en-eq-528-5}{(5)}. Thus when the inequalities \Go{en-eq-528-6}{(6)} hold, we have a cubic resolvent with three real roots and with signature \((+,\penalty300 -,\penalty300 +,\penalty300 -)\), hence with three \emph{positive} roots \(u^2\), \(v^2\), \(w^2\). Thus \(u\), \(v\), \(w\) are real and consequently \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\alpha_4\) are real too: \emph{A real biquadratic equation \Go{en-eq-528-5}{(5)} with positive discriminant has four real solutions if \(p<0\), \(p^2>4r\). In all other cases it has two pairs of complex roots.}

\Head{\SecKey{2.1-s2}\HeadMark{2.1-h529}{§ 2. The Bézoutiant and the Reality of the Roots}§ 2. The Bézoutiant and the Reality of the Roots.}
The theorems on the multiplicity and reality of the roots of the real equation \Go{en-eq-522-1}{(1)}, \Go{en-f-FR1-186}{p. 186}, are closely related to the Bézoutiant \(B(t_0,\penalty300 t_1,\penalty300 \cdots,\penalty300 t_{n-2})\) of the function \(f(x)\). Suppose the equation has in all \(m\) distinct roots \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_m\), with \(\alpha_1\) a root of multiplicity \(\nu_1\), \(\alpha_2\) one of multiplicity \(\nu_2\), etc. From \Go{en-f-FR1-182}{p. 182} we then have for the Bézoutiant \(B\) the equation
\[\EqKey{en-eq-530-1}\begin{gathered} B(t_0,t_1,\cdots,t_{n-2})+\frac{1}{n}\varphi(t)^2\\ =\sum_{k=1}^{m}\nu_k\left(t_{n-1}f_0(\alpha_k)+t_{n-2}f_1(\alpha_k)+\cdots+t_0f_{n-1}(\alpha_k)\right)^2, \end{gathered}\tag{1}\]
where \(\varphi(t)\) is the real linear form
\[\EqKey{en-eq-530-2}\varphi(t)=na_0t_{n-1}+(n-1)a_1t_{n-2}+\cdots+a_{n-1}t_0\tag{2}\]
and \(f_0(x)\), \(f_1(x)\), \(\cdots\), \(f_{n-1}(x)\) are given by \Go{en-eq-475-4}{(4)}, \Go{en-f-FR1-166}{p. 166}. \(B(t_0,\penalty300 t_1,\penalty300 \cdots,\penalty300 t_{n-2})\) is a quadratic form in the \((n-1)\) variables \(t_{n-2}\), \(t_{n-3}\), \(\cdots\), \(t_0\) with coefficients that we can express as polynomials of degree two in \(a_0\), \(a_1\), \(\cdots\), \(a_n\) with rational numerical coefficients.

Now in
\[\EqKey{en-eq-531-3}\left\{\begin{gathered} t_{n-1}f_0(\alpha_i)+t_{n-2}f_1(\alpha_i)+\cdots+t_0f_{n-1}(\alpha_i)=t_{n-i}',\quad i=1,2,\cdots,m\\ t_{n-m-1}=t_{n-m-1}',\quad\cdots,\quad t_1=t_1',\quad t_0=t_0' \end{gathered}\right.\tag{3}\]
\NFolio{FR1}{190}we have a nonsingular linear substitution in the variables \(t\). For the determinant of the substitution \Go{en-eq-531-3}{(3)} is
\[\begin{vmatrix} f_0(\alpha_1), & \cdots, & f_{m-1}(\alpha_1), & f_m(\alpha_1), & \cdots, & f_{n-1}(\alpha_1)\\ \hdotsfor{6}\\ f_0(\alpha_m), & \cdots, & f_{m-1}(\alpha_m), & f_m(\alpha_m), & \cdots, & f_{n-1}(\alpha_m)\\ 0, & \cdots, & 0, & 1,\ 0, & \cdots, & 0\\ \hdotsfor{6}\\ 0, & \cdots, & 0, & 0, & \cdots, & 1 \end{vmatrix}=\begin{vmatrix} f_0(\alpha_1), & \cdots, & f_{m-1}(\alpha_1)\\ \hdotsfor{3}\\ f_0(\alpha_m), & \cdots, & f_{m-1}(\alpha_m) \end{vmatrix}.\]
But if on the right we substitute for the functions \(f_0\), \(f_1\), \(\cdots\), \(f_{m-1}\) their representations \Go{en-eq-475-4}{(4)}, \Go{en-f-FR1-166}{p. 166}, then by a few simple theorems on determinants the determinant on the right changes into
\[a_0^m\begin{vmatrix} 1, & \alpha_1, & \alpha_1^2, & \cdots, & \alpha_1^{m-1}\\ \hdotsfor{5}\\ 1, & \alpha_m, & \alpha_m^2, & \cdots, & \alpha_m^{m-1} \end{vmatrix}=a_0^m(\alpha_2-\alpha_1)(\alpha_3-\alpha_1)\cdots(\alpha_m-\alpha_{m-1})\]
Thus, since \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_m\) are distinct, it differs from \(0\). Hence the substitution inverse to \Go{en-eq-531-3}{(3)} is nonsingular too. But this substitution takes the quadratic form on the left of \Go{en-eq-530-1}{(1)} into the sum of \(m\) pure square terms
\[\EqKey{en-eq-531-4}\nu_1t_{n-1}'^2+\nu_2t_{n-2}'^2+\cdots+\nu_mt_{n-m}'^2.\tag{4}\]

For our real equation, \(B\) and \(\varphi\) too are real forms. Still, among the first \(m\) equations \Go{en-eq-531-3}{(3)} there may yet occur pairs of equations with complex conjugate coefficients. Indeed, if we have a pair of complex conjugate solutions \(\alpha_i=\alpha'+i\alpha''\) and \(\alpha_k=\alpha'-i\alpha''\), by \Go{en-f-FR1-186}{p. 186} we have \(\nu_i=\nu_k\). Writing for short
\[\alpha_i=\alpha'+i\alpha''=\alpha,\quad \alpha_k=\alpha'-i\alpha''=\overline{\alpha},\quad \nu_i=\nu_k=\nu\]
we have for the two terms in question of the sum \Go{en-eq-531-4}{(4)}
\[\nu_it_{n-i}'^2+\nu_kt_{n-k}'^2=2\nu t_{n-i}''^2-2\nu t_{n-k}''^2\tag{5}\]
where \(t_{n-i}''\) and \(t_{n-k}''\) are given by
\[\EqKey{en-eq-532-6}\left\{\begin{aligned} t_{n-i}''&=t_{n-1}\frac{f_0(\alpha)+f_0(\overline{\alpha})}{2}+t_{n-2}\frac{f_1(\alpha)+f_1(\overline{\alpha})}{2}+\\ &\quad\cdots+t_0\frac{f_{n-1}(\alpha)+f_{n-1}(\overline{\alpha})}{2},\\ t_{n-k}''&=t_{n-1}\frac{f_0(\alpha)-f_0(\overline{\alpha})}{2i}+t_{n-2}\frac{f_1(\alpha)-f_1(\overline{\alpha})}{2i}+\\ &\quad\cdots+t_0\frac{f_{n-1}(\alpha)-f_{n-1}(\overline{\alpha})}{2i}. \end{aligned}\right.\tag{6}\]
These two equations again have real coefficients throughout. If we replace the two rows of the substitution \Go{en-eq-531-3}{(3)} by equations \Go{en-eq-532-6}{(6)}, we get a substitution whose determinant differs from that of the \NFolio{FR1}{191}substitution \Go{en-eq-531-3}{(3)} only by the factor \(\frac{1}{2}i\). Thus the new substitution too is nonsingular.

We can proceed in just the same way with every other pair of complex roots. Suppose that among the \(m\) distinct roots of the given real equation there are \(\mu\) pairs of complex conjugate roots and \((m-2\mu)\) real roots. Then there is a real nonsingular substitution that transforms the quadratic form on the left of \Go{en-eq-530-1}{(1)} into a sum of \(m\) pure square terms of which \((m-\mu)\) are positive and \(\mu\) negative.

By the law of inertia of quadratic forms (\Go{en-f-FR1-157}{p. 157}), the integers \((m-\mu)\) and \(\mu\) that occur here are fixed characteristic numbers of the quadratic form on the left of \Go{en-eq-530-1}{(1)}. The Bézoutiant taken by itself is, to be sure, a quadratic form in only \((n-1)\) variables \(t\). But by adjoining an equation
\[\EqKey{en-eq-534-7}c_1t_{n-1}+c_2t_{n-2}+\cdots+c_nt_0=t_{n-1}'\tag{7}\]
with \(c_1\neq 0\) we can extend any real nonsingular substitution in these \((n-1)\) variables to a real nonsingular substitution in all \(n\) variables \(t\). If in particular, in view of \Go{en-eq-530-2}{(2)}, we write equation \Go{en-eq-534-7}{(7)} in the form
\[na_0t_{n-1}+(n-1)a_1t_{n-2}+\cdots+a_{n-1}t_0=t_{n-1}'\]
we already have in \(\frac{1}{n}t_{n-1}'^2\) one positive square term, leaving \((m-\mu-1)\) and \(\mu\) as the characteristic numbers of positive and negative square terms, respectively, for the Bézoutiant. By \Go{en-f-FR1-180}{pp. 180} ff. the \emph{rank \(r\)} of the Bézoutiant equals \((m-1)\). Following \Sp{Frobenius}\Fn{See his paper ``Über das Trägheitsgesetz der quadratischen Formen''\Qm{10}, Berliner Monatsberichte for 1894.}\Qt{10}{``On the law of inertia of quadratic forms''}, by the ``\emph{signature}'' \(s\) of a real quadratic form we mean the difference between the number of positive squares in the canonical form \Go{en-eq-453-9}{(9)}, \Go{en-f-FR1-157}{p. 157}, of the form and the number of negative squares. Our argument has thus led us to the result: \emph{If the given real equation of degree \(n\) has in all \(m\) distinct roots, of which \((m-2\mu)\) are real and \(2\mu\) occur in complex conjugate pairs, then the rank \(r\) of the Bézoutiant \(B(t_0,\penalty300 t_1,\penalty300 \cdots,\penalty300 t_{n-2})\) is equal to \((m-1)\) and its signature \(s\) equal to \((m-2\mu-1)\).} Since, as we easily see, the converse holds, we can determine the number \(m\) of distinct roots of our given real equation and the number \(\mu\) of pairs of complex conjugate roots among them from the rank \(r\) and signature \(s\) of the Bézoutiant by the rules
\[m=r+1,\quad \mu=\frac{1}{2}(r-s).\tag{8}\]
Incidentally, as our discussion has shown, for a Bézoutiant of rank \(r\) the number of negative squares in the canonical form can never exceed \(\frac{1}{2}(r+1)\).

\NFolio{FR1}{192}To find the numbers in question in practice it is enough, by the discussions on \Go{en-f-FR1-75}{pp. 75} ff. and \Go{en-f-FR1-159}{pp. 159} ff., to examine the principal minors of the symmetric determinant built up from the coefficients \(B_{ik}\) of the Bézoutiant,
\[\begin{vmatrix} B_{00}, & B_{01}, & \cdots, & B_{0,n-2}\\ B_{10}, & B_{11}, & \cdots, & B_{1,n-2}\\ \hdotsfor{4}\\ B_{n-2,0}, & B_{n-2,1}, & \cdots, & B_{n-2,n-2} \end{vmatrix}.\]

The test for rank \(r\) is that all principal minors of more than \(r\) rows vanish, while at least one principal minor of order \(r\) does not vanish. Following the directions on \Go{en-f-FR1-75}{p. 75}, construct a sequence of principal minors
\[\EqKey{en-eq-536-9}M^{(0)},\quad M^{(1)},\quad M^{(2)},\quad\cdots,\quad M^{(r)}\tag{9}\]
distinguished by the properties discussed there. Then by the last theorem of \Go{en-1.5-s9}{§ 9}, \Go{en-f-FR1-163}{p. 163}, and the argument we have just given, we have the theorem: \emph{The number \(m\) of distinct solutions of the given real equation equals \((r+1)\), that is, the number of terms in the sequence \Go{en-eq-536-9}{(9)}, and the number \(\mu\) of pairs of complex solutions among them equals the number of variations of sign in the sequence \Go{en-eq-536-9}{(9)}. Here we may count any vanishing terms of the sequence \Go{en-eq-536-9}{(9)} as positive or negative at will.}

For any one Bézoutiant we can generally choose sequences of principal minors \Go{en-eq-536-9}{(9)} in more than one way\Fn{If, for instance, the rank \(r=n-1\) and no principal minors at all vanish, we have \((n-1)!\) sequences, corresponding to the fact that we can arrange \((n-1)\) indices in \((n-1)!\) ways.}. It follows from our discussion so far \emph{that all these sequences must have the same number of variations of sign.} But only for cubic equations is this still easy to see by converting the sequences into one another by elementary calculation. If we take the cubic equation as given from the outset in the form \(x^3+px+q=0\), the Bézoutiant multiplied by \(3\) has the determinant
\[\begin{vmatrix} 2p^2, & -9q\\ -9q, & -6p \end{vmatrix}\]
so that we have the two sequences of principal minors
\[1,\quad 2p^2,\quad D=-12p^3-81q^2\]
and
\[1,\quad -6p,\quad D=-12p^3-81q^2\]
For \(D>0\) there are three real roots. Then we must have \(p<0\), so that even in the second sequence there is no variation of sign. In the case \(D<0\) we have one variation of sign in each sequence, whatever the particular value of \(p\).

\NFolio{FR1}{193}For the biquadratic equation \(x^4+px^2+qx+r=0\) the Bézoutiant multiplied by \(4\) has by \Go{en-eq-509-13}{(13)}, \Go{en-f-FR1-183}{p. 183}, the determinant
\[\begin{vmatrix} 3q^2-8pr, & 2pq, & -16r\\ 2pq, & 4p^2-16r, & -12q,\\ -16r, & -12q, & -8p \end{vmatrix}\tag{10}\]
for whose value \(D\) we have by earlier results the equation
\[27D=16\left(4(p^2+12r)^3-(2p^3-72pr+27q^2)^2\right)\]
Now there will be, for instance, four distinct \emph{real} roots if the conditions
\[B_{22}>0,\quad B_{11}B_{22}-B_{12}^2>0,\quad D>0\]
or, written out in full,
\[\EqKey{en-eq-538-11}\left\{\begin{gathered} p<0,\quad -2p^3+8pr-9q^2>0,\\ 4(p^2+12r)^3-(2p^3-72pr+27q^2)^2>0 \end{gathered}\right.\tag{11}\]
hold. Earlier (\Go{en-f-FR1-189}{p. 189}) we characterized this case by
\[\EqKey{en-eq-538-12}p<0,\quad p^2-4r>0,\quad 4(p^2+12r)^3-(2p^3-72pr+27q^2)^2>0\tag{12}\]
Since the second condition \Go{en-eq-538-11}{(11)} gives
\[-2p(p^2-4r)>9q^2\geqq 0\]
the second condition \Go{en-eq-538-12}{(12)} follows from the first two conditions \Go{en-eq-538-11}{(11)}. But conversely it must also be possible to infer from conditions \Go{en-eq-538-12}{(12)} that the second condition \Go{en-eq-538-11}{(11)} holds. This, however, calls for the following rather more involved argument. We put the third condition \Go{en-eq-538-12}{(12)} in the form
\[\EqKey{en-eq-538-13}\begin{aligned} 4\left(4p^2-3(p^2-4r)\right)^3&-\bigl[-4p\left(4p^2-3(p^2-4r)\right)\\ &-3(-2p^3+8pr-9q^2)\bigr]^2>0 \end{aligned}\tag{13}\]
and infer first of all
\[4p^2-3(p^2-4r)>0.\]
Accordingly we put
\[4p^2-3(p^2-4r)=s^2\]
and take \(s\) positive. We then have
\[\EqKey{en-eq-538-14}2|p|>s.\tag{14}\]
If we use the further abbreviation
\[-2p^3+8pr-9q^2=t\]
inequality \Go{en-eq-538-13}{(13)} reads
\[4s^6>(4|p|s^2-3t)^2.\]
Now if \(t<0\), this would give
\[2s^3>4|p|s^2-3t>4|p|s^2\]
and hence \(s>2|p|\) in contradiction to inequality \Go{en-eq-538-14}{(14)}. Thus \(t>0\), which gives us the second inequality \Go{en-eq-538-11}{(11)}.

\NFolio{FR1}{194}Taking up the terminology of \Go{en-f-FR1-158}{p. 158} (end of \Go{en-1.5-s8}{§ 8}), we may add: \emph{The given real equation of degree \(n\) has only real solutions if its Bézoutiant is a ``definite'' quadratic form.} That it can then only be a \emph{positive} form already follows from a statement on \Go{en-f-FR1-191}{p. 191} about the greatest possible number of negative squares in its canonical form.

\Head{\SecKey{2.1-s3}\HeadMark{2.1-h540}{§ 3. Bounds for the Roots of an Equation}§ 3. Bounds for the Roots of an Equation.}
We can put the function \(f(x)\) on the left of the equation of degree \(n\),
\[\EqKey{en-eq-541-1}x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n=0\tag{1}\]
whose coefficients may for the present be arbitrary complex numbers, in the following form:
\[\EqKey{en-eq-541-2}f(x)=x^{n-1}\left(x+a_1+\frac{a_2}{x}+\frac{a_3}{x^2}+\cdots+\frac{a_n}{x^{n-1}}\right).\tag{2}\]
If we write \(A\) for short for the sum of the absolute values of the coefficients \(a\), we have for \(|x|>1\)
\[\left|a_1+\frac{a_2}{x}+\frac{a_3}{x^2}+\cdots+\frac{a_n}{x^{n-1}}\right|<|a_1|+|a_2|+\cdots+|a_n|=A.\tag{3}\]
Thus as soon as we choose \(|x|>A\) the expression in parentheses on the right of \Go{en-eq-541-2}{(2)} cannot vanish. We therefore have the theorem: \emph{No root of equation \Go{en-eq-541-1}{(1)} lies outside the circle we draw in the plane of the complex variable \(x\) about the origin with radius \(A\) or, if \(A<1\), with radius \(1\).}

For a real equation we can give the theorem a slightly more far-reaching form: \emph{If the coefficients \(a\) are real, then for a real \(x\) that is \(>A\) and \(>1\) we have \(f(x)\neq 0\) and it is positive. But for a real \(x\) that is \(<-A\) and \(<-1\) we have \(f(x)\neq 0\) and \(f(x)\) has the sign \((-1)^n\).}

In the case of a \emph{real} equation we can follow \Sp{Newton} and give bounds for the real roots as follows. By Taylor's theorem (\Go{en-f-FR1-28}{p. 28}) we have for any real \(\alpha\)
\[\EqKey{en-eq-543-4}f(x)=f(\alpha)+f'(\alpha)(x-\alpha)+f''(\alpha)\frac{(x-\alpha)^2}{2!}+\cdots+f^{(n)}(\alpha)\frac{(x-\alpha)^n}{n!}.\tag{4}\]
If we have found a \emph{positive} \(\alpha\) for which the inequalities
\[\EqKey{en-eq-543-5}f(\alpha)>0,\quad f'(\alpha)>0,\quad\cdots,\quad f^{(n)}(\alpha)>0\tag{5}\]
hold, the last of which, incidentally, always holds\Fn{Since the derivatives \(f'(x)\), \(f''(x)\), \(\cdots\) too have positive leading coefficients, there are numbers \(\alpha\) of this kind.}, it follows from \Go{en-eq-543-4}{(4)} \emph{that for all real \(x\) that are \(>\alpha\) we have \(f(x)>0\).} But if we have found a \emph{negative} \(\alpha\) for which the conditions
\[\EqKey{en-eq-543-6}(-1)^nf(\alpha)>0,\quad(-1)^{n-1}f'(\alpha)>0,\quad\cdots,\quad f^{(n)}(\alpha)>0\tag{6}\]
\NFolio{FR1}{195}hold, \emph{then for all real \(x\) that are \(<\alpha\) we have \(f(x)\neq 0\) and the sign is \((-1)^n\).} In the two values \(\alpha\) we thus have a lower and an upper bound for the real roots of our equation \Go{en-eq-541-1}{(1)}.

Following \Sp{Laguerre}\Fn{Cf. his papers in the ``Nouvelles annales de math.'', series 2, vol. 19 (1880), or in the ``Journal de math.'', series 3, vol. 9 (1883). Cf. also the papers on the theory of numerical equations collected in vol. 1 of the ``Oeuvres de Laguerre'' (Paris 1898).}, we can also use the functions we have often used,
\[\begin{aligned} &f_0(x)=1,\quad f_1(x)=x+a_1,\quad f_2(x)=x^2+a_1x+a_2,\quad\cdots,\\ &f_{n-1}(x)=x^{n-1}+a_1x^{n-2}+a_2x^{n-3}+\cdots+a_{n-1} \end{aligned}\]
to find such bounds. For equation \Go{en-eq-36-5}{(5)}, \Go{en-f-FR1-8}{p. 8}, gives
\[\EqKey{en-eq-544-7}f(x)=(x-\alpha)\left(x^{n-1}f_0(\alpha)+x^{n-2}f_1(\alpha)+\cdots+f_{n-1}(\alpha)\right)+f(\alpha).\tag{7}\]
From \Go{en-eq-544-7}{(7)}, as from \Go{en-eq-543-4}{(4)}, we have the following theorem: \emph{An upper bound for the real roots of \Go{en-eq-541-1}{(1)} is any positive number \(\alpha\) for which}
\[\EqKey{en-eq-544-8}f_0(\alpha)>0,\quad f_1(\alpha)>0,\quad f_2(\alpha)>0,\quad\cdots,\quad f_{n-1}(\alpha)>0,\quad f(\alpha)>0\tag{8}\]
\emph{holds. A lower bound is any negative number \(\alpha\) for which the conditions}
\[\EqKey{en-eq-544-9}\left\{\begin{aligned} &f_0(\alpha)>0,\quad -f_1(\alpha)>0,\quad f_2(\alpha)>0,\quad\cdots,\\ &\quad(-1)^{n-1}f_{n-1}(\alpha)>0,\quad(-1)^nf(\alpha)>0 \end{aligned}\right.\tag{9}\]
\emph{hold.}

Laguerre's rule is easier to work with, since the functions \(f_{\nu}(x)\) have simpler coefficients than the derivatives \(f^{(\nu)}(x)\). Against this we ought to mention that Newton's rule can always give bounds at least as close as Laguerre's. For a short calculation shows that we have the equation
\[\frac{1}{\nu!}f^{(\nu)}(\alpha)=\binom{n-1}{\nu-1}\alpha^{n-\nu}f_0(\alpha)+\binom{n-2}{\nu-1}\alpha^{n-\nu-1}f_1(\alpha)+\cdots+f_{n-\nu}(\alpha).\]
Thus Newton's conditions \Go{en-eq-543-5}{(5)} and \Go{en-eq-543-6}{(6)} follow from Laguerre's conditions \Go{en-eq-544-8}{(8)} and \Go{en-eq-544-9}{(9)}, respectively. But we cannot assert the converse, since for \(f_{\nu}(\alpha)\) we get a sum of terms in the derivatives with alternating signs.

\Head{\SecKey{2.1-s4}\HeadMark{2.1-h546}{§ 4. Theorems of Budan and Descartes}§ 4. Theorems of Budan and Descartes.}
Several theorems have long been known on the number of roots of a real equation in a prescribed interval of the real \(x\)-axis. To state a first theorem we form for the left side
\[f(x)=a_0x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n\tag{1}\]
of our real equation of degree \(n\) the sequence of derivatives
\[\EqKey{en-eq-547-2}f(x)=f^{(0)}(x),\quad f'(x),\quad f''(x),\quad\cdots,\quad f^{(n)}(x)=n!a_0\tag{2}\]
\NFolio{FR1}{196}where we also assume \(a_0\) positive. Now let \(\alpha\) and \(\beta\) be two real values, \(\alpha\) the smaller. We denote the interval of the real \(x\)-axis bounded by the two values \(\alpha\) and \(\beta\) by the symbol \((\alpha,\beta)\). Let neither \(\alpha\) nor \(\beta\) itself be a root of the equation \(f(x)=0\). We assume further that none of the derivatives \Go{en-eq-547-2}{(2)} vanishes at \(\alpha\) or \(\beta\)\Fn{Should this requirement fail to hold at first, we can meet it by a slight change in \(\alpha\) or \(\beta\), as the case may be. We must, however, make the change so small that the altered interval neither gains nor loses a root of \(f(x)\) as compared with the original interval.}.

Now for any point \(\gamma\) of the interval we form the values
\[\EqKey{en-eq-548-3}f(\gamma),\ f'(\gamma),\ f''(\gamma),\ \cdots,\ f^{(n-1)}(\gamma),\ f^{(n)}(\gamma)=n!a_0\tag{3}\]
the last of which is positive. If the two terms \(f^{(k)}(\gamma)\) and \(f^{(k+1)}(\gamma)\) of this sequence differ from \(0\), we say there is a \emph{permanence of sign} or a \emph{variation of sign} between them according as the two values have the same or opposite signs. Let \(F(\gamma)\) denote the number of permanences of sign in the sequence \Go{en-eq-548-3}{(3)}, and \(W(\gamma)\) the number of variations of sign. If none of the numbers \Go{en-eq-548-3}{(3)} vanishes, then of course
\[F(\gamma)+W(\gamma)=n.\tag{4}\]

As \(x\) runs through the interval from \(\alpha\) to \(\beta\), the state of affairs we have just discussed can change only when one or more terms of the sequence \Go{en-eq-547-2}{(2)} pass through \(0\). This happens at only finitely many points of the interval. If \(\gamma\) is one of these points, we can choose a positive number \(\delta\) so small that the interval \((\gamma-\delta,\gamma+\delta)\), endpoints included, contains no second zero of any of the functions \Go{en-eq-547-2}{(2)}.

Suppose now in particular that \(f^{(k)}(\gamma)=0\), while for \(k>0\) we have in addition \(f^{(k-1)}(\gamma)\neq 0\). If \(f^{(k)}(x)\) has \(\gamma\) as a root of multiplicity \(\lambda\), we have the equations
\[\begin{gathered} f^{(k)}(x)=(x-\gamma)^{\lambda}g(x),\quad f^{(k+1)}(x)=(x-\gamma)^{\lambda-1}\left(\lambda g(x)+(x-\gamma)g'(x)\right),\cdots,\\ f^{(k+\nu)}(x)=(x-\gamma)^{\lambda-\nu}\left(\lambda(\lambda-1)\cdots(\lambda-\nu+1)g(x)+(x-\gamma)h_{\nu}(x)\right),\quad\cdots,\\ f^{(k+\lambda)}(x)=\lambda!g(x)+(x-\gamma)h_{\lambda}(x), \end{gathered}\]
where the value \(g(\gamma)\) differs from \(0\) and has, say, the sign \(\varepsilon\). For \(x=\gamma-\delta\) we then have for the sequence \Go{en-eq-547-2}{(2)} the following sequence of signs
\[\cdots,\ \operatorname{sgn}f^{(k-1)}(\gamma),\ (-1)^{\lambda}\varepsilon,\ -(-1)^{\lambda}\varepsilon,\ (-1)^{\lambda}\varepsilon,\ \cdots,\ -\varepsilon,\ \operatorname{sgn}f^{(k+\lambda)}(\gamma)=\varepsilon,\ \cdots\]
and for \(x=\gamma+\delta\)
\[\cdots,\ \operatorname{sgn}f^{(k-1)}(\gamma),\quad\varepsilon,\ \varepsilon,\ \varepsilon,\ \cdots,\ \varepsilon,\quad\operatorname{sgn}f^{(k+\lambda)}(\gamma)=\varepsilon,\ \cdots\]
with the proviso that for \(k=0\) the sequences begin only with the second terms actually shown. If for the present we leave out of account the first pair of terms in each of these two sequences, then as far as the sequences are written out in full, we have in the first sequence \(\lambda\) variations of sign \NFolio{FR1}{197}and in the second no variation of sign. As for the first pair of terms, in passing from the first sequence to the second we gain or lose a variation of sign only for odd \(\lambda\), while for even \(\lambda\) there is no change. If \(f(x)\) has the value \(\gamma\) in the interval as a root of multiplicity \(\lambda\), we lose on this account \(\lambda\) variations of sign as \(x\) increases through \(\gamma\). If \(f(\gamma)\neq 0\), but for \(x=\gamma\) at least one intermediate term of the sequence \Go{en-eq-547-2}{(2)} vanishes, we lose an even number of variations of sign, the number \(0\) included.

Now determine in particular the numbers \(W(\alpha)\) and \(W(\beta)\) of variations of sign in the sequence \Go{en-eq-547-2}{(2)} for \(x=\alpha\) and \(x=\beta\) and let \(x\) run through the whole interval from \(\alpha\) to \(\beta\). We then have the following theorem stated by \Sp{Budan} and extended by \Sp{Fourier}\Fn{\Sp{Budan}'s paper ``Nouvelle méthode pour la résolution des équations numériques''\Qm{11} was presented to the Paris Academy in 1803. \Sp{Fourier}'s book ``Analyse des équations déterminées''\Qm{12}, published in 1831, has appeared in German translation by \Sp{Loewy} in Ostwald's ``Klassiker der exakten Wissenschaften''.}\Qt{11}{``New Method for the Solution of Numerical Equations''}\Qt{12}{``Analysis of Determinate Equations''}: \emph{The number of roots of the real equation \(f(x)=0\) lying in the interval \((\alpha,\beta)\), each root counted with its proper multiplicity, is at most equal to the difference \([W(\alpha)-W(\beta)]\) of the numbers \(W(\alpha)\) and \(W(\beta)\) or falls short of it by an ``even'' number.}

If in particular we put \(\alpha=0\) and choose \(\beta\) a positive number so large that \(W(\beta)=0\), then by \Go{en-f-FR1-194}{p. 194} for all \(x\) that are \(\geqq\beta\) we have \(f(x)\neq 0\). But apart from positive numerical factors, which do not affect the signs, for \(x=0\) the functions \Go{en-eq-547-2}{(2)} take the values \(a_n\), \(a_{n-1}\), \(\cdots\), \(a_1\), \(a_0\). Thus as a special case of the preceding theorem we get the theorem named after \Sp{Descartes} or also after \Sp{Harriot}\Fn{In 1631 he published a work ``Artis analyticae praxis ad aequationes algebraicas resolvendas''.}: \emph{The number of positive roots of a real equation of degree \(n\) with \(a_n\neq 0\) is at most equal to the number of variations of sign in the sequence of coefficients}
\[\EqKey{en-eq-552-5}a_0,\ a_1,\ a_2,\ \cdots,\ a_n\tag{5}\]
\emph{or falls short of it by an even number.} We have only to add here \emph{that in counting the variations of sign we are simply to pass over any of the coefficients \(a_1\), \(a_2\), \(\cdots\), \(a_{n-1}\) that happen to vanish.} For we can always choose a positive number \(\delta\) so small that all \((n+1)\) functions \Go{en-eq-547-2}{(2)} differ from \(0\) for every \(x\) in the interval \(0<x\leqq\delta\) and have the sign of their respective lowest terms. Then at any rate all positive roots of our equation lie above \(\delta\), so that we may also replace sequence \Go{en-eq-552-5}{(5)} by the following one:
\[\EqKey{en-eq-552-6}f^{(n)}(\delta),\ f^{(n-1)}(\delta),\ \cdots,\ f'(\delta),\ f(\delta).\tag{6}\]
But suppose the numbers \(a_i\), \(a_{i+1}\), \(\cdots\), \(a_{i+\nu-1}\) in sequence \Go{en-eq-552-5}{(5)} equal \(0\), while \(a_{i-1}\neq 0\), \(a_{i+\nu}\neq 0\). Repeating the argument we used to prove Budan's theorem shows that in sequence \Go{en-eq-552-6}{(6)} \NFolio{FR1}{198}the terms corresponding to \(a_{i-1}\), \(a_i\), \(a_{i+1}\), \(\cdots\), \(a_{i+\nu-1}\) all have the same sign, namely that of \(a_{i-1}\). Since the signs of the remaining corresponding terms in sequences \Go{en-eq-552-5}{(5)} and \Go{en-eq-552-6}{(6)} agree as well, the assertion is correct.

Since the roots of the equation
\[a_0x^{n}-a_1x^{n-1}+a_2x^{n-2}-a_3x^{n-3}+\cdots+(-1)^{n}a_n=0\]
come from those of the equation \(f(x)=0\) by a change of sign, we have as a simple consequence of the last theorem the following further theorem: \emph{The number of negative roots of a real equation \(f(x)=0\) of degree \(n\) with coefficients \(a_0\), \(a_1\), \(a_2\), \(\cdots\), \(a_n\), the last of which satisfies \(a_n\neq 0\), is at most equal to the number of variations of sign in the sequence}
\[\EqKey{en-eq-553-7}a_0,\ -a_1,\ a_2,\ -a_3,\ \cdots,\ (-1)^{n}a_n\tag{7}\]
\emph{or falls short of it by an even number. Here we are to pass over any vanishing terms of sequence \Go{en-eq-553-7}{(7)}.}

\Head{\SecKey{2.1-s5}\HeadMark{2.1-h554}{§ 5. The Theorem of Newton and Sylvester}§ 5. The Theorem of Newton and Sylvester.}
To the last results we may attach a theorem stated by \Sp{Newton} in the ``Arithmetica universalis'' but first proved and generalized by \Sp{Sylvester}\Fn{Cf. his communication in vol. 31 of series IV of the ``Philosophical magazine'', p. 214 (1866).}. Here we have to work with two sequences of functions, the first essentially the sequence in Budan's theorem. We make just a slight change in notation in that for the derivatives \(f^{(k)}(x)\) of the function \(f(x)\) we substitute the functions
\[\EqKey{en-eq-555-1}\varphi_k(x)=\frac{(n-k)!}{n!}f^{(k)}(x),\quad k=0,\ 1,\ 2,\ \cdots,\ n\FnM{en6}\tag{1}\]\FnT{en6}{The symbol \(0!\) means the unit \(1\).}which differ from them by positive factors and so always agree with them in sign. From \Go{en-eq-555-1}{(1)} we have
\[\EqKey{en-eq-555-2}\varphi_k'(x)=(n-k)\varphi_{k+1}(x)\tag{2}\]
a rule that holds, incidentally, in the case \(k=n\) as well. We define the second sequence of polynomials by
\[\EqKey{en-eq-555-3}\begin{gathered}\psi_0(x)=1,\ \psi_k(x)=\left(\varphi_k(x)\right)^{2}-\varphi_{k+1}(x)\varphi_{k-1}(x),\ \psi_n(x)=\left(\varphi_n(x)\right)^{2},\\ k=1,\ 2,\ \cdots,\ n-1,\end{gathered}\tag{3}\]
so that in particular \(\psi_0(x)\) and \(\psi_n(x)\) are constant and positive. By differentiation and the use of equation \Go{en-eq-555-2}{(2)} and the second equation \Go{en-eq-555-3}{(3)} we readily prove
\[\EqKey{en-eq-555-4}\begin{gathered}\varphi_k(x)\psi_k'(x)=(n-k-1)\left(\varphi_{k+1}(x)\psi_k(x)+\varphi_{k-1}(x)\psi_{k+1}(x)\right),\\ k=1,\ 2,\ \cdots,\ n-1.\end{gathered}\tag{4}\]

\NFolio{FR1}{199}We suppose the interval \((\alpha,\beta)\) chosen so that none of the functions \(\varphi_k(x)\), \(\psi_k(x)\) vanishes either for \(x=\alpha\) or for \(x=\beta\). Further, let the real function \(f(x)\) be so prepared, if necessary by removing a factor it has in common with \(f'(x)\), that it has no multiple roots. To simplify the discussion we assume in addition that none of the equations \(\varphi_k(x)=0\) has a multiple root in the interval \((\alpha,\beta)\). Since the discriminants of these equations do not vanish identically, by a theorem on \Go{en-f-FR1-96}{p. 96} we can meet this condition if necessary by changing the coefficients \(a_0\), \(a_1\), \(\cdots\), \(a_n\). Thanks to the continuity of the roots (\Go{en-f-FR1-93}{p. 93}), we can make these changes in the coefficients so small that the real roots of \(f(x)=0\) lying in the interval \((\alpha,\beta)\), all of them simple as we recall\Fn{Only if \(f(x)=0\) had a real double root in the interval could we conceive of such a real double root splitting into two complex conjugate roots under arbitrarily small changes of the coefficients.}, stay in that interval and no further roots enter it. In this way we have gained the advantage that at no point \(\gamma\) of the interval can two successive functions \(\varphi_k(x)\) and \(\varphi_{k+1}(x)\) vanish together. For otherwise by \Go{en-eq-555-2}{(2)} the value \(\gamma\) would be a root of multiplicity at least two of \(\varphi_k(x)=0\).

We base the theorem we are to state on the double sequence
\[\EqKey{en-eq-557-5}\left\{\begin{array}{lllll}\varphi_0(x), & \varphi_1(x), & \varphi_2(x), & \cdots, & \varphi_n(x)\\ \psi_0(x), & \psi_1(x), & \psi_2(x), & \cdots, & \psi_n(x)\end{array}\right.\tag{5}\]
If at a point \(x\) of the interval none of the functions in the two pairs placed one above the other in \Go{en-eq-557-5}{(5)},
\[\EqKey{en-eq-557-6}\left\{\begin{array}{ll}\varphi_k(x), & \varphi_{k+1}(x)\\ \psi_k(x), & \psi_{k+1}(x),\end{array}\right.\tag{6}\]
vanishes, we distinguish four cases as to the signs of these function values. If in the first place
\[\operatorname{sgn}\left(\varphi_k(x)\right)=\operatorname{sgn}\left(\varphi_{k+1}(x)\right),\quad \operatorname{sgn}\left(\psi_k(x)\right)=\operatorname{sgn}\left(\psi_{k+1}(x)\right)\]
we say the two pairs of terms \Go{en-eq-557-6}{(6)} of the double sequence \Go{en-eq-557-5}{(5)} show a \emph{``permanence-permanence''}, since in both rows of \Go{en-eq-557-6}{(6)} we have a permanence of sign. The other three cases are \emph{``permanence-variation''}, \emph{``variation-permanence''} and \emph{``variation-variation''}. We will denote these four cases for short by the symbols \emph{F-F}, \emph{F-W}, \emph{W-F} and \emph{W-W}.

As \(x\) increases through the interval \((\alpha,\beta)\), the signs of the functions \Go{en-eq-557-5}{(5)} can change only at points \(\gamma\) where one or more functions \Go{en-eq-557-5}{(5)} pass through \(0\). We will turn our attention here to the \emph{W-F} and \emph{F-F} and find how the numbers of \emph{W-F} and \emph{F-F} in the sequence \Go{en-eq-557-5}{(5)} change by examining the signs of the functions for \(\gamma-\delta\) and \(\gamma+\delta\), choosing \(\delta\) positive and sufficiently small.

\NFolio{FR1}{200}Suppose now first that \(\varphi_k(\gamma)=0\) with \(n>k>0\). We have \(\varphi_{k\pm 1}(\gamma)\neq 0\) and put
\[\operatorname{sgn}\varphi_{k+1}(\gamma)=\varepsilon,\quad \operatorname{sgn}\varphi_{k-1}(\gamma)=\varepsilon'.\]
From \Go{en-eq-555-3}{(3)} it follows that
\[\operatorname{sgn}\psi_{k-1}(\gamma)=+,\quad \operatorname{sgn}\psi_k(\gamma)=-\varepsilon\varepsilon',\quad \operatorname{sgn}\psi_{k+1}(\gamma)=+.\]
From \Go{en-eq-555-2}{(2)} we have \(\operatorname{sgn}\varphi_k'(\gamma)=\varepsilon\), so that \(\varphi_k(x)\) passes through \(0\) as an increasing or a decreasing function according as \(\varepsilon=+\) or \(=-\). We collect these data in a table:
\[\begin{array}{r|ccc} & k-1, & k, & k+1\\ \hline \varphi(\gamma-\delta) & \varepsilon', & -\varepsilon, & \varepsilon\\ \varphi(\gamma+\delta) & \varepsilon', & +\varepsilon, & \varepsilon\\ \hline \psi(\gamma) & +, & -\varepsilon\varepsilon', & +\end{array}\]
We must distinguish according as \(\varepsilon'=\varepsilon\) or \(=-\varepsilon\). In both cases we find \emph{that in passing through \(\gamma\) we neither gain nor lose a W-F or an F-F.} But for \(k=0\) we have the following signs:
\[\begin{array}{r|cc} & 0, & 1\\ \hline \varphi(\gamma-\delta) & -\varepsilon, & \varepsilon\\ \varphi(\gamma+\delta) & +\varepsilon, & \varepsilon\\ \hline \psi(\gamma) & +, & +\end{array}\]
Thus here a \emph{W-F} changes into an \emph{F-F}: \emph{As \(x\) passes through a root \(\gamma\) of the equation \(f(x)=0\), the double sequence \Go{en-eq-557-5}{(5)} loses a W-F and gains an F-F.}

Suppose secondly that for \(x=\gamma\) some \(\lambda\) successive functions \(\psi(x)\) in the second sequence \Go{en-eq-557-5}{(5)} vanish,
\[\EqKey{en-eq-560-7}\begin{gathered}\psi_{k-1}(\gamma)\neq 0,\quad \psi_k(\gamma)=0,\quad \psi_{k+1}(\gamma)=0,\quad \cdots,\\ \psi_{k+\lambda-1}(\gamma)=0,\quad \psi_{k+\lambda}(\gamma)\neq 0,\end{gathered}\tag{7}\]
where we must have \(k\geqq 1\) and \(k+\lambda\leqq n-1\) [cf. \Go{en-eq-555-3}{(3)}\Fn{The function \(\psi_{n-1}(x)\) is constant and equal to \(\frac{1}{n^{2}(n-1)}((n-1)a_1^{2}-2na_0a_2)\) and we suppose it different from \(0\).}]. For \(x=\gamma\) none of the functions \(\varphi_{k-1}\), \(\varphi_k\), \(\cdots\), \(\varphi_{k+\lambda}\) can vanish. For by \Go{en-eq-560-7}{(7)} we have, for example, \(\left(\varphi_k(\gamma)\right)^{2}=\varphi_{k-1}(\gamma)\varphi_{k+1}(\gamma)\). Thus if, say, \(\varphi_k(\gamma)=0\), one of the quantities \(\varphi_{k-1}(\gamma)\), \(\varphi_{k+1}(\gamma)\) would also have to vanish. But at no point of the interval do two successive functions \(\varphi\) vanish. From equations \Go{en-eq-560-7}{(7)} we infer further that up to the index \(k+\lambda\) all the values \(\varphi_{k-1}(\gamma)\), \(\varphi_{k+1}(\gamma)\), \(\varphi_{k+3}(\gamma)\), \(\cdots\) have the same sign, and likewise all the values \(\varphi_k(\gamma)\), \(\varphi_{k+2}(\gamma)\), \(\varphi_{k+4}(\gamma)\), \(\cdots\). But from \Go{en-eq-555-4}{(4)} it follows that
\[\EqKey{en-eq-560-8}\begin{aligned}\varphi_{k+\nu}(x)\psi_{k+\nu}'(x)=(n-k-\nu-1)&\left(\varphi_{k+\nu+1}(x)\psi_{k+\nu}(x)\right.\\ &\left.+\varphi_{k+\nu-1}(x)\psi_{k+\nu+1}(x)\right).\end{aligned}\tag{8}\]
\NFolio{FR1}{201}If \(\psi_{k+\nu}(x)\) contains the factor \((x-\gamma)\) with multiplicity exactly \(\mu\), then \(\psi_{k+\nu}'(x)\) still contains it with multiplicity \((\mu-1)\), and thus, since \(\varphi_{k+\nu}(\gamma)\neq 0\), \(\varphi_{k+\nu-1}(\gamma)\neq 0\), \(\psi_{k+\nu+1}(x)\) likewise contains the factor \((x-\gamma)\) with multiplicity \((\mu-1)\). At the same time if we put
\[\operatorname{sgn}\varphi_k(\gamma)=\varepsilon,\quad \operatorname{sgn}\varphi_{k-1}(\gamma)=\varepsilon'\tag{9}\]
we see from \Go{en-eq-560-8}{(8)} that in the immediate neighborhood of \(\gamma\)
\[\EqKey{en-eq-560-10}\operatorname{sgn}\psi_{k+\nu+1}(x)=\varepsilon\varepsilon'\cdot\operatorname{sgn}\psi_{k+\nu}'(x)\tag{10}\]
Since moreover \(\psi_{k+\lambda}(x)\) no longer contains the factor \((x-\gamma)\), we have this divisor once in \(\psi_{k+\lambda-1}(x)\), twice in \(\psi_{k+\lambda-2}(x)\), etc., and finally, in \(\psi_k(x)\), necessarily with multiplicity \(\lambda\). For short we now put
\[\operatorname{sgn}\psi_{k+\lambda}(\gamma)=\eta,\quad \operatorname{sgn}\psi_{k-1}(\gamma)=\eta'\tag{11}\]
and can then determine first of all \(\operatorname{sgn}\psi(\gamma+\delta)\) quite easily for the \(\psi\) that vanish at \(x=\gamma\). For by \Go{en-eq-560-10}{(10)} the sign of the derivative \(\psi_{k+\nu}'(\gamma+\delta)\) is
\[\varepsilon\varepsilon'\cdot\operatorname{sgn}\psi_{k+\nu+1}(\gamma+\delta).\]
But since \(\psi_{k+\nu}(\gamma)=0\), the sign of \(\psi_{k+\nu}(\gamma+\delta)\) is the same as that of the derivative \(\psi_{k+\nu}'(\gamma+\delta)\). Accordingly
\[\operatorname{sgn}\psi_{k+\nu}(\gamma+\delta)=\varepsilon\varepsilon'\operatorname{sgn}\psi_{k+\nu+1}(\gamma+\delta).\]
Finally, the signs of \(\psi(\gamma-\delta)\) and \(\psi(\gamma+\delta)\) agree or are opposite according as \(\psi(x)\) contains the divisor \((x-\gamma)\) to an even or an odd power.

To collect all these data once more in a table, it is convenient to distinguish according as \(\lambda\) is even or odd. For \emph{even \(\lambda\)} we have the table of signs
\[\begin{array}{r|ccccccc} & k-1, & k, & k+1, & \cdots, & k+\lambda-2, & k+\lambda-1, & k+\lambda\\ \hline \varphi(\gamma) & \varepsilon', & \varepsilon, & \varepsilon', & \cdots, & \varepsilon, & \varepsilon', & \varepsilon\\ \hline \psi(\gamma-\delta) & \eta', & \eta, & -\varepsilon\varepsilon'\eta, & \cdots, & \eta, & -\varepsilon\varepsilon'\eta, & \eta\\ \psi(\gamma+\delta) & \eta', & \eta, & \varepsilon\varepsilon'\eta, & \cdots, & \eta, & \varepsilon\varepsilon'\eta, & \eta\end{array}\]
and for \emph{odd \(\lambda\)} the following table:
\[\begin{array}{r|ccccccc} & k-1, & k, & k+1, & \cdots, & k+\lambda-2, & k+\lambda-1, & k+\lambda\\ \hline \varphi(\gamma) & \varepsilon', & \varepsilon, & \varepsilon', & \cdots, & \varepsilon', & \varepsilon, & \varepsilon'\\ \hline \psi(\gamma-\delta) & \eta', & -\varepsilon\varepsilon'\eta, & \eta, & \cdots, & \eta, & -\varepsilon\varepsilon'\eta, & \eta\\ \psi(\gamma+\delta) & \eta', & \varepsilon\varepsilon'\eta, & \eta, & \cdots, & \eta, & \varepsilon\varepsilon'\eta, & \eta\end{array}\]
Now if in the first place \(\varepsilon'=\varepsilon\), there are no \emph{W-F} here at all. But as \(x\) increases through \(\gamma\) we gain, for even \(\lambda\), a total of \(\lambda\) \emph{F-F} and for odd \(\lambda\) either \((\lambda+1)\) or \((\lambda-1)\) \emph{F-F} according as \(\eta'=\eta\) or \(\eta'=-\eta\). If on the other hand \(\varepsilon'=-\varepsilon\), there are no \NFolio{FR1}{202}\emph{F-F}. But as \(x\) increases through \(\gamma\) we lose, for even \(\lambda\), a total of \(\lambda\) \emph{W-F} and for odd \(\lambda\) either \((\lambda+1)\) or \((\lambda-1)\) \emph{W-F} according as \(\eta'=\eta\) or \(\eta'=-\eta\). The first and last terms of the second row of \Go{en-eq-557-5}{(5)} always differ from \(0\). Thus we find the result: \emph{As \(x\) increases through a point of the interval at which one or more functions \(\psi(x)\) vanish, the number of F-F in the sequence \Go{en-eq-557-5}{(5)} increases by an even number and the number of W-F decreases by an even number, where we must allow the number \(0\) in both cases.}

Combining our three separate results, we arrive at the theorem we set out to state. At a point \(x\) where none of the functions \Go{en-eq-557-5}{(5)} vanishes let us denote the number of variation-permanences in the sequence \Go{en-eq-557-5}{(5)} by \(W\text{-}F(x)\) and the number of permanence-permanences by \(F\text{-}F(x)\). The result then takes the form of the following twofold theorem: \emph{The number of roots of the equation \(f(x)=0\) in the interval \((\alpha,\beta)\) is at most equal to the number \(\left(W\text{-}F(\alpha)-W\text{-}F(\beta)\right)\) of variation-permanences lost in passing through the interval, or falls short of it by an even number. The number of roots of \(f(x)=0\) in the interval \((\alpha,\beta)\) is at most equal to the number \(\left(F\text{-}F(\beta)-F\text{-}F(\alpha)\right)\) of permanence-permanences gained in passing through the interval, or falls short of it by an even number.}

Let us draw a few further conclusions for the case where one endpoint of the interval \((\alpha,\beta)\) is the origin \(x=0\). Then
\[\begin{aligned}&\varphi_k(0)=\frac{(n-k)!}{n!}f^{(k)}(0)=\frac{k!\,(n-k)!}{n!}a_{n-k},\quad \psi_0(0)=1,\quad \psi_n(0)=a_0^{2},\\ &\psi_k(0)=\frac{(k-1)!\,k!\,(n-k-1)!\,(n-k)!}{n!\,n!}\left(k(n-k)a_{n-k}^{2}\right.\\ &\qquad\left.-(k+1)(n-k+1)a_{n-k-1}a_{n-k+1}\right),\end{aligned}\]
where in the last equation we are to take \(k=1,\penalty300 2,\penalty300 \cdots,\penalty300 n-1\). In discussing signs we can disregard positive factors. Accordingly, for \(x=0\) we replace the first row of \Go{en-eq-557-5}{(5)} by \(a_n\), \(a_{n-1}\), \(\cdots\), \(a_0\)\Fn{In keeping with our hypothesis we take all the \(a\) to differ from \(0\).} and the second row by \(A_n\), \(A_{n-1}\), \(\cdots\), \(A_0\), where these numbers have the following meaning:
\[\begin{gathered}A_n=1,\quad A_0=1,\\ A_{n-k}=k(n-k)a_{n-k}^{2}-(k+1)(n-k+1)a_{n-k-1}a_{n-k+1}\end{gathered}\]
and we reverse both rows as well:
\[\EqKey{en-eq-563-12}\left\{\begin{array}{lllll}a_0, & a_1, & a_2, & \cdots, & a_n,\\ A_0, & A_1, & A_2, & \cdots, & A_n\FnM{en7}.\end{array}\right.\tag{12}\]\par\nobreak \FnT{en7}{Since none of the expressions \(A\) in the \(a\) vanishes identically, if necessary we can meet the assumption that all the \(A\) differ from \(0\) by small changes in the \(a\).}

First take \(\alpha=0\) and choose \(\beta\) so large that in the first row of \Go{en-eq-557-5}{(5)} for \(x=\beta\) we have only permanences of sign left. Then all positive roots of \(f(x)\), if any, lie in the interval \((\alpha,\beta)\). But the first \NFolio{FR1}{203}part of the twofold theorem gives us the corollary: \emph{The number of positive roots of \(f(x)\) is at most equal to the number of variation-permanences in the double sequence \Go{en-eq-563-12}{(12)}, or falls short of it by an even number.} Indeed, at the upper limit \(\beta\) of the interval all these variation-permanences have been lost.

If on the other hand we choose \(\beta=0\) and take for \(\alpha\) a negative number so large in absolute value that in the first sequence \Go{en-eq-557-5}{(5)} for \(x=\alpha\) we have only variations of sign, then all negative roots of \(f(x)\), if any, lie in the interval \((\alpha,\beta)\). The second part of the twofold theorem now allows us to infer: \emph{The number of negative roots of \(f(x)\) is at most equal to the number of permanence-permanences in the double sequence \Go{en-eq-563-12}{(12)}, or falls short of it by an even number.} For now we gain all the \emph{F-F} in passing through the interval.

For the double sequence \Go{en-eq-563-12}{(12)} the sum of the two counts \emph{W-F} and \emph{F-F} is equal to the number of permanences of sign in the second row of \Go{en-eq-563-12}{(12)}. We thus have the further theorem: \emph{The total number of real roots of \(f(x)\) is at most equal to the number of permanences of sign in the second row of \Go{en-eq-563-12}{(12)}, or falls short of it by an even number.}

Since none of the numbers \(A\) vanishes, the sum of the numbers of variations and permanences of sign in the second row of \Go{en-eq-563-12}{(12)} is equal to \(n\). And since \(A_0>0\) and \(A_n>0\), the number of variations of sign is always even. Accordingly, we can also put the last theorem in the form: \emph{The number of complex roots of the equation \(f(x)=0\) is at least equal to the number of variations of sign in the second row of \Go{en-eq-563-12}{(12)}.} For the biquadratic equation, for instance, we have
\[A_1=3a_1^{2}-8a_0a_2,\quad A_2=4a_2^{2}-9a_1a_3,\quad A_3=3a_3^{2}-8a_2a_4.\]
Here all we can say definitely is that all four roots are complex if \(A_1<0\), \(A_2>0\), \(A_3<0\).

\Head{\SecKey{2.1-s6}\HeadMark{2.1-h568}{§ 6. Rolle’s Theorem}§ 6. Rolle's Theorem.}
The French mathematician \Sp{Rolle}\Fn{In his ``Traité d'algèbre''\Qm{13} (Paris 1690).}\Qt{13}{``Treatise on Algebra''} stated a theorem on the vanishing of the derivative \(f'(x)\) of a real function \(f(x)\). Let the function \(f(x)\) have a real root \(\alpha\) of multiplicity \(\lambda\) and a real root \(\beta\) of multiplicity \(\mu\). Let \(\alpha<\beta\), and suppose that no further roots of the function lie between \(\alpha\) and \(\beta\). If we put
\[\EqKey{en-eq-569-1}f(x)=(x-\alpha)^{\lambda}(x-\beta)^{\mu}\cdot f_1(x)\tag{1}\]
then \(f_1(x)\) differs from \(0\) everywhere in the interval \((\alpha,\beta)\), endpoints included, and so has the same sign throughout. From \Go{en-eq-569-1}{(1)} we readily find
\[\frac{(x-\alpha)(x-\beta)f'(x)}{f(x)}=\lambda(x-\beta)+\mu(x-\alpha)+(x-\alpha)(x-\beta)\frac{f_1'(x)}{f_1(x)}.\tag{2}\]
\NFolio{FR1}{204}The rational function on the right, and hence the one on the left as well, has for \(x=\alpha\) a negative value \(\lambda(\alpha-\beta)\) and for \(x=\beta\) a positive one \(\mu(\beta-\alpha)\). In the interior of the interval it never becomes \(\infty\) and must therefore have an odd number of zeros there. Since \((x-\alpha)\), \((x-\beta)\) and \(f(x)\) vanish nowhere in the interior of the interval and each keeps the same sign throughout, we have the theorem named after \Sp{Rolle}: \emph{In the interior of the interval \((\alpha,\beta)\) bounded by two successive roots \(\alpha\) and \(\beta\) of the equation \(f(x)=0\) there is an odd number of roots of the equation \(f'(x)=0\), where \(f'(x)\) is the derivative of \(f(x)\). Thus there is always at least one root of \(f'(x)\) there.}

Conversely, it follows \emph{that between two successive roots \(\alpha'\), \(\beta'\) of \(f'(x)\) there can be at most one simple root of \(f(x)\).} For if there were two roots of \(f(x)\) in the interval \((\alpha',\beta')\), there would be at least one more root of \(f'(x)\) between them and hence in the interval \((\alpha',\beta')\), so that \(\alpha'\) and \(\beta'\) would not be successive roots of \(f'(x)\). But if there were a root of \(f(x)\) of multiplicity at least two in \((\alpha',\beta')\), by \Go{en-f-FR1-85}{pp. 85} ff. it would itself also be a root of \(f'(x)\).

Now let the equation \(f(x)=0\) have in all \(m\) distinct real roots \(\alpha\), \(\beta\), \(\cdots\), and let \(\alpha\) be a root of multiplicity \(\lambda\), \(\beta\) one of multiplicity \(\mu\), etc. By \Go{en-f-FR1-85}{pp. 85} ff., \(\alpha\) is then a root of multiplicity \((\lambda-1)\) of \(f'(x)=0\), \(\beta\) one of multiplicity \((\mu-1)\), etc. Thus we have at the points \(\alpha\), \(\beta\), \(\cdots\) a total of \((\lambda+\mu+\cdots-m)\) roots of \(f'(x)\). In each of the \((m-1)\) intervals bounded by two successive roots \(\alpha\), \(\beta\), \(\cdots\) there is an odd number of roots of the equation \(f'(x)=0\), hence in all \((m-1+2l)\) roots, where \(l\) is a nonnegative integer. Above the greatest root of \(f(x)\) there are no roots or an even number of roots of the derivative \(f'(x)\). For if \(a_0>0\), \(f(x)\) is positive for all \(x\) greater than the greatest root of \(f(x)\), so that immediately to the right of the greatest root \(f(x)\) increases with \(x\) and thus \(f'(x)>0\). On the other hand, \(f'(x)\) is always positive for sufficiently large \(x\), and the assertion follows. Since a corresponding argument holds for the parts of the \(x\)-axis to the left of the least root of \(f(x)\), outside the interval bounded by the least and greatest roots of \(f(x)\) there are \(2l'\) roots of \(f'(x)\), where \(l'\) too is a nonnegative integer. Thus \(f'(x)\) has in all
\[\begin{aligned}(\lambda+\mu+\cdots-m)&+(m-1+2l)+2l'\\ &=(\lambda+\mu+\cdots)-1+2(l+l')\end{aligned}\]
real roots. Since the first parenthesis on the right gives the total number of real roots of \(f(x)\), we have the theorem: \emph{The number of real roots of \(f'(x)\) is one less than the number of real roots of \(f(x)\) or exceeds it by an odd number.}

Of these two possibilities the first holds if all \(n\) roots of \(f(x)\) are real, since \(f'(x)\) has only \((n-1)\) roots in all: \emph{If \(f(x)\) has} \NFolio{FR1}{205}\emph{only real roots, so does \(f'(x)\), and the same holds for \(f''(x)\), \(f'''(x)\), \(\cdots\).} Since in this case the two numbers we just denoted by \(l\) and \(l'\) equal \(0\), we have, keeping the notation used above, the theorem: \emph{Besides the roots \(\alpha\), \(\beta\), \(\cdots\) it may have in common with \(f(x)\), which for \(f'(x)\) have multiplicities \((\lambda-1)\), \((\mu-1)\), etc., the derivative \(f'(x)\) has \((m-1)\) further simple roots distributed over the \((m-1)\) intervals marked off by \(\alpha\), \(\beta\), \(\cdots\).} Repeated application of this theorem gives us the further theorem: \emph{Still in the case where the equation \(f(x)=0\) has only real roots, if the function \(f^{(k)}(x)\) has the value \(\gamma\) as a root of multiplicity \(\nu\), then, provided \(\nu>1\), \(\gamma\) is a root of multiplicity \((\nu+k)\) of \(f(x)\).}

\Head{\SecKey{2.1-s7}\HeadMark{2.1-h573}{§ 7. Invariant Form of Rolle’s Theorem}§ 7. Invariant Form of Rolle's Theorem.}
We can put the theorems just developed into an invariant and thus more general form that will become important later\Fn{Cf. on this point \Sp{Laguerre}, ``Théorèmes généraux sur les équations algébriques''\Qm{14}. Nouvelles annales de mathématiques, series II, vol. 19 (1880).}\Qt{14}{``General theorems on algebraic equations''}. To introduce homogeneous notation we replace the argument \(x\) of our function \(f(x)\) by the quotient \(x:y\) of two ``homogeneous variables'' \(x\), \(y\) which are to remain finite and must not vanish together. We denote the function \(f(x)\) multiplied by \(y^{n}\), as a form of degree \(n\), by \(f(x,y)\).

In \Go{en-eq-381-6}{(6)}, \Go{en-f-FR1-130}{p. 130}, we set up a covariant \(K(x,\penalty300 y\,|\,\xi,\penalty300 \eta)\) of the form \(f(x,y)\) in two cogredient pairs of variables \(x\), \(y\) and \(\xi\), \(\eta\), which, apart from a constant factor still to be supplied, we called \emph{the \(k\)th polar of the form \(f(x,y)\)}. More precisely, we now put
\[K(x,y\,|\,\xi,\eta)=\binom{n}{k}P_k(x,y\,|\,\xi,\eta)\tag{1}\]
and settle on \(P_k\) as the \(k\)th polar of \(f(x,y)\), which accordingly has the form
\[P_k(x,y\,|\,\xi,\eta)=\frac{(n-k)!}{n!}\sum_{\nu=0}^{k}\binom{k}{\nu}\xi^{k-\nu}\eta^{\nu}\frac{\partial^{k}f(x,y)}{\partial x^{k-\nu}\partial y^{\nu}}.\tag{2}\]
Euler's theorem \Go{en-eq-135-3}{(3)}, \Go{en-f-FR1-41}{p. 41}, on homogeneous functions then gives
\[P_k(x,y\,|\,x,y)=f(x,y).\tag{3}\]
We also note the relation that follows from \Go{en-eq-136-9}{(9)}, \Go{en-f-FR1-42}{p. 42}:
\[\EqKey{en-eq-575-4}P_k(\xi,\eta\,|\,x,y)=P_{n-k}(x,y\,|\,\xi,\eta).\tag{4}\]
The roots \(x\) of the function \(f(x)\) now give way to roots \(x:y\) of the form \(f(x,y)\) which, as before, when real we interpret as the points of a straight line (the \(x\)-axis). We proceed in the same way with whatever roots \(x:y\) an individual polar may have when formed for any particular set of values \(\xi\), \(\eta\). Incidentally we can return to nonhomogeneous notation simply by putting \(y=1\) in the formulas.

\NFolio{FR1}{206}Now by \Go{en-eq-381-5}{(5)}, \Go{en-f-FR1-130}{p. 130}, the polar \(P_k(x,\penalty300 y\,|\,\xi,\penalty300 \eta)\) is a \emph{covariant} of the form \(f(x,y)\). Since we are dealing here only with real forms, we will apply to the \(x\), \(y\) and correspondingly to the \(\xi\), \(\eta\) only substitutions with \emph{real} coefficients
\[\EqKey{en-eq-576-5}x=\alpha x'+\beta y',\quad y=\gamma x'+\delta y'\quad s=\alpha\delta-\beta\gamma\neq 0\tag{5}\]
and a nonvanishing determinant \(s\). The nonhomogeneous variable \(x\) then undergoes the linear fractional substitution
\[\EqKey{en-eq-576-6}x=\frac{\alpha x'+\beta}{\gamma x'+\delta}\text{ or conversely }x'=\frac{\delta x-\beta}{-\gamma x+\alpha}\tag{6}\]
which maps the real \(x\)-axis into itself by a single-valued continuous transformation. We must here imagine the \(x\)-axis closed at infinity, so that this axis has only a single point \(\infty\). The point \(x=\frac{\alpha}{\gamma}\) then goes over into the point \(x'=\infty\), while the point \(x=\infty\) goes over into \(x'=-\frac{\delta}{\gamma}\). If \(x\) runs through all real values in increasing order, then \(x'\) too runs through all real values, in increasing or decreasing order according as the determinant of the substitution is positive or negative. For we have
\[\frac{dx'}{dx}=\frac{s}{(\gamma x-\alpha)^{2}}.\tag{7}\]

Since the \(P_k\) are covariants, on applying a substitution \Go{en-eq-576-6}{(6)} the zeros of the form \(f(x,y)\) and of the polars \(P_k\), considered as forms in \(x\), \(y\), go over into those of the transformed forms. This holds in particular for the real zeros. Moreover, if, say, we work only with substitutions whose determinants \(s\) are positive, the relative positions of these zeros stay just as they were on the \(x\)-axis imagined closed at infinity.

Here we have the means of generalizing the theorems of the preceding section at the same time as we put them in invariant form. We first suppose that the ``point'' \(\xi:\eta\) does not happen to be a zero of the form \(f(x,y)\). We then put \(\alpha=\xi\), \(\gamma=\eta\) and, since \(\xi\) and \(\eta\) do not vanish together, we can give two further numbers \(\beta\), \(\delta\) that make \(s=\alpha\delta-\beta\gamma>0\). By this substitution \(f(x,y)\) goes over into the form
\[f(\xi x'+\beta y',\ \eta x'+\delta y')=\varphi(x',y')=a_0'x'^{n}+\cdots\tag{8}\]
whose leading coefficient
\[a_0'=f(\xi,\eta)\]
differs from \(0\). Further, from \Go{en-eq-576-5}{(5)} we calculate for \(\xi'\), \(\eta'\) the values \(\xi'=1\), \(\eta'=0\), so that by \Go{en-eq-381-5}{(5)}, \Go{en-f-FR1-130}{p. 130}, the transformed \(k\)th polar takes the form
\[P_k(\xi x'+\beta y',\ \eta x'+\delta y'\,|\,\xi,\eta)=\frac{(n-k)!}{n!}\frac{\partial^{k}\varphi(x',y')}{\partial x'^{k}}.\tag{9}\]
\NFolio{FR1}{207}If we put \(y'=1\) to reintroduce nonhomogeneous notation, the polynomial of degree \(n\)
\[\varphi(x')=a_0'x'^{n}+\cdots\]
takes the place of the form \(\varphi(x',y')\), and, apart from a constant factor, the \(k\)th derivative \(\varphi^{(k)}(x')\) of the function \(\varphi(x')\) takes the place of the polar \(P_k\).

We now bring in the theorems of the preceding section for the roots of the real polynomial of degree \(n\) and those of its derivatives. By means of the second substitution \Go{en-eq-576-6}{(6)} we then go back to the original form \(f(x,y)\) and its polars \(P_k(x,\penalty300 y\,|\,\xi,\penalty300 \eta)\), which take the place of the derivatives \(\varphi^{(k)}(x')\). In doing so we transfer all those theorems to the roots \(x:y\) of these forms. We still assume for the present, let us recall, that \(f(\xi,\eta)\neq 0\), and must hold fast to the view that the \(x\)-axis is closed at the point \(x=\infty\). In keeping with this view we must now imagine the \(m\) distinct roots of the form \(f(x,y)\) dividing the \(x\)-axis into \(m\) intervals, one of which contains the point \(\infty\) in its interior. In transferring the theorems we must bear in mind further that to the set of values \(\xi'=1\), \(\eta'=0\) and thus to the point \(\infty\) of the \(x'\)-axis there corresponds the point \(\xi:\eta\) of the original \(x\)-axis.

Let us now consider in particular the case \emph{where all the roots of \(f(x)\) are real.} Suppose there are \(m\) distinct roots \(\alpha\), \(\beta\), \(\cdots\) of multiplicities \(\lambda\), \(\mu\), \(\cdots\). We exclude the case \(m=1\) as elementary\Fn{Then \(f\) is the \(n\)th power of a linear form, and if necessary after making a substitution we can put \(f=a_0x^{n}\). Here we have simply \(P_k=a_0x^{n-k}\xi^{k}\), from which, incidentally, as the reader should observe, it follows in the case \(f(\xi,\eta)=0\), that is, for \(\xi=0\), that all the polars vanish identically.}. We then have the theorem \emph{that under our present assumption \(f(\xi,\eta)\neq 0\) all \((n-k)\) roots of \(P_k(x,y)\) are real as well. A root of \(f\) of multiplicity \(\nu\) still occurs among the roots of \(P_k\) as long as \(k<\nu\), and with multiplicity \((\nu-k)\).} For \(k=1\) we have the special theorem: \emph{The distinct roots \(\alpha\), \(\beta\), \(\cdots\) of \(f(x,y)\) recur as roots of multiplicities \((\lambda-1)\), \((\mu-1)\), etc., of \(P_1(x,y)\)\Fn{Thus for \(\lambda=1\), \(\alpha\) is no longer a root of \(P_1(x,y)\).}. Besides these, \(P_1(x,y)\) has a simple root in each of the \(m\) intervals into which \(\alpha\), \(\beta\), \(\cdots\) divide the \(x\)-axis, apart from the interval to which the point \(\xi:\eta\) belongs.} A corresponding theorem holds between the \((n-k)\) roots of \(P_k(x,y)\) and the \((n-k-1)\) roots of \(P_{k+1}(x,y)\).

We must now see what happens when \(\xi:\eta\) moves into a zero \(\gamma\) of \(f\), of multiplicity \(\nu\), say. On the one hand we must bear in mind that any change in \(\xi:\eta\), however small, takes us back to the statements of the preceding theorems. But on the other hand the case \(\xi:\eta=\gamma\) readily lends itself to direct examination. Thanks to the invariant character of our calculations we may take \(\gamma=0\) and thus suppose \(f(x,y)\) given in the form
\[\EqKey{en-eq-581-10}f(x,y)=a_0x^{n}+a_1x^{n-1}y+\cdots+a_{n-\nu}x^{\nu}y^{n-\nu},\quad a_{n-\nu}\neq 0\tag{10}\]
\NFolio{FR1}{208}In the present case \(\xi=0\), if we take \(\eta=1\) to shorten the formulas, we find for the \(k\)th polar
\[P_k(x,y)=\frac{(n-k)!}{n!}\frac{\partial^{k}f(x,y)}{\partial y^{k}}.\tag{11}\]

From this, in view of the special shape \Go{en-eq-581-10}{(10)} of the form \(f(x,y)\), it follows \emph{that all polars \(P_k(x,y)\) with \(k>n-\nu\) vanish identically.} But for \(k\leqq n-\nu\) we have
\[\EqKey{en-eq-582-12}\begin{gathered}\binom{n}{k}P_k(x,y)=x^{\nu}(a_kx^{n-\nu-k}+\binom{k+1}{1}a_{k+1}x^{n-\nu-k-1}y+\\ \cdots+\binom{n-\nu}{n-\nu-k}a_{n-\nu}y^{n-\nu-k}),\end{gathered}\tag{12}\]
so that \(x=0\) is a root of \(P_k\) of multiplicity \(\nu\). To get at the roots of \(f(x,y)\) different from \(0\) we put \(x=1\) and find the reciprocals of the roots we seek as roots \(y\) of the polynomial \(f(1,y)\) of degree \((n-\nu)\), whose \(k\)th derivative is given by the sum in parentheses on the right of \Go{en-eq-582-12}{(12)} taken for \(x=1\). To this function, which again has only real roots, we can now apply the theorems of the preceding section. Returning to an arbitrary position \(\gamma=\xi:\eta\) of the root of \(f(x,y)\), we have the following result: \emph{If the point \(\xi:\eta\) moves into a root \(\gamma\) of multiplicity \(\nu\) of \(f(x,y)\), all polars \(P_k(x,y)\) with \(k>n-\nu\) vanish identically. For \(k\leqq n-\nu\) the root \(\gamma\) of \(f\) is likewise a root of \(P_k(x,y)\) of multiplicity \(\nu\), while the remaining roots that still occur for \(k<n-\nu\) are all real and, insofar as they do not belong to the roots of \(f(x,y)\), simple\Fn{Here the root \(x=\infty\) (corresponding to the value \(y=0\)) is of course on the same footing as the finite roots.}. But if a root of the polar \(P_k(x,y)\) is also a root of \(f(x,y)\) of multiplicity \(\mu\), then it is a root of \(P_k(x,y)\) of multiplicity \((\mu-k)\).}

Since we were to have \(\nu<n\), \(P_1(x,y)\) does not vanish identically. If \(m\) is again the number of distinct roots of \(f(x,y)\), which divide the \(x\)-axis closed at infinity into \(m\) intervals, we have in particular for \(k=1\) the theorem: \emph{Imagine the point \(\xi:\eta\) moving along the \(x\)-axis. As this point leaves its interval and crosses a zero of \(f(x,y)\), the simple root of \(P_1(x,y)\) that has so far belonged to the neighboring interval crosses the same zero of \(f(x,y)\) at the same time, coming from that neighboring interval. Thus it exchanges intervals with the point \(\xi:\eta\), while the remaining simple roots of \(P_1(x,y)\) stay in the interior of their intervals.}

Let us state one more theorem, this time on the Hessian determinant \(H(x,y)\) of the form \(f(x,y)\), which we can deduce from the \((n-2)\)th polar. By \Go{en-eq-575-4}{(4)} we can put this polar in the form
\[P_{n-2}(x,y\,|\,\xi,\eta)=P_2(\xi,\eta\,|\,x,y)\]
\NFolio{FR1}{209}Thus if we use the abbreviations
\[\frac{\partial^{2}f(x,y)}{\partial x^{2}}=f_{11}(x,y),\quad \frac{\partial^{2}f(x,y)}{\partial x\partial y}=f_{12}(x,y),\quad \frac{\partial^{2}f(x,y)}{\partial y^{2}}=f_{22}(x,y)\]
we find for the polar in question the equation
\[\EqKey{en-eq-584-13}n(n-1)P_{n-2}(x,y)=x^{2}f_{11}(\xi,\eta)+2xyf_{12}(\xi,\eta)+y^{2}f_{22}(\xi,\eta).\tag{13}\]

Suppose first that \(f(\xi,\eta)\neq 0\). By the last theorem but one \(P_{n-2}(x,y)\) then has two real roots, which cannot coincide since otherwise \(f(x,y)\) would be the \(n\)th power of a linear expression. Thus the discriminant is
\[f_{12}(\xi,\eta)^{2}-f_{11}(\xi,\eta)f_{22}(\xi,\eta)>0\tag{14}\]
provided \(f(\xi,\eta)\neq 0\). If \(\xi:\eta\) coincides with a root of \(f(x,y)\) of multiplicity \(\nu\), we may again assume this root to lie at \(x=0\) and thus take \(f(x,y)\) as given in the form \Go{en-eq-581-10}{(10)}. For the discriminant of the quadratic form \Go{en-eq-584-13}{(13)} we then find
\[\EqKey{en-eq-585-15}\begin{gathered}f_{12}^{2}-f_{11}f_{22}=(n-1)\left((n-1)a_1^{2}-2na_0a_2\right)\xi^{2n-4}+\\ \cdots+\nu(n-1)(n-\nu)a_{n-\nu}^{2}\xi^{2\nu-2}\eta^{2n-2\nu-2}.\end{gathered}\tag{15}\]
Since \(a_{n-\nu}\neq 0\), since we were to have \(\nu<n\) and since we may leave the case \(n=1\) out of account, the last term on the right of \Go{en-eq-585-15}{(15)} does not drop out. Thus \(\xi=0\) is a root of multiplicity \((2\nu-2)\) of the discriminant of the quadratic form \Go{en-eq-584-13}{(13)}. Reversing the sign of the discriminant and writing \(x\), \(y\) in place of \(\xi\), \(\eta\), we arrive at the Hessian form
\[\EqKey{en-eq-585-16}H(x,y)=\frac{\partial^{2}f(x,y)}{\partial x^{2}}\frac{\partial^{2}f(x,y)}{\partial y^{2}}-\left(\frac{\partial^{2}f(x,y)}{\partial x\partial y}\right)^{2}\tag{16}\]
of the given form \(f(x,y)\). We accordingly have the theorem: \emph{If \(f(x,y)\) has only real roots, namely the root \(\alpha\) of multiplicity \(\lambda\), the root \(\beta\) of multiplicity \(\mu\), etc., then the Hessian form \(H(x,y)\) has \(\alpha\) as a root of multiplicity \((2\lambda-2)\), \(\beta\) as one of multiplicity \((2\mu-2)\), etc., and is otherwise negative for all real \(x:y\).}

If as before \(m\) is the number of distinct roots of \(f(x,y)\), the total number of real roots of \(H(x,y)\) is
\[2(\lambda+\mu+\cdots)-2m=2n-2m.\]
Since the degree of \(H(x,y)\) equals \((2n-4)\), the Hessian form has \((m-2)\) pairs of complex solutions. In particular we find: \emph{If \(f(x,y)\) has only real and simple roots, then the Hessian form \(H(x,y)\) has only complex roots and is always negative for real \(x:y\).}

\selectlanguage{english}\frenchspacing
\UnitStart{2.2}{PART TWO, CHAPTER 2}{2.2. Sturm’s Theorem and Related Developments}
\Source{Braunschweig: Vieweg, 1924, pp.~210--241}
\PaperTitle{\NFolio{FR1}{210}Chapter Two.\NL Sturm's Theorem and Related Developments.}
\Head{\SecKey{2.2-s1}\HeadMark{2.2-h587}{§ 1. Sturm’s Theorem}§ 1. Sturm's Theorem.}
While the theorems of the preceding chapter have so far given us only a bound for the number of roots of a real equation \(f(x)=0\) in an interval \((x_0,x_1)\), in 1829 \Sp{Sturm}\Fn{``Mémoire sur la résolution des équations numériques.''\Qm{15} Bulletin de Férussac, vol. 11 (Paris 1829).}\Qt{15}{``Memoir on the solution of numerical equations.''} found a theorem that gives this number exactly. Suppose \(f(x)\) has no multiple root at least in the interval \((x_0,x_1)\), and suppose further that \(f(x)\) vanishes neither at the lower limit \(x_0\) nor at the upper limit \(x_1\). Suppose then that by some means we have found a sequence of \(m\) further functions continuous in the interval \((x_0,x_1)\), none of which vanishes at the limits of the interval either. We append these functions to \(f(x)\),
\[\EqKey{en-eq-588-1}f(x),\ f_1(x),\ f_2(x),\ \cdots,\ f_m(x)\tag{1}\]
and make the following assumption about this chain of functions: \emph{If an intermediate term \(f_k(x)\) of the chain \Go{en-eq-588-1}{(1)} has a zero \(\gamma\) in the interval \((x_0,x_1)\), then the two adjacent terms \(f_{k-1}(x)\) and \(f_{k+1}(x)\) are to differ from \(0\) there and have opposite signs:}
\[\EqKey{en-eq-588-2}\operatorname{sgn}f_{k+1}(\gamma)=-\operatorname{sgn}f_{k-1}(\gamma)\tag{2}\]
\emph{at a zero \(\alpha\) of \(f(x)\) itself, which by hypothesis can only be simple in the interval, we require}
\[\EqKey{en-eq-588-3}\operatorname{sgn}f_1(\alpha)=\operatorname{sgn}f'(\alpha)\tag{3}\]
\emph{to hold, that is, \(f_1(\alpha)\) is to have the same sign as the value \(f'(\alpha)\) different from \(0\). Finally, throughout the interval we must have}
\[\EqKey{en-eq-588-4}f_m(x)\neq 0\tag{4}\]
\emph{so that by continuity \(f_m(x)\) has one and the same sign throughout the interval.} A sequence of functions \Go{en-eq-588-1}{(1)} distinguished by these properties we will call a \emph{``Sturm chain.''}

Now suppose that at a particular point \(x\) of the interval none of the functions \Go{en-eq-588-1}{(1)} equals \(0\). As above (\Go{en-f-FR1-196}{p. 196}), let \(W(x)\) denote the number of variations of sign in the corresponding sequence of values \Go{en-eq-588-1}{(1)}. As \(x\) runs in increasing order through the interval from \(x_0\) to \(x_1\), the continuity of the functions \Go{en-eq-588-1}{(1)} allows a change in the number \(W(x)\) only at a point \(x\) where one or more functions \Go{en-eq-588-1}{(1)} vanish. But the passage of an intermediate function \(f_k(x)\) through \(0\) at the point \(\gamma\) \NFolio{FR1}{211}produces no change in \(W(x)\). For in the immediate neighborhood of \(\gamma\) the values \(f_{k-1}(x)\) and \(f_{k+1}(x)\) have opposite signs, so that the sequence \(f_{k-1}(x)\), \(f_k(x)\), \(f_{k+1}(x)\) gives \emph{one} variation of sign just to the left as well as just to the right of \(\gamma\). But as \(x\) increases through a root \(\alpha\) of \(f(x)\), equation \Go{en-eq-588-3}{(3)} comes into play. If then \(\operatorname{sgn}f'(\alpha)=+\), \(f(x)\) passes from negative to positive values, so that we lose one variation of sign, and we come to the same result for \(\operatorname{sgn}f'(\alpha)=-\). Since finally by \Go{en-eq-588-4}{(4)} \(f_m(x)\) does not vanish in the interval, we arrive at the following theorem named after \Sp{Sturm}: \emph{The number of roots of \(f(x)\) in the interval \((x_0,x_1)\) equals the number of variations of sign lost in passing through the interval from the lower to the upper limit. That is, the number equals the excess \(\left(W(x_0)-W(x_1)\right)\) of the number \(W(x_0)\) of variations of sign at the lower limit \(x_0\) over the number \(W(x_1)\) at the upper limit.}

If \(f(x)\) has no multiple roots anywhere, even outside the interval, so that \(f(x)\) and \(f'(x)\) never vanish together, we can follow \Sp{Sturm} and form a sequence of functions \Go{en-eq-588-1}{(1)} as follows. In the present case the division process given in \Go{en-eq-58-1}{(1)}, \Go{en-f-FR1-13}{p. 13}, for finding the greatest common divisor of \(f(x)\) and \(f'(x)\) does not come out even, and thus leads to a last constant remainder different from \(0\). We now put \(f'(x)=f_1(x)\) and depart from formulas \Go{en-eq-58-1}{(1)}, \Go{en-f-FR1-13}{p. 13}, only in that we always write the remainders of the divisions with a negative sign:
\[\EqKey{en-eq-590-5}\left\{\begin{aligned}f(x)&=g(x)f_1(x)-f_2(x),\\ f_1(x)&=g_1(x)f_2(x)-f_3(x),\\ \hdotsfor{2}\\ f_{m-2}(x)&=g_{m-2}(x)f_{m-1}(x)-f_m(x).\end{aligned}\right.\tag{5}\]
Incidentally we need carry this calculation only far enough to get an \(f_m(x)\) that no longer vanishes in the interval, at the latest when \(f_m(x)\) is constant. \emph{The functions \(f(x)\), \(f_1(x)\), \(f_2(x)\), \(\cdots\), \(f_m(x)\) we get in this way form a Sturm chain.} For here conditions \Go{en-eq-588-3}{(3)} and \Go{en-eq-588-4}{(4)} hold at once. But if for a point \(\gamma\) of the interval \(f_k(\gamma)=0\), we must have \(f_{k-1}(\gamma)\neq 0\), \(f_{k+1}(\gamma)\neq 0\), since otherwise by \Go{en-eq-590-5}{(5)} all functions of the chain would vanish for \(x=\gamma\), whereas in fact \(f_m(\gamma)\neq 0\). The \(k\)th equation \Go{en-eq-590-5}{(5)} then gives \(f_{k-1}(\gamma)=-f_{k+1}(\gamma)\), so that condition \Go{en-eq-588-2}{(2)} too is satisfied.

Remarkable examples of Sturm chains are furnished by the \emph{Legendre polynomials} or \emph{spherical functions:}
\[\EqKey{en-eq-591-6}\left\{\begin{aligned}&P_0(x)=1,\ P_1(x)=x,\ P_2(x)=\frac{3}{2}(x^{2}-\frac{1}{3}),\ P_3(x)=\frac{5}{2}(x^{3}-\frac{3}{5}x),\ \cdots,\\ &P_n(x)=\frac{(2n)!}{2^{n}(n!)^{2}}\left(x^{n}-\frac{n(n-1)}{2(2n-1)}x^{n-2}+\frac{n(n-1)(n-2)(n-3)}{2\cdot 4(2n-1)(2n-3)}x^{n-4}\right.\\ &\qquad\left.-\frac{n(n-1)(n-2)(n-3)(n-4)(n-5)}{2\cdot 4\cdot 6(2n-1)(2n-3)(2n-5)}x^{n-6}+\cdots\right).\end{aligned}\right.\tag{6}\]
\NFolio{FR1}{212}Thus \(P_n(x)\) is a polynomial of degree \(n\) containing only even or only odd powers of \(x\) according as \(n\) itself is even or odd. We can also condense the expression for \(P_n(x)\) into the following form:
\[\EqKey{en-eq-591-7}\begin{gathered}P_n(x)=\sum_{\nu}\frac{(-1)^{\nu}}{2^{n}}\frac{(2n-2\nu)!}{\nu!(n-\nu)!(n-2\nu)!}x^{n-2\nu},\\ \nu=0,\ 1,\ 2,\ \cdots,\ \frac{n}{2}\text{ or }\frac{n-1}{2}.\end{gathered}\tag{7}\]
Thus starting with \(\nu=0\) we are to continue this sum as long as the exponents \((n-2\nu)\) are nonnegative.

Between the functions \Go{en-eq-591-6}{(6)} we have the relations
\[\begin{gathered}P_1(x)-xP_0(x)=0,\\ 2P_2(x)-3xP_1(x)+P_0(x)=0,\\ 3P_3(x)-5xP_2(x)+2P_1(x)=0,\\ \hdotsfor{1}\end{gathered}\]
These are the lowest cases of a relation that holds between any three successive functions \(P\),
\[\EqKey{en-eq-592-8}nP_n(x)-(2n-1)xP_{n-1}(x)+(n-1)P_{n-2}(x)=0.\tag{8}\]
For if we write for short
\[P_n(x)=a_{n,0}x^{n}+a_{n,1}x^{n-2}+a_{n,2}x^{n-4}+\cdots\tag{9}\]
then by \Go{en-eq-591-7}{(7)}
\[a_{n,\nu}=\frac{(-1)^{\nu}}{2^{n}}\frac{(2n-2\nu)!}{\nu!(n-\nu)!(n-2\nu)!}.\tag{10}\]
We then verify without difficulty the relation
\[na_{n,\nu}+(n-1)a_{n-2,\nu-1}=(2n-1)a_{n-1,\nu}\]
from which relation \Go{en-eq-592-8}{(8)} follows. In the same way we readily prove for two successive functions \(P_n(x)\), \(P_{n-1}(x)\) and the derivative \(P_n'(x)\) the relation
\[\EqKey{en-eq-592-11}(1-x^{2})P_n'(x)+nxP_n(x)-nP_{n-1}(x)=0.\tag{11}\]
Putting \(x=1\) here gives \(P_n(1)=P_{n-1}(1)\) and hence, since \(P_0(1)=1\), quite generally \(P_n(1)=1\). But since \(P_n(x)\) is an even or an odd function according as \(n\) is even or odd, we have
\[\EqKey{en-eq-592-12}P_n(1)=1,\quad P_n(-1)=(-1)^{n}.\tag{12}\]

It follows now from the preceding formulas \emph{that the functions}
\[\EqKey{en-eq-593-13}P_m(x),\quad P_{m-1}(x),\quad P_{m-2}(x),\quad \cdots,\quad P_1(x),\quad P_0(x)\tag{13}\]
\emph{for any choice of \(m\) form a Sturm chain for the interval \((-1,+1)\).} For at a point \(\gamma\) of this interval two successive functions \(P_n(x)\), \(P_{n-1}(x)\) cannot vanish together, since otherwise \NFolio{FR1}{213}by \Go{en-eq-592-8}{(8)} we should also have \(P_{n-2}(\gamma)=0\) and thus in the end \(P_0(\gamma)\) would have to equal \(0\), which is not the case. But if \(P_{n-1}(\gamma)=0\), \Go{en-eq-592-8}{(8)} gives
\[\operatorname{sgn}P_n(\gamma)=-\operatorname{sgn}P_{n-2}(\gamma)\]
so that condition \Go{en-eq-588-2}{(2)} holds generally. Again, if for some \(\alpha\) of the interval \((-1,+1)\) we have \(P_m(\alpha)=0\), from \Go{en-eq-592-11}{(11)} it follows that
\[\operatorname{sgn}P_{m-1}(\alpha)=\operatorname{sgn}P_m'(\alpha)\]
so that condition \Go{en-eq-588-3}{(3)} holds. Observe here that since \(P_{m-1}(\alpha)\neq 0\) we certainly have \(P_m'(\alpha)\neq 0\) as well, so that \(P_m(x)\) has in any case only simple roots in the interval \((-1,+1)\). Condition \Go{en-eq-588-4}{(4)} holds at once, since \(P_0(x)\) now takes the place of our former function \(f_m(x)\).

Now by \Go{en-eq-592-12}{(12)} the sequence \Go{en-eq-593-13}{(13)} clearly has \(m\) variations of sign for \(x=-1\) but not a single one for \(x=+1\). Thus in view of the degree of \(P_m(x)\) we have from Sturm's theorem: \emph{The function \(P_m(x)\) has only real roots, all simple and all in the interior of the interval \((-1,+1)\).} Let \(\alpha\) and \(\beta\) be two successive roots of \(P_m(x)\) and let \(\alpha<\beta\). If then \(P_m(x)\) is positive in the interval \((\alpha,\beta)\), as \(x\) increases through the value \(\alpha\), \(P_m(x)\) will pass from negative to positive values, so that \(\operatorname{sgn}P_m'(\alpha)=\operatorname{sgn}P_{m-1}(\alpha)=+\). Since further \(P_m(x)\) decreases through \(0\) at \(\beta\), we have \(\operatorname{sgn}P_{m-1}(\beta)=-\). Even when \(P_m(x)\) is negative in the interval \((\alpha,\beta)\), we find in the same way that the two signs \(\operatorname{sgn}P_{m-1}(\alpha)\) and \(\operatorname{sgn}P_{m-1}(\beta)\) are opposite. Thus between \(\alpha\) and \(\beta\) there are an odd number of roots of the function \(P_{m-1}(x)\). Since this holds for all \((m-1)\) intervals between the roots of \(P_m(x)\) and yet \(P_{m-1}(x)\) has only \((m-1)\) roots, we have the theorem: \emph{Between any two successive roots of \(P_m(x)\) lies one and only one root of \(P_{m-1}(x)\), and this accounts for all \((m-1)\) roots of that function.}

\Head{\SecKey{2.2-s2}\HeadMark{2.2-h595}{§ 2. The Secular Equation}§ 2. The Secular Equation.}
By \(M_n(x)\) let us understand the symmetric determinant of order \(n\)
\[\EqKey{en-eq-596-1}M_n(x)=\begin{vmatrix}a_{11}+x, & a_{12}, & \cdots, & a_{1n}\\ a_{21}, & a_{22}+x, & \cdots, & a_{2n}\\ \hdotsfor{4}\\ a_{n1}, & a_{n2}, & \cdots, & a_{nn}+x\end{vmatrix}\tag{1}\]
with real elements satisfying the condition \(a_{ki}=a_{ik}\), where we have thus added \(x\) to every term on one diagonal. The real equation of degree \(n\) with leading coefficient \(1\) that we get by equating the determinant \Go{en-eq-596-1}{(1)} to zero occurs in various applications, for instance in the theory of the secular perturbations of the planets, and for this reason is called the \emph{``secular equation.''}

\NFolio{FR1}{214}We form the corresponding determinants for \((n-1)\), \((n-2)\), \(\cdots\), \(2\), \(1\) and add the function \(M_0(x)\) identically equal to \(1\). In
\[\EqKey{en-eq-597-2}M_n(x),\ M_{n-1}(x),\ M_{n-2}(x),\ \cdots,\ M_1(x),\ M_0(x)=1\tag{2}\]
we then have a ``sequence of principal minors'' of the determinant \Go{en-eq-596-1}{(1)}. We are to investigate under what circumstances we have a Sturm chain before us here. Since condition \Go{en-eq-588-4}{(4)}, \Go{en-f-FR1-210}{p. 210}, holds at once, we turn straight to the study of condition \Go{en-eq-588-3}{(3)}, \Go{en-f-FR1-210}{p. 210}. For this purpose we start from formula \Go{en-eq-222-7}{(7)}, \Go{en-f-FR1-68}{p. 68}, applied to the determinant \(M_n(x)\) and put \(i=k\) and \(l=m\) for the indices. Writing the cofactors \(A\) by \Go{en-eq-189-9}{(9)}, \Go{en-f-FR1-56}{p. 56}, as partial derivatives of \(M_n(x)\) with respect to the corresponding elements \(a\) of the determinant, we have in view of the symmetry of the determinant \Go{en-eq-596-1}{(1)}
\[\frac{\partial M_n(x)}{\partial a_{kk}}\frac{\partial M_n(x)}{\partial a_{ll}}-\left(\frac{\partial M_n(x)}{\partial a_{kl}}\right)^{2}=M_n(x)\cdot D_{k,l\,|\,k,l}(x).\tag{3}\]
For a real root \(\alpha\) of \(M_n(x)\) the right side vanishes, so that for \(x=\alpha\) the two factors in the first term on the left have the same sign, provided both differ from \(0\). Since this holds for any two indices, all the principal minors of order \((n-1)\),
\[\frac{\partial M_n(x)}{\partial a_{11}},\quad \frac{\partial M_n(x)}{\partial a_{22}},\quad \cdots,\quad \frac{\partial M_n(x)}{\partial a_{nn}}=M_{n-1}(x)\]
that do not vanish for \(x=\alpha\) have the same sign. Now in view of the way the diagonal terms in \Go{en-eq-596-1}{(1)} are built up, by a familiar principle of the differential calculus the derivative \(M_n'(x)\) is given by
\[\EqKey{en-eq-597-4}M_n'(x)=\frac{\partial M_n(x)}{\partial a_{11}}+\frac{\partial M_n(x)}{\partial a_{22}}+\cdots+\frac{\partial M_n(x)}{\partial a_{nn}}.\tag{4}\]
Thus we note the theorem: \emph{For a real root \(\alpha\) of \(M_n(x)\) either all the principal minors of order \((n-1)\) of the determinant \Go{en-eq-596-1}{(1)} vanish together and hence in particular \(M_{n-1}(x)\) and also \(M_n'(x)\), in which case \(\alpha\) is a root of multiplicity at least two of \(M_n(x)\), or there is at least one principal minor of order \((n-1)\) that does not vanish for \(x=\alpha\). If necessary we may take this to be the principal minor \(M_{n-1}(x)\) after rearranging rows and columns in \Go{en-eq-596-1}{(1)}, and then we have}
\[M_n'(\alpha)\neq 0,\quad \operatorname{sgn}M_{n-1}(\alpha)=\operatorname{sgn}M_n'(\alpha)\tag{5}\]
\emph{so that now \(\alpha\) is a simple root of \(M_n(x)\).} If accordingly we assume that for no real value \(x\) do \(M_n(x)\) and \(M_{n-1}(x)\) vanish together, condition \Go{en-eq-588-3}{(3)}, \Go{en-f-FR1-210}{p. 210}, is satisfied.

To meet condition \Go{en-eq-588-2}{(2)}, \Go{en-f-FR1-210}{p. 210}, as well we assume that no two successive functions of the sequence \Go{en-eq-597-2}{(2)} have a real root in common. Then by the rule \Go{en-eq-222-7}{(7)}, \Go{en-f-FR1-68}{p. 68}, for any three successive functions \Go{en-eq-597-2}{(2)} we have the equation
\[\EqKey{en-eq-598-6}A_{k,k}(x)M_k(x)-\left(A_{k,k+1}(x)\right)^{2}=M_{k-1}(x)M_{k+1}(x)\tag{6}\]
\NFolio{FR1}{215}provided we apply that rule to the determinant \(M_{k+1}(x)\) of order \((k+1)\) and understand by the \(A\) the cofactors of the elements \(a\) of this determinant. If now for a value \(\gamma\) the function \(M_k(x)\) vanishes, then \(M_{k-1}(\gamma)\) and \(M_{k+1}(\gamma)\) are numbers different from \(0\), and from \Go{en-eq-598-6}{(6)} we have
\[\operatorname{sgn}M_{k+1}(\gamma)=-\operatorname{sgn}M_{k-1}(\gamma).\tag{7}\]

We have thus gained the following theorem: \emph{If for no real \(x\) do two successive functions \Go{en-eq-597-2}{(2)} vanish together, the sequence \Go{en-eq-597-2}{(2)} is a Sturm chain for every interval \((x_0,x_1)\) of the real axis.} Sturm's theorem then gives for every interval at whose endpoints none of the functions \Go{en-eq-597-2}{(2)} vanishes the number of roots of the secular equation in the interval. Here the last theorem but one shows that all these roots are simple. For \(x\) sufficiently large in absolute value we have \(\operatorname{sgn}M_k(x)=\left(\operatorname{sgn}(x)\right)^{k}\). For such an \(x\) we have in the sequence \Go{en-eq-597-2}{(2)} only permanences of sign if \(x\) is positive and only variations of sign if \(x\) is negative. Hence by Sturm's theorem: \emph{If for no real \(x\) do two successive functions \Go{en-eq-597-2}{(2)} vanish together, the secular equation has only real roots, and these are simple.}

We can remove the condition to which the validity of the preceding theorems is tied by the following consideration. The vanishing of the resultant of \(M_{k+1}(x)\) and \(M_k(x)\) is characteristic of the occurrence of a common root of these functions. The product of the resultants of every two successive functions of the sequence \(M_n(x)\), \(\cdots\), \(M_1(x)\) is a polynomial \(R(a_{ik})\) in the \(a_{ik}\) whose nonvanishing guarantees the condition in question. This function cannot vanish identically in the \(a_{ik}\), since for every \(n\) there are secular equations that satisfy the condition of our theorems under discussion. We get an example by putting \(a_{i,i+1}=a_{i+1,i}=1\) and all remaining \(a=0\). For here in general we have
\[M_{k+1}(x)=xM_k(x)-M_{k-1}(x),\quad k=1,\ 2,\ 3,\ \cdots\]
as we find by expanding \(M_{k+1}(x)\) in terms of the elements of the last row. Now if \(M_{k+1}(x)\) and \(M_k(x)\) had a common solution \(\gamma\), \(\gamma\) would also be a root of \(M_{k-1}(x)\), \(M_{k-2}(x)\), \(\cdots\), \(M_0(x)\), which is not the case.

Now if we have a secular equation with \(R(a_{ik})=0\), by the theorem on \Go{en-f-FR1-96}{p. 96} we can choose real quantities \(\varepsilon_{ik}=\varepsilon_{ki}\) not exceeding an arbitrarily small positive number \(\delta\) in such a way that \(R(a_{ik}+\varepsilon_{ik})\neq 0\). The modified secular equation \(\overline{M}_n(x)=0\) then satisfies the condition. Here we can choose \(\delta\) so small that no pair of complex roots that \(M_n(x)=0\) may have turns into two real roots\Fn{Cf. the theorems on \Go{en-f-FR1-93}{pp. 93} ff. on the continuity of the roots of an equation.}. Thus the equation \(\overline{M}_n(x)=0\) has no more real roots than \(M_n(x)=0\). But since by \NFolio{FR1}{216}the last theorem the former equation has \(n\) real solutions, we have quite generally the theorem: \emph{The secular equation never has complex solutions.}

Suppose further we are given an interval \((x_0,x_1)\) at whose endpoints none of the functions \Go{en-eq-597-2}{(2)} vanishes. We imagine \(\delta\) chosen so small that on passing to \(\overline{M}_n(x)\), \(\overline{M}_{n-1}(x)\), \(\cdots\) all the roots of the functions \Go{en-eq-597-2}{(2)} that belong to the interior of the interval, and only these roots, stay in the interior of the interval. Sturm's theorem then carries over at once from the \(\overline{M}_n(x)\), \(\overline{M}_{n-1}(x)\), \(\cdots\) to the original sequence \Go{en-eq-597-2}{(2)}, with the sole difference that separate roots of \(\overline{M}_n(x)\) may come together in \(M_n(x)\): \emph{If none of the functions \Go{en-eq-597-2}{(2)} vanishes at the endpoints of the interval \((x_0,x_1)\) and if we count multiple roots of \(M_n(x)\) according to their multiplicity, then the number of roots of the secular equation in this interval equals the excess of the number of variations of sign in the sequence \Go{en-eq-597-2}{(2)} for \(x_0\) over that for \(x_1\).}

These results are closely related to our investigations on \Go{en-f-FR1-159}{p. 159} of the canonical form of the quadratic form
\[\EqKey{en-eq-603-8}f(x_1,x_2,\cdots,x_n)=\sum_{i,k}a_{ik}x_ix_k\tag{8}\]
whose discriminant is the determinant \Go{en-eq-596-1}{(1)} taken for \(x=0\). We denote the rank of this determinant by \(r\) and imagine the rows and columns in \Go{en-eq-596-1}{(1)} so ordered that in
\[\EqKey{en-eq-603-9}M_n(0),\ M_{n-1}(0),\ \cdots,\ M_r(0)\neq 0,\quad M_{r-1}(0),\ \cdots,\ M_0(0)=1\tag{9}\]
we have a sequence of principal minors differing from our earlier one only in being written in reverse order. From \(M_r(0)\) on it has the properties of the earlier sequence \Go{en-eq-458-5}{(5)}, \Go{en-f-FR1-159}{p. 159}. Thus in particular, if one of the last \(r\) terms of the sequence \Go{en-eq-603-9}{(9)} vanishes, the two adjacent terms will not vanish and will have opposite signs. By \Go{en-f-FR1-163}{p. 163} the number \(\nu\) of negative squares in the canonical form of the form \Go{en-eq-603-8}{(8)} equals the number of variations of sign in the sequence \(M_r(0)\), \(M_{r-1}(0)\), \(\cdots\), \(M_0(0)=1\), where we may count any vanishing terms either as positive or as negative.

Differentiate equation \Go{en-eq-597-4}{(4)} once more with respect to \(x\) and expand each term of the right side, which represents a principal minor of order \((n-1)\) of \Go{en-eq-596-1}{(1)}, again by rule \Go{en-eq-597-4}{(4)}. We get \(M_n''(x)\) as twice the sum of all the principal minors of order \((n-2)\) of \Go{en-eq-596-1}{(1)}:
\[M_n''(x)=2\sum_{i,k}\frac{\partial^{2}M_n(x)}{\partial a_{ii}\partial a_{kk}},\quad i\neq k.\]
In the same way we find \(M_n'''(x)\) as six times the sum of all the principal minors of order \((n-3)\), etc. If \(r=n\), the very first term of the sequence \Go{en-eq-603-9}{(9)} already differs from \(0\). For \(r<n\), by what we have just shown, \(M_n(x)\) and the derivatives \(M_n'(x)\), \(M_n''(x)\), \(\cdots\), \(M_n^{(n-r-1)}(x)\) will vanish for \(x=0\). But then \(x=0\) is a root of multiplicity at least \((n-r)\) of the secular equation.

\NFolio{FR1}{217}We now choose a positive number \(\delta\) so small that apart from the roots of the functions \Go{en-eq-597-2}{(2)} at the point \(x=0\), no further roots of these functions belong to the interval \(-\delta\leqq x\leqq+\delta\). The sequence
\[\EqKey{en-eq-605-10}M_r(x),\quad M_{r-1}(x),\quad \cdots,\quad M_1(x),\quad M_0(x)\tag{10}\]
then has for \(x=+\delta\) and also for \(x=-\delta\) just as many variations of sign, namely \(\nu\), as for \(x=0\). For when \(x=0\) it made no difference whether we counted any vanishing terms of the sequence \Go{en-eq-605-10}{(10)} as positive or as negative. But in the sequence
\[\EqKey{en-eq-605-11}M_n(x),\quad M_{n-1}(x),\quad \cdots,\quad M_r(x)\tag{11}\]
whose last term keeps the same sign throughout the interval \(-\delta\leqq x\leqq+\delta\), we can lose at most \((n-r)\) variations of sign in going through the interval from the lower to the upper limit, and thus the same holds for the sequence \Go{en-eq-597-2}{(2)} as well. Since accordingly there can be no more than \((n-r)\) roots of \(M_n(x)\) in the interval \(-\delta\leqq x\leqq+\delta\) either, we have the theorem: \emph{If the quadratic form \Go{en-eq-603-8}{(8)} has rank \(r\), then the secular equation has \(0\) as a root of multiplicity \((n-r)\), and the sequence \Go{en-eq-605-11}{(11)} has only variations of sign for \(x=-\delta\) and only permanences of sign for \(x=\delta\), namely \((n-r)\) in each case.}

Finally we choose the positive number \(\omega\) so large that no term of the sequence \Go{en-eq-597-2}{(2)} vanishes either for \(x=+\omega\) or for \(x=-\omega\) and that in this sequence we have only permanences of sign for \(x=+\omega\) and only variations of sign for \(x=-\omega\). Then all roots of \(M_n(x)\) lie in the interval \(-\omega<x<+\omega\). But the last theorem but one applied to the intervals \((\delta,\omega)\) and \((-\omega,-\delta)\) gives the result: \emph{The number of positive roots of the secular equation equals the number \(\nu\) of negative squares in the canonical form of the quadratic form \Go{en-eq-603-8}{(8)}, and the number of negative roots equals the number \((r-\nu)\) of positive squares in that canonical form.}

\Head{\SecKey{2.2-s3}\HeadMark{2.2-h607}{§ 3. Hermite’s Theorems}§ 3. Hermite's Theorems.}
Quite generally \Sp{Hermite}\Fn{Cf. the paper ``Remarques sur le théorème de M. Sturm''\Qm{16}, Compt. rend. 1853, or \Sp{Hermite}, Oeuvres, vol. 1, p. 284.}\Qt{16}{``Remarks on Mr. Sturm's theorem''} connected the problem of finding the number of roots in a given interval \((x_0,x_1)\) with the theory of quadratic forms. Let the real equation
\[\EqKey{en-eq-608-1}f(x)=a_0x^{n}+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n=0\tag{1}\]
have the roots \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\), either real or complex conjugate in pairs. By removing any common factor of \(f(x)\) and \(f'(x)\) let us make sure that the roots \(\alpha_1\), \(\alpha_2\), \(\cdots\) are all \emph{simple}.

We now go back to Hermite's form \Go{en-eq-475-3}{(3)}, \Go{en-f-FR1-166}{p. 166}, of the Tschirnhaus transformation and suppose that to the root \(\alpha_k\) of equation \Go{en-eq-608-1}{(1)} there corresponds the root \(\beta_k\) of the Tschirnhaus resolvent
\[\EqKey{en-eq-609-2}\beta_k=t_{n-1}f_0(\alpha_k)+t_{n-2}f_1(\alpha_k)+\cdots+t_0f_{n-1}(\alpha_k),\quad k=1,2,\cdots,n\tag{2}\]
\NFolio{FR1}{218}where \(f_0(x)\), \(f_1(x)\), \(\cdots\), \(f_{n-1}(x)\) are the functions \Go{en-eq-475-4}{(4)}, \Go{en-f-FR1-166}{p. 166}, that we have already used so often. Taking for \(\xi\) any real value subject only to the proviso that it shall not equal a real root of equation \Go{en-eq-608-1}{(1)}, we form the quadratic form in the \(n\) variables \(t\),
\[\EqKey{en-eq-609-3}F_\xi(t_0,t_1,\cdots,t_{n-1})=(\alpha_1-\xi)\beta_1^{2}+(\alpha_2-\xi)\beta_2^{2}+\cdots+(\alpha_n-\xi)\beta_n^{2}.\tag{3}\]
Substituting for the \(\beta\) the expressions \Go{en-eq-609-2}{(2)} gives
\[\begin{gathered}F_\xi(t_0,t_1,\cdots,t_{n-1})\\ =\sum_{k=1}^{n}\left\{(\alpha_k-\xi)\left(t_{n-1}f_0(\alpha_k)+t_{n-2}f_1(\alpha_k)+\cdots+t_0f_{n-1}(\alpha_k)\right)^{2}\right\}\end{gathered}\tag{4}\]
or, on collecting terms,
\[\EqKey{en-eq-609-5}F_\xi(t_0,t_1,\cdots,t_{n-1})=\sum_{i,j}A_{ij}t_it_j,\quad i,j=0,1,\cdots,n-1\tag{5}\]
where the coefficients \(A\) are given by
\[A_{ij}=\sum_{k=1}^{n}(\alpha_k-\xi)f_{n-i-1}(\alpha_k)f_{n-j-1}(\alpha_k).\tag{6}\]

The discriminant of the form \(F\) considered as a form in the arguments \(\beta\) is
\[(\alpha_1-\xi)(\alpha_2-\xi)\cdots(\alpha_n-\xi)=(-1)^{n}a_0^{-1}f(\xi).\]
The linear substitution \Go{en-eq-609-2}{(2)} puts the form into the shape \Go{en-eq-609-5}{(5)}. In view of the shape of the functions \(f_0\), \(f_1\), \(f_2\), \(\cdots\), \(f_{n-1}\), we can express the determinant \(s\) of the substitution by the first rule \Go{en-eq-211-8}{(8)}, \Go{en-f-FR1-63}{p. 63}, as the product of the following two determinants:
\[\begin{vmatrix}a_0, & 0, & 0, & \cdots, & 0\\ a_1, & a_0, & 0, & \cdots, & 0\\ \hdotsfor{5}\\ a_{n-1}, & a_{n-2}, & & \cdots, & a_0\end{vmatrix},\quad \begin{vmatrix}1, & \alpha_1, & \alpha_1^{2}, & \cdots, & \alpha_1^{n-1}\\ 1, & \alpha_2, & \alpha_2^{2}, & \cdots, & \alpha_2^{n-1}\\ \hdotsfor{5}\\ 1, & \alpha_n, & \alpha_n^{2}, & \cdots, & \alpha_n^{n-1}\end{vmatrix}.\]
Thus by \Go{en-eq-329-2}{(2)} and \Go{en-eq-335-12}{(12)}, \Go{en-f-FR1-108}{pp. 108} ff., the square \(s^{2}\) of the determinant of the substitution equals \(a_0^{2}D\), if \(D\) is the discriminant of equation \Go{en-eq-608-1}{(1)}. By the second theorem of \Go{en-f-FR1-151}{p. 151} we thus have: \emph{The discriminant of the quadratic form \(F_\xi(t_0,\penalty300 t_1,\penalty300 \cdots,\penalty300 t_{n-1})\) is given by}
\[(-1)^{n}a_0D\cdot f(\xi)\tag{7}\]
\emph{the form thus has rank \(n\) since \(D\neq 0\) and we were to take \(\xi\) different from every root of equation \Go{en-eq-608-1}{(1)}.}

We take \(t_0\), \(t_1\), \(\cdots\), \(t_{n-1}\) as real variables. The coefficients \(A_{ij}\) too are all real, since complex roots \(\alpha\) occur in conjugate pairs. An individual term \((\alpha_k-\xi)\beta_k^{2}\) of the transformed form \Go{en-eq-609-3}{(3)} is real if and only if \(\alpha_k\) is real, \emph{in which case it gives a positive or a negative square according as \(\alpha_k>\xi\) or \(<\xi\).} But as we did before on \Go{en-f-FR1-190}{p. 190}, we convert a pair of complex conjugate terms
\[(\alpha_l-\xi)\beta_l^{2}+(\alpha_m-\xi)\beta_m^{2}\]
\NFolio{FR1}{219}by separating the real and imaginary parts into a sum of two real square terms, neither of which can drop out, since by the law of inertia the form must have \(n\) square terms: \emph{Thus each pair of complex conjugate terms on the right of \Go{en-eq-609-3}{(3)} gives one positive and one negative square term when we put the form into real shape.} This argument has led us to the theorem: \emph{In its canonical form the quadratic form \(F_\xi(t_0,\penalty300 t_1,\penalty300 \cdots,\penalty300 t_{n-1})\) has}
\[N_\xi=\mu+\nu_\xi\tag{8}\]
\emph{negative squares, if \(\mu\) is the number of pairs of complex solutions of equation \Go{en-eq-608-1}{(1)} and \(\nu_\xi\) denotes the number of real solutions less than \(\xi\).}

A further consequence follows at once: \emph{The number of roots of equation \Go{en-eq-608-1}{(1)} in the interval \((x_0,x_1)\) equals the excess \((N_{x_1}-N_{x_0})\) of the number of negative squares just defined at the upper limit \(x_1\) of the interval over the number \(N_{x_0}\) at the lower limit.} But by the theorem on \Go{en-f-FR1-163}{p. 163} we find \(N_\xi\) simply from a suitable sequence of principal minors of the determinant \(|A_{ij}(\xi)|\).

To construct the form \Go{en-eq-609-5}{(5)} in practice we can start directly from the calculations on \Go{en-f-FR1-178}{pp. 178} ff. Equation \Go{en-eq-501-6}{(6)}, \Go{en-f-FR1-179}{p. 179}, holds for any root \(\alpha_k\) of equation \Go{en-eq-608-1}{(1)} and the corresponding \(\beta_k\),
\[\EqKey{en-eq-613-9}\beta_kf_i(\alpha_k)=c_{i0}f_0(\alpha_k)+c_{i1}f_1(\alpha_k)+\cdots+c_{i,n-1}f_{n-1}(\alpha_k)\tag{9}\]
where the \(c_{i0}\), \(c_{i1}\), \(\cdots\), \(c_{i,n-1}\) are linear expressions in the \(t\) defined by \Go{en-eq-501-5}{(5)} and \Go{en-eq-502-7}{(7)}, \Go{en-f-FR1-179}{p. 179}, as the case may be. Multiply equation \Go{en-eq-613-9}{(9)} by \(\alpha_k\) and on the right substitute for the products \(\alpha_kf_0(\alpha_k)\), \(\alpha_kf_1(\alpha_k)\), \(\cdots\) the differences given by \Go{en-eq-500-2}{(2)}, \Go{en-f-FR1-178}{p. 178}:
\[\begin{aligned}\alpha_k\beta_kf_i(\alpha_k)={}&c_{i0}f_1(\alpha_k)+c_{i1}f_2(\alpha_k)+\cdots+c_{i,n-2}f_{n-1}(\alpha_k)\\ &-a_1c_{i0}-a_2c_{i1}-\cdots-c_{i,n-2}a_{n-1}-c_{i,n-1}a_n.\end{aligned}\]
We now define \(n\) further linear expressions \(c_{i,-1}\) in the variables \(t\) by the equations
\[\EqKey{en-eq-613-10}\begin{gathered}a_0c_{i,-1}+a_1c_{i0}+a_2c_{i1}+\cdots+a_{n-1}c_{i,n-2}+a_nc_{i,n-1}=0,\\ i=0,\ 1,\ \cdots,\ n-1.\end{gathered}\tag{10}\]
Then the last equation reads more briefly
\[\EqKey{en-eq-613-11}\begin{aligned}\alpha_k\beta_kf_i(\alpha_k)={}&c_{i,-1}f_0(\alpha_k)+c_{i0}f_1(\alpha_k)\\ &+c_{i1}f_2(\alpha_k)+\cdots+c_{i,n-2}f_{n-1}(\alpha_k),\end{aligned}\tag{11}\]
since \(f_0(x)\) is constant and equal to \(a_0\). If, by the way, we substitute in \Go{en-eq-613-10}{(10)} for \(c_{i0}\), \(c_{i1}\), \(\cdots\), \(c_{i,n-1}\) the expressions \Go{en-eq-501-5}{(5)}, \Go{en-f-FR1-179}{p. 179}, and apply equations \Go{en-eq-500-3}{(3)}, \Go{en-f-FR1-178}{p. 178}, we find on canceling the factor \(a_0\) common to all the terms
\[c_{i,-1}=a_0t_{n+i}+a_1t_{n+i-1}+\cdots+a_{i-1}t_{n+1}+a_it_n\tag{12}\]
\NFolio{FR1}{220}an equation that fits in exactly with the structure of the system \Go{en-eq-501-5}{(5)}, \Go{en-f-FR1-179}{p. 179}. Using the \((i+1)\)th relation \Go{en-eq-500-3}{(3)}, \Go{en-f-FR1-178}{p. 178}, we may also write
\[\EqKey{en-eq-613-13}c_{i,-1}=-a_{i+1}t_{n-1}-a_{i+2}t_{n-2}-\cdots-a_nt_i\tag{13}\]
an expression for \(c_{i,-1}\) that fits in exactly with the system \Go{en-eq-502-7}{(7)}, \Go{en-f-FR1-179}{p. 179}.

We now subtract equation \Go{en-eq-613-9}{(9)} multiplied by \(\xi\) from equation \Go{en-eq-613-11}{(11)} and multiply the result by \(t_{n-i-1}\):
\[\begin{aligned}(\alpha_k-\xi)&\beta_kt_{n-i-1}f_i(\alpha_k)=\left((c_{i,-1}-c_{i0}\xi)f_0(\alpha_k)\right.\\ &\left.+(c_{i0}-c_{i1}\xi)f_1(\alpha_k)+\cdots+(c_{i,n-2}-c_{i,n-1}\xi)f_{n-1}(\alpha_k)\right)t_{n-i-1}.\end{aligned}\]
If here we sum over \(i\) from \(i=0\) to \(i=n-1\), we get \((\alpha_k-\xi)\beta_k^{2}\) on the left. If we then sum over \(k\) from \(k=1\) to \(k=n\), by \Go{en-eq-609-3}{(3)} we get the form \(F_\xi(t_0,\penalty300 t_1,\penalty300 \cdots,\penalty300 t_{n-1})\). On the right we may sum first over \(k\), using the formulas
\[\sum_{k=1}^{n}f_0(\alpha_k)=na_0,\quad \sum_{k=1}^{n}f_1(\alpha_k)=(n-1)a_1,\cdots,\quad \sum_{k=1}^{n}f_{n-1}(\alpha_k)=a_{n-1}\]
readily deduced from \Go{en-eq-315-9}{(9)}, \Go{en-f-FR1-102}{p. 102}. \emph{In this way we get for our quadratic form the representation}
\[\begin{gathered}F_\xi(t_0,t_1,\cdots,t_{n-1})=\sum_{i=0}^{n-1}\left(na_0(c_{i,-1}-c_{i0}\xi)\right.\\ \left.+(n-1)a_1(c_{i0}-c_{i1}\xi)+\cdots+a_{n-1}(c_{i,n-2}-c_{i,n-1}\xi)\right)t_{n-i-1},\end{gathered}\tag{14}\]
\emph{where the \(c\) are the linear expressions in the \(t\) given above.}

In the case \(n=3\) we read off from \Go{en-eq-613-13}{(13)} and from equations \Go{en-eq-501-5}{(5)} and \Go{en-eq-502-7}{(7)}, \Go{en-f-FR1-179}{p. 179}, the following values of the \(c\):
\[\begin{array}{lll}c_{0,-1}=-a_1t_2-a_2t_1-a_3t_0, & c_{1,-1}=-a_2t_2-a_3t_1, & c_{2,-1}=-a_3t_2,\\ c_{00}=a_0t_2, & c_{10}=-a_2t_1-a_3t_0, & c_{20}=-a_3t_1,\\ c_{01}=a_0t_1, & c_{11}=a_0t_2+a_1t_1, & c_{21}=-a_3t_0,\\ c_{02}=a_0t_0, & c_{12}=a_0t_1+a_1t_0, & c_{22}=a_0t_2+a_1t_1+a_2t_0.\end{array}\]
But the calculation of the coefficients \(A_{ij}\) gives
\[\left\{\begin{aligned}A_{00}&=-a_2a_3+(2a_1a_3-a_2^{2})\xi,\\ A_{11}&=-(3a_0a_3+a_1a_2)-2(a_1^{2}-a_0a_2)\xi,\\ A_{22}&=-a_0a_1-3a_0^{2}\xi,\\ A_{01}&=A_{10}=-2a_1a_3+(3a_0a_3-a_1a_2)\xi,\\ A_{02}&=A_{20}=-3a_0a_3-a_0a_2\xi,\\ A_{12}&=A_{21}=-2a_0a_2-2a_0a_1\xi.\end{aligned}\right.\tag{15}\]
We put \(a_0=1\) and choose the sequence of principal minors
\[1,\quad A_{22},\quad A_{11}A_{22}-A_{12}^{2},\quad -D\cdot f(\xi)\]
\NFolio{FR1}{221}where for the third term we find
\[\begin{gathered}A_{11}A_{22}-A_{12}^{2}\\ =(3a_1a_3+a_1^{2}a_2-4a_2^{2})+(2a_1^{3}-7a_1a_2+9a_3)\xi+(2a_1^{2}-6a_2)\xi^{2}\end{gathered}\]
To find at least the number of real roots, we take \(\omega\) a positive number so large that all real roots, if any, belong to the interval \((-\omega,+\omega)\) and that for \(\xi=\pm\omega\) the terms of highest degree in \(\xi\) determine the sign. Omitting positive factors, we then have the following two sequences:
\[\begin{array}{lllll}\xi=+\omega; & +1, & -1, & a_1^{2}-3a_2, & -D,\\ \xi=-\omega; & +1, & +1, & a_1^{2}-3a_2, & +D.\end{array}\]
Now for \(a_0=1\) we have [cf. \Go{en-eq-335-14}{(14)}, \Go{en-f-FR1-110}{p. 110}]
\[27D=4(a_1^{2}-3a_2)^{3}-(2a_1^{3}-9a_1a_2+27a_3)^{2}\]
so that for \(D>0\) we must also have \(a_1^{2}-3a_2>0\). Thus for \(D>0\) we see at once that \(N_{+\omega}=3\), \(N_{-\omega}=0\) and for \(D<0\), whether \(a_1^{2}-3a_2>0\), \(<0\) or \(=0\), that \(N_{+\omega}=2\), \(N_{-\omega}=1\). We thus come back to a theorem stated on \Go{en-f-FR1-187}{pp. 187} ff., according to which the sign of \(D\) alone decides the number of real roots.

\Head{\SecKey{2.2-s4}\HeadMark{2.2-h616}{§ 4. Hurwitz’s Theorems}§ 4. Hurwitz's Theorems.}
In another way \Sp{Hurwitz}\Fn{Cf. his paper ``Über die Bedingungen, unter welchen eine Gleichung nur Wurzeln mit negativen reellen Teilen besitzt''\Qm{17}. Math. Ann., vol. 46 (1895).}\Qt{17}{``On the conditions under which an equation has only roots with negative real parts''} connected the problem of counting the real roots of a real equation
\[f(x)=a_0x^{n}+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n=0\tag{1}\]
with the law of inertia of quadratic forms.

Let \(g(x)\) be a second real function, say of degree \(l\), whose precise choice we reserve for later. Following formula \Go{en-eq-116-1}{(1)}, \Go{en-f-FR1-34}{p. 34}, let us expand the quotient of \(g(x)\) and \(f(x)\) in descending powers of \(x\):
\[\EqKey{en-eq-618-2}\frac{g(x)}{f(x)}=c_{-l+n}x^{l-n}+\cdots+c_{-1}x+c_0+c_1x^{-1}+\cdots+c_\nu x^{-\nu}+\frac{h(x)}{x^{\nu}f(x)}.\tag{2}\]
The function \(h(x)\) is of degree at most \((n-1)\), and by \Go{en-f-FR1-34}{pp. 34} ff. the very fact that the last term is the product of \(x^{-\nu}\) and a proper rational fraction uniquely determines the coefficients \(c\). We may choose the integer \(\nu\) as we please.

Let further
\[\varphi(x)=t_0+t_1x+t_2x^{2}+\cdots+t_{m-1}x^{m-1}\tag{3}\]
\NFolio{FR1}{222}be a polynomial of degree \((m-1)\), where \(m\geqq n\) and the coefficients \(t\) are real indeterminate quantities that are later to serve as the arguments of certain quadratic forms. To get these forms we multiply the quotient on the left in \Go{en-eq-618-2}{(2)} by the square of the function \(\varphi(x)\),
\[\EqKey{en-eq-619-4}\frac{g(x)\varphi(x)^{2}}{f(x)}=\frac{g(x)}{f(x)}\sum_{i,j}t_it_jx^{i+j},\quad i,j=0,\ 1,\ 2,\ \cdots,\ m-1\tag{4}\]
and on substituting the expansion \Go{en-eq-618-2}{(2)} we have for the rational function \Go{en-eq-619-4}{(4)} the representation
\[\EqKey{en-eq-619-5}\frac{g(x)\varphi(x)^{2}}{f(x)}=\left(\sum_{k=-l+n}^{\nu}c_kx^{-k}\right)\left(\sum_{i,j}t_it_jx^{i+j}\right)+\frac{h(x)\varphi(x)^{2}}{x^{\nu}f(x)}.\tag{5}\]
We again expand the rational function in the last term in descending powers of \(x\),
\[\EqKey{en-eq-619-6}\frac{h(x)\varphi(x)^{2}}{x^{\nu}f(x)}=c_{-2m+\nu+3}'x^{2m-\nu-3}+\cdots+c_\mu' x^{-\mu}+\frac{h_1(x)}{x^{\mu}f(x)}.\tag{6}\]
But the product of the two sums in \Go{en-eq-619-5}{(5)} gives
\[\EqKey{en-eq-619-7}\begin{gathered}\sum_{k=-l+n}^{\nu}\left(\sum_{i,j}c_kt_it_jx^{i+j-k}\right)=\sum_{\lambda}F_\lambda x^{-\lambda},\\ \lambda=-l-2m+n+2,\ \cdots,\ \nu-1,\ \nu,\end{gathered}\tag{7}\]
where on the right we have arranged the terms in descending powers of \(x\) and the coefficient \(F_\lambda\) stands for the following quadratic form:
\[F_\lambda(t_0,t_1,\cdots,t_{m-1})=\sum_{i,j}c_{i+j+\lambda}t_it_j,\quad i,j=0,\ 1,\ 2,\ \cdots,\ m-1.\tag{8}\]

We get the expansion of the rational function \Go{en-eq-619-5}{(5)} by adding the expansions \Go{en-eq-619-7}{(7)} and \Go{en-eq-619-6}{(6)}. We are still free to choose the positive number \(\nu\). If we take \(\nu>2m-3\), all the exponents on the right of \Go{en-eq-619-6}{(6)} turn out negative. We can even choose \(\nu\) so large \emph{that all the terms with negative exponents that we will have occasion to use below in the expansion}
\[\EqKey{en-eq-620-9}\begin{aligned}\frac{g(x)\varphi(x)^{2}}{f(x)}=\cdots&+F_{-1}x+F_0+F_1x^{-1}\\ &+F_2x^{-2}+\cdots+c_\mu' x^{-\mu}+\frac{h_1(x)}{x^{\mu}f(x)}\end{aligned}\tag{9}\]
\emph{come from the expansion \Go{en-eq-619-7}{(7)} alone.} This representation of the rational function on the left is then uniquely determined, since in the last term we have the product of \(x^{-\mu}\) and a proper rational fraction. Incidentally we will later use the form \(F_1\) almost exclusively.

\NFolio{FR1}{223}Before going into the forms \(F\) more closely we must insert a short digression. We assume \(m>n\) and divide \(\varphi(x)\) by \(f(x)\). Let the remainder of the division be
\[\psi(x)=t_0'+t_1'x+t_2'x^{2}+\cdots+t_{n-1}'x^{n-1}\tag{10}\]
Then the coefficients \(t_0'\), \(t_1'\), \(\cdots\), \(t_{n-1}'\) are homogeneous linear expressions
\[\EqKey{en-eq-621-11}\left\{\begin{aligned}t_0'&=\alpha_{00}t_0+\alpha_{01}t_1+\alpha_{02}t_2+\cdots+\alpha_{0,m-1}t_{m-1},\\ \hdotsfor{2}\\ t_{n-1}'&=\alpha_{n-1,0}t_0+\alpha_{n-1,1}t_1+\cdots+\alpha_{n-1,m-1}t_{m-1}\end{aligned}\right.\tag{11}\]
in the \(t\) whose coefficients are built up from \(a_0\), \(a_1\), \(\cdots\), \(a_n\). They cannot all vanish identically in the \(a\), since otherwise \(\varphi(x)\) would be divisible by \(f(x)\) for arbitrary choices of the \(t\). Thus the rank \(r\) of the matrix of the \(\alpha\) lies in the interval \(0<r\leqq n\). We pick out \(r\) linearly independent equations \Go{en-eq-621-11}{(11)} and give them the form
\[\EqKey{en-eq-621-12}\left\{\begin{aligned}t_0''&=\beta_{00}t_0+\beta_{01}t_1+\beta_{02}t_2+\cdots+\beta_{0,m-1}t_{m-1},\\ \hdotsfor{2}\\ t_{r-1}''&=\beta_{r-1,0}t_0+\beta_{r-1,1}t_1+\cdots+\beta_{r-1,m-1}t_{m-1}\end{aligned}\right.\tag{12}\]
Thus \(t_0''\), \(\cdots\), \(t_{r-1}''\) are certain \(r\) of the quantities \(t'\), while the remaining quantities \(t'\) can be expressed linearly and homogeneously in these \(t_0''\), \(\cdots\), \(t_{r-1}''\). Now add at once \((m-r)\) further equations
\[\EqKey{en-eq-621-13}\left\{\begin{aligned}t_r''&=\beta_{r0}t_0+\beta_{r1}t_1+\beta_{r2}t_2+\cdots+\beta_{r,m-1}t_{m-1},\\ \hdotsfor{2}\\ t_{m-1}''&=\beta_{m-1,0}t_0+\beta_{m-1,1}t_1+\cdots+\beta_{m-1,m-1}t_{m-1}\end{aligned}\right.\tag{13}\]
where we can choose the new \(\beta\) so that \Go{en-eq-621-12}{(12)} and \Go{en-eq-621-13}{(13)} give a nonsingular substitution.

Since now \(\left(\varphi(x)-\psi(x)\right)\) has the divisor \(f(x)\), the difference of the two rational functions
\[\frac{g(x)\varphi(x)^{2}}{f(x)},\quad \frac{g(x)\psi(x)^{2}}{f(x)}\tag{14}\]
is a polynomial. Thus in the expansion of the second function corresponding to formula \Go{en-eq-620-9}{(9)} we will again get for the powers of \(x\) with negative exponents the coefficients of the expansion \Go{en-eq-620-9}{(9)}. But when we carry out this expansion directly, the coefficients in question take the form of quadratic forms
\[\EqKey{en-eq-622-15}\overline{F}_\lambda(t_0'',t_1'',\cdots,t_{r-1}''),\quad \lambda=1,\ 2,\ \cdots\tag{15}\]
in \(t_0''\), \(t_1''\), \(\cdots\), \(t_{r-1}''\). Thus the substitution inverse to the nonsingular substitution \Go{en-eq-621-12}{(12)}, \Go{en-eq-621-13}{(13)} takes the forms \(F_\lambda(t_0,\penalty300 t_1,\penalty300 \cdots,\penalty300 t_{m-1})\) into the transformed forms \Go{en-eq-622-15}{(15)}, which now depend on only \(r\) variables. By a theorem stated on \Go{en-f-FR1-154}{p. 154} it follows \emph{that in the case \(m>n\)} \NFolio{FR1}{224}\emph{the rank of the quadratic forms \(F_\lambda(t_0,\penalty300 t_1,\penalty300 \cdots,\penalty300 t_{m-1})\) falls short of the number \(m\) of variables and is in fact \(\leqq n\).}

Let us now put in particular \(m=n\). We then have to note as a simple consequence of the last theorem: \emph{If the two functions \(f(x)\) and \(g(x)\) are not coprime, the rank of the quadratic forms \(F_\lambda(t_0,\penalty300 t_1,\penalty300 \cdots,\penalty300 t_{n-1})\) falls below the number \(n\) of variables \(t\).} For suppose that when we cancel the greatest common divisor of \(f(x)\) and \(g(x)\) on the left of \Go{en-eq-620-9}{(9)}, the denominator drops to degree \(n_0\), while the degree \((n-1)\) of \(\varphi(x)\) stays as it was. The assertion then follows simply from the last theorem. Thus if the forms \(F_\lambda(t_0,\penalty300 t_1,\penalty300 \cdots,\penalty300 t_{n-1})\) are to have rank \(n\), we can admit only functions \(g(x)\) coprime to \(f(x)\).

We have further the following theorem: \emph{The forms \(F_1\), \(F_2\), \(\cdots\) can be definite only if the function \(f(x)\) has only simple roots.} For if \(f(x)\) has at least one real double root or a pair of complex double roots, we write
\[f(x)=f_0(x)^{2}\cdot f_1(x)\]
where \(f_0(x)\) is a real function of the first or second degree. Now put \(\varphi(x)=f_0(x)\cdot f_1(x)\). We have thus determined a particular system of values \(t_0\), \(t_1\), \(\cdots\), \(t_{n-1}\), not all vanishing, for which \(\varphi(x)^{2}\) is divisible by \(f(x)\) without remainder. In the expansion \Go{en-eq-620-9}{(9)} no powers of \(x\) with negative exponents occur at all, so that for the \(t\) in question all the forms \(F_1\), \(F_2\), \(\cdots\) have the value \(0\). Thus they are indeed indefinite.

What underlies our next development is the fact that we can produce the expansion \Go{en-eq-620-9}{(9)} in descending powers of \(x\) in yet another way. We suppose \(f(x)\) has no multiple roots and denote its roots by \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\). The partial fraction formula \Go{en-eq-112-9}{(9)}, \Go{en-f-FR1-33}{p. 33}, then gives
\[\EqKey{en-eq-625-16}\frac{g(x)\varphi(x)^{2}}{f(x)}=G(x)+\sum_{k=1}^{n}\frac{g(\alpha_k)\varphi(\alpha_k)^{2}}{(x-\alpha_k)f'(\alpha_k)}\tag{16}\]
where \(G(x)\) is a polynomial in \(x\). For \((x-\alpha_k)^{-1}\) we have by \Go{en-eq-119-4}{(4)}, \Go{en-f-FR1-35}{p. 35}, the expansion
\[\frac{1}{x-\alpha_k}=\frac{1}{x}+\frac{\alpha_k}{x^{2}}+\frac{\alpha_k^{2}}{x^{3}}+\cdots+\frac{\alpha_k^{\nu-1}}{x^{\nu}}+\frac{1}{x^{\nu}}\cdot\frac{\alpha_k^{\nu}}{x-\alpha_k}\]
Substituting this in \Go{en-eq-625-16}{(16)}, we get the second form of the expansion \Go{en-eq-620-9}{(9)} that we wanted. We find the following new representation of the forms \(F_1\), \(F_2\), \(\cdots\):
\[\begin{aligned}F_\lambda(t_0,t_1,\cdots,t_{n-1})=\sum_{k=1}^{n}\frac{\alpha_k^{\lambda-1}g(\alpha_k)}{f'(\alpha_k)}&(t_0+\alpha_kt_1+\alpha_k^{2}t_2+\cdots\\ &+\alpha_k^{n-1}t_{n-1})^{2}.\end{aligned}\tag{17}\]

Let us take in particular \(\lambda=1\) and write simply \(F\) for \(F_1\). We use the inverse of the nonsingular substitution
\[\tau_k=t_0+\alpha_kt_1+\alpha_k^{2}t_2+\cdots+\alpha_k^{n-1}t_{n-1},\quad k=1,\ 2,\ \cdots,\ n.\tag{18}\]
\NFolio{FR1}{225}This inverse is therefore itself nonsingular and transforms the form into a sum of \(n\) square terms
\[\EqKey{en-eq-626-19}F(t_0,t_1,\cdots,t_{n-1})=\frac{g(\alpha_1)}{f'(\alpha_1)}\tau_1^{2}+\frac{g(\alpha_2)}{f'(\alpha_2)}\tau_2^{2}+\cdots+\frac{g(\alpha_n)}{f'(\alpha_n)}\tau_n^{2}.\tag{19}\]
The \(i\)th term on the right drops out only if \(\alpha_i\) is also a root of \(g(x)\). Thus the form \(F\) has rank \(r\) if \(f(x)\) and \(g(x)\) have in all \((n-r)\) roots in common. If \(\alpha_k\) is a real root that does not also satisfy \(g(x)=0\), the \(k\)th term is real and has the sign \(\operatorname{sgn}\left(f'(\alpha_k)g(\alpha_k)\right)\). If \(\alpha_l\), \(\alpha_m\) are a pair of complex roots that do not also satisfy \(g(x)=0\), we can convert (cf. \Go{en-f-FR1-190}{p. 190}) the sum of the \(l\)th and \(m\)th terms in \Go{en-eq-626-19}{(19)} into a sum of two real square terms of opposite signs. Here again the positive square term does not drop out, since even in the new shape of the form the total number of square terms remains \(r\). This proves the following theorem: \emph{The rank of the form \Go{en-eq-626-19}{(19)} equals \(n\) if \(f(x)\) and \(g(x)\) are coprime, and in general equals \(r\) if \(f(x)\) and \(g(x)\) have in all \((n-r)\) roots in common. The number \(\nu\) of negative terms in the canonical form equals the number of pairs of complex roots of \(f(x)\) that do not satisfy \(g(x)=0\) plus the number of real roots \(\alpha\) of \(f(x)\) for which \(g(\alpha)\neq 0\) and \(\operatorname{sgn}\left(f'(\alpha)g(\alpha)\right)=-\). The number \((r-\nu)\) of positive terms in the canonical form equals the number of pairs of complex roots of \(f(x)\) that do not satisfy \(g(x)=0\) plus the number of real roots \(\alpha\) of \(f(x)\) with \(g(\alpha)\neq 0\) and \(\operatorname{sgn}\left(f'(\alpha)g(\alpha)\right)=+\).}

Now let \(g(x)\) in particular be of degree \((n-1)\) and coprime to \(f(x)\). Then the quadratic form \Go{en-eq-626-19}{(19)} has rank \(n\). If this form is to be definite as well, there can be no complex roots of \(f(x)\). The \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\), which we take to be distinct throughout, must all be real. But for a definite form \Go{en-eq-626-19}{(19)} we require in addition that the signs \(\operatorname{sgn}\left(f'(\alpha)g(\alpha)\right)\) agree for all \(n\) roots. Since now at two successive roots \(\alpha_i\) and \(\alpha_k\) we have
\[\operatorname{sgn}\left(f'(\alpha_i)\right)=-\operatorname{sgn}\left(f'(\alpha_k)\right)\]
(\Go{en-f-FR1-204}{p. 204}), we must also have
\[\operatorname{sgn}\left(g(\alpha_i)\right)=-\operatorname{sgn}\left(g(\alpha_k)\right)\]
Accordingly an odd number of roots of the function \(g(x)\) lie between \(\alpha_i\) and \(\alpha_k\). But \(g(x)\) was to be of degree \((n-1)\), so that \(g(x)\) too must have only real simple roots, one between every two successive roots \(\alpha_i\), \(\alpha_k\). The conditions we have named are then also sufficient for a definite form \Go{en-eq-626-19}{(19)}. We imagine the function \(g(x)\) so chosen, by a change of sign if necessary, that in \(f(x)\) and \(g(x)\) the leading coefficients have the same sign. Then for the greatest root \(\alpha\), and hence for all of them, \(\operatorname{sgn}\left(f'(\alpha)g(\alpha)\right)=+\). The quadratic form \Go{en-eq-626-19}{(19)} is then a ``positive'' one (cf. \Go{en-f-FR1-158}{p. 158}). Conversely, in this case all the roots \(\alpha\) \NFolio{FR1}{226}are real and so are all \((n-1)\) roots of \(g(x)\), one in each of the \((n-1)\) intervals between the roots \(\alpha\).

We can now decide directly from the discriminant
\[D=\begin{vmatrix}c_1, & c_2, & \cdots, & c_n\\ c_2, & c_3, & \cdots, & c_{n+1}\\ \hdotsfor{4}\\ c_n, & c_{n+1}, & \cdots, & c_{2n-1}\end{vmatrix}\tag{20}\]
by the theorems on \Go{en-f-FR1-160}{pp. 160} ff. whether these statements hold. For this purpose we form as on \Go{en-f-FR1-76}{p. 76} a sequence of principal minors of \(D\),
\[\EqKey{en-eq-628-21}M^{(0)}=1,\ M^{(1)},\ M^{(2)},\ \cdots,\ M^{(n)}=D\tag{21}\]
and reach the following result: \emph{If the sign of the leading term of the function \(g(x)\) of degree \((n-1)\) is the same as \(\operatorname{sgn}(a_0)\), then for all the roots of \(f(x)\) to be real and distinct and for a single root of \(g(x)\) to lie between each two successive ones, it is sufficient and necessary that the sequence of principal minors \Go{en-eq-628-21}{(21)} have all its terms positive.} For indeed under this condition we have a positive form \(F(t_0,\cdots,t_{n-1})\) of rank \(n\). Thus \(f(x)\) has no multiple roots and no complex roots, \(g(x)\) is coprime to \(f(x)\), etc.

If in particular we put \(g(x)=f'(x)\), \(g(x)\) is of degree \((n-1)\) and the leading coefficient of \(g(x)\) has the sign \(\operatorname{sgn}(a_0)\). But then we have
\[\frac{g(x)}{f(x)}=\sum_{k=1}^{n}\frac{1}{x-\alpha_k}=\frac{p_0}{x}+\frac{p_1}{x^{2}}+\frac{p_2}{x^{3}}+\cdots+\frac{p_{\nu-1}}{x^{\nu}}+\frac{1}{x^{\nu}}\sum_{k=1}^{n}\frac{\alpha_k^{\nu}}{x-\alpha_k}\]
where the \(p\) are the power sums of the roots of \(f(x)\) (cf. \Go{en-f-FR1-35}{p. 35}). The discriminant \(D\) of the quadratic form \(F(t_0,\penalty300 t_1,\penalty300 \cdots,\penalty300 t_{n-1})\) is now
\[\EqKey{en-eq-629-22}D=\begin{vmatrix}p_0, & p_1, & \cdots, & p_{n-1}\\ p_1, & p_2, & \cdots, & p_n\\ \hdotsfor{4}\\ p_{n-1}, & p_n, & \cdots, & p_{2n-2}\end{vmatrix}\tag{22}\]
and by \Go{en-eq-331-4}{(4)} and \Go{en-eq-335-12}{(12)}, \Go{en-f-FR1-109}{pp. 109} ff., it turns out incidentally to equal the discriminant of \(f(x)\). Here we have the theorem: \emph{For \(f(x)\) to have real and distinct roots only, it is sufficient and necessary that a sequence of principal minors \Go{en-eq-628-21}{(21)} of determinant \Go{en-eq-629-22}{(22)} consist entirely of positive terms.} By Rolle's theorem the roots of \(f'(x)\) are then likewise simple and lie in the \((n-1)\) intervals formed by the roots of \(f(x)\) (cf. \Go{en-f-FR1-204}{pp. 204} ff.).

\Head{\SecKey{2.2-s5}\HeadMark{2.2-h630}{§ 5. Kronecker’s Theorem}§ 5. Kronecker's Theorem.}
We can generalize the problem of counting the roots of a real equation \(f(x)=0\) in a given interval of the real axis and ask, for any equation \(f(z)=0\) with real or complex coefficients, how many roots lie in a given \NFolio{FR1}{227}region of the plane of the complex variable \(z\). A theory of \Sp{Kronecker} solves this problem. It centers on the concept of the \emph{``characteristic''} of a system of \((n+1)\) functions of \(n\) variables\Fn{Cf. the two papers by \Sp{Kronecker}, ``Über Systeme von Funktionen mehrerer Variablen,''\Qm{18} in the Berliner Monatsberichte for 1869.}\Qt{18}{``On systems of functions of several variables''}. For our present purpose we need only consider the case \(n=2\).

We put \(z=x+iy\) and take \(\varphi(x,y)\), \(\psi(x,y)\), \(\chi(x,y)\) to be three real functions of the real variables \(x\), \(y\), single-valued and continuous, together with their first partial derivatives \(\varphi_x'\), \(\varphi_y'\), \(\psi_x'\), \(\cdots\), \(\chi_y'\), for all finite \(x\), \(y\). Let the equations
\[\varphi(x,y)=0,\quad \psi(x,y)=0,\quad \chi(x,y)=0\tag{1}\]
represent three curves \(k_\varphi\), \(k_\psi\), \(k_\chi\) lying entirely in the finite part of the plane\Fn{We will easily remove this restriction below.}, and let the corresponding function take values of opposite signs on the two sides of each curve. Each curve divides the plane into two or more pieces. We collect the pieces in which \(\varphi\) is positive into a region \(\Phi_+\) and the rest into a region \(\Phi_-\), and we use the symbols \(\Psi_+\), \(\Psi_-\) and \(X_+\), \(X_-\) in the corresponding sense. We give each curve a definite sense of direction, so that as we follow the curve in the sense prescribed once and for all, the region with the negative subscript always lies on our left. Even when multiple points occur, there is then never any doubt which way to follow any piece of a curve. No curve is to pass through a multiple point of another, and there is to be no point through which all three curves pass.

\Figs{\OneFig{FR1_227.2}{2}}
\Go{en-fig-FR1_227.2}{Fig. 2} shows a small piece of the curve \(k_\varphi\) with the tangent \(t\) and the normal \(n\) at a point \(P\). Let us reckon the arc length \(s\) as increasing in the prescribed direction along the curve. Let the tangent, taken in the same direction, make the angle \(\alpha\) with the positive \(x\)-axis. Then the normal pointing toward \(\Phi_+\) makes the angle \(\alpha-\frac{\pi}{2}\) with the positive \(x\)-axis. If we trace out an element of arc \(ds\) from \(P\) in the direction of the curve \(k_\varphi\), we have for the differentials of the coordinates and the total differential \(d\varphi\) of \(\varphi(x,y)\)
\[\frac{dx}{ds}=\cos\alpha,\quad \frac{dy}{ds}=\sin\alpha,\quad d\varphi=\varphi_x'dx+\varphi_y'dy=0.\tag{2}\]
This gives
\[\cos\alpha:\sin\alpha=-\varphi_y':\varphi_x'\tag{3}\]
\NFolio{FR1}{228}and hence, taking the square root positive,
\[\EqKey{en-eq-634-4}\frac{dx}{ds}=\cos\alpha=\mp\frac{\varphi_y'}{\sqrt{\varphi_x'^{2}+\varphi_y'^{2}}},\quad \frac{dy}{ds}=\sin\alpha=\pm\frac{\varphi_x'}{\sqrt{\varphi_x'^{2}+\varphi_y'^{2}}}.\tag{4}\]
To determine the sign, we lay off a differential \(dn\) from the point \(P\) along the normal \(n\) toward \(\Phi_+\), that is, in the direction of increasing values of \(\varphi(x,y)\), and let \(dx'\), \(dy'\) be the corresponding differentials of the coordinates. Then we have
\[\frac{dx'}{dn}=\sin\alpha,\quad \frac{dy'}{dn}=-\cos\alpha,\quad d\varphi=\varphi_x'dx'+\varphi_y'dy'>0\]
and hence, since \(dn>0\),
\[\varphi_x'\cdot\sin\alpha-\varphi_y'\cos\alpha>0.\]
Substituting the expressions \Go{en-eq-634-4}{(4)} for \(\sin\alpha\) and \(\cos\alpha\) and bearing in mind that the square root is positive, we find
\[\pm(\varphi_x'^{2}+\varphi_y'^{2})>0.\]
Thus the upper signs hold, and we have
\[\EqKey{en-eq-634-5}\frac{dx}{ds}=-\frac{\varphi_y'}{\sqrt{\varphi_x'^{2}+\varphi_y'^{2}}},\quad \frac{dy}{ds}=\frac{\varphi_x'}{\sqrt{\varphi_x'^{2}+\varphi_y'^{2}}}.\tag{5}\]

We assume that the Jacobian of the two functions \(\varphi(x,y)\), \(\psi(x,y)\), which we will denote by \([\varphi,\psi]\),
\[[\varphi,\psi]=\varphi_x'\psi_y'-\varphi_y'\psi_x'\tag{6}\]
vanishes at none of the points of intersection of the two curves \(k_\varphi\), \(k_\psi\)\Fn{Since we have already stipulated that neither curve is to pass through any multiple point of the other, we should need to require in addition only that the two curves be nowhere tangent to one another. The curves we will actually use below satisfy the requirement in the text.}, and that the same holds for the Jacobians \([\psi,\chi]\) and \([\chi,\varphi]\) and their respective pairs of curves. To be precise about our use of the symbol \(\operatorname{sgn}\), we put \(\operatorname{sgn}(a)=\pm 1\) according as the real number \(a\), different from \(0\), is positive or negative.

If we now follow \(k_\varphi\) in the prescribed direction, we have, by \Go{en-eq-634-5}{(5)}, at each intersection with \(k_\psi\)
\[d\psi=\psi_x'dx+\psi_y'dy=[\varphi,\psi]\frac{ds}{\sqrt{\varphi_x'^{2}+\varphi_y'^{2}}}\]
and hence
\[\operatorname{sgn}(d\psi)=\operatorname{sgn}([\varphi,\psi])\tag{7}\]
so that we pass there from the region \(\Psi_-\) to \(\Psi_+\) or from \(\Psi_+\) to \(\Psi_-\) according as \(\operatorname{sgn}([\varphi,\psi])\) is \(+1\) or \(-1\). As we follow \(k_\varphi\), a point of intersection with \(\operatorname{sgn}([\varphi,\psi])=+1\) \NFolio{FR1}{229}is always followed by one with \(\operatorname{sgn}([\varphi,\psi])=-1\), and conversely. On any closed circuit we make along \(k_\varphi\) we must plainly have
\[\EqKey{en-eq-636-8}\sum\operatorname{sgn}([\varphi,\psi])=0,\tag{8}\]
where the sum extends over the intersections with \(k_\psi\) through which we pass. For if, say, we start from a point of \(\Psi_+\), we end up again at a point of this region. A single traversal of the whole of \(k_\varphi\) consists of a number of such closed circuits\Fn{\(k_\varphi\) divides the plane into a number of regions. The circuit of each region plainly consists of a number of closed circuits. If we go around all these regions, we have traversed the whole of \(k_\varphi\) exactly twice.}. Thus equation \Go{en-eq-636-8}{(8)} holds also for a traversal of the whole of \(k_\varphi\). In the end, incidentally, the theorem concerns only the points of intersection of \(k_\varphi\) and \(k_\psi\) and no longer has anything to do with traversing the curve \(k_\varphi\): \emph{The sum of all the signs \(\operatorname{sgn}([\varphi,\psi])\) taken over all the points of intersection of \(k_\varphi\) and \(k_\psi\) vanishes.} Let us express the theorem by the equation
\[\EqKey{en-eq-636-9}\sum_{\varphi,\psi}\operatorname{sgn}([\varphi,\psi])=0.\tag{9}\]

We will call the curve of the equation \(\psi\cdot\chi=0\), made up of \(k_\psi\) and \(k_\chi\) together, simply \(k_{\psi\chi}\). We calculate the Jacobian of \(\varphi\) and \(\psi\cdot\chi\) as follows.
\[[\varphi,\psi\chi]=[\varphi,\psi]\chi-[\chi,\varphi]\psi.\tag{10}\]
Again it vanishes at none of the intersections of the two curves \(k_\varphi\) and \(k_{\psi\chi}\). For at a point, say, where \(k_\varphi\) intersects the component \(k_\psi\) of \(k_{\psi\chi}\) we have
\[\psi=0,\quad \chi\neq 0,\quad [\varphi,\psi]\neq 0.\]
It is also clear at once that the pair \(k_\varphi\), \(k_{\psi\chi}\) satisfies the assumptions we made above for the pair of curves \(k_\varphi\), \(k_\psi\). Thus by theorem \Go{en-eq-636-9}{(9)} we have for all the intersections of \(k_\varphi\) with \(k_{\psi\chi}\) the equation
\[\EqKey{en-eq-637-11}\sum_{\varphi,\psi\chi}\operatorname{sgn}([\varphi,\psi\chi])=\sum_{\varphi,\psi\chi}\operatorname{sgn}([\varphi,\psi]\chi-[\chi,\varphi]\psi)=0.\tag{11}\]

These points comprise the set of intersections of \(k_\varphi\) and \(k_\psi\) and the set of intersections of \(k_\varphi\) and \(k_\chi\). Since \(\psi\) vanishes at the points of the first set and \(\chi\) at those of the second, \Go{en-eq-637-11}{(11)} gives
\[\sum_{\varphi,\psi}\operatorname{sgn}([\varphi,\psi]\chi)=\sum_{\chi,\varphi}\operatorname{sgn}([\chi,\varphi]\psi)\tag{12}\]
\NFolio{FR1}{230}where the sums again extend over the intersections of the curves whose corresponding functions we have written below the summation signs. Since in much the same way we arrive at the equation
\[\sum_{\chi,\varphi}\operatorname{sgn}([\chi,\varphi]\psi)=\sum_{\psi,\chi}\operatorname{sgn}([\psi,\chi]\varphi),\]
we have the equality
\[\EqKey{en-eq-638-13}\sum_{\varphi,\psi}\operatorname{sgn}([\varphi,\psi]\chi)=\sum_{\chi,\varphi}\operatorname{sgn}([\chi,\varphi]\psi)=\sum_{\psi,\chi}\operatorname{sgn}([\psi,\chi]\varphi).\tag{13}\]

To put this result, which is fundamental to our discussion, in a simple form, divide the set of intersections of \(k_\varphi\) and \(k_\psi\) to which the first sum refers once more into two subsets according as the points belong to the domain \(X_+\) or \(X_-\). We can then split up the first sum in \Go{en-eq-638-13}{(13)} accordingly, as follows.
\[\sum_{\varphi,\psi}\operatorname{sgn}([\varphi,\psi]\chi)=\sum_{\varphi,\psi}^{\chi>0}\operatorname{sgn}([\varphi,\psi])-\sum_{\varphi,\psi}^{\chi<0}\operatorname{sgn}([\varphi,\psi])\tag{14}\]
The two terms on the right thus refer to the domains with \(\chi>0\) and \(\chi<0\), respectively. But by \Go{en-eq-636-9}{(9)} we have the equation
\[\sum_{\varphi,\psi}^{\chi>0}\operatorname{sgn}([\varphi,\psi])+\sum_{\varphi,\psi}^{\chi<0}\operatorname{sgn}([\varphi,\psi])=0\]
and so arrive at a further fundamental equation
\[\sum_{\varphi,\psi}\operatorname{sgn}([\varphi,\psi]\chi)=2\sum_{\varphi,\psi}^{\chi>0}\operatorname{sgn}([\varphi,\psi])=-2\sum_{\varphi,\psi}^{\chi<0}\operatorname{sgn}([\varphi,\psi])\tag{15}\]

It shows \emph{that the number we have expressed in three ways in \Go{en-eq-638-13}{(13)} is always even.} The negative of half this number is what \Sp{Kronecker} calls the \emph{``characteristic'' of the system of functions \(\varphi\), \(\psi\), \(\chi\).} We will denote this number by \(K(\varphi,\psi,\chi)\) or simply by \(K\). We will then give the name of \Sp{Kronecker}'s theorem to the fact \emph{that the characteristic \(K(\varphi,\psi,\chi)\) always comes out to the same numerical value, whichever of the following nine rules}
\[-2K=\sum_{\varphi,\psi}\operatorname{sgn}([\varphi,\psi]\chi)=\sum_{\chi,\varphi}\operatorname{sgn}([\chi,\varphi]\psi)=\sum_{\psi,\chi}\operatorname{sgn}([\psi,\chi]\varphi)\tag{16}\]
\[\EqKey{en-eq-640-17}\left\{\begin{aligned}+K&=\sum_{\varphi,\psi}^{\chi<0}\operatorname{sgn}([\varphi,\psi])=\sum_{\psi,\chi}^{\varphi<0}\operatorname{sgn}([\psi,\chi])=\sum_{\chi,\varphi}^{\psi<0}\operatorname{sgn}([\chi,\varphi]),\\ -K&=\sum_{\varphi,\psi}^{\chi>0}\operatorname{sgn}([\varphi,\psi])=\sum_{\psi,\chi}^{\varphi>0}\operatorname{sgn}([\psi,\chi])=\sum_{\chi,\varphi}^{\psi>0}\operatorname{sgn}([\chi,\varphi])\end{aligned}\right.\tag{17}\]
\emph{we may use to calculate it.}

Kronecker's theorem reveals a law governing the relative positions of the three curves. For example, by the first rule \Go{en-eq-640-17}{(17)} we can define the characteristic as follows. \(K\) is the number of ``points of entry'' \NFolio{FR1}{231}of the curve \(k_\varphi\) into the domain \(\Psi_+\) that lie in the region \(X_-\), less the number of ``points of exit'' from the domain \(\Psi_+\). By Kronecker's theorem this difference is then equal, for example, to the number of points in the domain \(\Psi_-\) at which the curve \(k_\chi\) enters the region \(\Phi_+\), less the number of points in \(\Psi_-\) at which \(k_\chi\) leaves \(\Phi_+\).

Our use here of the analytical device of Jacobians is quite incidental. Their signs merely tell us whether the points in question are points where our curves enter or leave regions. The particular analytical nature of the functions \(\varphi\), \(\psi\), \(\chi\) plays no part in Kronecker's theorem. The theorem concerns solely the ``relative positions'' of three curves made up entirely of closed paths. We may accordingly subject the curves to any continuous changes we please, provided only that the curves neither lose nor gain points of intersection with one another and that each point of intersection stays in the domains to which it originally belonged.

Finally we can even dispense with the restrictive assumption that none of the three curves is to run out to infinity. In fact, with the applications we are about to make in view, we will allow \(k_\varphi\) and \(k_\psi\) to run out to infinity. Following the practice of the theory of functions, we speak of \emph{one} point \(\infty\) of the \(z\)-plane, which, say, \(\lambda\) pieces of the region \(\Phi_+\) approach, with just as many pieces of \(\Phi_-\) interspersed between them. The curve \(k_\varphi\) then runs out to infinity in \(2\lambda\) branches, any two consecutive ones bounding a piece of \(\Phi_+\) or \(\Phi_-\). Now imagine a circle drawn about the origin of the \(z\)-plane, large enough to enclose the curve \(k_\chi\), which lies entirely in the finite part of the plane, and likewise all the finite points of intersection of \(k_\varphi\) and \(k_\psi\). Then only the \(2\lambda\) branches of \(k_\varphi\) and, if there are any, the \(2\mu\) branches of \(k_\psi\) will extend outside the circle\Fn{See the example we will discuss in the next section.}. Let us now take the curve \(k_\varphi\) first. Let us add to the curve \(k_\varphi\) the \(\lambda\) arcs of this circle belonging, say, to the pieces of \(\Phi_-\), and remove in exchange all the branches outside the circle. In this way we have a curve \(k_\varphi\) that lies entirely in the finite part of the plane and is again closed. If \(k_\psi\) too runs out to infinity, let us do exactly the same with this curve. Here it is convenient to use a circle enclosing the one just used. Kronecker's theorem now applies to the system of curves so modified.

\Head{\SecKey{2.2-s6}\HeadMark{2.2-h644}{§ 6. Counting the Complex Roots in a Region}§ 6. Counting the Complex Roots in a Region.}
We can now use Kronecker's theorem to deal with the problem of counting the roots of an algebraic equation \(f(z)=0\) of degree \(n\). Let the coefficients of \(f(z)\) be arbitrary complex \NFolio{FR1}{232}numbers, and put the coefficient \(a_0\) of the leading term equal to \(1\). We suppose we have so prepared \(f(z)\) that this function is coprime to its derivative \(f'(z)\) and thus the equation \(f(z)=0\) has only simple roots. Write \(z=x+iy\) and separate the real and imaginary parts by putting
\[\EqKey{en-eq-645-1}f(z)=\varphi(x,y)+i\psi(x,y)\tag{1}\]
where \(\varphi(x,y)\) and \(\psi(x,y)\) are then real polynomials of degree \(n\) in the real variables \(x\), \(y\).

Differentiating equation \Go{en-eq-645-1}{(1)} partially with respect to \(x\) and \(y\) gives
\[f'(z)=\varphi_x'+i\psi_x',\quad if'(z)=\varphi_y'+i\psi_y'\tag{2}\]
from which we draw the conclusions\Fn{These are the Cauchy--Riemann differential equations of the theory of functions.}
\[\varphi_x'=\psi_y',\quad \varphi_y'=-\psi_x'.\tag{3}\]
Here the Jacobian \([\varphi,\psi]\) takes the form
\[[\varphi,\psi]=\varphi_x'\psi_y'-\varphi_y'\psi_x'=\varphi_x'^{2}+\varphi_y'^{2}\tag{4}\]
so it is nowhere negative at a finite point \(x\), \(y\) and is equal to \(0\) only when all four derivatives \(\varphi_x'\), \(\varphi_y'\), \(\psi_x'\), \(\psi_y'\) vanish at once. This happens at the zeros of \(f'(z)\), and since at each such point we have \(f(z)\neq 0\) and thus \(\varphi(x,y)\) and \(\psi(x,y)\) do not vanish together, we have the following theorem: \emph{At the intersections of the two curves \(k_\varphi\) and \(k_\psi\) the Jacobian \([\varphi,\psi]\) is always positive.} Hence in the finite part of the plane neither of these curves will pass through any multiple point of the other, nor can the two curves touch.

That the two curves \(k_\varphi\) and \(k_\psi\) meet all the requirements of Kronecker's theorem follows from the very simplest principles of the theory of conformal mapping. We will go into no detail here, since such a development would be out of keeping with the otherwise purely algebraic character of our exposition. Only the course of the two curves at infinity must be ascertained more precisely, since our further argument will rest on it.

Along with rectangular coordinates introduce polar coordinates with the origin as pole and the positive \(x\)-axis as polar axis, and write
\[z=x+iy=re^{\vartheta i},\quad a_k=|a_k|e^{\alpha_ki}.\]
Then we have
\[f(z)=r^{n}e^{n\vartheta i}+|a_1|r^{n-1}e^{((n-1)\vartheta+\alpha_1)i}+\cdots+|a_n|e^{\alpha_ni}\]
and for \(\varphi\) and \(\psi\) we find the expressions
\[\EqKey{en-eq-648-5}\left\{\begin{aligned}\varphi&=r^{n}\cos n\vartheta+|a_1|r^{n-1}\cos\left((n-1)\vartheta+\alpha_1\right)+\cdots+|a_n|\cos\alpha_n,\\ \psi&=r^{n}\sin n\vartheta+|a_1|r^{n-1}\sin\left((n-1)\vartheta+\alpha_1\right)+\cdots+|a_n|\sin\alpha_n,\end{aligned}\right.\tag{5}\]
\NFolio{FR1}{233}From these we calculate the following derivatives with respect to \(\vartheta\).
\[\EqKey{en-eq-648-6}\left\{\begin{aligned}\frac{\partial\varphi}{\partial\vartheta}&=-nr^{n}\sin n\vartheta-(n-1)|a_1|r^{n-1}\sin\left((n-1)\vartheta+\alpha_1\right)-\cdots,\\ \frac{\partial\psi}{\partial\vartheta}&=+nr^{n}\cos n\vartheta+(n-1)|a_1|r^{n-1}\cos\left((n-1)\vartheta+\alpha_1\right)+\cdots.\end{aligned}\right.\tag{6}\]
We choose a value \(R\) of the radius vector so large that whenever \(r\geqq R\) the leading term in any one of the formulas \Go{en-eq-648-5}{(5)}, \Go{en-eq-648-6}{(6)} gives the sign of the function on the left for all \(\vartheta\) for which the function \(\cos n\vartheta\) or \(\sin n\vartheta\) in that leading term is at least \(\frac{1}{\sqrt{2}}\) in absolute value. We then examine \(\varphi\) and \(\psi\) on any circle of radius \(r>R\). On this circle we mark the \(4n\) points with arguments
\[\vartheta_0=\frac{\pi}{4n},\quad 3\vartheta_0,\quad 5\vartheta_0,\quad 7\vartheta_0,\quad \cdots,\quad (8n-1)\vartheta_0\]
which divide the circumference into \(4n\) intervals of equal length. Now for the first interval \((\vartheta_0,3\vartheta_0)\) we have
\[\begin{aligned}\operatorname{sgn}\left(\varphi(\vartheta_0)\right)&=+,\quad \operatorname{sgn}\left(\varphi(3\vartheta_0)\right)=-1,\\ \operatorname{sgn}\left(\psi(\vartheta)\right)&=+,\quad \operatorname{sgn}\left(\frac{\partial\varphi(\vartheta)}{\partial\vartheta}\right)=-,\quad \vartheta_0\leqq\vartheta\leqq 3\vartheta_0.\end{aligned}\]
Thus \(\varphi(\vartheta)\) has a simple zero in the interval \((\vartheta_0,3\vartheta_0)\) and passes there from positive to negative values as \(\vartheta\) increases, while \(\psi(\vartheta)\) is positive throughout the interval. For the second interval \(3\vartheta_0\leqq\vartheta\leqq 5\vartheta_0\) it is easy to verify that
\[\begin{aligned}\operatorname{sgn}\left(\psi(3\vartheta_0)\right)&=+,\quad \operatorname{sgn}\left(\psi(5\vartheta_0)\right)=-,\\ \operatorname{sgn}\left(\varphi(\vartheta)\right)&=-,\quad \operatorname{sgn}\left(\frac{\partial\psi(\vartheta)}{\partial\vartheta}\right)=-,\end{aligned}\]
so that now \(\varphi(\vartheta)\) stays negative while \(\psi(\vartheta)\) decreases through a zero. The reader will easily continue the argument. In the third interval \(\varphi\), now increasing again, passes through a zero, and so in the fourth does \(\psi\), etc. We thus find the following result: \emph{Beyond the circle of radius \(R\) the two curves \(k_\varphi\) and \(k_\psi\) each send \(2n\) branches out to infinity. Outside this circle these branches neither intersect nor touch at any finite point.}

Now modify the curves outside the circle in question as indicated at the end of the last section. We can see at a glance how things stand, and indeed for any \(n\), from \Go{en-fig-FR1_234.3}{Fig. 3} (\Go{en-f-FR1-234}{p. 234}), drawn for the case \(n=3\). The modified curves appear in heavy lines, and arrows indicate their sense of direction. As we follow the curves we have the regions \(\Phi_-\) and \(\Psi_-\) on our left, as prescribed.

\NFolio{FR1}{234}If we now take for the curve \(k_\chi\) the circle
\[\EqKey{en-eq-650-7}\chi(x,y)=x^{2}+y^{2}-R^{2}=0\tag{7}\]
the region \(X_-\) is the interior of the circle. All the roots of the equation \(f(z)=0\) belong to this region and are given simply by the intersections of the curves \(k_\varphi\) and \(k_\psi\). Since at every intersection \(\operatorname{sgn}([\varphi,\psi])=+1\), \emph{it follows from the first equation \Go{en-eq-640-17}{(17)}, \Go{en-f-FR1-230}{p. 230}, that the characteristic \(K\) equals the number of roots of our equation \(f(z)=0\).} In the region \(X_+\) lie \(n\) intersections of the modified curves \(k_\varphi\) and \(k_\psi\) (cf. \Go{en-fig-FR1_234.3}{Fig. 3}), and as we follow the curve \(k_\varphi\) we find that every one of them is a ``point of exit'' from \(\Psi_+\), so that each time \(\operatorname{sgn}([\varphi,\psi])=-1\). Thus the fourth rule \Go{en-eq-640-17}{(17)} gives \(K=n\). \emph{We have thus proved once more the fundamental theorem of algebra, that the equation \(f(z)=0\) of degree \(n\) always has \(n\) roots}\Fn{These are the considerations on which \Sp{Gauss} based his proof of the fundamental theorem in his dissertation (Helmstedt 1799).}. The other rules \Go{en-eq-640-17}{(17)} for finding \(K\) must of course give the same result. If we choose, for example, the third rule \Go{en-eq-640-17}{(17)}, we have to consider the intersections of the circle \(k_\chi\) with the curve \(k_\varphi\) that lie in the region \(\Psi_-\). We read off from \Go{en-fig-FR1_234.3}{Fig. 3} that we have \(n\) ``points of entry,'' so that \(K=n\).

\Figs{\OneFig{FR1_234.3}{3}}
If we follow any piece of \(k_\varphi\) entering \(X_-\), the curve must turn back toward the circle \(k_\chi\) after just one intersection with \(k_\psi\), and the same must hold for \(k_\psi\). This follows from the fact that along either curve a point of intersection with positive \([\varphi,\psi]\) must always be followed by one with \(\operatorname{sgn}([\varphi,\psi])=-1\). But inside \(k_\chi\) there are \emph{only} points with \([\varphi,\psi]>0\) and outside only points with \([\varphi,\psi]<0\). Going back to the curves \(k_\varphi\), \(k_\psi\) as they were before we modified them, we can also put it this way: \emph{Each branch of either of these two curves has just one finite point of intersection with the other curve.}

We can now use Kronecker's theorem to deal as follows with the problem of counting the complex roots of \(f(z)\) in a given region. Since there are no roots outside the circle \Go{en-eq-650-7}{(7)} or on it, we suppose the region to lie inside that circle. Let its boundary consist of a single closed path, which we take for our curve \(k_\chi\). Let the interior of the region \NFolio{FR1}{235}be the domain \(X_-\). Suppose we are given a parametric representation
\[x=\lambda(t),\quad y=\mu(t)\tag{8}\]
of the curve \(k_\chi\) such that we trace the whole of \(k_\chi\) exactly once in the prescribed direction as \(t\) runs from \(-\infty\) to \(+\infty\)\Fn{If, for example, the curve \(k_\chi\) is a circle of radius \(r\) about the point with coordinates \(x=\alpha\), \(y=\beta\), put
\[x=\alpha+r\frac{1-t^{2}}{1+t^{2}},\quad y=\beta+r\frac{2t}{1+t^{2}}\]
to get such a representation.}. \emph{Then by the first rule \Go{en-eq-640-17}{(17)}, \Go{en-f-FR1-230}{p. 230}, the characteristic equals the number of intersections of \(k_\varphi\) and \(k_\psi\) in \(X_-\), that is, the number of roots of \(f(z)\) in the given region.}

On the other hand we can also write the characteristic \(K\) in the form
\[K=\sum_{\chi,\varphi}^{\psi<0}\operatorname{sgn}([\chi,\varphi])\]
and so calculate it by an investigation confined to the curve \(k_\chi\) alone. We arrive at the following theorem: \emph{The number of roots of \(f(z)\) in the given region equals the number of points in the domain \(\Psi_-\) at which \(k_\chi\) enters \(\Phi_+\), less the number of points in \(\Psi_-\) at which \(k_\chi\) leaves \(\Phi_+\).} Introducing \(t\) gives us in place of \(k_\chi\) the ``real \(t\)-axis,'' which we must traverse in the direction of increasing \(t\). Here we must first apply our earlier rules to locate the real roots of the function \(\varphi\left(\lambda(t),\mu(t)\right)\) and determine at each root the signs of the function \(\psi\left(\lambda(t),\mu(t)\right)\) and of the derivative of \(\varphi\left(\lambda(t),\mu(t)\right)\) with respect to \(t\).

\Head{\SecKey{2.2-s7}\HeadMark{2.2-h655}{§ 7. Further Theorems of Hurwitz}§ 7. Further Theorems of Hurwitz.}
Prompted by a problem in engineering, \Sp{Hurwitz} has answered in the paper mentioned on \Go{en-f-FR1-221}{p. 221} the question of when a real equation of degree \(n\),
\[\EqKey{en-eq-656-1}f(z)=a_0z^{n}+a_1z^{n-1}+a_2z^{n-2}+\cdots+a_n=0\tag{1}\]
in which we assume, say, \(a_0>0\), has only roots with \emph{negative} real parts.

Let us use the circle introduced on \Go{en-f-FR1-87}{p. 87}, of radius \(R\) about the origin of the \(z\)-plane, inside which all the roots of \(f(z)\) lie. In the present case they are to lie more particularly inside the semicircle cut off by the imaginary axis and lying to its left. Let us take this region for \(X_-\), so that its boundary, which consists of a semicircle and a segment of the imaginary axis, is the curve \(k_\chi\). Let us again prepare the function \(f(z)\) so that it has no multiple roots, if necessary by dividing out its greatest common divisor with \(f'(z)\). All the roots of equation \Go{en-eq-656-1}{(1)} will have negative real parts if and only \NFolio{FR1}{236}if the corresponding characteristic \(K(\varphi,\psi,\chi)\) has the value \(n\).

Now write the characteristic in the form
\[\EqKey{en-eq-658-2}K=-\frac{1}{2}\sum_{\chi,\varphi}\operatorname{sgn}([\chi,\varphi]\psi)\text{ or }K=\frac{1}{2}\sum_{\chi,\psi}\operatorname{sgn}([\chi,\psi]\varphi)\tag{2}\]
according as \(n\) is even or odd. If we number the intervals \((\vartheta_0,3\vartheta_0)\), \((3\vartheta_0,5\vartheta_0)\), \(\cdots\) marked off above (\Go{en-f-FR1-233}{p. 233}) on the circumference of the circle as first, second, etc., the imaginary \(z\)-axis cuts through the \(n\)th and \(3n\)th intervals. Thus among the intervals on the semicircle \(k_\chi\) there are at any rate the \(n\) intervals numbered \(n+1\), \(n+3\), \(n+5\), \(\cdots\), \(3n-1\), all of which lie wholly on it. If \(n\) is even, so that the numbers \(n+1\), \(n+3\), \(\cdots\) are odd, each of these intervals contains \emph{one} point of intersection with \(k_\varphi\), and these account for all the intersections of the semicircle with \(k_\varphi\). At each of these intersections we have (cf. \Go{en-fig-FR1_234.3}{Fig. 3}, \Go{en-f-FR1-234}{p. 234})
\[\operatorname{sgn}([\chi,\varphi]\psi)=-1\]
so that the semicircle \(k_\chi\) contributes \(-n\) to the sum in the first equation \Go{en-eq-658-2}{(2)}. If \(n\) is odd, so that the interval numbers \(n+1\), \(n+3\), \(\cdots\) are even, each of those \(n\) intervals contains one point of intersection with \(k_\psi\), and we find, just as above, that the semicircle \(k_\chi\) now contributes \(n\) to the sum in the second formula \Go{en-eq-658-2}{(2)}.

Accordingly, for \(K=n\) it is sufficient and necessary \emph{that the ``straight line'' \(k_\chi\) contribute a further \(-n\) to the first sum \Go{en-eq-658-2}{(2)} when \(n\) is even, and \(n\) to the second sum \Go{en-eq-658-2}{(2)} when \(n\) is odd.} But for \(z=iy\) we have
\[f(iy)=a_0i^{n}y^{n}+a_1i^{n-1}y^{n-1}+\cdots+a_n\]
so that when \(n\) is even we have
\[\begin{aligned}\varphi(0,y)&=(-1)^{\frac{n}{2}}\left(a_0y^{n}-a_2y^{n-2}+a_4y^{n-4}-\cdots+(-1)^{\frac{n}{2}}a_n\right),\\ \psi(0,y)&=(-1)^{\frac{n-2}{2}}\left(a_1y^{n-1}-a_3y^{n-3}+a_5y^{n-5}-\cdots+(-1)^{\frac{n-2}{2}}a_{n-1}y\right)\end{aligned}\]
and when \(n\) is odd
\[\begin{aligned}\varphi(0,y)&=(-1)^{\frac{n-1}{2}}\left(a_1y^{n-1}-a_3y^{n-3}+a_5y^{n-5}-\cdots+(-1)^{\frac{n-1}{2}}a_n\right),\\ \psi(0,y)&=(-1)^{\frac{n-1}{2}}\left(a_0y^{n}-a_2y^{n-2}+a_4y^{n-4}-\cdots+(-1)^{\frac{n-1}{2}}a_{n-1}y\right).\end{aligned}\]
To abbreviate and combine the two cases we write
\[\left\{\begin{aligned}g(y)&=a_0y^{n}-a_2y^{n-2}+a_4y^{n-4}-\cdots,\\ h(y)&=a_1y^{n-1}-a_3y^{n-3}+a_5y^{n-5}-\cdots.\end{aligned}\right.\tag{3}\]

Now we chose the radius \(R\) of the circle so large (cf. \Go{en-f-FR1-86}{pp. 86} ff.) that for \(|y|\geqq R\) the leading term \(a_0y^{n}\) gives the sign of \(g(y)\). Thus all the real roots of \(g(y)\), if there are any, lie in the interval \NFolio{FR1}{237}\(-R<y<R\). In place of the intersections of the straight line \(k_{\chi}\) with \(k_{\varphi}\) when \(n\) is even, or with \(k_{\psi}\) when \(n\) is odd, we can therefore speak of all the real roots of the equation \(g(y)=0\). Let us consider first whether \(g(y)\) can have a multiple real root. Such a root occurs, in the first place, when the imaginary axis passes through a multiple point of \(k_{\varphi}\) (for even \(n\)) or of \(k_{\psi}\) (for odd \(n\)). To simplify the wording we take \(n\) even\Fn{For odd \(n\) we have only to interchange \(\varphi\) and \(\psi\).} and observe that \(k_{\psi}\) does not pass through the multiple point of \(k_{\varphi}\), for otherwise we should have a purely imaginary root of \Go{en-eq-656-1}{(1)} at the point in question. Thus we can also mark off a small neighborhood of the multiple point of the curve \(k_{\varphi}\) into which \(k_{\psi}\) does not enter. Now we stipulated above (\Go{en-f-FR1-227}{p. 227}) that \(k_{\chi}\) was to pass through no multiple point whatever of \(k_{\varphi}\). So we replace the ``straight line'' \(k_{\chi}\) by a parallel line close to the imaginary axis on its right. We then get at least \emph{two} intersections with \(k_{\varphi}\) in that neighborhood in place of the double point. At these two points, or, if there are still more intersections in the neighborhood, at two consecutive ones among them, the values of \([\chi,\varphi]\) have opposite signs and those of \(\psi\) the same sign. We easily conclude that we still have \(K<n\). Thus the imaginary axis must pass through no multiple point of \(k_{\varphi}\) (or \(k_{\psi}\)). But in the second place a multiple real root of \(g(y)\) might also arise if the imaginary axis were tangent to \(k_{\varphi}\)\Fn{We again take \(n\) even.}. Bring in the neighborhood and the substitute line \(k_{\chi}\) again, and it will be easy to see, just as before, that \(K\) can no longer reach the value \(n\).

If, then, we are to have \(K=n\), the equation \(g(y)=0\) of degree \(n\) must have \(n\) real roots, all distinct. For each root \(y\) we then have \(h(y)\neq 0\), since otherwise it would give a purely imaginary root of \(f(z)\) at \(z=iy\). But for these \(n\) roots actually to contribute \(-n\) or \(+n\), as the case may be, to the sum in question, we must in either case have at each root
\[\operatorname{sgn}\left(g'(y)h(y)\right)=+1.\tag{4}\]
Now at two consecutive roots \(y\) the derivative \(g'(y)\) has opposite signs, and the same must therefore hold for \(h(y)\). But \(h(y)\) is of degree \((n-1)\). Hence the roots of \(h(y)\) are all real too, and they fall one apiece in the \((n-1)\) intervals between the roots of \(g(y)\). Add to this that \(\operatorname{sgn}(a_1)=\operatorname{sgn}(a_0)\), since \(-a_1:a_0\) is the sum of the roots of equation \Go{en-eq-656-1}{(1)}, and we are back precisely at the hypotheses of the theorems on \Go{en-f-FR1-225}{pp. 225} ff.

This theorem accordingly enables us to give a final answer to the question we raised at the beginning of the section. We have to expand the quotient of the functions \(h(y)\) and \(g(y)\) in descending powers of \(y\). \NFolio{FR1}{238}Since by our assumption \(h(y)\) is an odd function and \(g(y)\) an even one, the expansion reads
\[\EqKey{en-eq-662-5}\frac{h(y)}{g(y)}=\frac{c_1}{y}+\frac{c_3}{y^{3}}+\frac{c_5}{y^{5}}+\cdots.\tag{5}\]
To determine the coefficients \(c\) we use the fact that the product of the right side of \Go{en-eq-662-5}{(5)} and \(g(y)\) must give back the function \(h(y)\). This gives us the equations
\[\EqKey{en-eq-662-6}\left\{\begin{aligned} a_1&=a_0c_1, \\ a_3&=-a_0c_3+a_2c_1, \\ a_5&=a_0c_5-a_2c_3+a_4c_1, \\ a_7&=-a_0c_7+a_2c_5-a_4c_3+a_6c_1, \\ &\ldots, \end{aligned}\right.\tag{6}\]
in which all the \(a\) whose indices are \(>n\) stand for the number \(0\). From these equations we can calculate \(c_1\), \(c_3\), \(c_5\), \(\cdots\) in turn. Now by the discussion on \Go{en-f-FR1-225}{p. 225} a sufficient and necessary condition for all the roots of equation \Go{en-eq-656-1}{(1)} to have negative real parts is that the quadratic form
\[\EqKey{en-eq-662-7}F(t_0,t_1,\cdots,t_{n-1})=\sum_{i,j}c_{1+i+j}t_it_j,\quad i,j=0,1,2,\cdots,n-1\tag{7}\]
be positive definite. Since the \(c\) with even indices vanish, the only terms that occur in \Go{en-eq-662-7}{(7)} are those in which the indices \(i\), \(j\) are both even or both odd. The form thus splits into the sum of two forms, the first with the arguments \(t_0\), \(t_2\), \(t_4\), \(\cdots\) and the second with the arguments \(t_1\), \(t_3\), \(t_5\), \(\cdots\). Both must be positive definite. The discriminants of these forms for even \(n\) are
\[D'=\begin{vmatrix} c_1, & c_3, & c_5, & \cdots, & c_{n-1} \\ c_3, & c_5, & c_7, & \cdots, & c_{n+1} \\ \hdotsfor{5} \\ c_{n-1}, & c_{n+1}, & c_{n+3}, & \cdots, & c_{2n-3} \end{vmatrix},\quad D''=\begin{vmatrix} c_3, & c_5, & c_7, & \cdots, & c_{n+1} \\ c_5, & c_7, & c_9, & \cdots, & c_{n+3} \\ \hdotsfor{5} \\ c_{n+1}, & c_{n+3}, & c_{n+5}, & \cdots, & c_{2n-1} \end{vmatrix}\tag{8}\]
and for odd \(n\)
\[D'=\begin{vmatrix} c_1, & c_3, & c_5, & \cdots, & c_n \\ c_3, & c_5, & c_7, & \cdots, & c_{n+2} \\ \hdotsfor{5} \\ c_n, & c_{n+2}, & c_{n+4}, & \cdots, & c_{2n-1} \end{vmatrix},\quad D''=\begin{vmatrix} c_3, & c_5, & c_7, & \cdots, & c_n \\ c_5, & c_7, & c_9, & \cdots, & c_{n+2} \\ \hdotsfor{5} \\ c_n, & c_{n+2}, & c_{n+4}, & \cdots, & c_{2n-3} \end{vmatrix}.\tag{9}\]
Thus by the discussion on \Go{en-f-FR1-226}{p. 226} neither \(D'\) nor \(D''\) may have a sequence of principal minors with a variation of sign. But it is already enough if the sequences we form from the principal minors in the ``upper left'' corner are free of variations of sign. Nor may they have a vanishing term, since by \NFolio{FR1}{239}\Go{en-f-FR1-76}{p. 76} such a term would be flanked by two terms of opposite signs.

Now \Sp{Hurwitz} has succeeded in putting this condition into a much simpler form that once more brings together the two cases of even \(n\) and odd \(n\) and involves only the original coefficients \(a_0\), \(a_1\), \(\cdots\). We form the determinant of order \(\nu\)
\[D_{\nu}=\begin{vmatrix} a_1, & a_0, & 0, & 0, & 0, & 0, & \cdots, & 0 \\ a_3, & a_2, & a_1, & a_0, & 0, & 0, & \cdots, & 0 \\ a_5, & a_4, & a_3, & a_2, & a_1, & a_0, & \cdots, & 0 \\ \hdotsfor{8} \\ a_{2\nu-1}, & a_{2\nu-2}, & a_{2\nu-3}, & a_{2\nu-4}, & a_{2\nu-5}, & & \cdots, & a_{\nu} \end{vmatrix}\tag{10}\]
again with the stipulation that all the \(a\) whose indices are \(>n\) shall equal \(0\). The theorem that \Sp{Hurwitz} found is then as follows: \emph{The necessary and sufficient condition for the equation} \Go{en-eq-656-1}{(1)} \emph{with \(a_0>0\) to have only roots with negative real parts is that the \(n\) determinants \(D_1=a_1\), \(D_2\), \(D_3\), \(\cdots\), \(D_n\) must all be positive.}

In fact the determinants \(D_{\nu}\) are equal to minors of \(D'\), \(D''\) multiplied by powers of the positive number \(a_0\). For odd \(\nu\) we get the minors of \(D'\) and for even \(\nu\) those of \(D''\). The calculation follows the same course in the two cases. We will carry it through here for even \(\nu\), writing more explicitly in this case
\[D_{\nu}=\begin{vmatrix} a_1, & a_0, & 0, & 0, & 0, & 0, & \cdots, & 0 \\ a_3, & a_2, & a_1, & a_0, & 0, & 0, & \cdots, & 0 \\ a_5, & a_4, & a_3, & a_2, & a_1, & a_0, & \cdots, & 0 \\ \hdotsfor{8} \\ a_{\nu-1}, & a_{\nu-2}, & a_{\nu-3}, & a_{\nu-4}, & a_{\nu-5}, & & \cdots, & a_0 \\ \hdotsfor{8} \\ a_{2\nu-1}, & a_{2\nu-2}, & a_{2\nu-3}, & a_{2\nu-4}, & a_{2\nu-5}, & & \cdots, & a_{\nu} \end{vmatrix}.\tag{11}\]
Here replace the \(a\) of odd index by their expressions \Go{en-eq-662-6}{(6)}. We have to make a series of formal transformations of the determinant that leave its value unaltered. It will be understood at once what we mean when we prescribe that the second column multiplied by \(c_1\) is to be subtracted from the first. The last terms, those containing \(c_1\), then all drop out of the expressions for \(a_1\), \(a_3\), \(a_5\), \(\cdots\). We achieve the same thing for all the odd-numbered columns by subtracting from each the next column multiplied by \(c_1\). Next add the fourth column multiplied by \(c_3\) to the first, whereupon here, that is, in the first column, all the terms with \(c_3\) drop out too. We do the same with the sixth and third columns, etc., so that in the end only the next to last column keeps the terms with \(c_3\). We then subtract the sixth column multiplied by \(c_5\) from the first and continue in the same way. We can easily state the final result if we \NFolio{FR1}{240}let \(a_{2k+1}'\) stand for the expression \Go{en-eq-662-6}{(6)} for \(a_{2k+1}\) cut short at the first term, \(a_{2k+1}''\) for the expression cut short at the first two terms, etc. We then find
\[\EqKey{en-eq-664-12}D_{\nu}=\begin{vmatrix} 0, & a_0, & 0, & 0, & 0, & 0, & \cdots, & 0 \\ 0, & a_2, & 0, & a_0, & 0, & 0, & \cdots, & 0 \\ \hdotsfor{8} \\ 0, & a_{\nu-2}, & 0, & a_{\nu-4}, & 0, & a_{\nu-6}, & \cdots, & a_0 \\ a_{\nu+1}', & a_{\nu}, & a_{\nu-1}', & a_{\nu-2}, & a_{\nu-3}', & a_{\nu-4}, & \cdots, & a_2 \\ a_{\nu+3}'', & a_{\nu+2}, & a_{\nu+1}'', & a_{\nu}, & a_{\nu-1}'', & a_{\nu-2}, & \cdots, & a_4 \\ \hdotsfor{8} \\ a_{2\nu-1}^{(\frac{1}{2}\nu)}, & a_{2\nu-2}, & a_{2\nu-3}^{(\frac{1}{2}\nu)}, & a_{2\nu-4}, & & & \cdots, & a_{\nu} \end{vmatrix}\tag{12}\]
so that in the first \(\frac{\nu}{2}\) rows all the entries in the odd-numbered columns are \(0\). Next come expressions of one term, then of two terms, etc.

Now in \Go{en-eq-664-12}{(12)} the matrix of the first \(\frac{\nu}{2}\) rows has only one determinant different from \(0\) of order \(\frac{1}{2}\nu\), namely
\[\begin{vmatrix} a_0, & 0, & 0, & 0, & \cdots, & 0 \\ a_2, & a_0, & 0, & 0, & \cdots, & 0 \\ a_4, & a_2, & a_0, & 0, & \cdots, & 0 \\ \hdotsfor{6} \\ a_{\nu-2}, & a_{\nu-4}, & a_{\nu-6}, & a_{\nu-8}, & \cdots, & a_0 \end{vmatrix}\]
which consists of the even-numbered columns of the matrix and has the value \(a_0^{\frac{1}{2}\nu}\). By \Go{en-eq-194-3}{(3)} and \Go{en-eq-195-5}{(5)}, \Go{en-f-FR1-58}{pp. 58} ff., we thus have
\[\EqKey{en-eq-665-13}D_{\nu}=(-1)^{\frac{\nu(\nu+2)}{8}}a_0^{\frac{\nu}{2}}\begin{vmatrix} a_{\nu+1}', & a_{\nu-1}', & a_{\nu-3}', & \cdots, & a_3' \\ a_{\nu+3}'', & a_{\nu+1}'', & a_{\nu-1}'', & \cdots, & a_5'' \\ \hdotsfor{5} \\ a_{2\nu-1}^{(\frac{1}{2}\nu)}, & a_{2\nu-3}^{(\frac{1}{2}\nu)}, & a_{2\nu-5}^{(\frac{1}{2}\nu)}, & \cdots, & a_{\nu+1}^{(\frac{1}{2}\nu)} \end{vmatrix}.\tag{13}\]
Now subtract the first row multiplied by \(\frac{a_2}{a_0}\) from the second, the first row multiplied by \(\frac{a_4}{a_0}\) from the third, the first row multiplied by \(\frac{a_6}{a_0}\) from the fourth, etc. The effect is to lower the upper index by one in every entry of the determinant \Go{en-eq-665-13}{(13)} except those of the first row. Repeat the operation, subtracting the second row of the \NFolio{FR1}{241}determinant we have now reached, multiplied by \(\frac{a_2}{a_0}\), \(\frac{a_4}{a_0}\), \(\cdots\), from the successive rows in turn, and continue in the same way. We arrive at the equation
\[D_{\nu}=(-1)^{\frac{\nu(\nu+2)}{8}}a_0^{\frac{\nu}{2}}\begin{vmatrix} a_{\nu+1}', & a_{\nu-1}', & \cdots, & a_3' \\ a_{\nu+3}', & a_{\nu+1}', & \cdots, & a_5' \\ \hdotsfor{4} \\ a_{2\nu-1}', & a_{2\nu-3}', & \cdots, & a_{\nu+1}' \end{vmatrix}.\]
If we write the columns in reverse order, the number of transpositions we must make (\Go{en-f-FR1-53}{p. 53}) calls for the factor \((-1)^{\frac{\nu(\nu-2)}{8}}\), and we have
\[D_{\nu}=(-1)^{\frac{\nu}{2}}a_0^{\frac{\nu}{2}}\begin{vmatrix} a_3', & a_5', & a_7', & \cdots, & a_{\nu+1}' \\ a_5', & a_7', & a_9', & \cdots, & a_{\nu+3}' \\ \hdotsfor{5} \\ a_{\nu+1}', & a_{\nu+3}', & & \cdots, & a_{2\nu-1}' \end{vmatrix}.\]
The entries here are the initial terms of the expressions \Go{en-eq-662-6}{(6)}. Substituting them, we can take out a factor \(a_0\) from each row, giving
\[D_{\nu}=(-1)^{\frac{\nu}{2}}a_0^{\nu}\begin{vmatrix} -c_3, & c_5, & -c_7, & \cdots, & (-1)^{\frac{\nu}{2}}c_{\nu+1} \\[7pt] c_5, & -c_7, & c_9, & \cdots, & -(-1)^{\frac{\nu}{2}}c_{\nu+3} \\[7pt] \hdotsfor{5} \\ (-1)^{\frac{\nu}{2}}c_{\nu+1}, & & & \cdots, & -c_{2\nu-1} \end{vmatrix}.\]
Now multiply all the odd-numbered columns by \(-1\) and then do the same with the even-numbered rows. Whether \(\frac{\nu}{2}\) is even or odd, we have introduced a total of \(\frac{\nu}{2}\) factors \(-1\). Thus we get
\[D_{\nu}=a_0^{\nu}\begin{vmatrix} c_3, & c_5, & c_7, & \cdots, & c_{\nu+1} \\ c_5, & c_7, & c_9, & \cdots, & c_{\nu+3} \\ \hdotsfor{5} \\ c_{\nu+1}, & c_{\nu+3}, & & \cdots, & c_{2\nu-1} \end{vmatrix}\]
and so in fact, apart from the positive factors \(a_0^{\nu}\), we get precisely the full set of principal minors of \(D''\) that concern us.

In just the same way we get for odd \(\nu\) the principal minors of \(D'\), and this proves Hurwitz's theorem.

\selectlanguage{english}\frenchspacing
\UnitStart{2.3}{PART TWO, CHAPTER 3}{2.3. Numerical Solution of Real Equations}
\Source{Braunschweig: Vieweg, 1924, pp.~242--264}
\PaperTitle{\NFolio{FR1}{242}Chapter Three.\NL Numerical Solution of Real Equations.}
\Head{\SecKey{2.3-s1}\HeadMark{2.3-h667}{§ 1. Newton’s Method of Approximation Extended}§ 1. Newton's Method of Approximation Extended.}
Many methods have been devised for solving real equations approximately. An exhaustive treatment of these methods lies outside the plan of this book. The first method we will discuss here for calculating the roots of a real equation approximately has little algebraic significance but is valuable from a purely practical point of view. It combines a procedure due to \Sp{Newton} with an interpolation, and so we may call it Newton's extended method.

If \(f(x)\) and \(f'(x)\) are not coprime, we can find their greatest common divisor by rational operations and deal with its roots separately. We can do the same with any common roots of \(f(x)\) and \(f''(x)\). Let us therefore assume that at a root \(\alpha\) of \(f(x)\) which we are to calculate, neither \(f'(\alpha)\) nor \(f''(\alpha)\) equals \(0\). Now in the preceding chapters we developed several theorems for enclosing roots of equations in intervals. Suppose we have already found an interval \((\beta,\gamma)\) in which \(\alpha\) is the only root of \(f(x)\). Suppose further that the interval is already so small that neither \(f'(x)\) nor \(f''(x)\) vanishes in it. We can then give a very simple process for replacing this interval \((\beta,\gamma)\) by successively smaller intervals \((\beta_1,\gamma_1)\), \((\beta_2,\gamma_2)\), \(\cdots\), all containing \(\alpha\), whose lengths decrease to \(0\), so that
\[\EqKey{en-eq-669-1}\lim_{k=\infty}\beta_k=\alpha,\quad \lim_{k=\infty}\gamma_k=\alpha\tag{1}\]
and thus we may take both the \(\beta\) and the \(\gamma\) as approximations to \(\alpha\).

We put \(y=f(x)\) and interpret the function in rectangular coordinates \(x\), \(y\) as a curve in the plane. Suppose first that both \(f'(x)>0\) and \(f''(x)>0\) hold in the interval \((\beta,\gamma)\). We then have the situation shown in \Go{en-fig-FR1_242.4}{Fig. 4}. The function increases as \(x\) increases in the interval, and the curve is concave upward there. Under these circumstances let \(\gamma\) be the upper and \(\beta\) the lower limit of the interval. The tangent to the curve at the point with coordinates \(\gamma\), \(f(\gamma)\) has the equation
\[y-f(\gamma)=f'(\gamma)(x-\gamma)\]
and the abscissa of its intersection with the \(x\)-axis is
\[\EqKey{en-eq-670-2}\gamma_1=\gamma-\frac{f(\gamma)}{f'(\gamma)}.\tag{2}\]
\NFolio{FR1}{243}The value \(\gamma_1\) belongs to the interval \((\alpha,\gamma)\) (cf. \Go{en-fig-FR1_242.4}{Fig. 4}), indeed to its interior, so that we may take \(\gamma_1\) as a better approximation to the root \(\alpha\) than \(\gamma\). It was \Sp{Newton}'s idea to replace the curve in this way by its tangent at the point with coordinates \(\gamma\), \(f(\gamma)\) and so use as an approximation to \(\alpha\) the abscissa \(\gamma_1\) at which this tangent meets the \(x\)-axis. Accordingly we call equation \Go{en-eq-670-2}{(2)} Newton's approximation formula\Fn{\Sp{Newton} had already stated it in his letter to Leibniz of June 13, 1676.}.

\Figs{\OneFig{FR1_242.4}{4}}
The chord joining the two points of the curve with coordinates \(\beta\), \(f(\beta)\) and \(\gamma\), \(f(\gamma)\) has the equation
\[\EqKey{en-eq-672-3}x\left(f(\beta)-f(\gamma)\right)-y(\beta-\gamma)=\gamma f(\beta)-\beta f(\gamma).\tag{3}\]
It cuts the \(x\)-axis at the point with abscissa
\[\EqKey{en-eq-672-4}\beta_1=\frac{\gamma f(\beta)-\beta f(\gamma)}{f(\beta)-f(\gamma)}\tag{4}\]
which (cf. \Go{en-fig-FR1_242.4}{Fig. 4}) belongs to the interval \((\beta,\alpha)\) and gives a better approximation to \(\alpha\) than \(\beta\). Here we have used the solution of the interpolation problem of \Go{en-f-FR1-20}{p. 20} in the case of lowest degree, replacing \(f(x)\) by the linear function \(y\) of \(x\) given in \Go{en-eq-672-3}{(3)}, which for the two arguments \(x=\beta\) and \(\gamma\) has the same values \(f(\beta)\) and \(f(\gamma)\) as \(f(x)\)\Fn{We can carry these developments further by using functions of the second, third, etc., degrees as well for interpolation, as on \Go{en-f-FR1-20}{p. 20}.}.

The preceding arguments and formulas hold without change even if one of the three other combinations of signs \(\operatorname{sgn}f'\), \(\operatorname{sgn}f''\) holds in the interval \((\beta,\gamma)\). As to the notation we need only remember the rule that \(\beta\) is to be the lower or the upper limit of the interval according as \(\operatorname{sgn}(f'\cdot f'')\) is \(+\) or \(-\) in the interval.

If in \Go{en-eq-670-2}{(2)} and \Go{en-eq-672-4}{(4)} we now put \(\gamma_1\) and \(\beta_1\) in place of \(\gamma\) and \(\beta\), these formulas give us another pair \(\gamma_2\), \(\beta_2\) of approximations to the root \(\alpha\) we are to calculate. We can go on in the same way and calculate an unending chain of pairs of approximations \(\gamma_k\), \(\beta_k\). If for our example we take once more the case shown in \Go{en-fig-FR1_242.4}{Fig. 4}, it is clear at once that we have the inequalities
\[\beta<\beta_1<\beta_2<\beta_3<\cdots<\alpha,\quad \gamma>\gamma_1>\gamma_2>\gamma_3>\cdots>\alpha.\tag{5}\]
But now the question is whether we can prove the equations \Go{en-eq-669-1}{(1)}. Since the equality \(\operatorname{sgn}(f'')=+\) holding in the interval \((\beta,\gamma)\) gives the inequality \(f'(\gamma)>f'(\gamma_k)\) for \(k=1,2,\cdots\), we have, in view of \(\operatorname{sgn}\left(f(\gamma_k)\right)=+\), \(\operatorname{sgn}\left(f'(\gamma_k)\right)=+\),
\[\gamma_k-\gamma_{k+1}=\frac{f(\gamma_k)}{f'(\gamma_k)}>\frac{f(\gamma_k)}{f'(\gamma)}\]
from which we easily deduce
\[\EqKey{en-eq-674-6}\gamma>\gamma_{k+1}+\frac{1}{f'(\gamma)}\left(f(\gamma)+f(\gamma_1)+f(\gamma_2)+\cdots+f(\gamma_k)\right).\tag{6}\]
\NFolio{FR1}{244}If \(\lim\limits_{k=\infty}f(\gamma_k)\) were a number different from \(0\) and thus positive, the sum on the right in \Go{en-eq-674-6}{(6)} would itself become infinite for \(\lim k=\infty\), since \(f(\gamma)\), \(f(\gamma_1)\), \(f(\gamma_2)\), \(\cdots\) form a decreasing sequence of positive numbers, while \(\gamma_{k+1}\) stays in the interval \((\beta,\gamma)\). Thus \(\lim\limits_{k=\infty}f(\gamma_k)=0\) and hence \(\lim\limits_{k=\infty}\gamma_k=\alpha\), since \(\alpha\) is the only root of \(f(x)\) in the interval. The equation \(\lim\limits_{k=\infty}\beta_k=\alpha\) now follows at once. For if
\[\EqKey{en-eq-674-7}\lim_{k=\infty}\beta_k=\delta<\alpha\tag{7}\]
we should have \(\lim\limits_{k=\infty}f(\beta_k)=\varepsilon<0\), and in view of the equation \(\lim\limits_{k=\infty}f(\gamma_k)=0\) already proved,
\[\beta_{k+1}=\frac{\gamma_kf(\beta_k)-\beta_kf(\gamma_k)}{f(\beta_k)-f(\gamma_k)}\]
would give, in contradiction to \Go{en-eq-674-7}{(7)},
\[\lim_{k=\infty}\beta_{k+1}=\lim_{k=\infty}\gamma_k=\alpha\]
The cases of the other three combinations of signs go through in the same way. We have the following theorem: \emph{In calculating the root \(\alpha\) of \(f(x)\) we find that the rules} \Go{en-eq-670-2}{(2)} \emph{and} \Go{en-eq-672-4}{(4)} \emph{give us two sequences of approximations \(\beta\), \(\beta_1\), \(\beta_2\), \(\cdots\) and \(\gamma\), \(\gamma_1\), \(\gamma_2\), \(\cdots\) for which equations} \Go{en-eq-669-1}{(1)} \emph{hold. For each approximation \(\beta_k\) or \(\gamma_k\) we have an error bound of \(|\beta_k-\gamma_k|\).}

The method we have developed, which incidentally applies to transcendental equations as well, is valuable in practice because the two sequences of approximations often converge extraordinarily fast. Take for example the equation of the fifth degree
\[f(x)=x^{5}-7x+3=0,\]
which has three real roots. One root lies between \(-1,8\) and \(-1,7\), a second between \(0,4\) and \(0,5\), the third between \(1,4\) and \(1,5\). In the interval \(0,4\leqq x\leqq 0,5\) we have \(\operatorname{sgn}\left(f'(x)\right)=-\), \(\operatorname{sgn}\left(f''(x)\right)=+\), so that we must put \(\gamma=0,4\) and \(\beta=0,5\). Here just two applications of rules \Go{en-eq-670-2}{(2)} and \Go{en-eq-672-4}{(4)} give
\[\begin{aligned} \gamma_1&=0,4306, & \beta_1&=0,4309, \\ \gamma_2&=0,430688412, & \beta_2&=0,4306884157, \end{aligned}\]
so that we have found the second real root of the equation to eight decimal places\Fn{For generalizations of Newton's rule and the accompanying computing procedure due to \Sp{Horner}, see the encyclopedic article by C. \Sp{Runge}, ``Separation und Approximation der Wurzeln,''\Qm{19} in vol. 1 of the Enzyklopädie der mathematischen Wissenschaften, pp. 433 ff.}\Qt{19}{``Separation and approximation of the roots''}.

\NFolio{FR1}{245}\Head{\SecKey{2.3-s2}\HeadMark{2.3-h676}{§ 2. Methods of Approximation of D. Bernoulli and Graeffe}§ 2. Methods of Approximation of D. Bernoulli and Graeffe.}
Of the \(n\) roots \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) of an equation \(f(x)=0\) of degree \(n\) let the first \(\alpha_1\) have a greater absolute value than any of the others. We can write the quotient of the \(k\)th and \((k-1)\)th power sums \(p_k\) and \(p_{k-1}\) in the form
\[\EqKey{en-eq-677-1}\frac{p_k}{p_{k-1}}=\alpha_1\frac{1+\left(\frac{\alpha_2}{\alpha_1}\right)^{k}+\left(\frac{\alpha_3}{\alpha_1}\right)^{k}+\cdots}{1+\left(\frac{\alpha_2}{\alpha_1}\right)^{k-1}+\left(\frac{\alpha_3}{\alpha_1}\right)^{k-1}+\cdots}\tag{1}\]
Since the quotients of roots that appear here in numerator and denominator are less than \(1\) in absolute value, we have
\[\lim_{k=\infty}\frac{p_k}{p_{k-1}}=\alpha_1.\tag{2}\]
Thus we have the following theorem: \emph{If among the \(n\) roots of an equation of degree \(n\) there is one whose absolute value exceeds the absolute values of the remaining roots, the quotient of the \(k\)th and \((k-1)\)th power sums approaches the value of that root of greatest absolute value as \(k\) increases.} Since we can calculate the power sums one after another from the coefficients of the equation, we have a means of finding a sequence of approximations to the root \(\alpha_1\) in question.

D. \Sp{Bernoulli} stated this method for calculating \(\alpha_1\) approximately in 1728\Fn{In vol. 3 of the Commentationes Petropolitanae.}. If the equation has a root whose absolute value is smaller than the absolute values of the remaining roots, we can get a sequence of approximations to this root in much the same way by using the power sums \(p_{-1}\), \(p_{-2}\), \(p_{-3}\), \(\cdots\). If several roots share the greatest absolute value, the method fails. It is true that in this case we can, following \Sp{Jacobi}\Fn{Cf. his ``Observatiunculae ad theoriam aequationum pertinentes,''\Qm{20} Journ. f. Math., vol. 13, p. 340 (1835).}\Qt{20}{``Some short observations relating to the theory of equations''}, use the power sums to form an approximately correct equation for these roots of greatest absolute value. But the method then has very little practical importance. Indeed the quotients \Go{en-eq-677-1}{(1)} converge to \(\alpha_1\) very slowly even when the absolute values of the quotients of roots on the right in \Go{en-eq-677-1}{(1)} merely come close to unity. Add to this that the power sums too can be quite troublesome to calculate, and one will attach no particular practical importance to Bernoulli's method of approximation.

Of far greater practical value is a method of approximation devised by \Sp{Graeffe}\Fn{``Die Auflösung der höheren numerischen Gleichungen''\Qm{21}. Zürich 1837.}\Qt{21}{``The Solution of Higher Numerical Equations''} which rests on a principle similar to that of \Sp{Bernoulli}'s method. Graeffe too makes use of the power sums, but his approach is simpler in that he works with one \NFolio{FR1}{246}power sum at a time instead of with pairs of consecutive power sums. For the \(k\)th root of \(p_k\) we have
\[\EqKey{en-eq-679-3}\sqrt[k]{p_k}=\alpha_1\sqrt[k]{1+\left(\frac{\alpha_2}{\alpha_1}\right)^{k}+\left(\frac{\alpha_3}{\alpha_1}\right)^{k}+\cdots+\left(\frac{\alpha_n}{\alpha_1}\right)^{k}}.\tag{3}\]
If again \(|\alpha_1|\) is greater than the absolute values \(|\alpha_2|\), \(|\alpha_3|\), \(\cdots\) of the remaining roots, the radicand on the right in \Go{en-eq-679-3}{(3)} approaches the limit \(1\) as \(k\) increases, and so the \(k\)th root will approach the value \(1\) still faster. Thus we have
\[\EqKey{en-eq-679-4}\alpha_1=\lim_{k=\infty}\sqrt[k]{p_k}.\tag{4}\]
If we use \(\sqrt[k]{p_k}\) as an approximation to \(\alpha_1\), we must of course still find out which of the \(k\) values of this \(k\)th root is the right one.

Now this approach lends itself to an interesting development. We will assume that no two of the absolute values \(|\alpha_1|\), \(|\alpha_2|\), \(\cdots\) are equal and that they are arranged in order of magnitude\Fn{On removing this restrictive condition cf. the article of \Sp{Runge} mentioned on \Go{en-f-FR1-244}{p. 244}, \Go{en-f-FR1-441}{pp. 441} ff.}.
\[\EqKey{en-eq-680-5}|\alpha_1|>|\alpha_2|>|\alpha_3|>\cdots>|\alpha_n|.\tag{5}\]
The two main points of the following argument are then, first, that we do not work with all the power sums \(p_1\), \(p_2\), \(p_3\), \(\cdots\), but only with the \(p_k\) whose indices \(k\) are powers of the number \(2\), and second, that we get approximations simultaneously for all \(n\) roots \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) and not merely for the root \(\alpha_1\) of greatest absolute value.

If the equation we are to solve is
\[\EqKey{en-eq-681-6}f(x)=a_0x^{n}+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n=0\tag{6}\]
then
\[(-1)^{n}f\left(\sqrt{x}\right)f\left(-\sqrt{x}\right)=b_0x^{n}+b_1x^{n-1}+b_2x^{n-2}+\cdots+b_n=0\tag{7}\]
gives us an equation of degree \(n\) whose roots are the squares \(\alpha_1^{2}\), \(\alpha_2^{2}\), \(\cdots\), \(\alpha_n^{2}\) of the roots of equation \Go{en-eq-681-6}{(6)}. The rules for calculating the coefficients \(b\) are
\[\left\{\begin{aligned} &b_0=a_0^{2},\quad b_1=2a_0a_2-a_1^{2},\quad b_2=2a_0a_4-2a_1a_3+a_2^{2}, \\ &b_3=2a_0a_6-2a_1a_5+2a_2a_4-a_3^{2},\quad \cdots. \end{aligned}\right.\tag{8}\]
By repeating the operation we arrive at an equation of degree \(n\) whose roots are the fourth powers \(\alpha_1^{4}\), \(\alpha_2^{4}\), \(\cdots\), \(\alpha_n^{4}\) of the \(\alpha\), and we can continue in the same way to get an equation of degree \(n\)
\[\EqKey{en-eq-681-9}c_0x^{n}+c_1x^{n-1}+c_2x^{n-2}+\cdots+c_n=0\tag{9}\]
whose roots are \(\alpha_1^{k}\), \(\alpha_2^{k}\), \(\cdots\), \(\alpha_n^{k}\), where \(k=2^{\nu}\) is any power of the number \(2\).

\NFolio{FR1}{247}Now to get approximations for \(\alpha_2\), \(\alpha_3\), \(\cdots\) as well as for \(\alpha_1\), let us consider the elementary symmetric functions of the roots of equation \Go{en-eq-681-9}{(9)}, which by \Go{en-eq-314-4}{(4)}, \Go{en-f-FR1-101}{p. 101}, we must write as follows.
\[\EqKey{en-eq-682-10}-\frac{c_1}{c_0}=S(\alpha_1^{k}),\quad \frac{c_2}{c_0}=S(\alpha_1^{k}\alpha_2^{k}),\quad -\frac{c_3}{c_0}=S(\alpha_1^{k}\alpha_2^{k}\alpha_3^{k}),\quad \cdots.\tag{10}\]
The first of these equations gives the power sum \(p_k\). But now we can apply the reasoning we based above on equations \Go{en-eq-679-3}{(3)} and \Go{en-eq-679-4}{(4)} to the remaining equations \Go{en-eq-682-10}{(10)} as well. By \Go{en-eq-680-5}{(5)}, the larger \(k=2^{\nu}\) is, the more the first terms \(\alpha_1^{k}\alpha_2^{k}\), \(\alpha_1^{k}\alpha_2^{k}\alpha_3^{k}\), \(\cdots\) predominate in the sums \(S(\alpha_1^{k}\alpha_2^{k})\), \(S(\alpha_1^{k}\alpha_2^{k}\alpha_3^{k})\), \(\cdots\). Accordingly the quotients
\[-\frac{c_1}{c_0},\quad -\frac{c_2}{c_1},\quad -\frac{c_3}{c_2},\quad \cdots\]
prove to be equal to the respective powers \(\alpha_1^{k}\), \(\alpha_2^{k}\), \(\alpha_3^{k}\), \(\cdots\) multiplied by factors that approach unity as \(k\) increases. We thus arrive at the following theorem: \emph{The larger \(k=2^{\nu}\) is, the more accurate are the approximation formulas}
\[\EqKey{en-eq-682-11}\alpha_1=\sqrt[k]{-\frac{c_1}{c_0}},\quad \alpha_2=\sqrt[k]{-\frac{c_2}{c_1}},\quad \alpha_3=\sqrt[k]{-\frac{c_3}{c_2}},\quad \cdots\tag{11}\]
\emph{where in each case we must make a separate investigation to find the right one among the \(k\) values of the root.}

Take for example the cubic equation
\[x^{3}+x^{2}-4x-3=0,\]
which has three real roots belonging to the intervals
\[-3<\alpha_1<-2,\quad 1<\alpha_2<2,\quad -1<\alpha_3<0.\]
The equations for the \(2\)nd, \(4\)th, \(8\)th and \(16\)th powers of these roots are
\[\begin{gathered} x^{3}-9x^{2}+22x-9=0, \\ x^{3}-37x^{2}+322x-81=0, \\ x^{3}-725x^{2}+97690x-6561=0. \\ x^{3}-330245x^{2}+9533822650x-43046721=0. \end{gathered}\]
If we treat the last equation as equation \Go{en-eq-681-9}{(9)}, we get from \Go{en-eq-682-11}{(11)} for \(k=16\) the approximations
\[\alpha_1=-2,2127,\quad \alpha_2=1,9001,\quad \alpha_3=-0,7135.\]
Since we can easily establish the inequalities
\[-2,20<\alpha_1<-2,19,\quad 1,91<\alpha_2<1{.}92,\quad -0,7136<\alpha_3<-0,7135\]
the approximation \(\alpha_3\) is accurate to four decimal places, while the other two are certainly off by more than a unit in the second decimal place.

\NFolio{FR1}{248}\Head{\SecKey{2.3-s3}\HeadMark{2.3-h684}{§ 3. Lagrange’s Method of Approximation}§ 3. Lagrange's Method of Approximation.}
\Sp{Lagrange} based a method for finding approximations to the real roots of equations with real coefficients on a few of the main formulas of the theory of continued fractions\Fn{Cf. J. L. \Sp{Lagrange}, ``De la résolution des équations numériques de tous les degrés,''\Qm{22} Paris (1798), Chap. 3.}\Qt{22}{``On the solution of numerical equations of all degrees''}. Let us first recall these formulas.

If \(\alpha\) is any positive real number, we mean by \(E(\alpha)\) the greatest integer that does not exceed \(\alpha\). Write \(E(\alpha)=e_0\) for short. We then have
\[\EqKey{en-eq-686-1}\alpha=e_0+\eta_0\tag{1}\]
where \(\eta_0\) is a real number in the interval \(0\leqq\eta_0<1\). If \(\eta_0>0\), put
\[E(\eta_0^{-1})=e_1,\quad \eta_0^{-1}=e_1+\eta_1\]
where we again have \(0\leqq\eta_1<1\). Formula \Go{en-eq-686-1}{(1)} gives
\[\EqKey{en-eq-686-2}\alpha=e_0+\frac{1}{e_1+\eta_1}.\tag{2}\]
If we also have \(\eta_1>0\), put next
\[E(\eta_1^{-1})=e_2,\quad \eta_1^{-1}=e_2+\eta_2,\quad 0\leqq\eta_2<1\]
whereupon equation \Go{en-eq-686-2}{(2)} gives us as a ``three-term continued fraction'' for \(\alpha\)
\[\EqKey{en-eq-686-3}\alpha=e_0+\frac{1}{e_1+\frac{1}{e_2+\eta_2}}.\tag{3}\]
We can continue the expansion as long as the ``remainder'' \(\eta\) does not vanish. Suppose that in this way we get as a ``\emph{continued fraction of \(\nu\) terms}'' for \(\alpha\)
\[\EqKey{en-eq-686-4}\alpha=e_0+\frac{1}{e_1+\frac{1}{e_2+\ddots+\frac{1}{e_{\nu-1}+\eta_{\nu-1}}}}.\tag{4}\]
As a short way of writing such a continued fraction we will use the symbol
\[(e_0,e_1,e_2,\cdots,e_{\nu-1};\eta_{\nu-1}).\tag{5}\]
Here \(e_0\) is a nonnegative integer and \(e_1\), \(e_2\), \(\cdots\), \(e_{\nu-1}\) are certain positive integers. They are called the ``\emph{partial denominators}'' of the continued fraction.

If \(\eta_{\nu-1}=0\), the continued fraction expansion breaks off at the partial denominator \(e_{\nu-1}\). The expansion breaks off in this way if and only if \(\alpha\) is a rational fraction \(\frac{p}{q}\). In this case we simply come back to the division process for finding the greatest \NFolio{FR1}{249}common divisor of \(p\) and \(q\), the partial denominators \(e\) of the continued fraction being the quotients in the divisions (cf. \Go{en-f-FR1-13}{pp. 13} ff.). If \(\alpha\) is irrational, all the numbers \(\eta\) are irrational too, and the continued fraction process never comes to an end.

Equations \Go{en-eq-686-1}{(1)}, \Go{en-eq-686-2}{(2)} and \Go{en-eq-686-3}{(3)} give us the following expressions for \(\alpha\).
\[\left\{\begin{aligned} &\alpha=e_0+\eta_0,\quad \alpha=\frac{(e_0e_1+1)+e_0\eta_1}{e_1+\eta_1}, \\ &\alpha=\frac{(e_0e_1e_2+e_0+e_2)+(e_0e_1+1)\eta_2}{(e_1e_2+1)+e_1\eta_2}. \end{aligned}\right.\tag{6}\]
These formulas all take the form
\[\EqKey{en-eq-688-7}\alpha=\frac{p_{\nu}+p_{\nu-1}\eta_{\nu-1}}{q_{\nu}+q_{\nu-1}\eta_{\nu-1}},\quad \nu=1,2,3\tag{7}\]
where the \(p\), \(q\) have the following meanings.
\[\EqKey{en-eq-688-8}\left\{\begin{aligned} &p_0=1, & &p_1=e_0, & &p_2=e_0e_1+1, & &p_3=e_0e_1e_2+e_0+e_2,\quad \cdots, \\ &q_0=0, & &q_1=1, & &q_2=e_1, & &q_3=e_1e_2+1,\quad \cdots. \end{aligned}\right.\tag{8}\]
The integers \(p\), \(q\) so defined satisfy the recurrence formulas
\[\EqKey{en-eq-688-9}p_{\nu+1}=e_{\nu}p_{\nu}+p_{\nu-1},\quad q_{\nu+1}=e_{\nu}q_{\nu}+q_{\nu-1}.\tag{9}\]
It is easy to show by induction that equations \Go{en-eq-688-9}{(9)} and \Go{en-eq-688-7}{(7)} hold in general. For we get from \Go{en-eq-686-4}{(4)} the continued fraction of \((\nu+1)\) terms for \(\alpha\) by putting for \(\eta_{\nu-1}\) the expression
\[\eta_{\nu-1}=\frac{1}{e_{\nu}+\eta_{\nu}}.\]
But this substitution turns equation \Go{en-eq-688-7}{(7)} into
\[\alpha=\frac{(e_{\nu}p_{\nu}+p_{\nu-1})+p_{\nu}\eta_{\nu}}{(e_{\nu}q_{\nu}+q_{\nu-1})+q_{\nu}\eta_{\nu}}\]
so that if \Go{en-eq-688-9}{(9)} holds we do indeed arrive at equation \Go{en-eq-688-7}{(7)} formed with \((\nu+1)\) in place of \(\nu\). We thus have the following theorem: \emph{On converting the continued fraction} \Go{en-eq-686-4}{(4)} \emph{into an ordinary fraction we get for \(\alpha\) the expression} \Go{en-eq-688-7}{(7)}, \emph{where the \(p\), \(q\) are integers that we calculate from their initial values} \Go{en-eq-688-8}{(8)} \emph{by the recurrence formulas}
\[\EqKey{en-eq-688-10}p_{k+1}=e_kp_k+p_{k-1},\quad q_{k+1}=e_kq_k+q_{k-1}.\tag{10}\]
\emph{Apart from \(q_0=0\) all the \(p\), \(q\) are positive integers, and in particular the \(q\) satisfy the inequalities}
\[\EqKey{en-eq-688-11}q_1\leqq q_2<q_3<q_4<\cdots\tag{11}\]
\emph{where equality in the first place occurs only for \(e_1=1\).}

The equation
\[(e_0,e_1,\cdots,e_{\nu-1};\eta_{\nu-1})=\frac{p_{\nu}+p_{\nu-1}\eta_{\nu-1}}{q_{\nu}+q_{\nu-1}\eta_{\nu-1}}\]
\NFolio{FR1}{250}is an identity in \(\eta_{\nu-1}\) and so remains true when we put \(\eta_{\nu-1}=0\). \emph{Thus \(\frac{p_{\nu}}{q_{\nu}}\) is the value of the continued fraction broken off at the partial denominator \(e_{\nu-1}\),}
\[\frac{p_{\nu}}{q_{\nu}}=e_0+\frac{1}{e_1+\frac{1}{e_2+\ddots+\frac{1}{e_{\nu-1}}}}.\tag{12}\]
We call this fraction the ``\emph{\(\nu\)th convergent}'' of the continued fraction expansion of \(\alpha\), a name the following argument will justify.

Eliminating \(e_k\) from \Go{en-eq-688-10}{(10)} gives
\[(p_{k+1}q_k-q_{k+1}p_k)=-(p_kq_{k-1}-q_kp_{k-1}).\]
Since this equation holds for all the indices \(k=1,\penalty300 2,\penalty300 3,\penalty300 \cdots\) and we have moreover \(p_1q_0-q_1p_0=-1\), \emph{the numerators and denominators of two consecutive convergents satisfy the relation}
\[p_kq_{k-1}-q_kp_{k-1}=(-1)^{k},\quad k=1,2,3,\cdots.\tag{13}\]
From this we get
\[\EqKey{en-eq-690-14}\frac{p_k}{q_k}-\frac{p_{k-1}}{q_{k-1}}=\frac{(-1)^{k}}{q_kq_{k-1}},\quad k=2,3,4,\cdots.\tag{14}\]
If for the moment we regard \(\eta_{\nu-1}\) as a real variable, \(\alpha\) is a linear function of \(\eta_{\nu-1}\), and we deduce from \Go{en-eq-688-7}{(7)} that
\[\frac{d\alpha}{d\eta_{\nu-1}}=\frac{(-1)^{\nu-1}}{(q_{\nu}+q_{\nu-1}\eta_{\nu-1})^{2}}.\]
Thus as \(\eta_{\nu-1}\) increases from \(0\), \(\alpha\) itself will increase or decrease from the initial value \(\frac{p_{\nu}}{q_{\nu}}\) according as \(\nu\) is odd or even. Unless \(\eta_{\nu-1}\) vanishes, this number lies in the interval \(0<\eta_{\nu-1}<1\). We thus have the following theorem: \emph{As long as the continued fraction expansion of \(\alpha\) has not come to an end through the vanishing of \(\eta_{\nu-1}\) (which happens only for a rational number \(\alpha\)), we have the inequalities}
\[\frac{p_1}{q_1}<\alpha,\quad \frac{p_2}{q_2}>\alpha,\quad \frac{p_3}{q_3}<\alpha,\quad \frac{p_4}{q_4}>\alpha\cdots.\tag{15}\]
Thus \(\alpha\) lies between any two consecutive convergents. By \Go{en-eq-688-11}{(11)} and \Go{en-eq-690-14}{(14)} the differences between consecutive convergents decrease as \(k\) increases, and in the case of a nonterminating continued fraction they approach the limit \(0\) for \(\lim k=\infty\). \emph{In this case in particular the convergents thus give us two sequences of approximations with the common limit \(\alpha\).}

To find the nonzero real roots of a real equation \(f(x)=0\) of degree \(n\) which we suppose so prepared that it \NFolio{FR1}{251}has only simple roots, we now proceed by \Sp{Lagrange}'s method as follows. We aim at finding a positive root \(\alpha\), taking the equation \(f(-x)=0\) as our starting point for any negative roots. Suppose we have found that at least one root \(\alpha\) lies between the two integers \(e_0\) and \((e_0+1)\). We then put
\[\alpha=e_0+\frac{1}{x_1}\tag{16}\]
so that \(x_1>1\) and \(x_1\) satisfies the equation
\[f\left(e_0+\frac{1}{x_1}\right)=f(e_0)+f'(e_0)\cdot\frac{1}{x_1}+\frac{f''(e_0)}{2!}\cdot\frac{1}{x_1^{2}}+\cdots+\frac{f^{(n)}(e_0)}{n!}\cdot\frac{1}{x_1^{n}}=0\]
which we put in the form
\[\EqKey{en-eq-691-17}f_1(x_1)=f(e_0)x_1^{n}+f'(e_0)x_1^{n-1}+\frac{f''(e_0)}{2!}x_1^{n-2}+\cdots+\frac{f^{(n)}(e_0)}{n!}=0.\tag{17}\]
This equation has at least one root \(x_1>1\). Suppose it turns out to have at least one root in the interval between the two integers \(e_1>0\) and \((e_1+1)\). We put
\[x_1=e_1+\frac{1}{x_2}\]
form an equation \(f_2(x_2)=0\) for \(x_2\) on the pattern of \Go{en-eq-691-17}{(17)}, and go on in the same way. As long as we keep finding several roots \(x_k\), \(x_k'\), \(\cdots\) in the intervals \((e_k,e_k+1)\), we are dealing with the common beginning of the continued fraction expansions of several roots \(\alpha\), \(\alpha'\), \(\cdots\) of \(f(x)=0\). But as soon as only one \(x_k\) lies in the interval in question, we are dealing with the continued fraction expansion
\[\alpha=e_0+\frac{1}{e_1+\frac{1}{e_2+\ddots}}\]
of just one root \(\alpha\) of \(f(x)=0\). \emph{The convergents of the continued fraction then give us the approximations to \(\alpha\).}

Let us apply the method to the equation
\[x^{3}+x^{2}-4x-3=0\]
already considered on \Go{en-f-FR1-247}{p. 247}, to determine more closely the root \(\alpha\) in the interval \(1<\alpha<2\). Here we find without any particular trouble the continued fraction
\[\alpha=(1,1,10,2,1,1,2,1,12,\cdots)\]
whose convergents are
\[\begin{gathered} \frac{p_1}{q_1}=1,\quad \frac{p_2}{q_2}=2,\quad \frac{p_3}{q_3}=\frac{21}{11},\quad \frac{p_4}{q_4}=\frac{44}{23},\quad \frac{p_5}{q_5}=\frac{65}{34},\quad \frac{p_6}{q_6}=\frac{109}{57}, \\ \frac{p_7}{q_7}=\frac{283}{148},\quad \frac{p_8}{q_8}=\frac{392}{205},\quad \frac{p_9}{q_9}=\frac{4987}{2608},\quad \cdots. \end{gathered}\]
\NFolio{FR1}{252}Calculating the last two convergents to six decimal places gives
\[\frac{p_8}{q_8}=1,912195\cdots,\quad \frac{p_9}{q_9}=1,912193\cdots.\]
Thus the value \(\alpha=1,912193\) falls short by less than three units in the sixth decimal place.

\Head{\SecKey{2.3-s4}\HeadMark{2.3-h693}{§ 4. Laguerre’s Method of Approximation}§ 4. Laguerre's Method of Approximation.}
\Sp{Laguerre}\Fn{``Sur une méthode pour obtenir par approximation les racines d'une équation algébrique, qui a toutes ses racines réelles,''\Qm{23} Annales de Mathémat., 2nd series, vol. 19 (1880) or Oeuvres de Laguerre, Paris (1898), vol. 1, p. 87.}\Qt{23}{``On a method for finding by approximation the roots of an algebraic equation all of whose roots are real''} has given a somewhat deeper method of finding approximations to the roots of an equation, which we can develop by calculations in the theory of invariants. He considers only the case of an equation of degree \(n\) whose roots \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) are all real and distinct, and we may suppose them arranged in increasing order. The last theorem on \Go{en-f-FR1-209}{p. 209} already referred to this case. The calculations we are to make here follow on directly from those we made there. We make just a few unimportant changes in notation to simplify the formulas.

By \Go{en-eq-103-14}{(14)}, \Go{en-f-FR1-30}{p. 30}, we have the equation
\[\sum_{k=1}^{n}\frac{1}{x-\alpha_k}=\frac{f'(x)}{f(x)}.\]
Differentiating once more with respect to \(x\) gives
\[\EqKey{en-eq-695-1}\sum_{k=1}^{n}\left(\frac{1}{x-\alpha_k}\right)^{2}=\frac{f'(x)^{2}-f(x)f''(x)}{f(x)^{2}}.\tag{1}\]
If \(x\) is a real value different from the \(\alpha_k\), the \(n\) terms on the left are all finite and positive. Thus for this value \(x\) and any root \(\alpha\) we have
\[\frac{1}{(x-\alpha)^{2}}<\frac{f'(x)^{2}-f(x)f''(x)}{f(x)^{2}}\]
from which in turn we get
\[|x-\alpha|>\frac{|f(x)|}{+\sqrt{f'(x)^{2}-f(x)f''(x)}}.\tag{2}\]
If we denote the quantity on the right simply by \(b\), it follows that no root \(\alpha\) can lie in the interval \((x-b,x+b)\). If, then, we chose \(x\), say, between \(\alpha_k\) and \(\alpha_{k+1}\), we have in \(x_1=x-b\) and \(x_2=x+b\) first approximations to \(\alpha_k\) and \(\alpha_{k+1}\), inasmuch as these two values \(x_1\) and \(x_2\) are certainly nearer than \(x\) to \(\alpha_k\) and \(\alpha_{k+1}\), respectively.

\NFolio{FR1}{253}We will now develop this basic idea of Laguerre's much further. We will first write formula \Go{en-eq-695-1}{(1)} in homogeneous form. In place of \(x\) we substitute the quotient \(\frac{x}{y}\) of two homogeneous variables and correspondingly write \(\frac{\alpha_k}{\beta_k}\) in place of each root \(\alpha_k\). Then
\[\EqKey{en-eq-696-3}y^{n}f\left(\frac{x}{y}\right)=\varphi(x,y)\tag{3}\]
is a binary form of degree \(n\). Partial differentiation with respect to \(x\) and \(y\) gives
\[\EqKey{en-eq-696-4}y^{n-1}f'\left(\frac{x}{y}\right)=\frac{\partial\varphi}{\partial x},\quad ny^{n-1}f\left(\frac{x}{y}\right)-xy^{n-2}f'\left(\frac{x}{y}\right)=\frac{\partial\varphi}{\partial y}\tag{4}\]
and for the second partial derivatives of \(\varphi(x,y)\)
\[\EqKey{en-eq-696-5}\left\{\begin{aligned} y^{n-2}f''\left(\frac{x}{y}\right)&=\frac{\partial^{2}\varphi}{\partial x^{2}}, \\ (n-1)y^{n-2}f'\left(\frac{x}{y}\right)-xy^{n-3}f''\left(\frac{x}{y}\right)&=\frac{\partial^{2}\varphi}{\partial x\partial y}, \\ n(n-1)y^{n-2}f\left(\frac{x}{y}\right)-2(n-1)xy^{n-3}f'\left(\frac{x}{y}\right)+x^{2}y^{n-4}f''\left(\frac{x}{y}\right)&=\frac{\partial^{2}\varphi}{\partial y^{2}}. \end{aligned}\right.\tag{5}\]
With an immaterial change in equation \Go{en-eq-585-16}{(16)}, \Go{en-f-FR1-209}{p. 209}, let us now define the Hessian \(H(x,y)\) of the form \(\varphi(x,y)\) by
\[(n-1)H(x,y)=\frac{\partial^{2}\varphi(x,y)}{\partial x^{2}}\frac{\partial^{2}\varphi(x,y)}{\partial y^{2}}-\left(\frac{\partial^{2}\varphi(x,y)}{\partial x\partial y}\right)^{2}.\tag{6}\]
From \Go{en-eq-696-5}{(5)} we then find
\[H(x,y)=-y^{2n-4}\left[(n-1)f'\left(\frac{x}{y}\right)^{2}-nf\left(\frac{x}{y}\right)f''\left(\frac{x}{y}\right)\right]\]
from which, using the first equation \Go{en-eq-696-4}{(4)}, we deduce
\[\left(\frac{\partial\varphi(x,y)}{\partial x}\right)^{2}-y^{2}H(x,y)=ny^{2n-2}\left[f'\left(\frac{x}{y}\right)^{2}-f\left(\frac{x}{y}\right)f''\left(\frac{x}{y}\right)\right].\]
If we write simply \(\varphi_x'(x,y)\) for the partial derivative in the first term on the left, we get the following \emph{homogeneous form of equation} \Go{en-eq-695-1}{(1)}.
\[\EqKey{en-eq-696-7}\sum_{k=1}^{n}\left(\frac{\beta_k}{x\beta_k-y\alpha_k}\right)^{2}=\frac{\varphi_x'(x,y)^{2}-y^{2}H(x,y)}{n\varphi(x,y)^{2}}.\tag{7}\]

As we explained on \Go{en-f-FR1-206}{p. 206}, we think of the real axis as closed at infinity. In homogeneous notation the ``point'' \(\infty\) no longer has a special position. It is given by \(y=0\). Now to put formula \Go{en-eq-696-7}{(7)} in invariant form we take \(\xi:\eta\) to be any point of the real axis, provided only that it coincides with no zero of the form \(\varphi(x,y)\). Then \(\xi\), \(\eta\) are two \NFolio{FR1}{254}numbers that do not both vanish. With them we associate two further real numbers \(d\), \(b\) in such a way that
\[s=d\xi-b\eta>0.\tag{8}\]
We then make the substitution with nonvanishing determinant \(s\)
\[\EqKey{en-eq-697-9}x=dx'-by',\quad y=-\eta x'+\xi y'\tag{9}\]
and wish to find its effect on equation \Go{en-eq-696-7}{(7)}. Since the letter \(f\) is now free, we put
\[\EqKey{en-eq-697-10}\varphi(x,y)=\varphi(dx'-by',-\eta x'+\xi y')=f(x',y').\tag{10}\]
For the zeros \(\alpha_k':\beta_k'\) of this form we have
\[\alpha_k=d\alpha_k'-b\beta_k',\quad \beta_k=-\eta\alpha_k'+\xi\beta_k'\tag{11}\]
from which it follows that
\[\beta_kx-\alpha_ky=s(\beta_k'x'-\alpha_k'y').\tag{12}\]
From \Go{en-eq-697-10}{(10)} and \Go{en-eq-697-9}{(9)} we get further
\[\varphi_x'(x,y)=\frac{1}{s}\left(\xi\frac{\partial f(x',y')}{\partial x'}+\eta\frac{\partial f(x'y')}{\partial y'}\right)=\frac{1}{s}P_1(x',y'|\xi,\eta)\tag{13}\]
if we define the first polar of the form \(f(x,y)\) by
\[P_1(x,y|\xi,\eta)=\xi\frac{\partial f(x,y)}{\partial x}+\eta\frac{\partial f(x,y)}{\partial y}.\tag{14}\]
Finally for \(H(x,y)\) as a covariant of weight \(2\) we have
\[H(x,y)=s^{-2}H'(x',y')\tag{15}\]
where on the right we mean the Hessian of the binary form \(f(x',y')\) of degree \(n\). If we now drop the superscripts on the new variables \(x'\), \(y'\), on the \(\alpha_k'\), \(\beta_k'\) and on \(H'\), \emph{we get the following invariant form of equation} \Go{en-eq-695-1}{(1)}.
\[\EqKey{en-eq-697-16}\sum_{k=1}^{n}\left(\frac{\beta_k\xi-\alpha_k\eta}{\beta_kx-\alpha_ky}\right)^{2}=\frac{P_1(x,y|\xi,\eta)^{2}-(\eta x-\xi y)^{2}H(x,y)}{nf(x,y)^{2}}\tag{16}\]
\emph{where \(\xi:\eta\) is any point we please, provided only that it coincides with no zero of \(f(x,y)\).} We get back to equation \Go{en-eq-696-7}{(7)} if we choose for \(\xi:\eta\) the point \(\infty\).

Let us now go straight back to taking for \(f(x,y)\) the form we get by multiplying the function \(f(x)\) by \(y^{n}\). The \(n\) zeros \(\alpha_k:\beta_k\) of the form \(f(x,y)\) are then, as we assumed, all real and distinct. For brevity we will again call them simply \(\alpha_k\) as at first, and we keep to the assumption that \(\alpha_1<\alpha_2<\cdots<\alpha_n\). For the expression on the right in \Go{en-eq-697-16}{(16)} let us write \(\Phi(x,y|\xi,\eta)\) for short.
\[\Phi(x,y|\xi,\eta)=\frac{P_1(x,y|\xi,\eta)^{2}-(\eta x-\xi y)^{2}H(x,y)}{nf(x,y)^{2}}.\tag{17}\]
\NFolio{FR1}{255}Since it is identical with the sum on the left in \Go{en-eq-697-16}{(16)}, it must always be positive. This is clear also from the fact that by \Go{en-f-FR1-209}{p. 209} the Hessian \(H(x,y)\) is always negative in the case of the function \(f(x)\) before us.

Laguerre's argument, which we have already sketched briefly above in connection with equation \Go{en-eq-695-1}{(1)}, now runs as follows. Choose the point \(x:y\) once and for all, distinct both from the point \(\xi:\eta\) and from any zero of \(f(x,y)\). We calculate the corresponding finite positive value
\[\Phi=\Phi(x,y|\xi,\eta).\tag{18}\]
With two new homogeneous variables \(X\), \(Y\) we form the function
\[\EqKey{en-eq-699-19}F(X,Y)=\left(\frac{Y\xi-X\eta}{Yx-Xy}\right)^{2}.\tag{19}\]
It is a rational function of the second degree in \(X:Y\), nowhere negative along the real axis, vanishing once, namely at the point \(\xi:\eta\), and becoming infinite once, namely at the point \(x:y\). For any one of the \(n\) zeros \(\alpha_k:\beta_k\) of \(f(x,y)\) we have
\[\EqKey{en-eq-699-20}F(\alpha_k,\beta_k)<\Phi\tag{20}\]
since by \Go{en-eq-697-16}{(16)} only the sum of all \(n\) values \(F(\alpha_k,\beta_k)\), formed for \(k=1,\penalty300 2,\penalty300 \cdots,\penalty300 n\), equals \(\Phi\). Accordingly, starting at the point \(x:y\), let us trace out in either direction the segments as far as the two nearest zeros of \(f(x,y)\), if need be thinking of the real axis as closed at infinity. Then \(F(X,Y)\) will decrease from the value \(+\infty\) to two values which by \Go{en-eq-699-20}{(20)} are less than \(\Phi\). Thus on either side \(F(X,Y)\) will pass through the value \(\Phi\) at least once before the moving point \(X:Y\) reaches the zeros of \(f(x,y)\). But on either side \(F(X,Y)\) can pass through the value \(\Phi\) only once, since the equation \(F(X,Y)=\Phi\), or written out in full
\[\EqKey{en-eq-699-21}(X\eta-Y\xi)^{2}-(Xy-Yx)^{2}\Phi(x,y|\xi,\eta)=0\tag{21}\]
is quadratic in \(X:Y\). Calling the two solutions of this quadratic equation \(X:Y\) and \(X':Y'\), the first being the smaller, we have the following theorem: \emph{The points \(X:Y\) and \(X':Y'\) divide the real axis, thought of as closed at infinity, into two parts of which we can say this. One contains the point \(x:y\), the other all the zeros of \(f(x,y)\) and also the point \(\xi:\eta\).}

We will state the result separately for two cases. In the first the point \(x:y\) lies between \(\alpha_k:\beta_k\) and \(\alpha_{k+1}:\beta_{k+1}\), and in the second it is the point \(\infty\), where we may put \(x=1\), \(y=0\). \emph{If we choose \(x:y\) between two consecutive roots \(\alpha_k\), \(\alpha_{k+1}\), we have the inequalities}
\[\EqKey{en-eq-700-22}\frac{\alpha_k}{\beta_k}<\frac{X}{Y}<\frac{x}{y}<\frac{X'}{Y'}<\frac{\alpha_{k+1}}{\beta_{k+1}}\tag{22}\]
\NFolio{FR1}{256}\emph{so that \(X:Y\) lies nearer to \(\alpha_k\) and \(X':Y'\) nearer to \(\alpha_{k+1}\) than does \(x:y\).} In the second case we find the following theorem: \emph{The two solutions of the equation}
\[(X\eta-Y\xi)^{2}-Y^{2}\Phi(1,0|\xi,\eta)=0\tag{23}\]
\emph{give two bounds within which lie all the roots of \(f(x,y)=0\) and also the point \(\xi:\eta\).}
\[\EqKey{en-eq-700-24}\frac{X}{Y}<\frac{\alpha_1}{\beta_1}<\frac{\alpha_2}{\beta_2}<\cdots<\frac{\alpha_n}{\beta_n}<\frac{X'}{Y'}.\tag{24}\]

We are free to choose the point \(\xi:\eta\), and on this choice depend the two roots \(X:Y\) of the quadratic equation \Go{en-eq-699-21}{(21)}. The question arises how to choose \(\xi:\eta\) so that the two roots of equation \Go{en-eq-699-21}{(21)} give in \Go{en-eq-700-22}{(22)} the best possible approximations to the values \(\alpha_k:\beta_k\) and \(\alpha_{k+1}:\beta_{k+1}\) or, in \Go{en-eq-700-24}{(24)}, the closest possible bounds for all the roots. Thus we have to calculate the extreme values of \(X:Y\) as \(\xi:\eta\) varies. The condition for an extreme value \(X:Y\) is that the first derivative of \(X:Y\) with respect to \(\xi:\eta\) vanish. Now on dividing equation \Go{en-eq-699-21}{(21)} by \(\eta^{2}Y^{2}\) we get a relation of the second degree both in \(X:Y\) and in \(\xi:\eta\). The condition just stated then amounts to requiring that the derivative of the left side of this relation with respect to \(\xi:\eta\) vanish. Thus the quadratic equation for \(\xi:\eta\) is to have a double solution, which will then also be real. \emph{We therefore prefer the point \(\xi:\eta\) for which the discriminant of the binary quadratic form in \(\xi\), \(\eta\) on the left in} \Go{en-eq-699-21}{(21)} \emph{vanishes.}

After multiplication by \(nf^{2}\) let this form read
\[A\xi^{2}+2B\xi\eta+C\eta^{2}.\]
The coefficients \(A\), \(B\), \(C\) then have the values
\[\begin{aligned} A&=nf^{2}Y^{2}-(Xy-Yx)^{2}(f_x'^{2}-y^{2}H), \\ B&=-nf^{2}XY-(Xy-Yx)^{2}(f_x'f_y'+xyH), \\ C&=nf^{2}X^{2}-(Xy-Yx)^{2}(f_y'^{2}-x^{2}H), \end{aligned}\]
where \(x\), \(y\) are the arguments of \(f\), \(H\), \(f_x'\), \(f_y'\). To expand the equation \(B^{2}-AC=0\) we need a short intermediate calculation in which we must use Euler's relation \(xf_x'+yf_y'=nf\). After removing the extraneous factors we arrive at the equation
\[\EqKey{en-eq-702-25}(Xf_x'+Yf_y')^{2}+(n-1)(Xy-Yx)^{2}H=0.\tag{25}\]

We return to nonhomogeneous notation by means of formulas \Go{en-eq-696-3}{(3)} ff., in which we must put \(f(x,y)\) in place of the form \(\varphi(x,y)\). Put further \(Y=1\), and if, to begin with, the point \(x:y\) lies between the \(k\)th and \((k+1)\)th roots of \(f(x)\), put \(y=1\) as well. We then arrive at the following theorem, which gives Laguerre's method of approximation: \emph{If the real equation \(f(x)=0\) of degree \(n\) has} \NFolio{FR1}{257}\emph{all its roots \(\alpha_1<\alpha_2<\cdots<\alpha_n\) real and distinct, and if \(x\) lies between \(\alpha_k\) and \(\alpha_{k+1}\), then the two values}
\[\EqKey{en-eq-703-26}X,X'=x-\frac{nf(x)}{f'(x)\pm\sqrt{(n-1)^{2}f'(x)^{2}-n(n-1)f(x)f''(x)}}\tag{26}\]
\emph{satisfy the inequalities}
\[\EqKey{en-eq-703-27}\alpha_k<X<x<X'<\alpha_{k+1}\tag{27}\]
\emph{and may serve as first approximations to \(\alpha_k\) and \(\alpha_{k+1}\).} To improve the accuracy, take \(X\) or \(X'\), as the case may be, for the value \(x\) and apply the rule again. To find two outer bounds for all the roots \(\alpha_k\) we substitute in \Go{en-eq-702-25}{(25)}
\[f(x,y)=a_0x^{n}+a_1x^{n-1}y+a_2x^{n-2}y^{2}+\cdots,\]
calculate \(f_x'\), \(f_y'\) and \(H\) for \(x=1\), \(y=0\), \(Y=1\) and solve the resulting equation for \(X\). We have the following theorem: \emph{All the roots \(\alpha_k\) of our equation \(f(x)=0\) lie within the two bounds}
\[\EqKey{en-eq-703-28}X,X'=\frac{1}{na_0}\left(-a_1\pm\sqrt{(n-1)^{2}a_1^{2}-2n(n-1)a_0a_2}\right).\tag{28}\]
If we use these two numbers as approximations to the smallest and the largest roots \(\alpha_1\) and \(\alpha_n\), we can calculate closer approximations from them by rule \Go{en-eq-703-26}{(26)}.

Laguerre's formula \Go{en-eq-703-26}{(26)} is of the same kind as Newton's rule of approximation \Go{en-eq-670-2}{(2)}, \Go{en-f-FR1-242}{p. 242}, but is a considerable refinement of it. Let us test its usefulness on the cubic equation
\[\EqKey{en-eq-704-29}f(x)=x^{3}+x^{2}-4x-3=0\tag{29}\]
which we have considered several times and whose three roots
\[\alpha_1=-2,19\cdots,\quad \alpha_2=-0,7135\cdots,\quad \alpha_3=1,91219\cdots\]
we have already calculated above to the number of decimal places given here. Equation \Go{en-eq-703-28}{(28)} gives
\[\frac{1}{3}\left(-1-\sqrt{52}\right)<\alpha_1<\alpha_2<\alpha_3<\frac{1}{3}\left(-1+\sqrt{52}\right).\]
The bounds are \(-2,737\cdots\) and \(2,07\cdots\), so that the upper bound at any rate differs from \(\alpha_3\) by less than two units in the first decimal place. To get approximations to \(\alpha_2\) and \(\alpha_3\) let us choose \(x=0\). The chain of inequalities \Go{en-eq-703-27}{(27)} then reads
\[\alpha_2<-0,6428\cdots<0<1,5<\alpha_3.\]
If we next put \(x=-0,6\) on the one hand and \(x=1,5\) on the other, we already get the good approximations
\[\alpha_2<-0,71315\cdots,\quad 1,9117\cdots<\alpha_3.\]
\NFolio{FR1}{258}To approach \(\alpha_3\) from the right we can also put \(x=2\) in \Go{en-eq-703-26}{(26)} and find
\[\alpha_3<\frac{122-\sqrt{123}}{58}=1,91223\cdots\]
a value now too large by less than five units in the fifth place.

\Head{\SecKey{2.3-s5}\HeadMark{2.3-h705}{§ 5. Trigonometric Solution of Cubic Equations}§ 5. Trigonometric Solution of Cubic Equations.}
For an approximate solution of cubic equations we can use the trigonometric tables. Write the equation in the form
\[\EqKey{en-eq-706-1}x^{3}\pm px-q=0\tag{1}\]
so that Cardano's formula \Go{en-eq-498-25}{(25)}, \Go{en-f-FR1-178}{p. 178}, gives as the solution
\[x=\sqrt[3]{\frac{q+w}{2}}+\sqrt[3]{\frac{q-w}{2}},\quad w=\sqrt{q^{2}\pm\frac{4}{27}p^{3}}.\tag{2}\]
We leave aside the simple cases \(q=0\), \(p=0\) or \(w=0\). Let the number \(q\) be positive, that is, let the constant term of the equation be negative. If need be, we can secure this by passing to the equation for \(-x\). Let \(p\) too be positive. The double sign in \Go{en-eq-706-1}{(1)} allows for both possibilities of a positive or a negative coefficient of the linear term.

Suppose first that the upper sign holds in \Go{en-eq-706-1}{(1)}. Then the discriminant of the equation is negative, \(w\) is real, and we have one real and two complex roots. In this case there is a definite acute angle \(\vartheta\) satisfying the equation
\[\EqKey{en-eq-707-3}q=\operatorname{cotg}\vartheta\sqrt{\frac{4p^{3}}{27}}\tag{3}\]
From this we easily find
\[w=\frac{1}{\sin\vartheta}\sqrt{\frac{4p^{3}}{27}}\tag{4}\]
and we have the following theorem: \emph{If in} \Go{en-eq-706-1}{(1)} \emph{the upper sign holds, we can calculate the roots of the cubic equation by means of the acute auxiliary angle \(\vartheta\) found from} \Go{en-eq-707-3}{(3)} \emph{in the form}
\[x=\sqrt{\frac{p}{3}}\left(\varrho^{\nu}\sqrt[3]{\operatorname{cotg}\frac{\vartheta}{2}}-\varrho^{-\nu}\sqrt[3]{\operatorname{tg}\frac{\vartheta}{2}}\right),\quad \nu=0,1,2\tag{5}\]
\emph{where \(\varrho\) is the complex cube root of unity \(\frac{-1+i\sqrt{3}}{2}\).}

If the lower sign holds in \Go{en-eq-706-1}{(1)} but \(27q^{2}>4p^{3}\), then \(w\) stays real, and we again have one real and two complex roots. We now have a definite acute angle \(\vartheta\) satisfying the equation
\[\EqKey{en-eq-708-6}q=\frac{1}{\sin\vartheta}\sqrt{\frac{4p^{3}}{27}}\tag{6}\]
\NFolio{FR1}{259}in terms of which, conversely, \(w\) can now be written
\[w=\operatorname{cotg}\vartheta\sqrt{\frac{4p^{3}}{27}}.\tag{7}\]
We arrive easily at the following theorem: \emph{If in} \Go{en-eq-706-1}{(1)} \emph{the lower sign holds and \(27q^{2}>4p^{3}\), then with the aid of the acute auxiliary angle \(\vartheta\) defined by} \Go{en-eq-708-6}{(6)} \emph{the three roots of the equation take the form}
\[x=\sqrt{\frac{p}{3}}\left(\varrho^{\nu}\sqrt[3]{\operatorname{cotg}\frac{\vartheta}{2}}+\varrho^{-\nu}\sqrt[3]{\operatorname{tg}\frac{\vartheta}{2}}\right),\quad \nu=0,1,2.\tag{8}\]

Finally there remains the ``casus irreducibilis''\Qm{24}\Qt{24}{``irreducible case''} (cf. \Go{en-f-FR1-188}{p. 188}). The lower sign holds in \Go{en-eq-706-1}{(1)} and we have \(27q^{2}<4p^{3}\), so that although all the roots are real now, \(w\) becomes imaginary, and it thus seems out of the question to calculate the roots directly from Cardano's formula while avoiding complex numbers. Here we must resort to trigonometric functions for the calculation. There is now a definite acute angle satisfying the equation
\[\EqKey{en-eq-709-9}q=\cos\vartheta\sqrt{\frac{4p^{3}}{27}}\tag{9}\]
From this we calculate for \(w\) the purely imaginary value
\[w=i\sin\vartheta\sqrt{\frac{4p^{3}}{27}}\tag{10}\]
which gives us for \(x\) the expression
\[x=\sqrt{\frac{p}{3}}\left(\sqrt[3]{\cos\vartheta+i\sin\vartheta}+\sqrt[3]{\cos\vartheta-i\sin\vartheta}\right).\]
Now by de Moivre's theorem
\[\sqrt[3]{\cos\vartheta\pm i\sin\vartheta}=\cos\frac{\vartheta+2\nu\pi}{3}\pm i\sin\frac{\vartheta+2\nu\pi}{3},\quad \nu=0,1,2.\]
From this we easily reach the following result: \emph{In the ``casus irreducibilis,'' that is, if in} \Go{en-eq-706-1}{(1)} \emph{the lower sign holds and \(27q^{2}<4p^{3}\), we calculate the three now real roots of the cubic equation by means of the acute auxiliary angle \(\vartheta\) to be found from} \Go{en-eq-709-9}{(9)} \emph{in the following forms}
\[x=2\sqrt{\frac{p}{3}}\cos\frac{\vartheta}{3},\quad -2\sqrt{\frac{p}{3}}\cos\frac{\pi-\vartheta}{3},\quad -2\sqrt{\frac{p}{3}}\cos\frac{\pi+\vartheta}{3}.\tag{11}\]

Equation \Go{en-eq-704-29}{(29)}, \Go{en-f-FR1-257}{p. 257}, works out to
\[\left(x+\frac{1}{3}\right)^{3}-\frac{13}{3}\left(x+\frac{1}{3}\right)-\frac{43}{27}=0\]
and here we have the ``casus irreducibilis.'' Here we have
\[43=\cos\vartheta\cdot 26\cdot\sqrt{13}\]
\NFolio{FR1}{260}and from the tables we find
\[\vartheta=62^{0}\,41'\,49,5''\]
and further
\[\cos\frac{\vartheta}{3}=0,934211,\quad \cos\frac{\pi-\vartheta}{3}=0,776036,\quad \cos\frac{\pi+\vartheta}{3}=0,158175.\]
Since \(2\sqrt{\frac{p}{3}}=2,4037012\), we get, in increasing order,
\[x+\frac{1}{3}=-1,86535866;\quad -0,3802054;\quad 2,2455641.\]
Thus for the roots of the cubic equation \Go{en-eq-704-29}{(29)}, \Go{en-f-FR1-257}{p. 257}, we find
\[\alpha_1=-2,19869199\cdots,\quad \alpha_2=-0,7135387\cdots,\quad \alpha_3=1,9122308\cdots.\]

\Head{\SecKey{2.3-s6}\HeadMark{2.3-h711}{§ 6. Solution of Three-Term Equations}§ 6. Solution of Three-Term Equations.}
\Sp{Gauss} developed a method of calculating the real roots of equations consisting of only three terms by means of his table of addition and subtraction logarithms\Fn{Cf. the ``Beiträge zur Theorie der algebraischen Gleichungen''\Qm{25} (second paper), communicated in 1849, Gauß' Werke, vol. 3, p. 85.}\Qt{25}{``Contributions to the theory of algebraic equations''}. Such a three-term or trinomial equation has the form
\[x^{m+n}+ax^{m}+b=0\]
so that in particular all quadratic and cubic equations come under this head. Since we may change the sign of \(x\), we can confine ourselves to looking for positive roots. The coefficients \(a\), \(b\) cannot then both be positive. Accordingly we distinguish the three possibilities
\[\begin{aligned} &\text{I.} & &x^{m+n}+px^{m}-q=0, \\ &\text{II.} & &x^{m+n}-px^{m}-q=0, \\ &\text{III.} & &x^{m+n}-px^{m}+q=0, \end{aligned}\]
where we take \(p\) and \(q\) positive. By Descartes' rule on \Go{en-f-FR1-197}{p. 197} equations I and II each have one positive root, but equation III has two or none.

For brevity put
\[\EqKey{en-eq-713-1}\lambda=\frac{q^{n}}{p^{m+n}}\tag{1}\]
and rewrite the three equations I ff. in the respective forms
\[\frac{x^{m+n}}{q}+\frac{px^{m}}{q}=1,\quad \frac{p}{x^{n}}+\frac{q}{x^{m+n}}=1,\quad \frac{x^{n}}{p}+\frac{q}{px^{m}}=1.\]
\NFolio{FR1}{261}Taking our cue from these forms of our equations, we try to solve each by means of an acute angle \(\vartheta\), putting
\[\begin{aligned} &\text{I.} & \frac{x^{m+n}}{q}&=(\sin\vartheta)^{2}, & \frac{px^{m}}{q}&=(\cos\vartheta)^{2}, & \lambda&=\frac{(\sin\vartheta)^{2m}}{(\cos\vartheta)^{2m+2n}}, \\ &\text{II.} & \frac{q}{x^{m+n}}&=(\sin\vartheta)^{2}, & \frac{p}{x^{n}}&=(\cos\vartheta)^{2}, & \lambda&=\frac{(\sin\vartheta)^{2n}}{(\cos\vartheta)^{2m+2n}}, \\ &\text{III.} & \frac{x^{n}}{p}&=(\sin\vartheta)^{2}, & \frac{q}{px^{m}}&=(\cos\vartheta)^{2}, & \lambda&=(\sin\vartheta)^{2m}(\cos\vartheta)^{2n}. \end{aligned}\]
In each case the equation for \(\lambda\) follows from the two preceding equations by the definition \Go{en-eq-713-1}{(1)} of \(\lambda\). As \(\vartheta\) varies, it is easy to see that \((\sin\vartheta)^{2m}\cdot(\cos\vartheta)^{2n}\) reaches its maximum when \(\vartheta\) satisfies the equation \(m(\cos\vartheta)^{2}=n(\sin\vartheta)^{2}\). \emph{For equation} III \emph{to have two real positive roots, the value \(\lambda\) given by} \Go{en-eq-713-1}{(1)} \emph{must be less than or equal to this maximum}\Fn{The case of equality leads to a double root and is quite simple, since we get the root by solving the pure equation \((m+n)x^{n}=mp\).}.
\[\lambda\leqq\frac{m^{m}n^{n}}{(m+n)^{m+n}}\tag{2}\]
Let us denote by \(M\) this greatest value of \(\lambda\) still admissible in the third case.

From the given value \(\lambda\) we must now first find, by the relation between \(\vartheta\) and \(\lambda\), the one corresponding acute angle \(\vartheta\) in cases I and II, but in case III, if \(\lambda<M\), the two acute angles. Once we have \(\vartheta\), it is easy to calculate \(x\). The main question then is how to solve the equation connecting \(\lambda\) and \(\vartheta\) for \(\vartheta\). We will first estimate whether \(\vartheta\) lies in the first or the second octant. For \(\vartheta=45^{0}\) we have the following values of \(\lambda\).
\[\text{I.}\quad \lambda=2^{n},\quad \text{II.}\quad \lambda=2^{m},\quad \text{III.}\quad \lambda=2^{-m-n}.\]
In the first and second cases \(\lambda\) increases steadily as a function of \(\vartheta\), and indeed from \(0\) to \(\infty\) as \(\vartheta\) increases through the first quadrant. This gives us the following theorem: \emph{In cases I and II \(\vartheta\) lies in the first or the second octant according as \(\lambda\) is less or greater than \(2^{n}\) or \(2^{m}\), respectively.} In case III, as \(\vartheta\) increases through the first quadrant, \(\lambda\) as a function of \(\vartheta\) increases from \(0\) to the maximum \(M\), which it reaches at the angle given by \((\operatorname{tg}\vartheta)^{2}=\frac{m}{n}\), and then decreases again to \(0\). A simple argument leads to the following theorem: \emph{If in case III we have the inequality \(\lambda>2^{-m-n}\), both acute angles lie in the first or the second octant according as \(m<n\) or \(m>n\)}\Fn{The case \(m=n\) is especially simple and we may leave it aside.}. \emph{But if \(\lambda<2^{-m-n}\), one of the angles \(\vartheta\) lies in the first octant and the other in the second}\Fn{For \(\lambda=2^{-m-n}\) one angle is \(\vartheta=45^{0}\), while the other belongs to the first or the second octant according as \(m<n\) or \(m>n\).}.

\NFolio{FR1}{262}We now introduce three positive numbers \(a\), \(b\), \(c\) with the following meanings.
\[\begin{aligned} 0&<\vartheta<45^{0}, & a&=(\operatorname{cotg}\vartheta)^{2}, & \frac{1}{b}&=(\cos\vartheta)^{2}, & \frac{1}{c}&=(\sin\vartheta)^{2}, \\ 45^{0}&<\vartheta<90^{0}, & a&=(\operatorname{tg}\vartheta)^{2}, & \frac{1}{b}&=(\sin\vartheta)^{2}, & \frac{1}{c}&=(\cos\vartheta)^{2}. \end{aligned}\]
For these numbers we then have the relations
\[a>1,\quad b=1+\frac{1}{a},\quad c=1+a,\quad ab=c.\tag{3}\]
Accordingly, if for the common logarithms of \(a\), \(b\) and \(c\) we use the abbreviations
\[\log a=A,\quad \log b=\log\left(1+\frac{1}{a}\right)=B,\quad \log c=\log(1+a)=C\tag{4}\]
then \(A\), \(B\) and \(C\) are precisely the three quantities whose corresponding values stand side by side in Gauss's table of addition and subtraction logarithms\Fn{The original table already appears in the earlier editions of Vega's logarithmic and trigonometric handbook. \Sp{Zech} later calculated a seven-place table, which was included in the Vega--Hülsse collection of mathematical tables.}.

For the several cases verify first the following statements.
\[\begin{aligned} &\text{I.} & \lambda&<2^{n}, & \lambda&=\frac{b^{m+n}}{c^{m}}=\frac{b^{n}}{a^{m}}=\frac{c^{n}}{a^{m+n}}, \\ & & & & x&=\sqrt[m+n]{\frac{q}{c}}=\sqrt[m]{\frac{q}{pb}}=\sqrt[n]{\frac{p}{a}}, \\ & & \lambda&>2^{n}, & \lambda&=\frac{c^{m+n}}{b^{m}}=a^{m+n}b^{n}=a^{m}c^{n}, \\ & & & & x&=\sqrt[m+n]{\frac{q}{b}}=\sqrt[m]{\frac{q}{pc}}=\sqrt[n]{pa}. \\ &\text{II.} & \lambda&<2^{m}, & \lambda&=\frac{b^{m+n}}{c^{n}}=\frac{b^{m}}{a^{n}}=\frac{c^{m}}{a^{m+n}}, \\ & & & & x&=\sqrt[m+n]{qc}=\sqrt[m]{\frac{qa}{p}}=\sqrt[n]{pb}, \\ & & \lambda&>2^{m}, & \lambda&=\frac{c^{m+n}}{b^{n}}=a^{m+n}b^{m}=a^{n}c^{m}, \\ & & & & x&=\sqrt[m+n]{qb}=\sqrt[m]{\frac{q}{pa}}=\sqrt[n]{pc}. \end{aligned}\]
\NFolio{FR1}{263}\[\begin{aligned} &\text{III.} & 0&<\vartheta<45^{0}, & \frac{1}{\lambda}&=b^{n}c^{m}=a^{m}b^{m+n}=\frac{c^{m+n}}{a^{n}}, \\ & & & & x&=\sqrt[m+n]{\frac{q}{a}}=\sqrt[m]{\frac{qb}{p}}=\sqrt[n]{\frac{p}{c}}, \\ & & 45^{0}&<\vartheta<90^{0}, & \frac{1}{\lambda}&=b^{m}c^{n}=a^{n}b^{m+n}=\frac{c^{m+n}}{a^{m}}, \\ & & & & x&=\sqrt[m+n]{qa}=\sqrt[m]{\frac{qc}{p}}=\sqrt[n]{\frac{p}{b}}. \end{aligned}\]

How to proceed from here we can best show at once by an example. We choose the equation of the fifth degree
\[x^{5}-7x+3=0\]
one of whose positive roots we found on \Go{en-f-FR1-244}{p. 244} to eight decimal places to be
\[x=0,43068841\cdots.\]
We have case III and in fact
\[m=1,\quad n=4,\quad p=7,\quad q=3,\quad \lambda=\frac{3^{4}}{7^{5}}<\frac{1}{2^{5}}\]
so that one angle \(\vartheta\) belongs to the interval \(0<\vartheta<45^{0}\). If we put \(\log a=A\), \(\log b=B\), the rules just given yield
\[\begin{gathered} -\log\lambda=5\log 7-4\log 3=\log(ab^{5}),\quad A+5B=2,3170048, \\ \log x=B+\log 3-\log 7. \end{gathered}\]
We must now use Zech's tables to find \(A\) and \(B\) from the second equation. For \(A=2,30\) we have \(B=0,0021712\). This value is still a little too small, while \(A=2,31\) proves to be too large already. The ``partes proportionales''\Qm{26}\Qt{26}{``proportional parts''} of the table allow us to interpolate and give
\[B=0,0021400,\quad \log x=9,6341633-10,\quad x=0,43068849\cdots\]
a value whose first error occurs in the eighth decimal place.

A collection of tables published by \Sp{Gundelfinger} allows us to shorten the calculation still further\Fn{``Tafeln zur Berechnung der reellen Wurzeln sämtlicher trinomischer Gleichungen''\Qm{27}. Leipzig 1897.}\Qt{27}{``Tables for the Computation of the Real Roots of All Trinomial Equations''}. In case II, for example, put
\[\frac{x^{m+n}}{q}=\frac{px^{m}}{q}+1,\quad \frac{px^{m}}{q}=a,\quad \frac{x^{m+n}}{q}=c=1+a.\]
For the logarithms \(A\) and \(C\) of \(a\) and \(c=1+a\) we then have
\[\begin{aligned} A&=m\log x+\log p-\log q, \\ C&=(m+n)\log x-\log q, \end{aligned}\]
from which, on eliminating \(\log x\), we find
\[\EqKey{en-eq-718-5}A-\frac{m}{m+n}C=\log p-\frac{n}{m+n}\log q.\tag{5}\]
\NFolio{FR1}{264}Now Gundelfinger's table gives not only the corresponding values of \(A\) and \(C\) but also the associated values of \((A-\mu C)\) for the proper fractions \(\mu=0,05\), \(\mu=0,1\), \(\mu=0,15\), \(\cdots\), \(\mu=0,95\). Thus from the value of the right side of \Go{en-eq-718-5}{(5)}, which we calculate first, the table lets us read off \(A\) and \(C\) directly. To calculate \(x\) we then use, for example, the equation
\[\log x=\frac{C+\log q}{m+n}.\]

Let us mention in passing that in the last part of the paper cited on \Go{en-f-FR1-260}{p. 260} \Sp{Gauss} also developed a method for calculating the complex roots of three-term equations.

Though the preceding developments have shown us how, at least for real equations, to calculate approximations to the roots from the coefficients, they are still far from disclosing the inner connection between the coefficients and the roots. Yet we may well regard the discovery of this connection as the greatest achievement in the development of algebra in the last century. Though Gauss's theory of the cyclotomic equations had marked a first and very substantial step in this development, the theory in its full generality grew up only on the foundation of Galois's ideas and accordingly goes by the name of the \emph{Galois theory of equations}\Fn{\Sp{Galois} died in 1832, barely twenty years old. Liouville collected his papers, at first hard to come by and little understood, in 1846 in vol. 11 of his journal. Maser prepared a German edition (Berlin, 1889).}. What follows lays the foundations of this theory on the three fundamental concepts of the ``\emph{group},'' the ``\emph{number field}'' and ``\emph{irreducibility}.''

\selectlanguage{english}\frenchspacing
\clearpage\VolumeStart{3.1}{Part Three. The Galois Theory of Equations}
\UnitStart{3.1}{PART THREE, CHAPTER 1}{3.1. Finite Groups}
\Source{Braunschweig: Vieweg, 1924, pp.~265--309}
\PaperTitle{\NFolio{FR1}{265}Chapter One.\NL Finite Groups.}
\Head{\SecKey{3.1-s1}\HeadMark{3.1-h721}{§ 1. The Concept of a Group}§ 1. The Concept of a Group.}
Let us introduce the concept of a ``\emph{group},'' which will be at the center of the following developments, by a few simple examples. If \(n\) is a positive integer, we call any two integers \(\alpha\) and \(\beta\) ``\emph{congruent with respect to the modulus \(n\) or modulo \(n\)}'' if on division by \(n\) they leave equal remainders and hence their difference \((\alpha-\beta)\) is divisible by \(n\). In the theory of numbers we express this by the ``\emph{congruence}''
\[\EqKey{en-eq-722-1}\alpha\equiv\beta \pmod{n}.\tag{1}\]
If \((\alpha-\beta)\) is not divisible by \(n\), we call \(\alpha\) and \(\beta\) ``\emph{incongruent}'' modulo \(n\) or for short \(\mkern-8mu\mon{n}\). Every integer is congruent \(\mkern-8mu\mon{n}\) to one and only one of the first \(n\) nonnegative integers \(0\), \(1\), \(2\), \(\cdots\), \(n-1\). Thus if we collect all the numbers congruent \(\mkern-8mu\mon{n}\) into one ``\emph{class of numbers},'' we have \(\mkern-8mu\mon{n}\) a total of \(n\) different classes of numbers, which we can represent by the numbers \(0\), \(1\), \(2\), \(\cdots\), \(n-1\) they contain. If the congruence \Go{en-eq-722-1}{(1)} holds, then \(\alpha=\beta+\varkappa n\), where \(\varkappa\) too is an integer. Thus the greatest common divisor of \(\beta\) and \(n\) is always also the greatest common divisor of \(\alpha\) and \(n\). All the numbers of any one class of numbers therefore always have the very same greatest common divisor with the modulus \(n\), and we may call it the greatest common divisor of the class of numbers and the modulus \(n\). If the factorization of \(n\) into primes is
\[n=p_1^{\nu_1}\cdot p_2^{\nu_2}\cdot p_3^{\nu_3}\cdots,\tag{2}\]
then as we know, of the \(n\) numbers \(0\), \(1\), \(2\), \(\cdots\), \(n-1\) representing the classes there are in all
\[\EqKey{en-eq-722-3}\varphi(n)=n\left(1-\frac{1}{p_1}\right)\left(1-\frac{1}{p_2}\right)\left(1-\frac{1}{p_3}\right)\cdots\tag{3}\]
\NFolio{FR1}{266}numbers coprime to \(n\)\Fn{Cf. \Sp{Dirichlet}'s ``Vorlesungen über Zahlentheorie,''\Qm{28} edited by \Sp{Dedekind}, 4th ed. (Braunschweig 1894), p. 19. In what follows we will cite this book as ``Dirichlet-Dedekind.''}\Qt{28}{``Lectures on Number Theory''}. Thus we have \(\mkern-8mu\mon{n}\) also \(\varphi(n)\) classes of numbers coprime to \(n\), which we may denote by \(K_0\), \(K_1\), \(K_2\), \(\cdots\), \(K_{\varphi-1}\). From the two congruences
\[\alpha\equiv\alpha',\quad \beta\equiv\beta' \pmod{n}\]
it follows easily that
\[\alpha\beta\equiv\alpha'\beta' \pmod{n}.\]
If here \(\alpha\) and \(\beta\) are coprime to \(n\), the same is true of \(\alpha\beta\). Thus if we multiply any two numbers from the classes \(K_a\) and \(K_b\) coprime to \(n\), the product always belongs to a class \(K_c\) coprime to \(n\) and uniquely determined by \(K_a\) and \(K_b\). We can therefore speak of a product of the two classes \(K_a\) and \(K_b\), which is a definite class \(K_c\).
\[K_b\cdot K_a=K_c.\tag{4}\]
We put it this way: \emph{The \(\varphi\) classes of numbers \(K_0\), \(K_1\), \(K_2\), \(\cdots\), \(K_{\varphi-1}\) form a ``group'' of ``order'' \(\varphi\), and we take as a first property of this group that any two classes of numbers of the group, multiplied together, always give us again a class belonging to the group.}

As a second example we consider a regular icosahedron and observe that a certain number of rotations about its center carry it into itself. To specify any one of these rotations, we choose a vertex \(e\) of the icosahedron and an edge \(k\) issuing from \(e\), and then prescribe to which vertex \(e'\) the vertex \(e\) is to go and to which edge \(k'\) among the five issuing from \(e'\) we are to carry the edge \(k\). Since we have in all \(12\) vertices and five edges issue from each, we have in all \(12\cdot 5=60\) rotations of the icosahedron into itself, counting as one the ``rotation'' in which the icosahedron stays at rest. Let us call these \(60\) ``icosahedral rotations'' \(D_0\), \(D_1\), \(D_2\), \(\cdots\), \(D_{59}\). If we perform two rotations \(D_a\) and \(D_b\) in succession, the icosahedron takes up a position we can also reach directly by a definite single rotation \(D_c\). Thus if we denote the result of performing the rotations \(D_a\) and \(D_b\) in succession symbolically by the ``product'' \(D_b\cdot D_a\), with this arrangement of the ``factors,'' we have
\[\EqKey{en-eq-723-5}D_b\cdot D_a=D_c\tag{5}\]
and we note the following theorem: \emph{The \(60\) rotations of the icosahedron into itself form a ``group'' of related operations, in which any two operations performed in succession always give another operation of the group.}

Third, let \(z\) be a complex variable and let \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) be any four integers satisfying the equation \(\alpha\delta-\beta\gamma=1\). With them we form the ``integral linear substitution of determinant \(1\)''
\[z'=\frac{\alpha z+\beta}{\gamma z+\delta},\quad \alpha\delta-\beta\gamma=1.\tag{6}\]
\NFolio{FR1}{267}There are infinitely many such substitutions. We can arrange them in a sequence and in this order call them \(S_0\), \(S_1\), \(S_2\), \(\cdots\) or more explicitly \(z'=S_0(z)\), \(z'=S_1(z)\), \(z'=S_2(z)\), \(\cdots\). We must include the so-called ``identity substitution'' \(z'=z\), and we will put it first in this arrangement as \(S_0\). If we now perform first
\[z'=S_a(z)=\frac{\alpha z+\beta}{\gamma z+\delta}\]
and then apply to \(z'\) the substitution
\[z''=S_b(z')=\frac{\alpha'z'+\beta'}{\gamma'z'+\delta'}\]
we find after a short calculation
\[\EqKey{en-eq-724-7}z''=S_b\left(S_a(z)\right)=\frac{(\alpha'\alpha+\beta'\gamma)z+(\alpha'\beta+\beta'\delta)}{(\gamma'\alpha+\delta'\gamma)z+(\gamma'\beta+\delta'\delta)}\tag{7}\]
and easily verify the equation
\[\begin{gathered} (\alpha'\alpha+\beta'\gamma)(\gamma'\beta+\delta'\delta)-(\alpha'\beta+\beta'\delta)(\gamma'\alpha+\delta'\gamma) \\ =(\alpha'\delta'-\beta'\gamma')(\alpha\delta-\beta\gamma)=1. \end{gathered}\]
Thus \(z''=S_c(z)\), where \(S_c\) is again one of our integral substitutions of determinant \(1\). We put it this way: \emph{The integral linear substitutions of determinant \(1\) taken all together form a ``group'' inasmuch as applying two of them, \(S_a\) and \(S_b\), in succession leads again to such a substitution \(S_c\).} We again write the resulting substitution \(S_c\) symbolically as a product of \(S_a\) and \(S_b\). The ``factors'' of the product, read from right to left as arranged in \Go{en-eq-724-7}{(7)}, give the order in which we apply the substitutions,
\[S_b\cdot S_a=S_c.\tag{8}\]
For the sake of consistency we followed this arrangement of the ``factors'' in \Go{en-eq-723-5}{(5)} as well. Convince yourself by actually calculating the substitution \(S_a\cdot S_b\) as we calculated \(S_b\cdot S_a\) above that \(S_a\cdot S_b\) is in general different from the substitution \(S_b\cdot S_a\).

We have neither treated the preceding examples exhaustively nor given in them a complete account of the concept of a group. They serve only to illustrate an essential feature of this concept and are intended to make the following abstract definition easier to understand. Suppose we are given a system of operations of the same kind or of analytical expressions of the same kind, or of mathematical objects defined in any other way. To leave aside every particular guise in which they may appear, we call them ``elements'' and denote them by \(E_0\), \(E_1\), \(E_2\), \(\cdots\). The number of distinct elements may be finite or infinite, but for the present we assume it finite and equal to \(m\). Further, let there be a law for composing any two elements \(E_a\) and \(E_b\) to give a uniquely determined result \NFolio{FR1}{268}\(E_b\cdot E_a\) which we write symbolically as a ``product.'' We then have the following definition: \emph{The \(m\) distinct elements \(E_0\), \(E_1\), \(E_2\), \(\cdots\), \(E_{m-1}\) form a ``group'' \(\mathfrak{G}_m\) of ``order'' \(m\) if the following three conditions hold.}

I. \emph{The result of the composition \(E_b\cdot E_a\) of any two elements \(E_a\) and \(E_b\) is again one of the elements.}

II. \emph{For the symbolic products of three factors we can form under} I \emph{the associative law holds.}
\[\EqKey{en-eq-727-9}E_c\cdot(E_b\cdot E_a)=(E_c\cdot E_b)\cdot E_a\tag{9}\]

III. \emph{If \(E_b\neq E_c\), that is, if \(E_b\) and \(E_c\) are any two distinct elements, and if \(E_a\) is any element, then we also have}
\[E_b\cdot E_a\neq E_c\cdot E_a\text{ \emph{and} }E_a\cdot E_b\neq E_a\cdot E_c.\tag{10}\]

For short we will call a group of finite order a ``\emph{finite group}'' and one of infinite order an ``\emph{infinite group}.'' For an infinite group the three conditions I, II, III are to hold as well. But here we must add a fourth condition, to which we will soon return. In the three examples with which we began, the first two of which give us finite groups \(\mathfrak{G}_{\varphi}\) and \(\mathfrak{G}_{60}\) while the third gives us an infinite group, we have always laid particular stress on property I. But properties II and III are satisfied as well, though we will go into no further detail here.

By induction, incidentally, we can show that the associative law holds generally for symbolic products of elements. Thus, for example, applying rule \Go{en-eq-727-9}{(9)} twice gives
\[E_d\cdot\left(E_c\cdot(E_b\cdot E_a)\right)=(E_d\cdot E_c)\cdot(E_b\cdot E_a)=\left((E_d\cdot E_c)\cdot E_b\right)\cdot E_a.\]
The ``commutative law,'' on the other hand, fails for the symbolic products, or at any rate fails for some groups, as we showed in the third example above. Nor does this law hold in the group \(\mathfrak{G}_{60}\) of icosahedral rotations. In the first example, on the other hand, the equation \(K_b\cdot K_a=K_a\cdot K_b\) holds in \(\mathfrak{G}_{\varphi}\) for any two classes of numbers. Here any two elements, as we say, ``\emph{commute}'' with one another. \emph{A group in which any two elements commute is called a ``commutative'' or an ``Abelian group.''} We will give these groups special attention in the next chapter.

\Head{\SecKey{3.1-s2}\HeadMark{3.1-h731}{§ 2. Identity Elements and Inverse Elements}§ 2. Identity Elements and Inverse Elements.}
If \(E_a\) is any one of the \(m\) elements of a given finite group \(\mathfrak{G}_m\), the \(m\) elements \(E_0\cdot E_a\), \(E_1\cdot E_a\), \(E_2\cdot E_a\), \(\cdots\), \(E_{m-1}\cdot E_a\) are all distinct (condition III), and hence, since they all belong to \(\mathfrak{G}_m\) (condition I), they represent \emph{all} \(m\) elements in some order. The same holds for the \(m\) products \(E_a\cdot E_0\), \(E_a\cdot E_1\), \(E_a\cdot E_2\), \(\cdots\), \(E_a\cdot E_{m-1}\). Thus if we choose \(E_a\) and \(E_c\) arbitrarily, there is always one and only one element \(E_b\) which, together with \(E_a\) and \(E_c\), satisfies the equation \NFolio{FR1}{269}\(E_b\cdot E_a=E_c\), and likewise there is only one element \(E_d\) satisfying the equation \(E_a\cdot E_d=E_c\).

We can no longer draw this conclusion for infinite groups. To be sure, here too, for example, the products \(E_0\cdot E_a\), \(E_1\cdot E_a\), \(E_2\cdot E_a\), \(\cdots\) are all distinct, but we cannot yet conclude that these products exhaust the group. Accordingly, to settle the point here and now, we include in the definition of an \emph{infinite} group the following fourth condition.

IV. \emph{If \(E_a\) and \(E_c\) are any two elements of the infinite group, there is in the group one and only one element \(E_b\) satisfying the equation \(E_b\cdot E_a=E_c\), and likewise one and only one element \(E_d\) satisfying the equation \(E_a\cdot E_d=E_c\).}

We now put in particular \(E_c=E_a\) and can then draw the following conclusions, whether the order is finite or not. For every element \(E_a\) there is one and only one element, which we may denote by \(E_{(a)}\), satisfying the equation \(E_{(a)}\cdot E_a=E_a\), and likewise a definite element \(E_{(a)}'\) satisfying the equation \(E_a\cdot E_{(a)}'=E_a\). From these two equations we find further
\[E_{(a)}\cdot(E_a\cdot E_d)=E_a\cdot E_d,\quad (E_b\cdot E_a)\cdot E_{(a)}'=E_b\cdot E_a.\]
Now we can choose \(E_d\) and \(E_b\) so that the products \(E_a\cdot E_d\) and \(E_b\cdot E_a\) give us any element \(E_c\) we please. Thus
\[E_{(a)}\cdot E_c=E_c,\quad E_c\cdot E_{(a)}'=E_c\]
so that all the elements \(E_{(0)}\), \(E_{(1)}\), \(E_{(2)}\), \(\cdots\) are equal to one another and likewise all the elements \(E_{(0)}'\), \(E_{(1)}'\), \(E_{(2)}'\), \(\cdots\). Writing \(E\) and \(E'\), then, for the only two elements left, we have for every \(E_a\)
\[E\cdot E_a=E_a,\quad E_a\cdot E'=E_a.\]
Put here in particular \(E_a=E\) and we find
\[E\cdot E=E,\quad E\cdot E'=E,\text{ thus }E\cdot E=E\cdot E'.\]
By property III, then, \(E\) and \(E'\) are not distinct. Let us now give the element \(E\) we have found the first place in the sequence of elements as \(E_0\) and call it the ``\emph{identity element}.'' It does indeed play the part of unity in the symbolic products, and for this reason we also denote it simply by \(1\). \emph{In every finite or infinite group there is one and only one ``identity element'' \(E_0=1\) with the property of giving, with any \(E_a\) of the group, the results \(E_0\cdot E_a=E_a\) and \(E_a\cdot E_0=E_a\).}

Further there are in the group two uniquely determined elements \(E_b\) and \(E_d\) answering to the equations \(E_b\cdot E_a=E_0\) and \(E_a\cdot E_d=E_0\). From these equations it follows that
\[E_b\cdot(E_a\cdot E_d)=E_b\cdot E_0=E_0\cdot E_d,\quad E_b=E_d.\]
Thus the elements \(E_b\) and \(E_d\) are equal and give the ``\emph{inverse element}'' of \(E_a\), which we denote by \(E_a^{-1}\). \emph{For each element \(E_a\) there is in the group a uniquely determined ``inverse element''} \NFolio{FR1}{270}\emph{\(E_a^{-1}\) which, when we compose it with \(E_a\) in either of the two orders, gives the identity element both times.}
\[E_a\cdot E_a^{-1}=E_0=1,\quad E_a^{-1}\cdot E_a=E_0=1.\tag{1}\]
\emph{Of course the inverse of \(E_a^{-1}\) is again \(E_a\).}

\Head{\SecKey{3.1-s3}\HeadMark{3.1-h737}{§ 3. The Concept of a Divisor of a Group}§ 3. The Concept of a Divisor of a Group.}
What follows for the time being concerns finite groups \(\mathfrak{G}_m\) alone. For the elements constantly recurring in the formulas that follow we must have a variety of symbols at hand. We take the symbol \(S\) we used in the third example of \Go{en-3.1-s1}{§ 1}, and the next letters of the alphabet \(T\), \(U\), \(\cdots\). Suppose now we are given a group \(\mathfrak{G}_m\) with the elements \(S_0=1\), \(S_1\), \(S_2\), \(\cdots\), \(S_{m-1}\). A group \(\mathfrak{G}_{\mu}\) of order \(\mu\) whose elements belong to \(\mathfrak{G}_m\) is then called a ``\emph{divisor}'' or a ``\emph{subgroup}'' of \(\mathfrak{G}_m\). The identity element \(S_0=1\) taken by itself forms a divisor \(\mathfrak{G}_1\). Similarly by definition we must count the whole group \(\mathfrak{G}_m\) itself among the divisors. A divisor \(\mathfrak{G}_{\mu}\) that does not contain all the elements of \(\mathfrak{G}_m\), and for which we thus have \(\mu<m\), is called a ``\emph{proper divisor}'' of \(\mathfrak{G}_m\).

Suppose now we are given a divisor \(\mathfrak{G}_{\mu}\) with the elements \(T_0=S_0=1\), \(T_1\), \(T_2\), \(\cdots\), \(T_{\mu-1}\). If \(U\) is any element of \(\mathfrak{G}_m\), we denote the system of \(\mu\) distinct elements
\[\EqKey{en-eq-739-1}T_0\cdot U=U,\quad T_1\cdot U,\quad T_2\cdot U,\quad \cdots,\quad T_{\mu-1}\cdot U\tag{1}\]
symbolically by \(\mathfrak{G}_{\mu}\cdot U\) and call it a ``\emph{coset}'' of \(\mathfrak{G}_{\mu}\). This coset, apart from the order of its elements, stays the same when we replace \(U\) by any one of its elements \(U'=T_a\cdot U\). For the elements \(T_0\cdot T_a\), \(T_1\cdot T_a\), \(T_2\cdot T_a\), \(\cdots\), \(T_{\mu-1}\cdot T_a\) again make up \(\mathfrak{G}_{\mu}\). Two cosets \(\mathfrak{G}_{\mu}\cdot U_1\) and \(\mathfrak{G}_{\mu}\cdot U_2\) are either equal, \(\mathfrak{G}_{\mu}\cdot U_1=\mathfrak{G}_{\mu}\cdot U_2\), that is, apart from their order they consist of the same elements, or they have no element in common. For if they have at least one element \(T_a\cdot U_1=T_b\cdot U_2\) in common, we have
\[(T_b^{-1}\cdot T_a)U_1=T_c\cdot U_1=U_2\]
that is, \(U_2\) belongs to the coset \(\mathfrak{G}_{\mu}\cdot U_1\), so that \(\mathfrak{G}_{\mu}\cdot U_2=\mathfrak{G}_{\mu}\cdot U_1\). The divisor \(\mathfrak{G}_{\mu}\) itself is one of the cosets, for we get it as such by putting \(U=1\). None of the other cosets is a group, for none contains the identity element.

Suppose we have now formed \(s\) different cosets \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\mu}\cdot U_1\), \(\mathfrak{G}_{\mu}\cdot U_2\), \(\cdots\), \(\mathfrak{G}_{\mu}\cdot U_{s-1}\), counting \(\mathfrak{G}_{\mu}\) itself. If the \(\mu\cdot s\) distinct elements they contain do not yet exhaust \(\mathfrak{G}_m\), there is at least one further element \(U_s\) in \(\mathfrak{G}_m\), but then at the same time there are \(\mu\) further elements forming a new coset \(\mathfrak{G}_{\mu}\cdot U_s\). Since \(m\) is finite, the process of forming ever new cosets comes to an end. Let us say that the \(t\) cosets \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\mu}\cdot U_1\), \(\mathfrak{G}_{\mu}\cdot U_2\), \(\cdots\), \(\mathfrak{G}_{\mu}\cdot U_{t-1}\) exhaust \(\mathfrak{G}_m\). Then \(\mu\cdot t=m\), \NFolio{FR1}{271}and we arrive at the following theorem: \emph{The order \(\mu\) of the divisor \(\mathfrak{G}_{\mu}\) is always a divisor of the order \(m\) of the whole group \(\mathfrak{G}_m\). The quotient \(t=\frac{m}{\mu}\) is called the ``index'' of the divisor. Corresponding to the divisor \(\mathfrak{G}_{\mu}\) we can decompose the whole group \(\mathfrak{G}_m\) into \(t\) cosets}
\[\EqKey{en-eq-740-2}\mathfrak{G}_m=\mathfrak{G}_{\mu}+\mathfrak{G}_{\mu}\cdot U_1+\mathfrak{G}_{\mu}\cdot U_2+\cdots+\mathfrak{G}_{\mu}\cdot U_{t-1}\tag{2}\]
\emph{where \(1\), \(U_1\), \(U_2\), \(\cdots\), \(U_{t-1}\) stand for suitably chosen elements of \(\mathfrak{G}_m\).} Equation \Go{en-eq-740-2}{(2)} is meant to express that \(\mathfrak{G}_m\) consists of the entire system of all \(\mu\cdot t\) elements of these cosets. If \(U_1'\) belongs to the coset \(\mathfrak{G}_{\mu}\cdot U_a\), we have, as we saw, \(\mathfrak{G}_{\mu}\cdot U_1'=\mathfrak{G}_{\mu}\cdot U_a\). It follows easily from this \emph{that the decomposition} \Go{en-eq-740-2}{(2)} \emph{of \(\mathfrak{G}_m\) corresponding to the divisor \(\mathfrak{G}_{\mu}\) is possible in only one way, apart from the order of the cosets.}

We can also form cosets by collecting, in place of \Go{en-eq-739-1}{(1)}, the elements
\[\EqKey{en-eq-741-3}V\cdot T_0=V,\quad V\cdot T_1,\quad V\cdot T_2,\quad \cdots,\quad V\cdot T_{\mu-1}\tag{3}\]
into a coset \(V\cdot\mathfrak{G}_{\mu}\). We can apply precisely the same reasoning to this system as to the system \Go{en-eq-739-1}{(1)} and in particular arrive again at a decomposition of \(\mathfrak{G}_m\) into \(t\) cosets
\[\EqKey{en-eq-741-4}\mathfrak{G}_m=\mathfrak{G}_{\mu}+V_1\cdot\mathfrak{G}_{\mu}+V_2\cdot\mathfrak{G}_{\mu}+\cdots+V_{t-1}\mathfrak{G}_{\mu}.\tag{4}\]
If \(V_1^{-1}\) belongs to \(\mathfrak{G}_{\mu}\cdot U_a\), then \(\mathfrak{G}_{\mu}\cdot U_a=\mathfrak{G}_{\mu}\cdot V_1^{-1}\), and since \(\mathfrak{G}_{\mu}\) contains together with each element \(T_b\) its inverse \(T_b^{-1}\) as well, we can write the elements of \(\mathfrak{G}_{\mu}\cdot U_a\) in the form
\[T_0^{-1}\cdot V_1^{-1},\quad T_1^{-1}\cdot V_1^{-1},\quad T_2^{-1}\cdot V_1^{-1},\quad \cdots,\quad T_{\mu-1}^{-1}\cdot V_1^{-1}.\]
But these are precisely the inverses of the elements \Go{en-eq-741-3}{(3)}, so that we will call the two cosets \(V_1\cdot\mathfrak{G}_{\mu}\) and \(\mathfrak{G}_{\mu}\cdot U_a\) themselves ``\emph{inverses of one another}.'' \emph{The two decompositions} \Go{en-eq-740-2}{(2)} \emph{and} \Go{en-eq-741-4}{(4)} \emph{are so related that either decomposition, apart from the order, consists of the inverses of the cosets of the other decomposition.} Thus in place of \Go{en-eq-741-4}{(4)} we may write the equation
\[\mathfrak{G}_m=\mathfrak{G}_{\mu}+U_1^{-1}\cdot\mathfrak{G}_{\mu}+U_2^{-1}\cdot\mathfrak{G}_{\mu}+\cdots+U_{t-1}^{-1}\cdot\mathfrak{G}_{\mu}\tag{5}\]
where \(U_1\), \(U_2\), \(\cdots\), \(U_{t-1}\) are the elements we used in \Go{en-eq-740-2}{(2)}.

Depending on the circumstances, it may be a very difficult problem to find all the divisors of a given group \(\mathfrak{G}_m\). For the present we will mention only one particularly simple kind of divisor. From any element \(S\) of \(\mathfrak{G}_m\) we form the elements
\[\EqKey{en-eq-742-6}S,\quad S\cdot S=S^{2},\quad S\cdot S\cdot S=S^{3},\quad \cdots\tag{6}\]
which likewise belong to \(\mathfrak{G}_m\) and which we write for short as ``powers'' of \(S\). Since the sequence \Go{en-eq-742-6}{(6)} can give us at most \(m\) distinct elements, it must certainly \NFolio{FR1}{272}contain powers representing one and the same element of \(\mathfrak{G}_m\). Suppose we find that \(S^{n+\nu}=S^{n}\), where \(\nu>0\), but that the elements \(S^{n+1}\), \(S^{n+2}\), \(\cdots\), \(S^{n+\nu-1}\) are still all different from \(S^{n}\).
\[S^{n}\cdot S^{\nu}=S^{n},\quad S^{n}\cdot S^{\mu}\neq S^{n},\quad 0<\mu<\nu.\]
From this we get
\[S^{\nu}=S_0=1,\quad S^{\mu}\neq 1,\quad 0<\mu<\nu.\tag{7}\]
But of the \(\nu\) elements
\[\EqKey{en-eq-742-8}S,\quad S^{2},\quad S^{3},\quad \cdots,\quad S^{\nu-1},\quad S^{\nu}=S_0=1\tag{8}\]
no two can be equal, since otherwise on repeating the argument we should find an \(S^{\mu}\) equal to the identity element with \(0<\mu<\nu\). Further it follows from \(S^{\nu}=S^{\mu}\cdot S^{\nu-\mu}=1\) that \(S^{\nu-1}\) is inverse to \(S\), \(S^{\nu-2}\) to \(S^{2}\), \(S^{\nu-3}\) to \(S^{3}\) and so on. If we take \(S^{0}\) to mean the identity element and in general \(S^{-n}\) the inverse of \(S^{n}\), then in the infinite sequence
\[\EqKey{en-eq-742-9}\cdots,\quad S^{-3},\quad S^{-2},\quad S^{-1},\quad S^{0}=1,\quad S,\quad S^{2},\quad S^{3},\quad \cdots\tag{9}\]
two powers represent the same element of \(\mathfrak{G}_m\) if and only if their exponents are congruent \(\mkern-8mu\mon{\nu}\). Thus there are only \(\nu\) distinct elements in the whole sequence and we can take for them the \(\nu\) elements \Go{en-eq-742-8}{(8)}. As we continue the sequence \Go{en-eq-742-9}{(9)} to the right and left, the same elements keep recurring in the same order.

The number \(\nu\) is called the ``\emph{period}'' of the element \(S\). The elements \Go{en-eq-742-8}{(8)} by themselves form a group \(\mathfrak{G}_{\nu}\) of order \(\nu\), which we call a ``\emph{cyclic group}.'' For the element \(S^{a}\cdot S^{b}=S^{a+b}\) occurs in the sequence \Go{en-eq-742-9}{(9)} and hence again among the \(\nu\) elements \Go{en-eq-742-8}{(8)}. It is easy to verify the group properties II and III too for the system of \(\nu\) elements \Go{en-eq-742-8}{(8)}. We call \(S\) a ``\emph{generating element}'' of the cyclic group \(\mathfrak{G}_{\nu}\) inasmuch as we can generate all the elements of \(\mathfrak{G}_{\nu}\) by repeatedly composing \(S\) with itself. Since the order of every divisor of \(\mathfrak{G}_m\) divides \(m\), the period of every element of \(\mathfrak{G}_m\) is a divisor of \(m\). To find all the divisors of \(\mathfrak{G}_m\) we will begin by finding all the cyclic divisors of \(\mathfrak{G}_m\). A great many examples follow below.

\Head{\SecKey{3.1-s4}\HeadMark{3.1-h744}{§ 4. Conjugate Divisors and Normal Divisors of a Group}§ 4. Conjugate Divisors and Normal Divisors of a Group.}
Along with any two elements \(T\) and \(U\) of \(\mathfrak{G}_m\) the group \(\mathfrak{G}_m\) always contains \(T'=U\cdot T\cdot U^{-1}\). We say that the element \(T'\) arises from \(T\) by ``\emph{transformation}'' with \(U\) or that \(T\) goes over into \(T'\) under transformation by \(U\). Conversely \(T=U^{-1}\cdot T'\cdot U\) so that \(T'\) goes back into \(T\) under transformation by the element \(U^{-1}\) inverse to \(U\). Two elements \(T\) and \(T'\) of \(\mathfrak{G}_m\) are called ``\emph{conjugate in \(\mathfrak{G}_m\)}'' or ``\emph{of equal standing}'' \NFolio{FR1}{273}if some \(U\) in \(\mathfrak{G}_m\) transforms \(T\) into \(T'\)\Fn{In the phrase ``conjugate in \(\mathfrak{G}_m\)'' we may leave out the qualification ``in \(\mathfrak{G}_m\)'' if there is no doubt which group is in question.}. By the associative law we easily prove
\[T'^{\mu}=(U\cdot T\cdot U^{-1})^{\mu}=U\cdot T^{\mu}\cdot U^{-1}.\]
Thus \(T^{\mu}=1\) implies \(T'^{\mu}=1\) and conversely: \emph{Conjugate elements therefore always have the same period.} The identity element is conjugate only to itself. It is the only element of period \(1\). If \(T\) and \(T_1\) are distinct, the two elements
\[T'=U\cdot T\cdot U^{-1},\quad T_1'=U\cdot T_1\cdot U^{-1}\]
are always distinct too.

Suppose transformation by \(U\) takes any two elements \(T_a\) and \(T_b\) of \(\mathfrak{G}_m\), which may even be equal, into \(T_a'\) and \(T_b'\). Then by the associative law we have
\[\EqKey{en-eq-746-1}T_b'\cdot T_a'=(U\cdot T_b\cdot U^{-1})\cdot(U\cdot T_a\cdot U^{-1})=U\cdot(T_b\cdot T_a)\cdot U^{-1}\tag{1}\]
so that \(U\) transforms \(T_b\cdot T_a\) into \(T_b'\cdot T_a'\). If the elements \(T_0=1\), \(T_1\), \(T_2\), \(\cdots\), \(T_{\mu-1}\) give a divisor \(\mathfrak{G}_{\mu}\) of \(\mathfrak{G}_m\), we denote by \(U\cdot\mathfrak{G}_{\mu}\cdot U^{-1}\) the system of \(\mu\) distinct elements \(1\), \(U\cdot T_1\cdot U^{-1}\), \(U\cdot T_2\cdot U^{-1}\), \(\cdots\), \(U\cdot T_{\mu-1}\cdot U^{-1}\). By \Go{en-eq-746-1}{(1)} this system has property I of a group, and we can verify the other two properties just as readily. We say that the divisor \(\mathfrak{G}_{\mu}\) of \(\mathfrak{G}_m\) goes over under transformation by \(U\) into the divisor \(\mathfrak{G}_{\mu}'=U\cdot\mathfrak{G}_{\mu}\cdot U^{-1}\), and conversely transformation by \(U^{-1}\) carries \(\mathfrak{G}_{\mu}'\) into \(\mathfrak{G}_{\mu}\). Two divisors \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\mu}'\) that go over into one another in this way by transformation by elements \(U\) and \(U^{-1}\), respectively, of \(\mathfrak{G}_m\) are called ``\emph{conjugate in \(\mathfrak{G}_m\)}'' or simply ``\emph{conjugate}'' (``\emph{of equal standing}'').

We put the elements of two conjugate divisors \(\mathfrak{G}_{\mu}\) and \(\mathfrak{G}_{\mu}'\) of \(\mathfrak{G}_m\) into one-to-one correspondence by making the element \(T_a'=U\cdot T_a\cdot U^{-1}\) correspond to the element \(T_a\) of \(\mathfrak{G}_{\mu}\). Here whenever \(T_b\cdot T_a=T_c\), we always have \(T_b'\cdot T_a'=T_c'\) as well by \Go{en-eq-746-1}{(1)}. Thus the rule by which we compose any two elements of \(\mathfrak{G}_{\mu}\) to give a third element of this group carries over unchanged to the corresponding elements of the conjugate divisor. Two groups of the same order whose elements are in one-to-one correspondence in this way are called ``\emph{isomorphic}.'' We thus have the following theorem: \emph{Two divisors \(\mathfrak{G}_{\mu}\) and \(\mathfrak{G}_{\mu}'\) conjugate in \(\mathfrak{G}_m\) are isomorphic.} For the present we discuss here only those properties of groups that are independent of the particular meaning of the elements or the form in which we represent them. In these properties isomorphic groups will accordingly always agree.

If the elements \(T_a'=U\cdot T_a\cdot U^{-1}\) of the divisor conjugate to \(\mathfrak{G}_{\mu}\) agree, apart from their order, with the \(T_a\), the groups \(\mathfrak{G}_{\mu}'\) and \(\mathfrak{G}_{\mu}\) are equal. We then have
\[U\cdot\mathfrak{G}_{\mu}\cdot U^{-1}=\mathfrak{G}_{\mu},\quad U\cdot\mathfrak{G}_{\mu}=\mathfrak{G}_{\mu}\cdot U\tag{2}\]
\NFolio{FR1}{274}and we say that the group \(\mathfrak{G}_{\mu}\) is ``\emph{permutable}'' with the element \(U\). The divisor \(\mathfrak{G}_{\mu}\) is permutable with each of its own elements. In general we have the following theorem: \emph{All the elements \(U\) of \(\mathfrak{G}_m\) with which the divisor \(\mathfrak{G}_{\mu}\) is permutable form a group \(\mathfrak{G}_{\mu\cdot\tau}\) containing \(\mathfrak{G}_{\mu}\) as a divisor.} For from
\[\EqKey{en-eq-748-3}U_1\cdot\mathfrak{G}_{\mu}\cdot U_1^{-1}=\mathfrak{G}_{\mu},\quad U_2\cdot\mathfrak{G}_{\mu}\cdot U_2^{-1}=\mathfrak{G}_{\mu}\tag{3}\]
by the associative law, which we can easily extend to the symbolic products we have here, we get
\[(U_2\cdot U_1)\cdot\mathfrak{G}_{\mu}\cdot(U_2\cdot U_1)^{-1}=U_2\cdot(U_1\cdot\mathfrak{G}_{\mu}\cdot U_1^{-1})\cdot U_2^{-1}=U_2\cdot\mathfrak{G}_{\mu}\cdot U_2^{-1}=\mathfrak{G}_{\mu}\]
so that \Go{en-eq-748-3}{(3)} also implies that \(\mathfrak{G}_{\mu}\) is permutable with \(U_2\cdot U_1\). The group properties II and III hold automatically here since we are dealing throughout with elements of \(\mathfrak{G}_m\). The group of the \(U\) with which \(\mathfrak{G}_{\mu}\) is permutable contains \(\mathfrak{G}_{\mu}\) as a divisor and hence has for its order a multiple \(\mu\tau\) of \(\mu\).

If, as in \Go{en-3.1-s3}{§ 3}, \(t\) is the index of \(\mathfrak{G}_{\mu}\), then \(\mathfrak{G}_{\mu\tau}\) as a divisor of \(\mathfrak{G}_m\) has the index \(\frac{t}{\tau}\). Now decompose the group \(\mathfrak{G}_m\) into cosets corresponding to the divisor \(\mathfrak{G}_{\mu\tau}\),
\[\EqKey{en-eq-749-4}\mathfrak{G}_m=\mathfrak{G}_{\mu\tau}+V_1\cdot\mathfrak{G}_{\mu\tau}+V_2\cdot\mathfrak{G}_{\mu\tau}+\cdots+V_{\frac{t}{\tau}-1}\mathfrak{G}_{\mu\tau}.\tag{4}\]
All the elements of any one coset \(V_a\cdot\mathfrak{G}_{\mu\tau}\) then give, when we use them to transform \(\mathfrak{G}_{\mu}\), one and the same divisor conjugate to \(\mathfrak{G}_{\mu}\),
\[\mathfrak{G}_{\mu}^{(a)}=V_a\cdot\mathfrak{G}_{\mu}\cdot V_a^{-1}.\]
Elements from two different cosets \Go{en-eq-749-4}{(4)}, on the other hand, give different conjugate divisors. For if we had
\[V_b\cdot\mathfrak{G}_{\mu}\cdot V_b^{-1}=V_a\cdot\mathfrak{G}_{\mu}\cdot V_a^{-1}\]
then \(\mathfrak{G}_{\mu}\) would have to be permutable with \(V_a^{-1}\cdot V_b\), and thus \(V_a^{-1}\cdot V_b\) would be an element \(U\) of \(\mathfrak{G}_{\mu\tau}\). But then we should have \(V_b=V_a\cdot U\), contrary to our assumption that \(V_a\) and \(V_b\) belong to different cosets \Go{en-eq-749-4}{(4)}. Thus we have the following theorem: \emph{By the elements of \(\mathfrak{G}_m\) we can transform the divisor \(\mathfrak{G}_{\mu}\) into a total of \(\frac{t}{\tau}\) different conjugate divisors.} Accordingly we may speak of a ``\emph{system of \(\frac{t}{\tau}\) divisors conjugate in \(\mathfrak{G}_m\)}.''

If \(\tau=t\), then \(\mathfrak{G}_{\mu}\) is permutable with all the elements of \(\mathfrak{G}_m\) and is conjugate only to itself. In this case we call \(\mathfrak{G}_{\mu}\) a ``\emph{normal divisor}'' of \(\mathfrak{G}_m\) or a ``\emph{distinguished subgroup}'' of \(\mathfrak{G}_m\). In the preceding discussion \(\mathfrak{G}_{\mu}\) is a normal divisor of \(\mathfrak{G}_{\mu\tau}\), but it is a normal divisor of \(\mathfrak{G}_m\) only if \(\tau=t\). The group \(\mathfrak{G}_1\) consisting of \(S_0=1\) alone is always a normal divisor of \(\mathfrak{G}_m\), and \(\mathfrak{G}_m\) itself is a normal divisor too. We call the group \(\mathfrak{G}_m\) ``\emph{simple}'' if it has no proper normal divisors other than \(\mathfrak{G}_1\). If it has any such divisors, we call \(\mathfrak{G}_m\) ``\emph{composite}.''

\NFolio{FR1}{275}Given any number of divisors \(\mathfrak{G}_{\lambda}\), \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\nu}\), \(\cdots\) of \(\mathfrak{G}_m\), we call the system of all elements belonging at once to \(\mathfrak{G}_{\lambda}\), \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\nu}\), \(\cdots\) the ``\emph{intersection}'' of the groups \(\mathfrak{G}_{\lambda}\), \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\nu}\), \(\cdots\) and denote it by \(\mathfrak{D}(\mathfrak{G}_{\lambda},\penalty300 \mathfrak{G}_{\mu},\penalty300 \mathfrak{G}_{\nu},\penalty300 \cdots)\). We then have the following theorem: \emph{The intersection \(\mathfrak{D}(\mathfrak{G}_{\lambda},\penalty300 \mathfrak{G}_{\mu},\penalty300 \mathfrak{G}_{\nu},\penalty300 \cdots)\) of the divisors \(\mathfrak{G}_{\lambda}\), \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\nu}\), \(\cdots\) of \(\mathfrak{G}_m\) is a group and as such a divisor of \(\mathfrak{G}_m\) and also of each of the groups \(\mathfrak{G}_{\lambda}\), \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\nu}\), \(\cdots\).} It is enough to verify group property I. If the elements \(S_a\), \(S_b\) belong to the intersection \(\mathfrak{D}\) and hence to each group \(\mathfrak{G}_{\lambda}\), \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\nu}\), \(\cdots\), then \(S_b\cdot S_a\) too belongs to each of these groups and hence to the intersection \(\mathfrak{D}\).

If an element \(U\) transforms the groups \(\mathfrak{G}_{\lambda}\), \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\nu}\), \(\cdots\) into \(\mathfrak{G}_{\lambda}'\), \(\mathfrak{G}_{\mu}'\), \(\mathfrak{G}_{\nu}'\), \(\cdots\), the transformation by \(U\) takes each element of the intersection \(\mathfrak{D}(\mathfrak{G}_{\lambda},\penalty300 \mathfrak{G}_{\mu},\penalty300 \mathfrak{G}_{\nu},\penalty300 \cdots)\) into an element of \(\mathfrak{D}'=\mathfrak{D}(\mathfrak{G}_{\lambda}',\penalty300 \mathfrak{G}_{\mu}',\penalty300 \mathfrak{G}_{\nu}',\penalty300 \cdots)\), so that \(U\cdot\mathfrak{D}\cdot U^{-1}\) is a divisor of \(\mathfrak{D}'\). But this cannot be a proper divisor, since otherwise the order of \(U\cdot\mathfrak{D}\cdot U^{-1}\) and hence that of \(\mathfrak{D}\) would be less than the order of \(\mathfrak{D}'\). This is impossible since \(U^{-1}\cdot\mathfrak{D}'\cdot U\) is a divisor of \(\mathfrak{D}\). \emph{Transformation by an element \(U\) carries the intersection \(\mathfrak{D}\) of the groups \(\mathfrak{G}_{\lambda}\), \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\nu}\), \(\cdots\) into the intersection \(\mathfrak{D}(\mathfrak{G}_{\lambda}',\penalty300 \mathfrak{G}_{\mu}',\penalty300 \mathfrak{G}_{\nu}',\penalty300 \cdots)\) of the transformed groups \(\mathfrak{G}_{\lambda}'\), \(\mathfrak{G}_{\mu}'\), \(\mathfrak{G}_{\nu}'\), \(\cdots\).}

If in particular the \(\mathfrak{G}_{\lambda}\), \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\nu}\), \(\cdots\) form a system of conjugate divisors \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\mu}'\), \(\mathfrak{G}_{\mu}''\), \(\cdots\), every transformation carries this system into itself, apart from the order of the divisors. It thus transforms the intersection \(\mathfrak{D}\) into itself. \emph{The intersection \(\mathfrak{D}(\mathfrak{G}_{\mu},\penalty300 \mathfrak{G}_{\mu}',\penalty300 \mathfrak{G}_{\mu}'',\penalty300 \cdots)\) of a system of conjugate divisors \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\mu}'\), \(\mathfrak{G}_{\mu}''\), \(\cdots\) of \(\mathfrak{G}_m\) is a normal divisor of \(\mathfrak{G}_m\).} If \(\mathfrak{G}_m\) is simple, the intersection of every system of \emph{proper} conjugate divisors is the group \(\mathfrak{G}_1\).

\Head{\SecKey{3.1-s5}\HeadMark{3.1-h754}{§ 5. Theorems on the Normal Divisors of a Group}§ 5. Theorems on the Normal Divisors of a Group.}
Let the elements \(T_0=1\), \(T_1\), \(T_2\), \(\cdots\), \(T_{\mu-1}\) of \(\mathfrak{G}_m\) form a normal divisor \(\mathfrak{G}_{\mu}\) of index \(t\). Since for a normal divisor \(\mathfrak{G}_{\mu}\) and any element \(U_a\) of \(\mathfrak{G}_m\) we have the equation \(\mathfrak{G}_{\mu}\cdot U_a=U_a\cdot\mathfrak{G}_{\mu}\), the two systems of cosets on which the decompositions \Go{en-eq-740-2}{(2)} and \Go{en-eq-741-4}{(4)}, \Go{en-f-FR1-271}{p. 271}, of \(\mathfrak{G}_m\) rest are the same apart from the order of the cosets. Along with each coset the system then always contains its inverse coset too. But this is so only when \(\mathfrak{G}_{\mu}\) is a normal divisor. For if, whatever element \(U_a\) we take, the coset \(U_a\cdot\mathfrak{G}_{\mu}\) is also to be a coset \(\mathfrak{G}_{\mu}\cdot U_b\), it follows that
\[U_a\cdot\mathfrak{G}_{\mu}=\mathfrak{G}_{\mu}\cdot U_b,\quad U_a\cdot\mathfrak{G}_{\mu}\cdot U_a^{-1}=\mathfrak{G}_{\mu}\cdot(U_b\cdot U_a^{-1}).\]
Thus \(\mathfrak{G}_{\mu}\cdot(U_b\cdot U_a^{-1})\) gives a ``group'' and hence as a coset of \(\mathfrak{G}_{\mu}\) is identical with \(\mathfrak{G}_{\mu}\) (cf. \Go{en-f-FR1-270}{p. 270}), so that every element \(U_a\) of \(\mathfrak{G}_m\) transforms \(\mathfrak{G}_{\mu}\) into itself.

Let \(\mathfrak{G}_{\mu}\cdot U_a\) and \(\mathfrak{G}_{\mu}\cdot U_b\) now be any two cosets of \(\mathfrak{G}_{\mu}\). If the element \(U_b\cdot U_a\) belongs to the coset \(\mathfrak{G}_{\mu}\cdot U_c\), then we have \NFolio{FR1}{276}\(U_b\cdot U_a=T\cdot U_c\), where \(T\) is an element of \(\mathfrak{G}_{\mu}\). \emph{Any two elements \(T_{\alpha}\cdot U_a\) and \(T_{\beta}\cdot U_b\) of the two cosets \(\mathfrak{G}_{\mu}\cdot U_a\) and \(\mathfrak{G}_{\mu}\cdot U_b\) then always combine to give an element of this very coset \(\mathfrak{G}_{\mu}\cdot U_c\).} For since there is an element \(T_{\gamma}\) of \(\mathfrak{G}_{\mu}\) satisfying the equation \(U_b\cdot T_{\alpha}=T_{\gamma}\cdot U_b\), we have the equation
\[\EqKey{en-eq-756-1}(T_{\beta}\cdot U_b)\cdot(T_{\alpha}\cdot U_a)=(T_{\beta}\cdot T_{\gamma})\cdot(U_b\cdot U_a)=(T_{\beta}\cdot T_{\gamma}\cdot T)\cdot U_c.\tag{1}\]
We can express the theorem just stated by the equation
\[\EqKey{en-eq-756-2}(\mathfrak{G}_{\mu}\cdot U_b)\cdot(\mathfrak{G}_{\mu}\cdot U_a)=\mathfrak{G}_{\mu}\cdot U_c,\tag{2}\]
in which we collect the equations \Go{en-eq-756-1}{(1)} corresponding to the various combinations \(T_{\beta}\), \(T_{\alpha}\).

Let us now take the \(t\) cosets corresponding to our normal divisor \(\mathfrak{G}_{\mu}\) in their turn as ``elements'' and write for short
\[\EqKey{en-eq-757-3}\mathfrak{G}_{\mu}=\overline{U}_0,\quad \mathfrak{G}_{\mu}\cdot U_1=\overline{U}_1,\quad \mathfrak{G}_{\mu}\cdot U_2=\overline{U}_2,\quad \cdots,\quad \mathfrak{G}_{\mu}\cdot U_{t-1}=\overline{U}_{t-1}.\tag{3}\]
Equation \Go{en-eq-756-2}{(2)} then gives us a rule of composition
\[\overline{U}_b\cdot\overline{U}_a=\overline{U}_c\tag{4}\]
under which the result of composing two elements is always again one of the elements \(\overline{U}\). Since a symbolic product of the elements \(\overline{U}\) stands collectively for a number of symbolic products of elements of \(\mathfrak{G}_m\), the associative law carries over to our new products. But group property III also holds for the \(t\) elements \Go{en-eq-757-3}{(3)}. For if \(\overline{U}_b\neq\overline{U}_c\), then the elements \(U_b\) and \(U_c\) belong to different cosets, and the same is then true of the products \(U_a\cdot U_b\) and \(U_a\cdot U_c\) of any element \(U_a\) with \(U_b\) and \(U_c\). For if these two products belonged to the same coset \(\mathfrak{G}_{\mu}\cdot U_d\), we should have the equations
\[U_a\cdot U_b=T\cdot U_d,\quad U_a\cdot U_c=T'\cdot U_d\]
with two elements \(T\) and \(T'\) of \(\mathfrak{G}_{\mu}\). But from this we should get
\[U_b=U_a^{-1}\cdot T\cdot U_d=T''\cdot(U_a^{-1}U_d),\quad U_c=T'''\cdot(U_a^{-1}\cdot U_d)\]
again with two elements \(T''\), \(T'''\) of \(\mathfrak{G}_{\mu}\), so that contrary to our assumption \(U_b\) and \(U_c\) would belong to the same coset. Thus \(\overline{U}_b\neq\overline{U}_c\) always implies \(\overline{U}_a\cdot\overline{U}_b\neq\overline{U}_a\cdot\overline{U}_c\) as well, and in the same way we prove that the inequality \(\overline{U}_b\cdot\overline{U}_a\neq\overline{U}_c\cdot\overline{U}_a\) holds too. We therefore have the following theorem: \emph{The \(t\) cosets} \Go{en-eq-757-3}{(3)} \emph{belonging to a normal divisor \(\mathfrak{G}_{\mu}\) of \(\mathfrak{G}_m\), taken in their turn as elements, give a group \(\overline{\mathfrak{G}}_t\) of order \(t=\frac{m}{\mu}\) which we call the ``complementary group'' or for short the ``complement'' of the normal divisor \(\mathfrak{G}_{\mu}\). We also call \(\overline{\mathfrak{G}}_t\) the ``quotient group'' of \(\mathfrak{G}_m\) and \(\mathfrak{G}_{\mu}\) and shall henceforth denote it by \(\mathfrak{G}_m/\mathfrak{G}_{\mu}\).}

We can put the whole group \(\mathfrak{G}_m\) and the complement \(\overline{\mathfrak{G}}_t\) of the normal divisor \(\mathfrak{G}_{\mu}\) into \(1\)-to-\(\mu\) correspondence by assigning to each \NFolio{FR1}{277}element \(S=T\cdot U_{a}\) of \(\mathfrak{G}_{m}\) the element \(\overline{U}_{a}\) of \(\overline{\mathfrak{G}}_{t}\), but to each element \(\overline{U}_{a}\) of \(\overline{\mathfrak{G}}_{t}\) the \(\mu\) elements \(U_{a}\), \(T_{1}\cdot U_{a}\), \(T_{2}\cdot U_{a}\), \(\cdots\), \(T_{\mu-1}\cdot U_{a}\) of \(\mathfrak{G}_{\mu}\cdot U_{a}\). Here the elements \(\overline{U}_{a}\) and \(\overline{U}_{b}\) of \(\overline{\mathfrak{G}}_{t}\) correspond to the elements \(T_{\alpha}\cdot U_{a}\), \(T_{\beta}\cdot U_{b}\) of \(\mathfrak{G}_{m}\), and it follows from \Go{en-eq-756-1}{(1)} that to the element \((T_{\beta}\cdot U_{b})\cdot(T_{\alpha}\cdot U_{a})\) formed by composing \(T_{\alpha}\cdot U_{a}\) and \(T_{\beta}\cdot U_{b}\) there again corresponds the element \(\overline{U}_{b}\cdot\overline{U}_{a}=\overline{U}_{c}\) formed by composing \(\overline{U}_{a}\) and \(\overline{U}_{b}\). We may thus look on the relation between \(\mathfrak{G}_{m}\) and \(\overline{\mathfrak{G}}_{t}\) as a generalization of the ``isomorphism'' defined on \Go{en-f-FR1-273}{p. 273} between groups of equal order (which we should have here for \(\mu=1\)). We say that the groups \(\mathfrak{G}_{m}\) and \(\overline{\mathfrak{G}}_{t}\) are ``1-\emph{to-\(\mu\) homomorphic}'' to one another.

From the homomorphism of \(\mathfrak{G}_{m}\) and \(\overline{\mathfrak{G}}_{t}\) we must now draw conclusions about other divisors of \(\mathfrak{G}_{m}\). Let any divisor \(\mathfrak{G}_{\lambda}\) of \(\mathfrak{G}_{m}\) consist of the elements \(W_{0}=1\), \(W_{1}\), \(W_{2}\), \(\cdots\), \(W_{\lambda-1}\). Let the elements corresponding to them be in all \(s\) distinct elements \(\overline{V}_{0}=1\), \(\overline{V}_{1}\), \(\overline{V}_{2}\), \(\cdots\), \(\overline{V}_{s-1}\) of \(\overline{\mathfrak{G}}_{t}\). If the elements \(W_{a}\) and \(W_{b}\) of \(\mathfrak{G}_{\lambda}\) (perhaps among others) correspond to the two elements \(\overline{V}_{\alpha}\) and \(\overline{V}_{\beta}\), then the element \(\overline{V}_{\beta}\cdot\overline{V}_{\alpha}\) of \(\overline{\mathfrak{G}}_{t}\) corresponds uniquely to the element \(W_{b}\cdot W_{a}\). Now \(W_{b}\cdot W_{a}\) belongs to \(\mathfrak{G}_{\lambda}\) and so \(\overline{V}_{\beta}\cdot\overline{V}_{\alpha}\) is always found among the elements \(\overline{V}_{0}=1\), \(\overline{V}_{1}\), \(\overline{V}_{2}\), \(\cdots\), \(\overline{V}_{s-1}\). Thus these elements by themselves form a group \(\overline{\mathfrak{G}}_{s}\). In particular this \(\overline{\mathfrak{G}}_{s}\) is a normal divisor of \(\overline{\mathfrak{G}}_{t}\) if \(\mathfrak{G}_{\lambda}\) too is a normal divisor of \(\mathfrak{G}_{m}\). For take any element \(\overline{U}\) of \(\overline{\mathfrak{G}}_{t}\) and any element \(\overline{V}_{\alpha}\) of \(\overline{\mathfrak{G}}_{s}\) and form the element \(\overline{U}\cdot\overline{V}_{\alpha}\cdot\overline{U}^{-1}\). If then \(S\) is an element of \(\mathfrak{G}_{m}\) corresponding to \(\overline{U}\), the element \(S\cdot W_{a}\cdot S^{-1}\) corresponds to the element \(\overline{U}\cdot\overline{V}_{\alpha}\cdot\overline{U}^{-1}\), provided that, as just now, \(W_{a}\) is an element corresponding to \(\overline{V}_{\alpha}\). But if \(\mathfrak{G}_{\lambda}\) is a normal divisor, \(S\cdot W_{a}\cdot S^{-1}\) again belongs to the divisor \(\mathfrak{G}_{\lambda}\), and so the corresponding element \(\overline{U}\cdot\overline{V}_{\alpha}\cdot\overline{U}^{-1}\) occurs among the \(\overline{V}_{0}\), \(\overline{V}_{1}\), \(\overline{V}_{2}\), \(\cdots\), \(\overline{V}_{s-1}\), that is, \(\overline{U}\) transforms \(\overline{\mathfrak{G}}_{s}\) into itself. This proves the following theorem: \emph{To every divisor \(\mathfrak{G}_{\lambda}\) of \(\mathfrak{G}_{m}\) there corresponds a uniquely determined divisor \(\overline{\mathfrak{G}}_{s}\) of \(\overline{\mathfrak{G}}_{t}\), and \(\overline{\mathfrak{G}}_{s}\) is a normal divisor of \(\overline{\mathfrak{G}}_{t}\) if \(\mathfrak{G}_{\lambda}\) is a normal divisor of \(\mathfrak{G}_{m}\).}

It is easy to see that an arbitrary divisor \(\mathfrak{G}_{\lambda}\) has the same number of elements in common with each of the \(s\) cosets of the normal divisor \(\mathfrak{G}_{\mu}\) with which it has any element in common at all. First, the elements common to \(\mathfrak{G}_{\lambda}\) and \(\mathfrak{G}_{\mu}\) form the intersection \(\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\), which is a divisor of \(\mathfrak{G}_{\lambda}\). Further, if \(\mathfrak{G}_{\lambda}\) has an element \(V_{a}\) in common with the coset \(\mathfrak{G}_{\mu}\cdot U_{a}\), all the elements we can collect in the symbolic product \(\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\cdot V_{a}\) belong to \(\mathfrak{G}_{\lambda}\). But \(\mathfrak{G}_{\lambda}\) and \(\mathfrak{G}_{\mu}\cdot U_{a}\) have no further elements in common. For by \Go{en-f-FR1-270}{p. 270} we can also write the coset \(\mathfrak{G}_{\mu}\cdot U_{a}\) as the product \(\mathfrak{G}_{\mu}\cdot V_{a}\). If now \(\mathfrak{G}_{\lambda}\) contains \(T\cdot V_{a}\) besides \(V_{a}\), this group also contains \((T\cdot V_{a})\cdot V_{a}^{-1}=T\). Thus \(T\) belongs to \(\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\) and hence \(T\cdot V_{a}\) to \(\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\cdot V_{a}\). Let us now denote the \(s\) cosets that have elements in common with \(\mathfrak{G}_{\lambda}\) by \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\mu}\cdot V_{1}\), \(\mathfrak{G}_{\mu}\cdot V_{2}\), \(\cdots\), \(\mathfrak{G}_{\mu}\cdot V_{s-1}\). The parts \NFolio{FR1}{278}of \(\mathfrak{G}_{\lambda}\) in these cosets are then \(\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\), \(\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\cdot V_{1}\), \(\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\cdot V_{2}\), \(\cdots\), \(\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\cdot V_{s-1}\), so that we can write \(\mathfrak{G}_{\lambda}\) as the sum
\[\EqKey{en-eq-760-5}\mathfrak{G}_{\lambda}=\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})+\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\cdot V_{1}+\cdots+\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\cdot V_{s-1}.\tag{5}\]
\emph{By equation} \Go{en-eq-760-5}{(5)} \emph{to any divisor \(\mathfrak{G}_{\lambda}\) of \(\mathfrak{G}_{m}\) there corresponds in the complement \(\overline{\mathfrak{G}}_{t}\) of the normal divisor \(\mathfrak{G}_{\mu}\) a divisor \(\overline{\mathfrak{G}}_{s}\) whose order \(s\) equals the index of \(\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\) as a divisor of \(\mathfrak{G}_{\lambda}\).} The group \(\overline{\mathfrak{G}}_{s}\) consists of the elements \(\overline{V}_{0}=1\), \(\overline{V}_{1}\), \(\overline{V}_{2}\), \(\cdots\), \(\overline{V}_{s-1}\) assigned to \(V_{0}=1\), \(V_{1}\), \(V_{2}\), \(\cdots\), \(V_{s-1}\) by the homomorphism of \(\overline{\mathfrak{G}}_{t}\) and \(\mathfrak{G}_{m}\).

Let \(\overline{\mathfrak{G}}_{s}\) now be any divisor of the complement \(\overline{\mathfrak{G}}_{t}\) of \(\mathfrak{G}_{\mu}\), and let \(\overline{\mathfrak{G}}_{s}\) consist of the elements \(1\), \(\overline{V}_{1}\), \(\overline{V}_{2}\), \(\cdots\), \(\overline{V}_{s-1}\), whose corresponding cosets of \(\mathfrak{G}_{\mu}\) we again denote by \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\mu}\cdot V_{1}\), \(\mathfrak{G}_{\mu}\cdot V_{2}\), \(\cdots\), \(\mathfrak{G}_{\mu}\cdot V_{s-1}\). Under the homomorphism of \(\mathfrak{G}_{m}\) and \(\overline{\mathfrak{G}}_{t}\) the group \(\overline{\mathfrak{G}}_{s}\) may correspond to more than one divisor \(\mathfrak{G}_{\lambda}\) of \(\mathfrak{G}_{m}\). But \(\overline{\mathfrak{G}}_{s}\) certainly corresponds to the divisor of order \(\mu s\) given by
\[\EqKey{en-eq-761-6}\mathfrak{G}_{\mu s}=\mathfrak{G}_{\mu}+\mathfrak{G}_{\mu}\cdot V_{1}+\mathfrak{G}_{\mu}\cdot V_{2}+\cdots+\mathfrak{G}_{\mu}\cdot V_{s-1}\tag{6}\]
which itself contains as divisors all other divisors \(\mathfrak{G}_{\lambda}\) that may correspond to \(\overline{\mathfrak{G}}_{s}\) and is therefore called the ``\emph{greatest}'' divisor of \(\mathfrak{G}_{m}\) corresponding to \(\overline{\mathfrak{G}}_{s}\). We need only convince ourselves that the elements given by the terms on the right in \Go{en-eq-761-6}{(6)} form a group. But this follows from our hypothesis that the elements \(1\), \(\overline{V}_{1}\), \(\overline{V}_{2}\), \(\cdots\), \(\overline{V}_{s-1}\) were to form a group. If \(\overline{\mathfrak{G}}_{s}\) is a normal divisor of \(\overline{\mathfrak{G}}_{t}\), then \(\mathfrak{G}_{\mu s}\) too proves to be a normal divisor of \(\mathfrak{G}_{m}\). For if \(T_{\alpha}\cdot V_{a}\) is any element of \(\mathfrak{G}_{\mu s}\) and \(S\) any element of \(\mathfrak{G}_{m}\), we have
\[S\cdot(T_{\alpha}\cdot V_{a})\cdot S^{-1}=(S\cdot T_{\alpha}\cdot S^{-1})\cdot(S\cdot V_{a}\cdot S^{-1}).\]
Now \(S\cdot T_{\alpha}\cdot S^{-1}=T_{\beta}\) is an element of \(\mathfrak{G}_{\mu}\) since \(\mathfrak{G}_{\mu}\) is a normal divisor. Further, if the element \(\overline{U}\) of \(\overline{\mathfrak{G}}_{t}\) corresponds to \(S\), then to the product \(S\cdot V_{a}\cdot S^{-1}\) there corresponds the element \(\overline{U}\cdot\overline{V}_{a}\cdot\overline{U}^{-1}=\overline{V}_{b}\), which belongs to the ``normal divisor'' \(\overline{\mathfrak{G}}_{s}\). Thus \(S\cdot V_{a}\cdot S^{-1}\) belongs to the coset \(\mathfrak{G}_{\mu}\cdot V_{b}\), so that we find \(S\cdot V_{a}\cdot S^{-1}=T_{\gamma}\cdot V_{b}\) and also
\[S\cdot(T_{\alpha}\cdot V_{a})\cdot S^{-1}=T_{\beta}\cdot(T_{\gamma}\cdot V_{b})=(T_{\beta}\cdot T_{\gamma})\cdot V_{b}\]
where the element on the right does indeed belong again to \(\mathfrak{G}_{\mu s}\). We accordingly have the following theorem: \emph{To any divisor \(\overline{\mathfrak{G}}_{s}\) of the complement \(\overline{\mathfrak{G}}_{t}\) of the normal divisor \(\mathfrak{G}_{\mu}\) there corresponds as ``greatest'' divisor of \(\mathfrak{G}_{m}\) the group \(\mathfrak{G}_{\mu s}\) given by} \Go{en-eq-761-6}{(6)}, \emph{which in particular is a normal divisor of \(\mathfrak{G}_{m}\) if \(\overline{\mathfrak{G}}_{s}\) is a normal divisor of \(\overline{\mathfrak{G}}_{t}\).}

\Head{\SecKey{3.1-s6}\HeadMark{3.1-h762}{§ 6. Composition Series of a Group G\_m}§ 6. Composition Series of a Group \(\mathfrak{G}_{m}\).}
A normal divisor \(\mathfrak{G}_{\mu}\) of \(\mathfrak{G}_{m}\) with \(\mu<m\) is called a ``\emph{maximal normal divisor}'' of \(\mathfrak{G}_{m}\) if apart from \(\mathfrak{G}_{m}\) and \(\mathfrak{G}_{\mu}\) there is no normal divisor that contains \(\mathfrak{G}_{\mu}\) and is contained in \(\mathfrak{G}_{m}\). \emph{\(\mathfrak{G}_{\mu}\) is a maximal} \NFolio{FR1}{279}\emph{normal divisor of \(\mathfrak{G}_{m}\) if and only if the complement \(\mathfrak{G}_{m}/\mathfrak{G}_{\mu}=\overline{\mathfrak{G}}_{t}\) is a simple group.} For by \Go{en-f-FR1-277}{p. 277} to a normal divisor \(\mathfrak{G}_{\mu s}\) with \(1<s<t\) containing \(\mathfrak{G}_{\mu}\) there corresponds a normal divisor \(\overline{\mathfrak{G}}_{s}\) of \(\overline{\mathfrak{G}}_{t}\), and conversely to each normal divisor \(\overline{\mathfrak{G}}_{s}\) of \(\overline{\mathfrak{G}}_{t}\) with \(1<s<t\) there corresponds, as the greatest associated divisor of \(\mathfrak{G}_{m}\), a normal divisor \(\mathfrak{G}_{\mu s}\) containing \(\mathfrak{G}_{\mu}\).

Let \(\mathfrak{G}_{\mu}\) now be a maximal normal divisor of \(\mathfrak{G}_{m}\) and \(\overline{\mathfrak{G}}_{t}=\mathfrak{G}_{m}/\mathfrak{G}_{\mu}\) the corresponding complement. To a normal divisor \(\mathfrak{G}_{\lambda}\) different from \(\mathfrak{G}_{\mu}\) there corresponds in \(\overline{\mathfrak{G}}_{t}\) a normal divisor \(\overline{\mathfrak{G}}_{s}\) which, since \(\overline{\mathfrak{G}}_{t}\) is simple, must be either \(\overline{\mathfrak{G}}_{1}\) or \(\overline{\mathfrak{G}}_{t}\) itself. In the first case \(\mathfrak{G}_{\lambda}\) is contained in \(\mathfrak{G}_{\mu}\). Thus if \(\mathfrak{G}_{\lambda}\) is itself to be a maximal normal divisor of \(\mathfrak{G}_{m}\), \(\overline{\mathfrak{G}}_{t}\) itself must correspond to it, and equation \Go{en-eq-760-5}{(5)}, \Go{en-f-FR1-278}{p. 278}, becomes a sum of \(t\) terms.
\[\EqKey{en-eq-764-1}\mathfrak{G}_{\lambda}=\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})+\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\cdot V_{1}+\cdots+\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})V_{t-1}.\tag{1}\]
Here we choose the \(V\) in such a way that \(V_{a}\) always belongs to the coset \(\mathfrak{G}_{\mu}\cdot U_{a}\).

The intersection \(\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\) of two different maximal normal divisors \(\mathfrak{G}_{\lambda}\) and \(\mathfrak{G}_{\mu}\) of \(\mathfrak{G}_{m}\) is again a normal divisor of \(\mathfrak{G}_{m}\). For transforming any element of \(\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\) by any element \(S\) of \(\mathfrak{G}_{m}\) again gives an element belonging to \(\mathfrak{G}_{\lambda}\) and \(\mathfrak{G}_{\mu}\) and hence to the intersection \(\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\) as well. To form the complement \(\overline{\mathfrak{G}}_{t}'=\mathfrak{G}_{\lambda}/\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\) of \(\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\) in \(\mathfrak{G}_{\lambda}\) we must set down as ``elements'' the cosets appearing on the right in \Go{en-eq-764-1}{(1)},
\[\begin{gathered}\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})=\overline{V}_{0}=1,\quad \mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\cdot V_{1}=\overline{V}_{1},\quad \cdots,\\ \mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\cdot V_{t-1}=\overline{V}_{t-1}\end{gathered}.\tag{2}\]
Then if we make the elements \(\overline{U}_{a}\) and \(\overline{V}_{a}\) correspond to one another, the two groups \(\overline{\mathfrak{G}}_{t}\) and \(\overline{\mathfrak{G}}_{t}'\) become isomorphic. For the cosets on the right in \Go{en-eq-764-1}{(1)} are parts of the cosets \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\mu}\cdot U_{1}\), \(\cdots\), \(\mathfrak{G}_{\mu}\cdot U_{t-1}\), so that \(\overline{U}_{b}\cdot\overline{U}_{a}=\overline{U}_{c}\) always implies \(\overline{V}_{b}\cdot\overline{V}_{a}=\overline{V}_{c}\). Thus \(\overline{\mathfrak{G}}_{t}'\) too is simple, and \(\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\) is a ``maximal'' normal divisor of \(\mathfrak{G}_{\lambda}\) of index \(t\). We can also begin the whole argument with \(\mathfrak{G}_{\lambda}\) in place of \(\mathfrak{G}_{\mu}\) and then let \(\mathfrak{G}_{\mu}\) follow. We have the following theorem: \emph{If \(\mathfrak{G}_{\lambda}\) and \(\mathfrak{G}_{\mu}\) are two distinct maximal normal divisors of \(\mathfrak{G}_{m}\), then the intersection \(\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\) is a maximal normal divisor both of \(\mathfrak{G}_{\lambda}\) and of \(\mathfrak{G}_{\mu}\). The complements \(\mathfrak{G}_{m}/\mathfrak{G}_{\mu}\) and \(\mathfrak{G}_{\lambda}/\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\) are isomorphic, and the same holds for the complements \(\mathfrak{G}_{m}/\mathfrak{G}_{\lambda}\) and \(\mathfrak{G}_{\mu}/\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu})\).}

Suppose we have now formed any series of divisors \(\mathfrak{G}_{m}\), \(\mathfrak{G}_{\mu_{1}}\), \(\mathfrak{G}_{\mu_{2}}\), \(\mathfrak{G}_{\mu_{3}}\), \(\cdots\), each a maximal normal divisor of the preceding one. Since \(m>\mu_{1}>\mu_{2}>\mu_{3}>\cdots\), such a series leads after a finite number \(n\) of steps to \(\mathfrak{G}_{1}\) and we get a terminating series
\[\EqKey{en-eq-766-3}\mathfrak{G}_{m},\mathfrak{G}_{\mu_{1}},\mathfrak{G}_{\mu_{2}},\mathfrak{G}_{\mu_{3}},\cdots,\mathfrak{G}_{\mu_{n}}=\mathfrak{G}_{1}\tag{3}\]
in which the next to last group is simple. The corresponding indices
\[\EqKey{en-eq-766-4}\frac{m}{\mu_{1}}=t_{1},\quad \frac{\mu_{1}}{\mu_{2}}=t_{2},\quad \frac{\mu_{2}}{\mu_{3}}=t_{3},\quad \cdots,\quad \frac{\mu_{n-1}}{\mu_{n}}=\mu_{n-1}=t_{n}\tag{4}\]
\NFolio{FR1}{280}give as their product the order \(m=t_{1}\cdot t_{2}\cdots t_{n}\) of the whole group. By \(\overline{\mathfrak{G}}_{t}\) we denote the complement of each group \(\mathfrak{G}_{\mu}\) in the preceding group of the series \Go{en-eq-766-3}{(3)}.
\[\EqKey{en-eq-766-5}\mathfrak{G}_{m}/\mathfrak{G}_{\mu_{1}}=\overline{\mathfrak{G}}_{t_{1}},\quad \mathfrak{G}_{\mu_{1}}/\mathfrak{G}_{\mu_{2}}=\overline{\mathfrak{G}}_{t_{2}},\quad \mathfrak{G}_{\mu_{2}}/\mathfrak{G}_{\mu_{3}}=\overline{\mathfrak{G}}_{t_{3}},\cdots.\tag{5}\]
We call the series \Go{en-eq-766-3}{(3)} a ``\emph{series of composition}'' or a ``\emph{composition series}'' of the group \(\mathfrak{G}_{m}\), and the series \Go{en-eq-766-4}{(4)} the corresponding ``\emph{series of indices}.'' We often append the latter directly to the composition series in the following arrangement.
\[\begin{array}{ccccccccccccc}\mathfrak{G}_{m}, & & \mathfrak{G}_{\mu_{1}}, & & \mathfrak{G}_{\mu_{2}}, & & \mathfrak{G}_{\mu_{3}}, & & \cdots, & & \mathfrak{G}_{\mu_{n-1}}, & & \mathfrak{G}_{1},\\ & t_{1}, & & t_{2}, & & t_{3}, & & t_{4}, & & \cdots, & & t_{n}. & \end{array}\]

Along with \Go{en-eq-766-3}{(3)} let
\[\EqKey{en-eq-767-6}\mathfrak{G}_{m},\mathfrak{G}_{\lambda_{1}},\mathfrak{G}_{\lambda_{2}},\mathfrak{G}_{\lambda_{3}},\cdots,\mathfrak{G}_{1}\tag{6}\]
also represent a composition series of \(\mathfrak{G}_{m}\), with the series of indices
\[\EqKey{en-eq-767-7}\frac{m}{\lambda_{1}}=s_{1},\quad \frac{\lambda_{1}}{\lambda_{2}}=s_{2},\quad \frac{\lambda_{2}}{\lambda_{3}}=s_{3},\cdots\tag{7}\]
and the complements
\[\EqKey{en-eq-767-8}\mathfrak{G}_{m}/\mathfrak{G}_{\lambda_{1}}=\overline{\mathfrak{G}}_{s_{1}},\quad \mathfrak{G}_{\lambda_{1}}/\mathfrak{G}_{\lambda_{2}}=\overline{\mathfrak{G}}_{s_{2}},\quad \mathfrak{G}_{\lambda_{2}}/\mathfrak{G}_{\lambda_{3}}=\overline{\mathfrak{G}}_{s_{3}},\cdots.\tag{8}\]
We then have the following fundamental theorem: \emph{The composition series} \Go{en-eq-766-3}{(3)} \emph{and} \Go{en-eq-767-6}{(6)} \emph{of \(\mathfrak{G}_{m}\) always have the same number \((n+1)\) of terms. The \(n\) indices} \Go{en-eq-766-4}{(4)} \emph{are, apart from their order, equal to the \(n\) indices} \Go{en-eq-767-7}{(7)}, \emph{and we can match up the complements} \Go{en-eq-766-5}{(5)} \emph{and} \Go{en-eq-767-8}{(8)} \emph{in pairs, \(\overline{\mathfrak{G}}_{t_{\alpha}}\) and \(\overline{\mathfrak{G}}_{s_{\beta}}\), in such a way that \(\overline{\mathfrak{G}}_{t_{\alpha}}\) and \(\overline{\mathfrak{G}}_{s_{\beta}}\) are isomorphic.}

We prove the theorem by mathematical induction. If \(m\) is a prime number, there is only the one composition series \(\mathfrak{G}_{m}\), \(\mathfrak{G}_{1}\), and the theorem is then self-evident. For an arbitrary order \(m\) we resolve the number \(m\) into its prime factors and count them. Suppose we have already proved the theorem for all orders \(m'\) having at least one prime factor fewer than \(m\). We can then show that the theorem holds for \(m\) as well.

For by the theorem we proved last, the intersection \(\mathfrak{D}(\mathfrak{G}_{\lambda_{1}},\mathfrak{G}_{\mu_{1}})=\mathfrak{G}_{\nu_{1}}\) is a maximal normal divisor both in \(\mathfrak{G}_{\mu_{1}}\) and in \(\mathfrak{G}_{\lambda_{1}}\). Thus any composition series \(\mathfrak{G}_{\nu_{1}}\), \(\mathfrak{G}_{\nu_{2}}\), \(\cdots\), \(\mathfrak{G}_{1}\) of \(\mathfrak{G}_{\nu_{1}}\) gives us in
\[\mathfrak{G}_{m},\mathfrak{G}_{\mu_{1}},\mathfrak{G}_{\nu_{1}},\mathfrak{G}_{\nu_{2}},\cdots,\mathfrak{G}_{1}\text{ and }\mathfrak{G}_{m},\mathfrak{G}_{\lambda_{1}},\mathfrak{G}_{\nu_{1}},\mathfrak{G}_{\nu_{2}},\cdots,\mathfrak{G}_{1}\]
two composition series for \(\mathfrak{G}_{m}\), where (again by that theorem) the groups \(\mathfrak{G}_{m}/\mathfrak{G}_{\mu_{1}}\) and \(\mathfrak{G}_{\lambda_{1}}/\mathfrak{G}_{\nu_{1}}\) are isomorphic, as are the groups \(\mathfrak{G}_{m}/\mathfrak{G}_{\lambda_{1}}\) and \(\mathfrak{G}_{\mu_{1}}/\mathfrak{G}_{\nu_{1}}\). Now in
\[\mathfrak{G}_{\mu_{1}},\mathfrak{G}_{\mu_{2}},\cdots,1\text{ and }\mathfrak{G}_{\mu_{1}},\mathfrak{G}_{\nu_{1}},\mathfrak{G}_{\nu_{2}},\cdots,1\]
we have two composition series of \(\mathfrak{G}_{\mu_{1}}\). Since the order \(\mu_{1}\) has at least one fewer prime factor than \(m\), these two series by hypothesis have the same number of terms, and we can match up the groups of the two series \(\mathfrak{G}_{\mu_{1}}/\mathfrak{G}_{\mu_{2}}\), \NFolio{FR1}{281}\(\mathfrak{G}_{\mu_{2}}/\mathfrak{G}_{\mu_{3}}\), \(\cdots\) and \(\mathfrak{G}_{\mu_{1}}/\mathfrak{G}_{\nu_{1}}\), \(\mathfrak{G}_{\nu_{1}}/\mathfrak{G}_{\nu_{2}}\), \(\cdots\) in pairs of isomorphic groups. Thus in the first series we find a group isomorphic to \(\mathfrak{G}_{\mu_{1}}/\mathfrak{G}_{\nu_{1}}\) and hence to \(\mathfrak{G}_{m}/\mathfrak{G}_{\lambda_{1}}\), while the remaining \((n-2)\) groups of the first series correspond in some order by isomorphism to the groups \(\mathfrak{G}_{\nu_{1}}/\mathfrak{G}_{\nu_{2}}\), \(\mathfrak{G}_{\nu_{2}}/\mathfrak{G}_{\nu_{3}}\), \(\cdots\). The very same argument applies to the two composition series
\[\mathfrak{G}_{\lambda_{1}},\mathfrak{G}_{\lambda_{2}},\cdots,\mathfrak{G}_{1}\text{ and }\mathfrak{G}_{\lambda_{1}},\mathfrak{G}_{\nu_{1}},\mathfrak{G}_{\nu_{2}},\cdots,1\]
of \(\mathfrak{G}_{\lambda_{1}}\). The first of them accordingly has \(n\) terms too, and to these series belong the two series of complements
\[\mathfrak{G}_{\lambda_{1}}/\mathfrak{G}_{\lambda_{2}},\mathfrak{G}_{\lambda_{2}}/\mathfrak{G}_{\lambda_{3}},\cdots\text{ and }\mathfrak{G}_{\lambda_{1}}/\mathfrak{G}_{\nu_{1}},\mathfrak{G}_{\nu_{1}}/\mathfrak{G}_{\nu_{2}},\cdots.\]
In the first of these series we thus find a group isomorphic to \(\mathfrak{G}_{\lambda_{1}}/\mathfrak{G}_{\nu_{1}}\) and hence to \(\mathfrak{G}_{m}/\mathfrak{G}_{\mu_{1}}\), while each of the remaining groups of the first series finds its isomorphic counterpart in the series \(\mathfrak{G}_{\nu_{1}}/\mathfrak{G}_{\nu_{2}}\), \(\mathfrak{G}_{\nu_{2}}/\mathfrak{G}_{\nu_{3}}\), \(\cdots\) and hence in the series \(\mathfrak{G}_{\mu_{1}}/\mathfrak{G}_{\mu_{2}}\), \(\mathfrak{G}_{\mu_{2}}/\mathfrak{G}_{\mu_{3}}\), \(\cdots\), from which, however, we must first remove the group already matched with \(\mathfrak{G}_{m}/\mathfrak{G}_{\lambda_{1}}\). This proves our theorem.

\Head{\SecKey{3.1-s7}\HeadMark{3.1-h770}{§ 7. Theorems on the Composition Series of a Group G\_m}§ 7. Theorems on the Composition Series of a Group \(\mathfrak{G}_{m}\).}
A composite group \(\mathfrak{G}_{m}\) may have many different composition series. Here we have the following theorem: \emph{If \(\mathfrak{G}_{\nu}\) is any normal divisor of \(\mathfrak{G}_{m}\), we can construct a composition series of \(\mathfrak{G}_{m}\) containing \(\mathfrak{G}_{\nu}\) as a term.} For if \(\mathfrak{G}_{\nu}\) is a maximal normal divisor of \(\mathfrak{G}_{m}\), put \(\mathfrak{G}_{\mu_{1}}=\mathfrak{G}_{\nu}\) and append the further terms \(\mathfrak{G}_{\mu_{2}}\), \(\mathfrak{G}_{\mu_{3}}\), \(\cdots\) of a composition series of \(\mathfrak{G}_{\mu_{1}}\). Otherwise there are a limited number of proper normal divisors of \(\mathfrak{G}_{m}\) containing \(\mathfrak{G}_{\nu}\) as a proper divisor. Any one of these normal divisors whose order is no smaller than the order of any other among them is necessarily a maximal normal divisor of \(\mathfrak{G}_{m}\). Choose this for the second term \(\mathfrak{G}_{\mu_{1}}\) of the composition series. If \(\mathfrak{G}_{\nu}\) is a maximal normal divisor of \(\mathfrak{G}_{\mu_{1}}\), put next \(\mathfrak{G}_{\nu}=\mathfrak{G}_{\mu_{2}}\). Otherwise we must once more list the normal divisors of \(\mathfrak{G}_{\mu_{1}}\) containing \(\mathfrak{G}_{\nu}\) and choose among them, as just now, \(\mathfrak{G}_{\mu_{2}}\) as a maximal normal divisor of \(\mathfrak{G}_{\mu_{1}}\). Since \(m>\mu_{1}>\mu_{2}>\cdots\), continuing the procedure brings us to an end and thus proves the theorem.

While \(\mathfrak{G}_{\mu_{1}}\) is a normal divisor of \(\mathfrak{G}_{m}\), we have in \(\mathfrak{G}_{\mu_{2}}\) a normal divisor of \(\mathfrak{G}_{\mu_{1}}\) but not necessarily one of \(\mathfrak{G}_{m}\). From \(\mathfrak{G}_{\mu_{1}}\) on we can continue the composition series in a particularly characteristic way. Let us discuss it now. To put the argument on a general footing at once, let \(\mathfrak{G}_{\varkappa}\) be any term of the composition series that is a normal divisor of the whole group \(\mathfrak{G}_{m}\), and suppose the same does not hold for the very next term \(\mathfrak{G}_{\lambda}\). Then there is an element \(V\) in \(\mathfrak{G}_{m}\) which, while transforming \(\mathfrak{G}_{\varkappa}\) into itself, carries \(\mathfrak{G}_{\lambda}\) into a different divisor \(\mathfrak{G}_{\lambda}'\) conjugate to \(\mathfrak{G}_{\lambda}\).
\[V\cdot\mathfrak{G}_{\varkappa}\cdot V^{-1}=\mathfrak{G}_{\varkappa},\quad V\cdot\mathfrak{G}_{\lambda}\cdot V^{-1}=\mathfrak{G}_{\lambda}'.\]
\NFolio{FR1}{282}This transformation puts \(\mathfrak{G}_{\varkappa}\) into isomorphic correspondence with itself. Thus like \(\mathfrak{G}_{\lambda}\), \(\mathfrak{G}_{\lambda}'\) is a maximal normal divisor of \(\mathfrak{G}_{\varkappa}\), the two indices of \(\mathfrak{G}_{\lambda}\) and \(\mathfrak{G}_{\lambda}'\) are equal to one another and equal to \(t=\frac{\varkappa}{\lambda}\), and finally the two complements \(\mathfrak{G}_{\varkappa}/\mathfrak{G}_{\lambda}\) and \(\mathfrak{G}_{\varkappa}/\mathfrak{G}_{\lambda}'\) are isomorphic.

Let the complete system of distinct divisors conjugate to \(\mathfrak{G}_{\lambda}\) in \(\mathfrak{G}_{m}\) be
\[\EqKey{en-eq-773-1}\mathfrak{G}_{\lambda},\mathfrak{G}_{\lambda}',\mathfrak{G}_{\lambda}'',\mathfrak{G}_{\lambda}''',\cdots\tag{1}\]
and let their intersection be
\[\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\lambda}',\mathfrak{G}_{\lambda}'',\cdots)=\mathfrak{G}_{\nu}.\tag{2}\]
By \Go{en-f-FR1-275}{p. 275} this is a normal divisor of \(\mathfrak{G}_{m}\). First form the intersection \(\mathfrak{D}_{1}=\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\lambda}')\), which is a proper divisor of \(\mathfrak{G}_{\lambda}\) since \(\mathfrak{G}_{\lambda}'\) is different from \(\mathfrak{G}_{\lambda}\). Now \(\mathfrak{D}_{1}\) is already equal to \(\mathfrak{G}_{\nu}\) if and only if \(\mathfrak{D}_{1}\) is a divisor of all the remaining groups \(\mathfrak{G}_{\lambda}''\), \(\mathfrak{G}_{\lambda}'''\), \(\cdots\). If, however, \(\mathfrak{G}_{\nu}\) is as yet only a proper divisor of \(\mathfrak{D}_{1}\), there is at least one more group conjugate to \(\mathfrak{G}_{\lambda}\) in \(\mathfrak{G}_{m}\) that does not contain \(\mathfrak{D}_{1}\). We call this group \(\mathfrak{G}_{\lambda}''\) and thus have in the intersection \(\mathfrak{D}_{2}=\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\lambda}',\mathfrak{G}_{\lambda}'')\) a proper divisor of \(\mathfrak{D}_{1}\). If \(\mathfrak{D}_{2}\) too still differs from \(\mathfrak{G}_{\nu}\), we can add a fourth group \(\mathfrak{G}_{\lambda}'''\) and with it a further intersection \(\mathfrak{D}_{3}=\mathfrak{D}(\mathfrak{G}_{\lambda},\penalty300 \mathfrak{G}_{\lambda}',\penalty300 \mathfrak{G}_{\lambda}'',\penalty300 \mathfrak{G}_{\lambda}''')\), which is contained in \(\mathfrak{D}_{2}\) as a proper divisor. We can go on with this process until we reach an intersection \(\mathfrak{D}_{i}\) equal to \(\mathfrak{G}_{\nu}\). We will reach it at the latest when we have brought in all the conjugate divisors \Go{en-eq-773-1}{(1)}.

Writing \(\mathfrak{G}_{\lambda}=\mathfrak{D}_{0}\) for the sake of uniformity, we now have in
\[\EqKey{en-eq-774-3}\mathfrak{G}_{\varkappa},\mathfrak{D}_{0},\mathfrak{D}_{1},\mathfrak{D}_{2},\cdots,\mathfrak{D}_{i-1},\mathfrak{G}_{\nu}\tag{3}\]
a series of groups in which each is contained as a divisor in the preceding one and the two end terms \(\mathfrak{G}_{\varkappa}\) and \(\mathfrak{G}_{\nu}\) are normal divisors of \(\mathfrak{G}_{m}\). To bring out the meaning of the series \Go{en-eq-774-3}{(3)}, let us form also the intersections
\[\EqKey{en-eq-774-4}\begin{gathered}\mathfrak{D}_{0}'=\mathfrak{G}_{\lambda}',\quad \mathfrak{D}_{1}'=\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\lambda}''),\quad \mathfrak{D}_{2}'=\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\lambda}',\mathfrak{G}_{\lambda}'''),\\ \mathfrak{D}_{3}'=\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\lambda}',\mathfrak{G}_{\lambda}'',\mathfrak{G}_{\lambda}^{(4)}),\cdots.\end{gathered}\tag{4}\]
These intersections \(\mathfrak{D}_{0}'\), \(\mathfrak{D}_{1}'\), \(\cdots\), \(\mathfrak{D}_{i-1}'\) arise from the \(\mathfrak{D}_{0}\), \(\mathfrak{D}_{1}\), \(\cdots\), \(\mathfrak{D}_{i-1}\) if we replace in each case the last group \Go{en-eq-773-1}{(1)} entering into the particular \(\mathfrak{D}\) by the following group of this series \Go{en-eq-773-1}{(1)}. From \Go{en-eq-774-4}{(4)} and the definitions of \(\mathfrak{D}_{0}\), \(\mathfrak{D}_{1}\), \(\cdots\), which we collect once more,
\[\begin{gathered}\mathfrak{D}_{0}=\mathfrak{G}_{\lambda},\quad \mathfrak{D}_{1}=\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\lambda}'),\quad \mathfrak{D}_{2}=\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\lambda}',\mathfrak{G}_{\lambda}''),\\ \mathfrak{D}_{3}=\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\lambda}',\mathfrak{G}_{\lambda}'',\mathfrak{G}_{\lambda}'''),\cdots\end{gathered},\tag{5}\]
we then get the equations
\[\begin{gathered}\mathfrak{D}_{1}=\mathfrak{D}(\mathfrak{D}_{0},\mathfrak{D}_{0}'),\quad \mathfrak{D}_{2}=\mathfrak{D}(\mathfrak{D}_{1},\mathfrak{D}_{1}'),\quad \mathfrak{D}_{3}=\mathfrak{D}(\mathfrak{D}_{2},\mathfrak{D}_{2}'),\cdots,\\ \mathfrak{G}_{\nu}=\mathfrak{D}(\mathfrak{D}_{i-1},\mathfrak{D}_{i-1}').\end{gathered}\tag{6}\]

\NFolio{FR1}{283}The argument that follows now rests on repeated application of the second theorem proved in \Go{en-3.1-s6}{§ 6} (\Go{en-f-FR1-279}{p. 279}). To begin with, \(\mathfrak{D}_{0}=\mathfrak{G}_{\lambda}\) and \(\mathfrak{D}_{0}'=\mathfrak{G}_{\lambda}'\) are maximal normal divisors of \(\mathfrak{G}_{\varkappa}\) with equal indices \(t\) and isomorphic complements \(\mathfrak{G}_{\varkappa}/\mathfrak{G}_{\lambda}\), \(\mathfrak{G}_{\varkappa}/\mathfrak{G}_{\lambda}'\). By that theorem \(\mathfrak{D}_{1}=\mathfrak{D}(\mathfrak{D}_{0},\mathfrak{D}_{0}')\) is a maximal normal divisor of \(\mathfrak{D}_{0}\), the complement \(\mathfrak{D}_{0}/\mathfrak{D}_{1}\) is isomorphic to \(\mathfrak{G}_{\varkappa}/\mathfrak{G}_{\lambda}'\) and hence to \(\mathfrak{G}_{\varkappa}/\mathfrak{G}_{\lambda}\), and the index of \(\mathfrak{D}_{1}\) as a divisor of \(\mathfrak{D}_{0}\) is thus equal to \(t\). Since \(\mathfrak{G}_{\lambda}''\), incidentally, also differs from \(\mathfrak{G}_{\lambda}\), we find that \(\mathfrak{D}_{1}'\) too is a maximal normal divisor of index \(t\) of \(\mathfrak{D}_{0}\) and that the complement \(\mathfrak{D}_{0}/\mathfrak{D}_{1}'\) is isomorphic to \(\mathfrak{G}_{\varkappa}/\mathfrak{G}_{\lambda}\).

Now apply the theorem of \Go{en-f-FR1-279}{p. 279} to \(\mathfrak{D}_{0}\), the two maximal normal divisors \(\mathfrak{D}_{1}\), \(\mathfrak{D}_{1}'\) of index \(t\) and their intersection \(\mathfrak{D}_{2}=\mathfrak{D}(\mathfrak{D}_{1},\mathfrak{D}_{1}')\), which is different from \(\mathfrak{D}_{1}\). We find at once that \(\mathfrak{D}_{2}\) is a maximal normal divisor of \(\mathfrak{D}_{1}\), the complement \(\mathfrak{D}_{1}/\mathfrak{D}_{2}\) is isomorphic to \(\mathfrak{D}_{0}/\mathfrak{D}_{1}'\) and hence to \(\mathfrak{G}_{\varkappa}/\mathfrak{G}_{\lambda}\), and the index of \(\mathfrak{D}_{2}\) as a divisor of \(\mathfrak{D}_{1}\) is thus again equal to \(t\). Likewise \(\mathfrak{D}_{0}\) has the two distinct maximal normal divisors \(\mathfrak{D}_{1}\) and \(\mathfrak{D}_{1}''=\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\lambda}''')\) of index \(t\)\Fn{If \(\mathfrak{D}_{1}=\mathfrak{D}_{1}''\), we should have \(\mathfrak{D}(\mathfrak{G}_{\lambda},\penalty300 \mathfrak{G}_{\lambda}')=\mathfrak{D}(\mathfrak{G}_{\lambda},\penalty300 \mathfrak{G}_{\lambda}''')=\mathfrak{D}(\mathfrak{G}_{\lambda},\penalty300 \mathfrak{G}_{\lambda}',\penalty300 \mathfrak{G}_{\lambda}''')\) and hence \(\mathfrak{D}(\mathfrak{G}_{\lambda},\penalty300 \mathfrak{G}_{\lambda}',\penalty300 \mathfrak{G}_{\lambda}'')=\mathfrak{D}(\mathfrak{G}_{\lambda},\penalty300 \mathfrak{G}_{\lambda}',\penalty300 \mathfrak{G}_{\lambda}'',\penalty300 \mathfrak{G}_{\lambda}''')\) as well, though \(\mathfrak{D}_{3}\) is a proper divisor of \(\mathfrak{D}_{2}\).}, whose intersection is \(\mathfrak{D}_{2}'\). Thus \(\mathfrak{D}_{2}'\) too is a maximal normal divisor of index \(t\) of \(\mathfrak{D}_{1}\) and \(\mathfrak{D}_{1}/\mathfrak{D}_{2}'\) is isomorphic to \(\mathfrak{G}_{\varkappa}/\mathfrak{G}_{\lambda}\).

We continue the argument in the same way. \(\mathfrak{D}_{1}\) contains the two maximal normal divisors \(\mathfrak{D}_{2}\) and \(\mathfrak{D}_{2}'\) of index \(t\), whose intersection is \(\mathfrak{D}_{3}\). Thus \(\mathfrak{D}_{3}\) is a maximal normal divisor of index \(t\) of \(\mathfrak{D}_{2}\) and \(\mathfrak{D}_{2}/\mathfrak{D}_{3}\) is isomorphic to \(\mathfrak{D}_{1}/\mathfrak{D}_{2}'\) and hence to \(\mathfrak{G}_{\varkappa}/\mathfrak{G}_{\lambda}\). Likewise \(\mathfrak{D}_{1}\) again contains \(\mathfrak{D}_{2}\) and \(\mathfrak{D}_{2}'''=\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\lambda}',\mathfrak{G}_{\lambda}^{(4)})\) as two distinct maximal normal divisors of index \(t\). Thus \(\mathfrak{D}_{3}'=\mathfrak{D}(\mathfrak{D}_{2},\mathfrak{D}_{2}''')\) too is a maximal normal divisor of index \(t\) of \(\mathfrak{D}_{2}\) and \(\mathfrak{D}_{2}/\mathfrak{D}_{3}'\) is isomorphic to \(\mathfrak{D}_{1}/\mathfrak{D}_{2}'''\) and consequently to \(\mathfrak{G}_{\varkappa}/\mathfrak{G}_{\lambda}\).

Nothing stands in the way of continuing the argument. Only observe further that, like \(\mathfrak{D}_{0}=\mathfrak{G}_{\lambda}\), none of the groups \(\mathfrak{D}_{1}\), \(\mathfrak{D}_{2}\), \(\cdots\), \(\mathfrak{D}_{i-1}\) can be a normal divisor of \(\mathfrak{G}_{m}\). For each of these \(\mathfrak{D}\) contains \(\mathfrak{G}_{\nu}\) as a proper divisor. An element \(T\) of \(\mathfrak{D}\) that does not belong to \(\mathfrak{G}_{\nu}\) therefore is missing from at least one of the groups \Go{en-eq-773-1}{(1)}. Let it be missing, say, in \(\mathfrak{G}_{\lambda}^{(k)}\). If we now transform in such a way that the group \(\mathfrak{G}_{\lambda}\) entering into \(\mathfrak{D}\) goes over into \(\mathfrak{G}_{\lambda}^{(k)}\), then \(\mathfrak{D}\) goes over into a conjugate group in which \(T\) does not occur and which is thus indeed different from \(\mathfrak{D}\).

The orders of the groups \(\mathfrak{D}_{i-1}\), \(\mathfrak{D}_{i-2}\), \(\cdots\), \(\mathfrak{D}_{0}\) are \(t\nu\), \(t^{2}\nu\), \(\cdots\), \(t^{i}\nu\), and for the order \(\varkappa\) of \(\mathfrak{G}_{\varkappa}\) we have \(\varkappa=t^{i+1}\nu\). We therefore write the section of the composition series we have constructed, together with the corresponding series of indices, as follows.
\[\EqKey{en-eq-779-7}\left\{\begin{array}{ccccccccccc}\mathfrak{G}_{\varkappa}=\mathfrak{G}_{t^{i+1}\nu}, & & \mathfrak{G}_{t^{i}\nu}, & & \mathfrak{G}_{t^{i-1}\nu}, & & \cdots, & & \mathfrak{G}_{t\nu}, & & \mathfrak{G}_{\nu}\\ & t, & & t, & & t, & & \cdots, & & t. & \end{array}\right.\tag{7}\]
Only \(\mathfrak{G}_{\varkappa}\) and \(\mathfrak{G}_{\nu}\) are normal divisors of \(\mathfrak{G}_{m}\). We can build up the whole composition series from such sections. Let us call those terms of the \NFolio{FR1}{284}series which are still normal divisors of \(\mathfrak{G}_{m}\), and at which therefore the different sections \Go{en-eq-779-7}{(7)} join on to one another, ``principal terms'' and the others ``secondary terms.'' In this way we have arrived at the following fundamental theorem: \emph{We can build up the composition series in such a way that it has a number of principal terms which are normal divisors of \(\mathfrak{G}_{m}\), with secondary terms interposed which are not normal divisors of \(\mathfrak{G}_{m}\). The first two terms \(\mathfrak{G}_{m}\) and \(\mathfrak{G}_{\mu_{1}}\) are of course always principal terms. Between any two consecutive principal terms the series of indices consists entirely of equal numbers \(t\), and the complements \(\overline{\mathfrak{G}}_{t}\) occurring here are all isomorphic. Here \(\mathfrak{G}_{\nu}\) is the intersection of all the groups conjugate in \(\mathfrak{G}_{m}\) to \(\mathfrak{G}_{t^{i}\nu}\). At all events we always pass a principal term of the composition series whenever the value changes in the series of indices.}

\Head{\SecKey{3.1-s8}\HeadMark{3.1-h780}{§ 8. Metacyclic Groups}§ 8. Metacyclic Groups.}
A group \(\mathfrak{G}_{m}\) whose series of indices consists entirely of prime numbers is called a ``\emph{metacyclic group}.'' For groups of this kind we have the following theorem, easily proved by mathematical induction: \emph{A metacyclic group \(\mathfrak{G}_{m}\) always has a commutative normal divisor \(\mathfrak{G}_{\lambda}\) of order \(\lambda>1\).}

If the composition series of \(\mathfrak{G}_{m}\) consists of only two terms \(\mathfrak{G}_{m}\), \(\mathfrak{G}_{1}\), then \(m\) is a prime number, for which we may substitute the letter \(p\). If \(S\) is any element of \(\mathfrak{G}_{p}\) different from \(S_{0}=1\), then by \Go{en-f-FR1-272}{p. 272} the period of \(S\) is a divisor of \(p\) and \(>1\), and is thus itself equal to \(p\). The \(p\) elements \(S\), \(S^{2}\), \(S^{3}\), \(\cdots\), \(S^{p}=S_{0}=1\), all distinct, belong to \(\mathfrak{G}_{p}\) and hence exhaust \(\mathfrak{G}_{p}\), \emph{so that a group of prime order is always a cyclic group.} But from \(S^{a}\cdot S^{b}=S^{b}\cdot S^{a}\) it follows further \emph{that a cyclic group is always commutative.} Thus for a composition series of two terms our theorem is self-evident.

In the case of a metacyclic group with a composition series of three terms \(\mathfrak{G}_{p\cdot q}\), \(\mathfrak{G}_{q}\), \(\mathfrak{G}_{1}\) the theorem is likewise clear. For here \(\mathfrak{G}_{q}\) is a normal divisor of \(\mathfrak{G}_{m}=\mathfrak{G}_{p\cdot q}\), and on the other hand \(\mathfrak{G}_{q}\) as a group of prime order \(q\) is cyclic and hence commutative.

Suppose now we are given any metacyclic group \(\mathfrak{G}_{m}\) with a composition series
\[\mathfrak{G}_{m},\mathfrak{G}_{\mu_{1}},\mathfrak{G}_{\mu_{2}},\cdots,\mathfrak{G}_{1}\tag{1}\]
of \((n+1)\) terms. Let the theorem be already proved for all metacyclic groups in which the number of terms of the composition series is \(\leqq n\). If we can then show that the theorem holds also for \(\mathfrak{G}_{m}\), its general validity follows from our preliminary considerations.

Now \(\mathfrak{G}_{\mu_{1}}\) is a metacyclic group with a composition series of \(n\) terms. Thus \(\mathfrak{G}_{\mu_{1}}\) contains a commutative normal divisor \(\mathfrak{G}_{\nu}\) of order \(\nu>1\). If there are several such divisors, \emph{let} \NFolio{FR1}{285}\emph{\(\mathfrak{G}_{\nu}\) be one of least order.} If \(\mathfrak{G}_{\nu}\) is a normal divisor of \(\mathfrak{G}_{m}\) as well, the theorem is proved for \(\mathfrak{G}_{m}\). Otherwise, exactly as on \Go{en-f-FR1-282}{p. 282}, we find a system of divisors conjugate in \(\mathfrak{G}_{m}\),
\[\EqKey{en-eq-785-2}\mathfrak{G}_{\nu},\mathfrak{G}_{\nu}',\mathfrak{G}_{\nu}'',\cdots\tag{2}\]
all of which are normal divisors in \(\mathfrak{G}_{\mu_{1}}\) and all of which, being isomorphic to one another, are commutative like \(\mathfrak{G}_{\nu}\).

If we now compose the elements of \(\mathfrak{G}_{\nu}\) with those of \(\mathfrak{G}_{\nu}'\) in every possible way, compose the elements so obtained in every way both among themselves and with those of \(\mathfrak{G}_{\nu}\) and \(\mathfrak{G}_{\nu}'\), and go on in this fashion as long as we can still generate new elements by this means, the whole system of elements we have formed gives us a group which we denote symbolically by \(\mathfrak{G}_{\nu}\cdot\mathfrak{G}_{\nu}'\) and call the ``product'' of the two groups \(\mathfrak{G}_{\nu}\), \(\mathfrak{G}_{\nu}'\). Along with \(\mathfrak{G}_{\nu}\) and \(\mathfrak{G}_{\nu}'\), clearly \(\mathfrak{G}_{\nu}\cdot\mathfrak{G}_{\nu}'\) too is a divisor of \(\mathfrak{G}_{\mu_{1}}\). Define the products \(\mathfrak{G}_{\nu}\cdot\mathfrak{G}_{\nu}'\cdot\mathfrak{G}_{\nu}''\), \(\mathfrak{G}_{\nu}\cdot\mathfrak{G}_{\nu}'\cdot\mathfrak{G}_{\nu}''\cdot\mathfrak{G}_{\nu}'''\), \(\cdots\) correspondingly and in particular understand by \(\mathfrak{G}_{\lambda}\) the product
\[\mathfrak{G}_{\lambda}=\mathfrak{G}_{\nu}\cdot\mathfrak{G}_{\nu}'\cdot\mathfrak{G}_{\nu}''\cdots\tag{3}\]
of all the divisors \Go{en-eq-785-2}{(2)} conjugate in \(\mathfrak{G}_{m}\)\Fn{This way of forming groups carries over at once to arbitrary divisors of \(\mathfrak{G}_{m}\). The products of groups we are dealing with here obey the commutative and associative laws without restriction.}. For the order \(\lambda\) of this group we have \(\lambda>\nu>1\). \(\mathfrak{G}_{\lambda}\) is a normal divisor of \(\mathfrak{G}_{m}\). For if we transform by the element \(S\), the groups \Go{en-eq-785-2}{(2)} go over into
\[\EqKey{en-eq-786-4}S\cdot\mathfrak{G}_{\nu}\cdot S^{-1},\quad S\cdot\mathfrak{G}_{\nu}'\cdot S^{-1},\quad S\cdot\mathfrak{G}_{\nu}''\cdot S^{-1},\cdots\tag{4}\]
and \(\mathfrak{G}_{\lambda}\) into the product of the groups \Go{en-eq-786-4}{(4)}. But apart from their order these groups are again the groups \Go{en-eq-785-2}{(2)}, and so their product is again \(\mathfrak{G}_{\lambda}\). Thus \(S\) transforms \(\mathfrak{G}_{\lambda}\) into itself and this group is therefore a normal divisor of \(\mathfrak{G}_{m}\).

Finally we can show that \(\mathfrak{G}_{\lambda}\) is commutative. To begin with it is certain that any two elements belonging to the same group \Go{en-eq-785-2}{(2)} commute, since each of these groups is commutative. Next let \(S\) and \(S'\) be two elements from different groups \Go{en-eq-785-2}{(2)}, say from \(\mathfrak{G}_{\nu}\) and \(\mathfrak{G}_{\nu}'\). From them we form the element
\[\EqKey{en-eq-787-5}T=S\cdot S'\cdot S^{-1}\cdot S'^{-1}\tag{5}\]
which we can put in the two forms
\[\EqKey{en-eq-787-6}T=(S\cdot S'\cdot S^{-1})\cdot S'^{-1},\quad T=S\cdot(S'\cdot S^{-1}\cdot S'^{-1}).\tag{6}\]
Now \(\mathfrak{G}_{\nu}'\) is a normal divisor of \(\mathfrak{G}_{\mu_{1}}\) and \(S\) belongs to \(\mathfrak{G}_{\nu}\) and hence to \(\mathfrak{G}_{\mu_{1}}\). Accordingly \(S\cdot S'\cdot S^{-1}\) belongs to \(\mathfrak{G}_{\nu}'\). Since the same holds for \(S'^{-1}\), it follows from the first equation \Go{en-eq-787-6}{(6)} that \(T\) too belongs to \(\mathfrak{G}_{\nu}'\). In just the same way it follows from the second equation \Go{en-eq-787-6}{(6)} that \(T\) belongs to \(\mathfrak{G}_{\nu}\). Thus \(T\) is an element of the intersection \(\mathfrak{D}(\mathfrak{G}_{\nu},\mathfrak{G}_{\nu}')\). Now since both \(\mathfrak{G}_{\nu}\) and \(\mathfrak{G}_{\nu}'\) are normal divisors of \(\mathfrak{G}_{\mu_{1}}\), \(\mathfrak{D}(\mathfrak{G}_{\nu},\mathfrak{G}_{\nu}')\) is \NFolio{FR1}{286}one too. Moreover it is again commutative like \(\mathfrak{G}_{\nu}\) and \(\mathfrak{G}_{\nu}'\) and, since \(\mathfrak{G}_{\nu}\) and \(\mathfrak{G}_{\nu}'\) are unequal, has order \(<\nu\). But \(\mathfrak{G}_{\nu}\) was to be a commutative normal divisor of \(\mathfrak{G}_{\mu_{1}}\) of the least order exceeding 1, so that \(\mathfrak{D}(\mathfrak{G}_{\nu},\mathfrak{G}_{\nu}')\) is necessarily \(\mathfrak{G}_{1}\) and hence \(T\) the identity element. Then, however, \Go{en-eq-787-5}{(5)} gives
\[S\cdot S'=S'\cdot S\]
so that two elements from different groups \Go{en-eq-785-2}{(2)} commute as well. That any two elements of \(\mathfrak{G}_{\lambda}\) commute now follows simply from the fact that we can write each of these elements as a symbolic product of elements of the groups \Go{en-eq-785-2}{(2)}. This proves the theorem.

Let us add the following theorem: \emph{In a metacyclic group \(\mathfrak{G}_{m}\) the complement \(\overline{\mathfrak{G}}_{t}\) belonging to two consecutive terms \(\mathfrak{G}_{\mu t}\) and \(\mathfrak{G}_{\mu}\), being a group of prime order \(t\), is cyclic and hence commutative.} We can also put the matter this way: \emph{If \(V\) is an element of \(\mathfrak{G}_{\mu t}\) that does not yet belong to \(\mathfrak{G}_{\mu}\), then \(V^{t}\) is the lowest power of \(V\) belonging to \(\mathfrak{G}_{\mu}\).} For if to begin with we call \(V^{s}\) the lowest power of \(V\) occurring in \(\mathfrak{G}_{\mu}\), then
\[\EqKey{en-eq-788-7}\mathfrak{G}_{\mu},\quad V\cdot\mathfrak{G}_{\mu},\quad V^{2}\cdot\mathfrak{G}_{\mu},\quad \cdots,\quad V^{s-1}\cdot\mathfrak{G}_{\mu}\tag{7}\]
are all distinct cosets, since \(V^{a}\cdot\mathfrak{G}_{\mu}\) and \(V^{b}\cdot\mathfrak{G}_{\mu}\) with \(b>a\) can have no element in common. Indeed from \(V^{a}\cdot T=V^{b}\cdot T'\) with elements \(T\), \(T'\) of \(\mathfrak{G}_{\mu}\) we should at once get \(V^{b-a}=T\cdot T'^{-1}\), whereas \(V^{b-a}\) does not belong to the group \(\mathfrak{G}_{\mu}\). If we now take the \(s\) cosets \Go{en-eq-788-7}{(7)} once more as elements \(\overline{V}_{0}\), \(\overline{V}_{1}\), \(\overline{V}_{2}\), \(\cdots\), \(\overline{V}_{s-1}\), it follows at once from \(\mathfrak{G}_{\mu}\cdot V=V\cdot\mathfrak{G}_{\mu}\) that \(\overline{V}_{a}=\overline{V}_{1}^{a}\), while \(\overline{V}_{1}^{s}=1\). Thus the elements \(\overline{V}_{0}\), \(\overline{V}_{1}\), \(\overline{V}_{2}=\overline{V}_{1}^{2}\), \(\cdots\), \(\overline{V}_{s-1}=\overline{V}_{1}^{s-1}\) corresponding to the cosets \Go{en-eq-788-7}{(7)} form a cyclic group \(\overline{\mathfrak{G}}_{s}\). But since \(\overline{\mathfrak{G}}_{s}\) must be contained in \(\overline{\mathfrak{G}}_{t}\) and \(t\) is a prime number, we have \(s=t\), which proves the last theorem.

Now let \(\mathfrak{G}_{m}\) in particular be a commutative or Abelian group. For such a group we have first the following theorem: \emph{Every divisor of an Abelian group \(\mathfrak{G}_{m}\) is a normal divisor.} This follows at once from the fact that the elements of \(\mathfrak{G}_{m}\) commute with one another. If we have two consecutive terms \(\mathfrak{G}_{\mu t}\) and \(\mathfrak{G}_{\mu}\) in the composition series of the Abelian group \(\mathfrak{G}_{m}\), then the complement \(\overline{\mathfrak{G}}_{t}\) of \(\mathfrak{G}_{\mu}\) in \(\mathfrak{G}_{\mu t}\) is again an Abelian group, as is easy to see from the definition of \(\overline{\mathfrak{G}}_{t}\). If \(\overline{\mathfrak{G}}_{t}\) contains a proper divisor distinct from \(\mathfrak{G}_{1}\), this divisor is normal and thus by the last theorem of \Go{en-3.1-s5}{§ 5} (\Go{en-f-FR1-278}{p. 278}) there corresponds to it a proper normal divisor of \(\mathfrak{G}_{\mu t}\) which in its turn contains \(\mathfrak{G}_{\mu}\) as a proper divisor. Then \(\mathfrak{G}_{\mu}\) would not be a maximal normal divisor of \(\mathfrak{G}_{\mu t}\). Thus \(\overline{\mathfrak{G}}_{t}\) has no proper divisor distinct from \(\mathfrak{G}_{1}\). The period of every element of \(\overline{\mathfrak{G}}_{t}\) different from the identity must therefore equal \(t\), since otherwise \(\overline{\mathfrak{G}}_{t}\) would have a proper cyclic divisor. If \(S\) is such an element and \(t\) a composite number \(t=\sigma\cdot\tau\), then \NFolio{FR1}{287}\(S^{\sigma}\) would have the period \(\tau<t\), which would be inadmissible. Thus \(t\) is a prime number and we have the following theorem: \emph{Every Abelian group is metacyclic.}

Thus the series of indices of an Abelian group consists entirely of prime numbers \(p_{1}\), \(p_{2}\), \(\cdots\), \(p_{n}\), and equations \Go{en-eq-766-4}{(4)}, \Go{en-f-FR1-279}{p. 279}, then give for the order \(m\) of the Abelian group
\[m=p_{1}\cdot p_{2}\cdots p_{n}.\tag{8}\]
Let \(p\) be one of these numbers and let \(\mathfrak{G}_{\mu p}\) and \(\mathfrak{G}_{\mu}\) be the two corresponding terms of the composition series. We then write the cosets of \(\mathfrak{G}_{\mu}\) as a divisor of \(\mathfrak{G}_{\mu p}\) as in \Go{en-eq-788-7}{(7)},
\[\mathfrak{G}_{\mu},\quad V\cdot\mathfrak{G}_{\mu},\quad V^{2}\cdot\mathfrak{G}_{\mu},\quad \cdots,\quad V^{p-1}\cdot\mathfrak{G}_{\mu}\]
where by \(V\) we understand an element belonging to \(\mathfrak{G}_{\mu p}\) but not to \(\mathfrak{G}_{\mu}\). Now \(V^{a}\) belongs to the coset \(V^{a_{0}}\cdot\mathfrak{G}_{\mu}\) if \(a_{0}\) is the least nonnegative number congruent to \(a\) \(\mkern-8mu\mon{p}\). Thus if \(V^{a}\) is to equal 1 and hence belong to \(\mathfrak{G}_{\mu}\), \(a\) must be a multiple of \(p\). Accordingly we put the period of \(V\) equal to \(p\cdot\alpha\). We then have in \(V^{\alpha}\) an element of period \(p\), so that the following theorem holds: \emph{If the order \(m\) of an Abelian group \(\mathfrak{G}_{m}\) contains the prime number \(p\) as a factor, there is in \(\mathfrak{G}_{m}\) at least one cyclic subgroup \(\mathfrak{G}_{p}\) of order \(p\).}

We can generalize this theorem. By \Go{en-f-FR1-281}{p. 281} we can choose a composition series of the Abelian group \(\mathfrak{G}_{m}\) in such a way that any given \(\mathfrak{G}_{p}\) contained in \(\mathfrak{G}_{m}\) (which like all divisors of \(\mathfrak{G}_{m}\) is a normal divisor) occurs in the series. Being a simple group, \(\mathfrak{G}_{p}\) is the next to last term of the series, the one preceding \(\mathfrak{G}_{1}\). The group \(\overline{\mathfrak{G}}_{m\cdot p^{-1}}=\mathfrak{G}_{m}/\mathfrak{G}_{p}\) is commutative too and so, if \(m\cdot p^{-1}\) is still divisible by \(p\), it again contains a \(\overline{\mathfrak{G}}_{p}\) to which by the last theorem of \Go{en-3.1-s5}{§ 5} there corresponds a normal divisor \(\mathfrak{G}_{p^{2}}\) of \(\mathfrak{G}_{m}\). Since \(\overline{\mathfrak{G}}_{p}\) is simple we can take \(\mathfrak{G}_{p^{2}}\) into the composition series as the third term from the end. In the same way we can go on as long as the orders \(m\cdot p^{-2}\), \(m\cdot p^{-3}\), \(\cdots\) of the complements still contain the prime factor \(p\). We thus have the following theorem: \emph{If the order \(m\) of an Abelian group \(\mathfrak{G}_{m}\) is divisible by the prime power \(p^{\nu}\), there occurs in \(\mathfrak{G}_{m}\) a divisor \(\mathfrak{G}_{p^{\nu}}\) of order \(p^{\nu}\).}

\Head{\SecKey{3.1-s9}\HeadMark{3.1-h792}{§ 9. Classes of Elements and Divisors of a Group G\_m}§ 9. Classes of Elements and Divisors of a Group \(\mathfrak{G}_{m}\).}
If the element \(S_{1}\) of a given group \(\mathfrak{G}_{m}\) commutes with each of the two elements \(U_{1}\) and \(U_{2}\), so that both \(U_{1}\) and \(U_{2}\) transform \(S_{1}\) into itself,
\[\EqKey{en-eq-793-1}U_{1}\cdot S_{1}\cdot U_{1}^{-1}=S_{1},\quad U_{2}\cdot S_{1}\cdot U_{2}^{-1}=S_{1}\tag{1}\]
then \(U_{2}\cdot U_{1}\) too transforms \(S_{1}\) into itself. For from \Go{en-eq-793-1}{(1)} we get
\[(U_{2}\cdot U_{1})\cdot S_{1}\cdot(U_{2}\cdot U_{1})^{-1}=U_{2}\cdot(U_{1}\cdot S_{1}\cdot U_{1}^{-1})\cdot U_{2}^{-1}=U_{2}\cdot S_{1}\cdot U_{2}^{-1}=S_{1}.\tag{2}\]
\emph{Accordingly all the elements \(U_{0}=1\), \(U_{1}\), \(U_{2}\), \(\cdots\), \(U_{\mu-1}\) of \(\mathfrak{G}_{m}\) that commute with \(S_{1}\) and so transform \(S_{1}\) into itself form a divisor \(\mathfrak{G}_{\mu}\) of \(\mathfrak{G}_{m}\).}

\NFolio{FR1}{288}Put \(m\cdot\mu^{-1}=\tau\) and form the system of cosets belonging to \(\mathfrak{G}_{\mu}\),
\[\EqKey{en-eq-794-3}\mathfrak{G}_{\mu}=V_{0}\cdot\mathfrak{G}_{\mu},\quad V_{1}\cdot\mathfrak{G}_{\mu},\quad V_{2}\cdot\mathfrak{G}_{\mu},\quad \cdots,\quad V_{\tau-1}\cdot\mathfrak{G}_{\mu}.\tag{3}\]
The elements of the coset \(V_{a}\cdot\mathfrak{G}_{\mu}\) all transform \(S_{1}\) into the same element \(V_{a}\cdot S_{1}\cdot V_{a}^{-1}\). If \(V\) is any element of \(\mathfrak{G}_{m}\) and we are to have \(V_{a}\cdot S_{1}\cdot V_{a}^{-1}=V\cdot S_{1}\cdot V^{-1}\), it follows that
\[\begin{gathered}(V_{a}^{-1}\cdot V)\cdot S_{1}\cdot(V_{a}^{-1}\cdot V)^{-1}=V_{a}^{-1}\cdot(V\cdot S_{1}\cdot V^{-1})\cdot V_{a}\\ =V_{a}^{-1}\cdot(V_{a}\cdot S_{1}\cdot V_{a}^{-1})\cdot V_{a}=S_{1},\end{gathered}\]
so that \(V_{a}^{-1}\cdot V\) belongs to \(\mathfrak{G}_{\mu}\) and hence \(V\) to \(V_{a}\cdot\mathfrak{G}_{\mu}\). Thus \(S_{1}\) is one of \(\tau=m\cdot\mu^{-1}\) distinct conjugate elements \(S_{1}\), \(S_{2}\), \(\cdots\), \(S_{\tau}\) which we collect into a ``\emph{class}'' of elements. We call the number \(\tau\) the ``\emph{degree}'' of the class. Let us record the following theorem: \emph{We collect the elements of \(\mathfrak{G}_{m}\) into classes of conjugate elements, the degree of the class, that is, the number \(\tau\) of elements in the class, being a divisor of \(m\).}

If \(\tau=1\), that is, if \(S_{1}\) commutes with all the elements of \(\mathfrak{G}_{m}\), we call \(S_{1}\) an ``\emph{isolated element}.'' It then forms a class of degree 1 all by itself. The group \(\mathfrak{G}_{\mu}\) just considered is the largest divisor of \(\mathfrak{G}_{m}\) in which \(S_{1}\) is an isolated element. From \(U_{1}\cdot S_{1}=S_{1}\cdot U_{1}\) it follows easily that
\[(V_{a}\cdot U_{1}\cdot V_{a}^{-1})\cdot(V_{a}\cdot S_{1}\cdot V_{a}^{-1})=(V_{a}\cdot S_{1}\cdot V_{a}^{-1})\cdot(V_{a}\cdot U_{1}\cdot V_{a}^{-1}).\]
Thus the elements commuting with \(V_{a}\cdot S_{1}\cdot V_{a}^{-1}\) form the group \(V_{a}\cdot\mathfrak{G}_{\mu}\cdot V_{a}^{-1}\) conjugate to \(\mathfrak{G}_{\mu}\). \emph{Each element \(S\) of the class \(S_{1}\), \(S_{2}\), \(\cdots\), \(S_{\tau}\) is an isolated element in a largest divisor \(\mathfrak{G}_{\mu}\) of \(\mathfrak{G}_{m}\) of order \(\mu=m\cdot\tau^{-1}\). The groups \(\mathfrak{G}_{\mu}\) belonging to \(S_{1}\), \(S_{2}\), \(\cdots\), \(S_{\tau}\), each of which contains the corresponding \(S\), are conjugate in \(\mathfrak{G}_{m}\), though they need by no means all be distinct.}

An Abelian group consists entirely of isolated elements. On the other hand in every group \(\mathfrak{G}_{m}\) the identity element is an isolated element. If \(T_{1}\) and \(T_{2}\) are isolated elements of \(\mathfrak{G}_{m}\), we have for any element \(V\) of \(\mathfrak{G}_{m}\)
\[V\cdot(T_{1}\cdot T_{2})\cdot V^{-1}=(V\cdot T_{1}\cdot V^{-1})\cdot(V\cdot T_{2}\cdot V^{-1})=T_{1}\cdot T_{2}\]
so that \(T_{1}\cdot T_{2}\) too is an isolated element. Since \(T_{2}\cdot T_{1}=T_{1}\cdot T_{2}\) and each isolated element is conjugate only to itself, we have the following theorem: \emph{All the isolated elements of \(\mathfrak{G}_{m}\) form a commutative normal divisor \(\mathfrak{G}_{\varkappa}\) of \(\mathfrak{G}_{m}\).}

We can generalize part of the preceding discussion as follows. If the divisor \(\mathfrak{G}_{\lambda}\) of \(\mathfrak{G}_{m}\) is permutable with the elements \(U_{1}\) and \(U_{2}\), so that \(U_{1}\) and \(U_{2}\) transform \(\mathfrak{G}_{\lambda}\) into itself,
\[U_{1}\cdot\mathfrak{G}_{\lambda}\cdot U_{1}^{-1}=\mathfrak{G}_{\lambda},\quad U_{2}\cdot\mathfrak{G}_{\lambda}\cdot U_{2}^{-1}=\mathfrak{G}_{\lambda}\tag{4}\]
it follows that
\[(U_{2}\cdot U_{1})\cdot\mathfrak{G}_{\lambda}\cdot(U_{2}\cdot U_{1})^{-1}=U_{2}\cdot(U_{1}\cdot\mathfrak{G}_{\lambda}\cdot U_{1}^{-1})\cdot U_{2}^{-1}=U_{2}\cdot\mathfrak{G}_{\lambda}\cdot U_{2}^{-1}=\mathfrak{G}_{\lambda}\]
\NFolio{FR1}{289}\emph{Accordingly all the elements \(U\) permutable with \(\mathfrak{G}_{\lambda}\) again form a group \(\mathfrak{G}_{\mu}\) whose order \(\mu\) is thus a multiple \(\mu=\varkappa\cdot\lambda\) of \(\lambda\) and which contains \(\mathfrak{G}_{\lambda}\) as a normal divisor.} For this reason we also call the divisor \(\mathfrak{G}_{\mu}\) the ``\emph{normalizer}'' of the divisor \(\mathfrak{G}_{\lambda}\). Here \(\mathfrak{G}_{\mu}\) is the largest divisor of \(\mathfrak{G}_{m}\) in which \(\mathfrak{G}_{\lambda}\) is a normal divisor.

It is just as easy to carry over the further argument we based on the cosets \Go{en-eq-794-3}{(3)}. The elements of \(\mathfrak{G}_{m}\) taken all together transform \(\mathfrak{G}_{\lambda}\) into a total of \(\tau=m\cdot\mu^{-1}\) distinct conjugate divisors
\[\EqKey{en-eq-798-5}\mathfrak{G}_{\lambda},V_{1}\cdot\mathfrak{G}_{\lambda}\cdot V_{1}^{-1},V_{2}\cdot\mathfrak{G}_{\lambda}\cdot V_{2}^{-1},\cdots,V_{\tau-1}\cdot\mathfrak{G}_{\lambda}\cdot V_{\tau-1}^{-1}\tag{5}\]
which we collect into a ``\emph{class}'' of ``\emph{degree}'' \(\tau\) of conjugate divisors of order \(\lambda\). \emph{Each of these groups is a normal divisor in a largest group \(\mathfrak{G}_{\mu}\), where the \(\mathfrak{G}_{\mu}\) corresponding to the \(\tau\) groups} \Go{en-eq-798-5}{(5)} \emph{are themselves conjugate divisors of \(\mathfrak{G}_{m}\), though incidentally they need by no means all be distinct.}

All these theorems are valuable and widely used aids in finding the divisors of a given group \(\mathfrak{G}_{m}\).

\Head{\SecKey{3.1-s10}\HeadMark{3.1-h800}{§ 10. The Commutator Group of a Group G\_m}§ 10. The Commutator Group of a Group \(\mathfrak{G}_{m}\).}
In a paper by \Sp{Dedekind}\Fn{``Über Gruppen, deren sämtliche Teiler Normalteiler sind,'' Mathem. Ann., vol. 48 (1896). These groups include all Abelian groups. Following Dedekind we call a noncommutative group all of whose divisors are normal divisors a ``Hamiltonian group.''} we find the following way of forming a group, important for arithmetical purposes. If \(S_{1}\) and \(S_{2}\) are any two elements of a given group \(\mathfrak{G}_{m}\), we call the element
\[\EqKey{en-eq-801-1}S_{1}^{-1}\cdot S_{2}^{-1}\cdot S_{1}\cdot S_{2}=T\tag{1}\]
the ``\emph{commutator}'' of the elements \(S_{1}\), \(S_{2}\), because the product \((S_{2}\cdot S_{1})\cdot T\) of \(S_{2}\cdot S_{1}\) and \(T\) gives the product \(S_{1}\cdot S_{2}\). It follows from \Go{en-eq-801-1}{(1)} that
\[S_{2}^{-1}\cdot S_{1}^{-1}\cdot S_{2}\cdot S_{1}=T^{-1}.\]
Thus along with \(T\) its inverse \(T^{-1}\) too is a commutator, namely that of \(S_{2}\), \(S_{1}\). For any two elements \(S\) and \(V\) of \(\mathfrak{G}_{m}\) we have
\[(V\cdot S\cdot V^{-1})^{-1}=V\cdot S^{-1}\cdot V^{-1}.\]
Thus from \Go{en-eq-801-1}{(1)} we easily deduce
\[(V\cdot S_{1}\cdot V^{-1})^{-1}\cdot(V\cdot S_{2}\cdot V^{-1})^{-1}\cdot(V\cdot S_{1}\cdot V^{-1})\cdot(V\cdot S_{2}\cdot V^{-1})=V\cdot T\cdot V^{-1}.\]
Hence if \(T\) is a commutator, so is every element conjugate to \(T\).

An Abelian group contains only the one commutator \(T_{0}=1\). A noncommutative group \(\mathfrak{G}_{m}\), however, contains several commutators, among which the identity element always occurs. We get the latter, for example, for \(S_{1}=S_{2}\). If \(\mathfrak{G}_{m}\) is noncommutative, let \(T_{1}\), \(T_{2}\), \(\cdots\), \(T_{k}\) be the commutators in \(\mathfrak{G}_{m}\) different from the identity element. The \NFolio{FR1}{290}divisor \(\mathfrak{G}_{\mu}\) of least order \(\mu\) containing all the commutators is called the ``\emph{commutator group}'' of \(\mathfrak{G}_{m}\). We can generate this group \(\mathfrak{G}_{\mu}\) by composing \(T_{1}\), \(T_{2}\), \(\cdots\), \(T_{k}\) repeatedly with one another in all possible ways. In this sense we call the \(T_{1}\), \(T_{2}\), \(\cdots\), \(T_{k}\) the ``\emph{generators}'' of \(\mathfrak{G}_{\mu}\). Of course we need go on forming symbolic products of the \(T_{1}\), \(T_{2}\), \(\cdots\), \(T_{k}\) only as long as we still get new elements for \(\mathfrak{G}_{\mu}\). If we have gone as far as products of \(\nu\) factors and have gained at least one new element every time we increased the number of factors by 1, we have so far found, counting the identity element and the \(k\) elements \(T_{1}\), \(T_{2}\), \(\cdots\), \(T_{k}\), at least \((k+\nu)\) distinct elements of \(\mathfrak{G}_{\mu}\), so that \(k+\nu\leqq\mu\). But if the products of \((\nu+1)\) factors then give no further elements of \(\mathfrak{G}_{\mu}\), that is, if we can already write all these products as products of fewer factors, we have exhausted \(\mathfrak{G}_{\mu}\). For we can also write all products of \((\nu+2)\), \((\nu+3)\), \(\cdots\) factors as products of fewer factors. We can record the following theorem, which plainly holds quite generally: \emph{If \(k\) elements \(T_{1}\), \(T_{2}\), \(\cdots\), \(T_{k}\) generate a finite group \(\mathfrak{G}_{\mu}\) of order \(\mu\), then each element of \(\mathfrak{G}_{\mu}\) can be written as a symbolic product of at most \((\mu-k)\) factors.}

We now have the following theorem on the commutator group: \emph{The commutator group \(\mathfrak{G}_{\mu}\) is a normal divisor of the whole group \(\mathfrak{G}_{m}\), and the complement \(\mathfrak{G}_{m}/\mathfrak{G}_{\mu}\) is an Abelian group.} For if we can write the element \(S\) of \(\mathfrak{G}_{\mu}\) as a product of commutators in the form
\[S=T'\cdot T''\cdots T^{(\lambda)}\]
then for any element \(V\) of \(\mathfrak{G}_{m}\) we have
\[V\cdot S\cdot V^{-1}=(V\cdot T'\cdot V^{-1})\cdot(V\cdot T''\cdot V^{-1})\cdots(V\cdot T^{(\lambda)}\cdot V^{-1}).\]
The expressions in parentheses on the right are again commutators, so that \(V\cdot S\cdot V^{-1}\) too belongs to \(\mathfrak{G}_{\mu}\) and thus \(\mathfrak{G}_{\mu}\) is a normal divisor of \(\mathfrak{G}_{m}\). But if \(V_{a}\cdot\mathfrak{G}_{\mu}\) and \(V_{b}\cdot\mathfrak{G}_{\mu}\) are two cosets of \(\mathfrak{G}_{\mu}\), we have, since \(\mathfrak{G}_{\mu}\) is a normal divisor,
\[\mathfrak{G}_{\mu}\cdot V_{b}=V_{b}\cdot\mathfrak{G}_{\mu}\text{ and }\mathfrak{G}_{\mu}\cdot V_{a}=V_{a}\cdot\mathfrak{G}_{\mu}.\]
Thus for the composition of the ``elements'' \(V_{a}\cdot\mathfrak{G}_{\mu}\) and \(V_{b}\cdot\mathfrak{G}_{\mu}\) of \(\mathfrak{G}_{m}/\mathfrak{G}_{\mu}\) we have the equations
\[\begin{gathered}(V_{b}\cdot\mathfrak{G}_{\mu})\cdot(V_{a}\cdot\mathfrak{G}_{\mu})=(V_{b}\cdot V_{a})\cdot\mathfrak{G}_{\mu},\\ (V_{a}\cdot\mathfrak{G}_{\mu})\cdot(V_{b}\cdot\mathfrak{G}_{\mu})=(V_{a}\cdot V_{b})\cdot\mathfrak{G}_{\mu}=V_{b}\cdot V_{a}\cdot T\cdot\mathfrak{G}_{\mu}=(V_{b}\cdot V_{a})\cdot\mathfrak{G}_{\mu},\end{gathered}\]
where \(T\) is the commutator of \(V_{a}\), \(V_{b}\), which belongs to \(\mathfrak{G}_{\mu}\) and hence gives \(T\cdot\mathfrak{G}_{\mu}=\mathfrak{G}_{\mu}\). Accordingly we have
\[(V_{b}\cdot\mathfrak{G}_{\mu})\cdot(V_{a}\cdot\mathfrak{G}_{\mu})=(V_{a}\cdot\mathfrak{G}_{\mu})\cdot(V_{b}\cdot\mathfrak{G}_{\mu})\]
so that \(\mathfrak{G}_{m}/\mathfrak{G}_{\mu}\) is commutative.

We have the following further theorem: \emph{If \(\mathfrak{G}_{\varkappa}\) is any normal divisor of \(\mathfrak{G}_{m}\), then the complement \(\mathfrak{G}_{m}/\mathfrak{G}_{\varkappa}\) is commutative if and only if the commutator group is a divisor of \(\mathfrak{G}_{\varkappa}\).} For if the commutator group \(\mathfrak{G}_{\mu}\) is a \NFolio{FR1}{291}divisor of \(\mathfrak{G}_{\varkappa}\), then by \Go{en-f-FR1-276}{pp. 276} ff. the complement \(\mathfrak{G}_{m}/\mathfrak{G}_{\varkappa}\) is a divisor of the Abelian group \(\mathfrak{G}_{m}/\mathfrak{G}_{\mu}\) and hence is itself an Abelian group. If on the other hand \(V_{a}\cdot\mathfrak{G}_{\varkappa}\) and \(V_{b}\cdot\mathfrak{G}_{\varkappa}\) are two cosets of \(\mathfrak{G}_{\varkappa}\) and \(\mathfrak{G}_{m}/\mathfrak{G}_{\varkappa}\) is commutative, then
\[\begin{aligned}(V_{b}\cdot V_{a})\cdot\mathfrak{G}_{\varkappa}&=(V_{b}\cdot\mathfrak{G}_{\varkappa})\cdot(V_{a}\cdot\mathfrak{G}_{\varkappa})=(V_{a}\cdot\mathfrak{G}_{\varkappa})\cdot(V_{b}\cdot\mathfrak{G}_{\varkappa})\\ &=(V_{a}\cdot V_{b})\cdot\mathfrak{G}_{\varkappa}=(V_{b}\cdot V_{a})\cdot T\cdot\mathfrak{G}_{\varkappa},\end{aligned}\]
where \(T\) is the commutator of the two elements \(V_{a}\), \(V_{b}\) which we may choose arbitrarily. Thus \(T\cdot\mathfrak{G}_{\varkappa}=\mathfrak{G}_{\varkappa}\), so that indeed every commutator and with it \(\mathfrak{G}_{\mu}\) belongs to \(\mathfrak{G}_{\varkappa}\).

In the case of an Abelian group \(\mathfrak{G}_{m}\), where \(\mathfrak{G}_{\mu}=\mathfrak{G}_{1}\), the theorems we have stated are self-evident. If a ``simple'' group \(\mathfrak{G}_{m}\) is to be commutative, it is a cyclic group of prime order (cf. \Go{en-f-FR1-287}{p. 287}). Apart from this case, in every simple group \(\mathfrak{G}_{m}\) the commutator group is identical with the whole group, for there are no normal divisors different from \(\mathfrak{G}_{m}\) and \(\mathfrak{G}_{1}\).

\Head{\SecKey{3.1-s11}\HeadMark{3.1-h806}{§ 11. Sylow’s Theorems}§ 11. Sylow's Theorems.}
We can now prove in general the theorem stated for Abelian groups at the end of \Go{en-3.1-s8}{§ 8} (\Go{en-f-FR1-287}{p. 287}): \emph{If the order \(m\) of a group \(\mathfrak{G}_{m}\) is divisible by the prime power \(p^{\nu}\), then \(\mathfrak{G}_{m}\) has a divisor \(\mathfrak{G}_{p^{\nu}}\) of order \(p^{\nu}\)}\Fn{The theorems of this section are named after \Sp{Sylow}. Cf. his paper ``Théorèmes sur les groupes de substitutions,''\Qm{29} Math. Ann., vol. 5 (1872).}\Qt{29}{``Theorems on permutation groups''}. In the case of a prime \(m=p\) the theorem is self-evident. If \(m=p^{2}\) is the square of a prime \(p\), then either an element \(S\) different from 1 has period \(p^{2}\), in which case \(S^{p}\) generates a divisor \(\mathfrak{G}_{p}\), or \(S\) itself generates a cyclic \(\mathfrak{G}_{p}\). Thus the theorem is clear in this case too. In any event it holds for the orders \(m=2\), 3, 4, 5.

We prove the theorem for an arbitrary group \(\mathfrak{G}_{m}\) by mathematical induction, assuming that it has already been proved for all groups of order \(<m\). First, if the order \(\varkappa\) of the group \(\mathfrak{G}_{\varkappa}\) of isolated elements (cf. \Go{en-f-FR1-288}{p. 288}) is divisible by \(p\), then since \(\mathfrak{G}_{\varkappa}\) is commutative it contains a divisor \(\mathfrak{G}_{p}\), which we take to be generated by the element \(S\). Since \(S\) is an isolated element of \(\mathfrak{G}_{m}\), \(\mathfrak{G}_{p}\) is a normal divisor of \(\mathfrak{G}_{m}\). The complement \(\mathfrak{G}_{m}/\mathfrak{G}_{p}\) has order \(m\cdot p^{-1}\), which is certainly still divisible by \(p^{\nu-1}\). Thus by hypothesis \(\mathfrak{G}_{m}/\mathfrak{G}_{p}\) has a divisor of order \(p^{\nu-1}\), to which by the last theorem of \Go{en-3.1-s5}{§ 5} (\Go{en-f-FR1-278}{p. 278}) there corresponds a ``greatest'' divisor of order \(p^{\nu}\) in \(\mathfrak{G}_{m}\). This proves the theorem in this case.

Second, if the order \(\varkappa\) of the group of isolated elements is coprime to \(p\), list after the \(\varkappa\) isolated elements of \(\mathfrak{G}_{m}\) the distinct classes of the remaining elements (cf. \Go{en-f-FR1-288}{p. 288}), containing \(\tau\), \(\tau'\), \(\tau''\), \(\cdots\) elements, respectively. Then
\[m=\varkappa+\tau+\tau'+\tau''+\cdots.\]
\NFolio{FR1}{292}Since \(\varkappa\) is now coprime to \(p\) and \(m\) is divisible by \(p\), at least one of the numbers \(\tau\), say the first, is coprime to \(p\) as well. If \(S\) is one of the \(\tau\) elements of the class in question, then by \Go{en-f-FR1-288}{p. 288} \(S\) is an isolated element in a largest divisor \(\mathfrak{G}_{\mu}\) of order \(\mu=m\cdot\tau^{-1}\), which is divisible by \(p^{\nu}\). Since \(\mu<m\), the induction hypothesis says that \(\mathfrak{G}_{\mu}\) contains a divisor \(\mathfrak{G}_{p^{\nu}}\), which is then contained in \(\mathfrak{G}_{m}\) too. Thus the theorem holds even when \(\varkappa\) is not divisible by \(p\).

Now let \(p^{\nu}\) be the greatest power of the prime \(p\) that divides \(m\). Then \(\mathfrak{G}_{m}\) has a divisor \(\mathfrak{G}_{p^{\nu}}\) of order \(p^{\nu}\). By \Go{en-f-FR1-289}{p. 289} this group \(\mathfrak{G}_{p^{\nu}}\) is a normal divisor of a group \(\mathfrak{G}_{\mu}\) of order \(\mu=t\cdot p^{\nu}\), which in turn is a divisor of index \(\tau=m\cdot\mu^{-1}\) of \(\mathfrak{G}_{m}\). If we form for \(\mathfrak{G}_{\mu}\) a system of cosets
\[\EqKey{en-eq-810-1}\mathfrak{G}_{\mu},\mathfrak{G}_{\mu}\cdot U_{1},\mathfrak{G}_{\mu}\cdot U_{2},\cdots,\mathfrak{G}_{\mu}\cdot U_{\tau-1}\tag{1}\]
then \(\mathfrak{G}_{p^{\nu}}\) is one of the \(\tau\) conjugate divisors of order \(p^{\nu}\) forming a class,
\[\begin{gathered}\mathfrak{G}_{p^{\nu}},\quad U_{1}^{-1}\cdot\mathfrak{G}_{p^{\nu}}\cdot U_{1}=\mathfrak{G}_{p^{\nu}}',\quad U_{2}^{-1}\cdot\mathfrak{G}_{p^{\nu}}\cdot U_{2}=\mathfrak{G}_{p^{\nu}}'',\cdots,\\ U_{\tau-1}^{-1}\cdot\mathfrak{G}_{p^{\nu}}\cdot U_{\tau-1}=\mathfrak{G}_{p^{\nu}}^{(\tau-1)}.\end{gathered}\tag{2}\]
The largest groups in which these are normal divisors are respectively
\[\EqKey{en-eq-810-3}\begin{gathered}\mathfrak{G}_{\mu},\quad U_{1}^{-1}\cdot\mathfrak{G}_{\mu}\cdot U_{1}=\mathfrak{G}_{\mu}',\quad U_{2}^{-1}\cdot\mathfrak{G}_{\mu}\cdot U_{2}=\mathfrak{G}_{\mu}'',\cdots,\\ U_{\tau-1}^{-1}\cdot\mathfrak{G}_{\mu}\cdot U_{\tau-1}=\mathfrak{G}_{\mu}^{(\tau-1)}.\end{gathered}\tag{3}\]

Let \(S\) be an element of \(\mathfrak{G}_{\mu}\) that is not already in \(\mathfrak{G}_{p^{\nu}}\), and let \(S^{\lambda}\) be the lowest power of \(S\) that occurs in \(\mathfrak{G}_{p^{\nu}}\). Then the systems of \(p^{\nu}\) elements each that we denote by the symbolic products \(\mathfrak{G}_{p^{\nu}}\), \(S\cdot\mathfrak{G}_{p^{\nu}}\), \(S^{2}\cdot\mathfrak{G}_{p^{\nu}}\), \(\cdots\), \(S^{\lambda-1}\cdot\mathfrak{G}_{p^{\nu}}\) are contained in \(\mathfrak{G}_{\mu}\) and no two have an element in common. Taken together, however, these \(\lambda\) systems form a group
\[\EqKey{en-eq-811-4}\mathfrak{G}_{\lambda\cdot p^{\nu}}=\mathfrak{G}_{p^{\nu}}+S\cdot\mathfrak{G}_{p^{\nu}}+S^{2}\cdot\mathfrak{G}_{p^{\nu}}+\cdots+S^{\lambda-1}\cdot\mathfrak{G}_{p^{\nu}}\tag{4}\]
because \(S\) and hence all powers of \(S\) are permutable with \(\mathfrak{G}_{p^{\nu}}\) and because \(S^{\lambda}\) belongs to \(\mathfrak{G}_{p^{\nu}}\), \(S^{\lambda+1}\) belongs to \(S\cdot\mathfrak{G}_{p^{\nu}}\), \(S^{\lambda+2}\) belongs to \(S^{2}\cdot\mathfrak{G}_{p^{\nu}}\), etc. The lowest power of \(S\) that equals 1 and thus belongs to \(\mathfrak{G}_{p^{\nu}}\) has as its exponent a multiple of \(\lambda\), so \(\lambda\) divides the period of \(S\). Since the order \(\lambda\cdot p^{\nu}\) of the group \Go{en-eq-811-4}{(4)} divides the order \(m\) of the whole group and \(p^{\nu}\) is the highest power of \(p\) that divides \(m\), \(\lambda\) is coprime to \(p\). \emph{An element \(S\) of \(\mathfrak{G}_{\mu}\) that is not already in \(\mathfrak{G}_{p^{\nu}}\) cannot therefore have a power of \(p\) as its period.} This theorem also applies to each corresponding pair \(\mathfrak{G}_{\mu}'\) and \(\mathfrak{G}_{p^{\nu}}'\), \(\mathfrak{G}_{\mu}''\) and \(\mathfrak{G}_{p^{\nu}}''\), etc. Now any two groups \(\mathfrak{G}_{p^{\nu}}^{(a)}\) and \(\mathfrak{G}_{p^{\nu}}^{(b)}\) are distinct, so we can find in the first an element not in the second whose period is a power of \(p\). This element accordingly belongs to \(\mathfrak{G}_{\mu}^{(a)}\) but not to \(\mathfrak{G}_{\mu}^{(b)}\). \emph{Among the \(\tau\) conjugate groups} \Go{en-eq-810-3}{(3)} \emph{no two} \NFolio{FR1}{293}\emph{are equal either, and \(\mathfrak{G}_{p^{\nu}}^{(a)}\) is a divisor of \(\mathfrak{G}_{\mu}^{(a)}\) alone among the groups} \Go{en-eq-810-3}{(3)}. We can deduce one more fact from this: \emph{The intersections}
\[\mathfrak{D}_{1}=\mathfrak{D}(\mathfrak{G}_{p^{\nu}},\mathfrak{G}_{\mu}'),\quad \mathfrak{D}_{2}=\mathfrak{D}(\mathfrak{G}_{p^{\nu}},\mathfrak{G}_{\mu}''),\cdots,\quad \mathfrak{D}_{\tau-1}=\mathfrak{D}(\mathfrak{G}_{p^{\nu}},\mathfrak{G}_{\mu}^{(\tau-1)})\tag{5}\]
\emph{are all proper divisors of \(\mathfrak{G}_{p^{\nu}}\), so their indices \(s_{1}\), \(s_{2}\), \(\cdots\), \(s_{\tau-1}\) are all \(>1\) and are powers of \(p\).}

Let us call the elements of \(\mathfrak{G}_{p^{\nu}}\) \(T_{0}=1\), \(T_{1}\), \(T_{2}\), \(\cdots\). Let \(\mathfrak{G}_{\mu}\cdot U_{a}\) be any of the cosets \Go{en-eq-810-1}{(1)}, with \(\mathfrak{G}_{\mu}\cdot U_{0}\) written for \(\mathfrak{G}_{\mu}\). We form the \(p^{\nu}\) cosets
\[\EqKey{en-eq-812-6}\mathfrak{G}_{\mu}\cdot U_{a},\quad \mathfrak{G}_{\mu}\cdot U_{a}\cdot T_{1},\quad \mathfrak{G}_{\mu}\cdot U_{a}\cdot T_{2},\cdots\tag{6}\]
and ask which cosets \Go{en-eq-810-1}{(1)} occur in this system. For \(a=0\) all the cosets \Go{en-eq-812-6}{(6)} are equal to one another and to \(\mathfrak{G}_{\mu}\), since all the \(T\) belong to \(\mathfrak{G}_{\mu}\). For \(a>0\) no coset \Go{en-eq-812-6}{(6)} equals \(\mathfrak{G}_{\mu}\), for \(\mathfrak{G}_{\mu}\cdot U_{a}\cdot T_{b}=\mathfrak{G}_{\mu}\) would imply
\[\mathfrak{G}_{\mu}\cdot U_{a}=\mathfrak{G}_{\mu}\cdot T_{b}^{-1}=\mathfrak{G}_{\mu}\]
and yet \(\mathfrak{G}_{\mu}\cdot U_{a}\) differs from \(\mathfrak{G}_{\mu}\). Further, the equation
\[\mathfrak{G}_{\mu}\cdot U_{a}\cdot T_{b}=\mathfrak{G}_{\mu}\cdot U_{a}\cdot T_{c}\]
holds if and only if
\[U_{a}^{-1}\cdot\mathfrak{G}_{\mu}\cdot U_{a}=(U_{a}^{-1}\cdot\mathfrak{G}_{\mu}\cdot U_{a})\cdot(T_{c}\cdot T_{b}^{-1})\]
that is, if the element \(T_{c}\cdot T_{b}^{-1}\) of \(\mathfrak{G}_{p^{\nu}}\) is also in \(\mathfrak{G}_{\mu}^{(a)}\) and thus in the intersection \(\mathfrak{D}_{a}\), or, which comes to the same thing, if \(T_{b}\) and \(T_{c}\) lie in the same one of the \(s_{a}\) cosets of \(\mathfrak{D}_{a}\) as a divisor of \(\mathfrak{G}_{p^{\nu}}\). \emph{For \(a>0\) the \(p^{\nu}\) cosets} \Go{en-eq-812-6}{(6)} \emph{occur \(p^{\nu}\cdot s_{a}^{-1}\) times each and give \(s_{a}\) distinct cosets different from \(\mathfrak{G}_{\mu}\) among the cosets} \Go{en-eq-810-1}{(1)}.

If this does not yet exhaust the system \Go{en-eq-810-1}{(1)}, let \(\mathfrak{G}_{\mu}\cdot U_{b}\) be a new coset \Go{en-eq-810-1}{(1)}. Then all the cosets
\[\EqKey{en-eq-813-7}\mathfrak{G}_{\mu}\cdot U_{b},\quad \mathfrak{G}_{\mu}\cdot U_{b}\cdot T_{1},\quad \mathfrak{G}_{\mu}\cdot U_{b}\cdot T_{2},\cdots\tag{7}\]
are necessarily new. For an equation
\[\mathfrak{G}_{\mu}\cdot U_{b}\cdot T_{c}=\mathfrak{G}_{\mu}\cdot U_{a}\cdot T_{d}\]
would at once give
\[\mathfrak{G}_{\mu}\cdot U_{b}=\mathfrak{G}_{\mu}\cdot U_{a}\cdot(T_{d}\cdot T_{c}^{-1})=\mathfrak{G}_{\mu}\cdot U_{a}\cdot T_{e}\]
and yet \(\mathfrak{G}_{\mu}\cdot U_{b}\) does not occur in system \Go{en-eq-812-6}{(6)}. None of the cosets \Go{en-eq-813-7}{(7)} equals \(\mathfrak{G}_{\mu}\), as we see just as for system \Go{en-eq-812-6}{(6)} above. Exactly as before we now conclude that \emph{the cosets} \Go{en-eq-813-7}{(7)} \emph{occur \(p^{\nu}\cdot s_{b}^{-1}\) times each and among the cosets} \Go{en-eq-810-1}{(1)} \emph{give \(s_{b}\) new ones.} We can continue the argument in the same way until all the cosets \Go{en-eq-810-1}{(1)} have been exhausted. Their number \(\tau\) can thus be written as
\[\tau=1+s_{a}+s_{b}+s_{c}+\cdots\tag{8}\]
\NFolio{FR1}{294}where the \(s\) are all numbers divisible by \(p\). This gives the theorem: \emph{If \(p^{\nu}\) is the highest power of the prime \(p\) dividing the order \(m\) of the group \(\mathfrak{G}_{m}\), then the group has \(\tau\) conjugate divisors \(\mathfrak{G}_{p^{\nu}}\) of order \(p^{\nu}\), where the integer \(\tau\) has the form \(\tau=kp+1\), so that the congruence \(\tau\equiv 1 \pmod{p}\) holds.}

Finally, let \(\mathfrak{G}_{p^{\lambda}}\) be any divisor of \(\mathfrak{G}_{m}\) whose order is a power \(p^{\lambda}\) of \(p\), with \(\lambda\leqq\nu\) of course. Let the elements of \(\mathfrak{G}_{p^{\lambda}}\) be \(V_{0}=1\), \(V_{1}\), \(V_{2}\), \(\cdots\). We denote the intersections of \(\mathfrak{G}_{p^{\lambda}}\) with the \(\tau\) conjugate groups \Go{en-eq-810-3}{(3)} by
\[\begin{gathered}\mathfrak{D}_{0}'=\mathfrak{D}(\mathfrak{G}_{p^{\lambda}},\mathfrak{G}_{\mu}),\quad \mathfrak{D}_{1}'=\mathfrak{D}(\mathfrak{G}_{p^{\lambda}},\mathfrak{G}_{\mu}'),\quad \cdots,\\ \mathfrak{D}_{\tau-1}'=\mathfrak{D}(\mathfrak{G}_{p^{\lambda}},\mathfrak{G}_{\mu}^{(\tau-1)}).\end{gathered}\tag{9}\]
These intersections are divisors of \(\mathfrak{G}_{p^{\lambda}}\) whose indices we denote by \(s_{0}'\), \(s_{1}'\), \(s_{2}'\), \(\cdots\), \(s_{\tau-1}'\). These numbers too are powers of \(p\), but now the power \(p^{0}=1\) is not excluded. Indeed \(s_{a}'\) equals 1 if and only if \(\mathfrak{D}_{a}'=\mathfrak{G}_{p^{\lambda}}\), that is, if \(\mathfrak{G}_{p^{\lambda}}\) is a divisor of \(\mathfrak{G}_{\mu}^{(a)}\).

Just as above, we now form the \(p^{\lambda}\) cosets
\[\EqKey{en-eq-815-10}\mathfrak{G}_{\mu}\cdot U_{a},\quad \mathfrak{G}_{\mu}\cdot U_{a}\cdot V_{1},\quad \mathfrak{G}_{\mu}\cdot U_{a}\cdot V_{2},\cdots\tag{10}\]
and can repeat the argument from before, this time treating the index \(a=0\) in the same way as the others. We find that the \(p^{\lambda}\) cosets \Go{en-eq-815-10}{(10)} occur \(p^{\lambda}\cdot s_{a}'^{-1}\) times each and account for \(s_{a}'\) distinct cosets \Go{en-eq-810-1}{(1)}. If \(\mathfrak{G}_{\mu}\cdot U_{b}\) is then a new coset \Go{en-eq-810-1}{(1)}, all the cosets
\[\mathfrak{G}_{\mu}\cdot U_{b},\quad \mathfrak{G}_{\mu}\cdot U_{b}\cdot V_{1},\quad \mathfrak{G}_{\mu}\cdot U_{b}\cdot V_{2},\cdots\]
are new. In all they give \(s_{b}'\) further cosets \Go{en-eq-810-1}{(1)}. Continue the argument until all cosets \Go{en-eq-810-1}{(1)} have been exhausted. Their number \(\tau\) then takes the form of the sum
\[\tau=s_{a}'+s_{b}'+s_{c}'+\cdots.\]

If none of the terms \(s'\) on the right equaled 1, then contrary to our last theorem \(\tau\) would be a multiple of \(p\). Thus at least one term, say \(s_{a}'\), equals 1. But then \(\mathfrak{G}_{p^{\lambda}}\) is contained in \(\mathfrak{G}_{\mu}^{(a)}\) as a divisor. The elements of \(\mathfrak{G}_{p^{\lambda}}\) other than 1 have powers of \(p\) as their periods. Wherever such elements occur in \(\mathfrak{G}_{\mu}^{(a)}\), they already belong to \(\mathfrak{G}_{p^{\nu}}^{(a)}\). Thus \(\mathfrak{G}_{p^{\lambda}}\) is a divisor of \(\mathfrak{G}_{p^{\nu}}^{(a)}\) and so equals \(\mathfrak{G}_{p^{\nu}}^{(a)}\) if \(\lambda=\nu\). We have the theorem: \emph{If \(p^{\nu}\) is the highest power of the prime \(p\) dividing the order \(m\) of the group \(\mathfrak{G}_{m}\), then in \(\mathfrak{G}_{m}\) there is precisely one system of \(\tau\) conjugate divisors \(\mathfrak{G}_{p^{\nu}}\) of order \(p^{\nu}\) in \(\mathfrak{G}_{m}\), where \(\tau\equiv 1 \pmod{p}\). Every further divisor \(\mathfrak{G}_{p^{\lambda}}\) occurring in \(\mathfrak{G}_{m}\) has \(\lambda<\nu\) and is contained as a divisor in at least one of the groups \(\mathfrak{G}_{p^{\nu}}\).}

\NFolio{FR1}{295}\Head{\SecKey{3.1-s12}\HeadMark{3.1-h817}{§ 12. Frobenius’s Theorems}§ 12. Frobenius's Theorems.}
We owe valuable contributions to the theory of finite groups to \Sp{Frobenius}\Fn{Cf. his papers ``Über auflösbare Gruppen I und II''\Qm{30} and ``Über endliche Gruppen''\Qm{31} in the Sitz.-Ber. d. Berliner Akademie of 1893 and 1895.}\Qt{30}{``On solvable groups I and II''}\Qt{31}{``On finite groups''}. One of his investigations concerns groups \(\mathfrak{G}_{m}\) of squarefree order \(m\), all of which Frobenius recognized to be ``metacyclic.'' Thus let us now assume that \(m\) is not divisible by the square of any prime. Then the following remarkable theorem holds: \emph{If \(m=k\cdot l\) is any decomposition of \(m\) into the product of two positive integers \(k\), \(l\), and every prime divisor of \(l\) is greater than every prime divisor of \(k\), then \(\mathfrak{G}_{m}\) has exactly \(l\) elements, and no more, whose periods divide \(l\).}

We can prove this theorem by mathematical induction. Let \(\nu\) be the number of prime divisors of \(k\). The theorem is clear when \(\nu=0\), that is, when \(k=1\), \(l=m\), for \(\mathfrak{G}_{m}\) consists of \(m\) elements whose periods divide the group order \(m\). Assume the theorem already proved for all squarefree orders \(m'\) and all decompositions \(m'=k'\cdot l'\) of the specified kind for which \(k'\) has fewer than \(\nu\) prime factors. The induction then rests on the following argument.

Let \(p\) be the greatest prime divisor of \(k\), and let \(\mathfrak{G}_{p}\) be a divisor of order \(p\), which occurs in \(\mathfrak{G}_{m}\) by \Go{en-f-FR1-291}{p. 291}. Let \(\mathfrak{G}_{\mu}\), of order \(\mu=t\cdot p\), be the largest group that contains it as a normal divisor. As in \Go{en-3.1-s11}{§ 11}, let \(\tau\) be the index of \(\mathfrak{G}_{\mu}\) as a divisor of \(\mathfrak{G}_{m}\). The integer \(t\) divides \(m=k\cdot l\). Decompose it into the product \(t=t_{1}\cdot t_{2}\), where \(t_{1}\) is the factor of \(t\) dividing \(k\) and \(t_{2}\) the factor dividing \(l\). Then again all prime divisors of \(t_{2}\) are greater than those of \(t_{1}\). Now we have the equation
\[\EqKey{en-eq-820-1}m=k\cdot l=\tau t_{1}\cdot pt_{2}.\tag{1}\]

Since \(k\cdot p^{-1}\) has only \((\nu-1)\) prime divisors left, by our assumption \(\mathfrak{G}_{m}\) contains exactly \(pl\) elements whose periods divide \(pl\). Let the symbol \([pl]\) denote the system of these \(pl\) elements. Since \(\mu=t_{1}\cdot pt_{2}\) and since \(t_{1}\), as a divisor of \(k\cdot p^{-1}\), has fewer than \(\nu\) prime divisors, all smaller than those of \(pt_{2}\), by our assumption \(\mathfrak{G}_{\mu}\) contains exactly \(pt_{2}\) elements whose periods divide \(pt_{2}\). Let \([pt_{2}]\) denote the system of these \(pt_{2}\) elements of \(\mathfrak{G}_{\mu}\).

As a group of prime order, \(\mathfrak{G}_{p}\) is cyclic. Let \(T\) be an element of \(\mathfrak{G}_{p}\) different from 1, and let \(U\) be any element of \([pt_{2}]\), hence an element of \(\mathfrak{G}_{\mu}\). Since \(\mathfrak{G}_{p}\) is a normal divisor of \(\mathfrak{G}_{\mu}\), \(U^{-1}\) transforms \(T\) into another element of \(\mathfrak{G}_{p}\) different from 1, and thus into one of the powers \(T\), \(T^{2}\), \(\cdots\), \(T^{p-1}\),
\[\EqKey{en-eq-822-2}U^{-1}\cdot T\cdot U=T^{s}.\tag{2}\]
Taking the \(s\)th power of the element in \Go{en-eq-822-2}{(2)} gives
\[U^{-1}\cdot T^{s}\cdot U=T^{s^{2}},\quad U^{-2}\cdot T\cdot U^{2}=T^{s^{2}}\]
\NFolio{FR1}{296}and by induction we easily find
\[\EqKey{en-eq-822-3}U^{-h}\cdot T\cdot U^{h}=T^{s^{h}}\tag{3}\]
for every positive integer exponent \(h\).

Let \(h\) now be the period of \(U\). From \Go{en-eq-822-3}{(3)} we then have
\[\EqKey{en-eq-823-4}T^{s^{h}}=T\text{ and hence }s^{h}\equiv 1 \pmod{p}.\tag{4}\]
The number \(h\) divides \(pt_{2}\) and hence \(pl\). Its prime divisors are therefore all \(\geqq p\), so it is coprime to \((p-1)\). By a well-known theorem of the theory of numbers\Fn{On this theorem and the theorem of Fermat we are about to mention, cf. ``Dirichlet-Dedekind,'' pp. 45 and 39.}, we can accordingly find an integer \(\eta\) that satisfies the congruence
\[h\eta\equiv 1 \pmod{(p-1)}\]
and hence the equation \(h\eta=a(p-1)+1\) for an integer \(a\). Now by Fermat's theorem \(s^{p-1}\equiv 1 \pmod{p}\), so
\[s^{h\eta}=s^{a(p-1)+1}=s\cdot(s^{p-1})^{a}\equiv s \pmod{p}\]
while from congruence \Go{en-eq-823-4}{(4)} we get \(s^{h\eta}\equiv 1 \pmod{p}\). Thus \(s=1\), and equation \Go{en-eq-822-2}{(2)} gives
\[\EqKey{en-eq-823-5}T\cdot U=U\cdot T.\tag{5}\]
The element \(U\) is accordingly permutable with \(\mathfrak{G}_{p}\) and in fact commutes with every individual element of \(\mathfrak{G}_{p}\).

From \Go{en-eq-823-5}{(5)} we have for any exponent \(e\) the equation \((U\cdot T)^{e}=U^{e}\cdot T^{e}\). Taking as \(e\) the period \(h\) of \(U\), we have
\[\EqKey{en-eq-824-6}(U\cdot T)^{h}=T^{h},\quad (U\cdot T)^{hp}=1\tag{6}\]
since \(T^{p}=1\). The number \(h\) divides \(pt_{2}\) because \(U\) is in the system \([pt_{2}]\). If \(h\) is divisible by \(p\), then by the first equation \Go{en-eq-824-6}{(6)}, whose right side then equals 1, the period of \(U\cdot T\) divides \(h\) and hence \(pt_{2}\). As an element of \(\mathfrak{G}_{\mu}\), \(U\cdot T\) therefore belongs in particular to the system \([pt_{2}]\). If \(h\) is coprime to \(p\), then \(h\) divides \(t_{2}\) and hence \(hp\) divides \(pt_{2}\). By the second equation \Go{en-eq-824-6}{(6)}, the period of \(U\cdot T\) divides \(hp\) and hence \(pt_{2}\), so \(U\cdot T\) again belongs to the system \([pt_{2}]\). Since \(T\) is any element of \(\mathfrak{G}_{p}\) different from 1, we have proved the theorem: \emph{Along with each element \(U\), the system \([pt_{2}]\) contains the entire coset \(U\cdot\mathfrak{G}_{p}\).}

We will now examine which of the \(p\) elements
\[\EqKey{en-eq-825-7}U\cdot T^{\lambda},\quad \lambda=0,1,2,\cdots,p-1\tag{7}\]
have periods divisible by \(p\). Since \(U\) also commutes with \(T^{\lambda}\), for the period \(h\) of \(U\) we have
\[(U\cdot T^{\lambda})^{h}=U^{h}\cdot T^{h\lambda}=T^{h\lambda}.\]
\NFolio{FR1}{297}If \(p\) does not divide \(h\), the identity element stands on the right only for \(\lambda=0\). Thus for the other \((p-1)\) values of \(\lambda\) we have
\[(U\cdot T^{\lambda})^{h}\neq 1,\text{ but }(U\cdot T^{\lambda})^{hp}=(U^{h})^{p}\cdot(T^{p})^{h\lambda}=1\]
so although the period of \(U\cdot T^{\lambda}\) divides \(hp\), it does not divide \(h\), and thus has \(p\) as a divisor. Second, if \(h\) is divisible by \(p\) and hence of the form \(h=g\cdot p\), the integer \(g\) is not divisible by \(p\), since \(h\) is squarefree. Thus \(U^{g}\) is an element of \(\mathfrak{G}_{\mu}\) of period \(p\). Since \(p\) divides \(m\) but \(p^{2}\) does not, by a theorem on \Go{en-f-FR1-292}{p. 292} the element already belongs to \(\mathfrak{G}_{p}\) and is therefore a power of \(T\),
\[U^{g}=T^{n}.\]
It follows that
\[\EqKey{en-eq-825-8}(U\cdot T^{\lambda})^{g}=U^{g}\cdot T^{\lambda g}=T^{g\lambda+n}.\tag{8}\]
As \(\lambda\) runs through 0, 1, 2, \(\cdots\), \(p-1\), the expression \((g\lambda+n)\) runs through a system of \(p\) numbers pairwise incongruent modulo \(p\), since \(g\) is not divisible by \(p\). Thus in \Go{en-eq-825-8}{(8)} the right side is the identity element for just one value of \(\lambda\) and for none of the other \((p-1)\) values of \(\lambda\). For that one value of \(\lambda\) the period of \(U\cdot T^{\lambda}\) divides \(g\) and so is not divisible by \(p\). But for the other \((p-1)\) values of \(\lambda\) the period of \(U\cdot T^{\lambda}\) does not divide \(g\), while by
\[(U\cdot T^{\lambda})^{gp}=U^{h}\cdot(T^{p})^{g\lambda}=1\]
it divides \(g\cdot p\) and therefore has \(p\) as a prime divisor. This establishes the following fact: \emph{Of the \(p\) elements} \Go{en-eq-825-7}{(7)} \emph{of the coset \(U\cdot\mathfrak{G}_{p}\), in every case \((p-1)\) have a period divisible by \(p\), while one has a period without the divisor \(p\).}

We now call the element hitherto denoted by \(U\) more precisely \(U_{1}\), and assuming \(t_{2}>1\) we take \(U_{2}\) to be an element of the system \([pt_{2}]\) that does not already occur in \(U_{1}\cdot\mathfrak{G}_{p}\). Then the two cosets \(U_{1}\cdot\mathfrak{G}_{p}\) and \(U_{2}\cdot\mathfrak{G}_{p}\) have no element at all in common. We can continue in like manner and build the whole system \([pt_{2}]\) out of \(t_{2}\) cosets \(U_{1}\cdot\mathfrak{G}_{p}\), \(U_{2}\cdot\mathfrak{G}_{p}\), \(\cdots\), \(U_{t_{2}}\cdot\mathfrak{G}_{p}\), no two of which share an element. The argument just given for \(U\cdot\mathfrak{G}_{p}\) holds for each of these cosets. We arrive at the theorem: \emph{The system \([pt_{2}]\) consists of \((p-1)t_{2}\) elements with periods divisible by \(p\) and \(t_{2}\) elements whose periods do not contain the prime divisor \(p\).}

Now let us draw on Sylow's theorems on \Go{en-f-FR1-292}{p. 292} ff. Since \(m\) is divisible by \(p\) but not by \(p^{2}\), \(\mathfrak{G}_{m}\) has in all \(\tau\) distinct divisors \(\mathfrak{G}_{p}\), \(\mathfrak{G}_{p}'\), \(\cdots\), \(\mathfrak{G}_{p}^{(\tau-1)}\), which are conjugate to one another and all cyclic, being groups of prime order \(p\). No two of these groups can have an element other than 1 in common, for they would otherwise be equal. The \(\tau\) groups \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\mu}'\), \(\cdots\), \(\mathfrak{G}_{\mu}^{(\tau-1)}\) corresponding to \(\mathfrak{G}_{p}\), \(\mathfrak{G}_{p}'\), \(\cdots\), \(\mathfrak{G}_{p}^{(\tau-1)}\) are the largest groups having respectively \(\mathfrak{G}_{p}\), \(\mathfrak{G}_{p}'\), \(\cdots\), \(\mathfrak{G}_{p}^{(\tau-1)}\) as normal divisors. They too are conjugate and distinct from one another. Each \(\mathfrak{G}_{\mu}^{(i)}\) has no element of period \(p\) outside \(\mathfrak{G}_{p}^{(i)}\).

\NFolio{FR1}{298}Let \(S\) be any element of \(\mathfrak{G}_{m}\) whose period is divisible by \(p\) and hence of the form \(\varkappa p\). Then \(\varkappa\) is not divisible by \(p\), since \(m\) is not divisible by \(p^{2}\). The element \(S^{\varkappa}\) is different from 1 and has period \(p\), so it belongs to precisely one group \(\mathfrak{G}_{p}^{(i)}\). Write \(S^{\varkappa}=T\) and deduce \(S\cdot T\cdot S^{-1}=T\), so that \(S\) transforms the element \(T\) into itself and therefore occurs in \(\mathfrak{G}_{\mu}^{(i)}\). On the other hand, \(S\) cannot occur in any of the other \((\tau-1)\) groups \(\mathfrak{G}_{\mu}\), for then \(S^{\varkappa}\) would also be in that \(\mathfrak{G}_{\mu}\) and, as an element of period \(p\), in the corresponding \(\mathfrak{G}_{p}\). Yet no two distinct \(\mathfrak{G}_{p}\) have an element other than 1 in common. We thus see the following fact: \emph{An element of \(\mathfrak{G}_{m}\) whose period is divisible by \(p\) occurs in one and only one of the \(\tau\) groups \(\mathfrak{G}_{\mu}\).}

By \([pl]\) we meant the system of all \(pl\) elements of \(\mathfrak{G}_{m}\) whose periods divide \(pl\). An element of \([pl]\) whose period is divisible by \(p\) belongs to one of the \(\tau\) groups \(\mathfrak{G}_{\mu}\). The period of the element divides \(\mu=tp=t_{1}\cdot pt_{2}\) and, as a divisor of \(pl\), is coprime to \(k\cdot p^{-1}\) and hence to \(t_{1}\). So this period divides \(pt_{2}\) and the element in question belongs to the system \([pt_{2}]\) corresponding to \(\mathfrak{G}_{\mu}\). Hence the element is one of the \((p-1)t_{2}\) elements of \(\mathfrak{G}_{\mu}\) whose periods are divisible by \(p\). Conversely, all these \((p-1)t_{2}\) elements belong to \([pl]\), because they belong to \([pt_{2}]\). Each of the \(\tau\) groups \(\mathfrak{G}_{\mu}\) contributes \((p-1)t_{2}\) such elements and by the last theorem no element is contributed by two distinct \(\mathfrak{G}_{\mu}\). We thus arrive at the theorem: \emph{The system \([pl]\) contains in all \(\tau t_{2}(p-1)\) elements with periods divisible by \(p\).}

The identity element, for example, has period 1, so some elements of \([pl]\) have periods not divisible by \(p\). Thus
\[\tau t_{2}(p-1)<pl\]
from which we deduce
\[\EqKey{en-eq-830-9}\frac{\tau t_{2}}{l}<\frac{p}{p-1}\leqq 2.\tag{9}\]
But \Go{en-eq-820-1}{(1)} gives \(kl=pt_{1}\cdot\tau t_{2}\), and since \(l\) is coprime to \(pt_{1}\), \(l\) divides \(\tau t_{2}\). We thus have a positive integer on the left in \Go{en-eq-830-9}{(9)}, and since by \Go{en-eq-830-9}{(9)} it is less than 2, it equals 1. We therefore have \(\tau t_{2}=l\) and can also state the last theorem as follows: \emph{The system \([pl]\) contains in all \(l(p-1)\) elements with periods divisible by \(p\).}

Since \(l\) is not divisible by \(p\), none of these \(l(p-1)\) elements has a period dividing \(l\). All the remaining
\[pl-(p-1)l=l\]
elements of \([pl]\) have periods dividing \(pl\), and since their periods are not divisible by \(p\), they also divide \(l\). This also accounts for every element of \(\mathfrak{G}_{m}\) whose period divides \(l\), for every such element is in \([pl]\) and has a period not divisible by \(p\). We have thus finally \NFolio{FR1}{299}reached the theorem \emph{that \(\mathfrak{G}_{m}\) has exactly \(l\) elements whose periods divide \(l\).} This completes the induction and proves the theorem stated at the beginning of the section.

\Head{\SecKey{3.1-s13}\HeadMark{3.1-h832}{§ 13. Consequences of Sylow’s and Frobenius’s Theorems}§ 13. Consequences of Sylow's and Frobenius's Theorems.}
By the first theorem stated in \Go{en-3.1-s11}{§ 11} (\Go{en-f-FR1-291}{p. 291}), a group \(\mathfrak{G}_{p^{\nu}}\) whose order is the prime power \(p^{\nu}\) has a divisor \(\mathfrak{G}_{\mu}\) of order \(\mu=p^{\nu-1}\) and index \(p\). We take up again the notation used in \Go{en-3.1-s11}{§ 11}, denoting the cosets belonging to \(\mathfrak{G}_{\mu}\) by
\[\EqKey{en-eq-833-1}\mathfrak{G}_{\mu},\mathfrak{G}_{\mu}\cdot U_{1},\mathfrak{G}_{\mu}\cdot U_{2},\cdots,\mathfrak{G}_{\mu}\cdot U_{p-1}\tag{1}\]
the divisors conjugate to \(\mathfrak{G}_{\mu}\) by
\[\begin{gathered}\mathfrak{G}_{\mu},\quad U_{1}^{-1}\cdot\mathfrak{G}_{\mu}\cdot U_{1}=\mathfrak{G}_{\mu}',\quad U_{2}^{-1}\cdot\mathfrak{G}_{\mu}\cdot U_{2}=\mathfrak{G}_{\mu}'',\cdots,\\ U_{p-1}^{-1}\cdot\mathfrak{G}_{\mu}\cdot U_{p-1}=\mathfrak{G}_{\mu}^{(p-1)}\end{gathered}\tag{2}\]
and the intersections of \(\mathfrak{G}_{\mu}\) with the conjugate divisors by
\[\begin{gathered}\mathfrak{D}(\mathfrak{G}_{\mu},\mathfrak{G}_{\mu}')=\mathfrak{D}_{1},\quad \mathfrak{D}(\mathfrak{G}_{\mu},\mathfrak{G}_{\mu}'')=\mathfrak{D}_{2},\cdots,\\ \mathfrak{D}(\mathfrak{G}_{\mu},\mathfrak{G}_{\mu}^{(p-1)})=\mathfrak{D}_{p-1}\end{gathered}.\tag{3}\]
Let us call the elements of \(\mathfrak{G}_{\mu}\) \(T_{0}=1\), \(T_{1}\), \(T_{2}\), \(\cdots\). The intersection \(\mathfrak{D}_{a}\) is a divisor of \(\mathfrak{G}_{\mu}\) and as such has index \(s_{a}\). If \(s_{a}=1\), then \(\mathfrak{G}_{\mu}\) and \(\mathfrak{G}_{\mu}^{(a)}\) are identical. Otherwise \(s_{a}\) is a power of \(p\).

Let \(\mathfrak{G}_{\mu}\cdot U_{a}\) now be any coset different from \(\mathfrak{G}_{\mu}\). Form the \(p^{\nu-1}\) products
\[\EqKey{en-eq-834-4}\mathfrak{G}_{\mu}\cdot U_{a}=\mathfrak{G}_{\mu}\cdot U_{a}\cdot T_{0},\quad \mathfrak{G}_{\mu}\cdot U_{a}\cdot T_{1},\quad \mathfrak{G}_{\mu}\cdot U_{a}\cdot T_{2},\cdots\tag{4}\]
and consider again which cosets \Go{en-eq-833-1}{(1)} they give. The group \(\mathfrak{G}_{\mu}\) itself is not among them. If in addition
\[\mathfrak{G}_{\mu}\cdot U_{a}\cdot T_{b}=\mathfrak{G}_{\mu}\cdot U_{a}\cdot T_{c}\]
then as above it follows that
\[U_{a}^{-1}\cdot\mathfrak{G}_{\mu}\cdot U_{a}=U_{a}^{-1}\cdot\mathfrak{G}_{\mu}\cdot U_{a}\cdot T_{c}\cdot T_{b}^{-1}.\]
This holds if and only if \(T_{c}\cdot T_{b}^{-1}\) belongs to \(\mathfrak{G}_{\mu}^{(a)}\) and thus to the intersection \(\mathfrak{D}_{a}\). Thus all the elements \(T\) of a given coset \(\mathfrak{D}_{a}\cdot T_{b}\) give the same coset \Go{en-eq-833-1}{(1)} in \Go{en-eq-834-4}{(4)}, while two elements \(T\) from different cosets \(\mathfrak{D}_{a}\cdot T_{b}\), \(\mathfrak{D}_{a}\cdot T_{d}\) give different cosets \Go{en-eq-833-1}{(1)}. Thus the products \Go{en-eq-834-4}{(4)} account for a total of \(s_{a}\) cosets \Go{en-eq-833-1}{(1)}. Since \(\mathfrak{G}_{\mu}\) is not among them, \(s_{a}<p\) and hence \(s_{a}=1\). Thus for every \(a\) we have the equation \(\mathfrak{G}_{\mu}^{(a)}=\mathfrak{G}_{\mu}\), that is, \(\mathfrak{G}_{\mu}\) is a normal divisor. \emph{Every group \(\mathfrak{G}_{p^{\nu}}\) whose order is a prime power \(p^{\nu}\) has a normal divisor \(\mathfrak{G}_{p^{\nu-1}}\) of order \(p^{\nu-1}\) and hence of index \(p\).}

\NFolio{FR1}{300}Applying this theorem to \(\mathfrak{G}_{p^{\nu-1}}\), we deduce the existence of a normal divisor \(\mathfrak{G}_{p^{\nu-2}}\) of \(\mathfrak{G}_{p^{\nu-1}}\), with index \(p\) again. Continuing in this way, we arrive at a composition series
\[\begin{array}{ccccccccccc}\mathfrak{G}_{p^{\nu}}, & & \mathfrak{G}_{p^{\nu-1}}, & & \mathfrak{G}_{p^{\nu-2}}, & & \cdots, & & \mathfrak{G}_{p}, & & \mathfrak{G}_{1}\\ & p, & & p, & & p, & & \cdots, & & p & \end{array}\]
and find the theorem: \emph{Every group \(\mathfrak{G}_{p^{\nu}}\) whose order is a prime power is metacyclic.}

As a counterpart, \Sp{Frobenius} found the theorem \emph{that every group \(\mathfrak{G}_{m}\) of squarefree order is metacyclic.} The proof follows almost at once from the theorem stated at the beginning of \Go{en-3.1-s12}{§ 12} (\Go{en-f-FR1-295}{p. 295}). For if \(p\) is the greatest prime dividing \(m\), and we put \(m=k\cdot p\), then all prime divisors of \(k\) are smaller than \(p\). Thus \(\mathfrak{G}_{m}\) has in all \(p\) elements whose periods divide \(p\). These are the identity element 1 and \((p-1)\) elements of period \(p\), which together with 1 form a cyclic \(\mathfrak{G}_{p}\). Since it is the only one in \(\mathfrak{G}_{m}\), this \(\mathfrak{G}_{p}\) is a normal divisor. We choose it as the next to last term of the composition series to be formed.

The corresponding complement \(\mathfrak{G}_{m}/\mathfrak{G}_{p}\) has squarefree order \(m\cdot p^{-1}\). If \(q\) is the greatest prime dividing the order \(m\cdot p^{-1}\), the argument just given shows that the complement contains a normal divisor \(\overline{\mathfrak{G}}_{q}\). By \Go{en-f-FR1-278}{p. 278} the greatest divisor of \(\mathfrak{G}_{m}\) corresponding to it is a normal divisor \(\mathfrak{G}_{pq}\). In it \(\mathfrak{G}_{p}\) is a normal divisor of index \(q\). We take \(\mathfrak{G}_{pq}\) as the third term from the end of the composition series and proceed in the same manner until we have used up all prime factors of \(m\). We arrive at a composition series in which each term is a normal divisor of the preceding term and also of the whole group \(\mathfrak{G}_{m}\). The series of indices consists of the prime divisors of the order \(m\) arranged in increasing order.

In addition to the papers mentioned on \Go{en-f-FR1-295}{p. 295}, \Sp{Frobenius} returned in a large number of further investigations to the question of when there are metacyclic or, as they are also called, ``solvable'' groups\Fn{On account of their connection with ``algebraically solvable'' equations, which we will discuss below.}\Fn{Cf. the papers ``Über auflösbare Gruppen''\Qm{32} III, IV and V in the Sitz.-Ber. der Berliner Akademie of 1901.}\Qt{32}{``On solvable groups''}. Frobenius found early on that \emph{every group \(\mathfrak{G}_{p^{\nu}q}\) whose order is the product of a prime power \(p^{\nu}\) and a further prime factor \(q\) is metacyclic.} We can prove this by mathematical induction provided the following lemma holds: \emph{A group \(\mathfrak{G}_{p^{\nu}q}\) with \(\nu>0\) can never be simple.} We will prove the lemma in a moment. For now we argue as follows. We have just proved that every group \(\mathfrak{G}_{pq}\) is metacyclic. Suppose it has also been proved for \(\mathfrak{G}_{p^{2}q}\), \(\mathfrak{G}_{p^{3}q}\), \(\cdots\), \(\mathfrak{G}_{p^{\nu-1}q}\). Then it also holds for \(\mathfrak{G}_{p^{\nu}q}\). For by the lemma there is a proper normal divisor \(\mathfrak{G}_{\mu}\) with \(\mu>1\) of \(\mathfrak{G}_{p^{\nu}q}\), with corresponding complement \(\overline{\mathfrak{G}}_{t}\). From \NFolio{FR1}{301}composition series of the groups \(\mathfrak{G}_{\mu}\) and \(\overline{\mathfrak{G}}_{t}\) we can then build up a composition series for \(\mathfrak{G}_{p^{\nu}q}\). But the orders \(\mu\) and \(t\) are of the form \(p^{\alpha}\) or \(p^{\beta}q\) with \(\beta<\nu\), so \(\mathfrak{G}_{\mu}\) and \(\overline{\mathfrak{G}}_{t}\) are metacyclic. Thus \(\mathfrak{G}_{p^{\nu}q}\) is also metacyclic.

The proof of the lemma is more involved and will be indirect. We assume that \(\mathfrak{G}_{p^{\nu}q}\) is simple and must derive a contradiction from this assumption. By Sylow's theorem on \Go{en-f-FR1-291}{p. 291}, \(\mathfrak{G}_{p^{\nu}q}\) certainly has a group \(\mathfrak{G}_{q}\). By \(p^{\varkappa}q\) we mean the greatest order for which a proper divisor \(\mathfrak{G}_{p^{\varkappa}q}\) occurs in \(\mathfrak{G}_{p^{\nu}q}\). Thus \(0\leqq\varkappa<\nu\) and no divisors of orders \(p^{\varkappa+1}q\), \(p^{\varkappa+2}q\), \(\cdots\), \(p^{\nu-1}q\) occur in \(\mathfrak{G}_{p^{\nu}q}\). For brevity we put \(p^{\varkappa}q=\mu\) for the order of the divisor and \(p^{\nu-\varkappa}=t\) for its index. Let a system of cosets of \(\mathfrak{G}_{\mu}\) be given by
\[\EqKey{en-eq-839-5}\mathfrak{G}_{\mu},\mathfrak{G}_{\mu}\cdot U_{1},\mathfrak{G}_{\mu}\cdot U_{2},\cdots,\mathfrak{G}_{\mu}\cdot U_{t-1}.\tag{5}\]
Then all the divisors conjugate to \(\mathfrak{G}_{\mu}\) are given by
\[\EqKey{en-eq-839-6}\begin{gathered}\mathfrak{G}_{\mu},\quad \mathfrak{G}_{\mu}'=U_{1}^{-1}\cdot\mathfrak{G}_{\mu}\cdot U_{1},\quad \mathfrak{G}_{\mu}''=U_{2}^{-1}\cdot\mathfrak{G}_{\mu}\cdot U_{2},\cdots,\\ \mathfrak{G}_{\mu}^{(t-1)}=U_{t-1}^{-1}\cdot\mathfrak{G}_{\mu}\cdot U_{t-1}\end{gathered}.\tag{6}\]
These groups, of course, need not all be distinct. The group \(\mathfrak{G}_{\mu}\) contains a cyclic \(\mathfrak{G}_{q}\) that cannot occur in every group \Go{en-eq-839-6}{(6)}. Otherwise this \(\mathfrak{G}_{q}\) would occur in the intersection \(\mathfrak{D}\left(\mathfrak{G}_{\mu},\mathfrak{G}_{\mu}',\cdots,\mathfrak{G}_{\mu}^{(t-1)}\right)\). The intersection would then have order \(>1\) and would be a proper normal divisor of \(\mathfrak{G}_{p^{\nu}q}\), contrary to the assumption that \(\mathfrak{G}_{p^{\nu}q}\) is simple. Say \(\mathfrak{G}_{q}\) is not contained in \(\mathfrak{G}_{\mu}^{(a)}\). Taking \(T_{0}=1\), \(T\), \(T^{2}\), \(\cdots\), \(T^{q-1}\) to be the elements of the cyclic \(\mathfrak{G}_{q}\), form the \(q\) cosets
\[\EqKey{en-eq-839-7}\mathfrak{G}_{\mu}\cdot U_{a},\mathfrak{G}_{\mu}\cdot U_{a}\cdot T,\mathfrak{G}_{\mu}\cdot U_{a}\cdot T^{2},\cdots,\mathfrak{G}_{\mu}\cdot U_{a}\cdot T^{q-1}\tag{7}\]
all of which must already occur among the cosets \Go{en-eq-839-5}{(5)}. No two cosets \Go{en-eq-839-7}{(7)} are equal, since none of the elements \(T\), \(T^{2}\), \(\cdots\), \(T^{q-1}\) belongs to \(\mathfrak{G}_{\mu}^{(a)}\). Moreover no coset \Go{en-eq-839-7}{(7)} equals \(\mathfrak{G}_{\mu}\), since \(\mathfrak{G}_{\mu}\cdot U_{a}\) and \(\mathfrak{G}_{\mu}\) are distinct. \emph{Thus the number \(q\) of cosets} \Go{en-eq-839-7}{(7)} \emph{is less than \(t\), that is, we have the inequality}
\[\EqKey{en-eq-839-8}q<p^{\nu-\varkappa}.\tag{8}\]

By Sylow's theorem there is also a divisor \(\mathfrak{G}_{p^{\nu}}\) of \(\mathfrak{G}_{p^{\nu}q}\) to which the statements of \Go{en-3.1-s11}{§ 11} apply. The ``normalizer'' of \(\mathfrak{G}_{p^{\nu}}\), that is, the greatest divisor containing \(\mathfrak{G}_{p^{\nu}}\) as a normal divisor, is \(\mathfrak{G}_{p^{\nu}}\) itself. For the only larger divisor would be the whole group \(\mathfrak{G}_{p^{\nu}q}\), which, being simple, cannot contain \(\mathfrak{G}_{p^{\nu}}\) as a ``normal divisor.'' We thus have \(q\) distinct conjugate divisors
\[\EqKey{en-eq-840-9}\mathfrak{G}_{p^{\nu}},\mathfrak{G}_{p^{\nu}}',\mathfrak{G}_{p^{\nu}}'',\cdots,\mathfrak{G}_{p^{\nu}}^{(q-1)}.\tag{9}\]
If every two of these groups shared only the element 1, together they would contain \(1+q(p^{\nu}-1)\) distinct elements, all of whose periods divide \(p^{\nu}\). The whole group would then have only \NFolio{FR1}{302}\((q-1)\) elements left, which together with 1 would necessarily form the \(\mathfrak{G}_{q}\) that certainly occurs in \(\mathfrak{G}_{p^{\nu}q}\). This \(\mathfrak{G}_{q}\) would therefore be unique and thus a normal divisor, and \(\mathfrak{G}_{p^{\nu}q}\) would not be simple. So among the groups \Go{en-eq-840-9}{(9)} some pairs have more than one element in common. Choose a pair having as many elements in common as possible. Since the order of the groups in \Go{en-eq-840-9}{(9)} has not yet been fixed, we call the pair \(\mathfrak{G}_{p^{\nu}}\) and \(\mathfrak{G}_{p^{\nu}}'\). Their common elements form the intersection of the two groups, contained as a divisor in each. Let its order be \(p^{\lambda}\),
\[\mathfrak{D}(\mathfrak{G}_{p^{\nu}},\mathfrak{G}_{p^{\nu}}')=\mathfrak{G}_{p^{\lambda}}.\tag{10}\]
Since \(\mathfrak{G}_{p^{\nu}}\) and \(\mathfrak{G}_{p^{\nu}}'\) are distinct and, as noted, have more than the element 1 in common, we have
\[\EqKey{en-eq-840-11}0<\lambda<\nu.\tag{11}\]

The intersection
\[\mathfrak{D}_{a}=\mathfrak{D}\left(\mathfrak{G}_{p^{\nu}},\mathfrak{G}_{p^{\nu}}^{(a)}\right)\]
of \(\mathfrak{G}_{p^{\nu}}\) with any further group \Go{en-eq-840-9}{(9)} then has order at most \(p^{\lambda}\) and is therefore a divisor of \(\mathfrak{G}_{p^{\nu}}\) whose index \(s_{a}\) is at least \(p^{\nu-\lambda}\) and may be a higher power of \(p\). Apply to \(\mathfrak{G}_{p^{\nu}}\) the argument we have used several times, for example for the group then denoted by \(\mathfrak{G}_{\mu}\) at the beginning of this section. We get for the index \(q\) of \(\mathfrak{G}_{p^{\nu}}\) as a divisor of \(\mathfrak{G}_{p^{\nu}q}\) an expression
\[q=1+s_{a}+s_{b}+\cdots\]
where the numbers \(s_{a}\), \(s_{b}\), \(\cdots\) are the indices of certain intersections \(\mathfrak{D}\left(\mathfrak{G}_{p^{\nu}},\mathfrak{G}_{p^{\nu}}^{(a)}\right)\), \(\mathfrak{D}\left(\mathfrak{G}_{p^{\nu}},\mathfrak{G}_{p^{\nu}}^{(b)}\right)\), \(\cdots\) as divisors of \(\mathfrak{G}_{p^{\nu}}\). These indices \(s_{a}\), \(s_{b}\), \(\cdots\) are divisible by \(p^{\nu-\lambda}\). Thus \(q\) is greater than \(p^{\nu-\lambda}\),
\[q>p^{\nu-\lambda}\tag{12}\]
and taking \Go{en-eq-839-8}{(8)} and \Go{en-eq-840-11}{(11)} into account we record
\[\EqKey{en-eq-841-13}0\leqq\varkappa<\lambda<\nu.\tag{13}\]

Now we use the same argument once more for \(\mathfrak{G}_{p^{\lambda}}\) as a divisor of index \(p^{\nu-\lambda}\) of \(\mathfrak{G}_{p^{\nu}}\). Take one of the cosets
\[\mathfrak{G}_{p^{\lambda}},\mathfrak{G}_{p^{\lambda}}\cdot U_{1},\mathfrak{G}_{p^{\lambda}}\cdot U_{2},\cdots\]
say \(\mathfrak{G}_{p^{\lambda}}\cdot U_{a}\), multiply it in turn by the elements of \(\mathfrak{G}_{p^{\lambda}}\) and see how many of the cosets just listed we can get in this way. Clearly we get just one coset if \(\mathfrak{G}_{p^{\lambda}}\) is permutable with \(U_{a}\), and otherwise a number divisible by \(p\). Thus we express the index \(p^{\nu-\lambda}\) of \(\mathfrak{G}_{p^{\lambda}}\) as a divisor of \(\mathfrak{G}_{p^{\nu}}\) in the familiar form
\[p^{\nu-\lambda}=1+s_{a}+s_{b}+\cdots\]
where here \(s_{a}\), \(s_{b}\), \(\cdots\) are equal to 1 or divisible by \(p\). It is clear that in the last equation at least \((p-1)\) terms in addition to the first must equal 1. Thus \NFolio{FR1}{303}there are elements in \(\mathfrak{G}_{p^{\nu}}\) permutable with \(\mathfrak{G}_{p^{\lambda}}\) that do not belong to \(\mathfrak{G}_{p^{\lambda}}\). Hence a divisor \(\mathfrak{G}_{p^{\sigma}}\) in \(\mathfrak{G}_{p^{\nu}}\) exists \emph{that in turn contains \(\mathfrak{G}_{p^{\lambda}}\) as a proper normal divisor.} The group \(\mathfrak{G}_{p^{\sigma}}\) cannot be contained in any other group \Go{en-eq-840-9}{(9)}, since no two of those groups can have a divisor of order \(>p^{\lambda}\) in common.

In the same way we establish the existence of a divisor \(\mathfrak{G}_{p^{\tau}}\) of \(\mathfrak{G}_{p^{\nu}}'\) that in turn contains \(\mathfrak{G}_{p^{\lambda}}\) as a proper normal divisor, and of the groups \Go{en-eq-840-9}{(9)} is contained only in \(\mathfrak{G}_{p^{\nu}}'\). As on \Go{en-f-FR1-285}{p. 285}, by the product \(\mathfrak{G}_{p^{\sigma}}\cdot\mathfrak{G}_{p^{\tau}}\) we mean the group we get by composing the elements of \(\mathfrak{G}_{p^{\sigma}}\) and \(\mathfrak{G}_{p^{\tau}}\) with one another in all possible ways. We could call \(\mathfrak{G}_{p^{\sigma}}\cdot\mathfrak{G}_{p^{\tau}}\) the ``\emph{least common multiple}'' of the two groups \(\mathfrak{G}_{p^{\sigma}}\), \(\mathfrak{G}_{p^{\tau}}\). Clearly \(\mathfrak{G}_{p^{\lambda}}\) is permutable with all elements of \(\mathfrak{G}_{p^{\sigma}}\cdot\mathfrak{G}_{p^{\tau}}\) as well, so it is contained in this group as a normal divisor.

The order of the group \(\mathfrak{G}_{p^{\sigma}}\cdot\mathfrak{G}_{p^{\tau}}\) cannot be a power of \(p\). Otherwise by Sylow's theorem on \Go{en-f-FR1-294}{p. 294} the group would have to be contained in at least one of the groups \Go{en-eq-840-9}{(9)}. But this is impossible, for as we have seen no group \Go{en-eq-840-9}{(9)} contains both \(\mathfrak{G}_{p^{\sigma}}\) and \(\mathfrak{G}_{p^{\tau}}\). Thus the order of the group \(\mathfrak{G}_{p^{\sigma}}\cdot\mathfrak{G}_{p^{\tau}}\) has the form \(p^{\mu}\cdot q\), where \(\mu\geqq\sigma\) and \(\mu\geqq\tau\), so in any case \(\mu>\lambda\) and therefore by \Go{en-eq-841-13}{(13)} also \(\mu>\varkappa\). Now \(p^{\varkappa}q\) is the greatest order divisible by \(q\) that occurs for a ``proper'' divisor of \(\mathfrak{G}_{p^{\nu}q}\). \emph{Thus \(\mu=\nu\), that is, \(\mathfrak{G}_{p^{\sigma}}\cdot\mathfrak{G}_{p^{\tau}}\) is the whole group, and contrary to our assumption we have found in} \(\mathfrak{G}_{p^{\lambda}}\) \emph{a ``normal divisor'' of the whole group.} No group \(\mathfrak{G}_{p^{\nu}q}\) can therefore be simple, and we have shown that all these groups are metacyclic.

\Head{\SecKey{3.1-s14}\HeadMark{3.1-h845}{§ 14. Simple Groups of Low Order}§ 14. Simple Groups of Low Order.}
The problem of enumerating the different possible groups \(\mathfrak{G}_{m}\) of a given order \(m\) and describing their structure was treated by \Sp{Hölder} in several extensive investigations\Fn{``Die einfachen Gruppen im ersten und zweiten Hundert der Ordnungszahlen,''\Qm{33} Math. Ann., vol. 40 (1891). ``Die Gruppen der Ordnungen \(p^{3}\), \(pq^{2}\), \(pqr\), \(p^{4}\),''\Qm{34} Math. Ann., vol. 43 (1893). ``Bildung zusammengesetzter Gruppen,'' Math. Ann., vol. 46 (1894). ``Die Gruppen mit quadratfreier Ordnungszahl,''\Qm{35} Göttinger Nachr. of 1895.}\Qt{33}{``The simple groups in the first and second hundred of the orders''}\Qt{34}{``The groups of the orders \(p^{3}\), \(pq^{2}\), \(pqr\), \(p^{4}\)''}\Qt{35}{``The groups of square-free order''}. Two isomorphic groups count as the same, since for now we are concerned only with the general law of composition of the elements and have yet to consider the particular meaning the elements may have.

It is a curious fact and one fundamental to what follows \emph{that among groups of low order the metacyclic groups greatly predominate in number (counting the cyclic groups \(\mathfrak{G}_{p}\)), while nonmetacyclic groups occur only here and there.} Yet each new nonmetacyclic group gives rise to a new and \NFolio{FR1}{304}important algebraic problem, while metacyclic groups, as we have noted, lead to ``algebraically solvable'' equations. It is therefore of great interest to know all the nonmetacyclic groups, at least those of low order. In particular, the lowest-order groups of this kind are \emph{simple} groups. So the question has been posed as one of finding the simple groups of low order. Of course, we must again count the cyclic groups of prime order as metacyclic and hence exclude them here. Simple groups of composite order \(m\) are always nonmetacyclic. On the other hand, every nonmetacyclic composite group must have simple groups of composite order among the complements of consecutive terms of its composition series. Finding such groups thus matters for the nonmetacyclic composite groups too.

If the order \(m\) is a prime \(p\) or a prime power \(p^{\nu}\), is squarefree, or finally has the form \(p^{\nu}\cdot q\), by \Go{en-3.1-s13}{§ 13} only metacyclic \(\mathfrak{G}_{m}\) occur. If we set aside these cases, only the six orders
\[36,\quad 60,\quad 72,\quad 84,\quad 90,\quad 100\]
remain among the first hundred orders. But it will even turn out \emph{that there is only one simple group \(\mathfrak{G}_{60}\) of order 60, and that the other five orders again give only metacyclic groups.}

By Sylow's theorem on \Go{en-f-FR1-294}{p. 294}, a group \(\mathfrak{G}_{36}\) has in all \(\tau=3k+1\) conjugate \(\mathfrak{G}_{9}\). If \(\tau=1\), then \(\mathfrak{G}_{9}\) is a normal divisor and \(\mathfrak{G}_{36}\) is therefore composite. Since \(\tau\) denotes the index of the divisor of the whole group called \(\mathfrak{G}_{\mu}\) on \Go{en-f-FR1-292}{p. 292} ff., in the present case of \(\mathfrak{G}_{36}\), \(\tau\) is a divisor of 4. Thus only \(\tau=4\) remains, so we find four conjugate \(\mathfrak{G}_{9}\) in \(\mathfrak{G}_{36}\). We write the cosets of the first of them as
\[\EqKey{en-eq-849-1}\mathfrak{G}_{9}=\mathfrak{G}_{9}\cdot U_{0},\quad \mathfrak{G}_{9}\cdot U_{1},\quad \mathfrak{G}_{9}\cdot U_{2},\quad \mathfrak{G}_{9}\cdot U_{3}\tag{1}\]
and then the four conjugate groups are
\[\EqKey{en-eq-849-2}\mathfrak{G}_{9},\quad U_{1}^{-1}\cdot\mathfrak{G}_{9}\cdot U_{1},\quad U_{2}^{-1}\cdot\mathfrak{G}_{9}\cdot U_{2},\quad U_{3}^{-1}\cdot\mathfrak{G}_{9}\cdot U_{3}.\tag{2}\]
Multiply the four cosets \Go{en-eq-849-1}{(1)} by all 36 elements \(S\) of \(\mathfrak{G}_{36}\) in turn. The system corresponding to any one \(S\),
\[\mathfrak{G}_{9}\cdot U_{0}\cdot S,\quad \mathfrak{G}_{9}\cdot U_{1}\cdot S,\quad \mathfrak{G}_{9}\cdot U_{2}\cdot S,\quad \mathfrak{G}_{9}\cdot U_{3}\cdot S\]
gives the four cosets \Go{en-eq-849-1}{(1)} again in some order, so each element \(S\) of \(\mathfrak{G}_{36}\) gives a permutation of the four cosets \Go{en-eq-849-1}{(1)}. Since there are only 24 permutations of four things, we can find two distinct elements \(S_{i}\) and \(S_{k}\) giving the same permutation,
\[\mathfrak{G}_{9}\cdot U_{a}\cdot S_{i}=\mathfrak{G}_{9}\cdot U_{a}\cdot S_{k},\quad a=0,1,2,3.\]
\NFolio{FR1}{305}It follows for the element \(S_{i}\cdot S_{k}^{-1}=S_{l}\) different from 1 that
\[(U_{a}^{-1}\cdot\mathfrak{G}_{9}\cdot U_{a})\cdot S_{l}=U_{a}^{-1}\cdot\mathfrak{G}_{9}\cdot U_{a},\quad a=0,1,2,3\]
so \(S_{l}\) is contained in all four groups \Go{en-eq-849-2}{(2)}. These groups therefore have an intersection \(\mathfrak{G}_{\mu}\) with \(\mu>1\) that by \Go{en-f-FR1-275}{p. 275} is a normal divisor of \(\mathfrak{G}_{36}\). Thus \(\mathfrak{G}_{36}\) is not simple. Now the two groups \(\mathfrak{G}_{36}/\mathfrak{G}_{\mu}\) and \(\mathfrak{G}_{\mu}\) are metacyclic, so it follows that \emph{every group \(\mathfrak{G}_{36}\) of order 36 is metacyclic.}

If a \(\mathfrak{G}_{60}\) is composite, then since all groups of lower order are metacyclic, it is certainly metacyclic itself. Our second question is therefore whether there can be simple groups \(\mathfrak{G}_{60}\) of order 60. By Sylow's theorem (\Go{en-f-FR1-294}{p. 294}) such a \(\mathfrak{G}_{60}\) has in all \(\tau=5k+1\) conjugate divisors \(\mathfrak{G}_{5}\). Since \(\tau=1\) would give a ``normal divisor'' \(\mathfrak{G}_{5}\) and \(\tau\) must be a divisor of 12, the only possibility is \(\tau=6\). So we have six conjugate divisors \(\mathfrak{G}_{5}\), giving 24 elements of period 5 in addition to the identity element. There are also \(\tau=3k+1\) conjugate \(\mathfrak{G}_{3}\), where \(\tau\) is a divisor of 20 different from 1. Thus the only possibilities are \(\tau=4\) and \(\tau=10\). But if \(\tau=4\), each \(\mathfrak{G}_{3}\) would be a normal divisor of a \(\mathfrak{G}_{15}\). By Frobenius's theorem such a \(\mathfrak{G}_{15}\) would have to contain a normal divisor \(\mathfrak{G}_{5}\), but each \(\mathfrak{G}_{5}\) is contained as a normal divisor only in a \(\mathfrak{G}_{10}\), as we will see in a moment. Thus \(\tau=10\). In \(\mathfrak{G}_{60}\) there are 10 conjugate \(\mathfrak{G}_{3}\) that give 20 elements of period 3 in addition to the identity. This leaves another \(60-1-24-20=15\) elements available.

Each \(\mathfrak{G}_{5}\), being one of 6 conjugate groups, is contained as a normal divisor in a \(\mathfrak{G}_{10}\), which by Frobenius's theorem contains one and only one \(\mathfrak{G}_{5}\). Thus there are six conjugate \(\mathfrak{G}_{10}\) of this kind. If the \(\mathfrak{G}_{10}\) were cyclic, each \(\mathfrak{G}_{10}\) would have four elements of period 10, and no two \(\mathfrak{G}_{10}\) would share any of these elements. This would give 24 elements of period 10, when only 15 elements are still available. Thus the \(\mathfrak{G}_{10}\) are not cyclic, and each can contain beyond its normal divisor \(\mathfrak{G}_{5}\) only five elements of period 2. If in one such \(\mathfrak{G}_{10}\), \(S\) generates \(\mathfrak{G}_{5}\) and \(T\) is one of the elements of period 2, the five elements of period 2 are given by
\[T,\quad T\cdot S,\quad T\cdot S^{2},\quad T\cdot S^{3},\quad T\cdot S^{4}.\]
From \(S^{4}=S^{-1}\), \(T^{2}=1\), \((T\cdot S)^{2}=1\) we easily deduce
\[T\cdot S\cdot T\cdot S=1,\quad S\cdot T\cdot S^{-1}=T\cdot S^{3}\]
so that \(T\cdot S^{3}\) is conjugate to \(T\). We also easily find
\[S^{2}\cdot T\cdot S^{-2}=T\cdot S,\quad S^{3}\cdot T\cdot S^{-3}=T\cdot S^{4},\quad S^{4}\cdot T\cdot S^{-4}=T\cdot S^{2}.\]
Thus the five elements of period 2 in a given \(\mathfrak{G}_{10}\) are all conjugate, and hence so are all the elements of period 2 contributed by the \(\mathfrak{G}_{10}\).

\NFolio{FR1}{306}If each element of period 2 occurred in only one \(\mathfrak{G}_{10}\), we would have 30 conjugate elements of that period, though only 15 elements are still available. If \(T\) occurred in three of the six groups \(\mathfrak{G}_{10}\), every element conjugate to \(T\) would likewise occur in three groups \(\mathfrak{G}_{10}\). This follows because transforming \(\mathfrak{G}_{60}\) by one of its elements maps it isomorphically to itself. Now let us call the six conjugate \(\mathfrak{G}_{10}\) by the names \(\mathfrak{G}_{10}\), \(\mathfrak{G}_{10}'\), \(\mathfrak{G}_{10}''\), \(\cdots\), \(\mathfrak{G}_{10}^{(5)}\) and assume \(T\) occurs, say, in \(\mathfrak{G}_{10}\), \(\mathfrak{G}_{10}'\), \(\mathfrak{G}_{10}''\). Then \(T\cdot S\) cannot occur in \(\mathfrak{G}_{10}'\) or \(\mathfrak{G}_{10}''\) because along with \(T\) and \(T\cdot S\) they would also contain \(T\cdot(T\cdot S)=S\), and yet \(S\) is found only in \(\mathfrak{G}_{10}\). So let \(T\cdot S\) also occur in \(\mathfrak{G}_{10}'''\), \(\mathfrak{G}_{10}^{(4)}\). Now even if \(T\cdot S^{2}\) occurs in \(\mathfrak{G}_{10}^{(5)}\), it must also occur in one of the groups \(\mathfrak{G}_{10}'\), \(\mathfrak{G}_{10}''\), \(\cdots\), \(\mathfrak{G}_{10}^{(4)}\), and hence occur together with \(T\) or \(T\cdot S\). But then that group also contains
\[T\cdot(T\cdot S^{2})=S^{2}\text{ or }(T\cdot S)\cdot(T\cdot S^{2})=(T\cdot S)^{2}\cdot S=S\]
which is impossible since \(S\), as noted, occurs only in \(\mathfrak{G}_{10}\). Still less can each element of period 2 occur in more than three of the six groups \(\mathfrak{G}_{10}\). The sole possibility left is that each element of period 2 occurs in \emph{two} groups \(\mathfrak{G}_{10}\). We have thus found 15 conjugate elements of period 2 in \(\mathfrak{G}_{60}\) and hence 15 conjugate \(\mathfrak{G}_{2}\). This accounts for all 60 elements. \emph{A simple group \(\mathfrak{G}_{60}\) has as cyclic divisors 6 conjugate \(\mathfrak{G}_{5}\), 10 conjugate \(\mathfrak{G}_{3}\), and 15 conjugate \(\mathfrak{G}_{2}\).}

Conversely, it is easy to prove the following theorem: \emph{A group \(\mathfrak{G}_{60}\) that has the three kinds of conjugate cyclic divisors just mentioned is necessarily simple.} For a normal divisor \(\mathfrak{G}_{\mu}\) of \(\mathfrak{G}_{60}\) contains either all six conjugate \(\mathfrak{G}_{5}\) or none, hence either all 24 elements of period 5 or none. Likewise \(\mathfrak{G}_{\mu}\) contains either all 20 elements of period 3 or none, and finally either all 15 elements of period 2 or none. The order \(\mu\) thus has the form
\[\mu=1+24\cdot\varepsilon_{1}+20\cdot\varepsilon_{2}+15\cdot\varepsilon_{3}\]
where the \(\varepsilon\) stand for either 0 or 1. But this gives a divisor \(\mu\) of 60 only if \(\varepsilon_{1}=\varepsilon_{2}=\varepsilon_{3}=0\) or \(\varepsilon_{1}=\varepsilon_{2}=\varepsilon_{3}=1\). Thus \(\mathfrak{G}_{60}\) has only the normal divisors \(\mathfrak{G}_{1}\) and \(\mathfrak{G}_{60}\), that is, it is simple.

The question now is whether there is even one \(\mathfrak{G}_{60}\) with these properties, or perhaps several. We already encountered one such group on \Go{en-f-FR1-266}{p. 266} in the \emph{group \(\mathfrak{G}_{60}\) of rotations taking a regular icosahedron into itself}. Five faces meet at each vertex of the icosahedron. The rotations taking the icosahedron into itself about an axis joining two opposite vertices give a cyclic divisor \(\mathfrak{G}_{5}\). But there are six such axes in all and hence six conjugate \(\mathfrak{G}_{5}\). The 20 faces are equilateral triangles. Rotations about an axis joining two face centers thus give \NFolio{FR1}{307}a \(\mathfrak{G}_{3}\), and the 10 axes of this kind give 10 conjugate \(\mathfrak{G}_{3}\). Finally, each axis joining the midpoints of two edges gives a \(\mathfrak{G}_{2}\), and the 15 axes of this kind in the icosahedron give 15 conjugate \(\mathfrak{G}_{2}\). If we call the group of all rotations that take the icosahedron into itself the ``\emph{icosahedral group},'' we have the theorem: \emph{The icosahedral group is a simple group \(\mathfrak{G}_{60}\) of order 60.}

The following argument prepares the way for deciding whether there can be other simple groups \(\mathfrak{G}_{60}\). Each element \(S\) of period 2 generates a \(\mathfrak{G}_{2}\) that, as one of 15 conjugate groups, is a normal divisor of a \(\mathfrak{G}_{4}\). This \(\mathfrak{G}_{4}\) contains two elements of period 2 beyond those in \(\mathfrak{G}_{2}\). If one of these elements is \(T\), the other is \(S\cdot T=U\). Since \(S\) and \(T\) commute, and \(S\) and \(U\) do too, it is easy to see that \(T\) also commutes with \(U\). So we get the same \(\mathfrak{G}_{4}\) if we start with \(T\) or \(U\) instead of \(S\). \emph{The 15 elements of period 2, grouped in threes, give five conjugate Abelian groups \(\mathfrak{G}_{4}\).}

Each \(\mathfrak{G}_{4}\), as one of five conjugate groups, is contained as a normal divisor in a \(\mathfrak{G}_{12}\). Choose the group \(\mathfrak{G}_{4}\) consisting of 1, \(S\), \(T\), \(U\) and let \(V\) be a further element of the corresponding \(\mathfrak{G}_{12}\). None of the elements \(S\), \(T\), \(U\) commutes with \(V\). But since \(V\cdot\mathfrak{G}_{4}\cdot V^{-1}=\mathfrak{G}_{4}\), transformation by \(V\) permutes the elements \(S\), \(T\), \(U\). If, say, \(V\cdot S\cdot V^{-1}=T\), then \(V\cdot T\cdot V^{-1}\) cannot equal \(S\), since otherwise we would have \(V\cdot U\cdot V^{-1}=U\). So we have
\[V\cdot S\cdot V^{-1}=T,\quad V\cdot T\cdot V^{-1}=U,\quad V\cdot U\cdot V^{-1}=S\]
from which we easily deduce \(V^{3}\cdot S\cdot V^{-3}=S\). Thus \(V^{3}\) belongs to \(\mathfrak{G}_{4}\) and is necessarily the identity element, since a simple \(\mathfrak{G}_{60}\) has no element of period 6. Hence all the elements of \(\mathfrak{G}_{12}\) that do not belong to \(\mathfrak{G}_{4}\) have period 3. \emph{Every simple \(\mathfrak{G}_{60}\) has a system of five conjugate divisors \(\mathfrak{G}_{12}\), each of which contains a commutative normal divisor \(\mathfrak{G}_{4}\) and four cyclic \(\mathfrak{G}_{3}\) besides.} Each group \(\mathfrak{G}_{3}\) therefore occurs in two groups \(\mathfrak{G}_{12}\).

If \(\mathfrak{G}_{12}\) is the first of the five groups and \(S\) again denotes any element of period 5, then \(\mathfrak{G}_{12}\) is not permutable with \(S\), since \(\mathfrak{G}_{12}\) is permutable only with its own elements. It follows that the five groups
\[\EqKey{en-eq-857-3}\mathfrak{G}_{12},\quad S\cdot\mathfrak{G}_{12}\cdot S^{-1}=\mathfrak{G}_{12}',\quad S^{2}\cdot\mathfrak{G}_{12}\cdot S^{-2}=\mathfrak{G}_{12}'',\cdots,\quad S^{4}\cdot\mathfrak{G}_{12}\cdot S^{-4}=\mathfrak{G}_{12}^{(4)}\tag{3}\]
are all distinct and thus constitute our system of five conjugate \(\mathfrak{G}_{12}\). Now transform the five groups \(\mathfrak{G}_{12}\), \(\mathfrak{G}_{12}'\), \(\cdots\), \(\mathfrak{G}_{12}^{(4)}\) in turn by the 60 elements \(S_{0}=1\), \(S_{1}\), \(S_{2}\), \(\cdots\), \(S_{59}\) of \(\mathfrak{G}_{60}\), and for each element we find a corresponding permutation of the five groups. No two distinct elements \(S_{i}\) and \(S_{k}\) can give the same permutation. Otherwise the element \(S_{i}^{-1}\cdot S_{k}\), different from 1, would give the ``identity'' permutation and would therefore be contained in all the \(\mathfrak{G}_{12}\). Yet the intersection of the five \(\mathfrak{G}_{12}\) consists of \(\mathfrak{G}_{1}\) alone. Thus we are led to 60 distinct permutations of the five groups \Go{en-eq-857-3}{(3)}.

\NFolio{FR1}{308}Transforming by the element \(S\) of period 5 permutes the groups \Go{en-eq-857-3}{(3)} ``cyclically.'' By \Go{en-f-FR1-49}{p. 49} such a permutation of five things is an ``even'' permutation. If we transform by an element \(T\) of period 2 from \(\mathfrak{G}_{12}\) (which therefore does not occur in the other four groups), \(\mathfrak{G}_{12}\) goes over into itself while the remaining four \(\mathfrak{G}_{12}\) exchange places in pairs. This is again an ``even'' permutation. If we transform by an element \(U\) of period 3 from \(\mathfrak{G}_{12}\), it occurs in a second \(\mathfrak{G}_{12}\) as well, but in none of the last three. So those two \(\mathfrak{G}_{12}\) go into themselves while the last three are permuted cyclically. Again the permutation is even. By repeatedly composing the elements \(S\), \(T\), \(U\) we can reach the whole of \(\mathfrak{G}_{60}\), since there can be no divisor of order \(2\cdot 3\cdot 5=30\)\Fn{A divisor \(\mathfrak{G}_{30}\) would be its own normalizer (cf. \Go{en-f-FR1-289}{p. 289}) and hence one of two conjugate divisors. But by Frobenius's theorem (\Go{en-f-FR1-295}{p. 295}) the group \(\mathfrak{G}_{30}\) contains only one cyclic divisor \(\mathfrak{G}_{5}\), so the two \(\mathfrak{G}_{30}\) contain only two, whereas there are six conjugate \(\mathfrak{G}_{5}\).}. In the chapter after next we return to permutation groups in detail. Let us anticipate the result here: \emph{The simple \(\mathfrak{G}_{60}\) can be represented as the group of the 60 even permutations of five things.}

For the time being, however, we consider the groups independently of the particular way they are represented and so count isomorphic groups as the same. From this point of view we have the theorem: \emph{There is one and only one simple group \(\mathfrak{G}_{60}\) of order 60. It can be represented as the ``icosahedral group'' or as the group of even permutations of five things.}

The next two cases, \(m=72\) and \(m=84\), are easily disposed of. By Sylow's theorem a simple \(\mathfrak{G}_{72}\) would have to contain \((3k+1)\) conjugate \(\mathfrak{G}_{9}\), where \((3k+1)\) would be a divisor of 8 different from 1. Thus \(3k+1=4\) and there would be four conjugate \(\mathfrak{G}_{9}\). Each group \(\mathfrak{G}_{9}\) would then be a normal divisor of a \(\mathfrak{G}_{18}\). A contradiction already follows on multiplying the four cosets \(\mathfrak{G}_{18}\), \(\mathfrak{G}_{18}\cdot U_{1}\), \(\mathfrak{G}_{18}\cdot U_{2}\), \(\mathfrak{G}_{18}\cdot U_{3}\) by all 72 elements of \(\mathfrak{G}_{72}\). Simplicity would require all 72 resulting permutations to be distinct, but there are only 24 permutations of four things. It is just as easy to see that a simple \(\mathfrak{G}_{84}\) is impossible. It would have to have \((7k+1)\) conjugate \(\mathfrak{G}_{7}\), where \((7k+1)\) is a divisor of 12 different from 1. There is no such divisor.

The case \(m=90\) takes somewhat more work. By Sylow's theorem on \Go{en-f-FR1-294}{p. 294} a simple \(\mathfrak{G}_{90}\) would have to contain six conjugate cyclic divisors \(\mathfrak{G}_{5}\), each with a \(\mathfrak{G}_{15}\) as its normalizer. Since by Frobenius's theorem \(\mathfrak{G}_{15}\) contains just one divisor \(\mathfrak{G}_{5}\), there are likewise six conjugate \(\mathfrak{G}_{15}\). If \(S\) generates \(\mathfrak{G}_{5}\) in a first \(\mathfrak{G}_{15}\) and \(T\) is an element of period 3 occurring in \(\mathfrak{G}_{15}\) by Sylow's theorem on \Go{en-f-FR1-291}{p. 291}, then since \(T\cdot\mathfrak{G}_{5}\cdot T^{-1}=\mathfrak{G}_{5}\) the equation
\[T\cdot S\cdot T^{-1}=S^{a}\]
\NFolio{FR1}{309}must hold, where \(a\) is one of 1, 2, 3, 4. We easily deduce
\[T^{3}\cdot S\cdot T^{-3}=S^{a^{3}}\]
and since \(T^{3}=1\), we have \(a^{3}\equiv 1 \pmod{5}\). But by Fermat's theorem \(a^{4}\equiv 1 \pmod{5}\), so \(a=1\), and therefore \(S\) and \(T\) commute. Now \(S\cdot T\) is an element of \(\mathfrak{G}_{15}\) different from 1 that satisfies the conditions
\[\begin{aligned}(S\cdot T)^{3}&=S^{3}\cdot T^{3}=S^{3}\neq 1,\\ (S\cdot T)^{5}&=S^{5}\cdot T^{5}=T^{2}\neq 1.\end{aligned}\]
Thus \(S\cdot T\) has neither period 3 nor period 5, so the period of \(S\cdot T\) is 15. Accordingly \(\mathfrak{G}_{90}\) would have to contain six conjugate cyclic \(\mathfrak{G}_{15}\). Each \(\mathfrak{G}_{15}\) contains eight elements of period 15 (corresponding to the eight residue classes \(\mkern-8mu\mon{15}\) coprime to 15). No two \(\mathfrak{G}_{15}\) can have one of these elements in common, so we find 48 elements of period 15. In addition the \(\mathfrak{G}_{5}\) give 24 elements of period 5. Each \(\mathfrak{G}_{15}\) also contains a \(\mathfrak{G}_{3}\). If each \(\mathfrak{G}_{3}\) belonged to two \(\mathfrak{G}_{15}\), then we would have only three conjugate \(\mathfrak{G}_{3}\), and each would be a normal divisor of a \(\mathfrak{G}_{30}\). The usual argument based on the cosets \(\mathfrak{G}_{30}\), \(\mathfrak{G}_{30}\cdot U_{1}\), \(\mathfrak{G}_{30}\cdot U_{2}\) shows that this is impossible. Still less can each \(\mathfrak{G}_{3}\) belong to three \(\mathfrak{G}_{15}\) or even to all of them. Thus we have six conjugate \(\mathfrak{G}_{3}\), which give 12 elements of period 3. Together with the identity element the \(\mathfrak{G}_{15}\) give a total of \(1+12+24+48=85\) elements, leaving only five available.

These last five elements would have to have period 2. For \(\mathfrak{G}_{90}\) must contain an odd number of such elements. But that number cannot equal 1 or 3. In the first case there would be a normal divisor \(\mathfrak{G}_{2}\). In the second we would infer the existence of a \(\mathfrak{G}_{30}\), which cannot occur, as we have just seen.

Finally, by Sylow's theorem on \Go{en-f-FR1-294}{p. 294} there would be ten conjugate \(\mathfrak{G}_{9}\), each containing four of the six \(\mathfrak{G}_{3}\), since there are no elements of period 9. Here we reach a contradiction. For if each \(\mathfrak{G}_{3}\) occurs in \(\nu\) groups \(\mathfrak{G}_{9}\), then we have \(10\cdot 4:\nu\) conjugate \(\mathfrak{G}_{3}\), and this number cannot equal 6. Thus the assumption of a simple \(\mathfrak{G}_{90}\) is untenable, and every \(\mathfrak{G}_{90}\) is therefore metacyclic.

The case \(m=100\) is again quite simple. By Sylow's theorem every \(\mathfrak{G}_{100}\) has a normal divisor \(\mathfrak{G}_{25}\) and is therefore composite and metacyclic.

Hölder's first paper mentioned on \Go{en-f-FR1-303}{p. 303} also deals with the second hundred orders. Here too only one simple group was found, namely a \(\mathfrak{G}_{168}\) of order 168. There is also, however, a composite but nonmetacyclic \(\mathfrak{G}_{120}\), which can be represented as the group of the 120 permutations of five things and contains the simple \(\mathfrak{G}_{60}\) as a normal divisor.

\NFolio{FR1}{310}\Sp{Cole} extended Hölder's investigations to the next three hundreds and then on to order 660\Fn{Cf. his papers ``Simple groups from order 201 to order 500'' and ``Simple groups as far as order 660'' in the Amer. Journ. of Math., vols. 14 and 15 (1892 and 1893).}. Up to order 500 only one simple group was found, a \(\mathfrak{G}_{360}\) that can be represented as the group of even permutations of six things. The next simple groups to become known are a \(\mathfrak{G}_{504}\) and a \(\mathfrak{G}_{660}\). All these groups
\[\mathfrak{G}_{60},\quad \mathfrak{G}_{168},\quad \mathfrak{G}_{360},\quad \mathfrak{G}_{504},\quad \mathfrak{G}_{660},\quad \cdots\]
are of the greatest interest for the further course of our algebraic investigations. They will stand at the center of the investigations in the second volume.

\selectlanguage{english}\frenchspacing
\UnitStart{3.2}{PART THREE, CHAPTER 2}{3.2. Abelian Groups}
\Source{Braunschweig: Vieweg, 1924, pp.~310--328}
\PaperTitle{Chapter Two.\NL Abelian Groups.}
\Head{\SecKey{3.2-s1}\HeadMark{3.2-h867}{§ 1. The Metacyclic Character of Abelian Groups}§ 1. The Metacyclic Character of Abelian Groups.}
A group \(\mathfrak{G}_{m}\) is to be called Abelian or commutative if every two of its elements commute with one another. An Abelian group consists entirely of isolated elements (cf. \Go{en-f-FR1-288}{p. 288}), and every one of its divisors is a normal divisor. If \(S_{1}\), \(S_{2}\), \(\cdots\), \(S_{k}\) are any elements of \(\mathfrak{G}_{m}\) of periods \(\nu_{1}\), \(\nu_{2}\), \(\cdots\), \(\nu_{k}\), then the period of \(S_{1}\cdot S_{2}\cdots S_{k}\) divides the least common multiple \(v\) of \(\nu_{1}\), \(\nu_{2}\), \(\cdots\), \(\nu_{k}\). For we plainly have the equation
\[(S_{1}\cdot S_{2}\cdots S_{k})^{v}=S_{1}^{v}\cdot S_{2}^{v}\cdots S_{k}^{v}=1.\]

Let \(\mathfrak{G}_{\mu_{1}}\), \(\mathfrak{G}_{\mu_{2}}\), \(\cdots\), \(\mathfrak{G}_{\mu_{i}}\) now be any divisors of \(\mathfrak{G}_{m}\), and let any two of the \(i\) numbers \(\mu_{1}\), \(\mu_{2}\), \(\cdots\), \(\mu_{i}\) be coprime to one another. By the product \(\mathfrak{G}_{\mu_{1}}\cdot\mathfrak{G}_{\mu_{2}}\cdots\mathfrak{G}_{\mu_{i}}\) we mean, as on \Go{en-f-FR1-285}{p. 285}, the group of all elements we can get as symbolic products of any elements of \(\mathfrak{G}_{\mu_{1}}\), \(\mathfrak{G}_{\mu_{2}}\), \(\cdots\), \(\mathfrak{G}_{\mu_{i}}\). Since the commutative law applies to every such product, we can put the factors from \(\mathfrak{G}_{\mu_{1}}\) first, then those from \(\mathfrak{G}_{\mu_{2}}\), and so on. We can therefore also write any element of the product \(\mathfrak{G}_{\mu_{1}}\cdot\mathfrak{G}_{\mu_{2}}\cdots\mathfrak{G}_{\mu_{i}}\) in the form \(S_{1}\cdot S_{2}\cdots S_{i}\), where the factors \(S_{1}\), \(S_{2}\), \(\cdots\), \(S_{i}\) belong to \(\mathfrak{G}_{\mu_{1}}\), \(\mathfrak{G}_{\mu_{2}}\), \(\cdots\), \(\mathfrak{G}_{\mu_{i}}\), respectively. The product \(\mathfrak{G}_{\mu_{1}}\cdot\mathfrak{G}_{\mu_{2}}\cdots\mathfrak{G}_{\mu_{i}}\) can therefore have at most \(\mu_{1}\cdot\mu_{2}\cdots\mu_{i}\) distinct elements. But the order of the group \(\mathfrak{G}_{\mu_{1}}\cdot\mathfrak{G}_{\mu_{2}}\cdots\mathfrak{G}_{\mu_{i}}\), which contains each of the groups \(\mathfrak{G}_{\mu_{1}}\), \(\mathfrak{G}_{\mu_{2}}\), \(\cdots\), \(\mathfrak{G}_{\mu_{i}}\) as a divisor, must be divisible by each of the numbers \(\mu_{1}\), \(\mu_{2}\), \(\cdots\), \(\mu_{i}\) and thus also by their product \(\mu_{1}\cdot\mu_{2}\cdots\mu_{i}\) since any two of the numbers \(\mu\) \NFolio{FR1}{311}are coprime. We thus have the theorem: \emph{If \(\mathfrak{G}_{\mu_{1}}\), \(\mathfrak{G}_{\mu_{2}}\), \(\cdots\), \(\mathfrak{G}_{\mu_{i}}\) are divisors of the Abelian group \(\mathfrak{G}_{m}\) and every two of the \(i\) numbers \(\mu\) are coprime, then the product \(\mathfrak{G}_{\mu_{1}}\cdot\mathfrak{G}_{\mu_{2}}\cdots\mathfrak{G}_{\mu_{i}}\) is a group of order \(\mu_{1}\cdot\mu_{2}\cdots\mu_{i}\).}

Let the prime factorization of the order \(m\) now be given by
\[m=p_{1}^{n_{1}}\cdot p_{2}^{n_{2}}\cdots p_{\nu}^{n_{\nu}}.\tag{1}\]
Then by Sylow's theorem (\Go{en-f-FR1-291}{p. 291}) there are in \(\mathfrak{G}_{m}\) the \(\nu\) groups
\[\EqKey{en-eq-870-2}\mathfrak{G}_{p_{1}^{n_{1}}},\quad \mathfrak{G}_{p_{2}^{n_{2}}},\quad \cdots,\quad \mathfrak{G}_{p_{\nu}^{n_{\nu}}}.\tag{2}\]
From the theorem just stated we get the following. The whole Abelian group \(\mathfrak{G}_{m}\) can be written as the product of the \(\nu\) groups \Go{en-eq-870-2}{(2)} in the form
\[\mathfrak{G}_{m}=\mathfrak{G}_{p_{1}^{n_{1}}}\cdot\mathfrak{G}_{p_{2}^{n_{2}}}\cdots\mathfrak{G}_{p_{\nu}^{n_{\nu}}}.\tag{3}\]

Let \(\mathfrak{G}_{p^{n}}\) be any of the groups \Go{en-eq-870-2}{(2)}. By Sylow's theorem (\Go{en-f-FR1-291}{p. 291}) it contains a divisor \(\mathfrak{G}_{p^{n-1}}\). Multiplying this by the other \((\nu-1)\) groups \Go{en-eq-870-2}{(2)} gives a divisor \(\mathfrak{G}_{\frac{m}{p}}\) of \(\mathfrak{G}_{m}\), which, like all divisors, is normal. \emph{If \(p\) is a prime divisor of the order \(m\) of the Abelian group \(\mathfrak{G}_{m}\), then in \(\mathfrak{G}_{m}\) there is a normal divisor \(\mathfrak{G}_{\frac{m}{p}}\) of prime index \(p\).}

Each divisor of an Abelian group is itself Abelian, so repeated application of this theorem gives a composition series whose series of indices consists entirely of prime numbers. We thus return to the theorem already stated on \Go{en-f-FR1-287}{p. 287}: \emph{Every Abelian group \(\mathfrak{G}_{m}\) is metacyclic, and its series of indices consists of all the prime factors of \(m\), each counted with its proper multiplicity.}

\Head{\SecKey{3.2-s2}\HeadMark{3.2-h873}{§ 2. Basis of an Abelian Group}§ 2. Basis of an Abelian Group.}
We have just expressed the Abelian group \(\mathfrak{G}_{m}\) as the product of its \(\nu\) divisors \(\mathfrak{G}_{p_{1}^{n_{1}}}\), \(\mathfrak{G}_{p_{2}^{n_{2}}}\), \(\cdots\). If \(S_{1}'\), \(S_{1}''\), \(S_{1}'''\), \(\cdots\) are the elements of \(\mathfrak{G}_{p_{1}^{n_{1}}}\), and likewise \(S_{2}'\), \(S_{2}''\), \(S_{2}'''\), \(\cdots\) those of \(\mathfrak{G}_{p_{2}^{n_{2}}}\), and so on, then every element \(S\) of \(\mathfrak{G}_{m}\) can be written in one and only one way as a product
\[\EqKey{en-eq-874-1}S=S_{1}^{(i_{1})}\cdot S_{2}^{(i_{2})}\cdot S_{3}^{(i_{3})}\cdots.\tag{1}\]
This expression can be developed in an important way. \emph{For we can express the Abelian group \(\mathfrak{G}_{m}\) as the product of a certain number of ``cyclic'' groups \(\mathfrak{G}_{l_{1}}\), \(\mathfrak{G}_{l_{2}}\), \(\cdots\), \(\mathfrak{G}_{l_{k}}\),}
\[\mathfrak{G}_{m}=\mathfrak{G}_{l_{1}}\cdot\mathfrak{G}_{l_{2}}\cdots\mathfrak{G}_{l_{k}}\tag{2}\]
\emph{where the order \(m\) of the whole group is the product \(l_{1}\cdot l_{2}\cdots l_{k}\) of the orders of the cyclic groups.} Let \(S_{1}\), \(S_{2}\), \(\cdots\), \(S_{k}\) be generators of these cyclic groups. Then we can also state the theorem just given as follows: \emph{The \(l_{1}\cdot l_{2}\cdots l_{k}\) products}
\[S_{1}^{\lambda_{1}}\cdot S_{2}^{\lambda_{2}}\cdots S_{k}^{\lambda_{k}}\tag{3}\]
\NFolio{FR1}{312}\emph{formed for every combination of exponents running through the sequences}
\[\lambda_{1}=0,1,2,\cdots,l_{1}-1;\quad \lambda_{2}=0,1,2,\cdots,l_{2}-1;\quad \cdots;\quad \lambda_{k}=0,1,2,\cdots,l_{k}-1\]
\emph{give all the elements of \(\mathfrak{G}_{m}\), each exactly once.} If there is such a system of elements \(S_{1}\), \(S_{2}\), \(\cdots\), \(S_{k}\), we say it forms a ``\emph{basis}'' of the group \(\mathfrak{G}_{m}\). We may denote this basis symbolically by \((S_{1},\penalty300 S_{2},\penalty300 \cdots,\penalty300 S_{k})\).

If we can prove the existence of a basis for an Abelian group \(\mathfrak{G}_{p^{n}}\) whose order is a prime power, then the theorems stated hold for every \(\mathfrak{G}_{m}\). For by expressing in \Go{en-eq-874-1}{(1)} the \(p_{1}^{n_{1}}\) elements \(S_{1}^{(i_{1})}\) in terms of a basis of \(\mathfrak{G}_{p_{1}^{n_{1}}}\), doing the same for \(S_{2}^{(i_{2})}\), and so on, we plainly get a basis of \(\mathfrak{G}_{m}\) by bringing together the bases of all the individual groups \(\mathfrak{G}_{p_{1}^{n_{1}}}\), \(\mathfrak{G}_{p_{2}^{n_{2}}}\), \(\cdots\).

To form a basis for an Abelian group \(\mathfrak{G}_{p^{n}}\), we choose from it an element \(S_{1}\) of greatest possible period \(\mu_{1}\), which is of course a power of \(p\). The element \(S_{1}\) generates a cyclic group \(\mathfrak{G}_{\mu_{1}}\). If \(\mathfrak{G}_{p^{n}}\) is already exhausted by \(\mathfrak{G}_{\mu_{1}}\), we have in \((S_{1})\) a basis for \(\mathfrak{G}_{p^{n}}\) and call this basis a ``\emph{one-element}'' basis. Otherwise, after removing \(\mathfrak{G}_{\mu_{1}}\) there are still elements of \(\mathfrak{G}_{p^{n}}\) available. Here and below we will always denote such elements still available by \(T\).

The period of each element \(T\) still available divides \(\mu_{1}\), since it is a power of \(p\) and does not exceed the period \(\mu_{1}\) of \(S_{1}\). Thus
\[\EqKey{en-eq-877-4}T^{\mu_{1}}=1.\tag{4}\]
Of the powers \(T\), \(T^{2}\), \(\cdots\) let \(T^{\mu_{2}}\) be the lowest contained in \(\mathfrak{G}_{\mu_{1}}\). Then in any case \(\mu_{2}\leqq\mu_{1}\). The \(\mu_{2}\) cosets
\[\mathfrak{G}_{\mu_{1}},\quad \mathfrak{G}_{\mu_{1}}\cdot T,\quad \mathfrak{G}_{\mu_{1}}\cdot T^{2},\quad \cdots,\quad \mathfrak{G}_{\mu_{1}}\cdot T^{\mu_{2}-1}\]
are then all distinct and taken together give (since all the elements before us commute) a group
\[\EqKey{en-eq-877-5}\mathfrak{G}_{\mu_{1}\cdot\mu_{2}}=\mathfrak{G}_{\mu_{1}}+\mathfrak{G}_{\mu_{1}}\cdot T+\mathfrak{G}_{\mu_{1}}\cdot T^{2}+\cdots+\mathfrak{G}_{\mu_{1}}\cdot T^{\mu_{2}-1}\tag{5}\]
of order \(\mu_{1}\cdot\mu_{2}\), so that \(\mu_{2}\) is a power of \(p\) too. We now choose \(T\) so that \(\mu_{2}\) is as large as possible. Then the exponent \(\mu_{2}\) of each element \(T\) still available is a power of \(p\) and hence a divisor of this maximal exponent \(\mu_{2}\). Thus for this maximal exponent each remaining \(T\) gives a power \(T^{\mu_{2}}\) contained in \(\mathfrak{G}_{\mu_{1}}\).

In particular, for the chosen \(T\) with maximal \(\mu_{2}\), let
\[T^{\mu_{2}}=S_{1}^{a_{1}}.\tag{6}\]
Since \(\mu_{2}\) divides \(\mu_{1}\), raising to the power \(\left(\frac{\mu_{1}}{\mu_{2}}\right)\) and using \Go{en-eq-877-4}{(4)} gives
\[1=T^{\mu_{1}}=S_{1}^{\frac{a_{1}\mu_{1}}{\mu_{2}}}.\]
\NFolio{FR1}{313}Thus the exponent of \(S_{1}\) is a multiple of the period \(\mu_{1}\) of \(S_{1}\), so \(\mu_{2}\) divides \(a_{1}\). Hence
\[S_{1}^{-\frac{a_{1}}{\mu_{2}}}\cdot T=S_{2}\tag{7}\]
is an element of period \(\mu_{2}\) that we can use in place of \(T\) to form the group \Go{en-eq-877-5}{(5)},
\[\mathfrak{G}_{\mu_{1}\cdot\mu_{2}}=\mathfrak{G}_{\mu_{1}}+\mathfrak{G}_{\mu_{1}}\cdot S_{2}+\mathfrak{G}_{\mu_{1}}\cdot S_{2}^{2}+\cdots+\mathfrak{G}_{\mu_{1}}\cdot S_{2}^{\mu_{2}-1}.\tag{8}\]
This group has the ``two-element'' basis \((S_{1},S_{2})\).

If we still have \(p^{n}>\mu_{1}\cdot\mu_{2}\), then there are elements \(T\) still available, and for each of them \(T^{\mu_{2}}\) is an element of \(\mathfrak{G}_{\mu_{1}}\). Of the powers \(T\), \(T^{2}\), \(\cdots\) let \(T^{\mu_{3}}\) now be the lowest contained in \(\mathfrak{G}_{\mu_{1}\cdot\mu_{2}}\). Then certainly \(\mu_{3}\leqq\mu_{2}\). We form the group
\[\EqKey{en-eq-879-9}\mathfrak{G}_{\mu_{1}\cdot\mu_{2}\cdot\mu_{3}}=\mathfrak{G}_{\mu_{1}\cdot\mu_{2}}+\mathfrak{G}_{\mu_{1}\cdot\mu_{2}}\cdot T+\mathfrak{G}_{\mu_{1}\cdot\mu_{2}}\cdot T^{2}+\cdots+\mathfrak{G}_{\mu_{1}\cdot\mu_{2}}\cdot T^{\mu_{3}-1}\tag{9}\]
whose order divides \(p^{n}\), so that \(\mu_{3}\) too is a power of \(p\). We choose \(T\) so that \(\mu_{3}\) is as large as possible. For each \(T\) still available the exponent \(\mu_{3}\) then divides this maximal \(\mu_{3}\), so for this \(\mu_{3}\) each \(T\) gives a power \(T^{\mu_{3}}\) lying in \(\mathfrak{G}_{\mu_{1}\cdot\mu_{2}}\).

In particular, for the chosen \(T\) with maximal \(\mu_{3}\), let
\[T^{\mu_{3}}=S_{1}^{a_{1}}\cdot S_{2}^{a_{2}}.\tag{10}\]
Raising to the integer power \(\frac{\mu_{2}}{\mu_{3}}\) gives
\[T^{\mu_{2}}=S_{1}^{\frac{a_{1}\mu_{2}}{\mu_{3}}}\cdot S_{2}^{\frac{a_{2}\mu_{2}}{\mu_{3}}}.\]
Since \(T^{\mu_{2}}\) is contained in \(\mathfrak{G}_{\mu_{1}}\), the exponent of the last factor on the right must be divisible by \(\mu_{2}\), and hence \(a_{2}\) by \(\mu_{3}\). Further, we have
\[T^{\mu_{2}}=S_{1}^{\frac{a_{1}\mu_{2}}{\mu_{3}}},\quad 1=T^{\mu_{1}}=S_{1}^{\frac{a_{1}\mu_{1}}{\mu_{3}}}\]
from which we infer that \(a_{1}\) also is divisible by \(\mu_{3}\). Hence
\[S_{1}^{-\frac{a_{1}}{\mu_{3}}}\cdot S_{2}^{-\frac{a_{2}}{\mu_{3}}}\cdot T=S_{3}\tag{11}\]
is an element of period \(\mu_{3}\) that we can use in place of \(T\) to form the group \Go{en-eq-879-9}{(9)},
\[\mathfrak{G}_{\mu_{1}\cdot\mu_{2}\cdot\mu_{3}}=\mathfrak{G}_{\mu_{1}\cdot\mu_{2}}+\mathfrak{G}_{\mu_{1}\cdot\mu_{2}}\cdot S_{3}+\mathfrak{G}_{\mu_{1}\cdot\mu_{2}}\cdot S_{3}^{2}+\cdots+\mathfrak{G}_{\mu_{1}\cdot\mu_{2}}\cdot S_{3}^{\mu_{3}-1}.\tag{12}\]
This group has the three-element basis \((S_{1},S_{2},S_{3})\).

If \(\mathfrak{G}_{p^{n}}\) is still not exhausted, nothing prevents us from continuing the argument. Among the remaining elements we seek a \(T\) of which as high a power \(T^{\mu_{4}}\) as possible is contained in \(\mathfrak{G}_{\mu_{1}\cdot\mu_{2}\cdot\mu_{3}}\),
\[\EqKey{en-eq-881-13}T^{\mu_{4}}=S_{1}^{a_{1}}\cdot S_{2}^{a_{2}}\cdot S_{3}^{a_{3}}.\tag{13}\]
Then \(\mu_{4}\leqq\mu_{3}\) is again a power of \(p\), and the \(\mu_{4}\)th power of each remaining \(T\) lies in \(\mathfrak{G}_{\mu_{1}\cdot\mu_{2}\cdot\mu_{3}}\).

\NFolio{FR1}{314}From \Go{en-eq-881-13}{(13)} we have
\[T^{\mu_{3}}=S_{1}^{\frac{a_{1}\mu_{3}}{\mu_{4}}}\cdot S_{2}^{\frac{a_{2}\mu_{3}}{\mu_{4}}}\cdot S_{3}^{\frac{a_{3}\mu_{3}}{\mu_{4}}}\]
so since \(T^{\mu_{3}}\) belongs to \(\mathfrak{G}_{\mu_{1}\cdot\mu_{2}}\), \(a_{3}\) is divisible by \(\mu_{4}\). As above, we find that \(a_{2}\) and \(a_{1}\) are also multiples of \(\mu_{4}\). Thus in
\[S_{1}^{-\frac{a_{1}}{\mu_{4}}}\cdot S_{2}^{-\frac{a_{2}}{\mu_{4}}}\cdot S_{3}^{-\frac{a_{3}}{\mu_{4}}}\cdot T=S_{4}\tag{14}\]
we have an element of period \(\mu_{4}\), which gives us in \((S_{1},\penalty300 S_{2},\penalty300 S_{3},\penalty300 S_{4})\) a basis for a group formed as above.

We continue the argument until the group \(\mathfrak{G}_{p^{n}}\) is exhausted. This shows that the theorems stated are correct. In particular we record one more theorem: \emph{For every Abelian group \(\mathfrak{G}_{m}\) we can choose a basis \((S_{1},\penalty300 S_{2},\penalty300 \cdots,\penalty300 S_{k})\) in such a way that the periods of the elements \(S_{1}\), \(S_{2}\), \(\cdots\), \(S_{k}\) are all prime powers.}

\Head{\SecKey{3.2-s3}\HeadMark{3.2-h884}{§ 3. Invariants of an Abelian Group}§ 3. Invariants of an Abelian Group.}
Let the Abelian group \(\mathfrak{G}_{m}\) have the basis \((S_{1},\penalty300 S_{2},\penalty300 \cdots,\penalty300 S_{k})\), and let \(l_{1}\), \(l_{2}\), \(\cdots\), \(l_{k}\) be the periods of the elements of this basis. Then we get all elements \(U\) of \(\mathfrak{G}_{m}\) in the form
\[\EqKey{en-eq-885-1}U=S_{1}^{\lambda_{1}}\cdot S_{2}^{\lambda_{2}}\cdots S_{k}^{\lambda_{k}}\tag{1}\]
where \(\lambda_{1}\) is to run through 0, 1, 2, \(\cdots\), \(l_{1}-1\), and \(\lambda_{2}\) through 0, 1, 2, \(\cdots\), \(l_{2}-1\), and so on. We say that each exponent \(\lambda_{i}\) runs through ``a complete residue system modulo \(l_{i}\)''\Fn{The numbers 0, 1, 2, \(\cdots\), \(l_{i}-1\) are the least ``remainders'' on division of positive integers by \(l_{i}\).}. Any two products
\[S_{1}^{\mu_{1}}\cdot S_{2}^{\mu_{2}}\cdots S_{k}^{\mu_{k}},\quad S_{1}^{\nu_{1}}\cdot S_{2}^{\nu_{2}}\cdots S_{k}^{\nu_{k}}\]
represent the same element if and only if \(\mu_{1}\equiv\nu_{1} \pmod{l_{1}}\), \(\mu_{2}\equiv\nu_{2} \pmod{l_{2}}\), etc. The element
\[T=S_{1}\cdot S_{2}\cdots S_{k}\tag{2}\]
therefore has as its period the least common multiple \(v\) of \(l_{1}\), \(l_{2}\), \(\cdots\), \(l_{k}\). If every two of these numbers \(l\) are coprime, then \(v\) equals their product \(m\). In that case \(\mathfrak{G}_{m}\) is cyclic and can also be represented by the one-element basis \((T)\).

An individual Abelian group can thus have bases of different kinds, and the question arises whether we can give properties common to its different bases and hence characteristic of the group \(\mathfrak{G}_{m}\) itself. To find such properties, suppose \(\mathfrak{G}_{m}\) has in addition to \((S_{1},\penalty300 S_{2},\penalty300 \cdots,\penalty300 S_{k})\) a second basis \((T_{1},\penalty300 T_{2},\penalty300 \cdots,\penalty300 T_{h})\). Let the periods of these elements \(T\) be denoted by \(i_{1}\), \(i_{2}\), \(\cdots\), \(i_{h}\). The elements \(U\) of \(\mathfrak{G}_{m}\) can then also be expressed in the form
\[U=T_{1}^{\iota_{1}}\cdot T_{2}^{\iota_{2}}\cdots T_{h}^{\iota_{h}}\tag{3}\]
where \(\iota_{1}\) runs through a complete residue system \(\mkern-8mu\mon{i_{1}}\), \(\iota_{2}\) through one \(\mkern-8mu\mon{i_{2}}\), and so on.

\NFolio{FR1}{315}Now let \(r\) be any divisor of the group order \(m\). If two elements of \(\mathfrak{G}_{m}\) can be expressed as \(r\)th powers \(U_{1}^{r}\), \(U_{2}^{r}\) of elements of the group, their product \(U_{1}^{r}\cdot U_{2}^{r}=(U_{1}\cdot U_{2})^{r}\) is again such an element. Thus all the elements that can be expressed as \(r\)th powers of elements of \(\mathfrak{G}_{m}\) form a divisor \(\mathfrak{G}_{\mu}\) of \(\mathfrak{G}_{m}\). To determine the order \(\mu\) of this divisor we first use the basis \((S_{1},\penalty300 S_{2},\penalty300 \cdots,\penalty300 S_{k})\). From \Go{en-eq-885-1}{(1)} we have
\[\EqKey{en-eq-887-4}U^{r}=S_{1}^{\lambda_{1}r}\cdot S_{2}^{\lambda_{2}r}\cdots S_{k}^{\lambda_{k}r}\tag{4}\]
so the task is to determine the number \(\mu\) of distinct elements expressible in this form. Let \(t_{1}\) be the greatest common divisor of \(l_{1}\) and \(r\) and put \(r=t_{1}\cdot\varrho_{1}\), so that \(\varrho_{1}\) is coprime to \(l_{1}\). Likewise put \(r=t_{2}\cdot\varrho_{2}\), \(r=t_{3}\cdot\varrho_{3}\), \(\cdots\), where \(t_{2}\), \(t_{3}\), \(\cdots\) are the greatest common divisors of \(l_{2}\) and \(r\), \(l_{3}\) and \(r\), etc. Equation \Go{en-eq-887-4}{(4)} then reads
\[U^{r}=S_{1}^{\lambda_{1}t_{1}\cdot\varrho_{1}}\cdot S_{2}^{\lambda_{2}t_{2}\cdot\varrho_{2}}\cdots S_{k}^{\lambda_{k}t_{k}\cdot\varrho_{k}}.\tag{5}\]
The \(\frac{l_{1}}{t_{1}}\) values \(\lambda_{1}=0\), 1, 2, \(\cdots\), \(\frac{l_{1}}{t_{1}}-1\) give exponents of \(S_{1}\) that are pairwise incongruent \(\mkern-8mu\mon{l_{1}}\). But this exhausts for that exponent all congruence classes \(\mkern-8mu\mon{l_{1}}\) of numbers divisible by \(t_{1}\). Likewise, to get all the distinct powers \(S_{2}^{\lambda_{2}t_{2}\cdot\varrho_{2}}\) and each just once, we must let \(\lambda_{2}\) run through 0, 1, 2, \(\cdots\), \(\frac{l_{2}}{t_{2}}-1\), and so on. Thus we have the theorem: \emph{If \(r\) is a divisor of \(m\) that has greatest common divisors \(t_{1}\), \(t_{2}\), \(\cdots\), \(t_{k}\) with \(l_{1}\), \(l_{2}\), \(\cdots\), \(l_{k}\), then the group \(\mathfrak{G}_{\mu}\) of all elements that are \(r\)th powers of elements of \(\mathfrak{G}_{m}\) has order}
\[\mu=\frac{l_{1}}{t_{1}}\cdot\frac{l_{2}}{t_{2}}\cdots\frac{l_{k}}{t_{k}}.\tag{6}\]

We can also use the basis \((T_{1},\penalty300 T_{2},\penalty300 \cdots,\penalty300 T_{h})\) to determine the order \(\mu\). By equating the two resulting expressions for \(\mu\), we arrive at the theorem: \emph{If \(l_{1}\), \(l_{2}\), \(\cdots\), \(l_{k}\) and \(i_{1}\), \(i_{2}\), \(\cdots\), \(i_{h}\) are the periods of the elements of two bases \((S_{1},\penalty300 S_{2},\penalty300 \cdots,\penalty300 S_{k})\) and \((T_{1},\penalty300 T_{2},\penalty300 \cdots,\penalty300 T_{h})\) of the Abelian group \(\mathfrak{G}_{m}\), then for the greatest common divisors \(t_{1}\), \(t_{2}\), \(\cdots\), \(t_{k}\) and \(s_{1}\), \(s_{2}\), \(\cdots\), \(s_{h}\) that any divisor \(r\) of the group order \(m\) has with \(l_{1}\), \(l_{2}\), \(\cdots\), \(l_{k}\) and with \(i_{1}\), \(i_{2}\), \(\cdots\), \(i_{h}\), respectively, we have the equation}
\[\EqKey{en-eq-888-7}\frac{l_{1}}{t_{1}}\cdot\frac{l_{2}}{t_{2}}\cdots\frac{l_{k}}{t_{k}}=\frac{i_{1}}{s_{1}}\cdot\frac{i_{2}}{s_{2}}\cdots\frac{i_{h}}{s_{h}}.\tag{7}\]

Now let \(p\) be any prime that divides \(m\). Put
\[\left\{\begin{aligned}l_{1}&=p^{\mu_{1}}\cdot\alpha_{1},\quad l_{2}=p^{\mu_{2}}\cdot\alpha_{2},\cdots,\quad l_{k}=p^{\mu_{k}}\cdot\alpha_{k},\\ i_{1}&=p^{\nu_{1}}\cdot\beta_{1},\quad i_{2}=p^{\nu_{2}}\cdot\beta_{2},\cdots,\quad i_{h}=p^{\nu_{h}}\cdot\beta_{h},\end{aligned}\right.\tag{8}\]
\NFolio{FR1}{316}with the highest power of \(p\) dividing each of the \(l\) and \(i\) taken out, so that the numbers \(\alpha\) and \(\beta\) are not divisible by \(p\). Let the elements of the two bases be arranged so that
\[\mu_{1}\geqq\mu_{2}\geqq\mu_{3}\geqq\cdots\geqq\mu_{k},\quad \nu_{1}\geqq\nu_{2}\geqq\nu_{3}\geqq\cdots\geqq\nu_{h}\tag{9}\]
holds. The least common multiple \(v\) of the numbers \(\alpha_{1}\), \(\alpha_{2}\), \(\cdots\), \(\alpha_{k}\) is then likewise not divisible by \(p\), and the same holds for the least common multiple \(w\) of the numbers \(\beta_{1}\), \(\beta_{2}\), \(\cdots\), \(\beta_{h}\).

First take \(r=p^{\mu_{1}}\cdot v\) for the divisor \(r\) of the group order \(m\). Then \(t_{1}=l_{1}\), \(t_{2}=l_{2}\), \(\cdots\), \(t_{k}=l_{k}\), so that \Go{en-eq-888-7}{(7)} gives
\[\frac{i_{1}}{s_{1}}\cdot\frac{i_{2}}{s_{2}}\cdots\frac{i_{h}}{s_{h}}=1.\]
The \(h\) integers appearing here in fractional form have product 1, so they are themselves all equal to 1. Thus all the numbers \(i\) divide \(p^{\mu_{1}}\cdot v\), so that \(\nu_{1}\leqq\mu_{1}\), and the least common multiple \(w\) of the numbers \(\beta\) divides \(v\), since each number \(\beta\) does. If we put \(r=p^{\nu_{1}}\cdot w\), we find similarly that \(\mu_{1}\leqq\nu_{1}\) and that \(v\) divides \(w\). \emph{The two highest exponents \(\mu_{1}\) and \(\nu_{1}\) are equal, and the least common multiple \(v\) of the numbers \(\alpha\) is also the least common multiple of the numbers \(\beta\).}

We can now show by mathematical induction that \(\mu_{2}=\nu_{2}\), \(\mu_{3}=\nu_{3}\), \(\cdots\) as well. Suppose we have proved these equations up to \(\mu_{e-1}=\nu_{e-1}\). Then the next two numbers \(\mu_{e}\) and \(\nu_{e}\) are either equal or one of them, say \(\nu_{e}\), is greater than the other. Thus \(\nu_{e}\geqq\mu_{e}\). Choose \(r=p^{\mu_{e}}\cdot v\) as a divisor of the group order \(m\). Then the factors on the left in \Go{en-eq-888-7}{(7)} are
\[\EqKey{en-eq-891-10}\begin{gathered}\frac{l_{1}}{t_{1}}=p^{\mu_{1}-\mu_{e}},\quad \frac{l_{2}}{t_{2}}=p^{\mu_{2}-\mu_{e}},\cdots,\quad \frac{l_{e-1}}{t_{e-1}}=p^{\mu_{e-1}-\mu_{e}},\\ \frac{l_{e}}{t_{e}}=\frac{l_{e+1}}{t_{e+1}}=\cdots=\frac{l_{k}}{t_{k}}=1,\end{gathered}\tag{10}\]
and since \(\nu_{1}=\mu_{1}\), \(\nu_{2}=\mu_{2}\), \(\cdots\), \(\nu_{e-1}=\mu_{e-1}\) have already been proved, the first \((e-1)\) factors on the right in \Go{en-eq-888-7}{(7)} have the same values
\[\frac{i_{1}}{s_{1}}=p^{\mu_{1}-\mu_{e}},\quad \frac{i_{2}}{s_{2}}=p^{\mu_{2}-\mu_{e}},\cdots,\quad \frac{i_{e-1}}{s_{e-1}}=p^{\mu_{e-1}-\mu_{e}}.\]
Since the product of all \(h\) factors on the right of \Go{en-eq-888-7}{(7)} equals the product of the \(k\) factors \Go{en-eq-891-10}{(10)}, the product of the integers \(\frac{i_{e}}{s_{e}}\), \(\cdots\), \(\frac{i_{h}}{s_{h}}\) is 1, so these numbers themselves equal 1. In particular \(s_{e}=i_{e}\), that is, \(p^{\nu_{e}}\cdot\beta_{e}\) divides \(p^{\mu_{e}}\cdot v\), and hence \(\nu_{e}\leqq\mu_{e}\). The only possibility left is therefore \(\mu_{e}=\nu_{e}\), which completes the induction.

If we abandon the particular ordering of the elements in the two bases just used, we have the following theorem: \emph{Given any two bases} \NFolio{FR1}{317}\emph{\((S_1,\penalty300  S_2,\penalty300  \cdots,\penalty300  S_k)\) and \((T_1,\penalty300  T_2,\penalty300  \cdots,\penalty300  T_h)\) of the Abelian group \(\mathfrak{G}_{m}\), the periods \(l_1\), \(l_2\), \(\cdots\), \(l_k\) and \(i_1\), \(i_2\), \(\cdots\), \(i_h\) of the elements \(S\) and \(T\) have the following property. If \(p\) is any prime dividing the group order \(m\), then apart from their order exactly the same powers of \(p\) occur as factors of the numbers \(i\) as of the numbers \(l\).} Of course, the number of \(l\) divisible by \(p\) is equal to the number of \(i\) divisible by \(p\).

We call the prime powers occurring in the periods of the elements of a basis \emph{the ``invariants'' of the Abelian group \(\mathfrak{G}_{m}\)}, since, as we just found, they are independent of the choice of basis. In the basis constructed in \Go{en-3.2-s2}{§ 2} for \(\mathfrak{G}_{m}\) the invariants occur directly as the periods of the elements of the basis. The product of all the invariants of \(\mathfrak{G}_{m}\) is the group order \(m\). The significance of the invariants rests on the theorem: \emph{Isomorphic Abelian groups have the same invariants, and Abelian groups with the same invariants are isomorphic.} For if the Abelian group \(\mathfrak{G}_{m}'\) is isomorphic to the group \(\mathfrak{G}_{m}\) under consideration, and the elements \(S_1\), \(S_2\), \(\cdots\), \(S_k\) of the basis used for \(\mathfrak{G}_{m}\) correspond in \(\mathfrak{G}_{m}'\) to the elements \(S_1'\), \(S_2'\), \(\cdots\), \(S_k'\), then these \(k\) elements form a basis of \(\mathfrak{G}_{m}'\). The periods of \(S_1'\), \(S_2'\), \(\cdots\), \(S_k'\) are at once the same \(l_1\), \(l_2\), \(\cdots\), \(l_k\), so \(\mathfrak{G}_{m}'\) has the same invariants as \(\mathfrak{G}_{m}\). Conversely, if two Abelian groups \(\mathfrak{G}_{m}\) and \(\mathfrak{G}_{m}'\) have the same invariants, form a basis for each according to \Go{en-f-FR1-312}{p. 312} ff. and let the resulting elements \(S_1\) and \(S_1'\), \(S_2\) and \(S_2'\), and so on, correspond. This pairs the elements of the two bases, and the two elements of each pair have the same period because the invariants are equal. We then establish the isomorphism of the two groups by making pairs of elements
\[S_1^{\lambda_1}\cdot S_2^{\lambda_2}\cdots S_k^{\lambda_k},\quad S_1'^{\lambda_1}\cdot S_2'^{\lambda_2}\cdots S_k'^{\lambda_k}\]
with matching exponents \(\lambda\) correspond to one another.

\Head{\SecKey{3.2-s4}\HeadMark{3.2-h894}{§ 4. Group Characters and the Existence of Abelian Groups}§ 4. Group Characters and the Existence of Abelian Groups.}
In the task of listing all the divisors of an Abelian group, the notion of a ``\emph{character}'' of the Abelian group \(\mathfrak{G}_{m}\) is an important aid. Much as in defining a function \(f(x)\) of a variable \(x\), we assign a definite numerical value different from \(0\) to each of the \(m\) elements \(S\) of \(\mathfrak{G}_{m}\) and view the system of these values as a ``function'' \(\chi(S)\) of the argument \(S\), so that \(\chi(S_i)\) is the value assigned to the element \(S_i\). \emph{Such a function \(\chi(S)\) is called a ``character'' of the Abelian group \(\mathfrak{G}_{m}\) if for any two elements \(S_a\) and \(S_b\) of \(\mathfrak{G}_{m}\) the condition}
\[\EqKey{en-eq-895-1}\chi(S_a)\cdot\chi(S_b)=\chi(S_a\cdot S_b)\tag{1}\]
\emph{holds, that is, if the product of the values \(\chi(S_a)\), \(\chi(S_b)\) for any two elements \(S_a\), \(S_b\) of \(\mathfrak{G}_{m}\) equals the value \(\chi(S_a\cdot S_b)\) corresponding to the element \(S_a\cdot S_b\) obtained by composing \(S_a\) and \(S_b\).}

\NFolio{FR1}{318}Condition \Go{en-eq-895-1}{(1)} is satisfied if we put \(\chi(S_a)=1\) for every element \(S_a\) of the group. The character defined in this way is called the ``\emph{identity character}'' of the group. If \(S_0=1\) is the identity element, then \(S_0\cdot S=S\), so \Go{en-eq-895-1}{(1)} gives
\[\chi(S_0)\cdot\chi(S)=\chi(S)\]
and since \(\chi(S)\neq 0\) we have
\[\EqKey{en-eq-896-2}\chi(S_0)=\chi(1)=1.\tag{2}\]
\emph{Every group character \(\chi(S)\) gives the value \(\chi(1)=1\) for the identity element \(S_0=1\).}

We can easily extend \Go{en-eq-895-1}{(1)} to any number of factors,
\[\chi(S_{\alpha_1})\cdot\chi(S_{\alpha_2})\cdots\chi(S_{\alpha_\nu})=\chi(S_{\alpha_1}\cdot S_{\alpha_2}\cdots S_{\alpha_\nu}).\]
Taking all \(\nu\) elements to be equal gives
\[\left(\chi(S)\right)^{\nu}=\chi(S^{\nu}).\]
If \(S\) has period \(l\) then \(S^{l}=1\), so \Go{en-eq-896-2}{(2)} gives
\[\left(\chi(S)\right)^{l}=1\tag{3}\]
\emph{and thus the character \(\chi(S)\) always takes an \(l\)th root of unity as its value for an element \(S\) of period \(l\).}

There are altogether \(l\) \(l\)th roots of unity,
\[e^{\frac{2i\pi}{l}},\quad e^{2\frac{2i\pi}{l}},\quad e^{3\frac{2i\pi}{l}},\cdots,\quad e^{l\cdot\frac{2i\pi}{l}}=1.\tag{4}\]
If we denote the first of them by \(\varepsilon\), they are all given by the powers \(\varepsilon\), \(\varepsilon^{2}\), \(\varepsilon^{3}\), \(\cdots\), \(\varepsilon^{l-1}\), \(\varepsilon^{l}=1\). Among the exponents \(1\), \(2\), \(3\), \(\cdots\), \(l\) there are by \Go{en-f-FR1-265}{p. 265} exactly \(\varphi(l)\) coprime to \(l\), with the number \(\varphi(l)\) given by equation \Go{en-eq-722-3}{(3)} on \Go{en-f-FR1-265}{p. 265}. To those exponents correspond the \(\varphi(l)\) ``primitive'' \(l\)th roots of unity. We can choose any one of them and again get all \(l\) \(l\)th roots of unity from the first \(l\) powers of this primitive root of unity.

Two characters \(\chi_1(S)\) and \(\chi_2(S)\) of \(\mathfrak{G}_{m}\) count as distinct if \(\chi_1(S)\neq\chi_2(S)\) for at least one element \(S\) of the group. We then have the theorem: \emph{An Abelian group \(\mathfrak{G}_{m}\) of order \(m\) has in all \(m\) distinct characters.} Take the basis \((S_1,\penalty300  S_2,\penalty300  \cdots,\penalty300  S_k)\) used in \Go{en-3.2-s3}{§ 3} again, and let \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_k\) be primitive roots of unity of degrees \(l_1\), \(l_2\), \(\cdots\), \(l_k\). We then put
\[\chi(S_1)=\varepsilon_1^{\alpha_1},\quad \chi(S_2)=\varepsilon_2^{\alpha_2},\cdots,\quad \chi(S_k)=\varepsilon_k^{\alpha_k}\tag{5}\]
and choose \(\alpha_1\) arbitrarily from the \(l_1\) numbers \(0\), \(1\), \(2\), \(\cdots\), \(l_1-1\) of a complete residue system \(\mkern-8mu\mon{l_1}\), and likewise \(\alpha_2\) from the numbers \(0\), \(1\), \(2\), \(\cdots\), \(l_2-1\), and so on. For any two elements
\[S_a=S_1^{\lambda_1}\cdot S_2^{\lambda_2}\cdots S_k^{\lambda_k},\quad S_b=S_1^{\mu_1}\cdot S_2^{\mu_2}\cdots S_k^{\mu_k}\]
of the group we then have
\[\chi(S_a)=\varepsilon_1^{\lambda_1\alpha_1}\cdot\varepsilon_2^{\lambda_2\alpha_2}\cdots\varepsilon_k^{\lambda_k\alpha_k},\quad \chi(S_b)=\varepsilon_1^{\mu_1\alpha_1}\cdot\varepsilon_2^{\mu_2\alpha_2}\cdots\varepsilon_k^{\mu_k\alpha_k}.\]
\NFolio{FR1}{319}But
\[S_a\cdot S_b=S_1^{\lambda_1+\mu_1}\cdot S_2^{\lambda_2+\mu_2}\cdots S_k^{\lambda_k+\mu_k}\]
gives \(\chi(S_a\cdot S_b)=\chi(S_a)\cdot\chi(S_b)\) at once, so condition \Go{en-eq-895-1}{(1)} is satisfied. Thus each of the \(m\) systems of numbers \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_k\) does give a character \(\chi\). The \(m\) characters are also all distinct from one another. For two distinct choices of the numbers \(\alpha\) already give different systems of values \(\chi(S_1)\), \(\chi(S_2)\), \(\cdots\), \(\chi(S_k)\) on the elements of the basis.

Each of the \(m\) systems of numbers \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_k\) can in turn be regarded as an element of a group and as such may be denoted by \([\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_k]\) or briefly by \([\alpha]\). Two elements \([\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_k]\) and \([\beta_1,\penalty300  \beta_2,\penalty300  \cdots,\penalty300  \beta_k]\) can be composed by addition, which gives
\[\EqKey{en-eq-900-6}[\alpha_1, \alpha_2, \cdots, \alpha_k]\cdot[\beta_1, \beta_2, \cdots, \beta_k]=[\alpha_1+\beta_1, \alpha_2+\beta_2, \cdots, \alpha_k+\beta_k]\tag{6}\]
where if necessary the sums \(\alpha_\nu+\beta_\nu\) may be reduced \(\mkern-8mu\mon{l_\nu}\) to their least nonnegative residues. \emph{The \(m\) systems \([\alpha]\) in turn form an Abelian group \(\mathfrak{G}_{m}\). The correspondence that assigns to the system \([\alpha]\) the element}
\[\EqKey{en-eq-900-7}S_{a}=S_1^{\alpha_1}\cdot S_2^{\alpha_2}\cdots S_k^{\alpha_k}\tag{7}\]
\emph{makes this group isomorphic to our original \(\mathfrak{G}_{m}\).} For with the element \(S_b\) assigned to the system \([\beta]\), the element \(S_a\cdot S_b\) will correspond, as it should, to the system on the right in \Go{en-eq-900-6}{(6)}. The identity element here is assigned to the system \([0,\penalty300  0,\penalty300  \cdots,\penalty300  0]\).

We can give \(\mathfrak{G}_{m}\) yet a third form by assigning to the system \([\alpha]\) the character uniquely defined by
\[\EqKey{en-eq-901-8}\chi(S_1^{\lambda_1}\cdot S_2^{\lambda_2}\cdots S_k^{\lambda_k})=\varepsilon_1^{\lambda_1\alpha_1}\cdot\varepsilon_2^{\lambda_2\alpha_2}\cdots\varepsilon_k^{\lambda_k\alpha_k}\tag{8}\]
which we denote more precisely by \(\chi_\alpha(S)\). We can then multiply any two characters \(\chi_\alpha(S)\) and \(\chi_\beta(S)\) and find
\[\begin{aligned}&\chi_\alpha(S_1^{\lambda_1}\cdot S_2^{\lambda_2}\cdots S_k^{\lambda_k})\cdot\chi_\beta(S_1^{\lambda_1}\cdot S_2^{\lambda_2}\cdots S_k^{\lambda_k})\\&\quad=\varepsilon_1^{\lambda_1(\alpha_1+\beta_1)}\cdot\varepsilon_2^{\lambda_2(\alpha_2+\beta_2)}\cdots\varepsilon_k^{\lambda_k(\alpha_k+\beta_k)},\end{aligned}\]
so the product of the two characters \(\chi_\alpha\) and \(\chi_\beta\) is the character corresponding to the system on the right in \Go{en-eq-900-6}{(6)}. \emph{Under multiplication the \(m\) characters also form an Abelian group isomorphic to \(\mathfrak{G}_{m}\), with the character \(\chi_\alpha\) corresponding to the element \(S_a\) given in \Go{en-eq-900-7}{(7)}.} The identity element of this group is the identity character.

From definition \Go{en-eq-901-8}{(8)} of the character \(\chi_\alpha\) we get the rule
\[\EqKey{en-eq-902-9}\chi_\alpha(S_1^{\beta_1}\cdot S_2^{\beta_2}\cdots S_k^{\beta_k})=\chi_\beta(S_1^{\alpha_1}\cdot S_2^{\alpha_2}\cdots S_k^{\alpha_k}).\tag{9}\]
On the other hand we have the theorem: \emph{If \(S_i\) runs through all the elements of the group \(\mathfrak{G}_{m}\), then for any given character \(\chi_\alpha\) we have the equation}
\[\EqKey{en-eq-902-10}\sum_{i=0}^{m-1}\chi_\alpha(S_i)=m\text{ or }\sum_{i=0}^{m-1}\chi_\alpha(S_i)=0\tag{10}\]
\NFolio{FR1}{320}\emph{according as \(\chi_\alpha\) is or is not the identity character.} The first rule in \Go{en-eq-902-10}{(10)} is clear, since for the identity character \(\chi_\alpha\) every term of the sum equals \(1\). If \(\chi_\alpha\) is not the identity character, however, there is an element \(S\) for which \(\chi_\alpha(S)=\varepsilon\) is different from \(1\). Now if we put
\[\EqKey{en-eq-902-11}\sum_{i=0}^{m-1}\chi_\alpha(S_i)=A\tag{11}\]
then multiplying by \(\chi_\alpha(S)=\varepsilon\) and using \Go{en-eq-895-1}{(1)} gives
\[\sum_{i=0}^{m-1}\left(\chi_\alpha(S_i)\chi_\alpha(S)\right)=\sum_{i=0}^{m-1}\chi_\alpha(S_i\cdot S)=A\varepsilon.\]
But the \(m\) elements \(S_i\cdot S\) are just the elements of \(\mathfrak{G}_{m}\) again, so we have
\[\sum_{i=0}^{m-1}\chi_\alpha(S_i)=A\varepsilon.\]
Comparing with \Go{en-eq-902-11}{(11)} gives \(A\varepsilon=A\), and since \(\varepsilon\neq 1\), it follows that \(A=0\), and we have the second equation \Go{en-eq-902-10}{(10)}.

We can also write the sum \Go{en-eq-902-10}{(10)} as
\[\sum_{\beta}\chi_\alpha(S_1^{\beta_1}\cdot S_2^{\beta_2}\cdots S_k^{\beta_k})\]
so by rule \Go{en-eq-902-9}{(9)} it can also be put in the form
\[\sum_{\beta}\chi_\beta(S_1^{\alpha_1}\cdot S_2^{\alpha_2}\cdots S_k^{\alpha_k}).\]
Here the element \(S_1^{\alpha_1}\cdot S_2^{\alpha_2}\cdots S_k^{\alpha_k}\) stays fixed, and the sum extends over all \(m\) characters \(\chi_\beta\). Thus \Go{en-eq-902-10}{(10)} also gives the theorem: \emph{For each individual element \(S\) of the group \(\mathfrak{G}_{m}\) we have the rule}
\[\sum_{\beta}\chi_\beta(S)=m\text{ \emph{or} }\sum_{\beta}\chi_\beta(S)=0\tag{12}\]
\emph{according as \(S\) is or is not the identity element.}

The foregoing considerations and the theorems of the preceding section let us give definitive answers about which Abelian groups exist. For every group \(\mathfrak{G}_{m}\) we can build a basis from elements whose periods are the group's invariants. These invariants uniquely determine the group \(\mathfrak{G}_{m}\) provided we count isomorphic groups as essentially the same. Take any decomposition of the number \(m\) into a product of prime powers,
\[\EqKey{en-eq-904-13}m=p_1^{\mu_1}\cdot p_1^{\mu_1'}\cdot p_1^{\mu_1''}\cdots p_2^{\mu_2}\cdot p_2^{\mu_2'}\cdot p_2^{\mu_2''}\cdots p_3^{\mu_3}\cdot p_3^{\mu_3'}\cdot p_3^{\mu_3''}\cdots.\tag{13}\]
For definiteness let us think of the primes \(p_1\), \(p_2\), \(\cdots\) as arranged in decreasing order and stipulate \(\mu\geqq\mu'\geqq\mu''\geqq\cdots\) for the exponents of each prime. To connect this with the foregoing developments we put the number of factors on the right in \Go{en-eq-904-13}{(13)} equal to \(k\) and further put
\[p_1^{\mu_1}=l_1,\quad p_1^{\mu_1'}=l_2,\quad p_1^{\mu_1''}=l_3,\cdots.\]
\NFolio{FR1}{321}\emph{The corresponding systems of numbers \([\alpha]\) then form an Abelian group \(\mathfrak{G}_{m}\) with invariants \(p_1^{\mu_1}\), \(p_1^{\mu_1'}\), \(\cdots\), and these invariants determine it uniquely.} We therefore have the theorem: \emph{For a given order \(m\) there are exactly as many essentially distinct Abelian groups \(\mathfrak{G}_{m}\) as there are decompositions \Go{en-eq-904-13}{(13)} of the number \(m\) into prime powers.}

\Head{\SecKey{3.2-s5}\HeadMark{3.2-h905}{§ 5. Divisors of an Abelian Group}§ 5. Divisors of an Abelian Group.}
Every divisor \(\mathfrak{G}_{\mu}\) of an Abelian group is a normal divisor. Let \(\mathfrak{G}_{\mu}\) consist of the elements \(T_0=1\), \(T_1\), \(T_2\), \(\cdots\), \(T_{\mu-1}\) and let the cosets belonging to \(\mathfrak{G}_{\mu}\) be
\[\EqKey{en-eq-906-1}\mathfrak{G}_{\mu}\cdot U_0=\mathfrak{G}_{\mu},\quad \mathfrak{G}_{\mu}\cdot U_1,\quad \mathfrak{G}_{\mu}\cdot U_2,\cdots,\quad \mathfrak{G}_{\mu}\cdot U_{t-1}\tag{1}\]
where \(m=\mu\cdot t\) and \(t\) denotes the index of the divisor \(\mathfrak{G}_{\mu}\) of \(\mathfrak{G}_{m}\). If we again take these cosets as elements \(\overline{U}_0=1\), \(\overline{U}_1\), \(\cdots\), \(\overline{U}_{t-1}\), they form the complementary group or ``complement'' \(\overline{\mathfrak{G}}_{t}\) of the divisor \(\mathfrak{G}_{\mu}\) of \(\mathfrak{G}_{m}\) (cf. \Go{en-f-FR1-276}{p. 276}). Since
\[(\mathfrak{G}_{\mu}\cdot U_a)\cdot(\mathfrak{G}_{\mu}\cdot U_b)=\mathfrak{G}_{\mu}\cdot(U_a\cdot U_b)=\mathfrak{G}_{\mu}\cdot(U_b\cdot U_a)=(\mathfrak{G}_{\mu}\cdot U_b)\cdot(\mathfrak{G}_{\mu}\cdot U_a)\]
\emph{the complement \(\overline{\mathfrak{G}}_{t}\) is again an Abelian group}, as already established on \Go{en-f-FR1-286}{p. 286}.

The Abelian group \(\overline{\mathfrak{G}}_{t}\) has \(t\) characters \(\overline{\chi}_0\), \(\overline{\chi}_1\), \(\cdots\), \(\overline{\chi}_{t-1}\), which under multiplication form a group isomorphic to \(\overline{\mathfrak{G}}_{t}\), to be denoted by \(\overline{\mathfrak{G}}_{t}^{(\chi)}\). We can assign to each character \(\overline{\chi}\) a definite character \(\chi\) of \(\mathfrak{G}_{m}\) by making the \(m\) values \(\chi(U_a)\), \(\chi(T_1\cdot U_a)\), \(\chi(T_2\cdot U_a)\), \(\cdots\), \(\chi(T_{\mu-1}\cdot U_a)\) for the elements of each individual coset \Go{en-eq-906-1}{(1)} equal to one another and to \(\overline{\chi}(\overline{U}_a)\). For since \((T_i\cdot U_a)\cdot(T_k\cdot U_b)\) is an element \(T_l\cdot(U_a\cdot U_b)\) of the coset \(\mathfrak{G}_{\mu}\cdot(U_a\cdot U_b)\), we have
\[\chi(T_i\cdot U_a)\cdot\chi(T_k\cdot U_b)=\overline{\chi}(\overline{U}_a)\cdot\overline{\chi}(\overline{U}_b)=\overline{\chi}(\overline{U}_a\cdot\overline{U}_b)=\chi\left(T_l\cdot(U_a\cdot U_b)\right)\]
so the values \(\chi(S)\) defined for all elements \(S\) of \(\mathfrak{G}_{m}\) do indeed satisfy the required condition \Go{en-eq-895-1}{(1)} on \Go{en-f-FR1-317}{p. 317}. In particular, the character \(\chi\) so obtained has the value \(1\) for the elements \(T\) of the divisor \(\mathfrak{G}_{\mu}\),
\[\EqKey{en-eq-907-2}\chi(T_0)=1,\quad \chi(T_1)=1,\quad \chi(T_2)=1,\quad \cdots,\quad \chi(T_{\mu-1})=1.\tag{2}\]

Conversely, if \(\chi\) is any character of \(\mathfrak{G}_{m}\) satisfying the \(\mu\) equations \Go{en-eq-907-2}{(2)}, then by \Go{en-eq-895-1}{(1)} on \Go{en-f-FR1-317}{p. 317}, \(\chi\) also always gives the same value \(\chi(U_a)\) for all \(\mu\) elements of a given coset \Go{en-eq-906-1}{(1)}. If now \(\overline{U}_a\cdot\overline{U}_b=\overline{U}_c\), then \(U_a\cdot U_b=T_i\cdot U_c\). Thus if we define the \(t\) values \(\overline{\chi}(\overline{U}_0)\), \(\overline{\chi}(\overline{U}_1)\), \(\cdots\), \(\overline{\chi}(\overline{U}_{t-1})\) by the stipulation \(\overline{\chi}(\overline{U}_a)=\chi(U_a)\), then again by \Go{en-eq-895-1}{(1)} on \Go{en-f-FR1-317}{p. 317} we have
\[\overline{\chi}(\overline{U}_a)\cdot\overline{\chi}(\overline{U}_b)=\chi(U_a)\cdot\chi(U_b)=\chi(T_i\cdot U_c)=\chi(U_c)=\overline{\chi}(\overline{U}_c)\]
so \(\overline{\chi}\) also satisfies condition \Go{en-eq-895-1}{(1)} on \Go{en-f-FR1-317}{p. 317} and is a character of the group \(\overline{\mathfrak{G}}_{t}\). \emph{Thus among the \(m\) characters of the group \(\mathfrak{G}_{m}\) a total of \(t\) give the same} \NFolio{FR1}{322}\emph{value \(1\) for all \(\mu\) elements \(T\) of the divisor \(\mathfrak{G}_{\mu}\). These \(t\) characters \(\chi\) are in one-to-one correspondence with the characters \(\overline{\chi}\) of the complement \(\overline{\mathfrak{G}}_{t}\).}

We denote the \(t\) characters in question by \(\chi_0\), \(\chi_1\), \(\cdots\), \(\chi_{t-1}\), with \(\chi_0\) the identity character, and let them correspond in this order to \(\overline{\chi}_0\), \(\overline{\chi}_1\), \(\cdots\), \(\overline{\chi}_{t-1}\). For any two indices \(a\), \(b\) in the sequence \(0\), \(1\), \(2\), \(\cdots\), \(t-1\) we then have the equation
\[\EqKey{en-eq-909-3}\overline{\chi}_a(\overline{U}_b)=\chi_a(T_i\cdot U_b),\quad i=0, 1, 2, \cdots, \mu-1.\tag{3}\]
Within the whole group of all \(m\) characters of \(\mathfrak{G}_{m}\), which we denote more precisely by \(\mathfrak{G}_{m}^{(\chi)}\), the \(t\) characters satisfying equations \Go{en-eq-907-2}{(2)} form a divisor \(\mathfrak{G}_{t}^{(\chi)}\). Indeed, for each \(T_i\) we have
\[\chi_a\cdot\chi_b(T_i)=\chi_a(T_i)\cdot\chi_b(T_i)=1,\quad i=1, 2, \cdots, \mu-1\]
if the two factors \(\chi_a(T_i)\) and \(\chi_b(T_i)\) equal \(1\). Now for any two elements \(\chi_a\) and \(\chi_b\) of \(\mathfrak{G}_{t}^{(\chi)}\) let the rule of composition give \(\chi_a\cdot\chi_b=\chi_c\), so that for every element \(T_i\cdot U_d\) of \(\mathfrak{G}_{m}\) we have
\[\chi_a(T_i\cdot U_d)\cdot\chi_b(T_i\cdot U_d)=\chi_c(T_i\cdot U_d).\]
Using \Go{en-eq-909-3}{(3)} we write this as
\[\overline{\chi}_a(\overline{U}_d)\cdot\overline{\chi}_b(\overline{U}_d)=\overline{\chi}_c(\overline{U}_d)\]
valid for every element \(\overline{U}_d\) of \(\overline{\mathfrak{G}}_{t}\). Thus \(\overline{\chi}_a\cdot\overline{\chi}_b=\overline{\chi}_c\), and we have the theorem: \emph{The \(t\) characters \(\chi\) of \(\mathfrak{G}_{m}\) that agree in taking the value \(1\) on the elements \(T\) of the divisor \(\mathfrak{G}_{\mu}\) form a divisor \(\mathfrak{G}_{t}^{(\chi)}\) in the group \(\mathfrak{G}_{m}^{(\chi)}\), which is isomorphic to the group \(\overline{\mathfrak{G}}_{t}^{(\chi)}\) and thus to the complement \(\overline{\mathfrak{G}}_{t}\) of the divisor \(\mathfrak{G}_{\mu}\).}

Now on \Go{en-f-FR1-319}{p. 319} we established an isomorphic correspondence between the group \(\mathfrak{G}_{m}^{(\chi)}\) and \(\mathfrak{G}_{m}\) by assigning to each element
\[S_1^{\alpha_1}\cdot S_2^{\alpha_2}\cdots S_k^{\alpha_k}\tag{4}\]
of \(\mathfrak{G}_{m}\) the character
\[\chi_\alpha(S_1^{\lambda_1}\cdot S_2^{\lambda_2}\cdots S_k^{\lambda_k})=\varepsilon_1^{\lambda_1\alpha_1}\cdot\varepsilon_2^{\lambda_2\alpha_2}\cdots\varepsilon_k^{\lambda_k\alpha_k}.\tag{5}\]
This correspondence is given by the particular basis \(S_1\), \(S_2\), \(\cdots\), \(S_k\) and the system of primitive roots of unity \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_k\). Thus it depends on our choice of basis and roots of unity, which we take to be fixed. To the divisor \(\mathfrak{G}_{t}^{(\chi)}\) of \(\mathfrak{G}_{m}^{(\chi)}\) there then corresponds in \(\mathfrak{G}_{m}\) a divisor \(\mathfrak{G}_{t}\), which we call the ``\emph{reciprocal group}'' of the group \(\mathfrak{G}_{\mu}\) within \(\mathfrak{G}_{m}\).

Starting from the representation of the group \(\mathfrak{G}_{m}\) by the systems of numbers \([\alpha]\) discussed on \Go{en-f-FR1-320}{p. 320} ff., we can define the reciprocal group directly by the following theorem: \emph{If there are \(\mu\) systems of numbers \([\lambda]\), \([\lambda']\), \(\cdots\), \([\lambda^{(\mu-1)}]\) forming a divisor \(\mathfrak{G}_{\mu}\) of \(\mathfrak{G}_{m}\), then there are exactly \(t=\frac{m}{\mu}\) systems of numbers \([\alpha]\), each satisfying the \(\mu\) equations}
\[\EqKey{en-eq-911-6}\varepsilon_1^{\lambda_1^{(i)}\alpha_1}\cdot\varepsilon_2^{\lambda_2^{(i)}\alpha_2}\cdots\varepsilon_k^{\lambda_k^{(i)}\alpha_k}=1,\quad i=0, 1, 2, \cdots, \mu-1.\tag{6}\]
\NFolio{FR1}{323}\emph{These \(t\) systems \([\alpha]\) in turn form a divisor \(\mathfrak{G}_{t}\) of \(\mathfrak{G}_{m}\), which gives the reciprocal group of \(\mathfrak{G}_{\mu}\).} If we start from \(\mathfrak{G}_{t}\) and hence from the \(t\) systems of numbers \([\alpha]\), \([\alpha']\), \(\cdots\), \([\alpha^{(t-1)}]\), then requiring the \(t\) equations
\[\varepsilon_1^{\lambda_1\alpha_1^{(i)}}\cdot\varepsilon_2^{\lambda_2\alpha_2^{(i)}}\cdots\varepsilon_k^{\lambda_k\alpha_k^{(i)}}=1,\quad i=0, 1, 2, \cdots, t-1\tag{7}\]
to hold brings us back to the \(\mu\) systems \([\lambda]\). \emph{Thus in turn the group \(\mathfrak{G}_{\mu}\) is reciprocal to the group \(\mathfrak{G}_{t}\).} The following theorem is also easy to prove: \emph{If \(\mathfrak{G}_{\mu'}\) is a divisor of \(\mathfrak{G}_{\mu}\), then the group \(\mathfrak{G}_{t'}\) reciprocal to \(\mathfrak{G}_{\mu'}\) in turn contains the group \(\mathfrak{G}_{t}\) as a divisor.}

As an example, consider an Abelian group \(\mathfrak{G}_{p^{2}}\) whose order is the square of a prime. The group \(\mathfrak{G}_{p^{2}}\) either has the one invariant \(p^{2}\) and is then cyclic, or has two invariants equal to \(p\). In the latter case \(\mathfrak{G}_{p^{2}}\) contains, besides the identity element, \((p^{2}-1)\) elements of period \(p\) that form \((p+1)\) cyclic groups \(\mathfrak{G}_{p}\). Choose a basis \((S_1, S_2)\) and a pair of primitive \(p\)th roots of unity \(\varepsilon_1\), \(\varepsilon_2\), with \(\varepsilon_2=\varepsilon_1^{\nu}\), say. Let \(S_1^{\lambda_1}\cdot S_2^{\lambda_2}\) be a generator of a particular \(\mathfrak{G}_{p}\). Here \(\lambda_1\) and \(\lambda_2\) must not both be \(\equiv 0 \pmod{p}\). The \(p\) pairs of numbers \([\lambda]\), \([\lambda']\), \(\cdots\) are then simply \([i\lambda_1, i\lambda_2]\), with \(i\) running through the values \(0\), \(1\), \(2\), \(\cdots\), \(p-1\). The \(p\) equations \Go{en-eq-911-6}{(6)} reduce to the single congruence
\[\lambda_1\alpha_1+\nu\lambda_2\alpha_2\equiv 0 \pmod{p}.\]
In every case this gives \(p\) solutions \([\alpha_1, \alpha_2]\), which give the group \(\mathfrak{G}_{p}'\) reciprocal to \(\mathfrak{G}_{p}\). \emph{The group \(\mathfrak{G}_{p}'\) generated here by \(S_1^{\nu\lambda_2}\cdot S_2^{-\lambda_1}\) is thus reciprocal to the group \(\mathfrak{G}_{p}\) generated by \(S_1^{\lambda_1}\cdot S_2^{\lambda_2}\).}

Thus the groups \(\mathfrak{G}_{p}\) and \(\mathfrak{G}_{p}'\) generated by \(S_1\) and \(S_2\), respectively, are reciprocal to one another. If the numbers \(\lambda_1\), \(\lambda_2\) are not divisible by \(p\), the two reciprocal groups \(\mathfrak{G}_{p}\) and \(\mathfrak{G}_{p}'\) are equal only if there is a number \(i\) satisfying the congruences
\[\nu\lambda_2\equiv i\lambda_1,\quad -\lambda_1\equiv i\lambda_2 \pmod{p}.\]
This requires
\[\lambda_1^{2}+\nu\lambda_2^{2}\equiv 0 \pmod{p}\]
to hold, so that \(-\nu\) is a ``quadratic residue'' modulo \(p\)\Fn{Cf. ``Dirichlet-Dedekind,'' p. 75 ff.}. In this case there are two self-reciprocal groups \(\mathfrak{G}_{p}\). The remaining groups \(\mathfrak{G}_{p}\) fall into reciprocal pairs.

For any Abelian group \(\mathfrak{G}_{m}\), let \(\chi_1\), \(\chi_2\), \(\cdots\), \(\chi_s\) be any \(s\) of the \(m\) characters. We then have the theorem: \emph{All elements \(T\) of \(\mathfrak{G}_{m}\) satisfying the \(s\) equations}
\[\EqKey{en-eq-914-8}\chi_1(T)=1,\quad \chi_2(T)=1,\cdots,\quad \chi_s(T)=1\tag{8}\]
\emph{form a divisor \(\mathfrak{G}_{\mu}\) of \(\mathfrak{G}_{m}\).} For if \(T_a\) and \(T_b\) belong to these elements, then for each of the \(s\) characters we have
\[\chi(T_a\cdot T_b)=\chi(T_a)\cdot\chi(T_b)=1\]
\NFolio{FR1}{324}so \(T_a\cdot T_b\) belongs to them too. The theorem on \Go{en-f-FR1-322}{p. 322} shows that the construction \Go{en-eq-914-8}{(8)} can give us every divisor of the group \(\mathfrak{G}_{m}\). We must also be able to generate the group \(\mathfrak{G}_{t}^{(\chi)}\) belonging to the divisor \(\mathfrak{G}_{\mu}\) by composing the \(s\) characters \(\chi_1\), \(\chi_2\), \(\cdots\), \(\chi_s\). For by the theorem just cited on \Go{en-f-FR1-322}{p. 322}, the \(s\) characters \(\chi_1\), \(\chi_2\), \(\cdots\), \(\chi_s\) belong to \(\mathfrak{G}_{t}^{(\chi)}\). But if they generated only a proper divisor \(\mathfrak{G}_{t'}^{(\chi)}\) of the entire \(\mathfrak{G}_{t}^{(\chi)}\), the theorem on \Go{en-f-FR1-322}{p. 322} would give a reciprocal group \(\mathfrak{G}_{\mu'}\) of \(\mathfrak{G}_{t'}\) containing \(\mathfrak{G}_{\mu}\) as a proper divisor. Thus the elements \(T\) would not yet be all the elements of \(\mathfrak{G}_{m}\) satisfying equations \Go{en-eq-914-8}{(8)}.

\Head{\SecKey{3.2-s6}\HeadMark{3.2-h915}{§ 6. Two-Sided Elements of an Abelian Group}§ 6. Two-Sided Elements of an Abelian Group.}
Following names used in the theory of integral binary quadratic forms, in particular in an important Abelian group occurring in that theory\Fn{This is the group formed by composition of the classes of quadratic forms of a given discriminant. This group will play an important role in the third volume of the present work.}, we call an element \(S\) of an Abelian group \(\mathfrak{G}_{m}\) that satisfies the equation \(S^{2}=1\) a ``\emph{two-sided element}.'' These elements are therefore the identity element and the elements of period \(2\). So if there is a two-sided element besides the identity, the order \(m\) of the group must be even.

To determine the number of two-sided elements, suppose \(\varkappa\) of the group's invariants are powers of \(2\). By \Go{en-f-FR1-312}{p. 312} ff. we can then choose a basis \((S_1,\penalty300  S_2,\penalty300  \cdots,\penalty300  S_k)\) so that the periods \(l_1\), \(l_2\), \(\cdots\), \(l_\varkappa\) of the first \(\varkappa\) basis elements are even, while the other \((k-\varkappa)\) periods are odd. For the element
\[S=S_1^{\lambda_1}\cdot S_2^{\lambda_2}\cdots S_k^{\lambda_k}\]
to be two-sided, we must have \(S^{2}=1\) and therefore
\[2\lambda_1\equiv 0 \pmod{l_1},\quad 2\lambda_2\equiv 0 \pmod{l_2},\quad \cdots,\quad 2\lambda_k\equiv 0 \pmod{l_k}.\]
The last \((k-\varkappa)\) congruences, since their moduli are odd, each have only the one solution \(\lambda\equiv 0\). The first \(\varkappa\) congruences have even moduli and each have the two solutions \(\lambda\equiv 0\) and \(\lambda\equiv\frac{1}{2}l\). Thus the two-sided elements are given by
\[S=S_1^{\alpha_1\frac{l_1}{2}}\cdot S_2^{\alpha_2\frac{l_2}{2}}\cdots S_\varkappa^{\alpha_\varkappa\frac{l_\varkappa}{2}}\tag{1}\]
where each \(\alpha\) takes the values \(0\) and \(1\). We thus have \(2^{\varkappa}\) combinations of the numbers \(\alpha\) and record the theorem: \emph{An Abelian group \(\mathfrak{G}_{m}\) with \(\varkappa\) even invariants contains in all \(2^{\varkappa}\) two-sided elements, which form a divisor \(\mathfrak{G}_{2^{\varkappa}}\) of order \(2^{\varkappa}\).} Indeed, it is easy to see that composing two two-sided elements always gives another two-sided element.

\NFolio{FR1}{325}Any character \(\chi\) takes the value \(\chi(S)=\pm 1\) on a two-sided element \(S\), since we must have \(\chi(S)^{2}=\chi(S^{2})=\chi(1)=1\). In the group \(\mathfrak{G}_{m}^{(\chi)}\), which by \Go{en-f-FR1-319}{p. 319} is isomorphic to \(\mathfrak{G}_{m}\), the two-sided elements \(S\) correspond to the so-called ``\emph{two-sided characters}.'' These are the characters that for \emph{all} elements \(S\) take only the values \(+1\) or \(-1\). \emph{Thus of the \(m\) characters \(\chi\), a total of \(2^{\varkappa}\) are two-sided and form by themselves a divisor \(\mathfrak{G}_{2^{\varkappa}}^{(\chi)}\) in \(\mathfrak{G}_{m}^{(\chi)}\).} By \Go{en-f-FR1-319}{p. 319} the isomorphic correspondence of the groups \(\mathfrak{G}_{m}\) and \(\mathfrak{G}_{m}^{(\chi)}\) depends on the choice of basis \((S_1,\penalty300  S_2,\penalty300  \cdots,\penalty300  S_k)\) and primitive roots of unity \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_k\). The group \(\mathfrak{G}_{2^{\varkappa}}^{(\chi)}\) of the two-sided characters, however, is unique. So whatever particular isomorphism between the groups \(\mathfrak{G}_{m}\) and \(\mathfrak{G}_{m}^{(\chi)}\) we take, the group of the two-sided characters always corresponds to the equally unique \(\mathfrak{G}_{2^{\varkappa}}\) of the two-sided elements.

By a theorem stated on \Go{en-f-FR1-322}{p. 322}, we can define the group \(\mathfrak{G}_{m\cdot 2^{-\varkappa}}\) reciprocal to the group \(\mathfrak{G}_{2^{\varkappa}}\) as the group of all elements for which the two-sided characters all take the value \(1\). By this definition, this group \(\mathfrak{G}_{m\cdot 2^{-\varkappa}}\), for which we introduce the special notation \(\mathfrak{H}\), is also unique and thus independent of the particular correspondence chosen between \(\mathfrak{G}_{m}\) and \(\mathfrak{G}_{m}^{(\chi)}\). For the cosets belonging to the divisor \(\mathfrak{H}\) we use the notation
\[\EqKey{en-eq-919-2}\mathfrak{H},\quad \mathfrak{H}_1,\quad \mathfrak{H}_2,\quad \cdots,\quad \mathfrak{H}_{2^{\varkappa}-1}.\tag{2}\]
They are determined by the fact that any two-sided character \(\chi\) takes one and the same value at all \(m\cdot 2^{-\varkappa}\) elements of a given coset. Again borrowing a way of speaking customary in the theory of integral binary quadratic forms, we say \emph{that the systems \Go{en-eq-919-2}{(2)} give the \(2^{\varkappa}\) ``genera'' of the elements of \(\mathfrak{G}_{m}\).} Thus each genus consists of \(m\cdot 2^{-\varkappa}\) elements that give one and the same system of values for the \(2^{\varkappa}\) two-sided characters. In particular, we call the first genus \(\mathfrak{H}\) given by the group reciprocal to \(\mathfrak{G}_{2^{\varkappa}}\) the ``\emph{principal genus}.'' The elements of the principal genus give the value \(+1\) for every two-sided character.

\Head{\SecKey{3.2-s7}\HeadMark{3.2-h920}{§ 7. Group of the φ(n) Residue Classes mod n}§ 7. Group of the \(\varphi(n)\) Residue Classes \(\mkern-8mu\mon{n}\).}
As an example of a noteworthy Abelian group, consider the first of the three groups discussed on \Go{en-f-FR1-265}{p. 265} ff. As there, let \(n\) be a positive integer. We now write its prime factorization in the form
\[\EqKey{en-eq-921-1}n=2^{\nu}\cdot p_1^{\nu_1}\cdot p_2^{\nu_2}\cdots p_k^{\nu_k}.\tag{1}\]
Let \(p_1\), \(p_2\), \(\cdots\), \(p_k\) be the distinct odd primes dividing \(n\), so that the exponents satisfy \(\nu_1\), \(\nu_2\), \(\cdots\), \(\nu_k\geqq 1\). The first exponent \(\nu\) is \(\geqq 0\), and it is \(=0\) when \(n\) is odd. Of the \(n\mon{n}\) distinct residue classes, \(\varphi(n)\) by \Go{en-f-FR1-265}{p. 265} consist of numbers coprime to \(n\). These \NFolio{FR1}{326}are the classes we called \(K_0\), \(K_1\), \(\cdots\), \(K_{\varphi-1}\). Let them be represented by the numbers among \(1\), \(2\), \(3\), \(\cdots\), \(n-1\) that are coprime to \(n\), with \(K_0\) in particular consisting of all numbers congruent to \(1\) \(\mkern-8mu\mon{n}\).

To connect more closely with the foregoing developments we now denote these \(\varphi(n)\) residue classes by \(S_0\), \(S_1\), \(\cdots\), \(S_{\varphi-1}\). \emph{They do indeed form the elements of an Abelian group \(\mathfrak{G}_{\varphi}\) of order \(\varphi(n)\), with the operation on the elements being the one defined on} \Go{en-f-FR1-266}{p. 266} \emph{as elementary multiplication of classes.} For we already established there that group property I on \Go{en-f-FR1-268}{p. 268} holds. The associative law II and the commutative law are self-evident here, since composition of the elements is ordinary multiplication. Group property III follows easily from the fact that the congruence \(ax\equiv 1 \pmod{n}\), with \(a\) coprime to \(n\), has one and only one solution \(x\), also coprime to \(n\)\Fn{See ``Dirichlet-Dedekind,'' p. 45.}. We denote this solution briefly by \(a^{-1}\). It follows that for each of the \(\varphi(n)\) residue classes \(S\) there is a residue class \(S'\) such that the product \(S\cdot S'\) gives the class \(S_0\) represented by \(1\), and we may accordingly denote it by \(S^{-1}\). Thus to each element \(S\) there corresponds a definite inverse element \(S^{-1}\). Group property III for \(S_0\), \(S_1\), \(\cdots\), \(S_{\varphi-1}\) follows very easily. For if \(S_i\neq S_k\), then also, for example, \(S_i\cdot S\neq S_k\cdot S\). Indeed, \(S_i\cdot S=S_k\cdot S\) would imply
\[(S_iS)\cdot S^{-1}=(S_k\cdot S)\cdot S^{-1},\quad S_i\cdot(S\cdot S^{-1})=S_i=S_k\cdot(S\cdot S^{-1})=S_k\FnM{en8}.\]\par\nobreak \FnT{en8}{The \(n\mon{n}\) distinct classes \(K_0\), \(K_1\), \(\cdots\), \(K_{n-1}\) do not form a group. For if \(K_0\) is the class represented by \(0\), then \(K_0\cdot K_i=K_0\cdot K_j\) even if \(K_i\neq K_j\). Thus group property III is not satisfied.}

Since the period of each element \(S\) divides the group order \(\varphi(n)\), we have \(S^{\varphi(n)}=1\). The \(\varphi(n)\)th power of any integer \(a\) coprime to \(n\) therefore satisfies the congruence
\[a^{\varphi(n)}\equiv 1 \pmod{n}\tag{2}\]
and in particular if \(n\) is a prime \(p\), we have
\[a^{p-1}\equiv 1 \pmod{p}.\tag{3}\]
Thus the congruence of degree \(\varphi(n)\),
\[\EqKey{en-eq-923-4}x^{\varphi(n)}\equiv 1 \pmod{n}\tag{4}\]
has \(\varphi(n)\) incongruent solutions, namely the \(\varphi(n)\) incongruent numbers coprime to \(n\). The group \(\mathfrak{G}_{\varphi(n)}\) is cyclic if and only if we can find in it an element of period \(\varphi(n)\). In that case congruence \Go{en-eq-923-4}{(4)} has a solution \(x\equiv g\) whose lowest power congruent to \(1\) is \(g^{\varphi(n)}\). Of the \(\varphi(n)\) powers
\[\EqKey{en-eq-923-5}g, g^{2}, g^{3}, \cdots, g^{\varphi-1}, g^{\varphi}\equiv 1\tag{5}\]
\NFolio{FR1}{327}no two can be congruent. For if \(g^{\nu}\equiv g^{\nu'}\) and, say, \(\nu<\nu'\), we would have \(g^{\nu'-\nu}\equiv 1 \pmod{n}\), contrary to the fact that \(g^{\varphi}\equiv 1 \pmod{n}\) is the first such power. Since the numbers \Go{en-eq-923-5}{(5)} are all coprime to \(n\), they give a complete system \(\mkern-8mu\mon{n}\) of pairwise incongruent numbers coprime to \(n\). We call such a number \(g\) a ``\emph{primitive root}'' of the congruence \Go{en-eq-923-4}{(4)}, or briefly a ``\emph{primitive root}'' of \(n\).

For the structure of our group \(\mathfrak{G}_{\varphi}\), then, the fundamental question is above all whether primitive roots of \(n\) exist. The theory of numbers answers it with the following theorem\Fn{For the proof see ``Dirichlet-Dedekind,'' p. 67 ff. and p. 332 ff.}: \emph{Primitive roots of \(n\) exist if and only if \(n\) is a power of an odd prime, twice such a power, or \(=1\) or \(2\) or \(4\). If \(n=2^{\nu}\) with \(\nu\geqq 3\) and hence \(\varphi(n)=\varphi(2^{\nu})=2^{\nu-1}\), the two systems of \(\frac{1}{2}\varphi(n)\) numbers each,}
\[5, 5^{2}, 5^{3}, \cdots, 5^{2^{\nu-2}}\equiv 1\text{ \emph{and} }-5, -5^{2}, -5^{3}, \cdots, -5^{2^{\nu-2}}\equiv -1\]
\emph{give representatives of our \(\varphi(n)\) residue classes.} Leaving aside the cases \(n=1\) and \(n=2\), we conclude that \emph{the group \(\mathfrak{G}_{\varphi(n)}\) is cyclic if and only if \(n\) is the power \(p^{\nu}\) of an odd prime \(p\), or twice such a power, \(2p^{\nu}\), or if \(n=4\). If \(n=2^{\nu}\) with \(\nu\geqq 3\), then we can find a cyclic divisor \(\mathfrak{G}_{\frac{1}{2}\varphi}\) in \(\mathfrak{G}_{\varphi}\).}

For any \(n\) with the prime factorization \Go{en-eq-921-1}{(1)} we can easily construct a basis of the group \(\mathfrak{G}_{\varphi(n)}\) of the kind discussed on \Go{en-f-FR1-312}{p. 312} ff. First let \(g_1'\), \(g_2'\), \(\cdots\), \(g_k'\) be any \(k\) primitive roots of \(p_1^{\nu_1}\), \(p_2^{\nu_2}\), \(\cdots\), \(p_k^{\nu_k}\). Each \(g_i'\) may be replaced by any number \(g_i\) congruent to it \(\mkern-8mu\mon{p_i^{\nu_i}}\). We make use of this by putting
\[g_i=g_i'+h_ip_i^{\nu_i}\equiv 1 \pmod{n\cdot p_i^{-\nu_i}}.\]
We can always find an integer \(h_i\) satisfying this congruence, since \(p_i^{\nu_i}\) is coprime to the modulus \(n\cdot p_i^{-\nu_i}\)\Fn{Cf. ``Dirichlet-Dedekind,'' p. 45.}. Then \(g_i\) is a primitive root of \(p_i^{\nu_i}\), and if for brevity we write
\[\varphi(p_i^{\nu_i})=(p_i-1)p_i^{\nu_i-1}=l_i\tag{6}\]
it also satisfies the congruence
\[g_i^{l_i}\equiv 1 \pmod{n}.\]
The element \(S_i\) corresponding to \(g_i\) now generates a cyclic divisor \(\mathfrak{G}_{l_i}\) of order \(l_i\) of the group \(\mathfrak{G}_{\varphi(n)}\). In the two cases \(\nu=0\) and \(\nu=1\), where \(\varphi(n)=l_1\cdot l_2\cdots l_k\), we obtain a system of representatives of all \(\varphi(n)\) classes \(S\) by forming the products
\[\EqKey{en-eq-925-7}g_1^{\lambda_1}\cdot g_2^{\lambda_2}\cdots g_k^{\lambda_k}\tag{7}\]
and letting \(\lambda_1\) run through a complete residue system \(\mkern-8mu\mon{l_1}\), \(\lambda_2\) through one \(\mkern-8mu\mon{l_2}\), and so on. For all \(\varphi(n)\) numbers \Go{en-eq-925-7}{(7)} are coprime to \(n\), and \NFolio{FR1}{328}it is easy to see that no two are congruent \(\mkern-8mu\mon{n}\)\Fn{For if the two systems of exponents \(\lambda_1\), \(\lambda_2\), \(\cdots\), \(\lambda_k\) and \(\lambda_1'\), \(\lambda_2'\), \(\cdots\), \(\lambda_k'\) gave two numbers congruent \(\mkern-8mu\mon{n}\), the numbers would also be congruent \(\mkern-8mu\mon{p_i^{\nu_i}}\). But since the \((k-1)\) numbers \(g_1\), \(\cdots\), \(g_{i-1}\), \(g_{i+1}\), \(\cdots\), \(g_k\) are congruent to \(1\) with respect to this modulus, we would have
\[g_i^{\lambda_i'}\equiv g_i^{\lambda_i} \pmod{p_i^{\nu_i}}\]
from which \(\lambda_i'=\lambda_i\) follows.}. \emph{Accordingly, in the two cases \(\nu=0\) and \(\nu=1\), that is, when \(n\) is either odd or twice an odd number, \((S_1,\penalty300  S_2,\penalty300  \cdots,\penalty300  S_k)\) is a basis of the group \(\mathfrak{G}_{\varphi(n)}\).}

Second, if \(\nu=2\), so that \(n\) is four times an odd number, add the number \(g'=\frac{1}{2}n+1\), which is \(\equiv 3 \pmod{4}\) and thus a primitive root of \(4\), and which also satisfies the congruence \(g'\equiv 1 \pmod{\frac{1}{4}n}\). We now have \(\varphi(n)=2\cdot l_1\cdot l_2\cdots l_k\) and get in the expression
\[g'^{\lambda'}\cdot g_1^{\lambda_1}\cdot g_2^{\lambda_2}\cdots g_k^{\lambda_k}\tag{8}\]
with \(\lambda'\) running through the numbers \(0\) and \(1\), and \(\lambda_1\), \(\lambda_2\), \(\cdots\), \(\lambda_k\) as before, a system of \(\varphi(n)\) numbers coprime to \(n\) and pairwise incongruent \(\mkern-8mu\mon{n}\). Let the element \(S'\) correspond to the number \(g'\). Then we have the theorem: \emph{If \(\nu=2\), so that \(n\) is four times an odd number, then \((S',\penalty300  S_1,\penalty300  S_2,\penalty300  \cdots,\penalty300  S_k)\) is a basis of the group \(\mathfrak{G}_{\varphi(n)}\).}

Third, if \(\nu>2\), then in addition to the primitive roots \(g_1\), \(g_2\), \(\cdots\), \(g_k\) we determine two integers \(g'\) and \(g''\) by the conditions
\[g'=h'\cdot 2^{\nu}-1\equiv 1,\quad g''=h''\cdot 2^{\nu}+5\equiv 1 \pmod{n\cdot 2^{-\nu}}.\]
Since \(2^{\nu}\) is coprime to the modulus \(n\cdot 2^{-\nu}\), there are integers \(h'\) and \(h''\) satisfying these congruences. By what we said above about representing all roots of congruence \Go{en-eq-923-4}{(4)} when \(n=2^{\nu}\), we now have a system of \(\varphi(n)\) numbers coprime to \(n\) and pairwise incongruent \(\mkern-8mu\mon{n}\) in the expression
\[g'^{\lambda'}\cdot g''^{\lambda''}\cdot g_1^{\lambda_1}\cdot g_2^{\lambda_2}\cdots g_k^{\lambda_k}\tag{9}\]
if \(\lambda'\) runs through \(0\) and \(1\), \(\lambda''\) through \(0\), \(1\), \(2\), \(\cdots\), \(\frac{1}{2}\varphi(2^{\nu})-1=2^{\nu-2}-1\), and \(\lambda_1\), \(\lambda_2\), \(\cdots\), \(\lambda_k\) are used as above. Let the elements \(S'\) and \(S''\) of the group \(\mathfrak{G}_{\varphi(n)}\) correspond to the numbers \(g'\) and \(g''\). We then have a third theorem: \emph{If \(\nu\geqq 3\) and thus \(n\) is divisible by \(8\), then \((S',\penalty300  S'',\penalty300  S_1,\penalty300  S_2,\penalty300  \cdots,\penalty300  S_k)\) is a basis of the Abelian group \(\mathfrak{G}_{\varphi(n)}\).}

In the three cases thus distinguished, the periods of the basis elements are
\[l_1=(p_1-1)p_1^{\nu_1-1}, l_2=(p_2-1)p_2^{\nu_2-1}, \cdots, l_k=(p_k-1)p_k^{\nu_k-1}\tag*{1.}\]
\[l'=2,\quad l_1,\quad l_2,\cdots, l_k\tag*{2.}\]
\[l'=2,\quad l''=2^{\nu-2},\quad l_1,\quad l_2,\cdots, l_k.\tag*{3.}\]
In each case the prime powers occurring in these numbers \(l\) are the ``\emph{invariants}'' of the group \(\mathfrak{G}_{\varphi(n)}\). Taking as an example \(n=17640\) \NFolio{FR1}{329}\(=2^{3}\cdot 3^{2}\cdot 5\cdot 7^{2}\), we are in case 3 and are dealing with a group \(\mathfrak{G}_{4032}\) of order \(4032\). The invariants of this group are \(4\), \(2\), \(2\), \(2\), \(2\), \(3\), \(3\), \(7\).

The number \(\varkappa\) of invariants that are powers of \(2\) is \(k\), \(k+1\), and \(k+2\) in the three cases, respectively. Accordingly the number of two-sided elements, and hence of two-sided characters, is \(2^{k}\), \(2\cdot 2^{k}\), and \(4\cdot 2^{k}\), respectively. For the \(\mathfrak{G}_{4032}\) just considered, the two-sided elements form a group \(\mathfrak{G}_{32}\), and the corresponding reciprocal group is a \(\mathfrak{G}_{126}\). If \(n\) is an odd prime \(p\), then \(\varkappa=1\) and there are two two-sided characters, the identity character and one other. The second two-sided character is given by the \emph{Legendre symbol} \(\left(\frac{a}{p}\right)\) from the theory of quadratic residues, where \(a\) is a number representing the residue class \(S\)\Fn{Cf. ``Dirichlet-Dedekind,'' p. 78 ff.}. Indeed the symbol \(\left(\frac{a}{p}\right)\) takes only the values \(+1\) or \(-1\) for the \((p-1)\) numbers \(a\) of a system of numbers not divisible by \(p\) and pairwise incongruent \(\mkern-8mu\mon{p}\), so each element \(S\) of the group has a definite one of these two values assigned to it. On the other hand, the Legendre symbol satisfies the condition
\[\left(\frac{a\cdot b}{p}\right)=\left(\frac{a}{p}\right)\cdot\left(\frac{b}{p}\right)\]
so it does indeed have the property \Go{en-eq-895-1}{(1)} on \Go{en-f-FR1-317}{p. 317} essential to a group character. Here the two-sided elements form the group \(\mathfrak{G}_{2}\) given by the two residue classes represented by \(1\) and \((p-1)\). The group \(\mathfrak{G}_{\frac{1}{2}(p-1)}\) reciprocal to \(\mathfrak{G}_{2}\) corresponds to the \(\frac{1}{2}(p-1)\) quadratic residues modulo \(p\).

\selectlanguage{english}\frenchspacing
\UnitStart{3.3}{PART THREE, CHAPTER 3}{3.3. Permutation Groups}
\Source{Braunschweig: Vieweg, 1924, pp.~329--353}
\PaperTitle{Chapter Three.\NL Permutation Groups.}
\Head{\SecKey{3.3-s1}\HeadMark{3.3-h930}{§ 1. Definition of Permutation Groups}§ 1. Definition of Permutation Groups.}
The general theorems on finite groups developed so far were independent of whatever particular meaning the elements of the group \(\mathfrak{G}_{m}\) might have. What follows concerns groups of permutations. Suppose we are given \(n\) objects of the same kind. We number them and use their numbers \(1\), \(2\), \(3\), \(\cdots\), \(n\) as names. There are then \(n!\) different arrangements of these objects in all. A first arrangement of the \(n\) objects is \(1\), \(2\), \(3\), \(\cdots\), \(n\), with the numbers written in their natural order. Denote any of the \(n!\) arrangements by \(a_1\), \(a_2\), \(a_3\), \(\cdots\), \(a_n\), \NFolio{FR1}{330}so that the \(a_k\) are the numbers \(1\), \(2\), \(3\), \(\cdots\), \(n\) in the arrangement in question. By the operation \(S_a\) we mean simultaneously replacing the object \(1\) by \(a_1\), \(2\) by \(a_2\), and so on, and in general \(k\) by \(a_k\). We call this operation \(S_a\) a ``\emph{permutation}'' of the \(n\) objects. Thus, corresponding to the \(n!\) arrangements \(a_1\), \(a_2\), \(a_3\), \(\cdots\), \(a_n\), there are \(n!\) different permutations of the \(n\) objects.

The permutation \(S_a\) can be written symbolically as
\[\EqKey{en-eq-932-1}S_a=\begin{pmatrix} 1, & 2, & 3, & \cdots, & n \\ a_1, & a_2, & a_3, & \cdots, & a_n \end{pmatrix}.\tag{1}\]
The object \(a_k\) that is to replace \(k\) thus stands below \(k\). The order chosen in the top row does not matter. For example, we may also write \(S_a\) as
\[S_a=\begin{pmatrix} 2, & 5, & 1, & \cdots, & n-3 \\ a_2, & a_5, & a_1, & \cdots, & a_{n-3} \end{pmatrix}\]
provided that each of the \(n\) objects appears once in the first row and \(k\) always has \(a_k\) below it. We also use \(S_a=(k, a_k)\) as a slightly shorter notation for \(S_a\).

The permutation \(S_0=(k, k)\), in which every object is replaced by itself, is called the ``\emph{identity permutation}.'' Since it will give the identity element of the group we are about to define, we also denote it simply by \(1\). The permutation \((a_k, k)\), which reverses this process by replacing \(a_1\) by \(1\), \(a_2\) by \(2\), and so on, is called ``\emph{inverse}'' to the permutation \(S_a\) and is denoted by \(S_a^{-1}\).

If we apply \(S_a=(k, a_k)\) first and then the permutation \(S_b=(k, b_k)=(a_k, b_{a_k})\), we again get just one permutation, namely \((k, b_{a_k})\), which we denote symbolically by the product \(S_b\cdot S_a\), as follows.
\[S_b\cdot S_a=(k, b_{a_k})=\begin{pmatrix} 1, & 2, & \cdots, & n \\ b_{a_1}, & b_{a_2}, & \cdots, & b_{a_n} \end{pmatrix}.\tag{2}\]
We can just as readily form such symbolic products of three or more factors, which again always give permutations. Thus the system of all \(n!\) permutations has group property I. It is also easy to see that the associative law holds for these products. Indeed, if in addition to \(S_a\) and \(S_b\) we have a third permutation given by \(S_c=(k, c_k)=\left(b_{a_k}, c_{b_{a_k}}\right)\), then
\[\EqKey{en-eq-934-3}S_c\cdot(S_b\cdot S_a)=\left(k, c_{b_{a_k}}\right).\tag{3}\]
On the other hand,
\[S_c\cdot S_b=\left(k, c_{b_k}\right)=\left(a_k, c_{b_{a_k}}\right)\]
so that \((S_c\cdot S_b)\cdot S_a\) takes us back to the permutation \(S_c\cdot(S_b\cdot S_a)\) given in \Go{en-eq-934-3}{(3)}. Thus group property II is satisfied as well. Finally, if the permutations \(S_b=\left(a_k, b_{a_k}\right)\) and \(S_c=\left(a_k, c_{a_k}\right)\) are different, then \(S_b\cdot S_a=\left(k, b_{a_k}\right)\) and \(S_c\cdot S_a=\left(k, c_{a_k}\right)\) are always different too, and likewise \(S_a\cdot S_b\neq S_a\cdot S_c\), so that group property III also holds. \emph{All} \NFolio{FR1}{331}\emph{\(n!\) permutations of \(n\) objects, taken as elements, form a group \(\mathfrak{G}_{n!}\) of order \(n!\), which we call a ``permutation group.''} The number \(n\) of objects is to be called the ``\emph{degree}'' of the group \(\mathfrak{G}_{n!}\).

Every divisor of \(\mathfrak{G}_{n!}\) is also to count as a ``\emph{permutation group}.'' To distinguish it from these, we also call the whole group \(\mathfrak{G}_{n!}\) the ``\emph{symmetric permutation group}'' or simply the ``\emph{symmetric group}'' of degree \(n\)\Fn{If we are dealing with the \(n!\) permutations of \(n\) variables \(x_1\), \(x_2\), \(\cdots\), \(x_n\), the ``symmetric functions'' (cf. \Go{en-f-FR1-99}{p. 99}) of \(x_1\), \(x_2\), \(\cdots\), \(x_n\) are invariant under the operations of \(\mathfrak{G}_{n!}\).}. Incidentally, the symmetric group \(\mathfrak{G}_{n!}\) contains all the preceding groups \(\mathfrak{G}_{(n-1)!}\), \(\mathfrak{G}_{(n-2)!}\), \(\cdots\) as divisors. For example, the divisor \(\mathfrak{G}_{(n-1)!}\) is given by all permutations \Go{en-eq-932-1}{(1)} with \(a_n=n\). We conclude from this \emph{that the permutation groups \(\mathfrak{G}_{n!}\) are not commutative.} For \(\mathfrak{G}_{6}\) of degree \(3\), which is contained in all the subsequent groups \(\mathfrak{G}_{4!}\), \(\mathfrak{G}_{5!}\), \(\cdots\), is not commutative. If, for instance, we put
\[S_1=\begin{pmatrix} 1, & 2, & 3 \\ 3, & 2, & 1 \end{pmatrix},\quad S_2=\begin{pmatrix} 1, & 2, & 3 \\ 2, & 3, & 1 \end{pmatrix}\]
it is easy to find
\[S_2\cdot S_1=\begin{pmatrix} 1, & 2, & 3 \\ 1, & 3, & 2 \end{pmatrix},\quad S_1\cdot S_2=\begin{pmatrix} 1, & 2, & 3 \\ 2, & 1, & 3 \end{pmatrix}\]
so that indeed \(S_1\cdot S_2\neq S_2\cdot S_1\).

To find the period of a permutation \(S\), and with it the order of the cyclic divisor of \(\mathfrak{G}_{n!}\) generated by \(S\), we proceed as follows. Suppose that on applying \(S\) an arbitrary one of the \(n\) objects, \(\alpha_1\), goes to \(\alpha_2\), then \(\alpha_2\) to \(\alpha_3\), \(\alpha_3\) to \(\alpha_4\), and so on. Follow the sequence \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\cdots\) until we first reach an object \(\alpha_{\tau+1}\) that has already occurred in the sequence. Then \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_\tau\) are all distinct, and \(\alpha_{\tau+1}\) must equal \(\alpha_1\). For if \(\alpha_{\tau+1}=\alpha_k\) with \(k>1\), the objects \(\alpha_\tau\) and \(\alpha_{k-1}\) obtained from \(\alpha_{\tau+1}\) and \(\alpha_k\) by \(S^{-1}\) would also be equal, and so \(\alpha_{\tau+1}\) would not be the first object of the sequence \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\cdots\) that had already occurred in it. The \(\tau\) objects \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_\tau\) are ``permuted in a cycle,'' as we say, by \(S\), and we call the list \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\cdots\), \(\alpha_\tau\) a ``\emph{cycle of length \(\tau\)}'' of the permutation \(S\).

If in particular \(\tau=n\), then \(S\) is the permutation
\[\EqKey{en-eq-937-4}S=\begin{pmatrix} \alpha_1, & \alpha_2, & \alpha_3, & \cdots, & \alpha_n \\ \alpha_2, & \alpha_3, & \alpha_4, & \cdots, & \alpha_1 \end{pmatrix}.\tag{4}\]
This permutation \(S\), which replaces each object in the arrangement in the first row by the next and the last \(\alpha_n\) by the first \(\alpha_1\) again, is called a ``\emph{cyclic permutation}'' of the \(n\) objects. It generates a cyclic divisor \(\mathfrak{G}_{n}\) of \(\mathfrak{G}_{n!}\). But if \(\tau<n\), then \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_\tau\) do not yet exhaust all \(n\) objects. Let the \(\tau'\) objects \(\alpha_1'\), \(\alpha_2'\), \(\cdots\), \(\alpha_{\tau'}'\) then form a second cycle of length \(\tau'\) of \(S\), and perhaps \(\alpha_1''\), \(\alpha_2''\), \(\cdots\), \(\alpha_{\tau''}''\) a cycle of length \(\tau''\), and so on. We now have
\[\EqKey{en-eq-937-5}S=\begin{pmatrix} \alpha_1, & \alpha_2, & \cdots, & \alpha_\tau, & \alpha_1', & \alpha_2', & \cdots, & \alpha_{\tau'}', & \cdots \\ \alpha_2, & \alpha_3, & \cdots, & \alpha_1, & \alpha_2', & \alpha_3', & \cdots, & \alpha_1', & \cdots \end{pmatrix}\tag{5}\]
\NFolio{FR1}{332}and in this way find \(S\) decomposed into a number of cycles. We then have the following theorem: \emph{The period \(\nu\) of the element \(S\), and with it the order \(\nu\) of the cyclic divisor of \(\mathfrak{G}_{n!}\) generated by \(S\), is the least common multiple of the lengths \(\tau\), \(\tau'\), \(\tau''\), \(\cdots\) of the individual cycles.}

\Head{\SecKey{3.3-s2}\HeadMark{3.3-h938}{§ 2. Transitive and Intransitive Groups}§ 2. Transitive and Intransitive Groups.}
We called the number \(n\) the ``degree'' of the group \(\mathfrak{G}_{n!}\) insofar as this group consists of all permutations of \(n\) objects. Thus the notion of degree attaches only to the representation of \(\mathfrak{G}_{n!}\) by permutations of \(n\) objects. In the same sense, we will also call every divisor of \(\mathfrak{G}_{n!}\) a ``permutation group of degree \(n\),'' since the elements of the divisor are themselves permutations of \(n\) objects. The divisor \(\mathfrak{G}_{(n-1)!}\) consisting of all permutations with \(a_n=n\) is in this sense a permutation group of degree \(n\). But if we simply leave out the \(n\)th object, this divisor can also be represented as a permutation group of degree \((n-1)\).

What follows about the transitivity and intransitivity of permutation groups of degree \(n\) likewise has meaning only for the representation of these groups by permutations of \(n\) objects. These notions thus by no means carry over from a group to every group isomorphic to it as all the notions and theorems developed in the preceding chapters do.

Let \(\mathfrak{G}_{m}\) now be any of our permutation groups of degree \(n\), that is, any divisor of \(\mathfrak{G}_{n!}\). Two objects \(\alpha_1\), \(\alpha_2\) are called ``\emph{connected by \(\mathfrak{G}_{m}\)}'' if there is a permutation \(S\) in \(\mathfrak{G}_{m}\) that replaces \(\alpha_1\) by \(\alpha_2\). The permutation \(S^{-1}\), also contained in \(\mathfrak{G}_{m}\), then of course replaces \(\alpha_2\) by \(\alpha_1\). If two objects are connected by \(\mathfrak{G}_{m}\) to a third, then they are also connected to each other by \(\mathfrak{G}_{m}\). Thus if \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_\tau\) are all the objects connected to \(\alpha_1\) by \(\mathfrak{G}_{m}\), each of these \(\tau\) objects is connected by \(\mathfrak{G}_{m}\) to every one of them and to no other object.

If \(\tau=n\), that is, if each of the \(n\) objects is connected to every other by \(\mathfrak{G}_{m}\), then the group \(\mathfrak{G}_{m}\) is called ``\emph{transitive}.'' If \(\tau<n\), we can set up a second system of objects \(\alpha_1'\), \(\alpha_2'\), \(\cdots\), \(\alpha_{\tau'}'\) connected by \(\mathfrak{G}_{m}\), and perhaps a third such system, and so on. Two objects taken from different systems are then not connected by \(\mathfrak{G}_{m}\). In the case \(\tau<n\), \(\mathfrak{G}_{m}\) is called ``\emph{intransitive},'' and the different systems of connected objects are called the ``\emph{systems of intransitivity}'' of \(\mathfrak{G}_{m}\). The cyclic permutation \Go{en-eq-937-4}{(4)}, \Go{en-f-FR1-331}{p. 331}, plainly generates a transitive group \(\mathfrak{G}_{n}\). The permutation \Go{en-eq-937-5}{(5)}, \Go{en-f-FR1-331}{p. 331}, with more than one cycle, on the other hand, generates an intransitive cyclic group, and its different cycles give the systems of intransitivity.

We can develop the notion of transitivity further as follows. A permutation group \(\mathfrak{G}_{m}\) of degree \(n\) is called ``\emph{\(k\)-transitive}'' \NFolio{FR1}{333}if, for an arbitrary choice of the \(k\) objects \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_k\), there is always a permutation \(S\) in \(\mathfrak{G}_{m}\) of the form
\[S=\begin{pmatrix} 1, & 2, & 3, & \cdots, & k, & \cdots \\ \alpha_1, & \alpha_2, & \alpha_3, & \cdots, & \alpha_k, & \cdots \end{pmatrix},\]
which therefore takes the \(k\) objects \(1\), \(2\), \(\cdots\), \(k\) to the \(k\) arbitrarily chosen objects \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_k\) in that order. The permutation \(S^{-1}\) inverse to \(S\), which is also contained in \(\mathfrak{G}_{m}\), then takes \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_k\) back to \(1\), \(2\), \(\cdots\), \(k\). Clearly, the \(k\)-transitive group \(\mathfrak{G}_{m}\) also always contains a permutation that takes any \(k\) objects \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_k\) to any \(k\) objects \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_k\) in that order. More precisely, we call the group \(\mathfrak{G}_{m}\) \(k\)-transitive when it is not also \((k+1)\)-transitive or \((k+2)\)-transitive, and so on.

\Head{\SecKey{3.3-s3}\HeadMark{3.3-h944}{§ 3. Representation of Every G\_m as a Permutation Group}§ 3. Representation of Every \(\mathfrak{G}_{m}\) as a Permutation Group.}
Permutation groups will take on a fundamental role in the algebraic applications of group theory. They are important for general group theory \emph{because every finite group can be represented as a permutation group.}

To see this, take any finite group \(\mathfrak{G}_{m}\) of order \(m\). Let \(\mathfrak{G}_{\mu}\) be an arbitrary proper divisor\Fn{Every \(\mathfrak{G}_{m}\) has at least one proper divisor, namely \(\mathfrak{G}_{1}\).} of \(\mathfrak{G}_{m}\), and let one of the two systems of cosets of \(\mathfrak{G}_{\mu}\) be
\[\EqKey{en-eq-946-1}\mathfrak{G}_{\mu},\quad V_1\cdot\mathfrak{G}_{\mu},\quad V_2\cdot\mathfrak{G}_{\mu},\cdots,\quad V_{t-1}\cdot\mathfrak{G}_{\mu}\tag{1}\]
where \(m=\mu\cdot t\) and \(t\) is the index of the divisor \(\mathfrak{G}_{\mu}\). With any element \(S_a\) of \(\mathfrak{G}_{m}\) we form the \(t\) symbolic products
\[S_a\cdot\mathfrak{G}_{\mu},\quad S_a\cdot V_1\cdot\mathfrak{G}_{\mu},\cdots,\quad S_a\cdot V_{t-1}\cdot\mathfrak{G}_{\mu}\tag{2}\]
these again represent the \(t\) cosets \Go{en-eq-946-1}{(1)} in some order. Thus in
\[\EqKey{en-eq-946-3}S_a'=\begin{pmatrix} \mathfrak{G}_{\mu}, & V_1\cdot\mathfrak{G}_{\mu}, & \cdots, & V_{t-1}\cdot\mathfrak{G}_{\mu} \\ S_a\cdot\mathfrak{G}_{\mu}, & S_a\cdot V_1\cdot\mathfrak{G}_{\mu}, & \cdots, & S_a\cdot V_{t-1}\cdot\mathfrak{G}_{\mu} \end{pmatrix}\tag{3}\]
we have a permutation \(S_a'\) of the \(t\) objects \Go{en-eq-946-1}{(1)} uniquely assigned to the group element \(S_a\).

A second permutation \(S_b'\) of this kind
\[S_b'=\begin{pmatrix} \mathfrak{G}_{\mu}, & V_1\cdot\mathfrak{G}_{\mu}, & \cdots, & V_{t-1}\cdot\mathfrak{G}_{\mu} \\ S_b\cdot\mathfrak{G}_{\mu}, & S_b\cdot V_1\cdot\mathfrak{G}_{\mu}, & \cdots, & S_b\cdot V_{t-1}\cdot\mathfrak{G}_{\mu} \end{pmatrix}\tag{4}\]
corresponding to the element \(S_b\) of the group \(\mathfrak{G}_{m}\) can also be put into the form
\[S_b'=\begin{pmatrix} S_a\cdot\mathfrak{G}_{\mu}, & S_a\cdot V_1\cdot\mathfrak{G}_{\mu}, & \cdots, & S_a\cdot V_{t-1}\cdot\mathfrak{G}_{\mu} \\ S_b\cdot S_a\cdot\mathfrak{G}_{\mu}, & S_b\cdot S_a\cdot V_1\cdot\mathfrak{G}_{\mu}, & \cdots, & S_b\cdot S_a\cdot V_{t-1}\cdot\mathfrak{G}_{\mu} \end{pmatrix}.\]
\NFolio{FR1}{334}Thus if we apply the permutations \(S_a'\) and \(S_b'\) in succession to the \(t\) objects \Go{en-eq-946-1}{(1)}, we get the permutation
\[S_b'\cdot S_a'=\begin{pmatrix} \mathfrak{G}_{\mu}, & V_1\cdot\mathfrak{G}_{\mu}, & \cdots, & V_{t-1}\cdot\mathfrak{G}_{\mu} \\ (S_b\cdot S_a)\cdot\mathfrak{G}_{\mu}, & (S_b\cdot S_a)\cdot V_1\cdot\mathfrak{G}_{\mu}, & \cdots, & (S_b\cdot S_a)\cdot V_{t-1}\cdot\mathfrak{G}_{\mu} \end{pmatrix}.\]
We thus arrive at the permutation of the \(t\) objects \Go{en-eq-946-1}{(1)} that is assigned to the group element \(S_b\cdot S_a\). So if \(S_0'\), \(S_1'\), \(\cdots\), \(S_{m-1}'\) are the permutations of the \(t\) objects \Go{en-eq-946-1}{(1)} corresponding to the group elements \(S_0\), \(S_1\), \(\cdots\), \(S_{m-1}\), with \(S_0'\) the identity permutation corresponding to the identity element \(S_0\), then the system \(S_0'\), \(S_1'\), \(\cdots\), \(S_{m-1}'\) certainly has group property I, since \(S_b'\cdot S_a'\) occurs again among the permutations. In fact \(S_b'\cdot S_a'\) is the permutation assigned to the element \(S_b\cdot S_a\). Group property II also holds, since the associative law applies to the composition of permutations. Finally, our system of permutations \(S'\) always has group property III as well, as we can already see from the relevant discussion on \Go{en-f-FR1-330}{pp. 330} ff.

We must now ask whether the \(m\) permutations \(S'\) are all different. Recall first that all divisors of \(\mathfrak{G}_{m}\) conjugate to \(\mathfrak{G}_{\mu}\) occur in the system of \(t\) groups
\[\EqKey{en-eq-948-5}\mathfrak{G}_{\mu},\quad V_1\cdot\mathfrak{G}_{\mu}\cdot V_1^{-1},\quad V_2\cdot\mathfrak{G}_{\mu}\cdot V_2^{-1},\quad \cdots,\quad V_{t-1}\cdot\mathfrak{G}_{\mu}\cdot V_{t-1}^{-1},\tag{5}\]
which need by no means all be different. The intersection \(\mathfrak{D}_{\nu}\) of the groups \Go{en-eq-948-5}{(5)} is a normal divisor of order \(\nu\) of \(\mathfrak{G}_{m}\), whose index \(s\) is found from \(m=\nu\cdot s\). We form a system of cosets of the normal divisor \(\mathfrak{D}_{\nu}\) as follows.
\[\EqKey{en-eq-948-6}U_0\cdot\mathfrak{D}_{\nu}=\mathfrak{D}_{\nu},\quad U_1\cdot\mathfrak{D}_{\nu},\quad U_2\cdot\mathfrak{D}_{\nu},\quad \cdots,\quad U_{s-1}\cdot\mathfrak{D}_{\nu}.\tag{6}\]
Now suppose that the same permutation corresponds to the two elements \(S_a\) and \(S_b\). The necessary and sufficient condition for this is that the \(t\) equations
\[S_a\cdot\mathfrak{G}_{\mu}=S_b\cdot\mathfrak{G}_{\mu},\quad S_a\cdot V_1\cdot\mathfrak{G}_{\mu}=S_b\cdot V_1\cdot\mathfrak{G}_{\mu},\quad \cdots,\quad S_a\cdot V_{t-1}\cdot\mathfrak{G}_{\mu}=S_b\cdot V_{t-1}\cdot\mathfrak{G}_{\mu}\]
or the \(t\) equivalent equations
\[\begin{gathered}\mathfrak{G}_{\mu}=(S_a^{-1}\cdot S_b)\cdot\mathfrak{G}_{\mu},\quad V_1\cdot\mathfrak{G}_{\mu}\cdot V_1^{-1}=(S_a^{-1}\cdot S_b)\cdot(V_1\cdot\mathfrak{G}_{\mu}\cdot V_1^{-1}),\quad \cdots,\\ V_{t-1}\cdot\mathfrak{G}_{\mu}\cdot V_{t-1}^{-1}=(S_a^{-1}\cdot S_b)\cdot(V_{t-1}\cdot\mathfrak{G}_{\mu}\cdot V_{t-1}^{-1})\end{gathered}\tag{7}\]
hold. But these equations hold if and only if \(S_a^{-1}\cdot S_b\) is contained in all the groups \Go{en-eq-948-5}{(5)}, and thus in their intersection \(\mathfrak{D}_{\nu}\). So \(S_b\) must belong to the coset \(S_a\cdot\mathfrak{D}_{\nu}\), or in other words the two elements \(S_a\), \(S_b\) must be contained in the same coset \Go{en-eq-948-6}{(6)}. The elements \(S\) of any one coset \Go{en-eq-948-6}{(6)} give the same permutation of the \(t\) objects \Go{en-eq-946-1}{(1)}, while two elements from different cosets \Go{en-eq-948-6}{(6)} always give different permutations.

So there are \(s\) different permutations in all, which are conveniently denoted by \(U_0'=1\), \(U_1'\), \(U_2'\), \(\cdots\), \(U_{s-1}'\) in correspondence with the cosets \Go{en-eq-948-6}{(6)}. Their composition takes us back to the composition of the \(s\) cosets \Go{en-eq-948-6}{(6)} discussed on \Go{en-f-FR1-276}{p. 276}. We then \NFolio{FR1}{335}had to regard the cosets as elements \(\overline{U}_0\), \(\overline{U}_1\), \(\cdots\), \(\overline{U}_{s-1}\), and as such they formed the complementary group \(\overline{\mathfrak{G}}_{s}=\mathfrak{G}_{m}/\mathfrak{D}_{\nu}\) belonging to the normal divisor \(\mathfrak{D}_{\nu}\). Notice also that the permutation group \(\mathfrak{G}_{s}'\) we have constructed, with elements \(U_0'=1\), \(U_1'\), \(U_2'\), \(\cdots\), \(U_{s-1}'\), is transitive. Indeed, the element \(V_i\) corresponds to a permutation \Go{en-eq-946-3}{(3)} that takes \(\mathfrak{G}_{\mu}\) to \(V_i\cdot\mathfrak{G}_{\mu}\). We have thus arrived at the following theorem: \emph{If \(\mathfrak{G}_{\mu}\) is an arbitrary divisor of \(\mathfrak{G}_{m}\), then the \(s\) different permutations \(U_0'=1\), \(U_1'\), \(U_2'\), \(\cdots\), \(U_{s-1}'\) of the \(t\) cosets \Go{en-eq-946-1}{(1)} corresponding to the elements of \(\mathfrak{G}_{m}\) form a transitive permutation group \(\mathfrak{G}_{s}'\) of degree \(t\), isomorphic to the complementary group \(\overline{\mathfrak{G}}_{s}=\mathfrak{G}_{m}/\mathfrak{D}_{\nu}\) of the intersection \(\mathfrak{D}_{\nu}\) of all the divisors conjugate to \(\mathfrak{G}_{\mu}\).}

If \(\nu=1\), so that the conjugate divisors \Go{en-eq-948-5}{(5)} have only the identity element in common, as always happens, for example, if \(\mathfrak{G}_{m}\) is simple, the group \(\overline{\mathfrak{G}}_{s}\) is identical with the group \(\mathfrak{G}_{m}\) itself. \emph{If the conjugate divisors \Go{en-eq-948-5}{(5)} have only the element \(1\) in common, we arrive at a representation of \(\mathfrak{G}_{m}\) in the form of a transitive permutation group of degree \(t\).} This happens in particular when we choose \(\mathfrak{G}_{1}\), consisting only of the identity element \(1\), as the group \(\mathfrak{G}_{\mu}\), for then the \(t\) cosets \Go{en-eq-946-1}{(1)} are the elements of \(\mathfrak{G}_{m}\) themselves. We arrive at the following theorem: \emph{Every finite group \(\mathfrak{G}_{m}\) can be represented as a simply transitive permutation group of degree \(m\), with the \(m\) elements themselves as the objects undergoing the permutations.}

As an example, consider the group of rotations of a regular hexahedron into itself. The centers of the faces of the hexahedron are the six vertices of a regular octahedron inscribed in it. The group in question, which turns out to be a \(\mathfrak{G}_{24}\) of order \(24\), is usually called the ``\emph{octahedral group}.'' To see that the octahedral group has order \(24\), note that a given one of the \(6\) vertices of the octahedron can go to any one of them under a rotation, which gives \(6\) possibilities. There are then \(4\) positions of the octahedron in which the vertex in question is held fixed in its new position. This gives \(6\cdot 4\) rotations of the octahedron, and hence of the hexahedron, into itself in all. We have counted the ``rotation'' in which the octahedron remains at rest. It gives the identity element of the octahedral group \(\mathfrak{G}_{24}\).

To enumerate the cyclic divisors of \(\mathfrak{G}_{24}\), we first take the three diagonals of the octahedron. They form three mutually perpendicular axes and, in the hexahedron, are the lines joining the centers of pairs of opposite faces. A rotation through \(90\) degrees about any one of these three diagonals takes the octahedron into itself. We have thus found an element of period \(4\) in \(\mathfrak{G}_{24}\) which generates a cyclic divisor \(\mathfrak{G}_{4}\). The three diagonals correspond to three conjugate cyclic groups \(\mathfrak{G}_{4}\), which besides the identity element give six elements of period \(4\) and three of period \(2\). The latter three generate three conjugate divisors \(\mathfrak{G}_{2}\). That the \NFolio{FR1}{336}three groups \(\mathfrak{G}_{4}\), \(\mathfrak{G}_{4}'\), \(\mathfrak{G}_{4}''\) belonging to the diagonals of the octahedron are conjugate follows from the fact that the diagonals are all of the same kind. If \(S\) is a rotation taking the first diagonal to the second, then \(\mathfrak{G}_{4}'=S\cdot\mathfrak{G}_{4}\cdot S^{-1}\). Next we consider the four diagonals of the hexahedron, which in the octahedron are the lines joining the centers of opposite faces. A rotation through \(120\) degrees about any one of these diagonals takes the hexahedron into itself. In this way we get an element of period \(3\) in \(\mathfrak{G}_{24}\) that generates a cyclic group \(\mathfrak{G}_{3}\). Corresponding to the four diagonals of the hexahedron, we get four conjugate cyclic groups \(\mathfrak{G}_{3}\), which besides the identity element give eight elements of period \(3\) in all. Finally, consider the six lines joining the midpoints of diametrically opposite edges of the hexahedron. These play the same role for the octahedron. A rotation through \(180\) degrees about any one of these lines takes the hexahedron into itself. We thus get six conjugate cyclic divisors of order \(2\), which we denote by \(\mathfrak{G}_{2}'\) to distinguish them from the three groups \(\mathfrak{G}_{2}\) mentioned above. These \(\mathfrak{G}_{2}'\) give six elements of period \(2\). The six elements of period \(4\), the eight of period \(3\), the three of period \(2\) and the further six of period \(2\) that we have just listed, together with the identity element, exhaust \(\mathfrak{G}_{24}\).

As shown on \Go{en-f-FR1-288}{pp. 288} ff., each \(\mathfrak{G}_{3}\), being one of four conjugate groups, has a normalizer \(\mathfrak{G}_{6}\) which, by Frobenius's theorem (cf. \Go{en-f-FR1-295}{p. 295}), contains only one \(\mathfrak{G}_{3}\). So we likewise have four conjugate groups \(\mathfrak{G}_{6}\) whose intersection can only be \(\mathfrak{G}_{1}\). Otherwise their intersection would have to be a \(\mathfrak{G}_{2}\), but there is no normal divisor \(\mathfrak{G}_{2}\) in \(\mathfrak{G}_{24}\). If we take one of these groups \(\mathfrak{G}_{6}\) for the group denoted above by \(\mathfrak{G}_{\mu}\), then \(t=4\), and we get the following theorem: \emph{The octahedral group \(\mathfrak{G}_{24}\) is isomorphic to the symmetric permutation group \(\mathfrak{G}_{4!}\) of degree four.}

As shown on \Go{en-f-FR1-289}{p. 289}, each \(\mathfrak{G}_{4}\), being one of three conjugate groups, has a normalizer \(\mathfrak{G}_{8}\). If we set the diagonal of the octahedron belonging to \(\mathfrak{G}_{4}\) upright, then it is taken into itself first by the two rotations of period \(2\) about the horizontal diagonals of the octahedron, and second by the rotations of period \(2\) about the two horizontal lines joining edge midpoints. So besides the \(\mathfrak{G}_{2}\) already contained in \(\mathfrak{G}_{4}\), \(\mathfrak{G}_{8}\) also contains the other two groups \(\mathfrak{G}_{2}\), as well as two of the six groups \(\mathfrak{G}_{2}'\), which are distributed two apiece among the three groups \(\mathfrak{G}_{8}\). The intersection of the three divisors \(\mathfrak{G}_{8}\) thus consists of the identity element together with the three elements of period \(2\) generating the groups \(\mathfrak{G}_{2}\). \emph{The three elements of period \(2\) belonging to the three conjugate groups \(\mathfrak{G}_{2}\) form a normal divisor \(\mathfrak{G}_{4}\) of the octahedral group \(\mathfrak{G}_{24}\) together with the identity element.} If we choose a \(\mathfrak{G}_{8}\) for the group \(\mathfrak{G}_{\mu}\) in the argument above, then
\[t=3,\quad \nu=4,\quad s=6\]
and the intersection \(\mathfrak{D}_{4}\) is the normal divisor \(\mathfrak{G}_{4}\) just mentioned. \emph{The complementary group \(\overline{\mathfrak{G}}_{6}=\mathfrak{G}_{24}/\mathfrak{G}_{4}\) belonging to the normal divisor \(\mathfrak{G}_{4}\) is thus isomorphic to the permutation group \(\mathfrak{G}_{6}'\) of degree \(3\), which is the symmetric group \(\mathfrak{G}_{3!}\) of that degree.}

\NFolio{FR1}{337}\Head{\SecKey{3.3-s4}\HeadMark{3.3-h955}{§ 4. Primitive and Imprimitive Groups}§ 4. Primitive and Imprimitive Groups.}
Suppose we are given a transitive permutation group \(\mathfrak{G}_{m}\) of degree \(n\). Suppose the \(n\) objects acted on by the permutations of \(\mathfrak{G}_{m}\) can be decomposed into a number of systems, which we denote symbolically by \(A\), \(A'\), \(A''\), \(\cdots\)
\[\EqKey{en-eq-956-1}\left\{\begin{array}{lllll}(A), & a_1, & a_2, & \cdots, & a_\sigma, \\ (A'), & a_1', & a_2', & \cdots, & a_{\sigma'}', \\ \hdotsfor{5},\end{array}\right.\tag{1}\]
in such a way that the decomposition is invariant under every permutation of \(\mathfrak{G}_{m}\). That is, when the systems \Go{en-eq-956-1}{(1)} of the \(n\) objects are taken by an arbitrary permutation of \(\mathfrak{G}_{m}\) to the systems
\[\begin{array}{lllll}(B), & b_1, & b_2, & \cdots, & b_\sigma, \\ (B'), & b_1', & b_2', & \cdots, & b_{\sigma'}', \\ \hdotsfor{5},\end{array}\]
the systems \(B\), \(B'\), \(\cdots\), taken as wholes (that is, disregarding any rearrangement of the objects within an individual system), must again be just the systems \(A\), \(A'\), \(\cdots\) in some order.

In the ``transitive'' group \(\mathfrak{G}_{m}\) there is a permutation taking the element \(a_1^{(i)}\) of any system \(A^{(i)}\) to \(b_1\). By assumption, the system \(A^{(i)}\) of \(\sigma^{(i)}\) objects \(a_1^{(i)}\), \(a_2^{(i)}\), \(\cdots\), \(a_{\sigma^{(i)}}^{(i)}\) then goes to the system \(B\) of \(\sigma\) objects \(b_1\), \(b_2\), \(\cdots\), \(b_\sigma\). \emph{Thus the numbers \(\sigma\), \(\sigma'\), \(\sigma''\), \(\cdots\) of objects in the systems \Go{en-eq-956-1}{(1)} are all equal, \(\sigma=\sigma'=\sigma''=\cdots\), so that \(\sigma\) is a divisor of the degree \(n\) of the group.}

For each \(\mathfrak{G}_{m}\) we can give two such partitions of the \(n\) objects, namely those for \(\sigma=n\) and \(\sigma=1\). If there are no other arrangements \Go{en-eq-956-1}{(1)} with this invariance property, the transitive group \(\mathfrak{G}_{m}\) is called ``\emph{primitive}.'' If, however, there is such an arrangement \Go{en-eq-956-1}{(1)} with \(1<\sigma<n\), then \(\mathfrak{G}_{m}\) is called ``\emph{imprimitive},'' and the \(\frac{n}{\sigma}\) systems \(A\), \(A'\), \(A''\), \(\cdots\) are called ``\emph{systems of imprimitivity}.''

Suppose now that \(\mathfrak{G}_{m}\) is imprimitive, so that when we put \(n=\sigma\cdot t\), \(t\) is a proper divisor of \(n\) different from \(1\). In the ``transitive'' group \(\mathfrak{G}_{m}\) there is a permutation \(T\) taking \(a_1\) to an arbitrarily chosen object of the first system \(A\). Then \(T\) transforms the whole system \(A\) into itself, which we write as \(T(A)=A\). \emph{All the permutations \(T_0=1\), \(T_1\), \(T_2\), \(\cdots\), \(T_{\mu-1}\) of \(\mathfrak{G}_{m}\) that transform \(A\) into itself form a divisor \(\mathfrak{G}_{\mu}\) of \(\mathfrak{G}_{m}\) that is intransitive and has \(A\) as a first system of intransitivity.}

The ``transitive'' group \(\mathfrak{G}_{m}\) also contains a permutation \(V_i\) taking \(A\) to an arbitrary system \(A^{(i)}\), which we write as \(V_i(A)=A^{(i)}\). Then we also have
\[V_i\cdot T_k(A)=A^{(i)},\quad k=0, 1, 2, \cdots, \mu-1.\tag{2}\]
\NFolio{FR1}{338}If, on the other hand, \(S(A)=A^{(i)}\) also holds, it follows that
\[V_i^{-1}\cdot S(A)=V_i^{-1}(A^{(i)})=A\]
so \(V_i^{-1}\cdot S\) is a permutation \(T_k\) of \(\mathfrak{G}_{\mu}\) and \(S=V_i\cdot T_k\) holds. \emph{The coset \(V_i\cdot\mathfrak{G}_{\mu}\) consists of all the permutations of \(\mathfrak{G}_{m}\) taking \(A\) to \(A^{(i)}\), which we write as \(V_i\cdot\mathfrak{G}_{\mu}(A)=A^{(i)}\).} Now every permutation \(S\) of \(\mathfrak{G}_{m}\) takes the system \(A\) to one of the systems \(A\), \(A'\), \(A''\), \(\cdots\), \(A^{(t-1)}\). Thus each \(S\) is contained in one of the cosets \(\mathfrak{G}_{\mu}\), \(V_1\cdot\mathfrak{G}_{\mu}\), \(V_2\cdot\mathfrak{G}_{\mu}\), \(\cdots\), \(V_{t-1}\cdot\mathfrak{G}_{\mu}\). \emph{Corresponding to the divisor \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{m}\) decomposes into the \(t\) cosets}
\[\mathfrak{G}_{\mu},\quad V_1\cdot\mathfrak{G}_{\mu},\quad V_2\cdot\mathfrak{G}_{\mu},\quad \cdots,\quad V_{t-1}\cdot\mathfrak{G}_{\mu}\tag{3}\]
\emph{so that we have}
\[\mu\cdot t=\mu\cdot\frac{n}{\sigma}=m,\quad \mu=\frac{\sigma m}{n}\]
\emph{and \(\sigma m\) is therefore a multiple of \(n\).}

We find all divisors conjugate to \(\mathfrak{G}_{\mu}\) in the system of \(t\) groups
\[\EqKey{en-eq-961-4}\mathfrak{G}_{\mu},\quad \mathfrak{G}_{\mu}'=V_1\cdot\mathfrak{G}_{\mu}\cdot V_1^{-1},\quad \mathfrak{G}_{\mu}''=V_2\cdot\mathfrak{G}_{\mu}\cdot V_2^{-1},\cdots,\quad \mathfrak{G}_{\mu}^{(t-1)}=V_{t-1}\cdot\mathfrak{G}_{\mu}\cdot V_{t-1}^{-1}\tag{4}\]
which of course need not all be different and are all equal if \(\mathfrak{G}_{\mu}\) is a normal divisor. \emph{Clearly \(V_i\cdot\mathfrak{G}_{\mu}\cdot V_i^{-1}\) consists of all the permutations of \(\mathfrak{G}_{m}\) taking the system \(A^{(i)}\) into itself, and the intersection}
\[\mathfrak{G}_{\nu}=\mathfrak{D}\left(\mathfrak{G}_{\mu}, \mathfrak{G}_{\mu}', \mathfrak{G}_{\mu}'', \cdots, \mathfrak{G}_{\mu}^{(t-1)}\right)\tag{5}\]
\emph{is a normal divisor of \(\mathfrak{G}_{m}\) consisting of all the permutations that transform each of the systems \Go{en-eq-956-1}{(1)} into itself.} It is possible that \(\nu=1\), so that the groups \Go{en-eq-961-4}{(4)} have only the identity element in common. If the opposite extreme \(\nu=\mu\) holds, so that \(\mathfrak{G}_{\mu}=\mathfrak{G}_{\nu}\) is already a normal divisor, \emph{then it is intransitive and the systems \Go{en-eq-956-1}{(1)} are its systems of intransitivity.}

The converse also holds: \emph{If the transitive group \(\mathfrak{G}_{m}\) contains an intransitive normal divisor \(\mathfrak{G}_{\mu}\) of order \(\mu>1\), then \(\mathfrak{G}_{m}\) is imprimitive, and the systems of intransitivity of \(\mathfrak{G}_{\mu}\) are systems of imprimitivity for \(\mathfrak{G}_{m}\).} The systems of intransitivity of \(\mathfrak{G}_{\mu}\), for which we use notation \Go{en-eq-956-1}{(1)}, are fixed, and in particular their number is uniquely determined. Let the arbitrary permutation \(S\) of \(\mathfrak{G}_{m}\) take the systems \(A\), \(A'\), \(A''\), \(\cdots\) to the systems denoted above by \(B\), \(B'\), \(B''\), \(\cdots\). Their number is thus the same as the number of systems \(A\), \(A'\), \(A''\), \(\cdots\). Then
\[\mathfrak{G}_{\mu}(A^{(i)})=A^{(i)},\quad S\cdot\mathfrak{G}_{\mu}(A^{(i)})=S(A^{(i)})=B^{(i)},\quad A^{(i)}=S^{-1}(B^{(i)})\]
and so it follows that \(S\cdot\mathfrak{G}_{\mu}\cdot S^{-1}(B^{(i)})=B^{(i)}\) or, since \(\mathfrak{G}_{\mu}\) is a normal divisor and hence \(S\cdot\mathfrak{G}_{\mu}\cdot S^{-1}=\mathfrak{G}_{\mu}\), that \(\mathfrak{G}_{\mu}(B^{(i)})=B^{(i)}\). Thus each \(B^{(i)}\) again forms a system of objects connected by \(\mathfrak{G}_{\mu}\), or perhaps several such systems. But the latter possibility is ruled out, since otherwise \(B\), \(B'\), \(B''\), \(\cdots\) together would give more systems of intransitivity for \(\mathfrak{G}_{\mu}\) than there are systems \(A\), \(A'\), \(A''\), \(\cdots\). \NFolio{FR1}{339}Thus \(B\), \(B'\), \(B''\), \(\cdots\) are again the systems of intransitivity of \(\mathfrak{G}_{\mu}\) and, as such, are the same as \(A\), \(A'\), \(A''\), \(\cdots\) apart from their order. The decomposition of all \(n\) objects into the systems \(A\), \(A'\), \(A''\), \(\cdots\) is therefore invariant under each permutation of \(\mathfrak{G}_{m}\) in the sense given at the beginning of this section. The number of systems \(A\), \(A'\), \(A''\), \(\cdots\) is \(>1\), since \(\mathfrak{G}_{\mu}\) is intransitive. On the other hand, this number is \(<n\), since \(\mu>1\). Thus \(\mathfrak{G}_{m}\) is imprimitive, and the theorem is proved.

There is also the following immediate consequence of this theorem: \emph{Every normal divisor of a primitive group \(\mathfrak{G}_{m}\) is transitive.}

\Head{\SecKey{3.3-s5}\HeadMark{3.3-h964}{§ 5. Cyclic Permutations, Transpositions, and the Alternating Group}§ 5. Cyclic Permutations, Transpositions, and the Alternating Group.}
In equation \Go{en-eq-937-5}{(5)}, \Go{en-f-FR1-331}{p. 331}, the individual permutation \(S\) of \(\mathfrak{G}_{n!}\) is decomposed into a number of ``\emph{cycles}.'' In permutation \Go{en-eq-937-4}{(4)} on the same page, there is a single cycle that involves all \(n\) objects. We called it a ``\emph{cyclic permutation}'' of the \(n\) objects. From now on, any permutation \(S\) of \(\mathfrak{G}_{n!}\) with a single cycle is to be called cyclic, specifically a ``\emph{cyclic permutation of length \(\mu\)}'' when \(\mu\) of the \(n\) objects take part in the cycle. In place of the full notation
\[S=\begin{pmatrix} a_1, & a_2, & \cdots, & a_{\mu-1}, & a_\mu, & a_{\mu+1}, & \cdots, & a_n \\ a_2, & a_3, & \cdots, & a_\mu, & a_1, & a_{\mu+1}, & \cdots, & a_n \end{pmatrix}\]
it suffices to write the cyclic permutation \(S\) of length \(\mu\) simply as
\[\EqKey{en-eq-965-1}S=(a_1, a_2, \cdots, a_\mu).\tag{1}\]
Since we can start the cycle at any of the \(\mu\) objects involved, we have a choice of \(\mu\) ways of writing \(S\) in the form \Go{en-eq-965-1}{(1)}. \emph{Thus there are \(\frac{1}{\mu}n(n-1)(n-2)\cdots(n-\mu+1)\) different cyclic permutations of length \(\mu\) in \(\mathfrak{G}_{n!}\) altogether, and they form a system of conjugate elements of \(\mathfrak{G}_{n!}\).} Indeed, if we transform the permutation \Go{en-eq-965-1}{(1)} by
\[T=\begin{pmatrix} a_1, & a_2, & \cdots, & a_\mu, & \cdots, & a_n \\ 1, & 2, & \cdots, & \mu, & \cdots, & n \end{pmatrix}\]
we find \(T\cdot S\cdot T^{-1}=(1,\penalty300  2,\penalty300  \cdots,\penalty300  \mu)\), so that the arbitrary cyclic permutation \Go{en-eq-965-1}{(1)} of length \(\mu\) is conjugate to \((1,\penalty300  2,\penalty300  \cdots,\penalty300  \mu)\). On the other hand, every element conjugate to the permutation \((1,\penalty300  2,\penalty300  \cdots,\penalty300  \mu)\) is again a cyclic permutation of length \(\mu\).

The element \Go{en-eq-965-1}{(1)} has period \(\mu\) and therefore generates a cyclic divisor \(\mathfrak{G}_{\mu}\) of order \(\mu\) of \(\mathfrak{G}_{n!}\). The power \(S^{\nu}\) contains the cycle \(a_k\), \(a_{k+\nu}\), \(a_{k+2\nu}\), \(a_{k+3\nu}\), \(\cdots\), where the indices \(k+\nu\), \(k+2\nu\), \(k+3\nu\), \(\cdots\) are to be reduced, if necessary, to their least positive residues \(\mkern-8mu\mon{\mu}\). For this cycle to have length \(\mu\) again, it is necessary and sufficient that \(\nu\) be coprime to \(\mu\). Thus the divisor \(\mathfrak{G}_{\mu}\) contains \(\varphi(\mu)\) different cyclic permutations of length \(\mu\) in all. \NFolio{FR1}{340}If \(\nu\) is coprime to \(\mu\), then \(\mathfrak{G}_{\mu}\) can also be generated by \(S^{\nu}\), so that two different groups \(\mathfrak{G}_{\mu}\) cannot have a cyclic permutation of length \(\mu\) in common. \emph{Thus \(\mathfrak{G}_{n!}\) contains a total of}
\[\frac{n(n-1)(n-2)\cdots(n-\mu+1)}{\mu\cdot\varphi(\mu)}\tag{2}\]
\emph{conjugate cyclic divisors that can be generated by cyclic permutations of length \(\mu\).}

For \(\mu=2\) we have \(\frac{1}{2}n(n-1)\) mutually conjugate cyclic permutations of length two, which on \Go{en-f-FR1-49}{p. 49} are also called ``\emph{transpositions}.'' By \Go{en-eq-937-5}{(5)}, \Go{en-f-FR1-331}{p. 331}, every element of period \(2\) can be decomposed into a number of transpositions, no two of which have any of the \(n\) objects in common. Conversely, composing a number of transpositions, no two of which have an object in common, always gives an element of period \(2\).

For degree \(n=4\), we have first \(6\) conjugate cyclic permutations of length four, which give \(3\) conjugate cyclic groups \(\mathfrak{G}_{4}\). Next come \(8\) conjugate cyclic permutations of length three, which give \(4\) conjugate groups \(\mathfrak{G}_{3}\). Then come \(6\) conjugate cyclic permutations of length two, which generate \(6\) conjugate groups \(\mathfrak{G}_{2}\). By the rule just given, these six transpositions compose to give the three elements of period \(2\)
\[\EqKey{en-eq-968-3}(1, 2)\cdot(3, 4),\quad (1, 3)\cdot(4, 2),\quad (1, 4)\cdot(2, 3)\tag{3}\]
these are mutually conjugate and generate the three divisors \(\mathfrak{G}_{2}\) contained in the cyclic groups \(\mathfrak{G}_{4}\). As expected, we have recovered all the cyclic divisors contained in the octahedral group \(\mathfrak{G}_{24}\). It is easy to check that composing any two of the three elements \Go{en-eq-968-3}{(3)} always gives the third. Together with the identity element they thus form a group \(\mathfrak{G}_{4}\) that is a normal divisor of \(\mathfrak{G}_{24}\), since the elements \Go{en-eq-968-3}{(3)} are conjugate only to one another.

On \Go{en-f-FR1-49}{p. 49} we already showed that each of the \(n!\) permutations \(S\) can be generated by composing a number of transpositions. The following theorem follows: \emph{A divisor of \(\mathfrak{G}_{n!}\) that contains the \((n-1)\) transpositions}
\[(1, 2),\quad (1, 3),\quad \cdots,\quad (1, n)\tag{4}\]
\emph{or, in general, the \((n-1)\) transpositions with a common object \(a_l\), is the whole group \(\mathfrak{G}_{n!}\).} For we have
\[(1, a_i)\cdot(1, a_k)\cdot(1, a_i)=(a_i, a_k)\tag{5}\]
so that the divisor contains all transpositions.

If a permutation \(S\) is built up from transpositions in two different ways, then by \Go{en-f-FR1-50}{p. 50} the two numbers of transpositions composed are congruent \(\mkern-8mu\mon{2}\). According as these numbers are even or odd, \(S\) itself is called an ``\emph{even}'' or an \NFolio{FR1}{341}``\emph{odd permutation}.'' Even permutations are also said to be ``\emph{of the first kind}'' and odd ones ``\emph{of the second kind}.'' By \Go{en-f-FR1-50}{p. 50} there are \(\frac{1}{2}n!\) permutations of each kind in all. Composing two permutations gives an even or an odd permutation according as the two permutations composed are of the same or of different kinds. \emph{Thus the \(\frac{1}{2}n!\) even permutations form a group of order \(\frac{1}{2}n!\) in their own right, a normal divisor \(\mathfrak{G}_{\frac{1}{2}n!}\) of \(\mathfrak{G}_{n!}\).} For if \(S\) is an even permutation and \(T\) is an arbitrary one, then \(T\cdot S\cdot T^{-1}\) is always even as well. The normal divisor \(\mathfrak{G}_{\frac{1}{2}n!}\) is called the ``\emph{alternating group}'' of degree \(n\)\Fn{The ``product of differences'' of \(n\) quantities given in \Go{en-eq-187-8}{(8)}, \Go{en-f-FR1-56}{p. 56}, stays unchanged under even permutations of these quantities and changes sign under odd permutations. Thus we call the product of differences an ``\emph{alternating function}'' of the \(n\) quantities. It stays unchanged under the permutations of the ``alternating group'' \(\mathfrak{G}_{\frac{1}{2}n!}\).}.

The simplest even permutations are composed of two transpositions. Here we have the rules
\[\EqKey{en-eq-971-6}(a_i, a_l)\cdot(a_i, a_k)=(a_i, a_k, a_l)\tag{6}\]
\[\EqKey{en-eq-971-7}(a_k, a_l)\cdot(a_h, a_i)=(a_h, a_k, a_i)\cdot(a_h, a_k, a_l)\tag{7}\]
where, as always with symbolic products of group elements, the factors are to be read from right to left. Two transpositions that have one of the \(n\) objects in common give a cyclic permutation of length three. If they have no object in common, the resulting permutation can also be written as a product of two cyclic permutations of length three. If we represent an arbitrary even permutation \(S\) as the product of an even number of transpositions, we can group them in successive pairs and replace each pair by means of \Go{en-eq-971-6}{(6)} or \Go{en-eq-971-7}{(7)}, as appropriate\Fn{If two successive transpositions grouped in a pair are equal, their product equals \(1\).}. \emph{Thus every even permutation can be written as a product of cyclic permutations of length three, and conversely every such product is an even permutation.} It is easy to deduce the following theorem: \emph{A divisor \(\mathfrak{G}_{\mu}\) of \(\mathfrak{G}_{n!}\) that contains the \((n-2)\) cyclic permutations of length three}
\[\EqKey{en-eq-971-8}(1, 2, 3),\quad (1, 2, 4),\quad (1, 2, 5),\quad \cdots,\quad (1, 2, n)\tag{8}\]
\emph{or more generally the \((n-2)\) cyclic permutations of length three \((a_i, a_k, 1)\), \((a_i, a_k, 2)\), \(\cdots\) with the first two objects \(a_i\), \(a_k\) in common, contains \(\mathfrak{G}_{\frac{1}{2}n!}\) and is therefore the alternating group or the whole group \(\mathfrak{G}_{n!}\).} For if the permutations \Go{en-eq-971-8}{(8)} occur in \(\mathfrak{G}_{\mu}\), then the \((n-2)\) permutations \((2, 1, 3)\), \((2, 1, 4)\), \(\cdots\) also occur. In general, of the two permutations \((a_1, a_2, a_3)\) and \((a_2, a_1, a_3)\), \NFolio{FR1}{342}each is the square of the other. But the divisor \(\mathfrak{G}_{\mu}\) also contains the permutations
\[\begin{aligned}(1, a_1, a_2)&=(2, 1, a_1)\cdot(2, 1, a_2)\cdot(1, 2, a_1),\\ (2, a_1, a_2)&=(1, 2, a_1)\cdot(1, 2, a_2)\cdot(2, 1, a_1),\\ (a_1, a_2, a_3)&=(1, 2, a_1)\cdot(2, a_2, a_3)\cdot(2, 1, a_1)\\ &=(1, 2, a_1)\cdot(1, 2, a_2)\cdot(1, 2, a_3)\cdot(2, 1, a_2)\cdot(2, 1, a_1),\end{aligned}\]
that is, it contains all cyclic permutations of length three and hence the alternating group.

We also have the following theorem: \emph{If the degree satisfies \(n>4\), then a divisor \(\mathfrak{G}_{\mu}\) of \(\mathfrak{G}_{n!}\) containing all permutations \((a_3, a_4)\cdot(a_1, a_2)\) with four distinct objects \(a_1\), \(a_2\), \(a_3\), \(a_4\) is either the alternating group \(\mathfrak{G}_{\frac{1}{2}n!}\) or the whole group.} For if \(a_1\), \(a_2\), \(a_3\) are any three of the \(n\) objects and \(a_4\), \(a_5\) are any two others, then by hypothesis \(\mathfrak{G}_{\mu}\) contains the permutations \((a_4, a_5)\cdot(a_1, a_2)\) and \((a_1, a_3)\cdot(a_4, a_5)\) and therefore their product
\[\left((a_1, a_3)\cdot(a_4, a_5)\right)\cdot\left((a_4, a_5)\cdot(a_1, a_2)\right)=(a_1, a_2, a_3)\]
that is, \(\mathfrak{G}_{\mu}\) contains all cyclic permutations of length three and hence the alternating group. If \(n=4\), we cannot draw this conclusion because we have no object \(a_5\). Indeed, here the permutations \Go{en-eq-968-3}{(3)} generate only the normal divisor \(\mathfrak{G}_{4}\) and do not yet give the alternating group \(\mathfrak{G}_{12}\).

We can now also prove the following important theorem: \emph{Except for the single degree \(n=4\), the alternating group \(\mathfrak{G}_{\frac{1}{2}n!}\) is a simple group.} For \(n=2\) the alternating group consists solely of the identity element. For \(n=3\) it is a cyclic group \(\mathfrak{G}_{3}\). At degree \(n=4\) the alternating group \(\mathfrak{G}_{12}\) contains the normal divisor \(\mathfrak{G}_{4}\) just mentioned, and is thus a composite group. To prove the theorem for \(n>4\), it is enough to find a cyclic permutation of length three in a normal divisor \(\mathfrak{G}_{\mu}\) of \(\mathfrak{G}_{\frac{1}{2}n!}\). For by the argument at the beginning of this section, all cyclic permutations of length three are already conjugate in \(\mathfrak{G}_{\frac{1}{2}n!}\)\Fn{If the permutation \(T\) we used for the transformation there should be odd, it can easily be replaced by an even one.}. Thus if one such permutation is contained in the normal divisor \(\mathfrak{G}_{\mu}\), all of them are, so that \(\mathfrak{G}_{\mu}\) contains all the even permutations and is thus \(\mathfrak{G}_{\frac{1}{2}n!}\) itself.

To find a cyclic permutation of length three, we distinguish several cases. First suppose \(\mathfrak{G}_{\mu}\) contains a permutation \(S\) with a cycle \(a_1\), \(a_2\), \(\cdots\), \(a_\tau\) of more than three terms, perhaps along with further cycles
\[S=\begin{pmatrix} a_1, & a_2, & \cdots, & a_\tau, & a_{\tau+1}, & \cdots, & a_n \\ a_2, & a_3, & \cdots, & a_1, & b_{\tau+1}, & \cdots, & b_n \end{pmatrix},\quad \tau>3.\]
Transform \(S\) by \(T=(a_1, a_2, a_3)\), and note here and in what follows that a cyclic permutation of length three is even and \NFolio{FR1}{343}thus belongs to \(\mathfrak{G}_{\frac{1}{2}n!}\). So \(T\cdot S\cdot T^{-1}\) is also contained in \(\mathfrak{G}_{\mu}\), and with it
\[\EqKey{en-eq-974-9}U=(T\cdot S\cdot T^{-1})\cdot S^{-1}=T\cdot S\cdot T^{-1}\cdot S^{-1}.\tag{9}\]
In this case \(U=(a_1, a_2, a_4)\), so that the theorem holds as soon as we have found at least one permutation in \(\mathfrak{G}_{\mu}\) with a cycle of more than three terms.

We now need to examine only the possibility that the permutations in \(\mathfrak{G}_{\mu}\) have cycles of lengths two and three exclusively. If an \(S\) with at least two cycles of length three occurs
\[S=\begin{pmatrix} a_1, & a_2, & a_3, & a_4, & a_5, & a_6, & a_7, & \cdots \\ a_2, & a_3, & a_1, & a_5, & a_6, & a_4, & b_7, & \cdots \end{pmatrix}\]
put \(T=(a_1, a_3, a_4)\) and we find \(U=(a_1,\penalty300  a_2,\penalty300  a_5,\penalty300  a_3,\penalty300  a_4)\) for the permutation in \Go{en-eq-974-9}{(9)}, so that we get back to case 1, which we have already dealt with. If an \(S\) with just one cycle of length three but at least one of length two is contained in \(\mathfrak{G}_{\mu}\)
\[S=\begin{pmatrix} a_1, & a_2, & a_3, & a_4, & a_5, & a_6, & \cdots \\ a_2, & a_3, & a_1, & a_5, & a_4, & b_6, & \cdots \end{pmatrix}\]
put \(T=(a_1, a_2, a_4)\) and we again find \(U=(a_1,\penalty300  a_2,\penalty300  a_5,\penalty300  a_3,\penalty300  a_4)\). The case of an \(S\) with a single cycle of length three and none of length two is already settled too, since this \(S\) is a cyclic permutation of length three.

The only possibility now left is that the permutations of \(\mathfrak{G}_{\mu}\) contain only cycles of length two. If we have an \(S\) with at least three such cycles
\[S=\begin{pmatrix} a_1, & a_2, & a_3, & a_4, & a_5, & a_6, & a_7, & \cdots \\ a_2, & a_1, & a_4, & a_3, & a_6, & a_5, & b_7, & \cdots \end{pmatrix}\]
choosing \(T=(a_1, a_3, a_5)\) gives a permutation \(U\) composed of \((a_1, a_3, a_5)\) and \((a_2, a_6, a_4)\), which brings us back to a case already settled. Finally, if \(S\) has only two cycles of length two
\[S=\begin{pmatrix} a_1, & a_2, & a_3, & a_4, & a_5, & \cdots \\ a_2, & a_1, & a_4, & a_3, & a_5, & \cdots \end{pmatrix}\]
then \(T=(a_1, a_2, a_5)\) gives \(U=(a_1, a_5, a_2)\), so that our theorem is now proved in all cases\Fn{Note that in the last case the proof worked only because \(n>4\), so that an object \(a_5\) was available.}.

The theorem we have just proved immediately gives the following fundamental theorem: \emph{The composition series of the symmetric permutation group \(\mathfrak{G}_{n!}\) of degree \(n\) is given for \(n\neq 4\) by \(\mathfrak{G}_{n!}\), \(\mathfrak{G}_{\frac{1}{2}n!}\), \(\mathfrak{G}_{1}\) and in the case \(n=4\) by}
\[\EqKey{en-eq-977-10}\mathfrak{G}_{24},\quad \mathfrak{G}_{12},\quad \mathfrak{G}_{4},\quad \mathfrak{G}_{2},\quad \mathfrak{G}_{1}.\tag{10}\]
\emph{It is uniquely determined, except that in the case \(n=4\) we may choose any of three groups for \(\mathfrak{G}_{2}\). The symmetric} \NFolio{FR1}{344}\emph{permutation group is metacyclic only for the first four degrees \(n\) and ceases to be metacyclic from \(n=5\) onward.} These statements are clear. One might just check from \Go{en-eq-968-3}{(3)}, for example, that the \(\mathfrak{G}_{4}\) occurring in \Go{en-eq-977-10}{(10)} is commutative and thus contains each of the three divisors \(\mathfrak{G}_{2}\) as a normal divisor.

Along with the four elements of \(\mathfrak{G}_{4}\), the alternating group \(\mathfrak{G}_{12}\) of degree \(4\) contains the eight permutations of period \(3\) that give four cyclic divisors \(\mathfrak{G}_{3}\). By \Go{en-f-FR1-336}{p. 336} the symmetric group \(\mathfrak{G}_{4!}\) is isomorphic to the octahedral group \(\mathfrak{G}_{24}\). \emph{Similarly, the alternating group \(\mathfrak{G}_{12}\) of degree \(4\) is isomorphic to the group of rotations of the tetrahedron into itself, called simply the ``tetrahedral group.''} First observe that the tetrahedral group is a \(\mathfrak{G}_{12}\). It contains four conjugate divisors \(\mathfrak{G}_{3}\) corresponding to rotations about the four altitudes of the tetrahedron, and three conjugate groups \(\mathfrak{G}_{2}\) corresponding to rotations about the three lines joining midpoints of opposite edges. Besides the identity element, the four groups \(\mathfrak{G}_{3}\) give eight elements of period \(3\), and the three groups \(\mathfrak{G}_{2}\) add three elements of period \(2\). Since the four groups \(\mathfrak{G}_{3}\) have only the identity element in common, the tetrahedral group \(\mathfrak{G}_{12}\) is isomorphic to a permutation group of order \(12\) and degree \(4\) (cf. \Go{en-f-FR1-335}{p. 335}). This permutation group \(\mathfrak{G}_{12}'\) must contain the eight cyclic permutations of length three of \(\mathfrak{G}_{24}\), for they are the only elements of period \(3\) in \(\mathfrak{G}_{24}\). So \(\mathfrak{G}_{12}'\) has at least eight elements in common with the alternating group \(\mathfrak{G}_{12}\) besides the identity element, and is thus identical with \(\mathfrak{G}_{12}\)\Fn{Otherwise the intersection \(\mathfrak{D}(\mathfrak{G}_{12}', \mathfrak{G}_{12})\) could have order at most \(6\), as a proper divisor of \(\mathfrak{G}_{12}\).}.

We can also see geometrically why the octahedral group \(\mathfrak{G}_{24}\) must contain a divisor \(\mathfrak{G}_{12}\) isomorphic to the tetrahedral group. The eight triangular faces of the octahedron can be decomposed into two systems of four each, so that the four triangles of each system meet only at vertices of the octahedron and have no edges in common. Extending the four faces of each system gives a tetrahedron. Each of these two tetrahedra is called the ``counter-tetrahedron'' of the other. Of the \(24\) rotations of the octahedron, \(12\) take each tetrahedron into itself. The remaining \(12\) exchange the two counter-tetrahedra.

In the symmetric group \(\mathfrak{G}_{120}\) of degree \(5\), the counts on \Go{en-f-FR1-339}{p. 339} give first \(24\) cyclic permutations of length five. These give \(6\) conjugate groups \(\mathfrak{G}_{5}\) already contained in the alternating group \(\mathfrak{G}_{60}\). Next come \(30\) cyclic permutations of length four, which give \(15\) conjugate cyclic groups \(\mathfrak{G}_{4}\). These are not contained in \(\mathfrak{G}_{60}\), although their divisors \(\mathfrak{G}_{2}\) are. Then come \(20\) cyclic permutations of length three. They give \(10\) conjugate groups \(\mathfrak{G}_{3}\) already belonging to \(\mathfrak{G}_{60}\). Finally, there are \(10\) transpositions among the cyclic permutations. They give \(10\) conjugate divisors \(\mathfrak{G}_{2}\) not belonging to \(\mathfrak{G}_{60}\). From these transpositions we form a total of \NFolio{FR1}{345}\(15\) further elements of period \(2\) of the form \((a_1, a_2)\cdot(a_3, a_4)\). They are also the squares of the cyclic permutations of length four above, give the \(15\) divisors \(\mathfrak{G}_{2}\) contained in the groups \(\mathfrak{G}_{4}\), and as such are conjugate. We have now enumerated all the elements of \(\mathfrak{G}_{60}\), namely \(24\) elements of period \(5\), \(20\) of period \(3\), \(15\) of period \(2\), and the identity element. The remaining \(60\) elements of \(\mathfrak{G}_{120}\) are the \(30\) elements of period \(4\), the \(10\) transpositions, and \(20\) elements of period \(6\) not yet mentioned, of the form \((a_1,\penalty300  a_2,\penalty300  a_3)\cdot(a_4,\penalty300  a_5)\), which give \(10\) conjugate cyclic divisors \(\mathfrak{G}_{6}\) of \(\mathfrak{G}_{120}\).

In the alternating group \(\mathfrak{G}_{60}\) we have recovered exactly the cyclic divisors of the icosahedral group. Indeed, we have the theorem already mentioned on \Go{en-f-FR1-308}{p. 308}: \emph{The alternating group \(\mathfrak{G}_{60}\) that occurs at degree \(5\) is isomorphic to the icosahedral group.} This follows already from the simplicity of the alternating group \(\mathfrak{G}_{60}\), for by \Go{en-f-FR1-308}{p. 308} there is only \emph{one} simple group \(\mathfrak{G}_{60}\) of order \(60\) at all, apart from the particular form it takes. But the assertion also follows easily, by a theorem on \Go{en-f-FR1-335}{p. 335}, from the existence of the five conjugate divisors \(\mathfrak{G}_{12}\) of order \(12\) exhibited on \Go{en-f-FR1-307}{p. 307} in the ``simple'' icosahedral group.

By \Go{en-f-FR1-307}{p. 307} each of these five groups \(\mathfrak{G}_{12}\) contains a commutative group \(\mathfrak{G}_{4}\) that has three elements of period \(2\) besides the identity element. It also contains four cyclic groups \(\mathfrak{G}_{3}\) that are conjugate in \(\mathfrak{G}_{12}\)\Fn{Indeed, using the notation of \Go{en-f-FR1-307}{p. 307}, we get
\[V\cdot S=T\cdot V,\quad S\cdot V\cdot S^{-1}=(S\cdot T)\cdot V=U\cdot V.\]
\(U\cdot V\) is contained in \(\mathfrak{G}_{12}\) but not in \(\mathfrak{G}_{4}\). It thus has period \(3\) and can equal neither \(V\) nor \(V^{2}\). If \(\mathfrak{G}_{3}\) is the group generated by \(V\), then \(S\cdot\mathfrak{G}_{3}\cdot S^{-1}=\mathfrak{G}_{3}'\) is a second of the four groups \(\mathfrak{G}_{3}\), and we readily recognize the third and fourth in \(T\cdot\mathfrak{G}_{3}\cdot T^{-1}\) and \(U\cdot\mathfrak{G}_{3}\cdot U^{-1}\). Thus the groups \(\mathfrak{G}_{3}\) are conjugate divisors of \(\mathfrak{G}_{12}\).}. By the theorem on \Go{en-f-FR1-335}{p. 335}, \(\mathfrak{G}_{12}\) is thus isomorphic to a permutation group of degree \(4\) and hence (cf. \Go{en-f-FR1-344}{p. 344}) to the tetrahedral group. \emph{The icosahedral group \(\mathfrak{G}_{60}\) contains five conjugate divisors \(\mathfrak{G}_{12}\) isomorphic to the tetrahedral group.}

\Head{\SecKey{3.3-s6}\HeadMark{3.3-h983}{§ 6. Theorems on Transitive Permutation Groups}§ 6. Theorems on Transitive Permutation Groups.}
Among a few theorems on transitive permutation groups, we put the following first: \emph{A transitive permutation group \(\mathfrak{G}_{\mu}\) of degree \(n\) that contains at least one transposition is either the symmetric group \(\mathfrak{G}_{n!}\) or imprimitive.}

We denote the one transposition that certainly occurs in \(\mathfrak{G}_{\mu}\) by \((a_1, a_2)\). Suppose that the following are all the transpositions involving \(a_1\) that are contained in \(\mathfrak{G}_{\mu}\).
\[(a_1, a_2), (a_1, a_3), (a_1, a_4), \cdots, (a_1, a_\nu)\tag{1}\]
Thus \(2\leqq\nu\leqq n\). Call the system of \(\nu\) objects \(a_1\), \(a_2\), \(\cdots\), \(a_\nu\) simply \(A\).
\[\EqKey{en-eq-985-2}(A)\quad a_1, a_2, a_3, \cdots, a_\nu.\tag{2}\]
\NFolio{FR1}{346}If \(\nu=n\), then by a theorem on \Go{en-f-FR1-340}{p. 340}, \(\mathfrak{G}_{\mu}\) is the whole group \(\mathfrak{G}_{n!}\). For \(\nu<n\), \(\mathfrak{G}_{\mu}\) is a proper divisor of \(\mathfrak{G}_{n!}\), and then we must show that \(\mathfrak{G}_{\mu}\) is imprimitive. In the case \(\nu<n\), by the theorem just mentioned \(\mathfrak{G}_{\mu}\) contains the group \(\mathfrak{G}_{\nu!}\) of permutations that rearrange \(a_1\), \(a_2\), \(\cdots\), \(a_\nu\) in all possible ways and leave \(a_{\nu+1}\), \(\cdots\), \(a_n\) in place. So \(\mathfrak{G}_{\nu!}\), and with it \(\mathfrak{G}_{\mu}\), contains every transposition of two objects of the system \(A\). But \(\mathfrak{G}_{\mu}\) cannot contain a transposition of an object \Go{en-eq-985-2}{(2)} with an object outside \(A\). For if \((a_i, a_{\nu+k})\) with \(i\leqq\nu\), \(k>0\) occurred in \(\mathfrak{G}_{\mu}\), then contrary to our hypothesis we would also have
\[(a_1, a_i)\cdot(a_i, a_{\nu+k})\cdot(a_1, a_i)=(a_1, a_{\nu+k}).\]

Now let an arbitrary permutation \(T_1\) of \(\mathfrak{G}_{\mu}\) take \(A\) to the system
\[(A')\quad a_1', a_2', a_3', \cdots, a_\nu'\tag{3}\]
of \(\nu\) distinct objects \(a_1'\), \(a_2'\), \(\cdots\), \(a_\nu'\). If \(a_i\) and \(a_k\) are any two objects from \(A\), then together with \((a_i, a_k)\), \(\mathfrak{G}_{\mu}\) also contains the transposition
\[T_1\cdot(a_i, a_k)\cdot T_1^{-1}=(a_i', a_k').\]
It cannot happen that one of the objects \(a_i'\), \(a_k'\) belongs to the system \(A\) while the other is outside it. Thus \(T_1\) takes \(A\) either into itself or to a system \(A'\) that has no object in common with \(A\).

Now list all the different systems
\[\EqKey{en-eq-987-4}\left\{\begin{array}{llllll}(A) & a_1, & a_2, & a_3, & \cdots, & a_\nu, \\ (A') & a_1', & a_2', & a_3', & \cdots, & a_\nu', \\ (A'') & a_1'', & a_2'', & a_3'', & \cdots, & a_\nu'', \\ \hdotsfor{6}\end{array}\right.\tag{4}\]
that can be obtained from \(A\) by permutations \(T_1\), \(T_2\), \(\cdots\) of \(\mathfrak{G}_{\mu}\). Two systems count as different when one contains at least one object outside the other. We already know that \(A\) can have no object in common with any of the systems \(A'\), \(A''\), \(\cdots\). But no two of the other systems can have an object in common either. For if \(a_i^{(r)}=a_k^{(s)}\) or, as we can write it more briefly, \(T_r(a_i)=T_s(a_k)\), then \(a_i=T_r^{-1}\cdot T_s(a_k)\), that is, \(T_r^{-1}\cdot T_s\) would take \(a_k\) to \(a_i\) and therefore take \(A\) into itself. We would thus have \(T_r(A)=T_s(A)\), that is, the systems \(A^{(r)}\) and \(A^{(s)}\) would have all their objects in common and so would not be different. Now, since \(\mathfrak{G}_{\mu}\) is transitive, each of the \(n\) objects occurs in one and only one system \Go{en-eq-987-4}{(4)}, and the number \(\nu\) in the interval \(2\leqq\nu<n\) is a divisor of \(n\). An arbitrary permutation of \(\mathfrak{G}_{\mu}\) cannot produce any new systems from the systems \Go{en-eq-987-4}{(4)}, so it must permute these systems among themselves, apart from any rearrangement of the objects within an individual system. Since \(2\leqq\nu<n\), we have in fact shown that the group \(\mathfrak{G}_{\mu}\) is imprimitive.

Along with the group \(\mathfrak{G}_{\nu!}\) already found in \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\mu}\) also contains the divisors conjugate to \(\mathfrak{G}_{\nu!}\)
\[T_1\cdot\mathfrak{G}_{\nu!}\cdot T_1^{-1}=\mathfrak{G}_{\nu!}',\quad T_2\cdot\mathfrak{G}_{\nu!}\cdot T_2^{-1}=\mathfrak{G}_{\nu!}'',\cdots\tag{5}\]
\NFolio{FR1}{347}whose meaning is given by the following theorem: \emph{The groups \(\mathfrak{G}_{\nu!}\), \(\mathfrak{G}_{\nu!}'\), \(\mathfrak{G}_{\nu!}''\), \(\cdots\) are contained in \(\mathfrak{G}_{\mu}\) as conjugate divisors. Each contains the \(\nu!\) permutations that rearrange the objects of an individual system \Go{en-eq-987-4}{(4)} in all possible ways and leave the remaining \((n-\nu)\) objects in place.}

The following theorem resembles the first and can be proved in much the same way: \emph{A transitive permutation group \(\mathfrak{G}_{\mu}\) of degree \(n\) containing at least one cyclic permutation of length three either has the alternating group \(\mathfrak{G}_{\frac{1}{2}n!}\) as a divisor or is imprimitive.}

Suppose \(\mathfrak{G}_{\mu}\) contains \((a_1, a_2, a_3)\) and that the cyclic permutations of length three it contains involving \(a_1\) and \(a_2\) consist of the following \((\nu-2)\)
\[(a_1, a_2, a_3),\quad (a_1, a_2, a_4),\cdots,\quad (a_1, a_2, a_\nu)\tag{6}\]
together with their inverse permutations and no others. If \(\nu=n\), then by a theorem on \Go{en-f-FR1-341}{p. 341}, the alternating group \(\mathfrak{G}_{\frac{1}{2}n!}\) is contained in \(\mathfrak{G}_{\mu}\). But this is not the case for \(\nu<n\), since, for example, \((a_1, a_2, a_{\nu+1})\) occurs in \(\mathfrak{G}_{\frac{1}{2}n!}\) but not in \(\mathfrak{G}_{\mu}\). Now we must show that \(\mathfrak{G}_{\mu}\) is imprimitive.

By the theorem just mentioned, \(\mathfrak{G}_{\mu}\) contains the alternating group \(\mathfrak{G}_{\frac{1}{2}\nu!}\) belonging to the system \(A\), whose permutations leave \(a_{\nu+1}\), \(\cdots\), \(a_n\) in place. Thus \(\mathfrak{G}_{\mu}\) contains all cyclic permutations of length three that can be formed from the objects of \(A\), for these permutations are even. But this exhausts the cyclic permutations of length three of \(\mathfrak{G}_{\mu}\) involving objects from \(A\). For if there were an \((a_i, a_k, a_{\nu+l})\) in \(\mathfrak{G}_{\mu}\) with \(i\leqq\nu\), \(k\leqq\nu\), \(l>0\), then besides the \((\nu-2)\) permutations \((a_i, a_k, a_h)\), where \(a_h\) ranges over the system \(A\) with \(a_i\), \(a_k\) excluded, \(\mathfrak{G}_{\mu}\) would also contain \((a_i, a_k, a_{\nu+l})\), and thus the whole group \(\mathfrak{G}_{\frac{1}{2}(\nu+1)!}\) belonging to the system \(a_1\), \(a_2\), \(\cdots\), \(a_\nu\), \(a_{\nu+l}\) and with it, for instance, \((a_1, a_2, a_{\nu+l})\). But it does not. If, on the other hand, the permutation \((a_i, a_{\nu+k}, a_{\nu+l})\) with \(i\leqq\nu\), \(k>0\), \(l>0\) occurs in \(\mathfrak{G}_{\mu}\), then we also have
\[(a_i, a_g, a_h)\cdot(a_i, a_{\nu+k}, a_{\nu+l})\cdot(a_i, a_h, a_g)=(a_g, a_{\nu+k}, a_{\nu+l})\]
where \(a_g\) and \(a_h\) are any two objects from \(A\) different from \(a_i\)\Fn{We now have \(\nu\geqq 3\).}. Thus all \(\nu\) permutations \((a_1, a_{\nu+k}, a_{\nu+l})\), \((a_2, a_{\nu+k}, a_{\nu+l})\), \(\cdots\), \((a_\nu, a_{\nu+k}, a_{\nu+l})\) would occur, and with them the group \(\mathfrak{G}_{\frac{1}{2}(\nu+2)!}\) belonging to the system \(a_1\), \(a_2\), \(\cdots\), \(a_\nu\), \(a_{\nu+k}\), \(a_{\nu+l}\). So we would also have, for example, \((a_1, a_2, a_{\nu+k})\), contrary to our assumption.

Now let \(A\), as above, be taken by an arbitrary element \(T_1\) of \(\mathfrak{G}_{\mu}\) to the system \(A'\) of \(\nu\) distinct objects \(a_1'\), \(a_2'\), \(\cdots\), \(a_\nu'\). Along with \((a_i, a_k, a_l)\), \(\mathfrak{G}_{\mu}\) then also contains
\[T_1\cdot(a_i, a_k, a_l)\cdot T_1^{-1}=(a_i', a_k', a_l').\]
Thus either none of the objects \(a_i'\), \(a_k'\), \(a_l'\) belong to the system \(A\) or all of them do. An arbitrary permutation \(T_1\) from \(\mathfrak{G}_{\mu}\) \NFolio{FR1}{348}therefore takes \(A\) either into itself or to a system \(A'\) that has no object in common with \(A\). From here on the proof goes exactly like the proof of the first theorem. We add the following corollary: \emph{The groups}
\[\mathfrak{G}_{\frac{1}{2}\nu!},\quad T_1\cdot\mathfrak{G}_{\frac{1}{2}\nu!}\cdot T_1^{-1}=\mathfrak{G}_{\frac{1}{2}\nu!}',\quad T_2\cdot\mathfrak{G}_{\frac{1}{2}\nu!}\cdot T_2^{-1}=\mathfrak{G}_{\frac{1}{2}\nu!}'',\cdots\tag{7}\]
\emph{are contained in \(\mathfrak{G}_{\mu}\) as conjugate divisors. Each contains the \(\frac{1}{2}\nu!\) even permutations of the \(\nu\) objects of an individual system \Go{en-eq-987-4}{(4)} and leaves the remaining \((n-\nu)\) objects untouched.}

\Head{\SecKey{3.3-s7}\HeadMark{3.3-h993}{§ 7. Theorems on the Indices of Divisors of G\_(n!)}§ 7. Theorems on the Indices of Divisors of \(\mathfrak{G}_{n!}\).}
The last series of theorems on permutation groups that we will give here concerns lower bounds for the indices of divisors of the symmetric group \(\mathfrak{G}_{n!}\) and thus upper bounds for their orders. For every degree \(n\) we have first of all the alternating group \(\mathfrak{G}_{\frac{1}{2}n!}\) as a normal divisor of index \(2\). We have also mentioned in passing the divisors \(\mathfrak{G}_{(n-1)!}\) of index \(n\) whose permutations leave one of the \(n\) objects in place and rearrange the other \((n-1)\) in all possible ways. We will use these divisors several times in what follows.

The first theorem is easy to prove: \emph{The index \(t\) of an imprimitive divisor \(\mathfrak{G}_{\mu}\) of \(\mathfrak{G}_{n!}\) is always greater than the degree \(n\) except in the case \(n=4\), where \(t\geqq 3\).} Suppose that for \(\mathfrak{G}_{\mu}\) we have \(\tau\) systems of imprimitivity \Go{en-eq-956-1}{(1)}, \Go{en-f-FR1-337}{p. 337}, \(A_1\), \(A_2\), \(\cdots\), \(A_\tau\) with \(\sigma\) objects each, so that \(\sigma\cdot\tau=n\) and neither \(\sigma\) nor \(\tau\) equals \(1\). Each element of \(\mathfrak{G}_{\mu}\) effects one of the \(\tau!\) rearrangements of the systems \(A\) and, within each of the \(\tau\) systems, one of the \(\sigma!\) permutations of the \(\sigma\) objects belonging to that system. Thus the element belongs to a system of \(\tau!\cdot(\sigma!)^{\tau}\) permutations of \(\mathfrak{G}_{n!}\), so we have
\[\EqKey{en-eq-995-1}\mu\leqq\tau!\cdot(\sigma!)^{\tau},\quad t\geqq\frac{n!}{\tau!(\sigma!)^{\tau}}.\tag{1}\]
In the case \(n=4\) we have \(\sigma=\tau=2\) and find \(t\geqq 3\). For \(n>4\), expanding the right side of the last inequality \Go{en-eq-995-1}{(1)} gives
\[\begin{gathered}t\geqq\frac{(\tau+1)(\tau+2)\cdots n}{(2\cdot 3\cdots\sigma)^{\tau}}\\ =\frac{n}{2}\cdot\left(\frac{\tau+1}{2}\cdot\frac{\tau+2}{2}\cdots\frac{2\tau-1}{2}\right)\cdot\left(\frac{2\tau}{3}\cdot\frac{2\tau+1}{3}\cdots\frac{3\tau-1}{3}\right)\cdots\\ \left(\frac{(\sigma-1)\tau}{\sigma}\cdot\frac{(\sigma-1)\tau+1}{\sigma}\cdots\frac{n-1}{\sigma}\right),\end{gathered}\]
from which, since \(\tau\geqq 2\) and \(n>4\), we easily find
\[t>\frac{n}{2}\left(\frac{\tau+1}{2}\right)^{\tau-1}\cdot\left(\frac{2\tau}{3}\right)^{\tau}\cdot\left(\frac{3\tau}{4}\right)^{\tau}\cdots\left(\frac{(\sigma-1)\tau}{\sigma}\right)^{\tau}.\tag{2}\]
\NFolio{FR1}{349}The quotients \(\frac{2\tau}{3}\), \(\frac{3\tau}{4}\), \(\cdots\), \(\frac{(\sigma-1)\tau}{\sigma}\) are all greater than \(1\) because \(\tau\geqq 2\). The factor \(\left(\frac{\tau+1}{2}\right)^{\tau-1}\) is \(>2\) as soon as \(\tau\geqq 3\). But for \(\tau=2\) we have
\[\left(\frac{\tau+1}{2}\right)^{\tau-1}\cdot\left(\frac{2\tau}{3}\right)^{\tau}=\frac{3}{2}\cdot\left(\frac{4}{3}\right)^{2}=\frac{8}{3}>2.\]
Thus \(t>n\), as claimed.

We prove the following theorem in much the same way: \emph{The index \(t\) of an intransitive divisor \(\mathfrak{G}_{\mu}\) of \(\mathfrak{G}_{n!}\) is likewise always greater than the degree \(n\), apart from the divisors \(\mathfrak{G}_{(n-1)!}\) mentioned above.} Among the systems of intransitivity, choose one with the fewest objects. Let that number be \(\nu\), so that \(\nu\leqq n-\nu\)\Fn{Equality holds only if there are two systems of intransitivity with \(\frac{1}{2}n\) objects each.}. An element of \(\mathfrak{G}_{\mu}\) then permutes the \(\nu\) objects of that system among themselves and likewise the other \((n-\nu)\) objects. It thus belongs to a system of \(\nu!(n-\nu)!\) permutations of \(\mathfrak{G}_{n!}\). So we now find
\[\mu\leqq\nu!(n-\nu)!,\quad t\geqq\frac{n!}{\nu!(n-\nu)!}=\binom{n}{\nu}\tag{3}\]
and the index is at least the \(\nu\)th binomial coefficient of the \(n\)th power. For \(\nu=1\) we have \(t\geqq n\), and equality holds here for one of the groups \(\mathfrak{G}_{(n-1)!}\) mentioned above and only for one of those groups. If \(\nu>1\), then always \(t>n\). We can also put the theorem we have just proved in the following form: \emph{The order \(\mu\) of an intransitive divisor \(\mathfrak{G}_{\mu}\) having at least one system of intransitivity with just one object is a divisor of \((n-1)!\). If there is no system of intransitivity with just one object, the order \(\mu\) is less than \((n-2)!2!\).}

For transitive groups we have the following theorem: \emph{If the degree satisfies \(n>6\), the index of a transitive and primitive proper divisor \(\mathfrak{G}_{\mu}\) of the symmetric group \(\mathfrak{G}_{n!}\), apart from the alternating group \(\mathfrak{G}_{\frac{1}{2}n!}\), is always greater than \(n\).}

Let \(\mathfrak{G}_{\mu}\) be a transitive and primitive divisor of index \(t\) that does not contain the alternating group \(\mathfrak{G}_{\frac{1}{2}n!}\). Let the system of cosets of \(\mathfrak{G}_{\mu}\) be
\[\mathfrak{G}_{\mu},\quad \mathfrak{G}_{\mu}\cdot U_1,\quad \mathfrak{G}_{\mu}\cdot U_2,\cdots,\quad \mathfrak{G}_{\mu}\cdot U_{t-1}.\tag{4}\]
By the first theorem of \Go{en-3.3-s6}{§ 6} (\Go{en-f-FR1-345}{p. 345}), none of the \((n-1)\) transpositions \((1, 2)\), \((1, 3)\), \(\cdots\), \((1, n)\) occur in \(\mathfrak{G}_{\mu}\), so they must occur in the \((t-1)\) cosets \(\mathfrak{G}_{\mu}\cdot U_1\), \(\mathfrak{G}_{\mu}\cdot U_2\), \(\cdots\), \(\mathfrak{G}_{\mu}\cdot U_{t-1}\). Thus if \(t<n\), one of the cosets must contain at least two of these transpositions. Suppose \(\mathfrak{G}_{\mu}\cdot U_l\) contains the two transpositions \((1, a_i)\) and \((1, a_k)\), so that two elements \(T_\alpha\) and \(T_\beta\) occur in \(\mathfrak{G}_{\mu}\) for which
\[T_\alpha\cdot U_l=(1, a_i),\quad T_\beta\cdot U_l=(1, a_k)\]
\NFolio{FR1}{350}holds. Since \((1, a_k)\) has period \(2\), we can also write \((1, a_k)=U_l^{-1}\cdot T_\beta^{-1}\) and find that
\[T_\alpha\cdot T_\beta^{-1}=(T_\alpha\cdot U_l)\cdot(U_l^{-1}\cdot T_\beta^{-1})=(1, a_i)\cdot(1, a_k)=(1, a_k, a_i)\]
is a permutation contained in \(\mathfrak{G}_{\mu}\). So, contrary to our assumption, \(\mathfrak{G}_{\mu}\) would have to contain \(\mathfrak{G}_{\frac{1}{2}n!}\) (cf. the third theorem of \Go{en-3.3-s6}{§ 6}, \Go{en-f-FR1-347}{p. 347}). Thus the assumption \(t<n\) cannot hold, and we have \(t\geqq n\).

It remains to check only whether we could have \(t=n\). We would then be dealing with a group \(\mathfrak{G}_{(n-1)!}\), and the \((n-1)\) transpositions \((1, 2)\), \((1, 3)\), \(\cdots\), \((1, n)\) would have to be distributed among the cosets \(\mathfrak{G}_{(n-1)!}\cdot U_1\), \(\mathfrak{G}_{(n-1)!}\cdot U_2\), \(\cdots\), \(\mathfrak{G}_{(n-1)!}\cdot U_{n-1}\) in such a way that one and only one of these transpositions occurs in each coset. In this case we can put the cosets in the form
\[\mathfrak{G}_{(n-1)!},\quad \mathfrak{G}_{(n-1)!}\cdot(1, 2),\quad \mathfrak{G}_{(n-1)!}\cdot(1, 3),\cdots,\quad \mathfrak{G}_{(n-1)!}\cdot(1, n).\tag{5}\]
Any other transposition \((a_i, a_k)\) can occur neither in \(\mathfrak{G}_{(n-1)!}\) nor in either of the cosets \(\mathfrak{G}_{(n-1)!}\cdot(1, a_i)\), \(\mathfrak{G}_{(n-1)!}\cdot(1, a_k)\). We already know from the first theorem of \Go{en-3.3-s6}{§ 6} (\Go{en-f-FR1-345}{p. 345}) that \(\mathfrak{G}_{(n-1)!}\) itself contains no transpositions. But if \((a_i, a_k)=T_\gamma\cdot(1, a_i)\), then \(T_\gamma=(1, a_k, a_i)\), which the third theorem of \Go{en-3.3-s6}{§ 6} (\Go{en-f-FR1-347}{p. 347}) rules out. So \((a_i, a_k)\) occurs in a coset \(\mathfrak{G}_{(n-1)!}\cdot(1, a_l)\) where \(a_l\) is different from \(1\), \(a_i\), and \(a_k\). From \((a_i, a_k)=T_\gamma\cdot(1, a_l)\) it follows that the divisor \(\mathfrak{G}_{(n-1)!}\) contains the permutation
\[\EqKey{en-eq-999-6}(a_i, a_k)\cdot(1, a_l)\tag{6}\]
of period \(2\).

All permutations of the group \(\mathfrak{G}_{(n-1)!}\) that leave the first object untouched form a proper divisor \(\mathfrak{G}_{\lambda}\) of \(\mathfrak{G}_{(n-1)!}\). Since the latter group is transitive, it contains \((n-1)\) permutations \(V_1\), \(V_2\), \(\cdots\), \(V_{n-1}\) taking the first object to \(2\), \(3\), \(\cdots\), \(n\) in that order. Then all permutations of the coset \(V_h\cdot\mathfrak{G}_{\lambda}\) take the object \(1\) to \((h+1)\). In fact this accounts for all permutations of \(\mathfrak{G}_{(n-1)!}\) taking \(1\) to \((h+1)\). For if \(T\) is a permutation of this kind, then \(V_h^{-1}\cdot T\) is contained in \(\mathfrak{G}_{\lambda}\) and thus \(T\) is contained in \(V_h\cdot\mathfrak{G}_{\lambda}\). In \(\mathfrak{G}_{\lambda}\), \(V_1\cdot\mathfrak{G}_{\lambda}\), \(V_2\cdot\mathfrak{G}_{\lambda}\), \(\cdots\), \(V_{n-1}\cdot\mathfrak{G}_{\lambda}\) we have \(n\) distinct cosets that exhaust \(\mathfrak{G}_{(n-1)!}\). So \(\mathfrak{G}_{\lambda}\) is a divisor of index \(n\) of \(\mathfrak{G}_{(n-1)!}\), and its order \(\lambda\) is given by
\[\EqKey{en-eq-1000-7}\lambda=\frac{(n-1)!}{n}\FnM{en9}.\tag{7}\]\par\nobreak \FnT{en9}{If \(n\) is prime, \(\lambda\) as calculated in \Go{en-eq-1000-7}{(7)} is fractional. Then the assumption \(t=n\) cannot hold and \(t>n\) is already proved.}

The objects \(2\), \(3\), \(\cdots\), \(n\) are still connected by \(\mathfrak{G}_{\lambda}\) (cf. \Go{en-f-FR1-332}{p. 332}). For if \(\mathfrak{G}_{\lambda}\), considered as a permutation group of degree \((n-1)\) on the objects \(2\), \(3\), \(\cdots\), \(n\), were intransitive, then by the last theorem either \((n-2)!\) would be divisible by \(\lambda\) or we would have \((n-3)!2!\geqq\lambda\). In the first case, \NFolio{FR1}{351}\Go{en-eq-1000-7}{(7)} would make the quotient \(\frac{n}{n-1}\) an integer, which does not hold for \(n>2\) and thus does not hold under our hypothesis \(n>6\). In the second case we would have
\[(n-3)!2!\geqq\frac{(n-1)!}{n},\quad 2n\geqq(n-1)(n-2)\]
which does not hold for \(n>4\).

It follows that all permutations in \(\mathfrak{G}_{\lambda}\) that leave object \(2\) untouched form a proper divisor \(\mathfrak{G}_{\varkappa}\) of \(\mathfrak{G}_{\lambda}\), which we can also define as the group of all permutations of \(\mathfrak{G}_{(n-1)!}\) that leave \(1\) and \(2\) untouched. In \(\mathfrak{G}_{\lambda}\) there are \((n-2)\) permutations \(W_1\), \(W_2\), \(\cdots\), \(W_{n-2}\) taking \(2\) to \(3\), \(4\), \(\cdots\), \(n\) in that order. As above, in \(\mathfrak{G}_{\varkappa}\), \(W_1\cdot\mathfrak{G}_{\varkappa}\), \(W_2\cdot\mathfrak{G}_{\varkappa}\), \(\cdots\), \(W_{n-2}\cdot\mathfrak{G}_{\varkappa}\) we recognize a system of cosets of \(\mathfrak{G}_{\varkappa}\) as a divisor of \(\mathfrak{G}_{\lambda}\), so the order \(\varkappa\) is given by
\[\varkappa=\frac{\lambda}{n-1}=\frac{(n-2)!}{n}.\tag{8}\]
The question again arises whether \(\mathfrak{G}_{\varkappa}\) can be intransitive on the objects \(3\), \(4\), \(\cdots\), \(n\). By the last theorem this would require either that \((n-3)!\) be divisible by \(\varkappa\) or that \((n-4)!2!\geqq\varkappa\) hold. In the first case, \(\frac{n}{n-2}\) would be an integer, which is not the case for \(n>4\). In the second case we would have
\[(n-4)!2!\geqq\frac{(n-2)!}{n},\quad 2n\geqq(n-2)(n-3),\]
which is ruled out for \(n>6\). So \(\mathfrak{G}_{\varkappa}\) is a transitive group of degree \((n-2)\).

Again form the proper divisor \(\mathfrak{G}_{\iota}\) of \(\mathfrak{G}_{\varkappa}\) consisting of all permutations of \(\mathfrak{G}_{\varkappa}\) that leave object \(3\) untouched, and thus comprising all permutations of \(\mathfrak{G}_{(n-1)!}\) that leave \(1\), \(2\), \(3\) untouched. As before we find
\[\iota=\frac{\varkappa}{n-2}=\frac{(n-3)!}{n}.\tag{9}\]
It now suffices to see that the permutations of \(\mathfrak{G}_{\iota}\) cannot all fix any one of the \((n-3)\) objects \(4\), \(5\), \(\cdots\), \(n\). For in that case, by the last theorem, \(\frac{n}{n-3}\) would be an integer, which is ruled out for \(n>6\).

Now choose the objects \(2\) and \(3\) for \(a_i\) and \(a_k\) in \Go{en-eq-999-6}{(6)}. In \(\mathfrak{G}_{(n-1)!}\) we can then find a permutation
\[T=(2, 3)\cdot(1, a_l),\]
where \(a_l\) is one of the objects \(4\), \(5\), \(\cdots\), \(n\). Further, \(\mathfrak{G}_{\iota}\), and hence \(\mathfrak{G}_{(n-1)!}\), contains a permutation that takes \(a_l\) to another of the \((n-3)\) objects \(4\), \(5\), \(\cdots\), \(n\), say to \(a_m\). If \(T'\) is this permutation, then
\[T'\cdot T\cdot T'^{-1}=T'\cdot(2, 3)\cdot(1, a_l)\cdot T'^{-1}=(1, a_m)\cdot(2, 3)\]
\NFolio{FR1}{352}and thus \(\mathfrak{G}_{(n-1)!}\) also contains
\[T\cdot(1, a_m)\cdot(2, 3)=(2, 3)\cdot(1, a_l)\cdot(1, a_m)\cdot(2, 3)=(1, a_m, a_l).\]
But then, by the third theorem of \Go{en-3.3-s6}{§ 6} (\Go{en-f-FR1-347}{p. 347}), \(\mathfrak{G}_{(n-1)!}\) would be imprimitive, contrary to our assumption. This completes the proof of our theorem.

As for the first of the theorems we have developed, we find \emph{that in \(\mathfrak{G}_{24}\), which occurs for \(n=4\), there are indeed three conjugate imprimitive divisors \(\mathfrak{G}_{8}\) of index \(3\).} For each of the cyclic groups \(\mathfrak{G}_{4}\) contained in the octahedral group is one of three conjugate groups and is a normal divisor of a group \(\mathfrak{G}_{8}\). Thus the group \(\mathfrak{G}_{4}\) generated by \(S=(1,\penalty300  2,\penalty300  3,\penalty300  4)\) is permutable with the transposition \(T=(1, 3)\). So in \(\mathfrak{G}_{8}=\mathfrak{G}_{4}+\mathfrak{G}_{4}\cdot T\) we have a transitive divisor with \(1\), \(3\) and \(2\), \(4\) as its systems of imprimitivity.

Finally, in connection with the last theorem, we still need to examine whether for \(n\leqq 6\) there can be transitive and primitive divisors \(\mathfrak{G}_{(n-1)!}\) of index \(n\) in \(\mathfrak{G}_{n!}\). In \(\mathfrak{G}_{3!}\) there are only three intransitive divisors \(\mathfrak{G}_{2}\). By Frobenius's theorem (cf. \Go{en-f-FR1-295}{p. 295}), a divisor \(\mathfrak{G}_{6}\) of \(\mathfrak{G}_{24}\) contains one and only one \(\mathfrak{G}_{3}\), which must therefore be a normal divisor of \(\mathfrak{G}_{6}\). Since the octahedral group contains four conjugate groups \(\mathfrak{G}_{3}\), each \(\mathfrak{G}_{3}\) is indeed a normal divisor of a \(\mathfrak{G}_{6}\) that contains, besides \(\mathfrak{G}_{3}\), three permutations of period \(2\). If \(T\) is one of these and \(S\) is the generating permutation of \(\mathfrak{G}_{3}\), then \(T\cdot S\cdot T^{-1}\) cannot equal \(S\). For if it did, \(S\) and \(T\) would commute and \(S\cdot T\) would have period \(6\), but no permutation of this period occurs in the octahedral group. Thus \(T\cdot S\cdot T^{-1}=S^{2}\). It is now immediate that \(S=(1, 2, 3)\) is transformed into \(S^{2}\) by the three transpositions \((1, 2)\), \((1, 3)\), \((2, 3)\). But the corresponding \(\mathfrak{G}_{6}\) is intransitive because it leaves the object \(4\) untouched. Thus the last theorem holds for \(n=4\) as well. That it holds for \(n=5\) was already established by the note on \Go{en-f-FR1-350}{p. 350}.

Only the case \(n=6\) now remains, and it is indeed an exception: \emph{In \(\mathfrak{G}_{720}\) of degree six, besides the six conjugate intransitive groups \(\mathfrak{G}_{120}\), each leaving one of the six objects untouched, there occurs a second system of six conjugate transitive and primitive divisors \(\mathfrak{G}_{120}\) that are likewise isomorphic to the symmetric group \(\mathfrak{G}_{120}\) of degree \(5\).}

We prove this remarkable theorem by an argument that can also serve as a transition to the investigations of the following chapters. We take six independent variables \(x_1\), \(x_2\), \(\cdots\), \(x_6\) as our six objects and form the \(15\) products of two distinct \(x\). From these \(15\) products we can form \(15\) sums of three terms in all, each involving all six variables \(x\). Further, we can form a system of five of these sums of three terms in six ways, so that each system contains exactly all \(15\) products \(x_ix_k\). Each \NFolio{FR1}{353}sum of three terms always belongs to two systems, for example the sum \(x_1x_2+x_3x_4+x_5x_6\) to the two systems
\[\EqKey{en-eq-1008-10}\left\{\begin{array}{ll}x_1x_2+x_3x_4+x_5x_6, & x_1x_2+x_3x_4+x_5x_6, \\ x_1x_3+x_2x_6+x_4x_5, & x_1x_3+x_2x_5+x_4x_6, \\ x_1x_4+x_2x_5+x_3x_6, & x_1x_4+x_2x_6+x_3x_5, \\ x_1x_5+x_2x_3+x_4x_6, & x_1x_5+x_2x_4+x_3x_6, \\ x_1x_6+x_2x_4+x_3x_5, & x_1x_6+x_2x_3+x_4x_5.\end{array}\right.\tag{10}\]

Applying a permutation of \(\mathfrak{G}_{720}\) permutes the \(15\) products \(x_ix_k\) among themselves, and likewise the \(15\) sums of three terms and the six systems of five sums each. For each of these six systems, all the permutations taking that system into itself form a divisor \(\mathfrak{G}_{\mu}\) of \(\mathfrak{G}_{720}\). To examine the first system \Go{en-eq-1008-10}{(10)}, for instance, we call the five sums of three terms belonging to it simply \(y_1\), \(y_2\), \(y_3\), \(y_4\), \(y_5\). We find that the following three permutations \(S\), \(T\), \(U\) of the \(x\) correspond to the permutations \(S'\), \(T'\), \(U'\) of the \(y\) written beside them.
\[\begin{array}{ll}S=(x_1, x_2, x_3, x_5, x_4), & S'=(y_1, y_4, y_5, y_2, y_3), \\ T=(x_1, x_2, x_3, x_6), & T'=(y_1, y_4, y_3, y_5), \\ U=(x_1, x_3)\cdot(x_4, x_5), & U'=(y_1, y_4)\cdot(y_3, y_5).\end{array}\]
Thus the permutations \(S\), \(T\), \(U\) transform the system of five sums \(y\) into itself. The same therefore holds for all the permutations that can be composed from \(S\), \(T\), and \(U\). Among them \(S\cdot T^{2}\) has period \(3\) and effects a cyclic permutation of period \(3\) of the \(y\).
\[S\cdot T^{2}=(x_1, x_5, x_4)\cdot(x_2, x_6, x_3),\quad S'\cdot T'^{2}=(y_2, y_3, y_4).\]
The permutation \(U\) transforms \(T\) into \(T^{-1}\), and correspondingly \(U'\) transforms \(T'\) into \(T'^{-1}\).
\[\begin{aligned}U\cdot T\cdot U^{-1}&=(x_6, x_3, x_2, x_1)=T^{-1},\\ U'\cdot T'\cdot U'^{-1}&=(y_5, y_3, y_4, y_1)=T'^{-1}.\end{aligned}\]
Thus the group \(\mathfrak{G}_{4}\) generated by \(T\) is permutable with \(U\), so that the \(\mathfrak{G}_{\mu}\) we are constructing contains a divisor \(\mathfrak{G}_{8}=\mathfrak{G}_{4}+\mathfrak{G}_{4}\cdot U\). The order \(\mu\) is therefore divisible by \(5\), \(3\), and \(8\), that is, by \(120\). But it cannot be greater than \(120\) either, since we have six systems of five sums of three terms each that are taken into one another by permutations of \(\mathfrak{G}_{720}\), and with them six conjugate divisors \(\mathfrak{G}_{\mu}\).

The group \(\mathfrak{G}_{120}\) we have found is transitive because \(x_1\), \(x_2\), \(x_3\), \(x_4\), \(x_5\) are already connected by the group \(\mathfrak{G}_{5}\) generated by \(S\), and \(x_3\) goes to \(x_6\) under \(T\). The group \(\mathfrak{G}_{120}\) is isomorphic to the group of permutations of the \(y\), that is, to the symmetric group \(\mathfrak{G}_{120}\) of degree \(5\). So all that remains is to show that \(\mathfrak{G}_{120}\) is primitive. An imprimitive group of degree \(6\) has either three systems of imprimitivity of two objects each or two systems of three objects each. In the first case \(x_6\) would be grouped with one of the five objects \(x_1\), \(x_2\), \(x_3\), \(x_4\), \(x_5\), but that grouping would already be disrupted by \(S\). Similarly, any grouping \(x_i\), \(x_k\), \(x_6\) would be disrupted by \(S\). This completes the proof of the theorem.

\selectlanguage{english}\frenchspacing
\UnitStart{3.4}{PART THREE, CHAPTER 4}{3.4. Principles of Galois’s Theory of Equations}
\Source{Braunschweig: Vieweg, 1924, pp.~354--398}
\PaperTitle{\NFolio{FR1}{354}Chapter Four.\NL Principles of Galois's Theory of Equations.}
\Head{\SecKey{3.4-s1}\HeadMark{3.4-h1011}{§ 1. Number Fields and Their Functions}§ 1. Number Fields and Their Functions.}
To lay the foundations of Galois's theory of equations, we need in addition to the notion of a group the \emph{notion of a field} introduced by \Sp{Dedekind}\Fn{Cf. the second edition, published in 1871, of the work mentioned on \Go{en-f-FR1-266}{p. 266}, p. 424.}. A system of constant numbers is called a ``\emph{field of numbers}'' or ``\emph{number field}'' or simply a ``\emph{field}'' \(\mathfrak{K}\) if, along with any two numbers \(a\), \(b\) of the system, the system also contains \((a+b)\), \((a-b)\), \(a\cdot b\) and, if \(b\neq 0\), also \(a:b\). Any rational calculation applied to numbers of \(\mathfrak{K}\) always gives another number of \(\mathfrak{K}\), provided we always avoid division by \(0\)\Fn{We can give the notion of a field a more general formulation in much the same way as we did above (\Go{en-f-FR1-267}{pp. 267} ff.) for the notion of a group. The numbers that make up a field are then replaced by ``elements,'' defined in some way and finite or infinite in number. We take \emph{two} rules of composition as the basis for these elements, called ``addition'' and ``multiplication.'' (In defining the notion of a group, we took only one rule of composition as our basis, the ``multiplication'' of the elements.) We make no further assumption about the precise nature of these rules of composition beyond requiring that they obey the elementary rules of algebra (the commutative law, the associative law, etc., of addition and multiplication). In all other respects, under these general assumptions the notion of a field is defined as in the text. \Sp{Weber} first formulated this general notion of a field in the paper ``Die allgemeinen Grundlagen der Galoisschen Gleichungstheorie,''\Qm{36} Math. Ann., vol. 43 (1893). E. \Sp{Steinitz} then went into it in detail in the years 1908 to 1910 in his paper ``Algebraische Theorie der Körper,''\Qm{37} Journ. f. Math., vol. 137 (1910), and showed that this was a fruitful extension of the original notion of a number field. He found a fundamental division of all fields into those ``of characteristic \(0\)'' and those whose ``characteristic is a prime number \(p\).'' Number fields, as well as the ``function fields'' to be considered later in the text, belong to those of characteristic \(0\). The principles of Galois theory to be developed in the text apply to these fields. It has turned out, on the other hand, that the theorems of this theory do not carry over to every field of characteristic \(p\), at least without some restriction.}\Qt{36}{``The general foundations of Galois's theory of equations''}\Qt{37}{``Algebraic theory of fields''}.

Let us exclude the case, admissible so far, in which \(\mathfrak{K}\) consists only of the number \(0\). Thus \(\mathfrak{K}\) certainly contains at least one number \(a\) different from \(0\), but then also the number \(a:a=1\) and with it at once all real rational numbers. \emph{Taken together, the real rational numbers themselves form a field contained in every number field \(\mathfrak{K}\).} In general, we will call a field \(\mathfrak{K}'\) all of whose numbers are contained in a field \(\mathfrak{K}\) a ``\emph{divisor}'' of the field \(\mathfrak{K}\), and a \emph{proper divisor} when \(\mathfrak{K}\) is not exhausted by \(\mathfrak{K}'\). The field of rational numbers, which we may also call simply the ``\emph{rational field},'' \NFolio{FR1}{355}is thus a divisor of every field \(\mathfrak{K}\). A further example of a number field is the system of all numbers \((a+ib)\) with rational \(a\), \(b\). All real and complex numbers also form a field, in which every field \(\mathfrak{K}\) is contained as a divisor.

From any system of finitely or infinitely many numbers that does not yet form a field, we can always form a uniquely determined field by adding to the system all the numbers that can be derived by rational calculations from the numbers of the system. Here, of course, division by \(0\) is again excluded, as is the case in which the system consists only of the number \(0\). We might call the field in question the ``\emph{domain of rationality}'' of the given system\Fn{\Sp{Kronecker} generally uses the term ``\emph{domain of rationality}'' in place of ``field.''}.

Now let any particular number field \(\mathfrak{K}\) be given. A polynomial in a variable \(z\),
\[\EqKey{en-eq-1015-1}f(z)=a_0z^{n}+a_1z^{n-1}+a_2z^{n-2}+\cdots+a_n,\tag{1}\]
is called a ``\emph{function in the field \(\mathfrak{K}\)},'' or simply a ``\emph{function in \(\mathfrak{K}\)},'' if the coefficients \(a_0\), \(a_1\), \(\cdots\), \(a_n\) belong to the field \(\mathfrak{K}\). For the degree in \Go{en-eq-1015-1}{(1)} actually to be \(n\), the coefficient \(a_0\) of the highest term is always to be taken as different from \(0\). We must then regard every number different from \(0\) in \(\mathfrak{K}\) as a ``\emph{function of degree zero in \(\mathfrak{K}\)}.'' The number \(0\) stands apart as the ``\emph{identically vanishing function in \(\mathfrak{K}\)}.''

The sum and difference of two functions in \(\mathfrak{K}\) are again functions in \(\mathfrak{K}\). Similarly, the product of two functions in \(\mathfrak{K}\) is again a function in \(\mathfrak{K}\) whose degree is the sum of the degrees of the factors. If, on the other hand, \(f(z)\) can be written as a product \(f(z)=\chi_1(z)\cdot\chi_2(z)\) of two functions in \(\mathfrak{K}\), then each of the functions \(\chi_1(z)\), \(\chi_2(z)\) is called a ``\emph{divisor}'' of the function \(f(z)\). Clearly \(f(z)\) has every function of degree zero in \(\mathfrak{K}\) as a divisor, and every product of \(f(z)\) and a function of degree zero in \(\mathfrak{K}\) is a divisor of \(f(z)\) as well.

\Head{\SecKey{3.4-s2}\HeadMark{3.4-h1017}{§ 2. Reducible and Irreducible Functions in K}§ 2. Reducible and Irreducible Functions in \(\mathfrak{K}\).}
The next arguments follow on from the developments on \Go{en-f-FR1-11}{pp. 11} ff. concerning the greatest common divisor of two functions. Let us consider the two functions \(f(z)\) and \(\varphi(z)\) in \(\mathfrak{K}\), whose degrees \(n\) and \(m\), respectively, are assumed different from \(0\)\Fn{If the degree \(m\) of \(\varphi(z)\) is \(0\), that is, if \(\varphi(z)\) is a constant different from \(0\), the theorems on the greatest common divisor of \(f(z)\) and \(\varphi(z)\) take a very simple form.}. Following \Go{en-eq-49-2}{(2)}, \Go{en-f-FR1-11}{p. 11}, we denote the greatest common divisor of \(f(z)\) and \(\varphi(z)\) by
\[\chi(z)=z^{\nu}+c_1z^{\nu-1}+c_2z^{\nu-2}+\cdots+c_\nu.\tag{1}\]
The degree \(\nu\) is in any event \(\leqq n\) and \(\leqq m\). We speak of a common divisor only if \(\nu>0\). If instead \(\chi(z)=1\), then the two functions \(f(z)\) and \(\varphi(z)\) are called coprime.

\NFolio{FR1}{356}By the calculations on \Go{en-f-FR1-14}{p. 14}, \(\chi(z)\) is also a function in \(\mathfrak{K}\), since the coefficients \(c\) of \(\chi(z)\) can be calculated rationally from those of \(f(z)\) and \(\varphi(z)\). By \Go{en-f-FR1-12}{p. 12} there are two polynomials \(F(z)\) and \(\Phi(z)\) that satisfy the equation
\[\EqKey{en-eq-1019-2}F(z)f(z)+\Phi(z)\varphi(z)=\chi(z)\tag{2}\]
identically, and thus, when \(f(z)\) and \(\varphi(z)\) are coprime, the equation
\[\EqKey{en-eq-1019-3}F(z)f(z)+\Phi(z)\varphi(z)=1\tag{3}\]
identically. In the case of equation \Go{en-eq-1019-3}{(3)}, the two functions \(F(z)\) and \(\Phi(z)\) are uniquely determined if we further require their degrees to be \(<m\) and \(<n\), respectively (cf. \Go{en-f-FR1-12}{pp. 12} ff.). In this case \(F(z)\) and \(\Phi(z)\) are also functions in \(\mathfrak{K}\) (cf. \Go{en-f-FR1-14}{pp. 14} ff.).

Now suppose in particular that \(f(z)\) and \(\varphi(z)\) are coprime functions in \(\mathfrak{K}\). Every function \(G(z)\) in \(\mathfrak{K}\) can be written, using two further functions \(F(z)\) and \(\Phi(z)\), in the form
\[\EqKey{en-eq-1020-4}G(z)=F(z)f(z)+\Phi(z)\varphi(z).\tag{4}\]
This representation is uniquely determined if we further require that the degree of \(\Phi(z)\) be less than the degree \(n\) of \(f(z)\) (cf. \Go{en-f-FR1-13}{p. 13}). In this case, along with \(G(z)\), \(F(z)\) and \(\Phi(z)\) are functions in \(\mathfrak{K}\) (cf. \Go{en-f-FR1-13}{pp.~13} ff.). The following theorem can easily be read off from \Go{en-eq-1019-3}{(3)}: \emph{If \(f(z)\), \(\varphi(z)\), and \(g(z)\) are functions in \(\mathfrak{K}\), the first two are coprime, and \(g(z)\cdot\varphi(z)\) has the divisor \(f(z)\), then the function \(g(z)\) also has the divisor \(f(z)\).} Indeed, from \Go{en-eq-1019-3}{(3)} we have
\[g(z)=f(z)\cdot\left(g(z)\cdot F(z)\right)+\left(g(z)\cdot\varphi(z)\right)\cdot\Phi(z).\]
Since both terms on the right have the divisor \(f(z)\), \(f(z)\) is a divisor of \(g(z)\) as well.

A notion of fundamental importance is that of ``\emph{irreducibility}.'' The function \(f(z)\) is called ``\emph{reducible in \(\mathfrak{K}\)}'' if it has as a divisor a function \(\chi(z)\) in \(\mathfrak{K}\) with degree \(>0\) and \(<n\). If there is no such divisor, \(f(z)\) is called ``\emph{irreducible in \(\mathfrak{K}\)}.'' The qualification ``\emph{in \(\mathfrak{K}\)}'' can also be dropped when it is understood. \emph{A reducible function \(f(z)\) can be split into the product \(f(z)=\chi(z)\cdot\chi_1(z)\) of two functions in \(\mathfrak{K}\) whose degrees lie between \(0\) and \(n\).} For it has a divisor \(\chi(z)\), and by dividing \(f(z)\) by \(\chi(z)\) we find a second function \(\chi_1(z)\) in \(\mathfrak{K}\) whose product with \(\chi(z)\) gives the function \(f(z)\). The sum of the degrees of \(\chi(z)\) and \(\chi_1(z)\) is of course \(n\).

If \(\mathfrak{K}\) is the field of all numbers, then every function \(f(z)\) of degree \(n>1\) is reducible. For by the fundamental theorem of algebra it can be decomposed into \(n\) factors of degree one, all of which in this case are ``functions in \(\mathfrak{K}\).'' If \(\mathfrak{K}\) is the field of all real numbers, then certainly every function \(f(z)\) in \(\mathfrak{K}\) of degree \(n>2\) is reducible, for in \(\mathfrak{K}\) it splits into factors of degree one or two.

We have the following theorem: \emph{If the first of the two functions \(f(z)\) and \(\varphi(z)\) in \(\mathfrak{K}\) is irreducible, then either \(f(z)\) and \(\varphi(z)\) are coprime or} \NFolio{FR1}{357}\emph{\(\varphi(z)\) has the divisor \(f(z)\).} For if they are not coprime, they have a greatest common divisor \(\chi(z)\) of degree \(\nu\) in the interval \(0<\nu\leqq n\). Since \(f(z)\) is irreducible, only \(\nu=n\) is possible. Thus \(f(z)=c\chi(z)\), where \(c\) is a number in \(\mathfrak{K}\). Along with \(\chi(z)\), \(c\chi(z)\), that is, \(f(z)\), is a divisor of \(\varphi(z)\). As a consequence, \emph{two irreducible functions \(f(z)\) and \(\varphi(z)\) are either coprime or identical up to a factor that is a number in \(\mathfrak{K}\).} For if they are not coprime, each function is a divisor of the other. \emph{An irreducible function \(f(z)\) is always coprime to its derivative \(f'(z)\).} Indeed, \(f'(z)\), as a function of degree \((n-1)\) in \(\mathfrak{K}\), cannot be divisible by \(f(z)\).

Finally, we have the following theorem: \emph{A reducible function \(f(z)\) can be written as a product of irreducible functions in only one way, apart from the possibility of changing each irreducible function by a factor that is a number in \(\mathfrak{K}\).} For if \(f(z)\) admits the two decompositions
\[\chi_1(z)\cdot\chi_2(z)\cdots\chi_\lambda(z)\text{ and }\psi_1(z)\cdot\psi_2(z)\cdots\psi_\mu(z)\]
into irreducible factors, then \(\psi_1(z)\) is a divisor of the product of \(\chi_1(z)\) and \(\chi_2(z)\cdots\chi_\lambda(z)\). Since \(\psi_1(z)\) and \(\chi_1(z)\) are irreducible, these functions are either identical up to a factor in \(\mathfrak{K}\) or coprime. In the latter case \(\psi_1(z)\) is a divisor of \(\chi_2(z)\chi_3(z)\cdots\chi_\lambda(z)\). Repeating the same argument for \(\psi_1(z)\) and the product of \(\chi_2(z)\) and \(\chi_3(z)\cdots\chi_\lambda(z)\) and continuing in the same way if necessary, we find that \(\psi_1(z)\) must occur among the functions \(\chi_1(z)\), \(\chi_2(z)\), \(\cdots\), \(\chi_\lambda(z)\), perhaps apart from a factor in \(\mathfrak{K}\). The rest of the proof is clear. Equate the two products after canceling the factors \(\psi_1(z)\), then proceed with \(\psi_2(z)\) just as with \(\psi_1(z)\), and so on.

\Head{\SecKey{3.4-s3}\HeadMark{3.4-h1025}{§ 3. Algebraic Numbers with Respect to a Number Field}§ 3. Algebraic Numbers with Respect to a Number Field.}
Setting a function \(f(z)\) in \(\mathfrak{K}\) equal to \(0\) gives an ``\emph{equation in the field \(\mathfrak{K}\)},'' or simply an ``\emph{equation in \(\mathfrak{K}\)},'' which is called ``\emph{reducible in \(\mathfrak{K}\)}'' or ``\emph{irreducible}'' according as the function \(f(z)\) is reducible or irreducible in \(\mathfrak{K}\). Here too, if there is no doubt about the field \(\mathfrak{K}\), we usually leave out the qualification ``in \(\mathfrak{K}\).'' Two equations \(f(z)=0\) and \(\varphi(z)=0\) in \(\mathfrak{K}\) have no root in common if the functions \(f(z)\) and \(\varphi(z)\) are coprime. For in this case an equation \Go{en-eq-1019-3}{(3)}, \Go{en-f-FR1-356}{p. 356}, holds identically, so that a root \(z=\alpha\) of \(f(z)=0\) cannot also satisfy the equation \(\varphi(z)=0\). If, however, \(f(z)\) and \(\varphi(z)\) have a greatest common divisor \(\chi(z)\) of degree \(\nu>0\), then by \Go{en-eq-1019-2}{(2)}, \Go{en-f-FR1-356}{p. 356}, every common root of \(f(z)=0\) and \(\varphi(z)=0\) is also a root of the equation \(\chi(z)=0\), and conversely every solution of \(\chi(z)=0\) satisfies both equations \(f(z)=0\) and \(\varphi(z)=0\).

\NFolio{FR1}{358}Several further consequences follow immediately from the theorems of the preceding section: \emph{An irreducible equation \(f(z)=0\) cannot have a multiple solution.} For such a multiple root would also satisfy the equation \(f'(z)=0\), but an irreducible function \(f(z)\) is coprime to its derivative \(f'(z)\). \emph{If the first of the two equations \(f(z)=0\) and \(\varphi(z)=0\) in \(\mathfrak{K}\) is irreducible, then either none of the roots of the first satisfy the second or all of them do.} For the two functions \(f(z)\) and \(\varphi(z)\) are either coprime or \(\varphi(z)\) has the divisor \(f(z)\). \emph{Two equations irreducible in \(\mathfrak{K}\) either have no root in common or have left sides that differ only by a constant factor (a number in \(\mathfrak{K}\)).}

The following definition is fundamental: \emph{A number \(\theta\) is called ``algebraic with respect to a field \(\mathfrak{K}\)'' if it is a root of an ``equation in \(\mathfrak{K}\).''} If this equation is reducible, its left side has at least one irreducible factor that vanishes at \(\theta\). Let this factor have degree \(n\) and give an equation for \(\theta\), irreducible in \(\mathfrak{K}\),
\[\EqKey{en-eq-1028-1}f(z)=z^n+a_1z^{n-1}+a_2z^{n-2}+\cdots+a_n=0\tag{1}\]
with leading coefficient \(1\). The last theorem shows \emph{that every number \(\theta\) algebraic with respect to \(\mathfrak{K}\) satisfies a uniquely determined equation of the form \Go{en-eq-1028-1}{(1)} irreducible in \(\mathfrak{K}\).} If the degree satisfies \(n=1\), then \(\theta\) is contained in \(\mathfrak{K}\). For \(n>1\) equation \Go{en-eq-1028-1}{(1)} has \(n\) distinct roots \(\theta\), \(\theta'\), \(\theta''\), \(\cdots\), \(\theta^{(n-1)}\), which are called \(n\) ``\emph{conjugate}'' numbers algebraic with respect to \(\mathfrak{K}\), and none of which is contained in \(\mathfrak{K}\). Otherwise \(f(z)\) would have a linear function in \(\mathfrak{K}\) as a divisor.

By the ``\emph{adjunction}'' of \(\theta\) to the field \(\mathfrak{K}\), we mean adding to the field \(\mathfrak{K}\) the number \(\theta\) and all numbers that can be calculated rationally from \(\theta\) and numbers of \(\mathfrak{K}\)\Fn{Of course, division by \(0\) remains excluded.}. This adjunction again gives a field, which we may denote by \((\mathfrak{K},\theta)\). The field \(\mathfrak{K}\) is clearly contained in \((\mathfrak{K},\theta)\) and is thus a ``\emph{divisor}'' of the field \((\mathfrak{K},\theta)\). If \(\theta\) is contained in \(\mathfrak{K}\), that is, if \(n=1\), then \((\mathfrak{K},\theta)\) is identical with the field \(\mathfrak{K}\), that is, \((\mathfrak{K},\theta)\) consists of all the numbers of \(\mathfrak{K}\) and only those numbers. If \(n>1\) and hence \(\theta\) is not contained in \(\mathfrak{K}\), then the adjunction extends the field \(\mathfrak{K}\). In this case \(\mathfrak{K}\) is a ``\emph{proper divisor}'' of \((\mathfrak{K},\theta)\).

Every number \(\zeta\) of the field \((\mathfrak{K},\theta)\) can be written in the form
\[\zeta=\frac{\psi(\theta)}{\varphi(\theta)},\tag{2}\]
where \(\varphi(z)\) and \(\psi(z)\) are functions in \(\mathfrak{K}\) and \(\varphi(\theta)\neq 0\). Thus the two functions \(f(z)\) and \(\varphi(z)\) are coprime. But it then follows by the theorem accompanying \Go{en-eq-1020-4}{(4)}, \Go{en-f-FR1-356}{p. 356}, that \(\psi(z)\) can be written in the form
\[\EqKey{en-eq-1030-3}\psi(z)=h(z)f(z)+g(z)\varphi(z)\tag{3}\]
\NFolio{FR1}{359}using two functions \(g(z)\), \(h(z)\) in \(\mathfrak{K}\), the first of which has degree less than the degree \(n\) of \(f(z)\). We therefore write
\[g(z)=c_0+c_1z+c_2z^2+\cdots+c_{n-1}z^{n-1}\tag{4}\]
where the \(c\) are numbers in \(\mathfrak{K}\). Now substituting \(z=\theta\) in \Go{en-eq-1030-3}{(3)} gives
\[\psi(\theta)=g(\theta)\cdot\varphi(\theta)\]
since \(f(\theta)=0\). We arrive at the following theorem: \emph{Every number \(\zeta\) of the field \((\mathfrak{K},\theta)\) can be written in the form}
\[\EqKey{en-eq-1030-5}\zeta=c_0+c_1\theta+c_2\theta^2+\cdots+c_{n-1}\theta^{n-1}\tag{5}\]
\emph{with numbers \(c\) from \(\mathfrak{K}\), and conversely every expression \Go{en-eq-1030-5}{(5)} is a number in \((\mathfrak{K},\theta)\). Moreover, the representation \Go{en-eq-1030-5}{(5)} of each number \(\zeta\) in \((\mathfrak{K},\theta)\) is uniquely determined.} For if, besides \Go{en-eq-1030-5}{(5)}, the same number \(\zeta\) also had the representation
\[\zeta=c_0'+c_1'\theta+c_2'\theta^2+\cdots+c_{n-1}'\theta^{n-1},\]
then by subtracting this equation from \Go{en-eq-1030-5}{(5)} we would find that \(\theta\) must be a root of the equation in \(\mathfrak{K}\) of degree at most \((n-1)\)
\[(c_{n-1}-c_{n-1}')z^{n-1}+(c_{n-2}-c_{n-2}')z^{n-2}+\cdots+(c_1-c_1')z+(c_0-c_0')=0.\]
It would therefore have to be satisfied by all \(n\) distinct roots of the irreducible equation \(f(z)=0\). But this is impossible unless \(c_0'=c_0\), \(c_1'=c_1\), \(\cdots\), \(c_{n-1}'=c_{n-1}\).

Now suppose the number \(\theta_1\) is algebraic with respect to the field \((\mathfrak{K},\theta)\) and satisfies the equation
\[h(z,\theta)=z^l+d_1(\theta)z^{l-1}+d_2(\theta)z^{l-2}+\cdots+d_l(\theta)=0\]
whose coefficients \(d(\theta)\), as numbers in the field \((\mathfrak{K},\theta)\), have the form \Go{en-eq-1030-5}{(5)}. Form the product
\[H(z)=h(z,\theta)\cdot h(z,\theta')\cdot h(z,\theta'')\cdots h(z,\theta^{(n-1)})\tag{6}\]
whose factors are found by substituting successively in \(h(z,\theta)\) the \(n\) numbers conjugate to \(\theta\), that is, the \(n\) roots of the irreducible equation \Go{en-eq-1028-1}{(1)}. As a function of \(\theta\), \(\theta'\), \(\cdots\), \(\theta^{(n-1)}\), \(H(z)\) is then a symmetric polynomial whose ``coefficients'' are functions in \(\mathfrak{K}\). By the fundamental theorem of symmetric functions (cf. \Go{en-f-FR1-107}{p. 107}) we can rewrite \(H(z)\) as a polynomial in the coefficients \(a_1\), \(a_2\), \(\cdots\), \(a_n\) of \Go{en-eq-1028-1}{(1)}. The coefficients of this function of the \(a\) are homogeneous linear combinations with integer coefficients of the ``functions in \(\mathfrak{K}\)'' just mentioned. Thus \(H(z)=0\) is an ``equation in \(\mathfrak{K}\),'' and since \(H(\theta_1)=0\), \(\theta_1\) is algebraic with respect to \(\mathfrak{K}\). \emph{If \(\theta\) is algebraic with respect to \(\mathfrak{K}\) and \(\theta_1\) is algebraic with respect to \((\mathfrak{K},\theta)\), then \(\theta_1\) is also algebraic with respect to \(\mathfrak{K}\).}

\NFolio{FR1}{360}\Head{\SecKey{3.4-s4}\HeadMark{3.4-h1032}{§ 4. Simultaneous Adjunction of Several Algebraic Numbers}§ 4. Simultaneous Adjunction of Several Algebraic Numbers.}
Let \(\theta_1\) and \(\theta_2\) be two distinct numbers algebraic with respect to \(\mathfrak{K}\) that satisfy the irreducible equations \(f_1(z)=0\), \(f_2(z)=0\) of degrees \(n_1\), \(n_2\) with leading coefficients \(1\). We do not exclude the possibility that these two equations are identical, in which case \(\theta_1\) and \(\theta_2\) are conjugate algebraic numbers with respect to \(\mathfrak{K}\). Since the coefficients of \(f_2(z)\) are contained in \(\mathfrak{K}\) and thus in \((\mathfrak{K},\theta_1)\), \(\theta_2\) is also algebraic with respect to \((\mathfrak{K},\theta_1)\). If \(\theta_2\) is already contained in \((\mathfrak{K},\theta_1)\), adjoining \(\theta_2\) to \((\mathfrak{K},\theta_1)\) does not extend this field. In that case the field obtained by adjoining \(\theta_2\) to \((\mathfrak{K},\theta_1)\), which we denote by \((\mathfrak{K},\theta_1,\theta_2)\), is already exhausted by its divisor \((\mathfrak{K},\theta_1)\). If \(\theta_2\) is not contained in \((\mathfrak{K},\theta_1)\), then \((\mathfrak{K},\theta_1)\) is a proper divisor of \((\mathfrak{K},\theta_1,\theta_2)\). In either case, the numbers of the field \((\mathfrak{K},\theta_1,\theta_2)\) can be written in the form
\[\EqKey{en-eq-1033-1}C_0+C_1\theta_2+C_2\theta_2^2+\cdots+C_{n_2-1}\theta_2^{n_2-1}\tag{1}\]
in terms of \(\theta_2\) with coefficients \(C\) in the field \((\mathfrak{K},\theta_1)\)\Fn{The representation \Go{en-eq-1033-1}{(1)} is uniquely determined for each number of the field \((\mathfrak{K},\theta_1,\theta_2)\) only if \(f_2(z)\) is also irreducible in the field \((\mathfrak{K},\theta_1)\). If this is not the case, then \(\theta_2\) satisfies an irreducible equation in \((\mathfrak{K},\theta_1)\) of degree \(n_2'<n_2\). For each number of \((\mathfrak{K},\theta_1,\theta_2)\) there is then a uniquely determined representation \Go{en-eq-1033-1}{(1)} of degree \((n_2'-1)\). The fact that the representation \Go{en-eq-1033-1}{(1)} of an individual number of \((\mathfrak{K},\theta_1,\theta_2)\) may fail to be unique does not affect the rest of the argument.}. Substituting for the \(C\) their representations \Go{en-eq-1030-5}{(5)}, \Go{en-f-FR1-359}{p. 359}, as numbers of the field \((\mathfrak{K},\theta_1)\), we find that representation \Go{en-eq-1033-1}{(1)} of the numbers of \((\mathfrak{K},\theta_1,\theta_2)\) takes the form
\[\EqKey{en-eq-1033-2}\sum_{\lambda,\mu}c_{\lambda\mu}\theta_1^\lambda\theta_2^\mu,\quad\lambda=0,1,\cdots,n_1-1,\quad\mu=0,1,\cdots,n_2-1\tag{2}\]
where the \(c_{\lambda\mu}\) are numbers in \(\mathfrak{K}\). Conversely, every expression \Go{en-eq-1033-2}{(2)} is a number in \((\mathfrak{K},\theta_1,\theta_2)\). We clearly arrive at the same field \((\mathfrak{K},\theta_1,\theta_2)\) if we first adjoin \(\theta_2\) to \(\mathfrak{K}\) and then adjoin the number \(\theta_1\) to \((\mathfrak{K},\theta_2)\). We can also think of \((\mathfrak{K},\theta_1,\theta_2)\) as arising from the simultaneous adjunction of \(\theta_1\) and \(\theta_2\) to \(\mathfrak{K}\). For a rational function of \(\theta_1\) and \(\theta_2\) with coefficients in \(\mathfrak{K}\) can be written both as a rational function of \(\theta_2\) with coefficients in \((\mathfrak{K},\theta_1)\) and as a rational function of \(\theta_1\) with coefficients in the field \((\mathfrak{K},\theta_2)\).

We first generalize this argument. Let \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_m\) be any \(m\) distinct numbers algebraic with respect to \(\mathfrak{K}\), satisfying the \(m\) irreducible equations \(f_1(z)=0\), \(f_2(z)=0\), \(\cdots\), \(f_m(z)=0\) with leading coefficients \(1\). The equations need by no means all be different. Some or even all of them may coincide, and in the latter case \(m\) is of course no greater than the degree of the equation. If \(n_1\), \(n_2\), \(\cdots\), \(n_m\) are the degrees of the equations, then \NFolio{FR1}{361}by adjoining the numbers \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_m\) to \(\mathfrak{K}\) we get a number field, denoted by \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_m)\), whose numbers \(\Theta\) can be written in the form
\[\EqKey{en-eq-1034-3}\Theta=\sum_{\lambda,\mu,\cdots}c_{\lambda\mu\nu\ldots}\theta_1^\lambda\theta_2^\mu\theta_3^\nu\cdots,\quad\lambda=0,1,\cdots,n_1-1,\quad\mu=0,1,\cdots,n_2-1,\cdots\tag{3}\]
with coefficients \(c\) in \(\mathfrak{K}\). Conversely, every such expression \Go{en-eq-1034-3}{(3)} is a number in \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_m)\). The proof follows simply by continuing the argument that gave the field \((\mathfrak{K},\theta_1,\theta_2)\) above, adding further numbers \(\theta_3\), \(\cdots\) one at a time.

We come now to a theorem fundamental to the development of Galois theory, which states the following fact: \emph{A field \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_m)\) obtained from \(\mathfrak{K}\) by adjoining numbers \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_m\), arbitrary in number and algebraic with respect to \(\mathfrak{K}\), can also be formed by adjoining a single number \(\eta\) algebraic with respect to \(\mathfrak{K}\) and expressible in the form}
\[\EqKey{en-eq-1035-4}\eta=\gamma_1\theta_1+\gamma_2\theta_2+\cdots+\gamma_m\theta_m\tag{4}\]
\emph{using integers \(\gamma_1\), \(\gamma_2\), \(\cdots\), \(\gamma_m\).}

To prove this theorem, let \(\eta\) first stand for the following homogeneous linear function of \(m\) independent variables \(z_1\), \(z_2\), \(\cdots\), \(z_m\).
\[\EqKey{en-eq-1036-5}\eta=z_1\theta_1+z_2\theta_2+z_3\theta_3+\cdots+z_m\theta_m.\tag{5}\]
Now \(\theta_1\) is one of \(n_1\) ``distinct'' conjugate numbers \(\theta_1\), \(\theta_1'\), \(\cdots\), \(\theta_1^{(n_1-1)}\), and likewise \(\theta_2\) is one of \(n_2\) distinct numbers \(\theta_2\), \(\theta_2'\), \(\cdots\), \(\theta_2^{(n_2-1)}\), and so on. In \Go{en-eq-1036-5}{(5)}, replace the coefficient \(\theta_1\) of \(z_1\) in turn by all \(n_1\) conjugate numbers \(\theta_1\), \(\theta_1'\), \(\cdots\), \(\theta_1^{(n_1-1)}\), and then for each of these \(n_1\) coefficients of \(z_1\) replace \(\theta_2\) by all the \(n_2\) conjugate numbers \(\theta_2\), \(\theta_2'\), \(\cdots\), \(\theta_2^{(n_2-1)}\). Continuing in this way, we get \(N=n_1\cdot n_2\cdots n_m\) functions \(\eta\), \(\eta'\), \(\eta''\), \(\cdots\), \(\eta^{(N-1)}\), no two of which are identical. Thus the \(\frac{1}{2}N(N-1)\) differences
\[\EqKey{en-eq-1036-6}\eta-\eta',\quad\eta-\eta'',\quad\cdots,\quad\eta-\eta^{(N-1)},\quad\eta'-\eta'',\quad\cdots,\quad\eta^{(N-2)}-\eta^{(N-1)}\tag{6}\]
give linear functions of the \(m\) variables \(z_1\), \(z_2\), \(\cdots\), \(z_m\), none of which vanish identically.

So by the theorem on \Go{en-f-FR1-96}{p. 96}, we can give the \(m\) arguments \(z\) integer values \(\gamma_1\), \(\gamma_2\), \(\cdots\), \(\gamma_m\) at which none of the \(\frac{1}{2}N(N-1)\) functions \Go{en-eq-1036-6}{(6)} vanishes. The values of the \(N\) functions \(\eta\), \(\eta'\), \(\cdots\), \(\eta^{(N-1)}\) corresponding to these \(\gamma\) are therefore all distinct. We now use \(\eta\), \(\eta'\), \(\cdots\), \(\eta^{(N-1)}\) specifically for these values and take the first as the number \(\eta\) already introduced in \Go{en-eq-1035-4}{(4)}.

Now from a variable \(Z\) and the \(N\) numbers \(\eta\), \(\eta'\), \(\cdots\), \(\eta^{(N-1)}\) just given, form the polynomial of degree \(N\)
\[F(Z)=(Z-\eta)(Z-\eta')(Z-\eta'')\cdots(Z-\eta^{(N-1)}),\]
which, arranged in descending powers of \(Z\), has the form
\[F(Z)=Z^N+A_1Z^{N-1}+A_2Z^{N-2}+\cdots+A_N.\tag{7}\]
\NFolio{FR1}{362}The coefficients \(A\), apart from sign, are the elementary symmetric functions of \(\eta\), \(\eta'\), \(\cdots\), \(\eta^{(N-1)}\). If we replace \(\eta\), \(\eta'\), \(\cdots\) by their expressions with integer coefficients in the \(\theta\), we find that the \(A\) are polynomials with integer coefficients in the roots of the \(m\) equations
\[f_1(z)=0,\quad f_2(z)=0,\quad\cdots,\quad f_m(z)=0,\]
and are symmetric in the roots of each of these equations\Fn{For example, in \(\theta_1\), \(\theta_1'\), \(\cdots\), \(\theta_1^{(n_1-1)}\) ``as roots of \(f_1(z)=0\).'' Keep this in mind in case equation \(f_1(z)=0\) should occur again among the further equations \(f_2(z)=0\), \(f_3(z)=0\), \(\cdots\).}. First take the \(A\) as symmetric functions of the \(n_1\) roots of \(f_1(z)=0\) and rewrite them as polynomials in the coefficients of that equation. By the theorem on \Go{en-f-FR1-107}{p. 107} the ``coefficients'' occurring in these polynomials are polynomials with integer coefficients in the roots of \(f_2(z)=0\), \(\cdots\), \(f_m(z)=0\), and are again symmetric in the roots of each of these equations. Repeating the same process for the roots of \(f_2(z)=0\) and so on, we finally get expressions for the \(A\) that are polynomials with integer coefficients in the coefficients of all the equations \(f_1(z)=0\), \(f_2(z)=0\), \(\cdots\), \(f_m(z)=0\), so that the \(A\) are numbers in \(\mathfrak{K}\). \emph{Thus \(F(Z)=0\) is an equation in \(\mathfrak{K}\) and \(\eta\) is a number algebraic with respect to \(\mathfrak{K}\). Moreover, for the derivative \(F'(Z)\) we have the inequality \(F'(\eta)\neq 0\), since the equation \(F(Z)=0\) has no multiple roots.}

Every number \(\Theta\) of the field \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_m)\) can now be written in the form \Go{en-eq-1034-3}{(3)}. By replacing \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_m\) in this representation by all \(N\) combinations of the roots of \(f_1(z)=0\), \(f_2(z)=0\), \(\cdots\), \(f_m(z)=0\), we get \(N\) numbers \(\Theta\), \(\Theta'\), \(\cdots\), \(\Theta^{(N-1)}\) uniquely assigned to the \(N\) numbers \(\eta\), \(\eta'\), \(\cdots\), \(\eta^{(N-1)}\). Now form the expression
\[\EqKey{en-eq-1039-8}\frac{F(Z)}{Z-\eta}\Theta+\frac{F(Z)}{Z-\eta'}\Theta'+\cdots+\frac{F(Z)}{Z-\eta^{(N-1)}}\Theta^{(N-1)}=H(Z)\tag{8}\]
and expand the left side in descending powers of \(Z\) to represent \(H(Z)\) in the form
\[H(Z)=B_1Z^{N-1}+B_2Z^{N-2}+\cdots+B_N\tag{9}\]
as a polynomial of degree \((N-1)\) in \(Z\). The coefficients \(B\) are symmetric polynomials in the roots of each of the \(m\) equations \(f_1(z)=0\), \(f_2(z)=0\), \(\cdots\), \(f_m(z)=0\), with coefficients in \(\mathfrak{K}\). By the theorem on \Go{en-f-FR1-107}{p. 107} we conclude, as just above, that \(H(Z)\) is a function in \(\mathfrak{K}\).

Substituting \(Z=\eta\) in \Go{en-eq-1039-8}{(8)} gives
\[\EqKey{en-xq-362-10}\Theta=\frac{H(\eta)}{F'(\eta)}\tag{10}\]
where for the denominator we have \(F'(\eta)\neq 0\), as noted above. So every number \(\Theta\) of the field \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_m)\) is contained in the field \((\mathfrak{K},\eta)\). On the other hand, \(\eta\), and hence every number of the field \((\mathfrak{K},\eta)\), is also contained in the \NFolio{FR1}{363}field \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_m)\). Thus these two fields are equal, since they are the same system of numbers, and this proves the theorem.

Incidentally, we can also construct the field \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_m)\) so that \(\theta_2\) is algebraic with respect to \((\mathfrak{K},\theta_1)\), \(\theta_3\) is algebraic with respect to \((\mathfrak{K},\theta_1,\theta_2)\), \(\theta_4\) is algebraic with respect to \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \theta_3)\), and so on. For by the last theorem of \Go{en-3.4-s3}{§ 3}, \Go{en-f-FR1-359}{p. 359}, \(\theta_2\) is then also algebraic with respect to \(\mathfrak{K}\). Likewise, since we can write \((\mathfrak{K},\theta_1,\theta_2)\) as a field \((\mathfrak{K},\eta_1)\), \(\theta_3\) is also algebraic with respect to \(\mathfrak{K}\) by that theorem. We can reason in the same way to show that \(\theta_4\), \(\theta_5\), \(\cdots\) are also algebraic with respect to \(\mathfrak{K}\). \emph{The field \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_m)\) obtained in this way by successive adjunctions can also be formed as a field \((\mathfrak{K},\eta)\) by a single adjunction.}

\Head{\SecKey{3.4-s5}\HeadMark{3.4-h1042}{§ 5. Primitive and Imprimitive Numbers of a Field (K,θ)}§ 5. Primitive and Imprimitive Numbers of a Field \((\mathfrak{K},\theta)\).}
Let the number \(\theta\) algebraic with respect to \(\mathfrak{K}\) satisfy the equation of degree \(n\) irreducible in \(\mathfrak{K}\)
\[\EqKey{en-eq-1043-1}f(z)=z^n+a_1z^{n-1}+a_2z^{n-2}+\cdots+a_n=0.\tag{1}\]
Accordingly, let \((\mathfrak{K},\theta)\) henceforth be called an ``\emph{algebraic field of degree \(n\) with respect to \(\mathfrak{K}\)}.'' If \(n=1\), then \((\mathfrak{K},\theta)=\mathfrak{K}\), that is, the fields \((\mathfrak{K},\theta)\) and \(\mathfrak{K}\) represent the same system of numbers. If \(n>1\), then \(\theta\) is not contained in \(\mathfrak{K}\), and so \((\mathfrak{K},\theta)\) contains the field \(\mathfrak{K}\) without being exhausted by it. In general, if \(\mathfrak{K}\) is contained in \(\mathfrak{K}'\), we agreed to call \(\mathfrak{K}\) a ``divisor'' of \(\mathfrak{K}'\), and a proper divisor when \(\mathfrak{K}'\) is not exhausted by \(\mathfrak{K}\). We may express this relation symbolically by \(\mathfrak{K}\leqq\mathfrak{K}'\) or \(\mathfrak{K}'\geqq\mathfrak{K}\), where the inequality signs apply when we are dealing with a proper divisor. Thus for \(n>1\) we have \(\mathfrak{K}<(\mathfrak{K},\theta)\).

Let the \(n\) distinct roots of \Go{en-eq-1043-1}{(1)} be denoted from now on by \(\theta=\theta_1\), \(\theta_2\), \(\theta_3\), \(\cdots\), \(\theta_n\). By \Go{en-f-FR1-358}{p. 358}, they are called \(n\) ``conjugate'' numbers algebraic with respect to \(\mathfrak{K}\). Correspondingly, the fields \((\mathfrak{K},\theta)=(\mathfrak{K},\theta_1)\), \((\mathfrak{K},\theta_2)\), \(\cdots\), \((\mathfrak{K},\theta_n)\) are called \(n\) ``\emph{conjugate}'' \emph{fields algebraic with respect to \(\mathfrak{K}\)}. By \Go{en-f-FR1-359}{p. 359} each number \(\zeta\) of \((\mathfrak{K},\theta)\) can be written in one and only one way in the form
\[\zeta=c_0+c_1\theta+c_2\theta^2+\cdots+c_{n-1}\theta^{n-1}\tag{2}\]
using numbers \(c\) in \(\mathfrak{K}\). If, with the same \(c\), we put
\[\zeta_i=c_0+c_1\theta_i+c_2\theta_i^2+\cdots+c_{n-1}\theta_i^{n-1},\quad i=1,2,\cdots,n\tag{3}\]
then all the numbers of the \(n\) conjugate fields \((\mathfrak{K},\theta_i)\) are uniquely matched with one another. We again call such a system of corresponding numbers \(\zeta=\zeta_1\), \(\zeta_2\), \(\zeta_3\), \(\cdots\), \(\zeta_n\) a system of ``\emph{conjugate}'' numbers.

In the variable \(w\) form the equation of degree \(n\)
\[g(w)=(w-\zeta_1)(w-\zeta_2)\cdots(w-\zeta_n)\tag{4}\]
\NFolio{FR1}{364}which, arranged in descending powers of \(w\), has the form
\[\EqKey{en-eq-1045-5}g(w)=w^n+b_1w^{n-1}+b_2w^{n-2}+\cdots+b_n=0.\tag{5}\]
By the theorem on symmetric functions on \Go{en-f-FR1-107}{p. 107}, the coefficients \(b\) are numbers in \(\mathfrak{K}\), so \(g(w)=0\) is an equation in \(\mathfrak{K}\). At the same time, by \Go{en-f-FR1-164}{p. 164}, we recognize it as a \emph{Tschirnhaus resolvent} of equation \Go{en-eq-1043-1}{(1)}, obtained from \Go{en-eq-1043-1}{(1)} by the Tschirnhaus transformation
\[\EqKey{en-eq-1045-6}w=c_0+c_1z+c_2z^2+\cdots+c_{n-1}z^{n-1}.\tag{6}\]
Conversely, it is clear \emph{that every Tschirnhaus transformation \Go{en-eq-1045-6}{(6)} with coefficients \(c\) in \(\mathfrak{K}\) gives a resolvent \Go{en-eq-1045-5}{(5)} of equation \Go{en-eq-1043-1}{(1)} whose roots are \(n\) conjugate numbers of the fields \((\mathfrak{K},\theta_i)\).}

Decompose the function \(g(w)\) into its factors irreducible in \(\mathfrak{K}\)
\[g(w)=h_1(w)\cdot h_2(w)\cdots h_\mu(w)\tag{7}\]
and give them leading coefficients \(1\) so that they are uniquely determined. Any one of the factors gives an equation \(h(w)=0\) in \(\mathfrak{K}\) satisfied by at least one number \(\zeta_i\). The corresponding number \(\theta_i\) then satisfies the equation in \(\mathfrak{K}\)
\[\EqKey{en-eq-1046-8}h(c_0+c_1z+c_2z^2+\cdots+c_{n-1}z^{n-1})=0\tag{8}\]
which accordingly has the solution \(\theta_i\) in common with the irreducible equation \Go{en-eq-1043-1}{(1)}. So by a theorem on \Go{en-f-FR1-358}{p. 358} equation \Go{en-eq-1046-8}{(8)} is also satisfied by the other \((n-1)\) numbers \(\theta\), and thus the equation \(h(w)=0\) is satisfied by all the \emph{distinct} numbers among the \(n\) numbers \(\zeta_1\), \(\zeta_2\), \(\cdots\), \(\zeta_n\), each just once (because \(h(w)=0\) is irreducible). The equation \(h(w)=0\) cannot have any further roots because its left side is a divisor of \(g(w)\). This argument applies to each of the \(\mu\) factors \(h(w)\). \emph{The left side of the Tschirnhaus resolvent \(g(w)=0\) is the \(\mu\)th power of a function \(h(w)\) that is irreducible in \(\mathfrak{K}\) and has degree \(\nu\), where \(\mu\cdot\nu=n\) holds. The \(n\) conjugate numbers \(\zeta_1\), \(\zeta_2\), \(\cdots\), \(\zeta_n\) are equal in groups of \(\mu\) and thus represent only \(\nu\) distinct numbers, which are the solutions of the equation \(h(w)=0\) irreducible in \(\mathfrak{K}\).}

We now distinguish the two cases \(\mu=1\) and \(\mu>1\) by introducing the following terminology: \emph{A number \(\zeta\) in \((\mathfrak{K},\theta)\) is to be called a ``primitive number'' of this field if the \(n\) conjugate numbers \(\zeta_1=\zeta\), \(\zeta_2\), \(\zeta_3\), \(\cdots\), \(\zeta_n\) are all distinct. Otherwise \(\zeta\) is called ``imprimitive''}\Fn{Here \(n>1\), since for \(n=1\) the distinction between primitive and imprimitive numbers loses its meaning.}. It is easy to show that there are infinitely many primitive numbers in \((\mathfrak{K},\theta)\). For with \(n\) independent variables \(z\) form the \(n\) functions
\[\psi_i=z_0+z_1\theta_i+z_2\theta_i^2+\cdots+z_{n-1}\theta_i^{n-1},\quad i=1,2,\cdots,n.\]
No two of these \(n\) functions are identical, because they all have different coefficients \(\theta_i\) in their terms with \(z_1\). Thus none of the \(\frac{1}{2}n(n-1)\) functions \((\psi_1-\psi_2)\), \((\psi_1-\psi_3)\), \(\cdots\), \((\psi_{n-1}-\psi_n)\) vanishes identically. \NFolio{FR1}{365}So by the arguments on \Go{en-f-FR1-361}{pp. 361} ff., we can in infinitely many ways substitute for the \(z\) a system of rational integers \(\gamma_0\), \(\gamma_1\), \(\cdots\), \(\gamma_{n-1}\) for which none of the function values \((\psi_1-\psi_2)\), \((\psi_1-\psi_3)\), \(\cdots\), \((\psi_{n-1}-\psi_n)\) equals \(0\). Each such system \(\gamma_0\), \(\gamma_1\), \(\cdots\), \(\gamma_{n-1}\) then gives a primitive number
\[\EqKey{en-eq-1047-9}\zeta=\gamma_0+\gamma_1\theta+\gamma_2\theta^2+\cdots+\gamma_{n-1}\theta^{n-1}.\tag{9}\]
\emph{Thus we can already form infinitely many primitive numbers \Go{en-eq-1047-9}{(9)} of the field \((\mathfrak{K},\theta)\) using rational integers \(\gamma\).}

Let \(\zeta\) now be any primitive number of \((\mathfrak{K},\theta)\) and \(g(w)=0\) the corresponding resolvent of degree \(n\) irreducible in \(\mathfrak{K}\), so that \(g'(\zeta)\neq 0\). Denote the numbers conjugate to \(\zeta\) as before by \(\zeta_1=\zeta\), \(\zeta_2\), \(\zeta_3\), \(\cdots\), \(\zeta_n\). Further, let \(\eta\) be an arbitrary number in \((\mathfrak{K},\theta)\), and let \(\eta_1=\eta\), \(\eta_2\), \(\eta_3\), \(\cdots\), \(\eta_n\) be the numbers conjugate to \(\eta\). Just as on \Go{en-f-FR1-362}{p. 362}, we then recognize in the expression
\[\frac{g(w)}{w-\zeta_1}\eta_1+\frac{g(w)}{w-\zeta_2}\eta_2+\cdots+\frac{g(w)}{w-\zeta_n}\eta_n=H(w)\tag{10}\]
a function \(H(w)\) of degree \((n-1)\) in \(\mathfrak{K}\). Substituting \(w=\zeta_1=\zeta\) in particular gives
\[\EqKey{en-xq-365-11}\eta=\frac{H(\zeta)}{g'(\zeta)}\tag{11}\]
where the denominator does not vanish. Thus every number \(\eta\) in \((\mathfrak{K},\theta)\) is contained in the field \((\mathfrak{K},\zeta)\). On the other hand, since \(\zeta\) and hence every number in \((\mathfrak{K},\zeta)\) occurs in \((\mathfrak{K},\theta)\), we have \((\mathfrak{K},\zeta)=(\mathfrak{K},\theta)\). \emph{Adjoining any primitive number \(\zeta\) of \((\mathfrak{K},\theta)\) to the field \(\mathfrak{K}\) always gives the whole field \((\mathfrak{K},\theta)\).}

An imprimitive number \(\zeta\) of the field, on the other hand, satisfies an equation \(h(w)=0\) of degree \(\nu<n\) irreducible in \(\mathfrak{K}\). Now \((\mathfrak{K},\zeta)\) is a field algebraic with respect to \(\mathfrak{K}\) of degree \(\nu\), all of whose numbers are roots of irreducible equations in \(\mathfrak{K}\) with degrees \(\leqq\nu\). Thus no primitive number of \((\mathfrak{K},\theta)\) occurs in \((\mathfrak{K},\zeta)\). \emph{If \(\zeta\) is an imprimitive number of the field \((\mathfrak{K},\theta)\), then \((\mathfrak{K},\zeta)<(\mathfrak{K},\theta)\), that is, \((\mathfrak{K},\zeta)\) is only a proper divisor of \((\mathfrak{K},\theta)\).}

The numbers of \(\mathfrak{K}\) are imprimitive numbers of \((\mathfrak{K},\theta)\). If all the other numbers in \((\mathfrak{K},\theta)\) are primitive, then the field \((\mathfrak{K},\theta)\) is called a ``\emph{primitive field}.'' Otherwise it is called ``\emph{imprimitive}.'' If \((\mathfrak{K},\theta)\) is imprimitive and \(\zeta\) is an imprimitive number of \((\mathfrak{K},\theta)\) not yet contained in \(\mathfrak{K}\), then \(\mathfrak{K}<(\mathfrak{K},\zeta)<(\mathfrak{K},\theta)\). We have the following theorem: \emph{If \(\mathfrak{K}'\) is a field satisfying \(\mathfrak{K}<\mathfrak{K}'<(\mathfrak{K},\theta)\), so that it contains \(\mathfrak{K}\) as a proper divisor and is itself contained in \((\mathfrak{K},\theta)\) as a proper divisor, then \((\mathfrak{K},\theta)\) is imprimitive, and \(\mathfrak{K}'\) can be obtained in the form \((\mathfrak{K},\zeta)\) by adjoining to \(\mathfrak{K}\) an imprimitive number \(\zeta\) of \((\mathfrak{K},\theta)\) not already contained in \(\mathfrak{K}\).} It follows immediately that \((\mathfrak{K},\theta)\) is imprimitive in this case. For if \(\zeta_1\) is a number of \(\mathfrak{K}'\) not already contained in \(\mathfrak{K}\), then \(\mathfrak{K}<(\mathfrak{K},\zeta_1)\leqq\mathfrak{K}'<(\mathfrak{K},\theta)\). If \((\mathfrak{K},\zeta_1)=\mathfrak{K}'\), the theorem is proved. But if \((\mathfrak{K},\zeta_1)<\mathfrak{K}'\), let \NFolio{FR1}{366}\((\mathfrak{K},\zeta_1)\), as a field algebraic with respect to \(\mathfrak{K}\), have degree \(\nu_1\) satisfying the inequality \(1<\nu_1<n\). If \(\zeta_2'\) is a number of \(\mathfrak{K}'\) not already contained in \((\mathfrak{K},\zeta_1)\), then \((\mathfrak{K},\penalty300 \zeta_1)<(\mathfrak{K},\penalty300 \zeta_1,\penalty300 \zeta_2')\leqq\mathfrak{K}'\). But by \Go{en-f-FR1-361}{p. 361}, \((\mathfrak{K},\zeta_1,\zeta_2')\) can also be formed as a field \((\mathfrak{K},\zeta_2)\) by adjoining a single number \(\zeta_2\) from \(\mathfrak{K}'\). Let its degree as a field algebraic with respect to \(\mathfrak{K}\) be \(\nu_2\). It follows from \((\mathfrak{K},\zeta_1)<(\mathfrak{K},\zeta_2)\) that \(\zeta_1\) is an imprimitive number of \((\mathfrak{K},\zeta_2)\), and so we have \(\nu_1<\nu_2\). On the other hand, \(\nu_2<n\) because \((\mathfrak{K},\zeta_2)<(\mathfrak{K},\theta)\). If we should still have \((\mathfrak{K},\zeta_2)<\mathfrak{K}'\), then by repeating the same argument we get a field \((\mathfrak{K},\zeta_3)\) satisfying the condition \((\mathfrak{K},\zeta_3)\leqq\mathfrak{K}'\) and whose degree \(\nu_3\) with respect to \(\mathfrak{K}\) satisfies the inequality \(\nu_2<\nu_3<n\). Continuing this argument, if necessary, must lead after a finite number of steps to a number \(\zeta_k=\zeta\) that gives \((\mathfrak{K},\zeta)=\mathfrak{K}'\). For the degrees \(\nu_1\), \(\nu_2\), \(\nu_3\), \(\cdots\) form an increasing sequence of positive integers, all \(<n\). This proves the theorem.

We mention a few simple consequences: \emph{A field \((\mathfrak{K},\theta)\) algebraic with respect to \(\mathfrak{K}\) is primitive if its degree \(n\) is a prime number.} For the decomposition \(n=\mu\cdot\nu\) occurring in the second theorem above now gives either \(n=1\cdot n\) or \(n=n\cdot 1\). Further, for any \(n\) we have the following theorem: \emph{A field \(\mathfrak{K}'\) satisfying the condition}
\[\mathfrak{K}<\mathfrak{K}'\leqq(\mathfrak{K},\theta)\tag{12}\]
\emph{and algebraic of degree \(n\) with respect to \(\mathfrak{K}\) is necessarily equal to \((\mathfrak{K},\theta)\).} For if, as above, we write \(\mathfrak{K}'\) as a field \((\mathfrak{K},\zeta)\), then \(\zeta\) satisfies an irreducible equation of degree \(n\) in \(\mathfrak{K}\) and is therefore a primitive number of \((\mathfrak{K},\theta)\), so that \(\mathfrak{K}'=(\mathfrak{K},\zeta)=(\mathfrak{K},\theta)\).

\Head{\SecKey{3.4-s6}\HeadMark{3.4-h1052}{§ 6. Galois Number Fields and Galois Resolvents}§ 6. Galois Number Fields and Galois Resolvents.}
Suppose we are given, as before, \(n\) conjugate fields \((\mathfrak{K},\theta)=(\mathfrak{K},\theta_1)\), \((\mathfrak{K},\theta_2)\), \(\cdots\), \((\mathfrak{K},\theta_n)\) algebraic with respect to \(\mathfrak{K}\), where \(\theta\) is a root of equation \Go{en-eq-1043-1}{(1)}, \Go{en-f-FR1-363}{p. 363}, which is irreducible in \(\mathfrak{K}\). The fact that the \(n\) numbers \(\theta\) are distinct by no means implies that the \(n\) conjugate fields are distinct. If, for example, the number \(\theta_i\) is contained in \((\mathfrak{K},\theta)\), then there is an equation
\[\EqKey{en-eq-1053-1}\theta_i=c_{i0}+c_{i1}\theta+c_{i2}\theta^2+\cdots+c_{i,n-1}\theta^{n-1}\tag{1}\]
where the \(c\), here and in the calculations immediately following, are always numbers in \(\mathfrak{K}\). Conversely, if such an equation \Go{en-eq-1053-1}{(1)} holds, then \(\theta_i\) is contained in \((\mathfrak{K},\theta)\). Thus \((\mathfrak{K},\theta_i)\leqq(\mathfrak{K},\theta)\), and by the last theorem of \Go{en-3.4-s5}{§ 5} we have equality here, since \((\mathfrak{K},\theta_i)\) has degree \(n\) with respect to \(\mathfrak{K}\). Thus conversely \(\theta\) also admits a representation of the form \Go{en-eq-1053-1}{(1)} in \(\theta_i\).

We now give the following fundamental definition: \emph{The field \((\mathfrak{K},\theta)\) of degree \(n\) is to be called a ``Galois number field'' or ``normal field'' with respect to \(\mathfrak{K}\) if it is equal to all its conjugate fields.} The qualification ``with respect to \(\mathfrak{K}\)'' may also be left out if there is no doubt about \NFolio{FR1}{367}the number field \(\mathfrak{K}\). A necessary and sufficient test for a normal field is that \(n\) equations \Go{en-eq-1053-1}{(1)} hold for all indices \(i=1,\penalty300 2,\penalty300 \cdots,\penalty300 n\). The first equation is of course \(\theta_1=\theta\). In general, in a normal field \((\mathfrak{K},\theta)\) every \(\theta_i\) can be represented in terms of every \(\theta_k\) in the form \Go{en-eq-1053-1}{(1)}. It goes without saying \emph{that a normal field contains, along with each of its numbers \(\zeta\), every number conjugate to \(\zeta\).}

It is now very easy, by adjunction, to extend an arbitrary field \((\mathfrak{K},\theta)\) of degree \(n\) to a Galois number field with respect to \(\mathfrak{K}\). Such a field would have to contain, along with \(\theta\), all the conjugate numbers \(\theta_1=\theta\), \(\theta_2\), \(\theta_3\), \(\cdots\), \(\theta_n\) at once, and so it would have \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) as a divisor. But we have the following theorem: \emph{The field \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) obtained by simultaneously adjoining the \(n\) conjugate numbers \(\theta_1=\theta\), \(\theta_2\), \(\theta_3\), \(\cdots\), \(\theta_n\) is itself a Galois number field with respect to \(\mathfrak{K}\) and can thus be called the ``smallest'' Galois number field containing the divisor \((\mathfrak{K},\theta)\).} For by \Go{en-f-FR1-361}{p. 361} the field \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) can also be formed as a field \((\mathfrak{K},\eta)\) by adjoining a single number
\[\eta=\gamma_1\theta_1+\gamma_2\theta_2+\cdots+\gamma_n\theta_n\tag{2}\]
with rational integer coefficients \(\gamma\)\Fn{The argument there assumes that the \(n\) numbers \(\theta_i\) are distinct. But the equations \(f_i(z)=0\) of which the \(\theta_i\) are solutions need not all be distinct. As we pointed out there, they may even all be the same, which is the case here.}. The number \(\eta\) satisfies an equation in \(\mathfrak{K}\) of degree \(N=n^n\), all of whose roots are included in the form
\[\EqKey{en-eq-1055-3}\gamma_1\theta_i+\gamma_2\theta_k+\cdots+\gamma_n\theta_l.\tag{3}\]
Let the uniquely determined irreducible component of this equation with \(\eta\) as a root now be denoted by \(F(Z)=0\) and have degree \(m\)\Fn{For definiteness, give \(F(Z)\) leading coefficient \(1\).}. Since all the roots of this equation are of the form \Go{en-eq-1055-3}{(3)}, they are contained in \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\), so that all numbers conjugate to \(\eta\) again belong to the field \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)=(\mathfrak{K},\penalty300 \eta)\). Thus this field is indeed a normal field with respect to \(\mathfrak{K}\).

The hypotheses of the last theorem allow a substantial extension. To apply the theorem on \Go{en-f-FR1-361}{p. 361}, we must assume that \(\theta_1=\theta\), \(\theta_2\), \(\theta_3\), \(\cdots\), \(\theta_n\) are all distinct. They may be all the solutions of a number of ``distinct'' equations irreducible in \(\mathfrak{K}\), or, which amounts to the same thing, all the solutions of an equation \(f(z)=0\) of degree \(n\) \emph{reducible} in \(\mathfrak{K}\). The only essential point is that the equation have no multiple roots, so that \(f'(z)\) vanishes at none of the \(\theta\). The proof that \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)=(\mathfrak{K},\penalty300 \eta)\) is a normal field in this case too proceeds exactly as before. The equation \(F(Z)=0\) of degree \(m\) formed for \(\eta\) is again irreducible in \(\mathfrak{K}\). \emph{If \(f(z)=0\) is a reducible or} \NFolio{FR1}{368}\emph{irreducible equation of degree \(n\) in \(\mathfrak{K}\) with \(n\) distinct solutions \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\), then \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)=(\mathfrak{K},\penalty300 \eta)\) is the ``smallest'' Galois number field with respect to \(\mathfrak{K}\) containing at least one root of each irreducible component of \(f(z)=0\)}\Fn{Of course it also contains the other roots of each irreducible component.}. \emph{Here \(\eta\) is the root of an equation \(F(Z)=0\) of degree \(m\) irreducible in \(\mathfrak{K}\).}

If we now denote the numbers of the Galois number field \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) generally by \(\eta\), each of them can be represented as a rational function
\[\EqKey{en-eq-1057-4}\eta=R(\theta_1,\theta_2,\cdots,\theta_n)\tag{4}\]
of the \(\theta\) with coefficients in \(\mathfrak{K}\), and every such expression \Go{en-eq-1057-4}{(4)} gives a number in the Galois number field. Every \emph{primitive} number \(\eta\) in this field satisfies an equation of degree \(m\) \emph{irreducible} in \(\mathfrak{K}\), which we again denote by
\[\EqKey{en-eq-1057-5}F(Z)=0\tag{5}\]
and call a ``\emph{Galois resolvent}'' of the equation \(f(z)=0\), whether that equation is reducible or irreducible in \(\mathfrak{K}\). If we consider the field \((\mathfrak{K},\eta)\) independently of \((\mathfrak{K},\theta)\) and of the equation \(f(z)=0\), as a ``\emph{normal field}'' formed by adjoining \(\eta\) to \(\mathfrak{K}\), it seems more appropriate to call equation \Go{en-eq-1057-5}{(5)} a ``\emph{normal equation}.'' Then by the definitions at the beginning of the section we have the following theorem: \emph{An irreducible equation of degree \(m\) in \(\mathfrak{K}\) is characterized as a ``normal equation'' by the fact that each solution \(\eta_i\) can be written in terms of any one of them, \(\eta_k\), in the form}
\[\eta_i=c_{i0}^{(k)}+c_{i1}^{(k)}\eta_k+c_{i2}^{(k)}\eta_k^2+\cdots+c_{i,m-1}^{(k)}\eta_k^{m-1}\tag{6}\]
\emph{with coefficients \(c\) in \(\mathfrak{K}\).} Since all the numbers \(\eta_2\), \(\eta_3\), \(\cdots\), \(\eta_m\) are contained in \((\mathfrak{K},\eta_1)\) and hence \((\mathfrak{K},\penalty300 \eta_1,\penalty300 \eta_2,\penalty300 \cdots,\penalty300 \eta_m)=(\mathfrak{K},\penalty300 \eta_1)\), we can also say \emph{that a normal equation is characterized by being its own Galois resolvent.}

The significance of the Galois resolvent can be seen as follows. Given any number field \(\mathfrak{K}\), we call the numbers of this field ``\emph{rationally known}'' quantities. If we are to solve an equation \(f(z)=0\), the coefficients of this equation at any rate count as ``rationally known'' at the outset, and with them all numbers expressible as rational expressions in these coefficients with rational numbers as coefficients. We reserve the choice of taking as the field \(\mathfrak{K}\) for our investigation either the field of these numbers or a larger field obtained from it by adjoining further suitably chosen numbers. Now if an equation \(f(z)=0\) of degree \(n>1\) is irreducible in \(\mathfrak{K}\), or if \(f(z)\) at least cannot be split entirely into ``linear factors in \(\mathfrak{K}\),'' then the roots of this equation are not yet, or at least are not yet all, among the ``rationally known'' quantities. But we have the following theorem: \emph{If we have found a single root \(\eta\) of a Galois} \NFolio{FR1}{369}\emph{resolvent \Go{en-eq-1057-5}{(5)} of \(f(z)=0\) and have extended the field \(\mathfrak{K}\) by adjoining \(\eta\) to form the field \((\mathfrak{K},\eta)\), then all the other roots of the Galois resolvent, as well as all the roots of the equation \(f(z)=0\) itself, are rationally known quantities.}

\Head{\SecKey{3.4-s7}\HeadMark{3.4-h1059}{§ 7. The Group of Transformations of a Normal Field into Itself}§ 7. The Group of Transformations of a Normal Field into Itself.}
Let a Galois number field with respect to \(\mathfrak{K}\) contain, as just above, a primitive number \(\eta\) satisfying the normal equation \(F(Z)=0\) irreducible in \(\mathfrak{K}\). Every number \(\zeta\) in \((\mathfrak{K},\eta)\) can be represented in one and only one way in the form
\[\EqKey{en-eq-1060-1}\zeta=c_0+c_1\eta+c_2\eta^2+\cdots+c_{m-1}\eta^{m-1}\tag{1}\]
using numbers \(c\) in \(\mathfrak{K}\), if, as before, \(m\) is the degree of the equation \(F(Z)=0\) and thus of the field \((\mathfrak{K},\eta)\). We again denote the numbers conjugate to \(\zeta\) by \(\zeta_1=\zeta\), \(\zeta_2\), \(\zeta_3\), \(\cdots\), \(\zeta_m\). They are all distinct if \(\zeta\) is primitive. Otherwise they are equal in groups of \(\mu\) and give only \(\nu\) distinct numbers \(\zeta_1=\zeta\), \(\zeta_2\), \(\cdots\), \(\zeta_\nu\), where \(\mu\) is a divisor of \(m\) different from \(1\) and \(m=\mu\cdot\nu\) holds. If we include the case \(\mu=1\), \(\nu=m\), we can in general denote a system of conjugate numbers of the normal field by \(\zeta_1\), \(\zeta_2\), \(\cdots\), \(\zeta_\nu\).

Now in expression \Go{en-eq-1060-1}{(1)} for any number \(\zeta\) of \((\mathfrak{K},\eta)\), replace the number \(\eta=\eta_1\) by an arbitrary \(\eta_\alpha\) from the list of \(m\) conjugate numbers \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_m\), all of which are contained in \((\mathfrak{K},\eta)\). This takes the number \(\zeta\) to a number conjugate to it. No two distinct numbers \(\zeta\) and
\[\zeta'=c_0'+c_1'\eta+c_2'\eta^2+\cdots+c_{m-1}'\eta^{m-1}\]
can be taken to one and the same number. Otherwise we would have
\[\begin{aligned}&(c_{m-1}-c_{m-1}')\eta_\alpha^{m-1}+(c_{m-2}-c_{m-2}')\eta_\alpha^{m-2}+\cdots\\&\quad+(c_1-c_1')\eta_\alpha+(c_0-c_0')=0,\end{aligned}\]
so that from the irreducibility of the equation \(F(Z)=0\), we would get the equations \(c_0'=c_0\), \(c_1'=c_1\), \(\cdots\), \(c_{m-1}'=c_{m-1}\) and hence, contrary to our assumption, \(\zeta'=\zeta\). \emph{Replacing \(\eta\) by \(\eta_\alpha\) thus effects a definite ``permutation'' of the conjugate numbers \(\zeta_1\), \(\zeta_2\), \(\cdots\), \(\zeta_\nu\) in each individual system.} These \(\nu\) conjugate numbers are all contained in the normal field \((\mathfrak{K},\eta)\). Replacing \(\eta\) by \(\eta_\alpha\) thus rearranges the numbers of \((\mathfrak{K},\eta)\) so that each system of conjugate numbers goes into itself. We call this rearrangement a ``\emph{transformation of the normal field into itself}'' and denote it by \(S_{\alpha-1}\). Accordingly, \(S_0\) denotes the ``\emph{identity transformation},'' under which \(\eta_1\) goes to \(\eta_1\) and thus every number \(\zeta\) goes to itself. In a moment we will define a group with \(S_0\) as its ``identity element.'' \emph{In all there are \(m\) such transformations \(S_0\), \(S_1\), \(S_2\), \(\cdots\), \(S_{m-1}\) of the normal field into itself.} We get them by replacing \(\eta_1\) in turn by \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_m\). To represent \NFolio{FR1}{370}these transformations, it is enough to use a single system of conjugate primitive numbers, for instance \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_m\). Each transformation \(S_{\alpha-1}\) of the normal field into itself then corresponds to a permutation of the \(m\) numbers \(\eta_1\), \(\eta_2\), \(\eta_3\), \(\cdots\), \(\eta_m\). We also denote this permutation by \(S_{\alpha-1}\) and write it as
\[\EqKey{en-eq-1061-2}S_{\alpha-1}=\begin{pmatrix}\eta_1, & \eta_2, & \cdots, & \eta_m \\ \eta_{\alpha_1}, & \eta_{\alpha_2}, & \cdots, & \eta_{\alpha_m}\end{pmatrix}.\tag{2}\]
For uniformity of notation we write \(\eta_{\alpha_1}\) for \(\eta_\alpha\).

First we must pause to consider an important property of the transformations \(S\) that rests on the irreducibility of equation \(F(Z)=0\). Let
\[R_1(z)=\frac{h_1(z)}{g_1(z)},\quad R_2(z)=\frac{h_2(z)}{g_2(z)}\]
be any two rational functions of a variable \(z\) with coefficients in \(\mathfrak{K}\). In each quotient we may assume that the two functions \(h(z)\), \(g(z)\) are coprime, since if they initially have a greatest common divisor, it would itself be a function in \(\mathfrak{K}\) and could be canceled. We then have the following theorem: \emph{If the functions \(R_1(z)\) and \(R_2(z)\) have two equal finite values \(R_1(\eta)=R_2(\eta)\) for \(z=\eta=\eta_1\), then they have equal finite values for ``each'' of the \(m\) conjugate numbers \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_m\).}
\[\EqKey{en-eq-1062-3}R_1(\eta_\alpha)=R_2(\eta_\alpha),\quad\alpha=1,2,\cdots,m.\tag{3}\]

By assumption, we have the three conditions
\[\EqKey{en-eq-1063-4}g_1(\eta)\neq 0,\quad g_2(\eta)\neq 0,\quad g_1(\eta)h_2(\eta)-g_2(\eta)h_1(\eta)=0\tag{4}\]
with three functions in \(\mathfrak{K}\) on the left. The first two conditions hold because \(g(z)\) and \(h(z)\) in each quotient \(R(z)\) are coprime and therefore do not vanish simultaneously for any value of \(z\). So if \(g(\eta)=0\), the value \(R(\eta)\) could not be finite. Now by the second theorem stated in \Go{en-3.4-s3}{§ 3} (\Go{en-f-FR1-358}{p. 358}), taking into account the irreducibility of \(F(Z)=0\) in \(\mathfrak{K}\), we get from \Go{en-eq-1063-4}{(4)}
\[g_1(\eta_\alpha)\neq 0,\quad g_2(\eta_\alpha)\neq 0,\quad g_1(\eta_\alpha)h_2(\eta_\alpha)-g_2(\eta_\alpha)h_1(\eta_\alpha)=0\]
and hence equation \Go{en-eq-1062-3}{(3)} for each of the \(m\) numbers \(\eta_\alpha\).

The theorem we have proved extends readily to the following important theorem: \emph{If, for any numbers \(\zeta\), \(\zeta'\), \(\zeta''\), \(\cdots\), \(\overline{\zeta}\), \(\overline{\zeta}'\), \(\overline{\zeta}''\), \(\cdots\) in \((\mathfrak{K},\eta)\), an equation}
\[\EqKey{en-eq-1064-5}R_1(\zeta,\zeta',\zeta'',\cdots)=R_2(\overline{\zeta},\overline{\zeta}',\overline{\zeta}'',\cdots)\tag{5}\]
\emph{holds with rational expressions having finite values and coefficients in \(\mathfrak{K}\) on the left and right, then the two values \(R_1(\zeta_\alpha,\penalty300 \zeta_\alpha',\penalty300 \zeta_\alpha'',\penalty300 \cdots)\) and \(R_2(\overline{\zeta}_\alpha,\penalty300 \overline{\zeta}_\alpha',\penalty300 \overline{\zeta}_\alpha'',\penalty300 \cdots)\) are also finite and equal,}
\[R_1(\zeta_\alpha,\zeta_\alpha',\zeta_\alpha'',\cdots)=R_2(\overline{\zeta}_\alpha,\overline{\zeta}_\alpha',\overline{\zeta}_\alpha'',\cdots)\tag{6}\]
\NFolio{FR1}{371}\emph{where \(\zeta_\alpha\), \(\zeta_\alpha'\), \(\zeta_\alpha''\), \(\cdots\), \(\overline{\zeta}_\alpha\), \(\overline{\zeta}_\alpha'\), \(\overline{\zeta}_\alpha''\), \(\cdots\) are obtained from \(\zeta\), \(\zeta'\), \(\zeta''\), \(\cdots\), \(\overline{\zeta}\), \(\overline{\zeta}'\), \(\overline{\zeta}''\), \(\cdots\) by the transformation \(S_{\alpha-1}\) of the normal field into itself.} Indeed, substitute for \(\zeta\), \(\zeta'\), \(\cdots\), \(\overline{\zeta}\), \(\overline{\zeta}'\), \(\cdots\) their expressions \Go{en-eq-1060-1}{(1)} in \(\eta\), and for \(\zeta_\alpha\), \(\zeta_\alpha'\), \(\cdots\), \(\overline{\zeta}_\alpha\), \(\overline{\zeta}_\alpha'\), \(\cdots\) their corresponding expressions in \(\eta_\alpha\). Then the theorem follows immediately from the preceding one.

Now let an arbitrary number \(\zeta'\) in \((\mathfrak{K},\eta)\) be taken to \(\zeta''\) by \(S_{\beta-1}\). In place of \(\eta=\eta_1\), we may also use any one of the numbers \(\eta_\alpha\) conjugate to \(\eta\) to write \(\zeta'\) in the form
\[\zeta'=c_0'+c_1'\eta_\alpha+c_2'\eta_\alpha^2+\cdots+c_{m-1}'\eta_\alpha^{m-1}\]
with numbers \(c'\) in \(\mathfrak{K}\). If we regard this relation as an equation \Go{en-eq-1064-5}{(5)}, then, when \(\eta_\alpha\) goes to \(\eta_{\beta_\alpha}\) under \(S_{\beta-1}\), we get
\[\EqKey{en-eq-1065-7}\zeta''=c_0'+c_1'\eta_{\beta_\alpha}+c_2'\eta_{\beta_\alpha}^2+\cdots+c_{m-1}'\eta_{\beta_\alpha}^{m-1}.\tag{7}\]
Thus we can carry out the transformation \(S_{\beta-1}\) of the normal field into itself by expressing every number in \((\mathfrak{K},\eta)\) in terms of \(\eta_1\) and replacing \(\eta_1\) by \(\eta_{\beta_1}\), or equally by expressing every number in \((\mathfrak{K},\eta)\) in terms of \(\eta_\alpha\) and replacing \(\eta_\alpha\) by \(\eta_{\beta_\alpha}\).

This shows that the \(m\) transformations of the normal field into itself can be composed. Suppose we first carry out the transformation \(S_{\alpha-1}\), which takes \(\eta_1=\eta\) to \(\eta_{\alpha_1}=\eta_\alpha\), then the transformation \(S_{\beta-1}\), which takes \(\eta\) to \(\eta_\beta\) and hence \(\eta_\alpha\) to \(\eta_{\beta_\alpha}\). An arbitrary number \(\zeta\) is taken by \(S_{\alpha-1}\) to \(\zeta'\), and that number \(\zeta'\) by \(S_{\beta-1}\) to \(\zeta''\). Then by \Go{en-eq-1065-7}{(7)} we get directly from \(\zeta\) to \(\zeta''\) by replacing \(\eta\) with \(\eta_{\beta_\alpha}\). This transformation, which we denote by \(S_{\beta-1}\cdot S_{\alpha-1}\), is again among our \(m\) transformations. To write it as a permutation of the \(\eta\), take notation \Go{en-eq-1061-2}{(2)} for \(S_{\alpha-1}\) and similarly write \(S_{\beta-1}\) as
\[S_{\beta-1}=\begin{pmatrix}\eta_1, & \eta_2, & \cdots, & \eta_m \\ \eta_{\beta_1}, & \eta_{\beta_2}, & \cdots, & \eta_{\beta_m}\end{pmatrix}.\]
The composition then has the form
\[S_{\beta-1}\cdot S_{\alpha-1}=\begin{pmatrix}\eta_1, & \eta_2, & \cdots, & \eta_m \\ \eta_{\beta_{\alpha_1}}, & \eta_{\beta_{\alpha_2}}, & \cdots, & \eta_{\beta_{\alpha_m}}\end{pmatrix}.\]
Thus the system of \(m\) transformations of the normal field \((\mathfrak{K},\eta)\) into itself has the first group property of \Go{en-f-FR1-268}{p. 268}.

We already saw on \Go{en-f-FR1-330}{p. 330} that the second and third group properties hold in general for systems of permutations of \(m\) objects. But the transformations of the normal field into itself are uniquely determined by the permutations of the \(m\) numbers \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_m\). We have thus arrived at the following important theorem: \emph{The \(m\) transformations \(S_0\), \(S_1\), \(\cdots\), \(S_{m-1}\) of the Galois number field \((\mathfrak{K},\eta)\) of degree \(m\) with respect to \(\mathfrak{K}\) into itself form a group \(\mathfrak{G}_m\) of order \(m\), represented on \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_m\), and more generally on any system of conjugate primitive numbers of \((\mathfrak{K},\eta)\), as a permutation group \(\mathfrak{G}_m\) of degree \(m\).}

\NFolio{FR1}{372}Among the \(m\) permutations of the \(\eta\) there is one and only one that takes \(\eta_1\) to any chosen conjugate number \(\eta_\alpha\), namely \(S_{\alpha-1}\). It then takes \(\eta_2\) to the definite number \(\eta_{\alpha_2}\), and we no longer have a free choice among the conjugate numbers. By \Go{en-f-FR1-332}{p. 332} it follows \emph{that the group \(\mathfrak{G}_m\), as a permutation group of degree \(m\) on \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_m\) or on another system of \(m\) conjugate primitive numbers of the field, is ``simply transitive.''}

\Head{\SecKey{3.4-s8}\HeadMark{3.4-h1069}{§ 8. Galois Group of an Equation f(z) = 0}§ 8. Galois Group of an Equation \(f(z)=0\).}
We return to the equation in \(\mathfrak{K}\) given as \Go{en-eq-1028-1}{(1)}, \Go{en-f-FR1-358}{p. 358}, with \(n\) distinct roots \(\theta=\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\). Suppose the left side \(f(z)\) of the equation can be split into \(\nu\) irreducible factors \(f_1(z)\), \(f_2(z)\), \(\cdots\), \(f_\nu(z)\) of degrees \(n_1\), \(n_2\), \(\cdots\), \(n_\nu\)
\[f(z)=f_1(z)\cdot f_2(z)\cdots f_\nu(z),\quad n=n_1+n_2+\cdots+n_\nu\tag{1}\]
including the case of an irreducible function \(f(z)\) with \(\nu=1\). As before, let the corresponding Galois number field \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) be representable as a field \((\mathfrak{K},\eta)\) using a root \(\eta\) of the Galois resolvent \(F(Z)=0\) of degree \(m\) belonging to \(f(z)=0\). If \(\theta_1=\theta\) is a primitive number of \((\mathfrak{K},\eta)\), then \(\nu=1\) and \(n=m\), and \(f(z)=0\) is a normal equation. If this is not the case, then \(\theta\) is an imprimitive number of \((\mathfrak{K},\eta)\).

To represent the transformations \(S\) of the group \(\mathfrak{G}_m\) uniquely, in place of the permutations of \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_m\) we can also use their corresponding permutations of the \(n\) roots \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\) of the equation \(f(z)=0\), as follows.
\[\EqKey{en-eq-1071-2}S_{\alpha-1}=\begin{pmatrix}\theta_1, & \theta_2, & \cdots, & \theta_n \\ \theta_{\alpha_1}, & \theta_{\alpha_2}, & \cdots, & \theta_{\alpha_n}\end{pmatrix}.\tag{2}\]
For no two distinct transformations \(S_i\) and \(S_k\) can give the same permutation of the \(\theta\). Otherwise the transformation \(S_k^{-1}\cdot S_i\) would take each of the \(n\) numbers \(\theta\), and therefore every number in the field \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\), into itself, so that we would find \(S_k^{-1}\cdot S_i=S_0=1\) and hence \(S_i=S_k\). This leads to the following fundamental definition: \emph{The \(m\) permutations of \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\) given by the transformations of the Galois number field \((\mathfrak{K},\eta)\) into itself give a particular realization of the group \(\mathfrak{G}_m\) as a permutation group of order \(m\) and degree \(n\), which we call the ``Galois group'' of the equation \(f(z)=0\).}

By \Go{en-f-FR1-369}{p. 369}, under the transformations of \(\mathfrak{G}_m\) a root \(\theta\) of an individual irreducible component of equation \(f(z)=0\) always goes to a root of that same component. Also, a suitable transformation can take a given root to any of the others. Thus under the permutations \Go{en-eq-1071-2}{(2)} the roots of each irreducible component of \(f(z)=0\) form a ``system of mutually connected objects'' (cf. \Go{en-f-FR1-332}{p. 332}). We now distinguish the two cases \NFolio{FR1}{373}\(\nu=1\) and \(\nu>1\) and get the following theorem: \emph{The Galois group \(\mathfrak{G}_m\) of the equation \(f(z)=0\) is transitive or intransitive according as the equation is irreducible or reducible in \(\mathfrak{K}\).} In the latter case the \(\nu\) systems of roots of the individual irreducible components form the ``systems of intransitivity.''

To establish some further important theorems about the Galois group of an equation, let \(R(\theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) again stand for a rational function of the \(\theta\) with coefficients in \(\mathfrak{K}\). If the value of \(R(\theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) is a number \(c\) already contained in \(\mathfrak{K}\), then we say that the following ``rational equation in \(\mathfrak{K}\)'' holds for \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\).
\[\EqKey{en-eq-1073-3}R(\theta_1,\theta_2,\cdots,\theta_n)=c.\tag{3}\]
Since the transformations of \(\mathfrak{G}_m\) take \(c\) into itself while \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\) undergo the permutations of the Galois group, it follows at once from the second theorem on \Go{en-f-FR1-370}{p. 370} \emph{that every rational equation in \(\mathfrak{K}\) that holds for \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\) again gives a valid equation if we subject \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\) to any permutation of the Galois group \(\mathfrak{G}_m\).} Conversely, we have the following theorem: \emph{A rational expression \(R(\theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) with a finite value that does not change under the permutations of the Galois group \(\mathfrak{G}_m\) represents a number in \(\mathfrak{K}\).} For \(R(\theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) is a number in \((\mathfrak{K},\eta)\) conjugate only to itself and hence belongs to \(\mathfrak{K}\). If the numbers counted as ``rationally known'' are the numbers of \(\mathfrak{K}\), then we may also say \emph{that a rational expression \(R(\theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) in the roots of \(f(z)=0\) whose value does not change under the permutations of the Galois group is ``rationally known.''}

The first of these three theorems admits the following converse: \emph{A permutation of \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\) that takes ``every'' rational equation in \(\mathfrak{K}\) holding among the \(\theta\) to another valid equation is contained in the Galois group \(\mathfrak{G}_m\). Thus \(\mathfrak{G}_m\) can also be defined as the group of all permutations of the roots \(\theta\) of \(f(z)=0\) under which ``all'' the rational equations \Go{en-eq-1073-3}{(3)} holding for the \(\theta\) remain valid.} For we can use rational integers \(\gamma\) to choose a number
\[\EqKey{en-eq-1074-4}\eta=\gamma_1\theta_1+\gamma_2\theta_2+\cdots+\gamma_n\theta_n\tag{4}\]
such that all \(n!\) numbers \(\eta_1=\eta\), \(\eta_2\), \(\eta_3\), \(\cdots\) obtained from \Go{en-eq-1074-4}{(4)} by the \(n!\) different permutations of \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\) have distinct values (cf. \Go{en-f-FR1-361}{pp. 361} ff.). In the sequence \(\eta_1\), \(\eta_2\), \(\cdots\), let the \(m\) numbers in \((\mathfrak{K},\eta)\) conjugate to \(\eta=\eta_1\) come first. They result from \Go{en-eq-1074-4}{(4)} by the permutations of the Galois group \(\mathfrak{G}_m\), while the rest come from the \((n!-m)\) permutations not in \(\mathfrak{G}_m\)\Fn{Let \(m<n!\), since for \(m=n!\) the theorem to be proved is obvious.}. If \(F(Z)=0\) is the Galois resolvent of \(f(z)=0\) corresponding to the number \Go{en-eq-1074-4}{(4)}, then
\[\EqKey{en-eq-1074-5}F(\eta_1)=0,\quad F(\eta_2)=0,\quad\cdots,\quad F(\eta_m)=0\tag{5}\]
\NFolio{FR1}{374}and, on the other hand,
\[\EqKey{en-eq-1074-6}F(\eta_{m+1})\neq 0,\quad F(\eta_{m+2})\neq 0,\quad\cdots,\quad F(\eta_{n!})\neq 0\tag{6}\]
because the equation \(F(Z)=0\) of degree \(m\) has only the \(m\) roots \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_m\) and is not satisfied by the numbers \(\eta_{m+1}\), \(\cdots\), \(\eta_{n!}\) distinct from them. If in \(F(\eta_1)=0\) we substitute expression \Go{en-eq-1074-4}{(4)} in the \(\theta\) for \(\eta_1=\eta\), we get
\[F(\gamma_1\theta_1+\gamma_2\theta_2+\cdots+\gamma_n\theta_n)=0\]
as a rational equation in \(\mathfrak{K}\) that holds for the \(\theta\). Now if a permutation of \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\) is to take this equation to another valid equation
\[F(\gamma_1\theta_i+\gamma_2\theta_k+\cdots+\gamma_n\theta_l)=0,\]
then by \Go{en-eq-1074-5}{(5)} and \Go{en-eq-1074-6}{(6)} it can only be one of the first \(m\) permutations corresponding to the transitions from \(\eta_1\) to the conjugate numbers \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_m\). Thus the permutation in question really does belong to the Galois group \(\mathfrak{G}_m\).

\Head{\SecKey{3.4-s9}\HeadMark{3.4-h1075}{§ 9. Imprimitive Equations}§ 9. Imprimitive Equations.}
Let the equation \(f(z)=0\) be irreducible in \(\mathfrak{K}\), so that its Galois group \(\mathfrak{G}_m\) is transitive. Suppose now the field \((\mathfrak{K},\theta)\) formed by adjoining the individual root \(\theta\) to \(\mathfrak{K}\) is imprimitive in the sense of \Go{en-f-FR1-365}{p. 365} and \(\zeta=R(\theta)\) is an imprimitive number of \((\mathfrak{K},\theta)\) not contained in \(\mathfrak{K}\), so that
\[\mathfrak{K}<(\mathfrak{K},\zeta)<(\mathfrak{K},\theta)\]
holds. In this case let \(f(z)=0\) also be called an ``\emph{imprimitive equation}.'' The \(n\) numbers conjugate to \(\zeta\) are equal in groups of \(\mu\) and give only \(\nu\) distinct numbers. Here \(\mu\) is a divisor of \(n\) different from \(1\) and \(n\), and \(n=\mu\cdot\nu\) holds (cf. also \Go{en-f-FR1-337}{pp. 337} ff.). We accordingly arrange the \(n\) numbers conjugate to \(\theta\) in \(\nu\) rows of \(\mu\) numbers each
\[\EqKey{en-eq-1076-1}\left\{\begin{matrix}\theta_1, & \theta_2, & \cdots, & \theta_\mu, \\ \theta_{\mu+1}, & \theta_{\mu+2}, & \cdots, & \theta_{2\mu}, \\ \theta_{2\mu+1}, & \theta_{2\mu+2}, & \cdots, & \theta_{3\mu}, \\ \hdotsfor{4}\end{matrix}\right.\tag{1}\]
in such a way that the \(\theta\) of the \(i\)th row, substituted for \(\theta\) in \(\zeta=R(\theta)\), all give the same number \(\zeta_i\) conjugate to \(\zeta\). Thus for any two numbers \(\theta_\alpha\) and \(\theta_\beta\) we have
\[\EqKey{en-eq-1076-2}R(\theta_\alpha)=R(\theta_\beta)\text{ or }R(\theta_\alpha)\neq R(\theta_\beta)\tag{2}\]
according as \(\theta_\alpha\) and \(\theta_\beta\) are in the same row of \Go{en-eq-1076-1}{(1)} or in different rows. By the theorems of \Go{en-3.4-s8}{§ 8}, a permutation of the Galois group \(\mathfrak{G}_m\) always takes an equation \Go{en-eq-1076-2}{(2)} to another equation and an inequality \Go{en-eq-1076-2}{(2)} to an inequality. Thus the arrangement of rows \Go{en-eq-1076-1}{(1)} is invariant under \(\mathfrak{G}_m\) in the sense that under its \NFolio{FR1}{375}permutations the rows \Go{en-eq-1076-1}{(1)} are preserved, apart from their order and the order of the numbers within a row. By the definition on \Go{en-f-FR1-337}{p. 337} it follows \emph{that the Galois group \(\mathfrak{G}_m\) of the imprimitive equation \(f(z)=0\) is an ``imprimitive group,'' and the rows \Go{en-eq-1076-1}{(1)} give the ``systems of imprimitivity.''}

The following argument about solving the imprimitive equation \(f(z)=0\) now suggests itself. Let
\[\EqKey{en-eq-1077-3}\sigma=R(\theta_1,\theta_2,\cdots,\theta_\mu)\tag{3}\]
be an arbitrary symmetric rational function of the \(\theta\) in the first row \Go{en-eq-1076-1}{(1)} with coefficients in \(\mathfrak{K}\). If in \(R\) we replace \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_\mu\) by the \(\theta\) of the \(i\)th row, we get the value \(\sigma_i\) in place of \(\sigma=\sigma_1\). The numbers \(\sigma_1=\sigma\), \(\sigma_2\), \(\cdots\), \(\sigma_\nu\) then form a system that is permuted under the permutations of \(\mathfrak{G}_m\) in exactly the same way as \(\zeta_1\), \(\zeta_2\), \(\cdots\), \(\zeta_\nu\). As on \Go{en-f-FR1-364}{p. 364}, denote by \(h(w)=0\) the equation of degree \(\nu\) irreducible in \(\mathfrak{K}\) whose roots are \(\zeta_1\), \(\zeta_2\), \(\cdots\), \(\zeta_\nu\). Then form the expression of degree \((\nu-1)\) in \(w\)
\[\EqKey{en-eq-1077-4}\frac{h(w)}{w-\zeta_1}\sigma_1+\frac{h(w)}{w-\zeta_2}\sigma_2+\cdots+\frac{h(w)}{w-\zeta_\nu}\sigma_\nu=H(w)\tag{4}\]
whose coefficients can be written rationally in \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\) with coefficients in \(\mathfrak{K}\). But as we noted, under any permutation of \(\mathfrak{G}_m\), the numbers \(\sigma_1\), \(\sigma_2\), \(\cdots\), \(\sigma_\nu\) undergo the same permutation as \(\zeta_1\), \(\zeta_2\), \(\cdots\), \(\zeta_\nu\), so that \(H(w)\) is taken into itself. Thus the coefficients of \(H(w)\) are numbers of the field \(\mathfrak{K}\), and \(H(w)\) is a function of degree \((\nu-1)\) in \(\mathfrak{K}\). Substituting \(w=\zeta=\zeta_1\) in \Go{en-eq-1077-4}{(4)} gives
\[\sigma=\frac{H(\zeta)}{h'(\zeta)}\tag{5}\]
where \(h'(\zeta)\neq 0\). \emph{Thus every number \(\sigma\) given by a symmetric rational expression \Go{en-eq-1077-3}{(3)} belongs to the field \((\mathfrak{K},\zeta)\) satisfying the condition \(\mathfrak{K}<(\mathfrak{K},\zeta)<(\mathfrak{K},\theta)\).}

If we then form the equation of degree \(\mu\)
\[g(z)=(z-\theta_1)(z-\theta_2)\cdots(z-\theta_\mu)=0\tag{6}\]
its coefficients are numbers of the field \((\mathfrak{K},\zeta)\). It is also clear that the argument carries over to all the fields \((\mathfrak{K},\zeta_i)\) conjugate to \((\mathfrak{K},\zeta)\). In the case of the imprimitive equation \(f(z)=0\), the process of solution can be split into two steps: \emph{First we solve the equation \(h(w)=0\) of degree \(\nu\) in \(\mathfrak{K}\) and obtain the \(\nu\) fields \((\mathfrak{K},\zeta_i)\) by adjoining its roots to \(\mathfrak{K}\). For the roots \(\theta\) of the \(i\)th row of \Go{en-eq-1076-1}{(1)}, there is then an equation of degree \(\mu\) in \((\mathfrak{K},\zeta_i)\) still to be solved.}

The preceding argument can be reversed. We start from an equation irreducible in \(\mathfrak{K}\) with an imprimitive Galois group \(\mathfrak{G}_m\), \NFolio{FR1}{376}whose systems of imprimitivity we write in the form \Go{en-eq-1076-1}{(1)}. Using a variable \(z\), form the following \(\nu\) functions
\[\EqKey{en-eq-1079-7}\left\{\begin{matrix}g_1(z)=(z-\theta_1)(z-\theta_2)(z-\theta_3)\cdots(z-\theta_\mu), \\ g_2(z)=(z-\theta_{\mu+1})(z-\theta_{\mu+2})\cdots(z-\theta_{2\mu}), \\ g_3(z)=(z-\theta_{2\mu+1})(z-\theta_{2\mu+2})\cdots(z-\theta_{3\mu}), \\ \hdotsfor{1}\end{matrix}\right.,\tag{7}\]
the first of which may also be called simply \(g(z)\) and no two of which are identical. Then, as we can show in the usual way by the theorem on \Go{en-f-FR1-96}{p. 96}, we can choose \(z\) to be a rational integer \(\gamma\) so that the \(\nu\) function values
\[\EqKey{en-eq-1079-8}\zeta_1=g_1(\gamma),\quad\zeta_2=g_2(\gamma),\quad\cdots,\quad\zeta_\nu=g_\nu(\gamma)\tag{8}\]
which are numbers of the Galois number field \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\), are all distinct. Since \Go{en-eq-1076-1}{(1)} gives the systems of imprimitivity of \(\mathfrak{G}_m\), the numbers \Go{en-eq-1079-8}{(8)} will themselves be permuted only among themselves under the permutations of \(\mathfrak{G}_m\). It follows that the polynomial formed using a variable \(w\)
\[h(w)=(w-\zeta_1)(w-\zeta_2)\cdots(w-\zeta_\nu)\]
has coefficients \(c\) in \(\mathfrak{K}\) when multiplied out as
\[h(w)=w^\nu+c_1w^{\nu-1}+c_2w^{\nu-2}+\cdots+c_\nu.\tag{9}\]
We now have the following theorem: \emph{The equation \(h(w)=0\) is irreducible in \(\mathfrak{K}\).} For otherwise \(\zeta_1\) would satisfy an equation
\[\EqKey{en-eq-1079-10}\zeta^{\nu'}+c_1'\zeta^{\nu'-1}+c_2'\zeta^{\nu'-2}+\cdots+c_{\nu'}'=0\tag{10}\]
of degree \(\nu'<\nu\) with coefficients \(c'\) in \(\mathfrak{K}\). If we substitute expression \Go{en-eq-1079-8}{(8)} for \(\zeta=\zeta_1\), we get an equation that holds for \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_\mu\). Now the ``transitive'' group \(\mathfrak{G}_m\) contains a permutation taking the first row of \Go{en-eq-1076-1}{(1)} to an arbitrary row, say the \(i\)th. It replaces \(\zeta\) by \(\zeta_i\), and since the relation found among \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_\mu\) again gives a valid equation, all \(\nu\) distinct numbers \Go{en-eq-1079-8}{(8)} satisfy equation \Go{en-eq-1079-10}{(10)}. Thus \(\nu'<\nu\) is impossible.

As in \Go{en-eq-1077-3}{(3)}, we form an arbitrary symmetric rational function \(\sigma\) of \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_\mu\) with coefficients in \(\mathfrak{K}\) and at once obtain as before the system of \(\nu\) expressions \(\sigma_1=\sigma\), \(\sigma_2\), \(\cdots\), \(\sigma_\nu\) corresponding to the \(\nu\) rows \Go{en-eq-1076-1}{(1)}. Under the permutations of \(\mathfrak{G}_m\), the \(\sigma\), which are again numbers of the Galois number field \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\), undergo exactly the same permutations as \(\zeta_1\), \(\zeta_2\), \(\cdots\), \(\zeta_\nu\). Repeating the argument following \Go{en-eq-1077-4}{(4)}, we find that here too the number \(\sigma\) belongs to the field \((\mathfrak{K},\zeta)\). Now multiplying out the \(\mu\) linear factors of the first function \Go{en-eq-1079-7}{(7)} gives a polynomial of degree \(\mu\) whose coefficients are such symmetric functions \(\sigma\) and therefore numbers in \((\mathfrak{K},\zeta)\). We accordingly write the equation obtained by setting this function equal to zero as
\[\EqKey{en-eq-1080-11}g(z,\zeta)=0\text{ or }g(z,\zeta_1)=0\tag{11}\]
\NFolio{FR1}{377}it has the roots \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_\mu\). If we substitute any of these \(\theta\) into \Go{en-eq-1080-11}{(11)}, \(g(\theta,\zeta)=0\) is a valid equation among numbers of the Galois number field. Applying a permutation of \(\mathfrak{G}_m\) that takes the first row of \Go{en-eq-1076-1}{(1)} to an arbitrary row, say the \(i\)th, takes it to the equation
\[\EqKey{en-eq-1080-12}g(z,\zeta_i)=0,\tag{12}\]
where \(z\) may stand for any number \(\theta\) of the \(i\)th row of \Go{en-eq-1076-1}{(1)}. \emph{So in \Go{en-eq-1080-12}{(12)} we have the equation of degree \(\mu\) for the numbers \(\theta\) of the \(i\)th row.}

The number \(\theta=\theta_1\) is in the first row of \Go{en-eq-1076-1}{(1)}, and the numbers in the other rows are different from \(\theta\). It follows that
\[g(\theta,\zeta)=0,\quad g(\theta,\zeta_2)\neq 0,\quad g(\theta,\zeta_3)\neq 0,\quad\cdots,\quad g(\theta,\zeta_\nu)\neq 0.\]
Thus the equation \(g(\theta,w)=0\), which goes up to degree \((\nu-1)\) in \(w\), has one and only one root in common with the equation \(h(w)=0\), namely \(w=\zeta\). But the greatest common factor \((w-\zeta)\) of the two functions \(g(\theta,w)\) and \(h(w)\) of \(w\) is found from them by rational division, so that \(\zeta\) can be written as a rational function of \(\theta\) with coefficients in \(\mathfrak{K}\). We have thus proved the converse of the theorem proved above: \emph{The number \(\zeta\) already belongs to the field \((\mathfrak{K},\theta)\), and because \(1<\nu<n\) it belongs as an imprimitive number. If the Galois group \(\mathfrak{G}_m\) of the irreducible equation \(f(z)=0\) is imprimitive, then the field \((\mathfrak{K},\theta)\) is imprimitive as well, and the solution of the equation \(f(z)=0\) can be split into the two steps described above.}

We add the following argument, which is fundamental to the continuation of the investigation. By \Go{en-f-FR1-337}{p. 337} the Galois group \(\mathfrak{G}_m\) contains an intransitive divisor \(\mathfrak{G}_\lambda\) of order \(\lambda\) in the range \(\mu\leqq\lambda<m\), consisting of all permutations \(T_0=1\), \(T_1\), \(\cdots\), \(T_{\lambda-1}\) of \(\mathfrak{G}_m\) that transform the first row \Go{en-eq-1076-1}{(1)} into itself. In \(\zeta\) we have a number of the Galois number field that is always taken only into itself by the transformations of the field into itself given by \(\mathfrak{G}_\lambda\). It is the root of an equation \(h(w)=0\) of degree \(\nu\) irreducible in \(\mathfrak{K}\). After calculating \(\zeta\) and adjoining it to \(\mathfrak{K}\), \(f(z)\) becomes reducible in the field \((\mathfrak{K},\zeta)\) and allows us to split off a factor \(g(z)\) with coefficients in the field \((\mathfrak{K},\zeta)\) and with roots \(\theta_1=\theta\), \(\theta_2\), \(\cdots\), \(\theta_\mu\).

To understand these relations in their general significance, we begin, for formal reasons, by substituting the \emph{Galois resolvent} \(F(Z)=0\) for the equation \(f(z)=0\), following the discussion at the end of \Go{en-3.4-s6}{§ 6} (\Go{en-f-FR1-368}{p. 368}). The Galois group \(\mathfrak{G}_m\) then takes the form of the simply transitive group of permutations of the \(\eta\). At first only the numbers of the field \(\mathfrak{K}\) count as ``rationally known,'' and we seek ``one'' root \(\eta\) of \(F(Z)=0\). We ask how the process of calculating \(\eta\) can be split systematically into individual steps of the simplest kind. The numbers of \(\mathfrak{K}\) are taken into themselves by all permutations of \(\mathfrak{G}_m\), and are ``invariant'' under the whole group \(\mathfrak{G}_m\). The number \(\eta\) that we seek is invariant only under the normal divisor \(\mathfrak{G}_1\) \NFolio{FR1}{378}of order one. As we will see, the \emph{composition series} of \(\mathfrak{G}_m\) (cf. \Go{en-f-FR1-279}{pp. 279} ff.) will give us a chain of maximal normal divisors whose corresponding numbers can be calculated from one another step by step by solving a chain of equations. Solving each of these equations will be one of the simplest steps into which we can split the solution of \(F(Z)=0\) and thus of \(f(z)=0\).

\Head{\SecKey{3.4-s10}\HeadMark{3.4-h1084}{§ 10. Divisors of the Galois Group G\_m and Their Corresponding Numbers}§ 10. Divisors of the Galois Group \(\mathfrak{G}_m\) and Their Corresponding Numbers.}
As just noted, the next arguments start from the Galois resolvent \(F(Z)=0\) of the original equation \(f(z)=0\). Thus we use the Galois number field in the form \((\mathfrak{K},\eta)\) and the Galois group in the form of a simply transitive permutation group \(\mathfrak{G}_m\) of degree \(m\) on the numbers \(\eta_1=\eta\), \(\eta_2\), \(\cdots\), \(\eta_m\). An arbitrary number \(\zeta\) of the field \((\mathfrak{K},\eta)\) can be represented in one and only one way as a polynomial of degree \((m-1)\) in \(\eta\) with coefficients \(c\) in \(\mathfrak{K}\). The \(m\) numbers conjugate to \(\zeta\) are equal in groups of \(\mu\) (cf. \Go{en-f-FR1-364}{p. 364}), where \(\mu\) is a divisor of \(m\), including \(\mu=m\) and \(\mu=1\). For \(\mu=m\), \(\zeta\) is already contained in \(\mathfrak{K}\). For \(\mu=1\), \(\zeta\) is a primitive number of \((\mathfrak{K},\eta)\).

The \(m\) permutations of \(\mathfrak{G}_m\) take the number \(\zeta\) to its conjugates. Thus among these permutations there are \(\mu\), which we call \(T_0=1\), \(T_1\), \(\cdots\), \(T_{\mu-1}\), that take \(\zeta=\zeta_1\) into itself. These \(\mu\) permutations form a divisor \(\mathfrak{G}_\mu\) of order \(\mu\) in \(\mathfrak{G}_m\), whose index \(\frac{m}{\mu}=t\) is the integer we have so far denoted by \(\nu\). We call \(\mathfrak{G}_\mu\) ``\emph{the divisor of \(\mathfrak{G}_m\) corresponding to the number \(\zeta\)}'' and conversely \(\zeta\) ``\emph{a number corresponding to the divisor \(\mathfrak{G}_\mu\)}.'' The group \(\mathfrak{G}_m\) itself then corresponds as divisor to a number \(\zeta\) in \(\mathfrak{K}\), while \(\mathfrak{G}_1\) corresponds to a primitive number of the field \((\mathfrak{K},\eta)\).

Let a system of cosets of the divisor \(\mathfrak{G}_\mu\) be given by
\[\EqKey{en-eq-1087-1}\mathfrak{G}_\mu,\quad V_1\cdot\mathfrak{G}_\mu,\quad V_2\cdot\mathfrak{G}_\mu,\quad\cdots,\quad V_{t-1}\cdot\mathfrak{G}_\mu.\tag{1}\]
The permutations of the coset \(V_{i-1}\cdot\mathfrak{G}_\mu\) take \(\zeta\) to one and the same conjugate number \(\zeta_i\). In this way the \(t(=\nu)\) distinct conjugate numbers \(\zeta_1=\zeta\), \(\zeta_2\), \(\cdots\), \(\zeta_t\) correspond to all \(t\) cosets \Go{en-eq-1087-1}{(1)}. To the number \(\zeta_i\) in turn there corresponds the divisor \(V_{i-1}\cdot\mathfrak{G}_\mu\cdot V_{i-1}^{-1}\) conjugate to \(\mathfrak{G}_\mu\). Of course the \(t\) divisors conjugate to \(\mathfrak{G}_\mu\)
\[\EqKey{en-eq-1087-2}\mathfrak{G}_\mu,\quad V_1\cdot\mathfrak{G}_\mu\cdot V_1^{-1},\quad V_2\cdot\mathfrak{G}_\mu\cdot V_2^{-1},\quad\cdots,\quad V_{t-1}\cdot\mathfrak{G}_\mu\cdot V_{t-1}^{-1}\tag{2}\]
that correspond in this way to the \(t\) conjugate numbers \(\zeta=\zeta_1\), \(\zeta_2\), \(\cdots\), \(\zeta_t\) need by no means all be different from one another.

The following theorem is fundamental: \emph{To every divisor \(\mathfrak{G}_\mu\) of \(\mathfrak{G}_m\) there correspond infinitely many numbers in the field \((\mathfrak{K},\eta)\). If \(\zeta\) is any one of these numbers, then every other such number, and indeed every number corresponding to a divisor containing \(\mathfrak{G}_\mu\), is contained in the field \((\mathfrak{K},\zeta)\) and can therefore be expressed rationally} \NFolio{FR1}{379}\emph{in terms of \(\zeta\) with coefficients in \(\mathfrak{K}\)}\Fn{This theorem is named after \Sp{Lagrange}. Cf. his ``Réflexions sur la résolution algébrique des équations,''\Qm{38} Abhandlg. der Berliner Akademie for 1770 and 1771. The theorem in its general form, however, was first stated by \Sp{Galois}.}\Qt{38}{``Reflections on the Algebraic Solution of Equations''}. For \(\mu=m\) the theorem is obvious, and for \(\mu=1\) it was proved on \Go{en-f-FR1-365}{p. 365}. So in the proof we assume \(1<\mu<m\). The proof follows by an argument we have used several times already, which we repeat in the following form.

We denote the numbers conjugate to \(\eta\) so that the permutations of the divisor \(\mathfrak{G}_\mu\) take \(\eta=\eta_1\) to the numbers \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_\mu\) in the first row \Go{en-eq-1089-3}{(3)}, while the permutation \(V_i\) takes the whole row to the row \(\eta_{i\mu+1}\), \(\eta_{i\mu+2}\), \(\cdots\), \(\eta_{(i+1)\mu}\).
\[\EqKey{en-eq-1089-3}\left\{\begin{matrix}\eta_1, & \eta_2, & \cdots, & \eta_\mu, \\ \eta_{\mu+1}, & \eta_{\mu+2}, & \cdots, & \eta_{2\mu}, \\ \eta_{2\mu+1}, & \eta_{2\mu+2}, & \cdots, & \eta_{3\mu}, \\ \hdotsfor{4}\end{matrix}\right.\tag{3}\]
Form the \(\mu\) elementary symmetric functions \(\sigma_1^{(i)}\), \(\sigma_2^{(i)}\), \(\cdots\), \(\sigma_\mu^{(i)}\) of the \(\eta\) in the row \(\eta_{i\mu+1}\), \(\eta_{i\mu+2}\), \(\cdots\). In this way we get \(t\) new rows of numbers
\[\EqKey{en-eq-1089-4}\left\{\begin{matrix}\sigma_1, & \sigma_2, & \cdots, & \sigma_\mu, \\ \sigma_1', & \sigma_2', & \cdots, & \sigma_\mu', \\ \sigma_1'', & \sigma_2'', & \cdots, & \sigma_\mu'', \\ \hdotsfor{4}\end{matrix}\right.,\tag{4}\]
no two of which are equal, since otherwise the \(\eta\) of the two corresponding rows \Go{en-eq-1089-3}{(3)} would agree apart from their order. Thus by the theorem on \Go{en-f-FR1-96}{p. 96}, applying an argument we have already used many times, we can choose a system of \(\mu\) integers \(\gamma_1\), \(\gamma_2\), \(\cdots\), \(\gamma_\mu\) in infinitely many ways so that the \(t\) numbers in \((\mathfrak{K},\eta)\)
\[\EqKey{en-eq-1089-5}\gamma_1\sigma_1+\gamma_2\sigma_2+\cdots+\gamma_\mu\sigma_\mu,\quad\gamma_1\sigma_1'+\gamma_2\sigma_2'+\cdots+\gamma_\mu\sigma_\mu',\quad\cdots\tag{5}\]
are all different from one another. The first of these numbers corresponds to the divisor \(\mathfrak{G}_\mu\). For the permutations of \(\mathfrak{G}_\mu\) permute the \(\eta\) of the first row \Go{en-eq-1089-3}{(3)} only among themselves and therefore leave the \(\sigma\) of the first row \Go{en-eq-1089-4}{(4)} unchanged. The other numbers \Go{en-eq-1089-5}{(5)} are obtained from the first by the permutations \(V_1\), \(V_2\), \(\cdots\), \(V_{t-1}\) and are thus the numbers conjugate to the first. In
\[\zeta=\gamma_1\sigma_1+\gamma_2\sigma_2+\cdots+\gamma_\mu\sigma_\mu\tag{6}\]
we have found a number corresponding to the divisor \(\mathfrak{G}_\mu\). Now form the function
\[g(w)=(w-\zeta_1)(w-\zeta_2)\cdots(w-\zeta_t)\tag{7}\]
using a variable \(w\). Arranged in descending powers of \(w\), it gives a function in \(\mathfrak{K}\) of degree \(t\), which by \Go{en-f-FR1-364}{p. 364} is irreducible in the field \(\mathfrak{K}\).

\NFolio{FR1}{380}Now let \(\zeta'\) be any number in \((\mathfrak{K},\eta)\) that is taken into itself by the permutations of the divisor \(\mathfrak{G}_\mu\). It then corresponds either to the divisor \(\mathfrak{G}_\mu\) itself or to a divisor containing \(\mathfrak{G}_\mu\). Let \(1\), \(V_1\), \(V_2\), \(\cdots\), \(V_{t-1}\) take \(\zeta'=\zeta_1'\) to the numbers \(\zeta_1'\), \(\zeta_2'\), \(\cdots\), \(\zeta_t'\), which therefore need not all be distinct. Dividing \(g(w)\) by \((w-\zeta_1)\), we find that
\[\EqKey{en-eq-1090-8}\frac{g(w)}{w-\zeta}\cdot\zeta'=\frac{g(w)}{w-\zeta_1}\cdot\zeta_1'\tag{8}\]
is a function of degree \((t-1)\) in \(w\), whose coefficients are numbers in \((\mathfrak{K},\eta)\) that are all taken into themselves by the permutations of the divisor \(\mathfrak{G}_\mu\). The permutations \(1\), \(V_1\), \(V_2\), \(\cdots\), \(V_{t-1}\) take the function \Go{en-eq-1090-8}{(8)} to the \(t\) ``conjugate functions''
\[\EqKey{en-eq-1090-9}\frac{g(w)}{w-\zeta_1}\cdot\zeta_1',\quad\frac{g(w)}{w-\zeta_2}\cdot\zeta_2',\quad\cdots,\quad\frac{g(w)}{w-\zeta_t}\cdot\zeta_t',\tag{9}\]
which any permutation of \(\mathfrak{G}_m\) permutes among themselves. The sum of the functions \Go{en-eq-1090-9}{(9)} is therefore unchanged by all permutations of \(\mathfrak{G}_m\). Thus it is a ``function in \(\mathfrak{K}\)'' of degree \((t-1)\).
\[\frac{g(w)}{w-\zeta_1}\cdot\zeta_1'+\frac{g(w)}{w-\zeta_2}\cdot\zeta_2'+\cdots+\frac{g(w)}{w-\zeta_t}\cdot\zeta_t'=h(w).\tag{10}\]
As usual, for \(w=\zeta_1=\zeta\) we get from this
\[\zeta'=\frac{h(\zeta)}{g'(\zeta)}\tag{11}\]
so that \(\zeta'\) indeed belongs to the field \((\mathfrak{K},\zeta)\). This proves the theorem.

We can also state the theorem in terms of the original equation \(f(z)=0\) of degree \(n\). The Galois number field is then to be defined in the form \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\), and \(\mathfrak{G}_m\) is the permutation group \(\mathfrak{G}_m\) on \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\) that we called the Galois group of the equation. Following \Sp{Kronecker}, we call a number of the Galois number field, that is, a rational expression \(R(\theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) with coefficients in \(\mathfrak{K}\), a ``\emph{natural irrationality}'' of the equation \(f(z)=0\). On the other hand, we call a number that might be used in solving the equation \(f(z)=0\) and that does not belong to the field \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) an ``\emph{accessory irrationality}'' of the equation.

The theorem proved above concerns the natural irrationalities and the divisors \(\mathfrak{G}_\mu\) corresponding to them. We can also state it in this form: \emph{To every divisor \(\mathfrak{G}_\mu\) of the Galois group \(\mathfrak{G}_m\) of the equation \(f(z)=0\) there correspond infinitely many natural irrationalities. In terms of any one of them we can express every other one rationally with coefficients in \(\mathfrak{K}\), as well as every natural irrationality corresponding to a divisor containing \(\mathfrak{G}_\mu\).}

\NFolio{FR1}{381}\Head{\SecKey{3.4-s11}\HeadMark{3.4-h1093}{§ 11. The System of Resolvents of an Equation f(z) = 0}§ 11. The System of Resolvents of an Equation \(f(z)=0\).}
Let
\[\EqKey{en-eq-1094-1}\zeta=c_0+c_1\eta+c_2\eta^2+\cdots+c_{m-1}\eta^{m-1}\tag{1}\]
be an arbitrary number of the field \((\mathfrak{K},\eta)\). If we replace \(\eta=\eta_1\) on the right in turn by all the roots of \(F(Z)=0\), we get \(m\) expressions in all, assigned to \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_m\), which undergo exactly the same permutations as the \(\eta\). If the number \Go{en-eq-1094-1}{(1)} is primitive in the field \((\mathfrak{K},\eta)\), the \(m\) expressions in question give the \(m\) numbers conjugate to \(\zeta=\zeta_1\), which in this case are all distinct. The \(m\) permutations of the \(\zeta\) are then distinct as well and form a simply transitive group \(\mathfrak{G}_m\), a new expression for the group of transformations of the Galois number field into itself. If \(\zeta\) corresponds to a divisor \(\mathfrak{G}_\mu\) of \(\mathfrak{G}_m\) with \(\mu>1\), we have an imprimitive number, and there are then \(t=\frac{m}{\mu}\) distinct conjugate numbers \(\zeta=\zeta_1\), \(\zeta_2\), \(\cdots\), \(\zeta_t\). Thus the \emph{degree} of the permutations of the \(\zeta\) drops from \(m\) to \(t\). The number of distinct permutations of the \(\zeta\), and thus the order of their group, may also be less than \(m\). Working out these relations gives the theorems at the heart of Galois's theory of equations.

The conjugate numbers \(\zeta_1=\zeta\), \(\zeta_2\), \(\cdots\), \(\zeta_t\) were the roots of an equation of degree \(t\) irreducible in \(\mathfrak{K}\),
\[\EqKey{en-eq-1095-2}g(w)=w^t+b_1w^{t-1}+b_2w^{t-2}+\cdots+b_t=0\tag{2}\]
whose \(\mu\)th power is obtained from \(F(Z)=0\) by the Tschirnhaus transformation
\[w=c_0+c_1Z+c_2Z^2+\cdots+c_{m-1}Z^{m-1}.\tag{3}\]
We will call every equation of the form \Go{en-eq-1095-2}{(2)} a ``\emph{rational resolvent}'' of the equation \(f(z)=0\), since its roots are rational functions of \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\) with coefficients in \(\mathfrak{K}\). Let the divisors conjugate to \(\mathfrak{G}_\mu\) again be given by \Go{en-eq-1087-2}{(2)}, \Go{en-f-FR1-378}{p. 378}. To them correspond, respectively, the \(t\) roots \(\zeta_1=\zeta\), \(\zeta_2\), \(\cdots\), \(\zeta_t\) of the resolvent \Go{en-eq-1095-2}{(2)}.

The intersection of the \(t\) divisors \Go{en-eq-1087-2}{(2)}, \Go{en-f-FR1-378}{p. 378},
\[\mathfrak{D}\left(\mathfrak{G}_\mu,V_1\cdot\mathfrak{G}_\mu\cdot V_1^{-1},\cdots,V_{t-1}\cdot\mathfrak{G}_\mu\cdot V_{t-1}^{-1}\right)=\mathfrak{G}_\lambda\tag{4}\]
is a \emph{normal divisor} of \(\mathfrak{G}_m\) whose order \(\lambda\) lies in the interval \(1\leqq\lambda\leqq\mu\). The group \(\mathfrak{G}_\lambda\) consists of all permutations of \(\mathfrak{G}_m\) that take each of the \(t\) numbers \(\zeta_1\), \(\zeta_2\), \(\cdots\), \(\zeta_t\) into itself. Let a system of cosets of the divisor \(\mathfrak{G}_\lambda\) be
\[\EqKey{en-eq-1096-5}\mathfrak{G}_\lambda,\quad U_1\cdot\mathfrak{G}_\lambda,\quad U_2\cdot\mathfrak{G}_\lambda,\quad\cdots,\quad U_{m'-1}\cdot\mathfrak{G}_\lambda\tag{5}\]
where by \(m'=\frac{m}{\lambda}\) we mean the index of \(\mathfrak{G}_\lambda\) as a divisor of \(\mathfrak{G}_m\). By \Go{en-f-FR1-276}{p. 276} the \emph{complementary group} of the normal divisor \(\mathfrak{G}_\lambda\) is given by
\[\mathfrak{G}_m/\mathfrak{G}_\lambda=\mathfrak{G}_{m'}'.\tag{6}\]
\NFolio{FR1}{382}This is a group \(\mathfrak{G}_{m'}'\) of order \(m'\) whose elements are the cosets \Go{en-eq-1096-5}{(5)} and which stands in a \(1\)-to-\(\lambda\) homomorphic correspondence with \(\mathfrak{G}_m\).

Since \(\mathfrak{G}_\lambda\) consists of all permutations of \(\mathfrak{G}_m\) that take each of the \(t\) numbers \(\zeta\) into itself, two permutations from the same coset \(U_i\cdot\mathfrak{G}_\lambda\) effect one and the same permutation of the \(\zeta\), which we may call \(S_i'\). But two permutations from different cosets \(U_i\cdot\mathfrak{G}_\lambda\) and \(U_k\cdot\mathfrak{G}_\lambda\) give different permutations \(S_i'\) and \(S_k'\) of the \(t\) numbers \(\zeta\). For if \(S_i'\) and \(S_k'\) were equal, then \(U_k^{-1}\cdot U_i\) would be contained in \(\mathfrak{G}_\lambda\). Thus the permutations of the \(\zeta\) correspond uniquely to the \(m'\) cosets \Go{en-eq-1096-5}{(5)} and behave under composition as these cosets do. We thus have the following theorem: \emph{Under the \(m\) permutations of the Galois group \(\mathfrak{G}_m\), the \(t\) roots \(\zeta_1\), \(\zeta_2\), \(\cdots\), \(\zeta_t\) of the rational resolvent \Go{en-eq-1095-2}{(2)} undergo \(m'\) permutations \(S_0'=1\), \(S_1'\), \(\cdots\), \(S_{m'-1}'\) in all. These form a group \(\mathfrak{G}_{m'}'\) isomorphic to the complementary group \(\mathfrak{G}_m/\mathfrak{G}_\lambda\) and thus in a \(1\)-to-\(\lambda\) homomorphic correspondence with \(\mathfrak{G}_m\).}

If \(\lambda=1\) and hence \(m'=m\), then the permutation group \(\mathfrak{G}_{m'}'\) is isomorphic to \(\mathfrak{G}_m\) and represents the ``Galois group'' of equation \Go{en-eq-1095-2}{(2)}. Equation \Go{en-eq-1095-2}{(2)} is then called a ``\emph{total resolvent}.'' The field \((\mathfrak{K},\penalty300 \zeta_1,\penalty300 \zeta_2,\penalty300 \cdots,\penalty300 \zeta_t)\) is our Galois number field \((\mathfrak{K},\eta)\), and solving equation \Go{en-eq-1095-2}{(2)} completely also solves \(f(z)=0\) completely. If instead \(\lambda>1\), equation \Go{en-eq-1095-2}{(2)} is called a ``\emph{partial resolvent}.'' Again form the Galois number field for the resolvent \Go{en-eq-1095-2}{(2)}
\[\mathfrak{K}'=(\mathfrak{K},\zeta_1,\zeta_2,\cdots,\zeta_t)\tag{7}\]
which can also be represented as the field \(\mathfrak{K}'=(\mathfrak{K},\eta')\) using any number \(\eta'\) corresponding to the divisor \(\mathfrak{G}_\lambda\). \emph{This number \(\eta'\) then satisfies the ``normal equation''}
\[\EqKey{en-eq-1098-8}G(W)=0\tag{8}\]
\emph{of degree \(m'\), irreducible in \(\mathfrak{K}\) and a ``Galois resolvent'' of equation \Go{en-eq-1095-2}{(2)}. In the form of the permutation group with elements \(S_0'=1\), \(S_1'\), \(\cdots\), \(S_{m'-1}'\), the group \(\mathfrak{G}_{m'}'\) of transformations of the field \(\mathfrak{K}'\) into itself gives the ``Galois group'' of equation \Go{en-eq-1095-2}{(2)}.}

The divisor \(\mathfrak{G}_\lambda\), as a permutation group on \(\eta_1=\eta\), \(\eta_2\), \(\cdots\), is intransitive and has \(m'\) systems of intransitivity of \(\lambda\) numbers \(\eta\) each. Let any one of these systems be \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_\lambda\). The elementary symmetric functions of these \(\lambda\) numbers \(\eta\) correspond to \(\mathfrak{G}_\lambda\) and are thus numbers of the field \(\mathfrak{K}'=(\mathfrak{K},\eta')\). Thus \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_\lambda\) are the roots of an equation
\[H(Z)=(Z-\eta_1)(Z-\eta_2)\cdots(Z-\eta_\lambda)=0\tag{9}\]
which, arranged in descending powers of \(Z\), is an ``equation in \(\mathfrak{K}'\),'' irreducible in that field. For if \(h(Z,\eta')\) is the irreducible component in \((\mathfrak{K},\eta')\) of \(H(Z)\) with root \(\eta_1\), then the equation \(h(\eta_1,\eta')=0\) with coefficients in \(\mathfrak{K}\) holds between \(\eta_1\) and \(\eta'\). It remains valid under the permutations of \(\mathfrak{G}_m\), and in particular under those of \(\mathfrak{G}_\lambda\). These permutations take \(\eta_1\) to \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_\lambda\), while they take \(\eta'\) into itself. Thus the equations \(h(\eta_2,\eta')=0\), \(\cdots\), \(h(\eta_\lambda,\eta')=0\) also hold, \NFolio{FR1}{383}that is, \(h(Z,\eta')\) is of degree \(\lambda\) in \(Z\) and hence identical with \(H(Z)\). Further, the permutations of each coset of \(\mathfrak{G}_\lambda\) take the number \(\eta'\) to one of its conjugate numbers, and the system \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_\lambda\) to one of the \(m'\) systems of intransitivity of the divisor \(\mathfrak{G}_\lambda\). This gives the following theorem: \emph{In the field \(\mathfrak{K}'=(\mathfrak{K},\eta')\) obtained by adjoining \(\eta'\) to \(\mathfrak{K}\), the original Galois resolvent \(F(Z)=0\) is reducible and splits into \(m'\) irreducible equations in \(\mathfrak{K}'\) of degree \(\lambda\). Each \(H(Z)=0\) has one of the \(m'\) systems of intransitivity of \(\mathfrak{G}_\lambda\) as its system of roots. We get the other equations from one equation \(H(Z)=0\) by replacing the number \(\eta'\) appearing in the coefficients of \(H(Z)\) by its conjugates.}

Each equation \(H(Z)=0\) of degree \(\lambda\) irreducible in \(\mathfrak{K}'\) gives \((\mathfrak{K}',\penalty300 \eta_1,\penalty300 \eta_2,\penalty300 \cdots,\penalty300 \eta_\lambda)\) as a Galois number field. This is of course identical with \((\mathfrak{K},\eta)\) and can also be defined as the field \((\mathfrak{K}',\eta_1)\). We get the \(\lambda\) transformations of this field into itself by replacing \(\eta_1\) in turn by \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_\lambda\). In this way we get the \(\lambda\) permutations of \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_\lambda\) given by the divisor \(\mathfrak{G}_\lambda\) for this system of intransitivity. In this form, as a permutation group of degree \(\lambda\), \(\mathfrak{G}_\lambda\) is again simply transitive: \emph{Each equation \(H(Z)=0\) of degree \(\lambda\) irreducible in \(\mathfrak{K}'\) is a normal equation whose Galois group is the group \(\mathfrak{G}_\lambda\) written as a permutation group of degree \(\lambda\).}

The preceding development replaces the task of calculating the roots of the resolvent \Go{en-eq-1095-2}{(2)} with that of solving the normal equation \Go{en-eq-1098-8}{(8)}, for which it suffices to find one root, with all the others then rationally known. In the question raised at the beginning of the section, we started with a system of conjugate divisors \(\mathfrak{G}_\mu\), \(V_1\cdot\mathfrak{G}_\mu\cdot V_1^{-1}\), \(\cdots\). It now seems sufficient to work only with normal divisors \(\mathfrak{G}_\lambda\). We sum up once more, in the following form, the results we have found that give the foundation of Galois theory: \emph{If \(\mathfrak{G}_\lambda\) is a normal divisor of the Galois group \(\mathfrak{G}_m\), then a natural irrationality \(\eta'\) of \(f(z)=0\) corresponding to \(\mathfrak{G}_\lambda\) satisfies a normal equation \Go{en-eq-1098-8}{(8)} of degree \(m'=\frac{m}{\lambda}\) irreducible in \(\mathfrak{K}\). Its Galois group is given by the complementary group \(\mathfrak{G}_m/\mathfrak{G}_\lambda\) of \(\mathfrak{G}_\lambda\). After adjoining \(\eta'\) to \(\mathfrak{K}\), the original Galois resolvent \(F(Z)=0\) becomes reducible in the field \(\mathfrak{K}'=(\mathfrak{K},\eta')\) and splits into \(m'\) equations \(H(Z)=0\) of degree \(\lambda\) irreducible in \(\mathfrak{K}'\) and ``conjugate'' within \((\mathfrak{K},\eta)\). They are again ``normal equations,'' and for each of them \(\mathfrak{G}_\lambda\) gives the Galois group.}

\Head{\SecKey{3.4-s12}\HeadMark{3.4-h1102}{§ 12. The Process of Solving an Equation f(z) = 0}§ 12. The Process of Solving an Equation \(f(z)=0\).}
If an equation of degree \(n\),
\[\EqKey{en-eq-1103-1}f(z)=z^n+a_1z^{n-1}+a_2z^{n-2}+\cdots+a_n=0,\tag{1}\]
is to be solved, we take as our ground field \(\mathfrak{K}\) the field determined by the coefficients of the equation,
\[\EqKey{en-eq-1103-2}\mathfrak{K}=(\mathfrak{R},a_1,a_2,\cdots,a_n),\tag{2}\]
\NFolio{FR1}{384}where \(\mathfrak{R}\) is the ``rational field.'' We assume that equation \Go{en-eq-1103-1}{(1)} is irreducible in the field \(\mathfrak{K}\), since otherwise we can start with an irreducible factor of \(f(z)\). The complete solution of equation \Go{en-eq-1103-1}{(1)}, that is, the calculation of all its roots \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\), comes down to solving an associated Galois resolvent \(F(z)=0\), and it suffices to calculate ``one'' root \(\eta\) of that resolvent. Indeed, \((\mathfrak{K},\eta)\) is the smallest number field in which all the roots \(\theta\) are rationally known.

The passage from \(\mathfrak{K}\) to \((\mathfrak{K},\eta)\) can be broken down into a series of steps of the simplest kind, as indicated by the theorems of the preceding section and by the theorems on the composition series of the Galois group \(\mathfrak{G}_m\) developed on \Go{en-f-FR1-280}{pp. 280} ff. Let \(\mathfrak{G}_m\) have the composition series
\[\EqKey{en-eq-1104-3}\mathfrak{G}_m,\quad\mathfrak{G}_{m_1},\quad\mathfrak{G}_{m_2},\quad\cdots,\quad\mathfrak{G}_1\tag{3}\]
with the associated series of indices
\[\frac{m}{m_1}=t_1,\quad\frac{m_1}{m_2}=t_2,\quad\frac{m_2}{m_3}=t_3,\quad\cdots\tag{4}\]
where the product of the indices is \(t_1\cdot t_2\cdot t_3\cdots=m\). Take the complementary group of each group \Go{en-eq-1104-3}{(3)} with respect to the group preceding it. These complementary groups
\[\mathfrak{G}_m/\mathfrak{G}_{m_1}=\mathfrak{G}_{t_1},\quad\mathfrak{G}_{m_1}/\mathfrak{G}_{m_2}=\mathfrak{G}_{t_2},\quad\cdots\tag{5}\]
are \emph{simple groups}, that is, none of the groups \(\mathfrak{G}_t\) contains a normal divisor (apart from \(\mathfrak{G}_t\) and \(\mathfrak{G}_1\)).

Now apply the final theorem of \Go{en-3.4-s11}{§ 11}, putting the ``largest'' normal divisor \(\mathfrak{G}_{m_1}\) in place of the group there called \(\mathfrak{G}_\lambda\). Let \(G_1(w)=0\) now denote the corresponding equation \Go{en-eq-1098-8}{(8)}, \Go{en-f-FR1-382}{p. 382}. It is a ``normal equation'' of degree \(t_1\) with the Galois group \(\mathfrak{G}_{t_1}\), which is simple. It is enough to find ``one'' root \(\zeta_1\) of this equation. Adjoining it to \(\mathfrak{K}\) gives the field \(\mathfrak{K}_1=(\mathfrak{K},\zeta_1)\). In \(\mathfrak{K}_1\) the Galois resolvent \(F(z)=0\) is reducible, splitting into \(t_1\) irreducible equations of degree \(m_1\). Let \(F_1(z)=0\) be any one of them. It is again a normal equation and has \(\mathfrak{G}_{m_1}\) as its Galois group. Since it suffices to calculate ``one'' solution of the original normal equation, we may confine the rest of the discussion to solving the equation \(F_1(z)=0\). \emph{By solving the normal equation \(G_1(w)=0\) with a ``simple'' Galois group, we have reduced the problem of calculating a root \(\eta\) of the normal equation \(F(z)=0\) of degree \(m\) with group \(\mathfrak{G}_m\) to that of calculating a root of the normal equation \(F_1(z)=0\) of reduced degree \(m_1\) and with Galois group \(\mathfrak{G}_{m_1}\) of reduced order \(m_1\).}

We now repeat the same argument, taking the largest normal divisor \(\mathfrak{G}_{m_2}\) of \(\mathfrak{G}_{m_1}\) and proceeding in the same way. After a finite number of steps we reach the ``group'' \(\mathfrak{G}_1\) \NFolio{FR1}{385}and hence know the desired root \(\eta\) of \(F(z)=0\). \emph{We find a root \(\eta\) of \(F(z)=0\), and thus solve the given equation \(f(z)=0\), by calculating, for the finite chain of normal equations}
\[\EqKey{en-eq-1106-6}G_1(w)=0,\quad G_2(w)=0,\quad G_3(w)=0,\quad\cdots\tag{6}\]
\emph{whose degrees \(t_1\), \(t_2\), \(t_3\), \(\cdots\) satisfy the condition \(t_1\cdot t_2\cdot t_3\cdots=m\), one root each, \(\zeta_1\), \(\zeta_2\), \(\zeta_3\), \(\cdots\). Each equation \(G_\nu(w)=0\) is irreducible in the field}
\[\mathfrak{K}_{\nu-1}=(\mathfrak{K},\zeta_1,\zeta_2,\cdots,\zeta_{\nu-1})\tag{7}\]
\emph{and has the ``simple'' Galois group \(\mathfrak{G}_{t_\nu}\). When the last group \(\mathfrak{G}_1\) of the series \Go{en-eq-1104-3}{(3)} is reached, we have a ``linear'' equation for the desired root \(\eta\), that is, \(\eta\) is known.}

A theorem on the various possible composition series of a group \(\mathfrak{G}_m\) was stated on \Go{en-f-FR1-280}{p. 280}. It follows that \emph{any other composition series of the Galois group \(\mathfrak{G}_m\) of our equation \(f(z)=0\) gives, in place of \Go{en-eq-1106-6}{(6)}, a chain of normal equations that agree with the equations \Go{en-eq-1106-6}{(6)} in number and, apart from order, in their degrees and Galois groups.} Two isomorphic groups count here as the same. We have now reached the concluding theorems of the Galois theory of equations.

On the view we have developed, the process of solving equation \Go{en-eq-1103-1}{(1)} consists essentially in adjoining one or more numbers to the field \(\mathfrak{K}\) given in \Go{en-eq-1103-2}{(2)} so that, in the enlarged field, the function \(f(z)\), or again the left-hand side \(F(z)\) of the Galois resolvent, splits into linear factors. Any such number is called an ``irrationality'' insofar as it lies outside the ``domain of rationality'' given by the field \(\mathfrak{K}\) (cf. \Go{en-f-FR1-380}{p. 380}). To solve \(f(z)=0\) it is necessary and sufficient to adjoin irrationalities such that the enlarged field becomes the splitting field of \(f(z)=0\). The process of solution can be broken down into individual steps. We accomplish part of the task by making an adjunction that allows some decomposition, even if it is not yet a decomposition into linear factors, of the function \(F(z)\), which is irreducible in \(\mathfrak{K}\). Let us do this by adjoining an irrationality \(\varepsilon\) or several such irrationalities \(\varepsilon\), \(\varepsilon'\), \(\cdots\). Let the equation \(g(z)=0\) split off from \(F(z)=0\) in the field \((\mathfrak{K},\penalty300 \varepsilon,\penalty300 \varepsilon',\penalty300 \cdots)\). The coefficients of \(g(z)\) then lie in the field \((\mathfrak{K},\penalty300 \varepsilon,\penalty300 \varepsilon',\penalty300 \cdots)\), but, as elementary symmetric functions of certain roots \(\eta\) of \(F(z)=0\), they also lie in the splitting field of the equation \(f(z)=0\). Thus they belong to the greatest common divisor of this splitting field and the field \((\mathfrak{K},\penalty300 \varepsilon,\penalty300 \varepsilon',\penalty300 \cdots)\). This common divisor is itself a field. Since it is a divisor of the splitting field, we can form it just by adjoining ``\emph{natural irrationalities}'' of \(f(z)=0\) to \(\mathfrak{K}\). We therefore have the theorem \emph{that every possible decomposition of the equation \(F(z)=0\) can be achieved simply by adjoining ``natural irrationalities,''} \NFolio{FR1}{386}\emph{so that the adjunction of ``accessory irrationalities,'' should it prove advisable for practical reasons, can serve only to help us construct suitable natural irrationalities for decomposing the equation \(F(z)=0\).}

\Head{\SecKey{3.4-s13}\HeadMark{3.4-h1109}{§ 13. The Notion of the Affect of an Equation f(z) = 0}§ 13. The Notion of the Affect of an Equation \(f(z)=0\).}
The Galois group of an equation of degree \(n\), \Go{en-eq-1103-1}{(1)}, \Go{en-f-FR1-383}{p. 383}, in its form as a permutation group of the roots \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\), is a divisor of the symmetric group \(\mathfrak{G}_{n!}\) of all \(n!\) permutations of the \(\theta\), so the order \(m\) of the Galois group \(\mathfrak{G}_m\) is a divisor of the number \(n!\). Following \Sp{Kronecker}, we say that the equation \(f(z)=0\) of degree \(n\) has an ``\emph{affect}'' when the order \(m\) of its Galois group is a \emph{proper} divisor of \(n!\). We call the integral quotient
\[q=\frac{n!}{m}\tag{1}\]
the ``\emph{height}'' of the affect. If \(m=n!\) and hence \(q=1\), the equation \(f(z)=0\) is said to be ``\emph{without an affect}.''

\Sp{Hilbert}\Fn{In the paper ``Über die Irreduzibilität ganzer rationaler Funktionen mit ganzzahligen Koeffizienten,''\Qm{39} Journ. f. Math., vol. 110 (1892).}\Qt{39}{``On the irreducibility of rational integral functions with integral coefficients''} proved \emph{that for every \(n\) there are already infinitely many equations \(f(z)=0\) with rational coefficients \(a_1\), \(a_2\), \(\cdots\), \(a_n\) that are without an affect in the associated field \Go{en-eq-1103-2}{(2)}, \Go{en-f-FR1-383}{p. 383}, which in this case is the rational field \(\mathfrak{R}\) itself, and that therefore have \(\mathfrak{G}_{n!}\) as their Galois group.} It is even possible, subject to certain rules, to choose the first \((n-1)\) coefficients \(a_1\), \(a_2\), \(\cdots\), \(a_{n-1}\) arbitrarily as rational numbers. Infinitely many rational numbers can still be substituted for \(a_n\) in such a way that \(f(z)\) is an equation without an affect in the rational field\Fn{In the paper just cited, \Sp{Hilbert} also proves the further theorem that for every degree \(n\) there are infinitely many equations \(f(z)=0\) with rational coefficients whose group in the rational field \(\mathfrak{R}\) is the alternating group \(\mathfrak{G}_{\frac{1}{2}n!}\).}.

Hilbert's argument relies in part on function-theoretic considerations that we cannot develop here\Fn{Hilbert's line of inquiry was later taken up successfully by Miss E. \Sp{Noether} in the paper ``Gleichungen mit vorgeschriebener Gruppe,''\Qm{40} Math. Ann., vol. 78 (1916). She considers whether there are equations of degree \(n\) when the group is prescribed arbitrarily and any field \(\mathfrak{K}\) is taken as ground field.}\Qt{40}{``Equations with a prescribed group''}. \Sp{Weber}\Fn{Cf. his paper ``Zur Theorie der ganzzahligen algebraischen Gleichungen''\Qm{41} in the ``Papers published by the american mathematical society,'' vol. I (Chicago congress papers), New York (1896).}\Qt{41}{``On the theory of algebraic equations with integral coefficients''} did succeed, however, in proving the theorem in question, at least for prime degrees \(n\), by the following almost entirely algebraic argument.

\NFolio{FR1}{387}We first establish an irreducibility theorem already used by \Sp{Eisenstein}\Fn{In the paper ``Über die Irreduzibilität und einige andere Eigenschaften der Gleichungen, von denen die Teilung der ganzen Lemniskate abhängt,''\Qm{42} Journ. f. Math., vol. 39 (1850).}\Qt{42}{``On the irreducibility and some other properties of the equations on which the division of the whole lemniscate depends''}. Let the polynomial with integer coefficients of arbitrary degree \(n\)
\[\EqKey{en-eq-1113-2}g(z)=c_0z^n+c_1z^{n-1}+c_2z^{n-2}+\cdots+c_n\tag{2}\]
be ``original'' or ``primitive''\Fn{Cf. p. 5. The term ``original'' is preferred here, since the term ``primitive'' has another meaning in the developments in the text.}, that is, let the coefficients have no divisor common to them all. \emph{If there is any prime \(p\) that does not divide \(c_0\) but does divide \(c_1\), \(c_2\), \(\cdots\), \(c_{n-1}\), then \(g(z)\) is certainly irreducible in the rational field \(\mathfrak{R}\) provided \(c_n\) is also divisible by \(p\) but not by \(p^2\).} For suppose that \(g(z)\) could be decomposed as
\[g(z)=(\alpha_0z^\mu+\alpha_1z^{\mu-1}+\cdots+\alpha_\mu)(\beta_0z^\nu+\beta_1z^{\nu-1}+\cdots+\beta_\nu)\tag{3}\]
into two ``functions in \(\mathfrak{R}\)'' whose degrees satisfy \(\mu>0\), \(\nu>0\). By \Go{en-f-FR1-6}{p. 6} we may again write both factors as ``original'' polynomials with integer coefficients. Then, since \(c_n=\alpha_\mu\beta_\nu\), one of the two numbers \(\alpha_\mu\), \(\beta_\nu\) is divisible by \(p\), but the other is not. Say \(\beta_\nu\equiv 0 \pmod{p}\). Since the second factor of \(g(z)\) is original, there is a first number, say \(\beta_k\), in the sequence \(\beta_\nu\), \(\beta_{\nu-1}\), \(\beta_{\nu-2}\), \(\cdots\) that is not divisible by \(p\). But then
\[\beta_k\alpha_\mu+\beta_{k+1}\alpha_{\mu-1}+\beta_{k+2}\alpha_{\mu-2}+\cdots=c_{n-\nu+k}\]
is not divisible by \(p\) either. We would therefore have to have \(n-\nu+k=0\) and \(\nu-k=n\), which is not the case, since already \(\nu<n\). The irreducibility of \(g(z)\) is thus established.

We also state the following theorem: \emph{For every degree \(n>2\)}\Fn{The cases \(n=1\) and \(n=2\) can be dealt with at once for the questions considered here.} \emph{we can form equations with rational numerical coefficients \(a\),}
\[\EqKey{en-eq-1114-4}f(z)=z^n+a_1z^{n-1}+a_2z^{n-2}+\cdots+a_n=0\tag{4}\]
\emph{that have \((n-2)\) real roots and a pair of complex conjugate roots and are irreducible in the rational field \(\mathfrak{R}\).} Choose any two complex conjugate numbers \(\theta_1\), \(\theta_2\) and \((n-2)\) ``distinct'' real numbers \(\theta_3\), \(\theta_4\), \(\cdots\), \(\theta_n\) and form the equation
\[h(z)=(z-\theta_1)(z-\theta_2)(z-\theta_3)\cdots(z-\theta_n)=0\]
which, when arranged by powers, may be written
\[\EqKey{en-eq-1114-5}h(z)=z^n+b_1z^{n-1}+b_2z^{n-2}+\cdots+b_n=0.\tag{5}\]
By \Go{en-f-FR1-93}{p. 93} the roots are ``continuous'' functions of the coefficients. If we allow only changes of the real coefficients \(b\) that leave the discriminant of equation \Go{en-eq-1114-5}{(5)} different from \(0\), then even after the change \NFolio{FR1}{388}\(\theta_1\), \(\theta_2\) are still complex conjugates and \(\theta_3\), \(\theta_4\), \(\cdots\), \(\theta_n\) are real and distinct, since a change in this respect can occur only after two roots come together. We can therefore choose a positive number \(\delta\) so small that if we replace the \(b_k\) by real numbers \(a_k\) subject to \(|a_k-b_k|<\delta\), the altered equation \Go{en-eq-1114-4}{(4)} also has two complex conjugate roots and \((n-2)\) distinct real roots. Now choose a prime \(p\), put \(\frac{\delta}{p}=\delta'\), and take from the intervals
\[\frac{b_k}{p}-\delta'<\frac{d_k}{e_k}<\frac{b_k}{p}+\delta'\]
any \(n\) rational fractions \(\frac{d_1}{e_1}\), \(\frac{d_2}{e_2}\), \(\cdots\), \(\frac{d_n}{e_n}\) whose numerators and denominators are not divisible by \(p\). Multiplying the fractions by \(p\) gives numbers \(a_k\) in the prescribed intervals. If \(c_0\) is the least common multiple of \(e_1\), \(e_2\), \(\cdots\), \(e_n\), and hence is also not divisible by \(p\), then
\[a_1=\frac{c_1}{c_0},\quad a_2=\frac{c_2}{c_0},\quad\cdots,\quad a_n=\frac{c_n}{c_0}\]
where the integers \(c\) satisfy the conditions imposed on the coefficients of the polynomial \Go{en-eq-1113-2}{(2)}. The equation \(g(z)=0\) does have two complex conjugate roots and \((n-2)\) real roots, as equation \Go{en-eq-1114-4}{(4)} was required to have.

It is now easy to show \emph{that the equation \Go{en-eq-1114-4}{(4)} we have constructed is without an affect at least whenever \(n\) is prime.} For if we adjoin the real roots \(\theta_3\), \(\theta_4\), \(\cdots\), \(\theta_n\) to the field \((\mathfrak{R},\penalty300 a_1,\penalty300 a_2,\penalty300 \cdots,\penalty300 a_n)\), which is the rational field \(\mathfrak{R}\) itself, the resulting field \((\mathfrak{R},\penalty300 \theta_3,\penalty300 \theta_4,\penalty300 \cdots,\penalty300 \theta_n)\) is not yet the splitting field of equation \Go{en-eq-1114-4}{(4)}. For the ``complex'' numbers \(\theta_1\), \(\theta_2\) are still not in the ``real'' field \((\mathfrak{R},\penalty300 \theta_3,\penalty300 \theta_4,\penalty300 \cdots,\penalty300 \theta_n)\). To determine \(\theta_1\), \(\theta_2\) a normal auxiliary equation of the \emph{second} degree remains to be solved, so that in the composition series of the Galois group \(\mathfrak{G}_m\) of equation \Go{en-eq-1114-4}{(4)} we have only reached the next-to-last term, the Galois group of that equation of the second degree. This group is a group \(\mathfrak{G}_2\) consisting of the identity permutation and the transposition \((\theta_1,\theta_2)\). The latter thus also occurs among the \(m\) permutations of the Galois group \(\mathfrak{G}_m\). Since this group \(\mathfrak{G}_m\) is transitive, by a theorem on \Go{en-f-FR1-345}{p. 345} it is either imprimitive or it is \(\mathfrak{G}_{n!}\). The first of these two cases cannot occur, since \(n\) is prime (cf. \Go{en-f-FR1-337}{p. 337}). Thus the Galois group of equation \Go{en-eq-1114-4}{(4)} is indeed \(\mathfrak{G}_{n!}\)\Fn{Several authors have recently succeeded in proving by algebraic methods the existence, in the rational field, of infinitely many equations without an affect for arbitrary degree \(n\). O. \Sp{Perron} found a particularly simple argument in the paper ``Über Gleichungen ohne Affekt,''\Qm{43} Heidelberger Berichte of 1923. The other papers to be considered are listed at the beginning of that paper.}\Qt{43}{``On equations without affect''}.

\NFolio{FR1}{389}\Head{\SecKey{3.4-s14}\HeadMark{3.4-h1116}{§ 14. The General Equation of Degree n}§ 14. The General Equation of Degree \(n\).}
In the account of Galois theory we have developed, we started from a given equation with ``constant'' coefficients. Other accounts start by assuming that the coefficients \(a_1\), \(a_2\), \(\cdots\), \(a_n\) of the equation are, at least to begin with, \(n\) independent variables\Fn{Cf., for example, E. \Sp{Netto}'s book ``Substitutionentheorie und ihre Anwendung auf die Algebra,''\Qm{44} Leipzig (1882). The investigations by \Sp{Hilbert} and E. \Sp{Noether} mentioned in \Go{en-3.4-s13}{§ 13} start from the assumption that the coefficients are rational functions of a number of indeterminate parameters, with numerical coefficients in a number field \(\mathfrak{K}\) taken as the ground field.}\Qt{44}{``Theory of Substitutions and Its Application to Algebra''}, in which case the roots \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\) are also independent variables. We then speak of the ``\emph{general}'' \emph{equation of degree \(n\)}
\[\EqKey{en-eq-1117-1}f(z)=z^n+a_1z^{n-1}+a_2z^{n-2}+\cdots+a_n=0.\tag{1}\]
The field
\[\mathfrak{K}=(\mathfrak{R},a_1,a_2,\cdots,a_n)\tag{2}\]
is then no longer a number field but a ``\emph{function field},'' consisting of all rational functions of \(a_1\), \(a_2\), \(\cdots\), \(a_n\) with rational numerical coefficients. A root \(\theta\) of equation \Go{en-eq-1117-1}{(1)} becomes an ``\emph{algebraic function}'' of the \(n\) arguments \(a\). The principles of Galois theory remain valid for the general equation of degree \(n\). All the group-theoretic developments are unaffected, since it makes no difference whether the permutations act on \(n\) constant or \(n\) variable quantities \(\theta\). The splitting field \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\), which can also be defined as the field \((\mathfrak{R},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\)\Fn{Just note that \(a_1\), \(a_2\), \(\cdots\), \(a_n\) are the elementary symmetric functions of the \(\theta\), and so are already contained in the field \((\mathfrak{R},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\).}, is again a ``function field.'' In such fields the notion of ``equality,'' that is, ``\emph{identity},'' of functions takes the place of ``equality of numbers'' in number fields.

Now use \(n\) pairwise distinct rational integers \(\gamma\) to form the function
\[\EqKey{en-eq-1118-3}\eta=\gamma_1\theta_1+\gamma_2\theta_2+\cdots+\gamma_n\theta_n\tag{3}\]
of this field. Under the \(n!\) distinct permutations of the \(\theta\) it goes over into \(n!\) pairwise distinct functions \(\eta_1=\eta\), \(\eta_2\), \(\eta_3\), \(\cdots\), \(\eta_{n!}\). We can also construct them by leaving the \(\theta\) unchanged and subjecting the numbers \(\gamma_1\), \(\gamma_2\), \(\cdots\), \(\gamma_n\) to all \(n!\) permutations. The equation set up with an additional variable \(Z\)
\[F(Z)=(Z-\eta_1)(Z-\eta_2)\cdots(Z-\eta_{n!})=0,\tag{4}\]
when arranged in descending powers of \(Z\), gives an ``\emph{equation in \(\mathfrak{K}\)}'' by the fundamental theorem on symmetric functions,
\[\EqKey{en-eq-1118-5}F(Z)=Z^{n!}+b_1Z^{n!-1}+b_2Z^{n!-2}+\cdots+b_{n!}=0.\tag{5}\]
\NFolio{FR1}{390}\emph{This equation is certainly irreducible in \(\mathfrak{K}\) as long as the \(\theta\) remain independent variables.} For if \(F(Z)\) were reducible, let \(\varphi(Z)\) be a divisor of \(F(Z)\) of degree less than \(n!\), with coefficients in \(\mathfrak{K}\), having the function \(\eta\) as a root. In the equation \(\varphi(\eta)=0\), substitute the expression \Go{en-eq-1118-3}{(3)} for \(\eta\) and the expressions in the \(a\) for the coefficients, then substitute the expressions in the \(\theta\) for these. This gives an equation that holds identically in the ``independent'' variables \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\). It must therefore remain valid unchanged if we subject the \(\theta\) to any of the \(n!\) permutations. The coefficients in \(\varphi(\eta)\), being symmetric in the \(\theta\), remain unchanged, while \(\eta\) can be carried into any of the functions \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{n!}\). Thus the equation \(\varphi(Z)=0\) has all \(n!\) distinct functions \(\eta\) as roots and, contrary to our assumption, has degree \(n!\). \emph{Since equation \Go{en-eq-1118-5}{(5)} is irreducible, it therefore gives a Galois resolvent of the general equation \(f(z)=0\) of degree \(n\), which has as its Galois group the symmetric group \(\mathfrak{G}_{n!}\) of all \(n!\) permutations of the \(\theta\) and is therefore to be called ``without an affect.''}

By carrying over the developments on \Go{en-f-FR1-360}{pp. 360} ff. we can show that the splitting field \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) can also be represented in the form \((\mathfrak{K},\eta)\) by adjoining the number \Go{en-eq-1118-3}{(3)} to \(\mathfrak{K}\). It is an algebraic function field of degree \(n!\) over \(\mathfrak{K}\), and each of its functions \(\zeta\) can be represented in one and only one way in the form
\[\zeta=c_0+c_1\eta+c_2\eta^2+\cdots+c_{n!-1}\eta^{n!-1},\tag{6}\]
where the \(c\) stand for quantities from the original field \(\mathfrak{K}\). Replacing \(\eta\) by any solution of equation \Go{en-eq-1118-5}{(5)} gives a transformation of \((\mathfrak{K},\eta)\) into itself, and all \(n!\) transformations, written as permutations of the \(\theta\), give the Galois group \(\mathfrak{G}_{n!}\) of the general equation of degree \(n\). The only equations that hold for the roots \(\theta\) have the form
\[\Psi(\theta_1,\theta_2,\cdots,\theta_n)=R(a_1,a_2,\cdots,a_n)\tag{7}\]
with a symmetric function of the \(\theta\) on the left and its rational expression in the \(a\) on the right. Every permutation of \(\mathfrak{G}_{n!}\) again carries such an equation into a valid equation. If we replace \(a_1\), \(a_2\), \(\cdots\), \(a_n\) by their expressions in the \(\theta\), the relation of course becomes an identity in the \(\theta\).

The developments in \Go{en-3.4-s10}{§ 10} carry over here, with no fundamental change in the reasoning, to a theory of ``\emph{single-form}'' and ``\emph{multiform functions}'' of the \(\theta\) and their associated groups \(\mathfrak{G}_\mu\). The functions in question are only rational functions \(\zeta(\theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) with coefficients in \(\mathfrak{K}\), that is, functions of the field \((\mathfrak{K},\eta)\). All the permutations of \(\mathfrak{G}_{n!}\) that transform an individual function \(\zeta\) of this kind into itself make up a divisor \(\mathfrak{G}_\mu\) of \(\mathfrak{G}_{n!}\), which is said to ``\emph{belong to the function \(\zeta\)}.'' Conversely, \(\zeta\) is called ``\emph{a function belonging to the divisor \(\mathfrak{G}_\mu\)}.'' If \(t\) is the index of the divisor \(\mathfrak{G}_\mu\), so that \(\mu\cdot t=n!\), then under all the permutations of \(\mathfrak{G}_{n!}\) the function \(\zeta\) goes over into \(t\) functions of distinct \NFolio{FR1}{391}form, again called ``\emph{conjugate}'' to one another. We may in this case say that the function \(\zeta\) is ``\emph{\(t\)-form}.'' The ``single-form'' functions are of course the symmetric functions of the \(\theta\). The function given in \Go{en-eq-1118-3}{(3)} is \(n!\)-form. On the other hand, the function \(\zeta=\theta_1\), for example, is \(n\)-form and belongs to the divisor \(\mathfrak{G}_{(n-1)!}\) consisting of all permutations of \(\theta_2\), \(\theta_3\), \(\cdots\), \(\theta_n\). Finally, \(\zeta=\theta_1+\theta_2\), for example, is a \(\frac{1}{2}n(n-1)\)-form function belonging to a group \(\mathfrak{G}_{2(n-2)!}\) that is easily characterized more closely. Its different forms are the sums \((\theta_i+\theta_k)\) with \(i\neq k\). Repeat the arguments of \Go{en-3.4-s10}{§ 10} in detail and you arrive again, in particular, at \Sp{Lagrange}'s theorem: \emph{Infinitely many functions belong to every divisor \(\mathfrak{G}_\mu\) of \(\mathfrak{G}_{n!}\). If \(\zeta\) is one of them, then every other such function, and indeed every function that belongs to a divisor containing \(\mathfrak{G}_\mu\), lies in the field \((\mathfrak{K},\zeta)\) and can therefore be expressed rationally in terms of \(\zeta\) with coefficients in \(\mathfrak{K}\).} This theorem is the chief tool in the further arguments of Galois theory.

In particular, we use Lagrange's theorem to develop the theory of the \emph{system of ``rational resolvents''} of the equation \(f(z)=0\) as in \Go{en-3.4-s11}{§ 11}. The problem of solving the equation \(f(z)=0\) completely is again replaced by that of finding a root of the Galois resolvent \(F(Z)=0\). It is a ``\emph{normal equation},'' so that with one root \(\eta\) all the roots are ``rationally known,'' that is, contained in the function field \((\mathfrak{K},\eta)\). The \emph{composition series} of the Galois group \(\mathfrak{G}_{n!}\) shows how the problem can be broken down into separate simpler steps in accordance with the theorem on \Go{en-f-FR1-383}{p. 383}. Now according to \Go{en-f-FR1-343}{p. 343} this series consists of just the three terms
\[\mathfrak{G}_{n!},\quad\mathfrak{G}_{\frac{1}{2}n!},\quad\mathfrak{G}_1\tag{8}\]
except in the single exceptional case \(n=4\), in which the composition series comprises the five terms
\[\mathfrak{G}_{24},\quad\mathfrak{G}_{12},\quad\mathfrak{G}_4,\quad\mathfrak{G}_2,\quad\mathfrak{G}_1\FnM{en10}.\tag{9}\]\FnT{en10}{The two lowest cases, \(n=1\) and \(n=2\), may be regarded as excluded.}The alternating group \(\mathfrak{G}_{\frac{1}{2}n!}\) was indeed a ``simple'' group: \emph{Thus, except in the case \(n=4\), Galois theory yields only the modest result that for the ``general'' equation of degree \(n\), as well as for every equation of that degree ``without an affect,'' the solution can be broken down into the solutions of two normal equations with ``simple'' Galois groups, namely an equation of the second degree and an equation of degree \(\frac{1}{2}n!\) whose Galois group is isomorphic to the alternating group \(\mathfrak{G}_{\frac{1}{2}n!}\).} The equation of the second degree has as one root a ``\emph{two-form function}'' of \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\) belonging to the alternating group \(\mathfrak{G}_{\frac{1}{2}n!}\). The simplest function of this kind is the ``\emph{product of differences}''
\[(\theta_1-\theta_2)(\theta_1-\theta_3)\cdots(\theta_1-\theta_n)(\theta_2-\theta_3)\cdots(\theta_{n-1}-\theta_n)\]
\NFolio{FR1}{392}and thus the square root \(\sqrt{D}\) of the discriminant \(D\) of the equation \(f(z)=0\). The equation of the second degree to be solved is therefore \(w^2=D\), where \(D\) is to be replaced by the rational expression for the discriminant in the coefficients \(a_1\), \(a_2\), \(\cdots\), \(a_n\).

If the equation \(F(Z)=0\) is to be reducible in the field \(\mathfrak{K}\), then by the preceding argument \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\) can no longer be independent of one another. Let the root \(\eta\) of equation \Go{en-eq-1118-5}{(5)} given in \Go{en-eq-1118-3}{(3)} satisfy the factor
\[G(Z)=0\tag{10}\]
of equation \Go{en-eq-1118-5}{(5)}. This factor has degree \(m\) and is irreducible in \(\mathfrak{K}\). We now assume \(m<n!\). The splitting field \((\mathfrak{K},\penalty300 \theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)=(\mathfrak{K},\penalty300 \eta)\) is therefore now an algebraic field of degree \(m\) over \(\mathfrak{K}\). Each of its functions \(\zeta\) can be written in one and only one way in the form
\[\EqKey{en-eq-1122-11}\zeta=c_0+c_1\eta+c_2\eta^2+\cdots+c_{m-1}\eta^{m-1}\tag{11}\]
with coefficients \(c\) in \(\mathfrak{K}\). The account on \Go{en-f-FR1-366}{pp. 366} ff. applies to the group \(\mathfrak{G}_m\) of transformations of this field into itself. Each function \Go{en-eq-1122-11}{(11)} is one of \(m\) conjugate functions, which need not be distinct, that are permuted among themselves by the transformations of \(\mathfrak{G}_m\). Written as a permutation group \(\mathfrak{G}_m\) of \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\), the group \(\mathfrak{G}_m\) is the Galois group of the equation \(f(z)=0\).

In this last form the group \(\mathfrak{G}_m\) is a proper divisor, of index \(q\), of the group \(\mathfrak{G}_{n!}\) of all permutations of the \(\theta\), where \(q\) is the height of the affect. If we form any function of the \(\theta\) belonging to \(\mathfrak{G}_m\) and hence having \(q\) forms (in terms of which, by Lagrange's theorem, all other functions of this kind can be expressed rationally with coefficients in \(\mathfrak{K}\)),
\[\zeta=\varphi(\theta_1,\theta_2,\cdots,\theta_n)\tag{12}\]
we have a function of the field \((\mathfrak{K},\eta)\) that is conjugate only to itself and thus is already a function \(c_0\) of \(\mathfrak{K}\). There is therefore an equation
\[\EqKey{en-eq-1123-13}\varphi(\theta_1,\theta_2,\cdots,\theta_n)=c_0\tag{13}\]
in which the function on the left takes on \(q\) different forms in all under the \(n!\) permutations of the \(\theta\), and so, since \(q>1\), is not symmetric. If we express \(c_0\) and the \(a_1\), \(a_2\), \(\cdots\), \(a_n\) occurring in the coefficients of \(\varphi\) in terms of the \(\theta\), namely as symmetric functions of the \(\theta\), then \Go{en-eq-1123-13}{(13)} gives an equation that holds for \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_n\) but is not symmetric in them,
\[\EqKey{en-eq-1123-14}\Phi(\theta_1,\theta_2,\cdots,\theta_n)=0\tag{14}\]
with rational numerical coefficients. It remains valid only under \(\mathfrak{G}_m\) and not when any of the other permutations of the \(\theta\) is applied. \emph{Equation \Go{en-eq-1123-14}{(14)}, then, does not hold identically in the \(\theta\) but expresses a relation binding the \(\theta\) to one another}, whose existence we inferred above for an equation \(f(z)=0\) with an ``affect.'' In this case a function \(\varphi(\theta_1,\penalty300 \theta_2,\penalty300 \cdots,\penalty300 \theta_n)\) belonging to the group \(\mathfrak{G}_m\) \NFolio{FR1}{393}is called an ``\emph{affect function}'' of the equation \(f(z)=0\). Thus the ``\emph{affect}'' of the equation \(f(z)=0\) can be characterized by saying \emph{that an affect function, though not yet symmetric in the \(\theta\), is equal in value to a function \(c_0\) occurring in the field \(\mathfrak{K}\).}

\Head{\SecKey{3.4-s15}\HeadMark{3.4-h1124}{§ 15. Solution of the General Equation of the Fourth Degree}§ 15. Solution of the General Equation of the Fourth Degree.}
According to \Go{en-f-FR1-391}{p. 391} the general equation of the fourth degree is the only one of the ``general equations'' whose solution led to a chain of more than two normal auxiliary equations, namely four normal equations, one cubic and three quadratic. In examining this case more closely we use the notation for the binary biquadratic form and its invariants from \Go{en-f-FR1-138}{pp. 138} ff. Let the coefficient \(a_0\) of the first term, however, be set equal to \(1\), so that the equation to be solved takes the form
\[\EqKey{en-eq-1125-1}z^4+4a_1z^3+6a_2z^2+4a_3z+a_4=0\tag{1}\]
and let its roots be called \(\theta_1\), \(\theta_2\), \(\theta_3\), \(\theta_4\) as in the foregoing developments. The three ``irrational invariants'' \(j_1\), \(j_2\), \(j_3\) are then given by
\[\EqKey{en-eq-1125-2}j_1=(\theta_1-\theta_2)(\theta_3-\theta_4),\quad j_2=(\theta_1-\theta_3)(\theta_4-\theta_2),\quad j_3=(\theta_1-\theta_4)(\theta_2-\theta_3).\tag{2}\]
The expressions \Go{en-eq-405-7}{(7)}, \Go{en-f-FR1-139}{p. 139}, hold for the two rational invariants \(g_2\), \(g_3\). The discriminant \(\Delta\) is given by \Go{en-eq-407-12}{(12)}, \Go{en-f-FR1-141}{p. 141}, as
\[\Delta=g_2^3-27g_3^2.\tag{3}\]
The ``product of differences'' of the roots can be written as the product \(j_1\cdot j_2\cdot j_3\) and, by the calculations on \Go{en-f-FR1-141}{pp. 141} ff., is related to the discriminant by the following equation.
\[\EqKey{en-eq-1125-4}j_1j_2j_3=16\sqrt{\Delta}.\tag{4}\]
We also note the two equations that follow from \Go{en-eq-403-3}{(3)} and \Go{en-eq-404-5}{(5)}, \Go{en-f-FR1-138}{p. 138}.
\[\EqKey{en-eq-1125-5}j_1+j_2+j_3=0,\quad j_1j_2+j_1j_3+j_2j_3=-12g_2.\tag{5}\]

The Galois group \(\mathfrak{G}_{24}\) of the general biquadratic equation \Go{en-eq-1125-1}{(1)} is isomorphic to the \emph{octahedral group}, and the alternating group \(\mathfrak{G}_{12}\) to the \emph{tetrahedral group} (cf. \Go{en-f-FR1-336}{pp. 336} and 344). The group \(\mathfrak{G}_{12}\) is the largest normal divisor of \(\mathfrak{G}_{24}\), and the \emph{auxiliary equation of the second degree} that we solve first corresponds to it.
\[\EqKey{en-eq-1126-6}w^2=\Delta.\tag{6}\]
To the field \(\mathfrak{K}=(\mathfrak{R},\penalty300 a_1,\penalty300 a_2,\penalty300 a_3,\penalty300 a_4)\) we must therefore first adjoin \(\sqrt{\Delta}\), which brings us to the field \((\mathfrak{K},\sqrt{\Delta})\). In \(\mathfrak{G}_{12}\) the group made up of the permutations
\[\EqKey{en-eq-1126-7}1,\quad(\theta_1,\theta_2)\cdot(\theta_3,\theta_4),\quad(\theta_1,\theta_3)\cdot(\theta_4,\theta_2),\quad(\theta_1,\theta_4)\cdot(\theta_2,\theta_3)\tag{7}\]
\NFolio{FR1}{394}is \(\mathfrak{G}_4\), the largest normal divisor, of index \(3\). It thus gives the \emph{cubic resolvent}. The three functions \Go{en-eq-1125-2}{(2)} belong to the group \(\mathfrak{G}_4\). They are themselves cyclically permuted by the permutation \((\theta_2,\theta_3,\theta_4)\) of period \(3\) contained in \(\mathfrak{G}_{12}\) and so are conjugate. By \Go{en-eq-1125-5}{(5)} and \Go{en-eq-1125-4}{(4)}, the \emph{cubic normal equation} they satisfy takes the form
\[\EqKey{en-eq-1126-8}w^3-12g_2w-16\sqrt{\Delta}=0.\tag{8}\]
By Cardano's formula (\Go{en-f-FR1-178}{p. 178}) the solutions \(j\) are given by
\[j=2\sqrt[3]{\sqrt{\Delta}+3i\sqrt{3}g_3}+2\sqrt[3]{\sqrt{\Delta}-3i\sqrt{3}g_3}\tag{9}\]
where the product of the two cube roots is equal to \(g_2\).

If we adjoin \(j=j_1\) to the field \((\mathfrak{K},\sqrt{\Delta})\), then by Lagrange's theorem (\Go{en-f-FR1-391}{p. 391}), \(j_2\) and \(j_3\) are also contained in \((\mathfrak{K},\sqrt{\Delta},j)\). This is very easy to check. By \Go{en-eq-404-5}{(5)}, \Go{en-f-FR1-138}{p. 138}, we have
\[\EqKey{en-eq-1127-10}(j_1-j_2)(j_1-j_3)\cdot(j_3-j_2)=432g_3.\tag{10}\]
For the product of the first two factors on the left, \Go{en-eq-1125-5}{(5)}, \Go{en-eq-1125-4}{(4)}, and equation \Go{en-eq-1126-8}{(8)} with \(w=j_1\) give
\[(j_1-j_2)(j_1-j_3)=2j_1^2+j_2j_3=2j_1^2+\frac{16\sqrt{\Delta}}{j_1}=\frac{24g_2j_1+48\sqrt{\Delta}}{j_1}\]
so that \Go{en-eq-1127-10}{(10)} gives
\[j_3-j_2=\frac{18g_3j}{g_2j_1+2\sqrt{\Delta}}=-\frac{4g_2^2}{3g_3}-\frac{\sqrt{\Delta}}{3g_3}j_1+\frac{g_2}{6g_3}j_1^2.\]
Since, further, \(j_3+j_2=-j_1\), the expressions for \(j_2\) and \(j_3\) in the field \((\mathfrak{K},\sqrt{\Delta},j)\) are
\[\left\{\begin{aligned}12g_3j_2&=+8g_2^2-(6g_3-2\sqrt{\Delta})j-g_2j^2,\\12g_3j_3&=-8g_2^2-(6g_3+2\sqrt{\Delta})j+g_2j^2.\end{aligned}\right.\tag{11}\]

In \(\mathfrak{G}_4\) there are three largest normal divisors \(\mathfrak{G}_2\), \(\mathfrak{G}_2'\), \(\mathfrak{G}_2''\), which can be generated by the three permutations of period \(2\) listed in \Go{en-eq-1126-7}{(7)}, to be denoted by \(S\), \(S'\), \(S''\). The three functions
\[\EqKey{en-eq-1128-12}\begin{gathered}\zeta=\theta_1+\theta_2-\theta_3-\theta_4,\quad\zeta'=\theta_1-\theta_2+\theta_3-\theta_4,\\\zeta''=\theta_1-\theta_2-\theta_3+\theta_4\end{gathered}\tag{12}\]
belong to \(S\), \(S'\), \(S''\) in the sense that, for example, \(\zeta\) goes over into itself under \(S\) and changes sign when \(S'\) or \(S''\) is applied\Fn{\(\zeta\) is a six-form function with the six forms \(\pm\zeta\), \(\pm\zeta'\), \(\pm\zeta''\). It therefore belongs to a group \(\mathfrak{G}_4\), namely the group consisting of \(1\), \((\theta_1,\theta_2)\), \((\theta_3,\theta_4)\), \(S\). Nevertheless, \((\mathfrak{K},\penalty300 \sqrt{\Delta},\penalty300 j,\penalty300 \zeta)\) is of course the same field we get from \((\mathfrak{K},\sqrt{\Delta},j)\) by adjoining a function belonging to \(\mathfrak{G}_2\).}.

We use the following calculation to express \(\zeta^2\) as a function in the field \((\mathfrak{K},\sqrt{\Delta},j)\). From the first equation \Go{en-eq-1128-12}{(12)} and the equation
\[\theta_1+\theta_2+\theta_3+\theta_4=-4a_1\]
\NFolio{FR1}{395}it follows readily that
\[\EqKey{en-eq-1129-13}\zeta^2-16a_1^2=-4(\theta_1+\theta_2)(\theta_3+\theta_4).\tag{13}\]
On the other hand, \Go{en-eq-1125-2}{(2)} and the expression for the coefficient \(6a_2\) of the equation in terms of the roots give
\[\begin{aligned}j_2-j_3&=(\theta_1+\theta_2)(\theta_3+\theta_4)-2(\theta_1\theta_2+\theta_3\theta_4),\\6a_2&=(\theta_1+\theta_2)(\theta_3+\theta_4)+(\theta_1\theta_2+\theta_3\theta_4),\end{aligned}\]
so that we find
\[j_2-j_3+12a_2=3(\theta_1+\theta_2)(\theta_3+\theta_4).\]
From \Go{en-eq-1129-13}{(13)} it follows that
\[3\zeta^2+4(j_2-j_3)-48(a_1^2-a_2)=0\tag{14}\]
so that \(\zeta\) is the solution of the following \emph{equation of the second degree in} \((\mathfrak{K},\sqrt{\Delta},j)\).
\[\EqKey{en-eq-1129-15}9g_3w^2=(144g_3(a_1^2-a_2)-16g_2^2)-4\sqrt{\Delta}j+2g_2j^2.\tag{15}\]
After solving this equation and adjoining \(\zeta\), we reach the field \((\mathfrak{K},\penalty300 \sqrt{\Delta},\penalty300 j,\penalty300 \zeta)\). When the permutation \((\theta_2,\theta_3,\theta_4)\) is applied, the function \(\zeta\) goes over into \(\zeta'\), while \(j_1\), \(j_2\), \(j_3\) are permuted cyclically. The function \(\zeta'\) therefore satisfies the equation
\[3\zeta'^2+4(j_3-j_1)-48(a_1^2-a_2)=0\tag{16}\]
so that \Go{en-eq-1126-6}{(6)}, \Go{en-eq-1126-8}{(8)}, and \Go{en-eq-1129-15}{(15)} are followed by the \emph{last quadratic auxiliary equation},
\[9g_3w^2=(144g_3(a_1^2-a_2)+8g_2^2)+(18g_3+2\sqrt{\Delta})j-g_2j^2.\tag{17}\]

Adjoining the root \(\zeta'\) of this equation of the second degree, which is irreducible in \((\mathfrak{K},\penalty300 \sqrt{\Delta},\penalty300 j,\penalty300 \zeta)\), gives us the splitting field \((\mathfrak{K},\penalty300 \sqrt{\Delta},\penalty300 j,\penalty300 \zeta,\penalty300 \zeta')\) of the biquadratic equation \Go{en-eq-1125-1}{(1)}. First of all, the function \(\zeta''\) must therefore also belong to this field. We can find the expression for \(\zeta''\) as follows. By \Go{en-eq-1128-12}{(12)} the product of \(\zeta\), \(\zeta'\), \(\zeta''\) is a symmetric polynomial with integer coefficients in the \(\theta\), homogeneous of the third degree and containing, in particular, the term \(\theta_1^3\). By a theorem on \Go{en-f-FR1-107}{p. 107}, therefore, \(\zeta\cdot\zeta'\cdot\zeta''\) is a polynomial of the third degree with integer coefficients in \(4a_1\), \(6a_2\), \(4a_3\), \(a_4\), isobaric of weight \(3\). We can thus set
\[\zeta\cdot\zeta'\cdot\zeta''=\alpha(4a_1)^3+\beta(4a_1\cdot 6a_2)+\gamma 4a_3\]
where \(\alpha\), \(\beta\), \(\gamma\) are integers. Substituting the \(\theta\) on the right and left gives an identity in these \(\theta\), and a few particular choices of values for the \(\theta\) allow us to determine \(\alpha\), \(\beta\), and \(\gamma\). We find
\[\zeta\cdot\zeta'\cdot\zeta''=-64a_1^3+96a_1a_2-32a_3.\tag{18}\]
Of course, each of the \(\theta\) is now also ``rationally known.'' From
\[-4a_1=\theta_1+\theta_2+\theta_3+\theta_4\]
\NFolio{FR1}{396}and the three equations \Go{en-eq-1128-12}{(12)} they are calculated as follows.
\[\left\{\begin{aligned}4\theta_1&=-4a_1+\zeta+\zeta'+\zeta'',\\4\theta_2&=-4a_1+\zeta-\zeta'-\zeta'',\\4\theta_3&=-4a_1-\zeta+\zeta'-\zeta'',\\4\theta_4&=-4a_1-\zeta-\zeta'+\zeta''.\end{aligned}\right.\tag{19}\]

There remains the question of what part the cubic equation found in \Go{en-eq-413-30}{(30)}, \Go{en-f-FR1-143}{p. 143},
\[\EqKey{en-eq-1131-20}4z^3-g_2z-g_3=0\tag{20}\]
with the roots \(e_1\), \(e_2\), \(e_3\) given by
\[12e_1=j_2-j_3,\quad 12e_2=j_3-j_1,\quad 12e_3=j_1-j_2,\]
plays in the Galois theory of the biquadratic equation. Above (\Go{en-f-FR1-352}{p. 352}) we found in \(\mathfrak{G}_{24}\) three conjugate imprimitive divisors \(\mathfrak{G}_8\), which came from the normal divisor \(\mathfrak{G}_4\) by adding the three conjugate cyclic groups \(\mathfrak{G}_4\), and whose intersection was the normal divisor \(\mathfrak{G}_4\). The functions \(e_1\), \(e_2\), \(e_3\) belong to these three groups \(\mathfrak{G}_8\). In the sense of \Go{en-f-FR1-382}{p. 382}, equation \Go{en-eq-1131-20}{(20)} is therefore a ``partial resolvent'' of the biquadratic equation, and solving it leads from \(\mathfrak{G}_{24}\) straight to the normal divisor \(\mathfrak{G}_4\), bypassing \(\mathfrak{G}_{12}\). Equation \Go{en-eq-1131-20}{(20)} is \emph{not} a normal equation. Its third root is ``rationally known'' only after two of its roots have been adjoined. Resolvent \Go{en-eq-1131-20}{(20)} could therefore not occur on the path laid out by the composition series.

\Head{\SecKey{3.4-s16}\HeadMark{3.4-h1132}{§ 16. Solution of the General Equation of the Third Degree}§ 16. Solution of the General Equation of the Third Degree.}
The solution of the general equation of the third degree can likewise serve as a welcome example of Galois theory, all the more because certain points that emerge here become fundamental in the next chapter and so lead into the developments to follow. We write the general cubic equation in the form
\[\EqKey{en-eq-1133-1}f(z)=z^3+a_1z^2+a_2z+a_3=0\tag{1}\]
and by \Go{en-eq-335-14}{(14)}, \Go{en-f-FR1-110}{p. 110}, we have the following expression for its discriminant.
\[\EqKey{en-eq-1133-2}D=a_1^2a_2^2+18a_1a_2a_3-4a_1^3a_3-4a_2^3-27a_3^2.\tag{2}\]
We define the square root of \(D\) as the product of differences of the three roots \(\theta_1\), \(\theta_2\), \(\theta_3\), by writing
\[\sqrt{D}=(\theta_1-\theta_2)(\theta_2-\theta_3)(\theta_3-\theta_1).\tag{3}\]

We can use \(\eta=\theta_1-\theta_2\) as a six-form function of the roots. Its six forms are
\[\EqKey{en-eq-1134-4}\eta=\eta_1=\theta_1-\theta_2,\quad\eta_2=\theta_2-\theta_3,\quad\eta_3=\theta_3-\theta_1\tag{4}\]
and \(-\eta_1\), \(-\eta_2\), \(-\eta_3\). Express the elementary symmetric functions of the six \(\eta\) in terms of the \(\theta\) and then in terms of \(a_1\), \(a_2\), \(a_3\), and we find that \NFolio{FR1}{397}\(\eta\) is a root of the Galois resolvent
\[\EqKey{en-eq-1134-5}Z^6-(2a_1^2-6a_2)Z^4+(a_1^4-6a_1^2a_2+9a_2^2)Z^2-D=0,\tag{5}\]
which is irreducible in the field \(\mathfrak{K}=(\mathfrak{R},\penalty300  a_1,\penalty300  a_2,\penalty300  a_3)\). After adjoining \(\sqrt{D}\) this equation becomes reducible in the field \(\left(\mathfrak{K}, \sqrt{D}\right)\) and splits into the two cubic normal equations
\[\EqKey{en-eq-1134-6}Z^3-(a_1^2-3a_2)Z\mp\sqrt{D}=0\tag{6}\]
whose Galois group is the alternating group \(\mathfrak{G}_3\). Equation \Go{en-eq-1134-6}{(6)} with the upper sign in the last term,
\[\EqKey{en-eq-1134-7}F_1(Z)=Z^3-(a_1^2-3a_2)Z-\sqrt{D}=0,\tag{7}\]
has the three roots \(\eta_1=\eta\), \(\eta_2\), \(\eta_3\) listed in \Go{en-eq-1134-4}{(4)}.

Since equation \Go{en-eq-1134-7}{(7)} has Galois group \(\mathfrak{G}_3\), the square root of its discriminant \(D_1\) must already belong to the field \((\mathfrak{K}, \sqrt{D})\). Indeed, by formula \Go{en-eq-1133-2}{(2)}, we find the discriminant of equation \Go{en-eq-1134-7}{(7)} to be
\[\EqKey{en-eq-1135-8}D_1=4(a_1^2-3a_2)^3-27D=(2a_1^3-9a_1a_2+27a_3)^2\tag{8}\]
and, after determining a sign,
\[\sqrt{D_1}=(\eta_1-\eta_2)(\eta_2-\eta_3)(\eta_3-\eta_1)=2a_1^3-9a_1a_2+27a_3.\tag{9}\]
Since equation \Go{en-eq-1134-7}{(7)} is a normal equation, the other two roots \(\eta_2\) and \(\eta_3\), for example, must be expressible rationally in terms of the root \(\eta_1=\eta\) with coefficients in \((\mathfrak{K}, \sqrt{D})\). Since \(F_1'(\eta_1)=F_1'(\eta)=(\eta_1-\eta_2)(\eta_1-\eta_3)\), we have
\[\eta_3-\eta_2=\frac{\sqrt{D_1}}{F_1'(\eta)},\quad \eta_3+\eta_2=-\eta_1=-\eta\]
from which we get the desired expressions for \(\eta_2\) and \(\eta_3\) in the form
\[2\eta_2=-\eta-\frac{\sqrt{D_1}}{F_1'(\eta)},\quad 2\eta_3=-\eta+\frac{\sqrt{D_1}}{F_1'(\eta)}.\tag{10}\]
In the form
\[\eta_2, \eta_3=-\frac{3\eta^3-(a_1^2-3a_2)\eta\pm(2a_1^3-9a_1a_2+27a_3)}{6\eta^2-2(a_1^2-3a_2)}\tag{11}\]
these equations correspond to the fact that all the solutions of the Galois resolvent \Go{en-eq-1134-5}{(5)} can be expressed rationally in terms of one of them with coefficients in \(\mathfrak{K}\).

The task that now remains is to solve the cubic normal equation \Go{en-eq-1134-7}{(7)} with the ``simple'' Galois group \(\mathfrak{G}_3\). Carrying it out leads to important new ideas. The solution is found through a \emph{cube root}, that is, through the \emph{solution of a pure equation \(w^3=c\)} of the third degree. Such an equation cannot belong to the ``rational resolvents'' of the given cubic \NFolio{FR1}{398}equation, for otherwise its roots, and with them their quotients, the complex third roots of unity
\[\EqKey{en-eq-1136-12}\varepsilon=\frac{-1+i\sqrt{3}}{2},\quad \varepsilon^2=\frac{-1-i\sqrt{3}}{2}\tag{12}\]
would belong to the splitting field of equation \Go{en-eq-1133-1}{(1)}. But this field \((\mathfrak{R},\penalty300  \theta_1,\penalty300  \theta_2,\penalty300  \theta_3)\) consists of the rational functions of the ``independent variables'' \(\theta\) with rational numerical coefficients and thus does not contain the complex roots of unity \Go{en-eq-1136-12}{(12)}. So if we use a ``pure'' equation \(w^3=c\) here to solve our cubic equation \Go{en-eq-1133-1}{(1)}, the former is to be called an ``\emph{irrational resolvent}'' of the cubic equation. The third roots of unity \Go{en-eq-1136-12}{(12)}, in the sense of \Go{en-f-FR1-380}{p. 380}, are ``\emph{accessory irrationalities},'' with whose help we construct the ``natural'' irrationalities we are looking for.

The calculation goes as follows. Adjoin \(\varepsilon\) to the field \(\mathfrak{K}\) and form in the corresponding splitting field \((\mathfrak{K}, \varepsilon, \eta)\) the functions
\[\EqKey{en-eq-1137-13}w_1=\eta_1+\varepsilon\eta_2+\varepsilon^2\eta_3,\quad w_2=\eta_1+\varepsilon^2\eta_2+\varepsilon\eta_3\tag{13}\]
which we will call ``\emph{Lagrange solvents}''\Fn{Cf. \Sp{Lagrange}'s paper cited on \Go{en-f-FR1-379}{p. 379}. The old name was ``Lagrange resolvent.'' This is unsuitable, however, since the term ``resolvent'' has been reserved for another meaning.}. Then
\[w_1^3=\eta_1^3+\eta_2^3+\eta_3^3+6\eta_1\eta_2\eta_3+3\varepsilon A+3\varepsilon^2B\]
where \(A\) and \(B\) stand for
\[A=\eta_1^2\eta_2+\eta_2^2\eta_3+\eta_3^2\eta_1,\quad B=\eta_1\eta_2^2+\eta_2\eta_3^2+\eta_3\eta_1^2.\]
Now from the form of equation \Go{en-eq-1134-7}{(7)} we have, by \Go{en-eq-317-14}{(14)}, \Go{en-f-FR1-103}{p. 103},
\[\eta_1^3+\eta_2^3+\eta_3^3+6\eta_1\eta_2\eta_3=9\sqrt{D}\]
while for the expressions \(A\) and \(B\) we have the equations
\[A+B=-3\sqrt{D},\quad A-B=-\sqrt{D_1}.\]
We thereupon calculate the expressions for \(w_1^3\) and, similarly, for \(w_2^3\),
\[\EqKey{en-eq-1137-14}w_1^3=\frac{3}{2}\left(9\sqrt{D}-i\sqrt{3}\sqrt{D_1}\right),\quad w_2^3=\frac{3}{2}\left(9\sqrt{D}+i\sqrt{3}\sqrt{D_1}\right).\tag{14}\]
and we should keep in mind that \(\sqrt{D_1}\) belongs to the field \(\mathfrak{K}\). From \Go{en-eq-1137-13}{(13)}, or from \Go{en-eq-1137-14}{(14)} with the help of \Go{en-eq-1135-8}{(8)}, it follows that
\[\EqKey{en-eq-1137-15}w_1\cdot w_2=3(a_1^2-3a_2).\tag{15}\]

The pure cubic equations \Go{en-eq-1137-14}{(14)} are the ``\emph{irrational resolvents}'' of the cubic equation, by means of which equation \Go{en-eq-1134-7}{(7)} was to be solved. The roots \(w_1\) and \(w_2\) are paired uniquely by \Go{en-eq-1137-15}{(15)}. If \(w_1\), \(w_2\) is a first pair of roots satisfying this relation \Go{en-eq-1137-15}{(15)}, there are two further pairs \(\varepsilon w_1\), \(\varepsilon^2w_2\) and \(\varepsilon^2w_1\), \(\varepsilon w_2\). From \Go{en-eq-1137-13}{(13)} and \(\eta_1+\eta_2+\eta_3=0\) we now have
\[3\eta_1=w_1+w_2,\quad 3\eta_2=\varepsilon^2w_1+\varepsilon w_2,\quad 3\eta_3=\varepsilon w_1+\varepsilon^2w_2.\tag{16}\]
\NFolio{FR1}{399}With the sums on the right, then, we return to ``natural irrationalities'' of the cubic equation \Go{en-eq-1133-1}{(1)}. Finally, for the roots of equation \Go{en-eq-1133-1}{(1)} we have
\[3\theta_1=\eta_1-\eta_3-a_1,\quad 3\theta_2=\eta_2-\eta_1-a_1,\quad 3\theta_3=\eta_3-\eta_2-a_1.\tag{17}\]

As far as the form of the calculation goes, it is a little simpler still to start directly from equation \Go{en-eq-1133-1}{(1)} without using the Galois resolvent \Go{en-eq-1134-5}{(5)}. After adjoining \(\sqrt{D}\), equation \Go{en-eq-1133-1}{(1)} itself becomes a normal equation with Galois group \(\mathfrak{G}_3\). The solutions \(\theta_2\) and \(\theta_3\) can then be expressed as follows, rationally in terms of \(\theta_1=\theta\) with coefficients in \((\mathfrak{K}, \sqrt{D})\).
\[2\theta_2=-a_1-\theta-\frac{\sqrt{D}}{f'(\theta)},\quad 2\theta_3=-a_1-\theta+\frac{\sqrt{D}}{f'(\theta)}.\tag{18}\]
For the Lagrange solvents we use
\[v_1=\theta_1+\varepsilon\theta_2+\varepsilon^2\theta_3,\quad v_2=\theta_1+\varepsilon^2\theta_2+\varepsilon\theta_3\tag{19}\]
which satisfy pure cubic equations in \((\mathfrak{K}, \varepsilon, \sqrt{D})\).

\selectlanguage{english}\frenchspacing
\UnitStart{3.5}{PART THREE, CHAPTER 5}{3.5. Algebraically Solvable Equations}
\Source{Braunschweig: Vieweg, 1924, pp.~399--461}
\PaperTitle{Chapter Five.\NL Algebraically Solvable Equations.}
\Head{\SecKey{3.5-s1}\HeadMark{3.5-h1140}{§ 1. Roots of Unity and Cyclotomic Equations}§ 1. Roots of Unity and Cyclotomic Equations.}
Whereas the main theorem of Galois theory (\Go{en-f-FR1-383}{p. 383}) at first yielded little for solving the general equation of degree \(n\), or for any equation of that degree without an affect, the theorem can be much more important for equations of degree \(n\) whose Galois group is neither the symmetric group \(\mathfrak{G}_{n!}\) nor the alternating group \(\mathfrak{G}_{\frac{1}{2}n!}\). In this respect the so-called ``cyclotomic equations,'' whose theory \Sp{Gauss} created in the sectio septima of the ``Disquisitiones arithmeticae,'' provide important examples and are at the same time of fundamental importance for further classes of equations that concern us here. The line of reasoning in Gauss's theory accords with the general conceptions of the Galois theory of equations, so that Gauss's treatment of the cyclotomic equations anticipates that theory. We begin here with an account of the definition, irreducibility, and discriminant of the cyclotomic equations.

By a ``root of unity of degree \(n\),'' or briefly an ``\emph{\(n\)th root of unity},'' we mean any real or complex number satisfying the equation of degree \(n\)
\[\EqKey{en-eq-1142-1}g(z)=z^n-1=0.\tag{1}\]
Since the equation \(g'(z)=nz^{n-1}=0\) has no root in common with \Go{en-eq-1142-1}{(1)}, \Go{en-eq-1142-1}{(1)} has no multiple root, so there are exactly \(n\) distinct \NFolio{FR1}{400}\(n\)th roots of unity. In transcendental form these are the \(n\) numbers
\[\EqKey{en-eq-1142-2}1, e^{\frac{2i\pi}{n}}, e^{2\frac{2i\pi}{n}}, e^{3\frac{2i\pi}{n}}, \cdots, e^{(n-1)\frac{2i\pi}{n}}.\tag{2}\]
If we write, for short,
\[e^{\frac{2i\pi}{n}}=\varepsilon\tag{3}\]
then all \(n\) roots of unity of degree \(n\) are given by the powers
\[\EqKey{en-eq-1142-4}\varepsilon^0=1, \varepsilon, \varepsilon^2, \varepsilon^3, \cdots, \varepsilon^{n-1}.\tag{4}\]
For any two integers \(k\) and \(l\) the powers \(\varepsilon^k\) and \(\varepsilon^l\) are equal or unequal according as \(k\equiv l \pmod{n}\) holds or does not. Obviously, the product and the quotient of two \(n\)th roots of unity are always \(n\)th roots of unity again.

The points representing the \(n\) numbers \Go{en-eq-1142-2}{(2)} in the plane of the complex variable \(z\) give the vertices of a regular polygon of \(n\) sides inscribed in the circle of radius 1 about the origin. They therefore divide the circle into \(n\) equal parts. Hence equation \Go{en-eq-1142-1}{(1)} is called the ``\emph{reducible cyclotomic equation of degree \(n\)}.'' It is always reducible in the rational field \(\mathfrak{R}\), since for every \(n>1\) we have
\[g(z)=(z-1)(z^{n-1}+z^{n-2}+\cdots+z+1).\tag{5}\]
The case \(n=1\) is set aside as irrelevant.

If \(k\) is one of the \(\varphi(n)\) numbers in the sequence 1, 2, 3, \(\cdots\), \(n-1\) that are coprime to \(n\)\Fn{The number \(\varphi(n)\) is given by \Go{en-eq-722-3}{(3)}, \Go{en-f-FR1-265}{p. 265}.}, then \(\varepsilon^k\) is called a ``\emph{primitive \(n\)th root of unity}.'' For brevity we put \(\varphi(n)=m\) and denote the \(m\) primitive \(n\)th roots of unity by
\[\EqKey{en-eq-1144-6}\varepsilon_1=\varepsilon, \varepsilon_2, \varepsilon_3, \cdots, \varepsilon_m\tag{6}\]
say in the order in which the numbers \(k\) occur in the sequence 1, 2, \(\cdots\), \(n-1\). No two of the numbers 0, \(k\), \(2k\), \(3k\), \(\cdots\), \((n-1)k\) are congruent \(\mkern-8mu\mon{n}\), so these numbers can also serve as ``representatives'' of the \(n\) classes of numbers incongruent \(\mkern-8mu\mon{n}\) (cf. \Go{en-f-FR1-265}{p. 265}). It follows that \emph{if \(\varepsilon_l=\varepsilon^k\) is any primitive \(n\)th root of unity, then the powers}
\[\EqKey{en-eq-1144-7}\varepsilon_l^0=1, \varepsilon_l, \varepsilon_l^2, \varepsilon_l^3, \cdots, \varepsilon_l^{n-1}\tag{7}\]
\emph{represent all \(n\) roots of unity of this degree \(n\).} For a primitive \(n\)th root of unity \(\varepsilon_l\), \(\varepsilon_l^n\) is the lowest power with positive exponent that is equal to 1. The \(m\) primitive \(n\)th roots of unity are given again in the sequence \Go{en-eq-1144-7}{(7)} by the exponents \(k'\) that are coprime to \(n\). We infer the theorem \emph{that if \(k\) is coprime to \(n\), then \(\varepsilon_1^k\), \(\varepsilon_2^k\), \(\cdots\), \(\varepsilon_m^k\) are again the \(m\) primitive \(n\)th roots of unity in some order.}

\NFolio{FR1}{401}Now let \(t\) be any divisor of \(n\), and let \(n=t\cdot n'\). Among the \(n\) numbers 0, 1, 2, \(\cdots\), \(n-1\), the \(n'\) numbers 0, \(t\), \(2t\), \(3t\), \(\cdots\), \((n'-1)t\) then have the divisor \(t\) in common with \(n\). To these numbers belong the \(n'\) roots of unity of degree \(n\),
\[\varepsilon^0=1, \varepsilon^t, \varepsilon^{2t}, \varepsilon^{3t}, \cdots, \varepsilon^{(n'-1)t},\tag{8}\]
which, whenever \(t>1\), are called ``\emph{imprimitive \(n\)th roots of unity}.'' These are of course simply all the roots of unity of degree \(n'=\frac{n}{t}\), including in particular the \(\varphi(n')=\varphi\left(\frac{n}{t}\right)\) primitive roots of unity of degree \(n'\). The latter are characterized by the fact that the \(n'\)th power of each is the lowest power with positive exponent that equals 1. Thus the numbers \Go{en-eq-1142-4}{(4)} include the \(\varphi(n')\) primitive roots of unity for every divisor \(n'\) of \(n\), including \(n'=1\) and \(n'=n\). On the other hand, this also exhausts the roots of unity \Go{en-eq-1142-4}{(4)}, since each is associated with a definite divisor \(n'\) of \(n\) as a primitive root of unity of degree \(n'\). We get the equation
\[\sum_{t}\varphi\left(\frac{n}{t}\right)=n\tag{9}\]
where the sum runs over all divisors \(t\) of \(n\), including \(t=1\) and \(t=n\)\Fn{Cf. ``Dirichlet-Dedekind,'' p. 25.}.

We have the following theorem: \emph{The \(m=\varphi(n)\) primitive \(n\)th roots of unity \Go{en-eq-1144-6}{(6)} satisfy an equation}
\[\EqKey{en-eq-1146-10}f(z)=z^m+a_1z^{m-1}+a_2z^{m-2}+\cdots+a_m=0\tag{10}\]
\emph{of degree \(m\) with integer coefficients, which, subject to justification later on, we call the ``irreducible cyclotomic equation of degree \(n\).''} It is easy to prove by complete induction that the coefficients \(a\) are integers. To begin with, the theorem is evident in the case of a prime degree \(n=p\), since here we have
\[\EqKey{en-eq-1146-11}f(z)=z^{p-1}+z^{p-2}+\cdots+z+1=0\tag{11}\]
as the equation for the \((p-1)\) primitive roots of unity. If \(n=p^{\nu}\) is a prime power with \(\nu>1\), besides the \((p^{\nu}-p^{\nu-1})\) primitive roots of unity there are \(p^{\nu-1}\) imprimitive ones, which are simply all \(p^{\nu-1}\) roots of unity of degree \(p^{\nu-1}\). For the irreducible cyclotomic equation of degree \(p^{\nu}\) it follows that
\[\EqKey{en-eq-1146-12}\begin{gathered} f(z)=\frac{z^{p^{\nu}}-1}{z^{p^{\nu-1}}-1} \\ =z^{(p-1)p^{\nu-1}}+z^{(p-2)p^{\nu-1}}+z^{(p-3)p^{\nu-1}}+\cdots+z^{p^{\nu-1}}+1=0. \end{gathered}\tag{12}\]
Now suppose the theorem is already known to hold for every degree with at least one fewer prime factor than \(n\). It remains to show that it holds for \(n\) as well. But we have
\[g(z)=z^n-1=f(z)\cdot h(z)\tag{13}\]
\NFolio{FR1}{402}where \(f(z)\) is the left-hand side of equation \Go{en-eq-1146-10}{(10)} and \(h(z)\) is the product of the left-hand sides of all the irreducible cyclotomic equations for the degrees that are proper divisors of \(n\). Thus \(h(z)\) is a polynomial with integer coefficients of degree \((n-m)\) with highest term \(z^{n-m}\). Dividing \(g(z)\) by \(h(z)\) therefore also gives integer coefficients \(a\) for \(f(z)\), which proves the theorem in general.

From \Go{en-eq-1146-11}{(11)} and \Go{en-eq-1146-12}{(12)} we have the following: \emph{The sum of all the primitive roots of unity of a prime degree \(p\) is \(-1\). The sum of all the primitive roots of unity of a degree \(p^{\nu}\) with \(\nu>1\) is \(0\).} It follows further \emph{that for the left-hand side \(f(z)\) of the irreducible cyclotomic equation of degree \(p^{\nu}\), including the case \(\nu=1\), the rule \(f(1)=p\) holds.} If \(n\) has at least two distinct prime factors, put
\[n=p_1^{\nu_1}\cdot p_2^{\nu_2}\cdot p_3^{\nu_3}\cdots.\tag{14}\]
Now \(g(z)\) is the product of the left-hand sides of the irreducible cyclotomic equations for all divisors \(t\) of \(n\). For the moment let us denote these equations by \(f_t(z)=0\). We then have
\[g(z)=\prod_{t}f_t(z).\]
If we leave out the divisor \(t=1\) and hence omit the factor \((z-1)\) from both sides of the last equation, it follows that
\[z^{n-1}+z^{n-2}+\cdots+z+1=\prod_{t}{}'f_t(z)\]
where the index on the product sign indicates that the divisor \(t=1\) is to be omitted. For \(z=1\) it follows that
\[\EqKey{en-eq-1147-15}\prod_{t}{}'f_t(1)=n.\tag{15}\]
All the factors on the left are integers, and the factors corresponding to the \(\nu_1\) divisors \(t=p_1\), \(p_1^2\), \(\cdots\), \(p_1^{\nu_1}\) are all equal to \(p_1\), so they contribute the factor \(p_1^{\nu_1}\) to the product. Thus the prime powers \(t\) by themselves already give the product \(n\), so the factors in the product \Go{en-eq-1147-15}{(15)} corresponding to the remaining divisors \(t\) of \(n\) must all be \(\pm 1\). At any rate, the product of these remaining factors is \(+1\). It is easy to show by complete induction that they are all \(+1\). For if \(\nu_1+\nu_2+\nu_3+\cdots=N\) is the number of prime factors of \(n\), then all divisors \(t\) except \(t=n\) have fewer than \(N\) prime factors. If \(N=2\), then only one factor \(f_t(1)=f_{p_1\cdot p_2}(1)\) occurs, which is necessarily equal to 1. Assume \(f_t(1)=+1\) has already been proved for a \(t\) with at most \((N-1)\) prime factors that are not all alike. But the product of the factors in question, whose value has already been established as \(+1\), contains just one factor \(f_t(1)\), namely \(f_n(1)\), whose \(t\) has more than \((N-1)\) prime factors, namely \(N\). Since the remaining factors and the product are all \(+1\), we also have \(f_n(1)=+1\). \emph{The left-hand side of the irreducible cyclotomic equation of degree \(n\) takes the value \(p\) at \(z=1\) if \(n\) is a prime power \(p^{\nu}\), and the value \(+1\) if \(n\) has at least two distinct prime factors.}

\NFolio{FR1}{403}If \(n=n_1\cdot n_2\) is the product of two coprime numbers \(n_1\), \(n_2\), then 1 is the only root of unity found both among the \(n_1\) roots of unity of degree \(n_1\) and among the \(n_2\) of degree \(n_2\). For if \(\varepsilon_1\) and \(\varepsilon_2\) are two primitive roots of unity of degrees \(n_1\), \(n_2\) and \(\varepsilon_1^{\nu_1}=\varepsilon_2^{\nu_2}\) is to hold, then, on raising to the power \(n_2\), we have
\[(\varepsilon_1^{n_2})^{\nu_1}=(\varepsilon_2^{n_2})^{\nu_2}=1.\]
But since \(\varepsilon_1^{n_2}\) is also a primitive root of unity of degree \(n_1\), it follows that \(\nu_1\equiv 0 \pmod{n_1}\), and \(1=\varepsilon_1^{\nu_1}=\varepsilon_2^{\nu_2}\) makes the assertion clear. Next, if \(\varepsilon_1\), \(\varepsilon_2\) are any two roots of unity of degrees \(n_1\), \(n_2\), then \(\varepsilon=\varepsilon_1\cdot\varepsilon_2\) is an \(n\)th root of unity, for
\[\varepsilon^n=(\varepsilon_1\cdot\varepsilon_2)^{n_1\cdot n_2}=(\varepsilon_1^{n_1})^{n_2}\cdot(\varepsilon_2^{n_2})^{n_1}=1.\]
If \(\varepsilon_1'\), \(\varepsilon_2'\) are also roots of unity of degrees \(n_1\), \(n_2\), then \(\varepsilon_1'\cdot\varepsilon_2'=\varepsilon_1\cdot\varepsilon_2\) necessarily implies \(\varepsilon_1'=\varepsilon_1\), \(\varepsilon_2'=\varepsilon_2\). For we have
\[\varepsilon_1'\cdot\varepsilon_1^{-1}=\varepsilon_2\cdot\varepsilon_2'^{-1}\]
and there is a root of unity of degree \(n_1\) on the left and one of degree \(n_2\) on the right, so by the preceding argument both equal 1 and hence \(\varepsilon_1'=\varepsilon_1\), \(\varepsilon_2'=\varepsilon_2\). Since there are \(n_1\) roots of unity of degree \(n_1\), \(n_2\) of degree \(n_2\), and \(n=n_1\cdot n_2\) of degree \(n\), it follows that \emph{if \(n=n_1\cdot n_2\) is the product of two coprime numbers, then each \(n\)th root of unity can be represented in one and only one way as the product of two roots of unity of degrees \(n_1\), \(n_2\).}

If one of the factors of the product \(\varepsilon_1\cdot\varepsilon_2\), say the first \(\varepsilon_1\), is an imprimitive \(n_1\)th root of unity, being a primitive one of degree \(n_1'\), which is a proper divisor of \(n_1\), then \(\varepsilon_1\cdot\varepsilon_2\) is a root of unity of degree \(n_1'\cdot n_2\) and thus an imprimitive root of degree \(n=n_1\cdot n_2\). Accordingly, if \(\varepsilon=\varepsilon_1\cdot\varepsilon_2\) is to be a primitive \(n\)th root of unity, then \(\varepsilon_1\) and \(\varepsilon_2\) must be primitive roots of unity of degrees \(n_1\) and \(n_2\). Now there are only \(\varphi(n_1)\) primitive \(\varepsilon_1\) and \(\varphi(n_2)\) primitive \(\varepsilon_2\), and hence \(\varphi(n_1)\cdot\varphi(n_2)\) products \(\varepsilon_1\cdot\varepsilon_2\). But since the number of primitive \(\varepsilon\) of degree \(n\) is \(\varphi(n)=\varphi(n_1)\cdot\varphi(n_2)\), we have the following: \emph{Each primitive root of unity \(\varepsilon\) of degree \(n\) can be represented in one and only one way as the product \(\varepsilon_1\cdot\varepsilon_2\) of two primitive roots of unity \(\varepsilon_1\), \(\varepsilon_2\) of degrees \(n_1\), \(n_2\), and conversely every such product gives a primitive \(\varepsilon\) of degree \(n\).}

\Head{\SecKey{3.5-s2}\HeadMark{3.5-h1150}{§ 2. Irreducibility of the Cyclotomic Equation}§ 2. Irreducibility of the Cyclotomic Equation.}
Since \Sp{Gauss} proved, in § 341 of the ``Disquisitiones arithmeticae,'' the irreducibility of the cyclotomic equation \Go{en-eq-1146-10}{(10)}, \Go{en-f-FR1-401}{p. 401}, in the rational field \(\mathfrak{R}\) for the case of a prime degree \(n=p\), the subject has often been treated for prime numbers and prime powers \(n\), as well as for composite degrees \(n\). We will begin with an argument of \Sp{Kronecker}'s\Fn{``Démonstration de l'irréductibilité etc.,''\Qm{45} Journ. de math., sér. II, vol. 1 (1856).}\Qt{45}{``Proof of irreducibility, etc.''} that holds for the case \(n=p^{\nu}\).

\NFolio{FR1}{404}If the cyclotomic equation \(f(z)=0\) given for \(n=p^{\nu}\) in \Go{en-eq-1146-12}{(12)}, \Go{en-f-FR1-401}{p. 401}, were reducible in the rational field \(\mathfrak{R}\), we could put
\[\EqKey{en-eq-1152-1}f(z)=\varphi(z)\cdot\psi(z)=0\tag{1}\]
where we can take the leading coefficients of \(\varphi(z)\) and \(\psi(z)\) to be 1. By Gauss's theorem on \Go{en-f-FR1-6}{p. 6} the remaining coefficients are then integers. Since \(\varphi(1)\), \(\psi(1)\) are nonzero integers and \(f(1)=p\), it follows that \(\varphi(1)\cdot\psi(1)=p\), so that one of the integers \(\varphi(1)\) and \(\psi(1)\) is \(\pm 1\) and the other is \(\pm p\). Let us say
\[\EqKey{en-eq-1152-2}\varphi(1)=\pm 1.\tag{2}\]

If \(\varepsilon\) is any primitive \(n\)th root of unity, they all occur in the sequence \(\varepsilon\), \(\varepsilon^2\), \(\cdots\), \(\varepsilon^{p-1}\), \(\varepsilon^{p+1}\), \(\cdots\), where the exponents are the \(m=\varphi(n)\) numbers in the sequence 1, 2, \(\cdots\), \(n-1\) that are not divisible by \(p\). These roots also include all the solutions of the equation \(\varphi(z)=0\), so that
\[\varphi(\varepsilon)\cdot\varphi(\varepsilon^2)\cdots\varphi(\varepsilon^{p-1})\cdot\varphi(\varepsilon^{p+1})\cdots=0\]
and hence the equation
\[\varphi(z)\cdot\varphi(z^2)\cdots\varphi(z^{p-1})\cdot\varphi(z^{p+1})\cdots=0\]
is satisfied by every primitive root of unity \(\varepsilon\) of degree \(n\), that is, by all \(m\) \emph{distinct} roots of \(f(z)=0\). The left-hand side of the last equation must therefore have the factor \(f(z)\),
\[\varphi(z)\cdot\varphi(z^2)\cdots\varphi(z^{p-1})\cdot\varphi(z^{p+1})\cdots=f(z)\cdot\chi(z)\]
where by Gauss's theorem (\Go{en-f-FR1-6}{p. 6}) \(\chi(z)\) is again a polynomial with integer coefficients. Substituting \(z=1\) and observing that the number \(m\) of factors on the left is even, we get from \Go{en-eq-1152-2}{(2)} the equation \(1=p\cdot\chi(1)\), where \(\chi(1)\) is an integer. Since this equation entails a contradiction, the decomposition \Go{en-eq-1152-1}{(1)} is ruled out, \emph{that is, the cyclotomic equation \Go{en-eq-1146-12}{(12)}, \Go{en-f-FR1-401}{p. 401}, for a prime power \(n=p^{\nu}\) is irreducible in the rational field \(\mathfrak{R}\).}

For an arbitrary composite degree \(n\), we follow \Sp{Dedekind}'s line of reasoning\Fn{Cf. his paper ``Beweis für die Irreduzibilität der Kreisteilungsgleichungen,''\Qm{46} Journ. f. Math., vol. 54, p. 27 (1856).}\Qt{46}{``Proof of the irreducibility of the cyclotomic equations''}. If we raise any sum \((u+v+w+\cdots)\) of quantities \(u\), \(v\), \(w\), \(\cdots\) to the \(p\)th power, where \(p\) is any prime, we have
\[\EqKey{en-eq-1154-3}(u+v+w+\cdots)^p\equiv u^p+v^p+w^p+\cdots \pmod{p}\tag{3}\]
if we call two polynomials in arbitrary arguments congruent \(\mkern-8mu\mon{p}\) when, after they have been duly arranged, the terms with the same powers of the arguments have coefficients congruent \(\mkern-8mu\mon{p}\). To prove \Go{en-eq-1154-3}{(3)} we need only note that all the multinomial coefficients of the \(p\)th power, apart from the coefficients 1 occurring at the terms \(u^p\), \(v^p\), \(\cdots\), are divisible by \(p\) by a theorem on \Go{en-f-FR1-27}{p. 27}.

\NFolio{FR1}{405}Now take an arbitrary equation of degree \(\mu\)
\[g(z)=z^{\mu}+b_1z^{\mu-1}+b_2z^{\mu-2}+\cdots+b_{\mu}=0\tag{4}\]
with integer coefficients \(b\), whose roots we call \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_{\mu}\) for the moment without reference to the foregoing developments. The numbers \(-b_1\), \(+b_2\), \(-b_3\), \(\cdots\) are the elementary symmetric functions of \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_{\mu}\).
\[\begin{gathered} -b_1=\varepsilon_1+\varepsilon_2+\cdots+\varepsilon_{\mu},\quad +b_2=\varepsilon_1\varepsilon_2+\varepsilon_1\varepsilon_3+\cdots, \\ -b_3=\varepsilon_1\varepsilon_2\varepsilon_3+\varepsilon_1\varepsilon_2\varepsilon_4+\cdots,\quad \cdots. \end{gathered}\tag{5}\]
Now let \(p\) be any prime and form the equation of degree \(\mu\) whose roots are the \(p\)th powers of \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_{\mu}\).
\[\EqKey{en-eq-1155-6}G(z)=(z-\varepsilon_1^p)(z-\varepsilon_2^p)\cdots(z-\varepsilon_{\mu}^p)=z^{\mu}+c_1z^{\mu-1}+\cdots+c_{\mu}=0.\tag{6}\]
The coefficients \(c\) of this equation are symmetric polynomials with integer coefficients in the \(\varepsilon\). Since the \(b\) are integers, by the fundamental theorem on \Go{en-f-FR1-107}{p. 107} these coefficients are themselves integers. Applying rule \Go{en-eq-1154-3}{(3)} and Fermat's theorem (cf. \Go{en-f-FR1-296}{p. 296}), we find
\[\left\{\begin{array}{l} -c_1=\varepsilon_1^p+\varepsilon_2^p+\cdots\equiv(\varepsilon_1+\varepsilon_2+\cdots)^p\equiv(-b_1)^p\equiv-b_1, \\ +c_2=\varepsilon_1^p\cdot\varepsilon_2^p+\varepsilon_1^p\varepsilon_3^p+\cdots\equiv(\varepsilon_1\varepsilon_2+\varepsilon_1\varepsilon_3+\cdots)^p\equiv b_2^p\equiv b_2, \\ \hdotsfor{1} \end{array}\right\}\pmod{p}\FnM{en11}\tag{7}\]\FnT{en11}{As for the signs, note that when \(p=2\) every number is congruent \(\mkern-8mu\mon{p}\) to its opposite}and hence the congruence
\[\EqKey{en-eq-1155-8}G(z)\equiv g(z) \pmod{p}.\tag{8}\]
We have the following theorem: \emph{If \(g(z)\) is irreducible in the rational field \(\mathfrak{R}\) and the numbers \(\varepsilon_1^p\), \(\varepsilon_2^p\), \(\cdots\), \(\varepsilon_{\mu}^p\) are pairwise distinct, then \(G(z)\) is also irreducible in \(\mathfrak{R}\).} For if \(h(z)=0\) is the irreducible factor of equation \Go{en-eq-1155-6}{(6)} having the root \(\varepsilon_1^p\), the ``equation \(h(z^p)=0\) in \(\mathfrak{R}\)'' shares the root \(\varepsilon_1\) with the irreducible equation \(g(z)=0\) and hence, by \Go{en-f-FR1-358}{p. 358}, shares all the roots \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_{\mu}\). Thus we also have
\[h(\varepsilon_2^p)=0,\quad h(\varepsilon_3^p)=0,\quad \cdots,\quad h(\varepsilon_{\mu}^p)=0\]
that is, \(h(z)\) is identical with \(G(z)\).

Now let \(\varepsilon\) again denote one of the \(m\) primitive roots of unity of arbitrary degree \(n\), and let \(g(z)=0\) be the factor of degree \(\mu\) of equation \Go{en-eq-1146-10}{(10)}, \Go{en-f-FR1-401}{p. 401}, which is irreducible in \(\mathfrak{R}\) and has \(\varepsilon\) as a root. Take the leading coefficient of \(g(z)\) to be 1. The remaining coefficients are then integers by Gauss's theorem on \Go{en-f-FR1-6}{p. 6}. If \(\nu\) is a number coprime to \(n\), then \(\varepsilon^{\nu}\) too is primitive, and all the roots of \Go{en-eq-1146-10}{(10)}, \Go{en-f-FR1-401}{p. 401}, can be represented as such powers \(\varepsilon^{\nu}\). If we can show that the equation \(g(\varepsilon^{\nu})=0\) holds for every \(\nu\), then the irreducible equation \(g(z)=0\) has all \(m\) roots of \Go{en-eq-1146-10}{(10)}, \Go{en-f-FR1-401}{p. 401}, and is therefore identical with that equation \(f(z)=0\), whose irreducibility would thus be proved.

\NFolio{FR1}{406}It is particularly important now \emph{that it suffices to prove the equation \(g(\varepsilon^p)=0\) for every prime \(p\) that does not divide \(n\).} Once that is done, we can argue as follows. From \(g(\varepsilon^p)=0\) it follows that the equation \(g(z^p)=0\) shares the root \(\varepsilon\) with the irreducible equation \(g(z)=0\) and so is satisfied by all \(\mu\) solutions of \(g(z)=0\). Since \(\varepsilon^{p'}\) is also among these solutions, with \(p'\) a prime that may or may not equal \(p\) and does not divide \(n\), we have \(g(\varepsilon^{pp'})=0\). Continuing in the same way, we also find
\[g(\varepsilon^{pp'p''})=0,\quad g(\varepsilon^{pp'p''p'''})=0,\quad \cdots\]
hence \(g(\varepsilon^{\nu})=0\) for every \(\nu\) coprime to \(n\). The proof of the irreducibility of the cyclotomic equation \Go{en-eq-1146-10}{(10)}, \Go{en-f-FR1-401}{p. 401}, now depends on showing that \(g(\varepsilon^p)=0\) for every prime \(p\) that does not divide \(n\).

Now let \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_{\mu}\) be the roots of \(g(z)=0\), and let \(p\) be any prime that does not divide \(n\). By the last theorem on \Go{en-f-FR1-400}{p. 400}, \(\varepsilon_1^p\), \(\varepsilon_2^p\), \(\cdots\), \(\varepsilon_{\mu}^p\) are then pairwise \emph{distinct}, so by the preceding argument the corresponding equation \Go{en-eq-1155-6}{(6)} is irreducible in \(\mathfrak{R}\), just as \(g(z)=0\) is. By \Go{en-f-FR1-358}{p. 358}, therefore, the equations \(g(z)=0\) and \(G(z)=0\) are either identical, in which case \(g(z)=0\) also has the root \(z=\varepsilon^p\) of the other equation, so \(g(\varepsilon^p)=0\), establishing the irreducibility of equation \Go{en-eq-1146-10}{(10)}, \Go{en-f-FR1-401}{p. 401}, or else \(g(z)=0\) and \(G(z)=0\) have no root in common. But in the latter case it is easy to find a contradiction. For the two coprime functions \(g(z)\) and \(G(z)\) are divisors of \((z^n-1)\). So put
\[z^n-1=g(z)G(z)\varphi(z)\]
and \(\varphi(z)\) too is a polynomial with integer coefficients (cf. Gauss's theorem, \Go{en-f-FR1-6}{p. 6}). From \Go{en-eq-1155-8}{(8)} it follows that
\[\EqKey{en-eq-1158-9}z^n-1\equiv\left(g(z)\right)^2\varphi(z) \pmod{p}\tag{9}\]
and then, on differentiating with respect to \(z\),
\[\EqKey{en-eq-1158-10}nz^{n-1}\equiv g(z)\psi(z) \pmod{p}\tag{10}\]
where \(\psi(z)\) too is a polynomial with integer coefficients. From \Go{en-eq-1158-9}{(9)} and \Go{en-eq-1158-10}{(10)} it follows that
\[n\equiv g(z)\left(z\psi(z)-ng(z)\varphi(z)\right) \pmod{p}.\]
Let the expression in parentheses on the right, arranged in descending powers of \(z\), give the polynomial \(\chi(z)\) with integer coefficients. Then
\[\EqKey{en-eq-1158-11}g(z)\chi(z)\equiv n \pmod{p}.\tag{11}\]
This result entails a contradiction. For we can omit from \(\chi(z)\) all terms whose coefficients are divisible by \(p\) without changing congruence \Go{en-eq-1158-11}{(11)}. Some terms must remain, since \(g(z)\chi(z)\equiv n\) and not \(\equiv 0 \pmod{p}\). If \(e_0z^{\lambda}\) is the highest term left, then \(e_0z^{\lambda+\mu}\) is the highest term in the product \(g(z)\chi(z)\) arranged in descending powers of \(z\). But by \Go{en-eq-1158-11}{(11)} only the constant term of this product is coprime to \(p\), so that \(\lambda=0\), \NFolio{FR1}{407}\(\mu=0\) would follow, contradicting \(\mu>0\). The assumption that the functions \(g(z)\) and \(G(z)\) are distinct is therefore untenable, \emph{and this proves the irreducibility of the cyclotomic equation \Go{en-eq-1146-10}{(10)}, \Go{en-f-FR1-401}{p. 401}, for arbitrary degree \(n\).}

The following more general theorem comes next: \emph{The cyclotomic equation \(f(z)=0\) of degree \(n\) given in \Go{en-eq-1146-10}{(10)}, \Go{en-f-FR1-401}{p. 401}, is also irreducible in a field \(\mathfrak{K}\) obtained from \(\mathfrak{R}\) by adjoining any roots of unity of degrees coprime to \(n\).} If \(n'\), \(n''\), \(\cdots\) are the degrees of the adjoined roots \(\eta'\), \(\eta''\), \(\cdots\), these may be regarded as roots of unity of degree \(l\), where \(l\) is the least common multiple of \(n'\), \(n''\), \(\cdots\). The field \((\mathfrak{R},\penalty300  \eta',\penalty300  \eta'',\penalty300  \cdots)\) is then a divisor of the field \(\mathfrak{K}=(\mathfrak{R}, \eta)\) if \(\eta\) is a primitive root of unity of degree \(l\) coprime to \(n\). So we may ask straight away whether \(f(z)\) is reducible in the field \(\mathfrak{K}=(\mathfrak{R}, \eta)\).

If now \(\varepsilon\) is a primitive root of unity of degree \(n\), then \(\varepsilon\eta\) is a primitive root of unity of degree \(ln\) (cf. \Go{en-f-FR1-403}{p. 403}). Since \(l\) and \(n\) are coprime, there are two integers \(\lambda\) and \(\nu\) satisfying the equation
\[\EqKey{en-eq-1160-12}\lambda l+\nu n=1\FnM{en12}.\tag{12}\]\FnT{en12}{The numbers 0, \(n\), \(2n\), \(3n\), \(\cdots\), \((l-1)n\) form a system of \(l\) numbers incongruent \(\mkern-8mu\mon{l}\), of which one, say \(\nu n\), belongs to the class represented by 1 \(\mkern-8mu\mon{l}\). From \(\nu n\equiv 1 \pmod{l}\) it follows that there is an integer \(\lambda\) satisfying the equation \(\nu n-1=-\lambda l\).}For the primitive root \(\theta=\varepsilon\eta\) of degree \(ln\) it follows from \Go{en-eq-1160-12}{(12)} that
\[\EqKey{en-eq-1160-13}\theta^{\lambda l}=\varepsilon^{1-\nu n}\cdot\eta^{\lambda l}=\varepsilon,\quad \theta^{\nu n}=\varepsilon^{\nu n}\cdot\eta^{1-\lambda l}=\eta.\tag{13}\]

Now let \(h(z, \eta)=0\) be the factor of \(f(z)=0\) that is irreducible in the field \(\mathfrak{K}\) and has the root \(z=\varepsilon\). By \Go{en-eq-1160-13}{(13)} we then have
\[\EqKey{en-eq-1161-14}h(\theta^{\lambda l}, \theta^{\nu n})=0\tag{14}\]
as an ``equation in \(\mathfrak{R}\)'' that holds for \(\theta\). Since the cyclotomic equation of degree \(ln\) is irreducible, equation \Go{en-eq-1161-14}{(14)} remains valid if we replace \(\theta\) by any power \(\theta^k\) with \(k\) coprime to \(ln\).
\[\EqKey{en-eq-1161-15}h(\theta^{k\lambda l}, \theta^{k\nu n})=0.\tag{15}\]
We get such a \(k\) by putting \(k=\varkappa l+1\) and choosing \(\varkappa\) to be an integer satisfying the congruence
\[k=\varkappa l+1\equiv\mu \pmod{n}\]
where \(\mu\) stands for an ``arbitrary'' number coprime to \(n\)\Fn{The congruence can be solved for \(\varkappa\), since the coefficient \(l\) of \(\varkappa\) is coprime to the modulus \(n\).}. On substituting \(k\) in \Go{en-eq-1161-15}{(15)} we find by \Go{en-eq-1160-13}{(13)} that
\[h(\varepsilon^{\mu}, \eta)=0\]
so that the equation \(h(z, \eta)=0\) is satisfied by every root of \(f(z)=0\) and is therefore identical with \(f(z)=0\). Thus \(f(z)\) is irreducible in \(\mathfrak{K}\) as well.

\NFolio{FR1}{408}\Head{\SecKey{3.5-s3}\HeadMark{3.5-h1162}{§ 3. Discriminant of the Cyclotomic Equation for Prime Degree}§ 3. Discriminant of the Cyclotomic Equation for Prime Degree.}
If the degree \(n\) is an odd prime \(p\), the irreducible cyclotomic equation takes the form
\[\EqKey{en-eq-1163-1}f(z)=z^{p-1}+z^{p-2}+\cdots+z+1=0.\tag{1}\]
To calculate the discriminant \(D\) of this equation, we start from the expression \Go{en-eq-337-15}{(15)}, \Go{en-f-FR1-111}{p. 111}, for \(D\),
\[\EqKey{en-eq-1163-2}D=(-1)^{\frac{p-1}{2}}f'(\varepsilon_1)f'(\varepsilon_2)\cdots f'(\varepsilon_{p-1})\tag{2}\]
where \(\varepsilon_1=\varepsilon\), \(\varepsilon_2=\varepsilon^2\), \(\varepsilon_3=\varepsilon^3\), \(\cdots\) are the \((p-1)\) primitive \(p\)th roots of unity in the order agreed on \Go{en-f-FR1-400}{p. 400}\Fn{For equation \Go{en-eq-1163-2}{(2)}, note that the coefficient of the highest term of equation \Go{en-eq-1163-1}{(1)} is 1 and that for every odd number \(p\) the congruence \(\frac{1}{2}(p-1)(p-2)\equiv\frac{1}{2}(p-1)\) holds \(\mkern-8mu\mon{2}\).}. Differentiating the equation \(z^p-1=(z-1)f(z)\) with respect to \(z\) gives
\[pz^{p-1}=f(z)+(z-1)f'(z)\]
and from this, by putting \(z=\varepsilon_k\),
\[p\varepsilon_k^{p-1}=-(1-\varepsilon_k)f'(\varepsilon_k).\]
Since \((p-1)\) is even and the product of \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_{p-1}\) is 1 by \Go{en-eq-1163-1}{(1)}, we have
\[p^{p-1}=\prod_{k=1}^{p-1}f'(\varepsilon_k)\cdot\prod_{k=1}^{p-1}(1-\varepsilon_k)=(-1)^{\frac{p-1}{2}}D\cdot f(1).\]
Since \(f(1)=p\), we conclude that \emph{the discriminant \(D\) of the irreducible cyclotomic equation of prime degree \(p\) has the value}
\[\EqKey{en-xq-408-3}D=(-1)^{\frac{p-1}{2}}p^{p-2}.\tag{3}\]

The product of differences
\[\EqKey{en-eq-1164-4}\begin{array}{r} P=(\varepsilon_1-\varepsilon_2)(\varepsilon_1-\varepsilon_3)(\varepsilon_1-\varepsilon_4)\cdots(\varepsilon_1-\varepsilon_{p-1}) \\ \cdot(\varepsilon_2-\varepsilon_3)(\varepsilon_2-\varepsilon_4)\cdots(\varepsilon_2-\varepsilon_{p-1}) \\ \hdotsfor{1} \\ \cdot(\varepsilon_{p-2}-\varepsilon_{p-1}) \end{array}\tag{4}\]
of the \((p-1)\) roots of \Go{en-eq-1163-1}{(1)}, whose square gives the discriminant \(D\), is thus already determined up to sign.
\[P=\pm p^{\frac{p-3}{2}}\cdot i^{\frac{p-1}{2}}\sqrt{p}.\tag{5}\]
Determining the sign, however, turns out to be cumbersome. To solve this problem at once under somewhat more general hypotheses, we note from \Go{en-f-FR1-400}{p. 400} that all the roots of \Go{en-eq-1163-1}{(1)} can be represented as the first \((p-1)\) \NFolio{FR1}{409}powers of any one of them, \(\varepsilon_k\). If we write in place of \Go{en-eq-1164-4}{(4)}
\[\EqKey{en-eq-1164-6}\begin{array}{r} P_k=(\varepsilon_k-\varepsilon_k^2)(\varepsilon_k-\varepsilon_k^3)(\varepsilon_k-\varepsilon_k^4)\cdots(\varepsilon_k-\varepsilon_k^{p-1}) \\ \cdot(\varepsilon_k^2-\varepsilon_k^3)(\varepsilon_k^2-\varepsilon_k^4)\cdots(\varepsilon_k^2-\varepsilon_k^{p-1}) \\ \hdotsfor{1} \\ \cdot(\varepsilon_k^{p-2}-\varepsilon_k^{p-1}), \end{array}\tag{6}\]
we have \((p-1)\) expressions for the product of differences, all with the same value apart from the sign. We now write, with \(\zeta_k\) taking the value \(+1\) or \(-1\),
\[\EqKey{en-eq-1164-7}P_k=\zeta_k\cdot p^{\frac{p-3}{2}}\cdot i^{\frac{p-1}{2}}\sqrt{p}\tag{7}\]
and we have to determine how the sign \(\zeta_k\) depends on the choice of \(k\). The square root \(\sqrt{p}\) is to be taken with the positive sign.

The \(\frac{(p-1)(p-2)}{2}\) factors of the product \Go{en-eq-1164-6}{(6)} are arranged in a triangular array. We first take the \(\frac{p-1}{2}\) factors \((\varepsilon_k-\varepsilon_k^{p-1})\), \((\varepsilon_k^2-\varepsilon_k^{p-2})\), \(\cdots\) standing on a single central line and combine them into the partial product
\[\EqKey{en-eq-1165-8}P_k'=(\varepsilon_k-\varepsilon_k^{p-1})(\varepsilon_k^2-\varepsilon_k^{p-2})\cdots\left(\varepsilon_k^{\frac{p-1}{2}}-\varepsilon_k^{\frac{p+1}{2}}\right)\tag{8}\]
which we can also write in the form
\[\EqKey{en-eq-1165-9}P_k'=2^{\frac{p-1}{2}}\cdot i^{\frac{p-1}{2}}\sin\frac{2k\pi}{p}\cdot\sin\frac{4k\pi}{p}\cdots\sin\frac{(p-1)k\pi}{p}\tag{9}\]
For each pair of factors \((\varepsilon_k^l-\varepsilon_k^m)\) and \((\varepsilon_k^{p-m}-\varepsilon_k^{p-l})\) standing symmetrically about the central line, one is obtained from the other by reversing the sign of the real part. Each such pair of factors thus gives a real negative product. Since we have
\[\frac{1}{2}\left(\frac{(p-1)(p-2)}{2}-\frac{p-1}{2}\right)=\frac{(p-1)(p-3)}{4}\]
hence an even number\Fn{Of the even numbers \((p-1)\) and \((p-3)\), one is divisible by 4.} of such pairs of factors, their product is real and positive. As we see by comparing \Go{en-eq-1164-7}{(7)} and \Go{en-eq-1165-9}{(9)}, the desired sign \(\zeta_k\) is consequently the sign of the product of sines on the right in \Go{en-eq-1165-9}{(9)}.
\[\zeta_k=\operatorname{sgn}\left(\sin\frac{2k\pi}{p}\cdot\sin\frac{4k\pi}{p}\cdots\sin\frac{(p-1)k\pi}{p}\right).\tag{10}\]

To determine this sign, we must reduce the numbers \(k\), \(2k\), \(3k\), \(\cdots\), \(\frac{p-1}{2}k\) \(\mkern-8mu\mon{p}\) to their least residues in ``absolute'' value, that is, to numbers from the sequence
\[-\frac{p-1}{2}, \cdots, -2, -1, 1, 2, \cdots, \frac{p-1}{2}.\]
\NFolio{FR1}{410}Then \(\zeta_k\) equals \(+1\) or \(-1\) according as we get an even or an odd number of negative residues. In absolute value the residues are again the numbers 1, 2, \(\cdots\), \(\frac{p-1}{2}\), for no two distinct numbers \(\alpha\), \(\beta\) in the sequence 1, 2, \(\cdots\), \(\frac{p-1}{2}\) can satisfy either of the congruences
\[\alpha k\equiv\beta k,\quad \alpha k\equiv-\beta k \pmod{p}.\]
Thus the product of \(k\), \(2k\), \(3k\), \(\cdots\), \(\frac{p-1}{2}k\) is congruent to the product of the residues 1, 2, \(\cdots\), \(\frac{p-1}{2}\) taken positively, multiplied by the sign \(\zeta_k\),
\[k\cdot 2k\cdot 3k\cdots\frac{p-1}{2}k\equiv\zeta_k\cdot 1\cdot 2\cdots\frac{p-1}{2} \pmod{p}\]
from which we get
\[\zeta_k\equiv k^{\frac{p-1}{2}} \pmod{p}.\tag{11}\]
We have thus returned to familiar elementary theorems of the theory of numbers, and recognize in \(\zeta_k\) the \emph{Legendre symbol} \(\left(\frac{k}{p}\right)\) of the theory of ``quadratic residues''\Fn{Cf. ``Dirichlet-Dedekind,'' pp. 75 ff., for details.}. Our result is that \emph{the product of differences \Go{en-eq-1164-6}{(6)} has the value}
\[\EqKey{en-eq-1166-12}P_k=\left(\frac{k}{p}\right)p^{\frac{p-3}{2}}i^{\frac{p-1}{2}}\sqrt{p}\tag{12}\]
\emph{with the root \(\sqrt{p}\) taken positively.}

The partial product \Go{en-eq-1165-8}{(8)} can be written in the following two forms.
\[\begin{aligned} P_k'&=(-1)^{\frac{p-1}{2}}\varepsilon_k^{-1}\cdot\varepsilon_k^{-2}\cdots\varepsilon_k^{-\frac{p-1}{2}}(1-\varepsilon_k^2)(1-\varepsilon_k^4)\cdots(1-\varepsilon_k^{p-1}), \\ P_k'&=\varepsilon_k\cdot\varepsilon_k^2\cdots\varepsilon_k^{\frac{p-1}{2}}(1-\varepsilon_k^{p-2})(1-\varepsilon_k^{p-4})\cdots(1-\varepsilon_k). \end{aligned}\]
Multiplying these two equations together gives
\[\begin{aligned} P_k'^2&=(-1)^{\frac{p-1}{2}}(1-\varepsilon_k)(1-\varepsilon_k^2)(1-\varepsilon_k^3)\cdots(1-\varepsilon_k^{p-1}) \\ &=(-1)^{\frac{p-1}{2}}f(1)=(-1)^{\frac{p-1}{2}}p. \end{aligned}\]
Now multiplying \(P_k'\) by a ``positive'' factor gives \(P_k\), so comparison with \Go{en-eq-1166-12}{(12)} gives the value of the partial product \(P_k'\) as
\[P_k'=\left(\frac{k}{p}\right)i^{\frac{p-1}{2}}\sqrt{p}\tag{13}\]
where the square root \(\sqrt{p}\) is to be taken \emph{positive}.

\Head{\SecKey{3.5-s4}\HeadMark{3.5-h1168}{§ 4. Metacyclic, Abelian, and Cyclic Equations}§ 4. Metacyclic, Abelian, and Cyclic Equations.}
With these facts about the cyclotomic equations established, we return to an arbitrary equation of degree \(n\),
\[\EqKey{en-eq-1169-1}f(z)=z^n+a_1z^{n-1}+a_2z^{n-2}+\cdots+a_n=0\tag{1}\]
\NFolio{FR1}{411}whose coefficients belong to a field \(\mathfrak{K}\) taken as the ground field. We leave open whether \(\mathfrak{K}\) is the field \((\mathfrak{R},\penalty300  a_1,\penalty300  a_2,\penalty300  \cdots,\penalty300  a_n)\) or is obtained from that field by adjoining other numbers. The irreducibility of \(f(z)\) in \(\mathfrak{K}\) is admittedly not an absolute requirement for all that follows. But every Galois resolvent of \Go{en-eq-1169-1}{(1)} is irreducible in \(\mathfrak{K}\), and since by the main theorem on \Go{en-f-FR1-383}{p. 383} the process of solution starts from such a resolvent, it is no essential restriction to continue to assume that equation \Go{en-eq-1169-1}{(1)} too is \emph{irreducible in \(\mathfrak{K}\)}\Fn{If an equation is reducible in \(\mathfrak{K}\), it is best first to perform the decomposition and then take the individual irreducible factors as the starting point for the discussion that follows.}. Recall that a number not contained in \(\mathfrak{K}\) is called a ``\emph{natural irrationality}'' of equation \Go{en-eq-1169-1}{(1)} if it belongs to its splitting field. A number outside that field that may be used in solving the equation is, by contrast, called an ``\emph{accessory irrationality}'' of equation \Go{en-eq-1169-1}{(1)}.

Equation \Go{en-eq-1169-1}{(1)} is now to be called a ``\emph{metacyclic equation}'' if its Galois group \(\mathfrak{G}_m\) is metacyclic. The series of indices of \(\mathfrak{G}_m\) then consists entirely of \emph{primes} \(t_1\), \(t_2\), \(t_3\), \(\cdots\), whose product is \(m\). By the main theorem on \Go{en-f-FR1-383}{p. 383}, the process of solving the metacyclic equation \Go{en-eq-1169-1}{(1)} consists in solving a chain of normal equations of degrees \(t_1\), \(t_2\), \(t_3\), \(\cdots\) with \emph{simple} Galois groups \(\mathfrak{G}_{t_1}\), \(\mathfrak{G}_{t_2}\), \(\mathfrak{G}_{t_3}\), \(\cdots\), which are \emph{cyclic} as groups of prime order.

In particular, commutative or Abelian groups belong to the metacyclic groups. Let equation \Go{en-eq-1169-1}{(1)}, irreducible in \(\mathfrak{K}\), be called an ``\emph{Abelian equation}'' if its Galois group \(\mathfrak{G}_m\) is a commutative or Abelian group. If we denote the roots of the equation by \(\theta=\theta_0\), \(\theta_1\), \(\cdots\), \(\theta_{n-1}\), then in the ``transitive'' group \(\mathfrak{G}_m\) of equation \Go{en-eq-1169-1}{(1)} there are certainly \(n\) permutations \(S_0=1\), \(S_1\), \(S_2\), \(\cdots\), \(S_{n-1}\), of which \(S_k\) replaces the root \(\theta=\theta_0\) by \(\theta_k\). \emph{These \(n\) permutations already constitute the whole Galois group of equation \Go{en-eq-1169-1}{(1)}.} For all the permutations of this group that carry \(\theta_0\) into itself form a divisor \(\mathfrak{G}_{\mu}\). The conjugate divisor \(S_k\cdot\mathfrak{G}_{\mu}\cdot S_k^{-1}\) then comprises all the permutations of the Galois group that carry \(\theta_k\) into itself. But a commutative group has only normal divisors, so \(S_k\cdot\mathfrak{G}_{\mu}\cdot S_k^{-1}=\mathfrak{G}_{\mu}\). Thus every root \(\theta_k\) is carried into itself by the permutations of \(\mathfrak{G}_{\mu}\), so \(\mathfrak{G}_{\mu}\) consists only of the identity permutation 1. If besides \(S_k\) another permutation \(S_k'\) also carries the root \(\theta_0\) into \(\theta_k\), then \(S_k^{-1}\cdot S_k'\) carries \(\theta_0\) into itself, so that \(S_k^{-1}\cdot S_k'=1\) and hence \(S_k'=S_k\). Thus there is one and only one permutation \(S_k\) in the Galois group that carries \(\theta_0\) into \(\theta_k\), which proves the theorem stated. From \Go{en-f-FR1-383}{pp. 383} ff. the following theorem follows at once: \emph{The Galois group of the Abelian equation of degree \(n\) irreducible in \(\mathfrak{K}\) is a simply transitive group \(\mathfrak{G}_n\) of order \(n\), and the splitting field, a field of degree \(n\),} \NFolio{FR1}{412}\emph{is already given by \((\mathfrak{K}, \theta)\). We have, then, a normal equation that is its own Galois resolvent.}

Each root \(\theta_k\) of the Abelian equation can be expressed rationally, with coefficients in \(\mathfrak{K}\), in terms of a first root \(\theta=\theta_0\) in the form \(\theta_k=R_k(\theta)\). If we apply the permutation \(S_l\), this equation between \(\theta_k\) and \(\theta\) also holds for the roots \(\theta_m\) and \(\theta_l=R_l(\theta)\) into which \(\theta_k\) and \(\theta\) are carried by \(S_l\).
\[\theta_m=R_k\left(R_l(\theta)\right).\]
The root \(\theta_m\) therefore comes from \(\theta\) by the permutation \(S_l\cdot S_k\). Since \(S_k\cdot S_l\) has the same effect, we also find
\[\theta_m=R_l\left(R_k(\theta)\right).\]
Recall that we can give the equation \(\theta_k=R_k(\theta)\) the form
\[\EqKey{en-eq-1172-2}\theta_k=R_k(\theta)=c_{k,0}+c_{k,1}\theta+c_{k,2}\theta^2+\cdots+c_{k,n-1}\theta^{n-1}\tag{2}\]
with coefficients \(c\) in \(\mathfrak{K}\). \emph{In an Abelian equation each root \(\theta_k\) can be expressed rationally in terms of a first root \(\theta\) in the form \Go{en-eq-1172-2}{(2)}, and any two of these \(n\) functions satisfy the condition}
\[R_k\left(R_l(\theta)\right)=R_l\left(R_k(\theta)\right).\tag{3}\]
This theorem is often put first as the definition of an irreducible Abelian equation.

The splitting field \((\mathfrak{R},\penalty300  \varepsilon_1,\penalty300  \varepsilon_2,\penalty300  \cdots,\penalty300  \varepsilon_m)\) of the irreducible cyclotomic equation \Go{en-eq-1146-10}{(10)}, \Go{en-f-FR1-401}{p. 401}, of degree \(n\) can already be written as the field \((\mathfrak{R}, \varepsilon)\) if we put \(\varepsilon_1=\varepsilon\). The cyclotomic equation in question is therefore a ``\emph{normal equation}.'' The \(m\) transformations of the splitting field are obtained by replacing the first primitive root of unity \(\varepsilon\) of degree \(n\) in turn by all \(m\) roots \(\varepsilon_1=\varepsilon\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_m\), which are powers of \(\varepsilon\). If \(\varepsilon\) is replaced by \(\varepsilon^k\) when \(S\) is applied and by \(\varepsilon^l\) when \(S'\) is applied, then the two transformations \(S'\cdot S\) and \(S\cdot S'\) effect one and the same replacement of \(\varepsilon\) by \(\varepsilon^{k\cdot l}\). The rule \(S'\cdot S=S\cdot S'\) therefore holds for the Galois group \(\mathfrak{G}_m\) of the irreducible cyclotomic equation: \emph{The irreducible cyclotomic equation of degree \(n\) is an Abelian equation, where the ground field is the rational field \(\mathfrak{R}\) or may also have been obtained from \(\mathfrak{R}\) by adjoining any roots of unity whose degrees are coprime to \(n\)}\Fn{Cf. the final theorem in \Go{en-3.5-s2}{§ 2}, \Go{en-f-FR1-407}{p. 407}.}. Conversely, by a theorem of \Sp{Kronecker}'s that will be treated in a later part of this work, every Abelian equation in the rational field \(\mathfrak{R}\) is a cyclotomic equation or a rational resolvent of one.

In particular, among the Abelian groups are all ``cyclic groups,'' whose elements can all be generated by a \emph{single} one of them. Equation \Go{en-eq-1169-1}{(1)}, irreducible in \(\mathfrak{K}\), is to be called a ``\emph{cyclic equation}'' if its Galois group is a cyclic \NFolio{FR1}{413}group. Since cyclic equations are Abelian, \emph{every cyclic equation is a normal equation, and the order of its Galois group is equal to the degree \(n\) of the equation.}

Since every group of prime order is cyclic, we have the converse theorem: \emph{Every normal equation of prime degree \(n\) is a cyclic equation.} It follows at once \emph{that the process of solving a metacyclic equation with Galois group \(\mathfrak{G}_m\) consists in solving a chain of cyclic equations of prime degrees \(t_1\), \(t_2\), \(t_3\), \(\cdots\), where the product \(t_1\cdot t_2\cdot t_3\cdots\) of these degrees equals the order \(m\) of the group.} Our next problem, then, is to solve cyclic equations of prime degree.

\Head{\SecKey{3.5-s5}\HeadMark{3.5-h1176}{§ 5. Solution of Cyclic Equations of Prime Degree}§ 5. Solution of Cyclic Equations of Prime Degree.}
Let a cyclic equation
\[\EqKey{en-eq-1177-1}f(z)=z^p+a_1z^{p-1}+a_2z^{p-2}+\cdots+ a_p=0\tag{1}\]
of prime degree \(p\) that is irreducible in a field \(\mathfrak{K}\) be given, and denote its roots by \(\theta=\theta_0\), \(\theta_1\), \(\cdots\), \(\theta_{p-1}\). The Galois group \(\mathfrak{G}_p\) can be generated by any of its permutations other than the identity. We choose a generating permutation \(S\) and order the roots so that
\[S=(\theta_0, \theta_1, \theta_2, \cdots, \theta_{p-1}).\tag{2}\]
We are still free to choose any root as \(\theta_0\). Once \(\theta_0\) has been chosen, however, \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_{p-1}\) are determined by \(S\). Just note here that \(S\) cannot consist of several cycles, for these would give systems of intransitivity for \(\mathfrak{G}_p\), whereas \(\mathfrak{G}_p\) is transitive.

Let \(\varepsilon\) stand for a primitive \(p\)th root of unity chosen arbitrarily to begin with, and adjoin \(\varepsilon\) to \(\mathfrak{K}\). The field \((\mathfrak{K}, \varepsilon)\) equals \(\mathfrak{K}\) if \(\varepsilon\) is contained in \(\mathfrak{K}\). Otherwise \(\varepsilon\) is an \emph{accessory} irrationality of equation \Go{en-eq-1177-1}{(1)}. For \(\varepsilon\) is algebraic over \(\mathfrak{R}\) and hence over \(\mathfrak{K}\) of degree at most \((p-1)\), whereas outside \(\mathfrak{K}\) the splitting field \((\mathfrak{K}, \theta)\) contains only primitive numbers that are algebraic over \(\mathfrak{K}\) of degree \(p\). Thus no reduction of the Galois group \(\mathfrak{G}_p\) takes place after adjoining \(\varepsilon\), and equation \Go{en-eq-1177-1}{(1)} therefore remains irreducible after this adjunction as well.

By the symbol \((\varepsilon^k, \theta)\) we mean the ``\emph{Lagrange solvent}'' (cf. \Go{en-f-FR1-398}{p. 398})
\[\EqKey{en-eq-1179-3}(\varepsilon^k, \theta)=\theta_0+\varepsilon^{-k}\theta_1+\varepsilon^{-2k}\theta_2+\cdots+\varepsilon^{-(p-1)k}\theta_{p-1}\tag{3}\]
where \(k\) is one of the numbers 1, 2, 3, \(\cdots\), \(p-1\). When the permutation \(S\) is applied, this solvent goes over into
\[\EqKey{en-eq-1179-4}(\varepsilon^k, \theta)'=\theta_1+\varepsilon^{-k}\theta_2+\varepsilon^{-2k}\theta_3+\cdots+\varepsilon^{-(p-1)k}\theta_0=\varepsilon^k(\varepsilon^k, \theta)\tag{4}\]
\NFolio{FR1}{414}and therefore changes only by the factor \(\varepsilon^k\). Thus the \(p\)th power of \((\varepsilon^k, \theta)\) remains unchanged when \(S\) is applied, and hence under every permutation of the Galois group \(\mathfrak{G}_p\). It therefore represents a number \(c_k\) in the field \((\mathfrak{K}, \varepsilon)\). This gives the equations
\[(\varepsilon^k, \theta)^p=c_k,\quad (\varepsilon^k, \theta)=\sqrt[p]{c_k}.\tag{5}\]

We can choose the primitive root of unity \(\varepsilon\) so that
\[\EqKey{en-eq-1180-6}(\varepsilon, \theta)=\sqrt[p]{c_1}=\sqrt[p]{c}\neq 0.\tag{6}\]
For if we write out the equations
\[\EqKey{en-eq-1180-7}\left\{\begin{array}{c} \theta_0+\theta_1+\theta_2+\cdots+\theta_{p-1}=-a_1, \\ \theta_0+\varepsilon^{-1}\theta_1+\varepsilon^{-2}\theta_2+\varepsilon^{-3}\theta_3+\cdots+\varepsilon^{-(p-1)}\theta_{p-1}=(\varepsilon, \theta), \\ \theta_0+\varepsilon^{-2}\theta_1+\varepsilon^{-4}\theta_2+\varepsilon^{-6}\theta_3+\cdots+\varepsilon^{-2(p-1)}\theta_{p-1}=(\varepsilon^2, \theta), \\ \hdotsfor{1} \\ \theta_0+\varepsilon^{-(p-1)}\theta_1+\varepsilon^{-2(p-1)}\theta_2+\cdots+\varepsilon^{-(p-1)(p-1)}\theta_{p-1}=(\varepsilon^{p-1}, \theta), \end{array}\right.\tag{7}\]
we can calculate \(\theta_k\) from them in the form
\[\EqKey{en-eq-1180-8}p\theta_k=-a_1+\varepsilon^k(\varepsilon, \theta)+\varepsilon^{2k}(\varepsilon^2, \theta)+\cdots+\varepsilon^{(p-1)k}(\varepsilon^{p-1}, \theta).\tag{8}\]
Indeed, multiplying equations \Go{en-eq-1180-7}{(7)} by 1, \(\varepsilon^k\), \(\varepsilon^{2k}\), \(\cdots\), \(\varepsilon^{(p-1)k}\) and adding makes the coefficient of \(\theta_k\) equal to \(p\), whereas the coefficient of any other root \(\theta_l\) is the sum of all \(p\) roots of unity of degree \(p\), hence 0. If all \((p-1)\) expressions \Go{en-eq-1179-3}{(3)} were zero, \(\theta_k\) would already lie in \(\mathfrak{K}\). So we may suppose that \(\varepsilon\) is chosen to meet condition \Go{en-eq-1180-6}{(6)}.

Depending on the choice of the first root \(\theta_0\), the Lagrange solvent \((\varepsilon, \theta)\) takes each of the \(p\) values of the \(p\)th root \(\sqrt[p]{c}\). Once we have chosen a definite value of \(\sqrt[p]{c}\) and thus determined \(\theta_0\), all the further values \((\varepsilon^2, \theta)=\sqrt[p]{c_2}\), \((\varepsilon^3, \theta)=\sqrt[p]{c_3}\), \(\cdots\) are also uniquely determined. For by \Go{en-eq-1179-4}{(4)} the product \((\varepsilon, \theta)^{p-k}(\varepsilon^k, \theta)\) is unchanged when \(S\) is applied and thus represents a number \(C_k\) in the field \((\mathfrak{K}, \varepsilon)\). But from this it follows that
\[(\varepsilon, \theta)^{p-k}(\varepsilon^k, \theta)=C_k,\quad c\cdot(\varepsilon^k, \theta)=C_k\left(\sqrt[p]{c}\right)^k.\tag{9}\]
Substituting the values found for \((\varepsilon^k, \theta)\) in \Go{en-eq-1180-8}{(8)} gives
\[cp\cdot\theta_k=-a_1c+C_1\left(\varepsilon^k\sqrt[p]{c}\right)+C_2\left(\varepsilon^k\sqrt[p]{c}\right)^2+\cdots+C_{p-1}\left(\varepsilon^k\sqrt[p]{c}\right)^{p-1}\tag{10}\]
where \(C_1=c\), \(C_2\), \(\cdots\), \(C_{p-1}\) are numbers in \((\mathfrak{K}, \varepsilon)\). This proves the following important theorem: \emph{After adjoining the root of unity \(\varepsilon\) of degree \(p\), we can solve equation \Go{en-eq-1177-1}{(1)}, cyclic in the field \(\mathfrak{K}\) and of prime degree \(p\), completely by a single extraction of a root apart from rational calculations, namely by calculating the \(p\)th root of the number \(c\) in the field \((\mathfrak{K}, \varepsilon)\).}

\NFolio{FR1}{415}If we write \(c\) as a complex number in the form \(c=re^{\vartheta i}\), the extraction just mentioned amounts to calculating
\[\EqKey{en-eq-1182-11}\sqrt[p]{c}=\sqrt[p]{r}e^{\frac{\vartheta}{p}i}\tag{11}\]
and hence to \emph{calculating the real \(p\)th root of a positive real number \(r\) and dividing an angle \(\vartheta\) into \(p\) equal parts}. It is remarkable that a further simplification occurs when the field \(\mathfrak{K}\) is \emph{real} and hence the coefficients \(a_1\), \(a_2\), \(\cdots\), \(a_p\) are real. Let
\[\EqKey{en-eq-1182-12}F(\theta_0, \theta_1, \cdots, \theta_{p-1})=0\tag{12}\]
be any ``equation in \(\mathfrak{K}\)'' that holds for the roots \(\theta\). A permutation of the \(\theta\) that carries every such equation into another valid equation belongs to the Galois group \(\mathfrak{G}_p\). If complex solutions occur, replacing the \(\theta_k\) by their complex conjugates is such a permutation, since the coefficients of equation \Go{en-eq-1182-12}{(12)} are real. But the permutation in question has period 2 and therefore cannot be contained in the group \(\mathfrak{G}_p\) for \(p>2\): \emph{If the field \(\mathfrak{K}\) is real, then the cyclic equation \Go{en-eq-1177-1}{(1)} of prime degree \(p\), which is real in this case, can never have a complex solution when \(p>2\)}\Fn{The argument carries over readily to cyclic equations of arbitrary degree \(n\) in ``real'' fields \(\mathfrak{K}\). If there are complex roots, the permutation in question of period 2 is necessarily the power \(S^{\frac{1}{2}n}\) of the generating permutation \(S=(\theta_0,\penalty300  \theta_1,\penalty300  \cdots,\penalty300  \theta_{n-1})\), which of course requires even \(n\). But that permutation leaves not a single root fixed. \emph{An equation of arbitrary degree \(n\) that is cyclic in a real field \(\mathfrak{K}\) never has complex roots if \(n\) is odd. If \(n\) is even, however, its roots are either all real or all complex.} The rest of the developments in the text can also be carried over to composite degrees \(n\). Condition \Go{en-eq-1180-6}{(6)} alone causes difficulties, but they can be overcome.}. A real cubic equation becomes cyclic after adjoining the square root of its discriminant \(D\) (cf. \Go{en-f-FR1-397}{p. 397}). For \(D>0\) the roots of the equation must therefore be real, as is indeed the case by \Go{en-f-FR1-187}{pp. 187} ff.

The product \((\varepsilon, \theta)\cdot(\varepsilon^{-1}, \theta)\), which by \Go{en-eq-1179-4}{(4)} is transformed into itself by \(S\), is now a \emph{real} number in the field \((\mathfrak{K}, \varepsilon)\) and hence a number in the field \(\left(\mathfrak{K}, \cos\frac{2\pi}{p}\right)\). We put \((\varepsilon, \theta)\cdot(\varepsilon^{-1}, \theta)=e\) and find for the \(p\)th root on the right in \Go{en-eq-1182-11}{(11)} that
\[\sqrt[p]{r}=\sqrt{e}.\tag{13}\]
\emph{Thus in the case of a real field \(\mathfrak{K}\) the simplification is that the only root extraction needed to solve the cyclic equation consists in extracting a ``square root'' of a positive number of the real field \(\left(\mathfrak{K}, \cos\frac{2\pi}{p}\right)\) and dividing an angle into \(p\) equal parts.}

The only operation beyond rational calculation needed to solve a cyclic equation of prime degree \(p\) was calculating the \(p\)th root of a known number \(c\). \NFolio{FR1}{416}But this number was known only after adjoining \(\varepsilon\), and calculating \(\varepsilon\) comes down to solving the cyclotomic equation of degree \(p\) and thus to solving a chain of cyclic equations whose degrees are \(<p\) (cf. \Go{en-f-FR1-383}{pp. 383} ff. and \Go{en-3.5-s6}{§§ 6} ff.). Once \(\varepsilon\) is adjoined, solving the cyclic equation has therefore been reduced to solving a so-called ``\emph{pure equation}'' \(z^p=c\) of degree \(p\).

If we start with such a pure equation
\[\EqKey{en-eq-1185-14}z^p=c\tag{14}\]
to characterize the algebraic nature of root extraction, the first theorem to state is this: \emph{Equation \Go{en-eq-1185-14}{(14)} is either irreducible in a field \(\mathfrak{K}\) containing \(c\), or \(c\) is the \(p\)th power of a number \(b\) in \(\mathfrak{K}\).} For if there is a decomposition
\[z^p-c=g(z)\cdot h(z)\]
with two functions \(g(z)\) and \(h(z)\) in \(\mathfrak{K}\) whose degrees are \(<p\), let \(q\) be the degree of \(g(z)\). The \(q\) roots of \(g(z)=0\) all have the form \(\varepsilon^{\lambda}\sqrt[p]{c}\) with integers \(\lambda\), and since their product, possibly apart from its sign, gives the constant term of \(g(z)\) and hence a number in \(\mathfrak{K}\), we have
\[\EqKey{en-eq-1185-15}\varepsilon^{\mu}\left(\sqrt[p]{c}\right)^q=a\tag{15}\]
where \(\mu\) stands for an integer and \(a\) lies in \(\mathfrak{K}\). Raising to the \(p\)th power gives from \Go{en-eq-1185-15}{(15)}
\[\EqKey{en-eq-1185-16}c^q=a^p.\tag{16}\]
Now \(p\) and \(q\) are coprime, so we can give two integers \(\alpha\), \(\beta\) that satisfy the equation \(\alpha p+\beta q=1\). With the help of \Go{en-eq-1185-16}{(16)} we then find
\[c=c^{\alpha p}\cdot c^{\beta q}=c^{\alpha p}\cdot a^{\beta p}=(c^{\alpha}\cdot a^{\beta})^p=b^p\]
where \(b\) is a number in \(\mathfrak{K}\). This proves the theorem.

If \Go{en-eq-1185-14}{(14)} is reducible in this way, then the roots of the equation are \(b\), \(\varepsilon b\), \(\varepsilon^2b\), \(\cdots\), \(\varepsilon^{p-1}b\). \emph{Solving it therefore comes down simply to solving the cyclotomic equation for degree \(p\).} We can also say that the equation is solved once \(\varepsilon\) is adjoined.

In the irreducible case, let \(\theta=\sqrt[p]{c}\) be one of the roots, in terms of which they can all be expressed in the form \(\theta\), \(\varepsilon\theta\), \(\varepsilon^2\theta\), \(\cdots\), \(\varepsilon^{p-1}\theta\). The root of unity \(\varepsilon\) therefore belongs to the splitting field of equation \Go{en-eq-1185-14}{(14)}. If \(\varepsilon\) is not yet contained in \(\mathfrak{K}\), equation \Go{en-eq-1185-14}{(14)} nevertheless remains irreducible in the field \((\mathfrak{K}, \varepsilon)\). We show this just as before, with \((\mathfrak{K}, \varepsilon)\) in place of \(\mathfrak{K}\). If equation \Go{en-eq-1185-14}{(14)} were reducible, \(c\) would be the \(p\)th power of a number \(b\) in \((\mathfrak{K}, \varepsilon)\), and we would find \(\theta=b\), \(\varepsilon b\), \(\varepsilon^2b\), \(\cdots\), \(\varepsilon^{p-1}b\) as the roots of \Go{en-eq-1185-14}{(14)}, \NFolio{FR1}{417}belonging to an algebraic field of degree \((p-1)\) over \(\mathfrak{K}\), whereas \((\mathfrak{K}, \theta)\) is already a field of degree \(p\). If we put \((\mathfrak{K}, \varepsilon)=\mathfrak{K}'\), every root of \Go{en-eq-1185-14}{(14)} is contained in \((\mathfrak{K}', \theta)\). Thus equation \Go{en-eq-1185-14}{(14)} is a normal equation over \(\mathfrak{K}'\) and hence, since its degree is prime, a cyclic equation. \emph{Conversely, then, extracting a \(p\)th root brings us back to a cyclic equation of prime degree \(p\).}

We should add that when the degree of the root is composite,
\[n=p_1\cdot p_2\cdot p_3\cdots\]
with equal or distinct primes \(p\), extracting a root of degree \(n\) comes down to a chain of root extractions of degrees \(p_1\), \(p_2\), \(p_3\), \(\cdots\). Correspondingly, by \Go{en-f-FR1-384}{p. 384}, a cyclic equation of degree \(n\) is solved by solving a chain of cyclic equations of prime degrees \(p_1\), \(p_2\), \(p_3\), \(\cdots\) (cf. \Go{en-f-FR1-411}{p. 411}).

We add the following observation. Let \(f(z)=0\) be an irreducible normal equation of \emph{odd} degree in a \emph{real} field \(\mathfrak{K}\). It has at least one real root \(\theta\), and since every other root lies in the field \((\mathfrak{K}, \theta)\), \emph{it has only real roots.} Thus the splitting field of the equation is real, so that all the irreducible auxiliary equations used in solving \(f(z)=0\) are themselves normal equations. They are irreducible over the fields already reached, have odd degree because the group of \(f(z)=0\) has odd order, and so have only real roots. It follows \emph{that no pure equation of the form \Go{en-eq-1185-14}{(14)} occurs among the auxiliary equations.} For if this equation is to enlarge the field reached up to that point at all, \(c\) cannot be the \(p\)th power of a number in that field. But then the equation is irreducible and, since \(p\) is odd, no longer has exclusively real solutions, so it does not occur among the auxiliary equations in question. Nor can a pure equation of composite degree occur, since it could be replaced by a chain of equations \Go{en-eq-1185-14}{(14)} of prime degree. \emph{In solving an irreducible normal equation of odd degree in a ``real'' field, we cannot make any progress by calculating and adjoining a ``real'' radical alone.}

This is what happens with a real cubic equation with positive discriminant \(D\). After adjoining \(\sqrt{D}\), the field remains real, while the equation becomes a normal equation, namely a cyclic one. So although all three roots of the cubic equation are real since \(D>0\), it is impossible to calculate them by \emph{real} radicals alone. This is the long familiar ``casus irreducibilis'' of cubic equations. But by the theorem we have just stated, the same state of affairs holds in general for irreducible normal equations of odd degree over real fields.

\NFolio{FR1}{418}\Head{\SecKey{3.5-s6}\HeadMark{3.5-h1191}{§ 6. The Resolvents of the Cyclotomic Equation}§ 6. The Resolvents of the Cyclotomic Equation.}
The irreducible cyclotomic equation \Go{en-eq-1146-10}{(10)}, \Go{en-f-FR1-401}{p. 401}, of degree \(n\) has the roots \(\varepsilon_0=\varepsilon\), \(\varepsilon_1=\varepsilon^{\nu_1}\), \(\varepsilon_2=\varepsilon^{\nu_2}\), \(\cdots\), \(\varepsilon_{m-1}=\varepsilon^{\nu_{m-1}}\), where \(\varepsilon\) is a primitive \(n\)th root of unity and 1, \(\nu_1\), \(\nu_2\), \(\cdots\), \(\nu_{m-1}\) stand for a system of \(m=\varphi(n)\) integers incongruent \(\mkern-8mu\mon{n}\) and coprime to \(n\). In each transformation of the associated splitting field into itself, \(\varepsilon\) is replaced by one of its conjugate numbers \(\varepsilon^{\nu_k}\), and the remaining numbers \(\varepsilon^{\nu_1}\), \(\varepsilon^{\nu_2}\), \(\cdots\) are replaced by \(\varepsilon^{\nu_k\nu_1}\), \(\varepsilon^{\nu_k\nu_2}\), \(\cdots\). The Galois group \(\mathfrak{G}_m\) of the cyclotomic equation is therefore isomorphic to the group \(\mathfrak{G}_{\varphi(n)}\) of the \(\varphi(n)\) classes of numbers coprime to \(n\) examined in \Go{en-3.2-s7}{§ 7}, \Go{en-f-FR1-325}{pp. 325} ff. From the theorem on \Go{en-f-FR1-327}{p. 327} on the existence of ``\emph{primitive congruence roots}'' of \(n\)\Fn{To distinguish them from primitive roots of unity, we call the ``primitive roots'' \(g\) of \(n\) introduced on \Go{en-f-FR1-327}{p. 327}, more precisely, ``primitive congruence roots.''} it follows at once \emph{that the irreducible cyclotomic equation of degree \(n\) is a cyclic equation only if \(n\) is a power of an odd prime, twice such a power, or equal to 2 or 4.} But in every case it is an Abelian equation by \Go{en-f-FR1-326}{p. 326}.

If \(n\) is the product \(n_1\cdot n_2\) of two coprime numbers, every primitive root of unity of degree \(n\) can be written as the product of two such roots of degrees \(n_1\) and \(n_2\). If the decomposition of \(n\) into a product of powers of distinct primes is
\[n=p_1^{\nu_1}\cdot p_2^{\nu_2}\cdot p_3^{\nu_3}\cdots\tag{1}\]
then after calculating the primitive roots of unity of degrees \(p_1^{\nu_1}\), \(p_2^{\nu_2}\), \(p_3^{\nu_3}\), \(\cdots\), the roots of unity of degree \(n\) are also rationally known from them. We may therefore confine our discussion to the case in which the degree \(n\) is a prime power \(p^{\nu}\). We then write the order \(m\) of the Galois group as
\[m=\varphi(p^{\nu})=p^{\nu-1}(p-1)=t_1\cdot t_2\cdot t_3\cdots p^{\nu-1}\tag{2}\]
where \(t_1\), \(t_2\), \(t_3\), \(\cdots\) are the prime factors of \((p-1)\). \emph{Calculating the roots of unity of degree \(n=p^{\nu}\) thus requires solving a chain of cyclic equations of prime degrees \(t_1\), \(t_2\), \(\cdots\) and a chain of \((\nu-1)\) cyclic equations of degree \(p\).}

This is also clear from the form \Go{en-eq-1146-12}{(12)}, \Go{en-f-FR1-401}{p. 401}, of the equation in question. The cyclic equations of degrees \(t_1\), \(t_2\), \(t_3\), \(\cdots\) serve to solve the equation
\[\EqKey{en-eq-1194-3}f(z)=z^{p-1}+z^{p-2}+\cdots+z+1=0\tag{3}\]
and hence to calculate, for example, the primitive root of unity \(e^{\frac{2i\pi}{p}}\) of degree \(p\). The \((\nu-1)\) equations that still follow are simply the pure equations
\[z^p=e^{\frac{2i\pi}{p}},\quad z^p=e^{\frac{2i\pi}{p^2}}, \cdots, z^p=e^{\frac{2i\pi}{p^{\nu-1}}}\tag{4}\]
\NFolio{FR1}{419}which must be solved by a chain of \((\nu-1)\) extractions of roots of degree \(p\). These equations have been dealt with in \Go{en-3.5-s5}{§ 5}, so only equation \Go{en-eq-1194-3}{(3)} for prime degree \(p\) remains for further investigation.

To represent the Galois group \(\mathfrak{G}_{p-1}\) of equation \Go{en-eq-1194-3}{(3)}, we use a primitive congruence root \(g\) of the prime \(p\). Then \(g^0=1\), \(g\), \(g^2\), \(\cdots\), \(g^{p-2}\) give us a system of \((p-1)\) numbers incongruent \(\mkern-8mu\mon{p}\) and not divisible by \(p\) (cf. \Go{en-f-FR1-326}{pp. 326} ff.). The \((p-1)\) solutions of \Go{en-eq-1194-3}{(3)} can then be expressed in terms of one of them, \(\varepsilon\), in the form
\[\EqKey{en-eq-1195-5}\varepsilon_0=\varepsilon,\quad \varepsilon_1=\varepsilon^g,\quad \varepsilon_2=\varepsilon^{g^2},\quad \varepsilon_3=\varepsilon^{g^3},\quad \cdots,\quad \varepsilon_{p-2}=\varepsilon^{g^{p-2}}.\tag{5}\]
The group \(\mathfrak{G}_{p-1}\) can now be generated by the permutation \(S\) that replaces \(\varepsilon_0=\varepsilon\) by \(\varepsilon_1=\varepsilon^g\). We see at once from \Go{en-eq-1195-5}{(5)} that this permutation \(S\) is given by
\[S=(\varepsilon_0, \varepsilon_1, \varepsilon_2, \cdots, \varepsilon_{p-2}).\tag{6}\]

For every decomposition \(p-1=\mu\cdot t\) of \(p-1\) into two positive integer factors \(\mu\), \(t\), there is a normal divisor \(\mathfrak{G}_{\mu}\) of the Galois group \(\mathfrak{G}_{p-1}\) that consists of the \(\mu\) permutations \(T_0=1\), \(T_1=S^t\), \(T_2=S^{2t}\), \(\cdots\), \(T_{\mu-1}=S^{(\mu-1)t}\) and can be generated by the second of them. This permutation \(T=S^t\) consists of \(t\) cycles with \(\mu\) terms each.
\[(\varepsilon_0, \varepsilon_t, \varepsilon_{2t}, \cdots, \varepsilon_{(\mu-1)t})\cdot(\varepsilon_1, \varepsilon_{t+1}, \cdots, \varepsilon_{(\mu-1)t+1})\cdots(\varepsilon_{t-1}, \varepsilon_{2t-1}, \cdots, \varepsilon_{\mu t-1}).\tag{7}\]

Each number in the splitting field \((\mathfrak{R}, \varepsilon)\) can now be written in one and only one way in the form
\[\EqKey{en-eq-1197-8}c_0\varepsilon_0+c_1\varepsilon_1+\cdots+c_{p-2}\varepsilon_{p-2}\tag{8}\]
with rational numbers \(c\)\Fn{The numbers in \((\mathfrak{R}, \varepsilon)\) are given to begin with in the form
\[c_0'+c_1'\varepsilon+c_2'\varepsilon^2+\cdots+c_{p-2}'\varepsilon^{p-2}.\]
Now put
\[c_0'=-c_0'(\varepsilon+\varepsilon^2+\cdots+\varepsilon^{p-1})\]
and note that \(\varepsilon_0\), \(\varepsilon_1\), \(\cdots\), \(\varepsilon_{p-2}\) are, apart from order, the powers \(\varepsilon\), \(\varepsilon^2\), \(\varepsilon^3\), \(\cdots\), \(\varepsilon^{p-1}\).}. If a number \(\zeta\) is to belong to the divisor \(\mathfrak{G}_{\mu}\), the permutation \(T\) must carry the number \Go{en-eq-1197-8}{(8)} into itself, that is, we must have
\[\begin{array}{rl} c_0 & =c_t=c_{2t}=\cdots=c_{(\mu-1)t}, \\ c_1 & =c_{t+1}=c_{2t+1}=\cdots, \\ \hdotsfor{2} \\ c_{t-1} & =c_{2t-1}=\cdots=c_{\mu t-1} \end{array}.\]
If we write, for short,
\[\EqKey{en-eq-1197-9}\left\{\begin{array}{rl} \eta_0 & =\varepsilon_0+\varepsilon_t+\varepsilon_{2t}+\cdots+\varepsilon_{(\mu-1)t}, \\ \eta_1 & =\varepsilon_1+\varepsilon_{t+1}+\varepsilon_{2t+1}+\cdots+\varepsilon_{(\mu-1)t+1}, \\ \hdotsfor{2} \\ \eta_{t-1} & =\varepsilon_{t-1}+\varepsilon_{2t-1}+\varepsilon_{3t-1}+\cdots+\varepsilon_{\mu t-1}, \end{array}\right.\tag{9}\]
\NFolio{FR1}{420}we get the following theorem: \emph{Every number \(\zeta\) of the field \((\mathfrak{R}, \varepsilon)\) belonging to the divisor \(\mathfrak{G}_{\mu}\) can be expressed in one and only one way as a homogeneous linear expression in \Go{en-eq-1197-9}{(9)} with rational coefficients \(c\),}
\[\EqKey{en-eq-1197-10}\zeta=c_0\eta_0+c_1\eta_1+c_2\eta_2+\cdots+c_{t-1}\eta_{t-1}\tag{10}\]
\emph{and conversely every such expression is a number belonging to the divisor \(\mathfrak{G}_{\mu}\).} The \(t\) expressions \(\eta_0\), \(\eta_1\), \(\cdots\), \(\eta_{t-1}\) themselves are called \(t\) conjugate ``\emph{periods of \(\mu\) terms}'' of the roots of unity. \emph{They are the solutions of a resolvent of degree \(t\) of the cyclotomic equation \Go{en-eq-1194-3}{(3)} with integer coefficients\Fn{These coefficients are given by symmetric polynomials with ``integer coefficients'' in the roots of unity.}. The resolvent is again cyclic, and after calculating one of its roots \(\eta\), equation \Go{en-eq-1194-3}{(3)} splits in the field \((\mathfrak{R}, \eta)\) into \(t\) conjugate cyclic equations of degree \(\mu\).} This follows at once from the main theorems of Galois theory.

We can set up the resolvent as follows. Put \(\eta=\eta_0\) and form the \(t\) products \(\eta\eta_0\), \(\eta\eta_1\), \(\eta\eta_2\), \(\cdots\), \(\eta\eta_{t-1}\), which are numbers in \((\mathfrak{R}, \varepsilon)\) belonging to the divisor \(\mathfrak{G}_{\mu}\) and can therefore be written in the form \Go{en-eq-1197-10}{(10)}.
\[\EqKey{en-eq-1198-11}\eta\eta_k=c_{k0}\eta_0+c_{k1}\eta_1+c_{k2}\eta_2+\cdots+c_{k,t-1}\eta_{t-1},\quad k=0, 1, 2, \cdots, t-1.\tag{11}\]
The coefficients \(c\) are \emph{integers}. Thus \(\eta_0\), \(\eta_1\), \(\cdots\), \(\eta_{t-1}\) satisfy the \(t\) homogeneous linear equations
\[\begin{array}{lllll} (c_{00}-\eta)\eta_0 & +c_{01}\eta_1 & +c_{02}\eta_2 & +\cdots+c_{0,t-1}\eta_{t-1} & =0, \\ c_{10}\eta_0 & +(c_{11}-\eta)\eta_1 & +c_{12}\eta_2 & +\cdots+c_{1,t-1}\eta_{t-1} & =0, \\ \hdotsfor{5} \\ c_{t-1,0}\eta_0 & +c_{t-1,1}\eta_1 & +c_{t-1,2}\eta_2 & +\cdots+(c_{t-1,t-1}-\eta)\eta_{t-1} & =0, \end{array}\]
whose determinant must therefore vanish.
\[\begin{vmatrix} c_{00}-\eta, & c_{01}, & c_{02}, & \cdots, & c_{0,t-1} \\ c_{10}, & c_{11}-\eta, & c_{12}, & \cdots, & c_{1,t-1} \\ \hdotsfor{5} \\ c_{t-1,0}, & c_{t-1,1}, & c_{t-1,2}, & \cdots, & c_{t-1,t-1}-\eta \end{vmatrix}=0.\]
\emph{The resolvent of degree \(t\) of the cyclotomic equation is therefore given by}
\[\EqKey{en-eq-1198-12}g(w)=(-1)^t\begin{vmatrix} c_{00}-w, & c_{01}, & c_{02}, & \cdots, & c_{0,t-1} \\ c_{10}, & c_{11}-w, & c_{12}, & \cdots, & c_{1,t-1} \\ \hdotsfor{5} \\ c_{t-1,0}, & c_{t-1,1}, & c_{t-1,2}, & \cdots, & c_{t-1,t-1}-w \end{vmatrix}=0.\tag{12}\]

The coefficients \(c\) are readily found. If we put, for short,
\[g^k\equiv\varkappa,\quad g^l\equiv\lambda \pmod{p}\]
then
\[\eta_k=\sum_{\alpha=0}^{\mu-1}\varepsilon^{\varkappa g^{\alpha t}},\quad \eta_l=\sum_{\beta=0}^{\mu-1}\varepsilon^{\lambda g^{\beta t}}\]
\NFolio{FR1}{421}so that for the product of the two periods \(\eta_k\) and \(\eta_l\) we get the expression
\[\eta_k\cdot\eta_l=\sum_{\alpha, \beta}\varepsilon^{\varkappa g^{\alpha t}+\lambda g^{\beta t}},\]
where \(\alpha\) and \(\beta\) independently run through complete residue systems \(\mkern-8mu\mon{\mu}\). With \(\alpha\) held fixed, sum first over \(\beta\), and note that changing \(\beta\) by a multiple of \(\mu\) leaves that term of the sum unchanged. Now since for fixed \(\alpha\), \((\alpha+\beta)\) runs through a complete residue system \(\mkern-8mu\mon{\mu}\) as \(\beta\) does, we have
\[\eta_k\eta_l=\sum_{\alpha}\left(\sum_{\beta}\varepsilon^{(\varkappa+\lambda g^{\beta t})g^{\alpha t}}\right)\]
or, reversing the order of summation,
\[\eta_k\eta_l=\sum_{\beta}\left(\sum_{\alpha}\varepsilon^{(\varkappa+\lambda g^{\beta t})g^{\alpha t}}\right).\]
The inner sum has the value
\[\mu=-\mu\eta_0-\mu\eta_1-\cdots-\mu\eta_{t-1}\]
if \(\varkappa+\lambda g^{\beta t}\equiv 0 \pmod{p}\). If this congruence does not hold, the sum formed for the particular \(\beta\) is itself one of the periods \Go{en-eq-1197-9}{(9)}, so we already have the homogeneous linear expression for \(\eta_k\eta_l\) in terms of \(\eta_0\), \(\eta_1\), \(\cdots\), \(\eta_{t-1}\).

With one solution \(\eta=\eta_0\) of the resolvent \Go{en-eq-1198-12}{(12)}, the others are rationally known and can be written in the form
\[\EqKey{en-eq-1200-13}\eta_k=e_{k0}+e_{k1}\eta+e_{k2}\eta^2+\cdots+e_{k,t-1}\eta^{t-1}\tag{13}\]
where the \(e\) are rational numbers. To find these expressions, use \Go{en-eq-1198-11}{(11)} repeatedly to express the powers \(\eta^2\), \(\eta^3\), \(\cdots\), \(\eta^{t-1}\) as homogeneous linear expressions in \(\eta_0\), \(\eta_1\), \(\cdots\), \(\eta_{t-1}\), and solve the resulting equations, together with
\[1=-\eta_0-\eta_1-\cdots-\eta_{t-1},\quad \eta=\eta_0,\]
for \(\eta_0\), \(\eta_1\), \(\cdots\), \(\eta_{t-1}\). Incidentally, the Galois group of the resolvent \Go{en-eq-1198-12}{(12)} is the group \(\mathfrak{G}_t\) generated by the cyclic permutation
\[U=(\eta_0, \eta_1, \eta_2, \cdots, \eta_{t-1}).\tag{14}\]

Once we have solved the resolvent and formed the field \((\mathfrak{R}, \eta)\) by adjoining \(\eta\), \emph{the cyclotomic equation becomes reducible in it and splits into \(t\) conjugate equations in \((\mathfrak{R}, \eta)\), each of which has as its solutions the \(\mu\) roots of unity collected in the corresponding period \Go{en-eq-1197-9}{(9)}} (cf. \Go{en-f-FR1-383}{p. 383}). Each remaining irreducible factor of the cyclotomic equation is therefore
\[\begin{gathered} h_k(z)=(z-\varepsilon_k)(z-\varepsilon_{t+k})(z-\varepsilon_{2t+k})\cdots(z-\varepsilon_{(\mu-1)t+k})=0, \\ k=0, 1, \cdots, t-1 \end{gathered}\tag{15}\]
or, arranged in descending powers of \(z\),
\[\EqKey{en-eq-1201-16}h_k(z)=z^{\mu}+b_1^{(k)}z^{\mu-1}+b_2^{(k)}z^{\mu-2}+\cdots+b_{\mu}^{(k)}=0\tag{16}\]
\NFolio{FR1}{422}with coefficients \(b\) in \((\mathfrak{R}, \eta)\). Each of these equations is again cyclic, and its Galois group is the group \(\mathfrak{G}_{\mu}\) generated by
\[T=(\varepsilon_k, \varepsilon_{t+k}, \varepsilon_{2t+k}, \cdots, \varepsilon_{(\mu-1)t+k}).\tag{17}\]

Each coefficient \(b\) appears to begin with as a linear combination, with integer coefficients, of the roots of unity of degree \(p\). But since the permutation \(T\) carries this combination into itself, the terms can be collected into periods \Go{en-eq-1197-9}{(9)}, \emph{so that \(b\) is expressed as a linear function of the periods \Go{en-eq-1197-9}{(9)} with integer coefficients.} Using the relation \(1=-\eta_0-\eta_1-\cdots-\eta_{t-1}\), we can in particular express the \(b\) as homogeneous linear expressions with integer coefficients in \(\eta_0\), \(\eta_1\), \(\cdots\), \(\eta_{t-1}\). Incidentally, the other equations \Go{en-eq-1201-16}{(16)} can be formed from the finished expression for \(h_0(z)=0\) simply by applying the permutation \(U\).

To calculate the coefficients \(b\) of \(h_0(z)=0\), we can also start from the power sums
\[p_{\varkappa}=\varepsilon^{\varkappa}+\varepsilon^{\varkappa g^t}+\varepsilon^{\varkappa g^{2t}}+\cdots+\varepsilon^{\varkappa g^{(\mu-1)t}},\quad \varkappa=1, 2, \cdots, \mu\tag{18}\]
of the roots of this equation. If for a given \(\varkappa\) we determine the associated exponent \(k\) from \(g^k\equiv\varkappa \pmod{p}\), we get
\[p_{\varkappa}=\varepsilon^{g^k}+\varepsilon^{g^{k+t}}+\varepsilon^{g^{k+2t}}+\cdots+\varepsilon^{g^{k+(\mu-1)t}}\]
and we see at once that \(p_{\varkappa}\) is the period \(\eta_{k_0}\), where \(k_0\) is the least nonnegative residue of \(k\) \(\mkern-8mu\mon{t}\). The coefficients \(b\) are then found from the power sums, and hence from the periods, by means of Newton's formulas (\Go{en-f-FR1-102}{p. 102}). The higher powers and products of the periods are then to be expressed homogeneously and linearly in \(\eta_0\), \(\eta_1\), \(\cdots\), \(\eta_{t-1}\) by the formulas \Go{en-eq-1198-11}{(11)} above. Finally, if we replace \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{t-1}\) by their expressions \Go{en-eq-1200-13}{(13)} in \(\eta_0=\eta\), we find for the \(b\) polynomial expressions of degree \((t-1)\) in \(\eta\) with rational numerical coefficients.

Let \(p=13\) serve as an example, and take \(g=2\) as the primitive congruence root. We arrange the powers of \(g\) in a table.
\[\begin{array}{rrrrrrrrrrrrr} k= & 0, & 1, & 2, & 3, & 4, & 5, & 6, & 7, & 8, & 9, & 10, & 11 \\ g^k\equiv & 1, & 2, & 4, & 8, & 3, & 6, & 12, & 11, & 9, & 5, & 10, & 7. \end{array}\]
The periods of six terms
\[\eta_0=\varepsilon+\varepsilon^4+\varepsilon^3+\varepsilon^{12}+\varepsilon^9+\varepsilon^{10},\quad \eta_1=\varepsilon^2+\varepsilon^8+\varepsilon^6+\varepsilon^{11}+\varepsilon^5+\varepsilon^7\]
are the solutions of the quadratic resolvent
\[w^2+w-3=0.\]
After adjoining \(\eta=\eta_0\), the cyclotomic equation splits into two equations of the sixth degree that are irreducible in \((\mathfrak{R}, \eta)\).
\[\begin{gathered} z^6-\eta z^5+2z^4-(1+\eta)z^3+2z^2-\eta z+1=0, \\ z^6+(1+\eta)z^5+2z^4+\eta z^3+2z^2+(1+\eta)z+1=0. \end{gathered}\]

\NFolio{FR1}{423}The three periods of four terms are
\[\eta_0=\varepsilon+\varepsilon^8+\varepsilon^{12}+\varepsilon^5,\quad \eta_1=\varepsilon^2+\varepsilon^3+\varepsilon^{11}+\varepsilon^{10},\quad \eta_2=\varepsilon^4+\varepsilon^6+\varepsilon^9+\varepsilon^7.\]
For \(\eta_0^2\), \(\eta_0\eta_1\), \(\eta_0\eta_2\) we find the following homogeneous linear expressions in \(\eta_0\), \(\eta_1\), \(\eta_2\).
\[\eta_0^2=-4\eta_0-3\eta_1-2\eta_2,\quad \eta_0\eta_1=\eta_0+2\eta_1+\eta_2,\quad \eta_0\eta_2=2\eta_0+\eta_1+\eta_2.\]
The determinant \Go{en-eq-1198-12}{(12)} then gives the cubic resolvent
\[w^3+w^2-4w+1=0.\]
The expressions \Go{en-eq-1200-13}{(13)} for \(\eta_1\) and \(\eta_2\) in terms of \(\eta=\eta_0\) are
\[\eta_1=2-2\eta_0-\eta_0^2,\quad \eta_2=-3+\eta_0+\eta_0^2.\]
The equation of the fourth degree \(h_0(z)=0\) is
\[z^4-\eta_0z^3-(2\eta_0+2\eta_1+\eta_2)z^2-\eta_0z+1=0\]
or, when the coefficients are expressed in \(\eta=\eta_0\) alone,
\[z^4-\eta z^3-(1-\eta-\eta^2)z^2-\eta z+1=0.\]
The other two equations follow by cyclic permutation of \(\eta_0\), \(\eta_1\), \(\eta_2\).

Next come the four periods of three terms.
\[\begin{array}{ll} \eta_0=\varepsilon+\varepsilon^3+\varepsilon^9, & \eta_2=\varepsilon^4+\varepsilon^{12}+\varepsilon^{10}, \\ \eta_1=\varepsilon^2+\varepsilon^6+\varepsilon^5, & \eta_3=\varepsilon^8+\varepsilon^{11}+\varepsilon^7. \end{array}\]
The four equations
\[\begin{array}{ll} \eta_0^2=\eta_1+2\eta_2, & \eta_0\eta_2=-3\eta_0-2\eta_1-3\eta_2-2\eta_3, \\ \eta_0\eta_1=\eta_0+\eta_1+\eta_3, & \eta_0\eta_3=\eta_0+\eta_2+\eta_3 \end{array}\]
give, by rule \Go{en-eq-1198-12}{(12)}, the biquadratic resolvent
\[w^4+w^3+2w^2-4w+3=0\]
whose solutions \(\eta_1\), \(\eta_2\), \(\eta_3\) now require fractional coefficients in their expressions in terms of \(\eta=\eta_0\).
\[\begin{gathered} \eta_1=-2+\frac{4}{3}\eta_0+\eta_0^2+\frac{2}{3}\eta_0^3,\quad \eta_2=1-\frac{2}{3}\eta_0-\frac{1}{3}\eta_0^3, \\ \eta_3=-\frac{5}{3}\eta_0-\eta_0^2-\frac{1}{3}\eta_0^3. \end{gathered}\]
One of the four irreducible factors of the cyclotomic equation is
\[z^3-\eta_0z^2+\eta_2z-1=0\]
or, in the alternative form,
\[z^3-\eta z^2+(1-\frac{2}{3}\eta-\frac{1}{3}\eta^3)z-1=0.\]

Finally, there are the six periods of two terms,
\[\begin{array}{lll} \eta_0=\varepsilon+\varepsilon^{12}, & \eta_1=\varepsilon^2+\varepsilon^{11}, & \eta_2=\varepsilon^4+\varepsilon^9, \\ \eta_3=\varepsilon^8+\varepsilon^5, & \eta_4=\varepsilon^3+\varepsilon^{10}, & \eta_5=\varepsilon^6+\varepsilon^7 \end{array}\]
with the resolvent of the sixth degree
\[w^6+w^5-5w^4-4w^3+6w^2+3w-1=0.\]
\NFolio{FR1}{424}The expressions for \(\eta_1\), \(\eta_2\), \(\cdots\) in terms of \(\eta_0\) are
\[\begin{gathered} \eta_1=-2+\eta_0^2,\quad \eta_2=2-4\eta_0^2+\eta_0^4,\quad \eta_3=5\eta_0-5\eta_0^3+\eta_0^5, \\ \eta_4=-3\eta_0+\eta_0^3,\quad \eta_5=-2+9\eta_0^2-6\eta_0^4+\eta_0^6. \end{gathered}\]
The first irreducible factor of the cyclotomic equation in \((\mathfrak{R}, \eta)\) is
\[z^2-\eta z+1=0.\]

\Head{\SecKey{3.5-s7}\HeadMark{3.5-h1208}{§ 7. The Quadratic Resolvent of the Cyclotomic Equation}§ 7. The Quadratic Resolvent of the Cyclotomic Equation.}
By the discussion in \Go{en-3.5-s6}{§ 6}, for every degree \(p\) the cyclotomic equation \Go{en-eq-1194-3}{(3)}, \Go{en-f-FR1-418}{p. 418}, has a quadratic resolvent whose solutions are the two periods of \(\frac{1}{2}(p-1)\) terms,
\[\EqKey{en-eq-1209-1}\left\{\begin{aligned} \eta_0&=\varepsilon+\varepsilon^{g^2}+\varepsilon^{g^4}+\varepsilon^{g^6}+\cdots+\varepsilon^{g^{p-3}} \\ \eta_1&=\varepsilon^g+\varepsilon^{g^3}+\varepsilon^{g^5}+\varepsilon^{g^7}+\cdots+\varepsilon^{g^{p-2}} \end{aligned}\right..\tag{1}\]
The exponents of the \(\varepsilon\) occurring in \(\eta_0\) are the \(\frac{1}{2}(p-1)\) quadratic residues of the prime \(p\), whereas the exponents in \(\eta_1\) are the \(\frac{1}{2}(p-1)\) quadratic nonresidues. The \((p-1)\) primitive roots of unity that are the terms of the two sums \Go{en-eq-1209-1}{(1)} are paired as reciprocals. If \(p\equiv 1 \pmod{4}\), then \(-1\) is a quadratic residue of \(p\). Two reciprocal roots of unity then always occur in the same sum \Go{en-eq-1209-1}{(1)}. For \(p\equiv-1 \pmod{4}\), by contrast, they always occur in different sums \Go{en-eq-1209-1}{(1)}. Thus if we calculate \(\eta_0\cdot\eta_1\) by multiplying each term of one sum \Go{en-eq-1209-1}{(1)} by each term of the other, for \(p\equiv 1 \pmod{4}\) we get a sum of \(\left(\frac{p-1}{2}\right)^2\) ``primitive'' \(p\)th roots of unity, whereas for \(p\equiv-1 \pmod{4}\) we get a sum of
\[\left(\frac{p-1}{2}\right)^2-\frac{p-1}{2}=\frac{p-1}{2}\cdot\frac{p-3}{2}\]
``primitive'' roots of unity of degree \(p\), as well as the term 1 occurring \(\frac{p-1}{2}\) times. Since \(\eta_0\cdot\eta_1\) is an integer, in both cases every primitive root of unity must occur just as often as any other. In this way we find
\[\begin{array}{ll} \eta_0\eta_1=\frac{p-1}{4}(\varepsilon+\varepsilon^2+\varepsilon^3+\cdots+\varepsilon^{p-1})=-\frac{p-1}{4}, & p\equiv+1 \pmod{4}, \\[7pt] \eta_0\eta_1=\frac{p-1}{2}+\frac{p-3}{4}(\varepsilon+\varepsilon^2+\cdots+\varepsilon^{p-1})=\frac{p+1}{4}, & p\equiv-1 \pmod{4}. \end{array}\]
\emph{The quadratic resolvent of the cyclotomic equation thus has the form}
\[\left\{\begin{array}{ll} w^2+w-\frac{p-1}{4}=0, & p\equiv+1 \pmod{4}, \\[7pt] w^2+w+\frac{p+1}{4}=0, & p\equiv-1 \pmod{4}, \end{array}\right.\tag{2}\]
\NFolio{FR1}{425}\emph{so that for the two periods \Go{en-eq-1209-1}{(1)} of \(\frac{1}{2}(p-1)\) terms we find the values}
\[\EqKey{en-eq-1209-3}\eta=\frac{-1\pm\sqrt{p}}{2},\quad \eta=\frac{-1\pm i\sqrt{p}}{2}\tag{3}\]
\emph{according as \(p\equiv+1\) or \(-1 \pmod{4}\) holds.}

To decide which sign in \Go{en-eq-1209-3}{(3)} gives the first period \(\eta_0\), we need to choose the root of unity \(\varepsilon\). The periods \(\eta_0\) and \(\eta_1\) remain unchanged when a permutation of the group \(\mathfrak{G}_{\frac{p-1}{2}}\) generated by
\[T=\left(\varepsilon, \varepsilon^{g^2}, \varepsilon^{g^4}, \cdots, \varepsilon^{g^{p-3}}\right)\]
is applied, that is, when \(\varepsilon\) is replaced by \(\varepsilon^a\) for \(a\) a quadratic residue of \(p\). But \(\eta_0\) and \(\eta_1\) are interchanged if we replace \(\varepsilon\) by \(\varepsilon^b\) with a nonresidue \(b\). Now choose, for example, \(\varepsilon=e^{\frac{2i\pi}{p}}\) and let \(A\) be the value of the sum
\[\EqKey{en-eq-1210-4}A=\sum_{\nu=0}^{p-1}\varepsilon^{\nu^2}=\sum_{\nu=0}^{p-1}e^{\frac{\nu^22i\pi}{p}}.\tag{4}\]
Apart from the term 1, every term of the period \(\eta_0\) occurs twice in this sum. The sum therefore has the value \((2\eta_0+1)\), and combining the two cases \Go{en-eq-1209-3}{(3)} gives
\[\EqKey{en-eq-1210-5}A=2\eta_0+1=\pm i^{\left(\frac{p-1}{2}\right)^2}\sqrt{p}\tag{5}\]
where \(\sqrt{p}\) is to be taken positively.

\Sp{Gauss} devoted a separate paper to determining the sign in \Go{en-eq-1210-5}{(5)} and thereby completing the calculation of the value \(A\) of the sum of the series \Go{en-eq-1210-4}{(4)}\Fn{``Summatio quarumdam serierum singularium,''\Qm{47} Gaußsche Werke, vol. 2.}\Qt{47}{``Summation of certain singular series''}. The sum \Go{en-eq-1210-4}{(4)} has come to be called a ``\emph{Gauss sum}'' after him. The question of determining the sign in \Go{en-eq-1210-5}{(5)} was later treated by several authors using other means. The following argument, which leaves nothing to be desired in brevity, was found by F. \Sp{Mertens}\Fn{``Über die Gaußischen Summen,''\Qm{48} Sitzungsber. der Berl. Akad. of 1896.}\Qt{48}{``On Gauss sums''}.

We easily infer from \Go{en-eq-1210-4}{(4)} the equation
\[\EqKey{en-eq-1212-6}(1+i^p)A=\sum_{\nu=0}^{2p-1}e^{\frac{\nu^2\pi i}{2p}}.\tag{6}\]
For the values \(\nu=0\), 2, 4, \(\cdots\), \(2p-2\) give us the terms of sum \Go{en-eq-1210-4}{(4)} again. Instead of the numbers \(\nu=1\), 3, 5, \(\cdots\), \(2p-1\) we can allow any system of odd numbers incongruent \(\mkern-8mu\mon{2p}\) in the last sum. But if we replace \(\nu\) by \((p+2\mu)\) and let \(\mu\) run through the values 0, 1, 2, \(\cdots\), \(p-1\), then the corresponding terms give
\[\sum_{\mu=0}^{p-1}e^{(p+2\mu)^2\frac{\pi i}{2p}}=\sum_{\mu=0}^{p-1}e^{\frac{p\pi i}{2}+\frac{\mu^22i\pi}{p}}=i^pA\]
\NFolio{FR1}{426}which proves formula \Go{en-eq-1212-6}{(6)}. Now form the new sum
\[\EqKey{en-eq-1212-7}B=\sum_{\nu=0}^{8p-1}e^{\frac{\nu^2\pi i}{8p}}=\sum_{\nu=0}^{4p-1}e^{\frac{\nu^2\pi i}{8p}}+\sum_{\nu=4p}^{8p-1}e^{\frac{\nu^2\pi i}{8p}}.\tag{7}\]
We can also write the last sum on the right as
\[\sum_{\nu=4p}^{8p-1}e^{\frac{\nu^2\pi i}{8p}}=\sum_{\nu=0}^{4p-1}e^{\frac{(4p+\nu)^2\pi i}{8p}}=\sum_{\nu=0}^{4p-1}(-1)^{\nu}e^{\frac{\nu^2\pi i}{8p}}\]
so that for \(B\) we can also write
\[\EqKey{en-eq-1212-8}B=\sum_{\nu=0}^{4p-1}\left(1+(-1)^{\nu}\right)e^{\frac{\nu^2\pi i}{8p}}=2\sum_{\mu=0}^{2p-1}e^{\frac{\mu^2\pi i}{2p}}.\tag{8}\]
Just note that in the last sum over \(\nu\) all the terms for odd \(\nu\) vanish, so we need sum only over even \(\nu=2\mu\). Incidentally, the two sums on the right in \Go{en-eq-1212-7}{(7)} are equal, as is easy to see by setting \(\nu=8p-\mu\) in the second sum and letting \(\mu\) run from 1 to \(4p\) or, which amounts to the same thing, from 0 to \((4p-1)\). So we also have
\[B=2\sum_{\nu=0}^{4p-1}e^{\frac{\nu^2\pi i}{8p}}\]
and from \Go{en-eq-1210-5}{(5)}, \Go{en-eq-1212-6}{(6)}, and \Go{en-eq-1212-8}{(8)} we find
\[\pm(1+i^p)i^{\left(\frac{p-1}{2}\right)^2}\sqrt{p}=\pm(1+i)\sqrt{p}=\sum_{\nu=0}^{4p-1}e^{\frac{\nu^2\pi i}{8p}}\]
or, separating the real and imaginary parts,
\[\EqKey{en-eq-1212-9}\pm\sqrt{p}=\sum_{\nu=0}^{4p-1}\cos\frac{\nu^2\pi}{8p}=\sum_{\nu=1}^{4p-1}\sin\frac{\nu^2\pi}{8p}\tag{9}\]
with the value \(\sqrt{p}\) taken positively.

Now put, for short,
\[\frac{\pi}{64p}=\omega\tag{10}\]
and deduce from the equation
\[\sin^2(2\nu+1)^2\omega-\sin^2(2\nu-1)^2\omega=\sin 8\nu\omega\cdot\sin(8\nu^2+2)\omega\]
that
\[\begin{gathered} \sin(8\nu^2+2)\omega=\sin 2\omega\cos 8\nu^2\omega+\cos 2\omega\sin 8\nu^2\omega \\ =\frac{\sin^2(2\nu+1)^2\omega-\sin^2(2\nu-1)^2\omega}{\sin 8\nu\omega}. \end{gathered}\]
Put \(\nu=1\), 2, 3, \(\cdots\), \(4p-1\) and add the resulting equations. Using \Go{en-eq-1212-9}{(9)}, we get
\[\begin{gathered} -\sin 2\omega\pm\sqrt{p}(\cos 2\omega+\sin 2\omega)=\frac{\sin^2 9\omega-\sin^2\omega}{\sin 8\omega} \\ +\frac{\sin^2 25\omega-\sin^2 9\omega}{\sin 16\omega}+\cdots+\frac{\sin^2(8p-1)^2\omega-\sin^2(8p-3)^2\omega}{\sin 8(4p-1)\omega} \end{gathered}\]
\NFolio{FR1}{427}or, rearranging the terms,
\[\begin{aligned} &\pm\sqrt{p}(\cos 2\omega+\sin 2\omega)=\sin\omega\left(\frac{\sin 2\omega}{\sin\omega}-\frac{\sin\omega}{\sin 8\omega}\right) \\ &+\sin^2 9\omega\left(\frac{1}{\sin 8\omega}-\frac{1}{\sin 16\omega}\right)+\sin^2 25\omega\left(\frac{1}{\sin 16\omega}-\frac{1}{\sin 24\omega}\right)+\cdots \\ &+\sin^2(8p-3)^2\omega\left(\frac{1}{\sin 8(4p-2)\omega}-\frac{1}{\sin 8(4p-1)\omega}\right)+\frac{\sin^2(8p-1)^2\omega}{\sin 8(4p-1)\omega}. \end{aligned}\]
The sum in parentheses on the left is positive since \(0<\omega<\frac{\pi}{180}\). Further, since
\[\sin\omega>0,\quad \sin 8\omega>0,\quad \sin 2\omega\sin 8\omega>\sin^2\omega\]
the first term of the sum on the right is positive. Finally, we have the inequalities
\[0<8\omega<16\omega<\cdots<8(4p-1)\omega=\frac{(4p-1)\pi}{8p}<\frac{\pi}{2}\]
and hence
\[\frac{1}{\sin 8\omega}>\frac{1}{\sin 16\omega}>\frac{1}{\sin 24\omega}>\cdots>\frac{1}{\sin 8(4p-1)\omega}>0\]
so that all further terms of the sum on the right of the last equation are also positive. So the \emph{upper} sign holds on the left. \emph{The periods \(\eta_0\), \(\eta_1\) of \(\frac{1}{2}(p-1)\) terms have the values}
\[\EqKey{en-eq-1213-11}\eta_0=\frac{-1+\sqrt{p}}{2},\quad \eta_1=\frac{-1-\sqrt{p}}{2}\quad\text{ or }\quad \eta_0=\frac{-1+i\sqrt{p}}{2},\quad \eta_1=\frac{-1-i\sqrt{p}}{2}\tag{11}\]
\emph{if \(\varepsilon=e^{\frac{2a\pi i}{p}}\), where \(a\) is understood to be a quadratic residue of \(p\). If, however, \(\varepsilon=e^{\frac{2b\pi i}{p}}\) with \(b\) a nonresidue of \(p\), then all the signs before \(\sqrt{p}\) in \Go{en-eq-1213-11}{(11)} must be reversed.} In terms of the Legendre symbol we can also say that \emph{the Gauss sum has the value}
\[\EqKey{en-xq-427-12}\sum_{\nu=0}^{p-1}e^{\nu^2\frac{2k\pi i}{p}}=\left(\frac{k}{p}\right)i^{\left(\frac{p-1}{2}\right)^2}\sqrt{p}\tag{12}\]
\emph{where \(\sqrt{p}\) is to be taken positively throughout.}

The two equations of degree \(\frac{1}{2}(p-1)\) into which the cyclotomic equation splits after adjoining \(\eta_0\) have, for \(p>3\), the forms
\[\EqKey{en-eq-1214-13}\left\{\begin{aligned} &z^{\frac{p-1}{2}}-\eta_0z^{\frac{p-3}{2}}+\cdots+(-1)^{\frac{p-1}{2}}=0, \\ &z^{\frac{p-1}{2}}+(1+\eta_0)z^{\frac{p-3}{2}}+\cdots+(-1)^{\frac{p-1}{2}}=0, \end{aligned}\right.\tag{13}\]
since it is easy to see that for \(p>3\) the sum of the quadratic residues of \(p\) and likewise the sum of the nonresidues are divisible by \(p\). For \(p\equiv 1 \pmod{4}\) these are ``\emph{reciprocal}'' equations, since if \(z\) satisfies either equation, so does \(z'=z^{-1}\). If, however, \(p\equiv-1\) \NFolio{FR1}{428}\(\pmod{4}\), then the substitution \(z'=z^{-1}\) transforms the two equations \Go{en-eq-1214-13}{(13)} into one another. We thus have, for example, the following form for the first equation \Go{en-eq-1214-13}{(13)}.
\[\left\{\begin{aligned} &z^{\frac{p-1}{2}}-\eta_0z^{\frac{p-3}{2}}+\cdots-\eta_0z+1=0,\quad p\equiv 1 \pmod{4}, \\ &z^{\frac{p-1}{2}}-\eta_0z^{\frac{p-3}{2}}+\cdots-(1+\eta_0)z-1=0,\quad p\equiv-1 \pmod{4}. \end{aligned}\right.\tag{14}\]

In other respects the general rules of the preceding section apply to the calculation of the coefficients. The \(k\)th power sum \(p_k\) of the roots of the first equation \Go{en-eq-1214-13}{(13)} is \(\eta_0\) or \(\eta_1\) according as \(k\) is a quadratic residue or a nonresidue of \(p\),
\[2p_k=\left(1+\left(\frac{k}{p}\right)\right)\eta_0+\left(1-\left(\frac{k}{p}\right)\right)\eta_1\tag{15}\]
so that with the help of the law of quadratic reciprocity we can easily determine \(p_2\), \(p_3\), \(\cdots\). The coefficients \(b_2\), \(b_3\), \(\cdots\) of the first equation \Go{en-eq-1214-13}{(13)} are then calculated one by one on the basis of the recurrence formula
\[-kb_k=p_k+b_1p_{k-1}+b_2p_{k-2}+\cdots+b_{k-1}p_1\tag{16}\]
[cf. \Go{en-eq-315-9}{(9)}, \Go{en-f-FR1-102}{p. 102}], say as linear functions of \(\eta_0\) with integer coefficients. For this we use the expressions for \(\eta_1\), \(\eta_0^2\), and \(\eta_0\eta_1\) in terms of \(\eta_0\).
\[\begin{gathered} \eta_1=-1-\eta_0,\quad \eta_0\eta_1=\frac{1}{4}\left(1-(-1)^{\frac{p-1}{2}}p\right), \\ \eta_0^2=\frac{1}{4}\left(-1+(-1)^{\frac{p-1}{2}}p\right)-\eta_0. \end{gathered}\tag{17}\]
For instance, for \(p=31\) we find the following as the first equation \Go{en-eq-1214-13}{(13)}.
\[\begin{aligned} &z^{15}-\eta_0z^{14}-(4+\eta_0)z^{13}-(5-\eta_0)z^{12}+(2+2\eta_0)z^{11}+4z^{10} \\ &-(2+\eta_0)z^9-(2-\eta_0)z^8+(3+\eta_0)z^7+(1-\eta_0)z^6-4z^5 \\ &+2\eta_0z^4+(6+\eta_0)z^3+(3-\eta_0)z^2-(1+\eta_0)z-1=0. \end{aligned}\tag{18}\]
Substituting for \(\eta_0\) its value \Go{en-eq-1213-11}{(11)} and inserting the factor 2 puts this equation into the form
\[\begin{aligned} &(2z^{15}+z^{14}-7z^{13}-11z^{12}+2z^{11}+8z^{10}-3z^9-5z^8+5z^7 \\ &+3z^6-8z^5-2z^4+11z^3+7z^2-z-2)-i\sqrt{31}(z^{14}+z^{13} \\ &-z^{12}-2z^{11}+z^9-z^8-z^7+z^6-2z^4-z^3+z^2+z)=0. \end{aligned}\tag{19}\]

Equations \Go{en-eq-1214-13}{(13)}, multiplied by 2, can always be written in the form
\[\Phi(z)\mp i^{\left(\frac{p-1}{2}\right)^2}\sqrt{p}\Psi(z)=0\tag{20}\]
where \(\Phi\) and \(\Psi\) are polynomials in \(z\) with integer coefficients, of degrees \(\frac{p-1}{2}\) and \(\frac{p-3}{2}\) and with leading coefficients 2 and 1. We have
\[z^{\frac{p-1}{2}}\Phi\left(\frac{1}{z}\right)=\pm\Phi(z),\quad z^{\frac{p-1}{2}}\Psi\left(\frac{1}{z}\right)=\Psi(z)\tag{21}\]
where the upper or lower sign holds according as \(p\equiv 1\) or \(-1 \pmod{4}\).

\NFolio{FR1}{429}\Head{\SecKey{3.5-s8}\HeadMark{3.5-h1217}{§ 8. The Lagrange Solvents of the Cyclotomic Equation}§ 8. The Lagrange Solvents of the Cyclotomic Equation.}
The ``\emph{Lagrange solvents}'' of the cyclotomic equations are essential to their further study. As before, let \(\varepsilon\) stand for a primitive \(p\)th root of unity and \(g\) for a primitive congruence root of \(p\), and introduce a primitive root of unity \(\alpha\) of degree \((p-1)\). With its help we form, in accordance with equations \Go{en-eq-1137-13}{(13)}, \Go{en-f-FR1-398}{p. 398}, the solvent
\[\EqKey{en-eq-1218-1}(\alpha^{\mu}, \varepsilon)=\sum_{\varkappa=0}^{p-2}\alpha^{\mu\varkappa}\varepsilon^{g^{\varkappa}}\tag{1}\]
where \(\mu\) is an integer that, as an exponent of the root of unity of degree \((p-1)\), may be restricted to the values 0, 1, 2, \(\cdots\), \(p-2\). For \(\mu=0\) we of course have simply \((1, \varepsilon)=-1\).

If we put
\[g^{\varkappa}\equiv k \pmod{p}\tag{2}\]
then \(k\) runs \(\mkern-8mu\mon{p}\) through a residue system 1, 2, 3, \(\cdots\), \(p-1\) of numbers not divisible by \(p\) as \(\varkappa\) runs through the numbers 0, 1, 2, \(\cdots\), \(p-2\). In the elements of the theory of numbers\Fn{Cf. ``Dirichlet-Dedekind,'' pp. 67 ff.} the number \(\varkappa\) is called the ``\emph{index}'' of \(k\) and we write \(\varkappa=\operatorname{ind}k\), so that each of the residues 1, 2, 3, \(\cdots\), \(p-1\) is assigned one definite number from 0, 1, 2, \(\cdots\), \(p-2\) as its index\Fn{In 1839 \Sp{Jacobi} published tables of indices for all primes \(p\) under 1000 in the ``Canon arithmeticus.''}. In accordance with a familiar rule for logarithms, the indices satisfy the congruence
\[\EqKey{en-eq-1219-3}\operatorname{ind}(k\cdot l)\equiv\operatorname{ind}k+\operatorname{ind}l \pmod{p-1}\tag{3}\]
which can be read directly from the congruence
\[k\cdot l\equiv g^{\operatorname{ind}k}\cdot g^{\operatorname{ind}l}\equiv g^{\operatorname{ind}k+\operatorname{ind}l} \pmod{p}.\]

The Lagrange solvent \Go{en-eq-1218-1}{(1)} can be rewritten as
\[\EqKey{en-xq-429-4}(\alpha^{\mu}, \varepsilon)=\sum_{k=1}^{p-1}\alpha^{\mu\operatorname{ind}k}\varepsilon^k.\tag{4}\]
In this notation it is easy to derive some important rules for products of two solvents. First we have
\[(\alpha^{\mu}, \varepsilon)(\alpha^{\nu}, \varepsilon)=\sum_{k=1}^{p-1}\sum_{l=1}^{p-1}\alpha^{\mu\operatorname{ind}k+\nu\operatorname{ind}l}\varepsilon^{k+l}.\]
Since, with \(k\) fixed, \(kl\) as well as \(l\) runs through a system of numbers incongruent \(\mkern-8mu\mon{p}\) and not divisible by \(p\), we can use \Go{en-eq-1219-3}{(3)} to write
\[(\alpha^{\mu}, \varepsilon)(\alpha^{\nu}, \varepsilon)=\sum_{k=1}^{p-1}\left(\alpha^{(\mu+\nu)\operatorname{ind}k}\sum_{l=1}^{p-1}\alpha^{\nu\operatorname{ind}l}\varepsilon^{k(l+1)}\right)\]
\NFolio{FR1}{430}or, reversing the order of summation,
\[\EqKey{en-eq-1220-5}(\alpha^{\mu}, \varepsilon)(\alpha^{\nu}, \varepsilon)=\sum_{l=1}^{p-1}\left(\alpha^{\nu\operatorname{ind}l}\sum_{k=1}^{p-1}\alpha^{(\mu+\nu)\operatorname{ind}k}\varepsilon^{k(l+1)}\right).\tag{5}\]

First, if \(\mu\equiv-\nu \pmod{p-1}\), the inner sum has the value \(-1\) or \((p-1)\), according as \(l=1\), 2, \(\cdots\), \(p-2\) or \(=p-1\).
\[\EqKey{en-eq-1221-6}(\alpha^{\nu}, \varepsilon)(\alpha^{-\nu}, \varepsilon)=-\sum_{l=1}^{p-1}\alpha^{\nu\operatorname{ind}l}+p\alpha^{\nu\operatorname{ind}(p-1)}.\tag{6}\]
Now \(\operatorname{ind}l\) runs through a residue system \(\mkern-8mu\mon{(p-1)}\) in the first sum. If \(\nu\not\equiv 0 \pmod{p-1}\), then \(\alpha^{\nu}\) is a root of unity of degree \((p-1)\) different from 1, so that the sum on the right in \Go{en-eq-1221-6}{(6)} vanishes. On the other hand,
\[\operatorname{ind}(p-1)=\frac{p-1}{2},\quad \alpha^{\operatorname{ind}(p-1)}=-1\]
which leads to the following theorem: \emph{If \(\nu\not\equiv 0 \pmod{p-1}\), the product of the two solvents \((\alpha^{\nu}, \varepsilon)\) and \((\alpha^{-\nu}, \varepsilon)\) is given by the rule}
\[\EqKey{en-eq-1221-7}(\alpha^{\nu}, \varepsilon)(\alpha^{-\nu}, \varepsilon)=(-1)^{\nu}p.\tag{7}\]
For \(\nu\equiv 0 \pmod{p-1}\) this rule does not hold, however, since, as we noted above, \((\alpha^0, \varepsilon)=(1, \varepsilon)=-1\).

Second, if \(\mu+\nu\not\equiv 0 \pmod{p-1}\), the inner sum \Go{en-eq-1220-5}{(5)} vanishes for \(l=p-1\). At this value of \(l\), we have \(\varepsilon^{k(l+1)}=1\), while \(\alpha^{\mu+\nu}\) is a root of unity of degree \((p-1)\) different from 1. We can therefore also write, in place of \Go{en-eq-1220-5}{(5)},
\[(\alpha^{\mu}, \varepsilon)(\alpha^{\nu}, \varepsilon)=\sum_{l=1}^{p-2}\left(\alpha^{\nu\operatorname{ind}l}\sum_{k=1}^{p-1}\alpha^{(\mu+\nu)\operatorname{ind}k}\varepsilon^{k(l+1)}\right).\]
On the basis of \Go{en-eq-1219-3}{(3)} we can also rewrite the expression on the right as
\[(\alpha^{\mu}, \varepsilon)(\alpha^{\nu}, \varepsilon)=\sum_{l=1}^{p-2}\left(\alpha^{\nu\operatorname{ind}l-(\mu+\nu)\operatorname{ind}(l+1)}\sum_{k=1}^{p-1}\alpha^{(\mu+\nu)\operatorname{ind}k(l+1)}\varepsilon^{k(l+1)}\right).\]
Now since \(l+1\not\equiv 0 \pmod{p}\), both \(k\) and \(k(l+1)\) run through a system of numbers incongruent \(\mkern-8mu\mon{p}\) and not divisible by \(p\). The inner sum thus gives the solvent \((\alpha^{\mu+\nu}, \varepsilon)\), independently of \(l\). For brevity we put
\[\EqKey{en-eq-1222-8}\sum_{l=1}^{p-2}\alpha^{\nu\operatorname{ind}l-(\mu+\nu)\operatorname{ind}(l+1)}=\psi_{\mu,\nu}(\alpha)\tag{8}\]
and we have the following theorem: \emph{If \(\mu+\nu\not\equiv 0 \pmod{p-1}\), the product of the two solvents \((\alpha^{\mu}, \varepsilon)\) and \((\alpha^{\nu}, \varepsilon)\) is the solvent \((\alpha^{\mu+\nu}, \varepsilon)\) multiplied by \(\psi_{\mu,\nu}(\alpha)\),}
\[\EqKey{en-eq-1222-9}(\alpha^{\mu}, \varepsilon)(\alpha^{\nu}, \varepsilon)=\psi_{\mu,\nu}(\alpha)\cdot(\alpha^{\mu+\nu}, \varepsilon)\tag{9}\]
\emph{where \(\psi_{\mu,\nu}(\alpha)\) is the linear combination with integer coefficients of roots of unity of degree \((p-1)\) defined by \Go{en-eq-1222-8}{(8)}.} Relation \Go{en-eq-1222-9}{(9)} remains valid if one of the numbers \(\mu\), \(\nu\) is congruent \(\mkern-8mu\mon{(p-1)}\) to 0, in which case \NFolio{FR1}{431}we have \((1, \varepsilon)=-1\) and \(\psi_{\mu,0}(\alpha)=-1\) or \(\psi_{0,\nu}(\alpha)=-1\), respectively. These last two statements can also be read from \Go{en-eq-1222-8}{(8)}, the equation \(\psi_{\mu,0}(\alpha)=-1\) at once and the equation \(\psi_{0,\nu}(\alpha)=-1\) by a short argument\Fn{If \(l^{-1}\) is the residue modulo \(p\) that gives a product congruent to 1 when multiplied by \(l\), then \(\operatorname{ind}l^{-1}\equiv-\operatorname{ind}l \pmod{p-1}\), so that \Go{en-eq-1222-8}{(8)} gives
\[\psi_{0,\nu}(\alpha)=\sum_{l=1}^{p-2}\alpha^{-\nu(\operatorname{ind}l^{-1}+\operatorname{ind}(l+1))}=\sum_{l=1}^{p-2}\alpha^{-\nu\operatorname{ind}(1+l^{-1})}.\]
Since \(l^{-1}\), like \(l\), runs \(\mkern-8mu\mon{p}\) through the numbers 1, 2, \(\cdots\), \(p-2\), it follows that \(\psi_{0,\nu}(\alpha)=-1\).}.

Since interchanging \(\mu\) and \(\nu\) takes relation \Go{en-eq-1222-9}{(9)} into itself, the expressions \(\psi_{\mu,\nu}(\alpha)\) satisfy the rule
\[\EqKey{en-eq-1223-10}\psi_{\nu,\mu}(\alpha)=\psi_{\mu,\nu}(\alpha).\tag{10}\]
We can readily verify the rule directly from expression \Go{en-eq-1222-8}{(8)} for \(\psi_{\mu,\nu}(\alpha)\) by extending the argument of the last note.

To find another relation between the functions \(\psi_{\mu,\nu}(\alpha)\) of \(\alpha\), we substitute \(-\mu-\nu\) for \(\mu\) in \Go{en-eq-1222-9}{(9)} and must then assume \(\mu\not\equiv 0 \pmod{p-1}\).
\[(\alpha^{-\mu-\nu}, \varepsilon)(\alpha^{\nu}, \varepsilon)=\psi_{-\mu-\nu,\nu}(\alpha)(\alpha^{-\mu}, \varepsilon).\]
If we multiply both sides by the factor \((\alpha^{\mu+\nu}, \varepsilon)(\alpha^{\mu}, \varepsilon)\), then, still assuming \(\mu+\nu\not\equiv 0 \pmod{p-1}\), we get by rule \Go{en-eq-1221-7}{(7)}
\[(-1)^{\mu+\nu}p(\alpha^{\mu}, \varepsilon)(\alpha^{\nu}, \varepsilon)=(-1)^{\mu}p\cdot\psi_{-\mu-\nu,\nu}(\alpha)(\alpha^{\mu+\nu}, \varepsilon).\]
Comparison with equation \Go{en-eq-1222-9}{(9)} gives the following theorem: \emph{If \(\mu\not\equiv 0\), \(\mu+\nu\not\equiv 0 \pmod{p-1}\), the expressions \(\psi\) satisfy the rule}
\[\EqKey{en-eq-1224-11}\psi_{-\mu-\nu,\nu}(\alpha)=(-1)^{\nu}\psi_{\mu,\nu}(\alpha).\tag{11}\]

Replacing \(\alpha\) by \(\alpha^{-1}\), also a primitive root of unity of degree \((p-1)\), gives from \Go{en-eq-1222-9}{(9)}
\[(\alpha^{-\mu}, \varepsilon)(\alpha^{-\nu}, \varepsilon)=\psi_{\mu,\nu}(\alpha^{-1})(\alpha^{-\mu-\nu}, \varepsilon).\]
Multiply this equation by \Go{en-eq-1222-9}{(9)} and apply rule \Go{en-eq-1221-7}{(7)} repeatedly, and we find the theorem \emph{that if \(\mu\not\equiv 0\), \(\nu\not\equiv 0\), \(\mu+\nu\not\equiv 0 \pmod{p-1}\), the rule is}
\[\EqKey{en-eq-1225-12}\psi_{\mu,\nu}(\alpha)\psi_{\mu,\nu}(\alpha^{-1})=p.\tag{12}\]

Neither \((\alpha^0, \varepsilon)=-1\) nor any of the solvents \((\alpha, \varepsilon)\), \((\alpha^2, \varepsilon)\), \(\cdots\) is zero, as is clear at once from \Go{en-eq-1221-7}{(7)}. Now when \(\lambda+\mu\not\equiv 0\), \(\lambda+\mu+\nu\not\equiv 0 \pmod{p-1}\), we have by \Go{en-eq-1222-9}{(9)}
\[\begin{aligned} (\alpha^{\lambda}, \varepsilon)(\alpha^{\mu}, \varepsilon)&=\psi_{\lambda,\mu}(\alpha)(\alpha^{\lambda+\mu}, \varepsilon), \\ (\alpha^{\lambda+\mu}, \varepsilon)(\alpha^{\nu}, \varepsilon)&=\psi_{\lambda+\mu,\nu}(\alpha)(\alpha^{\lambda+\mu+\nu}, \varepsilon). \end{aligned}\]
Multiply the two equations and cancel the common nonzero factor \((\alpha^{\lambda+\mu}, \varepsilon)\) on the right and left.
\[(\alpha^{\lambda}, \varepsilon)(\alpha^{\mu}, \varepsilon)(\alpha^{\nu}, \varepsilon)=\psi_{\lambda,\mu}(\alpha)\psi_{\lambda+\mu,\nu}(\alpha)(\alpha^{\lambda+\mu+\nu}, \varepsilon).\]
\NFolio{FR1}{432}If \((\lambda+\nu)\) and \((\mu+\nu)\) are not divisible by \((p-1)\) either, we can set up a corresponding equation with any other order of the three exponents \(\lambda\), \(\mu\), \(\nu\). The form of these equations gives the theorem \emph{that if the conditions}
\[\mu+\nu\not\equiv 0,\quad \nu+\lambda\not\equiv 0,\quad \lambda+\mu\not\equiv 0,\quad \lambda+\mu+\nu\not\equiv 0 \pmod{p-1}\]
\emph{are satisfied, then the value of the product \(\psi_{\lambda,\mu}(\alpha)\psi_{\lambda+\mu,\nu}(\alpha)\) is unchanged by any permutation of the three numbers \(\lambda\), \(\mu\), \(\nu\), so that we find, for example, the relation}
\[\EqKey{en-eq-1226-13}\psi_{\lambda,\mu}(\alpha)\psi_{\lambda+\mu,\nu}(\alpha)=\psi_{\mu,\nu}(\alpha)\psi_{\mu+\nu,\lambda}(\alpha).\tag{13}\]

We now take the first of the two numbers \(\mu\), \(\nu\) to be a multiple of the second, \(\nu\), and for this purpose put, say, \(\mu\nu\) in place of \(\mu\). For brevity put
\[\alpha^{\nu}=\beta\tag{14}\]
so that \(\beta\) may be any root of unity of degree \((p-1)\). Only the case \(\beta=1\) will be excluded from the next formulas, since we will require \(\nu\not\equiv 0 \pmod{p-1}\). First, substituting \(\mu\nu\) for \(\nu\) in \Go{en-eq-1221-7}{(7)}, we find \emph{the rule, valid under the condition \(\beta^{\mu}\neq 1\),}
\[\EqKey{en-eq-1227-15}(\beta^{\mu}, \varepsilon)(\beta^{-\mu}, \varepsilon)=(-1)^{\mu\nu}p.\tag{15}\]
From \Go{en-eq-1218-1}{(1)} we have
\[\EqKey{en-eq-1227-16}(\alpha^{\mu\nu}, \varepsilon)=(\beta^{\mu}, \varepsilon)=\varepsilon+\beta^{\mu}\varepsilon^g+\beta^{2\mu}\varepsilon^{g^2}+\cdots+\beta^{(p-2)\mu}\varepsilon^{g^{p-2}}.\tag{16}\]
Now rewrite relation \Go{en-eq-1222-9}{(9)}, with \(\mu\nu\) in place of \(\mu\), in terms of these expressions formed with the root of unity \(\beta\) of degree \((p-1)\). It follows \emph{that if}
\[\EqKey{en-eq-1227-17}(\mu+1)\nu\not\equiv 0 \pmod{p-1}\tag{17}\]
\emph{then the relation}
\[\EqKey{en-eq-1227-18}(\beta^{\mu}, \varepsilon)(\beta, \varepsilon)=\psi_{\mu}(\beta)(\beta^{\mu+1}, \varepsilon)\tag{18}\]
\emph{holds, where \(\psi_{\mu}(\beta)\) has the following meaning.}
\[\EqKey{en-eq-1227-19}\psi_{\mu}(\beta)=\sum_{l=1}^{p-2}\beta^{\operatorname{ind}l-(\mu+1)\operatorname{ind}(l+1)}.\tag{19}\]
If \(\nu\) is coprime to \((p-1)\), then all the numbers \(\mu=1\), 2, 3, \(\cdots\), \(p-3\) satisfy condition \Go{en-eq-1227-17}{(17)}. But if the greatest common divisor of \(\nu\) and \((p-1)\) is \(\nu'\), with, say, \((p-1)=\nu'\cdot t\), then the numbers \(\mu=1\), 2, \(\cdots\), \(t-2\) at any rate satisfy \Go{en-eq-1227-17}{(17)}.

Now take \(\nu\) to be any divisor of \((p-1)\) other than \((p-1)\) itself, and put \(p-1=\nu t\), so that \(\beta\) becomes a primitive root of unity of degree \(t\). Then \(\beta^{t\mu}=1\), \(\beta^{(t+1)\mu}=\beta^{\mu}\), \(\cdots\) hold, and the sum \Go{en-eq-1227-16}{(16)} becomes
\[\EqKey{en-eq-1228-20}(\beta^{\mu}, \eta)=\eta_0+\beta^{\mu}\eta_1+\beta^{2\mu}\eta_2+\cdots+\beta^{(t-1)\mu}\eta_{t-1}\tag{20}\]
\NFolio{FR1}{433}where the \(\eta\) are the periods of \(\nu\) terms of the \(p\)th roots of unity, to be formed in accordance with \Go{en-eq-1197-9}{(9)}, \Go{en-f-FR1-419}{p. 419}. \emph{For these ``Lagrange solvents of the periods of \(\nu\) terms'' we then have, in accordance with \Go{en-eq-1227-15}{(15)} and \Go{en-eq-1227-18}{(18)}, the relations}
\[\EqKey{en-eq-1228-21}(\beta^{\mu}, \eta)(\beta^{-\mu}, \eta)=(-1)^{\mu\nu}p\tag{21}\]
\[\EqKey{en-eq-1228-22}(\beta^{\mu}, \eta)(\beta, \eta)=\psi_{\mu}(\beta)(\beta^{\mu+1}, \eta)\tag{22}\]
\emph{where \(\mu\) is one of the numbers \(\mu=1\), 2, 3, \(\cdots\), \(t-2\) and \(\psi_{\mu}(\beta)\) is given by \Go{en-eq-1227-19}{(19)}.}

Rules \Go{en-eq-1223-10}{(10)} ff. have a few more consequences for the expressions \Go{en-eq-1227-19}{(19)}. First \Go{en-eq-1223-10}{(10)} gives
\[\psi_{\mu}(\beta)=\psi_{\mu\nu,\nu}(\alpha)=\psi_{\nu,\mu\nu}(\alpha)\]
so that by \Go{en-eq-1222-8}{(8)} the expression \(\psi_{\mu}(\beta)\) can be defined in place of \Go{en-eq-1227-19}{(19)} by
\[\EqKey{en-eq-1229-23}\psi_{\mu}(\beta)=\sum_{l=1}^{p-2}\beta^{\mu\operatorname{ind}l-(\mu+1)\operatorname{ind}(l+1)}.\tag{23}\]

The number \(\beta\) is any primitive root of unity of degree \(t\). If \(\varkappa\) is any number in the sequence 1, 2, 3, \(\cdots\), \((t-2)\) coprime to \(t\), we can also use \(\beta^{\varkappa}\) in place of \(\beta\) and then have by \Go{en-eq-1229-23}{(23)}
\[\psi_{\mu}(\beta^{\varkappa})=\sum_{l=1}^{p-2}\beta^{\varkappa\mu\operatorname{ind}l-(\varkappa+\varkappa\mu)\operatorname{ind}(l+1)}.\]
If we choose for \(\mu\) the number among 1, 2, \(\cdots\), \(t-2\) satisfying the congruence \(\varkappa\mu\equiv 1 \pmod{t}\), then the right-hand side of the last equation gives the expression \(\psi_{\varkappa}(\beta)\). We therefore have the following theorem: \emph{If \(\beta\) is a primitive root of unity of degree \(t\), \(\varkappa\) is a number in the sequence 1, 2, \(\cdots\), \(t-2\) coprime to \(t\), and \(\mu\) is the solution of the congruence \(\varkappa\mu\equiv 1 \pmod{t}\) that differs from \(\mu=t-1\), then}
\[\EqKey{en-eq-1230-24}\psi_{\mu}(\beta^{\varkappa})=\psi_{\varkappa}(\beta).\tag{24}\]
Once a single \(\psi_{\mu}(\beta)\) has been calculated, \(\psi_{\varkappa}(\beta)\) follows simply by replacing \(\beta\) by \(\beta^{\varkappa}\).

Let \(p-1=\nu t\) still hold. Substituting the product \(\mu\nu\) for \(\mu\) in equation \Go{en-eq-1224-11}{(11)} gives
\[\psi_{-\mu-1}(\beta)=(-1)^{\nu}\psi_{\mu}(\beta).\]
\emph{If \(\lambda\) satisfies the congruence}
\[\lambda+\mu+1\equiv 0 \pmod{t}\tag{25}\]
\emph{then we have the equation}
\[\EqKey{en-eq-1231-26}\psi_{\lambda}(\beta)=(-1)^{\nu}\psi_{\mu}(\beta).\tag{26}\]
Along with \(\mu\), \(\lambda\) is also in the sequence 1, 2, \(\cdots\), \(t-2\).

We add to this the relation that follows from \Go{en-eq-1225-12}{(12)},
\[\EqKey{en-eq-1232-27}\psi_{\mu}(\beta)\psi_{\mu}(\beta^{-1})=p.\tag{27}\]
\NFolio{FR1}{434}Finally, substitute the numbers \(2\mu\nu\) and \(\nu\) for \(\lambda\) and \(\mu\) in relation \Go{en-eq-1226-13}{(13)}, which by the hypotheses used there requires
\[2\nu\not\equiv 0,\quad (2\mu+1)\nu\not\equiv 0,\quad 2\nu(\mu+1)\not\equiv 0 \pmod{p-1}\]
In view of \(p-1=\nu t\), these conditions can be put in the form
\[\EqKey{en-eq-1232-28}2\not\equiv 0,\quad 2\mu+1\not\equiv 0,\quad 2\mu+2\not\equiv 0 \pmod{t}.\tag{28}\]
If we also take into account that \(\psi_{2\nu,2\mu\nu}(\alpha)=\psi_{\mu}(\alpha^{2\nu})=\psi_{\mu}(\beta^2)\), then under conditions \Go{en-eq-1232-28}{(28)} we get the relation
\[\EqKey{en-eq-1232-29}\psi_{2\mu}(\beta)\psi_{2\mu+1}(\beta)=\psi_1(\beta)\psi_{\mu}(\beta^2).\tag{29}\]

To solve the cyclotomic equation by means of Lagrange solvents, we need to know the expressions \(\psi_{\mu}(\beta)\). Relations \Go{en-eq-1230-24}{(24)} ff. are valuable for calculating them. Apart from \Go{en-eq-1232-27}{(27)}, these relations are independent of which number \(p\) congruent \(\mkern-8mu\mon{t}\) to 1 is given. If \(t=7\), for instance, then since \(\nu\) is even in this case, \Go{en-eq-1231-26}{(26)} gives the relations
\[\EqKey{en-eq-1233-30}\psi_4(\beta)=\psi_2(\beta),\quad \psi_5(\beta)=\psi_1(\beta).\tag{30}\]
for the five expressions \(\psi_1(\beta)\), \(\psi_2(\beta)\), \(\cdots\), \(\psi_5(\beta)\). From \Go{en-eq-1230-24}{(24)} we have the four equations
\[\EqKey{en-eq-1233-31}\psi_2(\beta^4)=\psi_4(\beta),\quad \psi_3(\beta^5)=\psi_5(\beta),\quad \psi_4(\beta^2)=\psi_2(\beta),\quad \psi_5(\beta^3)=\psi_3(\beta)\tag{31}\]
of which the last two follow from the first two. Thus the expression \(\psi_2(\beta)\) satisfies the equation
\[\psi_2(\beta)=\psi_2(\beta^2)=\psi_2(\beta^4)\tag{32}\]
and can therefore be put in the following form, using the cyclotomic equation of degree 7 that holds for \(\beta\).
\[\psi_2(\beta)=a+b(\beta+\beta^2+\beta^4)\]
Here \(a\) and \(b\) are integers. This may also be written as
\[\psi_2(\beta)=a+b\frac{-1+i\sqrt{7}}{2}\]
and from \Go{en-eq-1232-27}{(27)} we further infer that
\[4p=(2a-b)^2+7b^2.\]
If \(b\) were odd, the right-hand side of this equation would be divisible by 8, whereas on the left we have a number congruent \(\mkern-8mu\mon{8}\) to 4. We can therefore put \(b=2c\) with integer \(c\) and find
\[\EqKey{en-eq-1233-33}p=(a-c)^2+7c^2\tag{33}\]
an equation that could be taken further quite readily, using some theorems on binary quadratic forms with integer coefficients. For \(p=29\) we find
\[\psi_2(\beta)=1+4\beta+4\beta^2+4\beta^4\]
\NFolio{FR1}{435}by direct calculation from \Go{en-eq-1227-19}{(19)}, so that here \(a=1\), \(c=2\) in agreement with \Go{en-eq-1233-33}{(33)}. Further, from \Go{en-eq-1233-31}{(31)} and \Go{en-eq-1233-30}{(30)} we have
\[\psi_3(\beta)=\psi_1(\beta^3),\quad \psi_5(\beta)=\psi_1(\beta)\]
so that only \(\psi_1(\beta)\) remains to be calculated. In the case \(p=29\), direct calculation of \(\psi_1(\beta)\) from \Go{en-eq-1227-19}{(19)} gives
\[\begin{aligned} \psi_1(\beta)&=-4\beta^2+2\beta^4-\beta^5+2\beta^6, \\ \psi_3(\beta)&=-\beta+2\beta^4+2\beta^5-4\beta^6. \end{aligned}\]
The relations that follow from \Go{en-eq-1232-27}{(27)} and \Go{en-eq-1232-29}{(29)},
\[\psi_1(\beta)\psi_1(\beta^{-1})=29,\quad \psi_3(\beta)\psi_3(\beta^{-1})=29,\quad \psi_2(\beta)\psi_3(\beta)=\psi_1(\beta)\psi_1(\beta^2)\]
are easily checked.

\Head{\SecKey{3.5-s9}\HeadMark{3.5-h1234}{§ 9. Solution of the Cyclotomic Equation}§ 9. Solution of the Cyclotomic Equation.}
The general theorems of Galois theory provide a way to set about solving the cyclotomic equation
\[\EqKey{en-eq-1235-1}x^{p-1}+x^{p-2}+\cdots+x+1=0.\tag{1}\]
which is irreducible in the rational field \(\mathfrak{R}\). The series of indices of the Galois group \(\mathfrak{G}_{p-1}\) of this equation is given by the prime divisors \(t_1\), \(t_2\), \(t_3\), \(\cdots\) of the number \(p-1=t_1\cdot t_2\cdot t_3\cdots\). Each auxiliary equation of degree \(t_{\nu}\) is cyclic and, by \Go{en-f-FR1-416}{pp. 416} ff., after adjoining a primitive root of unity of degree \(t_{\nu}\), can be solved by a pure equation of that degree, and hence by extracting a root of degree \(t_{\nu}\). All the roots of unity to be adjoined are contained in the field \(\mathfrak{K}=(\mathfrak{R}, \alpha)\), where \(\alpha\) is, as just before, a primitive root of unity of degree \((p-1)\). The quantity \(\alpha\), an ``accessory irrationality'' of equation \Go{en-eq-1235-1}{(1)}, is found by solving cyclotomic equations of degrees below \(p\). \emph{In the field \(\mathfrak{K}\), then, the cyclotomic equation \Go{en-eq-1235-1}{(1)} can be solved by a chain of root extractions of degrees \(t_1\), \(t_2\), \(t_3\), \(\cdots\).} The discussion on \Go{en-f-FR1-418}{p. 418} applies to calculating \(\alpha\). We find \(\alpha\) by solving cyclotomic equations of prime degrees \(<p\) and by extracting roots. We thus have the theorem \emph{that in the rational field \(\mathfrak{R}\) the cyclotomic equations are solvable ``algebraically,'' that is, by rational calculations and root extractions alone.}

The reduction of the cyclotomic equation \Go{en-eq-1235-1}{(1)} to pure equations is carried out by means of the Lagrange solvents introduced in \Go{en-3.5-s8}{§ 8}. Put \(p-1=\nu\cdot t\) with \(t>1\), without requiring the latter factor to be prime, and let \(\beta\) again stand for a primitive root of unity of degree \(t\). From \Go{en-eq-1228-22}{(22)}, \Go{en-f-FR1-433}{p. 433}, we then set up the equations
\[\begin{array}{rl} (\beta, \eta)(\beta, \eta) & =\psi_1(\beta)(\beta^2, \eta), \\ (\beta^2, \eta)(\beta, \eta) & =\psi_2(\beta)(\beta^3, \eta), \\ (\beta^3, \eta)(\beta, \eta) & =\psi_3(\beta)(\beta^4, \eta), \\ \hdotsfor{2} \\ (\beta^{\mu-1}, \eta)(\beta, \eta) & =\psi_{\mu-1}(\beta)(\beta^{\mu}, \eta). \end{array}\]
\NFolio{FR1}{436}By \Go{en-eq-1228-21}{(21)}, \Go{en-f-FR1-433}{p. 433}, none of the solvents that occur here can vanish. If we multiply the preceding equations, we can therefore cancel the common nonzero factor \((\beta^2,\penalty300  \eta)(\beta^3,\penalty300  \eta)\cdots(\beta^{\mu-1},\penalty300  \eta)\) on the right and left.
\[\EqKey{en-eq-1236-2}(\beta, \eta)^{\mu}=\psi_1(\beta)\psi_2(\beta)\cdots\psi_{\mu-1}(\beta)\cdot(\beta^{\mu}, \eta).\tag{2}\]
In particular, put \(\mu=t-1\) and multiply both sides by the further factor \((\beta, \eta)\). In place of the product \((\beta, \eta)(\beta^{t-1}, \eta)\) on the right, we may put the value \((-1)^{\nu}p\) by \Go{en-eq-1228-21}{(21)}, \Go{en-f-FR1-433}{p. 433}, and thus get
\[\EqKey{en-eq-1236-3}(\beta, \eta)^t=(-1)^{\nu}p\psi_1(\beta)\psi_2(\beta)\cdots\psi_{t-2}(\beta).\tag{3}\]

Equations \Go{en-eq-1236-2}{(2)} and \Go{en-eq-1236-3}{(3)}, together with the equations following from \Go{en-eq-1228-20}{(20)}, \Go{en-f-FR1-432}{p. 432},
\[\EqKey{en-eq-1237-4}\left\{\begin{array}{llll} \eta_0+\beta\eta_1 & +\beta^2\eta_2 & +\cdots+\beta^{t-1}\eta_{t-1} & =(\beta, \eta), \\ \eta_0+\beta^2\eta_1 & +\beta^4\eta_2 & +\cdots+\beta^{2(t-1)}\eta_{t-1} & =(\beta^2, \eta), \\ \eta_0+\beta^3\eta_1 & +\beta^6\eta_2 & +\cdots+\beta^{3(t-1)}\eta_{t-1} & =(\beta^3, \eta), \\ \hdotsfor{4} \\ \eta_0+\beta^{t-1}\eta_1 & +\beta^{2(t-1)}\eta_2 & +\cdots+\beta^{(t-1)^2}\eta_{t-1} & =(\beta^{t-1}, \eta) \end{array}\right.\tag{4}\]
give the solution of the resolvent \(g(w)=0\) of degree \(t\), set up in \Go{en-eq-1198-12}{(12)}, \Go{en-f-FR1-420}{p. 420}, for the cyclotomic equation. Its roots are the periods \(\eta_0\), \(\eta_1\), \(\cdots\), \(\eta_{t-1}\) of \(\nu\) terms. \emph{From \Go{en-eq-1236-3}{(3)} we get \((\beta, \eta)\) by extracting a root of degree \(t\) of a number in the field \((\mathfrak{R}, \beta)\). We can then find \((\beta^2, \eta)\), \((\beta^3, \eta)\), \(\cdots\), \((\beta^{t-1}, \eta)\) from \Go{en-eq-1236-2}{(2)} and}
\[\EqKey{en-eq-1237-5}(\beta, \eta)(\beta^{t-1}, \eta)=(-1)^{\nu}p\tag{5}\]
\emph{by rational calculation in terms of \((\beta, \eta)\). We then get the period \(\eta_{\varkappa}\) from \Go{en-eq-1237-4}{(4)} and}
\[\eta_0+\eta_1+\eta_2+\cdots+\eta_{t-1}=-1\tag{6}\]
\emph{in the form}
\[t\eta_{\varkappa}=-1+\beta^{-\varkappa}(\beta, \eta)+\beta^{-2\varkappa}(\beta^2, \eta)+\beta^{-3\varkappa}(\beta^3, \eta)+\cdots+\beta^{-(t-1)\varkappa}(\beta^{t-1}, \eta).\tag{7}\]

In this procedure we can take \(\nu=1\), \(t=p-1\). The solvents \((\alpha, \varepsilon)\) then take the place of the \((\beta, \eta)\), and the individual roots \(\varepsilon_{\varkappa}\) take the place of the periods \(\eta_{\varkappa}\). On the other hand, it accords with the conceptions of Galois theory to work only with cyclic equations of prime degree and to set \(t\) in the preceding development equal to a first prime divisor \(t_1\) of \((p-1)\). The further cyclic auxiliary equations of prime degree that then follow are to be treated by the general rules on \Go{en-f-FR1-413}{pp. 413} ff.

As a first example we consider the degree \(p=13\). If \(\varepsilon=e^{\frac{2i\pi}{13}}\), then the period
\[\eta=\varepsilon+\varepsilon^4+\varepsilon^3+\varepsilon^{12}+\varepsilon^9+\varepsilon^{10}\]
satisfies the quadratic resolvent given on \Go{en-f-FR1-422}{p. 422} and has the value
\[\eta=\frac{-1+\sqrt{13}}{2}.\]
\NFolio{FR1}{437}In the field \((\mathfrak{R}, \eta)\) the cyclotomic equation becomes reducible and gives the equation of the sixth degree for the six terms of the period \(\eta\) (cf. \Go{en-f-FR1-422}{p. 422}).
\[\EqKey{en-eq-1239-8}z^{6}-\eta z^{5}+2z^{4}-(1+\eta)z^{3}+2z^{2}-\eta z+1=0.\tag{8}\]
The biquadratic resolvent, also given on \Go{en-f-FR1-423}{p. 423}, becomes reducible in the field \((\mathfrak{R}, \eta)\) as well and gives for the two periods
\[\zeta=\varepsilon+\varepsilon^{3}+\varepsilon^{9},\quad \zeta'=\varepsilon^{4}+\varepsilon^{12}+\varepsilon^{10}=\eta-\zeta\]
the quadratic equation
\[w^{2}-\eta w+(2-\eta)=0\]
with the two solutions
\[\zeta, \zeta'=\frac{-1+\sqrt{13}}{4}\pm\frac{i}{2}\sqrt{\frac{13-3\sqrt{13}}{2}}.\]
After adjoining \(\zeta\), equation \Go{en-eq-1239-8}{(8)} too becomes reducible and gives, by \Go{en-f-FR1-423}{p. 423}, the cyclic cubic equation for \(\varepsilon\), \(\varepsilon^{3}\), \(\varepsilon^{9}\),
\[z^{3}-\zeta z^{2}+\zeta' z-1=0\]
which, by \Go{en-f-FR1-413}{pp. 413} ff., can be solved using a cube root.

The example \(p=17\) is historically noteworthy because it was in this case that \Sp{Gauss} recognized that the cyclotomic equation could be solved by four square roots and so established that the regular polygon with 17 vertices could be constructed with compass and straightedge. We could work here with the resolvents \((\beta, \eta)\) belonging to the decomposition of \(p-1=16\) into the factors \(\nu=2\), \(t=8\). But it is simpler still to reduce the cyclotomic equation to a chain of four quadratic equations.

If we choose \(g=3\) as a primitive root of 17, then from \Go{en-eq-1209-1}{(1)}, \Go{en-f-FR1-424}{p. 424}, we first find the two periods of eight terms to be
\[\begin{aligned} \varepsilon+\varepsilon^{9}+\varepsilon^{13}+\varepsilon^{15}+\varepsilon^{16}+\varepsilon^{8}+\varepsilon^{4}+\varepsilon^{2}&=\frac{-1+\sqrt{17}}{2}, \\ \varepsilon^{3}+\varepsilon^{10}+\varepsilon^{5}+\varepsilon^{11}+\varepsilon^{14}+\varepsilon^{7}+\varepsilon^{12}+\varepsilon^{6}&=\frac{-1-\sqrt{17}}{2}, \end{aligned}\]
if \(\varepsilon=e^{\frac{2i\pi}{17}}\). Of the periods of four terms,
\[\begin{aligned} \eta_0&=\varepsilon+\varepsilon^{13}+\varepsilon^{16}+\varepsilon^{4},\quad & \eta_1&=\varepsilon^{9}+\varepsilon^{15}+\varepsilon^{8}+\varepsilon^{2}, \\ \eta_2&=\varepsilon^{3}+\varepsilon^{5}+\varepsilon^{14}+\varepsilon^{12},\quad & \eta_3&=\varepsilon^{10}+\varepsilon^{11}+\varepsilon^{7}+\varepsilon^{6} \end{aligned}\]
the first two then satisfy, as is easily checked, the equation
\[w^{2}+\frac{1-\sqrt{17}}{2}w-1=0\]
with the two roots
\[\eta_0, \eta_1=\frac{-1+\sqrt{17}}{4}\pm\sqrt{\frac{17-\sqrt{17}}{8}}\]
\NFolio{FR1}{438}while the last two satisfy the equation
\[w^{2}+\frac{1+\sqrt{17}}{2}w-1=0\]
with the roots
\[\eta_2, \eta_3=\frac{-1-\sqrt{17}}{4}\pm\sqrt{\frac{17+\sqrt{17}}{8}}.\]
Determining the signs presents no difficulty if we consider the positions of the points representing the roots of unity \(\varepsilon\), \(\varepsilon^{2}\), \(\varepsilon^{3}\), \(\cdots\) in the complex plane. Solving the third quadratic equation gives the periods of two terms. In particular, the two periods \((\varepsilon+\varepsilon^{16})\) and \((\varepsilon^{4}+\varepsilon^{13})\) are the roots of the quadratic equation
\[w^{2}-\eta_0 w+\eta_2=0\]
and with the sign chosen correctly we find
\[\begin{aligned} \varepsilon+\varepsilon^{16}=2\cos\frac{2\pi}{17}=\frac{-1+\sqrt{17}}{8}&+\frac{1}{4}\sqrt{\frac{17-\sqrt{17}}{2}} \\ &+\frac{1}{4}\sqrt{(3+\sqrt{17})\left(\sqrt{17}-\sqrt{\frac{17-\sqrt{17}}{2}}\right)}. \end{aligned}\]
The final square root still to be extracted to complete the solution of the cyclotomic equation is used to calculate \(\sin\frac{2\pi}{17}\) from \(\cos\frac{2\pi}{17}\). All square roots in the foregoing calculation are to be taken positively.

\Head{\SecKey{3.5-s10}\HeadMark{3.5-h1242}{§ 10. Cubic and Biquadratic Resolvents of the Cyclotomic Equation}§ 10. Cubic and Biquadratic Resolvents of the Cyclotomic Equation.}
The cyclotomic equation of degree \(p\) has a cubic resolvent if and only if the prime satisfies \(p\equiv 1 \pmod{3}\), hence in the cases
\[p=7, 13, 19, 31, 37, 43, 61, 67, 73, 79, \cdots.\]
This is the cubic equation whose roots are the periods of \(\frac{1}{3}(p-1)\) terms
\[\EqKey{en-eq-1243-1}\left\{\begin{aligned} \eta_0&=\varepsilon+\varepsilon^{g^{3}}+\varepsilon^{g^{6}}+\varepsilon^{g^{9}}+\cdots+\varepsilon^{g^{p-4}}, \\ \eta_1&=\varepsilon^{g}+\varepsilon^{g^{4}}+\varepsilon^{g^{7}}+\varepsilon^{g^{10}}+\cdots+\varepsilon^{g^{p-3}}, \\ \eta_2&=\varepsilon^{g^{2}}+\varepsilon^{g^{5}}+\varepsilon^{g^{8}}+\varepsilon^{g^{11}}+\cdots+\varepsilon^{g^{p-2}} \end{aligned}\right..\tag{1}\]

To set up the cubic resolvent, we first note the equation
\[\EqKey{en-eq-1244-2}\eta_0+\eta_1+\eta_2=-1.\tag{2}\]
Then let \(\varrho\) stand for the third root of unity
\[\varrho=e^{\frac{2i\pi}{3}}=\frac{-1+i\sqrt{3}}{2}.\tag{3}\]
\NFolio{FR1}{439}We form the solvents
\[\EqKey{en-eq-1244-4}(\varrho, \eta)=\eta_0+\varrho\eta_1+\varrho^{2}\eta_2,\quad (\varrho^{2}, \eta)=\eta_0+\varrho^{2}\eta_1+\varrho\eta_2\tag{4}\]
and construct the only expression \(\psi_1(\varrho)=\psi(\varrho)\) that occurs in this case, which by \Go{en-eq-1227-19}{(19)}, \Go{en-f-FR1-432}{p. 432}, since \(-2\equiv 1 \pmod{3}\), can be written as
\[\EqKey{en-eq-1244-5}\psi(\varrho)=\sum_{l=1}^{p-2}\varrho^{\operatorname{ind}l+\operatorname{ind}(l+1)}.\tag{5}\]
By substituting \(-1-\varrho\) for \(\varrho^{2}\) throughout the expanded expression for \(\psi(\varrho)\), we put \(\psi(\varrho)\) into the form
\[\EqKey{en-eq-1244-6}\psi(\varrho)=a+b\varrho\tag{6}\]
with two integers \(a\), \(b\). From \Go{en-eq-1232-27}{(27)}, \Go{en-f-FR1-433}{p. 433}, we then have
\[\EqKey{en-eq-1244-7}\psi(\varrho)\psi(\varrho^{2})=(a+b\varrho)(a+b\varrho^{2})=a^{2}-ab+b^{2}=p.\tag{7}\]
Further, \Go{en-eq-1228-21}{(21)}, \Go{en-f-FR1-433}{p. 433}, gives
\[\EqKey{en-eq-1244-8}(\varrho, \eta)(\varrho^{2}, \eta)=p\tag{8}\]
and \Go{en-eq-1236-3}{(3)}, \Go{en-f-FR1-436}{p. 436}, gives
\[\EqKey{en-eq-1244-9}(\varrho, \eta)^{3}=p\psi(\varrho),\quad (\varrho^{2}, \eta)^{3}=p\psi(\varrho^{2}).\tag{9}\]

To determine the coefficients of the cubic resolvent, we still need the symmetric functions of the periods \Go{en-eq-1243-1}{(1)}. From \Go{en-eq-1244-8}{(8)}, \Go{en-eq-1244-4}{(4)}, and \Go{en-eq-1244-2}{(2)} it follows that
\[\begin{aligned} \eta_0^{2}+\eta_1^{2}+\eta_2^{2}-\eta_1\eta_2-\eta_2\eta_0-\eta_0\eta_1&=p, \\ \eta_0^{2}+\eta_1^{2}+\eta_2^{2}+2\eta_1\eta_2+2\eta_2\eta_0+2\eta_0\eta_1&=1. \end{aligned}\]
Hence
\[\EqKey{en-eq-1245-10}\eta_0^{2}+\eta_1^{2}+\eta_2^{2}=\frac{1}{3}(2p+1),\quad \eta_1\eta_2+\eta_2\eta_0+\eta_0\eta_1=-\frac{1}{3}(p-1).\tag{10}\]

Finding the value of \(\eta_0\eta_1\eta_2\) is somewhat more cumbersome. It is an integer and we will denote it by \(c\). First, using the abbreviations
\[\begin{gathered} \eta_0^{3}+\eta_1^{3}+\eta_2^{3}=u,\quad \eta_0^{2}\eta_1+\eta_1^{2}\eta_2+\eta_2^{2}\eta_0=v, \\ \eta_0\eta_1^{2}+\eta_1\eta_2^{2}+\eta_2\eta_0^{2}=v' \end{gathered},\]
rewrite the two equations \Go{en-eq-1244-9}{(9)} in the forms
\[\EqKey{en-eq-1246-11}\left\{\begin{aligned} u+3\varrho v+3\varrho^{2}v'+6c&=p(a+b\varrho), \\ u+3\varrho^{2}v+3\varrho v'+6c&=p(a+b\varrho^{2}), \end{aligned}\right.\tag{11}\]
whence, by adding and using the abbreviation \(2a-b=A\), we get
\[2u-3v-3v'+12c=p(2a-b)=pA.\]
Cubing equation \Go{en-eq-1244-2}{(2)} gives
\[u+3v+3v'+6c=-1\]
so that adding this equation to the preceding one gives
\[\EqKey{en-eq-1246-12}3u+18c=Ap-1.\tag{12}\]
\NFolio{FR1}{440}But the third of Newton's formulas \Go{en-eq-315-9}{(9)}, \Go{en-f-FR1-102}{p. 102}, gives, in view of \Go{en-eq-1244-2}{(2)} and \Go{en-eq-1245-10}{(10)},
\[3c=u+p\]
so that using \Go{en-eq-1246-12}{(12)} we find
\[\EqKey{en-eq-1246-13}27c=(A+3)p-1=(2a-b+3)p-1.\tag{13}\]
After finding \(a\) and \(b\) from \Go{en-eq-1244-5}{(5)} and \Go{en-eq-1244-6}{(6)}, we calculate \(c\) and hence the constant term \(-c\) of the cubic resolvent from \Go{en-eq-1246-13}{(13)}.

In practice the following way to find \(c\) is preferable. From \Go{en-eq-1244-7}{(7)} we have
\[\EqKey{en-eq-1247-14}4p=A^{2}+3b^{2}\tag{14}\]
and hence by \Go{en-eq-1246-13}{(13)}
\[4\cdot 27c=(A+3)(A^{2}+3b^{2})-4=(A^{3}+3A^{2}-4)+3b^{2}(A+3).\]
Since \(p\equiv 1 \pmod{3}\), it also follows from \Go{en-eq-1246-13}{(13)} that \(A\equiv 1 \pmod{3}\). If, accordingly, we write \(A=3h+1\), then \((A^{3}+3A^{2}-4)\) is seen to be a multiple of 27. Thus \(3b^{2}(A+3)\equiv 0 \pmod{27}\) and hence \(b\equiv 0 \pmod{3}\). If we therefore write \(b=3B\) with integer \(B\), it follows from \Go{en-eq-1247-14}{(14)} that
\[4p=A^{2}+27B^{2}.\tag{15}\]
For the degrees \(p\) listed at the start of the section, the numbers \(A\) are therefore easily determined by taking \(A\equiv 1 \pmod{3}\) into account.
\[A=1, -5, 7, 4, -11, -8, 1, -5, 7, -17, \cdots.\]
This gives the following equations for the degrees \(p\) in question.
\[\begin{aligned} p&=7, & w^{3}+w^{2}-2w-1&=0, & p&=13, & w^{3}+w^{2}-4w+1&=0, \\ p&=19, & w^{3}+w^{2}-6w-7&=0, & p&=31, & w^{3}+w^{2}-10w-8&=0, \\ p&=37, & w^{3}+w^{2}-12w+11&=0, & p&=43, & w^{3}+w^{2}-14w+8&=0, \\ p&=61, & w^{3}+w^{2}-20w-9&=0, & p&=67, & w^{3}+w^{2}-22w+5&=0, \\ p&=73, & w^{3}+w^{2}-24w-27&=0, & p&=79, & w^{3}+w^{2}-26w+41&=0. \end{aligned}\]

For the square root of the discriminant \(D\) of the cubic resolvent we find
\[\sqrt{D}=(\eta_0-\eta_1)(\eta_0-\eta_2)(\eta_1-\eta_2)=v-v'.\]
Subtracting the equations \Go{en-eq-1246-11}{(11)} gives \(3(v-v')=pb\), so that
\[3\sqrt{D}=pb,\quad \sqrt{D}=pB.\tag{16}\]
We therefore find \(D>0\), \emph{so that by} \Go{en-f-FR1-187}{pp. 187} ff. \emph{the cubic resolvent has three real roots \(\eta_0\), \(\eta_1\), \(\eta_2\).} Incidentally, if we introduce \(y=3w+1\) as the new unknown, the cubic resolvent takes the form
\[\EqKey{en-eq-1248-17}y^{3}-3py-Ap=0.\tag{17}\]
\NFolio{FR1}{441}For the four values of \(y\),
\[\EqKey{en-eq-1248-18}-2\sqrt{p},\quad -\sqrt{p},\quad +\sqrt{p},\quad +2\sqrt{p}\tag{18}\]
the left-hand side of equation \Go{en-eq-1248-17}{(17)} takes the respective values
\[-p(2\sqrt{p}+A),\quad +p(2\sqrt{p}-A),\quad -p(2\sqrt{p}+A),\quad p(2\sqrt{p}-A)\]
which, since \(|A|<2\sqrt{p}\), are alternately positive and negative. \emph{The three roots of the cubic equation} \Go{en-eq-1248-17}{(17)}, \emph{that is, the three real values \((3\eta_0+1)\), \((3\eta_1+1)\), \((3\eta_2+1)\), therefore lie in the three intervals that the four values} \Go{en-eq-1248-18}{(18)} \emph{bound.}

If \(p\equiv 1 \pmod{4}\), the cyclotomic equation has a biquadratic resolvent. Thus the prime degrees in question are
\[p=5, 13, 17, 29, 37, 41, 53, 61, 73, \cdots.\]
The periods \(\eta_0\), \(\eta_1\), \(\eta_2\), \(\eta_3\) of \(\frac{1}{4}(p-1)\) terms are to be formed according to \Go{en-eq-1195-5}{(5)} and \Go{en-eq-1197-9}{(9)}, \Go{en-f-FR1-419}{p. 419}, where \(\varepsilon\) is to be the primitive \(p\)th root of unity \(e^{\frac{2i\pi}{p}}\). The sums \((\eta_0+\eta_2)\) and \((\eta_1+\eta_3)\) are then the periods of \(\frac{1}{2}(p-1)\) terms, so that by \Go{en-eq-1209-3}{(3)}, \Go{en-f-FR1-425}{p. 425}, the equations
\[\EqKey{en-eq-1249-19}\eta_0+\eta_2=\frac{-1+\sqrt{p}}{2},\quad \eta_1+\eta_3=\frac{-1-\sqrt{p}}{2},\quad \eta_0-\eta_1+\eta_2-\eta_3=\sqrt{p}.\tag{19}\]
hold. Here we substitute the imaginary unit \(i\) for \(\beta\) in the equations on \Go{en-f-FR1-432}{pp. 432} ff. and find from \Go{en-eq-1227-19}{(19)}, \Go{en-f-FR1-432}{p. 432},
\[\EqKey{en-eq-1249-20}\psi_2(i)=\sum_{l=1}^{p-2}i^{\operatorname{ind}(l^{2}+l)}=a+ib\tag{20}\]
where \(a\) and \(b\) are integers. Further, from \Go{en-eq-1231-26}{(26)}, \Go{en-f-FR1-433}{p. 433}, we have
\[\psi_1(i)=(-1)^{\frac{p-1}{4}}\psi_2(i)=(-1)^{\frac{p-1}{4}}(a+ib).\tag{21}\]

Let us start by forming the equation of the second degree for \(\eta_0\) and \(\eta_2\). From
\[(i, \eta)=\eta_0+i\eta_1-\eta_2-i\eta_3,\quad (-i, \eta)=\eta_0-i\eta_1-\eta_2+i\eta_3\]
it follows that
\[4\eta_0^{2}+4\eta_2^{2}-8\eta_0\eta_2=(i, \eta)^{2}+(-i, \eta)^{2}+2(i, \eta)(-i, \eta).\]
But from \Go{en-eq-1236-2}{(2)}, \Go{en-f-FR1-436}{p. 436}, we find
\[\begin{gathered} (i, \eta)^{2}=\psi_1(i)(-1, \eta)=(-1)^{\frac{p-1}{4}}(a+ib)\sqrt{p}, \\ (-i, \eta)^{2}=(-1)^{\frac{p-1}{4}}(a-ib)\sqrt{p}, \end{gathered}\]
while by \Go{en-eq-1237-5}{(5)}, \Go{en-f-FR1-436}{p. 436}, \((i, \eta)\cdot(-i, \eta)\) is \((-1)^{\frac{p-1}{4}}p\). It follows that
\[4\eta_0^{2}+4\eta_2^{2}-8\eta_0\eta_2=2(-1)^{\frac{p-1}{4}}(p+a\sqrt{p})\]
and, since on the other hand by \Go{en-eq-1249-19}{(19)} we have
\[4\eta_0^{2}+4\eta_2^{2}+8\eta_0\eta_2=p+1-2\sqrt{p},\]
\NFolio{FR1}{442}we find the value of the product \(\eta_0\eta_2\) to be
\[\eta_0\eta_2=\frac{1}{16}\left(p+1-2\sqrt{p}-2(-1)^{\frac{p-1}{4}}(p+a\sqrt{p})\right).\tag{22}\]
\emph{Thus the quadratic equation for \(\eta_0\) and \(\eta_2\) takes the form}
\[w^{2}+\frac{1-\sqrt{p}}{2}w+\frac{1}{16}\left(p+1-2\sqrt{p}-2(-1)^{\frac{p-1}{4}}(p+a\sqrt{p})\right)=0\]
\emph{or, with the terms arranged somewhat differently,}
\[\begin{gathered} w^{2}+\frac{1}{2}w+\frac{1}{16}\left(p+1-2(-1)^{\frac{p-1}{4}}p\right) \\ -\sqrt{p}\left(\frac{1}{2}w+\frac{1}{8}\left(1+(-1)^{\frac{p-1}{4}}a\right)\right)=0. \end{gathered}\tag{23}\]

Reversing the sign of \(\sqrt{p}\) gives the quadratic equation for \(\eta_1\), \(\eta_3\). \emph{The product of the two equations then gives the biquadratic resolvent in the form}
\[\EqKey{en-eq-1251-24}\begin{gathered} \left(w^{2}+\frac{1}{2}w+\frac{1}{16}\left(p+1-2(-1)^{\frac{p-1}{4}}p\right)\right)^{2} \\ -p\left(\frac{1}{2}w+\frac{1}{8}\left(1+(-1)^{\frac{p-1}{4}}a\right)\right)^{2}=0. \end{gathered}\tag{24}\]
If we distinguish the two cases \(p\equiv 1\) and \(p\equiv 5 \pmod{8}\), then in the first case we have
\[\begin{aligned} w^{4}+w^{3}-\frac{3}{8}(p-1)w^{2}&-\frac{1}{16}(2ap+3p-1)w \\ &+\frac{1}{256}\left((p-1)^{2}-4p(a+1)^{2}\right)=0, \end{aligned}\tag{25}\]
and for \(p\equiv 5 \pmod{8}\) we have
\[\begin{aligned} w^{4}+w^{3}+\frac{1}{8}(p+3)w^{2}&+\frac{1}{16}(2ap+p+1)w \\ &+\frac{1}{256}\left((3p+1)^{2}-4p(a-1)^{2}\right)=0. \end{aligned}\tag{26}\]
Equation \Go{en-eq-1251-24}{(24)} takes a particularly simple form if we introduce \(y=4w+1\) as the unknown. We find
\[\EqKey{en-eq-1251-27}\left\{\begin{aligned} (y^{2}-p)^{2}-4p(y+a)^{2}&=0\quad\text{for}\quad p\equiv 1 \pmod{8}, \\ (y^{2}+3p)^{2}-4p(y-a)^{2}&=0\quad\text{for}\quad p\equiv 5 \pmod{8}, \end{aligned}\right.\tag{27}\]

From \Go{en-eq-1232-27}{(27)}, \Go{en-f-FR1-433}{p. 433}, and equation \Go{en-eq-1249-20}{(20)} above we have
\[\psi_2(i)\psi_2(-i)=a^{2}+b^{2}=p.\]
Since the coefficient of \(w\) in the resolvent is an integer,
\[(a+1)p+(-1)^{\frac{p-1}{4}}\frac{p-1}{2}\equiv 0 \pmod{8}\]
so that
\[\EqKey{en-eq-1252-28}a\equiv -1\quad\text{or}\quad \equiv +1 \pmod{4}\tag{28}\]
\NFolio{FR1}{443}according as \(p\equiv 1\) or \(\equiv 5 \pmod{8}\). Thus \(b\) is even, so, on writing \(b=2c\), we get the expression for \(p\),
\[\EqKey{en-eq-1252-29}p=a^{2}+4c^{2}.\tag{29}\]
For the small values of \(p\) listed above, \Go{en-eq-1252-29}{(29)} and \Go{en-eq-1252-28}{(28)} determine the numbers \(a\) uniquely at once. We get the following equations as the resulting resolvents for \(p=13, 17, \cdots\).
\[\begin{aligned} p&=13,\quad w^{4}+w^{3}+2w^{2}-4w+3=0, \\ p&=17,\quad w^{4}+w^{3}-6w^{2}-w+1=0, \\ p&=29,\quad w^{4}+w^{3}+4w^{2}+20w+23=0, \\ p&=37,\quad w^{4}+w^{3}+5w^{2}+7w+49=0, \\ p&=41,\quad w^{4}+w^{3}-15w^{2}+18w-4=0, \\ p&=53,\quad w^{4}+w^{3}+7w^{2}-43w+47=0, \\ p&=61,\quad w^{4}+w^{3}+8w^{2}+42w+117=0, \\ p&=73,\quad w^{4}+w^{3}-27w^{2}-41w+2=0. \end{aligned}\]

The cyclic character of the biquadratic resolvents is evident at once from \Go{en-eq-1251-27}{(27)}. These equations can each be solved by two square roots. The first equation \Go{en-eq-1251-27}{(27)} has the four real solutions
\[y=\sqrt{p}\pm\sqrt{2(p+a\sqrt{p})},\quad y=-\sqrt{p}\pm\sqrt{2(p-a\sqrt{p})}\]
while the second has four complex solutions in conjugate pairs,
\[y=\sqrt{p}\pm i\sqrt{2(p+a\sqrt{p})},\quad y=-\sqrt{p}\pm i\sqrt{2(p-a\sqrt{p})}.\]
Note that \Go{en-eq-1252-29}{(29)} gives the inequality
\[|a|<\sqrt{p}.\]

\Head{\SecKey{3.5-s11}\HeadMark{3.5-h1254}{§ 11. Metacyclic Equations of Prime Degree}§ 11. Metacyclic Equations of Prime Degree.}
The theory of metacyclic equations has been developed substantially further for the case of prime degree \(p\). Let a given equation \(f(z)=0\) of this degree \(p\) be irreducible and metacyclic in a field given at the outset. Suppose the process of solution, by adjoining suitable irrationalities and correspondingly reducing the Galois group, has already gone so far that the equation \(f(z)=0\) is still irreducible in the field \(\mathfrak{K}\) thus reached, but the next adjunction makes it split. Let the original group of the equation have been reduced to a group \(\mathfrak{G}_{m}\), which is accordingly the Galois group of our equation when we take \(\mathfrak{K}\) as the ground field. The passage to the largest normal divisor \(\mathfrak{G}_{\mu}\) of \(\mathfrak{G}_{m}\), which follows \(\mathfrak{G}_{m}\) in the composition series, was to make the equation split, so \(\mathfrak{G}_{\mu}\) is an intransitive normal divisor of \(\mathfrak{G}_{m}\).

The account on \Go{en-f-FR1-338}{pp. 338} ff. applies directly to the case at hand. The systems of intransitivity of \(\mathfrak{G}_{\mu}\) play the role of systems of imprimitivity for \(\mathfrak{G}_{m}\). Thus in \NFolio{FR1}{444}each system there is the same number \(\sigma\) of roots of the equation \(f(z)=0\). But since \(\sigma\) is a divisor of the degree \(p\) distinct from \(p\), we must have \(\sigma=1\). The group \(\mathfrak{G}_{\mu}\) is therefore \(\mathfrak{G}_{1}\), and the formulas on \Go{en-f-FR1-338}{p. 338} give \(m=p\). We have the theorem \emph{that the metacyclic equation \(f(z)=0\) of prime degree \(p\) becomes reducible only at the last adjunction and then splits at once into \(p\) linear factors. Before the last adjunction it is a cyclic equation with a Galois group \(\mathfrak{G}_{p}\) of order \(p\).}

The group \(\mathfrak{G}_{p}\), being of prime order \(p\), is cyclic and can be generated by any of its \((p-1)\) permutations \(S\) other than the identity. We take the roots \(\theta_0\), \(\theta_1\), \(\cdots\), \(\theta_{p-1}\) of the equation to be arranged so that \(S\) consists of the cycle
\[S=(\theta_0, \theta_1, \theta_2, \cdots, \theta_{p-1}).\tag{1}\]

We now introduce a notation for the permutations of \(\mathfrak{G}_{p}\) that will be fundamental to the rest of the argument. We also allow other integers as indices of the roots \(\theta\), with any two indices congruent \(\mkern-8mu\mon{p}\) giving the same root. Thus we are to have \(\theta_l=\theta_{l\pm p}=\theta_{l\pm 2p}=\cdots\). The power \(S^{\beta}\) of the permutation \(S\) can then be characterized by the ``substitution''
\[\EqKey{en-eq-1258-2}l'\equiv l+\beta \pmod{p}\tag{2}\]
acting on the indices \(l\), which we will likewise denote by \(S\). If we regard indices \(l\) congruent \(\mkern-8mu\mon{p}\) as essentially the same, then under composition the \(p\) substitutions \(S^{0}=1\), \(S\), \(S^{2}\), \(\cdots\), \(S^{p-1}\) form a group \(\mathfrak{G}_{p}\), which is one representation of our group of the equation \(f(z)=0\).

We can now enlarge the group \(\mathfrak{G}_{p}\) of substitutions \Go{en-eq-1258-2}{(2)} by adding the linear substitutions
\[\EqKey{en-eq-1259-3}l'\equiv\alpha l+\beta \pmod{p}\tag{3}\]
with any integers \(\alpha\) not divisible by \(p\). Here we may of course reduce \(\alpha\mon{p}\) as we please, so that the only essentially new substitutions are those with \(\alpha=2,\penalty300  3,\penalty300  \cdots,\penalty300  p-1\). \emph{We thus have \(p(p-1)\) incongruent substitutions in all, which under composition form a group \(\mathfrak{G}_{p(p-1)}\) to be called the ``metacyclic congruence group of the \(p\)th stage.''} The law of composition of these substitutions is very simple. If we apply first substitution \Go{en-eq-1259-3}{(3)}, which we may denote by \(T\), and then the substitution with coefficients \(\alpha'\), \(\beta'\), which we will call \(T'\), we arrive at the substitution \(T'\cdot T\),
\[\EqKey{en-eq-1259-4}l'\equiv\alpha\alpha' l+(\alpha'\beta+\beta') \pmod{p}\tag{4}\]
which likewise has a first coefficient not divisible by \(p\). Each substitution \(T\) has a definite inverse substitution \(T^{-1}\),
\[l'\equiv\alpha^{-1}l-\alpha^{-1}\beta \pmod{p}\tag{5}\]
\NFolio{FR1}{445}where \(\alpha^{-1}\) is the number among \(1,\penalty300  2,\penalty300  \cdots,\penalty300  p-1\) that gives a product congruent to 1 \(\mkern-8mu\mon{p}\) when multiplied by \(\alpha\). The group properties II and III, \Go{en-f-FR1-268}{p. 268}, are easily proved.

If in \Go{en-eq-1259-3}{(3)} we substitute the numbers \(0,\penalty300  1,\penalty300  2,\penalty300  \cdots,\penalty300  p-1\) in turn for \(l\), no two of the resulting numbers \(l'\mon{p}\) are congruent, so the \(l'\) are again the numbers \(0,\penalty300  1,\penalty300  2,\penalty300  \cdots,\penalty300  p-1\) in some order. Thus each substitution \(T\) corresponds to a permutation, also to be denoted by \(T\), of the \(p\) roots \(\theta_l\), in which each root \(\theta_l\) is replaced by \(\theta_{\alpha l+\beta}\). The law of composition of these permutations is again given by \Go{en-eq-1259-4}{(4)}, \emph{so that we arrive at a representation of the metacyclic congruence group of the \(p\)th stage as a permutation group of the \(p\) roots of \(f(z)=0\).}

It is very easy to enumerate the divisors contained in \(\mathfrak{G}_{p(p-1)}\), all of which are to be called \emph{``congruence groups of the \(p\)th stage.''} We write an arbitrary substitution \(T\) of \(\mathfrak{G}_{p(p-1)}\), using a primitive root \(g\) of the prime \(p\), in the form
\[\EqKey{en-eq-1261-6}l'\equiv g^{\nu}l+\beta \pmod{p}\tag{6}\]
where \(\nu\) runs through a complete residue system \(\mkern-8mu\mon{(p-1)}\) and \(\beta\) runs through one \(\mkern-8mu\mon{p}\). For \(\nu=0\) we get the substitutions of the cyclic divisor \(\mathfrak{G}_{p}\), which can be generated by the substitution denoted above by \(S\). The substitution \(T\) with \(\nu=1\), \(\beta=0\) has period \((p-1)\) and generates the group made up of the \((p-1)\) substitutions
\[\EqKey{en-eq-1261-7}l'\equiv gl,\quad l'\equiv g^{2}l,\quad l'\equiv g^{3}l,\quad \cdots,\quad l'\equiv g^{p-1}l\equiv l \pmod{p}.\tag{7}\]
Conjugate to this substitution \(T\) is the substitution \(S^{\varkappa}\cdot T\cdot S^{-\varkappa}\),
\[l'\equiv gl+\varkappa(1-g) \pmod{p}.\]
Since \((1-g)\) is not divisible by \(p\), we can make \(\varkappa(1-g)\) congruent to any number \(\beta\mon{p}\) by a suitable choice of \(\varkappa\). So all \(p\) substitutions
\[\EqKey{en-eq-1261-8}l'\equiv gl,\quad l'\equiv gl+1,\quad l'\equiv gl+2,\quad \cdots,\quad l'\equiv gl+(p-1) \pmod{p}\tag{8}\]
are conjugate and generate as many conjugate cyclic divisors \(\mathfrak{G}_{p-1}\) of order \((p-1)\). No two of these groups \(\mathfrak{G}_{p-1}\) have any substitution in common except the identity. For the \(\nu\)th power of \(l'\equiv gl+\beta\) is
\[l'\equiv g^{\nu}l+(g^{\nu-1}+g^{\nu-2}+\cdots+g+1)\beta \pmod{p}\]
and can also be written as
\[l'\equiv g^{\nu}l+(g-1)^{-1}(g^{\nu}-1)\beta \pmod{p}.\]
If \(\nu<p-1\), the number \((g-1)^{-1}(g^{\nu}-1)\) is not divisible by \(p\), so that \((g-1)^{-1}(g^{\nu}-1)\beta\) does indeed run through a residue system \(\mkern-8mu\mon{p}\) along with \(\beta\). For \(\nu<p-1\), then, the \(\nu\)th powers of substitutions \Go{en-eq-1261-8}{(8)} are pairwise distinct. Let \(T\) again be the first substitution \Go{en-eq-1261-7}{(7)} and \(T^{e}\) a power of \(T\). Let \(e\) have with \((p-1)\) \NFolio{FR1}{446}the greatest common divisor \(t\), and let \(p-1=\mu\cdot t\). Repeating \(T^{e}\) then gives the \(\mu\) substitutions
\[\EqKey{en-eq-1261-9}l'\equiv g^{t}l,\quad l'\equiv g^{2t}l,\quad l'\equiv g^{3t}l,\quad \cdots,\quad l'\equiv g^{\mu t}l\equiv l \pmod{p}\tag{9}\]
which form a cyclic divisor \(\mathfrak{G}_{\mu}\) of \(\mathfrak{G}_{p-1}\). This enumerates all the cyclic divisors of \(\mathfrak{G}_{p(p-1)}\). \emph{The group \(\mathfrak{G}_{p(p-1)}\) contains the cyclic normal divisor \(\mathfrak{G}_{p}\) and \(p\) conjugate cyclic divisors \(\mathfrak{G}_{p-1}\). The only other cyclic divisors are contained in the latter groups, namely \(p\) conjugate cyclic divisors \(\mathfrak{G}_{\mu}\) for each divisor \(\mu\) of \((p-1)\).}

Any noncyclic divisor of \(\mathfrak{G}_{p(p-1)}\) must contain at least one substitution \Go{en-eq-1261-6}{(6)} with an exponent \(\nu\) in the interval \(0<\nu<p-1\). Since the coefficients \(g^{\nu}\) appearing in the divisor are closed under multiplication, we are dealing, as in \Go{en-eq-1261-9}{(9)}, with a system of coefficients \(g^{t}\), \(g^{2t}\), \(\cdots\), \(g^{\mu t}\equiv 1\), where \(t\) is a divisor of \((p-1)\) and \(\mu t=p-1\). If the divisor gives just one substitution \(l'\equiv g^{\varkappa t}l+\beta_{\varkappa}\) for each coefficient \(g^{\varkappa t}\), it can be generated by \(l'\equiv g^{t}l+\beta_1\), so that we get one of the cyclic groups \(\mathfrak{G}_{\mu}\). Since the divisor is to be noncyclic, at least one coefficient \(g^{\varkappa t}\) must therefore occur in at least two substitutions,
\[\EqKey{en-eq-1262-10}l'\equiv g^{\varkappa t}l+\beta,\quad l'\equiv g^{\varkappa t}l+\beta' \pmod{p}\tag{10}\]
which we may call \(U\) and \(V\). If \(\varkappa=0\), then \(\mathfrak{G}_{p}\) is contained in the divisor in question, since at least one of the numbers \(\beta\), \(\beta'\) in \Go{en-eq-1262-10}{(10)} is nonzero. But if \(0<\varkappa<\mu\), then \(V\cdot U^{-1}\) is given by
\[l'\equiv l+(\beta'-\beta) \pmod{p}\]
so that the divisor again contains the group \(\mathfrak{G}_{p}\). But then the divisor consists of precisely all the substitutions
\[l'\equiv g^{\varkappa t}l,\quad l'\equiv g^{\varkappa t}l+1,\quad l'\equiv g^{\varkappa t}l+2,\quad \cdots,\quad l'\equiv g^{\varkappa t}l+(p-1)\tag{11}\]
where \(\varkappa\) runs through the numbers \(1,\penalty300  2,\penalty300  \cdots,\penalty300  \mu\). \emph{Among the noncyclic divisors of \(\mathfrak{G}_{p(p-1)}\), for every divisor \(\mu\) of \((p-1)\) other than 1 and \((p-1)\) there is one and only one divisor \(\mathfrak{G}_{\mu p}\) of order \(\mu p\). Being unique, it is a normal divisor.}

A composition series for \(\mathfrak{G}_{p(p-1)}\) follows at once. Decompose \((p-1)\) into its prime factors.
\[\EqKey{en-eq-1263-12}p-1=t_1\cdot t_2\cdot t_3\cdots.\tag{12}\]
\emph{For \(\mathfrak{G}_{p(p-1)}\) we find the composition series}
\[\mathfrak{G}_{p(p-1)}, \mathfrak{G}_{p\cdot t_2t_3t_4\cdots}, \mathfrak{G}_{p\cdot t_3t_4\cdots}, \cdots, \mathfrak{G}_{p}, \mathfrak{G}_{1}.\tag{13}\]
The different arrangements of the prime factors in \Go{en-eq-1263-12}{(12)} give the different possible composition series. But the next-to-last group in the series is always \(\mathfrak{G}_{p}\). Since the series of indices consists of the primes \(t_1\), \(t_2\), \(t_3\), \(\cdots\), \(p\), the name ``metacyclic'' congruence group of the \(p\)th stage for \(\mathfrak{G}_{p(p-1)}\) is justified.

If we put the divisors of \(\mathfrak{G}_{p(p-1)}\) in their form as permutation groups of \(\theta_0\), \(\theta_1\), \(\cdots\), \(\theta_{p-1}\), the following theorem holds: \emph{The cyclic divisor} \NFolio{FR1}{447}\emph{\(\mathfrak{G}_{p}\) and all the noncyclic divisors of \(\mathfrak{G}_{p(p-1)}\) are transitive as permutation groups. The cyclic divisors \(\mathfrak{G}_{p-1}\), and hence the divisors contained in them, are intransitive.} Indeed, \(\mathfrak{G}_{p}\) is simply transitive, and the noncyclic divisors, since they contain \(\mathfrak{G}_{p}\), are therefore transitive as well. A group \(\mathfrak{G}_{p-1}\) already fails to be transitive because its order is \(<p\). When the substitution \(l'\equiv gl+\beta\) is applied \(\nu\) times, the index \(l\) goes over into
\[l'\equiv g^{\nu}l+(g^{\nu-1}+g^{\nu-2}+\cdots+g+1)\beta\equiv g^{\nu}l+(g-1)^{-1}(g^{\nu}-1)\beta.\]
If we require \(l'\equiv l \pmod{p}\), it follows that
\[(g^{\nu}-1)\left(l+(g-1)^{-1}\beta\right)\equiv 0 \pmod{p}.\]
This congruence is satisfied independently of \(\nu\) for the index given by
\[\EqKey{en-eq-1264-14}l\equiv -(g-1)^{-1}\beta \pmod{p}.\tag{14}\]
For any other index it is satisfied only when \(\nu\) has reached \((p-1)\). \emph{As a permutation group, each cyclic group \(\mathfrak{G}_{p-1}\) leaves one of the roots \(\theta\) in place and cyclically permutes the \((p-1)\) other \(\theta\).}

We now have the following remarkable fact, which is fundamental to the rest of the argument: \emph{If any of our transitive congruence groups \(\mathfrak{G}_{\mu p}\) is a normal divisor of a permutation group \(\mathfrak{G}\) of \(\theta_0\), \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_{p-1}\), then \(\mathfrak{G}\) is likewise a congruence group and is therefore contained in \(\mathfrak{G}_{p(p-1)}\).}

For let
\[U=\begin{pmatrix} \theta_0, & \theta_1, & \theta_2, & \cdots, & \theta_{p-1} \\ \theta_{\beta_0}, & \theta_{\beta_1}, & \theta_{\beta_2}, & \cdots, & \theta_{\beta_{p-1}} \end{pmatrix}\tag{15}\]
be any permutation in \(\mathfrak{G}\), so that \(\beta_0\), \(\beta_1\), \(\cdots\), \(\beta_{p-1}\) is some arrangement of the numbers \(0,\penalty300  1,\penalty300  2,\penalty300  \cdots,\penalty300  p-1\). Then by Lagrange's interpolation formula \Go{en-eq-108-5}{(5)}, \Go{en-f-FR1-31}{p. 31}, we can represent \(U\) by a substitution
\[\EqKey{en-eq-1266-16}l'\equiv\varphi(l) \pmod{p}.\tag{16}\]
For this purpose we would need to form a function \(\varphi(x)\) that takes at the integer arguments \(x=0,\penalty300  1,\penalty300  2,\penalty300  \cdots,\penalty300  p-1\) the respective integer values \(\beta_0\), \(\beta_1\), \(\cdots\), \(\beta_{p-1}\). The interpolation formula gives just such a polynomial of degree at most \((p-1)\). We put
\[\psi(x)=x(x-1)(x-2)\cdots(x-p+1)\]
and then have simply
\[\EqKey{en-eq-1266-17}\begin{gathered} \varphi(x)=\psi(x)\left(\frac{\beta_0}{x\psi'(0)}+\frac{\beta_1}{(x-1)\psi'(1)}+\frac{\beta_2}{(x-2)\psi'(2)}+\cdots\right. \\ \left.\cdots+\frac{\beta_{p-1}}{(x-p+1)\psi'(p-1)}\right). \end{gathered}\tag{17}\]

\NFolio{FR1}{448}The congruence
\[(x-1)(x-2)(x-3)\cdots(x-p+1)\equiv x^{p-1}-1 \pmod{p}\]
now holds identically, for it has the \((p-1)\) solutions \(1,\penalty300  2,\penalty300  3,\penalty300  \cdots,\penalty300  p-1\) by Fermat's theorem, \Go{en-f-FR1-296}{p. 296}, while after collecting like powers of \(x\) it has degree less than \((p-1)\)\Fn{Cf. ``Dirichlet-Dedekind,'' p. 59.}. Thus for every integer \(x\) we have
\[\EqKey{en-eq-1267-18}\psi(x)\equiv x^{p}-x,\quad \psi'(x)\equiv px^{p-1}-1\equiv -1 \pmod{p}.\tag{18}\]
If we now multiply equation \Go{en-eq-1266-17}{(17)} by the congruence
\[-1\equiv\psi'(0)\cdot\psi'(1)\cdot\psi'(2)\cdots\psi'(p-1) \pmod{p}\]
then, using the second congruence \Go{en-eq-1267-18}{(18)}, we find the congruence valid for every integer \(x\),
\[-\varphi(x)\equiv\beta_0\frac{\psi(x)}{x}+\beta_1\frac{\psi(x)}{x-1}+\beta_2\frac{\psi(x)}{x-2}+\cdots+\beta_{p-1}\frac{\psi(x)}{x-p+1}, \pmod{p}.\]
Now in congruence \Go{en-eq-1266-16}{(16)} we may change the integer values \(\varphi(l)\) by any multiples of \(p\). For our purpose we can therefore work directly with the polynomial with integer coefficients
\[\varphi(x)=-\beta_0\frac{\psi(x)}{x}-\beta_1\frac{\psi(x)}{x-1}-\beta_2\frac{\psi(x)}{x-2}-\cdots-\beta_{p-1}\frac{\psi(x)}{x-p+1}.\tag{19}\]

Now \(\mathfrak{G}_{\mu p}\) is a normal divisor of \(\mathfrak{G}\), so the permutation \(S\) contained in \(\mathfrak{G}_{\mu p}\) is transformed by \(U\) into a permutation of \(\mathfrak{G}_{\mu p}\). But since only powers of \(S\) are permutations of period \(p\) in \(\mathfrak{G}_{\mu p}\), we have the equation
\[U\cdot S\cdot U^{-1}=S^{\alpha},\quad U\cdot S=S^{\alpha}\cdot U\]
with a certain integer exponent \(\alpha\). The latter form of the equation gives, for every integer \(x\),
\[\varphi(x+1)\equiv\varphi(x)+\alpha \pmod{p}\]
and repeated application of this rule gives
\[\begin{gathered} \varphi(x+2)\equiv\varphi(x)+2\alpha,\quad \varphi(x+3)\equiv\varphi(x)+3\alpha,\quad \cdots, \\ \varphi(x+l)\equiv\varphi(x)+l\alpha \pmod{p}. \end{gathered}\]
Finally, in the last of these congruences substitute \(x=0\) and with it \(\varphi(0)=\beta_0\). Dropping the index 0 gives
\[\varphi(l)\equiv\alpha l+\beta \pmod{p}\]
so that \(U\) turns out to be one of our linear substitutions. This proves the theorem.

By \Go{en-f-FR1-411}{p. 411} a metacyclic equation \(f(z)=0\) is solvable by a chain of root extractions. It is, as we say, \emph{``algebraically solvable,''} and conversely every algebraically solvable equation is metacyclic. A \NFolio{FR1}{449}metacyclic equation of prime degree \(p\) that is irreducible in the ground field \(\mathfrak{K}\) has the cyclic group \(\mathfrak{G}_{p}\) as the next-to-last term of the composition series of its Galois group, as was established at the outset of this section. Working backward through the composition series, we get the following from the theorem just proved: \emph{The Galois group of an irreducible metacyclic equation \(f(z)=0\) of prime degree \(p\) is one of our transitive congruence groups \(\mathfrak{G}_{\mu p}\), and conversely of course every equation of degree \(p\) whose Galois group is one of the groups \(\mathfrak{G}_{\mu p}\) is an irreducible metacyclic equation.} As above, we set up the composition series of \(\mathfrak{G}_{\mu p}\) from the decomposition of \(\mu\) into its prime factors.

In particular, let \(\mathfrak{G}_{p(p-1)}\) be the Galois group of \(f(z)=0\). Adjoining a root \(\theta_k\) of the equation makes it reducible and allows a linear equation to split off in the field \((\mathfrak{K}, \theta_k)\). The Galois group is reduced to an intransitive divisor of \(\mathfrak{G}_{p(p-1)}\) having \(\theta_k\) as a system of intransitivity, that is, by \Go{en-eq-1264-14}{(14)}, to the cyclic group \(\mathfrak{G}_{p-1}\) generated by the substitution \(l'\equiv gl-k(g-1)\). The remaining equation of degree \((p-1)\) is therefore cyclic, and after adjoining one of its roots \(\theta_i\) all the other roots are rationally known. We reach the same result in every other case in which the Galois group of the equation \(f(z)=0\) is some group \(\mathfrak{G}_{\mu p}\). If we adjoin any two roots \(\theta_i\), \(\theta_k\), the Galois group is reduced to an intransitive divisor of \(\mathfrak{G}_{\mu p}\) that has at least \(\theta_i\) and \(\theta_k\) as two systems of intransitivity. But the only permutation of \(\mathfrak{G}_{\mu p}\) that leaves both \(\theta_i\) and \(\theta_k\) fixed is the identity. The divisor in question of \(\mathfrak{G}_{\mu p}\) is therefore \(\mathfrak{G}_{1}\), so that the following theorem holds in general: \emph{All the roots of a metacyclic equation of prime degree \(p\) can be expressed rationally in terms of any two of its roots \(\theta_i\), \(\theta_k\) with coefficients in \(\mathfrak{K}\).} It hardly needs saying that for \(\mu=1\), that is, when the Galois group is \(\mathfrak{G}_{p}\), the equation is cyclic and all its roots can then already be expressed rationally in terms of one of them.

The last theorem is reversible: \emph{If all the roots of an irreducible equation \(f(z)=0\) of prime degree \(p\) can be expressed rationally in terms of any two of them with coefficients in the ground field \(\mathfrak{K}\), then the equation \(f(z)=0\) is metacyclic in \(\mathfrak{K}\) and hence solvable by a chain of root extractions.} We therefore have a necessary and sufficient criterion for metacyclic equations. At the same time, calling the equation \(f(z)=0\) ``metacyclic'' is justified in that these equations lie next to the cyclic equations, all of whose roots can be expressed rationally in terms of one of them\Fn{Note that of course only equations of prime degree are at issue here.}.

To prove the assertion, suppose we are given an equation \(f(z)=0\) of prime degree \(p\), irreducible in the field \(\mathfrak{K}\) \NFolio{FR1}{450}and with Galois group \(\mathfrak{G}_{m}\), and suppose any root \(\theta_k\) can be expressed rationally in terms of any two of them \(\theta_0\), \(\theta_1\) in the form \(\theta_k=R(\theta_0, \theta_1)\). The equation \(\theta_k=R(\theta_0, \theta_1)\) remains valid under every permutation of \(\mathfrak{G}_{m}\). A permutation of \(\mathfrak{G}_{m}\) that carries \(\theta_0\) and \(\theta_1\) into themselves therefore sends each \(\theta_k\) to itself and is thus the identity permutation. Since \(\theta_0\) and \(\theta_1\) here are any two roots of \(f(z)=0\), apart from the identity permutation \(\mathfrak{G}_{m}\) contains no permutation at all that leaves ``two'' roots fixed.

Now decompose any permutation of \(\mathfrak{G}_{m}\) into its cycles of more than one term,
\[\EqKey{en-eq-1273-20}(\theta_i, \theta_k, \cdots)(\theta_l, \cdots)\cdots\FnM{en13},\tag{20}\]\FnT{en13}{That is, if the permutation leaves a root in place, we omit it from the expression \Go{en-eq-1273-20}{(20)}.}and if the cycles have different numbers of terms, arrange them by increasing number of terms. If \(h\) is the number of terms of the first cycle, the \(h\)th power of permutation \Go{en-eq-1273-20}{(20)} leaves the roots of the first cycle in place, so by the preceding argument it is the identity permutation. Thus no cycles with more than \(h\) terms occur at all. But since \(h\) is the least number of terms in any cycle, all the cycles of permutation \Go{en-eq-1273-20}{(20)} have the same number of terms.

From the foregoing argument, \(\mathfrak{G}_{m}\) consists of two kinds of permutations apart from the identity. A permutation of the first kind leaves no root \(\theta\) in place and so, since \(p\) is prime, consists of a single cycle of \(p\) terms. Such a permutation has period \(p\) and generates a cyclic divisor \(\mathfrak{G}_{p}\). Let \(\mathfrak{G}_{m}\) have \(\lambda\) divisors \(\mathfrak{G}_{p}\) in all, which apart from the identity permutation account for \(\lambda(p-1)\) permutations of \(\mathfrak{G}_{m}\). A permutation of the second kind leaves one root in place and consists of a number of cycles of equal length, a fact we will not need further.

Now let \(\mathfrak{G}_{\nu}\) be the divisor of \(\mathfrak{G}_{m}\) comprising all permutations of \(\mathfrak{G}_{m}\) that leave \(\theta_0\) unchanged. Further let \(S_1\), \(S_2\), \(\cdots\), \(S_{p-1}\) be permutations of the ``transitive'' group \(\mathfrak{G}_{m}\) carrying \(\theta_0\) respectively into \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_{p-1}\). Then the coset \(S_k\cdot\mathfrak{G}_{\nu}\) consists of precisely all permutations that carry \(\theta_0\) into \(\theta_k\). But since every permutation of \(\mathfrak{G}_{m}\) carries \(\theta_0\) into some \(\theta_k\), we have
\[\mathfrak{G}_{m}=\mathfrak{G}_{\nu}+S_1\cdot\mathfrak{G}_{\nu}+S_2\cdot\mathfrak{G}_{\nu}+\cdots+S_{p-1}\cdot\mathfrak{G}_{\nu}\]
and find \(\nu p=m\).

It follows further that the divisor conjugate to \(\mathfrak{G}_{\nu}\),
\[\mathfrak{G}_{\nu}^{(k)}=S_k\cdot\mathfrak{G}_{\nu}\cdot S_k^{-1},\]
comprises all permutations of \(\mathfrak{G}_{m}\) that carry \(\theta_k\) into itself. Apart from the identity permutation, these \(p\) conjugate divisors give \NFolio{FR1}{451}a further \(p(\nu-1)\) permutations. This exhausts all the permutations of \(\mathfrak{G}_{m}\), so we find
\[1+\lambda(p-1)+p(\nu-1)=m.\]
Substituting \(m=\nu p\) gives \(\lambda=1\). Thus \(\mathfrak{G}_{m}\) contains only \emph{one} divisor \(\mathfrak{G}_{p}\) of order \(p\), which is therefore a \emph{normal divisor}. We arrange the roots \(\theta\) so that the divisor \(\mathfrak{G}_{p}\) is directly our cyclic congruence group \(\mathfrak{G}_{p}\) of the \(p\)th stage. By the main theorem on \Go{en-f-FR1-447}{p. 447}, \(\mathfrak{G}_{m}\) then also turns out to be a congruence group of the \(p\)th stage. This completes the proof of the theorem.

If \(\mathfrak{K}\) is real, the equation \(f(z)=0\) has at least one real root, leaving aside the case \(p=2\). If a second root is also real, then by the theorems just established all the roots are real. Hence we have the following theorem: \emph{A metacyclic equation of odd prime degree \(p\) irreducible in a real field \(\mathfrak{K}\) has either all its roots real or only one real root.} The discriminant \(D\) of the equation, as the square of the product of differences, is made up of factors \((\theta_i-\theta_k)^{2}\). If all the roots are real, all these factors are positive. If only one root is real, then whenever \(\theta_i\) and \(\theta_k\) are not complex conjugates, the conjugate of each factor \((\theta_i-\theta_k)^{2}\) also occurs and their product is real and positive. But the factors \((\theta_i-\theta_k)^{2}\) whose \(\theta_i\), \(\theta_k\) are complex conjugates occur singly. For them \((\theta_i-\theta_k)\) is purely imaginary and hence \((\theta_i-\theta_k)^{2}\) is real and negative. The discriminant \(D\) is always real and has the sign \((-1)^{\frac{p-1}{2}}\) in the case of \emph{one} real root. \emph{In the case at hand of a real field, the discriminant \(D\) is always positive if \(p\equiv 1 \pmod{4}\). If, however, \(p\equiv 3 \pmod{4}\), then either all the roots are real or just one is, according as \(D\) is positive or negative.}

\Head{\SecKey{3.5-s12}\HeadMark{3.5-h1278}{§ 12. Behavior of the Lagrange Solvents under the Group G\_(p(p − 1))}§ 12. Behavior of the Lagrange Solvents under the Group \(\mathfrak{G}_{p(p-1)}\).}
To prepare for solving the metacyclic equations of prime degree \(p\), we first need to examine how the Lagrange solvents behave under the metacyclic congruence group \(\mathfrak{G}_{p(p-1)}\). Let the ground field be a field \(\mathfrak{K}\) in which the cyclotomic equation of degree \(p\) is irreducible. Further, let \(z_0\), \(z_1\), \(z_2\), \(\cdots\), \(z_{p-1}\) be independent variables. The cyclotomic equation is then also irreducible in the field \(\mathfrak{K}'=(\mathfrak{K},\penalty300  z_0,\penalty300  z_1,\penalty300  \cdots,\penalty300  z_{p-1})\). For if its left-hand side split into factors of degrees \(<p-1\) with coefficients in \(\mathfrak{K}'\), which could not all vanish identically, we could give the \(z\) rational numerical values such that the coefficients that do not vanish identically are nonzero. This is possible by \Go{en-f-FR1-96}{p. 96}. We would then have a decomposition of the cyclotomic equation in the field \(\mathfrak{K}\), whereas it was supposed to be irreducible in that field. The cyclotomic equation will then be irreducible in every divisor of the field \(\mathfrak{K}'\) as well.

\NFolio{FR1}{452}If we adjoin a primitive root of unity \(\varepsilon\) of degree \(p\) to the field \(\mathfrak{K}'\), then every function of the field \((\mathfrak{K}', \varepsilon)\) can be written in one and only one way in the form
\[\EqKey{en-eq-1280-1}c_0+c_1\varepsilon+c_2\varepsilon^{2}+\cdots+c_{p-2}\varepsilon^{p-2}\tag{1}\]
with coefficients \(c\) in \(\mathfrak{K}'\). If \(\mathfrak{G}\) is any permutation group of \(z_0\), \(z_1\), \(\cdots\), \(z_{p-1}\), then by the uniqueness of representation \Go{en-eq-1280-1}{(1)}, a function in the field \((\mathfrak{K}', \varepsilon)\) that is carried into itself by the permutations of \(\mathfrak{G}\) has coefficients \(c\) in this representation \emph{that themselves belong to the group \(\mathfrak{G}\), that is, are carried into themselves by its permutations.} If the function also remains unchanged when \(\varepsilon\) is replaced by any primitive \(p\)th root of unity, \emph{then in representation} \Go{en-eq-1280-1}{(1)} \emph{all the coefficients \(c_1\), \(c_2\), \(\cdots\), \(c_{p-2}\) vanish, so the function is a function of the field \(\mathfrak{K}'\) belonging to the group \(\mathfrak{G}\).} For the function then admits the \((p-1)\) representations
\[c_0+c_1\varepsilon^{g^{\nu}}+c_2\varepsilon^{2g^{\nu}}+c_3\varepsilon^{3g^{\nu}}+\cdots+c_{p-2}\varepsilon^{(p-2)g^{\nu}},\quad \nu=0, 1, 2, \cdots, p-2\]
whose sum, divided by \((p-1)\), gives the further representation
\[c_0-\frac{1}{p-1}(c_1+c_2+\cdots+c_{p-2})\]
in which terms with \(\varepsilon\), \(\varepsilon^{2}\), \(\cdots\), \(\varepsilon^{p-2}\) do not occur. It therefore follows from the uniqueness of the representation that \(c_1=0\), \(c_2=0\), \(\cdots\), \(c_{p-2}=0\).

To apply the permutations of the metacyclic congruence group \(\mathfrak{G}_{p(p-1)}\) conveniently to \(z_0\), \(z_1\), \(\cdots\), \(z_{p-1}\), we allow arbitrary numbers \(l\) as indices of the \(z\), and thus use the \(z\) with indices congruent \(\mkern-8mu\mon{p}\) to denote the same variable \(z\). The group \(\mathfrak{G}_{p(p-1)}\) can be generated by the two substitutions, which we will denote by \(S\) and \(T\),
\[(S)\quad l'\equiv l+1,\quad (T)\quad l'\equiv gl \pmod{p}\tag{2}\]
since an arbitrary substitution \(l'\equiv g^{\nu}l+\beta\) can be written in the form \(S^{\beta}\cdot T^{\nu}\), where \(\nu\) runs through a residue system \(\mkern-8mu\mon{(p-1)}\) and \(\beta\) through one \(\mkern-8mu\mon{p}\). We denote the results of applying the permutations \(S\) and \(T\) to the Lagrange solvent
\[(\varepsilon, z)=z_0+\varepsilon z_1+\varepsilon^{2}z_2+\cdots+\varepsilon^{p-1}z_{p-1}\tag{3}\]
by \(S(\varepsilon, z)\) and \(T(\varepsilon, z)\). We find
\[\begin{aligned} S(\varepsilon, z)&=z_1+\varepsilon z_2+\varepsilon^{2}z_3+\cdots+\varepsilon^{p-1}z_0=\varepsilon^{-1}\cdot(\varepsilon, z), \\ T(\varepsilon, z)&=z_0+\sum_{k=1}^{p-1}\varepsilon^{k}z_{gk}=z_0+\sum_{l=1}^{p-1}\varepsilon^{g^{-1}l}z_l=(\varepsilon^{g^{-1}}, z), \end{aligned}\]
since \(l=gk\), like \(k\), runs through a system of numbers incongruent \(\mkern-8mu\mon{p}\) and not divisible by \(p\). \emph{The permutations \(S\) and \(T\) act on the solvent \((\varepsilon, z)\) as follows,}
\[\EqKey{en-eq-1281-4}S(\varepsilon, z)=\varepsilon^{-1}\cdot(\varepsilon, z),\quad T(\varepsilon, z)=(\varepsilon^{g^{-1}}, z)\tag{4}\]
\NFolio{FR1}{453}\emph{whence for the inverses of \(S\) and \(T\), the permutations \(S^{-1}\) and \(T^{-1}\), we have}
\[S^{-1}(\varepsilon, z)=\varepsilon\cdot(\varepsilon, z),\quad T^{-1}(\varepsilon, z)=(\varepsilon^{g}, z).\tag{5}\]
Here \(\varepsilon\) is any primitive \(p\)th root of unity.

By \Go{en-eq-1281-4}{(4)} the functions
\[\EqKey{en-eq-1282-6}(\varepsilon, z)^{p},\quad (\varepsilon^{\nu}, z)\cdot(\varepsilon, z)^{-\nu},\quad \nu=1, 2, 3, \cdots, p-1\tag{6}\]
belong to the cyclic group \(\mathfrak{G}_{p}\) generated by \(S\). \emph{When the functions} \Go{en-eq-1282-6}{(6)} \emph{are expressed in the form} \Go{en-eq-1280-1}{(1)}, \emph{the coefficients \(c\) are therefore rational functions of the \(z\) with rational numerical coefficients, and these functions belong to the cyclic group \(\mathfrak{G}_{p}\).} In particular, put \(\nu=g\) and substitute all the primitive \(p\)th roots of unity in turn for \(\varepsilon\). We thus get the \((p-1)\) functions belonging to \(\mathfrak{G}_{p}\),
\[\EqKey{en-eq-1282-7}\left\{\begin{aligned} (\varepsilon^{g}, z)(\varepsilon, z)^{-g}&=\varphi_0(\varepsilon, z), \\ (\varepsilon^{g^{2}}, z)(\varepsilon^{g}, z)^{-g}&=\varphi_1(\varepsilon, z), \\ \hdotsfor{2} \\ (\varepsilon^{g^{p-1}}, z)(\varepsilon^{g^{p-2}}, z)^{-g}&=\varphi_{p-2}(\varepsilon, z). \end{aligned}\right.\tag{7}\]
Then clearly
\[\varphi_k(\varepsilon, z)=\varphi_0(\varepsilon^{g^{k}}, z),\quad k=1, 2, \cdots, p-2\tag{8}\]
and in fact these functions are pairwise distinct when the \(z\) vary independently, since any two are built from different linear functions.

When the permutation \(T^{-1}\) is applied to the \(z\), the \((p-1)\) functions \(\varphi\) undergo the cyclic permutation \((\varphi_0,\penalty300  \varphi_1,\penalty300  \varphi_2,\penalty300  \cdots,\penalty300  \varphi_{p-2})\). By
\[\EqKey{en-eq-1283-9}F(\varphi_0, \varphi_1, \varphi_2, \cdots, \varphi_{p-2})\tag{9}\]
we mean a ``cyclic function'' of the \((p-1)\) arguments \(\varphi\), that is, a function carried into itself by the permutation \((\varphi_0,\penalty300  \varphi_1,\penalty300  \varphi_2,\penalty300  \cdots,\penalty300  \varphi_{p-2})\) and hence unchanged under the cyclic group \(\mathfrak{G}_{p-1}\) generated by \((\varphi_0,\penalty300  \varphi_1,\penalty300  \varphi_2,\penalty300  \cdots,\penalty300  \varphi_{p-2})\)\Fn{In the sense of \Go{en-f-FR1-390}{p. 390}, \(F(\varphi_0,\penalty300  \varphi_1,\penalty300  \cdots,\penalty300  \varphi_{p-2})\) is an ``\((p-2)!\)-form'' function with respect to the full group of all \((p-1)!\) permutations of the \(\varphi\).}. As a function of \(z_0\), \(z_1\), \(\cdots\), \(z_{p-1}\), \(F\) is therefore unchanged by the permutation \(T^{-1}\), and since the \(\varphi\) are individually carried into themselves by the permutation \(S\), \emph{the cyclic function} \Go{en-eq-1283-9}{(9)} \emph{belongs to the metacyclic group \(\mathfrak{G}_{p(p-1)}\), and when written in the form} \Go{en-eq-1280-1}{(1)} \emph{it gives, as coefficients \(c\), functions of \(z\) that in turn belong to the group \(\mathfrak{G}_{p(p-1)}\).}

The functions \Go{en-eq-1282-7}{(7)} also undergo the cyclic permutation \((\varphi_0,\penalty300  \varphi_1,\penalty300  \varphi_2,\penalty300  \cdots,\penalty300  \varphi_{p-2})\) if \(\varepsilon\) is replaced by \(\varepsilon^{g}\). Let the cyclic function \Go{en-eq-1283-9}{(9)} in particular be formed with coefficients from the original field \(\mathfrak{K}\). The argument at the beginning of the section then gives the following theorem: \emph{If the cyclic function \(F(\varphi_0,\penalty300  \varphi_1,\penalty300  \cdots,\penalty300  \varphi_{p-2})\) has coefficients in \(\mathfrak{K}\), so that the root of unity \(\varepsilon\) occurs only as an argument of the functions \(\varphi\) and does not occur in the coefficients,} \NFolio{FR1}{454}\emph{then in the form} \Go{en-eq-1280-1}{(1)} \emph{of \(F\) all the coefficients \(c_1\), \(c_2\), \(\cdots\), \(c_{p-2}\) vanish, so that \(F\) is a function \(c_0\) of \(z_0\), \(z_1\), \(\cdots\), \(z_{p-1}\) with coefficients in \(\mathfrak{K}\) and belonging to the metacyclic group \(\mathfrak{G}_{p(p-1)}\).}

Since \(g^{p-1}\equiv 1 \pmod{p}\) and hence \((\varepsilon^{g^{p-1}}, z)=(\varepsilon, z)\), we have from \Go{en-eq-1282-7}{(7)}
\[\EqKey{en-eq-1285-10}(\varepsilon, z)^{1-g^{p-1}}=\varphi_0^{g^{p-2}}\varphi_1^{g^{p-3}}\varphi_2^{g^{p-4}}\cdots\varphi_{p-3}^{g}\varphi_{p-2}.\tag{10}\]
Now let \(g_0\) be a fixed primitive congruence root of \(p\), and put \(g=g_0+np\), where we are still free to choose \(n\) as an integer. Then the congruence
\[g^{p-1}\equiv g_0^{p-1}+np(p-1)g_0^{p-2}\equiv g_0^{p-1}-npg_0^{p-2} \pmod{p^{2}}\]
holds, from which we further get
\[\frac{1-g^{p-1}}{p}\equiv\frac{1-g_0^{p-1}}{p}+ng_0^{p-2} \pmod{p}.\]
Since \(g_0^{p-2}\) is coprime to the modulus \(p\), we can choose the integer \(n\) in such a way that
\[ng_0^{p-2}\equiv\frac{g_0^{p-1}-1}{p}+1\text{ and hence }\frac{1-g^{p-1}}{p}\equiv 1 \pmod{p}.\]
We may therefore put
\[1-g^{p-1}=p-\nu p^{2}\]
where \(\nu\) is an integer. Equation \Go{en-eq-1285-10}{(10)} can thus be rewritten as
\[\EqKey{en-eq-1285-11}(\varepsilon, z)^{p}=\left(\psi_0(\varepsilon, z)\right)^{p}\varphi_0^{g^{p-2}}\varphi_1^{g^{p-3}}\cdots\varphi_{p-3}^{g}\varphi_{p-2}\tag{11}\]
where \(\psi_0(\varepsilon, z)\) stands for
\[\EqKey{en-eq-1285-12}\psi_0(\varepsilon, z)=(\varepsilon, z)^{p\nu}\tag{12}\]
and so represents a function of \(z_0\), \(z_1\), \(\cdots\), \(z_{p-1}\) that belongs to the cyclic group \(\mathfrak{G}_{p}\).

If we replace \(\varepsilon\) by \(\varepsilon^{g^{k}}\), the function \Go{en-eq-1285-12}{(12)} goes over into
\[\psi_0(\varepsilon^{g^{k}}, z)=\psi_k(\varepsilon, z)=(\varepsilon^{g^{k}}, z)^{p\nu}.\tag{13}\]
If we form this formula for arbitrary integers \(k\), then of course two functions \(\psi_k\) whose indices are congruent \(\mkern-8mu\mon{(p-1)}\) are identical. We will also allow arbitrary integer indices for the functions \(\varphi_k\) and for the functions \(\chi_k\) to be defined in a moment. Two functions \(\varphi\), and likewise two functions \(\chi\), are always to be identical if their indices are congruent \(\mkern-8mu\mon{(p-1)}\). Replacing \(\varepsilon\) by \(\varepsilon^{g^{k}}\) then takes equation \Go{en-eq-1285-11}{(11)} into
\[\EqKey{en-eq-1286-14}(\varepsilon^{g^{k}}, z)^{p}=\psi_k^{p}\cdot\varphi_k^{g^{p-2}}\varphi_{k+1}^{g^{p-3}}\cdots\varphi_{k+p-3}^{g}\varphi_{k+p-2}.\tag{14}\]

We now also reduce the exponents of the functions \(\varphi\) to their least positive residues for the modulus \(p\). We put
\[\EqKey{en-eq-1287-15}g^{l}=pq_l+r_l,\quad 0<r_l<p\tag{15}\]
\NFolio{FR1}{455}where \(r_0\), \(r_1\), \(\cdots\), \(r_{p-2}\) are then the numbers \(1,\penalty300  2,\penalty300  3,\penalty300  \cdots,\penalty300  p-1\) in a definite order, and in particular \(r_0=1\). Note that changing \(g\) by a multiple of \(p\) leaves the residues \(r_l\) unchanged. If we also use the abbreviation
\[\psi_k\cdot\varphi_k^{q_{p-2}}\varphi_{k+1}^{q_{p-3}}\cdots\varphi_{k+p-3}^{q_1}=\chi_k(\varepsilon, z)\tag{16}\]
equation \Go{en-eq-1286-14}{(14)} becomes
\[\EqKey{en-eq-1287-17}(\varepsilon^{r_k}, z)^{p}=\chi_k^{p}\cdot\varphi_k^{r_{p-2}}\varphi_{k+1}^{r_{p-3}}\cdots\varphi_{k+p-2}^{r_0}.\tag{17}\]

The theorems stated above for \(\varphi_0\), \(\varphi_1\), \(\varphi_2\), \(\cdots\) apply to the two systems of functions \(\psi_0\), \(\psi_1\), \(\psi_2\), \(\cdots\) and \(\chi_0\), \(\chi_1\), \(\chi_2\), \(\cdots\). \emph{They are carried into themselves by the permutation \(S\) of the \(z\), while they undergo the cyclic permutations \((\psi_0,\penalty300  \psi_1,\penalty300  \psi_2,\penalty300  \cdots,\penalty300  \psi_{p-2})\) and \((\chi_0,\penalty300  \chi_1,\penalty300  \chi_2,\penalty300  \cdots,\penalty300  \chi_{p-2})\), respectively, both when \(T^{-1}\) is applied and when \(\varepsilon\) is replaced by \(\varepsilon^{g}\). A cyclic function \(F(\psi_0,\penalty300  \psi_1,\penalty300  \cdots,\penalty300  \psi_{p-2})\) or \(F(\chi_0,\penalty300  \chi_1,\penalty300  \cdots,\penalty300  \chi_{p-2})\) with coefficients in \(\mathfrak{K}\) is a function belonging to the metacyclic group \(\mathfrak{G}_{p(p-1)}\), expressed in the \(z\) with coefficients in \(\mathfrak{K}\).}

Now let \(\omega_0\), \(\omega_1\), \(\cdots\), \(\omega_{p-2}\) be any particular system of functions of the field \((\mathfrak{K},\penalty300  z_0,\penalty300  z_1,\penalty300  \cdots,\penalty300  z_{p-1},\penalty300  \varepsilon)\) having the properties just stated with respect to \(S\), \(T^{-1}\) and the replacement of \(\varepsilon\) by \(\varepsilon^{g}\). We then have the following theorem: \emph{If no two of the functions \(\omega\) are identical, every system of functions \(\eta_0\), \(\eta_1\), \(\cdots\), \(\eta_{p-2}\) of the field with the properties in question with respect to \(S\), \(T^{-1}\) and the replacement of \(\varepsilon\) by \(\varepsilon^{g}\) can be represented in the form}
\[\EqKey{en-eq-1289-18}\eta_k=R(\omega_k),\quad k=0, 1, 2, \cdots, p-2\tag{18}\]
\emph{where \(R\) is a rational function whose coefficients are in the field \((\mathfrak{K},\penalty300  z_0,\penalty300  z_1,\penalty300  \cdots,\penalty300  z_{p-1})\) and belong to the group \(\mathfrak{G}_{p(p-1)}\).}

The proof uses an argument often employed in the preceding chapter. With a variable \(Z\), we form the function of degree \((p-1)\),
\[(Z-\omega_0)(Z-\omega_1)(Z-\omega_2)\cdots(Z-\omega_{p-2})=G(Z)\tag{19}\]
which is carried into itself by the permutations \(S\) and \(T^{-1}\) and also by replacing \(\varepsilon\) with \(\varepsilon^{g}\). Hence when \(G(Z)\) is arranged in powers of \(Z\), its coefficients are in \((\mathfrak{K},\penalty300  z_0,\penalty300  z_1,\penalty300  \cdots,\penalty300  z_{p-1})\) and belong to the group \(\mathfrak{G}_{p(p-1)}\). But in
\[\EqKey{en-eq-1290-20}\frac{\eta_0G(Z)}{Z-\omega_0}+\frac{\eta_1G(Z)}{Z-\omega_1}+\cdots+\frac{\eta_{p-2}G(Z)}{Z-\omega_{p-2}}=H(Z)\tag{20}\]
we also have a function of degree \((p-2)\) that has the repeatedly stated behavior with respect to \(S\), \(T^{-1}\) and the replacement of \(\varepsilon\) by \(\varepsilon^{g}\). Thus, when arranged in powers of \(Z\), it has coefficients in the field \((\mathfrak{K},\penalty300  z_0,\penalty300  z_1,\penalty300  \cdots,\penalty300  z_{p-1})\) that belong to \(\mathfrak{G}_{p(p-1)}\). If we now define the rational function \(R(Z)\) by
\[R(Z)=\frac{H(Z)}{G'(Z)}\tag{21}\]
\NFolio{FR1}{456}then substituting \(Z=\omega_k\) in \Go{en-eq-1290-20}{(20)} gives the equation \Go{en-eq-1289-18}{(18)} to be proved. So, for example, we can use the system of functions \(\varphi\), no two of which are identical, to represent the other two systems of functions \(\psi\) and \(\chi\) in the form \Go{en-eq-1289-18}{(18)}.

\Head{\SecKey{3.5-s13}\HeadMark{3.5-h1291}{§ 13. Solution of Metacyclic Equations of Prime Degree}§ 13. Solution of Metacyclic Equations of Prime Degree.}
The calculations in \Go{en-3.5-s12}{§ 12} are meant to give explicit expressions for the roots of a metacyclic equation \(f(z)=0\) of prime degree \(p\), irreducible in a given field \(\mathfrak{K}\). \Sp{Abel}\Fn{``Sur la résolution algébrique des équations,''\Qm{49} collected works, new edition by Sylow and Lie, vol. 2, pp. 217 ff.}\Qt{49}{``On the algebraic solution of equations''} took up this problem, and \Sp{Kronecker}\Fn{``Über die algebraisch auflösbaren Gleichungen,''\Qm{50} Berichte der Berl. Akad. of 1853 and 1856.}\Qt{50}{``On algebraically solvable equations''} later solved it. \Sp{Weber}\Fn{``Über algebraisch auflösbare Gleichungen von Primzahlgrad,''\Qm{51} Berichte der Marburger Ges. zur Beförderung der Naturwiss. of 1892, or ``Lehrbuch der Algebra,'' vol. 1, pp. 680 ff.}\Qt{51}{``On algebraically solvable equations of prime degree''} presented the results in a new way. In what follows we adopt Weber's approach, though we will not go into the various possible cases in detail and hence shall not get the simplest expressions for the roots in every case\Fn{An exhaustive treatment of the subject in this respect was first given by A. \Sp{Wiman}. See his paper ``Über metazyklische Gleichungen von Primzahlgrad,''\Qm{52} Acta mathem., vol. 27, p. 163 (1903).}\Qt{52}{``On metacyclic equations of prime degree''}.

In the equations of \Go{en-3.5-s12}{§ 12} we now substitute the roots \(\theta_0\), \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_{p-1}\) of the equation \(f(z)=0\) for the independent variables \(z_0\), \(z_1\), \(z_2\), \(\cdots\), \(z_{p-1}\). When applying the final theorem of \Go{en-3.5-s12}{§ 12}, we use the \(\varphi_k(\varepsilon, z)\) as the functions \(\omega_k\). To keep the denominators of the expressions \(R(\omega_k)\) from vanishing when we substitute the \(\theta\) for the \(z\), we must require \emph{that the \((p-1)\) numerical values}
\[\varphi_0(\varepsilon, \theta),\quad \varphi_1(\varepsilon, \theta),\quad \cdots,\quad \varphi_{p-2}(\varepsilon, \theta)\]
\emph{be finite and pairwise distinct}, which presupposes in particular \emph{that the Lagrange solvent \((\varepsilon, \theta)\) does not vanish for any of the \((p-1)\) primitive \(p\)th roots of unity \(\varepsilon\).}

We can get around this requirement, however, by stating the following theorem: \emph{Whether or not the given equation \(f(z)=0\) satisfies the stated hypothesis, we can always use a transformation}
\[\EqKey{en-eq-1294-1}x=\alpha_0+\alpha_1z+\alpha_2z^{2}+\cdots+\alpha_{p-1}z^{p-1}\tag{1}\]
\emph{with rational coefficients \(\alpha\) to pass to a Tschirnhaus resolvent \(g(x)=0\) that satisfies it.}

Let the roots \(\xi_0\), \(\xi_1\), \(\cdots\), \(\xi_{p-1}\) of the resolvent corresponding to \(\theta_0\), \(\theta_1\), \(\cdots\), \(\theta_{p-1}\) be pairwise distinct, that is, let the discriminant of the resolvent be nonzero. Then \(\xi_k\) is a primitive number of the \NFolio{FR1}{457}field \((\mathfrak{K}, \theta_k)\), so that \((\mathfrak{K}, \xi_k)=(\mathfrak{K}, \theta_k)\). Conversely, then, we also have a transformation
\[z=\beta_0+\beta_1x+\beta_2x^{2}+\cdots+\beta_{p-1}x^{p-1}\tag{2}\]
which takes the \(\xi_k\) back to the \(\theta_k\) and transforms \(g(x)=0\) back into equation \(f(z)=0\). To prove the theorem, we write out the equations
\[\EqKey{en-eq-1295-3}\left\{\begin{aligned} \xi_0&=\alpha_0+\alpha_1\theta_0+\alpha_2\theta_0^{2}+\cdots+\alpha_{p-1}\theta_0^{p-1}, \\ \xi_1&=\alpha_0+\alpha_1\theta_1+\alpha_2\theta_1^{2}+\cdots+\alpha_{p-1}\theta_1^{p-1}, \\ \hdotsfor{2} \\ \xi_{p-1}&=\alpha_0+\alpha_1\theta_{p-1}+\alpha_2\theta_{p-1}^{2}+\cdots+\alpha_{p-1}\theta_{p-1}^{p-1}, \end{aligned}\right.\tag{3}\]
and initially regard \(\alpha_0\), \(\alpha_1\), \(\cdots\), \(\alpha_{p-1}\) as independent variables, while the \(\theta\) keep their meaning. The determinant of the system of equations \Go{en-eq-1295-3}{(3)} is the product of differences of the \(\theta\) and is nonzero, so that \(\xi_0\), \(\xi_1\), \(\cdots\), \(\xi_{p-1}\) too are independent variables to begin with. Now form the Lagrange solvents \((\varepsilon, \xi)\), \((\varepsilon^{g}, \xi)\), \(\cdots\), \((\varepsilon^{g^{p-2}}, \xi)\), which are \((p-1)\) pairwise distinct functions of the \(\xi\) that do not vanish identically. Thus the discriminant of the resolvent is also a function of the \(\xi\) that does not vanish identically. Use the solvents to construct the functions
\[\varphi_0(\varepsilon, \xi),\quad \varphi_1(\varepsilon, \xi),\quad \cdots,\quad \varphi_{p-2}(\varepsilon, \xi)\]
as prescribed in \Go{en-eq-1282-7}{(7)}, \Go{en-f-FR1-453}{p. 453}. Then by \Go{en-f-FR1-453}{p. 453},
\[\EqKey{en-eq-1295-4}\varphi_i(\varepsilon, \xi)-\varphi_k(\varepsilon, \xi)\tag{4}\]
will also be a function of the \(\xi\) that does not vanish identically, for any pair of distinct indices \(i\), \(k\). Through \Go{en-eq-1295-3}{(3)}, however, all these functions become functions of \(\alpha_0\), \(\alpha_1\), \(\cdots\), \(\alpha_{p-1}\) that do not vanish identically. By a theorem often applied from \Go{en-f-FR1-96}{p. 96}, we can now give \(\alpha_0\), \(\alpha_1\), \(\cdots\), \(\alpha_{p-1}\) rational values for which the discriminant, the solvents, and the differences \Go{en-eq-1295-4}{(4)} are all nonzero. This proves the theorem.

We now take the view that the solutions of \(f(z)=0\) are given along with those of the Tschirnhaus resolvent \(g(x)=0\). We can therefore work with the latter, or start from the assumption that the equation \(f(z)=0\) originally given already satisfies the condition stated above. Afterward, we may also examine the effect of the Tschirnhaus transformation on the form of the roots, so as to get in every case a result on the representation of the roots of an irreducible metacyclic equation of prime degree \(p\).

Let us assume, then, that for the roots \(\theta_0\), \(\theta_1\), \(\cdots\), \(\theta_{p-1}\) of the metacyclic equation \(f(z)=0\), irreducible in \(\mathfrak{K}\), the solvents \((\varepsilon^{g^{k}}, \theta)\) are nonzero and give pairwise distinct numerical values
\[\EqKey{en-eq-1297-5}\varphi_0=\varphi_0(\varepsilon, \theta),\quad \varphi_1=\varphi_1(\varepsilon, \theta),\quad \cdots,\quad \varphi_{p-2}=\varphi_{p-2}(\varepsilon, \theta).\tag{5}\]
\NFolio{FR1}{458}These are the roots of an equation of degree \((p-1)\),
\[G(Z)=(Z-\varphi_0)(Z-\varphi_1)(Z-\varphi_2)\cdots(Z-\varphi_{p-2})=0\tag{6}\]
which, arranged in powers of \(Z\) as
\[\EqKey{en-eq-1297-7}G(Z)=Z^{p-1}+C_1Z^{p-2}+C_2Z^{p-3}+\cdots+C_{p-1}=0,\tag{7}\]
has coefficients \(C\) in \((\mathfrak{K},\penalty300  \theta_0,\penalty300  \theta_1,\penalty300  \cdots,\penalty300  \theta_{p-1})\) that belong to \(\mathfrak{G}_{p(p-1)}\) and thus to the Galois group of the equation \(f(z)=0\). They are therefore contained in the field \(\mathfrak{K}\), or ``rationally known.'' The numbers \Go{en-eq-1297-5}{(5)} belong to the normal divisor \(\mathfrak{G}_{p}\) of the group, so \Go{en-eq-1297-7}{(7)} gives us a resolvent of the equation \(f(z)=0\) whose Galois group is the complementary group \(\mathfrak{G}_{p(p-1)}/\mathfrak{G}_{p}=\mathfrak{G}_{p-1}\) of \(\mathfrak{G}_{p}\). \emph{Equation} \Go{en-eq-1297-7}{(7)} \emph{is therefore a normal equation with cyclic group \(\mathfrak{G}_{p-1}\), and each of its roots can be expressed rationally in terms of any one of them.}

By the final theorem of \Go{en-3.5-s12}{§ 12}, for the numbers
\[\chi_0=\chi_0(\varepsilon, \theta),\quad \chi_1=\chi_1(\varepsilon, \theta),\quad \cdots,\quad \chi_{p-2}=\chi_{p-2}(\varepsilon, \theta)\tag{8}\]
which are likewise nonzero, there is a rational function \(R\) with coefficients in \(\mathfrak{K}\) such that the representations
\[\chi_0=R(\varphi_0),\quad \chi_1=R(\varphi_1),\quad \cdots,\quad \chi_{p-2}=R(\varphi_{p-2}).\tag{9}\]
hold. \emph{Thus the numbers \(\chi\) too can already be expressed rationally in terms of one of the numbers} \Go{en-eq-1297-5}{(5)} \emph{with coefficients in \(\mathfrak{K}\).}

Now substitute the roots \(\theta\) of the metacyclic equation for the \(z\) in equation \Go{en-eq-1287-17}{(17)}, \Go{en-f-FR1-455}{p. 455}, and use the abbreviations
\[\varphi_k^{r_{p-2}}\varphi_{k+1}^{r_{p-3}}\cdots\varphi_{k+p-2}^{r_0}=\Phi_k,\quad k=0, 1, 2, \cdots, p-2\tag{10}\]
by which we get \((p-1)\) nonzero numbers \emph{that are built from the roots of the resolvent} \Go{en-eq-1297-7}{(7)} \emph{by rational operations.} Extracting the \(p\)th roots gives
\[\EqKey{en-eq-1299-11}(\varepsilon^{r_k}, \theta)=\chi_k\sqrt[p]{\Phi_k},\quad k=0, 1, 2, \cdots, p-2.\tag{11}\]
\emph{These \((p-1)\) roots of degree \(p\) are uniquely determined by any one of them.} For since, by \Go{en-eq-1282-7}{(7)}, \Go{en-f-FR1-453}{p. 453},
\[(\varepsilon^{r_k}, \theta)(\varepsilon^{r_{k-1}}, \theta)^{-g}=\varphi_{k-1},\]
it follows from \Go{en-eq-1299-11}{(11)} that
\[\EqKey{en-eq-1299-12}\chi_k\sqrt[p]{\Phi_k}=\varphi_{k-1}\chi_{k-1}^{g}\left(\sqrt[p]{\Phi_{k-1}}\right)^{g}\tag{12}\]
which establishes the assertion.

Now \(\theta_0+\theta_1+\cdots+\theta_{p-1}=A\), where \(A\) is a number in \(\mathfrak{K}\). Adding the \((p-1)\) equations \Go{en-eq-1299-11}{(11)} to this equation gives
\[\EqKey{en-eq-1300-13}p\theta_0=A+\chi_0\sqrt[p]{\Phi_0}+\chi_1\sqrt[p]{\Phi_1}+\cdots+\chi_{p-2}\sqrt[p]{\Phi_{p-2}}\tag{13}\]
where the \(p\)th roots are to be determined from one of them, say \(\sqrt[p]{\Phi_0}\), according to rule \Go{en-eq-1299-12}{(12)}. For an arbitrary index \(l\) we find
\[\EqKey{en-eq-1300-14}p\theta_l=A+\varepsilon^{-lr_0}\chi_0\sqrt[p]{\Phi_0}+\varepsilon^{-lr_1}\chi_1\sqrt[p]{\Phi_1}+\cdots+\varepsilon^{-lr_{p-2}}\chi_{p-2}\sqrt[p]{\Phi_{p-2}}\tag{14}\]
\NFolio{FR1}{459}where the \((p-1)\) roots \(\sqrt[p]{\Phi_k}\) of degree \(p\) have exactly the same values as in \Go{en-eq-1300-13}{(13)}. If in \Go{en-eq-1299-12}{(12)} we substitute \(\varepsilon^{-lr_k}\sqrt[p]{\Phi_k}\) and \(\varepsilon^{-lr_{k-1}}\sqrt[p]{\Phi_{k-1}}\) for \(\sqrt[p]{\Phi_k}\) and \(\sqrt[p]{\Phi_{k-1}}\), then, by the meaning of the integers \(r_k\) [cf. \Go{en-eq-1287-15}{(15)}, \Go{en-f-FR1-454}{p. 454}], equation \Go{en-eq-1299-12}{(12)} remains valid. We can therefore also give our result the following form: \emph{The \(p\) roots of the metacyclic equation \(f(z)=0\) of prime degree \(p\), irreducible in \(\mathfrak{K}\), are given by}
\[\EqKey{en-eq-1300-15}\theta=p^{-1}(A+\chi_0\sqrt[p]{\Phi_0}+\chi_1\sqrt[p]{\Phi_1}+\cdots+\chi_{p-2}\sqrt[p]{\Phi_{p-2}})\tag{15}\]
\emph{where all \(p\) values of the root \(\sqrt[p]{\Phi_0}\) are to be substituted in turn, and the other roots \(\sqrt[p]{\Phi_1}\), \(\cdots\), \(\sqrt[p]{\Phi_{p-2}}\) are uniquely determined by \(\sqrt[p]{\Phi_0}\) according to rule} \Go{en-eq-1299-12}{(12)} \emph{in each case.}

We now determine the effect of a Tschirnhaus transformation \Go{en-eq-1294-1}{(1)} on the result. Suppose it is not known at the outset whether the equation \(f(z)=0\) meets the requirement that the numbers \(\varphi_0\), \(\varphi_1\), \(\cdots\), \(\varphi_{p-2}\) be distinct, but that the Tschirnhaus resolvent \(g(x)=0\) does meet the requirement. We then apply the preceding development to this resolvent and can return to the equation \(f(z)=0\) by the following argument. First, for independently varying \(x\) and \(z\) linked by equation \Go{en-eq-1294-1}{(1)} with rational coefficients \(\alpha\), define the \((p-1)\) quotients
\[\EqKey{en-eq-1301-16}\frac{(\varepsilon^{r_k}, z)}{(\varepsilon^{r_k}, x)}=\frac{(\varepsilon^{g^{k}}, z)}{(\varepsilon^{g^{k}}, x)}=\tau_k(\varepsilon, x),\quad k=0, 1, \cdots, p-2\tag{16}\]
which are each carried into themselves under the permutation \(S\), since applying this permutation to the \(x\) entails the same permutation of the \(z\). Similarly we find that the \(\tau\) undergo the cyclic permutation \((\tau_0,\penalty300  \tau_1,\penalty300  \cdots,\penalty300  \tau_{p-2})\) under the permutation \(T^{-1}\). The same permutation takes place if \(\varepsilon\) is replaced by \(\varepsilon^{g}\). By the final theorem of \Go{en-3.5-s12}{§ 12}, therefore, there is a rational function \(R\) with coefficients in the field \((\mathfrak{K},\penalty300  x_0,\penalty300  x_1,\penalty300  \cdots,\penalty300  x_{p-1})\) belonging to \(\mathfrak{G}_{p(p-1)}\) such that the representations
\[\tau_k(\varepsilon, x)=R\left(\varphi_k(\varepsilon, x)\right),\quad k=0, 1, \cdots, p-2.\tag{17}\]
hold.

Now substitute the roots \(\xi\) of the Tschirnhaus resolvent for the \(x\) and correspondingly the roots \(\theta\) of \(f(z)=0\) for the \(z\). Then the denominators of the quotients \Go{en-eq-1301-16}{(16)} remain nonzero and we find
\[(\varepsilon^{r_k}, \theta)=R(\varphi_k)(\varepsilon^{r_k}, \xi)=R(\varphi_k)\chi_k\sqrt[p]{\Phi_k}\tag{18}\]
where the coefficients of \(R\) are numbers in \(\mathfrak{K}\). \emph{In place of equation} \Go{en-eq-1300-15}{(15)}, \emph{we now have the following expression for the roots of the metacyclic equation \(f(z)=0\).}
\[\theta=p^{-1}\left(A+\chi_0R(\varphi_0)\sqrt[p]{\Phi_0}+\chi_1R(\varphi_1)\sqrt[p]{\Phi_1}+\cdots+\chi_{p-2}R(\varphi_{p-2})\sqrt[p]{\Phi_{p-2}}\right).\tag{19}\]
\NFolio{FR1}{460}\emph{Here it must be left open whether some of the numbers}
\[R(\varphi_0),\quad R(\varphi_1),\quad \cdots,\quad R(\varphi_{p-2})\]
\emph{vanish, but they certainly cannot all be zero, since otherwise the \(\theta\) would be rational numbers.}

\Head{\SecKey{3.5-s14}\HeadMark{3.5-h1303}{§ 14. Real Metacyclic Equations of Prime Degree}§ 14. Real Metacyclic Equations of Prime Degree.}
A remarkable consequence can be drawn from the preceding development in the case where the field \(\mathfrak{K}\) is \emph{real}. The equation \(f(z)=0\) of odd degree \(p\) then has a real root in any case. If a second root is real as well, then all the roots are real by a theorem on \Go{en-f-FR1-451}{p. 451} about irreducible metacyclic equations of prime degree. Thus we must distinguish the two cases \emph{in which the equation \(f(z)=0\) has either all real roots or one real root and \(\frac{1}{2}(p-1)\) pairs of complex conjugate roots.} The cyclic equation \Go{en-eq-1297-7}{(7)}, \Go{en-f-FR1-458}{p. 458}, is also an equation in the real field \(\mathfrak{K}\). By the note on \Go{en-f-FR1-415}{p. 415} we thus have the theorem \emph{that the cyclic equation} \Go{en-eq-1297-7}{(7)}, \Go{en-f-FR1-458}{p. 458}, \emph{has either all real roots or \(\frac{1}{2}(p-1)\) pairs of complex conjugate roots.}

If all the roots of the cyclic equation are real, then \(\varphi_k\), \(\chi_k\), and \(\Phi_k\) are all real, and the relations \Go{en-eq-1299-12}{(12)}, \Go{en-f-FR1-458}{p. 458}, certainly are satisfied if we choose all the \(p\)th roots \(\sqrt[p]{\Phi_k}\) to be real. But then, by \Go{en-eq-1300-14}{(14)}, \Go{en-f-FR1-458}{p. 458}, the root \(\theta_0\) is real, while \(\theta_l\) and \(\theta_{p-l}\) turn out to be complex conjugates.

If, on the other hand, the roots \(\varphi_0\), \(\varphi_1\), \(\cdots\), \(\varphi_{p-2}\) are complex, and \(U\) is the generating permutation of the Galois group of equation \Go{en-eq-1297-7}{(7)}, \Go{en-f-FR1-458}{p. 458}, applying to the \(\varphi\) the cyclic permutation \((\varphi_0,\penalty300  \varphi_1,\penalty300  \varphi_2,\penalty300  \cdots,\penalty300  \varphi_{p-2})\), then by the note on \Go{en-f-FR1-415}{p. 415}, \(U^{\frac{1}{2}(p-1)}\) is the permutation that carries each \(\varphi_k\) into its complex conjugate. Thus the numbers \(\varphi_k\) and \(\varphi_{k+\frac{1}{2}(p-1)}\) in each pair are complex conjugates. Now from \Go{en-eq-1299-12}{(12)}, \Go{en-f-FR1-458}{p. 458}, we infer
\[\EqKey{en-eq-1306-1}\sqrt[p]{\Phi_{k+\frac{1}{2}(p-1)}}=\Psi(\varphi_k)\left(\sqrt[p]{\Phi_k}\right)^{g^{\frac{p-1}{2}}},\quad k=0, 1, \cdots, \frac{p-3}{2}\tag{1}\]
where \(\Psi\) is a rational function with coefficients in \(\mathfrak{K}\)\Fn{All the numbers \(\varphi\), \(\chi\) can be represented rationally in terms of one of the numbers \(\varphi\), so we can use \(\varphi_k\) for this purpose.}. From \Go{en-eq-1306-1}{(1)} it follows that
\[\sqrt[p]{\Phi_k}\sqrt[p]{\Phi_{k+\frac{1}{2}(p-1)}}=\Psi(\varphi_k)\left(\sqrt[p]{\Phi_k}\right)^{1+g^{\frac{p-1}{2}}}.\tag{2}\]
Since the exponent \(1+g^{\frac{1}{2}(p-1)}\) on the right is divisible by \(p\), the right-hand side represents a rational function \(X(\varphi_k)\) of \(\varphi_k\) with coefficients in \(\mathfrak{K}\),
\[\EqKey{en-eq-1306-3}\sqrt[p]{\Phi_k}\sqrt[p]{\Phi_{k+\frac{1}{2}(p-1)}}=X(\varphi_k).\tag{3}\]

\NFolio{FR1}{461}We can extend this argument to the indices \(k=\frac{p-1}{2}, \cdots, p-2\) as well, and then need only reduce the index \(\left(k+\frac{1}{2}(p-1)\right)\mon{(p-1)}\). From \Go{en-eq-1306-3}{(3)} we then have
\[X\left(\varphi_{k+\frac{1}{2}(p-1)}\right)=X(\varphi_k)\tag{4}\]
so that the function \(X(\varphi_k)\), whose coefficients are real because they are in \(\mathfrak{K}\), does not change when \(\varphi_k\) is replaced by its complex conjugate. Hence \(X(\varphi_k)\) is a \emph{real} number. But then \Go{en-eq-1306-3}{(3)} shows that the two numbers
\[\EqKey{en-eq-1307-5}\sqrt[p]{\Phi_k}\text{ and }\sqrt[p]{\Phi_{k+\frac{1}{2}(p-1)}}\tag{5}\]
are complex conjugates. This holds, to begin with, for their \(p\)th powers. Thus the second number \Go{en-eq-1307-5}{(5)} is the product of a root of unity of degree \(p\) and the conjugate of the first number. But this root of unity can only be 1, since, as we established, the product of the two numbers \Go{en-eq-1307-5}{(5)} is real.

Finally, if we take into account that by \Go{en-eq-1287-15}{(15)}, \Go{en-f-FR1-454}{p. 454},
\[r_{k+\frac{1}{2}(p-1)}\equiv -r_k \pmod{p},\]
we find that the terms in the sum \Go{en-eq-1300-14}{(14)}, \Go{en-f-FR1-458}{p. 458}, are complex conjugates in pairs. Thus \(\theta_l\) is real. This proves the theorem: \emph{If the cyclic equation} \Go{en-eq-1297-7}{(7)}, \Go{en-f-FR1-458}{p. 458}, \emph{has all its roots real, then the metacyclic equation \(f(z)=0\) has one real solution and \(\frac{1}{2}(p-1)\) pairs of complex conjugate solutions. If, on the other hand, the cyclic equation has \(\frac{1}{2}(p-1)\) pairs of complex conjugate solutions, then all \(p\) roots of the metacyclic equation are real.} The simplest example of this is the case of real cubic equations.

\ShortRule
It was already \Sp{Abel}'s intention\Fn{Cf. the paper ``Sur la résolution algébrique des équations,''\Qm{53} published posthumously from \Sp{Abel}'s papers, in vol. 2 of the edition of Abel's works edited by Sylow and Lie, pp. 217 ff.}\Qt{53}{``On the algebraic solution of equations''} to carry developments of this kind further to the cases where the degree of the algebraically solvable equation is a prime power or any composite number. Several investigations in this direction were subsequently carried out. But the livelier interest in algebra turned toward other questions. It was the ``nonmetacyclic'' equations, and thus the ones no longer solvable by root extractions, that came to the forefront in the second half of the last century. Among simple but noncyclic groups of lowest order, we found the groups \(\mathfrak{G}_{60}\), \(\mathfrak{G}_{168}\), \(\mathfrak{G}_{360}\), \(\mathfrak{G}_{504}\), \(\mathfrak{G}_{660}\), \(\cdots\), the first of which is the alternating permutation group of degree five and so leads into the theory of the general equation of the fifth degree. The next part of our account is devoted to the algebraic problems connected with these groups.

\selectlanguage{english}\frenchspacing
\UnitStart{X}{INDEX}{Index}
\Source{Braunschweig: Vieweg, 1924, pp.~463--468}
\PaperTitle{\NFolio{FR1}{463}Index.}
\Center{[A dash repeats the entry word. The numbers give the pages. References within each entry follow in order of increasing page number.]}
\Sp{Abelian} groups, definition 268, detailed theory 310 ff. --- equations 411 ff.

\Sp{Descending pair} in arrangements of \(n\) objects 49.

\Sp{Derivative} of a polynomial 28. --- of a function of several variables 39. --- of a determinant with respect to one of its elements 56.

\Sp{Adjunction} of a number to a field 358. --- of several numbers 360 ff.

\Sp{Affect} of an equation 386, 393. Equations without an --- in the rational field 386 ff. --- function of an equation 393.

\Sp{Accessory irrationality} 380.

\Sp{Algebraic}. --- calculations 3. --- numbers over a field 358. --- fields of degree \(n\) 363. --- functions 389. Algebraically solvable equations 399, in particular metacyclic equations of prime degree 448 ff.

\Sp{General equation} of degree \(n\) 389 ff., of the fourth degree 393, of the third degree 396.

\Sp{Alternating} group 341 ff., 391, proof that it is simple 342. --- function 341.

\Sp{Analytic} theorems on polynomials 83 ff.

\Sp{Arrangements} of \(n\) objects 48.

\Sp{Arithmetic series} of higher order 24.

\Sp{Ascending pair} in arrangements of \(n\) objects 49.

\Sp{Solvable groups} 300.

\Sp{Basis} of an Abelian group 312.

\Sp{Bernoulli's approximation method} for calculating roots 245.

\Sp{Bézoutiant} of an equation 180, 189 ff.

\Sp{Bézout's theorem} 123.

\Sp{Bilinear forms} 150.

\Sp{Binomial coefficient} 19.

\Sp{Binomial theorem} 19.

\Sp{Biquadratic} binary form 138 ff. --- equation, its solution 183 ff., 393 ff. --- resolvents of the cyclotomic equation 441.

\Sp{Budan--Fourier theorem} 197.

\Sp{Cardano's formula} 178.

\Sp{Descartes's theorem} on the number of positive roots of an equation 197.

\Sp{Characters} of an Abelian group 317 ff.

\Sp{Theory of characteristics} of Kronecker 227 ff.

\Sp{Cramer's theorem} on solving linear equations 77.

\Sp{Determinant} of \(n^{2}\) quantities 51. Bordered ---s 59. Reciprocal ---s 66. Symmetric --- 73. --- of a system of linear equations 77. Jacobian --- 131, 151. Hessian --- 131, 151. --- of a bilinear and of a quadratic form 150 ff.

\Sp{Derivative} of a function 28. --- of a function of several variables 40.

\NFolio{FR1}{464}\Sp{Differences} of the first and higher orders of a function 21 ff.

\Sp{Product of differences} of \(n\) quantities 56, 108. --- of the \(n\) roots of an equation 391. --- of the primitive roots of unity of prime degree 409.

\Sp{Discriminant} of a function of the third degree 16. --- of a function or equation of degree \(n\) 110. --- of the cyclotomic equation 408.

\Sp{Division} of polynomials by one another 7. --- by a linear function 8.

\Sp{Cross-ratio} of four quantities 128.

\Sp{Three-term} (trinomial) \Sp{equations}, their solution 260 ff.

\Sp{Intersection} of several groups 275.

\Sp{Simple groups} 274. --- --- of lower orders that are nonmetacyclic 304 ff.

\Sp{Single-form functions} for permutation groups 390.

\Sp{Bounds} for the roots of an equation 194.

\Sp{Identity character} of an Abelian group 318.

\Sp{Identity element} of a group 269.

\Sp{Root of unity} of degree \(n\) 399 ff. Primitive (imprimitive) \(n\)th --- 400.

\Sp{Elementary divisors} 163.

\Sp{Element} of a matrix or determinant 50. --- of a group 267. Identity --- of a group 268. Inverse ---s of a group 268. Commuting ---s of a group 268. Conjugate ---s of a group 272. Isolated ---s of a group 288. --- of a field 354.

\Sp{Elimination} with two variables 121.

\Sp{Generating} function of an arithmetic series of the \(n\)th order 25. --- elements of groups 272.

\Sp{Euler's theorem} on homogeneous functions 41.

\Sp{Factorial} of an integer 18.

\Sp{Permanence, permanence-permanence, permanence-variation} in systems of real numbers 187, 199.

\Sp{Forms}. Binary, ternary, etc. --- 37. Binary --- of degree \(n\), their theory of invariants 124 ff., specifically for cubic forms 132, for biquadratic forms 138. Bilinear --- 150. Quadratic --- in \(n\) variables 151. Definite and indefinite --- 158. Positive and negative --- 158.

\Sp{Frobenius's theorems} on finite groups 295 ff.

\Sp{Jacobian} of two binary forms 131. --- of \(n\) forms in \(n\) variables 151.

\Sp{Function}. Polynomial ---s 4. Rational ---s 9. Proper (improper) rational fractions 9. ---s of several variables 36. Homogeneous ---s of several variables 40. Symmetric ---s 99. Elementary symmetric ---s 100. --- in a field 355. Single-form and multiform ---s for permutation groups 390. Cyclic ---s 453.

\Sp{Galois} resolvent 368. --- number field 366. --- group of an equation 372. --- theory of equations, its main theorems 381 ff.

Gauss's theorem on the product of two polynomials with rational coefficients 6. ---'s proof of the fundamental theorem of algebra 234. --- sums 425.

\Sp{Genera} of elements of an Abelian group 325.

\Sp{Weight} for symmetric functions 103. --- of the invariant of a binary form 128.

\Sp{Equal standing} of elements and of divisors (subgroups) of a group 272 ff.

\Sp{Uniform continuity} of a function in a region 87.

\Sp{Equations}. Solution of linear --- 77 ff. Solution of homogeneous linear --- 79 ff. General theorems on the solvability of --- 84 ff. Numerical solution of real --- 242 ff. --- in a field 357. Normal --- 368. Imprimitive --- 374 ff. --- without an affect 386. General --- of higher degrees 389 ff. Metacyclic, Abelian, and cyclic --- 411. Pure --- 416. Metacyclic --- of prime degree 443 ff., their solution 456 ff.

\Sp{Degree} of a polynomial \(f(x)\) 4. --- of a class of elements or divisors of a group 288. --- of a permutation group 331.

\Sp{Graeffe's approximation method} for calculating roots 246.

\Sp{Elementary functions}, symmetric 100.

\NFolio{FR1}{465}\Sp{Group}, definition 268. Commutative or Abelian --- 268. Cyclic --- 272. Isomorphic ---s 273. Simple ---, composite --- 274. Complementary --- 276. Homomorphic ---s 277 ff. Metacyclic --- 284. Solvable --- 300. Permutation ---s, general theory 329 ff. Symmetric --- 331. Transitive and intransitive ---s 332. Primitive and imprimitive ---s 337. Alternating --- 341. --- of transformations of a Galois number field into itself 371. Galois --- of an equation 372. Congruence --- of the \(p\)th stage 444.

\Sp{Harriot's theorem} on the number of positive roots of an equation 197.

\Sp{Principal genus} of elements of an Abelian group 325.

\Sp{Principal term} of a determinant 51.

\Sp{Principal minors} of a determinant 52.

\Sp{Fundamental theorem} on the reducibility of polynomials \(f(x,\penalty300  y,\penalty300  z,\penalty300  \cdots)\) 44. --- of algebra 84, its proof 90 ff. --- on symmetric functions 107. Main theorem of Galois theory 383.

\Sp{Hermite}'s treatment of the Tschirnhaus transformation 166. ---'s theorems on numbers of roots in intervals 219.

\Sp{Hessian determinant} (or form) of a binary form 131, of a quadratic form in \(n\) variables 151.

\Sp{Homogeneous} functions 40. --- variables in the binary domain 124.

\Sp{Homomorphism} of groups 277 ff.

\Sp{Height} of the affect of an equation 386.

\Sp{Hurwitz's theorems} on numbers of roots in intervals and regions 225 ff., 235 ff.

\Sp{Icosahedral group} 266, 307 ff., as a permutation group 308, 345.

\Sp{Imprimitive} groups 337. --- numbers of an algebraic field 364. --- algebraic fields 365. --- equations 374 ff. --- roots of unity of degree \(n\) 401.

\Sp{Index} of a divisor of a group 271. Series of indices of a group 280. --- of a number with respect to a primitive congruence root 429.

\Sp{Interpolation} by polynomials 20. Lagrange's --- formula 31.

\Sp{Intransitive} groups 332.

\Sp{Invariant} of a binary form 127. Absolute --- 128. Irrational --- of a binary form 128. Simultaneous ---s of several forms 128. ---s of the binary cubic form 132 ff., of the binary biquadratic form 138 ff. ---s of an Abelian group 314 ff.

\Sp{Inverse elements} of a group 268.

\Sp{Inversion} in permutations 49.

\Sp{Irrational} numbers 2. --- invariants 128. --- resolvent of the cubic equation 398.

\Sp{Irrationality} 380, 385. Natural --- of an equation 380, 385, accessory 380.

\Sp{Irreducibility} of functions \(f(x, y, \cdots)\) 44. --- of a determinant 57, of a discriminant 110, of a resultant 114. --- of functions or equations in a field 356. Eisenstein's --- theorem 387. --- of the cyclotomic equations 403 ff.

\Sp{Isobaric} symmetric functions 103.

\Sp{Isolated elements} of a group 288.

\Sp{Isomorphism} of groups 273.

\Sp{Canonical form} of the binary cubic form 134, of the binary biquadratic form 140. --- --- of a quadratic form in \(n\) variables 154 ff.

\Sp{Continued fractions}, elementary theorems 248.

\Sp{Classes} of numbers \(\mkern-8mu\mon{n}\) 265. --- of elements and divisors of a group 288.

\Sp{Cogredient} sets of variables 126, 151.

\Sp{Commutative group} 268.

\Sp{Commutator} of two group elements 289. --- group 290.

\Sp{Complementary group} 276.

\Sp{Cofactor} of a minor of a determinant 54, 58. Complementary group of a normal divisor of a group 276.

\Sp{Composition series} of a group 280. --- of the symmetric group 343.

\Sp{Congruence} with respect to a numerical modulus 265.

\Sp{Congruence group} of the \(p\)th stage 444.

\NFolio{FR1}{466}\Sp{Conjugate} divisors of a group 273. --- algebraic numbers 358, 363. --- algebraic fields 363.

\Sp{Covariant} of a binary form 129. Simultaneous ---s of several forms 129. ---s of the binary cubic form 132 ff., of the binary biquadratic form 144 ff.

\Sp{Field} (number field), general definition 354. Rational --- 354. Algebraic --- 359. Conjugate algebraic ---s 363. Primitive and imprimitive ---s 365. Galois number ---, normal --- 366.

\Sp{Cyclotomic equation} 399. Reducible --- of degree \(n\) 400, irreducible 401. Resolvents of the --- 418 ff., 424, 438. Solution of cyclotomic equations 435 ff., for the \(17\)th degree 437.

\Sp{Cubic} binary forms \(f(x, y)\) 132. --- equations, trigonometric solution 258. Solution of the general --- equation 396. --- resolvents of the cyclotomic equation 438.

\Sp{Spherical functions} of Legendre 211.

\Sp{Lagrange} interpolation formula 31. ---'s approximation method for calculating roots 251. ---'s theorem 379, 391. --- solvents 398, 413, of the cyclotomic equation 429, for the periods of \(\nu\) terms of roots of unity 433. --- solvents for metacyclic equations of prime degree 451 ff.

\Sp{Laguerre's approximation method} for calculating roots 252.

\Sp{Laplace's theorem} on determinants 59.

\Sp{Legendre} polynomials 211. --- symbol 329, 410.

\Sp{Linearly dependent} (independent) systems of quantities 70. --- (independent) functions 72.

\Sp{Linear} equations, their solution 77 ff. --- factors of a polynomial of degree \(n\) 85. --- substitutions (transformations) in one variable 124, in \(n\) variables 148 ff.

\Sp{Matrix} of \(m\cdot n\) quantities 50. Rows and columns of a --- 50. Symmetric --- 73.

\Sp{Matrix algebra} 61.

\Sp{Multiform functions} for permutation groups 390.

\Sp{Metacyclic} group 284. --- equations 411, of prime degree 443 ff., their solution 456 ff. --- congruence group of the \(p\)th stage 444. Real --- equations of prime degree 460.

\Sp{Minor} of a determinant 52. Principal ---s 52. Conjugate ---s 52.

\Sp{Multiplication rule} for matrices 61, for determinants 63.

\Sp{Natural irrationality} 380, 385.

\Sp{Approximation method} for calculating roots, Newton's 242, Bernoulli's and Graeffe's 245, Lagrange's 248, Laguerre's 252.

\Sp{Cosets} 270. Inverse --- 271.

\Sp{Newton}'s formulas for power sums and elementary symmetric functions 102. ---'s approximation method for calculating roots 242.

\Sp{Newton--Sylvester theorem} on the number of real roots in an interval 202 ff.

\Sp{Normal equation}, definition 368.

\Sp{Normalizer} of a group divisor 289.

\Sp{Normal field}, definition 366.

\Sp{Normal divisor} of a group 274. Largest --- 278.

\Sp{Octahedral group} 335, as a permutation group of the fourth degree 336.

\Sp{Order} of a determinant 51. --- of a symmetric \(S\)-function 100. --- of a group 268.

\Sp{Partial fraction decomposition} of a rational function 32, for repeated linear factors in the denominator 34.

\Sp{Partial resolvent} of an equation 382.

\Sp{Period} of a group element 272. ---s of several terms formed from roots of unity 419 ff., for the \(13\)th degree 422 ff.

\Sp{Permutation} of \(n\) objects 48. Identity --- 48. Even and odd ---s 49, 340. --- groups 329 ff. Cyclic --- 331. ---s of the first and second kinds 340.

\Sp{Polar} of a form in \(m\) variables 41, for binary forms 130.

\Sp{Multinomial coefficients} 27.

\Sp{Multinomial theorem} 26.

\Sp{Power sums} of \(n\) quantities 101.

\NFolio{FR1}{467}\Sp{Primitive} functions 5. --- roots (congruence roots) of a prime or composite number 327. --- groups 337. --- numbers of an algebraic field 364. --- algebraic fields 365. --- \(n\)th root of unity 400.

\Sp{Product} of two matrices 61, of two determinants 62. Symbolic --- of two elements of a group 268.

\Sp{Rank} of a matrix 52. --- of a determinant 52. --- of a quadratic and of a bilinear form 153.

\Sp{Rationally known} quantities 368.

\Sp{Rational} numbers, calculations, fractions, points 2. --- functions 9, 34 ff. --- field 354. --- resolvents of an equation 381 ff.

\Sp{Domain of rationality} 355.

\Sp{Bordering} of a determinant 59.

\Sp{Reality} of the roots of real equations of lower degrees 186 ff., in general 189 ff., for metacyclic equations of prime degree 451, 460 ff.

\Sp{Reducibility} of functions \(f(x, y, \cdots)\) 44. --- of functions or equations in a field 356.

\Sp{Series of composition} of a group 280.

\Sp{Pure equations} 416.

\Sp{Resolvent}. Tschirnhaus --- 164. Galois ---s 368. Rational ---s of an equation 381 ff. Total ---, partial --- of an equation 382. ---s of the cyclotomic equation 418 ff., quadratic 424 ff., cubic and biquadratic 438 ff.

\Sp{Resultant} of two functions of the second degree 16, of two functions of arbitrary degree 113 ff.

\Sp{Reciprocal} of a determinant 66. --- groups within Abelian groups 322.

\Sp{Rolle's theorem} 204, in invariant form 207 ff.

\Sp{Secular equation} 213.

\Sp{Cut} in Dedekind's sense 2.

\Sp{Signature} of a real quadratic form 191.

\Sp{Lagrange solvent} for cubic equations 398, 413, for the cyclotomic equation 429, for the periods of \(\nu\) terms of roots of unity 433.

\Sp{Columns} of a matrix or determinant 50. Column index 51.

\Sp{Continuity} of systems of numbers 3. --- of polynomials 87. --- of the roots of an equation 93.

\Sp{Sturm chains} 211.

\Sp{Sturm's theorem} 211.

\Sp{Substitutions}, linear in one or two variables 124, in \(n\) variables 148 ff. Singular (nonsingular) --- 149. Linear --- written as congruences \(\mkern-8mu\mon{p}\) 444 ff.

\Sp{Sylow's theorems} on finite groups 291 ff.

Sylvester's determinant theorem 68.

\Sp{Symmetric} matrices and determinants 73. --- functions 99. --- \(S\)-functions 99. Elementary --- functions 100.

\Sp{Systems} of intransitivity 332, of imprimitivity 337.

\Sp{Taylor's formula} for a function \(f(x)\) 29, for a function of several variables 40.

\Sp{Divisibility} of polynomials 10.

\Sp{Divisor} of an imprimitive polynomial with integer coefficients 6. Greatest common --- of two polynomials 11, its calculation 13, represented as a determinant 120. --- of a group 270. Proper --- of a group 270. Conjugate ---s of a group 273. Normal --- of a group 274. --- of a field 354. Proper --- of a field 354.

\Sp{Coprime} (coprime) polynomials 11, in several variables 44.

\Sp{Partial denominator} of a continued fraction 248.

\Sp{Tetrahedral group}, as a permutation group of the fourth degree 344.

\Sp{Total resolvent} of an equation 382.

\Sp{Transformations}, linear 124, in \(n\) variables 148 ff. --- of higher degree 163 ff. --- of a Galois number field into itself 371.

\Sp{Transitive groups} 332. \(k\)-fold --- --- 332.

\Sp{Transposition} in permutations 49, 340.

\NFolio{FR1}{468}\Sp{Law of inertia} of quadratic forms 157.

\Sp{Trinomial equations} 260 ff.

\Sp{Tschirnhaus resolvent} of an equation 164. --- of the cubic equation 175. --- in the form of a determinant 179.

\Sp{Tschirnhaus transformation} 164. Hermite's (invariant) form of the --- 166 ff.

\Sp{Subdeterminant} 52.

\Sp{Subgroup} 270. Distinguished --- 274.

\Sp{Original function} 387.

\Sp{Variation, variation-permanence, variation-variation} in systems of real numbers 187, 199.

\Sp{Root} of an algebraic equation 83, its continuity 93.

\Sp{Numbers}, natural, positive and negative 1. Number line 1. Rational, irrational --- 2. Real, complex --- 3. Number plane 3. Algebraic --- over a field 358.

\Sp{Classes of numbers} \(\mkern-8mu\mon{n}\) 265.

\Sp{Number field}, see Field.

\Sp{Row} of a matrix or a determinant 50. --- index 51.

\Sp{Two-sided} elements of an Abelian group 324. --- characters of an Abelian group 325.

\Sp{Cyclic} group 272. --- permutation 331, 339 ff. --- equations 412, of prime degree 413 ff. --- functions 453.

\Volume{II}{1}
\input{v2_figures_en}
\selectlanguage{english}\frenchspacing
\clearpage\AtKey{\Here-1}\BookStart{Volume II\\ Equations of Low Degree}{II. Equations of Low Degree (1926)}
\UnitStart{V}{PREFACE}{Preface}
\Source{Braunschweig: Vieweg, 1926, pp.~III--IV}
\PaperTitle{\NFolio{FR2}{III}Preface.}
The preface to the first volume, which appeared two years ago, gives a brief outline of the general plan of my work on algebra. In keeping with that plan, the second volume, now appearing, deals with the equations of lowest degree that are no longer metacyclic and hence no longer solvable algebraically. I have in mind the theories of equations of the fifth, sixth and seventh degrees that have grown up over the last seven decades. In giving this account I have been guided above all by the principle that in each theory we must draw a clear line between its algebraic part and those means of solving equations that go beyond the province of algebra and are thus transcendental, and must show why the transcendental part is necessary. It would be a mistake to look on the intervention of elliptic modular functions in the solution of the general equation of the fifth degree as an isolated development foreign to algebra. In every case, in fact, one must carry the ``algebraic'' development to the point of formulating the simplest ``normal problem'' underlying the case in hand, and then solve this last problem by ``transcendental'' means, using the automorphic functions that naturally go with the normal problem by virtue of their kinship with it. What is more, I have given the transcendental theory a part to play even in ``laying the foundations'' of the algebraic developments. No other path takes us so quickly and so far into the algebraic side of each theory. The example of the Valentiner group should be convincing on this score.

In this second volume too I have included \Sp{Weber}'s name in the title of the book. In support of this I may point out that I have modeled the line of thought in the last chapter, and to some extent in the next to last, on Weber's work, though admittedly both chapters are only rather loosely connected with the rest of the volume. I have also \NFolio{FR2}{IV}been able to draw on Weber's work for some of the discussions in the chapter on the general equation of the fifth degree. In the first two parts, however, I have given the fullest possible scope to the ideas underlying the algebraic researches of my late teacher and dear friend \Sp{Felix Klein}. While this volume was taking shape I was still able to report to him regularly on the many new and surprising turns the work took. I will never forget the last time we were together. On my way back from the university conference at Darmstadt in January 1925 I had the privilege of spending an hour at his sickbed and was able to tell him that I had finished my investigation of the general equation of the sixth degree. He heard my account with delight and the liveliest interest, and his mind was so alive that one almost forgot how frail his body had grown. It was a happy turn of fortune in my life that in my youth I found in Felix Klein so inspiring a guide, and that through all those decades I was privileged to be so close to him both in my work and personally. He has always been a shining example to me, and I close with the wish that this book too may bear witness to the gratitude I have always felt toward him.

\Sp{Bad Harzburg}, April 25, 1926.

\Right{\textbf{Robert Fricke.}}
\selectlanguage{english}\frenchspacing
\UnitStart{E}{INTRODUCTION}{Introduction}
\Source{Braunschweig: Vieweg, 1926, p.~1}
\PaperTitle{\NFolio{FR2}{1}Introduction.}
According to Galois's theory of equations, an algebraic equation in one unknown has, in the \emph{Galois group} that belongs to it over a given number field or function field, an attribute important for the process of solving it [cf. \GoV{I}{en-f-FR1-372}{I, 372} ff.\Fn{\GoV{I}{en-f-FR1-372}{I, 372} means vol. \GoV{I}{en-f-FR1-372}{I, p. 372}.}]. If then we wish to lay down a principle for classifying the problems connected with the solution of equations, it seems more fitting to arrange them by the order \(m\) of the Galois group \(\mathfrak{G}_{m}\) than by the degree \(n\) of the equation.

Now among the first hundred orders \(m\) there is, according to \GoV{I}{en-f-FR1-310}{I, 310}, just one group \(\mathfrak{G}_{m}\) that is not metacyclic, namely the group \(\mathfrak{G}_{60}\) given by the 60 even permutations of five things. This ``alternating permutation group of degree five,'' to which the Galois group of the ``general equation of the fifth degree'' reduces on adjoining the square root of the discriminant, is isomorphic, by \GoV{I}{en-f-FR1-308}{I, 308}, to the ``icosahedral group'' \(\mathfrak{G}_{60}\). This fact gives us the basis for the treatment of the group \(\mathfrak{G}_{60}\) and the general equation of the fifth degree that we will give in the first part. After a first chapter on finite groups of linear substitutions we will turn in particular to the finite groups of binary substitutions, and there it is precisely the icosahedral group that will claim our chief attention.

The next two simple nonmetacyclic groups are, according to \GoV{I}{en-f-FR1-310}{I, 310}, a group \(\mathfrak{G}_{168}\) and a group \(\mathfrak{G}_{360}\). The latter can be defined as the alternating permutation group of degree six and thus bears the same relation to the theory of the general equation of the sixth degree as the icosahedral group does to that of the general equation of the fifth degree. Both groups can be represented as groups of ternary linear substitutions, a fact we will again take as our starting point in the second part when we treat the algebraic theory of the groups \(\mathfrak{G}_{168}\) and \(\mathfrak{G}_{360}\).

The third part of this second volume will be devoted to some algebraic problems that arise in analytic geometry.

\selectlanguage{english}\frenchspacing
\clearpage\VolumeStart{1.1}{Part One. Finite Groups of Binary Substitutions and Equations of the Fifth Degree}
\UnitStart{1.1}{PART ONE, CHAPTER 1}{1.1. Preliminary Theorems on Groups of Linear Substitutions}
\Source{Braunschweig: Vieweg, 1926, pp.~2--23}
\PaperTitle{\NFolio{FR2}{2}Chapter One.\NL Preliminary Theorems on Groups of Linear Substitutions.}
\Head{\SecKey{1.1-s1}\HeadMark{1.1-h8}{§ 1. Definition and Composition of Linear Substitutions}§ 1. Definition and Composition of Linear Substitutions.}
Let us subject the \(n\) complex variables \(z_1\), \(z_2\), \(\cdots\), \(z_n\) to a \emph{homogeneous linear substitution}, which we will denote by \(S\),
\[\EqKey{en-eq-9-1}\left\{\begin{aligned} z_1'&=\alpha_{11}z_1+\alpha_{12}z_2+\cdots+\alpha_{1n}z_n,\\ z_2'&=\alpha_{21}z_1+\alpha_{22}z_2+\cdots+\alpha_{2n}z_n,\\ \hdotsfor{2},\\ z_n'&=\alpha_{n1}z_1+\alpha_{n2}z_2+\cdots+\alpha_{nn}z_n \end{aligned}\right..\tag{1}\]
The number \(n\) of variables is called the ``\emph{dimension}'' of the substitution \(S\). In the lowest cases \(n=1\), 2, 3 and 4 we speak of \emph{unary}, \emph{binary}, \emph{ternary} and \emph{quaternary substitutions}. The coefficients \(\alpha_{ik}\) are arbitrary complex numbers. Their matrix, which we will denote by \(\mathfrak{a}\), is called the ``\emph{matrix}'' of the substitution \(S\) and its determinant \(D\) the ``\emph{determinant}'' of \(S\). If \(D=0\), we call \(S\) ``\emph{singular},'' otherwise ``\emph{nonsingular}.'' Unless otherwise stated, we take the substitution to be nonsingular\Fn{If \(D=0\), then by \GoV{I}{en-f-FR1-72}{I, 72} the \(z_1'\), \(z_2'\), \(\cdots\), \(z_n'\) are linearly dependent.}.

If the only nonzero entries of the matrix \(\mathfrak{a}\) are the elements \(\alpha_{11}\), \(\alpha_{22}\), \(\cdots\), \(\alpha_{nn}\) on one of its diagonals, so that \(S\) has the form
\[z_1'=\alpha_{11}z_1,\quad z_2'=\alpha_{22}z_2,\quad \cdots,\quad z_n'=\alpha_{nn}z_n\tag{2}\]
we speak of a ``\emph{multiplicative substitution}'' and call \(\alpha_{11}\), \(\alpha_{22}\), \(\cdots\), \(\alpha_{nn}\) the ``\emph{multipliers}'' of \(S\). In particular, if all the multipliers are equal, we have a ``\emph{similarity substitution}''
\[\EqKey{en-eq-10-3}z_1'=\alpha z_1,\quad z_2'=\alpha z_2,\quad \cdots,\quad z_n'=\alpha z_n.\tag{3}\]
\NFolio{FR2}{3}If, finally, we also have \(\alpha=1\) here, we have the ``\emph{identity substitution},'' which we denote by the symbol 1 in view of the way it behaves when we compose substitutions.

Now apply a second substitution \(S'\) with coefficients \(\alpha_{ik}'\) to the \(z_1'\), \(z_2'\), \(\cdots\), \(z_n'\) calculated in \Go{en-eq-9-1}{(1)}
\[z_i''=\alpha_{i1}'z_1'+\alpha_{i2}'z_2'+\cdots+\alpha_{in}'z_n',\quad i=1, 2, \cdots, n.\tag{4}\]
On inserting the expressions \Go{en-eq-9-1}{(1)} for the \(z_k'\), we find that the new variables \(z_1''\), \(z_2''\), \(\cdots\), \(z_n''\) too are connected with the original \(z_1\), \(z_2\), \(\cdots\), \(z_n\) by a linear substitution \(S''\)
\[z_i''=\alpha_{i1}''z_1+\alpha_{i2}''z_2+\cdots+\alpha_{in}''z_n,\quad i=1, 2, \cdots, n,\tag{5}\]
where in fact
\[\EqKey{en-eq-11-6}\alpha_{ik}''=\alpha_{i1}'\alpha_{1k}+\alpha_{i2}'\alpha_{2k}+\cdots+\alpha_{in}'\alpha_{nk},\quad i, k=1, 2, \cdots, n.\tag{6}\]

We say that the substitution \(S''\) arises from \(S\) and \(S'\) by ``\emph{composition}'' and write \(S''\) symbolically as the ``\emph{product}'' \(S'\cdot S\) of \(S\) and \(S'\). In products of group elements (see \GoV{I}{en-f-FR1-267}{I, 267}) we must read the factors from right to left. The matrices \(\mathfrak{a}\), \(\mathfrak{a}'\) and \(\mathfrak{a}''\) of the three substitutions \(S\), \(S'\) and \(S''\) obey the law of multiplication given in \GoV{I}{en-f-FR1-61}{I, 61} for the product \(\mathfrak{a}''=\mathfrak{a}'\cdot\mathfrak{a}\). By \GoV{I}{en-f-FR1-63}{I, 63} the determinant \(D''\) of \(S''=S'\cdot S\) equals the \emph{product} \(D''=D'\cdot D\) of the determinants \(D'\) and \(D\) of \(S'\) and \(S\). Thus \(S''\) is nonsingular if and only if \(S\) and \(S'\) are nonsingular.

Since by \GoV{I}{en-f-FR1-62}{I, 62} the commutative law fails for products of matrices, it fails for products of substitutions as well, \emph{that is, the substitutions \(S'\cdot S\) and \(S\cdot S'\) are in general different.} This still allows for the possibility that \(S'\cdot S=S\cdot S'\) in special cases. We then say that the substitutions \(S\) and \(S'\) are ``\emph{commuting}'' or ``\emph{commutative}.'' For example, every substitution \Go{en-eq-9-1}{(1)} commutes with a similarity substitution \Go{en-eq-10-3}{(3)}, since in either order the substitutions give the coefficients \(\alpha_{ik}''=\alpha\cdot\alpha_{ik}\). Incidentally, all substitutions that arise from an arbitrary substitution \(S\) by composition with similarity substitutions are called ``\emph{similar}'' to \(S\).

We have already dealt with the composition of substitutions in \GoV{I}{en-f-FR1-148}{I, 148} ff.\Fn{There the individual substitution \(S\) is written in the form we get by solving \Go{en-eq-9-1}{(1)} here for \(z_1\), \(z_2\), \(\cdots\), \(z_n\).}. In particular, we proved there under (6) the ``\emph{associative law}''
\[S''\cdot(S'\cdot S)=(S''\cdot S')\cdot S\tag{7}\]
for symbolic products of several substitutions.

\NFolio{FR2}{4}If the substitution \(S\) given by \Go{en-eq-9-1}{(1)} is nonsingular, we can solve equations \Go{en-eq-9-1}{(1)} for \(z_1\), \(z_2\), \(\cdots\), \(z_n\) and find
\[\EqKey{en-eq-15-8}\left\{\begin{aligned} z_1&=\beta_{11}z_1'+\beta_{21}z_2'+\cdots+\beta_{n1}z_n',\\ z_2&=\beta_{12}z_1'+\beta_{22}z_2'+\cdots+\beta_{n2}z_n',\\ \hdotsfor{2},\\ z_n&=\beta_{1n}z_1'+\beta_{2n}z_2'+\cdots+\beta_{nn}z_n', \end{aligned}\right.\tag{8}\]
where
\[\beta_{ik}=\frac{A_{ik}}{D}\tag{9}\]
and \(A_{ik}\) is the cofactor of the element \(\alpha_{ik}\) of the matrix \(\mathfrak{a}\) (cf. \GoV{I}{en-f-FR1-77}{I, 77}). The substitution \Go{en-eq-15-8}{(8)} is called the ``\emph{inverse}'' of \(S\) and is denoted by \(S^{-1}\). This substitution \(S^{-1}\) too is nonsingular, since by \GoV{I}{en-f-FR1-66}{I, 66} its determinant has the value \(D^{-1}\). The inverse of \(S^{-1}\) is in turn the original substitution \(S\). Any two mutually inverse substitutions composed in either order always give the identity substitution
\[S\cdot S^{-1}=1,\quad S^{-1}\cdot S=1.\]

The inverse of the substitution \(S'\cdot S\) formed by composing two nonsingular substitutions \(S\), \(S'\) is the substitution \(S^{-1}\cdot S'^{-1}\)
\[(S'\cdot S)^{-1}=S^{-1}\cdot S'^{-1}.\tag{10}\]
Indeed, by the associative law
\[(S'\cdot S)\cdot(S^{-1}\cdot S'^{-1})=S'\cdot(S\cdot S^{-1})\cdot S'^{-1}=S'\cdot S'^{-1}=1.\]

\Head{\SecKey{1.1-s2}\HeadMark{1.1-h17}{§ 2. Poles and Characteristic Equation of a Substitution}§ 2. Poles and Characteristic Equation of a Substitution.}
To simplify the account we will speak in geometrical terms, taking \(z_1\), \(z_2\), \(\cdots\), \(z_n\) as homogeneous coordinates in a space \(R_{n-1}\) of \((n-1)\) dimensions\Fn{Of course we can picture what these words mean only in the lowest cases \(n\leqq 4\) and even then only for real values of \(z\).}. To each system of finite values \(z\), not all zero, there then corresponds a definite ``point'' of the space \(R_{n-1}\), which we denote symbolically by \((z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_n)\). We may still multiply the coordinates \(z\) of the point by any common factor \(\mu\) other than 0 without their ceasing to represent the same point. Thus all systems of values \(z_1'\), \(z_2'\), \(\cdots\), \(z_n'\) that arise from an initial system \(z_1\), \(z_2\), \(\cdots\), \(z_n\) by similarity substitutions represent the same point in \(R_{n-1}\).

A nonsingular substitution \(S\) assigns to any point \((z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_n)\) of \(R_{n-1}\) a point \((z_1',\penalty300  z_2',\penalty300  \cdots,\penalty300  z_n')\) in a one-to-one correspondence, or transforms \((z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_n)\) into \((z_1',\penalty300  z_2',\penalty300  \cdots,\penalty300  z_n')\). Here, \NFolio{FR2}{5}as we have just explained, all substitutions similar to \(S\) will give the same pairing of the points.

A point \((z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_n)\) that the substitution \(S\) transforms into itself is called a ``\emph{fixed point}'' or ``\emph{pole}'' of \(S\). Thus \(S\) transforms the coordinates \(z_1\), \(z_2\), \(\cdots\), \(z_n\) of the pole into \(n\) values \(z_1'\), \(z_2'\), \(\cdots\), \(z_n'\) equal to \(z_1\), \(z_2\), \(\cdots\), \(z_n\) apart from a common factor \(\mu\)
\[z_1'=\mu z_1,\quad z_2'=\mu z_2,\quad \cdots,\quad z_n'=\mu z_n.\]

Inserting these values of \(z_1'\), \(z_2'\), \(\cdots\), \(z_n'\) in the expression \Go{en-eq-9-1}{(1)}, \Go{en-f-FR2-2}{p. 2}, for the substitution \(S\) gives the following \(n\) homogeneous linear equations for the coordinates \(z_1\), \(z_2\), \(\cdots\), \(z_n\) of the pole
\[\EqKey{en-eq-21-1}\left\{\begin{aligned} (\alpha_{11}-\mu)z_1+\alpha_{12}z_2+\cdots+\alpha_{1n}z_n&=0,\\ \alpha_{21}z_1+(\alpha_{22}-\mu)z_2+\cdots+\alpha_{2n}z_n&=0,\\ \hdotsfor{2},\\ \alpha_{n1}z_1+\alpha_{n2}z_2+\cdots+(\alpha_{nn}-\mu)z_n&=0. \end{aligned}\right.\tag{1}\]
Conversely, every solution of this system of equations in \(n\) values \(z_1\), \(z_2\), \(\cdots\), \(z_n\) that are not all zero gives a pole of \(S\).

By \GoV{I}{en-f-FR1-79}{I, 79} ff. there is at least one such system of solutions if and only if the rank of the determinant of the \(n\) equations \Go{en-eq-21-1}{(1)} is less than \(n\). This determinant then vanishes,
\[\EqKey{en-eq-22-2}\begin{vmatrix} \alpha_{11}-\mu, & \alpha_{12}, & \cdots, & \alpha_{1n} \\ \alpha_{21}, & \alpha_{22}-\mu, & \cdots, & \alpha_{2n} \\ \hdotsfor{4} \\ \alpha_{n1}, & \alpha_{n2}, & \cdots, & \alpha_{nn}-\mu \end{vmatrix}=0.\tag{2}\]
Let us denote the left side of this equation multiplied by \((-1)^{n}\) by \(G(\mu)\) and expand in descending powers of \(\mu\). In place of \Go{en-eq-22-2}{(2)} we then have the equation
\[\EqKey{en-eq-22-3}G(\mu)=\mu^{n}+A_1\mu^{n-1}+A_2\mu^{n-2}+\cdots+A_n=0.\tag{3}\]
We call it the ``\emph{characteristic equation}'' of the substitution \(S\). Since we continue to assume that \(S\) is nonsingular, we have \(A_n\neq 0\). Equation \Go{en-eq-22-3}{(3)} then has \(n\) nonzero solutions, which of course need not all be distinct. If for a particular solution \(\mu\) the determinant \Go{en-eq-22-2}{(2)} has rank \(r\), then by \GoV{I}{en-f-FR1-81}{I, 81} ff. equations \Go{en-eq-21-1}{(1)} have in all \((n-r)\) linearly independent solutions, in terms of which we can express all solutions by the rules given there. In the simplest case \(r=n-1\), \(S\) has just one pole corresponding to the solution \(\mu\) in question.

We will now see how a change of coordinates in \(R_{n-1}\) affects the form of the substitutions \(S\). Let the new \NFolio{FR2}{6}coordinates be \(\overline{z}_1\), \(\overline{z}_2\), \(\cdots\), \(\overline{z}_n\) and let them arise from the old by the nonsingular substitution
\[\left\{\begin{aligned} \overline{z}_1&=\tau_{11}z_1+\tau_{12}z_2+\cdots+\tau_{1n}z_n,\\ \overline{z}_2&=\tau_{21}z_1+\tau_{22}z_2+\cdots+\tau_{2n}z_n,\\ \hdotsfor{2}\\ \overline{z}_n&=\tau_{n1}z_1+\tau_{n2}z_2+\cdots+\tau_{nn}z_n \end{aligned}\right..\tag{4}\]
Denote this substitution by \(T\) and let its determinant have the value \(\Delta\). If we now express an arbitrary substitution \(S\) in the new coordinates, we arrive at the substitution
\[\overline{S}=T\cdot S\cdot T^{-1}\tag{5}\]
which \emph{we say arises from \(S\) by transformation with the substitution \(T\).} Conversely, transformation with \(T^{-1}\) takes \(\overline{S}\) back into \(S\). Since \(T^{-1}\) has the determinant \(\Delta^{-1}\), \emph{two substitutions \(S\) and \(\overline{S}\) that can be transformed into one another always have equal determinants.} Thus whenever one is nonsingular, so is the other.

Next we will see how transforming \(S\) by a substitution \(T\) affects the characteristic equation of \(S\). Denote the coefficients of \(\overline{S}\) by \(\overline{\alpha}_{ik}\). To calculate their matrix we multiply the matrices of \(T\), \(S\) and \(T^{-1}\) by the law \Go{en-eq-11-6}{(6)} on \Go{en-f-FR2-3}{p. 3} for products of substitutions. Precisely the same coefficients \(\overline{\alpha}_{ik}\) turn up in the following calculation too. We first multiply the determinant \(\Delta\) of \(T\) by the determinant on the left of \Go{en-eq-22-2}{(2)}, which we will denote by \(D(\mu)\) and in which we take \(\mu\) as independent variable. The result is
\[\EqKey{en-eq-24-6}\Delta\cdot D(\mu)=\begin{vmatrix} \alpha_{11}'-\mu\tau_{11}, & \alpha_{12}'-\mu\tau_{12}, & \cdots, & \alpha_{1n}'-\mu\tau_{1n} \\ \alpha_{21}'-\mu\tau_{21}, & \alpha_{22}'-\mu\tau_{22}, & \cdots, & \alpha_{2n}'-\mu\tau_{2n} \\ \hdotsfor{4} \\ \alpha_{n1}'-\mu\tau_{n1}, & \alpha_{n2}'-\mu\tau_{n2}, & \cdots, & \alpha_{nn}'-\mu\tau_{nn} \end{vmatrix}\tag{6}\]
where \(\alpha_{ik}'\) denotes the coefficients of the substitution \(T\cdot S\). The matrix of \(T^{-1}\) is
\[\EqKey{en-eq-24-7}\left\{\begin{matrix} t_{11}\cdot\Delta^{-1}, & t_{21}\cdot\Delta^{-1}, & \cdots, & t_{n1}\cdot\Delta^{-1}, \\ t_{12}\cdot\Delta^{-1}, & t_{22}\cdot\Delta^{-1}, & \cdots, & t_{n2}\cdot\Delta^{-1}, \\ \hdotsfor{4} \\ t_{1n}\cdot\Delta^{-1}, & t_{2n}\cdot\Delta^{-1}, & \cdots, & t_{nn}\cdot\Delta^{-1}, \end{matrix}\right.\tag{7}\]
where \(t_{ik}\) is the cofactor of \(\tau_{ik}\) in the determinant \(\Delta\). If we introduce the corresponding determinant \(\Delta^{-1}\) as a third factor in \Go{en-eq-24-6}{(6)}, we find, still using the multiplication rule \Go{en-eq-11-6}{(6)} on \Go{en-f-FR2-3}{p. 3} and \NFolio{FR2}{7}calling on formulas \GoV{I}{en-eq-183-2}{(2)} and \GoV{I}{en-eq-185-4}{(4)} in \GoV{I}{en-f-FR1-54}{I, 54}, applied to the determinant \(\Delta\),
\[\Delta\cdot D(\mu)\cdot\Delta^{-1}=\begin{vmatrix} \overline{\alpha}_{11}-\mu, & \overline{\alpha}_{12}, & \cdots, & \overline{\alpha}_{1n} \\ \overline{\alpha}_{21}, & \overline{\alpha}_{22}-\mu, & \cdots, & \overline{\alpha}_{2n} \\ \hdotsfor{4} \\ \overline{\alpha}_{n1}, & \overline{\alpha}_{n2}, & \cdots, & \overline{\alpha}_{nn}-\mu, \end{vmatrix}\tag{8}\]
where the \(\overline{\alpha}_{ik}\) now give the coefficients of the transformed substitution \(\overline{S}\). This equation holds for variable \(\mu\) and has \((-1)^{n}\overline{G}(\mu)\) on the right if \(\overline{G}(\mu)=0\) is the characteristic equation of the transformed substitution. But on the left, after we cancel \(\Delta\) against \(\Delta^{-1}\), we have simply \((-1)^{n}G(\mu)\). Thus the equation
\[G(\mu)=\overline{G}(\mu)\]
holds identically in \(\mu\). This proves the following important theorem: \emph{The coefficients \(A_1\), \(A_2\), \(\cdots\), \(A_n\) of the characteristic equation} \Go{en-eq-22-3}{(3)} \emph{are \(n\) ``invariants'' of the substitution \(S\), whose values remain unchanged when we transform \(S\) by any nonsingular substitution \(T\).} We had already established the invariance of the constant term above, since the determinant of the substitution gives us this term.

We call the \(n\) nonzero roots \(\mu\) of the characteristic equation of our nonsingular substitution \(S\) the ``\emph{multipliers}'' of \(S\) (because of the importance they assume in \Go{en-1.1-s3}{§ 3}). They are \(n\) ``\emph{irrational invariants}'' of \(S\), in contrast to which we call the \(A\) the \(n\) ``\emph{rational invariants}'' of the substitution.

\Head{\SecKey{1.1-s3}\HeadMark{1.1-h26}{§ 3. Normal Form of a Linear Substitution}§ 3. Normal Form of a Linear Substitution.}
Let \(\mu_1\) be a first root of the characteristic equation of a given nonsingular substitution \(S\). Put \(\mu_1\) for \(\mu\) in \Go{en-eq-21-1}{(1)} on \Go{en-f-FR2-5}{p. 5}. We can then give a solution of these equations whose entries are not all zero. We will write it as \(z_1=\sigma_{11}\), \(z_2=\sigma_{12}\), \(\cdots\), \(z_n=\sigma_{1n}\). Take these numbers as the entries in the first column of the matrix of a substitution to be denoted by \(T^{-1}\). We choose the remaining entries so that \(T^{-1}\), and hence also the corresponding inverse substitution \(T\), will be nonsingular. By \Go{en-eq-21-1}{(1)} on \Go{en-f-FR2-5}{p. 5} the matrix of \(S\cdot T^{-1}\) then has the entries \(\mu_1\sigma_{11}\), \(\mu_1\sigma_{12}\), \(\cdots\), \(\mu_1\sigma_{1n}\) in its first column. On the other hand, the entries in the first row of the substitution \(T\) are the cofactors of the entries \(\sigma_{11}\), \(\sigma_{12}\), \(\cdots\), \(\sigma_{1n}\) in the first column of \(T^{-1}\) divided by the determinant of \(T^{-1}\). Thus if we calculate the matrix of \(T\cdot(S\cdot T^{-1})\) as usual by rule \Go{en-eq-11-6}{(6)} on \Go{en-f-FR2-3}{p. 3}, its first entry will equal \(\mu_1\) by \GoV{I}{en-eq-183-2}{(2)} in \GoV{I}{en-f-FR1-54}{I, 54}. But by formula \GoV{I}{en-eq-185-4}{(4)} in \GoV{I}{en-f-FR1-55}{I, 55} the remaining rows of \(T\) give for the other entries in the first column of the matrix of \(T\cdot(S\cdot T^{-1})\) in every case \NFolio{FR2}{8}the value 0. We again call the remaining entries of the transformed substitution \(\alpha_{ik}\), so that its matrix takes the form
\[\EqKey{en-eq-27-1}\left\{\begin{matrix} \mu_1, & \alpha_{12}, & \alpha_{13}, & \cdots, & \alpha_{1n}, \\ 0, & \alpha_{22}, & \alpha_{23}, & \cdots, & \alpha_{2n}, \\ \hdotsfor{5} \\ 0, & \alpha_{n2}, & \alpha_{n3}, & \cdots, & \alpha_{nn}. \end{matrix}\right.\tag{1}\]

Since the characteristic equation is invariant, the equation of degree \((n-1)\)
\[\begin{vmatrix} \alpha_{22}-\mu, & \alpha_{23}, & \cdots, & \alpha_{2n} \\ \alpha_{32}, & \alpha_{33}-\mu, & \cdots, & \alpha_{3n} \\ \hdotsfor{4} \\ \alpha_{n2}, & \alpha_{n3}, & \cdots, & \alpha_{nn}-\mu \end{vmatrix}=0\tag{2}\]
gives the \((n-1)\) remaining multipliers \(\mu_2\), \(\mu_3\), \(\cdots\), \(\mu_n\) of the original substitution \(S\). For a second transformation let us now use a new nonsingular substitution \(T\) that affects only the variables \(z_2\), \(z_3\), \(\cdots\), \(z_n\) and so in particular leaves \(z_1\) unchanged. Thus \(T\) will have a matrix
\[\EqKey{en-eq-28-3}\left\{\begin{matrix} 1, & 0, & 0, & \cdots, & 0, \\ 0, & \tau_{22}, & \tau_{23}, & \cdots, & \tau_{2n}, \\ \hdotsfor{5} \\ 0, & \tau_{n2}, & \tau_{n3}, & \cdots, & \tau_{nn} \end{matrix}\right.\tag{3}\]
and hence by \Go{en-eq-24-7}{(7)} on \Go{en-f-FR2-6}{p. 6} the inverse substitution \(T^{-1}\) will have a matrix of the form
\[\EqKey{en-eq-28-4}\left\{\begin{matrix} 1, & 0, \quad 0, & \cdots, & 0, \\ 0, & t_{22}\cdot\Delta^{-1}, & \cdots, & t_{n2}\cdot\Delta^{-1}, \\ \hdotsfor{4} \\ 0, & t_{2n}\cdot\Delta^{-1}, & \cdots, & t_{nn}\cdot\Delta^{-1} \end{matrix}\right..\tag{4}\]
If we again write \(S\) for the substitution with matrix \Go{en-eq-27-1}{(1)} reached by the first transformation, we get the matrix of the substitution \(T\cdot S\cdot T^{-1}\) by multiplying the matrices \Go{en-eq-28-4}{(4)}, \Go{en-eq-27-1}{(1)} and \Go{en-eq-28-3}{(3)}. The matrix of \(T\cdot S\) has the same first row and first column as \Go{en-eq-27-1}{(1)}, and we find the remaining entries by multiplying the two matrices of order \((n-1)\)
\[\EqKey{en-eq-28-5}\left\{\begin{matrix} \tau_{22}, & \tau_{23}, & \cdots, & \tau_{2n}, \\ \hdotsfor{4} \\ \tau_{n2}, & \tau_{n3}, & \cdots, & \tau_{nn}, \end{matrix}\quad \begin{matrix} \alpha_{22}, & \alpha_{23}, & \cdots, & \alpha_{2n}, \\ \hdotsfor{4} \\ \alpha_{n2}, & \alpha_{n3}, & \cdots, & \alpha_{nn}. \end{matrix}\right.\tag{5}\]
Including the factor \Go{en-eq-28-4}{(4)} gives for \((T\cdot S)\cdot T^{-1}\) a matrix whose first column agrees with that of \Go{en-eq-27-1}{(1)}, while the entries outside the \NFolio{FR2}{9}first row and first column come from multiplying the product of the matrices \Go{en-eq-28-5}{(5)} by
\[\begin{matrix} t_{22}\cdot\Delta^{-1}, & \cdots, & t_{n2}\cdot\Delta^{-1}, \\ \hdotsfor{3} \\ t_{2n}\cdot\Delta^{-1}, & \cdots, & t_{nn}\cdot\Delta^{-1} \end{matrix}.\]
Apart from its first equation, then, the new substitution has the form
\[\begin{aligned} \overline{z}_2'&=\overline{\alpha}_{22}\overline{z}_2+\overline{\alpha}_{23}\overline{z}_3+\cdots+\overline{\alpha}_{2n}\overline{z}_n,\\ \overline{z}_3'&=\overline{\alpha}_{32}\overline{z}_2+\overline{\alpha}_{33}\overline{z}_3+\cdots+\overline{\alpha}_{3n}\overline{z}_n,\\ \hdotsfor{2}\\ \overline{z}_n'&=\overline{\alpha}_{n2}\overline{z}_2+\overline{\alpha}_{n3}\overline{z}_3+\cdots+\overline{\alpha}_{nn}\overline{z}_n, \end{aligned}\]
involving only \(\overline{z}_2\), \(\overline{z}_3\), \(\cdots\), \(\overline{z}_n\). This form arises from the original substitution \(S\) stripped of its first equation simply by transformation with the substitution of dimension \((n-1)\) whose matrix is the first in \Go{en-eq-28-5}{(5)}.

Now by singling out a second multiplier \(\mu_2\) we can carry out this transformation just as we did the one for \(\mu_1\) at the beginning of the section. We arrive at a transformed substitution whose matrix has the form
\[\EqKey{en-eq-29-6}\left\{\begin{matrix} \mu_1, & \alpha_{12}, & \alpha_{13}, & \cdots, & \alpha_{1n}, \\ 0, & \mu_2, & \alpha_{23}, & \cdots, & \alpha_{2n}, \\ 0, & 0, & \alpha_{33}, & \cdots, & \alpha_{3n}, \\ \hdotsfor{5} \\ 0, & 0, & \alpha_{n3}, & \cdots, & \alpha_{nn} \end{matrix}\right.\tag{6}\]
where of course we are using the \(\alpha\) in a new sense.

We can continue the argument in the same way. For our third transformation we use a substitution with the matrix
\[\begin{matrix} 1, & 0, & 0, & \cdots, & 0, \\ 0, & 1, & 0, & \cdots, & 0, \\ 0, & 0, & \tau_{33}, & \cdots, & \tau_{3n}, \\ \hdotsfor{5} \\ 0, & 0, & \tau_{n3}, & \cdots, & \tau_{nn} \end{matrix}\]
and easily find that the transformed substitution again has the same first two columns as in \Go{en-eq-29-6}{(6)}, while the entries outside the first two rows and the first two columns are calculated just as though we were transforming \NFolio{FR2}{10}a substitution of dimension \((n-2)\). In particular we can thus arrive at a transformed substitution with the following matrix
\[\begin{matrix} \mu_1, & \alpha_{12}, & \alpha_{13}, & \alpha_{14}, & \cdots, & \alpha_{1n}, \\ 0, & \mu_2, & \alpha_{23}, & \alpha_{24}, & \cdots, & \alpha_{2n}, \\ 0, & 0, & \mu_3, & \alpha_{34}, & \cdots, & \alpha_{3n}, \\ 0, & 0, & 0, & \alpha_{44}, & \cdots, & \alpha_{4n}, \\ \hdotsfor{6} \\ 0, & 0, & 0, & \alpha_{n4}, & \cdots, & \alpha_{nn}. \end{matrix}\]

If we transform successively by the substitutions \(T\), \(T'\), \(T''\), \(\cdots\), we can achieve the same result by a single transformation with \(\cdots\ T''\cdot T'\cdot T\). But if all of \(T\), \(T'\), \(T''\), \(\cdots\) are nonsingular, so is \(\cdots\ T''\cdot T'\cdot T\). By combining a certain set of \((n-1)\) transformations we arrive at the theorem: \emph{By means of a nonsingular substitution the given nonsingular substitution \(S\) can be transformed into a new form with the matrix}
\[\EqKey{en-eq-31-7}\left\{\begin{matrix} \mu_1, & \alpha_{12}, & \alpha_{13}, & \cdots, & \alpha_{1n}, \\ 0, & \mu_2, & \alpha_{23}, & \cdots, & \alpha_{2n}, \\ 0, & 0, & \mu_3, & \cdots, & \alpha_{3n}, \\ \hdotsfor{5} \\ 0, & 0, & 0, & \cdots, & \mu_n \end{matrix}\right.\tag{7}\]
\emph{where \(\mu_1\), \(\mu_2\), \(\cdots\), \(\mu_n\) are the multipliers of \(S\) in any order whatsoever, and where all the entries on one side of the diagonal are zeros.}

If some of the multipliers are equal, let us stipulate that equal multipliers shall always come immediately after one another on the diagonal of the matrix \Go{en-eq-31-7}{(7)}. If the multipliers are not all equal, a transformation can simplify the substitution still further. Transform by a substitution \(T\) of the following form
\[\EqKey{en-eq-32-8}\left\{\begin{gathered} \overline{z}_1=z_1,\quad \cdots,\quad \overline{z}_{i-1}=z_{i-1},\quad \overline{z}_i=z_i+\tau z_k,\\ \overline{z}_{i+1}=z_{i+1},\quad \cdots,\quad \overline{z}_n=z_n, \end{gathered}\right.\tag{8}\]
where \(k>i\). Thus only the \(i\)th variable is to change. The substitution \(T^{-1}\) inverse to \(T\) is
\[\left\{\begin{gathered} z_1=\overline{z}_1,\quad \cdots,\quad z_{i-1}=\overline{z}_{i-1},\quad z_i=\overline{z}_i-\tau\overline{z}_k,\\ z_{i+1}=\overline{z}_{i+1},\quad \cdots,\quad z_n=\overline{z}_n. \end{gathered}\right.\tag{9}\]
From these formulas we can easily write down directly the matrix of the transformed substitution \(T\cdot S\cdot T^{-1}\), where \(S\) stands for the substitution with matrix \Go{en-eq-31-7}{(7)}. We find that the only \NFolio{FR2}{11}entries that change from \Go{en-eq-31-7}{(7)} are those in the \(i\)th row from the \(k\)th to the last and those in the \(k\)th column from the first to the \(i\)th. The new entries are
\[\left\{\begin{matrix} \cdots, & \alpha_{1k}-\tau\alpha_{1i}, & \hdotsfor{3} \\ \cdots, & \alpha_{2k}-\tau\alpha_{2i}, & \hdotsfor{3} \\ \hdotsfor{5} \\ \cdots, & \alpha_{ik}-\tau(\mu_i-\mu_k), & \alpha_{i,k+1}+\tau\alpha_{k,k+1}, & \cdots, & \alpha_{in}+\tau\alpha_{kn}, \\ \hdotsfor{5} \end{matrix}\right..\tag{10}\]

Now if \(\mu_i\neq\mu_k\), we can calculate a finite value of the number \(\tau\), which we are still free to choose, from the equation
\[\alpha_{ik}-\tau(\mu_i-\mu_k)=0.\]
Transformation by the substitution \Go{en-eq-32-8}{(8)} gives our substitution \(S\) a new form in which the value 0 has taken the place of the old entry \(\alpha_{ik}\). All entries in rows after the \(i\)th and all entries in columns before the \(k\)th remain unchanged. Suppose now that the multipliers \(\mu_n\), \(\mu_{n-1}\), \(\cdots\), \(\mu_{l+1}\) are equal, while new values occur from \(\mu_l\) on. We can then carry out a succession of transformations that replace the entries \(\alpha_{l,l+1}\), \(\alpha_{l,l+2}\), \(\cdots\), \(\alpha_{l,n}\) of the \(l\)th row one by one by 0. Suppose further, say, that \(\mu_l=\mu_{l-1}=\mu_{l-2}=\cdots=\mu_{m+1}\), while another new value begins with \(\mu_m\). We can transform in the same way so as to replace first \(\alpha_{l-1,l+1}\), \(\cdots\), \(\alpha_{l-1,n}\), then \(\alpha_{l-2,l+1}\), \(\cdots\), \(\alpha_{l-2,n}\), etc., and finally \(\alpha_{m+1,l+1}\), \(\cdots\), \(\alpha_{m+1,n}\) by 0, that is, we have replaced the last \((n-l)\) entries of each of these rows by 0. But since \(\mu_m\) differs from all the multipliers that follow it, we can even transform the last \((n-m)\) entries of the \(m\)th row and of the preceding rows into zeros. Continuing in this way, we arrive at the normal form we set out to find for our substitution \(S\). Since all the substitutions \(T\) we have used in transforming it are nonsingular, we have the theorem: \emph{By transforming a nonsingular substitution \(S\) with a substitution that is likewise nonsingular we can bring it to a normal form with matrix} \Go{en-eq-31-7}{(7)} \emph{in which the multipliers \(\mu\) are arranged in any order that puts equal multipliers immediately after one another, and in which even above the diagonal every entry \(\alpha_{ik}\) vanishes whenever \(\mu_i\neq\mu_k\).} Thus the nonzero entries in the matrix \Go{en-eq-31-7}{(7)} fall into a staircase pattern.

Our result includes the following theorem as a special case: \emph{A nonsingular substitution \(S\) with all its (nonzero) multipliers \(\mu_1\), \(\mu_2\), \(\cdots\), \(\mu_n\) distinct can be transformed into the form}
\[\EqKey{en-eq-34-11}z_1'=\mu_1z_1,\quad z_2'=\mu_2z_2,\quad \cdots,\quad z_n'=\mu_nz_n\tag{11}\]
\emph{that is, into a ``multiplicative substitution.''}

\NFolio{FR2}{12}\Head{\SecKey{1.1-s4}\HeadMark{1.1-h35}{§ 4. Finite Groups of Linear Substitutions}§ 4. Finite Groups of Linear Substitutions.}
In \GoV{I}{en-f-FR1-268}{I, 268} we gave three characteristic tests for \(m\) elements to form a ``group'' of finite order \(m\). If in particular the elements are nonsingular substitutions \(S\) of dimension \(n\), the first test alone suffices. \emph{A system of \(m\) distinct nonsingular substitutions of dimension \(n\) forms a group \(\mathfrak{G}_{m}\) of order \(m\) if composing any two substitutions of the system always gives a substitution of the same system.} By \Go{en-f-FR2-3}{p. 3} linear substitutions always meet group test II, which concerns the associative law. But test III too is always met here. In fact, suppose for example that three substitutions \(S\), \(S'\) and \(S''\) of the system satisfy \(S\cdot S'=S\cdot S''\). On introducing the factor \(S^{-1}\), whether or not this inverse of \(S\) belongs to the system, we have by the associative law
\[S^{-1}\cdot(S\cdot S')=S^{-1}\cdot(S\cdot S''),\quad (S^{-1}\cdot S)\cdot S'=(S^{-1}\cdot S)\cdot S'',\quad S'=S''.\]

We now denote the substitutions of a given group \(\mathfrak{G}_{m}\) by \(S_0=1\), \(S_1\), \(S_2\), \(\cdots\), \(S_{m-1}\), taking \(S_0\) to be the identity substitution, which is sure to occur in \(\mathfrak{G}_{m}\). Moreover, by \GoV{I}{en-f-FR1-271}{I, 271}, along with each substitution its inverse always occurs in \(\mathfrak{G}_{m}\) too. If we transform all \(m\) substitutions of \(\mathfrak{G}_{m}\) at once by one and the same substitution \(T\), the \(m\) transformed substitutions form a group isomorphic to \(\mathfrak{G}_{m}\), which we denote by \(T\cdot\mathfrak{G}_{m}\cdot T^{-1}\) and may well think of simply as a new form of \(\mathfrak{G}_{m}\).

We now transform so as to bring a substitution \(S\) chosen at will from \(\mathfrak{G}_{m}\) into the normal form described at the end of \Go{en-1.1-s3}{§ 3}. Suppose that \(\cdots=\mu_{i-2}=\mu_{i-1}=\mu_i\), while new multipliers occur from \(\mu_{i+1}\) on. Then the substitution \(S\) has the form
\[\cdots,\quad z_{i-1}'=\mu z_{i-1}+\alpha z_i,\quad z_i'=\mu z_i,\quad \cdots\]
where for brevity we have written \(\mu\) for \(\mu_{i-1}=\mu_i\) and \(\alpha\) for \(\alpha_{i-1,i}\). Thus the \(\nu\)th power \(S^{\nu}\) of \(S\) will, as one easily shows by induction, contain the equations
\[z_{i-1}'=\mu^{\nu}z_{i-1}+\nu\mu^{\nu-1}\alpha z_i,\quad z_i'=\mu^{\nu}z_i.\]
Now by \GoV{I}{en-f-FR1-272}{I, 272} the period of \(S\) is a divisor of the order \(m\) of the group. Taking \(\nu\) to be the period, we have in the last equations
\[\mu^{\nu}=1,\quad \nu\mu^{\nu-1}\alpha=0.\]
Thus \(\alpha\) vanishes and \(\mu\) is an \(m\)th root of unity. If we include the \((i-2)\)th equation of \(S\) as well, then
\[z_{i-2}'=\mu z_{i-2}+\alpha z_{i-1}+\alpha'z_i,\quad z_{i-1}'=\mu z_{i-1},\quad z_i'=\mu z_i\]
\NFolio{FR2}{13}gives part of \(S\), where we have put \(\alpha\) and \(\alpha'\) for \(\alpha_{i-2,i-1}\) and \(\alpha_{i-2,i}\). Thus \(S^{\nu}\) contains the equations
\[\begin{gathered} z_{i-2}'=\mu^{\nu}z_{i-2}+\nu\mu^{\nu-1}\alpha z_{i-1}+\nu\mu^{\nu-1}\alpha'z_i,\\ z_{i-1}'=\mu^{\nu}z_{i-1},\quad z_i'=\mu^{\nu}z_i. \end{gathered}\]
Just as before we conclude that we must have \(\alpha=0\), \(\alpha'=0\). Continuing the argument in the same way, we reach the result: \emph{The only substitutions \(S\) that occur in a finite group \(\mathfrak{G}_{m}\) of linear substitutions are those that are ``multiplicative'' when brought to normal form,}
\[\EqKey{en-eq-38-1}z_1'=\mu_1z_1,\quad z_2'=\mu_2z_2,\quad \cdots,\quad z_n'=\mu_nz_n\tag{1}\]
\emph{and the multipliers are all \(m\)th roots of unity.}

Suppose \(\mathfrak{G}_{m}\) contains \(\lambda\) similarity substitutions in all, the identity substitution among them. Since by \Go{en-f-FR2-3}{p. 3} a similarity substitution commutes with every substitution, \emph{these \(\lambda\) similarity substitutions form a normal divisor \(\mathfrak{G}_{\lambda}\) of \(\mathfrak{G}_{m}\).} Each of the corresponding cosets consists of the \(\lambda\) substitutions of \(\mathfrak{G}_{m}\) similar to one of their number. \emph{Thus the group \(\mathfrak{G}_{m}\) reduces to the complementary group \(\overline{\mathfrak{G}}_{\frac{m}{\lambda}}\) of the normal divisor \(\mathfrak{G}_{\lambda}\) if in each case we make no distinction among the \(\lambda\) mutually similar substitutions of \(\mathfrak{G}_{m}\).} If \(\mu=e^{\frac{2i\pi}{m}\beta}\) is a multiplier occurring in \(\mathfrak{G}_{\lambda}\), its \(\lambda\)th power equals 1, so that \(\beta\lambda\) is a multiple \(km\) of \(m\). Thus
\[\mu=e^{\frac{2i\pi}{\lambda}k}\]
and since we have \(\lambda\) distinct multipliers of this kind, all the numbers \(k=0,\penalty300  1,\penalty300  2,\penalty300  \cdots,\penalty300  \lambda-1\) come into play. Thus the divisor \(\mathfrak{G}_{\lambda}\) is \emph{cyclic} and can be generated by the substitution
\[z_1'=e^{\frac{2i\pi}{\lambda}}z_1,\quad z_2'=e^{\frac{2i\pi}{\lambda}}z_2,\quad \cdots.\tag{2}\]

In the case \(n=1\) every substitution in \(\mathfrak{G}_{m}\) has the form
\[z'=e^{\frac{2i\pi}{m}k}z\tag{3}\]
and since we must have \(m\) distinct substitutions of this kind, all the numbers \(k=0,\penalty300  1,\penalty300  2,\penalty300  \cdots,\penalty300  m-1\) must come into play. Thus for each natural number \(m\) there is one and only one group \(\mathfrak{G}_{m}\), and it has a cyclic structure. These groups, then, are still very simple. They play only an incidental part in what follows.

\NFolio{FR2}{14}\Head{\SecKey{1.1-s5}\HeadMark{1.1-h41}{§ 5. Invariants of Finite Groups G\_m}§ 5. Invariants of Finite Groups \(\mathfrak{G}_{m}\).}
A \emph{form} \(f(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_n)\), that is, a homogeneous polynomial of degree at least one\Fn{We thus exclude forms of degree zero, that is, nonzero constants.} in the \(n\) independent variables \(z_1\), \(z_2\), \(\cdots\), \(z_n\), which the substitutions \(S_0=1\), \(S_1\), \(S_2\), \(\cdots\), \(S_{m-1}\) of a given group \(\mathfrak{G}_{m}\) carry into itself apart from constant factors, is called an \emph{``invariant'' of the group \(\mathfrak{G}_{m}\)}. If the \(m\) constant factors all equal 1, we call \(f\) an ``\emph{absolute}'' invariant, otherwise a ``\emph{relative}'' invariant. We denote the factors corresponding to the \(m\) substitutions \(S_0=1\), \(S_1\), \(S_2\), \(\cdots\), \(S_{m-1}\) by \(\sigma_0=1\), \(\sigma_1\), \(\sigma_2\), \(\cdots\), \(\sigma_{m-1}\) and call them, taken together, the ``\emph{system of factors}'' of the invariant \(f\). If \(S_b\cdot S_a=S_c\), then for the corresponding factors we have \(\sigma_b\cdot\sigma_a=\sigma_c\), a rule that extends at once to products of several factors. Since the factor 1 corresponds to the identity substitution, this easily gives us the theorem: \emph{For a substitution \(S\) the corresponding factor \(\sigma\) of an invariant \(f\) is a \(\nu\)th root of unity, where \(\nu\) is the period of \(S\).} Thus all the factors \(\sigma\) are \(m\)th roots of unity and as such are powers of the primitive root of unity \(\varepsilon=e^{\frac{2i\pi}{m}}\) of this degree.

We also have the following theorem: \emph{All the substitutions of \(\mathfrak{G}_{m}\) that give the factor 1 for an invariant \(f\) form a normal divisor \(\mathfrak{G}_{l}\) whose complementary group is cyclic.} Suppose the \(l\) substitutions \(T_0=1\), \(T_1\), \(T_2\), \(\cdots\), \(T_{l-1}\) make up the whole list of those giving the factor 1. Along with \(T_a\) and \(T_b\), \(T_b\cdot T_a\) too gives the factor 1, so that the \(l\) substitutions \(T\) form a divisor \(\mathfrak{G}_{l}\) of \(\mathfrak{G}_{m}\). Along with \(T\), \(S\cdot T\cdot S^{-1}\) too gives the factor 1 for any \(S\) taken from \(\mathfrak{G}_{m}\), so that \(\mathfrak{G}_{l}\) is a normal divisor. If \(S\) and \(S'\) are arbitrary substitutions of \(\mathfrak{G}_{m}\), the factor 1 belongs to \(S^{-1}\cdot S'^{-1}\cdot S\cdot S'\), so that \(\mathfrak{G}_{l}\) contains the commutator group of \(\mathfrak{G}_{m}\) as a divisor. Thus by \GoV{I}{en-f-FR1-290}{I, 290} the complementary group of \(\mathfrak{G}_{l}\) is commutative. We see its cyclic structure as follows. Put \(m\cdot l^{-1}=t\) and form the cosets of \(\mathfrak{G}_{l}\), namely \(\mathfrak{G}_{l}\), \(V_1\cdot\mathfrak{G}_{l}\), \(V_2\cdot\mathfrak{G}_{l}\), \(\cdots\), \(V_{t-1}\cdot\mathfrak{G}_{l}\). They correspond, as we can easily show, to \(t\) distinct factors, the full list for the invariant \(f\) in question,
\[\EqKey{en-eq-43-1}\sigma_0=1,\quad \sigma_1=\varepsilon^{k_1},\quad \sigma_2=\varepsilon^{k_2},\quad \cdots,\quad \sigma_{t-1}=\varepsilon^{k_{t-1}}.\tag{1}\]
Let us order the factors (and hence the cosets) so that the numbers \(k\), which we may take in the interval \(0<k<m\), follow one another in increasing order. Since inverse substitutions give reciprocal multipliers, along with each \(k\) we also have \((m-k)\). Multiplication of the factors \Go{en-eq-43-1}{(1)} reproduces these same factors, and in this way they give a representation of the complementary group \(\overline{\mathfrak{G}}_{t}\) of \(\mathfrak{G}_{l}\). Thus the \(t\) exponents \(k_0=0\), \(k_1\), \(k_2\), \(\cdots\), \(k_{t-1}\), taken \(\mkern-8mu\mon{m}\), are closed under addition and, since \NFolio{FR2}{15}\((m-k)\) occurs along with \(k\), under subtraction as well. In particular, then, the multiples \(k_1\), \(2k_1\), \(3k_1\), \(4k_1\), \(\cdots\) of the least positive exponent \(k_1\) must also occur. But if there were another exponent \(k\) between two consecutive multiples on this list, then by what we have just said there would also be one between 0 and \(k_1\), so that \(k_1\) would not be the least positive exponent. Thus the \(k\) are simply the multiples of \(k_1\), and the cyclic structure of \(\overline{\mathfrak{G}}_{t}\) is clear. The system of factors \Go{en-eq-43-1}{(1)} itself reads
\[\EqKey{en-eq-43-2}\sigma_0=1,\quad \sigma_1=\varepsilon^{l},\quad \sigma_2=\varepsilon^{2l},\quad \cdots,\quad \sigma_{t-1}=\varepsilon^{(t-1)l}.\tag{2}\]

If on the other hand \(\mathfrak{G}_{l}\) is any normal divisor of \(\mathfrak{G}_{m}\) with a cyclic complementary group \(\overline{\mathfrak{G}}_{\frac{m}{l}}=\overline{\mathfrak{G}}_{t}\), then by \GoV{I}{en-f-FR1-290}{I, 290} \(\mathfrak{G}_{l}\) contains the commutator group of \(\mathfrak{G}_{m}\). Let us then call the system of \(t\) roots of unity of degree \(t\), such as we have in \Go{en-eq-43-2}{(2)}, a ``\emph{theoretically possible system of factors}.'' We will take up below the question how far invariants actually occur for any such system of factors.

In keeping with the definition in \GoV{I}{en-f-FR1-129}{I, 129} we take the notion of a covariant in \(n\) variables as follows. We call a form \(K(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_n)\) a covariant of any given form \(f(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_n)\) if \(K\) is a homogeneous polynomial in the coefficients of \(f\) and if, on applying any nonsingular substitution\Fn{For the moment the group \(\mathfrak{G}_{m}\) does not enter the discussion.}, \(K\) goes over, apart from a factor that is an integral power of the determinant of the substitution, into the expression \(K'(z_1',\penalty300  z_2',\penalty300  \cdots,\penalty300  z_n')\) built up in the same way from the transformed \(z\) and the coefficients of the transformed form \(f'(z_1',\penalty300  z_2',\penalty300  \cdots,\penalty300  z_n')\). Now let \(f\) again be an invariant of our \(\mathfrak{G}_{m}\) and let us admit only substitutions \(S\) of \(\mathfrak{G}_{m}\) for the transformation. Then in every case the coefficients of the transformed form \(f'(z_1',\penalty300  z_2',\penalty300  \cdots,\penalty300  z_n')\) equal the original coefficients apart from a common factor \(\mu\). Thus when we take out a power of \(\mu\) common to all the terms of \(K'(z_1',\penalty300  z_2',\penalty300  \cdots,\penalty300  z_n')\) we again have the coefficients of \(K(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_n)\). \emph{By forming covariants of any invariant \(f\) of \(\mathfrak{G}_{m}\) already found we thus find new invariants of this group.}

\Head{\SecKey{1.1-s6}\HeadMark{1.1-h46}{§ 6. Existence and Representation of the Invariants of a Group G\_m}§ 6. Existence and Representation of the Invariants of a Group \(\mathfrak{G}_{m}\).}
To construct invariants for a given group \(\mathfrak{G}_{m}\) of linear substitutions of the \(n\) independent variables \(z_1\), \(z_2\), \(\cdots\), \(z_n\), form any linear form
\[\EqKey{en-eq-47-1}\varphi(z)=c_1z_1+c_2z_2+\cdots+c_nz_n\tag{1}\]
\NFolio{FR2}{16}and apply to the \(z\) the \(m\) substitutions \(S_0=1\), \(S_1\), \(S_2\), \(\cdots\), \(S_{m-1}\) of \(\mathfrak{G}_{m}\). Let \(S_i\) take \(z_1\), \(z_2\), \(\cdots\) into \(z_1^{(i)}\), \(z_2^{(i)}\), \(\cdots\), so that \(z_1^{(0)}\), \(z_2^{(0)}\), \(\cdots\) are simply \(z_1\), \(z_2\), \(\cdots\). By virtue of the substitutions \(S\) of \(\mathfrak{G}_{m}\) [cf. \Go{en-eq-9-1}{(1)}, \Go{en-f-FR2-2}{p. 2}], the \(m\) expressions
\[\EqKey{en-eq-47-2}\varphi(z^{(i)})=c_1z_1^{(i)}+c_2z_2^{(i)}+\cdots+c_nz_n^{(i)},\quad i=0, 1, 2, \cdots, m-1\tag{2}\]
are then just as many linear forms in \(z_1\), \(z_2\), \(\cdots\), and any substitution of the group \(\mathfrak{G}_{m}\) will merely permute these \(m\) forms among themselves. \emph{Their product is thus an invariant of \(\mathfrak{G}_{m}\), of degree \(m\) in the \(z\).}

This invariant is absolute. An extension of the method, however, can sometimes lead to relative invariants too. Let \(S\) be the generating substitution of a cyclic divisor \(\mathfrak{G}_{\nu}\) of order \(\nu\) of \(\mathfrak{G}_{m}\). By introducing suitable new coordinates \(\overline{z}_1\), \(\overline{z}_2\), \(\cdots\), \(\overline{z}_n\) we can then transform the substitution \(S\) into the form \Go{en-eq-34-11}{(11)} on \Go{en-f-FR2-11}{p. 11}, where the multipliers \(\mu\) are \(\nu\)th roots of unity. Take as our form \(\varphi(z)\) one of the \(n\) expressions for these new coordinates in terms of \(z_1\), \(z_2\), \(\cdots\), \(z_n\). This form \(\varphi(z)\) is a (relative) invariant of the divisor \(\mathfrak{G}_{\nu}\), and the \(m\) expressions \Go{en-eq-47-2}{(2)} fall into sets of \(\nu\) equal expressions, apart from constant factors. \emph{Thus in this case the product of the \(m\) forms} \Go{en-eq-47-2}{(2)} \emph{is the \(\nu\)th power of a form of degree \(m\nu^{-1}\) that is an invariant of \(\mathfrak{G}_{m}\).} Indeed, under the substitutions of \(\mathfrak{G}_{m}\) this form either remains unchanged or takes on a \(\nu\)th root of unity as a factor. A relative invariant can of course occur only if \(\mathfrak{G}_{m}\) has a normal divisor with a cyclic complementary group whose order divides \(\nu\).

At any rate, since we can choose the coefficients \(c\) in \Go{en-eq-47-1}{(1)} at will, we are now assured of \emph{the existence of infinitely many absolute invariants of the group \(\mathfrak{G}_{m}\)}. We can also construct new absolute invariants from invariants already found by forming polynomials in them homogeneous in \(z_1\), \(z_2\), \(\ldots\), \(z_n\). Here we have the important theorem: \emph{All the absolute invariants of the group \(\mathfrak{G}_{m}\) can be expressed as polynomials in a finite number of them.} We call this the ``theorem on the finiteness of the system of invariants'' of a group \(\mathfrak{G}_{m}\), by which of course we do not mean that \(\mathfrak{G}_{m}\) has only finitely many invariants altogether. \Sp{Hilbert} gave the first proof of the theorem in 1890\Fn{``Über die Theorie der algebraischen Formen,''\Qm{1} Math. Ann. vol. 36, p. 473 ff. Cf. also \Sp{Weber}, Lehrb. d. Algebr. (2nd ed.) vol. 2, p. 231 ff.}\Qt{1}{``On the theory of algebraic forms''}. Miss E. \Sp{Noether} found an elementary proof in 1915 that at the same time went deeper into the theorem\Fn{``Der Endlichkeitssatz der Invarianten endlicher Gruppen,''\Qm{2} Math. Ann. vol. 77, p. 89 ff.}\Qt{2}{``The finiteness theorem for the invariants of finite groups''}. This proof rests on the following argument.

\NFolio{FR2}{17}Let us take any absolute invariant of the group \(\mathfrak{G}_{m}\)
\[\EqKey{en-eq-50-3}f(z_1, z_2, \cdots, z_n)=\sum_{\alpha, \beta, \ldots}C_{\alpha, \beta, \ldots}z_1^{\alpha}z_2^{\beta}\cdots,\quad \alpha+\beta+\cdots=r\tag{3}\]
and denote its degree by \(r\). Let the substitution \(S_i\) of \(\mathfrak{G}_{m}\) take \(z_1\), \(z_2\), \(\cdots\), \(z_n\) into \(z_1^{(i)}\), \(z_2^{(i)}\), \(\cdots\), \(z_n^{(i)}\). If we apply the \((m-1)\) substitutions \(S_1\), \(S_2\), \(\cdots\), \(S_{m-1}\) to equation \Go{en-eq-50-3}{(3)}, add the results to equation \Go{en-eq-50-3}{(3)} and divide the sum by \(m\), we find for the invariant \(f\) the expression
\[f=\frac{1}{m}\sum_{\alpha, \beta, \ldots}C_{\alpha, \beta, \ldots}(z_1^{\alpha}z_2^{\beta}\cdots+z_1'^{\alpha}z_2'^{\beta}\cdots+z_1''^{\alpha}z_2''^{\beta}\cdots+\cdots).\tag{4}\]
The expression in parentheses on the right, taken by itself, remains unchanged under all substitutions of \(\mathfrak{G}_{m}\). If then we write
\[\EqKey{en-eq-50-5}J_{\alpha, \beta, \ldots}=z_1^{\alpha}z_2^{\beta}\cdots+z_1'^{\alpha}z_2'^{\beta}\cdots+z_1''^{\alpha}\cdot z_2''^{\beta}\cdots+\cdots\tag{5}\]
we have in this expression an absolute invariant of degree \(r\) and we can express \(f\) as a homogeneous linear function of such invariants \Go{en-eq-50-5}{(5)}
\[\EqKey{en-eq-50-6}f=\sum_{\alpha, \beta, \ldots}\frac{1}{m}C_{\alpha, \beta, \ldots}J_{\alpha, \beta, \ldots}\FnM{en5}.\tag{6}\]\FnT{en5}{We need not discuss the possibility that an expression \Go{en-eq-50-5}{(5)} might vanish identically. For since we assume that \(f\) does not vanish identically, the right side of \Go{en-eq-50-6}{(6)} certainly contains terms in which the \(J_{\alpha, \beta, \ldots}\) do not vanish identically.}Thus if we can prove the ``finiteness theorem'' for all the invariants \(J_{\alpha, \beta, \ldots}\), we will have proved it in full generality.

Now with \(n\) indeterminates \(u_1\), \(u_2\), \(\cdots\), \(u_n\) form the sum
\[u_1z_1+u_2z_2+\cdots+u_nz_n\]
which the \(m\) substitutions 1, \(S_1\), \(S_2\), \(\cdots\), \(S_{m-1}\) take into the \(m\) sums
\[\EqKey{en-eq-51-7}\left\{\begin{aligned} &u_1z_1+u_2z_2+\cdots+u_nz_n,\\ &u_1z_1'+u_2z_2'+\cdots+u_nz_n',\\ &u_1z_1''+u_2z_2''+\cdots+u_nz_n'',\\ \hdotsfor{2} \end{aligned}\right..\tag{7}\]
To expand the \(r\)th power sum \(p_r\) of the \(m\) quantities \Go{en-eq-51-7}{(7)}
\[p_r=(u_1z_1+u_2z_2+\cdots+u_nz_n)^{r}+(u_1z_1'+u_2z_2'+\cdots+u_nz_n')^{r}+\cdots,\tag{8}\]
apply the multinomial theorem \GoV{I}{en-eq-95-5}{(5)} in \GoV{I}{en-f-FR1-27}{I, 27} to each \(r\)th power on the right and each time collect like terms in the \(u\). This gives us for \(p_r\) the expression
\[\EqKey{en-eq-51-9}p_r=\sum_{\alpha, \beta, \ldots}\binom{r}{\alpha, \beta, \ldots}J_{\alpha, \beta, \ldots}u_1^{\alpha}u_2^{\beta}\cdots,\quad r=\alpha+\beta+\cdots\tag{9}\]
\NFolio{FR2}{18}where the sum extends over all decompositions of the number \(r\) into sums of nonnegative integers \(\alpha\), \(\beta\), \(\cdots\), the symbols in parentheses are the integral multinomial coefficients and the \(J_{\alpha, \beta, \ldots}\) are our invariants \Go{en-eq-50-5}{(5)}. In fact all the invariants \Go{en-eq-50-5}{(5)} of degree \(r\) that do not vanish identically occur as coefficients in the expansion \Go{en-eq-51-9}{(9)}.

Now the power sums \(p_{m+1}\), \(p_{m+2}\), \(\cdots\), being symmetric functions of the \(m\) quantities \Go{en-eq-51-7}{(7)}, are polynomials with rational numerical coefficients in the \(m\) elementary symmetric functions of these \(m\) quantities and hence by \GoV{I}{en-xq-103-13}{(13)} in \GoV{I}{en-f-FR1-103}{I, 103} also in the first \(m\) power sums \(p_1\), \(p_2\), \(\cdots\), \(p_m\) of the \(m\) quantities \Go{en-eq-51-7}{(7)}
\[p_r=G_r(p_1, p_2, \cdots, p_m),\quad r=m+1, m+2, \cdots.\tag{10}\]

This equation is an identity in the quantities \Go{en-eq-51-7}{(7)} and thus also in the \(z\) and \(u\). The expression on the right is therefore homogeneous of degree \(r\) in the \(u\) and, arranged in powers of the \(u\), gives
\[\EqKey{en-eq-53-11}p_r=\sum_{\alpha, \beta, \ldots}\Phi_{\alpha, \beta, \ldots}(J, J', \cdots)\cdot u_1^{\alpha}u_2^{\beta}\cdots,\quad \alpha+\beta+\cdots=r\tag{11}\]
where the coefficients \(\Phi\) are polynomials in the invariants \Go{en-eq-50-5}{(5)} of the first \(m\) degrees, of which there are only finitely many. Since this equation holds identically in the \(u\), comparison of \Go{en-eq-51-9}{(9)} and \Go{en-eq-53-11}{(11)} gives the equation
\[\EqKey{en-eq-53-12}\binom{r}{\alpha, \beta, \ldots}J_{\alpha, \beta, \ldots}=\Phi_{\alpha, \beta, \ldots}(J, J', \cdots).\tag{12}\]

This proves the finiteness theorem and takes it a step further in the following direction: \emph{Every absolute invariant \(f\) of the group \(\mathfrak{G}_{m}\) can be expressed as a polynomial in the finitely many invariants} \Go{en-eq-50-5}{(5)} \emph{of the first \(m\) degrees, and in particular only rational numerical coefficients occur in the expressions} \Go{en-eq-53-12}{(12)}\emph{.}

To express the relative invariants \(f(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_n)\) of \(\mathfrak{G}_{m}\) we must take as our starting point the second theorem of \Go{en-1.1-s5}{§ 5}, \Go{en-f-FR2-14}{p. 14}. Let \(f\) belong as an absolute invariant to the normal divisor \(\mathfrak{G}_{l}\) of index \(t=m\cdot l^{-1}\), and let \(\mathfrak{G}_{l}\), \(V_1\cdot\mathfrak{G}_{l}\), \(V_2\mathfrak{G}_{l}\), \(\cdots\) be the \(t\) corresponding cosets, to which the multipliers 1, \(\varepsilon^{l}\), \(\varepsilon^{2l}\), \(\cdots\) belong as on \Go{en-f-FR2-15}{p. 15}. If we again write \(f\) in the form \Go{en-eq-50-3}{(3)} and apply to this equation the \(m\) substitutions of \(\mathfrak{G}_{m}\), the left side remains unchanged under the \(l\) substitutions of \(\mathfrak{G}_{l}\), takes on the factor \(\varepsilon^{l}\) under the \(l\) substitutions of \(V_1\cdot\mathfrak{G}_{l}\), the factor \(\varepsilon^{2l}\) under those of \(V_2\cdot\mathfrak{G}_{l}\), etc. This gives us the expression
\[\EqKey{en-eq-55-13}f=\frac{1}{m}\sum_{\alpha, \beta, \ldots}C_{\alpha, \beta, \ldots}(j_{\alpha, \beta, \ldots}+\varepsilon^{-l}j_{\alpha, \beta, \ldots}'+\varepsilon^{-2l}j_{\alpha, \beta, \ldots}''+\cdots)\tag{13}\]
where \(j_{\alpha, \beta, \ldots}\) is the sum of the terms that arise from \(z_1^{\alpha}\cdot z_2^{\beta}\cdots\) under the substitutions of \(\mathfrak{G}_{l}\), and \(j_{\alpha, \beta, \ldots}'\), \(j_{\alpha, \beta, \ldots}''\), \(\cdots\) arise from \(j_{\alpha, \beta, \ldots}\) under \NFolio{FR2}{19}the substitutions \(V_1\), \(V_2\), \(\cdots\). Since \(\mathfrak{G}_{l}\) is a normal divisor of \(\mathfrak{G}_{m}\), we have the theorem: \emph{The \(j_{\alpha, \beta, \ldots}\), \(j_{\alpha, \beta, \ldots}'\), \(\cdots\) are absolute invariants of \(\mathfrak{G}_{l}\) and as such can be expressed as polynomials in a finite number of such invariants whose degrees are \(\leqq l\). In terms of the \(j_{\alpha, \beta, \ldots}\), \(j_{\alpha, \beta, \ldots}'\), \(j_{\alpha, \beta, \ldots}''\), \(\cdots\), all of which arise from the first of them under the substitutions 1, \(V_1\), \(V_2\), \(\cdots\), every relative invariant with the system of factors in question can be expressed in the form} \Go{en-eq-55-13}{(13)}\emph{.} On the other hand, starting from any absolute invariant \(j_{\alpha, \beta, \ldots}\) of \(\mathfrak{G}_{l}\), we can construct in the form
\[j_{\alpha, \beta, \ldots}+\varepsilon^{-l}j_{\alpha, \beta, \ldots}'+\varepsilon^{-2l}j_{\alpha, \beta, \ldots}''+\cdots\tag{14}\]
an expression that, provided it does not vanish identically, gives a relative invariant with the system of factors \(\varepsilon^{0}=1\), \(\varepsilon^{l}\), \(\varepsilon^{2l}\), \(\cdots\). We will see in the next section \emph{that for every theoretically possible system of factors we can form relative invariants in this way.}

\Head{\SecKey{1.1-s7}\HeadMark{1.1-h56}{§ 7. The Form Problem of a Finite Group G\_m}§ 7. The Form Problem of a Finite Group \(\mathfrak{G}_{m}\).}
From among the invariants \Go{en-eq-50-5}{(5)} on \Go{en-f-FR2-17}{p. 17} of \(\mathfrak{G}_{m}\) of degrees \(\leqq m\) let us imagine that we have chosen a system
\[\EqKey{en-eq-57-1}J, J', J'', \cdots, J^{(p-1)}\tag{1}\]
in such a way that we can express all the other invariants as polynomials in these invariants \Go{en-eq-57-1}{(1)}, but cannot express any one of the \(p\) invariants \Go{en-eq-57-1}{(1)} in this way in terms of the rest. If by means of the substitutions of \(\mathfrak{G}_{m}\) we express all the terms of each sum \Go{en-eq-50-5}{(5)} on \Go{en-f-FR2-17}{p. 17} in terms of the original \(z_1\), \(z_2\), \(\cdots\), \(z_n\), we get expressions for the \(J\) in \(z_1\), \(z_2\), \(\cdots\), \(z_n\) with coefficients in a field that arises from the rational field by adjoining the coefficients occurring in the substitutions. But it is quite possible that the coefficients in the expressions for the \(J\) already lie in a proper subfield of this field, perhaps even in the rational field itself.

If \(p>n\), the invariants \Go{en-eq-57-1}{(1)} satisfy \((p-n)\) algebraic relations
\[\EqKey{en-eq-58-2}\left\{\begin{aligned} \Psi_1(J, J', J'', \cdots, J^{(p-1)})&=0,\\ \Psi_2(J, J', J'', \cdots, J^{(p-1)})&=0,\\ \hdotsfor{2}, \end{aligned}\right.\tag{2}\]
which we can find by eliminating the \(n\) independent variables \(z_1\), \(z_2\), \(\cdots\), \(z_n\) from the expressions for the \(p\) absolute invariants in terms of them, and whose coefficients belong to the same field as the \NFolio{FR2}{20}coefficients of these expressions. For that matter, we suppose that we actually have these expressions before us in the form
\[\EqKey{en-eq-58-3}\left\{\begin{aligned} J&=\psi(z_1, z_2, \cdots, z_n),\\ J'&=\psi_1(z_1, z_2, \cdots, z_n),\\ \hdotsfor{2},\\ J^{(p-1)}&=\psi_{p-1}(z_1, z_2, \cdots, z_n) \end{aligned}\right.\tag{3}\]
where, then, the \(\psi\) are polynomials of degrees \(\leqq m\) in the \(z\).

This leads to the following ``form problem of the group \(\mathfrak{G}_{m}\),'' which \Sp{Klein}\Fn{Cf. the papers ``Über die Auflösung gewisser Gleichungen vom siebenten und achten Grade,''\Qm{3} Math. Ann., vol. 15 or Ges. math. Abh., vol. 2, p. 390 and ``Zur Theorie der allgemeinen Gleichungen sechsten und siebenten Grades,''\Qm{4} Math. Ann., vol. 28 or Ges. math. Abh., vol. 2, p. 439. See also \Sp{Klein}'s ``Vorlesungen über das Ikosaeder und die Auflösung der Gleichungen vom fünften Grade''\Qm{5} (Leipzig 1884), p. 126.}\Qt{3}{``On the solution of certain equations of the seventh and eighth degrees''}\Qt{4}{``On the theory of the general equations of the sixth and seventh degrees''}\Qt{5}{``Lectures on the Icosahedron and the Solution of Equations of the Fifth Degree''} posed and which lies at the very foundation of his work in algebra: \emph{Given in any way whatever \(p\) values of the invariants} \Go{en-eq-57-1}{(1)} \emph{satisfying the relations} \Go{en-eq-58-2}{(2)}\emph{, find by solving equations} \Go{en-eq-58-3}{(3)} \emph{all the corresponding systems of values \(z_1\), \(z_2\), \(\cdots\), \(z_n\).} Of course, once one system of values belongs to the given \(J\), \(J'\), \(\cdots\), \(J^{(p-1)}\), we have at once \(m\) such systems, namely those that arise from the first by the substitutions of \(\mathfrak{G}_{m}\). For the \(J\), \(J'\), \(\cdots\), \(J^{(p-1)}\) are invariant under these substitutions. If we think of the absolute invariants as variable, we can describe the problem as follows. To the number field \(\mathfrak{K}\) given by the coefficients in the expressions on the right of \Go{en-eq-58-3}{(3)} adjoin the complex variables \(J\), \(J'\), \(\cdots\), \(J^{(p-1)}\) subject to the relations \Go{en-eq-58-2}{(2)}. \emph{We are then to calculate \(z_1\), \(z_2\), \(\cdots\), \(z_n\) from} \Go{en-eq-58-3}{(3)} \emph{as algebraic functions over the field \((\mathfrak{K},\penalty300  J,\penalty300  J',\penalty300  \cdots,\penalty300  J^{(p-1)})\).}

To bring out the nature of this form problem, let us first turn it into an ordinary problem of solving an equation. As on \Go{en-f-FR2-17}{p. 17} we start with the linear form with coefficients \(u\) left undetermined for the moment,
\[\EqKey{en-eq-60-4}w=u_1z_1+u_2z_2+\cdots+u_nz_n.\tag{4}\]
Applying a substitution \(S\) of \(\mathfrak{G}_{m}\) given by \Go{en-eq-9-1}{(1)} on \Go{en-f-FR2-2}{p. 2} takes \(w\) into
\[w'=u_1z_1'+u_2z_2'+\cdots+u_nz_n'\]
or, on collecting terms in \(z_1\), \(z_2\), \(\cdots\), \(z_n\) again, into
\[w'=u_1'z_1+u_2'z_2+\cdots+u_n'z_n\]
\NFolio{FR2}{21}where \(u_1'\), \(u_2'\), \(\cdots\), \(u_n'\) are expressed in terms of \(u_1\), \(u_2\), \(\cdots\), \(u_n\) by the ``transposed substitution'' \(\overline{S}\) belonging to \(S\)
\[\left\{\begin{aligned} u_1'&=\alpha_{11}u_1+\alpha_{21}u_2+\cdots+\alpha_{n1}u_n,\\ u_2'&=\alpha_{12}u_1+\alpha_{22}u_2+\cdots+\alpha_{n2}u_n,\\ \hdotsfor{2}\\ u_n'&=\alpha_{1n}u_1+\alpha_{2n}u_2+\cdots+\alpha_{nn}u_n \end{aligned}\right..\tag{5}\]
Now we take it for granted from the outset that no two substitutions of \(\mathfrak{G}_{m}\), and hence no two of the transposed substitutions either, are identical. Thus when the substitutions \(S_0=1\), \(S_1\), \(S_2\), \(\cdots\) take the form \Go{en-eq-60-4}{(4)} into the \(m\) forms
\[\EqKey{en-eq-60-6}\left\{\begin{aligned} w&=u_1z_1+u_2z_2+\cdots+u_nz_n,\\ w'&=u_1'z_1+u_2'z_2+\cdots+u_n'z_n,\\ \hdotsfor{2}\\ w^{(m-1)}&=u_1^{(m-1)}z_1+\cdots+u_n^{(m-1)}z_n \end{aligned}\right.\tag{6}\]
the difference of any two of these \(m\) forms will have at least one coefficient that does not vanish identically in the \(u\). By the theorem in \GoV{I}{en-f-FR1-96}{I, 96} we can therefore put for the \(u\) a system of \(n\) integers so chosen that no two of the \(m\) forms \Go{en-eq-60-6}{(6)} in the \(z\) become identical.

From the \(m\) forms thus found, all distinct, we construct with the aid of a variable \(Z\) the polynomial of degree \(m\) in \(Z\)
\[\mathfrak{G}(Z)=(Z-w)(Z-w')(Z-w'')\cdots(Z-w^{(m-1)})\tag{7}\]
which, expanded and set equal to 0, gives the equation of degree \(m\) with solutions \(w\), \(w'\), \(w''\), \(\cdots\)
\[\EqKey{en-eq-61-8}\mathfrak{G}(Z)=Z^{m}+C_1Z^{m-1}+C_2Z^{m-2}+\cdots+C_m=0.\tag{8}\]

The substitutions of \(\mathfrak{G}_{m}\) permute the \(m\) forms \Go{en-eq-60-6}{(6)} among themselves, so that their symmetric functions, and hence the coefficients of equation \Go{en-eq-61-8}{(8)}, are absolute invariants and as such can be expressed as polynomials in the \(p\) invariants \Go{en-eq-57-1}{(1)}. The coefficients of the linear forms \Go{en-eq-60-6}{(6)} belong to the number field that arises from the rational field by adjoining the coefficients of the substitutions. Thus the coefficients in the expressions for \(C_1\), \(C_2\), \(\cdots\) in terms of \(J\), \(J'\), \(\cdots\) will also belong to this field, though they may already lie in a proper subfield of it. We denote the field given by the coefficients in question by \(\mathfrak{K}'\) and must accordingly take
\[\EqKey{en-eq-62-9}(\mathfrak{K}', J, J', \cdots, J^{(p-1)})\tag{9}\]
as the base field for equation \Go{en-eq-61-8}{(8)}.

We have the theorem: \emph{Equation} \Go{en-eq-61-8}{(8)} \emph{is irreducible in the function field} \Go{en-eq-62-9}{(9)} \emph{and remains irreducible even if we adjoin to the field} \Go{en-eq-62-9}{(9)} \NFolio{FR2}{22}\emph{any ``numerical'' irrationalities whatever.} For if the theorem failed, we could give an equation
\[\EqKey{en-eq-63-10}g(Z)=D_0Z^{l}+D_1Z^{l-1}+\cdots+D_l=0\tag{10}\]
of degree \(l<m\) whose coefficients are some absolute invariants of \(\mathfrak{G}_{m}\) and which the form \(w\) in the \(n\) independent variables \(z_1\), \(z_2\), \(\cdots\), \(z_n\) would satisfy. Expressing the \(D\) in terms of \(z_1\), \(z_2\), \(\cdots\), \(z_n\) and putting \(w\) for \(Z\) would lead to an identity in the \(z\). Thus it would still hold if we put for \(z_1\), \(z_2\), \(\cdots\), \(z_n\) any of the \(m\) systems \(z_1'\), \(z_2'\), \(\cdots\), or \(z_1''\), \(z_2''\), \(\cdots\), or \(\cdots\). The coefficients \(D\) would remain unchanged, while \(w\) would go over into \(w'\), \(w''\), \(\cdots\). Thus the \(m\) ``distinct'' forms \(w\), \(w'\), \(w''\), \(\cdots\) would all have to satisfy equation \Go{en-eq-63-10}{(10)}, that is, we should have \(l\geqq m\). This proves the irreducibility theorem.

As in \Go{en-eq-47-1}{(1)} on \Go{en-f-FR2-15}{p. 15}, let \(\varphi\) stand for any linear form, say with rational coefficients. Let the substitutions of \(\mathfrak{G}_{m}\) take \(\varphi\) into \(\varphi\), \(\varphi'\), \(\cdots\), \(\varphi^{(m-1)}\), so that the coefficients of the substitutions too now enter into the coefficients of these linear forms. Following the procedure we have described repeatedly in \GoV{I}{en-f-FR1-362}{I, 362} ff., write
\[\EqKey{en-eq-64-11}\frac{\mathfrak{G}(Z)}{Z-w}\varphi+\frac{\mathfrak{G}(Z)}{Z-w'}\varphi'+\cdots+\frac{\mathfrak{G}(Z)}{Z-w^{(m-1)}}\varphi^{(m-1)}=H(Z).\tag{11}\]
Then \(H(Z)\) is a function of degree \((m-1)\) whose coefficients are absolute invariants and as such polynomials in \(J\), \(J'\), \(\cdots\). Thus these coefficients belong to the function field \Go{en-eq-62-9}{(9)}, to which at most we may still need to adjoin some numerical irrationalities. These, however, belong to the field of the coefficients of the substitutions. In particular, if we put \(Z=w\) in \Go{en-eq-64-11}{(11)}, we find
\[\varphi=\frac{H(w)}{\mathfrak{G}'(w)}\tag{12}\]
so that we can express the form \(\varphi\) rationally in terms of a first solution \(w\) of equation \Go{en-eq-61-8}{(8)}. For \(\varphi\) we can choose in particular a single variable \(z_i\). We thus reach the result: \emph{Each of the variables \(z_1\), \(z_2\), \(\cdots\), \(z_n\), and hence each of the forms} \Go{en-eq-60-6}{(6)} \emph{and indeed every rational function of the \(z\), is known rationally once we adjoin a single solution \(w\) of equation} \Go{en-eq-61-8}{(8)}\emph{, chosen at will, to the function field} \Go{en-eq-62-9}{(9)}\emph{.} To be sure, we must still adjoin \emph{numerical} irrationalities if need be. To calculate the \(z\) individually and the forms \Go{en-eq-60-6}{(6)}, it suffices in any case to adjoin the coefficients of the substitutions.

Using the principles developed in \GoV{I}{en-f-FR1-368}{I, 368}, we conclude from this discussion that \emph{equation} \Go{en-eq-61-8}{(8)}\emph{, irreducible in the field} \Go{en-eq-62-9}{(9)}\emph{, is a ``normal equation'' with a Galois group isomorphic to our group of substitutions \(\mathfrak{G}_{m}\).} For in fact, after the necessary \NFolio{FR2}{23}numerical adjunctions, the field we get by adjoining one solution of equation \Go{en-eq-61-8}{(8)} to \Go{en-eq-62-9}{(9)} is already the Galois splitting field of that equation. But the \(m\) transformations of this field into itself that take, say, \(w\) in turn into \(w\), \(w'\), \(w''\), \(\cdots\) are given by precisely our \(m\) substitutions of \(\mathfrak{G}_{m}\).

Let us take \(\mathfrak{G}_{m}\) in its proper guise as the Galois group of \Go{en-eq-61-8}{(8)}, that is, as a permutation group of the \(w\), \(w'\), \(\cdots\), and apply the principles developed in \GoV{I}{en-f-FR1-378}{I, 378}. Then, for example, for any normal divisor \(\mathfrak{G}_{l}\) with cyclic complementary group \(\overline{\mathfrak{G}}_{t}\) we can form a function of the \(w\), \(w'\), \(\cdots\) and hence of \(z_1\), \(z_2\), \(\cdots\) that is invariant under \(\mathfrak{G}_{l}\) and belongs in the strict sense to \(\mathfrak{G}_{l}\), that is, under the whole of \(\mathfrak{G}_{m}\) it goes over into \(t\) functions all distinct. From this we see without difficulty that \emph{relative invariants of our group \(\mathfrak{G}_{m}\) exist for every theoretically possible system of factors} (cf. \Go{en-f-FR2-19}{p. 19}).

Later we will work out these general ideas in detail by means of some important and fruitful examples. For the present let us add here only the following general remarks on the significance of form problems. In the argument we have just finished we turned the form problem of the substitution group \(\mathfrak{G}_{m}\) into the problem of solving equation \Go{en-eq-61-8}{(8)} with a Galois group isomorphic to \(\mathfrak{G}_{m}\). Conversely, we can try to replace the solution of an equation by an equivalent form problem for a group \(\mathfrak{G}_{m}\) of substitutions isomorphic to the Galois group of the equation.

In this connection let us first mention that we can interpret the solution of the ``general'' equation of degree \(n\) (cf. \GoV{I}{en-f-FR1-389}{I, 389})
\[\EqKey{en-eq-68-13}z^{n}+a_1z^{n-1}+a_2z^{n-2}+\cdots+a_n=0\tag{13}\]
directly as a form problem of dimension \(n\), where of course the ``dimension of the form problem'' is that of the substitutions. If we write the permutations of the symmetric group of the \(n\) solutions \(z_1\), \(z_2\), \(\cdots\), \(z_n\) in the form
\[z_1'=z_{i_1},\quad z_2'=z_{i_2},\quad \cdots,\quad z_n'=z_{i_n}\]
where \(i_1\), \(i_2\), \(\cdots\), \(i_n\) are the \(n\) indices 1, 2, \(\cdots\), \(n\) in any order, our \(\mathfrak{G}_{n!}\) takes the form of a group of substitutions. In the \(n\) elementary symmetric functions of \(z_1\), \(z_2\), \(\cdots\), \(z_n\), which equal \(-a_1\), \(a_2\), \(-a_3\), \(\cdots\), we have a system of independent invariants in terms of which we can express all the invariants of this group (that is, all symmetric polynomials in the \(n\) roots \(z_1\), \(z_2\), \(\cdots\), \(z_n\)) as polynomials. To give equation \Go{en-eq-68-13}{(13)}, then, amounts to specifying the \(n\) values of these invariants. We see that the corresponding form problem asks us directly to find the roots of the equation.

If we can reduce the solution of an equation to several different form problems, we must give preference to the one of lowest dimension \NFolio{FR2}{24}\(n\). On this view the simplest equations are those that reduce to \emph{one-dimensional form problems} or to problems with a \emph{unary} group. By \Go{en-f-FR2-13}{p. 13} we have for each number \(m\) one and only one unary group \(\mathfrak{G}_{m}\), consisting of the \(m\) substitutions
\[z'=e^{\frac{2i\pi}{m}k}z,\quad k=0, 1, 2, \cdots, m-1.\]
Every power of the one variable \(z\) is a relative invariant. An absolute invariant is \(z^{m}\), and every absolute invariant can be expressed as a power of \(z^{m}\). The form problem asks us to find \(z\) given the value of \(z^{m}=c\). \emph{Thus the one-dimensional form problems come down simply to the problem of solving the pure equations \(z^{m}=c\).} Next in line are the form problems of finite groups of binary substitutions, to which we now turn.

\selectlanguage{english}\frenchspacing
\UnitStart{1.2}{PART ONE, CHAPTER 2}{1.2. Polyhedral Groups}
\Source{Braunschweig: Vieweg, 1926, pp.~24--51}
\PaperTitle{Chapter Two.\NL Polyhedral Groups\Fn{For fuller proofs and further developments the following account often refers to the publications of F. \Sp{Klein} and those of the \Sp{author}. The works in question are the following. \Sp{Klein}, ``Vorlesungen über das Ikosaeder und die Auflösung der Gleichungen vom fünften Grade'' (Leipzig 1884), cited as ``Ikos.''; \Sp{Klein} and \Sp{Fricke}, ``Vorlesungen über die Theorie der elliptischen Modulfunktionen''\Qm{6}, 2 vols. (Leipzig 1890 and 1892), cited as ``Modulfunkt.''; \Sp{Fricke} and \Sp{Klein}, ``Vorlesungen über die Theorie der automorphen Funktionen''\Qm{7}, 2 vols. (Leipzig 1897 and 1912), cited as ``Autom. Funkt.''; \Sp{Fricke}, ``Die elliptischen Funktionen und ihre Anwendungen''\Qm{8}, 2 vols. so far (Leipzig 1916 and 1922), cited as ``Ellipt. Funkt.''; \Sp{Klein}, ``Gesammelte mathematische Abhandlungen'', 3 vols. (Berlin 1921, 1922 and 1923), cited as ``Ges. Abh.'', always giving the volume and page. The last work gives the dates when \Sp{Klein}'s papers were written.}\Qt{6}{``Lectures on the Theory of Elliptic Modular Functions''}\Qt{7}{``Lectures on the Theory of Automorphic Functions''}\Qt{8}{``The Elliptic Functions and Their Applications''}.}
\Head{\SecKey{1.2-s1}\HeadMark{1.2-h70}{§ 1. Classification of the Linear Substitutions of One Variable}§ 1. Classification of the Linear Substitutions of One Variable.}
From now on we will write the nonsingular binary substitutions in the form
\[\EqKey{en-eq-71-1}z_1'=\alpha z_1+\beta z_2,\quad z_2'=\gamma z_1+\delta z_2.\tag{1}\]
Suppose a given group \(\mathfrak{G}_{m}\) of such substitutions contains \(\lambda\) similarity substitutions, which by \Go{en-f-FR2-13}{p. 13} form a normal divisor \(\mathfrak{G}_{\lambda}\). The group \(\mathfrak{G}_{m}\) reduces to the corresponding complementary group \(\overline{\mathfrak{G}}_{\frac{m}{\lambda}}\) if each time we count the \(\lambda\) similar substitutions as one. We can put this view into practice very simply \NFolio{FR2}{25}by passing from the two ``\emph{homogeneous variables}'' \(z_1\), \(z_2\) to their quotient \(z=z_1:z_2\) and replacing the homogeneous binary substitution \Go{en-eq-71-1}{(1)} by the fractional linear substitution of the one variable \(z\)
\[\EqKey{en-eq-71-2}z'=\frac{\alpha z+\beta}{\gamma z+\delta}.\tag{2}\]
We also say that here we have put the substitution \Go{en-eq-71-1}{(1)} into ``\emph{inhomogeneous form}.'' In fact we can multiply the four coefficients in \Go{en-eq-71-2}{(2)} by any common factor other than 0 without making any essential change in the ``inhomogeneous substitution'' \Go{en-eq-71-2}{(2)} itself. Thus the same substitution \Go{en-eq-71-2}{(2)} corresponds to all substitutions similar to one another.

We remove the indeterminacy of the coefficients of an individual substitution \Go{en-eq-71-2}{(2)} at least in part by requiring
\[\EqKey{en-eq-72-3}\alpha\delta-\beta\gamma=1\tag{3}\]
and in this way, as we say, writing the substitution \Go{en-eq-71-2}{(2)} in ``\emph{unimodular}'' form. But even then we can still change the signs of all the coefficients at once without making any essential change in the substitution.

Apart from the determinant \Go{en-eq-72-3}{(3)} of the substitution, which has the constant value 1, the unimodular substitution \Go{en-eq-71-2}{(2)} now has only \emph{one rational invariant} (cf. \Go{en-f-FR2-7}{p. 7}), which we will henceforth denote by \(j\) and which is given by
\[j=\alpha+\delta.\tag{4}\]
The characteristic equation \Go{en-eq-22-3}{(3)} on \Go{en-f-FR2-5}{p. 5} takes the form
\[\mu^{2}-j\mu+1=0\tag{5}\]
and gives for the two multipliers the mutually reciprocal values
\[\EqKey{en-eq-73-6}\mu=\frac{1}{2}(j\pm\sqrt{j^{2}-4}).\tag{6}\]

If we represent the complex values of \(z\) and \(z'\) in the same plane, each substitution \Go{en-eq-71-2}{(2)} maps this plane onto itself in a one-to-one correspondence preserving angles. Here there are \emph{two} points that correspond to themselves, or ``\emph{poles}'' (``fixed points'') of the substitution (cf. \Go{en-f-FR2-5}{p. 5}), given by the solutions of the quadratic equation
\[\gamma z^{2}+(\delta-\alpha)z-\beta=0.\tag{7}\]
For \(\gamma\neq 0\) the poles lie at the finite points
\[\EqKey{en-eq-74-8}z=\frac{1}{2\gamma}(\alpha-\delta\pm\sqrt{j^{2}-4})\tag{8}\]
for \(\gamma=0\), \(\alpha\neq\delta\) only one pole is finite, namely at
\[z=\frac{\beta}{\delta-\alpha},\tag{9}\]
\NFolio{FR2}{26}while the other lies at the point \(z=\infty\), and finally for \(\gamma=0\), \(\alpha=\delta\), \(\beta\neq 0\) both poles coincide at the point \(z=\infty\).

\Sp{Klein}\Fn{Cf. ``Ges. Abh.'' III, 25 and 661 and, for example, ``Autom. Funkt.'' I, 7 ff.} has given a classification of the substitutions \Go{en-eq-71-2}{(2)} whose usefulness will become clear as we go on. We call the unimodular substitution ``\emph{loxodromic}'' if its invariant \(j\) is not real. The substitutions with real invariants, on the other hand, fall into the three classes of ``\emph{elliptic},'' ``\emph{parabolic}'' and ``\emph{hyperbolic substitutions}'' according as the real invariant \(j\) satisfies \(|j|<2\), \(|j|=2\) or \(|j|>2\). The identity substitution, for which \(|j|=2\) and of course \(j\) is real, shall, however, stand by itself, that is, we will by no means count it among the parabolic substitutions. From the above, and in particular from equation \Go{en-eq-74-8}{(8)}, it follows that \emph{a parabolic substitution has coincident poles, while for a substitution of any of the other three kinds the two poles are distinct.}

For the substitutions \Go{en-eq-71-2}{(2)} we resume the symbolic notation \(S\), \(T\), \(\cdots\) and specify an individual substitution simply by giving its coefficients, say in the form \(S=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\). By \Go{en-eq-73-6}{(6)}, apart from the identity substitution, only a parabolic substitution has its two multipliers equal. For any substitution of the other kinds they are distinct and reciprocal to one another. The theorem on normal forms of substitutions on \Go{en-f-FR2-11}{p. 11} gives us the result: \emph{By transformation with a substitution \(T\) we can bring any of our unimodular substitutions} \Go{en-eq-71-2}{(2)} \emph{into the first or the second of the following forms}
\[\EqKey{en-eq-76-10}S=\begin{pmatrix} 1, & \beta \\ 0, & 1 \end{pmatrix},\quad S=\begin{pmatrix} \mu, & 0 \\ 0, & \mu^{-1} \end{pmatrix}\tag{10}\]
\emph{according as it is parabolic or not.} The two poles of a parabolic substitution \Go{en-eq-76-10}{(10)} coincide at the point \(z=\infty\). Those of a nonparabolic substitution \Go{en-eq-76-10}{(10)} lie at \(z=0\) and \(z=\infty\).

\Head{\SecKey{1.2-s2}\HeadMark{1.2-h77}{§ 2. Picturing the Linear Substitutions of One Variable}§ 2. Picturing the Linear Substitutions of One Variable.}
The mapping of the \(z\)-plane onto itself given by a linear substitution \(S\) has the distinctive property \emph{that it always takes circles of the \(z\)-plane into circles again.} Here we must \emph{count the straight lines of the \(z\)-plane among the circles}, namely as circles of radius \(\infty\). For this reason we also call the conformal mapping in question a ``\emph{circular transformation}'' \NFolio{FR2}{27}\Fn{Cf. \Sp{Möbius}, ``Die Theorie der Kreisverwandtschaft in rein geometrischer Darstellung''\Qm{9}, Abh. der Leipz. Ges. der Wiss., vol. 2 (1855) or \Sp{Möbius}, Ges. Werke, vol. 2. Cf. also ``Modulfunkt.'' I, 82 and ``Ellipt. Funkt.'' I, 66.}\Qt{9}{``The Theory of Circular Transformation in a Purely Geometrical Exposition''}. We can verify this directly for the two substitutions\Fn{In the calculations that follow we do not keep throughout to the unimodular form of the substitutions.} just found under \Go{en-eq-76-10}{(10)}
\[\EqKey{en-eq-78-1}z'=z+\beta,\quad z'=\mu^{2}z\tag{1}\]
Writing the coefficient \(\mu^{2}\) in the polar form \(re^{\vartheta i}\), we can compose the second of these from the two substitutions
\[\EqKey{en-eq-78-2}z'=e^{\vartheta i}z,\quad z'=rz.\tag{2}\]
A \emph{translation} of the \(z\)-plane that moves the origin to the point \(\beta\) gives the mapping effected by the parabolic substitution \Go{en-eq-78-1}{(1)}. The first substitution \Go{en-eq-78-2}{(2)} means a \emph{rotation} of the \(z\)-plane about the origin and the second a \emph{similarity transformation}. We see at once that all three transformations are circular transformations. Thus the same is true of any \emph{integral} linear substitution we can compose from them
\[z'=\alpha z+\beta.\tag{3}\]

We can rewrite any substitution \Go{en-eq-71-2}{(2)} on \Go{en-f-FR2-25}{p. 25} with \(\gamma\neq 0\), again in unimodular form to begin with, as
\[z'=\frac{-1}{\gamma^{2}z+\gamma\delta}+\frac{\alpha}{\gamma}\]
and so can compose it from the following four substitutions
\[z'=\gamma^{2}z,\quad z'=z+\gamma\delta,\quad z'=\frac{-1}{z},\quad z'=z+\frac{\alpha}{\gamma}.\]
Three of these are integral substitutions. The third gives, if we write \(z=x+iy\) for the rectangular coordinates \(x\), \(y\),
\[x'=\frac{-x}{x^{2}+y^{2}},\quad y'=\frac{y}{x^{2}+y^{2}}\tag{4}\]
from which we easily see that this substitution is a circular transformation.

\Sp{Klein}\Fn{Cf. ``Modulfunkt.'' I, 165 ff.} pictures a substitution \(S\) by a continuous deformation of the \(z\)-plane into itself. We will do this here for the nonloxodromic substitutions, the only ones we will have to consider from now on. Thus we need consider only real invariants \(j=\alpha+\delta\). First let the substitution \(S\) be in the normal form \Go{en-eq-76-10}{(10)} \NFolio{FR2}{28}on \Go{en-f-FR2-26}{p. 26}. If \(|j|<2\) and hence \(S\) is elliptic, \(\mu\) is a complex number of absolute value 1. Write
\[\mu=\frac{1}{2}(j+\sqrt{j^{2}-4})=\cos\frac{\vartheta}{2}+i\sin\frac{\vartheta}{2}=e^{\frac{1}{2}\vartheta i}\tag{5}\]
and we come to the first substitution \Go{en-eq-78-2}{(2)}. We picture \(S\) simply by a rotation of the \(z\)-plane about the origin through the angle \(\vartheta\). The concentric circles about the origin along which the individual points of the \(z\)-plane run are called the ``\emph{path curves}'' of \(S\), and the straight lines through the origin perpendicular to them are called its ``\emph{level lines}.'' If \(|j|>2\) and hence \(S\) is hyperbolic, \(\mu\) is real and \(\mu^{2}=r\) positive, and we come to the second substitution \Go{en-eq-78-2}{(2)}. In keeping with the similarity transformation we picture it by a continuous stretching \((r>1)\) or shrinking \((r<1)\) of the \(z\)-plane, in which each point \(z\) runs along the straight line through the origin toward the point \(z'=rz\). The straight lines radiating from the origin are now the ``\emph{path curves}'' and the concentric circles about the origin that cut them at right angles are the ``\emph{level lines}.'' If \(|j|=2\), we have the parabolic substitution \Go{en-eq-78-1}{(1)}. We picture it by the translation of the \(z\)-plane that takes the origin to the point \(z=\beta\). The ``\emph{path curves}'' are now the straight lines running in the direction of the translation, the ``\emph{level lines}'' the straight lines perpendicular to them.

\Figs{\OneFig{FR2_028.1}{1}}
By transformation with a suitably chosen substitution \(T\) we can bring any substitution \(S\) with real invariant \(j\) into one \NFolio{FR2}{29}of the three normal forms just discussed. Take the motion of the \(z\)-plane into itself belonging to this normal form and map it by the circular transformation \(T^{-1}\). This gives us our picture of the substitution \(S\). In the case \(|j|\neq 2\), \(T^{-1}\) moves the poles that just now lay at \(z=0\) and \(z=\infty\) to the two positions \(z_1\), \(z_2\) given by \Go{en-eq-74-8}{(8)} on \Go{en-f-FR2-25}{p. 25}. \emph{The family of circles through the poles \(z_1\), \(z_2\) and the corresponding orthogonal family of circles then give us the path curves and the level lines.} \Go{en-fig-FR2_028.1}{Fig. 1} pictures the case of a hyperbolic substitution, where the circles marked with arrows are the path curves. In the elliptic case they are the level lines, while the other family of circles gives the path curves. We may picture a parabolic substitution \((|j|=2)\) by taking the limiting case of \Go{en-fig-FR2_028.1}{Fig. 1} in which \(z_1\) and \(z_2\) coincide. \emph{If the pole \(z_0\) of the parabolic substitution \(S\) is finite, the path curves are given by a certain family of circles tangent to one another at the point \(z_0\), the level lines by the corresponding orthogonal family of circles.}

\Head{\SecKey{1.2-s3}\HeadMark{1.2-h83}{§ 3. Projection of the z-Plane onto a Sphere}§ 3. Projection of the \(z\)-Plane onto a Sphere.}
Besides the \(z\)-plane we will use the surface of a sphere to represent the values of the complex variable \(z=x+iy\). We think of the \(z\)-plane as horizontal and place a sphere of radius 1 about its origin. Introduce rectangular coordinates \(\xi\), \(\eta\), \(\zeta\) in space so that the \(z\)-plane becomes the \(\xi\), \(\eta\)-plane and in it the positive real \(z\)-axis gives the positive \(\xi\)-axis. Let the positive \(\zeta\)-axis point upward.

We now project the \(z\)-plane \emph{stereographically} onto the sphere as \Go{en-fig-FR2_029.2}{Fig. 2} shows in any diametral plane of the sphere through the \(\zeta\)-axis, hence in a plane we think of as vertical. Thus the center of projection is to be the lowest point of the sphere. Let a point \(P\) of the plane go over into the point \(P'\) of the sphere. In particular the point \(z=0\) goes over into the highest point of the sphere and the point \(\infty\) into the lowest. If \(P\) is the point representing \(z=x+iy\) and \(P'\) has coordinates \(\xi\), \(\eta\), \(\zeta\), we have in the first place
\[\EqKey{en-eq-85-1}\xi^{2}+\eta^{2}+\zeta^{2}=1\tag{1}\]
and we calculate \(\xi\), \(\eta\), \(\zeta\) from \(x\), \(y\) by the equations
\[\xi=\frac{2x}{1+x^{2}+y^{2}},\quad \eta=\frac{2y}{1+x^{2}+y^{2}},\quad \zeta=\frac{1-x^{2}-y^{2}}{1+x^{2}+y^{2}}\tag{2}\]
\NFolio{FR2}{30}while conversely we have
\[\EqKey{en-eq-85-3}x=\frac{\xi}{1+\zeta},\quad y=\frac{\eta}{1+\zeta},\quad z=x+iy=\frac{\xi+i\eta}{1+\zeta}\tag{3}\]
(cf. \Go{en-fig-FR2_029.2}{Fig. 2}).

\Figs{\OneFig{FR2_029.2}{2}}
We have the theorem: \emph{Stereographic projection maps the \(z\)-plane onto the sphere preserving angles, and the circles of the plane (including the straight lines) give the circles of the sphere.} To prove this, draw the tangent plane to the sphere at \(P'\). It cuts the plane of \Go{en-fig-FR2_029.2}{Fig. 2} in the straight line \(P'Q\). Then \(\overline{PQ}=\overline{P'Q}\). The pencil of planes with axis \(PP'\) projects the arms of the angles with vertex \(P\) onto the surface of the sphere and hence onto the tangent plane. Since \(\overline{PQ}=\overline{P'Q}\), the projection onto the tangent plane and thus onto the sphere preserves angles. On the other hand, by \Go{en-eq-85-3}{(3)} the circle of the \(z\)-plane with equation
\[a(x^{2}+y^{2})+bx+cy+d=0\]
maps onto the intersection of the sphere with the plane given by
\[b\xi+c\eta+(d-a)\zeta+(d+a)=0,\]
that is, onto a circle again.

We get a particularly vivid picture of the nonloxodromic substitutions \(S\). If \(|j|\neq 2\), the two poles lie apart on the sphere. Take the chord that joins them and its conjugate polar as axes of the two pencils of planes that cut out on the sphere the path curves and level lines. In the parabolic case two tangents to the sphere crossing at right angles take the place of the chord and its polar. In particular, if the two poles \(z_1\), \(z_2\) lie at opposite ends of a diameter of the sphere and \(|j|<2\), that is, \(S\) is elliptic, the level lines are the meridian semicircles belonging to these two poles, and the parallels of latitude give the path curves. In this case we picture \(S\) by an ordinary rotation of the sphere about a diameter. \emph{The rotations of the surface of the sphere into itself about diameters, taken all together, represent precisely all the elliptic substitutions \(S\) whose poles lie at opposite ends of a diameter of the sphere}\Fn{To a ``loxodromic'' substitution \(z'=re^{\vartheta i}z\) there corresponds a continuous deformation of the sphere into itself in which the ``path curves'' are what are called ``loxodromes.''}.

To express these particular elliptic substitutions by formulas we calculate for any two diametrically opposite points \((\xi, \eta, \zeta)\) and \((-\xi, -\eta, -\zeta)\), which we will take as poles, the values
\[\EqKey{en-eq-89-4}z_1=\frac{\xi+i\eta}{1+\zeta},\quad z_2=-\frac{\xi+i\eta}{1-\zeta}=-\frac{1+\zeta}{\xi-i\eta}\tag{4}\]
\NFolio{FR2}{31}each of which is the negative reciprocal of the complex conjugate of the other. Let the corresponding substitution have the invariant
\[j=2\cos\frac{\vartheta}{2}\tag{5}\]
and so rotate the sphere through the angle \(\vartheta\). By transformation with the substitution
\[\overline{z}=\frac{z-z_1}{z-z_2}\]
which moves the poles \(z_1\), \(z_2\) to \(\overline{z}_1=0\), \(\overline{z}_2=\infty\), we arrive at the normal form \(\overline{z}'=e^{\vartheta i}\overline{z}\). Thus in terms of \(z\) we can put the substitution into the form
\[\EqKey{en-eq-89-6}\frac{z'-z_1}{z'-z_2}=e^{\vartheta i}\frac{z-z_1}{z-z_2}.\tag{6}\]

If we insert the values \Go{en-eq-89-4}{(4)} for \(z_1\), \(z_2\) and solve for \(z'\), we arrive, in unimodular notation, at the substitution
\[\EqKey{en-eq-90-7}z'=\frac{(A+iB)z+(C+iD)}{(-C+iD)z+(A-iB)}\tag{7}\]
where \(A\), \(B\), \(C\), \(D\) are the following four real quantities
\[A=\cos\frac{\vartheta}{2},\quad B=\zeta\sin\frac{\vartheta}{2},\quad C=\eta\sin\frac{\vartheta}{2},\quad D=-\xi\sin\frac{\vartheta}{2}\tag{8}\]
which do indeed satisfy the equation
\[A^{2}+B^{2}+C^{2}+D^{2}=1.\tag{9}\]
\emph{Thus the unimodular elliptic substitution} \Go{en-eq-90-7}{(7)} \emph{is so constructed that the first and fourth coefficients are complex conjugates, and so too are the second and the negative of the third.}

Conversely, given any unimodular substitution \Go{en-eq-90-7}{(7)} other than the identity substitution, calculate \(\vartheta\) as well as \(\xi\), \(\eta\), \(\zeta\) from
\[\left\{\begin{gathered} \cos\frac{\vartheta}{2}=A,\quad \sin\frac{\vartheta}{2}=\sqrt{1-A^{2}},\quad \xi=\frac{-D}{\sqrt{1-A^{2}}},\\ \eta=\frac{C}{\sqrt{1-A^{2}}},\quad \zeta=\frac{B}{\sqrt{1-A^{2}}} \end{gathered}\right.,\tag{10}\]
choosing either sign for the square root. The two points \((\xi, \eta, \zeta)\) and \((-\xi, -\eta, -\zeta)\) lie on the sphere, and in fact at opposite ends of a diameter. If we define two corresponding values \(z_1\), \(z_2\) by \Go{en-eq-89-4}{(4)}, we can rewrite the substitution in the form \Go{en-eq-89-6}{(6)}. \emph{The rotations of the sphere about its diameters are given, one and all, by precisely the full set of unimodular elliptic substitutions} \Go{en-eq-90-7}{(7)}\emph{.} In keeping \NFolio{FR2}{32}with our previous agreement we do not count the identity substitution \Go{en-eq-90-7}{(7)}, for which \(A=\pm 1\), \(B=C=D=0\), among the elliptic substitutions.

We have the theorem: \emph{The unimodular elliptic substitutions} \Go{en-eq-90-7}{(7)} \emph{together with the identity substitution, that is, all unimodular substitutions} \Go{en-eq-90-7}{(7)} \emph{with real \(A\), \(B\), \(C\), \(D\), form a group of infinite order.} For any two substitutions
\[S=\begin{pmatrix} A+iB, & C+iD \\ -C+iD, & A-iB \end{pmatrix},\quad S'=\begin{pmatrix} A'+iB', & C'+iD' \\ -C'+iD', & A'-iB' \end{pmatrix}\tag{11}\]
give on composition
\[S''=S'\cdot S=\begin{pmatrix} A''+iB'', & C''+iD'' \\ -C''+iD'', & A''-iB'' \end{pmatrix}\tag{12}\]
where we again calculate \(A''\), \(B''\), \(C''\), \(D''\) as real quantities by the formulas
\[\left\{\begin{aligned} A''&=A'A-B'B-C'C-D'D,\\ B''&=A'B+B'A+C'D-D'C,\\ C''&=A'C-B'D+C'A+D'B,\\ D''&=A'D+B'C-C'B+D'A \end{aligned}\right..\tag{13}\]
Moreover \(S''\) is unimodular, since \(S\) and \(S'\) are. Our theorem corresponds to the fact that the displacements of the sphere onto itself, taken all together, form a group. For every such displacement is a rotation about a diameter of the sphere\Fn{For further details on these last developments see ``Ikos.'', p. 36.}.

\Head{\SecKey{1.2-s4}\HeadMark{1.2-h93}{§ 4. A Diophantine Equation for the Groups G\_m}§ 4. A Diophantine Equation for the Groups \(\mathfrak{G}_{m}\).}
In keeping with the discussion on \Go{en-f-FR2-25}{p. 25} ff. let us now try first to find all finite groups \(\mathfrak{G}_{m}\) of unimodular substitutions
\[z'=\frac{\alpha z+\beta}{\gamma z+\delta},\quad \alpha\delta-\beta\gamma=1\tag{1}\]
for which we keep the notation \(z'=S(z)\). We call the least positive exponent \(\nu\) for which \(S^{\nu}=1\) the ``\emph{period}'' of \(S\) (cf. \GoV{I}{en-f-FR1-272}{I, 272}). From the normal forms \Go{en-eq-76-10}{(10)} on \Go{en-f-FR2-26}{p. 26} and \Go{en-eq-78-2}{(2)} on \Go{en-f-FR2-27}{p. 27} it follows that a parabolic, hyperbolic or loxodromic substitution has no finite period\Fn{Two substitutions \(S\) and \(T\cdot S\cdot T^{-1}\) that can be transformed into one another obviously always have the same period.}. \emph{Apart from the identity substitution \(S_0=1\), \(\mathfrak{G}_{m}\) contains only elliptic substitutions, whose periods \(\nu\) divide the group order \(m\)}\Fn{Cf. the theorem following \Go{en-eq-38-1}{(1)} on \Go{en-f-FR2-13}{p. 13}.}.

Secondly we have the theorem: \emph{Two elliptic substitutions \(S\) and \(S'\) of the finite group \(\mathfrak{G}_{m}\) have either both poles in common or neither.} This property too is independent of any transformation of the group. \NFolio{FR2}{33}Suppose then, for example, that \(S\) and \(S'\) have the pole \(\infty\) in common and that the second pole of \(S\) lies at \(z=0\). We then have
\[S=\begin{pmatrix} \alpha, & 0 \\ 0, & \delta \end{pmatrix},\quad S'=\begin{pmatrix} \alpha', & \beta' \\ 0, & \delta' \end{pmatrix}\]
and calculate for the commutator of these substitutions (cf. \GoV{I}{en-f-FR1-289}{I, 289})
\[S^{-1}\cdot S'^{-1}\cdot S\cdot S'=\begin{pmatrix} 1, & (1-\delta^{2})\beta'\delta' \\ 0, & 1 \end{pmatrix}.\]
Since there are no parabolic substitutions in the group, we have \((1-\delta^{2})\beta'\delta'=0\). But now \(\delta\neq\pm 1\), \(\delta'\neq 0\), so that \(\beta'=0\) follows. Thus \(S'\) has the second pole too in common with \(S\), which proves the assertion.

To this we can add the further theorem: \emph{All substitutions of \(\mathfrak{G}_{m}\) with the same pair of poles \(z=e\), \(z=e'\) form, together with \(S_0=1\), a cyclic divisor \(\mathfrak{G}_{\mu}\).} If \(S\) and \(S'\) have the poles \(e\), \(e'\), then \(S'\cdot S\) too transforms these points into themselves, so that we can see at once that the system of substitutions in question forms a group. If we have a divisor \(\mathfrak{G}_{\mu}\) of order \(\mu\), the period of each substitution in it divides \(\mu\). Thus using the notation \Go{en-eq-89-6}{(6)} on \Go{en-f-FR2-31}{p. 31} we can write the substitutions of \(\mathfrak{G}_{\mu}\) as follows
\[\frac{z'-e}{z'-e'}=e^{\frac{2i\pi}{\mu}k}\frac{z-e}{z-e'}\tag{2}\]
where we can restrict \(k\) to the numbers in the interval \(0\leqq k<\mu\), and \(k=0\) gives the identity substitution. Since we must have \(\mu\) distinct substitutions, \emph{all} the numbers \(k=0,\penalty300  1,\penalty300  2,\penalty300  \cdots,\penalty300  \mu-1\) must occur. Thus we can generate \(\mathfrak{G}_{\mu}\) from the substitution belonging to \(k=1\), which shows it to be cyclic. We call the group \(\mathfrak{G}_{\mu}\) a \emph{``maximal'' cyclic divisor} of \(\mathfrak{G}_{m}\), since no still larger cyclic divisor of \(\mathfrak{G}_{m}\) can contain it. \emph{Two distinct maximal cyclic divisors \(\mathfrak{G}_{\mu}\) and \(\mathfrak{G}_{\mu'}\) have no substitution in common apart from \(S_0=1\).} For two elliptic substitutions \(S\), \(S'\) from \(\mathfrak{G}_{\mu}\) and \(\mathfrak{G}_{\mu'}\) have different pairs of poles.

We call two points of the \(z\)-plane that the substitutions of \(\mathfrak{G}_{m}\) can carry into one another ``\emph{equivalent with respect to the group \(\mathfrak{G}_{m}\)}.'' Thus the following points are always equivalent to one another
\[\EqKey{en-eq-97-3}z_0,\quad z_1=S_1(z_0),\quad z_2=S_2(z_0),\quad \cdots,\quad z_{m-1}=S_{m-1}(z_0).\tag{3}\]
The \(m\) equivalent points \Go{en-eq-97-3}{(3)} are distinct whenever \(z_0\) is not a pole of an elliptic substitution of \(\mathfrak{G}_{m}\). If, however, \(z_0\) is one of the two poles of a maximal cyclic divisor \(\mathfrak{G}_{\mu}\) of index \(t=m\cdot\mu^{-1}\), the \(m\) points \Go{en-eq-97-3}{(3)} come together in sets of \(\mu\) at \(t\) distinct positions. Each of these positions is then a pole of \((\mu-1)\) elliptic substitutions which, together \NFolio{FR2}{34}with \(S_0=1\), form a divisor conjugate to \(\mathfrak{G}_{\mu}\). For if we form the cosets
\[\mathfrak{G}_{\mu},\quad V_1\mathfrak{G}_{\mu},\quad V_2\cdot\mathfrak{G}_{\mu},\quad \cdots,\quad V_{t-1}\mathfrak{G}_{\mu}\]
the substitutions of any one coset transform \(z_0\) into one and the same point. But \(V_i\) and \(V_k\) with \(i\neq k\) give distinct points \(V_i(z_0)\) and \(V_k(z_0)\), since otherwise \(V_i^{-1}\cdot V_k\) would transform \(z_0\) into itself, though this substitution does not belong to the divisor \(\mathfrak{G}_{\mu}\). Thus when we say that the \((m-1)\) elliptic substitutions of \(\mathfrak{G}_{m}\) give \((2m-2)\) poles in all, we count an individual pole \((\mu-1)\) times if it belongs to a maximal cyclic divisor \(\mathfrak{G}_{\mu}\), and the \(t\) equivalent poles just considered account for a total of
\[t(\mu-1)=m\mu^{-1}(\mu-1)=m\left(1-\frac{1}{\mu}\right)\tag{4}\]
poles out of all \((2m-2)\).

If this system of equivalent poles has not yet accounted for all \((2m-2)\) poles, let us write \(\mu_1\) for the number we have just denoted by \(\mu\) and let a second system of equivalent poles account for a further \(m\mu_2^{-1}(\mu_2-1)\) poles. If we can distribute all \((2m-2)\) poles among \(k\) such systems, we clearly have
\[2m-2=m\mu_1^{-1}(\mu_1-1)+m\mu_2^{-1}(\mu_2-1)+\cdots+m\mu_k^{-1}(\mu_k-1)\]
or, on dividing by \(m\),
\[\EqKey{en-eq-98-5}2-\frac{2}{m}=\left(1-\frac{1}{\mu_1}\right)+\left(1-\frac{1}{\mu_2}\right)+\cdots+\left(1-\frac{1}{\mu_k}\right).\tag{5}\]
This gives us a \emph{Diophantine equation for the numbers \(m\), \(\mu_1\), \(\mu_2\), \(\cdots\), \(\mu_k\)}.

Since the numbers \(m=1\) and \(\mu=1\) are out of the question, we have
\[\EqKey{en-eq-99-6}1\leqq 2-\frac{2}{m}<2,\quad \frac{1}{2}\leqq 1-\frac{1}{\mu}<1.\tag{6}\]
For the right side of equation \Go{en-eq-98-5}{(5)} this gives
\[\frac{k}{2}\leqq\left(1-\frac{1}{\mu_1}\right)+\left(1-\frac{1}{\mu_2}\right)+\cdots+\left(1-\frac{1}{\mu_k}\right)<k\]
from which by \Go{en-eq-98-5}{(5)} and the first formula \Go{en-eq-99-6}{(6)} we get
\[1\leqq 2-\frac{2}{m}<k,\quad \frac{k}{2}\leqq 2-\frac{2}{m}<2.\]
\NFolio{FR2}{35}Thus only the two possibilities \(k=2\) and \(k=3\) remain. We easily reach the following result: \emph{There are in all only the following five solutions of the Diophantine equation} \Go{en-eq-98-5}{(5)}
\[\begin{array}{rlllll} \text{I.} & k=2, & \mu_1=m, & \mu_2=m, & & \\ \text{II.} & k=3, & \mu_1=2, & \mu_2=2, & \mu_3=\frac{1}{2}m, & \\[7pt] \text{III.} & k=3, & \mu_1=2, & \mu_2=3, & \mu_3=3, & m=12, \\ \text{IV.} & k=3, & \mu_1=2, & \mu_2=3, & \mu_3=4, & m=24, \\ \text{V.} & k=3, & \mu_1=2, & \mu_2=3, & \mu_3=5, & m=60, \end{array}\]
\emph{where in case} I \emph{we have \(m\geqq 2\) but can otherwise choose the number at will, while in case} II \emph{the number \(m\) is even and \(\geqq 4\).} In fact, in the case \(k=2\) we have from \Go{en-eq-98-5}{(5)}
\[\frac{m}{\mu_1}+\frac{m}{\mu_2}=2\tag{7}\]
and since \(\mu_1\) and \(\mu_2\) are divisors of \(m\), both terms on the left are positive integers and thus can only equal 1. This gives I as the only solution with \(k=2\). If \(k=3\), the Diophantine equation \Go{en-eq-98-5}{(5)} takes the form
\[\EqKey{en-eq-99-8}\frac{1}{\mu_1}+\frac{1}{\mu_2}+\frac{1}{\mu_3}=1+\frac{2}{m}.\tag{8}\]
If we had \(\mu\geqq 3\) for all the numbers, the left side would be \(\leqq 1\), while the right is \(>1\). Thus we have at least one \(\mu=2\), and we put, say, \(\mu_1=2\). Equation \Go{en-eq-99-8}{(8)} then gives further
\[\EqKey{en-eq-99-9}\frac{1}{\mu_2}+\frac{1}{\mu_3}=\frac{1}{2}+\frac{2}{m}.\tag{9}\]
Thus the numbers \(\mu_2\) and \(\mu_3\) cannot both exceed 3. Accordingly we put \(\mu_2\) first equal to 2 and then equal to 3. For \(\mu_2=2\) we reach solution II, in which we are still free to take \(m\) to be any even number above 2. For \(\mu_2=3\) it follows from \Go{en-eq-99-9}{(9)} that
\[\frac{1}{\mu_3}=\frac{1}{6}+\frac{2}{m}\]
so that only the three values \(\mu_3=3\), 4 and 5 are still available\Fn{\(\mu_3=2\) would take us back to case II with \(m=6\) and the numbers \(\mu\) rearranged.}. We arrive at the three solutions III, IV and V.

\Head{\SecKey{1.2-s5}\HeadMark{1.2-h100}{§ 5. Existence of the Finite Groups G\_m}§ 5. Existence of the Finite Groups \(\mathfrak{G}_{m}\).}
We now have to ask whether to each of the five systems of numbers I to V just listed there corresponds a group \(\mathfrak{G}_{m}\) of linear substitutions \(S\), and how many different groups might \NFolio{FR2}{36}belong to it. Here we will count two groups that we can transform into one another as essentially the same. We see from the outset that this must lead us back to the groups of rotations of the regular polyhedra into themselves, which we have discussed repeatedly in \GoV{I}{en-f-FR1-266}{I, 266}, 307, 335 and 344. For example, an icosahedron concentric with the \(z\)-sphere gives us in its sixty rotations into itself sixty substitutions of the form \Go{en-eq-90-7}{(7)} on \Go{en-f-FR2-31}{p. 31} making up a group \(\mathfrak{G}_{60}\). But we can now show \emph{that to each of the five sets of numbers there belongs one, and essentially, that is, apart from transformation, only one group \(\mathfrak{G}_{m}\) of substitutions \(S\), the last three cases giving the groups of the tetrahedron, the octahedron and the icosahedron.} We must establish this in detail and in each case give a convenient normal form of the group in question. In doing so we will at any rate not always keep to the unimodular notation for substitutions\Fn{Cf. throughout ``Ikos.'', part I, chaps. 1 and 2.}.

In the first case \(\mu_1=m\), \(\mu_2=m\) we have just two poles inequivalent to one another, each of which remains fixed under the whole of \(\mathfrak{G}_{m}\). We come to the \emph{cyclic group \(\mathfrak{G}_{m}\)}, for which we use the normal form
\[\EqKey{en-eq-102-1}z'=e^{\frac{2\lambda i\pi}{m}}z,\quad \lambda=0, 1, 2, \cdots, m-1.\tag{1}\]

In case II, \(m\) is even and we put it equal to \(2n\). Here \(\mu_3=n\) gives two equivalent poles, each fixed under a maximal cyclic group \(\mathfrak{G}_{n}\). Since by \(\mu_1=2\), \(\mu_2=2\) all further poles belong to maximal cyclic groups \(\mathfrak{G}_{2}\), the first two poles are those of a cyclic divisor \(\mathfrak{G}_{n}\). For \(\mathfrak{G}_{n}\) we take the normal form \Go{en-eq-102-1}{(1)}. All \(n\) remaining substitutions of \(\mathfrak{G}_{2n}\) have period 2 on account of \(\mu_1=2\), \(\mu_2=2\). Any one of them, \(S\), interchanges the poles 0 and \(\infty\) of \(\mathfrak{G}_{n}\), so that \(S=\begin{pmatrix} 0, & \beta \\ \gamma, & 0 \end{pmatrix}\). Since we are still free to transform with any substitution \(\overline{z}=az\) without changing the poles 0 and \(\infty\) of \(\mathfrak{G}_{n}\), we can arrange for one pole of \(S\) to move to the point \(z=i\). Then in unimodular notation \(S\) has the form \(\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix}\), so that we arrive at the group \(\mathfrak{G}_{2n}\) consisting of the substitutions
\[\EqKey{en-eq-103-2}z'=e^{\frac{2\lambda i\pi}{n}}z,\quad z'=\frac{-e^{\frac{2\lambda i\pi}{n}}}{z},\quad \lambda=0, 1, 2, \cdots, n-1.\tag{2}\]

To picture the rotations of the sphere corresponding to \(\mathfrak{G}_{2n}\), imagine the values \(z\) laid out on the sphere as on \Go{en-f-FR2-29}{p. 29}. The highest and lowest points give the poles of \(\mathfrak{G}_{n}\), and the corresponding ``equator'' carries the \(z\) of absolute value 1. Inscribe in the equator a regular polygon of \(n\) sides with its first vertex at \(z=i\) and think of the surface of this polygon \NFolio{FR2}{37}as two-sided, so as to get the idea of a ``two-faced solid'' or ``dihedron.'' The group \(\mathfrak{G}_{2n}\) consists of all the rotations of the sphere onto itself that carry the dihedron onto itself. For this reason we call the group we have found the ``\emph{dihedral group}'' \(\mathfrak{G}_{2n}\). It contains as a normal divisor the group \(\mathfrak{G}_{n}\) of the \(n\) rotations about the axis of the sphere. We must further distinguish according as \(n\) is odd or even. For odd \(n\) we have \(n\) conjugate groups \(\mathfrak{G}_{2}\), corresponding to turning the polygon over about its \(n\) equivalent lines of symmetry. For even \(n\) the polygon has two systems of \(\frac{1}{2}n\) equivalent lines of symmetry each, namely the \(\frac{1}{2}n\) diagonals and the \(\frac{1}{2}n\) lines through midpoints of opposite sides. Accordingly \(\mathfrak{G}_{2n}\) here contains two systems of \(\frac{1}{2}n\) conjugate groups \(\mathfrak{G}_{2}\) each\Fn{For details cf. ``Ikos.'', p. 11.}.

For \(n=2\) we get the dihedral group \(\mathfrak{G}_{4}\) known as the ``\emph{four-group},'' which in the normal representation we have chosen consists of the substitutions
\[\EqKey{en-eq-105-3}z'=z,\quad z'=-z,\quad z'=\frac{-1}{z},\quad z'=\frac{1}{z}\FnM{en6}.\tag{3}\]\FnT{en6}{Cf. ``Ikos.'', p. 12.}Each of the last three substitutions generates a normal divisor \(\mathfrak{G}_{2}\). Indeed, any two of these substitutions prove to be commutative.

Since \(\mu_1=2\), \(m=12\), system III first gives us six equivalent poles for maximal cyclic groups \(\mathfrak{G}_{2}\), and since all further poles belong to cyclic groups \(\mathfrak{G}_{3}\), these six poles give the three pairs of poles for three conjugate groups \(\mathfrak{G}_{2}\). By \GoV{I}{en-f-FR1-289}{I, 289} each \(\mathfrak{G}_{2}\), as one of three conjugate groups, has for its normalizer a group \(\mathfrak{G}_{4}\) which must contain the other two \(\mathfrak{G}_{2}\) as well, since by \(\mu_2=3\), \(\mu_3=3\) all remaining substitutions of \(\mathfrak{G}_{12}\) have period 3. For the same reason \(\mathfrak{G}_{4}\) is a normal divisor of \(\mathfrak{G}_{12}\) and, being noncyclic, must be a four-group. For this group we take the form \Go{en-eq-105-3}{(3)} and write its substitutions other than \(S_0=1\) in unimodular form
\[\EqKey{en-eq-106-4}S_1=\begin{pmatrix} i, & 0 \\ 0, & -i \end{pmatrix},\quad S_2=\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix},\quad S_3=\begin{pmatrix} 0, & i \\ i, & 0 \end{pmatrix}.\tag{4}\]
The remaining eight permutations, all of period 3, do not commute with the substitutions \Go{en-eq-106-4}{(4)}. Thus transformation by one of them, which we will call \(T\), permutes the substitutions \Go{en-eq-106-4}{(4)} cyclically, say in the order
\[\EqKey{en-eq-106-5}T\cdot S_1\cdot T^{-1}=S_2,\quad T\cdot S_2\cdot T^{-1}=S_3,\quad T\cdot S_3\cdot T^{-1}=S_1.\tag{5}\]
Then \(T^{2}\) will give the inverse cyclic permutation of the \(S\). Thus four of the eight substitutions of period 3 will effect the cyclic permutation \Go{en-eq-106-5}{(5)} of the \(S\). Incidentally, by virtue of the relations \(S_1\cdot S_2=S_3\), \(S_2\cdot S_3=S_1\) the third equation \Go{en-eq-106-5}{(5)} is a consequence \NFolio{FR2}{38}of the first two. If we write \(T\) in unimodular form with arbitrary coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), these two equations take the forms
\[\begin{pmatrix} (\alpha\delta+\beta\gamma)i, & -2\alpha\beta i \\ 2\gamma\delta i, & -(\alpha\delta+\beta\gamma)i \end{pmatrix}=\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix},\quad \begin{pmatrix} \alpha\gamma+\beta\delta, & -\alpha^{2}-\beta^{2} \\ \gamma^{2}+\delta^{2}, & -\alpha\gamma-\beta\delta \end{pmatrix}=\begin{pmatrix} 0, & i \\ i, & 0 \end{pmatrix}.\]
From these we get enough equations to find \(\alpha\), \(\beta\), \(\gamma\), \(\delta\). It turns out that the following four substitutions are the only ones that meet the condition \Go{en-eq-106-5}{(5)}
\[\EqKey{en-eq-106-6}\begin{pmatrix} \frac{1+i}{2}, & -\frac{1+i}{2} \\[7pt] \frac{1-i}{2}, & \frac{1-i}{2} \end{pmatrix},\quad \begin{pmatrix} \frac{1+i}{2}, & \frac{1+i}{2} \\[7pt] -\frac{1-i}{2}, & \frac{1-i}{2} \end{pmatrix},\quad \begin{pmatrix} \frac{1-i}{2}, & -\frac{1-i}{2} \\[7pt] \frac{1+i}{2}, & \frac{1+i}{2} \end{pmatrix},\quad \begin{pmatrix} \frac{1-i}{2}, & \frac{1-i}{2} \\[7pt] -\frac{1+i}{2}, & \frac{1+i}{2} \end{pmatrix}.\tag{6}\]
They represent the rotations of the sphere through the angle \(\frac{2}{3}\pi\) about the four axes of the octants of the coordinate system \(\xi\), \(\eta\), \(\zeta\). In case III we get just one group \(\mathfrak{G}_{12}\), namely the \emph{tetrahedral group}, for which the substitutions \Go{en-eq-106-4}{(4)} and \Go{en-eq-106-6}{(6)} and the four squares of the latter give us a normal representation.

In case IV, since \(\mu_3=4\), \(m=24\), we have six equivalent poles for cyclic groups \(\mathfrak{G}_{4}\). Since the only other cyclic groups that occur are \(\mathfrak{G}_{2}\) and \(\mathfrak{G}_{3}\), these poles taken in pairs give the pairs of poles for three conjugate maximal cyclic divisors \(\mathfrak{G}_{4}\). By \GoV{I}{en-f-FR1-289}{I, 289} each \(\mathfrak{G}_{4}\) has for its normalizer a group \(\mathfrak{G}_{8}\), which must be of dihedral type. Let the first \(\mathfrak{G}_{8}\) consist of the substitutions
\[\EqKey{en-eq-107-7}\left\{\begin{array}{llll} 1, & S, & S^{2}=T, & S^{3}, \\ U, & S\cdot U, & S^{2}\cdot U, & S^{3}\cdot U, \end{array}\right.\tag{7}\]
where the second row contains four substitutions of period 2. For the substitutions of the two groups \(\mathfrak{G}_{8}'\), \(\mathfrak{G}_{8}''\) conjugate to \(\mathfrak{G}_{8}\) we use the notation 1, \(S'\), \(\cdots\) and 1, \(S''\), \(\cdots\). In \(\mathfrak{G}_{24}\), besides the three conjugate substitutions \(T\), \(T'\) and \(T''\) of period 2, there occur, since \(\mu_1=2\), \(\mu_2=3\), only six more conjugate substitutions of period 2. If neither \(T'\) nor \(T''\) occurs in the second row of \Go{en-eq-107-7}{(7)}, so that the second rows of the groups \(\mathfrak{G}_{8}\), \(\mathfrak{G}_{8}'\), \(\mathfrak{G}_{8}''\) consist entirely of the last six substitutions, two of these substitutions occur both in the list \(U\), \(S\cdot U\), \(S^{2}\cdot U\), \(S^{3}\cdot U\) and in \(U'\), \(S'\cdot U'\), \(S'^{2}\cdot U'\), \(S'^{3}\cdot U'\). Now we may take \(U\) to stand for any of the four substitutions of \(\mathfrak{G}_{8}\) outside the cyclic group \(\mathfrak{G}_{4}\). Thus in the case in question we may put \(U'=U\), whereupon one of the substitutions \(S\cdot U\), \(S^{2}\cdot U\), \(S^{3}\cdot U\) occurs also in the list \(S'\cdot U\), \(S'^{2}\cdot U\), \(S'^{3}\cdot U\). But this is impossible, since otherwise one of the substitutions \(S'\), \(S'^{2}\), \(S'^{3}\) would belong to \(\mathfrak{G}_{4}\), contrary to a theorem stated on \Go{en-f-FR2-33}{p. 33}. At least one of the substitutions \(T'\) and \(T''\), say \(T'\), therefore occurs in the second row of \Go{en-eq-107-7}{(7)}. Thus \(T'\) belongs to the normalizer of \(\mathfrak{G}_{4}\), so that \(T\) and \(T'\) commute. Along with \(T\) and \(T'\), \NFolio{FR2}{39}\(T\cdot T'=T'\cdot T\) too has period 2, and since in \(\mathfrak{G}_{24}\) this substitution can be transformed only into the three substitutions
\[T\cdot T'=T'\cdot T,\quad T'\cdot T''=T''\cdot T',\quad T''\cdot T=T\cdot T''\]
we must have here again the three substitutions \(T''\), \(T\), \(T'\). The three conjugate substitutions \(T\), \(T'\), \(T''\) of period 2 form in \(\mathfrak{G}_{24}\) a normal divisor \(\mathfrak{G}_{4}\), which must be of the \emph{four-group type}.

For this \(\mathfrak{G}_{4}\) we take the representation \Go{en-eq-105-3}{(3)}. We can then dispose at once of the eight substitutions of period 3 corresponding to the number \(\mu_2=3\). They are the substitutions \Go{en-eq-106-6}{(6)} just calculated in case III and their squares. We find the tetrahedral group in the normal form established above as a normal divisor \(\mathfrak{G}_{12}\) of \(\mathfrak{G}_{24}\).

Each of the twelve substitutions still missing will always transform one of the three substitutions
\[T=\begin{pmatrix} i, & 0 \\ 0, & -i \end{pmatrix},\quad T'=\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix},\quad T''=\begin{pmatrix} 0, & i \\ i, & 0 \end{pmatrix}\]
into itself and permute the other two. To construct, for example, the group \(\mathfrak{G}_{8}\) shown in \Go{en-eq-107-7}{(7)} in the most general way, we must construct the unimodular substitution \(S\) with poles 0 and \(\infty\), thus of the form \(S=\begin{pmatrix} \alpha, & 0 \\ 0, & \alpha^{-1} \end{pmatrix}\), so as to have
\[S^{2}=\begin{pmatrix} \alpha^{2}, & 0 \\ 0, & \alpha^{-2} \end{pmatrix}=\begin{pmatrix} i, & 0 \\ 0, & -i \end{pmatrix}.\]
We find only the two mutually inverse substitutions\Fn{Do not forget that we are free to change the signs of all four coefficients of a substitution at once.}
\[\EqKey{en-eq-109-8}S=\begin{pmatrix} \frac{1+i}{\sqrt{2}}, & 0 \\[7pt] 0, & \frac{1-i}{\sqrt{2}} \end{pmatrix},\quad \begin{pmatrix} \frac{1-i}{\sqrt{2}}, & 0 \\[7pt] 0, & \frac{1+i}{\sqrt{2}} \end{pmatrix}.\tag{8}\]
Thus there is just one such \(\mathfrak{G}_{8}\). In case IV too we come to one and only one group \(\mathfrak{G}_{24}\), which is accordingly the \emph{octahedral group} that presents itself here. We find its normal representation by composing the tetrahedral group \Go{en-eq-106-4}{(4)}, \Go{en-eq-106-6}{(6)} with the substitution \(S\) of period 4 given in \Go{en-eq-109-8}{(8)}.

In a group \(\mathfrak{G}_{60}\) belonging to the system of numbers \(\mu_1=2\), \(\mu_2=3\), \(\mu_3=5\), \(m=60\) we find, in keeping with just these numbers \(\mu\), 15 conjugate maximal cyclic divisors \(\mathfrak{G}_{2}\), 10 such divisors \(\mathfrak{G}_{3}\) and 6 divisors \(\mathfrak{G}_{5}\). By \GoV{I}{en-f-FR1-306}{I, 306} the group \(\mathfrak{G}_{60}\) is simple and by \GoV{I}{en-f-FR1-308}{I, 308} it is isomorphic to the icosahedral group \(\mathfrak{G}_{60}\). Each of the six conjugate groups \(\mathfrak{G}_{5}\) has as normalizer a group \(\mathfrak{G}_{10}\) of dihedral type. For one of these \(\mathfrak{G}_{10}\) we take \NFolio{FR2}{40}the form \Go{en-eq-103-2}{(2)} of the dihedral group and so can generate this \(\mathfrak{G}_{10}\) from the following two substitutions written in unimodular form
\[\EqKey{en-eq-110-9}S=\begin{pmatrix} \varepsilon^{3}, & 0 \\ 0, & \varepsilon^{2} \end{pmatrix},\quad U=\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix},\quad \varepsilon=e^{\frac{2i\pi}{5}}.\tag{9}\]
Now let \(T=\begin{pmatrix} \alpha, & \beta \\ \gamma, & -\alpha \end{pmatrix}\) be any substitution of period 2 from \(\mathfrak{G}_{60}\), written in unimodular form. Then the substitutions \(S\cdot T\), \(T\cdot U\) and \(S\cdot T\cdot U\) also belong to \(\mathfrak{G}_{60}\). Thus their invariants, which we calculate to be
\[j=\alpha(\varepsilon^{3}-\varepsilon^{2}),\quad j'=\beta-\gamma,\quad j''=\varepsilon^{3}\beta-\varepsilon^{2}\gamma,\tag{10}\]
are real. Since \(j\) and \(j'\) are real, \(\alpha\) is purely imaginary and the imaginary parts of \(\beta\) and \(\gamma\) agree,
\[\alpha=iB,\quad \beta=C+iD,\quad \gamma=C'+iD.\]
It follows further from the equation
\[-\alpha^{2}-\beta\gamma=B^{2}-CC'+D^{2}-(C+C')iD=1\]
that either \(D=0\) or \(C+C'=0\). If \(D=0\), we use the fact that
\[j''=C\varepsilon^{3}-C'\varepsilon^{2}=(C-C')\cos\frac{6\pi}{5}+i(C+C')\sin\frac{6\pi}{5}\]
is real and find \(C+C'=0\). Thus the substitution \(T\) has the form \Go{en-eq-90-7}{(7)} on \Go{en-f-FR2-31}{p. 31} of a rotation of the \(z\)-sphere about a diameter.

The substitution \(U\), whose axis of rotation is the \(\eta\)-axis of the coordinate system, has as normalizer a four-group \(\mathfrak{G}_{4}\). Let it contain besides 1 and \(U\) the substitutions \(T\) and \(U\cdot T\). The axes of rotation of \(U\), \(T\) and \(U\cdot T\) form a set of three mutually perpendicular axes, so that in particular the axes of \(U\cdot T\) and \(T\) lie in the \(\xi\), \(\zeta\)-plane and are perpendicular to one another at the origin. Thus one half-axis lies in each of the four quadrants of the coordinate system in the \(\xi\), \(\zeta\)-plane, and in one of the two quadrants adjoining the positive \(\zeta\)-axis the half-axis in question makes an angle \(\leqq\frac{\pi}{4}\) with the positive \(\zeta\)-axis. Should this be the quadrant on the side of the negative \(\xi\)-axis, transform once more by \(\overline{z}=-z\), a substitution that transforms both \(S\) and \(U\) into themselves. Then on the side of the positive \(\xi\)-axis the half-axis makes an angle \(\leqq\frac{\pi}{4}\) with the positive \(\zeta\)-axis. Let \(T\) be the substitution of period 2 belonging to this half-axis. An elementary consideration shows that it has the form
\[\EqKey{en-eq-111-11}T=\begin{pmatrix} iB, & iD \\ iD, & -iB \end{pmatrix},\quad \frac{1}{\sqrt{2}}\leqq B<1,\quad D=-\sqrt{1-B^{2}}.\tag{11}\]
\NFolio{FR2}{41}Now the invariant \(j\) of \(S\cdot T\) is
\[\EqKey{en-eq-111-12}j=iB(\varepsilon^{3}-\varepsilon^{2})=2B\sin\frac{4\pi}{5}=B\sqrt{\frac{5-\sqrt{5}}{2}}.\tag{12}\]
But the only nonzero invariants that occur in \(\mathfrak{G}_{60}\), taken with the positive sign, are the three
\[j=1,\quad j'=2\cos\frac{2\pi}{5}=\frac{-1+\sqrt{5}}{2},\quad j''=-2\cos\frac{4\pi}{5}=\frac{1+\sqrt{5}}{2}.\]
If the invariant \Go{en-eq-111-12}{(12)} were equal to \(j'\) or \(j''\), then \(B\) would equal \(\sqrt{\frac{5-\sqrt{5}}{10}}\) or \(\sqrt{\frac{2+\sqrt{5}}{\sqrt{5}}}\), respectively. Neither of these two values belongs to the interval given for \(B\) in \Go{en-eq-111-11}{(11)}. Thus \(j=1\), and using the relation
\[\EqKey{en-eq-111-13}\varepsilon-\varepsilon^{2}-\varepsilon^{3}+\varepsilon^{4}=\sqrt{5}\tag{13}\]
we easily find for \(iB\) and \(iD\) the expressions
\[iB=\frac{\varepsilon-\varepsilon^{4}}{\sqrt{5}},\quad iD=-\frac{\varepsilon^{2}-\varepsilon^{3}}{\sqrt{5}}.\]
There is then only one substitution \(T\) that will serve and, since \(\mathfrak{G}_{60}\) can be generated by \(S\), \(T\), \(U\)\Fn{\(T\) and \(U\) generate the four-group \(\mathfrak{G}_{4}\), \(S\) has period 5 and \(S\cdot T\) period 3, so that the group generated by \(S\), \(T\), \(U\) has order divisible by \(3\cdot 4\cdot 5\). Thus it is \(\mathfrak{G}_{60}\).}, only one \(\mathfrak{G}_{60}\) as well, namely the \emph{icosahedral group.}

This proves in full the theorem stated at the beginning of \Go{en-1.2-s5}{§ 5} about the existence of the groups \(\mathfrak{G}_{m}\). From now on let us call the groups we have found, including the cyclic and dihedral groups, the ``\emph{polyhedral groups}.''

\Head{\SecKey{1.2-s6}\HeadMark{1.2-h113}{§ 6. Normal Form of the Icosahedral Group}§ 6. Normal Form of the Icosahedral Group.}
In view of its greater importance let us look a little more closely at the icosahedral group. Fixing the first substitution \(S\) just given in \Go{en-eq-110-9}{(9)} amounts to inscribing the icosahedron in the \(z\)-sphere so that two vertices of the icosahedron lie at the diametrically opposite points \(z=0\) and \(z=\infty\), that is, at the highest and lowest points of the sphere in the position we chose on \Go{en-f-FR2-29}{p. 29}. The horizontal great circle then bisects exactly 10 edges of the icosahedron\Fn{Picture these statements to yourself on a model of the icosahedron.} and gives us in these 10 midpoints the 5 pairs of poles for the 5 divisors \(\mathfrak{G}_{2}\) contained in the dihedral group \(\mathfrak{G}_{10}\) generated by \(S\) and \(U\). We have turned the icosahedron about the vertical axis so that one of these five pairs of poles \NFolio{FR2}{42}(the one belonging to the substitution \(U\)) is cut out by the \(\eta\)-axis. But this arrangement still holds if we rotate the icosahedron through \(180^{0}\) about its vertical axis. Of the two positions thus still possible we have preferred in \Go{en-1.2-s5}{§ 5} the one in which an edge of the icosahedron starts right at the point \(z=0\) (the highest point of the sphere) in the direction of the positive real \(z\)-axis. The midpoint of this edge is one of the poles of the substitution \(T\).

We now have the theorem: \emph{The two substitutions}
\[\EqKey{en-eq-115-1}S=\begin{pmatrix} \varepsilon^{3}, & 0 \\ 0, & \varepsilon^{2} \end{pmatrix},\quad T=\begin{pmatrix} \frac{\varepsilon-\varepsilon^{4}}{\sqrt{5}}, & -\frac{\varepsilon^{2}-\varepsilon^{3}}{\sqrt{5}} \\[7pt] -\frac{\varepsilon^{2}-\varepsilon^{3}}{\sqrt{5}}, & -\frac{\varepsilon-\varepsilon^{4}}{\sqrt{5}} \end{pmatrix}\tag{1}\]
\emph{alone suffice to generate the icosahedral group \(\mathfrak{G}_{60}\), so that in particular it must be possible to express \(U\) in terms of \(S\) and \(T\).} For since \(S\), \(T\) and \(S\cdot T\) have periods 5, 2 and 3, \(S\) and \(T\) generate a divisor of order divisible by 30. The only such divisor is \(\mathfrak{G}_{60}\) itself, since by \GoV{I}{en-f-FR1-308}{I, 308} there is no divisor \(\mathfrak{G}_{30}\). To express \(U\) in terms of \(S\) and \(T\) use the notation \Go{en-eq-111-11}{(11)} on \Go{en-f-FR2-40}{p. 40} for \(T\) and calculate the substitutions
\[T\cdot S^{2}\cdot T\cdot S^{3}=\begin{pmatrix} B^{2}+D^{2}\varepsilon^{3}, & BD(\varepsilon^{2}-1) \\ BD(1-\varepsilon^{3}), & B^{2}+D^{2}\varepsilon^{2} \end{pmatrix},\quad U\cdot S^{3}\cdot T=\begin{pmatrix} -iD\varepsilon, & iB\varepsilon \\ iB\varepsilon^{4}, & iD\varepsilon^{4} \end{pmatrix}.\]
On inserting the values of \(B\) and \(D\) found in the meantime, we see that these two substitutions are equal. This gives us for \(U\) in terms of \(S\) and \(T\) the expression
\[U=T\cdot S^{2}\cdot T\cdot S^{3}\cdot T\cdot S^{2}.\tag{2}\]

Composing the substitutions \(S\), \(T\) and \(U\), we find the following \emph{normal representation of the icosahedral group,} corresponding to the arrangement of the icosahedron in the \(z\)-sphere described above
\[\begin{aligned} S^{\varkappa}&=\begin{pmatrix} \varepsilon^{3\varkappa}, & 0 \\ 0, & \varepsilon^{2\varkappa} \end{pmatrix},\quad S^{\varkappa}\cdot T\cdot S^{\lambda}=\begin{pmatrix} \varepsilon^{3(\varkappa+\lambda)}\frac{\varepsilon-\varepsilon^{4}}{\sqrt{5}}, & -\varepsilon^{3\varkappa+2\lambda}\frac{\varepsilon^{2}-\varepsilon^{3}}{\sqrt{5}} \\[7pt] -\varepsilon^{2\varkappa+3\lambda}\frac{\varepsilon^{2}-\varepsilon^{3}}{\sqrt{5}}, & -\varepsilon^{2(\varkappa+\lambda)}\frac{\varepsilon-\varepsilon^{4}}{\sqrt{5}} \end{pmatrix}, \\ U\cdot S^{\varkappa}&=\begin{pmatrix} 0, & -\varepsilon^{2\varkappa} \\ \varepsilon^{3\varkappa}, & 0 \end{pmatrix},\quad U\cdot S^{\varkappa}\cdot T\cdot S^{\lambda}=\begin{pmatrix} \varepsilon^{2\varkappa+3\lambda}\frac{\varepsilon^{2}-\varepsilon^{3}}{\sqrt{5}}, & \varepsilon^{2(\varkappa+\lambda)}\frac{\varepsilon-\varepsilon^{4}}{\sqrt{5}} \\[7pt] \varepsilon^{3(\varkappa+\lambda)}\frac{\varepsilon-\varepsilon^{4}}{\sqrt{5}}, & -\varepsilon^{3\varkappa+2\lambda}\frac{\varepsilon^{2}-\varepsilon^{3}}{\sqrt{5}} \end{pmatrix}, \end{aligned}\]
where \(\varkappa\) and \(\lambda\) are to run independently through the numbers 0, 1, 2, 3, 4. We have here in fact 60 distinct substitutions, which exhaust the group \(\mathfrak{G}_{60}\). Thus besides the identity substitution \(S^{0}=1\) we ought to be able to exhibit 15 substitutions of period 2, 20 of period 3 and 24 of period 5. The substitutions \(S\), \(S^{2}\), \(S^{3}\), \(S^{4}\) have period 5 and all five substitutions \(U\cdot S^{\varkappa}\) have \NFolio{FR2}{43}period 2. Thus of the 50 substitutions \(S^{\varkappa}\cdot T\cdot S^{\lambda}\), \(U\cdot S^{\varkappa}\cdot T\cdot S^{\lambda}\), 20 must have period 5, just as many period 3 and 10 period 2. In fact the following 10 substitutions have invariant \(j=0\) and hence period 2
\[S^{\varkappa}\cdot T\cdot S^{-\varkappa},\quad U\cdot S^{\varkappa}\cdot T\cdot S^{\varkappa},\quad \varkappa=0, 1, 2, 3, 4\]
and the 20 substitutions
\[S^{\varkappa}\cdot T\cdot S^{-\varkappa\pm 1},\quad U\cdot S^{\varkappa}\cdot T\cdot S^{\varkappa\mp 2},\quad \varkappa=0, 1, 2, 3, 4\]
have invariant \(j=\pm 1\) and hence period 3, while of the 20 substitutions
\[S^{\varkappa}\cdot T\cdot S^{-\varkappa\pm 2},\quad U\cdot S^{\varkappa}\cdot T\cdot S^{\varkappa\mp 1},\quad \varkappa=0, 1, 2, 3, 4\]
10 have the invariant \(\pm(\varepsilon+\varepsilon^{4})\) and the remaining 10 the invariant \(\mp(\varepsilon^{2}+\varepsilon^{3})\), so that all 20 have period 5.

Besides the cyclic divisors of \(\mathfrak{G}_{60}\) already listed in \GoV{I}{en-f-FR1-306}{I, 306} let us give here the noncyclic divisors of the icosahedral group as well. By \GoV{I}{en-f-FR1-308}{I, 308} there are no divisors \(\mathfrak{G}_{30}\). By Sylow's theorem (\GoV{I}{en-f-FR1-294}{I, 294}) a divisor \(\mathfrak{G}_{20}\) would contain only one cyclic divisor \(\mathfrak{G}_{5}\) (since it cannot contain all six \(\mathfrak{G}_{5}\)) and would moreover have to be its own normalizer (since otherwise it would be a normal divisor). Thus we should have three conjugate groups \(\mathfrak{G}_{20}\) and hence only three conjugate groups \(\mathfrak{G}_{5}\), whereas there are six of them. Thus no divisor \(\mathfrak{G}_{20}\) occurs. By the theorem of \Sp{Frobenius} (\GoV{I}{en-f-FR1-295}{I, 295}) a divisor \(\mathfrak{G}_{15}\) would contain one and only one divisor \(\mathfrak{G}_{5}\), which by the argument we have just given leads to a contradiction. A divisor \(\mathfrak{G}_{12}\) can be neither cyclic nor dihedral, since no cyclic groups \(\mathfrak{G}_{12}\) and \(\mathfrak{G}_{6}\) occur in \(\mathfrak{G}_{60}\). Thus a divisor \(\mathfrak{G}_{12}\) must be a tetrahedral group, and by \GoV{I}{en-f-FR1-307}{I, 307} there are five conjugate groups of this kind in \(\mathfrak{G}_{60}\), but no more. For \(\mathfrak{G}_{60}\) contains only five conjugate four-groups \(\mathfrak{G}_{4}\), and these have the groups \(\mathfrak{G}_{12}\) as their normalizers. Divisors \(\mathfrak{G}_{10}\) and \(\mathfrak{G}_{6}\) must be dihedral. We find at once six conjugate groups \(\mathfrak{G}_{10}\) and ten conjugate groups \(\mathfrak{G}_{6}\), which are the normalizers of the cyclic groups \(\mathfrak{G}_{5}\) and \(\mathfrak{G}_{3}\). If we add the five conjugate four-groups \(\mathfrak{G}_{4}\), we have now listed all the noncyclic divisors of \(\mathfrak{G}_{60}\). For later use let us put on record the theorem: \emph{The divisors of the icosahedral group of least index, namely index 5, are the five conjugate tetrahedral groups \(\mathfrak{G}_{12}\). Next in order, with the next higher index 6, come the six conjugate dihedral groups \(\mathfrak{G}_{10}\).}

\Head{\SecKey{1.2-s7}\HeadMark{1.2-h118}{§ 7. Extended Polyhedral Groups}§ 7. Extended Polyhedral Groups.}
As we saw on \Go{en-f-FR2-31}{p. 31} ff., the infinite group \(\mathfrak{G}\) of all rotations of the \(z\)-sphere about its center consists of all linear substitutions
\[\EqKey{en-eq-119-1}z'=\frac{(A+iB)z+(C+iD)}{(-C+iD)z+(A-iB)},\quad A^{2}+B^{2}+C^{2}+D^{2}=1\tag{1}\]
\NFolio{FR2}{44}with any real numbers \(A\), \(B\), \(C\), \(D\) satisfying the equation included in \Go{en-eq-119-1}{(1)}. This group admits an important extension, which we will first discuss without reference to the polyhedral groups. If from now on we take \(\overline{z}\) to mean the complex conjugate of \(z\), the transformation of each point \(z\) of the sphere into the point
\[\EqKey{en-eq-119-2}z'=\frac{-1}{\overline{z}},\tag{2}\]
which we will henceforth denote by \(\overline{S}_{0}\), carries every point of the sphere into the one diametrically opposite it\Fn{The transformation amounts to changing the signs of the three coordinates \(\xi\), \(\eta\), \(\zeta\) simultaneously. From this, with the help of equations \Go{en-eq-85-1}{(1)} and \Go{en-eq-85-3}{(3)} on \Go{en-f-FR2-29}{p. 29} ff., we easily find the expression for it by the substitution \Go{en-eq-119-2}{(2)}.}. For this reason let us call the transformation simply ``\emph{diametral symmetry}.'' A short calculation shows \emph{that diametral symmetry commutes with every substitution \(S\) included in the formula} \Go{en-eq-119-1}{(1)}\emph{.} Thus adjoining \(\overline{S}_{0}\) extends the group \(\mathfrak{G}\) to a group
\[\overline{\mathfrak{G}}=\mathfrak{G}+\overline{S}_{0}\cdot\mathfrak{G}\tag{3}\]
in which \(\mathfrak{G}\) is a normal divisor of index 2. The new substitutions are
\[\EqKey{en-eq-119-4}z'=\frac{(C+iD)\overline{z}-(A+iB)}{(A-iB)\overline{z}+(C-iD)}\tag{4}\]
or, as we write them to bring out the correspondence with \Go{en-eq-119-1}{(1)} more clearly, replacing \(A\), \(B\), \(C\), \(D\) by \(-C\), \(-D\), \(A\), \(B\),
\[\EqKey{en-eq-119-5}z'=\frac{(A+iB)\overline{z}+(C+iD)}{(-C+iD)\overline{z}+(A-iB)},\quad A^{2}+B^{2}+C^{2}+D^{2}=1.\tag{5}\]
We call them ``\emph{substitutions of the second kind}'' and in contrast to them we call the substitutions \Go{en-eq-119-1}{(1)} those of the ``\emph{first kind}.'' For the substitutions \Go{en-eq-119-5}{(5)} we use the symbols \(\overline{S}\), \(\overline{T}\), \(\cdots\).

If \(\overline{S}=\overline{S}_{0}\cdot S\) is to have period 2, we must have
\[\overline{S}^{2}=(\overline{S}_{0}\cdot S)^{2}=\overline{S}_{0}^{2}\cdot S^{2}=S^{2}=1,\tag{6}\]
so that \(S\) must either be the identity substitution, which leads to \(\overline{S}=\overline{S}_{0}\), or have period 2, which requires \(A\) in \Go{en-eq-119-4}{(4)} and hence \(C\) in \Go{en-eq-119-5}{(5)} to vanish. In the latter case we arrive at the substitution
\[\EqKey{en-eq-120-7}z'=\frac{(A+iB)\overline{z}+iD}{iD\overline{z}+(A-iB)},\quad A^{2}+B^{2}+D^{2}=1\tag{7}\]
which has the property of transforming every point of the circle
\[\EqKey{en-eq-120-8}D(x^{2}+y^{2})-2Bx+2Ay-D=0\tag{8}\]
\NFolio{FR2}{45}into itself. By \Go{en-f-FR2-30}{p. 30} the plane
\[\EqKey{en-eq-120-9}B\xi-A\eta+D\zeta=0\tag{9}\]
cuts this circle out on the sphere, so that it represents a great circle. By choosing \(A\), \(B\), \(D\) suitably we can in fact get any great circle we please. The substitution \Go{en-eq-120-7}{(7)} represents simply a \emph{reflection} (in the elementary sense) of the \(z\)-sphere in the diametral plane \Go{en-eq-120-9}{(9)} or in the great circle \Go{en-eq-120-8}{(8)} it cuts out. This is clear from the way \Go{en-eq-120-7}{(7)} is composed of a substitution \(S\) of period 2 and the diametral symmetry \(\overline{S}_{0}\). The circle \Go{en-eq-120-8}{(8)} is the ``equator'' for the two poles of the substitution \(S\). In the \(z\)-plane the transformation \Go{en-eq-120-7}{(7)} interchanges the inside and outside of the circle \Go{en-eq-120-8}{(8)}. We have here the transformation of the \(z\)-plane onto itself known as ``\emph{inversion}'' or ``\emph{transformation by reciprocal radii}'' or simply ``\emph{reflection}'' in the circle \Go{en-eq-120-8}{(8)}, and we call the circle \Go{en-eq-120-8}{(8)} the ``\emph{circle of inversion}'' or again the ``\emph{circle of symmetry}'' of the reflection\Fn{In \Go{en-eq-120-8}{(8)} we have all the circles of the \(z\)-plane that cut the ``unit circle,'' that is, the circle of radius 1 about the origin, in two diametrically opposite points. For further details cf. also ``Modulfunkt.'' I, 85 or ``Ellipt. Funkt.'' I, 73.}. \emph{Apart from the diametral symmetry \(\overline{S}_{0}\) the substitutions of the second kind} \Go{en-eq-119-5}{(5)} \emph{of period 2 are the reflections} \Go{en-eq-120-7}{(7)} \emph{in great circles.}

Since the diametral symmetry \(\overline{S}_{0}\) commutes with every substitution \Go{en-eq-119-1}{(1)}, adjoining \(\overline{S}_{0}\) to any polyhedral group \(\mathfrak{G}_{m}\) gives an ``\emph{extended polyhedral group}'' \(\overline{\mathfrak{G}}_{2m}=\mathfrak{G}_{m}+\overline{S}_{0}\cdot\mathfrak{G}_{m}\), in which the original group \(\mathfrak{G}_{m}\) is a normal divisor of index 2. That we can extend \(\mathfrak{G}_{m}\) is clear geometrically too. Diametral symmetry carries the octahedron and the icosahedron into themselves, and hence the extended groups \(\overline{\mathfrak{G}}_{48}\) and \(\overline{\mathfrak{G}}_{120}\) contain the reflections in all planes of symmetry of the polyhedron, as we will show in a moment for the icosahedron. Things stand differently with the tetrahedron, which \(\overline{S}_{0}\) carries into the opposite tetrahedron. The rotations of the original \(\mathfrak{G}_{12}\) carry the latter too into itself. Thus the only reflections that occur in the extended tetrahedral group \(\overline{\mathfrak{G}}_{24}\) are the three that interchange the tetrahedron and the opposite tetrahedron\Fn{There is a second extended tetrahedral group \(\overline{\mathfrak{G}}'_{24}\) which contains the six reflections in the six planes of symmetry of the tetrahedron. Cf. on this point ``Modulfunkt.'' I, 104. Both groups \(\overline{\mathfrak{G}}_{24}\) and \(\overline{\mathfrak{G}}'_{24}\) are contained in the extended octahedral group \(\overline{\mathfrak{G}}_{48}\).}.

Let us illustrate this by the example of greatest importance to us, the icosahedral group. By what we said above, the 15 substitutions of period 2 in \(\mathfrak{G}_{60}\) give the 15 reflections of the extended icosahedral group in the planes of symmetry of the icosahedron. \emph{The 15 corresponding great} \NFolio{FR2}{47}\emph{circles then give a division of the sphere into 120 spherical triangles with angles \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{5}\), alternately symmetric and congruent. We call this the ``icosahedral tessellation of the sphere'' and show it in} \Go{en-fig-FR2_046.3}{Fig. 3}\emph{.} Think of the \(z\)-sphere here as seen from above, so that the center of the figure is the origin \(z=0\). The vertices of the tessellation are the poles of the substitutions of \(\mathfrak{G}_{60}\). The 10 triangles about \(z=0\) correspond to one face of the dodecahedron, while 6 triangles about a pole of a substitution of period 3 give one face of the icosahedron.

\Figs{\OneFig{FR2_046.3}{3}}
\Figs{\OneFig{FR2_046.4}{4}}
\Go{en-fig-FR2_046.4}{Fig. 4} shows the stereographic projection of the icosahedral tessellation of the sphere onto the \(z\)-plane\Fn{In keeping with the next to last note, each of the 15 circles of symmetry here cuts the unit circle at two diametrically opposite points. In \Go{en-fig-FR2_046.4}{Fig. 4} look in particular for the 10 poles of the substitutions \(U\cdot S^{\varkappa}\) that lie on the unit circle.}. In \Go{en-fig-FR2_046.3}{Figs. 3} and \Go{en-fig-FR2_046.4}{4} we have hatched the triangles and left them blank by turns to make them stand out still more clearly as triangles. A substitution of the first kind in \(\overline{\mathfrak{G}}_{120}\) then always takes a hatched triangle into a hatched one again and likewise a blank triangle into a blank one. Substitutions of the second kind, on the other hand, interchange the two kinds of triangles. Make it clear to yourself that you can get the whole icosahedral tessellation of the sphere by starting with any one of the 120 triangles, reflecting it in its sides and carrying on the process of reflection further and further with the new triangles as they arise\Fn{For all further details, on the other polyhedral groups too, see ``Modulfunkt.'' I, 75, 104 and 197 ff.}.

\Head{\SecKey{1.2-s8}\HeadMark{1.2-h126}{§ 8. Domain of Discontinuity of a Group}§ 8. Domain of Discontinuity of a Group.}
Let \(\mathfrak{G}\) be one of the original or extended polyhedral groups. Taking up a term introduced on \Go{en-f-FR2-33}{p. 33}, we call two points \(z\) and \(z'\) ``\emph{equivalent}'' with respect to \(\mathfrak{G}\) if there is a substitution in \(\mathfrak{G}\) that takes \(z\) into \(z'\). This leads us to the definition of a fundamental concept introduced by \Sp{Klein}: \emph{We call a ``domain of discontinuity'' of the group \(\mathfrak{G}\)} [written ``\textbf{DB}'' for short\Fn{As in \GoV{I}{en-f-FR1-87}{I, 87} ff. we mark regions by bold type.}] \emph{a region of the \(z\)-plane or the \(z\)-sphere that contains for each point \(z\) one and only one point equivalent to it with respect to \(\mathfrak{G}\)}\Fn{\Sp{Klein} originally used the name ``fundamental polygon'' of a group, cf. ``Ges. Abh.'' III, 35. Later the term ``fundamental domain'' was used in a somewhat more general sense, cf. ``Ges. Abh.'' III, 637 and ``Aut. Funkt.'' II, 4.}. As a first illustration take the extended icosahedral group \(\overline{\mathfrak{G}}_{120}\). Any single triangle picked out at will from the icosahedral tessellation of the sphere is a \textbf{DB} of \(\overline{\mathfrak{G}}_{120}\), for example the \NFolio{FR2}{48}hatched triangle that lies immediately along the positive real \(z\)-axis at the origin \(z=0\) and has for vertices the poles of the substitutions \(S\), \(T\) and \(T\cdot S\) at
\[\EqKey{en-eq-127-1}\left\{\begin{aligned} z_{0}=0,\quad z_{1}&=-\frac{1+\sqrt{5}}{2}+\sqrt{\frac{5+\sqrt{5}}{2}}, \\ z_{2}&=\varepsilon^{2}\left(\frac{3+\sqrt{5}}{4}-\sqrt{\frac{15+3\sqrt{5}}{8}}\right) \end{aligned}\right..\tag{1}\]
Indeed no two distinct points of this triangle are equivalent, while on the other hand any point of a blank or hatched triangle is equivalent to the corresponding point of the triangle we have picked out.

We can form a \textbf{DB} for the original icosahedral group \(\mathfrak{G}_{60}\) by joining to the triangle just picked out its mirror image across the real \(z\)-axis. Thus as a \textbf{DB} of \(\mathfrak{G}_{60}\) we get the \emph{pair of triangles} of the icosahedral tessellation of the sphere that has besides the vertices \Go{en-eq-127-1}{(1)} the vertex
\[\overline{z}_{2}=\varepsilon^{3}\left(\frac{3+\sqrt{5}}{4}-\sqrt{\frac{15+3\sqrt{5}}{8}}\right)\tag{2}\]
conjugate to \(z_{2}\) and forming one pole of the substitution \(S\cdot T\). Here, however, we must make one reservation. Any two corresponding boundary points on the sides \(z_{0}z_{2}\) and \(z_{0}\overline{z}_{2}\) of the pair of triangles are equivalent, since \(S\) transforms one into the other, and likewise any two corresponding boundary points on the sides \(z_{1}z_{2}\) and \(z_{1}\overline{z}_{2}\) are equivalent, since \(T\) transforms them into one another. We get round this difficulty by counting as part of the pair of triangles, say, only the boundary points on the two sides \(z_{0}z_{2}\) and \(z_{1}z_{2}\) and none of the others. Then in fact each point \(z\) is equivalent to one and only one point of the pair of triangles with respect to the group \(\mathfrak{G}_{60}\).

If we cut off any piece of the \textbf{DB} of a group \(\mathfrak{G}\) and replace it by an equivalent piece, the region modified in this way is still a \textbf{DB} of the group. In this sense we speak of a ``\emph{permitted modification}'' of a \textbf{DB}. In particular, for one of our polyhedral groups of the \emph{first} kind, that is, one not yet extended by substitutions of the second kind, we can always make a permitted modification in such a way that the \textbf{DB} remains a connected region, that is, one consisting of a single piece. In view of later applications let us illustrate this first on the \textbf{DB} of the tetrahedral group \(\mathfrak{G}_{12}\), which we suppose given in the normal form \Go{en-eq-106-4}{(4)}, \Go{en-eq-106-6}{(6)} on \Go{en-f-FR2-37}{p. 37} ff.

If by diametral symmetry we extend \(\mathfrak{G}_{12}\) to \(\overline{\mathfrak{G}}_{24}\), we find in \(\overline{\mathfrak{G}}_{24}\) three \NFolio{FR2}{49}reflections corresponding to the substitutions \Go{en-eq-106-4}{(4)} on \Go{en-f-FR2-37}{p. 37}. The circles of symmetry of these reflections are cut out on the sphere by the three coordinate planes \(\xi=0\), \(\eta=0\), \(\zeta=0\). We get the division of the sphere into eight octants belonging to the four-group \(\overline{\mathfrak{G}}_{8}\) extended by diametral symmetry. \Go{en-fig-FR2_049.5}{Fig. 5} shows the projection onto the \(z\)-plane, where we have alternately hatched the octants and left them blank. If we join the center of each octant to its three vertices by great circles\Fn{Drawn in heavy lines in \Go{en-fig-FR2_049.5}{Fig. 5}.}, each octant breaks up into three triangles equivalent with respect to \(\mathfrak{G}_{12}\). Any one of these triangles, for instance the one marked \(ABC\) in \Go{en-fig-FR2_049.5}{Fig. 5}, is a \textbf{DB} of \(\overline{\mathfrak{G}}_{24}\), and for a \textbf{DB} of \(\mathfrak{G}_{12}\) we can use, for example, the pair of triangles \(ABCD\). Here, to be sure, the boundary points are again equivalent in pairs. In fact the sides \(AB\) and \(AD\) go over into \(CB\) and \(CD\), respectively, under these substitutions in \(\mathfrak{G}_{12}\)
\[\EqKey{en-eq-130-3}\begin{pmatrix} \frac{1+i}{2}, & \frac{1+i}{2} \\[7pt] -\frac{1-i}{2}, & \frac{1-i}{2} \end{pmatrix},\quad \begin{pmatrix} \frac{1-i}{2}, & \frac{1-i}{2} \\[7pt] -\frac{1+i}{2}, & \frac{1+i}{2} \end{pmatrix}.\tag{3}\]
\Go{en-fig-FR2_049.6}{Fig. 6} now shows a \textbf{DB} of \(\mathfrak{G}_{12}\) that arises by a permitted modification from the \textbf{DB} just constructed. For clarity we have chosen a slightly larger scale. The equivalent pieces \(CC'B\) and \(CC''D\) have taken the place of \(AA'B\) and \(AA'D\). The \textbf{DB} of \(\mathfrak{G}_{12}\) is now the pentagon \(A'BC'C''D\). Here again the substitutions \Go{en-eq-130-3}{(3)} take the sides \(A'B\) and \(A'D\) into \(C'B\) and \(C''D\), respectively, and the first substitution \Go{en-eq-106-4}{(4)} on \Go{en-f-FR2-37}{p. 37} transforms the two halves \(CC'\) and \(CC''\) of the fifth side into one another.

\Figs{\OneFig{FR2_049.5}{5}}
\Figs{\OneFig{FR2_049.6}{6}}
\NFolio{FR2}{50}\Head{\SecKey{1.2-s9}\HeadMark{1.2-h133}{§ 9. Homogeneous Polyhedral Groups}§ 9. Homogeneous Polyhedral Groups.}
We now go back from the inhomogeneous substitutions to the homogeneous ones
\[z_{1}'=\alpha z_{1}+\beta z_{2},\quad z_{2}'=\gamma z_{1}+\delta z_{2},\quad \alpha\delta-\beta\gamma=1\tag{1}\]
which we continue to write in unimodular form and for which we keep the symbolic notation \(S=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\). Thus we now distinguish from the individual substitution \(S=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) the substitution \(\begin{pmatrix} -\alpha, & -\beta \\ -\gamma, & -\delta \end{pmatrix}\), which we may denote by \(-S\). Composition with the substitution \(\begin{pmatrix} -1, & 0 \\ 0, & -1 \end{pmatrix}\), which for brevity we will denote by \(-1\), takes \(S\) into \(-S\). By the law \Go{en-eq-11-6}{(6)} on \Go{en-f-FR2-3}{p. 3} for composing two substitutions, or again by going back to the normal form \Go{en-eq-34-11}{(11)} on \Go{en-f-FR2-11}{p. 11}, we easily prove the theorem: \emph{The substitution \(-1\) alone has period 2, and further the period is 3, 4, 5, 6, 8, 10 according as the invariant of the substitution has the respective values}
\[j=-1, 0,\quad \frac{-1\pm\sqrt{5}}{2}, 1, \pm\sqrt{2},\quad \frac{1\pm\sqrt{5}}{2}.\tag{2}\]

Now let \(\mathfrak{G}_{m}\) be any one of our polyhedral groups. To each of its (inhomogeneous) substitutions \(S\) we assign the two homogeneous substitutions \(S\) and \(-S\). Since the substitution \(-1\) commutes with every substitution \(S\), \emph{the homogeneous substitutions we get in this way form a group \(\mathfrak{G}_{2m}\) of twice the order \(2m\), homomorphic in the sense of} \GoV{I}{en-f-FR1-277}{I, 277} \emph{to \(\mathfrak{G}_{m}\) in a} 1-2-\emph{valued correspondence, which we will call a ``homogeneous polyhedral group.''} In \(\mathfrak{G}_{2m}\) the two substitutions 1 and \(-1\) give a normal divisor \(\mathfrak{G}_{2}\) whose complementary group is of course again the ``inhomogeneous polyhedral group'' \(\mathfrak{G}_{m}\).

As for the structure of these homogeneous polyhedral groups, \emph{apart from the cyclic groups they are all of new types.} The homogeneous cyclic group \(\mathfrak{G}_{2m}\), which in the normal representation we can generate from the substitution
\[\EqKey{en-eq-136-3}z_{1}'=e^{\frac{\pi i}{m}}z_{1},\quad z_{2}'=e^{-\frac{\pi i}{m}}z_{2}\tag{3}\]
is again cyclic.

The homogeneous dihedral group \(\mathfrak{G}_{4n}\), which in keeping with the normal representation \Go{en-eq-103-2}{(2)} on \Go{en-f-FR2-36}{p. 36} we can generate from the two substitutions
\[\EqKey{en-eq-137-4}\left\{\begin{aligned} z_{1}'&=e^{\frac{\pi i}{n}}z_{1},\quad z_{2}'=e^{-\frac{\pi i}{n}}z_{2}, \\ z_{1}'&=-z_{2},\quad z_{2}'=z_{1} \end{aligned}\right.\tag{4}\]
contains a cyclic normal divisor generated by the first substitution \Go{en-eq-137-4}{(4)} and \(n\) divisors \(\mathfrak{G}_{4}\). These \(n\) groups \(\mathfrak{G}_{4}\) are \NFolio{FR2}{51}all conjugate for odd \(n\), while for even \(n\) they give two systems of \(\frac{1}{2}n\) conjugate divisors each. For \(n=2\) we come to the homogeneous four-group \(\mathfrak{G}_{8}\), which we can generate from the two substitutions
\[S=\begin{pmatrix} i, & 0 \\ 0, & -i \end{pmatrix},\quad T=\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix}.\tag{5}\]
This \(\mathfrak{G}_{8}\), though not commutative\Fn{For instance \(S\cdot T\neq T\cdot S\).}, contains only normal divisors, namely three \(\mathfrak{G}_{4}\) and a divisor \(\mathfrak{G}_{2}\) common to them. We call \(\mathfrak{G}_{8}\) the ``\emph{quaternion group}'' because of its relation to Hamilton's calculus of quaternions\Fn{Compare the rules for composing the three substitutions \(S\), \(T\), \(U=S\cdot T\) with the rules for multiplying the three units \(i\), \(j\), \(k\) in the calculus of quaternions.}. It is the smallest example of a ``\emph{Hamiltonian group}.'' This is the name \Sp{Dedekind}\Fn{``Über Gruppen, deren sämtliche Teiler Normalteiler sind'', Math. Ann. vol. 48.} gives to every group that, without being commutative, has only normal divisors.

The maximal cyclic divisors of the homogeneous tetrahedral group \(\mathfrak{G}_{24}\) are four conjugate groups \(\mathfrak{G}_{6}\) and three conjugate groups \(\mathfrak{G}_{4}\), which as homogeneous groups correspond to the maximal cyclic divisors of the inhomogeneous tetrahedral group. The same holds for the homogeneous groups of the octahedron and the icosahedron.

In general we must distinguish two kinds of divisors of the homogeneous polyhedral groups, those that contain the substitution \(-1\) and so stand in a 1-2-valued homomorphic correspondence with the corresponding divisors of the inhomogeneous groups, and those that do not contain \(-1\) and hence are \emph{isomorphic} to the corresponding inhomogeneous divisors. Groups of the second kind, which thus contain no similarity transformations (apart of course from 1), are called ``\emph{pure}'' groups. By Sylow's theorem (cf. \GoV{I}{en-f-FR1-291}{I, 291}) every divisor \(\mathfrak{G}_{\mu}\) of even order \(\mu\) of one of our groups contains a divisor \(\mathfrak{G}_{2}\), and the only such divisor there is consists of the substitutions \(-1\) and 1. On the other hand, every divisor \(\mathfrak{G}_{\mu}\) containing this \(\mathfrak{G}_{2}\) has even order \(\mu\). Thus all divisors \(\mathfrak{G}_{\mu}\) of even order \(\mu\) belong to the first kind, and all divisors of odd order \(\mu\) to the second kind, that is, to the pure groups.

Now the only divisors of odd order that occur in the inhomogeneous polyhedral groups are the \emph{cyclic} divisors \(\mathfrak{G}_{\mu}\) of \emph{odd} order \(\mu\). In keeping with \Go{en-eq-136-3}{(3)} we can generate the corresponding homogeneous group \(\mathfrak{G}_{2\mu}\) from the substitution
\[z_{1}'=e^{\frac{\pi i}{\mu}}z_{1},\quad z_{2}'=e^{-\frac{\pi i}{\mu}}z_{2}.\tag{6}\]
In this \(\mathfrak{G}_{2\mu}\) we can in fact point out at once a divisor isomorphic to the inhomogeneous group \(\mathfrak{G}_{\mu}\). It has simply the generating substitution
\[z_{1}'=-e^{\frac{\pi i}{\mu}}z_{1},\quad z_{2}'=-e^{-\frac{\pi i}{\mu}}z_{2}\tag{7}\]
\NFolio{FR2}{52}\emph{The divisors contained in the homogeneous polyhedral groups \(\mathfrak{G}_{2m}\) stand in a} 1-2-\emph{valued homomorphic correspondence with the corresponding divisors of the inhomogeneous groups \(\mathfrak{G}_{m}\), with the sole exception of the cyclic divisors of odd order of \(\mathfrak{G}_{2m}\), which are isomorphic to the corresponding cyclic divisors of \(\mathfrak{G}_{m}\).}

To return to the original plan at the beginning of this chapter (\Go{en-f-FR2-24}{p. 24}), it would now remain to combine the homogeneous groups we have found with cyclic groups \(\mathfrak{G}_{\lambda}\) of similarity transformations
\[z_{1}'=e^{\frac{2i\pi}{\lambda}k}z_{1},\quad z_{2}'=e^{\frac{2i\pi}{\lambda}k}z_{2},\quad k=0, 1, 2, \cdots, \lambda-1.\tag{8}\]
But the groups that arise in this way hold no particular interest for us in what follows.

\selectlanguage{english}\frenchspacing
\UnitStart{1.3}{PART ONE, CHAPTER 3}{1.3. The Icosahedral Equation and Its Resolvents}
\Source{Braunschweig: Vieweg, 1926, pp.~52--75}
\PaperTitle{Chapter Three.\NL The Icosahedral Equation and Its Resolvents.}
\Head{\SecKey{1.3-s1}\HeadMark{1.3-h142}{§ 1. Invariants of the Icosahedral Group}§ 1. Invariants of the Icosahedral Group.}
We can easily set up the invariants of the homogeneous polyhedral groups \(\mathfrak{G}_{2m}\) and the corresponding form problems by the general rules on \Go{en-f-FR2-15}{p. 15} ff. But these form problems are by no means all of equal importance to us. For it was easy to recognize in the polyhedral groups, with the sole exception of the icosahedral group, ``metacyclic groups'' (cf. \GoV{I}{en-f-FR1-284}{I, 284}). The inhomogeneous icosahedral group \(\mathfrak{G}_{60}\), however, gives us precisely the first of those simple nonmetacyclic groups whose closer algebraic study was, according to the introduction (\Go{en-f-FR2-1}{p. 1}), to be the subject of our new developments. Accordingly we turn at once to the icosahedral group\Fn{For the other groups see ``Ikos.'', p. 62 ff.}.

If according to the prescription on \Go{en-f-FR2-16}{p. 16} we construct absolute invariants of the icosahedral group \(\mathfrak{G}_{60}\) as products of ``equivalent'' linear forms, that is, forms that arise from one of their number by the substitutions of the group, we arrive at forms of degree \(60\) whose zeros are 60 equivalent points \(z\) of the icosahedral tessellation of the sphere. In keeping with the discussion on \Go{en-f-FR2-16}{p. 16} we have three special cases to mention here. If the 60 equivalent points draw together in threes at the centers of the 20 faces of the icosahedron, the form is the cube of a form of degree \(20\) which we will call \(\varphi(z_{1}, z_{2})\) and which may as yet be only a relative invariant. In the same way we arrive at an invariant \(\psi(z_{1}, z_{2})\) of degree \(30\) whose zeros are the 30 midpoints of the edges of the icosahedron and finally at a form \NFolio{FR2}{53}\(\chi(z_{1}, z_{2})\) of degree \(12\) whose zeros are the 12 vertices of the icosahedron. We will call these three invariants the ``\emph{ground forms}'' of the icosahedron.

To test whether the ground forms are relative or absolute invariants and to write them down explicitly, let us suppose that we have the icosahedral group in the normal form of \Go{en-f-FR2-42}{p. 42} and keep the notation \(S\), \(T\) and \(U\) for the substitutions so named there. Since as a homogeneous substitution \(T\) has period 4 but \(T^{2}=-1\), the form \(\chi(z_{1}, z_{2})\), for instance, being of even degree, can at most change sign under \(T\). Yet the fifth power of \(\chi(z_{1}, z_{2})\) is absolutely invariant, so that under any substitution of the group \(\chi(z_{1}, z_{2})\) itself can take on at most a fifth root of unity as a factor. Thus \(\chi(z_{1}, z_{2})\) remains absolutely invariant under \(T\). Likewise we find that \(\chi(z_{1}, z_{2})\) remains unchanged under \(S\cdot T\). But then this form is also invariant under \(S=(S\cdot T)\cdot T^{-1}\) and hence under all substitutions of the group, since we can generate the group from \(S\) and \(T\). We proceed in the same way with the other two forms. \emph{The three ground forms \(\psi\), \(\varphi\), \(\chi\) of the icosahedron are absolute invariants of the icosahedral group.}

By \Go{en-f-FR2-15}{p. 15} every covariant of a ground form is itself again an invariant of \(\mathfrak{G}_{60}\). By \GoV{I}{en-f-FR1-131}{I, 131} we have such a covariant in the \Sp{Hess}ian determinant of the ground form \(\chi(z_{1}, z_{2})\) of degree \(12\). This \Sp{Hess}ian determinant is of degree \(20\) and must therefore lead to the ground form \(\varphi(z_{1}, z_{2})\). For this is the only invariant of degree \(20\) apart from a constant factor, which for the moment we may still allow ourselves to insert throughout in our forms. Further, by \GoV{I}{en-eq-383-11}{(11)} in \GoV{I}{en-f-FR1-131}{I, 131} we have an invariant of degree \(30\) in the Jacobian of \(\varphi(z_{1}, z_{2})\) and \(\chi(z_{1}, z_{2})\). This must then lead to the ground form \(\psi(z_{1}, z_{2})\), which as the only invariant of degree 30 is again uniquely determined apart from a constant factor. Reserving the right to insert suitable factors, let us record the theorem: \emph{The ground form \(\varphi(z_{1}, z_{2})\) is the \Sp{Hess}ian determinant of \(\chi(z_{1}, z_{2})\), while the ground form \(\psi(z_{1}, z_{2})\) is the Jacobian of \(\varphi(z_{1}, z_{2})\) and \(\chi(z_{1}, z_{2})\).}

To find the actual form \(\chi(z_{1}, z_{2})\) note that the ``linear form'' \(z_{1}\) has its zero at a vertex of the icosahedron. Accordingly, apart from constant factors, the substitutions of the homogeneous icosahedral group take it into only 12 distinct linear forms
\[z_{1},\quad z_{2},\quad (\varepsilon-\varepsilon^{4})\varepsilon^{3\varkappa}z_{1}-(\varepsilon^{2}-\varepsilon^{3})\varepsilon^{2\varkappa}z_{2},\quad (\varepsilon^{2}-\varepsilon^{3})\varepsilon^{3\varkappa}z_{1}+(\varepsilon-\varepsilon^{4})\varepsilon^{2\varkappa}z_{2}\]
with \(\varkappa=0,\penalty300  1,\penalty300  2,\penalty300  3,\penalty300  4\), as the normal form of the icosahedral group given on \Go{en-f-FR2-42}{p. 42} shows. We divide the product of these twelve forms by the factor \(-25\sqrt{5}\) and so get the ground form
\[\EqKey{en-eq-147-1}\chi(z_{1}, z_{2})=z_{1}z_{2}(z_{1}^{10}+11z_{1}^{5}z_{2}^{5}-z_{2}^{10}).\tag{1}\]
\NFolio{FR2}{54}By the last theorem we then go on to express the forms \(\varphi(z_{1}, z_{2})\) and \(\psi(z_{1}, z_{2})\) as follows
\[\varphi(z_{1}, z_{2})=\frac{-1}{121}\begin{vmatrix} \frac{\partial^{2}\chi}{\partial z_{1}^{2}}, & \frac{\partial^{2}\chi}{\partial z_{1}\partial z_{2}} \\[7pt] \frac{\partial^{2}\chi}{\partial z_{2}\partial z_{1}}, & \frac{\partial^{2}\chi}{\partial z_{2}^{2}} \end{vmatrix},\quad \psi(z_{1}, z_{2})=\frac{1}{20}\begin{vmatrix} \frac{\partial\varphi}{\partial z_{1}}, & \frac{\partial\varphi}{\partial z_{2}} \\[7pt] \frac{\partial\chi}{\partial z_{1}}, & \frac{\partial\chi}{\partial z_{2}} \end{vmatrix}\tag{2}\]
and from \Go{en-eq-147-1}{(1)} we easily find in this way the following expressions for the two ground forms \(\varphi\) and \(\psi\)
\[\varphi(z_{1}, z_{2})=(z_{1}^{20}+z_{2}^{20})-228(z_{1}^{15}z_{2}^{5}-z_{1}^{5}z_{2}^{15})+494z_{1}^{10}z_{2}^{10}\tag{3}\]
\[\left\{\begin{aligned} \psi(z_{1}, z_{2})&=(z_{1}^{30}+z_{2}^{30})+522(z_{1}^{25}z_{2}^{5}-z_{1}^{5}z_{2}^{25}) \\ &-10005(z_{1}^{20}z_{2}^{10}+z_{1}^{10}z_{2}^{20}). \end{aligned}\right.\tag{4}\]

With the aid of two parameters \(a\), \(b\), not both zero, form from \(\varphi\) and \(\psi\) the family of forms of degree \(60\)
\[\EqKey{en-eq-148-5}a\varphi(z_{1}, z_{2})^{3}+b\psi(z_{1}, z_{2})^{2}.\tag{5}\]
We can then choose the ratio \(a:b\) of the parameters \(a\), \(b\) in one and only one way so that the form \Go{en-eq-148-5}{(5)} vanishes at any prescribed point of the \textbf{DB} of the icosahedral group (cf. \Go{en-f-FR2-48}{p. 48}), since this requirement gives an equation of the first degree for \(a\), \(b\) with coefficients that do not both vanish. Now the form \Go{en-eq-148-5}{(5)}, being of degree \(60\), has 60 zeros in all on the \(z\)-sphere, which, since \Go{en-eq-148-5}{(5)} is an invariant, represent 60 points equivalent with respect to \(\mathfrak{G}_{60}\). For \(b=0\) these 60 points coincide in threes at the 20 face centers of the icosahedron and for \(a=0\) in pairs at the 30 midpoints of the edges. Our next task is to find how to choose \(a\) and \(b\) so that the 60 zeros coincide in fives at the 12 vertices of the icosahedron. In this case the form \Go{en-eq-148-5}{(5)} gives, apart from a constant factor \(c\), the fifth power of \(\chi(z_{1}, z_{2})\), so that the equation
\[a\varphi(z_{1}, z_{2})^{3}+b\psi(z_{1}, z_{2})^{2}=c\chi(z_{1}, z_{2})^{5}\]
holds identically. Since \(a\neq 0\), we may put \(a=1\). Then we have further \(b=-1\), since \(\chi\) vanishes with \(z_{2}\) and the expression on the left must therefore contain no term independent of \(z_{2}\). Finally put \(z_{1}=1\), \(z_{2}=1\) and thus \(\varphi=4\cdot 124\), \(\psi=-8\cdot 2501\), \(\chi=11\). This gives \(c=-12^{3}\). \emph{Thus the one identical relation that by} \Go{en-f-FR2-19}{p. 19} \emph{holds between the three invariants \(\varphi\), \(\psi\) and \(\chi\) is given by}
\[\EqKey{en-eq-148-6}\varphi^{3}-\psi^{2}+12^{3}\chi^{5}=0.\tag{6}\]

\NFolio{FR2}{55}In agreement with the discussion on \Go{en-f-FR2-18}{p. 18} we have further the theorem: \emph{Every invariant \(J(z_{1}, z_{2})\) of the icosahedral group can be expressed by means of the three ground forms \(\varphi\), \(\psi\), \(\chi\) in the form}
\[\EqKey{en-eq-149-7}J(z_{1}, z_{2})=c\varphi^{k}\psi^{l}\chi^{m}\prod_{\nu=1}^{n}(a_{\nu}\varphi^{3}+b_{\nu}\psi^{2})\tag{7}\]
\emph{.} For its zeros determine the invariant apart from a constant factor \(c\). But the system of these zeros goes over into itself under all rotations of the icosahedral group. The expression \Go{en-eq-149-7}{(7)} rests on the assumption that at each face center of the icosahedron we have a zero of multiplicity \(k\), at each midpoint of an edge one of multiplicity \(l\) and at each vertex one of multiplicity \(m\), while besides these we have in the \textbf{DB} of \(\mathfrak{G}_{60}\) a further \(n\) simple zeros, which may, however, also come together to form zeros of higher order.

\Head{\SecKey{1.3-s2}\HeadMark{1.3-h150}{§ 2. The Form Problem of the Icosahedral Group}§ 2. The Form Problem of the Icosahedral Group.}
By the rules on \Go{en-f-FR2-20}{p. 20} ff. we are to state the form problem of the icosahedral group \(\mathfrak{G}_{120}\) as follows. Three complex numbers \(u\), \(v\), \(w\) are prescribed, subject to the condition
\[u^{3}-v^{2}+12^{3}w^{5}=0\tag{1}\]
but otherwise at our free disposal, and we are then to solve the three equations
\[\varphi(z_{1}, z_{2})=u,\quad \psi(z_{1}, z_{2})=v,\quad \chi(z_{1}, z_{2})=w\tag{2}\]
for \(z_{1}\), \(z_{2}\). The general discussion on \Go{en-f-FR2-21}{p. 21} ff. has already fully described the algebraic character of this problem. Since the coefficients of the ground forms are rational integers, the function field we must take as our starting point is
\[(\mathfrak{R}, u, v, w)\tag{3}\]
where \(\mathfrak{R}\) is the field of rational numbers. We then have the theorem: \emph{The form problem of the icosahedral group \(\mathfrak{G}_{120}\) has 120 solutions \(z_{1}\), \(z_{2}\), which, after the necessary adjunctions of numerical irrationalities, we can calculate rationally from any one of them, namely by means of the 120 substitutions of \(\mathfrak{G}_{120}\).} The normal form of \(\mathfrak{G}_{120}\) shows \emph{that to express all the solutions in terms of one it is necessary and sufficient to adjoin the primitive fifth root of unity \(\varepsilon\) as a numerical irrationality.}

In the function field \((\mathfrak{R},\penalty300  \varepsilon,\penalty300  u,\penalty300  v,\penalty300  w)\) the form problem is equivalent to the problem of solving a normal equation of degree \(120\) whose Galois group is isomorphic to the homogeneous icosahedral group \(\mathfrak{G}_{120}\). Now the composition series of this \(\mathfrak{G}_{120}\) is given by \(\mathfrak{G}_{120}\), \(\mathfrak{G}_{2}\), \(\mathfrak{G}_{1}\), where \(\mathfrak{G}_{2}\) is the normal divisor consisting of the two substitutions 1 and \(-1\). For to any normal divisor of \(\mathfrak{G}_{120}\) there corresponds \NFolio{FR2}{56}under the 1-2-valued correspondence of \(\mathfrak{G}_{120}\) with the inhomogeneous \(\mathfrak{G}_{60}\) a normal divisor of \(\mathfrak{G}_{60}\) again. But \(\mathfrak{G}_{60}\) has only the normal divisors \(\mathfrak{G}_{60}\) and \(\mathfrak{G}_{1}\), of which the latter gives the group \(\mathfrak{G}_{2}\) just mentioned. The corresponding complementary group \(\overline{\mathfrak{G}}_{60}=\mathfrak{G}_{120}/\mathfrak{G}_{2}\) is isomorphic to the inhomogeneous icosahedral group\Fn{While \(\mathfrak{G}_{60}\) is isomorphic to the alternating permutation group of degree five, \(\mathfrak{G}_{120}\), as we see, has nothing to do with the symmetric permutation group of this degree.}.

By the principles of Galois theory (\GoV{I}{en-f-FR1-383}{I, 383} ff.) we can thus break up the solution of the form problem of the icosahedral group, or the solution of the equivalent normal equation of degree \(120\), into two steps: \emph{Once we have solved a normal equation of degree \(60\) with the simple Galois group \(\mathfrak{G}_{60}\), we have only to extract a square root, corresponding to \(\mathfrak{G}_{2}\).}

To construct the equation of degree \(60\) form from \(z_{1}\), \(z_{2}\) the quotient \(z=z_{1}:z_{2}\), which is invariant under \(\mathfrak{G}_{2}\). This brings us back to the inhomogeneous group \(\mathfrak{G}_{60}\). Correspondingly, from the ground forms of the icosahedral group construct the fractional function
\[\EqKey{en-eq-154-4}Z=-\frac{\varphi^{3}}{12^{3}\chi^{5}}=1-\frac{\psi^{2}}{12^{3}\chi^{5}}\tag{4}\]
of dimension zero in \(z_{1}\), \(z_{2}\), which thus depends on \(z\) alone. Expanding, we can combine the two expressions for \(Z\) given in \Go{en-eq-154-4}{(4)} in the proportion
\[\EqKey{en-eq-154-5}\begin{aligned} Z:(Z-1):1&=\left((z^{20}+1)-228(z^{15}-z^{5})+494z^{10}\right)^{3} \\ &:\left((z^{30}+1)+522(z^{25}-z^{5})-10005(z^{20}+z^{10})\right)^{2} \\ &:-12^{3}\left(z(z^{10}+11z^{5}-1)\right)^{5}. \end{aligned}\tag{5}\]

Here we have before us the ``\emph{icosahedral equation}'' that stands at the center of \Sp{Klein}'s theory of the icosahedron\Fn{Cf. ``Ikos.'', p. 60 ff.}. It is \emph{irreducible in the function field \((\mathfrak{R}, \varepsilon, Z)\)} and remains irreducible even on adjoining further ``numerical'' irrationalities (cf. \Go{en-f-FR2-21}{p. 21} ff.). It is a \emph{normal equation} with a Galois group isomorphic to the icosahedral \(\mathfrak{G}_{60}\), and all its roots can be calculated from a first one of them by the sixty substitutions of the inhomogeneous icosahedral group.

Once we have solved the icosahedral equation \Go{en-eq-154-5}{(5)}, all that remains to settle the form problem is to extract a square root. For this purpose we can start from the equation
\[\frac{\varphi(z_{1}, z_{2})\chi(z_{1}, z_{2})}{\psi(z_{1}, z_{2})}=z_{2}^{2}\frac{\varphi(z, 1)\chi(z, 1)}{\psi(z, 1)}.\]
\NFolio{FR2}{57}Thus the square root in question is
\[\EqKey{en-eq-156-6}z_{2}=\pm\sqrt{\frac{uw\psi(z, 1)}{v\varphi(z, 1)\chi(z, 1)}}\tag{6}\]
where we must insert for \(z\) a solution of the icosahedral equation.

In keeping with the rational coefficients of the icosahedral equation \Go{en-eq-154-5}{(5)} we must take the function field \((\mathfrak{R}, Z)\) as our starting point in treating this equation algebraically. Along with the two roots \(z\) and \(\varepsilon z\) of this equation the Galois splitting field of the icosahedral equation contains their quotient \(\varepsilon\) as well, \emph{so that the primitive fifth root of unity \(\varepsilon\) is a ``natural'' irrationality of the icosahedral equation.} Thus the Galois splitting field of the icosahedral equation is simply the field \((\mathfrak{R}, \varepsilon, z)\). For this field contains \((\mathfrak{R}, Z)\) as a proper subfield, and all sixty solutions of the icosahedral equation lie in it. \emph{Over \((\mathfrak{R}, Z)\), then, \((\mathfrak{R}, \varepsilon, z)\) is a field of degree \(4\cdot 60\), and accordingly before we adjoin \(\varepsilon\) the icosahedral equation} \Go{en-eq-154-5}{(5)} \emph{has a Galois group \(\mathfrak{G}_{240}\) of order 240 in which \(\mathfrak{G}_{60}\) is a normal divisor of index 4.} We get \(\mathfrak{G}_{240}\) from \(\mathfrak{G}_{60}\) written as a permutation group by adjoining the cyclic group \(\mathfrak{G}_{4}\) which we generate by repeatedly replacing \(\varepsilon\) by \(\varepsilon^{2}\). Under this replacement the icosahedral substitutions (cf. \Go{en-f-FR2-42}{p. 42}) go over into one another, so that \(\mathfrak{G}_{60}\) is indeed a normal divisor.

In this connection we can give an important interpretation of the group \(\mathfrak{G}_{60}\) in the theory of functions. By \Go{en-eq-154-5}{(5)}, \(Z\) is a function of degree \(60\) of \(z\) in such a way that to any prescribed complex value \(Z\) there belongs a system of 60 points \(z\) of the \(z\)-sphere equivalent with respect to \(\mathfrak{G}_{60}\) at which the rational function in question takes the prescribed value \(Z\). In general these 60 points are all distinct. Only for \(Z=0\) do the 60 equivalent points \(z\) coincide in threes at the 20 face centers of the icosahedron (zeros of the ground form \(\varphi\)), for \(Z=1\) they coincide in twos at the 30 midpoints of the edges and for \(Z=\infty\) in fives at the 12 vertices of the icosahedron. If then we map the \(z\)-sphere by means of the function \(Z\) onto the \(Z\)-plane, we arrive at a \emph{60-sheeted Riemann surface over the \(Z\)-plane,} each sheet of which corresponds to a pair of triangles of the icosahedral tessellation of the sphere. This surface is branched only at \(Z=0\), 1 and \(\infty\). In fact at \(Z=0\) there are twenty three-sheeted branch points, at \(Z=1\) thirty two-sheeted and at \(Z=\infty\) twelve five-sheeted ones\Fn{On such ``regularly branched Riemann surfaces'' cf. \Sp{Klein}, ``Ges. Abh.'' III, 656 and 121 ff. and also ``Modulfunkt.'' I, 319 and 333.}.

On this surface the 60-valued algebraic function \(z\) of \(Z\) is now a single-valued function of position. We can express all 60 branches in terms of a first one, which we will call \(z\), by the 60 substitutions of the \NFolio{FR2}{58}inhomogeneous group \(\mathfrak{G}_{60}\). Since the surface is connected, we can go from a first sheet carrying the branch \(z\) to all other sheets by going round the branch points and so pass continuously from \(z\) to all the other branches of our algebraic function. We may also look at the matter by working only with the simple \(Z\)-plane and setting the 60 roots \(z\), \(z'\), \(z''\), \(\cdots\) of the icosahedral equation side by side in any order. When \(Z\) goes round any closed path in its plane from an initial position \(Z\) back to this same position, the roots reappear in a certain order \(z^{(i)}\), \(z^{(k)}\), \(z^{(l)}\), \(\cdots\). For the roots to admit of unique continuation we need only avoid the branch points \(Z=0\), 1 and \(\infty\) on our closed paths. The permutations of the 60 roots of the icosahedral equation that we can find in this way then form precisely the simply transitive permutation group \(\mathfrak{G}_{60}\) isomorphic to the icosahedral \(\mathfrak{G}_{60}\), which is the Galois group of the icosahedral equation when we take \((\mathfrak{R}, \varepsilon, Z)\) as our base field. Since we construct it by letting the one ``\emph{parameter}'' \(Z\) of the icosahedral equation go round closed paths in its plane, we call the permutation group in question the ``\emph{monodromy group}'' of equation \Go{en-eq-154-5}{(5)}\Fn{\Sp{Hermite} introduced the monodromy group. Cf. the Paris Compt. Rend., vol. 32, p. 458 (1851).}.

Thus here and in what follows, when we consider equations with one parameter, that is, when we study algebraic functions of one argument, we must distinguish between the ``Galois group'' and the ``monodromy group.'' For our icosahedral equation the Galois group over the field \((\mathfrak{R}, Z)\) is the group \(\mathfrak{G}_{240}\) mentioned above, and only after we adjoin \(\varepsilon\) does the Galois group reduce to the monodromy group \(\mathfrak{G}_{60}\).

\Head{\SecKey{1.3-s3}\HeadMark{1.3-h161}{§ 3. Resolvent of the Fifth Degree of the Icosahedral Equation}§ 3. Resolvent of the Fifth Degree of the Icosahedral Equation.}
By \GoV{I}{en-f-FR1-381}{I, 381} ff., the maximal proper divisors of the icosahedral \(\mathfrak{G}_{60}\), namely the five conjugate tetrahedral groups \(\mathfrak{G}_{12}\), correspond to a resolvent of the icosahedral equation of lowest degree, namely the fifth. To construct this resolvent we use a method from the theory of functions and geometry devised by \Sp{Klein}, who applied it with great success, particularly in studying the modular equations of elliptic functions\Fn{Cf. ``Ges. Abh.'' III, 35 ff., and especially III, 81 ff.}.

The substitutions of \(\mathfrak{G}_{60}\) denoted by \(T\) and \(U\) on \Go{en-f-FR2-42}{p. 42} give one of the five four-groups \(\mathfrak{G}_{4}\), consisting of \(T\), \(U\), \(T\cdot U\) and 1. The group \(\overline{\mathfrak{G}}_{8}\) extended by diametral symmetry contains three reflections. Their circles of symmetry are the real \(z\)-axis and the two circles of symmetry \NFolio{FR2}{59}of the icosahedral tessellation perpendicular to this axis, which are easily picked out in \Go{en-fig-FR2_046.4}{Fig. 4} (p. 46). They divide the surface of the sphere into eight octants equivalent with respect to \(\overline{\mathfrak{G}}_{8}\). In two adjacent octants among these eight we now mark off, exactly as in \Go{en-fig-FR2_049.6}{Fig. 6} (\Go{en-f-FR2-49}{p. 49}), a pentagonal \textbf{DB} for the normalizer of \(\mathfrak{G}_{4}\), that is, for the corresponding tetrahedral group \(\mathfrak{G}_{12}\). The pentagon drawn here in \Go{en-fig-FR2_059.7}{Fig. 7} has the same vertex labels as the pentagon in \Go{en-fig-FR2_049.6}{Fig. 6}\Fn{Thus a face of the dodecahedron gives the \textbf{DB} of the tetrahedral group \(\mathfrak{G}_{12}\).}. As before, the sides \(A'B\) and \(C'B\) are equivalent with respect to \(\mathfrak{G}_{12}\), as are the sides \(A'D\) and \(C''D\) and the sides \(CC'\) and \(CC''\). The first side named in each of these three pairs is carried into its equivalent by the respective substitutions \(S\cdot T\cdot S^{3}\), \(S^{4}\cdot T\cdot S^{2}\), \(T\) of \(\mathfrak{G}_{12}\). The resulting \textbf{DB} of \(\mathfrak{G}_{12}\) consists of five pairs of triangles of the icosahedral tessellation of the sphere. They are arranged around the origin \(z=0\) and arise from the \textbf{DB} of the icosahedral \(\mathfrak{G}_{60}\) selected above (\Go{en-f-FR2-48}{p. 48}) by the five substitutions 1, \(S\), \(S^{2}\), \(S^{3}\), \(S^{4}\). This corresponds to the decomposition
\[\mathfrak{G}_{60}=\mathfrak{G}_{12}+\mathfrak{G}_{12}\cdot S+\mathfrak{G}_{12}\cdot S^{2}+\mathfrak{G}_{12}\cdot S^{3}+\mathfrak{G}_{12}\cdot S^{4}\tag{1}\]
of \(\mathfrak{G}_{60}\) into five cosets of \(\mathfrak{G}_{12}\).

\Figs{\OneFig{FR2_059.7}{7}}
For the tetrahedral group \(\mathfrak{G}_{12}\) we can construct from the invariants, just as we did for the icosahedral group, a rational function \(\zeta\) of degree twelve in \(z\) that takes any prescribed complex value at one and only one point of the \textbf{DB} of \(\mathfrak{G}_{12}\). Note that this function \(\zeta\) is still not uniquely determined. Indeed, every linear function
\[\zeta'=\frac{a\zeta+b}{c\zeta+d}\tag{2}\]
of \(\zeta\) also has the property just stated for \(\zeta\). We can use this to prescribe for \(\zeta'\) three arbitrary distinct values at any three distinct points of the \textbf{DB}\Fn{This gives three homogeneous linear equations for the four coefficients \(a\), \(b\), \(c\), \(d\).}. Let us drop the distinguishing mark on \(\zeta'\) at once and stipulate, say, that \(\zeta\) becomes infinite at the center \(z=0\) of the \textbf{DB}, vanishes at the point \(C\), and takes the value 3 at the three equivalent vertices \(A'\), \(C'\), \(C''\) of the \textbf{DB}.

Corresponding to the order 12 of the chosen \(\mathfrak{G}_{12}\), \(\zeta\) is a rational function of degree \(12\) in \(z\). It will turn out that \NFolio{FR2}{60}this function belongs to the field \((\mathfrak{R}, z)\). It is one of five conjugate functions
\[\EqKey{en-eq-166-3}\zeta(z),\quad \zeta(\varepsilon^{4}z),\quad \zeta(\varepsilon^{3}z),\quad \zeta(\varepsilon^{2}z),\quad \zeta(\varepsilon z)\tag{3}\]
which, in the sense of the general principles of Galois theory (cf. \GoV{I}{en-f-FR1-378}{I, 378} and 389 ff.), belong to the five tetrahedral groups \(\mathfrak{G}_{12}\), \(S^{-1}\cdot\mathfrak{G}_{12}\cdot S\), \(S^{-2}\cdot\mathfrak{G}_{12}\cdot S^{2}\), \(\cdots\). These five functions \Go{en-eq-166-3}{(3)} are now the roots of the resolvent of the fifth degree that we seek for the icosahedral equation. We could find this resolvent by eliminating \(z\) between the expression for \(\zeta\) as a rational function of \(z\) and the icosahedral equation. But this is where \Sp{Klein}'s method for constructing the resolvent comes in, allowing us to set up the equation with a minimum of calculation.

The algebraic relation between \(\zeta\) and \(Z\) is such that to a single value of \(\zeta\) (twelve equivalent points \(z\)) there always corresponds just one value of \(Z\). Conversely, to a single value of \(Z\) (five systems of twelve \(z\) each, equivalent with respect to \(\mathfrak{G}_{12}\)) there always correspond five values \Go{en-eq-166-3}{(3)}. Thus \(Z\) is simply a rational function of the fifth degree in \(\zeta\), and in particular a polynomial, since \(Z\) becomes infinite only when \(\zeta\) does. To set up this function, imagine the \textbf{DB} of the tetrahedral group \(\mathfrak{G}_{12}\), shown in \Go{en-fig-FR2_059.7}{Fig. 7}, mapped by the function \(Z\) onto a closed five-sheeted Riemann surface over the \(Z\)-plane. We must join together the images of the sides \(A'B\) and \(C'B\), and so on, that \(\mathfrak{G}_{12}\) relates to one another. Again the surface branches only at \(Z=0\), 1 and \(\infty\). The pairing of the sides of the \textbf{DB} readily tells us how. At \(Z=0\) two sheets run separately (corresponding to the vertices \(B\) and \(D\)), while the others form a three-sheeted branch point (corresponding to the vertices \(A'\), \(C'\), \(C''\)). At \(Z=1\) one sheet runs separately (corresponding to the point \(C\)) and there are also two two-sheeted branch points (corresponding to the midpoints of the sides \(A'B\), \(C'B\) and \(A'D\), \(C''D\)). At \(Z=\infty\) there is a five-sheeted branch point (corresponding to the point \(z=0\)).

The two expressions
\[\EqKey{en-eq-168-4}cZ=(\zeta^{2}+a\zeta+b)(\zeta-3)^{3},\quad c(Z-1)=\zeta(\zeta^{2}+d\zeta+e)^{2}\tag{4}\]
for the function \(Z\) of \(\zeta\) we seek agree with these facts. We need only note that \(\zeta=3\) holds at the three-sheeted branch point over \(Z=0\) by our stipulation, and that \(\zeta=0\) should hold on the sheet that runs separately at \(Z=1\).

From \Go{en-eq-168-4}{(4)} we get the equation
\[\EqKey{en-eq-169-5}(\zeta^{2}+a\zeta+b)(\zeta-3)^{3}-c=\zeta(\zeta^{2}+d\zeta+e)^{2}\tag{5}\]
which holds identically in \(\zeta\). Differentiating with respect to \(\zeta\) leads to the further identity
\[\left(5\zeta^{2}+(4a-6)\zeta+3(b-a)\right)(\zeta-3)^{2}=(5\zeta^{2}+3d\zeta+e)(\zeta^{2}+d\zeta+e).\]
\NFolio{FR2}{61}Since \((\zeta^{2}+d\zeta+e)\) is not divisible by \((\zeta-3)\), this equation splits into the two equations
\[\begin{aligned} 5\zeta^{2}+3d\zeta+e&=5(\zeta^{2}-6\zeta+9), \\ 5\zeta^{2}+(4a-6)\zeta+3(b-a)&=5(\zeta^{2}+d\zeta+e). \end{aligned}\]
Comparing coefficients gives
\[3d=-30,\quad e=45,\quad 4a-6=5d,\quad 3(b-a)=5e\]
and hence
\[a=-11,\quad b=64,\quad d=-10,\quad e=45.\]
If we substitute these values in \Go{en-eq-169-5}{(5)} and put \(\zeta=3\), we find
\[-c=3(9-10\cdot 3+45)^{2}=3\cdot 24^{2}=12^{3}=1728.\]
\emph{For the chosen function \(\zeta\), the resolvent of the fifth degree of the icosahedral equation takes a form that we write as a proportion, like the icosahedral equation} \Go{en-eq-154-5}{(5)} on \Go{en-f-FR2-56}{p. 56} \emph{itself.}
\[\EqKey{en-eq-169-6}\begin{aligned} Z:(Z-1):1&=(\zeta^{2}-11\zeta+64)(\zeta-3)^{3} \\ &:\zeta(\zeta^{2}-10\zeta+45)^{2} \\ &:-1728. \end{aligned}\tag{6}\]
Thus the function \(\zeta\) takes the values \(\frac{1}{2}(11\pm 3i\sqrt{15})\) at the vertices \(B\) and \(D\) of the \textbf{DB} of \(\mathfrak{G}_{12}\) and the values \((5\pm 2i\sqrt{5})\) at the midpoints of the sides \(A'B\), etc.

The following gives us \(\zeta\) as a ``natural irrationality'' of the icosahedral equation, that is, as a function in the field \((\mathfrak{R}, \varepsilon, z)\). The twelve poles of this rational function are the vertices of the icosahedron, hence the zeros of the function \(z(z^{10}+11z^{5}-1)\) and the point \(z=\infty\). The twelve zeros of \(\zeta\) are the points equivalent with respect to the tetrahedral group \(\mathfrak{G}_{12}\) to the point \(C\) in \Go{en-fig-FR2_059.7}{Fig. 7}. That is, they coincide in pairs at the six intersections of the circles of symmetry of the extended four-group \(\overline{\mathfrak{G}}_{8}\) mentioned above. These three circles have the equations
\[\begin{gathered} y=0,\quad (x^{2}+y^{2}-1)\cos\frac{2\pi}{5}+x=0, \\ (x^{2}+y^{2}-1)\cos\frac{4\pi}{5}+x=0, \end{gathered}\]
where we put \(z=x+iy\) as above (\Go{en-f-FR2-29}{p. 29} ff.). So we have the four real zeros of the function
\[\begin{gathered} \left((z^{2}-1)+(1+\sqrt{5})z\right)\left((z^{2}-1)+(1-\sqrt{5})z\right) \\ =z^{4}+2z^{3}-6z^{2}-2z+1 \end{gathered}\]
\NFolio{FR2}{62}and, in addition, the poles \(z=\pm i\) of the substitution \(U\). From this we readily find the theorem: \emph{The function \(\zeta\) belonging to the chosen tetrahedral group \(\mathfrak{G}_{12}\) lies in the field \((\mathfrak{R}, z)\) and is given by}
\[\EqKey{en-eq-170-7}\zeta=\frac{(z^{6}+2z^{5}-5z^{4}-5z^{2}-2z+1)^{2}}{z(z^{10}+11z^{5}-1)}.\tag{7}\]
From what we have so far, \(\zeta\) is the product of a constant \(c\) and the function on the right. For \(\lim z=\infty\) we then find, using \Go{en-eq-169-6}{(6)} as well,
\[\zeta=cz,\quad -12^{3}Z=\zeta^{5}=c^{5}z^{5}\]
so that comparison with the icosahedral equation \Go{en-eq-154-5}{(5)} on \Go{en-f-FR2-56}{p. 56} allows us to conclude that \(c^{5}=1\). Now since \(\zeta\) must be real when \(z\) is real, we do indeed have \(c=1\). Substituting expression \Go{en-eq-170-7}{(7)} for \(\zeta\) in \Go{en-eq-169-6}{(6)} brings us back to the icosahedral equation \Go{en-eq-154-5}{(5)} on \Go{en-f-FR2-56}{p. 56}.

\Head{\SecKey{1.3-s4}\HeadMark{1.3-h171}{§ 4. Further Forms of the Resolvent of the Fifth Degree}§ 4. Further Forms of the Resolvent of the Fifth Degree.}
The simplicity of the resolvent \Go{en-eq-169-6}{(6)} just found rests on the fortunate choice of the function \(\zeta\) belonging to the tetrahedral group \(\mathfrak{G}_{12}\). We can make it simpler still if we bring back the homogeneous variables \(z_{1}\), \(z_{2}\) and so allow ``forms'' of the tetrahedral group as unknowns in our resolvents. Let \(f(z_{1}, z_{2})\) denote first the form of the sixth degree
\[\EqKey{en-eq-172-1}f(z_{1}, z_{2})=(z_{1}^{6}+z_{2}^{6})+2z_{1}z_{2}(z_{1}^{4}-z_{2}^{4})-5z_{1}^{2}z_{2}^{2}(z_{1}^{2}+z_{2}^{2})\tag{1}\]
whose zeros are the six intersections of the three circles of symmetry of \(\mathfrak{G}_{12}\) extended by diametral symmetry. Since \(f(z_{1}, z_{2})\) is invariant under the substitution \(-1\), the 16 substitutions of the homogeneous tetrahedral group that have periods 3 and 6 reproduce the form \(f(z_{1}, z_{2})\) up to factors that are cube roots of unity. But by the equation
\[\EqKey{en-eq-172-2}f(z_{1}, z_{2})=\sqrt{\zeta(z)\chi(z_{1}, z_{2})}\tag{2}\]
that follows from \Go{en-eq-170-7}{(7)} of \Go{en-1.3-s3}{§ 3}, the square of \(f(z_{1}, z_{2})\) is absolutely invariant under those 16 substitutions, so that the cube roots of unity are all 1. Thus \(f(z_{1}, z_{2})\) is absolutely invariant under the 16 substitutions and hence under all 24 substitutions of the homogeneous tetrahedral group.

Accordingly the substitutions of the icosahedral \(\mathfrak{G}_{120}\) give a total of five conjugate forms from the form \Go{en-eq-172-1}{(1)}. We produce them by applying the substitutions 1, \(S\), \(S^{2}\), \(S^{3}\), \(S^{4}\) and denote them by
\[\EqKey{en-eq-173-3}\left\{\begin{aligned} f_{\nu}(z_{1}, z_{2})&=(\varepsilon^{3\nu}z_{1}^{6}+\varepsilon^{2\nu}z_{2}^{6})+2z_{1}z_{2}(\varepsilon^{2\nu}z_{1}^{4}-\varepsilon^{3\nu}z_{2}^{4}) \\ &-5z_{1}^{2}z_{2}^{2}(\varepsilon^{\nu}z_{1}^{2}+\varepsilon^{4\nu}z_{2}^{2}) \end{aligned}\right.\tag{3}\]
where we put \(\nu=0,\penalty300  1,\penalty300  2,\penalty300  3,\penalty300  4\). These five forms are now the roots of an equation of the fifth degree whose coefficients \NFolio{FR2}{63}are invariants of the icosahedral \(\mathfrak{G}_{120}\) and as such can be expressed in terms of the ground forms \(\varphi\), \(\psi\), \(\chi\). But the equation follows at once from the resolvent \Go{en-eq-169-6}{(6)} of \Go{en-1.3-s3}{§ 3} and the icosahedral equation. In fact, if we write the icosahedral equation in the abbreviated form
\[\EqKey{en-eq-173-4}Z:(Z-1):1=\varphi^{3}:\psi^{2}:-1728\chi^{5},\tag{4}\]
we have first the equation
\[\chi^{5}\zeta(\zeta^{2}-10\zeta+45)^{2}=-1728\chi^{5}(Z-1)=\psi^{2}.\]
On introducing \(f\) by \Go{en-eq-172-2}{(2)} and taking the square root we get
\[f(f^{4}-10\chi f^{2}+45\chi^{2})=\pm\psi.\]
In this identity in \(z_{1}\), \(z_{2}\), the upper sign must hold on the right, as we see easily by putting \(z_{1}=1\), \(z_{2}=0\). \emph{The resolvent of the fifth degree in homogeneous form, with the five solutions} \Go{en-eq-173-3}{(3)}\emph{, has the form}
\[\EqKey{en-eq-173-5}f^{5}-10\chi f^{3}+45\chi^{2}f-\psi=0.\tag{5}\]
We arrive at an equation of the fifth degree in which the fourth and second powers of the unknown \(f\) drop out. \Sp{Klein} calls equations of the fifth degree of this form ``\emph{diagonal equations}''\Fn{For the reason for this name cf. ``Ikos.'', p. 166.}.

If we want to get back from \Go{en-eq-173-5}{(5)} to an inhomogeneous resolvent without squaring, we can introduce the function
\[F(z)=\frac{12\chi(z_{1}, z_{2})^{2}f(z_{1}, z_{2})}{\psi(z_{1}, z_{2})},\tag{6}\]
which depends only on the quotient \(z=z_{1}:z_{2}\), as the unknown of an equation of the fifth degree. From \Go{en-eq-173-5}{(5)} we easily find that this equation has the form
\[\EqKey{en-eq-174-7}48(Z-1)^{2}F^{5}+40(Z-1)F^{3}+15F-4=0.\tag{7}\]
As a rational function of \(\zeta\), \(F\) is given, as we easily verify, by
\[F=\frac{12}{\zeta^{2}-10\zeta+45}.\tag{8}\]

The \Sp{Hess}ian determinant of \(f(z_{1}, z_{2})\) is also an invariant of the tetrahedral group \(\mathfrak{G}_{12}\). It is of the eighth degree in \(z_{1}\), \(z_{2}\), and if we set
\[\begin{vmatrix} \frac{\partial^{2}f}{\partial z_{1}^{2}}, & \frac{\partial^{2}f}{\partial z_{1}\partial z_{2}} \\[7pt] \frac{\partial^{2}f}{\partial z_{2}\partial z_{1}}, & \frac{\partial^{2}f}{\partial z_{2}^{2}} \end{vmatrix}=-400h(z_{1}, z_{2}),\]
\NFolio{FR2}{64}we find for \(h(z_{1}, z_{2})\) the expression
\[\left\{\begin{aligned} h(z_{1}, z_{2})&=(z_{1}^{8}+z_{2}^{8})-z_{1}z_{2}(z_{1}^{6}-z_{2}^{6})+7z_{1}^{2}z_{2}^{2}(z_{1}^{4}+z_{2}^{4}) \\ &+7z_{1}^{3}z_{2}^{3}(z_{1}^{2}-z_{2}^{2}). \end{aligned}\right.\tag{9}\]
Under the substitutions of the icosahedral group the form \(h(z_{1}, z_{2})\) goes over into the five conjugate forms
\[\EqKey{en-eq-175-10}\left\{\begin{aligned} h_{\nu}(z_{1}, z_{2})&=(\varepsilon^{4\nu}z_{1}^{8}+\varepsilon^{\nu}z_{2}^{8})-z_{1}z_{2}(\varepsilon^{3\nu}z_{1}^{6}-\varepsilon^{2\nu}z_{2}^{6}) \\ &+7z_{1}^{2}z_{2}^{2}(\varepsilon^{2\nu}z_{1}^{4}+\varepsilon^{3\nu}z_{2}^{4})+7z_{1}^{3}z_{2}^{3}(\varepsilon^{\nu}z_{1}^{2}-\varepsilon^{4\nu}z_{2}^{2}) \end{aligned}\right.,\tag{10}\]
which are the roots of another form of the resolvent of the fifth degree. We could again derive this resolvent easily from \Go{en-eq-169-6}{(6)} on \Go{en-f-FR2-61}{p. 61}. But let us use this example to illustrate a different line of reasoning.

The coefficients of the equation in question are invariants of the icosahedral \(\mathfrak{G}_{120}\) of degrees 8, 16, 24, 32 and 40, all divisible by 8. But by \Go{en-eq-149-7}{(7)} on \Go{en-f-FR2-55}{p. 55} the only nonvanishing invariants of \(\mathfrak{G}_{120}\) of these degrees, up to constant factors, are the three invariants \(\chi^{2}\), \(\varphi\chi\) and \(\varphi^{2}\) of degrees 24, 32 and 40. We therefore put the resolvent in the form
\[h^{5}+a\chi^{2}h^{2}+b\varphi\chi h+c\varphi^{2}=0\]
where \(a\), \(b\), \(c\) are constant factors. Now this equation must hold identically in \(z_{1}\) and \(z_{2}\). Substitute the expressions for \(h\), \(\varphi\) and \(\chi\) in \(z_{1}\), \(z_{2}\) and arrange the left side in descending powers of \(z_{1}\). The first three terms then give the equation
\[(c+1)z_{1}^{40}+(b-5)z_{1}^{39}z_{2}+(a-b+45)z_{1}^{38}z_{2}^{2}+\cdots=0.\]
Since this equation is to hold identically, we have \(c=-1\), \(b=5\) and \(a=-40\). \emph{The homogeneous resolvent of the fifth degree with the five conjugate forms} \Go{en-eq-175-10}{(10)} \emph{as roots is}
\[\EqKey{en-eq-176-11}h^{5}-40\chi^{2}h^{2}+5\varphi\chi h-\varphi^{2}=0.\tag{11}\]
This leads us to what \Sp{Klein} calls a ``\emph{principal equation}'' of the fifth degree, that is, an equation in which the fourth and third powers of the unknown do not occur\Fn{Cf. ``Ikos.'', p. 160.}.

To rewrite equation \Go{en-eq-176-11}{(11)} so that it depends only on the quotient \(z\) of the homogeneous variables \(z_{1}\), \(z_{2}\), we may introduce the function
\[\EqKey{en-eq-177-12}H(z)=\frac{12h(z_{1}, z_{2})\chi(z_{1}, z_{2})}{\varphi(z_{1}, z_{2})},\tag{12}\]
which depends on \(z\) alone. Using the icosahedral equation \Go{en-eq-173-4}{(4)}, we then find
\[\EqKey{en-eq-177-13}ZH^{5}+40H^{2}-60H+144=0\tag{13}\]
\NFolio{FR2}{65}as the form of the resolvent of the fifth degree. We express \(H\) as a rational function of \(\zeta\) as follows. The eight zeros of \(h(z_{1}, z_{2})\) form a system of points invariant under the tetrahedral group \(\mathfrak{G}_{12}\). They can only be the four vertices of the tetrahedron counted twice each, the four face centers counted twice each, or the system made up of the vertices and the face centers. The last case holds, since \(h\) is not the square of a form of the fourth degree. So the zeros of \(h\) are the points \(B\) and \(D\) of the \textbf{DB} of \Go{en-fig-FR2_059.7}{Fig. 7} on \Go{en-f-FR2-59}{p. 59} and the points equivalent to them with respect to \(\mathfrak{G}_{12}\). Thus \(h\) is a divisor of the icosahedral form \(\varphi\), as a calculation indeed confirms. We find
\[\varphi(z_{1}, z_{2})=g(z_{1}, z_{2})\cdot h(z_{1}, z_{2})\]
where the form of degree \(12\), \(g\), is given by
\[\left\{\begin{aligned} g(z_{1}, z_{2})&=(z_{1}^{12}+z_{2}^{12})+z_{1}z_{2}(z_{1}^{10}-z_{2}^{10})-6z_{1}^{2}z_{2}^{2}(z_{1}^{8}+z_{2}^{8}) \\ &-20z_{1}^{3}z_{2}^{3}(z_{1}^{6}-z_{2}^{6})+15z_{1}^{4}z_{2}^{4}(z_{1}^{4}+z_{2}^{4})-24z_{1}^{5}z_{2}^{5}(z_{1}^{2}-z_{2}^{2}) \\ &+11z_{1}^{6}z_{2}^{6}. \end{aligned}\right.\tag{14}\]

The right side of equation \Go{en-eq-177-12}{(12)} therefore reduces to
\[H(z)=\frac{12\chi(z_{1}, z_{2})}{g(z_{1}, z_{2})}\tag{15}\]
so that \(H\), as the quotient of two tetrahedral forms of the \emph{twelfth} degree, is a linear function of \(\zeta\). The zero of \(H\) is at the center \(z=0\) of the \textbf{DB} (\Go{en-fig-FR2_059.7}{Fig. 7}, \Go{en-f-FR2-59}{p. 59}), where \(\zeta=\infty\), while the pole of \(H\) is at the equivalent vertices \(A'\), \(C'\), \(C''\), where \(\zeta=3\). Thus \(H\) is expressed as a rational function of \(\zeta\) by
\[\EqKey{en-eq-178-16}H(z)=\frac{12}{\zeta-3}\tag{16}\]
and we can easily confirm the factor 12 in the numerator. For \(H\) is real at the point \(C\) on the real \(z\)-axis of the \textbf{DB} of \Go{en-fig-FR2_059.7}{Fig. 7}, where \(\zeta=0\) and \(Z=1\) hold. But equation \Go{en-eq-177-13}{(13)} becomes reducible for \(Z=1\) and gives
\[(H+4)(H^{2}-2H+6)^{2}=0\]
so that only the real value \(H=-4\) comes into consideration for \(\zeta=0\). To confirm this, substitute the value \Go{en-eq-178-16}{(16)} of \(H\) in \Go{en-eq-177-13}{(13)} to get
\[Z\frac{12^{5}}{(\zeta-3)^{5}}+40\frac{12^{2}}{(\zeta-3)^{2}}-60\frac{12}{\zeta-3}+144=0\]
from which we recover at once
\[-12^{3}Z=(\zeta-3)^{3}\left((\zeta-3)^{2}-5(\zeta-3)+40\right)\]
that is, the resolvent \Go{en-eq-169-6}{(6)} on \Go{en-f-FR2-61}{p. 61}.

\NFolio{FR2}{66}\Head{\SecKey{1.3-s5}\HeadMark{1.3-h179}{§ 5. Discriminants of the Resolvents of the Fifth Degree}§ 5. Discriminants of the Resolvents of the Fifth Degree.}
The five roots of any one of the resolvents of the fifth degree we have set up are invariant under the substitution \(-1\), for they either depend on \(z\) alone or are forms of even degree in \(z_{1}\), \(z_{2}\). The substitution \(S\) permutes the five roots cyclically. This permutation is even. The substitution \(T\) belongs to only \emph{one} tetrahedral group, so that it leaves one root unchanged and interchanges the other four in pairs. This permutation too is even. We can generate the whole icosahedral group from \(S\) and \(T\). Since the only substitution the five tetrahedral groups have in common is 1, this alone gives the identity permutation of the roots. We have, then, the theorem: \emph{The icosahedral substitutions subject the five roots of any one resolvent of the fifth degree to the sixty even permutations, so that the product of their differences is always an invariant of the icosahedral group.}

If the resolvent \Go{en-eq-173-5}{(5)} on \Go{en-f-FR2-63}{p. 63} is to have a double root \(f\), this root must also satisfy the equation we get by differentiating with respect to \(f\):
\[5(f^{4}-6\chi f^{2}+9\chi^{2})=5(f^{2}-3\chi)^{2}=0.\]
Substituting the value \(f=\pm\sqrt{3\chi}\) that follows from this in the resolvent, we find
\[\pm 24\chi^{2}\sqrt{3\chi}=\psi\]
so that by \Go{en-eq-148-6}{(6)} on \Go{en-f-FR2-54}{p. 54} a double root \(f\) can occur only for \(\varphi=0\). The product of the differences of the five roots \Go{en-eq-173-3}{(3)} on \Go{en-f-FR2-62}{p. 62},
\[\EqKey{en-eq-181-1}P_{f}(z_{1}, z_{2})=\prod_{\nu<\nu'}(f_{\nu}-f_{\nu'})\tag{1}\]
is an icosahedral form of degree \(60\) with the factor \(\varphi\) and so, by \Go{en-eq-149-7}{(7)} on \Go{en-f-FR2-55}{p. 55}, must be the cube of \(\varphi\) apart from a constant factor. To find this factor we put \(z_{1}=1\), \(z_{2}=0\). The product of the differences then takes the form
\[P_{f}(1, 0)=\prod_{\nu<\nu'}(\varepsilon^{3\nu}-\varepsilon^{3\nu'})=25\sqrt{5}\]
as we readily calculate with the aid of equation \Go{en-eq-111-13}{(13)} on \Go{en-f-FR2-41}{p. 41}. Since \(\varphi(1, 0)=1\), we conclude that \emph{the product of the differences} \Go{en-eq-181-1}{(1)} \emph{for the resolvent of the fifth degree} \Go{en-eq-173-5}{(5)} on \Go{en-f-FR2-63}{p. 63} \emph{is}
\[P_{f}(z_{1}, z_{2})=\prod_{\nu<\nu'}(f_{\nu}-f_{\nu'})=25\sqrt{5}\varphi(z_{1}, z_{2})^{3}\tag{2}\]
\emph{from which, with the aid of the icosahedral equation} \Go{en-eq-154-4}{(4)} on \Go{en-f-FR2-56}{p. 56}, \emph{we calculate the product of the differences for the resolvent} \Go{en-eq-174-7}{(7)} on \Go{en-f-FR2-63}{p. 63} \emph{to be}
\[P_{F}(z)=\prod_{\nu<\nu'}(F_{\nu}-F_{\nu'})=\frac{25\sqrt{5}Z}{144(Z-1)^{5}}.\tag{3}\]

\NFolio{FR2}{67}The product of the differences of the five roots \Go{en-eq-175-10}{(10)} of the resolvent \Go{en-eq-176-11}{(11)} on \Go{en-f-FR2-64}{p. 64} is an invariant of degree \(80\) and certainly has the divisor \(\varphi\), since for \(\varphi=0\) the resolvent has the double root \(h=0\). On multiplying by \(12^{5}\chi^{5}\) we can put the resolvent in the form
\[\begin{gathered} (12h\chi)^{5}-40\cdot 12^{3}\chi^{5}(12h\chi)^{2}+60\cdot 12^{3}\chi^{5}\varphi(12h\chi) \\ -144\cdot 12^{3}\chi^{5}\varphi^{2}=0. \end{gathered}\]
If \(\psi=0\), we can substitute the value \(-\varphi^{3}\) for \(12^{3}\chi^{5}\) here by \Go{en-eq-148-6}{(6)} on \Go{en-f-FR2-54}{p. 54} and find
\[(12h\chi)^{5}+40\varphi^{3}(12h\chi)^{2}-60\varphi^{4}(12h\chi)+144\varphi^{5}=0\]
an equation which is reducible and has two double roots in view of its form
\[(12h\chi+4\varphi)\left((12h\chi)^{2}-2(12h\chi)\varphi+6\varphi^{2}\right)^{2}=0.\]
Thus the product of differences \(P_{h}(z_{1}, z_{2})\) we are looking for must also vanish with \(\psi\) and so has the divisor \(\varphi\cdot\psi\). The remaining factor is of degree \(30\) and so, apart from a constant factor, must again equal \(\psi\). Just as above, we find the constant factor to be \(25\sqrt{5}\) by putting \(z_{1}=1\), \(z_{2}=0\). \emph{As an invariant of the icosahedral group, the product of the differences for the resolvent} \Go{en-eq-176-11}{(11)} on \Go{en-f-FR2-64}{p. 64} \emph{can be written}
\[P_{h}(z_{1}, z_{2})=\prod_{\nu<\nu'}(h_{\nu}-h_{\nu'})=25\sqrt{5}\varphi(z_{1}, z_{2})\cdot\psi(z_{1}, z_{2})^{2}\tag{4}\]
\emph{from which, with the aid of the icosahedral equation} \Go{en-eq-154-4}{(4)} on \Go{en-f-FR2-56}{p. 56}, \emph{we find for the product of the differences of the five roots of equation} \Go{en-eq-177-13}{(13)} on \Go{en-f-FR2-64}{p. 64} \emph{the expression}
\[\EqKey{en-eq-182-5}P_{H}(z)=\prod_{\nu<\nu'}(H_{\nu}-H_{\nu'})=518400\sqrt{5}\frac{Z-1}{Z^{3}}.\tag{5}\]

Finally, \Go{en-eq-178-16}{(16)} on \Go{en-f-FR2-65}{p. 65} gives
\[\zeta_{\nu}-\zeta_{\nu'}=\frac{-12}{H_{\nu}H_{\nu'}}(H_{\nu}-H_{\nu'}).\]
But from \Go{en-eq-177-13}{(13)} on \Go{en-f-FR2-64}{p. 64} we calculate the product of the five functions \(H_{\nu}\) to be \(-12^{2}\cdot Z^{-1}\). From \Go{en-eq-182-5}{(5)} we thus arrive at the theorem: \emph{The product of the differences of the five roots \(\zeta\) of the resolvent} \Go{en-eq-169-6}{(6)} on \Go{en-f-FR2-61}{p. 61} \emph{can be expressed in terms of \(Z\) as follows:}
\[P_{\zeta}(z_{1}, z_{2})=\prod_{\nu<\nu'}(\zeta_{\nu}-\zeta_{\nu'})=12^{6}\cdot 25\sqrt{5}Z(Z-1).\tag{6}\]

As it must, the discriminant always lies in the field \((\mathfrak{R}, Z)\) or \((\mathfrak{R},\penalty300  \varphi,\penalty300  \psi,\penalty300  \chi)\), as the case may be. \emph{The products of differences, on the other hand, contain the numerical irrationality \(\sqrt{5}\), which is thus in every case a natural irrationality of the resolvent of the fifth degree.} The algebraic \NFolio{FR2}{68}character of each resolvent of the fifth degree is now plain. Over the field \((\mathfrak{R}, Z)\) or \((\mathfrak{R},\penalty300  \varphi,\penalty300  \psi,\penalty300  \chi)\), as the case may be, it is an \emph{irreducible} equation of the fifth degree \emph{without an affect}, since its Galois group is the symmetric permutation group \(\mathfrak{G}_{120}\). In accordance with the theorems in \GoV{I}{en-f-FR1-391}{I, 391} ff., adjoining the square root of the discriminant, that is, here, the natural irrationality \(\sqrt{5}\), reduces the Galois group to the alternating group \(\mathfrak{G}_{60}\), which by the first theorem of this section is the \emph{monodromy group} of the resolvent (cf. \Go{en-f-FR2-58}{p. 58}). In the sense of \GoV{I}{en-f-FR1-382}{I, 382}, if we take \((\mathfrak{R}, Z)\) or \((\mathfrak{R},\penalty300  \varphi,\penalty300  \psi,\penalty300  \chi)\) as our base field, the equation of the fifth degree is a \emph{partial resolvent} of the icosahedral equation. The Galois group \(\mathfrak{G}_{120}\) of the resolvent is the complementary group of a normal divisor \(\mathfrak{G}_{2}\) of the Galois group \(\mathfrak{G}_{240}\) of the icosahedral equation. We can easily specify this normal divisor \(\mathfrak{G}_{2}\). Let replacing \(\varepsilon\) by \(\varepsilon^{2}\) give the permutation \(V\), which leaves one of the roots of the resolvent unchanged (namely \(\zeta_{0}\), \(f_{0}\), \(\cdots\)) and permutes the other four cyclically. Then \(V^{2}\) effects the same permutation as the icosahedral substitution \(U\), so that the operations 1, \(V^{2}\cdot U\) form the divisor \(\mathfrak{G}_{2}\) in question. Even after we adjoin \(\sqrt{5}\) the equation of the fifth degree remains a partial resolvent, but on adjoining \(\varepsilon\) it becomes a \emph{total resolvent} of the icosahedral equation, for the two Galois groups are now isomorphic groups \(\mathfrak{G}_{60}\). \emph{The homogeneous equations} \Go{en-eq-173-5}{(5)} on \Go{en-f-FR2-63}{p. 63} \emph{and} \Go{en-eq-176-11}{(11)} on \Go{en-f-FR2-64}{p. 64} \emph{too are only partial resolvents for the form problem of the icosahedral group,} for the symmetric group \(\mathfrak{G}_{120}\) of degree five is by no means isomorphic to the homogeneous icosahedral group \(\mathfrak{G}_{120}\). Once we have adjoined \(\varepsilon\) and solved a resolvent of the fifth degree, we must, it is true, know the solution \(z\) of the icosahedral equation rationally. But this solution cannot also have taken care of the last square root (\Go{en-f-FR2-57}{p. 57}) in the solution of the form problem, the one that gives us \(z_{1}\), \(z_{2}\) separately. This is also clear at once from the argument at the beginning of this section.

Calculation bears out the conclusions we have drawn here. Once we have adjoined \(\varepsilon\), it is particularly simple to calculate \(z\) from the roots of the resolvent \Go{en-eq-176-11}{(11)} on \Go{en-f-FR2-64}{p. 64}. From the form \Go{en-eq-175-10}{(10)} on \Go{en-f-FR2-64}{p. 64} of the \(h_{\nu}(z_{1}, z_{2})\) we readily find the four equations
\[\left\{\begin{aligned} \sum_{\nu=0}^{4}\varepsilon^{\nu}h_{\nu}(z_{1}, z_{2})&=5z_{1}^{3}(z_{1}^{5}-7z_{2}^{5}), \\ \sum_{\nu=0}^{4}\varepsilon^{2\nu}h_{\nu}(z_{1}, z_{2})&=-5z_{1}^{2}z_{2}(z_{1}^{5}-7z_{2}^{5}), \\ \sum_{\nu=0}^{4}\varepsilon^{3\nu}h_{\nu}(z_{1}, z_{2})&=5z_{1}z_{2}^{2}(7z_{1}^{5}+z_{2}^{5}), \\ \sum_{\nu=0}^{4}\varepsilon^{4\nu}h_{\nu}(z_{1}, z_{2})&=5z_{2}^{3}(7z_{1}^{5}+z_{2}^{5}), \end{aligned}\right.\tag{7}\]
\NFolio{FR2}{69}from which we deduce the two expressions for \(z\):
\[\EqKey{en-eq-185-8}z=-\frac{\sum\limits_{\nu}\varepsilon^{\nu}h_{\nu}}{\sum\limits_{\nu}\varepsilon^{2\nu}h_{\nu}}=\frac{\sum\limits_{\nu}\varepsilon^{3\nu}h_{\nu}}{\sum\limits_{\nu}\varepsilon^{4\nu}h_{\nu}}.\tag{8}\]
Either of the two equations for \(z\) combined in \Go{en-eq-185-8}{(8)} goes over into the other when we carry out the operation we denoted a little earlier by \(V^{2}\cdot U\). The \(h_{\nu}\) remain unchanged, and we must replace \(\varepsilon\) by \(\varepsilon^{4}\) and \(z\) by \(-z^{-1}\), since the permutation \(V^{2}\) of the 60 roots of the icosahedral equation leaves \(z\) in its place.

\Head{\SecKey{1.3-s6}\HeadMark{1.3-h186}{§ 6. Resolvent of the Sixth Degree of the Icosahedral Equation}§ 6. Resolvent of the Sixth Degree of the Icosahedral Equation.}
The resolvent of the sixth degree corresponding to the six conjugate divisors \(\mathfrak{G}_{10}\) of dihedral type of the icosahedral group \(\mathfrak{G}_{60}\) is far easier to find. One of these groups \(\mathfrak{G}_{10}\) is the group generated by the icosahedral substitutions \(S\) and \(U\), to which, for example, the expression \((z^{5}-z^{-5})\) belongs as a function. To bring out the connection with the icosahedral equation more clearly, however, let us use in place of this expression the linear function of it
\[\EqKey{en-eq-187-1}\xi=\frac{125}{z^{5}-z^{-5}+11}=\frac{125z_{1}^{6}z_{2}^{6}}{\chi(z_{1}, z_{2})}\tag{1}\]
as a root of the form of the resolvent of the sixth degree we will set up first. Conversely, then,
\[\EqKey{en-eq-187-2}z^{5}-\frac{1}{z^{5}}=\frac{125}{\xi}-11.\tag{2}\]

We can put the icosahedral equation \Go{en-eq-154-5}{(5)} on \Go{en-f-FR2-56}{p. 56} in the form
\[\begin{aligned} Z:(Z-1):1&=\left((z^{5}-z^{-5})^{2}-228(z^{5}-z^{-5})+496\right)^{3} \\ &:\left((z^{5}-z^{-5})^{2}+4\right)\left((z^{5}-z^{-5})^{2}+522(z^{5}-z^{-5})-10004\right)^{2} \\ &:-12^{3}\left((z^{5}-z^{-5})+11\right)^{5}. \end{aligned}\]
If we substitute the expression \Go{en-eq-187-2}{(2)} in \(\xi\) for \((z^{5}-z^{-5})\) and rearrange the resulting equation, we arrive at the following theorem: \emph{The resolvent of the sixth degree of the icosahedral equation, whose first root is the function \(\xi\) defined by} \Go{en-eq-187-1}{(1)}, \emph{can be put in the form}
\[\EqKey{en-eq-188-3}\left\{\begin{aligned} Z:(Z-1):1&=(\xi^{2}-10\xi+5)^{3} \\ &:(\xi^{2}-22\xi+125)(\xi^{2}-4\xi-1)^{2} \\ &:-12^{3}\xi. \end{aligned}\right.\tag{3}\]

We could easily deduce a second form of the resolvent of the sixth degree from \Go{en-eq-188-3}{(3)}. But we can also arrive at it by another route and so get a new proof of equation \Go{en-eq-188-3}{(3)}, as follows. The product \(z_{1}\cdot z_{2}\) is invariant under the homogeneous substitution \(S\) (cf. \Go{en-f-FR2-42}{p. 42}) and changes sign when \NFolio{FR2}{70}we apply \(U\). Thus the biquadratic form \(z_{1}^{2}z_{2}^{2}\) belongs to the homogeneous dihedral group \(\mathfrak{G}_{2\cdot 10}\) generated by \(S\) and \(U\). For the calculation it is more convenient to introduce \(5z_{1}^{2}z_{2}^{2}\), a form of \(\mathfrak{G}_{2\cdot 10}\) which we denote by
\[\EqKey{en-eq-189-4}g_{\infty}(z_{1}, z_{2})=5z_{1}^{2}z_{2}^{2}\FnM{en7}\tag{4}\]\FnT{en7}{We choose the subscript \(\infty\) and, later on, the subscripts 0, 1, 2, 3, 4 for the biquadratic forms \(g\) because of the part these forms play in the theory of elliptic modular functions.}By \Go{en-eq-115-1}{(1)} on \Go{en-f-FR2-42}{p. 42} the five substitutions \(T\), \(S\cdot T\), \(S^{2}\cdot T\), \(S^{3}\cdot T\), \(S^{4}\cdot T\) take the form \Go{en-eq-189-4}{(4)} into the five forms
\[\EqKey{en-eq-189-5}g_{\nu}(z_{1}, z_{2})=(\varepsilon^{\nu}z_{1}^{2}+z_{1}z_{2}-\varepsilon^{4\nu}z_{2}^{2})^{2},\quad \nu=0, 1, 2, 3, 4\tag{5}\]
all distinct from one another and from \(g_{\infty}\). Together with \(g_{\infty}\) they thus give six conjugate forms of the dihedral groups.

If we now set up the equation whose solutions are these forms, its coefficients are invariants of the icosahedral group. Since, apart from constant factors, the invariants of lowest degree are \(\chi\), \(\varphi\), \(\chi^{2}\) of degrees 12, 20 and 24, we can write the resolvent in the form
\[g^{6}+a\chi g^{3}+b\varphi g+c\chi^{2}=0\tag{6}\]
By \Go{en-eq-189-4}{(4)} and \Go{en-eq-189-5}{(5)} the product \(c\chi^{2}\) equals \(5\chi^{2}\), so that \(c=5\). If we now substitute
\[g=5z_{1}^{2}z_{2}^{2},\quad \chi=z_{1}z_{2}(z_{1}^{10}+11z_{1}^{5}z_{2}^{5}-z_{2}^{10})\]
and divide out \(5z_{1}^{2}z_{2}^{2}\), we get
\[5^{5}z_{1}^{10}z_{2}^{10}+a25z_{1}^{4}z_{2}^{4}\chi+b\varphi+(z_{1}^{10}+11z_{1}^{5}z_{2}^{5}-z_{2}^{10})^{2}=0\]
as an identity in \(z_{1}\), \(z_{2}\). For \(z_{1}=1\), \(z_{2}=0\) we have \(b+1=0\), so that \(b=-1\). Further, for \(z_{1}=1\), \(z_{2}=1\) we find
\[5^{5}+11\cdot 25a-496+121=0,\quad a=-10.\]
\emph{The resolvent of the sixth degree of the icosahedral equation, whose solutions are the six forms \(g\), has the form}
\[\EqKey{en-eq-190-7}g^{6}-10\chi g^{3}-\varphi g+5\chi^{2}=0.\tag{7}\]
To derive from it a resolvent depending only on the ratio \(z=z_{1}:z_{2}\), put, for example,
\[\EqKey{en-eq-190-8}G(z)=\frac{g(z_{1}, z_{2})\varphi(z_{1}, z_{2})}{12\chi(z_{1}, z_{2})^{2}}.\tag{8}\]
Equation \Go{en-eq-190-7}{(7)} then goes over into the following equation for \(G\):
\[\EqKey{en-eq-190-9}G^{6}+10ZG^{3}-12Z^{2}G+5Z^{2}=0.\tag{9}\]

The relation between the form \(g(z_{1}, z_{2})\) and the function \(\xi(z)\) is given by
\[\EqKey{en-eq-191-10}g(z_{1}, z_{2})^{3}=\xi(z)\chi(z_{1}, z_{2})\tag{10}\]
\NFolio{FR2}{71}Equation \Go{en-eq-190-7}{(7)} then gives
\[(\xi^{2}-10\xi+5)\chi^{2}=\varphi\sqrt[3]{\xi\chi}\]
from which we recover the resolvent \Go{en-eq-188-3}{(3)} by cubing and using the icosahedral equation \Go{en-eq-154-4}{(4)} on \Go{en-f-FR2-56}{p. 56}.

By \Go{en-eq-189-4}{(4)} and \Go{en-eq-189-5}{(5)} even the square roots of the forms \(g\) are rational in \(z_{1}\), \(z_{2}\):
\[\EqKey{en-eq-192-11}\sqrt{g_{\infty}}=\sqrt{5}z_{1}z_{2},\quad \sqrt{g_{\nu}}=\varepsilon^{\nu}z_{1}^{2}+z_{1}z_{2}-\varepsilon^{4\nu}z_{2}^{2},\quad \nu=0, 1, \cdots, 4\tag{11}\]
they belong to the six conjugate cyclic divisors \(\mathfrak{G}_{2\cdot 5}\) of the homogeneous icosahedral group. In terms of the three quadratic combinations
\[\EqKey{en-eq-192-12}u_{0}=z_{1}z_{2},\quad u_{1}=z_{1}^{2},\quad u_{2}=-z_{2}^{2}\tag{12}\]
subject to the relation
\[u_{0}^{2}+u_{1}u_{2}=0\tag{13}\]
the square roots of the forms \(g\) can be written as follows:
\[\EqKey{en-eq-192-14}\sqrt{g_{\infty}}=\sqrt{5}u_{0},\quad \sqrt{g_{\nu}}=u_{0}+\varepsilon^{\nu}u_{1}+\varepsilon^{4\nu}u_{2}.\tag{14}\]
\emph{The square roots of the forms \(g\), uniquely defined by} \Go{en-eq-192-11}{(11)}, \emph{are thus connected by the following relations:}
\[\EqKey{en-eq-192-15}\left\{\begin{aligned} -\sqrt{5}\sqrt{g_{\infty}}+\sqrt{g_{0}}+\sqrt{g_{1}}+\sqrt{g_{2}}+\sqrt{g_{3}}+\sqrt{g_{4}}&=0, \\ \sqrt{g_{0}}+\varepsilon^{2}\sqrt{g_{1}}+\varepsilon^{4}\sqrt{g_{2}}+\varepsilon\sqrt{g_{3}}+\varepsilon^{3}\sqrt{g_{4}}&=0, \\ \sqrt{g_{0}}+\varepsilon^{3}\sqrt{g_{1}}+\varepsilon\sqrt{g_{2}}+\varepsilon^{4}\sqrt{g_{3}}+\varepsilon^{2}\sqrt{g_{4}}&=0. \end{aligned}\right.\tag{15}\]

Under the binary linear substitutions of the homogeneous icosahedral group, \(u_{0}\), \(u_{1}\), \(u_{2}\) must undergo ternary linear substitutions. Since the substitution \(-1\) leaves each of them unchanged, \emph{we arrive at a group \(\mathfrak{G}_{60}\) of only sixty ternary substitutions of the \(u\), isomorphic to the inhomogeneous icosahedral group \(\mathfrak{G}_{60}\) and generated by the two substitutions which we will again denote by \(S\) and \(T\):}
\[u_{0}'=u_{0},\quad u_{1}'=\varepsilon u_{1},\quad u_{2}'=\varepsilon^{4}u_{2}\tag{S}\]
\[\left\{\begin{aligned} \sqrt{5}u_{0}'&=u_{0}+u_{1}+u_{2}, \\ \sqrt{5}u_{1}'&=2u_{0}+(\varepsilon^{2}+\varepsilon^{3})u_{1}+(\varepsilon+\varepsilon^{4})u_{2}, \\ \sqrt{5}u_{2}'&=2u_{0}+(\varepsilon+\varepsilon^{4})u_{1}+(\varepsilon^{2}+\varepsilon^{3})u_{2}. \end{aligned}\right.\tag{T}\]
The substitutions of this ternary group \(\mathfrak{G}_{60}\) are \emph{unimodular}, and they transform the quadratic form \((u_{0}^{2}+u_{1}u_{2})\) into itself\Fn{For the theory of the ternary group \(\mathfrak{G}_{60}\) with the \(u\) varying independently, its invariants and its form problem, cf. ``Ikos.,'' p. 211 ff.}.

The resolvent \Go{en-eq-190-7}{(7)} is called a ``\emph{Jacobi equation}.'' Among the ``multiplier equations'' that \Sp{Jacobi}\Fn{Cf. his ``Notices sur les fonctions elliptiques''\Qm{10} in Journ. f. Math., vol. 3, p. 308, or \Sp{Jacobi}'s Werke, vol. 1, p. 261.}\Qt{10}{``Notices on elliptic functions''} set up for the transformation \NFolio{FR2}{72}of prime degree \(n\) of elliptic functions, he found equations of degree \((n+1)\) in which the square roots of the \((n+1)\) solutions can be expressed by means of the \(n\)th roots of unity in terms of \(\frac{1}{2}(n+1)\) quantities \(u_{0}\), \(u_{1}\), \(u_{2}\), \(\cdots\), \(u_{\frac{n-1}{2}}\) in precisely the way we have seen in \Go{en-eq-192-14}{(14)} for \(n=5\). The relations \Go{en-eq-192-15}{(15)} also admit of a generalization here\Fn{For the general notion of ``Jacobi equations'' and in particular for those of the sixth degree, cf. ``Ikos.,'' p. 148 ff. and 223 ff.}.

\Head{\SecKey{1.3-s7}\HeadMark{1.3-h195}{§ 7. Discriminant of the Resolvent of the Sixth Degree}§ 7. Discriminant of the Resolvent of the Sixth Degree.}
The substitution \(S\) transforms the form \(g_{\infty}\) into itself, but \(S\) permutes the other five forms \(g_{\nu}\) cyclically, so that \(S\) effects an even permutation of all six forms \(g\). The substitution \(T\) belongs to two of the six conjugate dihedral groups \(\mathfrak{G}_{2\cdot 10}\)\Fn{The inhomogeneous icosahedral group \(\mathfrak{G}_{60}\) contains 15 conjugate substitutions of period 2, while the six dihedral groups \(\mathfrak{G}_{10}\) contain a total of 30 such substitutions, so that each of them does indeed occur in two dihedral groups.}. Thus \(T\) transforms two forms \(g\) into themselves, and since \(T^{2}=-1\) takes each of the \(g\) into itself, applying \(T\) interchanges the other four in pairs. This again gives an even permutation of all six \(g\). We record the theorem at once: \emph{The monodromy group of the resolvent of the sixth degree consists of 60 ``even'' permutations of the six roots corresponding to the icosahedral substitutions.}

Thus the product of the differences
\[P_{g}(z_{1}, z_{2})=\prod_{\mu=0}^{4}(g_{\infty}-g_{\mu})\cdot\prod_{\nu<\nu'}(g_{\nu}-g_{\nu'})\tag{1}\]
of the six roots \Go{en-eq-189-4}{(4)} and \Go{en-eq-189-5}{(5)} on \Go{en-f-FR2-70}{p. 70} of the resolvent \Go{en-eq-190-7}{(7)} on \Go{en-f-FR2-70}{p. 70} is an invariant of the icosahedral group, and one of degree \(60\) at that. This invariant has the factor \(\psi(z_{1}, z_{2})\), and since removing it leaves an invariant factor of degree \(30\), the invariant equals the square of the ground form \(\psi\) apart from a constant factor. The fact is that for \(\psi=0\) the resolvent has two double roots, as we see most easily from equation \Go{en-eq-190-9}{(9)} on \Go{en-f-FR2-70}{p. 70}, which for \(Z=1\) takes the form
\[(G^{2}+G-1)^{2}(G^{2}-2G+5)=0\FnM{en8}\]\FnT{en8}{In view of the relation \Go{en-eq-190-8}{(8)} on \Go{en-f-FR2-70}{p. 70}, equation \Go{en-eq-190-7}{(7)} there then also has two double roots for \(\psi=0\).}We find the constant factor as usual by putting \(z_{1}=1\), \(z_{2}=0\). \emph{As an invariant of the icosahedral group, the product of the differences of the six} \NFolio{FR2}{73}\emph{roots of the resolvent} \Go{en-eq-190-7}{(7)} on \Go{en-f-FR2-70}{p. 70} \emph{is given by}
\[\EqKey{en-eq-197-2}P_{g}(z_{1}, z_{2})=-25\sqrt{5}\psi(z_{1}, z_{2})^{2}\tag{2}\]
\emph{from which, with the aid of the icosahedral equation} \Go{en-eq-154-4}{(4)} on \Go{en-f-FR2-56}{p. 56}, \emph{we calculate the product of the differences of the roots of the resolvent} \Go{en-eq-190-9}{(9)} on \Go{en-f-FR2-70}{p. 70} \emph{to be}
\[\EqKey{en-eq-197-3}P_{G}(z)=-12^{3}\cdot 25\sqrt{5}Z^{5}(Z-1).\tag{3}\]

If \(g\) and \(g'\) are two distinct roots of equation \Go{en-eq-190-7}{(7)} on \Go{en-f-FR2-70}{p. 70}, it follows from this equation that
\[g^{6}-g'^{6}-10\chi(g^{3}-g'^{3})=\varphi(g-g')\]
holds identically in \(z_{1}\), \(z_{2}\). Since \(g'\) is not identical with \(g\),
\[(g^{3}+g'^{3}-10\chi)(g^{2}+gg'+g'^{2})=\varphi\]
also holds identically. Thus the form \((g^{2}+gg'+g'^{2})\) of degree eight vanishes only at the centers of faces of the icosahedron. Now we have
\[g^{3}-g'^{3}=(g-g')(g^{2}+gg'+g'^{2})\]
and from this we find for the product of the differences of the six cubes of the forms \(g\)
\[\prod_{\mu=0}^{4}(g_{\infty}^{3}-g_{\mu}^{3})\prod_{\nu<\nu'}(g_{\nu}^{3}-g_{\nu'}^{3})=P_{g}\cdot\prod(g^{2}+gg'+g'^{2})\]
where on the right we mean the product of the 15 factors \((g^{2}+gg'+g'^{2})\) formed in the same way as the product on the left. By what we have just seen, this product equals the sixth power of the form \(\varphi\) apart from a constant factor. Substituting also the value \Go{en-eq-197-2}{(2)} for \(P_{g}\), we can write
\[\EqKey{en-eq-198-4}\prod_{\mu=0}^{4}(g_{\infty}^{3}-g_{\mu}^{3})\prod_{\nu<\nu'}(g_{\nu}^{3}-g_{\nu'}^{3})=c\varphi^{6}\psi^{2}\tag{4}\]
where, on putting \(z_{1}=1\), \(z_{2}=0\), we calculate \(c\) to be
\[c=-\prod_{\mu=0}^{4}\varepsilon^{\mu}\cdot\prod_{\nu<\nu'}(\varepsilon^{\nu}-\varepsilon^{\nu'})=25\sqrt{5}\]
Equation \Go{en-eq-198-4}{(4)} now gives, by \Go{en-eq-191-10}{(10)} on \Go{en-f-FR2-70}{p. 70},
\[P_{\xi}(z)\cdot\chi^{15}=25\sqrt{5}\varphi^{6}\psi^{2}.\]
Using the icosahedral equation \Go{en-eq-154-4}{(4)} on \Go{en-f-FR2-56}{p. 56} we conclude that \emph{the product of the differences \(P_{\xi}(z)\) of the six roots \(\xi\) of the resolvent of the sixth degree} \Go{en-eq-188-3}{(3)} on \Go{en-f-FR2-69}{p. 69} \emph{can be written as a rational function of \(Z\) as follows:}
\[\EqKey{en-eq-198-5}P_{\xi}(z)=-12^{9}\cdot 25\sqrt{5}Z^{2}(Z-1).\tag{5}\]

Formulas \Go{en-eq-197-2}{(2)}, \Go{en-eq-197-3}{(3)} and \Go{en-eq-198-5}{(5)} give us at once \NFolio{FR2}{74}the discriminants of the various forms of the resolvent of the sixth degree as well. As they must, they belong to the field \((\mathfrak{R},\penalty300  \varphi,\penalty300  \psi,\penalty300  \chi)\) or \((\mathfrak{R}, Z)\), as the case may be, determined by the coefficients of the resolvent. \emph{Here too adjoining the square root of the discriminant amounts to adjoining \(\sqrt{5}\), which again gives us a natural irrationality of the resolvent.} The remaining algebraic conclusions too follow those for the resolvent of the fifth degree exactly. \emph{The Galois group of the resolvent of the sixth degree, like that of the resolvent of the fifth degree, is the complementary group of the normal divisor \(\mathfrak{G}_{2}\) consisting of the operations 1 and \(V^{2}\cdot U\) in the Galois group \(\mathfrak{G}_{4\cdot 60}\) of the icosahedral equation.} In fact, by \Go{en-eq-189-4}{(4)} and \Go{en-eq-189-5}{(5)} on \Go{en-f-FR2-70}{p. 70} the operation \(V^{2}\cdot U\) leaves each of the \(g\) unchanged. What we said about the resolvent of the fifth degree applies word for word to the question whether our equations of the sixth degree are partial or total resolvents of the icosahedral equation. Only after we adjoin \(\varepsilon\) do the equations of the sixth degree give us \emph{total resolvents} of the icosahedral equation. Accordingly, after adjoining \(\varepsilon\) we can express the solution \(z\) of the icosahedral equation rationally in terms of the roots of a resolvent of the sixth degree. From \Go{en-eq-189-5}{(5)} on \Go{en-f-FR2-70}{p. 70}, for example, we easily deduce the equations
\[\sum_{\nu=0}^{4}\varepsilon^{4\nu}g_{\nu}=2zg_{\infty},\quad \sum_{\nu=0}^{4}\varepsilon^{\nu}g_{\nu}=-2z^{-1}g_{\infty}\tag{6}\]
which the operation \(V^{2}\cdot U\) again takes into one another.

\Head{\SecKey{1.3-s8}\HeadMark{1.3-h200}{§ 8. Relation between the Two Resolvents of the Fifth and Sixth Degrees}§ 8. Relation between the Two Resolvents of the Fifth and Sixth Degrees.}
As partial resolvents of the icosahedral equation, the equations of the fifth and sixth degrees we have studied belong to the same normal divisor \(\mathfrak{G}_{2}\) of the Galois group \(\mathfrak{G}_{4\cdot 60}\) of the icosahedral equation. It follows \emph{that we must always be able to express any root of either of our two resolvents as a rational function of the roots of the other, the only irrationality allowed in the coefficients being \(\sqrt{5}\), which, after all, is a ``natural'' one for both resolvents.}

It is easy, for example, to give the expression in question for the first solution \(\xi\) of the resolvent of the sixth degree in terms of the five roots of the resolvent of the fifth degree \Go{en-eq-173-5}{(5)} on \Go{en-f-FR2-63}{p. 63}. From \Go{en-eq-173-3}{(3)} on \Go{en-f-FR2-62}{p. 62} we read off
\[\sum_{\nu=0}^{4}\varepsilon^{\nu}f_{\nu}=-25z_{1}^{2}z_{2}^{4},\quad \sum_{\nu=0}^{4}\varepsilon^{4\nu}f_{\nu}=-25z_{1}^{4}z_{2}^{2}\]
and by multiplying and using \Go{en-eq-189-4}{(4)} and \Go{en-eq-191-10}{(10)} on \Go{en-f-FR2-70}{p. 70} we conclude that
\[\left(\sum_{\nu}\varepsilon^{\nu}f_{\nu}\right)\cdot\left(\sum_{\nu}\varepsilon^{4\nu}f_{\nu}\right)=625z_{1}^{6}z_{2}^{6}=5\xi\chi(z_{1}, z_{2})\]
where here and in the next few formulas the summation always extends over the numbers \(\nu=0,\penalty300  1,\penalty300  2,\penalty300  3,\penalty300  4\). Expanding the left side \NFolio{FR2}{75}of the last equation and using the fact that the first two power sums of the \(f_{\nu}\) vanish, we readily arrive at the theorem: \emph{The first root \(\xi\) of the resolvent of the sixth degree can be expressed in terms of the solutions of the resolvent of the fifth degree} \Go{en-eq-173-5}{(5)} on \Go{en-f-FR2-63}{p. 63} \emph{as follows:}
\[\sqrt{5}\xi\chi=\sum_{\nu}f_{\nu}f_{\nu+1}\tag{1}\]
\emph{where the subscripts of the solutions \(f\) are to be reduced \(\mkern-8mu\mon{5}\) if necessary.} The permutations of the \(f_{\nu}\) corresponding to the substitutions \(T\), \(S\cdot T\), \(S^{2}\cdot T\), \(S^{3}\cdot T\), \(S^{4}\cdot T\) give expressions for the remaining roots of the resolvent \Go{en-eq-188-3}{(3)} on \Go{en-f-FR2-69}{p. 69}\Fn{Compare with this the work of \Sp{Kronecker} described in ``Ikos.,'' p. 153 ff.}.

To solve the converse problem we start from the product of the differences \(P_{g}\) for the resolvent of the sixth degree \Go{en-eq-190-7}{(7)} on \Go{en-f-FR2-70}{p. 70}. We see from the expression \Go{en-eq-197-2}{(2)} on \Go{en-f-FR2-73}{p. 73} for \(P_{g}\) that the four zeros of each of the 15 conjugate forms \((g-g')\) of degree four lie at four midpoints of edges of the icosahedron. In particular, the four zeros of \((g_{\infty}-g_{0})\) lie on the real \(z\)-axis at the points
\[z=-\frac{1+\sqrt{5}}{2}\pm\sqrt{\frac{5+\sqrt{5}}{2}},\quad z=-\frac{1-\sqrt{5}}{2}\pm\sqrt{\frac{5-\sqrt{5}}{2}}\]
that is, at the four midpoints of edges lying on this circle of symmetry of the icosahedral tessellation (cf. \Go{en-fig-FR2_046.4}{Fig. 4}, p. 46). Accordingly, the substitutions \(T\) and \(T\cdot U\), and hence also \(U\), transform the form \((g_{\infty}-g_{0})\) into itself apart from the sign. Thus a unique circle of symmetry, the real \(z\)-axis, belongs to the form \((g_{\infty}-g_{0})\), and so too does a unique one of the 15 substitutions of period 2, namely \(U\), whose axis of rotation is perpendicular to the diametral plane of the circle of symmetry.

Now the four-group \(\mathfrak{G}_{4}\) consisting of 1, \(T\), \(U\), \(T\cdot U\) is precisely the one that belongs to the first root \(\zeta\) of the resolvent of the fifth degree given in \Go{en-eq-170-7}{(7)} on \Go{en-f-FR2-62}{p. 62}. Starting from \((g_{\infty}-g_{0})\) and applying a substitution of period 3 in the corresponding tetrahedral group \(\mathfrak{G}_{12}\), we find \((g_{1}-g_{4})\) and \((g_{2}-g_{3})\) as the forms corresponding to the other two circles of symmetry of the four-group. The product of all three forms therefore has a zero of the second order at each of the six points of intersection of these three circles of symmetry. But just these points, counted once each, are the zeros of the form \(f(z_{1}, z_{2})\) of degree six given in \Go{en-eq-172-1}{(1)} on \Go{en-f-FR2-62}{p. 62}. Hence we can write
\[(g_{\infty}-g_{0})(g_{1}-g_{4})(g_{2}-g_{3})=cf(z_{1}, z_{2})^{2}\]
where \(c\) is a constant. Putting \(z_{1}=1\), \(z_{2}=0\) gives \(c=\sqrt{5}\). We can also confirm this result by direct calculation if we substitute for the \(g\) their expressions \Go{en-eq-189-4}{(4)} and \Go{en-eq-189-5}{(5)} on \Go{en-f-FR2-70}{p. 70}. \NFolio{FR2}{76}Using \Go{en-eq-172-2}{(2)} on \Go{en-f-FR2-62}{p. 62}, we arrive at the result: \emph{The first root \(\zeta\) of the resolvent of the fifth degree} \Go{en-eq-169-6}{(6)} on \Go{en-f-FR2-61}{p. 61} \emph{can be expressed in terms of the roots of the resolvent of the sixth degree} \Go{en-eq-190-7}{(7)} on \Go{en-f-FR2-70}{p. 70} \emph{as follows:}
\[\EqKey{en-eq-204-2}\sqrt{5}\zeta\chi=(g_{\infty}-g_{0})(g_{1}-g_{4})(g_{2}-g_{3}).\tag{2}\]
To express the other roots \(\zeta\) we must leave \(g_{\infty}\) unchanged and permute the five quantities \(g_{0}\), \(g_{1}\), \(g_{2}\), \(g_{3}\), \(g_{4}\) cyclically\Fn{By a transformation of the form \Go{en-eq-204-2}{(2)} \Sp{Hermite} had already derived the resolvent of the fifth degree that exists in this case from the modular equation of the sixth degree for transforming elliptic functions in the case of the prime degree 5. Cf. the paper ``Sur la résolution de l'équation du cinquième degré,''\Qm{11} Compt. Rend., vol. 46 (1858).}\Qt{11}{``On the solution of the equation of the fifth degree''}.

\selectlanguage{english}\frenchspacing
\UnitStart{1.4}{PART ONE, CHAPTER 4}{1.4. Transcendental Solution of the Icosahedral Equation}
\Source{Braunschweig: Vieweg, 1926, pp.~76--99}
\PaperTitle{Chapter Four.\NL Transcendental Solution of the Icosahedral Equation.}
\Head{\SecKey{1.4-s1}\HeadMark{1.4-h205}{§ 1. Introduction of the Modular Group G}§ 1. Introduction of the Modular Group \(\mathfrak{G}\).}
The algebraic equations that arise in the division and transformation of elliptic functions gave fresh impetus on several occasions to the development of algebra in the last century. The so-called general division equations and the process of solving them served \Sp{Abel} as a model when he worked out the solution of the equations later named after him. The modular equations for a transformation of prime degree guided \Sp{Galois} in working out his principles of group theory. The methods of solving the equation of the fifth degree by elliptic functions that \Sp{Hermite}, \Sp{Kronecker} and \Sp{Brioschi} developed in the late fifties of the last century start from the modular and multiplier equations that arise in the transformation of degree five of elliptic functions, and are most closely connected with our discussion in the last chapter of the resolvents of the icosahedral equation. The real foundation for understanding these matters lies in the transcendental solution of the icosahedral equation by elliptic modular functions. To present it we must acquaint ourselves with some of the main theorems on elliptic modular functions, which we will also need to have at hand for other investigations later on. For all further details we must refer to the special treatises (cf. the note on \Go{en-f-FR2-24}{p. 24})\Fn{Cf. in this connection the preliminary remarks that \Sp{Klein} prefixed to the reprint of his papers on elliptic modular functions in vol. 3, p. 3, of the ``Ges. Abh.''}.

\NFolio{FR2}{77}Let \(\omega=\xi+i\eta\) be a complex variable\Fn{In the theory of elliptic functions \(\omega\) is the ratio of the periods of the elliptic integral of the first kind. To make it easier to refer to the special treatises we retain the notation \(\omega\) here.} which we will subject to an \emph{integral unimodular substitution}
\[\EqKey{en-eq-207-1}\omega'=\frac{\alpha\omega+\beta}{\gamma\omega+\delta},\quad \alpha\delta-\beta\gamma=1\tag{1}\]
We again use the symbol \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) for short to represent the substitutions \Go{en-eq-207-1}{(1)} and denote them by \(S\), \(T\), etc. As with the inhomogeneous substitutions on \Go{en-f-FR2-25}{p. 25}, here too we can change the signs of all four integral coefficients at once without changing the substitution. Composing two substitutions
\[S=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix},\quad S'=\begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix}\tag{2}\]
by the rule \Go{en-eq-11-6}{(6)} on \Go{en-f-FR2-3}{p. 3}, we arrive at the substitution
\[S'\cdot S=\begin{pmatrix} \alpha'\alpha+\beta'\gamma, & \alpha'\beta+\beta'\delta \\ \gamma'\alpha+\delta'\gamma, & \gamma'\beta+\delta'\delta \end{pmatrix}\]
which is again integral and, as we readily verify, unimodular. \emph{The totality of the integral unimodular substitutions} \Go{en-eq-207-1}{(1)} \emph{forms a group \(\mathfrak{G}\) which lies at the foundation of the theory of elliptic modular functions and is called the ``modular group.''}

Two points \(\omega\) and \(\omega'\) connected by a substitution \Go{en-eq-207-1}{(1)} of the modular group \(\mathfrak{G}\) are called ``\emph{equivalent}'' with respect to \(\mathfrak{G}\). If we write \(\omega=\xi+i\eta\), \(\omega'=\xi'+i\eta'\), we get from \Go{en-eq-207-1}{(1)}
\[\EqKey{en-eq-208-3}\xi'=\frac{\alpha\gamma(\xi^{2}+\eta^{2})+(\alpha\delta+\beta\gamma)\xi+\beta\delta}{(\gamma\xi+\delta)^{2}+(\gamma\eta)^{2}},\quad \eta'=\frac{\eta}{(\gamma\xi+\delta)^{2}+(\gamma\eta)^{2}}.\tag{3}\]
Thus if \(\eta\neq 0\), \(\eta'\) and \(\eta\) always have the same sign. We call the part of the \(\omega\)-plane characterized by \(\eta>0\) the \emph{positive \(\omega\)-half-plane,} and the region with \(\eta<0\) the \emph{negative \(\omega\)-half-plane.} By \Go{en-eq-208-3}{(3)} the points equivalent to a point of either half-plane then always belong to that same half-plane, and a point of the real \(\omega\)-axis can be equivalent with respect to \(\mathfrak{G}\) only to another real point \(\omega\). Here we must count the point \(\infty\) among the real points.

Since the invariant \(j=\alpha+\delta\) of \(S\) is an integer, we conclude from \Go{en-f-FR2-26}{p. 26} ff. that \emph{all substitutions of the modular group \(\mathfrak{G}\) are nonloxodromic. More precisely, for \(\alpha+\delta=0\) we have elliptic substitutions of period 2, for \(|\alpha+\delta|=1\) likewise elliptic substitutions of period 3, for \(|\alpha+\delta|=2\) parabolic substitutions besides the identity substitution, and finally for \(|\alpha+\delta|>2\) hyperbolic substitutions.} By \Go{en-eq-74-8}{(8)} on \Go{en-f-FR2-25}{p. 25} the two poles of an elliptic substitution lie at two points of the \(\omega\)-half-planes symmetric about the real \NFolio{FR2}{78}axis, whereas the poles of the parabolic and hyperbolic substitutions lie on the real \(\omega\)-axis, those of the parabolic substitutions at rational points.

Like the polyhedral groups (\Go{en-f-FR2-50}{p. 50}), the modular group \(\mathfrak{G}\) too can be put in \emph{homogeneous} form. We split \(\omega\) into the ratio \(\omega_{1}:\omega_{2}\) of two homogeneous variables \(\omega_{1}\), \(\omega_{2}\)\Fn{In the theory of elliptic functions \(\omega_{1}\), \(\omega_{2}\) are then simply the two periods of the elliptic integral of the first kind.} and let the two homogeneous substitutions
\[\left\{\begin{aligned} \omega_{1}'&=+\alpha\omega_{1}+\beta\omega_{2},\quad \omega_{2}'=+\gamma\omega_{1}+\delta\omega_{2}, \\ \omega_{1}'&=-\alpha\omega_{1}-\beta\omega_{2},\quad \omega_{2}'=-\gamma\omega_{1}-\delta\omega_{2} \end{aligned}\right.\tag{4}\]
correspond to the inhomogeneous substitution \Go{en-eq-207-1}{(1)}. Either arises from the other by composition with the substitution \(\omega_{1}'=-\omega_{1}\), \(\omega_{2}'=-\omega_{2}\), which we will denote symbolically by \(-1\). Though here we are dealing with groups of infinite order, the following theorem will be clear at once: \emph{The two substitutions 1 and \(-1\) form a normal divisor of the homogeneous modular group, and the corresponding complementary group is isomorphic to the inhomogeneous modular group.}

We extended the polyhedral group (\Go{en-f-FR2-43}{p. 43} ff.) by using the diametral symmetry of the \(z\)-sphere to add ``substitutions of the second kind.'' For the modular group \(\mathfrak{G}\) a different kind of extension is in order. If \(\overline{\omega}=\xi-i\eta\) is the complex conjugate of \(\omega\), passing from \(\omega\) to \(\omega'=-\overline{\omega}\) amounts to reflecting the \(\omega\)-plane in the imaginary axis. Again each of the two half-planes goes into itself. This reflection transforms any one substitution
\[S=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\text{ into }S'=\begin{pmatrix} \alpha, & -\beta \\ -\gamma, & \delta \end{pmatrix}\]
and so transforms the inhomogeneous modular group \(\mathfrak{G}\) into itself. If, then, we denote this reflection by \(\overline{U}\), we get, by composing all the substitutions \Go{en-eq-207-1}{(1)} of the ``first'' kind with \(\overline{U}\), just as many \emph{integral unimodular substitutions of the ``second'' kind:}
\[\EqKey{en-eq-211-5}\omega'=\frac{\alpha\overline{\omega}-\beta}{\gamma\overline{\omega}-\delta},\quad \alpha\delta-\beta\gamma=1\tag{5}\]
which together with the substitutions \Go{en-eq-207-1}{(1)} form \emph{the ``extended'' modular group \(\overline{\mathfrak{G}}\)}:
\[\overline{\mathfrak{G}}=\mathfrak{G}+\mathfrak{G}\cdot\overline{U}.\tag{6}\]

As with the extended polyhedral groups, here too the \emph{reflections} among the substitutions \Go{en-eq-211-5}{(5)} are important. The square of the substitution \Go{en-eq-211-5}{(5)} is
\[\omega'=\frac{(\alpha^{2}-\beta\gamma)\omega-\beta(\alpha-\delta)}{\gamma(\alpha-\delta)\omega+(\delta^{2}-\beta\gamma)}.\]
\NFolio{FR2}{79}For it to be the identity substitution the condition \(\delta=\alpha\) is sufficient and necessary. \emph{The substitutions of the second kind of period 2 contained in the extended modular group \(\overline{\mathfrak{G}}\) are the following:}
\[\EqKey{en-eq-212-7}\omega'=\frac{\alpha\overline{\omega}-\beta}{\gamma\overline{\omega}-\alpha},\quad \alpha^{2}-\beta\gamma=1\tag{7}\]
\emph{each substitution} \Go{en-eq-212-7}{(7)} \emph{represents a ``reflection'' of the kind described more fully on} p. 44 ff. \emph{and has as its ``circle of symmetry'' or ``circle of inversion'' the circle cutting the real \(\omega\)-axis at right angles:}
\[\EqKey{en-eq-212-8}\gamma(\xi^{2}+\eta^{2})-2\alpha\xi+\beta=0,\quad \alpha^{2}-\beta\gamma=1.\tag{8}\]

\Head{\SecKey{1.4-s2}\HeadMark{1.4-h213}{§ 2. Net of Triangles and DB of the Modular Group}§ 2. Net of Triangles and DB of the Modular Group.}
Imagine drawing in either \(\omega\)-half-plane, say the positive one, the semicircles of symmetry \Go{en-eq-212-8}{(8)} of all the reflections in \(\overline{\mathfrak{G}}\). A curious figure appears in this half-plane, one that has become an extraordinarily valuable aid in developing the theory of elliptic modular functions. It is easy to arrange these circles so that we can see at a glance what we have. First, for \(\gamma=0\) we have infinitely many straight lines
\[\EqKey{en-eq-214-1}2\xi=\beta,\quad \beta=0, \pm 1, \pm 2, \pm 3, \cdots\tag{1}\]
perpendicular to the real \(\omega\)-axis and following one another at intervals of \(\frac{1}{2}\), starting with the imaginary axis. If \(\gamma\neq 0\), we may put \(\gamma>0\), since we are free to change the signs of \(\alpha\), \(\beta\), \(\gamma\) together. From \Go{en-eq-212-8}{(8)} of \Go{en-1.4-s1}{§ 1} we then get as the equation of the circle of symmetry
\[\left(\xi-\frac{\alpha}{\gamma}\right)^{2}+\eta^{2}=\left(\frac{1}{\gamma}\right)^{2}\tag{2}\]
where we must admit all positive integers \(\gamma=1,\penalty300  2,\penalty300  3,\penalty300  \cdots\) and for each \(\gamma\) let \(\alpha\) run through all positive and negative integers satisfying the congruence
\[\alpha^{2}\equiv 1 \pmod{\gamma}\]
Thus we have the circles of radius 1 about the integral points \(\omega=0,\penalty300  \pm 1,\penalty300  \pm 2,\penalty300  \cdots\), then those of radius \(\frac{1}{2}\) about the points \(\omega=\pm\frac{1}{2},\penalty300  \pm\frac{3}{2},\penalty300  \pm\frac{5}{2},\penalty300  \cdots\), next those of radius \(\frac{1}{3}\) about the points \(\omega=\pm\frac{1}{3},\penalty300  \pm\frac{2}{3},\penalty300  \pm\frac{4}{3},\penalty300  \pm\frac{5}{3},\penalty300  \cdots\), those of radius \(\frac{1}{4}\) about the points \(\omega=\pm\frac{1}{4},\penalty300  \pm\frac{3}{4},\penalty300  \pm\frac{5}{4},\penalty300  \cdots\), etc.

For a detailed study of the division of the positive \(\omega\)-half-plane by all the circles of symmetry of the reflections in \(\overline{\mathfrak{G}}\) see, for example, ``Ellipt. Funkt.'' I, 285 ff. \emph{We} \NFolio{FR2}{80}\emph{get a net of infinitely many circular-arc triangles with angles \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), 0 spanning the whole \(\omega\)-half-plane without a gap.} \Go{en-fig-FR2_080.8}{Fig. 8} alongside, in which we have drawn a few triangles of the net and shaded alternate ones to help the eye, may give some idea of what this net looks like. We have marked a few values of \(\omega\), where \(\varrho\) denotes the cube root of unity \(\frac{-1+i\sqrt{3}}{2}\).

\Figs{\OneFig{FR2_080.8}{8}}
The key to understanding this figure is the theorem that any substitution of the group \(\overline{\mathfrak{G}}\) transforms each reflection \Go{en-eq-212-7}{(7)} of \Go{en-1.4-s1}{§ 1} into another reflection and that consequently every substitution of the extended modular group takes the system of all the semicircles \Go{en-eq-212-8}{(8)} of \Go{en-1.4-s1}{§ 1} into itself. In particular, then, reflection or transformation by reciprocal radii in any one of the semicircles \Go{en-eq-212-8}{(8)} takes the whole figure of semicircles into itself. Consider in particular the three circles of symmetry
\[\xi=0,\quad 2\xi+1=0,\quad \xi^{2}+\eta^{2}=1\tag{3}\]
two of which are parallel straight lines, and denote the reflections in them by \(\overline{U}\), \(\overline{T}\), \(\overline{S}\):
\[\EqKey{en-eq-217-4}\omega'=\overline{S}(\omega)=\frac{1}{\overline{\omega}},\quad \omega'=\overline{T}(\omega)=-\overline{\omega}-1,\quad \omega'=\overline{U}(\omega)=-\overline{\omega}.\tag{4}\]
They bound the shaded triangle in \Go{en-fig-FR2_080.8}{Fig. 8} with vertices \(\omega=\varrho\), \(i\) and \(i\infty\), which we will call \NFolio{FR2}{81}the ``\emph{first triangle}'' of the whole net\Fn{We have a triangle in the strict sense only when we project the figure onto the ``\(\omega\)-sphere.''}. The reflections \Go{en-eq-217-4}{(4)} take the first triangle into the three neighboring triangles left blank in \Go{en-fig-FR2_080.8}{Fig. 8}. Let us name these triangles \(\overline{S}\), \(\overline{T}\) and \(\overline{U}\) after the reflections \Go{en-eq-217-4}{(4)}, and correspondingly give the first triangle the symbol 1 of the identity substitution as its name. The triangle \(\overline{S}\), whose vertex of angle 0 reaches the point \(\omega=0\) of the real \(\omega\)-axis, again goes over by reflection in its three sides into three neighboring triangles, one of which is the first triangle 1. We could get the other two from triangle 1 by the substitutions \(\overline{S}\cdot\overline{U}\) and \(\overline{S}\cdot\overline{T}\). Again let these substitutions give them their names. \emph{We can now construct the whole net of triangles by carrying on the process of reflection we have started from triangle 1. Little by little the circular-arc triangles span the whole \(\omega\)-half-plane once and without a gap, fitting neatly together six or four at a time about their vertices in the interior of the half-plane.} The process never comes to an end. Toward the real \(\omega\)-axis ever new triangles follow, growing smaller and smaller.

We have now the easily proved theorem: \emph{For the region of the positive \(\omega\)-half-plane, triangle 1 is a} \textbf{DB} \emph{of the extended modular group \(\overline{\mathfrak{G}}\)}\Fn{It will be easy to understand why we apply the notion of a \textbf{DB} here to only part of the \(\omega\)-plane, namely the positive \(\omega\)-half-plane.}. Indeed, since the triangles of the net span the whole \(\omega\)-half-plane once and without a gap, each point of this half-plane belongs to a definite triangle and has an equivalent in the corresponding point of triangle 1. But no two distinct equivalent points can occur in triangle 1. Otherwise there would have to be a substitution other than 1 in \(\overline{\mathfrak{G}}\) taking triangle 1 into itself. Now this substitution, since it represents a ``conformal'' mapping of triangle 1 onto itself, would have to take each of the vertices \(\varrho\), \(i\) and \(i\infty\) separately into itself. But only the identity substitution 1 does this, as a simple calculation shows.

As we constructed the first triangles of the net above by reflection from triangle 1, we named them after the substitutions that carry triangle 1 into them. Triangle 1 was surrounded in the first instance by the triangles \(\overline{S}\), \(\overline{T}\), \(\overline{U}\), and triangle \(\overline{S}\) in turn by the triangles \(\overline{S}\cdot\overline{S}=1\), \(\overline{S}\cdot\overline{T}\), \(\overline{S}\cdot\overline{U}\). Suppose that in the course of the reflections we have reached a triangle of the net that arises from 1 by the substitution \(V\) of the first or second kind. We are then to name the three triangles immediately adjacent to \(V\) by \(V\cdot\overline{S}\), \(V\cdot\overline{T}\), \(V\cdot\overline{U}\), except where they already have names, \NFolio{FR2}{82}that is, belong to the part of the net already constructed. Thus to pass to neighboring triangles we need only prefix one more factor \(\overline{S}\) or \(\overline{T}\) or \(\overline{U}\) to the symbolic products we have so far used as names for the triangles\Fn{Remember that we are to read the factors of the symbolic products from right to left.}. All the triangles of the net get symbolic products of the factors \(\overline{S}\), \(\overline{T}\), \(\overline{U}\) as names. This gives us the theorem: \emph{All substitutions of the extended modular group can be expressed as symbolic products of the factors \(\overline{S}\), \(\overline{T}\), \(\overline{U}\), that is, the substitutions \(\overline{S}\), \(\overline{T}\), \(\overline{U}\) generate the modular group \(\overline{\mathfrak{G}}\).} Since we must take account here of the relations
\[\EqKey{en-eq-219-5}\overline{S}^{2}=1,\quad \overline{T}^{2}=1,\quad \overline{U}^{2}=1\tag{5}\]
we need admit only those symbolic products in which no two consecutive factors are equal.

The products we have just considered give us a substitution of the first or second kind according as the number of factors is even or odd. If we group the factors in pairs in a product with an even number of factors, which therefore represents a substitution \(V\) of the original modular group \(\mathfrak{G}\), we can express \(V\) as a symbolic product of factors \(\overline{U}\cdot\overline{T}\), \(\overline{S}\cdot\overline{U}\), \(\overline{T}\cdot\overline{S}\), \(\overline{T}\cdot\overline{U}\), \(\overline{U}\cdot\overline{S}\), \(\overline{S}\cdot\overline{T}\). Denote the first three substitutions by \(S\), \(T\), \(U\). The last three are their inverses:
\[\EqKey{en-eq-220-6}\left\{\begin{aligned} S&=\overline{U}\cdot\overline{T},\quad T=\overline{S}\cdot\overline{U},\quad U=\overline{T}\cdot\overline{S}, \\ S^{-1}&=\overline{T}\cdot\overline{U},\quad T^{-1}=\overline{U}\cdot\overline{S},\quad U^{-1}=\overline{S}\cdot\overline{T}. \end{aligned}\right.\tag{6}\]
From \Go{en-eq-217-4}{(4)} we get
\[\EqKey{en-eq-220-7}S=\begin{pmatrix} 1, & 1 \\ 0, & 1 \end{pmatrix},\quad T=\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix},\quad U=\begin{pmatrix} 1, & 1 \\ -1, & 0 \end{pmatrix}\tag{7}\]
so that \(S\) is parabolic with pole \(\infty\), \(T\) elliptic of period 2 with poles \(\pm i\), and \(U\) elliptic of period 3 with poles \(\varrho\) and \(\varrho^{2}\):
\[T^{2}=1,\quad U^{3}=1.\tag{8}\]
In view of \Go{en-eq-219-5}{(5)} the last three equations of \Go{en-eq-220-6}{(6)} also give
\[S^{-1}\cdot T^{-1}\cdot U^{-1}=1,\quad U=S^{-1}\cdot T^{-1},\quad U^{-1}=U^{2}=T\cdot S.\tag{9}\]
Since \(U^{-1}\) too has period 3, we have the relation between \(S\) and \(T\)
\[T\cdot S\cdot T\cdot S\cdot T\cdot S=1.\tag{10}\]
We thus find the following expressions for the last four substitutions of \Go{en-eq-220-6}{(6)}
\[U=T\cdot S\cdot T\cdot S,\quad S^{-1}=T\cdot S\cdot T\cdot S\cdot T,\quad T^{-1}=T,\quad U^{-1}=T\cdot S\tag{11}\]
\NFolio{FR2}{83}in terms of \(S\) and \(T\). We have thus arrived at the theorem: \emph{Every substitution \(V\) of the original modular group \(\mathfrak{G}\) can be expressed as a symbolic product}
\[\EqKey{en-eq-220-12}V=S^{m_{1}}\cdot T\cdot S^{m_{2}}\cdot T\cdot S^{m_{3}}\cdots T\cdot S^{m_{\nu}}\tag{12}\]
\emph{where the \(m\) are positive integers, except that the first and last may also vanish}\Fn{If we also had \(m_{2}=0\), we could combine the two consecutive factors \(T\) into \(T^{2}=1\).}. \emph{Thus \(S\) and \(T\) are generating substitutions of the original modular group.} By \Go{en-eq-220-7}{(7)} the expression \Go{en-eq-220-12}{(12)} corresponds to the ``\emph{continued fraction expansion}'' of the substitution \(V\):
\[\omega'=m_{1}-\frac{1}{m_{2}-\frac{1}{m_{3}-\frac{1}{m_{4}-\ddots-\frac{1}{\omega+m_{\nu}}}}}\tag{13}\]

\Figs{\OneFig{FR2_083.9}{9}}
The substitutions \(V\) of the original modular group \(\mathfrak{G}\) taken together carry triangle 1 into all the shaded triangles of the net, and the triangle \(\overline{U}\) to the right of the imaginary axis into all the unshaded triangles of the net. Let us now join triangle 1 to its neighbor \(\overline{U}\), as indicated in \Go{en-fig-FR2_083.9}{Fig. 9}, to form a ``first pair of triangles,'' and likewise every other shaded triangle \(V\) to its unshaded neighbor \(V\cdot\overline{U}\) to form another pair of triangles, which we name \(V\). The substitutions of the modular group \(\mathfrak{G}\) then carry the first pair of triangles, named 1 after the identity substitution, into all the pairs of triangles that cover the \(\omega\)-half-plane once and without a gap with a net of pairs of triangles. This consideration leads us to the theorem: \emph{If we confine ourselves to the positive \(\omega\)-half-plane, the first pair of triangles 1 shown in} \Go{en-fig-FR2_083.9}{Fig. 9} \emph{is a} \textbf{DB} \emph{of the original modular group \(\mathfrak{G}\).} Indeed, every point in the interior of a pair of triangles has an equivalent in the corresponding point of pair 1. But two distinct interior points of pair 1 cannot be equivalent, since a substitution \(V\) different from 1 takes the one into an interior point of pair \(V\). Only the boundary points of pair 1 prove to be equivalent in pairs. In fact, each point \(\omega\) on the left straight edge of the region in \Go{en-fig-FR2_083.9}{Fig. 9} is equivalent to the corresponding point \(\omega'=\omega+1\) on the straight edge to the right, and likewise a point \(\omega\) \NFolio{FR2}{84}of the circular arc joining the points \(\varrho\) and \(i\) is equivalent to the point \(\omega'=\frac{-1}{\omega}\) symmetrically placed on the circular arc between \(-\varrho^{2}\) and \(i\). Count the boundary points of the first pair of triangles, then, as belonging to the pair only so far as they belong to the part of the boundary drawn in heavy lines in \Go{en-fig-FR2_083.9}{Fig. 9}. The pair of triangles then meets all the requirements of a \textbf{DB} of the modular group \(\mathfrak{G}\) for the positive \(\omega\)-half-plane\Fn{Similarly the region symmetric to the first pair of triangles about the real \(\omega\)-axis is a \textbf{DB} of the group \(\mathfrak{G}\) for the negative \(\omega\)-half-plane.}.

\Head{\SecKey{1.4-s3}\HeadMark{1.4-h223}{§ 3. The Modular Function J(ω)}§ 3. The Modular Function \(J(\omega)\).}
Just as for a finite group of linear substitutions, we can define the notion of an \emph{invariant} for the homogeneous modular group \(\mathfrak{G}\). By this we mean a homogeneous function of the two arguments \(\omega_{1}\), \(\omega_{2}\) which remains unchanged when we apply any substitution of the homogeneous modular group to \(\omega_{1}\), \(\omega_{2}\). We call such an invariant a ``\emph{modular form}'' if its dimension in \(\omega_{1}\), \(\omega_{2}\) is an integer different from 0, and, in particular, a ``\emph{modular function}'' if it has dimension 0 in \(\omega_{1}\), \(\omega_{2}\) and so depends only on the ratio \(\omega\) of \(\omega_{1}\), \(\omega_{2}\).

The most important approach to the theory of these modular functions and modular forms is through the theory of doubly periodic or elliptic functions in the form \Sp{Weierstrass} gave it\Fn{Cf. the account in ``Ellipt. Funkt.'' I, especially p. 279 ff.}. In this way we see from the outset what the modular functions mean for the elliptic functions, and conversely we draw from the theory of the latter important analytic expressions for the modular functions. For the purpose of this digression on modular functions another route is more advantageous. \Sp{Dedekind}\Fn{In the ``Schreiben an Herrn Borchardt über die Theorie der elliptischen Modulfunktionen,''\Qm{12} Journ. f. Math., vol. 83, p. 265 (1877).}\Qt{12}{``Letter to Mr. Borchardt on the theory of elliptic modular functions''} was the first to take it, and \Sp{Klein} later developed it in full generality to prove the existence of automorphic functions.

By Riemann's principles for mapping simply connected domains onto one another there is a function \(J(\omega)\) that maps the interior of the first triangle in the division of the \(\omega\)-half-plane onto the positive \(J\)-half-plane above the real \(J\)-axis. Any linear fractional function of \(J\) with real coefficients effects the same mapping of triangle 1. Of the \(\infty^{3}\) functions \(J(\omega)\) thus at our disposal we single out one by stipulating that
\[J(\varrho)=0,\quad J(i)=1,\quad J(i\infty)=\infty.\tag{1}\]
\NFolio{FR2}{85}Thus the boundary of triangle 1 maps onto the real \(J\)-axis in such a way that the vertices of the triangle give the points \(J=0\), 1 and \(\infty\). At these points the mapping ceases to be conformal, in that the angles \(\frac{\pi}{3}\), \(\frac{\pi}{2}\), 0 of the triangle go over into angles of size \(\pi\) in the \(J\)-plane.

If we now continue the function \(J(\omega)\) across the boundary of triangle 1 into one of the three neighboring triangles, we come to an extremely simple ``\emph{law of symmetry},'' implicit in Dedekind's argument but used in full detail in the papers of H. A. \Sp{Schwarz}\Fn{Cf. the paper ``Über einige Abbildungsaufgaben,''\Qm{13} Journ. f. Math., vol. 70, p. 105 (1869). See also ``Modulfunkt.'' I, 88 ff.}\Qt{13}{``On some mapping problems''}: \emph{If an analytic function \(w=f(z)\) maps a circular arc in the \(z\)-plane onto a portion of the real \(w\)-axis, then on continuation of the function two points \(z\) that go over into one another by inversion or reflection in the circular arc have complex conjugate function values \(w\).} It follows at once that the function \(J(\omega)\) continued into one of the triangles adjacent to 1 maps that triangle onto the negative \(J\)-half-plane in such a way that at two points of these two triangles equivalent with respect to \(\overline{\mathfrak{G}}\) the values of \(J\) are always complex conjugates. If we again cross the boundary of the second triangle into another shaded triangle, \(J(\omega)\) again maps this triangle onto the positive \(J\)-half-plane in such a way that equivalent points of the first and third triangles have equal values of \(J\). We can carry this process on over the whole net of triangles and so arrive at a theorem fundamental to the theory of modular functions: \emph{The function \(J(\omega)\) is a single-valued function of \(\omega\) existing throughout the positive \(\omega\)-half-plane, which has equal values at points equivalent with respect to \(\mathfrak{G}\),}
\[J\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)=J(\omega)\tag{2}\]
\emph{and which takes any given complex value only once in the \textbf{DB} of the modular group \(\mathfrak{G}\) and hence in any one pair of triangles of the net}\Fn{Cf. ``Modulfunkt.'' I, 113 ff. or ``Ellipt. Funkt.'' I, 301 ff.}.

\Head{\SecKey{1.4-s4}\HeadMark{1.4-h228}{§ 4. The Modular Forms g\_2, g\_3 and Δ}§ 4. The Modular Forms \(g_2\), \(g_3\) and \(\Delta\).}
The modular function \(J(\omega)\) occupies the same position with respect to the modular group \(\mathfrak{G}\) as the function \(Z(z)\) defined by the icosahedral equation \Go{en-eq-154-5}{(5)} on \Go{en-f-FR2-56}{p. 56} does with respect to the icosahedral group \(\mathfrak{G}_{60}\). We had in \(Z\) a single-valued function of \(z\) which remains unchanged under the 60 substitutions of \(\mathfrak{G}_{60}\) and takes each prescribed complex value only once in the \textbf{DB} of \(\mathfrak{G}_{60}\). Now just as above (\Go{en-f-FR2-53}{p. 53} ff.) we had alongside \(Z(z)\) the three ground forms \NFolio{FR2}{86}\(\varphi(z_1, z_2)\), \(\psi(z_1, z_2)\), \(\chi(z_1, z_2)\) of the icosahedral group, whose zeros lie at the vertices of the triangles that occur in the icosahedral tessellation of the sphere, so alongside \(J(\omega)\) we have three ``\emph{modular forms}''
\[\EqKey{en-eq-229-1}g_2(\omega_1, \omega_2),\quad g_3(\omega_1, \omega_2),\quad \Delta(\omega_1, \omega_2)\tag{1}\]
which occupy the corresponding position for the homogeneous modular group \(\mathfrak{G}\).

Again the most natural way to introduce these quantities is through the theory of elliptic functions. There \(g_2\), \(g_3\) are the \emph{invariants} and \(\Delta\) the \emph{discriminant} of the biquadratic ``\emph{branch form}'' that gives an elliptic configuration its algebraic foundation, and in particular \(g_2\) and \(g_3\) occur as coefficients in Weierstrass's normal form of the integral of the first kind\Fn{Cf. ``Ellipt. Funkt.'' I, 118.}. For our present purpose, however, a practicable course is to derive the modular forms \Go{en-eq-229-1}{(1)} directly from \(J(\omega)\) by a ``process of differentiation''\Fn{Cf. the detailed account in ``Ellipt. Funkt.'' I, 313 ff.}.

Let any substitution of \(\mathfrak{G}\) be given by
\[\EqKey{en-eq-231-2}\omega'=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\tag{2}\]
Differentiating the equation in the first line below with respect to \(\omega\) gives the second:
\[\begin{gathered} J(\omega')=J\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)=J(\omega), \\ \frac{dJ(\omega')}{d\omega'}\cdot\frac{d\omega'}{d\omega}=\frac{1}{(\gamma\omega+\delta)^{2}}\frac{dJ(\omega')}{d\omega'}=\frac{dJ(\omega)}{d\omega} \end{gathered}\]
and from this, dividing by \(\omega_2^{2}\) and introducing the homogeneous substitution corresponding to \Go{en-eq-231-2}{(2)},
\[\EqKey{en-eq-231-3}\omega_1'=\alpha\omega_1+\beta\omega_2,\quad \omega_2'=\gamma\omega_1+\delta\omega_2\tag{3}\]
we find
\[\EqKey{en-eq-231-4}\frac{dJ(\omega')}{\omega_2'^{2}\cdot d\omega'}=\frac{dJ(\omega)}{\omega_2^{2}\cdot d\omega}.\tag{4}\]
For the denominators that occur here we have the following calculation. First, differentiating \Go{en-eq-231-3}{(3)} gives
\[\EqKey{en-eq-231-5}d\omega_1'=\alpha\,d\omega_1+\beta\,d\omega_2,\quad d\omega_2'=\gamma\,d\omega_1+\delta\,d\omega_2.\tag{5}\]
It follows from \Go{en-eq-231-3}{(3)} and \Go{en-eq-231-5}{(5)} that the two-term differential expression which we will denote symbolically by \((\omega, d\omega)\),
\[\EqKey{en-eq-231-6}(\omega, d\omega)=\omega_1 d\omega_2-\omega_2 d\omega_1=-\omega_2^{2}d\omega\tag{6}\]
is invariant under the substitutions of the homogeneous group \(\mathfrak{G}\):
\[(\omega', d\omega')=(\omega, d\omega).\]
On introducing the factor \(-1\) we put equation \Go{en-eq-231-4}{(4)} in the form
\[\EqKey{en-eq-231-7}\frac{dJ(\omega')}{(\omega', d\omega')}=\frac{dJ(\omega)}{(\omega, d\omega)}\tag{7}\]
\NFolio{FR2}{87}and thus in the expression on the right we have our first \emph{modular form of dimension \(-2\) in \(\omega_1\), \(\omega_2\)}.

We will now find the zeros and poles of this modular form. We can confine ourselves here to the \textbf{DB} of the group \(\mathfrak{G}\). Since the mapping preserves angles, zeros or poles can occur only at the points \(\varrho\), \(i\) and \(i\infty\) of the \textbf{DB}. At the first two points of the \(\omega\)-half-plane, \(J\) and \((J-1)\) have zeros of orders 3 and 2, respectively, and so the form \Go{en-eq-231-7}{(7)} has zeros of orders 2 and 1. To find how it behaves in the cusp of the \textbf{DB} at \(\omega=i\infty\), we observe that the square of the exponential function
\[\EqKey{en-eq-232-8}q=e^{\pi i\omega}=e^{\frac{\pi i\omega_1}{\omega_2}}\tag{8}\]
maps this cusp of the \textbf{DB} onto a closed neighborhood of the origin of the \(q^{2}\)-plane, covering it once. Here we have the expansion variable \(q\), which has found a great variety of uses in the theory of elliptic functions since \Sp{Jacobi} and which we too shall often use in what follows. Since \(J\) has a pole of the first order at the origin of the \(q^{2}\)-plane, we have an expansion of the form
\[\EqKey{en-eq-232-9}J(\omega)=c_{-1}q^{-2}+c_0+c_1q^{2}+c_2q^{4}+\cdots.\tag{9}\]
We express this state of affairs by saying that \(J(\omega)\) \emph{has a pole of the first order in the cusp of the \textbf{DB} at \(\omega=i\infty\).}

\noindent From \Go{en-eq-232-9}{(9)} we now readily find
\[\frac{dJ(\omega)}{(\omega, d\omega)}=\frac{2\pi i}{\omega_2^{2}}(c_{-1}q^{-2}-c_1q^{2}-2c_2q^{4}-\cdots).\tag{10}\]
We take account only of the expansion in parentheses here when we say that the modular form \Go{en-eq-231-7}{(7)} has a pole of the first order in the cusp of the \textbf{DB} at \(\omega=i\infty\).

By dividing powers of the modular form \Go{en-eq-231-7}{(7)} by suitable powers of \(J\) and \((J-1)\) we can now \emph{construct three ``entire,'' that is, pole-free modular forms of dimensions \(-4\), \(-6\) and \(-12\). The first has simple zeros only at the points equivalent to \(\omega=\varrho\), the second has such zeros only at the points equivalent to \(\omega=i\), while the third has a simple zero in the cusp of the \textbf{DB} at \(\omega=i\infty\) and at the cusp of each of the other pairs of triangles.} Indeed, it is easy to verify that the following three expressions vanish in just this way:
\[\EqKey{en-eq-234-11}\left\{\begin{aligned} g_2(\omega_1, \omega_2)&=-\frac{\pi^{2}}{3J(J-1)}\left(\frac{dJ(\omega)}{(\omega, d\omega)}\right)^{2}, \\ g_3(\omega_1, \omega_2)&=+\frac{\pi^{3}i}{27J^{2}(J-1)}\left(\frac{dJ(\omega)}{(\omega, d\omega)}\right)^{3}, \\ \Delta(\omega_1, \omega_2)&=-\frac{\pi^{6}}{27J^{4}(J-1)^{3}}\left(\frac{dJ(\omega)}{(\omega, d\omega)}\right)^{6}, \end{aligned}\right.\tag{11}\]
\NFolio{FR2}{88}Here we have the three modular forms already named in \Go{en-eq-229-1}{(1)}. We have inserted the numerical factors so that \(g_2\), \(g_3\) and \(\Delta\) come out to be precisely the invariants already mentioned above that arise from the algebraic foundations of elliptic functions. From \Go{en-eq-234-11}{(11)} we get
\[\EqKey{en-eq-234-12}\Delta=g_2^{3}-27g_3^{2}\tag{12}\]
as an expression for \(\Delta\) in terms of \(g_2\) and \(g_3\). On the other hand, we find the following expression for the modular function \(J\) in terms of the modular forms
\[\EqKey{en-eq-234-13}J:(J-1):1=g_2^{3}:27g_3^{2}:\Delta\tag{13}\]
which in this form corresponds exactly to the icosahedral equation \Go{en-eq-173-4}{(4)} on \Go{en-f-FR2-63}{p. 63}. If we take \(g_2\), \(g_3\), \(\Delta\) as forms in the arguments \(\omega_1\), \(\omega_2\), we have here the equation introduced in ``Modulfunkt.'' I, 125 as the ``\emph{modulus equation}.''

We are thus led back to formulas \GoV{I}{en-eq-407-12}{(12)} and \GoV{I}{en-eq-408-14}{(14)} in \GoV{I}{en-f-FR1-141}{I, 141}, where, by the way, the reader will find a detailed algebraic derivation of \(g_2\), \(g_3\) as the rational invariants of the biquadratic binary form \(f(x, y)\) given in \GoV{I}{en-f-FR1-138}{I, 138} under (1). We have now brought out how \(g_2\), \(g_3\) and \(\Delta\) depend on the periods \(\omega_1\), \(\omega_2\) of the elliptic integral of the first kind
\[\int\frac{x\,dy-y\,dx}{\sqrt{f(x, y)}}\]
and for our purposes it is above all desirable to learn at least one analytic expression for \(g_2\), \(g_3\) and \(\Delta\) exhibiting this dependence on \(\omega_1\) and \(\omega_2\). We prefer here power series in Jacobi's expansion variable \(q\), such as the reader will find treated in detail, for example, in ``Ellipt. Funkt.'' I, 271 ff. For \(g_2\) and \(g_3\) we have the series
\[\left\{\begin{aligned} g_2(\omega_1, \omega_2)&=\left(\frac{2\pi}{\omega_2}\right)^{4}\left(\frac{1}{12}+20\sum_{n=1}^{\infty}\chi_3(n)q^{2n}\right), \\ g_3(\omega_1, \omega_2)&=\left(\frac{2\pi}{\omega_2}\right)^{6}\left(\frac{1}{216}-\frac{7}{3}\sum_{n=1}^{\infty}\chi_5(n)q^{2n}\right), \end{aligned}\right.\tag{14}\]
where \(\chi_k(n)\) is the integer we get by summing the \(k\)th powers of all divisors of \(n\) (including 1 and \(n\)). The first terms are
\[\left\{\begin{aligned} g_2(\omega_1, \omega_2)&=\left(\frac{2\pi}{\omega_2}\right)^{4}\left(\frac{1}{12}+20q^{2}+180q^{4}+560q^{6}+1460q^{8}+\cdots\right), \\ g_3(\omega_1, \omega_2)&=\left(\frac{2\pi}{\omega_2}\right)^{6}\left(\frac{1}{216}-\frac{7}{3}q^{2}-77q^{4}-\frac{1708}{3}q^{6}-\frac{7399}{3}q^{8}-\cdots\right). \end{aligned}\right.\tag{15}\]
\NFolio{FR2}{89}The series converge for \(|q|<1\), a condition satisfied throughout the positive \(\omega\)-half-plane and only there. For \(\Delta(\omega_1, \omega_2)\) the best-known expression is the product
\[\EqKey{en-xq-89-16}\Delta(\omega_1, \omega_2)=\left(\frac{2\pi}{\omega_2}\right)^{12}q^{2}\left(\prod_{n=1}^{\infty}(1-q^{2n})\right)^{24}\tag{16}\]
for which see ``Ellipt. Funkt.'' I, 313. The first terms of the power series are
\[\EqKey{en-eq-235-17}\Delta(\omega_1, \omega_2)=\left(\frac{2\pi}{\omega_2}\right)^{12}(q^{2}-24q^{4}+252q^{6}-1472q^{8}+\cdots).\tag{17}\]
The first terms of the power series for \(J(\omega)\) are
\[\EqKey{en-eq-235-18}J(\omega)=\frac{1}{1728}q^{-2}+\frac{31}{72}+\frac{1823}{16}q^{2}+\cdots.\tag{18}\]
The function \(12^{3}\cdot J(\omega)\), which H. \Sp{Weber} denotes by \(j(\omega)\), has a power series with integer coefficients throughout. The first terms are
\[j(\omega)=q^{-2}+744+196\,884q^{2}+\cdots.\tag{19}\]
The condition for convergence of all these series is \(|q|<1\)\Fn{For the mapping of the \(\omega\)-half-plane onto the \(q^{2}\)-plane see Fig. 63 in ``Ellipt. Funkt.'' I, 300. The peculiar character of this mapping gives us a conclusion about the speed of convergence of the power series in \(q\) when \(\omega\) belongs to the \textbf{DB} of the group \(\mathfrak{G}\). For details see the first note on p. 299 in the place cited.}.

Admittedly, these series expressions do not show directly that \(g_2\), \(g_3\), \(\Delta\), \(J\) remain unchanged under all the substitutions of the modular group \(\mathfrak{G}\). Only their invariance under the substitution \(S\) given in \Go{en-eq-220-7}{(7)} on \Go{en-f-FR2-82}{p. 82} is clear at once, since \(q^{2}\) itself already has this invariance.

\Head{\SecKey{1.4-s5}\HeadMark{1.4-h237}{§ 5. The Form Problem of the Modular Group}§ 5. The Form Problem of the Modular Group.}
We can extend to the modular group \(\mathfrak{G}\) the ``\emph{form problem}'' discussed on \Go{en-f-FR2-19}{p. 19} ff. for any finite group of linear substitutions and on \Go{en-f-FR2-55}{p. 55} ff. for the icosahedral group in particular. The problem is \emph{to find, from any three complex values \(g_2\), \(g_3\), \(\Delta\) subject to the condition} \Go{en-eq-234-12}{(12)} on \Go{en-f-FR2-88}{p. 88}, \emph{the corresponding \(\omega_1\), \(\omega_2\).} We are thus simply to find the periods \(\omega_1\), \(\omega_2\) of an elliptic integral of the first kind given by its rational invariants \(g_2\), \(g_3\).

The solution of the problem has a transcendental and an algebraic part. The transcendental part consists \emph{in} \NFolio{FR2}{90}\emph{calculating the period ratio \(\omega\) from a given value \(J\)}\Fn{We may say that the problem is to solve the ``modulus equation,'' in which we take \(J\) as given and \(\omega\) as the unknown.}. We will come back to this at once. Once we know \(\omega\) we also count as known
\[\begin{aligned} g_2(\omega, 1)&=(2\pi)^{4}\left(\frac{1}{12}+20q^{2}+\cdots\right), \\ g_3(\omega, 1)&=(2\pi)^{6}\left(\frac{1}{216}-\frac{7}{3}q^{2}-\cdots\right). \end{aligned}\]
To calculate \(\omega_1\) and \(\omega_2\) separately we then need only \emph{extract a square root} [cf. \Go{en-eq-156-6}{(6)} on \Go{en-f-FR2-57}{p. 57}]:
\[\omega_2=\pm\sqrt{\frac{g_2\cdot g_3(\omega, 1)}{g_3\cdot g_2(\omega, 1)}},\quad \omega_1=\omega\cdot\omega_2.\tag{1}\]

The calculation of \(\omega\) from a given \(J\) rests on the fact that the periods multiplied by the factor \(\sqrt[12]{\Delta}\), as functions of \(J\), satisfy the \emph{hypergeometric differential equation}
\[J(J-1)\frac{d^{2}\Omega}{dJ^{2}}+\left(\frac{7}{6}J-\frac{2}{3}\right)\frac{d\Omega}{dJ}+\frac{1}{144}\Omega=0\FnM{en9}\tag{2}\]\FnT{en9}{Cf. the detailed account in ``Ellipt. Funkt.'' I, 323 ff.}We can integrate the hypergeometric differential equation in general by means of the ``hypergeometric series''
\[F(\alpha, \beta, \gamma; z)=1+\frac{\alpha\cdot\beta}{1\cdot\gamma}z+\frac{\alpha(\alpha+1)\beta(\beta+1)}{1\cdot 2\cdot\gamma(\gamma+1)}z^{2}+\cdots\tag{3}\]
and the closely related series\Fn{For this cf. the general discussion of the hypergeometric differential equation in ``Ellipt. Funkt.'' I, 105 ff.}
\[\left\{\begin{aligned} F_1(\alpha, \beta; z)&=\frac{\alpha\cdot\beta}{1\cdot 1}\left(\frac{1}{\alpha}+\frac{1}{\beta}-\frac{2}{1}\right)z+\frac{\alpha(\alpha+1)\beta(\beta+1)}{1\cdot 2\cdot 1\cdot 2} \\ &\quad\left(\frac{1}{\alpha}+\frac{1}{\alpha+1}+\frac{1}{\beta}+\frac{1}{\beta+1}-\frac{2}{1}-\frac{2}{2}\right)z^{2}+\cdots. \end{aligned}\right.\tag{4}\]

Of the various expressions this theory gives us for the period ratio \(\omega\) we note the following:
\[\EqKey{en-eq-241-5}2i\pi\omega=-\ln J-3\ln 12+\frac{F_1\left(\frac{1}{12}, \frac{5}{12}; \frac{1}{J}\right)}{F\left(\frac{1}{12}, \frac{5}{12}, 1; \frac{1}{J}\right)}.\tag{5}\]
\NFolio{FR2}{91}The series used converge for \(|J|>1\). If we take the ``principal value'' of the natural logarithm \(\ln J\), the solution \(\omega\) we find belongs to the \textbf{DB} of the modular group \(\mathfrak{G}\). The remaining solutions arise from this \(\omega\) by the substitutions of the group \(\mathfrak{G}\)\Fn{For expressions for \(\omega\) in terms of the series \(F(\alpha, \beta, \gamma; z)\) alone when \(|J|<1\) or \(|J-1|<1\), see formulas (7) and (8) in ``Ellipt. Funkt.'' I, 334.}.

\Head{\SecKey{1.4-s6}\HeadMark{1.4-h242}{§ 6. The Principal Congruence Group of Level Five}§ 6. The Principal Congruence Group of Level Five.}
Two inhomogeneous substitutions \(V=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) and \(V'=\begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix}\) are said to be congruent modulo \(n\), \(V'\equiv V \pmod{n}\), if the congruences
\[\alpha'\equiv\pm\alpha,\quad \beta'\equiv\pm\beta,\quad \gamma'\equiv\pm\gamma,\quad \delta'\equiv\pm\delta \pmod{n}\tag{1}\]
hold, with either the upper signs throughout or the lower signs throughout. From the law for composing two substitutions given on \Go{en-f-FR2-77}{p. 77} we readily draw the following conclusions. If \(V_1'\equiv V_1\) and \(V_2'\equiv V_2 \pmod{n}\), then also \(V_1'\cdot V_2'\equiv V_1\cdot V_2 \pmod{n}\). If one of the two substitutions \(V\), \(V'\) is congruent to the identity substitution 1, \(V'\cdot V\) is congruent to the other. If one of the substitutions \(V\), \(V'\) is congruent to the inverse substitution of the other, we have \(V'\cdot V\equiv 1 \pmod{n}\). To this we can add the theorem: \emph{All substitutions of the inhomogeneous modular group \(\mathfrak{G}\) congruent to 1 \(\mkern-8mu\mon{n}\),}
\[\alpha\equiv\delta\equiv\pm 1,\quad \beta\equiv\gamma\equiv 0 \pmod{n}\tag{2}\]
\emph{form a normal divisor of the group \(\mathfrak{G}\).} That they form a divisor follows from the first two of the three statements just made. That this divisor is normal follows from the last two. The divisor is called the ``\emph{principal congruence group of level \(n\)}'' and we will denote it by \(\mathfrak{H}_n\)\Fn{Cf. here and in what follows ``Modulfunkt.'' I, 387 ff. and ``Ellipt. Funkt.'' II, 218 ff.}.

The substitutions of any one coset of \(\mathfrak{H}_n\) are congruent \(\mkern-8mu\mon{n}\), but two substitutions taken from different cosets are incongruent. If we reduce the coefficients of the substitutions of any one coset \(\mkern-8mu\mon{n}\) to their least nonnegative residues, the coset gives a quadruple of numbers \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) satisfying the congruence
\[\EqKey{en-eq-244-3}\alpha\delta-\beta\gamma\equiv 1 \pmod{n}\tag{3}\]
Conversely, for every solution of this congruence in integers \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) there certainly are substitutions in the modular group \(\mathfrak{G}\) congruent to it \(\mkern-8mu\mon{n}\)\Fn{For a proof see ``Ellipt. Funkt.'' II, 223. In the cases we will have to consider we will easily be able to verify this assertion later.}. Since the discussion in \GoV{I}{en-f-FR1-275}{I, 275} ff. of \NFolio{FR2}{92}the complementary groups of normal divisors of finite groups carries over to infinite groups without essential change, we have the theorem: \emph{The index of the principal congruence group of level \(n\) as a normal divisor of the modular group, and hence the order of the corresponding complementary group, equals the number of incongruent solutions of the congruence} \Go{en-eq-244-3}{(3)}, \emph{where two solutions count as the same if changing the signs of \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) all at once in one solution makes them congruent}\Fn{The number in question is
\[\EqKey{en-eq-244-4}\frac{1}{2}n^{3}\left(1-\frac{1}{p_1^{2}}\right)\left(1-\frac{1}{p_2^{2}}\right)\left(1-\frac{1}{p_3^{2}}\right)\cdots\tag{4}\]
where \(p_1\), \(p_2\), \(p_3\), \(\cdots\) are the ``distinct'' primes dividing \(n\).}.

To take account of how matters stand in the complementary group in question we write \(V\equiv\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} \pmod{n}\) and, whenever we compose substitutions, reduce the coefficients of the resulting substitution \(\mkern-8mu\mon{n}\) afresh. We can also proceed by \emph{counting substitutions congruent \(\mkern-8mu\mon{n}\) as one and the same. The infinite group \(\mathfrak{G}\), on reduction \(\mkern-8mu\mon{n}\), then contracts to the complementary group of \(\mathfrak{H}_n\)}\Fn{\Sp{Weber} calls the finite group thus defined a ``congruence group,'' a usage we will occasionally follow in a later chapter.}.

In the case \(n=5\), taking \(j=\alpha+\delta\) as on \Go{en-f-FR2-77}{p. 77} to be the invariant of the individual substitution, we start from the congruences
\[\EqKey{en-eq-246-5}V\equiv\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix},\quad V^{2}\equiv\begin{pmatrix} \alpha j-1, & \beta j \\ \gamma j, & \delta j-1 \end{pmatrix},\quad V^{3}\equiv\begin{pmatrix} \alpha(j^{2}-1)-j, & \beta(j^{2}-1) \\ \gamma(j^{2}-1), & \delta(j^{2}-1)-j \end{pmatrix},\cdots\tag{5}\]
and state first the theorem: \emph{In the complementary group of the principal congruence group \(\mathfrak{H}_5\) of level five, the substitutions \(V\) have periods 2, 3 or 5 according as \(j\equiv 0\), \(j\equiv\pm 1\) or \(j\equiv\pm 2 \pmod{5}\), except that for \(j\equiv\pm 2\) we also have the identity substitution.} The cases \(j\equiv 0\) and \(j\equiv\pm 1\) follow at once from \Go{en-eq-246-5}{(5)}. In the third case we readily conclude from \(\alpha+\delta\equiv\pm 2\) that \(V^{3}\) is congruent to the inverse substitution of \(V^{2}\), whence \(V^{5}\equiv 1\).

For \(j\equiv 0\) we must now count the essentially distinct solutions of the congruence
\[\beta\gamma\equiv-\alpha^{2}-1 \pmod{5}\]
that is, those that cannot be taken into one another by changing the signs of \(\alpha\), \(\beta\), \(\gamma\). If \(\alpha\equiv 0\), we may restrict \(\beta\) to the ``two'' values 1, 2, and in both cases \(\gamma\equiv-\beta^{-1} \pmod{5}\) is uniquely determined at the same time. If \(\alpha\equiv 1\), \(\beta\) is restricted to the ``four'' values 1, 2, 3, 4 and in each of these four cases \(\gamma\equiv-2\beta^{-1} \pmod{5}\) is uniquely determined as well. If, finally, \(\alpha\equiv 2\), we have \(\beta\gamma\equiv 0 \pmod{5}\), so that one of the two numbers \(\beta\), \(\gamma\) is divisible by 5 and the other then remains arbitrary. This gives ``nine'' incongruent pairs of numbers \(\beta\), \(\gamma\). Since \NFolio{FR2}{93}a change of sign brings the cases \(\alpha\equiv 3\) and 4 back to the solutions already counted for \(\alpha\equiv 2\) and 1, we have 15 incongruent substitutions with \(j\equiv 0 \pmod{5}\). In view of the change of sign we have mentioned several times, we need only pursue the two remaining possibilities \(j\equiv 1\) and \(j\equiv 2 \pmod{5}\). We have still, then, to count the solutions of the congruences
\[j\equiv 1,\quad \delta\equiv 1-\alpha,\quad -\beta\gamma\equiv\alpha^{2}-\alpha+1 \pmod{5}\]
and further of the congruences
\[j\equiv 2,\quad \delta\equiv 2-\alpha,\quad -\beta\gamma\equiv(\alpha-1)^{2} \pmod{5}\]
In both cases the number \(\alpha\) must run through all the residues 0, 1, 2, 3, 4. Since we always have \(\alpha^{2}-\alpha+1\not\equiv 0\), for \(j\equiv 1\) and each \(\alpha\) we must restrict \(\beta\) to the residues 1, 2, 3, 4, after which we can determine \(\gamma\) uniquely from
\[\gamma\equiv-\beta^{-1}(\alpha^{2}-\alpha+1) \pmod{5}\]
Thus \(j\equiv 1\) gives 20 solutions in all. For \(j\equiv 2\) we again get \(\beta\gamma\equiv 0\) when \(\alpha\equiv 1\), hence 9 solutions. For the other four residues \(\alpha\) we have \(\beta\not\equiv 0\) and \(\gamma\equiv-\beta^{-1}(\alpha-1)^{2}\), which gives 16 solutions in all. The identity is among these 25 substitutions. This proves the following theorem: \emph{The complementary group of the principal congruence group of level five \(\mathfrak{H}_5\) is a group \(\mathfrak{G}_{60}\) with 15 substitutions of period 2, 20 substitutions of period 3, 24 substitutions of period 5 and the identity substitution.}

In particular, \(\mathfrak{G}_{60}\) contains \(T\equiv\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix}\) as a substitution of period 2. A substitution \(V\equiv\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) transforming \(T\) into itself must satisfy the congruence
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\cdot\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix}\equiv\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix}\cdot\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} \pmod{5}.\]
We readily verify that just the following four substitutions
\[V\equiv 1,\quad \begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix},\quad \begin{pmatrix} 0, & 2 \\ 2, & 0 \end{pmatrix},\quad \begin{pmatrix} 2, & 0 \\ 0, & 3 \end{pmatrix}\]
satisfy it. Thus \(T\) has as its normalizer a group \(\mathfrak{G}_4\) of the four-group type, so that all 15 substitutions of period 2 are conjugate. They fall into five conjugate four-groups. This establishes the theorem: \emph{The complementary group of the principal congruence group of level five \(\mathfrak{H}_5\) is isomorphic to the icosahedral group \(\mathfrak{G}_{60}\)}\Fn{To this we may add the theorems that the modular group reduces \(\mkern-8mu\mon{4}\) to a group \(\mathfrak{G}_{24}\) isomorphic to the octahedral group, \(\mkern-8mu\mon{3}\) to a group \(\mathfrak{G}_{12}\) isomorphic to the tetrahedral group, and finally \(\mkern-8mu\mon{2}\) to a group isomorphic to the dihedral group \(\mathfrak{G}_6\). Cf. ``Modulfunkt.'' I, 353 ff.}. It is now also clear that on reducing the modular group \(\mathfrak{G}\) \(\mkern-8mu\mon{5}\) we get \NFolio{FR2}{94}all 60 substitutions corresponding to the 60 incongruent solutions of the congruence \Go{en-eq-244-3}{(3)} on \Go{en-f-FR2-91}{p. 91}. Otherwise the modular group \(\mathfrak{G}\) would reduce \(\mkern-8mu\mon{5}\) to a group isomorphic to a proper divisor of the icosahedral group \(\mathfrak{G}_{60}\). But this divisor would contain cyclic divisors \(\mathfrak{G}_5\), \(\mathfrak{G}_2\) and \(\mathfrak{G}_3\) corresponding to the substitutions \(S\), \(T\) and \(U\) of \(\mathfrak{G}\), and so would have order 30. Yet the icosahedral group \(\mathfrak{G}_{60}\) has no divisor \(\mathfrak{G}_{30}\).

By carrying over the argument of \GoV{I}{en-f-FR1-277}{I, 277} ff. we find a 1-to-\(\infty\) homomorphism between the complementary group \(\mathfrak{G}_{60}\) of \(\mathfrak{H}_5\) and the modular group \(\mathfrak{G}\). Here to each divisor \(\mathfrak{G}_{\mu}\) of order \(\mu\) and index \(60\cdot\mu^{-1}\) in \(\mathfrak{G}_{60}\) there corresponds a ``largest'' divisor of the modular group \(\mathfrak{G}\) of the same index \(60\cdot\mu^{-1}\). This divisor consists of all those cosets of \(\mathfrak{H}_5\) that as elements of \(\mathfrak{G}_{60}\) form the divisor \(\mathfrak{G}_{\mu}\). All the divisors of the modular group \(\mathfrak{G}\) that we can get in this way, which clearly contain the principal congruence group \(\mathfrak{H}_5\) as a common divisor, are likewise called ``\emph{congruence groups of level five}.'' Indeed, we can define them all by specifying congruences that the coefficients of the substitutions are to satisfy. Thus to the five conjugate divisors \(\mathfrak{G}_{12}\) of \(\mathfrak{G}_{60}\) there corresponds a system of five conjugate congruence groups of level five of index 5, and likewise to the six conjugate divisors \(\mathfrak{G}_{10}\) six congruence groups of level five of index 6, etc.\Fn{For a general account of the ``principle of division into levels'' that \Sp{Klein} laid down see ``Ellipt. Funkt.'' I, 374. It has clarified and advanced the whole theory of elliptic functions in the highest degree. The work ``Ellipt. Funkt.'' is built entirely on the principle of levels and develops in detail the theory of elliptic functions of level one (\Sp{Weierstrass}) and of level two (\Sp{Jacobi}).}.

\Head{\SecKey{1.4-s7}\HeadMark{1.4-h250}{§ 7. Modular Functions of Level Five}§ 7. Modular Functions of Level Five.}
The group \(\mathfrak{G}_{60}\) we have just considered, the complementary group of \(\mathfrak{H}_5\), contains a cyclic divisor \(\mathfrak{G}_5\) generated by the substitution \(S\equiv\begin{pmatrix} 1, & 1 \\ 0, & 1 \end{pmatrix}\). To it corresponds a congruence group of level five of index 12, which we may denote by \(\mathfrak{G}_{(12)}\) and define by the congruences
\[\alpha\equiv\delta\equiv\pm 1,\quad \gamma\equiv 0 \pmod{5}\FnM{en10}\]\FnT{en10}{We put the index 12 in parentheses in the symbol \(\mathfrak{G}_{(12)}\) to keep it from being read as the order of the group.}The argument on \Go{en-f-FR2-78}{p. 78} shows that by adjoining the reflection \(\overline{U}\) we can extend \(\mathfrak{G}_{(12)}\) to a divisor of index 12
\[\overline{\mathfrak{G}}_{(12)}=\mathfrak{G}_{(12)}+\mathfrak{G}_{(12)}\cdot\overline{U}\]
of the modular group \(\overline{\mathfrak{G}}\). This \(\overline{\mathfrak{G}}_{(12)}\) contains all the reflections \Go{en-eq-212-7}{(7)} on \Go{en-f-FR2-79}{p. 79} with \(\gamma\equiv 0 \pmod{5}\), for from \Go{en-eq-212-8}{(8)} on \Go{en-f-FR2-79}{p. 79} it follows that
\[\EqKey{en-eq-251-1}\alpha^{2}\equiv 1 \pmod{\gamma}\tag{1}\]
so that \(\alpha\mon{5}\) is restricted to the residue classes \(\pm 1\), as required. Among these reflections we have first, for \(\gamma=0\), all \NFolio{FR2}{95}the straight lines \Go{en-eq-214-1}{(1)} on \Go{en-f-FR2-79}{p. 79} of the division of the \(\omega\)-half-plane into triangles. Next we must put \(\gamma=5\), 10, 15, 20, \(\cdots\), find the integers \(\alpha\) satisfying the congruence \Go{en-eq-251-1}{(1)}\Fn{For the number of incongruent solutions of this congruence cf. ``Dirichlet-Dedekind'' (see the note in \GoV{I}{en-f-FR1-266}{I, 266}), p. 87.} and for each pair \(\alpha\), \(\gamma\) draw the semicircle that meets the real \(\omega\)-axis at right angles at the two points \(\frac{\alpha\pm 1}{\gamma}\).

\Figs{\OneFig{FR2_095.10}{10}}
Now draw in particular the two semicircles corresponding to the pairs of numbers \(\alpha=1\), \(\gamma=5\) and \(\alpha=9\), \(\gamma=20\). We have drawn them in \Go{en-fig-FR2_095.10}{Fig. 10}. Together with two straight lines of the net of triangles they form the boundary of a circular-arc quadrilateral with vertices 0, \(\frac{2}{5}\), \(\frac{1}{2}\), \(i\infty\) into which, as we can easily show, none of the other semicircles of symmetry of \(\overline{\mathfrak{G}}_{(12)}\) penetrates\Fn{Of course we need only test whether the circles of symmetry of the entire net of triangles that belong to the quadrilateral belong to \(\overline{\mathfrak{G}}_{(12)}\).}. As with the full group \(\overline{\mathfrak{G}}\) we thus arrive here at the theorem: \emph{The quadrilateral of} \Go{en-fig-FR2_095.10}{Fig. 10} \emph{is a \textbf{DB} of \(\overline{\mathfrak{G}}_{(12)}\) and, in keeping with the index 12, consists, as the figure shows, of twelve triangles of the original division.} Now we have
\[\begin{gathered} \overline{\mathfrak{G}}_{(12)}=\mathfrak{G}_{(12)}+\mathfrak{G}_{(12)}\cdot\overline{U}, \\ \mathfrak{G}_{(12)}=\mathfrak{H}_5+\mathfrak{H}_5\cdot S+\mathfrak{H}_5\cdot S^{2}+\mathfrak{H}_5\cdot S^{-2}+\mathfrak{H}_5\cdot S^{-1}. \end{gathered}\]
Join the quadrilateral in \Go{en-fig-FR2_095.10}{Fig. 10}, then, to its reflection in the imaginary axis to make a double quadrilateral, and to this last join the four equivalent double quadrilaterals we get by the substitutions \(S^{\pm 1}\), \(S^{\pm 2}\). \emph{This gives the region in} \Go{en-fig-FR2_096.11}{Fig. 11} (\Go{en-f-FR2-96}{p. 96}) \emph{spanning 120 triangles of the original net, in which we recognize a \textbf{DB} of the principal congruence group of level five \(\mathfrak{H}_5\).} The boundary curves of this \textbf{DB} are equivalent in pairs with respect to the group \(\mathfrak{H}_5\). In fact the substitution \(S^{5}\) takes the straight side on the left into the one on the right. Arrows indicate how the remaining sides go together. Here the five parabolic substitutions with poles 0, \(\pm 1\), \(\pm 2\) come into play,
\[\begin{pmatrix} 1, & 0 \\ 5, & 1 \end{pmatrix},\quad \begin{pmatrix} 4, & \mp 5 \\ \pm 5, & -6 \end{pmatrix},\quad \begin{pmatrix} 9, & \mp 20 \\ \pm 5, & -11 \end{pmatrix}\]
then the four parabolic substitutions with poles \(\pm\frac{1}{2}\), \(\pm\frac{3}{2}\),
\[\begin{pmatrix} 9, & \mp 5 \\ \pm 20, & -11 \end{pmatrix},\quad \begin{pmatrix} 29, & \mp 45 \\ \pm 20, & -31 \end{pmatrix}\]
\NFolio{FR2}{96}and finally the hyperbolic substitution \(\begin{pmatrix} 49, & 120 \\ 20, & 49 \end{pmatrix}\). All these substitutions do indeed belong to the principal congruence group of level five \(\mathfrak{H}_5\).

We must now call attention to the following important property of the \textbf{DB} of \(\mathfrak{H}_5\). Imagine cutting this region shown in \Go{en-fig-FR2_096.11}{Fig. 11} out of the \(\omega\)-half-plane and then bending it about the cusps until the corresponding boundary curves coincide. We get a closed ``simply connected'' region, that is, a region with the connectivity of the sphere. Now map the \textbf{DB} of \(\mathfrak{H}_5\) by means of the function \(J(\omega)\) onto the \(J\)-plane. The 60 pairs of triangles of the \textbf{DB} give 60 sheets lying one above another and branching into one another over the \(J\)-plane. Imagine gluing together as before the images of each two corresponding boundary curves, which become portions of the banks of the positive and negative \(J\)-half-planes. \emph{We get a closed 60-sheeted Riemann surface over the \(J\)-plane, which again represents a simply connected region and so has genus \(p=0\) in Riemann's sense.} Let us call this surface \(\mathbf{F}_{60}\) for short.

\Figs{\OneFig{FR2_096.11}{11}}
The regions equivalent to the \textbf{DB} of \(\mathfrak{H}_5\) with respect to this group, each consisting of 60 pairs of triangles of the net, now cover the \(\omega\)-half-plane once and without a gap, as the notion of a \textbf{DB} requires. Each of these regions maps by \(J(\omega)\) onto the same \(\mathbf{F}_{60}\). \emph{Thus there is a 1-to-\(\infty\) correspondence between the Riemann surface \(\mathbf{F}_{60}\) and the \(\omega\)-half-plane. To a point of the \(\omega\)-half-plane corresponds one point} \NFolio{FR2}{97}\emph{of the surface, but to a point of the surface a system of infinitely many points of the \(\omega\)-half-plane equivalent with respect to \(\mathfrak{H}_5\).}

On this basis \Sp{Klein}\Fn{Cf. ``Modulfunkt.'' I, 574 ff.} proves the existence of the ``\emph{modular functions of level five},'' that is, single-valued functions of \(\omega\) that remain unchanged under the substitutions of \(\mathfrak{H}_5\) and have no essential singular points in the \textbf{DB} of \(\mathfrak{H}_5\)\Fn{See the general definition of an automorphic function in ``Autom. Funkt.'' II, 5.}. Viewed as a function of \(J\), such a function becomes single-valued and free of essential singular points on \(\mathbf{F}_{60}\) and so represents an ``algebraic function of \(\mathbf{F}_{60}\),'' for it has the same value at all points \(\omega\) equivalent with respect to \(\mathfrak{H}_5\). Conversely, every algebraic function of \(\mathbf{F}_{60}\), viewed as a function of \(\omega\), gives a single-valued modular function of level five. Indeed, the sheets of \(\mathbf{F}_{60}\) lying ``one above another,'' which correspond to the various branches of the function, give pairs of triangles lying ``side by side'' in the \(\omega\)-half-plane, and to any one point of \(\mathbf{F}_{60}\) there correspond points \(\omega\) equivalent with respect to \(\mathfrak{H}_5\). \emph{Thus all the algebraic functions of \(\mathbf{F}_{60}\) give precisely the totality of the modular functions of level five.}

But \(\mathbf{F}_{60}\) had genus \(p=0\). On such a surface there are \(\infty^{3}\) so-called \emph{univalent} functions, that is, functions that take any prescribed complex value only once on the surface, and they are all linear fractional functions of any one of them\Fn{Cf. also ``Ellipt. Funkt.'' I, 94.}. Such a univalent function considered as a function of \(\omega\) we call a ``\emph{principal function of level five}.'' Let us choose a suitable principal function at once and call it \(z(\omega)\). We can then express every other principal function \(z'(\omega)\) in terms of it in the form
\[\EqKey{en-eq-258-2}z'=\frac{az+b}{cz+d}\tag{2}\]

Let 1, \(V_1\), \(V_2\), \(\cdots\) \(V_{59}\) be the 60 substitutions of the modular group \(\mathfrak{G}\) that carry the pair of triangles 1 into all 60 pairs of the \textbf{DB} in \Go{en-fig-FR2_096.11}{Fig. 11} and so belong to the 60 cosets of \(\mathfrak{H}_5\). If \(V\) is any of these substitutions, \(z'(\omega)=z\left(V(\omega)\right)\) belongs as a modular function to the group \(\mathfrak{H}_5'=V^{-1}\cdot\mathfrak{H}_5\cdot V\). But \(\mathfrak{H}_5\) is a normal divisor, so that \(z'(\omega)\) too is a modular function of level five, and in fact a ``principal function.'' Thus we can express \(z'\) in terms of \(z\) in the form \Go{en-eq-258-2}{(2)}: \emph{Under all the substitutions of \(\mathfrak{G}\), the principal function \(z(\omega)\) undergoes only 60 linear substitutions in all, which 1, \(V_1\), \(V_2\), \(\cdots\), \(V_{59}\) already give us and which by} \Go{en-f-FR2-35}{p. 35} ff. \emph{form an icosahedral group \(\mathfrak{G}_{60}\).} We \NFolio{FR2}{98}choose the principal function \(z(\omega)\) so as to recover here at once the normal form of the icosahedral group \(\mathfrak{G}_{60}\) on \Go{en-f-FR2-42}{p. 42}, and in particular so that the two generating substitutions \(S\) and \(T\) of the modular group (\Go{en-f-FR2-82}{p. 82}) correspond to the generating substitutions of the icosahedral group \(\mathfrak{G}_{60}\) listed in \Go{en-eq-115-1}{(1)} on \Go{en-f-FR2-42}{p. 42}\Fn{Mapping the \textbf{DB} of \(\mathfrak{H}_5\) onto the \(z\)-plane by this principal function \(z(\omega)\) then gives us at once the icosahedral tessellation of \Go{en-fig-FR2_046.4}{Fig. 4}, p. 46.}. We may add the theorem that every modular function of level five can be expressed as a rational function of \(z\), and that conversely every such rational function gives a modular function of level five.

\Head{\SecKey{1.4-s8}\HeadMark{1.4-h260}{§ 8. Transcendental Solution of the Icosahedral Equation and Its Resolvents}§ 8.\NL Transcendental Solution of the Icosahedral Equation and Its Resolvents.}
If we form the rational function \(Z\) of degree \(60\) given in \Go{en-eq-154-5}{(5)} on \Go{en-f-FR2-56}{p. 56} in terms of the principal function \(z(\omega)\), we get a univalent modular function of level one, that is, one which takes a prescribed value only once in the \textbf{DB} of the group \(\mathfrak{G}\). Since \(Z\) takes the values 0, 1 and \(\infty\) at the vertices \(\varrho\), \(i\) and \(i\infty\) of the \textbf{DB}, we have at once \(Z=J(\omega)\), so that \(J(\omega)\) and \(z(\omega)\) are connected by the icosahedral equation
\[J:(J-1):1=\varphi(z, 1)^{3}:\psi(z, 1)^{2}:-1728\chi(z, 1)^{5}\tag{1}\]
\emph{Thus we can express the given variable \(Z\) of the icosahedral equation and its root \(z\) as single-valued modular functions of \(\omega\), or, as we say, \(\omega\) is a ``uniformizing variable'' of the icosahedral equation.}

Of course \(z\) itself is already a uniformizing variable of the icosahedral equation. By introducing \(\omega\) as the independent variable, however, we bring the treatment of the icosahedral equation and, in turn, of its resolvents into touch with the extensive and familiar developments of the theory of elliptic functions and their modular functions, \emph{and in particular we can put the analytic expressions for these functions to use in a transcendental solution of the icosahedral equation and its resolvents.}

To explain this in more detail first for the icosahedral equation itself, we will begin by finding from the given value \(Z=J(\omega)\), by means of hypergeometric series [cf. formula \Go{en-eq-241-5}{(5)} on \Go{en-f-FR2-90}{p. 90}], the corresponding \(\omega\) in the \textbf{DB} of the modular group \(\mathfrak{G}\). This also fixes the value of Jacobi's expansion variable defined by \Go{en-eq-232-8}{(8)} on \Go{en-f-FR2-87}{p. 87}. To solve the icosahedral equation it then remains to take from the theory of modular functions a suitable expression for \(z(\omega)\) in terms of \(q\). The most obvious is one in terms of Jacobi's \(\vartheta_1\)-function
\[\vartheta_1(v, q)=2q^{\frac{1}{4}}\sin\pi v-2q^{\frac{9}{4}}\sin 3\pi v+2q^{\frac{25}{4}}\sin 5\pi v-\cdots.\tag{2}\]
\NFolio{FR2}{99}For according to \Sp{Klein}\Fn{Cf. ``Ges. Abh.'' III, 186 or ``Modulfunkt.'' II, 383.} we have for \(z\) the expression
\[z=q^{-\frac{3}{5}}\frac{\vartheta_1(\omega, q^{5})}{\vartheta_1(2\omega, q^{5})}=q^{\frac{2}{5}}\frac{\sum\limits_{n=-\infty}^{+\infty}(-1)^{n}q^{5n^{2}+3n}}{\sum\limits_{n=-\infty}^{+\infty}(-1)^{n}q^{5n^{2}+n}}.\tag{3}\]
From the first solution \(z\) of the icosahedral equation thus found we get the other 59 solutions by the icosahedral substitutions.

Once we have solved the icosahedral equation we can of course count its resolvents as solved too, inasmuch as the roots of the resolvents are known rational functions of \(z\). The only point to remark on here is that \Sp{Klein} also found directly a particularly simple expression for the root \(\xi\) of the resolvent of the sixth degree \Go{en-eq-188-3}{(3)} on \Go{en-f-FR2-69}{p. 69} in terms of the discriminant \(\Delta(\omega_1, \omega_2)\)\Fn{Cf. ``Ges. Abh.'' III, 49 and ``Ellipt. Funkt.'' II, 390 ff.}. \emph{In fact we have the expression}
\[\xi=-\sqrt[4]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{5}\right)}{\Delta(\omega_1, \omega_2)}}\tag{4}\]
\emph{where the numerator of the radicand is the modular form of level five that arises from \(\Delta(\omega_1, \omega_2)\) by ``transformation of the fifth degree.''} In the resolvent we thus have before us a ``transformation equation'' that occurs in degree five\Fn{For the equations that occur in the transformation of elliptic functions (modular and multiplier equations) see in general ``Ellipt. Funkt.'' II, 335 ff.}.

When we come to solve our equations numerically by means of modular functions, the extraordinarily rapid convergence of the power series in \(q\) as soon as \(\omega\) belongs to the \textbf{DB} of the modular group is valuable. The hypergeometric series we use to calculate \(\omega\), on the other hand, are by no means quick to converge. Indeed, one may object to bringing in \(\omega\) as a ``uniformizing variable'' at all on the ground that it takes us a long way round. After all, \(z\) itself will already serve as a ``uniformizing variable'' of the icosahedral equation, and if we are going to admit analytic aids at all, we can express \(z\) directly in terms of \(Z\) by means of the hypergeometric series or Riemann's \(P\)-function\Fn{Cf. ``Ikos.,'' p. 78 ff.}. Even so, we must rate the value of the transcendental investigations for algebra very high. They are of great importance in guiding discovery, for they will reveal to us in a particularly \NFolio{FR2}{100}accessible way new and valuable algebraic developments. The very next chapter gives an interesting example.

\selectlanguage{english}\frenchspacing
\UnitStart{1.5}{PART ONE, CHAPTER 5}{1.5. Bring’s Equation of the Fifth Degree}
\Source{Braunschweig: Vieweg, 1926, pp.~100--137}
\PaperTitle{Chapter Five.\NL Bring's Equation of the Fifth Degree.}
\Head{\SecKey{1.5-s1}\HeadMark{1.5-h266}{§ 1. Introduction of a New Infinite Group}§ 1. Introduction of a New Infinite Group.}
For a complex variable \(\zeta\) form the unimodular substitutions of the two types
\[\EqKey{en-eq-267-1}\zeta'=\frac{\alpha\sqrt{2}\zeta+\beta}{\gamma\zeta+\delta\sqrt{2}},\quad \zeta'=\frac{\alpha\zeta+\beta\sqrt{2}}{\gamma\sqrt{2}\zeta+\delta}\tag{1}\]
with integers \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) satisfying, respectively, the equations
\[\EqKey{en-eq-267-2}2\alpha\delta-\beta\gamma=1,\quad \alpha\delta-2\beta\gamma=1.\tag{2}\]
Calculation then shows that composing two substitutions of the same type gives a substitution of the second type, but composing two of different types gives one of the first. This gives us the theorem: \emph{All the substitutions} \Go{en-eq-267-1}{(1)} \emph{form a group of infinite order in which the substitutions of the second type give a normal divisor of index 2.} Let us again denote the group by \(\mathfrak{G}\). Where confusion with the modular group is likely, let us denote it by \(\mathfrak{G}^{(\zeta)}\) and the modular group in turn by \(\mathfrak{G}^{(\omega)}\).

For a substitution \Go{en-eq-267-1}{(1)} to be elliptic its invariant \(j=(\alpha+\delta)\sqrt{2}\) or \(j=\alpha+\delta\), as the case may be, must be \(<2\) in absolute value. Substitutions with \(j=0\) occur in both types \Go{en-eq-267-1}{(1)}. If we had \(|j|=1\), we should be dealing with the second type, and one of the numbers \(\alpha\), \(\delta\) would have to be even, contrary to the second equation of \Go{en-eq-267-2}{(2)}. Substitutions with \(|j|=\sqrt{2}\), on the other hand, do occur in the first type: \emph{The group \(\mathfrak{G}\) contains elliptic substitutions of periods 2 and 4 and otherwise only parabolic and hyperbolic substitutions.}

We take \(\overline{\zeta}\) to mean the complex conjugate of \(\zeta\) and observe that by adjoining the reflection \(\zeta'=-\overline{\zeta}\) in the imaginary \(\zeta\)-axis we can extend the group \(\mathfrak{G}\) to a group \(\overline{\mathfrak{G}}\) in which \(\mathfrak{G}\) is a normal divisor of index 2\Fn{Compare the corresponding argument for the modular group on \Go{en-f-FR2-78}{p. 78}.}. The reflections in this group \(\overline{\mathfrak{G}}\),
\[\EqKey{en-eq-269-3}\zeta'=\frac{\alpha\sqrt{2}\overline{\zeta}-\beta}{\gamma\overline{\zeta}-\alpha\sqrt{2}},\quad \zeta'=\frac{\alpha\overline{\zeta}-\beta\sqrt{2}}{\gamma\sqrt{2}\overline{\zeta}-\alpha}\tag{3}\]
\NFolio{FR2}{101}have as their circles of symmetry the circles with equations
\[\gamma(\xi^{2}+\eta^{2})-2\sqrt{2}\alpha\xi+\beta=0,\quad 2\alpha^{2}-\beta\gamma=1\tag{4}\]
\[\EqKey{en-eq-269-5}\gamma(\xi^{2}+\eta^{2})-\sqrt{2}\alpha\xi+\beta=0,\quad \alpha^{2}-2\beta\gamma=1.\tag{5}\]
Straight lines occur only in case \Go{en-eq-269-5}{(5)}, namely for \(\alpha=1\), \(\gamma=0\)
\[\EqKey{en-eq-269-6}\sqrt{2}\xi=\beta,\quad \beta=0, \pm 1, \pm 2, \cdots.\tag{6}\]
Otherwise we have only circles proper:
\[\EqKey{en-eq-269-7}\left(\xi-\frac{\alpha\sqrt{2}}{\gamma}\right)^{2}+\eta^{2}=\left(\frac{1}{\gamma}\right)^{2},\quad 2\alpha^{2}\equiv 1 \pmod{\gamma}\tag{7}\]
\[\EqKey{en-eq-269-8}\left(\xi-\frac{\alpha}{\gamma\sqrt{2}}\right)^{2}+\eta^{2}=\left(\frac{1}{\gamma\sqrt{2}}\right)^{2},\quad \alpha^{2}\equiv 1 \pmod{2\gamma}.\tag{8}\]

From \Go{en-eq-269-6}{(6)} and \Go{en-eq-269-7}{(7)} we now pick out the two straight lines and the circle
\[\xi=0,\quad \sqrt{2}\xi+1=0,\quad \xi^{2}+\eta^{2}=1\tag{9}\]
bounding the shaded triangle in \Go{en-fig-FR2_101.12}{Fig. 12} with vertices \(\zeta=\frac{-1+i}{\sqrt{2}}\), \(i\) and \(i\infty\). The circle \Go{en-eq-269-8}{(8)} with \(\alpha=-1\), \(\gamma=1\) just passes through the vertex \(\frac{-1+i}{\sqrt{2}}\) of this triangle, and so does the circle \Go{en-eq-269-7}{(7)} belonging to \(\alpha=-1\), \(\gamma=1\). But none of the remaining circles \Go{en-eq-269-7}{(7)}, \Go{en-eq-269-8}{(8)} has a point in common with the triangle. Take this circular-arc triangle with angles \(\frac{\pi}{4}\), \(\frac{\pi}{2}\), 0 as the ``first triangle'' and apply to it the process of successive reflections that led us above to the net of triangles of the modular group \(\mathfrak{G}^{(\omega)}\). We get a covering of the \(\zeta\)-half-plane once and without a gap by circular-arc triangles with angles \(\frac{\pi}{4}\), \(\frac{\pi}{2}\), 0. Again we have the theorem: \emph{A single triangle, for example the one in} \Go{en-fig-FR2_101.12}{Fig. 12} \emph{determined by the vertices \(\frac{-1+i}{\sqrt{2}}\), \(i\), \(i\infty\), is a \textbf{DB} of the group \(\overline{\mathfrak{G}}^{(\zeta)}\). The pair of triangles consisting of this triangle and its reflection in the imaginary axis, on the other hand, gives a \textbf{DB} of the original group \(\mathfrak{G}^{(\zeta)}\), where we may again agree to count the boundary points to the right of the imaginary axis as lying outside the pair.}

\Figs{\OneFig{FR2_101.12}{12}}
The proof runs just as for the modular group. Every point of the positive \(\zeta\)-half-plane, to which we again confine ourselves here, \NFolio{FR2}{102}has a corresponding point in the first triangle of \Go{en-fig-FR2_101.12}{Fig. 12}, equivalent to it, then, with respect to \(\overline{\mathfrak{G}}\). But if there were two distinct points equivalent with respect to \(\overline{\mathfrak{G}}\) inside this triangle, the substitution effecting this equivalence, since it carries the net of triangles given by the circles \Go{en-eq-269-6}{(6)}, \Go{en-eq-269-7}{(7)} and \Go{en-eq-269-8}{(8)} into itself, would in particular carry the first triangle of \Go{en-fig-FR2_101.12}{Fig. 12} into itself. It would thus have the three vertices as poles and so would be the substitution 1. We pass to the \textbf{DB} of the original group \(\mathfrak{G}^{(\zeta)}\) likewise just as with the modular group. We record one more theorem: \emph{The group \(\mathfrak{G}^{(\zeta)}\) can be generated by the two substitutions}
\[\zeta'=\zeta+\sqrt{2},\quad \zeta'=\frac{-1}{\zeta}.\tag{10}\]

When we transform the substitutions \Go{en-eq-267-1}{(1)} of the group \(\mathfrak{G}^{(\zeta)}\) to the variable
\[\EqKey{en-eq-273-11}\omega=\zeta\sqrt{2}\tag{11}\]
they take the form
\[\EqKey{en-eq-273-12}\omega'=\frac{\alpha\sqrt{2}\omega+\beta\sqrt{2}}{\frac{\gamma}{\sqrt{2}}\omega+\delta\sqrt{2}},\quad \omega'=\frac{\alpha\omega+2\beta}{\gamma\omega+\delta}.\tag{12}\]
The substitutions \Go{en-eq-267-1}{(1)} of the second type, which form a normal divisor of index 2 in \(\mathfrak{G}^{(\zeta)}\), now belong in their new form to the modular group \(\mathfrak{G}^{(\omega)}\) as well. If we go back to the notation \Go{en-eq-207-1}{(1)} on \Go{en-f-FR2-77}{p. 77} for \(\mathfrak{G}^{(\omega)}\), they form in it the congruence group of level two of index 3 defined by \(\beta\equiv 0 \pmod{2}\). If two infinite groups of substitutions have a common divisor of finite index in each of the two groups, we call the two groups ``\emph{commensurable}'' with one another. We have thus the theorem: \emph{The group \(\mathfrak{G}^{(\zeta)}\) transformed to \(\omega\) by means of equation} \Go{en-eq-273-11}{(11)} \emph{is commensurable with the modular group \(\mathfrak{G}^{(\omega)}\). The common divisor has index 2 in \(\mathfrak{G}^{(\zeta)}\) and index 3 in \(\mathfrak{G}^{(\omega)}\).} \Go{en-fig-FR2_102.13}{Fig. 13} shows the \textbf{DB} of the common divisor. It consists of four triangles of the group \(\mathfrak{G}^{(\zeta)}\) outlined in heavy lines in the figure and of six triangles of \(\mathfrak{G}^{(\omega)}\) brought out by shading. The boundary curves of this region are equivalent in pairs. The corresponding substitutions are
\[\EqKey{en-eq-273-13}\omega'=\omega+2,\quad \omega'=\frac{\omega}{-\omega+1}\tag{13}\]
and from them we can generate the common divisor of the two groups. We keep the notation \(\mathfrak{G}^{(\zeta)}\) for the group even after we have \NFolio{FR2}{103}transformed it to \(\omega\). We call the intersection of the two groups \(\mathfrak{G}^{(\zeta)}\) and \(\mathfrak{G}^{(\omega)}\) expressed in \(\omega\) \(\mathfrak{D}(\mathfrak{G}^{(\zeta)}, \mathfrak{G}^{(\omega)})\) or, for short, \(\mathfrak{D}\). From the normal divisor \(\mathfrak{D}\) of \(\mathfrak{G}^{(\zeta)}\) we get the latter group back by adjoining the first substitution \Go{en-eq-273-12}{(12)} with \(\alpha=\delta=0\), \(\beta=-1\), \(\gamma=1\).

\Figs{\OneFig{FR2_102.13}{13}}
\Head{\SecKey{1.5-s2}\HeadMark{1.5-h275}{§ 2. Functions of the Group G\textasciicircum{}(ζ)}§ 2. Functions of the Group \(\mathfrak{G}^{(\zeta)}\).}
To construct functions of the group \(\mathfrak{G}^{(\zeta)}\) we start from the modular form \(\Delta(\omega_1, \omega_2)\) of level one and dimension \(-12\), which is everywhere finite and different from 0 in the interior of the \(\omega\)-half-plane. For short we write
\[\Delta(\omega_1, \omega_2)=\Delta,\quad \Delta\left(\frac{\omega_1}{\sqrt{2}}, \omega_2\sqrt{2}\right)=\Delta'.\tag{1}\]
The second of these two functions, though it is not invariant under the whole modular group \(\mathfrak{G}^{(\omega)}\), is invariant under the substitutions of the intersection \(\mathfrak{D}\), that is, the congruence group of level two defined by \(\beta\equiv 0 \pmod{2}\), as we see from
\[\begin{gathered} \Delta\left(\frac{\alpha\omega_1+\beta\omega_2}{\sqrt{2}}, (\gamma\omega_1+\delta\omega_2)\sqrt{2}\right) \\ =\Delta\left(\alpha\frac{\omega_1}{\sqrt{2}}+\frac{\beta}{2}\cdot\omega_2\sqrt{2}, 2\gamma\frac{\omega_1}{\sqrt{2}}+\delta\cdot\omega_2\sqrt{2}\right)=\Delta\left(\frac{\omega_1}{\sqrt{2}}, \omega_2\sqrt{2}\right) \end{gathered}\]
Thus the ratio
\[\EqKey{en-eq-276-2}\frac{\Delta'}{\Delta}=\frac{\Delta\left(\frac{\omega_1}{\sqrt{2}}, \omega_2\sqrt{2}\right)}{\Delta(\omega_1, \omega_2)}=Q(\omega)\tag{2}\]
is a function of \(\omega\) alone which belongs to the group \(\mathfrak{D}\) and is everywhere finite and different from 0 in the \textbf{DB} of \Go{en-fig-FR2_102.13}{Fig. 13} apart from the two cusps at \(\omega=i\infty\) and \(\omega=0\). Now \Go{en-eq-235-17}{(17)} on \Go{en-f-FR2-89}{p. 89} gives
\[\Delta'=\frac{1}{2^{6}}\left(\frac{2\pi}{\omega_2}\right)^{12}(q-24q^{2}+252q^{3}-\cdots)\]
so that for \(64\,Q(\omega)\) we find as the first term of the series expansion
\[64\,Q(\omega)=q^{-1}+\cdots\]
Thus \(Q(\omega)\) has a pole of the first order at the cusp \(\omega=i\infty\) of the \textbf{DB} of the group \(\mathfrak{D}\) and must have a zero of this order in the \textbf{DB} at \(\omega=0\), so that in \(Q(\omega)\) we have a \emph{univalent} function of the group \(\mathfrak{D}\).

The substitution
\[\EqKey{en-eq-277-3}\omega_1'=-\sqrt{2}\omega_2,\quad \omega_2'=\frac{\omega_1}{\sqrt{2}}\tag{3}\]
\NFolio{FR2}{104}which extends the intersection \(\mathfrak{D}\) to the whole group \(\mathfrak{G}^{(\zeta)}\) transforms the function \(Q(\omega)\) by \Go{en-eq-276-2}{(2)} into its reciprocal. Thus
\[Q(\omega)+\frac{1}{Q(\omega)}=\frac{\Delta'}{\Delta}+\frac{\Delta}{\Delta'}=\frac{\Delta^{2}+\Delta'^{2}}{\Delta\Delta'}\tag{4}\]
is a univalent function of \(\mathfrak{G}^{(\zeta)}\) with its pole of the first order at the cusp \(\omega=i\infty\) of the \textbf{DB}. At the pole \(\omega=i\sqrt{2}\) of the substitution \Go{en-eq-277-3}{(3)} written in inhomogeneous form we can put \(\omega_1=i\sqrt{2}\), \(\omega_2=1\) and, remembering that the modular form \(\Delta(\omega_1, \omega_2)\) of level one has dimension \(-12\), we readily find \(Q(i\sqrt{2})=1\) from \Go{en-eq-276-2}{(2)}. This substitution also interchanges the two vertices
\[\omega=\pm 1+i,\quad \zeta=\frac{\pm 1+i}{\sqrt{2}}\tag{5}\]
of the \textbf{DB} of \(\mathfrak{G}^{(\zeta)}\), which are, however, also equivalent with respect to \(\mathfrak{D}\). Thus at these vertices we have one and the same value \(Q(\omega)\), which at the same time equals its reciprocal. Since \(Q=1\) is now out of the question, we have
\[Q(1+i)=Q(-1+i)=-1.\]
Accordingly we put
\[\EqKey{en-eq-277-6}K(\omega)=\frac{1}{4}\left(Q(\omega)+\frac{1}{Q(\omega)}+2\right)=\frac{(\Delta+\Delta')^{2}}{4\Delta\Delta'}\tag{6}\]
and record the theorem: \emph{The function \(K(\omega)\) takes the values 0, 1 and \(\infty\) at the vertices \((\pm 1+i)\), \(i\sqrt{2}\) and \(i\infty\) of the \textbf{DB} of the group \(\mathfrak{G}^{(\zeta)}\) drawn in the \(\omega\)-half-plane, and maps this \textbf{DB} onto the \(K\)-plane in a single-valued fashion in such a way that the triangle shaded in} \Go{en-fig-FR2_101.12}{Fig. 12} \emph{with vertices \(\frac{-1+i}{\sqrt{2}}\), \(i\), \(i\infty\) gives the positive \(K\)-half-plane and the unshaded one the negative.} The first terms of the series expansion of this function \(K(\omega)\) are given by
\[256\,K(\omega)=q^{-1}+104+4372q+96\,256q^{2}+\cdots.\tag{7}\]

By the process of differentiation used above (\Go{en-f-FR2-86}{p. 86} ff.) for the modular group \(\mathfrak{G}^{(\omega)}\) we can also construct for the group \(\mathfrak{G}^{(\zeta)}\) three ``\emph{forms}'' corresponding to the ground forms \(\varphi\), \(\psi\), \(\chi\) of the icosahedral group and the three modular forms \(g_2\), \(g_3\), \(\Delta\). Like these forms, each has simple zeros in just one system of equivalent points. \emph{Written as functions of \(\omega_1\), \(\omega_2\), these ``ground forms'' of the group \(\mathfrak{G}^{(\zeta)}\) are}
\[\EqKey{en-eq-278-8}\left\{\begin{aligned} h_1(\omega_1, \omega_2)&=-\frac{4\pi i}{\sqrt{K(K-1)}}\left(\frac{dK}{(\omega, d\omega)}\right), \\ h_2(\omega_1, \omega_2)&=-\frac{16\pi^{2}}{\sqrt{K^{3}(K-1)}}\left(\frac{dK}{(\omega, d\omega)}\right)^{2}, \\ h_4(\omega_1, \omega_2)&=+\frac{\pi^{4}}{K^{3}(K-1)^{2}}\left(\frac{dK}{(\omega, d\omega)}\right)^{4}, \end{aligned}\right.\tag{8}\]
\NFolio{FR2}{105}\emph{and they have the following series expansions:}
\[\EqKey{en-eq-278-9}\left\{\begin{aligned} h_1(\omega_1, \omega_2)&=\left(\frac{2\pi}{\omega_2}\right)^{2}(1+24q+24q^{2}+96q^{3}+\cdots), \\ h_2(\omega_1, \omega_2)&=\left(\frac{2\pi}{\omega_2}\right)^{4}(1-80q-400q^{2}-2240q^{3}+\cdots), \\ h_4(\omega_1, \omega_2)&=\left(\frac{2\pi}{\omega_2}\right)^{8}(q-8q^{2}+12q^{3}+64q^{4}+\cdots). \end{aligned}\right.\tag{9}\]
The symbol \((\omega, d\omega)\) stands for the two-term differential expression given by \Go{en-eq-231-6}{(6)} on \Go{en-f-FR2-86}{p. 86}. In fact the derivative \(\frac{dK}{(\omega, d\omega)}\) has a zero of the third order at the point \((-1+i)\) and one of the first order at the point \(\omega=i\sqrt{2}\). Introducing the denominator \(\sqrt{K(K-1)}\) has the effect that \(h_1(\omega_1, \omega_2)\) has a zero of the first order at the point \(\omega=-1+i\) and hence at all equivalent points, while at the point \(\omega=i\sqrt{2}\) this form is finite and different from 0. Likewise we find that \(h_2(\omega_1, \omega_2)\) has a zero of the first order at each of the points equivalent to \(\omega=i\sqrt{2}\), while \(h_4(\omega_1, \omega_2)\) has a zero of the first order at the cusp of the \textbf{DB} at \(\omega=i\infty\). For \(K\) in terms of the forms \Go{en-eq-278-8}{(8)} we find the expression
\[\EqKey{en-eq-278-10}K:(K-1):1=h_1^{4}:h_2^{2}:256h_4\tag{10}\]
an equation that corresponds exactly to the ``modulus equation'' \Go{en-eq-234-13}{(13)} on \Go{en-f-FR2-88}{p. 88}.

By \Go{en-eq-278-9}{(9)} the three forms \(h\) are invariant under the substitution \(\omega'=\omega+2\). When we apply the substitution \Go{en-eq-277-3}{(3)}, \(h_4\) is indeed invariant, but \(h_1\) and \(h_2\) either both change sign or are likewise both invariant, since we used the square root \(\sqrt{K(K-1)}\) in defining them. To decide between the two, substitute in
\[h_1\left(-\sqrt{2}\omega_2, \frac{\omega_1}{\sqrt{2}}\right)=\pm h_1(\omega_1, \omega_2)\]
the values \(\omega_1=i\sqrt{2}\), \(\omega_2=1\), a pair of arguments for which \(h_1\) does not vanish:
\[h_1(-\sqrt{2}, i)=\pm h_1(i\sqrt{2}, 1).\]
Since \(h_1\) has dimension \(-2\) in \(\omega_1\), \(\omega_2\), we have
\[h_1(-\sqrt{2}, i)=\pm h_1(i\sqrt{2}, -i\cdot i)=\pm(-i)^{2}h_1(-\sqrt{2}, i)\]
so that the lower sign holds: \emph{Under the substitution \(\omega'=\omega+2\) all three forms \(h\) are invariant. Under the substitution} \Go{en-eq-277-3}{(3)} \emph{\(h_1\) and \(h_2\) change sign, while \(h_4\) is invariant.}

The Legendre-Jacobi modulus of the integral \(k^{2}(\omega)\) belongs as a ``principal function'' to the principal congruence group of level two. For this see, for example, ``Ellipt. Funkt.'' I, 433. The second substitution \Go{en-eq-273-13}{(13)} on \Go{en-f-FR2-102}{p. 102} takes \(k^{2}(\omega)\) into its reciprocal, \NFolio{FR2}{106}so that \(\left(k^{2}(\omega)+k^{-2}(\omega)\right)\) belongs as a univalent function to the group we denoted above by \(\mathfrak{D}\) and is thus linearly related to the univalent function \(Q(\omega)\) we have already chosen above. Now we have the following corresponding values\Fn{Cf. here and in what follows ``Ellipt. Funkt.'' I, 440 ff. and II, 516 ff. There the function \(k^{2}(\omega)\) is also denoted by \(\lambda(\omega)\) and \(L(\omega)\) is written in place of \(K(\omega)\).}:
\[\begin{aligned} Q(i\infty)&=\infty, & k^{2}(i\infty)&=0, \\ Q(-1+i)&=-1, & k^{2}(-1+i)&=-1, \\ Q(0)&=0, & k^{2}(0)&=1. \end{aligned}\]
Hence for the linear relation between \(Q\) and \((k^{2}+k^{-2})\) we have
\[Q=\frac{1}{4}\left(k^{2}+\frac{1}{k^{2}}-2\right)=\frac{(1-k^{2})^{2}}{4k^{2}}=\frac{k'^{4}}{4k^{2}}\tag{11}\]
where \(k'^{2}=1-k^{2}\) is the ``complementary modulus of the integral.'' Using \Go{en-eq-277-6}{(6)} we find the theorem: \emph{The principal function \(K(\omega)\) of the group \(\mathfrak{G}^{(\zeta)}\) is connected with the modulus of the integral \(k^{2}(\omega)\) by the equation}
\[\EqKey{en-eq-280-12}K(\omega)=\frac{(1+k^{2})^{4}}{16k^{2}k'^{4}}.\tag{12}\]

To the commensurability of the groups \(\mathfrak{G}^{(\zeta)}\) and \(\mathfrak{G}^{(\omega)}\) there corresponds an algebraic relation between \(K(\omega)\) and \(J(\omega)\) which we can easily set up. We first put equation \Go{en-eq-277-6}{(6)} in the form
\[K:(K-1):1=(Q+1)^{2}:(Q-1)^{2}:4Q.\tag{13}\]
It expresses the fact that in the \textbf{DB} of \Go{en-fig-FR2_102.13}{Fig. 13} the two points with \(K=0\) coincide at \(Q=-1\) and likewise the two points with \(K=1\) at \(Q=1\), while the two poles of \(K\) lie at the cusps \(\omega=i\infty\) and \(\omega=0\) of the \textbf{DB}, where \(Q=\infty\) and \(Q=0\). The function \(J\) in turn can be expressed as a rational function of degree three of \(Q\). From the distribution of the values of \(J\) in the shaded triangles in \Go{en-fig-FR2_102.13}{Fig. 13} we read off the form
\[\EqKey{en-eq-281-14}J:(J-1):1=(Q+a)^{3}:(Q+1)(Q+b)^{2}:cQ.\tag{14}\]
At the cusp \(\omega=i\infty\) we accordingly have the approximate equality \(cJ=Q^{2}\), and since
\[12^{3}J=q^{-2}+\cdots,\quad 4^{3}Q=q^{-1}+\cdots\]
are the first terms of the series expansions, we have \(64c=27\). We will do better, then, to put \Go{en-eq-281-14}{(14)} in the form
\[J:(J-1):1=(4Q+d)^{3}:(Q+1)(8Q+e)^{2}:27Q\]
where \(d\) and \(e\) must be real, since \(Q\) is real on the boundary of the \textbf{DB} and on the imaginary \(\omega\)-axis. The equation
\[(4Q+d)^{3}-27Q=(Q+1)(8Q+e)^{2}\]
\NFolio{FR2}{107}must now hold identically in \(Q\). Put \(Q=-1\) and we find
\[(d-4)^{3}=-3^{3}\text{ and hence }d=1\]
from which \(e=-1\) then follows at once. Thus the expression for \(J\) in terms of \(Q\) is
\[\EqKey{en-eq-281-15}J:(J-1):1=(4Q+1)^{3}:(Q+1)(8Q-1)^{2}:27Q.\tag{15}\]
To a given value \(K\) there now correspond two values \(Q\) and \(Q'=Q^{-1}\) and so two values \(J\) and \(J'\) given by \Go{en-eq-281-15}{(15)} as follows:
\[\EqKey{en-eq-281-16}J=\frac{(4Q+1)^{3}}{27Q},\quad J'=\frac{(4Q'+1)^{3}}{27Q'}=\frac{(Q+4)^{3}}{27Q^{2}}\tag{16}\]
With the aid of the equation
\[Q+\frac{1}{Q}=4K-2\]
we readily convert the two symmetric functions \((J+J')\) and \(J\cdot J'\) into rational functions of \(K\). The relation between \(J\) and \(K\) is the equation quadratic in \(J\) with the two roots \(J\) and \(J'\) given in \Go{en-eq-281-16}{(16)}. This readily gives us the theorem: \emph{The algebraic relation between \(J\) and \(K\) is}
\[\EqKey{en-eq-281-17}729J^{2}-54J(512K^{2}-414K+27)+(16K+9)^{3}=0.\tag{17}\]

\Head{\SecKey{1.5-s3}\HeadMark{1.5-h282}{§ 3. The Principal Congruence Group of Level Five}§ 3. The Principal Congruence Group of Level Five.}
Two substitutions \Go{en-eq-267-1}{(1)} on \Go{en-f-FR2-100}{p. 100} of the same type are called congruent to each other \(\mkern-8mu\mon{5}\) if their numbers \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) and \(\alpha'\), \(\beta'\), \(\gamma'\), \(\delta'\) satisfy the congruences
\[\alpha'\equiv\pm\alpha,\quad \beta'\equiv\pm\beta,\quad \gamma'\equiv\pm\gamma,\quad \delta'\equiv\pm\delta \pmod{5}\]
where either the upper signs alone or the lower signs alone are to hold. If we call the substitutions \(V\) and \(V'\), we will again denote their congruence by \(V'\equiv V \pmod{5}\). Just as for the modular group \(\mathfrak{G}^{(\omega)}\) on \Go{en-f-FR2-91}{p. 91} we deduce for \(\mathfrak{G}^{(\zeta)}\) too from the law of composition of substitutions the following statements. If \(V_1'\equiv V_1\) and \(V_2'\equiv V_2 \pmod{5}\), then also \(V_1'\cdot V_2'\equiv V_1\cdot V_2 \pmod{5}\). If one of the two substitutions \(V\), \(V'\) is congruent to the identity substitution 1, \(V'\cdot V\) is congruent to the other. If one of the substitutions \(V\), \(V'\) is congruent to the inverse substitution of the other, we have \(V'\cdot V\equiv 1 \pmod{5}\). Exactly as on \Go{en-f-FR2-91}{p. 91} we infer from this the theorem: \emph{All substitutions of \(\mathfrak{G}^{(\zeta)}\) congruent \(\mkern-8mu\mon{5}\) to the identity substitution 1 and thus belonging to the second type} \Go{en-eq-267-1}{(1)} on \Go{en-f-FR2-100}{p. 100} \emph{form a normal divisor of \(\mathfrak{G}^{(\zeta)}\), which we will call the ``principal congruence group of level five'' and denote by \(\mathfrak{H}_5^{(\zeta)}\) or, for short, \(\mathfrak{H}_5\).}

We arrive at the corresponding complementary group if we count substitutions of \(\mathfrak{G}^{(\zeta)}\) congruent to one another \(\mkern-8mu\mon{5}\) as one and the same \NFolio{FR2}{108}substitution. For the substitutions of this complementary group we again use the notation by congruences
\[V\equiv\begin{pmatrix} \alpha\sqrt{2}, & \beta \\ \gamma, & \delta\sqrt{2} \end{pmatrix},\quad V\equiv\begin{pmatrix} \alpha, & \beta\sqrt{2} \\ \gamma\sqrt{2}, & \delta \end{pmatrix} \pmod{5}\tag{1}\]
where \(2\alpha\delta-\beta\gamma\equiv 1\) and \(\alpha\delta-2\beta\gamma\equiv 1 \pmod{5}\) hold in the two cases respectively. In the complementary group the substitutions of the second type by themselves form a divisor, which we will examine more closely first. For the lowest powers of any one such substitution we find
\[\EqKey{en-eq-284-2}V\equiv\begin{pmatrix} \alpha, & \beta\sqrt{2} \\ \gamma\sqrt{2}, & \delta \end{pmatrix},\quad V^{2}\equiv\begin{pmatrix} \alpha j-1, & \beta j\sqrt{2} \\ \gamma j\sqrt{2}, & \delta j-1 \end{pmatrix},\quad V^{3}\equiv\begin{pmatrix} \alpha(j^{2}-1)-j, & \beta(j^{2}-1)\sqrt{2} \\ \gamma(j^{2}-1)\sqrt{2}, & \delta(j^{2}-1)-j \end{pmatrix}\tag{2}\]
where \(j=\alpha+\delta\) denotes the invariant of \(V\). We may confine ourselves to the cases \(j\equiv 0\), 1 and 2 \(\pmod{5}\), since we may change the signs of all four coefficients at once. We can now read off from \Go{en-eq-284-2}{(2)} without difficulty that \(V\) has period 2, 3 or 5 according as \(j\equiv 0\), 1 or 2, except of course that here too the identity substitution belongs to \(j\equiv 2\). In particular for \(j\equiv 2\) we easily show that \(V^{3}\equiv V^{-2}\), whence \(V^{5}\equiv 1\). It is easy to count the solutions of the congruence
\[\alpha\delta-2\beta\gamma\equiv 1 \pmod{5}\tag{3}\]
in the three cases \(j\equiv 0\), 1 and 2. On writing \(2\beta\equiv\beta'\) we come straight back to the 60 incongruent solutions of the congruence \Go{en-eq-244-3}{(3)} on \Go{en-f-FR2-91}{p. 91} that we counted on \Go{en-f-FR2-92}{p. 92} ff. Thus the divisor consisting of the substitutions of the second type in the complementary group of \(\mathfrak{H}_5^{(\zeta)}\) is again isomorphic to the icosahedral group \(\mathfrak{G}_{60}\)\Fn{One might wonder whether the divisor of \(\mathfrak{G}^{(\zeta)}\) consisting of the substitutions of the second type might not reduce \(\mkern-8mu\mon{5}\) to a ``proper'' divisor of the icosahedral group \(\mathfrak{G}_{60}\). To meet this doubt we need only exhibit the three substitutions \(\begin{pmatrix} 1, & \sqrt{2} \\ -\sqrt{2}, & -1 \end{pmatrix}\), \(\begin{pmatrix} 3, & 2\sqrt{2} \\ 2\sqrt{2}, & 3 \end{pmatrix}\), \(\begin{pmatrix} 1, & \sqrt{2} \\ 0, & 1 \end{pmatrix}\) which occur in \(\mathfrak{G}^{(\zeta)}\) and on reduction \(\mkern-8mu\mon{5}\) give substitutions of periods 2, 3 and 5. The divisor in question would thus have order divisible by 30 and is accordingly \(\mathfrak{G}_{60}\) itself.}.

For a substitution of the first type \Go{en-eq-267-1}{(1)} on \Go{en-f-FR2-100}{p. 100} we write down, taking \(j=(\alpha+\delta)\sqrt{2}\) to be the invariant,
\[V\equiv\begin{pmatrix} \alpha\sqrt{2}, & \beta \\ \gamma, & \delta\sqrt{2} \end{pmatrix},\quad V^{2}\equiv\begin{pmatrix} \alpha j\sqrt{2}-1, & j\beta \\ j\gamma, & \delta j\sqrt{2}-1 \end{pmatrix}.\tag{4}\]
Here we can restrict \(j\) to the three values 0, \(\sqrt{2}\) and \(2\sqrt{2}\). We find that \(V\) has period 2, 4 or 6 according as \(j\equiv 0\), \(\sqrt{2}\) or \(2\sqrt{2}\). In fact in the first case \(V^{2}\equiv 1\), while in the second and third cases the substitution \(V^{2}\), which is of the second type, has the invariant
\[j'=(\alpha+\delta)\sqrt{2}j-2\equiv j^{2}-2\]
so that \(j'\equiv 0\) and \(\equiv 1 \pmod{5}\) in the two cases respectively. Thus \(V^{2}\) has period 2 or 3 and hence \(V\) has period 4 or 6, respectively, since an odd period for \(V\) is out of the \NFolio{FR2}{109}question. To count these substitutions of periods 2, 4 and 6 we have to find the numbers of corresponding solutions of the congruence
\[2\alpha\delta-\beta\gamma\equiv 1 \pmod{5}\tag{5}\]
If first \(j\equiv 0\) and hence \(\delta\equiv-\alpha\), we must solve
\[-\beta\gamma\equiv 2\alpha^{2}+1 \pmod{5}\]
For \(\alpha\equiv 0\) we have two distinct solutions and for \(\alpha\equiv 1\) and \(\alpha\equiv 2\) four each, so that we find ten substitutions of period 2. For \(j=\sqrt{2}\) and hence \(\delta\equiv 1-\alpha\) we have to solve the congruence
\[-\beta\gamma\equiv 2\alpha^{2}-2\alpha+1 \pmod{5}\]
For \(\alpha\equiv 2\) and \(\alpha\equiv 4\) we find nine essentially distinct solutions each, for the remaining three numbers \(\alpha\) four each. Thus we get 30 substitutions of period 4. Finally \(j=2\sqrt{2}\), hence \(\delta\equiv 2-\alpha\), leads to the congruence
\[-\beta\gamma\equiv 2\alpha^{2}-4\alpha+1 \pmod{5}.\]
Since the right side is divisible by 5 for no \(\alpha\), we have for each \(\alpha\) four pairs of numbers \(\beta\), \(\gamma\), so that there are 20 substitutions of period 6.

These numbers agree exactly with the numbers of odd permutations of periods 2, 4 and 6 of five things that we found in \GoV{I}{en-f-FR1-344}{I, 344} ff. In fact we have the theorem: \emph{The complementary group of the principal congruence group of level five \(\mathfrak{H}_5^{(\zeta)}\) is a group \(\mathfrak{G}_{120}\) of order 120 isomorphic to the symmetric permutation group of degree five.} For the divisors \(\mathfrak{G}_{12}\) of tetrahedral type already contained in the normal divisor \(\mathfrak{G}_{60}\) form in \(\mathfrak{G}_{120}\) too a system of \emph{five} conjugate divisors \(\mathfrak{G}_{12}\) whose intersection consists of the identity substitution 1 alone. From this the assertion follows by a familiar theorem stated in \GoV{I}{en-f-FR1-335}{I, 335}.

\Head{\SecKey{1.5-s4}\HeadMark{1.5-h287}{§ 4. DB of the Principal Congruence Group of Level Five}§ 4. DB of the Principal Congruence Group of Level Five.}
To get a \textbf{DB} of the group \(\mathfrak{H}_5^{(\zeta)}\) we proceed as on \Go{en-f-FR2-94}{p. 94} ff. for the group \(\mathfrak{H}_5^{(\omega)}\), calling first on the cyclic group \(\mathfrak{G}_5\) generated within \(\mathfrak{G}_{120}\) by the substitution \(\zeta'\equiv\zeta+\sqrt{2}\). To it corresponds as a divisor of \(\mathfrak{G}^{(\zeta)}\) a congruence group of level five \(\mathfrak{G}_{(24)}\) of index 24 whose substitutions are of the second type and satisfy the congruences
\[\alpha\equiv\delta\equiv\pm 1,\quad \gamma\equiv 0 \pmod{5}\]
By reflection \(\overline{U}\) in the imaginary \(\zeta\)-axis we can extend \(\mathfrak{G}_{(24)}\) to a group \(\overline{\mathfrak{G}}_{(24)}\) which includes in particular among its reflections \NFolio{FR2}{110}all the substitutions of the second type \Go{en-eq-269-3}{(3)} on \Go{en-f-FR2-100}{p. 100} for which \(\gamma\equiv 0 \pmod{5}\). In fact, for \(\gamma\equiv 0 \pmod{5}\) the congruence
\[\alpha^{2}\equiv 1 \pmod{2\gamma}\tag{1}\]
arising from the second equation of \Go{en-eq-269-5}{(5)} on \Go{en-f-FR2-101}{p. 101} gives only numbers \(\alpha\) that are \(\equiv\pm 1 \pmod{10}\). We readily find the following lowest solutions of this congruence: \(\alpha=1\) for \(\gamma=5\), \(\alpha=9\) for \(\gamma=20\), \(\alpha=11\) for \(\gamma=20\), \(\alpha=19\) for \(\gamma=30\), \(\alpha=11\) for \(\gamma=15\) and finally \(\alpha=9\) for \(\gamma=10\). We will denote the semicircles of symmetry of the corresponding reflections in the positive \(\zeta\)-half-plane by writing down for each the pair of its endpoints on the real \(\zeta\)-axis:
\[\left(0, \frac{\sqrt{2}}{5}\right), \left(\frac{\sqrt{2}}{5}, \frac{1}{2\sqrt{2}}\right), \left(\frac{1}{2\sqrt{2}}, \frac{3}{5\sqrt{2}}\right), \left(\frac{3}{5\sqrt{2}}, \frac{\sqrt{2}}{3}\right), \left(\frac{\sqrt{2}}{3}, \frac{2\sqrt{2}}{5}\right), \left(\frac{2\sqrt{2}}{5}, \frac{1}{\sqrt{2}}\right)\]
the reflections themselves are given by
\[\EqKey{en-eq-288-2}\left\{\begin{aligned} \zeta'&=\frac{\overline{\zeta}}{5\sqrt{2}\overline{\zeta}-1}, & \zeta'&=\frac{9\overline{\zeta}-2\sqrt{2}}{20\sqrt{2}\overline{\zeta}-9}, & \zeta'&=\frac{11\overline{\zeta}-3\sqrt{2}}{20\sqrt{2}\overline{\zeta}-11}, \\ \zeta'&=\frac{19\overline{\zeta}-6\sqrt{2}}{30\sqrt{2}\overline{\zeta}-19}, & \zeta'&=\frac{11\overline{\zeta}-4\sqrt{2}}{15\sqrt{2}\overline{\zeta}-11}, & \zeta'&=\frac{9\overline{\zeta}-4\sqrt{2}}{10\sqrt{2}\overline{\zeta}-9}. \end{aligned}\right.\tag{2}\]
Add the two reflections \(\zeta'=-\overline{\zeta}\) and \(\zeta'=-\overline{\zeta}+\sqrt{2}\) with lines of symmetry given by the equations \(\xi=0\) and \(\sqrt{2}\xi=1\). Together with the six semicircles just named these lines form the circular-arc octagon drawn in \Go{en-fig-FR2_111.14}{Fig. 14}, in which we have found the \textbf{DB} of \(\overline{\mathfrak{G}}_{(24)}\). Indeed, as \Go{en-fig-FR2_111.14}{Fig. 14} shows, the area of this octagon consists of a complex of 24 triangles of the net belonging to \(\mathfrak{G}^{(\zeta)}\).

If we join to this octagon its reflection in the imaginary \(\zeta\)-axis we get a \textbf{DB} of the group \(\mathfrak{G}_{(24)}\). Here the substitution \(\zeta'=\zeta+\sqrt{2}\) takes the straight edge on the left into the one on the right, while a substitution of \(\mathfrak{G}_{(24)}\) takes each of the lower semicircles to the left of the imaginary axis into the semicircle symmetrically placed to the right. The substitutions in question, which we can get at once from the reflections \Go{en-eq-288-2}{(2)}, are
\[\EqKey{en-eq-289-3}\left\{\begin{aligned} \zeta'&=\frac{\zeta}{5\sqrt{2}\zeta+1}, & \zeta'&=\frac{9\zeta+2\sqrt{2}}{20\sqrt{2}\zeta+9}, & \zeta'&=\frac{11\zeta+3\sqrt{2}}{20\sqrt{2}\zeta+11}, \\ \zeta'&=\frac{19\zeta+6\sqrt{2}}{30\sqrt{2}\zeta+19}, & \zeta'&=\frac{11\zeta+4\sqrt{2}}{15\sqrt{2}\zeta+11}, & \zeta'&=\frac{9\zeta+4\sqrt{2}}{10\sqrt{2}\zeta+9}, \end{aligned}\right.\tag{3}\]
the first of which is parabolic, while the remaining five are hyperbolic. Let us denote these substitutions by the symbols \(V_0\), \(V_1\), \(\cdots\), \(V_5\) and call the substitution \(\zeta'=\zeta+\sqrt{2}\) simply \(S\).

\NFolio{FR2}{111}Now apply the four substitutions \(S^{\pm 1}\), \(S^{\pm 2}\) to the \textbf{DB} of \(\mathfrak{G}_{(24)}\) and join to it the four regions that arise. No two of the five regions thus put together are equivalent with respect to \(\mathfrak{H}_5^{(\zeta)}\). Taken together they therefore give a \textbf{DB} of the principal congruence group of level five \(\mathfrak{H}_5^{(\zeta)}\). Here the substitution \(\zeta'=\zeta+5\sqrt{2}\) takes the straight edge on the left into the one on the right. Further, by composing the six substitutions \(V_0\), \(V_1\), \(\cdots\), \(V_5\) given in \Go{en-eq-289-3}{(3)} with suitable powers of \(S\) we construct the following six substitutions contained in the group \(\mathfrak{H}_5^{(\zeta)}\), which, as we indicate at the same time, carry the six boundary circles lying between \(\zeta=0\) and \(\zeta=-\frac{1}{\sqrt{2}}\) into the ones equivalent to them with respect to \(\mathfrak{H}_5^{(\zeta)}\):
\[\left\{\begin{aligned} V_0&=\begin{pmatrix} 1, & 0 \\ 5\sqrt{2}, & 1 \end{pmatrix}, & \left(0, -\frac{\sqrt{2}}{5}\right)&\to\left(0, \frac{\sqrt{2}}{5}\right), \\ S^{2}\cdot V_1&=\begin{pmatrix} 89, & 20\sqrt{2} \\ 20\sqrt{2}, & 9 \end{pmatrix}, & \left(-\frac{\sqrt{2}}{5}, -\frac{1}{2\sqrt{2}}\right)&\to\left(\frac{11\sqrt{2}}{5}, \frac{9}{2\sqrt{2}}\right), \\ S^{2}\cdot V_2&=\begin{pmatrix} 91, & 25\sqrt{2} \\ 20\sqrt{2}, & 11 \end{pmatrix}, & \left(-\frac{1}{2\sqrt{2}}, -\frac{3}{5\sqrt{2}}\right)&\to\left(\frac{9}{2\sqrt{2}}, \frac{23}{5\sqrt{2}}\right), \\ S\cdot V_3&=\begin{pmatrix} 79, & 25\sqrt{2} \\ 30\sqrt{2}, & 19 \end{pmatrix}, & \left(-\frac{3}{5\sqrt{2}}, -\frac{\sqrt{2}}{3}\right)&\to\left(\frac{13}{5\sqrt{2}}, \frac{4\sqrt{2}}{3}\right), \\ S\cdot V_4&=\begin{pmatrix} 41, & 15\sqrt{2} \\ 15\sqrt{2}, & 11 \end{pmatrix}, & \left(-\frac{\sqrt{2}}{3}, -\frac{2\sqrt{2}}{5}\right)&\to\left(\frac{4\sqrt{2}}{3}, \frac{7\sqrt{2}}{5}\right), \\ S^{-1}\cdot V_5&=\begin{pmatrix} 11, & 5\sqrt{2} \\ -10\sqrt{2}, & -9 \end{pmatrix}, & \left(-\frac{2\sqrt{2}}{5}, -\frac{1}{\sqrt{2}}\right)&\to\left(-\frac{3\sqrt{2}}{5}, -\frac{1}{\sqrt{2}}\right) \end{aligned}\right.\tag{4}\]
\NFolio{FR2}{112}The first and last of these substitutions are parabolic, the rest hyperbolic. Since the substitution \(S\) transforms the ``normal divisor'' \(\mathfrak{H}_5^{(\zeta)}\) into itself, the pairing of the boundary curves is invariant under \(S\). From the foregoing data we can therefore easily supply the pairing of those boundary curves of the \textbf{DB} of the principal congruence group of level five that we have not yet named.

\Figs{\OneFig{FR2_111.14}{14}}
Even these data give us some preliminary theorems on the functions of the principal congruence group \(\mathfrak{H}_5^{(\zeta)}\). Imagine mapping the \textbf{DB} of \(\mathfrak{H}_5^{(\zeta)}\) by the function \(K(\zeta\sqrt{2})\) onto the \(K\)-plane\Fn{We introduced the function \(K\) in \Go{en-eq-277-6}{(6)} on \Go{en-f-FR2-104}{p. 104} as a function of the argument \(\omega\) under the notation \(K(\omega)\) and so must denote it as a function of \(\zeta\) by \(K(\zeta\sqrt{2})\).} and joining the images of each pair of corresponding boundary curves. \emph{We get a 120-sheeted Riemann surface \(\mathbf{F}_{120}\) with 30 branch points at \(K=0\) where four sheets meet, 60 at \(K=1\) where two sheets meet and 24 at \(K=\infty\) where five sheets meet, and unbranched everywhere else.} The genus of this surface is \(p=4\). The last statement follows from the familiar equation\Fn{Cf. for example ``Ellipt. Funkt.'' I, 88.}
\[\EqKey{en-eq-292-5}p=-m+1+\sum_{i=1}^{l}\frac{\nu_i-1}{2}\tag{5}\]
by which we find the genus of a closed \(m\)-sheeted Riemann surface with \(l\) branch points at which \(\nu_1\), \(\nu_2\), \(\cdots\), \(\nu_l\) sheets meet respectively.

For a Riemann surface of genus \(p>2\) the first question that comes up is whether it is hyperelliptic or not. In the former case the surface admits a uniquely determined transformation of period 2 into itself with \((2p+2)\) fixed points, hence ten in our case. All other transformations of the surface into itself could only permute these ten points among themselves. But in our group \(\mathfrak{G}_{120}\) the 24 points with \(K=\infty\) form the smallest system of equivalent points. \emph{Thus our Riemann surface \(\mathbf{F}_{120}\) is not hyperelliptic.} By familiar theorems of the theory of algebraic functions\Fn{Cf. the theorems on the normal curve of the functions \(\varphi\) of a Riemann surface of genus \(p\) as developed, for example, in ``Modulfunkt.'' I, 545 ff.} we therefore have, in geometrical language, the following theorem: \emph{We can map our Riemann surface \(\mathbf{F}_{120}\) in a single-valued manner onto an irreducible space curve of degree six which, in accordance with \(\mathfrak{G}_{120}\), 120 collineations take into itself.} We will get at these matters by beginning with a study of the resolvents of lowest degree of the ``form problem of \(\mathfrak{G}_{120}\).''

\NFolio{FR2}{113}\Head{\SecKey{1.5-s5}\HeadMark{1.5-h294}{§ 5. Bring’s Equation of the Fifth Degree}§ 5. Bring's Equation of the Fifth Degree.}
The 15 substitutions of period 2 in the normal divisor \(\mathfrak{G}_{60}\) of \(\mathfrak{G}_{120}\) fall into sets of three. Each set together with the substitution 1 gives a four-group, so that here too, within \(\mathfrak{G}_{120}\), we have five conjugate four-groups \(\mathfrak{G}_4\). Their normalizers are five conjugate groups \(\mathfrak{G}_{24}\) of octahedral type\Fn{These groups \(\mathfrak{G}_{24}\) are simply the five conjugate permutation groups \(\mathfrak{G}_{4!}\) of degree four that occur in the symmetric group \(\mathfrak{G}_{5!}\) (cf. \GoV{I}{en-f-FR1-336}{I, 336}).}. To the groups \(\mathfrak{G}_{24}\) correspond \emph{five conjugate congruence groups of level five \(\mathfrak{G}_{(5)}^{(\zeta)}\) of index 5} within \(\mathfrak{G}^{(\zeta)}\).

One of the four-groups consists of the substitutions
\[\EqKey{en-eq-296-1}1, V_1\equiv\begin{pmatrix} 3, & 0 \\ 0, & 2 \end{pmatrix},\quad V_2\equiv\begin{pmatrix} 0, & \sqrt{2} \\ 2\sqrt{2}, & 0 \end{pmatrix},\quad V_3\equiv\begin{pmatrix} 0, & 2\sqrt{2} \\ \sqrt{2}, & 0 \end{pmatrix}\tag{1}\]
The following four substitutions
\[\EqKey{en-eq-296-2}\left\{\begin{aligned} T_1&=\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix}, & T_2&=\begin{pmatrix} \sqrt{2}, & 3 \\ -1, & -\sqrt{2} \end{pmatrix}, \\ T_3&=\begin{pmatrix} \sqrt{2}, & -3 \\ 1, & -\sqrt{2} \end{pmatrix}, & T_4&=\begin{pmatrix} 2\sqrt{2}, & 7 \\ 1, & 2\sqrt{2} \end{pmatrix} \end{aligned}\right.\tag{2}\]
transform this \(\mathfrak{G}_4\) into itself. To see this it is enough to verify the four congruences
\[\EqKey{en-eq-296-3}\left\{\begin{aligned} T_1\cdot V_1\cdot T_1^{-1}&\equiv V_1, & T_2\cdot V_1\cdot T_2^{-1}&\equiv V_3, \\ T_3\cdot V_1\cdot T_3^{-1}&\equiv V_3, & T_4\cdot V_1\cdot T_4^{-1}&\equiv V_2. \end{aligned}\right.\tag{3}\]
For any two of the five four-groups \(\mathfrak{G}_4\) have only the substitution 1 in common. Thus a group \(\mathfrak{G}_4\) that contains one of the substitutions \(V_1\), \(V_2\), \(V_3\) is always the very group \(\mathfrak{G}_4\) of the substitutions \Go{en-eq-296-1}{(1)}, so that the assertion follows from equations \Go{en-eq-296-3}{(3)}.

Let \(S\) as on \Go{en-f-FR2-110}{p. 110} ff. be the substitution \(\zeta'=\zeta+\sqrt{2}\). Of the five pairs of triangles in the net of triangles of the \(\zeta\)-half-plane that correspond to the substitutions 1, \(S^{\pm 1}\), \(S^{\pm 2}\), no two are equivalent with respect to the congruence group \(\mathfrak{G}_{(5)}\) belonging to the group \(\mathfrak{G}_4\) we have just considered, or more precisely to its normalizer \(\mathfrak{G}_{24}\), since the cyclic group \(\mathfrak{G}_5\) generated by \(S\) is no divisor of the octahedral group \(\mathfrak{G}_{24}\) belonging to \(\mathfrak{G}_4\). Accordingly we can build up a \textbf{DB} of the congruence group \(\mathfrak{G}_{(5)}\) from the five pairs of triangles of the net that belong to the substitutions 1, \(S^{\pm 1}\), \(S^{\pm 2}\). \Go{en-fig-FR2_114.15}{Fig. 15} (\Go{en-f-FR2-114}{p. 114}) shows this \textbf{DB} and indicates the pairing of the boundary curves in the figure itself. We have first the three elliptic substitutions \(T_1\), \(T_2\), \(T_3\) of period 2 with poles \(\zeta=i\), \(\pm\sqrt{2}+i\), given in full under \Go{en-eq-296-2}{(2)}, \NFolio{FR2}{114}then the hyperbolic substitution \(T_4\) which comes last in \Go{en-eq-296-2}{(2)}. Finally we must mention the substitution \(\zeta'=\zeta+5\sqrt{2}\), left out of account in \Go{en-fig-FR2_114.15}{Fig. 15}, which takes the straight edge on the left of the \textbf{DB} into the one on the right. From \Go{en-fig-FR2_114.15}{Fig. 15} we now infer at once the important theorem: \emph{Mapped by the function \(K(\zeta\sqrt{2})\), the \textbf{DB} of the congruence group \(\mathfrak{G}_{(5)}\) we have chosen gives a five-sheeted Riemann surface \(\mathbf{F}_5\) over the \(K\)-plane, with a four-sheeted branch} \emph{point at \(K=0\), a two-sheeted one at \(K=1\) and a five-sheeted one at \(K=\infty\), unbranched elsewhere and thus of genus \(p=0\).} To verify all these statements we need only observe that, as we showed above, \(T_1\), \(T_2\), \(T_3\), \(T_4\) transform the four-group \(\mathfrak{G}_4\) into itself and so as unimodular substitutions belong to the congruence group \(\mathfrak{G}_{(5)}\).

\Figs{\OneFig{FR2_114.15}{15}}
Let us denote a principal function (univalent function) of the group \(\mathfrak{G}_{(5)}\) by \(\sigma(\zeta)\) and determine it uniquely by stipulating that \(\sigma\) shall equal 0 at the four points \(\frac{\pm 1+i}{\sqrt{2}}\), \(\frac{\pm 3+i}{\sqrt{2}}\) equivalent with respect to \(\mathfrak{G}_{(5)}\), 5 at the two equivalent points \(\frac{\pm 5+i}{\sqrt{2}}\) and \(\infty\) at the cusp \(\zeta=i\infty\). Then \(\sigma=0\) at the four-sheeted branch point at \(K=0\), \(\sigma=5\) at \(K=0\) on the sheet that runs separately there, and \(\sigma=\infty\) at the five-sheeted branch point at \(K=\infty\). Hence for \(K\) as a rational function of degree five in \(\sigma\) we can write
\[\sigma^{4}(\sigma-5)=cK\]
where \(c\) is a nonvanishing constant. At \(K=1\) we have a two-sheeted branch point as well. Thus the equation
\[\sigma^{5}-5\sigma^{4}-c=0\]
has a double root different from 0. Differentiating the last equation gives the equation \(5\sigma^{3}(\sigma-4)=0\), from which we calculate this root \NFolio{FR2}{115}to be \(\sigma=4\). To sum up, we have the following distribution of values:
\[\left\{\begin{gathered} \sigma\left(\frac{\pm 1+i}{\sqrt{2}}\right)=\sigma\left(\frac{\pm 3+i}{\sqrt{2}}\right)=0,\quad \sigma(\pm 2\sqrt{2}+i)=4, \\ \sigma\left(\frac{\pm 5+i}{\sqrt{2}}\right)=5,\quad \sigma(i\infty)=\infty. \end{gathered}\right.\tag{4}\]
Substituting \(K=1\) and \(\sigma=4\) in the equation we set up between \(\sigma\) and \(K\) gives \(c=-256\), and we arrive at the important result: \emph{We can put the algebraic relation between the principal function \(\sigma(\zeta)\) of the congruence group \(\mathfrak{G}_{(5)}\) just defined and the function \(K\) in the form}
\[\EqKey{en-eq-299-5}K:(K-1):1=\sigma^{4}(\sigma-5):(\sigma-4)^{2}(\sigma^{3}+3\sigma^{2}+8\sigma+16):-256.\tag{5}\]
For a given value \(K\), then, \(\sigma\) is a solution of the particularly simple equation of the fifth degree
\[\EqKey{en-eq-299-6}\sigma^{5}-5\sigma^{4}+256K=0.\tag{6}\]
If we give the particular function \(\sigma(\zeta)\) belonging to the \textbf{DB} of \Go{en-fig-FR2_114.15}{Fig. 15} the special name \(\sigma_0\), the five roots of equation \Go{en-eq-299-6}{(6)} are given by
\[\EqKey{en-eq-299-7}\left\{\begin{gathered} \sigma_0=\sigma(\zeta),\quad \sigma_1=\sigma(\zeta+\sqrt{2}),\quad \sigma_2=\sigma(\zeta+2\sqrt{2}), \\ \sigma_3=\sigma(\zeta+3\sqrt{2}),\quad \sigma_4=\sigma(\zeta+4\sqrt{2}). \end{gathered}\right.\tag{7}\]

From \Go{en-eq-299-5}{(5)}, using \Go{en-eq-278-10}{(10)} on \Go{en-f-FR2-105}{p. 105}, we have
\[256K=\frac{h_1^{4}}{h_4}=\sigma^{4}(5-\sigma).\]
Thus in
\[\EqKey{en-eq-300-8}\varphi(\omega_1, \omega_2)=\frac{h_1}{\sigma}=\sqrt[4]{(5-\sigma)h_4}\tag{8}\]
we have a form of dimension \((-2)\) in \(\omega_1\), \(\omega_2\) which is invariant apart from the sign (cf. \Go{en-f-FR2-105}{p. 105}) under the substitutions of the group \(\mathfrak{G}_{(5)}\) written in homogeneous form in \(\omega_1\), \(\omega_2\). But \Go{en-eq-299-6}{(6)} gives us the result: \emph{The form \(\varphi\) of the congruence group of level five \(\mathfrak{G}_{(5)}\) is a solution of the equation of the fifth degree}
\[\EqKey{en-eq-300-9}\varphi^{5}-5h_4\varphi+h_1h_4=0\tag{9}\]
\emph{whose five solutions we get from one of them in accordance with equations} \Go{en-eq-299-7}{(7)}, \emph{in the following} \emph{forms:}
\[\left\{\begin{aligned} \varphi_0&=\varphi(\omega_1, \omega_2), & \varphi_1&=\varphi(\omega_1+2\omega_2, \omega_2), \\ \varphi_2&=\varphi(\omega_1+4\omega_2, \omega_2),\quad \cdots, & \varphi_4&=\varphi(\omega_1+8\omega_2, \omega_2) \end{aligned}\right..\tag{10}\]
If we prefer to avoid the use of homogeneous variables \(\omega_1\), \(\omega_2\), we may introduce the function
\[f=-\frac{5}{\sigma}=-\frac{5\varphi}{h_1}\tag{11}\]
\NFolio{FR2}{116}which by \Go{en-eq-299-6}{(6)} satisfies the equation of the fifth degree
\[\EqKey{en-eq-300-12}f^{5}-\frac{5^{5}}{2^{8}K}(f+1)=0.\tag{12}\]

Closely related to these equations is also the resolvent of the fifth degree introduced by \Sp{Hermite}\Fn{``Sur la résolution de l'équation du cinquième degré,''\Qm{14} Paris Compt. Rend., vol. 46 (1858).}\Qt{14}{``On the solution of the equation of the fifth degree''} for the modular equation of the sixth degree that occurs in the transformation of degree five of the elliptic function. We can pass to it from \Go{en-eq-299-6}{(6)} by putting, in accordance with \Go{en-eq-280-12}{(12)} on \Go{en-f-FR2-106}{p. 106},
\[w=\frac{-4\sqrt{5}(1+k^{2})}{\sigma},\quad K=\frac{(1+k^{2})^{4}}{16k^{2}k'^{4}}\tag{13}\]
In fact Hermite's equation of the fifth degree has the form
\[\EqKey{en-eq-301-14}w^{5}-2^{4}\cdot 5^{3}k^{2}k'^{4}w-2^{6}\cdot 5^{2}\sqrt{5}k^{2}k'^{4}(1+k^{2})=0.\tag{14}\]
It is, however, less simple than the preceding equations, since its root is a function only of a smaller group, namely the intersection, within the modular group, of the congruence group of level five we started from here with the principal congruence group of level two.

The equations we have arrived at stand at the center of the present chapter. Taking the forms \Go{en-eq-300-9}{(9)} and \Go{en-eq-300-12}{(12)} as our starting point, we are dealing here with \emph{equations of the fifth degree in which the fourth, third and second powers of the unknown do not occur.} Following \Sp{Klein} we call an equation of the fifth degree of this special form ``\emph{Bring's equation}'' and for the reasons for this name refer to the detailed account in ``Ikos,'' p. 143. We can always transform Bring's equation into an \emph{equation of the fifth degree with only one ``parameter.''} If the equation has the form
\[z^{5}+a_4z+a_5=0\tag{15}\]
and one of the coefficients \(a_4\), \(a_5\) vanishes, we have an equation of the fifth degree with only one ``parameter,'' \(a_5\) or \(a_4\) respectively. But if both coefficients \(a_4\), \(a_5\) differ from 0, put \(z=\frac{a_5}{a_4}v\) and we find the equation
\[v^{5}+b(v+1)=0,\quad b=\frac{a_4^{5}}{a_5^{4}}\tag{16}\]
with only one parameter \(b\) left.

\Head{\SecKey{1.5-s6}\HeadMark{1.5-h303}{§ 6. Transcendental Solution of Bring’s Equation}§ 6. Transcendental Solution of Bring's Equation.}
\Sp{Hermite}'s expression for the root \(w\) of equation \Go{en-eq-301-14}{(14)} in terms of the transformed values of the Legendre-Jacobi modulus of the integral \(k^{2}\) can also be found in ``Ellipt. Funkt.'' II, 518 ff. \NFolio{FR2}{117}Indirectly this solves the other equations of the fifth degree of \Go{en-1.5-s5}{§ 5} too by means of elliptic modular functions. The value of these transcendental solutions of the equations lies in the series in powers of the expansion variable \(q\) that they yield. These power series enable us to carry out algebraic developments. On the other hand they allow us to solve the equations numerically to an approximation. Here from the ``parameters'' of the equations, that is, from \(K\) or from \(h_1\) and \(h_4\), we must calculate the value \(\omega\) or \(\zeta\), respectively. We may do this either in much the same way as we calculated \(\omega\) from \(J\) by hypergeometric series (cf. \Go{en-f-FR2-90}{p. 90}), or directly with the aid of \(J\) by solving equation \Go{en-eq-281-17}{(17)} on \Go{en-f-FR2-107}{p. 107}, which is quadratic in \(J\). From \(\omega\) or \(\zeta\) we must then find the value of the expansion variable
\[q=e^{\pi i\omega}=e^{\pi i\sqrt{2}\zeta}\]

We can, incidentally, find enough of the first terms of the power series for the roots of our equations of the fifth degree even without going any farther into modular functions, as follows. We can expand the pole-free form \(\varphi(\omega_1, \omega_2)\) of dimension \((-2)\) in a power series of the form
\[\varphi(\omega_1, \omega_2)=\left(\frac{2\pi}{\omega_2}\right)^{2}(a_1q^{\frac{1}{5}}+a_2q^{\frac{2}{5}}+a_3q^{\frac{3}{5}}+\cdots)\tag{1}\]
as we see from the definition \Go{en-eq-300-8}{(8)} on \Go{en-f-FR2-115}{p. 115} of \(\varphi\) and the behavior of \(\sigma\) in the \textbf{DB} of the group \(\mathfrak{G}_{(5)}\). Since \(\varphi\) is free of poles, the series converges throughout the \textbf{DB} of the principal congruence group \(\mathfrak{H}_5^{(\zeta)}\)\Fn{At the cusps of this \textbf{DB} that reach down to the real axis \(\varphi(\omega_1, \omega_2)\) vanishes.}. Substitute this expansion in equation \Go{en-eq-300-9}{(9)} on \Go{en-f-FR2-115}{p. 115} for \(\varphi\) and replace \(h_1\) and \(h_4\) by their power series \Go{en-eq-278-9}{(9)} on \Go{en-f-FR2-105}{p. 105}. If we then expand the left side of the equation in ascending powers of \(q\), the coefficient of every term must vanish, since we have an identity in \(q\). This determines \(a_1\) up to a fifth root of unity as a factor, and once we have fixed this root we can calculate \(a_2\), \(a_3\), \(\cdots\) uniquely. One of the series has real coefficients. It gives the form \(\varphi_0(\omega_1, \omega_2)\), since by its definition and the symmetry of the \textbf{DB} of \Go{en-fig-FR2_114.15}{Fig. 15} about the imaginary \(\omega\)-axis the function \(\sigma_0\) has real values on this axis. We arrive at the result: \emph{The transcendental solution of Bring's equation} \Go{en-eq-300-9}{(9)} on \Go{en-f-FR2-115}{p. 115} \emph{is given by}
\[\EqKey{en-eq-305-2}\left\{\begin{aligned} \varphi_{\nu}(\omega_1, \omega_2)&=\left(\frac{2\pi}{\omega_2}\right)^{2}\left(-\varepsilon^{\nu}q^{\frac{1}{5}}-\varepsilon^{2\nu}q^{\frac{2}{5}}+\varepsilon^{3\nu}q^{\frac{3}{5}}-\varepsilon^{4\nu}q^{\frac{4}{5}}\right. \\ &\quad\left.+*+\varepsilon^{\nu}q^{\frac{6}{5}}+2\varepsilon^{2\nu}q^{\frac{7}{5}}-\varepsilon^{3\nu}q^{\frac{8}{5}}+2\varepsilon^{4\nu}q^{\frac{9}{5}}+*+\cdots\right), \end{aligned}\right.\tag{2}\]
\NFolio{FR2}{118}\emph{where the asterisks indicate that all terms with integer exponents drop out}\Fn{This goes without saying, since the sum of all five forms \(\varphi\) vanishes identically.}. From this we can easily deduce transcendental expressions for the solutions of equations \Go{en-eq-299-6}{(6)} and \Go{en-eq-300-12}{(12)} of \Go{en-1.5-s5}{§ 5} as well. For the functions \(\sigma\), for instance, we record the power series
\[\EqKey{en-eq-305-3}\left\{\begin{aligned} \sigma_{\nu}(\omega)&=-\varepsilon^{-\nu}q^{-\frac{1}{5}}+1-2\varepsilon^{\nu}q^{\frac{1}{5}}+4\varepsilon^{2\nu}q^{\frac{2}{5}}-7\varepsilon^{3\nu}q^{\frac{3}{5}} \\ &\quad-12\varepsilon^{4\nu}q^{\frac{4}{5}}+*-4\varepsilon^{\nu}q^{\frac{6}{5}}+13\varepsilon^{2\nu}q^{\frac{7}{5}}-12\varepsilon^{3\nu}q^{\frac{8}{5}}+\cdots, \end{aligned}\right.\tag{3}\]
where again all terms with integer exponents drop out apart from the constant term\Fn{Cf. equation (9) in ``Ellipt. Funkt.'' II, 524.}.

As a first application of the series expansions just given let us calculate the products of differences for the equations of the fifth degree. The simplest way to calculate the discriminant \(D_{\sigma}\) of equation \Go{en-eq-299-6}{(6)} on \Go{en-f-FR2-115}{p. 115} is by the rule \GoV{I}{en-eq-337-15}{(15)} in \GoV{I}{en-f-FR1-111}{I, 111}, which gives
\[D_{\sigma}=\prod_{\nu=0}^{4}\left(5\sigma_{\nu}^{3}(\sigma_{\nu}-4)\right)=-5^{5}\left(\prod_{\nu}\sigma_{\nu}\right)^{3}\prod_{\nu}(4-\sigma_{\nu})\]
But by \Go{en-eq-299-6}{(6)} on \Go{en-f-FR2-115}{p. 115} we have
\[\prod_{\nu}\sigma_{\nu}=-256K,\quad \prod_{\nu}(4-\sigma_{\nu})=256(K-1)\]
so that for the \emph{discriminant} \(D_{\sigma}\) of the equation in question we find
\[\EqKey{en-eq-306-4}D_{\sigma}=5^{5}\cdot 2^{32}K^{3}(K-1).\tag{4}\]
Let the product of the differences \(P_{\sigma}\) of the \(\sigma\) be given by
\[P_{\sigma}=\prod_{\nu<\nu'}(\sigma_{\nu}-\sigma_{\nu'})\]
and let us define the products of differences \(P_{\varphi}\) and \(P_f\) for equations \Go{en-eq-300-9}{(9)} and \Go{en-eq-300-12}{(12)} on \Go{en-f-FR2-115}{p. 115} ff. in the same way. Then by \Go{en-eq-300-8}{(8)} on \Go{en-f-FR2-115}{p. 115} we have
\[P_{\varphi}=h_1^{10}\frac{\prod\limits_{\nu<\nu'}(\sigma_{\nu}-\sigma_{\nu'})}{\left(\prod\limits_{\nu}\sigma_{\nu}\right)^{4}}=\frac{h_4^{4}}{h_1^{6}}P_{\sigma}\]
and since from \Go{en-eq-306-4}{(4)}, using \Go{en-eq-278-10}{(10)} on \Go{en-f-FR2-105}{p. 105}, we find
\[P_{\sigma}=\pm 25\sqrt{5}\frac{h_1^{6}h_2}{h_4^{2}}\]
we have for \(P_{\varphi}\)
\[P_{\varphi}=\pm 25\sqrt{5}h_2h_4^{2}.\]
\NFolio{FR2}{119}To determine the sign, calculate from \Go{en-eq-305-2}{(2)} the first term of the series expansion of \(P_{\varphi}\), using the equation
\[\prod_{\nu<\nu'}(\varepsilon^{\nu}-\varepsilon^{\nu'})=-25\sqrt{5}\tag{5}\]
As the \emph{product of the differences} \(P_{\varphi}\) of the roots of Bring's equation \Go{en-eq-300-9}{(9)} on \Go{en-f-FR2-115}{p. 115} we find
\[\EqKey{en-eq-306-6}P_{\varphi}=\prod_{\nu<\nu'}(\varphi_{\nu}-\varphi_{\nu'})=-25\sqrt{5}h_2h_4^{2}.\tag{6}\]
Finally we note for equation \Go{en-eq-300-12}{(12)} on \Go{en-f-FR2-116}{p. 116}
\[\EqKey{en-eq-306-7}D_f=\frac{5^{25}(K-1)}{2^{32}K^{5}},\quad P_f=-5^{12}\sqrt{5}\frac{h_2h_4^{2}}{h_1^{10}}.\tag{7}\]

\Head{\SecKey{1.5-s7}\HeadMark{1.5-h307}{§ 7. The Splitting Field of Bring’s Equation}§ 7. The Splitting Field of Bring's Equation.}
Let us now call the substitutions denoted on \Go{en-f-FR2-113}{p. 113} by \(S\) and \(T_1\) simply \(S\) and \(T\) and write them as homogeneous substitutions in the variables \(\omega_1\), \(\omega_2\):
\[(S)\quad \omega_1'=\omega_1+2\omega_2,\quad \omega_2'=\omega_2;\quad (T)\quad \omega_1'=-\sqrt{2}\omega_2,\quad \omega_2'=\frac{\omega_1}{\sqrt{2}}.\]
From these two substitutions we can generate the group \(\mathfrak{G}^{(\zeta)}\). On applying \(S\) we subject the five functions \(\sigma\) to the cyclic permutation
\[\EqKey{en-eq-308-1}\sigma_0'=\sigma_1,\quad \sigma_1'=\sigma_2,\quad \sigma_2'=\sigma_3,\quad \sigma_3'=\sigma_4,\quad \sigma_4'=\sigma_0\tag{1}\]
and the five roots \(f\) of equation \Go{en-eq-300-12}{(12)} on \Go{en-f-FR2-116}{p. 116} and the five roots \(\varphi\) of \Go{en-eq-300-9}{(9)} on \Go{en-f-FR2-115}{p. 115} undergo the same permutation. On the other hand, the substitution \(T\) belongs to the three groups of \(\sigma_0\), \(\sigma_1\), \(\sigma_4\), but not to the groups of \(\sigma_2\) and \(\sigma_3\). On applying the substitution \(T\) we subject the \(\sigma\) to the transposition
\[\EqKey{en-eq-308-2}\sigma_0'=\sigma_0,\quad \sigma_1'=\sigma_1,\quad \sigma_2'=\sigma_3,\quad \sigma_3'=\sigma_2,\quad \sigma_4'=\sigma_4\tag{2}\]
and the \(f_{\nu}\) undergo the same permutation, whereas the \(\varphi_{\nu}\), owing to the factor \(h_1\) that occurs in the definition \Go{en-eq-300-8}{(8)} on \Go{en-f-FR2-115}{p. 115}, behave as follows:
\[\varphi_0'=-\varphi_0,\quad \varphi_1'=-\varphi_1,\quad \varphi_2'=-\varphi_3,\quad \varphi_3'=-\varphi_2,\quad \varphi_4'=-\varphi_4.\tag{3}\]
From the two permutations \Go{en-eq-308-1}{(1)} and \Go{en-eq-308-2}{(2)} we can generate the whole symmetric permutation group \(\mathfrak{G}_{120}\)\Fn{The group generated by the permutations \Go{en-eq-308-1}{(1)} and \Go{en-eq-308-2}{(2)} is transitive, since it contains the cyclic permutation \Go{en-eq-308-1}{(1)}, and cannot be imprimitive, since its degree is the prime number 5 (cf. \GoV{I}{en-f-FR1-337}{I, 337}). Thus by \GoV{I}{en-f-FR1-345}{I, 345} it is the symmetric group \(\mathfrak{G}_{120}\), since it contains the transposition \Go{en-eq-308-2}{(2)}.}. For the five forms \(\varphi\) we are dealing, as we see, with a group \(\mathfrak{G}_{120}\) containing the 60 even permutations, while each of the 60 odd permutations goes with a simultaneous change of sign of all five \(\varphi\).

\NFolio{FR2}{120}On the 120-sheeted Riemann surface \(\mathbf{F}_{120}\) introduced on \Go{en-f-FR2-112}{p. 112}, onto which the function \(K\) maps the \textbf{DB} of the principal congruence group \(\mathfrak{H}_5\), a circuit about the point \(K=\infty\) corresponds to the substitution \(S\) and one about the point \(K=1\) to the substitution \(T\). Taking up again the notion of the ``monodromy group'' we introduced on \Go{en-f-FR2-58}{p. 58}, we are led to the theorem: \emph{For equation} \Go{en-eq-299-6}{(6)} on \Go{en-f-FR2-115}{p. 115} \emph{and Bring's equation} \Go{en-eq-300-12}{(12)} on \Go{en-f-FR2-116}{p. 116} \emph{with parameter \(K\) the monodromy group is the symmetric permutation group \(\mathfrak{G}_{120}\).} In this respect, then, these equations differ essentially from the equations of the fifth degree with one parameter we found in the last chapter.

We will do well to base our study of the ``splitting field'' of our equation on the five forms \(\varphi_{\nu}(\omega_1, \omega_2)\). They are linearly dependent, since the equation
\[\sum_{\nu=0}^{4}\varphi_{\nu}(\omega_1, \omega_2)=0\tag{4}\]
holds identically. \emph{But there is no further homogeneous linear relation between them,} for otherwise there would already be an equation
\[a_1\varphi_1+a_2\varphi_2+a_3\varphi_3+a_4\varphi_4=0\]
between the four quantities \(\varphi_1\), \(\varphi_2\), \(\varphi_3\), \(\varphi_4\) with the \(a\) not all zero. Substituting the series \Go{en-eq-305-2}{(2)} on \Go{en-f-FR2-117}{p. 117} we should arrive at the four equations
\[a_1\varepsilon^{k}+a_2\varepsilon^{2k}+a_3\varepsilon^{3k}+a_4\varepsilon^{4k}=0,\quad k=1, 2, 3, 4\]
which, however, imply by \GoV{I}{en-f-FR1-79}{I, 79} ff. that all the \(a\) vanish.

Now introduce the differential
\[(\omega, d\omega)=\omega_1 d\omega_2-\omega_2 d\omega_1=-\omega_2^{2}d\omega\tag{5}\]
and put
\[\frac{-1}{20\pi i}\int\varphi_{\nu}(\omega_1, \omega_2)\cdot(\omega, d\omega)=w_{\nu}(\omega).\tag{6}\]
From \Go{en-eq-305-2}{(2)} on \Go{en-f-FR2-117}{p. 117} we then find for \(\nu=0\), 1, 2, 3, 4
\[\left\{\begin{aligned} w_{\nu}(\omega)&=\varepsilon^{\nu}q^{\frac{1}{5}}+\frac{1}{2}\varepsilon^{2\nu}q^{\frac{2}{5}}-\frac{1}{3}\varepsilon^{3\nu}q^{\frac{3}{5}}+\frac{1}{4}\varepsilon^{4\nu}q^{\frac{4}{5}}+*-\frac{1}{6}\varepsilon^{\nu}q^{\frac{6}{5}} \\ &\quad-\frac{2}{7}\varepsilon^{2\nu}q^{\frac{7}{5}}+\frac{1}{8}\varepsilon^{3\nu}q^{\frac{8}{5}}-\frac{2}{9}\varepsilon^{4\nu}q^{\frac{9}{5}}+*+\cdots. \end{aligned}\right.\tag{7}\]
Again we have the relation
\[\sum_{\nu=0}^{4}w_{\nu}(\omega)=0\tag{8}\]
yet the four functions \(w_1(\omega)\), \(\cdots\), \(w_4(\omega)\) are linearly independent. Like the \(\varphi_{\nu}(\omega_1, \omega_2)\), the \(w_{\nu}(\omega)\) too are everywhere finite in the \textbf{DB} of the principal congruence group \(\mathfrak{H}_5\), but as integrals they change by additive constants under the substitutions of this group. Now the Riemann surface \(\mathbf{F}_{120}\) over the \(K\)-plane corresponding to the \textbf{DB} \NFolio{FR2}{121}has genus \(p=4\) and is not hyperelliptic. We arrive at the theorem: \emph{The \(w_{\nu}(\omega)\), viewed as functions of \(K\), are integrals of the first kind on the Riemann surface \(\mathbf{F}_{120}\) of genus \(p=4\). In particular \(w_1\), \(w_2\), \(w_3\), \(w_4\) are four linearly independent integrals in terms of which we can express all the others linearly.}

We have thus made contact with familiar theorems on algebraic functions\Fn{Cf. ``Modulfunkt.'' I, 569 ff.}. Let us introduce the four quantities \(\varphi_1\), \(\varphi_2\), \(\varphi_3\), \(\varphi_4\) as homogeneous coordinates in space, or even retain, as \Sp{Klein} does in ``Ikos.,'' p. 162 ff., all five quantities connected by the relation
\[\varphi_0+\varphi_1+\varphi_2+\varphi_3+\varphi_4=0\tag{9}\]
which then give so-called ``\emph{pentahedral coordinates}'' in the space \(R_3\) of three dimensions. The forms \(\varphi_{\nu}(\omega_1, \omega_2)\) then map the Riemann surface \(\mathbf{F}_{120}\) onto a \emph{space curve of degree six and genus \(p=4\)} known in the theory of algebraic functions as the ``normal curve of the forms \(\varphi\).'' In the present connection we follow \Sp{Klein} (``Ikos.,'' p. 167) in calling this curve ``\emph{Bring's curve}.'' We can represent it in \(R_3\) as the intersection of a surface of degree two and one of degree three given by the equations
\[\EqKey{en-eq-312-10}\left\{\begin{aligned} \varphi_0^{2}+\varphi_1^{2}+\varphi_2^{2}+\varphi_3^{2}+\varphi_4^{2}&=0, \\ \varphi_0^{3}+\varphi_1^{3}+\varphi_2^{3}+\varphi_3^{3}+\varphi_4^{3}&=0 \end{aligned}\right.\tag{10}\]
But these equations follow at once from the Bring form of the equation of the fifth degree \Go{en-eq-300-9}{(9)} on \Go{en-f-FR2-115}{p. 115}. To the 120 substitutions of \(\mathfrak{G}^{(\zeta)}\) incongruent \(\mkern-8mu\mon{5}\) correspond \emph{120 collineations of Bring's curve into itself.} They consist of the 60 even permutations of the \(\varphi\) and the 60 odd permutations, each of the latter combined with a simultaneous change of sign of all five coordinates.

From \Go{en-eq-300-9}{(9)} on \Go{en-f-FR2-115}{p. 115} we get the \emph{expressions for \(h_1\) and \(h_4\) in terms of the forms \(\varphi_{\nu}\):}
\[\EqKey{en-eq-313-11}\left\{\begin{aligned} 20h_4(\omega_1, \omega_2)&=\varphi_0^{4}+\varphi_1^{4}+\varphi_2^{4}+\varphi_3^{4}+\varphi_4^{4}, \\ h_1(\omega_1, \omega_2)\cdot h_4(\omega_1, \omega_2)&=-\varphi_0\cdot\varphi_1\cdot\varphi_2\cdot\varphi_3\cdot\varphi_4. \end{aligned}\right.\tag{11}\]
With the aid of equation \Go{en-eq-278-10}{(10)} on \Go{en-f-FR2-105}{p. 105} we get further as the \emph{expression for \(K\) in terms of the forms \(\varphi_{\nu}\):}
\[K=\frac{h_1^{4}}{256h_4}=2^{2}\cdot 5^{5}\frac{\left(\prod\limits_{\nu}\varphi_{\nu}\right)^{4}}{\left(\sum\limits_{\nu}\varphi_{\nu}^{4}\right)^{5}}.\tag{12}\]
\NFolio{FR2}{122}Thus the surface of degree \(20\)
\[2^{2}\cdot 5^{5}\left(\prod_{\nu}\varphi_{\nu}\right)^{4}-K\left(\sum_{\nu}\varphi_{\nu}^{4}\right)^{5}=0.\tag{13}\]
cuts out on Bring's curve the system of 120 points for any given \(K\). Geometrically speaking, solving the Galois resolvent of Bring's equation amounts to \emph{finding, for a given \(K\), the coordinates of one of the corresponding 120 points on Bring's curve.} We then know the other 119 points at the same time. It is clear that the problem is equivalent to that of solving Bring's equation completely.

\Head{\SecKey{1.5-s8}\HeadMark{1.5-h314}{§ 8. Bring’s Curve in Tetrahedral Coordinates}§ 8. Bring's Curve in Tetrahedral Coordinates.}
Adjoin \(\varepsilon\) and from the five forms \(\varphi_{\nu}(\omega_1, \omega_2)\) now construct four linearly independent forms \(z_1(\omega_1, \omega_2)\), \(\cdots\), \(z_4(\omega_1, \omega_2)\) by means of the expressions
\[\EqKey{en-eq-315-1}5z_k=\varphi_0+\varepsilon^{k}\varphi_1+\varepsilon^{2k}\varphi_2+\varepsilon^{3k}\varphi_3+\varepsilon^{4k}\varphi_4,\quad k=1, 2, 3, 4\tag{1}\]
modeled on Lagrange's solvents. In terms of these forms we can then express the \(\varphi_{\nu}\) in turn as follows:
\[\varphi_{\nu}=\varepsilon^{-\nu}z_1+\varepsilon^{-2\nu}z_2+\varepsilon^{-3\nu}z_3+\varepsilon^{-4\nu}z_4,\quad \nu=0, 1, 2, 3, 4.\tag{2}\]
From \Go{en-eq-305-2}{(2)} on \Go{en-f-FR2-117}{p. 117} we find as the power series for these forms \(z\)
\[\left\{\begin{aligned} z_1(\omega_1, \omega_2)&=-\left(\frac{2\pi}{\omega_2}\right)^{2}q^{\frac{4}{5}}(1-2q+\cdots), \\ z_2(\omega_1, \omega_2)&=+\left(\frac{2\pi}{\omega_2}\right)^{2}q^{\frac{3}{5}}(1-q+\cdots), \\ z_3(\omega_1, \omega_2)&=-\left(\frac{2\pi}{\omega_2}\right)^{2}q^{\frac{2}{5}}(1-2q+\cdots), \\ z_4(\omega_1, \omega_2)&=-\left(\frac{2\pi}{\omega_2}\right)^{2}q^{\frac{1}{5}}(1-q+\cdots) \end{aligned}\right.\tag{3}\]
with real coefficients throughout. The group \(\mathfrak{G}_{120}\) of permutations or, as the case may be, substitutions of the \(\varphi\) transforms into a group of 120 quaternary substitutions of the \(z_k\). We can generate it from the two substitutions corresponding to \(S\) and \(T\), of determinants 1 and \(-1\) respectively:
\[\EqKey{en-eq-315-4}z_1'=\varepsilon^{4}z_1,\quad z_2'=\varepsilon^{3}z_2,\quad z_3'=\varepsilon^{2}z_3,\quad z_4'=\varepsilon z_4\tag{4}\]
\[\EqKey{en-eq-315-5}\left\{\begin{aligned} \sqrt{5}z_1'&=-\frac{1+\sqrt{5}}{2}z_1-z_2+z_3+\frac{1-\sqrt{5}}{2}z_4, \\ \sqrt{5}z_2'&=-z_1+\frac{1-\sqrt{5}}{2}z_2-\frac{1+\sqrt{5}}{2}z_3+z_4, \\ \sqrt{5}z_3'&=z_1-\frac{1+\sqrt{5}}{2}z_2+\frac{1-\sqrt{5}}{2}z_3-z_4, \\ \sqrt{5}z_4'&=\frac{1-\sqrt{5}}{2}z_1+z_2-z_3-\frac{1+\sqrt{5}}{2}z_4. \end{aligned}\right.\tag{5}\]

\NFolio{FR2}{123}Now interpret the \(z\) as ``tetrahedral coordinates'' in space and express Bring's curve in them. Rewritten in terms of the \(z_k\), the power sums of the \(\varphi\) on the left of \Go{en-eq-312-10}{(10)} on \Go{en-f-FR2-121}{p. 121} give
\[\begin{aligned} \varphi_0^{2}+\varphi_1^{2}+\varphi_2^{2}+\cdots&=10(z_1z_4+z_2z_3), \\ \varphi_0^{3}+\varphi_1^{3}+\varphi_2^{3}+\cdots&=15(z_1^{2}z_3+z_3^{2}z_4+z_4^{2}z_2+z_2^{2}z_1). \end{aligned}\]
\emph{Accordingly the equations}
\[\EqKey{en-eq-316-6}z_1z_4+z_2z_3=0,\quad z_1^{2}z_3+z_3^{2}z_4+z_4^{2}z_2+z_2^{2}z_1=0\tag{6}\]
\emph{represent Bring's curve in tetrahedral coordinates.} The second equation gives the surface of degree three which \Sp{Clebsch} called the ``\emph{diagonal surface}''\Fn{For details cf. ``Ikos.,'' p. 166.}. Under the 120 quaternary substitutions the left side of the first equation of \Go{en-eq-316-6}{(6)} remains absolutely invariant. That of the second remains invariant only under the 60 substitutions of the normal divisor \(\mathfrak{G}_{60}\) and otherwise changes sign.

If we are to set up the problem of solving the Galois resolvent of Bring's equation by means of the \(z_k\), we must rewrite equations \Go{en-eq-313-11}{(11)} on \Go{en-f-FR2-121}{p. 121} in terms of the \(z_k\). Simplifying the results by means of the first equation of \Go{en-eq-316-6}{(6)}, we arrive at two expressions
\[\EqKey{en-eq-317-7}\left\{\begin{aligned} X(z_1, z_2, z_3, z_4)&=z_1^{3}z_2+z_2^{3}z_4+z_4^{3}z_3+z_3^{3}z_1+3z_1z_2z_3z_4, \\ \Phi(z_1, z_2, z_3, z_4)&=z_1^{5}+z_2^{5}+z_4^{5}+z_3^{5} \\ &\quad-10(z_1^{3}z_3z_4+z_2^{3}z_1z_3+z_4^{3}z_2z_1+z_3^{3}z_4z_2), \end{aligned}\right.\tag{7}\]
in terms of which the forms \(h\) can be written as follows:
\[\EqKey{en-eq-317-8}-h_1h_4=\Phi(z_1, z_2, z_3, z_4),\quad h_4=X(z_1, z_2, z_3, z_4).\tag{8}\]
It is far more laborious to rewrite equation \Go{en-eq-306-6}{(6)} on \Go{en-f-FR2-119}{p. 119} for the product of the differences \(P_{\varphi}\) in terms of the \(z_k\). Here we arrive at the expression of degree ten
\[\EqKey{en-eq-317-9}\left\{\begin{aligned} \Psi(z_1, z_2, z_3, z_4)&=\sum_{k}\left(\frac{k}{5}\right)(z_k^{10}-11z_k^{5}z_{2k}^{5}-126z_k^{5}z_{4k}^{5} \\ &\quad+25z_k^{8}z_{3k}z_{4k}-50z_k^{7}z_{2k}^{2}z_{4k}-75z_k^{6}z_{3k}^{2}z_{4k}^{2}-150z_k^{4}z_{3k}^{3}z_{4k}^{3}), \end{aligned}\right.\tag{9}\]
where \(k\) runs through the numbers 1, 2, 3, 4 and \(\left(\frac{k}{5}\right)\) is the Legendre symbol. To \Go{en-eq-317-8}{(8)} we can then add the equation
\[h_2h_4^{2}=\Psi(z_1, z_2, z_3, z_4).\tag{10}\]
On the strength of \Go{en-eq-278-10}{(10)} on \Go{en-f-FR2-105}{p. 105} we have the theorem: \emph{The function \(K\) can be expressed as a rational function on Bring's curve in the form}
\[\EqKey{en-eq-317-11}K:(K-1):1=\Phi^{4}:\Psi^{2}:256X^{5}.\tag{11}\]
\NFolio{FR2}{124}Thus to solve the Galois resolvent of Bring's equation we have to find, for a given value \(K\), the corresponding 120 systems of values of the ratios of \(z_1\), \(z_2\), \(z_3\), \(z_4\) by solving equations \Go{en-eq-316-6}{(6)} and \Go{en-eq-317-11}{(11)}.

\Head{\SecKey{1.5-s9}\HeadMark{1.5-h318}{§ 9. Parametric Representation of Bring’s Curve}§ 9. Parametric Representation of Bring's Curve.}
The surface of degree two given by the equation
\[\EqKey{en-eq-319-1}z_1z_4+z_2z_3=0\tag{1}\]
carries two families of straight lines. One we can represent by means of a parameter \(\lambda\) by
\[z_1+\lambda z_2=0,\quad z_3-\lambda z_4=0\tag{2}\]
while we can give the other with the parameter \(\mu\) by
\[z_1-\mu z_3=0,\quad z_2+\mu z_4=0.\tag{3}\]
Through each point of the surface there passes one line of the first family and one of the second\Fn{Notice that we use the language of geometry here in a figurative sense, since both the \(z\) and the parameters \(\lambda\), \(\mu\) are arbitrary complex quantities.}. Thus to each point of the surface \Go{en-eq-319-1}{(1)} there belongs a definite pair of values \(\lambda\), \(\mu\), so that we can use the two parameters \(\lambda\), \(\mu\) as ``coordinates'' for the points of the surface \Go{en-eq-319-1}{(1)}. We will accordingly be able to represent Bring's curve too, which lies on the surface \Go{en-eq-319-1}{(1)}, by means of the parameters \(\lambda\), \(\mu\).

Let us first find how the parameters \(\lambda\), \(\mu\) behave under the 120 collineations of space of our group \(\mathfrak{G}_{120}\). Put
\[\EqKey{en-eq-320-4}\lambda=-\frac{z_1}{z_2}=\frac{z_3}{z_4},\quad \mu=\frac{z_1}{z_3}=-\frac{z_2}{z_4}\tag{4}\]
and notice first that under the collineation \Go{en-eq-315-4}{(4)} on \Go{en-f-FR2-122}{p. 122} each of the two families of lines goes over into itself. The parameters undergo the substitution
\[\EqKey{en-eq-320-5}\lambda'=\varepsilon\lambda,\quad \mu'=\varepsilon^{2}\mu.\tag{5}\]
The collineation \Go{en-eq-315-5}{(5)} on \Go{en-f-FR2-122}{p. 122}, however, interchanges the two families. For instance, the line of the first family given by \(z_1=0\), \(z_3=0\) goes over into the line given by
\[\frac{z_1'}{z_3'}=-\frac{z_2'}{z_4'}=\frac{-1+\sqrt{5}}{2}\]
\NFolio{FR2}{125}which belongs to the second family. After a short calculation we find from \Go{en-eq-315-5}{(5)} on \Go{en-f-FR2-122}{p. 122} that to this collineation correspond the substitutions
\[\EqKey{en-eq-320-6}\lambda'=\frac{+\frac{\varepsilon-\varepsilon^{4}}{\sqrt{5}}\mu-\frac{\varepsilon^{2}-\varepsilon^{3}}{\sqrt{5}}}{-\frac{\varepsilon^{2}-\varepsilon^{3}}{\sqrt{5}}\mu-\frac{\varepsilon-\varepsilon^{4}}{\sqrt{5}}},\quad \mu'=\frac{-\frac{\varepsilon-\varepsilon^{4}}{\sqrt{5}}\lambda+\frac{\varepsilon^{2}-\varepsilon^{3}}{\sqrt{5}}}{+\frac{\varepsilon^{2}-\varepsilon^{3}}{\sqrt{5}}\lambda+\frac{\varepsilon-\varepsilon^{4}}{\sqrt{5}}}\tag{6}\]
of determinant 1. \emph{From the substitutions \Go{en-eq-320-5}{(5)} and \Go{en-eq-320-6}{(6)} we generate a group \(\mathfrak{G}_{120}\) of order 120 of pairs of substitutions giving a new representation of our earlier group \(\mathfrak{G}_{120}\).}

To the ``odd'' permutation \((\sigma_1,\penalty300  \sigma_2,\penalty300  \sigma_4,\penalty300  \sigma_3)\) of the \(\sigma\) there corresponds as substitution of the forms \(\varphi\)
\[\varphi_0'=-\varphi_0,\quad \varphi_1'=-\varphi_2,\quad \varphi_2'=-\varphi_4,\quad \varphi_4'=-\varphi_3,\quad \varphi_3'=-\varphi_1\]
and this gives by \Go{en-eq-315-1}{(1)} on \Go{en-f-FR2-122}{p. 122} as substitution of the \(z_k\)
\[z_1'=-z_3,\quad z_3'=-z_4,\quad z_4'=-z_2,\quad z_2'=-z_1\]
and thus as the corresponding substitution of the parameters
\[\EqKey{en-eq-321-7}\lambda'=-\frac{1}{\mu},\quad \mu'=\lambda.\tag{7}\]
Composing the substitutions \Go{en-eq-321-7}{(7)} and \Go{en-eq-320-6}{(6)} in this order leads to the substitution
\[\EqKey{en-eq-321-8}\lambda'=\frac{\frac{\varepsilon-\varepsilon^{4}}{\sqrt{5}}\lambda-\frac{\varepsilon^{2}-\varepsilon^{3}}{\sqrt{5}}}{-\frac{\varepsilon^{2}-\varepsilon^{3}}{\sqrt{5}}\lambda-\frac{\varepsilon-\varepsilon^{4}}{\sqrt{5}}},\quad \mu'=\frac{-\frac{\varepsilon^{2}-\varepsilon^{3}}{\sqrt{5}}\mu+\frac{\varepsilon^{4}-\varepsilon}{\sqrt{5}}}{+\frac{\varepsilon^{4}-\varepsilon}{\sqrt{5}}\mu+\frac{\varepsilon^{2}-\varepsilon^{3}}{\sqrt{5}}}.\tag{8}\]
\emph{In \Go{en-eq-320-5}{(5)} and \Go{en-eq-321-8}{(8)} we have recovered for \(\lambda\) the generating substitutions \(S\) and \(T\) of the inhomogeneous icosahedral group \(\mathfrak{G}_{60}\)} [cf. \Go{en-eq-115-1}{(1)} on \Go{en-f-FR2-42}{p. 42}], \emph{while the substitutions of \(\mu\) arise from those of \(\lambda\) by replacing \(\varepsilon\) by \(\varepsilon^{2}\)}\Fn{In the process \(\sqrt{5}\) changes sign in accordance with equation \Go{en-eq-111-13}{(13)} on \Go{en-f-FR2-41}{p. 41}.}. From this representation of the normal divisor \(\mathfrak{G}_{60}\) we then get \(\mathfrak{G}_{120}\) by adjoining the substitution \Go{en-eq-321-7}{(7)} of period 4.

To represent Bring's curve we will do well to use in place of \(\lambda\), \(\mu\) homogeneous variables \(\lambda_1\), \(\lambda_2\) and \(\mu_1\), \(\mu_2\), putting \(\lambda=\frac{\lambda_1}{\lambda_2}\) and \(\mu=\frac{\mu_1}{\mu_2}\). We satisfy equations \Go{en-eq-320-4}{(4)} by prescribing
\[\EqKey{en-eq-322-9}z_1=\lambda_1\mu_1,\quad z_2=-\lambda_2\mu_1,\quad z_3=\lambda_1\mu_2,\quad z_4=\lambda_2\mu_2\tag{9}\]
\NFolio{FR2}{126}But in place of \Go{en-eq-320-5}{(5)} and \Go{en-eq-320-6}{(6)} we now have the homogeneous unimodular substitutions
\[\EqKey{en-eq-322-10}\lambda_1'=\varepsilon^{3}\lambda_1,\quad \lambda_2'=\varepsilon^{2}\lambda_2,\quad \mu_1'=\varepsilon\mu_1,\quad \mu_2'=\varepsilon^{4}\mu_2.\tag{10}\]
\[\EqKey{en-eq-322-11}\left\{\begin{aligned} \sqrt{5}\lambda_1'&=+(\varepsilon-\varepsilon^{4})\mu_1-(\varepsilon^{2}-\varepsilon^{3})\mu_2, & \sqrt{5}\mu_1'&=+(\varepsilon-\varepsilon^{4})\lambda_1-(\varepsilon^{2}-\varepsilon^{3})\lambda_2, \\ \sqrt{5}\lambda_2'&=-(\varepsilon^{2}-\varepsilon^{3})\mu_1-(\varepsilon-\varepsilon^{4})\mu_2, & \sqrt{5}\mu_2'&=-(\varepsilon^{2}-\varepsilon^{3})\lambda_1-(\varepsilon-\varepsilon^{4})\lambda_2. \end{aligned}\right.\tag{11}\]

To represent Bring's curve we need now only use equations \Go{en-eq-322-9}{(9)} to rewrite the second equation of \Go{en-eq-316-6}{(6)} on \Go{en-f-FR2-123}{p. 123} in terms of \(\lambda\), \(\mu\). \emph{For the parametric representation of Bring's curve we find}
\[\EqKey{en-eq-323-12}\lambda_1^{3}\mu_1^{2}\mu_2+\lambda_1^{2}\lambda_2\mu_2^{3}-\lambda_2^{3}\mu_1\mu_2^{2}+\lambda_1\lambda_2^{2}\mu_1^{3}=0.\tag{12}\]
The expression of degree six on the left of this equation remains unchanged when we apply \Go{en-eq-322-10}{(10)}, whereas under the substitution \Go{en-eq-322-11}{(11)} it changes sign. It is therefore invariant under the icosahedral group \(\mathfrak{G}_{60}\) contained in \(\mathfrak{G}_{120}\) as a normal divisor.

If on the right sides of equations \Go{en-eq-317-7}{(7)} on \Go{en-f-FR2-123}{p. 123} we substitute for the \(z\) their expressions \Go{en-eq-322-9}{(9)} in \(\lambda\), \(\mu\), we arrive at the following two expressions of degrees eight and ten in \(\lambda\), \(\mu\), which we will again denote simply by \(X(\lambda, \mu)\) and \(\Phi(\lambda, \mu)\):
\[\EqKey{en-eq-324-13}X(\lambda, \mu)=\lambda_1^{4}\mu_1\mu_2^{3}-\lambda_2^{4}\mu_1^{3}\mu_2-\lambda_1^{3}\lambda_2\mu_1^{4}+\lambda_1\lambda_2^{3}\mu_2^{4}-3\lambda_1^{2}\lambda_2^{2}\mu_1^{2}\mu_2^{2}\tag{13}\]
\[\EqKey{en-eq-324-14}\left\{\begin{gathered} \Phi(\lambda, \mu)=\lambda_1^{5}\mu_1^{5}+\lambda_1^{5}\mu_2^{5}-\lambda_2^{5}\mu_1^{5}+\lambda_2^{5}\mu_2^{5} \\ -10\lambda_1\lambda_2\mu_1\mu_2(\lambda_1^{3}\mu_1^{2}\mu_2-\lambda_2^{3}\mu_1\mu_2^{2}-\lambda_1^{2}\lambda_2\mu_2^{3}-\lambda_1\lambda_2^{2}\mu_1^{3}). \end{gathered}\right.\tag{14}\]
In the same way equation \Go{en-eq-317-9}{(9)} on \Go{en-f-FR2-123}{p. 123} takes the form
\[\left\{\begin{aligned} \Psi(\lambda, \mu)&=(\lambda_1^{10}+11\lambda_1^{5}\lambda_2^{5}-\lambda_2^{10})(\mu_1^{10}+11\mu_1^{5}\mu_2^{5}-\mu_2^{10}) \\ &-625\lambda_1^{5}\lambda_2^{5}\mu_1^{5}\mu_2^{5}+25[(\lambda_1^{9}\lambda_2+3\lambda_1^{4}\lambda_2^{6})(\mu_1^{8}\mu_2^{2}-2\mu_1^{3}\mu_2^{7}) \\ &-(\lambda_1\lambda_2^{9}-3\lambda_1^{6}\lambda_2^{4})(\mu_1^{2}\mu_2^{8}+2\mu_1^{7}\mu_2^{3}) \\ &+(\lambda_1^{8}\lambda_2^{2}-2\lambda_1^{3}\lambda_2^{7})(\mu_1\mu_2^{9}-3\mu_1^{6}\mu_2^{4}) \\ &-(\lambda_1^{2}\lambda_2^{8}+2\lambda_1^{7}\lambda_2^{3})(\mu_1^{9}\mu_2+3\mu_1^{4}\mu_2^{6})]. \end{aligned}\right.\tag{15}\]
In terms of these expressions we have for \(h_1\), \(h_2\), \(h_4\)
\[-h_1h_4=\Phi(\lambda, \mu),\quad h_2h_4^{2}=\Psi(\lambda, \mu),\quad h_4=X(\lambda, \mu).\tag{16}\]
But the expression for the function \(K\) as a rational function on Bring's curve, now given by equation \Go{en-eq-323-12}{(12)}, is again
\[K:(K-1):1=\Phi(\lambda, \mu)^{4}:\Psi(\lambda, \mu)^{2}:256X(\lambda, \mu)^{5}.\tag{17}\]
To this we can add a new formulation of the problem of solving the Galois resolvent of Bring's equation\Fn{For the theory of invariants of the group \(\mathfrak{G}_{120}\) of linear substitutions generated by \Go{en-eq-320-5}{(5)} and \Go{en-eq-320-6}{(6)} cf. \Sp{Gordan}'s paper ``Über die Auflösung der Gleichungen vom fünften Grade,''\Qm{15} Math. Ann., vol. 13 (1878), and the information \Sp{Klein} gives in ``Ges. Abh.'' II, 380.}\Qt{15}{``On the solution of equations of the fifth degree''}.

\NFolio{FR2}{127}\Head{\SecKey{1.5-s10}\HeadMark{1.5-h325}{§ 10. Resolvent of the Sixth Degree of Bring’s Equation}§ 10. Resolvent of the Sixth Degree of Bring's Equation.}
The group \(\mathfrak{G}_{120}\) contains six conjugate divisors \(\mathfrak{G}_{5}\), each of which has as its normalizer a divisor \(\mathfrak{G}_{20}\) of order 20. If we go back to the original definition of \(\mathfrak{G}_{120}\) as \(\mathfrak{G}^{(\zeta)}\) reduced \(\mkern-8mu\mon{5}\), one of the cyclic groups \(\mathfrak{G}_{5}\), for example, is generated by the substitution \(\begin{pmatrix} 1, & \sqrt{2} \\ 0, & 1 \end{pmatrix}\). The corresponding divisor \(\mathfrak{G}_{20}\) consists of all substitutions satisfying the congruence \(\gamma\equiv 0 \pmod{5}\). The same congruence \(\gamma\equiv 0 \pmod{5}\) then defines the congruence group of level five corresponding to the group \(\mathfrak{G}_{20}\), giving a divisor \(\mathfrak{G}_{(6)}\) of index 6 within \(\mathfrak{G}^{(\zeta)}\).

To get a \textbf{DB} of this congruence group \(\mathfrak{G}_{(6)}\) we go back to the congruence group of level five of index 24 denoted on \Go{en-f-FR2-109}{p. 109} by \(\mathfrak{G}_{(24)}\), whose substitutions are congruent \(\mkern-8mu\mon{5}\) to \(\begin{pmatrix} 1, & \sqrt{2} \\ 0, & 1 \end{pmatrix}\) and the powers of this substitution. Adjoining the reflection \(\zeta'=-\overline{\zeta}\) in the imaginary \(\zeta\)-axis led to the group denoted there by \(\overline{\mathfrak{G}}_{(24)}\), whose \textbf{DB} is shown in \Go{en-fig-FR2_111.14}{Fig. 14} on \Go{en-f-FR2-111}{p. 111}. We have here an octagon whose eight boundary circles were all circles of symmetry of reflections in \(\overline{\mathfrak{G}}_{(24)}\). Now the center of this octagon is the pole \(\zeta=\frac{3+i}{5\sqrt{2}}\), surrounded by eight circular-arc triangles, of the substitution of period 4
\[\EqKey{en-eq-327-1}\zeta'=\frac{\sqrt{2}\zeta-1}{5\zeta-2\sqrt{2}}\tag{1}\]
This substitution, which belongs to \(\mathfrak{G}_{(6)}\), and its powers transform the octagon into itself. Adjoining the substitution \Go{en-eq-327-1}{(1)} to \(\overline{\mathfrak{G}}_{(24)}\) gives the group \(\overline{\mathfrak{G}}_{(6)}\) extended by the reflection \(\zeta'=-\overline{\zeta}\), whose \textbf{DB} is shown in \Go{en-fig-FR2_127.16}{Fig. 16}. The two sides of this pentagon connected by an arrow are equivalent by virtue of the substitution \Go{en-eq-327-1}{(1)}, while the three other sides are circles of symmetry of reflections in \(\overline{\mathfrak{G}}_{(6)}\). If we now join to this \textbf{DB} its mirror image in the imaginary \(\zeta\)-axis we arrive at the \textbf{DB} of our congruence group \(\mathfrak{G}_{(6)}\) shown in \Go{en-fig-FR2_128.17}{Fig. 17} (\Go{en-f-FR2-128}{p. 128}).

\Figs{\OneFig{FR2_127.16}{16}}
From the pairing of the boundary curves of this \textbf{DB} we see that the function \(K\) maps it onto a six-sheeted Riemann surface \(\mathbf{F}_{6}\) over the \(K\)-plane with the following branching: \NFolio{FR2}{128}At \(K=0\) we have a four-sheeted branch point corresponding to the vertices \(\frac{\pm 1+i}{\sqrt{2}}\), \(\frac{\pm 5+i}{13\sqrt{2}}\) of the region, while the two remaining sheets at \(K=0\), corresponding to the vertices \(\frac{\pm 3+i}{5\sqrt{2}}\), run separately. At \(K=1\) we have three two-sheeted branch points. At \(K=\infty\) we find a five-sheeted branch point corresponding to the cusp \(\zeta=0\), while the last sheet at \(K=\infty\), corresponding to the cusp \(\zeta=i\infty\), runs separately. There are no other branch points.

\Figs{\OneFig{FR2_128.17}{17}}
That this Riemann surface \(\mathbf{F}_{6}\) has genus \(p=0\) is clear already from the pairing of the boundary curves in \Go{en-fig-FR2_128.17}{Fig. 17}. If, then, we choose a suitable univalent function \(\tau\) of the surface and express \(K\) as a rational function of degree six in \(\tau\), this expression, taken as an equation of the sixth degree for \(\tau\) given \(K\), will give \emph{a resolvent of the sixth degree of Bring's equation}. We choose \(\tau\) by prescribing the values of \(\tau\) at any three points of the \textbf{DB}. For this purpose let us stipulate that
\[\tau(0)=\infty,\quad \tau(i\infty)=0,\quad \tau\left(\frac{\pm 1+i}{\sqrt{2}}\right)=\tau\left(\frac{\pm 5+i}{13\sqrt{2}}\right)=-1\tag{2}\]
that is, \(\tau\) is itself to become infinite at the five-sheeted branch point at \(K=\infty\), to vanish on the sheet that runs separately at \(K=\infty\) and to have the value \(-1\) at the four-sheeted branch point at \(K=0\).

From these data and the branching of the surface \(\mathbf{F}_{6}\) we have just described we read off the two following forms for \(K\) as a rational function of degree six in \(\tau\):
\[\EqKey{en-eq-332-3}K=\frac{(\tau^{2}+a\tau+b)(\tau+1)^{4}}{c\tau},\quad K-1=\frac{(\tau^{3}+\alpha\tau^{2}+\beta\tau+\gamma)^{2}}{c\tau}\tag{3}\]
where \(a\), \(b\), \(c\), \(\alpha\), \(\beta\), \(\gamma\) are constants still to be determined. Equate the expressions for the derivative of \(K\) with respect to \(\tau\) that follow from these two equations. A short calculation then gives us the following identity in \(\tau\):
\[\EqKey{en-eq-332-4}\left\{\begin{gathered} (\tau+1)^{3}(5\tau^{3}+(4a+1)\tau^{2}+3b\tau-b) \\ =(\tau^{3}+\alpha\tau^{2}+\beta\tau+\gamma)(5\tau^{3}+3\alpha\tau^{2}+\beta\tau-\gamma). \end{gathered}\right.\tag{4}\]
\NFolio{FR2}{129}Now by \Go{en-eq-332-3}{(3)} the first factor on the right is coprime to \((\tau+1)^{3}\). Thus the identity \Go{en-eq-332-4}{(4)} splits into the two equations
\[\begin{gathered} 5\tau^{3}+3\alpha\tau^{2}+\beta\tau-\gamma=5(\tau+1)^{3}, \\ 5\tau^{3}+(4a+1)\tau^{2}+3b\tau-b=5(\tau^{3}+\alpha\tau^{2}+\beta\tau+\gamma). \end{gathered}\]
Hence \(\alpha=5\), \(\beta=15\), \(\gamma=-5\), and substituting these values in the second equation further gives \(a=6\), \(b=25\). Finally substitute the corresponding values \(\tau=-1\), \(K=0\) in the second equation of \Go{en-eq-332-3}{(3)} and we have
\[c=(\gamma-\beta+\alpha-1)^{2}=256.\]
This gives us the following result: \emph{The resolvent of the sixth degree of Bring's equation we set out to find has, as an equation with unknown \(\tau\) and parameter \(K\), the form}
\[\EqKey{en-eq-332-5}\begin{aligned} K:(K-1):1&=(\tau^{2}+6\tau+25)(\tau+1)^{4} \\ &:(\tau^{3}+5\tau^{2}+15\tau-5)^{2} \\ &:256\tau. \end{aligned}\tag{5}\]
At the two vertices \(\zeta=\frac{\pm 3+i}{5\sqrt{2}}\) of the \textbf{DB} we have \(K=0\). The two corresponding values \(\tau\) are the roots of \((\tau^{2}+6\tau+25)\):
\[\tau\left(\frac{\pm 3+i}{5\sqrt{2}}\right)=-3\pm 4i.\tag{6}\]

\Head{\SecKey{1.5-s11}\HeadMark{1.5-h333}{§ 11. Relation of the Resolvent of the Sixth Degree to Bring’s Curve}§ 11. Relation of the Resolvent of the Sixth Degree to Bring's Curve.}
When we use the quaternary substitutions of the \(z_k\), the divisor \(\mathfrak{G}_{20}\) defined by \(\gamma\equiv 0 \pmod{5}\) is represented by the 20 substitutions that transform the coordinate tetrahedron into itself. Written in terms of the parameters \(\lambda\) and \(\mu\), the group \(\mathfrak{G}_{20}\) is generated by the two substitutions \Go{en-eq-320-5}{(5)} and \Go{en-eq-321-7}{(7)} on \Go{en-f-FR2-124}{p. 124} ff., which in homogeneous notation take the form
\[\EqKey{en-eq-334-1}\left\{\begin{aligned} \lambda_1'&=\varepsilon^{3}\lambda_1, & \lambda_2'&=\varepsilon^{2}\lambda_2, & \mu_1'&=\varepsilon\mu_1, & \mu_2'&=\varepsilon^{4}\mu_2, \\ \lambda_1'&=\mu_1, & \lambda_2'&=\mu_2, & \mu_1'&=\lambda_2, & \mu_2'&=-\lambda_1. \end{aligned}\right.\tag{1}\]
We see from \Go{en-eq-316-6}{(6)} on \Go{en-f-FR2-123}{p. 123} that the only points Bring's curve has in common with the coordinate planes \(z_k=0\) are the four vertices of the tetrahedron. Let us give the particular solution \(\tau\) of the resolvent of the sixth degree belonging to the divisor \(\mathfrak{G}_{20}\) we have picked out the name \(\tau_{\infty}\) and the five others the names \(\tau_0\), \(\tau_1\), \(\cdots\), \(\tau_4\). Let the substitution \(\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix}\) take \(\tau_{\infty}\) into \(\tau_0\) and let \(\begin{pmatrix} 1, & k\sqrt{2} \\ 0, & 1 \end{pmatrix}\) take this root in turn into \(\tau_k\). The 20 zeros of the function \(\tau_{\infty}\) coincide five at a time at four places of Bring's curve, which are simply \NFolio{FR2}{130}the four vertices of the \(z\)-tetrahedron. These are the four places arising from the cusps
\[\zeta=i\infty,\quad \frac{\sqrt{2}}{5},\quad \frac{3}{5\sqrt{2}},\quad \frac{2\sqrt{2}}{5}\]
of the \textbf{DB} of \Go{en-fig-FR2_111.14}{Fig. 14} on \Go{en-f-FR2-111}{p. 111}.

From what we have said we can easily deduce the expression for \(\tau_{\infty}\) as a rational function on Bring's curve. The form
\[\psi_{\infty}=-5\lambda_1\lambda_2\mu_1\mu_2\tag{2}\]
reproduces itself under the substitutions \Go{en-eq-334-1}{(1)} apart from the sign. The square of this form
\[\psi_{\infty}^{2}=25\lambda_1^{2}\lambda_2^{2}\mu_1^{2}\mu_2^{2}=-25z_1z_2z_3z_4\tag{3}\]
set equal to 0 gives in \(z_k\)-space the four planes of the coordinate tetrahedron, which cut Bring's curve at the four vertices of the tetrahedron. Divide \(\psi_{\infty}^{2}\) by the biquadratic form \(X\) given in \Go{en-eq-317-7}{(7)} on \Go{en-f-FR2-123}{p. 123}, whose 24 zeros on Bring's curve are the points with \(K=\infty\). We get a function belonging to the group \(\mathfrak{G}_{20}\) and hence to the domain of discontinuity of \Go{en-fig-FR2_128.17}{Fig. 17} that can vanish or become infinite only at the two cusps \(\zeta=i\infty\) and \(\zeta=0\) of the \textbf{DB}. The first terms of the power series for \(\psi_{\infty}^{2}\) and \(X\) are
\[\psi_{\infty}^{2}=25\left(\frac{2\pi}{\omega_2}\right)^{8}q^{2}+\cdots,\quad X=\left(\frac{2\pi}{\omega_2}\right)^{8}q+\cdots\]
so that the ratio of these two forms has first term \(25q\) and hence a simple zero at the cusp \(\zeta=i\infty\) of the \textbf{DB}. It follows that at the cusp \(\zeta=0\) there is a pole of the first order. Thus apart from a constant factor the ratio equals the function \(\tau\). But this factor itself equals 1, for we readily read off from the resolvent \Go{en-eq-332-5}{(5)} for \(\lim\tau=0\) that the series expansion of \(\tau\) likewise begins with \(25q\).

To construct the forms conjugate to \(\psi_{\infty}\) we apply first the second substitution \Go{en-eq-334-1}{(1)} and then the substitution \Go{en-eq-322-11}{(11)} on \Go{en-f-FR2-126}{p. 126}. Let this give the form \(\psi_0\), from which repeated application of the first substitution \Go{en-eq-334-1}{(1)} then leads to the forms \(\psi_1\), \(\psi_2\), \(\psi_3\), \(\psi_4\). \emph{The six conjugate forms \(\psi\) are given by}
\[\left\{\begin{gathered} \psi_{\infty}(\lambda, \mu)=-5\lambda_1\lambda_2\mu_1\mu_2, \\ \psi_k=(\varepsilon^{k}\lambda_1^{2}+\lambda_1\lambda_2-\varepsilon^{4k}\lambda_2^{2})(\varepsilon^{2k}\mu_1^{2}+\mu_1\mu_2-\varepsilon^{3k}\mu_2^{2}),\quad k=0, 1, \cdots, 4, \end{gathered}\right.\tag{4}\]
\emph{and in terms of them the roots of the resolvent} \Go{en-eq-332-5}{(5)} on \Go{en-f-FR2-129}{p. 129} \emph{can be written as follows:}
\[\tau_{\infty}=\frac{\psi_{\infty}(\lambda, \mu)^{2}}{X(\lambda, \mu)},\quad \tau_k=\frac{\psi_k(\lambda, \mu)^{2}}{X(\lambda, \mu)},\quad k=0, 1, \cdots, 4.\tag{5}\]
This gives the roots of the resolvent as rational functions on Bring's curve represented by \Go{en-eq-323-12}{(12)} on \Go{en-f-FR2-126}{p. 126}.

\NFolio{FR2}{131}Multiplying the resolvent of the sixth degree by \(h_4^{6}\) gives
\[h_4^{6}(\tau^{3}+5\tau^{2}+15\tau-5)^{2}=256(K-1)h_4^{6}\tau=h_2^{2}h_4^{5}\tau.\]
If here, in accordance with the last equations, we substitute \(\psi^{2}\) for \(h_4\tau=X\tau\) and take the square root, we get
\[\psi^{6}+5h_4\psi^{4}+15h_4^{2}\psi^{2}-5h_4^{3}=\pm h_2h_4^{2}\psi.\]
To determine the sign, substitute
\[\begin{gathered} \psi=-5z_1z_4=-5\left(\frac{2\pi}{\omega_2}\right)^{4}(q-3q^{2}+\cdots), \\ h_2=\left(\frac{2\pi}{\omega_2}\right)^{4}(1-80q+\cdots),\quad h_4=\left(\frac{2\pi}{\omega_2}\right)^{8}(q-8q^{2}+\cdots) \end{gathered}\]
after which we must have an identity in \(q\). We find that the upper sign holds: \emph{The six conjugate forms \(\psi\) satisfy the equation of the sixth degree}
\[\EqKey{en-eq-337-6}\psi^{6}+5h_4\psi^{4}+15h_4^{2}\psi^{2}-h_2h_4^{2}\psi-5h_4^{3}=0.\tag{6}\]

If we base our representation of the splitting field of Bring's equation \Go{en-eq-300-9}{(9)} on \Go{en-f-FR2-115}{p. 115} directly on the roots of this equation, we find from \Go{en-eq-315-1}{(1)} on \Go{en-f-FR2-122}{p. 122}
\[\begin{gathered} -5\psi_{\infty}=25z_1z_4 \\ =\sum_{\nu}\varphi_{\nu}^{2}-\frac{1-\sqrt{5}}{2}\sum_{\nu}\varphi_{\nu}\varphi_{\nu+1}-\frac{1+\sqrt{5}}{2}\sum_{\nu}\varphi_{\nu}\varphi_{\nu+2}, \end{gathered}\]
where \(\nu\) is to run through the values 0, 1, 2, 3, 4 and the subscripts of the \(\varphi\) are to be reduced \(\mkern-8mu\mon{5}\) if necessary. Now on the right of the last equation the first sum vanishes and the third is the negative of the second, so that we get as the \emph{expression for \(\psi_{\infty}\) in terms of the roots of Bring's equation} \Go{en-eq-300-9}{(9)} on \Go{en-f-FR2-115}{p. 115}
\[\EqKey{en-eq-338-7}-\sqrt{5}\psi_{\infty}=\varphi_0\varphi_1+\varphi_1\varphi_2+\varphi_2\varphi_3+\varphi_3\varphi_4+\varphi_4\varphi_0.\tag{7}\]
Since we know how the \(\varphi\) behave under the generating substitutions of \(\mathfrak{G}_{120}\), we easily get corresponding expressions for the other roots of the resolvent \Go{en-eq-337-6}{(6)} in the \(\psi\).

By the equations on \Go{en-f-FR2-115}{p. 115} ff. we can also readily deduce from \Go{en-eq-338-7}{(7)} the \emph{expression for the root \(\tau_{\infty}\) of the resolvent of the sixth degree} \Go{en-eq-332-5}{(5)} on \Go{en-f-FR2-129}{p. 129} \emph{as a function belonging to the splitting field of the equation of the fifth degree} \Go{en-eq-299-5}{(5)} on \Go{en-f-FR2-115}{p. 115}, \emph{as follows:}
\[1280K\tau_{\infty}=\left(\sum_{\nu}\sigma_{\nu}\sigma_{\nu+1}\sigma_{\nu+2}\right)^{2}.\]
Since the intersection of the six conjugate divisors \(\mathfrak{G}_{20}\) is \(\mathfrak{G}_{1}\), the Galois group of the resolvent \Go{en-eq-332-5}{(5)} on \Go{en-f-FR2-129}{p. 129} is isomorphic to \(\mathfrak{G}_{120}\). It is at the same time the monodromy group of this equation.

\NFolio{FR2}{132}\Head{\SecKey{1.5-s12}\HeadMark{1.5-h340}{§ 12. Relation of Bring’s Equation to the Resolvent of the Fifth Degree of the Icosahedral Equation}§ 12. Relation of Bring's Equation to the Resolvent of the Fifth Degree of the Icosahedral Equation.}
To establish the relation of Bring's equation to the resolvent of the fifth degree of the icosahedral equation, let us start from equation \Go{en-eq-299-5}{(5)} on \Go{en-f-FR2-115}{p. 115} and take \(\sigma\) to mean the univalent function defined there for the \textbf{DB} of \Go{en-fig-FR2_114.15}{Fig. 15}. Rewrite the corresponding group \(\mathfrak{G}_{(5)}\) in terms of \(\omega\) by means of the transformation \(\omega=\zeta\sqrt{2}\). It is then commensurable with the modular group. More precisely, the intersection is a divisor \(\mathfrak{G}_{(10)}^{(\zeta)}\) of index 10 in \(\mathfrak{G}^{(\zeta)}\), contained in \(\mathfrak{G}_{(5)}\) as a divisor of index 2. \Go{en-fig-FR2_132.18}{Fig. 18} shows the \textbf{DB} of this group \(\mathfrak{G}_{(10)}^{(\zeta)}\), which the reader will easily understand from \Go{en-fig-FR2_114.15}{Fig. 15} on \Go{en-f-FR2-114}{p. 114}. The boundary curves of this \textbf{DB} are connected by the substitutions \(T_1\), \(T_2\), \(T_3\), \(T_4\) given in \Go{en-eq-296-2}{(2)} on \Go{en-f-FR2-113}{p. 113} and the substitution \(\zeta'=\zeta+5\sqrt{2}\), which we may call \(T_5\). The three substitutions indicated in \Go{en-fig-FR2_132.18}{Fig. 18} that take the lower boundary curves into one another are then simply
\[V_1=T_1\cdot T_2,\quad V_2=T_3\cdot T_1,\quad V_3=T_4\cdot T_5^{-1}\cdot T_4.\tag{1}\]
On passing to \(\omega\) these give the substitutions
\[V_1=\begin{pmatrix} 1, & 2 \\ 1, & 3 \end{pmatrix},\quad V_2=\begin{pmatrix} 3, & 2 \\ 1, & 1 \end{pmatrix},\quad V_3=\begin{pmatrix} 5, & 24 \\ 1, & 5 \end{pmatrix}\tag{2}\]
to which we must still add for the two straight lines of the \textbf{DB} the substitution \(T_5=\begin{pmatrix} 1, & 10 \\ 0, & 1 \end{pmatrix}\) rewritten in terms of \(\omega\). All four substitutions belong to the modular group, so that here we have indeed the intersection of \(\mathfrak{G}_{(5)}\) with the modular group \(\mathfrak{G}^{(\omega)}\).

\Figs{\OneFig{FR2_132.18}{18}}
We see immediately from the pairing of the boundary curves that \(\sigma\) maps the \textbf{DB} of \Go{en-fig-FR2_132.18}{Fig. 18} onto a two-sheeted surface \emph{of genus \(p=1\)} over the \(\sigma\)-plane. We see at once too that the four branch points of this surface arise from the three poles of the substitutions \(T_1\), \(T_2\), \(T_3\) and the two vertices \(\omega=\pm 5+i\) equivalent with respect to \(\mathfrak{G}_{(5)}\). Thus by \Go{en-eq-299-5}{(5)} on \Go{en-f-FR2-115}{p. 115} they lie at the three zeros of the polynomial \((\sigma^{3}+3\sigma^{2}+8\sigma+16)\) and at \(\sigma=5\). By familiar theorems we can record the result at once: \emph{To} \NFolio{FR2}{133}\emph{express the functions of the group \(\mathfrak{G}_{(10)}\) we must adjoin to \(\sigma\) the following square root:}
\[\EqKey{en-eq-343-3}\sqrt{(\sigma-5)(\sigma^{3}+3\sigma^{2}+8\sigma+16)}.\tag{3}\]

As a divisor of the modular group \(\mathfrak{G}^{(\omega)}\) the group \(\mathfrak{G}_{(10)}^{(\zeta)}\) has index 15 and so is to be denoted by \(\mathfrak{G}_{(15)}^{(\omega)}\). In fact, if we fit the region of \Go{en-fig-FR2_132.18}{Fig. 18} into the net of triangles of \(\mathfrak{G}^{(\omega)}\), we get the \textbf{DB} in \Go{en-fig-FR2_133.19}{Fig. 19} made up of 15 pairs of triangles. Now \(\mathfrak{G}_{(15)}^{(\omega)}\) is a divisor of index 3 in one of those five conjugate congruence groups of level five within the modular group that give the resolvent of the fifth degree of the icosahedral equation
\[\EqKey{en-eq-344-4}\begin{aligned} J:(J-1):1&=(v^{2}-11v+64)(v-3)^{3} \\ &:v(v^{2}-10v+45)^{2} \\ &:-1728\FnM{en11} \end{aligned}\tag{4}\]\FnT{en11}{This is equation \Go{en-eq-169-6}{(6)} on \Go{en-f-FR2-61}{p. 61}. The quantity \(Z\) there is, as a function of \(\omega\), the modular function of level one \(J(\omega)\). Let us denote the unknown \(\zeta\) of the equation as a modular function by \(v(\omega)\).}We now pick out a particular one of the five roots of this equation as a function \(v(\omega)\) of \(\omega\) by transferring the region in \Go{en-fig-FR2_059.7}{Fig. 7} on \Go{en-f-FR2-59}{p. 59} on the sphere with its icosahedral tessellation to the \textbf{DB} shown in \Go{en-fig-FR2_133.20}{Fig. 20} of one of the five conjugate congruence groups \(\mathfrak{G}_{(5)}^{(\omega)}\). The substitutions marked \(U_1\), \(U_2\), \(U_3\) in \Go{en-fig-FR2_133.20}{Fig. 20} are
\[\left\{\begin{gathered} U_1=\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix},\quad U_2=\begin{pmatrix} -1, & -3 \\ 1, & 2 \end{pmatrix}, \\ U_3=\begin{pmatrix} 2, & -3 \\ 1, & -1 \end{pmatrix}, \end{gathered}\right.\tag{5}\]
To these we must add the substitution \(U_4=\begin{pmatrix} 1, & 5 \\ 0, & 1 \end{pmatrix}\), not indicated in detail in the figure. We verify at once the equations
\[V_1=U_1\cdot U_2,\quad V_2=U_3\cdot U_1,\quad V_3=U_4\cdot U_1\cdot U_4,\quad T_5=U_4^{2}\tag{6}\]
which do indeed characterize the group \(\mathfrak{G}_{(15)}^{(\omega)}\) as a divisor of \(\mathfrak{G}_{(5)}^{(\omega)}\).

\Figs{\OneFig{FR2_133.19}{19}}
\Figs{\OneFig{FR2_133.20}{20}}
\NFolio{FR2}{134}We now have in \(v\) a trivalent and in \(\sigma\) a bivalent function of the group \(\mathfrak{G}_{(15)}^{(\omega)}\), so that there must be an algebraic relation between \(v\) and \(\sigma\) of degree two in \(v\) and degree three in \(\sigma\). To set up this relation we first use the fact that \(v\) and \(\sigma\) become infinite only together, namely at the cusps of the \textbf{DB}. If we write the relation as a cubic equation for \(\sigma\), the coefficient of the term in \(\sigma^{3}\) is constant and we may take it to be 1. Likewise, if we write the relation as a quadratic equation for \(v\), the coefficient of the highest term is constant. Make use further of the fact that the two places with \(\sigma=0\) arise from the points \(\omega=\pm 1+i\), \(\omega=\pm 2+i\), to which correspond the two zeros of the function \((v^{2}-10v+45)\). These data suggest the form
\[\EqKey{en-eq-347-7}\sigma^{3}+(\alpha v+\beta)\sigma^{2}+(av+b)\sigma+c(v^{2}-10v+45)=0.\tag{7}\]

To find the five coefficients still unknown substitute the series expansions
\[\EqKey{en-eq-348-8}\left\{\begin{aligned} \sigma&=-q^{-\frac{1}{5}}+1-2q^{\frac{1}{5}}+4q^{\frac{2}{5}}-7q^{\frac{3}{5}}-12q^{\frac{4}{5}}+*-4q^{\frac{6}{5}}+\cdots, \\ v&=-q^{-\frac{2}{5}}+4+6q^{\frac{2}{5}}-20q^{\frac{4}{5}}+\cdots \end{aligned}\right.\tag{8}\]
the first of which we know from \Go{en-eq-305-3}{(3)} on \Go{en-f-FR2-118}{p. 118}. The series for \(v\) must proceed in powers of \(q^{\frac{2}{5}}\) and begin with exponent \((-1)\). Write it down with undetermined coefficients, substitute it in \Go{en-eq-344-4}{(4)} and require that it give the series for \(J(\omega)\) [cf. \Go{en-eq-235-18}{(18)} on \Go{en-f-FR2-89}{p. 89}]. This gives us the first terms recorded in \Go{en-eq-348-8}{(8)}. If we substitute the series \Go{en-eq-348-8}{(8)} in \Go{en-eq-347-7}{(7)} and arrange in ascending powers of \(q^{\frac{1}{5}}\), the coefficient of every power must vanish, since we have an identity in \(\omega\). This gives us linear equations for finding the unknown coefficients \(\alpha\), \(\beta\), \(a\), \(b\), \(c\). We arrive at the following result: \emph{Between the roots \(\sigma\) and \(v\) we have picked out of our two equations of the fifth degree we have the relation}
\[\EqKey{en-eq-348-9}\sigma^{3}-(v-1)\sigma^{2}+(3v-21)\sigma-(v^{2}-10v+45)=0\tag{9}\]
\emph{or, on arranging in powers of \(v\),}
\[\EqKey{en-eq-348-10}v^{2}+(\sigma^{2}-3\sigma-10)v-(\sigma^{3}+\sigma^{2}-21\sigma-45)=0.\tag{10}\]
We find confirmation of the result in the fact that of the three places with \(v=0\) one lies at \(\omega=\pm 5+i\), where \(\sigma=5\), while the other two coincide at \(\omega=i\). Thus the cubic expression in the last parentheses of equation \Go{en-eq-348-10}{(10)} must be the product of \((\sigma-5)\) and a square. In fact we have
\[\sigma^{3}+\sigma^{2}-21\sigma-45=(\sigma-5)(\sigma+3)^{2}.\]
\NFolio{FR2}{135}We have a further check in solving equation \Go{en-eq-348-10}{(10)} for \(v\), where the irrationality \Go{en-eq-343-3}{(3)} must appear. We do indeed get
\[\EqKey{en-eq-348-11}2v=-\sigma^{2}+3\sigma+10\pm\sqrt{(\sigma-5)(\sigma^{3}+3\sigma^{2}+8\sigma+16)}.\tag{11}\]
\emph{The transformation} \Go{en-eq-348-11}{(11)} \emph{takes equation} \Go{en-eq-299-5}{(5)} on \Go{en-f-FR2-115}{p. 115}, \emph{closely related to Bring's equation, into the resolvent of the fifth degree} \Go{en-eq-344-4}{(4)} \emph{of the icosahedral equation. The two ``parameters'' \(K\) and \(J\) of the equations are connected by the relation} \Go{en-eq-281-17}{(17)} on \Go{en-f-FR2-107}{p. 107} \emph{which, solved for \(J\), reads as follows:}
\[\EqKey{en-eq-348-12}3^{3}J=(2^{9}K^{2}-2\cdot 3^{2}\cdot 23K+3^{3})\pm(2^{9}K-2\cdot 3^{4})\sqrt{K(K-1)}.\tag{12}\]

We can also verify this statement directly by substituting on the right of \Go{en-eq-348-12}{(12)}, in accordance with equation \Go{en-eq-299-5}{(5)} on \Go{en-f-FR2-115}{p. 115},
\[K=-\frac{1}{256}(\sigma^{5}-5\sigma^{4})\]
After the necessary intermediate calculation we can put the result in the form
\[-2^{5}\cdot 1728J=((2v)^{2}-22(2v)+256)(2v-6)^{3}\]
taking \(2v\) to mean the expression \Go{en-eq-348-11}{(11)} in \(\sigma\). But this brings us to equation \Go{en-eq-344-4}{(4)}.

\Head{\SecKey{1.5-s13}\HeadMark{1.5-h350}{§ 13. Relation between the Two Resolvents of the Sixth Degree}§ 13. Relation between the Two Resolvents of the Sixth Degree.}
Let us also give briefly the corresponding discussion for the resolvent of the sixth degree \Go{en-eq-332-5}{(5)} on \Go{en-f-FR2-129}{p. 129} of Bring's equation and the resolvent of the same degree \Go{en-eq-188-3}{(3)} on \Go{en-f-FR2-69}{p. 69} of the icosahedral equation. If we write the quantities \(Z\) and \(\xi\) occurring in the latter equation as modular functions \(J(\omega)\) and \(w(\omega)\), the resolvent in question reads
\[\EqKey{en-eq-351-1}\begin{aligned} J:(J-1):1&=(w^{2}-10w+5)^{3} \\ &:(w^{2}-22w+125)(w^{2}-4w-1)^{2} \\ &:-1728w. \end{aligned}\tag{1}\]

In setting up equation \Go{en-eq-332-5}{(5)} on \Go{en-f-FR2-129}{p. 129} we started from a divisor \(\mathfrak{G}_{(6)}^{(\zeta)}\) of index 6 of the group \(\mathfrak{G}^{(\zeta)}\) whose \textbf{DB} we showed in \Go{en-fig-FR2_128.17}{Fig. 17} on \Go{en-f-FR2-128}{p. 128}. The substitutions of \(\mathfrak{G}_{(6)}^{(\zeta)}\) marked \(U_1\), \(U_2\), \(\cdots\) in that figure are
\[U_1=\begin{pmatrix} 1, & 0 \\ -5\sqrt{2}, & 1 \end{pmatrix},\quad U_2=\begin{pmatrix} \sqrt{2}, & -1 \\ 5, & -2\sqrt{2} \end{pmatrix},\quad U_3=\begin{pmatrix} 2\sqrt{2}, & 1 \\ -5, & -\sqrt{2} \end{pmatrix},\quad U_4=\begin{pmatrix} 1, & \sqrt{2} \\ 0, & 1 \end{pmatrix}.\]
The group \(\mathfrak{G}_{(6)}^{(\zeta)}\) contains \(\zeta\)-substitutions of both types (cf. \Go{en-f-FR2-100}{p. 100}). Its substitutions of the second type \Go{en-eq-267-1}{(1)} on \Go{en-f-FR2-100}{p. 100} give a normal divisor of \NFolio{FR2}{136}index 2, which as a divisor of \(\mathfrak{G}^{(\zeta)}\) we must therefore denote by \(\mathfrak{G}_{(12)}^{(\zeta)}\). \Go{en-fig-FR2_136.21}{Fig. 21} gives its \textbf{DB}. The substitutions \(V_1\), \(V_2\), \(\cdots\) indicated more precisely by the arrows are
\[\begin{gathered} V_1=U_1=\begin{pmatrix} 1, & 0 \\ -5\sqrt{2}, & 1 \end{pmatrix},\quad V_2=U_2^{2}=\begin{pmatrix} 3, & -\sqrt{2} \\ 5\sqrt{2}, & -3 \end{pmatrix}, \\ V_3=U_3^{2}=\begin{pmatrix} 3, & \sqrt{2} \\ -5\sqrt{2}, & -3 \end{pmatrix},\quad V_4=U_2\cdot U_3=\begin{pmatrix} 9, & 2\sqrt{2} \\ 20\sqrt{2}, & 9 \end{pmatrix}, \\ V_5=U_4=\begin{pmatrix} 1, & \sqrt{2} \\ 0, & 1 \end{pmatrix}. \end{gathered}\]
On passing to \(\omega\) we have here the substitutions
\[\begin{gathered} V_1=\begin{pmatrix} 1, & 0 \\ -5, & 1 \end{pmatrix},\quad V_2=\begin{pmatrix} 3, & -2 \\ 5, & -3 \end{pmatrix},\quad V_3=\begin{pmatrix} 3, & 2 \\ -5, & -3 \end{pmatrix}, \\ V_4=\begin{pmatrix} 9, & 4 \\ 20, & 9 \end{pmatrix},\quad V_5=\begin{pmatrix} 1, & 2 \\ 0, & 1 \end{pmatrix}. \end{gathered}\]
In this form \(\mathfrak{G}_{(12)}^{(\zeta)}\) gives the intersection of \(\mathfrak{G}_{(6)}^{(\zeta)}\) with the modular group \(\mathfrak{G}^{(\omega)}\) and as a divisor of the latter is to be called \(\mathfrak{G}_{(18)}^{(\omega)}\). Drawing in the net of triangles of \(\mathfrak{G}^{(\omega)}\) gives the \textbf{DB} of \(\mathfrak{G}_{(18)}^{(\omega)}\) shown in \Go{en-fig-FR2_137.22}{Fig. 22}. This group is at the same time a divisor of index 3 of the congruence group of level five characterized by \(\gamma\equiv 0 \pmod{5}\) to which the resolvent \Go{en-eq-351-1}{(1)} of the icosahedral equation belongs.

\Figs{\OneFig{FR2_136.21}{21}}
The roots \(\tau\) and \(w\) of the two resolvents belonging to the groups we have singled out here are bivalent and trivalent, respectively, as functions of \(\mathfrak{G}_{(18)}^{(\omega)}\) and so are once again connected by an algebraic relation of degree three in \(\tau\) and degree two in \(w\). Here the first terms of the series expansions and a study of the distribution of the values of our functions in the \textbf{DB} already suffice to find \NFolio{FR2}{137}the relation. We record the result at once: \emph{The relation of degree three}
\[\EqKey{en-eq-354-2}\tau^{3}+\tau^{2}w+5\tau w+w^{2}=0\tag{2}\]
\emph{connects the two roots \(\tau\) and \(w\) we have selected from the equations of the sixth degree.}

Matters are particularly simple here because, as we see, the \textbf{DB} of \Go{en-fig-FR2_137.22}{Fig. 22} has \emph{genus \(p=0\)}. In fact in \Go{en-eq-354-2}{(2)} too we have a relation of genus 0. If we interpret \(\tau\) and \(w\) as rectangular coordinates, equation \Go{en-eq-354-2}{(2)} gives a \emph{plane curve of degree three with a double point} at the origin. As we know, in this case we get a \emph{univalent} function \(\lambda\) by means of the equation
\[\EqKey{en-eq-355-3}w+\lambda\tau=0\tag{3}\]
that is, geometrically speaking, by cutting the curve of degree three with the pencil of straight lines through the double point. We must then be able to express \(w\) and \(\tau\) rationally in terms of \(\lambda\). In fact \Go{en-eq-354-2}{(2)} and \Go{en-eq-355-3}{(3)} give at once
\[\EqKey{en-eq-355-4}w=-\frac{\lambda^{2}(\lambda-5)}{\lambda-1},\quad \tau=\frac{\lambda(\lambda-5)}{\lambda-1}.\tag{4}\]

\Figs{\OneFig{FR2_137.22}{22}}
To pass from one equation of the sixth degree to the other by the transformation given in \Go{en-eq-354-2}{(2)}, we do well to use the quantity \(\lambda\) as an intermediary. On the other side, between \(J\) and \(K\) we interpose the function \(Q=\frac{k'^{4}}{4k^{2}}\) introduced on \Go{en-f-FR2-103}{p. 103}, in terms of which by \Go{en-f-FR2-106}{p. 106} ff. we can write \(J\) and \(K\) as follows:
\[\EqKey{en-eq-357-5}J=\frac{(4Q+1)^{3}}{27Q},\quad K=\frac{(Q+1)^{2}}{4Q}.\tag{5}\]
\NFolio{FR2}{138}For we can then take as our starting point the easily verified expression of degree six for \(Q\) in terms of \(\lambda\)
\[\EqKey{en-eq-357-6}Q:(Q+1):1=(\lambda-1)^{5}(\lambda-5):(\lambda^{2}-2\lambda+5)(\lambda^{2}-4\lambda-1)^{2}:64\lambda\tag{6}\]
and from it construct the two equations of the sixth degree on the basis of \Go{en-eq-355-4}{(4)} and \Go{en-eq-357-5}{(5)}. First, from \Go{en-eq-357-6}{(6)} and \Go{en-eq-355-4}{(4)} we get
\[\begin{gathered} 16\lambda(4Q+1)=(\lambda-1)^{5}(\lambda-5)+16\lambda \\ =\lambda^{4}(\lambda-5)^{2}+10\lambda^{2}(\lambda-5)(\lambda-1)+5(\lambda-1)^{2}, \\ 16\lambda(4Q+1)=(w^{2}-10w+5)(\lambda-1)^{2}, \\ (16\lambda)^{3}\cdot 27Q=64\cdot 27\lambda^{2}(\lambda-1)^{5}(\lambda-5)=-1728w(\lambda-1)^{6}, \end{gathered}\]
which by the first equation of \Go{en-eq-357-5}{(5)} brings us to the resolvent \Go{en-eq-351-1}{(1)}. Next the second equation of \Go{en-eq-355-4}{(4)} gives
\[\begin{gathered} (\tau^{2}+6\tau+25)(\lambda-1)^{2}=(\lambda^{2}-2\lambda+5)^{2}, \\ (\tau+1)(\lambda-1)=\lambda^{2}-4\lambda-1, \end{gathered}\]
from which in turn we infer by \Go{en-eq-357-6}{(6)} that
\[(64\lambda)^{2}(Q+1)^{2}=(\tau^{2}+6\tau+25)(\tau+1)^{4}(\lambda-1)^{6}.\]
If we divide this equation by the equation
\[(64\lambda)^{2}4Q=256\tau(\lambda-1)^{6}\]
which again follows from \Go{en-eq-357-6}{(6)} and \Go{en-eq-355-4}{(4)}, we arrive by the second equation of \Go{en-eq-357-5}{(5)} at the resolvent of the sixth degree of Bring's equation.

\selectlanguage{english}\frenchspacing
\UnitStart{1.6}{PART ONE, CHAPTER 6}{1.6. The General Equation of the Fifth Degree}
\Source{Braunschweig: Vieweg, 1926, pp.~138--181}
\PaperTitle{Chapter Six.\NL The General Equation of the Fifth Degree.}
\Head{\SecKey{1.6-s1}\HeadMark{1.6-h358}{§ 1. The General Equation and the Principal Equation of the Fifth Degree}§ 1. The General Equation and the Principal Equation of the Fifth Degree.}
According to \GoV{I}{en-f-FR1-391}{I, 391} the result of Galois theory for the general equation of the fifth degree is contained in the simple theorem that, if we take as our base the function field we get from the rational field by adjoining the coefficients of the equation, the Galois group of the equation is the symmetric permutation group \(\mathfrak{G}_{120}\), but that after we adjoin the square root of the discriminant the Galois group reduces to the alternating group \(\mathfrak{G}_{60}\). But this by no means exhausts the interest of the general equation of the fifth degree. In the preceding chapters we have considered a whole series of equations of the fifth degree and studied their relations to one another and to their most important resolvents. What all these equations had in common was \emph{that each} \NFolio{FR2}{139}\emph{contains just one single parameter we can choose at will.} The general equation of the fifth degree, even if we take the coefficient of the highest term to be 1 and make the coefficient of the second term vanish by the transformation \GoV{I}{en-eq-473-1}{(1)} in \GoV{I}{en-f-FR1-165}{I, 165}, still has \emph{four arbitrary parameters.} Might it be possible by a Tschirnhaus transformation to reduce the number of these parameters still further and finally even to reduce the general equation to the equations we have treated in the preceding chapters and solved by transcendental processes?

We write the general equation of the fifth degree with binomial coefficients
\[\EqKey{en-eq-360-1}x^{5}+10ax^{3}+10bx^{2}+5cx+d=0\tag{1}\]
taking the coefficient of the highest term to be 1 and having removed the second term by the transformation just mentioned. We take the coefficients \(a\), \(b\), \(c\), \(d\) as parameters that we can choose at will. Let us return to the geometrical interpretation introduced by \Sp{Klein} which we already used on \Go{en-f-FR2-121}{p. 121}. We take the five roots \(x_k\) of \Go{en-eq-360-1}{(1)} subject to the condition
\[x_0+x_1+x_2+x_3+x_4=0\tag{2}\]
as homogeneous pentahedral coordinates in the space \(\mathbf{R}_{3}\) of three dimensions. The \(x_k\) are algebraic functions of the four parameters \(a\), \(b\), \(c\), \(d\). To any one system of values of these parameters there then belongs a definite point \(x_k=\alpha_k\) of \(\mathbf{R}_{3}\), or rather, since we may alter the order of the roots in any way, a system of 120 points of \(\mathbf{R}_{3}\) carried into one another by the 120 permutations of the \(\alpha_k\), hence by 120 collineations of \(\mathbf{R}_{3}\) forming a group \(\mathfrak{G}_{120}\)\Fn{Throughout this discussion cf. ``Ikos.,'' p. 162 ff.}.

If in particular the coefficient \(a\) too is 0, these 120 points lie on the surface of degree two given by the equation
\[x_0^{2}+x_1^{2}+x_2^{2}+x_3^{2}+x_4^{2}=0\tag{3}\]
which \Sp{Klein} calls the ``\emph{principal surface}'' and which the 120 collineations transform into itself. Correspondingly we call an equation of the fifth degree \Go{en-eq-360-1}{(1)} with vanishing \(a\) a \emph{principal equation} of the fifth degree.

Our first task now will be to transform the general equation \Go{en-eq-360-1}{(1)} into a principal equation. To keep a term in the fourth power of the unknown from reappearing in the transformed equation, we must by \GoV{I}{en-f-FR1-167}{I, 167} set up the Tschirnhaus transformation in the form
\[x'=t_3F_0(x)+t_2F_1(x)+t_1F_2(x)+t_0F_3(x)\tag{4}\]
\NFolio{FR2}{140}where the meaning of \(F_0(x)\), \(F_1(x)\), \(\cdots\) is clear from \GoV{I}{en-eq-475-6}{(6)} in \GoV{I}{en-f-FR1-167}{I, 167}. To arrive at a principal equation, by \GoV{I}{en-f-FR1-180}{I, 180} the Bézoutiant must vanish. This gives a quadratic equation for the \(t\). Of these four quantities we can still choose three arbitrarily, though not all zero, and can then find the fourth as desired from a quadratic equation. Now since \(F_0(x)\), \(F_1(x)\), \(\cdots\) are functions of increasing degrees, we will get the simplest state of affairs if we put \(t_0=0\), \(t_1=0\) and choose \(t_2\) equal to a constant different from 0, say equal to the coefficient \(10a\). Thus if we write
\[\alpha_k'=t_3F_0(\alpha_k)+10aF_1(\alpha_k)\]
or in full
\[\EqKey{en-eq-362-5}\alpha_k'=t_3\alpha_k+10a(\alpha_k^{2}+4a),\quad k=0, 1, \cdots, 4\tag{5}\]
then, geometrically speaking, for a given point \(\alpha_k\) and with \(t_3\) still arbitrary the point \(\alpha_k'\) describes a straight line through the point \(\alpha_k\), cutting the principal surface in two points. They correspond to the two values \(t_3\) we get by solving the equation of the second degree for the \(t\) mentioned a little earlier.

The equation of the second degree to be solved is now
\[\sum_{k=0}^{4}(t_3\alpha_k+10a(\alpha_k^{2}+4a))^{2}=0\]
or, if on the left we expand the squares and express the power sums of the \(\alpha_k\) in terms of the coefficients of equation \Go{en-eq-360-1}{(1)} by \GoV{I}{en-f-FR1-102}{I, 102}, and cancel the superfluous factor \(-20a\),
\[t^{2}+30bt+100a(c-6a^{2})=0.\tag{6}\]
The two solutions, either of which we may choose for \(t\), are
\[\EqKey{en-eq-363-7}t=-15b\pm 5\sqrt{24a^{3}-4ac+9b^{2}}.\tag{7}\]
For independent variables \(a\), \(b\), \(c\) the radicand of the square root occurring here is not the square of a rational expression in these quantities. We have thus reached the following result: \emph{After adjoining the irrationality}
\[\EqKey{en-eq-363-8}\sqrt{24a^{3}-4ac+9b^{2}}\tag{8}\]
\emph{to the field \((\mathfrak{R},\penalty300  a,\penalty300  b,\penalty300  c)\) we can transform the general equation of the fifth degree} \Go{en-eq-360-1}{(1)} \emph{by means of the Tschirnhaus transformation}
\[x'=tx+10a(x^{2}+4a)\tag{9}\]
\emph{where \(t\) stands for either of the quantities} \Go{en-eq-363-7}{(7)}, \emph{into a principal} \emph{equation}
\[\EqKey{en-eq-363-10}x'^{5}+10b'x'^{2}+5c'x'+d'=0.\tag{10}\]

It is easy to show \emph{that the square root} \Go{en-eq-363-8}{(8)} \emph{is an ``accessory''} \emph{irrationality of equation} \Go{en-eq-360-1}{(1)} (cf. \GoV{I}{en-f-FR1-380}{I, 380}). Otherwise it would be \NFolio{FR2}{141}a rational function of the roots \(\alpha\) and as such would have to belong to a normal divisor of \(\mathfrak{G}_{120}\), since the permutations of the roots reproduce it apart from the sign. But the only such divisor is the alternating group \(\mathfrak{G}_{60}\). Thus we could express the square root \Go{en-eq-363-8}{(8)} rationally in terms of the coefficients and the square root of the discriminant. More particularly, it would be the product of the square root of the discriminant and a rational function of the coefficients. The very structure of the square root \Go{en-eq-363-8}{(8)} rules this out, as we learn by comparison with the discriminant of the principal equation to be given in \Go{en-1.6-s2}{§ 2}.

Incidentally, from \Go{en-eq-362-5}{(5)} we have
\[\prod_{i<k}(\alpha_i'-\alpha_k')=\prod_{i<k}(\alpha_i-\alpha_k)\cdot\prod_{i<k}(t+10a(\alpha_i+\alpha_k))\]
where the second product on the right is a \emph{symmetric} function of the roots. This gives us the theorem: \emph{Apart from a factor which is a function of the field \((\mathfrak{R},\penalty300  a,\penalty300  b,\penalty300  c,\penalty300  \sqrt{24a^{3}-4ac+9b^{2}})\), the square root of the discriminant of the principal equation} \Go{en-eq-363-10}{(10)} \emph{equals the square root of the discriminant of the original equation} \Go{en-eq-360-1}{(1)}. This agrees with equation \GoV{I}{en-eq-489-37}{(37)} in \GoV{I}{en-f-FR1-172}{I, 172}.

\Head{\SecKey{1.6-s2}\HeadMark{1.6-h366}{§ 2. Two Families of Principal Equations as Resolvents}§ 2. Two Families of Principal Equations as Resolvents.}
Dropping the superscripts, we write the principal equation of the fifth degree we have found as
\[\EqKey{en-eq-367-1}x^{5}+10bx^{2}+5cx+d=0\tag{1}\]
and the corresponding functions \(F_k(x)\) are
\[\left\{\begin{aligned} F_0(x)&=x, \\ F_1(x)&=x^{2}, \\ F_2(x)&=x^{3}+6b, \\ F_3(x)&=x^{4}+10bx+4c. \end{aligned}\right.\tag{2}\]
We now ask whether we can carry out a further Tschirnhaus transformation
\[\EqKey{en-eq-367-3}x'=t_3F_0(x)+t_2F_1(x)+t_1F_2(x)+t_0F_3(x)\tag{3}\]
in such a way that the transformed equation is still a principal equation. By \GoV{I}{en-f-FR1-180}{I, 180}, the Bézoutiant gives us the coefficient \(10a'\) of the third power of the unknown in the transformed equation, multiplied by \(-2\):
\[\EqKey{en-eq-367-4}-20a'=\sum_{i, k}B_{ik}t_it_k,\quad i, k=0, 1, 2, 3\tag{4}\]
where \(B_{ik}=B_{ki}\) is given by
\[B_{ik}=\sum_{l}F_{3-i}(\alpha_l)F_{3-k}(\alpha_l),\quad l=0, 1, \cdots, 4\tag{5}\]
\NFolio{FR2}{142}and \(\alpha_0\), \(\alpha_1\), \(\cdots\), \(\alpha_4\) are the solutions of equation \Go{en-eq-367-1}{(1)}. As symmetric functions of these roots, the \(B_{ik}\) are rationally expressible in terms of the coefficients \(b\), \(c\), \(d\) of equation \Go{en-eq-367-1}{(1)}:
\[\EqKey{en-eq-367-6}\left\{\begin{aligned} &B_{00}=20(c^{2}-bd), & &B_{01}=30bc,\quad B_{02}=B_{33}=0, \\ &B_{03}=B_{12}=-5d, & &B_{11}=120b^{2}, \\ &B_{13}=B_{22}=-20c, & &B_{23}=-30b, \end{aligned}\right.\tag{6}\]
so that \Go{en-eq-367-4}{(4)} gives us the following expression for \(2a'\):
\[\left\{\begin{gathered} 2a'=2(bd-c^{2})t_0^{2}-12b^{2}t_1^{2}+2c(t_2^{2}+2t_1t_3)-6bct_0t_1 \\ +d(t_0t_3+t_1t_2)+6bt_2t_3. \end{gathered}\right.\tag{7}\]

By \GoV{I}{en-xq-181-7}{(7)} in \GoV{I}{en-f-FR1-181}{I, 181}, five times the discriminant \(|B_{ik}|\) of the Bézoutiant equals the discriminant of equation \Go{en-eq-367-1}{(1)}. This gives us, in passing, the theorem: \emph{The discriminant \(D\) of the principal equation} \Go{en-eq-367-1}{(1)} \emph{is given by}
\[\EqKey{en-eq-368-8}\left\{\begin{gathered} D=5^{5}(d^{4}+360b^{2}cd^{2}-640bc^{3}d+256c^{5}+3456b^{5}d \\ -2160b^{4}c^{2}). \end{gathered}\right.\tag{8}\]

It is now easy to construct two families of transformations \Go{en-eq-367-3}{(3)} that meet our requirement. To follow the reasoning that leads us to them, we use the geometrical interpretation we gave on \Go{en-f-FR2-139}{p. 139} of five quantities whose sum vanishes as ``pentahedral coordinates'' in the space \(\mathbf{R}_{3}\). We denote the point with coordinates \(x_0\), \(x_1\), \(x_2\), \(x_3\), \(x_4\) simply by the symbol \((x_k)\). Since \(x_4\) is always the negative of the sum of the first four coordinates, we could also confine ourselves to these four, which would then serve as ordinary homogeneous coordinates in space.

To begin with, it is clear that the four points \((F_0(\alpha_k))=(\alpha_k)\), \((F_1(\alpha_k))\), \((F_2(\alpha_k))\), \((F_3(\alpha_k))\) do not lie in a plane. Otherwise the four systems of four numbers each
\[F_i(\alpha_0),\quad F_i(\alpha_1),\quad F_i(\alpha_2),\quad F_i(\alpha_3),\quad i=0, 1, 2, 3\]
would be linearly dependent in the sense of \GoV{I}{en-f-FR1-69}{I, 69}, and so the determinant \(|F_i(\alpha_k)|\) would be 0. But then the four systems
\[F_0(\alpha_k),\quad F_1(\alpha_k),\quad F_2(\alpha_k),\quad F_3(\alpha_k),\quad k=0, 1, 2, 3\]
would also be linearly dependent, i.e., there would be four numbers \(c_0'\), \(c_1'\), \(c_2'\), \(c_3'\), not all zero, for which the equations
\[c_0'F_0(\alpha_k)+c_1'F_1(\alpha_k)+c_2'F_2(\alpha_k)+c_3'F_3(\alpha_k)=0,\quad k=0, 1, 2, 3\]
hold. The same equation for \(k=4\) would follow from the four preceding equations\Fn{In view of equations \GoV{I}{en-eq-315-9}{(9)} in \GoV{I}{en-f-FR1-102}{I, 102}, this follows from the general definition of the functions \(F\) by equations \GoV{I}{en-eq-475-6}{(6)} in \GoV{I}{en-f-FR1-167}{I, 167}.}, and we should have in
\[c_0'F_0(x)+c_1'F_1(x)+c_2'F_2(x)+c_3'F_3(x)=0\]
\NFolio{FR2}{143}an equation of degree at most four, not identically zero, with five solutions \(\alpha_0\), \(\alpha_1\), \(\cdots\), \(\alpha_4\), which seems out of the question so long as \(D\neq 0\). We assume accordingly that \(D\neq 0\) and draw the further conclusion that no three of the four points \((F_0(\alpha_k))\), \(\cdots\), \((F_3(\alpha_k))\) lie on a straight line.

We now write
\[t_3=t,\quad t_2=s\tau_2,\quad t_1=s\tau_1,\quad t_0=s\tau_0\]
for the four indeterminate quantities \(t\) in \Go{en-eq-367-3}{(3)} and introduce the abbreviations
\[F_0(x)=\Phi(x),\quad \tau_2F_1(x)+\tau_1F_2(x)+\tau_0F_3(x)=\Psi(x)\tag{9}\]
leaving ourselves free to choose \(\tau_2\), \(\tau_1\), \(\tau_0\). The Tschirnhaus transformation is then
\[\EqKey{en-eq-371-10}x'=t\Phi(x)+s\Psi(x).\tag{10}\]
Once the \(\tau\) are fixed, while \(t\), \(s\) are still variable parameters, the point
\[(x_k')=(t\Phi(\alpha_k)+s\Psi(\alpha_k))\tag{11}\]
traces out a straight line through the point \((\Phi(\alpha_k))=(\alpha_k)\). This line must lie on the principal surface if the transformation \Go{en-eq-371-10}{(10)} is always to lead us back to a principal equation. Now through the point \((\alpha_k)\) pass two straight lines of the principal surface, cut out by the tangent plane at the point of contact \((\alpha_k)\). Thus the point \((\Psi(\alpha_k))\) would have to be a point distinct from \((\alpha_k)\) on one or the other of these two lines. But as the parameters \(\tau\) vary, the point
\[(\Psi(\alpha_k))=(\tau_2F_1(\alpha_k)+\tau_1F_2(\alpha_k)+\tau_0F_3(\alpha_k))\tag{12}\]
traces out the plane through the three points \((F_1(\alpha_k))\), \((F_2(\alpha_k))\), \((F_3(\alpha_k))\), which, as we know, does not contain the point \((\alpha_k)\). This plane cuts the principal surface in a conic, and on this conic the tangent plane at the point of contact \((\alpha_k)\) cuts out a pair of points, either of which will serve as the point \((\Psi(\alpha_k))\). We therefore determine the \(\tau\) so as to satisfy the two conditions
\[\EqKey{en-eq-371-13}\sum_{k}\Phi(\alpha_k)\Psi(\alpha_k)=0,\quad \sum_{k}\Psi(\alpha_k)^{2}=0,\quad k=0, 1, \cdots, 4\tag{13}\]
the first of which says that the point \((\Psi(\alpha_k))\) lies in the tangent plane of the principal surface just mentioned, while the second says that this point lies on the principal surface. Since \(\sum\limits_{k}\Phi(\alpha_k)^{2}=0\), it is also immediately clear that the second power sum of the quantities
\[\alpha_k'=t\Phi(\alpha_k)+s\Psi(\alpha_k)\]
vanishes independently of \(s\) and \(t\) if the two conditions \Go{en-eq-371-13}{(13)} hold.

\NFolio{FR2}{144}Written out explicitly, these conditions are
\[\EqKey{en-eq-372-14}\left\{\begin{aligned} &B_{03}\tau_0+B_{13}\tau_1+B_{23}\tau_2=0, \\ &B_{00}\tau_0^{2}+B_{11}\tau_1^{2}+B_{22}\tau_2^{2}+2B_{12}\tau_1\tau_2+2B_{02}\tau_0\tau_2+2B_{01}\tau_0\tau_1=0, \end{aligned}\right.\tag{14}\]
where the \(B_{ik}\) have the meaning given in \Go{en-eq-367-6}{(6)}. From these equations we can find the ratios of the \(\tau\) by means of a square root. It is convenient to arrange the calculation as follows. For brevity put
\[\begin{aligned} B_{00}\tau_0+B_{10}\tau_1+B_{20}\tau_2&=B_0, \\ B_{01}\tau_0+B_{11}\tau_1+B_{21}\tau_2&=B_1, \\ B_{02}\tau_0+B_{12}\tau_1+B_{22}\tau_2&=B_2, \end{aligned}\]
so that we can also write the two equations \Go{en-eq-372-14}{(14)} as
\[\EqKey{en-eq-372-15}\left\{\begin{aligned} B_{03}\tau_0+B_{13}\tau_1+B_{23}\tau_2&=0, \\ B_0\tau_0+B_1\tau_1+B_2\tau_2&=0. \end{aligned}\right.\tag{15}\]
Introducing a quantity \(\tau_3\) which we leave undetermined for the moment, we form from these the equation
\[\EqKey{en-eq-372-16}(B_0+\tau_3B_{03})\tau_0+(B_1+\tau_3B_{13})\tau_1+(B_2+\tau_3B_{23})\tau_2=0\tag{16}\]
and may replace the second condition \Go{en-eq-372-15}{(15)} by equation \Go{en-eq-372-16}{(16)}. We solve this equation by assuming
\[\EqKey{en-eq-372-17}B_0+\tau_3B_{03}=0,\quad B_1+\tau_3B_{13}=\sigma\tau_2,\quad B_2+\tau_3B_{23}=-\sigma\tau_1\tag{17}\]
as we are free to do since we still have \(\tau_3\) at our disposal. Here \(\sigma\) denotes a further quantity still to be determined. The three equations \Go{en-eq-372-17}{(17)} and the first equation \Go{en-eq-372-15}{(15)}, which we have still to use, give us the following conditions for finding the \(\tau\):
\[\EqKey{en-eq-372-18}\left\{\begin{aligned} &B_{00}\tau_0+B_{10}\tau_1+B_{20}\tau_2+B_{30}\tau_3 & &=0, \\ &B_{01}\tau_0+B_{11}\tau_1+(B_{21}-\sigma)\tau_2+B_{31}\tau_3 & &=0, \\ &B_{02}\tau_0+(B_{12}+\sigma)\tau_1+B_{22}\tau_2+B_{32}\tau_3 & &=0, \\ &B_{03}\tau_0+B_{13}\tau_1+B_{23}\tau_2 & &=0. \end{aligned}\right.\tag{18}\]
For these equations to have a system of solutions \(\tau_0\), \(\tau_1\), \(\tau_2\), \(\tau_3\), not all zero, the determinant of order four must vanish:
\[\EqKey{en-eq-372-19}\begin{vmatrix} B_{00}, & B_{10}, & B_{20}, & B_{30} \\ B_{01}, & B_{11}, & B_{21}-\sigma, & B_{31} \\ B_{02}, & B_{12}+\sigma, & B_{22}, & B_{32} \\ B_{03}, & B_{13}, & B_{23}, & 0 \end{vmatrix}=0.\tag{19}\]
Here we have a quadratic equation for \(\sigma\), and indeed a pure quadratic, since transposing rows and columns gives us, by \(B_{ik}=B_{ki}\), the very same equation for \(-\sigma\). Since for \(\sigma=0\) \NFolio{FR2}{145}the left side of \Go{en-eq-372-19}{(19)} is the discriminant of the Bézoutiant, the quadratic equation for \(\sigma\) is
\[-B_{03}^{2}\sigma^{2}+\frac{1}{5}D=0\]
and by \Go{en-eq-367-6}{(6)} we find the two values of \(\sigma\) to be
\[\sigma=\pm\frac{\sqrt{5D}}{25d}.\tag{20}\]
After substituting the chosen value of \(\sigma\) in \Go{en-eq-372-18}{(18)}, we solve this system of equations by setting \(\tau_0\), \(\tau_1\), \(\tau_2\) equal to three suitably chosen minors of the determinant \Go{en-eq-372-19}{(19)}. The \(\tau\) we have calculated belong to the field \((\mathfrak{R},\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  \sqrt{5D})\), while \(t\) and \(s\) are still at our disposal as parameters.

We have thus proved the following important theorem: \emph{Once we have adjoined the square root of five times the discriminant of equation} \Go{en-eq-367-1}{(1)} \emph{or of the original equation} \Go{en-eq-360-1}{(1)} on \Go{en-f-FR2-139}{p. 139}\Fn{Cf. the last theorem of \Go{en-1.6-s1}{§ 1}, \Go{en-f-FR2-141}{p. 141}.}, \emph{we can use the transformation} \Go{en-eq-371-10}{(10)} \emph{to construct two families of Tschirnhaus resolvents of the principal equation} \Go{en-eq-367-1}{(1)} \emph{which are themselves principal equations. A change of sign of \(\sqrt{5D}\) interchanges the two families.}

The first square root we adjoined above, \Go{en-eq-363-8}{(8)} on \Go{en-f-FR2-140}{p. 140}, proved to be accessory. Of the second square root \(\sqrt{5D}\), which we have now adjoined, we can say the following: \emph{While the factor \(\sqrt{D}\) is, as we know, a ``natural'' irrationality, \(\sqrt{5}\) is a ``numerical'' irrationality which is ``accessory'' for the ``general'' equation of the fifth degree.} For if \(\sqrt{5}\) were in the Galois splitting field \((\mathfrak{R},\penalty300  \alpha_0,\penalty300  \alpha_1,\penalty300  \cdots,\penalty300  \alpha_4)\) of equation \Go{en-eq-367-1}{(1)}, this number would belong to the alternating group \(\mathfrak{G}_{60}\), and by Lagrange's theorem (cf. \GoV{I}{en-f-FR1-391}{I, 391}) we should have the representation
\[\sqrt{5}=R(b, c, d)\sqrt{D}\]
of \(\sqrt{5}\), where \(R\) is a rational function with rational numerical coefficients. Comparison with equation \Go{en-eq-368-8}{(8)} shows \emph{that \(\sqrt{5}\) is a natural irrationality of the principal equation} \Go{en-eq-367-1}{(1)} \emph{if and only if the expression}
\[\EqKey{en-eq-374-21}d^{4}+360b^{2}cd^{2}-640bc^{3}d+256c^{5}+3456b^{5}d-2160b^{4}c^{2}\tag{21}\]
\emph{is the square of a rational expression in \(b\), \(c\), \(d\) with rational numerical coefficients.} When \(b\), \(c\), \(d\) vary arbitrarily this is not the case, which confirms our theorem. The condition we have just given for \(\sqrt{5}\) to be natural is, incidentally, satisfied by the principal equations we met on \Go{en-f-FR2-64}{pp. 64} ff. as resolvents of the fifth degree of the icosahedral equation. Indeed, we already recognized \NFolio{FR2}{146}on \Go{en-f-FR2-67}{p. 67} that \(\sqrt{5}\) was a natural irrationality of those equations. If, for example, we put, as in equation \Go{en-eq-176-11}{(11)} on \Go{en-f-FR2-64}{p. 64},
\[b=-4\chi^{2},\quad c=\varphi\chi,\quad d=-\varphi^{2}\]
the expression \Go{en-eq-374-21}{(21)} contracts to the following square:
\[\varphi^{8}+2\cdot 12^{3}\varphi^{5}\chi^{5}+12^{6}\varphi^{2}\chi^{10}=\varphi^{2}(\varphi^{3}+12^{3}\chi^{5})^{2}.\]

\Head{\SecKey{1.6-s3}\HeadMark{1.6-h375}{§ 3. Bring’s Equation as a Resolvent of the General Equation of the Fifth Degree}§ 3. Bring's Equation as a Resolvent of the General Equation of the Fifth Degree.}
The two families of principal equations we have found as resolvents of the general equation of the fifth degree correspond in the space \(\mathbf{R}_{3}\) to the points of two straight lines on the principal surface. These lines cross at the point of the surface given by the roots of equation \Go{en-eq-367-1}{(1)} on \Go{en-f-FR2-141}{p. 141}. If we wish to admit only principal equations that call for no fresh adjunction, we must of course take the two parameters \(s\) and \(t\) of the transformation \Go{en-eq-371-10}{(10)} on \Go{en-f-FR2-143}{p. 143} from the field we have reached so far.

If, on the other hand, we wish to pick out of either family a principal equation for which the third power sum of the roots also vanishes, we need a further adjunction beyond the two square roots we have adjoined so far. This requirement gives us the \emph{cubic equation}
\[\EqKey{en-eq-377-1}\sum_{k}(t\Phi(\alpha_k)+s\Psi(\alpha_k))^{3}=0\tag{1}\]
for the ratio of the parameters \(t\), \(s\). Its coefficients, once we have collected terms, are quantities in the field \((\mathfrak{R},\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  \sqrt{5D})\)\Fn{Do not forget that the coefficients \(b\), \(c\), \(d\) of the principal equation \Go{en-eq-367-1}{(1)} on \Go{en-f-FR2-141}{p. 141} already contain the first accessory square root.}. As we will see later, this cubic equation has a Galois group \(\mathfrak{G}_{6}\). \emph{To get a resolvent of the form}
\[\EqKey{en-eq-377-2}x'^{5}+5c'x'+d'=0\tag{2}\]
\emph{that is, what we call ``Bring's equation,'' we must further adjoin a square root and a cube root.}

The geometrical meaning of this argument is clear. The point in space given by the roots of an equation of Bring's lies both on the principal surface and on the ``\emph{diagonal surface}'' (cf. \Go{en-f-FR2-123}{p. 123})
\[x_0^{3}+x_1^{3}+x_2^{3}+x_3^{3}+x_4^{3}=0,\tag{3}\]
and hence on ``\emph{Bring's curve}'' (cf. \Go{en-f-FR2-121}{p. 121}). Every straight line on the principal surface does indeed cut this curve in three points, which in our case correspond to the three solutions of the cubic equation \Go{en-eq-377-1}{(1)}.

\NFolio{FR2}{147}By the linear transformation
\[x'=\frac{d'}{5c'}x,\quad K=-\frac{d'^{4}}{256c'^{5}}\tag{4}\]
we can bring the resolvent \Go{en-eq-377-2}{(2)} into the \emph{normal form}
\[\EqKey{en-eq-379-5}x^{5}-\frac{5^{5}}{2^{8}K}(x+1)=0\tag{5}\]
\emph{of Bring's equation with a single ``parameter'' \(K\)} which we found in \Go{en-eq-300-12}{(12)} on \Go{en-f-FR2-116}{p. 116}. We have thus seen a first way of ``\emph{solving'' the general equation of the fifth degree}. Bear in mind that, by \GoV{I}{en-f-FR1-164}{I, 164} ff., once we have solved a Tschirnhaus resolvent we can always count the roots of the original equation too as known. \emph{To solve the general equation of the fifth degree we reduce this original equation of the fifth degree with its five indeterminate coefficients by algebraic means to the ``one-parameter'' equation} \Go{en-eq-379-5}{(5)}; \emph{to solve this equation} \Go{en-eq-379-5}{(5)} \emph{we must then turn to} \Go{en-f-FR2-117}{pp. 117} ff. \emph{for the transcendental processes discussed there.}

\Sp{Hermite} had already reached this result in 1858 in his often cited paper ``Sur la résolution de l'équation du cinquième degré''\Qm{16}\Qt{16}{``On the solution of the equation of the fifth degree''}\Fn{In the Compt. Rend., vol. 46.}. His resolvent is, to be sure, not equation \Go{en-eq-379-5}{(5)} itself. It is an equation of Bring's built up in a somewhat more complicated way from the modulus \(k^{2}\) of Jacobi's integral and the complementary modulus \(k'^{2}\)\Fn{Cf. ``Ikos.'', p. 148, or ``Ellipt. Funkt.'' II, 520. Cf. also equation \Go{en-eq-301-14}{(14)} above, \Go{en-f-FR2-116}{p. 116}.}. On the value and significance of the ``solution of the equation of the fifth degree by elliptic functions'', which first appears in \Sp{Hermite}'s work, cf. the remarks at the close of the fourth chapter, \Go{en-f-FR2-99}{p. 99}.

One thing remains unsatisfactory about our argument. We stopped short even of writing out the cubic equation \Go{en-eq-377-1}{(1)} explicitly. \Sp{Cayley} did, to be sure, actually calculate it\Fn{In the paper ``On Tschirnhausen's transformation'', Philosoph. Transactions for 1861, or ``Gesammelte Werke'', vol. 4.}, but it is so long that there seems little to gain by following the course we have outlined any further into the details of the calculation.

Finally, a word here about the Galois group of equation \Go{en-eq-379-5}{(5)}. By \GoV{I}{en-eq-489-37}{(37)} in \GoV{I}{en-f-FR1-172}{I, 172}, the field we have reached by our adjunctions so far contains the square root of the discriminant of equation \Go{en-eq-379-5}{(5)}. Yet this square root does not as yet belong to the field \((\mathfrak{R}, K)\), nor can we reach it by adjoining merely numerical irrationalities, as the first of equations \Go{en-eq-306-7}{(7)} on \Go{en-f-FR2-119}{p. 119} shows. This accords with the fact, established already on \Go{en-f-FR2-120}{p. 120}, that the monodromy group of Bring's equation \Go{en-eq-379-5}{(5)} is the symmetric group \(\mathfrak{G}_{120}\).

\NFolio{FR2}{148}\Head{\SecKey{1.6-s4}\HeadMark{1.6-h383}{§ 4. The Diagonal Equation of the Fifth Degree with One Parameter}§ 4. The Diagonal Equation of the Fifth Degree with One Parameter.}
In his investigations on equations of the fifth degree, \Sp{Kronecker} already saw\Fn{Letter to Hermite of June 1858, published in the Compt. Rend., vol. 46, and ``Algebraische Mitteilungen'' in the Berliner Monatsberichte for 1861.} that we can reach a one-parameter resolvent, again closely connected with elliptic functions, without solving an auxiliary cubic equation, i.e., without going beyond the field \((\mathfrak{R},\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  \sqrt{5D})\). Many writers have treated this subject. We will begin here with a method of \Sp{Gordan}'s\Fn{``Über Gleichungen fünften Grades''\Qm{17} (1886), Math. Ann., vol. 28.}\Qt{17}{``On equations of the fifth degree''} which fits in best with our earlier calculations in \Go{en-1.6-s2}{§ 2}\Fn{Cf. also the calculations \Sp{Kiepert} makes in § 8 of his paper ``Auflösung der Gleichungen fünften Grades,''\Qm{18} Journ. f. Math., vol. 87. Further references follow below.}\Qt{18}{``Solution of the equations of the fifth degree''}.

The five systems of five quantities each which we considered in \Go{en-1.6-s2}{§ 2},
\[\Phi(\alpha_i)^{2},\quad \Phi(\alpha_i)\Psi(\alpha_i),\quad \Psi(\alpha_i)^{2},\quad \Phi(\alpha_i),\quad \Psi(\alpha_i),\quad i=0, 1, \cdots, 4\tag{1}\]
are linearly dependent (cf. \GoV{I}{en-f-FR1-71}{I, 71} ff.). For the corresponding determinant of order five vanishes, since the sum of the elements in each column vanishes [cf. \Go{en-eq-371-13}{(13)} on \Go{en-f-FR2-143}{p. 143}]. Thus there are five quantities \(L\), \(M\), \(N\), \(m\), \(n\), not all zero, for which the following five equations hold:
\[\EqKey{en-eq-385-2}L\Phi(\alpha_i)^{2}+M\Phi(\alpha_i)\Psi(\alpha_i)+N\Psi(\alpha_i)^{2}=m\Phi(\alpha_i)+n\Psi(\alpha_i).\tag{2}\]
To calculate \(L\), \(M\), \(N\), \(m\), \(n\), we can expand \Go{en-eq-385-2}{(2)} and use the principal equation \Go{en-eq-367-1}{(1)} on \Go{en-f-FR2-141}{p. 141} to eliminate the powers \(\alpha_i^{8}\), \(\alpha_i^{7}\), \(\alpha_i^{6}\), \(\alpha_i^{5}\). We thus arrive at an equation of the fourth degree satisfied by each of the five roots \(\alpha_i\), so that every coefficient in it must vanish\Fn{We may set aside as elementary the case in which the discriminant of the equation of the fifth degree vanishes.}. In this way we find five equations, two of which are
\[\EqKey{en-eq-385-3}\left\{\begin{aligned} M\tau_1+N(3c\tau_0^{2}+12b\tau_0\tau_1+\tau_2^{2})-n\tau_0&=0, \\ M\tau_2+N(-d\tau_0^{2}-2c\tau_0\tau_1+2b\tau_1^{2})-n\tau_1&=0. \end{aligned}\right.\tag{3}\]
From these equations we determine \(M\), \(N\), \(n\) as quantities in the field \(\mathfrak{K}=(\mathfrak{R},\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  \sqrt{5D})\). By virtue of the relations \Go{en-eq-372-14}{(14)} on \Go{en-f-FR2-144}{p. 144}, a third of the five equations proves to be dependent on equations \Go{en-eq-385-3}{(3)}. The last two equations express \(L\) and \(m\) in terms of the quantities \(M\), \(N\), \(n\) already calculated, and hence likewise as quantities in the field \(\mathfrak{K}\).

For the moment let us look at the expression
\[\EqKey{en-eq-386-4}L\Phi^{2}+M\Phi\Psi+N\Psi^{2}\tag{4}\]
\NFolio{FR2}{149}as a quadratic form in which we let \(\Phi\), \(\Psi\) vary independently. We can write this form in many ways as a sum of two quadratic terms (cf. \GoV{I}{en-f-FR1-155}{I, 155} ff.). One particular representation of this kind will give us the Tschirnhaus transformation to apply to the principal equation \Go{en-eq-367-1}{(1)} on \Go{en-f-FR2-141}{p. 141}. To find this representation of the form \Go{en-eq-386-4}{(4)}, we take \(\Phi'\), \(\Psi'\) to be two further independent variables and form the identity
\[\EqKey{en-eq-386-5}\left\{\begin{gathered} 4(L\Phi'^{2}+M\Phi'\Psi'+N\Psi'^{2})(L\Phi^{2}+M\Phi\Psi+N\Psi^{2}) \\ =(2L\Phi\Phi'+M(\Phi\Psi'+\Psi\Phi')+2N\Psi\Psi')^{2}-3\Delta(\Psi'\Phi-\Phi'\Psi)^{2}, \end{gathered}\right.\tag{5}\]
where \(3\Delta\) stands for the discriminant
\[3\Delta=M^{2}-4LN\tag{6}\]
of the quadratic form \Go{en-eq-386-4}{(4)}\Fn{We include the factor 3 to make the final equation as simple as possible. Incidentally, the quantity \(\Delta\) we have defined is closely related to the modular form of level one denoted by the same letter.}. Substitute \(\Phi'=n\), \(\Psi'=-m\) here and define two quantities \(k\), \(l\) in the field \(\mathfrak{K}\) by
\[\EqKey{en-eq-386-7}k=2Ln-Mm,\quad l=Mn-2Nm.\tag{7}\]
Call the determinant of the four quantities \(k\), \(l\), \(m\), \(n\) simply \(\delta\):
\[kn-lm=\delta.\tag{8}\]
Then \Go{en-eq-386-7}{(7)} gives us for the first expression in parentheses on the left of \Go{en-eq-386-5}{(5)}
\[Ln^{2}-Mnm+Nm^{2}=\frac{1}{2}\delta\]
and from \Go{en-eq-386-5}{(5)} we find the desired representation of the form \Go{en-eq-386-4}{(4)}:
\[\EqKey{en-eq-386-9}2\delta(L\Phi^{2}+M\Phi\Psi+N\Psi^{2})=(k\Phi+l\Psi)^{2}-3\Delta(m\Phi+n\Psi)^{2}.\tag{9}\]

From now on we again take \(\Phi\) and \(\Psi\) to mean our functions above. From the bases of the two squares on the right of \Go{en-eq-386-9}{(9)} we build up the following Tschirnhaus transformation
\[\EqKey{en-eq-387-10}x'=\frac{k\Phi(x)+l\Psi(x)}{m\Phi(x)+n\Psi(x)},\tag{10}\]
assuming for the moment that the determinant \(\delta\) differs from 0\Fn{Contrary to the usual practice, we have defined the right side of \Go{en-eq-387-10}{(10)} as a ``fractional'' function of \(x\), as indeed we did too, at least at first, in \GoV{I}{en-f-FR1-164}{I, 164} when we introduced the Tschirnhaus transformation.}. Let the result of applying this transformation to the principal equation \Go{en-eq-367-1}{(1)} on \Go{en-f-FR2-141}{p. 141} be the transformed equation
\[\EqKey{en-eq-387-11}x'^{5}+5a'x'^{4}+10b'x'^{3}+10c'x'^{2}+5d'x'+e'=0.\tag{11}\]
Denote its roots by \(\alpha_i'\).

Besides \Go{en-eq-387-11}{(11)} we introduce two further equations of the fifth degree, defining their roots by
\[\beta_i=\frac{1}{\alpha_i'\pm\sqrt{3\Delta}},\quad i=0, 1, \cdots, 4,\tag{12}\]
\NFolio{FR2}{150}where we take the upper sign for the first equation and the lower for the second. In terms of the corresponding root \(\alpha_i\) of the principal equation we have the following expression for \(\beta_i\):
\[\beta_i=\frac{m\Phi(\alpha_i)+n\Psi(\alpha_i)}{k\Phi(\alpha_i)+l\Psi(\alpha_i)\pm\sqrt{3\Delta}(m\Phi(\alpha_i)+n\Psi(\alpha_i))}.\tag{13}\]
Now in \Go{en-eq-386-9}{(9)} let \(\Phi\), \(\Psi\) again stand for \(\Phi(\alpha_i)\), \(\Psi(\alpha_i)\). If we replace the expression in parentheses on the left by \((m\Phi(\alpha_i)+n\Psi(\alpha_i))\) in accordance with equation \Go{en-eq-385-2}{(2)}, and factor the difference of the squares on the right into two linear factors, we can draw from \Go{en-eq-386-9}{(9)} the conclusion
\[\begin{gathered} \frac{2\delta(m\Phi(\alpha_i)+n\Psi(\alpha_i))}{k\Phi(\alpha_i)+l\Psi(\alpha_i)\pm\sqrt{3\Delta}(m\Phi(\alpha_i)+n\Psi(\alpha_i))}= \\ k\Phi(\alpha_i)+l\Psi(\alpha_i)\mp\sqrt{3\Delta}(m\Phi(\alpha_i)+n\Psi(\alpha_i)). \end{gathered}\]
Thus for the roots \(\beta_i\) of the two equations of the fifth degree in question we also have the expressions
\[2\delta\beta_i=k\Phi(\alpha_i)+l\Psi(\alpha_i)\mp\sqrt{3\Delta}(m\Phi(\alpha_i)+n\Psi(\alpha_i))\tag{14}\]
in terms of the corresponding roots \(\alpha_i\) of the given principal equation. But it follows that the first and second power sums of the \(\beta_i\) vanish [cf. \Go{en-eq-371-13}{(13)} on \Go{en-f-FR2-143}{p. 143}], so that the two equations with roots \(\beta_i\) are themselves principal equations of the fifth degree.

Each of the two transformations
\[x'=z\mp\sqrt{3\Delta}\]
must therefore turn equation \Go{en-eq-387-11}{(11)} into an equation of the fifth degree in \(z\),
\[(z\mp\sqrt{3\Delta})^{5}+5a'(z\mp\sqrt{3\Delta})^{4}+\cdots+5d'(z\mp\sqrt{3\Delta})+e'=0\]
in which the terms of the first and second degrees drop out when we collect terms. This gives us the four equations
\[\begin{gathered} 9\Delta^{2}\mp 12a'\Delta\sqrt{3\Delta}+18b'\Delta\mp 4c'\sqrt{3\Delta}+d'=0, \\ \mp 3\Delta\sqrt{3\Delta}+9a'\Delta\mp 3b'\sqrt{3\Delta}+c'=0, \end{gathered}\]
for the coefficients \(a'\), \(b'\), \(\cdots\). Adding and subtracting them in pairs, we find
\[\EqKey{en-eq-389-15}\left\{\begin{gathered} 9\Delta^{2}+18b'\Delta+d'=0,\quad 3a'\Delta+c'=0, \\ \Delta+b'=0,\quad 9a'\Delta+c'=0. \end{gathered}\right.\tag{15}\]

First let \(\Delta\neq 0\). Then equations \Go{en-eq-389-15}{(15)} give
\[a'=0,\quad b'=-\Delta,\quad c'=0,\quad d'=9\Delta^{2}.\]
We reserve for later the proof that the two assumptions \(\delta\neq 0\), \(\Delta\neq 0\) always hold, apart from special equations of the fifth degree which we may exclude. Dropping \NFolio{FR2}{151}the superscripts, we have reached the following result: \emph{Once we have adjoined the square root \(\sqrt{5D}\) of five times the discriminant, the Tschirnhaus transformation} \Go{en-eq-387-10}{(10)} \emph{carries the principal equation of the fifth degree} \Go{en-eq-367-1}{(1)} on \Go{en-f-FR2-141}{p. 141} \emph{into the ``diagonal equation''} (cf. \Go{en-f-FR2-63}{p. 63})
\[\EqKey{en-eq-390-16}x^{5}-10\Delta x^{3}+45\Delta^{2}x+e=0,\tag{16}\]
\emph{which in turn passes under the further transformation}
\[x=\frac{e}{3\Delta^{2}}y,\quad \frac{9\Delta^{5}}{e^{2}}=w\tag{17}\]
\emph{into the ``one-parameter diagonal equation''}
\[\EqKey{en-eq-390-18}y^{5}-10wy^{3}+45w^{2}y+3w^{2}=0.\tag{18}\]
Observe that we have not adjoined the irrationality \(\sqrt{3\Delta}\), nor does it occur in the transformation \Go{en-eq-387-10}{(10)}. It was merely a temporary aid to the calculation.

We still have to examine the possibilities \(\delta=0\) and \(\Delta=0\). If \(\delta=0\), the quadratic form \Go{en-eq-386-4}{(4)} vanishes for \(\Phi=n\), \(\Psi=-m\) and so has the linear factor \((m\Phi+n\Psi)\). Let the other linear factor be \((\mu\Phi+\nu\Psi)\), where \(\mu\), \(\nu\) are again quantities in the field \(\mathfrak{K}\). Equation \Go{en-eq-385-2}{(2)} gives
\[(m\Phi(\alpha_i)+n\Psi(\alpha_i))(\mu\Phi(\alpha_i)+\nu\Psi(\alpha_i))=m\Phi(\alpha_i)+n\Psi(\alpha_i).\tag{19}\]
Since we have already excluded equations of the fifth degree with vanishing discriminant, the expression on the right, of degree at most four in \(\alpha_i\)\Fn{\(m\) and \(n\) do not vanish together, since otherwise all five coefficients \(L\), \(M\), \(\cdots\), \(n\) in \Go{en-eq-385-2}{(2)} would be 0.}, cannot vanish for all five \(\alpha_i\). Thus there is at least one \(\alpha_i\) for which
\[\mu\Phi(\alpha_i)+\nu\Psi(\alpha_i)=1\]
holds. Hence our equation of the fifth degree is reducible in the field \(\mathfrak{K}\), a case we may likewise exclude. This disposes of the possibility \(\delta=0\).

If, secondly, \(\delta\neq 0\) but \(\Delta=0\), apply in place of \Go{en-eq-387-10}{(10)} the transformation
\[x'=k\Phi(x)+l\Psi(x),\]
so that the transformed equation is again a principal equation. From \Go{en-eq-385-2}{(2)} and \Go{en-eq-386-9}{(9)} we now have
\[2\delta(m\Phi(\alpha_i)+n\Psi(\alpha_i))=(k\Phi(\alpha_i)+l\Psi(\alpha_i))^{2}.\]
Thus we have the two equations
\[\alpha_i'=k\Phi(\alpha_i)+l\Psi(\alpha_i),\quad \alpha_i'^{2}=2\delta(m\Phi(\alpha_i)+n\Psi(\alpha_i))\]
from which it follows that the third and fourth power sums of the \(\alpha_i'\) also vanish. We are thus led to a \emph{pure} equation of the fifth degree, a case we may likewise take as excluded.

\NFolio{FR2}{152}\Head{\SecKey{1.6-s5}\HeadMark{1.6-h393}{§ 5. The General Equation of the Fifth Degree and Partial Resolvents of the Icosahedral Equation}§ 5. The General Equation of the Fifth Degree and Partial Resolvents of the Icosahedral Equation.}
The diagonal equation \Go{en-eq-390-16}{(16)} we have just found connects the general equation of the fifth degree with the resolvents of the icosahedral equation. Indeed, equation \Go{en-eq-390-16}{(16)} has precisely the same structure as the resolvent of the icosahedral equation we found in \Go{en-eq-173-5}{(5)} on \Go{en-f-FR2-63}{p. 63}. As far as the coefficients go, we turn it into that resolvent simply by setting \(\Delta\) and \(-e\) equal to the icosahedral forms \(\chi\) and \(\psi\):
\[\Delta=\chi,\quad -e=\psi.\tag{1}\]
\emph{The roots of our equation}
\[\EqKey{en-eq-394-2}x^{5}-10\Delta x^{3}+45\Delta^{2}x+e=0\tag{2}\]
\emph{depend on the two parameters \(\Delta\) and \(-e\) still present in it in just the way we saw in the third chapter that the forms \(f_{\nu}\) introduced on} \Go{en-f-FR2-62}{p. 62} \emph{depend on the icosahedral forms \(\chi\), \(\psi\).}

This gives us a \emph{second way of solving the general equation of the fifth degree}. \emph{It has an algebraic part, in which we apply the Tschirnhaus transformation repeatedly to bring the general equation of the fifth degree into equation} \Go{en-eq-394-2}{(2)} \emph{and thus into the resolvent}
\[\EqKey{en-eq-395-3}f^{5}-10\chi f^{3}+45\chi^{2}f-\psi=0\tag{3}\]
\emph{of the icosahedral equation, and a transcendental part, in which we solve equation} \Go{en-eq-395-3}{(3)} \emph{by modular functions} (cf. \Go{en-f-FR2-98}{pp. 98} ff.). What we have here is essentially the resolvent that \Sp{Brioschi}\Fn{The papers in question are \Sp{Brioschi}'s first papers in the first volume of the Annali di matematica (1858). Cf. also ``Ikos.'', p. 151, where (26) gives the special Brioschi resolvent which agrees in all essentials with equations \Go{en-eq-394-2}{(2)} and \Go{en-eq-395-3}{(3)} of the text.} had found in a somewhat more general form in his first investigations on equations of the fifth degree\Fn{Cf. also Brioschi's paper ``Sul metodo di Kronecker per la risoluzione delle equazioni di quinto grado''\Qm{19} of 1858 in the first volume of the ``Atti del Istituto Lombardo''\Qm{20}.}\Qt{19}{``On Kronecker's method for solving equations of the fifth degree''}\Qt{20}{``Proceedings of the Lombard Institute''}.

We have based these remarks on the two-parameter equations. We can also use in their place the one-parameter equation \Go{en-eq-390-18}{(18)} on \Go{en-f-FR2-151}{p. 151}, which the transformation
\[4y=-F,\quad 192w=\frac{1}{1-Z}\tag{4}\]
carries into the resolvent \Go{en-eq-174-7}{(7)} on \Go{en-f-FR2-63}{p. 63} of the icosahedral equation.

\NFolio{FR2}{153}This second solution of the general equation of the fifth degree\Fn{Following \Sp{Klein} in ``Ikos.'', p. 151, we might call it the ``\emph{Brioschi-Kronecker method}'' and by way of contrast call the one we discussed in \Go{en-1.6-s3}{§ 3}, \Go{en-f-FR2-147}{p. 147}, ``\emph{Hermite's method of solution}''.} has at any rate this advantage over the first method of solution, that in its algebraic part we adjoin no irrationalities beyond the two square roots so often mentioned. The first method, on the other hand, also required us to solve an auxiliary cubic equation which, for that matter, we did not even write down, so exceedingly complicated was it. This state of affairs cannot change even if we try to push on to Bring's equation by way of the diagonal equation. And yet this latter route does have the advantage \emph{that the auxiliary cubic equation in question now takes a very tractable form.} For all we have to deal with then is the relation \Go{en-eq-348-9}{(9)} on \Go{en-f-FR2-134}{p. 134}, of the third and second degrees in the two quantities in turn, between the solution \(v\) of the resolvent of the fifth degree \Go{en-eq-344-4}{(4)} on \Go{en-f-FR2-133}{p. 133} of the icosahedral equation and the corresponding root \(\sigma\) of Bring's equation \Go{en-eq-299-5}{(5)} on \Go{en-f-FR2-115}{p. 115}\Fn{Even simpler is the cubic equation \Go{en-eq-354-2}{(2)} on \Go{en-f-FR2-137}{p. 137} between corresponding roots of the resolvents of the sixth degree.}. Incidentally, the discriminant of this cubic equation is by no means the square of a rational function of \(v\). From this follows our remark on \Go{en-f-FR2-146}{p. 146} about the Galois group of the cubic equation.

\Head{\SecKey{1.6-s6}\HeadMark{1.6-h398}{§ 6. The Icosahedral Equation as a Resolvent of the General Equation of the Fifth Degree}§ 6. The Icosahedral Equation as a Resolvent of the General Equation of the Fifth Degree.}
In his theory of the icosahedron and equations of the fifth degree, \Sp{Klein} put the \emph{icosahedral equation} as a one-parameter resolvent at the center of his investigation. This presupposes that we adjoin the fifth root of unity \(\varepsilon\), which, like \(\sqrt{5}\), is an \emph{accessory} irrationality of the general equation of the fifth degree. In this respect Klein's theory meets Kronecker's familiar demand that no accessory irrationalities whatever be admitted even less fully than does the transformation we carried out two sections back. After all, the latter uses only \(\sqrt{5}\) as a numerical irrationality accessory to the general equation. But it is precisely the theory of the icosahedron, which has contributed so much to our understanding of the whole of the earlier work on equations of the fifth degree as well, that shows us what valuable and interesting developments we should have missed had we held fast to Kronecker's demand.

\Sp{Klein} has made the passage from the general equation of the fifth degree to the icosahedral equation in two ways. The first method starts from the principal equation
\[\EqKey{en-eq-400-1}x^{5}+10bx^{2}+5cx+d=0\tag{1}\]
\NFolio{FR2}{154}and thus presupposes that we have already adjoined the first accessory square root \Go{en-eq-363-8}{(8)} on \Go{en-f-FR2-140}{p. 140} of the original equation \Go{en-eq-360-1}{(1)} on \Go{en-f-FR2-139}{p. 139}. To pass from \Go{en-eq-400-1}{(1)} to the icosahedral equation we need then only repeat the argument on \Go{en-f-FR2-122}{pp. 122} ff., changing a sign here and there in the formulas.

The roots \(x_0\), \(x_1\), \(\cdots\), \(x_4\) of the principal equation \Go{en-eq-400-1}{(1)}, taken in a definite order, give us a certain point on the principal surface, which we first represented in ``pentahedral coordinates''. Our first step is to use the \emph{Lagrange solvents} to introduce tetrahedral coordinates \(z_k\) in \(\mathbf{R}_{3}\):
\[\EqKey{en-eq-401-2}5z_k=x_0+\varepsilon^{k}x_1+\varepsilon^{2k}x_2+\varepsilon^{3k}x_3+\varepsilon^{4k}x_4=(\varepsilon^{k}, x),\quad k=1, 2, 3, 4\text{\FnM{en12}}\tag{2}\]\FnT{en12}{If we keep to the notation \GoV{I}{en-eq-1179-3}{(3)} in \GoV{I}{en-f-FR1-413}{I, 413}, the right side of equation \Go{en-eq-401-2}{(2)} should really read \((\varepsilon^{-k}, x)\).}. Conversely, in terms of these coordinates we can express the pentahedral coordinates as follows:
\[\EqKey{en-eq-401-3}x_{\nu}=\varepsilon^{-\nu}z_1+\varepsilon^{-2\nu}z_2+\varepsilon^{-3\nu}z_3+\varepsilon^{-4\nu}z_4,\quad \nu=0, 1, \cdots, 4.\tag{3}\]
The symmetric permutation group of the \(x\) gives us for the \(z\) a quaternary substitution group \(\mathfrak{G}_{120}\) which we can generate from the two substitutions
\[z_1'=\varepsilon^{4}z_1,\quad z_2'=\varepsilon^{3}z_2,\quad z_3'=\varepsilon^{2}z_3,\quad z_4'=\varepsilon z_4\tag{4}\]
\[\left\{\begin{aligned} \sqrt{5}z_1'&=\frac{1+\sqrt{5}}{2}z_1+z_2-z_3-\frac{1-\sqrt{5}}{2}z_4, \\ \sqrt{5}z_2'&=z_1-\frac{1-\sqrt{5}}{2}z_2+\frac{1+\sqrt{5}}{2}z_3-z_4, \\ \sqrt{5}z_3'&=-z_1+\frac{1+\sqrt{5}}{2}z_2-\frac{1-\sqrt{5}}{2}z_3+z_4, \\ \sqrt{5}z_4'&=-\frac{1-\sqrt{5}}{2}z_1-z_2+z_3+\frac{1+\sqrt{5}}{2}z_4\FnM{en13}. \end{aligned}\right.\tag{5}\]\FnT{en13}{There is a difference of sign here from formulas \Go{en-eq-315-5}{(5)} on \Go{en-f-FR2-122}{p. 122}. The reason is that the permutation of the forms \(\varphi\) underlying that substitution was combined with a simultaneous change of sign of the \(\varphi\). This difference of sign has no effect on the remaining formulas, since from now on we will use only quotients of the \(z\).}Half the substitutions of the quaternary group \(\mathfrak{G}_{120}\) have determinant 1, the other half \(-1\). The unimodular substitutions give us the normal divisor \(\mathfrak{G}_{60}\). The equation of the principal surface in tetrahedral coordinates is
\[z_1z_4+z_2z_3=0.\tag{6}\]
We introduce the coordinates \(\lambda\), \(\mu\) on the principal surface exactly as on \Go{en-f-FR2-124}{p. 124} by the equations
\[\EqKey{en-eq-401-7}\lambda=-\frac{z_1}{z_2}=\frac{z_3}{z_4},\quad \mu=\frac{z_1}{z_3}=-\frac{z_2}{z_4}.\tag{7}\]
\NFolio{FR2}{155}The group \(\mathfrak{G}_{120}\) passes into a group of substitutions on \(\lambda\), \(\mu\) which we can generate from the two substitutions \Go{en-eq-320-5}{(5)} and \Go{en-eq-320-6}{(6)} on \Go{en-f-FR2-124}{pp. 124} ff. We split \(\lambda\), \(\mu\) into homogeneous quantities \(\lambda_1\), \(\lambda_2\) and \(\mu_1\), \(\mu_2\) as on \Go{en-f-FR2-125}{p. 125}. If, in agreement with \Go{en-eq-401-7}{(7)}, we put
\[\EqKey{en-eq-401-8}z_1=\lambda_1\mu_1,\quad z_2=-\lambda_2\mu_1,\quad z_3=\lambda_1\mu_2,\quad z_4=\lambda_2\mu_2\tag{8}\]
our homogeneous generating substitutions are those given in \Go{en-eq-322-10}{(10)} and \Go{en-eq-322-11}{(11)} on \Go{en-f-FR2-126}{p. 126}. We now have a homomorphic correspondence between the alternating permutation group of the \(x_k\) and the \emph{homogeneous icosahedral group}, to whose substitutions we subject \(\lambda_1\), \(\lambda_2\) and \(\mu_1\), \(\mu_2\) simultaneously. The generating substitutions are
\[\lambda_1'=\varepsilon^{3}\lambda_1,\quad \lambda_2'=\varepsilon^{2}\lambda_2,\quad \mu_1'=\varepsilon\mu_1,\quad \mu_2'=\varepsilon^{4}\mu_2\tag{9}\]
\[\left\{\begin{aligned} \sqrt{5}\lambda_1'&=+(\varepsilon-\varepsilon^{4})\lambda_1-(\varepsilon^{2}-\varepsilon^{3})\lambda_2, \\ \sqrt{5}\lambda_2'&=-(\varepsilon^{2}-\varepsilon^{3})\lambda_1-(\varepsilon-\varepsilon^{4})\lambda_2, \\ -\sqrt{5}\mu_1'&=+(\varepsilon^{2}-\varepsilon^{3})\mu_1-(\varepsilon^{4}-\varepsilon)\mu_2, \\ -\sqrt{5}\mu_2'&=-(\varepsilon^{4}-\varepsilon)\mu_1-(\varepsilon^{2}-\varepsilon^{3})\mu_2. \end{aligned}\right.\tag{10}\]
The substitution on \(\lambda\) passes into the simultaneous substitution on \(\mu\) when we replace \(\varepsilon\) by \(\varepsilon^{2}\), in which process \(\sqrt{5}\) changes sign.

To pass now from the principal equation \Go{en-eq-400-1}{(1)} to the icosahedral equation, we further adjoin the square root \(\sqrt{D}\) of the discriminant \(D\) calculated in \Go{en-eq-368-8}{(8)} on \Go{en-f-FR2-142}{p. 142}. Since we have already adjoined \(\varepsilon\), we now know \(\sqrt{5D}\) too by rational operations. The group of equation \Go{en-eq-400-1}{(1)} is then the alternating group \(\mathfrak{G}_{60}\). Let us again call its roots, in the chosen order, \(\alpha_0\), \(\alpha_1\), \(\cdots\), \(\alpha_4\). From the Galois splitting field \((\mathfrak{R},\penalty300  \varepsilon,\penalty300  \alpha_0,\penalty300  \alpha_1,\penalty300  \cdots,\penalty300  \alpha_4)\) we take the function
\[\EqKey{en-eq-402-11}\lambda=-\frac{(\varepsilon, \alpha)}{(\varepsilon^{2}, \alpha)}\tag{11}\]
and form the corresponding resolvent of equation \Go{en-eq-400-1}{(1)} over the field \((\mathfrak{R},\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  \varepsilon,\penalty300  \sqrt{D})\). To the sixty even permutations of \(\alpha_0\), \(\alpha_1\), \(\cdots\), \(\alpha_4\) correspond the sixty icosahedral substitutions on \(\lambda\). The rational function of degree sixty in \(\lambda\) given by \Go{en-eq-154-4}{(4)} or \Go{en-eq-154-5}{(5)} on \Go{en-f-FR2-56}{p. 56},
\[Z(\lambda)=-\frac{\varphi(\lambda, 1)^{3}}{1728\chi(\lambda, 1)^{5}},\tag{12}\]
is invariant under these 60 substitutions. Thus as a function of \(\alpha_0\), \(\alpha_1\), \(\cdots\), \(\alpha_4\) it belongs to the alternating group \(\mathfrak{G}_{60}\) and hence lies in the field \((\mathfrak{R},\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  \varepsilon,\penalty300  \sqrt{D})\). As a function of the quantities \(b\), \(c\), \(d\), \(\sqrt{D}\), which we are to think of as variable, let us call it \(R(b,\penalty300  c,\penalty300  d,\penalty300  \sqrt{D})\). \emph{Then the resolvent corresponding to our chosen function} \Go{en-eq-402-11}{(11)} \emph{for equation} \Go{en-eq-400-1}{(1)},
\[\EqKey{en-eq-402-13}\varphi(\lambda, 1)^{3}+1728R(b, c, d, \sqrt{D})\chi(\lambda, 1)^{5}=0,\tag{13}\]
\NFolio{FR2}{156}\emph{is the icosahedral equation of degree sixty with the one parameter \(R\).} It is a ``normal equation'' whose Galois group, after the adjunctions we have made, is isomorphic to the icosahedral group \(\mathfrak{G}_{60}\).

We have thus found a \emph{third method of solving the general equation of the fifth degree}\Fn{If here too we prefer to name the method after a person, we must call it Klein's method.}. \emph{The algebraic part of this solution consists in transforming the general equation of the fifth degree into the one-parameter icosahedral equation} \Go{en-eq-402-13}{(13)}\Fn{For the explicit expression for \(R(b,\penalty300  c,\penalty300  d,\penalty300  \sqrt{D})\) cf. ``Ikos.'', pp. 182 ff., in particular equations (35) and (36) on p. 193 of that work.}; \emph{on} \Go{en-f-FR2-98}{pp. 98} ff. \emph{we have already given further details of the transcendental solution of the icosahedral equation by modular functions.}

\Sp{Klein}\Fn{Cf. ``Ges. Abh.'' II, 484.} draws a parallel between the ``icosahedral equation'' and the ``pure equations.'' To the solution of the former equation by modular functions corresponds the transcendental solution of the pure equations by the logarithm. The share of algebra in the solution consists then, on the one hand, in transforming the general equation of the fifth degree into the icosahedral equation and, on the other, in reducing general cyclic equations to pure equations\Fn{Cf. the developments in \GoV{I}{en-f-FR1-413}{I, 413} ff.}.

\Head{\SecKey{1.6-s7}\HeadMark{1.6-h405}{§ 7. The Family of Principal Resolvents}§ 7. The Family of Principal Resolvents.}
As we have already suggested, the theory of the icosahedron is very valuable, beyond the last theorems of \Go{en-1.6-s6}{§ 6}, for understanding other developments too, some of which we have already given. In particular, let us go back once more to the two families of principal resolvents we worked out in \Go{en-1.6-s2}{§ 2}, \Go{en-f-FR2-141}{pp. 141} ff. For a definite ordering of the roots, the points of the two straight lines on the principal surface belonging to the ``parameter values''
\[\EqKey{en-eq-406-1}\lambda=-\frac{(\varepsilon, \alpha)}{(\varepsilon^{2}, \alpha)},\quad \mu=\frac{(\varepsilon, \alpha)}{(\varepsilon^{3}, \alpha)}\tag{1}\]
gave us these two families of principal resolvents. Here \(\alpha_0\), \(\alpha_1\), \(\cdots\), \(\alpha_4\) stand for the roots of the principal resolvent
\[\EqKey{en-eq-406-2}x^{5}+10bx^{2}+5cx+d=0\tag{2}\]
which we reached first, taken, of course, in the chosen order. To separate the two families we had to adjoin \(\sqrt{5D}\), and the choice of a particular sign for this square root came down to picking out a particular one of the two families. Let us suppose we have chosen the sign that leads to the straight line with parameter \(\lambda\). Then \(\lambda\) has the definite value \Go{en-eq-406-1}{(1)}, while \(\mu\) must run through all possible values to trace out the whole line.

\NFolio{FR2}{157}To begin with, the formulas of \Go{en-1.6-s6}{§ 6} now give us a simple way of expressing the roots of the principal resolvents of the chosen family. Let us, for instance, define \(\lambda_1\), \(\lambda_2\) by
\[\EqKey{en-eq-407-3}\lambda_1=(\varepsilon, \alpha),\quad \lambda_2=-(\varepsilon^{2}, \alpha)\tag{3}\]
so that equation \Go{en-eq-406-2}{(2)} and the order of its roots fix these values, and take \(\mu_1\), \(\mu_2\) to be two finite variables which do not vanish together. \emph{Then, in accordance with equations} \Go{en-eq-401-3}{(3)} \emph{and} \Go{en-eq-401-8}{(8)} of \Go{en-1.6-s6}{§ 6}, \emph{the roots of the principal resolvent are given by}
\[\EqKey{en-eq-407-4}x_{\nu}=\varepsilon^{-\nu}\lambda_1\mu_1-\varepsilon^{-2\nu}\lambda_2\mu_1+\varepsilon^{-3\nu}\lambda_1\mu_2+\varepsilon^{-4\nu}\lambda_2\mu_2,\quad \nu=0, 1, \cdots, 4.\tag{4}\]

We have already found the power sums of these quantities, as far as we need them here, in the calculations on \Go{en-f-FR2-123}{pp. 123} ff. If we use the notation \GoV{I}{en-eq-313-1}{(1)} in \GoV{I}{en-f-FR1-101}{I, 101} for the power sums, we find
\[\EqKey{en-eq-408-5}\left\{\begin{aligned} \frac{1}{15}p_3&=\lambda_1^{3}\mu_1^{2}\mu_2+\lambda_1^{2}\lambda_2\mu_2^{3}+\lambda_1\lambda_2^{2}\mu_1^{3}-\lambda_2^{3}\mu_1\mu_2^{2}, \\ \frac{1}{20}p_4&=\lambda_1^{4}\mu_1\mu_2^{3}-\lambda_1^{3}\lambda_2\mu_1^{4}-3\lambda_1^{2}\lambda_2^{2}\mu_1^{2}\mu_2^{2}+\lambda_1\lambda_2^{3}\mu_2^{4}-\lambda_2^{4}\mu_1^{3}\mu_2, \\ \frac{1}{5}p_5&=\lambda_1^{5}(\mu_1^{5}+\mu_2^{5})-10\lambda_1^{4}\lambda_2\mu_1^{3}\mu_2^{2}+10\lambda_1^{3}\lambda_2^{2}\mu_1\mu_2^{4}+10\lambda_1^{2}\lambda_2^{3}\mu_1^{4}\mu_2 \\ &+10\lambda_1\lambda_2^{4}\mu_1^{2}\mu_2^{3}-\lambda_2^{5}(\mu_1^{5}-\mu_2^{5}). \end{aligned}\right.\tag{5}\]
Let us denote the expression on the right of the first equation by \(B(\lambda, \mu)\), since, equated to 0, it represents ``Bring's curve'' on the principal surface. For the right sides of the second and third equations \Go{en-eq-408-5}{(5)} we take up again the notation \(X(\lambda, \mu)\) and \(\Phi(\lambda, \mu)\) already introduced in \Go{en-eq-324-13}{(13)} and \Go{en-eq-324-14}{(14)} on \Go{en-f-FR2-126}{p. 126}. We arrive at the theorem: \emph{We can represent the chosen family of principal resolvents in the form}
\[\EqKey{en-eq-408-6}x^{5}-5B(\lambda, \mu)x^{2}-5X(\lambda, \mu)x-\Phi(\lambda, \mu)=0\tag{6}\]
\emph{where \(\lambda_1\), \(\lambda_2\) are given by} \Go{en-eq-407-3}{(3)} \emph{and \(\mu_1\), \(\mu_2\) denote two finite variable parameters that do not vanish together.}

We have met one of these equations already. For if we put
\[\EqKey{en-eq-409-7}\mu_1=\lambda_1^{2}(\lambda_1^{5}-7\lambda_2^{5}),\quad \mu_2=\lambda_2^{2}(7\lambda_1^{5}+\lambda_2^{5})\tag{7}\]
we find
\[\EqKey{en-eq-409-8}x_{\nu}=(\varepsilon^{4\nu}\lambda_1^{3}-\varepsilon^{3\nu}\lambda_1^{2}\lambda_2)(\lambda_1^{5}-7\lambda_2^{5})+(\varepsilon^{2\nu}\lambda_1\lambda_2^{2}+\varepsilon^{\nu}\lambda_2^{3})(7\lambda_1^{5}+\lambda_2^{5})\tag{8}\]
and here, in a slightly different order, we have recovered the five forms \(h_{\nu}(\lambda_1, \lambda_2)\) defined in \Go{en-eq-175-10}{(10)} on \Go{en-f-FR2-64}{p. 64}: \emph{For the parameter values} \Go{en-eq-409-7}{(7)} \emph{equation} \Go{en-eq-408-6}{(6)} \emph{passes into the resolvent} \Go{en-eq-176-11}{(11)} on \Go{en-f-FR2-64}{p. 64} \emph{of the icosahedral equation.} Multiply the form \(h_{\nu}(\lambda_1, \lambda_2)\) of degree eight by the form \(f_{\nu}(\lambda_1, \lambda_2)\) of degree six given in \Go{en-eq-173-3}{(3)} on \Go{en-f-FR2-62}{p. 62}, which was the root of the diagonal equation \Go{en-eq-173-5}{(5)} on \Go{en-f-FR2-63}{p. 63}. Suitably arranged, the product is
\[\EqKey{en-eq-409-9}\begin{aligned} h_{\nu}(\lambda_1, \lambda_2)f_{\nu}(\lambda_1, \lambda_2)&=(\varepsilon^{4\nu}\lambda_1-\varepsilon^{3\nu}\lambda_2)\cdot\lambda_2^{3}(26\lambda_1^{10}-39\lambda_1^{5}\lambda_2^{5}-\lambda_2^{10}) \\ &+(\varepsilon^{2\nu}\lambda_1+\varepsilon^{\nu}\lambda_2)\cdot\lambda_1^{3}(\lambda_1^{10}-39\lambda_1^{5}\lambda_2^{5}-26\lambda_2^{10}). \end{aligned}\tag{9}\]
\NFolio{FR2}{158}\emph{These five forms too are the roots of a resolvent of the fifth degree of the icosahedral equation which fits into the family} \Go{en-eq-408-6}{(6)}, \emph{namely for}
\[\left\{\begin{aligned} \mu_1&=\lambda_2^{3}(26\lambda_1^{10}-39\lambda_1^{5}\lambda_2^{5}-\lambda_2^{10}), \\ \mu_2&=\lambda_1^{3}(\lambda_1^{10}-39\lambda_1^{5}\lambda_2^{5}-26\lambda_2^{10}), \end{aligned}\right.\tag{10}\]
as we see at once by comparing \Go{en-eq-407-4}{(4)} and \Go{en-eq-409-9}{(9)}. The three coefficients of this resolvent are icosahedral forms of degrees 42, 56 and 70, and so, apart from constant factors, equal to \(\psi\chi\), \(\varphi\chi^{3}\) and \(\varphi^{2}\psi\). We can easily find these constants and get as the resolvent of the fifth degree of the forms \Go{en-eq-409-9}{(9)}
\[x^{5}-5\psi\chi x^{2}-5\cdot 27\varphi\chi^{3}x-\varphi^{2}\psi=0.\tag{11}\]

We can also write equation \Go{en-eq-409-8}{(8)} in the form
\[h_{\nu}(\lambda_1, \lambda_2)=(\varepsilon^{4\nu}\lambda_1-\varepsilon^{3\nu}\lambda_2)\cdot\lambda_1^{2}(\lambda_1^{5}-7\lambda_2^{5})+(\varepsilon^{2\nu}\lambda_1+\varepsilon^{\nu}\lambda_2)\cdot\lambda_2^{2}(7\lambda_1^{5}+\lambda_2^{5}).\]
On adding equation \Go{en-eq-409-9}{(9)} we have a system of linear equations for \((\varepsilon^{4\nu}\lambda_1-\varepsilon^{3\nu}\lambda_2)\) and \((\varepsilon^{2\nu}\lambda_1+\varepsilon^{\nu}\lambda_2)\) whose determinant is easily calculated to be \(\varphi(\lambda_1, \lambda_2)\). Solve these equations for \((\varepsilon^{4\nu}\lambda_1-\varepsilon^{3\nu}\lambda_2)\), \((\varepsilon^{2\nu}\lambda_1+\varepsilon^{\nu}\lambda_2)\) and substitute the expressions you find in
\[x_{\nu}=(\varepsilon^{4\nu}\lambda_1-\varepsilon^{3\nu}\lambda_2)\mu_1+(\varepsilon^{2\nu}\lambda_1+\varepsilon^{\nu}\lambda_2)\mu_2,\]
introducing in place of \(\mu_1\), \(\mu_2\) new parameters \(m_1\), \(m_2\) defined by
\[\left\{\begin{aligned} &\lambda_1^{3}(\lambda_1^{10}-39\lambda_1^{5}\lambda_2^{5}-26\lambda_2^{10})\mu_1-\lambda_2^{3}(26\lambda_1^{10}-39\lambda_1^{5}\lambda_2^{5}-\lambda_2^{10})\mu_2=m_1\varphi\psi, \\ &-\lambda_2^{2}(7\lambda_1^{5}+\lambda_2^{5})\mu_1+\lambda_1^{2}(\lambda_1^{5}-7\lambda_2^{5})\mu_2=m_2\varphi\chi^{2}. \end{aligned}\right.\tag{12}\]
\emph{The linear family of roots of our principal resolvent} \Go{en-eq-408-6}{(6)} \emph{then takes the form}
\[\EqKey{en-eq-410-13}x_{\nu}=m_1(\psi h_{\nu})+m_2(\chi^{2}f_{\nu}h_{\nu}),\tag{13}\]
\emph{where \(m_1\), \(m_2\) are two finite parameters which do not vanish together.} The extra factors \(\psi\) and \(\chi^{2}\) serve to make \(\psi h_{\nu}\) and \(\chi^{2}f_{\nu}h_{\nu}\) forms of the same degree in \(\lambda_1\), \(\lambda_2\). We arrive at the two special resolvents by putting first \(m_1=\psi^{-1}\), \(m_2=0\) and then \(m_1=0\), \(m_2=\chi^{-2}\).

Only now, in the light of these last remarks, can we understand the transformation of the principal equation of the fifth degree into the one-parameter diagonal equation which we carried out in \Go{en-1.6-s4}{§ 4}, \Go{en-f-FR2-148}{pp. 148} ff. For the family of roots \Go{en-eq-410-13}{(13)} is the very one we represented on \Go{en-f-FR2-143}{p. 143} by
\[x_{\nu}=t\Phi(\alpha_{\nu})+s\Psi(\alpha_{\nu}).\]
The particular roots
\[\EqKey{en-eq-411-14}k\Phi(\alpha_{\nu})+l\Psi(\alpha_{\nu}),\quad m\Phi(\alpha_{\nu})+n\Psi(\alpha_{\nu})\tag{14}\]
we picked out of this family on \Go{en-f-FR2-149}{p. 149} \NFolio{FR2}{159}take simply the forms \(f_{\nu}h_{\nu}\), \(h_{\nu}\) in the family \Go{en-eq-410-13}{(13)}, i.e., they give us the two resolvents we singled out for attention just now. For the quotient of the roots \Go{en-eq-411-14}{(14)} we then have
\[x_{\nu}'=\frac{k\Phi(\alpha_{\nu})+l\Psi(\alpha_{\nu})}{m\Phi(\alpha_{\nu})+n\Psi(\alpha_{\nu})}=\frac{f_{\nu}h_{\nu}}{h_{\nu}}=f_{\nu},\]
so that the \(x_{\nu}'\) are the roots of the diagonal equation \Go{en-eq-395-3}{(3)} on \Go{en-f-FR2-152}{p. 152}.

\Head{\SecKey{1.6-s8}\HeadMark{1.6-h412}{§ 8. A Second Route from the General Equation to the Icosahedron}§ 8. A Second Route from the General Equation to the Icosahedron.}
\Sp{Klein} has developed yet a second method of passing from the general equation of the fifth degree to the icosahedron. We will touch briefly on this method too, both because we mean to extend it to equations of the sixth degree in the next part and because it is closely connected with the investigations of \Sp{Kronecker} and \Sp{Brioschi} on equations of the fifth degree which we have still to discuss.

We suppose the general equation of the fifth degree given and denote its roots as before by \(\alpha_0\), \(\alpha_1\), \(\cdots\), \(\alpha_4\). Let us at once adjoin the square root of the discriminant, thus a natural irrationality, so that the group of the equation is the alternating group \(\mathfrak{G}_{60}\). Our new argument rests in particular on the use of the \emph{resolvent of the sixth degree} of the equation of the fifth degree which belongs to the six conjugate divisors \(\mathfrak{G}_{10}\) of dihedral type. By \(S\), \(T\) and \(U\) we mean the following three permutations of the group \(\mathfrak{G}_{60}\), corresponding to the icosahedral substitutions of the same names:
\[\begin{aligned} S&=\begin{pmatrix} \alpha_0, & \alpha_1, & \alpha_2, & \alpha_3, & \alpha_4 \\ \alpha_1, & \alpha_2, & \alpha_3, & \alpha_4, & \alpha_0 \end{pmatrix}, \\ T&=\begin{pmatrix} \alpha_0, & \alpha_1, & \alpha_2, & \alpha_3, & \alpha_4 \\ \alpha_0, & \alpha_2, & \alpha_1, & \alpha_4, & \alpha_3 \end{pmatrix}, \\ U&=\begin{pmatrix} \alpha_0, & \alpha_1, & \alpha_2, & \alpha_3, & \alpha_4 \\ \alpha_4, & \alpha_3, & \alpha_2, & \alpha_1, & \alpha_0 \end{pmatrix}. \end{aligned}\]
The permutations \(S\) and \(T\) generate the whole group \(\mathfrak{G}_{60}\), and \(S\) and \(U\) give us one of the dihedral groups \(\mathfrak{G}_{10}\).

The simplest functions of the group \(\mathfrak{G}_{10}\) we have chosen are
\[\left\{\begin{aligned} \alpha_0\alpha_1+\alpha_1\alpha_2+\alpha_2\alpha_3+\alpha_3\alpha_4+\alpha_4\alpha_0, \\ \alpha_0\alpha_2+\alpha_2\alpha_4+\alpha_4\alpha_1+\alpha_1\alpha_3+\alpha_3\alpha_0, \end{aligned}\right.\tag{1}\]
and by Lagrange's theorem we can express every other function of the group \(\mathfrak{G}_{10}\) in terms of either one of these, the coefficients of the equation and the square root \(\sqrt{D}\). Kronecker and Brioschi, however, base their work on other functions. In his first communication of 1858 Kronecker merely mentions in passing that he worked with the square of a rather complicated function of the fifth degree in the \(\alpha_k\)\Fn{The function is given in ``Ikos.'', p. 154, under (29).} \NFolio{FR2}{160}and then goes on to record only the results he reached with this function. In doing so Kronecker uses accessory irrationalities, contrary to the principle he later championed. In Brioschi we find the function\Fn{We choose the indices of the functions here as on \Go{en-f-FR2-70}{pp. 70} ff.}
\[\EqKey{en-eq-415-2}v_{\infty}=(\alpha_0-\alpha_1)(\alpha_1-\alpha_2)(\alpha_2-\alpha_3)(\alpha_3-\alpha_4)(\alpha_4-\alpha_0)\tag{2}\]
which so far remains unchanged only under \(S\) but changes sign when we apply \(U\). The same holds for the function
\[w_{\infty}=(\alpha_0-\alpha_2)(\alpha_2-\alpha_4)(\alpha_4-\alpha_1)(\alpha_1-\alpha_3)(\alpha_3-\alpha_0)\tag{3}\]
which on multiplication by \(v_{\infty}\) gives the product \(\sqrt{D}\):
\[\EqKey{en-eq-415-4}v_{\infty}\cdot w_{\infty}=\sqrt{D}.\tag{4}\]

Now let the permutation \(T\) carry the function \(v_{\infty}\) into \(v_0\), and \(S^{\nu}\) carry \(v_0\) into \(v_{\nu}\). Then, written out in full, we have
\[\EqKey{en-eq-416-5}\left\{\begin{aligned} v_0&=(\alpha_0-\alpha_2)(\alpha_2-\alpha_1)(\alpha_1-\alpha_4)(\alpha_4-\alpha_3)(\alpha_3-\alpha_0), \\ v_1&=(\alpha_1-\alpha_3)(\alpha_3-\alpha_2)(\alpha_2-\alpha_0)(\alpha_0-\alpha_4)(\alpha_4-\alpha_1), \\ v_2&=(\alpha_2-\alpha_4)(\alpha_4-\alpha_3)(\alpha_3-\alpha_1)(\alpha_1-\alpha_0)(\alpha_0-\alpha_2), \\ v_3&=(\alpha_3-\alpha_0)(\alpha_0-\alpha_4)(\alpha_4-\alpha_2)(\alpha_2-\alpha_1)(\alpha_1-\alpha_3), \\ v_4&=(\alpha_4-\alpha_1)(\alpha_1-\alpha_0)(\alpha_0-\alpha_3)(\alpha_3-\alpha_2)(\alpha_2-\alpha_4). \end{aligned}\right.\tag{5}\]
We denote the functions arising from \(w_{\infty}\) correspondingly by \(w_0\), \(w_1\), \(\cdots\), \(w_4\). From \Go{en-eq-415-2}{(2)} and \Go{en-eq-416-5}{(5)} we easily find that the permutations \(S\) and \(T\) act on the six functions \(v\) as follows:
\[\left\{\begin{aligned} (S)\quad v_{\infty}'=v_{\infty},\quad v_0'=v_1,\quad v_1'=v_2,\quad v_2'=v_3,\quad v_3'=v_4,\quad v_4'=v_0, \\ (T)\quad v_{\infty}'=v_0,\quad v_0'=v_{\infty},\quad v_1'=v_4,\quad v_2'=-v_2,\quad v_3'=-v_3,\quad v_4'=v_1, \end{aligned}\right.\tag{6}\]
and the six functions \(w\) undergo just the same substitutions, as we see at once from \Go{en-eq-415-4}{(4)}. Thus in
\[\EqKey{en-eq-416-7}\beta_{\infty}=(mv_{\infty}+nw_{\infty})^{2},\quad \beta_{\nu}=(mv_{\nu}+nw_{\nu})^{2},\quad \nu=0, 1, \cdots, 4\tag{7}\]
we have found six conjugate families of functions of our dihedral groups \(\mathfrak{G}_{10}\), which are themselves permuted as follows when we apply the permutations \(S\) and \(T\):
\[\EqKey{en-eq-416-8}S=\begin{pmatrix} \beta_{\infty}, & \beta_0, & \beta_1, & \beta_2, & \beta_3, & \beta_4 \\ \beta_{\infty}, & \beta_1, & \beta_2, & \beta_3, & \beta_4, & \beta_0 \end{pmatrix},\quad T=\begin{pmatrix} \beta_{\infty}, & \beta_0, & \beta_1, & \beta_2, & \beta_3, & \beta_4 \\ \beta_0, & \beta_{\infty}, & \beta_4, & \beta_2, & \beta_3, & \beta_1 \end{pmatrix}.\tag{8}\]
Here \(m\), \(n\) are two parameters we are still free to choose.

The resolvent of the sixth degree we are to set up will, incidentally, be closely related to the functions \Go{en-eq-416-7}{(7)}, though its roots will not be these functions themselves. We will come back to this below. For the moment let us linger over the square roots of the \(\beta\), which we write as single-valued functions of the roots \(\alpha\) as follows:
\[\EqKey{en-eq-417-9}\sqrt{\beta_{\infty}}=mv_{\infty}+nw_{\infty},\quad \sqrt{\beta_{\nu}}=mv_{\nu}+nw_{\nu},\quad \nu=0, 1, \cdots, 4.\tag{9}\]
\NFolio{FR2}{161}Under the permutations \(S\) and \(T\) they behave like the functions \(v\) and \(w\), i.e., they undergo the permutations \Go{en-eq-416-8}{(8)}, except that \(\sqrt{\beta_2}\), \(\sqrt{\beta_3}\) also change sign under \(T\). Here we follow \Sp{Klein}\Fn{Cf. in particular the short sketch of the argument in ``Ges. Abh.'' II, 487 ff.} in the following consideration.

We adjoin the fifth root of unity \(\varepsilon\) and introduce the two homogeneous variables \(\lambda_1\), \(\lambda_2\), on which the icosahedral substitutions are to act. From them we calculate by \Go{en-eq-192-12}{(12)} on \Go{en-f-FR2-71}{p. 71} the combinations of the second degree
\[u_0=\lambda_1\lambda_2,\quad u_1=\lambda_1^{2},\quad u_2=-\lambda_2^{2}\tag{10}\]
which, by \Go{en-f-FR2-71}{p. 71}, undergo the following ternary substitutions for the generators \(S\) and \(T\):
\[u_0'=u_0,\quad u_1'=\varepsilon u_1,\quad u_2'=\varepsilon^{4}u_2\tag{\(S\)}\]
\[\left\{\begin{aligned} \sqrt{5}u_0'&=u_0+u_1+u_2, \\ \sqrt{5}u_1'&=2u_0+(\varepsilon^{2}+\varepsilon^{3})u_1+(\varepsilon+\varepsilon^{4})u_2, \\ \sqrt{5}u_2'&=2u_0+(\varepsilon+\varepsilon^{4})u_1+(\varepsilon^{2}+\varepsilon^{3})u_2 \end{aligned}\right..\tag{\(T\)}\]
Let us write the square roots \Go{en-eq-417-9}{(9)} briefly as
\[\EqKey{en-eq-418-11}\sqrt{\beta_{\infty}}=t_{\infty},\quad \sqrt{\beta_{\nu}}=t_{\nu},\quad \nu=0, 1, \cdots, 4.\tag{11}\]
From the three quantities \(u\) we form the six expressions
\[\EqKey{en-eq-418-12}s_{\infty}=\sqrt{5}u_0,\quad s_{\nu}=u_0+\varepsilon^{\nu}u_1+\varepsilon^{-\nu}u_2,\quad \nu=0, 1, \cdots, 4.\tag{12}\]
Under the generating substitutions \(S\) and \(T\) of the ternary group \(\mathfrak{G}_{60}\) of substitutions on the \(u\), the \(s\) behave as follows:
\[s_{\infty}'=s_{\infty},\quad s_0'=s_1,\quad s_1'=s_2,\quad s_2'=s_3,\quad s_3'=s_4,\quad s_4'=s_0\tag{\(S\)}\]
\[s_{\infty}'=s_0,\quad s_0'=s_{\infty},\quad s_1'=s_4,\quad s_2'=-s_2,\quad s_3'=-s_3,\quad s_4'=s_1\tag{\(T\)}\]
i.e., the \(s\) behave just as the \(t\) do under the permutations \(S\), \(T\) of the roots \(\alpha\). This gives us the theorem: \emph{The bilinear combination}
\[\Omega(s, t)=s_{\infty}t_{\infty}+\sum_{\nu=0}^{4}s_{\nu}t_{\nu}\tag{13}\]
\emph{is invariant if we apply an even permutation to the \(\alpha_k\) and simultaneously apply to \(\lambda_1\), \(\lambda_2\) either of the two corresponding icosahedral substitutions, both of which give one and the same ternary substitution on the \(u\).}

If for the \(s\) we substitute their expressions \Go{en-eq-418-12}{(12)} in \(u_0\), \(u_1\), \(u_2\) and collect terms in the \(u\), then \(\Omega\) takes the form
\[\Omega=2A_0u_0+A_1u_1+A_2u_2,\tag{14}\]
\NFolio{FR2}{162}where \(2A_0\), \(A_1\), \(A_2\) are given by
\[\left\{\begin{aligned} 2A_0&=\sqrt{5}t_{\infty}+t_0+t_1+t_2+t_3+t_4, \\ A_1&=t_0+\varepsilon t_1+\varepsilon^{2}t_2+\varepsilon^{3}t_3+\varepsilon^{4}t_4, \\ A_2&=t_0+\varepsilon^{4}t_1+\varepsilon^{3}t_2+\varepsilon^{2}t_3+\varepsilon t_4. \end{aligned}\right.\tag{15}\]
We have thus constructed three functions of the fifth degree in the roots \(\alpha_k\) which in their turn undergo linear homogeneous substitutions under the even permutations of the \(\alpha_k\). If a particular permutation carries the \(u\) into \(u'\) and the \(A\) into \(A'\), we have, as we know,
\[2A_0'u_0'+A_1'u_1'+A_2'u_2'=2A_0u_0+A_1u_1+A_2u_2.\]
In this case we say that \(2A_0\), \(A_1\), \(A_2\) transform ``\emph{contragrediently}'' to \(u_0\), \(u_1\), \(u_2\). In particular, to the two ternary substitutions \(S\) and \(T\) on the \(u\) correspond the following two substitutions on \(A_0\), \(A_1\), \(A_2\):
\[A_0'=A_0,\quad A_1'=\varepsilon^{4}A_1,\quad A_2'=\varepsilon A_2\tag{\(S\)}\]
\[\left\{\begin{aligned} \sqrt{5}A_0'&=A_0+A_1+A_2, \\ \sqrt{5}A_1'&=2A_0+(\varepsilon^{2}+\varepsilon^{3})A_1+(\varepsilon+\varepsilon^{4})A_2, \\ \sqrt{5}A_2'&=2A_0+(\varepsilon+\varepsilon^{4})A_1+(\varepsilon^{2}+\varepsilon^{3})A_2. \end{aligned}\right.\tag{\(T\)}\]
\emph{We thus arrive at a group \(\mathfrak{G}_{60}\) of ternary substitutions on the \(A\) which we can derive from the corresponding substitutions on the \(u\) simply by replacing \(\varepsilon\) by \(\varepsilon^{-1}\).}

We now pass to the icosahedron on the strength of familiar results of projective geometry\Fn{One finds them developed in detail in ``Aut. Funkt.'' I, 12 ff.}. The quadratic form
\[\EqKey{en-eq-420-16}\Delta=A_0^{2}+A_1A_2\tag{16}\]
in \(A_0\), \(A_1\), \(A_2\) is invariant under the substitutions of the group \(\mathfrak{G}_{60}\). If we interpret \(A_0\), \(A_1\), \(A_2\) as homogeneous coordinates in the plane, \(\Delta=0\) represents a conic which the \(\infty^{3}\) collineations
\[\EqKey{en-eq-420-17}\left\{\begin{aligned} A_0'&=(\alpha\delta+\beta\gamma)A_0-\beta\delta A_1+\alpha\gamma A_2, \\ A_1'&=-2\gamma\delta A_0+\delta^{2}A_1-\gamma^{2}A_2, \\ A_2'&=+2\alpha\beta A_0-\beta^{2}A_1+\alpha^{2}A_2 \end{aligned}\right.\tag{17}\]
carry into itself. Here let \(\alpha\delta-\beta\gamma=1\). Then the ternary substitution \Go{en-eq-420-17}{(17)} too is unimodular.

As we know, we can represent the points of the conic in terms of a parameter \(\zeta\) by putting
\[\EqKey{en-eq-421-18}A_2:A_0:-A_1=\zeta^{2}:\zeta:1.\tag{18}\]
\NFolio{FR2}{163}We can extend this parametric representation to all points of the projective plane. To any point \(A_0\), \(A_1\), \(A_2\) of the plane correspond the two parameter values
\[\EqKey{en-eq-421-19}\zeta=\frac{-A_0+\sqrt{\Delta}}{A_1},\quad \overline{\zeta}=\frac{-A_0-\sqrt{\Delta}}{A_1}\tag{19}\]
which in the sense of \Go{en-eq-421-18}{(18)} are the parameters of the two points of contact of the tangents drawn from that point to the conic. When we apply the transformation \Go{en-eq-420-17}{(17)}, \(\zeta\) and \(\overline{\zeta}\) then undergo the substitutions
\[\zeta'=\frac{\alpha\zeta+\beta}{\gamma\zeta+\delta},\quad \overline{\zeta}'=\frac{\alpha\overline{\zeta}+\beta}{\gamma\overline{\zeta}+\delta}.\tag{20}\]
cogrediently. \emph{Under the group \(\mathfrak{G}_{60}\) of ternary substitutions on the \(A\), the quantity \(\zeta\) defined by the first of equations} \Go{en-eq-421-19}{(19)} \emph{undergoes a group \(\mathfrak{G}_{60}\) of linear fractional substitutions, and in fact the calculation shows that we are led back to the original normal form of the icosahedral group \(\mathfrak{G}_{60}\).}

To appreciate the algebraic significance of this result, observe that as a function of the \(\alpha_k\), \(\Delta\) remains unchanged under the 60 even permutations and so can be expressed rationally in terms of the coefficients of the equation of the fifth degree and the square root \(\sqrt{D}\)\Fn{Of numerical irrationalities we should need only \(\sqrt{5}\) here. Incidentally the two parameters \(m\), \(n\) introduced in \Go{en-eq-416-7}{(7)} are of course still at our disposal.}. We have thus reached the following result: \emph{Once we have adjoined the second, and this time accessory}\Fn{This follows from ``Kronecker's theorem'', which we will discuss below.} \emph{square root}
\[\sqrt{\Delta}=\sqrt{A_0^{2}+A_1A_2},\tag{21}\]
\emph{we have in}
\[\zeta=\frac{-A_0+\sqrt{A_0^{2}+A_1A_2}}{A_1}\tag{22}\]
\emph{a function of the roots \(\alpha_k\) which undergoes icosahedral substitutions under the even permutations of the \(\alpha_k\).} To proceed, we must substitute the expression \(\zeta\) for \(z\) in the icosahedral equation \Go{en-eq-154-5}{(5)} on \Go{en-f-FR2-56}{p. 56} and then express \(Z\) rationally in terms of the coefficients of the given equation and the two square roots we have adjoined. Thus we have reduced the general equation of the fifth degree to the one-parameter icosahedral equation in a second way\Fn{We have thus found a ``second method of Klein's'' for solving the equation of the fifth degree. In contrast with the first, here we adjoin the natural irrationality \(\sqrt{D}\) first and only then the accessory square root. On the relation between the two methods and for the further details of the second, see ``Ikos.'', part II, chs. 4 and 5.}.

\NFolio{FR2}{164}\Head{\SecKey{1.6-s9}\HeadMark{1.6-h423}{§ 9. System of Forms of the Ternary Icosahedral Group}§ 9. System of Forms of the Ternary Icosahedral Group.}
\Sp{Klein} puts the ``\emph{form problem}'' of the ternary group \(\mathfrak{G}_{60}\) of unimodular substitutions on the \(A\) at the center of his argument under the name ``problem of the \(A\)''. We split each of the two variable quantities \(\zeta\) and \(\overline{\zeta}\) introduced in \Go{en-eq-421-19}{(19)} on \Go{en-f-FR2-163}{p. 163} into two homogeneous variables, \(\zeta_1\), \(\zeta_2\) and \(\overline{\zeta}_1\), \(\overline{\zeta}_2\), which are to undergo the homogeneous unimodular icosahedral substitutions cogrediently. If we then put
\[\EqKey{en-eq-424-1}A_0=\frac{1}{2}(\zeta_1\overline{\zeta}_2+\zeta_2\overline{\zeta}_1),\quad A_1=-\zeta_2\overline{\zeta}_2,\quad A_2=\zeta_1\overline{\zeta}_1\tag{1}\]
the \(A_0\), \(A_1\), \(A_2\) undergo the corresponding homogeneous unimodular substitutions of the \emph{ternary icosahedral group} \(\mathfrak{G}_{60}\), whose generating substitutions \(S\), \(T\) we have already given on \Go{en-f-FR2-162}{p. 162}\Fn{Observe that in homogeneous form this ternary group is a group \(\mathfrak{G}_{60}\), while the homogeneous binary icosahedral group is a group \(\mathfrak{G}_{120}\).}.

One invariant form of the ternary group \(\mathfrak{G}_{60}\) is the quadratic form we introduced in \Go{en-eq-420-16}{(16)} on \Go{en-f-FR2-162}{p. 162}:
\[\Delta=A_0^{2}+A_1A_2.\tag{2}\]
If we interpret \(A_0\), \(A_1\), \(A_2\) as homogeneous coordinates in the plane, \(\Delta=0\) represents a conic in one-to-one correspondence with the surface of the icosahedron. \Sp{Klein} constructs further invariant forms by taking the \(6\)th, \(10\)th and \(15\)th polars\Fn{Cf. \GoV{I}{en-eq-381-6}{(6)} in \GoV{I}{en-f-FR1-130}{I, 130}.} of the icosahedral forms \(\chi\), \(\varphi\) and \(\psi\) in turn, with \(\zeta_1\), \(\zeta_2\) as the original and \(\overline{\zeta}_1\), \(\overline{\zeta}_2\) as the new variables, and then using \Go{en-eq-424-1}{(1)} to introduce the \(A\) in place of the \(\zeta\) in the resulting expressions. In this way we get three invariant forms of degrees 6, 10 and 15 in the \(A\).

We may simplify the first of these forms still further by adding a term \(\alpha\Delta^{3}\), where \(\alpha\) is a constant. We may also introduce or cancel a constant factor. In this way we find as a particularly simple form of the sixth degree
\[\Lambda(A_0, A_1, A_2)=8A_0^{4}A_1A_2-2A_0^{2}A_1^{2}A_2^{2}-A_0(A_1^{5}+A_2^{5})+A_1^{3}A_2^{3}.\tag{3}\]
Similarly we may simplify the form of the tenth degree by adding a term \((\beta\Lambda\Delta^{2}+\gamma\Delta^{5})\) with suitably chosen constants \(\beta\) and \(\gamma\). Here the simplest form proves to be
\[\left\{\begin{aligned} &M(A_0, A_1, A_2)=320A_0^{6}A_1^{2}A_2^{2}-128A_0^{5}(A_1^{5}+A_2^{5}) \\ &-160A_0^{4}A_1^{3}A_2^{3}+80A_0^{3}A_1A_2(A_1^{5}+A_2^{5})+20A_0^{2}A_1^{4}A_2^{4} \\ &-20A_0A_1^{2}A_2^{2}(A_1^{5}+A_2^{5})+(A_1^{10}+A_2^{10}+6A_1^{5}A_2^{5}) \end{aligned}\right.,\tag{4}\]
\NFolio{FR2}{165}or, if we use \(2A_0\) in place of \(A_0\) as the first variable,
\[\left\{\begin{aligned} &M(A_0, A_1, A_2)=5(2A_0)^{6}A_1^{2}A_2^{2}-4(2A_0)^{5}(A_1^{5}+A_2^{5}) \\ &\quad -10(2A_0)^{4}A_1^{3}A_2^{3}+10(2A_0)^{3}A_1A_2(A_1^{5}+A_2^{5})+5(2A_0)^{2}A_1^{4}A_2^{4} \\ &\quad -10(2A_0)A_1^{2}A_2^{2}(A_1^{5}+A_2^{5})+(A_1^{10}+A_2^{10}+6A_1^{5}A_2^{5}). \end{aligned}\right.\tag{5}\]

There is another, purely algebraic way to find these forms which at the same time brings out their geometrical meaning. It is the following. On the conic \(\Delta=0\) the curve of the sixth degree \(\Lambda=0\) cuts out a system of 12 points equivalent only to one another, and so these are the 12 vertices of the icosahedron. Now if we equate to zero each of the six linear forms
\[\EqKey{en-eq-427-6}g_{\infty}=\sqrt{5}A_0,\quad g_{\nu}=A_0+\varepsilon^{-\nu}A_1+\varepsilon^{\nu}A_2,\quad \nu=0, 1, 2, 3, 4\tag{6}\]
each cuts out on the icosahedron \(\Delta=0\) two diametrically opposite vertices. The first gives us the two poles \((0, 0, 1)\) and \((0, 1, 0)\) of the substitution \(S\) lying on the conic \(\Delta=0\). Under the substitutions \(S\) and \(T\) the linear forms \Go{en-eq-427-6}{(6)} behave as follows:
\[g_{\infty}'=g_{\infty},\quad g_0'=g_1,\quad g_1'=g_2,\quad g_2'=g_3,\quad g_3'=g_4,\quad g_4'=g_0\tag{S}\]
\[g_{\infty}'=g_0,\quad g_0'=g_{\infty},\quad g_1'=g_4,\quad g_2'=-g_2,\quad g_3'=-g_3,\quad g_4'=g_1.\tag{T}\]
It follows that the product of the six forms \Go{en-eq-427-6}{(6)} gives us an invariant form of the sixth degree. As we easily verify, this form of the sixth degree and the form \(\Lambda\) above satisfy the relation
\[\EqKey{en-eq-427-7}A_0\cdot\prod_{\nu=0}^{4}(A_0+\varepsilon^{-\nu}A_1+\varepsilon^{\nu}A_2)=-\Lambda+\Delta^{3}.\tag{7}\]

To find a similar explanation for the invariant form of the tenth degree, we construct the five quadratic forms
\[\EqKey{en-eq-428-8}\left\{\begin{aligned} k_{\nu}=4A_0^{2}-2A_1A_2&+(\eta+1)(\varepsilon^{3\nu}A_1^{2}+\varepsilon^{2\nu}A_2^{2}) \\ &-2(\eta-2)A_0(\varepsilon^{4\nu}A_1+\varepsilon^{\nu}A_2) \end{aligned}\right.\tag{8}\]
for \(\nu=0,\penalty300  1,\penalty300  2,\penalty300  3,\penalty300  4\), where \(\eta\) is the following quadratic irrationality:
\[\eta=\frac{1-i\sqrt{15}}{2}.\tag{9}\]
Equated to 0, they give five conics associated with the five conjugate divisors \(\mathfrak{G}_{12}\) of tetrahedral type. Each of these conics cuts out four face centers on the icosahedron \(\Delta=0\). Under the generating substitutions \(S\) and \(T\) of the group \(\mathfrak{G}_{60}\) the forms \Go{en-eq-428-8}{(8)} behave as follows:
\[k_0'=k_1,\quad k_1'=k_2,\quad k_2'=k_3,\quad k_3'=k_4,\quad k_4'=k_0\tag{S}\]
\[k_0'=k_0,\quad k_1'=\varrho k_2,\quad k_2'=\varrho^{2}k_1,\quad k_3'=\varrho^{2}k_4,\quad k_4'=\varrho k_3\tag{T}\]
\NFolio{FR2}{166}where \(\varrho=\frac{-1+i\sqrt{3}}{2}\). \emph{The five forms} \Go{en-eq-428-8}{(8)} \emph{are the forms of lowest degree which, under the group \(\mathfrak{G}_{60}\), undergo the 60 even permutations apart from multipliers which are cube roots of unity}\Fn{It is only when we come to the five \emph{cubic} forms \(\delta_{\nu}\) defined by \Sp{Klein} in ``Ikos.'', p. 222, that we have the 60 even permutations pure and simple. These forms give rise to Brioschi's resolvent of the fifth degree.}. As we see, the product of the five forms \Go{en-eq-428-8}{(8)} is an invariant form of the tenth degree. Equated to 0, it cuts out the 20 face centers on the icosahedron \(\Delta=0\), as does the equation \(M=0\). The product of the forms \Go{en-eq-428-8}{(8)}, expressed in terms of the forms \(\Delta\), \(\Lambda\), \(M\), is
\[\prod_{\nu=0}^{4}k_{\nu}(A_0, A_1, A_2)=-9(5\eta-1)M+480(\eta-2)\Lambda\Delta^{2}+1024\Delta^{5}.\tag{10}\]

As collineations, the 15 substitutions of period 2 are what are called \emph{``harmonic perspectivities.''} The points that correspond to themselves (poles) in such a collineation are, first, all the points of a straight line, the ``axis of perspectivity'', and further a point off the axis, the ``center of perspectivity''. The remaining points of the plane are interchanged in pairs in such a way that two corresponding points lie on a straight line with the center and are separated harmonically by this center and the point where their joining line meets the axis. With respect to the conic \(\Delta=0\) the axis is the polar of the center. The axes of perspectivity of the substitutions of period 2 contained in the group \(\mathfrak{G}_{60}\) are given by the 15 equations
\[\EqKey{en-eq-429-11}\varepsilon^{4\nu}A_1-\varepsilon^{\nu}A_2=0,\quad (1\pm\sqrt{5})A_0+\varepsilon^{4\nu}A_1+\varepsilon^{\nu}A_2=0,\quad \nu=0, 1, \cdots, 4.\tag{11}\]
We have the theorem: \emph{The product of the left sides of the 15 equations} \Go{en-eq-429-11}{(11)},
\[\left\{\begin{aligned} &N(A_0, A_1, A_2)=-(A_1^{5}-A_2^{5})\bigl(1024A_0^{10}-3840A_0^{8}A_1A_2 \\ &\quad +3840A_0^{6}A_1^{2}A_2^{2}-352A_0^{5}(A_1^{5}+A_2^{5})-1200A_0^{4}A_1^{3}A_2^{3} \\ &\quad +160A_0^{3}A_1A_2(A_1^{5}+A_2^{5})+100A_0^{2}A_1^{4}A_2^{4} \\ &\quad -10A_0A_1^{2}A_2^{2}(A_1^{5}+A_2^{5})-(A_1^{5}+A_2^{5})^{2}\bigr) \end{aligned}\right.,\tag{12}\]
\emph{or, with \(2A_0\) as the first variable,}
\[\left\{\begin{aligned} &N(A_0, A_1, A_2)=-(A_1^{5}-A_2^{5})\bigl((2A_0)^{10}-15(2A_0)^{8}A_1A_2 \\ &\quad +60(2A_0)^{6}A_1^{2}A_2^{2}-11(2A_0)^{5}(A_1^{5}+A_2^{5})-75(2A_0)^{4}A_1^{3}A_2^{3} \\ &\quad +20(2A_0)^{3}A_1A_2(A_1^{5}+A_2^{5})+25(2A_0)^{2}A_1^{4}A_2^{4} \\ &\quad -5(2A_0)A_1^{2}A_2^{2}(A_1^{5}+A_2^{5})-(A_1^{5}+A_2^{5})^{2}\bigr) \end{aligned}\right.,\tag{13}\]
\emph{is, apart from a constant factor, the only invariant form of the \(15\)th degree.} For an invariant (absolute or relative) of the \(15\)th degree, \NFolio{FR2}{167}equated to 0, gives a curve of the \(15\)th degree which cuts the icosahedron \(\Delta=0\) in a system of 30 points equivalent only to one another. There is only one such system of points, namely the 30 midpoints of the edges cut out by the 15 axes \Go{en-eq-429-11}{(11)}. Now each perspectivity carries the curve of the \(15\)th degree into itself. Hence, unless the curve includes the corresponding axis as a component, at each of the two intersections of this axis with the conic \(\Delta=0\) it must either touch the conic or have a double point. In either case the intersection of the curve of the \(15\)th degree with the conic counts twice, so that we should have 60 points of intersection instead of 30. The curve of the \(15\)th degree therefore contains one and hence all the axes of perspectivity, which proves the assertion.

It follows further without difficulty \emph{that \(N\) is an absolute invariant.} For we have another such invariant in the Jacobian determinant of \(\Delta\), \(\Lambda\) and \(M\), and by the theorem we have just proved this determinant equals \(N\) apart from a constant factor. In fact one proves the equation
\[\begin{vmatrix} \frac{\partial\Delta}{\partial A_0}, & \frac{\partial\Delta}{\partial A_1}, & \frac{\partial\Delta}{\partial A_2} \\[7pt] \frac{\partial\Lambda}{\partial A_0}, & \frac{\partial\Lambda}{\partial A_1}, & \frac{\partial\Lambda}{\partial A_2} \\[7pt] \frac{\partial M}{\partial A_0}, & \frac{\partial M}{\partial A_1}, & \frac{\partial M}{\partial A_2} \end{vmatrix}=-10N(A_0, A_1, A_2).\tag{14}\]

We now have the theorem: \emph{In \(\Delta\), \(\Lambda\), \(M\) and \(N\) we have the full system of invariant forms of the ternary icosahedral group \(\mathfrak{G}_{60}\). We can express all invariant forms of the group \(\mathfrak{G}_{60}\) as polynomials in these forms.} Given any form, first take out the highest power of \(\Delta\) that divides it. The other factor \(\Phi\) is then also an invariant, and indeed an absolute one\Fn{For under \(S\) and \(T\) we have \(\Phi'=\varepsilon^{\nu}\Phi\) and \(\Phi'=\pm\Phi\) for \(\Phi\), respectively, and \(\pm\varepsilon^{\nu}\) must be a cube root of unity since \(S\cdot T\) has period 3. Thus \(\pm\varepsilon^{\nu}=1\), which proves the assertion.}. The curve \(\Phi=0\) cuts out an invariant system of points on the icosahedron \(\Delta=0\). Let it consist of the vertices of the icosahedron counted \(\lambda\) times, the face centers counted \(\mu\) times, the midpoints of the edges counted \(\nu\) times and further a certain number of systems of 60 equivalent points each, each system counted with a certain multiplicity \(\varkappa_{i}\). Now we can cut out each of these last systems, counted once, by a curve of the \(30\)th degree, \(\alpha\Lambda^{5}+\beta M^{3}=0\), if we choose the parameters \(\alpha\), \(\beta\) suitably. We can then build up an equation
\[\EqKey{en-eq-431-15}\Lambda^{\lambda}M^{\mu}N^{\nu}\prod_{i}(\alpha_{i}\Lambda^{5}+\beta_{i}M^{3})^{\varkappa_{i}}=0\tag{15}\]
\NFolio{FR2}{168}by which we cut out on the conic \(\Delta=0\) precisely the same system of points as by \(\Phi=0\). Now if \(\Phi\) is not already identical, apart from a constant factor, with the left side of equation \Go{en-eq-431-15}{(15)}, we choose any further point on the icosahedron \(\Delta=0\). At this point the left side of equation \Go{en-eq-431-15}{(15)} and the form \(\Phi\) will then both have values different from 0. We can then find a finite constant \(C\) different from 0 such that the equation
\[\EqKey{en-eq-431-16}\Phi-C\Lambda^{\lambda}M^{\mu}N^{\nu}\prod_{i}(\alpha_{i}\Lambda^{5}+\beta_{i}M^{3})^{\varkappa_{i}}=0\tag{16}\]
holds for the point chosen. Equation \Go{en-eq-431-16}{(16)}, which does not vanish identically, then represents a curve which cuts out one point too many for its degree on the conic \(\Delta=0\), namely the point we have just chosen, and hence must contain this conic as a component. Let the factor \(\Delta\) occur in all \(\delta\) times on the left of equation \Go{en-eq-431-16}{(16)}. We must then put
\[\Phi=C\Lambda^{\lambda}M^{\mu}N^{\nu}\prod_{i}(\alpha_{i}\Lambda^{5}+\beta_{i}M^{3})^{\varkappa_{i}}+\Delta^{\delta}\cdot\Phi_1,\tag{17}\]
where \(\Phi_1\) is an invariant form of the group \(\mathfrak{G}_{60}\) of lower degree than \(\Phi\). Applying the same argument to \(\Phi_1\) and repeating the process if necessary, we arrive at a proof of the theorem.

The curve of the \(30\)th degree \(\alpha\Lambda^{5}+\beta M^{3}=0\) with nonvanishing \(\alpha\), \(\beta\) cuts the conic in general in 60 distinct points. Only for a certain ratio \(\alpha:\beta\) do these 60 points coincide in pairs at the 30 midpoints of the edges of the icosahedron. One of these points has the coordinates \(A_0=i\), \(A_1=A_2=1\). By requiring it to lie on the curve of the \(30\)th degree, we find that the 60 points coincide in pairs for \(\alpha=12^{3}\), \(\beta=-1\). The curve \(N^{2}=0\) gives exactly the same intersection with the conic \(\Delta=0\). Since one can further show that the equation
\[\EqKey{en-eq-432-18}N^{2}+1728\Lambda^{5}-M^{3}=0\tag{18}\]
also holds for one more point \(A_0=A_1=0\), \(A_2=1\) of the conic, it follows that on the left of \Go{en-eq-432-18}{(18)} we have a form divisible by \(\Delta\):
\[\EqKey{en-eq-432-19}N^{2}+1728\Lambda^{5}-M^{3}=\Delta\Phi_1.\tag{19}\]
Now express the form \(\Phi_1\) in the system of forms \(\Delta\), \(\Lambda\), \(\cdots\). To begin with, we have to allow for 11 terms. Most of these terms drop out, however, since the powers \(A_0^{30}\), \(A_0^{28}\), \(A_0^{25}\), \(A_0^{23}\) do not occur on the left of \Go{en-eq-432-19}{(19)}. We are thus left with
\[\begin{aligned} N^{2}+1728\Lambda^{5}-M^{3}=\alpha M^{2}\Delta^{5}+\beta\Lambda^{2}M\Delta^{4}+\gamma\Lambda^{4}\Delta^{3}&+\delta\Lambda M^{2}\Delta^{2} \\ &+\varepsilon\Lambda^{3}M\Delta. \end{aligned}\]
\NFolio{FR2}{169}We find the coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\cdots\) very easily by substituting the expressions for \(\Lambda\), \(M\), \(\cdots\) in terms of the \(A\) and comparing coefficients on the right and left. We have the theorem: \emph{We can express the square of the form \(N\) in terms of the other forms of the system as follows:}
\[\begin{aligned} N^{2}=-1728\Lambda^{5}+M^{3}&+64M^{2}\Delta^{5}-640\Lambda^{2}M\Delta^{4} \\ &+1600\Lambda^{4}\Delta^{3}-80\Lambda M^{2}\Delta^{2}+720\Lambda^{3}M\Delta. \end{aligned}\tag{20}\]
If we wish to confine ourselves to the icosahedron \(\Delta=0\), we have to put \(\overline{\zeta}=\zeta\), so that the following equations take the place of \Go{en-eq-424-1}{(1)}:
\[A_0=\zeta_1\zeta_2,\quad A_1=-\zeta_2^{2},\quad A_2=\zeta_1^{2}.\tag{21}\]
The three forms \(\Lambda\), \(M\) and \(N\) then give us back the icosahedral forms \(\chi\), \(\varphi\) and \(\psi\):
\[\left\{\begin{aligned} \Lambda(A_0, A_1, A_2)&=-\chi(\zeta_1, \zeta_2), \\ M(A_0, A_1, A_2)&=\varphi(\zeta_1, \zeta_2), \\ N(A_0, A_1, A_2)&=\psi(\zeta_1, \zeta_2). \end{aligned}\right.\tag{22}\]

\Head{\SecKey{1.6-s10}\HeadMark{1.6-h433}{§ 10. The Jacobi Equation of the Sixth Degree}§ 10. The Jacobi Equation of the Sixth Degree.}
The function \(A_0\) of the fifth degree in the roots \(\alpha\) of the given general equation of the fifth degree remains unchanged under the permutation \(S\), while the permutation \(U\) changes the sign of \(A_0\). Indeed, under \(U\) the expressions \(t\) defined in \Go{en-eq-418-11}{(11)} on \Go{en-f-FR2-161}{p. 161} undergo the substitution
\[t_{\infty}'=-t_{\infty},\quad t_0'=-t_4,\quad t_1'=-t_3,\quad t_2'=-t_2,\quad t_3'=-t_1,\quad t_4'=-t_0.\]
Thus \(A_0^{2}\) belongs to the dihedral group \(\mathfrak{G}_{10}\) generated by \(S\) and \(U\). The resolvent of the sixth degree of the equation of the fifth degree that we now propose to set up is to have
\[\gamma_{\infty}=5A_0^{2}\tag{1}\]
as a first root, and its remaining roots \(\gamma_0\), \(\gamma_1\), \(\cdots\), \(\gamma_4\) are to arise from \(\gamma_{\infty}\) by the permutations \(T\), \(ST\), \(\cdots\), \(S^{4}T\). From the action of \(S\) and \(T\) on the \(A\) we then have the theorem: \emph{We can express the square roots of the six solutions \(\gamma\) of the resolvent of the sixth degree we are to set up in terms of the three quantities \(A\) as follows:}
\[\sqrt{\gamma_{\infty}}=\sqrt{5}A_0,\quad \sqrt{\gamma_{\nu}}=A_0+\varepsilon^{\nu}A_1+\varepsilon^{-\nu}A_2,\quad \nu=0, 1, \cdots, 4\tag{2}\]
\emph{the resolvent is accordingly a ``Jacobi equation'' of the sixth degree}\Fn{Cf. the definition of the Jacobi equations on \Go{en-f-FR2-71}{pp. 71} ff.}.

The coefficients of this resolvent of the sixth degree are forms of the ternary group \(\mathfrak{G}_{60}\) and as such expressible in terms of \(\Delta\), \(\Lambda\), \(\cdots\). We write the resolvent in the form
\[\EqKey{en-eq-435-3}z^{6}+a_1z^{5}+a_2z^{4}+a_3z^{3}+a_4z^{2}+a_5z+a_6=0\tag{3}\]
\NFolio{FR2}{170}and express the power sums of its roots,
\[p_k=5^{k}A_0^{2k}+\sum_{\nu=0}^{4}(A_0+\varepsilon^{\nu}A_1+\varepsilon^{4\nu}A_2)^{2k}\]
as polynomials in the forms \(\Delta\), \(\Lambda\), \(M\). A short calculation gives us for the first five power sums
\[\begin{aligned} &p_1=10\Delta,\quad p_2=30\Delta^{2},\quad p_3=10(13\Delta^{3}-3\Lambda), \\ &p_4=70\Delta(9\Delta^{3}-4\Lambda),\quad p_5=10\Delta^{2}(313\Delta^{3}-190\Lambda)+5M. \end{aligned}\]
We now calculate the first five coefficients of equation \Go{en-eq-435-3}{(3)} by formulas \GoV{I}{en-eq-315-9}{(9)} in \GoV{I}{en-f-FR1-102}{I, 102}. For the constant term take the product of the roots \(\gamma\), and thus five times the square of the left side of equation \Go{en-eq-427-7}{(7)} on \Go{en-f-FR2-165}{p. 165}. We find
\[\begin{gathered} a_1=-10\Delta,\quad a_2=35\Delta^{2},\quad a_3=-60\Delta^{3}+10\Lambda, \\ a_4=55\Delta^{4}-30\Delta\Lambda,\quad a_5=-26\Delta^{5}+30\Delta^{2}\Lambda-M, \\ a_6=5\Delta^{6}-10\Delta^{3}\Lambda+5\Lambda^{2}. \end{gathered}\]
From this we see that we can give the resolvent a simpler form if we introduce \((z-\Delta)\) in place of our former \(z\) as the unknown. In fact we have the theorem: \emph{The resolvent of the sixth degree of the general equation of the fifth degree corresponding to the functions \(\gamma\) we have defined is}
\[\EqKey{en-eq-435-4}\left\{\begin{aligned} (z-\Delta)^{6}-4\Delta(z-\Delta)^{5}&+10\Lambda(z-\Delta)^{3}-M(z-\Delta) \\ &+(5\Lambda^{2}-\Delta M)=0, \end{aligned}\right.\tag{4}\]
\emph{where \(\Delta\), \(\Lambda\) and \(M\) are the invariant forms of the ternary group \(\mathfrak{G}_{60}\) which we can express rationally in terms of the coefficients of the given equation and the square root \(\sqrt{D}\).}

Since we are still free to choose the two quantities \(m\) and \(n\) introduced in \Go{en-eq-416-7}{(7)} on \Go{en-f-FR2-160}{p. 160}, we are dealing here with a family of resolvents of the sixth degree. Accordingly, with \(m\), \(n\) left undetermined, we call the equation \Go{en-eq-435-4}{(4)} we have found the \emph{general Jacobi equation of the sixth degree.} \Sp{Kronecker} now took the important step of passing from here to a ``special'' Jacobi equation, which gave him a connection with Jacobi's multiplier equation for the transformation of degree five of elliptic functions\Fn{The route we have before us here is ``Kronecker's method of solving the general equation of the fifth degree'' proper, as he outlined it as early as 1858 in his letter to Hermite. \Sp{Brioschi} both treated ``Kronecker's method'' in detail and then, following Hermite, returned to the resolvent of the fifth degree which later took his name (cf. \Go{en-f-FR2-152}{p. 152}).}. In our notation the task is \emph{to choose \(m\) and \(n\) so that \(\Delta\) vanishes.} Now \(\Delta\) is a quadratic form in \(m\), \(n\) whose \NFolio{FR2}{171}coefficients we can express rationally in terms of the coefficients of the equation of the fifth degree and \(\sqrt{D}\). Thus in \(\Delta=0\) we have a quadratic equation for the ratio \(m:n\). We arrive at the theorem: \emph{Once we have adjoined a second square root which, by the theorem of Kronecker already mentioned on} \Go{en-f-FR2-163}{p. 163}, \emph{must be accessory, we can reduce the general Jacobi equation} \Go{en-eq-435-4}{(4)} \emph{to a special Jacobi equation} with \(\Delta=0\), \emph{that is, to the equation}
\[z^{6}+10\Lambda z^{3}-Mz+5\Lambda^{2}=0,\tag{5}\]
\emph{which in turn takes us straight back to the resolvent} \Go{en-eq-190-7}{(7)} on \Go{en-f-FR2-70}{p. 70} \emph{of the icosahedral equation and so, by} \Go{en-f-FR2-98}{pp. 98} ff., \emph{can be solved by modular functions.}

\Head{\SecKey{1.6-s11}\HeadMark{1.6-h437}{§ 11. Some Lemmas}§ 11. Some Lemmas.}
We were able to transform the general equation of the fifth degree into one with only \emph{one} parameter after adjoining two square roots, one of which is ``accessory''. As early as 1861 \Sp{Kronecker}\Fn{Cf. the ``Algebraischen Mitteilungen'' in the Monatsber. der Berl. Akad. for 1861.} asserted \emph{that it is impossible to transform the general equation of the fifth degree into a ``one-parameter'' equation by the use of ``natural'' irrationalities alone.}

We base the proof of this ``theorem of Kronecker'' on several lemmas. The first is the following theorem of \Sp{Lüroth}\Fn{Cf. his paper ``Beweis eines Satzes über rationale Kurven''\Qm{21}, Math. Ann., vol. 9 (1875).}\Qt{21}{``Proof of a theorem on rational curves''}. \emph{If}
\[\EqKey{en-eq-439-1}x_1=\frac{\varphi_1(s)}{\psi_1(s)},\quad x_2=\frac{\varphi_2(s)}{\psi_2(s)}\tag{1}\]
\emph{are two rational functions of \(s\), where \(\varphi_1(s)\) and \(\psi_1(s)\) and likewise \(\varphi_2(s)\), \(\psi_2(s)\) are in each case coprime polynomials, not both of degree 0, i.e., constant, we can construct a rational function \(\lambda\) of \(x_1\), \(x_2\),}
\[\EqKey{en-eq-439-2}\lambda=R(x_1, x_2)\tag{2}\]
\emph{in terms of which we can express both \(x_1\) and \(x_2\) rationally:}
\[\EqKey{en-eq-439-3}x_1=R_1(\lambda),\quad x_2=R_2(\lambda).\tag{3}\]

To prove this theorem we introduce a second variable \(t\) independent of \(s\) and denote the values of the functions \Go{en-eq-439-1}{(1)} for the argument \(t\) by \(y_1\), \(y_2\):
\[y_1=\frac{\varphi_1(t)}{\psi_1(t)},\quad y_2=\frac{\varphi_2(t)}{\psi_2(t)}.\tag{4}\]
\NFolio{FR2}{172}Then in
\[\EqKey{en-eq-440-5}\varphi_i(s)\psi_i(t)-\psi_i(s)\varphi_i(t)=X_i(s, t),\quad i=1, 2\tag{5}\]
we have two polynomials in the two variables \(s\), \(t\), each different from the zero polynomial. As in \GoV{I}{en-f-FR1-44}{I, 44}, we think of these functions as split into their irreducible factors, and call the product of all the factors common to \(X_1\) and \(X_2\), each containing both \(s\) and \(t\), the ``greatest common divisor'' of \(X_1\) and \(X_2\). Let us denote it by \(D(s, t)\) and put
\[\EqKey{en-eq-440-6}X_1(s, t)=D(s, t)\chi_1(s, t),\quad X_2(s, t)=D(s, t)\chi_2(s, t),\tag{6}\]
where \(\chi_1(s, t)\) and \(\chi_2(s, t)\) are two polynomials which no longer have a factor containing both \(s\) and \(t\) in common. So far we have defined \(D(s, t)\) only up to a constant factor different from 0. For definiteness let us suppose we have chosen this factor in some way.

When we interchange \(s\) and \(t\), \(X_i(s, t)\) changes sign:
\[X_1(s, t)=-D(t, s)\chi_1(t, s),\quad X_2(s, t)=-D(t, s)\chi_2(t, s).\]
Thus \(D(t, s)\) is again a common divisor of \(X_1\), \(X_2\), and indeed a greatest common divisor, since otherwise \(\chi_1\) and \(\chi_2\) would still have a factor containing \(s\) and \(t\) in common. It follows that \(D(t, s)\) equals \(D(s, t)\) apart from a constant factor. This factor can only be \(\pm 1\), since interchanging \(s\) and \(t\) twice brings us back to \(D(s, t)\). If, however, \(D(t, s)=D(s, t)\), it would follow that
\[\chi_i(t, s)=-\chi_i(s, t)\]
and so \(\chi_i(s, s)=0\), i.e., \(\chi_i(s, t)\) as a function of \(t\) would vanish for \(t=s\) and hence be divisible by \((t-s)\), contrary to the fact that \(\chi_1(s, t)\) and \(\chi_2(s, t)\) have no factor containing \(s\) and \(t\) in common. Hence
\[D(t, s)=-D(s, t).\tag{7}\]
The polynomial \(D(s, t)\) thus contains the factor \((s-t)\) and has one and the same degree \(m\geqq 1\) in \(s\) and \(t\).

To calculate the common divisor \(D(s, t)\) in practice, we can use the familiar ``algorithm of the greatest common factor'' (cf. \GoV{I}{en-f-FR1-13}{I, 13} ff.). Here we must give one of the two variables, say \(t\), precedence and admit in our calculations fractional rational functions of \(s\) as well. Giving \(t\) precedence, then, write
\[\EqKey{en-eq-442-8}\left\{\begin{aligned} X_1(t)&=a_0t^{k}+a_1t^{k-1}+\cdots+a_k, \\ X_2(t)&=b_0t^{l}+b_1t^{l-1}+\cdots+b_l, \end{aligned}\right.\tag{8}\]
where the \(a\), \(b\) are polynomials in \(s\). If, say, \(k\geqq l\), we begin by dividing \(X_1(t)\) by \(X_2(t)\) and get
\[X_1(t)=Q(t)X_2(t)+P(t)\]
\NFolio{FR2}{173}where \(Q(t)\) is the quotient and \(P(t)\) the remainder. Clearly, if we multiply \(P(t)\) by a suitable polynomial in \(s\) alone, we have a polynomial in \(s\), \(t\) again divisible by \(D(s, t)\). Continuing the process, we get the greatest common divisor, as in \GoV{I}{en-f-FR1-14}{I, 14}, from the next to last remainder. Here, of course, we must first clear its denominators by multiplying by a polynomial in \(s\) alone.

This last consideration lets us say something further of importance about the structure of the common divisor \(D(s, t)\). Once we admit fractional rational functions of \(s\) in the calculation, we may as well start the process of division with the two functions
\[-\frac{X_1(t)}{\psi_1(s)}=\varphi_1(t)-x_1\psi_1(t),\quad -\frac{X_2(t)}{\psi_2(s)}=\varphi_2(t)-x_2\psi_2(t)\]
in place of the functions \Go{en-eq-442-8}{(8)}. The next to last remainder is then a polynomial of degree \(m\) in \(t\) whose coefficients are rational functions of \(x_1\), \(x_2\). We call this remainder \(f(t, x_1, x_2)\). To get the divisor \(D(s, t)\) from it we have to multiply it by a certain polynomial \(g(s)\) in \(s\) alone:
\[D(s, t)=g(s)f(t, x_1, x_2).\tag{9}\]

Now let \(\alpha\) and \(\beta\) be any two rational numbers for which the two functions \(D(s, \alpha)\) and \(D(s, \beta)\) of degree \(m\) are not identical. Then in the quotient
\[\lambda=\frac{D(s, \alpha)}{D(s, \beta)}=\frac{f(\alpha, x_1, x_2)}{f(\beta, x_1, x_2)}=R(x_1, x_2)\tag{10}\]
we have a rational function of \(x_1\), \(x_2\) whose coefficients belong to the field of the coefficients of the functions \Go{en-eq-439-1}{(1)}. We assert that we have now found the function we proposed to construct in \Go{en-eq-439-2}{(2)}.

To show this we substitute an arbitrary value \(s_1\) for \(s\) and consider the equation \(D(s_1, t)=0\) of degree \(m\) in \(t\), which at any rate has the solution \(t=s_1\). Let the full set of its solutions be
\[\EqKey{en-eq-445-11}t=s_1, s_2, \cdots, s_m.\tag{11}\]
Since \(D(s, t)\) divides both functions \Go{en-eq-440-5}{(5)}, we then have
\[\begin{aligned} \varphi_i(s_1)\psi_i(s_{\nu})-\varphi_i(s_{\nu})\psi_i(s_1)&=0, \\ \varphi_i(s_1)\psi_i(s_{\mu})-\varphi_i(s_{\mu})\psi_i(s_1)&=0, \end{aligned}\quad \mu, \nu=1, 2, \cdots, m\]
two equations from which we easily deduce further \NFolio{FR2}{174}that
\[\EqKey{en-eq-445-12}\left\{\begin{aligned} \varphi_i(s_1)\bigl(\varphi_i(s_{\mu})\psi_i(s_{\nu})-\varphi_i(s_{\nu})\psi_i(s_{\mu})\bigr)&=0, \\ \psi_i(s_1)\bigl(\varphi_i(s_{\mu})\psi_i(s_{\nu})-\varphi_i(s_{\nu})\psi_i(s_{\mu})\bigr)&=0 \end{aligned}\right..\tag{12}\]
But \(\varphi_i(s)\) and \(\psi_i(s)\), being coprime, do not vanish together for \(s=s_1\). Hence the expression in parentheses in \Go{en-eq-445-12}{(12)} equals 0:
\[\varphi_i(s_{\mu})\psi_i(s_{\nu})-\varphi_i(s_{\nu})\psi_i(s_{\mu})=X_i(s_{\mu}, s_{\nu})=0,\quad i=1, 2\tag{13}\]
so that the two functions \(X_1(s, t)\) and \(X_2(s, t)\) always vanish when we put any two roots \Go{en-eq-445-11}{(11)} of the equation \(D(s_1, t)=0\) in place of the arguments. From this we may conclude that the factor of the two functions \(X_i\) which vanishes for \(s=s_{\mu}\), \(t=s_{\nu}\) must be the greatest common divisor \(D(s, t)\). For otherwise the two coprime functions \(\chi_i(s, t)\) introduced in \Go{en-eq-440-6}{(6)} would have to vanish for \(s_{\mu}\), \(s_{\nu}\). Now by \GoV{I}{en-eq-157-4}{(4)} in \GoV{I}{en-f-FR1-47}{I, 47} there are two polynomials \(F(s, t)\), \(\Phi(s, t)\) which in
\[F(s, t)\chi_1(s, t)+\Phi(s, t)\chi_2(s, t)=\omega(s)\]
give a polynomial \(\omega(s)\) in \(s\) alone. Thus if the functions \(\chi_i(s, t)\) were to vanish together for \(s_{\mu}\), \(s_{\nu}\), \(s_{\mu}\) would be restricted to the finitely many solutions of \(\omega(s)=0\). Hence \(D(s_{\mu}, s_{\nu})\neq 0\) could hold at most for finitely many sets of solutions \Go{en-eq-445-11}{(11)}\Fn{Observe that we can choose \(s_1\) arbitrarily but that the choice of \(s_1\) fixes the set of solutions \Go{en-eq-445-11}{(11)}.}. But the continuity of \(D(s, t)\) rules this out, so that we have the equation
\[D(s_{\mu}, s_{\nu})=0,\quad \mu, \nu=1, 2, \cdots, m.\tag{14}\]

Thus for our system of quantities \Go{en-eq-445-11}{(11)} the \(m\) equations
\[D(s_1, t)=0,\quad D(s_2, t)=0,\quad \cdots,\quad D(s_m, t)=0\]
of degree \(m\) in the unknown \(t\) all have one and the same set of solutions. Accordingly, write
\[\EqKey{en-eq-446-15}D(s, t)=h(s)\cdot D_1(s, t)\tag{15}\]
where \(h(s)\) stands for the coefficient of \(t^{m}\) in the equation \(D(s, t)=0\). Then for any one system \Go{en-eq-445-11}{(11)} the \(m\) polynomials \(D_1(s_1, t)\), \(D_1(s_2, t)\), \(D_1(s_3, t)\), \(\cdots\), \(D_1(s_m, t)\) in \(t\) will have equal coefficients and hence be identical. In particular for the two rational numbers \(\alpha\), \(\beta\) chosen above we have
\[\left\{\begin{aligned} D_1(s_1, \alpha)=D_1(s_2, \alpha)=\cdots=D_1(s_m, \alpha), \\ D_1(s_1, \beta)=D_1(s_2, \beta)=\cdots=D_1(s_m, \beta), \end{aligned}\right.\tag{16}\]
from which, on the strength of \Go{en-eq-446-15}{(15)}, we get the equations
\[\frac{D(s_1, \alpha)}{D(s_1, \beta)}=\frac{D(s_2, \alpha)}{D(s_2, \beta)}=\cdots=\frac{D(s_m, \alpha)}{D(s_m, \beta)}.\tag{17}\]
\NFolio{FR2}{175}From this we infer the following theorem: The \(m\) solutions of the equation of degree \(m\) in \(s\),
\[\EqKey{en-eq-446-18}D(s, \alpha)-\lambda D(s, \beta)=0\tag{18}\]
with parameter \(\lambda\), likewise always form a system \Go{en-eq-445-11}{(11)} of associated values \(s_1\), \(s_2\), \(\cdots\), \(s_m\).

For each such system of values \Go{en-eq-445-11}{(11)} the equations
\[X_i(s_{\nu}, s_1)=0,\quad \varphi_i(s_{\nu})\psi_i(s_1)-\varphi_i(s_1)\psi_i(s_{\nu})=0\]
now give us
\[x_i=\frac{\varphi_i(s_1)}{\psi_i(s_1)}=\frac{\varphi_i(s_2)}{\psi_i(s_2)}=\cdots=\frac{\varphi_i(s_m)}{\psi_i(s_m)}\]
from which we further conclude
\[x_i=\frac{1}{m}\sum_{\nu=1}^{m}\frac{\varphi_i(s_{\nu})}{\psi_i(s_{\nu})},\quad i=1, 2.\]
Thus \(x_1\), \(x_2\) are symmetric functions of the roots of equation \Go{en-eq-446-18}{(18)} of degree \(m\) and hence rational functions of the coefficients of this equation, i.e., rational functions of \(\lambda\). The coefficients of these rational functions belong to the field of the coefficients of the functions \Go{en-eq-439-1}{(1)}. We have thus actually found the expressions \Go{en-eq-439-3}{(3)} for \(x_1\), \(x_2\) asserted in the theorem we set out to prove.

Next comes the ``generalized theorem of Lüroth'': \emph{Given \(n\geqq 2\) rational functions of \(s\),}
\[\EqKey{en-eq-448-19}x_1=\frac{\varphi_1(s)}{\psi_1(s)},\quad x_2=\frac{\varphi_2(s)}{\psi_2(s)},\quad \cdots,\quad x_n=\frac{\varphi_n(s)}{\psi_n(s)},\tag{19}\]
\emph{where in each quotient the numerator and denominator are coprime polynomials, not both of degree 0, we can construct a rational function}
\[\lambda=R(x_1, x_2, \cdots, x_n)\tag{20}\]
\emph{in terms of which we can express \(x_1\), \(x_2\), \(\cdots\), \(x_n\) all rationally.}

We can prove this by mathematical induction. Suppose the theorem holds for \((n-1)\) of the functions \Go{en-eq-448-19}{(19)}. We can thus give a nonconstant rational function
\[\EqKey{en-eq-449-21}\mu=P(x_1, x_2, \cdots, x_{n-1})\tag{21}\]
in terms of which \(x_1\), \(x_2\), \(\cdots\), \(x_{n-1}\) are rational:
\[x_1=P_1(\mu),\quad x_2=P_2(\mu),\quad \cdots,\quad x_{n-1}=P_{n-1}(\mu).\tag{22}\]
We then have
\[\mu=\frac{\varphi(s)}{\psi(s)},\quad x_n=\frac{\varphi_n(s)}{\psi_n(s)}\tag{23}\]
\NFolio{FR2}{176}where we get the first equation from \Go{en-eq-449-21}{(21)} by substituting the expressions \Go{en-eq-448-19}{(19)} for \(x_1\), \(x_2\), \(\cdots\), \(x_{n-1}\). By the theorem already proved for \(n=2\) there is now a rational function
\[\lambda=Q(\mu, x_n)\]
in terms of which we can in turn express \(\mu\) and \(x_n\) rationally:
\[\mu=Q_1(\lambda),\quad x_n=R_n(\lambda).\]
From the foregoing equations it further follows that
\[\begin{gathered} \lambda=Q\bigl(P(x_1, x_2, \cdots, x_{n-1}), x_n\bigr)=R(x_1, x_2, \cdots, x_n), \\ x_1=P_1\bigl(Q_1(\lambda)\bigr)=R_1(\lambda), \cdots, x_{n-1}=P_{n-1}\bigl(Q_1(\lambda)\bigr)=R_{n-1}(\lambda), \\ x_n=R_n(\lambda), \end{gathered}\]
which proves the generalized theorem of Lüroth. Here too the coefficients of the functions \(R\) belong to the field given by the coefficients of the functions \Go{en-eq-448-19}{(19)}.

It is easy to prove the following second lemma: \emph{If each of the two quantities \(x\), \(y\) is a rational function of the other, they are linear functions of one another.} Let us then put
\[\EqKey{en-eq-450-24}y=\frac{f(x)}{g(x)},\quad x=\frac{\varphi(y)}{\psi(y)}\tag{24}\]
where in both cases the numerator and denominator are coprime polynomials. The second equation gives \(\varphi(y)-x\psi(y)=0\) and, on arranging in descending powers of \(y\), let it read
\[a_0y^{m}+a_1y^{m-1}+\cdots+a_m=0\]
where the coefficients \(a\) are linear functions of \(x\). If we substitute for \(y\) its expression in terms of \(x\) given by the first equation \Go{en-eq-450-24}{(24)}, we find
\[a_0f(x)^{m}+a_1f(x)^{m-1}g(x)+\cdots+a_mg(x)^{m}=0\]
as an identity in \(x\). Writing this equation in the form
\[-a_0f(x)^{m}=g(x)\bigl(a_1f(x)^{m-1}+a_2f(x)^{m-2}g(x)+\cdots+a_mg(x)^{m-1}\bigr)\]
we see that \(g(x)\) divides \(a_0f(x)^{m}\). But since \(f(x)\) and \(g(x)\) are coprime, \(g(x)\) divides the linear function \(a_0\) and so is itself linear or constant. In the same way it follows from
\[-a_mg(x)^{m}=f(x)\bigl(a_0f(x)^{m-1}+a_1f(x)^{m-2}g(x)+\cdots+a_{m-1}g(x)^{m-1}\bigr)\]
that \(f(x)\) too is linear or constant, which proves the theorem.

\Head{\SecKey{1.6-s12}\HeadMark{1.6-h451}{§ 12. Resolvents with One Parameter}§ 12. Resolvents with One Parameter.}
Suppose we are given the general equation of any degree \(m\geqq 5\),
\[\EqKey{en-eq-452-1}z^{m}+a_1z^{m-1}+a_2z^{m-2}+\cdots+a_m=0\tag{1}\]
\NFolio{FR2}{177}whose roots we denote by \(z_1\), \(z_2\), \(\cdots\), \(z_m\) to bring out more clearly that they vary independently. Thus here we must also take the coefficients \(a_1\), \(a_2\), \(\cdots\), \(a_m\) as independent variables. Let us further adjoin to the function field \((\mathfrak{R},\penalty300  a_1,\penalty300  a_2,\penalty300  \cdots,\penalty300  a_m)\) the square root \(\sqrt{D}\) of the discriminant of the equation. This reduces the Galois group of equation \Go{en-eq-452-1}{(1)} to the alternating group \(\mathfrak{G}_{\frac{1}{2}m!}\). In asking whether there exists a resolvent
\[\EqKey{en-eq-452-2}f(x, p)=0\tag{2}\]
with a single parameter \(p\), whose coefficients are thus rational functions of \(p\) with numerical coefficients, we take the view that we may adjoin ``numerical'' irrationalities without restriction. As for the dependence on the variables \(z_1\), \(z_2\), \(\cdots\), \(z_m\), on the other hand, we are to admit only ``natural'' irrationalities, i.e., rational functions of \(z_1\), \(z_2\), \(\cdots\), \(z_m\). Thus a first root \(x\) of the resolvent \Go{en-eq-452-2}{(2)} is to be a rational function
\[\EqKey{en-eq-452-3}x=g(z_1, z_2, \cdots, z_m)\tag{3}\]
with arbitrary numerical coefficients. This function must not already belong to the alternating group \(\mathfrak{G}_{\frac{1}{2}m!}\), since otherwise in \Go{en-eq-452-2}{(2)} we should have a ``partial resolvent'' of the first degree, and solving it would not be equivalent to solving equation \Go{en-eq-452-1}{(1)}. Let the permutations of the group \(\mathfrak{G}_{\frac{1}{2}m!}\) carry the function \Go{en-eq-452-3}{(3)} into \(n>1\) distinct functions, which are then the solutions of the resolvent \Go{en-eq-452-2}{(2)} of degree \(n\). Let us denote them by \(x_1=x\), \(x_2\), \(x_3\), \(\cdots\), \(x_n\). Once we have adjoined \(\sqrt{D}\) we know the parameter \(p\) by rational operations. As a rational function of the roots \(z\) we write it
\[p=\chi(z_1, z_2, \cdots, z_m).\tag{4}\]

With the help of the theorems of the preceding section we can now draw several important conclusions from these assumptions. Let the permutations of the group \(\mathfrak{G}_{\frac{1}{2}m!}\) carry equation \Go{en-eq-452-3}{(3)} into the \(n\) distinct equations
\[\EqKey{en-eq-453-5}x_k=g_k(z_1, z_2, \cdots, z_m),\quad k=1, 2, \cdots, n\tag{5}\]
where for \(k=1\) we have equation \Go{en-eq-452-3}{(3)} itself. Let
\[\EqKey{en-eq-453-6}F(x_1, x_2, \cdots, x_n)\tag{6}\]
be a rational function of the \(x\) and hence of the \(z\). We make it a rational function of a single variable \(s\) by substituting for the \(z\) the following rational functions of \(s\):
\[\EqKey{en-eq-453-7}z_1=h_1(s),\quad z_2=h_2(s),\quad \cdots,\quad z_m=h_m(s).\tag{7}\]
\NFolio{FR2}{178}Suppose that as a rational function of \(s\) the function \Go{en-eq-453-6}{(6)} vanishes identically. On the other hand, let
\[\EqKey{en-eq-453-8}p=\chi\bigl(h_1(s), h_2(s), \cdots, h_m(s)\bigr)\tag{8}\]
be a rational function of \(s\) not identically equal to a constant. Under these circumstances we can prove \emph{that the function} \Go{en-eq-453-6}{(6)} \emph{must vanish identically even as a function of the ``independent'' variables \(z_1\), \(z_2\), \(\cdots\), \(z_m\).}

To show this we call in the monodromy group of equation \Go{en-eq-452-2}{(2)}, to which the Galois group of this equation reduces on adjoining suitable numerical irrationalities if need be. We apply the permutations of the monodromy group
\[\EqKey{en-eq-454-9}\begin{pmatrix} x_1, & x_2, & \cdots, & x_n \\ x_{i_1}, & x_{i_2}, & \cdots, & x_{i_n} \end{pmatrix}\tag{9}\]
to the function \Go{en-eq-453-6}{(6)} and form the product of all the functions \(F(x_{i_1},\penalty300  x_{i_2},\penalty300  \cdots,\penalty300  x_{i_n})\). This is a rational function of \(p\):
\[\EqKey{en-eq-454-10}\prod F(x_{i_1}, x_{i_2}, \cdots, x_{i_n})=H(p).\tag{10}\]
Now if we substitute the rational functions \Go{en-eq-453-7}{(7)} for \(z_1\), \(z_2\), \(\cdots\), \(z_m\), then \(F(x_1,\penalty300  x_2,\penalty300  \cdots,\penalty300  x_n)\) is identically 0. Thus the left side and hence also the right side of \Go{en-eq-454-10}{(10)} vanish identically. But since \(p\) is not constant, the polynomial in \(p\) in the numerator of \(H(p)\) must vanish identically, i.e., have all its coefficients 0. It follows that even before we substitute the expressions \Go{en-eq-453-7}{(7)} for the \(z\) the product \Go{en-eq-454-10}{(10)} vanishes identically and so has at least one vanishing factor. But if one of them is 0, they all vanish, since they do not change their value under the permutations \Go{en-eq-454-9}{(9)} of the monodromy group. Hence the function \Go{en-eq-453-6}{(6)} vanishes for the roots \(x_1\), \(x_2\), \(\cdots\), \(x_n\), i.e., when \(z_1\), \(z_2\), \(\cdots\), \(z_m\) vary independently.

With Lüroth's theorem we can now establish the further fact: \emph{We can express the roots \(x_1\), \(x_2\), \(\cdots\), \(x_n\) of the resolvent \(f(x, p)=0\) with one parameter \(p\) as rational functions of a single quantity \(\lambda\) which is itself a rational function of \(x_1\), \(x_2\), \(\cdots\), \(x_n\) and hence also of the \(m\) independent variables \(z_1\), \(z_2\), \(\cdots\), \(z_m\).} For let us again substitute for the \(z\) the rational functions \Go{en-eq-453-7}{(7)} of \(s\), which we suppose chosen, as we can without difficulty, so that the expression for \(p\) in terms of \(s\) calculated in \Go{en-eq-453-8}{(8)} becomes a rational function of \(s\) not identically equal to a constant. Then \(x_1\), \(x_2\), \(\cdots\), \(x_n\) too become rational functions of \(s\), and by the generalized theorem of Lüroth we can construct a rational function
\[\EqKey{en-eq-455-11}\lambda=R(x_1, x_2, \cdots, x_n)\tag{11}\]
in terms of which we can express the rational functions \(x_1\), \(x_2\), \(\cdots\), \(x_n\) of \(s\) themselves rationally:
\[\EqKey{en-eq-455-12}x_1=R_1(\lambda),\quad x_2=R_2(\lambda),\quad \cdots,\quad x_n=R_n(\lambda).\tag{12}\]

\NFolio{FR2}{179}These equations are identities in \(s\). Since \(p\) has become a nonconstant rational function of \(s\), it follows by the first theorem just proved that they still hold when we again take the \(x\) to mean the functions \Go{en-eq-453-5}{(5)} of the independent variables \(z_1\), \(z_2\), \(\cdots\), \(z_m\). The quantity \(\lambda\) then becomes the rational function
\[\lambda=R\bigl(g_1(z_1, z_2, \cdots), g_2(z_1, z_2, \cdots), \cdots, g_n(z_1, z_2, \cdots)\bigr)\tag{13}\]
of \(z_1\), \(z_2\), \(\cdots\), \(z_m\), for which we write briefly
\[\lambda=\overline{R}(z_1, z_2, \cdots, z_m).\tag{14}\]

Now apply to the \(z\) the permutations of the alternating group \(\mathfrak{G}_{\frac{1}{2}m!}\). To it corresponds a group \(\mathfrak{G}_{\frac{1}{2}m!}\) of permutations \Go{en-eq-454-9}{(9)} of the roots of the resolvent. Any one permutation \Go{en-eq-454-9}{(9)} carries equations \Go{en-eq-455-11}{(11)} and \Go{en-eq-455-12}{(12)} into
\[\lambda'=R(x_{i_1}, x_{i_2}, \cdots, x_{i_n})\tag{15}\]
\[\EqKey{en-eq-457-16}x_{i_1}=R_1(\lambda'),\quad x_{i_2}=R_2(\lambda'),\quad \cdots,\quad x_{i_n}=R_n(\lambda').\tag{16}\]
If in the first of these equations we substitute for \(x_{i_1}\), \(x_{i_2}\), \(\cdots\), \(x_{i_n}\) their expressions \Go{en-eq-455-12}{(12)} in terms of \(\lambda\), we see that \(\lambda'\) is a rational function of \(\lambda\). If, on the other hand, we substitute in \Go{en-eq-455-11}{(11)} for \(x_1\), \(x_2\), \(\cdots\), \(x_n\) their expressions \Go{en-eq-457-16}{(16)} in terms of \(\lambda'\), we see that conversely \(\lambda\) too is a rational function of \(\lambda'\). Thus by the second lemma of \Go{en-1.6-s11}{§ 11} (\Go{en-f-FR2-176}{p. 176}) \(\lambda\) and \(\lambda'\) depend \emph{linearly} on each other. To the \(\frac{1}{2}m!\) distinct permutations \Go{en-eq-454-9}{(9)} there must correspond \(\frac{1}{2}m!\) distinct linear substitutions on \(\lambda\). At last we have reached the following fundamental theorem: \emph{If the general equation} \Go{en-eq-452-1}{(1)} \emph{of degree \(m\) has, after we adjoin the square root of the discriminant, a rational resolvent} \Go{en-eq-452-2}{(2)} \emph{with ``one'' parameter \(p\), we can always construct a rational function \(\lambda=\overline{R}(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_m)\) of the \(m\) roots which itself, under the substitutions of the alternating group, undergoes the linear substitutions}
\[\lambda'=\frac{\alpha\lambda+\beta}{\gamma\lambda+\delta}\tag{17}\]
\emph{of a group \(\mathfrak{G}_{\frac{1}{2}m!}\).}

\Head{\SecKey{1.6-s13}\HeadMark{1.6-h458}{§ 13. Kronecker’s Theorem}§ 13. Kronecker's Theorem.}
We are now in a position to prove the theorem of \Sp{Kronecker} stated at the beginning of \Go{en-1.6-s11}{§ 11}, \Go{en-f-FR2-171}{p. 171}. We can even show more generally \emph{that the general equation of degree \(m\geqq 5\) cannot have a rational resolvent with only ``one'' parameter.} For if such a resolvent is to exist, we can construct a rational function \(\lambda(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_m)\) of the \(m\) independent variables \(z_1\), \(z_2\), \(\cdots\), \(z_m\) \NFolio{FR2}{180}which gives us a group \(\mathfrak{G}_{\frac{1}{2}m!}\) of linear substitutions when we apply the even permutations of the \(z\). Now on \Go{en-f-FR2-35}{pp. 35} ff. we listed all the finite groups of linear substitutions on one variable that exist. The only degree that can possibly come into question is the lowest one, \(m=5\), where the group \(\mathfrak{G}_{\frac{1}{2}m!}\) is the icosahedral group \(\mathfrak{G}_{60}\).

We have therefore only the following question left to answer: Can we form a rational function \(\lambda\) of five ``independent'' variables \(z_1\), \(z_2\), \(\cdots\), \(z_5\) which under the 60 even permutations of the \(z\) undergoes sixty linear substitutions forming an icosahedral group \(\mathfrak{G}_{60}\)? We write the rational function \(\lambda\) as the quotient of two polynomials
\[\lambda=\frac{\lambda_1(z_1, z_2, \cdots, z_5)}{\lambda_2(z_1, z_2, \cdots, z_5)}\tag{1}\]
which we write briefly as \(\lambda_1(z_k)\), \(\lambda_2(z_k)\) and may suppose coprime. Let any one of the 60 permutations carry \(z_k\) into \(z_k'\), so that \(z_1'\), \(z_2'\), \(\cdots\), \(z_5'\) are \(z_1\), \(z_2\), \(\cdots\), \(z_5\) in the order in question. Then, if the answer to our question is yes, we have
\[\frac{\lambda_1(z_k')}{\lambda_2(z_k')}=\frac{\alpha\lambda_1(z_k)+\beta\lambda_2(z_k)}{\gamma\lambda_1(z_k)+\delta\lambda_2(z_k)}.\tag{2}\]
This equation is an identity in the \(z\). Hence \(\lambda_1(z_k')\) equals the numerator on the right apart from a constant factor, and \(\lambda_2(z_k')\) equals the product of this same factor and the denominator on the right.

We absorb this common constant factor in the coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\delta\). Then each even permutation of the \(z\) gives a homogeneous linear substitution
\[\EqKey{en-eq-461-3}\lambda_1(z_k')=\alpha\lambda_1(z_k)+\beta\lambda_2(z_k),\quad \lambda_2(z_k')=\gamma\lambda_1(z_k)+\delta\lambda_2(z_k)\tag{3}\]
on the two functions \(\lambda_1\), \(\lambda_2\). By \Go{en-f-FR2-42}{p. 42} we can generate the icosahedral group \(\mathfrak{G}_{60}\) from two substitutions \(S\) and \(T\), of which \(S\) has period 5 and \(T\) period 2, while \(ST\) is a substitution of period 3. A permutation of period \(\nu\) gives a substitution \Go{en-eq-461-3}{(3)} whose determinant \((\alpha\delta-\beta\gamma)\) is a \(\nu\)th root of unity. Thus the substitutions corresponding to the permutations \(S\) and \(T\) have as determinants a fifth and a second root of unity. But since the product of these is a cube root of unity, all these roots of unity equal \(+1\). Hence all 60 substitutions \Go{en-eq-461-3}{(3)} are \emph{unimodular}.

Now look in particular at the substitution corresponding to the permutation \(T\) of period 2:
\[\EqKey{en-eq-462-4}\lambda_1'=\alpha\lambda_1+\beta\lambda_2,\quad \lambda_2'=\gamma\lambda_1+\delta\lambda_2,\quad \alpha\delta-\beta\gamma=1.\tag{4}\]
Since applying this substitution twice gives the identity substitution, its coefficients satisfy the conditions
\[\EqKey{en-eq-462-5}\alpha^{2}+\beta\gamma=1,\quad (\alpha+\delta)\beta=0,\quad (\alpha+\delta)\gamma=0,\quad \delta^{2}+\beta\gamma=1.\tag{5}\]
\NFolio{FR2}{181}If at least one of the numbers \(\beta\), \(\gamma\) differs from 0, it follows that \(\delta=-\alpha\). Then the last equation \Go{en-eq-462-5}{(5)} gives us \(\alpha\delta-\beta\gamma=-1\), in contradiction to the last equation \Go{en-eq-462-4}{(4)}. Thus \(\beta=0\), \(\gamma=0\), and since \Go{en-eq-462-4}{(4)} cannot be the identity substitution, we find as the substitution corresponding to the permutation \(T\)
\[\lambda_1'=-\lambda_1,\quad \lambda_2'=-\lambda_2.\]
But then \(ST\) has period 10 instead of the required period 3. We have thus brought a contradiction to light. The answer to our question is therefore no, and Kronecker's theorem is proved. Only after adjoining the \emph{accessory} square root \Go{en-eq-363-8}{(8)} on \Go{en-f-FR2-140}{p. 140} can we transform the general equation of the fifth degree into a principal equation, and this we can indeed then bring into an equation with only one parameter by adjoining the ``natural'' irrationality \(\sqrt{D}\) and the pure number \(\sqrt{5}\).

As we remarked already on \Go{en-f-FR2-171}{p. 171}, Kronecker stated the theorem in question as early as 1861 but gave no proof. \Sp{Klein} published the first proof of the theorem\Fn{Cf. ``Ikos.'', pp. 258 ff., and the paper ``Weitere Untersuchungen über das Ikosaeder''\Qm{22} published in 1877, ``Ges. Abh.'' II, 379.}\Qt{22}{``Further investigations on the icosahedron''}. \Sp{Gordan} too came back to the subject later\Fn{In the paper ``Über biquadratische Gleichungen''\Qm{23}, Math. Ann., vol. 29 (1887). On the relation between the proofs of Klein and Gordan cf. the remarks of M. \Sp{Noether} in his account of Gordan, Math. Ann., vol. 75, pp. 24 ff.}\Qt{23}{``On biquadratic equations''}. It was possible later to reconstruct Kronecker's own reasoning from the papers he left behind, as \Sp{Klein} has reported in detail in ``Ges. Abh.'' II, 503\Fn{Cf. also what \Sp{Klein} says in ``Ges. Abh.'' II, 491.}. Our account follows in the main \Sp{Weber}, Algebra II, who in turn took Gordan in essentials as his model.

\selectlanguage{english}\frenchspacing
\clearpage\VolumeStart{2.1}{Part Two. Finite Groups of Ternary Substitutions and Their Equations}
\UnitStart{2.1}{PART TWO, CHAPTER 1}{2.1. Klein’s Group and the Associated Invariant Forms}
\Source{Braunschweig: Vieweg, 1926, pp.~182--210}
\PaperTitle{\NFolio{FR2}{182}Chapter One.\NL Klein's Group and the Associated Invariant Forms.}
\Head{\SecKey{2.1-s1}\HeadMark{2.1-h464}{§ 1. Congruence Groups of Level Seven in the Modular Group}§ 1. Congruence Groups of Level Seven in the Modular Group.}
By \GoV{I}{en-f-FR1-310}{I, 310}, the next simple nonmetacyclic group after the icosahedral group \(\mathfrak{G}_{60}\) is a group \(\mathfrak{G}_{168}\) of order 168. It was one of \Sp{Klein}'s most beautiful and far-reaching discoveries that we can represent this \(\mathfrak{G}_{168}\) as a \emph{group of ternary linear substitutions}\Fn{In the Journ. f. Math., vol. 84, pp. 89 ff. (1878), C. \Sp{Jordan} attempted to draw up a list of all finite groups of ternary substitutions. Yet he overlooked precisely the two most interesting groups, Klein's group and the Valentiner group we will discuss below.}. We owe the richly developed theory of this ternary group too to Klein's own work, followed later by \Sp{Gordan}'s, so that it seems quite justifiable to give the group Klein's name.

The modular group gives us a particularly simple introduction to the theory of Klein's group. Following \Go{en-f-FR2-91}{pp. 91} ff., we form within the inhomogeneous modular group the \emph{principal congruence group of level seven} \(\mathfrak{H}_{7}\). By \Go{en-eq-244-4}{(4)} on \Go{en-f-FR2-92}{p. 92} it is a normal divisor of index 168, so that the complementary group of \(\mathfrak{H}_{7}\) is a group \(\mathfrak{G}_{168}\). We can also say that the inhomogeneous modular group \(\mathfrak{G}\), reduced \(\mkern-8mu\mon{7}\), contracts to a finite group \(\mathfrak{G}_{168}\), and on this basis we can easily give some particulars of the structure of this group \(\mathfrak{G}_{168}\).

We again denote the substitutions as in \Go{en-eq-246-5}{(5)} on \Go{en-f-FR2-92}{p. 92}, the congruences here referring, of course, to the modulus 7. Since in working with the inhomogeneous modular group we can change the signs of all four coefficients at once without changing the substitution \(V\), we may restrict the invariant \(j=\alpha+\delta\) to the four residues \(j\equiv 0\), 1, \NFolio{FR2}{183}2, 3. Let us first supplement the system of formulas \Go{en-eq-246-5}{(5)} on \Go{en-f-FR2-92}{p. 92} by calculating \(V^{4}\):
\[\EqKey{en-eq-467-1}\left\{\begin{aligned} V&\equiv\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix},\quad V^{2}\equiv\begin{pmatrix} \alpha j-1, & \beta j \\ \gamma j, & \delta j-1 \end{pmatrix}, \\ V^{3}&\equiv\begin{pmatrix} \alpha(j^{2}-1)-j, & \beta(j^{2}-1) \\ \gamma(j^{2}-1), & \delta(j^{2}-1)-j \end{pmatrix}, \\ V^{4}&\equiv\begin{pmatrix} \alpha(j^{3}-2j)-(j^{2}-1), & \beta(j^{3}-2j) \\ \gamma(j^{3}-2j), & \delta(j^{3}-2j)-(j^{2}-1) \end{pmatrix}. \end{aligned}\right.\tag{1}\]
This gives us as a first theorem: \emph{In the complementary group \(\mathfrak{G}_{168}\) of the principal congruence group \(\mathfrak{H}_{7}\) of level seven we have substitutions of periods 2, 3, 7 and 4 according as \(j\equiv 0\), 1, 2 or \(3 \pmod{7}\), except that for \(j\equiv 2\) we have the identity substitution as well.} For \(j\equiv 0\) and 1 we read off the periods 2 and 3 in turn straight from formulas \Go{en-eq-467-1}{(1)}. For \(j\equiv 3\) the invariant of \(V^{2}\) is 0, so that \(V\) has period 4. For \(j\equiv 2\) we find that \(V^{3}\) and \(V^{4}\) are inverses, so that \(V\) has period 7 or is the identity substitution.

To find the numbers of substitutions of the various periods we have, by \Go{en-f-FR2-92}{p. 92}, to count for each residue \(j\equiv 0\), 1, 2, 3 the incongruent solutions \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) of the congruence
\[\EqKey{en-eq-468-2}\alpha\delta-\beta\gamma\equiv 1 \pmod{7}.\tag{2}\]
Since we may change the signs of \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), we may for \(j\equiv 0\) restrict \(\alpha\) to the residues 0, 1, 2, 3 and for \(j\equiv 0\), \(\alpha\equiv 0\) restrict \(\beta\) to the residues 1, 2, 3. We arrive without difficulty at the theorem: \emph{In the group \(\mathfrak{G}_{168}\) we have 21 substitutions of period 2, 56 substitutions of period 3, 48 of period 7 and 42 of period 4, which together with the identity exhaust the group \(\mathfrak{G}_{168}\).} If, for instance, the invariant is \(j=\alpha+\delta\equiv 1\), we have in place of \Go{en-eq-468-2}{(2)}
\[-\beta\gamma\equiv\alpha^{2}-\alpha+1 \pmod{7}.\]
For the two residues \(\alpha\equiv 3\) and 5 we thus have \(\beta\gamma\equiv 0\), a congruence with 13 incongruent solutions. For each of the remaining five residues \(\alpha\) we have
\[-\beta\gamma\equiv\alpha^{2}-\alpha+1\not\equiv 0 \pmod{7}\]
with six incongruent solutions apiece. Thus we do indeed have
\[2\cdot 13+5\cdot 6=56\]
substitutions of period 3. The other counts are just as easy.

From these counts we see that the group \(\mathfrak{G}_{168}\) contains 21 cyclic divisors \(\mathfrak{G}_{4}\) and in them just as many cyclic divisors \(\mathfrak{G}_{2}\), as well as 28 cyclic divisors \(\mathfrak{G}_{3}\) and 8 cyclic divisors \(\mathfrak{G}_{7}\). We must ask to what extent cyclic divisors of the same order are conjugate. To decide this we start from the three substitutions
\[\EqKey{en-eq-469-3}S\equiv\begin{pmatrix} 1, & 1 \\ 0, & 1 \end{pmatrix},\quad T\equiv\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix},\quad U\equiv\begin{pmatrix} 1, & 1 \\ -1, & 0 \end{pmatrix}.\tag{3}\]
\NFolio{FR2}{184}These correspond to the generating substitutions of the modular group introduced on \Go{en-f-FR2-82}{p. 82} and connected by the relation \(U\cdot T\cdot S=1\). To find first the normalizer of the cyclic group \(\mathfrak{G}_{2}\) generated by \(T\), we must collect all substitutions \(V\) which commute with \(T\), that is, which satisfy the congruence \(V\cdot T\equiv T\cdot V\) or, written out in full,
\[\begin{pmatrix} \beta, & -\alpha \\ \delta, & -\gamma \end{pmatrix}\equiv\begin{pmatrix} -\gamma, & -\delta \\ \alpha, & \beta \end{pmatrix} \pmod{7}.\]
We arrive at the following eight substitutions
\[\EqKey{en-eq-469-4}\left\{\begin{aligned} &\begin{pmatrix} 2, & 2 \\ -2, & 2 \end{pmatrix},\quad \begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix},\quad \begin{pmatrix} 2, & -2 \\ 2, & 2 \end{pmatrix},\quad \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}, \\ &\begin{pmatrix} 3, & 2 \\ 2, & -3 \end{pmatrix},\quad \begin{pmatrix} -3, & 2 \\ 2, & 3 \end{pmatrix},\quad \begin{pmatrix} -2, & 3 \\ 3, & 2 \end{pmatrix},\quad \begin{pmatrix} 2, & 3 \\ 3, & -2 \end{pmatrix}, \end{aligned}\right.\tag{4}\]
which form a dihedral group \(\mathfrak{G}_{8}\). The substitutions in the first row form a cyclic divisor \(\mathfrak{G}_{4}\) containing \(T\), which likewise has the dihedral group \(\mathfrak{G}_{8}\) for its normalizer. We have the theorem: \emph{The group \(\mathfrak{G}_{168}\) contains 21 conjugate cyclic divisors \(\mathfrak{G}_{4}\) and in them just as many conjugate divisors \(\mathfrak{G}_{2}\). They have as normalizers 21 conjugate divisors \(\mathfrak{G}_{8}\) of dihedral type.} Carrying out a corresponding argument for the substitution \(U\), we find further: \emph{The group \(\mathfrak{G}_{168}\) contains 28 conjugate cyclic divisors \(\mathfrak{G}_{3}\) which have as normalizers 28 conjugate dihedral groups \(\mathfrak{G}_{6}\).} Finally, to find the normalizer of the cyclic group \(\mathfrak{G}_{7}\) generated by \(S\), we must collect the substitutions \(V\) which satisfy the congruence \(V\cdot S\cdot V^{-1}\equiv S^{\nu}\) or, written out in full,
\[\begin{pmatrix} 1-\alpha\gamma, & \alpha^{2} \\ -\gamma^{2}, & 1+\alpha\gamma \end{pmatrix}\equiv\begin{pmatrix} 1, & \nu \\ 0, & 1 \end{pmatrix} \pmod{7}.\tag{5}\]
We come to the 21 substitutions with \(\gamma\equiv 0\):
\[\begin{pmatrix} 1, & \beta \\ 0, & 1 \end{pmatrix},\quad \begin{pmatrix} 2, & \beta \\ 0, & 4 \end{pmatrix},\quad \begin{pmatrix} 4, & \beta \\ 0, & 2 \end{pmatrix}\tag{6}\]
they form a divisor \(\mathfrak{G}_{21}\) of order 21 consisting, besides the group \(\mathfrak{G}_{7}\), of 14 substitutions of period 3: \emph{The group \(\mathfrak{G}_{168}\) contains eight conjugate cyclic divisors \(\mathfrak{G}_{7}\) and, as their normalizers, eight conjugate divisors \(\mathfrak{G}_{21}\) of order 21, one of which is characterized by the congruence \(\gamma\equiv 0 \pmod{7}\).}

The dihedral group \(\mathfrak{G}_{8}\) given by \Go{en-eq-469-4}{(4)} contains two four-groups which have the substitution \(T\) in common and one of which consists of
\[\EqKey{en-eq-470-7}\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix},\quad \begin{pmatrix} 3, & 2 \\ 2, & -3 \end{pmatrix},\quad \begin{pmatrix} -2, & 3 \\ 3, & 2 \end{pmatrix},\quad \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}.\tag{7}\]
This same four-group lies also in the normalizers of the second and third substitutions \Go{en-eq-470-7}{(7)}. Thus we have \NFolio{FR2}{185}only twice 7 four-groups \(\mathfrak{G}_{4}\) instead of twice 21. Now these 14 four-groups form either one system of conjugate divisors \(\mathfrak{G}_{4}\) or two systems of 7 conjugate divisors \(\mathfrak{G}_{4}\) each. In the first case each \(\mathfrak{G}_{4}\) has as its normalizer a group \(\mathfrak{G}_{12}\) of tetrahedral type, in the second an octahedral group \(\mathfrak{G}_{24}\). The latter case must hold, for the four-group \Go{en-eq-470-7}{(7)} is a normal divisor of the dihedral group \Go{en-eq-469-4}{(4)}, and so the normalizer of the four-group contains a cyclic divisor \(\mathfrak{G}_{4}\), which the tetrahedral group does not: \emph{The group \(\mathfrak{G}_{168}\) contains two systems of seven conjugate divisors \(\mathfrak{G}_{24}\) each, of octahedral type.} These are the divisors of highest order in the group \(\mathfrak{G}_{168}\).

It is now easy to show \emph{that the group \(\mathfrak{G}_{168}\) we have found is simple.} Of any one system of conjugate cyclic divisors a normal divisor must contain either all or none. The order of a normal divisor must therefore have the form
\[\EqKey{en-eq-471-8}1+21\varepsilon_1+42\varepsilon_2+48\varepsilon_3+56\varepsilon_4\tag{8}\]
where the \(\varepsilon\) stand for one of the numbers 0 or 1, and where, moreover, \(\varepsilon_2\) can equal 1 only if \(\varepsilon_1=1\) as well. But if the value of the sum \Go{en-eq-471-8}{(8)} is to divide 168, the \(\varepsilon\) must, as we easily verify, either all be 0 or all be 1, so that the groups \(\mathfrak{G}_{1}\) and \(\mathfrak{G}_{168}\) are the only normal divisors.

\Figs{\OneFig{FR2_185.23}{23}}
For constructing a \textbf{DB} of the principal congruence group \(\mathfrak{H}_{7}\) of level seven we can take as our model the argument on \Go{en-f-FR2-110}{pp. 110} ff. Within the inhomogeneous modular group the cyclic divisor \(\mathfrak{G}_{7}\) generated by the substitution \(S\) in the group \(\mathfrak{G}_{168}\) corresponds to a congruence group \(\mathfrak{G}_{(24)}\) of level seven and index 24 whose substitutions are characterized by the congruences
\[\left\{\begin{aligned} \alpha&\equiv\delta\equiv\pm 1, \\ \gamma&\equiv 0 \end{aligned}\right\} \pmod{7}.\tag{9}\]
By adding the reflection \(\overline{U}\) in the imaginary \(\omega\)-axis we extend \(\mathfrak{G}_{(24)}\) to a group \(\overline{\mathfrak{G}}_{(24)}\) whose \textbf{DB} is the hexagon shown in \Go{en-fig-FR2_185.23}{Fig. 23} and bounded entirely by semicircles of symmetry. If we denote these semicircles by writing side by side \NFolio{FR2}{186}the values of \(\omega\) at their two endpoints, we have the following reflections in them:
\[\begin{aligned} &(i\infty, 0), && \omega'=-\overline{\omega}; && \left(0, \frac{2}{7}\right), && \omega'=\frac{\overline{\omega}}{7\overline{\omega}-1}; \\ &\left(\frac{2}{7}, \frac{1}{3}\right), && \omega'=\frac{13\overline{\omega}-4}{42\overline{\omega}-13}; && \left(\frac{1}{3}, \frac{3}{7}\right), && \omega'=\frac{8\overline{\omega}-3}{21\overline{\omega}-8}; \\ &\left(\frac{3}{7}, \frac{1}{2}\right), && \omega'=\frac{13\overline{\omega}-6}{28\overline{\omega}-13}; && \left(\frac{1}{2}, i\infty\right), && \omega'=-\overline{\omega}+1, \end{aligned}\]
all of which do indeed belong to the group \(\overline{\mathfrak{G}}_{(24)}\). Incidentally, we can count in \Go{en-fig-FR2_185.23}{Fig. 23} and see that this hexagon really consists of 24 circular-arc triangles of the \(\omega\)-half-plane.

Attach to the hexagon of \Go{en-fig-FR2_185.23}{Fig. 23} its mirror image in the imaginary \(\omega\)-axis and we have a \textbf{DB} of the group \(\mathfrak{G}_{(24)}\). Of the ten semicircles bounding this region, any two symmetric about the imaginary \(\omega\)-axis correspond to each other. We find the corresponding substitutions simply by combining the first of the six reflections just given with each of the other five in turn:
\[\begin{aligned} &\left(-\frac{2}{7}, 0\right) &&\rightarrow\left(0, \frac{2}{7}\right), && \omega'=\frac{\omega}{7\omega+1}, \\ &\left(-\frac{1}{3}, -\frac{2}{7}\right) &&\rightarrow\left(\frac{2}{7}, \frac{1}{3}\right), && \omega'=\frac{13\omega+4}{42\omega+13}, \\ &\left(-\frac{3}{7}, -\frac{1}{3}\right) &&\rightarrow\left(\frac{1}{3}, \frac{3}{7}\right), && \omega'=\frac{8\omega+3}{21\omega+8}, \\ &\left(-\frac{1}{2}, -\frac{3}{7}\right) &&\rightarrow\left(\frac{3}{7}, \frac{1}{2}\right), && \omega'=\frac{13\omega+6}{28\omega+13}, \\ &\left(-\frac{1}{2}, i\infty\right) &&\rightarrow\left(\frac{1}{2}, i\infty\right), && \omega'=\omega+1. \end{aligned}\]
Let us call the first four substitutions, one of which is parabolic and three hyperbolic, \(V_1\), \(V_2\), \(V_3\), \(V_4\). In the last place we have simply the substitution \(S\).

Now apply the six substitutions \(S^{\pm 1}\), \(S^{\pm 2}\), \(S^{\pm 3}\) to the \textbf{DB} we have found for the group \(\mathfrak{G}_{(24)}\) and attach the six regions so formed to it. No two of the seven regions thus ranged side by side are equivalent under the principal congruence group \(\mathfrak{H}_{7}\). Taken together, therefore, they give a \textbf{DB} of the principal congruence group \(\mathfrak{H}_{7}\). Here, to begin with, the conjugate parabolic substitutions
\[S^{\nu}\cdot V_1\cdot S^{-\nu}=\begin{pmatrix} 1+7\nu, & -7\nu^{2} \\ 7, & 1-7\nu \end{pmatrix},\quad \nu=-3, -2, \cdots, +3\]
\NFolio{FR2}{187}pair off the two semicircles meeting at each of the cusps 0, \(\pm 1\), \(\pm 2\), \(\pm 3\). Further, the two semicircles meeting at each of the six points \(\pm\frac{1}{2}\), \(\pm\frac{3}{2}\), \(\pm\frac{5}{2}\) are paired by parabolic substitutions, namely the substitutions
\[S^{-\nu}\cdot V_4\cdot S^{\nu-1}=\begin{pmatrix} 28\nu-13, & 28\nu^{2}-28\nu+7 \\ -28, & -28\nu+15 \end{pmatrix},\quad \nu=3, 2, \cdots, -2.\]
Next come, for the two outermost semicircles and the two straight boundary lines, the substitutions
\[\begin{aligned} &\left(-\frac{7}{2}, -\frac{24}{7}\right) &&\rightarrow\left(\frac{24}{7}, \frac{7}{2}\right), && S^{3}\cdot V_4\cdot S^{3}=\begin{pmatrix} 97, & 336 \\ 28, & 97 \end{pmatrix}, \\ &\left(-\frac{7}{2}, i\infty\right) &&\rightarrow\left(\frac{7}{2}, i\infty\right), && S^{7}=\begin{pmatrix} 1, & 7 \\ 0, & 1 \end{pmatrix}. \end{aligned}\]
For the 14 pairs of semicircles still left we have first the pairings
\[\begin{aligned} &\left(-\frac{1}{3}, -\frac{2}{7}\right)\rightarrow\left(-\frac{19}{7}, -\frac{8}{3}\right), && S^{-3}\cdot V_2=\begin{pmatrix} 113, & 35 \\ -42, & -13 \end{pmatrix}, \\ &\left(-\frac{3}{7}, -\frac{1}{3}\right)\rightarrow\left(-\frac{8}{3}, -\frac{18}{7}\right), && S^{-3}\cdot V_3=\begin{pmatrix} 55, & 21 \\ -21, & -8 \end{pmatrix}. \end{aligned}\]
Correspondingly we are to pair off the last 12 pairs of semicircles by the rule
\[\begin{aligned} &\left(-\frac{1}{3}+\nu, -\frac{2}{7}+\nu\right)\rightarrow\left(-\frac{19}{7}+\nu, -\frac{8}{3}+\nu\right), \\ &\left(-\frac{3}{7}+\nu, -\frac{1}{3}+\nu\right)\rightarrow\left(-\frac{8}{3}+\nu, -\frac{18}{7}+\nu\right), \end{aligned}\quad \nu=1, 2, \cdots, 6.\]
For \(\nu=4\), 5, 6, however, we must diminish each of the endpoints in the parentheses on the left by 7, since as they stand these endpoints would no longer belong to the \textbf{DB}.

To each divisor \(\mathfrak{G}_{\mu}\) of the group \(\mathfrak{G}_{168}\) corresponds a congruence group of index \(168\cdot\mu^{-1}\) consisting of all substitutions of the modular group congruent \(\mkern-8mu\mon{7}\) to the substitutions of \(\mathfrak{G}_{\mu}\). Thus as groups of lowest index we have two systems of seven conjugate congruence groups each, of level seven and index 7, corresponding to the octahedral groups \(\mathfrak{G}_{24}\). It is important to observe \emph{that the two systems of seven congruence groups each of index 7 are conjugate in the modular group extended by reflections.} For the dihedral group \(\mathfrak{G}_{8}\) given in \Go{en-eq-469-4}{(4)} contains the two four-groups
\[\EqKey{en-eq-476-10}\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix},\quad \begin{pmatrix} 3, & 2 \\ 2, & -3 \end{pmatrix},\quad \begin{pmatrix} -2, & 3 \\ 3, & 2 \end{pmatrix},\quad \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}\tag{10}\]
and
\[\EqKey{en-eq-476-11}\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix},\quad \begin{pmatrix} -3, & 2 \\ 2, & 3 \end{pmatrix},\quad \begin{pmatrix} 2, & 3 \\ 3, & -2 \end{pmatrix},\quad \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}\tag{11}\]
\NFolio{FR2}{188}which, as we found above, are not conjugate in the group \(\mathfrak{G}_{168}\) but are carried into one another by the reflection \(\omega'=-\overline{\omega}\). Now the normalizers belonging to these two four-groups were two octahedral groups \(\mathfrak{G}_{24}\) not yet conjugate within the group \(\mathfrak{G}_{168}\).

\Head{\SecKey{2.1-s2}\HeadMark{2.1-h477}{§ 2. Definition of Klein’s Group}§ 2. Definition of Klein's Group.}
To the group-theoretical discussion of \Go{en-2.1-s1}{§ 1} \Sp{Klein}\Fn{``Über die Transformation siebenter Ordnung der elliptischen Funktionen''\Qm{24}, Math. Ann., vol. 14 (1878), or ``Ges. Abh.'' III, 90.}\Qt{24}{``On the transformation of the seventh order of elliptic functions''} now adds the following fundamental consideration. Since the principal congruence group \(\mathfrak{H}_{7}\) is a normal divisor of the modular group, all 168 incongruent substitutions of the modular group carry the \textbf{DB} of the group \(\mathfrak{H}_{7}\) into itself. If we map this \textbf{DB} by means of the function \(J(\omega)\) onto the \(J\)-plane, we get a 168-sheeted surface over this plane, which in turn admits 168 single-valued transformations into itself. Any one sheet of the surface passes in this way into all 168 sheets, so that the surface is built up in just the same way from any one sheet as from any other\Fn{For this reason \Sp{Klein} calls it a ``regularly branched Riemann surface''.}. The branching of the surface is as follows. At \(J=0\) we have 56 three-sheeted branch points, at \(J=1\) a further 84 two-sheeted ones and finally at \(J=\infty\) we have 24 seven-sheeted ones. There are no other branch points. By rule \Go{en-eq-292-5}{(5)} on \Go{en-f-FR2-112}{p. 112} we now find \emph{that the genus of the 168-sheeted surface is \(p=3\).}

This last fact in turn suggests the following argument from the theory of functions. On our surface of genus 3 there are three linearly independent integrals of the first kind which become single-valued functions of \(\omega\). As such let us denote them by \(u_1(\omega)\), \(u_2(\omega)\), \(u_3(\omega)\). Under the 168 transformations of the surface into itself these three integrals undergo inhomogeneous linear substitutions. If from their differentials \(du_1\), \(du_2\), \(du_3\) we form, with the help of the differential
\[(\omega, d\omega)=\omega_1\cdot d\omega_2-\omega_2\cdot d\omega_1=-\omega_2^{2}\cdot d\omega\tag{1}\]
invariant under all unimodular substitutions, the three modular forms of level seven and dimension \((-2)\):
\[\EqKey{en-eq-479-2}x_1=\frac{du_1}{(\omega, d\omega)},\quad x_2=\frac{du_2}{(\omega, d\omega)},\quad x_3=\frac{du_3}{(\omega, d\omega)}\tag{2}\]
\emph{then under the homogeneous modular group these will undergo 168 homogeneous linear substitutions}\Fn{Observe that as modular forms of even dimension \(x_1\), \(x_2\), \(x_3\) remain unchanged under the substitution \(\omega_1'=-\omega_1\), \(\omega_2'=-\omega_2\).}, \emph{which form a group isomorphic to the group \(\mathfrak{G}_{168}\) of \Go{en-2.1-s1}{§ 1}.} In honor of its discoverer we will henceforth call this ternary group ``\emph{Klein's group}''.

From familiar theorems of the theory of functions \Sp{Klein} further inferred \emph{the existence of an invariant form \(F(x_1, x_2, x_3)\) of the fourth degree} of the \NFolio{FR2}{189}ternary group \(\mathfrak{G}_{168}\). For we easily see that the 168-sheeted surface over the \(J\)-plane is not hyperelliptic\Fn{Cf. ``Ges. Abh.'' III, 100. Cf. also the corresponding argument above on \Go{en-f-FR2-112}{p. 112} for the Riemann surface \(\mathbf{F}_{120}\) we considered there.}. Taken as proportional quantities, the \(x\) give us the so-called ``forms \(\varphi\)'' of the surface and are connected by a homogeneous relation of the fourth degree
\[\EqKey{en-eq-480-3}F(x_1, x_2, x_3)=0\FnM{en14}.\tag{3}\]\FnT{en14}{For details on surfaces of genus \(p=3\) see \Sp{Klein}, ``Ges. Abh.'' III, 435 ff.}If we interpret \(x_1\), \(x_2\), \(x_3\) as homogeneous coordinates in the plane, equation \Go{en-eq-480-3}{(3)} gives us a curve of the fourth degree free of double points, which 168 collineations corresponding to Klein's group carry into itself\Fn{We are dealing here with the so-called ``normal curve of the forms \(\varphi\)'', which for \(p=3\) is of the fourth degree.}.

It is easy to see \emph{that the biquadratic form \(F(x_1, x_2, x_3)\) is an absolute invariant of Klein's group.} For, corresponding to the generators \Go{en-eq-220-7}{(7)} on \Go{en-f-FR2-82}{p. 82} of the modular group, we can generate Klein's group from two substitutions \(S\) and \(T\) which satisfy the conditions
\[S^{7}=1,\quad T^{2}=1,\quad (S\cdot T)^{3}=1.\tag{4}\]
Accordingly, when we apply \(S\), the form \(F\) picks up a seventh root of unity \(\varepsilon\) as a factor, and likewise under \(T\) the factor \(\pm 1\) appears. But since \(\pm\varepsilon\) must be a cube root of unity, we have \(\varepsilon=1\) and the upper sign holds, which proves the assertion.

\Head{\SecKey{2.1-s3}\HeadMark{2.1-h482}{§ 3. Representation of Klein’s Group in Octahedral Coordinates}§ 3. Representation of Klein's Group in Octahedral Coordinates.}
In his original papers Klein based his representation of the ternary group \(\mathfrak{G}_{168}\) on a symmetric system of coordinates which we will examine more closely in \Go{en-2.1-s5}{§ 5}. This system, however, requires us to adjoin the seventh root of unity \(\varepsilon=e^{\frac{2i\pi}{7}}\). By giving up symmetry, on the other hand, we can make do with the quadratic irrationality
\[\varepsilon+\varepsilon^{2}+\varepsilon^{4}=\frac{-1+i\sqrt{7}}{2},\tag{1}\]
which is preferable from the algebraic point of view. The lack of symmetry in the representation we will use to begin with lies in our giving preference to one of the two four-groups \Go{en-eq-476-10}{(10)}, \Go{en-eq-476-11}{(11)} on \Go{en-f-FR2-187}{p. 187} or, what comes to the same thing, to one of the two corresponding octahedral groups \(\mathfrak{G}_{24}\). Accordingly we will call the system of coordinates we are to introduce an ``octahedral'' one.

\NFolio{FR2}{190}In its projective form the octahedral group consists of the substitutions that carry the figure of the complete quadrilateral (cf. \Go{en-fig-FR2_190.24}{Fig. 24}) into itself\Fn{Cf. ``Autom. Funkt.'' I, 71.}. Let the heavy straight lines of the figure be, as indicated, the sides of the triangle of reference, and assign to the point \(A\) the coordinates \(x_1=1\), \(x_2=1\), \(x_3=1\). The group \(\mathfrak{G}_{24}\) then consists simply of the 24 unimodular ternary substitutions under which the squares \(x_1^{2}\), \(x_2^{2}\), \(x_3^{2}\) undergo the six possible permutations. To each permutation there always correspond 4 substitutions, since we require the determinant of the substitution to be 1.

\Figs{\OneFig{FR2_190.24}{24}}
As an absolute invariant of the group \(\mathfrak{G}_{24}\) the biquadratic form \(F(x_1, x_2, x_3)\) is a symmetric polynomial of the second degree in \(x_1^{2}\), \(x_2^{2}\), \(x_3^{2}\), so that we can put
\[\EqKey{en-eq-486-2}F(x_1, x_2, x_3)=a(x_1^{4}+x_2^{4}+x_3^{4})+b(x_2^{2}x_3^{2}+x_3^{2}x_1^{2}+x_1^{2}x_2^{2}).\tag{2}\]
If we give preference to the other of the two four-groups \Go{en-eq-476-10}{(10)} and \Go{en-eq-476-11}{(11)} on \Go{en-f-FR2-187}{p. 187}, the expression we have found holds without change. Let us write \(x_1'\), \(x_2'\), \(x_3'\) for the corresponding coordinates. For the biquadratic form in them we have the expression
\[\EqKey{en-eq-486-3}a'(x_1'^{4}+x_2'^{4}+x_3'^{4})+b'(x_2'^{2}x_3'^{2}+x_3'^{2}x_1'^{2}+x_1'^{2}x_2'^{2}).\tag{3}\]
Let the substitution of period 2 common to the two four-groups be the harmonic perspectivity\Fn{On harmonic perspectivities cf. \Go{en-f-FR2-166}{p. 166}.} with axis \(x_1=0\) and pole \(x_2=x_3=0\). Then the triangle of reference of the second system \(x_1'\), \(x_2'\), \(x_3'\) is represented in the first by the three straight lines
\[x_1=0,\quad x_2+x_3=0,\quad x_2-x_3=0.\]
Now the reflection \(\omega'=-\overline{\omega}\), which interchanges the two four-groups, turns the 168-sheeted surface over symmetrically onto itself. Thus the complex conjugates \(\overline{x}_1'\), \(\overline{x}_2'\), \(\overline{x}_3'\) of \(x_1'\), \(x_2'\), \(x_3'\) will depend linearly on \(x_1\), \(x_2\), \(x_3\), and \NFolio{FR2}{191}a substitution of the form
\[\EqKey{en-eq-486-4}\overline{x}_1'=\alpha x_1,\quad \overline{x}_2'=\beta(x_2+x_3),\quad \overline{x}_3'=\gamma(x_2-x_3)\tag{4}\]
will carry us from the one octahedral coordinate system \(x_1\), \(x_2\), \(x_3\) to the other \(x_1'\), \(x_2'\), \(x_3'\). But this is a substitution of period 2, so that \(\beta=\gamma\) and we may therefore write in place of \Go{en-eq-486-4}{(4)}
\[\EqKey{en-eq-486-5}\sigma\overline{x}_1'=\theta x_1,\quad \sigma\overline{x}_2'=x_2+x_3,\quad \sigma\overline{x}_3'=x_2-x_3\tag{5}\]
where \(\sigma\) and \(\theta\) stand for factors still to be determined.

We must now require that the substitution \Go{en-eq-486-5}{(5)} relate the forms \Go{en-eq-486-2}{(2)} and \Go{en-eq-486-3}{(3)}. Thus \Go{en-eq-486-5}{(5)} is to carry the curve of the fourth degree\Fn{Here again \(\overline{a'}\), \(\overline{b'}\) stand for the complex conjugates of \(a'\), \(b'\).} represented by
\[\EqKey{en-eq-487-6}\overline{a}'(\overline{x}_1'^{4}+\overline{x}_2'^{4}+\overline{x}_3'^{4})+\overline{b}'(\overline{x}_2'^{2}\overline{x}_3'^{2}+\overline{x}_3'^{2}\overline{x}_1'^{2}+\overline{x}_1'^{2}\overline{x}_2'^{2})=0\tag{6}\]
into the curve \(F(x_1, x_2, x_3)=0\). Now on applying the substitution \Go{en-eq-486-5}{(5)} to \Go{en-eq-487-6}{(6)} we find
\[\EqKey{en-eq-487-7}\left\{\begin{aligned} \overline{a}'(\theta^{4}x_1^{4}+2x_2^{4}+2x_3^{4})&+\overline{b}'(x_2^{4}+x_3^{4})+2(6\overline{a}'-\overline{b}')x_2^{2}x_3^{2} \\ &+2\overline{b}'\theta^{2}(x_3^{2}x_1^{2}+x_1^{2}x_2^{2})=0. \end{aligned}\right.\tag{7}\]
To arrive here at the form \(F(x_1, x_2, x_3)\) apart from a constant factor, we must have the equations
\[\EqKey{en-eq-487-8}\overline{a}'\theta^{4}=2\overline{a}'+\overline{b}',\quad 6\overline{a}'-\overline{b}'=\overline{b}'\theta^{2}.\tag{8}\]
Eliminating \(\overline{a}'\) and \(\overline{b}'\), we get for \(\theta\) the equation
\[\theta^{6}+\theta^{4}-2\theta^{2}-8=0.\tag{9}\]
The real solution \(\theta^{2}=2\) of this cubic equation in \(\theta^{2}\) is of no use, since Klein's group cannot consist wholly of real collineations\Fn{By \Go{en-f-FR2-6}{pp. 6} ff. a substitution of period 7 cannot have exclusively \emph{real} rational invariants.}. Which of the two solutions
\[\theta^{2}=\left(\frac{-1\pm i\sqrt{7}}{2}\right)^{2}\]
we use makes no difference, since a change amounts simply to exchanging the four-group \Go{en-eq-476-10}{(10)} on \Go{en-f-FR2-187}{p. 187} for \Go{en-eq-476-11}{(11)} or conversely. We put
\[\EqKey{en-eq-487-10}\theta=\frac{-1+i\sqrt{7}}{2},\quad \overline{\theta}=\frac{-1-i\sqrt{7}}{2}\tag{10}\]
and take \(\sigma\) in \Go{en-eq-486-5}{(5)} equal to \(\sqrt{2}\) so that the substitution
\[\EqKey{en-eq-487-11}\sqrt{2}\overline{x}_1'=\theta x_1,\quad \sqrt{2}\overline{x}_2'=x_2+x_3,\quad \sqrt{2}\overline{x}_3'=x_2-x_3\tag{11}\]
\NFolio{FR2}{192}has period 2. If we further put \(a'=1\)\Fn{We may still alter the biquadratic form by a constant factor.}, we find from \Go{en-eq-487-8}{(8)} the values of \(a'\) and \(b'\) to be
\[a'=1,\quad b'=3\overline{\theta}.\]
Equation \Go{en-eq-487-7}{(7)} then passes into
\[(3\theta+2)(x_1^{4}+x_2^{4}+x_3^{4})-6(\theta-2)(x_2^{2}x_3^{2}+x_3^{2}x_1^{2}+x_1^{2}x_2^{2})=0.\]
We now define the form \(F(x_1, x_2, x_3)\) once for all as the left side of this equation multiplied by the factor \(\frac{1}{16}(3\overline{\theta}+2)\):
\[\EqKey{en-eq-487-12}F(x_1, x_2, x_3)=x_1^{4}+x_2^{4}+x_3^{4}+3\overline{\theta}(x_2^{2}x_3^{2}+x_3^{2}x_1^{2}+x_1^{2}x_2^{2}).\tag{12}\]

To generate the ternary group \(\mathfrak{G}_{168}\) we need now only add to our chosen \(\mathfrak{G}_{24}\) any substitution of the second group \(\mathfrak{G}_{24}\). This group \(\mathfrak{G}_{24}\) arises from the first by transformation with the substitution \Go{en-eq-487-11}{(11)}, which we will denote briefly by \(\overline{U}\). From now on we denote the substitutions for short by enclosing the matrices of their coefficients in parentheses. As before we write the substitutions of the group \(\mathfrak{G}_{24}\) we have singled out in unimodular form, while we will find it most convenient to write the remaining 144 substitutions in ``\emph{octomodular}'' form, i.e., with determinant 8. From the first group \(\mathfrak{G}_{24}\) we take the three substitutions
\[V=\begin{pmatrix} 0, & 0, & 1 \\ 0, & -1, & 0 \\ 1, & 0, & 0 \end{pmatrix},\quad V'=\begin{pmatrix} -1, & 0, & 0 \\ 0, & -1, & 0 \\ 0, & 0, & 1 \end{pmatrix},\quad V''=\begin{pmatrix} 0, & 0, & -1 \\ 0, & -1, & 0 \\ -1, & 0, & 0 \end{pmatrix}\tag{13}\]
and form the substitution
\[S=V''\cdot(\overline{U}^{-1}\cdot V\cdot\overline{U})\cdot V'=\begin{pmatrix} -\theta, & -1, & 1 \\ \theta, & -1, & 1 \\ 0, & \overline{\theta}, & \overline{\theta} \end{pmatrix}.\tag{14}\]
of the group \(\mathfrak{G}_{168}\). It has period 7 and its powers are
\[\EqKey{en-eq-488-15}\left\{\begin{aligned} S&=\begin{pmatrix} -\theta, & -1, & 1 \\ \theta, & -1, & 1 \\ 0, & \overline{\theta}, & \overline{\theta} \end{pmatrix},\quad S^{2}=\begin{pmatrix} \overline{\theta}, & 0, & \overline{\theta} \\ 1, & -\theta, & -1 \\ 1, & \theta, & -1 \end{pmatrix},\quad S^{3}=\begin{pmatrix} -1, & \theta, & -1 \\ 1, & \theta, & 1 \\ \overline{\theta}, & 0, & -\overline{\theta} \end{pmatrix}, \\ S^{4}&=\begin{pmatrix} -1, & 1, & \theta \\ \overline{\theta}, & \overline{\theta}, & 0 \\ -1, & 1, & -\theta \end{pmatrix},\quad S^{5}=\begin{pmatrix} \theta, & 1, & 1 \\ 0, & -\overline{\theta}, & \overline{\theta} \\ \theta, & -1, & -1 \end{pmatrix},\quad S^{6}=\begin{pmatrix} -\overline{\theta}, & \overline{\theta}, & 0 \\ -1, & -1, & \theta \\ 1, & 1, & \theta \end{pmatrix}. \end{aligned}\right.\tag{15}\]
\emph{We now build up Klein's group \(\mathfrak{G}_{168}\) simply from the group \(\mathfrak{G}_{24}\) and the powers of \(S\)} \emph{as the sum}
\[\EqKey{en-eq-488-16}\mathfrak{G}_{168}=\mathfrak{G}_{24}+S\cdot\mathfrak{G}_{24}+S^{2}\cdot\mathfrak{G}_{24}+\cdots+S^{6}\cdot\mathfrak{G}_{24}.\tag{16}\]

It is easy to describe the substitutions of each coset \(S^{\nu}\cdot\mathfrak{G}_{24}\) more closely. We must permute the columns of the matrix \(S^{\nu}\) in all six ways. If the permutation is even, we must change the signs \NFolio{FR2}{193}of either none or two of the columns. If it is odd, however, we must change the signs of one or all three. This gives us four possibilities in either case. The period of each substitution depends on the invariant \(j\), given in unimodular notation by the sum of the diagonal elements and in octomodular notation by half this sum. The following invariants occur:
\[j=-1, 0, 1, \theta, \overline{\theta}\tag{17}\]
to which correspond in turn the periods 2, 3, 4, 7, 7. We have the easily verified theorem: \emph{Each coset \(S^{\nu}\cdot\mathfrak{G}_{24}\) always contains two substitutions of period 2, eight of period 3, six of period 4 and finally eight of period 7.} For the proof we need only follow the changes in the diagonal elements of each matrix as we permute the columns and change their signs, and make repeated use of the relation \(\theta+\overline{\theta}=-1\). When we include the substitutions of the group \(\mathfrak{G}_{24}\) we find \(9+6\cdot 2=21\) substitutions of period two, \(8+6\cdot 8=56\) substitutions of period three, \(6+6\cdot 6=42\) of period four and \(6\cdot 8\) of period seven. This brings us back to the count we made already on \Go{en-f-FR2-183}{p. 183}.

Of course we can now also verify by direct calculation that the 168 ternary substitutions form a group. All we need do is use the relations
\[\theta^{2}=-\theta-2,\quad \overline{\theta}^{2}=-\overline{\theta}-2,\quad \theta+\overline{\theta}=-1,\quad \theta\cdot\overline{\theta}=2\tag{18}\]
throughout. In addition, when we combine two substitutions from the cosets \Go{en-eq-488-16}{(16)}, we must divide the nine coefficients of the resulting substitution by their common factor 2 or 4 according as this substitution again belongs to a coset or to the group \(\mathfrak{G}_{24}\). It is also an easy matter to check the absolute invariance of the biquadratic form \Go{en-eq-487-12}{(12)}. Here it suffices to make the test with a single substitution from a coset, since invariance under the group \(\mathfrak{G}_{24}\) is plain.

Finally we record the theorem: \emph{We can generate Klein's group from the two substitutions}
\[\EqKey{en-eq-491-19}S=\begin{pmatrix} -\theta, & -1, & 1 \\ \theta, & -1, & 1 \\ 0, & \overline{\theta}, & \overline{\theta} \end{pmatrix},\quad T=\begin{pmatrix} -1, & 0, & 0 \\ 0, & -1, & 0 \\ 0, & 0, & 1 \end{pmatrix}\tag{19}\]
\emph{of periods 7 and 2}\Fn{We denote these generating substitutions by the same symbols as the generating substitutions of the modular group. In doing so we do not mean to assert that the substitutions \Go{en-eq-491-19}{(19)} represent the action of the substitutions \Go{en-eq-469-3}{(3)} on \Go{en-f-FR2-183}{p. 183} on the modular forms \Go{en-eq-479-2}{(2)} on \Go{en-f-FR2-188}{p. 188}.}. For since \(S\cdot T\) has period 3, \(S\) and \(T\) generate a divisor of order \(42\cdot\nu\). But \NFolio{FR2}{194}the group \(\mathfrak{G}_{168}\) contains no divisors \(\mathfrak{G}_{84}\) or \(\mathfrak{G}_{42}\). For a divisor \(\mathfrak{G}_{84}\) would be its own normalizer since it is not a normal divisor, so that we should have two conjugate divisors \(\mathfrak{G}_{84}\), \(\mathfrak{G}_{84}'\). Since their intersection is a normal divisor, hence the group \(\mathfrak{G}_{1}\), the two divisors \(\mathfrak{G}_{84}\), \(\mathfrak{G}_{84}'\) have only the identity substitution in common. By Sylow's theorem the groups \(\mathfrak{G}_{84}\), \(\mathfrak{G}_{84}'\) contain cyclic divisors \(\mathfrak{G}_{2}\). Thus the 21 conjugate cyclic groups \(\mathfrak{G}_{2}\) would have to be distributed in equal numbers between the two groups \(\mathfrak{G}_{84}\), \(\mathfrak{G}_{84}'\), which is a contradiction. In the same way we show that no divisors \(\mathfrak{G}_{42}\) occur.

\Head{\SecKey{2.1-s4}\HeadMark{2.1-h492}{§ 4. Geometrical Theorems on the Collineation Group G\_(168)}§ 4. Geometrical Theorems on the Collineation Group \(\mathfrak{G}_{168}\).}
A point \((x_1, x_2, x_3)\) is in general one of 168 distinct points equivalent under the collineation group \(\mathfrak{G}_{168}\). This number drops, however, for the poles of the collineations, as we will now show, paying particular attention to the curve of the fourth degree represented by equating the biquadratic form \(F(x_1, x_2, x_3)\) to zero. For brevity let us henceforth denote this curve by the symbol \(\mathbf{F}\).

The 21 conjugate substitutions of period 2 represent \emph{``harmonic perspectivities''.} Their poles form a system of 21 points equivalent only to one another and lying off the curve \(\mathbf{F}\). One of these points, namely the pole of the substitution \(T\), is \((0, 0, 1)\). From it we can easily find the rest by the substitutions of the group \(\mathfrak{G}_{168}\). Of these points nine are real. They are the points where \emph{two} straight lines cross in \Go{en-fig-FR2_190.24}{Fig. 24} (\Go{en-f-FR2-190}{p. 190}) and the three vertices of the triangle of reference. The 21 axes of perspectivity, of which the nine straight lines of \Go{en-fig-FR2_190.24}{Fig. 24} are the real ones, are represented by equating to zero the following 21 linear forms \(p(x_1, x_2, x_3)\):
\[\EqKey{en-eq-494-1}\left\{\begin{aligned} p_0&=2x_1, & p_7&=2x_2, & p_{14}&=2x_3, \\ p_1&=-\theta x_1-x_2+x_3, & p_8&=\theta x_1-x_2+x_3, & p_{15}&=+\overline{\theta}x_2+\overline{\theta}x_3, \\ p_2&=\overline{\theta}x_1+\overline{\theta}x_3, & p_9&=x_1-\theta x_2-x_3, & p_{16}&=+x_1+\theta x_2-x_3, \\ p_3&=-x_1+\theta x_2-x_3, & p_{10}&=x_1+\theta x_2+x_3, & p_{17}&=+\overline{\theta}x_1-\overline{\theta}x_3, \\ p_4&=-x_1+x_2+\theta x_3, & p_{11}&=\overline{\theta}x_1+\overline{\theta}x_2, & p_{18}&=-x_1+x_2-\theta x_3, \\ p_5&=\theta x_1+x_2+x_3, & p_{12}&=-\overline{\theta}x_2+\overline{\theta}x_3, & p_{19}&=+\theta x_1-x_2-x_3, \\ p_6&=-\overline{\theta}x_1+\overline{\theta}x_2, & p_{13}&=-x_1-x_2+\theta x_3, & p_{20}&=+x_1+x_2+\theta x_3, \end{aligned}\right.\tag{1}\]
as we readily infer from \Go{en-eq-488-15}{(15)} on \Go{en-f-FR2-192}{p. 192}. With a view to later applications we observe that the substitution \(S\) permutes cyclically the seven forms \(p\) arranged one below another in each column:
\[\left\{\begin{gathered} p_0'=p_1,\quad p_1'=p_2,\quad \cdots,\quad p_6'=p_0,\quad p_7'=p_8,\quad p_8'=p_9,\quad \cdots \\ \cdots,\quad p_{20}'=p_{14}, \end{gathered}\right.\tag{S}\]
\NFolio{FR2}{195}while the second generating substitution \(T\) acts as follows:
\[\left\{\begin{aligned} &p_0'=-p_0,\quad p_1'=p_5,\quad p_2'=-p_{17},\quad p_3'=p_9,\quad p_4'=-p_{18}, \\ &p_5'=p_1,\quad p_6'=-p_6,\quad p_7'=-p_7,\quad p_8'=-p_{19},\quad p_9'=p_3, \\ &p_{10}'=-p_{16},\quad p_{11}'=-p_{11},\quad p_{12}'=p_{15},\quad p_{13}'=p_{20},\quad p_{14}'=p_{14}, \\ &p_{15}'=p_{12},\quad p_{16}'=-p_{10},\quad p_{17}'=-p_2,\quad p_{18}'=-p_4, \\ &p_{19}'=-p_8,\quad p_{20}'=p_{13}. \end{aligned}\right.\tag{T}\]

The 21 axes cut the curve \(\mathbf{F}\) of the fourth degree in 84 points equivalent only to one another. The substitutions of the dihedral group \(\mathfrak{G}_{8}\) which serves as normalizer of the perspectivity in question interchange the four points of intersection of any one axis. \Sp{Klein} at once recognized in these 84 points the so-called \emph{``sextactic points''} of the curve \(\mathbf{F}\), i.e., the points at which a conic has six-point contact with the curve. \Sp{Cayley} showed\Fn{In the ``Philosophical Transactions'', vol. 155, p. 545 (1865).} that a curve of degree \(n\) free of double points has \(3n(4n-9)\) sextactic points, hence 84 for \(n=4\). On the 168-sheeted Riemann surface over the \(J\)-plane these are simply the 84 two-sheeted branch points. The character of the 84 points in question becomes immediately apparent to the eye on the real branch which the curve of the fourth degree acquires in the coordinate system we will define in \Go{en-2.1-s5}{§ 5}. Here three axes of perspectivity become real and serve as lines of symmetry of the curve (cf. \Go{en-fig-FR2_198.25}{Fig. 25}, \Go{en-f-FR2-198}{p. 198}), each cutting the curve in two real points. At each of these points there is just one conic that cuts the curve \(\mathbf{F}\) in at least five coincident points. Thus it too has the axis in question as a line of symmetry and so cuts the curve \(\mathbf{F}\) there in an \emph{even} number of points, in this case six.

As an example of one of the 28 conjugate divisors \(\mathfrak{G}_{3}\) let us take the one generated by the substitution
\[\EqKey{en-eq-496-2}x_1'=x_2,\quad x_2'=x_3,\quad x_3'=x_1.\tag{2}\]
One pole \((1, 1, 1)\) gives us a system of 28 points equivalent only to one another and lying off the curve \(\mathbf{F}\). The other two poles
\[(1, \varrho, \varrho^{2}),\quad (1, \varrho^{2}, \varrho),\quad \varrho=e^{\frac{2i\pi}{3}},\tag{3}\]
on the other hand, lie on the curve \(\mathbf{F}\) and give us a system of 56 points equivalent only to one another. These are the 56 three-sheeted branch points of the Riemann surface over the \(J\)-plane or, in the language of the theory of curves, \emph{the 56 points of contact of the} \NFolio{FR2}{196}\emph{28 bitangents} of the curve \(\mathbf{F}\) of the fourth degree. The proof follows simply by writing down the bitangent belonging to the substitution \Go{en-eq-496-2}{(2)}:
\[\EqKey{en-eq-496-4}x_1+x_2+x_3=0.\tag{4}\]
From \Go{en-eq-496-4}{(4)} we find the other 27 bitangents without difficulty by the substitutions of the group \(\mathfrak{G}_{168}\). It will be easy to mark the positions of the four real ones in \Go{en-fig-FR2_190.24}{Fig. 24} (\Go{en-f-FR2-190}{p. 190}).

The only special points now left on the curve \(\mathbf{F}\) are the 24 which correspond to the seven-sheeted branch points of the Riemann surface. Now in its 24 points of inflection, cut out by equating to zero its Hessian form\Fn{Formula \GoV{I}{en-xq-152-21}{(21)} in \GoV{I}{en-f-FR1-152}{I, 152} defines the Hessian form. In calculating the right side of equation \Go{en-eq-497-5}{(5)} above we have, however, dropped a superfluous numerical factor from that definition.}
\[\EqKey{en-eq-497-5}\left\{\begin{aligned} \Phi(x_1, x_2, x_3)=2(x_1^{6}+x_2^{6}+x_3^{6})&-5\overline{\theta}(x_1^{4}x_2^{2}+x_1^{2}x_2^{4}+x_2^{4}x_3^{2} \\ &+x_2^{2}x_3^{4}+x_3^{4}x_1^{2}+x_3^{2}x_1^{4})+20(\overline{\theta}-1)x_1^{2}x_2^{2}x_3^{2} \end{aligned}\right.,\tag{5}\]
the curve \(\mathbf{F}\) of the fourth degree has an invariant system of 24 points. Since we found only one such system of 24 points on the curve \(\mathbf{F}\), the 24 seven-sheeted branch points of the Riemann surface must correspond to \emph{the 24 points of inflection of the curve} \(\mathbf{F}\). We will return at once in more detail to the 24 inflectional tangents\Fn{Throughout this discussion cf. \Sp{Klein}'s original paper, ``Ges. Abh.'' III, 90 ff.}.

Of points off the curve \(\mathbf{F}\) we have now only to mention the 42 poles of the 21 cyclic divisors \(\mathfrak{G}_{4}\). They lie two apiece on the 21 axes of perspectivity and together with the 21 centers of perspectivity give us all the poles of the groups \(\mathfrak{G}_{4}\). As examples from this last system of 42 points equivalent only to one another we give the two poles
\[(e^{\frac{\pi i}{4}}, e^{-\frac{\pi i}{4}}, 0),\quad (e^{-\frac{\pi i}{4}}, e^{\frac{\pi i}{4}}, 0)\tag{6}\]
of the cyclic group \(\mathfrak{G}_{4}\) generated by the substitution
\[x_1'=-x_2,\quad x_2'=x_1,\quad x_3'=x_3.\tag{7}\]
From these data we draw the conclusion, to be used later, \emph{that the 42 poles in question of the groups \(\mathfrak{G}_{4}\) lie on the curve of the sixth degree} given by equating the Hessian form \Go{en-eq-497-5}{(5)} to zero.

\Head{\SecKey{2.1-s5}\HeadMark{2.1-h499}{§ 5. Representation of Klein’s Group in Inflection Triangle Coordinates}§ 5. Representation of Klein's Group in Inflection Triangle Coordinates.}
The 24 points of inflection of the curve \(\mathbf{F}\) gave \Sp{Klein} the following line of thought, which leads to the representation of the group \(\mathfrak{G}_{168}\) that he used. Besides the point of inflection each inflectional tangent meets the curve \(\mathbf{F}\) in \emph{one} fourth point. In these 24 fourth points of intersection the 24 inflectional tangents give us a system of \NFolio{FR2}{197}points equivalent only to one another which, as we know, can only be the 24 points of inflection themselves again: \emph{The fourth point of intersection of an inflectional tangent with the curve} \(\mathbf{F}\) \emph{is therefore always another point of inflection.} Now begin with an inflectional tangent and at its fourth point of intersection with \(\mathbf{F}\) take the corresponding tangent as a second inflectional tangent, at the fourth point of intersection of this one the third inflectional tangent, and so on. The chain of inflectional tangents formed in this way must close after a number of links which divides 24. Now observe that the first point of inflection is a pole of a cyclic divisor \(\mathfrak{G}_{7}\) whose substitutions carry the inflectional tangent, hence the second point of inflection, and so indeed the whole chain, into itself. But the group \(\mathfrak{G}_{7}\) has \emph{three} poles. We have the theorem: \emph{Each chain of inflectional tangents has three links, so that the 24 inflectional tangents arrange themselves in eight so-called ``inflection triangles''.}

Let us now take, for instance, the triangle belonging to our substitution \(S\) as the basis of a new system of coordinates \(z_1\), \(z_2\), \(z_3\). Then the substitution \(S\) appears in the normal form \Go{en-eq-34-11}{(11)} on \Go{en-f-FR2-11}{p. 11}, where the multipliers \(\mu\) must be seventh roots of unity (cf. \Go{en-f-FR2-13}{p. 13}). The ``characteristic equation'' \Go{en-eq-22-3}{(3)} on \Go{en-f-FR2-5}{p. 5} of the substitution \(S\) is
\[\mu^{3}-\overline{\theta}\mu^{2}+\theta\mu-1=0.\tag{1}\]
It has the three solutions
\[\mu_1=\varepsilon^{3},\quad \mu_2=\varepsilon^{5},\quad \mu_3=\varepsilon^{6},\quad \varepsilon=e^{\frac{2i\pi}{7}}\tag{2}\]
where the exponents of \(\varepsilon\) are the three quadratic nonresidues modulo 7. The substitution \(S\) thus has the form
\[\EqKey{en-eq-501-3}z_1'=\varepsilon^{3}z_1,\quad z_2'=\varepsilon^{5}z_2,\quad z_3'=\varepsilon^{6}z_3.\tag{3}\]

The normalizer \(\mathfrak{G}_{21}\) of the group \(\mathfrak{G}_{7}\) contains substitutions of period 3 which permute the three sides of the chosen inflection triangle cyclically. Choose the \(z\) so that one of these permutations is given by
\[\EqKey{en-eq-502-4}z_1'=z_2,\quad z_2'=z_3,\quad z_3'=z_1\FnM{en15}.\tag{4}\]\FnT{en15}{The choice of the triangle of reference fixes the coordinates \(z\) themselves only up to constant factors.}From \Go{en-eq-501-3}{(3)} and \Go{en-eq-502-4}{(4)} we then generate the divisor \(\mathfrak{G}_{21}\) in question. Thus the feature that distinguishes the system of coordinates used by \Sp{Klein} is \emph{that it gives one of the eight conjugate divisors \(\mathfrak{G}_{21}\) a preferred position.} We have only \emph{one} system of eight conjugate divisors \(\mathfrak{G}_{21}\), whereas we have two systems of seven conjugate octahedral divisors \(\mathfrak{G}_{24}\) each, which the symmetric transformation \(\overline{U}\) interchanges. \emph{Thus in representing Klein's group in ``inflection triangle coordinates'' we do preserve symmetry, but at the cost of adjoining the seventh root of unity \(\varepsilon\), while for the representation we used above the quadratic irrationality \(\theta\) sufficed.} The use of \NFolio{FR2}{198}octahedral coordinates also has the advantage that 24 substitutions of the group \(\mathfrak{G}_{168}\) come out real and particularly simple.

The only expressions of the fourth degree in the coordinates \(z\) which are absolutely invariant under the substitution \Go{en-eq-501-3}{(3)} are \(z_1^{3}z_2\), \(z_2^{3}z_3\), \(z_3^{3}z_1\). \emph{Since the invariant form of the fourth degree of the group \(\mathfrak{G}_{168}\) must also pass into itself under the substitution} \Go{en-eq-502-4}{(4)}, \emph{it must therefore have in inflection triangle coordinates the form}
\[\EqKey{en-eq-503-5}\boldsymbol{F}(z_1, z_2, z_3)=z_1^{3}z_2+z_2^{3}z_3+z_3^{3}z_1\tag{5}\]
\emph{from which we find for the corresponding Hessian form of the sixth degree} (after dropping the factor 54) \emph{the expression}
\[\EqKey{en-eq-503-6}\boldsymbol{\Phi}(z_1, z_2, z_3)=5z_1^{2}z_2^{2}z_3^{2}-z_1z_2^{5}-z_2z_3^{5}-z_3z_1^{5}.\tag{6}\]
The rationality of the coefficients in \Go{en-eq-503-5}{(5)} and \Go{en-eq-503-6}{(6)} is of course an advantage of inflection triangle coordinates.

The curve \(\boldsymbol{F}(z_1, z_2, z_3)=0\) has a closed real branch of which \Sp{Klein} gave only a schematic sketch in his original paper. Later \Sp{Haskell} studied this real curve in detail in his dissertation\Fn{``Über die zur Kurve \(\lambda^{3}\mu+\mu^{3}\nu+\nu^{3}\lambda=0\) im projektiven Sinne gehörige mehrfache Überdeckung der Ebene''\Qm{25}, Göttingen 1889.}\Qt{25}{``On the multiple covering of the plane that belongs in the projective sense to the curve \(\lambda^{3}\mu+\mu^{3}\nu+\nu^{3}\lambda=0\)''}, and \Sp{Klein} included it in the shape Haskell found in ``Ges. Abh.'' III, 134. \Go{en-fig-FR2_198.25}{Fig. 25} reproduces the branch in question. We notice three real axes of perspectivity which cut out on the curve the six real sextactic points. Further, we have three real bitangents with real points of contact (six points \(b\)). Finally we see six real points of inflection \(c\) and two real inflection triangles, of which the one drawn in heavy lines is the triangle of reference\Fn{\Sp{Klein} has made these relations clear to the eye by bending the \textbf{DB} of the principal congruence group \(\mathfrak{H}_{7}\) of level seven described on \Go{en-f-FR2-186}{pp. 186} ff. so as to bring corresponding boundary curves together. He thus turns it into a closed surface in space which then has a ``regular symmetric'' division into \(2\cdot 168\) triangles. The sides of the triangles join up to form 28 closed lines of symmetry of the surface, one of which, for the coordinates we have chosen, gives the real branch of \Go{en-fig-FR2_198.25}{Fig. 25}. The order of the vertices of the regular division along the line of symmetry is in fact the same as that of the points \(a\), \(b\), \(c\) in \Go{en-fig-FR2_198.25}{Fig. 25}. For the details see ``Ges. Abh.'' III, 129.}.

\Figs{\OneFig{FR2_198.25}{25}}
The real curve is carried into itself by six substitutions forming a dihedral group \(\mathfrak{G}_{6}\). The cyclic group \(\mathfrak{G}_{3}\) contained in \(\mathfrak{G}_{6}\) is \NFolio{FR2}{199}generated by substitution \Go{en-eq-502-4}{(4)}, which we may denote briefly by \(U\). The three harmonic perspectivities that complete the group, one of which we will denote by \(T'\), are then very easy to find. First notice that the structure of the dihedral \(\mathfrak{G}_{6}\) gives \(T'\cdot U=U^{2}\cdot T'\). This gives us the following form for the substitution \(T'\).
\[\begin{aligned} z_1'&=\alpha z_1+\beta z_2+\gamma z_3, \\ z_2'&=\beta z_1+\gamma z_2+\alpha z_3, \\ z_3'&=\gamma z_1+\alpha z_2+\beta z_3. \end{aligned}\]
The coefficients simply mean that \((\alpha, \beta, \gamma)\) is one of the three real points of inflection other than the vertices of the triangle of reference. We can choose any one of these points, and that uniquely determines \(T'\) among the three real perspectivities. Now a very short calculation shows that at the real point
\[(\varepsilon-\varepsilon^{6}, \quad \varepsilon^{2}-\varepsilon^{5}, \quad \varepsilon^{4}-\varepsilon^{3})\]
both forms \Go{en-eq-503-5}{(5)} and \Go{en-eq-503-6}{(6)} vanish, so that this is one of the points of inflection in question. Thus we can write \(T'\) in the form
\[\begin{aligned} \sigma z_1'&=(\varepsilon-\varepsilon^{6})z_1+(\varepsilon^{2}-\varepsilon^{5})z_2+(\varepsilon^{4}-\varepsilon^{3})z_3, \\ \sigma z_2'&=(\varepsilon^{2}-\varepsilon^{5})z_1+(\varepsilon^{4}-\varepsilon^{3})z_2+(\varepsilon-\varepsilon^{6})z_3, \\ \sigma z_3'&=(\varepsilon^{4}-\varepsilon^{3})z_1+(\varepsilon-\varepsilon^{6})z_2+(\varepsilon^{2}-\varepsilon^{5})z_3. \end{aligned}\]
But in unimodular notation a ternary substitution of period 2 has invariant \(j=-1\). Thus
\[-\sigma=(\varepsilon-\varepsilon^{6})+(\varepsilon^{4}-\varepsilon^{3})+(\varepsilon^{2}-\varepsilon^{5})=i\sqrt{7}\]
so that the substitution \(T'\) takes the form
\[\left\{\begin{aligned} -i\sqrt{7}z_1'&=(\varepsilon-\varepsilon^{6})z_1+(\varepsilon^{2}-\varepsilon^{5})z_2+(\varepsilon^{4}-\varepsilon^{3})z_3, \\ -i\sqrt{7}z_2'&=(\varepsilon^{2}-\varepsilon^{5})z_1+(\varepsilon^{4}-\varepsilon^{3})z_2+(\varepsilon-\varepsilon^{6})z_3, \\ -i\sqrt{7}z_3'&=(\varepsilon^{4}-\varepsilon^{3})z_1+(\varepsilon-\varepsilon^{6})z_2+(\varepsilon^{2}-\varepsilon^{5})z_3. \end{aligned}\right.\tag{$T'$}\]
\emph{The substitution \(T'\) and the substitution \(S\) given in} \Go{en-eq-501-3}{(3)} \emph{generate Klein's group in inflection triangle coordinates}\Fn{We see at once that \(T'\cdot S\) has invariant \(j=0\) and hence period 3. The substitutions \(S\), \(T'\) just found correspond exactly to the generators \Go{en-eq-115-1}{(1)} on \Go{en-f-FR2-42}{p. 42} of the icosahedral group. ``Modulfunkt.'' I, 704 ff., also uses the ternary substitutions \(S\) and \(T'\) of the \(z\). Only the coordinates there are called \(z_1\), \(z_4\), \(z_2\) (instead of \(z_1\), \(z_2\), \(z_3\) as here), and the substitution denoted here by \(S\) corresponds to the substitution \(\omega'=\omega-1\) of the modular group and is thus inverse to the substitution denoted there by \(S\).}. Proving directly that \(\boldsymbol{F}(z_1, z_2, z_3)\) is invariant under \(T'\) is a little more cumbersome than in octahedral coordinates.

\NFolio{FR2}{200}Representing the whole group \(\mathfrak{G}_{168}\) in inflection triangle coordinates gives a rule for constructing its substitutions that corresponds exactly to the representation of the icosahedral group given on \Go{en-f-FR2-42}{p. 42}. The 7 substitutions
\[S^{\varkappa}=\begin{pmatrix} \varepsilon^{3\varkappa}, & 0, & 0 \\ 0, & \varepsilon^{5\varkappa}, & 0 \\ 0, & 0, & \varepsilon^{6\varkappa} \end{pmatrix},\quad \varkappa=0, 1, \cdots, 6\tag{7}\]
are followed first by another 49 substitutions \(S^{\varkappa}\cdot T'\cdot S^{\lambda}\), written out in full as
\[\EqKey{en-eq-507-8}\left\{\begin{aligned} -i\sqrt{7}z_1'&=\varepsilon^{3\varkappa+3\lambda}(\varepsilon-\varepsilon^{6})z_1+\varepsilon^{3\varkappa+5\lambda}(\varepsilon^{2}-\varepsilon^{5})z_2+\varepsilon^{3\varkappa+6\lambda}(\varepsilon^{4}-\varepsilon^{3})z_3, \\ -i\sqrt{7}z_2'&=\varepsilon^{5\varkappa+3\lambda}(\varepsilon^{2}-\varepsilon^{5})z_1+\varepsilon^{5\varkappa+5\lambda}(\varepsilon^{4}-\varepsilon^{3})z_2+\varepsilon^{5\varkappa+6\lambda}(\varepsilon-\varepsilon^{6})z_3, \\ -i\sqrt{7}z_3'&=\varepsilon^{6\varkappa+3\lambda}(\varepsilon^{4}-\varepsilon^{3})z_1+\varepsilon^{6\varkappa+5\lambda}(\varepsilon-\varepsilon^{6})z_2+\varepsilon^{6\varkappa+6\lambda}(\varepsilon^{2}-\varepsilon^{5})z_3, \end{aligned}\right.\tag{8}\]
where \(\varkappa\) and \(\lambda\) run through the numbers 0, 1, 2, \(\cdots\), 6. The rest consist of the \(2\cdot 56\) substitutions of similar form
\[U^{\mu}\cdot S^{\varkappa},\quad U^{\mu}\cdot S^{\varkappa}\cdot T'\cdot S^{\lambda},\quad \mu=1, 2\tag{9}\]
where \(U\) is the cyclic permutation \Go{en-eq-502-4}{(4)} of the \(z\).

To set up the formulas for transforming one coordinate system into the other, we first calculate, following \Go{en-f-FR2-4}{p. 4} ff., the poles \((x_1, x_2, x_3)\) of the substitution \(S\) given by \Go{en-eq-491-19}{(19)} on \Go{en-f-FR2-193}{p. 193}. We find the three points
\[(\varepsilon^{5}, -1-\varepsilon-\varepsilon^{2}, \varepsilon+\varepsilon^{6}),\quad (\varepsilon^{6}, -1-\varepsilon^{4}-\varepsilon, \varepsilon^{4}+\varepsilon^{3}),\quad (\varepsilon^{3}, -1-\varepsilon^{2}-\varepsilon^{4}, \varepsilon^{2}+\varepsilon^{5}).\]
Two of these triples can also be replaced by the triples that arise from the third by cyclic permutations of the \(x\). We can then write down at once the equations of the sides of the corresponding triangle of poles. Choose \(z_1\), \(z_2\), \(z_3\) so that cyclic permutation of the \(x\) corresponds to cyclic permutation of the \(z\) and the substitution \(S\) takes the form \Go{en-eq-501-3}{(3)} in the \(z\). \emph{The relation between the octahedral coordinates \(x_1\), \(x_2\), \(x_3\) and the inflection triangle coordinates \(z_1\), \(z_2\), \(z_3\) can be put in the form}
\[\EqKey{en-eq-508-10}\left\{\begin{aligned} z_1&=+x_1-(\varepsilon^{3}+\varepsilon^{4}+\varepsilon^{5})x_2+(\varepsilon^{4}+\varepsilon^{6})x_3, \\ z_2&=+(\varepsilon^{4}+\varepsilon^{6})x_1+x_2-(\varepsilon^{3}+\varepsilon^{4}+\varepsilon^{5})x_3, \\ z_3&=-(\varepsilon^{3}+\varepsilon^{4}+\varepsilon^{5})x_1+(\varepsilon^{4}+\varepsilon^{6})x_2+x_3. \end{aligned}\right.\tag{10}\]
We readily see that the substitution \(T\) given in \Go{en-eq-491-19}{(19)} on \Go{en-f-FR2-193}{p. 193} becomes, in the coordinates \(z\), the substitution \(S^{3}\cdot T'\cdot S^{4}\) obtained from \Go{en-eq-507-8}{(8)}. Indeed, from the form of the substitution \(S^{3}\cdot T'\cdot S^{4}\) we easily find
\[z_1'+z_1=(\varepsilon^{4}+\varepsilon^{6})(z_3'+z_3),\quad z_2'+z_2=-(\varepsilon^{3}+\varepsilon^{4}+\varepsilon^{5})(z_3'+z_3)\]
and then, using the substitution \Go{en-eq-508-10}{(10)},
\[z_3'+z_3=2x_3,\quad z_1'+z_1=2x_3(\varepsilon^{4}+\varepsilon^{6}),\quad z_2'+z_2=-2x_3(\varepsilon^{3}+\varepsilon^{4}+\varepsilon^{5}).\]
\NFolio{FR2}{201}Thus \Go{en-eq-508-10}{(10)} gives for the substitution of the \(x\) corresponding to \(S^{3}\cdot T'\cdot S^{4}\) the equations
\[\begin{aligned} (x_1'+x_1)-(\varepsilon^{3}+\varepsilon^{4}+\varepsilon^{5})(x_2'+x_2)+(\varepsilon^{4}+\varepsilon^{6})(x_3'-x_3)&=0, \\ (\varepsilon^{4}+\varepsilon^{6})(x_1'+x_1)+(x_2'+x_2)-(\varepsilon^{3}+\varepsilon^{4}+\varepsilon^{5})(x_3'-x_3)&=0, \\ -(\varepsilon^{3}+\varepsilon^{4}+\varepsilon^{5})(x_1'+x_1)+(\varepsilon^{4}+\varepsilon^{6})(x_2'+x_2)+(x_3'-x_3)&=0. \end{aligned}\]
The determinant of these homogeneous linear equations in \((x_1'+x_1)\), \((x_2'+x_2)\), \((x_3'-x_3)\) is the determinant of substitution \Go{en-eq-508-10}{(10)}, and so is different from 0. Thus
\[x_1'+x_1=0,\quad x_2'+x_2=0,\quad x_3'-x_3=0\]
which gives us the substitution \(T\) of \Go{en-f-FR2-193}{p. 193}.

\Head{\SecKey{2.1-s6}\HeadMark{2.1-h509}{§ 6. Two Systems of Quadratic Octahedral Forms}§ 6. Two Systems of Quadratic Octahedral Forms.}
The simplest absolute invariant of the distinguished octahedral group \(\mathfrak{G}_{24}\) is the invariant of the second degree \((x_1^{2}+x_2^{2}+x_3^{2})\). Thus under the whole of Klein's group it is one of \emph{seven conjugate quadratic octahedral forms, the invariants belonging to the seven conjugate divisors \(\mathfrak{G}_{24}\) of one system.} We denote the form \((x_1^{2}+x_2^{2}+x_3^{2})\) multiplied by 4 by \(\psi_0(x_1, x_2, x_3)\) and derive the other six forms from it by applying the substitutions \(S\), \(S^{2}\), \(\cdots\), \(S^{6}\).
\[\EqKey{en-eq-510-1}\left\{\begin{aligned} \psi_0&=4(x_1^{2}+x_2^{2}+x_3^{2}), \\ \psi_1&=-2(\theta+2)x_1^{2}+(\theta+1)(x_2^{2}+x_3^{2})+2(\theta-3)x_2x_3, \\ \psi_2&=-2(\theta+2)x_2^{2}+(\theta+1)(x_3^{2}+x_1^{2})+2(\theta-3)x_3x_1, \\ \psi_3&=-2(\theta+2)x_2^{2}+(\theta+1)(x_3^{2}+x_1^{2})-2(\theta-3)x_3x_1, \\ \psi_4&=-2(\theta+2)x_3^{2}+(\theta+1)(x_1^{2}+x_2^{2})+2(\theta-3)x_1x_2, \\ \psi_5&=-2(\theta+2)x_1^{2}+(\theta+1)(x_2^{2}+x_3^{2})-2(\theta-3)x_2x_3, \\ \psi_6&=-2(\theta+2)x_3^{2}+(\theta+1)(x_1^{2}+x_2^{2})-2(\theta-3)x_1x_2. \end{aligned}\right.\tag{1}\]
Under the generating substitutions \(S\) and \(T\) of \(\mathfrak{G}_{168}\) these forms undergo the permutations
\[\EqKey{en-eq-510-2}S=(\psi_0, \psi_1, \psi_2, \psi_3, \psi_4, \psi_5, \psi_6),\quad T=(\psi_1, \psi_5)\cdot(\psi_2, \psi_3).\tag{2}\]
Cyclic permutation of \(x_1\), \(x_2\), \(x_3\) cyclically permutes the three forms \(\psi\) whose indices are quadratic residues modulo 7, and likewise the three forms \(\psi_{\nu}\) whose indices \(\nu\) are quadratic nonresidues.

\NFolio{FR2}{202}Applying the substitution \(\overline{U}\) (cf. \Go{en-eq-487-11}{(11)} on \Go{en-f-FR2-191}{p. 191}) to the forms \Go{en-eq-510-1}{(1)} gives the \emph{seven conjugate quadratic octahedral forms belonging to the second system of seven conjugate divisors \(\mathfrak{G}_{24}\).}
\[\EqKey{en-eq-511-3}\left\{\begin{aligned} \overline{\psi}_0&=(\theta+1)(x_1^{2}+x_2^{2}+x_3^{2})-(3\theta+5)(x_2x_3+x_3x_1+x_1x_2), \\ \overline{\psi}_1&=-(3\theta+1)(x_1^{2}+x_2^{2})+2(\theta-1)x_3^{2}, \\ \overline{\psi}_2&=-(3\theta+1)(x_2^{2}+x_3^{2})+2(\theta-1)x_1^{2}, \\ \overline{\psi}_3&=(\theta+1)(x_1^{2}+x_2^{2}+x_3^{2})+(3\theta+5)(x_2x_3+x_3x_1-x_1x_2), \\ \overline{\psi}_4&=-(3\theta+1)(x_3^{2}+x_1^{2})+2(\theta-1)x_2^{2}, \\ \overline{\psi}_5&=(\theta+1)(x_1^{2}+x_2^{2}+x_3^{2})+(3\theta+5)(x_2x_3-x_3x_1+x_1x_2), \\ \overline{\psi}_6&=(\theta+1)(x_1^{2}+x_2^{2}+x_3^{2})+(3\theta+5)(-x_2x_3+x_3x_1+x_1x_2). \end{aligned}\right.\tag{3}\]
Under the generating substitutions \(S\) and \(T\) these forms undergo the permutations
\[\EqKey{en-eq-511-4}S=(\overline{\psi}_0, \overline{\psi}_1, \overline{\psi}_2, \overline{\psi}_3, \overline{\psi}_4, \overline{\psi}_5, \overline{\psi}_6),\quad T=(\overline{\psi}_0, \overline{\psi}_3)\cdot(\overline{\psi}_5, \overline{\psi}_6).\tag{4}\]
Under cyclic permutations of the \(x\) they behave just like the forms \Go{en-eq-510-1}{(1)}.

Among the forms \(\psi\) of each system there are six linearly independent ones, and of course only six. Indeed, there are only the six linearly independent quadratic expressions \(x_1^{2}\), \(x_2^{2}\), \(\cdots\), \(x_1x_2\) altogether, which we can easily express in terms of the \(\psi\) of either system. \emph{The sum of the forms of each system vanishes identically.}
\[\EqKey{en-eq-512-5}\sum_{\nu=0}^{6}\psi_{\nu}=0,\quad \sum_{\nu=0}^{6}\overline{\psi}_{\nu}=0.\tag{5}\]
Expressing \(x_1^{2}\), \(x_2^{2}\), \(\cdots\), \(x_1x_2\) in terms of the forms of one system and substituting in the expressions for the other system \emph{gives the following important relations}
\[\EqKey{en-eq-512-6}\left\{\begin{aligned} \theta\overline{\psi}_{\nu}&=\psi_{\nu+3}+\psi_{\nu+5}+\psi_{\nu+6}, \\ \overline{\theta}\psi_{\nu}&=\overline{\psi}_{\nu+1}+\overline{\psi}_{\nu+2}+\overline{\psi}_{\nu+4}, \end{aligned}\right.\quad \nu=0, 1, 2, \cdots, 6\tag{6}\]
\emph{by which we can express the forms of either system in terms of the forms of the other.} In \Go{en-eq-512-6}{(6)} reduce the indices on the right \(\mkern-8mu\mon{7}\) when necessary. We can see from \Go{en-eq-512-6}{(6)} that the permutations of the forms of either system follow readily from the permutations of the forms of the other.

Since cyclic permutation of the \(x\) brings about cyclic permutation of the \(z\), the forms \(\psi_0\) and \(\overline{\psi}_0\) are also symmetric in \(z_1\), \(z_2\), \(z_3\). We can therefore write \(\psi_0\) in the form
\[\psi_0=a(z_1^{2}+z_2^{2}+z_3^{2})+b(z_2z_3+z_3z_1+z_1z_2).\]
But a short calculation from \Go{en-eq-508-10}{(10)} on \Go{en-f-FR2-200}{p. 200} gives
\[\begin{aligned} z_1^{2}+z_2^{2}+z_3^{2}&=-\theta\varepsilon^{6}(\varepsilon^{2}-\varepsilon^{5})^{2}\bigl(x_1^{2}+x_2^{2}+x_3^{2}+\overline{\theta}(x_2x_3+x_3x_1+x_1x_2)\bigr), \\ z_2z_3+z_3z_1+z_1z_2&=-\varepsilon^{6}(\varepsilon^{2}-\varepsilon^{5})^{2}\bigl(x_1^{2}+x_2^{2}+x_3^{2}-\overline{\theta}(x_2x_3+x_3x_1+x_1x_2)\bigr) \end{aligned}.\]
\NFolio{FR2}{203}Changing all the octahedral forms written in the \(z\) by a common constant factor disturbs neither the permutations \Go{en-eq-510-2}{(2)} and \Go{en-eq-511-4}{(4)} nor the relations \Go{en-eq-512-6}{(6)}. We therefore define the octahedral form \(\boldsymbol{\psi}_0(z_1, z_2, z_3)\) by
\[\EqKey{en-eq-513-7}\boldsymbol{\psi}_0=z_1^{2}+z_2^{2}+z_3^{2}+\theta(z_2z_3+z_3z_1+z_1z_2)\tag{7}\]
and find from the last two equations the relation
\[-\overline{\theta}\boldsymbol{\psi}_0(z_1, z_2, z_3)=\varepsilon^{6}(\varepsilon^{2}-\varepsilon^{5})^{2}\psi_0(x_1, x_2, x_3).\tag{8}\]
We thus arrive at the following result: \emph{The octahedral forms of the two systems are written in \(z_1\), \(z_2\), \(z_3\) as}
\[\EqKey{en-eq-513-9}\left\{\begin{aligned} \boldsymbol{\psi}_{\nu}&=\varepsilon^{6\nu}z_1^{2}+\varepsilon^{3\nu}z_2^{2}+\varepsilon^{5\nu}z_3^{2}+\theta(\varepsilon^{4\nu}z_2z_3+\varepsilon^{2\nu}z_3z_1+\varepsilon^{\nu}z_1z_2), \\ \overline{\boldsymbol{\psi}}_{\nu}&=\varepsilon^{6\nu}z_1^{2}+\varepsilon^{3\nu}z_2^{2}+\varepsilon^{5\nu}z_3^{2}+\overline{\theta}(\varepsilon^{4\nu}z_2z_3+\varepsilon^{2\nu}z_3z_1+\varepsilon^{\nu}z_1z_2), \end{aligned}\right.\tag{9}\]
\emph{where \(\nu\) runs through the values 0, 1, \(\cdots\), 6. The permutations} \Go{en-eq-510-2}{(2)} \emph{and} \Go{en-eq-511-4}{(4)}, \emph{as well as the relations} \Go{en-eq-512-5}{(5)} \emph{and} \Go{en-eq-512-6}{(6)}, \emph{continue to hold.} The forms \(\boldsymbol{\psi}_{\nu}\) follow directly from \Go{en-eq-513-7}{(7)} by repeated application of the substitution \(S\). From them we can calculate the forms \(\overline{\boldsymbol{\psi}}_{\nu}\) most easily by means of the relations \Go{en-eq-512-6}{(6)}.

\Head{\SecKey{2.1-s7}\HeadMark{2.1-h514}{§ 7. System of Invariants of Klein’s Group}§ 7. System of Invariants of Klein's Group\Fn{It is convenient in the following investigation to use the inflection triangle coordinates \(z_1\), \(z_2\), \(z_3\), so we use the notation introduced on p. 198 for the invariant forms of the fourth and sixth degrees.}.}
By \Go{en-f-FR2-189}{p. 189} the biquadratic form \(\boldsymbol{F}\) is an \emph{absolute} invariant of \(\mathfrak{G}_{168}\). The argument there shows that every invariant form of Klein's group is in fact an absolute invariant of it. By \Go{en-f-FR2-18}{p. 18} all these forms can be expressed polynomially in some finite number of them. These finitely many forms make up the \emph{``full system of forms''} of the group \(\mathfrak{G}_{168}\). \Sp{Klein} showed that this system consists of \emph{four} forms. To the forms \(\boldsymbol{F}\) and \(\boldsymbol{\Phi}\) we already know, we need add only two more, one of degree \(14\) and one of degree \(21\). Klein proves this fundamental fact by geometric arguments based on the curve of the fourth degree \(\boldsymbol{F}=0\). Any invariant form of \(\mathfrak{G}_{168}\) either contains \(\boldsymbol{F}\) as a factor or, if \(n\) is its degree, gives on being set equal to 0 a curve of degree \(n\) that meets the curve \(\boldsymbol{F}=0\) in an invariant system of \(4n\) points. Such a system consists of \(4n\) points equivalent only to one another. We can, however, easily characterize these invariant systems of points on the curve \(\boldsymbol{F}=0\) by \Go{en-f-FR2-194}{p. 194} ff.

\NFolio{FR2}{204}The invariant systems of points on the curve of the fourth degree consist first of the 24 points of inflection, the 56 points of contact of the bitangents, and the 84 sextactic points, and then of any systems of 168 equivalent points distinct from the special points just mentioned. An arbitrary invariant system of points is made up of those particular systems in such a way that it contains the 24 points of inflection \(\alpha\) times, the 56 points of contact of the bitangents \(\beta\) times, etc. Thus if \(n\) is the degree of any invariant form that does not contain \(\boldsymbol{F}\) as a factor, \(4n\) satisfies an equation
\[\EqKey{en-eq-516-1}4n=24\alpha+56\beta+84\gamma+168\delta\tag{1}\]
where \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are nonnegative integers.

We count two forms differing only by a constant factor as essentially the same. It then follows from \Go{en-eq-516-1}{(1)}, first, that for \(n<6\) there can be no invariant of Klein's group apart from the form
\[\EqKey{en-eq-517-2}\boldsymbol{F}(z_1, z_2, z_3)=z_1^{3}z_2+z_2^{3}z_3+z_3^{3}z_1\tag{2}\]
itself. Next, for \(n=6\) we have only one form, which we also know already,
\[\EqKey{en-eq-517-3}\boldsymbol{\Phi}(z_1, z_2, z_3)=5z_1^{2}z_2^{2}z_3^{2}-z_1z_2^{5}-z_2z_3^{5}-z_3z_1^{5}.\tag{3}\]
For if there were a second invariant form \(\boldsymbol{\Phi}'\) of this degree, it too would have as zeros the points of inflection of the curve of the fourth degree, since again \(\alpha=1\), \(\beta=0\), \(\gamma=0\), \(\delta=0\) would hold for it. We could then choose a constant factor \(\lambda\) so that the curve of the sixth degree \(\boldsymbol{\Phi}'-\lambda\boldsymbol{\Phi}=0\) shared any further point we pleased with the curve \(\boldsymbol{F}=0\). Thus the form \((\boldsymbol{\Phi}'-\lambda\boldsymbol{\Phi})\) would have \(\boldsymbol{F}\) as a factor without vanishing identically, and the other factor would be an invariant of the second degree, which is impossible.

For forms of degrees \(n=7\), 8, \(\cdots\), 11 it follows easily from \Go{en-eq-516-1}{(1)} that they must have \(\boldsymbol{F}\) as a factor. Thus there are only the two possibilities \(\boldsymbol{F}^{2}\) and \(\boldsymbol{F}\cdot\boldsymbol{\Phi}\) for \(n=8\) and \(n=10\). For \(n=12\) we have in addition a family of forms \((\varkappa\boldsymbol{F}^{3}+\lambda\boldsymbol{\Phi}^{2})\), which, when set equal to 0,
\[\varkappa\boldsymbol{F}^{3}+\lambda\boldsymbol{\Phi}^{2}=0\tag{4}\]
give a \emph{family of invariant curves of the twelfth degree} to which we will return below. Each of these curves has 24 cusps at the points of inflection of the curve \(\boldsymbol{F}=0\) of the fourth degree. The family otherwise covers the coordinate plane simply, so that one and only one curve of the family passes through each point of the plane.

For \(n=14\) we have an essentially new solution of the Diophantine equation \Go{en-eq-516-1}{(1)}, namely \(\alpha=0\), \(\beta=1\), \(\gamma=\delta=0\). \Sp{Klein} defined an invariant form of this degree by bordering the Hessian determinant of \(\boldsymbol{F}\) with the \NFolio{FR2}{205}first derivatives of \(\boldsymbol{\Phi}\)\Fn{The invariance of this determinant is shown on \Go{en-f-FR2-332}{p. 332} ff.}. We put
\[9\,\boldsymbol{\Psi}(z_1, z_2, z_3)=\begin{vmatrix} \frac{\partial^{2}\boldsymbol{F}}{\partial z_1^{2}}, & \frac{\partial^{2}\boldsymbol{F}}{\partial z_1\partial z_2}, & \frac{\partial^{2}\boldsymbol{F}}{\partial z_1\partial z_3}, & \frac{\partial\boldsymbol{\Phi}}{\partial z_1} \\[7pt] \frac{\partial^{2}\boldsymbol{F}}{\partial z_2\partial z_1}, & \frac{\partial^{2}\boldsymbol{F}}{\partial z_2^{2}}, & \frac{\partial^{2}\boldsymbol{F}}{\partial z_2\partial z_3}, & \frac{\partial\boldsymbol{\Phi}}{\partial z_2} \\[7pt] \frac{\partial^{2}\boldsymbol{F}}{\partial z_3\partial z_1}, & \frac{\partial^{2}\boldsymbol{F}}{\partial z_3\partial z_2}, & \frac{\partial^{2}\boldsymbol{F}}{\partial z_3^{2}}, & \frac{\partial\boldsymbol{\Phi}}{\partial z_3} \\[7pt] \frac{\partial\boldsymbol{\Phi}}{\partial z_1}, & \frac{\partial\boldsymbol{\Phi}}{\partial z_2}, & \frac{\partial\boldsymbol{\Phi}}{\partial z_3}, & 0 \end{vmatrix}.\tag{5}\]
By \Sp{Gordan}'s calculation\Fn{In the paper ``Über die typische Darstellung der ternären biquadratischen Form usw.''\Qm{26}, Math. Ann. vol. 17, p. 372 (1880).}\Qt{26}{``On the typical representation of the ternary biquadratic form, etc.''}, the expanded form is
\[\EqKey{en-eq-519-6}\left\{\begin{aligned} \boldsymbol{\Psi}&=z_1^{14}+z_2^{14}+z_3^{14}-34z_1z_2z_3(z_1^{10}z_2+\cdots)-250z_1z_2z_3(z_1^{3}z_2^{8}+\cdots) \\ &\quad+375z_1^{2}z_2^{2}z_3^{2}(z_1^{6}z_2^{2}+\cdots)+18(z_1^{7}z_2^{7}+\cdots)-126z_1^{3}z_2^{3}z_3^{3}(z_1^{2}z_2^{3}+\cdots), \end{aligned}\right.\tag{6}\]
where in each parenthesis we add the terms arising from the first by cyclic permutation of the \(z\). Clearly \(\boldsymbol{\Psi}\) does not contain \(\boldsymbol{F}\) as a factor, so the curve \(\boldsymbol{\Psi}=0\) of degree \(14\) cuts out the 56 points of contact of the bitangents on the curve of the fourth degree. The two decomposable forms of degree \(14\)
\[\EqKey{en-eq-519-7}\prod_{\nu=0}^{6}\boldsymbol{\psi}_{\nu}(z_1, z_2, z_3),\quad \prod_{\nu=0}^{6}\overline{\boldsymbol{\psi}}_{\nu}(z_1, z_2, z_3)\tag{7}\]
serve the same purpose, with \(\boldsymbol{\psi}_{\nu}\) and \(\overline{\boldsymbol{\psi}}_{\nu}\) the octahedral forms \Go{en-eq-513-9}{(9)} on \Go{en-f-FR2-203}{p. 203}. As before we see very easily \emph{that all invariant forms of degree \(14\) of the group \(\mathfrak{G}_{168}\) form a family that can be written as}
\[\EqKey{en-eq-519-8}\varkappa\boldsymbol{\Psi}+\lambda\boldsymbol{F}^{2}\boldsymbol{\Phi}\tag{8}\]
\emph{.} In particular we easily find the following expressions for the two forms \Go{en-eq-519-7}{(7)}.
\[\prod_{\nu}\boldsymbol{\psi}_{\nu}=\boldsymbol{\Psi}+(7\theta-62)\boldsymbol{F}^{2}\boldsymbol{\Phi},\quad \prod_{\nu}\overline{\boldsymbol{\psi}}_{\nu}=\boldsymbol{\Psi}+(7\overline{\theta}-62)\boldsymbol{F}^{2}\boldsymbol{\Phi}.\tag{9}\]
We will return below to the family of curves of degree \(14\) obtained by setting the form \Go{en-eq-519-8}{(8)} equal to zero.

For the next degrees \(n=16\), \(18\) and \(20\) the invariant forms again all turn out to be rationally expressible in \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\) and \(\boldsymbol{\Psi}\). The smallest odd number \(n\) allowed by \Go{en-eq-516-1}{(1)} is 21, with solution \(\alpha=\beta=\delta=0\), \(\gamma=1\) of this Diophantine equation. There can be only a single invariant form \(\boldsymbol{X}(z_1, z_2, z_3)\) \NFolio{FR2}{206}of degree \(21\). Indeed, any such form, set equal to 0, gives a curve of degree \(21\) which by \Go{en-eq-516-1}{(1)} cuts out the 84 sextactic points on the curve of the fourth degree. If there were two essentially different forms \(\boldsymbol{X}\) and \(\boldsymbol{X}'\), we could use a previous argument to form an expression \((\boldsymbol{X}-\lambda\boldsymbol{X}')\) which does not vanish identically and has \(\boldsymbol{F}\) as a factor. The other factor would be an invariant form of degree \(17\), which is impossible. \Sp{Klein} defines the form \(\boldsymbol{X}\) as the Jacobian of the forms \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\) by
\[-14\boldsymbol{X}(z_1, z_2, z_3)=\begin{vmatrix} \frac{\partial\boldsymbol{F}}{\partial z_1}, & \frac{\partial\boldsymbol{F}}{\partial z_2}, & \frac{\partial\boldsymbol{F}}{\partial z_3} \\[7pt] \frac{\partial\boldsymbol{\Phi}}{\partial z_1}, & \frac{\partial\boldsymbol{\Phi}}{\partial z_2}, & \frac{\partial\boldsymbol{\Phi}}{\partial z_3} \\[7pt] \frac{\partial\boldsymbol{\Psi}}{\partial z_1}, & \frac{\partial\boldsymbol{\Psi}}{\partial z_2}, & \frac{\partial\boldsymbol{\Psi}}{\partial z_3} \end{vmatrix}.\tag{10}\]
According to \Sp{Gordan}'s calculations we have explicitly
\[\left\{\begin{aligned} \boldsymbol{X}(z_1, z_2, z_3)&=z_1^{21}+z_2^{21}+z_3^{21}-7z_1z_2z_3(z_1^{17}z_2+\cdots)+217z_1z_2z_3(z_1^{3}z_2^{15}+\cdots) \\ &\quad-308z_1^{2}z_2^{2}z_3^{2}(z_1^{13}z_2^{2}+\cdots)-57(z_1^{14}z_2^{7}+\cdots)-289(z_1^{7}z_2^{14}+\cdots) \\ &\quad+4018z_1^{3}z_2^{3}z_3^{3}(z_1^{2}z_2^{10}+\cdots)+637z_1^{3}z_2^{3}z_3^{3}(z_1^{9}z_2^{3}+\cdots) \\ &\quad+1638z_1z_2z_3(z_1^{10}z_2^{8}+\cdots)-6279z_1^{2}z_2^{2}z_3^{2}(z_1^{6}z_2^{9}+\cdots) \\ &\quad+7007z_1^{5}z_2^{5}z_3^{5}(z_1z_2^{5}+\cdots)-10010z_1^{4}z_2^{4}z_3^{4}(z_1^{5}z_2^{4}+\cdots) \\ &\quad+10296z_1^{7}z_2^{7}z_3^{7}, \end{aligned}\right.\tag{11}\]
where again in each parenthesis we add the two terms arising from the first by cyclic permutation of the \(z\). This form decomposes into the product of 21 linear forms that when set equal to 0 represent the 21 \emph{axes of perspectivity}. Indeed, the product of these 21 linear forms is an invariant form of degree \(21\), and we have essentially only one such form.

Any system of 168 distinct points of the curve of the fourth degree equivalent with respect to \(\mathfrak{G}_{168}\) can be cut out by a curve of degree \(42\) with equation
\[\EqKey{en-eq-521-12}\varkappa\boldsymbol{\Psi}^{3}+\lambda\boldsymbol{\Phi}^{7}=0.\tag{12}\]
For we can choose the value \(\varkappa:\lambda\) so that the form on the left of \Go{en-eq-521-12}{(12)} vanishes at any prescribed point of the curve of the fourth degree. It then vanishes at all equivalent points as well.

The following main theorem is now easy to prove: \emph{The full system of forms of Klein's group consists of the forms \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\) and \(\boldsymbol{X}\).} The proof is by induction. From an arbitrary given form remove any power of \(\boldsymbol{F}\) occurring as a factor. Let the remaining form \(f(z_1, z_2, z_3)\) have degree \(n\) and give a curve \(f=0\) of degree \(n\) that cuts out on the curve \NFolio{FR2}{207}of the fourth degree an invariant system of points. By equation \Go{en-eq-516-1}{(1)} this consists of the system of points of inflection counted \(\alpha\) times, the system of points of contact of the bitangents counted \(\beta\) times, the system of sextactic points counted \(\gamma\) times, and \(\delta\) systems each of 168 distinct equivalent points\Fn{These \(\delta\) systems need of course not all be distinct.}. It is then possible to construct a form of degree \(n\)
\[\EqKey{en-eq-522-13}\boldsymbol{\Phi}^{\alpha}\boldsymbol{\Psi}^{\beta}\boldsymbol{X}^{\gamma}\cdot\prod_{i=1}^{\delta}(\varkappa_i\boldsymbol{\Psi}^{3}+\lambda_i\boldsymbol{\Phi}^{7})\tag{13}\]
with suitable factors in the product, which, when set equal to 0, gives a curve of degree \(n\) with exactly the same system of intersections on the curve \(\boldsymbol{F}=0\). We can then choose a nonzero constant \(c\) so that the form of degree \(n\)
\[f-c\,\boldsymbol{\Phi}^{\alpha}\boldsymbol{\Psi}^{\beta}\boldsymbol{X}^{\gamma}\prod_{i=1}^{\delta}(\varkappa_i\boldsymbol{\Psi}^{3}+\lambda_i\boldsymbol{\Phi}^{7})\]
has a \((4n+1)\)st zero at any point we please on the curve \(\boldsymbol{F}=0\), and hence has the factor \(\boldsymbol{F}\) on account of this extra zero. It follows that we can write \(f\) as
\[f=c\,\boldsymbol{\Phi}^{\alpha}\boldsymbol{\Psi}^{\beta}\boldsymbol{X}^{\gamma}\cdot\prod_{i=1}^{\delta}(\varkappa_i\boldsymbol{\Psi}^{3}+\lambda_i\boldsymbol{\Phi}^{7})+\boldsymbol{F}f_1\]
where \(f_1\) is a form of degree \((n-4)\). This establishes the induction, since up through degree \(n=21\) all invariant forms of \(\mathfrak{G}_{168}\) can be expressed polynomially in \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\) and \(\boldsymbol{X}\).

There must now be an algebraic relation between the \emph{four} forms \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\) and \(\boldsymbol{X}\) in the \emph{three} variables \(z_1\), \(z_2\), \(z_3\), and we still have to find it. The curve of degree \(42\) given by \Go{en-eq-521-12}{(12)} cuts out on the curve \(\boldsymbol{F}=0\) a system of 168 points, in general distinct. The points coincide in groups only for the following values. For \(\varkappa=0\) they coincide in sevens at the 24 points of inflection, for \(\lambda=0\) in threes at the 56 points of contact of the bitangents, and for a ratio \(\varkappa:\lambda\) still to be determined in pairs at the 84 sextactic points. These last points, counted once each, are cut out by \(\boldsymbol{X}=0\). Repeating the reasoning just used in connection with \Go{en-eq-522-13}{(13)} gives the form
\[\EqKey{en-eq-523-14}\boldsymbol{X}^{2}=\varkappa\boldsymbol{\Psi}^{3}+\lambda\boldsymbol{\Phi}^{7}+\boldsymbol{F}\cdot f_1\tag{14}\]
for the relation in question. Here \(f_1\) is a form of degree \(38\) and by this degree must be a polynomial in \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\) and \(\boldsymbol{\Psi}\) alone. It is easy to write the rational expression for \(f_1\) in \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\) and \(\boldsymbol{\Psi}\) with undetermined coefficients. To find the coefficients we can use the fact that substituting in \Go{en-eq-523-14}{(14)} the \NFolio{FR2}{208}expressions for the forms \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\), \(\boldsymbol{X}\) in terms of \(z_1\), \(z_2\), \(z_3\) must give an equation holding identically in the \(z\). This yields linear equations from which we can calculate the undetermined coefficients uniquely, since relation \Go{en-eq-523-14}{(14)} itself is uniquely determined. In the paper just cited, \Sp{Gordan} had in fact already found the full expression of relation \Go{en-eq-523-14}{(14)} by a different route, in the form we now give: \emph{The four forms of the full system of Klein's group \(\mathfrak{G}_{168}\) satisfy the relation}
\[\EqKey{en-eq-523-15}\left\{\begin{aligned} \boldsymbol{X}^{2}&=\boldsymbol{\Psi}^{3}+2^{6}\cdot 3^{3}\boldsymbol{\Phi}^{7}-2^{3}\cdot 11\boldsymbol{F}^{2}\boldsymbol{\Phi}\boldsymbol{\Psi}^{2}-2^{8}\boldsymbol{F}^{7}\boldsymbol{\Psi}+2^{6}\cdot 17\boldsymbol{F}^{4}\boldsymbol{\Phi}^{2}\boldsymbol{\Psi} \\ &\quad+2^{4}\cdot 3^{2}\cdot 7\boldsymbol{F}\boldsymbol{\Phi}^{4}\boldsymbol{\Psi}-2^{11}\boldsymbol{F}^{9}\boldsymbol{\Phi}+2^{9}\cdot 43\boldsymbol{F}^{6}\boldsymbol{\Phi}^{3}-2^{7}\cdot 7\cdot 67\boldsymbol{F}^{3}\boldsymbol{\Phi}^{5}, \end{aligned}\right.\tag{15}\]
\emph{which expresses the square of the form \(\boldsymbol{X}\) as a polynomial in the other three forms.}

\Head{\SecKey{2.1-s8}\HeadMark{2.1-h524}{§ 8. Invariants of Klein’s Group in Octahedral Coordinates}§ 8. Invariants of Klein's Group in Octahedral Coordinates.}
In the original octahedral coordinates the biquadratic form had, by \Go{en-f-FR2-192}{p. 192}, the form
\[\EqKey{en-eq-525-1}F(x_1, x_2, x_3)=x_1^{4}+x_2^{4}+x_3^{4}+3\overline{\theta}(x_2^{2}x_3^{2}+x_3^{2}x_1^{2}+x_1^{2}x_2^{2}).\tag{1}\]
Here let the following definition of the invariant form \(\Phi(x_1, x_2, x_3)\) of the sixth degree in terms of the Hessian determinant of \(F\) apply.
\[216(\theta-1)\Phi(x_1, x_2, x_3)=\begin{vmatrix} \frac{\partial^{2}F}{\partial x_1^{2}}, & \frac{\partial^{2}F}{\partial x_1\partial x_2}, & \frac{\partial^{2}F}{\partial x_1\partial x_3} \\[7pt] \frac{\partial^{2}F}{\partial x_2\partial x_1}, & \frac{\partial^{2}F}{\partial x_2^{2}}, & \frac{\partial^{2}F}{\partial x_2\partial x_3} \\[7pt] \frac{\partial^{2}F}{\partial x_3\partial x_1}, & \frac{\partial^{2}F}{\partial x_3\partial x_2}, & \frac{\partial^{2}F}{\partial x_3^{2}} \end{vmatrix}.\tag{2}\]
We then easily calculate the expanded form of \(\Phi\).
\[\EqKey{en-eq-525-3}\left\{\begin{aligned} \Phi&=2(x_1^{6}+x_2^{6}+x_3^{6})-5\overline{\theta}(x_1^{4}x_2^{2}+x_1^{4}x_3^{2}+x_2^{4}x_1^{2}+x_2^{4}x_3^{2}+x_3^{4}x_1^{2}+x_3^{4}x_2^{2}) \\ &\quad-20(\theta+2)x_1^{2}x_2^{2}x_3^{2}. \end{aligned}\right.\tag{3}\]
The forms \Go{en-eq-525-1}{(1)} and \Go{en-eq-525-3}{(3)} are symmetric functions of \(x_1^{2}\), \(x_2^{2}\), \(x_3^{2}\). In terms of the elementary symmetric functions \(s_1\), \(s_2\), \(s_3\) of these three quantities (cf. \GoV{I}{en-f-FR1-100}{I, 100}), they take the following simple form.
\[\EqKey{en-eq-525-4}\left\{\begin{aligned} F&=s_1^{2}-(3\theta+5)s_2, \\ \Phi&=2s_1^{3}+(5\theta-1)s_1s_2-7(5\theta+7)s_3. \end{aligned}\right.\tag{4}\]

Using these elementary symmetric functions \(s_1\), \(s_2\), \(s_3\) also makes it easy to construct two forms of degrees \(14\) and \(21\). The simplest way to find a form of degree \(14\) is to divide the product of the seven octahedral forms \Go{en-eq-510-1}{(1)} on \Go{en-f-FR2-201}{p. 201} by 4,
\[4\Psi(x_1, x_2, x_3)=\prod_{\nu=0}^{6}\psi_{\nu}(x_1, x_2, x_3)\tag{5}\]
\NFolio{FR2}{209}or, writing it out more fully,
\[\left\{\begin{aligned} \Psi&=(x_1^{2}+x_2^{2}+x_3^{2})\prod(4(3\theta+2)x_1^{4}+(\theta-1)(x_2^{4}+x_3^{4}) \\ &\quad-8\theta x_1^{2}(x_2^{2}+x_3^{2})+30(\theta-1)x_2^{2}x_3^{2}), \end{aligned}\right.\tag{6}\]
where the product runs over the three factors obtained from the expression in parentheses by cyclic permutations of the \(x\). The form \(\Psi\) is a symmetric function of \(x_1^{2}\), \(x_2^{2}\), \(x_3^{2}\) of degree 7 and weight 7 in the three elementary symmetric functions. Since it has the factor \(s_1\), we can easily write it as a sum of seven terms with undetermined coefficients. A very short calculation determines four of the coefficients if we put \(x_3=0\). For the other three coefficients we substitute some particular values of \(x_1^{2}\), \(x_2^{2}\), \(x_3^{2}\), for example \(x_1^{2}=1\), \(x_2^{2}=i\), \(x_3^{2}=-i\) or \(x_1^{2}=1\), \(x_2^{2}=\varrho\), \(x_3^{2}=\varrho^{2}\). We find the following expanded expression for the form \(\Psi\).
\[\EqKey{en-eq-526-7}\left\{\begin{aligned} \Psi&=2^{6}s_1^{7}+2^{4}\cdot 7(\theta+11)s_1^{5}s_2-2^{2}\cdot 7^{2}(41\theta-5\cdot 73)s_1^{4}s_3 \\ &\quad+7^{2}(53\theta-3^{3}\cdot 11)s_1^{3}s_2^{2}+2\cdot 7^{2}(421\theta-3\cdot 883)s_1^{2}s_2s_3 \\ &\quad-2^{2}\cdot 7^{3}(11\theta-23)s_1s_2^{3}+7^{3}(7\cdot 41\theta+23\cdot 67)s_1s_3^{2}. \end{aligned}\right.\tag{7}\]

We could express the form of degree \(21\) as the Jacobian of \(F\), \(\Phi\), \(\Psi\) with respect to \(x_1\), \(x_2\), \(x_3\). This splits into the product of the Jacobian of \(F\), \(\Phi\), \(\Psi\) with respect to \(s_1\), \(s_2\), \(s_3\) and that of \(s_1\), \(s_2\), \(s_3\) with respect to \(x_1\), \(x_2\), \(x_3\). The latter determinant is the product of \(x_1x_2x_3\) and the product of the differences of \(x_1^{2}\), \(x_2^{2}\), \(x_3^{2}\), hence the square root of \(D\cdot s_3\), where \(D\) denotes the discriminant of the cubic equation with roots \(x_1^{2}\), \(x_2^{2}\), \(x_3^{2}\). By \GoV{I}{en-f-FR1-110}{I, 110} this discriminant takes the following form in the elementary symmetric functions.
\[D=s_1^{2}s_2^{2}-4s_1^{3}s_3+18s_1s_2s_3-4s_2^{3}-27s_3^{2}.\tag{8}\]
We can, however, also define the form \(X(x_1, x_2, x_3)\) of degree \(21\) by means of the linear forms \Go{en-eq-494-1}{(1)} on \Go{en-f-FR2-194}{p. 194}, using the equation
\[8(\theta-1)X(x_1, x_2, x_3)=\prod_{\nu=0}^{20}p_{\nu}(x_1, x_2, x_3).\tag{9}\]
We then find
\[\left\{\begin{aligned} X&=-(3\theta+1)x_1x_2x_3(x_1^{2}-x_2^{2})(x_2^{2}-x_3^{2})(x_3^{2}-x_1^{2}) \\ &\cdot\prod((3\theta+2)x_1^{4}+x_2^{4}+x_3^{4}+2(\theta+2)x_1^{2}(x_2^{2}+x_3^{2})-2x_2^{2}x_3^{2}) \end{aligned}\right.\tag{10}\]
or, more briefly,
\[\EqKey{en-eq-527-11}\left\{\begin{aligned} X&=-(3\theta+1)\sqrt{Ds_3}\prod(s_1^{2}+2(\theta+1)s_2+(3\theta+1)x_1^{4} \\ &\quad-2(\theta+3)x_2^{2}x_3^{2}), \end{aligned}\right.\tag{11}\]
\NFolio{FR2}{210}where the products again run over cyclic permutations of the \(x\). Multiplying out the three expressions in parentheses in \Go{en-eq-527-11}{(11)} gives the following expanded expression for \(X\).
\[\EqKey{en-eq-527-12}\left\{\begin{aligned} X&=\sqrt{Ds_3}(2^{4}s_1^{6}+2^{3}(3\theta-7)s_1^{4}s_2+2^{2}\cdot 3(23\theta+3^{2}\cdot 5)s_1^{3}s_3 \\ &\quad-(3^{2}\cdot 11\theta+7^{2})s_1^{2}s_2^{2}-2(5\cdot 19\theta+3\cdot 151)s_1s_2s_3 \\ &\quad+2^{2}(3\theta+17)s_2^{3}+(457\theta+3\cdot 11\cdot 19)s_3^{2}). \end{aligned}\right.\tag{12}\]

We can write the expression for \(X^{2}\) in the three other forms with nine undetermined coefficients. This relation holds identically in \(s_1\), \(s_2\), \(s_3\). By requiring it to hold identically and substituting in turn \(s_3=0\), \(s_1=0\), \(s_2=0\), we can find the coefficients. The calculation is cumbersome, however.

\Head{\SecKey{2.1-s9}\HeadMark{2.1-h529}{§ 9. System of the Eight Inflection Triangles}§ 9. System of the Eight Inflection Triangles.}
To the eight conjugate divisors \(\mathfrak{G}_{21}\) of Klein's group \(\mathfrak{G}_{168}\) belong eight conjugate cubic forms as invariants, which when set equal to 0 represent the eight inflection triangles. Since one of these triangles is the triangle of reference for the \(z\), inflection triangle coordinates are appropriate here. The choice of indices of these eight forms, which we call \(\varphi_{\infty}\), \(\varphi_0\), \(\varphi_1\), \(\cdots\), \(\varphi_6\), comes from the theory of modular functions of level seven. Let the first form \(\varphi_{\infty}(z_1, z_2, z_3)\) give the triangle of reference and be defined more precisely by
\[\varphi_{\infty}=-7z_1z_2z_3.\tag{1}\]
Let it go over into \(\varphi_0\) under substitution \(T'\) on \Go{en-f-FR2-199}{p. 199}, and let \(\varphi_0\) be carried into \(\varphi_{\nu}\) by substitution \(S^{\nu}\) on \Go{en-f-FR2-197}{p. 197}. A simple calculation then yields the following form of the \(\varphi_{\nu}\).
\[\left\{\begin{aligned} \varphi_{\nu}&=z_1z_2z_3-\varepsilon^{2\nu}(z_1^{3}-z_2^{2}z_3)-\varepsilon^{\nu}(z_2^{3}-z_3^{2}z_1)-\varepsilon^{4\nu}(z_3^{3}-z_1^{2}z_2) \\ &\quad+2\varepsilon^{3\nu}z_2z_3^{2}+2\varepsilon^{5\nu}z_3z_1^{2}+2\varepsilon^{6\nu}z_1z_2^{2},\quad \nu=0, 1, 2, \cdots, 6. \end{aligned}\right.\tag{2}\]

Under the substitutions of Klein's group the eight cubic forms \(\varphi\) give a group \(\mathfrak{G}_{168}\) of 168 even permutations. As we easily verify, the two generating substitutions \(S\) and \(T'\) correspond to the permutations
\[\left\{\begin{aligned} S&=(\varphi_0, \varphi_1, \varphi_2, \varphi_3, \varphi_4, \varphi_5, \varphi_6), \\ T'&=(\varphi_{\infty}, \varphi_0)\cdot(\varphi_1, \varphi_6)\cdot(\varphi_2, \varphi_3)\cdot(\varphi_4, \varphi_5). \end{aligned}\right.\tag{3}\]

\selectlanguage{english}\frenchspacing
\UnitStart{2.2}{PART TWO, CHAPTER 2}{2.2. The Form Problem of Klein’s Group and Equations of the Seventh Degree}
\Source{Braunschweig: Vieweg, 1926, pp.~211--240}
\PaperTitle{\NFolio{FR2}{211}Chapter Two.\NL The Form Problem of Klein's Group and Equations of the Seventh Degree.}
\Head{\SecKey{2.2-s1}\HeadMark{2.2-h532}{§ 1. Statement of the Form Problem and Resolvent of the Seventh Degree}§ 1. Statement of the Form Problem and Resolvent of the Seventh Degree.}
In keeping with the general statements on \Go{en-f-FR2-19}{p. 19} ff., we are to formulate the ``form problem'' of Klein's ternary group \(\mathfrak{G}_{168}\) as follows: \emph{Given values of the four invariant forms \(F\), \(\Phi\), \(\Psi\), \(X\), which must satisfy the relation between these forms, calculate the arguments, that is, either \(x_1\), \(x_2\), \(x_3\) or \(z_1\), \(z_2\), \(z_3\).} This is a ``Galois problem'' or ``normal problem'' with 168 solutions, since from one solution all 168 solutions are known rationally. Indeed all the solutions are expressed in terms of a first solution by the 168 substitutions of our ternary group \(\mathfrak{G}_{168}\). If we work with \(x_1\), \(x_2\), \(x_3\), the numerical irrationality we must adjoin to the rational field from the start is the \emph{algebraic integer \(\theta\) of degree two}. If we prefer \(z_1\), \(z_2\), \(z_3\), we must even adjoin the \emph{seventh root of unity \(\varepsilon\)}, an algebraic integer of degree six.

As ``total resolvents'' (cf. \GoV{I}{en-f-FR1-382}{I, 382}) of lowest degree we have two equations of the seventh degree corresponding to the two systems of seven conjugate octahedral divisors \(\mathfrak{G}_{24}\). These equations are very easy to construct by expressing the power sums of the seven octahedral forms of each system in terms of the forms \(F\), \(\Phi\), \(\Psi\) and then calculating the coefficients of the resolvent by the rules of \GoV{I}{en-f-FR1-102}{I, 102} ff. \emph{In octahedral coordinates one resolvent [system of forms} \Go{en-eq-510-1}{(1)} on \Go{en-f-FR2-201}{p. 201}] \emph{takes the form}
\[\EqKey{en-eq-534-1}\left\{\begin{gathered} \psi^{7}-14(\theta+1)F\psi^{5}+14(\theta-1)\Phi\psi^{4}+7(11\theta-7)F^{2}\psi^{3} \\ +14(9\theta+19)F\Phi\psi^{2}+7\left(4(\theta+11)F^{3}-(17\theta+11)\Phi^{2}\right)\psi \\ -4\Psi=0 \end{gathered}\right.\tag{1}\]
\emph{and the second [system of forms} \Go{en-eq-511-3}{(3)} on \Go{en-f-FR2-202}{p. 202}] takes the form
\[\left\{\begin{gathered} \overline{\psi}^{7}+7(\theta+3)F\overline{\psi}^{5}-7(3\theta+1)\Phi\overline{\psi}^{4}+7(13\theta+15)F^{2}\overline{\psi}^{3} \\ -14(13\theta-1)F\Phi\overline{\psi}^{2}+7\left((31\theta+5)F^{3}-8(\theta+3)\Phi^{2}\right)\overline{\psi} \\ -\left(4\Psi-7(13\theta+31)F^{2}\Phi\right)=0, \end{gathered}\right.\tag{2}\]
\emph{while in inflection triangle coordinates the first resolvent [first system of forms} \Go{en-eq-513-9}{(9)} on \Go{en-f-FR2-203}{p. 203}] takes the form
\[\EqKey{en-eq-534-3}\left\{\begin{gathered} \boldsymbol{\psi}^{7}-7\theta\boldsymbol{F}\boldsymbol{\psi}^{5}+7\theta\boldsymbol{\Phi}\boldsymbol{\psi}^{4}-7(2\theta+5)\boldsymbol{F}^{2}\boldsymbol{\psi}^{3}+14(2\theta+3)\boldsymbol{F}\boldsymbol{\Phi}\boldsymbol{\psi}^{2} \\ +7\left((3\theta-2)\boldsymbol{F}^{3}-(\theta+3)\boldsymbol{\Phi}^{2}\right)\boldsymbol{\psi}-\left(\boldsymbol{\Psi}+(7\theta-62)\boldsymbol{F}^{2}\boldsymbol{\Phi}\right)=0, \end{gathered}\right.\tag{3}\]
\emph{which goes over directly into the second resolvent when we replace \(\theta\) by \(\overline{\theta}\).}

\NFolio{FR2}{212}After solving one of these equations of the seventh degree completely, we still know only the squares and the products in pairs of the \(x\) or the \(z\), respectively, as rational expressions. To calculate the quantities themselves from the \(\psi\) we still have to extract a square root\Fn{Note that specifying the value of the form \(X\) of odd degree uniquely determines the square root.}. For if we work, for example, with resolvent \Go{en-eq-534-1}{(1)}, we easily find from \Go{en-eq-510-1}{(1)} on \Go{en-f-FR2-201}{p. 201} the following expressions for the squares and products of the \(x\) in terms of the \(\psi_{\nu}\).
\[\left\{\begin{aligned} 56x_1^{2}&=(\theta+4)\psi_0+(3\theta-2)(\psi_1+\psi_5), \\ 56x_2^{2}&=(\theta+4)\psi_0+(3\theta-2)(\psi_2+\psi_3), \\ 56x_3^{2}&=(\theta+4)\psi_0+(3\theta-2)(\psi_4+\psi_6), \\ 56x_2x_3&=-(\theta+4)(\psi_1-\psi_5), \\ 56x_3x_1&=-(\theta+4)(\psi_2-\psi_3), \\ 56x_1x_2&=-(\theta+4)(\psi_4-\psi_6), \end{aligned}\right.\tag{4}\]
The statement follows from these. The additional square root is indispensable, since changing the signs of all the \(x\) leaves the \(\psi_{\nu}\) unchanged. If we work with resolvent \Go{en-eq-534-3}{(3)}, we must adjoin \(\varepsilon\), as noted. The squares and products of the \(z\) are then given by the ``Lagrange solvents'' (cf. \GoV{I}{en-f-FR1-413}{I, 413}) of the roots of equation \Go{en-eq-534-3}{(3)}.
\[\left\{\begin{aligned} 7z_1^{2}&=\sum_{\nu}\varepsilon^{\nu}\boldsymbol{\psi}_{\nu}, &\quad 14z_2z_3&=-(\theta+1)\sum_{\nu}\varepsilon^{3\nu}\boldsymbol{\psi}_{\nu}, \\ 7z_2^{2}&=\sum_{\nu}\varepsilon^{4\nu}\boldsymbol{\psi}_{\nu}, &\quad 14z_3z_1&=-(\theta+1)\sum_{\nu}\varepsilon^{5\nu}\boldsymbol{\psi}_{\nu}, \\ 7z_3^{2}&=\sum_{\nu}\varepsilon^{2\nu}\boldsymbol{\psi}_{\nu}, &\quad 14z_1z_2&=-(\theta+1)\sum_{\nu}\varepsilon^{6\nu}\boldsymbol{\psi}_{\nu}, \end{aligned}\right.\tag{5}\]
Here \(\nu\) runs through the numbers 0, 1, 2, \(\cdots\), 6. These equations follow directly from \Go{en-eq-513-9}{(9)} on \Go{en-f-FR2-203}{p. 203}.

\Head{\SecKey{2.2-s2}\HeadMark{2.2-h536}{§ 2. Special Resolvents of the Seventh Degree}§ 2. Special Resolvents of the Seventh Degree.}
There is a remarkable way of constructing the resolvents of the seventh degree by a direct algebraic approach, which does, admittedly, require a transcendental justification. By \Go{en-f-FR2-187}{p. 187} (at the bottom), to each divisor \(\mathfrak{G}_{\mu}\) within \(\mathfrak{G}_{168}\) (the group of all substitutions of the modular group incongruent \(\mkern-8mu\mon{7}\)) there corresponds a congruence group of level seven and index \(168\mu^{-1}\) in the modular group. Thus, corresponding to the two systems of seven octahedral groups \(\mathfrak{G}_{24}\) each, we have \emph{two systems of seven conjugate congruence groups each of index} 7. The \textbf{DB} of any one of these groups must be made up of the seven pairs of triangles of the net of triangles of the modular group \NFolio{FR2}{213}corresponding to the substitutions 1, \(S^{\pm 1}\), \(S^{\pm 2}\), \(S^{\pm 3}\), where \(S\) denotes the generator \(\begin{pmatrix} 1, & 1 \\ 0, & 1 \end{pmatrix}\) of the modular group. For the octahedral \(\mathfrak{G}_{24}\) does not contain the cyclic group \(\mathfrak{G}_{7}\) belonging to this substitution. The \textbf{DB} in question is reproduced in \Go{en-fig-FR2_213.26}{Fig. 26}. Trying the possibilities shows that there is essentially only one way to pair the boundary curves of this region. Indeed, the pairing must be such that mapping the region by the modular function \(J(\omega)\) of level one gives a seven-sheeted Riemann surface over the \(J\)-plane with admissible branching. Branch points are admissible only at \(J=0\), 1 and \(\infty\), and at the first two points only three-sheeted and two-sheeted branch points, respectively, are allowed. The claim that ``essentially'' only the pairing of the boundary curves of the \textbf{DB} shown in \Go{en-fig-FR2_213.26}{Fig. 26} exists is to be understood as follows. We can carry the pairing into another by the substitutions \(S^{\pm 1}\), \(S^{\pm 2}\), \(S^{\pm 3}\), by the reflection \(\overline{U}\) in the imaginary \(\omega\)-axis, and by \(S^{\pm 1}\cdot\overline{U}\), \(S^{\pm 2}\cdot\overline{U}\), \(S^{\pm 3}\cdot\overline{U}\). In this way, however, we obtain precisely the \textbf{DB} of all \(2\cdot 7\) congruence groups in question.

\Figs{\OneFig{FR2_213.26}{26}}
Before working out what this approach yields algebraically, let us return to the group \(\mathfrak{G}^{(\zeta)}\) commensurable with the modular group, on which we based the theory of Bring's equation of the fifth degree on \Go{en-f-FR2-100}{p. 100} ff. To this group belonged a division of the upper \(\zeta\)-half-plane into a net of circular-arc triangles of angles \(\frac{\pi}{2}\), \(\frac{\pi}{4}\), 0. Arithmetically the substitutions of this group were to be defined by means of the irrationality \(\sqrt{2}\). Since 2 is a quadratic nonresidue modulo 5, the principal congruence group of level five gave a normal divisor of index \(2\cdot 60\) in \(\mathfrak{G}^{(\zeta)}\). On the other hand, 2 is a quadratic residue modulo 7, so the principal congruence group of level seven is a normal divisor of index 168 in \(\mathfrak{G}^{(\zeta)}\). \emph{Here, then, two systems of seven conjugate congruence groups each of index} 7 \emph{must again occur.}

Let \(K(\zeta)\) denote the function that maps a pair of triangles of the new net onto the full \(K\)-plane [cf. \Go{en-f-FR2-104}{p. 104} ff.]\Fn{By \Go{en-eq-273-11}{(11)} on \Go{en-f-FR2-102}{p. 102} the function \(K(\omega)\) used there should really have been denoted by \(K(\zeta\sqrt{2})\).}. At the \NFolio{FR2}{214}three vertices of angles \(\frac{\pi}{4}\), \(\frac{\pi}{2}\), 0, let \(K\) take the values 0, 1, \(\infty\). The \textbf{DB} of each of the congruence groups of index 7 just mentioned again consists of seven pairs of triangles ranged side by side. Once again, branch points over the \(K\)-plane can occur only at \(K=0\), 1 and \(\infty\). At the first of these places only four- and two-sheeted branch points can occur, at the second only two-sheeted ones. \Go{en-fig-FR2_214.27}{Fig. 27} shows the \textbf{DB} of one of the groups, from which we can again derive the \textbf{DB} of the other groups as in the case just discussed. Trying the possibilities does give three further ways to pair the boundary curves that lead to seven-sheeted Riemann surfaces over the \(K\)-plane with admissible branching. But these three \textbf{DB} are symmetric and so are of no use to us here.

\Figs{\OneFig{FR2_214.27}{27}}
The function \(J(\omega)\) maps the \textbf{DB} of \Go{en-fig-FR2_213.26}{Fig. 26} onto a seven-sheeted surface over the \(J\)-plane with two three-sheeted branch points at \(J=0\), two two-sheeted branch points at \(J=1\) and a seven-sheeted branch point at \(J=\infty\). The rule \Go{en-eq-292-5}{(5)} on \Go{en-f-FR2-112}{p. 112} gives \(p=0\) as the genus of this surface. Let \(\sigma\) denote a univalent function on the surface, chosen so that at \(J=0\) the function \(\sigma\) vanishes on the sheet that runs separately there and \(\sigma=\infty\) holds at the point \(J=\infty\). We leave for later a third requirement that will determine \(\sigma\) completely. The algebraic relation between \(J\) and \(\sigma\), which expresses \(J\) as a rational function of the seventh degree in \(\sigma\), can then be determined from the branching of the Riemann surface alone by the method devised by \Sp{Klein}\Fn{On this relation in particular cf. ``Ges. Abh.'' III, p. 83 ff.}. Indeed, the positions of the points \(\sigma=0\) and \(\infty\) and the branching in question give us an expression for \(J\) in terms of \(\sigma\), which we set up as before (\Go{en-f-FR2-60}{pp. 60} and 128) as a proportion with three terms.
\[\EqKey{en-eq-542-1}J:(J-1):1=\sigma(\sigma^{2}+a\sigma+7b)^{3}:(\sigma^{3}+c\sigma^{2}+d\sigma+e)(\sigma^{2}+f\sigma+g)^{2}:h.\tag{1}\]
We include the factor 7 in the constant term of the first factor in parentheses on the right to shorten the subsequent calculation. By \Go{en-eq-542-1}{(1)} the following identity must hold.
\[\EqKey{en-eq-542-2}\sigma(\sigma^{2}+a\sigma+7b)^{3}-h=(\sigma^{3}+c\sigma^{2}+d\sigma+e)(\sigma^{2}+f\sigma+g)^{2}.\tag{2}\]
\NFolio{FR2}{215}Differentiating with respect to \(\sigma\) gives the further identity
\[\begin{gathered} (\sigma^{2}+a\sigma+7b)^{2}(7\sigma^{2}+4a\sigma+7b)=(\sigma^{2}+f\sigma+g)\left(7\sigma^{4}+(6c+5f)\sigma^{3}\right. \\ \left.+(5d+4cf+3g)\sigma^{2}+(4e+3df+2cg)\sigma+(2ef+dg)\right). \end{gathered}\]
Since the first factors on the right and left cannot have a linear factor in common, the preceding equation splits into the following two identities.
\[\begin{gathered} 7\sigma^{2}+4a\sigma+7b=7(\sigma^{2}+f\sigma+g), \\ 7(\sigma^{2}+a\sigma+7b)^{2}=7\sigma^{4}+(6c+5f)\sigma^{3}+(5d+4cf+3g)\sigma^{2}+\cdots+(2ef+dg). \end{gathered}\]
The unknown coefficients therefore satisfy the relations
\[\begin{gathered} 4a=7f,\quad b=g,\quad 6c+5f=14a,\quad 5d+4cf+3g=7a^{2}+98b, \\ 4e+3df+2cg=98ab,\quad 2ef+dg=343b^{2}. \end{gathered}\]
If \(a=0\), it would follow that \(f=0\), \(c=0\), \(e=0\). But \Go{en-eq-542-1}{(1)} would then give \(\sigma=0\) at \(J=1\), which is not the case. Since \(a\) is thus different from 0, we can determine the function \(\sigma\) completely by choosing any nonzero value for \(a\). It serves our purposes to put \(a=7\theta\). We then have
\[\begin{gathered} a=7\theta,\quad f=4\theta,\quad c=13\theta,\quad 19b-d=27\theta+54 \\ 3\theta d+e=165\theta b,\quad db+8\theta e=343b^{2}, \end{gathered}\]
where the fourth and fifth equations give expressions for \(d\) and \(e\) in terms of \(b\). Putting these expressions into the last equation gives the quadratic equation for \(b\)
\[4b^{2}+11(\theta+2)b+8(3\theta+2)=0\]
whose two solutions lead us to two equations \Go{en-eq-542-1}{(1)}. They correspond to the two unsymmetric \textbf{DB}, and hence to the two systems of our conjugate congruence groups of index 7. We choose the solution \(b=-\theta-3\) and so find the following values of the coefficients.
\[\begin{gathered} a=7\theta,\quad b=-(\theta+3),\quad c=13\theta,\quad d=-(46\theta+111), \\ e=-27(5\theta-2),\quad f=4\theta, \end{gathered}\]
The coefficient \(g\) equals \(b\). Finally, we find \(h\) from \Go{en-eq-542-2}{(2)} at \(\sigma=0\).
\[h=-eg^{2}=27(5\theta-2)(\theta+3)^{2}=-12^{3}.\]
\emph{The equation that expresses \(J\) as a rational function of the seventh degree in \(\sigma\) is}
\[\EqKey{en-eq-542-3}\begin{aligned} &J:(J-1):1= \\ &\sigma\left(\sigma^{2}+7\theta\sigma-7(\theta+3)\right)^{3} \\ &:\left(\sigma^{3}+13\theta\sigma^{2}-(46\theta+111)\sigma-27(5\theta-2)\right)\left(\sigma^{2}+4\theta\sigma-(\theta+3)\right)^{2} \\ &:-12^{3}. \end{aligned}\tag{3}\]

\NFolio{FR2}{216}The function \(K(\zeta)\) maps the \textbf{DB} of \Go{en-fig-FR2_214.27}{Fig. 27} onto a seven-sheeted surface over the \(K\)-plane with the following branching. At \(K=0\) there is a two-sheeted and a four-sheeted branch point, at \(K=1\) there are two two-sheeted branch points, and at \(K=\infty\) a seven-sheeted branch point. Here too the genus is \(p=0\). Denote the corresponding univalent function by \(\tau\) and choose it so that at \(K=0\) we have \(\tau=0\) on the isolated sheet and \(\tau=i\sqrt{7}=2\theta+1\) at the four-sheeted branch point, while \(\tau\) itself becomes infinite at \(K=\infty\). The expression for \(K\) as a rational function of the seventh degree in \(\tau\) then takes the form
\[K:(K-1):1=\tau(\tau+a)^{2}\left(\tau-(2\theta+1)\right)^{4}:(\tau^{3}+b\tau^{2}+c\tau+d)(\tau^{2}+e\tau+f)^{2}:g.\]
Determining the coefficients \(a\), \(b\), \(\cdots\), \(g\) by \Sp{Klein}'s method takes a little more calculation here. \emph{The expression for \(K\) as a rational function of the seventh degree in \(\tau\) takes the form}
\[\EqKey{en-eq-543-4}\begin{aligned} &K:(K-1):1= \\ &\tau\left(\tau-(3\theta-2)\right)^{2}\left(\tau-(2\theta+1)\right)^{4} \\ &:\left(\tau^{3}-2(4\theta+1)\tau^{2}-(8\theta+47)\tau+16(3\theta+1)\right)\left(\tau^{2}-(3\theta-1)\tau-(\theta+2)\right)^{2} \\ &:2^{8}. \end{aligned}\tag{4}\]

Now if we regard equation \Go{en-eq-542-3}{(3)} as an equation of the seventh degree in \(\sigma\) with one parameter \(J\), it has a monodromy group \(\mathfrak{G}_{168}\) of order 168. The corresponding Galois resolvent of degree 168 then corresponds simply to the regularly branched Riemann surface of 168 sheets to which we were led on \Go{en-f-FR2-188}{p. 188} by the \textbf{DB} of the principal congruence group of level seven of the modular group. It is clear, then, \emph{that the Galois resolvent of equation} \Go{en-eq-542-3}{(3)} \emph{reduces simply to the form problem of Klein's group in the particular case in which \(\boldsymbol{F}(z_1, z_2, z_3)=0\) holds,} provided we use inflection triangle coordinates. In this sense we call equation \Go{en-eq-542-3}{(3)} a ``\emph{special resolvent of the seventh degree}'' of the form problem of Klein's group.

A closer look confirms this. If \(\boldsymbol{F}=0\) holds, relation \Go{en-eq-523-15}{(15)} on \Go{en-f-FR2-208}{p. 208} gives
\[\boldsymbol{X}^{2}=\boldsymbol{\Psi}^{3}+12^{3}\boldsymbol{\Phi}^{7}.\tag{5}\]
The equation
\[\EqKey{en-eq-545-6}J:(J-1):1=\boldsymbol{\Psi}^{3}:\boldsymbol{X}^{2}:-12^{3}\boldsymbol{\Phi}^{7}\tag{6}\]
defines on the curve \(\boldsymbol{F}=0\) of the fourth degree a function of valence 168 that takes the same value at each set of 168 points equivalent with respect to Klein's group. In particular it becomes infinite at the 24 points of inflection, vanishes at the 56 points of contact of the bitangents and becomes \NFolio{FR2}{217}equal to 1 at the 84 sextactic points. Substituting expression \Go{en-eq-545-6}{(6)} for \(J\) in \Go{en-eq-542-3}{(3)} gives
\[\boldsymbol{\Phi}^{7}\sigma\left(\sigma^{2}+7\theta\sigma-7(\theta+3)\right)^{3}=\boldsymbol{\Psi}^{3}\]
or, after extracting the cube root,
\[\sqrt[3]{\boldsymbol{\Phi}\sigma}\left((\boldsymbol{\Phi}\sigma)^{2}+7\theta\boldsymbol{\Phi}(\boldsymbol{\Phi}\sigma)-7\boldsymbol{\Phi}^{2}(\theta+3)\right)-\boldsymbol{\Psi}=0.\]
For brevity let us put
\[\sqrt[3]{\boldsymbol{\Phi}\sigma}=\boldsymbol{\psi}\tag{7}\]
We thus do indeed recover the ``special resolvent of the seventh degree'' that follows from \Go{en-eq-534-3}{(3)} on \Go{en-f-FR2-211}{p. 211} for \(\boldsymbol{F}=0\),
\[\boldsymbol{\psi}^{7}+7\theta\boldsymbol{\Phi}\boldsymbol{\psi}^{4}-7(\theta+3)\boldsymbol{\Phi}^{2}\boldsymbol{\psi}-\boldsymbol{\Psi}=0.\tag{8}\]

An analogous argument applies to equation \Go{en-eq-543-4}{(4)} of the seventh degree in \(\tau\) with one parameter \(K\). It also has a monodromy group of order 168. Its Galois resolvent corresponds to a regularly branched Riemann surface of 168 sheets over the \(K\)-plane, branched at \(K=0\), 1 and \(\infty\). At these places there are, respectively, 42 four-sheeted, 84 two-sheeted and 24 seven-sheeted branch points. The genus of this surface thus comes out to \(p=10\). As we will show in more detail later, \emph{the Galois resolvent of equation} \Go{en-eq-543-4}{(4)} \emph{reduces simply to the form problem of Klein's group in the particular case in which the equation of the sixth degree \(\boldsymbol{\Phi}(z_1, z_2, z_3)=0\) holds.} Indeed, the curve of the sixth degree represented by this equation has no singularities and therefore has genus \(p=10\). On this curve of the sixth degree we have, as special points, first the 24 intersections with the curve \(\boldsymbol{F}=0\) of the fourth degree and then the 126 intersections with the 21 axes of perspectivity. The latter split into a system of 42 points that are poles of substitutions of period 4 and a further system of 84 points.

On the curve of the sixth degree our function \(K\) is defined by the proportion
\[\EqKey{en-eq-547-9}K:(K-1):1=\boldsymbol{\Psi}^{3}:\boldsymbol{X}^{2}:2^{8}\boldsymbol{F}^{7}\boldsymbol{\Psi}\tag{9}\]
where we must note that relation \Go{en-eq-523-15}{(15)} on \Go{en-f-FR2-208}{p. 208}, when \(\boldsymbol{\Phi}=0\) holds, takes the form
\[\boldsymbol{X}^{2}=\boldsymbol{\Psi}^{3}-2^{8}\boldsymbol{F}^{7}\boldsymbol{\Psi}.\tag{10}\]
To confirm these statements, simply substitute expression \Go{en-eq-547-9}{(9)} for \(K\) in equation \Go{en-eq-543-4}{(4)}. This leads to the ``special resolvent of the seventh degree''
\[\EqKey{en-eq-547-11}\boldsymbol{\psi}^{7}-7\theta\boldsymbol{F}\boldsymbol{\psi}^{5}-7(2\theta+5)\boldsymbol{F}^{2}\boldsymbol{\psi}^{3}+7(3\theta-2)\boldsymbol{F}^{3}\boldsymbol{\psi}-\boldsymbol{\Psi}=0\tag{11}\]
\NFolio{FR2}{218}which follows from the ``general resolvent'' \Go{en-eq-534-3}{(3)} on \Go{en-f-FR2-211}{p. 211} for \(\boldsymbol{\Phi}=0\). In fact, from equation \Go{en-eq-543-4}{(4)} we first find
\[\boldsymbol{F}\tau\left(\boldsymbol{F}\tau-(3\theta-2)\boldsymbol{F}\right)^{2}\left(\boldsymbol{F}\tau-(2\theta+1)\boldsymbol{F}\right)^{4}=\boldsymbol{\Psi}^{2}.\]
If we put
\[\sqrt{\boldsymbol{F}\tau}=\boldsymbol{\psi}\tag{12}\]
for brevity and extract the square root on both sides, relation \Go{en-eq-547-11}{(11)} reappears.

\Head{\SecKey{2.2-s3}\HeadMark{2.2-h548}{§ 3. Resolvent of the Eighth Degree}§ 3. Resolvent of the Eighth Degree.}
After the \(2\cdot 7\) octahedral groups, the eight conjugate groups \(\mathfrak{G}_{21}\) of order 21 are the largest divisors of \(\mathfrak{G}_{168}\). The eight conjugate inflection triangles correspond to them so that each triangle is carried into itself by the substitutions of its group \(\mathfrak{G}_{21}\) and thus gives an invariant form of the third degree of \(\mathfrak{G}_{21}\). It is of course appropriate to use inflection triangle coordinates \(z_1\), \(z_2\), \(z_3\) here. We denote the eight conjugate cubic forms by \(\varphi_{\infty}\), \(\varphi_0\), \(\varphi_1\), \(\cdots\), \(\varphi_6\), where the notation for the indices \(\infty\), 0, 1, \(\cdots\), 6, as already noted on \Go{en-f-FR2-210}{p. 210}, follows a convention of the theory of modular functions. The expanded forms were already calculated on \Go{en-f-FR2-210}{p. 210}, where we found
\[\EqKey{en-eq-549-1}\varphi_{\infty}=-7z_1z_2z_3\tag{1}\]
\[\EqKey{en-eq-549-2}\begin{aligned} \varphi_{\nu}&=z_1z_2z_3-\varepsilon^{2\nu}(z_1^{3}-z_2^{2}z_3)-\varepsilon^{\nu}(z_2^{3}-z_3^{2}z_1)-\varepsilon^{4\nu}(z_3^{3}-z_1^{2}z_2) \\ &\quad+2\varepsilon^{3\nu}z_2z_3^{2}+2\varepsilon^{5\nu}z_3z_1^{2}+2\varepsilon^{6\nu}z_1z_2^{2},\quad \nu=0, 1, 2, \cdots, 6. \end{aligned}\tag{2}\]
The first form corresponds in particular to the triangle of reference.

The eight forms \Go{en-eq-549-1}{(1)} and \Go{en-eq-549-2}{(2)} are the roots of an equation of the eighth degree whose coefficients are invariant forms of Klein's group of degrees 3, 6, etc. Since there are no invariant forms of odd degree below 21, all terms of the equation with odd powers of the unknown drop out except for the linear term. We can write the equation of the eighth degree in the form
\[\EqKey{en-eq-550-3}\begin{aligned} &\varphi^{8}+a\boldsymbol{\Phi}\varphi^{6}+(b\boldsymbol{\Phi}^{2}+c\boldsymbol{F}^{3})\varphi^{4}+(d\boldsymbol{\Phi}^{3}+e\boldsymbol{\Phi}\boldsymbol{F}^{3}+f\boldsymbol{\Psi}\boldsymbol{F})\varphi^{2} \\ &\quad+g\boldsymbol{X}\varphi+(h\boldsymbol{\Phi}^{4}+i\boldsymbol{\Phi}^{2}\boldsymbol{F}^{3}+k\boldsymbol{F}^{6}+l\boldsymbol{\Psi}\boldsymbol{\Phi}\boldsymbol{F})=0, \end{aligned}\tag{3}\]
where \(a\), \(b\), \(c\), \(\cdots\), \(l\) are eleven numerical constants still to be determined.

It is now very easy to express the power sums \(p_2\), \(p_4\), \(p_6\) of the \(\varphi\) in the forms \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\cdots\). Since \(p_1\), \(p_3\), \(p_5\) vanish, we then find the coefficients of \(\varphi^{6}\), \(\varphi^{4}\), \(\varphi^{2}\) in \Go{en-eq-550-3}{(3)} from \GoV{I}{en-eq-315-9}{(9)} in \GoV{I}{en-f-FR1-102}{I, 102}. To calculate \(g\), use the particular values \(z_1=1\), \(z_2=z_3=0\), for which
\[\boldsymbol{F}=0,\quad \boldsymbol{\Phi}=0,\quad \boldsymbol{X}=1,\quad \varphi_{\infty}=0,\quad \varphi_{\nu}=-\varepsilon^{2\nu}\]
\NFolio{FR2}{219}holds. But in this case \Go{en-eq-550-3}{(3)} simply gives \(\varphi^{8}+g\varphi=0\), so that \(g=1\). The constant term in \Go{en-eq-550-3}{(3)}, when set equal to 0, gives the 24 inflectional tangents. The requirement that the constant term vanish with \(z_3\) gives, by \Go{en-eq-517-2}{(2)}, \Go{en-eq-517-3}{(3)} and \Go{en-eq-519-6}{(6)} on \Go{en-f-FR2-204}{p. 204} ff.,
\[h=k=l,\quad i=18h\]
which determines the constant term up to a constant factor. The latter is conveniently calculated by using the particular values \(z_1=z_2=z_3=1\). We arrive at the result: \emph{The eight cubic forms} \Go{en-eq-549-1}{(1)} \emph{and} \Go{en-eq-549-2}{(2)} \emph{of the eight conjugate divisors \(\mathfrak{G}_{21}\) are the solutions of a resolvent of the eighth degree of the form problem of Klein's group, namely}
\[\EqKey{en-eq-551-4}\begin{aligned} &\varphi^{8}-14\boldsymbol{\Phi}\varphi^{6}+21(3\boldsymbol{\Phi}^{2}-2\boldsymbol{F}^{3})\varphi^{4}-7(10\boldsymbol{\Phi}^{3}+14\boldsymbol{\Phi}\boldsymbol{F}^{3}-\boldsymbol{\Psi}\boldsymbol{F})\varphi^{2} \\ &\quad+\boldsymbol{X}\varphi-7(\boldsymbol{\Phi}^{4}+18\boldsymbol{\Phi}^{2}\boldsymbol{F}^{3}+\boldsymbol{F}^{6}+\boldsymbol{\Psi}\boldsymbol{\Phi}\boldsymbol{F})=0. \end{aligned}\tag{4}\]

Since we can still multiply the \(z\) by a common cube root of unity without changing the \(\varphi\), we can only calculate \(z_1\), \(z_2\), \(z_3\) from the roots \(\varphi\) of the resolvent \Go{en-eq-551-4}{(4)} alone by extracting a cube root. We do find rational expressions for the ratios of the \(z\),
\[\frac{z_2}{z_3}=-\frac{\sum\limits_{\nu}\varepsilon^{\nu}\varphi_{\nu}}{2\varphi_{\infty}},\quad \frac{z_3}{z_1}=-\frac{\sum\limits_{\nu}\varepsilon^{4\nu}\varphi_{\nu}}{2\varphi_{\infty}},\quad \frac{z_1}{z_2}=-\frac{\sum\limits_{\nu}\varepsilon^{2\nu}\varphi_{\nu}}{2\varphi_{\infty}}\tag{5}\]
where \(\nu\) runs through the numbers 0, 1, \(\cdots\), 6. But for the coordinates themselves we get rational expressions only for the \emph{cubes} of the \(z\).
\[\left\{\begin{gathered} -7z_1^{3}=\varphi_{\infty}\frac{\sum\varepsilon^{2\nu}\varphi_{\nu}}{\sum\varepsilon^{4\nu}\varphi_{\nu}},\quad -7z_2^{3}=\varphi_{\infty}\frac{\sum\varepsilon^{\nu}\varphi_{\nu}}{\sum\varepsilon^{2\nu}\varphi_{\nu}}, \\ -7z_3^{3}=\varphi_{\infty}\frac{\sum\varepsilon^{4\nu}\varphi_{\nu}}{\sum\varepsilon^{\nu}\varphi_{\nu}}. \end{gathered}\right.\tag{6}\]
Nevertheless equation \Go{en-eq-551-4}{(4)} is a \emph{total resolvent} of the form problem of Klein's group, since once the value of the form \(\boldsymbol{F}\) is given, the cube root initially required to calculate the \(z\) is uniquely determined.

Of the two special resolvents of the eighth degree that arise for \(\boldsymbol{F}=0\) and for \(\boldsymbol{\Phi}=0\), the first is also easily approached directly by the theory of functions. Here we are dealing with the transformation of degree seven of the elliptic modular functions\Fn{Cf. ``Ges. Abhandl.'' III, 46 and 113, and ``Modulfunkt.'' I, 741 ff.}. One of the eight conjugate congruence groups of index 8 in the modular group, corresponding to the eight groups \(\mathfrak{G}_{21}\), has the \textbf{DB} shown in \Go{en-fig-FR2_220.28}{Fig. 28}. It consists of seven \NFolio{FR2}{220}pairs of triangles ranged side by side and one attached below\Fn{This is simply the congruence group in the modular group defined by \(\beta\equiv 0 \pmod{7}\).}. The function \(J(\omega)\) maps this \textbf{DB} onto an eight-sheeted Riemann surface over the \(J\)-plane with the following branching. At \(J=0\) two sheets run separately, while the other six come together in threes at two branch points. At \(J=1\) there are four two-sheeted branch points, and at \(J=\infty\) a seven-sheeted branch point with one sheet running separately.

\Figs{\OneFig{FR2_220.28}{28}}
This surface again has genus \(p=0\), so we can work with a univalent function. We call it \(\tau\) and stipulate that at \(J=\infty\) we have \(\tau=\infty\) at the seven-sheeted branch point and \(\tau=0\) on the isolated sheet, leaving a third stipulation for later. For \(J\) as a rational function of the eighth degree in \(\tau\) we then have the form
\[\begin{aligned} J:(J-1):1&=(\tau^{2}+\alpha\tau+\beta)(\tau^{2}+\gamma\tau+\delta)^{3} \\ &:(\tau^{4}+a\tau^{3}+b\tau^{2}+c\tau+d)^{2}:e\tau \end{aligned}\tag{7}\]
with nine numbers \(\alpha\), \(\beta\), \(\cdots\) still to be determined, as follows from the branching described. We now have the identity
\[\EqKey{en-eq-555-8}(\tau^{2}+\alpha\tau+\beta)(\tau^{2}+\gamma\tau+\delta)^{3}-e\tau=(\tau^{4}+a\tau^{3}+b\tau^{2}+c\tau+d)^{2}.\tag{8}\]
Differentiate this equation with respect to \(\tau\), multiply the result by \(\tau\) and subtract the preceding equation. Collecting terms gives the further identity
\[\begin{aligned} &(\tau^{2}+\gamma\tau+\delta)^{2}\left(7\tau^{4}+(6\alpha+4\gamma)\tau^{3}+(5\beta+3\alpha\gamma+\delta)\tau^{2}+2\beta\gamma\tau-\beta\delta\right) \\ &\quad=(\tau^{4}+a\tau^{3}+b\tau^{2}+c\tau+d)(7\tau^{4}+5a\tau^{3}+3b\tau^{2}+c\tau-d). \end{aligned}\]
Now the two expressions in the first parentheses on the left and on the right cannot have any linear factors in common. So the preceding equation splits into the two identities
\[\begin{gathered} 7\tau^{4}+(6\alpha+4\gamma)\tau^{3}+(5\beta+3\alpha\gamma+\delta)\tau^{2}+2\beta\gamma\tau-\beta\delta=7(\tau^{4}+a\tau^{3}+b\tau^{2}+c\tau+d), \\ 7\tau^{4}+5a\tau^{3}+3b\tau^{2}+c\tau-d=7(\tau^{2}+\gamma\tau+\delta)^{2}. \end{gathered}\]
\NFolio{FR2}{221}from which we get the equations determining \(\alpha\), \(\beta\), \(\cdots\),
\[\begin{gathered} 6\alpha+4\gamma=7a,\quad 5\beta+3\alpha\gamma+\delta=7b, \\ 2\beta\gamma=7c,\quad -\beta\delta=7d,\quad 5a=14\gamma, \\ 3b=7\gamma^{2}+14\delta,\quad c=14\gamma\delta,\quad d=-7\delta^{2}. \end{gathered}\]
The choices made so far for \(\tau\) determine this function only up to a constant factor still freely available. We can choose it so that \(\gamma=-5\). The eight preceding equations then give
\[\begin{gathered} a=-14,\quad \alpha=-13,\quad 3b=175+14\delta, \\ c=-70\delta,\quad d=-7\delta^{2}, \\ 3\beta=128+19\delta,\quad \beta=49\delta. \end{gathered}\]
Hence \(\delta=1\), \(b=63\), \(c=-70\), \(d=-7\), \(\beta=49\). Finally, equating the coefficients of \(\tau\) on the right and left of the identity \Go{en-eq-555-8}{(8)} yields \(e\), namely \(e=-1728\). We thus arrive at the theorem: \emph{The functions conjugate to \(\tau\) corresponding to the eight conjugate congruence groups of level seven and index} 8 \emph{are the roots of an equation of the eighth degree, which we put in the usual form}
\[\EqKey{en-eq-555-9}\begin{aligned} J:(J-1):1&=(\tau^{2}-13\tau+49)(\tau^{2}-5\tau+1)^{3} \\ &:(\tau^{4}-14\tau^{3}+63\tau^{2}-70\tau-7)^{2} \\ &:-1728\tau. \end{aligned}\tag{9}\]
This is the equation \Sp{Klein} uses as a ``substitute for the modular equation of level one'' in the transformation of degree seven of the elliptic functions\Fn{Cf. ``Ges. Abh.'' III, 31 ff., and ``Modulfunkt.'' II, 58 ff.}. From it Klein derives by a simple step the equation that he calls the ``multiplier equation of level one'' for the transformation of degree seven\Fn{For the relation between the function \(\tau\) and the modular form \(\Delta(\omega_1, \omega_2)\) of level one introduced on \Go{en-f-FR2-87}{p. 87}, see ``Ges. Abhandl.'' III, 49 and ``Modulfunkt.'' II, 64.}. This is simply the passage from equation \Go{en-eq-555-9}{(9)} to the special resolvent that follows from \Go{en-eq-551-4}{(4)} when \(\boldsymbol{F}=0\).
\[\EqKey{en-eq-555-10}\varphi^{8}-14\boldsymbol{\Phi}\varphi^{6}+63\boldsymbol{\Phi}^{2}\varphi^{4}-70\boldsymbol{\Phi}^{3}\varphi^{2}+\boldsymbol{X}\varphi-7\boldsymbol{\Phi}^{4}=0.\tag{10}\]
Indeed, using equation \Go{en-eq-545-6}{(6)} on \Go{en-f-FR2-216}{p. 216}, the last two terms of proportion \Go{en-eq-555-9}{(9)} give
\[\boldsymbol{\Phi}^{7}(\tau^{4}-14\tau^{3}+63\tau^{2}-70\tau-7)^{2}=\boldsymbol{X}^{2}\tau.\]
Multiplying by \(\boldsymbol{\Phi}\) and extracting the square root gives
\[(\boldsymbol{\Phi}\tau)^{4}-14\boldsymbol{\Phi}(\boldsymbol{\Phi}\tau)^{3}+63\boldsymbol{\Phi}^{2}(\boldsymbol{\Phi}\tau)^{2}-70\boldsymbol{\Phi}^{3}(\boldsymbol{\Phi}\tau)+\boldsymbol{X}\sqrt{\boldsymbol{\Phi}\tau}-7\boldsymbol{\Phi}^{4}=0.\]
\NFolio{FR2}{222}Comparing with \Go{en-eq-555-10}{(10)} shows that we must put
\[\sqrt{\boldsymbol{\Phi}\tau}=\varphi\tag{11}\]
to pass from equation \Go{en-eq-555-9}{(9)} to the special resolvent \Go{en-eq-555-10}{(10)}\Fn{We can develop a corresponding theory for the special resolvent of the eighth degree that follows from \Go{en-eq-551-4}{(4)} when \(\Phi=0\). Only the equation is no longer so readily accessible by the theory of functions, since here we have to work with an eight-sheeted Riemann surface ``of genus \(p=1\).''}.

There is another extensive literature on the special resolvent \Go{en-eq-555-10}{(10)}. Here we have a \emph{Jacobi equation} in which the square roots of the eight solutions can be expressed in four quantities \(A_0\), \(A_1\), \(A_2\), \(A_3\) as follows\Fn{On the notion of ``Jacobi equations'' cf. p. 71 ff. above.}.
\[\left\{\begin{aligned} \sqrt{\varphi_{\infty}}&=-i\sqrt{7}A_0, \\ \sqrt{\varphi_{\nu}}&=A_0+\varepsilon^{6\nu}A_1+\varepsilon^{5\nu}A_2+\varepsilon^{3\nu}A_3. \end{aligned}\right.\tag{12}\]
These expansions are particularly easy to write down if we introduce \(A_0\), \(A_1\), \(A_2\), \(A_3\) as modular forms of level seven and work with their series in successive powers of \(q=e^{\pi i\omega}\). But here too \Sp{Klein} succeeded in developing a purely algebraic theory, independent of transcendental aids, that works with the ``contact curves of the third degree'' of the plane curve \(\boldsymbol{F}=0\) of the fourth degree\Fn{Cf. ``Ges. Abhandl.'' III, 115 ff., or ``Modulfunkt.'' I, 716 ff.}.

\Head{\SecKey{2.2-s4}\HeadMark{2.2-h557}{§ 4. General Equation of the Seventh Degree with Galois Group G\_(168)}§ 4. General Equation of the Seventh Degree with Galois Group \(\mathfrak{G}_{168}\).}
Just as we based the treatment of the general equation of the fifth degree on the theory of the icosahedron above on \Go{en-f-FR2-153}{p. 153} ff., \Sp{Klein}\Fn{``Ges. Abhandl.'' II, 407.} early on took up the problem of using the ternary group \(\mathfrak{G}_{168}\) he had discovered to solve the most general equation of the seventh degree whose Galois group is isomorphic to that ternary group \(\mathfrak{G}_{168}\). He succeeded in reducing the solution of any equation of this kind \emph{rationally} to the form problem of the ternary \(\mathfrak{G}_{168}\). Reducing it to a special form problem with \(F=0\), however, required solving an auxiliary equation of the fourth degree. Following directly on \Sp{Klein}'s work, \Sp{Gordan}\Fn{``Über Gleichungen siebenten Grades mit einer Gruppe von 168 Substitutionen''\Qm{27} I and II, Math. Ann., vols. 20 and 25. The reader will do well to consult Klein's account of Gordan's papers in ``Ges. Abhandl.'' II, 426 first, since Gordan's papers, filled as they are with enormous calculations, always make for somewhat laborious reading.}\Qt{27}{``On equations of the seventh degree with a group of 168 substitutions''} devoted two papers to this subject and established a theorem on the affect functions of the equation in question, which we will come to later.

\NFolio{FR2}{223}We write the equation of the seventh degree, with the term of the sixth degree absent, in the form
\[\EqKey{en-eq-559-1}f(x)=x^{7}+a_2x^{5}+a_3x^{4}+a_4x^{3}+a_5x^{2}+a_6x+a_7=0\tag{1}\]
and denote its roots by \(\alpha_0\), \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_6\). We have been able to generate \(\mathfrak{G}_{168}\) as a permutation group in two ways from two permutations \(S\) and \(T\), namely from the two permutations given in \Go{en-eq-510-2}{(2)} on \Go{en-f-FR2-201}{p. 201} and in \Go{en-eq-511-4}{(4)} on \Go{en-f-FR2-202}{p. 202}, respectively. Let the first two permutations
\[\EqKey{en-eq-559-2}S=(\alpha_0, \alpha_1, \alpha_2, \alpha_3, \alpha_4, \alpha_5, \alpha_6),\quad T=(\alpha_1, \alpha_5)\cdot(\alpha_2, \alpha_3)\tag{2}\]
generate the Galois group \(\mathfrak{G}_{168}\) of equation \Go{en-eq-559-1}{(1)}. The first question then is how to characterize the ``affect'' (cf. \GoV{I}{en-f-FR1-386}{I, 386}) of equation \Go{en-eq-559-1}{(1)}.

To answer this, note that \(\mathfrak{G}_{168}\) has \emph{two} systems each of seven conjugate divisors \(\mathfrak{G}_{24}\) of octahedral type. Corresponding to the second system, equation \Go{en-eq-559-1}{(1)} has a resolvent of the seventh degree, which we write in the form
\[\EqKey{en-eq-560-3}\overline{f}(x)=x^{7}+\overline{a}_2x^{5}+\overline{a}_3x^{4}+\overline{a}_4x^{3}+\overline{a}_5x^{2}+\overline{a}_6x+\overline{a}_7=0\tag{3}\]
and whose roots we call \(\overline{\alpha}_0\), \(\overline{\alpha}_1\), \(\cdots\), \(\overline{\alpha}_6\). The equations \Go{en-eq-512-6}{(6)} on \Go{en-f-FR2-202}{p. 202} tell us directly how to define this resolvent. We express its roots \(\overline{\alpha}_{\nu}\) in terms of the \(\alpha_{\nu}\) in the form
\[\EqKey{en-eq-560-4}\theta\overline{\alpha}_{\nu}=\alpha_{\nu+6}+\alpha_{\nu+5}+\alpha_{\nu+3},\quad \nu=0, 1, \cdots, 6\FnM{en16}.\tag{4}\]\FnT{en16}{Gordan writes the factor 2 on the left in place of \(\theta\). This also works, but is inconvenient, since later on avoidable ``accessory'' irrationalities would arise besides the ``natural'' irrationality \(\theta\) of Klein's group.}First, the second term does indeed drop out of \Go{en-eq-560-3}{(3)} as well. In addition, applying \Go{en-eq-559-2}{(2)} permutes the \(\overline{\alpha}_{\nu}\) among themselves, giving the corresponding rearrangements
\[\EqKey{en-eq-560-5}S'=(\overline{\alpha}_0, \overline{\alpha}_1, \overline{\alpha}_2, \overline{\alpha}_3, \overline{\alpha}_4, \overline{\alpha}_5, \overline{\alpha}_6),\quad T'=(\overline{\alpha}_0, \overline{\alpha}_3)\cdot(\overline{\alpha}_5, \overline{\alpha}_6).\tag{5}\]
This gives us the second representation of the permutation group \(\mathfrak{G}_{168}\) that follows from \Go{en-eq-511-4}{(4)} on \Go{en-f-FR2-202}{p. 202}. We can also get it as follows. If we generate the first representation from \(S^{-1}\) and
\[S^{-1}\cdot T\cdot S=(\alpha_0, \alpha_4)\cdot(\alpha_1, \alpha_2)\]
then transforming by the substitution
\[U=(\alpha_1, \alpha_6)\cdot(\alpha_2, \alpha_5)\cdot(\alpha_3, \alpha_4)\]
gives the permutations
\[\begin{gathered} U^{-1}\cdot S^{-1}\cdot U=(\alpha_0, \alpha_1, \alpha_2, \alpha_3, \alpha_4, \alpha_5, \alpha_6), \\ U^{-1}\cdot S^{-1}\cdot T\cdot S\cdot U=(\alpha_0, \alpha_3)\cdot(\alpha_5, \alpha_6), \end{gathered}\]
which agree formally with \Go{en-eq-560-5}{(5)}.

\NFolio{FR2}{224}The relationship between equations \Go{en-eq-559-1}{(1)} and \Go{en-eq-560-3}{(3)} is reciprocal. Since the sums of the roots vanish, \Go{en-eq-560-4}{(4)} gives conversely
\[\EqKey{en-eq-561-6}\overline{\theta}\alpha_{\nu}=\overline{\alpha}_{\nu+1}+\overline{\alpha}_{\nu+2}+\overline{\alpha}_{\nu+4},\quad \nu=0, 1, \cdots, 6.\tag{6}\]
Now the symmetric functions of the roots of one equation, expressed in the roots of the other by \Go{en-eq-561-6}{(6)} or \Go{en-eq-560-4}{(4)}, give expressions invariant under \(\mathfrak{G}_{168}\). In particular, calculate the power sums of the \(\overline{\alpha}_{\nu}\) and convert them to elementary symmetric functions by the formulas of \GoV{I}{en-f-FR1-102}{I, 102}. First we have
\[s_1=0,\quad \overline{s}_1=0,\quad \theta\overline{s}_2=\overline{\theta}s_2\]
which still gives us no affect function. Calculating the third power sum, on the other hand, leads to the equation
\[(2-\theta)\overline{s}_3=2\boldsymbol{A}_3\tag{7}\]
where \(\boldsymbol{A}_3\) is the following seven-term expression.
\[\EqKey{en-eq-561-8}\boldsymbol{A}_3=\alpha_6\alpha_5\alpha_3+\alpha_0\alpha_6\alpha_4+\alpha_1\alpha_0\alpha_5+\alpha_2\alpha_1\alpha_6+\alpha_0\alpha_3\alpha_2+\alpha_1\alpha_4\alpha_3+\alpha_2\alpha_5\alpha_4.\tag{8}\]
\emph{Thus in \(\boldsymbol{A}_3\) we have the simplest affect function of equation} \Go{en-eq-559-1}{(1)}, \emph{in terms of which all the other affect functions can be expressed rationally, with the aid of the elementary symmetric functions, by Lagrange's theorem in} \GoV{I}{en-f-FR1-378}{I, 378}\emph{.} For any expression of the second degree in the \(\alpha\) invariant under \(\mathfrak{G}_{168}\) is seen to be a symmetric function of the roots. On the other hand, as we readily verify, function \Go{en-eq-561-8}{(8)} of the roots \(\alpha_{\nu}\) does indeed take 30 distinct forms under the symmetric group. From \Go{en-eq-561-8}{(8)} we at once obtain as an affect function of the fourth degree
\[\EqKey{en-eq-561-9}\begin{aligned} \boldsymbol{A}_4&=\alpha_0\alpha_1\alpha_2\alpha_4+\alpha_1\alpha_2\alpha_3\alpha_5+\alpha_2\alpha_3\alpha_4\alpha_6+\alpha_0\alpha_3\alpha_4\alpha_5+\alpha_1\alpha_4\alpha_5\alpha_6 \\ &\quad+\alpha_0\alpha_2\alpha_5\alpha_6+\alpha_0\alpha_1\alpha_3\alpha_6, \end{aligned}\tag{9}\]
where the terms on the right in \Go{en-eq-561-8}{(8)} and \Go{en-eq-561-9}{(9)} correspond as complements. Applying the substitution
\[\alpha_0=\overline{\alpha}_0, \alpha_1=\overline{\alpha}_6, \alpha_2=\overline{\alpha}_5, \alpha_3=\overline{\alpha}_4, \alpha_4=\overline{\alpha}_3, \alpha_5=\overline{\alpha}_2, \alpha_6=\overline{\alpha}_1\tag{10}\]
gives the affect functions
\[\begin{aligned} \overline{\boldsymbol{A}}_3&=\overline{\alpha}_1\overline{\alpha}_2\overline{\alpha}_4+\overline{\alpha}_0\overline{\alpha}_1\overline{\alpha}_3+\overline{\alpha}_6\overline{\alpha}_0\overline{\alpha}_2+\overline{\alpha}_5\overline{\alpha}_6\overline{\alpha}_1+\overline{\alpha}_4\overline{\alpha}_5\overline{\alpha}_0+\overline{\alpha}_3\overline{\alpha}_4\overline{\alpha}_6+\overline{\alpha}_2\overline{\alpha}_3\overline{\alpha}_5, \\ \overline{\boldsymbol{A}}_4&=\overline{\alpha}_0\overline{\alpha}_6\overline{\alpha}_5\overline{\alpha}_3+\overline{\alpha}_6\overline{\alpha}_5\overline{\alpha}_4\overline{\alpha}_2+\overline{\alpha}_5\overline{\alpha}_4\overline{\alpha}_3\overline{\alpha}_1+\overline{\alpha}_4\overline{\alpha}_3\overline{\alpha}_2\overline{\alpha}_0+\overline{\alpha}_3\overline{\alpha}_2\overline{\alpha}_1\overline{\alpha}_6 \\ &\quad+\overline{\alpha}_2\overline{\alpha}_1\overline{\alpha}_0\overline{\alpha}_5+\overline{\alpha}_1\overline{\alpha}_0\overline{\alpha}_6\overline{\alpha}_4 \end{aligned}\]
of equation \Go{en-eq-560-3}{(3)}.

If we regard the permutation group \(\mathfrak{G}_{168}\) of the \(\alpha_{\nu}\) as a finite group of ``septenary'' linear substitutions, then by the theorem on \Go{en-f-FR2-18}{p. 18} there is a finite number of corresponding invariant forms in which all these forms can be expressed polynomially. More detail is given by a theorem of \Sp{Gordan}, to which the papers mentioned above are \NFolio{FR2}{225}chiefly devoted. Gordan's theorem reads as follows: \emph{The invariant forms of the permutation group \(\mathfrak{G}_{168}\) of the \(\alpha_{\nu}\) can be expressed polynomially in the elementary symmetric functions of the \(\alpha_{\nu}\) and the affect functions obtained from the elementary symmetric functions of the \(\overline{\alpha}_{\nu}\) by expressing them in the \(\alpha_{\nu}\). Of these, the elementary symmetric functions \(s_6\), \(s_7\) and the affect functions obtained from \(\overline{s}_6\), \(\overline{s}_7\) can be expressed rationally in the rest. Among the latter there is a further relation in which \(s_5\) and the ``affect function'' \(\overline{s}_5\) rise to the sixth degree.} For the proof we must refer to Gordan's own account.

The affect function given by \(\overline{s}_4\) is, apart from symmetric terms and the factor 12,
\[\sum_{\nu}(\alpha_{\nu+3}+\alpha_{\nu+5}+\alpha_{\nu+6})\alpha_{\nu+3}\alpha_{\nu+5}\alpha_{\nu+6}.\]
To express, for example, the function \(\boldsymbol{A}_4\) in accordance with Gordan's theorem, split the product \(s_1\boldsymbol{A}_3\) into the two sums
\[\begin{aligned} s_1\boldsymbol{A}_3&=\sum_{\nu}(\alpha_{\nu}+\alpha_{\nu+1}+\alpha_{\nu+2}+\alpha_{\nu+4})\alpha_{\nu+3}\alpha_{\nu+5}\alpha_{\nu+6} \\ &\quad+\sum_{\nu}(\alpha_{\nu+3}+\alpha_{\nu+5}+\alpha_{\nu+6})\alpha_{\nu+3}\alpha_{\nu+5}\alpha_{\nu+6}. \end{aligned}\]
The first sum is found to equal \((s_4-\boldsymbol{A}_4)\), so since \(s_1=0\) we find the expression
\[\boldsymbol{A}_4=s_4+\sum_{\nu}(\alpha_{\nu+3}+\alpha_{\nu+5}+\alpha_{\nu+6})\alpha_{\nu+3}\alpha_{\nu+5}\alpha_{\nu+6}.\]

The permutations of the Galois group \(\mathfrak{G}_{168}\) can be characterized very easily by means of the affect function \(\boldsymbol{A}_4\). First note that all the permutations are \emph{even}. Each term of \(\boldsymbol{A}_4\) is carried into itself by three permutations of period 2 that permute the other six terms among themselves. Thus for the first term we have the permutations
\[(\alpha_0, \alpha_1)\cdot(\alpha_2, \alpha_4),\quad (\alpha_0, \alpha_2)\cdot(\alpha_4, \alpha_1),\quad (\alpha_0, \alpha_4)\cdot(\alpha_1, \alpha_2).\tag{11}\]
Altogether the seven terms of \(\boldsymbol{A}_4\) give us in this way \emph{the 21 permutations of period} 2. Next form the four triples from the four factors of the first term of \(\boldsymbol{A}_4\). Each triple is carried into itself by two mutually inverse cyclic permutations of period 3. To each of these permutations we must add a cyclic permutation of \(\alpha_3\), \(\alpha_5\), \(\alpha_6\), which do not occur in the first term, using the following rule.
\[\left\{\begin{aligned} (\alpha_1, \alpha_2, \alpha_4)\cdot(\alpha_6, \alpha_5, \alpha_3),\quad (\alpha_4, \alpha_2, \alpha_1)\cdot(\alpha_3, \alpha_5, \alpha_6), \\ (\alpha_0, \alpha_4, \alpha_2)\cdot(\alpha_6, \alpha_5, \alpha_3),\quad (\alpha_2, \alpha_4, \alpha_0)\cdot(\alpha_3, \alpha_5, \alpha_6), \\ (\alpha_0, \alpha_1, \alpha_4)\cdot(\alpha_6, \alpha_5, \alpha_3),\quad (\alpha_4, \alpha_1, \alpha_0)\cdot(\alpha_3, \alpha_5, \alpha_6), \\ (\alpha_2, \alpha_1, \alpha_0)\cdot(\alpha_6, \alpha_5, \alpha_3),\quad (\alpha_0, \alpha_1, \alpha_2)\cdot(\alpha_3, \alpha_5, \alpha_6). \end{aligned}\right.\tag{12}\]
\NFolio{FR2}{226}The 56 permutations obtained in this way from all seven terms of \(\boldsymbol{A}_4\) are \emph{the 56 permutations of period} 3 in \(\mathfrak{G}_{168}\). Six permutations of period 4 carry the first term into itself. We can write them as \((\alpha_0,\penalty300  \alpha_i,\penalty300  \alpha_k,\penalty300  \alpha_l)\), with \(\alpha_i\), \(\alpha_k\), \(\alpha_l\) running through the six arrangements of \(\alpha_1\), \(\alpha_2\), \(\alpha_4\). As they stand these permutations are odd. To each we must append a transposition of two of \(\alpha_3\), \(\alpha_5\), \(\alpha_6\).
\[\left\{\begin{aligned} (\alpha_0, \alpha_1, \alpha_2, \alpha_4)\cdot(\alpha_5, \alpha_6),\quad (\alpha_0, \alpha_4, \alpha_2, \alpha_1)\cdot(\alpha_5, \alpha_6), \\ (\alpha_0, \alpha_2, \alpha_1, \alpha_4)\cdot(\alpha_6, \alpha_3),\quad (\alpha_0, \alpha_4, \alpha_1, \alpha_2)\cdot(\alpha_6, \alpha_3), \\ (\alpha_0, \alpha_1, \alpha_4, \alpha_2)\cdot(\alpha_3, \alpha_5),\quad (\alpha_0, \alpha_2, \alpha_4, \alpha_1)\cdot(\alpha_3, \alpha_5). \end{aligned}\right.\tag{13}\]
In this way the seven terms of \(\boldsymbol{A}_4\) give \emph{the 42 permutations of period} 4 of our group \(\mathfrak{G}_{168}\). Each of the eight cyclic divisors \(\mathfrak{G}_{7}\) contains a permutation \((\alpha_0,\penalty300  \alpha_1,\penalty300  \alpha_i,\penalty300  \alpha_k,\penalty300  \alpha_l,\penalty300  \alpha_m,\penalty300  \alpha_n)\) that generates the divisor \(\mathfrak{G}_{7}\). In any case one of these divisors is generated by
\[\EqKey{en-eq-564-14}(\alpha_0, \alpha_1, \alpha_2, \alpha_3, \alpha_4, \alpha_5, \alpha_6).\tag{14}\]
We can obtain the remaining seven permutations \((\alpha_0,\penalty300  \alpha_1,\penalty300  \alpha_i,\penalty300  \cdots)\) from \Go{en-eq-564-14}{(14)} by transforming it by the seven permutations of \(\mathfrak{G}_{168}\) that either leave \(\alpha_0\) and \(\alpha_1\) unchanged or interchange them. First there are the three permutations
\[(\alpha_2, \alpha_3)\cdot(\alpha_4, \alpha_6),\quad (\alpha_2, \alpha_4)\cdot(\alpha_3, \alpha_6),\quad (\alpha_2, \alpha_6)\cdot(\alpha_3, \alpha_4)\]
which transform permutation \Go{en-eq-564-14}{(14)} respectively into
\[\EqKey{en-eq-564-15}\left\{\begin{gathered} (\alpha_0, \alpha_1, \alpha_3, \alpha_2, \alpha_6, \alpha_5, \alpha_4),\quad (\alpha_0, \alpha_1, \alpha_4, \alpha_6, \alpha_2, \alpha_5, \alpha_3), \\ (\alpha_0, \alpha_1, \alpha_6, \alpha_4, \alpha_3, \alpha_5, \alpha_2) \end{gathered}\right.\tag{15}\]
and then the four permutations
\[\begin{gathered} (\alpha_0, \alpha_1)\cdot(\alpha_2, \alpha_4),\quad (\alpha_0, \alpha_1)\cdot(\alpha_3, \alpha_6), \\ (\alpha_2, \alpha_3, \alpha_4, \alpha_6)\cdot(\alpha_0, \alpha_1),\quad (\alpha_2, \alpha_6, \alpha_4, \alpha_3)\cdot(\alpha_0, \alpha_1), \end{gathered}\]
which transform \Go{en-eq-564-14}{(14)} respectively into the inverses of the following four permutations.
\[\EqKey{en-eq-564-16}\left\{\begin{aligned} (\alpha_0, \alpha_1, \alpha_6, \alpha_5, \alpha_2, \alpha_3, \alpha_4),\quad (\alpha_0, \alpha_1, \alpha_3, \alpha_5, \alpha_4, \alpha_6, \alpha_2), \\ (\alpha_0, \alpha_1, \alpha_2, \alpha_5, \alpha_6, \alpha_4, \alpha_3),\quad (\alpha_0, \alpha_1, \alpha_4, \alpha_5, \alpha_3, \alpha_2, \alpha_6). \end{aligned}\right.\tag{16}\]
Repetition of the eight permutations \Go{en-eq-564-14}{(14)}, \Go{en-eq-564-15}{(15)} and \Go{en-eq-564-16}{(16)} gives \emph{the 48 permutations of period} 7 in \(\mathfrak{G}_{168}\).

\Head{\SecKey{2.2-s5}\HeadMark{2.2-h565}{§ 5. Reduction of the Equation of the Seventh Degree to the Form Problem of Klein’s Group}§ 5. Reduction of the Equation of the Seventh Degree to the Form Problem of Klein's Group.}
As already noted, \Sp{Klein} was able to reduce the solution of the general equation of the seventh degree \Go{en-eq-559-1}{(1)} on \Go{en-f-FR2-223}{p. 223} with Galois group \(\mathfrak{G}_{168}\) \emph{rationally} to the form problem of the ternary \(\mathfrak{G}_{168}\)\Fn{Cf. ``Ges. Abhandl.'' II, 407.}. We \NFolio{FR2}{227}prove this possibility by a new and entirely simple procedure, avoiding the use of the seventh root of unity \(\varepsilon\) and adjoining only the quadratic irrationality \(\theta\).

Alongside the octahedral point coordinates \(x_1\), \(x_2\), \(x_3\), first introduce the corresponding line coordinates \(u_1\), \(u_2\), \(u_3\). They transform ``contragrediently'' to the \(x\), that is, so that \((u_1x_1+u_2x_2+u_3x_3)\) is always absolutely invariant. The generating substitutions of Klein's group in line coordinates that correspond to the two substitutions \Go{en-eq-491-19}{(19)} on \Go{en-f-FR2-193}{p. 193} are then
\[\left\{\begin{aligned} 2u_1'&=-\overline{\theta}u_1-u_2+u_3, \\ 2u_2'&=\overline{\theta}u_1-u_2+u_3, \\ 2u_3'&=\theta u_2+\theta u_3, \end{aligned}\right.\tag{\(S\)}\]
\[u_1'=-u_1,\quad u_2'=-u_2,\quad u_3'=u_3\tag{\(T\)}\]
so that the substitutions written in line coordinates are simply the complex conjugates of those written in point coordinates.

The 21 centers of perspectivity are represented by setting equal to zero as many linear forms \(P_0(u_1, u_2, u_3)\), \(P_1(u_1, u_2, u_3)\), \(\cdots\), \(P_{20}(u_1, u_2, u_3)\). We can write them down at once as the complex conjugates of the forms \Go{en-eq-494-1}{(1)} on \Go{en-f-FR2-194}{p. 194} for the axes of perspectivity.
\[\left\{\begin{aligned} P_0&=2u_1, &\quad P_7&=2u_2, &\quad P_{14}&=2u_3, \\ P_1&=-\overline{\theta}u_1-u_2+u_3, &\quad P_8&=\overline{\theta}u_1-u_2+u_3, &\quad P_{15}&=\theta u_2+\theta u_3, \\ P_2&=\theta u_1+\theta u_3, &\quad P_9&=u_1-\overline{\theta}u_2-u_3, &\quad P_{16}&=u_1+\overline{\theta}u_2-u_3, \\ P_3&=-u_1+\overline{\theta}u_2-u_3, &\quad P_{10}&=u_1+\overline{\theta}u_2+u_3, &\quad P_{17}&=\theta u_1-\theta u_3, \\ P_4&=-u_1+u_2+\overline{\theta}u_3, &\quad P_{11}&=\theta u_1+\theta u_2, &\quad P_{18}&=-u_1+u_2-\overline{\theta}u_3, \\ P_5&=\overline{\theta}u_1+u_2+u_3, &\quad P_{12}&=-\theta u_2+\theta u_3, &\quad P_{19}&=\overline{\theta} u_1-u_2-u_3, \\ P_6&=-\theta u_1+\theta u_2, &\quad P_{13}&=-u_1-u_2+\overline{\theta}u_3, &\quad P_{20}&=u_1+u_2+\overline{\theta}u_3. \end{aligned}\right.\tag{1}\]
Under \(S\) and \(T\) the forms \(P(u_1, u_2, u_3)\) behave exactly like the forms \(p(x_1, x_2, x_3)\), for which cf. \Go{en-f-FR2-194}{p. 194} ff.
\[(P_0, P_1, P_2, \cdots, P_6)\cdot(P_7, P_8, P_9, \cdots, P_{13})\cdot(P_{14}, P_{15}, P_{16}, \cdots, P_{20})\tag{\(S\)}\]
\[\left\{\begin{aligned} P_0'&=-P_0, &\quad P_1'&=P_5, &\quad P_2'&=-P_{17}, &\quad P_3'&=P_9, \\ P_4'&=-P_{18}, &\quad P_5'&=P_1, &\quad P_6'&=-P_6, &\quad P_7'&=-P_7, \\ P_8'&=-P_{19}, &\quad P_9'&=P_3, &\quad P_{10}'&=-P_{16}, &\quad P_{11}'&=-P_{11}, \\ P_{12}'&=P_{15}, &\quad P_{13}'&=P_{20}, &\quad P_{14}'&=P_{14}, &\quad P_{15}'&=P_{12}, \\ P_{16}'&=-P_{10}, &\quad P_{17}'&=-P_2, &\quad P_{18}'&=-P_4, &\quad P_{19}'&=-P_8, \\ P_{20}'&=P_{13}. \end{aligned}\right.\tag{\(T\)}\]

\NFolio{FR2}{228}Our next aim is to construct from the seven roots \(\alpha_{\nu}\) of the equation \(f(x)=0\) a system of 21 conjugate functions that behave under the generating permutations
\[S=(\alpha_0, \alpha_1, \alpha_2, \alpha_3, \alpha_4, \alpha_5, \alpha_6),\quad T=(\alpha_1, \alpha_5)\cdot(\alpha_2, \alpha_3)\]
exactly as the forms \(P\) do. It is easy to see how to construct such functions. Consider that the center \(P_0=0\) is carried into itself by the substitutions of a dihedral group \(\mathfrak{G}_{8}\) generated by the two substitutions
\[\EqKey{en-eq-569-2}\left\{\begin{aligned} u_1'&=u_1, &\quad u_2'&=u_3, &\quad u_3'&=-u_2, \\ u_1'&=-u_1, &\quad u_2'&=-u_2, &\quad u_3'&=u_3 \end{aligned}\right..\tag{2}\]
The first generates a cyclic divisor \(\mathfrak{G}_{4}\) under which \(P_0\) is absolutely invariant. Under the other four substitutions \(P_0\) changes sign. To the substitutions \Go{en-eq-569-2}{(2)} correspond the permutations
\[\EqKey{en-eq-569-3}(\alpha_1, \alpha_5)\cdot(\alpha_2, \alpha_6, \alpha_3, \alpha_4),\quad (\alpha_1, \alpha_5)\cdot(\alpha_2, \alpha_3)\tag{3}\]
as we find by going back to the forms \Go{en-eq-510-1}{(1)} on \Go{en-f-FR2-201}{p. 201}, which undergo the same permutations. We now have to construct from the \(\alpha_{\nu}\) a function that takes 21 forms under \(\mathfrak{G}_{168}\) apart from changes of sign, stays unchanged under the first permutation \Go{en-eq-569-3}{(3)}, and changes sign under the second. The simplest functions satisfying these requirements are the function of the second degree
\[\EqKey{en-eq-569-4}(\alpha_1-\alpha_5)(\alpha_2+\alpha_3-\alpha_4-\alpha_6)\tag{4}\]
and the cubic function
\[\EqKey{en-eq-569-5}(\alpha_1-\alpha_5)(\alpha_2\alpha_3-\alpha_4\alpha_6).\tag{5}\]
Using these functions directly, however, would not yet get us where we want to go, because a bilinear form that we will set up in a moment would vanish identically. But for our purposes it suffices to add in both cases the factor \(\alpha_0^{2}\), which does not disturb the conditions satisfied by the functions\Fn{The root \(\alpha_0\) does not occur in the permutations \Go{en-eq-569-3}{(3)}.}.

Choosing the function \Go{en-eq-569-4}{(4)}, say, we add the factor \(\alpha_0^{2}\) and construct the 21 functions by repeated application of \(S\) and \(T\).
\[\left\{\begin{aligned} A_{\nu}&=\alpha_{\nu}^{2}(\alpha_{\nu+1}-\alpha_{\nu+5})(\alpha_{\nu+2}+\alpha_{\nu+3}-\alpha_{\nu+4}-\alpha_{\nu+6}), \\ A_{\nu+7}&=\alpha_{\nu}^{2}(\alpha_{\nu+2}-\alpha_{\nu+3})(\alpha_{\nu+4}+\alpha_{\nu+6}-\alpha_{\nu+1}-\alpha_{\nu+5}),\quad \nu=0, 1, 2, \cdots, 6. \\ A_{\nu+14}&=\alpha_{\nu}^{2}(\alpha_{\nu+4}-\alpha_{\nu+6})(\alpha_{\nu+1}+\alpha_{\nu+5}-\alpha_{\nu+2}-\alpha_{\nu+3}), \end{aligned}\right.\tag{6}\]
If we write the system out in full, we see at once that under the permutations \(S\) and \(T\) these 21 functions transform just like the linear forms \(P\).

\NFolio{FR2}{229}Now form the sum of the 21 products \(A_kP_k\) and denote it, as a function of \(u_1\), \(u_2\), \(u_3\) and \(\alpha_0\), \(\alpha_1\), \(\cdots\), \(\alpha_6\), by \(h(u|\alpha)\).
\[\EqKey{en-eq-571-7}h(u|\alpha)=\sum_{k=0}^{20}A_k(\alpha)P_k(u).\tag{7}\]
We then have the theorem: \emph{The function \(h(u|\alpha)\) is absolutely invariant whenever the \(u\) undergo a substitution of Klein's group and the \(\alpha\) undergo the corresponding permutation.} Collecting the terms of function \Go{en-eq-571-7}{(7)} by the \(u\), we find
\[h(u|\alpha)=u_1x_1(\alpha)+u_2x_2(\alpha)+u_3x_3(\alpha)\tag{8}\]
where the \(x(\alpha)\) are the following three functions of the roots \(\alpha\).
\[\EqKey{en-eq-571-9}\left\{\begin{aligned} x_1(\alpha)&=(2A_0-A_3-A_4+A_9+A_{10}-A_{13}+A_{16}-A_{18}+A_{20}) \\ &\quad+\theta(A_2-A_6+A_{11}+A_{17})+\overline{\theta}(-A_1+A_5+A_8+A_{19}), \\ x_2(\alpha)&=(-A_1+A_4+A_5+2A_7-A_8-A_{13}+A_{18}-A_{19}+A_{20}) \\ &\quad+\theta(A_6+A_{11}-A_{12}+A_{15})+\overline{\theta}(A_3-A_9+A_{10}+A_{16}), \\ x_3(\alpha)&=(A_1-A_3+A_5+A_8-A_9+A_{10}+2A_{14}-A_{16}-A_{19}) \\ &\quad+\theta(A_2+A_{12}+A_{15}-A_{17})+\overline{\theta}(A_4+A_{13}-A_{18}+A_{20}). \end{aligned}\right.\tag{9}\]
The invariance of \(h(u|\alpha)\) brings us to the important theorem: \emph{The three functions of the fourth degree of the roots \(\alpha_{\nu}\) obtained in} \Go{en-eq-571-9}{(9)} \emph{undergo the substitutions of Klein's ternary group \(\mathfrak{G}_{168}\) in point coordinates when the \(\alpha\) undergo the permutations of the Galois group of the equation \(f(x)=0\).} For the \(x(\alpha)\) transform contragrediently to the \(u\) and thus cogrediently with the original point coordinates. It remains only to prove that the expressions \Go{en-eq-571-9}{(9)} do not vanish identically. If they did, they would also vanish when we put \(\alpha_3=\alpha_4=\alpha_5=\alpha_6=0\). In this case, however, we find
\[\begin{aligned} x_1(\alpha)&=\alpha_0\alpha_1\alpha_2\left(2\alpha_0-\alpha_1-\alpha_2-\theta(\alpha_1-\alpha_2)\right), \\ x_2(\alpha)&=\alpha_0\alpha_1\alpha_2\left(\alpha_1+\alpha_2-2\alpha_0-\theta(\alpha_1-\alpha_2)\right), \\ x_3(\alpha)&=\alpha_0\alpha_1\alpha_2(\alpha_1-\alpha_2)\overline{\theta}, \end{aligned}\]
where we have used the relation \(\theta+\overline{\theta}+1=0\)\Fn{Had we used the function \Go{en-eq-569-4}{(4)} or \Go{en-eq-569-5}{(5)} directly, or added only the factor \(\alpha_0\), the same procedure would have given expressions \(x(\alpha)\) that vanish identically.}.

In these calculations we have used Klein's ternary group \(\mathfrak{G}_{168}\) in the form introduced above in octahedral coordinates. This is important algebraically because, as we already pointed out, it lets us avoid using the \NFolio{FR2}{230}seventh root of unity \(\varepsilon\) and adjoin only the quadratic irrationality \(\theta\).

Equations \Go{en-eq-571-9}{(9)} do indeed reduce the task of solving our general equation of the seventh degree \(f(x)=0\) with Galois group \(\mathfrak{G}_{168}\) rationally to the form problem of the ternary group \(\mathfrak{G}_{168}\). For the \(x\) on the right sides of equations \Go{en-eq-525-4}{(4)}, \Go{en-eq-526-7}{(7)} and \Go{en-eq-527-12}{(12)} on \Go{en-f-FR2-208}{p. 208} ff., substitute the expressions \Go{en-eq-571-9}{(9)} in the \(\alpha_{\nu}\). We thus get four polynomials in the \(\alpha_{\nu}\) that are invariant under \(\mathfrak{G}_{168}\) and by Gordan's theorem (\Go{en-f-FR2-225}{p. 225}) can therefore be expressed polynomially in the coefficients \(a_k\), \(\overline{a}_k\) of equations \Go{en-eq-559-1}{(1)} and \Go{en-eq-560-3}{(3)} on \Go{en-f-FR2-223}{p. 223}\Fn{When equation \Go{en-eq-559-1}{(1)} is given, the coefficients \(\overline{a}_k\) of \Go{en-eq-560-3}{(3)} are ``known rationally'' as its affect functions.}. The task of calculating \(x_1\), \(x_2\), \(x_3\) from given values of these four functions is the ``form problem'' of Klein's group. \emph{After adjoining the numerical irrationality \(\theta\) of degree two, the solution of the equation \(f(x)=0\) of the seventh degree with Galois group \(\mathfrak{G}_{168}\) is reduced rationally to the form problem of Klein's group. The form problem takes the place of the Galois resolvent of that equation and shows its ``normal character'' by the fact that all 168 solutions can be expressed linearly in terms of any one of them with the help of \(\theta\).}

\Sp{Klein} also took up the problem of reducing the ``general'' form problem of the ternary group \(\mathfrak{G}_{168}\) to a ``special'' one with \(F=0\), and finds that solving an accessory biquadratic equation is both necessary and sufficient for this purpose\Fn{Cf. ``Ges. Abhandl.'' II, 421.}. The task is to associate to an arbitrary point \((x_1, x_2, x_3)\) of the coordinate plane a point \((y_1, y_2, y_3)\) on the curve \(F=0\) of the fourth degree in a covariant way. One way to do so is to intersect the \emph{linear polar} of the point \((x_1, x_2, x_3)\) with respect to the curve of the fourth degree with that curve. This gives the two equations
\[\begin{gathered} x_1\left(2x_1^{2}+3\overline{\theta}(x_2^{2}+x_3^{2})\right)y_1+x_2\left(2x_2^{2}+3\overline{\theta}(x_3^{2}+x_1^{2})\right)y_2 \\ +x_3\left(2x_3^{2}+3\overline{\theta}(x_1^{2}+x_2^{2})\right)y_3=0, \\ y_1^{4}+y_2^{4}+y_3^{4}+3\overline{\theta}(y_2^{2}y_3^{2}+y_3^{2}y_1^{2}+y_1^{2}y_2^{2})=0. \end{gathered}\]
To determine one of the four points of intersection we do indeed have to solve an equation of the fourth degree. These developments would be more important if in solving the form problem of Klein's group transcendentally we had to rely on elliptic modular functions alone (the case \(F=0\)), and so had to accept an ``accessory'' equation. But this is by no means the case.

\NFolio{FR2}{231}\Head{\SecKey{2.2-s6}\HeadMark{2.2-h575}{§ 6. Solution of the Special Form Problems of Klein’s Group}§ 6. Solution of the Special Form Problems of Klein's Group.}
We know from the nonmetacyclic character of \(\mathfrak{G}_{168}\) that the solution of the form problem of Klein's group cannot be sought in algebra. To describe how \(x_1\), \(x_2\), \(x_3\) depend on the values of the forms \(F\), \(\Phi\), \(\Psi\), \(X\), or how \(z_1\), \(z_2\), \(z_3\) depend on the values of \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\), \(\boldsymbol{X}\), we must therefore have recourse to the theory of functions, which goes beyond algebra. The basic idea is \emph{to avoid considering directly the dependence of \(x_1\), \(x_2\), \(x_3\) on \(F\), \(\Phi\), \(\Psi\), \(X\) and to put between these two systems of quantities a new variable \(\zeta\) or two homogeneous variables \(\zeta_1\), \(\zeta_2\), to be calculated from \(F\), \(\Phi\), \(\Psi\), \(X\), in terms of which both the forms \(F\), \(\Phi\), \(\Psi\), \(X\) and especially \(x_1\), \(x_2\), \(x_3\) can then be expressed as single-valued functions.} We have here a so-called ``\emph{uniformizing variable}'' \(\zeta\), whose existence and nature are given by the ``\emph{limit-circle theorem}'' of automorphic functions\Fn{Cf. ``Ges. Abhandl.'' III, 627 and ``Autom. Funkt.'' II, 408 ff.}.

Here, to be sure, we need this theorem only in the lowest cases of all. Let a Riemann surface of genus \(p=0\) be given, say a plane. Mark on it any \(n\) points \(e_1\), \(e_2\), \(\cdots\), \(e_n\) and assign to them \(n\) integers \(l_1\), \(l_2\), \(\cdots\), \(l_n\) that are \(\geqq 2\). The plane (Riemann surface) is said to have ``signature'' \((0,\penalty300  n; l_1,\penalty300  l_2,\penalty300  \cdots,\penalty300  l_n)\), the first number giving the genus. Then by the theorem just mentioned there exists on the plane a ``linearly polymorphic function'' \(\zeta\), and essentially only one\Fn{A function with in general infinitely many values, transforming by a fractional linear substitution with real coefficients on going around the points \(e\).}, that maps the plane, cut appropriately, onto the \textbf{DB} of a real substitution group. This region is a polygon in the ``upper \(\zeta\)-half-plane'' with \(n\) ``fixed vertices'' of angles \(\frac{2\pi}{l_1}\), \(\frac{2\pi}{l_2}\), \(\cdots\), \(\frac{2\pi}{l_n}\). This \textbf{DB} likewise receives the ``signature'' \((0,\penalty300  n; l_1,\penalty300  l_2,\penalty300  \cdots,\penalty300  l_n)\). The \((2n-6)\)-fold continuum\Fn{Three of the \(n\) points \(e\) can be brought to prescribed positions by a linear substitution. That still leaves \((n-3)\) ``complex'' values \(e\) to be chosen freely, so that we do indeed have a \(2(n-3)\)-fold continuum.} of planes with this signature corresponds bijectively to the \((2n-6)\)-fold continuum of the \textbf{DB} of this signature\Fn{For all the details cf. ``Autom. Funkt.'' I, 383 ff. and II, 440 ff.}. In what follows we use only the two lowest cases, \(n=3\) and \(n=4\). In the first case we always have a symmetric \textbf{DB}. If we draw a circle through the three points \(e_1\), \(e_2\), \(e_3\), its interior (and likewise its exterior) is mapped onto a circular-arc triangle of angles \(\frac{\pi}{l_1}\), \(\frac{\pi}{l_2}\), \(\frac{\pi}{l_3}\) in the \(\zeta\)-half-plane. In correspondence with the whole substitution group we then get \NFolio{FR2}{232}a single covering of the whole \(\zeta\)-half-plane by a net of such triangles\Fn{The few low cases in which the net covers the whole \(\zeta\)-plane are treated in the text as excluded.}. In the case \(n=4\), however, symmetry is a special case.

In the special case \(F=0\) of the form problem of Klein's group, we can also solve the form problem by \emph{modular functions}, following the developments on \Go{en-f-FR2-182}{p. 182} ff. In the sense explained just above, however, this is a detour. Still, it is the only approach that has actually been carried out so far, using the inflection triangle coordinates \(z_1\), \(z_2\), \(z_3\). We will give only the results here and refer to ``Modulfunktionen'' for all further details. In the case \(\boldsymbol{F}=0\) we first calculate the modular forms of level one \(g_2\), \(g_3\) and \(\Delta\) (cf. \Go{en-f-FR2-86}{p. 86}) from the forms \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\), \(\boldsymbol{X}\) of Klein's group by the equations\Fn{Cf. ``Modulf.'' I, 737.}
\[\boldsymbol{\Phi}=-\Delta,\quad \boldsymbol{\Psi}=12g_2\Delta^{2},\quad \boldsymbol{X}=216g_3\Delta^{3}.\tag{1}\]
From \(g_2\), \(g_3\) and \(\Delta\) we then calculate the periods \(\omega_1\), \(\omega_2\) by the rules on \Go{en-f-FR2-89}{p. 89} ff., which gives us the uniformizing variables as well as the expansion variable \(q=e^{\pi i\omega}\). We then solve the form problem of Klein's group simply by treating \(z_1\), \(z_2\), \(z_3\) as modular functions of level seven and representing them analytically as such. This is done with the series expansions (cf. ``Modulf.'' II, 393)
\[\EqKey{en-eq-578-2}\left\{\begin{aligned} z_1&=-\left(\frac{2\pi}{\omega_2}\right)^{2}q^{\frac{8}{7}}(1-4q^{2}+3q^{4}+5q^{6}+\cdots), \\ z_2&=+\left(\frac{2\pi}{\omega_2}\right)^{2}q^{\frac{4}{7}}(1-3q^{2}-q^{4}+8q^{6}+\cdots), \\ z_3&=+\left(\frac{2\pi}{\omega_2}\right)^{2}q^{\frac{2}{7}}(1-3q^{2}+*+4q^{6}+\cdots), \end{aligned}\right.\tag{2}\]
where the asterisk in the third series draws attention to the absence of the term in \(q^{4}\)\Fn{There is only a slight discrepancy here. The substitution denoted so far by \(S\) does not correspond to the generating substitution \(\omega_1'=\omega_1+\omega_2\), \(\omega_2'=\omega_2\) of the modular group denoted by that name, but to its inverse, the substitution \(\omega_1'=\omega_1-\omega_2\), \(\omega_2'=\omega_2\).}. The coefficients are all integers and can be derived from the exponents by a simple number-theoretical rule (cf. ``Modulf.'' II, 583). Finally we find representations of the \(z\) in terms of the \(\vartheta_1\)-function in ``Modulf.'' II, 394.

\NFolio{FR2}{233}If we followed the older view and worked with the lowest resolvents, those of the eighth and seventh degrees, in place of the Galois problem, then in the case \(\boldsymbol{F}=0\) the modular and multiplier equations for the transformation of degree seven of the elliptic functions and their resolvents of the seventh degree would take the place of the form problem. Their roots would then have to be expressed as modular functions or forms of level seven, respectively, in series in \(q\).

The use of modular functions fits into the general scheme just developed as follows. First, using equation \Go{en-eq-545-6}{(6)} on \Go{en-f-FR2-216}{p. 216}, form the quantity \(J\) from the forms \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\), \(\boldsymbol{X}\). Earlier (\Go{en-f-FR2-188}{p. 188}) the \textbf{DB} of the principal congruence group of level seven lay as a 168-sheeted surface over the \(J\)-plane and led us to our curve \(\boldsymbol{F}=0\) of the fourth degree. By the limit-circle theorem this argument can be reversed. Mark the three points \(e_1=1\), \(e_2=0\), \(e_3=\infty\) in the \(J\)-plane and prescribe the signature \((0,\penalty300  3; 2,\penalty300  3,\penalty300  \infty)\). The corresponding linearly polymorphic function is then \(\omega(J)\), and our approach leads to uniformization by modular functions.

We can now see why using modular functions is a detour. The signature \((0,\penalty300  3; 2,\penalty300  3,\penalty300  7)\) and its corresponding polymorphic function \(\zeta(J)\) already achieve the uniformization. All that matters is that the 168-sheeted surface over the \(J\)-plane map onto a region that covers the net of circular-arc triangles of angles \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{7}\) only once. This gives the region made up of 168 pairs of triangles shown in ``Ges. Abhandl.'' III, 126 or in ``Modulfunkt.'' I, 370, which has always been used for more detailed geometric investigations of the Riemann surface in question\Fn{To make that figure easier to take in, the \(\zeta\)-half-plane is carried by a linear transformation onto the interior of a circle.}. The region in question is simply once more the \textbf{DB} of the principal congruence group of level seven within the group of substitutions of the \(\zeta\), whose arithmetic character is described in ``Autom. Funkt.'' I, 606 ff.\Fn{Cf. also the \Sp{author}'s paper ``Über den arithmetischen Charakter der zu den Verzweigungen \((2, 3, 7)\) und \((2, 4, 7)\) gehörenden Dreiecksfunktionen''\Qm{28}, Math. Ann., vol. 41, p. 443.}\Qt{28}{``On the arithmetic character of the triangle functions that belong to the branchings \((2, 3, 7)\) and \((2, 4, 7)\)''}. The quantity \(\zeta\) is a single-valued function of \(\omega\), whereas conversely \(\omega\) depends on \(\zeta\) as an infinitely many-valued function. This accounts for the preference for \(\zeta\) over \(\omega\) in our uniformization. The representations of \(z_1\), \(z_2\), \(z_3\) in terms of \(\zeta\), however, have yet to be investigated in detail.

The case \(\boldsymbol{\Phi}=0\) of our form problem has an entirely analogous transcendental theory, which has as yet been developed only a little. First observe that the curve of the sixth degree \(\boldsymbol{\Phi}=0\) \NFolio{FR2}{234}contains the 24 conjugate poles of the cyclic divisors \(\mathfrak{G}_{7}\), as well as the 42 poles of the cyclic divisors \(\mathfrak{G}_{4}\) specified on \Go{en-f-FR2-196}{p. 196}. The curve, however, does not pass through the 21 remaining poles of \(\mathfrak{G}_{4}\) (the 21 centers of perspectivity), or through any pole of a cyclic divisor \(\mathfrak{G}_{3}\). On the other hand, the 21 axes of perspectivity meet the curve \(\boldsymbol{\Phi}=0\) in 84 further conjugate points besides those 42 conjugate poles. We now return to the function \(K\) on the curve \(\boldsymbol{\Phi}=0\), already defined on \Go{en-f-FR2-217}{p. 217}, which is given by
\[\EqKey{en-eq-582-3}K:(K-1):1=\boldsymbol{\Psi}^{3}:\boldsymbol{X}^{2}:2^{8}\boldsymbol{F}^{7}\boldsymbol{\Psi}.\tag{3}\]
It is of valence 168 and always takes a given complex value at 168 points equivalent with respect to \(\mathfrak{G}_{168}\). These points are generally distinct. However, for \(K=1\) they coincide in pairs at 84 distinct points, for \(K=0\) in fours at 42 distinct points, and for \(K=\infty\) in sevens at 24 distinct points. We immediately conclude that the function \(K\) maps the curve of the sixth degree onto a 168-sheeted Riemann surface over the \(K\)-plane with 84 two-sheeted branch points over \(K=1\), 42 four-sheeted branch points over \(K=0\), 24 seven-sheeted branch points over \(K=\infty\) and no further branch points. The genus of this surface does indeed come out to \(p=10\), in agreement with the genus of the plane curve of the sixth degree without double points.

Again mark the points \(e_1=1\), \(e_2=0\), \(e_3=\infty\) in the \(K\)-plane and introduce the polymorphic function \(\zeta(K)\) corresponding to the signature \((0,\penalty300  3; 2,\penalty300  4,\penalty300  7)\), and thus also the net of circular-arc triangles of angles \(\frac{\pi}{2}\), \(\frac{\pi}{4}\), \(\frac{\pi}{7}\). The main result is the following theorem: \emph{In the case \(\boldsymbol{\Phi}=0\) the transcendental solution of the form problem of Klein's group is given by automorphic functions of the group of signature \((0,\penalty300  3; 2,\penalty300  4,\penalty300  7)\).} What has already been worked out in this direction can be found in ``Autom. Funkt.'' I, 606 ff. and the author's paper just mentioned. First, the arithmetic rule for the corresponding group of substitutions of \(\zeta\) is known. It was also easy to show that its principal congruence group of level seven again has index 168 and that the corresponding \textbf{DB} leads to the 168-sheeted surface over the \(K\)-plane described above. Thus \(z_1\), \(z_2\), \(z_3\) are again, in the case \(\boldsymbol{\Phi}=0\), ``automorphic functions of level seven.''

If we want usable analytic representations of \(z_1\), \(z_2\), \(z_3\), then, following our experience with the case \(\boldsymbol{F}=0\), we can take the detour of introducing the polymorphic function of signature \((0,\penalty300  3; 2,\penalty300  4,\penalty300  \infty)\). The corresponding group, commensurable with the modular group, is presented on \Go{en-f-FR2-100}{p. 100} ff. with the aid of the irrationality \(\sqrt{2}\). The ground forms \(h_1\), \(h_2\), \(h_4\) of this group could be defined as modular forms of level two and expanded into the power series \Go{en-eq-278-9}{(9)} on \Go{en-f-FR2-105}{p. 105}. In terms of these forms, \NFolio{FR2}{235}the invariants of Klein's group in the case \(\boldsymbol{\Phi}=0\) are expressed as
\[\boldsymbol{F}=h_4,\quad \boldsymbol{\Psi}=h_1^{2}h_4^{3},\quad \boldsymbol{X}=h_1h_2h_4^{4}\cdot\sqrt{h_4}\tag{4}\]
This is confirmed by comparing equation \Go{en-eq-582-3}{(3)} with the equation known from \Go{en-f-FR2-105}{p. 105}.
\[K:(K-1):1=h_1^{4}:h_2^{2}:256h_4\]
Since 2 is a quadratic residue modulo 7, the principal congruence group of level seven within the group of signature \((0,\penalty300  3; 2,\penalty300  4,\penalty300  \infty)\) again has index 168, just as within the modular group. In \(z_1\), \(z_2\), \(z_3\) we have the simplest system of forms of this group. As such forms they are of dimension \((-2)\) and their ratios give functions of valence six. The series expansions corresponding to formulas \Go{en-eq-578-2}{(2)} have yet to be investigated in detail.

\Head{\SecKey{2.2-s7}\HeadMark{2.2-h585}{§ 7. Solution of the General Form Problem of Klein’s Group}§ 7. Solution of the General Form Problem of Klein's Group.}
We speak of the ``general form problem'' of the ternary group \(\mathfrak{G}_{168}\) when neither of the cases \(\boldsymbol{F}=0\), \(\boldsymbol{\Phi}=0\) just treated applies. To prepare for the transcendental solution of this form problem, we now introduce the \emph{family of curves of the twelfth degree}
\[\EqKey{en-eq-586-1}\varkappa\boldsymbol{\Phi}^{2}+4\boldsymbol{F}^{3}=0\tag{1}\]
each of which is carried into itself by the substitutions of \(\mathfrak{G}_{168}\). For \(\varkappa=0\) we have the curve of the fourth degree \(\boldsymbol{F}=0\) counted three times, while for \(\varkappa=\infty\) we have the curve of the sixth degree \(\boldsymbol{\Phi}=0\) counted twice. \emph{All the other curves} \Go{en-eq-586-1}{(1)} \emph{are irreducible.} The only possible invariant factors of the left side of \Go{en-eq-586-1}{(1)} of degree \(m<12\) would be \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\boldsymbol{F}^{2}\) and \(\boldsymbol{F}\cdot\boldsymbol{\Phi}\), and these are excluded. So if the left side of \Go{en-eq-586-1}{(1)} had a factor \(f\) of degree \(m<12\), this factor would belong to a divisor of \(\mathfrak{G}_{168}\) of index \(\mu>1\), and the left side of \Go{en-eq-586-1}{(1)} would contain \(\mu\) conjugate factors \(f_1=f\), \(f_2\), \(f_3\), \(\cdots\), \(f_{\mu}\). Since \(\mu\geqq 7\), we would have \(m=1\), with the three possibilities \(\mu=7\), 8 and 12. But \(\mathfrak{G}_{168}\) has no system of 7, 8 or 12 conjugate linear forms.

If in place of the inflection triangle coordinates \(z_1\), \(z_2\), \(z_3\) we introduce ordinary Cartesian coordinates \(x\), \(y\) by
\[x:y:1=z_1:z_2:z_3,\]
equation \Go{en-eq-586-1}{(1)} becomes
\[4x^{3}+\varkappa y^{2}+\cdots=0\]
where all terms not shown are of degree greater than 3. It follows that the 24 poles of the cyclic divisors \(\mathfrak{G}_{7}\), which are the common base points of all curves of the pencil \Go{en-eq-586-1}{(1)}, are \emph{cusps} of the irreducible curves. By a familiar rule an irreducible curve \Go{en-eq-586-1}{(1)} with \NFolio{FR2}{236}no further singular points has genus \(p=31\).

If there is to be a further singular point, all points equivalent to it with respect to \(\mathfrak{G}_{168}\) are at once singular points of the same kind. Thus we must see what becomes of the curve \Go{en-eq-586-1}{(1)} when we choose the parameter \(\varkappa\) so that it passes through one of the other systems of poles of \(\mathfrak{G}_{168}\)\Fn{Note that 168, or even 84, further singular points cannot occur.}. Only the 28 conjugate poles of the cyclic groups \(\mathfrak{G}_{3}\) and the 21 centers of perspectivity can come into question, since the remaining poles always lie on one of the two curves \(\boldsymbol{F}=0\), \(\boldsymbol{\Phi}=0\) and so cannot come into question for the irreducible curves \Go{en-eq-586-1}{(1)}.

Since \(z_1=1\), \(z_2=1\), \(z_3=1\) are the coordinates of one of the 28 poles of the groups \(\mathfrak{G}_{3}\), the irreducible curve with equation
\[\EqKey{en-eq-589-2}4\boldsymbol{F}^{3}-27\boldsymbol{\Phi}^{2}=0\tag{2}\]
passes through the 28 poles of the \(\mathfrak{G}_{3}\). We readily verify that the curve has \emph{double points} at the 28 poles in question, so that its genus drops to \(p=3\). Here we have the curve of the twelfth degree and fourth class corresponding by the principle of duality to the curve \(\boldsymbol{F}=0\) of the fourth degree and twelfth class. Its 28 double points and 24 cusps correspond to the 28 bitangents and 24 points of inflection of that curve.

It is more convenient to examine the irreducible curve of the twelfth degree passing through the 21 centers of perspectivity in octahedral coordinates \(x_1\), \(x_2\), \(x_3\), where we can use, say, the particular center \(x_1=0\), \(x_2=0\). We readily see that the curve again has \emph{double points} at the 21 centers, so that the genus now drops to \(p=10\). To determine the corresponding value of the parameter \(\varkappa\), substitute
\[x_1=0,\quad x_2=0,\quad x_3=\varepsilon^{4}(\varepsilon^{2}+\varepsilon^{5}-\varepsilon^{4}-\varepsilon^{3})\]
in the transformation formulas \Go{en-eq-508-10}{(10)} on \Go{en-f-FR2-200}{p. 200} to find
\[\begin{aligned} z_1&=\varepsilon^{2}(\varepsilon+\varepsilon^{6}-\varepsilon^{2}-\varepsilon^{5}), \\ z_2&=\varepsilon(\varepsilon^{4}+\varepsilon^{3}-\varepsilon-\varepsilon^{6}), \\ z_3&=\varepsilon^{4}(\varepsilon^{2}+\varepsilon^{5}-\varepsilon^{4}-\varepsilon^{3}). \end{aligned}\]
From here apply the substitution \(S^{4}\) to pass to the real center of perspectivity
\[\begin{aligned} z_1&=\varepsilon+\varepsilon^{6}-\varepsilon^{2}-\varepsilon^{5}, \\ z_2&=\varepsilon^{4}+\varepsilon^{3}-\varepsilon-\varepsilon^{6}, \\ z_3&=\varepsilon^{2}+\varepsilon^{5}-\varepsilon^{4}-\varepsilon^{3}. \end{aligned}\]
\NFolio{FR2}{237}A short calculation then shows that the curve of the family \Go{en-eq-586-1}{(1)} passing through this point has the equation
\[\EqKey{en-eq-590-3}\boldsymbol{\Phi}^{2}+4\boldsymbol{F}^{3}=0.\tag{3}\]
Thus we record the theorem: \emph{The irreducible curves of the family} \Go{en-eq-586-1}{(1)} \emph{have genus \(p=31\), with the two exceptions} \Go{en-eq-589-2}{(2)} \emph{and} \Go{en-eq-590-3}{(3)}, \emph{where the genera drop to \(p=3\) and \(p=10\).}

Now introduce also the family of curves of degree \(14\) invariant under \(\mathfrak{G}_{168}\), with equation
\[\EqKey{en-eq-591-4}\boldsymbol{\Psi}-8\lambda\boldsymbol{F}^{2}\boldsymbol{\Phi}=0.\tag{4}\]
They all pass through the 56 conjugate poles of the cyclic groups \(\mathfrak{G}_{3}\) and the 42 conjugate poles of the cyclic groups \(\mathfrak{G}_{4}\) (points of contact of the curves \(\boldsymbol{\Phi}=0\) and \(\boldsymbol{\Psi}=0\)). Apart from these points, through which none of the irreducible curves \Go{en-eq-586-1}{(1)} passes, one and only one curve of the family \Go{en-eq-591-4}{(4)} passes through each point of the plane.

Along each irreducible curve \Go{en-eq-586-1}{(1)}, \(\lambda\) is now a single-valued function of valence 168 that takes each complex value at 168 points equivalent with respect to \(\mathfrak{G}_{168}\). In general these points are distinct, with the following exceptions. First, for \(\lambda=\infty\) the 168 points coincide in sevens at the 24 poles of the \(\mathfrak{G}_{7}\) [base points of the family \Go{en-eq-586-1}{(1)}]. Setting aside the special curves \Go{en-eq-589-2}{(2)} and \Go{en-eq-590-3}{(3)} for the moment, we need only consider the \(12\cdot 21\) intersections of the curve \Go{en-eq-586-1}{(1)} with the axes of perspectivity. Since each axis is carried into itself by four substitutions forming a cyclic divisor \(\mathfrak{G}_{4}\)\Fn{In addition, the axis is carried into itself by four further substitutions generated from the cyclic \(\mathfrak{G}_{4}\) and its own perspectivity.}, its intersections with the curve \Go{en-eq-586-1}{(1)} give three systems of four equivalent points each. On the irreducible curve \Go{en-eq-586-1}{(1)} altogether [apart from cases \Go{en-eq-589-2}{(2)} and \Go{en-eq-590-3}{(3)}], we find only three further instances in which the 168 equivalent points coincide in pairs at 84 points. If we exclude the special cases \Go{en-eq-589-2}{(2)} and \Go{en-eq-590-3}{(3)} and assume that the three sets of 84 points just found are all distinct and lead to the values \(\lambda=v_1\), \(\lambda=v_2\) and \(\lambda=v_3\), we get the theorem: \emph{Each irreducible curve} \Go{en-eq-586-1}{(1)} \emph{is mapped by the function \(\lambda\) onto a 168-sheeted surface over the \(\lambda\)-plane, branched only at the four points \(\lambda=v_1\), \(v_2\), \(v_3\) and \(\infty\). At each of the first three points there are 84 two-sheeted branch points, while at \(\lambda=\infty\) there are 24 seven-sheeted branch points.} We can verify that the genus of this surface, like that of curve \Go{en-eq-586-1}{(1)}, is indeed \(p=31\).

We must now look more closely at the positions of the branch values \(v_1\), \(v_2\), \(v_3\). At the points in question of the coordinate plane \NFolio{FR2}{238}of \(z_1\), \(z_2\), \(z_3\) the form \(\boldsymbol{X}\) vanishes, so by \Go{en-eq-523-15}{(15)} on \Go{en-f-FR2-208}{p. 208} we have the equation
\[\begin{gathered} \boldsymbol{\Psi}^{3}+2^{6}\cdot 3^{3}\boldsymbol{\Phi}^{7}-2^{3}\cdot 11\boldsymbol{F}^{2}\boldsymbol{\Phi}\boldsymbol{\Psi}^{2}-2^{8}\boldsymbol{F}^{7}\boldsymbol{\Psi}+2^{6}\cdot 17\boldsymbol{F}^{4}\boldsymbol{\Phi}^{2}\boldsymbol{\Psi} \\ +2^{4}\cdot 3^{2}\cdot 7\boldsymbol{F}\boldsymbol{\Phi}^{4}\boldsymbol{\Psi}-2^{11}\boldsymbol{F}^{9}\boldsymbol{\Phi}+2^{9}\cdot 43\boldsymbol{F}^{6}\boldsymbol{\Phi}^{3}-2^{7}\cdot 7\cdot 67\boldsymbol{F}^{3}\boldsymbol{\Phi}^{5}=0. \end{gathered}\]
Eliminating \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\) and \(\boldsymbol{\Psi}\) between this equation and equations \Go{en-eq-586-1}{(1)} and \Go{en-eq-591-4}{(4)} gives
\[\EqKey{en-eq-593-5}\begin{gathered} \varkappa^{2}\lambda^{3}-11\varkappa^{2}\lambda^{2}+\varkappa(\varkappa^{2}+17\varkappa-3^{2}\cdot 7)\lambda \\ +(\varkappa^{3}+43\varkappa^{2}+7\cdot 67\varkappa+2\cdot 3^{3})=0 \end{gathered}\tag{5}\]
as the cubic equation for the three values \(v_1\), \(v_2\), \(v_3\). Write \(\lambda\) as the ratio \(\lambda_1:\lambda_2\) of two homogeneous variables. Add the factor \(\lambda_2\) to take account also of the branch point \(\lambda=\infty\), and the factor 12 to get binomial coefficients. We thus get from the left side of \Go{en-eq-593-5}{(5)}
\[\begin{gathered} 4\cdot 3\varkappa^{2}\cdot\lambda_1^{3}\lambda_2-6\cdot 22\varkappa^{2}\cdot\lambda_1^{2}\lambda_2^{2}+4(3\varkappa^{3}+51\varkappa^{2}-189\varkappa)\lambda_1\lambda_2^{3} \\ +12(\varkappa^{3}+43\varkappa^{2}+469\varkappa+54)\lambda_2^{4} \end{gathered}\tag{6}\]
as the biquadratic ``branch form'' of our 168-sheeted Riemann surface over the \(\lambda\)-plane. The invariants \(g_2\), \(g_3\) of this form, defined by \GoV{I}{en-eq-405-7}{(7)} in \GoV{I}{en-f-FR1-139}{I, 139}, are expressed in \(\varkappa\) as
\[\left\{\begin{aligned} g_2&=-2^{2}\cdot 3\varkappa^{3}(3\varkappa^{2}-2\cdot 5\cdot 7\varkappa-3^{3}\cdot 7), \\ g_3&=-2^{3}\cdot\varkappa^{4}(3^{2}\cdot 7\varkappa^{3}+7\cdot 13\varkappa^{2}+3^{3}\cdot 7\cdot 17\varkappa+3^{6}), \end{aligned}\right.\tag{7}\]
from which we find for the discriminant \(\Delta\)
\[\Delta=-2^{6}\cdot 3^{6}\varkappa^{8}(\varkappa+27)^{3}(\varkappa-1)^{4}.\tag{8}\]
The absolute rational invariant \(J\) of the branch form [cf. formula \GoV{I}{en-eq-408-14}{(14)} in \GoV{I}{en-f-FR1-141}{I, 141}] then satisfies
\[\begin{aligned} J:(J-1):1&=\varkappa(3\varkappa^{2}-2\cdot 5\cdot 7\varkappa-3^{3}\cdot 7)^{3} \\ &:-(3^{2}\cdot 7\varkappa^{3}+7\cdot 13\varkappa^{2}+3^{3}\cdot 7\cdot 17\varkappa+3^{6})^{2} \\ &:27(\varkappa+27)^{3}(\varkappa-1)^{4}. \end{aligned}\tag{9}\]

This gives the important theorem: \emph{For the irreducible curves} \Go{en-eq-586-1}{(1)} \emph{the Riemann surface degenerates through the coalescence of branch values caused by the vanishing of the discriminant \(\Delta\) only for \(\varkappa=-27\) and \(\varkappa=1\), that is, in the two special cases} \Go{en-eq-589-2}{(2)} \emph{and} \Go{en-eq-590-3}{(3)}\emph{.}

For \(\varkappa=-27\) equation \Go{en-eq-593-5}{(5)} takes the following form on dropping the factor 27.
\[(3\lambda+1)^{2}(3\lambda-35)=0.\]
\NFolio{FR2}{239}But equation \Go{en-eq-591-4}{(4)} shows that \(3\lambda=-1\) holds at the point \(z_1=1\), \(z_2=1\), \(z_3=1\). We are led back to the 28 conjugate poles of the cyclic divisors \(\mathfrak{G}_{3}\), through each of which curve \Go{en-eq-589-2}{(2)} passes twice\Fn{Three axes of perspectivity pass through each pole (cf. \Go{en-fig-FR2_198.25}{Fig. 25}, \Go{en-f-FR2-198}{p. 198}), so the pole is where three pairs of previously two-sheeted branch points coincide. The 84 previously distinct pairs of points do indeed come together at the 28 distinct poles.}. The 168-sheeted Riemann surface over the \(\lambda\)-plane now has only the three branch values \(\lambda=\frac{35}{3}\), \(\lambda=-\frac{1}{3}\), \(\lambda=\infty\). At the first there are 84 two-sheeted branch points, at the second 56 three-sheeted branch points, and at the third 24 seven-sheeted branch points. This brings us back to the Riemann surface of the case \(\boldsymbol{F}=0\).

For \(\varkappa=1\) equation \Go{en-eq-593-5}{(5)} takes the form
\[(\lambda-9)^{2}(\lambda+7)=0.\]
The situation here is much like the one we just considered. Four axes pass through each center of perspectivity (cf. \Go{en-fig-FR2_190.24}{Fig. 24}, \Go{en-f-FR2-190}{p. 190}). At each center four pairs of previously distinct intersections of the axes with curve \Go{en-eq-586-1}{(1)} coincide. But since curve \Go{en-eq-590-3}{(3)} passes twice through each center, the present coalescence of two-sheeted branch points produces 42 four-sheeted branch points. Thus the function \(\lambda\) maps curve \Go{en-eq-590-3}{(3)} onto a 168-sheeted Riemann surface with three branch values \(\lambda=-7\), \(\lambda=9\) and \(\lambda=\infty\). At the first there are 84 two-sheeted branch points, at the second 42 four-sheeted branch points, and at the third 24 seven-sheeted branch points. We have thus recovered the surface of the case \(\boldsymbol{\Phi}=0\).

Again leaving aside the two special cases \Go{en-eq-589-2}{(2)} and \Go{en-eq-590-3}{(3)} for the moment, we use the limit-circle theorem to introduce for the \(\lambda\)-plane marked with \(v_1\), \(v_2\), \(v_3\), \(\infty\) the polymorphic function \(\zeta\) of signature \((0,\penalty300  4; 2,\penalty300  2,\penalty300  2,\penalty300  7)\). It maps the suitably cut \(\lambda\)-plane onto the \textbf{DB} of a limit-circle group of signature \((0,\penalty300  4; 2,\penalty300  2,\penalty300  2,\penalty300  7)\). By a theorem proved in ``Autom. Funkt.'' I, 385, all the groups of this signature form a two-dimensional continuum corresponding bijectively to the two-dimensional\Fn{\(\varkappa\) is a ``complex'' parameter.} continuum of \(\lambda\)-planes with this signature. The limit-circle groups of signature \((0,\penalty300  4; 2,\penalty300  2,\penalty300  2,\penalty300  7)\) are all isomorphic and each contains a normal divisor of index 168.

Suppose neither case \Go{en-eq-589-2}{(2)} nor case \Go{en-eq-590-3}{(3)} holds and let our ``general'' form problem have the solution \(z_1\), \(z_2\), \(z_3\). The point with these coordinates lies on neither the curve \(\boldsymbol{F}=0\) nor the curve \(\boldsymbol{\Phi}=0\) \NFolio{FR2}{240}nor on either curve \Go{en-eq-589-2}{(2)} or \Go{en-eq-590-3}{(3)}. Thus one and only one of the irreducible curves \Go{en-eq-586-1}{(1)} of genus \(p=31\) passes through it, and all 168 points corresponding to the solutions of the form problem lie on this curve. \emph{The uniformizing variable that gives the transcendental solution of the form problem is the polymorphic function \(\zeta\) of signature \((0,\penalty300  4; 2,\penalty300  2,\penalty300  2,\penalty300  7)\) corresponding to the parameter value \(\varkappa\). In terms of \(\zeta\) the forms \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\) and \(\boldsymbol{X}\), subject to equation} \Go{en-eq-523-15}{(15)} on \Go{en-f-FR2-208}{p. 208} \emph{and relation} \Go{en-eq-586-1}{(1)}, \emph{are single-valued functions for the full group, and \(z_1\), \(z_2\), \(z_3\) can likewise be expressed as single-valued automorphic functions of \(\zeta\) for a normal divisor of index} 168\emph{.}

This approach has not yet been carried out in a single case. It is also hard to carry out because to represent \(z_1\), \(z_2\), \(z_3\) as automorphic functions of \(\zeta\) we have only the Poincaré series, which are quite impractical. Here too we can help ourselves by using the polymorphic function of signature \((0,\penalty300  4; 2,\penalty300  2,\penalty300  2,\penalty300  \infty)\) in place of that of signature \((0,\penalty300  4; 2,\penalty300  2,\penalty300  2,\penalty300  7)\), which of course means a theoretical detour. The advantage is that we again have power series in the exponential function \(q\), which converge well and are altogether more useful as ``power series'' than the Poincaré series. Yet here too nothing further has been carried out.

The reader will still ask what becomes of our approach in the two special cases \Go{en-eq-589-2}{(2)} and \Go{en-eq-590-3}{(3)}. The answer is simple: \emph{In each case two elliptic vertices of the} \textbf{DB} \emph{coalesce into one parabolic vertex, and in both cases we arrive at the polymorphic function of signature} \((0,\penalty300  3; 2,\penalty300  \infty,\penalty300  7)\). Presumably within this group the principal congruence groups of levels three and four lead to our 168-sheeted surfaces. But nothing further has been established on this point. The \Sp{author} has carried out a detailed investigation, both algebraic and transcendental, of the \emph{symmetric} cases of the limit-circle groups of signature \((0,\penalty300  4; 2,\penalty300  2,\penalty300  2,\penalty300  7)\)\Fn{In the paper ``Entwicklungen zur Transformation fünfter und siebenter Ordnung einiger speziellen automorphen Funktionen''\Qm{29}, Acta math., vol. 17, p. 388 ff.}\Qt{29}{``On the transformation of the fifth and seventh orders of some special automorphic functions''}.

\selectlanguage{english}\frenchspacing
\UnitStart{2.3}{PART TWO, CHAPTER 3}{2.3. The Valentiner Group and Its Invariant Forms}
\Source{Braunschweig: Vieweg, 1926, pp.~241--294}
\PaperTitle{\NFolio{FR2}{241}Chapter Three.\NL The Valentiner Group and Its Invariant Forms.}
\Head{\SecKey{2.3-s1}\HeadMark{2.3-h601}{§ 1. Introduction of a New Infinite Substitution Group G}§ 1. Introduction of a New Infinite Substitution Group \(\mathfrak{G}\).}
From now on let \(j\) and \(\overline{j}\) denote the solutions
\[j=\frac{-1+\sqrt{5}}{2},\quad \overline{j}=\frac{-1-\sqrt{5}}{2}\tag{1}\]
of the quadratic equation \(x^{2}+x-1=0\) with integer coefficients. The ``integers'' of the quadratic number field \((\mathfrak{R}, j)\) are the numbers expressible in the form \((a+bj)\) with arbitrary rational integers \(a\), \(b\). Using integers \(A\), \(B\), \(C\), \(D\) of the field \((\mathfrak{R}, j)\) and the square root \(\sqrt{j}\), we construct linear substitutions of a complex variable \(\zeta=\xi+i\eta\) of the form
\[\EqKey{en-eq-602-2}\zeta'=\frac{\left(A+B\sqrt{j}\right)\zeta+\left(C+D\sqrt{j}\right)}{\left(-C+D\sqrt{j}\right)\zeta+\left(A-B\sqrt{j}\right)}.\tag{2}\]
Thus the first and fourth coefficients are to be two numbers \(\left(A\pm B\sqrt{j}\right)\) that we call ``conjugate,'' and likewise the second and the negative of the third. \emph{This form is preserved when we compose two substitutions.} For if we apply a substitution \Go{en-eq-602-2}{(2)} with the numbers \(A'\), \(B'\), \(C'\), \(D'\) to \(\zeta'\), we get a substitution of the same form with the integers
\[\EqKey{en-eq-602-3}\left\{\begin{aligned} A''&=A'A+jB'B-C'C+jD'D, \\ B''&=A'B+B'A+C'D-D'C, \\ C''&=A'C+jB'D+C'A-jD'B, \\ D''&=A'D+B'C-C'B+D'A \end{aligned}\right.\tag{3}\]
of the quadratic field \((\mathfrak{R}, j)\).

It follows at once that all unimodular substitutions \Go{en-eq-602-2}{(2)} form a group. We also have the important theorem: \emph{All quadrimodular substitutions} \Go{en-eq-602-2}{(2)}, \emph{that is, all substitutions} \Go{en-eq-602-2}{(2)} \emph{of determinant} 4,
\[\EqKey{en-eq-603-4}A^{2}+C^{2}-j(B^{2}+D^{2})=4\tag{4}\]
\emph{including in particular all unimodular substitutions scaled by 2, likewise form a group \(\mathfrak{G}'\).} We readily show that for every quadrimodular substitution \Go{en-eq-602-2}{(2)},
\[\EqKey{en-eq-603-5}A\equiv C,\quad B\equiv D \pmod{2}\tag{5}\]
\NFolio{FR2}{242}holds. Thus if both substitutions being composed are quadrimodular, \Go{en-eq-602-3}{(3)} shows that \(A''\), \(B''\), \(C''\), \(D''\) are divisible by 2. After removing the factor 2 the composite substitution is again quadrimodular. To prove the congruences \Go{en-eq-603-5}{(5)}, note that there are sixteen residues \(\mkern-8mu\mon{4}\) for the integers of the field \((\mathfrak{R}, j)\). The sum \((B^{2}+D^{2})\) of the squares of two numbers \(B\), \(D\) satisfies one of the four congruences
\[\EqKey{en-eq-603-6}B^{2}+D^{2}\equiv 0,\quad 2,\quad 2+2j,\quad 2j \pmod{4}\tag{6}\]
if \(B\equiv D \pmod{2}\), while in the case \(B\not\equiv D \pmod{2}\) it satisfies one of the six congruences
\[B^{2}+D^{2}\equiv 1,\quad 3,\quad 1+3j,\quad 3+j,\quad 2+j,\quad 2+3j \pmod{4}.\]
In the latter case \(B\not\equiv D \pmod{2}\), \Go{en-eq-603-4}{(4)} would give, respectively,
\[A^{2}+C^{2}\equiv j(B^{2}+D^{2})\equiv j,\quad 3j,\quad 3+2j,\quad 1+2j,\quad 1+j,\quad 3+3j \pmod{4}.\]
But these are precisely the six remaining residues, to which a sum of two squares cannot be congruent \(\mkern-8mu\mon{4}\). Hence \(B\equiv D \pmod{2}\), and \Go{en-eq-603-4}{(4)} gives, corresponding to congruences \Go{en-eq-603-6}{(6)},
\[A^{2}+C^{2}\equiv j(B^{2}+D^{2})\equiv 0,\quad 2j,\quad 2,\quad 2+2j \pmod{4}\]
so that in fact the first congruence \Go{en-eq-603-5}{(5)} holds as well.

We also have the theorem: \emph{All quadrimodular substitutions} \Go{en-eq-602-2}{(2)} \emph{and all dimodular substitutions, that is, all those of determinant} 2,
\[A^{2}+C^{2}-j(B^{2}+D^{2})=2\tag{7}\]
\emph{form a group in which the group \(\mathfrak{G}'\) of quadrimodular substitutions is a normal divisor of index} 2\emph{.} Let \(U\) denote the particular dimodular substitution
\[\zeta'=\frac{\zeta-1}{\zeta+1}\tag{\(U\)}\]
of the form \Go{en-eq-602-2}{(2)}. Denote substitution \Go{en-eq-602-2}{(2)} briefly by the symbol \([A,\penalty300  B,\penalty300  C,\penalty300  D]\). It is then easy to show that
\[U\cdot[A, B, C, D]\cdot U^{-1}=[A, -D, C, B].\]
Thus \(U\) is permutable with \(\mathfrak{G}'\), and \(\mathfrak{G}=\mathfrak{G}'+\mathfrak{G}'\cdot U\) is a group containing \(\mathfrak{G}'\) as a normal divisor of index 2\Fn{The substitution \(U^{2}\) belongs to the group \(\mathfrak{G}'\).}. We need only show, then, that the coset \(\mathfrak{G}'\cdot U\) consists precisely of all dimodular substitutions \Go{en-eq-602-2}{(2)}. First, if \([A,\penalty300  B,\penalty300  C,\penalty300  D]\) is any substitution from \(\mathfrak{G}'\), then
\[[A, B, C, D]\cdot U=[\frac{1}{2}(A+C), \frac{1}{2}(B+D), -\frac{1}{2}(A-C), -\frac{1}{2}(B-D)]\]
has by \Go{en-eq-603-5}{(5)} four integral quantities \(\frac{1}{2}(A+C)\), \(\cdots\) and is dimodular. Conversely, if \(V\) is any dimodular substitution, \NFolio{FR2}{243}\(V\cdot U^{-1}=V'\) is quadrimodular and hence the coset \(\mathfrak{G}'\cdot U\) contains \(V=V'\cdot U\).

We record one last theorem: \emph{The group \(\mathfrak{G}\) of all quadrimodular and dimodular substitutions} \Go{en-eq-602-2}{(2)} \emph{has only real substitution coefficients, and the reflection \(\overline{S}\) in the imaginary \(\zeta\)-axis,}
\[\zeta'=-\overline{\zeta}\tag{\(\overline{S}\)}\]
\emph{where \(\overline{\zeta}\) is the complex conjugate of \(\zeta\), extends it to a group \(\overline{\mathfrak{G}}=\mathfrak{G}+\mathfrak{G}\cdot\overline{S}\) in which \(\mathfrak{G}\) is a normal divisor of index} 2\emph{.} The proof follows directly from the equation
\[\overline{S}\cdot[A, B, C, D]\cdot\overline{S}=[A, B, -C, -D].\]

\Head{\SecKey{2.3-s2}\HeadMark{2.3-h606}{§ 2. Net of Triangles and DB of the Group G}§ 2. Net of Triangles and DB of the Group \(\mathfrak{G}\).}
We will determine what periods can occur for any elliptic substitutions of the group \(\mathfrak{G}\). When we change the sign of \(\sqrt{5}\), let the integers \(A\), \(B\), \(C\), \(D\) of a substitution \([A,\penalty300  B,\penalty300  C,\penalty300  D]\) go over into \(\overline{A}\), \(\overline{B}\), \(\overline{C}\), \(\overline{D}\). They satisfy the equation
\[\overline{A}^{2}+\overline{C}^{2}+\frac{1+\sqrt{5}}{2}(\overline{B}^{2}+\overline{D}^{2})=4\text{ or }=2\]
according as the substitution is quadrimodular or dimodular. Since \(\overline{A}\), \(\overline{B}\), \(\overline{C}\), \(\overline{D}\) are real, it follows that
\[|\overline{A}|\leqq 2\text{ or }|\overline{A}|<\sqrt{2}\tag{1}\]
where in the first case equality holds only for the identity substitution. Now the criterion for an elliptic substitution is \(|A|<2\) or \(|A|<\sqrt{2}\), according as the substitution is quadrimodular or dimodular. Only the integers
\[A=0,\quad \pm 1,\quad \pm j,\quad \pm\overline{j}\tag{2}\]
satisfy the simultaneous conditions \(|\overline{A}|<2\) and \(|A|<2\), and only the integers
\[A=0\text{ and }A=\pm 1.\tag{3}\]
satisfy the simultaneous conditions \(|\overline{A}|<\sqrt{2}\), \(|A|<\sqrt{2}\). For quadrimodular substitutions the value \(A=\pm 1\) cannot occur. Here we would have \(C\equiv 1 \pmod{2}\), and so
\[A^{2}+C^{2}\equiv 2,\quad B^{2}+D^{2}\equiv 2+2j \pmod{4}\]
which implies \(B\equiv D\equiv j \pmod{2}\). We therefore put
\[\EqKey{en-eq-607-4}B=j+2b,\quad D=j+2d\tag{4}\]
\NFolio{FR2}{244}where \(b\) and \(d\) are integers of the field \((\mathfrak{R}, j)\). Now from \Go{en-eq-603-4}{(4)} on \Go{en-f-FR2-241}{p. 241} with \(A=\pm 1\), on multiplying by \((j+1)\), we get
\[B^{2}+D^{2}=(j+1)(C^{2}-3)\]
and when we substitute expressions \Go{en-eq-607-4}{(4)} for \(B\) and \(D\) we get
\[2-2j+4j(b+d)+4(b^{2}+d^{2})=(j+1)(C^{2}-3).\]
Putting \(b+d=x\) and reducing \(\mkern-8mu\mon{8}\) gives, according as \(C^{2}\equiv 1\) or \(\equiv 5 \pmod{8}\),
\[4x^{2}+4jx\equiv 4\text{ or }\equiv 4j \pmod{8}\]
and hence, on removing the factors 4,
\[x^{2}+jx+1\equiv 0\text{ or }x^{2}+jx+j\equiv 0 \pmod{2}.\]
Both congruences are irreducible, so \(A=\pm 1\) cannot occur. But for all other \(A\) we will find substitutions in \(\mathfrak{G}\). \emph{Among the quadrimodular substitutions the elliptic substitutions that occur} \emph{have period} 2 \emph{for \(A=0\), and period} 5 \emph{for \(A=\pm j\) and \(A=\pm\overline{j}\), with no others. Among the dimodular substitutions the only elliptic substitutions have period} 2 \emph{for \(A=0\) and period} 4 \emph{for \(A=\pm 1\).}

\Figs{\OneFig{FR2_244.29}{29}}
We now put together the three reflections
\[\text{(\(\overline{S}\))}\quad \zeta'=-\overline{\zeta},\qquad \text{(\(\overline{T}\))}\quad \zeta'=\frac{-\overline{\zeta}+1}{\overline{\zeta}+1},\qquad \text{(\(\overline{U}\))}\quad \zeta'=\frac{1+j+\sqrt{j}}{(1+j-\sqrt{j})\overline{\zeta}}\]
contained in the extended group \(\overline{\mathfrak{G}}\). Their semicircles of symmetry in the upper \(\zeta\)-half-plane are given by
\[\xi=0,\quad \xi^{2}+\eta^{2}+2\xi-1=0,\quad \xi^{2}+\eta^{2}=(1+j)(1+\sqrt{j})\tag{5}\]
and enclose the circular-arc triangle shown in \Go{en-fig-FR2_244.29}{Fig. 29} with vertices \(e_0\), \(e_1\), \(e_2\) at the points
\[\zeta=(1+j+\sqrt{j})\frac{-\sqrt{j}+i\sqrt{2-j}}{2},\quad \frac{1+j+\sqrt{j}}{\sqrt{2}}i,\quad i.\tag{6}\]
\NFolio{FR2}{245}This is a circular-arc triangle with angles \(\frac{\pi}{2}\), \(\frac{\pi}{4}\), \(\frac{\pi}{5}\). By continued reflection it gives a single covering without gaps of the whole \(\zeta\)-half-plane by a net of such triangles (cf. \Go{en-fig-FR2_244.29}{Fig. 29}). \emph{Thus the limit-circle group of signature \((0,\penalty300  3; 2,\penalty300  4,\penalty300  5)\) is a divisor of our arithmetically defined group \(\mathfrak{G}\).}

We claim further that the group \(\mathfrak{G}\) contains no reflections besides those already present in this limit-circle group. This can easily be seen geometrically. An intersection of two circles of symmetry is always a pole of an elliptic substitution. Conversely, if the pole of an elliptic substitution of period \(\nu\) lies on a circle of symmetry, altogether \(\nu\) circles of symmetry pass through this pole, meeting at angles \(\frac{\pi}{\nu}\). Now if \(\mathfrak{G}\) still has a reflection whose circle of symmetry does not belong to the net in \Go{en-fig-FR2_244.29}{Fig. 29}, there must also be such a circle of symmetry through the interior of triangle \(e_0\), \(e_1\), \(e_2\). This circle cannot pass through either vertex \(e_0\) or \(e_2\), since we already have there the smallest admissible angles \(\frac{\pi}{5}\) and \(\frac{\pi}{4}\). If it passed through \(e_1\) (bisecting the angle \(\frac{\pi}{2}\) there), it would meet the opposite side \(e_0\), \(e_2\) in its interior. Thus the circle in question would have to meet at least one of the two sides \(e_0e_1\) and \(e_0e_2\) in its interior. Suppose an interior point of side \(e_0e_1\) were a pole of a substitution of period 5. A circle of symmetry would then pass through it making an angle \(\frac{\pi}{5}\) with \(e_0e_1\)\Fn{Imagine forming this circle of symmetry from the circle \(ce_0e_2d\) by a hyperbolic substitution that has the semicircle \(ae_0e_1b\) as its path curve and moves points from \(a\) toward \(b\).}. This circle would meet side \(e_1e_2\) at an angle \(\vartheta\) in the interval
\[\EqKey{en-eq-610-7}\frac{\pi}{4}<\vartheta<\frac{3\pi}{10}.\tag{7}\]
But none of the admissible angles \(\frac{m\pi}{4}\), \(\frac{n\pi}{5}\) belongs to this interval, so the pole in question cannot occur. In exactly the same way we show that no pole of an elliptic substitution of period 2 of our group \(\mathfrak{G}\) can lie in the interior of side \(e_0e_1\). For then there would be a circle of symmetry perpendicular to \(e_0e_1\), and it would have to meet \(e_0e_2\) at an angle \(\vartheta\) in interval \Go{en-eq-610-7}{(7)}. For the same reason no pole of a substitution of period 4 can occur, since the square of that substitution would have period 2. The investigation of possible poles of periods 5 and 4 in the interior of \(e_0e_2\) \NFolio{FR2}{246}proceeds in the same way with the same result, except that in place of \Go{en-eq-610-7}{(7)} we have the interval
\[\frac{\pi}{2}<\vartheta<\frac{11\pi}{20}.\]
If, however, a new circle of symmetry crossed \(e_0e_2\) perpendicularly at an interior point \(e\), the corresponding reflection would carry either the pole \(e_0\) or the pole \(e_2\) into an equivalent pole \(e_2''\) on the side \(e_0e_2\) of the triangle. But both possibilities have already been shown to be impossible.

Since \(\mathfrak{G}\) contains only the reflections of the limit-circle group of signature \((0,\penalty300  3; 2,\penalty300  4,\penalty300 5)\) and no others, all the substitutions of \(\mathfrak{G}\) and hence of \(\overline{\mathfrak{G}}\) carry the net of \Go{en-fig-FR2_244.29}{Fig. 29} into itself. Each substitution of \(\overline{\mathfrak{G}}\) will thus carry triangle \(e_0e_1e_2\) into itself or into another triangle of our net. Only the identity substitution, however, carries the triangle into itself, since each of the vertices \(e_0\), \(e_1\), \(e_2\) must correspond to itself. \emph{Thus the circular-arc triangle in question is a} \textbf{DB} \emph{of the group \(\overline{\mathfrak{G}}\), and we have recognized that the group defined arithmetically in \Go{en-2.3-s1}{§ 1} is the limit-circle group of signature \((0,\penalty300  3; 2,\penalty300  4,\penalty300  5)\).} A pair of triangles of the net gives us a \textbf{DB} of the original group \(\mathfrak{G}\). This group is generated by the substitutions
\[S=\overline{T}\cdot\overline{U},\quad T=\overline{U}\cdot\overline{S},\quad U=\overline{S}\cdot\overline{T}\tag{8}\]
which satisfy the relations
\[\EqKey{en-eq-611-9}S^5=1,\quad T^2=1,\quad U^4=1,\quad S\cdot T\cdot U=1\tag{9}\]
and have the expanded forms
\[\EqKey{en-eq-611-10}\left\{\begin{aligned} &S=\begin{pmatrix} 1+j-\sqrt{j}, & -1-j-\sqrt{j} \\ 1+j-\sqrt{j}, & 1+j+\sqrt{j} \end{pmatrix}, \\ &T=\begin{pmatrix} 0, & 1+j+\sqrt{j} \\ -1-j+\sqrt{j}, & 0 \end{pmatrix},\quad U=\begin{pmatrix} 1, & -1 \\ 1, & 1 \end{pmatrix}. \end{aligned}\right.\tag{10}\]
\emph{By the fourth relation \Go{en-eq-611-9}{(9)}, \(\mathfrak{G}\) can already be generated from the two substitutions \(S\) and \(T\), which satisfy the relations}
\[S^5=1,\quad T^2=1,\quad (S\cdot T)^4=1.\tag{11}\]
Of course we can also generate \(\mathfrak{G}\) from \(T\) and \(U\), or from \(U\) and \(S\).

\Head{\SecKey{2.3-s3}\HeadMark{2.3-h612}{§ 3. Principal Congruence Group of Level Three in the Group G}§ 3. Principal Congruence Group of Level Three in the Group \(\mathfrak{G}\).}
We can use the principle of congruence groups to find divisors of the group \(\mathfrak{G}\). In particular all substitutions of \(\mathfrak{G}\) satisfying the congruences
\[\EqKey{en-eq-613-1}B\equiv 0,\quad C\equiv 0,\quad D\equiv 0 \pmod{3}\tag{1}\]
\NFolio{FR2}{247}form a normal divisor of finite index \(\mu\), which we call the ``\emph{principal congruence group of level three}.'' That the congruences \Go{en-eq-613-1}{(1)} define a divisor follows from the composition rule \Go{en-eq-602-3}{(3)} on \Go{en-f-FR2-241}{p. 241}. We need only write \(2A''\), \(2B''\), \(\cdots\) in place of \(A''\), \(B''\), \(\cdots\) when necessary, which causes no difficulty since 2 is coprime to 3. That it is a normal divisor follows from the equations
\[\begin{gathered} U^{-1}\cdot[A, B, C, D]\cdot U=[A, D, C, -B], \\ T^{-1}\cdot[A, B, C, D]\cdot T=[A, -B, (1+j)C-D, (1+j)(C-D)] \end{gathered}\]
once we recall that \(\mathfrak{G}\) is generated by \(T\) and \(U\).

Determining the index \(\mu\) calls for a somewhat cumbersome count. If two substitutions \(V'\) and \(V\) satisfy
\[\EqKey{en-eq-614-2}A'\equiv\sigma A,\quad B'\equiv\sigma B,\quad C'\equiv\sigma C,\quad D'\equiv\sigma D \pmod{3}\tag{2}\]
where \(\sigma\) is an integer of the field \((\mathfrak{R}, j)\), then \(V'\cdot V^{-1}\) belongs to the principal congruence group of level three. Thus we get the corresponding complementary group \(\mathfrak{G}_{\mu}\) by reducing the group \(\mathfrak{G}\mon{3}\), counting two substitutions that satisfy \Go{en-eq-614-2}{(2)} as the same.

In the reduction in question \(j\) becomes a ``\emph{Galois imaginary number},'' defined as a root of the irreducible congruence
\[j^2+j+2\equiv 0 \pmod{3}.\tag{3}\]
By
\[A^2+C^2-j(B^2+D^2)\equiv\pm 1 \pmod{3}\tag{4}\]
we have to work at first with determinants \(+1\) and \(-1\). But in the latter case, scaling by the factor \(\sigma\equiv 1-j\), which satisfies the congruence \(\sigma^2\equiv -1 \pmod{3}\), gives a substitution of determinant 1. We must therefore count all incongruent solutions of
\[\EqKey{en-eq-615-5}A^2+C^2-j(B^2+D^2)\equiv 1 \pmod{3}\tag{5}\]
counting two solutions that differ by simultaneously changing the signs of \(A\), \(B\), \(C\), \(D\) as the same\Fn{Note that the congruence \(\sigma^2\equiv 1 \pmod{3}\) has only the solutions \(\sigma\equiv 1\) and \(\sigma\equiv -1\).}.

Because of this last fact we may restrict \(A\) to the five residues
\[\EqKey{en-eq-616-6}A\equiv 0, 1, 1-j, j, 1+j \pmod{3}.\tag{6}\]
Now \(A\) is the invariant of the substitution \([A,\penalty300  B,\penalty300  C,\penalty300  D]\) of \(\mathfrak{G}_{\mu}\) that determines its period. In fact we have the following theorem: \emph{Apart from the identity substitution, \([A,\penalty300  B,\penalty300  C,\penalty300  D]\) has period 2, 3, 4 or 5 according as the first, second, third or either of the last two congruences \Go{en-eq-616-6}{(6)} holds.} Indeed, we have
\[V^2\equiv[A^2+1, AB, AC, AD]\tag{7}\]
\[V^4\equiv[A^4-A^2-1, AB(A^2+1), AC(A^2+1), AD(A^2+1)].\tag{8}\]
\NFolio{FR2}{248}Thus for \(A\equiv 0\) we find \(V^2\equiv 1\), but \(V\equiv 1\) does not hold. For \(A\equiv 1-j\) we have \(A^2+1\equiv 0\) and therefore \(V^4\equiv 1\), but \(V^2\equiv 1\) does not hold. For \(A\equiv 1\) (or better \(\equiv -1\)) we get
\[V^2\equiv[A, -B, -C, -D]\equiv V^{-1} \pmod{3}\]
so \(V\) is either the identity substitution or has period 3. If \(A\equiv j\), we find
\[A^4-A^2-1\equiv j\equiv A,\quad A^3+A\equiv -1\]
so that \(V^4\equiv V^{-1}\), but \(V\equiv 1\) does not hold. Thus \(V\) has period 5. The same holds for \(A\equiv 1+j\), since here we find that \(V^2\) has invariant \(j\) and hence period 5.

To determine the number of substitutions belonging to each period, first note that there are five quadratic residues modulo 3.
\[0, 1, 1-j, -1+j, -1.\]
By forming sums of two quadratic residues we find that the congruence
\[B^2+D^2\equiv a+bj \pmod{3}\tag{9}\]
is satisfied by 17 or by 8 incongruent pairs \(B\), \(D\) according as \(a+bj\equiv 0\) or \(\not\equiv 0 \pmod{3}\) holds, respectively.

First, if \(A\equiv 0\) and we must therefore solve the congruence
\[B^2+D^2\equiv(1+j)(C^2-1) \pmod{3},\]
we restrict \(C\) to the five residues \Go{en-eq-616-6}{(6)}. For \(C\equiv 1\) we have 17 solutions and for each of the other four values of \(C\) we have 8. But the eight solutions for \(C\equiv 0\) give only four distinct substitutions, since here we can still change the signs of \(B\) and \(D\) simultaneously. Thus the number of substitutions with \(A\equiv 0\) is 45. For \(A\equiv 1\) we must solve the congruence
\[B^2+D^2\equiv(1+j)C^2 \pmod{3}.\]
For \(C\equiv 0\) there are 17 solutions, for each of the other eight residues 8. Thus besides the identity substitution, which belongs here, we find a further 80 with \(A\equiv 1\). For \(A\equiv 1-j\) we have to count the incongruent solutions of the congruence
\[B^2+D^2\equiv(1+j)(C^2+1) \pmod{3}.\]
In the two cases \(C\equiv\pm(1-j)\) there are 17 solutions each and for each of the other seven residues \(C\) there are 8, thus 90 solutions in all. In the final two cases \(A\equiv j\) and \(A\equiv 1+j\) the two congruences
\[B^2+D^2\equiv(1+j)(C^2+2j),\quad B^2+D^2\equiv(1+j)(C^2+1+j) \pmod{3}\]
\NFolio{FR2}{249}must be solved. Since \(j\) and \(-1-j\) are quadratic nonresidues, for all nine incongruent values of \(C\) the numbers on the right are indivisible by 3. For each of the nine incongruent residues \(C\) we therefore have eight incongruent solutions in both cases, \(2\cdot 72\) such solutions in all. The total number of incongruent substitutions is
\[45+1+80+90+2\cdot 72=360\]
and we arrive at the theorem: \emph{The complementary group of the principal congruence group of level three in the group \(\mathfrak{G}\) is a group \(\mathfrak{G}_{360}\) of order 360 that includes, besides the identity substitution, 45 substitutions of period 2, 80 substitutions of period 3, 90 substitutions of period 4 and 144 of period 5.}

\Head{\SecKey{2.3-s4}\HeadMark{2.3-h619}{§ 4. Cyclic and Related Divisors of the Group G\_(360)}§ 4. Cyclic and Related Divisors of the Group \(\mathfrak{G}_{360}\).}
The cyclic divisors contained in \(\mathfrak{G}_{360}\) follow from the last theorem of \Go{en-2.3-s3}{§ 3}. To decide which of them are conjugate, we determine their normalizers. First, the substitution \([0,\penalty300  0,\penalty300  1,\penalty300  0]\) gives a divisor \(\mathfrak{G}_{2}\) whose normalizer consists of all substitutions \(V\equiv[A,\penalty300  B,\penalty300  C,\penalty300  D]\) that satisfy the condition
\[V\cdot[0, 0, 1, 0]\equiv[0, 0, 1, 0]\cdot V \pmod{3}\]
or, written out,
\[[C, D, -A, -B]\equiv[C, -D, -A, B] \pmod{3}.\]
Thus either \(B\equiv D\equiv 0\) or \(A\equiv C\equiv 0\) holds, which leads to the eight substitutions
\[\EqKey{en-eq-620-1}\left\{\begin{aligned} &[1-j, 0, 1-j, 0], && [0, 0, 1, 0], && [1-j, 0, -1+j, 0], && [1, 0, 0, 0], \\ &[0, j, 0, 1], && [0, 1, 0, -j], && [0, j, 0, -1], && [0, 1, 0, j]. \end{aligned}\right.\tag{1}\]
These substitutions form a \emph{dihedral group} \(\mathfrak{G}_{8}\), while the first four form the \emph{cyclic divisor} \(\mathfrak{G}_{4}\) contained in the dihedral group \(\mathfrak{G}_{8}\). Every substitution that commutes with \([1-j,\penalty300  0,\penalty300  1-j,\penalty300  0]\) also commutes with \([0,\penalty300  0,\penalty300  1,\penalty300  0]\) and hence belongs to \(\mathfrak{G}_{8}\). We find that \([1-j,\penalty300  0,\penalty300  1-j,\penalty300  0]\) has the cyclic group \(\mathfrak{G}_{4}\) as its normalizer, and this group \(\mathfrak{G}_{4}\) in turn has the dihedral \(\mathfrak{G}_{8}\) as its normalizer. We get our first theorem: \emph{All 45 substitutions of period 2 are conjugate, as are all 90 substitutions of period 4. There are 45 conjugate cyclic groups \(\mathfrak{G}_{4}\) and, as their normalizers, 45 conjugate dihedral divisors \(\mathfrak{G}_{8}\).} Each divisor \(\mathfrak{G}_{2}\) is contained in five groups \(\mathfrak{G}_{8}\), but is a normal divisor in only one dihedral group \(\mathfrak{G}_{8}\).

Among the 80 substitutions of period 3 there are in particular the two substitutions
\[\EqKey{en-eq-621-2}V_1\equiv[1, 1, 0, 1-j],\quad V_2\equiv[1, 1, 0, -1+j]\tag{2}\]
\NFolio{FR2}{250}\emph{which are not conjugate.} Otherwise there would be a substitution \(V\) satisfying the condition \(V\cdot V_2\equiv V_1\cdot V \pmod{3}\), or in full the congruences
\[\begin{aligned} A+jB+(1+j)D&\equiv\pm(A+jB-(1+j)D), \\ A+B-(1-j)C&\equiv\pm(A+B-(1-j)C), \\ (1+j)B+C-jD&\equiv\pm((1+j)B+C+jD), \\ -(1-j)A-C+D&\equiv\pm((1-j)A+C+D) \end{aligned}.\]
Taking the lower signs leads to the inadmissible conclusion \(A\equiv B\equiv C\equiv D\equiv 0\). If, however, the upper signs hold, we get
\[(1-j)A+C\equiv 0,\quad D\equiv 0\]
after which \Go{en-eq-615-5}{(5)} on \Go{en-f-FR2-247}{p. 247} gives
\[-jB^2\equiv 1,\quad B^2\equiv 2j+2 \pmod{3}.\]
But \((2j+2)\) is a quadratic nonresidue, so \(V_1\) and \(V_2\) are not conjugate.

The congruence
\[\begin{gathered}{} [1, B, 0, (1-j)B]\cdot[1, B', 0, (1-j)B'] \\ \equiv[1, B+B', 0, (1-j)(B+B')] \end{gathered}\]
gives the theorem: \emph{The nine substitutions \([1,\penalty300  B,\penalty300  0,\penalty300  (1-j)B]\) form a commutative divisor \(\mathfrak{G}_{9}\) that contains, apart from the identity substitution, eight substitutions of period 3, including \(V_1\). Likewise the nine substitutions \([1,\penalty300  B,\penalty300  0,\penalty300  (-1+j)B]\) form a commutative divisor \(\mathfrak{G}_{9}\) with eight substitutions of period 3, including \(V_2\).} These two groups \(\mathfrak{G}_{9}\) are the normalizers of substitutions \(V_1\) and \(V_2\). For instance, for a substitution \([A,\penalty300  B,\penalty300  C,\penalty300  D]\) to commute with \(V_1\) we find the conditions \((1-j)B\equiv D\), \(C\equiv 0\), which bring us back to the nine substitutions \([1,\penalty300  B,\penalty300  0,\penalty300  (1-j)B]\). \emph{Thus there are two systems each of 40 conjugate substitutions of period 3, one containing \(V_1\) and the other \(V_2\).}

We are to determine which substitutions of the form \([1,\penalty300  B',\penalty300  0,\penalty300  (1-j)B']\) are conjugate to \([1,\penalty300  1,\penalty300  0,\penalty300  1-j]\). Thus the question is whether there is a substitution \(V\equiv[A,\penalty300  B,\penalty300  C,\penalty300  D]\) satisfying the condition
\[V\cdot[1, 1, 0, 1-j]\equiv[1, B', 0, (1-j)B']\cdot V\]
or, written out, the congruences
\[\EqKey{en-eq-623-3}\left\{\begin{aligned} A+jB-(1+j)D&\equiv\pm(A+B'[jB-(1+j)D]), \\ A+B+(1-j)C&\equiv\pm(B+B'[A-(1-j)C]), \\ C-((1+j)B+jD)&\equiv\pm(C+B'[(1+j)B+jD]), \\ (1-j)A-C+D&\equiv\pm(D+B'[(1-j)A+C]) \end{aligned}\right..\tag{3}\]
\NFolio{FR2}{251}If the lower signs hold, the second congruence and the fourth multiplied by \((j-1)\) give
\[\begin{aligned} A+(1-j)C&\equiv B-B'(A-(1-j)C), \\ A+(1-j)C&\equiv -(1-j)D-B'(A-(1-j)C). \end{aligned}\]
We therefore find
\[-B\equiv(1-j)D\]
and deduce from it the four congruences
\[\begin{aligned} B+(1-j)D&\equiv 0, & jB-(1+j)D&\equiv 0, \\ (1+j)B+jD&\equiv 0, & B^2+D^2&\equiv 0. \end{aligned}\]
Thus the first and third congruences \Go{en-eq-623-3}{(3)} give \(A\equiv 0\), \(C\equiv 0\), whereas in contradiction to this the congruence \Go{en-eq-615-5}{(5)} on \Go{en-f-FR2-247}{p. 247} gives \(A^2+C^2\equiv 1\). So the lower signs in \Go{en-eq-623-3}{(3)} are inadmissible. If the upper signs hold, the first congruence \Go{en-eq-623-3}{(3)} multiplied by \((1+j)\) and the third multiplied by \(j\) give
\[(B'-1)(B+(1-j)D)\equiv 0,\quad (B'+1)(B+(1-j)D)\equiv 0.\]
Subtracting these congruences and using \Go{en-eq-615-5}{(5)} on \Go{en-f-FR2-247}{p. 247} gives
\[B+(1-j)D\equiv 0,\quad A^2+C^2\equiv 1.\]
Multiplying the last congruence \Go{en-eq-623-3}{(3)} by \(((1-j)A-C)\) now gives
\[((1-j)A-C)^2\equiv B'((1-j)^2A^2-C^2)\equiv -B'(A^2+C^2)\equiv -B'\]
and since \(-1\) is a quadratic residue modulo 3, it follows that \(B'\) must also be a quadratic residue modulo 3. We arrive at the result: \emph{Among the eight substitutions \([1,\penalty300  B,\penalty300  0,\penalty300  (1-j)B]\) with \(B\not\equiv 0\), the four for which \(B\) is a quadratic residue modulo 3 are conjugate, and so are the four with quadratic nonresidues \(B\). Thus the commutative group \(\mathfrak{G}_{9}\) contains four substitutions from each of the two systems of 40 conjugate substitutions of period 3. Every substitution of period 3 is conjugate to its inverse.} For the last statement we need only note that \(-1\) is a quadratic residue modulo 3. We can readily carry this argument over step by step to the second substitution \Go{en-eq-621-2}{(2)} with the same result.

Since each commutative group \(\mathfrak{G}_{9}\) contains four substitutions from each of the two systems of 40 conjugate substitutions of period 3, and since each substitution of this period lies in only one group \(\mathfrak{G}_{9}\) (its normalizer), we have the further theorem: \emph{In \(\mathfrak{G}_{360}\) there are ten conjugate commutative divisors \(\mathfrak{G}_{9}\), which must therefore have divisors \(\mathfrak{G}_{36}\) of order 36 as normalizers}\Fn{This agrees with Sylow's theorems in \GoV{I}{en-f-FR1-294}{I, 294}.}. The normalizer of the group \(\mathfrak{G}_{9}\) of substitutions \([1,\penalty300  B,\penalty300  0,\penalty300  (1-j)B]\) is characterized by \NFolio{FR2}{252}\(D\equiv(1-j)B\). It contains the nine substitutions of period 2
\[\EqKey{en-eq-624-4}[0, B, 1, (1-j)B]\tag{4}\]
and the 18 substitutions of period 4
\[[1-j, B, 1-j, (1-j)B],\quad [1-j, B, -1+j, (1-j)B].\tag{5}\]
The nine substitutions \Go{en-eq-624-4}{(4)} together with \(\mathfrak{G}_{9}\) by themselves form a divisor \(\mathfrak{G}_{18}\). \emph{Thus \(\mathfrak{G}_{360}\) contains ten conjugate divisors \(\mathfrak{G}_{36}\), and within them as many conjugate divisors \(\mathfrak{G}_{18}\).} Each cyclic group \(\mathfrak{G}_{4}\) always occurs in two of the ten conjugate groups \(\mathfrak{G}_{36}\).

For the substitution \([j,\penalty300  1-j,\penalty300  0,\penalty300  0]\) of period 5 to commute with \([A,\penalty300  B,\penalty300  C,\penalty300  D]\), we must have
\[\begin{aligned} &[jA-(1+j)B, & (1-j)A+jB, && jC-(1+j)D, && (1-j)C+jD] \\ \equiv\ &[jA-(1+j)B, & (1-j)A+jB, && jC+(1+j)D, && -(1-j)C+jD] \end{aligned}.\]
It follows that \(C\equiv 0\), \(D\equiv 0\), and the only substitutions satisfying these congruences are the five powers of
\[[j, 1-j, 0, 0]\]
as we readily see by finding all solutions of \(A^2-jB^2\equiv 1\). Thus the substitution \([j,\penalty300  1-j,\penalty300  0,\penalty300  0]\) is one of 72 conjugate substitutions, so that all 72 substitutions of invariant \(j\) [fourth case of \Go{en-eq-616-6}{(6)} on \Go{en-f-FR2-247}{p. 247}] are conjugate and in particular any inverse pair among them is conjugate. Exactly the same statements hold for the 72 substitutions of invariant \((1+j)\), which can be written as the squares of the substitutions with \(A=j\). Moreover \([0,\penalty300  0,\penalty300  1,\penalty300  0]\) carries \([j,\penalty300  1-j,\penalty300  0,\penalty300  0]\) into its inverse \([j,\penalty300  -1+j,\penalty300  0,\penalty300  0]\). Thus these two substitutions generate a dihedral group \(\mathfrak{G}_{10}\), which is the normalizer of the cyclic divisor \(\mathfrak{G}_{5}\) generated by \([j,\penalty300  1-j,\penalty300  0,\penalty300  0]\). We have thus reached the result: \emph{The group \(\mathfrak{G}_{360}\) contains 72 conjugate substitutions of period 5 with \(A\equiv j\) and just as many conjugate substitutions of the same period with \(A\equiv 1+j\). They form 36 conjugate cyclic divisors \(\mathfrak{G}_{5}\), whose normalizers are as many conjugate divisors \(\mathfrak{G}_{10}\) of dihedral type.}

It is now easy to show \emph{that the group \(\mathfrak{G}_{360}\) is ``simple.''} For a normal divisor contains either none or all of the substitutions of each conjugacy class. If the substitutions of period 4 occur, the normal divisor also contains the system of 45 substitutions of period 2. Likewise all 144 substitutions of period 5 occur or none do. Thus the order \(\mu\) of a normal divisor can be written in the form
\[\mu=1+45\varepsilon_1+90\varepsilon_1\varepsilon_2+40\varepsilon_3+40\varepsilon_4+144\varepsilon_5\]
\NFolio{FR2}{253}where the \(\varepsilon\) are 0 or 1. For a proper divisor, first \(\varepsilon_5=0\), so \(\mu\) is coprime to 5 and must therefore divide 72. Thus \(\varepsilon_2=0\) as well, and we would have to choose \(\varepsilon_1\), \(\varepsilon_3\), \(\varepsilon_4\) so that
\[\mu=1+45\varepsilon_1+40\varepsilon_3+40\varepsilon_4\]
divides 72. It follows that \(\varepsilon_1=0\), \(\varepsilon_3=0\), \(\varepsilon_4=0\), which proves the assertion.

\Head{\SecKey{2.3-s5}\HeadMark{2.3-h627}{§ 5. Tetrahedral, Octahedral, and Icosahedral Groups in G\_(360)}§ 5. Tetrahedral, Octahedral, and Icosahedral Groups in \(\mathfrak{G}_{360}\).}
Requiring the two substitutions \([0,\penalty300  0,\penalty300  1,\penalty300  0]\), \([0,\penalty300  B,\penalty300  C,\penalty300  D]\) of period 2 to commute leads to the congruences
\[\EqKey{en-eq-628-1}C\equiv 0,\quad B^2+D^2\equiv -1-j \pmod{3}\tag{1}\]
or to \(B\equiv 0\), \(D\equiv 0\). The last two congruences lead to the substitution \([0,\penalty300  0,\penalty300  1,\penalty300  0]\), while congruences \Go{en-eq-628-1}{(1)} are satisfied by the four further substitutions
\[[0, 1, 0, j],\quad [0, 1, 0, -j],\quad [0, j, 0, 1],\quad [0, j, 0, -1]\tag{2}\]
and only by these. These are the four substitutions of period 2 besides \([0,\penalty300  0,\penalty300  1,\penalty300  0]\) contained in the dihedral \(\mathfrak{G}_{8}\) of \Go{en-eq-620-1}{(1)} on \Go{en-f-FR2-249}{p. 249}. Following the structure of the dihedral \(\mathfrak{G}_{8}\), we arrive at two four-groups that are certainly not conjugate in \(\mathfrak{G}_{8}\).
\[[0, 0, 1, 0],\quad [0, 1, 0, j],\quad [0, j, 0, -1],\quad [1, 0, 0, 0]\tag{3}\]
\[[0, 0, 1, 0],\quad [0, 1, 0, -j],\quad [0, j, 0, 1],\quad [1, 0, 0, 0].\tag{4}\]
Since each substitution of period 2 occurs in two four-groups, we have \(2\cdot 45:3=30\) four-groups altogether in \(\mathfrak{G}_{360}\). Either they are all conjugate or they give two systems each of 15 conjugate groups \(\mathfrak{G}_{4}\). In the first case each \(\mathfrak{G}_{4}\) has a normalizer \(\mathfrak{G}_{12}\), known to be of tetrahedral type, and in the second a normalizer \(\mathfrak{G}_{24}\) of octahedral type. The second case holds, since the normalizer, as we know, contains a dihedral group \(\mathfrak{G}_{8}\). \emph{The group \(\mathfrak{G}_{360}\) contains two systems each of 15 conjugate divisors \(\mathfrak{G}_{24}\) of octahedral type and hence naturally also two systems each of 15 conjugate tetrahedral groups \(\mathfrak{G}_{12}\) and four-groups \(\mathfrak{G}_{4}\) within them.}

The method used so far, of passing from cyclic to noncyclic divisors by finding normalizers, now fails for the most important divisors of our group \(\mathfrak{G}_{360}\), namely the two systems each of six conjugate divisors \(\mathfrak{G}_{60}\) of icosahedral type. To find them we start with the two substitutions
\[\EqKey{en-eq-629-5}\mathbf{S}\equiv[1+j, 1+j, 0, 0],\quad \mathbf{T}\equiv[0, 1, 0, -j]\tag{5}\]
\NFolio{FR2}{254}of periods 5 and 2\Fn{Their product \(\mathbf{S}\cdot\mathbf{T}\equiv[1,\penalty300  1+j,\penalty300  -j,\penalty300  -1]\) is a substitution of period 3. From this, by a familiar theorem of group theory (cf. ``Modulfunkt.'' I, 456), it would already follow that \(\mathbf{S}\) and \(\mathbf{T}\) generate an icosahedral group \(\mathfrak{G}_{60}\).}, and put these substitutions into a new form as follows. The algebraic integer
\[\varepsilon=-j+(1-j)\sqrt{j}\tag{6}\]
satisfies the congruence
\[\varepsilon^5\equiv 1\tag{7}\]
\(\mkern-8mu\mon{3}\), and its powers satisfy
\[\left\{\begin{aligned} &\varepsilon\equiv -j+(1-j)\sqrt{j}, && \varepsilon^2\equiv(1+j)-(1+j)\sqrt{j}, \\ &\varepsilon^3\equiv(1+j)+(1+j)\sqrt{j}, && \varepsilon^4\equiv -j-(1-j)\sqrt{j}. \end{aligned}\right.\tag{8}\]
From this we get further
\[\EqKey{en-eq-629-9}\left\{\begin{aligned} &\varepsilon+\varepsilon^4\equiv j,\quad \varepsilon^2+\varepsilon^3\equiv -1-j, \\ &\varepsilon-\varepsilon^2-\varepsilon^3+\varepsilon^4\equiv 1+2j=\sqrt{5}, \\ &\varepsilon-\varepsilon^4\equiv -(1+2j)\sqrt{j}\equiv -\sqrt{5}\sqrt{j}, \end{aligned}\right.\tag{9}\]
and, by multiplying the first and fourth congruences \Go{en-eq-629-9}{(9)},
\[\varepsilon^2-\varepsilon^3\equiv -\sqrt{5}j\sqrt{j}.\]
We put the last two congruences in the forms
\[\frac{\varepsilon-\varepsilon^4}{\sqrt{5}}\equiv -\sqrt{j},\quad \frac{\varepsilon^2-\varepsilon^3}{\sqrt{5}}\equiv -j\sqrt{j}.\tag{10}\]
Using the number \(\varepsilon\) just introduced, substitutions \Go{en-eq-629-5}{(5)} are written as
\[\EqKey{en-eq-629-11}\mathbf{S}\equiv\begin{pmatrix} \varepsilon^3, & 0 \\ 0, & \varepsilon^2 \end{pmatrix},\quad \mathbf{T}\equiv\begin{pmatrix} -\frac{\varepsilon-\varepsilon^4}{\sqrt{5}}, & \frac{\varepsilon^2-\varepsilon^3}{\sqrt{5}} \\[7pt] \frac{\varepsilon^2-\varepsilon^3}{\sqrt{5}}, & \frac{\varepsilon-\varepsilon^4}{\sqrt{5}} \end{pmatrix}.\tag{11}\]
Here we are brought back to the generating substitutions \Go{en-eq-115-1}{(1)} on \Go{en-f-FR2-42}{p. 42} of the icosahedral group, with congruences \(\mkern-8mu\mon{3}\) in place of the equations there, and with \(\varepsilon\mon{3}\) playing the role of a fifth root of unity.

A corresponding argument can start from the two substitutions
\[\EqKey{en-eq-630-12}\mathbf{S}\equiv[1+j, 1+j, 0, 0],\quad \mathbf{T}'\equiv[0, 1, 0, j]\tag{12}\]
with \(\varepsilon\) used in its previous sense. We again arrive at the forms \Go{en-eq-629-11}{(11)}, except that the second and third coefficients of the second substitution have the opposite signs\Fn{For the icosahedral group \(\mathfrak{G}_{60}\) considered on \Go{en-f-FR2-42}{p. 42}, then, we would reflect the substitution variable in the imaginary axis to obtain the new form of the group.}.

\NFolio{FR2}{255}The two icosahedral groups thus obtained do have the substitution \(\mathbf{S}\) in common. But they are not identical, for otherwise the substitution of period 4
\[\mathbf{T}'\cdot\mathbf{T}\equiv[1-j, 0, 1-j, 0]\]
would also occur in them, which is impossible. Each \(\mathfrak{G}_{60}\) is its own normalizer\Fn{We will prove in a moment that the groups \(\mathfrak{G}_{60}\) are the proper divisors of highest order of \(\mathfrak{G}_{360}\).} and therefore belongs to a system of six conjugate divisors \(\mathfrak{G}_{60}\). Since \(\mathfrak{G}_{60}\) contains six cyclic groups \(\mathfrak{G}_{5}\) and altogether 36 conjugate groups \(\mathfrak{G}_{5}\) occur in \(\mathfrak{G}_{360}\), each \(\mathfrak{G}_{5}\) occurs in only one of the six conjugate groups \(\mathfrak{G}_{60}\). Thus the two groups \(\mathfrak{G}_{60}\) constructed above are not conjugate. \emph{The group \(\mathfrak{G}_{360}\) contains two systems each of six conjugate divisors \(\mathfrak{G}_{60}\) of icosahedral type, represented by the two groups \(\mathfrak{G}_{60}\) generated by the substitutions \Go{en-eq-629-5}{(5)} and \Go{en-eq-630-12}{(12)}, respectively.}

If we pass from any proper divisor to its normalizer, repeating the process if necessary, then, since \(\mathfrak{G}_{360}\) is simple, we must in every case reach a \emph{proper} divisor \(\mathfrak{G}_{\mu}\) of highest order that is its own normalizer. It is then one of \(t\) conjugate proper divisors, where \(\mu\cdot t=360\). Since \(\mathfrak{G}_{360}\) is simple, the intersection of the \(t\) divisors \(\mathfrak{G}_{\mu}\) is just \(\mathfrak{G}_{1}\). By the second theorem in \GoV{I}{en-f-FR1-335}{I, 335}, these divisors let us represent \(\mathfrak{G}_{360}\) as a transitive permutation group of degree \(t\). Hence \(t\geqq 6\), and we see that the proper divisors \(\mathfrak{G}_{\mu}\) have order \(\mu\leqq 60\). \emph{The icosahedral groups \(\mathfrak{G}_{60}\) of the two systems are the proper divisors of highest order of \(\mathfrak{G}_{360}\), and this group can be represented as a transitive permutation group of degree six. That is, it is isomorphic to the alternating group \(\mathfrak{G}_{360}\) of that degree}\Fn{The first generator \Go{en-eq-611-10}{(10)} on \Go{en-f-FR2-246}{p. 246}, of period 5, occurs in one and only one group \(\mathfrak{G}_{60}\) of each system. It therefore corresponds to a permutation that fixes one group \(\mathfrak{G}_{60}\) while the other five undergo a permutation of period 5, that is, a cyclic and therefore \emph{even} permutation. The generator \(T\) occurs in two icosahedral groups \(\mathfrak{G}_{60}\) of each system. It therefore carries these two groups \(\mathfrak{G}_{60}\) into themselves and interchanges the remaining four groups \(\mathfrak{G}_{60}\) in pairs, so this permutation is again even. As a permutation group of degree six, \(\mathfrak{G}_{360}\) is thus the group of the \emph{even} permutations.}. We will soon represent \(\mathfrak{G}_{360}\) directly in this way.

\Head{\SecKey{2.3-s6}\HeadMark{2.3-h633}{§ 6. Congruence Groups of Index 6 and the Corresponding Equations of the Sixth Degree}§ 6. Congruence Groups of Index 6 and the Corresponding Equations of the Sixth Degree.}
The two systems of icosahedral groups \(\mathfrak{G}_{60}\) within \(\mathfrak{G}_{360}\) correspond to two systems, each of six conjugate congruence groups of level three and index 6, within the group \(\mathfrak{G}\) defined in \Go{en-2.3-s1}{§ 1}, \Go{en-f-FR2-241}{p. 241} ff. We will denote them by \(\mathfrak{G}_{(6)}\) in keeping with their index. \NFolio{FR2}{256}We first note \emph{that the two systems of these groups \(\mathfrak{G}_{(6)}\) are conjugate within the group \(\overline{\mathfrak{G}}\) extended by reflections.} Indeed, conjugating by reflection in the imaginary \(\zeta\)-axis amounts to changing the signs of the second and third coefficients of each substitution of \(\zeta\). This does indeed interchange the pairs of generators \Go{en-eq-629-5}{(5)} and \Go{en-eq-630-12}{(12)} on \Go{en-f-FR2-253}{p. 253} ff. for two groups \(\mathfrak{G}_{60}\) that are still not conjugate in \(\mathfrak{G}\).

If we choose a group \(\mathfrak{G}_{60}\) that does not contain the first generator \(S\) of \(\mathfrak{G}\) given in \Go{en-eq-611-10}{(10)} on \Go{en-f-FR2-246}{p. 246}, the five pairs of triangles around the point \(e_0\) in \Go{en-fig-FR2_244.29}{Fig. 29}, \Go{en-f-FR2-244}{p. 244}, are inequivalent with respect to \(\mathfrak{G}_{(6)}\). As in \Go{en-fig-FR2_256.30}{Fig. 30}, attach also the pair of triangles \(e_0'e_2e_2'\). If we pair the boundary curves suitably, we then get the \textbf{DB} of one of our groups \(\mathfrak{G}_{(6)}\). In any case the sides \(e_0'e_2\) and \(e_0'e_2'\) belong together. The pairing must otherwise be unsymmetric. Only two pairings turn out to work, namely the one shown in \Go{en-fig-FR2_256.30}{Fig. 30} and the one symmetric to it about the circular arc \(e_0e_1e_0'\). Indeed, let \(L(\zeta)\) be the function that maps the pair of triangles of the \(\zeta\)-half-plane onto the single-sheeted \(L\)-plane, with the values \(L=0, 1, \infty\) at the vertices \(e_2\), \(e_1\), \(e_0\), respectively. Then the \textbf{DB} of \Go{en-fig-FR2_256.30}{Fig. 30} is mapped onto \emph{a six-sheeted Riemann surface over the \(L\)-plane} with the following branching: \emph{At \(L=0\) there is a two-sheeted and a four-sheeted branch point, at \(L=1\) there are two two-sheeted branch points and two sheets running separately, and at \(L=\infty\) there is a five-sheeted branch point and one sheet running separately.} We have thus found branching admissible for our net of triangles. We obtain the surface symmetric to the one just described by taking the pairing obtained from \Go{en-fig-FR2_256.30}{Fig. 30} by reflection in the circle \(e_0e_1e_0'\). We readily verify that every other unsymmetric pairing of the boundary curves of the \textbf{DB} leads to Riemann surfaces with inadmissible branching. \emph{Thus in} \Go{en-fig-FR2_256.30}{Fig. 30} \emph{we do indeed have the} \textbf{DB} \emph{of one of the twelve congruence groups \(\mathfrak{G}_{(6)}\).}

\Figs{\OneFig{FR2_256.30}{30}}
It is fundamental here \emph{that the six-sheeted Riemann surface we have found has genus \(p=0\).} There is therefore a single-valued automorphic function \(\tau(\zeta)\) of the chosen group \(\mathfrak{G}_{(6)}\) that takes each complex value only once in its \textbf{DB}. As an algebraic function of \(L\) this function \(\tau\) satisfies an equation of the sixth degree, \NFolio{FR2}{257}and conversely \(L\) is a rational function of the sixth degree in \(\tau\). We will uniquely determine \(\tau\) by prescribing on the Riemann surface that at \(L=\infty\) the isolated sheet has \(\tau=0\) and the five-sheeted branch point has \(\tau=\infty\), while at \(L=0\) the four-sheeted branch point has \(\tau=1\). In the usual way we then derive from the branching of the surface the following expression for \(L\) as a rational function of \(\tau\).
\[\EqKey{en-eq-637-1}L:(L-1):1=(\tau+a)^2(\tau-1)^4:(\tau^2+\alpha\tau+\beta)(\tau^2+\gamma\tau+\delta)^2:b\tau.\tag{1}\]

Differentiating \Go{en-eq-637-1}{(1)} with respect to \(\tau\) gives
\[\begin{aligned} b\tau^2\frac{dL}{d\tau}&=(\tau+a)(\tau-1)^3(5\tau^2+(3a-1)\tau+a), \\ b\tau^2\frac{dL}{d\tau}&=(\tau^2+\gamma\tau+\delta)(5\tau^4+(4\alpha+3\gamma)\tau^3+(2\alpha\gamma+3\beta+\delta)\tau^2 \\ &\quad +\beta\gamma\tau-\beta\delta) \end{aligned}.\]
The two polynomials of the sixth degree in \(\tau\) on the right are identical. But since \((\tau^2+\gamma\tau+\delta)\) cannot contain either linear factor \((\tau+a)\) or \((\tau-1)\), we have the two identities
\[\begin{gathered} 5\tau^2+(3a-1)\tau+a=5(\tau^2+\gamma\tau+\delta), \\ 5\tau^4+(4\alpha+3\gamma)\tau^3+(2\alpha\gamma+3\beta+\delta)\tau^2+\beta\gamma\tau-\beta\delta=5(\tau+a)(\tau-1)^3. \end{gathered}\]
Comparing coefficients of like powers on the right and left gives the following equations to determine the unknown constants \(a\), \(\alpha\), \(\beta\), \(\cdots\).
\[\begin{gathered} 3a-1=5\gamma,\quad a=5\delta,\quad 4\alpha+3\gamma=5a-15, \\ 2\alpha\gamma+3\beta+\delta=15-15a,\quad \beta\gamma=15a-5,\quad \beta\delta=5a. \end{gathered}\]
Since \(a\) and \(\delta\) are different from 0\Fn{The value \(\tau=0\) occurs at \(L=\infty\).}, the second and sixth equations give \(\beta=25\). The first, third and fifth equations then also give
\[\EqKey{en-eq-638-2}\alpha=\frac{2}{5}(2a-9),\quad \gamma=\frac{1}{5}(3a-1),\quad \delta=\frac{1}{5}a.\tag{2}\]
Substituting these expressions and the value of \(\beta\) into the fourth equation gives the quadratic equation for \(a\).
\[a^2+11a+64=0.\]
We get two values of \(a\), as we must,
\[a=-\frac{1}{2}(11\pm 3i\sqrt{15})\]
and then the corresponding values of \(\alpha\), \(\gamma\), \(\delta\) from \Go{en-eq-638-2}{(2)}. We find the coefficient \(b\) from \Go{en-eq-637-1}{(1)} by putting \(\tau=1\), \(L=0\) and using the values just calculated for \(a\), \(\alpha\), \(\beta\), \(\cdots\).

\NFolio{FR2}{258}In this way we have arrived at the following fundamental result: \emph{The automorphic functions \(\tau(\zeta)\) belonging to the two systems each of six conjugate congruence groups of level three and index 6 satisfy, as algebraic functions of \(L\), the two equations of the sixth degree}
\[\EqKey{en-eq-639-3}\begin{aligned} L:(L-1):1&=5^3(2\tau-(11\pm 3i\sqrt{15}))^2(\tau-1)^4 \\ &\quad :(5\tau^2-(40\pm 6i\sqrt{15})\tau+125)(10\tau^2 \\ &\quad\quad -(35\pm 9i\sqrt{15})\tau-(11\pm 3i\sqrt{15}))^2 \\ &\quad :\pm 2^{10}\cdot 3^4\cdot i\sqrt{15}\tau. \end{aligned}\tag{3}\]
If \(\eta\) denotes the quadratic irrationality
\[\EqKey{en-eq-639-4}\eta=\frac{1-i\sqrt{15}}{2}\tag{4}\]
equation \Go{en-eq-639-3}{(3)} with the upper sign can be put in the form
\[\EqKey{en-eq-639-5}\begin{aligned} L:(L-1):1&=5^3(\tau+(3\eta-7))^2(\tau-1)^4 \\ &\quad :(5\tau^2+2(6\eta-23)\tau+125)(5\tau^2+(9\eta-22)\tau \\ &\quad\quad +(3\eta-7))^2 \\ &\quad :-12^4(2\eta-1)\tau. \end{aligned}\tag{5}\]
The second equation \Go{en-eq-639-3}{(3)} follows from \Go{en-eq-639-5}{(5)} if we replace \(\eta\) by the conjugate number \(\overline{\eta}\).

\Head{\SecKey{2.3-s7}\HeadMark{2.3-h640}{§ 7. Splitting Field of the Equations of the Sixth Degree}§ 7. Splitting Field of the Equations of the Sixth Degree.}
Of the two equations of the sixth degree just found, we first work with equation \Go{en-eq-639-5}{(5)}, which we put in the form
\[\EqKey{en-eq-641-1}5^3(\tau+(3\eta-7))^2(\tau-1)^4+12^4(2\eta-1)L\tau=0.\tag{1}\]
By the form of the coefficients we must first adjoin the quadratic irrationality \(\eta\) to the rational field \(\mathfrak{R}\). Let \(\mathfrak{K}\) denote the resulting quadratic number field \((\mathfrak{R}, \eta)\). We must then extend \(\mathfrak{K}\) to the function field \((\mathfrak{K}, L)\) by adjoining \(L\). The intersection of the six icosahedral groups of the system corresponding to equation \Go{en-eq-641-1}{(1)} is \(\mathfrak{G}_{1}\). Correspondingly, the intersection of the six congruence groups of level three and index 6 belonging to the groups \(\mathfrak{G}_{60}\) is the principal congruence group of that level, of index 360. \emph{The Galois group [monodromy group]}\Fn{The square root of the discriminant of equation \Go{en-eq-641-1}{(1)}, that is, its product of differences, is as a function for the full group \(\mathfrak{G}\) certainly a rational function of \(L\). The question is only whether the coefficients of this rational function belong to the field \(\mathfrak{K}\) or whether a further numerical square root must be adjoined.} \emph{of equation \Go{en-eq-641-1}{(1)} is therefore the alternating permutation group \(\mathfrak{G}_{360}\) of degree six.}

\NFolio{FR2}{259}Let \(\tau_1\), \(\tau_2\), \(\cdots\), \(\tau_6\) be the six roots of our equation. The Galois splitting field of this equation results from adjoining \(\tau_1\), \(\tau_2\), \(\cdots\), \(\tau_6\) to \((\mathfrak{K}, L)\). But since \(L\) is rational in each \(\tau\), we already get the Galois splitting field as the field \((\mathfrak{K},\penalty300  \tau_1,\penalty300  \tau_2,\penalty300  \cdots,\penalty300  \tau_6)\). Thus \(\tau_1(\zeta)\), \(\tau_2(\zeta)\), \(\cdots\), \(\tau_6(\zeta)\) give us a system of functions for the principal congruence group of level three, which we denote according to its index by \(\mathfrak{G}_{(360)}\). Even without actually drawing the \textbf{DB} of this normal divisor, we can see that the function \(L(\zeta)\) maps it onto a 360-\emph{sheeted Riemann surface over the \(L\)-plane}. The surface is branched only at \(L=0, 1, \infty\) and has 90 four-sheeted branch points at \(L=0\), 180 two-sheeted branch points at \(L=1\), and 72 five-sheeted branch points at \(L=\infty\). By a familiar rule (cf. equation \Go{en-eq-292-5}{(5)} on \Go{en-f-FR2-112}{p. 112}), it follows \emph{that the 360-sheeted Riemann surface has genus \(p=10\).}

All substitutions of \(\zeta\) carry the \textbf{DB} of the normal divisor \(\mathfrak{G}_{(360)}\) into itself. Accordingly the 360-sheeted Riemann surface admits 360 transformations into itself corresponding to the substitutions incongruent \(\mkern-8mu\mon{3}\). For these we have, to begin with, the representation by the 360 even permutations of \(\tau_1\), \(\tau_2\), \(\cdots\), \(\tau_6\). The goal of the next development is to give a considerably simpler representation of the group of 360 transformations of the Riemann surface into itself.

We first prove \emph{that the surface cannot be hyperelliptic.} For if it were, there would exist on it a function \(z(\zeta)\) of valence two that would give, in correspondence with the transformations of the surface into itself, either a group \(\mathfrak{G}_{360}\) or a group \(\mathfrak{G}_{180}\) of linear substitutions of \(z\). But no groups \(\mathfrak{G}_{180}\) or \(\mathfrak{G}_{360}\) of linear substitutions of a single variable \(z\) exist (cf. \Go{en-f-FR2-35}{p. 35}).

On our 360-sheeted Riemann surface, which we will denote briefly by \(\mathbf{F}_{360}\), the functions \(\tau(\zeta)\), ``of valence 60,'' by no means give the simplest system of functions. The ten homogeneous quantities \(\varphi_1\), \(\varphi_2\), \(\cdots\), \(\varphi_{10}\), which we make proportional in the usual way to the ten linearly independent differentials of the first kind (cf. ``Modulfunkt.'' I, 543 ff. and II, 493 ff.), already give functions of valence only 18 as their ratios. Take \(\varphi_1\), \(\varphi_2\), \(\cdots\), \(\varphi_{10}\) as homogeneous coordinates of a space \(\mathbf{R}_{9}\) of nine dimensions. Then (cf. ``Modulfunkt.'' I, 569 ff.) the surface \(\mathbf{F}_{360}\) is mapped onto a curve of degree \(18\) in \(\mathbf{R}_{9}\), the so-called ``\emph{normal curve of the \(\varphi\)},'' which, in correspondence with the transformations of the surface into itself, undergoes 360 \emph{collineations into itself forming a group}. But even this does not give us the simplest system of functions of \(\mathbf{F}_{360}\).

We can make a first improvement as follows. The tetrahedral groups contained in the six icosahedral groups of the distinguished system are all conjugate. As each icosahedral group \(\mathfrak{G}_{60}\) contains five tetrahedral groups \(\mathfrak{G}_{12}\), while for such groups \(\mathfrak{G}_{12}\) there are two systems each of 15 conjugate divisors in \(\mathfrak{G}_{360}\), each \NFolio{FR2}{260}tetrahedral group \(\mathfrak{G}_{12}\) is always contained in two groups \(\mathfrak{G}_{60}\), as their intersection. \emph{If we pair the six conjugate congruence groups \(\mathfrak{G}_{(6)}\) of level three in the 15 possible ways, the intersection of the two groups \(\mathfrak{G}_{(6)}\) in each pair is a congruence group \(\mathfrak{G}_{(30)}\) of level three and index 30. The 15 conjugate groups \(\mathfrak{G}_{(30)}\) formed in this way correspond to the 15 tetrahedral groups \(\mathfrak{G}_{12}\) of one of the systems contained in \(\mathfrak{G}_{360}\).}

We can take a \textbf{DB} for one of these groups \(\mathfrak{G}_{(30)}\) in the star-shaped form given in \Go{en-fig-FR2_260.31}{Fig. 31}\Fn{Here the circular-arc triangles are drawn so that the whole net spans the interior of a circle instead of the upper \(\zeta\)-half-plane.}. The group \(\mathfrak{G}_{(30)}\) is the intersection of two groups \(\mathfrak{G}_{(6)}\) and \(\mathfrak{G}_{(6)}'\), whose \textbf{DB} are marked by heavy solid and dotted lines, respectively, for the boundaries and their pairings. The five pairs of triangles in each wreath around the center of \Go{en-fig-FR2_260.31}{Fig. 31} are equivalent with respect to \(\mathfrak{G}_{(6)}\), but turn out to be inequivalent with respect to \(\mathfrak{G}_{(6)}'\). Thus no two of the 30 pairs of triangles are in fact equivalent with respect to the intersection \(\mathfrak{G}_{(30)}\). The pairing of the boundary circles is indicated twice by arrows and elsewhere by letters, with \(a\) paired with \(a'\), \(b\) with \(b'\), and so on. Over the \(L\)-plane this \textbf{DB} gives a 30-sheeted Riemann surface with one two-sheeted and seven four-sheeted branch points at \(L=0\), fourteen two-sheeted branch points at \(L=1\), and six five-sheeted branch points at \(L=\infty\). From this follows the important theorem \NFolio{FR2}{261}\emph{that this surface has genus \(p=1\).} We have here a limit-circle group of signature \((1,\penalty300  3; 2,\penalty300  2,\penalty300  2)\).

\Figs{\OneFig{FR2_260.31}{31}}
Let the functions \(\tau_1(\zeta)\), \(\tau_2(\zeta)\) belong to the groups \(\mathfrak{G}_{(6)}\), \(\mathfrak{G}_{(6)}'\). Their zeros and poles lie exclusively at the points marked \(e\) in the \textbf{DB} of \(\mathfrak{G}_{(30)}\). At \(e_1\) there is a zero of order five of \(\tau_1(\zeta)\) and a pole of order one of \(\tau_2(\zeta)\). Conversely, at \(e_2\) there is a zero of order five of \(\tau_2(\zeta)\) and a pole of order one of \(\tau_1(\zeta)\). At \(e_3\), \(e_4\), \(e_5\) and \(e_6\) both functions have poles of order one, so their ratio there is finite and different from 0. Thus the ratio of \(\tau_2\) to \(\tau_1\), for which \Go{en-eq-641-1}{(1)} gives the expression
\[\EqKey{en-eq-649-2}\frac{\tau_2}{\tau_1}=\frac{(\tau_2+3\eta-7)^2(\tau_2-1)^4}{(\tau_1+3\eta-7)^2(\tau_1-1)^4}\tag{2}\]
is a function of valence six in the \textbf{DB} of \(\mathfrak{G}_{(30)}\) with a pole of order six at \(e_1\) and a zero of that order at \(e_2\), and is otherwise finite and different from 0. As the right side of equation \Go{en-eq-649-2}{(2)} shows, the square root of the ratio is also a function for the group \(\mathfrak{G}_{(30)}\). But this no longer holds for the sixth root of our ratio. On the Riemann surface of genus \(p=1\) that arises from the \textbf{DB}, this root is indeed unbranched, but it is no longer single-valued, for otherwise it would be a \emph{univalent} function on that surface. It is a ``\emph{root function}'' on the surface, which under the substitutions of \(\mathfrak{G}_{(30)}\) reproduces itself only up to factors that are cube roots of unity. The sixth root remains unchanged under the substitutions of the normal divisor of index 3 in \(\mathfrak{G}_{(30)}\) corresponding to the normal divisor \(\mathfrak{G}_{4}\) of four-group type in the tetrahedral \(\mathfrak{G}_{12}\). If we count two reciprocal ratios as essentially the same, we arrive at the theorem: \emph{The 15 essentially distinct ratios of the six homogeneous quantities}
\[\EqKey{en-eq-649-3}\sqrt[6]{\tau_1}\quad \sqrt[6]{\tau_2}\quad \sqrt[6]{\tau_3}\quad \sqrt[6]{\tau_4}\quad \sqrt[6]{\tau_5}\quad \sqrt[6]{\tau_6}\tag{3}\]
\emph{are single-valued automorphic functions of the 15 conjugate congruence groups \(\mathfrak{G}_{(90)}\) of index 90 corresponding to the 15 conjugate four-groups of one system. In the corresponding} \textbf{DB} \emph{they are functions of valence three.}

That the six homogeneous quantities \Go{en-eq-649-3}{(3)} are \emph{linearly independent} follows without much difficulty from their behavior under the substitutions of \(\mathfrak{G}_{360}\). By contrast, it takes a somewhat deeper investigation in the theory of functions to prove \emph{that every function of the principal congruence group \(\mathfrak{G}_{(360)}\) which in the} \textbf{DB} \emph{of this group is of valence twelve} \NFolio{FR2}{262}\emph{and has its poles at the twelve zeros of \(\sqrt[6]{\tau_1}\) can be expressed in the six-parameter family of functions}
\[\EqKey{en-eq-650-4}\frac{\varkappa_1\sqrt[6]{\tau_1}+\varkappa_2\sqrt[6]{\tau_2}+\cdots+\varkappa_6\sqrt[6]{\tau_6}}{\sqrt[6]{\tau_1}}\tag{4}\]
\emph{with parameters \(\varkappa\)}\Fn{In the theory of algebraic functions this is a complete six-parameter family of special functions (cf. the references immediately following). The correctness of the theorem follows from the independent construction of the Valentiner group below. Indeed, the two ``general'' resolvents of the sixth degree of the form problem of the Valentiner group that we will obtain below will bring us back in a certain special case to our two equations of the sixth degree \Go{en-eq-639-3}{(3)} on \Go{en-f-FR2-258}{p. 258}.}.

Granting this, we now easily arrive at the simplest system of functions of the principal congruence group \(\mathfrak{G}_{(360)}\) by applying two familiar theorems of the theory of algebraic functions\Fn{Cf. ``Modulfunkt.'' I, 549 and 553.}, namely the \Sp{Riemann}--Roch theorem and the \Sp{Brill}--Noether reciprocity theorem. The first theorem says that if we are given \(m\) points on a Riemann surface of genus \(p\), the most general function with simple poles at those \(m\) points involves \((m-p+t+1)\) arbitrary constants homogeneously and linearly, where \(t\) is the number of linearly independent homogeneous quantities \(\varphi\) vanishing at those \(m\) points. In our case \(m=12\), \(p=10\) and \(t=3\). We have the six-parameter family of functions \Go{en-eq-650-4}{(4)} of valence twelve. In the geometric language of the theory of algebraic functions we take the six quantities \Go{en-eq-649-3}{(3)} as homogeneous coordinates of a space of five dimensions. \emph{In this space the Riemann surface \(\mathbf{F}_{360}\) is mapped onto an irreducible curve of the twelfth degree, which is carried into itself by 360 collineations corresponding to \(\mathfrak{G}_{360}\).} This collineation group, which we will soon represent explicitly, consists of the 360 even permutations of the coordinates, which in a certain way also acquire factors that are cube roots of unity.

Using \(m\), \(p\), \(t\) in the general sense just given, we can state the \Sp{Brill}--Noether theorem as follows. Put
\[m'=2p-2-m,\quad t'=m-p+t+1\]
Then the existence of a family of \(m\)-valent functions with \(t'\) parameters always implies the existence of a family of \(m'\)-valent functions with \(t\) parameters that is reciprocal to the first family. In our case \(m'=6\) and \(t=3\). We get the fundamental theorem: \emph{On the Riemann surface \(\mathbf{F}_{360}\) there is a system of three homogeneous quantities \(x_1\), \(x_2\), \(x_3\) whose ratios are functions of valence six} \NFolio{FR2}{263}\emph{on the surface. Thus there is an irreducible homogeneous relation of the sixth degree between the \(x\),}
\[\EqKey{en-eq-652-5}F(x_1, x_2, x_3)=0\tag{5}\]
\emph{representing a plane curve of the sixth degree, which is carried into itself by 360 collineations corresponding to \(\mathfrak{G}_{360}\).} This collineation group \(\mathfrak{G}_{360}\) was discovered in 1889 by \Sp{Valentiner} by another route\Fn{Cf. his paper ``De endelige Transformationsgruppers-Theorie''\Qm{30} in the Abhandl. of the Danish Academy, sixth series, vol. 5, p. 64. Jordan had overlooked the Valentiner group in his investigation mentioned on \Go{en-f-FR2-182}{p. 182}.}\Qt{30}{``The Theory of Finite Transformation Groups''} and is to be named after him. The later literature on this group will be cited below. The six homogeneous quantities \Go{en-eq-649-3}{(3)} are proportional to six particular linearly independent homogeneous linear combinations of the squares and products \(x_1^2\), \(x_2^2\), \(x_3^2\), \(x_2x_3\), \(x_3x_1\), \(x_1x_2\) of the \(x\). As the ten homogeneous quantities \(\varphi\) we can use the combinations of the third degree
\[x_1^3, x_2^3, x_3^3,\quad x_1^2x_2, x_1^2x_3,\quad x_2^2x_3, x_2^2x_1, x_3^2x_1, x_3^2x_2, x_1x_2x_3\]
of the \(x\). The linear independence of both these combinations and the six quadratic combinations just mentioned follows from the fact that the relation of lowest degree between the \(x\) is the irreducible equation \Go{en-eq-652-5}{(5)} of the sixth degree.

\Head{\SecKey{2.3-s8}\HeadMark{2.3-h653}{§ 8. Construction of the Valentiner Group}§ 8. Construction of the Valentiner Group.}
In constructing the Valentiner group we can use different coordinate systems, depending on which divisor of the group we want to represent particularly simply. We first use \emph{icosahedral coordinates} \(z_1\), \(z_2\), \(z_3\). In these coordinates one of the divisors \(\mathfrak{G}_{60}\) takes the form of the ternary icosahedral group \(\mathfrak{G}_{60}\) constructed on \Go{en-f-FR2-161}{p. 161} ff. This group \(\mathfrak{G}_{60}\) contained in particular the three substitutions specified by their coefficients alone,
\[\EqKey{en-eq-654-1}\mathbf{S}=\begin{pmatrix} \varepsilon, & 0, & 0 \\ 0, & 1, & 0 \\ 0, & 0, & \varepsilon^4 \end{pmatrix},\quad \mathbf{T}=\begin{pmatrix} \frac{\varepsilon^2+\varepsilon^3}{\sqrt{5}}, & \frac{2}{\sqrt{5}}, & \frac{\varepsilon+\varepsilon^4}{\sqrt{5}} \\[7pt] \frac{1}{\sqrt{5}}, & \frac{1}{\sqrt{5}}, & \frac{1}{\sqrt{5}} \\[7pt] \frac{\varepsilon+\varepsilon^4}{\sqrt{5}}, & \frac{2}{\sqrt{5}}, & \frac{\varepsilon^2+\varepsilon^3}{\sqrt{5}} \end{pmatrix},\quad \mathbf{U}=\begin{pmatrix} 0, & 0, & -1 \\ 0, & -1, & 0 \\ -1, & 0, & 0 \end{pmatrix}\tag{1}\]
with \(\varepsilon\) denoting the fifth root of unity \(e^{\frac{2i\pi}{5}}\), and is generated by the first two of them.

The construction of the Valentiner group is now quite simple. Choose one of the divisors \(\mathfrak{G}_{12}\) of tetrahedral type from \(\mathfrak{G}_{60}\) and for convenience transform \(z_1\), \(z_2\), \(z_3\) to \emph{octahedral coordinates} \(x_1\), \(x_2\), \(x_3\) in which the tetrahedral group takes the form used on \Go{en-f-FR2-190}{p. 190}. \NFolio{FR2}{264}In that form it carries the complete quadrilateral shown there in \Go{en-fig-FR2_190.24}{Fig. 24} into itself. This ternary group \(\mathfrak{G}_{12}\) can be extended in only one way to a ternary octahedral \(\mathfrak{G}_{24}\). Within the Valentiner group the octahedral group is the normalizer of the tetrahedral \(\mathfrak{G}_{12}\). \emph{Adjoining, say, a substitution of period 4 from \(\mathfrak{G}_{24}\) to the original icosahedral group \(\mathfrak{G}_{60}\) suffices to generate the whole Valentiner group,} since \(\mathfrak{G}_{60}\) is a maximal divisor of \(\mathfrak{G}_{360}\).

To carry out this approach, we choose the group \(\mathfrak{G}_{12}\) that contains the four-group \(\mathfrak{G}_{4}\) of substitutions
\[1, \mathbf{T}, \mathbf{U}\text{ and }\mathbf{T}\cdot\mathbf{U}=\begin{pmatrix} -\frac{\varepsilon+\varepsilon^4}{\sqrt{5}}, & -\frac{2}{\sqrt{5}}, & -\frac{\varepsilon^2+\varepsilon^3}{\sqrt{5}} \\[7pt] -\frac{1}{\sqrt{5}}, & -\frac{1}{\sqrt{5}}, & -\frac{1}{\sqrt{5}} \\[7pt] -\frac{\varepsilon^2+\varepsilon^3}{\sqrt{5}}, & -\frac{2}{\sqrt{5}}, & -\frac{\varepsilon+\varepsilon^4}{\sqrt{5}} \end{pmatrix}\tag{2}\]
as a normal divisor, and further contains the following substitution of period 3.
\[\EqKey{en-eq-656-3}\mathbf{S}^4\cdot\mathbf{T}\cdot\mathbf{S}^2=\begin{pmatrix} \frac{\varepsilon(\varepsilon^2+\varepsilon^3)}{\sqrt{5}}, & \frac{2\varepsilon^4}{\sqrt{5}}, & \frac{\varepsilon^2(\varepsilon+\varepsilon^4)}{\sqrt{5}} \\[7pt] \frac{\varepsilon^2}{\sqrt{5}}, & \frac{1}{\sqrt{5}}, & \frac{\varepsilon^3}{\sqrt{5}} \\[7pt] \frac{\varepsilon^3(\varepsilon+\varepsilon^4)}{\sqrt{5}}, & \frac{2\varepsilon}{\sqrt{5}}, & \frac{\varepsilon^4(\varepsilon^2+\varepsilon^3)}{\sqrt{5}} \end{pmatrix}.\tag{3}\]
With \(\varrho\) denoting the cube root of unity \(e^{\frac{2i\pi}{3}}\), we introduce the octahedral coordinates \(x_1\), \(x_2\), \(x_3\) by the nonsingular substitution (cf. \GoV{I}{en-f-FR1-149}{I, 149})
\[\EqKey{en-eq-656-4}\left\{\begin{aligned} \sqrt{5}x_1&=\varrho(\varepsilon^2-\varepsilon^3)(-z_1+2(\varepsilon^2+\varepsilon^3)z_2-z_3), \\ \sqrt{5}x_2&=\sqrt{5}(z_1-z_3), \\ \sqrt{5}x_3&=\varrho^2(\varepsilon-\varepsilon^4)(z_1-2(\varepsilon+\varepsilon^4)z_2+z_3) \end{aligned}\right.\tag{4}\]
whose inverse is the following substitution.
\[\EqKey{en-eq-656-5}\left\{\begin{aligned} 2\sqrt{5}z_1&=(\varepsilon^2-\varepsilon^3)\varrho^2x_1+\sqrt{5}x_2-(\varepsilon-\varepsilon^4)\varrho x_3, \\ 2\sqrt{5}z_2&=(\varepsilon-\varepsilon^4)\varrho^2x_1+(\varepsilon^2-\varepsilon^3)\varrho x_3, \\ 2\sqrt{5}z_3&=(\varepsilon^2-\varepsilon^3)\varrho^2x_1-\sqrt{5}x_2-(\varepsilon-\varepsilon^4)\varrho x_3. \end{aligned}\right.\tag{5}\]
In octahedral coordinates the substitutions \(\mathbf{T}\), \(\mathbf{U}\), \(\mathbf{T}\cdot\mathbf{U}\) take the forms
\[\EqKey{en-eq-656-6}\mathbf{T}=\begin{pmatrix} 1, & 0, & 0 \\ 0, & -1, & 0 \\ 0, & 0, & -1 \end{pmatrix},\ \mathbf{U}=\begin{pmatrix} -1, & 0, & 0 \\ 0, & 1, & 0 \\ 0, & 0, & -1 \end{pmatrix},\ \mathbf{T}\cdot\mathbf{U}=\begin{pmatrix} -1, & 0, & 0 \\ 0, & -1, & 0 \\ 0, & 0, & 1 \end{pmatrix}\tag{6}\]
\NFolio{FR2}{265}while substitution \Go{en-eq-656-3}{(3)} becomes
\[\EqKey{en-eq-656-7}\mathbf{S}^4\cdot\mathbf{T}\cdot\mathbf{S}^2=\begin{pmatrix} 0, & 0, & \varrho^2 \\ \varrho^2, & 0, & 0 \\ 0, & \varrho^2, & 0 \end{pmatrix}.\tag{7}\]
The occurrence of the common factor \(\varrho^2\) in the coefficients has important consequences later. For the moment we are concerned only with \emph{collineations}, for which the common factor plays no role. Thus \Go{en-eq-656-7}{(7)} is simply a cyclic permutation of the coordinates \(x\), and we have indeed recovered the form of the collineation group \(\mathfrak{G}_{12}\) of tetrahedral type already familiar from \Go{en-f-FR2-190}{p. 190}.

We can now proceed in two ways when bringing in the octahedral \(\mathfrak{G}_{24}\) from \Go{en-f-FR2-190}{p. 190}. We can take from \(\mathfrak{G}_{24}\), say, a substitution of period 4, which is certainly not yet contained in \(\mathfrak{G}_{12}\), convert it to icosahedral coordinates, and generate the whole Valentiner group from it and \(\mathfrak{G}_{60}\). Or we can keep the octahedral coordinates, convert the first substitution \Go{en-eq-654-1}{(1)} to octahedral coordinates \(x_1\), \(x_2\), \(x_3\) by \Go{en-eq-656-4}{(4)}, which gives
\[\EqKey{en-eq-657-8}\mathbf{S}=\begin{pmatrix} \frac{1+\sqrt{5}}{4}, & \frac{1}{2}\varrho, & \frac{-1+\sqrt{5}}{4}\varrho^2 \\[7pt] -\frac{1}{2}\varrho^2, & \frac{-1+\sqrt{5}}{4}, & \frac{1+\sqrt{5}}{4}\varrho \\[7pt] \frac{-1+\sqrt{5}}{4}\varrho, & -\frac{1+\sqrt{5}}{4}\varrho^2, & \frac{1}{2} \end{pmatrix}\tag{8}\]
and generate the whole Valentiner group from this substitution and the octahedral \(\mathfrak{G}_{24}\) in its simplest form, familiar from \Go{en-f-FR2-190}{p. 190} ff. \emph{The second route, which uses octahedral coordinates, is better algebraically, since, as we will see, it suffices to adjoin a single numerical irrationality of degree four. In icosahedral coordinates we must adjoin \(\varepsilon\) and \(\varrho\), or an irrationality of degree eight equivalent to them.} Accordingly we record the result: \emph{The Valentiner group can be generated by substitution \Go{en-eq-657-8}{(8)} and the ternary octahedral \(\mathfrak{G}_{24}\) in the simplest form that} \Go{en-f-FR2-190}{p. 190} ff. \emph{gives for it.} We reserve the option of replacing the generator \(\mathbf{S}\) later by a substitution more convenient for calculations.

Since the existence of the Valentiner group was proved above by an argument in the theory of functions that was not altogether simple, we would like a direct proof that the substitutions in question do generate a collineation group \(\mathfrak{G}_{360}\) of order 360 isomorphic to the alternating permutation group of degree six. This \NFolio{FR2}{266}will then establish the existence of the Valentiner group independently of the preceding transcendental theory\Fn{Conversely, we will later easily pass back from the algebraic theory of our group to the transcendental theory.}.

Subject to the reservation just made about replacing \(\mathbf{S}\), we use for the time being as generators of the Valentiner group the substitutions of periods 3, 2 and 5.
\[\EqKey{en-eq-659-9}U=\begin{pmatrix} 0, & 1, & 0 \\ 0, & 0, & 1 \\ 1, & 0, & 0 \end{pmatrix},\quad V=\begin{pmatrix} -1, & 0, & 0 \\ 0, & 0, & 1 \\ 0, & 1, & 0 \end{pmatrix},\quad \mathbf{S}.\tag{9}\]
The first two substitutions generate the distinguished octahedral \(\mathfrak{G}_{24}\). Since this group \(\mathfrak{G}_{24}\) is a maximal proper divisor of the Valentiner group, adjoining \(\mathbf{S}\) generates the whole group.

The distinguished icosahedral group \(\mathfrak{G}_{60}\) had as an absolute invariant the quadratic form \((z_1z_3+z_2^2)\), which up to a constant factor becomes in octahedral coordinates \(x_1\), \(x_2\), \(x_3\) the quadratic form
\[\EqKey{en-eq-660-10}x_1^2+\varrho^2x_2^2+\varrho x_3^2\tag{10}\]
(by substitution \Go{en-eq-656-5}{(5)}). Corresponding to the six conjugate icosahedral groups \(\mathfrak{G}_{60}\), we have six conjugate forms of this kind. We multiply them by 2, call them the ``icosahedral forms'' of one of the two systems, and denote them by \(\overline{\varphi}(x_1, x_2, x_3)\) or briefly by \(\overline{\varphi}\) without the arguments\Fn{We reserve the notation \(\varphi\) also for the icosahedral forms of the other system, whose construction in the \(x\) will be much easier to see.}. To calculate the forms \(\overline{\varphi}\) we simply apply the generating substitutions \Go{en-eq-659-9}{(9)} repeatedly to form \Go{en-eq-660-10}{(10)} multiplied by 2. We get the result: \emph{The six conjugate icosahedral forms of one of the two systems are}
\[\EqKey{en-eq-660-11}\left\{\begin{aligned} \overline{\varphi}_1&=2(x_1^2+\varrho^2x_2^2+\varrho x_3^2), \\ \overline{\varphi}_2&=2(x_1^2+\varrho x_2^2+\varrho^2x_3^2), \\ \overline{\varphi}_3&=-\frac{1}{2}\eta(x_1^2+x_2^2+x_3^2)+(2-\eta)(+x_2x_3+x_3x_1-x_1x_2), \\ \overline{\varphi}_4&=-\frac{1}{2}\eta(x_1^2+x_2^2+x_3^2)+(2-\eta)(+x_2x_3-x_3x_1+x_1x_2), \\ \overline{\varphi}_5&=-\frac{1}{2}\eta(x_1^2+x_2^2+x_3^2)-(2-\eta)(+x_2x_3+x_3x_1+x_1x_2), \\ \overline{\varphi}_6&=-\frac{1}{2}\eta(x_1^2+x_2^2+x_3^2)+(2-\eta)(-x_2x_3+x_3x_1+x_1x_2), \end{aligned}\right.\tag{11}\]
\emph{where \(\eta\) is the quadratic irrationality \Go{en-eq-639-4}{(4)}} on \Go{en-f-FR2-258}{p. 258}\emph{.}

Now let us determine explicitly the effect of the three generating substitutions \Go{en-eq-659-9}{(9)} on these forms. We find
\[\overline{\varphi}_1'=\varrho\overline{\varphi}_1,\quad \overline{\varphi}_2'=\varrho^2\overline{\varphi}_2,\quad \overline{\varphi}_3'=\overline{\varphi}_6,\quad \overline{\varphi}_4'=\overline{\varphi}_3,\quad \overline{\varphi}_5'=\overline{\varphi}_5,\quad \overline{\varphi}_6'=\overline{\varphi}_4\tag{\(U\)}\]
\[\overline{\varphi}_1'=\overline{\varphi}_2,\quad \overline{\varphi}_2'=\overline{\varphi}_1,\quad \overline{\varphi}_3'=\overline{\varphi}_3,\quad \overline{\varphi}_4'=\overline{\varphi}_4,\quad \overline{\varphi}_5'=\overline{\varphi}_6,\quad \overline{\varphi}_6'=\overline{\varphi}_5\tag{\(V\)}\]
\[\overline{\varphi}_1'=\overline{\varphi}_1,\quad \overline{\varphi}_2'=\varrho^2\overline{\varphi}_3,\quad \overline{\varphi}_3'=\varrho\overline{\varphi}_4,\quad \overline{\varphi}_4'=\overline{\varphi}_5,\quad \overline{\varphi}_5'=\varrho^2\overline{\varphi}_6,\quad \overline{\varphi}_6'=\varrho\overline{\varphi}_2.\tag{\(\mathbf{S}\)}\]
\NFolio{FR2}{267}Consider first only the ``collineations'' and set the six forms \Go{en-eq-660-11}{(11)} equal to zero to represent \emph{the six conjugate icosahedral conics} of one system. We speak briefly of a conic \(\overline{\varphi}\). Under the generating collineations \Go{en-eq-659-9}{(9)} the six conics \(\overline{\varphi}\) undergo the following three \emph{even} permutations.
\[\left\{\begin{gathered} U=(\overline{\varphi}_3, \overline{\varphi}_6, \overline{\varphi}_4),\quad V=(\overline{\varphi}_1, \overline{\varphi}_2)\cdot(\overline{\varphi}_5, \overline{\varphi}_6), \\ \mathbf{S}=(\overline{\varphi}_2, \overline{\varphi}_3, \overline{\varphi}_4, \overline{\varphi}_5, \overline{\varphi}_6). \end{gathered}\right.\tag{12}\]
The group generated by these permutations is primitive, since by permutation \(\mathbf{S}\) the conic \(\overline{\varphi}_1\) can belong to a block of imprimitivity with neither one nor two other conics. The group is transitive, since \(\overline{\varphi}_1\) is connected with all the other \(\overline{\varphi}\) already by \(V\) and \(\mathbf{S}\). Since the group contains the three-cycle \(U\), by the second theorem in \GoV{I}{en-f-FR1-347}{I, 347} it contains the alternating group \(\mathfrak{G}_{360}\) of degree six as a divisor, and since all three permutations are even, \emph{it is identical with the alternating group \(\mathfrak{G}_{360}\) of degree six.}

Suppose now that the group generated by the three collineations \Go{en-eq-659-9}{(9)} contains \(\nu\) collineations that carry each individual one of the six conics \(\overline{\varphi}\) into itself. The \(\nu\) collineations then permute in particular the four intersections
\[(1, 1, 1),\quad (1, -1, -1),\quad (-1, 1, -1),\quad (-1, -1, 1)\]
of the first two conics \(\overline{\varphi}_1\), \(\overline{\varphi}_2\). We readily show by calculation or geometrically that all the collineations permuting these four points form our distinguished octahedral \(\mathfrak{G}_{24}\). Of these, \emph{only} the identity collineation carries all the conics \(\overline{\varphi}\) into themselves. This gives the theorem. \emph{The collineations \Go{en-eq-659-9}{(9)} generate a collineation group \(\mathfrak{G}_{360}\) of order 360 isomorphic to the alternating permutation group of degree six.} Thus the existence of the Valentiner group is established independently of the argument from the theory of functions on \Go{en-f-FR2-259}{p. 259} ff.

All three substitutions \Go{en-eq-659-9}{(9)} are unimodular. The group of ternary unimodular substitutions that they generate has as similarity substitutions (cf. \Go{en-f-FR2-2}{p. 2}) either only the identity substitution or the three substitutions
\[\EqKey{en-eq-663-13}x_1'=\varrho^{\nu}x_1,\quad x_2'=\varrho^{\nu}x_2,\quad x_3'=\varrho^{\nu}x_3,\quad \nu=0, 1, 2.\tag{13}\]
Now a simple calculation gives
\[\EqKey{en-eq-663-14}\mathbf{S}^3\cdot(U\cdot V\cdot U)^2\cdot\mathbf{S}\cdot U^2=\begin{pmatrix} \varrho, & 0, & 0 \\ 0, & \varrho, & 0 \\ 0, & 0, & \varrho \end{pmatrix}.\tag{14}\]
This yields the theorem: \emph{The Valentiner group, as the group of ternary unimodular substitutions generated by the substitutions \Go{en-eq-659-9}{(9)},} \NFolio{FR2}{268}\emph{is a group \(\mathfrak{G}_{1080}\) of order 1080. The three similarity substitutions \Go{en-eq-663-13}{(13)} form in it a normal divisor \(\mathfrak{G}_{3}\) whose complementary group is the collineation group \(\mathfrak{G}_{360}\).}

We still have to examine whether \(\mathfrak{G}_{1080}\) contains a divisor isomorphic to the collineation group \(\mathfrak{G}_{360}\). Denote the three similarity substitutions \Go{en-eq-663-13}{(13)} briefly by the symbols 1, \(\varrho\), \(\varrho^2\). Then \(\mathfrak{G}_{1080}\) consists of 360 triples of similar substitutions \(W\), \(\varrho\cdot W\), \(\varrho^2\cdot W\). In particular there are altogether 144 such triples of substitutions of periods 5 and 15, giving 144 substitutions of period 5 and \(2\cdot 144\) of period 15. The first 144 substitutions, being the only ones of period 5, would all have to occur in the divisor \(\mathfrak{G}_{360}\). A similar argument shows that the substitution \(V\) of period 2 and the substitution \(U\cdot V\) of period 4 occur in the divisor. Hence \(U\) also occurs in \(\mathfrak{G}_{360}\). But by \Go{en-eq-663-14}{(14)} the three substitutions \(U\), \(V\) and \(\mathbf{S}\) generate the substitution \(\varrho\) and thus already the whole group \(\mathfrak{G}_{1080}\). We therefore have the theorem: \emph{There is no divisor in the ternary unimodular Valentiner group \(\mathfrak{G}_{1080}\) isomorphic to the collineation group \(\mathfrak{G}_{360}\).}

\Head{\SecKey{2.3-s9}\HeadMark{2.3-h665}{§ 9. Invariant of the Sixth Degree. Extension of G\_(360)}§ 9. Invariant of the Sixth Degree. Extension of \(\mathfrak{G}_{360}\).}
The Riemann surface \(\mathbf{F}_{360}\) introduced on \Go{en-f-FR2-259}{p. 259} is mapped by the three homogeneous quantities \(x_1\), \(x_2\), \(x_3\) existing on it onto an irreducible plane curve of the sixth degree, which we represent by the equation
\[\EqKey{en-eq-666-1}F(x_1, x_2, x_3)=0.\tag{1}\]
The form of the sixth degree on the left is then either relatively or absolutely invariant under the substitutions of the Valentiner group. There can be only \emph{one} such invariant of the sixth degree. For if there were a second, setting it equal to 0 would give a curve of the sixth degree that would meet the irreducible curve \Go{en-eq-666-1}{(1)} in 36 points equivalent only to one another with respect to \(\mathfrak{G}_{360}\). Now on \(\mathbf{F}_{360}\) the points are in general equivalent in sets of 360. This number drops only at the branch points, and no system of 36 branch points occurs (cf. \Go{en-f-FR2-259}{p. 259}).

Now by formulas \Go{en-eq-660-11}{(11)} ff. on \Go{en-f-FR2-266}{p. 266} the third power sum of the forms \(\overline{\varphi}\) is an absolute invariant of the Valentiner group. It does not vanish identically, since in its expression in the \(x\) the term in \(x_1^6\) has a nonzero coefficient. Thus that power sum gives the invariant form \(F(x_1, x_2, x_3)\) we seek. As an absolute invariant of the distinguished octahedral \(\mathfrak{G}_{24}\), \(F\) is a symmetric function of \(x_1^2\), \(x_2^2\), \(x_3^2\). Include a constant factor \NFolio{FR2}{269}so that the nonvanishing coefficient of the term in \(x_1^6\) is 1, and we have the form
\[\begin{aligned} F&=x_1^6+x_2^6+x_3^6+a(x_1^4x_2^2+x_1^4x_3^2+x_2^4x_1^2+x_2^4x_3^2+x_3^4x_1^2+x_3^4x_2^2) \\ &\quad +bx_1^2x_2^2x_3^2, \end{aligned}\]
which we can put more simply as
\[\EqKey{en-eq-667-2}\begin{aligned} F&=(1-a)(x_1^6+x_2^6+x_3^6)+a(x_1^4+x_2^4+x_3^4)(x_1^2+x_2^2+x_3^2) \\ &\quad +bx_1^2x_2^2x_3^2 \end{aligned}.\tag{2}\]
To determine \(a\) and \(b\) (instead of actually calculating the third power sum of the \(\overline{\varphi}\)), first substitute the two coordinate triples equivalent under \(\mathbf{S}\),
\[(0, -2\varrho^2, 0),\quad \left(-1, \frac{1-\sqrt{5}}{2}\varrho^2, \frac{1+\sqrt{5}}{2}\varrho\right)\]
in \Go{en-eq-667-2}{(2)} and equate the two resulting values of \(F\), and then do the same with the two triples
\[(\varrho^2, \varrho, 1),\quad \left(\frac{1+\sqrt{5}}{2}\varrho^2, \frac{-1+\sqrt{5}}{2}\varrho, 0\right).\]
This gives the two equations for \(a\) and \(b\)
\[\begin{gathered} 2^6=19(1-a)+a\frac{25+i\sqrt{15}}{2}+b, \\ 3(1-a)+b=18(1-a)+\frac{33+i\sqrt{15}}{2}a, \end{gathered}\]
which, when solved, give the values
\[a=-\frac{3}{4}(5+i\sqrt{15})=\frac{3}{2}(\eta-3),\quad b=3(5-i\sqrt{15})=6(\eta+2).\]
\emph{In octahedral coordinates the invariant form \(F(x_1, x_2, x_3)\) of the sixth degree of the Valentiner group takes the form}
\[\EqKey{en-eq-667-3}\begin{aligned} F&=x_1^6+x_2^6+x_3^6+\frac{3}{2}(\eta-3)(x_1^4x_2^2+x_1^4x_3^2+x_2^4x_1^2+x_2^4x_3^2 \\ &\quad +x_3^4x_1^2+x_3^4x_2^2)+6(\eta+2)x_1^2x_2^2x_3^2; \end{aligned}\tag{3}\]
\emph{it is an absolute invariant of the group.}

The result just found admits a remarkable confirmation which is important for what follows. The group of substitutions of \(\zeta\) introduced on \Go{en-f-FR2-241}{p. 241} ff. can be extended by reflection in the imaginary \(\zeta\)-axis to a group \(\overline{\mathfrak{G}}\) in which the principal congruence group of level three is a divisor of index \(2\cdot 360\). The group \(\mathfrak{G}_{360}\) of transformations of the curve \(F=0\) of the sixth degree into itself can correspondingly be extended to a group \(\overline{\mathfrak{G}}_{2\cdot 360}\) by adding 360 linear substitutions of \(x_1\), \(x_2\), \(x_3\) in the form
\[x_k'=\alpha_{k1}\overline{x}_1+\alpha_{k2}\overline{x}_2+\alpha_{k3}\overline{x}_3,\quad k=1, 2, 3\]
\NFolio{FR2}{270}where \(\overline{x}_l\) denotes the complex conjugate of \(x_l\). First we will find a suitable ``reflection'' among the new substitutions. The following argument serves that purpose.

The normalizer of the substitution \(\mathbf{T}\) given in \Go{en-eq-656-6}{(6)} on \Go{en-f-FR2-264}{p. 264} is a dihedral group \(\mathfrak{G}_{8}\) that contains two four-groups \(\mathfrak{G}_{4}\) with common substitutions 1 and \(\mathbf{T}\). They are still not conjugate within \(\mathfrak{G}_{360}\), but are conjugate within \(\overline{\mathfrak{G}}_{2\cdot 360}\). One group \(\mathfrak{G}_{4}\) also contains \(\mathbf{U}\) and \(\mathbf{T}\cdot\mathbf{U}\) with the axes of perspectivity \(x_2=0\), \(x_3=0\). The other four-group contains, besides 1 and \(\mathbf{T}\), the substitutions
\[\begin{pmatrix} -1, & 0, & 0 \\ 0, & 0, & 1 \\ 0, & 1, & 0 \end{pmatrix},\quad \begin{pmatrix} -1, & 0, & 0 \\ 0, & 0, & -1 \\ 0, & -1, & 0 \end{pmatrix}\]
with the axes of perspectivity \(x_2+x_3=0\), \(x_2-x_3=0\). Thus the reflection we are to construct interchanges these two pairs of axes and carries the axis \(x_1=0\) of \(\mathbf{T}\) into itself. If we also note that the reflection must interchange the two poles \((0, 1, \pm i)\) of the cyclic group \(\mathfrak{G}_{4}\) contained in the dihedral \(\mathfrak{G}_{8}\) above, we get the following form for the reflection.
\[\sqrt{2}x_1'=\alpha\overline{x}_1,\quad \sqrt{2}x_2'=\overline{x}_2+\overline{x}_3,\quad \sqrt{2}x_3'=\overline{x}_2-\overline{x}_3\]
Here \(\alpha\) must be a complex number\Fn{If \(\alpha\) were real, the whole Valentiner group would be real.} of absolute value \(\sqrt{2}\). Thus it must be possible to choose \(\alpha\) so that the form \(F(x_1', x_2', x_3')\) in the \(x'\), after substituting the preceding expressions for \(x_1'\), \(x_2'\), \(x_3'\), goes over, perhaps up to a constant factor, into
\[\begin{gathered} \overline{x}_1^6+\overline{x}_2^6+\overline{x}_3^6+\frac{3}{2}(\overline{\eta}-3)(\overline{x}_1^4\overline{x}_2^2+\overline{x}_1^4\overline{x}_3^2+\overline{x}_2^4\overline{x}_1^2+\cdots) \\ +6(\overline{\eta}+2)\overline{x}_1^2\overline{x}_2^2\overline{x}_3^2 \end{gathered}\]
where \(\overline{\eta}\) denotes the complex conjugate of \(\eta\). The calculation shows \emph{that this does indeed hold if we choose for \(\alpha\) the conjugate \(\overline{\theta}\) of the following algebraic integer of degree four,}
\[\theta=\frac{\sqrt{5}-i\sqrt{3}}{2}\tag{4}\]
\emph{whose square is our irrationality \(\eta\).} Thus we arrive at the following result: \emph{We can extend the Valentiner group \(\mathfrak{G}_{360}\) to the group \(\overline{\mathfrak{G}}_{2\cdot 360}\) by adjoining the substitution of period 2}
\[\EqKey{en-eq-669-5}\sqrt{2}x_1'=\overline{\theta}\overline{x}_1,\quad \sqrt{2}x_2'=\overline{x}_2+\overline{x}_3,\quad \sqrt{2}x_3'=\overline{x}_2-\overline{x}_3\tag{5}\]
\NFolio{FR2}{271}\emph{which we can also write in the form}
\[\sqrt{2}\overline{x}_1=\theta x_1',\quad \sqrt{2}\overline{x}_2=x_2'+x_3',\quad \sqrt{2}\overline{x}_3=x_2'-x_3'.\tag{6}\]

As a first use of this result, we can replace the generator \(\mathbf{S}\) of the Valentiner group used so far by one more convenient for calculations. The two substitutions \(U\) and \(V\) in \Go{en-eq-659-9}{(9)} on \Go{en-f-FR2-266}{p. 266} generate the distinguished group \(\mathfrak{G}_{24}\). Adjoining any third substitution of \(\mathfrak{G}_{3\cdot 360}\) not contained in this \(\mathfrak{G}_{24}\) suffices to generate the group. First transform the substitution
\[x_1'=x_2,\quad x_2'=x_1,\quad x_3'=-x_3\]
by the reflection \Go{en-eq-669-5}{(5)} to get
\[2x_1'=\overline{\theta}(x_2+x_3),\quad 2x_2'=\theta x_1-x_2+x_3,\quad 2x_3'=\theta x_1+x_2-x_3.\]
Transforming further by \(U\) gives the third of the following substitutions,
\[\EqKey{en-eq-670-7}U=\begin{pmatrix} 0, & 1, & 0 \\ 0, & 0, & 1 \\ 1, & 0, & 0 \end{pmatrix},\quad V=\begin{pmatrix} -1, & 0, & 0 \\ 0, & 0, & 1 \\ 0, & 1, & 0 \end{pmatrix},\quad W=\begin{pmatrix} -\frac{1}{2}, & \frac{1}{2}\theta, & \frac{1}{2} \\[7pt] \frac{1}{2}\overline{\theta}, & 0, & \frac{1}{2}\overline{\theta} \\[7pt] \frac{1}{2}, & \frac{1}{2}\theta, & -\frac{1}{2} \end{pmatrix}\tag{7}\]
which is unimodular and has period 2. \emph{The Valentiner group \(\mathfrak{G}_{3\cdot 360}\) is generated by the three unimodular substitutions \(U\), \(V\), \(W\) of periods 3, 2 and 2, so that adjoining the one biquadratic irrationality \(\theta\) to the rational field suffices to represent the group.} Once \(\theta\) is given, both cube roots of unity \(\varrho\) and \(\varrho^2\) as well as \(\sqrt{5}\) are of course known rationally, as the equations
\[\theta\cdot\overline{\theta}=2,\quad \theta-\overline{\theta}=-i\sqrt{3},\quad \theta+\overline{\theta}=\sqrt{5}\tag{8}\]
show\Fn{Comparison with the developments on \Go{en-f-FR2-192}{p. 192} leads to the remarkable theorem that the substitutions \Go{en-eq-670-7}{(7)} generate Klein's group \(\mathfrak{G}_{168}\) or the Valentiner group \(\mathfrak{G}_{1080}\) according as \(\theta\) denotes the quadratic irrationality \(\frac{-1+i\sqrt{7}}{2}\) or the biquadratic irrationality \(\frac{\sqrt{5}-i\sqrt{3}}{2}\). Note only that composing the substitution \(x_1'=x_2\), \(x_2'=-x_1\), \(x_3'=x_3\) contained in \(\mathfrak{G}_{168}\) with the substitution \(S^5\) given in \Go{en-eq-488-15}{(15)} on \Go{en-f-FR2-192}{p. 192}, using unimodular notation, gives exactly our present substitution \(W\), with \(\theta\) having the meaning given in \Go{en-eq-487-10}{(10)} on \Go{en-f-FR2-191}{p. 191}.}.

\Head{\SecKey{2.3-s10}\HeadMark{2.3-h671}{§ 10. Two Systems of Six Icosahedral Forms Each}§ 10. Two Systems of Six Icosahedral Forms Each.}
We found that the six conjugate quadratic icosahedral forms \Go{en-eq-660-11}{(11)} on \Go{en-f-FR2-266}{p. 266} correspond to one system of six icosahedral divisors \(\mathfrak{G}_{60}\) of the Valentiner group. It is easy to see how they behave under the generating substitution \(W\). We record all the results at once. \NFolio{FR2}{272}The forms \(\overline{\varphi}\) behave as follows under the three generating substitutions \(U\), \(V\), \(W\):
\[\overline{\varphi}_1'=\varrho\overline{\varphi}_1,\quad \overline{\varphi}_2'=\varrho^2\overline{\varphi}_2,\quad \overline{\varphi}_3'=\overline{\varphi}_6,\quad \overline{\varphi}_4'=\overline{\varphi}_3,\quad \overline{\varphi}_5'=\overline{\varphi}_5,\quad \overline{\varphi}_6'=\overline{\varphi}_4\tag{\(U\)}\]
\[\overline{\varphi}_1'=\overline{\varphi}_2,\quad \overline{\varphi}_2'=\overline{\varphi}_1,\quad \overline{\varphi}_3'=\overline{\varphi}_3,\quad \overline{\varphi}_4'=\overline{\varphi}_4,\quad \overline{\varphi}_5'=\overline{\varphi}_6,\quad \overline{\varphi}_6'=\overline{\varphi}_5\tag{\(V\)}\]
\[\overline{\varphi}_1'=\varrho^2\overline{\varphi}_3,\quad \overline{\varphi}_2'=\varrho\overline{\varphi}_6,\quad \overline{\varphi}_3'=\varrho\overline{\varphi}_1,\quad \overline{\varphi}_4'=\overline{\varphi}_4,\quad \overline{\varphi}_5'=\overline{\varphi}_5,\quad \overline{\varphi}_6'=\varrho^2\overline{\varphi}_2.\tag{\(W\)}\]

Applying substitution \Go{en-eq-669-5}{(5)} of \Go{en-2.3-s9}{§ 9} to the form \(\overline{\varphi}_1\) gives a first form \(\varphi_1\) of the second system of conjugate icosahedral forms. The simplest way to get the other five forms from it is to apply suitable substitutions from the distinguished octahedral \(\mathfrak{G}_{24}\). \emph{The second system of six conjugate icosahedral forms is:}
\[\EqKey{en-eq-673-1}\left\{\begin{aligned} \varphi_1&=\eta x_1^2-x_2^2-x_3^2+2i\sqrt{3}x_2x_3, \\ \varphi_2&=\eta x_1^2-x_2^2-x_3^2-2i\sqrt{3}x_2x_3, \\ \varphi_3&=-x_1^2+\eta x_2^2-x_3^2+2i\sqrt{3}x_3x_1, \\ \varphi_4&=-x_1^2+\eta x_2^2-x_3^2-2i\sqrt{3}x_3x_1, \\ \varphi_5&=-x_1^2-x_2^2+\eta x_3^2+2i\sqrt{3}x_1x_2, \\ \varphi_6&=-x_1^2-x_2^2+\eta x_3^2-2i\sqrt{3}x_1x_2. \end{aligned}\right.\tag{1}\]

The six forms in each of the two systems are \emph{linearly independent}, since in either case it is easy to express the six quadratic monomials in \(x_1\), \(x_2\), \(x_3\) linearly in the forms of the system. The forms of each system must therefore also be expressible linearly in those of the other, as we can check at once. \emph{The icosahedral forms \(\varphi\) are expressed in terms of the six forms \(\overline{\varphi}\) of the other system as follows:}
\[\EqKey{en-eq-674-2}\left\{\begin{aligned} (2-\eta)\varphi_1&=(\overline{\varphi}_1+\overline{\varphi}_2)+\varrho(\overline{\varphi}_3+\overline{\varphi}_4)+\varrho^2(\overline{\varphi}_5+\overline{\varphi}_6), \\ (2-\eta)\varphi_2&=(\overline{\varphi}_1+\overline{\varphi}_2)+\varrho^2(\overline{\varphi}_3+\overline{\varphi}_4)+\varrho(\overline{\varphi}_5+\overline{\varphi}_6), \\ (2-\eta)\varphi_3&=\varrho(\overline{\varphi}_1+\overline{\varphi}_3+\overline{\varphi}_6)+\varrho^2(\overline{\varphi}_2+\overline{\varphi}_4+\overline{\varphi}_5), \\ (2-\eta)\varphi_4&=\varrho(\overline{\varphi}_1+\overline{\varphi}_4+\overline{\varphi}_5)+\varrho^2(\overline{\varphi}_2+\overline{\varphi}_3+\overline{\varphi}_6), \\ (2-\eta)\varphi_5&=\varrho^2(\overline{\varphi}_1+\overline{\varphi}_3+\overline{\varphi}_5)+\varrho(\overline{\varphi}_2+\overline{\varphi}_4+\overline{\varphi}_6), \\ (2-\eta)\varphi_6&=\varrho^2(\overline{\varphi}_1+\overline{\varphi}_4+\overline{\varphi}_6)+\varrho(\overline{\varphi}_2+\overline{\varphi}_3+\overline{\varphi}_5), \end{aligned}\right.\tag{2}\]
\emph{These six equations can be inverted to give the following six expressions for \(\overline{\varphi}\) in terms of the forms \(\varphi\):}
\[\left\{\begin{aligned} (2-\overline{\eta})\overline{\varphi}_1&=(\varphi_1+\varphi_2)+\varrho^2(\varphi_3+\varphi_4)+\varrho(\varphi_5+\varphi_6), \\ (2-\overline{\eta})\overline{\varphi}_2&=(\varphi_1+\varphi_2)+\varrho(\varphi_3+\varphi_4)+\varrho^2(\varphi_5+\varphi_6), \\ (2-\overline{\eta})\overline{\varphi}_3&=\varrho^2(\varphi_1+\varphi_3+\varphi_6)+\varrho(\varphi_2+\varphi_4+\varphi_5), \\ (2-\overline{\eta})\overline{\varphi}_4&=\varrho^2(\varphi_1+\varphi_4+\varphi_5)+\varrho(\varphi_2+\varphi_3+\varphi_6), \\ (2-\overline{\eta})\overline{\varphi}_5&=\varrho(\varphi_1+\varphi_3+\varphi_5)+\varrho^2(\varphi_2+\varphi_4+\varphi_6), \\ (2-\overline{\eta})\overline{\varphi}_6&=\varrho(\varphi_1+\varphi_4+\varphi_6)+\varrho^2(\varphi_2+\varphi_3+\varphi_5). \end{aligned}\right.\tag{3}\]

\NFolio{FR2}{273}The advantage of the system of forms \(\varphi\) is that their structure is clearer in \(x_1\), \(x_2\), \(x_3\). We can determine their behavior under the generating substitutions \(U\), \(V\), \(W\) either directly from \Go{en-eq-673-1}{(1)} or by reading it off from the behavior of \(\overline{\varphi}\) using equations \Go{en-eq-674-2}{(2)}. Both ways lead to the following result:
\[\varphi_1'=\varphi_3,\quad \varphi_2'=\varphi_4,\quad \varphi_3'=\varphi_5,\quad \varphi_4'=\varphi_6,\quad \varphi_5'=\varphi_1,\quad \varphi_6'=\varphi_2\tag{\(U\)}\]
\[\varphi_1'=\varphi_1,\quad \varphi_2'=\varphi_2,\quad \varphi_3'=\varphi_6,\quad \varphi_4'=\varphi_5,\quad \varphi_5'=\varphi_4,\quad \varphi_6'=\varphi_3\tag{\(V\)}\]
\[\varphi_1'=\varphi_5,\quad \varphi_2'=\varphi_2,\quad \varphi_3'=\varrho\varphi_4,\quad \varphi_4'=\varrho^2\varphi_3,\quad \varphi_5'=\varphi_1,\quad \varphi_6'=\varphi_6.\tag{\(W\)}\]

A few simple geometric consequences may follow here\Fn{For further details see the original papers. F. \Sp{Gerbaldi} (Palermo) has studied the Valentiner group in greatest detail. Cf. his paper ``Sul gruppo semplice di 360 collineazioni piane,''\Qm{31} which appeared in several installments in vols. 12 ff. of the Rendiconti del circ. mathem. di Palermo. A. \Sp{Wiman} (Lund) had already studied the Valentiner group with the greatest success from the standpoint of invariant theory in the paper ``Über eine einfache Gruppe von 360 ebenen Kollineationen,''\Qm{32} Math. Ann., vol. 47.}\Qt{31}{``On the simple group of 360 plane collineations''}\Qt{32}{``On a simple group of 360 plane collineations''}. Setting the forms \(\varphi\) equal to zero gives us \emph{two systems of six conjugate icosahedral conics each}, any one of which can be regarded as a representation of the icosahedron in the sense of \Go{en-f-FR2-164}{p. 164}. The two systems of 20 conjugate cyclic \(\mathfrak{G}_{3}\) each are distributed among the icosahedral \(\mathfrak{G}_{60}\) so that each group \(\mathfrak{G}_{3}\) is always contained in three groups \(\mathfrak{G}_{60}\). \emph{If we take the six icosahedral \(\mathfrak{G}_{60}\) of either system three at a time in the 20 possible ways, the intersections of the three \(\mathfrak{G}_{60}\) in each triple are the 20 conjugate \(\mathfrak{G}_{3}\) of one system.} For the corresponding conics we have the following theorem: \emph{Two of the three sides of the triangle of poles of the \(\mathfrak{G}_{3}\) are tangents to each conic, and the third side is the corresponding chord of contact.} Calculation confirms this at once. For example, take the three conics given by \(\overline{\varphi}_1=0\), \(\overline{\varphi}_2=0\), \(\overline{\varphi}_5=0\). They correspond to the group \(\mathfrak{G}_{3}\) generated by \(U\), with the three poles \((1, 1, 1)\), \((1, \varrho, \varrho^2)\), \((1, \varrho^2, \varrho)\). We record one more theorem: \emph{The \(2\cdot 60\) poles of the \(\mathfrak{G}_{3}\) form two systems of 60 points each, equivalent only among themselves. These points, incidentally, do not lie on the curve of the sixth degree \(F(x_1, x_2, x_3)=0\).}

If we pair an icosahedral \(\mathfrak{G}_{60}\) from one system with one from the other, which can be done in 36 ways, the intersection of the paired \(\mathfrak{G}_{60}\) is a dihedral \(\mathfrak{G}_{10}\). There are indeed 36 conjugate groups of this kind. Two of the three poles of the corresponding \(\mathfrak{G}_{5}\) lie on each conic. The third is the pole of the chord joining them with respect to the conic. It follows that \emph{each conic of one system is in double contact with each conic of the other. The two points of contact give two poles of the \(\mathfrak{G}_{5}\), and the third is the intersection of the two common tangents.} We can also put it this way. Each icosahedral conic is touched by the six conics of \NFolio{FR2}{274}the other system at twelve points corresponding to the vertices of the icosahedron. Since there is only \emph{one} system of 12 points on the conic that are equivalent only among themselves under the \(\mathfrak{G}_{60}\), these must be the twelve points cut out by the invariant curve of the sixth degree. On this curve we thus get the 72 equivalent points corresponding to the five-sheeted branch points of \(\mathbf{F}_{360}\). We have also proved the following theorem: \emph{The \(3\cdot 36\) poles of the cyclic \(\mathfrak{G}_{5}\) fall into two systems of 72 and 36 points, each equivalent only among themselves, and only the former lie on the curve of the sixth degree.}

Calculation readily confirms this. The poles of the substitution \(\mathbf{S}\) of period 5 are the vertices of the icosahedral coordinate triangle. By \Go{en-eq-656-4}{(4)} on \Go{en-f-FR2-264}{p. 264} they therefore have the octahedral coordinates
\[\EqKey{en-eq-678-4}(-\varrho(\varepsilon^2-\varepsilon^3), \pm\sqrt{5}, \varrho^2(\varepsilon-\varepsilon^4)),\quad (\varrho(\varepsilon-\varepsilon^4), 0, \varrho^2(\varepsilon^2-\varepsilon^3))\tag{4}\]
and by \Go{en-eq-656-5}{(5)} on \Go{en-f-FR2-264}{p. 264} the line joining the first two points \Go{en-eq-678-4}{(4)} has the equation
\[\EqKey{en-eq-678-5}\varrho^2(\varepsilon-\varepsilon^4)x_1+\varrho(\varepsilon^2-\varepsilon^3)x_3=0.\tag{5}\]
It is indeed the common polar of the third point \Go{en-eq-678-4}{(4)} with respect to the two conics given by
\[\EqKey{en-eq-678-6}\left\{\begin{aligned} &\varrho x_1^2+x_2^2+\varrho^2x_3^2=0, \\ &-x_1^2+\eta x_2^2-x_3^2+2i\sqrt{3}x_3x_1=0 \end{aligned}\right.\tag{6}\]
that correspond to the forms \(\overline{\varphi}_1\) and \(\varphi_3\). The first two points \Go{en-eq-678-4}{(4)} satisfy both equations \Go{en-eq-678-6}{(6)} and also the equation \(F(x_1, x_2, x_3)=0\). The square of the linear form on the left of \Go{en-eq-678-5}{(5)} is expressed in terms of the two quadratic icosahedral forms \(\overline{\varphi}_1\) and \(\varphi_3\) as follows:
\[i\sqrt{3}(\varrho^2(\varepsilon-\varepsilon^4)x_1+\varrho(\varepsilon^2-\varepsilon^3)x_3)^2=\frac{\sqrt{5}}{2}\varrho\eta\overline{\varphi}_1-\sqrt{5}\varphi_3.\tag{7}\]

For the theory of the general equation of the sixth degree, the 36 points equivalent to \((\varrho(\varepsilon-\varepsilon^4), 0, \varrho^2(\varepsilon^2-\varepsilon^3))\) and the 36 lines equivalent to line \Go{en-eq-678-5}{(5)} have a fundamental importance. \emph{They give us the smallest number of ``linear'' figures that are equivalent only among themselves under the \(\mathfrak{G}_{360}\).} For now we need only pursue this for the 36 lines, since we can later deduce the behavior of the 36 points from that of the lines by the principle of duality. First of all, we must work with linear forms in place of lines. Under the substitutions of the Valentiner group, of course, these are permuted only up to multiplication by sixth roots of unity. Multiplying the left side of \Go{en-eq-678-5}{(5)} by a suitable constant factor gives the linear form \(-\overline{\theta}x_1-(\theta-1)x_3\), which thus corresponds to the pair of forms \(\overline{\varphi}_1\), \(\varphi_3\). \emph{The following table gives the 36 conjugate linear forms along with their corresponding pairs of forms \(\overline{\varphi}\), \(\varphi\):} \NFolio{FR2}{275}\[\begin{aligned} &(\overline{\varphi}_2, \varphi_1), && g_1=\overline{\theta}x_2+(\theta-1)x_3, && (\overline{\varphi}_2, \varphi_2), && g_7=\overline{\theta}x_2-(\theta-1)x_3, \\ &(\overline{\varphi}_2, \varphi_3), && g_2=(\theta-1)x_1+\overline{\theta}x_3, && (\overline{\varphi}_2, \varphi_4), && g_8=-(\theta-1)x_1+\overline{\theta}x_3, \\ &(\overline{\varphi}_2, \varphi_5), && g_3=\overline{\theta}x_1+(\theta-1)x_2, && (\overline{\varphi}_2, \varphi_6), && g_9=\overline{\theta}x_1-(\theta-1)x_2, \\ &(\overline{\varphi}_1, \varphi_2), && g_4=(\theta-1)x_2-\overline{\theta}x_3, && (\overline{\varphi}_1, \varphi_1), && g_{10}=-(\theta-1)x_2-\overline{\theta}x_3, \\ &(\overline{\varphi}_1, \varphi_4), && g_5=-\overline{\theta}x_1+(\theta-1)x_3, && (\overline{\varphi}_1, \varphi_3), && g_{11}=-\overline{\theta}x_1-(\theta-1)x_3, \\ &(\overline{\varphi}_1, \varphi_6), && g_6=(\theta-1)x_1-\overline{\theta}x_2, && (\overline{\varphi}_1, \varphi_5), && g_{12}=-(\theta-1)x_1-\overline{\theta}x_2, \end{aligned}\]
\[\begin{aligned} &(\overline{\varphi}_6, \varphi_1), && g_{13}=(1-\overline{\theta})x_1+x_2+x_3, && (\overline{\varphi}_5, \varphi_1), && g_{19}=(1-\overline{\theta})x_1-x_2-x_3, \\ &(\overline{\varphi}_4, \varphi_3), && g_{14}=x_1+(1-\overline{\theta})x_2+x_3, && (\overline{\varphi}_5, \varphi_3), && g_{20}=-x_1+(1-\overline{\theta})x_2-x_3, \\ &(\overline{\varphi}_3, \varphi_5), && g_{15}=x_1+x_2+(1-\overline{\theta})x_3, && (\overline{\varphi}_5, \varphi_5), && g_{21}=-x_1-x_2+(1-\overline{\theta})x_3, \\ &(\overline{\varphi}_4, \varphi_2), && g_{16}=(1-\overline{\theta})x_1+x_2-x_3, && (\overline{\varphi}_3, \varphi_2), && g_{22}=(1-\overline{\theta})x_1-x_2+x_3, \\ &(\overline{\varphi}_3, \varphi_4), && g_{17}=-x_1+(1-\overline{\theta})x_2+x_3, && (\overline{\varphi}_6, \varphi_4), && g_{23}=x_1+(1-\overline{\theta})x_2-x_3, \\ &(\overline{\varphi}_6, \varphi_6), && g_{18}=x_1-x_2+(1-\overline{\theta})x_3, && (\overline{\varphi}_4, \varphi_6), && g_{24}=-x_1+x_2+(1-\overline{\theta})x_3, \end{aligned}\]
\[\begin{aligned} &(\overline{\varphi}_6, \varphi_2), && g_{25}=\frac{1-\sqrt{5}}{2}((1+\overline{\theta})x_1+x_2+x_3), \\ &(\overline{\varphi}_4, \varphi_4), && g_{26}=\frac{1-\sqrt{5}}{2}(x_1+(1+\overline{\theta})x_2+x_3), \\ &(\overline{\varphi}_3, \varphi_6), && g_{27}=\frac{1-\sqrt{5}}{2}(x_1+x_2+(1+\overline{\theta})x_3), \\ &(\overline{\varphi}_4, \varphi_1), && g_{28}=\frac{1-\sqrt{5}}{2}((1+\overline{\theta})x_1+x_2-x_3), \\ &(\overline{\varphi}_3, \varphi_3), && g_{29}=\frac{1-\sqrt{5}}{2}(-x_1+(1+\overline{\theta})x_2+x_3), \\ &(\overline{\varphi}_6, \varphi_5), && g_{30}=\frac{1-\sqrt{5}}{2}(x_1-x_2+(1+\overline{\theta})x_3), \\ &(\overline{\varphi}_5, \varphi_2), && g_{31}=\frac{1-\sqrt{5}}{2}((1+\overline{\theta})x_1-x_2-x_3), \\ &(\overline{\varphi}_5, \varphi_4), && g_{32}=\frac{1-\sqrt{5}}{2}(-x_1+(1+\overline{\theta})x_2-x_3), \\ &(\overline{\varphi}_5, \varphi_6), && g_{33}=\frac{1-\sqrt{5}}{2}(-x_1-x_2+(1+\overline{\theta})x_3), \\ &(\overline{\varphi}_3, \varphi_1), && g_{34}=\frac{1-\sqrt{5}}{2}((1+\overline{\theta})x_1-x_2+x_3), \\ &(\overline{\varphi}_6, \varphi_3), && g_{35}=\frac{1-\sqrt{5}}{2}(x_1+(1+\overline{\theta})x_2-x_3), \\ &(\overline{\varphi}_4, \varphi_5), && g_{36}=\frac{1-\sqrt{5}}{2}(-x_1+x_2+(1+\overline{\theta})x_3). \end{aligned}\]

\NFolio{FR2}{276}The permutations of the linear forms \(g\) under the generating substitutions of the Valentiner group can be read straight off from the permutations of the forms \(\overline{\varphi}\), \(\varphi\). But to account for the sixth roots of unity that appear as factors, we must still apply the substitutions \(U\), \(V\), \(W\) to the forms \(g\). We find the following permutations of the indices of the linear forms \(g\), writing in the relevant sixth root of unity at once:
\[\begin{aligned} U=&\left(\begin{matrix} 1, & 2, & 3, & 4, & 5, & 6, & 7, & 8, & 9, & 10, & 11, & 12, & 13, & 14, & 15, & 16, & 17, & 18, \\ 2, & 3, & 1, & 5, & 6, & 4, & 8, & 9, & 7, & 11, & 12, & 10, & 14, & 15, & 13, & 17, & 18, & 16, \end{matrix}\right. \\ &\left.\begin{matrix} 19, & 20, & 21, & 22, & 23, & 24, & 25, & 26, & 27, & 28, & 29, & 30, & 31, & 32, & 33, & 34, & 35, & 36 \\ 20, & 21, & 19, & 23, & 24, & 22, & 26, & 27, & 25, & 29, & 30, & 28, & 32, & 33, & 31, & 35, & 36, & 34 \end{matrix}\right), \end{aligned}\]
\Wide{\normalsize}{3.5pt}{\[\begin{aligned} V=&\left(\begin{matrix} 1, & 2, & 3, & 4, & 5, & 6, & 7, & 8, & 9, & 10, & 11, & 12, & 13, & 14, & 15, & 16, & 17, & 18, \\ -10, & -6, & 5, & -7, & 3, & -2, & -4, & -12, & 11, & -1, & 9, & -8, & -19, & 24, & 17, & -16, & 15, & 20, \end{matrix}\right. \\ &\left.\begin{matrix} 19, & 20, & 21, & 22, & 23, & 24, & 25, & 26, & 27, & 28, & 29, & 30, & 31, & 32, & 33, & 34, & 35, & 36 \\ -13, & 18, & 23, & -22, & 21, & 14, & -31, & 36, & 29, & -28, & 27, & 32, & -25, & 30, & 35, & -34, & 33, & 26 \end{matrix}\right), \end{aligned}\]}
\[\begin{aligned} W=&\left(\begin{matrix} 1, & 2, & 3, & 4, & 5, & 6, & 7, & 8, & 9, & 10, & 11, & 12, \\ \varrho^2 30, & -\varrho^2 23, & 13, & 22, & 29, & -\varrho^2 27, & \varrho^2 25, & -35, & -18, & -15, & \varrho^2 17, & -\varrho^2 34, \end{matrix}\right. \\ &\begin{matrix} 13, & 14, & 15, & 16, & 17, & 18, & 19, & 20, & 21, & 22, & 23, & 24, \\ 3, & \varrho 26, & -10, & -16, & \varrho 11, & -9, & 21, & -\varrho 32, & 19, & 4, & -\varrho 2, & -24, \end{matrix} \\ &\left.\begin{matrix} 25, & 26, & 27, & 28, & 29, & 30, & 31, & 32, & 33, & 34, & 35, & 36 \\ \varrho 7, & \varrho^2 14, & -\varrho 6, & 36, & 5, & \varrho 1, & -31, & -\varrho^2 20, & -33, & -\varrho 12, & -8, & 28 \end{matrix}\right). \end{aligned}\]

\Head{\SecKey{2.3-s11}\HeadMark{2.3-h681}{§ 11. Two Systems of 15 Octahedral Forms Each}§ 11. Two Systems of 15 Octahedral Forms Each.}
We will also use the quadratic octahedral forms belonging to the two systems of 15 octahedral \(\mathfrak{G}_{24}\) each, although they are less important than the icosahedral forms. A first form from each of the two systems of 15 conjugate quadratic octahedral forms is given by
\[\overline{\psi}_1=4(x_1^2+x_2^2+x_3^2),\quad \psi_1=2(\eta x_1^2+2x_2^2+2x_3^2).\tag{1}\]
The first form is, as we know, the absolute invariant of the second degree of the distinguished octahedral \(\mathfrak{G}_{24}\), and the second comes from the first by transformation \Go{en-eq-669-5}{(5)} on \Go{en-f-FR2-270}{p. 270}. In terms of the icosahedral forms, the two octahedral forms are given by
\[\left\{\begin{aligned} -\eta\overline{\psi}_1&=2(\overline{\varphi}_3+\overline{\varphi}_4+\overline{\varphi}_5+\overline{\varphi}_6), \\ -\overline{\eta}\psi_1&=2(\varphi_3+\varphi_4+\varphi_5+\varphi_6) \end{aligned}\right..\tag{2}\]
The simplest way to find the forms conjugate to \(\overline{\psi}_1\) and \(\psi_1\), respectively, is to apply the generating substitutions \(U\), \(V\), \(W\) repeatedly to these equations. In the parentheses on the right, \NFolio{FR2}{277}we arrive in each case at the 15 possible four-term sums of the six icosahedral forms, although in twelve of these sums the coefficients \(\varrho\) and \(\varrho^2\) also appear in two of the terms. This gives us a theorem that we will use later: \emph{The 15 conjugate octahedral forms of either system are permuted by the generating substitutions \(U\), \(V\), \(W\), up to occasional factors that are third roots of unity.} For the proof we need only go back to the permutations of the forms \(\overline{\varphi}\), \(\varphi\) given on \Go{en-f-FR2-272}{pp. 272} ff. We need not actually work out the permutations of the octahedral forms here.

For later applications, though, we would like to have explicit expressions for the octahedral forms \(\overline{\psi}\), \(\psi\) in \(x_1\), \(x_2\), \(x_3\). \emph{The following three types occur among the forms \(\overline{\psi}\):}
\[\EqKey{en-eq-683-3}\left\{\begin{gathered} 4(x_1^2+x_2^2+x_3^2), \\ 2\eta x_1^2+(3-\eta)(x_2^2+x_3^2)-2(1+\eta)x_2x_3, \\ (\eta-1)(x_1^2+\varrho x_2^2+\varrho^2x_3^2)-2(\eta+1)(x_2x_3+\varrho x_3x_1+\varrho^2x_1x_2); \end{gathered}\right.\tag{3}\]
\emph{Only two types occur among the forms \(\psi\):}
\[\EqKey{en-eq-683-4}\left\{\begin{gathered} 2(\eta x_1^2+2x_2^2+2x_3^2), \\ \frac{1}{2}(3\eta-4)x_1^2-\frac{1}{2}(\eta-4)(x_2^2+x_3^2)+\eta i\sqrt{3}x_1(x_2+x_3)+3\eta x_2x_3. \end{gathered}\right.\tag{4}\]
The first form \Go{en-eq-683-3}{(3)} stands alone. The second form \Go{en-eq-683-3}{(3)} represents six forms of the same structure carried into one another by the substitutions of the distinguished octahedral \(\mathfrak{G}_{24}\). The third form \Go{en-eq-683-3}{(3)} likewise represents eight octahedral forms. Similarly the forms \Go{en-eq-683-4}{(4)} represent three and 12 octahedral forms, respectively. Given the simple structure of that octahedral \(\mathfrak{G}_{24}\), there is no need to list both systems of 15 conjugate forms in full.

Since the \(\mathfrak{G}_{24}\) contains three cyclic \(\mathfrak{G}_{4}\), and there are 45 conjugate cyclic \(\mathfrak{G}_{4}\) in the \(\mathfrak{G}_{360}\) in all, each cyclic group \(\mathfrak{G}_{4}\) occurs in \emph{one} octahedral group of each system. We get the following theorem. \emph{Each octahedral conic is always in double contact with three conics of the other system. The 45 chords of contact are the axes of perspectivity of the 45 conjugate collineations of period 2 contained in the Valentiner group.} These 45 axes include, first of all, the nine lines of \Go{en-fig-FR2_190.24}{Fig. 24}, \Go{en-f-FR2-190}{p. 190}, given by setting the nine linear forms
\[\EqKey{en-eq-684-5}4x_1, 4x_2, 4x_3,\quad 2\overline{\theta}(x_2\pm x_3),\quad 2\overline{\theta}(x_3\pm x_1),\quad 2\overline{\theta}(x_1\pm x_2)\tag{5}\]
equal to zero. The linear forms belonging to the remaining 36 axes of perspectivity come in the two types
\[\EqKey{en-eq-684-6}2(\theta x_1+x_2+x_3),\quad 2x_1+(\overline{\eta}-\overline{\theta})x_2+(\overline{\eta}+\overline{\theta})x_3.\tag{6}\]
\NFolio{FR2}{278}The first form \Go{en-eq-684-6}{(6)} is carried by the substitutions of the distinguished octahedral \(\mathfrak{G}_{24}\) into 12 forms of similar structure in all, and the second into 24\Fn{The factors added in the forms \Go{en-eq-684-5}{(5)} and \Go{en-eq-684-6}{(6)} ensure that the substitutions of the Valentiner group permute the 45 linear forms up to multiplication by sixth roots of unity. There is no need to pursue this further.}.

Let us return once more to a pair of octahedral conics in double contact, with one of the axes of perspectivity as their chord of contact. For example, to the two conics
\[\EqKey{en-eq-685-7}4(x_1^2+x_2^2+x_3^2)=0,\quad 2(\eta x_1^2+2x_2^2+2x_3^2)=0\tag{7}\]
there corresponds the axis given by \(x_1=0\), which cuts out on the conics the two poles \((0, 1, \pm i)\) of the corresponding cyclic \(\mathfrak{G}_{4}\). The third pole is the intersection of the two tangents to the conics \Go{en-eq-685-7}{(7)} at their two points of contact. It is also the center of perspectivity \((1, 0, 0)\) belonging to the axis \(x_1=0\). The curve of the sixth degree \(F=0\) also passes through the two points \((0, 1, \pm i)\). Since this curve has no double points and is carried into itself by the perspectivity in question, it too has the same tangents as the two conics \Go{en-eq-685-7}{(7)} at the points \((0, 1, \pm i)\). We readily arrive at the following theorem: \emph{Each octahedral conic is cut by the curve of the sixth degree \(F=0\) at twelve points that coincide in pairs, and the resulting six points of contact are the six vertices of the octahedron.} Conversely, the following theorem holds for the curve of the sixth degree: \emph{Setting the product of the 15 octahedral forms of either system equal to zero gives a reducible curve of the \(30\)th degree invariant under the \(\mathfrak{G}_{360}\). It touches the curve of the sixth degree \(F=0\) at 90 points equivalent only among themselves. They correspond to the 90 four-sheeted branch points of the Riemann surface \(\mathbf{F}_{360}\).}

The pencil determined by the two conics \Go{en-eq-685-7}{(7)} also contains the conic given by
\[\EqKey{en-eq-686-8}\theta\sqrt{5}x_1^2-x_2^2-x_3^2=0.\tag{8}\]
It too, then, touches the curve of the sixth degree \(F=0\) at the two points \((0, 1, \pm i)\). But if we calculate all twelve intersections of conic \Go{en-eq-686-8}{(8)} with the curve \(F=0\), eliminating \((x_2^2+x_3^2)\) from equations \Go{en-eq-686-8}{(8)} and \(F=0\) gives \(x_1^6=0\). Thus all twelve intersections coincide at the two places \((0, 1, \pm i)\) where conic \Go{en-eq-686-8}{(8)} is cut by the straight line \(x_1=0\). Now the collineation \(x_1'=-x_1\), \(x_2'=x_2\), \(x_3'=-x_3\), which interchanges the points \((0, 1, \pm i)\), carries each of the two curves into itself. So the twelve \NFolio{FR2}{279}intersections coincide in groups of six at the places \((0, 1, \pm i)\). \emph{The 90 points of the curve of the sixth degree corresponding to the four-sheeted branch points of the surface \(\mathbf{F}_{360}\) are therefore sextactic}\Fn{Cf. the note on \Go{en-f-FR2-195}{p. 195}.}.

A curve of the sixth degree without double points has 270 sextactic points. It is easy to see \emph{that the remaining 180 sextactic points of the curve \(F=0\) are the 180 as yet unmentioned intersections with the 45 axes of perspectivity, which correspond to the 180 two-sheeted branch points of the Riemann surface.} The conic with at least five-point contact at any one of these points is uniquely determined and is therefore carried into itself by the corresponding harmonic perspectivity, just as the curve \(F=0\) itself is. It must therefore touch the curve \(F=0\) in an even number of points, so it has six-point contact.

Incidentally, we can also get from the icosahedral forms to the axes of perspectivity very easily. The difference of the cubes of two conjugate icosahedral forms splits into a product of six linear forms contained in the system of 45 forms \Go{en-eq-684-5}{(5)}, \Go{en-eq-684-6}{(6)}. In fact we find
\[\left\{\begin{aligned} \overline{\varphi}_1^3-\overline{\varphi}_2^3&=24i\sqrt{3}(x_2+x_3)(x_2-x_3)(x_3+x_1)(x_3-x_1)(x_1+x_2)(x_1-x_2), \\ \varphi_1^3-\varphi_2^3&=12i\sqrt{3}x_2x_3(\theta x_1+x_2+x_3)(\theta x_1-x_2-x_3) \\ &\quad (\theta x_1+x_2-x_3)(\theta x_1-x_2+x_3) \end{aligned}\right..\tag{9}\]
Notice that the 15 differences of cubes are all equivalent to one another both within the system of forms \(\overline{\varphi}\) and within the system \(\varphi\). We record a theorem that will be important later: \emph{Each of the two products of differences}
\[\EqKey{en-eq-688-10}\prod_{k<l}(\overline{\varphi}_k^3-\overline{\varphi}_l^3),\quad \prod_{k<l}(\varphi_k^3-\varphi_l^3)\tag{10}\]
\emph{is, up to a constant factor, the square of the product of all 45 linear forms that give the axes of perspectivity when set equal to zero.}

\Head{\SecKey{2.3-s12}\HeadMark{2.3-h689}{§ 12. System of Forms of the Valentiner Group}§ 12. System of Forms of the Valentiner Group.}
In a very valuable study\Fn{``Über eine einfache Gruppe von 360 ebenen Kollineationen,'' Math. Ann., vol. 47, p. 531 (1895).} that first drew general attention to the Valentiner group, A. \Sp{Wiman} established the complete system of forms of the group. He used the methods of invariant theory that Klein had applied to the ternary group \(\mathfrak{G}_{168}\) and arrived at results entirely analogous to Klein's.

\NFolio{FR2}{280}For uniformity we now denote our absolutely invariant form \Go{en-eq-667-3}{(3)} of the sixth degree on \Go{en-f-FR2-269}{p. 269} by \(\boldsymbol{F}\). We first form its \Sp{Hessian} form of the twelfth degree and set
\[3^3\cdot 5^2\cdot\overline{\eta}\boldsymbol{\Phi}(x_1, x_2, x_3)=\begin{vmatrix} \frac{\partial^2\boldsymbol{F}}{\partial x_1^2}, & \frac{\partial^2\boldsymbol{F}}{\partial x_1\partial x_2}, & \frac{\partial^2\boldsymbol{F}}{\partial x_1\partial x_3} \\[7pt] \frac{\partial^2\boldsymbol{F}}{\partial x_2\partial x_1}, & \frac{\partial^2\boldsymbol{F}}{\partial x_2^2}, & \frac{\partial^2\boldsymbol{F}}{\partial x_2\partial x_3} \\[7pt] \frac{\partial^2\boldsymbol{F}}{\partial x_3\partial x_1}, & \frac{\partial^2\boldsymbol{F}}{\partial x_3\partial x_2}, & \frac{\partial^2\boldsymbol{F}}{\partial x_3^2} \end{vmatrix}.\tag{1}\]
We then have in \(\boldsymbol{\Phi}\) an absolutely invariant form of the twelfth degree with the following expansion:
\[\EqKey{en-eq-691-2}\begin{aligned} \boldsymbol{\Phi}&=2(x_1^{12}+\cdots)-6(\eta-3)(x_1^{10}x_2^2+\cdots)-3(11\eta+7)(x_1^8x_2^4+\cdots) \\ &\quad -12(\eta-28)x_1^2x_2^2x_3^2(x_1^6+\cdots)+4(3\eta+7)(x_1^6x_2^6+\cdots) \\ &\quad +24(3\eta-4)x_1^2x_2^2x_3^2(x_1^4x_2^2+\cdots)-60(\eta+16)x_1^4x_2^4x_3^4. \end{aligned}\tag{2}\]
The parentheses contain symmetric functions of \(x_1\), \(x_2\), \(x_3\), each indicated by its ``initial term'' or ``leading term.'' The equation \(\boldsymbol{\Phi}=0\) gives a curve of the twelfth degree that cuts out an invariant system of 72 points on the curve of the sixth degree \(\boldsymbol{F}=0\). These are the 72 poles of the cyclic divisors \(\mathfrak{G}_{5}\) lying on the curve \(\boldsymbol{F}=0\). These poles are the 72 \emph{points of inflection} of our curve of the sixth degree without double points.

Following Wiman, we then form the \Sp{Hessian} determinant of \(\boldsymbol{F}\) bordered by the first derivatives of \(\boldsymbol{\Phi}\) (cf. \Go{en-f-FR2-332}{p. 332}) and set
\[\EqKey{en-eq-692-3}-2^6\cdot 3^4\cdot 5\cdot\overline{\eta}\boldsymbol{\Psi}(x_1, x_2, x_3)=\begin{vmatrix} \frac{\partial^2\boldsymbol{F}}{\partial x_1^2}, & \frac{\partial^2\boldsymbol{F}}{\partial x_1\partial x_2}, & \frac{\partial^2\boldsymbol{F}}{\partial x_1\partial x_3}, & \frac{\partial\boldsymbol{\Phi}}{\partial x_1} \\[7pt] \frac{\partial^2\boldsymbol{F}}{\partial x_2\partial x_1}, & \frac{\partial^2\boldsymbol{F}}{\partial x_2^2}, & \frac{\partial^2\boldsymbol{F}}{\partial x_2\partial x_3}, & \frac{\partial\boldsymbol{\Phi}}{\partial x_2} \\[7pt] \frac{\partial^2\boldsymbol{F}}{\partial x_3\partial x_1}, & \frac{\partial^2\boldsymbol{F}}{\partial x_3\partial x_2}, & \frac{\partial^2\boldsymbol{F}}{\partial x_3^2}, & \frac{\partial\boldsymbol{\Phi}}{\partial x_3} \\[7pt] \frac{\partial\boldsymbol{\Phi}}{\partial x_1}, & \frac{\partial\boldsymbol{\Phi}}{\partial x_2}, & \frac{\partial\boldsymbol{\Phi}}{\partial x_3}, & 0 \end{vmatrix}.\tag{3}\]
Calculating at least the initial terms
\[\boldsymbol{\Psi}=x_1^{30}+x_2^{30}+x_3^{30}+\cdots\tag{4}\]
shows that we have an absolutely invariant form of the \(30\)th degree that does not vanish identically. We assume that \(\boldsymbol{\Psi}\) does not have the form \(\boldsymbol{F}\) as a factor\Fn{One way to try to establish this assumption would be to show that \(\Psi\) is nonzero at a suitably chosen point on the curve \(\boldsymbol{F}=0\).} and intersect the curve of the sixth degree with the \NFolio{FR2}{281}invariant curve of the \(30\)th degree given by \(\boldsymbol{\Psi}=0\). We get an invariant system of 180 points on the curve of the sixth degree. There are only two such systems. The first consists of the 90 poles of the cyclic divisors \(\mathfrak{G}_{4}\) counted twice, which, following \Go{en-f-FR2-279}{p. 279}, we call the sextactic points ``of the first kind.'' The second consists of the remaining 180 intersections of the 45 axes of perspectivity with the curve \(\boldsymbol{F}=0\), which we may call the sextactic points ``of the second kind''\Fn{The sextactic points of the first kind also lie on the axes of perspectivity.}. These latter points are ruled out. For each harmonic perspectivity carries the curve \(\boldsymbol{\Psi}=0\) into itself. As a curve of the \(30\)th degree it cannot contain the 45 axes of perspectivity, so if a sextactic point of the second kind lies on it, it must either have the same tangent through the center of perspectivity there as the curve \(\boldsymbol{F}=0\), or have a multiple point there. In either case the intersection of \(\boldsymbol{F}=0\) and \(\boldsymbol{\Psi}=0\) would count twice at that point, giving \(2\cdot 180\) intersections in all instead of 180. \emph{The curve of the \(30\)th degree \(\boldsymbol{\Psi}=0\) cuts the curve \(\boldsymbol{F}=0\) at the 90 sextactic points of the first kind, each counted twice.} The (reducible) curve of the \(30\)th degree \(\Psi=0\) that we will actually use below will touch the curve of the sixth degree at these 90 places.

Finally we form the Jacobian determinant
\[\boldsymbol{X}(x_1, x_2, x_3)=\begin{vmatrix} \frac{\partial\boldsymbol{F}}{\partial x_1}, & \frac{\partial\boldsymbol{F}}{\partial x_2}, & \frac{\partial\boldsymbol{F}}{\partial x_3} \\[7pt] \frac{\partial\boldsymbol{\Phi}}{\partial x_1}, & \frac{\partial\boldsymbol{\Phi}}{\partial x_2}, & \frac{\partial\boldsymbol{\Phi}}{\partial x_3} \\[7pt] \frac{\partial\boldsymbol{\Psi}}{\partial x_1}, & \frac{\partial\boldsymbol{\Psi}}{\partial x_2}, & \frac{\partial\boldsymbol{\Psi}}{\partial x_3} \end{vmatrix}\tag{5}\]
of the three forms \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\). It does not vanish identically and is an absolute invariant of the \(45\)th, hence odd, degree. \emph{Up to a constant factor there can be only ``one'' invariant form of the \(45\)th degree. It is reducible and gives the 45 axes of perspectivity when set equal to zero.} For \(\boldsymbol{X}=0\) cuts out on the curve of the sixth degree an invariant system of 270 points consisting either of all the sextactic points or of the sextactic points of the first kind counted three times, since there are no other systems of 270 points on the curve of the sixth degree that are equivalent only among themselves. Now each perspectivity carries both the curve \(\boldsymbol{X}=0\) and the curve \(\boldsymbol{F}=0\) into themselves. If the former curve does not contain the axis of perspectivity itself, then where it passes through a sextactic point of the curve \NFolio{FR2}{282}\(\boldsymbol{F}=0\) it either touches the latter curve with an even number of coincident intersections or has a multiple point of even multiplicity. In both of these cases the intersection of the curves has even multiplicity, a possibility we have ruled out. Thus \(\boldsymbol{X}=0\) contains one axis of perspectivity and hence all of them. We can also argue algebraically as follows. First let \(\boldsymbol{X}\) be any absolutely invariant form of odd degree. Since \(\boldsymbol{X}\) is unchanged by the substitution
\[x_1'=-x_1,\quad x_2'=-x_3,\quad x_3'=-x_2\]
in the Valentiner group and is of odd degree, it changes sign under the substitution \(x_1'=x_1\), \(x_2'=x_3\), \(x_3'=x_2\), that is, when \(x_2\) and \(x_3\) are interchanged. Hence \(\boldsymbol{X}\) has the linear factor \((x_2-x_3)\) and therefore all 45 conjugate linear factors \Go{en-eq-684-5}{(5)}, \Go{en-eq-684-6}{(6)} on \Go{en-f-FR2-277}{p. 277}. Thus the lowest invariant form of odd degree has degree 45 and, up to a constant factor, is the product of those 45 linear factors.

Just as for Klein's group (cf. \Go{en-f-FR2-206}{pp. 206} ff.), we can now prove the theorem: \emph{The complete system of forms of the Valentiner group consists of the four forms \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\), \(\boldsymbol{X}\) of degrees 6, 12, 30, and 45.} For the proof, consider the family of curves of the \(60\)th degree
\[\EqKey{en-eq-694-6}\boldsymbol{\Phi}^5+\mu\boldsymbol{\Psi}^2=0\tag{6}\]
with parameter \(\mu\). By choosing \(\mu\) suitably, we can use curve \Go{en-eq-694-6}{(6)} to cut out any system of 360 equivalent points chosen on the curve \(\boldsymbol{F}=0\). Three special cases arise. For \(\mu=0\) the 360 points coincide five at a time at the 72 points of inflection, for \(\mu=\infty\)\Fn{As we may say in a readily understood sense.} they coincide four at a time at the 90 sextactic points of the first kind, and for a value \(\mu\) to be determined later they coincide two at a time at the 180 sextactic points of the second kind. Now let any absolutely invariant form \(\Omega\) be given. We have to show that \(\Omega\) is a polynomial in \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\), \(\boldsymbol{X}\). Take out the highest power of \(\boldsymbol{F}\) dividing \(\Omega\), so that the forms \(\Omega\) still to be considered are coprime to \(\boldsymbol{F}\). If the degree \(m\) of \(\Omega\) is odd, it follows at once from the algebraic argument just given that the highest power of \(\boldsymbol{X}\) dividing \(\Omega\) is \emph{odd}. Thus, after also taking out the highest power of \(\boldsymbol{X}\) that divides \(\Omega\), we have only to consider a form \(\Omega\) of even degree \(m\), coprime to \(\boldsymbol{X}\). The corresponding curve \(\Omega=0\) either misses the 180 sextactic points of the second kind on the curve of the sixth degree entirely or cuts them out with even multiplicity. Indeed, those branches of the curve \(\Omega=0\) through a sextactic point that cut the curve of the sixth degree there with odd multiplicity occur \NFolio{FR2}{283}in pairs, the branches in each pair being interchanged by the corresponding perspectivity. Suppose the total intersection of the curves \(\Omega=0\) and \(\boldsymbol{F}=0\) further contains the 72 points of inflection with multiplicity \(\alpha\) each, the 90 sextactic points of the first kind with multiplicity \(\beta'\), and finally some further systems of 360 points each. Since the number of intersections at the sextactic points of the second kind is also a multiple of 360, we have
\[6m=72\alpha+90\beta'+360\gamma.\]
Since \(m\) is even, \(\beta'\) is even as well, so let it be \(2\beta\). We can then construct a form
\[\EqKey{en-eq-694-7}\boldsymbol{\Phi}^{\alpha}\boldsymbol{\Psi}^{\beta}\prod_{k}(\boldsymbol{\Phi}^5+\mu_k\boldsymbol{\Psi}^2)\tag{7}\]
which, when set equal to zero, cuts out exactly the same system of points on the curve of the sixth degree as \(\Omega=0\) and so likewise has degree \(m\)\Fn{The parameters \(\mu_k\) are all finite and nonzero. Each factor in the product \Go{en-eq-694-7}{(7)} must occur as many times as the multiplicity of the corresponding intersection requires. If necessary, the sextactic points of the second kind are also accounted for among the \(k\) factors of the product in \Go{en-eq-694-7}{(7)}.}. We can now choose a finite nonzero constant \(c\) so that the curve of degree \(m\) given by
\[\EqKey{en-eq-694-8}\Omega-c\boldsymbol{\Phi}^{\alpha}\boldsymbol{\Psi}^{\beta}\prod_{k}(\boldsymbol{\Phi}^5+\mu_k\boldsymbol{\Psi}^2)=0\tag{8}\]
cuts the curve of the sixth degree at a new \((6m+1)\)st point as well. Then the form on the left of \Go{en-eq-694-8}{(8)} contains the irreducible function \(\boldsymbol{F}\) to at least the first power. If the highest power that occurs is \(\boldsymbol{F}^{\nu}\), we have the identity
\[\Omega=c\boldsymbol{\Phi}^{\alpha}\boldsymbol{\Psi}^{\beta}\prod_{k}(\boldsymbol{\Phi}^5+\mu_k\boldsymbol{\Psi}^2)+\boldsymbol{F}^{\nu}\cdot\Omega_1\tag{9}\]
where \(\Omega_1\) is a new invariant form of the reduced even degree \(m_1=m-6\nu\). This gives the basis for an inductive argument. To finish the proof we need only take into account that \(\boldsymbol{F}\), up to a constant factor, is the only invariant form of the sixth degree, a fact already implicit in the argument above.

A certain curve of family \Go{en-eq-694-6}{(6)} cuts out on the curve \(\boldsymbol{F}=0\) the 180 sextactic points of the second kind, counted twice. If we include the factor \(\boldsymbol{\Psi}\), the reducible curve of the \(90\)th degree
\[\boldsymbol{\Psi}(\boldsymbol{\Phi}^5+\mu\boldsymbol{\Psi}^2)=0\tag{10}\]
cuts out all 270 sextactic points, counted twice. This is exactly the same system of intersections as that given \NFolio{FR2}{284}by the equation \(\boldsymbol{X}^2=0\). As before we conclude that there is a finite nonzero constant \(a\) for which the form
\[\boldsymbol{X}^2-a\boldsymbol{\Psi}(\boldsymbol{\Phi}^5+\mu\boldsymbol{\Psi}^2)\]
acquires the factor \(\boldsymbol{F}\). By the theorem just proved, the other factor, of degree 84, is a polynomial in \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), and \(\boldsymbol{\Psi}\). We therefore have the following theorem: \emph{The four forms \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\), \(\boldsymbol{X}\) of the complete system are linked by the algebraic relation}
\[\EqKey{en-eq-695-11}\boldsymbol{X}^2=a\boldsymbol{\Psi}(\boldsymbol{\Phi}^5+\mu\boldsymbol{\Psi}^2)+\boldsymbol{F}\cdot G(\boldsymbol{F}, \boldsymbol{\Phi}, \boldsymbol{\Psi})\tag{11}\]
\emph{which expresses the square of the form \(\boldsymbol{X}\) as a polynomial in the three other forms \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\).} We will come back to this relation below [cf. \Go{en-eq-726-6}{(6)} on \Go{en-f-FR2-297}{p. 297}].

\Head{\SecKey{2.3-s13}\HeadMark{2.3-h696}{§ 13. A New Choice of Forms for the Valentiner Group}§ 13. A New Choice of Forms for the Valentiner Group.}
Instead of the notation \(\boldsymbol{F}\) for the invariant form of the sixth degree, we will now go back to the earlier \(F\). From the behavior of the forms \(\varphi\) under the generating substitutions \(U\), \(V\), \(W\) (cf. \Go{en-f-FR2-272}{pp. 272} ff.), the products
\[\Phi(x_1, x_2, x_3)=\prod_{k=1}^{6}\varphi_k,\quad \overline{\Phi}(x_1, x_2, x_3)=\prod_{k=1}^{6}\overline{\varphi}_k\tag{1}\]
are absolutely invariant (reducible) forms of the twelfth degree of the Valentiner group. It is clear from the start that they do not contain the form \(F\) as a factor. We may therefore use either of them in place of the form \(\boldsymbol{\Phi}\) with all the conclusions drawn in \Go{en-2.3-s12}{§ 12} still holding. From now on we will use the form with the very transparent expression
\[\EqKey{en-eq-697-2}\begin{aligned} \Phi&=\prod_{(3)}((\eta x_1^2-x_2^2-x_3^2)^2+12x_2^2x_3^2) \\ &=(\eta-4)(x_1^{12}+\cdots)+6(3\eta-8)(x_1^{10}x_2^2+\cdots)+3(18\eta+35)(x_1^8x_2^4+\cdots)+\cdots, \end{aligned}\tag{2}\]
where the product runs over the three factors obtained from the one actually shown by cyclically permuting \(x_1\), \(x_2\), \(x_3\)\Fn{Here and below the number in parentheses under the product sign gives the number of factors in the product.}.

From \(\Phi\) and \(F\) we can form the family of invariant forms of the twelfth degree
\[\EqKey{en-eq-698-3}\varkappa\Phi+\lambda F^2.\tag{3}\]
\emph{This family \Go{en-eq-698-3}{(3)} contains every absolutely invariant form of the twelfth degree of the Valentiner group.} Indeed, if an arbitrary invariant form \(\Omega\) of this degree has \(\Phi\) or \(F\) as a divisor, it can be written as \(\varkappa\Phi\) or \(\lambda F^2\), respectively. If neither is the case, intersect the curve \(\Omega=0\) with the curve of the sixth degree. We get an invariant system of 72 points \NFolio{FR2}{285}of the curve \(F=0\), thus the points of inflection, which are also cut out by the curve \(\Phi=0\). We can then choose a constant \(\varkappa\) so that the curve \(\Omega-\varkappa\Phi=0\) cuts the curve \(F=0\) at an arbitrarily chosen point other than the points of inflection. Then \((\Omega-\varkappa\Phi)\) necessarily has the factor \(F\) and hence has the form \(\lambda F^{2}\), which proves the theorem.

Thus both \(\overline{\Phi}\) and the form \(\boldsymbol{\Phi}\) expressed in \Go{en-eq-691-2}{(2)} on \Go{en-f-FR2-280}{p. 280} belong to family \Go{en-eq-698-3}{(3)}. For example, we readily find the expression
\[\EqKey{en-eq-699-4}18\boldsymbol{\Phi}=-(\eta+7)\Phi+4(\eta+1)F^{2}\tag{4}\]
for the form \(\boldsymbol{\Phi}\). It also shows at once that \(\boldsymbol{\Phi}\) is coprime to \(F\).

We have reducible invariant forms of the \(30\)th degree in the products
\[\EqKey{en-eq-700-5}\Psi(x_1, x_2, x_3)=\prod_{k=1}^{15}\psi_k,\quad \overline{\Psi}(x_1, x_2, x_3)=\prod_{k=1}^{15}\overline{\psi}_k\tag{5}\]
of the octahedral forms of the two systems. By a theorem stated on \Go{en-f-FR2-277}{p. 277}, the only factors these forms can acquire under the substitutions of the Valentiner group are third roots of unity. But the Valentiner group can be generated by two substitutions \(S\) and \(T\) of periods 5 and 2, under which the forms \Go{en-eq-700-5}{(5)} do not acquire complex third roots of unity as factors. \emph{The forms \(\Psi\), \(\overline{\Psi}\) are therefore absolutely invariant.} From now on we use the first of the forms \Go{en-eq-700-5}{(5)} in place of \(\boldsymbol{\Psi}\). We read off its expression from \Go{en-eq-683-4}{(4)} on \Go{en-f-FR2-277}{p. 277}:
\[\begin{gathered}\Psi=8\prod_{(3)}(\eta x_1^{2}+2x_2^{2}+2x_3^{2})\\ \cdot\prod_{(12)}\left(\tfrac{1}{2}(3\eta-4)x_1^{2}-\tfrac{1}{2}(\eta-4)(x_2^{2}+x_3^{2})+\eta i\sqrt{3}x_1(x_2+x_3)+3\eta x_2x_3\right),\end{gathered}\tag{6}\]
where the indices on the product signs have the same meaning as in \Go{en-eq-697-2}{(2)}. It is clear that this form \(\Psi\) has neither \(\Phi\) nor \(F\) as a factor. The form \(\boldsymbol{\Psi}\) can be expressed as
\[\boldsymbol{\Psi}=a\Psi+b\Phi^{2}F+c\Phi F^{3}+dF^{5}.\]
There is no need to work out the coefficients.

Finally, following \Go{en-eq-684-5}{(5)} and \Go{en-eq-684-6}{(6)} on \Go{en-f-FR2-277}{p. 277}, we write the fourth form in the complete system \(F\), \(\Phi\), \(\Psi\), \(X\) of the Valentiner group that we will use from now on as
\[\begin{gathered}X=x_1x_2x_3(x_2^{2}-x_3^{2})(x_3^{2}-x_1^{2})(x_1^{2}-x_2^{2})\cdot\prod_{(12)}(\theta x_1+x_2+x_3)\\ \cdot\prod_{(24)}\left(2x_1+(\overline{\eta}-\overline{\theta})x_2+(\overline{\eta}+\overline{\theta})x_3\right).\end{gathered}\tag{7}\]
\NFolio{FR2}{286}Here the products run over the 12 and 24 factors, respectively, obtained from the ones shown by the substitutions of the distinguished octahedral group.

Of course, the forms of the new system also satisfy a relation of the form
\[\EqKey{en-eq-702-8}X^{2}=a\Psi(\Phi^{5}+\mu\Psi^{2})+F\cdot G(F, \Phi, \Psi)\tag{8}\]
where \(G\) is a polynomial in \(F\), \(\Phi\), \(\Psi\) of the \(84\)th degree in \(x_1\), \(x_2\), \(x_3\). Later the right side of this equation will be closely related to the resolvent of the sixth degree of the form problem of the Valentiner group (cf. \Go{en-f-FR2-297}{p. 297}).

\Head{\SecKey{2.3-s14}\HeadMark{2.3-h703}{§ 14. Use of Icosahedral Coordinates}§ 14. Use of Icosahedral Coordinates.}
Although the theory of the Valentiner group presented so far would provide a sufficient basis for what follows, a few further developments concerning this group may be added here, valuable in their own right as well. We first show how to lay the foundations of the treatment of the group using the icosahedral coordinates \(z_1\), \(z_2\), \(z_3\) introduced on \Go{en-f-FR2-263}{p. 263}. The invariant forms of the ternary icosahedral group generated by the substitutions \(\mathbf{S}\) and \(\mathbf{T}\) (cf. \Go{en-eq-654-1}{(1)} on \Go{en-f-FR2-263}{p. 263}) are given in other notation on \Go{en-f-FR2-164}{p. 164}. The two lowest forms are of the second and sixth degrees and, written in \(z_1\), \(z_2\), \(z_3\), take the following forms:
\[\EqKey{en-eq-704-1}z_1z_3+z_2^{2},\quad z_1^{3}z_3^{3}-(z_1^{5}+z_3^{5})z_2-2z_1^{2}z_2^{2}z_3^{2}+8z_1z_2^{4}z_3.\tag{1}\]

Since the Valentiner group contains the icosahedral group \(\mathfrak{G}_{60}\) generated by \(\mathbf{S}\) and \(\mathbf{T}\), its irreducible form of the sixth degree, written in icosahedral coordinates \(z_1\), \(z_2\), \(z_3\), must be expressible as the sum of the second form \Go{en-eq-704-1}{(1)} and the cube of the first form \Go{en-eq-704-1}{(1)} multiplied by a constant \(a\) still to be determined. Thus it has the form
\[\EqKey{en-eq-705-2}(1+a)z_1^{3}z_3^{3}-(z_1^{5}+z_3^{5})z_2+(3a-2)z_1^{2}z_2^{2}z_3^{2}+(3a+8)z_1z_2^{4}z_3+az_2^{6}.\tag{2}\]
The Valentiner group contains a second icosahedral \(\mathfrak{G}_{60}'\), which is not conjugate to the first \(\mathfrak{G}_{60}\) and has in common with it the cyclic divisor \(\mathfrak{G}_{5}\) generated by \(\mathbf{S}\). If we start from the second \(\mathfrak{G}_{60}'\) in its ternary form with the corresponding coordinates \(z_1'\), \(z_2'\), \(z_3'\), its forms are the ones written in \(z_1'\), \(z_2'\), \(z_3'\). The invariant \Go{en-eq-705-2}{(2)} of the sixth degree of the Valentiner group then necessarily has, possibly up to a constant factor, the form
\[\EqKey{en-eq-705-3}\begin{gathered}(1+a')z_1'^{3}z_3'^{3}-(z_1'^{5}+z_3'^{5})z_2'+(3a'-2)z_1'^{2}z_2'^{2}z_3'^{2}\\ +(3a'+8)z_1'z_2'^{4}z_3'+a'z_2'^{6}.\end{gathered}\tag{3}\]
\NFolio{FR2}{287}Both systems share the coordinate triangle, since it is the triangle of poles of the substitution \(\mathbf{S}\). Hence there is a substitution
\[\EqKey{en-eq-705-4}z_1'=\alpha z_1,\quad z_2'=\beta z_2,\quad z_3'=\gamma z_3\tag{4}\]
that takes form \Go{en-eq-705-3}{(3)} into form \Go{en-eq-705-2}{(2)} multiplied by a constant \(b\). This holds if and only if the following six equations hold:
\[\EqKey{en-eq-705-5}\left\{\begin{aligned}(1+a')\alpha^{3}\gamma^{3}&=b(1+a),\\ \alpha^{5}\beta=\gamma^{5}\beta&=b,\\ (3a'-2)\alpha^{2}\beta^{2}\gamma^{2}&=b(3a-2),\\ (3a'+8)\alpha\beta^{4}\gamma&=b(3a+8),\\ a'\beta^{6}&=ba.\end{aligned}\right.\tag{5}\]
From these equations we are to determine \(a\), \(a'\), \(b\), \(\alpha\), \(\beta\), \(\gamma\).

Neither constant \(a\), \(a'\) vanishes, that is, the second form \Go{en-eq-704-1}{(1)} is not already a form of the Valentiner group\Fn{This is easy to check from \Go{en-eq-705-5}{(5)}. If one of the numbers \(a\), \(a'\) were zero, the other would vanish as well, since neither \(\beta\) nor \(b\) vanishes. It is then easy to see from \Go{en-eq-705-5}{(5)} that substitution \Go{en-eq-705-4}{(4)} is a power of \(\mathbf{S}\).}. Eliminating \(b\) leads to the equations
\[\EqKey{en-eq-706-6}\left\{\begin{aligned}a(a'+1)\alpha^{3}\gamma^{3}&=\beta^{6}a'(a+1),\\ a(3a'-2)\alpha^{2}\gamma^{2}&=\beta^{4}a'(3a-2),\\ a(3a'+8)\alpha\gamma&=\beta^{2}a'(3a+8),\\ a\alpha^{5}=a\gamma^{5}&=a'\beta^{5}.\end{aligned}\right.\tag{6}\]
If we write the number \(\alpha\gamma\cdot\beta^{-2}\) as \(\delta\) for short, the first three equations \Go{en-eq-706-6}{(6)} become
\[\EqKey{en-eq-706-7}\left\{\begin{aligned}aa'(\delta^{3}-1)+a\delta^{3}-a'&=0,\\ 3aa'(\delta^{2}-1)-2a\delta^{2}+2a'&=0,\\ 3aa'(\delta-1)+8a\delta-8a'&=0.\end{aligned}\right.\tag{7}\]
Since \(a\), \(a'\), \(aa'\) do not vanish, these give the following equation for \(\delta\):
\[\begin{vmatrix}\delta^{3}-1, & \delta^{3}, & -1\\ 3(\delta^{2}-1), & -2\delta^{2}, & 2\\ 3(\delta-1), & 8\delta, & -8\end{vmatrix}=0.\]
Expanded, it takes the form
\[10\delta(\delta-1)^{2}(4\delta^{2}+7\delta+4)=0.\tag{8}\]
Since \(\alpha\), \(\beta\), \(\gamma\) do not vanish, \(\delta\) is also nonzero. The solution \(\delta=1\) is unusable as well. For since we allowed a factor \(b\) to appear when we applied substitution \Go{en-eq-705-4}{(4)}, we are free to choose one of the coefficients \(\alpha\), \(\beta\), \(\gamma\). Let us set \(\beta=1\). Since \NFolio{FR2}{288}for \(\delta=1\) equation \Go{en-eq-706-7}{(7)} gives the equality \(a'=a\), we have from \Go{en-eq-706-6}{(6)} and \(\delta=1\) that
\[\alpha^{5}=1,\quad \gamma^{5}=1,\quad \alpha\gamma=1,\quad \alpha=\varepsilon^{\nu},\quad \gamma=\varepsilon^{-\nu}\]
so substitution \Go{en-eq-705-4}{(4)} would again be a power of \(\mathbf{S}\). All that remains for \(\delta\), then, are the two roots of the quadratic equation
\[4\delta^{2}+7\delta+4=0.\tag{9}\]
There had to be 2 values of \(\delta\), since we left open which of the two icosahedral groups containing \(\mathbf{S}\) was to come first as \(\mathfrak{G}_{60}\). We settle the matter by choosing the solution
\[\delta=\frac{-7+i\sqrt{15}}{8}=\frac{1}{4}\overline{\eta}^{2}.\tag{10}\]
Solving the three linear equations \Go{en-eq-706-7}{(7)} for \(aa'\), \(a\), \(a'\) further gives
\[aa':a:a'=8\delta:3(4\delta+5):3\delta(5\delta+4)\]
from which we conclude that
\[a=\frac{8}{3(5\delta+4)}=\frac{5\eta-4}{9},\quad a'=\frac{8\delta}{3(4\delta+5)}=\frac{5\overline{\eta}-4}{9}.\tag{11}\]

As already noted, we may choose \(\beta\) arbitrarily. We define \(\beta\) by the first of the following equations, and the rest follow easily:
\[\EqKey{en-eq-707-12}\beta=-\tfrac{1}{2}\eta,\quad \alpha\gamma=\beta^{2}\delta=\tfrac{1}{4}\eta^{2}\cdot\tfrac{1}{4}\overline{\eta}^{2}=1.\tag{12}\]
Using the value \(a'\), we further find
\[a'\beta^{5}=-\frac{5\overline{\eta}-4}{9}\cdot\frac{5\eta+28}{32}=\frac{5\eta-4}{9}=a\]
so the last equations of \Go{en-eq-706-6}{(6)}, together with \Go{en-eq-707-12}{(12)}, give
\[\alpha^{5}=1,\quad \gamma^{5}=1,\quad \alpha\gamma=1,\quad \alpha=\varepsilon^{\nu},\quad \gamma=\varepsilon^{-\nu}.\tag{13}\]
Substitution \Go{en-eq-705-4}{(4)} still serves our purpose if we multiply it by \(\mathbf{S}^{-\nu}\). This means we may set \(\alpha=1\), \(\gamma=1\). We have thus proved the theorem: \emph{In the two icosahedral coordinate systems \(z_1\), \(z_2\), \(z_3\) and \(z_1'\), \(z_2'\), \(z_3'\), the invariant form of the sixth degree of the Valentiner group is to be written in the forms}
\[\EqKey{en-eq-707-14}\left\{\begin{aligned}F(z_1, z_2, z_3)&=5(\eta+1)z_1^{3}z_3^{3}-9(z_1^{5}+z_3^{5})z_2\\ &\quad+15(\eta-2)z_1^{2}z_2^{2}z_3^{2}+15(\eta+4)z_1z_2^{4}z_3+(5\eta-4)z_2^{6},\\ F'(z_1', z_2', z_3')&=5(\overline{\eta}+1)z_1'^{3}z_3'^{3}-9(z_1'^{5}+z_3'^{5})z_2'\\ &\quad+15(\overline{\eta}-2)z_1'^{2}z_2'^{2}z_3'^{2}+15(\overline{\eta}+4)z_1'z_2'^{4}z_3'+(5\overline{\eta}-4)z_2'^{6}\end{aligned}\right..\tag{14}\]
\NFolio{FR2}{289}\emph{The two coordinate systems are related by the transformation}
\[z_1'=z_1,\quad z_2'=-\tfrac{1}{2}\eta z_2,\quad z_3'=z_3\tag{15}\]
\emph{which, for the forms} \Go{en-eq-707-14}{(14)}, \emph{has the relation}
\[F'(z_1', z_2', z_3')=-\tfrac{1}{2}\eta F(z_1, z_2, z_3)\tag{16}\]
\emph{as a consequence.}

Since the coefficients in the two forms \Go{en-eq-707-14}{(14)} are complex conjugates, we can also give the curve of the sixth degree \(F(z_1, z_2, z_3)=0\) by the equation \(F'(\overline{z}_1, \overline{z}_2, \overline{z}_3)=0\), where \(\overline{z}\) denotes the complex conjugate of \(z\). The substitution
\[\EqKey{en-eq-708-17}\overline{z}_1=z_1',\quad \overline{z}_2=-\tfrac{1}{2}\eta z_2',\quad \overline{z}_3=z_3'\tag{17}\]
which we can also write as
\[\EqKey{en-eq-708-18}z_1'=\overline{z}_1,\quad z_2'=-\tfrac{1}{2}\overline{\eta}\,\overline{z}_2,\quad z_3'=\overline{z}_3\tag{18}\]
takes the left side of the latter equation back to the left side of \(F(z_1, z_2, z_3)=0\), up to the factor \(-\tfrac{1}{2}\eta\). \emph{In} \Go{en-eq-708-17}{(17)} \emph{or} \Go{en-eq-708-18}{(18)} \emph{we have thus recovered a ``reflection'' that carries the curve of the sixth degree into itself and transforms the two icosahedral groups \(\mathfrak{G}_{60}\) and \(\mathfrak{G}_{60}'\) into one another.}

Incidentally, we can define a \emph{symmetric} icosahedral coordinate system by introducing new coordinates \(x\), \(y\), \(z\) through the transformation
\[x=-i\sqrt{3}z_1,\quad y=\theta z_2,\quad z=-i\sqrt{3}z_3.\tag{19}\]
The reflection \Go{en-eq-708-17}{(17)} then takes the simple form
\[x'=-\overline{x},\quad y'=-\overline{y},\quad z'=-\overline{z}\tag{20}\]
from which we see that the form \(F\) must have real coefficients in \(x\), \(y\), \(z\). \emph{In fact, when we multiply the form \(F\) by the constant factor \(9(\eta-2)\) and convert to the symmetric icosahedral coordinates \(x\), \(y\), \(z\), it becomes the form of the sixth degree}
\[10x^{3}z^{3}-9(x^{5}+z^{5})y-45x^{2}y^{2}z^{2}-135xy^{4}z+27y^{6}\tag{21}\]
\emph{with real rational integer coefficients.} Here, then, we have a counterpart to the inflection triangle coordinates for Klein's group, in which the form of the fourth degree of the \(\mathfrak{G}_{168}\) likewise has real integer coefficients. On the other hand, expressing the Valentiner group in icosahedral coordinates requires the further adjunction of the fifth root of unity \(\varepsilon\).

\Head{\SecKey{2.3-s15}\HeadMark{2.3-h710}{§ 15. Use of Canonical Coordinates}§ 15. Use of Canonical Coordinates.}
We have just used the icosahedral coordinates as a new way to obtain the Valentiner group and its invariant of the sixth degree. There is an equally interesting way to reach the same \NFolio{FR2}{290}goal, starting from the conjugate divisors \(\mathfrak{G}_{36}\) of the collineation group \(\mathfrak{G}_{360}\). Each of these divisors \(\mathfrak{G}_{36}\) contained a commutative normal divisor \(\mathfrak{G}_{9}\) made up of four cyclic \(\mathfrak{G}_{3}\), two from each of the two systems of conjugate \(\mathfrak{G}_{3}\).

With the \(\mathfrak{G}_{36}\) we come to the familiar theory \emph{of the syzygetic pencil of curves of the third degree}\Fn{Cf., for example, ``Enzyklop. der math. Wiss.,'' vol. 3, part 2, p. 493. In the first chapter of the next part we return to this pencil in greater detail.} and of the \Sp{Hessian} collineation group \(\mathfrak{G}_{216}\), which carries the pencil and its nine base points (the points of inflection of the curves in the pencil) into themselves. Each curve is invariant under a \(\mathfrak{G}_{18}\) and is one of 12 conjugate curves that undergo the permutations of a tetrahedral group under the \(\mathfrak{G}_{216}\). Four curves of the pencil split into the four trilaterals of inflection lines, and four curves are equianharmonic. They correspond to the four vertices and the four face centers of the tetrahedron. Six curves of the pencil are harmonic. These correspond to the six edge midpoints of the tetrahedron. Each harmonic curve of the pencil is carried into itself precisely by a collineation \(\mathfrak{G}_{36}\) of the kind occurring in the Valentiner group, and is one of six conjugate curves within the \Sp{Hessian} group\Fn{Within the Valentiner \(\mathfrak{G}_{360}\), which has intersection \(\mathfrak{G}_{36}\) with the \Sp{Hessian} group, the harmonic curve is of course one of ten conjugate curves.}.

These facts are only mentioned in passing here. If we want to verify them, say in octahedral coordinates, we can start from the \(\mathfrak{G}_{36}\) generated by the first two of the following substitutions:
\[\left\{\begin{gathered}U=\begin{pmatrix}0, & 1, & 0\\ 0, & 0, & 1\\ 1, & 0, & 0\end{pmatrix},\quad W=\begin{pmatrix}\tfrac{1}{2}, & \tfrac{1}{2}\theta, & -\tfrac{1}{2},\\ -\tfrac{1}{2}\overline{\theta}, & 0, & -\tfrac{1}{2}\overline{\theta}\\ -\tfrac{1}{2}, & \tfrac{1}{2}\theta, & \tfrac{1}{2}\end{pmatrix},\\ U'=\begin{pmatrix}\frac{1}{2}, & \frac{1+\sqrt{5}}{4}\varrho^{2}, & \frac{1-\sqrt{5}}{4}\varrho\\[7pt] \frac{1-\sqrt{5}}{4}\varrho^{2}, & \frac{1}{2}\varrho, & \frac{1+\sqrt{5}}{4}\\[7pt] \frac{1+\sqrt{5}}{4}\varrho, & \frac{1-\sqrt{5}}{4} & \frac{1}{2}\varrho^{2}\end{pmatrix}\end{gathered}\right..\tag{1}\]
The first and third substitutions are of period 3 and commute. The second substitution is of period 4, and we have
\[W\cdot U\cdot W^{-1}=U',\quad W\cdot U'\cdot W^{-1}=U^{-1}.\]
Thus \(W\) belongs to the normalizer of the commutative \(\mathfrak{G}_{9}\) consisting of the substitutions \(U^{\alpha}\cdot U'^{\beta}\), so adjoining \(W\) to the \(\mathfrak{G}_{9}\) \NFolio{FR2}{291}generates the divisor \(\mathfrak{G}_{36}\). The triangles of poles of \(U\) and \(U'\) are given by setting the two reducible cubic forms
\[\left\{\begin{aligned}\Delta_1&=x_1^{3}+x_2^{3}+x_3^{3}-3x_1x_2x_3,\\ \Delta_2&=-\eta(x_1^{3}+x_2^{3}+x_3^{3})-3(x_1^{2}x_2+x_1^{2}x_3+x_2^{2}x_1+\cdots+x_3^{2}x_2)\\ &\quad+6x_1x_2x_3\end{aligned}\right.\tag{2}\]
equal to zero. From these we get the equation of the syzygetic pencil in the form
\[\varkappa\Delta_1+\lambda\Delta_2=0.\tag{3}\]
Without much calculation we can express the last two trilaterals of inflection lines of the pencil, and hence the triangles of poles of the substitutions \(U\cdot U'\) and \(U^{2}\cdot U'\), by setting the forms
\[\left\{\begin{aligned}\Delta_3&=-\left(2+(1-\sqrt{5})\varrho\right)\Delta_1-\Delta_2,\\ \Delta_4&=-\left(2+(1+\sqrt{5})\varrho^{2}\right)\Delta_1-\Delta_2\end{aligned}\right.\tag{4}\]
equal to zero. We will leave this here and use what we have established to set up a new way to obtain the Valentiner group and its invariant form of the sixth degree.

Every plane curve of the third degree admits 18 collineations into itself. To express them, \Sp{Klein}\Fn{Cf. the details in ``Ges. Abh.'' III, p. 217, or ``Modulfunkt.'' II, 246} uses a ``canonical coordinate system'' \(z_1\), \(z_2\), \(z_3\) in which the curve has the equation
\[z_1^{2}z_3-4z_2^{3}+g_2z_2z_3^{2}+g_3z_3^{3}=0\tag{5}\]
where \(g_2\) and \(g_3\), up to numerical factors, are the two Aronhold invariants of the fourth and sixth degrees in the coefficients of the ternary cubic form originally chosen at will. In the \emph{harmonic} case in particular, \(g_3=0\), so the curve of the third degree is given by
\[\EqKey{en-eq-714-6}z_1^{2}z_3-4z_2^{3}+g_2z_2z_3^{2}=0.\tag{6}\]
To simplify the formulas without changing the coordinate triangle, we make the further transformation
\[z_1=y_3\sqrt{2i\sqrt{3}g_2\sqrt{g_2}},\quad z_2=y_1\sqrt{g_2},\quad z_3=y_2 2i\sqrt{3}\tag{7}\]
and keep the name ``canonical coordinates'' for the \(y\) as well. Dropping a constant factor common to all terms, equation \Go{en-eq-714-6}{(6)} becomes
\[\EqKey{en-eq-714-8}y_1^{3}+3y_1y_2^{2}+3y_2y_3^{2}=0.\tag{8}\]

Below we will give a very simple passage from the ternary form on the left here,
\[\EqKey{en-eq-715-9}f=y_1^{3}+3y_1y_2^{2}+3y_2y_3^{2}\tag{9}\]
\NFolio{FR2}{292}to the invariant form of the sixth degree of the Valentiner group. The reason we touch only briefly here on this way of constructing the Valentiner group is that even to write down the whole \(\mathfrak{G}_{36}\) of collineations carrying curve \Go{en-eq-714-8}{(8)} into itself, we must adjoin new and cumbersome numerical irrationalities. If we take one of the four trilaterals of inflection lines as the coordinate triangle, the equation of the curve takes the familiar Hesse form, and then the collineation \(\mathfrak{G}_{18}\) can indeed be expressed with extraordinary simplicity\Fn{Cf. ``Modulfunkt.'' II, 251 ff., and below, \Go{en-f-FR2-335}{pp. 335} ff.}. Now the \Sp{Hessian} form \(h\) of \(f\) divided by 216 is given by
\[h=y_1^{2}y_2-y_1y_3^{2}-y_2^{3}\tag{10}\]
so the syzygetic pencil is given by
\[\EqKey{en-eq-715-11}\varkappa f+\lambda h=\varkappa(y_1^{3}+3y_1y_2^{2}+3y_2y_3^{2})+\lambda(y_1^{2}y_2-y_1y_3^{2}-y_2^{3})=0.\tag{11}\]
We readily determine the four curves \Go{en-eq-715-11}{(11)} that split into the trilaterals of inflection lines by requiring the left side of \Go{en-eq-715-11}{(11)} to have a linear factor \((y_1-\mu y_2)\). For \(\mu\) we find a biquadratic equation that gives the four inflection lines through the point of inflection \((0, 0, 1)\). We choose a root \(\mu\) and get an inflection triangle whose sides are given by
\[\EqKey{en-eq-715-12}\left\{\begin{gathered}\sqrt{3+2\sqrt{3}}\,y_1-\sqrt{3}y_2=0,\\ \sqrt[4]{-3+2\sqrt{3}}\,y_1+\sqrt[4]{3}\sqrt[4]{3+2\sqrt{3}}\,y_2\pm\sqrt{3}y_3=0\end{gathered}\right..\tag{12}\]
In fact, multiplying these three equations gives an equation of the form \Go{en-eq-715-11}{(11)}:
\[\sqrt{3}(y_1^{3}+3y_1y_2^{2}+3y_2y_3^{2})+3\sqrt{3+2\sqrt{3}}(y_1^{2}y_2-y_1y_3^{2}-y_2^{3})=0.\]
To put the equation of the curve of the third degree into Hesse form, we must introduce as new coordinates the left sides of equations \Go{en-eq-715-12}{(12)} multiplied by suitable constants. As we see, actually writing down the \(\mathfrak{G}_{18}\) requires adjoining new irrationalities.

In view of this, we confine what follows to deriving the invariant form of the sixth degree of the Valentiner group. The ternary cubic form \(f\), written at first with arbitrary coefficients, has a family of covariants of the sixth degree in the variables and the eighth degree in the coefficients. Let \(h\) be the \Sp{Hessian} form and let \(g\) denote the \Sp{Hessian} determinant of the given ground form \(f\) bordered by the first partial \NFolio{FR2}{293}derivatives of \(h\), namely
\[g=\begin{vmatrix}\frac{\partial^{2}f}{\partial y_1^{2}}, & \frac{\partial^{2}f}{\partial y_1\partial y_2}, & \frac{\partial^{2}f}{\partial y_1\partial y_3}, & \frac{\partial h}{\partial y_1}\\[7pt] \frac{\partial^{2}f}{\partial y_2\partial y_1}, & \frac{\partial^{2}f}{\partial y_2^{2}}, & \frac{\partial^{2}f}{\partial y_2\partial y_3}, & \frac{\partial h}{\partial y_2}\\[7pt] \frac{\partial^{2}f}{\partial y_3\partial y_1}, & \frac{\partial^{2}f}{\partial y_3\partial y_2}, & \frac{\partial^{2}f}{\partial y_3^{2}}, & \frac{\partial h}{\partial y_3}\\[7pt] \frac{\partial h}{\partial y_1}, & \frac{\partial h}{\partial y_2}, & \frac{\partial h}{\partial y_3}, & 0\end{vmatrix}.\tag{13}\]
We have in \(g\) a first covariant of the stated degrees. Using the Aronhold invariant \(S\) of the fourth degree (in the coefficients), we find the family of covariants in the form
\[\EqKey{en-eq-716-14}\varkappa g+\lambda Sfh.\tag{14}\]

For our form \Go{en-eq-715-9}{(9)} with numerical coefficients, the invariant \(S\) is likewise numerical and need not be considered further. Up to a constant factor, the form \(g\) is given by
\[\left\{\begin{aligned}g&=y_3^{6}-9y_3^{4}y_1y_2-y_3^{2}(8y_1^{4}-30y_1^{2}y_2^{2}-6y_2^{4})\\ &\quad-y_1y_2(y_1^{4}-6y_1^{2}y_2^{2}+21y_2^{4})\end{aligned}\right..\tag{15}\]
For the ``irreducible'' form \(F\) of the sixth degree of the Valentiner group contained in family \Go{en-eq-716-14}{(14)}, we may set \(\varkappa=1\). Writing \(\lambda S=-\mu\) then gives the following expression with only one unknown quantity \(\mu\) left:
\[\left\{\begin{aligned}F&=y_3^{6}+(3\mu-9)y_3^{4}y_1y_2+30y_3^{2}y_1^{2}y_2^{2}-(2\mu-6)y_1^{3}y_2^{3}\\ &+y_3^{2}\left((\mu-8)y_1^{4}+(3\mu+6)y_2^{4}\right)-y_1y_2\left((\mu+1)y_1^{4}-(3\mu-21)y_2^{4}\right).\end{aligned}\right.\tag{16}\]

To determine \(\mu\), observe that the \(\mathfrak{G}_{36}\) contains the substitution of period 4
\[\EqKey{en-eq-718-17}y_1'=iy_1,\quad y_2'=-iy_2,\quad y_3'=y_3.\tag{17}\]
The cyclic \(\mathfrak{G}_{4}\) that it generates is its own normalizer in the \(\mathfrak{G}_{36}\). In the Valentiner group, by contrast, it has a dihedral \(\mathfrak{G}_{8}\) as normalizer, which also contains four substitutions of period 2 that transform substitution \Go{en-eq-718-17}{(17)} into its inverse. They therefore carry vertex \((0, 0, 1)\) of the coordinate triangle into itself and interchange the other two vertices, so in unimodular notation they have the form
\[y_1'=\alpha y_2,\quad y_2'=\alpha^{-1}y_1,\quad y_3'=y_3.\tag{18}\]
\NFolio{FR2}{294}The two biquadratic forms
\[(\mu-8)y_1^{4}+3(\mu+2)y_2^{4},\quad (\mu+1)y_1^{4}-3(\mu-7)y_2^{4}\tag{19}\]
must therefore be absolutely invariant under this substitution. This gives the two equations
\[\EqKey{en-eq-718-20}(\mu-8)\alpha^{4}=3(\mu+2),\quad (\mu+1)\alpha^{4}+3(\mu-7)=0.\tag{20}\]
Eliminating \(\alpha\) gives for \(\mu\) the quadratic equation
\[(\mu+1)(\mu+2)+(\mu-7)(\mu-8)=0\]
with the two solutions
\[\EqKey{en-eq-718-21}\mu=3\pm 2i\sqrt{5}.\tag{21}\]
There are thus two essentially different choices for the canonical coordinate system. We prefer the upper sign in \Go{en-eq-718-21}{(21)} and determine one of the four corresponding values of \(\alpha\) from \Go{en-eq-718-20}{(20)}:
\[\mu=3+2i\sqrt{5},\quad \alpha=\frac{\sqrt{2-i\sqrt{5}}}{\sqrt[4]{3}}.\tag{22}\]
This gives the following theorem: \emph{In canonical coordinates the invariant form of the sixth degree of the Valentiner group takes the form}
\[\left\{\begin{aligned}F&=y_3^{6}+6i\sqrt{5}y_1y_2y_3^{4}+30y_1^{2}y_2^{2}y_3^{2}-4i\sqrt{5}y_1^{3}y_2^{3}\\ &\quad+\left((-5+2i\sqrt{5})y_1^{4}+3(5+2i\sqrt{5})y_2^{4}\right)y_3^{2}\\ &\quad-y_1y_2\left((4+2i\sqrt{5})y_1^{4}+3(4-2i\sqrt{5})y_2^{4}\right),\end{aligned}\right.\tag{23}\]
\emph{and the Valentiner group itself arises from the collineation group \(\mathfrak{G}_{36}\) by adjoining the substitution of period \(2\)}
\[y_1'=\frac{\sqrt{2-i\sqrt{5}}}{\sqrt[4]{3}}y_2,\quad y_2'=\frac{\sqrt{2+i\sqrt{5}}}{\sqrt{3\sqrt{3}}}y_1,\quad y_3'=y_3.\]

For further details on the Valentiner group, see the paper by \Sp{Wiman} mentioned on \Go{en-f-FR2-279}{p. 279}, the \Sp{author}'s account in ``Autom. Funkt.'' II, 617 ff., and especially the investigations by \Sp{Gerbaldi} cited on \Go{en-f-FR2-273}{p. 273}.

\selectlanguage{english}\frenchspacing
\UnitStart{2.4}{PART TWO, CHAPTER 4}{2.4. The Form Problem of the Valentiner Group and the General Equation of the Sixth Degree}
\Source{Braunschweig: Vieweg, 1926, pp.~295--329}
\PaperTitle{\NFolio{FR2}{295}Chapter Four.\NL The Form Problem of the Valentiner Group and the General Equation of the Sixth Degree.}
\Head{\SecKey{2.4-s1}\HeadMark{2.4-h720}{§ 1. The Form Problem of the Valentiner Group and the Resolvent of the Sixth Degree}§ 1. The Form Problem of the Valentiner Group and the Resolvent of the Sixth Degree.}
We set up the form problem of the Valentiner group in the usual way. \emph{Suppose, for example, that we prescribe four values satisfying relation} \Go{en-eq-702-8}{(8)} on \Go{en-f-FR2-286}{p. 286} \emph{for the forms \(F\), \(\Phi\), \(\Psi\), \(X\). Find either the corresponding values \(x_1\), \(x_2\), \(x_3\) themselves or just their ratios \(x_1:x_2:x_3\).} The first problem has 1080 solutions, all expressible in terms of any one of them by the substitutions of the Valentiner group \(\mathfrak{G}_{1080}\). The second problem amounts to finding a point \((x_1, x_2, x_3)\) in the coordinate plane of the \(x\) that corresponds to the given values \(F\), \(\Phi\), \(\Psi\), \(X\). This problem has 360 solutions, and all 360 points come from any one of them by the collineations of the Valentiner group \(\mathfrak{G}_{360}\). Once this problem is solved, solving the more general problem only requires extracting a cube root.

The lowest resolvents of the stated problem are first of all \emph{two resolvents of the sixth degree}, belonging to the two systems of six conjugate icosahedral groups each. Next comes \emph{a resolvent of the tenth degree}, belonging to the ten conjugate divisors \(\mathfrak{G}_{36}\). Finally there are \emph{two resolvents of the \(15\)th degree}, supplied by the two systems of octahedral groups. \Sp{Gerbaldi} carried out most extensive calculations on all these resolvents. He succeeded in giving the resolvents of the sixth and tenth degrees in their final form (in §§ 44 and 55 of his papers). The case \(F=0\) proved accessible to the theory of functions and was investigated exhaustively by the \Sp{author} and presented in detail in ``Autom. Funkt.'' II, 553 ff. \emph{This is the transformation of the third degree of the automorphic functions that belong to the limit-circle group of signature} \((0,\penalty300  3; 2,\penalty300  4,\penalty300  5)\)\emph{.} It was this group that gave us our entry into the theory of the Valentiner group above (\Go{en-f-FR2-241}{pp. 241} ff.). In particular, in the case \(F=0\) the resolvent of the tenth degree gives the ``transformation equation'' for the \emph{third} degree of transformation. It has two resolvents of the sixth degree as its lowest resolvents. The work cited gives not only these equations of the tenth and sixth degrees but also the two resolvents of the \(15\)th degree, all fully calculated. The fact that these equations could be obtained by algebraic methods alone, without using transcendental methods, rests on the circumstance that all three cases involved congruence groups of genus \(p=0\).

\NFolio{FR2}{296}The simplest forms of the divisors \(\mathfrak{G}_{60}\) are the two systems of six icosahedral forms \(\varphi\) and \(\overline{\varphi}\) each. But, by \Go{en-f-FR2-272}{pp. 272} ff., it is only the cubes of the forms of each system that are permuted by the substitutions of the Valentiner group, and their permutations form the alternating \(\mathfrak{G}_{360}\) of degree six. Thus the two simplest resolvents of the sixth degree are the equations for the third powers of the icosahedral forms \(\varphi\), \(\overline{\varphi}\) of the two systems. It will suffice to set up the equation satisfied by the cubes of the forms \(\varphi\) given in \Go{en-eq-673-1}{(1)} on \Go{en-f-FR2-272}{p. 272}. To do so, express the power sums of the six forms \(\varphi\) for degrees divisible by 3 in terms of, say, the forms \(F\), \(\Phi\), \(\Psi\) introduced on \Go{en-f-FR2-284}{pp. 284} ff. The coefficients of the resolvent can then be calculated from the power sums of the cubes \(\varphi_1^{3}\), \(\varphi_2^{3}\), \(\cdots\) as in \GoV{I}{en-f-FR1-102}{I, 102}. We have the following theorem: \emph{One of the two resolvents of the sixth degree of the form problem of the Valentiner group, namely the equation of the sixth degree satisfied by the cubes of the icosahedral forms \(\varphi\), takes the following form if \(Z\) denotes the unknown:}
\[\EqKey{en-eq-723-1}\begin{aligned}Z^{6}&+6(\eta+2)FZ^{5}+\left(\tfrac{3}{2}(\eta-3)\Phi+6(11\eta+1)F^{2}\right)Z^{4}-\left(3(\eta+15)\Phi F\right.\\ &\left.-4(51\eta-55)F^{3}\right)Z^{3}-\left(\tfrac{3}{16}(11\eta+1)\Phi^{2}+\tfrac{3}{2}(29\eta+39)\Phi F^{2}\right.\\ &\left.-3(53\eta-145)F^{4}\right)Z^{2}+\left(\tfrac{1}{16}\Psi+\tfrac{3}{16}(123\eta-127)\Phi^{2}F\right.\\ &\left.-16(7\eta+5)\Phi F^{3}\right)Z+\Phi^{3}=0.\end{aligned}\tag{1}\]

The calculation needed to obtain this resolvent was by no means short, so a comparison with the resolvent previously calculated by \Sp{Gerbaldi} is desirable. For that purpose we use equation \Go{en-eq-699-4}{(4)} on \Go{en-f-FR2-285}{p. 285} to introduce the form \(\boldsymbol{\Phi}\) in place of \(\Phi\) and for uniformity write \(\boldsymbol{F}\) in place of \(F\), while retaining \(\Psi\). Resolvent \Go{en-eq-723-1}{(1)} then takes the form
\[\EqKey{en-eq-724-2}\begin{aligned}Z^{6}&+6(\eta+2)\boldsymbol{F}\cdot Z^{5}-\left(\tfrac{9}{4}(\eta-2)\boldsymbol{\Phi}-66\eta\boldsymbol{F}^{2}\right)Z^{4}-\left(\tfrac{9}{5}(2\eta-31)\boldsymbol{F}\boldsymbol{\Phi}\right.\\ &\left.-\tfrac{8}{5}(114\eta-157)\boldsymbol{F}^{3}\right)Z^{3}-\left(\tfrac{81}{80}(2\eta+3)\boldsymbol{\Phi}^{2}-\tfrac{27}{5}(8\eta+17)\boldsymbol{\Phi}\boldsymbol{F}^{2}\right.\\ &\left.-\tfrac{12}{5}(34\eta-169)\boldsymbol{F}^{4}\right)Z^{2}+\left(\tfrac{1}{16}\Psi+\tfrac{81}{80}(31\eta-1)\boldsymbol{\Phi}^{2}\boldsymbol{F}\right.\\ &\left.+\tfrac{3}{10}(169\eta+919)\boldsymbol{\Phi}\boldsymbol{F}^{3}-\tfrac{1}{5}(835\eta-207)\boldsymbol{F}^{5}\right)Z\\ &+\left(\tfrac{3}{20}(\eta-8)\boldsymbol{\Phi}+\tfrac{2}{5}(\eta+2)\boldsymbol{F}^{2}\right)^{3}=0.\end{aligned}\tag{2}\]
To get Gerbaldi's notation, we introduce the forms \(A\) and \(H\) and the irrationality \(c\) by the definitions
\[A=-2\boldsymbol{F},\quad H=-\tfrac{9}{2}\boldsymbol{\Phi},\quad c=\tfrac{1}{2}\eta.\tag{3}\]
Equation \Go{en-eq-724-2}{(2)} then takes the form
\[\EqKey{en-eq-724-4}\begin{aligned}Z^{6}&-6(c+1)AZ^{5}+\left((c-1)H+33cA^{2}\right)Z^{4}-\left(\tfrac{1}{5}(4c-31)AH\right.\\ &\left.+\tfrac{1}{5}(228c-157)A^{3}\right)Z^{3}-\left(\tfrac{1}{20}(4c+3)H^{2}+\tfrac{3}{10}(16c+17)A^{2}H\right.\\ &\left.-\tfrac{3}{20}(68c-169)A^{4}\right)Z^{2}+\left(\tfrac{1}{16}\Psi-\tfrac{1}{40}(62c-1)AH^{2}\right.\\ &\left.+\tfrac{1}{120}(338c+919)A^{3}H+\tfrac{1}{160}(1670c-207)A^{5}\right)Z\\ &+\left(\tfrac{1}{5}(c+1)A^{2}-\tfrac{1}{15}(c-4)H\right)^{3}=0.\end{aligned}\tag{4}\]
\NFolio{FR2}{297}This is indeed the resolvent that Gerbaldi gives in § 44 of his paper. The only difference from equation \Go{en-eq-724-4}{(4)} is one of presentation. Gerbaldi uses the coefficient of the linear term as an invariant form \(G\) of the \(30\)th degree in its own right in place of \(\Psi\). It is clear that we can choose a suitable form from the totality of invariant forms of the \(30\)th degree
\[\EqKey{en-eq-724-5}a\Psi+b\Phi^{2}F+c\Phi F^{3}+dF^{5}\tag{5}\]
as circumstances require.

Since the group of equation \Go{en-eq-724-2}{(2)} is the alternating \(\mathfrak{G}_{360}\), the square root of its discriminant is rationally known. This also follows directly from the theorem following \Go{en-eq-688-10}{(10)} on \Go{en-f-FR2-279}{p. 279}. By that theorem, the product of the differences of the six solutions of our equation of the sixth degree equals, up to a constant factor, the square of the form \(X\) of the \(45\)th degree. The discriminant of the general equation of the sixth degree is known\Fn{Its admittedly very lengthy expression is given, for example, in \Sp{Salmon Fiedler}, ``Algebra der linearen Transformationen,''\Qm{33} 2nd ed., p. 344 (1877).}\Qt{33}{``Algebra of linear transformations''}. In principle there is therefore no difficulty in expressing this discriminant in terms of, say, the forms \(\Psi\), \(\boldsymbol{\Phi}\), \(\boldsymbol{F}\). It must turn out to be the square of a rational expression in these forms. This latter expression then equals the square of the form \(X\) up to a constant factor. In this way we see how to work out relation \Go{en-eq-702-8}{(8)} on \Go{en-f-FR2-286}{p. 286} or \Go{en-eq-695-11}{(11)} on \Go{en-f-FR2-284}{p. 284} explicitly.

One particular accomplishment of Gerbaldi's investigations is that they went all the way to calculating this relation explicitly. It is formula (194) in § 60 of \Sp{Gerbaldi}'s paper. Because of its importance we give the formula here. The symbols \(\boldsymbol{F}\) and \(\boldsymbol{\Phi}\) denote the forms we have called by those names so far. Up to a constant factor, \(\boldsymbol{X}\) is our form of the \(45\)th degree that gives the 45 axes of perspectivity when set equal to zero, and \(\boldsymbol{\Psi}\) is a form of the \(30\)th degree chosen from system \Go{en-eq-724-5}{(5)} as especially suitable for the present purpose\Fn{Thus \(\boldsymbol{\Psi}\) need not be the particular form \Go{en-eq-692-3}{(3)} on \Go{en-f-FR2-280}{p. 280} that we denoted by that symbol above.}. \emph{According to} \Sp{Gerbaldi}'s \emph{calculations, the relation between the forms \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\), \(\boldsymbol{X}\) is then as follows:}
\[\EqKey{en-eq-726-6}\begin{aligned}\boldsymbol{X}^{2}&=\boldsymbol{\Psi}^{3}+3(3^{8}\boldsymbol{\Phi}^{5}-2^{4}\cdot 3^{7}\cdot 5\boldsymbol{\Phi}^{4}\boldsymbol{F}^{2}+2^{4}\cdot 3^{5}\cdot 5\cdot 31\boldsymbol{\Phi}^{3}\boldsymbol{F}^{4}\\ &-2^{7}\cdot 3^{5}\cdot 5\cdot 11\boldsymbol{\Phi}^{2}\boldsymbol{F}^{6}+2^{10}\cdot 3^{5}\cdot 5\boldsymbol{\Phi}\boldsymbol{F}^{8}+2^{13}\cdot 3^{4}\boldsymbol{F}^{10})\boldsymbol{\Psi}\\ &+2^{2}\cdot 3^{6}\boldsymbol{F}(3^{6}\cdot 5\boldsymbol{\Phi}^{7}-2^{2}\cdot 3^{7}\cdot 5\boldsymbol{\Phi}^{6}\cdot\boldsymbol{F}^{2}+2^{4}\cdot 3^{3}\cdot 773\boldsymbol{\Phi}^{5}\boldsymbol{F}^{4}\\ &-2^{6}\cdot 3^{5}\cdot 5\cdot 11\boldsymbol{\Phi}^{4}\boldsymbol{F}^{6}+2^{12}\cdot 3^{2}\cdot 5\cdot 7\boldsymbol{\Phi}^{3}\boldsymbol{F}^{8}-2^{13}\cdot 3^{2}\cdot 5^{2}\boldsymbol{\Phi}^{2}\boldsymbol{F}^{10}\\ &+2^{16}\cdot 3^{2}\cdot 5\boldsymbol{\Phi}\boldsymbol{F}^{12}-2^{18}\cdot 5\boldsymbol{F}^{14}).\end{aligned}\tag{6}\]

\NFolio{FR2}{298}\Head{\SecKey{2.4-s2}\HeadMark{2.4-h727}{§ 2. Special Resolvents of the Sixth Degree}§ 2. Special Resolvents of the Sixth Degree.}
First let us recall the two equations \Go{en-eq-639-3}{(3)} on \Go{en-f-FR2-258}{p. 258}, derived from the two systems then under consideration of conjugate congruence groups of level three and index 6. Following \Go{en-eq-641-1}{(1)} on \Go{en-f-FR2-258}{p. 258}, we can put one of these equations in the form
\[\EqKey{en-eq-728-1}\tau^{3}+3(\eta-3)\tau^{2}-3(2\eta-5)\tau+(3\eta-7)=\frac{144}{5\sqrt{5}}\sqrt{(1-2\eta)L\tau}.\tag{1}\]
The other equation follows from it simply by replacing \(\eta\) with \(\overline{\eta}\). If we then replace \(\overline{\eta}\) by \(1-\eta\) again, we find
\[\EqKey{en-eq-728-2}\tau^{3}-3(\eta+2)\tau^{2}+3(2\eta+3)\tau-(3\eta+4)=\frac{144}{5\sqrt{5}}\sqrt{(2\eta-1)L\tau}.\tag{2}\]

Starting from one of these equations, we introduced the Valentiner group above (\Go{en-f-FR2-259}{pp. 259} ff.) by an argument from the theory of functions that was not altogether simple. We now confirm that argument by going the other way, from resolvent \Go{en-eq-723-1}{(1)} on \Go{en-f-FR2-296}{p. 296} back to one of equations \Go{en-eq-728-1}{(1)} or \Go{en-eq-728-2}{(2)}. The 360-sheeted Riemann surface mentioned repeatedly on \Go{en-f-FR2-259}{pp. 259} ff. corresponds to the curve of the sixth degree \(F=0\). We are therefore concerned here with the ``special resolvent'' contained in the general equation \Go{en-eq-723-1}{(1)} on \Go{en-f-FR2-296}{p. 296} that occurs for \(F=0\) and hence has the form
\[\EqKey{en-eq-729-3}\left\{\begin{gathered}(2Z)^{6}+6(\eta-3)\Phi(2Z)^{4}-3(11\eta+1)\Phi^{2}(2Z)^{2}+2\Psi(2Z)\\ +(4\Phi)^{3}=0.\end{gathered}\right.\tag{3}\]

The quantity \(L\) in \Go{en-eq-728-1}{(1)} and \Go{en-eq-728-2}{(2)} is a function of valence 360 on the curve of the sixth degree \(F=0\). Its zeros coincide four at a time at the 90 sextactic points of the first kind (cf. \Go{en-f-FR2-281}{p. 281}), while its poles lie five at a time at the 72 points of inflection. Thus the rational expression for \(L\) on the curve of the sixth degree is
\[\EqKey{en-eq-730-4}L=c\frac{\Psi^{2}}{\Phi^{5}}\tag{4}\]
where \(c\) is a constant still to be determined.

To construct a function of valence 60 belonging to a first icosahedral divisor \(\mathfrak{G}_{60}\), denote the corresponding icosahedral form of the second degree by \(\varphi_1\). Take, for instance, the first form \Go{en-eq-673-1}{(1)} on \Go{en-f-FR2-272}{p. 272}. The product of the other five icosahedral forms \(\varphi_2\), \(\varphi_3\), \(\cdots\), \(\varphi_6\) also belongs to this divisor. To begin with, independently of \Go{en-eq-728-1}{(1)} and \Go{en-eq-728-2}{(2)}, we define the desired function \(\tau\) of the \(\mathfrak{G}_{60}\) by
\[\EqKey{en-eq-731-5}\tau=\frac{4\varphi_1^{5}}{\overline{\eta}\cdot\varphi_2\varphi_3\varphi_4\varphi_5\varphi_6}.\tag{5}\]
\NFolio{FR2}{299}The 60 zeros of \(\tau\) coincide five at a time at the 12 points of inflection that the icosahedral conic \(\varphi_1=0\) cuts out on the curve of the sixth degree. The 60 poles lie at the remaining 60 points of inflection, which are equivalent only among themselves under the \(\mathfrak{G}_{60}\). Multiplying the numerator and denominator on the right of \Go{en-eq-731-5}{(5)} by \(\varphi_1\) and setting \(\varphi_1^{3}=Z\) as on \Go{en-f-FR2-296}{p. 296}, we have
\[\tau=\frac{4Z^{2}}{\overline{\eta}\Phi},\quad 2Z=-\sqrt{\overline{\eta}\Phi\tau}.\tag{6}\]
Thus by \Go{en-eq-729-3}{(3)} the function \(\tau\) of the icosahedral \(\mathfrak{G}_{60}\) introduced in \Go{en-eq-731-5}{(5)} satisfies the equation
\[\begin{gathered}\overline{\eta}^{3}\Phi^{3}\tau^{3}+6(\eta-3)\Phi\overline{\eta}^{2}\Phi^{2}\tau^{2}-3(11\eta+1)\Phi^{2}\overline{\eta}\Phi\tau+(4\Phi)^{3}\\ =2\Psi\sqrt{\overline{\eta}\Phi\tau}.\end{gathered}\]
Multiply this equation by \(\eta^{3}=-(3\eta+4)\) and then divide by \((4\Phi)^{3}\) to get
\[\tau^{3}-3(\eta+2)\tau^{2}+3(2\eta+3)\tau-(3\eta+4)=\frac{1}{16}\sqrt{(5\eta+28)\frac{\Psi^{2}}{\Phi^{5}}\tau}.\]
If, in place of \Go{en-eq-730-4}{(4)}, we accordingly write more precisely, determining the hitherto unknown constant \(c\),
\[L=-\frac{5^{2}}{2^{16}\cdot 3^{5}}(61\eta-68)\frac{\Psi^{2}}{\Phi^{5}}\tag{7}\]
then the last equation becomes exactly equation \Go{en-eq-728-2}{(2)}, so we do indeed return to the second of the equations of the sixth degree given on \Go{en-f-FR2-258}{p. 258}. That puts the capstone on the account of the Valentiner group we set out to give here.

\Head{\SecKey{2.4-s3}\HeadMark{2.4-h732}{§ 3. Notes on the General Equation of the Sixth Degree}§ 3. Notes on the General Equation of the Sixth Degree.}
Soon after publishing the ``Vorles. über das Ikos.,'' \Sp{Klein} undertook to extend the principles developed there to the solution of the general equations of the sixth and seventh degrees\Fn{Cf. the 1886 paper ``Zur Theorie der allgemeinen Gleichungen sechsten und siebenten Grades,'' Math. Ann., vol. 28, or ``Ges. Abhandl.'' II, 439.}. In both cases he succeeded in defining quaternary substitution groups, of orders \(6!\) and \(\tfrac{1}{2}7!\), isomorphic to the symmetric permutation group of degree 6 and the alternating permutation group of degree 7. These groups were then assigned the role that the icosahedral group played in the solution of the general equation of the fifth degree.

As far as equations of the sixth degree are concerned, these developments became superfluous once the Valentiner group became known. For the general equation of the sixth degree, after adjoining \NFolio{FR2}{300}the square root of the discriminant, the ternary Valentiner group is of course preferable to a quaternary group. Indeed, in his 1905 paper ``Über die Auflösung der allgemeinen Gleichungen fünften und sechsten Grades''\Qm{34}\Qt{34}{``On the solution of the general equations of the fifth and sixth degrees''} (``Ges. Abhandl.'' II, 481), \Sp{Klein} based his treatment of the equation of the sixth degree on the Valentiner group. In doing so he followed the second method developed in his theory of the icosahedron for solving the general equation of the fifth degree, the one based on the icosahedral group in the form of a ternary \(\mathfrak{G}_{60}\) (cf. \Go{en-f-FR2-159}{pp. 159} ff. above). The first task in that method is to start with five independently variable quantities \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_5\), namely the five roots of the general equation of the fifth degree, and construct by a chain of algebraic operations of the simplest possible kind three quantities \(z_1\), \(z_2\), \(z_3\) that undergo the 60 substitutions of the ternary icosahedral group when the \(\alpha\) are subjected to the 60 even permutations. Substituting the calculated \(z_1\), \(z_2\), \(z_3\) into the invariant forms of the ternary \(\mathfrak{G}_{60}\) gives rationally known quantities. Finding \(z_1\), \(z_2\), \(z_3\) from given values of those invariant forms is the ``form problem of the ternary icosahedral \(\mathfrak{G}_{60}\).'' The aim of the algebraic part of the theory of the general equation of the fifth degree was thus to reduce that equation to the form problem of the ternary icosahedral \(\mathfrak{G}_{60}\). The transcendental part of the theory then shows how to solve the form problem by modular functions (cf. \Go{en-f-FR2-98}{pp. 98} ff.).

In the paper just cited, \Sp{Klein} sketched a first approach to extending this theory to the general equation of the sixth degree. The route he took, however, runs into difficulties because cube roots of unity keep turning up where they are unwelcome. The reason is that the Valentiner group is a \(\mathfrak{G}_{360}\) as a collineation group and has order \(3\cdot 360\) as a ternary substitution group, whereas the icosahedral group remains a \(\mathfrak{G}_{60}\) even as a ternary substitution group. Klein also had the idea that overcomes this difficulty. It came from the simple thought of introducing, alongside point coordinates \(x_1\), \(x_2\), \(x_3\) in the plane (say, the octahedral coordinates), \emph{line coordinates} \(u_1\), \(u_2\), \(u_3\) and working accordingly with \emph{mixed forms}.

\Sp{Gordan} took up this idea and developed it in a very extensive paper\Fn{``Über eine Kleinsche Bilinearform,''\Qm{35} Math. Ann., vol. 68 (1910).}\Qt{35}{``On a bilinear form of Klein's''}. In his characteristic way he approached the subject by the symbolic methods of invariant theory, though he did not reach conclusive results. After Gordan, the idea of ``\emph{Klein bilinear forms}'' (which yield ``\emph{Klein connexes}'' when set equal to 0) was taken up by \Sp{Coble}\Fn{``The reduction of the sextic equation to the Valentiner form problem,'' Math. Ann., vol. 70 (1910).}, \NFolio{FR2}{301}and it is to him that credit is due for actually carrying through the algebraic side of our problem by a first route, after exchanging ideas with Klein in person. Coble too is essentially guided by invariant theory. From the standpoint of group theory and geometry he does not yet get far enough to see the true simplicity of the subject. The account that follows grew out of an investigation by the \Sp{author} in the winter of 1924/25, reported in the ``Gött. Nachr.'' of 1925 (meeting of May 15).

Finally, as for the transcendental solution of the form problem for the Valentiner group, and hence of the general equation of the sixth degree, in the special case \(F=0\) it follows directly from the account we chose above (\Go{en-f-FR2-241}{pp. 241} ff.) to introduce the theory of the Valentiner group. We must return to the automorphic functions of the limit-circle group of signature \((0,\penalty300  3; 2,\penalty300  4,\penalty300  5)\), and in ``Autom. Funkt'' II, 553 ff. we find a theory already worked out in detail. The ``transformation equation,'' which reaches degree ten, for transformation of the ``third'' degree provides the resolvent that plays the same role for the general equation of the sixth degree as the modular equation for transformation of the fifth degree of the elliptic functions plays for the general equation of the fifth degree. Outside the special case \(F=0\), however, to find suitable uniformizing variables we will have to follow the line of thought developed on \Go{en-f-FR2-235}{pp. 235} ff. for Klein's group.

\Sp{Lachtin}\Fn{``Die Differentialresolvente einer algebraischen Gleichung sechsten Grades allgemeiner Art,''\Qm{36} Math. Ann., vol. 56.}\Qt{36}{``The differential resolvent of an algebraic equation of the sixth degree of general type''} and \Sp{Gordan}\Fn{``Über die partiellen Differentialgleichungen des Valentinerproblems,''\Qm{37} Math. Ann., vol. 61.}\Qt{37}{``On the partial differential equations of the Valentiner problem''} developed a direct approach to the transcendental solution of the form problem for the Valentiner group without reference to automorphic functions. From the octahedral coordinates \(x_1\), \(x_2\), \(x_3\), say, calculate the three quantities of dimension zero
\[\EqKey{en-eq-738-1}y_1=\frac{x_1}{\sqrt[6]{F}},\quad y_2=\frac{x_2}{\sqrt[6]{F}},\quad y_3=\frac{x_3}{\sqrt[6]{F}}\tag{1}\]
and from the forms \(F\), \(\Phi\), \(\Psi\) form the quotients, also of dimension zero,
\[v=\frac{\Psi}{F^{5}},\quad w=\frac{\Phi}{F^{2}}.\tag{2}\]
The three quantities \Go{en-eq-738-1}{(1)}, as functions of the independent variables \(v\), \(w\), then satisfy three partial differential equations that express the second derivatives \(\frac{\partial^{2}y}{\partial v^{2}}\), \(\frac{\partial^{2}y}{\partial v\partial w}\), \(\frac{\partial^{2}y}{\partial w^{2}}\) linearly in \(\frac{\partial y}{\partial v}\), \(\frac{\partial y}{\partial w}\), \(y\). Lachtin shows that the coefficients of these differential equations \NFolio{FR2}{302}are polynomials in \(v\) and \(w\), and was able to give upper bounds for their degrees. Gordan went so far as to write down the partial differential equations themselves. This laid the groundwork for finding power series for the \(y\) as functions of \(v\), \(w\). To keep the transcendental developments within bounds, below we will content ourselves with developing the connection with the automorphic functions that enter into the uniformization. This approach accords with the general direction of our account, which we also followed for equations of the fifth and seventh degrees.

\Head{\SecKey{2.4-s4}\HeadMark{2.4-h739}{§ 4. Construction of a Klein Bilinear Form}§ 4. Construction of a Klein Bilinear Form.}
To construct a ``Klein bilinear form'' that will serve to reduce the general equation of the sixth degree to the form problem for the Valentiner group, we first need a system of conjugate linear forms in \(x_1\), \(x_2\), \(x_3\) that are equivalent only to one another under the Valentiner group. Any linear form left unchanged by no substitution of the Valentiner group other than the identity substitution is, apart from multiplicative cube roots of unity, one of 360 distinct conjugate forms. It is in our interest, however, to reduce the number of distinct forms as far as possible. If, for example, we started with the form
\[x_1+x_2+x_3,\]
which when set equal to 0 gives one side of the polar triangle of the substitution \(U\) of period 3, then, apart from multiplicative sixth roots of unity, we would get only 60 distinct conjugate forms. These are the forms on which Coble's investigation is based. It would already be considerably simpler to use the 45 axes of perspectivity. The simplest approach, though, is to use the 36 linear forms \(g\) listed on \Go{en-f-FR2-275}{p. 275}, which, when set equal to 0, give the lines joining the two poles of each cyclic divisor \(\mathfrak{G}_{5}\) that lie on the curve of the sixth degree.

The behavior of these 36 linear forms \(g(x_1, x_2, x_3)\) under the generating substitutions \(U\), \(V\), \(W\) is given on \Go{en-f-FR2-276}{p. 276}. They are permuted among themselves, but changes of sign and multiplicative cube roots of unity still occur. This is what causes the complication in our development mentioned earlier (\Go{en-f-FR2-300}{p. 300}).

To overcome this difficulty we follow \Sp{Klein}'s idea and introduce, alongside \(x_1\), \(x_2\), \(x_3\), the variables \(u_1\), \(u_2\), \(u_3\) that are ``contragredient'' to them. These are subjected to substitutions at the same time as the \(x\) in such a way that the bilinear expression
\[\EqKey{en-eq-742-1}(u, x)=u_1x_1+u_2x_2+u_3x_3\tag{1}\]
\NFolio{FR2}{303}remains absolutely invariant. Geometrically, \(u_1\), \(u_2\), \(u_3\) simply denote the line coordinates corresponding to the point coordinates \(x_1\), \(x_2\), \(x_3\). The form of the generating substitutions \(U\), \(V\), \(W\) [cf. \Go{en-eq-670-7}{(7)}, \Go{en-f-FR2-271}{p. 271}] first gives us the following theorem: \emph{Whenever any substitution of the Valentiner group is applied to the \(x\), at the same time the \(u\) always undergo the substitution with the complex conjugate coefficients.}

We write \(\overline{g}\) for the linear forms in the contragredient variables \(u\) that are complex conjugate to the 36 linear forms \(g\) listed on \Go{en-f-FR2-275}{p. 275}.
\[\left\{\begin{aligned}&\overline{g}_1(u_1, u_2, u_3)=\theta u_2+(\overline{\theta}-1)u_3,\\ &\overline{g}_2(u_1, u_2, u_3)=(\overline{\theta}-1)u_1+\theta u_3,\\ &\hdotsfor{1}\\ &\overline{g}_{36}(u_1, u_2, u_3)=\frac{1-\sqrt{5}}{2}\left(-u_1+u_2+(1+\theta)u_3\right).\end{aligned}\right.\tag{2}\]
When set equal to 0 they represent the 36 poles of the cyclic divisors \(\mathfrak{G}_{5}\) that lie off the curve of the sixth degree. Under the generating substitutions \(U\), \(V\), \(W\) of the Valentiner group written in the \(u\) they undergo exactly the same substitutions as the \(g\) (cf. \Go{en-f-FR2-276}{p. 276}), except that the factors \(\varrho\) and \(\varrho^{2}\) must always be interchanged. It follows \emph{that the \(36\) products \(g_{\nu}(x)\overline{g}_{\nu}(u)\), if the \(x\) and \(u\) undergo the substitutions of the Valentiner group as contragredient variables, are simply permuted, free of any further changes of sign or multiplicative cube roots of unity.} We give the permutations corresponding to the generating substitutions \(U\), \(V\), \(W\) in full once more, writing just the permutations of the indices for brevity, as on \Go{en-f-FR2-276}{p. 276}.
\[\begin{gathered}U=\left(\begin{array}{*{18}{r}}1, & 2, & 3, & 4, & 5, & 6, & 7, & 8, & 9, & 10, & 11, & 12, & 13, & 14, & 15, & 16, & 17, & 18,\\ 2, & 3, & 1, & 5, & 6, & 4, & 8, & 9, & 7, & 11, & 12, & 10, & 14, & 15, & 13, & 17, & 18, & 16,\end{array}\right.\\ \left.\begin{array}{*{18}{r}}19, & 20, & 21, & 22, & 23, & 24, & 25, & 26, & 27, & 28, & 29, & 30, & 31, & 32, & 33, & 34, & 35, & 36\\ 20, & 21, & 19, & 23, & 24, & 22, & 26, & 27, & 25, & 29, & 30, & 28, & 32, & 33, & 31, & 35, & 36, & 34\end{array}\right),\end{gathered}\]
\[\begin{gathered}V=\left(\begin{array}{*{18}{r}}1, & 2, & 3, & 4, & 5, & 6, & 7, & 8, & 9, & 10, & 11, & 12, & 13, & 14, & 15, & 16, & 17, & 18,\\ 10, & 6, & 5, & 7, & 3, & 2, & 4, & 12, & 11, & 1, & 9, & 8, & 19, & 24, & 17, & 16, & 15, & 20,\end{array}\right.\\ \left.\begin{array}{*{18}{r}}19, & 20, & 21, & 22, & 23, & 24, & 25, & 26, & 27, & 28, & 29, & 30, & 31, & 32, & 33, & 34, & 35, & 36\\ 13, & 18, & 23, & 22, & 21, & 14, & 31, & 36, & 29, & 28, & 27, & 32, & 25, & 30, & 35, & 34, & 33, & 26\end{array}\right),\end{gathered}\]
\[\begin{gathered}W=\left(\begin{array}{*{18}{r}}1, & 2, & 3, & 4, & 5, & 6, & 7, & 8, & 9, & 10, & 11, & 12, & 13, & 14, & 15, & 16, & 17, & 18,\\ 30, & 23, & 13, & 22, & 29, & 27, & 25, & 35, & 18, & 15, & 17, & 34, & 3, & 26, & 10, & 16, & 11, & 9,\end{array}\right.\\ \left.\begin{array}{*{18}{r}}19, & 20, & 21, & 22, & 23, & 24, & 25, & 26, & 27, & 28, & 29, & 30, & 31, & 32, & 33, & 34, & 35, & 36\\ 21, & 32, & 19, & 4, & 2, & 24, & 7, & 14, & 6, & 36, & 5, & 1, & 31, & 20, & 33, & 12, & 8, & 28\end{array}\right).\end{gathered}\]

\NFolio{FR2}{304}We now introduce the general equation of the sixth degree in the form
\[\EqKey{en-eq-744-3}z^{6}+a_1z^{5}+a_2z^{4}+a_3z^{3}+a_4z^{2}+a_5z+a_6=0\tag{3}\]
and call its roots \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\alpha_4\), \(\alpha_5\), \(\alpha_6\). Let the square root of the discriminant be adjoined to the field \((\mathfrak{R},\penalty300  a_1,\penalty300  a_2,\penalty300  \cdots,\penalty300  a_6)\), so that the Galois group of the equation is the alternating permutation group of degree six, which is isomorphic to the Valentiner \(\mathfrak{G}_{360}\). We can generate this permutation group \(\mathfrak{G}_{360}\) from three permutations, which we again call \(U\), \(V\), \(W\). They are to be the permutations of \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_6\) that have the same structure as the permutations \(U\), \(V\), \(W\) of the six icosahedral forms \(\varphi_1\), \(\varphi_2\), \(\cdots\), \(\varphi_6\) given on \Go{en-f-FR2-273}{p. 273}, leaving aside the multiplicative sixth roots of unity that sometimes occur in the latter. \emph{The generating permutations of the Galois group \(\mathfrak{G}_{360}\) of equation} \Go{en-eq-744-3}{(3)}, \emph{then, written as products of cycles, are}
\[\EqKey{en-eq-744-4}\left\{\begin{aligned}U&=(\alpha_1, \alpha_3, \alpha_5)\cdot(\alpha_2, \alpha_4, \alpha_6),\\ V&=(\alpha_3, \alpha_6)\cdot(\alpha_4, \alpha_5),\\ W&=(\alpha_1, \alpha_5)\cdot(\alpha_3, \alpha_4).\end{aligned}\right.\tag{4}\]

The first aim of the algebraic part of the theory of the general equation of the sixth degree is now to construct from the roots \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_6\), considered as independently variable, three quantities that undergo the Valentiner substitutions \(U\), \(V\), \(W\) when the \(\alpha\) are subjected to the permutations \Go{en-eq-744-4}{(4)}. To this end we first set ourselves the task of building, as simply as possible, 36 polynomials in \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_6\) that undergo, under the permutations \Go{en-eq-744-4}{(4)}, the three permutations \(U\), \(V\), \(W\) just listed for the 36 products \(g_{\nu}(x)\overline{g}_{\nu}(u)\). These are 36 conjugate functions belonging to the 36 divisors \(\mathfrak{G}_{10}\) of dihedral type. It is clear how these functions are to be formed. The simplest function belonging to the cyclic substitution \((\alpha_2,\penalty300  \alpha_3,\penalty300  \alpha_4,\penalty300  \alpha_5,\penalty300  \alpha_6)\) that takes 36 forms under the Galois group is of the second degree and has the form
\[\alpha_2\alpha_3+\alpha_3\alpha_4+\alpha_4\alpha_5+\alpha_5\alpha_6+\alpha_6\alpha_2.\]
But for a reason we will discuss shortly, this function would still fall short of our aim. It is enough, however, to add the factor \(\alpha_1^{2}\) that is unaffected by the cyclic permutation just mentioned. We will thus work with a function of the fourth degree. The 36 forms this function takes under \(\mathfrak{G}_{360}\) are easy to find. These 36 expressions, which we will call \(A_1(\alpha)\), \(\cdots\), \(A_{36}(\alpha)\), must then be matched up \NFolio{FR2}{305}correctly with the 36 products \(g_{\nu}(x)\overline{g}_{\nu}(u)\), as follows.
\[\begin{aligned}A_{1}&=\alpha_1^{2}(\alpha_2\alpha_5+\alpha_2\alpha_6+\alpha_3\alpha_4+\alpha_3\alpha_5+\alpha_4\alpha_6),\\ A_{2}&=\alpha_3^{2}(\alpha_1\alpha_4+\alpha_1\alpha_5+\alpha_2\alpha_4+\alpha_2\alpha_6+\alpha_5\alpha_6),\\ A_{3}&=\alpha_5^{2}(\alpha_1\alpha_2+\alpha_1\alpha_3+\alpha_2\alpha_4+\alpha_3\alpha_6+\alpha_4\alpha_6),\\ A_{4}&=\alpha_2^{2}(\alpha_1\alpha_3+\alpha_1\alpha_4+\alpha_3\alpha_6+\alpha_4\alpha_5+\alpha_5\alpha_6),\\ A_{5}&=\alpha_4^{2}(\alpha_1\alpha_2+\alpha_1\alpha_6+\alpha_2\alpha_5+\alpha_3\alpha_5+\alpha_3\alpha_6),\\ A_{6}&=\alpha_6^{2}(\alpha_1\alpha_4+\alpha_1\alpha_5+\alpha_2\alpha_3+\alpha_2\alpha_5+\alpha_3\alpha_4),\\ A_{7}&=\alpha_2^{2}(\alpha_1\alpha_5+\alpha_1\alpha_6+\alpha_3\alpha_4+\alpha_3\alpha_6+\alpha_4\alpha_5),\\ A_{8}&=\alpha_4^{2}(\alpha_1\alpha_3+\alpha_1\alpha_6+\alpha_2\alpha_3+\alpha_2\alpha_5+\alpha_5\alpha_6),\\ A_{9}&=\alpha_6^{2}(\alpha_1\alpha_2+\alpha_1\alpha_4+\alpha_2\alpha_3+\alpha_3\alpha_5+\alpha_4\alpha_5),\\ A_{10}&=\alpha_1^{2}(\alpha_2\alpha_3+\alpha_2\alpha_4+\alpha_3\alpha_5+\alpha_4\alpha_6+\alpha_5\alpha_6),\\ A_{11}&=\alpha_3^{2}(\alpha_1\alpha_2+\alpha_1\alpha_5+\alpha_2\alpha_6+\alpha_4\alpha_5+\alpha_4\alpha_6),\\ A_{12}&=\alpha_5^{2}(\alpha_1\alpha_3+\alpha_1\alpha_6+\alpha_2\alpha_4+\alpha_2\alpha_6+\alpha_3\alpha_4),\\ A_{13}&=\alpha_1^{2}(\alpha_2\alpha_3+\alpha_2\alpha_5+\alpha_3\alpha_6+\alpha_4\alpha_5+\alpha_4\alpha_6),\\ A_{14}&=\alpha_3^{2}(\alpha_1\alpha_4+\alpha_1\alpha_6+\alpha_2\alpha_5+\alpha_2\alpha_6+\alpha_4\alpha_5),\\ A_{15}&=\alpha_5^{2}(\alpha_1\alpha_4+\alpha_1\alpha_6+\alpha_2\alpha_3+\alpha_2\alpha_4+\alpha_3\alpha_6),\\ A_{16}&=\alpha_2^{2}(\alpha_1\alpha_4+\alpha_1\alpha_5+\alpha_3\alpha_5+\alpha_3\alpha_6+\alpha_4\alpha_6),\\ A_{17}&=\alpha_4^{2}(\alpha_1\alpha_3+\alpha_1\alpha_5+\alpha_2\alpha_5+\alpha_2\alpha_6+\alpha_3\alpha_6),\\ A_{18}&=\alpha_6^{2}(\alpha_1\alpha_3+\alpha_1\alpha_4+\alpha_2\alpha_4+\alpha_2\alpha_5+\alpha_3\alpha_5),\\ A_{19}&=\alpha_1^{2}(\alpha_2\alpha_4+\alpha_2\alpha_6+\alpha_3\alpha_5+\alpha_3\alpha_6+\alpha_4\alpha_5),\\ A_{20}&=\alpha_3^{2}(\alpha_1\alpha_5+\alpha_1\alpha_6+\alpha_2\alpha_4+\alpha_2\alpha_5+\alpha_4\alpha_6),\\ A_{21}&=\alpha_5^{2}(\alpha_1\alpha_3+\alpha_1\alpha_4+\alpha_2\alpha_3+\alpha_2\alpha_6+\alpha_4\alpha_6),\\ A_{22}&=\alpha_2^{2}(\alpha_1\alpha_3+\alpha_1\alpha_6+\alpha_3\alpha_5+\alpha_4\alpha_5+\alpha_4\alpha_6),\\ A_{23}&=\alpha_4^{2}(\alpha_1\alpha_5+\alpha_1\alpha_6+\alpha_2\alpha_3+\alpha_2\alpha_6+\alpha_3\alpha_5),\\ A_{24}&=\alpha_6^{2}(\alpha_1\alpha_3+\alpha_1\alpha_5+\alpha_2\alpha_3+\alpha_2\alpha_4+\alpha_4\alpha_5),\\ A_{25}&=\alpha_2^{2}(\alpha_1\alpha_3+\alpha_1\alpha_5+\alpha_3\alpha_4+\alpha_4\alpha_6+\alpha_5\alpha_6),\\ A_{26}&=\alpha_4^{2}(\alpha_1\alpha_2+\alpha_1\alpha_3+\alpha_2\alpha_6+\alpha_3\alpha_5+\alpha_5\alpha_6),\\ A_{27}&=\alpha_6^{2}(\alpha_1\alpha_2+\alpha_1\alpha_5+\alpha_2\alpha_4+\alpha_3\alpha_4+\alpha_3\alpha_5),\\ A_{28}&=\alpha_1^{2}(\alpha_2\alpha_4+\alpha_2\alpha_5+\alpha_3\alpha_4+\alpha_3\alpha_6+\alpha_5\alpha_6),\\ A_{29}&=\alpha_3^{2}(\alpha_1\alpha_2+\alpha_1\alpha_4+\alpha_2\alpha_5+\alpha_4\alpha_6+\alpha_5\alpha_6),\\ A_{30}&=\alpha_5^{2}(\alpha_1\alpha_2+\alpha_1\alpha_4+\alpha_2\alpha_6+\alpha_3\alpha_4+\alpha_3\alpha_6),\\ A_{31}&=\alpha_2^{2}(\alpha_1\alpha_4+\alpha_1\alpha_6+\alpha_3\alpha_4+\alpha_3\alpha_5+\alpha_5\alpha_6),\\ A_{32}&=\alpha_4^{2}(\alpha_1\alpha_2+\alpha_1\alpha_5+\alpha_2\alpha_3+\alpha_3\alpha_6+\alpha_5\alpha_6),\\ A_{33}&=\alpha_6^{2}(\alpha_1\alpha_2+\alpha_1\alpha_3+\alpha_2\alpha_5+\alpha_3\alpha_4+\alpha_4\alpha_5),\\ A_{34}&=\alpha_1^{2}(\alpha_2\alpha_3+\alpha_2\alpha_6+\alpha_3\alpha_4+\alpha_4\alpha_5+\alpha_5\alpha_6),\\ A_{35}&=\alpha_3^{2}(\alpha_1\alpha_2+\alpha_1\alpha_6+\alpha_2\alpha_4+\alpha_4\alpha_5+\alpha_5\alpha_6),\\ A_{36}&=\alpha_5^{2}(\alpha_1\alpha_2+\alpha_1\alpha_6+\alpha_2\alpha_3+\alpha_3\alpha_4+\alpha_4\alpha_6).\end{aligned}\]
As is easy to show, \emph{when the three permutations} \Go{en-eq-744-4}{(4)} \emph{are applied, these \(36\) functions of the roots do indeed undergo exactly the permutations \(U\), \(V\), \(W\) given above for the \(36\) products \(g_{\nu}(x)\overline{g}_{\nu}(u)\).}

\NFolio{FR2}{306}A step of fundamental importance is now to form the following sum of 36 terms
\[\EqKey{en-eq-746-5}\sum_{\nu=1}^{36}A_{\nu}(\alpha)g_{\nu}(x)\overline{g}_{\nu}(u)\tag{5}\]
which Gordan called a ``Klein bilinear form,'' since the idea of using such forms does indeed come from \Sp{Klein}. The essential feature of this form is \emph{that it is absolutely invariant when the \(x\) and \(u\) undergo the substitutions of the Valentiner group together as contragredient variables and the six quantities \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_6\) are simultaneously subjected to the permutations specified by} \Go{en-eq-744-4}{(4)} \emph{in the alternating \(\mathfrak{G}_{360}\) that correspond to those substitutions..} Indeed, the generating operations \(U\), \(V\), \(W\) simply permute the 36 terms of the sum \Go{en-eq-746-5}{(5)}. Gordan and Coble undertook to treat Klein bilinear forms of this kind in general by the symbolic methods of invariant theory. Coble arrives at definitive theorems on the construction of all Klein bilinear forms for the Valentiner group. In particular, he shows that these forms must have degree at least 4 in the \(\alpha\). \emph{Indeed, for our purposes only a Klein bilinear form that neither vanishes identically in the \(x\) and \(u\) nor reduces to the product of a function of the \(\alpha\) and the bilinear form} \Go{en-eq-742-1}{(1)}, \Go{en-f-FR2-302}{p. 302}, \emph{will do.} To meet this requirement, in the formulas defining the \(A(\alpha)\) above we put the square of a root \(\alpha\) in front of each of the five-term expressions in parentheses. From the group-theoretic point of view, the five-term expressions would have done the same job as our choice of \(A(\alpha)\). But they would have given no usable Klein form \Go{en-eq-746-5}{(5)}.

The Klein form that Coble is led to in his developments in invariant theory is easy to understand from our account. In place of the product \(g_1(x)\overline{g}_1(u)\) he uses the bilinear form
\[(x_2u_3+x_3u_2)+(x_3u_1+x_1u_3)+(x_1u_2+x_2u_1),\]
which belongs to a dihedral \(\mathfrak{G}_{6}\) and is thus one of 60 conjugate forms. This form can also be written as
\[(x_1+x_2+x_3)(u_1+u_2+u_3)-(u, x)\]
so that Coble's theory is based on the 60 sides of the polar triangles of the 20 conjugate cyclic divisors \(\mathfrak{G}_{3}\) in one of the systems\Fn{The symbol \((u, x)\) is defined in equation \Go{en-eq-742-1}{(1)}, \Go{en-f-FR2-302}{p. 302}.}. In place of the \(A(\alpha)\), Coble uses a function of the fourth degree in the roots that takes 60 forms and has already occurred earlier. It is built entirely out of differences of roots. This last feature has an advantage still to be mentioned, which the present treatment admittedly has to do without.

\NFolio{FR2}{307}To show that form \Go{en-eq-746-5}{(5)} serves our purpose, we collect its terms by the products \(u_ix_k\) and thus write it in the form
\[\EqKey{en-eq-748-6}B_{11}(\alpha)u_1x_1+B_{22}(\alpha)u_2x_2+\cdots+B_{12}(\alpha)u_1x_2+\cdots+B_{23}(\alpha)u_2x_3.\tag{6}\]
The coefficients that occur here are as follows.
\[\EqKey{en-eq-748-7}\begin{aligned}B_{11}&=2(A_{3}+A_{5}+A_{9}+A_{11}+A_{25}+A_{28}+A_{31}+A_{34})\\ &+(A_{14}+A_{15}+A_{17}+A_{18}+A_{20}+A_{21}+A_{23}+A_{24})\\ &+(3-\sqrt{5})(A_{2}+A_{6}+A_{8}+A_{12}+A_{13}+A_{16}+A_{19}+A_{22})\\ &+\frac{3-\sqrt{5}}{2}(A_{26}+A_{27}+A_{29}+A_{30}+A_{32}+A_{33}+A_{35}+A_{36}),\end{aligned}\tag{7}\]
\[\begin{aligned}B_{12}&=(\eta-\theta)A_{3}-(\overline{\eta}-\overline{\theta})A_{6}-(\eta-\theta)A_{9}+(\overline{\eta}-\overline{\theta})A_{12}\\ &+(1-\theta)A_{13}+(1-\overline{\theta})A_{14}+A_{15}+(1-\theta)A_{16}-(1-\overline{\theta})A_{17}-A_{18}\\ &-(1-\theta)A_{19}-(1-\overline{\theta})A_{20}+A_{21}-(1-\theta)A_{22}+(1-\overline{\theta})A_{23}-A_{24}\\ &+\frac{3-\sqrt{5}}{2}\left((1+\theta)A_{25}+(1+\overline{\theta})A_{26}+A_{27}+(1+\theta)A_{28}-(1+\overline{\theta})A_{29}-A_{30}\right.\\ &\left.-(1+\theta)A_{31}-(1+\overline{\theta})A_{32}+A_{33}-(1+\theta)A_{34}+(1+\overline{\theta})A_{35}-A_{36}\right),\end{aligned}\tag{8}\]
\[\begin{aligned}B_{13}&=(\overline{\eta}-\overline{\theta})A_{2}-(\eta-\theta)A_{5}-(\overline{\eta}-\overline{\theta})A_{8}+(\eta-\theta)A_{11}\\ &+(1-\theta)A_{13}+A_{14}+(1-\overline{\theta})A_{15}-(1-\theta)A_{16}-A_{17}+(1-\overline{\theta})A_{18}\\ &-(1-\theta)A_{19}+A_{20}-(1-\overline{\theta})A_{21}+(1-\theta)A_{22}-A_{23}-(1-\overline{\theta})A_{24}\\ &+\frac{3-\sqrt{5}}{2}\left((1+\theta)A_{25}+A_{26}+(1+\overline{\theta})A_{27}-(1+\theta)A_{28}-A_{29}+(1+\overline{\theta})A_{30}\right.\\ &\left.-(1+\theta)A_{31}+A_{32}-(1+\overline{\theta})A_{33}+(1+\theta)A_{34}-A_{35}-(1+\overline{\theta})A_{36}\right).\end{aligned}\tag{9}\]
The expressions for \(B_{22}\), \(B_{23}\), \(B_{21}\) and for \(B_{33}\), \(B_{31}\), \(B_{32}\) follow from these by applying the permutation \(U\) once and twice, respectively. It permutes each triple \(A_{3\nu+1}\), \(A_{3\nu+2}\), \(A_{3\nu+3}\) cyclically. We see that \(B_{12}\) and \(B_{21}\) are complex conjugates in form, as are \(B_{13}\) and \(B_{31}\), and \(B_{23}\) and \(B_{32}\). It is then easy to see that \(B_{12}\) has the form
\[B_{12}=\frac{1-\sqrt{5}}{2}(\eta+1)\alpha_1\alpha_2\alpha_3(\alpha_1-\alpha_2)+\cdots\]
where each of the omitted terms contains at least one of the factors \(\alpha_4\), \(\alpha_5\), \(\alpha_6\). Thus \(B_{12}\) does not vanish identically, and, as we set out to prove, form \Go{en-eq-748-6}{(6)} neither vanishes identically nor reduces to the form
\[B(\alpha)(u_1x_1+u_2x_2+u_3x_3).\]

\NFolio{FR2}{308}\Head{\SecKey{2.4-s5}\HeadMark{2.4-h749}{§ 5. Reduction of the General Equation of the Sixth Degree to the Form Problem for the Valentiner Group}§ 5. Reduction of the General Equation of the Sixth Degree to the Form Problem for the Valentiner Group.}
The figure represented by setting a mixed form equal to zero is generally called a ``\emph{connex}.'' The degree of the mixed form in the \(x\) is called the ``order'' of the connex and its degree in the \(u\) the ``class''\Fn{Cf., for example, \Sp{Clebsch-Lindemann}, ``Vorlesungen über Geometrie''\Qm{38} (1st ed.), pp. 924 ff.}\Qt{38}{``Lectures on Geometry''}. In particular, Coble calls a connex of the first order and first class a ``\emph{Klein connex}'' if it is constructed as above in connection with the general equation of the sixth degree and has the invariance property stated on \Go{en-f-FR2-306}{p. 306}. A connex of the first order and first class represents a one-to-one point correspondence in the plane. To each point \((x_1, x_2, x_3)\) it assigns the point given in line coordinates by the equation of the connex.

Turning at once to the Klein bilinear form \Go{en-eq-748-6}{(6)}, \Go{en-f-FR2-307}{p. 307}, we see that the point correspondence represented by
\[\EqKey{en-eq-751-1}\sum_{i,k}B_{ik}(\alpha)u_ix_k=0,\quad i, k=1, 2, 3\tag{1}\]
is of course the very one ordinarily represented by the collineation
\[\EqKey{en-eq-751-2}\left\{\begin{aligned}\mu x_1'&=B_{11}x_1+B_{12}x_2+B_{13}x_3,\\ \mu x_2'&=B_{21}x_1+B_{22}x_2+B_{23}x_3,\\ \mu x_3'&=B_{31}x_1+B_{32}x_2+B_{33}x_3\end{aligned}\right.\tag{2}\]
If the determinant of substitution \Go{en-eq-751-2}{(2)} vanished, it would, as we will see, impose a certain relation of the sixth degree on the coefficients \(a_1\), \(a_2\), \(\cdots\), \(a_6\) of the given equation of the sixth degree. The same applies if we require \Go{en-eq-751-2}{(2)} to be a harmonic perspectivity. Since we are working here with the ``general'' equation of the sixth degree, we must assume \emph{that} \Go{en-eq-751-2}{(2)}, \emph{and hence also} \Go{en-eq-751-1}{(1)}, \emph{gives a collineation with three and only three points corresponding to themselves, or poles.} We have already shown in \Go{en-2.4-s4}{§ 4}, moreover, that \Go{en-eq-751-1}{(1)} is distinct from the ``identity connex''
\[u_1x_1+u_2x_2+u_3x_3=0,\]
under which every point corresponds to itself.

We choose one of the three poles of the Klein connex \Go{en-eq-751-1}{(1)} arbitrarily and call its coordinates \(\xi_1\), \(\xi_2\), \(\xi_3\). We want to establish how these three quantities are related to the equation of the sixth degree. As we will show in a moment, they can be calculated rationally from the roots \(\alpha\) once a cubic auxiliary equation has been solved. Above all, however, they \emph{behave} \NFolio{FR2}{309}\emph{covariantly} under \(\mathfrak{G}_{360}\). If we change the coordinate system by applying any Valentiner substitution and apply the corresponding even permutation to the roots \(\alpha\), the connex is carried into itself. Thus \(\xi_1\), \(\xi_2\), \(\xi_3\) also undergo the Valentiner substitution in question, written for point coordinates. \emph{In \(\xi_1\), \(\xi_2\), \(\xi_3\) we have thus found the functions of the six roots we were looking for, which have the property that they undergo the Valentiner substitutions when we subject the roots \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_6\) to the even permutations.} We should bear in mind that \(\xi_1\), \(\xi_2\), \(\xi_3\) can be calculated from the roots only with the help of certain irrationalities still to be described. It should therefore come as no surprise that the group of substitutions of \(\xi_1\), \(\xi_2\), \(\xi_3\) corresponding to the 360 even permutations of the roots is a \(\mathfrak{G}_{3\cdot 360}\) rather than a \(\mathfrak{G}_{360}\).

To calculate \(\xi_1\), \(\xi_2\), \(\xi_3\) we first have to solve the cubic equation in \(\mu\)
\[\begin{vmatrix}B_{11}-\mu, & B_{12}, & B_{13}\\ B_{21}, & B_{22}-\mu, & B_{23}\\ B_{31}, & B_{32}, & B_{33}-\mu\end{vmatrix}=0,\tag{3}\]
whose roots, according to \Go{en-f-FR2-7}{p. 7}, are the ``\emph{irrational invariants}'' of substitution \Go{en-eq-751-2}{(2)}. In the expanded cubic equation the coefficients are the ``\emph{rational invariants}'' of substitution \Go{en-eq-751-2}{(2)}, which remain unchanged when the substitution is transformed. As functions of the \(\alpha\) these coefficients therefore remain unchanged under the permutations of the alternating group. Indeed, as polynomials of degrees four, eight, and twelve in the roots \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_6\), they fall short of degree 15, the degree of the product of the differences. They are therefore symmetric in the roots \(\alpha\) and so are polynomials in the coefficients \(a_1\), \(a_2\), \(\cdots\), \(a_6\) of the equation of the sixth degree. The expanded form of this auxiliary equation of the third degree for \(\mu\) is
\[\EqKey{en-eq-753-4}\left\{\begin{aligned}&\mu^{3}-3(5-\sqrt{5})(a_1a_3-4a_4)\mu^{2}-2(3-\sqrt{5})(20a_1^{3}a_5-12a_1^{2}a_3^{2}\\ &\quad-8a_1^{2}a_2a_4+30a_1^{2}a_6-78a_1a_2a_5+123a_1a_3a_4+24a_2^{2}a_4\\ &\quad-9a_2a_3^{2}-72a_2a_6+135a_3a_5-288a_4^{2})\mu-\left(16(7-3\sqrt{5})a_1^{3}a_3^{3}\right.\\ &\quad\left.+72(3-\sqrt{5})a_1a_2a_3^{3}+216(2-\sqrt{5})a_3^{4}+\cdots\right)=0,\end{aligned}\right.\tag{4}\]
where the omitted terms of the constant term each contain at least one of the factors \(a_4\), \(a_5\), \(a_6\)\Fn{Calculating the omitted terms is laborious and very time-consuming. At the corresponding point in his theory, \Sp{Coble} can give a complete auxiliary equation of the third degree, albeit one so cumbersome that it is of little use for numerical purposes, since his approach lets him work with seminvariants.}. As the diagonal terms \(B_{11}\), \(B_{22}\), \(B_{33}\) have real coefficients by \Go{en-eq-748-7}{(7)} ff., \Go{en-f-FR2-307}{p. 307}, while, \NFolio{FR2}{310}for the remaining terms, \(B_{ik}\) and \(B_{ki}\) are complex conjugates in form, equation \Go{en-eq-753-4}{(4)} has exclusively real numerical coefficients. In other words, the coefficients of the cubic equation \Go{en-eq-753-4}{(4)} now involve only \(\sqrt{5}\) and no longer \(i\sqrt{3}\).

The fundamental question of whether the cubic auxiliary equation \Go{en-eq-753-4}{(4)} has a Galois group \(\mathfrak{G}_{6}\) of order 6 can be answered in the affirmative even without calculating the entire constant term. For if the square root of the discriminant of \Go{en-eq-753-4}{(4)} were ``rationally known,'' it would still be so when we set \(a_1=0\), \(a_4=0\), \(a_5=0\), \(a_6=0\). In that case, however, the cubic equation \Go{en-eq-753-4}{(4)} takes the form
\[\mu^{3}+18(3-\sqrt{5})a_2a_3^{2}\mu-216(2-\sqrt{5})a_3^{4}=0\tag{5}\]
and its discriminant is
\[-2^{6}\cdot 3^{6}(2-\sqrt{5})^{2}a_3^{6}(4a_2^{3}+27a_3^{2}).\]
Its square root therefore does not belong to the initial field \((\mathfrak{R},\penalty300  \theta,\penalty300  a_1,\penalty300  a_2,\penalty300  \cdots,\penalty300  a_6)\). Solving equation \Go{en-eq-753-4}{(4)} thus requires extracting two roots, one square root and one cube root. This gives us the important result: \emph{After adjoining the algebraic integer \(\theta\) of the fourth degree as a numerical irrationality to the field \((\mathfrak{R},\penalty300  a_1,\penalty300  a_2,\penalty300  \cdots,\penalty300  a_6)\), and then adjoining a nonnumerical square root and a nonnumerical cube root}\Fn{In any event, these roots cannot both be ``natural'' irrationalities of the equation of the sixth degree, since otherwise the Valentiner group could not rise to order \(3\cdot 360\).} [\emph{the radicals that solving the auxiliary equation} \Go{en-eq-753-4}{(4)} \emph{yields}], \emph{we can calculate from the roots \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_6\) of the general equation of the sixth degree} \Go{en-eq-744-3}{(3)}, \Go{en-f-FR2-304}{p. 304}, \emph{by rational operations, namely by solving linear equations, three quantities \(\xi_1(\alpha)\), \(\xi_2(\alpha)\), \(\xi_3(\alpha)\) that undergo the Valentiner substitutions under the} 360 \emph{even permutations of the roots.}

This theorem establishes the reduction of the general equation of the sixth degree to the form problem for the Valentiner group. If we substitute the calculated expressions \(\xi_1(\alpha)\), \(\xi_2(\alpha)\), \(\xi_3(\alpha)\) for the arguments \(x_1\), \(x_2\), \(x_3\) in the invariant forms \(F\), \(\Phi\), \(\Psi\), \(X\) of the Valentiner group, we get four expressions in the roots \(\alpha\) that are unchanged by even permutations of the roots and hence are rationally known after adjunction of the square root of the discriminant of the equation of the sixth degree. \emph{Calculating \(\xi_1\), \(\xi_2\), \(\xi_3\) from the known values \(F\), \(\Phi\), \(\Psi\), \(X\) solves the ``form problem for the Valentiner group.'' This is thus the ``normal problem'' or ``Galois problem'' that takes the place of the ``Galois resolvent'' of the general equation of the sixth degree.} In keeping with its normal character, as soon as one solution \(\xi_1\), \(\xi_2\), \(\xi_3\) is known, all the solutions are ``rationally known,'' that is, expressible linearly in terms of the first. It differs from the Galois resolvent \NFolio{FR2}{311}in that the form problem is of degree \(3\cdot 360\) rather than 360. This reflects the fact that the equation of the sixth degree could be reduced to the form problem in question only by solving a cubic auxiliary equation, so the reduction cannot be accomplished rationally.

\Head{\SecKey{2.4-s6}\HeadMark{2.4-h756}{§ 6. Solution of the Form Problem for the Valentiner Group}§ 6. Solution of the Form Problem for the Valentiner Group.}
In seeking a transcendental solution of the form problem for the Valentiner group, we might at first follow the example of equations of the fifth degree and try to reduce an arbitrary form problem by further adjunctions to one with \(F=0\). We would then have the transcendental part of the solution of the general equation of the sixth degree immediately to hand, in the theory developed in ``Autom. Funkt.'' II, 553 ff. of the \emph{transformation of the third degree of the automorphic functions of the limit-circle group of signature} \((0,\penalty300  3; 2,\penalty300  4,\penalty300  5)\). The transformation equation of the tenth degree established there and its two resolvents of the sixth degree\Fn{These last are the two equations of the sixth degree considered above (\Go{en-f-FR2-257}{pp. 257} ff.).} (all equations with only \emph{one} parameter) would be the simplest equations to which the general equation of the sixth degree could be reduced. This conclusion to the theory would correspond exactly to what \Sp{Hermite}, \Sp{Kronecker}, and \Sp{Brioschi} developed for the general equation of the fifth degree toward the end of the fifties of the last century.

In geometric terms, reduction to a problem with \(F=0\) amounts to assigning a point of the curve of the sixth degree \(F=0\) covariantly to an arbitrary point \((\xi_1, \xi_2, \xi_3)\) of the plane. The simplest way to do this seems to be to take the linear polar of \((\xi_1, \xi_2, \xi_3)\) with respect to the curve of the sixth degree, choose one of its six intersections with that curve, and assign it to the point \((\xi_1, \xi_2, \xi_3)\). But this itself would again require solving an equation of the sixth degree. Under these circumstances we will have to set aside the reduction to a problem with \(F=0\) and pursue a line of thought modeled on the account of the transcendental solution of the form problem for Klein's group on \Go{en-f-FR2-235}{pp. 235} ff.

Let us use, say, the forms \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\), \(\boldsymbol{X}\) connected by relation \Go{en-eq-726-6}{(6)}, \Go{en-f-FR2-297}{p. 297}, and start from the \emph{family of curves of the twelfth degree} represented by the equation
\[\EqKey{en-eq-759-1}\boldsymbol{\Phi}(x_1, x_2, x_3)-\lambda\boldsymbol{F}(x_1, x_2, x_3)^{2}=0.\tag{1}\]
\emph{The curve of the twelfth degree} \Go{en-eq-759-1}{(1)} \emph{is irreducible apart from three particular values of the parameter \(\lambda\). Only for \(\lambda=\infty\) does it reduce to the curve of the sixth degree \(\boldsymbol{F}=0\) counted twice, and at two particular finite} \NFolio{FR2}{312}\emph{values of the parameter \(\lambda\) we get the six icosahedral conics of one system and of the other, respectively.} For the Valentiner group has no invariant forms of degree \(<12\) apart from \(\boldsymbol{F}\), and the smallest number of conjugate forms is 6, attained only by the two systems of icosahedral conics. The six icosahedral conics of each system intersect in sixty points, the sixty equivalent poles of the twenty cyclic divisors \(\mathfrak{G}_{3}\) of that system.

The curves of family \Go{en-eq-759-1}{(1)} all have as common base points the 72 poles of the cyclic divisors \(\mathfrak{G}_{5}\) lying on the curve \(\boldsymbol{F}=0\), which are the points of inflection of the curve of the sixth degree. \emph{Through every other point of the plane one and only one curve of family} \Go{en-eq-759-1}{(1)} \emph{passes.} Each curve of family \Go{en-eq-759-1}{(1)} is carried into itself by the 360 collineations of the Valentiner group. It is \emph{in general free of singularities} and then has \emph{genus} \(p=55\). If a multiple point occurs, all points equivalent to it are at once multiple points of the same kind. If we exclude the reducible curves, the only possibilities are the system of the 36 poles of the cyclic divisors \(\mathfrak{G}_{5}\) off the curve \(\boldsymbol{F}=0\) and the system of the 45 centers of perspectivity. The curve \Go{en-eq-759-1}{(1)} passing through those 36 poles has double points there, so its genus drops to \(p=19\). Likewise the curve \Go{en-eq-759-1}{(1)} passing through the 45 centers of perspectivity has double points there and thus has genus \(p=10\).

Alongside family \Go{en-eq-759-1}{(1)} we now introduce the family of curves of the \(30\)th degree given by the equation
\[\boldsymbol{\Psi}(x_1, x_2, x_3)-M\boldsymbol{F}(x_1, x_2, x_3)^{5}=0.\tag{2}\]
Each member is likewise carried into itself by the 360 collineations of the Valentiner group. Thus it has in common with each curve of the \(12\)th degree given by \Go{en-eq-759-1}{(1)} 360 points equivalent under \(\mathfrak{G}_{360}\). Accordingly, on each curve \Go{en-eq-759-1}{(1)},
\[\EqKey{en-eq-761-3}M=\frac{\boldsymbol{\Psi}(x_1, x_2, x_3)}{\boldsymbol{F}(x_1, x_2, x_3)^{5}}\tag{3}\]
is an algebraic function of valence 360, taking each complex value at 360 points equivalent under \(\mathfrak{G}_{360}\). In general these 360 points are distinct, with the following exceptions. First, the 360 points with \(M=\infty\) coincide in fives at the 72 base points of pencil \Go{en-eq-759-1}{(1)}. Second, the 540 intersections of the chosen curve \Go{en-eq-759-1}{(1)} with the 45 axes of perspectivity give three systems of 180 equivalent points each\Fn{Note that each axis of perspectivity is carried into itself by eight collineations forming a dihedral group, which, however, includes the perspectivity in question.}. Thus in three more instances we find the \NFolio{FR2}{313}360 points coinciding in pairs at 180 places. In all other cases each set of 360 points of curve \Go{en-eq-759-1}{(1)} with the same \(M\) consists of distinct points, provided curve \Go{en-eq-759-1}{(1)} is irreducible and \(p=55\) holds, so that neither of the special cases \(p=19\) and \(p=10\) occurs. Substituting \(\boldsymbol{X}=0\) for the axes of perspectivity in relation \Go{en-eq-726-6}{(6)}, \Go{en-f-FR2-297}{p. 297}, and setting \(\boldsymbol{\Phi}=\lambda\boldsymbol{F}^{2}\), \(\boldsymbol{\Psi}=M\boldsymbol{F}^{5}\), then canceling \(\boldsymbol{F}^{15}\), gives the cubic equation in \(M\)
\[\EqKey{en-eq-761-4}\begin{aligned}M^{3}&+3(3^{8}\lambda^{5}-2^{4}\cdot 3^{7}\cdot 5\lambda^{4}+2^{4}\cdot 3^{5}\cdot 5\cdot 31\lambda^{3}-2^{7}\cdot 3^{5}\cdot 5\cdot 11\lambda^{2}\\ &+2^{10}\cdot 3^{5}\cdot 5\lambda+2^{13}\cdot 3^{4})M+2^{2}\cdot 3^{6}(3^{6}\cdot 5\lambda^{7}-2^{2}\cdot 3^{7}\cdot 5\lambda^{6}\\ &+2^{4}\cdot 3^{3}\cdot 773\lambda^{5}-2^{6}\cdot 3^{5}\cdot 5\cdot 11\lambda^{4}+2^{12}\cdot 3^{2}\cdot 5\cdot 7\lambda^{3}\\ &-2^{13}\cdot 3^{2}\cdot 5^{2}\lambda^{2}+2^{16}\cdot 3^{2}\cdot 5\lambda-2^{18}\cdot 5)=0,\end{aligned}\tag{4}\]
whose three solutions \(M=e_1\), \(e_2\), \(e_3\) are the values of the function \(M\) at which each set of 360 points of curve \Go{en-eq-759-1}{(1)} coincides in pairs. We record the result: \emph{If curve} \Go{en-eq-759-1}{(1)} \emph{is irreducible and neither of the exceptional cases \(p=19\) and \(p=10\) occurs, then the curve of the twelfth degree} \Go{en-eq-759-1}{(1)} \emph{is mapped by the function} \Go{en-eq-761-3}{(3)} \emph{onto a regularly branched \(360\)-sheeted Riemann surface over the \(M\)-plane, branched at only the four places \(M=e_1\), \(e_2\), \(e_3\), \(\infty\). At each of the first three places there are \(180\) two-sheeted branch points, and at \(M=\infty\) there are \(72\) five-sheeted ones. This surface does indeed have genus \(p=55\) and admits \(360\) single-valued transformations into itself, corresponding to the Valentiner group.}

By the limit-circle theorem, the simplest ``\emph{uniformizing variable}'' for the algebraic functions of the 360-sheeted Riemann surface we have obtained is the polymorphic function that maps each sheet of the surface onto the ``\textbf{DB}'' of a limit-circle group of signature \((0,\penalty300  4; 2,\penalty300  2,\penalty300  2,\penalty300  5)\). The family of these limit-circle groups is two-dimensional\Fn{Cf. ``Autom. Funkt.'' I, 385.}, in keeping with the fact that the factor \(\lambda\) in \Go{en-eq-759-1}{(1)} is a \emph{complex} parameter. The corresponding limit-circle group contains a normal divisor of index 360 whose quotient group is isomorphic to our \(\mathfrak{G}_{360}\), and the group itself leads back to the above 360-sheeted Riemann surface by means of its ``\textbf{DB}.''

The transcendental solution of the form problem for the Valentiner group now proceeds in the following steps. We take the values of the forms \(\boldsymbol{F}\), \(\boldsymbol{\Phi}\), \(\boldsymbol{\Psi}\), \(\boldsymbol{X}\) as rationally known. We calculate the corresponding value of the parameter \(\lambda\) from \Go{en-eq-759-1}{(1)}, which gives the relevant curve of the twelfth degree \Go{en-eq-759-1}{(1)}. Solving equation \Go{en-eq-761-4}{(4)} gives the branch points \(e_1\), \(e_2\), \(e_3\), and \(\infty\) of the \(M\)-plane. In place of the polymorphic function \(\zeta\) it is then convenient to introduce at once two polymorphic forms \(\zeta_1\), \(\zeta_2\), to be defined \NFolio{FR2}{314}as solutions of a certain linear differential equation of the second order. The general foundations of this part of the theory are developed in ``Autom. Funkt.'' II, 109 ff. \emph{The quantities \(\xi_1\), \(\xi_2\), \(\xi_3\) that give the solution of the form problem are then single-valued automorphic forms in \(\zeta_1\), \(\zeta_2\) belonging to the normal divisor of index} 360 \emph{in the corresponding group of linear substitutions of \(\zeta\), and to write them down explicitly we would turn to Poincaré series.}

If we wanted to carry out this program, experience with equations of the fifth degree suggests it would be better to work with the limit-circle groups of signature \((0,\penalty300  4; 2,\penalty300  2,\penalty300  2,\penalty300  \infty)\) in place of those of signature \((0,\penalty300  4; 2,\penalty300  2,\penalty300  2,\penalty300  5)\). This changes nothing in principle, but it does let us represent \(\xi_1\), \(\xi_2\), \(\xi_3\) by well-convergent \emph{power series} in the expansion variable
\[e^{\frac{2i\pi\zeta}{5}}\]
in place of Poincaré series.

As for the two special cases of irreducible curves \Go{en-eq-759-1}{(1)} of genera \(p=19\) and \(p=10\), in both cases signature \((0,\penalty300  4; 2,\penalty300  2,\penalty300  2,\penalty300  5)\) degenerates into signature \((0,\penalty300  3; 2,\penalty300  5,\penalty300  \infty)\) as two elliptic vertices of the ``\textbf{DB}'' come together. This does not, however, give the simplest polymorphic functions that may be used in those two exceptional cases. The cases instead lead to the two signatures \((0,\penalty300  3; 2,\penalty300  5,\penalty300  5)\) and \((0,\penalty300  3; 2,\penalty300  4,\penalty300  5)\). These cases, like the three cases of reducible curves \Go{en-eq-759-1}{(1)}, have yet to be studied more closely.

\Head{\SecKey{2.4-s7}\HeadMark{2.4-h766}{§ 7. Wiman’s Theorem}§ 7. Wiman's Theorem.}
As an appendix to this chapter, let us add an account of some related investigations. As we have already mentioned several times, the algebraic developments so far fall under a single way of looking at the subject that comes from \Sp{Klein}. The problem of solving a pure equation of degree \(n\), \(x^{n}=a\), takes the shape of a ``unary form problem.'' Behind it is a ``unary group,'' namely the cyclic group \(\mathfrak{G}_{n}\) generated by the substitution \(x'=\varepsilon x\), where \(\varepsilon\) is a primitive \(n\)th root of unity. We are given the value \(a\) of the ``invariant form'' \(x^{n}\) of \(\mathfrak{G}_{n}\). In the ``transcendental solution'' of the form problem, \(\zeta=\ln a=n\cdot\ln x\) is the ``uniformizing variable'' in which \(x\) can be represented as the ``single-valued automorphic function'' \(x=e^{\frac{1}{n}\zeta}\). Next comes the ``general equation of the fifth degree,'' reduced to the ``binary form problem'' for the icosahedron, and then the ``general equation of the sixth \NFolio{FR2}{315}degree,'' which reduces to the ``ternary form problem'' for the Valentiner group. In each of the last two cases we assume the square root of the discriminant has been adjoined.

The question now is how to continue this development. First, Klein succeeded (as we will come back to later) in reducing the general equation of the seventh degree to a ``quaternary form problem'' after adjoining the square root of the discriminant. On the other hand, we can always view the problem of solving the general equation of degree \(n\) as a form problem with \((n-1)\) homogeneous variables, or as a form problem in a space of \((n-2)\) dimensions. We simply write the equation with the term of degree \((n-1)\) absent and take the roots \(x_1\), \(x_2\), \(\cdots\), \(x_n\), which satisfy the relation
\[x_1+x_2+\cdots+x_n=0\]
because the second term is absent, as redundant coordinates of a flat space of \((n-2)\) dimensions. The question then is whether reductions to form problems of smaller dimension, as in the initial cases \(n=5\), 6, 7, remain possible for the higher degrees as well. In his lectures given in 1893 at Evanston near Chicago\Fn{Cf. \Sp{Klein}, ``Evanston Colloquium'' (New York 1894), p. 74.}, \Sp{Klein} conjectured that such a reduction was no longer possible for \(n=8\). \Sp{Wiman} confirmed this conjecture\Fn{``Note über die Vertauschungsgruppe von acht Dingen,''\Qm{39} Göttinger Nachrichten, 1897, p. 55.}\Qt{39}{``Note on the permutation group of eight things''}. Following on from this, \Sp{Wiman} succeeded in proving the following fundamental theorem: \emph{For \(n>7\) there is no collineation group in a space of fewer than \((n-2)\) dimensions that is isomorphic to the symmetric, or even to the alternating, permutation group of degree \(n\)}\Fn{Cf. \Sp{Wiman}'s paper ``Über die Darstellung der symmetrischen und alternierenden Vertauschungsgruppen als Kollineationsgruppen von möglichst geringer Dimensionenanzahl,''\Qm{40} Math. Ann., vol. 52.}\Qt{40}{``On the representation of the symmetric and alternating permutation groups as collineation groups of the least possible number of dimensions''}.

Here we will prove Wiman's theorem at least in the lowest case \(n=8\), following for the most part the account given by \Sp{Weber} in vol. II of his algebra, pp. 373 ff. It is enough to show that in a space of five dimensions (thus with six homogeneous variables) there can be no collineation group isomorphic to the alternating group of degree 8. Then there can be no collineation group there isomorphic to the symmetric permutation group of degree eight either, and still less can such groups occur in a space of even fewer dimensions. But if there is a collineation group in six homogeneous variables isomorphic to the alternating group of degree 8, each divisor of the latter \NFolio{FR2}{316}group also has a corresponding isomorphic divisor in the collineation group. The proof of Wiman's theorem in degree 8 rests on the fact that, for a certain commutative divisor \(\mathfrak{G}_{8}\) of the permutation group which we will specify in a moment, assuming an isomorphic divisor of the collineation group in a space of five dimensions leads to a contradiction.

Besides the identity permutation, the commutative divisor \(\mathfrak{G}_{8}\) in question contains the seven even permutations of period 2 of the eight roots, which we again call \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\cdots\), \(\alpha_8\)\Fn{Here and below we indicate permutations of the roots of the equation of the eighth degree simply by permuting the subscripts 1, 2, 3, \(\cdots\), 8.}.
\[\EqKey{en-eq-770-1}\left\{\begin{aligned}S_1&=(1, 2)\cdot(3, 4)\cdot(5, 6)\cdot(7, 8),\\ S_2&=(1, 3)\cdot(2, 4)\cdot(5, 7)\cdot(6, 8),\\ S_3&=(1, 4)\cdot(2, 3)\cdot(5, 8)\cdot(6, 7),\\ S_4&=(1, 5)\cdot(2, 6)\cdot(3, 7)\cdot(4, 8),\\ S_5&=(1, 6)\cdot(2, 5)\cdot(3, 8)\cdot(4, 7),\\ S_6&=(1, 7)\cdot(2, 8)\cdot(3, 5)\cdot(4, 6),\\ S_7&=(1, 8)\cdot(2, 7)\cdot(3, 6)\cdot(4, 5).\end{aligned}\right.\tag{1}\]
We see at once that the following four relations hold,
\[\EqKey{en-eq-770-2}\left\{\begin{aligned}&S_1\cdot S_3=S_3\cdot S_1=S_2,\quad S_1\cdot S_5=S_5\cdot S_1=S_4,\\ &S_3\cdot S_5=S_5\cdot S_3=S_6,\quad S_1\cdot S_3\cdot S_5=S_7,\end{aligned}\right.\tag{2}\]
and from them it follows that the permutations \(S_0=1\), \(S_1\), \(S_2\), \(\cdots\), \(S_7\) do indeed form an Abelian group \(\mathfrak{G}_{8}\) for which the three substitutions \(S_1\), \(S_3\), \(S_5\) form a ``basis'' (cf. \GoV{I}{en-f-FR1-312}{I, 312}).

If \(\mathfrak{N}\) is the intersection of the normalizer of \(\mathfrak{G}_{8}\) with the alternating group, it is easy to show \emph{that all seven substitutions} \Go{en-eq-770-1}{(1)} \emph{are conjugate within \(\mathfrak{N}\).} For the six permutations
\[\EqKey{en-eq-771-3}\left\{\begin{aligned}&(2, 3)\cdot(6, 7),\quad (2, 4)\cdot(6, 8),\quad (2, 5)\cdot(4, 7)\\ &(2, 6)\cdot(4, 8),\quad (2, 7)\cdot(4, 5),\quad (2, 8)\cdot(4, 6)\end{aligned}\right.\tag{3}\]
belong to the divisor \(\mathfrak{N}\) and transform \(S_1\) into \(S_2\), \(S_3\), \(\cdots\), \(S_7\), respectively, so that they are all conjugate to \(S_1\), and hence any two of them are conjugate within \(\mathfrak{N}\).

The following lemma now holds: \emph{If \(S_i\), \(S_k\), \(S_l\) are any three distinct permutations} \Go{en-eq-770-1}{(1)}, \emph{then there is an even permutation \(T\) that transforms \(S_i\) into itself and \(S_k\) into \(S_l\).}
\[\EqKey{en-eq-772-4}T\cdot S_i\cdot T^{-1}=S_i,\quad T\cdot S_k\cdot T^{-1}=S_l.\tag{4}\]
The theorem holds in general if it holds for \(i=1\). For suppose
\[\EqKey{en-eq-772-5}T\cdot S_1\cdot T^{-1}=S_1,\quad T\cdot S_k\cdot T^{-1}=S_l\tag{5}\]
\NFolio{FR2}{317}holds for each of the 30 combinations \(k\), \(l\) of two indices from the list 2, 3, \(\cdots\), 7, and let \(U\) be the permutation \Go{en-eq-771-3}{(3)} that transforms \(S_1\) into \(S_i\). Set
\[U\cdot T\cdot U^{-1}=T',\quad U\cdot S_k\cdot U^{-1}=S_{k'},\quad U\cdot S_l\cdot U^{-1}=S_{l'}.\]
Conjugating equations \Go{en-eq-772-5}{(5)} by \(U\) then gives
\[\EqKey{en-eq-772-6}T'\cdot S_i\cdot T'^{-1}=S_i,\quad T'\cdot S_{k'}\cdot T'^{-1}=S_{l'}.\tag{6}\]
The 30 pairs \(S_{k'}\), \(S_{l'}\) satisfy \(k'\gtrless i\), \(l'\gtrless i\), \(k'\gtrless l'\), since \(k\) and \(l\) are different from 1 and from each other. No two of these pairs are identical, since that would imply that the corresponding pairs \(S_k\), \(S_l\) were identical. Thus equations \Go{en-eq-772-6}{(6)} do apply to all 30 combinations \(k'\), \(l'\) of two indices from the list 1, 2, \(\cdots\), \(i-1\), \(i+1\), \(\cdots\), 7. We can show further that if the theorem holds for \(i=1\), \(k=2\), it also holds for \(i=1\) and arbitrary \(k\), \(l\), and thus in general. For if \(l=2\), using \(T^{-1}\) in place of \(T\) takes us straight back to the case \(k=2\). If, however, \(k>2\), \(l>2\), then by hypothesis we have the equations
\[\begin{aligned}T'\cdot S_1\cdot T'^{-1}&=S_1,\quad &T'\cdot S_2\cdot T'^{-1}&=S_k,\\ T''\cdot S_1\cdot T''^{-1}&=S_1,\quad &T''\cdot S_2\cdot T''^{-1}&=S_l.\end{aligned}\]
From them it follows easily that
\[(T''\cdot T'^{-1})\cdot S_1\cdot(T'\cdot T''^{-1})=S_1,\quad (T''\cdot T'^{-1})\cdot S_k\cdot(T'\cdot T''^{-1})=S_l\]
so we need only prove our theorem for \(i=1\), \(k=2\) and arbitrary \(l\). But we readily find
\[T\cdot S_1\cdot T^{-1}=S_1,\quad T\cdot S_2\cdot T^{-1}=S_l\]
for \(l=3\), 4, 5, 6, 7, if for \(T\) we take the respective permutation
\[(1, 2)\cdot(5, 6),\quad (3, 5)\cdot(4, 6),\quad (3, 6)\cdot(4, 5),\quad (3, 7)\cdot(4, 8),\quad (3, 8)\cdot(4, 7).\]
This completes the proof of the lemma. Incidentally, all of the permutations \(T\) belong to the divisor \(\mathfrak{N}\).

Let us now suppose there is a collineation group in six homogeneous variables \(x_1\), \(x_2\), \(\cdots\), \(x_6\) isomorphic to the alternating group of degree eight. It then contains divisors corresponding to \(\mathfrak{N}\) and \(\mathfrak{G}_{8}\), which we may again call \(\mathfrak{N}\) and \(\mathfrak{G}_{8}\). Similarly, we denote the collineations in them, like the corresponding permutations, by \(S_i\), \(T\), \(U\). In each of the associated substitutions of \(x_1\), \(x_2\), \(\cdots\), \(x_6\), which we also call \(S_i\), \(T\), \(U\), only the ratios of the coefficients are yet uniquely determined. Still, let us suppose that we have written down some definite choice for each substitution. In the relations among the substitutions corresponding to equations \Go{en-eq-772-4}{(4)} ff., similarity substitutions, which we denote by \(A\), \(A'\), \(\cdots\), still occur at first. Recall that such a similarity substitution of the \(x\) commutes with every \NFolio{FR2}{318}substitution of these variables (cf. \Go{en-f-FR2-3}{p. 3}). The squares of the \(S_i\) are also similarity substitutions, since the collineations \(S_i\) have period 2.

Now \emph{any two collineations \(S_i\), \(S_k\) commute, and so do the substitutions \(S_i\), \(S_k\).} To begin with, for any three distinct indices \(i\), \(k\), \(l\) from the list 1, 2, \(\cdots\), 7, we take the equations
\[\EqKey{en-eq-774-7}S_i\cdot S_k=A\cdot S_k\cdot S_i\tag{7}\]
\[\EqKey{en-eq-774-8}T\cdot S_i\cdot T^{-1}=A'\cdot S_i,\quad T\cdot S_k\cdot T^{-1}=A''\cdot S_l\tag{8}\]
to hold for the substitutions. If we conjugate substitution \Go{en-eq-774-7}{(7)} by \(T\) and use the product of equations \Go{en-eq-774-8}{(8)}, we get
\[T\cdot S_iS_k\cdot T^{-1}=A\cdot A'A''\cdot S_lS_i=A'A''\cdot S_iS_l.\]
Multiplying by the factors \(A'^{-1}\), \(A''^{-1}\) gives
\[\EqKey{en-eq-774-9}S_i\cdot S_l=A\cdot S_l\cdot S_i\tag{9}\]
with the same similarity substitution \(A\) as in \Go{en-eq-774-7}{(7)}. Applying \(S_i\) and then substitution \Go{en-eq-774-7}{(7)} gives, since \(S_i^{2}\) is a similarity substitution and commutes with \(S_k\),
\[S_i\cdot S_k\cdot S_i=A\cdot S_i^{2}\cdot S_k.\tag{10}\]
If we start with \Go{en-eq-774-7}{(7)} and follow it with \(S_i\), we get
\[S_i^{2}\cdot S_k=A\cdot S_iS_kS_i=A^{2}\cdot S_i^{2}S_k.\]
Thus \(A^{2}=1\), so \(A\) is either the identity substitution or the substitution
\[x_1'=-x_1,\quad x_2'=-x_2,\quad \cdots,\quad x_6'=-x_6.\]
In both cases \Go{en-eq-774-7}{(7)} and \Go{en-eq-774-9}{(9)} give
\[\EqKey{en-eq-774-11}S_k\cdot S_i=A\cdot S_i\cdot S_k,\quad S_l\cdot S_i=A\cdot S_i\cdot S_l.\tag{11}\]
Now let the substitution \(S_k\cdot S_l\) take the place of \(S_l\). The corresponding collineation is also contained in \(\mathfrak{G}_{8}\). The two equations that take the place of \Go{en-eq-774-8}{(8)} are then
\[\EqKey{en-eq-774-12}T'\cdot S_i\cdot T'^{-1}=A'''\cdot S_i,\quad T'\cdot S_k\cdot T'^{-1}=A''''\cdot S_kS_l.\tag{12}\]
We can apply the same reasoning to \Go{en-eq-774-7}{(7)} and \Go{en-eq-774-12}{(12)} as we did above to \Go{en-eq-774-7}{(7)} and \Go{en-eq-774-8}{(8)}. In place of \Go{en-eq-774-9}{(9)} we get
\[\EqKey{en-eq-774-13}S_i\cdot S_kS_l=A\cdot S_kS_l\cdot S_i,\quad S_kS_l\cdot S_i=A\cdot S_i\cdot S_kS_l\tag{13}\]
with the same substitution \(A\) as before. If we now apply substitution \Go{en-eq-774-9}{(9)} and then the first substitution \Go{en-eq-774-11}{(11)}, and bear in mind that \(S_i^{2}\) is a similarity substitution, it follows that
\[S_k\cdot S_i^{2}\cdot S_l=S_k\cdot S_l\cdot S_i^{2}=A^{2}\cdot S_iS_k\cdot S_lS_i,\quad S_k\cdot S_l\cdot S_i=S_i\cdot S_k\cdot S_l\]
\NFolio{FR2}{319}and so, finally, comparison with the second equation \Go{en-eq-774-13}{(13)} gives \(A=1\) and, as we set out to prove, \(S_i\cdot S_k=S_k\cdot S_i\). That is, the substitutions \(S\) also commute.

By \Go{en-f-FR2-13}{p. 13}, with a suitable choice of coordinate system for the \(x\) we can bring, say, substitution \(S_1\) into the ``normal form''
\[\EqKey{en-eq-775-14}x_1'=\mu_1x_1,\quad x_2'=\mu_2x_2,\quad x_3'=\mu_3x_3,\quad \cdots,\quad x_6'=\mu_6x_6.\tag{14}\]
Here the \(\mu\) are the irrational invariants or ``multipliers'' of the substitution (cf. \Go{en-f-FR2-7}{p. 7}). Since \(S_1^{2}\) is a similarity substitution, the \(\mu\) agree with one another apart from sign. We can now write \(S_1\) as a substitution in such a way that its multipliers become \(+1\) or \(-1\)\Fn{Of course, we may still multiply all the coefficients by the common factor \(-1\).}. Let \(\alpha\) multipliers equal \(-1\) and \((6-\alpha)\) equal \(+1\). We can then arrange the \(x\) so that the final form of \(S_1\) as a substitution is
\[\EqKey{en-eq-775-15}x_1'=-x_1,\quad \cdots,\quad x_{\alpha}'=-x_{\alpha},\quad x_{\alpha+1}'=+x_{\alpha+1},\quad \cdots,\quad x_6'=x_6.\tag{15}\]
Since \(S_1\) is distinct from the identity substitution, the number \(\alpha\) lies in the interval \(0<\alpha<6\).

We write substitution \(S_3\) in the form
\[\EqKey{en-eq-776-16}x_i'=c_{i1}x_1+c_{i2}x_2+\cdots+c_{i6}x_6.\tag{16}\]
But if we require substitutions \(S_1\cdot S_3\) and \(S_3\cdot S_1\) to be equal, using \(S_1\) in its provisional form \Go{en-eq-775-14}{(14)}, the law for composing two substitutions (cf. \Go{en-f-FR2-3}{p. 3}) gives
\[\mu_ic_{ik}=\mu_k\cdot c_{ik}.\tag{17}\]
Thus if \(\mu_i\neq\mu_k\), then \(c_{ik}\) vanishes. It follows from the final form \Go{en-eq-775-15}{(15)} of \(S_1\) that in the matrix of \(S_3\) only the \(\alpha^{2}\) entries at the upper left and the \((6-\alpha)^{2}\) at the lower right can be nonzero. If we now apply a transformation to \(x_1\), \(x_2\), \(\cdots\), \(x_{\alpha}\) alone to bring this part of \(S_3\) into ``normal form'' (\Go{en-f-FR2-13}{p. 13}), then \(S_1\) behaves like a similarity substitution with respect to this transformation and thus retains its form \Go{en-eq-775-15}{(15)}. We can likewise apply a transformation to \(x_{\alpha+1}\), \(\cdots\), \(x_6\) alone to bring the rest of \(S_3\) into normal form while leaving \(S_1\) as it stands. Thus the final form of \(S_3\) is now \Go{en-eq-775-14}{(14)}. Also, the first \(\alpha\) coordinates and likewise the last \((6-\alpha)\) may still be rearranged without altering \Go{en-eq-775-15}{(15)}. So we may take \(S_3\) in form \Go{en-eq-775-14}{(14)} with the first \(\beta\) multipliers equal to \(-1\), the next \((\alpha-\beta)\) equal to \(+1\), the following \(\gamma\) multipliers equal to \(-1\), and the last \((6-\alpha-\gamma)\) equal to \(+1\).

\NFolio{FR2}{320}Now let \(S_5\) be written in form \Go{en-eq-776-16}{(16)}. Since it commutes with \(S_1\), again only the \(\alpha^{2}\) coefficients at the upper left and the \((6-\alpha)^{2}\) at the lower right can be nonzero. But now there is also the requirement that it commute with \(S_3\). In the matrix of those \(\alpha^{2}\) coefficients, in turn only the \(\beta^{2}\) at the upper left and the \((\alpha-\beta)^{2}\) at the lower right can be nonzero. The same reasoning applies to the last \((6-\alpha)^{2}\) coefficients \(c\). Clearly we can now apply four transformations in succession, acting on \(\beta\), \(\alpha-\beta\), \(\gamma\), \(6-\alpha-\gamma\) variables respectively, so that \(S_5\) ultimately also has normal form \Go{en-eq-775-14}{(14)} while \(S_1\) and \(S_3\) are unchanged. Of course, we may again choose the final form of \(S_5\) so that the multipliers are all equal to \(+1\) or \(-1\). Finally, recalling equations \Go{en-eq-770-2}{(2)}, which construct \(S_2\), \(S_4\), \(S_6\), and \(S_7\) from \(S_1\), \(S_3\), \(S_5\), we arrive at the theorem: \emph{We can choose the variables \(x\) so that all seven substitutions \(S\) have the form} \Go{en-eq-775-14}{(14)}, \emph{with the multipliers \(\mu\) restricted to the values \(+1\) and \(-1\).}

There are now several different types of substitution \(S\) of our kind, depending on the number \(\pi\) of positive and \(\nu\) of negative multipliers. If we denote the individual type by the symbol \((\pi, \nu)\), the types are \((5, 1)\), \((4, 2)\), \((3, 3)\), \((2, 4)\) \((1, 5)\). If we work with collineations, we are still free to include a common factor \(-1\) in all six coefficients of each substitution \(S\). In that case the types \((5, 1)\) and \((1, 5)\) are essentially the same, as are \((4, 2)\) and \((2, 4)\), so that for collineations we have only \emph{three} essentially different types.

Within the group \(\mathfrak{N}\) the seven substitutions \(S\) are conjugate. Thus by \Go{en-f-FR2-7}{p. 7} they have the same sets of multipliers (apart from their arrangement, of course). Therefore the collineations \(S\) all belong to one and the same type. Neither of the types \((5, 1)\), \((3, 3)\) is possible, for composing two substitutions of either type gives a substitution of type \((4, 2)\)\Fn{For types \((5, 1)\), \((3, 3)\) the determinant of the substitution is \(-1\), whereas for \((4, 2)\) it is \(+1\).}. Hence all seven substitutions \(S\) are of type \((4, 2)\).

We easily count 15 substitutions of type \((4, 2)\) in all, which together with the identity substitution yield a commutative collineation group \(\mathfrak{G}_{16}\). Any three of its substitutions distinct from one another and from the identity substitution give a basis for a commutative divisor \(\mathfrak{G}_{8}\) of \(\mathfrak{G}_{16}\). Let us now take the particular \(\mathfrak{G}_{8}\) that is contained as a divisor in the collineation group \(\mathfrak{N}\) assumed to exist. Denoting each substitution \(S\) briefly by listing the signs of its coefficients, we can think of the \(x\) as ordered so that \(\mathfrak{G}_{8}\) contains a first \NFolio{FR2}{321}substitution \(S_i=(-,\penalty300  -,\penalty300  +,\penalty300  +,\penalty300  +,\penalty300  +)\). Then \(\mathfrak{G}_{8}\) certainly has a second substitution whose first two coefficients are equal. Otherwise the others would all be substitutions whose first two coefficients have opposite signs. But then composing two such substitutions immediately gives a substitution \(S\) whose first two coefficients are equal. Since we can still rearrange the four variables \(x_3\), \(\cdots\), \(x_6\) without changing \(S_i\), we may assume that a second substitution \(S_k\) is given in the form \((+,\penalty300  +,\penalty300  -,\penalty300  -,\penalty300  +,\penalty300  +)\).

Let \(S_l\) be any of the other five substitutions and return to equations \Go{en-eq-774-8}{(8)}. Combining the first of equations \Go{en-eq-774-8}{(8)} with itself gives \(A'^{2}=1\). Thus \(A'\) is either the identity substitution or changes the signs of all the \(x\) at once. The latter is impossible, since the set of multipliers of \(S_i\) is unchanged by conjugation by \(T\). Thus \(T\cdot S_i=S_i\cdot T\), which as above implies that in \(T\) only the four coefficients at the upper left and the 16 at the lower right can be nonzero. But then the second of equations \Go{en-eq-774-8}{(8)} immediately shows that the first two coefficients in \(S_l\) are also equal. Thus the first two coefficients agree in each of the seven substitutions \(S\). Now make the same argument with the roles of \(S_i\) and \(S_k\) interchanged. We find that in each of the seven substitutions \(S\) the third coefficient also agrees with the fourth. But then we have only the three substitutions
\[\begin{gathered}(-, -, +, +, +, +),\quad (+, +, -, -, +, +),\\ (+, +, +, +, -, -),\end{gathered}\]
at our disposal, so there is no \(\mathfrak{G}_{8}\) that can serve our purpose. This finally proves \Sp{Wiman}'s theorem in the case \(n=8\).

\Head{\SecKey{2.4-s8}\HeadMark{2.4-h782}{§ 8. Quaternary Collineation Group for the General Equation of the Seventh Degree}§ 8. Quaternary Collineation Group for the General Equation of the Seventh Degree.}
As far as equations without an affect are concerned, Wiman's theorem tells us that the program of our \emph{algebraic} developments so far is exhausted at degree 7. Beyond that point, algebraic reduction of the general equation of degree \(n\) to a form problem of fewer than \((n-2)\) dimensions is impossible. The transcendental solution would have to start directly from the equation of degree \(n\) itself, treated as a form problem of \((n-2)\) dimensions. It is only in degree 7 that the general equation can apparently still be reduced to a form problem with fewer than five variables. Indeed, by an interesting argument in line geometry, \Sp{Klein} succeeded in constructing a collineation group \NFolio{FR2}{322}in a space of three dimensions, hence with four homogeneous variables, that is isomorphic to the alternating permutation group of degree 7\Fn{``Zur Theorie der allgemeinen Gleichungen sechsten und siebenten Grades,'' Math. Ann., vol. 28 (1886), or ``Ges. Abhandl.'' II, 439.}.

To sketch at least the main ideas of this development, we take the general equation of the seventh degree at once in the form corresponding to the ``principal equation'' of the fifth degree (cf. \Go{en-f-FR2-64}{p. 64}),
\[z^{7}+a_3z^{4}+a_4z^{3}+a_5z^{2}+a_6z+a_7=0\tag{1}\]
that is, we assume an equation in which a Tschirnhaus transformation has removed the second and third terms from the outset. The roots of the equation, say \(\alpha_0\), \(\alpha_1\), \(\cdots\), \(\alpha_6\), then satisfy the two equations
\[\EqKey{en-eq-784-2}\sum_{k=0}^{6}\alpha_k=0,\quad \sum_{k=0}^{6}\alpha_k^{2}=0.\tag{2}\]

Using the seventh root of unity \(\varepsilon=e^{\frac{2i\pi}{7}}\), we form the six Lagrange solvents (cf. \GoV{I}{en-f-FR1-413}{I, 413})
\[\beta_m=\alpha_0+\varepsilon^{m}\alpha_1+\varepsilon^{2m}\alpha_2+\varepsilon^{3m}\alpha_3+\cdots+\varepsilon^{6m}\alpha_6,\quad m=1, 2, \cdots, 6\tag{3}\]
and, by the first of equations \Go{en-eq-784-2}{(2)}, express the roots \(\alpha\) in terms of the \(\beta\) in turn as
\[\EqKey{en-eq-785-4}7\alpha_n=\varepsilon^{-n}\beta_1+\varepsilon^{-2n}\beta_2+\varepsilon^{-3n}\beta_3+\cdots+\varepsilon^{-6n}\beta_6,\quad n=0, 1, \cdots, 6.\tag{4}\]
Rewriting the second power sum of the roots \(\alpha\) in terms of the quantities \(\beta\) gives
\[7(\alpha_0^{2}+\alpha_1^{2}+\alpha_2^{2}+\cdots+\alpha_6^{2})=2(\beta_1\beta_6+\beta_2\beta_5+\beta_3\beta_4).\tag{5}\]

Let \(S\) and \(T\) be the following two permutations of the roots \(\alpha\).
\[\EqKey{en-eq-786-6}S=(\alpha_0, \alpha_1, \alpha_2, \cdots, \alpha_6),\quad T=(\alpha_3, \alpha_4).\tag{6}\]
By the first theorem of § 6 in \GoV{I}{en-f-FR1-345}{I, 345}, the permutations \(S\) and \(T\) generate the symmetric permutation group of the seventh degree. If we use \Go{en-eq-784-2}{(2)} to write \(\alpha_0\) as the negative sum of the other roots, we can view the permutations \Go{en-eq-786-6}{(6)} as linear integral substitutions of \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_6\). Then \(S\) has determinant 1, and \(T\) has determinant \(-1\). They generate a \(\mathfrak{G}_{5040}\) of such substitutions isomorphic to the symmetric permutation group of the seventh degree. The unimodular substitutions of this \(\mathfrak{G}_{5040}\) form a normal divisor \(\mathfrak{G}_{2520}\) isomorphic to the alternating permutation group of the seventh degree.

\NFolio{FR2}{323}Now transform this group \(\mathfrak{G}_{5040}\) to the variables \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_6\). The substitution used for this transformation,
\[\beta_m=(\varepsilon^{m}-1)\alpha_1+(\varepsilon^{2m}-1)\alpha_2+\cdots+(\varepsilon^{6m}-1)\alpha_6\tag{7}\]
with \(m=1\), 2, \(\cdots\), 6, is nonsingular. The substitution \(S\) easily converts to the form
\[\EqKey{en-eq-787-8}\beta_m'=\varepsilon^{-m}\beta_m,\quad m=1, 2, \cdots, 6\tag{8}\]
and \(T\) is also easy to write down, though its expression is slightly more complicated. \emph{We arrive at a \(\mathfrak{G}_{5040}\) of linear substitutions of \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_6\) for which the left-hand side of the equation connecting the \(\beta\),}
\[\EqKey{en-eq-787-9}\beta_1\beta_6+\beta_2\beta_5+\beta_3\beta_4=0\tag{9}\]
\emph{is an absolute invariant. Half are unimodular and the other half have determinant \(-1\).} Of course, the isomorphism with the permutation groups of the seventh degree still holds.

This last description allows a very simple geometric interpretation in three-dimensional space. If \(x_1\), \(x_2\), \(x_3\), \(x_4\) and \(y_1\), \(y_2\), \(y_3\), \(y_4\) are the homogeneous coordinates of two points, the Plücker line coordinates \(p_{12}\), \(p_{13}\), \(p_{14}\), \(p_{34}\), \(p_{42}\), \(p_{23}\) of the line through both points are given by
\[\EqKey{en-eq-788-10}p_{ik}=x_iy_k-x_ky_i\tag{10}\]
and are related by
\[\EqKey{en-eq-788-11}p_{12}p_{34}+p_{13}p_{42}+p_{14}p_{23}=0,\tag{11}\]
which is an identity in the \(x\) and \(y\). Apart from this, the \(p_{ik}\) are freely variable as homogeneous line coordinates. We may therefore interpret the quantities \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_6\) subject to relation \Go{en-eq-787-9}{(9)} as line coordinates in space, for instance by setting
\[\EqKey{en-eq-788-12}\left\{\begin{aligned}\beta_6&=p_{12},\quad &\beta_3&=p_{13},\quad &\beta_5&=p_{14},\\ \beta_1&=p_{34},\quad &\beta_4&=p_{42},\quad &\beta_2&=p_{23}.\end{aligned}\right.\tag{12}\]
By \Go{en-eq-785-4}{(4)} the roots \(\alpha\) are expressed in line coordinates as follows.
\[\EqKey{en-eq-788-13}7\alpha_n=\varepsilon^{n}p_{12}+\varepsilon^{4n}p_{13}+\varepsilon^{2n}p_{14}+\varepsilon^{6n}p_{34}+\varepsilon^{3n}p_{42}+\varepsilon^{5n}p_{23}.\tag{13}\]
We have the theorem \emph{that to each set of values \(\alpha_0\), \(\alpha_1\), \(\cdots\), \(\alpha_6\) there corresponds a unique line in space, given by the calculated coordinates \(p_{ik}\). To the \(5040\) sets of values of the roots arising from permutations of the \(\alpha\) correspond just as many lines in space. Their coordinates \(p_{ik}\) are obtained from the coordinates of a first such line by the \(5040\) substitutions of the \(\mathfrak{G}_{5040}\) found above for the \(\beta\) and hence for the \(p_{ik}\).}

\NFolio{FR2}{324}To return to point coordinates, we must introduce the corresponding plane coordinates alongside them. If \(u_1\), \(u_2\), \(u_3\), \(u_4\) and \(v_1\), \(v_2\), \(v_3\), \(v_4\) are the coordinates of two planes, the line coordinates \(q_{12}\), \(q_{13}\), \(q_{14}\), \(q_{34}\), \(q_{42}\), \(q_{23}\) of their line of intersection are given by
\[q_{ik}=u_iv_k-u_kv_i.\tag{14}\]
Their relation to the coordinates \(p\) of the same line\Fn{For line coordinates, see the textbooks of solid geometry, or the articles by E. \Sp{Müller}, ``Die verschiedenen Koordinatensysteme,''\Qm{41} in vol. III, 1, 1 of the Enzyklopädie, pp. 722 ff., and K. \Sp{Zindler}, ``Algebraische Liniengeometrie,'' in the same work, vol. III, 2, 2, pp. 973 ff.}\Qt{41}{``The various systems of coordinates''} is
\[\EqKey{en-eq-789-15}\left\{\begin{aligned}q_{12}&=p_{34},\quad &q_{13}&=p_{42},\quad &q_{14}&=p_{23},\\ q_{34}&=p_{12},\quad &q_{42}&=p_{13},\quad &q_{23}&=p_{14}.\end{aligned}\right.\tag{15}\]
By a theorem of \Sp{Klein}'s\Fn{Cf. ``Ges. Abhandl.'' II, 272.}, any linear homogeneous transformation of the line coordinates \(p\) that leaves the quadratic form on the left of \Go{en-eq-788-11}{(11)} absolutely invariant corresponds either to a collineation of space or to a duality transformation (an interchange of points and planes). We have the first or the second according as the determinant of the substitution of the \(p\), whose square is \(+1\), has the value \(+1\) or \(-1\). Now the \(7!\) permutations of the roots \(\alpha\) give just as many linear substitutions of the \(p_{ik}\), with determinant 1 for the \(\tfrac{1}{2}7!\) even permutations and determinant \(-1\) for the rest. This gives our main result: \emph{To the alternating permutation group of the seven roots \(\alpha\) there corresponds an isomorphic group \(\mathfrak{G}_{2520}\) of collineations of space. Likewise to the symmetric group there corresponds a \(\mathfrak{G}_{5040}\) that contains, besides those \(2520\) collineations, just as many duality transformations of space.}

We will also call the generating operations corresponding to permutations \Go{en-eq-786-6}{(6)} \(S\) and \(T\). From \Go{en-eq-787-8}{(8)} and \Go{en-eq-788-12}{(12)} the permutation \(S\) gives the substitution of the \(p_{ik}\)
\[\left\{\begin{aligned}p_{12}'&=\varepsilon p_{12},\quad &p_{13}'&=\varepsilon^{4}p_{13},\quad &p_{14}'&=\varepsilon^{2}p_{14},\\ p_{34}'&=\varepsilon^{6}p_{34},\quad &p_{42}'&=\varepsilon^{3}p_{42},\quad &p_{23}'&=\varepsilon^{5}p_{23}.\end{aligned}\right.\tag{16}\]
The corresponding collineation \(S\) is uniquely determined. Written as a quaternary substitution of the \(x\), it is
\[\pm x_1'=x_1,\quad \pm x_2'=\varepsilon x_2,\quad \pm x_3'=\varepsilon^{4}x_3,\quad \pm x_4'=\varepsilon^{2}x_4\tag{17}\]
where we take either all the upper or all the lower signs. Either choice of sign will do. The operation \(T\), which interchanges \(\alpha_3\) and \(\alpha_4\), maps the equation \(\alpha_4-\alpha_3=0\), which in the \(p_{ik}\) is written as
\[\EqKey{en-eq-790-18}(\varepsilon^{4}-\varepsilon^{3})(p_{12}-p_{34})+(\varepsilon-\varepsilon^{6})(p_{14}-p_{23})+(\varepsilon^{2}-\varepsilon^{5})(p_{13}-p_{42})=0,\tag{18}\]
\NFolio{FR2}{325}into itself, and hence likewise the linear complex represented by \Go{en-eq-790-18}{(18)}. By virtue of this complex, each point of space corresponds to a plane (and conversely), and this duality transformation gives the desired form of operation \(T\). Substituting expressions \Go{en-eq-788-10}{(10)} into \Go{en-eq-790-18}{(18)} and collecting by the \(y\) gives
\[\begin{aligned} & y_1\left(-(\varepsilon^4-\varepsilon^3)x_2-(\varepsilon^2-\varepsilon^5)x_3-(\varepsilon-\varepsilon^6)x_4\right) \\ & +y_2\left((\varepsilon^4-\varepsilon^3)x_1+(\varepsilon-\varepsilon^6)x_3-(\varepsilon^2-\varepsilon^5)x_4\right) \\ & +y_3\left((\varepsilon^2-\varepsilon^5)x_1-(\varepsilon-\varepsilon^6)x_2+(\varepsilon^4-\varepsilon^3)x_4\right) \\ & +y_4\left((\varepsilon-\varepsilon^6)x_1+(\varepsilon^2-\varepsilon^5)x_2-(\varepsilon^4-\varepsilon^3)x_3\right)=0 \end{aligned}\]
Introducing a factor of proportionality \(\sigma\), we thus have to write the duality transformation \(T\) of space in the form
\[\EqKey{en-eq-790-19}\left\{\begin{aligned} \sigma u_1&=*+(\varepsilon^4-\varepsilon^3)x_2+(\varepsilon^2-\varepsilon^5)x_3+(\varepsilon-\varepsilon^6)x_4, \\ \sigma u_2&=-(\varepsilon^4-\varepsilon^3)x_1+*-(\varepsilon-\varepsilon^6)x_3+(\varepsilon^2-\varepsilon^5)x_4, \\ \sigma u_3&=-(\varepsilon^2-\varepsilon^5)x_1+(\varepsilon-\varepsilon^6)x_2+*-(\varepsilon^4-\varepsilon^3)x_4, \\ \sigma u_4&=-(\varepsilon-\varepsilon^6)x_1-(\varepsilon^2-\varepsilon^5)x_2+(\varepsilon^4-\varepsilon^3)x_3+*, \end{aligned}\right.\tag{19}\]
where the stars draw attention to the absence of the four diagonal terms.

To determine the factor \(\sigma\), \Sp{Klein} applies substitution \(T\) to the edge of the coordinate tetrahedron given by \(x_3=0\), \(x_4=0\). This may be viewed as the line joining the two vertices of the tetrahedron
\[\EqKey{en-eq-791-20}\left\{\begin{aligned} x_1&=\sigma, & x_2&=0, & x_3&=0, & x_4&=0, \\ y_1&=0, & y_2&=\sigma, & y_3&=0, & y_4&=0 \end{aligned}\right.\tag{20}\]
and consequently has the line coordinates
\[\EqKey{en-eq-791-21}p_{12}=\sigma^2,\quad p_{13}=0,\quad p_{14}=0,\quad p_{34}=0,\quad p_{42}=0,\quad p_{23}=0.\tag{21}\]
By \Go{en-eq-790-19}{(19)}, the two sets of point coordinates \Go{en-eq-791-20}{(20)} correspond to the two sets of plane coordinates
\[\left\{\begin{aligned} u_1&=0, & u_2&=\varepsilon^3-\varepsilon^4, & u_3&=\varepsilon^5-\varepsilon^2, & u_4&=\varepsilon^6-\varepsilon, \\ v_1&=\varepsilon^4-\varepsilon^3, & v_2&=0, & v_3&=\varepsilon-\varepsilon^6, & v_4&=\varepsilon^5-\varepsilon^2. \end{aligned}\right.\tag{22}\]
For the line of intersection of these two planes, \Go{en-eq-789-15}{(15)} gives the coordinates
\[\EqKey{en-eq-791-23}\left\{\begin{aligned} p_{12}&=q_{34}=-5-\varepsilon-\varepsilon^6, & p_{34}&=q_{12}=-2+\varepsilon+\varepsilon^6, \\ p_{13}&=q_{42}=-\varepsilon+\varepsilon^2+\varepsilon^5-\varepsilon^6, & p_{42}&=q_{13}=\varepsilon-\varepsilon^2-\varepsilon^5+\varepsilon^6, \\ p_{14}&=q_{23}=-\varepsilon^2+\varepsilon^3+\varepsilon^4-\varepsilon^5, & p_{23}&=q_{14}=\varepsilon^2-\varepsilon^3-\varepsilon^4+\varepsilon^5. \end{aligned}\right.\tag{23}\]
Thus the two sets of coordinates \Go{en-eq-791-21}{(21)} and \Go{en-eq-791-23}{(23)} are interchanged by substitution \(T\). Let us return to the roots \(\alpha\), \NFolio{FR2}{326}which we compute from \Go{en-eq-788-13}{(13)}, and let \(\alpha_0\), \(\alpha_1\), \(\cdots\), \(\alpha_6\) be the values corresponding to the \(p_{ik}\) given in \Go{en-eq-791-21}{(21)}, and \(\alpha_0'\), \(\alpha_1'\), \(\cdots\), \(\alpha_6'\) the values corresponding to those in \Go{en-eq-791-23}{(23)}. Then the equations
\[\begin{gathered} \alpha_0'=\alpha_0,\quad \alpha_1'=\alpha_1,\quad \alpha_2'=\alpha_2,\quad \alpha_3'=\alpha_4,\quad \alpha_4'=\alpha_3, \\ \alpha_5'=\alpha_5,\quad \alpha_6'=\alpha_6 \end{gathered}\]
must hold. Now it follows readily from \Go{en-eq-788-13}{(13)} that
\[\begin{gathered} \begin{aligned} 7\alpha_0&=\sigma^2, & 7\alpha_1&=\varepsilon\sigma^2, & 7\alpha_2&=\varepsilon^2\sigma^2, & 7\alpha_3&=\varepsilon^3\sigma^2, \\ 7\alpha_4&=\varepsilon^4\sigma^2, & 7\alpha_5&=\varepsilon^5\sigma^2, & 7\alpha_6&=\varepsilon^6\sigma^2, \end{aligned} \\ \begin{aligned} 7\alpha_0'&=-7, & 7\alpha_1'&=-7\varepsilon, & 7\alpha_2'&=-7\varepsilon^2, & 7\alpha_3'&=-7\varepsilon^4, \\ 7\alpha_4'&=-7\varepsilon^3, & 7\alpha_5'&=-7\varepsilon^5, & 7\alpha_6'&=-7\varepsilon^6. \end{aligned} \end{gathered}\]
This gives us the factor \(\sigma=\pm i\sqrt{7}\) and, at least for the particular lines considered, confirms the reasoning that led to \Go{en-eq-790-19}{(19)}. We record the result: \emph{The group \(\mathfrak{G}_{5040}\) of collineations and duality transformations of space can be generated by the two particular operations}
\[\pm x_1'=x_1,\quad \pm x_2'=\varepsilon x_2,\quad \pm x_3'=\varepsilon^4x_3,\quad \pm x_4'=\varepsilon^2x_4\tag{S}\]
\[\left\{\begin{aligned} \pm i\sqrt{7}u_1&=*+(\varepsilon^4-\varepsilon^3)x_2+(\varepsilon^2-\varepsilon^5)x_3+(\varepsilon-\varepsilon^6)x_4, \\ \pm i\sqrt{7}u_2&=-(\varepsilon^4-\varepsilon^3)x_1+*-(\varepsilon-\varepsilon^6)x_3+(\varepsilon^2-\varepsilon^5)x_4, \\ \pm i\sqrt{7}u_3&=-(\varepsilon^2-\varepsilon^5)x_1+(\varepsilon-\varepsilon^6)x_2+*-(\varepsilon^4-\varepsilon^3)x_4, \\ \pm i\sqrt{7}u_4&=-(\varepsilon-\varepsilon^6)x_1-(\varepsilon^2-\varepsilon^5)x_2+(\varepsilon^4-\varepsilon^3)x_3+*. \end{aligned}\right.\tag{T}\]
Because of the two signs, the collineation group \(\mathfrak{G}_{2520}\) corresponds at first to a \(\mathfrak{G}_{2\cdot 2520}\) of quaternary substitutions of the \(x\). \Sp{Klein} answered in the negative the question of whether this \(\mathfrak{G}_{2\cdot 2520}\) contains a divisor \(\mathfrak{G}_{2520}\) of quaternary substitutions of the \(x\) isomorphic to the collineation group, just as he did the corresponding question for the icosahedral group.

The collineation group \(\mathfrak{G}_{2520}\) and its invariant forms have yet to be investigated in detail. However, the last part of the paper cited on \Go{en-f-FR2-322}{p. 322} contains \Sp{Klein}'s account of reducing the general equation of the seventh degree to the form problem for \(\mathfrak{G}_{2520}\).

\Head{\SecKey{2.4-s9}\HeadMark{2.4-h793}{§ 9. Report on Further Investigations}§ 9. Report on Further Investigations.}
As explained in \Go{en-2.4-s7}{§ 7}, for \(n>7\) the general equation of degree \(n\) appears to admit no reduction to a form problem of fewer than \((n-2)\) dimensions. Still, for equations with an affect, \NFolio{FR2}{327}the method of solution used so far may yet succeed, namely reduction to a form problem of the smallest possible dimension together with its transcendental solution. It will be of particular interest to see what part the two simple nonmetacyclic groups next after order 360, \(\mathfrak{G}_{504}\) and \(\mathfrak{G}_{660}\) (cf. \GoV{I}{en-f-FR1-310}{I, 310}), might play here.

The first of these two groups was found by \Sp{Cole}\Fn{Besides the papers already cited in \GoV{I}{en-f-FR1-310}{I, 310}, cf. the note ``List of the substitutiongroups of nine letters,'' Quarterly Journ., vol. 26, which defines \(\mathfrak{G}_{504}\) as a permutation group of nine objects.}. \Sp{Wiman}\Fn{At the end of the note ``Über die Vertauschungsgruppe von acht Dingen,''\Qm{42} Gött. Nachr. of 1897, p. 62.}\Qt{42}{``On the permutation group of eight things''} and the author\Fn{In the paper ``Über eine einfache Gruppe von 504 Operationen,''\Qm{43} Math. Ann., vol. 52, p. 321.}\Qt{43}{``On a simple group of 504 operations''} have also studied it. The last of these papers gives a transcendental foundation for the group \(\mathfrak{G}_{504}\). It starts from the limit-circle group of signature \((0,\penalty300  3; 2,\penalty300  3,\penalty300  7)\), which can be defined arithmetically by means of the cubic field belonging to the algebraic integer
\[\eta=e^{\frac{2i\pi}{7}}+e^{-\frac{2i\pi}{7}}.\tag{1}\]
This number \(\eta\) satisfies the cubic resolvent
\[\eta^3+\eta^2-2\eta-1=0\tag{2}\]
of the cyclotomic equation for division of degree seven. The limit-circle group in question is then built from the quadrimodular substitutions
\[S=\begin{pmatrix} A+B\sqrt{\eta-1}, & C+D\sqrt{\eta-1} \\ -C+D\sqrt{\eta-1}, & A-B\sqrt{\eta-1} \end{pmatrix}\tag{3}\]
in which \(A\), \(B\), \(C\), \(D\) are integers of that cubic field subject, however, to certain congruences \(\mkern-8mu\mon{2}\). This group contains a normal divisor of index 504 that can be defined as a congruence group of level two. Its quotient group is precisely our \(\mathfrak{G}_{504}\). This gives a very convenient way to investigate the structure of \(\mathfrak{G}_{504}\), and it also makes \(\mathfrak{G}_{504}\) accessible by the methods of both the theory of functions and algebra.

On the algebraic side, it is easy to see that the lowest-degree resolvent of the algebraic problem belonging to \(\mathfrak{G}_{504}\) has degree nine. In fact, in the special case given by the limit-circle group just mentioned, it is easy \NFolio{FR2}{328}to write it as an equation in one parameter\Fn{This is the equation by which \Sp{Goursat} expresses the commensurability of the two limit-circle groups of signatures \((0,\penalty300  3; 2,\penalty300  3,\penalty300  7)\) and \((0,\penalty300  3; 2,\penalty300  7,\penalty300  7)\). Cf. his ``Recherches sur l'équation de Kummer,''\Qm{44} Akten der Finnischen Akad. in Helsingfors, 1888, vol. 15, pp. 90 ff.}\Qt{44}{``Investigations of Kummer's equation''}. \Sp{Wiman} leaves open, in the place cited, the possibility that the equation of the ninth degree can be reduced to a form problem in a space of six dimensions, but rules out any further reduction in the number of dimensions.

The theory of the next simple nonmetacyclic group, \(\mathfrak{G}_{660}\), has been developed in much greater detail. The principal congruence group of level eleven has index 660 in the modular group, and the corresponding quotient group gives a first representation of \(\mathfrak{G}_{660}\). The equations of lowest degree whose Galois group is our \(\mathfrak{G}_{660}\) are therefore the modular equation of degree twelve for transformation of the eleventh degree of the elliptic functions and its two resolvents of degree eleven discovered by \Sp{Galois}. \Sp{Klein} devoted a detailed investigation to this subject, taking up where his theory of the ternary \(\mathfrak{G}_{168}\) left off, and brought it to an equally successful conclusion despite considerably greater difficulties\Fn{``Über die Transformation elfter Ordnung der elliptischen Funktionen,''\Qm{45} Math. Ann., vol. 15, or ``Ges. Abhandl.'' III, 140 ff.}\Qt{45}{``On the transformation of the eleventh order of elliptic functions''}. He succeeds in writing out in their simplest form the resolvents of degree eleven that Hermite had already worked on without conclusive success, and above all he develops the reduction of the equations in question to a form problem in five variables\Fn{Cf. also the much more detailed account in ``Modulfunkt.'' II, 401 ff.}. Admittedly, for the collineation group in four-dimensional space that occurs here, only a ``special form problem'' comes into play, corresponding in the ternary \(\mathfrak{G}_{168}\) to the special problem in which the invariant \(F\) of the fourth degree vanishes. The corresponding general form problem has yet to be investigated.

These developments have long since been extended to transformations of the elliptic functions of arbitrary prime degree. If \(n>11\), the modular equation of degree \((n+1)\) is the lowest-degree resolvent. Its Galois group has order \(\frac{1}{2}n(n^2-1)\) and is isomorphic to the quotient group given by the principal congruence group of level \(n\) and index \(\frac{1}{2}n(n^2-1)\) in the modular group. \Sp{Klein} generalizes the representation of \(\mathfrak{G}_{168}\) and \(\mathfrak{G}_{660}\) by collineation groups by constructing a collineation group in \(\frac{1}{2}(n-1)\) variables isomorphic to the Galois group of the modular equation\Fn{For this, see \Sp{Klein}'s papers ``Über gewisse Teilwerte der \(\vartheta\)-Funktion''\Qm{46} and ``Über die elliptischen Normalkurven \(n^{\text{ter}}\) Ordnung''\Qm{47} in ``Ges. Abhandl.'' III, 179 and 198. Cf. also ``Modulfunkt.'' II, 312 ff.}\Qt{46}{``On certain partial values of the \(\vartheta\)-function''}\Qt{47}{``On elliptic normal curves of the \(n\)th order''}. In general, the transformation and division equations \NFolio{FR2}{329}of the elliptic functions, which have drawn the attention of function theorists from the beginning, provide very valuable examples illustrating the general principles of the theory of equations. They also played an essential role in advancing the theory of algebraic equations, particularly in the work of Abel and Galois. A closer treatment of these equations, however, belongs to the theory of elliptic functions\Fn{See the second volume of the \Sp{author}'s ``Die elliptischen Funktionen und ihre Anwendungen'' (Leipzig 1922), which treats these equations in detail in the spirit of the general views of algebra put forward here.}.

\selectlanguage{english}\frenchspacing
\clearpage\VolumeStart{3.1}{Part Three. Geometric Applications of Group Theory}
\UnitStart{3.1}{PART THREE, CHAPTER 1}{3.1. Points of Inflection of Plane Curves of the Third Degree}
\Source{Braunschweig: Vieweg, 1926, pp.~330--356}
\PaperTitle{\NFolio{FR2}{330}Chapter One.\NL Points of Inflection of Plane Curves of the Third Degree.}
\Head{\SecKey{3.1-s1}\HeadMark{3.1-h799}{§ 1. Covariants of the Ternary Cubic Form}§ 1. Covariants of the Ternary Cubic Form.}
Let a ternary cubic form
\[\EqKey{en-eq-800-1}F=a_{111}x_1^3+a_{222}x_2^3+\cdots\tag{1}\]
in the three arguments \(x_1\), \(x_2\), \(x_3\) with indeterminate coefficients \(a_{111}\), \(a_{222}\), \(\cdots\) be given. When we wish to indicate only the arguments, let us denote this form by \(F(x_1, x_2, x_3)\), or more briefly by \(F(x)\). When we wish to indicate the coefficients as well, we write \(F(x, a)\).

Write an arbitrary nonsingular substitution of the three homogeneous variables \(x_1\), \(x_2\), \(x_3\) as
\[\EqKey{en-eq-801-2}\left\{\begin{aligned} x_1&=\alpha_{11}x_1'+\alpha_{12}x_2'+\alpha_{13}x_3', \\ x_2&=\alpha_{21}x_1'+\alpha_{22}x_2'+\alpha_{23}x_3', \\ x_3&=\alpha_{31}x_1'+\alpha_{32}x_2'+\alpha_{33}x_3'; \end{aligned}\right.\tag{2}\]
and denote its determinant by \(s\). Form \Go{en-eq-800-1}{(1)} then has three important covariants under substitution \Go{en-eq-801-2}{(2)}. The first is the Hessian determinant of \(F\)
\[\EqKey{en-eq-801-3}H(x, a)=\begin{vmatrix} \frac{\partial^2F}{\partial x_1^2}, & \frac{\partial^2F}{\partial x_1\partial x_2}, & \frac{\partial^2F}{\partial x_1\partial x_3} \\[7pt] \frac{\partial^2F}{\partial x_2\partial x_1}, & \frac{\partial^2F}{\partial x_2^2}, & \frac{\partial^2F}{\partial x_2\partial x_3} \\[7pt] \frac{\partial^2F}{\partial x_3\partial x_1}, & \frac{\partial^2F}{\partial x_3\partial x_2}, & \frac{\partial^2F}{\partial x_3^2} \end{vmatrix}\tag{3}\]
\NFolio{FR2}{331}the second is the Hessian determinant of \(F\) bordered with the first derivatives of \(H\)
\[\EqKey{en-eq-801-4}J(x, a)=\begin{vmatrix} \frac{\partial^2F}{\partial x_1^2}, & \frac{\partial^2F}{\partial x_1\partial x_2}, & \frac{\partial^2F}{\partial x_1\partial x_3}, & \frac{\partial H}{\partial x_1} \\[7pt] \frac{\partial^2F}{\partial x_2\partial x_1}, & \frac{\partial^2F}{\partial x_2^2}, & \frac{\partial^2F}{\partial x_2\partial x_3}, & \frac{\partial H}{\partial x_2} \\[7pt] \frac{\partial^2F}{\partial x_3\partial x_1}, & \frac{\partial^2F}{\partial x_3\partial x_2}, & \frac{\partial^2F}{\partial x_3^2}, & \frac{\partial H}{\partial x_3} \\[7pt] \frac{\partial H}{\partial x_1}, & \frac{\partial H}{\partial x_2}, & \frac{\partial H}{\partial x_3}, & 0 \end{vmatrix}\tag{4}\]
and the third is the Jacobian determinant of \(F\), \(H\), and \(J\)
\[\EqKey{en-eq-801-5}K(x, a)=\begin{vmatrix} \frac{\partial F}{\partial x_1}, & \frac{\partial F}{\partial x_2}, & \frac{\partial F}{\partial x_3} \\[7pt] \frac{\partial H}{\partial x_1}, & \frac{\partial H}{\partial x_2}, & \frac{\partial H}{\partial x_3} \\[7pt] \frac{\partial J}{\partial x_1}, & \frac{\partial J}{\partial x_2}, & \frac{\partial J}{\partial x_3} \end{vmatrix}.\tag{5}\]

The degrees of the expressions \(H\), \(J\), \(K\) are 3, 6, 9 in the arguments and 3, 8, 12 in the coefficients. Their weights are 2, 6, 9, so that when substitution \Go{en-eq-801-2}{(2)} is applied, the expressions \(H\), \(J\), and \(K\) formed in the new variables \(x'\) and the new coefficients \(a'\) are related to the original expressions by the equations
\[\EqKey{en-eq-802-6}\left\{\begin{gathered} H(x', a')=s^2H(x, a),\quad J(x', a')=s^6J(x, a), \\ K(x', a')=s^9K(x, a), \end{gathered}\right.\tag{6}\]
while the cubic ground form \Go{en-eq-800-1}{(1)} satisfies the equation
\[\EqKey{en-eq-802-7}F(x', a')=F(x, a).\tag{7}\]
We are still free to change the right-hand sides of equations \Go{en-eq-801-3}{(3)}, \Go{en-eq-801-4}{(4)}, and \Go{en-eq-801-5}{(5)} by numerical factors.

We already used the covariance of expressions \Go{en-eq-801-3}{(3)}, \Go{en-eq-801-4}{(4)}, and \Go{en-eq-801-5}{(5)} above for the forms \(F\) of the fourth and sixth degrees that occurred with the ternary groups \(\mathfrak{G}_{168}\) and \(\mathfrak{G}_{360}\). To verify that this property does hold, we extend the argument in \GoV{I}{en-f-FR1-130}{I, 130} to ternary forms. We introduce \(\xi_1\), \(\xi_2\), \(\xi_3\) as variables cogredient with the \(x\) and start from the equation following from \Go{en-eq-802-7}{(7)},
\[F(x'+t\xi', a')=F(x+t\xi, a)\tag{8}\]
where \(t\) is a parameter. Expanding both sides in powers of \(t\) and equating coefficients of like powers of \(t\) on the right and \NFolio{FR2}{332}left gives, in particular, for the terms in \(t\) and \(t^2\), the equations
\[\left\{\begin{aligned} & \xi_1'\frac{\partial F(x', a')}{\partial x_1'}+\cdots+\xi_3'\frac{\partial F(x', a')}{\partial x_3'}= \\ & \xi_1\frac{\partial F(x, a)}{\partial x_1}+\cdots+\xi_3\frac{\partial F(x, a)}{\partial x_3}, \end{aligned}\right.\tag{9}\]
\[\EqKey{en-eq-803-10}\left\{\begin{aligned} & \xi_1'^2\frac{\partial^2F(x', a')}{\partial x_1'^2}+\cdots+2\xi_2'\xi_3'\frac{\partial^2F(x', a')}{\partial x_2'\partial x_3'}+\cdots= \\ & \xi_1^2\frac{\partial^2F(x, a)}{\partial x_1^2}+\cdots+2\xi_2\xi_3\frac{\partial^2F(x, a)}{\partial x_2\partial x_3}+\cdots. \end{aligned}\right.\tag{10}\]
The discriminant of the quadratic form in \(\xi_1\), \(\xi_2\), \(\xi_3\) on the right of \Go{en-eq-803-10}{(10)}, which gives our Hessian form \Go{en-eq-801-3}{(3)} directly, is by \GoV{I}{en-f-FR1-151}{I, 151} an invariant of weight 2. This proves covariance of \(H\) and equation \Go{en-eq-802-6}{(6)} for \(H\).

Expand the expressions on the right and left of the equation
\[H(x'+t\xi', a')=s^2H(x+t\xi, a)\]
in powers of \(t\) and equate the coefficients of the terms linear in \(t\). This gives
\[\EqKey{en-eq-804-11}\left\{\begin{aligned} & \xi_1'\frac{\partial H(x', a')}{\partial x_1'}+\cdots+\xi_3'\frac{\partial H(x', a')}{\partial x_3'}= \\ & s^2\left(\xi_1\frac{\partial H(x, a)}{\partial x_1}+\cdots+\xi_3\frac{\partial H(x, a)}{\partial x_3}\right). \end{aligned}\right.\tag{11}\]
Combining \Go{en-eq-803-10}{(10)} and \Go{en-eq-804-11}{(11)} gives the equation
\[\EqKey{en-eq-804-12}\left\{\begin{aligned} & \xi_1'^2\frac{\partial^2F(x', a')}{\partial x_1'^2}+\cdots+2\xi_2'\xi_3'\frac{\partial^2F(x', a')}{\partial x_2'\partial x_3'}+\cdots \\ & \quad+\lambda'\left(\xi_1'\frac{\partial H(x', a')}{\partial x_1'}+\cdots\right)= \\ & \xi_1^2\frac{\partial^2F(x, a)}{\partial x_1^2}+\cdots+2\xi_2\xi_3\frac{\partial^2F(x, a)}{\partial x_2\partial x_3}+\cdots \\ & \quad+\lambda\left(\xi_1\frac{\partial H(x, a)}{\partial x_1}+\cdots\right), \end{aligned}\right.\tag{12}\]
where \(\lambda'\) is a new variable and
\[\EqKey{en-eq-804-13}\lambda=s^2\lambda'\tag{13}\]
holds. Now we adjoin \(\lambda\) to \(\xi_1\), \(\xi_2\), \(\xi_3\) as a fourth variable. On the right of \Go{en-eq-804-12}{(12)} we then have a quaternary quadratic form in \(\xi_1\), \(\xi_2\), \(\xi_3\), \(\lambda\). It is carried into the form on the left of \Go{en-eq-804-12}{(12)} by the \NFolio{FR2}{333}quaternary substitution obtained by adding equation \Go{en-eq-804-13}{(13)} to \Go{en-eq-801-2}{(2)}, and its determinant is
\[\begin{vmatrix} \alpha_{11}, & \alpha_{12}, & \alpha_{13}, & 0 \\ \alpha_{21}, & \alpha_{22}, & \alpha_{23}, & 0 \\ \alpha_{31}, & \alpha_{32}, & \alpha_{33}, & 0 \\ 0, & 0, & 0, & s^2 \end{vmatrix}=s^3.\tag{14}\]
But the discriminant of the form on the right in \Go{en-eq-804-12}{(12)} is precisely our expression \Go{en-eq-801-4}{(4)}. Its covariance and weight 6 are thus a consequence of equation \GoV{I}{en-eq-433-16}{(16)} in \GoV{I}{en-f-FR1-151}{I, 151}.

The covariance of the Jacobian determinant and its weight 9 can be proved only by a simple calculation.

\Head{\SecKey{3.1-s2}\HeadMark{3.1-h806}{§ 2. Points of Inflection of the Plane Curve of the Third Degree}§ 2. Points of Inflection of the Plane Curve of the Third Degree.}
If we interpret \(x_1\), \(x_2\), \(x_3\) as homogeneous coordinates in the plane, \(F=0\) represents a curve of the third degree, which we call simply the curve \(F\). Such a curve has either genus \(p=1\) or genus \(p=0\). The latter is the special case in which the curve has a double point. Then the discriminant of \(F\), obtained by eliminating the \(x\) from the three equations
\[\EqKey{en-eq-807-1}\frac{\partial F}{\partial x_1}=0,\quad \frac{\partial F}{\partial x_2}=0,\quad \frac{\partial F}{\partial x_3}=0,\tag{1}\]
vanishes. The developments that follow concern the ``general case'' of a curve of the third degree free of double points.

Setting the associated Hessian form \(H\) of \(F\) equal to zero gives a second curve of the third degree, called the ``Hessian curve'' of the given curve \(F\), which we may also call simply the curve \(H\). First let us briefly recall the significance of this curve \(H\) for the curve \(F\).

Since the curve \(F\) has no double points, it has a definite tangent at each point. We choose the coordinates \(x\) afresh to make an arbitrary point of the curve \(F\) the vertex \(x_1=0\), \(x_2=0\) of the coordinate triangle, and take the tangent to the curve there as the side \(x_1=0\) of the triangle. The form \(F\) then takes the special form
\[\EqKey{en-eq-809-2}\begin{aligned} F&=ex_1x_3^2+(ax_1^2+2bx_1x_2+cx_2^2)x_3 \\ &\quad+(\alpha x_1^3+3\beta x_1^2x_2+3\gamma x_1x_2^2+\delta x_2^3), \end{aligned}\tag{2}\]
where \(e\neq 0\). The three intersections of the line \(x_1=0\) with the curve \(F\) are determined by the equation
\[x_2^2(\delta x_2+cx_3)=0.\]
\NFolio{FR2}{334}We conclude that \(x_1=0\), \(x_2=0\) is a point of inflection of the curve \(F\) if and only if \(c=0\).

The Hessian form \(H\) of form \Go{en-eq-809-2}{(2)} works out to be
\[-\frac{1}{8}H=ce^2x_3^3+\left((ace-b^2e+3e^2\gamma)x_1+3e^2\delta x_2\right)x_3^2+\cdots.\tag{3}\]
If the Hessian curve is also to pass through the point \(x_1=0\), \(x_2=0\) of the curve \(F\), we must have \(ce^2=0\), so \(c\) must vanish since \(e\neq 0\). Conversely, if \(c=0\), it certainly passes through the point \(x_1=0\), \(x_2=0\). \emph{The Hessian curve \(H\) of the given curve \(F\) passes through every point of inflection of that curve, and conversely every intersection of the curve \(H\) with the curve \(F\) is a point of inflection of the latter.} The two curves cannot have contact at the point in question. For the tangent to the curve \(H\) there is given by
\[(3e\gamma-b^2)x_1+3e\delta x_2=0.\]
If it shares its tangent with the curve \(F\), then \(\delta=0\) would have to hold. But with \(c=0\), \(\delta=0\), the form \(F\) would be reducible, contrary to our assumption. The two curves therefore share nine distinct points. This shows \emph{that a curve of the third degree free of double points has nine distinct points of inflection.}

Choose a new coordinate system so that \(x_1=0\) and \(x_2=0\) give the inflectional tangents at any two points of inflection of the curve \(F\), while the line \(x_3=0\) joins those points of inflection. The form \(F\) then reduces to the single term containing \(x_3^3\) both when \(x_1=0\) and when \(x_2=0\). Thus we now have
\[\EqKey{en-eq-811-4}F=x_1x_2(ax_1+bx_2+cx_3)+ex_3^3\tag{4}\]
where, again, \(e\neq 0\). If for instance \(a=0\), the point \(x_2=0\), \(x_3=0\) would turn out to be a double point of the curve, with coordinates that would indeed satisfy the three equations \Go{en-eq-807-1}{(1)}. As no such point occurs under our assumption, \(a\neq 0\), and likewise we find that \(b\neq 0\). The intersection of the line
\[ax_1+bx_2+cx_3=0\tag{5}\]
with the side \(x_3=0\) of the coordinate triangle is therefore distinct from both vertices of that triangle on this side. By \Go{en-eq-811-4}{(4)}, this point too is a point of inflection. This leads to the theorem: \emph{The line joining any two points of inflection of the curve \(F\) of the third degree cuts out a third point of inflection on the curve.}

We call a line of this kind, which cuts out three points of inflection on the curve \(F\), an ``\emph{inflection line}.'' Four such lines issue from every point of inflection, so there are twelve inflection lines in all. \emph{The twelve inflection lines can be arranged into four ``trilaterals of inflection lines''} \NFolio{FR2}{335}\emph{so that the three sides of each trilateral carry all nine points of inflection.} Indeed, choose any first inflection line \(L_1\). From a point of inflection \(W_1\) off that line there are three inflection lines to the points of inflection on \(L_1\). Let \(L_2\) be the fourth inflection line through that point. There are then nine inflection lines joining the points of \(L_1\) to those of \(L_2\). Apart from \(L_1\) and \(L_2\) themselves, just one inflection line \(L_3\) remains on which none of the points of inflection on \(L_1\) or \(L_2\) lies. Thus the last three points of inflection lie on \(L_3\), and \(L_1\), \(L_2\), \(L_3\) give us a first trilateral of inflection lines. Since each inflection line belongs to one and only one such trilateral, there are indeed four of them.

\Head{\SecKey{3.1-s3}\HeadMark{3.1-h813}{§ 3. The Singular Coordinate System of the Curve of the Third Degree}§ 3. The Singular Coordinate System of the Curve of the Third Degree.}
Form \Go{en-eq-811-4}{(4)} of the cubic \(F\) just given is based on a coordinate triangle whose side \(x_3=0\) is an inflection line. We can easily pass to a new triangle with the other two sides also inflection lines. Since \(a\) and \(b\) are nonzero,
\[\left\{\begin{aligned} ax_1&=\varepsilon x_1'+\varepsilon^2x_2'-\frac{1}{3}cx_3', \\ bx_2&=\varepsilon^2x_1'+\varepsilon x_2'-\frac{1}{3}cx_3', \\ x_3&=x_3' \end{aligned}\right.\quad \varepsilon=e^{\frac{2i\pi}{3}}=\frac{-1+i\sqrt{3}}{2}\tag{1}\]
is a nonsingular substitution, for which we find
\[\begin{aligned} -(ax_1+bx_2+cx_3)&=x_1'+x_2'-\frac{1}{3}cx_3', \\ -ab\cdot x_1x_2(ax_1+bx_2+cx_3)&=x_1'^3+x_2'^3-\frac{1}{27}c^3x_3'^3+cx_1'x_2'x_3', \end{aligned}\]
Thus the cubic form \Go{en-eq-811-4}{(4)} of \Go{en-3.1-s2}{§ 2} is written in the new coordinates as
\[-ab\cdot F=x_1'^3+x_2'^3-(abe+\frac{1}{27}c^3)x_3'^3+cx_1'x_2'x_3'.\]
We take the expression in parentheses in the third term on the right to be nonzero, since otherwise the curve would have a double point at the vertex \(x_1'=0\), \(x_2'=0\) of the coordinate triangle. The further substitution
\[-\sqrt[3]{ab}x_1''=x_1',\quad -\sqrt[3]{ab}x_2''=x_2',\quad 3\sqrt[3]{ab}x_3''=\sqrt[3]{27abe+c^3}x_3'\]
finally takes our cubic form \(F\), after dropping the superscripts on the new variables, to the so-called ``\emph{Hesse normal form}''
\[\EqKey{en-eq-814-2}F=x_1^3+x_2^3+x_3^3+6\theta x_1x_2x_3,\tag{2}\]
in which only a single parameter \(\theta\) remains, given by the equation
\[-\frac{c}{\sqrt[3]{27abe+c^3}}=2\theta\tag{3}\]
\NFolio{FR2}{336}Following \Sp{Klein}\Fn{Cf. the paper ``Über die elliptischen Normalkurven der \(n^{\text{ten}}\) Ordnung,'' Ges. Abhandl. III, 198, § 6.}, we call the coordinate system \(x_1\), \(x_2\), \(x_3\) thus reached ``\emph{singular}.'' As noted, the coordinate triangle is a \emph{trilateral of inflection lines.} The side \(x_3=0\) is the inflection line we have been using, and from the symmetry of equation \Go{en-eq-814-2}{(2)} in \(x_1\), \(x_2\), \(x_3\) it follows that its other two sides must also be inflection lines.

If we count projectively related curves as essentially the same, \emph{then by} \Go{en-eq-814-2}{(2)} \emph{there is only a one-parameter infinity of essentially distinct curves of the third degree free of double points, all representable as the curves of pencil} \Go{en-eq-814-2}{(2)} \emph{with parameter \(\theta\).} Along with each curve the pencil always contains its Hessian curve, since the Hessian form of \Go{en-eq-814-2}{(2)}, after removing the numerical factor 216, works out to be
\[H=-\theta^2(x_1^3+x_2^3+x_3^3)+(2\theta^3+1)x_1x_2x_3.\tag{4}\]
Thus, starting from any particular curve \Go{en-eq-814-2}{(2)}, we can also represent the entire pencil by the equation
\[\varkappa F+\lambda H=0\tag{5}\]
with parameter \(\varkappa:\lambda\)\Fn{This is the so-called ``syzygetic pencil'' of curves of the third degree.}. The nine base points of the pencil are the nine points of inflection of our curves, common to all curves of the pencil. Their coordinates are
\[\EqKey{en-eq-815-6}\left\{\begin{aligned} & (0, 1, -1), & & (0, \varepsilon, -\varepsilon^2), & & (0, \varepsilon^2, -\varepsilon), \\ & (-1, 0, 1), & & (-\varepsilon^2, 0, \varepsilon), & & (-\varepsilon, 0, \varepsilon^2), \\ & (1, -1, 0), & & (\varepsilon, -\varepsilon^2, 0), & & (\varepsilon^2, -\varepsilon, 0). \end{aligned}\right.\tag{6}\]
The twelve inflection lines have equations
\[\left\{\begin{aligned} x_1&=0, & x_2&=0, & x_3&=0, \\ x_1+x_2+x_3&=0, & x_1+\varepsilon x_2+\varepsilon^2x_3&=0, & x_1+\varepsilon^2x_2+\varepsilon x_3&=0, \\ \varepsilon x_1+x_2+x_3&=0, & x_1+\varepsilon x_2+x_3&=0, & x_1+x_2+\varepsilon x_3&=0, \\ \varepsilon^2x_1+x_2+x_3&=0, & x_1+\varepsilon^2x_2+x_3&=0, & x_1+x_2+\varepsilon^2x_3&=0. \end{aligned}\right.\tag{7}\]
Each set of three inflection lines whose equations stand in the same row gives a trilateral of inflection lines. Thus the four trilaterals can be represented by setting the following four reducible cubic forms equal to zero.
\[\Delta_\infty=x_1x_2x_3,\quad \Delta_\nu=x_1^3+x_2^3+x_3^3-3\varepsilon^\nu x_1x_2x_3,\quad \nu=0, 1, 2.\tag{8}\]
\emph{The four ``curves'' \(\Delta=0\) are contained in the pencil of curves \(F=0\)}\Fn{The curve \(\Delta_\infty=0\) occurs at parameter value \(\theta=\infty\).} \emph{as its only reducible curves. We may also characterize them as the only curves in the pencil} \NFolio{FR2}{337}\emph{that are each identical with their own Hessian curves.} For the ``curve'' \(\Delta_\infty=0\) this is clear. Otherwise, setting the three partial derivatives of form \Go{en-eq-814-2}{(2)} equal to zero gives
\[\EqKey{en-eq-815-9}x_1^2=-2\theta x_2x_3,\quad x_2^2=-2\theta x_3x_1,\quad x_3^2=-2\theta x_1x_2.\tag{9}\]
If these three equations are to hold for finite \(\theta\) with the \(x\) not all zero, then no \(x\) may vanish. Multiplying the three equations \Go{en-eq-815-9}{(9)} then gives
\[\EqKey{en-eq-815-10}8\theta^3=-1,\quad \theta=-\frac{1}{2}\varepsilon^\nu,\quad \nu=0, 1, 2\tag{10}\]
which yields the three forms \(\Delta_\nu\). On the other hand, if the Hessian form \(H\) is to be identical with the form \(F\) up to a factor independent of the \(x\), the equation
\[(2\theta^3+1)+6\theta^3=0\]
must hold, again leading to the values \Go{en-eq-815-10}{(10)} of \(\theta\).

\Head{\SecKey{3.1-s4}\HeadMark{3.1-h816}{§ 4. Collineation Groups of the Plane Curve of the Third Degree}§ 4. Collineation Groups of the Plane Curve of the Third Degree.}
It is clear that the collineations carrying the figure of the four trilaterals of inflection lines into itself must form a group. This leads to a \emph{collineation group \(\mathfrak{G}_{216}\) of order 216}, which C. \Sp{Jordan} called the ``\emph{Hessian group}''\Fn{This \(\mathfrak{G}_{216}\) and its divisors were the only essentially new ternary collineation groups that Jordan found in his investigations of finite ternary groups (cf. \Go{en-f-FR2-182}{p. 182}).}. \emph{Among its divisors the Hessian group contains four conjugate divisors \(\mathfrak{G}_{54}\), whose intersection is a normal divisor \(\mathfrak{G}_{18}\).} The collineations of the normal divisor \(\mathfrak{G}_{18}\) carry each trilateral of inflection lines into itself and at the same time carry each curve of the pencil \(F=0\) into itself. Each group \(\mathfrak{G}_{54}\) is defined as consisting of the collineations of the Hessian group that leave a given one of the four trilaterals of inflection lines invariant.

It is very easy to confirm these assertions using the singular coordinates. If a collineation is to carry the coordinate triangle into itself and reproduce the three trilaterals of inflection lines \(\Delta_\nu=0\) up to their order, we can write it in the form
\[\EqKey{en-eq-818-1}x_1'=x_i,\quad x_2'=\varepsilon^\alpha x_k,\quad x_3'=\varepsilon^\beta x_l,\quad \alpha, \beta=0, 1, 2\tag{1}\]
where \(i\), \(k\), \(l\) are one of the six arrangements of the indices 1, 2, 3. This does indeed give 54 collineations. The normal divisor \(\mathfrak{G}_{18}\) is obtained for \(\beta\equiv-\alpha \pmod{3}\).

Of the collineations \Go{en-eq-818-1}{(1)} we single out the following, which we call \(S\),
\[x_1'=x_1,\quad x_2'=x_2,\quad x_3'=\varepsilon x_3\tag{S}\]
\NFolio{FR2}{338}and add the further collineation
\[\left\{\begin{aligned} i\sqrt{3}x_1'&=x_1+x_2+x_3, \\ i\sqrt{3}x_2'&=x_1+\varepsilon x_2+\varepsilon^2x_3, \\ i\sqrt{3}x_3'&=x_1+\varepsilon^2x_2+\varepsilon x_3, \end{aligned}\right.\tag{T}\]
written in unimodular form. It is easy to see that \(S\) and \(T\) effect the following \emph{even} permutations of the trilaterals of inflection lines.
\[(\Delta_0, \Delta_1, \Delta_2)\tag{S}\]
\[(\Delta_\infty, \Delta_0)\cdot(\Delta_1, \Delta_2).\tag{T}\]
The substitutions \(S\) and \(T\) generate the entire alternating permutation group \(\mathfrak{G}_{12}\) of the four trilaterals. It follows \emph{that the normal divisor \(\mathfrak{G}_{18}\) of the Hessian group gives the complementary group \(\mathfrak{G}_{12}\), which is isomorphic to the alternating group of degree four and hence to the tetrahedral group.}

Returning to the form \(F\) takes us straight to the tetrahedral group. \emph{Under the Hessian group \(\mathfrak{G}_{216}\) the curves \(F=0\) of our pencil are in general permuted in sets of twelve, and the twelve parameter values \(\theta\) arise from any one of them by the twelve linear substitutions of the tetrahedral group \(\mathfrak{G}_{12}\).} Two generating substitutions of this tetrahedral \(\mathfrak{G}_{12}\) are
\[\theta'=\varepsilon\theta\tag{S}\]
\[\theta'=\frac{-\theta+1}{2\theta+1}\tag{T}\]
which correspond, as is easy to verify, to the collineations just called \(S\) and \(T\)\Fn{See also the account of the tetrahedral group on \Go{en-f-FR2-37}{p. 37}.}. In particular, we have first the values of the parameter corresponding to the four vertices of the tetrahedron,
\[\theta=\infty,\quad -\frac{1}{2},\quad -\frac{1}{2}\varepsilon,\quad -\frac{1}{2}\varepsilon^2\tag{2}\]
which give the reducible curves of the third degree, that is, the trilaterals of inflection lines. Next come the values corresponding to the centers of the four faces of the tetrahedron,
\[\theta=0,\quad 1,\quad \varepsilon,\quad \varepsilon^2\tag{3}\]
which give what is called the ``\emph{harmonic case}''\Fn{The elliptic figure belonging to the curve of the third degree can then be related to a two-sheeted Riemann surface with four branch points of harmonic cross-ratio.}. In each of these two cases we have just four curves interchanged under the Hessian group, each invariant under 54 collineations forming a \(\mathfrak{G}_{54}\). Finally, there is the special case of the six values corresponding to the midpoints of the edges of the tetrahedron,
\[\theta=\frac{-1\pm\sqrt{3}}{2},\quad \frac{-1\pm\sqrt{3}}{2}\varepsilon,\quad \frac{-1\pm\sqrt{3}}{2}\varepsilon^2\tag{4}\]
\NFolio{FR2}{339}with six curves of the third degree interchanged by the group \(\mathfrak{G}_{216}\). Each of these curves is carried into itself by 36 collineations forming a \(\mathfrak{G}_{36}\). Here we speak of the ``\emph{equianharmonic case}.''

We can read off the system of forms of the tetrahedral group and the tetrahedral equation from the preceding results. We write \(\theta\) as the quotient \(\theta_1:\theta_2\) of two homogeneous variables \(\theta_1\), \(\theta_2\) and define the first ground form \(g_2\) of the tetrahedral group, whose zeros are the centers of the four faces of the tetrahedron, by
\[\EqKey{en-eq-821-5}g_2=12\theta_1(\theta_1^3-\theta_2^3).\tag{5}\]
Next comes the second ground form \(h\), the Hessian form of \(g_2\) defined by
\[432h=\begin{vmatrix} \frac{\partial^2g_2}{\partial\theta_1^2}, & \frac{\partial^2g_2}{\partial\theta_1\partial\theta_2} \\[7pt] \frac{\partial^2g_2}{\partial\theta_2\partial\theta_1}, & \frac{\partial^2g_2}{\partial\theta_2^2} \end{vmatrix}.\tag{6}\]
In expanded form it is
\[\EqKey{en-eq-821-7}h=-3\theta_2(8\theta_1^3+\theta_2^3)\tag{7}\]
and setting it equal to 0 gives the four vertices of the tetrahedron. Third is the Jacobian determinant \(g_3\) of \(g_2\) and \(h\), given by
\[-144g_3=\begin{vmatrix} \frac{\partial g_2}{\partial\theta_1}, & \frac{\partial g_2}{\partial\theta_2} \\[7pt] \frac{\partial h}{\partial\theta_1}, & \frac{\partial h}{\partial\theta_2} \end{vmatrix}\tag{8}\]
whose expanded form is
\[\EqKey{en-eq-821-9}g_3=8\theta_1^6+20\theta_1^3\theta_2^3-\theta_2^6\tag{9}\]
and whose zeros are the six edge midpoints of the tetrahedron. \emph{The forms \(g_2\), \(g_3\), and \(h\) constitute the complete system of forms of the tetrahedral group \(\mathfrak{G}_{12}\). They are connected by the relation}
\[\EqKey{en-eq-821-10}h^3=g_2^3-27g_3^2.\tag{10}\]

Collecting equations \Go{en-eq-821-5}{(5)}, \Go{en-eq-821-7}{(7)}, and \Go{en-eq-821-9}{(9)} in the proportion
\[\EqKey{en-eq-822-11}\begin{aligned} g_2^3:27g_3^2:h^3&=64\theta_1^3(\theta_1^3-\theta_2^3)^3 \\ &\quad:(8\theta_1^6+20\theta_1^3\theta_2^3-\theta_2^6)^2 \\ &\quad:-\theta_2^3(8\theta_1^3+\theta_2^3)^3 \end{aligned}\tag{11}\]
gives us the \emph{tetrahedral equation}. The tetrahedral equation given in inhomogeneous form as (1) in ``Modulfunkt.'' I, 104 follows from \Go{en-eq-822-11}{(11)} by the substitution
\[\theta_1:\theta_2=\xi:-2.\tag{12}\]

\NFolio{FR2}{340}We record a further theorem: \emph{An irreducible curve of the third degree free of double points, outside the two special cases we called harmonic and equianharmonic, admits in all} 18 \emph{collineations into itself, forming a \(\mathfrak{G}_{18}\). Besides the identity collineation there are eight of period} 3 \emph{and nine of period} 2. \emph{The latter are harmonic perspectivities, whose centers are the nine points of inflection and whose axes are the corresponding nine harmonic polars}\Fn{In addition to the inflectional tangent, three more tangents to the curve issue from each point of inflection. The points of contact of these tangents lie on a line called the ``harmonic polar'' of the point of inflection.}. The nine perspectivities are conjugate within \(\mathfrak{G}_{18}\). Prove these assertions, for example, for the point of inflection with coordinates \(x_1=0\), \(x_2=1\), \(x_3=-1\), where the inflectional tangent and the harmonic polar are given by the equations
\[2\theta x_1-x_2-x_3=0,\quad x_2-x_3=0.\tag{13}\]

\Head{\SecKey{3.1-s5}\HeadMark{3.1-h824}{§ 5. The Canonical Coordinate System for the Curve of the Third Degree}§ 5. The Canonical Coordinate System for the Curve of the Third Degree.}
The singular coordinate system \(x_1\), \(x_2\), \(x_3\) used so far gives an equation for the curve of the third degree whose parameter \(\theta\) is what we call an ``\emph{irrational invariant}.'' The twelve conjugate values of \(\theta\) are, as we found, the solutions of the tetrahedral equation. We now introduce a second coordinate system, which \Sp{Klein}\Fn{Cf. the first note on \Go{en-f-FR2-336}{p. 336}.} calls ``\emph{canonical}'' and which will give us an equation for the curve with \emph{rational} invariants. Let the new coordinates provisionally be \(y_1\), \(y_2\), \(y_3\). We take side \(y_3=0\) to be an inflectional tangent, side \(y_1=0\) to be its harmonic polar, and side \(y_2=0\) of the new coordinate triangle to be a line still to be determined through the point of contact of the chosen inflectional tangent \(y_3=0\). Choosing the point of inflection with singular coordinates \(x_1=0\), \(x_2=1\), \(x_3=-1\), we write, in accordance with the preceding description,
\[\EqKey{en-eq-825-1}\left\{\begin{aligned} y_1&=x_2-x_3, \\ y_2&=2\eta x_1+x_2+x_3, \\ y_3&=2\theta x_1-x_2-x_3, \end{aligned}\right.\tag{1}\]
where \(\eta\) is still to be chosen. We also reserve the option of rescaling the \(y\) by suitable constants to fix the final canonical coordinates.

The old coordinates in terms of the new ones are
\[\left\{\begin{aligned} \sigma x_1&=y_2+y_3, \\ \sigma x_2&=(\theta+\eta)y_1+\theta y_2-\eta y_3, \\ \sigma x_3&=-(\theta+\eta)y_1+\theta y_2-\eta y_3, \end{aligned}\right.\quad \sigma=2(\theta+\eta)\tag{2}\]
\NFolio{FR2}{341}where the factor of proportionality \(\sigma\) is given on the right. The equation of our curve of the third degree in the singular coordinates takes the following form in the \(y\).
\[\EqKey{en-eq-826-3}\left\{\begin{aligned} 6(\theta+\eta)^3y_1^2y_3&=(8\theta^3+1)y_2^3+(6\theta^3-18\theta^2\eta+3)y_2^2y_3 \\ &\quad+(12\theta\eta^2-12\theta^2\eta+3)y_2y_3^2+(6\theta\eta^2-2\eta^3+1)y_3^3. \end{aligned}\right.\tag{3}\]
We now determine \(\eta\) so as to make the coefficient of the second term on the right vanish.
\[\EqKey{en-eq-826-4}6\theta^3-18\theta^2\eta+3=0,\quad \eta=\frac{2\theta^3+1}{6\theta^2}.\tag{4}\]
The coefficients of equation \Go{en-eq-826-3}{(3)} then have the following expressions in \(\theta\).
\[\begin{gathered} \theta+\eta=\frac{8\theta^3+1}{6\theta^2}, \\ 12\theta\eta^2-12\theta^2\eta+3=-\frac{(8\theta^3+1)(\theta^3-1)}{3\theta^3}, \\ 6\theta\eta^2-2\eta^3+1=\frac{(8\theta^3+1)(8\theta^6+20\theta^3-1)}{108\theta^6}, \end{gathered}\]
After dropping an unnecessary factor, equation \Go{en-eq-826-3}{(3)} takes the form
\[\EqKey{en-eq-826-5}\left\{\begin{aligned} 3(8\theta^3+1)^2y_1^2y_3&=108\theta^6y_2^3-36\theta^3(\theta^3-1)y_2y_3^2 \\ &\quad+(8\theta^6+20\theta^3-1)y_3^3. \end{aligned}\right.\tag{5}\]

We again write \(\theta\) as the quotient of the two homogeneous quantities \(\theta_1\), \(\theta_2\) and multiply equation \Go{en-eq-826-5}{(5)} by \(\theta_2^6\). We can then write it in the form
\[\begin{gathered} \left((8\theta_1^3+\theta_2^3)i\sqrt{3}y_1\right)^2\cdot(-y_3)=4(3\theta_1^2y_2)^3 \\ -12\theta_1(\theta_1^3-\theta_2^3)(3\theta_1^2y_2)(-y_3)^2-(8\theta_1^6+20\theta_1^3\theta_2^3-\theta_2^6)(-y_3)^3 \end{gathered}.\]
As we see, the tetrahedral forms \(g_2\) and \(g_3\) occur in the last two terms. Introducing the final canonical coordinate system \(z_1\), \(z_2\), \(z_3\) by setting
\[\EqKey{en-eq-827-6}(8\theta_1^3+\theta_2^3)i\sqrt{3}y_1=z_1,\quad 3\theta_1^2y_2=z_2,\quad -y_3=z_3,\tag{6}\]
we get the \emph{equation of the curve of the third degree in canonical coordinates,}
\[\EqKey{en-eq-827-7}z_1^2z_3=4z_2^3-g_2z_2z_3^2-g_3z_3^3\tag{7}\]
whose right-hand side is the normal form of the binary cubic that corresponds to the elliptic integral of the first kind in Weierstrass's form\Fn{Cf. ``Ellipt. Funkt.'' I, 123 and 153, and the discussion below of the connection with elliptic functions.}.

\NFolio{FR2}{342}From \Go{en-eq-827-7}{(7)} we can easily define the second side of the canonical coordinate triangle invariantly. The three intersections of the curve with the harmonic polar \(z_1=0\) are the points of contact of the three tangents to the curve from the chosen point of inflection besides the inflectional tangent. They are given by the zeros of the binary cubic form
\[\varphi(z_2, z_3)=4z_2^3-g_2z_2z_3^2-g_3z_3^3.\tag{8}\]
Following the prescription in \GoV{I}{en-f-FR1-130}{I, 130}, we form the linear polar of this form.
\[\frac{\partial\varphi}{\partial z_2}\zeta_2+\frac{\partial\varphi}{\partial z_3}\zeta_3=(12z_2^2-g_2z_3^2)\zeta_2-(2g_2z_2z_3+3g_3z_3^2)\zeta_3.\tag{9}\]
In particular, substituting \(z_3=0\) to represent the intersection of the harmonic polar and the inflectional tangent, we find that the zero of the linear polar is given by \(\zeta_2=0\) and therefore lies on the second side. We can sum this up in the following theorem: \emph{The canonical coordinate triangle has an inflectional tangent as its side \(z_3=0\) and the corresponding harmonic polar as its side \(z_1=0\). Its side \(z_2=0\) may be called the linear polar of the inflectional tangent with respect to the three other tangents running from the point of inflection to the curve.}

The ternary cubic form has two rational invariants, introduced by \Sp{Aronhold} and usually denoted by \(S\) and \(T\). The first is of degree four in the indeterminate coefficients of the form, and the second of degree six. The expanded expressions for the invariants \(S\) and \(T\) can be found in \Sp{Salmon-Fiedler}'s ``Analytische Geometrie der höheren ebenen Kurven''\Fn{Leipzig 1873.}, pp. 232 ff. of the first edition. If we substitute into the formulas there the particular coefficients of form \Go{en-eq-827-7}{(7)}, we get
\[S=-\frac{4}{27}g_2,\quad T=\frac{16}{27}g_3.\tag{10}\]
This confirms the claim made above, \emph{that the canonical coordinate system gives an equation of the curve of the third degree with ``rational'' invariants as its coefficients.} This is in no way at odds with the fact that the canonical coordinate triangle itself can be chosen in \emph{nine} ways, for these nine triangles are conjugate under the group \(\mathfrak{G}_{18}\) of collineations of the curve of the third degree into itself, so the passage from one triangle to another leaves the equation of the curve unchanged. The singular coordinate triangle used earlier, by contrast, was carried into itself by those 18 collineations. Passing to another singular coordinate triangle therefore corresponded to a tetrahedral substitution of the parameter \(\theta\) distinct from the identity.

\NFolio{FR2}{343}\Head{\SecKey{3.1-s6}\HeadMark{3.1-h830}{§ 6. Calculating the Points of Inflection in Canonical Coordinates}§ 6. Calculating the Points of Inflection in Canonical Coordinates.}
Of the two normal equations we have used for the curve of the third degree, the one in canonical coordinates has the algebraic advantage that the coefficients \(g_2\) and \(g_3\) are \emph{rational} invariants of the general ternary cubic form. The \emph{problem of calculating the coordinates of the points of inflection} in the canonical system then essentially comes down to passing to the singular coordinate system, and is thus already solved by the formulas of the preceding sections.

In the language of Galois theory we can state the following theorem: \emph{Calculating the canonical coordinates of the nine points of inflection of a plane curve of the third degree is equivalent to solving the form problem for the tetrahedral group.} This problem calls for calculating \(\theta_1\), \(\theta_2\) from given values of the tetrahedral forms, connected by relation \Go{en-eq-821-10}{(10)}, \Go{en-f-FR2-339}{p. 339}.
\[\left\{\begin{aligned} g_2&=12\theta_1(\theta_1^3-\theta_2^3), \\ g_3&=8\theta_1^6+20\theta_1^3\theta_2^3-\theta_2^6, \\ h&=-3\theta_2(8\theta_1^3+\theta_2^3). \end{aligned}\right.\tag{1}\]
If we introduce the absolute rational invariant \(J\) according to the equation
\[J:(J-1):1=g_2^3:27g_3^2:h^3,\tag{2}\]
we can state the problem as \emph{the solution of the ``tetrahedral equation''}
\[\begin{aligned} J:(J-1):1&=64\theta^3(\theta^3-1)^3 \\ &\quad:(8\theta^6+20\theta^3-1)^2 \\ &\quad:-(8\theta^3+1)^3 \end{aligned}\tag{3}\]
\emph{which, as is well known, requires extracting one cube root and two square roots}\Fn{Cf. ``Ikos.,'' p. 97, or the account of the tetrahedral group in \GoV{I}{en-f-FR1-343}{I, 343} ff.}, \emph{and the extraction of the square root}
\[\EqKey{en-eq-832-4}\theta_2=\pm\sqrt{\frac{12\theta(\theta^3-1)g_3}{(8\theta^6+20\theta^3-1)g_2}}\tag{4}\]
\emph{as well.}

Once \(\theta\) and \(\theta_2\) have been calculated, \(\theta_1\) and the quantity \(\eta\) defined in \Go{en-eq-826-4}{(4)}, \Go{en-f-FR2-341}{p. 341}, are rationally known. Note, further, that the cube root of unity \(\varepsilon\) is a natural irrationality of the tetrahedral equation. Introducing inhomogeneous coordinates \(x\), \(y\) by setting
\[z_1:z_2:z_3=y:x:1,\tag{5}\]
we get the equation of the curve
\[y^2=4x^3-g_2x-g_3.\tag{6}\]
\NFolio{FR2}{344}and one of the points of inflection lies at infinity. The other eight points of inflection have the same abscissa \(x\) in pairs. Indeed, returning to the singular coordinates \Go{en-eq-815-6}{(6)}, \Go{en-f-FR2-336}{p. 336}, of the points of inflection, we get from formulas \Go{en-eq-825-1}{(1)} and \Go{en-eq-827-6}{(6)} of \Go{en-3.1-s5}{§ 5} the four inflection-point abscissas
\[\EqKey{en-eq-833-7}x=3\theta_1^2,\quad -3\theta_1^2\frac{2\eta-1}{2\theta+1},\quad -3\theta_1^2\frac{2\eta-\varepsilon}{2\theta+\varepsilon},\quad -3\theta_1^2\frac{2\eta-\varepsilon^2}{2\theta+\varepsilon^2}.\tag{7}\]
The two ordinates corresponding to each abscissa are then found simply by extracting the square roots
\[\EqKey{en-eq-833-8}y=\pm\sqrt{4x^3-g_2x-g_3}\tag{8}\]
which of course are themselves ``rationally known'' once the tetrahedral equation has been solved and the square root \Go{en-eq-832-4}{(4)} calculated.

We can also start from the \emph{quartic equation for the four finite abscissas of the points of inflection} \Go{en-eq-833-7}{(7)} instead of working with the tetrahedral equation. The coefficients of this equation must be rational invariants. Indeed, calculating the elementary symmetric functions of the four expressions \Go{en-eq-833-7}{(7)} from the formulas of \Go{en-3.1-s4}{§ 4} gives us the quartic equation in question.
\[\EqKey{en-eq-834-9}x^4-\frac{1}{2}g_2x^2-g_3x-\frac{1}{48}g_2^2=0.\tag{9}\]
After solving this equation, which has the tetrahedral equation as its Galois resolvent, we must again calculate the square roots \Go{en-eq-833-8}{(8)}\Fn{Equation \Go{en-eq-834-9}{(9)} is the special division equation of the Weierstrass \(\wp\)-function for division of degree three. Cf. ``Modulfunkt,'' II, 16, and ``Ellipt. Funkt.'' II, 245.}.

\Head{\SecKey{3.1-s7}\HeadMark{3.1-h835}{§ 7. Connection with Elliptic Functions}§ 7. Connection with Elliptic Functions.}
As is well known, the plane curve of the third degree free of double points is uniformized by elliptic functions. We touch on the subject here only in passing and without detailed proofs, to show how simply the groups that occurred in the preceding developments can be represented by the elliptic integral of the first kind and its periods. The \emph{uniformizing variable} for the coordinates of the points of our curve of the third degree is the algebraic integral of the first kind associated with this curve. In the language of the theory of functions, the curve is replaced by its single-valued image, the two-sheeted Riemann surface over the plane of the ``complex'' variable \(x\) belonging to the algebraic function
\[\EqKey{en-eq-836-1}y=\sqrt{4x^3-g_2x-g_3}.\tag{1}\]
The surface has four branch points, at \(x=\infty\) and at the three finite zeros \(x=e_1\), \(e_2\), \(e_3\) of the radicand in \Go{en-eq-836-1}{(1)}. \NFolio{FR2}{345}\emph{The uniformizing variable in question is then simply given in the form of the Weierstrass normal integral of the first kind,}
\[\EqKey{en-eq-836-2}u=\int\limits_{\infty}^{x}\frac{dx}{\sqrt{4x^3-g_2x-g_3}}\tag{2}\]
\emph{which arises when we use canonical coordinates, and the coordinates \(x\), \(y\) are the single-valued elliptic functions of \(u\),}
\[x=\wp(u),\quad y=\wp'(u)\tag{3}\]
\emph{which Weierstrass introduced and denoted in just this way}\Fn{Cf. ``Ellipt. Funkt.'' I, 152 and 198.}. The Riemann surface (curve of the third degree) is mapped one-to-one onto a ``\emph{period parallelogram}'' in the \(u\)-plane, which we take to have straight sides and vertices \(u=0\), \(\omega_2\), \(\omega_1+\omega_2\), \(\omega_1\), where \(\omega_1\), \(\omega_2\) are a ``primitive pair of periods'' of integral \Go{en-eq-836-2}{(2)}\Fn{Cf. ``Ellipt. Funkt.'' I, 195.}. Points \(u\) and \(u'\) in the \(u\)-plane related by an equation
\[u'=u+m_1\omega_1+m_2\omega_2\]
with integers \(m_1\), \(m_2\) give the same values of both \(x\) and \(y\) and hence the same point on the curve.

Abel's theorem and the addition theorem for elliptic functions are fundamental to using elliptic functions in the theory of curves of the third degree. By Abel's theorem (cf. ``Ellipt. Funkt.'' I, 214 ff.), three points of the curve of the third degree with integral values \(u_1\), \(u_2\), \(u_3\) lie on a straight line if and only if the sum \((u_1+u_2+u_3)\) is an integral multiple \((m_1\omega_1+m_2\omega_2)\) of the period, or, in the language of the theory of numbers, if the sum \((u_1+u_2+u_3)\) is congruent to 0 modulo \(\omega_1\), \(\omega_2\).
\[u_1+u_2+u_3\equiv 0 \pmod{\omega_1, \omega_2}.\tag{4}\]
If at the place on the curve corresponding to the value \(u\) three consecutive points are to lie on a line, that is, if the place is to give a point of inflection, then we must have \(3u\equiv 0 \pmod{\omega_1, \omega_2}\). It follows at once \emph{that the nine places}
\[\EqKey{en-eq-837-5}u=\frac{\lambda\omega_1+\mu\omega_2}{3},\quad \lambda, \mu=0, 1, 2\tag{5}\]
\emph{of the period parallelogram, and only these, give points of inflection of the curve.} We can therefore represent the nine points of inflection symbolically by the nine pairs of residues \((\lambda, \mu)\mon{3}\). The existence of the inflection lines is also immediately clear. For any two distinct \NFolio{FR2}{346}points of inflection \((\lambda_1, \mu_1)\), \((\lambda_2, \mu_2)\) are always collinear with the third point \((\lambda_3, \mu_3)\) for which
\[\lambda_3\equiv-\lambda_1-\lambda_2,\quad \mu_3\equiv-\mu_1-\mu_2 \pmod{3}\]
holds.

By the addition theorem (cf. ``Ellipt. Funkt.'' I, 204), for every complex value \(c\) the equations
\[\left\{\begin{aligned} \wp(u+c)&=R_1\left(\wp(u), \wp'(u), \wp(c), \wp'(c)\right), \\ \wp'(u+c)&=R_2\left(\wp(u), \wp'(u), \wp(c), \wp'(c)\right), \end{aligned}\right.\tag{6}\]
hold, with rational functions of simple form in the indicated arguments on the right. Thus
\[\left\{\begin{aligned} x'&=R_1\left(x, y, \wp(c), \wp'(c)\right), \\ y'&=R_2\left(x, y, \wp(c), \wp'(c)\right) \end{aligned}\right.\tag{7}\]
gives a one-to-one rational transformation of the curve of the third degree into itself, which we can write briefly in terms of the integral as \(u'=u+c\). We already get all these transformations by restricting \(c\) to the period parallelogram, so we can use the congruence
\[u'\equiv u+c \pmod{\omega_1, \omega_2}\tag{8}\]
to represent them in place of the equation just given. These transformations form a ``continuous group'' (of infinite order). We can extend it by adding the transformation \(x'=x\), \(y'=-y\) that corresponds to changing the sign of \(u\). In transcendental form this extended group is represented by
\[\EqKey{en-eq-838-9}u'\equiv\pm u+c \pmod{\omega_1, \omega_2}.\tag{9}\]
If we now ask whether ``collineations'' occur in this extended group as well, the transcendental theory again gives a very simple answer: \emph{A substitution} \Go{en-eq-838-9}{(9)} \emph{corresponds to a collineation of the curve of the third degree into itself if and only if \(c\) is one third of a period multiple. We thus get a finite group \(\mathfrak{G}_{18}\) of collineations of the curve of the third degree into itself,}
\[u'\equiv\pm u+\frac{\lambda\omega_1+\mu\omega_2}{3} \pmod{\omega_1, \omega_2}\tag{10}\]
\emph{given here in transcendental form.} It is easy to work out the 18 collineations of our \(\mathfrak{G}_{18}\) in canonical coordinates from the formulas of the addition theorem. The calculation is carried out in ``Modulfunkt.'' II, 249.

\NFolio{FR2}{347}The four distinct abscissas \(x\) of the points of inflection that we find by solving equation \Go{en-eq-834-9}{(9)}, \Go{en-f-FR2-344}{p. 344}, are now expressed by means of the \(\wp\)-function in the forms
\[\EqKey{en-eq-839-11}x=\wp\left(\frac{\omega_1}{3}\right),\quad \wp\left(\frac{\omega_2}{3}\right),\quad \wp\left(\frac{\omega_1+\omega_2}{3}\right),\quad \wp\left(\frac{\omega_1+2\omega_2}{3}\right).\tag{11}\]
These are the four distinct finite ``\emph{division values of the \(\wp\)-function}'' \emph{given by}
\[x=\wp\left(\frac{\lambda\omega_1+\mu\omega_2}{3}\right)\tag{12}\]
\emph{for division of degree three.} Accordingly, equation \Go{en-eq-834-9}{(9)}, \Go{en-f-FR2-344}{p. 344}, is called the ``\emph{special division equation}'' of the \(\wp\)-function for division of degree three. The division values \Go{en-eq-839-11}{(11)} are ``\emph{elliptic modular forms}'' \emph{of level three}, in that they remain unchanged under the substitutions of the principal congruence group of level three in the modular group\Fn{Cf. ``Modulfunkt.'' II, 7 ff.}. This congruence group is a normal divisor of index 12 in the full modular group, whose complementary group \(\mathfrak{G}_{12}\) is isomorphic to the tetrahedral group\Fn{Cf. ``Modulfunkt.'' I, 354.}. This brings us back to the tetrahedral group, which we already found above to be isomorphic to the Galois group of equation \Go{en-eq-834-9}{(9)}, \Go{en-f-FR2-344}{p. 344}.

For the special division equations of the elliptic functions and their most important resolvents, the modular equations, which have played a very important part in the development of algebra since the work of \Sp{Gauss} and \Sp{Abel}, see ``Ellipt. Funkt.'' II in general, particularly pp. 211 ff. for the division equations and pp. 342 ff. for the modular equations (there called ``transformation equations'').

\Head{\SecKey{3.1-s8}\HeadMark{3.1-h841}{§ 8. The Notion of an Equation of Triples of the Ninth Degree}§ 8. The Notion of an Equation of Triples of the Ninth Degree.}
So far we have solved the problem of calculating the nine points of inflection of a curve of the third degree only in a special form. The restriction is that we took the curve of the third degree to be given at the outset in canonical coordinates. We now ask how the solution of our problem works when any curve of the third degree free of double points is given. This should show which algebraic operations, beyond solving the tetrahedral equation and extracting a square root, are still needed to find the coordinates of the points of inflection. The notion of an ``\emph{equation of triples of the ninth degree}'' will be at the center of this argument, and we must first develop it further.

\NFolio{FR2}{348}Let the equation of the curve of the third degree be given in the form \(F(x, y)=0\) in rectangular Cartesian coordinates \(x\), \(y\). For the moment we impose just one condition on its coefficients, that the discriminant of the equation does not vanish, so that no double point occurs. Let \(H(x, y)=0\) represent the Hessian curve of the given curve. The coefficients of \(H\) are polynomials, homogeneous of degree three in those of \(F\). Arranging by powers of \(y\), we can write
\[\EqKey{en-eq-843-1}\left\{\begin{aligned} F(x, y)&=A_0y^3+A_1y^2+A_2y+A_3=0, \\ H(x, y)&=B_0y^3+B_1y^2+B_2y+B_3=0, \end{aligned}\right.\tag{1}\]
where \(A_k\) and \(B_k\) are polynomials of degree \(k\) in \(x\), homogeneous of degrees one and three, respectively, in the coefficients of \(F\). No numerical irrationalities occur in the \(B_k\).

By the theorems on resultants in \GoV{I}{en-f-FR1-113}{I, 113}, eliminating \(y\) from the two equations \Go{en-eq-843-1}{(1)} gives an equation whose left-hand side is a polynomial with integer coefficients in the \(A\), \(B\), homogeneous of degree 3 in the \(A\) and of degree 3 in the \(B\). In the \(A\) and \(B\) taken together it is isobaric of weight 9, so that it reaches degree nine in \(x\). If we therefore write the result of eliminating \(y\) in the form
\[\EqKey{en-eq-844-2}f(x)=C_0x^9+C_1x^8+\cdots+C_9=0,\tag{2}\]
the coefficients \(C\) are homogeneous polynomials of degree twelve with integer coefficients in the coefficients of \(F\). The nine solutions of equation \Go{en-eq-844-2}{(2)} are the abscissas of the nine points of inflection of our curve of the third degree. We assume these nine abscissas are finite and distinct, which puts a certain restriction on our freedom to choose the coefficients of \(F\).

The next argument rests on the fact that the line joining any two points of inflection of the curve of the third degree cuts out a definite third point of inflection on the curve. It is from this fact that the arrangement of the nine points of inflection on the twelve inflection lines followed directly. On any one of these lines, any two of its points of inflection uniquely determine the third. We must find the algebraic property of equation \Go{en-eq-844-2}{(2)} that corresponds to this fact.

Let \(x_i\) be any abscissa of a point of inflection. Since the nine abscissas are distinct, substituting \(x_i\) into equations \Go{en-eq-843-1}{(1)} gives two cubic equations for \(y\) that have the ordinate \(y_i\) as their only common solution. We can calculate this solution by rational division. This leads to a rational expression
\[y_i=\varphi(x_i)\tag{3}\]
\NFolio{FR2}{349}for \(y_i\) in terms of \(x_i\), in which the coefficients of this function \(\varphi\) are formed rationally from those of \(F\) without numerical irrationalities. Now let \(x_k\) and \(y_k=\varphi(x_k)\) be the coordinates of any second point of inflection. Then the inflection line through the two points is given by the equation
\[y=y_k+\frac{y_i-y_k}{x_i-x_k}(x-x_k)\]
which we may also write as
\[\EqKey{en-eq-846-4}y=\varphi(x_k)+\frac{\varphi(x_i)-\varphi(x_k)}{x_i-x_k}(x-x_k).\tag{4}\]
If \(x_l\), \(y_l\) are the coordinates of the third point of inflection cut out by this inflection line, substituting expression \Go{en-eq-846-4}{(4)} for \(y\) into the first of equations \Go{en-eq-843-1}{(1)} gives a cubic equation in \(x\) with the three roots \(x_i\), \(x_k\), \(x_l\). Thus dividing out the quadratic factor \((x-x_i)(x-x_k)\) from the left-hand side of this equation leaves a linear equation for \(x_l\). \emph{From this equation we calculate for \(x_l\) a rational expression}
\[\EqKey{en-eq-846-5}x_l=R(x_i, x_k)\tag{5}\]
\emph{in \(x_i\), \(x_k\) with coefficients formed rationally from those of \(F\) without numerical irrationalities. For any two distinct abscissas \(x_i\), \(x_k\) of points of inflection, equation} \Go{en-eq-846-5}{(5)} \emph{always holds for the third abscissa \(x_l\) given by their inflection line.}

This leads to the following definition: \emph{An algebraic equation in one unknown with distinct roots and coefficients in a given field \(\mathfrak{K}\) is called an ``equation of triples'' if there is a rational function \(R\) of two variables with coefficients in \(\mathfrak{K}\) of the following kind. If \(x_i\) and \(x_k\) are any two distinct roots of the equation, \(x_l=R(x_i, x_k)\) is always a third root of the equation distinct from \(x_i\) and \(x_k\), and the grouping of the roots into triples is such that for any two roots of a given triple the function \(R\) always gives its third root.} Equation \Go{en-eq-844-2}{(2)} is such an equation of triples of the ninth degree. In developing general theorems about solving equations of triples of this degree, we will therefore also be treating the solution of equation \Go{en-eq-844-2}{(2)}.

\Head{\SecKey{3.1-s9}\HeadMark{3.1-h848}{§ 9. Galois Group of an Equation of Triples of the Ninth Degree}§ 9. Galois Group of an Equation of Triples of the Ninth Degree.}
Let an arbitrary equation of triples of the ninth degree now be given in the form
\[\EqKey{en-eq-849-1}f(x)=C_0x^9+C_1x^8+C_2x^7+\cdots+C_9=0,\tag{1}\]
keeping the definitions and algebraic developments of \Go{en-3.1-s8}{§ 8}. Finding the Galois group of this equation depends on labeling its nine roots suitably. To distinguish the roots \NFolio{FR2}{350}we simply draw on the nine pairs of numbers \(\lambda\), \(\mu\) incongruent \(\mkern-8mu\mon{3}\) that occurred in \Go{en-3.1-s7}{§ 7} in the division values of the Weierstrass functions \(\wp\), \(\wp'\). We now use them as pairs of indices for the roots \(x=\alpha_{\lambda\mu}\) of equation \Go{en-eq-849-1}{(1)}. As the results will show, assigning the pairs of indices to the roots in the right way, as naturally suggested by the connection with elliptic functions, leads to a fairly simple representation of the Galois group of our equation of triples.

The definition of an equation of triples implies that each of the nine roots occurs in four triples, so that there are \(4\cdot 9:3=12\) triples of roots in all. We select any one of these twelve triples, denote its three roots by \(\alpha_{00}\), \(\alpha_{12}\), \(\alpha_{21}\), and write the triple itself in parentheses.
\[\EqKey{en-eq-850-2}(\alpha_{00}, \alpha_{12}, \alpha_{21}).\tag{2}\]
An arbitrary fourth root \(\alpha_{11}\) determines with the three roots of triple \Go{en-eq-850-2}{(2)} three further triples containing three new and distinct roots, which we call \(\alpha_{22}\), \(\alpha_{10}\), \(\alpha_{01}\). These triples are thus
\[\EqKey{en-eq-850-3}(\alpha_{11}, \alpha_{00}, \alpha_{22}),\quad (\alpha_{11}, \alpha_{12}, \alpha_{10}),\quad (\alpha_{11}, \alpha_{21}, \alpha_{01}).\tag{3}\]
Indeed, no two of these three new roots can be equal, since by the definition of an equation of triples the corresponding two triples \Go{en-eq-850-3}{(3)} would then have to be equal. They must also differ from the three roots \Go{en-eq-850-2}{(2)}, since otherwise triple \Go{en-eq-850-2}{(2)} would reappear in \Go{en-eq-850-3}{(3)}, although \(\alpha_{11}\) does not occur in \Go{en-eq-850-2}{(2)}.

Only two roots now remain. We are to denote them by \(\alpha_{02}\) and \(\alpha_{20}\), leaving the order undecided for the moment. Since \(\alpha_{11}\) is already grouped with six roots in the three triples \Go{en-eq-850-3}{(3)} and \(\alpha_{11}\) occurs in a fourth triple as well, this fourth triple must be
\[(\alpha_{11}, \alpha_{20}, \alpha_{02}).\tag{4}\]

We now have to find the remaining seven triples. First we look for the third root belonging to the pair \(\alpha_{00}\), \(\alpha_{20}\), which has yet to occur in a triple. It can be grouped with neither \(\alpha_{00}\) nor \(\alpha_{20}\) in any of the triples already found. This rules out the roots \(\alpha_{12}\), \(\alpha_{21}\), \(\alpha_{11}\), \(\alpha_{22}\), \(\alpha_{02}\), leaving only \(\alpha_{01}\) and \(\alpha_{10}\) as possibilities. These same two roots \(\alpha_{01}\), \(\alpha_{10}\) are also the only ones left for the triple belonging to the pair \(\alpha_{00}\), \(\alpha_{02}\). We had still to decide which of the last two roots to call \(\alpha_{02}\) and which \(\alpha_{20}\). We can therefore still interchange the two labels so that the next two triples are
\[\EqKey{en-eq-852-5}(\alpha_{00}, \alpha_{20}, \alpha_{10}),\quad (\alpha_{00}, \alpha_{02}, \alpha_{01}).\tag{5}\]

\NFolio{FR2}{351}Of the triples containing \(\alpha_{10}\), two are already known and given in \Go{en-eq-850-3}{(3)} and \Go{en-eq-852-5}{(5)}. The two triples containing \(\alpha_{10}\) still to be determined must contain the roots \(\alpha_{01}\), \(\alpha_{02}\), \(\alpha_{21}\), \(\alpha_{22}\). But the pairs \(\alpha_{01}\), \(\alpha_{21}\) and \(\alpha_{01}\), \(\alpha_{02}\) lead to triples already found, so the two missing triples containing \(\alpha_{10}\) are
\[(\alpha_{10}, \alpha_{01}, \alpha_{22}),\quad (\alpha_{10}, \alpha_{21}, \alpha_{02}).\tag{6}\]
For \(\alpha_{01}\) just one triple is missing. Since this root has already occurred with \(\alpha_{11}\), \(\alpha_{21}\), \(\alpha_{00}\), \(\alpha_{02}\), \(\alpha_{10}\), \(\alpha_{22}\), the missing triple is
\[(\alpha_{01}, \alpha_{12}, \alpha_{20}).\tag{7}\]
Lastly, by continuing the argument we find the last two triples.
\[(\alpha_{02}, \alpha_{12}, \alpha_{22}),\quad (\alpha_{20}, \alpha_{21}, \alpha_{22}).\tag{8}\]
This gives the important theorem: \emph{With our choice of labels for the roots \(\alpha_{\lambda\mu}\), a triple always consists of three roots \(\alpha_{\lambda_1,\mu_1}\), \(\alpha_{\lambda_2,\mu_2}\), \(\alpha_{\lambda_3,\mu_3}\) whose indices satisfy the congruences}
\[\EqKey{en-eq-853-9}\lambda_1+\lambda_2+\lambda_3\equiv 0,\quad \mu_1+\mu_2+\mu_3\equiv 0 \pmod{3}.\tag{9}\]
The rule for division values of elliptic functions thus holds for equations of triples of the ninth degree in general.

For the permutations of the nine roots of our equation of triples \Go{en-eq-849-1}{(1)}, we now introduce a representation by congruences \(\mkern-8mu\mon{3}\) of the indices \(\lambda\), \(\mu\) that follows on from the developments in \GoV{I}{en-f-FR1-445}{I, 445} and could be derived inductively from the constructions there. But in the simple situation before us we can also argue directly. Write
\[\EqKey{en-eq-854-10}\lambda'\equiv g(\lambda, \mu),\quad \mu'\equiv h(\lambda, \mu) \pmod{3}\tag{10}\]
where \(g\) and \(h\) are two polynomials with integer coefficients in \(\lambda\), \(\mu\), of degree at most two in either argument\Fn{By Fermat's theorem, functions of degree greater than two in \(\lambda\) and \(\mu\) would do no more than those used in the text.}. These congruences assign the root \(\alpha_{\lambda'\mu'}\) to each root \(\alpha_{\lambda\mu}\). We have the theorem \emph{that the integer coefficients of \(g\) and \(h\) can be chosen so that} \Go{en-eq-854-10}{(10)} \emph{represents any prescribed permutation \(S=(\alpha_{\lambda\mu}, \alpha_{\lambda'\mu'})\) of the nine roots.} To see this, write out the two congruences \Go{en-eq-854-10}{(10)} as
\[\EqKey{en-eq-854-11}\left\{\begin{aligned} \lambda'&\equiv(a_{00}+a_{01}\mu+a_{02}\mu^2)+(a_{10}+a_{11}\mu+a_{12}\mu^2)\lambda+(a_{20}+a_{21}\mu+a_{22}\mu^2)\lambda^2, \\ \mu'&\equiv(b_{00}+b_{01}\mu+b_{02}\mu^2)+(b_{10}+b_{11}\mu+b_{12}\mu^2)\lambda+(b_{20}+b_{21}\mu+b_{22}\mu^2)\lambda^2 \end{aligned}\right.\tag{11}\]
and consider them separately. The integers \(a_{ik}\) of the first congruence must be chosen so that specified numbers \(\lambda'\) correspond to the nine residue pairs \(\lambda\), \(\mu\). This gives nine linear congruences for the nine \NFolio{FR2}{352}unknown numbers \(a_{ik}\). The determinant of the nine congruences is readily found to be congruent \(\mkern-8mu\mon{3}\) to \(-1\). Thus there is a system of numbers \(a_{ik}\) (taken \(\mkern-8mu\mon{3}\), of course) meeting our requirement. The same applies to the second of congruences \Go{en-eq-854-11}{(11)}, which proves the theorem.

The Galois group of our equation \Go{en-eq-849-1}{(1)} consists of all permutations of its nine roots that carry every relation between the roots into a relation that still holds among them. By the definition of an equation of triples, relation \Go{en-eq-846-5}{(5)}, \Go{en-f-FR2-349}{p. 349}, holds for each triple of roots, where the coefficients of the rational function \(R\) are in the base field \(\mathfrak{K}\). There are, however, no essentially new relations among the roots. Thus the relevant relations are
\[\alpha_{\lambda_3,\mu_3}=R(\alpha_{\lambda_1,\mu_1}, \alpha_{\lambda_2,\mu_2})\tag{12}\]
formed for all systems of three roots that satisfy the congruences
\[\EqKey{en-eq-855-13}\lambda_1+\lambda_2+\lambda_3\equiv 0,\quad \mu_1+\mu_2+\mu_3\equiv 0 \pmod{3}.\tag{13}\]
We therefore have to take all congruences \Go{en-eq-854-11}{(11)} that permute the twelve triples of roots among themselves. That is, whenever three residue pairs \(\lambda_1\), \(\mu_1\) and \(\lambda_2\), \(\mu_2\) and \(\lambda_3\), \(\mu_3\) satisfy \Go{en-eq-855-13}{(13)}, the congruences \Go{en-eq-854-11}{(11)} must again give three residue pairs \(\lambda_1'\), \(\mu_1'\) and \(\lambda_2'\), \(\mu_2'\) and \(\lambda_3'\), \(\mu_3'\) satisfying
\[\EqKey{en-eq-855-14}\lambda_1'+\lambda_2'+\lambda_3'\equiv 0,\quad \mu_1'+\mu_2'+\mu_3'\equiv 0 \pmod{3}.\tag{14}\]

First set, in agreement with \Go{en-eq-855-13}{(13)},
\[\lambda_1\equiv 0,\quad \lambda_2\equiv 1,\quad \lambda_3\equiv 2,\quad \mu_1\equiv\mu_2\equiv\mu_3\equiv\mu \pmod{3}\]
and from \Go{en-eq-854-11}{(11)} we find that conditions \Go{en-eq-855-14}{(14)} become
\[a_{20}+a_{21}\mu+a_{22}\mu^2\equiv 0,\quad b_{20}+b_{21}\mu+b_{22}\mu^2\equiv 0 \pmod{3}.\]
Since these congruences must hold for all three residues \(\mu\), the six numbers \(a_{20}\), \(a_{21}\), \(a_{22}\), \(b_{20}\), \(b_{21}\), \(b_{22}\) are congruent to \(0\mon{3}\). Second, making the particular choice
\[\lambda_1\equiv\lambda_2\equiv\lambda_3\equiv\lambda,\quad \mu_1\equiv 0,\quad \mu_2\equiv 1,\quad \mu_3\equiv 2 \pmod{3}\]
again in agreement with \Go{en-eq-855-13}{(13)}, we likewise see that \(a_{02}\), \(a_{12}\), \(b_{02}\), \(b_{12}\equiv 0 \pmod{3}\). Thus at most the congruences
\[\left.\begin{aligned} \lambda'&\equiv a_{00}+a_{01}\mu+a_{10}\lambda+a_{11}\lambda\mu \\ \mu'&\equiv b_{00}+b_{01}\mu+b_{10}\lambda+b_{11}\lambda\mu \end{aligned}\right\} \pmod{3}\]
can serve our purpose. Third, in accordance with \Go{en-eq-855-13}{(13)} we set
\[\lambda_1\equiv\mu_1\equiv 0,\quad \lambda_2\equiv\mu_2\equiv 1,\quad \lambda_3\equiv\mu_3\equiv 2 \pmod{3}\]
and find for congruences \Go{en-eq-855-14}{(14)}
\[2a_{11}\equiv 0,\quad 2b_{11}\equiv 0 \pmod{3}\]
\NFolio{FR2}{353}so that \(a_{11}\) and \(b_{11}\) are also congruent to 0. Relabeling the coefficients, we must restrict the general form \Go{en-eq-854-11}{(11)} to the particular form
\[\EqKey{en-eq-856-15}\left\{\begin{aligned} \lambda'&\equiv\alpha\lambda+\beta\mu+\lambda_0 \\ \mu'&\equiv\gamma\lambda+\delta\mu+\mu_0 \end{aligned}\right\} \pmod{3}.\tag{15}\]
for the Galois group of our equation of triples \Go{en-eq-849-1}{(1)}.

If this substitution of the indices \(\lambda\), \(\mu\) is to represent a permutation of the roots \(\alpha_{\lambda\mu}\) taking all nine roots into all nine roots again, the necessary and sufficient condition, as is easy to see, is that the determinant \((\alpha\delta-\beta\gamma)\) of substitution \Go{en-eq-856-15}{(15)} be indivisible by 3. Thus one of the congruences
\[\EqKey{en-eq-857-16}\alpha\delta-\beta\gamma\equiv\pm 1 \pmod{3}.\tag{16}\]
must hold. Note also that three pairs of numbers \(\lambda_1\), \(\mu_1\) and \(\lambda_2\), \(\mu_2\) and \(\lambda_3\), \(\mu_3\) satisfying congruences \Go{en-eq-855-13}{(13)} are taken by substitution \Go{en-eq-856-15}{(15)} into three pairs \(\lambda_1'\), \(\mu_1'\) and \(\lambda_2'\), \(\mu_2'\) and \(\lambda_3'\), \(\mu_3'\) that always satisfy congruences \Go{en-eq-855-14}{(14)} as well. \emph{The Galois group of the equation of triples of the ninth degree} \Go{en-eq-849-1}{(1)} \emph{consists of all permutations of its nine roots given by the linear substitutions} \Go{en-eq-856-15}{(15)}, \emph{where \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\lambda_0\), \(\mu_0\) are integers, and for the first four one of the congruences} \Go{en-eq-857-16}{(16)} \emph{must hold.}

The totality of substitutions \Go{en-eq-856-15}{(15)} that are incongruent \(\mkern-8mu\mon{3}\) evidently forms a group, which we will call the \emph{binary inhomogeneous congruence group of level three}\Fn{Here the term ``congruence group'' is thus used in a different sense from its use for divisors of the modular group.}. Our Galois group is isomorphic to it, for it is easy to see that two incongruent substitutions \Go{en-eq-856-15}{(15)} always give two distinct permutations of the nine roots of the equation of triples. In this form, as a congruence group, our group will prove very amenable to closer investigation.

\Head{\SecKey{3.1-s10}\HeadMark{3.1-h859}{§ 10. Order and Structure of the Galois Group of an Equation of Triples of the Ninth Degree}§ 10. Order and Structure of the Galois Group of an Equation of Triples of the Ninth Degree.}
The order of the congruence group of level three just defined equals the number of incongruent substitutions \Go{en-eq-856-15}{(15)} of \Go{en-3.1-s9}{§ 9}. To determine this order, note that to each quadruple \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) satisfying one of congruences \Go{en-eq-857-16}{(16)} there always correspond nine substitutions, since \(\lambda_0\), \(\mu_0\) are to run through systems of residues modulo 3 independently of each other and of \(\alpha\), \(\beta\), \(\gamma\), \(\delta\). Of the 81 incongruent quadruples \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), we readily count 33 that satisfy the congruence \(\alpha\delta-\beta\gamma\equiv 0\). The remaining 48 quadruples therefore satisfy congruences \Go{en-eq-857-16}{(16)} of \Go{en-3.1-s9}{§ 9}, with the upper sign for 24 quadruples \NFolio{FR2}{354}and the lower sign for the other 24. \emph{Our congruence group, and hence the Galois group of the equation of triples} \Go{en-eq-849-1}{(1)} of \Go{en-3.1-s9}{§ 9}, \emph{is a \(\mathfrak{G}_{432}\) of order} 432.

It is very easy to decompose this \(\mathfrak{G}_{432}\) into a chain of maximal normal divisors. The inverse of substitution \Go{en-eq-856-15}{(15)} of \Go{en-3.1-s9}{§ 9} is
\[\left\{\begin{aligned} \pm\lambda'&\equiv\delta\lambda-\beta\mu-(\delta\lambda_0-\beta\mu_0), \\ \pm\mu'&\equiv-\gamma\lambda+\alpha\mu+(\gamma\lambda_0-\alpha\mu_0). \end{aligned}\right.\tag{1}\]
From this we see readily that the nine substitutions
\[\EqKey{en-eq-861-2}\lambda'\equiv\lambda+\lambda_0,\quad \mu'\equiv\mu+\mu_0\tag{2}\]
form \emph{a commutative normal divisor \(\mathfrak{G}_{9}\)}. The 48 substitutions
\[\EqKey{en-eq-861-3}\lambda'\equiv\alpha\lambda+\beta\mu,\quad \mu'\equiv\gamma\lambda+\delta\mu,\quad \alpha\delta-\beta\gamma\equiv\pm 1,\tag{3}\]
in turn, form a \emph{nonnormal divisor \(\mathfrak{G}_{48}\)}, which we call \emph{the homogeneous congruence group of level three \(\mathfrak{G}_{48}\)}. \emph{This divisor \(\mathfrak{G}_{48}\) can be used directly as the complementary group of the normal divisor \(\mathfrak{G}_{9}\).} Thus decomposing \(\mathfrak{G}_{48}\) and adding the \(\mathfrak{G}_{9}\) of substitutions \Go{en-eq-861-2}{(2)} to each maximal normal divisor obtained gives the composition series (cf. \GoV{I}{en-f-FR1-280}{I, 280}) for the full group \(\mathfrak{G}_{432}\), at least as far as the normal divisor \(\mathfrak{G}_{9}\).

First, the homogeneous congruence group \(\mathfrak{G}_{48}\) contains a normal divisor \(\mathfrak{G}_{24}\) of index 2 consisting of the substitutions
\[\lambda'\equiv\alpha\lambda+\beta\mu,\quad \mu'\equiv\gamma\lambda+\delta\mu,\quad \alpha\delta-\beta\gamma\equiv 1.\tag{4}\]
It is called the \emph{unimodular homogeneous congruence group of level three}. The homogeneous modular group (cf. \Go{en-f-FR2-78}{p. 78}) reduces modulo 3 to this divisor \(\mathfrak{G}_{24}\). In \(\mathfrak{G}_{24}\) there is the (nonmaximal) normal divisor \(\mathfrak{G}_{2}\) consisting of the two substitutions
\[\lambda'\equiv\pm\lambda,\quad \mu'\equiv\pm\mu.\tag{5}\]
The complementary group is the \(\mathfrak{G}_{12}\) to which the inhomogeneous modular group reduces \(\mkern-8mu\mon{3}\). We readily recognize \(\mathfrak{G}_{12}\) as being of tetrahedral type, so from here on we use the decomposition of the tetrahedral group \(\mathfrak{G}_{12}\).

It is now easy to give the composition series of our group \(\mathfrak{G}_{432}\). First there is a normal divisor \(\mathfrak{G}_{216}\) of index 2 consisting of all substitutions with \(\alpha\delta-\beta\gamma\equiv 1\). Corresponding to the passage from the tetrahedral group to the normal divisor \(\mathfrak{G}_{4}\) of four-group type, we then have a normal divisor \(\mathfrak{G}_{72}\) of index 3 in the group \(\mathfrak{G}_{216}\), made up of all substitutions \Go{en-eq-856-15}{(15)} of \Go{en-3.1-s9}{§ 9} whose quadruples satisfy one of the eight congruences
\[\EqKey{en-eq-863-6}\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\equiv\pm\begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix},\quad \pm\begin{pmatrix} 0, & 1 \\ 2, & 0 \end{pmatrix},\quad \pm\begin{pmatrix} 2, & 1 \\ 1, & 1 \end{pmatrix},\quad \pm\begin{pmatrix} 1, & 1 \\ 1, & 2 \end{pmatrix}\tag{6}\]
\NFolio{FR2}{355}given here\Fn{The congruences meant are, of course,
\[\begin{array}{llll} \alpha\equiv 1, & \beta\equiv 0, & \gamma\equiv 0, & \delta\equiv 1, \\ \alpha\equiv-1, & \beta\equiv 0, & \gamma\equiv 0, & \delta\equiv-1, \\ \hdotsfor{4} \end{array}.\]
}. In the four-group we now have a choice of three normal divisors \(\mathfrak{G}_{2}\). In \(\mathfrak{G}_{72}\) let us pick the normal divisor \(\mathfrak{G}_{36}\) whose substitutions satisfy the first two congruences \Go{en-eq-863-6}{(6)}, and then in \(\mathfrak{G}_{36}\) the normal divisor \(\mathfrak{G}_{18}\) of all substitutions satisfying the first congruence \Go{en-eq-863-6}{(6)}. Next comes the commutative normal divisor \(\mathfrak{G}_{9}\) of all substitutions \Go{en-eq-861-2}{(2)} already mentioned, and in it at last we have a choice among four cyclic normal divisors \(\mathfrak{G}_{3}\) of index 3. \emph{Thus the composition series of the Galois group \(\mathfrak{G}_{432}\) of an equation of triples of the ninth degree is given by}
\[\EqKey{en-eq-863-7}\mathfrak{G}_{432},\quad \mathfrak{G}_{216},\quad \mathfrak{G}_{72},\quad \mathfrak{G}_{36},\quad \mathfrak{G}_{18},\quad \mathfrak{G}_{9},\quad \mathfrak{G}_{3},\quad \mathfrak{G}_{1}\tag{7}\]
\emph{and its series of indices is therefore} 2, 3, 2, 2, 2, 3, 3, \emph{so that every equation of triples of the ninth degree is a metacyclic equation} (cf. \GoV{I}{en-f-FR1-410}{I, 410})\emph{.}

If we let the roots \(\alpha_{\lambda\mu}\) of the equation of triples correspond to the transcendental arguments
\[u=\frac{\lambda\omega_1+\mu\omega_2}{3}\]
given in \Go{en-eq-837-5}{(5)}, \Go{en-f-FR2-345}{p. 345}, for the points of inflection of the curve of the third degree, the collineation group \(\mathfrak{G}_{18}\) of the curve into itself gives the normal divisor \(\mathfrak{G}_{18}\) in series \Go{en-eq-863-7}{(7)}. Adding the unimodular \emph{homogeneous} congruence group of level three (tetrahedral group) gives the \(\mathfrak{G}_{216}\) in series \Go{en-eq-863-7}{(7)}, which thus proves to be isomorphic to the Hessian group \(\mathfrak{G}_{216}\).

Fixing one root of the equation of triples, for example \(\alpha_{00}\), gives a nonnormal intransitive divisor \(\mathfrak{G}_{48}\) of the Galois group \(\mathfrak{G}_{432}\) of the equation of triples, and it proves to be isomorphic to the homogeneous congruence group of all substitutions \Go{en-eq-861-3}{(3)}. This group is especially familiar in the case of the curve of the third degree. \emph{We arrive at the Galois group \(\mathfrak{G}_{48}\) of the special division equation for division of degree three, which reduces to the ``monodromy group'' \(\mathfrak{G}_{24}\) of the equation after adjunction of the cube root of unity, that is, of the quadratic irrationality \(\sqrt{-3}\).} This \(\mathfrak{G}_{24}\) is then isomorphic to the homogeneous \emph{unimodular} congruence group of level three\Fn{For more detail, cf. ``Ellipt. Funkt.'' II, 244 ff.}.

\Head{\SecKey{3.1-s11}\HeadMark{3.1-h866}{§ 11. Notes on Real Equations of Triples}§ 11. Notes on Real Equations of Triples.}
We add a few remarks about the special case in which the base number field, and hence the coefficients of the equation of triples, are real. The equation
\[\EqKey{en-eq-867-1}\alpha_{\lambda_3,\mu_3}=R(\alpha_{\lambda_1,\mu_1}, \alpha_{\lambda_2,\mu_2})\tag{1}\]
\NFolio{FR2}{356}between the three roots of a triple then also has real coefficients. As the roots of the triple can be substituted in any order, we get our first theorem: \emph{If two roots in a triple are real or complex conjugate, the third root is real.}

If the nine roots of the equation of triples are not all real, at least two complex conjugate roots occur. They give a triple whose third root is real. But each of the two complex roots occurs in three further triples, and by the theorem just proved these triples contain at least three more complex solutions. Since the number of complex roots is even, there must now be at least six. We arrive at the theorem: \emph{A real equation of triples of the ninth degree has either just one, just three, or all its solutions real.}

If there is one real solution and four pairs of complex conjugate solutions, these four pairs together with the real root give, one by one, the four triples involving the real root. Of particular interest is the case of three real roots and three pairs of complex conjugate roots, since this case arises for the equation of the points of inflection of a real curve of the third degree free of double points. Let us denote the three real roots, which together form one of the twelve triples, by \(\alpha_{00}\), \(\alpha_{11}\), \(\alpha_{22}\). From the six complex roots first form the two triples
\[\EqKey{en-eq-869-2}(\alpha_{01}, \alpha_{12}, \alpha_{20}),\quad (\alpha_{10}, \alpha_{21}, \alpha_{02}).\tag{2}\]
Neither triple can contain two conjugate roots, since its third root would then be real. Thus the three roots of the first triple \Go{en-eq-869-2}{(2)} are conjugate, in some order, to the three roots of the second triple. This also leads to the theorem: \emph{The three pairs of complex conjugate roots are matched with the three real roots, each pair forming a triple with the real root assigned to it.} For example, the real root \(\alpha_{00}\) occurs in the real triple \((\alpha_{00}, \alpha_{11}, \alpha_{22})\) and in the three triples
\[(\alpha_{00}, \alpha_{12}, \alpha_{21}),\quad (\alpha_{00}, \alpha_{01}, \alpha_{02}),\quad (\alpha_{00}, \alpha_{10}, \alpha_{20}).\tag{3}\]
Suppose, contrary to the theorem, that at least two of the three pairs
\[\EqKey{en-eq-869-4}\alpha_{12}, \alpha_{21},\quad \alpha_{01}, \alpha_{02},\quad \alpha_{10}, \alpha_{20}\tag{4}\]
were pairs of complex conjugate roots. Then only two complex conjugate roots could be left for the third pair. Now form the triple \((\alpha_{11}, \alpha_{02}, \alpha_{20})\) and recall that along with the three numbers \(\alpha_{11}\), \(\alpha_{02}\), \(\alpha_{20}\) their complex conjugates \(\alpha_{11}\), \(\alpha_{01}\), \(\alpha_{10}\) also satisfy equation \Go{en-eq-867-1}{(1)}, which has real coefficients, \NFolio{FR2}{357}and thus form a triple. But this is impossible, since condition \Go{en-eq-853-9}{(9)}, \Go{en-f-FR2-351}{p. 351}, for a triple would fail. So at most one pair in \Go{en-eq-869-4}{(4)} consists of complex conjugate roots. Applying the same reasoning to the other two real roots \(\alpha_{11}\), \(\alpha_{22}\) easily proves our theorem.

\selectlanguage{english}\frenchspacing
\UnitStart{3.2}{PART THREE, CHAPTER 2}{3.2. Bitangents of Plane Curves of the Fourth Degree}
\Source{Braunschweig: Vieweg, 1926, pp.~357--414}
\PaperTitle{Chapter Two.\NL Bitangents of Plane Curves of the Fourth Degree.}
\Head{\SecKey{3.2-s1}\HeadMark{3.2-h870}{§ 1. Number of Bitangents of a Plane Curve of the Fourth Degree}§ 1. Number of Bitangents of a Plane Curve of the Fourth Degree.}
The plane curve of the fourth degree associated with Klein's group had 28 bitangents with 56 distinct points of contact, which we could cut out on the curve in two ways by seven conics in each case. The theory of the bitangents of plane curves of the fourth degree in general is rich in algebraic connections and interesting. We will treat it here as a final example of applications of group theory in analytic geometry.

Suppose an irreducible plane curve of the fourth degree free of double points is given in homogeneous coordinates \(x_1\), \(x_2\), \(x_3\) by
\[\EqKey{en-eq-872-1}F(x_1, x_2, x_3)=0,\tag{1}\]
and write \(F(x)\) for the left-hand side of the equation. Let \(x_1\), \(x_2\), \(x_3\) be the coordinates of a point on the curve. The tangent at this point, in variable coordinates \(\xi_1\), \(\xi_2\), \(\xi_3\), is represented by
\[\EqKey{en-eq-872-2}\xi_1F_1'(x)+\xi_2F_2'(x)+\xi_3F_3'(x)=0\tag{2}\]
where \(F_k'\) is the partial derivative of \(F\) with respect to \(x_k\). Choose any point \((\xi_1, \xi_2, \xi_3)\) on the tangent distinct from the point of contact. The point
\[\EqKey{en-eq-872-3}(x_1+t\xi_1,\quad x_2+t\xi_2,\quad x_3+t\xi_3)\tag{3}\]
with \(t\) a variable parameter, then runs along the tangent in question.

To calculate all intersections of tangent \Go{en-eq-872-2}{(2)} with the curve of the fourth degree, we must substitute the coordinates \Go{en-eq-872-3}{(3)} into the equation of the curve and solve the equation
\[\EqKey{en-eq-873-4}F(x_1+t\xi_1, x_2+t\xi_2, x_3+t\xi_3)=0\tag{4}\]
of degree four in \(t\) for \(t\). Expand the left-hand side of equation \Go{en-eq-873-4}{(4)} by polars using \GoV{I}{en-eq-136-8}{(8)} in \GoV{I}{en-f-FR1-41}{I, 41} and thus at the same time by powers of \(t\). By \Go{en-eq-872-1}{(1)} and \Go{en-eq-872-2}{(2)} the constant term and the term in \(t\) \NFolio{FR2}{358}drop out, in keeping with the fact that two of the four roots \(t\) are equal to 0. The third and fourth roots satisfy the quadratic equation
\[\EqKey{en-eq-873-5}P_2(x|\xi)+P_3(x|\xi)t+P_4(x|\xi)t^2=0\tag{5}\]
where \(P_\nu(x|\xi)\), or in full \(P_\nu(x_1,\penalty300  x_2,\penalty300  x_3|\xi_1,\penalty300  \xi_2,\penalty300  \xi_3)\), is the \(\nu\)th polar of \(F(x)\) with respect to the point \((\xi_1, \xi_2, \xi_3)\). By relation \GoV{I}{en-eq-136-9}{(9)} in \GoV{I}{en-f-FR1-42}{I, 42}, the simplest way to write these polars in full is
\[\begin{aligned} 2P_2&=F_{11}''(\xi)x_1^2+F_{22}''(\xi)x_2^2+\cdots+2F_{23}''(\xi)x_2x_3\FnM{en17}, \\ P_3&=F_1'(\xi)x_1+F_2'(\xi)x_2+F_3'(\xi)x_3, \\ P_4&=F(\xi). \end{aligned}\]\FnT{en17}{Here \(F_{ik}''\) means the second partial derivative of \(F\) with respect to \(x_i\) and \(x_k\).}.

For the tangent under consideration to be a bitangent of the curve of the fourth degree, it is necessary and sufficient that the quadratic equation \Go{en-eq-873-5}{(5)} have coincident roots, or that its discriminant \(\Delta(x_1,\penalty300  x_2,\penalty300  x_3|\xi_1,\penalty300  \xi_2,\penalty300  \xi_3)\) vanish.
\[\EqKey{en-eq-874-6}\Delta(x|\xi)=P_3^2-4P_2P_4=0.\tag{6}\]
This equation is of the second degree in the \(x\) and of the sixth degree in the \(\xi\). \emph{If the point \((x_1, x_2, x_3)\) lies on the curve [equation} \Go{en-eq-872-1}{(1)}] \emph{and if \((\xi_1, \xi_2, \xi_3)\) is a point of the tangent at \((x_1, x_2, x_3)\) distinct from the point of contact [equation} \Go{en-eq-872-2}{(2)}], \emph{then this is the necessary and sufficient condition for \((x_1, x_2, x_3)\) to be the point of contact of a bitangent of the curve of the fourth degree.}

We must turn equation \Go{en-eq-874-6}{(6)} into a condition on the point of contact \((x_1, x_2, x_3)\) of a bitangent that is independent of \(\xi_1\), \(\xi_2\), \(\xi_3\). First we satisfy equation \Go{en-eq-872-2}{(2)} for \(\xi_1\), \(\xi_2\), \(\xi_3\) in the most general way by means of three indeterminate quantities \(b_1\), \(b_2\), \(b_3\), setting
\[\EqKey{en-eq-875-7}\left\{\begin{aligned} \xi_1&=b_2F_3'(x)-b_3F_2'(x), \\ \xi_2&=b_3F_1'(x)-b_1F_3'(x), \\ \xi_3&=b_1F_2'(x)-b_2F_1'(x) \end{aligned}\right.\tag{7}\]
After substituting expressions \Go{en-eq-875-7}{(7)} for the \(\xi\), equation \Go{en-eq-872-2}{(2)} holds identically in the \(x\). The geometric meaning of this solution is evidently that on tangent \Go{en-eq-872-2}{(2)} we choose the point \((\xi_1, \xi_2, \xi_3)\) where it is cut by the line
\[b_1\xi_1+b_2\xi_2+b_3\xi_3=0.\]
Let us write the linear form on the left in the \(x\) in place of the \(\xi\) and denote it briefly by \(B(x)\).
\[B(x)=b_1x_1+b_2x_2+b_3x_3.\]
\NFolio{FR2}{359}The choice of linear form \(B(x)\) is subject to just one restriction. It must not vanish at the coordinates \(x_1\), \(x_2\), \(x_3\) of the point of contact of our tangent,
\[\EqKey{en-eq-875-8}B(x)\neq 0\tag{8}\]
since otherwise the point \((\xi_1, \xi_2, \xi_3)\) on the tangent would be the point of contact, contrary to our assumption.

Substituting expressions \Go{en-eq-875-7}{(7)} for the \(\xi\) into condition \Go{en-eq-874-6}{(6)} for the point of contact of a bitangent puts this condition in the form
\[\Delta\left(x_1, x_2, x_3|b_2F_3'(x)-b_3F_2'(x), \cdots\right)=0.\]
Let us denote the expression on the left, of degree \(20\) in the \(x\) and degree six in the indeterminate quantities \(b\), briefly by \(D(x_1,\penalty300  x_2,\penalty300  x_3|b_1,\penalty300  b_2,\penalty300  b_3)\) or \(D(x|b)\). The condition for \((x_1, x_2, x_3)\) to be the point of contact of a bitangent is then
\[\EqKey{en-eq-876-9}D(x|b)=0\tag{9}\]
together with inequality \Go{en-eq-875-8}{(8)}. This inequality is essential. Indeed, after \(b_1\), \(b_2\), \(b_3\) have been chosen, curve \Go{en-eq-876-9}{(9)} of degree \(20\) always passes through the four intersections of the line \(B(x)=0\) with the curve of the fourth degree. For if \((x_1, x_2, x_3)\) is one of these intersections, the points \((\xi_1, \xi_2, \xi_3)\) and \((x_1, x_2, x_3)\) coincide. At these coordinates \(x_1\), \(x_2\), \(x_3\) all polars \(P_\nu\) are then equal to \(F(x)\) by \GoV{I}{en-xq-42-10}{(10)} in \GoV{I}{en-f-FR1-42}{I, 42}, hence equal to 0, so that equation \Go{en-eq-874-6}{(6)}, and thus equation \Go{en-eq-876-9}{(9)}, holds.

We must now eliminate the extraneous intersections we just found of the curve \(F=0\) with the curve \(D(x|b)=0\) of degree \(20\) by developing equation \Go{en-eq-876-9}{(9)} further algebraically. For our purposes the point \((\xi_1, \xi_2, \xi_3)\) can be replaced by any other point
\[\EqKey{en-eq-877-10}(\lambda x_1+\mu\xi_1, \lambda x_2+\mu\xi_2, \lambda x_3+\mu\xi_3),\quad \mu\neq 0\tag{10}\]
of the tangent distinct from the point of contact \((x_1, x_2, x_3)\). We first determine how equation \Go{en-eq-874-6}{(6)} behaves under this replacement. Expanding the equation
\[F\left(x+t(\lambda x+\mu\xi)\right)=F\left((1+\lambda t)x+\mu t\xi\right)=(1+\lambda t)^4F\left(x+\frac{\mu t}{1+\lambda t}\xi\right)\]
on both sides by polars [equation \GoV{I}{en-eq-136-8}{(8)} in \GoV{I}{en-f-FR1-41}{I, 41}] and using the fact that the zeroth and first polars vanish gives
\[\begin{aligned} & t^2P_2(x|\lambda x+\mu\xi)+t^3P_3(x|\lambda x+\mu\xi)+t^4P_4(x|\lambda x+\mu\xi) \\ & =(1+\lambda t)^2\mu^2t^2P_2(x|\xi)+(1+\lambda t)\mu^3t^3P_3(x|\xi)+\mu^4t^4P_4(x|\xi). \end{aligned}\]
\NFolio{FR2}{360}Collecting the terms on the right in powers of \(t\) and equating coefficients of like powers of \(t\) on the right and left gives
\[\begin{aligned} P_2(x|\lambda x+\mu\xi)&=\mu^2P_2(x|\xi), \\ P_3(x|\lambda x+\mu\xi)&=\mu^3P_3(x|\xi)+2\lambda\mu^2P_2(x|\xi), \\ P_4(x|\lambda x+\mu\xi)&=\mu^4P_4(x|\xi)+\lambda\mu^3P_3(x|\xi)+\lambda^2\mu^2P_2(x|\xi), \end{aligned}\]
which can also be read off from the expanded expressions for the polars, since \(P_0\) and \(P_1\) vanish for the arguments in question. Thus for the arguments \(x\), \(\xi\) at issue here, the expression \(\Delta\) given in \Go{en-eq-874-6}{(6)} obeys the rule
\[\EqKey{en-eq-877-11}\Delta(x|\lambda x+\mu\xi)=\mu^6\Delta(x|\xi).\tag{11}\]

We now determine the parameters \(\lambda\), \(\mu\) so that point \Go{en-eq-877-10}{(10)} is the intersection of tangent \Go{en-eq-872-2}{(2)} with the arbitrary line
\[A(x)=a_1x_1+a_2x_2+a_3x_3=0\]
that we take to avoid the point of contact of this tangent. By analogy with equations \Go{en-eq-875-7}{(7)}, we must set
\[\begin{aligned} \lambda x_1+\mu\xi_1&=a_2F_3'(x)-a_3F_2'(x), \\ \lambda x_2+\mu\xi_2&=a_3F_1'(x)-a_1F_3'(x), \\ \lambda x_3+\mu\xi_3&=a_1F_2'(x)-a_2F_1'(x) \end{aligned}\]
and from \Go{en-eq-877-11}{(11)} we deduce
\[\EqKey{en-eq-878-12}D(x|a)=\mu^6D(x|b).\tag{12}\]
To determine \(\mu\) more explicitly, multiply the three expressions just given for the \((\lambda x+\mu\xi)\) by \(a_1\), \(a_2\), \(a_3\) and add. This gives
\[\EqKey{en-eq-878-13}\lambda A(x)+\mu A(\xi)=0\tag{13}\]
Multiplying the three equations for the \((\lambda x+\mu\xi)\) instead by \(b_1\), \(b_2\), \(b_3\) and adding gives, since \(B(\xi)=0\),
\[\lambda B(x)=\begin{vmatrix} b_1, & b_2, & b_3 \\ a_1, & a_2, & a_3 \\ F_1'(x), & F_2'(x), & F_3'(x) \end{vmatrix}.\]
On the other hand, \Go{en-eq-875-7}{(7)} gives
\[A(\xi)=\begin{vmatrix} a_1, & a_2, & a_3 \\ b_1, & b_2, & b_3 \\ F_1'(x), & F_2'(x), & F_3'(x) \end{vmatrix}\]
and since the two determinants on the right are equal in magnitude and opposite in sign, from \Go{en-eq-878-13}{(13)} we infer
\[\begin{gathered} \mu A(\xi)=-\lambda\mu B(x)=-\lambda A(x), \\ A(x)=\mu B(x). \end{gathered}\]
\NFolio{FR2}{361}Dividing equation \Go{en-eq-878-12}{(12)} by the sixth power of the last equation gives
\[\EqKey{en-eq-878-14}\frac{D(x|a)}{A(x)^6}=\frac{D(x|b)}{B(x)^6}.\tag{14}\]
\emph{For the arguments \(x\) under consideration, the expression \(D(x|a)\) divided by the sixth power of the linear form \(A(x)\) is independent of \(a_1\), \(a_2\), \(a_3\).}

Equation \Go{en-eq-878-14}{(14)} was proved under the assumption that \((x_1, x_2, x_3)\) is an arbitrary point of the given curve of the fourth degree. The curve of degree \(26\) given by
\[B(x)^6D(x|a)-A(x)^6D(x|b)=0\]
therefore contains the curve of the fourth degree as a component, and so, by \GoV{I}{en-f-FR1-43}{I, 43} ff., the form on the left in the last equation has the irreducible form \(F(x)\) as a divisor. Setting
\[\EqKey{en-eq-879-15}B(x)^6D(x|a)-A(x)^6D(x|b)=F(x)\Phi(x|a, b)\tag{15}\]
we thus have in \(\Phi(x|a, b)\) a form of degree \(22\) in the \(x\), of degree six in the \(a\) and likewise in the \(b\).

To see the structure of the form \(\Phi\) more readily, we assume that the lines \(A(x)=0\) and \(B(x)=0\) intersect off the curve \(F(x)=0\) and choose these two lines as the \(X\)- and \(Y\)-axes of a temporary Cartesian coordinate system. Equation \Go{en-eq-879-15}{(15)} is an identity in the \(x\). If we convert it into the new coordinates \(X\), \(Y\), the left-hand side consists entirely of terms divisible by either \(Y^6\) or \(X^6\). The first factor on the right is an expression with a nonzero constant term. Suppose that any terms at all remained in the second factor after we discarded every term containing at least one of the factors \(X^6\), \(Y^6\). When multiplied out by \(F\), the terms of least degree would, because of the nonzero constant term, give terms in the product that survive and are divisible by neither \(X^6\) nor \(Y^6\). But that contradicts the fact that the equation is an identity. Hence we can put the form \(\Phi\) in the shape
\[\Phi(x|a, b)=A(x)^6\Phi_1(x|a, b)-B(x)^6\Phi_2(x|a, b)\]
where \(\Phi_1\) and \(\Phi_2\) are forms of degree \(16\) in the \(x\).

Equation \Go{en-eq-879-15}{(15)} now gives the identity
\[A(x)^6\left(D(x|b)+F(x)\Phi_1(x|a, b)\right)=B(x)^6\left(D(x|a)+F(x)\Phi_2(x|a, b)\right).\]
By the theorems in \GoV{I}{en-f-FR1-43}{I, 43} ff., \(A(x)^6\) divides the form of degree \(20\) multiplied by \(B(x)^6\) on the right. Writing
\[D(x|a)+F(x)\Phi_2(x|a, b)=A(x)^6\Psi(x|a, b)\]
\NFolio{FR2}{362}gives \(\Psi\) as a form of degree \(14\) in the \(x\). We put this equation in the form
\[\EqKey{en-eq-881-16}\frac{D(x|a)}{A(x)^6}=\Psi(x|a, b)-F(x)\frac{\Phi_2(x|a, b)}{A(x)^6}\tag{16}\]
and now substitute particular numbers, say rational numbers \(\alpha_1\), \(\alpha_2\), \(\alpha_3\) and \(\beta_1\), \(\beta_2\), \(\beta_3\), for the previously indeterminate quantities \(a\), \(b\). For these numbers we call the two linear forms \(\mathbf{A}(x)\) and \(\mathbf{B}(x)\)\Fn{Of course, the rational numbers \(\alpha\), \(\beta\) must be chosen so that the lines \(\mathbf{A}(x)=0\) and \(\mathbf{B}(x)=0\) do not intersect on the curve of the fourth degree.}. We write \(X(x)\) for the form \(\Psi(x|\alpha, \beta)\) of degree \(14\), \emph{which depends only on the \(x\) and the coefficients of the form \(F(x)\).}
\[\frac{D(x|\alpha)}{\mathbf{A}(x)^6}=X(x)-F(x)\frac{\Phi_2(x|\alpha, \beta)}{\mathbf{A}(x)^6}.\]
Subtracting the last equation from the preceding one gives
\[\frac{D(x|a)}{A(x)^6}-\frac{D(x|\alpha)}{\mathbf{A}(x)^6}=\Psi(x|a, b)-X(x)-F(x)\left(\frac{\Phi_2(x|a, b)}{A(x)^6}-\frac{\Phi_2(x|\alpha, \beta)}{\mathbf{A}(x)^6}\right).\]
By \Go{en-eq-879-15}{(15)} the difference on the left can be written as
\[\frac{D(x|a)}{A(x)^6}-\frac{D(x|\alpha)}{\mathbf{A}(x)^6}=F(x)\frac{\Phi(x|a, \alpha)}{\left(A(x)\mathbf{A}(x)\right)^6}\]
so it follows that
\[\Psi(x|a, b)-X(x)=F(x)\left(\frac{\Phi_2(x|a, b)}{A(x)^6}-\frac{\Phi_2(x|\alpha, \beta)}{\mathbf{A}(x)^6}+\frac{\Phi(x|a, \alpha)}{\left(A(x)\mathbf{A}(x)\right)^6}\right).\]
Multiplying this equation by the sixth power of the product of the two linear forms \(A(x)\) and \(\mathbf{A}(x)\) gives an identity of the form
\[A(x)^6\mathbf{A}(x)^6\left(\Psi(x|a, b)-X(x)\right)=F(x)\Omega(x)\]
where \(\Omega(x)\) is a form of degree \(22\). Now \(F(x)\) is coprime to \(A(x)\) and \(\mathbf{A}(x)\), so \(\Omega(x)\) is divisible by the sixth power of the product of these linear forms. We find that
\[\Psi(x|a, b)-X(x)=F(x)H(x)\]
where \(H(x)\) is a form of degree ten. We substitute the resulting expression for \(\Psi(x|a, b)\) into equation \Go{en-eq-881-16}{(16)}, and with the abbreviation
\[A(x)^6H(x)-\Phi_2(x|a, b)=G(x)\]
get for the polynomial \(X(x)\) of degree \(14\) the representation
\[\EqKey{en-eq-881-17}X(x)=\frac{D(x|a)-F(x)G(x)}{A(x)^6}\tag{17}\]
where \(G(x)\) is a form of degree \(16\).

\NFolio{FR2}{363}The curve \(D(x|a)=0\) of degree \(20\) cuts out all the points of contact of bitangents on the curve of the fourth degree \(F(x)=0\). But as we saw, it also cuts out extraneous points, namely the intersections of the curve of the fourth degree with the line \(A(x)=0\), which we can take to pass through none of the points of contact of a bitangent. By \Go{en-eq-881-17}{(17)}, the curve \(X(x)=0\) of degree \(14\) also cuts out all the points of contact of the bitangents. The extraneous intersections can no longer occur, for the curve \(X(x)=0\) of degree \(14\) is independent of the choice of line \(A(x)=0\). This proves the theorem: \emph{On the curve of the fourth degree \(F(x)=0\) lie 56 points of contact of bitangents, so the number of bitangents is 28.} The only objection still possible is that our argument so far has established 28 only as an upper bound for the number of bitangents. For it might be that the curve \(F(x)=0\) always passes through multiple points of the curve \(X(x)=0\) of degree \(14\). Klein's curve,
\[x_1^3x_2+x_2^3x_3+x_3^3x_1=0\tag{18}\]
which does indeed have 28 bitangents, shows that this does not always happen.

\Head{\SecKey{3.2-s2}\HeadMark{3.2-h883}{§ 2. Steiner Complexes of Bitangents}§ 2. Steiner Complexes of Bitangents.}
Choose a first bitangent as side \(x_1=0\) of the coordinate triangle. Then factor \(x_1\) out of all the terms of the quartic form \(F\) that contain \(x_1\). We can put \(F\) in the form
\[\EqKey{en-eq-884-1}F=x_1\varphi(x_1, x_2, x_3)-\psi(x_2, x_3)^2\tag{1}\]
where \(\varphi\) is a cubic form in \(x_1\), \(x_2\), \(x_3\) and \(\psi\) is a quadratic form in \(x_2\), \(x_3\). For when \(x_1=0\) the quartic equation \(F=0\) must have two double roots for the ratio \(x_2:x_3\). If we also admit \(x_1\) in the last term, the quartic form can be put in shape \Go{en-eq-884-1}{(1)} in a three-parameter infinity of ways. Indeed, if \(\lambda(x_1, x_2, x_3)\) is a linear form with three arbitrary coefficients, we can also write
\[F=x_1(\varphi+2\lambda\psi+x_1\lambda^2)-(\psi+\lambda x_1)^2\tag{2}\]
where there is again a cubic form in the first parentheses and a quadratic form in the second.

Let any second bitangent be represented by setting the form \(y_1\), linear in the \(x\), equal to zero. We require the conic \(\psi+\lambda x_1=0\) to pass through the two points of contact of this second bitangent. This imposes two linear conditions on the three coefficients of \(\lambda\). We take \(y_1=0\) as the second side of the coordinate triangle and, for the sake \NFolio{FR2}{364}of uniformity, call the third coordinate \(z\). We at once rewrite the resulting quartic form as
\[\EqKey{en-eq-885-3}F=x_1\varphi(x_1, y_1, z)-\psi(x_1, y_1, z)^2.\tag{3}\]

At the coordinates of the two points of contact of the bitangent \(y_1=0\), \(\psi\) and \(F\) vanish, and hence by \Go{en-eq-885-3}{(3)} so does \(\varphi\). Since the tangent at both of these points is given by \(y_1=0\), the partial derivatives of \(F\) with respect to \(x_1\) and \(z\) vanish at both points.
\[\begin{aligned} \frac{\partial F}{\partial x_1}&=\varphi+x_1\frac{\partial\varphi}{\partial x_1}-2\psi\frac{\partial\psi}{\partial x_1}=0, \\ \frac{\partial F}{\partial z}&=x_1\frac{\partial\varphi}{\partial z}-2\psi\frac{\partial\psi}{\partial z}=0. \end{aligned}\]
Since \(\varphi\) and \(\psi\) vanish at both points while \(x_1\) is nonzero\Fn{If the line \(x_1=0\) passed through either of these points, both lines would have a twofold intersection with the curve there. The curve would then have a double point there, and the lines \(x_1=0\), \(y_1=0\) would be two tangents drawn from the double point to the curve. But the curve was assumed free of double points.}, it follows that
\[\frac{\partial\varphi(x_1, y_1, z)}{\partial x_1}=0,\quad \frac{\partial\varphi(x_1, y_1, z)}{\partial z}=0.\]
Therefore the line \(y_1=0\) is also a bitangent of the curve of the third degree \(\varphi=0\), so that this curve splits into the line in question and a conic. Accordingly, we set \(\varphi=y_1\chi\) and, after choosing any two bitangents \(x_1=0\), \(y_1=0\), have the following representation of the quartic form,
\[\EqKey{en-eq-886-4}F=x_1y_1\chi-\psi^2\tag{4}\]
where \(\chi\) and \(\psi\) are quadratic forms.

Our quartic form can still be put in this shape in a one-parameter infinity of ways. If we have obtained a second form
\[F=x_1y_1X-\Psi^2,\tag{5}\]
we have the identity
\[\EqKey{en-eq-887-6}x_1y_1(X-\chi)=(\Psi-\psi)(\Psi+\psi).\tag{6}\]
Suppose \(x_1\) divides one factor on the right of this equation and \(y_1\) the other. Then at the intersection of the two lines \(x_1=0\), \(y_1=0\) both factors \((\Psi\pm\psi)\) vanish, and so does their difference \(2\psi\). By \Go{en-eq-886-4}{(4)} this intersection lies on the curve of the fourth degree and is a double point of that curve. Since we assumed the curve to be free of double points, the supposition cannot hold, and \(x_1y_1\) therefore divides only one of the two factors on the right of \Go{en-eq-887-6}{(6)}. Since the sign of \(\Psi\) \NFolio{FR2}{365}can still be chosen freely, we may suppose that \(x_1y_1\) divides \((\Psi-\psi)\). Because \((\Psi-\psi)\) is of the second degree, we then have the identity
\[\Psi=\psi+\mu x_1y_1\]
where \(\mu\) is a constant. From \Go{en-eq-887-6}{(6)} it follows that
\[X=\chi+2\mu\psi+\mu^2x_1y_1\]
and we do indeed have the one-parameter infinity of representations
\[F=x_1y_1(\chi+2\mu\psi+\mu^2x_1y_1)-(\psi+\mu x_1y_1)^2\tag{7}\]
of our quartic form.

We now determine the constant \(\mu\) so that the quadratic form
\[\EqKey{en-eq-888-8}\chi+2\mu\psi+\mu^2x_1y_1\tag{8}\]
becomes reducible and splits into two linear forms, say \(x_2\) and \(y_2\). The quadratic form \Go{en-eq-888-8}{(8)} splits precisely when its discriminant vanishes. Writing it out explicitly,
\[\left\{\begin{aligned} \chi&=a_{11}x_1^2+a_{22}y_1^2+a_{33}z^2+2a_{12}x_1y_1+2a_{13}x_1z+2a_{23}y_1z, \\ \psi&=b_{11}x_1^2+b_{22}y_1^2+b_{33}z^2+2b_{12}x_1y_1+2b_{13}x_1z+2b_{23}y_1z, \end{aligned}\right.\tag{9}\]
we find that the requirement of a vanishing discriminant gives the equation of the fifth degree in \(\mu\)
\[\EqKey{en-eq-888-10}\begin{vmatrix} a_{11}+2\mu b_{11}, & a_{12}+2\mu b_{12}+\frac{1}{2}\mu^2, & a_{13}+2\mu b_{13} \\[7pt] a_{21}+2\mu b_{21}+\frac{1}{2}\mu^2, & a_{22}+2\mu b_{22}, & a_{23}+2\mu b_{23} \\[7pt] a_{31}+2\mu b_{31}, & a_{32}+2\mu b_{32}, & a_{33}+2\mu b_{33} \end{vmatrix}=0.\tag{10}\]
Substituting any of the five roots \(\mu\) of this equation into form \Go{en-eq-888-8}{(8)} makes it split into two linear factors. We call the factorizations of form \Go{en-eq-888-8}{(8)} corresponding to the five roots \(\mu\) by the names \(x_2y_2\), \(x_3y_3\), \(\cdots\), \(x_6y_6\) and denote the associated quadratic forms \((\psi+\mu x_1y_1)\) by \(\psi_2\), \(\psi_3\), \(\cdots\), \(\psi_6\). This gives the theorem: \emph{After choosing any pair of bitangents \(x_1=0\), \(y_1=0\) of the curve of the fourth degree, the equation of the curve can be put in five ways into the form}
\[\EqKey{en-eq-888-11}x_1y_1x_ky_k-\psi_k^2=0,\quad k=2,3,\cdots,6\tag{11}\]
\emph{where \(x_k\), \(y_k\) are five pairs of linear forms and \(\psi_k\) are five corresponding quadratic forms.}

It is immediately clear from \Go{en-eq-888-11}{(11)} that \(x_k=0\), \(y_k=0\) again represent a pair of bitangents of the curve of the fourth degree, whose four points of contact also lie on the conic \(\psi_k=0\). We can therefore put our result in the following form: \emph{After choosing any pair of bitangents \(x_1=0\), \(y_1=0\) there are five} \NFolio{FR2}{366}\emph{further pairs \(x_k=0\), \(y_k=0\) associated with it, such that the eight points of contact of each of the five quadruples are cut out on the curve of the fourth degree by a conic \(\psi_k=0\)}\Fn{Requiring any two of the twelve bitangents in question to coincide imposes a relation between the coefficients \(a_{ik}\), \(b_{ik}\). We may therefore first suppose the coefficients chosen so that no coincidences occur. From the theory of functions we know that all curves of the fourth degree free of double points form a single continuum. But a coincidence of two bitangents entails the appearance of two double points (cf. the preceding footnote). Thus for curves of the fourth degree free of double points the system considered in the text always consists of twelve distinct bitangents.}. In \Sp{Weber}'s terminology, the system of six pairs of bitangents \(x_k=0\), \(y_k=0\) is called a ``\emph{Steiner complex}'' of bitangents\Fn{\Sp{Steiner} made the first fundamental and far-reaching discoveries on the problem of the bitangents of the curve of the fourth degree in 1852. Cf. his paper ``Eigenschaften der Kurven vierten Grades rücksichtlich ihrer Doppeltangenten,'' Journ. f. Math., vol. 49, p. 265. Independently of Steiner, at the same time \Sp{Hesse} wrote his fundamental paper ``Über die Doppeltangenten der Kurven vierter Ordnung,''\Qm{48} Journ. f. Math., vol. 49, p. 279.}\Qt{48}{``On the bitangents of curves of the fourth order''}. The earlier expression ``Steiner group'' is unsuitable because a ``group'' means something different in algebra.

Let \(x_2=0\), \(y_2=0\) and \(x_3=0\), \(y_3=0\) now represent any two of the five pairs of bitangents \(x_k=0\), \(y_k=0\) that we found associated with the pair \(x_1=0\), \(y_1=0\). From the two forms
\[F=x_1y_1x_2y_2-\psi_2^2,\quad F=x_1y_1x_3y_3-\psi_3^2\]
of the quartic form follow the identities
\[\begin{gathered} x_1y_1x_2y_2-\psi_2^2=x_1y_1x_3y_3-\psi_3^2, \\ x_1y_1(x_2y_2-x_3y_3)=(\psi_2-\psi_3)(\psi_2+\psi_3). \end{gathered}\]
As above, we conclude that \(x_1y_1\) divides \emph{one} of the two factors on the right, since the curve was assumed free of double points. As the sign of \(\psi_3\) may still be changed, we can therefore infer the further identities
\[ax_1y_1=\psi_2-\psi_3,\quad x_2y_2-x_3y_3=a(\psi_2+\psi_3)\tag{12}\]
with \(a\) a constant different from \(0\). For the quadratic form \(\psi_2\) this gives the equation
\[2a\psi_2=a^2x_1y_1+x_2y_2-x_3y_3\]
and for the quartic form \(F\) it gives the representation
\[\EqKey{en-eq-890-13}4a^2F=4a^2x_1y_1x_2y_2-(a^2x_1y_1+x_2y_2-x_3y_3)^2.\tag{13}\]

\NFolio{FR2}{367}We may still rescale the linear forms \(x_1\), \(x_2\), \(x_3\) by constant factors without making them any less suitable for our purpose. In their place we introduce \(x_1'\), \(x_2'\), \(x_3'\) by the equations
\[ax_1=x_1',\quad x_2=ax_2',\quad x_3=ax_3'.\]
If, after transforming \Go{en-eq-890-13}{(13)} to the \(x'\), we drop the superscripts again at once and cancel the factor \(a^2\) from equation \Go{en-eq-890-13}{(13)}, we get four times our quartic form \(F\) in the representation
\[4F=4x_1y_1x_2y_2-(x_1y_1+x_2y_2-x_3y_3)^2\]
or in expanded form
\[\EqKey{en-eq-891-14}\left\{\begin{aligned} 4F=2x_2y_2x_3y_3&+2x_3y_3x_1y_1+2x_1y_1x_2y_2 \\ &-x_1^2y_1^2-x_2^2y_2^2-x_3^2y_3^2 \end{aligned}\right.\tag{14}\]

The symmetry of the right-hand side in the three indices 1, 2, 3 is fundamental. We see that all six pairs of bitangents \(x_k=0\), \(y_k=0\) in the Steiner complex stand on an equal footing. \emph{We are always led back to the same Steiner complex if we start the preceding development from any of the other five pairs \(x_k=0\), \(y_k=0\) instead of from \(x_1=0\), \(y_1=0\).} Since we can make 378 pairs from the 28 bitangents, it follows \emph{that for a curve of the fourth degree free of double points there are 63 Steiner complexes in all. Each pair of tangents belongs to one and only one of these complexes.}

\Head{\SecKey{3.2-s3}\HeadMark{3.2-h893}{§ 3. Triples and Quadruples of Bitangents}§ 3. Triples and Quadruples of Bitangents.}
For brevity we will identify each bitangent given by the equation \(x_k=0\) or \(y_k=0\) simply by giving the left-hand side, \(x_k\) or \(y_k\). The six pairs of bitangents of each Steiner complex can in turn be combined into 15 pairs of pairs.
\[\EqKey{en-eq-894-1}x_i,\ y_i;\quad x_k,\ y_k,\quad i,\ k=1,2,\cdots,6\tag{1}\]
Each of these 15 quadruples of tangents \Go{en-eq-894-1}{(1)} is characterized by the fact that the eight points of contact of its four tangents lie on a conic and form the full intersection of that conic with the curve of the fourth degree. The same quadruple is also given by two other Steiner complexes with the following pairs of pairs of bitangents.
\[\left\{\begin{aligned} &x_i,\ x_k;\quad y_i,\ y_k, \\ &x_i,\ y_k;\quad x_k,\ y_i. \end{aligned}\right.\tag{2}\]
Furthermore, the calculations of \Go{en-3.2-s2}{§ 2} make it clear that \emph{every} quadruple of bitangents whose eight points of contact lie on \NFolio{FR2}{368}a conic occurs in the Steiner complexes, and always in three of them. As there are 63 such complexes, it follows \emph{that there are 315 quadruples of bitangents of the curve of the fourth degree in all with the property that a conic passes through the eight points of contact of the tangents in each quadruple.}

In connection with a study of theta characteristics, \Sp{Frobenius}\Fn{Cf. his paper ``Über die Beziehungen zwischen den 28 Doppeltangenten einer ebenen Kurve vierter Ordnung,''\Qm{49} Journ. f. Math., vol. 99, p. 275.}\Qt{49}{``On the relations between the 28 bitangents of a plane curve of the fourth order''} introduced the following terminology for triples of bitangents. A \emph{triple} of bitangents of the plane curve of the fourth degree is called ``\emph{syzygetic}'' or ``\emph{azygetic}'' according as the six points of contact of its three tangents do or do not lie on a conic. The previous discussion immediately gives the theorem: \emph{Three bitangents that belong to one and the same Steiner complex, two of them forming a pair of that complex, as for example the three tangents \(x_1\), \(y_1\), \(x_2\), always form a syzygetic triple.}

The following theorem can also be shown without much trouble: \emph{Three bitangents belonging to one and the same Steiner complex with no two forming a pair in it, like the tangents \(x_1\), \(x_2\), \(x_3\), always give an azygetic triple.} To prove this, note that the three lines \(x_1\), \(x_2\), \(x_3\) do not pass through a single point, for by \Go{en-eq-891-14}{(14)}, \Go{en-f-FR2-367}{p. 367}, any such point would lie on the curve of the fourth degree and be a multiple point, which is excluded. We can therefore take the three tangents in question as the sides of the coordinate triangle, and write the linear forms \(y_1\), \(y_2\), \(y_3\) in the \(x\) as
\[\EqKey{en-eq-896-3}\left\{\begin{aligned} y_1&=\alpha_{11}x_1+\alpha_{12}x_2+\alpha_{13}x_3, \\ y_2&=\alpha_{21}x_1+\alpha_{22}x_2+\alpha_{23}x_3, \\ y_3&=\alpha_{31}x_1+\alpha_{32}x_2+\alpha_{33}x_3. \end{aligned}\right.\tag{3}\]
From the equation of the curve,
\[\EqKey{en-eq-896-4}\left\{\begin{aligned} 2x_2y_2x_3y_3&+2x_3y_3x_1y_1+2x_1y_1x_2y_2 \\ &-x_1^2y_1^2-x_2^2y_2^2-x_3^2y_3^2=0\FnM{en18} \end{aligned}\right.\tag{4}\]\FnT{en18}{This equation is also often written in the irrational form
\[\sqrt{x_1y_1}+\sqrt{x_2y_2}+\sqrt{x_3y_3}=0.\]
}, we can infer that none of the three coefficients \(\alpha_{11}\), \(\alpha_{22}\), \(\alpha_{33}\) can vanish. If, for instance, \(\alpha_{11}=0\), the tangent \(y_1\) would pass through the intersection of the tangents \(x_2\), \(x_3\), and that point would by \Go{en-eq-896-4}{(4)} belong to the curve, again as a multiple point. Now calculate the coordinates of the points of contact of the \NFolio{FR2}{369}three tangents \(x_1\), \(x_2\), \(x_3\). By \Go{en-eq-896-3}{(3)} and \Go{en-eq-896-4}{(4)} we have three pairs of equations to solve,
\[\EqKey{en-eq-896-5}\left\{\begin{aligned} x_1&=0,&\quad x_2(\alpha_{22}x_2+\alpha_{23}x_3)-x_3(\alpha_{32}x_2+\alpha_{33}x_3)&=0, \\ x_2&=0,&\quad x_3(\alpha_{31}x_1+\alpha_{33}x_3)-x_1(\alpha_{11}x_1+\alpha_{13}x_3)&=0, \\ x_3&=0,&\quad x_1(\alpha_{11}x_1+\alpha_{12}x_2)-x_2(\alpha_{21}x_1+\alpha_{22}x_2)&=0, \end{aligned}\right.\tag{5}\]
each pair giving the points of contact of one tangent. If these six points lie on a conic, let its equation be
\[A_1x_1^2+A_2x_2^2+A_3x_3^2+2A_{23}x_2x_3+2A_{31}x_3x_1+2A_{12}x_1x_2=0.\]
Then it must be possible to replace the three quadratic equations on the right in \Go{en-eq-896-5}{(5)} by the three equations
\[\begin{aligned} A_2x_2^2+A_3x_3^2+2A_{23}x_2x_3&=0, \\ A_1x_1^2+A_3x_3^2+2A_{13}x_1x_3&=0, \\ A_1x_1^2+A_2x_2^2+2A_{12}x_1x_2&=0, \end{aligned}\]
from which, with \(c_1\), \(c_2\), and \(c_3\) denoting three constants, we infer
\[\begin{aligned} A_2&=c_1\alpha_{22},&\quad A_3&=-c_1\alpha_{33}, \\ A_3&=c_2\alpha_{33},&\quad A_1&=-c_2\alpha_{11}, \\ A_1&=c_3\alpha_{11},&\quad A_2&=-c_3\alpha_{22}. \end{aligned}\]
Since \(\alpha_{11}\), \(\alpha_{22}\), \(\alpha_{33}\) do not vanish, it follows that
\[c_1=-c_3,\quad c_3=-c_2,\quad c_2=-c_1\]
so the constants \(c\) vanish, and hence we also have \(A_1=0\), \(A_2=0\), \(A_3=0\). The equation of the conic in question would therefore have to be
\[A_{23}x_2x_3+A_{31}x_3x_1+A_{12}x_1x_2=0.\]
But then the conic would pass through the vertices of the coordinate triangle, whereas, as we know, these vertices are not the points of contact of the tangents. This proves the last theorem.

We also call a \emph{quadruple} of bitangents ``\emph{syzygetic}'' if the eight points of contact of its bitangents lie on a conic. An arbitrary system of bitangents is called ``\emph{azygetic}'' if any three bitangents selected from it form an azygetic triple.

As before, let us denote an arbitrary first Steiner complex by
\[\EqKey{en-eq-898-6}x_1,y_1,\quad x_2,y_2,\quad x_3,y_3,\quad x_4,y_4,\quad x_5,y_5,\quad x_6,y_6.\tag{6}\]
\NFolio{FR2}{370}From the equation of the curve,
\[x_1y_1x_2y_2-\psi_2^2=0,\]
it follows that the complex belonging to the pair of tangents \(x_1\), \(x_2\) must also contain the pair \(y_1\), \(y_2\), and that in the complex of the pair \(x_1\), \(y_2\) the pair \(x_2\), \(y_1\) also occurs. Accordingly, to Steiner complex \Go{en-eq-898-6}{(6)} we add the two complexes
\[\EqKey{en-eq-898-7}x_1,x_2,\quad y_1,y_2,\quad \cdots\tag{7}\]
\[\EqKey{en-eq-898-8}x_1,y_2,\quad x_2,y_1,\quad \cdots.\tag{8}\]
The last two theorems show that complexes \Go{en-eq-898-6}{(6)} and \Go{en-eq-898-7}{(7)} have no bitangents in common apart from \(x_1\), \(y_1\), \(x_2\), \(y_2\). For if, say, the bitangent \(x_3\) also occurred in complex \Go{en-eq-898-7}{(7)}, the first theorem would make \(x_1\), \(x_2\), \(x_3\) a syzygetic triple. Yet by the second theorem the places of \(x_1\), \(x_2\), \(x_3\) in complex \Go{en-eq-898-6}{(6)} make those bitangents an azygetic triple. The same reasoning shows that any two of complexes \Go{en-eq-898-6}{(6)}, \Go{en-eq-898-7}{(7)}, and \Go{en-eq-898-8}{(8)} have no bitangent in common apart from \(x_1\), \(x_2\), \(y_1\), \(y_2\). Since each of these complexes contains eight further bitangents in addition to \(x_1\), \(y_1\), \(x_2\), \(y_2\), it follows that in the three complexes \Go{en-eq-898-6}{(6)}, \Go{en-eq-898-7}{(7)}, and \Go{en-eq-898-8}{(8)} all 28 bitangents occur, with \(x_1\), \(y_1\), \(x_2\), \(y_2\) occurring three times each, and every other bitangent once.

All the bitangents occurring in \Go{en-eq-898-7}{(7)} and \Go{en-eq-898-8}{(8)} except \(x_2\) and \(y_2\) now form azygetic triples with \(x_1\), \(y_1\). As we chose pair \(x_1\), \(y_1\) arbitrarily at the start, it follows \emph{that with any pair \(x_1\), \(y_1\) of bitangents exactly ten further bitangents form syzygetic triples, namely the ten bitangents belonging to the Steiner complex of the pair \(x_1\), \(y_1\).} Thus each syzygetic triple is completed to a syzygetic quadruple by a definite fourth bitangent. The conic through the six points of contact of the triple also cuts out the points of contact of that fourth tangent on the curve of the fourth degree. Each of the 315 syzygetic quadruples thus gives us four syzygetic triples. Since there are 3276 triples of bitangents in all, it follows \emph{that for a curve of the fourth degree free of double points there are 1260 syzygetic and 2016 azygetic triples of bitangents.}

\Head{\SecKey{3.2-s4}\HeadMark{3.2-h900}{§ 4. Pairs and Triples of Steiner Complexes}§ 4. Pairs and Triples of Steiner Complexes.}
Let any of the 63 Steiner complexes, which we denote symbolically by \(K_1\), consist of the following six pairs of tangents.
\[x_1,y_1,\quad x_2,y_2,\quad x_3,y_3,\quad x_4,y_4,\quad x_5,y_5,\quad x_6,y_6.\tag{\(K_1\)}\]
\NFolio{FR2}{371}From \(K_1\) we construct, as in \Go{en-3.2-s3}{§ 3}, the two further complexes
\[x_1,x_2,\quad y_1,y_2,\quad \cdots\tag{\(K_2\)}\]
\[x_1,y_2,\quad x_2,y_1,\quad \cdots\tag{\(K_3\)}\]
which together with \(K_1\), as we know, already exhaust the 28 bitangents. In this procedure we singled out the following pair of pairs of tangents.
\[x_1,y_1,\quad x_2,y_2\]
But we can select 15 pairs of pairs of tangents
\[x_i,y_i,\quad x_k,y_k\]
from complex \(K_1\) in all, and form for each such pair a pair of complexes
\[x_i,x_k,\quad y_i,y_k,\quad \cdots\tag{\(K_2'\)}\]
\[x_i,y_k,\quad x_k,y_i,\quad \cdots\tag{\(K_3'\)}\]
all distinct from one another and from \(K_1\). This accounts for 31 of the 63 complexes.

To obtain the other complexes, let \(z_1\) run through the 16 bitangents in \(K_2\) and \(K_3\) that do not occur in \(K_1\). The 32 complexes
\[x_1,z_1,\quad \cdots\tag{\(K_4\)}\]
\[y_1,z_1,\quad \cdots\tag{\(K_5\)}\]
are then distinct from one another and from the 31 already constructed, so that in \(K_1\), \(K_2'\), \(K_3'\), \(K_4\), and \(K_5\) we have all 63 complexes.

We now look more closely at how the bitangents are distributed between complexes \(K_4\) and \(K_5\). Pick any of the 16 bitangents \(z_1\). Without loss of generality we may assume that it belongs to complex \(K_2\)\Fn{If \(z_1\) belongs to \(K_3\), we need only interchange the labels \(x_1\) and \(y_1\) to arrive at the assumption made in the text.} and occurs there in the pair \(z_1\), \(z_2\). Complexes \(K_4\) and \(K_5\) can then be written in a little more detail as
\[x_1,z_1,\quad x_2,z_2,\quad \cdots\tag{\(K_4\)}\]
\[y_1,z_1,\quad y_2,z_2,\quad \cdots.\tag{\(K_5\)}\]

Now set the three complexes
\[x_1,z_1,\quad x_2,z_2,\quad \cdots\tag{\(K_4\)}\]
\[x_1,x_2,\quad z_1,z_2,\quad \cdots\tag{\(K_2\)}\]
\[x_1,z_2,\quad x_2,z_1,\quad \cdots\tag{\(K_6\)}\]
alongside one another. Like the complexes \(K_1\), \(K_2\), \(K_3\), they contain all 28 bitangents. Thus the two tangents \(x_3\), \(y_3\) also occur here, \NFolio{FR2}{372}though of course they occur as a pair only in \(K_1\). As we already know, neither \(x_3\) nor \(y_3\) can occur in \(K_2\). Nor can these bitangents both be in \(K_4\) or both in \(K_6\), for then the triple \(x_1\), \(x_3\), \(y_3\) would be azygetic, yet \(K_1\) shows that it is syzygetic. Since we can still interchange the labels \(x_3\) and \(y_3\), we lose no generality by assuming that bitangent \(x_3\) is in \(K_4\) and \(y_3\) in \(K_6\). In particular, let \(x_3\) belong to the pair \(x_3\), \(z_3\) in \(K_4\). The second bitangent \(z_3\) of this pair cannot belong to \(K_1\), for then \(K_4\) would be among the complexes \(K_2'\), \(K_3'\) by virtue of its pair \(x_3\), \(z_3\). So \(z_3\) is in \(K_2\) or \(K_3\). But if \(z_3\) occurred in \(K_2\), \(z_1\), \(z_2\), \(z_3\) would be a syzygetic triple, which the complex
\[x_1,z_1,\quad x_2,z_2,\quad x_3,z_3,\quad \cdots\tag{\(K_4\)}\]
rules out. So \(z_3\) belongs to complex \(K_3\).

Now consider the two complexes
\[x_2,z_2,\quad x_3,z_3,\quad \cdots\tag{\(K_4\)}\]
\[x_2,x_3,\quad z_2,z_3,\quad \cdots.\tag{\(K_7\)}\]
Since \(x_2\), \(x_3\), \(y_2\), \(y_3\) form a syzygetic quadruple, \(K_7\) also contains the pair \(y_2\), \(y_3\). Thus the bitangents \(y_2\), \(y_3\), \(z_2\), \(z_3\) also form a syzygetic quadruple. The pairs \(y_2\), \(z_2\) and \(y_3\), \(z_3\) therefore belong to the same complex. In more detail we thus have
\[x_1,z_1,\quad x_2,z_2,\quad x_3,z_3,\quad \cdots\tag{\(K_4\)}\]
\[y_1,z_1,\quad y_2,z_2,\quad y_3,z_3,\quad \cdots.\tag{\(K_5\)}\]

We can apply the same reasoning just used for the pair \(x_3\), \(y_3\) to each of the last three pairs of complex \(K_1\), with the same result. We therefore find that the final form of complexes \(K_4\) and \(K_5\) is
\[x_1,z_1,\quad x_2,z_2,\quad x_3,z_3,\quad x_4,z_4,\quad x_5,z_5,\quad x_6,z_6\tag{\(K_4\)}\]
\[y_1,z_1,\quad y_2,z_2,\quad y_3,z_3,\quad y_4,z_4,\quad y_5,z_5,\quad y_6,z_6.\tag{\(K_5\)}\]
The six bitangents \(z_1\), \(z_2\), \(\cdots\), \(z_6\) form an azygetic system. Since complex \(K_2\) contains the pair \(z_1\), \(z_2\), the other four bitangents \(z_3\), \(z_4\), \(z_5\), \(z_6\) must belong to complex \(K_3\), with no two of them paired in \(K_3\).

Recall now that \(K_1\) was an arbitrary choice of complex, and that the other 62 complexes consist of the 30 complexes \(K_2'\), \(K_3'\) and the 32 complexes \(K_4\), \(K_5\). This gives the important theorem: \emph{Any two Steiner complexes have in common either a syzygetic quadruple of bitangents or an azygetic system of six bitangents.} In the first case, as with the pair \(K_1\), \(K_2'\) or \(K_1\), \(K_3'\), we speak of a ``\emph{syzygetic pair of complexes}.'' To each such pair there corresponds \NFolio{FR2}{373}a definite third complex containing the same syzygetic quadruple. Three such complexes, like \(K_1\), \(K_2'\), \(K_3'\), form a ``\emph{syzygetic triple of complexes}.'' Two Steiner complexes that share an azygetic system of six bitangents are said to form an ``\emph{azygetic pair of complexes}.'' To each such pair there corresponds a third complex that in turn forms an azygetic pair with either member of the pair. We then speak of an ``\emph{azygetic triple of complexes},'' as formed, for example, by the three complexes \(K_1\), \(K_4\), \(K_5\). All 28 bitangents occur in a syzygetic triple of complexes, and only 18 in an azygetic one.

\Head{\SecKey{3.2-s5}\HeadMark{3.2-h908}{§ 5. Aronhold Sevens}§ 5. Aronhold Sevens.}
The existence of Steiner complexes makes it clear that there are azygetic systems of six bitangents. \Sp{Aronhold} drew attention to some important \emph{azygetic systems of seven bitangents}, which are called ``\emph{Aronhold sevens}'' after him\Fn{Cf. Aronhold's paper ``Über den gegenseitigen Zusammenhang der 28 Doppeltangenten einer allgemeinen Kurve vierten Grades,''\Qm{50} Berliner Monatsberichte of 1864, p. 499.}\Qt{50}{``On the mutual connection of the 28 bitangents of a general curve of the fourth degree''}. The existence of such sevens follows readily from the arguments of \Go{en-3.2-s4}{§ 4}. Let
\[\EqKey{en-eq-909-1}\left\{\begin{aligned} &x_1,y_1,\quad x_2,y_2,\quad x_3,y_3,\quad x_4,y_4,\quad x_5,y_5,\quad x_6,y_6, \\ &x_1,z_1,\quad x_2,z_2,\quad x_3,z_3,\quad x_4,z_4,\quad x_5,z_5,\quad x_6,z_6 \end{aligned}\right.\tag{1}\]
be an arbitrary azygetic pair of complexes. \emph{Then, for example,}
\[\EqKey{en-eq-909-2}x_1,\quad x_2,\quad x_3,\quad x_4,\quad x_5,\quad y_6,\quad z_6\tag{2}\]
\emph{is an Aronhold seven.} Indeed, the triples from \Go{en-eq-909-2}{(2)} containing neither of the bitangents \(y_6\), \(z_6\), or only one of them, are all azygetic by \Go{en-eq-909-1}{(1)}. The complex belonging to the pair \(y_6\), \(z_6\), which completes the pair of complexes \Go{en-eq-909-1}{(1)} to an azygetic triple (called \(K_5\) in \Go{en-3.2-s4}{§ 4}), contains none of the bitangents \(x\), so the five triples \(x_k\), \(y_6\), \(z_6\) are azygetic as well.

The following theorem now holds: \emph{Any six bitangents of an Aronhold seven occur in one and only one Steiner complex.} Given any seven
\[\EqKey{en-eq-910-3}x_1,\quad x_2,\quad x_3,\quad x_4,\quad x_5,\quad x_6,\quad x_7\tag{3}\]
we must first prove that the six tangents
\[\EqKey{en-eq-910-4}x_1,\quad x_2,\quad x_3,\quad x_4,\quad x_5,\quad x_6\tag{4}\]
cannot occur in two different Steiner complexes. If there were two such complexes, we would write them as \NFolio{FR2}{374}in \Go{en-eq-909-1}{(1)}. The pair of complexes is then azygetic. We now also bring in the complex
\[\EqKey{en-eq-910-5}y_1,z_1,\quad y_2,z_2,\quad y_3,z_3,\quad y_4,z_4,\quad y_5,z_5,\quad y_6,z_6\tag{5}\]
that completes pair \Go{en-eq-909-1}{(1)} to the azygetic triple of complexes and construct from complex \Go{en-eq-910-5}{(5)} the syzygetic triple of complexes
\[\EqKey{en-eq-910-6}\left\{\begin{aligned} &y_1,z_1,\quad y_2,z_2,\quad y_3,z_3,\quad \cdots, \\ &y_1,y_2,\quad z_1,z_2,\quad x_1,x_2,\quad \cdots, \\ &y_1,z_2,\quad y_2,z_1,\quad \cdots,\quad \cdots. \end{aligned}\right.\tag{6}\]
In this triple the five bitangents \(x_3\), \(x_4\), \(x_5\), \(x_6\), \(x_7\) would all have to occur, clearly in the last complex \Go{en-eq-910-6}{(6)} alone. For if one of these \(x_k\) occurred in the second complex, the triple \(x_1\), \(x_2\), \(x_k\) would be syzygetic. But in the last complex \Go{en-eq-910-6}{(6)} only four pairs of tangents are still unnamed. If the five tangents \(x_3\), \(x_4\), \(\cdots\), \(x_7\) are to fit there, at least two of them, \(x_i\), \(x_k\), must be paired. Then we immediately find syzygetic triples \(x_i\), \(x_k\), \(x_l\), contradicting the fact that system \Go{en-eq-910-3}{(3)} is azygetic. Thus system \Go{en-eq-910-4}{(4)} can occur in at most \emph{one} complex. Since the labels of the seven tangents \Go{en-eq-910-3}{(3)} can still be interchanged arbitrarily, it is clear that no system of six bitangents taken from \Go{en-eq-910-3}{(3)} can occur in more than one complex.

To see whether system \Go{en-eq-910-4}{(4)}, arbitrarily taken from \Go{en-eq-910-3}{(3)}, really does always occur in a Steiner complex, we take any two bitangents from \Go{en-eq-910-4}{(4)}, say \(x_1\) and \(x_2\), and form the complex belonging to this pair.
\[x_1,x_2,\quad y_1,y_2,\quad \cdots.\]
Let \(y_1\), \(y_2\) be one of the five other pairs of this complex. We then form the syzygetic triple of complexes
\[x_1,x_2,\quad y_1,y_2,\quad \cdots\tag{\(K_1\)}\]
\[x_1,y_1,\quad x_2,y_2,\quad \cdots\tag{\(K_2\)}\]
\[x_1,y_2,\quad x_2,y_1,\quad \cdots\tag{\(K_3\)}\]
which can be done in five ways, since we have, as mentioned, five pairs of tangents to choose from for \(y_1\), \(y_2\). The five remaining tangents \(x_3\), \(x_4\), \(x_5\), \(x_6\), \(x_7\) certainly occur in the triple \(K_1\), \(K_2\), \(K_3\). None of these tangents can occur in \(K_1\), as otherwise we would have a syzygetic triple \(x_1\), \(x_2\), \(x_k\). For the same reason none of them can occur paired with another in \(K_2\) or \(K_3\). Thus \(x_3\), \(x_4\), \(x_5\), \(x_6\), \(x_7\) must be distributed without pairing between complexes \(K_2\), \(K_3\) either as three and two or as four and one. We examine the first possibility and, since we may still interchange the labels \(y_1\), \(y_2\) and thus \(K_2\), \(K_3\) if necessary, write
\[x_1,y_1,\quad x_2,y_2,\quad x_3,y_3,\quad x_4,y_4,\quad x_5,y_5,\quad \cdots\tag{\(K_2\)}\]
\[x_1,y_2,\quad x_2,y_1,\quad x_6,y_6,\quad x_7,y_7,\quad \cdots,\quad \cdots\tag{\(K_3\)}\]
\NFolio{FR2}{375}with three of the tangents \(x_3\), \(x_4\), \(x_5\), \(x_6\), \(x_7\) in \(K_2\) and two in \(K_3\)\Fn{It makes no difference to the next argument whether \(x_6\) and \(x_7\) or two others of the five tangents \(x_3\), \(x_4\), \(\cdots\), \(x_7\) occur in \(K_3\).}. Now add the complex
\[x_6,x_7,\quad y_6,y_7,\quad \cdots.\tag{\(K_4\)}\]
The two complexes \(K_4\) and \(K_2\) cannot form an azygetic pair, for neither of the bitangents \(x_1\) and \(y_1\) can occur in \(K_4\), since the triples \(x_1\), \(x_6\), \(x_7\) and \(y_1\), \(y_6\), \(y_7\) are azygetic by \Go{en-eq-910-3}{(3)} and \(K_3\). Thus \(K_2\) and \(K_4\) form a syzygetic pair of complexes and therefore share a syzygetic quadruple of tangents. But however we pick two pairs of tangents from \(K_2\), the resulting pair of pairs always contains at least one tangent \(x_k\) from \(x_1\), \(x_2\), \(x_3\), \(x_4\), \(x_5\). This tangent \(x_k\) then also occurs in \(K_4\), so that \(x_k\), \(x_6\), \(x_7\) would be a syzygetic triple, contrary to seven \Go{en-eq-910-3}{(3)}. Accordingly, the five tangents \(x_3\), \(\cdots\), \(x_7\) are distributed between \(K_2\) and \(K_3\) with four in one complex and one in the other. We may assume (since \(y_1\) and \(y_2\) can be interchanged) that there are four in \(K_2\) and one in \(K_3\). Let \(x_n\) be in \(K_3\), while the other four tangents \(x_i\), \(x_k\), \(x_l\), \(x_m\) are contained in \(K_2\).
\[x_1,y_1,\quad x_2,y_2,\quad x_i,y_i,\quad x_k,y_k,\quad x_l,y_l,\quad x_m,y_m\tag{\(K_2\)}\]
\[x_1,y_2,\quad x_2,y_1,\quad x_n,y_n,\quad \cdots,\quad \cdots,\quad \cdots.\tag{\(K_3\)}\]

Recall now that we can form five such pairs of complexes in all. No two pairs of complexes can have the same tangent \(x_n\) in \(K_3\). Otherwise there would have to be \emph{two} complexes with the system \(x_1\), \(x_2\), \(x_i\), \(x_k\), \(x_l\), \(x_m\), and we already know this is impossible. Thus \(x_7\) occurs in \(K_3\) once, and in
\[x_1,y_1,\quad x_2,y_2,\quad x_3,y_3,\quad x_4,y_4,\quad x_5,y_5,\quad x_6,y_6\tag{\(K_2\)}\]
we have the Steiner complex whose existence remained to be shown.

\Head{\SecKey{3.2-s6}\HeadMark{3.2-h913}{§ 6. New Notation for the Bitangents and Its Consequences}§ 6. New Notation for the Bitangents and Its Consequences.}
Following \Sp{Hesse} (cf. the note on \Go{en-f-FR2-366}{p. 366}), \Sp{Cayley}\Fn{Cf. his paper ``Note sur l'algorithme des tangentes double d'une courbe du quatrième ordre,''\Qm{51} Journ. f. Math., vol. 68, p. 176.}\Qt{51}{``Note on the algorithm of the bitangents of a curve of the fourth order''} introduced a new notation for the bitangents that led to a very useful way to represent systems of bitangents by pictorial symbols\Fn{Cf. \Sp{Salmon}, ``Treatise on the higher plane curves,'' or the German adaptation by \Sp{Fiedler}, ``Analytische Geometrie der höheren ebenen Kurven,'' p. 285, Leipzig 1873.}. We start by choosing any Aronhold seven
\[\EqKey{en-eq-914-1}x_1,\quad x_2,\quad x_3,\quad x_4,\quad x_5,\quad x_6,\quad x_7\tag{1}\]
\NFolio{FR2}{376}whose tangents we can denote still more briefly by the seven digits 1, 2, 3, 4, 5, 6, 7. First set bitangent 1 aside and introduce the complex of the other six tangents \Go{en-eq-914-1}{(1)}, which is uniquely determined by \Go{en-3.2-s5}{§ 5}:
\[\EqKey{en-eq-914-2}x_2,y_2,\quad x_3,y_3,\quad x_4,y_4,\quad x_5,y_5,\quad x_6,y_6,\quad x_7,y_7.\tag{2}\]
The tangent \(y_2\) is uniquely determined by the tangent \(x_1\) we set aside, as the tangent paired with \(x_2\) in this complex. The symbol \([1,2]\) therefore characterizes it uniquely. Clearly we can likewise denote the bitangents \(y_\nu\) in \Go{en-eq-914-2}{(2)} by \([1,\nu]\). If we set aside the tangent \(x_\mu\) from the seven \Go{en-eq-914-1}{(1)}, we can similarly define six bitangents \([\mu,\nu]\) with the six digits \(\nu\) distinct from \(\mu\).

Since we are still free to interchange the seven tangents of system \Go{en-eq-914-1}{(1)} at will, all the tangents \([\mu,\nu]\) are on an equal footing. This equality extends to systems of tangents \([\mu,\nu]\), \([\mu',\nu']\), \(\cdots\) as well. A theorem in which no tangent or system of tangents is singled out immediately carries over from the system \([\mu,\nu]\), \([\mu',\nu']\), \(\cdots\) to any system that arises from it by applying any permutation to the digits 1, 2, \(\cdots\), 7. So if, for example, we can show that the two tangents \([1,2]\) and \([2,1]\) are identical, it follows at once \emph{that for every combination \(\mu\), \(\nu\) the two tangents \([\mu,\nu]\) and \([\nu,\mu]\) are identical.} To show that \([1,2]\) and \([2,1]\) are identical, form the complex belonging to the system \(x_1\), \(x_3\), \(x_4\), \(x_5\), \(x_6\), \(x_7\). It has more than four tangents in common with complex \Go{en-eq-914-2}{(2)} and so forms an azygetic pair with it. This complex necessarily has the form
\[\EqKey{en-eq-915-3}x_1,y_2,\quad x_3,z_3,\quad x_4,z_4,\quad x_5,z_5,\quad x_6,z_6,\quad x_7,z_7\tag{3}\]
for besides the pairs containing \(x_3\), \(x_4\), \(\cdots\), \(x_7\), it contains a pair with \(x_1\) and one of the tangents of the first pair \(x_2\), \(y_2\) in \Go{en-eq-914-2}{(2)}, and that tangent must be \(y_2\) since \(x_2\) cannot occur in complex \Go{en-eq-915-3}{(3)}. Thus \(y_2\) can also be represented as the tangent \([2,1]\), proving our assertion.

The six tangents \([1,2]\), \([1,3]\), \([1,4]\), \(\cdots\), \([1,7]\) are distinct as members of complex \Go{en-eq-914-2}{(2)}. Thus any six tangents \([\mu,\nu]\) with the same digit \(\mu\) are distinct, and the same holds, by the rule \([\mu,\nu]=[\nu,\mu]\), for any six tangents with the same digit \(\nu\). As we know, the two complexes \Go{en-eq-914-2}{(2)}, \Go{en-eq-915-3}{(3)} contain 18 distinct bitangents. In particular, for example, the bitangent \(z_3=[2,3]\) is distinct from \(y_4=[1,4]\). From this we see at once that \emph{any two bitangents \([\mu,\nu]\) and \([\mu',\nu']\) with no} \NFolio{FR2}{377}\emph{digit in common are always distinct.} The 21 pairs that can be chosen from the seven digits 1, 2, \(\cdots\), 7 thus give 21 distinct bitangents. Together with the bitangents 1, 2, \(\cdots\), 7, which are clearly distinct from these, they exhaust all 28 bitangents.

As a first consequence we can now prove \emph{that there is no azygetic system of eight bitangents, and hence none of more than eight bitangents either.} For the proof, append to the arbitrarily chosen azygetic system of bitangents \Go{en-eq-914-1}{(1)} one of the 21 tangents \([\mu,\nu]\) distinct from them. Since these tangents are on an equal footing, we may choose, for example, \(y_2=[1,2]\). By \Go{en-eq-915-3}{(3)}, \(x_1\), \(y_2\), \(x_3\) then form a syzygetic triple, which proves the theorem.

Incidentally, we can make the notation still more uniform by bringing the digit 8 into use and henceforth denoting the bitangents 1, 2, \(\cdots\), 7 by \([1,8]\), \([2,8]\), \(\cdots\), \([7,8]\) or, extending the rule \([\mu,\nu]=[\nu,\mu]\), by \([8,1]\), \([8,2]\), \(\cdots\), \([8,7]\). The 28 bitangents then correspond to the 28 pairs of the eight digits 1, 2, \(\cdots\), 8. We must remember, though, that the digit 8 has a special position in the definition of our notation. The rule we have used repeatedly, that the tangents \([\mu,\nu]\) are on an equal footing, cannot therefore be applied without restriction to systems in which the digit 8 figures.

The new notation for the bitangents becomes particularly valuable if we develop it further into a pictorial representation of the bitangents and their systems. We represent each bitangent \([\mu,\nu]\) by a stroke \(|\) and think of its two ends as labeled with the digits \(\mu\) and \(\nu\). A pair of bitangents \([\mu,\nu]\), \([\mu',\nu']\) is represented by the sign \(||\) if the four digits \(\mu\), \(\nu\), \(\mu'\), \(\nu'\) are distinct, and by the symbol \(\DtVee\) if \([\mu,\nu]\) and \([\mu',\nu']\) have a digit in common. So for triples of bitangents we can distinguish at once the five possibilities represented by the symbols
\[\EqKey{en-eq-919-4}|||,\quad \DtVee|,\quad \DtStarThree,\quad \DtCap,\quad \DtTri.\tag{4}\]

Before proceeding, let us see at once how the syzygetic and azygetic triples may be represented by the signs \Go{en-eq-919-4}{(4)}. To do so, we complete the two Steiner complexes \Go{en-eq-914-2}{(2)} and \Go{en-eq-915-3}{(3)} to the azygetic triple of complexes
\[\EqKey{en-eq-920-5}\left\{\begin{aligned} &x_2,y_2,\quad x_3,y_3,\quad x_4,y_4,\quad x_5,y_5,\quad x_6,y_6,\quad x_7,y_7, \\ &x_1,y_2,\quad x_3,z_3,\quad x_4,z_4,\quad x_5,z_5,\quad x_6,z_6,\quad x_7,z_7, \\ &x_1,x_2,\quad y_3,z_3,\quad y_4,z_4,\quad y_5,z_5,\quad y_6,z_6,\quad y_7,z_7. \end{aligned}\right.\tag{5}\]
\NFolio{FR2}{378}We now examine the signs \Go{en-eq-919-4}{(4)} one at a time, beginning with \(\DtStarThree\). Because the digit 8 has a special position, we must distinguish three kinds of triples, according as the digit 8 occurs in none, one, or all three of the bitangents. We can use the following three triples to represent these three kinds:
\[\EqKey{en-eq-920-6}\left\{\begin{aligned}{} [1,5],\quad [1,6],\quad [1,7]&=y_5,\ y_6,\ y_7, \\{} [1,6],\quad [1,7],\quad [1,8]&=y_6,\ y_7,\ x_1, \\{} [1,8],\quad [2,8],\quad [3,8]&=x_1,\ x_2,\ x_3. \end{aligned}\right.\tag{6}\]
By the third theorem of \Go{en-3.2-s3}{§ 3}, the first two triples are azygetic on account of the third complex \Go{en-eq-920-5}{(5)}. The third triple \Go{en-eq-920-6}{(6)} is azygetic since it is part of the seven \Go{en-eq-914-1}{(1)}. For the sign \(\DtVee|\) we must distinguish four kinds of triples, which can be represented by
\[\left\{\begin{aligned}{} [3,8],\quad [4,8],\quad [1,2]&=x_3,\ x_4,\ y_2, \\{} [4,8],\quad [1,4],\quad [2,3]&=x_4,\ y_4,\ z_3, \\{} [1,2],\quad [1,3],\quad [4,8]&=y_2,\ y_3,\ x_4, \\{} [1,4],\quad [1,5],\quad [2,3]&=y_4,\ y_5,\ z_3. \end{aligned}\right.\tag{7}\]
From the complexes \Go{en-eq-920-5}{(5)} we see at once that the first, third, and fourth triples are azygetic. The second triple is likewise azygetic, since the pair \(x_4\), \(y_4\) occurs in the first complex \Go{en-eq-920-5}{(5)}, and the bitangent \(z_3\) does not. For the symbol \(\DtTri\) we have two kinds of triples, represented by
\[\left\{\begin{aligned}{} [1,8],\quad [2,8],\quad [1,2]&=x_1,\ x_2,\ y_2, \\{} [1,2],\quad [1,3],\quad [2,3]&=y_2,\ y_3,\ z_3. \end{aligned}\right.\tag{8}\]
Both are azygetic, since the pairs \(x_1\), \(x_2\) and \(y_3\), \(z_3\) belong to the third complex \Go{en-eq-920-5}{(5)}, while the bitangent \(y_2\) does not. For the symbol \(|||\) we likewise have two kinds of triples, represented by
\[\EqKey{en-eq-920-9}\left\{\begin{aligned}{} [1,3],\quad [2,4],\quad [5,8]&=y_3,\ z_4,\ x_5, \\{} [1,3],\quad [2,4],\quad [5,6]&=y_3,\ z_4,\ [5,6]. \end{aligned}\right.\tag{9}\]
To decide the nature of these triples, we form the syzygetic triple of complexes
\[\EqKey{en-eq-920-10}\left\{\begin{aligned} &y_3,z_4,\quad y_4,z_3,\quad \cdots,\quad \cdots, \\ &y_3,y_4,\quad z_3,z_4,\quad x_3,x_4,\quad \cdots, \\ &y_3,z_3,\quad y_4,z_4,\quad \cdots,\quad \cdots, \end{aligned}\right.\tag{10}\]
in which all bitangents occur, including \([5,8]\) and \([5,6]\). Yet they can occur in neither the second nor the third complex \Go{en-eq-920-10}{(10)}, since the two triples
\[\begin{aligned} y_3,\ y_4,\ [5,8]&=[1,3],\quad [1,4],\quad [5,8], \\ y_3,\ z_3,\ [5,8]&=[1,3],\quad [2,3],\quad [5,8], \end{aligned}\]
\NFolio{FR2}{379}and likewise the two triples
\[\begin{aligned} y_3,\ y_4,\ [5,6]&=[1,3],\quad [1,4],\quad [5,6], \\ y_3,\ z_3,\ [5,6]&=[1,3],\quad [2,3],\quad [5,6] \end{aligned}\]
all have the sign \(\DtVee|\) and are therefore azygetic. So both tangents \([5,6]\) and \([5,8]\) are contained in the first complex \Go{en-eq-920-10}{(10)}, and both triples \Go{en-eq-920-9}{(9)} are syzygetic. For the remaining sign \(\DtCap\) we again have three kinds of triples, which can be represented by
\[\EqKey{en-eq-920-11}\left\{\begin{aligned}{} [1,2],\quad [2,3],\quad [3,4]&=y_2,\ z_3,\ [3,4], \\{} [1,2],\quad [2,3],\quad [3,8]&=y_2,\ z_3,\ x_3, \\{} [1,8],\quad [2,8],\quad [2,3]&=x_1,\ x_2,\ z_3. \end{aligned}\right.\tag{11}\]
We can see from \Go{en-eq-920-5}{(5)} at once that the last two triples are syzygetic. For the first triple of tangents \Go{en-eq-920-11}{(11)}, form the syzygetic triple of complexes
\[\EqKey{en-eq-920-12}\left\{\begin{aligned} &y_2,z_3,\quad x_1,x_3,\quad \cdots, \\ &y_2,x_1,\quad z_3,x_3,\quad \cdots, \\ &y_2,x_3,\quad z_3,x_1,\quad \cdots. \end{aligned}\right.\tag{12}\]
The last two complexes cannot contain the bitangent \([3,4]\), since both triples
\[\begin{aligned} y_2,\quad x_1,\quad [3,4]&=[1,2],\quad [1,8],\quad [3,4], \\ y_2,\quad x_3,\quad [3,4]&=[1,2],\quad [3,8],\quad [3,4] \end{aligned}\]
have the sign \(\DtVee|\) and are therefore azygetic. So the tangent \([3,4]\) is contained in the first complex \Go{en-eq-920-12}{(12)}, and the first triple \Go{en-eq-920-11}{(11)} is syzygetic as well. Putting the results together gives the following theorem: \emph{All triples of bitangents with the symbols}
\[|||,\quad \DtCap\]
\emph{are syzygetic and all triples with the signs}
\[\DtVee|,\quad \DtStarThree,\quad \DtTri\]
\emph{are azygetic.} Remarkably, in this result there is no longer any trace of the special position that the digit 8 occupied in the argument so far.

A further theorem follows immediately: \emph{All quadruples of bitangents with the two signs}
\[||||,\quad \DtSquare\]
\emph{are syzygetic, while all quadruples with the signs}
\[\DtStarFour,\quad \DtTri|,\quad \DtStarThree|,\quad \DtVee\DtVee\]
\emph{are azygetic.} For whichever stroke we remove, the sign that remains is always that of a syzygetic or an azygetic triple, respectively. \NFolio{FR2}{380}All other quadruples are neither syzygetic nor azygetic. Each such quadruple contains at least one syzygetic triple and at least one azygetic triple. An example is the quadruple
\[[1,2],\quad [2,3],\quad [3,1],\quad [1,4]\]
which has the sign \(\DtTriRay\)\Fn{As already established on \Go{en-f-FR2-368}{p. 368}, there are 315 syzygetic quadruples. We remark in passing that there are 5,040 azygetic quadruples, leaving 15,120 quadruples of the remaining kind. Cf. the work by \Sp{Salmon-Fiedler} mentioned on \Go{en-f-FR2-375}{p. 375}, \Go{en-f-FR2-285}{p. 285}.}.

Finally, let us consider the symbols for the Aronhold sevens. Such a figure consists of seven strokes joined in such a way as to have at most eight distinct endpoints, since we have only eight digits available. There must be no way to remove four strokes from the figure and produce either of the two figures \(|||\), \(\DtCap\), since there is no syzygetic triple of bitangents in the seven. Thus the figure can consist only of one or two connected systems of strokes. For if there were three such systems, we could always remove four strokes to leave the figure \(|||\). Accordingly, we will say that the figure of the seven is ``in one piece'' or ``in two pieces.'' The figure \(\DtTri\) can occur as one of the pieces. Apart from this, no piece can have more than one point from which at least two strokes extend, since otherwise we could pick out the figure \(\DtCap\).

If the figure of the seven is in one piece, it consists of a seven-rayed star \(\DtStarSeven\), as follows from what we have just said. Since any of the eight digits can be placed at the center, we have eight possibilities, and our original seven \Go{en-eq-914-1}{(1)}
\[[1,8],\quad [2,8],\quad [3,8],\quad [4,8],\quad [5,8],\quad [6,8],\quad [7,8]\]
is one of the eight systems of this kind.

If the figure is in two pieces, neither piece can consist of one stroke, two strokes, or a three-rayed star. In these cases the other piece would have to be a star with six, five, or four rays, respectively. The number of distinct endpoints would always exceed 8. The only remaining possibility is that one piece is \(\DtTri\) and the other is a four-rayed star \(\DtStarFour\). Indeed, from the figure
\[\DtTri\ \DtStarFour\]
\NFolio{FR2}{381}there is likewise no way to produce either of the two pictures of the syzygetic triples by removing four strokes. An example of an Aronhold seven of this kind is
\[[1,2],\quad [1,3],\quad [2,3],\quad [4,5],\quad [4,6],\quad [4,7],\quad [4,8].\]
Now we have \(\binom{8}{3}=56\) triples with the symbol \(\DtTriUp\). After choosing one of these triples, we have five digits left, any of which can be put at the center of the four-rayed star. So we have \(56\cdot 5=280\) sevens with the figure in two pieces just described. This gives the theorem: \emph{There are 288 Aronhold sevens in all, distributed between the two figures in groups of 8 and 280, respectively:}
\[\DtStarSeven,\quad \DtTri\ \DtStarFour.\]
The difference between the two symbols in no way warrants inferring the existence of two types of Aronhold sevens. After all, our whole symbolic notation depends on the free choice of the first seven \Go{en-eq-914-1}{(1)}. If we replace this seven by one of the 280 sevens we just found with the sign \(\DtTri\ \DtStarFour\), then the new seven we start from acquires the sign \(\DtStarSeven\) as one of eight particular systems.

As noted above, the syzygetic quadruples of bitangents are represented by two symbolic figures, either four separate strokes or a square. The six pairs of tangents in a Steiner complex, taken two at a time, always give a syzygetic quadruple. From this it is fairly easy to see that there are two types of Steiner complexes as far as the notation is concerned. A complex of the first type is
\[\EqKey{en-eq-925-13}\left\{\begin{gathered}{} [1,2]\,[3,4],\quad [1,3]\,[2,4],\quad [1,4]\,[2,3],\quad [5,6]\,[7,8], \\{} [5,7]\,[6,8],\quad [5,8]\,[6,7]. \end{gathered}\right.\tag{13}\]
What distinguishes it is that four of the eight digits 1, 2, \(\cdots\), 8 occur in three pairs of bitangent pairs, while the rest of the eight digits occur in the other three pairs. A complex of the second type is
\[\EqKey{en-eq-925-14}\left\{\begin{gathered}{} [1,7]\,[1,8],\quad [2,7]\,[2,8],\quad [3,7]\,[3,8],\quad [4,7]\,[4,8], \\{} [5,7]\,[5,8],\quad [6,7]\,[6,8]. \end{gathered}\right.\tag{14}\]
Here two of the eight digits occur in the two tangents of every pair, one in each tangent, while the remaining six digits are distributed among the six pairs of the complex.

\NFolio{FR2}{382}\Head{\SecKey{3.2-s7}\HeadMark{3.2-h926}{§ 7. Theorems of Aronhold}§ 7. Theorems of Aronhold.}
The following theorem of \Sp{Aronhold}\Fn{Cf. the paper mentioned in the note on \Go{en-f-FR2-373}{p. 373}.} is fundamental to the algebraic treatment of the bitangent problem: \emph{If any one of the 288 sevens of bitangents of a curve of the fourth degree is given, all the other bitangents can be computed rationally from it.}

To prove this theorem, suppose that an arbitrary Aronhold seven
\[\EqKey{en-eq-928-1}x_1,\ x_2,\ x_3,\ x_4,\ x_5,\ x_6,\ x_7\tag{1}\]
is given. This can be done explicitly as follows. The three bitangents \(x_1\), \(x_2\), \(x_3\) form an azygetic triple, so by \Go{en-f-FR2-368}{p. 368} they do not pass through a \emph{single} point and can therefore be used as the sides of a coordinate triangle. We then suppose that the seven \Go{en-eq-928-1}{(1)} is given explicitly by specifying \(x_4\), \(x_5\), \(x_6\), \(x_7\) as linear forms in \(x_1\), \(x_2\), \(x_3\):
\[\EqKey{en-eq-928-2}\left\{\begin{aligned} x_4&=a_1x_1+a_2x_2+a_3x_3, \\ x_5&=b_1x_1+b_2x_2+b_3x_3, \\ x_6&=c_1x_1+c_2x_2+c_3x_3, \\ x_7&=d_1x_1+d_2x_2+d_3x_3\FnM{en19}. \end{aligned}\right.\tag{2}\]\FnT{en19}{Since no three of the seven tangents \Go{en-eq-928-1}{(1)} pass through a \emph{single} point, all twelve coefficients in \Go{en-eq-928-2}{(2)} are nonzero and none of the two- or three-row determinants that can be taken from the matrix of these coefficients vanishes.}.

We now take the first three bitangents out of the seven \Go{en-eq-928-1}{(1)} in turn and in each case form the Steiner complex for the six remaining bitangents. By \Go{en-eq-914-2}{(2)} and \Go{en-eq-915-3}{(3)} on \Go{en-f-FR2-376}{p. 376}, these complexes are
\[\EqKey{en-eq-929-3}\left\{\begin{aligned} &x_2,\xi_3,\quad x_3,\xi_2,\quad x_4,\xi_{41},\quad x_5,\xi_{51},\quad x_6,\xi_{61},\quad x_7,\xi_{71}, \\ &x_3,\xi_1,\quad x_1,\xi_3,\quad x_4,\xi_{42},\quad x_5,\xi_{52},\quad x_6,\xi_{62},\quad x_7,\xi_{72}, \\ &x_1,\xi_2,\quad x_2,\xi_1,\quad x_4,\xi_{43},\quad x_5,\xi_{53},\quad x_6,\xi_{63},\quad x_7,\xi_{73}, \end{aligned}\right.\tag{3}\]
where we denote the new bitangents in general by \(\xi\) and distinguish them by subscripts. In the notation of \Go{en-3.2-s6}{§ 6} we have
\[\xi_1=[2,3],\quad \xi_2=[3,1],\quad \xi_3=[1,2],\quad \xi_{41}=[1,4],\quad \cdots.\]
From \Go{en-eq-929-3}{(3)} we get a further Steiner complex
\[x_1,\xi_1,\quad x_2,\xi_2,\quad x_3,\xi_3,\quad \cdots\tag{4}\]
which forms a syzygetic pair with each of the complexes \Go{en-eq-929-3}{(3)} and hence contains none of the four bitangents \(x_4\), \(x_5\), \(x_6\), \(x_7\).

\NFolio{FR2}{383}Our aim now is to calculate the bitangents \(\xi_1\), \(\xi_2\), \(\xi_3\) by giving \(\xi_1\), \(\xi_2\), \(\xi_3\) as linear forms in \(x_1\), \(x_2\), \(x_3\). The three forms \(\xi_1\), \(\xi_2\), \(\xi_3\) at first each remain undetermined up to an arbitrary factor. We can restrict the choice of these factors by applying the calculations of \Go{en-f-FR2-366}{pp. 366} ff., made there for the tangents \(x_1\), \(y_1\), \(x_2\), \(y_2\), \(x_3\), \(y_3\), to our present tangents \(x_1\), \(\xi_1\), \(x_2\), \(\xi_2\), \(x_3\), \(\xi_3\). In particular we require the curve of the fourth degree to have the equation
\[\EqKey{en-eq-930-5}\left\{\begin{aligned} 2x_2\xi_2x_3\xi_3&+2x_3\xi_3x_1\xi_1+2x_1\xi_1x_2\xi_2 \\ &-x_1^2\xi_1^2-x_2^2\xi_2^2-x_3^2\xi_3^2=0. \end{aligned}\right.\tag{5}\]
Yet even then \(\xi_1\), \(\xi_2\), \(\xi_3\) remain undetermined up to a \emph{common} constant factor, as the reader should bear in mind below.

We can write the quartic form in the following three identically equal forms:
\[\EqKey{en-eq-931-6}F=4x_2\xi_2x_3\xi_3-\psi_1^2=4x_3\xi_3x_1\xi_1-\psi_2^2=4x_1\xi_1x_2\xi_2-\psi_3^2\tag{6}\]
where the quadratic forms \(\psi\) are given by
\[\EqKey{en-eq-931-7}\left\{\begin{aligned} \psi_1&=-x_1\xi_1+x_2\xi_2+x_3\xi_3, \\ \psi_2&=+x_1\xi_1-x_2\xi_2+x_3\xi_3, \\ \psi_3&=+x_1\xi_1+x_2\xi_2-x_3\xi_3\FnM{en20}. \end{aligned}\right.\tag{7}\]\FnT{en20}{Cf. \Go{en-f-FR2-366}{p. 366}. Here we write \(F\) for \(4F\) for short.}By \Go{en-eq-929-3}{(3)}, \(x_2\), \(\xi_3\), \(x_4\), \(\xi_{41}\) also form a syzygetic quadruple. Thus, by suitably choosing a constant factor to include in the linear form \(\xi_{41}\), we can also put the quartic form \(F\) into the form
\[\EqKey{en-eq-931-8}F=4x_2\xi_3x_4\xi_{41}-\chi^2\tag{8}\]
where \(\chi\) is a quadratic form determined up to sign.

From \Go{en-eq-931-8}{(8)} and the first expression \Go{en-eq-931-6}{(6)} for \(F\) follows the identity in \(x_1\), \(x_2\), \(x_3\)
\[4x_2\xi_3(x_3\xi_2-x_4\xi_{41})=(\psi_1-\chi)(\psi_1+\chi).\]
Just as on \Go{en-f-FR2-364}{p. 364}, we conclude that \(x_2\xi_3\) can divide only one of the two factors on the right. We choose the still free sign of \(\chi\) so that this is the first factor. There is then a nonzero constant factor \(\lambda_1\) that makes \((\psi_1-\chi)\) identical to \(2\lambda_1x_2\xi_3\), and the last equation splits into the two equations
\[\psi_1-\chi=2\lambda_1x_2\xi_3,\quad \lambda_1(\psi_1+\chi)=2(x_3\xi_2-x_4\xi_{41}).\]
If in the consequent equation
\[\lambda_1\psi_1=\lambda_1^2x_2\xi_3+x_3\xi_2-x_4\xi_{41}\]
\NFolio{FR2}{384}we replace the quadratic form \(\psi_1\) by its expression \Go{en-eq-931-7}{(7)}, we get
\[x_4\xi_{41}=x_3\xi_2-\lambda_1(-x_1\xi_1+x_2\xi_2+x_3\xi_3)+\lambda_1^2x_2\xi_3.\]
Using the second and third quadratic forms \Go{en-eq-931-7}{(7)}, we can argue in exactly the same way for the two syzygetic quadruples \(x_3\), \(\xi_1\), \(x_4\), \(\xi_{42}\) and \(x_1\), \(\xi_2\), \(x_4\), \(\xi_{43}\). In this way we get three equations in all, which are carried into one another by cyclically permuting the three indices 1, 2, 3:
\[\EqKey{en-eq-932-9}\left\{\begin{aligned} x_4\xi_{41}&=x_3\xi_2-\lambda_1(x_3\xi_3-x_1\xi_1+x_2\xi_2)+\lambda_1^2x_2\xi_3, \\ x_4\xi_{42}&=x_1\xi_3-\lambda_2(x_1\xi_1-x_2\xi_2+x_3\xi_3)+\lambda_2^2x_3\xi_1, \\ x_4\xi_{43}&=x_2\xi_1-\lambda_3(x_2\xi_2-x_3\xi_3+x_1\xi_1)+\lambda_3^2x_1\xi_2. \end{aligned}\right.\tag{9}\]

Now we are to determine the constants \(\lambda\). We divide the second equation \Go{en-eq-932-9}{(9)} by \(\lambda_2\) and the third by \(\lambda_3\), then add. This gives an identity in \(x_1\), \(x_2\), \(x_3\):
\[\EqKey{en-eq-933-10}x_4\left(\frac{\xi_{42}}{\lambda_2}+\frac{\xi_{43}}{\lambda_3}\right)+x_1\left(2\xi_1-\lambda_3\xi_2-\frac{\xi_3}{\lambda_2}\right)=\xi_1\left(\lambda_2x_3+\frac{x_2}{\lambda_3}\right).\tag{10}\]
By \Go{en-eq-929-3}{(3)}, the triple of bitangents \(x_1\), \(\xi_1\), \(x_4\) is azygetic, so the three tangents do not meet at one point (cf. \Go{en-f-FR2-368}{p. 368}). The last equation thus shows that the line given by
\[\lambda_2x_3+\frac{x_2}{\lambda_3}=0\]
passes through the intersection of the tangents \(x_1\), \(x_4\). Conversely, then, \(x_4\) can be written as a linear form in \(x_1\), \(x_2\), \(x_3\) as follows:
\[x_4=\alpha x_1+\alpha'\left(\lambda_2x_3+\frac{x_2}{\lambda_3}\right).\]
But we have already been given this expression in \Go{en-eq-928-2}{(2)}. We conclude that the product \(\lambda_2\lambda_3\) equals the quotient \(a_3:a_2\). Introducing a new constant \(\mu_1\), we accordingly write
\[\EqKey{en-eq-933-11}\lambda_2=\mu_1a_3,\quad \frac{1}{\lambda_3}=\mu_1a_2.\tag{11}\]
It follows further that
\[\lambda_2x_3+\frac{x_2}{\lambda_3}=\mu_1x_4-\mu_1a_1x_1\]
and from \Go{en-eq-933-10}{(10)} we readily derive the further identity in \(x_1\), \(x_2\), \(x_3\):
\[\mu_1x_4\left(\frac{\xi_{42}}{\lambda_2}+\frac{\xi_{43}}{\lambda_3}-\mu_1\xi_1\right)=x_1\left(-\mu_1(2+a_1\mu_1)\xi_1+\frac{\xi_2}{a_2}+\frac{\xi_3}{a_3}\right).\]
\NFolio{FR2}{385}Since \(x_1\) and \(x_4\) are distinct bitangents, this equation splits into the following two:
\[\EqKey{en-eq-933-12}\left\{\begin{gathered} \nu_1x_4=-\mu_1(2+a_1\mu_1)\xi_1+\frac{\xi_2}{a_2}+\frac{\xi_3}{a_3}, \\ \frac{\xi_{42}}{\lambda_2}+\frac{\xi_{43}}{\lambda_3}=\mu_1\xi_1+\frac{\nu_1}{\mu_1}x_1. \end{gathered}\right.\tag{12}\]

In \Go{en-eq-933-10}{(10)} we combined the second and third equations \Go{en-eq-932-9}{(9)}. If we combine the third and first and then the first and second in the same way, the same procedure gives two further pairs of equations obtained simply from \Go{en-eq-933-12}{(12)} by cyclically permuting the three indices 1, 2, 3. Thus, first of all, the first equation \Go{en-eq-933-12}{(12)} appears as one of the following three:
\[\EqKey{en-eq-934-13}\left\{\begin{aligned} \nu_1x_4&=-\mu_1(2+a_1\mu_1)\xi_1+\frac{\xi_2}{a_2}+\frac{\xi_3}{a_3}, \\ \nu_2x_4&=+\frac{\xi_1}{a_1}-\mu_2(2+a_2\mu_2)\xi_2+\frac{\xi_3}{a_3}, \\ \nu_3x_4&=+\frac{\xi_1}{a_1}+\frac{\xi_2}{a_2}-\mu_3(2+a_3\mu_3)\xi_3. \end{aligned}\right.\tag{13}\]
In place of \(x_1\), \(x_2\), \(x_3\) we can also use \(\xi_1\), \(\xi_2\), \(\xi_3\) as coordinates. The three expressions here for \(x_4\) in \(\xi_1\), \(\xi_2\), \(\xi_3\) must then be identical, whence we conclude that
\[\begin{gathered} -\frac{\mu_1}{\nu_1}(2+a_1\mu_1)=\frac{1}{a_1\nu_2}=\frac{1}{a_1\nu_3}, \\ \frac{1}{a_2\nu_1}=-\frac{\mu_2}{\nu_2}(2+a_2\mu_2)=\frac{1}{a_2\nu_3}, \\ \frac{1}{a_3\nu_1}=\frac{1}{a_3\nu_2}=-\frac{\mu_3}{\nu_3}(2+a_3\mu_3). \end{gathered}\]
It follows that \(\nu_1=\nu_2=\nu_3\), so we can drop the subscripts on the \(\nu\). It follows further that
\[\begin{aligned} -a_1\mu_1(2+a_1\mu_1)&=1,&\quad \mu_1&=-\frac{1}{a_1}, \\ -a_2\mu_2(2+a_2\mu_2)&=1,&\quad \mu_2&=-\frac{1}{a_2}, \\ -a_3\mu_3(2+a_3\mu_3)&=1,&\quad \mu_3&=-\frac{1}{a_3}. \end{aligned}\]
Equations \Go{en-eq-934-13}{(13)} all take the form
\[\nu x_4=\frac{\xi_1}{a_1}+\frac{\xi_2}{a_2}+\frac{\xi_3}{a_3}\]
\NFolio{FR2}{386}from which we infer, using \Go{en-eq-928-2}{(2)}, that
\[\EqKey{en-eq-934-14}\nu(a_1x_1+a_2x_2+a_3x_3)=\frac{\xi_1}{a_1}+\frac{\xi_2}{a_2}+\frac{\xi_3}{a_3}.\tag{14}\]
Substituting the calculated values of \(\mu\) into \Go{en-eq-933-11}{(11)} and into the equation for \(\lambda_1\) derived in the same way gives the sought values of the three constants \(\lambda\):
\[\lambda_1=-\frac{a_2}{a_3},\quad \lambda_2=-\frac{a_3}{a_1},\quad \lambda_3=-\frac{a_1}{a_2}.\tag{15}\]

The second equation \Go{en-eq-933-12}{(12)} is also one of three that are carried into one another by cyclically permuting the indices 1, 2, 3. Replacing the \(\mu\) in these equations by their calculated values and dropping the subscripts on the \(\nu\), we find after changing signs that
\[\begin{aligned} -\frac{\xi_{42}}{\lambda_2}-\frac{\xi_{43}}{\lambda_3}&=\frac{\xi_1}{a_1}+\nu a_1x_1, \\ -\frac{\xi_{43}}{\lambda_3}-\frac{\xi_{41}}{\lambda_1}&=\frac{\xi_2}{a_2}+\nu a_2x_2, \\ -\frac{\xi_{41}}{\lambda_1}-\frac{\xi_{42}}{\lambda_2}&=\frac{\xi_3}{a_3}+\nu a_3x_3. \end{aligned}\]
Adding these equations and using \Go{en-eq-934-14}{(14)} gives
\[\frac{\xi_{41}}{\lambda_1}+\frac{\xi_{42}}{\lambda_2}+\frac{\xi_{43}}{\lambda_3}=-\nu(a_1x_1+a_2x_2+a_3x_3)\]
and so we have the following expressions for \(\xi_{41}\), \(\xi_{42}\), \(\xi_{43}\):
\[\EqKey{en-eq-935-16}\left\{\begin{aligned} \xi_{41}&=\frac{a_2}{a_3}\left(\nu(a_2x_2+a_3x_3)-\frac{\xi_1}{a_1}\right), \\ \xi_{42}&=\frac{a_3}{a_1}\left(\nu(a_3x_3+a_1x_1)-\frac{\xi_2}{a_2}\right), \\ \xi_{43}&=\frac{a_1}{a_2}\left(\nu(a_1x_1+a_2x_2)-\frac{\xi_3}{a_3}\right). \end{aligned}\right.\tag{16}\]

Here the constant \(\nu\) still remains unknown. To learn more about it, notice that in the argument following the formulas \Go{en-eq-931-7}{(7)} we singled out the three pairs of tangents \(x_4\) with \(\xi_{41}\), \(x_4\) with \(\xi_{42}\), and \(x_4\) with \(\xi_{43}\). We can make exactly the same argument for the three systems
\[x_i,\ \xi_{i1},\quad x_i,\ \xi_{i2},\quad x_i,\ \xi_{i3},\quad i=5,6,7\tag{17}\]
taken from the three complexes \Go{en-eq-929-3}{(3)}, using the last three equations \Go{en-eq-928-2}{(2)}. We then have four \NFolio{FR2}{387}constants \(\nu\), which we distinguish by the notation \(\nu_4\), \(\nu_5\), \(\nu_6\), \(\nu_7\). Equation \Go{en-eq-934-14}{(14)} is replaced by a system of four relations
\[\EqKey{en-eq-936-18}\left\{\begin{aligned} \nu_4(a_1x_1+a_2x_2+a_3x_3)&=\frac{\xi_1}{a_1}+\frac{\xi_2}{a_2}+\frac{\xi_3}{a_3}, \\ \nu_5(b_1x_1+b_2x_2+b_3x_3)&=\frac{\xi_1}{b_1}+\frac{\xi_2}{b_2}+\frac{\xi_3}{b_3}, \\ \nu_6(c_1x_1+c_2x_2+c_3x_3)&=\frac{\xi_1}{c_1}+\frac{\xi_2}{c_2}+\frac{\xi_3}{c_3}, \\ \nu_7(d_1x_1+d_2x_2+d_3x_3)&=\frac{\xi_1}{d_1}+\frac{\xi_2}{d_2}+\frac{\xi_3}{d_3}. \end{aligned}\right.\tag{18}\]
Here we have \emph{four} linear equations to determine \emph{three} linear forms \(\xi_1\), \(\xi_2\), \(\xi_3\). One of these equations must therefore follow from the other three. To express the condition for this dependence symmetrically, we introduce four quantities \(\varkappa_4\), \(\varkappa_5\), \(\varkappa_6\), \(\varkappa_7\), which are to satisfy the three equations
\[\EqKey{en-eq-936-19}\left\{\begin{aligned} \frac{\varkappa_4}{a_1}+\frac{\varkappa_5}{b_1}+\frac{\varkappa_6}{c_1}+\frac{\varkappa_7}{d_1}&=0, \\ \frac{\varkappa_4}{a_2}+\frac{\varkappa_5}{b_2}+\frac{\varkappa_6}{c_2}+\frac{\varkappa_7}{d_2}&=0, \\ \frac{\varkappa_4}{a_3}+\frac{\varkappa_5}{b_3}+\frac{\varkappa_6}{c_3}+\frac{\varkappa_7}{d_3}&=0 \end{aligned}\right..\tag{19}\]
The quantities \(\varkappa\) are thus determined up to a common factor that remains arbitrary. The dependence in question among relations \Go{en-eq-936-18}{(18)} is then expressed by the three further equations
\[\EqKey{en-eq-936-20}\left\{\begin{aligned} a_1\varkappa_4\nu_4+b_1\varkappa_5\nu_5+c_1\varkappa_6\nu_6+d_1\varkappa_7\nu_7&=0, \\ a_2\varkappa_4\nu_4+b_2\varkappa_5\nu_5+c_2\varkappa_6\nu_6+d_2\varkappa_7\nu_7&=0, \\ a_3\varkappa_4\nu_4+b_3\varkappa_5\nu_5+c_3\varkappa_6\nu_6+d_3\varkappa_7\nu_7&=0 \end{aligned}\right..\tag{20}\]
From these equations we can calculate \(\nu_4\), \(\nu_5\), \(\nu_6\), \(\nu_7\) up to a common factor that remains arbitrary.

We already stressed above [just after equation \Go{en-eq-930-5}{(5)}] that such an undetermined factor must appear here. Indeed, it appears as a common factor in the solutions \(\xi_1\), \(\xi_2\), \(\xi_3\) of equations \Go{en-eq-936-18}{(18)}, in the expressions for \(\xi_{41}\), \(\xi_{42}\), \(\xi_{43}\) that we then derive from \Go{en-eq-935-16}{(16)}, and finally in the expressions for the nine bitangents \(\xi_{i1}\), \(\xi_{i2}\), \(\xi_{i3}\) that we get from the three further systems of equations corresponding to \Go{en-eq-935-16}{(16)}. But the 15 bitangents
\[\xi_k,\quad \xi_{ik},\quad i=4,5,6,7,\quad k=1,2,3\]
\NFolio{FR2}{388}themselves have now actually been calculated from the given Aronhold seven \Go{en-eq-928-1}{(1)}. Only the following six bitangents remain:
\[[4,5],\quad [4,6],\quad [4,7],\quad [5,6],\quad [5,7],\quad [6,7].\]
We get all of them by forming three Steiner complexes of the kind \Go{en-eq-929-3}{(3)} and singling out \(x_7\), \(x_6\), \(x_5\) instead of the three bitangents \(x_1\), \(x_2\), \(x_3\) singled out before. This completes the proof of Aronhold's theorem.

A second theorem of \Sp{Aronhold} states the following: \emph{Given any seven straight lines in the plane, one can in general, that is, when certain rational functions of the coefficients in the equations of the lines do not vanish, find by rational calculations the equation of a curve of the fourth degree without double points that has those seven lines as a seven of bitangents.} The proof follows simply by reversing the argument we have gone through. No three of the seven straight lines may pass through one point. We choose three of the lines as the axes \(x_1=0\), \(x_2=0\), \(x_3=0\) of the coordinate triangle and represent the other four by setting the four linear forms \(x_4\), \(x_5\), \(x_6\), \(x_7\) in \Go{en-eq-928-2}{(2)} equal to zero. Then none of the determinants that can be taken from the matrix of the twelve coefficients \(a\), \(b\), \(c\), \(d\)\Fn{The coefficients themselves belong to the matrix as ``one-row'' determinants.} may vanish. Apart from this, let \(a\), \(b\), \(c\), \(d\) be arbitrary variables for now. Equations \Go{en-eq-936-18}{(18)}, \Go{en-eq-936-19}{(19)}, and \Go{en-eq-936-20}{(20)} now determine \(\xi_1\), \(\xi_2\), \(\xi_3\) rationally as linear forms in \(x_1\), \(x_2\), \(x_3\). We can then likewise calculate \(\xi_{i1}\), \(\xi_{i2}\), \(\xi_{i3}\) rationally from \Go{en-eq-935-16}{(16)} and the three corresponding systems of equations for \(i=5,6,7\). Substituting the resulting expressions for \(\xi_1\), \(\xi_2\), \(\xi_3\) into equation \Go{en-eq-930-5}{(5)} gives the equation of a curve of the fourth degree by rational means. The discriminant of this equation cannot vanish identically, since above we went the other way, from our curve without double points, which has a nonzero discriminant, to systems of equations \Go{en-eq-936-18}{(18)}, \Go{en-eq-936-19}{(19)}, \Go{en-eq-936-20}{(20)} that necessarily fit our present setup, given that \(a\), \(b\), \(c\), \(d\) were assumed arbitrary. Finally, from equations \Go{en-eq-936-18}{(18)} and \Go{en-eq-935-16}{(16)} we can reach expression \Go{en-eq-931-8}{(8)} for \(F\) and the corresponding expressions with the index 4 replaced by 5, 6, and 7. These expressions let us conclude that \(x_4\), \(x_5\), \(x_6\), \(x_7\) together with \(x_1\), \(x_2\), \(x_3\) form an Aronhold seven for the curve of the fourth degree we have obtained.

\Head{\SecKey{3.2-s8}\HeadMark{3.2-h939}{§ 8. Galois Group of the Bitangent Equation}§ 8. Galois Group of the Bitangent Equation.}
We now develop the problem of the bitangents of a plane curve of the fourth degree in the sense of the Galois theory of equations. We are given a ternary quartic form \(F\) whose 15 terms \NFolio{FR2}{389}have indeterminate coefficients. The base field is \(\mathfrak{K}\), obtained from the field of rational numbers by adjoining the 14 independent ratios of those 15 coefficients. The 28 bitangents can be represented by setting a reducible covariant of the \(28\)th degree of the form \(F\) equal to zero, the covariant in question splitting into 28 linear forms. For example, take its intersection with a side of the coordinate triangle chosen so that no two bitangents meet on it. The 28 intersections are then determined by an equation of the \(28\)th degree with no multiple roots, which we will call the ``bitangent equation'' for short.

To specify this setup more precisely, we change the coordinate system to an ordinary Cartesian system \(x\), \(y\) and assume that no two bitangents meet on the \(x\)-axis. Let the equation of the curve of the fourth degree be
\[F(x,y)=0.\tag{1}\]
A single one of the 28 bitangents, meeting the \(x\)-axis at the point of abscissa \(\xi\), is represented by
\[\EqKey{en-eq-941-2}y=\theta(x-\xi).\tag{2}\]
We then have a pair of values \(\theta\), \(\xi\) for which the equation
\[\EqKey{en-eq-941-3}F\left(x,\theta(x-\xi)\right)=0\tag{3}\]
of degree four in \(x\) has two double roots. Conversely, every pair of values \(\theta\), \(\xi\) for which equation \Go{en-eq-941-3}{(3)} has this property gives a bitangent in \Go{en-eq-941-2}{(2)}. Arrange the quartic equation \Go{en-eq-941-3}{(3)} in powers of \(x\), and it is easy to see that it has two double roots if and only if two particular relations
\[\EqKey{en-eq-941-4}g_1(\theta,\xi)=0,\quad g_2(\theta,\xi)=0\tag{4}\]
readily formed from the coefficients of the quartic equation hold. Eliminating \(\theta\) from these two equations gives us the bitangent equation. For each solution \(\xi\) we calculate the corresponding value \(\theta\) as the common solution of equations \Go{en-eq-941-4}{(4)}, in the form of a rational function of \(\xi\):
\[\EqKey{en-eq-941-5}\theta=R(\xi).\tag{5}\]

We arrange the roots \(\xi\) of the bitangent equation, like the bitangents themselves, in syzygetic and azygetic triples and quadruples, in Steiner complexes, and in Aronhold sevens. Correspondingly, we also denote the roots by the symbols \([\mu,\nu]\), where \(\mu\), \(\nu\) are two distinct digits of the series 1, 2, 3, \(\cdots\), 8, and we always have \([\nu,\mu]=[\mu,\nu]\).

Now if \(t_1(x,y)=0\) and \(t_2(x,y)=0\) are the equations of two bitangents, the calculations of \Go{en-f-FR2-364}{pp. 364} ff. let us use \NFolio{FR2}{390}rational means to put the function \(F(x,y)\) of the fourth degree into the form
\[F(x,y)=t_1t_2\varphi-\psi^2\tag{6}\]
where \(\psi=0\) gives a conic through the four points of contact of the two bitangents \(t_1=0\), \(t_2=0\). In the family of conics
\[\varphi+2\lambda\psi+\lambda^2t_1t_2=0\]
with parameter \(\lambda\), there are then five, corresponding to the values \(\lambda_1\), \(\lambda_2\), \(\cdots\), \(\lambda_5\) of the parameter, that split into pairs of straight lines. Form the product
\[\Phi=\prod_{i=1}^{5}(\varphi+2\lambda_i\psi+\lambda_i^2t_1t_2)\tag{7}\]
over those five values of \(\lambda\), which are the roots of equation \Go{en-eq-888-10}{(10)} on \Go{en-f-FR2-365}{p. 365}. The product can be expressed rationally in the coefficients of \(F\) and those of \(t_1\) and \(t_2\). Here \(\Phi\) is a reducible function of the tenth degree in \(x\), \(y\). The ten linear factors into which \(\Phi\) splits, when set equal to zero, give the five pairs of bitangents that together with the pair \(t_1=0\), \(t_2=0\) form a Steiner complex.

Since the values of \(\theta\) can be expressed rationally in terms of their corresponding values of \(\xi\) by \Go{en-eq-941-5}{(5)}, the coefficients of \(\Phi\) can also be expressed rationally over the field \(\mathfrak{K}\) in terms of the two roots \(\xi_1\), \(\xi_2\) of the bitangent equation belonging to \(t_1\) and \(t_2\). Setting the ordinate \(y=0\) in the equation \(\Phi=0\) then gives an equation of the tenth degree in \(\xi\):
\[\EqKey{en-eq-944-8}\Phi(\xi_1,\xi_2,\xi)=0\tag{8}\]
whose coefficients are rational functions of \(\xi_1\), \(\xi_2\) (over the field \(\mathfrak{K}\)), and whose ten solutions \(\xi\) are the ten roots of the bitangent equation that form syzygetic triples with the two roots \(\xi_1\), \(\xi_2\). This gives the following theorem: \emph{There is a rational function \(\Phi(\xi_1,\xi_2,\xi_3)\) of three arguments over the field \(\mathfrak{K}\) that vanishes if and only if \(\xi_1\), \(\xi_2\), \(\xi_3\) form a syzygetic triple of roots of the bitangent equation.}

By the theorems of \Go{en-f-FR2-382}{pp. 382} ff., every root of the bitangent equation can be expressed rationally in terms of an Aronhold seven of roots
\[\EqKey{en-eq-945-9}\xi_1,\ \xi_2,\ \xi_3,\ \xi_4,\ \xi_5,\ \xi_6,\ \xi_7.\tag{9}\]
Our earlier arguments give, for example, an expression for the root \([1,2]\) or \(\xi_{12}\):
\[\EqKey{en-eq-945-10}\xi_{12}=\Psi(\xi_1,\xi_2\,|\,\xi_3,\xi_4,\xi_5,\xi_6,\xi_7)\tag{10}\]
where \(\Psi\) is a rational function unchanged when we interchange \(\xi_1\) and \(\xi_2\) or apply any permutation to \(\xi_3\), \(\xi_4\), \(\cdots\), \(\xi_7\). But if in \Go{en-eq-945-10}{(10)} we replace \NFolio{FR2}{391}\(\xi_1\), \(\xi_2\) by the pair \(\xi_\mu\), \(\xi_\nu\), then \(\xi_{12}\) becomes the root \(\xi_{\mu\nu}\) or \([\mu,\nu]\). Recall also that the roots \Go{en-eq-945-9}{(9)} themselves have the symbols \([1,8]\), \([2,8]\), \(\cdots\), \([7,8]\).

Thus each permutation of the seven roots of the seven \Go{en-eq-945-9}{(9)} corresponds to a definite permutation of all 28 roots of our bitangent equation. If we go further and replace the Aronhold seven \Go{en-eq-945-9}{(9)} by any other of the 288 sevens, that in turn entails, by the expressions \Go{en-eq-945-10}{(10)}, a permutation of the 28 roots of our bitangent equation. We have the following main theorem: \emph{The Galois group of the bitangent equation is obtained by passing from the expression of all 28 roots \(\xi_{\mu\nu}\) in terms of the seven \Go{en-eq-945-9}{(9)} to the corresponding expressions in terms of all 288 sevens, and by forming in each of the 288 cases all \(7!\) permutations of the 28 roots that arise from all the permutations of the seven roots of the seven.} To show this, we must verify for the group of \(288\cdot 7!\) permutations the necessary and sufficient criteria developed in \GoV{I}{en-f-FR1-372}{I, 372} ff. for the Galois group of an equation.

First we must show that every permutation \(S\) of the roots \(\xi\) that takes all rational relations among the \(\xi\) into valid relations again belongs to the group of those \(288\cdot 7!\) permutations. Every power of \(S\), including \(S^{-1}\), will then also transform every valid relation among the roots into a valid relation. Now the equation
\[\Phi(\xi_1,\xi_2,\xi_3)=0\tag{11}\]
holds for every syzygetic triple and for no azygetic triple, so \(S\) takes every syzygetic triple into a syzygetic triple. But applying \(S\) also takes every azygetic triple into an azygetic triple, for otherwise \(S^{-1}\) would take a syzygetic triple into an azygetic one. Thus \(S\) transforms the seven \Go{en-eq-945-9}{(9)} into another seven
\[\xi_1',\ \xi_2',\ \xi_3',\ \xi_4',\ \xi_5',\ \xi_6',\ \xi_7'\tag{12}\]
so that among the \(288\cdot 7!\) permutations defined above there is one, \(S'\), which acts on the roots \Go{en-eq-945-9}{(9)} in the same way as \(S\). But \(S\) also takes the relation
\[\EqKey{en-eq-947-13}\xi_{\varkappa\lambda}=\Psi(\xi_\varkappa,\xi_\lambda\,|\,\xi_\mu,\xi_\nu,\cdots)\tag{13}\]
into another valid equation:
\[\xi_{\varkappa\lambda}'=\Psi(\xi_\varkappa',\xi_\lambda'\,|\,\xi_\mu',\xi_\nu',\cdots).\]
On the right is the expression for the root into which \(\xi_{\varkappa\lambda}\) is taken by \(S'\). Thus \(S\), as we had to show, is identical to \(S'\) and therefore belongs to the \(288\cdot 7!\) permutations.

\NFolio{FR2}{392}Second, we must show that each of the \(288\cdot 7!\) permutations takes any rational relation that actually holds among the 28 roots of the bitangent equation with coefficients in the field \(\mathfrak{K}\) into another valid relation. Suppose such a relation is given by
\[\EqKey{en-eq-948-14}\Omega(\xi_1,\xi_2,\cdots,\xi_7,\xi_{12},\cdots,a,\cdots)=0\tag{14}\]
where \(a\), \(\cdots\) are the ratios of the coefficients in the equation of the curve. First, by \Go{en-eq-947-13}{(13)} we can express \(\xi_{12}\), \(\cdots\) rationally in terms of \(\xi_1\), \(\xi_2\), \(\cdots\), \(\xi_7\) over the field \(\mathfrak{K}\). Then by the first theorem of \Go{en-3.2-s7}{§ 7}, \Go{en-f-FR2-382}{pp. 382} ff., according to which the curve can be calculated rationally from a complete seven of its bitangents, we can express the quantities \(a\), \(\cdots\) rationally with numerical coefficients in terms of the seven pairs of quantities
\[\EqKey{en-eq-948-15}\xi_1,\theta_1,\quad \xi_2,\theta_2,\quad \xi_3,\theta_3,\quad \cdots,\quad \xi_7,\theta_7.\tag{15}\]
Since by the second theorem of \Go{en-3.2-s7}{§ 7}, \Go{en-f-FR2-388}{p. 388}, there is a curve of the fourth degree with any seven straight lines as bitangents, the resulting equation must hold identically in the quantities \Go{en-eq-948-15}{(15)}. It will therefore remain correct if we permute the seven pairs \Go{en-eq-948-15}{(15)} arbitrarily or replace them by the seven pairs of any other of the 288 sevens in any order. This simply means that equation \Go{en-eq-948-14}{(14)} remains valid if we subject the roots \(\xi\) to any of the \(288\cdot 7!\) permutations. The \(\mathfrak{G}_{288\cdot 7!}\) is thus the Galois group of the bitangent equation.

\Head{\SecKey{3.2-s9}\HeadMark{3.2-h949}{§ 9. Generating the Galois Group of the Bitangent Equation}§ 9. Generating the Galois Group of the Bitangent Equation.}
We used the notation \(\xi_1\), \(\xi_2\), \(\cdots\), \(\xi_7\), \(\xi_{12}\), \(\xi_{13}\), \(\cdots\), \(\xi_{67}\) for the 28 roots of the bitangent equation. We also had the somewhat more symmetric notation \([\mu,\nu]\), where \(\mu\), \(\nu\) are two distinct digits among 1, 2, \(\cdots\), 8 and \([\nu,\mu]=[\mu,\nu]\) holds. We have already found the order of our Galois group to be
\[288\cdot 7!=36\cdot 8!=1\,451\,520.\]

In this group \(\mathfrak{G}_{288\cdot 7!}\) we have a divisor \(\mathfrak{G}_{7!}\) given by the \(7!\) permutations of the roots \(\xi_1\), \(\xi_2\), \(\cdots\), \(\xi_7\) and thus isomorphic to the symmetric permutation group of degree 7. The roots \(\xi_{\mu\nu}\) with two subscripts are permuted according to their expressions
\[\xi_{\mu\nu}=\Psi(\xi_\mu,\xi_\nu\,|\,\xi_\varkappa,\xi_\lambda,\cdots).\tag{1}\]
From the arguments on \Go{en-f-FR2-377}{pp. 377} ff., we saw that in arranging the roots of the bitangent equation into syzygetic and azygetic triples and quadruples, Steiner complexes, and Aronhold sevens, the digit 8 occurs as an index on exactly the same footing as the \NFolio{FR2}{393}digits 1, 2, \(\cdots\), 7. These arrangements alone underlie all the conclusions we have drawn about relations among the roots and about the Galois group of the bitangent equation. So if we use the symmetric notation \([\mu,\nu]\) for the roots, those relations are again carried into valid relations under every one of the \(8!\) permutations of the digits 1, 2, \(\cdots\), 8. \emph{The Galois group \(\mathfrak{G}_{36\cdot 8!}\) therefore also has a divisor \(\mathfrak{G}_{8!}\) of order \(8!\) and index 36, which is isomorphic to the symmetric permutation group of degree 8 and is given by the \(8!\) permutations in question.}

Under the divisor \(\mathfrak{G}_{7!}\) the seven
\[\EqKey{en-eq-952-2}[1,8],\quad [2,8],\quad [3,8],\quad \cdots,\quad [7,8]\tag{2}\]
is carried into itself. Under the divisor \(\mathfrak{G}_{8!}\) just mentioned, however, the eight sevens with the symbol \(\DtStarSeven\) are permuted among themselves. So if we now want to construct the whole group by including the 35 cosets of the divisor \(\mathfrak{G}_{8!}\), we must use permutations that carry a seven with the symbol just mentioned into one with the symbol \(\DtTri\ \DtStarFour\). Now a seven with the symbol \(\DtStarSeven\), for instance the seven \Go{en-eq-952-2}{(2)}, can be carried into a seven with the second symbol in exactly 35 essentially different ways. For we can choose three rays of the seven-rayed star in \(\binom{7}{3}=35\) ways and form the triangle \(\DtTri\) from the three numbers at the tips of these rays. The 35 ways of passing from the seven \Go{en-eq-952-2}{(2)} to a seven with the second symbol are again on an equal footing, so a particular example of such a passage will show us in general how the corresponding permutation of the roots \(\xi\) behaves.

Take, for instance, the permutation \(S\), which acts on the roots of the first seven \Go{en-eq-952-2}{(2)} as follows:
\[\EqKey{en-eq-953-3}S=\begin{pmatrix}{} [1,8], & [2,8], & [3,8], & [4,8], & [5,8], & [6,8], & [7,8] \\{} [2,3], & [3,1], & [1,2], & [4,8], & [5,8], & [6,8], & [7,8] \end{pmatrix}.\tag{3}\]
In this permutation the digits 1, 2, 3 are on an equal footing, as are the four digits 4, 5, 6, 7. The question is now which root each root \([\mu,\nu]\) that does not involve the digit 8 is carried into. Because of the symmetries just noted, we need only consider the three roots \([1,2]\), \([1,4]\), \([4,5]\). For this purpose we first form the Steiner complex
\[\EqKey{en-eq-953-4}[2,8]\,[1,2],\quad [3,8]\,[1,3],\quad [4,8]\,[1,4],\quad [5,8]\,[1,5],\quad [6,8]\,[1,6],\quad [7,8]\,[1,7]\tag{4}\]
which has type \Go{en-eq-925-14}{(14)} on \Go{en-f-FR2-381}{p. 381}. From \Go{en-eq-953-3}{(3)} we can read off at once the roots into which the six roots \([2,8]\), \([3,8]\), \(\cdots\), \([7,8]\) are carried by \(S\). In any case the complex resulting from \Go{en-eq-953-4}{(4)} contains the roots \([4,8]\), \([5,8]\), \([6,8]\), \([7,8]\) in the last four pairs of \NFolio{FR2}{394}roots. Hence it is again of type \Go{en-eq-925-14}{(14)} on \Go{en-f-FR2-381}{p. 381}, and it is easy to see that we arrive at
\[[3,1]\,[3,8],\quad [2,1]\,[2,8],\quad [4,8]\,[1,4],\quad [5,8]\,[5,1],\quad [6,8]\,[6,1],\quad [7,8]\,[7,1]\]
and so return to complex \Go{en-eq-953-4}{(4)}. Thus the permutation \(S\) takes the root \([1,2]\) into \([3,8]\) and the root \([1,4]\) into itself. Next consider the complex
\[\EqKey{en-eq-953-5}[1,8]\,[1,4],\quad [2,8]\,[2,4],\quad [3,8]\,[3,4],\quad [5,8]\,[5,4],\quad [6,8]\,[6,4],\quad [7,8]\,[7,4]\tag{5}\]
which has type \Go{en-eq-925-14}{(14)} on \Go{en-f-FR2-381}{p. 381}. As before we readily find that applying the permutation \(S\) to \Go{en-eq-953-5}{(5)} gives the complex
\[[2,3]\,[1,4],\quad [3,1]\,[2,4],\quad [1,2]\,[3,4],\quad [5,8]\,[6,7],\quad [6,8]\,[5,7],\quad [7,8]\,[5,6]\]
of type \Go{en-eq-925-13}{(13)} on \Go{en-f-FR2-381}{p. 381}. Thus \(S\) takes the root \([4,5]\) into \([6,7]\). To sum up, we have the following representation for \(S\):
\[\EqKey{en-eq-953-6}S=\begin{pmatrix}{} [1,2], & [1,4], & [4,5], & \cdots \\{} [3,8], & [1,4], & [6,7], & \cdots \end{pmatrix}.\tag{6}\]

Given that the three digits 1, 2, 3 are on an equal footing and likewise the four digits 4, 5, 6, 7, we can easily state the result in general if we append the four digits 4, 5, 6, 7 together as a subscript to \(S\). This describes operation \Go{en-eq-953-3}{(3)} more clearly in a way that is immediately understandable. The notation \(S_{4,5,6,7}\) then specifies the permutation in question uniquely. The order of the four indices of course makes no difference, and we get all 35 permutations \(S\) by taking the 35 combinations of four digits from the series 1, 2, 3, \(\cdots\), 7. We read off the following general result at once from \Go{en-eq-953-3}{(3)} and \Go{en-eq-953-6}{(6)}: \emph{A permutation \(S_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}\) carries the root \([\mu,\nu]\) into itself if only one of the digits \(\mu\), \(\nu\) occurs in the quadruple \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\alpha_4\). If both digits \(\mu\), \(\nu\) occur in the quadruple \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\alpha_4\) or if neither of the digits \(\mu\), \(\nu\) occurs in it, then \([\mu,\nu]\) goes into \([\mu',\nu']\), where \(\mu\), \(\nu\), \(\mu'\), \(\nu'\) make up that quadruple or the remaining four of the eight digits, respectively.} It follows at once that \emph{all 35 permutations \(S\) have period 2.} We now generate the whole group \(\mathfrak{G}_{36\cdot 8!}\) simply by including the 35 cosets of the divisor \(\mathfrak{G}_{8!}\):
\[\mathfrak{G}_{36\cdot 8!}=\mathfrak{G}_{8!}+S^{(1)}\cdot\mathfrak{G}_{8!}+S^{(2)}\cdot\mathfrak{G}_{8!}+\cdots+S^{(35)}\cdot\mathfrak{G}_{8!}\tag{7}\]
where for brevity we have distinguished the 35 permutations \(S\) by superscripts.

To establish a few more formulas that we will need, it is convenient to write the permutation \(S_{4,5,6,7}\) also as \(S_{1,2,3,8}\), using the other four digits as indices. We do the same for any permutation \(S_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}\), so that the digit 8 always occurs as an index \NFolio{FR2}{395}in the second representation of the permutation. In this new representation, too, the order of the digits in the subscript makes no difference. Even the wording of the main theorem just established about the action of the permutations \(S\) stays the same when we use the second notation for our permutations. With this convention we can always write two distinct permutations \(S_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}\), \(S_{\alpha_1',\alpha_2',\alpha_3',\alpha_4'}\) so that their two subscripts have either two or three digits in common. Of course the two subscripts might have just one digit in common. But then we need only use the other available notation for one of the permutations to get one of the two cases stated, namely the one in which the two subscripts have three digits in common. In applying the main theorem we have just obtained, the indices 1, 2, 3, \(\cdots\), 8 are now on an equal footing again.

By \(T\) we mean the permutation of the divisor \(\mathfrak{G}_{8!}\) that corresponds to the permutation
\[\begin{pmatrix} 1, & 2, & 3, & 4, & 5, & 6, & 7, & 8 \\ \alpha_1, & \alpha_2, & \alpha_3, & \alpha_4, & \alpha_5, & \alpha_6, & \alpha_7, & \alpha_8 \end{pmatrix}\tag{8}\]
of the eight digits. Denote the permutation corresponding to a transposition of the two digits \(\mu\), \(\nu\) by \((\mu,\nu)\). We first record, in agreement with the second of the two theorems above, that
\[S_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}\cdot S_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}=1.\tag{9}\]
We also record the equation\Fn{Recall that in symbolic products of group elements the factors are to be read from right to left.}
\[\EqKey{en-eq-956-10}T\cdot S_{1,2,3,4}=S_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}\cdot T\tag{10}\]
which shows that the 35 permutations \(S\) are on an equal footing. We need not check equation \Go{en-eq-956-10}{(10)} for all 28 roots \(\xi\). Since the eight digits are on an equal footing, we need only check the three roots \([1,2]\), \([1,5]\), and \([5,6]\). The symbol \([\mu,\nu]\) of the first root has two digits in common with the quadruple 1, 2, 3, 4, the second has one in common, and the third has none. Here and in a moment we will repeatedly use the theorem just established on how the permutation \(S\) transforms the roots \([\mu,\nu]\). In fact, \([1,2]\) is taken into \([\alpha_3,\alpha_4]\) by the permutations on both sides of \Go{en-eq-956-10}{(10)}. Likewise, on both sides \([1,5]\) is taken into \([\alpha_1,\alpha_5]\) and \([5,6]\) into \([\alpha_7,\alpha_8]\). This establishes relation \Go{en-eq-956-10}{(10)}.

As already noted, when we combine two permutations \(S\) we need only distinguish whether the subscripts of the two \(S\) have three digits or two digits in common. In both cases it suffices \NFolio{FR2}{396}to consider one example, since the others, being on an equal footing with it, are dealt with in the same way. We record the two rules
\[\EqKey{en-eq-957-11}S_{1,2,3,5}\cdot S_{1,2,3,4}=S_{1,2,3,4}\cdot(4,5)\tag{11}\]
\[\EqKey{en-eq-957-12}S_{1,2,5,6}\cdot S_{1,2,3,4}=S_{1,2,7,8}\cdot(7,8)\cdot(5,6)\cdot(3,4)\cdot(1,2).\tag{12}\]
For rule \Go{en-eq-957-11}{(11)} it suffices to check the eight roots \([1,2]\), \([1,4]\), \([1,5]\), \([1,6]\), \([4,5]\), \([4,6]\), \([5,6]\), \([6,7]\). Each of them is indeed taken into one and the same root by the two permutations equated in \Go{en-eq-957-11}{(11)}. The last rule \Go{en-eq-957-12}{(12)} is also easy to prove.

\Head{\SecKey{3.2-s10}\HeadMark{3.2-h958}{§ 10. Simplicity of the Group of the Bitangent Equation}§ 10. Simplicity of the Group of the Bitangent Equation.}
To set up a composition series for the Galois group \(\mathfrak{G}_{36\cdot 8!}\) of the bitangent equation, we return to the decomposition
\[\EqKey{en-eq-959-1}\mathfrak{G}_{36\cdot 8!}=\mathfrak{G}_{8!}+S^{(1)}\cdot\mathfrak{G}_{8!}+S^{(2)}\cdot\mathfrak{G}_{8!}+\cdots+S^{(35)}\cdot\mathfrak{G}_{8!}\tag{1}\]
where the divisor \(\mathfrak{G}_{8!}\) is isomorphic to the symmetric permutation group of degree 8. The divisor \(\mathfrak{G}_{8!}\) in turn has one and only one\Fn{Apart, of course, from the divisors \(\mathfrak{G}_{1}\) and \(\mathfrak{G}_{8!}\) of the group \(\mathfrak{G}_{8!}\).} normal divisor \(\mathfrak{G}_{4\cdot 7!}\), isomorphic to the alternating permutation group of degree 8, and thus admits the decomposition
\[\EqKey{en-eq-959-2}\mathfrak{G}_{8!}=\mathfrak{G}_{4\cdot 7!}+U\cdot\mathfrak{G}_{4\cdot 7!}\tag{2}\]
where \(U\) is the permutation induced by an odd permutation of the eight digits, for example a transposition.

Now let \(\mathfrak{G}_{\mu}\) be any normal divisor of the whole group with order \(\mu\) greater than 1, so that it does not consist of the identity permutation alone. The intersection \(\mathfrak{D}(\mathfrak{G}_{\mu},\mathfrak{G}_{8!})\) is then a normal divisor of the group \(\mathfrak{G}_{8!}\) that either consists of the identity permutation alone or contains the divisor \(\mathfrak{G}_{4\cdot 7!}\). We record our first theorem: \emph{If the normal divisor \(\mathfrak{G}_{\mu}\) has a permutation besides the identity in common with \(\mathfrak{G}_{8!}\), it contains the group \(\mathfrak{G}_{4\cdot 7!}\).}

Suppose now that \(\mathfrak{G}_{\mu}\) contains the group \(\mathfrak{G}_{4\cdot 7!}\). Then \(\mathfrak{G}_{\mu}\) contains, for example, the permutation of the roots \(\xi\) that corresponds to the cyclic permutation of three digits \((6,5,4)\). Let the permutation of the \(\xi\) itself be denoted by the symbol \((6,5,4)\). As a normal divisor, \(\mathfrak{G}_{\mu}\) also contains all permutations conjugate to \((6,5,4)\), including, for instance,
\[S_{1,2,3,5}\cdot(6,5,4)\cdot S_{1,2,3,5}\tag{3}\]
since the permutation \(S_{1,2,3,5}\) has period 2. But by rule \Go{en-eq-956-10}{(10)} on \Go{en-f-FR2-395}{p. 395} we have
\[S_{1,2,3,5}\cdot(6,5,4)\cdot S_{1,2,3,5}=S_{1,2,3,5}\cdot S_{1,2,3,4}\cdot(6,5,4).\]
\NFolio{FR2}{397}Applying rule \Go{en-eq-957-11}{(11)} on \Go{en-f-FR2-396}{p. 396} to the product of the first two factors on the right, we find that \(\mathfrak{G}_{\mu}\) also contains the permutation \(S_{1,2,3,4}\cdot(4,\penalty300 5)\cdot(6,\penalty300 5,\penalty300 4)\) and so, since \((6,5,4)\) occurs in \(\mathfrak{G}_{\mu}\), it also contains \(S_{1,2,3,4}\cdot(4,\penalty300 5)\). Thus \(\mathfrak{G}_{\mu}\) contains every permutation of the system
\[S_{1,2,3,4}\cdot(4,5)\cdot\mathfrak{G}_{4\cdot 7!}=S_{1,2,3,4}\cdot\left((4,5)\cdot\mathfrak{G}_{4\cdot 7!}\right)=S_{1,2,3,4}\cdot\mathfrak{N}_{4\cdot 7!}\]
where for brevity we denote the coset in the last term of formula \Go{en-eq-959-2}{(2)} by \(\mathfrak{N}_{4\cdot 7!}\).

This result admits a substantial generalization. By \(T\) we mean the permutation of the divisor \(\mathfrak{G}_{8!}\) corresponding to the permutation
\[\EqKey{en-eq-962-4}\begin{pmatrix} 1, & 2, & 3, & 4, & 5, & 6, & 7, & 8 \\ \alpha_1, & \alpha_2, & \alpha_3, & \alpha_4, & \alpha_5, & \alpha_6, & \alpha_7, & \alpha_8 \end{pmatrix}\tag{4}\]
of the eight digits. We may choose \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\alpha_4\) arbitrarily and then still arrange the remaining digits \(\alpha_5\), \(\alpha_6\), \(\alpha_7\), \(\alpha_8\) so that permutation \Go{en-eq-962-4}{(4)} is even or odd, as we wish, and \(T\) belongs to \(\mathfrak{G}_{4\cdot 7!}\) or \(\mathfrak{N}_{4\cdot 7!}\), respectively. If we choose an even permutation \(T\), then
\[T^{-1}\cdot\mathfrak{N}_{4\cdot 7!}=\mathfrak{N}_{4\cdot 7!}\]
and since \(S_{1,2,3,4}\cdot\mathfrak{N}_{4\cdot 7!}\) and \(T\) occur in \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\mu}\) also contains the whole system of permutations
\[\EqKey{en-eq-962-5}T\cdot S_{1,2,3,4}\cdot T^{-1}\cdot\mathfrak{N}_{4\cdot 7!}=S_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}\cdot\mathfrak{N}_{4\cdot 7!}.\tag{5}\]
The right side of the equation follows from the left by rule \Go{en-eq-956-10}{(10)} on \Go{en-f-FR2-395}{p. 395}.

The permutation
\[S_{1,2,3,4}\cdot(4,6)\cdot(3,5)\cdot S_{1,2,3,4}\]
likewise belongs to the normal divisor \(\mathfrak{G}_{\mu}\), since it is conjugate to \((4,6)\cdot(3,5)\). By rule \Go{en-eq-956-10}{(10)} on \Go{en-f-FR2-395}{p. 395}, we can also write it as
\[S_{1,2,3,4}\cdot S_{1,2,5,6}\cdot(4,6)\cdot(3,5).\]
Applying rule \Go{en-eq-957-12}{(12)} on \Go{en-f-FR2-396}{p. 396} gives the form
\[\begin{aligned} &S_{1,2,7,8}\cdot(7,8)\cdot(3,4)\cdot(5,6)\cdot(1,2)\cdot(4,6)\cdot(3,5) \\ &\quad=S_{1,2,7,8}\cdot(1,2)\cdot(3,6)\cdot(4,5)\cdot(7,8). \end{aligned}\]
Since the permutation of the \(\xi\) multiplied by \(S_{1,2,7,8}\) on the right arises from an even permutation of the eight digits and hence belongs to the divisor \(\mathfrak{G}_{\mu}\), we also find \(S_{1,2,7,8}\), and therefore all the permutations of the system
\[\EqKey{en-eq-963-6}S_{1,2,7,8}\cdot\mathfrak{G}_{4\cdot 7!}\tag{6}\]
in the normal divisor \(\mathfrak{G}_{\mu}\). Earlier, from the occurrence of \(S_{1,2,3,4}\cdot\mathfrak{N}_{4\cdot 7!}\) in \(\mathfrak{G}_{\mu}\), we concluded that every system \(S_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}\cdot\mathfrak{N}_{4\cdot 7!}\) occurs in \(\mathfrak{G}_{\mu}\). In the same way, the fact that \NFolio{FR2}{398}system \Go{en-eq-963-6}{(6)} occurs now implies that all the permutations of the system \(S_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}\cdot\mathfrak{G}_{4\cdot 7!}\) occur in \(\mathfrak{G}_{\mu}\), where \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\alpha_4\) is any quadruple of digits in the series 1, 2, \(\cdots\), 8. Adding system \Go{en-eq-962-5}{(5)}, we have in \(\mathfrak{G}_{\mu}\) the system
\[S_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}\cdot\mathfrak{G}_{4\cdot 7!}+S_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}\cdot\mathfrak{N}_{4\cdot 7!}=S_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}\cdot\mathfrak{G}_{8!}\]
and thus have exhibited each coset on the right of \Go{en-eq-959-1}{(1)}. Along with \(S_{1,2,3,4}\cdot\mathfrak{G}_{8!}\) we get \(S_{1,2,3,4}\) itself and hence also
\[S_{1,2,3,4}\cdot(S_{1,2,3,4}\cdot\mathfrak{G}_{8!})=(S_{1,2,3,4}\cdot S_{1,2,3,4})\cdot\mathfrak{G}_{8!}=\mathfrak{G}_{8!}.\]
Thus \(\mathfrak{G}_{\mu}\) is the whole group. Combining this with the first theorem gives the second theorem: \emph{A normal divisor \(\mathfrak{G}_{\mu}\) that has at least one permutation besides the identity in common with the divisor \(\mathfrak{G}_{8!}\) is identical to the whole group.}

If there is to be a normal divisor \(\mathfrak{G}_{\mu}\) distinct from \(\mathfrak{G}_{1}\) and \(\mathfrak{G}_{36\cdot 8!}\), all its permutations apart from the identity must belong to the 35 cosets on the right of \Go{en-eq-959-1}{(1)}. But no permutation \(S_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}\) can occur in \(\mathfrak{G}_{\mu}\). For by \Go{en-eq-956-10}{(10)} on \Go{en-f-FR2-395}{p. 395} all 35 of these permutations are conjugate to one another, so if one of them occurs in the normal divisor \(\mathfrak{G}_{\mu}\), all 35 occur. Then it must also contain the permutation
\[S_{1,2,3,4}\cdot S_{1,2,3,5}\cdot S_{1,2,3,4}=(4,5)\]
[cf. \Go{en-eq-957-11}{(11)} on \Go{en-f-FR2-396}{p. 396}]. But this permutation belongs to the group \(\mathfrak{G}_{8!}\), contrary to our present assumption.

Thus \(\mathfrak{G}_{\mu}\) would have to contain a permutation
\[\EqKey{en-eq-965-7}S_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}\cdot U'\tag{7}\]
where \(U'\) is a nonidentity permutation of the divisor \(\mathfrak{G}_{8!}\). But then the normal divisor \(\mathfrak{G}_{\mu}\) also contains every permutation conjugate to \Go{en-eq-965-7}{(7)}:
\[\EqKey{en-eq-965-8}(T^{-1}\cdot S_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}\cdot T)\cdot(T^{-1}\cdot U'\cdot T).\tag{8}\]
By \Go{en-eq-956-10}{(10)} on \Go{en-f-FR2-395}{p. 395}, we can choose the permutation \(T\) from the divisor \(\mathfrak{G}_{8!}\) so that the permutation in the first parentheses in \Go{en-eq-965-8}{(8)} becomes \(S_{1,2,3,4}\). The second parentheses enclose a nonidentity permutation of the divisor \(\mathfrak{G}_{8!}\). Let us call it \(U\) and let it correspond to the nonidentity permutation of digits
\[\EqKey{en-eq-965-9}\begin{pmatrix} 1, & 2, & 3, & 4, & 5, & 6, & 7, & 8 \\ \alpha_1, & \alpha_2, & \alpha_3, & \alpha_4, & \alpha_5, & \alpha_6, & \alpha_7, & \alpha_8 \end{pmatrix}.\tag{9}\]
There is at least one digit \(i\) in the upper row \Go{en-eq-965-9}{(9)} for which \(\alpha_i\) is unequal to \(i\). This digit \(i\) occurs in one of the two quadruples
\[\EqKey{en-eq-965-10}1,2,3,4,\quad 5,6,7,8.\tag{10}\]
In the same quadruple there are three more digits, at least two of which are distinct from \(\alpha_i\). Choose one of these two and call it \(k\). \NFolio{FR2}{399}Then \((i,k)\) and \((\alpha_i,\alpha_k)\) are certainly distinct permutations, since \(\alpha_i\) is neither \(i\) nor \(k\). From \Go{en-eq-965-9}{(9)} we conclude that
\[U\cdot(i,k)\cdot U^{-1}=(\alpha_i,\alpha_k).\tag{11}\]

Along with \(S_{1,2,3,4}\cdot U\) the normal divisor contains the permutations
\[U^{-1}\cdot S_{1,2,3,4},\quad (i,k)\cdot S_{1,2,3,4}\cdot U\cdot(i,k),\]
the first of which is the inverse of \(S_{1,2,3,4}\cdot U\), while the second is conjugate to this substitution. Thus the normal divisor also contains
\[U^{-1}\cdot S_{1,2,3,4}\cdot(i,k)\cdot S_{1,2,3,4}\cdot U\cdot(i,k)\]
and hence
\[\EqKey{en-eq-966-12}S_{1,2,3,4}\cdot(i,k)\cdot S_{1,2,3,4}\cdot U\cdot(i,k)\cdot U^{-1}.\tag{12}\]
By \Go{en-eq-956-10}{(10)} on \Go{en-f-FR2-395}{p. 395} we have
\[S_{1,2,3,4}\cdot(i,k)=(i,k)\cdot S_{1,2,3,4}\]
since the digits \(i\), \(k\) belong to the same quadruple \Go{en-eq-965-10}{(10)}. The permutation \Go{en-eq-966-12}{(12)} occurring in \(\mathfrak{G}_{\mu}\) can therefore also be written as
\[(i,k)(S_{1,2,3,4})^2\cdot U\cdot(i,k)\cdot U^{-1}=(i,k)\cdot\left(U\cdot(i,k)\cdot U^{-1}\right)=(i,k)\cdot(\alpha_i,\alpha_k)\]
and since \((i,k)\neq(\alpha_i,\alpha_k)\) holds, it is a nonidentity permutation of the divisor \(\mathfrak{G}_{8!}\). This once again gives a contradiction. We therefore have the theorem: \emph{The Galois group of the bitangent equation has no proper normal divisor other than \(\mathfrak{G}_{1}\), so the group \(\mathfrak{G}_{36\cdot 8!}\) is simple.}

The principles of Galois theory (cf. \GoV{I}{en-f-FR1-383}{I, 383} ff.) therefore give us no such simplification as a reduction of the solution of the bitangent equation to a chain of solutions of \emph{several} resolvents with Galois groups of \emph{smaller} orders. In particular, a solution by means of cyclic equations is excluded.

Incidentally, the \emph{even} permutations of the roots \(\xi\) contained in the group \(\mathfrak{G}_{36\cdot 8!}\) necessarily form a normal divisor of it. Since the square of every permutation is even, and since \(\mathfrak{G}_{36\cdot 8!}\) contains permutations with periods \(>2\), that normal divisor is the whole group. We thus record one more theorem: \emph{The Galois group of the bitangent equation of the \(28\)th degree is contained as a divisor in the alternating permutation group of degree 28, so the discriminant of the equation is a perfect square in the base field.}

\NFolio{FR2}{400}\Head{\SecKey{3.2-s11}\HeadMark{3.2-h969}{§ 11. Transitivity of the Group of the Bitangent Equation}§ 11. Transitivity of the Group of the Bitangent Equation.}
The Galois group of the bitangent equation is certainly transitive, for already in the divisor \(\mathfrak{G}_{8!}\) there is a permutation taking the root \([1,2]\) into any prescribed root \([\mu,\nu]\). For the group to be at least doubly transitive, it is necessary and sufficient that among the permutations fixing \([1,2]\) there be one that takes the root \([1,3]\) into any prescribed root \([\mu,\nu]\) distinct from \([1,2]\). Now \([1,3]\) is taken by the permutation \((1,2)\), which fixes \([1,2]\), into the root \([2,3]\). But \(\mathfrak{G}_{8!}\) also contains permutations that leave \([1,2]\) unchanged and take \([1,3]\) into \([1,4]\), \([1,5]\), \([1,6]\), \([1,7]\), \([1,8]\), and take the root \([2,3]\) into \([2,4]\), \([2,5]\), \([2,6]\), \([2,7]\), \([2,8]\). In the divisor that leaves \([1,2]\) unchanged, \([1,3]\) is therefore certainly linked with all the roots \([1,\nu]\) and \([2,\nu]\) apart from \([1,2]\) (cf. \GoV{I}{en-f-FR1-332}{I, 332}). This divisor also contains a permutation that takes the first of the two sevens
\[\begin{gathered}{} [1,2],\quad [1,3],\quad [1,4],\quad [1,5],\quad [1,6],\quad [1,7],\quad [1,8], \\{} [1,2],\quad [4,5],\quad [3,4],\quad [3,5],\quad [1,6],\quad [1,7],\quad [1,8] \end{gathered}\]
into the second, so \([1,3]\) is linked with \([4,5]\). Finally, already in the intersection of this divisor with the group \(\mathfrak{G}_{8!}\), \([4,5]\) is linked with all \([\mu,\nu]\) that do not involve the digits 1 and 2. The \(\mathfrak{G}_{36\cdot 8!}\) cannot be triply transitive, since none of its permutations can take a syzygetic triple of roots into an azygetic one. \emph{The Galois group \(\mathfrak{G}_{36\cdot 8!}\) of the bitangent equation is exactly doubly transitive.}

If we adjoin one root of the bitangent equation, the other 27 roots satisfy an equation whose coefficients belong to the extended field. Its Galois group \(\mathfrak{G}\) is the divisor of the \(\mathfrak{G}_{36\cdot 8!}\) that belongs to the adjoined root in the sense of \GoV{I}{en-f-FR1-378}{I, 378} ff., and thus consists of all the permutations of the \(\mathfrak{G}_{36\cdot 8!}\) that leave the adjoined root unchanged. As we have seen, this group \(\mathfrak{G}\) is still transitive on the other 27 roots, \emph{so that the equation of the \(27\)th degree is irreducible over the extended field} [cf. \GoV{I}{en-f-FR1-373}{I, 373}]\Fn{In the paper ``Über die Doppeltangenten einer ebenen Kurve vierten Grades,''\Qm{52} Math. Ann., vol. 1, p. 129, C. F. \Sp{Geiser} established the theorem that a plane curve of the fourth degree can always be regarded as a section of a cone tangent to a surface of the third degree from a point on that surface. This gives an interesting connection between the 28 bitangents of the curve and the 27 straight lines of the surface of the third degree. From these arguments one can conclude that the Galois group of the equation of the \(27\)th degree on which the solution of the problem of the 27 straight lines on the surface of the third degree depends is isomorphic to the group of the equation of the \(27\)th degree considered in the text.}\Qt{52}{``On the bitangents of a plane curve of the fourth degree''}.

\NFolio{FR2}{401}If we adjoin two roots, the situation is different. The Galois group of the remaining equation of the \(26\)th degree is indeed intransitive, \emph{so that the equation becomes reducible.} A factor of the tenth degree splits off. Set equal to zero, it gives the equation of the tenth degree already obtained in \Go{en-eq-944-8}{(8)} on \Go{en-f-FR2-390}{p. 390},
\[\Phi(\xi)=0\tag{1}\]
with coefficients in the field extended by adjoining the two roots. The ten solutions give the roots that form syzygetic triples of roots with the two adjoined roots.

Finally, we point once more to the group \(\mathfrak{G}_{8!}\) that we have mentioned so often. As a divisor of the Galois group \(\mathfrak{G}_{36\cdot 8!}\) it has index 36. This group is singly transitive. Indeed, \(\mathfrak{G}_{8!}\) still links the root \([1,2]\) with all the roots \([\mu,\nu]\). But, for example, the divisor of \(\mathfrak{G}_{8!}\) belonging to \([1,2]\) does not link the root \([1,3]\) with \([4,5]\), so we have only single transitivity. Now let \(x_1\), \(x_2\), \(\cdots\), \(x_8\) denote the eight products of roots
\[\EqKey{en-eq-973-2}\left\{\begin{aligned} x_1&=[1,2]\cdot[1,3]\cdot[1,4]\cdot[1,5]\cdot[1,6]\cdot[1,7]\cdot[1,8], \\ x_2&=[2,1]\cdot[2,3]\cdot[2,4]\cdot[2,5]\cdot[2,6]\cdot[2,7]\cdot[2,8], \\ \hdotsfor{2} \end{aligned}\right..\tag{2}\]
The symmetric functions of these eight products are functions of the divisor \(\mathfrak{G}_{8!}\). As such, by Lagrange's theorem (\GoV{I}{en-f-FR1-379}{I, 379}), they can be expressed rationally in a suitably chosen function belonging to the \(\mathfrak{G}_{8!}\) that is itself a solution of an equation of the \(36\)th degree with coefficients in the original base field. Once we adjoin that root of this equation, the eight quantities \Go{en-eq-973-2}{(2)} become the solutions of an equation of the eighth degree without an affect, with coefficients in the field just extended.

\Head{\SecKey{3.2-s12}\HeadMark{3.2-h974}{§ 12. Real Bitangents of Real Curves of the Fourth Degree}§ 12. Real Bitangents of Real Curves of the Fourth Degree.}
Let the equation of our curve of the fourth degree without double points now have real coefficients, so that the base number field is real. With every complex solution \(\xi\) of the bitangent equation, the number \(\overline{\xi}\) complex conjugate to \(\xi\) is also a solution of that equation, so the nonreal bitangents come in conjugate pairs. Three syzygetic bitangents are characterized by equation \Go{en-eq-944-8}{(8)} on \Go{en-f-FR2-390}{p. 390}, whose coefficients are now real. Thus any syzygetic system of bitangents, or of roots \(\xi\) of the bitangent equation, gives another such system when we replace all the roots \(\xi\) at once by their conjugates. In the same way, of course, an azygetic system gives another azygetic system.

\NFolio{FR2}{402}To avoid using the word ``complex'' in two senses when discussing Steiner complexes, we do better to speak of ``conjugate imaginary'' bitangents or roots of the bitangent equation. A Steiner complex \(K\) gives another complex when we replace all its roots or bitangents \(\xi\) by their imaginary conjugates \(\overline{\xi}\). If this second complex is identical to the first, we call \(K\) a ``\emph{real complex}.'' Otherwise we speak of a pair of ``\emph{conjugate imaginary complexes}'' and call each an ``\emph{imaginary complex}.'' In a real complex a real tangent \(\xi\) can never be paired with a nonreal tangent \(\eta\). Otherwise the complex would contain the pair \(\xi\), \(\overline{\eta}\) as well as the pair \(\xi\), \(\eta\), yet two pairs of a complex never have a bitangent in common. So in a real complex two real tangents are paired, or an imaginary tangent \(\xi\) is paired with its conjugate \(\overline{\xi}\), or, thirdly, two imaginary tangents \(\xi\), \(\eta\) that are not conjugate are paired. In the third case the pair of bitangents \(\overline{\xi}\), \(\overline{\eta}\) conjugate to \(\xi\), \(\eta\) also occurs in the same complex.

An Aronhold seven, which we will denote by the symbol \(A\), likewise becomes a seven \(\overline{A}\) when all seven bitangents are replaced by their imaginary conjugates. We call it conjugate to \(A\). If \(\overline{A}=A\), we call \(A\) ``real,'' and otherwise ``imaginary.'' A real seven always contains an odd number of real bitangents, so it contains at least one.

We first ask whether all 28 bitangents can be imaginary. If so, choose any pair of conjugate imaginary tangents \(\xi\), \(\overline{\xi}\) and add a third bitangent \(\eta\) that forms an azygetic triple with the pair \(\xi\), \(\overline{\xi}\) and is likewise imaginary by assumption. The Steiner complex \(K\) belonging to the pair \(\xi\), \(\eta\) cannot contain \(\overline{\xi}\) (since otherwise \(\xi\), \(\eta\), \(\overline{\xi}\) would form a syzygetic triple) and so is distinct from its conjugate complex \(\overline{K}\) and hence nonreal. We write
\[\xi,\eta,\quad \xi_1,\eta_1,\quad \xi_2,\eta_2,\quad \xi_3,\eta_3,\quad \xi_4,\eta_4,\quad \xi_5,\eta_5\tag{\(K\)}\]
\[\overline{\xi},\overline{\eta},\quad \overline{\xi}_1,\overline{\eta}_1,\quad \overline{\xi}_2,\overline{\eta}_2,\quad \overline{\xi}_3,\overline{\eta}_3,\quad \overline{\xi}_4,\overline{\eta}_4,\quad \overline{\xi}_5,\overline{\eta}_5\tag{\(\overline{K}\)}\]
where, as always, \(\overline{\xi}_\nu\) is the imaginary conjugate of \(\xi_\nu\) and \(\overline{\eta}_\nu\) is the imaginary conjugate of \(\eta_\nu\).

Such a pair is either syzygetic or azygetic (cf. \Go{en-f-FR2-372}{p. 372}). In the first case \(K\) and \(\overline{K}\) have four bitangents in common, and the other 16 bitangents are all distinct. The four tangents that occur twice form two pairs in \(K\) and two in \(\overline{K}\). The two pairs of \(K\) turn into the pairs of \(\overline{K}\) when two tangents are interchanged. But as we already know, \NFolio{FR2}{403}\(\overline{\xi}\) does not occur in \(K\), and for that very reason \(\xi\) does not occur in \(\overline{K}\). Thus neither the pair \(\xi\), \(\eta\) nor \(\overline{\xi}\), \(\overline{\eta}\) includes any tangent that occurs twice. Since the last five pairs in \(K\) can still be reordered at will, we assume that \(\xi_1\), \(\eta_1\), \(\xi_2\), \(\eta_2\) are the tangents that occur twice. Could one of these tangents, say the one placed first and hence called \(\xi_1\), occur in one of the last three pairs of \(\overline{K}\)? Then let us order the tangents so that \(\overline{\xi}_3=\xi_1\). But then we would also have \(\xi_3=\overline{\xi}_1\), so the fourth pair \(\xi_3\), \(\eta_3\) would also be involved in the tangents occurring twice, contrary to our assumption. Hence the tangents \(\xi_1\), \(\eta_1\), \(\xi_2\), \(\eta_2\) must be identical, apart from order, to the tangents \(\overline{\xi}_1\), \(\overline{\eta}_1\), \(\overline{\xi}_2\), \(\overline{\eta}_2\). But we cannot have \(\xi_1=\overline{\xi}_1\), because we assumed there were no real tangents. Nor can we have \(\xi_1=\overline{\eta}_1\), since then we would have \(\eta_1=\overline{\xi}_1\), giving \(\overline{K}=K\). Thirdly, we cannot have \(\xi_1=\overline{\xi}_2\), since the second and third pairs of \(K\) would then become the second and third pairs of \(\overline{K}\) by interchanging \(\xi_1\) and \(\xi_2\), so that \(\eta_1=\overline{\eta}_1\) and the tangent would be real. The fourth assumption \(\xi_1=\overline{\eta}_2\) would lead to the same result. This argument shows that two conjugate syzygetic complexes cannot occur at all if all bitangents are assumed imaginary.

The only possibility left is that the pair \(K\), \(\overline{K}\) is azygetic. Each pair of tangents then contains one tangent that occurs in the other complex and a second that does not. Now \(\xi\) does not occur in the second complex \(\overline{K}\). Indeed, \(\xi\), being imaginary, is distinct from \(\overline{\xi}\). Further, \(\xi\neq\overline{\eta}\), since otherwise we would have \(\overline{K}=K\). Finally, \(\xi\) does not belong to any of the last five pairs of \(\overline{K}\), since \(\overline{\xi}\), \(\overline{\eta}\), \(\xi\) form an azygetic triple. Thus \(\eta\) occurs in \(\overline{K}\) (of course not in the first pair), and we can arrange the labels so that \(\eta=\overline{\eta}_1\) and consequently \(\eta_1=\overline{\eta}\). Of the third pair \(\xi_2\), \(\eta_2\), let \(\eta_2\) be the tangent that also occurs in \(\overline{K}\). Since the first two pairs are already taken and \(\eta_2\) clearly cannot occur in the pair \(\overline{\xi}_2\), \(\overline{\eta}_2\) either, we may put \(\eta_2=\overline{\eta}_3\) and hence \(\overline{\eta}_2=\eta_3\). Our two complexes are thus
\[\xi,\eta,\quad \xi_1,\overline{\eta},\quad \xi_2,\eta_2,\quad \xi_3,\overline{\eta}_2,\quad \cdots\tag{\(K\)}\]
\[\overline{\xi},\overline{\eta},\quad \overline{\xi}_1,\eta,\quad \overline{\xi}_2,\overline{\eta}_2,\quad \overline{\xi}_3,\eta_2,\quad \cdots.\tag{\(\overline{K}\)}\]
Now form the two complexes
\[\eta,\eta_2,\quad \cdots\tag{\(K'\)}\]
\[\overline{\eta},\overline{\eta}_2,\quad \cdots.\tag{\(\overline{K}'\)}\]
These complexes are distinct. For \(\overline{\eta}\) is neither \(\eta\) nor \(\eta_2\), and \(\overline{\eta}\) also cannot occur in any other pair of \(K'\), \NFolio{FR2}{404}since the triple \(\eta\), \(\overline{\eta}\), \(\eta_2\) would then be syzygetic, yet these tangents occur in three distinct pairs of \(K\) and hence give an azygetic triple by \Go{en-f-FR2-368}{p. 368}. Nor does \(\overline{\eta}_2\) occur in \(K'\), since \(\eta\), \(\eta_2\), \(\overline{\eta}_2\) is likewise an azygetic triple. Thus \(K'\) and \(\overline{K}'\) are a pair of conjugate ``syzygetic'' complexes, and as we already know, the assumption that all the bitangents are imaginary is incompatible with the existence of such a pair. This assumption is therefore untenable. Since we cannot have an odd number of imaginary bitangents, we get our first theorem: \emph{Among the 28 bitangents at least two are always real.}

We now prove that there are always at least four real bitangents. We denote the two real bitangents we know to exist by \(x\) and \(y\)\Fn{In the following arguments we will use Latin letters for real bitangents and Greek letters for imaginary ones.} and form the real complex \(K\) belonging to the pair \(x\), \(y\). The remaining five pairs of \(K\) are real, conjugate to themselves like \(\xi\), \(\overline{\xi}\), or conjugate to one another two at a time like \(\xi\), \(\eta\) and \(\overline{\xi}\), \(\overline{\eta}\). Since 5 is odd, at least one pair is real or conjugate to itself. If the pair is real, including \(x\), \(y\) gives us a syzygetic system of four real bitangents, and our assertion is already established. We thus have to assume that a pair \(\xi\), \(\overline{\xi}\) occurs, and we form the syzygetic triple of complexes
\[x,y,\quad \xi,\overline{\xi},\quad \cdots\tag{\(K_1\)}\]
\[x,\xi,\quad y,\overline{\xi},\quad \xi_1,\eta_1,\quad \cdots\tag{\(K_2\)}\]
\[x,\overline{\xi},\quad y,\xi,\quad \overline{\xi}_1,\overline{\eta}_1,\quad \cdots.\tag{\(\overline{K}_2\)}\]
Since \(K_2\) and \(\overline{K}_2\) are conjugate and have no common bitangents besides \(x\), \(\xi\), \(y\), \(\overline{\xi}\), all the other bitangents \(\xi_1\), \(\eta_1\), \(\cdots\) occurring in \(K_2\) and \(\overline{K}_2\) are imaginary. Now form the two conjugate complexes
\[x,\xi_1,\quad \xi,\eta_1,\quad \cdots\tag{\(K_3\)}\]
\[x,\overline{\xi}_1,\quad \overline{\xi},\overline{\eta}_1,\quad \cdots.\tag{\(\overline{K}_3\)}\]
The bitangent \(y\) does not occur in \(K_3\), hence does not occur in \(\overline{K}_3\) either, because otherwise \(x\), \(\xi\), \(y\) would form an azygetic triple by \Go{en-f-FR2-368}{p. 368}, which contradicts complex \(K_2\). For the same reason, in view of \(K_2\), the bitangent \(\xi\) cannot occur in \(\overline{K}_3\) nor \(\overline{\xi}\) in \(K_3\).

Suppose first that the two complexes \(K_3\), \(\overline{K}_3\) are syzygetic. Then \(\xi_1\) must occur in \(\overline{K}_3\) and \(\overline{\xi}_1\) in \(K_3\). By the structure of syzygetic complexes, \(\xi_1\) and \(\overline{\xi}_1\) are paired with the very same bitangent, \NFolio{FR2}{405}which is its own conjugate and hence real. Call it \(z\). This tangent \(z\) is distinct from \(x\) and \(y\) and must occur in \(K_1\), since by \Go{en-f-FR2-373}{p. 373} the complexes \(K_1\), \(K_2\), \(\overline{K}_2\) contain all 28 bitangents, and \(K_2\), \(\overline{K}_2\) contain only imaginary bitangents apart from \(x\), \(y\), as we know. In \(K_1\), \(z\) is paired with a real bitangent \(t\), so in the case of two syzygetic complexes \(K_3\), \(\overline{K}_3\) we have exhibited a syzygetic quadruple of real bitangents \(x\), \(y\), \(z\), \(t\).

But the complexes \(K_3\), \(\overline{K}_3\) can also form an azygetic pair. Then \(\xi_1\) does not occur in \(\overline{K}_3\). Since \(\xi\) does not occur in \(\overline{K}_3\) either, as we have already found, \(\eta_1\) occurs in \(\overline{K}_3\). The bitangent paired with \(\eta_1\) in \(\overline{K}_3\) then does not occur in \(K_3\) and is therefore imaginary. Call it \(\overline{\xi}_2\). If any real tangent occurs in the last three pairs, it is distinct from both \(x\) and \(y\). Call it \(z\). Just as above, it leads to a real syzygetic quadruple in \(K_1\). If the last three pairs of \(K_3\) contain only imaginary tangents, let the fourth pair of \(K_3\) be denoted by \(\xi_3\), \(\eta_3\). Since \(K_3\) is nonreal, \(\xi_3\) and \(\eta_3\) cannot be conjugate. If \(\xi_3\) is the bitangent that also occurs in \(\overline{K}_3\), we have
\[x, \xi_1,\quad \xi, \eta_1,\quad \xi_2, \overline{\eta}_1,\quad \xi_3, \eta_3,\quad \overline{\xi}_3, \eta_4,\quad \cdots\tag{\(K_3\)}\]
\[x, \overline{\xi}_1,\quad \overline{\xi}, \overline{\eta}_1,\quad \overline{\xi}_2, \eta_1,\quad \overline{\xi}_3, \overline{\eta}_3,\quad \xi_3, \overline{\eta}_4,\quad \cdots.\tag{\(\overline{K}_3\)}\]
The two last pairs \(\xi_5\), \(\eta_5\) and \(\overline{\xi}_5\), \(\overline{\eta}_5\) must then have a bitangent in common. But we cannot have \(\xi_5=\overline{\eta}_5\), since then \(\overline{\xi}_5=\eta_5\) would follow and we would have to have \(\overline{K}_3=K_3\). So either \(\xi_5=\overline{\xi}_5\) or \(\eta_5=\overline{\eta}_5\). In either case, then, there is a real bitangent, which we had better denote by \(z\), and starting from it we can finish the proof as above. \emph{Among the 28 bitangents at least four are always real and form a syzygetic quadruple.}

If there is at least one further real bitangent besides the four real bitangents of a syzygetic quadruple that we now know to exist, then we can show that there are eight real bitangents forming four pairs in a Steiner complex. We call the four real bitangents of the syzygetic quadruple first found \(x\), \(y\), \(v\), \(w\) and form the syzygetic triple of complexes
\[x, y,\quad v, w,\quad \cdots\tag{\(K_1\)}\]
\[x, v,\quad y, w,\quad \cdots\tag{\(K_2\)}\]
\[x, w,\quad y, v,\quad \cdots.\tag{\(K_3\)}\]
We prove the assertion indirectly. Assume that none of the three complexes \(K_1\), \(K_2\), \(K_3\) contains four real \NFolio{FR2}{406}pairs of tangents. So they are to contain at most three real pairs, or just the two shown, and from this we can derive a contradiction. In any case one of the three complexes has a further real pair, since together they contain all 28 bitangents and we have assumed there is a fifth real tangent. We may assume that \(K_1\) contains the third real pair \(p\), \(q\). This leaves three imaginary pairs in \(K_1\). Two of them may be conjugate imaginary, but there is certainly a pair \(\varrho\), \(\overline{\varrho}\) that is conjugate to itself, so we can write \(K_1\) more fully as
\[x, y,\quad v, w,\quad p, q,\quad \varrho, \overline{\varrho},\quad \cdots.\tag{\(K_1\)}\]
Let \(\xi\), \(\eta\) be any imaginary pair of \(K_2\):
\[x, v,\quad y, w,\quad \xi, \eta,\quad \cdots.\tag{\(K_2\)}\]
We can then show that \(\xi\) and \(\eta\) cannot be conjugate. Indeed, add the real complex
\[x, p,\quad y, q,\quad \cdots\tag{\(K_4\)}\]
that is syzygetic to \(K_1\) and azygetic to \(K_2\). One of the tangents \(\xi\), \(\eta\), say \(\xi\), occurs in \(K_4\), while the other, \(\eta\), does not. But if \(\eta\) were conjugate to \(\xi\), then along with \(\xi\) we would find \(\eta\) in the \emph{real} complex \(K_4\). Thus no imaginary pair conjugate to itself can occur in \(K_2\) or, by the same reasoning, in \(K_3\). The imaginary pairs in \(K_2\) and \(K_3\) are therefore conjugate two at a time, so three imaginary pairs in either complex are ruled out, and each contains four. There are thus six real and 22 imaginary tangents.

We write the azygetic pair of complexes \(K_2\), \(K_4\) more fully as
\[x, v,\quad y, w,\quad \xi, \eta,\quad \overline{\xi}, \overline{\eta},\quad \cdots\tag{\(K_2\)}\]
\[x, p,\quad y, q,\quad \xi, \zeta,\quad \overline{\xi}, \overline{\zeta},\quad \cdots\tag{\(K_4\)}\]
where \(\zeta\) does not occur in \(K_2\) and therefore cannot be \(\overline{\xi}\). Paired as it is with the imaginary tangent \(\xi\) in the real complex \(K_4\), it is a new imaginary tangent. The complex
\[\xi, \overline{\xi},\quad \eta, \overline{\eta},\quad \zeta, \overline{\zeta},\quad \cdots\tag{\(K_5\)}\]
is syzygetic to both \(K_2\) and \(K_4\) and therefore contains none of the six real bitangents \(x\), \(y\), \(v\), \(w\), \(p\), \(q\). Together \(K_5\) and the conjugate complexes
\[x, \xi,\quad v, \eta,\quad p, \zeta,\quad \cdots\tag{\(K_6\)}\]
\[x, \overline{\xi},\quad v, \overline{\eta},\quad p, \overline{\zeta},\quad \cdots\tag{\(\overline{K}_6\)}\]
form an azygetic triple. The three real bitangents \(y\), \(w\), \(q\) do not occur in \(K_6\) or \(\overline{K}_6\). Otherwise \(x\), \(y\), \(p\), or correspondingly \(v\), \(w\), \(x\), or finally \(p\), \(q\), \(x\) would form azygetic triples, which contradicts \(K_1\). Thus each of the complexes \(K_6\), \(\overline{K}_6\) is azygetic to \(K_1\), so \NFolio{FR2}{407}one tangent of the pair \(\varrho\), \(\overline{\varrho}\) occurring in \(K_1\), say \(\varrho\), occurs in \(K_6\). The other, \(\overline{\varrho}\), then occurs in \(\overline{K}_6\). Since no more real tangents are available, \(\varrho\) is paired in \(K_6\) with an imaginary tangent distinct from \(\overline{\varrho}\), which we denote by \(\sigma\). We then have
\[x, \xi,\quad v, \eta,\quad p, \zeta,\quad \varrho, \sigma,\quad \overline{\sigma}, \tau,\quad \cdots\tag{\(K_6\)}\]
\[x, \overline{\xi},\quad v, \overline{\eta},\quad p, \overline{\zeta},\quad \overline{\varrho}, \overline{\sigma},\quad \sigma, \overline{\tau},\quad \cdots\tag{\(\overline{K}_6\)}\]
where \(\tau\) and \(\overline{\tau}\) are conjugate imaginary tangents. Now only one pair of imaginary tangents \(\varkappa\), \(\lambda\) in \(K_6\) and its conjugate pair \(\overline{\varkappa}\), \(\overline{\lambda}\) in \(\overline{K}_6\) remain. Here the contradiction comes to light. One of the two tangents \(\varkappa\), \(\lambda\), say the one placed first, \(\varkappa\), must also occur in the pair \(\overline{\varkappa}\), \(\overline{\lambda}\). But since \(\varkappa\) differs from \(\overline{\varkappa}\), it would follow that \(\varkappa=\overline{\lambda}\) and hence \(\lambda=\overline{\varkappa}\). That is, \(K_6\) would be real, contrary to fact. We have thus proved the second theorem: \emph{If there is at least a fifth real bitangent besides the syzygetic quadruple of real bitangents, there are at least eight real bitangents forming four real pairs in a Steiner complex.}

We go one step further and ask what follows if a complex
\[x_1, y_1,\quad x_2, y_2,\quad x_3, y_3,\quad x_4, y_4,\quad x_5, y_5,\quad \cdots\tag{\(K_1\)}\]
contains at least five real pairs \(x_\nu\), \(y_\nu\). It can be shown that all 28 bitangents are then real. Suppose first that there is at least one imaginary pair \(\xi\), \(\overline{\xi}\), not counting the last pair of \(K_1\), which may itself be imaginary. The real complex \(K_2\) determined by this pair is syzygetic to \(K_1\), since neither tangent of the pair \(\xi\), \(\overline{\xi}\) occurs in \(K_1\). Thus \(K_1\) and \(K_2\) have four tangents in common that form two pairs both in \(K_1\) and in \(K_2\). The last pair of \(K_1\) cannot be among them, since otherwise the \emph{real} complex \(K_2\) would pair imaginary bitangents with real ones. Arrange the notation for the bitangents \(x\), \(y\) so that \(K_2\) is given by
\[x_1, x_2,\quad y_1, y_2,\quad \xi, \overline{\xi}\cdots.\tag{\(K_2\)}\]
Complete \(K_2\) to a syzygetic triple by the two conjugate complexes
\[x_1, \xi,\quad x_2, \overline{\xi},\quad \cdots\tag{\(K_3\)}\]
\[x_1, \overline{\xi},\quad x_2, \xi,\quad \cdots.\tag{\(\overline{K}_3\)}\]
Apart from the four tangents \(x_1\), \(x_2\), \(\xi\), \(\overline{\xi}\) just named, \(K_3\) and \(\overline{K}_3\) have no tangents in common. The other 16 bitangents of \(K_3\) and \(\overline{K}_3\) are therefore imaginary. But this is impossible, since \(K_3\) is azygetic to \(K_1\) and must therefore also contain three of the six real tangents \(x_3\), \(y_3\), \(x_4\), \(y_4\), \(x_5\), \(y_5\). \NFolio{FR2}{408}The assumption that there is even one imaginary tangent \(\xi\) outside \(K_1\) is therefore untenable.

But \(K_1\) could still have the form
\[x_1, y_1,\quad x_2, y_2,\quad x_3, y_3,\quad x_4, y_4,\quad x_5, y_5,\quad \eta, \overline{\eta}.\tag{\(K_1\)}\]
This too is ruled out, since the complex
\[x_1, \eta,\quad y_1, \overline{\eta},\quad \cdots\tag{\(K_4\)}\]
syzygetic to \(K_1\) could not be real and yet would have four real pairs, as only real bitangents are still available. We therefore have the third theorem: \emph{If a Steiner complex contains five pairs of real bitangents, all 28 bitangents are real.}

Finally, suppose that more than eight bitangents are real, but that some are nonreal. We can then start from the following syzygetic triple of complexes:
\[x_1, y_1,\quad x_2, y_2,\quad x_3, y_3,\quad x_4, y_4,\quad \cdots\tag{\(K_1\)}\]
\[x_1, x_2,\quad y_1, y_2,\quad z_1, z_2,\quad \cdots,\quad \cdots\tag{\(K_2\)}\]
\[x_1, y_2,\quad x_2, y_1,\quad \cdots,\quad \cdots,\quad \cdots.\tag{\(K_3\)}\]
Indeed, by the next-to-last theorem there is a complex \(K_1\), which here has two imaginary pairs besides, since not all 28 bitangents are assumed real. Since the triple \(K_1\), \(K_2\), \(K_3\) contains all 28 tangents, the ninth real tangent \(z_1\) occurs in \(K_2\) or \(K_3\), say in \(K_2\), and there it is paired with a tenth real tangent \(z_2\). Form the complex
\[x_1, z_1,\quad x_2, z_2,\quad \cdots\tag{\(K_4\)}\]
syzygetic to \(K_2\). It is azygetic to \(K_1\), since \(x_1\) occurs in \(K_1\) but \(z_1\) does not. Thus \(K_4\) must contain one bitangent from each of the pairs \(x_3\), \(y_3\) and \(x_4\), \(y_4\) of \(K_1\), say \(x_3\) and \(x_4\), so that we must write
\[x_1, z_1,\quad x_2, z_2,\quad x_3, z_3,\quad x_4, z_4,\quad \cdots.\tag{\(K_4\)}\]
The two bitangents \(z_3\), \(z_4\) do not occur in the complex \(K_1\), which is azygetic to \(K_4\). Neither do they occur in \(K_2\), since \(K_2\) and \(K_4\) are syzygetic and already have the four tangents \(x_1\), \(x_2\), \(z_1\), \(z_2\) in common. So \(z_3\), \(z_4\) occur in \(K_3\) in separate pairs. For otherwise \(x_1\), \(z_3\), \(z_4\) would be a syzygetic triple, contrary to complex \(K_4\). Hence \(K_3\) has the form
\[x_1, y_2,\quad x_2, y_1,\quad z_3, t_3,\quad z_4, t_4,\quad \cdots\tag{\(K_3\)}\]
with two further real tangents \(t_3\), \(t_4\). By our assumption, the four still missing are imaginary.

If we now repeat this argument for the triple
\[x_1, y_1,\quad x_2, y_2,\quad x_3, y_3,\quad x_4, y_4,\quad \cdots\tag{\(K_1\)}\]
\[x_1, y_2,\quad x_2, y_1,\quad z_3, t_3,\quad \cdots,\quad \cdots\tag{\(K_2'=K_3\)}\]
\[x_1, x_2,\quad y_1, y_2,\quad \cdots,\quad \cdots,\quad \cdots\tag{\(K_3'=K_2\)}\]
\NFolio{FR2}{409}we find that \(K_2\) also has four pairs of real bitangents. Thus we have the fourth theorem: \emph{If more than eight bitangents are real, without all 28 being real, there are 16 real bitangents that make up four real pairs in each of the three complexes of a syzygetic triple.}

This exhausts the possibilities. We sum up the results once more: \emph{For the real bitangents of a nonsingular plane curve of the fourth degree, only the following four cases are possible:}

I. \emph{Four real bitangents of a syzygetic quadruple.}

II. \emph{Eight real bitangents forming four pairs of a Steiner complex.}

III. \emph{Sixteen real bitangents forming four real pairs in each of the three complexes of a syzygetic triple.}

IV. \emph{All 28 bitangents real.}

\Head{\SecKey{3.2-s13}\HeadMark{3.2-h995}{§ 13. Proof That All Four Cases of Real Bitangents Occur}§ 13. Proof That All Four Cases of Real Bitangents Occur.}
We now ask whether all four cases of real bitangents that we have just found to be the only possible ones actually occur. We base the argument on the theorem (cf. \Go{en-3.2-s7}{§ 7}, \Go{en-f-FR2-382}{pp. 382} ff.) that given a system of seven chosen straight lines of the plane, we can calculate by rational means a curve of the fourth degree for which those seven lines form an Aronhold seven of bitangents. Some of the seven lines may be imaginary. But for the equation of the curve to be real, we must require that the conjugate of each imaginary line also occurs in the system. We therefore have to distinguish the following four cases.

I. One real line and three pairs of conjugate imaginary lines.

II. Three real lines and two pairs of conjugate imaginary lines.

III. Five real lines and one pair of conjugate imaginary lines.

IV. Seven real lines.

These four cases lead to exactly the four cases at the end of \Go{en-3.2-s12}{§ 12}, which will prove that each of them occurs. This is readily seen using the notation for bitangents by seven digits introduced on \Go{en-f-FR2-376}{p. 376}. We keep the original version, in which the seven tangents of the first Aronhold seven are denoted by one digit apiece and the other 21 tangents by pairs of digits. We need only choose the digits so that it is immediately clear which of the four cases just distinguished we have. In case I, then, we denote the seven \NFolio{FR2}{410}tangents of the given seven by \(1\), \(2\), \(\overline{2}\), \(3\), \(\overline{3}\), \(4\), \(\overline{4}\), in case II by \(1\), \(2\), \(3\), \(4\), \(\overline{4}\), \(5\), \(\overline{5}\), and so on.

I. Suppose the first case holds, with the given real Aronhold seven
\[1, 2, \overline{2}, 3, \overline{3}, 4, \overline{4}.\tag{\(A\)}\]
We form the complex \(K\) of type \Go{en-eq-925-14}{(14)} on \Go{en-f-FR2-381}{p. 381},
\[1, [1, 2],\quad \overline{2}, [2, \overline{2}],\quad 3, [2, 3],\quad \overline{3}, [2, \overline{3}],\quad 4, [2, 4],\quad \overline{4}, [2, \overline{4}]\tag{\(K\)}\]
and assert that its conjugate complex is given by
\[1, [1, \overline{2}],\quad 2, [\overline{2}, 2],\quad \overline{3}, [\overline{2}, \overline{3}],\quad 3, [\overline{2}, 3],\quad \overline{4}, [\overline{2}, \overline{4}],\quad 4, [\overline{2}, 4].\tag{\(\overline{K}\)}\]
First of all, we have a Steiner complex here since it is again of type \Go{en-eq-925-14}{(14)} on \Go{en-f-FR2-381}{p. 381}. The complex conjugate to \(K\) contains in its six pairs the bitangents \(1\), \(2\), \(\overline{3}\), \(3\), \(\overline{4}\), \(4\), and by a theorem on \Go{en-f-FR2-373}{p. 373} it is uniquely determined by these six of the seven tangents of the Aronhold seven \(A\). Thus \(\overline{K}\) is the complex conjugate to \(K\). If \(\overline{K}=K\), so that \(K\) were real, the pair \(2\), \([\overline{2}, 2]\), which has the tangent \([2, \overline{2}]\) in common with the pair \(\overline{2}\), \([2, \overline{2}]\), would be identical to that pair \(\overline{2}\), \([2, \overline{2}]\). But \(\overline{2}\neq 2\). So we have two conjugate imaginary complexes \(K\), \(\overline{K}\), which are clearly azygetic. The only bitangents the two complexes have in common are the six \(1\), \([2, \overline{2}]\), \(3\), \(\overline{3}\), \(4\), \(\overline{4}\). The tangents \([1, 2]\) and \([1, \overline{2}]\) are distinct, and since they correspond to one another in \(K\) and \(\overline{K}\), they are conjugate imaginary. Likewise, \([2, \overline{2}]\) and \([\overline{2}, 2]\) correspond to one another in \(K\) and \(\overline{K}\) and so are imaginary conjugates. Since they are equal, however, \([2, \overline{2}]\) is real. From \(\overline{K}\) we get \([\overline{2}, \overline{3}]\) as the conjugate of \([2, 3]\). But since \([2, 3]\) cannot occur in \(\overline{K}\), \([2, 3]\) and \([\overline{2}, \overline{3}]\) are distinct, so \([2, 3]\) is imaginary. In the same way we find that the bitangents \([2, \overline{3}]\), \([2, 4]\), \(\cdots\) are imaginary. Since the last three pairs of digits in \(A\) are clearly on an equal footing and we can interchange the two digits \(\nu\), \(\overline{\nu}\) of each pair, the theorem follows: \emph{In the first case we have four real bitangents}
\[\EqKey{en-eq-1002-1}1,\quad [2, \overline{2}],\quad [3, \overline{3}],\quad [4, \overline{4}]\tag{1}\]
\emph{and the other 24 are imaginary, which gives case I of \Go{en-3.2-s12}{§ 12}.} That we have obtained a syzygetic quadruple in \Go{en-eq-1002-1}{(1)} is shown by the Steiner complex formed according to the rule in \Go{en-eq-925-13}{(13)} on \Go{en-f-FR2-381}{p. 381}:
\[\begin{gathered} 1, [2, \overline{2}],\quad 2, [1, \overline{2}],\quad \overline{2}, [1, 2],\quad [3, \overline{3}], [4, \overline{4}], \\{} [3, 4], [\overline{3}, \overline{4}],\quad [3, \overline{4}], [\overline{3}, 4]. \end{gathered}\]
The real bitangents make up its first and fourth pairs.

II. Next we give the seven
\[1, 2, 3, 4, \overline{4}, 5, \overline{5}\tag{\(A\)}\]
\NFolio{FR2}{411}with three real tangents and two pairs of conjugate imaginary tangents. It is convenient here to work with the following three complexes
\[2, [1, 2],\quad 3, [1, 3],\quad 4, [1, 4],\quad \overline{4}, [1, \overline{4}],\quad 5, [1, 5],\quad \overline{5}, [1, \overline{5}]\tag{\(K_1\)}\]
\[1, [1, 4],\quad 2, [2, 4],\quad 3, [3, 4],\quad \overline{4}, [4, \overline{4}],\quad 5, [4, 5],\quad \overline{5}, [4, \overline{5}]\tag{\(K_2\)}\]
\[1, [1, \overline{4}],\quad 2, [2, \overline{4}],\quad 3, [3, \overline{4}],\quad 4, [\overline{4}, 4],\quad \overline{5}, [\overline{4}, \overline{5}],\quad 5, [\overline{4}, 5]\tag{\(\overline{K}_2\)}\]
which are of type \Go{en-eq-925-14}{(14)} on \Go{en-f-FR2-381}{p. 381}. The complex conjugate to \(K_1\) contains the six bitangents \(2\), \(3\), \(\overline{4}\), \(4\), \(\overline{5}\), \(5\) of the seven \(A\). By the theorem on \Go{en-f-FR2-373}{p. 373} these determine it uniquely, so it is identical to \(K_1\) and thus \(K_1\) is real. It follows that \([1, 2]\) and \([1, 3]\) are real, while \([1, 4]\) and \([1, \overline{4}]\) must be conjugate imaginary, as must \([1, 5]\) and \([1, \overline{5}]\). The theorem on \Go{en-f-FR2-373}{p. 373} already cited several times also shows that \(K_2\) and \(\overline{K}_2\) must be conjugate imaginary. As above, \([4, \overline{4}]\) is real, while \([4, 5]\) and \([\overline{4}, \overline{5}]\) are conjugate imaginary, as are \([4, \overline{5}]\) and \([\overline{4}, 5]\). The digits \(1\), \(2\), \(3\) are on an equal footing, as are the pairs of digits \(4\), \(\overline{4}\) and \(5\), \(\overline{5}\). So we record the result: \emph{In the second case there are eight real bitangents}
\[\EqKey{en-eq-1003-2}1,\quad 2,\quad 3,\quad [2, 3],\quad [3, 1],\quad [1, 2],\quad [4, \overline{4}],\quad [5, \overline{5}]\tag{2}\]
\emph{and twenty imaginary ones}
\[\left\{\begin{aligned} &4,\quad 5,\quad [1, 4],\quad [1, 5],\quad [2, 4],\quad [2, 5],\quad [3, 4],\quad [3, 5],\quad [4, 5],\quad [4, \overline{5}], \\ &\overline{4},\quad \overline{5},\quad [1, \overline{4}],\quad [1, \overline{5}],\quad [2, \overline{4}],\quad [2, \overline{5}],\quad [3, \overline{4}],\quad [3, \overline{5}],\quad [\overline{4}, \overline{5}],\quad [\overline{4}, 5], \end{aligned}\right.\tag{3}\]
\emph{with each pair of conjugates placed one below the other. We have thus reached case II of \Go{en-3.2-s12}{§ 12}.} So there must be a real Steiner complex in which the eight tangents \Go{en-eq-1003-2}{(2)} occur together as four pairs. This complex is
\[1, [2, 3],\quad 2, [3, 1],\quad 3, [1, 2],\quad [4, \overline{4}] [5, \overline{5}],\quad [4, 5], [\overline{4}, \overline{5}],\quad [4, \overline{5}], [\overline{4}, 5]\]
it belongs to type \Go{en-eq-925-13}{(13)} on \Go{en-f-FR2-381}{p. 381}.

III. In the third case we start from the seven
\[1, 2, 3, 4, 5, 6, \overline{6}\tag{\(A\)}\]
with five real bitangents and one pair of conjugate imaginary ones. We form the three complexes of type \Go{en-eq-925-14}{(14)} on \Go{en-f-FR2-381}{p. 381}:
\[2, [2, 1],\quad 3, [3, 1],\quad 4, [4, 1],\quad 5, [5, 1],\quad 6, [6, 1],\quad \overline{6}, [\overline{6}, 1]\tag{\(K_1\)}\]
\[1, [1, 6],\quad 2, [2, 6],\quad 3, [3, 6],\quad 4, [4, 6],\quad 5, [5, 6],\quad \overline{6}, [\overline{6}, 6]\tag{\(K_2\)}\]
\[1, [1, \overline{6}],\quad 2, [2, \overline{6}],\quad 3, [3, \overline{6}],\quad 4, [4, \overline{6}],\quad 5, [5, \overline{6}],\quad 6, [6, \overline{6}].\tag{\(\overline{K}_2\)}\]
The complex conjugate to \(K_1\) contains the six bitangents \(2\), \(3\), \(4\), \(5\), \(\overline{6}\), \(6\) of the Aronhold seven \(A\) and is therefore identical to \(K_1\). That is, \(K_1\) is real. Similarly, we see that \(\overline{K}_2\) is conjugate \NFolio{FR2}{412}to \(K_2\). The rest of the argument proceeds as in the two preceding cases. The result is as follows: \emph{In the third case there are sixteen real bitangents}
\[\begin{gathered} 1,\quad 2,\quad 3,\quad 4,\quad 5 \\{} [1, 2],\quad [1, 3],\quad [1, 4],\quad [1, 5],\quad [2, 3],\quad [2, 4],\quad [2, 5],\quad [3, 4],\quad [3, 5],\quad [4, 5], \\{} [6, \overline{6}], \end{gathered}\]
\emph{while the other twelve bitangents are conjugate imaginary in pairs:}
\[\begin{gathered} 6,\quad [1, 6],\quad [2, 6],\quad [3, 6],\quad [4, 6],\quad [5, 6], \\ \overline{6},\quad [1, \overline{6}],\quad [2, \overline{6}],\quad [3, \overline{6}],\quad [4, \overline{6}],\quad [5, \overline{6}]. \end{gathered}\]
\emph{This realizes case III of \Go{en-3.2-s12}{§ 12}.} Here we must be able to exhibit a syzygetic triple of complexes with four real pairs and two mutually conjugate imaginary pairs of tangents in each complex. One such triple is
\[\begin{gathered} 1, 2,\quad [1, 3], [2, 3],\quad [1, 4], [2, 4],\quad [1, 5], [2, 5],\quad [1, 6], [2, 6],\quad [1, \overline{6}], [2, \overline{6}], \\ 3, 4,\quad [1, 3], [1, 4],\quad [2, 3], [2, 4],\quad [5, 3], [5, 4],\quad [3, 6], [4, 6],\quad [3, \overline{6}], [4, \overline{6}], \\{} [1, 2], [3, 4],\quad [1, 3], [2, 4],\quad [1, 4], [2, 3],\quad 5, [6, \overline{6}],\quad 6, [5, \overline{6}],\quad \overline{6}, [5, 6]. \end{gathered}\]
The first two complexes are of type \Go{en-eq-925-14}{(14)} on \Go{en-f-FR2-381}{p. 381}, while the third complex belongs to type \Go{en-eq-925-13}{(13)} on \Go{en-f-FR2-381}{p. 381}. Incidentally, permuting the digits \(1\), \(2\), \(3\), \(4\), \(5\) gives us further syzygetic triples that serve the same purpose.

IV. The last case is immediate. If seven \emph{real} lines are given as the seven bitangents of an Aronhold seven, then all 28 bitangents are real. For by \Go{en-f-FR2-382}{pp. 382} ff. they are calculated from those seven by \emph{rational} operations. \emph{Thus all four cases of real bitangents of real plane curves of the fourth degree found possible in \Go{en-3.2-s12}{§ 12} actually occur.} The preceding lines, incidentally, fall well short of showing that a real Aronhold seven exists for every real curve of the fourth degree. We therefore do not claim that the real bitangents and the imaginary pairs can be set out in the way given above for \emph{every} real curve of the fourth degree.

Finally, note that the reality of a bitangent does not yet imply that both its points of contact are real. These depend in turn on a real quadratic equation, which may have real or complex conjugate solutions. In this respect the ``Klein curve of the fourth degree'' obtained by setting the quartic form \Go{en-eq-503-5}{(5)} on \Go{en-f-FR2-198}{p. 198} equal to zero,
\[z_1^3z_2+z_2^3z_3+z_3^3z_1=0\tag{4}\]
\NFolio{FR2}{413}is instructive. There are at least four real bitangents. Let one of them be given by
\[a_1z_1+a_2z_2+a_3z_3=0.\tag{5}\]
The six substitutions
\[z_1'=\varepsilon^{3\nu}z_1,\quad z_2'=\varepsilon^{5\nu}z_2,\quad z_3'=\varepsilon^{6\nu}z_3,\quad \nu=1, 2, 3, \cdots, 6\]
where \(\varepsilon\) is the primitive seventh root of unity \(e^{\frac{2i\pi}{7}}\), take it into six bitangents conjugate imaginary in pairs,
\[a_1\varepsilon^{3\nu}z_1+a_2\varepsilon^{5\nu}z_2+a_3\varepsilon^{6\nu}z_3=0.\tag{6}\]
The Klein curve thus has four real bitangents and twelve pairs of conjugate imaginary bitangents. The equations of the real bitangents are easy to give. Direct calculation shows that the following equation holds identically:
\[\EqKey{en-eq-1006-7}\begin{gathered} -7(z_1^3z_2+z_2^3z_3+z_3^3z_1)= \\ (z_1+z_2+z_3)\cdot\prod\left((\varepsilon+\varepsilon^6-2)z_1+(\varepsilon^4+\varepsilon^3-2)z_2+(\varepsilon^2+\varepsilon^5-2)z_3\right) \\ +7\left(z_1^2+z_2^2+z_3^2+3(z_2z_3+z_3z_1+z_1z_2)\right)^2, \end{gathered}\tag{7}\]
where the product runs over the three linear factors obtained from the one shown by cyclically permuting \(z_1\), \(z_2\), \(z_3\). The four linear factors in the first term on the right of \Go{en-eq-1006-7}{(7)}, set equal to zero, give the four real bitangents. The quadratic form in the last term of \Go{en-eq-1006-7}{(7)} gives the conic through the eight points of contact of the bitangents of the real syzygetic quadruple. As a glance at \Go{en-fig-FR2_198.25}{Fig. 25} on \Go{en-f-FR2-198}{p. 198} already shows, the real Klein curve has only three bitangents with real points of contact. The fourth real bitangent
\[z_1+z_2+z_3=0\]
the line at infinity in the plane of \Go{en-fig-FR2_198.25}{Fig. 25}, has the two complex conjugate points of contact
\[\left(1, e^{\frac{2i\pi}{3}}, e^{\frac{4i\pi}{3}}\right),\quad \left(1, e^{\frac{4i\pi}{3}}, e^{\frac{2i\pi}{3}}\right).\]

The various shapes of real curves of the fourth degree were studied in detail by \Sp{Zeuthen}\Fn{``Sur les différentes formes des courbes du quatrième ordre,''\Qm{53} Math. Ann., vol. 7 (1874).}\Qt{53}{``On the different forms of curves of the fourth order''}. \Sp{Klein}\Fn{``Über den Verlauf der Abelschen Integrale bei den Kurven vierten Grades,''\Qm{54} § 5, Math. Ann., vol. 10 (1876), or ``Ges. Abh.'' II, 111.}\Qt{54}{``On the course of the Abelian integrals for curves of the fourth degree''} found a direct visual approach to the subject by starting with a curve of the fourth degree that splits into two intersecting ellipses and applying to it the ``process of resolving the double points.'' For example, take ordinary rectangular \NFolio{FR2}{414}coordinates \(x\), \(y\) and start from the two congruent crossing ellipses
\[\begin{aligned} \varphi&=b^2x^2+a^2y^2-1=0, \\ \psi&=a^2x^2+b^2y^2-1=0 \end{aligned}.\]
If \(\delta\) is a very small real number, then the equation
\[\varphi\cdot\psi-\delta=0\]
gives a ``belt curve'' with two components or a ``curve with four components,'' as shown in \Go{en-fig-FR2_414.32}{Fig. 32} and \Go{en-fig-FR2_414.33}{Fig. 33}, according as \(\delta\) is positive or negative. In the first case there are four real tangents with real points of contact. The curve with four components is the extreme case of 28 real bitangents. For the other curve shapes obtainable by Klein's method, see the paper cited.

\Figs{\OneFig{FR2_414.32}{32}}
\Figs{\OneFig{FR2_414.33}{33}}
\selectlanguage{english}\frenchspacing
\UnitStart{X}{INDEX}{Index}
\Source{Braunschweig: Vieweg, 1926, pp.~415--418}
\PaperTitle{\NFolio{FR2}{415}Index.}
\Center{[A dash repeats the headword. The numbers give the page. Under each headword the references are in ascending page order.]}
\Sp{Absolute invariant} of a group 14.

\Sp{Similar substitutions} 3.

\Sp{Similarity substitution} 2.

\Sp{Equianharmonic case} for plane curves of the third degree 339.

\Sp{Equivalence} of points under a group 33, 47.

\Sp{Aronhold invariants} of the ternary cubic form 342.

\Sp{Aronhold's theorems} on constructing a curve of the fourth degree 382, 388.

\Sp{Aronhold sevens} of bitangents 373.

\Sp{Associative law} for substitutions 3.

\Sp{Azygetic quadruples} of bitangents 369.

\Sp{Azygetic systems} of bitangents 369.

\Sp{Azygetic triples} of bitangents 368. --- --- of Steiner complexes 373.

\Sp{Path curve} of a substitution 28.

\Sp{Bilinear forms}, Klein's --- 300, 302.

\Sp{Brill--Noether reciprocity theorem} 262.

\Sp{Bring's equation} of the fifth degree 116, 146. Transcendental solution of --- --- 117. \Sp{Splitting field} of --- --- 120.

\Sp{Bring's curve} 121. Parametric representation of --- --- 126.

\Sp{Brioschi's resolvent} of the general equation of the fifth degree 152.

\Sp{Characteristic equation} of a substitution 5.

\Sp{Determinant} of a substitution 2.

\Sp{Diagonal surface} of \Sp{Clebsch} 123.

\Sp{Diagonal equation} of the fifth degree 63, 151.

\Sp{Diametral symmetry} 44.

\Sp{Dihedral group} 37.

\Sp{Differential equations} for solving the form problem of the Valentiner group 301.

\Sp{Diophantine equation} for polyhedral groups 34.

\Sp{Domain of discontinuity} of a group 47. --- of the modular group 81, 83.

\Sp{Bitangents} of plane curves of the fourth degree 357 ff., their number 363. Reality of the --- 401 ff.

\Sp{Bitangent equation} 389.

\Sp{Rotations of the sphere}, represented analytically 30.

\Sp{Net of triangles} of the modular group 80.

\Sp{Duality transformations} in space 325.

\Sp{Elliptic substitution} 26.

\Sp{Permitted modification} of a domain of discontinuity 48.

\Sp{Extension} of polyhedral groups 45. --- of the modular group 78. --- of the Valentiner group 270.

\Sp{System of factors} of a group invariant 15.

\Sp{Fixed point} of a substitution 5.

\Sp{Surface of the third degree}, problem of the 27 lines 400.

\Sp{Form problem} of a finite group 20. Algebraic significance of ---s 22. --- of the icosahedral group 55. --- of the modular group 89. --- of \Sp{Klein}'s \NFolio{FR2}{416}group 211. --- of the Valentiner group 295.

\Sp{System of forms} of the icosahedral group 55. --- of Klein's group 206, in octahedral coordinates 208. --- of the Valentiner group by invariant processes 280, by forming products 284.

\Sp{Fundamental polygon} 47.

\Sp{Equation}, characteristic for a substitution 5. ---, Diophantine for the polyhedral groups 34. Jacobi --- 71. Bring's --- of the fifth degree 116. Hermite's --- of the fifth degree 116. General --- of the seventh degree with a group \(\mathfrak{G}_{168}\) 222. General --- of the sixth degree 300.

\Sp{Gordan's theorem} on the affect of equations of the seventh degree 225.

\Sp{Largest cyclic divisor} of a group 33.

\Sp{Ground forms} of the icosahedral group 53.

\Sp{Group} of linear substitutions 12. Cyclic --- 36. \Sp{Hamiltonian} --- 51. Pure --- 51. Klein's --- 188. --- of the equation of triples of the ninth degree 355. --- of the bitangent equation 391.

\Sp{Belt curve} of the fourth degree 414.

\Sp{Hamiltonian group} 51.

\Sp{Harmonic perspectivity} 166.

\Sp{Harmonic polar} for a plane curve of the third degree 340.

\Sp{Harmonic case} for a plane curve of the third degree 291, 338.

\Sp{Principal surface} for the general equation of the fifth degree 139.

\Sp{Principal function} (modular function) of the fifth level 97.

\Sp{Principal equation} of the fifth degree 64, 139. Families of ---s of the fifth degree 145.

\Sp{Principal congruence group} of the \(n\)th level in the modular group 91. --- of the fifth level in the modular group 93. --- of the seventh level in the modular group 182, its domain of discontinuity 185.

\Sp{Hermite's equation} of the fifth degree 116.

\Sp{Hermite's solution} of the equation of the fifth degree 147.

\Sp{Hessian group} \(\mathfrak{G}_{216}\) 290, 337.

\Sp{Hesse normal form} of the ternary cubic form 335.

\Sp{Hessian curve} of the plane curve of the third degree 333.

\Sp{Hyperbolic substitution} 26.

\Sp{Hypergeometric differential equation} for the modular group 90.

\Sp{Identity connex} 308.

\Sp{Identity substitution} 3.

\Sp{Icosahedral forms} for the Valentiner group 266, 272.

\Sp{Icosahedral equation} 56.

\Sp{Icosahedral group} 41. Generation and normal representation of the --- 42. Decomposition of the --- 43. Ternary form of the --- 162.

\Sp{Icosahedral conics} for the Valentiner group 267.

\Sp{Icosahedral coordinates} for the Valentiner group 263, 286. Symmetric --- --- 289.

\Sp{Icosahedral tessellation of the sphere} 47.

\Sp{Modulus of the integral} \(k^2(\omega)\) as principal function 105.

\Sp{Invariants} of a substitution 7. --- of a group of linear substitutions 14. Existence of --- of a group 16. Rule for forming --- of a group 17. Existence of relative --- 19. --- of the icosahedral group 53. --- of Klein's group 204, 206, in octahedral coordinates 208. --- of the sixth degree of the Valentiner group 269.

\Sp{Inverse substitution} 4.

\Sp{Inversion} in a circle 45.

\Sp{Circle of inversion} 45.

\Sp{Jacobi equation} 71. --- --- of the sixth degree 169. --- --- of the eighth degree 222.

\Sp{Canonical coordinates} for the Valentiner group 291. --- --- for the plane curve of the third degree 291, 340.

\Sp{Continued fraction expansion} of the substitutions of the modular group 83.

\Sp{Klein's bilinear forms} 300, 302.

\Sp{Klein's group} 182, 188. Cyclic and other divisors of --- --- 184. --- --- in octahedral coordinates 189. Generation of --- --- 193. --- --- in inflection triangle coordinates 199.

\Sp{Klein's connexes} 300.

\NFolio{FR2}{417}\Sp{Klein's solutions} of the equation of the fifth degree 156, 159.

\Sp{Commensurable groups} 102.

\Sp{Commutative substitutions} 3.

\Sp{Congruence groups} of the fifth level in the modular group 94. --- of the seventh level in the modular group 182. --- of the third level for the Valentiner group 247. --- of the third level for equations of triples 353.

\Sp{Connex}, Klein's ---es 300. Class and order of a --- 308. Identity --- 308.

\Sp{Covariants} for groups of linear substitutions 15. --- of the ternary cubic form 330.

\Sp{Circular transformation} 27.

\Sp{Kronecker's solution} of the equation of the fifth degree 170.

\Sp{Kronecker's theorem} on resolvents with one parameter 179.

\Sp{Rotations of the sphere}, represented analytically 30.

\Sp{Tessellation of the sphere}, icosahedral 47.

\Sp{Linear forms}, conjugate for the Valentiner group 274.

\Sp{Linearly polymorphic functions} of a given signature 231.

\Sp{Line coordinates}, their introduction for the Valentiner group 300. --- in space 323.

\Sp{Loxodromic substitution} 26.

\Sp{Lüroth's theorem} 171.

\Sp{Matrix} of a substitution 2.

\Sp{Modular equations} of elliptic functions 328.

\Sp{Modular form} 84. ---s \(g_2\), \(g_3\), \(\Delta\) 87.

\Sp{Modular function} 84. --- \(J(\omega)\) 85. ---s of the fifth level 97.

\Sp{Modulus equation} 88.

\Sp{Modular group} 76. Homogeneous --- 78. Extended --- 78. Net of triangles of the --- 80. Domain of discontinuity of the --- 81. Generation of the --- 82. Form problem of the --- 89.

\Sp{Multiplicative substitution} 2, 11.

\Sp{Multipliers} of a substitution 2, 7.

\Sp{Level line} of a substitution 28.

\Sp{Normal form} of a substitution 11.

\Sp{Normal curve} of the forms \(\varphi\) for the Valentiner group 259.

\Sp{Octahedral forms} for Klein's group 201. --- for the Valentiner group 276.

\Sp{Octahedral group} 39.

\Sp{Octahedral conics} for the Valentiner group 277.

\Sp{Octahedral coordinates} for the Valentiner group 263.

\Sp{Parabolic substitution} 26.

\Sp{Pentahedral coordinates} in space 121.

\Sp{Perspectivity}, harmonic 166.

\Sp{Pole} of a substitution 5.

\Sp{Polyhedral groups} 36, 41. Extended --- 45. Homogeneous --- 50.

\Sp{Polymorphic functions} of a given signature 231.

\Sp{Product} of two substitutions 3.

\Sp{Projection}, stereographic 29.

\Sp{Quadrimodular substitution} 241.

\Sp{Quaternary collineation group} for the general equation of the seventh degree 326.

\Sp{Quaternion group} 51.

\Sp{Relative invariant} of a group 14.

\Sp{Resolvent} of the fifth degree of the icosahedral equation 61, 63. --- of the sixth degree of the icosahedral equation 69, 70. --- of the sixth degree of Bring's equation 129. Hermite's --- of the equation of the fifth degree 147. Brioschi's --- of the equation of the fifth degree 152. Kronecker's --- of the equation of the fifth degree 170. ---s with one parameter 177. General and special ---s of the seventh degree for Klein's group 211, 215, 217. ---s of the eighth degree for Klein's group 221. Special --- of the sixth degree for the Valentiner group 258, 298. General --- of the sixth degree for the Valentiner group 296.

\Sp{Reciprocity theorem} of \Sp{Brill} and \Sp{Noether} 262.

\Sp{Riemann--Roch theorem} 262.

\Sp{Sextactic points} on the curve of the fourth degree of Klein's group 195. --- --- of the first and second kinds for the curve of the sixth degree of the Valentiner group 281.

\NFolio{FR2}{418}\Sp{Signature} of a plane or of a Riemann surface 231.

\Sp{Singular coordinates} for the plane curve of the third degree 336.

\Sp{Singular substitution} 2.

\Sp{Special functions} on a Riemann surface 262.

\Sp{Special division equation} of the \(\wp\)-function for the third degree of division 347.

\Sp{Reflection} in a circle 45.

\Sp{Stereographic projection} 29.

\Sp{Steiner complexes} of bitangents 366.

\Sp{Substitution}, homogeneous linear with \(n\) variables 2. ---s, singular and nonsingular 2. Multiplicative --- 2. Identity --- 3. Commuting or commutative ---s 3. Similar ---s 3. Inverse --- 4. Normal form of a --- 11. Multiplicative --- 11. Homogeneous and inhomogeneous --- 25. Elliptic, parabolic, loxodromic ---s 26. ---s of the first and second kinds 44.

\Sp{Law of symmetry} 85.

\Sp{Circle of symmetry} of a reflection 45.

\Sp{Syzygetic quadruples} of bitangents 369.

\Sp{Syzygetic pencil} of curves of the third degree 290, 336.

\Sp{Syzygetic triples} of bitangents 368. --- --- of Steiner complexes 373.

\Sp{Division equations} of elliptic functions 328.

\Sp{Ternary cubic forms} and their covariants 330.

\Sp{Tetrahedral equation} 339.

\Sp{Tetrahedral group} 38, 338. System of forms of the --- 339.

\Sp{Transformation} of a substitution 6. --- by reciprocal radii 45.

\Sp{Transformation equations} of elliptic functions 328.

\Sp{Transcendental solution} of the icosahedral equation and its resolvents 99.

\Sp{Transcendental solution} of Bring's equation 117. --- --- of the form problem of Klein's group 232, 234, 240. --- --- of the form problem of the Valentiner group 311.

\Sp{Equation of triples} 349. Group of the --- of the ninth degree 355. Real ---s of the ninth degree 356.

\Sp{Uniformizing variable} of the icosahedral equation 98. --- --- for Klein's group 231. --- --- for the Valentiner group 313. --- --- of the plane curve of the third degree 344.

\Sp{Unimodular substitution} 25.

\Sp{Valentiner group}, first definition 263. --- in octahedral coordinates 265. Generation of the --- 267, 271. --- in icosahedral coordinates 286.

\Sp{Commuting substitutions} 3.

\Sp{Four-group} 37.

\Sp{Curve with four components}, of the fourth degree 414.

\Sp{Complete family} of special functions on a Riemann surface 262.

\Sp{Weierstrass normal integral} of the first kind 345.

\Sp{Inflection triangles} for the curve of the fourth degree of Klein's group 210.

\Sp{Inflection triangle coordinates} for Klein's group 197.

\Sp{Trilaterals of inflection lines} of the plane curve of the third degree 334.

\Sp{Inflection lines} of the plane curve of the third degree 334.

\Sp{Points of inflection} of the plane curve of the third degree 334.

\Sp{Wiman's theorem} 315.

\Sp{Root functions} on a Riemann surface with \(p=1\) 261.

\Sp{Composition} of substitutions 3. --- of rotations of the sphere 32.

\Sp{Mixed forms} for the Valentiner group 300.

\Sp{Cyclic groups} 36.

\Volume{III}{1}
\input{v3_figures_en}
\selectlanguage{english}\frenchspacing
\clearpage\AtKey{\Here-1}\BookStart{Volume III\\ Algebraic Numbers}{III. Algebraic Numbers (1928)}
\UnitStart{V}{PREFACE}{Preface}
\Source{Braunschweig: Vieweg, 1928, pp.~III--IV}
\PaperTitle{\NFolio{FR3}{III}Preface.}
The second volume of my work on algebra is devoted chiefly to the theory of the general equations of the fifth and sixth degrees and thus moves in the field of \Sp{Felix Klein}'s algebraic researches. This last volume takes up in detail the case of equations with numerical coefficients, specifically rational ones, and so leads into the theory of numbers. But I by no means offer a comprehensive textbook on the theory of numbers here. I take up only those parts of the theory of numbers that are of importance for algebra and lie at its foundations. Even here I have let the aim of my exposition, which I will specify more closely a little further on, guide both my choice of topics and the extent to which I had to pursue them to reach that aim.

True to a remark I made in the preface to the first volume, I have followed \Sp{Richard Dedekind} in my basic views on the theory of numbers. The excellent papers that Mr. \Sp{Öystein Ore} has published in the last few years have been of very great help to me here. Only in dealing with the relative case have I borrowed anything at all from Kronecker's methods, and then only in passing.

I had, I believe, originally counted on giving an account of \Sp{Leopold Kronecker}'s two well-known theorems on Abelian fields relative to the rational field and to an imaginary quadratic field, as well as of the modern theory of the class field. I have now been able to forgo this in favor of other topics, since we have today two exceedingly valuable treatments of this hitherto rather inaccessible subject. One is Mr. \Sp{Rudolf Fueter}'s penetrating two-volume work ``Vorlesungen über die singulären Moduln und die komplexe Multiplikation der elliptischen Funktionen''\Qm{1}\Qt{1}{``Lectures on Singular Moduli and the Complex Multiplication of Elliptic Functions''} (Leipzig, 1924 and 1927), the other Mr. \Sp{Helmut Hasse}'s excellent ``Bericht über neuere Untersuchungen und Probleme aus der Theorie der algebraischen Zahlkörper''\Qm{2}\Qt{2}{``Report on Recent Investigations and Problems in the Theory of Algebraic Number Fields''}, Parts I and I\(^{\text{a}}\) (Jahresbericht der Deutschen Mathematikervereinigung, vol. 35, p. 1 and vol. 36, p. 233).

\NFolio{FR3}{IV}The way was thus clear for me to go more fully into those equations which undoubtedly rank among the most interesting examples of the general Galois theory of equations developed in vol. 1. I mean the class equations for integral binary quadratic forms of negative discriminant that arise from the theory of the transformation of elliptic modular functions. Here I also found occasion to include \Sp{Heinrich Weber}'s name in the title of the third volume. The general Galois theory of the class equation, as he set it out in his papers and in the third volume of his work on algebra, ranks among Weber's deepest and most beautiful achievements, and I was able to follow the reasoning of Weber's theory all the way. In developing the subject further, however, and particularly in bringing in the theory of elliptic modular functions, I have taken quite different paths, those marked out for me by my own earlier investigations.

It is now exactly 100 years since N. H. \Sp{Abel}, with the clear vision of a seer of genius, discovered the equations we now call class equations and recognized that they could be solved algebraically. For decades after him what he had said was still not understood. Now a richly developed theory of this beautiful field of algebra lies before us all.

\Sp{Bad Harzburg}, October 14, 1928.

\Right{Robert Fricke.}
\selectlanguage{english}\frenchspacing
\UnitStart{E}{INTRODUCTION}{Introduction}
\Source{Braunschweig: Vieweg, 1928, p.~1}
\PaperTitle{\NFolio{FR3}{1}Introduction.}
The first two volumes have disposed of one of the main tasks of this work, that of presenting the theory of solving algebraic equations. The last part of the first volume gave the general principles of \Sp{Galois} theory. The second volume developed the theory of equations of low degree, in particular of degrees 5 and 6. The aim there was to treat the ``general equations'' of these degrees, so that we often had to work with the methods of the theory of functions. In contrast to these equations, those with fixed rational integer coefficients lead us into the domain of the \emph{theory of numbers}. The theory of the roots of such an equation and of its Tschirnhaus resolvents, for which we have already laid part of the foundation in \GoV{I}{en-f-FR1-354}{I, 354} ff.,\Fn{\GoV{I}{en-f-FR1-354}{I, 354} means vol. \GoV{I}{en-f-FR1-354}{I, p. 354}.} leads us to the theory of fields of numbers algebraic with respect to the rational field \(\mathfrak{R}\). Work over the last 50 years, chiefly by German number theorists, has carried this theory of ``fields of algebraic numbers'' to great depths. In what follows I bring the algebraic side of the subject very much to the fore. I do not intend to go deeply into more specialized questions in the theory of numbers, in particular into the ``analytic theory of numbers,'' which even today is still developing vigorously where problems of prime numbers and prime ideals are concerned.

The first part treats the general theory of algebraic number fields, giving preference to the methods and ideas that we owe to \Sp{Dedekind}\Fn{I have no wish here to slight in any way the great importance, in the historical development of the theory of number fields, of the ideas we owe to \Sp{Kronecker} and of the investigations of \Sp{Hensel}, who followed in his footsteps. But now that the investigations of \Sp{Öystein Ore} have shown that the methods originally used by \Sp{Dedekind}, based on the theory of higher congruences, serve even in the deeper parts of the theory of ideals, these methods may claim precedence over those of \Sp{Kronecker}, which are in themselves foreign to arithmetic.}. The second part goes on to deal with special number fields. The cyclotomic fields and the quadratic fields, which we will take up in the first two chapters, furnish important examples of \Sp{Galois} number fields. We will then turn to the class equations and class fields that arise in the complex multiplication of elliptic functions. As far as possible we will give brief proofs of the theorems we have to borrow from the theory of elliptic functions.

\selectlanguage{english}\frenchspacing
\clearpage\VolumeStart{1.1}{Part One. General Theory of Number Fields}
\UnitStart{1.1}{PART ONE, CHAPTER 1}{1.1. Algebraic Numbers, Number Fields, and Ideals}
\Source{Braunschweig: Vieweg, 1928, pp.~2--35}
\PaperTitle{\NFolio{FR3}{2}Chapter One.\NL Algebraic Numbers, Number Fields, and Ideals.}
\Head{\SecKey{1.1-s1}\HeadMark{1.1-h9}{§ 1. Algebraic Numbers and Algebraic Number Fields}§ 1. Algebraic Numbers and Algebraic Number Fields.}
In \GoV{I}{en-f-FR1-354}{I, 354} ff. we have already explained the first few basic concepts we will need. Recall first the ``concept of a field'' introduced by \Sp{Dedekind}. From now on we will call any system of numbers with the following property a ``field of numbers'' or ``number field'' or simply a ``field'' \(\mathfrak{K}\). If \(a\) and \(b\) are any two numbers of the system, the system must always contain the numbers \((a+b)\), \((a-b)\), \(a\cdot b\) and, if \(b\) is not equal to 0, \(\frac{a}{b}\) as well. We exclude the case, still admissible under this condition alone, in which the system consists solely of the number 0. Since a field \(\mathfrak{K}\) must then contain some number \(a\) different from 0, it also contains the number \(a:a=1\), and so all rational numbers occur in \(\mathfrak{K}\). These latter numbers by themselves form a field called the ``rational field'' and denoted by \(\mathfrak{R}\). If all the numbers of a field \(\mathfrak{K}'\) are contained in the field \(\mathfrak{K}\), we call \(\mathfrak{K}'\) a divisor of \(\mathfrak{K}\). \emph{The rational field \(\mathfrak{R}\) is thus a divisor of every number field \(\mathfrak{K}\).}

Further, according to \GoV{I}{en-f-FR1-357}{I, 357} ff., a number \(\alpha\) is said to be ``algebraic with respect to a field \(\mathfrak{K}\)'' or ``relative to the field \(\mathfrak{K}\)'' if \(\alpha\) satisfies an ``equation in \(\mathfrak{K}\)''
\[\EqKey{en-eq-11-1}f(z)=z^n+a_1z^{n-1}+a_2z^{n-2}+\cdots+a_n=0\tag{1}\]
that is, an equation whose coefficients \(a_1\), \(a_2\), \(\cdots\), \(a_n\) are contained in \(\mathfrak{K}\). If \(\alpha\) is not already in \(\mathfrak{K}\), then by adjoining \(\alpha\) to \(\mathfrak{K}\) we get an ``extended field'' \(\mathfrak{K}'=(\mathfrak{K}, \alpha)\) containing \(\mathfrak{K}\) as a ``proper divisor.'' According to \GoV{I}{en-f-FR1-164}{I, 164} every number of the extended field \(\mathfrak{K}'\) satisfies a Tschirnhaus resolvent of equation \Go{en-eq-11-1}{(1)}, itself \NFolio{FR3}{3}again an ``equation in \(\mathfrak{K}\).'' Thus all numbers of \(\mathfrak{K}'\) are algebraic relative to the field \(\mathfrak{K}\). We say that \emph{the field \(\mathfrak{K}'\) is algebraic relative to the field \(\mathfrak{K}\) or with respect to \(\mathfrak{K}\).}

If \(\beta\) is algebraic relative to \((\mathfrak{K}, \alpha)\), then by \GoV{I}{en-f-FR1-363}{I, 363} we can also construct the field \((\mathfrak{K}, \alpha, \beta)\) by adjoining to the field \(\mathfrak{K}\) a single number \(\theta\) algebraic relative to \(\mathfrak{K}\). \emph{Even if we have made more than two such adjunctions to \(\mathfrak{K}\) in succession (or for that matter simultaneously), we always get a field algebraic relative to \(\mathfrak{K}\) which we can also construct from \(\mathfrak{K}\) by a single adjunction.}

Now let \(\mathfrak{K}\) be, in particular, the rational field \(\mathfrak{R}\). We call \(\alpha\) an ``algebraic number'' without further qualification if \(\alpha\) is algebraic relative to the rational field \(\mathfrak{R}\). Likewise in this case we call \(\mathfrak{K}=(\mathfrak{R}, \alpha)\) simply an ``algebraic field.'' Every number algebraic with respect to an algebraic field is then also an algebraic number in the absolute sense, and adjoining any number of algebraic numbers to the rational field \(\mathfrak{R}\) always gives an algebraic field which we can also construct by adjoining a single algebraic number to \(\mathfrak{R}\).

\Head{\SecKey{1.1-s2}\HeadMark{1.1-h14}{§ 2. Conjugate Algebraic Numbers and Number Fields}§ 2. Conjugate Algebraic Numbers and Number Fields.}
We will now begin by drawing the consequences of the ``concept of irreducibility'' established in \GoV{I}{en-f-FR1-356}{I, 356}. For the present we take the rational field \(\mathfrak{R}\) as our ground field, so that we are speaking of algebraic numbers in the absolute sense. Irreducibility too, then, will always be relative to \(\mathfrak{R}\).

If the equation in \(\mathfrak{R}\) of which the algebraic number \(\alpha\) is a solution is reducible, its left-hand side has an irreducible divisor that vanishes for \(\alpha\). Let this divisor give us the equation irreducible in \(\mathfrak{R}\)
\[\EqKey{en-eq-16-1}f(z)=z^n+a_1z^{n-1}+a_2z^{n-2}+\cdots+a_n=0\tag{1}\]
which \(\alpha\) satisfies. Since we took the coefficient of the highest term in \Go{en-eq-16-1}{(1)} equal to 1, the first theorem in \GoV{I}{en-f-FR1-357}{I, 357} gives us the following theorem: \emph{An algebraic number \(\alpha\) satisfies one and only one irreducible equation \Go{en-eq-16-1}{(1)} in \(\mathfrak{R}\), whose degree we will also call the ``degree'' of the algebraic number \(\alpha\) and of the algebraic field \(\mathfrak{K}=(\mathfrak{R}, \alpha)\).}

The theorems of \GoV{I}{en-f-FR1-358}{I, 358} ff. are fundamental to the representation of all the numbers of the field \(\mathfrak{K}=(\mathfrak{R}, \alpha)\) of degree \(n\). \emph{Every number \(\beta\) of the field \(\mathfrak{K}=(\mathfrak{R}, \alpha)\) of degree \(n\) can be expressed in terms of \(\alpha\) in one and only one way in the form}
\[\EqKey{en-eq-17-2}\beta=c_0+c_1\alpha+c_2\alpha^2+\cdots+c_{n-1}\alpha^{n-1}\tag{2}\]
\emph{with rational numbers \(c\), and every such expression \Go{en-eq-17-2}{(2)} gives a number of \(\mathfrak{K}\).}

Equation \Go{en-eq-16-1}{(1)} is uniquely determined by \(\alpha\), and equally well by any one of the \(n\) roots \(\alpha\), \(\alpha'\), \(\alpha''\), \(\cdots\), \(\alpha^{(n-1)}\) of this irreducible equation, which are distinct from one another and from \NFolio{FR3}{4}0. We call these \(n\) roots \(\alpha\), \(\alpha'\), \(\alpha''\), \(\cdots\), \(\alpha^{(n-1)}\) \(n\) ``conjugate'' algebraic numbers of degree \(n\), and likewise we call the \(n\) fields \(\mathfrak{K}=(\mathfrak{R}, \alpha)\), \(\mathfrak{K}'=(\mathfrak{R}, \alpha')\), \(\cdots\), \(\mathfrak{K}^{(n-1)}=(\mathfrak{R}, \alpha^{(n-1)})\) ``conjugate'' algebraic fields of degree \(n\). If on the right of \Go{en-eq-17-2}{(2)} we replace \(\alpha\) in turn by the \(n\) conjugate numbers \(\alpha\), \(\alpha'\), \(\alpha''\), \(\cdots\), \(\alpha^{(n-1)}\), we get \(n\) conjugate algebraic numbers which lie in the fields \(\mathfrak{K}\), \(\mathfrak{K}'\), \(\mathfrak{K}''\), \(\cdots\), \(\mathfrak{K}^{(n-1)}\), respectively, and are the \(n\) roots of a Tschirnhaus resolvent of equation \Go{en-eq-16-1}{(1)}. By \GoV{I}{en-f-FR1-364}{I, 364} this resolvent of degree \(n\) is either irreducible or has for its left-hand side a power higher than the first of a function irreducible in \(\mathfrak{R}\). In the first case, according to \GoV{I}{en-f-FR1-364}{I, 364}, \(\beta\) is called a ``primitive number'' of the field \(\mathfrak{K}\), and we can also construct this field as the field \((\mathfrak{R}, \beta)\) by adjoining \(\beta\) to the rational field. In the second case \((\mathfrak{R}, \beta)\) is a ``proper divisor'' of \(\mathfrak{K}\), that is, it does not exhaust \(\mathfrak{K}\), and we then call \(\beta\) an ``imprimitive number'' of \(\mathfrak{K}\).

If we put each set of \(n\) conjugate numbers \(\beta\), \(\beta'\), \(\beta''\), \(\cdots\), \(\beta^{(n-1)}\) in correspondence with one another, then by this correspondence the \(n\) number fields \(\mathfrak{K}\), \(\mathfrak{K}'\), \(\cdots\), \(\mathfrak{K}^{(n-1)}\) are, we may say, mapped \emph{isomorphically} onto one another. The isomorphism rests on the fact that any equation holding among numbers of \(\mathfrak{K}\) still holds if we replace all the numbers by their conjugates in any one of the fields \(\mathfrak{K}'\), \(\cdots\), \(\mathfrak{K}^{(n-1)}\). This fact follows at once from the principles of \Sp{Galois} theory, since the group of our ``irreducible'' equation \Go{en-eq-16-1}{(1)} is certainly transitive (cf. \GoV{I}{en-f-FR1-373}{I, 373}).

It by no means follows from the distinctness of the \(n\) roots of equation \Go{en-eq-16-1}{(1)} that the \(n\) conjugate number fields \(\mathfrak{K}\), \(\mathfrak{K}'\), \(\cdots\), \(\mathfrak{K}^{(n-1)}\) are distinct. In the special case in which all the fields \(\mathfrak{K}'\), \(\mathfrak{K}''\), \(\cdots\), \(\mathfrak{K}^{(n-1)}\) coincide with \(\mathfrak{K}\), we call \(\mathfrak{K}\) a ``\Sp{Galois} number field'' or ``normal field'' (\GoV{I}{en-f-FR1-366}{I, 366} ff.). The ``smallest'' \Sp{Galois} field containing \(\mathfrak{K}\) as a divisor is the field \((\mathfrak{R},\penalty300  \alpha,\penalty300  \alpha',\penalty300  \cdots,\penalty300  \alpha^{(n-1)})\), which we get by adjoining all \(n\) conjugate numbers \(\alpha\), \(\alpha'\), \(\cdots\), \(\alpha^{(n-1)}\) simultaneously to \(\mathfrak{R}\)\Fn{We call this field the ``smallest'' because it is contained as a divisor in every \Sp{Galois} field that contains \(\mathfrak{K}\).}. We will consider examples of \Sp{Galois} fields in the second part. In particular, all ``quadratic fields'' and all ``cyclotomic fields'' belong here.

\Head{\SecKey{1.1-s3}\HeadMark{1.1-h21}{§ 3. Algebraic Integers}§ 3. Algebraic Integers.}
An algebraic number \(\alpha\) is called an ``algebraic integer,'' or simply an ``integer,'' if it satisfies a reducible or irreducible equation in \(\mathfrak{R}\)
\[\EqKey{en-eq-22-1}f(z)=z^n+a_1z^{n-1}+a_2z^{n-2}+\cdots+a_n=0\tag{1}\]
\NFolio{FR3}{5}with rational ``integers'' \(a_1\), \(a_2\), \(\cdots\), \(a_n\) as coefficients\Fn{In the next few developments we will always distinguish the rational integers by adding the word ``rational.''}. If \(f(z)\) is reducible and the function in \(\mathfrak{R}\)
\[\varphi(z)=z^{\nu}+b_1z^{\nu-1}+b_2z^{\nu-2}+\cdots+b_{\nu}\]
is a divisor of \(f(z)\), then by the theorem of \Sp{Gauss} stated in \GoV{I}{en-f-FR1-6}{I, 6} the coefficients \(b\) too are rational integers. Thus the irreducible equation in \(\mathfrak{R}\) with leading coefficient 1 that \(\alpha\) satisfies also has rational \emph{integer} coefficients. It follows \emph{that an algebraic integer belonging to the rational field is a rational ``integer.''} For it satisfies an equation \Go{en-eq-22-1}{(1)} with integer coefficients\Fn{That is, an equation \Go{en-eq-22-1}{(1)} with rational \emph{integers} \(a_1\), \(a_2\), \(\cdots\) as coefficients.} of degree 1 in \(\mathfrak{R}\).

Further, it is clear \emph{that all the conjugates of an integer are themselves integers.} Thus in the isomorphic correspondence between the conjugate fields \(\mathfrak{K}\), \(\mathfrak{K}'\), \(\cdots\), the integers correspond to one another. \emph{If \(\alpha\) is any algebraic number, there is a positive rational integer \(c\) such that \(c\alpha\) is an integer.} For if \(\alpha\) satisfies equation \Go{en-eq-22-1}{(1)} with rational coefficients \(a\) and \(c\) is the least common denominator of these fractions \(a_1\), \(a_2\), \(\cdots\), \(a_n\), then \(c\alpha\) satisfies the following equation in \(\mathfrak{R}\) with integer coefficients:
\[z^n+ca_1z^{n-1}+c^2a_2z^{n-2}+\cdots+c^na_n=0.\]

To this let us add the following theorem: \emph{If \(\alpha\) and \(\beta\) are integers, then \((\alpha+\beta)\) is also an integer, and so is \(\alpha\cdot\beta\).} Let \(\alpha\), \(\alpha'\), \(\cdots\), \(\alpha^{(n-1)}\) and \(\beta\), \(\beta'\), \(\cdots\), \(\beta^{(m-1)}\) be the conjugates of \(\alpha\) and \(\beta\), respectively. The elementary symmetric functions of the \(m\cdot n\) sums
\[\EqKey{en-eq-24-2}\alpha^{(i)}+\beta^{(k)},\quad i=0, 1, \cdots, (n-1);\quad k=0, 1, \cdots, (m-1)\tag{2}\]
are symmetric polynomials in each of the two sets \(\alpha\), \(\alpha'\), \(\cdots\), \(\alpha^{(n-1)}\) and \(\beta\), \(\beta'\), \(\cdots\), \(\beta^{(m-1)}\), with rational integer coefficients. By \GoV{I}{en-f-FR1-107}{I, 107} each elementary symmetric function of the \(m\cdot n\) sums \Go{en-eq-24-2}{(2)} is therefore a polynomial in the elementary symmetric functions of \(\alpha\), \(\alpha'\), \(\cdots\), \(\alpha^{(n-1)}\) and those of \(\beta\), \(\beta'\), \(\cdots\), \(\beta^{(m-1)}\), with rational integer coefficients. Since the elementary symmetric functions of the \(\alpha\) and likewise those of the \(\beta\) are rational integers, \((\alpha+\beta)\) satisfies an equation in \(\mathfrak{R}\) with integer coefficients and leading coefficient 1, so that \((\alpha+\beta)\) is an integer. The same argument applied to the \(m\cdot n\) products \(\alpha^{(i)}\cdot\beta^{(k)}\) shows that \(\alpha\cdot\beta\) too is an integer. By induction we get the further general theorem: \emph{Every polynomial in any integers \(\alpha\), \(\beta\), \(\gamma\), \(\cdots\) with rational integer coefficients is itself an integer.}

With the aid of this theorem we can easily establish the following fact: \emph{Every root of an algebraic equation}
\[\varphi(z)=z^{\nu}+\alpha_1z^{\nu-1}+\alpha_2z^{\nu-2}+\cdots+\alpha_{\nu}=0\tag{3}\]
\NFolio{FR3}{6}\emph{with integer coefficients \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_{\nu}\) is itself an integer.} Let the field \((\mathfrak{R},\penalty300  \alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_{\nu})\) be of degree \(n\). Form the \(n\) conjugate functions:
\[\begin{aligned} \varphi(z)&=z^{\nu}+\alpha_1z^{\nu-1}+\alpha_2z^{\nu-2}+\cdots+\alpha_{\nu}, \\ \varphi'(z)&=z^{\nu}+\alpha_1'z^{\nu-1}+\alpha_2'z^{\nu-2}+\cdots+\alpha_{\nu}', \\ \varphi''(z)&=z^{\nu}+\alpha_1''z^{\nu-1}+\alpha_2''z^{\nu-2}+\cdots+\alpha_{\nu}'', \\ \hdotsfor{2} \end{aligned}.\]
Their product is a function of degree \(\nu\cdot n\) in \(\mathfrak{R}\), and by the last theorem its coefficients are integers. The coefficients are thus rational integers, which proves the assertion.

\Head{\SecKey{1.1-s4}\HeadMark{1.1-h26}{§ 4. Generalization of a Theorem of Gauss}§ 4. Generalization of a Theorem of Gauss.}
An integer \(\alpha\) is said to be divisible by another integer \(\beta\) if there is an integer \(\gamma\) such that \(\alpha=\beta\cdot\gamma\). We say that \(\beta\) divides \(\alpha\) and call \(\beta\) a ``divisor'' of \(\alpha\). We need to generalize the theorem of \Sp{Gauss} stated in \GoV{I}{en-f-FR1-5}{I, 5} ff. to arbitrary algebraic integers. Let the two functions
\[\left\{\begin{aligned} \varphi(z)&=\alpha_0z^{\mu}+\alpha_1z^{\mu-1}+\cdots+\alpha_{\mu}, \\ \psi(z)&=\beta_0z^{\nu}+\beta_1z^{\nu-1}+\cdots+\beta_{\nu} \end{aligned}\right.\tag{1}\]
have integer coefficients, the two leading ones, \(\alpha_0\) and \(\beta_0\), being different from 0. Then the product
\[f(z)=\varphi(z)\psi(z)=\gamma_0z^n+\gamma_1z^{n-1}+\gamma_2z^{n-2}+\cdots+\gamma_n\tag{2}\]
of degree \(n=\mu+\nu\) also has integer coefficients \(\gamma\), and we have \(\gamma_0\neq 0\). The theorem to be proved runs as follows: \emph{If the integer \(\delta\) divides each of the numbers \(\gamma_0\), \(\gamma_1\), \(\gamma_2\), \(\cdots\), \(\gamma_n\), then each of the \((\mu+1)(\nu+1)\) products}
\[\alpha_i\beta_k,\quad i=0, 1, 2, \cdots, \mu;\quad k=0, 1, 2, \cdots, \nu\tag{3}\]
\emph{is also divisible by \(\delta\)}\Fn{Cf. \Sp{Dedekind}'s paper ``Über einen arithmetischen Satz von \Sp{Gauß}''\Qm{3}, Mitteil. d. math. Ges. zu Prag, 1892.}\Qt{3}{``On an arithmetical theorem of Gauss's''}.

We will first show that the \((\nu+1)\) products
\[\alpha_0\beta_0,\quad \alpha_0\beta_1,\quad \alpha_0\beta_2,\quad \cdots,\quad \alpha_0\beta_{\nu}\tag{4}\]
are divisible by \(\delta\). For \(\alpha_0\beta_0=\gamma_0\) this already follows from the hypothesis. Let \(z_1\), \(z_2\), \(\cdots\), \(z_{\nu}\) denote the \(\nu\) roots of the equation
\[\alpha_0\psi(z)=\gamma_0z^{\nu}+\alpha_0\beta_1z^{\nu-1}+\alpha_0\beta_2z^{\nu-2}+\cdots+\alpha_0\beta_{\nu}=0.\tag{5}\]
We then have
\[(-1)^k\frac{\alpha_0\beta_k}{\gamma_0}=s_k(z_1, z_2, \cdots, z_{\nu})\tag{6}\]
where the right-hand side stands for the \(k\)th elementary symmetric function of \(z_1\), \(z_2\), \(\cdots\), \(z_{\nu}\) (cf. \GoV{I}{en-f-FR1-100}{I, 100}). For short, let us now call any one of these \(\nu\) elementary functions \(s\). \NFolio{FR3}{7}As a function of the \(n\) roots \(z_1\), \(\cdots\), \(z_{\nu}\), \(z_{\nu+1}\), \(\cdots\), \(z_n\) of the equation \(f(z)=0\), it remains unchanged under all permutations of the roots that permute the \(\nu\) roots \(z_1\), \(z_2\), \(\cdots\), \(z_{\nu}\) only among themselves, and likewise the \(\mu\) roots \(z_{\nu+1}\), \(\cdots\), \(z_n\). These permutations form a divisor of order \(\nu!\cdot(n-\nu)!\) and hence of index
\[t=\frac{n!}{\nu!(n-\nu)!}=\binom{n}{\nu}\]
in the symmetric group \(\mathfrak{G}_{n!}\) of the \(n\) roots \(z_1\), \(z_2\), \(\cdots\), \(z_n\). According to \GoV{I}{en-f-FR1-378}{I, 378} ff., \(s\) therefore satisfies an equation of degree \(t\)
\[\EqKey{en-eq-28-7}s^t+\varepsilon_1s^{t-1}+\varepsilon_2s^{t-2}+\cdots+\varepsilon_t=0\tag{7}\]
where \(-\varepsilon_1\), \(\varepsilon_2\), \(-\varepsilon_3\), \(\varepsilon_4\), \(\cdots\) are the elementary symmetric functions of the \(t\) expressions into which \(s(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_{\nu})\) is transformed by all the permutations of the \(\mathfrak{G}_{n!}\). Now apply the fundamental theorem on symmetric functions (cf. \GoV{I}{en-f-FR1-107}{I, 107}), bearing in mind that \(s\) and the other roots of \Go{en-eq-28-7}{(7)} are of degree at most 1 in each individual \(z\). Thus \(\varepsilon_i\) is a symmetric polynomial in \(z_1\), \(z_2\), \(\cdots\), \(z_n\) with rational integer coefficients, of degree as high as \(i\) in each individual \(z\). The fundamental theorem just cited shows that \(\varepsilon_i\) is a polynomial with rational integer coefficients in the elementary symmetric functions of \(z_1\), \(z_2\), \(\cdots\), \(z_n\), and hence in \(\frac{\gamma_1}{\gamma_0}\), \(\frac{\gamma_2}{\gamma_0}\), \(\cdots\), \(\frac{\gamma_n}{\gamma_0}\), of degree \(i\) in these arguments.

Thus in equation \Go{en-eq-28-7}{(7)} multiplied by \(\gamma_0^t\), which we can write in the form
\[(\gamma_0s)^t+(\gamma_0\varepsilon_1)(\gamma_0s)^{t-1}+(\gamma_0^2\varepsilon_2)(\gamma_0s)^{t-2}+\cdots+(\gamma_0^t\varepsilon_t)=0\tag{8}\]
as an equation of degree \(t\) for \(\gamma_0s\), the coefficient \(\gamma_0^i\varepsilon_i\) is a homogeneous polynomial of degree \(i\) in \(\gamma_0\), \(\gamma_1\), \(\gamma_2\), \(\cdots\), \(\gamma_n\) with rational integer coefficients. By hypothesis, then, the coefficient \(\gamma_0^i\varepsilon_i\) is a number divisible by \(\delta^i\). The equation
\[\left(\frac{\gamma_0s}{\delta}\right)^t+\left(\frac{\gamma_0\varepsilon_1}{\delta}\right)\left(\frac{\gamma_0s}{\delta}\right)^{t-1}+\left(\frac{\gamma_0^2\varepsilon_2}{\delta^2}\right)\left(\frac{\gamma_0s}{\delta}\right)^{t-2}+\cdots+\left(\frac{\gamma_0^t\varepsilon_t}{\delta^t}\right)=0\tag{9}\]
of degree \(t\) with roots \(\gamma_0s\cdot\delta^{-1}\) thus has integer coefficients, so that by the last theorem of \Go{en-1.1-s3}{§ 3} the root \(\gamma_0s\cdot\delta^{-1}\) is an integer and \(\gamma_0s\) is an integer divisible by \(\delta\). If, to be more precise, we write \(s_k\) for \(s\), it follows that
\[(-1)^k\gamma_0s_k=\alpha_0\beta_k\]
is an integer divisible by \(\delta\), which proves our first assertion.

We can now proceed by induction as follows. By the part of our theorem already proved, the product of
\[\varphi(z)-\alpha_0z^{\mu}=\alpha_1z^{\mu-1}+\alpha_2z^{\mu-2}+\cdots+\alpha_{\mu}\]
and \(\psi(z)\), that is, the function
\[\left(\varphi(z)-\alpha_0z^{\mu}\right)\psi(z)=f(z)-z^{\mu}(\alpha_0\beta_0z^{\nu}+\alpha_0\beta_1z^{\nu-1}+\cdots+\alpha_0\beta_{\nu})\]
likewise has for its coefficients integers all divisible by \(\delta\). If \(\alpha_1\neq 0\), we find by \NFolio{FR3}{8}repeating our argument that \(\alpha_1\beta_0\), \(\alpha_1\beta_1\), \(\alpha_1\beta_2\), \(\cdots\), \(\alpha_1\beta_{\nu}\) are integers divisible by \(\delta\). If \(\alpha_1=0\), this goes without saying. In the latter case we go straight on to consider \(\alpha_2\beta_0\), \(\alpha_2\beta_1\), \(\alpha_2\beta_2\), \(\cdots\), \(\alpha_2\beta_{\nu}\) and so come in an obvious way to the end of the proof.

\Head{\SecKey{1.1-s5}\HeadMark{1.1-h31}{§ 5. Trace, Norm, Different, and Discriminant of a Number}§ 5. Trace, Norm, Different, and Discriminant of a Number.}
Let \(\mathfrak{K}\), \(\mathfrak{K}'\), \(\mathfrak{K}''\), \(\cdots\), \(\mathfrak{K}^{(n-1)}\) be \(n\) conjugate algebraic number fields of degree \(n\). Let \(\alpha\), \(\alpha'\), \(\alpha''\), \(\cdots\), \(\alpha^{(n-1)}\) be a system of conjugate numbers of these fields. By the ``trace'' \(S(\alpha)\) of the number \(\alpha\) we mean the sum of the \(n\) conjugate numbers
\[S(\alpha)=\alpha+\alpha'+\alpha''+\cdots+\alpha^{(n-1)}.\tag{1}\]
The trace of an algebraic number is a rational number and in particular a rational integer if \(\alpha\) is an integer. We have the rule
\[S(\alpha\pm\beta)=S(\alpha)\pm S(\beta)\tag{2}\]
for any two numbers \(\alpha\), \(\beta\) of \(\mathfrak{K}\), since the numbers conjugate to \((\alpha\pm\beta)\) are \((\alpha'\pm\beta')\), \((\alpha''\pm\beta'')\), \(\cdots\).

By the ``norm'' \(N(\alpha)\) of the number \(\alpha\) we mean the product of the \(n\) conjugate numbers
\[N(\alpha)=\alpha\cdot\alpha'\cdot\alpha''\cdots\alpha^{(n-1)}.\tag{3}\]
The norm of a number \(\alpha\) different from 0 is a nonvanishing rational number and in particular an integer different from 0 if \(\alpha\) is an integer. For two numbers \(\alpha\), \(\beta\) of \(\mathfrak{K}\) we have the rule
\[\EqKey{en-eq-33-4}N(\alpha\cdot\beta)=N(\alpha)\cdot N(\beta)\tag{4}\]
since the numbers conjugate to \(\alpha\beta\) are \(\alpha'\beta'\), \(\alpha''\beta''\), \(\cdots\). It is clear that conjugate numbers have equal traces and likewise equal norms.

By the ``different'' \(d(\alpha)\) of a number \(\alpha\) of \(\mathfrak{K}\) we mean the product of the \((n-1)\) factors
\[d(\alpha)=(\alpha-\alpha')(\alpha-\alpha'')(\alpha-\alpha''')\cdots(\alpha-\alpha^{(n-1)})\tag{5}\]
which are the differences between the number \(\alpha\) and the \((n-1)\) numbers \(\alpha'\), \(\alpha''\), \(\cdots\), \(\alpha^{(n-1)}\) conjugate to \(\alpha\). If \(\alpha\) is a root of the equation in \(\mathfrak{R}\)
\[\EqKey{en-eq-34-6}f(z)=z^n+a_1z^{n-1}+a_2z^{n-2}+\cdots+a_n=0\tag{6}\]
then for the different we have
\[\EqKey{en-eq-34-7}d(\alpha)=f'(\alpha)\tag{7}\]
so that the different \(d(\alpha)\) is a number of \(\mathfrak{K}\) and in particular an integer if \(\alpha\) is an integer. The different is nonzero if and only if \(\alpha\) is a primitive number of the field \(\mathfrak{K}\). The differents of the \(n\) conjugate numbers \(\alpha\), \(\alpha'\), \(\alpha''\), \(\cdots\), \(\alpha^{(n-1)}\) are themselves \(n\) conjugate numbers \(d(\alpha)\), \(d(\alpha')\), \(d(\alpha'')\), \(\cdots\), \(d(\alpha^{(n-1)})\).

\NFolio{FR3}{9}The square of the determinant of order \(n\)
\[\begin{vmatrix} 1, & \alpha, & \alpha^2, & \cdots, & \alpha^{n-1} \\ 1, & \alpha', & \alpha'^2, & \cdots, & \alpha'^{n-1} \\ \hdotsfor{5} \\ 1, & \alpha^{(n-1)}, & \alpha^{(n-1)2}, & \cdots, & \alpha^{(n-1)n-1} \end{vmatrix}\tag{8}\]
and hence of the product of the differences of the \(n\) conjugate numbers \(\alpha\), \(\alpha'\), \(\alpha''\), \(\cdots\) is the discriminant of equation \Go{en-eq-34-6}{(6)}. We call it the ``discriminant'' of the algebraic number \(\alpha\) and denote it by \(D(\alpha)\):
\[D(\alpha)=\prod_{i<k}(\alpha^{(i)}-\alpha^{(k)})^2,\quad i, k=0, 1, 2, \cdots, (n-1)\FnM{en12}.\tag{9}\]\FnT{en12}{\(\alpha^{(0)}\) is of course the number \(\alpha\).}By \GoV{I}{en-eq-337-15}{(15)} in \GoV{I}{en-f-FR1-111}{I, 111} we have the following expression for \(D(\alpha)\) in terms of the differents of the numbers \(\alpha\), \(\alpha'\), \(\alpha''\), \(\cdots\), \(\alpha^{(n-1)}\):
\[D(\alpha)=(-1)^{1/2\,n(n-1)}d(\alpha)d(\alpha')d(\alpha'')\cdots d(\alpha^{(n-1)}).\tag{10}\]
With the aid of the norm we can also write this equation as follows:
\[\EqKey{en-eq-35-11}D(\alpha)=(-1)^{1/2\,n(n-1)}N\left(d(\alpha)\right).\tag{11}\]
The discriminant \(D(\alpha)\) is a rational number and in particular an integer if \(\alpha\) is an integer. Conjugate numbers have equal discriminants. The discriminant \(D(\alpha)\) vanishes if and only if \(\alpha\) is an imprimitive number.

\Head{\SecKey{1.1-s6}\HeadMark{1.1-h36}{§ 6. Systems of Linearly Independent Numbers of K}§ 6. Systems of Linearly Independent Numbers of \(\mathfrak{K}\).}
Let \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) be any \(n\) numbers of the field \(\mathfrak{K}\) of degree \(n\), and again let \(\alpha_k\), \(\alpha_k'\), \(\alpha_k''\), \(\cdots\), \(\alpha_k^{(n-1)}\) denote the numbers conjugate to \(\alpha_k\). We call the square of the determinant of order \(n\)
\[\EqKey{en-eq-37-1}\begin{vmatrix} \alpha_1, & \alpha_2, & \cdots, & \alpha_n \\ \alpha_1', & \alpha_2', & \cdots, & \alpha_n' \\ \hdotsfor{4} \\ \alpha_1^{(n-1)}, & \alpha_2^{(n-1)}, & \cdots, & \alpha_n^{(n-1)} \end{vmatrix}\tag{1}\]
the ``discriminant'' of the system \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) and denote it by \(D(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_n)\). We can also define the discriminant of a single number in the sense of \Go{en-1.1-s5}{§ 5} as the discriminant \(D(1,\penalty300  \alpha,\penalty300  \alpha^2,\penalty300  \cdots,\penalty300  \alpha^{n-1})\) of the system \(1\), \(\alpha\), \(\alpha^2\), \(\cdots\), \(\alpha^{n-1}\).

The system \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) is said to be ``linearly dependent over \(\mathfrak{R}\)'' if there are \(n\) rational numbers \(b_1\), \(b_2\), \(\cdots\), \(b_n\), not all zero, for which the equation
\[\EqKey{en-eq-38-2}b_1\alpha_1+b_2\alpha_2+\cdots+b_n\alpha_n=0\tag{2}\]
holds. If there are no such numbers \(b_1\), \(b_2\), \(\cdots\), \(b_n\), we call the numbers \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) ``linearly independent over \(\mathfrak{R}\).'' Since \Go{en-eq-38-2}{(2)} implies the further \((n-1)\) equations
\[\begin{gathered} b_1\alpha_1'+b_2\alpha_2'+\cdots+b_n\alpha_n'=0, \\ \cdots\cdots\cdots, \\ b_1\alpha_1^{(n-1)}+b_2\alpha_2^{(n-1)}+\cdots+b_n\alpha_n^{(n-1)}=0 \end{gathered}\]
\NFolio{FR3}{10}we have by \GoV{I}{en-f-FR1-70}{I, 70} ff. the following theorem: \emph{If the \(n\) numbers \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) form a system linearly dependent over \(\mathfrak{R}\), the discriminant \(D(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_n)\) vanishes.}

The converse of this theorem holds. Let \(\alpha\) stand for a primitive number of \(\mathfrak{K}\) in terms of which the numbers of the given system are expressed in the forms
\[\EqKey{en-eq-39-3}\left\{\begin{aligned} \alpha_1&=c_{11}+c_{12}\alpha+c_{13}\alpha^2+\cdots+c_{1n}\alpha^{n-1}, \\ \alpha_2&=c_{21}+c_{22}\alpha+c_{23}\alpha^2+\cdots+c_{2n}\alpha^{n-1}, \\ \hdotsfor{2} \\ \alpha_n&=c_{n1}+c_{n2}\alpha+c_{n3}\alpha^2+\cdots+c_{nn}\alpha^{n-1} \end{aligned}\right.\tag{3}\]
with rational \(c_{ik}\). If we append the \((n-1)\) systems of equations conjugate to \Go{en-eq-39-3}{(3)}, the multiplication law for determinants (cf. \GoV{I}{en-f-FR1-61}{I, 61} ff.) gives us the equation
\[\EqKey{en-eq-39-4}D(\alpha_1, \alpha_2, \cdots, \alpha_n)=|c_{ik}|^2\cdot D(\alpha)\tag{4}\]
where \(|c_{ik}|\) is the determinant of the \(n^2\) rational numbers \(c_{ik}\). Since \(D(\alpha)\) is a rational number different from 0, we get the following theorem: \emph{The discriminant of a system of \(n\) numbers \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) of the field \(\mathfrak{K}\) is a rational number which, if it does not vanish, has the same sign as the nonzero rational number \(D(\alpha)\).}

By \Go{en-eq-39-4}{(4)}, \(D(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_n)\) vanishes only if \(|c_{ik}|=0\). If so, the \(n\) systems
\[c_{i1}, c_{i2}, c_{i3}, \cdots, c_{in},\quad i=1, 2, \cdots, n.\tag{5}\]
of \(n\) numbers each are linearly dependent in the sense of \GoV{I}{en-f-FR1-69}{I, 69}. There is then a system of \(n\) numbers \(b_1\), \(b_2\), \(\cdots\), \(b_n\), not all zero, such that the \(n\) equations
\[\EqKey{en-eq-40-6}b_1c_{1k}+b_2c_{2k}+\cdots+b_nc_{nk}=0\quad k=1, 2, \cdots, n\tag{6}\]
hold. Since we can calculate the \(b\) from minors of the determinant \(|c_{ik}|\), they are rational numbers. For these \(b\) we have by \Go{en-eq-40-6}{(6)} and \Go{en-eq-39-3}{(3)}
\[b_1\alpha_1+b_2\alpha_2+\cdots+b_n\alpha_n=0\]
so that the system \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) is linearly dependent over \(\mathfrak{R}\). We may also put the result as follows: \emph{A system of \(n\) numbers \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) of \(\mathfrak{K}\) is linearly independent over \(\mathfrak{R}\) if and only if the discriminant \(D(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_n)\) does not vanish.}

Clearly the powers \(1\), \(\alpha\), \(\alpha^2\), \(\cdots\), \(\alpha^{n-1}\) of a primitive number \(\alpha\) form a system linearly independent over \(\mathfrak{R}\). If equations \Go{en-eq-39-3}{(3)} give us any linearly independent system \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) of \(\mathfrak{K}\), we can, since \(|c_{ik}|\neq 0\), solve equations \Go{en-eq-39-3}{(3)} for \(1\), \(\alpha\), \(\alpha^2\), \(\cdots\), \(\alpha^{n-1}\). For these \(n\) powers of \(\alpha\) they give us homogeneous linear expressions in \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) with rational coefficients. If we substitute these expressions in the representations \Go{en-eq-17-2}{(2)} on \Go{en-f-FR3-3}{p. 3} of all the numbers of \(\mathfrak{K}\) in terms of the primitive number \(\alpha\), we arrive at the following important theorem: \emph{If the system of \(n\) numbers \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) of \(\mathfrak{K}\) has a nonvanishing} \NFolio{FR3}{11}\emph{discriminant, then every number \(\alpha\) of \(\mathfrak{K}\) can be expressed in terms of \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) in one and only one way in the form}
\[\alpha=c_1\alpha_1+c_2\alpha_2+\cdots+ c_n\alpha_n\tag{7}\]
\emph{with rational numbers \(c_1\), \(c_2\), \(\cdots\), \(c_n\).} This representation is uniquely determined because \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) form a system linearly independent over \(\mathfrak{R}\).

Let us add a remarkable expression for the discriminant \(D(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_n)\) as a determinant of \(n^2\) rational numbers. If we multiply the determinant \Go{en-eq-37-1}{(1)} by itself according to the second of the laws given in \GoV{I}{en-f-FR1-63}{I, 63} under (8), we arrive at the following expression for the discriminant in question in terms of the traces of the products of the numbers \(\alpha\) taken two at a time:
\[\EqKey{en-eq-42-8}D(\alpha_1, \alpha_2, \cdots, \alpha_n)=\begin{vmatrix} S(\alpha_1\alpha_1), & S(\alpha_1\alpha_2), & S(\alpha_1\alpha_3), & \cdots, & S(\alpha_1\alpha_n) \\ S(\alpha_2\alpha_1), & S(\alpha_2\alpha_2), & S(\alpha_2\alpha_3), & \cdots, & S(\alpha_2\alpha_n) \\ \hdotsfor{5} \\ S(\alpha_n\alpha_1), & S(\alpha_n\alpha_2), & S(\alpha_n\alpha_3), & \cdots, & S(\alpha_n\alpha_n) \end{vmatrix}.\tag{8}\]

\Head{\SecKey{1.1-s7}\HeadMark{1.1-h43}{§ 7. Basis and Fundamental Number of a Field K}§ 7. Basis and Fundamental Number of a Field \(\mathfrak{K}\).}
If the numbers \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) of \(\mathfrak{K}\) form a system linearly independent over \(\mathfrak{R}\), the same is true of \(c_1\alpha_1\), \(c_2\alpha_2\), \(\cdots\), \(c_n\alpha_n\), where the \(c\) are any rational numbers. We can choose rational integers for the \(c\) so that \(c_1\alpha_1\), \(c_2\alpha_2\), \(\cdots\), \(c_n\alpha_n\) become integers (cf. \Go{en-f-FR3-5}{p. 5}). We may therefore take the system \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) to consist of integers from the outset. The discriminants \(D\) of all these systems are nonzero rational integers of one and the same sign, which depends only on the field \(\mathfrak{K}\). Among these rational integers \(D\) that occur as discriminants for the field \(\mathfrak{K}\) there is one of least absolute value, which we call the ``discriminant'' or ``fundamental number'' \(\mathbf{D}\) of the field \(\mathfrak{K}\).

A system of integers \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) linearly independent over \(\mathfrak{R}\) with discriminant of least absolute value, and thus with the fundamental number \(\mathbf{D}\) of \(\mathfrak{K}\) as its discriminant, is called a ``basis'' of the field. The expression
\[e_1\beta_1+e_2\beta_2+\cdots+e_n\beta_n\]
with rational integers \(e_1\), \(e_2\), \(\cdots\), \(e_n\) always gives an integer of \(\mathfrak{K}\). Conversely we have the following fundamental theorem: \emph{Every integer \(\alpha\) of \(\mathfrak{K}\) can be expressed in one and only one way by means of a basis \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) in the form}
\[\EqKey{en-eq-45-1}\alpha=e_1\beta_1+e_2\beta_2+\cdots+e_n\beta_n\tag{1}\]
\emph{with rational ``integers'' \(e\).} We will give an indirect proof. Suppose there were in \(\mathfrak{K}\) an integer \(\alpha\) expressible in terms of the basis with rational numbers not all of them integers. Let \(h\) be the least common denominator of the rational coefficients. It is then divisible by \NFolio{FR3}{12}at least one rational prime \(p\) (different from 1), and we may put it equal to \(ap\). The integer \(a\alpha\) can be written
\[a\alpha=\frac{1}{p}(e_1\beta_1+e_2\beta_2+\cdots+e_n\beta_n)\]
where the \(e\) stand for rational integers not all divisible by \(p\). Let us imagine the \(\beta\) so ordered that \(e_1\) is coprime to \(p\). There is then a rational integer \(b\) satisfying the congruence \(be_1\equiv 1 \pmod{p}\). If we write \(be_1=ep+1\), then \(e\) is rational and integral. Thus
\[\beta_1'=ab\alpha-e\beta_1=\frac{1}{p}\beta_1+c_2\beta_2+\cdots+c_n\beta_n,\quad c_k=\frac{be_k}{p}\tag{2}\]
too gives us an \emph{integer} of \(\mathfrak{K}\). Elementary theorems on determinants (cf. \GoV{I}{en-f-FR1-54}{I, 54} ff.) now give
\[D(\beta_1', \beta_2, \beta_3, \cdots, \beta_n)=\frac{1}{p^2}D(\beta_1, \beta_2, \beta_3, \cdots, \beta_n).\tag{3}\]
Here we have a contradiction, for the basis \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) is a system of integers linearly independent over \(\mathfrak{R}\) with discriminant of least absolute value, so that the system \(\beta_1'\), \(\beta_2\), \(\beta_3\), \(\cdots\), \(\beta_n\) cannot exist. This proves our assertion.

The following theorems are easily proved: \emph{Starting from a given basis \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) we always arrive again at a basis of the field \(\mathfrak{K}\) by the substitution}
\[\EqKey{en-eq-46-4}\beta_i'=e_{i1}\beta_1+e_{i2}\beta_2+\cdots+e_{in}\beta_n,\quad i=1, 2, \cdots, n\tag{4}\]
\emph{provided the \(e\) are rational integers with determinant \(+1\) or \(-1\), \(|e_{ik}|=\pm 1\), and in this way we get every basis of \(\mathfrak{K}\). A system of integers \(\beta_1'\), \(\beta_2'\), \(\cdots\), \(\beta_n'\) of \(\mathfrak{K}\) is certainly a basis of this field if the discriminant of the system is a rational integer free of square factors.} For if we express \(\beta_1'\), \(\beta_2'\), \(\cdots\), \(\beta_n'\) in terms of the basis \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) by equations \Go{en-eq-46-4}{(4)}, we have the equation
\[D(\beta_1', \beta_2', \cdots, \beta_n')=|e_{ik}|^2D(\beta_1, \beta_2, \cdots, \beta_n).\]

\Head{\SecKey{1.1-s8}\HeadMark{1.1-h47}{§ 8. Divisibility of the Integers of a Field}§ 8. Divisibility of the Integers of a Field.}
An integer \(\eta\) of the field \(\mathfrak{K}\) whose reciprocal \(\eta'=\eta^{-1}\) is likewise an integer is called a ``unit'' of the field. From \(1=\eta\cdot\eta'\) we have by \Go{en-eq-33-4}{(4)} on \Go{en-f-FR3-8}{p. 8}
\[1=N(\eta\cdot\eta')=N(\eta)\cdot N(\eta').\]
Since both factors on the right are rational and integral, we have
\[\EqKey{en-eq-48-1}N(\eta)=N(\eta')=\pm 1.\tag{1}\]
If, on the other hand, equation \Go{en-eq-48-1}{(1)} holds for an integer \(\eta\) of \(\mathfrak{K}\), the number \(\eta\) satisfies an equation with rational integer coefficients \(a\)
\[z^n+a_1z^{n-1}+a_2z^{n-2}+\cdots+a_{n-1}z\pm 1=0.\]
\NFolio{FR3}{13}Hence \(\eta'=\eta^{-1}\) too is an integer. \emph{The units of \(\mathfrak{K}\) are thus those integers of this field that have norm \(+1\) or \(-1\).} If \(\alpha\) is any integer of \(\mathfrak{K}\) and \(\eta\) is a unit of this field, we call the numbers \(\alpha\) and \(\eta\alpha\) ``associates.'' In the rational field \(\mathfrak{R}\) there are only the two units \(+1\) and \(-1\). Here the integers are always associated in pairs \(+a\) and \(-a\).

Of two integers \(\alpha\) and \(\beta\) of \(\mathfrak{K}\), the first is divisible by the second if there is an integer \(\gamma\) such that \(\alpha=\beta\cdot\gamma\). We call the number \(\beta\) a ``divisor'' of \(\alpha\) and say that \(\beta\) divides \(\alpha\). From \(\alpha=\eta'\cdot(\eta\alpha)\) we see that an integer \(\alpha\) is divisible by every unit of \(\mathfrak{K}\) and also by every associate of \(\alpha\). \emph{If each of two integers \(\alpha\), \(\beta\) of \(\mathfrak{K}\) is divisible by the other, these numbers are associates.} For from \(\alpha=\beta\cdot\gamma\) and \(\beta=\alpha\cdot\delta\) with integers \(\gamma\), \(\delta\) it follows that \(\gamma\cdot\delta=1\), so that \(\gamma\) and \(\delta\) are units.

We will call an integer \(\alpha\) of \(\mathfrak{K}\) ``indecomposable'' if its only divisors are the units \(\eta\) and the numbers \(\eta\alpha\) associated with \(\alpha\). In the rational field \(\mathfrak{R}\) the indecomposable numbers are precisely the prime numbers \(p\). For these rational primes we have the principle that if the product \(a\cdot b\) of two integers \(a\), \(b\) is divisible by the prime \(p\), at least one of the factors is divisible by \(p\). This property gives \(p\) its character as a prime, and from it follows the fundamental fact that every rational integer can be decomposed into a product of indecomposable integers in essentially\Fn{That is, apart from the fact that each indecomposable factor \(p\) can be replaced by its associate \(-p\), and of course apart also from the order of the factors.} only one way. This theorem is fundamental to the construction of the arithmetic of the rational field.

Now one of the most far-reaching discoveries in arithmetic was that in higher number fields \(\mathfrak{K}\) the indecomposable integers by no means always have this character of primes. In such a field \(\mathfrak{K}\) we can no longer always assert that an integer can be decomposed into a product of indecomposable integers in an essentially \emph{unique} way. Thus for those fields \(\mathfrak{K}\) one of the most important supports of rational arithmetic was lost.

An example will make the situation clear. We adjoin to the rational field the algebraic integer \(i\sqrt{5}\) satisfying the equation \(z^2+5=0\) and thus take up the field \(\mathfrak{K}=(\mathfrak{R}, i\sqrt{5})\) of degree two. This is a \Sp{Galois} field, since the field \((\mathfrak{R}, -i\sqrt{5})\) conjugate to \(\mathfrak{K}\) coincides with \(\mathfrak{K}\). The numbers of \(\mathfrak{K}\) have the form \(a+bi\sqrt{5}\), where \(a\) and \(b\) are rational numbers. In particular we have an integer if and only if
\[S(a+bi\sqrt{5})=2a,\quad N(a+bi\sqrt{5})=a^2+5b^2\tag{2}\]
are integers. If \(a\) is integral, \(b\) too must be integral. If \(a\) is a fraction with denominator 2, then \(b\) would have to be one too, but \NFolio{FR3}{14}then \(N(a+bi\sqrt{5})\) would also be a fraction with denominator 2, which is out of the question. Thus we have an integer \((a+bi\sqrt{5})\) only if \(a\) and \(b\) are rational integers. In \(1\), \(i\sqrt{5}\) we have a basis of the field in question, whose fundamental number is \(\mathbf{D}=-20\).

Now the number 21 belonging to the field \(\mathfrak{K}\) admits the two decompositions
\[\EqKey{en-eq-53-3}21=3\cdot 7,\quad 21=(1+2i\sqrt{5})(1-2i\sqrt{5})\tag{3}\]
into integral factors, which are easily seen to be indecomposable integers of \(\mathfrak{K}\). For if there were a decomposition \(3=\beta\cdot\gamma\) with neither \(N(\beta)\) nor \(N(\gamma)\) equal to 1\Fn{The norms of the numbers of \(\mathfrak{K}\) are all positive.}, it would necessarily follow from
\[9=N(3)=N(\beta)N(\gamma)\]
that \(N(\beta)=3\) and \(N(\gamma)=3\). But for the norms of the integers of \(\mathfrak{K}\) we have
\[N(a+bi\sqrt{5})=a^2+5b^2\not\equiv 3 \pmod{4}.\]
Thus there is no integer \(\beta\) of norm 3 in \(\mathfrak{K}\). The same argument shows that the remaining factors in \Go{en-eq-53-3}{(3)} are indecomposable. In the field \(\mathfrak{K}\) the indecomposable number 3 has lost its character as a prime. It divides neither of the two numbers \((1\pm 2i\sqrt{5})\), but it does divide their product\Fn{Mark well that the argument in the text rests on the essential assumption that we restrict ourselves to \emph{rational} operations on the numbers of the field \(\mathfrak{K}\). If we admit arbitrary integers, every integer can be decomposed without limit, for every root of an integer is itself already an integer. For later use let us note the decomposition of the number 21 into the product of the four integral factors
\[\sqrt{2+i\sqrt{5}}\cdot\sqrt{2-i\sqrt{5}}\cdot\sqrt{-2-3i\sqrt{5}}\cdot\sqrt{-2+3i\sqrt{5}}\]
none of which, however, belongs to the quadratic field. Taken two at a time, these factors give us in the products
\[\begin{gathered} \sqrt{2+i\sqrt{5}}\cdot\sqrt{2-i\sqrt{5}}=3,\quad \sqrt{-2-3i\sqrt{5}}\cdot\sqrt{-2+3i\sqrt{5}}=7, \\ \sqrt{2+i\sqrt{5}}\cdot\sqrt{-2+3i\sqrt{5}}=1+2i\sqrt{5},\quad \sqrt{2-i\sqrt{5}}\cdot\sqrt{-2-3i\sqrt{5}}=1-2i\sqrt{5} \end{gathered}\]
the numbers \(3\), \(7\), \(1\pm 2i\sqrt{5}\) which we found to be indecomposable in \(\mathfrak{K}\).}.

\Head{\SecKey{1.1-s9}\HeadMark{1.1-h54}{§ 9. The Concept of an Ideal}§ 9. The Concept of an Ideal.}
The first attempt to save for number fields of higher degree the theorem, valid in the rational field, that integers decompose uniquely into indecomposable integral factors was made, and made successfully, by \Sp{Kummer} for ``cyclotomic fields'' by creating the concept of ``ideal prime numbers''\Fn{Cf. \Sp{Kummer}'s paper ``Über die Zerlegung der aus Wurzeln der Einheit gebildeten komplexen Zahlen in ihre Primfaktoren''\Qm{4}, Journ. f. Mathem. vol. 35 (1847).}\Qt{4}{``On the decomposition of the complex numbers formed from roots of unity into their prime factors''}. R. \Sp{Dedekind} created a theory valid for all \NFolio{FR3}{15}algebraic number fields and presented it in ever more complete form in the second, third, and fourth editions of \Sp{Dirichlet}'s lectures\Fn{``Vorlesungen über Zahlentheorie''\Qm{5} by P. G. \Sp{Lejeune-Dirichlet}, edited and supplemented by R. \Sp{Dedekind} (last supplement), 2nd, 3rd, and 4th eds., Braunschweig, 1871, 1879, 1894.}\Qt{5}{``Lectures on Number Theory''}. Shortly after the fourth edition of the work just mentioned appeared, A. \Sp{Hurwitz}\Fn{``Über die Theorie der Ideale''\Qm{6}, Göttinger Nachr. 1894.}\Qt{6}{``On the theory of ideals''} published a particularly short proof of the fundamental theorem of \Sp{Dedekind}'s theory of ideals. \Sp{Dedekind} had known the line of reasoning in \Sp{Hurwitz}'s proof as early as 1887. \Sp{Dedekind} himself spoke of this\Fn{``Über die Begründung der Idealtheorie''\Qm{7}, Göttinger Nachr. 1895.}\Qt{7}{``On the foundation of ideal theory''} and explained why he preferred his own last account. Understandable as this position seems in the context of \Sp{Dedekind}'s exposition as a whole, one cannot deny that for the purposes of an introductory textbook the proof of the fundamental theorem first published by \Sp{Hurwitz} deserves preference for its great brevity and simplicity. I have made my choice of treatment in the rest of this book accordingly.

We may take \Sp{Dedekind}'s guiding idea, from which all the consequences follow simply and naturally, to be this. In place of the individual integer \(\alpha\) of any given field \(\mathfrak{K}\) he puts the system \(\mathfrak{a}\) of all integers of this field divisible by \(\alpha\). One property of this system of numbers is then singled out as essential and used by \Sp{Dedekind} to define the fundamental concept of an ``ideal.'' \emph{We call any system of integers of the field \(\mathfrak{K}\) that does not consist solely of the number 0 an ideal \(\mathfrak{a}\) of the field \(\mathfrak{K}\) if it has the following property. Along with the numbers \(\alpha\) and \(\beta\), the system \(\mathfrak{a}\) contains every number \((\lambda\alpha+\mu\beta)\) where \(\lambda\) and \(\mu\) are any integers of \(\mathfrak{K}\)}\Fn{We generally denote individual integers of the field \(\mathfrak{K}\) by lowercase Greek letters and the ideals of \(\mathfrak{K}\) by lowercase Fraktur letters.}.

The system of all integers \(\lambda\alpha\) of a field \(\mathfrak{K}\) divisible by an integer \(\alpha\) of that field clearly forms an ideal. More generally, if \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_m\) are any \(m\) given integers of \(\mathfrak{K}\), we have an ideal \(\mathfrak{a}\) in the system of all numbers
\[\lambda_1\alpha_1+\lambda_2\alpha_2+\cdots+\lambda_m\alpha_m\tag{1}\]
where \(\lambda_1\), \(\lambda_2\), \(\cdots\), \(\lambda_m\) run through all combinations of \(m\) integers of \(\mathfrak{K}\). We denote this ideal \(\mathfrak{a}\) by the bracket symbol \([\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_m]\) and write
\[\EqKey{en-eq-57-2}\mathfrak{a}=[\alpha_1, \alpha_2, \cdots, \alpha_m].\tag{2}\]
We have the following theorem: \emph{From every ideal \(\mathfrak{a}\) of the field \(\mathfrak{K}\) of degree \(n\) we can select \(m\leqq n\) numbers \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_m\) such that the} \NFolio{FR3}{16}\emph{ideal is \(\mathfrak{a}=[\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_m]\).} For if \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) is a basis of \(\mathfrak{K}\) and \(\alpha\) is a number of \(\mathfrak{a}\) different from 0, then
\[\alpha_1=\alpha\beta_1,\quad \alpha_2=\alpha\beta_2,\quad \alpha_3=\alpha\beta_3,\quad \cdots,\quad \alpha_n=\alpha\beta_n\tag{3}\]
gives us a system of numbers of \(\mathfrak{a}\) linearly independent over \(\mathfrak{R}\). Every number of \(\mathfrak{K}\) and hence of \(\mathfrak{a}\) can be expressed (in one and only one way) as a linear form in \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) with rational coefficients. Of all the systems \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) in \(\mathfrak{a}\) that are linearly independent over \(\mathfrak{R}\), we choose one for which the absolute value of the discriminant is the smallest possible rational integer. We call this system \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) a ``basis'' of the ideal \(\mathfrak{a}\). We have the following theorem: \emph{Every number \(\alpha\) of \(\mathfrak{a}\) can be expressed in terms of the basis \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) in one and only one way in the form}
\[\EqKey{en-eq-57-4}\alpha=e_1\alpha_1+e_2\alpha_2+\cdots+e_n\alpha_n\tag{4}\]
\emph{by means of rational ``integers'' \(e\), and every such linear form \Go{en-eq-57-4}{(4)} is a number of the ideal \(\mathfrak{a}\).} The second part of the theorem goes without saying. To prove the first we need only repeat word for word the argument of \Go{en-f-FR3-11}{p. 11} ff. that led to the theorem on a basis of the field. Just replace \(\mathfrak{K}\) throughout by the ideal \(\mathfrak{a}\) and the basis of the field by the basis \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) of the ideal. That we can now write
\[\mathfrak{a}=[\alpha_1, \alpha_2, \cdots, \alpha_n]\]
is again self-evident.

It is possible that we can already express \(\mathfrak{a}\) in the form \Go{en-eq-57-2}{(2)} with \(m<n\). If even the representation \(\mathfrak{a}=[\alpha]\) is possible, that is, if \(\mathfrak{a}\) consists of all the integers of \(\mathfrak{K}\) divisible by the integer \(\alpha\), we call \(\mathfrak{a}\) a ``principal ideal.'' It thus takes the place of the integer \(\alpha\) of \(\mathfrak{K}\) for us. We will see later that we can express every other ideal of \(\mathfrak{K}\) in the form \(\mathfrak{a}=[\alpha_1, \alpha_2]\) with just two suitably chosen numbers \(\alpha_1\), \(\alpha_2\) of \(\mathfrak{K}\). The principal ideal \([1]\) is called the ``unit ideal'' and denoted by \(\mathfrak{e}\). It consists of all the integers of the field \(\mathfrak{K}\).

\Head{\SecKey{1.1-s10}\HeadMark{1.1-h59}{§ 10. Multiplication of Ideals}§ 10. Multiplication of Ideals.}
Two ideals of \(\mathfrak{K}\) are said to be equal if every number of either ideal belongs to the other as well. If the two ideals \([\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_p]\) and \([\alpha_1',\penalty300  \alpha_2',\penalty300  \cdots,\penalty300  \alpha_q']\) are to be equal, we must therefore have representations
\[\alpha_i'=\lambda_{i1}\alpha_1+\lambda_{i2}\alpha_2+\cdots+\lambda_{ip}\alpha_p,\quad i=1, 2, \cdots, q\]
of the \(\alpha_i'\) with integers \(\lambda\) of \(\mathfrak{K}\) and also representations
\[\alpha_k=\mu_{k1}\alpha_1'+\mu_{k2}\alpha_2'+\cdots+\mu_{kq}\alpha_q',\quad k=1, 2, \cdots, p\]
of the \(\alpha_k\) with integers \(\mu\) of \(\mathfrak{K}\).

By the ``product'' \(\mathfrak{a}\cdot\mathfrak{b}\) of two ideals \(\mathfrak{a}\), \(\mathfrak{b}\) we mean the system of all numbers that are products of a number of \(\mathfrak{a}\) and a number of \(\mathfrak{b}\) or any sums of such products. We have the following theorem: \NFolio{FR3}{17}\emph{The product of two ideals \(\mathfrak{a}\), \(\mathfrak{b}\) is again an ideal of \(\mathfrak{K}\). More precisely, if \(\mathfrak{a}\) and \(\mathfrak{b}\) are given by}
\[\mathfrak{a}=[\alpha_1, \alpha_2, \cdots, \alpha_p],\quad \mathfrak{b}=[\beta_1, \beta_2, \cdots, \beta_q]\tag{1}\]
\emph{we have for the product \(\mathfrak{a}\mathfrak{b}\) the ideal}
\[\EqKey{en-eq-61-2}\mathfrak{a}\cdot\mathfrak{b}=[\alpha_1\beta_1, \alpha_1\beta_2, \cdots, \alpha_1\beta_q, \alpha_2\beta_1, \cdots, \alpha_p\beta_q].\tag{2}\]
The proof is clear from the definition of the product. The ``commutative'' and ``associative'' laws hold for products of ideals\Fn{As follows at once from \Go{en-eq-61-2}{(2)}.}:
\[\mathfrak{a}\cdot\mathfrak{b}=\mathfrak{b}\cdot\mathfrak{a},\quad (\mathfrak{a}\cdot\mathfrak{b})\cdot\mathfrak{c}=\mathfrak{a}\cdot(\mathfrak{b}\cdot\mathfrak{c}).\tag{3}\]

We have the following important theorem: \emph{If \(\mathfrak{a}=[\alpha_0,\penalty300  \alpha_1,\penalty300  \cdots,\penalty300  \alpha_r]\) is any ideal of \(\mathfrak{K}\), there is a second ideal \(\mathfrak{b}\) in \(\mathfrak{K}\) such that \(\mathfrak{a}\cdot\mathfrak{b}\) is a principal ideal \([c]\) with \(c\) a rational integer.} For the proof let \(\varphi(z)\) stand for the function
\[\varphi(z)=\alpha_0z^r+\alpha_1z^{r-1}+\alpha_2z^{r-2}+\cdots+\alpha_r\tag{4}\]
and \(\psi(z)\) for the product of the \((n-1)\) functions conjugate to \(\varphi(z)\):
\[\left\{\begin{aligned} &\alpha_0'z^r+\alpha_1'z^{r-1}+\alpha_2'z^{r-2}+\cdots+\alpha_r', \\ &\alpha_0''z^r+\alpha_1''z^{r-1}+\alpha_2''z^{r-2}+\cdots+\alpha_r'', \\ \hdotsfor{2} \end{aligned}\right..\tag{5}\]
The function \(\psi(z)\) is of degree \(s=(n-1)r\)
\[\psi(z)=\beta_0z^s+\beta_1z^{s-1}+\beta_2z^{s-2}+\cdots+\beta_s\tag{6}\]
and has for its coefficients integers \(\beta\) of \(\mathfrak{K}\). They are integers because we can calculate them by multiplication and addition from the integers \(\alpha_1'\), \(\cdots\). They lie in \(\mathfrak{K}\) because the product
\[f(z)=\varphi(z)\cdot\psi(z)=c_0z^m+c_1z^{m-1}+c_2z^{m-2}+\cdots+c_m\tag{7}\]
of degree \(m=n\cdot r\) has rational integer coefficients \(c_0\), \(c_1\), \(\cdots\). If the positive rational integer \(c\) is the greatest common divisor of the \((m+1)\) numbers \(c_0\), \(c_1\), \(\cdots\), \(c_m\), then by the generalized theorem of \Sp{Gauss} (cf. \Go{en-f-FR3-6}{p. 6}) \(c\) divides all \((r+1)(s+1)\) products \(\alpha_i\beta_k\). If we put \([\beta_0,\penalty300  \beta_1,\penalty300  \cdots,\penalty300  \beta_s]=\mathfrak{b}\), all numbers of the ideal \(\mathfrak{a}\cdot\mathfrak{b}\) are divisible by \(c\) and thus contained in the ideal \([c]\). But \(\mathfrak{a}\cdot\mathfrak{b}\) also contains the numbers \(c_0\), \(c_1\), \(\cdots\), \(c_m\) and hence every number
\[\EqKey{en-eq-62-8}e_0c_0+e_1c_1+\cdots+ e_mc_m\tag{8}\]
with rational integers \(e\). We can choose these \(e\) so that the number \Go{en-eq-62-8}{(8)} equals the greatest common divisor \(c\) of the numbers \(c_0\), \(c_1\), \(\cdots\), \(c_m\)\Fn{We have already used this fact many times for \(m=1\) in vols. I and II. The theorem for arbitrary \(m\) follows easily from this by induction.}. Thus \(\mathfrak{a}\cdot\mathfrak{b}\) also contains \(c\) and hence every number of the ideal \([c]\), that is, we have proved that \(\mathfrak{a}\cdot\mathfrak{b}=[c]\).

The last theorem has the following further consequence: \emph{From \(\mathfrak{a}\cdot\mathfrak{c}=\mathfrak{b}\cdot\mathfrak{c}\) it follows that \(\mathfrak{a}=\mathfrak{b}\). Two ideals \(\mathfrak{a}\) and \(\mathfrak{b}\) are equal if on multiplication by an ideal \(\mathfrak{c}\)} \NFolio{FR3}{18}\emph{they give equal products \(\mathfrak{a}\cdot\mathfrak{c}\) and \(\mathfrak{b}\cdot\mathfrak{c}\).} For if \(\mathfrak{c}\cdot\mathfrak{c}'=[c]\), where \(c\) is rational and integral, then multiplying \(\mathfrak{a}\cdot\mathfrak{c}=\mathfrak{b}\cdot\mathfrak{c}\) by \(\mathfrak{c}'\) and using the associative law gives
\[\mathfrak{a}\cdot[c]=\mathfrak{b}\cdot[c].\]
From this \(\mathfrak{a}=\mathfrak{b}\) follows at once.

\Head{\SecKey{1.1-s11}\HeadMark{1.1-h64}{§ 11. Divisibility of Ideals}§ 11. Divisibility of Ideals.}
If the difference of two numbers \(\alpha\) and \(\alpha'\) of \(\mathfrak{K}\) is divisible by the integer \(\mu\) which likewise belongs to \(\mathfrak{K}\), then \(\alpha\) and \(\alpha'\) are said to be ``congruent'' with respect to the modulus \(\mu\) or modulo \(\mu\):
\[\alpha'\equiv\alpha \pmod{\mu}.\]
All the integers of \(\mathfrak{K}\) congruent modulo \(\mu\) are grouped together in a ``number class'' modulo \(\mu\). Every positive rational integer \(m\) belongs to \(\mathfrak{K}\). \emph{The integers of the field \(\mathfrak{K}\) of degree \(n\) give altogether \(m^n\) distinct number classes modulo \(m\).} For if we express these integers, according to \Go{en-eq-45-1}{(1)} on \Go{en-f-FR3-11}{p. 11}, in terms of a basis \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) of the field, then the two numbers
\[\alpha=e_1\beta_1+e_2\beta_2+\cdots+e_n\beta_n,\quad \alpha'=e_1'\beta_1+e_2'\beta_2+\cdots+e_n'\beta_n\]
are congruent modulo \(m\) if and only if the \(n\) congruences \(e_i'\equiv e_i \pmod{m}\) hold. From this it follows further, quite easily, that \emph{there are only a limited number of ideals \(\mathfrak{a}\) in \(\mathfrak{K}\) that contain a prescribed positive rational integer \(m\).} For as soon as such an ideal \(\mathfrak{a}\) contains the number \(\alpha\), it contains the whole number class \(\mkern-8mu\mon{m}\) to which \(\alpha\) belongs. But we can form only finitely many combinations in all from the \(m^n\) number classes.

For the divisibility of ideals we give the following definition: \emph{An ideal \(\mathfrak{a}\) of \(\mathfrak{K}\) is ``divisible'' by an ideal \(\mathfrak{b}\) of this field if there is an ideal \(\mathfrak{c}\) in \(\mathfrak{K}\) for which \(\mathfrak{a}=\mathfrak{b}\cdot\mathfrak{c}\).} We call the ideal \(\mathfrak{b}\) (and of course \(\mathfrak{c}\) too) a ``divisor'' of \(\mathfrak{a}\) and say that \(\mathfrak{b}\) ``divides \(\mathfrak{a}\).'' \emph{All numbers of \(\mathfrak{a}\) are contained in \(\mathfrak{b}\)}\Fn{Conversely, all numbers of \(\mathfrak{b}\) are contained in \(\mathfrak{a}\) only when \(\mathfrak{c}=\mathfrak{e}\) and \(\mathfrak{a}=\mathfrak{b}\). Thus a ``proper'' divisor \(\mathfrak{b}\) of \(\mathfrak{a}\), as a set of numbers, is more extensive than \(\mathfrak{a}\). This is the reverse of the concept of divisor for fields and groups and makes the argument a little awkward at first.}. Conversely we have the following exceedingly simple theorem: \emph{If all the numbers of an ideal \(\mathfrak{a}\) are contained in an ideal \(\mathfrak{b}\), then \(\mathfrak{b}\) is a divisor of \(\mathfrak{a}\).} For let \(\mathfrak{c}'\) be an ideal giving a product \(\mathfrak{b}\cdot\mathfrak{c}'=[c]\) with positive rational \(c\). Since all the numbers of \(\mathfrak{a}\) lie in \(\mathfrak{b}\), all the numbers of \(\mathfrak{a}\cdot\mathfrak{c}'\) are divisible by \(c\). We can therefore write \(\mathfrak{a}\cdot\mathfrak{c}'\) in the form \([c\gamma_1,\penalty300  c\gamma_2,\penalty300  \cdots,\penalty300  c\gamma_k]\), where the \(\gamma\) are integers of \(\mathfrak{K}\). If we define the ideal \(\mathfrak{c}\) by \([\gamma_1,\penalty300  \gamma_2,\penalty300  \cdots,\penalty300  \gamma_k]\), then \(\mathfrak{a}\cdot\mathfrak{c}'=[c]\cdot\mathfrak{c}\), and we find
\[\mathfrak{a}\cdot\mathfrak{c}'=[c]\cdot\mathfrak{c}=(\mathfrak{b}\cdot\mathfrak{c}')\cdot \mathfrak{c}=(\mathfrak{b}\cdot\mathfrak{c})\cdot\mathfrak{c}'.\]
The last theorem of \Go{en-1.1-s10}{§ 10} gives \(\mathfrak{a}=\mathfrak{b}\cdot\mathfrak{c}\), as we had to prove.

\NFolio{FR3}{19}If \(\mathfrak{a}\) and \(\mathfrak{a}'\) are any two ideals of \(\mathfrak{K}\) given by
\[\mathfrak{a}=[\alpha_1, \alpha_2, \cdots, \alpha_i],\quad \mathfrak{a}'=[\alpha_1', \alpha_2', \cdots, \alpha_k']\tag{1}\]
we are to call the ideal
\[\EqKey{en-eq-67-2}\mathfrak{b}=[\alpha_1, \alpha_2, \cdots, \alpha_i, \alpha_1', \alpha_2', \cdots, \alpha_k']\tag{2}\]
the ``greatest common divisor'' of the ideals \(\mathfrak{a}\) and \(\mathfrak{a}'\). To begin with, \(\mathfrak{b}\) is clearly a divisor of both \(\mathfrak{a}\) and \(\mathfrak{a}'\). But every ideal that divides both \(\mathfrak{a}\) and \(\mathfrak{a}'\) contains the numbers \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_i\), \(\alpha_1'\), \(\cdots\), \(\alpha_k'\) and is thus a divisor of \(\mathfrak{b}\). Two ideals \(\mathfrak{a}\) and \(\mathfrak{a}'\) whose greatest common divisor is the unit ideal \(\mathfrak{e}\) are said to be ``coprime.''

Here are a few more simple consequences: \emph{If two ideals \(\mathfrak{a}\) and \(\mathfrak{b}\) satisfy the equation \(\mathfrak{a}\cdot\mathfrak{b}=\mathfrak{e}\), then \(\mathfrak{a}=\mathfrak{e}\) and \(\mathfrak{b}=\mathfrak{e}\).} For both \(\mathfrak{a}\) and \(\mathfrak{b}\) contain all the numbers of \(\mathfrak{e}\), that is, all the integers of \(\mathfrak{K}\). \emph{A given ideal \(\mathfrak{a}\) has only finitely many divisors.} For if we choose the ideal \(\mathfrak{c}\) so that \(\mathfrak{a}\cdot\mathfrak{c}=[c]\), where \(c\) is rational and integral, then \(c\) occurs in \(\mathfrak{a}\) and hence in every divisor of \(\mathfrak{a}\). But there are only finitely many ideals in \(\mathfrak{K}\) containing \(c\). \emph{If \(\mathfrak{a}=\mathfrak{b}\cdot\mathfrak{c}\) and \(\mathfrak{c}\) is not the unit ideal, then \(\mathfrak{b}\) has fewer divisors than \(\mathfrak{a}\).} For every divisor of \(\mathfrak{b}\) is also a divisor of \(\mathfrak{a}\). But not every divisor of \(\mathfrak{a}\) is also a divisor of \(\mathfrak{b}\). The ideal \(\mathfrak{a}\) itself, for example, divides \(\mathfrak{a}\) but does not divide \(\mathfrak{b}\). For if \(\mathfrak{a}\) divided \(\mathfrak{b}\), there would be an ideal \(\mathfrak{d}\) for which \(\mathfrak{b}=\mathfrak{a}\cdot\mathfrak{d}\). We should then have
\[\mathfrak{a}\cdot\mathfrak{e}=\mathfrak{a}=\mathfrak{b}\cdot\mathfrak{c}=\mathfrak{a}\cdot(\mathfrak{d}\cdot\mathfrak{c}),\quad \mathfrak{d}\cdot\mathfrak{c}=\mathfrak{e},\quad \mathfrak{c}=\mathfrak{e}\]
contrary to the hypothesis.

\Head{\SecKey{1.1-s12}\HeadMark{1.1-h69}{§ 12. Decomposition of an Ideal into a Product of Prime Ideals}§ 12. Decomposition of an Ideal into a Product of Prime Ideals.}
Every ideal has itself and the unit ideal as divisors. An ideal different from \(\mathfrak{e}\) that has only these two divisors is called a ``prime ideal,'' and we will denote it by \(\mathfrak{p}\). \emph{Every ideal \(\mathfrak{a}\) different from \(\mathfrak{e}\) is divisible by at least one prime ideal \(\mathfrak{p}\).} For let the divisors of \(\mathfrak{a}\) other than \(\mathfrak{e}\) be
\[\EqKey{en-eq-70-1}\mathfrak{a}, \mathfrak{b}, \mathfrak{c}, \cdots\tag{1}\]
Their number is at least 1 and lies below a finite bound fixed once \(\mathfrak{a}\) is given. For each ideal \Go{en-eq-70-1}{(1)} we also count the divisors other than \(\mathfrak{e}\). This gives us a finite list of numbers, all at least 1 and all below that bound. Among these numbers of divisors there is a least. Suppose the divisor \(\mathfrak{b}\) has this least number. If the number of divisors of \(\mathfrak{b}\) is greater than 1, there is a decomposition \(\mathfrak{b}=\mathfrak{b}'\cdot\mathfrak{b}''\) in which, by the last theorem of \Go{en-1.1-s11}{§ 11}, the ideal \(\mathfrak{b}'\) has fewer divisors than \(\mathfrak{b}\). But \(\mathfrak{b}'\) is also a divisor of \(\mathfrak{a}\) and so occurs in the list \Go{en-eq-70-1}{(1)}. We thus contradict the assumption that \(\mathfrak{b}\) is an ideal of the list \Go{en-eq-70-1}{(1)} with the least number of divisors. Hence the number of divisors of \(\mathfrak{b}\) is 1, and \(\mathfrak{b}\) is a prime ideal \(\mathfrak{p}\).

The following theorem is now fundamental: \emph{If the prime ideal \(\mathfrak{p}\) divides the product \(\mathfrak{a}\cdot\mathfrak{b}\) of the two ideals \(\mathfrak{a}\) and \(\mathfrak{b}\), then \(\mathfrak{p}\) divides at least} \NFolio{FR3}{20}\emph{one of the factors \(\mathfrak{a}\), \(\mathfrak{b}\).} We suppose that \(\mathfrak{p}\) does not divide \(\mathfrak{b}\) and must then show that \(\mathfrak{p}\) is a divisor of \(\mathfrak{a}\). Since
\[\mathfrak{b}=[\beta_1,\ \beta_2,\ \cdots,\ \beta_r]\text{ and }\mathfrak{p}=[\gamma_1,\ \gamma_2,\ \cdots,\ \gamma_s]\]
are coprime, we have
\[[\beta_1,\ \beta_2,\ \cdots,\ \beta_r,\quad \gamma_1,\ \gamma_2,\ \cdots,\ \gamma_s]=\mathfrak{e}\]
and the number \(1\) contained in \(\mathfrak{e}\) can be expressed in the form
\[1=\lambda_1\beta_1+\lambda_2\beta_2+\cdots+\lambda_r\beta_r+\mu_1\gamma_1+\mu_2\gamma_2+\cdots+\mu_s\gamma_s\]
by means of integers \(\lambda\) and \(\mu\) of \(\mathfrak{K}\). Thus we can write any number \(\alpha\) of \(\mathfrak{a}\) as a sum of two terms
\[\alpha=\alpha(\lambda_1\beta_1+\lambda_2\beta_2+\cdots+\lambda_r\beta_r)+\alpha(\mu_1\gamma_1+\mu_2\gamma_2+\cdots+\mu_s\gamma_s).\]
The first term belongs to \(\mathfrak{p}\), since \(\mathfrak{p}\) is a divisor of \(\mathfrak{a}\cdot\mathfrak{b}\). The second term likewise belongs to \(\mathfrak{p}\), since the expression in parentheses is a number of \(\mathfrak{p}\). Thus every number \(\alpha\) of \(\mathfrak{a}\) lies in \(\mathfrak{p}\), so that \(\mathfrak{p}\) divides \(\mathfrak{a}\).

We now come to the ``fundamental theorem.'' \emph{Every ideal \(\mathfrak{a}\) of \(\mathfrak{K}\) different from \(\mathfrak{e}\) can be expressed as a product of finitely many prime ideals}
\[\EqKey{en-eq-72-2}\mathfrak{a}=\mathfrak{p}_1\cdot\mathfrak{p}_2\cdots\mathfrak{p}_m\tag{2}\]
\emph{and, apart from the order of the factors, in only one way}\Fn{Equal prime ideals, if any, in \Go{en-eq-72-2}{(2)} can be combined into powers of prime ideals. The unit ideal \(\mathfrak{e}\) has of course only itself as a divisor, since \(\mathfrak{e}\) is contained in no other ideal of \(\mathfrak{K}\).}. If \(\mathfrak{a}\) is itself a prime ideal, the theorem goes without saying. Otherwise by the next-to-last theorem \(\mathfrak{a}\) is divisible by a prime ideal \(\mathfrak{p}_1\). If we put \(\mathfrak{a}=\mathfrak{p}_1\cdot\mathfrak{b}\), then \(\mathfrak{b}\) has fewer divisors than \(\mathfrak{a}\). If \(\mathfrak{b}\) is still not a prime ideal, we have \(\mathfrak{b}=\mathfrak{p}_2\cdot\mathfrak{c}\), where \(\mathfrak{c}\) again has fewer divisors than \(\mathfrak{b}\). Since the number of divisors of \(\mathfrak{a}\) is bounded, this process comes to an end and gives us a representation \Go{en-eq-72-2}{(2)} of \(\mathfrak{a}\). Now let any representation of \(\mathfrak{a}\) as a product of prime ideals be given:
\[\EqKey{en-eq-72-3}\mathfrak{a}=\mathfrak{p}_1'\cdot\mathfrak{p}_2'\cdots\mathfrak{p}_l'.\tag{3}\]
We can then argue as follows. Since \(\mathfrak{p}_1\) divides the product \(\mathfrak{p}_1'\cdot(\mathfrak{p}_2'\cdot\mathfrak{p}_3'\cdots\mathfrak{p}_l')\), either \(\mathfrak{p}_1=\mathfrak{p}_1'\) or \(\mathfrak{p}_1\) divides \(\mathfrak{p}_2'\cdot(\mathfrak{p}_3'\cdot\mathfrak{p}_4'\cdots\mathfrak{p}_l')\). In the latter case either \(\mathfrak{p}_1=\mathfrak{p}_2'\) or \(\mathfrak{p}_1\) divides \(\mathfrak{p}_3'\cdot(\mathfrak{p}_4'\cdot\mathfrak{p}_5'\cdots\mathfrak{p}_l')\). Continuing in this way we see that \(\mathfrak{p}_1\) must occur among the ideals \(\mathfrak{p}_1'\), \(\cdots\), \(\mathfrak{p}_l'\). Let us imagine the factors in \Go{en-eq-72-3}{(3)} so ordered that \(\mathfrak{p}_1'=\mathfrak{p}_1\). From the two equations (cf. the last theorem of \Go{en-1.1-s10}{§ 10})
\[\mathfrak{b}=\mathfrak{p}_2\cdot\mathfrak{p}_3\cdots\mathfrak{p}_m,\quad \mathfrak{b}=\mathfrak{p}_2'\cdot\mathfrak{p}_3'\cdots\mathfrak{p}_l'\]
we infer in the same way that \(\mathfrak{p}_2\) occurs among the ideals \(\mathfrak{p}_2'\), \(\cdots\), \(\mathfrak{p}_l'\). We may put \(\mathfrak{p}_2'=\mathfrak{p}_2\). Continuing the procedure we find that we must have \(l=m\) and that the decomposition \Go{en-eq-72-2}{(2)} of \(\mathfrak{a}\) into a product of prime ideals can indeed be made in only one way apart from the order of the factors.

\NFolio{FR3}{21}In the quadratic field \(\mathfrak{K}=(\mathfrak{R},\ i\sqrt{5})\) considered on \Go{en-f-FR3-13}{pp. 13} ff. the principal ideal \([21]\) admits the two decompositions
\[\EqKey{en-eq-73-4}[21]=[3]\cdot[7],\quad [21]=[1+2i\sqrt{5}]\cdot[1-2i\sqrt{5}]\tag{4}\]
again into products of principal ideals. These latter ideals are not yet prime ideals. But it follows very easily from theorems to come that their greatest common divisors
\[\begin{aligned}\mathfrak{p}_1&=[3,\ 1+2i\sqrt{5}],\quad \mathfrak{p}_2=[3,\ 1-2i\sqrt{5}],\\ \mathfrak{p}_3&=[7,\ 1+2i\sqrt{5}],\quad \mathfrak{p}_4=[7,\ 1-2i\sqrt{5}]\end{aligned}\]
are prime ideals of the field \(\mathfrak{K}\). All the numbers of the product
\[\mathfrak{p}_1\cdot\mathfrak{p}_2=[9,\ 3+6i\sqrt{5},\quad 3-6i\sqrt{5},\ 21]\]
are divisible by \(3\), and since \(3=21-2\cdot 9\) is contained in the ideal \(\mathfrak{p}_1\cdot\mathfrak{p}_2\), we have \(\mathfrak{p}_1\cdot\mathfrak{p}_2=[3]\). All the numbers of the product
\[\mathfrak{p}_1\cdot\mathfrak{p}_3=[21,\ 7(1+2i\sqrt{5}),\ 3(1+2i\sqrt{5}),\ (1+2i\sqrt{5})^2]\]
are divisible by \((1+2i\sqrt{5})\), and since
\[1+2i\sqrt{5}=7(1+2i\sqrt{5})-2\cdot 3(1+2i\sqrt{5})\]
is contained in the ideal \(\mathfrak{p}_1\cdot\mathfrak{p}_3\), we have \(\mathfrak{p}_1\cdot\mathfrak{p}_3=[1+2i\sqrt{5}]\). In the same way we find
\[\mathfrak{p}_2\cdot\mathfrak{p}_4=[1-2i\sqrt{5}],\quad \mathfrak{p}_3\cdot\mathfrak{p}_4=[7].\]
The decomposition of \([21]\) into a product of prime ideals is
\[[21]=\mathfrak{p}_1\cdot\mathfrak{p}_2\cdot\mathfrak{p}_3\cdot\mathfrak{p}_4\]
and we arrive at the two decompositions \Go{en-eq-73-4}{(4)} by grouping the factors as follows:
\[[21]=(\mathfrak{p}_1\cdot\mathfrak{p}_2)\cdot(\mathfrak{p}_3\cdot\mathfrak{p}_4),\quad [21]=(\mathfrak{p}_1\cdot\mathfrak{p}_3)\cdot(\mathfrak{p}_2\cdot\mathfrak{p}_4).\]

\Head{\SecKey{1.1-s13}\HeadMark{1.1-h74}{§ 13. Consequences of the Fundamental Theorem}§ 13. Consequences of the Fundamental Theorem.}
Combining into powers the equal prime ideals that occur in the factorization of an ideal \(\mathfrak{a}\), we write the decomposition of \(\mathfrak{a}\) into a product of prime ideals in the form
\[\EqKey{en-eq-75-1}\mathfrak{a}=\mathfrak{p}_1^{\nu_1}\cdot\mathfrak{p}_2^{\nu_2}\cdots\mathfrak{p}_m^{\nu_m}\tag{1}\]
where the exponents are thus positive rational integers. The fundamental theorem we have just proved on the existence and uniqueness of this decomposition \Go{en-eq-75-1}{(1)} enables us to carry over to a number field \(\mathfrak{K}\) of degree \(n\) the familiar arguments used in questions of divisibility in the theory of rational numbers. We can at once give all the divisors of \(\mathfrak{a}\) in the form
\[\mathfrak{p}_1^{\tau_1}\cdot\mathfrak{p}_2^{\tau_2}\cdots\mathfrak{p}_m^{\tau_m}\tag{2}\]
where the \(\tau\) are any whole numbers in the intervals \(0\leqq\tau_1\leqq\nu_1\), \(0\leqq\tau_2\leqq\nu_2\), \(\cdots\). The greatest common \NFolio{FR3}{22}divisor of two ideals \(\mathfrak{a}\) and \(\mathfrak{a}'\) is the largest product of prime ideals common to the two decompositions \Go{en-eq-75-1}{(1)} of \(\mathfrak{a}\) and \(\mathfrak{a}'\). In place of \Go{en-eq-67-2}{(2)} on \Go{en-f-FR3-19}{p. 19} we use the still shorter notation \([\mathfrak{a},\ \mathfrak{a}']\) for this greatest common divisor. In just the same way we can derive the ``greatest common divisor'' of any number of ideals \(\mathfrak{a}\), \(\mathfrak{a}'\), \(\mathfrak{a}''\), \(\cdots\) from the prime ideal decompositions \Go{en-eq-75-1}{(1)} of \(\mathfrak{a}\), \(\mathfrak{a}'\), \(\mathfrak{a}''\), \(\cdots\) and again denote this divisor in the abbreviated form \([\mathfrak{a},\penalty300 \ \mathfrak{a}',\penalty300 \ \mathfrak{a}'',\penalty300 \ \cdots]\). If this divisor equals \(\mathfrak{e}\), we say that the ideals \(\mathfrak{a}\), \(\mathfrak{a}'\), \(\mathfrak{a}''\), \(\cdots\) are ``coprime.'' Since \(\mathfrak{e}\) also contains the number \(1\), we can, when \(\mathfrak{a}\), \(\mathfrak{a}'\), \(\mathfrak{a}''\) \(\cdots\) are coprime, take from each of these ideals a number \(\alpha\), \(\alpha'\), \(\alpha''\), \(\cdots\) in such a way that we have the equation
\[\alpha+\alpha'+\alpha''+\cdots=1.\tag{3}\]

Here is another important consequence: \emph{If \(\mathfrak{a}\) and \(\mathfrak{b}\) are any two ideals of \(\mathfrak{K}\), we can find an ideal \(\mathfrak{c}\) in \(\mathfrak{K}\) coprime to \(\mathfrak{b}\) which on multiplication by \(\mathfrak{a}\) gives a principal ideal \(\mathfrak{a}\cdot\mathfrak{c}=[\alpha]\).} For the proof let \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\cdots\), \(\mathfrak{p}_m\) denote the distinct prime ideals dividing the product \(\mathfrak{a}\cdot\mathfrak{b}\). If we use the representation \Go{en-eq-75-1}{(1)} for \(\mathfrak{a}\), the exponents \(\nu\) are now, of course, ``nonnegative'' integers, since an individual \(\nu\) vanishes when the corresponding \(\mathfrak{p}\) divides \(\mathfrak{b}\) but does not divide \(\mathfrak{a}\). We now define \(m\) ideals \(\mathfrak{d}_1\), \(\mathfrak{d}_2\), \(\cdots\), \(\mathfrak{d}_m\) by
\[\EqKey{en-eq-76-4}\left\{\begin{aligned}\mathfrak{d}_1&=\mathfrak{p}_2^{\nu_2+1}\cdot\mathfrak{p}_3^{\nu_3+1}\cdots\mathfrak{p}_m^{\nu_m+1},\\ \mathfrak{d}_2&=\mathfrak{p}_1^{\nu_1+1}\cdot\mathfrak{p}_3^{\nu_3+1}\cdots\mathfrak{p}_m^{\nu_m+1},\\ \hdotsfor{2}\\ \mathfrak{d}_m&=\mathfrak{p}_1^{\nu_1+1}\cdot\mathfrak{p}_2^{\nu_2+1}\cdots\mathfrak{p}_{m-1}^{\nu_{m-1}+1}.\end{aligned}\right.\tag{4}\]
Since these ideals are coprime, we can take from them the \(m\) numbers \(\delta_1\), \(\delta_2\), \(\cdots\), \(\delta_m\) in such a way that
\[\EqKey{en-eq-76-5}\delta_1+\delta_2+\cdots+\delta_m=1\tag{5}\]
holds. Further, we take from \(\mathfrak{p}_1^{\nu_1}\) a number \(\pi_1\) that does not belong to \(\mathfrak{p}_1^{\nu_1+1}\), and by \(\pi_2\), \(\pi_3\), \(\cdots\), \(\pi_m\) we mean numbers chosen in like manner from \(\mathfrak{p}_2^{\nu_2}\), \(\mathfrak{p}_3^{\nu_3}\), \(\cdots\), \(\mathfrak{p}_m^{\nu_m}\). From the numbers \(\delta\) and \(\pi\) we form the integer
\[\alpha=\delta_1\pi_1+\delta_2\pi_2+\cdots+\delta_m\pi_m.\tag{6}\]
By \Go{en-eq-76-4}{(4)} the \((m-1)\) numbers \(\delta_2\), \(\delta_3\), \(\cdots\), \(\delta_m\) lie in \(\mathfrak{p}_1^{\nu_1+1}\) and hence also in \(\mathfrak{p}_1\). Since \(1\) does not belong to the ideal \(\mathfrak{p}_1\), \(\delta_1\) too lies outside \(\mathfrak{p}_1\) [cf. \Go{en-eq-76-5}{(5)}]. The number \(\pi_1\) lies in \(\mathfrak{p}_1^{\nu_1}\) but not in \(\mathfrak{p}_1^{\nu_1+1}\). Thus the principal ideal \([\delta_1\pi_1]\) too is divisible by \(\mathfrak{p}_1^{\nu_1}\) but no longer by \(\mathfrak{p}_1^{\nu_1+1}\), so that \(\delta_1\pi_1\) occurs in \(\mathfrak{p}_1^{\nu_1}\) but not in \(\mathfrak{p}_1^{\nu_1+1}\). Since the numbers \(\delta_2\pi_2\), \(\cdots\), \(\delta_m\pi_m\) lie in \(\mathfrak{p}_1^{\nu_1+1}\) and hence in \(\mathfrak{p}_1^{\nu_1}\), \(\alpha\) lies in \(\mathfrak{p}_1^{\nu_1}\) but not in \(\mathfrak{p}_1^{\nu_1+1}\). Extending this argument in the same way to the prime ideals \(\mathfrak{p}_2\), \(\mathfrak{p}_3\), \(\cdots\), \(\mathfrak{p}_m\), we see that \([\alpha]\) is divisible by \(\mathfrak{a}\), but that none of the prime ideals \NFolio{FR3}{23}\(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\cdots\), \(\mathfrak{p}_m\) divides \([\alpha]\) to a higher power than it divides \(\mathfrak{a}\). If we accordingly write \([\alpha]=\mathfrak{a}\cdot\mathfrak{c}\), then \(\mathfrak{c}\) is divisible by none of the prime ideals \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\cdots\), \(\mathfrak{p}_m\). Thus \(\mathfrak{c}\) is coprime to \(\mathfrak{b}\), as we had to prove.

Suppose we have chosen the ideal \(\mathfrak{b}\) from the outset so that \(\mathfrak{a}\cdot\mathfrak{b}=[\alpha']\) too is a principal ideal, as is always possible (cf. \Go{en-f-FR3-17}{p. 17}). Then \(\mathfrak{a}\) is the greatest common divisor of the two principal ideals \([\alpha]\) and \([\alpha']\), and we arrive at the following important theorem: \emph{Every ideal \(\mathfrak{a}\) of \(\mathfrak{K}\) can be expressed as the greatest common divisor of two principal ideals \([\alpha]\), \([\alpha']\) of this field, so that \(\mathfrak{a}=[\alpha,\ \alpha']\) and hence all the numbers of \(\mathfrak{a}\) can be expressed in terms of two of them, \(\alpha\) and \(\alpha'\), in the form \((\lambda\alpha+\lambda'\alpha')\) with arbitrary integers \(\lambda\), \(\lambda'\) of \(\mathfrak{K}\).} We have already mentioned this theorem on \Go{en-f-FR3-16}{p. 16}.

\Head{\SecKey{1.1-s14}\HeadMark{1.1-h78}{§ 14. Bases of an Ideal}§ 14. Bases of an Ideal.}
A basis of an ideal \(\mathfrak{a}\) in the field \(\mathfrak{K}\) of degree \(n\) consisted of \(n\) numbers \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) of \(\mathfrak{a}\) whose discriminant \(D(\alpha_1,\penalty300 \ \alpha_2,\penalty300 \ \cdots,\penalty300 \ \alpha_n)\) was nonzero and of least absolute value. In terms of this basis every number \(\alpha\) of \(\mathfrak{a}\) can be written in the form
\[\EqKey{en-eq-79-1}\alpha=e_1\alpha_1+e_2\alpha_2+\cdots+e_n\alpha_n\tag{1}\]
by means of rational integers \(e\), and in only one way. Also, every expression \Go{en-eq-79-1}{(1)} with rational integers \(e\) is a number of \(\mathfrak{a}\). \emph{Conversely, any system of \(n\) numbers \(\alpha_1'\), \(\alpha_2'\), \(\cdots\), \(\alpha_n'\) of \(\mathfrak{a}\) in terms of which all the integers of \(\mathfrak{a}\) can be expressed linearly and homogeneously with rational integer coefficients is necessarily a basis of \(\mathfrak{a}\).} In particular we can express the numbers of the first basis themselves by \(n\) equations
\[\alpha_i=e_{i1}\alpha_1'+e_{i2}\alpha_2'+\cdots+e_{in}\alpha_n',\quad i=1,\ 2,\ \cdots,\ n.\tag{2}\]
It follows that
\[D(\alpha_1,\ \alpha_2,\ \cdots,\ \alpha_n)=|e_{ik}|^2\cdot D(\alpha_1',\ \alpha_2',\ \cdots,\ \alpha_n').\]
Now both factors on the right are rational integers and \(D(\alpha_1',\penalty300 \ \alpha_2',\penalty300 \ \cdots,\penalty300 \ \alpha_n')\) cannot be smaller in absolute value than \(D(\alpha_1,\penalty300 \ \alpha_2,\penalty300 \ \cdots,\penalty300 \ \alpha_n)\), so that
\[|e_{ik}|=\pm 1,\quad D(\alpha_1',\ \alpha_2',\ \cdots,\ \alpha_n')=D(\alpha_1,\ \alpha_2,\ \cdots,\ \alpha_n).\]
This proves our assertion, and we see \emph{that every homogeneous linear substitution on \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) with rational integer coefficients and determinant \(+1\) or \(-1\) again gives a basis of \(\mathfrak{a}\).}

We will now construct a particularly simple basis of an ideal from the numbers \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) of a basis of the field. For each \(i=1\), \(2\), \(\cdots\), \(n\) there are in \(\mathfrak{a}\) numbers \(\alpha\) of the form
\[\EqKey{en-eq-80-3}\alpha=e_1\beta_1+e_2\beta_2+\cdots+e_i\beta_i\tag{3}\]
\NFolio{FR3}{24}and in particular there are such numbers with \(e_i\neq 0\). For by the second theorem of \Go{en-1.1-s10}{§ 10} (\Go{en-f-FR3-17}{p. 17}) there are nonzero rational integers in \(\mathfrak{a}\). But if \(e_i\) is such a number, then \(e_i\beta_i\) too belongs to \(\mathfrak{a}\). Now for each index \(i\) we denote by \(\mathfrak{A}_i\) the system of all numbers \Go{en-eq-80-3}{(3)} that occur in \(\mathfrak{a}\). Let \(h_{ii}\) be the least positive \(e_i\) that occurs among the numbers \Go{en-eq-80-3}{(3)} of \(\mathfrak{A}_i\). Suppose, for example, that it occurs in the number
\[\alpha_i=h_{i1}\beta_1+h_{i2}\beta_2+\cdots+h_{ii}\beta_i\tag{4}\]
of our system \(\mathfrak{A}_i\). Since the numbers of \(\mathfrak{A}_i\) are closed under addition and subtraction, the last coefficient \(e_i\) in every number of \(\mathfrak{A}_i\) is a multiple of \(h_{ii}\). For if there were in \(\mathfrak{A}_i\) a number \Go{en-eq-80-3}{(3)} with \(e_i\not\equiv 0 \pmod{h_{ii}}\), we could, by adding or subtracting a multiple of \(\alpha_i\), make from it a number \Go{en-eq-80-3}{(3)} of \(\mathfrak{A}_i\) with \(0<e_i<h_{ii}\), contrary to our assumption about \(h_{ii}\). Since for every number \Go{en-eq-80-3}{(3)} of \(\mathfrak{A}_i\) the coefficient \(e_i\) is thus a product \(c_ih_{ii}\) with \(c_i\) a rational integer, we get from \(\alpha\), in the difference \((\alpha-c_i\alpha_i)\), a number belonging to \(\mathfrak{A}_{i-1}\). If \(\alpha\) already belonged to \(\mathfrak{A}_{i-1}\), we are to take \(c_i=0\) here.

Now if \(\alpha\) is any number of \(\mathfrak{a}=\mathfrak{A}_n\), we form from it the difference \((\alpha-c_n\alpha_n)\) contained in \(\mathfrak{A}_{n-1}\), from this in turn the difference \((\alpha-c_n\alpha_n-c_{n-1}\alpha_{n-1})\) contained in \(\mathfrak{A}_{n-2}\), and so on. After \((n-1)\) steps there remains a difference contained in \(\mathfrak{A}_1\), of the form \(c_1\alpha_1\). For the number \(\alpha=0\) of \(\mathfrak{a}\) we must of course take all the numbers \(c\) equal to \(0\). We arrive at the following theorem: \emph{For every ideal \(\mathfrak{a}\) of \(\mathfrak{K}\) we can construct a basis \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) whose numbers are expressed in terms of a previously chosen basis \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) of the field as follows:}
\[\EqKey{en-eq-81-5}\left\{\begin{aligned}\alpha_1&=h_{11}\beta_1,\\ \alpha_2&=h_{21}\beta_1+h_{22}\beta_2,\\ \alpha_3&=h_{31}\beta_1+h_{32}\beta_2+h_{33}\beta_3,\\ \hdotsfor{2},\\ \alpha_n&=h_{n1}\beta_1+h_{n2}\beta_2+\cdots+h_{nn}\beta_n;\end{aligned}\right.\tag{5}\]
\emph{the \(h\) are rational integers, and in particular \(h_{11}\), \(h_{22}\), \(\cdots\), \(h_{nn}\) are positive.} Let us call such a basis a ``normal basis'' of \(\mathfrak{a}\), bearing in mind that this name has no absolute meaning, since it rests on a prior choice of a basis \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) of the field.

\Head{\SecKey{1.1-s15}\HeadMark{1.1-h82}{§ 15. Norms and Congruences}§ 15. Norms and Congruences.}
If \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) form a basis of the field and \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) a basis of the ideal \(\mathfrak{a}\), then the positive square root
\[\EqKey{en-eq-83-1}\sqrt{\frac{D(\alpha_1,\ \alpha_2,\ \cdots,\ \alpha_n)}{D(\beta_1,\ \beta_2,\ \cdots,\ \beta_n)}}\tag{1}\]
is a positive rational integer independent of the choice of bases and characteristic of the ideal \(\mathfrak{a}\) of \(\mathfrak{K}\). We call it the ``norm'' of the \NFolio{FR3}{25}ideal \(\mathfrak{a}\) and denote it by \(N(\mathfrak{a})\). With the normal basis \Go{en-eq-81-5}{(5)} on \Go{en-f-FR3-24}{p. 24} we have simply
\[N(\mathfrak{a})=h_{11}\cdot h_{22}\cdot h_{33}\cdots h_{nn}.\tag{2}\]
For a principal ideal we have the following theorem: \emph{The norm of a principal ideal \([\alpha]\) equals the absolute value of the norm of the number \(\alpha\):}
\[\EqKey{en-eq-83-3}N([\alpha])=|N(\alpha)|.\tag{3}\]
For the numbers \(\alpha\beta_1\), \(\alpha\beta_2\), \(\cdots\), \(\alpha\beta_n\) form a basis of \([\alpha]\). Indeed, for the discriminant of this system of numbers formed according to \Go{en-f-FR3-10}{p. 10} we find
\[D(\alpha\beta_1,\ \alpha\beta_2,\ \cdots,\ \alpha\beta_n)=(\alpha\cdot\alpha'\cdot\alpha''\cdots\alpha^{(n-1)})^2\cdot D(\beta_1,\ \beta_2,\ \cdots,\ \beta_n)\]
where the first pair of parentheses on the right encloses the product of the \(n\) conjugate numbers \(\alpha\), \(\alpha'\), \(\cdots\), \(\alpha^{(n-1)}\), that is, the norm \(N(\alpha)\).

To explain the meaning of \(N(\mathfrak{a})\) in general we give the following definition. Two integers \(\beta\) and \(\gamma\) of \(\mathfrak{K}\) are said to be congruent with respect to the ``modulus'' \(\mathfrak{a}\) or, for short, ``congruent \(\mkern-8mu\mon{\mathfrak{a}}\)'', in symbols
\[\EqKey{en-eq-84-4}\beta\equiv\gamma \pmod{\mathfrak{a}}\tag{4}\]
if the difference \((\beta-\gamma)\) lies in \(\mathfrak{a}\). For a principal ideal \(\mathfrak{a}=[\alpha]\) the congruence \Go{en-eq-84-4}{(4)} of course reduces to the congruence \(\beta\equiv\gamma \pmod{\alpha}\) already introduced on \Go{en-f-FR3-18}{p. 18}. We can calculate with the congruences \Go{en-eq-84-4}{(4)} just as we do with the congruences in the theory of rational numbers. From the congruences \(\beta\equiv\gamma\) and \(\beta'\equiv\gamma'\) holding \(\mkern-8mu\mon{\mathfrak{a}}\), for example, we easily deduce the congruences
\[\beta\pm\beta'\equiv\gamma\pm\gamma',\quad \beta\beta'\equiv\gamma\gamma' \pmod{\mathfrak{a}}.\]

If we group all the integers of \(\mathfrak{K}\) congruent \(\mkern-8mu\mon{\mathfrak{a}}\) in a single ``number class,'' we have the following theorem: \emph{There are altogether \(N(\mathfrak{a})\) distinct number classes \(\mkern-8mu\mon{\mathfrak{a}}\).} For if we use the normal basis \Go{en-eq-81-5}{(5)} on \Go{en-f-FR3-24}{p. 24} and the underlying basis \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) of the field, the \(N(\mathfrak{a})\) numbers
\[\EqKey{en-eq-85-5}\left\{\begin{gathered}e_1\beta_1+e_2\beta_2+\cdots+e_n\beta_n,\\ 0\leqq e_1<h_{11},\quad 0\leqq e_2<h_{22},\quad \cdots,\quad 0\leqq e_n<h_{nn}\end{gathered}\right.\tag{5}\]
give us a complete system of incongruent numbers \(\mkern-8mu\mon{\mathfrak{a}}\). The difference of two distinct numbers \Go{en-eq-85-5}{(5)}
\[\EqKey{en-eq-85-6}(e_1-e_1')\beta_1+(e_2-e_2')\beta_2+\cdots+(e_n-e_n')\beta_n\tag{6}\]
has coefficients that do not all vanish. But the last nonzero coefficient \((e_i-e_i')\) cannot be divisible by \(h_{ii}\), so that the number \Go{en-eq-85-6}{(6)} cannot belong to the system \(\mathfrak{A}_i\) (cf. \Go{en-f-FR3-24}{p. 24}), and hence cannot belong to \(\mathfrak{a}\) either. On the other hand, by successively subtracting suitable multiples \(c_n\alpha_n\), \(c_{n-1}\alpha_{n-1}\), \(\cdots\) of the numbers of the normal basis we can reduce any integer of \(\mathfrak{K}\) to one of the \(N(\mathfrak{a})\) numbers \Go{en-eq-85-5}{(5)}. Thus every integer of \(\mathfrak{K}\) is congruent \(\mkern-8mu\mon{\mathfrak{a}}\) to one of the numbers \Go{en-eq-85-5}{(5)}.

Let the numbers \(\varkappa_1\), \(\varkappa_2\), \(\cdots\), \(\varkappa_N\), where \(N=N(\mathfrak{a})\), furnish a ``system of representatives'' \(\mkern-8mu\mon{\mathfrak{a}}\) for all integers of \(\mathfrak{K}\). \NFolio{FR3}{26}Then no two of the \(N\) numbers \(\varkappa_1+1\), \(\varkappa_2+1\), \(\cdots\), \(\varkappa_N+1\) are congruent \(\mkern-8mu\mon{\mathfrak{a}}\) either, so that these last \(N\) numbers too form a system of representatives. It follows that
\[(\varkappa_1+1)+(\varkappa_2+1)+\cdots+(\varkappa_N+1)\equiv\varkappa_1+\varkappa_2+\cdots+\varkappa_N \pmod{\mathfrak{a}}\]
and hence \(N(\mathfrak{a})\equiv 0 \pmod{\mathfrak{a}}\). Using the second theorem of \Go{en-1.1-s11}{§ 11} (\Go{en-f-FR3-18}{p. 18}) we get the following result: \emph{The ideal \(\mathfrak{a}\) contains the positive integer \(N(\mathfrak{a})\), so that for a given value of the norm \(N(\mathfrak{a})\) there are only finitely many ideals \(\mathfrak{a}\) in \(\mathfrak{K}\).}

We have the rule
\[\EqKey{en-eq-87-7}N(\mathfrak{a}\cdot\mathfrak{p})=N(\mathfrak{a})\cdot N(\mathfrak{p})\tag{7}\]
where \(\mathfrak{a}\) is any ideal and \(\mathfrak{p}\) a prime ideal of \(\mathfrak{K}\). For the proof we choose from \(\mathfrak{a}\) a number \(\alpha\) not contained in \(\mathfrak{a}\cdot\mathfrak{p}\). Then \([\alpha]=\mathfrak{a}\cdot\mathfrak{b}\), where \(\mathfrak{b}\) is coprime to \(\mathfrak{p}\). Let systems of representatives \(\mkern-8mu\mon{\mathfrak{a}}\) and \(\mkern-8mu\mon{\mathfrak{p}}\) be
\[\varkappa_1,\ \varkappa_2,\ \cdots,\ \varkappa_N,\quad \pi_1,\ \pi_2,\ \cdots,\ \pi_P\]
where \(N=N(\mathfrak{a})\) and \(P=N(\mathfrak{p})\). We will have proved rule \Go{en-eq-87-7}{(7)} if we can show that
\[\EqKey{en-eq-87-8}\varkappa_l+\alpha\pi_m,\quad l=1,\ 2,\ \cdots,\ N,\quad m=1,\ 2,\ \cdots,\ P\tag{8}\]
is a system of representatives \(\mkern-8mu\mon{\mathfrak{a}\cdot\mathfrak{p}}\).

We will show first that no two distinct numbers \Go{en-eq-87-8}{(8)} can be congruent \(\mkern-8mu\mon{\mathfrak{a}\cdot\mathfrak{p}}\). For if
\[\EqKey{en-eq-88-9}\varkappa_{l'}+\alpha\pi_{m'}\equiv\varkappa_l+\alpha\pi_m \pmod{\mathfrak{a}\cdot\mathfrak{p}}\tag{9}\]
this congruence holds also \(\mkern-8mu\mon{\mathfrak{a}}\), and since \(\alpha\) lies in \(\mathfrak{a}\), it follows that \(\varkappa_{l'}\equiv\varkappa_l \pmod{\mathfrak{a}}\) and hence \(\varkappa_{l'}=\varkappa_l\). From \Go{en-eq-88-9}{(9)} we have further
\[\alpha(\pi_{m'}-\pi_m)\equiv 0, \pmod{\mathfrak{a}\cdot\mathfrak{p}}\]
so that \(\mathfrak{a}\cdot\mathfrak{p}\) is a divisor of
\[[\alpha(\pi_{m'}-\pi_m)]=[\alpha]\cdot[\pi_{m'}-\pi_m]=\mathfrak{a}\cdot\mathfrak{b}\cdot[\pi_{m'}-\pi_m].\]
Thus \(\mathfrak{p}\) divides \(\mathfrak{b}\cdot[\pi_{m'}-\pi_m]\) and, since \(\mathfrak{b}\) and \(\mathfrak{p}\) are coprime, also \([\pi_{m'}-\pi_m]\). It follows that \(\pi_{m'}\equiv\pi_m \pmod{\mathfrak{p}}\) and hence \(\pi_{m'}=\pi_m\), as we had to show.

Second, every integer \(\beta\) of \(\mathfrak{K}\) must be congruent \(\mkern-8mu\mon{\mathfrak{a}\cdot\mathfrak{p}}\) to some number \Go{en-eq-87-8}{(8)}. If \(\beta\) belongs to the class of \(\varkappa_l\) \(\mkern-8mu\mon{\mathfrak{a}}\), then \(\beta=\varkappa_l+\alpha'\), where \(\alpha'\) lies in \(\mathfrak{a}\). The number \(\alpha'\) lies in the greatest common divisor \(\mathfrak{a}\) of \(\mathfrak{a}\cdot\mathfrak{b}=[\alpha]\) and \(\mathfrak{a}\cdot\mathfrak{p}\), and so by \Go{en-eq-67-2}{(2)} on \Go{en-f-FR3-19}{p. 19} we can write it as the sum
\[\alpha'=\delta\alpha+\gamma\]
of a number \(\delta\alpha\) of \([\alpha]\) and a number \(\gamma\) of \(\mathfrak{a}\cdot\mathfrak{p}\). If \(\delta\) belongs to the class of \(\pi_m\) \(\mkern-8mu\mon{\mathfrak{p}}\), we have \(\delta=\pi_m+\pi\), where \(\pi\) lies in \(\mathfrak{p}\). We find
\[\alpha'=\alpha\pi_m+\alpha\pi+\gamma,\quad \beta=\varkappa_l+\alpha\pi_m+(\alpha\pi+\gamma)\]
and hence, as we had to prove, \(\beta\equiv\varkappa_l+\alpha\pi_m \pmod{\mathfrak{a}\cdot\mathfrak{p}}\), since \(\gamma\) and \(\alpha\pi\) lie in \(\mathfrak{a}\cdot\mathfrak{p}\).

\NFolio{FR3}{27}From \Go{en-eq-87-7}{(7)} we easily get by mathematical induction the following general theorem: \emph{The norm of the product of any two ideals \(\mathfrak{a}\) and \(\mathfrak{b}\) of \(\mathfrak{K}\) is equal to the product of the norms of \(\mathfrak{a}\) and \(\mathfrak{b}\).}
\[\EqKey{en-eq-90-10}N(\mathfrak{a}\cdot\mathfrak{b})=N(\mathfrak{a})\cdot N(\mathfrak{b}).\tag{10}\]
Suppose the theorem holds when \(\mathfrak{b}\) has fewer than \(\nu\) prime ideal divisors. Then it still holds when \(\mathfrak{b}\) has \(\nu\) prime ideal divisors. In the latter case write \(\mathfrak{b}=\mathfrak{p}\cdot\mathfrak{c}\), where \(\mathfrak{p}\) is one of these divisors. Then \(\mathfrak{c}\) has only \((\nu-1)\) prime ideal divisors, and so we have the following chain of equations:
\[\begin{gathered}N(\mathfrak{a}\cdot\mathfrak{b})=N\left(\mathfrak{a}\cdot(\mathfrak{p}\cdot\mathfrak{c})\right)=N\left((\mathfrak{a}\cdot\mathfrak{p})\cdot\mathfrak{c}\right)=N(\mathfrak{a}\cdot\mathfrak{p})\cdot N(\mathfrak{c})\\ =N(\mathfrak{a})\cdot N(\mathfrak{p})\cdot N(\mathfrak{c})=N(\mathfrak{a})\cdot N(\mathfrak{p}\cdot\mathfrak{c})=N(\mathfrak{a})\cdot N(\mathfrak{b}).\end{gathered}\]
We need only bear in mind that for \(\nu=1\) we proved the theorem in \Go{en-eq-87-7}{(7)}.

\Head{\SecKey{1.1-s16}\HeadMark{1.1-h91}{§ 16. Statement of Lemmas}§ 16. Statement of Lemmas.}
Before we consider the decomposition of a rational prime \(p\) into prime ideals of the field \(\mathfrak{K}\), let us establish two lemmas. \emph{If \(\gamma_1\), \(\gamma_2\), \(\cdots\), \(\gamma_n\) are any \(n\) integers of \(\mathfrak{K}\), and if}
\[\EqKey{en-eq-92-1}\alpha=c_1\gamma_1+c_2\gamma_2+\cdots+c_n\gamma_n\tag{1}\]
\emph{with \(n\) rational fractions \(c\) of least common denominator \(h\) is an integer, then the discriminant \(D(\gamma_1,\penalty300 \ \gamma_2,\penalty300 \ \cdots,\penalty300 \ \gamma_n)\) is divisible by \(h^2\).} If this discriminant vanishes, the theorem goes without saying. If it does not vanish, we express the \(\gamma\) in terms of the basis \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) of the field:
\[\gamma_i=e_{i1}\beta_1+e_{i2}\beta_2+\cdots+e_{in}\beta_n,\quad i=1,\ 2,\ \cdots,\ n.\]
The determinant \(e=|e_{ik}|\) is now different from \(0\) and of course rational and integral, and we have
\[D(\gamma_1,\ \gamma_2,\ \cdots,\ \gamma_n)=e^2\cdot \mathbf{D}\tag{2}\]
where \(\mathbf{D}\) is the fundamental number of \(\mathfrak{K}\). Hence \(D(\gamma_1,\penalty300 \ \gamma_2,\penalty300 \ \cdots,\penalty300 \ \gamma_n)\) is certainly divisible by \(e^2\). Since \(e\neq 0\), we can express every integer of \(\mathfrak{K}\) as a homogeneous linear form in \(\gamma_1\), \(\gamma_2\), \(\cdots\), \(\gamma_n\) with coefficients which, insofar as they are not rational integers, are at any rate rational fractions whose least common denominator divides \(e\). The integer \(\alpha\) expressed in \Go{en-eq-92-1}{(1)} has rational coefficients \(c\) of least common denominator \(h\). Hence \(h\) divides \(e\), so that \(h^2\) divides \(e^2\) and therefore \(D(\gamma_1,\penalty300 \ \gamma_2,\penalty300 \ \cdots,\penalty300 \ \gamma_n)\).

If \(\alpha\) and \(\beta\) are any integers, we have
\[\EqKey{en-eq-93-3}(\alpha+\beta)^p\equiv\alpha^p+\beta^p \pmod{p}\tag{3}\]
for every rational prime \(p\), since the binomial coefficients \(\binom{p}{1}\), \(\binom{p}{2}\), \(\cdots\), \(\binom{p}{p-1}\) are multiples of \(p\)\Fn{The congruence \Go{en-eq-93-3}{(3)} refers of course to the number field \((\mathfrak{R},\ \alpha,\ \beta)\).}. We easily generalize rule \Go{en-eq-93-3}{(3)} to
\[\EqKey{en-eq-93-4}(\alpha+\beta+\gamma+\cdots)^p\equiv\alpha^p+\beta^p+\gamma^p+\cdots \pmod{p}\tag{4}\]
\NFolio{FR3}{28}where \(\alpha\), \(\beta\), \(\gamma\), \(\cdots\) are any integers. If we form this congruence in particular for \(n\) conjugate integers \(\alpha\), \(\alpha'\), \(\alpha''\), \(\cdots\), \(\alpha^{(n-1)}\), the first of which belongs to our field \(\mathfrak{K}\), we get for the traces of \(\alpha\) and \(\alpha^p\)
\[\left(S(\alpha)\right)^p\equiv S(\alpha^p) \pmod{p}\]
and since by \Sp{Fermat}'s theorem in the theory of rational numbers \(\left(S(\alpha)\right)^p\) is congruent \(\mkern-8mu\mon{p}\) to \(S(\alpha)\), we find
\[\EqKey{en-eq-93-5}S(\alpha)\equiv S(\alpha^p) \pmod{p}.\tag{5}\]

By \Go{en-eq-42-8}{(8)} on \Go{en-f-FR3-11}{p. 11} we can express the discriminant \(D(\alpha_1,\penalty300 \ \alpha_2,\penalty300 \ \cdots,\penalty300 \ \alpha_n)\) of any \(n\) integers \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) of \(\mathfrak{K}\) in terms of the traces of the products of the \(\alpha\) taken two at a time. Thus on the strength of \Go{en-eq-93-5}{(5)} we arrive at the second lemma: \emph{For any \(n\) integers \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_n\) of \(\mathfrak{K}\) we have, with \(p\) denoting a rational prime:}
\[\EqKey{en-eq-94-6}D(\alpha_1,\ \alpha_2,\ \cdots,\ \alpha_n)\equiv D(\alpha_1^p,\ \alpha_2^p,\ \cdots,\ \alpha_n^p) \pmod{p}.\tag{6}\]

\Head{\SecKey{1.1-s17}\HeadMark{1.1-h95}{§ 17. Decomposition of Rational Primes into Prime Ideals}§ 17. Decomposition of Rational Primes into Prime Ideals\Fn{We say that an integer \(\alpha\) is divisible by an ideal \(\mathfrak{a}\) if \(\mathfrak{a}\) divides the principal ideal \([\alpha]\). We use the statement that an ideal \(\mathfrak{a}\) is divisible by an integer \(\alpha\) in the corresponding sense.}.}
Let \(a\) denote the least positive rational integer that occurs in an ideal \(\mathfrak{a}\) of \(\mathfrak{K}\). Then all the rational integers occurring in \(\mathfrak{a}\) are \(0\), \(\pm a\), \(\pm 2a\), \(\pm 3a\), \(\cdots\). It is clear that all multiples of \(a\) occur in the ideal \(\mathfrak{a}\). But if there were even one other rational integer, some number of the series \(1\), \(2\), \(\cdots\), \(a-1\) would also occur in \(\mathfrak{a}\), contrary to our assumption about \(a\). According to \Go{en-f-FR3-26}{p. 26}, \(\mathfrak{a}\) also contains the number \(N(\mathfrak{a})\). Since on the other hand \(\mathfrak{a}\) divides \([a]\) and hence \(N(\mathfrak{a})\) divides \(N([a])=a^n\), we have the following result: \emph{The norm \(N(\mathfrak{a})\) of the ideal \(\mathfrak{a}\) is a multiple of \(a\) and divides \(a^n\), where \(a\) denotes the least positive rational integer of \(\mathfrak{a}\).}

We have the following theorem: \emph{The least positive rational number occurring in a prime ideal \(\mathfrak{p}\) is a rational prime \(p\).} Suppose, contrary to the theorem, that the number \(a\) belonging to \(\mathfrak{p}\) equals \(a_1\cdot a_2\), where \(a_1\) and \(a_2\) are rational, integral, positive, and \(>1\). Since \(\mathfrak{p}\) divides \([a]=[a_1]\cdot[a_2]\), at least one of the ideals \([a_1]\), \([a_2]\), say \([a_1]\), is divisible by \(\mathfrak{p}\). Then the number \(a_1\) of the series \(2\), \(3\), \(4\), \(\cdots\), \(a-1\) would occur in \(\mathfrak{p}\), contrary to our assumption about \(a\). For the prime ideal \(\mathfrak{p}\) we will henceforth denote the least positive rational number in \(\mathfrak{p}\) by \(p\) instead of \(a\) and record the following theorem: \emph{If \(p\) denotes the rational prime contained in the prime ideal \(\mathfrak{p}\) as its least positive rational number, we have for \(N(\mathfrak{p})\) the expression}
\[\EqKey{en-eq-97-1}N(\mathfrak{p})=p^{\lambda}\tag{1}\]
\emph{where \(\lambda\) is a number of the series \(1\), \(2\), \(3\), \(\cdots\), \(n\) called the ``degree'' of the prime ideal \(\mathfrak{p}\).}

\NFolio{FR3}{29}We call \(\nu\) integers \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_{\nu}\) of \(\mathfrak{K}\) ``linearly independent over \(\mathfrak{R}\) \(\mkern-8mu\mon{\mathfrak{p}}\)'' if the congruence
\[e_1\alpha_1+e_2\alpha_2+\cdots+e_{\nu}\alpha_{\nu}\equiv 0 \pmod{\mathfrak{p}}\]
can be satisfied in rational integers \(e\) only by taking all \(\nu\) numbers \(e\equiv 0 \pmod{p}\). We then have the following theorem: \emph{Of the numbers \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) of a basis of the field precisely \(\lambda\) are linearly independent over \(\mathfrak{R}\) \(\mkern-8mu\mon{\mathfrak{p}}\).} Let us imagine the numbers \(\beta\) so ordered that \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_{\mu}\) are linearly independent over \(\mathfrak{R}\) \(\mkern-8mu\mon{\mathfrak{p}}\), while adjoining any further number \(\beta\) gives a system of \((\mu+1)\) numbers no longer linearly independent over \(\mathfrak{R}\) \(\mkern-8mu\mon{\mathfrak{p}}\). Since not all the numbers \(\beta\) lie in \(\mathfrak{p}\), we have \(1\leqq\mu\leqq n\), and for each of the \((n-\mu)\) numbers \(\beta_{\mu+1}\), \(\beta_{\mu+2}\), \(\cdots\), \(\beta_n\) we have, as we easily verify, a congruence
\[\beta_{\mu+i}\equiv e_{i1}\beta_1+e_{i2}\beta_2+\cdots+e_{i\mu}\beta_{\mu},\quad i=1,\ 2,\ \cdots,\ n-\mu\]
\(\mkern-8mu\mon{\mathfrak{p}}\) with rational integers \(e\). From this, as is easily seen, we have for every integer \(\alpha\) of \(\mathfrak{K}\) a representation
\[\alpha\equiv e_1\beta_1+e_2\beta_2+\cdots+e_{\mu}\beta_{\mu} \pmod{\mathfrak{p}}\]
with rational integers \(e\) uniquely determined \(\mkern-8mu\mon{p}\). Clearly we get a system of representatives for all the incongruent number classes \(\mkern-8mu\mon{\mathfrak{p}}\) if here we restrict the \(\mu\) numbers \(e\) to the interval \(0\leqq e<p\). Thus the number of these classes equals \(p^{\mu}\), so that we must have \(\mu=\lambda\). This proves our theorem.

Now let the principal ideal \([p]\) split into a product of \(m\) prime ideals
\[\EqKey{en-eq-99-2}[p]=\mathfrak{p}_1\cdot\mathfrak{p}_2\cdots\mathfrak{p}_m\tag{2}\]
among which occurs the one we have just denoted by \(\mathfrak{p}\). Each of these \(m\) prime ideals contains \(p\) as its least positive rational number, for it contains \(p\), so that the least positive rational integer of the ideal must divide \(p\)\Fn{The number \(1\) does not occur, since the prime ideal is different from \(\mathfrak{e}\).}. If \(\lambda_1\), \(\lambda_2\), \(\cdots\), \(\lambda_m\) are the degrees of the \(m\) prime ideals on the right of \Go{en-eq-99-2}{(2)}, we have
\[p^n=N\left([p]\right)=p^{\lambda_1}\cdot p^{\lambda_2}\cdots p^{\lambda_m}.\]
Since the degrees \(\lambda\) are at least \(1\), it follows that \emph{the principal ideal \([p]\) belonging to a rational prime \(p\) splits in the field \(\mathfrak{K}\) into the product of \(m\) prime ideals \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\cdots\), \(\mathfrak{p}_m\), where the number \(m\) belongs to the series \(1\), \(2\), \(\cdots\), \(n\). Each of these prime ideals contains \(p\) as its least positive rational number, and the sum of the degrees \(\lambda_1\), \(\lambda_2\), \(\cdots\), \(\lambda_m\) of these prime ideals equals \(n\).}

Let us now suppose that the prime ideal \(\mathfrak{p}\) occurs twice among the factors on the right of \Go{en-eq-99-2}{(2)}. Then \([p]=\mathfrak{a}\cdot\mathfrak{p}^2\), and the ideal \(\mathfrak{a}\cdot\mathfrak{p}\) is not yet divisible by \([p]\). Hence there is in \(\mathfrak{a}\cdot\mathfrak{p}\) a number \(\beta\) not divisible by \(p\). But since \((\mathfrak{a}\cdot\mathfrak{p})^2=\mathfrak{a}\cdot[p]\) is divisible by \([p]\), \(\beta^2\) and therefore \(\beta^p\) is divisible by \(p\). If we express \(\beta\) in terms of a basis \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) of the field
\[\beta=e_1\beta_1+e_2\beta_2+\cdots+e_n\beta_n\]
\NFolio{FR3}{30}the rational integers \(e\) are not all divisible by \(p\). Using congruence \Go{en-eq-93-4}{(4)} on \Go{en-f-FR3-27}{p. 27} and \Sp{Fermat}'s theorem we have
\[\beta^p\equiv e_1\beta_1^p+e_2\beta_2^p+\cdots+e_n\beta_n^p \pmod{p}\]
and hence, since \(\beta^p\) is divisible by \(p\),
\[e_1\beta_1^p+e_2\beta_2^p+\cdots+e_n\beta_n^p\equiv 0 \pmod{p}.\]
Thus
\[\EqKey{en-eq-100-3}\alpha=\frac{e_1}{p}\beta_1^p+\frac{e_2}{p}\beta_2^p+\cdots+\frac{e_n}{p}\beta_n^p\tag{3}\]
gives us an \emph{integer} whose coefficients are not all integers, since not all the \(e\) are divisible by \(p\). By the first lemma in \Go{en-1.1-s16}{§ 16} (\Go{en-f-FR3-27}{p. 27}) the square of the least common denominator \(p\) of the coefficients in \Go{en-eq-100-3}{(3)} occurs as a factor in \(D\left(\beta_1^p,\ \beta_2^p,\ \cdots,\ \beta_n^p\right)\). But by \Go{en-eq-94-6}{(6)} on \Go{en-f-FR3-28}{p. 28} we have
\[D\left(\beta_1^p,\ \beta_2^p,\ \cdots,\ \beta_n^p\right)\equiv D(\beta_1,\ \beta_2,\ \cdots,\ \beta_n) \pmod{p}\]
so that \(p\) divides \(D(\beta_1,\penalty300 \ \beta_2,\penalty300 \ \cdots,\penalty300 \ \beta_n)\) and hence the fundamental number \(\mathbf{D}\) of the field.

We started from the assumption that \([p]\) was divisible by the square \(\mathfrak{p}^2\) of a prime ideal \(\mathfrak{p}\) and found that then \(p\) divides \(\mathbf{D}\). Accordingly we record the following theorem: \emph{If the prime \(p\) does not divide the fundamental number \(\mathbf{D}\) of the field, then in the field \(\mathfrak{K}\) the principal ideal \([p]\) can be decomposed into a product of entirely ``distinct'' prime ideals.} This is the first part of a fundamental theorem of \Sp{Dedekind}\Fn{Cf. the paper ``Über die Diskriminanten endlicher Körper''\Qm{8}, Göttinger Abhandl., 1882.}\Qt{8}{``On the discriminants of finite fields''}, whose second part, far harder to prove, states that every rational prime \(p\) dividing the fundamental number \(\mathbf{D}\) does then indeed give in the field \(\mathfrak{K}\) an ideal \([p]\) divisible by the square of at least one prime ideal.

\Head{\SecKey{1.1-s18}\HeadMark{1.1-h102}{§ 18. Number Classes Coprime to an Ideal a}§ 18. Number Classes Coprime to an Ideal \(\mathfrak{a}\).}
By the greatest common divisor \(\mathfrak{d}\) of an ideal \(\mathfrak{a}\) and an integer \(\beta\) of \(\mathfrak{K}\) we mean the greatest common divisor of the ideals \(\mathfrak{a}\) and \([\beta]\). Abbreviating formula \Go{en-eq-67-2}{(2)} on \Go{en-f-FR3-19}{p. 19}, we denote \(\mathfrak{d}\) by \([\mathfrak{a},\ \beta]\). If \(\beta'\equiv\beta \pmod{\mathfrak{a}}\), then \((\beta'-\beta)\) lies in \(\mathfrak{a}\) and thus in \(\mathfrak{d}\). The sum \(\beta'\) of the numbers \(\beta\) and \((\beta'-\beta)\) also lies in \(\mathfrak{d}\), so that \(\mathfrak{d}\) divides the greatest common divisor \(\mathfrak{d}'=[\mathfrak{a},\ \beta']\). Since by starting with \(\beta'\) we see in the same way that \(\mathfrak{d}'\) divides \(\mathfrak{d}\), we have \(\mathfrak{d}'=\mathfrak{d}\). \emph{All the numbers of any one of the \(N(\mathfrak{a})\) number classes to be distinguished \(\mkern-8mu\mon{\mathfrak{a}}\) have the same greatest common divisor with \(\mathfrak{a}\), which we will call the greatest common divisor \(\mathfrak{d}\) of the number class and the ideal \(\mathfrak{a}\).} If \(\mathfrak{d}=\mathfrak{e}\), the number class is said to be ``coprime'' to \(\mathfrak{a}\).

In keeping with the notation customary in the theory of rational numbers, we denote the number of all number classes \(\mkern-8mu\mon{\mathfrak{a}}\) coprime to \(\mathfrak{a}\) \NFolio{FR3}{31}by \(\varphi(\mathfrak{a})\). We have the following theorem: \emph{If the ideals \(\mathfrak{a}\) and \(\mathfrak{b}\) are coprime, then}
\[\EqKey{en-eq-104-1}\varphi(\mathfrak{a}\cdot\mathfrak{b})=\varphi(\mathfrak{a})\cdot\varphi(\mathfrak{b}).\tag{1}\]
For the proof let \(\varkappa_1\), \(\varkappa_2\), \(\cdots\) stand for a system of representatives of the \(N(\mathfrak{a})\) number classes \(\mkern-8mu\mon{\mathfrak{a}}\) and similarly \(\lambda_1\), \(\lambda_2\), \(\cdots\) for a system of representatives of the \(N(\mathfrak{b})\) number classes \(\mkern-8mu\mon{\mathfrak{b}}\). Since \(\mathfrak{a}\) and \(\mathfrak{b}\) are coprime, we can take two numbers \(\alpha\) and \(\beta\) from these ideals in such a way that \(\alpha+\beta=1\). Then
\[\alpha\equiv 1 \pmod{\mathfrak{b}},\quad \beta\equiv 1 \pmod{\mathfrak{a}}.\tag{2}\]
Form the \(N(\mathfrak{a})\cdot N(\mathfrak{b})\) numbers
\[\EqKey{en-eq-104-3}\mu_{ik}=\beta\varkappa_i+\alpha\lambda_k,\quad i=1,\ 2,\ \cdots,\ N(\mathfrak{a}),\quad k=1,\ 2,\ \cdots,\ N(\mathfrak{b}).\tag{3}\]
No two of these numbers are congruent \(\mkern-8mu\mon{\mathfrak{a}\cdot\mathfrak{b}}\). For from
\[\beta\varkappa_{i'}+\alpha\lambda_{k'}\equiv\beta\varkappa_i+\alpha\lambda_k \pmod{\mathfrak{a}\cdot\mathfrak{b}}\]
it follows, since \(\alpha\equiv 0\), \(\beta\equiv 1 \pmod{\mathfrak{a}}\), that \(\varkappa_{i'}\equiv\varkappa_i \pmod{\mathfrak{a}}\) and hence \(i'=i\). Similarly we have \(k'=k\). The numbers \Go{en-eq-104-3}{(3)} thus form a system of representatives of the \(N(\mathfrak{a}\cdot\mathfrak{b})\) number classes \(\mkern-8mu\mon{\mathfrak{a}\cdot\mathfrak{b}}\). Now for \([\mu_{ik},\ \mathfrak{a}\cdot\mathfrak{b}]=\mathfrak{e}\) to hold it is necessary and sufficient that \(\mu_{ik}\) be coprime both to \(\mathfrak{a}\) and to \(\mathfrak{b}\). But we have
\[[\mu_{ik},\ \mathfrak{a}]=[\beta\varkappa_i,\ \mathfrak{a}]=[\varkappa_i,\ \mathfrak{a}]\]
so that \([\mu_{ik},\ \mathfrak{a}]=\mathfrak{e}\) holds if and only if \([\varkappa_i,\ \mathfrak{a}]=\mathfrak{e}\), that is, if \(\varkappa_i\) belongs to one of the \(\varphi(\mathfrak{a})\) classes \(\mkern-8mu\mon{\mathfrak{a}}\) coprime to \(\mathfrak{a}\). Extending this argument to \(\mathfrak{b}\) makes rule \Go{en-eq-104-1}{(1)} clear.

Now let any ideal \(\mathfrak{a}\) of \(\mathfrak{K}\) have the decomposition
\[\mathfrak{a}=\mathfrak{p}_1^{\nu_1}\cdot\mathfrak{p}_2^{\nu_2}\cdots\mathfrak{p}_m^{\nu_m}\tag{4}\]
where \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\cdots\), \(\mathfrak{p}_m\) are the distinct prime ideals dividing \(\mathfrak{a}\). Then by \Go{en-eq-104-1}{(1)}
\[\EqKey{en-eq-105-5}\varphi(\mathfrak{a})=\varphi(\mathfrak{p}_1^{\nu_1})\cdot\varphi(\mathfrak{p}_2^{\nu_2})\cdots\varphi\left(\mathfrak{p}_m^{\nu_m}\right).\tag{5}\]
To determine the individual factor \(\varphi(\mathfrak{p}^{\nu})\) let \(\sigma_1\), \(\sigma_2\), \(\sigma_3\), \(\cdots\) stand for a system of \(N(\mathfrak{p})\) incongruent numbers \(\mkern-8mu\mon{\mathfrak{p}}\). We again divide the numbers divisible by \(\mathfrak{p}\), which form one of these \(N(\mathfrak{p})\) classes, into classes \(\mkern-8mu\mon{\mathfrak{p}^{\nu}}\) whose number we denote by the symbol \((\mathfrak{p},\ \nu)\) and which we represent by \(\tau_1\), \(\tau_2\), \(\tau_3\), \(\cdots\). No two of the \((\mathfrak{p},\ \nu)\cdot N(\mathfrak{p})\) numbers
\[\EqKey{en-eq-105-6}\sigma_i+\tau_k,\quad i=1,\ 2,\ \cdots,\ N(\mathfrak{p}),\quad k=1,\ 2,\ \cdots,\ (\mathfrak{p},\ \nu)\tag{6}\]
are congruent \(\mkern-8mu\mon{\mathfrak{p}^{\nu}}\). For if
\[\EqKey{en-eq-105-7}\sigma_{i'}+\tau_{k'}\equiv\sigma_i+\tau_k \pmod{\mathfrak{p}^{\nu}}\tag{7}\]
we should have, since \(\tau\equiv 0 \pmod{\mathfrak{p}}\) in every case, \(\sigma_{i'}\equiv\sigma_i \pmod{\mathfrak{p}}\) and hence \(\sigma_{i'}=\sigma_i\). From \Go{en-eq-105-7}{(7)} it would then follow that \(\tau_{k'}\equiv\tau_k \pmod{\mathfrak{p}^{\nu}}\) and hence \(\tau_{k'}=\tau_k\). On the other hand every number \(\alpha\) of \(\mathfrak{K}\) is congruent \(\mkern-8mu\mon{\mathfrak{p}}\) to some \(\sigma_i\), and the number \((\alpha-\sigma_i)\) divisible by \(\mathfrak{p}\) is congruent \(\mkern-8mu\mon{\mathfrak{p}^{\nu}}\) to some \(\tau_k\), whence
\[\alpha\equiv\sigma_i+\tau_k \pmod{\mathfrak{p}^{\nu}}\]
\NFolio{FR3}{32}Thus the \((\mathfrak{p},\ \nu)\,N(\mathfrak{p})\) numbers \Go{en-eq-105-6}{(6)} form a system of representatives \(\mkern-8mu\mon{\mathfrak{p}^{\nu}}\), so that
\[N(\mathfrak{p}^{\nu})=(\mathfrak{p},\ \nu)\cdot N(\mathfrak{p}).\]
Applying rule \Go{en-eq-90-10}{(10)} on \Go{en-f-FR3-27}{p. 27} to the left-hand side, we get
\[\left(N(\mathfrak{p})\right)^{\nu}=(\mathfrak{p},\ \nu)\cdot N(\mathfrak{p}),\quad (\mathfrak{p},\ \nu)=\left(N(\mathfrak{p})\right)^{\nu-1}.\tag{8}\]

The \(N(\mathfrak{p}^{\nu})\) incongruent classes \(\mkern-8mu\mon{\mathfrak{p}^{\nu}}\) comprise in all the \(\varphi(\mathfrak{p}^{\nu})\) classes not divisible by \(\mathfrak{p}\) and the \((\mathfrak{p},\ \nu)\) incongruent classes \(\mkern-8mu\mon{\mathfrak{p}^{\nu}}\) divisible by \(\mathfrak{p}\):
\[N(\mathfrak{p}^{\nu})=\left(N(\mathfrak{p})\right)^{\nu}=\varphi(\mathfrak{p}^{\nu})+\left(N(\mathfrak{p})\right)^{\nu-1}.\]
From this we get
\[\varphi(\mathfrak{p}^{\nu})=\left(N(\mathfrak{p})\right)^{\nu}-\left(N(\mathfrak{p})\right)^{\nu-1}=N(\mathfrak{p}^{\nu})\left(1-\frac{1}{N(\mathfrak{p})}\right).\tag{9}\]
Using formula \Go{en-eq-105-5}{(5)} we arrive at the following general result: \emph{If \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\cdots\), \(\mathfrak{p}_m\) are all the distinct prime ideals dividing the ideal \(\mathfrak{a}\), the number \(\varphi(\mathfrak{a})\) of incongruent number classes \(\mkern-8mu\mon{\mathfrak{a}}\) coprime to \(\mathfrak{a}\) is given by}
\[\EqKey{en-eq-106-10}\varphi(\mathfrak{a})=N(\mathfrak{a})\cdot\prod_{i=1}^{m}\left(1-\frac{1}{N(\mathfrak{p}_i)}\right).\tag{10}\]

By \Go{en-eq-97-1}{(1)} on \Go{en-f-FR3-28}{p. 28} we find for the \(\nu\)th power of a prime ideal \(\mathfrak{p}\) of degree \(\lambda\)\Fn{Observe that \(\varphi(1)=\varphi(\mathfrak{e})\) must be put equal to \(1\), since all integers of \(\mathfrak{K}\) form just one number class \(\mkern-8mu\mon{\mathfrak{e}}\).}
\[\begin{gathered}\varphi(1)+\varphi(\mathfrak{p})+\varphi(\mathfrak{p}^2)+\cdots+\varphi(\mathfrak{p}^{\nu})=1+(p^{\lambda}-1)+p^{\lambda}(p^{\lambda}-1)\\ +p^{2\lambda}(p^{\lambda}-1)+\cdots+p^{(\nu-1)\lambda}(p^{\lambda}-1)=p^{\nu\lambda}=N(\mathfrak{p}^{\nu}).\end{gathered}\]
If now \(\mathfrak{a}\) is any ideal of \(\mathfrak{K}\) with the decomposition
\[\mathfrak{a}=\mathfrak{p}_1^{\nu_1}\cdot\mathfrak{p}_2^{\nu_2}\cdots\mathfrak{p}_m^{\nu_m}\]
we have the \(m\) equations
\[\begin{aligned}\varphi(1)+\varphi(\mathfrak{p}_1)+\varphi(\mathfrak{p}_1^2)+\cdots+\varphi(\mathfrak{p}_1^{\nu_1})&=N(\mathfrak{p}_1^{\nu_1}),\\ \varphi(1)+\varphi(\mathfrak{p}_2)+\varphi(\mathfrak{p}_2^2)+\cdots+\varphi(\mathfrak{p}_2^{\nu_2})&=N(\mathfrak{p}_2^{\nu_2}),\\ \hdotsfor{2}\\ \varphi(1)+\varphi(\mathfrak{p}_m)+\varphi(\mathfrak{p}_m^2)+\cdots+\varphi\left(\mathfrak{p}_m^{\nu_m}\right)&=N\left(\mathfrak{p}_m^{\nu_m}\right).\end{aligned}\]
Multiplying these \(m\) equations together and repeatedly applying the rule \Go{en-eq-104-1}{(1)} above, we get on the right \(N(\mathfrak{a})\) and on the left the sum of all the numbers \(\varphi(\mathfrak{t})\), where
\[\mathfrak{t}=\mathfrak{p}_1^{i_1}\cdot\mathfrak{p}_2^{i_2}\cdots\mathfrak{p}_m^{i_m}\]
and \(i_1\), \(i_2\), \(\cdots\), \(i_m\) run through all combinations of integral exponents in the intervals \(0\leqq i_1\leqq\nu_1\), \(0\leqq i_2\leqq\nu_2\), \(\cdots\), \(0\leqq i_m\leqq\nu_m\). We thus have the following theorem: \emph{For any ideal \(\mathfrak{a}\) of \(\mathfrak{K}\) we have the rule}
\[\EqKey{en-eq-107-11}\sum\varphi(\mathfrak{t})=N(\mathfrak{a})\tag{11}\]
\emph{where the sum extends over all ideal divisors \(\mathfrak{t}\) of \(\mathfrak{a}\).}

\NFolio{FR3}{33}\Head{\SecKey{1.1-s19}\HeadMark{1.1-h108}{§ 19. Congruences with Respect to a Modulus a}§ 19. Congruences with Respect to a Modulus \(\mathfrak{a}\).}
On the solvability of a congruence of the first degree with respect to a modulus \(\mathfrak{a}\) we have the following theorem: \emph{The congruence of the first degree}
\[\EqKey{en-eq-109-1}\beta x\equiv\gamma \pmod{\mathfrak{a}}\tag{1}\]
\emph{in which \(\beta\) and \(\gamma\) are integers of \(\mathfrak{K}\) and \(\mathfrak{a}\) denotes an ideal of this field, admits a solution in integers \(x\) of \(\mathfrak{K}\) if and only if the greatest common divisor \(\mathfrak{d}=[\mathfrak{a},\ \beta]\) of \(\mathfrak{a}\) and \(\beta\) divides the integer \(\gamma\), that is, the principal ideal \([\gamma]\). In particular, if \(\mathfrak{d}=\mathfrak{e}\), the solution \(x\mon{\mathfrak{a}}\) is uniquely determined.}

Suppose first that \(\mathfrak{d}=\mathfrak{e}\), that is, that \([\beta]\) and \(\mathfrak{a}\) are coprime. If we let \(x\) run through a system of \(N(\mathfrak{a})\) incongruent integers \(\mkern-8mu\mon{\mathfrak{a}}\) of \(\mathfrak{K}\), then \(\beta x\) too runs through such a system. For if \(\beta x_1\equiv\beta x_2 \pmod{\mathfrak{a}}\) holds, then \(\mathfrak{a}\) divides \(\beta(x_1-x_2)\) and, since \([\beta]\) and \(\mathfrak{a}\) are coprime, also \((x_1-x_2)\). Among the \(N(\mathfrak{a})\) products \(\beta x\) there is then one and only one congruent to \(\gamma\) \(\mkern-8mu\mon{\mathfrak{a}}\).

If \(\mathfrak{d}\neq\mathfrak{e}\), the greatest common divisor \(\mathfrak{d}\) of \(\beta\) and \(\mathfrak{a}\) is also a common divisor of \(\beta x\) and \(\mathfrak{a}\) and hence of \(\gamma\) and \(\mathfrak{a}\), so that \(\mathfrak{d}=[\mathfrak{a},\ \beta]\) must divide \(\gamma\). We accordingly put \([\gamma]=\mathfrak{c}\cdot\mathfrak{d}\) and further write
\[\mathfrak{a}=\mathfrak{d}\cdot\mathfrak{a}_0,\quad [\beta]=\mathfrak{d}\cdot\mathfrak{b}_0\]
so that \(\mathfrak{a}_0\) and \(\mathfrak{b}_0\) are coprime ideals. Now by a theorem stated on \Go{en-f-FR3-22}{p. 22} there is an ideal \(\mathfrak{c}_0\) coprime to \(\mathfrak{a}\) such that \(\mathfrak{b}_0\cdot\mathfrak{c}_0\) is a principal ideal \([\alpha]\). The ideal \([\beta]=\mathfrak{d}\cdot\mathfrak{b}_0\) divides
\[\mathfrak{d}\cdot\mathfrak{b}_0\cdot\mathfrak{c}_0\cdot\mathfrak{c}=(\mathfrak{b}_0\cdot\mathfrak{c}_0)\cdot(\mathfrak{c}\cdot\mathfrak{d})=[\alpha]\cdot[\gamma],\]
that is, the integer \(\beta\) is a divisor of \(\alpha\cdot\gamma\). The congruence
\[\alpha x\equiv\frac{\alpha\gamma}{\beta} \pmod{\mathfrak{a}_0}\]
is solvable by the part of our theorem already proved, since \(\mathfrak{b}_0\) and \(\mathfrak{c}_0\) and hence also \(\mathfrak{b}_0\cdot\mathfrak{c}_0=[\alpha]\) are coprime to \(\mathfrak{a}_0\). If \(x\) is a solution of the last congruence, then \(\mathfrak{a}_0\) divides \(\left[\alpha x-\frac{\alpha\gamma}{\beta}\right]\) and consequently \([\beta]\cdot\mathfrak{a}_0\) divides \([\alpha\beta x-\alpha\gamma]\). Thus \(\mathfrak{d}\cdot\mathfrak{b}_0\cdot\mathfrak{a}_0=\mathfrak{a}\cdot\mathfrak{b}_0\) divides
\[[\alpha]\cdot[\beta x-\gamma]=\mathfrak{b}_0\cdot\mathfrak{c}_0\cdot[\beta x-\gamma]\]
and hence \(\mathfrak{a}\) divides \(\mathfrak{c}_0\cdot[\beta x-\gamma]\). But since \(\mathfrak{a}\) and \(\mathfrak{c}_0\) are coprime, \(\mathfrak{a}\) divides \([\beta x-\gamma]\), so that in \(x\) we have a solution of congruence \Go{en-eq-109-1}{(1)}.

If the modulus is a prime ideal \(\mathfrak{p}\), the following theorem is easily proved: \emph{A congruence of any degree \(l\)}
\[\EqKey{en-eq-112-2}x^l+\alpha_1x^{l-1}+\alpha_2x^{l-2}+\cdots+\alpha_l\equiv 0 \pmod{\mathfrak{p}}\tag{2}\]
\emph{with respect to a prime ideal modulus \(\mathfrak{p}\), with integers \(\alpha\) of \(\mathfrak{K}\) as coefficients, has at most \(l\) incongruent solutions \(x\) \(\mkern-8mu\mon{\mathfrak{p}}\).} The proof follows by \NFolio{FR3}{34}mathematical induction. The theorem holds for \(l=1\), as we have just proved. Suppose we have already proved it up to and including degree \((l-1)\). Let us call the polynomial of degree \(l\) on the left of \Go{en-eq-112-2}{(2)} \(f(x)\) and suppose the congruence \(f(x)\equiv 0 \pmod{\mathfrak{p}}\) has a solution \(x\equiv\alpha \pmod{\mathfrak{p}}\). We have
\[f(x)-f(\alpha)=(x-\alpha)\cdot f_1(x)\]
where \(f_1(x)\) is a polynomial of degree \((l-1)\) with integers of \(\mathfrak{K}\) as coefficients and with leading coefficient \(1\). Since \(f(\alpha)\) is divisible by \(\mathfrak{p}\), it follows that
\[f(x)\equiv(x-\alpha)\cdot f_1(x) \pmod{\mathfrak{p}}.\tag{3}\]
If \(\alpha'\) is a solution of \Go{en-eq-112-2}{(2)} not congruent \(\mkern-8mu\mon{\mathfrak{p}}\) to \(\alpha\), the product \((\alpha'-\alpha)\cdot f_1(\alpha')\) is divisible by \(\mathfrak{p}\). But since \(\alpha'-\alpha\not\equiv 0 \pmod{\mathfrak{p}}\), we have \(f_1(\alpha')\equiv 0 \pmod{\mathfrak{p}}\). Thus the number \(\alpha'\) can belong to at most \((l-1)\) number classes \(\mkern-8mu\mon{\mathfrak{p}}\), which proves our theorem.

If \(\beta_1\equiv\beta_2\), \(\gamma_1\equiv\gamma_2 \pmod{\mathfrak{a}}\), then by \Go{en-f-FR3-25}{p. 25} we also have \(\beta_1\gamma_1\equiv\beta_2\gamma_2 \pmod{\mathfrak{a}}\). Thus for the \(N(\mathfrak{a})\) number classes to be distinguished \(\mkern-8mu\mon{\mathfrak{a}}\) we have the rule that the product of any two numbers taken from two prescribed classes belongs to a definite third class. We call this last class the ``product'' of the first two classes. Since whenever \(\beta\) and \(\gamma\) are coprime to \(\mathfrak{a}\) so too is \(\beta\cdot\gamma\), in particular the \(\varphi(\mathfrak{a})\) number classes coprime to \(\mathfrak{a}\) are closed under multiplication. From the principles developed in \GoV{I}{en-f-FR1-268}{I, 268} it follows easily that \emph{the \(\varphi(\mathfrak{a})\) number classes \(\mkern-8mu\mon{\mathfrak{a}}\) coprime to an ideal \(\mathfrak{a}\) form under multiplication a commutative group \(\mathfrak{G}_{\varphi(\mathfrak{a})}\) of order \(\varphi(\mathfrak{a})\).} Indeed, the group properties I and II are satisfied here without further ado. We easily deduce group property III if we start from the fact that among the \((\varphi(\mathfrak{a})+1)\) numbers \(1\), \(\beta\), \(\beta^2\), \(\cdots\), \(\beta^{\varphi(\mathfrak{a})}\) at least two must belong to one and the same class. For the rest, compare the first example of a group treated in \GoV{I}{en-f-FR1-266}{I, 266}.

The ``identity element'' of \(\mathfrak{G}_{\varphi(\mathfrak{a})}\) is the class that contains the unit \(1\) and can therefore be represented by \(1\). The ``period'' of an individual element is the least positive exponent to which we must raise a number \(\beta\) taken from the element to get a power congruent \(\mkern-8mu\mon{\mathfrak{a}}\) to \(1\). Since this period is always a divisor of the order \(\varphi(\mathfrak{a})\) of the group, we have the following generalization of ``\Sp{Fermat}'s theorem.'' \emph{The \(\varphi(\mathfrak{a})\)th power of any integer \(\beta\) of the field \(\mathfrak{K}\) coprime to \(\mathfrak{a}\) is congruent \(\mkern-8mu\mon{\mathfrak{a}}\) to \(1\):}
\[\beta^{\varphi(\mathfrak{a})}\equiv 1 \pmod{\mathfrak{a}}.\tag{4}\]
Thus, for example, for the square of a prime ideal we find
\[\beta^{p^{\lambda}(p^{\lambda}-1)}\equiv 1 \pmod{\mathfrak{p}^2}\tag{5}\]
\NFolio{FR3}{35}where \(\lambda\) is the degree of \(\mathfrak{p}\) and \(p\) the rational prime belonging to \(\mathfrak{p}\). For a prime ideal itself we have
\[\beta^{p^{\lambda}-1}\equiv 1 \pmod{\mathfrak{p}}.\tag{6}\]
If in the familiar way we include here the number class represented \(\mkern-8mu\mon{\mathfrak{p}}\) by \(0\), we have the following generalization of \Sp{Fermat}'s theorem: \emph{Every integer \(\beta\) of \(\mathfrak{K}\) satisfies with respect to a prime ideal \(\mathfrak{p}\) of \(\mathfrak{K}\) the congruence}
\[\EqKey{en-eq-114-7}\beta^{p^{\lambda}}\equiv\beta \pmod{\mathfrak{p}}\tag{7}\]
\emph{where \(\lambda\) denotes the degree of \(\mathfrak{p}\).}

In the case of a prime ideal \(\mathfrak{p}\) let \(t\) denote any rational integer divisor of the group order \(\varphi(\mathfrak{p})=p^{\lambda}-1\). We wish to find how many elements of \(\mathfrak{G}_{\varphi(\mathfrak{p})}\) have precisely the period \(t\). We are asking for the number of incongruent integers \(\beta\) that satisfy the congruence
\[\beta^t\equiv 1 \pmod{\mathfrak{p}}\]
without already satisfying such a congruence with a smaller positive exponent. If there is any such number \(\beta\) at all, then the \(t\) numbers \(\beta^0=1\), \(\beta\), \(\beta^2\), \(\cdots\), \(\beta^{t-1}\), which are in that case incongruent \(\mkern-8mu\mon{\mathfrak{p}}\), all satisfy the congruence \(x^t\equiv 1 \pmod{\mathfrak{p}}\) and so by \Go{en-f-FR3-33}{p. 33} represent all the incongruent solutions of this congruence. All the numbers we seek therefore occur in the series
\[\beta^s,\quad s=0,\ 1,\ 2,\ \cdots,\ t-1.\]
But they satisfy no congruence
\[x^r\equiv 1 \pmod{\mathfrak{p}}\]
with \(0<r<t\) if and only if \(s\) is coprime to \(t\). Accordingly let us write \(\varphi_{\mathfrak{R}}(t)\) for the symbol \(\varphi(t)\) used in the theory of rational numbers, that is, let there be among the numbers \(0\), \(1\), \(2\), \(\cdots\), \(t-1\) a total of \(\varphi_{\mathfrak{R}}(t)\) coprime to \(t\). Then if any element of the group has period \(t\) at all, we get in all \(\varphi_{\mathfrak{R}}(t)\) elements of this period. Thus by taking \(\varepsilon_t\) equal either to \(0\) or to \(1\) we can say that the group \(\mathfrak{G}_{\varphi(\mathfrak{p})}\) has precisely \(\varepsilon_t\varphi_{\mathfrak{R}}(t)\) elements of period \(t\).

Now write down this count for all divisors \(t\) of the group order \(\varphi(\mathfrak{p})=p^{\lambda}-1\), including \(t=1\) and \(t=p^{\lambda}-1\). The sum of all these counts equals the group order:
\[\sum_{t}\varepsilon_t\varphi_{\mathfrak{R}}(t)=p^{\lambda}-1.\]
But by the theorem in the theory of rational numbers corresponding to rule \Go{en-eq-107-11}{(11)} on \Go{en-f-FR3-32}{p. 32} we have
\[\sum_{t}\varphi_{\mathfrak{R}}(t)=p^{\lambda}-1.\]
Thus all the factors \(\varepsilon_t=1\). \emph{In the group \(\mathfrak{G}_{\varphi(\mathfrak{p})}\), for any divisor \(t\) of the group order \(\varphi(\mathfrak{p})\), precisely \(\varphi_{\mathfrak{R}}(t)\) elements have period \(t\).} Of particular importance is the special case \(t=\varphi(\mathfrak{p})\). This gives \NFolio{FR3}{36}us the following theorem: \emph{In the case of a prime ideal \(\mathfrak{p}\) the group \(\mathfrak{G}_{\varphi(\mathfrak{p})}\) is cyclic, since it contains \(\varphi_{\mathfrak{R}}(p^{\lambda}-1)\) elements whose period is the group order \((p^{\lambda}-1)\) itself.} We call a number \(\gamma\) taken from one of these \(\varphi_{\mathfrak{R}}(p^{\lambda}-1)\) number classes a ``primitive root'' of the prime ideal \(\mathfrak{p}\). It satisfies the congruence
\[x^{p^{\lambda}-1}\equiv 1 \pmod{\mathfrak{p}}\]
without satisfying any congruence of the same form of lower degree. Its powers \(\gamma^0=1\), \(\gamma\), \(\gamma^2\), \(\cdots\), \(\gamma^{p^{\lambda}-2}\) are all incongruent and can serve as representatives of all \(\varphi(\mathfrak{p})\) number classes coprime to \(\mathfrak{p}\).

For the divisor \(t=p-1\) of \(\varphi(\mathfrak{p})=p^{\lambda}-1\) the numbers \(1\), \(2\), \(\cdots\), \(p-1\) form a system of \((p-1)\) incongruent solutions \(\mkern-8mu\mon{\mathfrak{p}}\)\Fn{Recall that \(p\) is the least positive rational integer occurring in \(\mathfrak{p}\).} of the congruence \(x^{p-1}\equiv 1 \pmod{\mathfrak{p}}\). Among them, in particular, the \(\varphi_{\mathfrak{R}}(p-1)\) ``primitive roots'' of the rational prime \(p\) in the sense of the theory of rational numbers give precisely those number classes \(\mkern-8mu\mon{\mathfrak{p}}\) which furnish the elements of period \((p-1)\) in \(\mathfrak{G}_{\varphi(\mathfrak{p})}\). If to the number classes representable by \(1\), \(2\), \(3\), \(\cdots\), \(p-1\) we add the class of all numbers divisible by \(\mathfrak{p}\), we get the following theorem: \emph{All those integers \(\beta\) of \(\mathfrak{K}\), and only those, that satisfy the congruence \(\beta^p\equiv\beta \pmod{\mathfrak{p}}\) are congruent \(\mkern-8mu\mon{\mathfrak{p}}\) to rational integers.}

\selectlanguage{english}\frenchspacing
\UnitStart{1.2}{PART ONE, CHAPTER 2}{1.2. Polynomial Congruences and Decompositions of Ideals}
\Source{Braunschweig: Vieweg, 1928, pp.~36--78}
\PaperTitle{Chapter Two.\NL Polynomial Congruences and Decompositions of Ideals.}
\Head{\SecKey{1.2-s1}\HeadMark{1.2-h118}{§ 1. Reduction and Decomposition of Polynomials mod p}§ 1. Reduction and Decomposition of Polynomials \(\mkern-8mu\mon{p}\).}
Throughout this chapter by a ``polynomial'' in the variable \(x\) we will mean a polynomial in \(x\) with rational integer coefficients. We imagine the polynomial arranged in descending powers of \(x\). By \(p\) we mean an arbitrary but fixed rational prime. A polynomial \(f(x)\) is said to be congruent \(\mkern-8mu\mon{p}\) to \(0\), \(f(x)\equiv 0 \pmod{p}\), if all the coefficients of \(f(x)\) are divisible by \(p\), that is, are \(\equiv 0 \pmod{p}\). Two polynomials \(f(x)\) and \(g(x)\) are said to be congruent \(\mkern-8mu\mon{p}\), \(f(x)\equiv g(x) \pmod{p}\), if \(\left(f(x)-g(x)\right)\) is congruent to \(0\). Otherwise we call them incongruent \(\mkern-8mu\mon{p}\). By the ``degree'' of a polynomial \(f(x)\) not congruent to \(0\) we mean the exponent of the highest term whose coefficient is \(\not\equiv 0 \pmod{p}\). The degree \(n\) is a nonnegative rational integer. A polynomial congruent to \(0\) has no degree. If in particular in a polynomial \(f(x)\) of degree \(n\) the coefficient \(a_0\) of \(x^n\) is \(\equiv 1 \pmod{p}\), we call \(f(x)\) \NFolio{FR3}{37}``primary.'' If \(f(x)\) is not primary, multiplication by the integer \(a_0^{-1}\) turns it into a primary polynomial\Fn{If \(a\not\equiv 0 \pmod{p}\), we mean by \(a^{-1}\) the number \(x\) of the series \(1\), \(2\), \(3\), \(\cdots\), \(p-1\) that satisfies the congruence \(ax\equiv 1 \pmod{p}\).}. \emph{There are altogether \((p-1)p^n\) incongruent polynomials of degree \(n\) \(\mkern-8mu\mon{p}\) and in particular \(p^n\) incongruent primary polynomials of this degree.} For every polynomial of degree \(n\) is congruent \(\mkern-8mu\mon{p}\) to one and only one polynomial
\[\EqKey{en-eq-119-1}f(x)=a_0x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n\tag{1}\]
whose coefficients are rational integers in the intervals
\[\EqKey{en-eq-119-2}1\leqq a_0<p,\quad 0\leqq a_i<p,\quad i=1,\ 2,\ \cdots,\ n.\tag{2}\]
Only in the case of primary polynomials do we have the further condition \(a_0=1\).

Once we have found a congruence \(\mkern-8mu\mon{p}\) between polynomials \(f(x)\), \(g(x)\), \(h(x)\), \(\cdots\), both sides of which are polynomial expressions with integer\Fn{We mean of course that all the coefficients are to be ``rational'' integers.} coefficients in \(f(x)\), \(g(x)\), \(h(x)\), \(\cdots\), we can replace any one of these polynomials wherever it occurs in the congruence by a polynomial congruent to it \(\mkern-8mu\mon{p}\) without impairing the validity of the congruence. We may also replace the variable \(x\) by any polynomial in \(x\) without invalidating the congruence. Differentiating such a congruence with respect to \(x\) again gives a true congruence. We may add, subtract, and multiply several congruences together. Division too is permissible in the following sense. If
\[f_1(x)\cdot g_1(x)\equiv f_2(x)\cdot g_2(x) \pmod{p}\]
and if the congruence \(f_1(x)\equiv f_2(x)\not\equiv 0 \pmod{p}\) also holds, then \(g_1(x)\equiv g_2(x) \pmod{p}\) follows. For we have
\[f_1(x)\cdot g_1(x)\equiv f_2(x)\cdot g_2(x)\equiv f_1(x)\cdot g_2(x),\quad f_1(x)\left(g_1(x)-g_2(x)\right)\equiv 0 \pmod{p}.\]
Now two polynomials of degrees \(m\) and \(n\), neither of them congruent to \(0\), give a product of degree \((m+n)\). Thus if such a product is to be \(\equiv 0\) and hence to have no degree, at least one factor must necessarily be \(\equiv 0\). But in our case \(f_1(x)\not\equiv 0\), so that
\[g_1(x)-g_2(x)\equiv 0,\quad g_1(x)\equiv g_2(x) \pmod{p}.\]

If a polynomial \(F(x)\) not congruent to \(0\) is congruent \(\mkern-8mu\mon{p}\) to the product of the two polynomials \(f_1(x)\) and \(f_2(x)\)
\[F(x)\equiv f_1(x)\cdot f_2(x) \pmod{p}\tag{3}\]
we call the polynomials \(f_1(x)\) and \(f_2(x)\) ``divisors \(\mkern-8mu\mon{p}\)'' or, when the addition of ``\(\mkern-8mu\mon{p}\)'' goes without saying, simply ``divisors'' of \(F(x)\). The polynomial \(F(x)\) is said to be ``divisible \(\mkern-8mu\mon{p}\)'' by \(f_1(x)\) and \(f_2(x)\), or we say that the polynomials \(f_1(x)\) and \(f_2(x)\) ``divide \(F(x)\) \(\mkern-8mu\mon{p}\).'' Clearly \(f_1(x)\) and \(f_2(x)\) cannot be congruent to \(0\), and the degree of a divisor of \(F(x)\) cannot exceed that of \(F(x)\). Every polynomial \(F(x)\) is divisible by the \((p-1)\) polynomials \NFolio{FR3}{38}of degree zero \(a\) and also by the \((p-1)\) polynomials \(a\cdot F(x)\), for we have
\[F(x)\equiv a\cdot\left(a^{-1}F(x)\right)\equiv a^{-1}\cdot\left(aF(x)\right) \pmod{p}.\]
A polynomial not congruent to \(0\) that has no divisors other than these is called a ``prime function \(\mkern-8mu\mon{p}\)'' or, when the addition of ``\(\mkern-8mu\mon{p}\)'' goes without saying, simply a ``prime function.'' Clearly in looking for the divisors \(f(x)\) of a polynomial \(F(x)\) we can confine ourselves to primary polynomials \(f(x)\), and for that matter we need take only primary polynomials \(F(x)\) as given, since the polynomials \(a\cdot F(x)\) have all their divisors in common with \(F(x)\).

It is clear that a polynomial \(F(x)\) reducible in the rational field \(\mathfrak{R}\) cannot be a prime function \(\mkern-8mu\mon{p}\)\Fn{Compare the theorem of \Sp{Gauss} stated in \GoV{I}{en-f-FR1-6}{I, 6}.}. Conversely, a polynomial irreducible in the rational field need by no means be a prime function \(\mkern-8mu\mon{p}\), as the simplest examples show:
\[\begin{aligned}x^2+1&\equiv(x+2)(x+3) \pmod{5},\\ x^2+x+1&\equiv(x+3)(x+5) \pmod{7},\\ x^3+2x^2+x-1&\equiv(x-1)(x^2+1) \pmod{3}.\end{aligned}\]
Prime functions \(\mkern-8mu\mon{p}\) exist for every degree. We will give their number below.

For two polynomials \(f_1(x)\), \(f_2(x)\) not congruent to \(0\) we can develop the ``algorithm of the greatest common divisor'' as prescribed in \GoV{I}{en-f-FR1-13}{I, 13}. In dividing, we will always reduce the polynomials \(\mkern-8mu\mon{p}\) in accordance with \Go{en-eq-119-1}{(1)} and \Go{en-eq-119-2}{(2)}, and the reader will please remember our convention as to the meaning of the ``integer'' \(a_0^{-1}\). Let the degree of \(f_2(x)\) be no greater than that of \(f_1(x)\). We can then form by repeated division and reduction \(\mkern-8mu\mon{p}\) the following chain of congruences
\[\EqKey{en-eq-123-4}\left\{\begin{aligned}f_1(x)&\equiv q_1(x)f_2(x)+f_3(x),\\ f_2(x)&\equiv q_2(x)f_3(x)+f_4(x),\\ \hdotsfor{2}\\ f_{\nu-2}(x)&\equiv q_{\nu-2}(x)f_{\nu-1}(x)+f_{\nu}(x),\\ f_{\nu-1}(x)&\equiv q_{\nu-1}(x)f_{\nu}(x),\end{aligned}\right\} \pmod{p}\tag{4}\]
in which the degree of each polynomial \(f_2\), \(f_3\), \(\cdots\), \(f_{\nu}\) is at least one less than that of the preceding polynomial. We are to carry the process far enough to recognize in \(f_{\nu}(x)\) a divisor of \(f_{\nu-1}(x)\). This happens at the latest when the degree of \(f_{\nu}(x)\) equals \(0\), in which case \(f_{\nu}(x)\) is congruent to one of the numbers \(1\), \(2\), \(\cdots\), \((p-1)\).

A common divisor \(t(x)\) of \(f_1(x)\) and \(f_2(x)\) also divides \(q_1\cdot f_2\) and \((f_1-q_1f_2)\), and thus also \(f_3\). By \Go{en-eq-123-4}{(4)}, \(t(x)\) then divides \(f_4(x)\), \(f_5(x)\), \(\cdots\), \(f_{\nu}(x)\) as well. Conversely \(f_{\nu}\) divides \(f_{\nu-1}\), hence also \(f_{\nu-2}\), and finally, on following the chain of congruences \Go{en-eq-123-4}{(4)} backward, \(f_2\) and \(f_1\) as well, and so is a common divisor \NFolio{FR3}{39}of \(f_1\) and \(f_2\). We can multiply \(f_{\nu}(x)\) by an integer \(a\) so that the polynomial given by
\[a\cdot f_{\nu}(x)\equiv T(x) \pmod{p},\]
whose coefficients we again suppose reduced to their least nonnegative residues \(\mkern-8mu\mon{p}\), becomes primary. We call \(T(x)\) so determined the ``greatest common divisor \(\mkern-8mu\mon{p}\)'' of \(f_1(x)\) and \(f_2(x)\). \emph{Two polynomials \(f_1(x)\) and \(f_2(x)\) not congruent to \(0\) have a uniquely determined primary greatest common divisor \(T(x)\) \(\mkern-8mu\mon{p}\), likewise not congruent to \(0\), which every common divisor \(t(x)\) of \(f_1(x)\) and \(f_2(x)\) divides \(\mkern-8mu\mon{p}\) and which can be expressed in the form}
\[\EqKey{en-eq-124-5}T(x)\equiv f_1(x)g_1(x)+f_2(x)g_2(x) \pmod{p}\tag{5}\]
\emph{by means of two polynomials \(g_1(x)\) and \(g_2(x)\).} Congruence \Go{en-eq-124-5}{(5)} follows in the usual way by eliminating \(f_3\), \(f_4\), \(\cdots\), \(f_{\nu-1}\) successively from congruences \Go{en-eq-123-4}{(4)}\Fn{Cf. equations \GoV{I}{en-xq-14-3}{(3)} in \GoV{I}{en-f-FR1-14}{I, 14}.}. If in particular \(T(x)=1\), we say that the polynomials \(f_1(x)\) and \(f_2(x)\) are ``coprime \(\mkern-8mu\mon{p}\).'' \emph{If \(f_1(x)\) and \(f_2(x)\) are coprime polynomials \(\mkern-8mu\mon{p}\), we can find two polynomials \(g_1(x)\) and \(g_2(x)\) such that we have the congruence}
\[\EqKey{en-eq-124-6}f_1(x)g_1(x)+f_2(x)g_2(x)\equiv 1 \pmod{p}.\tag{6}\]

If \(P(x)\) is a prime function and \(F(x)\) any polynomial not congruent to \(0\), then either \(P\) divides \(F\) or the two polynomials are coprime \(\mkern-8mu\mon{p}\). For \(P\) has only the divisors \(a\cdot P\) and \(a\). Two primary prime functions are either equal or coprime. If \(P\) divides the product \(F\cdot G\) \(\mkern-8mu\mon{p}\) of two polynomials not congruent to \(0\) and \(P\) does not divide \(G\), then \(F\) is divisible \(\mkern-8mu\mon{p}\) by \(P\). For since \(P\) and \(G\) are coprime, there are two polynomials \(g_1\) and \(g_2\) such that
\[P\cdot g_1+G\cdot g_2\equiv 1 \pmod{p}.\]
Multiplying by \(F\) gives
\[P\cdot(Fg_1)+(FG)\cdot g_2\equiv F \pmod{p}\]
and since \(P\) divides both terms on the left, \(P\) is also a divisor of \(F\).

Any polynomial \(F(x)\) not congruent to \(0\) can be expressed in the form
\[\EqKey{en-eq-126-7}F\equiv aP_1^{e_1}\cdot P_2^{e_2}\cdot P_3^{e_3}\cdots P_{\nu}^{e_{\nu}} \pmod{p}\tag{7}\]
as a product of primary prime functions, where \(a\) is the highest coefficient of \(F\) not divisible by \(p\) and the degree \(n\) of \(F\) is connected with the degrees \(n_1\), \(n_2\), \(\cdots\), \(n_{\nu}\) of the prime functions by the relation
\[\EqKey{en-eq-126-8}n=n_1e_1+n_2e_2+n_3e_3+\cdots+n_{\nu}e_{\nu}.\tag{8}\]
If \(F\) is itself a prime function, this goes without saying. If \(F\) is reducible and \(\equiv F_1\cdot F_2 \pmod{p}\), the factors \(F_1\) and \(F_2\) are either prime functions or admit further decomposition. Since at every \NFolio{FR3}{40}further decomposition the degrees of the factors decrease, the process necessarily leads to a representation \Go{en-eq-126-7}{(7)}. But if \(F\) admitted a second decomposition into prime functions
\[F\equiv aQ_1^{d_1}\cdot Q_2^{d_2}\cdot Q_3^{d_3}\cdots Q_{\mu}^{d_{\mu}} \pmod{p}\tag{9}\]
we should have
\[\EqKey{en-eq-126-10}P_1^{e_1}\cdot P_2^{e_2}\cdot P_3^{e_3}\cdots P_{\nu}^{e_{\nu}}\equiv Q_1^{d_1}\cdot Q_2^{d_2}\cdot Q_3^{d_3}\cdots Q_{\mu}^{d_{\mu}} \pmod{p}.\tag{10}\]
Thus \(P_1\), as a divisor of the polynomial on the right, must either equal \(Q_1\) or divide
\[Q_1^{d_1-1}\cdot Q_2^{d_2}\cdot Q_3^{d_3}\cdots Q_{\mu}^{d_{\mu}}.\]
Clearly if we pursue the argument we must meet with \(P_1\) among the polynomials \(Q\). We can also put the polynomial \(Q\) in question first and thus denote it by \(Q_1\), in which case it equals \(P_1\). We find
\[P_1^{e_1-1}\cdot P_2^{e_2}\cdot P_3^{e_3}\cdots P_{\nu}^{e_{\nu}}\equiv P_1^{d_1-1}\cdot Q_2^{d_2}\cdot Q_3^{d_3}\cdots Q_{\mu}^{d_{\mu}} \pmod{p}.\]
Again it is clear that by pursuing the argument we must find all the factors on the left of \Go{en-eq-126-10}{(10)} on the right as well. Finally, after we have canceled all the factors on the left, only \(1\) can remain on the right, for the primary prime functions \(Q(x)\) are of degree at least one, so that a product of prime functions cannot be congruent to \(1\). This establishes the following fundamental theorem: \emph{A polynomial \(F(x)\) not congruent to \(0\) can be expressed \(\mkern-8mu\mon{p}\) in the form \Go{en-eq-126-7}{(7)} as the product of the leading coefficient \(a\) and a number of powers of primary prime functions, and, apart from the order of the factors, in one way only.}

All the primary divisors of \(F\) can be given in the form
\[P_1^{c_1}\cdot P_2^{c_2}\cdot P_3^{c_3}\cdots P_{\nu}^{c_{\nu}}\quad 0\leqq c_1\leqq e_1,\quad 0\leqq c_2\leqq e_2,\ \cdots.\tag{11}\]
Their number equals \((e_1+1)(e_2+1)\cdots(e_{\nu}+1)\).

What we have just said invites comparison with the situation in elementary number theory. If we regard polynomials congruent \(\mkern-8mu\mon{p}\) as identical, the system of distinct polynomials, infinite in number because the degree is unbounded, corresponds to the system of integers. In particular the \((p-1)\) polynomials of degree zero correspond to the two units \(+1\) and \(-1\) and the prime functions to the prime numbers. In this comparison we should call the positive numbers primary. To the decomposition of an integer into the product of a unit and a number of ``primary'' primes there then corresponds here the unique decomposition of a polynomial \(F\) in the form \Go{en-eq-126-7}{(7)}.

\Head{\SecKey{1.2-s2}\HeadMark{1.2-h129}{§ 2. Polynomial Congruences with Respect to a Double Modulus}§ 2. Polynomial Congruences with Respect to a Double Modulus.}
We now carry the analogy we have just developed a step further by asking what, in the system of our polynomials \(f(x)\) incongruent \(\mkern-8mu\mon{p}\), corresponds to the ordinary numerical congruences of elementary \NFolio{FR3}{41}number theory. To correspond to the numerical modulus of number theory we must here take as ``modulus'' a polynomial which we may denote by \(M(x)\). We then say that two polynomials \(f_1(x)\) and \(f_2(x)\) are congruent \(\mkern-8mu\mon{M(x)}\) if the difference \(\left(f_2(x)-f_1(x)\right)\) has \(M(x)\) as a divisor \(\mkern-8mu\mon{p}\). Otherwise we call them incongruent \(\mkern-8mu\mon{M(x)}\). In the first case, then, there is a polynomial \(g(x)\) satisfying the congruence
\[\EqKey{en-eq-130-1}f_2(x)-f_1(x)\equiv g(x)M(x) \pmod{p}\tag{1}\]
or there are two polynomials \(g(x)\) and \(h(x)\) satisfying the equation
\[\EqKey{en-eq-130-2}f_2(x)-f_1(x)=g(x)M(x)+ph(x).\tag{2}\]
In place of \Go{en-eq-130-1}{(1)} we will henceforth write the congruence with respect to the ``double modulus'' \(p\), \(M\)
\[f_1(x)\equiv f_2(x)\quad (\operatorname{modd} p,\ M)\tag{3}\]
which thus means exactly the same as the congruence \Go{en-eq-130-1}{(1)} or the equation \Go{en-eq-130-2}{(2)}.

Clearly two polynomials congruent \(\mkern-8mu\mon{p}\) are also congruent \(\operatorname{modd} p,\ M\), since \(g(x)\) in \Go{en-eq-130-1}{(1)} may be congruent \(\mkern-8mu\mon{p}\) to \(0\). The new congruences thus refer to the distinct ``classes'' of polynomials congruent \(\mkern-8mu\mon{p}\) which in our discussion at the end of \Go{en-1.2-s1}{§ 1} we took to be analogous to the integers. We assume the degree \(m\) of the modulus \(M(x)\) to be \(>0\), since any two polynomials \(f_1(x)\), \(f_2(x)\) are congruent with respect to a polynomial of degree zero. It is also convenient, and in no way restricts the generality of our argument, to take \(M(x)\) to be primary. By dividing any polynomial \(f(x)\) by \(M(x)\) we can form the congruence
\[f(x)\equiv q(x)M(x)+R(x) \pmod{p}\]
where \(R(x)\) is of degree at most \((m-1)\):
\[\EqKey{en-eq-131-4}R(x)\equiv a_1x^{m-1}+a_2x^{m-2}+\cdots+a_m \pmod{p}.\tag{4}\]
We may here imagine the coefficients \(a\) restricted to the interval \(0\leqq a<p\), so that we have \(p^m\) incongruent polynomials \Go{en-eq-131-4}{(4)} \(\mkern-8mu\mon{p}\) to consider. These \(p^m\) polynomials are then also incongruent \(\operatorname{modd} p,\ M\), for the difference of any two distinct ones is a polynomial of a degree \(n\) in the interval \(0\leqq n<m\), and such a polynomial cannot be divisible by the polynomial \(M(x)\) of degree \(m\). \emph{Thus with respect to the double modulus \(\operatorname{modd} p,\ M\) there are altogether \(p^m\) incongruent polynomials.}

The elementary rules of calculation remain in force for the new congruences too, that is, we can add two congruences, subtract one from the other, and multiply them together without getting a false result. Division too is permissible in the following sense. If the two congruences
\[\EqKey{en-eq-132-5}f_1F_1\equiv f_2F_2,\quad f_1\equiv f_2\quad (\operatorname{modd} p,\ M)\tag{5}\]
\NFolio{FR3}{42}hold and \(f_1\) (and hence \(f_2\)) is coprime to \(M\), we also have
\[F_1\equiv F_2\quad (\operatorname{modd} p,\ M).\]
For from the second and first congruences \Go{en-eq-132-5}{(5)} we have
\[f_1F_2\equiv f_2F_2\equiv f_1F_1,\quad f_1(F_1-F_2)\equiv 0\quad (\operatorname{modd} p,\ M).\]
Thus the product \(f_1(F_1-F_2)\) has the divisor \(M\). But since \(f_1\) is coprime to \(M\), by \Go{en-1.2-s1}{§ 1} the second factor \((F_1-F_2)\) is divisible by \(M\), as we asserted. In general, in a congruence both sides of which are polynomial expressions with integer coefficients in any given polynomials, we can replace any one of these polynomials at any point in the congruence by a polynomial congruent to it \(\operatorname{modd} p,\ M\) without invalidating the congruence.

We form a ``congruence of degree \(\nu\) in one unknown''
\[\EqKey{en-eq-133-6}f_0y^{\nu}+f_1y^{\nu-1}+f_2y^{\nu-2}+\cdots+f_{\nu}\equiv 0\quad (\operatorname{modd} p,\ M)\tag{6}\]
where the \(f\) are any polynomials, the first of which, \(f_0\), is not to be divisible by \(M\), and call any polynomial that satisfies this congruence when substituted for \(y\) a ``root'' of the congruence. Every polynomial congruent \(\operatorname{modd} p,\ M\) to a first root is again a root, so that we need only determine which polynomials in a system of \(p^m\) incongruent polynomials \(\operatorname{modd} p,\ M\) satisfy congruence \Go{en-eq-133-6}{(6)}.

For a congruence of the first degree
\[\EqKey{en-eq-134-7}f_0y+f_1\equiv 0\quad (\operatorname{modd} p,\ M)\tag{7}\]
the following argument applies. If \(f_0\) is coprime to \(M\) and \(y\) runs through a system of \(p^m\) incongruent polynomials \(\operatorname{modd} p,\ M\), the \(p^m\) products \(f_0y\) also form such a system, and hence among these products there is one and only one that is \(\equiv -f_1\quad (\operatorname{modd} p,\ M)\). Thus in this case congruence \Go{en-eq-134-7}{(7)} has one and only one solution. If, however, \(f_0\) and \(M\) have the greatest common divisor \(T\) of degree \(\tau>0\), put
\[f_0\equiv Tg_0,\quad M\equiv TM_0 \pmod{p}\]
and we have in \(g_0\) and \(M_0\) two coprime polynomials. For congruence \Go{en-eq-134-7}{(7)} to be solvable \(f_1\) too must have the divisor \(T\). If we put \(f_1\equiv Tg_1 \pmod{p}\) accordingly, it follows from \Go{en-eq-134-7}{(7)} that
\[\EqKey{en-eq-134-8}g_0y+g_1\equiv 0\quad (\operatorname{modd} p,\ M_0)\tag{8}\]
and conversely this congruence in turn implies congruence \Go{en-eq-134-7}{(7)}. Now congruence \Go{en-eq-134-8}{(8)} has one and only one solution \(y_0\) \(\operatorname{modd} p,\ M_0\), from which we can derive all the solutions \(\mkern-8mu\mon{p}\) in the form
\[y\equiv y_0+hM_0 \pmod{p}\tag{9}\]
where \(h\) stands for an arbitrary polynomial. We have to count those among these solutions that are incongruent \(\operatorname{modd} p,\ M\). But two of these solutions
\[y_1\equiv y_0+h_1M_0,\quad y_2\equiv y_0+h_2M_0\quad (\operatorname{modd} p,\ M)\]
\NFolio{FR3}{43}are congruent \(\operatorname{modd} p,\ M\) if and only if
\[\begin{aligned}(h_1-h_2)M_0&\equiv 0\quad (\operatorname{modd} p,\ TM_0),\\ h_1-h_2&\equiv 0\quad (\operatorname{modd} p,\ T)\end{aligned}\]
holds. Since we have in all \(p^{\tau}\) incongruent polynomials \(h\) \(\operatorname{modd} p,\ T\), the following theorem is clear: \emph{The congruence of the first degree \Go{en-eq-134-7}{(7)} has one and only one solution \(y\) \(\operatorname{modd} p,\ M\) if \(f_0\) is coprime to \(M\). If \(f_0\) and \(M\) have a greatest common divisor \(T\) of degree \(\tau\), then congruence \Go{en-eq-134-7}{(7)} is solvable only if \(T\) also divides \(f_1\), and in that case \(p^{\tau}\) is the number of incongruent roots \(\operatorname{modd} p,\ M\).}

We have the following theorem: \emph{If \(M_1(x)\) and \(M_2(x)\) are coprime, the common roots of the two congruences}
\[\EqKey{en-eq-135-10}y\equiv f_1\quad (\operatorname{modd} p,\ M_1),\quad y\equiv f_2\quad (\operatorname{modd} p,\ M_2)\tag{10}\]
\emph{form one and only one class of polynomials \((\operatorname{modd} p,\ M_1\cdot M_2)\).} All \(y\) given \(\mkern-8mu\mon{p}\) by
\[y\equiv f_1+zM_1 \pmod{p}\tag{11}\]
satisfy the first congruence \Go{en-eq-135-10}{(10)}. Here \(z\) is an arbitrary polynomial. For this \(y\) to satisfy the second congruence \Go{en-eq-135-10}{(10)} as well, \(z\) must satisfy the congruence
\[M_1z\equiv f_2-f_1\quad (\operatorname{modd} p,\ M_2).\]
Since \(M_1\) is coprime to \(M_2\), this congruence has one and only one solution \(g\) \(\operatorname{modd} p,\ M_2\), which gives us for \(y\) the congruences
\[\begin{aligned}y&\equiv f_1+gM_1+hM_1M_2 \pmod{p},\\ y&\equiv f_1+gM_1\quad (\operatorname{modd} p,\ M_1M_2)\end{aligned}.\]
The last congruence proves the theorem.

If \(P(x)\) is a prime function of degree \(m\), we have the following theorem: \emph{A congruence of degree \(n\)}
\[\EqKey{en-eq-136-12}f_0y^n+f_1y^{n-1}+f_2y^{n-2}+\cdots+f_n\equiv 0\quad (\operatorname{modd} p,\ P)\tag{12}\]
\emph{can have at most \(n\) incongruent roots \((\operatorname{modd} p,\ P)\).} The theorem is true for \(n=1\). Here, since \(f_0\) is not divisible by \(P\), we have ``one'' root. Suppose we have already proved the theorem for all degrees \(2\), \(3\), \(\cdots\), \(n-1\). Then it holds for degree \(n\) as well. For suppose congruence \Go{en-eq-136-12}{(12)} had the \((n+1)\) incongruent roots \(y_1\), \(y_2\), \(\cdots\), \(y_{n+1}\) \(\operatorname{modd} p,\ P\). We start from the following equation, which holds identically in \(y\):
\[\EqKey{en-eq-136-13}\begin{gathered}(f_0y^n+f_1y^{n-1}+\cdots+f_n)-(f_0y_1^n+f_1y_1^{n-1}+\cdots+f_n)\\ =(y-y_1)(f_0y^{n-1}+g_1y^{n-2}+\cdots+g_{n-1}),\end{gathered}\tag{13}\]
where \(g_1\), \(\cdots\), \(g_{n-1}\) too are polynomials in \(x\). Since on the left of \Go{en-eq-136-13}{(13)} the second parenthesis is \(\equiv 0\quad (\operatorname{modd} p,\ P)\) and for \(y=y_2\), \(y_3\), \(\cdots\), \(y_{n+1}\) the first parenthesis too is congruent to \(0\) with respect to the double modulus, we also have
\[(y-y_1)(f_0y^{n-1}+g_1y^{n-2}+\cdots+g_{n-1})\equiv 0\quad (\operatorname{modd} p,\ P)\]
\NFolio{FR3}{44}for \(y=y_2\), \(y_3\), \(\cdots\), \(y_{n+1}\). Since \(P\) is a prime function, the \(n\) polynomials \((y_2-y_1)\), \((y_3-y_1)\), \(\cdots\), \((y_{n+1}-y_1)\) are coprime to \(P\). Thus the congruence of degree \((n-1)\)
\[f_0y^{n-1}+g_1y^{n-2}+\cdots+g_{n-1}\equiv 0\quad (\operatorname{modd} p,\ P)\]
would have \(n\) incongruent roots \(y_2\), \(y_3\), \(\cdots\), \(y_{n+1}\), which is not the case. This completes the proof of the theorem by mathematical induction.

We get the following corollary: \emph{If congruence \Go{en-eq-136-12}{(12)} actually has \(n\) incongruent roots \(y_1\), \(y_2\), \(\cdots\), \(y_n\), then the coefficients of}
\[f_0y^n+f_1y^{n-1}+f_2y^{n-2}+\cdots+f_n\tag{14}\]
\emph{are congruent to the corresponding coefficients in the following polynomial in \(y\), arranged in descending powers of \(y\):}
\[f_0(y-y_1)(y-y_2)(y-y_3)\cdots(y-y_n)\tag{15}\]
\emph{The congruence is with respect to the double modulus \(p\), \(P\).} Otherwise the congruence
\[f_0y^n+f_1y^{n-1}+\cdots+f_n-f_0\prod_{k=1}^{n}(y-y_k)\equiv 0\quad (\operatorname{modd} p,\ P)\]
which no longer reaches degree \(n\), would have the \(n\) incongruent roots \(y_k\).

\Head{\SecKey{1.2-s3}\HeadMark{1.2-h138}{§ 3. Number of Classes of Polynomials Coprime to the Modulus M}§ 3. Number of Classes of Polynomials Coprime to the Modulus \(M\).}
Let \(t(x)\) be any divisor of \(M(x)\), and put \(M\equiv t\cdot M_0 \pmod{p}\). From \Go{en-eq-130-1}{(1)} on \Go{en-f-FR3-41}{p. 41} it follows that if a polynomial \(f\) has \(t\) as its greatest common divisor with \(M\), every polynomial congruent \(\operatorname{modd} p,\ M\) to \(f\) likewise has \(t\) as its greatest common divisor with \(M\). This divisor is thus an attribute of the class of polynomials. In keeping with a notation from elementary number theory we take \(\varphi(M)\) to mean the number of incongruent polynomials \(\operatorname{modd} p,\ M\) coprime to \(M\), in other words the number of classes of polynomials \(\operatorname{modd} p,\ M\) that have \(t=1\) as their greatest common divisor with \(M\). The following argument leads us to the value of this number \(\varphi(M)\).

Let \(t\) be any divisor of degree \(\tau\) of \(M\) and let \(M\equiv t\cdot M_0 \pmod{p}\). For two polynomials \(f_1t\) and \(f_2t\) divisible by \(t\) the congruence
\[f_1t\equiv f_2t\quad (\operatorname{modd} p,\ tM_0)\]
holds if and only if
\[f_1\equiv f_2\quad (\operatorname{modd} p,\ M_0)\]
holds. Now since \(M_0\) is of degree \((m-\tau)\) there are \(p^{m-\tau}\) incongruent polynomials \(\operatorname{modd} p,\ M_0\). Thus there are altogether \(p^{m-\tau}\) classes of polynomials \(\operatorname{modd} p,\ M\) that have in common with \(M\) the divisor \(t\) of degree \(\tau\).

In particular \(t\) is the greatest common divisor of \(M\) and the class of polynomials to which \(f\cdot t\) belongs if \(f\) is coprime to \(M_0\). But we agreed to denote the number of classes of polynomials \((\operatorname{modd} p,\ M_0)\) coprime to \(M_0\) \NFolio{FR3}{45}by \(\varphi(M_0)\). \emph{Thus there are \(\varphi(M_0)\) classes of polynomials incongruent with respect to the double modulus \(p\), \(M\) that have \(t\) as their greatest common divisor with \(M\).} If \(t\) runs through all the primary divisors of \(M\), so does \(M_0\), since we were free to assume \(M\) primary. Each of the \(p^m\) incongruent classes of polynomials \(\operatorname{modd} p,\ M\) has some particular one of these divisors as its greatest common divisor with \(M\). \emph{Thus we have the rule}
\[\EqKey{en-eq-141-1}\sum_{t}\varphi(t)=p^m\tag{1}\]
\emph{where the sum on the left extends over all primary divisors of \(M\).}

In particular, if \(M\) is the power \(P^e\) of a primary prime function \(P\) of degree \(n\), then \(m=e\cdot n\), and all the primary divisors of \(M\) are\Fn{Observe that we must count the divisor \(1\) too, which gives \(\varphi(1)=1\). In the preceding argument it corresponds to the case \(t=M\), \(M_0=1\) and gives the one class of polynomials congruent to \(0\) \(\operatorname{modd} p,\ M\), that is, the system of polynomials divisible by \(M\) \(\mkern-8mu\mon{p}\).}:
\[1,\ P,\ P^2,\ P^3,\ \cdots,\ P^e.\]
Rule \Go{en-eq-141-1}{(1)} gives
\[\varphi(1)+\varphi(P)+\varphi(P^2)+\cdots+\varphi(P^e)=p^{en}.\]
Since it holds for every number \(e\), we have further
\[\varphi(1)+\varphi(P)+\varphi(P^2)+\cdots+\varphi(P^{e-1})=p^{(e-1)n}.\]
Subtracting this equation from the preceding one we get, for the case in which \(M\) is the \(e\)th power of a prime function of degree \(n\),
\[\EqKey{en-eq-142-2}\varphi(P^e)=p^{en}\left(1-\frac{1}{p^n}\right).\tag{2}\]

If \(M_1\) and \(M_2\) are coprime, let us go back to the argument following congruences \Go{en-eq-135-10}{(10)} on \Go{en-f-FR3-43}{p. 43}. We form the congruences
\[\EqKey{en-eq-143-3}y\equiv f_1\quad (\operatorname{modd} p,\ M_1)\tag{3}\]
by letting \(f_1\) run through a system of \(\varphi(M_1)\) incongruent polynomials \(\operatorname{modd} p,\ M_1\) coprime to \(M_1\). Likewise we set up the \(\varphi(M_2)\) congruences
\[\EqKey{en-eq-143-4}y\equiv f_2\quad (\operatorname{modd} p,\ M_2).\tag{4}\]
To each of the \(\varphi(M_1)\cdot\varphi(M_2)\) pairs of congruences \Go{en-eq-143-3}{(3)}, \Go{en-eq-143-4}{(4)} there corresponds by \Go{en-f-FR3-43}{p. 43} a unique congruence
\[\EqKey{en-eq-143-5}y\equiv F\quad (\operatorname{modd} p,\ M_1M_2)\tag{5}\]
in which \(F\) is coprime to \(M_1\cdot M_2\). For we have \(F\equiv f_1\quad (\operatorname{modd} p,\ M_1)\) and \(F\equiv f_2\quad (\operatorname{modd} p,\ M_2)\), so that \(F\) is coprime to \(M_1\) and \(M_2\). If on the other hand we form the \(\varphi(M_1M_2)\) congruences \Go{en-eq-143-5}{(5)} by letting \(F\) run through a system of incongruent polynomials \(\operatorname{modd} p,\ M_1\cdot M_2\) coprime to \(M_1\cdot M_2\), then conversely to each of these \(\varphi(M_1M_2)\) congruences \Go{en-eq-143-5}{(5)} there corresponds a unique pair of congruences \Go{en-eq-143-3}{(3)}, \Go{en-eq-143-4}{(4)} \NFolio{FR3}{46}in which \(f_1\) is coprime to \(M_1\) and \(f_2\) coprime to \(M_2\). Thus for coprime polynomials \(M_1\), \(M_2\) we have obtained the rule
\[\EqKey{en-eq-143-6}\varphi(M_1M_2)=\varphi(M_1)\cdot\varphi(M_2).\tag{6}\]

Rules \Go{en-eq-142-2}{(2)} and \Go{en-eq-143-6}{(6)} now give us at once the following result: \emph{If the decomposition of \(M\) into prime functions is given by}
\[M\equiv P_1^{e_1}P_2^{e_2}P_3^{e_3}\cdots P_{\nu}^{e_{\nu}} \pmod{p}\tag{7}\]
\emph{then the number \(\varphi(M)\) of incongruent classes of polynomials \(\operatorname{modd} p,\ M\) coprime to \(M\) is expressed by}
\[\EqKey{en-eq-144-8}\varphi(M)=p^m\left(1-\frac{1}{p^{n_1}}\right)\left(1-\frac{1}{p^{n_2}}\right)\cdots\left(1-\frac{1}{p^{n_{\nu}}}\right)\tag{8}\]
\emph{where \(m\) is the degree of \(M\) and \(n_1\), \(n_2\), \(\cdots\), \(n_{\nu}\) are the degrees of \(P_1\), \(P_2\), \(\cdots\), \(P_{\nu}\) satisfying equation \Go{en-eq-126-8}{(8)} on \Go{en-f-FR3-39}{p. 39}.}

We can also deduce rule \Go{en-eq-144-8}{(8)} from \Go{en-eq-141-1}{(1)} by means of a well-known and much used theorem of arithmetic, which we will first state. If \(m\) is an integer \(>1\) and \(p_1\), \(p_2\), \(\cdots\), \(p_{\nu}\) are the distinct primes dividing \(m\), we form the following \((\nu+1)\) rows \(Z_0\), \(Z_1\), \(\cdots\), \(Z_{\nu}\) of divisors of the number \(m\):
\[\begin{array}{lccccc}(Z_0)&&&m,&&\\ (Z_1)&\frac{m}{p_1},&\frac{m}{p_2},&\frac{m}{p_3},&\cdots,&\frac{m}{p_{\nu}},\\[7pt] (Z_2)&\frac{m}{p_1p_2},&\frac{m}{p_1p_3},&\frac{m}{p_1p_4},&\cdots,&\frac{m}{p_{\nu-1}p_{\nu}},\\[7pt] (Z_3)&\frac{m}{p_1p_2p_3},&\frac{m}{p_1p_2p_4},&&\cdots,&\frac{m}{p_{\nu-2}p_{\nu-1}p_{\nu}},\\[7pt] \hdotsfor{6},\\ (Z_{\nu})&&&\frac{m}{p_1p_2\cdots p_{\nu}}.&&\end{array}\]
Row \(Z_k\) corresponds to the \(\binom{\nu}{k}\) combinations of the primes \(p_1\), \(p_2\), \(\cdots\), \(p_{\nu}\) taken \(k\) at a time and thus contains \(\binom{\nu}{k}\) divisors of \(m\). We collect the divisors of \(m\) in the rows \(Z_0\), \(Z_2\), \(Z_4\), \(\cdots\) into a system of divisors \(\Sigma_0\) and likewise the numbers in the rows \(Z_1\), \(Z_3\), \(Z_5\), \(\cdots\) into the system of divisors \(\Sigma_1\). The two systems contain equally many divisors, for as we know
\[1+\binom{\nu}{2}+\binom{\nu}{4}+\cdots=\binom{\nu}{1}+\binom{\nu}{3}+\binom{\nu}{5}+\cdots.\]

We have the following fact: \emph{Every number \(t\) dividing \(m\) divides just as many numbers of the system \(\Sigma_0\) as of the system \(\Sigma_1\), with the sole exception of the divisor \(t=m\), which occurs as a divisor in only one number of \(\Sigma_0\), namely \(m\) itself.} For suppose that a divisor \(t\) of the number \(m\), different from \(m\) itself, contains \(\mu\) of the primes \(p\) to lower powers than does \(m\). We put these primes first \NFolio{FR3}{47}in order and thus call them \(p_1\), \(p_2\), \(\cdots\), \(p_{\mu}\)\Fn{We have \(\mu>0\) since we required \(t<m\).}. Then \(t\) divides the one number in row \(Z_0\). Further \(t\) divides \(\binom{\mu}{1}\) numbers in row \(Z_1\), \(\binom{\mu}{2}\) numbers in row \(Z_2\), \(\binom{\mu}{3}\) numbers in row \(Z_3\), and so on. Our assertion now follows simply from the equation
\[1+\binom{\mu}{2}+\binom{\mu}{4}+\cdots=\binom{\mu}{1}+\binom{\mu}{3}+\binom{\mu}{5}+\cdots.\]

Now let \(\Phi(n)\) be a function that has a definite finite value for every positive integer argument \(n\), and let a second function \(\Psi(m)\) be defined by
\[\EqKey{en-eq-147-9}\Psi(m)=\sum_{t}\Phi(t)\tag{9}\]
where the sum runs over all divisors \(t\) of \(m\), including \(1\) and \(m\). Then we have the following theorem: \emph{Conversely the function \(\Phi\) can be expressed in terms of \(\Psi\) in the form}
\[\EqKey{en-eq-147-10}\Phi(m)=\Psi(m)-\sum_{i}\Psi\left(\frac{m}{p_i}\right)+\sum_{i,\,k}\Psi\left(\frac{m}{p_ip_k}\right)-\sum_{i,\,k,\,l}\Psi\left(\frac{m}{p_ip_kp_l}\right)+\cdots\tag{10}\]
\emph{where in the sums the numbers in rows \(Z_0\), \(Z_1\), \(Z_2\), \(\cdots\) are taken as arguments of \(\Psi\).} The theorem follows at once from the preceding one. For if we express all the functions \(\Psi\) on the right of \Go{en-eq-147-10}{(10)} in terms of \(\Phi\) according to \Go{en-eq-147-9}{(9)}, then \(\Phi(m)\) occurs only once on the right of \Go{en-eq-147-10}{(10)}, coming from the first term \(\Psi(m)\). But for every other divisor \(t\) of \(m\), \(\Phi(t)\) occurs by the preceding theorem just as often with a plus as with a minus sign, so that equation \Go{en-eq-147-10}{(10)} becomes the identity \(\Phi(m)=\Phi(m)\).

The proof of theorem \Go{en-eq-147-10}{(10)} rests on considerations of combinatorics alone. It remains valid if we replace \(m\) by \(M\), take \(P_1\), \(P_2\), \(\cdots\), \(P_{\nu}\) to mean the distinct primary prime functions dividing \(M\) and \(t\) to mean all the divisors of \(M\). For these divisors are formed from the prime functions \(P_1\), \(P_2\), \(\cdots\), \(P_{\nu}\) by precisely the same rule as all the divisors \(t\) of \(m\) are formed from the prime factors \(p_1\), \(p_2\), \(\cdots\), \(p_{\nu}\) of this number. Accordingly, if we take equation \Go{en-eq-141-1}{(1)} as an example of the general equation \Go{en-eq-147-9}{(9)}, then conversely, again taking \(m\) to mean the degree of \(M\) and \(n_1\), \(n_2\), \(\cdots\), \(n_{\nu}\) the degrees of \(P_1\), \(P_2\), \(\cdots\), \(P_{\nu}\), we get
\[\varphi(M)=p^m-\sum_{i}p^{m-n_i}+\sum_{i,\,k}p^{m-n_i-n_k}-\sum_{i,\,k,\,l}p^{m-n_i-n_k-n_l}+\cdots.\tag{11}\]
But this gives us back equation \Go{en-eq-144-8}{(8)} in expanded form.

\Head{\SecKey{1.2-s4}\HeadMark{1.2-h149}{§ 4. Generalization of Fermat’s Theorem and Related Theorems}§ 4. Generalization of Fermat's Theorem and Related Theorems.}
Let \(f_1\), \(f_2\), \(\cdots\), \(f_{\varphi}\) form a system of \(\varphi\) incongruent polynomials \(\operatorname{modd} p,\ M\) coprime to \(M\). If \(f\) is a particular one of these \NFolio{FR3}{48}polynomials, the \(\varphi\) products \(f_1f\), \(f_2f\), \(\cdots\), \(f_{\varphi}f\) too are coprime to \(M\) and incongruent \(\operatorname{modd} p,\ M\). Thus congruence \(\operatorname{modd} p,\ M\) puts the polynomials \(f_if\) in one-to-one correspondence with the polynomials \(f_k\), so that in particular the product of the polynomials \(f_1\), \(f_2\), \(\cdots\), \(f_{\varphi}\) is congruent to the product of \(f_1f\), \(f_2f\), \(\cdots\), \(f_{\varphi}f\):
\[f^{\varphi}\cdot\prod_{i}f_i\equiv\prod_{i}f_i\quad (\operatorname{modd} p,\ M).\]
Since the product of the \(f_i\) is coprime to \(M\), we have the following generalization of \Sp{Fermat}'s theorem: \emph{Every polynomial \(f\) coprime to \(M\) satisfies the congruence:}
\[f^{\varphi}\equiv 1\quad (\operatorname{modd} p,\ M).\tag{1}\]

If \(M\) is a prime function \(P\) of degree \(n\), this congruence reads
\[\EqKey{en-eq-151-2}f^{p^n-1}\equiv 1\quad (\operatorname{modd} p,\ P).\tag{2}\]
Multiplying by \(f\) we get
\[\EqKey{en-eq-151-3}f^{p^n}\equiv f\quad (\operatorname{modd} p,\ P)\tag{3}\]
a congruence which holds also for the polynomials \(f\) divisible by \(P\) \(\pmod{p}\). Conversely \Go{en-eq-151-2}{(2)} follows from \Go{en-eq-151-3}{(3)} for all polynomials not divisible by \(P\). \emph{If \(P\) is a prime function of degree \(n\), every polynomial \(f\) satisfies congruence \Go{en-eq-151-3}{(3)} \(\operatorname{modd} p,\ P\).} Since there are \(p^n\) incongruent polynomials \(\operatorname{modd} p,\ P\), the congruence
\[y^{p^n}\equiv y\quad (\operatorname{modd} p,\ P)\tag{4}\]
has the greatest number of incongruent roots it can possibly have in view of its degree (cf. \Go{en-f-FR3-43}{p. 43}).

Now form the sequence of polynomials
\[\EqKey{en-eq-152-5}f,\ f^p,\ f^{p^2},\ f^{p^3},\ f^{p^4},\ \cdots.\tag{5}\]
Suppose we find that
\[\EqKey{en-eq-152-6}f^{p^i}\equiv f^{p^{i+k}}\quad (\operatorname{modd} p,\ P)\tag{6}\]
holds. Raising both sides to the \(p\)th power gives
\[\EqKey{en-eq-152-7}f^{p^{i+1}}\equiv f^{p^{i+1+k}}\quad (\operatorname{modd} p,\ P).\tag{7}\]
Raising both sides of \Go{en-eq-152-6}{(6)} to the power \(p^{n-1}\) gives
\[\left.\begin{aligned}f^{p^{n+i-1}}&\equiv f^{p^{n+i-1+k}}\\ \left(f^{p^n}\right)^{p^{i-1}}&\equiv\left(f^{p^n}\right)^{p^{i-1+k}}\end{aligned}\right\}\quad (\operatorname{modd} p,\ P)\]
and hence, using \Go{en-eq-151-3}{(3)},
\[\EqKey{en-eq-152-8}f^{p^{i-1}}\equiv f^{p^{i-1+k}}\quad (\operatorname{modd} p,\ P).\tag{8}\]
Thus congruences \Go{en-eq-152-7}{(7)} and \Go{en-eq-152-8}{(8)} are simple consequences of congruence \Go{en-eq-152-6}{(6)}. From this we get the following theorem on the sequence of polynomials \Go{en-eq-152-5}{(5)}: \emph{If \(\tau\) is the least positive number for which}
\[f^{p^{\tau}}\equiv f\quad (\operatorname{modd} p,\ P)\tag{9}\]
\NFolio{FR3}{49}\emph{holds, we say that the polynomial \(f\) belongs to the number \(\tau\). The polynomials}
\[\EqKey{en-eq-152-10}f,\ f^p,\ f^{p^2},\ \cdots,\ f^{p^{\tau-1}}\tag{10}\]
\emph{are then all incongruent \(\operatorname{modd} p,\ P\), while the subsequent terms of the sequence \Go{en-eq-152-5}{(5)} are congruent over and over again to the polynomials \Go{en-eq-152-10}{(10)} in the same order. In particular the polynomials \(f^{p^{\tau}}\), \(f^{p^{2\tau}}\), \(f^{p^{3\tau}}\), \(f^{p^{4\tau}}\), \(\cdots\) are congruent to \(f\), so that by \Go{en-eq-151-3}{(3)} the number \(\tau\) is a divisor of the degree \(n\) of the prime function \(P\).}

The polynomial \(f\) and all the other \((\tau-1)\) polynomials \Go{en-eq-152-10}{(10)} belong to the number \(\tau\). For if we call the \((i+1)\)th polynomial of the sequence \Go{en-eq-152-10}{(10)} simply \(f_i\), then by repeatedly raising to the \(p\)th power we have
\[f_i\equiv f^{p^i},\quad f_i^p\equiv f^{p^{i+1}},\quad f_i^{p^2}\equiv f^{p^{i+2}},\ \cdots\]
so that the sequence formed from \(f_i\) according to \Go{en-eq-152-10}{(10)} is simply a cyclic permutation of the sequence \Go{en-eq-152-10}{(10)}. If \(g\) is a polynomial not occurring in the sequence \Go{en-eq-152-10}{(10)} that likewise belongs to the number \(\tau\), then the \(\tau\) incongruent polynomials
\[g,\ g^p,\ g^{p^2},\ \cdots,\ g^{p^{\tau-1}}\tag{11}\]
also belong to the number \(\tau\), and none of these polynomials is congruent to any one of the \(\tau\) polynomials \Go{en-eq-152-10}{(10)}. For if we had
\[g^{p^i}\equiv f^{p^k}\quad (\operatorname{modd} p,\ P)\]
then on raising both sides to the power \(p^{n-i}\) we should have
\[g^{p^n}\equiv g\equiv f^{p^{n+k-i}}\quad (\operatorname{modd} p,\ P)\]
so that there would be a polynomial congruent to \(g\) in the sequence \Go{en-eq-152-5}{(5)} and hence, contrary to our assumption, also in the sequence \Go{en-eq-152-10}{(10)}. We thus record the following theorem: \emph{Among the \(p^n\) incongruent polynomials \(\operatorname{modd} p,\ P\) there are for each divisor \(\tau\) of \(n\) altogether \(\tau\cdot\psi(\tau)\) polynomials belonging to \(\tau\), where \(\psi(\tau)\) stands for a certain nonnegative integer depending on \(\tau\).} For the number in question is a multiple of \(\tau\), the ``multiple'' \(0\) not being excluded for the present.

Every polynomial \(f\) belonging to the number \(\tau\) is a root of the congruence
\[\EqKey{en-eq-154-12}y^{p^{\tau}}\equiv y\quad (\operatorname{modd} p,\ P)\tag{12}\]
and conversely every root of this congruence is a polynomial belonging either to \(\tau\) or to a divisor \(\delta\) of \(\tau\). Also every polynomial belonging to a divisor \(\delta\) of \(\tau\) occurs among the roots of \Go{en-eq-154-12}{(12)}. Now it is easy to see that this congruence has \(p^{\tau}\) incongruent roots. For since \(\tau\) divides \(n\) and hence \((p^{\tau}-1)\) divides \((p^n-1)\), the polynomial \((y^{p^{\tau}-1}-1)\) divides \((y^{p^n-1}-1)\) and hence also \((y^{p^{\tau}}-y)\) divides \((y^{p^n}-y)\). Thus the congruence
\[y^{p^n}-y\equiv 0\quad (\operatorname{modd} p,\ P)\]
is reducible and in fact splits into
\[\EqKey{en-eq-154-13}y^{p^{\tau}}-y\equiv 0\quad (\operatorname{modd} p,\ P)\tag{13}\]
\NFolio{FR3}{50}and a second congruence of degree \((p^n-p^{\tau})\). Together the two congruences have \(p^n\) incongruent solutions, and since in neither can the number of incongruent roots exceed the degree, congruence \Go{en-eq-154-13}{(13)} does indeed have \(p^{\tau}\) incongruent solutions. Now in our notation \(\delta\psi(\delta)\) polynomials belong to the number \(\delta\), which of course is also a divisor of \(n\). Thus we have the equation
\[\EqKey{en-eq-154-14}\sum_{\delta}\delta\psi(\delta)=p^{\tau}\tag{14}\]
where the sum runs over all divisors \(\delta\) of \(\tau\).

The general theorem of arithmetic \Go{en-eq-147-10}{(10)} on \Go{en-f-FR3-47}{p. 47} enables us, on the strength of \Go{en-eq-154-14}{(14)}, to determine \(\psi(\tau)\) at once as well. If we use equation \Go{en-eq-154-14}{(14)} as an example of the general equation \Go{en-eq-147-9}{(9)} on \Go{en-f-FR3-47}{p. 47}, we find for \(\psi(\tau)\) the expression
\[\tau\psi(\tau)=p^{\tau}-\sum_{i}p^{\frac{\tau}{q_i}}+\sum_{i,\,k}p^{\frac{\tau}{q_iq_k}}-\sum_{i,\,k,\,l}p^{\frac{\tau}{q_iq_kq_l}}+\cdots\tag{15}\]
where \(q_1\), \(q_2\), \(q_3\), \(\cdots\) are the distinct prime factors of the number \(\tau\).

What is surprising is that the number \(\psi(\tau)\) depends only on \(\tau\) and proves to be independent both of the degree \(n\) of the prime function \(P\) on which we have based our argument and of this prime function itself. The argument that follows will make this clear.

\Head{\SecKey{1.2-s5}\HeadMark{1.2-h157}{§ 5. Number of Prime Functions of a Given Degree}§ 5. Number of Prime Functions of a Given Degree.}
For a positive integral \(m\) consider the polynomial
\[\EqKey{en-eq-158-1}x^{p^m}-x\tag{1}\]
and imagine it decomposed \(\mkern-8mu\mon{p}\) into its primary prime functions:
\[\EqKey{en-eq-158-2}x^{p^m}-x\equiv P_1\cdot P_2\cdots P_{\nu} \pmod{p}.\tag{2}\]

No two of the prime functions on the right can be congruent \(\mkern-8mu\mon{p}\). Otherwise the polynomial \Go{en-eq-158-1}{(1)} would be divisible by the square of a prime function and its derivative therefore by at least the first power of this prime function. But the derivative of the polynomial \Go{en-eq-158-1}{(1)} is congruent \(\mkern-8mu\mon{p}\) to \(-1\) and hence to a polynomial of degree zero, and so cannot be divisible by any prime function.

Every prime function \(P\) whose degree \(t\) is a divisor of \(m\) occurs on the right of \Go{en-eq-158-2}{(2)}. For by \Go{en-eq-151-3}{(3)} on \Go{en-f-FR3-48}{p. 48} we have
\[x\equiv x^{p^t}\quad (\operatorname{modd} p,\ P).\]
Raising both sides repeatedly to the power \(p^t\) gives
\[x\equiv x^{p^t}\equiv x^{p^{2t}}\equiv x^{p^{3t}}\equiv\cdots\equiv x^{p^{at}}\quad (\operatorname{modd} p,\ P)\]
where \(a\) is any integer. Thus we also have
\[x^{p^m}\equiv x\quad (\operatorname{modd} p,\ P)\]
so that the polynomial \Go{en-eq-158-1}{(1)} has the divisor \(P\).

\NFolio{FR3}{51}None of the prime functions on the right of \Go{en-eq-158-2}{(2)} can have a degree greater than \(m\). For if \(f(x)\) is any polynomial, it follows from \Go{en-eq-93-4}{(4)} on \Go{en-f-FR3-27}{p. 27} and \Sp{Fermat}'s theorem that
\[\left(f(x)\right)^{p^a}\equiv f(x^{p^a}) \pmod{p}\]
for every positive integer \(a\). Now if \(P\) is a prime function dividing the polynomial \Go{en-eq-158-1}{(1)}, we have
\[\left(f(x)\right)^{p^m}\equiv f(x^{p^m})\equiv f(x)\quad (\operatorname{modd} p,\ P).\]
Thus all the incongruent polynomials \(\operatorname{modd} p,\ P\) are roots of the congruence
\[y^{p^m}\equiv y\quad (\operatorname{modd} p,\ P).\]
According to \Go{en-f-FR3-43}{p. 43} the number of these polynomials is therefore no greater than the degree \(p^m\) of this congruence, so that the degree of \(P\) cannot exceed \(m\).

The degree \(t\) of every prime divisor \(P\) of \Go{en-eq-158-1}{(1)} is a divisor of \(m\). Observe, in fact, that the ``polynomial'' \(x\) belongs to the number \(t\) \(\operatorname{modd} p,\ P\). For by \Go{en-eq-151-3}{(3)} on \Go{en-f-FR3-48}{p. 48} we have
\[\EqKey{en-eq-162-3}x^{p^t}\equiv x\quad (\operatorname{modd} p,\ P)\tag{3}\]
and on the other hand we cannot already have for a positive integer \(\nu<t\) the congruence
\[x^{p^{\nu}}\equiv x\quad (\operatorname{modd} p,\ P)\]
since otherwise the degree would be \(t>\nu\), contrary to the argument just concluded. Thus the powers
\[x,\ x^p,\ x^{p^2},\ x^{p^3},\ \cdots,\ x^{p^{t-1}}\]
are all incongruent \(\operatorname{modd} p,\ P\), and it is only at \Go{en-eq-162-3}{(3)} that a congruence first holds. But since we have in addition the congruence
\[x^{p^m}\equiv x\quad (\operatorname{modd} p,\ P)\]
it follows by the argument already given on \Go{en-f-FR3-49}{p. 49} that \(m\) is a multiple of \(t\).

Gathering together our separate results we record the following theorem: \emph{The polynomial \Go{en-eq-158-1}{(1)} is congruent \(\mkern-8mu\mon{p}\) to the product of all primary prime functions whose degrees \(t\) are divisors of the number \(m\).} Thus, for example, in the lowest case \(m=1\) we have the congruence
\[x^p-x\equiv x(x-1)(x-2)(x-3)\cdots\left(x-(p-1)\right) \pmod{p}\]
where on the right we have the product of the \(p\) incongruent primary prime functions of the first degree\Fn{Observe that the congruence \(x^p\equiv x \pmod{p}\) has the solutions \(0\), \(1\), \(2\), \(\cdots\), \((p-1)\).}.

If we denote the number of primary prime functions of degree \(t\) by \(\chi(t)\), these polynomials contribute a factor of degree \(t\chi(t)\) to the right-hand side of \Go{en-eq-158-2}{(2)}. The total degree, equal to \(p^m\), of the product of prime functions on the right of \NFolio{FR3}{52}\Go{en-eq-158-2}{(2)} is therefore the sum of all the products \(t\chi(t)\) taken over all divisors \(t\) of \(m\):
\[\sum_{t}t\chi(t)=p^m.\tag{4}\]
If \(q_1\), \(q_2\), \(q_3\), \(\cdots\) are the distinct prime divisors of the number \(m\), we get from this, conversely, by the theorem on \Go{en-f-FR3-47}{p. 47} the equation for the number \(\chi(m)\)
\[\EqKey{en-eq-164-5}m\chi(m)=p^m-\sum_{i}p^{\frac{m}{q_i}}+\sum_{i,\,k}p^{\frac{m}{q_iq_k}}-\sum_{i,\,k,\,l}p^{\frac{m}{q_iq_kq_l}}+\cdots.\tag{5}\]
\emph{Thus the number \(\chi(m)\) of primary prime functions of degree \(m\) proves to be identical with the number denoted on} \Go{en-f-FR3-49}{p. 49} ff. \emph{by \(\psi(m)\).} We can also easily account for this identity directly\Fn{On this point cf. Art. 20 of \Sp{Dedekind}'s paper ``Abriß einer Theorie der höheren Kongruenzen in bezug auf einen reellen Primzahlmodulus''\Qm{9}, Journ. f. Math., vol. 54 (1856), which the foregoing account has followed in its main outlines.}\Qt{9}{``Outline of a theory of higher congruences with respect to a real prime modulus''}.

For \(m=1\) we have \(\chi(1)=p\). If for some \(m>1\) we had, say, \(\chi(m)=0\), then we should have
\[p^m-\sum_{i}p^{\frac{m}{q_i}}+\sum_{i,\,k}p^{\frac{m}{q_iq_k}}-\sum_{i,\,k,\,l}p^{\frac{m}{q_iq_kq_l}}+\cdots=0.\]
This would give us an expression for the last term of the sum on the left, which is a power of \(p\), as a multiple of a higher power of \(p\), a contradiction. Thus we always have \(\chi(m)>0\). \emph{For every degree \(m\) the number \(\chi(m)\) of primary prime functions \(\mkern-8mu\mon{p}\) is different from \(0\) and can be calculated from equation \Go{en-eq-164-5}{(5)} by dividing by \(m\).}

\Head{\SecKey{1.2-s6}\HeadMark{1.2-h166}{§ 6. Numerical Congruences and Polynomial Congruences}§ 6. Numerical Congruences and Polynomial Congruences.}
Let \(\theta\) be a primitive integer of a given number field \(\mathfrak{K}\) of degree \(n\), satisfying the following equation in \(\mathfrak{R}\):
\[\EqKey{en-eq-167-1}F(x)=x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n=0.\tag{1}\]
In terms of a basis \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) of \(\mathfrak{K}\) let the powers \(1\), \(\theta\), \(\theta^2\), \(\cdots\), \(\theta^{n-1}\) of the integer \(\theta\) be given by
\[\EqKey{en-eq-167-2}\theta^{i-1}=c_{i1}\beta_1+c_{i2}\beta_2+\cdots+c_{in}\beta_n,\quad i=1,\ 2,\ \cdots,\ n.\tag{2}\]
The discriminant \(D(1,\penalty300 \ \theta,\penalty300 \ \theta^2,\penalty300 \ \cdots,\penalty300 \ \theta^{n-1})=D(\theta)\) is given by
\[\EqKey{en-eq-167-3}D(\theta)=J^2\cdot\mathbf{D}\tag{3}\]
where \(\mathbf{D}\) is the fundamental number of the field \(\mathfrak{K}\) and \(J\) denotes the determinant \(|c_{ik}|\) of the \(n^2\) coefficients \(c\) in \Go{en-eq-167-2}{(2)}, a determinant different from \(0\). The rational integer \(J\), whose absolute value is independent of the choice of basis, is called the ``index'' of the number \(\theta\). For the present the sign of \(J\) is immaterial.

\NFolio{FR3}{53}\Sp{Dedekind}\Fn{Cf. here and in what follows \Sp{Dedekind}'s paper ``Über den Zusammenhang zwischen der Theorie der Ideale und der Theorie der höheren Kongruenzen''\Qm{10}, Göttinger Abhandl. of 1878.}\Qt{10}{``On the connection between the theory of ideals and the theory of higher congruences''} calls the system of all integers \(\omega\) of \(\mathfrak{K}\) expressible in the form
\[\EqKey{en-eq-168-4}\omega=b_0+b_1\theta+b_2\theta^2+\cdots+b_{n-1}\theta^{n-1}\tag{4}\]
by means of rational integers \(b_0\), \(b_1\), \(b_2\), \(\cdots\), \(b_{n-1}\) an ``order'' of the field \(\mathfrak{K}\). Let us denote it for short by \(\mathfrak{O}\). More recently, following \Sp{Hilbert}\Fn{Cf. \Sp{Hilbert}, ``Theorie der algebraischen Zahlkörper''\Qm{11}, Chap. 9 in vol. 4 of the Jahresbericht der Deutschen Mathematikervereinigung.}\Qt{11}{``Theory of algebraic number fields''}, the name ``number ring'' or simply ``ring'' has come into use in place of order. We too shall use this name in what follows\Fn{We retain the notation \(\mathfrak{O}\) to avoid confusion with the notation \(\mathfrak{R}\) for the rational field.}. If the index \(J=\pm 1\), then \(\mathfrak{O}\) of course coincides with the entire system \(\mathfrak{e}\) of all the integers of \(\mathfrak{K}\). To express the numbers \(\omega\) of \(\mathfrak{O}\) we can also use arbitrary polynomials \(f(x)\) in the sense we have given the word so far\Fn{That is, polynomials \(f(x)\) of arbitrary degree with integer coefficients.}. If division of \(f(x)\) by \(F(x)\) gives
\[f(x)=q(x)F(x)+g(x)\tag{5}\]
where \(g(x)\) is of degree \((n-1)\), then since \(F(\theta)=0\) we have simply \(f(\theta)=g(\theta)\). The expression \Go{en-eq-168-4}{(4)} of the individual number \(\omega\) by a polynomial \(g\) of degree \((n-1)\) is uniquely determined.

A rational prime \(p\) is said to be of the ``first'' or ``second kind'' according as it is coprime to the index \(J\) or divides \(J\). In particular, if \(J=1\), every prime is of the first kind. Let the representation of the number \Go{en-eq-168-4}{(4)} in terms of the basis of the field be
\[\omega=d_1\beta_1+d_2\beta_2+\cdots+d_n\beta_n\tag{6}\]
where the integers \(d\) are given by
\[\EqKey{en-eq-169-7}d_i=c_{1i}b_0+c_{2i}b_1+\cdots+c_{ni}b_{n-1},\quad i=1,\ 2,\ \cdots,\ n.\tag{7}\]

To begin with let \(p\) be a prime of the first kind. For \(\omega\equiv 0 \pmod{p}\) to hold, the \(n\) numbers \(d_1\), \(d_2\), \(\cdots\), \(d_n\) must be divisible by \(p\). By \Go{en-eq-169-7}{(7)} the \(n\) products \(Jb_0\), \(Jb_1\), \(\cdots\), \(Jb_{n-1}\) are linear expressions with integer coefficients in the numbers \(d_1\), \(d_2\), \(\cdots\), \(d_n\), so that these \(n\) products too are \(\equiv 0 \pmod{p}\). Since \(J\) is not divisible by \(p\), \(p\) divides each of the numbers \(b_0\), \(b_1\), \(\cdots\), \(b_{n-1}\). From this we easily arrive at the following theorem: \emph{A number \(\omega\) of the ring \(\mathfrak{O}\) is divisible by a prime \(p\) of the first kind if and only if all coefficients \(b\) in the representation \Go{en-eq-168-4}{(4)} of \(\omega\) are divisible by \(p\), and thus the integer \(\omega/p\) too belongs to the ring \(\mathfrak{O}\).}

Two numbers \(\omega_1\) and \(\omega_2\) of \(\mathfrak{O}\) are congruent to one another \(\mkern-8mu\mon{p}\) if and only if their difference \((\omega_1-\omega_2)\) is divisible by \(p\), that is, if in their representations \Go{en-eq-168-4}{(4)} the coefficients of like powers \NFolio{FR3}{54}of \(\theta\) are congruent \(\mkern-8mu\mon{p}\). If we use arbitrary polynomials \(f(x)\) to represent the numbers of \(\mathfrak{O}\), \emph{the congruence}
\[f_1(\theta)\equiv f_2(\theta) \pmod{p}\]
\emph{will hold if and only if the polynomials \(f_1(x)\) and \(f_2(x)\) are congruent with respect to the double modulus \(p\), \(F\):}
\[\EqKey{en-eq-171-8}f_1(x)\equiv f_2(x)\quad (\operatorname{modd} p,\ F).\tag{8}\]
Now with respect to \(\operatorname{modd} p,\ F\) we have altogether \(p^n\) incongruent polynomials \(f(x)\) \(\mkern-8mu\mon{p}\). Thus we also have altogether \(p^n\) incongruent numbers \(\mkern-8mu\mon{p}\) in the order \(\mathfrak{O}\). But all the integers of the field \(\mathfrak{K}\) together also form only \(N(p)=p^n\) incongruent classes \(\mkern-8mu\mon{p}\). \emph{Accordingly each of these classes also contains numbers of the ring \(\mathfrak{O}\), so that we can make up a system of \(N(p)=p^n\) representatives for the incongruent classes \(\mkern-8mu\mon{p}\) of integers of the field \(\mathfrak{K}\) entirely from numbers of the ring \(\mathfrak{O}\).}

If on the other hand \(p\) is a prime of the second kind, that is, divides the index \(J\) of the number \(\theta\), we can give \(n\) numbers \(b_0\), \(b_1\), \(b_2\), \(\cdots\), \(b_{n-1}\) not all divisible by \(p\) for which the numbers \(d_1\), \(d_2\), \(\cdots\), \(d_n\) given in \Go{en-eq-169-7}{(7)} are all divisible by \(p\). For since their determinant is \(|c_{ki}|\equiv 0 \pmod{p}\) we can satisfy the \(n\) congruences
\[\left\{\begin{aligned}c_{11}y_1+c_{21}y_2+\cdots+c_{n1}y_n&\equiv 0,\\ c_{12}y_1+c_{22}y_2+\cdots+c_{n2}y_n&\equiv 0,\\ \hdotsfor{2}\\ c_{1n}y_1+c_{2n}y_2+\cdots+c_{nn}y_n&\equiv 0,\end{aligned}\right\} \pmod{p}\tag{9}\]
by a system of numbers \(y_1\), \(y_2\), \(\cdots\), \(y_n\) not all divisible by \(p\). We prove this theorem by carrying over the argument of \GoV{I}{en-f-FR1-79}{I, 79} ff. from equations to congruences. Thus for a prime \(p\) of the second kind there are also numbers \(\omega\) of the ring \(\mathfrak{O}\) divisible by \(p\) with coefficients \(b_0\), \(b_1\), \(\cdots\), \(b_{n-1}\) not all divisible by \(p\). In this case, then, fewer than \(p^n\) numbers \Go{en-eq-168-4}{(4)} of the ring \(\mathfrak{O}\) are incongruent \(\mkern-8mu\mon{p}\). It follows \emph{that among the \(p^n\) incongruent number classes \(\mkern-8mu\mon{p}\) of the field \(\mathfrak{K}\) there are some that contain no numbers of the ring \(\mathfrak{O}\).}

\Head{\SecKey{1.2-s7}\HeadMark{1.2-h173}{§ 7. Decomposition of a Prime p of the First Kind into Prime Ideals}§ 7. Decomposition of a Prime \(p\) of the First Kind into Prime Ideals.}
Let \(p\) be any rational prime not dividing the index \(J\) of the number \(\theta\). Let the decomposition of the polynomial \(F\) given in \Go{en-eq-167-1}{(1)} on \Go{en-f-FR3-52}{p. 52} into primary prime functions \(\mkern-8mu\mon{p}\) be
\[\EqKey{en-eq-174-1}F\equiv P_1^{e_1}\cdot P_2^{e_2}\cdots P_{\nu}^{e_{\nu}} \pmod{p}.\tag{1}\]
Let \(P\) be any one of these \(\nu\) prime functions and let \(n\) denote its degree\Fn{Later we will use the more precise notation \(P_i\) and \(n_i\). In the next argument, then, take \(n\) in the sense given in the text, not as the degree of the field.}. Let \(\omega\) be the number \(\omega=P(\theta)\) contained in the ring \(\mathfrak{O}\) and let \(\mathfrak{p}\) stand for the ideal
\[\mathfrak{p}=[\omega,\ p]\tag{2}\]
\NFolio{FR3}{55}which is thus the greatest common divisor of the principal ideals \([\omega]\) and \([p]\). We can then show \emph{that \(\mathfrak{p}\) is a prime ideal of degree \(n\).}

For the proof let us consider the numbers \(f(\theta)\) of the ring \(\mathfrak{O}\) divisible by \(\mathfrak{p}\):
\[\EqKey{en-eq-175-3}f(\theta)\equiv 0 \pmod{\mathfrak{p}}.\tag{3}\]
This numerical congruence proves to mean precisely the same as the polynomial congruence
\[\EqKey{en-eq-175-4}f(x)\equiv 0\quad (\operatorname{modd} p,\ P).\tag{4}\]
For the number \(f(\theta)\), being contained in the ideal \(\mathfrak{p}\), can be written in the form
\[\EqKey{en-eq-175-5}f(\theta)=\lambda\omega+\mu p=\lambda P(\theta)+\mu p\tag{5}\]
where \(\lambda\) and \(\mu\) are integers of \(\mathfrak{K}\). Now \(\mathfrak{O}\) contains a number \(g(\theta)\) congruent \(\mkern-8mu\mon{p}\) to \(\lambda\), so that by \Go{en-eq-175-5}{(5)}
\[f(\theta)\equiv g(\theta)P(\theta) \pmod{p}.\]
But by \Go{en-eq-171-8}{(8)} on \Go{en-f-FR3-54}{p. 54} this congruence is equivalent to
\[f(x)\equiv g(x)P(x)\quad (\operatorname{modd} p,\ F)\]
and since \(F\) is divisible by \(P\), we get congruence \Go{en-eq-175-4}{(4)}. On the other hand it follows at once from \Go{en-eq-175-4}{(4)} that \(f(\theta)\) can be written in the form \Go{en-eq-175-5}{(5)} and thus satisfies congruence \Go{en-eq-175-3}{(3)}. Thus two numbers \(f_1(\theta)\) and \(f_2(\theta)\) are congruent \(\mkern-8mu\mon{\mathfrak{p}}\) if and only if the polynomials \(f_1(x)\) and \(f_2(x)\) are congruent \(\operatorname{modd} p,\ P\). Since there are \(p^n\) incongruent polynomials \(\operatorname{modd} p,\ P\), we also have in all \(p^n\) incongruent numbers \(f(\theta)\) \(\mkern-8mu\mon{\mathfrak{p}}\). But since every number class \(\mkern-8mu\mon{p}\) and thus also every class \(\mkern-8mu\mon{\mathfrak{p}}\) contains numbers of the ring \(\mathfrak{O}\), the integers of \(\mathfrak{K}\) split \(\mkern-8mu\mon{\mathfrak{p}}\) into \(p^n\) incongruent classes. By a theorem on \Go{en-f-FR3-25}{p. 25} it follows that \emph{the norm \(N(\mathfrak{p})\) of the ideal \(\mathfrak{p}\) equals \(p^n\):}
\[N(\mathfrak{p})=p^n.\tag{6}\]

That \(\mathfrak{p}\) is a prime ideal follows from the fact that the product of two ideals \(\mathfrak{a}\) and \(\mathfrak{b}\) can be divisible by \(\mathfrak{p}\) only if at least one of the factors \(\mathfrak{a}\), \(\mathfrak{b}\) is divisible by \(\mathfrak{p}\). We prove this indirectly by assuming that there are two ideals \(\mathfrak{a}\), \(\mathfrak{b}\), neither divisible by \(\mathfrak{p}\), whose product is \(\mathfrak{a}\cdot\mathfrak{b}\equiv 0 \pmod{\mathfrak{p}}\). By a theorem on \Go{en-f-FR3-22}{p. 22} we can choose two ideals \(\mathfrak{a}'\) and \(\mathfrak{b}'\) coprime to \(\mathfrak{p}\) such that the products \(\mathfrak{a}\cdot\mathfrak{a}'\) and \(\mathfrak{b}\cdot\mathfrak{b}'\) are principal ideals:
\[\mathfrak{a}\cdot\mathfrak{a}'=[\alpha],\quad \mathfrak{b}\cdot\mathfrak{b}'=[\beta].\]
Then \(\mathfrak{p}\) divides neither \(\alpha\) nor \(\beta\) but does divide \(\alpha\beta\). If we take from the order \(\mathfrak{O}\) two numbers \(f(\theta)\) and \(g(\theta)\) congruent \(\mkern-8mu\mon{p}\) to \(\alpha\) and \(\beta\), respectively, we have the congruences
\[f(\theta)\equiv\alpha\not\equiv 0,\quad g(\theta)\equiv\beta\not\equiv 0,\quad f(\theta)g(\theta)\equiv\alpha\beta\equiv 0 \pmod{\mathfrak{p}}.\]
By \Go{en-eq-171-8}{(8)} on p. 54 it follows that
\[f(x)\not\equiv 0,\quad g(x)\not\equiv 0,\quad f(x)\cdot g(x)\equiv 0\quad (\operatorname{modd} p,\ P).\]
This contradicts the fact that \(P\) is a prime function, \emph{so that \(\mathfrak{p}\) is indeed a prime ideal.}

\NFolio{FR3}{56}We now write, in keeping with the decomposition \Go{en-eq-174-1}{(1)},
\[F\equiv P^e\cdot Q \pmod{p}\tag{7}\]
where \(Q\) is thus coprime to \(P\). It then follows from \Go{en-eq-175-3}{(3)} and \Go{en-eq-175-4}{(4)} that for the number \(\eta=Q(\theta)\) we have
\[\EqKey{en-eq-177-8}\eta=Q(\theta)\not\equiv 0 \pmod{\mathfrak{p}}.\tag{8}\]
Since \(\mathfrak{p}\) is the greatest common divisor of \([p]\) and \([\omega]=[P(\theta)]\), we put
\[\EqKey{en-eq-177-9}[p]=\mathfrak{p}\cdot\mathfrak{a},\quad [\omega]=\mathfrak{p}\cdot\mathfrak{b}\tag{9}\]
where \(\mathfrak{a}\) and \(\mathfrak{b}\) are coprime ideals\Fn{They have of course nothing to do with the ideals we denoted a little earlier by \(\mathfrak{a}\) and \(\mathfrak{b}\).}. We can now show that \(\mathfrak{p}^{e-1}\) is the highest power of \(\mathfrak{p}\) dividing \(\mathfrak{a}\). To prove this observe that the number
\[\EqKey{en-eq-177-10}\zeta=\eta\cdot\omega^{e-1}=Q(\theta)P(\theta)^{e-1}\tag{10}\]
is not divisible by \(p\). For otherwise we should have by \Go{en-eq-171-8}{(8)} on \Go{en-f-FR3-54}{p. 54} the congruence
\[Q(x)P(x)^{e-1}\equiv 0\quad (\operatorname{modd} p,\ F)\]
which, however, does not hold. Yet the number \(\zeta\) is divisible by \(\mathfrak{p}^{e-1}\), since \(\omega\) is divisible by \(\mathfrak{p}\). But since
\[Q(x)P(x)^e\equiv 0\quad (\operatorname{modd} p,\ F)\]
holds, by \Go{en-eq-171-8}{(8)} on \Go{en-f-FR3-54}{p. 54} the number \(\zeta\omega=\eta\omega^e\) is divisible by \(p\). Thus by \Go{en-eq-177-9}{(9)} \([\zeta]\mathfrak{p}\mathfrak{b}\) is divisible by \(\mathfrak{p}\mathfrak{a}\) and hence \([\zeta]\mathfrak{b}\) too by \(\mathfrak{a}\). But since \(\mathfrak{b}\) and \(\mathfrak{a}\) are coprime, \([\zeta]\) too is divisible by \(\mathfrak{a}\). If we accordingly write
\[[\zeta]=\mathfrak{a}\cdot\mathfrak{c}\]
then \(\mathfrak{c}\) is not divisible by \(\mathfrak{p}\), for otherwise \([\zeta]\) would be divisible by \(\mathfrak{p}\cdot\mathfrak{a}=[p]\), which we have already seen just after \Go{en-eq-177-10}{(10)} is not the case. But we have already established the divisibility of \([\zeta]\) by \(\mathfrak{p}^{e-1}\), so that \(\mathfrak{a}\) is divisible by \(\mathfrak{p}^{e-1}\). --- If \(\mathfrak{a}\) were even divisible by \(\mathfrak{p}^e\), this ideal \(\mathfrak{a}\), since \(e\geqq 1\), would certainly be divisible by \(\mathfrak{p}\). Thus \(\mathfrak{b}\) would be coprime to \(\mathfrak{p}\) and consequently \(\omega\) would not be divisible by \(\mathfrak{p}^2\). Since \(\eta\) is not divisible by \(\mathfrak{p}\) [cf. \Go{en-eq-177-8}{(8)}], \(\mathfrak{p}^{e-1}\) would be the highest power of the prime ideal \(\mathfrak{p}\) dividing \(\zeta=\eta\cdot\omega^{e-1}\). Hence the ideal \(\mathfrak{a}\) dividing \(\zeta\) cannot be divisible by \(\mathfrak{p}^e\). \emph{It is thus established that \(p\) is divisible by the power \(\mathfrak{p}^e\) but not by a higher power of the prime ideal \(\mathfrak{p}\).}

We return to the decomposition \Go{en-eq-174-1}{(1)} and let \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\cdots\), \(\mathfrak{p}_{\nu}\) denote the prime ideals corresponding to the prime functions \(P_1\), \(P_2\), \(\cdots\), \(P_{\nu}\) of degrees \(n_1\), \(n_2\), \(\cdots\), \(n_{\nu}\). These prime ideals are all distinct. For if \(\mathfrak{p}_i=\mathfrak{p}_k\), we should have \(P_i(\theta)\equiv 0 \pmod{\mathfrak{p}_k}\), and so by \Go{en-eq-175-3}{(3)} and \Go{en-eq-175-4}{(4)} we should also have
\[P_i(x)\equiv 0\quad (\operatorname{modd} p,\ P_k)\]
which, however, is not the case. The norms of our prime ideals are
\[N(\mathfrak{p}_1)=p^{n_1},\quad N(\mathfrak{p}_2)=p^{n_2},\ \cdots,\quad N(\mathfrak{p}_{\nu})=p^{n_{\nu}}\tag{11}\]
\NFolio{FR3}{57}so that their degrees are given by \(n_1\), \(n_2\), \(\cdots\), \(n_{\nu}\). The highest powers of the prime ideals dividing \(p\) are \(\mathfrak{p}_1^{e_1}\), \(\mathfrak{p}_2^{e_2}\), \(\cdots\), \(\mathfrak{p}_{\nu}^{e_{\nu}}\). But \(p\) cannot be divisible by yet another prime ideal \(\mathfrak{q}\). For we have
\[P_1(\theta)^{e_1}P_2(\theta)^{e_2}\cdots P_{\nu}(\theta)^{e_{\nu}}\equiv 0 \pmod{p}\]
so that a prime ideal \(\mathfrak{q}\) dividing \(p\) would divide one of the \(\nu\) integers \(P_k(\theta)\) and thus also the greatest common divisor \(\mathfrak{p}_k\) of \([P_k(\theta)]\) and \([p]\). But then \(\mathfrak{q}\), being different from the unit ideal \(\mathfrak{e}\), would have to coincide with \(\mathfrak{p}_k\).

Putting all our separate results together we get the following theorem: \emph{If the rational prime \(p\) does not divide the index \(J\) of the number \(\theta\) and if the decomposition of the primary polynomial \(F(x)\) into primary prime functions \(\mkern-8mu\mon{p}\) is given by}
\[F\equiv P_1^{e_1}\cdot P_2^{e_2}\cdots P_{\nu}^{e_{\nu}} \pmod{p}\]
\emph{then in the field \(\mathfrak{K}\) the ideal \([p]\) splits into the \(\nu\) prime ideal powers}
\[\EqKey{en-eq-179-12}[p]=\mathfrak{p}_1^{e_1}\cdot\mathfrak{p}_2^{e_2}\cdots\mathfrak{p}_{\nu}^{e_{\nu}}\tag{12}\]
\emph{where the prime ideal \(\mathfrak{p}_k\) is the greatest common divisor of \([P_k(\theta)]\) and \([p]\) and the degree \(n_k\) of \(\mathfrak{p}_k\) proves equal to that of the prime function \(P_k(x)\).} The equality of the norms of the ideals on the right and left of \Go{en-eq-179-12}{(12)} confirms the formula already given on \Go{en-f-FR3-39}{p. 39} under \Go{en-eq-126-8}{(8)}:
\[n=n_1e_1+n_2e_2+\cdots+n_{\nu}e_{\nu}.\]

This theorem would bring the problem of decomposing ideals into prime ideals to a satisfactory and very simple conclusion\Fn{As we easily see, it suffices to decompose into prime ideals just the principal ideals \([p]\) belonging to the rational primes \(p\).} if to any given prime \(p\) we could always assign an integer \(\theta\) of the field \(\mathfrak{K}\) whose index \(J\) was not divisible by the prime \(p\). Unfortunately, as \Sp{Dedekind} showed in the paper mentioned on \Go{en-f-FR3-53}{p. 53}, this is by no means the case. Even among cubic fields we find cases in which one and the same prime \(p\) divides the indices \(J\) of \emph{all} integers \(\theta\) of \(\mathfrak{K}\).

Only quite recently has \Sp{Öystein Ore} succeeded, by taking prime powers as moduli for polynomial congruences, in extending \Sp{Dedekind}'s methods so far that it became possible to build up a theory of the decomposition of arbitrary primes into prime ideals valid without exception\Fn{The account that follows adheres especially closely to \Sp{Ore}'s paper ``Über den Zusammenhang zwischen den definierenden Gleichungen und der Idealtheorie in algebraischen Körpern''\Qm{12} (first communication), Math. Ann., vol. 96, p. 313 (1926).}\Qt{12}{``On the connection between the defining equations and ideal theory in algebraic fields''}. To go into this we must extend polynomial congruences to prime power moduli.

\NFolio{FR3}{58}\Head{\SecKey{1.2-s8}\HeadMark{1.2-h182}{§ 8. Statement of a Lemma}§ 8. Statement of a Lemma.}
Suppose we are given by
\[\left\{\begin{aligned}f(x)&=a_0x^n+a_1x^{n-1}+\cdots+a_n,\\ g(x)&=b_0x^m+b_1x^{m-1}+\cdots+b_m\end{aligned}\right.\tag{1}\]
two polynomials\Fn{Recall that the coefficients \(a\), \(b\) here are all rational integers.} which when equated to \(0\) give equations with no common roots. Then the resultant of \(f\) and \(g\), defined as in \GoV{I}{en-f-FR1-113}{I, p. 113} and denoted by \(R(f,\ g)\) or simply \(R\), is a rational integer different from \(0\). Choose the rational prime \(p\) arbitrarily but keep it fixed in what follows. Let \(p^{\varrho}\) be the highest power of \(p\) dividing \(R\). We write
\[\EqKey{en-eq-183-2}R=p^{\varrho}r\tag{2}\]
so that \(r\) is an integer not divisible by \(p\). Further, let
\[F(x)=c_0x^{n+m-1}+c_1x^{n+m-2}+\cdots+c_{n+m-1}\tag{3}\]
be any polynomial whose degree is to be \(<n+m\). Finally by \(\nu\) we mean any integer subject only to the condition that it be \(>\varrho\).

We wish to see whether it is possible to choose two polynomials
\[\begin{aligned}f_1(x)&=\alpha_0x^{n-1}+\alpha_1x^{n-2}+\cdots+\alpha_{n-1},\\ g_1(x)&=\beta_0x^{m-1}+\beta_1x^{m-2}+\cdots+\beta_{m-1}\end{aligned}\tag{4}\]
of degrees less than \(n\) and \(m\), respectively, in such a way that the congruence
\[\EqKey{en-eq-184-5}f(x)g_1(x)+g(x)f_1(x)\equiv p^{\varrho}F(x) \pmod{p^{\nu}}\tag{5}\]
holds. Expanding the left-hand side in descending powers of \(x\) and setting the coefficients that occur congruent to the corresponding coefficients on the right, we get for the coefficients \(\alpha\), \(\beta\) the following system of \((n+m)\) linear congruences to be satisfied if \Go{en-eq-184-5}{(5)} is to hold:
\[\left\{\begin{aligned}&a_0\beta_0+b_0\alpha_0\equiv p^{\varrho}c_0,\\ &a_1\beta_0+a_0\beta_1+b_1\alpha_0+b_0\alpha_1\equiv p^{\varrho}c_1,\\ &a_2\beta_0+a_1\beta_1+a_0\beta_2+b_2\alpha_0+b_1\alpha_1+b_0\alpha_2\equiv p^{\varrho}c_2,\\ \hdotsfor{2}\\ &a_n\beta_{m-1}+b_m\alpha_{n-1}\equiv p^{\varrho}c_{n+m-1}.\end{aligned}\right\} \pmod{p^{\nu}}.\tag{6}\]

The determinant of these \((m+n)\) linear congruences in the unknowns \(\alpha\), \(\beta\) is the resultant \(R\) in its familiar form as a determinant of order \((m+n)\). Solving for the \(\alpha\) and \(\beta\) we arrive at \((m+n)\) congruences
\[\left.\begin{aligned}R\alpha_i&\equiv p^{\varrho}A_i\\ R\beta_k&\equiv p^{\varrho}B_k\end{aligned}\right\} \pmod{p^{\nu}}\quad \begin{aligned}i&=0,\ 1,\ 2,\ \cdots,\ n-1,\\ k&=0,\ 1,\ 2,\ \cdots,\ m-1.\end{aligned}\]
By equation \Go{en-eq-183-2}{(2)} these congruences are equivalent to the following ones:
\[r\alpha_i\equiv A_i,\quad r\beta_k\equiv B_k \pmod{p^{\nu-\varrho}}.\]
\NFolio{FR3}{59}Since \(r\) is not divisible by \(p\), we can choose an integer \(s\) such that \(rs\equiv 1 \pmod{p^{\nu-\varrho}}\). From the last congruences we thus find the desired coefficients \(\alpha\), \(\beta\) in the form
\[\alpha_i\equiv sA_i,\quad \beta_k\equiv sB_k \pmod{p^{\nu-\varrho}}.\tag{7}\]
As we see, these coefficients are uniquely determined \(\mkern-8mu\mon{p^{\nu-\varrho}}\). We thus arrive at the following lemma: \emph{If \(p^{\varrho}\) is the highest power of \(p\) dividing the resultant \(R(f,\ g)\), there are two polynomials \(f_1(x)\), \(g_1(x)\) satisfying congruence \Go{en-eq-184-5}{(5)} and of degrees \(<n\) and \(<m\), respectively, and these polynomials \(f_1(x)\), \(g_1(x)\) are uniquely determined \(\mkern-8mu\mon{p^{\nu-\varrho}}\).}

\Head{\SecKey{1.2-s9}\HeadMark{1.2-h186}{§ 9. Factorization of a Polynomial mod p\textasciicircum{}ν}§ 9. Factorization of a Polynomial \(\mkern-8mu\mon{p^{\nu}}\).}
If in a polynomial the coefficient of the highest power of \(x\) is not divisible by \(p\), we call the polynomial ``reduced.'' If in particular this coefficient is \(=1\), we will call the polynomial ``primary.'' We say that the polynomial \(f(x)\) has the polynomial \(\varphi(x)\) as a ``\emph{divisor} \(\mkern-8mu\mon{p^{\nu}}\)'' if there is a polynomial \(\psi(x)\) such that
\[f(x)\equiv\varphi(x)\psi(x) \pmod{p^{\nu}}\tag{1}\]
holds. We write a polynomial \(f(x)\), \emph{any one not congruent to \(0\) \(\mkern-8mu\mon{p}\)}, in the form
\[\EqKey{en-eq-187-2}f(x)=a_0x^n+a_1x^{n-1}+\cdots+a_{n-k-1}x^{k+1}+a_{n-k}x^k+\cdots+a_n\tag{2}\]
where \(a_{n-k}\) is to be the first coefficient not divisible by \(p\). We will then give the name ``\Sp{Schönemann}'s first theorem\Fn{Cf. § 54 of \Sp{Schönemann}'s fundamental paper ``Zur Theorie der höheren Kongruenzen'' in Journ. f. Math., vol. 32}'' to the following fact: \emph{For the polynomial given in \Go{en-eq-187-2}{(2)} there is a decomposition uniquely determined \(\mkern-8mu\mon{p^{\nu}}\)}
\[\EqKey{en-eq-187-3}f(x)\equiv g(x)\left(A+ph(x)\right) \pmod{p^{\nu}}\tag{3}\]
\emph{where \(g(x)\) is a primary polynomial of degree \(k\), \(A\) a number not divisible by \(p\) and \(h(x)\) a polynomial.} \Sp{Öystein Ore} has proved this theorem, as well as a number of further theorems on higher congruences that he was the first to state, by the method of mathematical induction. The theorem certainly holds for \(\nu=1\). For if we determine the integers \(b_1\), \(b_2\), \(\cdots\), \(b_k\) from the congruences
\[b_ia_{n-k}\equiv a_{n-k+i} \pmod{p}\quad i=1,\ 2,\ \cdots,\ k\]
and write
\[x^k+b_1x^{k-1}+b_2x^{k-2}+\cdots+b_k=g^{(1)}(x)\]
we have the decomposition
\[f(x)\equiv g^{(1)}(x)\cdot a_{n-k} \pmod{p}\tag{4}\]
which is clearly uniquely determined \(\pmod{p}\) and has the form \Go{en-eq-187-3}{(3)}. Suppose that a decomposition of our kind
\[\EqKey{en-eq-187-5}f(x)\equiv g^{(\nu-1)}(x)\left(A_{\nu-1}+ph^{(\nu-1)}(x)\right) \pmod{p^{\nu-1}}\tag{5}\]
\NFolio{FR3}{60}uniquely determined \(\mkern-8mu\mon{p^{\nu-1}}\) holds as well. We must then first show that for the next exponent \(\nu\) too there is a decomposition
\[\EqKey{en-eq-187-6}f(x)\equiv g^{(\nu)}(x)\left(A_{\nu}+ph^{(\nu)}(x)\right) \pmod{p^{\nu}}.\tag{6}\]
Since \Go{en-eq-187-6}{(6)} implies
\[f(x)\equiv g^{(\nu)}(x)\left(A_{\nu}+ph^{(\nu)}(x)\right) \pmod{p^{\nu-1}},\]
and the decomposition \Go{en-eq-187-5}{(5)} is unique \(\mkern-8mu\mon{p^{\nu-1}}\), we should necessarily have
\[\begin{aligned}g^{(\nu)}(x)&=g^{(\nu-1)}(x)+p^{\nu-1}G(x),\\ A_{\nu}+ph^{(\nu)}(x)&=A_{\nu-1}+ph^{(\nu-1)}(x)+p^{\nu-1}H(x)\end{aligned}\]
where the polynomial \(G(x)\) would be of degree at most \((k-1)\). For \Go{en-eq-187-6}{(6)} to hold the polynomials \(G(x)\) and \(H(x)\) must satisfy the condition
\[f(x)\equiv\left(g^{(\nu-1)}(x)+p^{\nu-1}G(x)\right)\left(A_{\nu-1}+ph^{(\nu-1)}(x)+p^{\nu-1}H(x)\right) \pmod{p^{\nu}}.\]
Since \(\nu\geqq 2\) and hence \(2\nu-2\geqq\nu\), the condition to be imposed on \(G\) and \(H\) is
\[\begin{gathered}f(x)-g^{(\nu-1)}(x)\left(A_{\nu-1}+ph^{(\nu-1)}(x)\right)\\ \equiv p^{\nu-1}\left(g^{(\nu-1)}(x)H(x)+A_{\nu-1}G(x)\right) \pmod{p^{\nu}}.\end{gathered}\]
By \Go{en-eq-187-5}{(5)} we may write
\[f(x)-g^{(\nu-1)}(x)\left(A_{\nu-1}+ph^{(\nu-1)}(x)\right)=p^{\nu-1}F(x)\]
so that the condition for \(G(x)\) and \(H(x)\) amounts to the following congruence with respect to the modulus \(p\):
\[\EqKey{en-eq-187-7}g^{(\nu-1)}(x)H(x)+A_{\nu-1}G(x)\equiv F(x) \pmod{p}.\tag{7}\]
We can satisfy this congruence as follows. Divide \(F(x)\) by the primary polynomial \(g^{(\nu-1)}(x)\) and let this give
\[F(x)=Q(x)g^{(\nu-1)}(x)+R(x)\]
with a remainder \(R(x)\) of degree \(<k\). Then choose \(G(x)\) and \(H(x)\), taking \(G(x)\) of degree \(<k\), so that
\[A_{\nu-1}G(x)\equiv R(x),\quad H(x)\equiv Q(x) \pmod{p}\]
holds. This presents no difficulty, since \(A_{\nu-1}\) is not divisible by \(p\). Congruence \Go{en-eq-187-7}{(7)} is thus satisfied.

It remains to show that the decomposition \Go{en-eq-187-6}{(6)} is uniquely determined \(\mkern-8mu\mon{p^{\nu}}\). But if \(G_1(x)\) and \(H_1(x)\) are any polynomials satisfying congruence \Go{en-eq-187-7}{(7)}, we have
\[\EqKey{en-eq-188-8}g^{(\nu-1)}(x)\left(H_1(x)-H(x)\right)\equiv A_{\nu-1}\left(G(x)-G_1(x)\right) \pmod{p}\tag{8}\]
since \Go{en-eq-187-7}{(7)} gives
\[g^{(\nu-1)}(x)H_1(x)+A_{\nu-1}G_1(x)\equiv g^{(\nu-1)}(x)H(x)+A_{\nu-1}G(x) \pmod{p}.\]
It follows from \Go{en-eq-188-8}{(8)} that the difference \(\left(H_1(x)-H(x)\right)\) cannot contain any term not divisible by \(p\), for otherwise there would occur in \Go{en-eq-188-8}{(8)} on the left but not on the right a term of degree at least \(k\) not divisible by \(p\). Thus \(H_1(x)\equiv H(x) \pmod{p}\) follows and then, from \Go{en-eq-188-8}{(8)}, since \(A_{\nu-1}\not\equiv 0 \pmod{p}\), also \(G_1(x)\equiv G(x) \pmod{p}\). But the uniqueness \NFolio{FR3}{61}of \(G(x)\) and \(H(x)\) \(\mkern-8mu\mon{p}\) and the fact that the decomposition \Go{en-eq-187-5}{(5)} is uniquely determined imply the uniqueness of \(g^{(\nu)}(x)\) and \(\left(A_{\nu}+ph^{(\nu)}(x)\right)\) \(\mkern-8mu\mon{p^{\nu}}\).

In factoring polynomials we can confine ourselves to primary polynomials, or at any rate to such reduced polynomials as are congruent to primary polynomials with respect to the particular modulus at hand. Let \(f(x)\) be a primary polynomial admitting \(\mkern-8mu\mon{p^{\nu}}\) the following decomposition into \(\lambda\) factors:
\[\EqKey{en-eq-189-9}f(x)\equiv f_1(x)f_2(x)\cdots f_{\lambda}(x) \pmod{p^{\nu}}.\tag{9}\]
None of the factors on the right is \(\equiv 0 \pmod{p}\), for otherwise we should also have \(f(x)\equiv 0 \pmod{p}\), which would contradict the very notion of a primary polynomial. But the factors on the right of \Go{en-eq-189-9}{(9)} need by no means be reduced.

In accordance with \Sp{Schönemann}'s first theorem we now bring in the decompositions
\[\EqKey{en-eq-190-10}f_i(x)\equiv g_i(x)\left(A_i+ph_i(x)\right) \pmod{p^{\nu}},\quad i=1,\ 2,\ \cdots,\ \lambda\tag{10}\]
where \(g_i(x)\) is primary and \(A_i\not\equiv 0 \pmod{p}\). If we put
\[\EqKey{en-eq-190-11}\left\{\begin{gathered}g_1(x)g_2(x)\cdots g_{\lambda}(x)=G(x),\\ \left(A_1+ph_1(x)\right)\left(A_2+ph_2(x)\right)\cdots\left(A_{\lambda}+ph_{\lambda}(x)\right)=A+pH(x),\end{gathered}\right.\tag{11}\]
then \(G(x)\) too is primary and \(A\not\equiv 0 \pmod{p}\). From \Go{en-eq-189-9}{(9)} we get
\[\EqKey{en-eq-190-12}f(x)\equiv G(x)\left(A+pH(x)\right) \pmod{p^{\nu}}.\tag{12}\]

In particular \Go{en-eq-190-12}{(12)} implies \(f(x)\equiv AG(x) \pmod{p}\). Since \(f(x)\) and \(G(x)\) are primary polynomials, it follows from this congruence that the two polynomials have the same degree and that \(A\equiv 1 \pmod{p}\). If \(pH(x)\) contained terms in \(x\) that were \(\not\equiv 0 \pmod{p^{\nu}}\), terms in \(x\) would occur on the right of \Go{en-eq-190-12}{(12)} of higher degree than the polynomial on the left of this identical congruence. Accordingly \(pH(x)\) reduces \(\mkern-8mu\mon{p^{\nu}}\) to \(0\) and hence \(\left(A+pH(x)\right)\) to a constant, and in particular we have
\[\EqKey{en-eq-191-13}A+pH(x)\equiv 1 \pmod{p^{\nu}}\tag{13}\]
since \(f(x)\) and \(G(x)\) are primary. This gives us the following important theorem: \emph{If the primary polynomial \(f(x)\) admits any decomposition \Go{en-eq-189-9}{(9)} at all, it also admits a corresponding decomposition}
\[\EqKey{en-eq-191-14}f(x)\equiv g_1(x)g_2(x)\cdots g_{\lambda}(x) \pmod{p^{\nu}}\tag{14}\]
\emph{into factors \(g_i(x)\) all of which are primary.}

From \Go{en-eq-191-13}{(13)} and \Go{en-eq-190-11}{(11)} we have further
\[\EqKey{en-eq-192-15}\left(A_1+ph_1(x)\right)\left(A_2+ph_2(x)\right)\cdots\left(A_{\lambda}+ph_{\lambda}(x)\right)\equiv 1 \pmod{p^{\nu}}.\tag{15}\]
\Sp{Öystein Ore} calls factors of the kind on the left here ``\emph{unit divisors}'' and states the following theorem about such divisors: \emph{If a polynomial of the form \(\left(A+pH(x)\right)\) with \(A\not\equiv 0 \pmod{p}\) divides some primary polynomial \(f(x)\) \(\mkern-8mu\mon{p^{\nu}}\), there is a second polynomial \(\left(B+pK(x)\right)\) which on multiplication by \(\left(A+pH(x)\right)\) gives a product congruent \(\mkern-8mu\mon{p^{\nu}}\) to \(1\):}
\[\EqKey{en-eq-192-16}\left(A+pH(x)\right)\left(B+pK(x)\right)\equiv 1 \pmod{p^{\nu}}.\tag{16}\]
\NFolio{FR3}{62}For apply to the polynomial \(f(x)\) in question the argument beginning with \Go{en-eq-189-9}{(9)} for \(\lambda=2\), starting from the decomposition
\[f(x)\equiv\left(A+pH(x)\right)\cdot f'(x) \pmod{p^{\nu}}.\]
In accordance with \Go{en-eq-190-10}{(10)} let us have for \(f'(x)\)
\[f'(x)\equiv g'(x)\left(B+pK(x)\right) \pmod{p^{\nu}}\]
then \Go{en-eq-192-16}{(16)} follows from \Go{en-eq-192-15}{(15)}. Thus every polynomial \(\left(A+pH(x)\right)\) dividing a primary (or even just a reduced) polynomial is a unit divisor\Fn{There are such divisors for every modulus \(p^{\nu}\) with \(\nu>1\). One example is \((1+p^{\mu}x^m)\), where we take \(2\mu\geqq\nu\), for we have \((1+p^{\mu}x^m)(1-p^{\mu}x^m)\equiv 1 \pmod{p^{\nu}}\).}. Clearly the only reduced unit divisors are the integers not divisible by \(p\). The only primary unit divisor is the unit \(1\).

Continuing to confine ourselves to the factorization of primary polynomials in place of the somewhat more general reduced polynomials, we use the theorem expressed by \Go{en-eq-191-14}{(14)}. This theorem allows us to confine ourselves to decompositions into primary factors. We call a primary polynomial ``irreducible'' \(\mkern-8mu\mon{p^{\nu}}\) if apart from itself and \(1\) it has no primary divisor \(\mkern-8mu\mon{p^{\nu}}\). Otherwise it is said to be ``reducible.'' If we have decomposed a reducible polynomial \(f(x)\) into a product of two or more factors \(\mkern-8mu\mon{p^{\nu}}\) different from \(1\) and \(f(x)\) which, like \(f(x)\) itself, are primary, then the degrees of the factors are lower than the degree of \(f(x)\). From this we can easily deduce the following theorem: \emph{Every primary polynomial \(f(x)\) can be decomposed \(\mkern-8mu\mon{p^{\nu}}\) into the product of finitely many irreducible primary factors}\Fn{Incidentally, if \(\nu>1\), this decomposition of \(f(x)\) into irreducible factors is in general no longer uniquely determined.}.

\Head{\SecKey{1.2-s10}\HeadMark{1.2-h194}{§ 10. Relation between the Decompositions mod p\textasciicircum{}ν for Different ν}§ 10. Relation between the Decompositions \(\mkern-8mu\mon{p^{\nu}}\) for Different \(\nu\).}
Let us be given a primary polynomial \(f(x)\). We denote its discriminant by \(D(f)\) and assume that it is different from \(0\). Let \(p^{\delta}\) be the highest power of the prime \(p\) dividing \(D(f)\). Further let \(\varepsilon\) and \(\nu\) be two rational integers satisfying the condition
\[\EqKey{en-eq-195-1}\nu>\varepsilon>\delta.\tag{1}\]
We suppose that a decomposition
\[\EqKey{en-eq-195-2}f(x)\equiv f_1(x)f_2(x) \pmod{p^{\varepsilon}}\tag{2}\]
of \(f(x)\) into primary factors is given and that the resultant of the two polynomials \(f_1(x)\), \(f_2(x)\), which we will denote by \(R(f_1,\ f_2)\), has \(p^{\varrho}\) as the highest power of the prime \(p\) dividing it.

The expressions for the discriminant and resultant in terms of the roots of the equations (cf. \GoV{I}{en-f-FR1-108}{I, 108} and 113) give
\[D(f_1\cdot f_2)=D(f_1)D(f_2)\left(R(f_1,\ f_2)\right)^2.\tag{3}\]
Thus by \Go{en-eq-195-2}{(2)} we have the congruence
\[\EqKey{en-eq-196-4}D(f)\equiv D(f_1)D(f_2)\left(R(f_1,\ f_2)\right)^2 \pmod{p^{\varepsilon}}.\tag{4}\]
\NFolio{FR3}{63}By \Go{en-eq-195-1}{(1)}, even after we add to \(D(f)\) a multiple of \(p^{\varepsilon}\), the highest power of \(p\) dividing the result is still only \(p^{\delta}\), while the number on the right of \Go{en-eq-196-4}{(4)} is certainly divisible by \(p^{2\varrho}\). Thus we have the inequality
\[\EqKey{en-eq-196-5}\delta\geqq 2\varrho.\tag{5}\]
We now have the following theorem: \emph{If we assume a decomposition \Go{en-eq-195-2}{(2)}, then for every exponent \(\nu>\varepsilon\) there also exists a decomposition}
\[\EqKey{en-eq-196-6}f(x)\equiv f_1^{(\nu)}(x)f_2^{(\nu)}(x) \pmod{p^{\nu}}\tag{6}\]
\emph{of \(f(x)\) into primary factors satisfying the congruences}
\[\EqKey{en-eq-196-7}f_1^{(\nu)}(x)\equiv f_1(x),\quad f_2^{(\nu)}(x)\equiv f_2(x) \pmod{p^{\varepsilon-\varrho}}.\tag{7}\]

Following \Sp{Ore} we give the proof by mathematical induction. For \(\nu=\varepsilon\) the assertion is identical with the hypothesis. We assume that the theorem holds for the arbitrary exponent \(\nu-1\geqq\varepsilon\). Thus we have a decomposition
\[\EqKey{en-eq-197-8}f(x)\equiv f_1^{(\nu-1)}(x)f_2^{(\nu-1)}(x) \pmod{p^{\nu-1}}\tag{8}\]
with the congruences
\[\EqKey{en-eq-197-9}f_1^{(\nu-1)}(x)\equiv f_1(x),\quad f_2^{(\nu-1)}(x)\equiv f_2(x) \pmod{p^{\varepsilon-\varrho}}.\tag{9}\]
holding. We can then prove the theorem for the next exponent \(\nu\) as well, which completes the inductive argument.

First, from the congruences \Go{en-eq-197-9}{(9)} we infer for the resultants
\[\EqKey{en-eq-198-10}R(f_1^{(\nu-1)},\ f_2^{(\nu-1)})\equiv R(f_1,\ f_2) \pmod{p^{\varepsilon-\varrho}}.\tag{10}\]
Since by \Go{en-eq-195-1}{(1)} and \Go{en-eq-196-5}{(5)} we have the inequalities
\[\varepsilon-\varrho>\delta-\varrho\geqq\varrho\]
and \(p^{\varrho}\) is the highest power of \(p\) dividing \(R(f_1,\ f_2)\), it follows from \Go{en-eq-198-10}{(10)} that \(p^{\varrho}\) is also the highest power of the prime \(p\) dividing \(R(f_1^{(\nu-1)},\ f_2^{(\nu-1)})\). We now try to obtain the decomposition \Go{en-eq-196-6}{(6)} by means of two polynomials
\[\EqKey{en-eq-198-11}\left\{\begin{aligned}f_1^{(\nu)}(x)&=f_1^{(\nu-1)}(x)+p^{\nu-1-\varrho}g_1(x),\\ f_2^{(\nu)}(x)&=f_2^{(\nu-1)}(x)+p^{\nu-1-\varrho}g_2(x)\end{aligned}\right.\tag{11}\]
where the degrees of the additional polynomials \(g_1(x)\), \(g_2(x)\) still to be determined are to be less than those of \(f_1^{(\nu-1)}(x)\) and \(f_2^{(\nu-1)}(x)\), respectively. Since \(\nu-1\geqq\varepsilon\), we see from \Go{en-eq-197-9}{(9)} that the polynomials \(f_1^{(\nu)}(x)\) and \(f_2^{(\nu)}(x)\) defined in \Go{en-eq-198-11}{(11)} certainly satisfy the asserted congruences \Go{en-eq-196-7}{(7)}. But if we substitute the expressions \Go{en-eq-198-11}{(11)} for \(f_1^{(\nu)}(x)\), \(f_2^{(\nu)}(x)\) in \Go{en-eq-196-6}{(6)} and use the inequalities
\[\nu\geqq\varepsilon+1\geqq\delta+2\geqq 2\varrho+2,\quad 2\nu-2\varrho-2\geqq\nu\]
that follow from \Go{en-eq-195-1}{(1)} and \Go{en-eq-196-5}{(5)}, the condition still to be satisfied takes the form
\[\EqKey{en-eq-198-12}\begin{aligned}f(x)\equiv f_1^{(\nu-1)}(x)f_2^{(\nu-1)}(x)&+p^{\nu-1-\varrho}(g_1(x)f_2^{(\nu-1)}(x)\\ &+g_2(x)f_1^{(\nu-1)}(x)) \pmod{p^{\nu}}.\end{aligned}\tag{12}\]
Now \Go{en-eq-197-8}{(8)} gives
\[f(x)-f_1^{(\nu-1)}(x)f_2^{(\nu-1)}(x)=p^{\nu-1}F(x)\]
\NFolio{FR3}{64}where the degree of the polynomial \(F(x)\) is less than the common degree of \(f(x)\) and the product \(f_1^{(\nu-1)}(x)\cdot f_2^{(\nu-1)}(x)\). The congruence \Go{en-eq-198-12}{(12)} still to be satisfied thus takes the form
\[\EqKey{en-eq-198-13}g_1(x)f_2^{(\nu-1)}(x)+g_2(x)f_1^{(\nu-1)}(x)\equiv p^{\varrho}F(x) \pmod{p^{\varrho+1}}.\tag{13}\]
Here all the hypotheses of the lemma in \Go{en-1.2-s8}{§ 8} are satisfied, so there are two polynomials \(g_1(x)\) and \(g_2(x)\) satisfying condition \Go{en-eq-198-13}{(13)} whose degrees are less than those of \(f_1^{(\nu-1)}(x)\) and \(f_2^{(\nu-1)}(x)\), respectively. This proves the theorem stated.

We will now extend the theorem from decompositions into two factors to decompositions into any number of factors. We keep \(\delta\), \(\varepsilon\), and \(\nu\) in their former meanings and suppose that we are given a decomposition of \(f(x)\) into \(\lambda\) primary factors
\[\EqKey{en-eq-199-14}f(x)\equiv f_1(x)f_2(x)\cdots f_{\lambda}(x) \pmod{p^{\varepsilon}}.\tag{14}\]
Let \(p^{\delta_i}\) be the highest power of the prime \(p\) dividing the discriminant \(D(f_i)\), and \(p^{\varrho_{ik}}\) the highest power dividing the resultant \(R(f_i, f_k)\). For the discriminant of the product on the right of \Go{en-eq-199-14}{(14)} we have the rule
\[\EqKey{en-eq-199-15}D(f_1f_2\cdots f_{\lambda})=\prod_{i}D(f_i)\cdot\prod_{i<k}\left(R(f_i, f_k)\right)^{2},\quad i, k=1, 2, \ldots, \lambda.\tag{15}\]
Since \(\varepsilon>\delta\), it follows from \Go{en-eq-199-14}{(14)} that \(p^{\delta}\) is also the highest power of \(p\) dividing \(D(f_1f_2\cdots f_{\lambda})\). Thus by \Go{en-eq-199-15}{(15)} we have the equation
\[\EqKey{en-eq-199-16}\delta=\sum_{i}\delta_i+2\sum_{i<k}\varrho_{ik},\quad i, k=1, 2, \ldots, \lambda.\tag{16}\]
For short put
\[\EqKey{en-eq-199-17}\sum_{i<k}\varrho_{ik}=\varrho\tag{17}\]
so that \Go{en-eq-199-16}{(16)} is replaced by the shorter equation
\[\EqKey{en-eq-199-18}\delta=\sum_{i=1}^{\lambda}\delta_i+2\varrho.\tag{18}\]
The generalization of the last theorem that we are to prove then reads as follows: \emph{If the decomposition} \Go{en-eq-199-14}{(14)} \emph{of \(f(x)\) holds, then for every exponent \(\nu\) there is also a corresponding decomposition into primary factors}
\[\EqKey{en-eq-199-19}f(x)\equiv f_1^{(\nu)}(x)f_2^{(\nu)}(x)\cdots f_{\lambda}^{(\nu)}(x) \pmod{p^{\nu}}\tag{19}\]
\emph{where we have the congruences}
\[\EqKey{en-eq-199-20}f_i^{(\nu)}(x)\equiv f_i(x) \pmod{p^{\varepsilon-\varrho}},\quad i=1, 2, \ldots, \lambda.\tag{20}\]

The proof is again by mathematical induction. The theorem is true for \(\lambda=2\). Suppose it holds also for \((\lambda-1)\) factors. For short put
\[f_2(x)f_3(x)\cdots f_{\lambda}(x)=\overline{f}_2(x)\tag{21}\]
so that by \Go{en-eq-199-14}{(14)}
\[f(x)\equiv f_1(x)\cdot\overline{f}_2(x) \pmod{p^{\varepsilon}}.\tag{22}\]
\NFolio{FR3}{65}By the theorem already proved we have a decomposition
\[\EqKey{en-eq-200-23}f(x)\equiv f_1^{(\nu)}(x)\cdot\overline{f}_2^{(\nu)}(x) \pmod{p^{\nu}}\tag{23}\]
where we have the two congruences
\[\EqKey{en-eq-200-24}f_1^{(\nu)}(x)\equiv f_1(x),\quad \overline{f}_2^{(\nu)}(x)\equiv\overline{f}_2(x) \pmod{p^{\varepsilon-\varrho_{12}-\varrho_{13}-\cdots-\varrho_{1\lambda}}},\tag{24}\]
since the highest power of \(p\) dividing the resultant \(R(f_1, f_2f_3\cdots f_{\lambda})\) has exponent \(\varrho_{12}+\varrho_{13}+\cdots+\varrho_{1\lambda}\). For short we put
\[\EqKey{en-eq-200-25}\varepsilon-\varrho_{12}-\varrho_{13}-\cdots-\varrho_{1\lambda}=\overline{\varepsilon}\tag{25}\]
so that the last congruence \Go{en-eq-200-24}{(24)} reads in full
\[\EqKey{en-eq-200-26}\overline{f}_2^{(\nu)}(x)\equiv f_2(x)f_3(x)\cdots f_{\lambda}(x) \pmod{p^{\overline{\varepsilon}}}.\tag{26}\]
The exponent \(\overline{\delta}\) of the highest power of \(p\) dividing \(D(f_2f_3\cdots f_{\lambda})\) is
\[\overline{\delta}=\sum_{i}\delta_i+2\sum_{i<k}\varrho_{ik},\quad i, k=2, 3, \ldots, \lambda\tag{27}\]
so that by \Go{en-eq-199-16}{(16)} we have
\[\overline{\varepsilon}>\delta-\varrho_{12}-\varrho_{13}-\cdots-\varrho_{1\lambda}\geqq\delta_1+\overline{\delta}\geqq\overline{\delta}.\tag{28}\]
Therefore \(p^{\overline{\delta}}\) is also the highest power of \(p\) dividing \(D\left(\overline{f}_2^{(\nu)}(x)\right)\). Since we assume our theorem true for \((\lambda-1)\) factors, it follows from \Go{en-eq-200-26}{(26)}, in view of \(\overline{\varepsilon}>\overline{\delta}\), that we have a decomposition
\[\EqKey{en-eq-200-29}\overline{f}_2^{(\nu)}(x)\equiv f_2^{(\nu)}(x)f_3^{(\nu)}(x)\cdots f_{\lambda}^{(\nu)}(x) \pmod{p^{\nu}}\tag{29}\]
where the individual factors on the right satisfy the congruences
\[\EqKey{en-eq-200-30}f_i^{(\nu)}(x)\equiv f_i(x) \pmod{p^{\overline{\varepsilon}-\overline{\varrho}}},\quad i=2, 3, \ldots, \lambda\tag{30}\]
with \(\overline{\varrho}\) standing for the following integer
\[\EqKey{en-eq-200-31}\overline{\varrho}=\sum_{i<k}\varrho_{ik},\quad i, k=2, 3, \ldots, \lambda.\tag{31}\]
Now from \Go{en-eq-199-17}{(17)}, \Go{en-eq-200-25}{(25)}, and \Go{en-eq-200-31}{(31)} we get
\[\overline{\varepsilon}-\overline{\varrho}=\varepsilon-\varrho,\quad \overline{\varepsilon}=\varepsilon-\varrho_{12}-\varrho_{13}-\cdots-\varrho_{1\lambda}\geqq\varepsilon-\varrho.\]
Thus \Go{en-eq-200-24}{(24)} and \Go{en-eq-200-30}{(30)} give congruences \Go{en-eq-199-20}{(20)}, while congruence \Go{en-eq-199-19}{(19)} follows at once from \Go{en-eq-200-23}{(23)} and \Go{en-eq-200-29}{(29)}. This completes the proof of the theorem for decompositions into any number of primary factors as well.

\Head{\SecKey{1.2-s11}\HeadMark{1.2-h201}{§ 11. Schönemann’s Second Theorem}§ 11. Schönemann's Second Theorem\Fn{Cf. § 59 of the paper by \Sp{Schönemann} cited on p. 59.}.}
At the place just cited \Sp{Schönemann} stated and proved the following theorem: \emph{If the primary polynomial \(f(x)\) admits a decomposition}
\[\EqKey{en-eq-202-1}f(x)\equiv f_1(x)f_2(x) \pmod{p}\tag{1}\]
\NFolio{FR3}{66}\emph{into two primary factors \(f_1(x)\) and \(f_2(x)\) which are} \(\mkern-8mu\mon{p}\) \emph{coprime, then for every power \(p^{\nu}\) we have a decomposition into primary factors}
\[\EqKey{en-eq-202-2}f(x)\equiv f_1^{(\nu)}(x)f_2^{(\nu)}(x) \pmod{p^{\nu}}\tag{2}\]
\emph{with the congruences}
\[\EqKey{en-eq-202-3}f_1^{(\nu)}(x)\equiv f_1(x),\quad f_2^{(\nu)}(x)\equiv f_2(x) \pmod{p}.\tag{3}\]

We will prove the theorem by \Sp{Ore}'s methods, which rest on the use of mathematical induction. We take \(\nu\geqq 2\) and assume that the theorem holds for the exponent \((\nu-1)\), as it does in fact for \(\nu=2\). Thus from \Go{en-eq-202-1}{(1)} we have a decomposition into primary factors
\[\EqKey{en-eq-203-4}f(x)\equiv f_1^{(\nu-1)}(x)f_2^{(\nu-1)}(x) \pmod{p^{\nu-1}}\tag{4}\]
with the congruences
\[\EqKey{en-eq-203-5}f_1^{(\nu-1)}(x)\equiv f_1(x),\quad f_2^{(\nu-1)}(x)\equiv f_2(x) \pmod{p}.\tag{5}\]
To satisfy congruence \Go{en-eq-202-2}{(2)} we write
\[\EqKey{en-eq-203-6}\left\{\begin{aligned} f_1^{(\nu)}(x)&=f_1^{(\nu-1)}(x)+p^{\nu-1}g_1(x),\\ f_2^{(\nu)}(x)&=f_2^{(\nu-1)}(x)+p^{\nu-1}g_2(x), \end{aligned}\right.\tag{6}\]
where the degrees of the additional polynomials \(g_1(x)\), \(g_2(x)\) must be less than those of \(f_1^{(\nu-1)}(x)\) and \(f_2^{(\nu-1)}(x)\), respectively. Since \(\nu\geqq 2\), the following congruence is necessary and sufficient for \Go{en-eq-202-2}{(2)} to hold:
\[\EqKey{en-eq-203-7}\left\{\begin{aligned} f(x)\equiv{}&f_1^{(\nu-1)}(x)f_2^{(\nu-1)}(x)+p^{\nu-1}\bigl(g_1(x)f_2^{(\nu-1)}(x)\\ &+g_2(x)f_1^{(\nu-1)}(x)\bigr) \pmod{p^{\nu}}. \end{aligned}\right.\tag{7}\]
In keeping with \Go{en-eq-203-4}{(4)} we put
\[f(x)-f_1^{(\nu-1)}(x)f_2^{(\nu-1)}(x)=p^{\nu-1}F(x)\]
where the degree of the polynomial \(F(x)\) is less than the sum of the degrees of \(f_1^{(\nu-1)}(x)\) and \(f_2^{(\nu-1)}(x)\). Congruence \Go{en-eq-203-7}{(7)} is then equivalent to the following congruence
\[g_1(x)f_2^{(\nu-1)}(x)+g_2(x)f_1^{(\nu-1)}(x)\equiv F(x) \pmod{p}\]
and hence by \Go{en-eq-203-5}{(5)} also to the congruence
\[\EqKey{en-eq-203-8}g_1(x)f_2(x)+g_2(x)f_1(x)\equiv F(x) \pmod{p}.\tag{8}\]
Since \(f_1(x)\) and \(f_2(x)\mon{p}\) are coprime, we can give two polynomials \(g_1(x)\) and \(g_2(x)\) satisfying congruence \Go{en-eq-203-8}{(8)} (cf. \Go{en-f-FR3-39}{p. 39}). Together with these we also have
\[g_1'(x)=g_1(x)-h(x)f_1(x),\quad g_2'(x)=g_2(x)+h(x)f_2(x)\]
as solutions of congruence \Go{en-eq-203-8}{(8)}. We can here choose the polynomial \(h(x)\) so that the degree of \(g_1'(x)\) becomes less than that of \(f_1(x)\). Then by \Go{en-eq-203-8}{(8)} the degree of \(g_2'(x)\) is less than that of \(f_2(x)\). Thus we may imagine \(g_1(x)\) and \(g_2(x)\) chosen from the start so that their degrees \NFolio{FR3}{67}are less than those of \(f_1(x)\) and \(f_2(x)\), respectively. Congruences \Go{en-eq-202-3}{(3)} follow immediately from \Go{en-eq-203-5}{(5)} and \Go{en-eq-203-6}{(6)}\Fn{If \(\overline{g}_1(x)\) and \(\overline{g}_2(x)\) too satisfy the conditions of our theorem, it follows from congruence \Go{en-eq-203-8}{(8)} and the corresponding congruence for the polynomials \(\overline{g}_1(x)\) and \(\overline{g}_2(x)\) that
\[\left(g_1(x)-\overline{g}_1(x)\right)f_2(x)\equiv\left(\overline{g}_2(x)-g_2(x)\right)f_1(x) \pmod{p}.\]
Since \(f_1(x)\) and \(f_2(x)\) are coprime \(\mkern-8mu\mon{p}\), \(\left(g_1(x)-\overline{g}_1(x)\right)\mon{p}\) has the divisor \(f_1(x)\) and is therefore \(\equiv 0 \pmod{p}\), since the degree of this difference is less than that of \(f_1(x)\). It follows that \(\overline{g}_1(x)\equiv g_1(x)\), \(\overline{g}_2(x)\equiv g_2(x) \pmod{p}\), from which we can conclude that the representation \Go{en-eq-202-2}{(2)} of \(f(x)\) is possible in one and only one way. \Sp{Schönemann} particularly stresses this fact.}.

Though \Sp{Schönemann}'s discussion refers only to decompositions into two factors, we will nevertheless call the generalization of the preceding theorem to the case of any number of factors ``\Sp{Schönemann}'s second theorem.'' \emph{If the primary polynomial \(f(x)\) admits a decomposition}
\[f(x)\equiv f_1(x)f_2(x)\cdots f_{\lambda}(x) \pmod{p}\tag{9}\]
\emph{into primary factors any two of which are coprime} \(\mkern-8mu\mon{p}\), \emph{then for every power \(p^{\nu}\) we have a decomposition}
\[\EqKey{en-eq-204-10}f(x)\equiv f_1^{(\nu)}(x)f_2^{(\nu)}(x)\cdots f_{\lambda}^{(\nu)}(x) \pmod{p^{\nu}}\tag{10}\]
\emph{with the congruences}
\[\EqKey{en-eq-204-11}f_i^{(\nu)}(x)\equiv f_i(x) \pmod{p},\quad i=1, 2, \ldots, \lambda.\tag{11}\]

Again the proof is easy by mathematical induction. We have proved the theorem for \(\lambda=2\). Suppose it holds also for \((\lambda-1)\) factors. We have then to show that it holds for \(\lambda\) factors as well. Put
\[f_2(x)f_3(x)\cdots f_{\lambda}(x)=\overline{f}_2(x)\tag{12}\]
so that we have the decomposition
\[f(x)\equiv f_1(x)\overline{f}_2(x) \pmod{p}\tag{13}\]
where the two factors on the right are coprime \(\mkern-8mu\mon{p}\). By the theorem already proved we have a decomposition
\[\EqKey{en-eq-205-14}f(x)\equiv f_1^{(\nu)}(x)\overline{f}_2^{(\nu)}(x) \pmod{p^{\nu}}\tag{14}\]
with the congruences
\[f_1^{(\nu)}(x)\equiv f_1(x),\quad \overline{f}_2^{(\nu)}(x)\equiv\overline{f}_2(x)\equiv f_2(x)f_3(x)\cdots f_{\lambda}(x) \pmod{p}.\tag{15}\]
From the last congruence our hypothesis gives a decomposition
\[\EqKey{en-eq-205-16}\overline{f}_2^{(\nu)}(x)\equiv f_2^{(\nu)}(x)f_3^{(\nu)}(x)\cdots f_{\lambda}^{(\nu)}(x) \pmod{p^{\nu}}\tag{16}\]
where we have the congruences
\[f_i^{(\nu)}(x)\equiv f_i(x) \pmod{p},\quad i=2, 3, \ldots, \lambda.\]
From \Go{en-eq-205-14}{(14)} and \Go{en-eq-205-16}{(16)} we get the assertion \Go{en-eq-204-10}{(10)}. We have also secured congruences \Go{en-eq-204-11}{(11)}, so that the theorem does indeed hold for \(\lambda\) factors as well and hence in general.

\NFolio{FR3}{68}\Head{\SecKey{1.2-s12}\HeadMark{1.2-h206}{§ 12. Consequences of the Decomposition Theorems mod p\textasciicircum{}ν}§ 12. Consequences of the Decomposition Theorems \(\mkern-8mu\mon{p^{\nu}}\).}
It follows easily from \Sp{Schönemann}'s second theorem \emph{that a polynomial \(f(x)\) irreducible} \(\mkern-8mu\mon{p^{\nu}}\) \emph{must be congruent} \(\mkern-8mu\mon{p}\) \emph{to a prime function or a power of a prime function.} For if \(f(x)\mon{p}\) has two distinct prime functions \(f_1(x)\) and \(f_2(x)\) as divisors, which are thus both of degree greater than zero, then \(f(x)\mon{p^{\nu}}\) has the corresponding divisors \(f_1^{(\nu)}(x)\) and \(f_2^{(\nu)}(x)\), which by the congruences \Go{en-eq-202-3}{(3)} on \Go{en-f-FR3-66}{p. 66} are likewise of degree other than zero. Thus \(f(x)\mon{p^{\nu}}\) would fail to be irreducible.

Now suppose we are given a decomposition of the primary polynomials \(f(x)\mon{p^{\delta+1}}\) into irreducible primary factors,
\[\EqKey{en-eq-208-1}f(x)\equiv f_1(x)f_2(x)\cdots f_{\lambda}(x) \pmod{p^{\delta+1}}\tag{1}\]
where \(\delta\) has its earlier meaning (cf. \Go{en-f-FR3-62}{p. 62}). \emph{These factors are then all distinct.} For if at least two factors were equal, the discriminant \(D(f_1f_2\cdots f_{\lambda})\) would vanish, and so, by \Go{en-eq-208-1}{(1)}, \(D(f)\) would be divisible at least by \(p^{\delta+1}\), whereas \(p^{\delta}\) is the highest power of \(p\) dividing \(D(f)\).

Now for every integer \(\nu>\delta+1\) there corresponds to the decomposition \Go{en-eq-208-1}{(1)} a decomposition
\[f(x)\equiv f_1^{(\nu)}(x)f_2^{(\nu)}(x)\cdots f_{\lambda}^{(\nu)}(x) \pmod{p^{\nu}}\tag{2}\]
with the congruences
\[\EqKey{en-eq-209-3}f_i^{(\nu)}(x)\equiv f_i(x) \pmod{p^{\delta-\varrho+1}},\quad i=1, 2, \ldots, \lambda\tag{3}\]
where \(\varrho\) denotes the number \Go{en-eq-199-17}{(17)} on \Go{en-f-FR3-64}{p. 64} calculated for the decomposition \Go{en-eq-208-1}{(1)}. We can show \emph{that the polynomials \(f_i^{(\nu)}(x)\) are irreducible also} \(\mkern-8mu\mon{p^{\nu}}\)\emph{.} For by \Go{en-eq-199-16}{(16)} and \Go{en-eq-199-17}{(17)} on \Go{en-f-FR3-64}{p. 64} we have for every index \(i\)
\[\delta_i\leqq\delta-\varrho\]
so that by \Go{en-eq-209-3}{(3)} we also have the congruence
\[f_i^{(\nu)}(x)\equiv f_i(x) \pmod{p^{\delta_i+1}}.\tag{4}\]
Now by the very meaning of \(\delta_i\), \(f_i(x)\) must be irreducible \(\mkern-8mu\mon{p^{\delta_i+1}}\). For if \(f_i(x)\mon{p^{\delta_i+1}}\) were congruent to the product of at least two polynomials, then by the theorem on \Go{en-f-FR3-64}{p. 64}, since \(\delta\geqq\delta_i\), the polynomial \(f_i(x)\mon{p^{\delta+1}}\) would likewise be congruent to the product of at least two polynomials, whereas we assumed that \(f_i(x)\mon{p^{\delta+1}}\) was to be irreducible. But if \(f_i(x)\) is irreducible, and hence \(f_i^{(\nu)}(x)\mon{p^{\delta_i+1}}\) is too, then, since \(\nu>\delta_i+1\), \(f_i^{(\nu)}(x)\) is irreducible also \(\mkern-8mu\mon{p^{\nu}}\), as asserted.

We therefore record the following result: \emph{Suppose that the primary polynomial \(f(x)\), in whose discriminant \(D(f)\) the prime \(p\) occurs to the highest power \(p^{\delta}\), has been decomposed} \(\mkern-8mu\mon{p^{\delta+1}}\) \emph{into the irreducible factors (necessarily all distinct)}
\[\EqKey{en-eq-210-5}f(x)\equiv f_1(x)f_2(x)\cdots f_{\lambda}(x) \pmod{p^{\delta+1}}\tag{5}\]
\NFolio{FR3}{69}\emph{Then for every \(\nu>\delta+1\) there is a corresponding decomposition}
\[\EqKey{en-eq-210-6}f(x)\equiv f_1^{(\nu)}(x)f_2^{(\nu)}(x)\cdots f_{\lambda}^{(\nu)}(x) \pmod{p^{\nu}}\tag{6}\]
\emph{where we have the congruences}
\[\EqKey{en-eq-210-7}f_i^{(\nu)}(x)\equiv f_i(x) \pmod{p^{\delta-\varrho+1}},\quad i=1, 2, \ldots, \lambda\tag{7}\]
\emph{and the \(f_i^{(\nu)}(x)\) are likewise irreducible} \(\mkern-8mu\mon{p^{\nu}}\)\emph{, while \(\varrho\) is the number defined in} \Go{en-eq-199-17}{(17)} \emph{on \Go{en-f-FR3-64}{p. 64}.}

Since \(\delta_i\leqq\delta-\varrho\), it follows from \Go{en-eq-210-7}{(7)} that in \(D(f_i^{(\nu)})\) too the highest power of the prime \(p\) occurring as a factor is \(p^{\delta_i}\). Further, since \Go{en-eq-199-16}{(16)} and \Go{en-eq-199-17}{(17)} on \Go{en-f-FR3-64}{p. 64} give the inequality \(\varrho_{ik}\leqq\delta-\varrho\), we have
\[f_i^{(\nu)}(x)\equiv f_i(x),\quad f_k^{(\nu)}(x)\equiv f_k(x) \pmod{p^{\varrho_{ik}+1}}.\]
Hence \(p^{\varrho_{ik}}\) is also the highest power of the prime \(p\) dividing the resultant \(R(f_i^{(\nu)}, f_k^{(\nu)})\). \emph{Accordingly the numbers \(\delta_i\) and \(\varrho_{ik}\), first defined for the decomposition} \Go{en-eq-210-5}{(5)}, \emph{retain their values unchanged for all the decompositions} \Go{en-eq-210-6}{(6)} \emph{of the polynomial \(f(x)\) corresponding to the exponents \(\nu>\delta+1\).}

\Head{\SecKey{1.2-s13}\HeadMark{1.2-h212}{§ 13. Formulation of Lemmas}§ 13. Formulation of Lemmas.}
Equating to zero the ``polynomial''
\[\EqKey{en-eq-213-1}f(x)=x^{n}+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n\tag{1}\]
which is irreducible over the rational field gives an equation of degree \(n\), of which the algebraic integer \(\theta\) is to be one of the roots. The rational functions of \(\theta\) with rational coefficients form a field of degree \(n\), which we denote by \(\mathfrak{K}\) and for which we suppose a basis \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_n\) given. Equations \Go{en-eq-167-2}{(2)} on \Go{en-f-FR3-52}{p. 52} express the powers of the number \(\theta\) in terms of the basis. The numerical value of the determinant \(J=|c_{ik}|\) of the integer coefficients \(c\) that occur here is called the index of \(\theta\). By \Go{en-eq-167-3}{(3)} on \Go{en-f-FR3-52}{p. 52} the discriminant \(D(f)\) of the polynomial \Go{en-eq-213-1}{(1)} and the fundamental number \(\mathbf{D}\) of \(\mathfrak{K}\) are connected by the equation
\[\EqKey{en-eq-213-2}D(f)=J^{2}\cdot\mathbf{D}.\tag{2}\]
The basis elements \(\beta\) in turn can be expressed in powers of the integer \(\theta\) by \(n\) equations
\[J\beta_k=e_{k0}+e_{k1}\theta+e_{k2}\theta^{2}+\cdots+e_{k,n-1}\theta^{n-1},\quad k=1, 2, \ldots, n\tag{3}\]
with rational integer coefficients. The algebraic integers of \(\mathfrak{K}\) that can be written in the form \(F(\theta)\) by means of any ``polynomials'' \(F(x)\) form a ``number ring'' \(\mathfrak{O}\) contained in this field (cf. \Go{en-f-FR3-53}{p. 53}).

Let \(p^{\iota}\) be the highest power of the prime \(p\) dividing the index \(J\). If, then, we put
\[\EqKey{en-eq-214-4}J=p^{\iota}\cdot j\tag{4}\]
the integer \(j\) is not divisible by \(p\). Choose any rational integer \(\nu>\iota\). Since
\[p^{\iota}\beta_k\equiv j^{-1}(p^{\iota}j\beta_k)\equiv j^{-1}(J\beta_k) \pmod{p^{\nu}}\tag{5}\]
\NFolio{FR3}{70}holds, there is a number in the ring \(\mathfrak{O}\) congruent to \(p^{\iota}\beta_k\mon{p^{\nu}}\). Further, since \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_n\) form a basis of \(\mathfrak{K}\), we have the following result: \emph{If \(\alpha\) is any integer of \(\mathfrak{K}\), there is a number in the number ring \(\mathfrak{O}\) congruent to the product \(p^{\iota}\alpha\)} \(\mkern-8mu\mon{p^{\nu}}\)\emph{, where \(p^{\iota}\) is the highest power of \(p\) dividing the index \(J\) and the exponent must satisfy \(\nu>\iota\) but is otherwise arbitrary}\Fn{For \(\nu\leqq\iota\) this theorem is self-evident.}.

Any element \(\omega\) of the ring can be written in the form
\[\EqKey{en-eq-215-6}\omega=F(\theta)=b_0+b_1\theta+b_2\theta^{2}+\cdots+b_{n-1}\theta^{n-1}\tag{6}\]
where \(F(x)\) is a polynomial\Fn{In the sense used so far, that is, a polynomial with rational integer coefficients.} of degree \((n-1)\). We wish to find a condition for the element \(F(\theta)\) of the ring to be divisible by \(p^{\nu}\) in the field \(\mathfrak{K}\). In \Go{en-eq-215-6}{(6)} substitute for the powers of \(\theta\) their expressions \Go{en-eq-167-2}{(2)} on \Go{en-f-FR3-52}{p. 52} in terms of the basis. If \(F(\theta)\equiv 0 \pmod{p^{\nu}}\), the \(n\) congruences
\[\left.\begin{array}{l} b_0c_{11}+b_1c_{21}+\cdots+b_{n-1}c_{n1}\equiv 0\\ \hdotsfor{1}\\ b_0c_{1n}+b_1c_{2n}+\cdots+b_{n-1}c_{nn}\equiv 0 \end{array}\right\} \pmod{p^{\nu}}.\]
must hold. Since \(J\) is the determinant of this system, it follows that
\[J\cdot b_k\equiv 0 \pmod{p^{\nu}},\quad k=0, 1, 2, \ldots, n-1\]
and hence by \Go{en-eq-214-4}{(4)} that
\[\EqKey{en-eq-215-7}b_k\equiv 0 \pmod{p^{\nu-\iota}},\quad k=0, 1, 2, \ldots, n-1.\tag{7}\]
We therefore record the theorem: \emph{The element \(F(\theta)\) of the ring can be divisible by \(p^{\nu}\) in \(\mathfrak{K}\) only if the congruences} \Go{en-eq-215-7}{(7)} \emph{hold and hence the polynomial \(F(x)\) satisfies the condition}
\[\EqKey{en-eq-215-8}F(x)\equiv 0 \pmod{p^{\nu-\iota}}\tag{8}\]
\emph{.} It follows further that \emph{two elements \(F_1(\theta)\) and \(F_2(\theta)\) of the ring can satisfy the congruence}
\[F_1(\theta)\equiv F_2(\theta) \pmod{p^{\nu}}\tag{9}\]
\emph{only if the polynomials \(F_1(x)\) and \(F_2(x)\) satisfy the condition}
\[F_1(x)\equiv F_2(x) \pmod{p^{\nu-\iota}}.\tag{10}\]

\Head{\SecKey{1.2-s14}\HeadMark{1.2-h216}{§ 14. Irreducible Divisors of f(x) and Ideal Divisors of p}§ 14. Irreducible Divisors of \(f(x)\) and Ideal Divisors of \(p\).}
Now decompose the polynomial \(f(x)\) given in \Go{en-eq-213-1}{(1)} of \Go{en-1.2-s13}{§ 13} \(\mkern-8mu\mon{p^{\nu}}\) into irreducible primary factors
\[\EqKey{en-eq-217-1}f(x)\equiv f_1(x)f_2(x)\cdots f_{\lambda}(x) \pmod{p^{\nu}}\tag{1}\]
choosing the exponent arbitrarily subject to \(\nu>\delta\), where \(p^{\delta}\) is the highest power of \(p\) dividing the discriminant \(D(f)\). Let the factors on the right in \Go{en-eq-217-1}{(1)} have degrees \(n_1\), \(n_2\), \(\ldots\), \(n_{\lambda}\), so that
\[\EqKey{en-eq-217-2}n_1+n_2+\cdots+n_{\lambda}=n\tag{2}\]
holds. The factors \(f_k(x)\) are all distinct, their discriminants \(D(f_k)\) do not vanish, and for no two of them does the resultant \(R(f_k, f_l)\) vanish. Otherwise by \Go{en-eq-199-15}{(15)} on \Go{en-f-FR3-64}{p. 64} and \NFolio{FR3}{71}congruence \Go{en-eq-217-1}{(1)}, since \(\nu>\delta\), the discriminant \(D(f)\) would be divisible by a higher power of the prime \(p\) than \(p^{\delta}\). Let the highest power of \(p\) dividing \(D(f_k)\) be \(p^{\delta_k}\), and likewise let \(p^{\varrho_{kl}}\) be the highest power of \(p\) dividing \(R(f_k, f_l)\). Then by \Go{en-eq-199-16}{(16)} on \Go{en-f-FR3-64}{p. 64} we have the equation
\[\delta=\sum_{k}\delta_k+2\sum_{k<l}\varrho_{kl},\quad k, l=1, 2, \ldots, \lambda.\tag{3}\]
Since \(R(f_k, f_l)\) does not vanish, the lemma in \Go{en-1.2-s8}{§ 8} (\Go{en-f-FR3-59}{p. 59}) enables us to give two polynomials \(g_{kl}(x)\) and \(h_{kl}(x)\) of degrees \(<n_l\) and \(<n_k\) respectively satisfying the congruence
\[\EqKey{en-eq-217-4}g_{kl}(x)f_k(x)+h_{kl}(x)f_l(x)\equiv p^{\varrho_{kl}} \pmod{p^{\nu}}\tag{4}\]
We need only take the polynomial denoted by \(F(x)\) on \Go{en-f-FR3-58}{p. 58} equal to 1.

By \Go{en-eq-217-1}{(1)} we have the congruence
\[\EqKey{en-eq-218-5}f_1(\theta)f_2(\theta)\cdots f_{\lambda}(\theta)\equiv 0 \pmod{p^{\nu}}.\tag{5}\]
We see from this that the elements \(f_k(\theta)\) of the ring have prime ideal divisors in common with \(p\). Let \(\mathfrak{p}\) be any one of the prime ideals dividing \(p\), and let \(\mathfrak{p}^{\gamma_k}\) be the highest power of this prime ideal \(\mathfrak{p}\) dividing the element \(f_k(\theta)\) of the ring. Let us call the exponent \(\gamma_k\) the ``characteristic number'' of the prime ideal \(\mathfrak{p}\) with respect to the element \(f_k(\theta)\) of the ring. Suppose that none of the characteristic numbers \(\gamma_1\), \(\gamma_2\), \(\ldots\), \(\gamma_{\lambda}\) of the prime ideal \(\mathfrak{p}\) exceeds \(\gamma_m\). From \Go{en-eq-217-4}{(4)} it follows that
\[\EqKey{en-eq-218-6}g_{kl}(\theta)f_k(\theta)+h_{kl}(\theta)f_l(\theta)\equiv p^{\varrho_{kl}} \pmod{p^{\nu}}.\tag{6}\]
Let \(\mathfrak{p}^{e}\) be the highest power of \(\mathfrak{p}\) dividing \(p\). Then \(\mathfrak{p}^{e\varrho_{kl}}\) and \(\mathfrak{p}^{e\nu}\) are the highest powers of the prime ideal \(\mathfrak{p}\) dividing \(p^{\varrho_{kl}}\) and \(p^{\nu}\) respectively. Since now \(e\varrho_{kl}<e\nu\), the highest power of \(\mathfrak{p}\) contained in the element of the ring on the left in \Go{en-eq-218-6}{(6)} is \(\mathfrak{p}^{e\varrho_{kl}}\). Thus \(\mathfrak{p}\) cannot divide both ring elements \(f_k(\theta)\) and \(f_l(\theta)\) to a power higher than the \((e\varrho_{kl})^{\text{ter}}\)th power. Here \(k\) and \(l\) are any two distinct indices among the \(\lambda\) indices. If in particular we take \(l=m\), with the greatest characteristic number \(\gamma_m\), we find
\[\EqKey{en-eq-218-7}\gamma_k\leqq e\varrho_{km},\quad k\neq m\tag{7}\]
since otherwise \(\gamma_k\) and \(\gamma_m\geqq\gamma_k\) would both exceed \(e\varrho_{km}\). From \Go{en-eq-218-5}{(5)} we have for the sum of the \(\lambda\) characteristic numbers of the prime ideal divisor \(\mathfrak{p}\) of \(p\)
\[\gamma_1+\gamma_2+\cdots+\gamma_{\lambda}\geqq e\nu.\]
By \Go{en-eq-218-7}{(7)} we find further
\[\begin{aligned} &\gamma_m+e(\varrho_{1m}+\varrho_{2m}+\cdots+\varrho_{m-1,m}+\varrho_{m,m+1}+\cdots+\varrho_{m,\lambda})\geqq e\nu,\\ &\gamma_m\geqq e(\nu-\varrho_{1m}-\cdots-\varrho_{m-1,m}-\varrho_{m,m+1}-\cdots-\varrho_{m,\lambda}). \end{aligned}\]
Using the number \(\varrho\) introduced in \Go{en-eq-199-17}{(17)} on \Go{en-f-FR3-64}{p. 64}, we find \emph{the following lower bound for the greatest characteristic number \(\gamma_m\) of the prime ideal \(\mathfrak{p}\)}
\[\EqKey{en-eq-218-8}\gamma_m\geqq e(\nu-\varrho).\tag{8}\]
Now the equation \Go{en-eq-199-18}{(18)} on \Go{en-f-FR3-64}{p. 64} for \(\delta\) and the condition \(\nu>\delta\) give
\[\nu-\varrho>\delta-\varrho=\sum_{k}\delta_k+\varrho\geqq\varrho_{km}\]
\[\EqKey{en-eq-218-9}\gamma_m\geqq e(\nu-\varrho)>e\varrho_{km}\tag{9}\]
\NFolio{FR3}{72}so that \(\gamma_m\) lies above every bound \Go{en-eq-218-7}{(7)}. We have thus established the following fact: \emph{Among the characteristic numbers \(\gamma_1\), \(\gamma_2\), \(\ldots\), \(\gamma_{\lambda}\) of any one prime ideal \(\mathfrak{p}\) dividing \(p\) there is a unique greatest one \(\gamma_m\), for which we have the lower bound} \Go{en-eq-218-8}{(8)}, \emph{while for the \((\lambda-1)\) remaining characteristic numbers \(\gamma\) we found in} \Go{en-eq-218-7}{(7)} \emph{upper bounds independent of \(\nu\)}\Fn{Recall that by the last theorem of \Go{en-1.2-s12}{§ 12} (\Go{en-f-FR3-69}{p. 69}) the numbers \(\varrho_{kl}\) retain their values unchanged for all exponents \(\nu>\delta\).}. \emph{We have thus assigned the prime ideal divisor \(\mathfrak{p}\) of \(p\) uniquely to the particular irreducible divisor \(f_m(x)\) in the decomposition} \Go{en-eq-217-1}{(1)} \emph{to which it belongs.}

We can prove further \emph{that conversely, to each irreducible factor \(f_k(x)\) there belongs at least one prime ideal \(\mathfrak{p}\) dividing \(p\)}\Fn{If \(\lambda=1\), so that \(f(x)\) itself is irreducible, this is self-evident.}. To prove this theorem indirectly, suppose that no prime ideal divisor of \(p\) belongs to the irreducible factor \(f_k(x)\). Form the element \(f_k(\theta)\) of the ring and let \(\mathfrak{p}\) denote any prime ideal divisor of \(p\), the highest power of it dividing \(p\) being \(\mathfrak{p}^{e}\). If \(\mathfrak{p}\) belongs to the factor \(f_m(x)\), which by hypothesis differs from \(f_k(x)\), we have the bound \(\gamma_k\leqq e\varrho_{km}\) for the characteristic number \(\gamma_k\). Now the highest power dividing \(f_k(\theta)\) is \(\mathfrak{p}^{\gamma_k}\), and by \Go{en-eq-218-5}{(5)} the product of all \(\lambda\) elements \(f_1(\theta)\), \(f_2(\theta)\), \(\ldots\), \(f_{\lambda}(\theta)\) of the ring is divisible by \(\mathfrak{p}^{e\nu}\). Omitting the factor \(f_k(\theta)\), we thus have the congruence
\[f_1(\theta)\cdots f_{k-1}(\theta)f_{k+1}(\theta)\cdots f_{\lambda}(\theta)\equiv 0 \pmod{\mathfrak{p}^{e(\nu-\varrho_{km})}}\]
and hence also
\[f_1(\theta)\cdots f_{k-1}(\theta)f_{k+1}(\theta)\cdots f_{\lambda}(\theta)\equiv 0 \pmod{\mathfrak{p}^{e(\nu-\varrho)}}.\]
But this congruence holds for every prime ideal divisor \(\mathfrak{p}\) of \(p\), so that we can conclude
\[f_1(\theta)\cdots f_{k-1}(\theta)f_{k+1}(\theta)\cdots f_{\lambda}(\theta)\equiv 0 \pmod{p^{\nu-\varrho}}.\]
By the second lemma of \Go{en-1.2-s13}{§ 13} (\Go{en-f-FR3-70}{p. 70}) this gives the polynomial congruence
\[\EqKey{en-eq-219-10}f_1(x)\cdots f_{k-1}(x)f_{k+1}(x)\cdots f_{\lambda}(x)\equiv 0 \pmod{p^{\nu-\varrho-\iota}}\tag{10}\]
where the number \(\iota\) has the meaning given on \Go{en-f-FR3-69}{p. 69}. But now the factors on the left in \Go{en-eq-219-10}{(10)} are primary polynomials. Thus the leading coefficient of the product \Go{en-eq-219-10}{(10)} when expanded is 1, so that the exponent of \(p\) in the modulus cannot be \(>0\):
\[\EqKey{en-eq-219-11}\nu-\varrho-\iota\leqq 0,\quad \nu\leqq\varrho+\iota.\tag{11}\]
Yet \Go{en-eq-199-18}{(18)} on \Go{en-f-FR3-64}{p. 64} and \Go{en-eq-213-2}{(2)} on \Go{en-f-FR3-69}{p. 69} give
\[2\varrho\leqq\delta,\quad 2\iota\leqq\delta\]
and from this by \Go{en-eq-219-11}{(11)} it follows that
\[\nu\leqq\varrho+\iota\leqq\delta\]
This contradicts the inequality \(\nu>\delta\), which we know holds, and so the assumption that no divisor \(\mathfrak{p}\) belongs to the factor \(f_k(x)\) is untenable.

\NFolio{FR3}{73}Now let \(\mu>\nu\) be any exponent greater than the exponent \(\nu\) used so far. By the theorem of \Go{en-1.2-s10}{§ 10} (\Go{en-f-FR3-64}{p. 64}) there is then a decomposition
\[\EqKey{en-eq-220-12}f(x)\equiv f_1^{(\mu)}(x)f_2^{(\mu)}(x)\cdots f_{\lambda}^{(\mu)}(x) \pmod{p^{\mu}}\tag{12}\]
with the congruences
\[\EqKey{en-eq-220-13}f_i^{(\mu)}(x)\equiv f_i(x) \pmod{p^{\nu-\varrho}}\tag{13}\]
By the last theorem of \Go{en-1.2-s12}{§ 12} (\Go{en-f-FR3-69}{p. 69}) the numbers \(\delta_i\) and \(\varrho_{ik}\) retain for the primary polynomials \(f_1^{(\mu)}(x)\), \(\ldots\), \(f_{\lambda}^{(\mu)}(x)\) exactly the values they had for \(f_1(x)\), \(\ldots\), \(f_{\lambda}(x)\).

From \Go{en-eq-220-13}{(13)} we have
\[\EqKey{en-eq-221-14}f_i^{(\mu)}(\theta)\equiv f_i(\theta) \pmod{\mathfrak{p}^{e(\nu-\varrho)}}\tag{14}\]
where \(\mathfrak{p}\) is again any prime ideal divisor of \(p\), with \(\mathfrak{p}^{e}\) the highest power of it dividing \(p\). If \(\mathfrak{p}\) belongs to \(f_k(x)\) and \(i\neq k\), then \(\mathfrak{p}^{\gamma_i}\) is the highest power of \(\mathfrak{p}\) dividing the element \(f_i(\theta)\) of the ring, where \(\gamma_i\) satisfies the bound \(\gamma_i\leqq e\varrho_{ik}\). Since now [cf. \Go{en-eq-218-9}{(9)}]
\[\gamma_i\leqq e\varrho_{ik}<e(\nu-\varrho)\]
it follows from \Go{en-eq-221-14}{(14)} that \(\mathfrak{p}^{\gamma_i}\) is likewise the highest power of \(\mathfrak{p}\) dividing the element \(f_i^{(\mu)}(\theta)\) of the ring. On the other hand, since we supposed \(\mathfrak{p}\) to belong to \(f_k(x)\), we have for the greatest characteristic number \(\gamma_k\) of \(\mathfrak{p}\) the lower bound corresponding to \Go{en-eq-218-8}{(8)},
\[\gamma_k\geqq e(\mu-\varrho)\]
for the argument given above for the exponent \(\nu\) and the decomposition \Go{en-eq-217-1}{(1)} applies equally to the exponent \(\mu\) and the decomposition \Go{en-eq-220-12}{(12)}\Fn{The exponent \(\nu\) had only to satisfy the inequality \(\nu>\delta\).}. \emph{When we use the decomposition} \Go{en-eq-220-12}{(12)}, \emph{each prime divisor \(\mathfrak{p}\) of \(p\) belongs to the polynomial \(f_k^{(\mu)}(x)\) if it formerly belonged to the polynomial \(f_k(x)\). The characteristic numbers \(\gamma_1\), \(\gamma_2\), \(\ldots\), \(\gamma_{k-1}\), \(\gamma_{k+1}\), \(\ldots\), \(\gamma_{\lambda}\) of \(\mathfrak{p}\) have the same values for the decomposition} \Go{en-eq-220-12}{(12)} \emph{as for the decomposition} \Go{en-eq-217-1}{(1)}, \emph{while the greatest characteristic number \(\gamma_k\) of \(\mathfrak{p}\) depends on \(\mu\) and grows without bound with \(\mu\).}

\Head{\SecKey{1.2-s15}\HeadMark{1.2-h222}{§ 15. Divisibility of Ring Elements by Powers of Prime Ideals}§ 15. Divisibility of Ring Elements by Powers of Prime Ideals.}
Let \(\mathfrak{p}\) again be any prime ideal divisor of \(p\) and \(\mathfrak{p}^{e}\) the highest power of \(\mathfrak{p}\) dividing \(p\). If \(\varkappa\) is any positive rational integer, there certainly are polynomials \(G(x)\) satisfying the two conditions
\[\EqKey{en-eq-223-1}G(x)\not\equiv 0 \pmod{p},\quad G(\theta)\equiv 0 \pmod{\mathfrak{p}^{e\varkappa}}.\tag{1}\]
For if \(f_i(x)\) is the factor of the decomposition \Go{en-eq-208-1}{(1)} on \Go{en-f-FR3-68}{p. 68} that belongs to \(\mathfrak{p}\), the primary polynomial \(f_i^{(\mu)}(x)\), which is thus not congruent to \(0\mon{p}\), is divisible by the \(e(\mu-\varrho)\)th power of \(\mathfrak{p}\). It therefore meets the requirements \Go{en-eq-223-1}{(1)} imposed on \(G(x)\) if we choose \(\mu\geqq\varkappa+\varrho\). For the particular \(\varkappa\) in question, we choose from among all the polynomials satisfying the conditions \Go{en-eq-223-1}{(1)} \NFolio{FR3}{74}one of least degree, which is then certainly \(\leqq n_i\), where \(n_i\) denotes the degree of \(f_i(x)\) and hence of \(f_i^{(\mu)}(x)\). If the polynomial \(G(x)\) we have chosen is not primary, we can replace it by a primary polynomial \(F(x)\) satisfying the same conditions. For since \(G(x)\not\equiv 0 \pmod{p}\), we can write, by \Sp{Schönemann}'s first theorem,
\[\EqKey{en-eq-223-2}G(x)\equiv F(x)\left(A+pH(x)\right) \pmod{p^{\varkappa}}\tag{2}\]
where \(F(x)\) is primary and the degree of \(F(x)\) does not exceed that of \(G(x)\). From \Go{en-eq-223-1}{(1)} and \Go{en-eq-223-2}{(2)} we have
\[G(\theta)\equiv F(\theta)\left(A+pH(\theta)\right)\equiv 0 \pmod{\mathfrak{p}^{e\varkappa}}.\]
Since \(A\not\equiv 0 \pmod{p}\), we also have \(A+pH(\theta)\not\equiv 0 \pmod{\mathfrak{p}}\). Thus \(F(\theta)\) is divisible by \(\mathfrak{p}^{e\varkappa}\), so that \(F(x)\) can take the place of the polynomial \(G(x)\) we first chose.

To be more precise, we write \(F_{\varkappa}(x)\) for the polynomial just found and denote its degree by \(m_{\varkappa}\). We then have for all the degrees \(m_{\varkappa}\) the bound
\[\EqKey{en-eq-224-3}m_{\varkappa}\leqq n_i.\quad \varkappa=1, 2, 3, \ldots\tag{3}\]
For any two indices \(\varkappa\) and \(\varkappa'>\varkappa\) we have \(m_{\varkappa}\leqq m_{\varkappa'}\). For if \(m_{\varkappa'}<m_{\varkappa}\), then \(F_{\varkappa'}(x)\) would meet the requirements \Go{en-eq-223-1}{(1)}, and \(F_{\varkappa}(x)\) would fail to have the minimum degree for the index \(\varkappa\). Thus \(m_1\), \(m_2\), \(m_3\), \(\ldots\) form a nondecreasing sequence of numbers. Since the bound \Go{en-eq-224-3}{(3)} holds for all of them, the following theorem is clear: \emph{There is a definite least finite index \(\varkappa_0\) such that for this and all subsequent indices \(\varkappa\) the degrees \(m_{\varkappa}\) are equal,}
\[m_{\varkappa}=m_{\varkappa_0},\quad \varkappa\geqq\varkappa_0.\tag{4}\]

All these equal degrees satisfy the bound \Go{en-eq-224-3}{(3)}. We ask whether perhaps the equality sign holds here,
\[m_{\varkappa}=m_{\varkappa_0}=n_i,\quad \varkappa\geqq\varkappa_0.\]
To decide this, we choose two indices \(\varkappa\) and \(\mu\) in accordance with
\[\EqKey{en-eq-225-5}\varkappa>\varkappa_0,\quad \mu\geqq\varkappa+\varrho\tag{5}\]
so that \(F_{\varkappa}(x)\) has degree \(m_{\varkappa_0}\) and both elements \(F_{\varkappa}(\theta)\) and \(f_i^{(\mu)}(\theta)\) of the ring are divisible by \(\mathfrak{p}^{e\varkappa}\). Now divide \(f_i^{(\mu)}(x)\) by the primary polynomial \(F_{\varkappa}(x)\), whose degree is \(\leqq n_i\):
\[\EqKey{en-eq-225-6}f_i^{(\mu)}(x)=Q(x)F_{\varkappa}(x)+R(x).\tag{6}\]
Substituting \(\theta\) for \(x\) in \Go{en-eq-225-6}{(6)}, we find that the element \(R(\theta)\) of the ring is also divisible by \(\mathfrak{p}^{e\varkappa}\). Thus \(R(x)\) satisfies the second condition \Go{en-eq-223-1}{(1)} imposed on \(G(x)\), but the degree of \(R(x)\) is \(<m_{\varkappa_0}\). Hence \(R(x)\) cannot satisfy the first condition \Go{en-eq-223-1}{(1)}, that is, we have \(R(x)\equiv 0 \pmod{p}\). Accordingly we put
\[\EqKey{en-eq-225-7}R(x)=p^{\sigma}R_1(x),\quad R_1(x)\not\equiv 0 \pmod{p}\tag{7}\]
where \(\sigma\) is a positive integer. Since \(R(\theta)\) is divisible by \(\mathfrak{p}^{e\varkappa}\) and \(\mathfrak{p}^{e\sigma}\) is the highest power of \(\mathfrak{p}\) dividing \(p^{\sigma}\), the element \(R_1(\theta)\) of the ring is \NFolio{FR3}{75}divisible by \(\mathfrak{p}^{e(\varkappa-\sigma)}\). Thus, since the degree of \(R_1(x)\) is less than \(m_{\varkappa_0}\), the exponent \(e(\varkappa-\sigma)\) must be less than \(e\varkappa_0\),
\[e(\varkappa-\sigma)<e\varkappa_0,\quad \sigma>\varkappa-\varkappa_0.\tag{8}\]
If, then, we choose \(\varkappa\) so large that \(\varkappa-\varkappa_0\geqq\delta+1\) and hence \(\sigma>\delta+1\), it follows from \Go{en-eq-225-6}{(6)} and \Go{en-eq-225-7}{(7)} that
\[f_i^{(\mu)}(x)\equiv Q(x)F_{\varkappa}(x) \pmod{p^{\delta+1}}.\tag{9}\]
But now \(f_i^{(\mu)}(x)\) is irreducible \(\mkern-8mu\mon{p^{\delta+1}}\) (cf. \Go{en-f-FR3-68}{pp. 68} ff.), and further \(f_i^{(\mu)}(x)\) and \(F_{\varkappa}(x)\) are primary. Thus \(Q(x)\equiv 1 \pmod{p^{\delta+1}}\), and hence \(F_{\varkappa}(x)\) has the same degree as \(f_i^{(\mu)}(x)\). \emph{The degrees \(m_{\varkappa}\) from \(\varkappa_0\) on are all equal to one another and equal to the degree \(n_i\) of the irreducible polynomial \(f_i(x)\) belonging to \(\mathfrak{p}\).} It follows that the polynomial \(Q(x)\) is identically equal to 1, so that \Go{en-eq-225-6}{(6)} and \Go{en-eq-225-7}{(7)} give
\[f_i^{(\mu)}(x)=F_{\varkappa}(x)+p^{\sigma}R_1(x)\]
Since \(\sigma>\varkappa-\varkappa_0\), it follows that
\[F_{\varkappa}(x)\equiv f_i^{(\mu)}(x) \pmod{p^{\varkappa-\varkappa_0}}.\tag{10}\]

If now any element \(F(\theta)\) of the ring is to be divisible by \(\mathfrak{p}^{e\varkappa}\) with \(\varkappa>\varkappa_0\), again choose \(\mu\) in accordance with condition \Go{en-eq-225-5}{(5)}. Divide the polynomial \(F(x)\), whose degree is \(\geqq n_i\), by \(f_i^{(\mu)}(x)\). The result is of the form
\[F(x)=Q(x)f_i^{(\mu)}(x)+R(x).\tag{11}\]
Just as above, we conclude that the element \(R(\theta)\) of the ring is divisible by \(\mathfrak{p}^{e\varkappa}\) and that the congruence
\[R(x)\equiv 0 \pmod{p^{\varkappa-\varkappa_0}}\]
holds. We therefore have the following important result: \emph{If the element \(F(\theta)\) of the ring is to be divisible by \(\mathfrak{p}^{e\varkappa}\), where \(\varkappa>\varkappa_0\), then we have the polynomial congruence with double modulus}\Fn{We define the congruences \(\operatorname{modd} p^{\varkappa-\varkappa_0}\), \(f_i^{(\mu)}(x)\) just as we do the polynomial congruences with respect to the double modulus \(p\), \(f(x)\). As on \Go{en-f-FR3-41}{p. 41} we prove that there are in all \(p^{n_i(\varkappa-\varkappa_0)}\) incongruent polynomials \(\operatorname{modd} p^{\varkappa-\varkappa_0}\), \(f_i^{(\mu)}(x)\), where, as before, \(n_i\) denotes the degree of \(f_i^{(\mu)}(x)\).}
\[F(x)\equiv 0 \quad \left(\operatorname{modd} p^{\varkappa-\varkappa_0}, f_i^{(\mu)}(x)\right)\tag{12}\]
\emph{and correspondingly, if two elements \(F(\theta)\) and \(G(\theta)\) of the ring satisfy the congruence}
\[F(\theta)\equiv G(\theta) \pmod{\mathfrak{p}^{e\varkappa}}\tag{13}\]
\emph{we have the polynomial congruence}
\[F(x)\equiv G(x) \quad \left(\operatorname{modd} p^{\varkappa-\varkappa_0}, f_i^{(\mu)}(x)\right).\tag{14}\]

\Head{\SecKey{1.2-s16}\HeadMark{1.2-h227}{§ 16. Decomposition of an Arbitrary Prime Number into Prime Ideals}§ 16. Decomposition of an Arbitrary Prime Number into Prime Ideals.}
With the aid of his theorems developed above, \Sp{Öystein Ore} has succeeded in treating in full generality the problem of decomposing an \emph{arbitrary} prime \(p\) into prime ideals of the field \(\mathfrak{K}\).

\NFolio{FR3}{76}The number of incongruent polynomials \(F(x)\) \(\operatorname{modd} p^{\varkappa-\varkappa_0}\), \(f_i^{(\mu)}(x)\) is \(p^{n_i(\varkappa-\varkappa_0)}\). Now by the last theorem of \Go{en-1.2-s15}{§ 15} two polynomials \(F(x)\) and \(G(x)\) incongruent with respect to this double modulus certainly give ring elements \(F(\theta)\), \(G(\theta)\) incongruent \(\mkern-8mu\mon{\mathfrak{p}^{e\varkappa}}\), so there are at least \(p^{n_i(\varkappa-\varkappa_0)}\) incongruent ring elements \(\mkern-8mu\mon{\mathfrak{p}^{e\varkappa}}\). But if we denote the degree of the prime ideal \(\mathfrak{p}\) by \(g\) (denoted by \(\lambda\) on \Go{en-f-FR3-28}{pp. 28} ff.), we have in all only
\[N(\mathfrak{p}^{e\varkappa})=p^{eg\varkappa}\tag{1}\]
integers in \(\mathfrak{K}\) incongruent \(\mkern-8mu\mon{\mathfrak{p}^{e\varkappa}}\). We therefore have the inequality
\[\EqKey{en-eq-229-2}p^{n_i(\varkappa-\varkappa_0)}\leqq p^{eg\varkappa}.\tag{2}\]

Every integer \(\omega\) of \(\mathfrak{K}\), when multiplied by the index \(J\), gives as product an element \(F(\theta)\) of the ring (cf. \Go{en-f-FR3-69}{p. 69}),
\[\EqKey{en-eq-230-3}J\omega=F(\theta).\tag{3}\]
Let \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_N\) be a system of integers of \(\mathfrak{K}\) incongruent \(\mkern-8mu\mon{\mathfrak{p}^{e\varkappa}}\) and from them form, by \Go{en-eq-230-3}{(3)}, the ring elements \(F_1(\theta)\), \(F_2(\theta)\), \(\ldots\), \(F_N(\theta)\). Then the \(N\) polynomials
\[\EqKey{en-eq-230-4}F_1(x), F_2(x), \ldots, F_N(x)\tag{4}\]
are certainly incongruent with respect to the double modulus
\[\EqKey{en-eq-230-5}\left(\operatorname{modd} p^{\iota+\varkappa}, f_i^{(\mu)}(x)\right),\quad \mu>\iota+\varkappa+\varrho\FnM{en13}.\tag{5}\]\FnT{en13}{The number \(\iota\) has the meaning given on \Go{en-f-FR3-69}{p. 69}.}For if two of the polynomials \Go{en-eq-230-4}{(4)} satisfied the congruence
\[F_k(x)\equiv F_l(x) \quad \left(\operatorname{modd} p^{\iota+\varkappa}, f_i^{(\mu)}(x)\right)\]
we should have an equation
\[F_k(x)-F_l(x)=Q(x)f_i^{(\mu)}(x)+p^{\iota+\varkappa}R(x).\]
For \(x=\theta\) the right side gives a ring element divisible by \(\mathfrak{p}^{e(\iota+\varkappa)}\), so that we should have
\[J(\omega_k-\omega_l)=p^{\iota}j(\omega_k-\omega_l)\equiv 0 \pmod{\mathfrak{p}^{e(\iota+\varkappa)}}\]
Now \(\mathfrak{p}^{e\iota}\) is the highest power of \(\mathfrak{p}\) dividing \(p^{\iota}\), and \(j\) is coprime to \(p\) and thus not divisible by \(\mathfrak{p}\). We should therefore have
\[\omega_k\equiv\omega_l \pmod{\mathfrak{p}^{e\varkappa}},\]
contrary to our choice of \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_N\). Thus the \(N\) polynomials \Go{en-eq-230-4}{(4)} are incongruent with respect to the double modulus \Go{en-eq-230-5}{(5)}, and so \(N\) is no greater than the number \(p^{n_i(\iota+\varkappa)}\) of all incongruent polynomials with respect to this double modulus,
\[\EqKey{en-eq-230-6}p^{eg\varkappa}\leqq p^{n_i(\iota+\varkappa)}.\tag{6}\]

Combining the inequalities \Go{en-eq-229-2}{(2)} and \Go{en-eq-230-6}{(6)}, we find
\[n_i(\varkappa-\varkappa_0)\leqq eg\varkappa\leqq n_i(\varkappa+\iota)\]
and hence on dividing by \(\varkappa\),
\[\EqKey{en-eq-231-7}n_i\left(1-\frac{\varkappa_0}{\varkappa}\right)\leqq eg\leqq n_i\left(1+\frac{\iota}{\varkappa}\right).\tag{7}\]
\NFolio{FR3}{77}Here \(n_i\), \(e\), \(g\), \(\varkappa_0\) are fixed integers, while \(\varkappa\) is an integer we may choose as large as we please. By choosing \(\varkappa\) sufficiently large we can thus bring both values in parentheses in \Go{en-eq-231-7}{(7)} as close to 1 as we please, and the lower and upper bounds for \(eg\) then come arbitrarily close to the number \(n_i\). Since \(eg\) is an integer, we arrive at the important result
\[\EqKey{en-eq-231-8}eg=n_i.\tag{8}\]
\emph{For each prime ideal \(\mathfrak{p}\) dividing \(p\), the highest power of it dividing \(p\) being \(\mathfrak{p}^{e}\), equation} \Go{en-eq-231-8}{(8)} \emph{holds if \(g\) denotes the degree of the prime ideal and \(n_i\) is the degree of the irreducible factor \(f_i(x)\) assigned to the prime ideal \(\mathfrak{p}\) in the decomposition} \Go{en-eq-217-1}{(1)} \emph{on \Go{en-f-FR3-70}{p. 70}.}

The following fact now emerges almost at once: \emph{For each of the \(\lambda\) irreducible polynomials \(f_i(x)\) in the decomposition} \Go{en-eq-217-1}{(1)} \emph{on \Go{en-f-FR3-70}{p. 70} there is just one corresponding prime ideal divisor \(\mathfrak{p}_i\) of the prime \(p\).} By \Go{en-f-FR3-72}{p. 72} there is for each factor \(f_i(x)\) at least one prime ideal \(\mathfrak{p}_i\) dividing \(p\). We make up a system of \(\lambda\) prime ideals \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\), \(\mathfrak{p}_{\lambda}\) for the \(\lambda\) irreducible polynomials \(f_1(x)\), \(f_2(x)\), \(\ldots\), \(f_{\lambda}(x)\). Let the degree of \(\mathfrak{p}_i\) be \(g_i\), and let \(\mathfrak{p}_i^{e_i}\) be the highest power of \(\mathfrak{p}_i\) dividing \(p\), so that we have the \(\lambda\) equations
\[e_ig_i=n_i,\quad i=1, 2, \ldots, \lambda.\tag{9}\]
The ideal
\[\mathfrak{a}=\mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2}\cdots\mathfrak{p}_{\lambda}^{e_{\lambda}}\tag{10}\]
is a divisor of \(p\). But from
\[N(\mathfrak{p}_i^{e_i})=p^{e_ig_i}=p^{n_i},\quad i=1, 2, \ldots, \lambda\]
we have, using \Go{en-eq-217-2}{(2)} on \Go{en-f-FR3-70}{p. 70},
\[N(\mathfrak{a})=p^{n_1+n_2+\cdots+n_{\lambda}}=p^{n}=N(p).\]
Thus \(\mathfrak{a}=[p]\), which proves the assertion.

At the same time we have proved the following main theorem: \emph{Suppose that the left side \(f(x)\) of the equation defining the algebraic number field \(\mathfrak{K}\) of degree \(n\) can be decomposed} \(\mkern-8mu\mon{p^{\nu}}\) \emph{into the \(\lambda\) irreducible primary factors}
\[\EqKey{en-eq-233-11}f(x)\equiv f_1(x)f_2(x)\cdots f_{\lambda}(x) \pmod{p^{\nu}}\tag{11}\]
\emph{where we choose the exponent \(\nu\geqq\delta+1\) and \(p^{\delta}\) is the highest power of the prime \(p\) dividing the discriminant \(D(f)\). Then the prime \(p\), or more precisely the principal ideal \([p]\), has in the field \(\mathfrak{K}\) the corresponding decomposition into prime ideals}
\[[p]=\mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2}\cdots\mathfrak{p}_{\lambda}^{e_{\lambda}}\tag{12}\]
and we have the equations
\[N(\mathfrak{p}_i^{e_i})=p^{e_ig_i},=p^{n_i},\quad i=1, 2, \ldots, \lambda\tag{13}\]
\emph{where \(g_1\), \(g_2\), \(\ldots\), \(g_{\lambda}\) are the degrees of the prime ideals \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\), \(\mathfrak{p}_{\lambda}\) and \(n_1\), \(n_2\), \(\ldots\), \(n_{\lambda}\) denote the degrees of the irreducible polynomials \(f_1(x)\), \(f_2(x)\), \(\ldots\), \(f_{\lambda}(x)\) in \(x\).}

\NFolio{FR3}{78}\Head{\SecKey{1.2-s17}\HeadMark{1.2-h234}{§ 17. Supplement to an Earlier Theorem}§ 17. Supplement to an Earlier Theorem.}
Here we wish to supplement the theorem on \Go{en-f-FR3-75}{p. 75} on the divisibility of ring elements by powers of prime ideals. Denote the characteristic number of \(\mathfrak{p}_i\) with respect to \(f_k(x)\) by \(\gamma_{ik}\). Then by \Go{en-f-FR3-71}{p. 71} we have
\[\gamma_{ik}\leqq e_i\varrho_{ik},\quad i\neq k\tag{1}\]
while on the other hand
\[\EqKey{en-eq-235-2}f_k(\theta)\equiv 0 \pmod{\mathfrak{p}_k^{e_k(\nu-\varrho)}}\tag{2}\]
holds, where the numbers \(\varrho_{ik}\) have the meaning given on \Go{en-f-FR3-64}{p. 64} and \(\varrho\) is given by equation \Go{en-eq-199-17}{(17)} on that page.

In the theorem stated on \Go{en-f-FR3-75}{p. 75} about the divisibility of a ring element \(F(\theta)\) with \(F(x)\not\equiv 0 \pmod{p}\) by a power \(\mathfrak{p}_i^{e_i\varkappa}\) whose exponent is a multiple of \(e_i\), there occurs a further number \(\varkappa_0\), which we will now determine more closely. To begin with, let \(G(x)\) be any polynomial of degree \(<n_i\), and let us ask when \(G(\theta)\) can be divisible by \(\mathfrak{p}_i^{e_i\varkappa}\). Supposing the exponent \(\nu\) in \Go{en-eq-233-11}{(11)} on \Go{en-f-FR3-77}{p. 77} chosen to satisfy the condition
\[\EqKey{en-eq-236-3}\nu\geqq\varkappa+\varrho\tag{3}\]
we form the ring element
\[\EqKey{en-eq-236-4}f_1(\theta)\cdots f_{i-1}(\theta)G(\theta)f_{i+1}(\theta)\cdots f_{\lambda}(\theta)\tag{4}\]
where the degree of the corresponding polynomial in \(x\) is certainly \(<n\). By hypothesis this number is divisible by \(\mathfrak{p}_i^{e_i\varkappa}\) on account of the factor \(G(\theta)\). On the other hand, for each \(k\neq i\) the number \(f_k(\theta)\) is divisible by \(\mathfrak{p}_k^{e_k\varkappa}\) by \Go{en-eq-235-2}{(2)} and \Go{en-eq-236-3}{(3)}. Thus the ring element \Go{en-eq-236-4}{(4)} proves to be divisible by \(p^{\varkappa}\), and so by \Go{en-eq-215-8}{(8)} on \Go{en-f-FR3-70}{p. 70} we have
\[\EqKey{en-eq-236-5}f_1(x)\cdots f_{i-1}(x)G(x)f_{i+1}(x)\cdots f_{\lambda}(x)\equiv 0 \pmod{p^{\varkappa-\iota}}\tag{5}\]
where \(p^{\iota}\) is the highest power of the prime \(p\) dividing the index \(J\). Since the polynomial on the left in \Go{en-eq-236-5}{(5)} has degree \(<n\) and all the \(f_k(x)\) are primary, this congruence is possible only if
\[\EqKey{en-eq-236-6}G(x)\equiv 0 \pmod{p^{\varkappa-\iota}}\tag{6}\]
holds, that is, if all the coefficients of \(G(x)\) are divisible by \(p^{\varkappa-\iota}\).

Now if the ring element \(F(\theta)\) considered above, with a polynomial \(F(x)\not\equiv 0 \pmod{p}\) of any degree \(<n\), is to be divisible by \(\mathfrak{p}_i^{e_i\varkappa}\), divide \(F(x)\) by the polynomial \(f_i(x)\) of degree \(n_i\). This gives
\[F(x)=Q(x)f_i(x)+G(x)\]
with a remainder \(G(x)\) of degree \(<n_i\). Since by \Go{en-eq-235-2}{(2)} and \Go{en-eq-236-3}{(3)} \(f_i(\theta)\) too is divisible by \(\mathfrak{p}_i^{e_i\varkappa}\), so is \(G(\theta)\), and hence we have the congruence \Go{en-eq-236-6}{(6)}. All the coefficients of \(G(x)\) are thus divisible by \(p^{\varkappa-\iota}\), and we arrive at the theorem: \emph{If the ring element \(F(\theta)\) with \(F(x)\not\equiv 0 \pmod{p}\) is to be divisible by \(\mathfrak{p}_i^{e_i\varkappa}\), the polynomial congruence}
\[F(x)\equiv 0 \quad (\operatorname{modd} p^{\varkappa-\iota}, f_i(x))\tag{7}\]
\emph{must hold.} This gives the supplement to the theorem on \Go{en-f-FR3-75}{p. 75}.

\selectlanguage{english}\frenchspacing
\UnitStart{1.3}{PART ONE, CHAPTER 3}{1.3. Differents and Discriminants of Number Fields}
\Source{Braunschweig: Vieweg, 1928, pp.~79--120}
\PaperTitle{\NFolio{FR3}{79}Chapter Three.\NL Differents and Discriminants of Number Fields.}
\Head{\SecKey{1.3-s1}\HeadMark{1.3-h238}{§ 1. Fractional Ideals}§ 1. Fractional Ideals.}
In proving fundamental theorems about differents it is convenient to use a somewhat more general concept of an ideal. The generalization consists in allowing any numbers of the underlying field \(\mathfrak{K}\) of degree \(n\), hence also \emph{fractional} numbers, in forming ideals. \emph{By an ideal \(\mathfrak{a}\) of the field \(\mathfrak{K}\) we mean any system of numbers in \(\mathfrak{K}\), not consisting of the number \(0\) alone, that has the following properties.}

I. \emph{Along with the numbers \(\alpha\) and \(\beta\) the system contains every number \((\lambda\alpha+\mu\beta)\), where \(\lambda\) and \(\mu\) are any integers of \(\mathfrak{K}\).}

II. \emph{We can specify an integer \(\gamma\) of \(\mathfrak{K}\) different from \(0\) such that the product \(\gamma\alpha\) is integral for every number \(\alpha\) in \(\mathfrak{a}\).}

If \(\mathfrak{a}\) consists entirely of integers, we have an ``integral ideal,'' that is, an ideal in our former sense, for which property II is self-evident. If \(\mathfrak{a}\) also contains fractional numbers, we have a ``fractional ideal.''

If \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_m\) are any \(m\) numbers in \(\mathfrak{K}\) that do not all vanish, then the system of all numbers
\[\EqKey{en-eq-243-1}\gamma_1\alpha_1+\gamma_2\alpha_2+\cdots+\gamma_m\alpha_m\tag{1}\]
with arbitrary integers \(\gamma_1\), \(\gamma_2\), \(\ldots\), \(\gamma_m\) of \(\mathfrak{K}\) always forms an ideal, which we denote symbolically by \([\alpha_1,\penalty300  \alpha_2,\penalty300  \ldots,\penalty300  \alpha_m]\). For the system of numbers \Go{en-eq-243-1}{(1)} clearly has property I. For property II, observe that by \Go{en-f-FR3-5}{p. 5} for each of the \(m\) numbers \(\alpha_i\) there is a rational integer \(c_i\) such that \(c_i\alpha_i\) is integral. If \(c\) is the least common multiple of the \(m\) numbers \(c_i\), the product of \(c\) and any number \Go{en-eq-243-1}{(1)} is integral.

If \(\gamma\) is any integer satisfying condition II for our ideal \(\mathfrak{a}\), the system of all products of \(\gamma\) and the numbers of \(\mathfrak{a}\), which we denote by \(\gamma\cdot\mathfrak{a}\), is an integral ideal. If \(\beta_1\), \(\beta_2\), \(\cdots\) \(\beta_n\) form a basis of this ideal \(\gamma\cdot\mathfrak{a}\), it follows from the meaning of a basis (\Go{en-f-FR3-16}{p. 16}) of \(\gamma\cdot\mathfrak{a}\) that every number of the ideal \(\mathfrak{a}\) can be written in one and only one way, by means of rational integers \(e\), in the form
\[e_1\frac{\beta_1}{\gamma}+e_2\frac{\beta_2}{\gamma}+\cdots+e_n\frac{\beta_n}{\gamma}\tag{2}\]
and conversely every such expression belongs to the ideal \(\mathfrak{a}\). Thus in the system of \(n\) numbers \(\frac{\beta_1}{\gamma}\), \(\frac{\beta_2}{\gamma}\), \(\ldots\), \(\frac{\beta_n}{\gamma}\) we have a ``basis'' of the ideal \(\mathfrak{a}\).

\NFolio{FR3}{80}We define products of ideals just as we did for integral ideals on \Go{en-f-FR3-17}{p. 17}. Thus, for example, the product of the two ideals
\[[\alpha_1, \alpha_2, \ldots, \alpha_l],\quad [\alpha_1', \alpha_2', \cdots \alpha_m']\tag{3}\]
is the ideal defined by
\[[\alpha_1\alpha_1', \alpha_1\alpha_2', \ldots, \alpha_1\alpha_m', \alpha_2\alpha_1', \alpha_2\alpha_2', \ldots, \alpha_l\alpha_m']\tag{4}\]
Again the commutative and associative laws hold for these products. Forming the integral ideal \(\gamma\cdot \mathfrak{a}\) then amounts to multiplying \(\mathfrak{a}\) by the principal ideal \([\gamma]\). Invoking a theorem on \Go{en-f-FR3-17}{p. 17}, we record the result: \emph{If \(\mathfrak{a}\) is any ideal, we can always specify ideals \(\mathfrak{c}\) and \(\mathfrak{b}\) such that \(\mathfrak{a}\cdot\mathfrak{c}\) is an integral ideal and \(\mathfrak{a}\cdot\mathfrak{b}\) an integral principal ideal.}

As with integral ideals, equality of two ideals means that every number of either ideal also belongs to the other. We have the theorem: \emph{If three ideals \(\mathfrak{a}\), \(\mathfrak{i}\) and \(\mathfrak{j}\) satisfy the equation \(\mathfrak{a}\cdot\mathfrak{i}=\mathfrak{a}\cdot\mathfrak{j}\), then also \(\mathfrak{i}=\mathfrak{j}\).} For if \(\mathfrak{a}'\) is an ideal such that \(\mathfrak{a}\cdot\mathfrak{a}'=[\alpha]\) is a principal ideal, multiplying the equation \(\mathfrak{a}\cdot\mathfrak{i}=\mathfrak{a}\cdot\mathfrak{j}\) by \(\mathfrak{a}'\) gives \(\alpha\cdot\mathfrak{i}=\alpha\cdot\mathfrak{j}\) and hence \(\mathfrak{i}=\mathfrak{j}\).

By the quotient \(\frac{\mathfrak{a}}{\beta}\) of an ideal \(\mathfrak{a}\) by a nonzero number \(\beta\) of \(\mathfrak{K}\) we mean the uniquely determined ideal whose numbers we get by dividing all the numbers of \(\mathfrak{a}\) by \(\beta\). \emph{For any two ideals \(\mathfrak{a}\) and \(\mathfrak{b}\) there is always one and only one ideal \(\mathfrak{c}\) satisfying the equation}
\[\EqKey{en-eq-247-5}\mathfrak{a}=\mathfrak{b}\cdot\mathfrak{c}.\tag{5}\]
For if we choose \(\mathfrak{b}'\) so that \(\mathfrak{b}\cdot\mathfrak{b}'=[\beta]\) is a principal ideal, the ideal \(\mathfrak{c}=\frac{\mathfrak{a}\cdot\mathfrak{b}'}{\beta}\) satisfies equation \Go{en-eq-247-5}{(5)}. We have
\[\beta\cdot\mathfrak{c}=\mathfrak{a}\cdot\mathfrak{b}',\quad \beta\cdot\mathfrak{b}\cdot\mathfrak{c}=\mathfrak{a}\cdot(\mathfrak{b}\cdot\mathfrak{b}')=\beta\cdot\mathfrak{a}\]
from which equation \Go{en-eq-247-5}{(5)} follows. But if the ideal \(\mathfrak{c}'\) also satisfied equation \Go{en-eq-247-5}{(5)}, we should have \(\mathfrak{b}\cdot\mathfrak{c}=\mathfrak{b}\cdot\mathfrak{c}'\) and hence \(\mathfrak{c}=\mathfrak{c}'\). We call this uniquely determined ideal \(\mathfrak{c}\) the ``quotient'' \(\frac{\mathfrak{a}}{\mathfrak{b}}\) of the two ideals \(\mathfrak{a}\) and \(\mathfrak{b}\). In particular, if \(\mathfrak{a}\) is any ideal and \(\mathfrak{e}\) denotes the unit ideal as before, we have, since \(\mathfrak{a}=\mathfrak{a}\cdot\mathfrak{e}\),
\[\frac{\mathfrak{a}}{\mathfrak{e}}=\mathfrak{a},\quad \frac{\mathfrak{a}}{\mathfrak{a}}=\mathfrak{e}.\tag{6}\]
Of the two equations
\[\EqKey{en-eq-247-7}\frac{\mathfrak{a}}{\mathfrak{b}}=\frac{\mathfrak{a}'}{\mathfrak{b}'},\quad \mathfrak{a}\cdot\mathfrak{b}'=\mathfrak{a}'\cdot\mathfrak{b}\tag{7}\]
each follows from the other. For if we call the ideal quotient given by the first equation \(\mathfrak{c}\), we have \(\mathfrak{a}=\mathfrak{b}\cdot\mathfrak{c}\), \(\mathfrak{b}'\cdot\mathfrak{c}=\mathfrak{a}'\) and hence \((\mathfrak{a}\cdot\mathfrak{b}')\cdot\mathfrak{c}=(\mathfrak{a}'\cdot\mathfrak{b})\cdot\mathfrak{c}\). The second equation \Go{en-eq-247-7}{(7)} follows by the next to last theorem. If on the other hand we define \(\mathfrak{c}\) by the equation \NFolio{FR3}{81}\(\mathfrak{a}=\mathfrak{b}\cdot\mathfrak{c}\) and substitute the product \(\mathfrak{b}\cdot\mathfrak{c}\) for \(\mathfrak{a}\) in the second equation \Go{en-eq-247-7}{(7)}, we find \((\mathfrak{b}'\cdot\mathfrak{c})\cdot\mathfrak{b}=\mathfrak{a}'\cdot\mathfrak{b}\), so that we also have \(\mathfrak{a}'=\mathfrak{b}'\cdot\mathfrak{c}\). The two equations \(\mathfrak{a}=\mathfrak{b}\cdot\mathfrak{c}\), \(\mathfrak{a}'=\mathfrak{b}'\cdot\mathfrak{c}\) then give the first equation \Go{en-eq-247-7}{(7)}.

If the two equations
\[\EqKey{en-eq-248-8}\frac{\mathfrak{a}_1}{\mathfrak{b}_1}=\frac{\mathfrak{a}_1'}{\mathfrak{b}_1'},\quad \frac{\mathfrak{a}_2}{\mathfrak{b}_2}=\frac{\mathfrak{a}_2'}{\mathfrak{b}_2'}\tag{8}\]
hold, we can multiply them to infer
\[\EqKey{en-eq-248-9}\frac{\mathfrak{a}_1\cdot\mathfrak{a}_2}{\mathfrak{b}_1\cdot\mathfrak{b}_2}=\frac{\mathfrak{a}_1'\cdot\mathfrak{a}_2'}{\mathfrak{b}_1'\cdot\mathfrak{b}_2'}.\tag{9}\]
For from \Go{en-eq-248-8}{(8)} we infer \(\mathfrak{a}_1\cdot\mathfrak{b}_1'=\mathfrak{a}_1'\cdot\mathfrak{b}_1\), \(\mathfrak{a}_2\cdot\mathfrak{b}_2'=\mathfrak{a}_2'\cdot\mathfrak{b}_2\), and multiplying these equations by the commutative and associative laws gives \((\mathfrak{a}_1\cdot\mathfrak{a}_2)\cdot(\mathfrak{b}_1'\cdot\mathfrak{b}_2')=(\mathfrak{a}_1'\cdot\mathfrak{a}_2')\cdot(\mathfrak{b}_1\cdot\mathfrak{b}_2)\) and hence \Go{en-eq-248-9}{(9)}. For any three ideals \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) the equation
\[\EqKey{en-eq-248-10}\frac{\mathfrak{a}\cdot\mathfrak{c}}{\mathfrak{b}\cdot\mathfrak{c}}=\frac{\mathfrak{a}}{\mathfrak{b}}.\tag{10}\]
follows from \(\mathfrak{a}\cdot(\mathfrak{b}\cdot\mathfrak{c})=(\mathfrak{a}\cdot \mathfrak{c})\cdot\mathfrak{b}\). Since we can write every ideal as the quotient of an integral ideal by an integer or (what amounts to the same thing) as the quotient of an integral ideal by an integral principal ideal, the decomposition theorems for integral ideals in the first chapter give us, by \Go{en-eq-248-10}{(10)}, the theorem \emph{that we can write every ideal as the quotient of two coprime integral ideals.} This representation is unique. In particular we can write every fractional principal ideal \([\omega]\) or, as we also say for short, every fractional number \(\omega\) of \(\mathfrak{K}\)\Fn{Of course also every integer \(\omega\).} as the quotient
\[\omega=\frac{\mathfrak{a}}{\mathfrak{b}}\tag{11}\]
of two coprime ideals \(\mathfrak{a}\) and \(\mathfrak{b}\), which we call the ``numerator ideal'' and ``denominator ideal'' of \(\omega\) respectively.

We say that the ideal \(\mathfrak{b}\) ``divides the ideal \(\mathfrak{a}\)'' or that ``\(\mathfrak{a}\) is divisible by \(\mathfrak{b}\)'' if the quotient \(\frac{\mathfrak{a}}{\mathfrak{b}}\) is an integral ideal. If \(\mathfrak{a}\) and \(\mathfrak{b}\) are integral, we recover our earlier concept of divisibility. If the principal ideal \([\omega]\) is divisible by an ideal \(\mathfrak{a}\), we have an equation \([\omega]=\mathfrak{a}\cdot\mathfrak{c}\) with an integral ideal \(\mathfrak{c}\). Since all the numbers of \(\mathfrak{a}\cdot\mathfrak{c}\) belong to \(\mathfrak{a}\), \(\omega\) too belongs to \(\mathfrak{a}\). If on the other hand the number \(\omega\) of the field belongs to an ideal \(\mathfrak{a}\), and \(\gamma\) is an integer of \(\mathfrak{K}\) such that \(\gamma\cdot\mathfrak{a}\) is an integral ideal, then \(\gamma\omega\) too is an integer belonging to the ideal \(\gamma\cdot\mathfrak{a}\). Thus by \Go{en-f-FR3-18}{p. 18} there is an equation \(\gamma\cdot[\omega]=\gamma\cdot\mathfrak{a}\cdot\mathfrak{c}\) with \(\mathfrak{c}\) integral. Since \([\omega]=\mathfrak{a}\cdot\mathfrak{c}\) follows, \([\omega]\) is divisible by \(\mathfrak{a}\). \emph{The number \(\omega\) of the field belongs to the ideal \(\mathfrak{a}\) if and only if the principal ideal \([\omega]\) is divisible by \(\mathfrak{a}\).} In general we again have the theorem \emph{that \(\mathfrak{a}\) is divisible by \(\mathfrak{b}\) if and only if all the numbers of \(\mathfrak{a}\) belong to \(\mathfrak{b}\).} Accordingly the number 1 belongs to an ideal \NFolio{FR3}{82}if and only if the ideal satisfies an equation \(\mathfrak{e}=\mathfrak{a}\cdot\mathfrak{c}\) with an integral ideal \(\mathfrak{c}\), that is, if and only if it is an ideal \(\mathfrak{a}=\frac{\mathfrak{e}}{\mathfrak{c}}\), which we call ``the reciprocal of an integral ideal.''

Suppose that the reciprocal of an integer \(\eta\) belongs to the reciprocal of the integral ideal \(\mathfrak{c}\). Then there is an integral ideal \(\mathfrak{g}\) such that
\[\left[\frac{1}{\eta}\right]=\frac{\mathfrak{e}}{\mathfrak{c}}\cdot\mathfrak{g}=\frac{\mathfrak{g}}{\mathfrak{c}}\]
Multiplying by \(\eta\) gives
\[\EqKey{en-eq-250-12}\mathfrak{e}=\eta\cdot\frac{\mathfrak{g}}{\mathfrak{c}}=\frac{\eta\cdot\mathfrak{g}}{\mathfrak{c}},\quad \mathfrak{c}=\eta\cdot\mathfrak{g}=[\eta]\cdot\mathfrak{g}.\tag{12}\]
\emph{If the reciprocal of the integer \(\eta\) belongs to the reciprocal of the integral ideal \(\mathfrak{c}\), then \(\mathfrak{c}\) is divisible by the principal ideal \([\eta]\).}

To define the ``norm'' of any ideal \(\mathfrak{a}\) of \(\mathfrak{K}\), we write \(\mathfrak{a}\) as the quotient of two integral ideals \(\mathfrak{b}\) and \(\mathfrak{c}\), for which we defined the norms on \Go{en-f-FR3-24}{pp. 24} ff., and stipulate that
\[N(\mathfrak{a})=\frac{N(\mathfrak{b})}{N(\mathfrak{c})},\quad \left(\mathfrak{a}=\frac{\mathfrak{b}}{\mathfrak{c}}\right)\tag{13}\]
It is convenient here to take \(\mathfrak{b}\) and \(\mathfrak{c}\) coprime. If a second ideal \(\mathfrak{a}'\) is the quotient of the integral ideals \(\mathfrak{b}'\) and \(\mathfrak{c}'\), it follows that
\[N(\mathfrak{a}\cdot\mathfrak{a}')=N\left(\frac{\mathfrak{b}\cdot\mathfrak{b}'}{\mathfrak{c}\cdot\mathfrak{c}'}\right)=\frac{N(\mathfrak{b}\cdot\mathfrak{b}')}{N(\mathfrak{c}\cdot\mathfrak{c}')}=\frac{N(\mathfrak{b})\cdot N(\mathfrak{b}')}{N(\mathfrak{c})\cdot N(\mathfrak{c}')}\]
which gives the rule
\[N(\mathfrak{a}\cdot\mathfrak{a}')=N(\mathfrak{a})\cdot N(\mathfrak{a}')\tag{14}\]
for fractional ideals as well.

Again, for any ideal \(\mathfrak{a}\) let the integer \(\gamma\) be chosen so that \(\gamma\cdot\mathfrak{a}=\mathfrak{b}\) is an integral ideal. If then \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_n\) form a basis of \(\mathfrak{b}\), the numbers
\[\alpha_1=\frac{\beta_1}{\gamma},\quad \alpha_2=\frac{\beta_2}{\gamma},\quad \ldots,\quad \alpha_n=\frac{\beta_n}{\gamma}\]
form a basis of \(\mathfrak{a}\). The equation for the discriminants
\[\left(N(\gamma)\right)^{2}\cdot D(\alpha_1, \alpha_2, \ldots, \alpha_n)=D(\beta_1, \beta_2, \ldots, \beta_n)\tag{15}\]
which follows at once from their determinants (cf. \Go{en-f-FR3-9}{p. 9}), gives, on using \(N(\gamma)\cdot N(\mathfrak{a})=N(\mathfrak{b})\), the relation
\[\EqKey{en-eq-252-16}\left(N(\mathfrak{b})\right)^{2}\cdot D(\alpha_1, \alpha_2, \ldots, \alpha_n)=\left(N(\mathfrak{a})\right)^{2}\cdot D(\beta_1, \beta_2, \ldots, \beta_n).\tag{16}\]
But by the definition of the norm of an integral ideal given in \Go{en-eq-83-1}{(1)} on \Go{en-f-FR3-24}{p. 24} we have
\[\EqKey{en-eq-252-17}\left(N(\mathfrak{b})\right)^{2}\cdot\mathbf{D}=D(\beta_1, \beta_2, \ldots, \beta_n)\tag{17}\]
\NFolio{FR3}{83}where \(\mathbf{D}\) is the fundamental number of \(\mathfrak{K}\). From \Go{en-eq-252-16}{(16)} and \Go{en-eq-252-17}{(17)} we have the following theorem: \emph{We can calculate the norm of any ideal \(\mathfrak{a}\) of \(\mathfrak{K}\) from a basis \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) of \(\mathfrak{a}\) and the fundamental number \(\mathbf{D}\) of the field by the formula}
\[N(\mathfrak{a})=\frac{\sqrt{|D(\alpha_1, \alpha_2, \ldots, \alpha_n)|}}{\sqrt{|\mathbf{D}|}}.\tag{18}\]

\Head{\SecKey{1.3-s2}\HeadMark{1.3-h253}{§ 2. The Different of the Number Field K}§ 2. The Different of the Number Field \(\mathfrak{K}\).}
For any ideal \(\mathfrak{a}\) of \(\mathfrak{K}\) let a basis \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) be given as above. If \(\gamma\) is any number in \(\mathfrak{K}\), the traces of the \(n\) numbers \(\gamma\alpha_1\), \(\gamma\alpha_2\), \(\ldots\), \(\gamma\alpha_n\),
\[\EqKey{en-eq-254-1}S(\gamma\alpha_k)=\gamma\alpha_k+\gamma'\alpha_k'+\gamma''\alpha_k''+\cdots+\gamma^{(n-1)}\alpha_k^{(n-1)}=c_k\FnM{en14}\tag{1}\]\FnT{en14}{We use superscripts to distinguish the conjugate numbers.}have rational values \(c_1\), \(c_2\), \(\ldots\), \(c_n\). Solving these \(n\) equations, whose determinant \(|\alpha_k^{(i)}|\) does not vanish, for \(\gamma\) gives
\[\EqKey{en-eq-254-2}\gamma=\frac{c_1A_1+c_2A_2+\cdots+c_nA_n}{|\alpha_k^{(i)}|}\tag{2}\]
where \(A_1\), \(A_2\), \(\ldots\), \(A_n\) are the minors belonging to the entries of the first column of the determinant \(|\alpha_k^{(i)}|\). The \(n\) quotients
\[\EqKey{en-eq-254-3}\frac{A_1}{|\alpha_k^{(i)}|},\quad \frac{A_2}{|\alpha_k^{(i)}|},\quad \ldots,\quad \frac{A_n}{|\alpha_k^{(i)}|}\tag{3}\]
are numbers of the field \(\mathfrak{K}\) (cf. \GoV{I}{en-f-FR1-373}{I, 373} ff.) fixed once the basis \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) is given. Thus we can choose a nonzero integer \(\eta\) of \(\mathfrak{K}\) such that multiplying the numbers \Go{en-eq-254-3}{(3)} by \(\eta\) gives integral products throughout. If in \Go{en-eq-254-2}{(2)} the coefficients \(c_1\), \(c_2\), \(\ldots\), \(c_n\) are rational integers, then \(\eta\gamma\) too is integral.

We now require of the number \(\gamma\) that the trace \(S(\gamma\alpha)\) be integral for every number \(\alpha\) in \(\mathfrak{a}\). Since \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) form a basis of \(\mathfrak{a}\), a sufficient and necessary condition for this is that the \(n\) traces \(S(\gamma\alpha_k)=c_k\) be integral. Thus the \(\gamma\) still admissible, when multiplied by \(\eta\), give integral products \(\eta\gamma\). We have the theorem: \emph{All the numbers \(\gamma\) that give integral traces \(S(\gamma\alpha)\) for all numbers \(\alpha\) in \(\mathfrak{a}\) form an ideal depending on \(\mathfrak{a}\), which we will denote by \(\mathfrak{i}_{\mathfrak{a}}\).} For if \(\gamma_1\) and \(\gamma_2\) are any two of these numbers, we have
\[S\left((\lambda\gamma_1+\mu\gamma_2)\alpha\right)=S\left(\gamma_1(\lambda\alpha)\right)+S\left(\gamma_2(\mu\alpha)\right).\]
Since \(\lambda\alpha\) and \(\mu\alpha\) belong to \(\mathfrak{a}\), both traces on the right and hence their sum are integral. Moreover, as we have already observed, all the \(\eta\gamma\) are integral.

In particular the ideal \(\mathfrak{i}_{\mathfrak{e}}\) belonging to the unit ideal \(\mathfrak{e}\) consists of all those numbers \(\delta\) in \(\mathfrak{K}\) each of which gives an integral trace \(S(\delta\varepsilon)\) for every integer \(\varepsilon\) of \(\mathfrak{K}\). Now the fact of fundamental \NFolio{FR3}{84}importance is that for any ideal \(\mathfrak{a}\) of \(\mathfrak{K}\) the product \(\mathfrak{a}\cdot\mathfrak{i}_{\mathfrak{a}}\) is independent of \(\mathfrak{a}\) and hence equal to \(\mathfrak{e}\cdot\mathfrak{i}_{\mathfrak{e}}=\mathfrak{i}_{\mathfrak{e}}\). We first show that the product of any number \(\gamma\) in \(\mathfrak{i}_{\mathfrak{a}}\) and any number in \(\mathfrak{a}\) belongs to \(\mathfrak{i}_{\mathfrak{e}}\). It suffices to prove that the \(n\) numbers \(\gamma\alpha_1\), \(\gamma\alpha_2\) \(\cdots\), \(\gamma\alpha_n\) belong to \(\mathfrak{i}_{\mathfrak{e}}\). But if \(\varepsilon\) is any integer of \(\mathfrak{K}\), the \(n\) numbers \(\alpha_k\varepsilon\) too belong to \(\mathfrak{a}\), so that the traces \(S\left(\gamma(\alpha_k\varepsilon)\right)=S\left((\gamma\alpha_k)\varepsilon\right)\) are all integral. When we write the traces in the latter form, this says that the \(n\) numbers \(\gamma\alpha_k\) belong to \(\mathfrak{i}_{\mathfrak{e}}\), as we had to show. On the other hand we have to show that every number \(\delta\) of \(\mathfrak{i}_{\mathfrak{e}}\) belongs to \(\mathfrak{a}\cdot\mathfrak{i}_{\mathfrak{a}}\). Let \(\eta_1\), \(\eta_2\), \(\ldots\), \(\eta_n\) be a basis of the ideal \(\frac{\mathfrak{e}}{\mathfrak{a}}\) reciprocal to \(\mathfrak{a}\). Then for any number \(\alpha\) of \(\mathfrak{a}\) the \(n\) products \(\alpha\eta_1\), \(\alpha\eta_2\), \(\ldots\), \(\alpha\eta_n\) are integral, so that for every \(\delta\) in \(\mathfrak{i}_{\mathfrak{e}}\) the traces \(S\left(\delta(\alpha\eta_k)\right)=S\left((\delta\eta_k)\alpha\right)\) are integral. Thus the products \(\delta\eta_k\) and hence the products of \(\delta\) and all the numbers of \(\frac{\mathfrak{e}}{\mathfrak{a}}\) belong to the ideal \(\mathfrak{i}_{\mathfrak{a}}\). It follows that \(\delta\), that is, every number in \(\mathfrak{i}_{\mathfrak{e}}\), belongs to \(\mathfrak{a}\cdot\mathfrak{i}_{\mathfrak{a}}\). Thus we do indeed have \(\mathfrak{a}\cdot\mathfrak{i}_{\mathfrak{a}}=\mathfrak{i}_{\mathfrak{e}}\). Observe further that the ideal \(\mathfrak{i}_{\mathfrak{e}}\) contains the number 1. By \Go{en-f-FR3-81}{pp. 81} ff. this ideal \(\mathfrak{i}_{\mathfrak{e}}\), which depends on \(\mathfrak{K}\) alone, is therefore the reciprocal of an \emph{integral} ideal \(\mathfrak{d}\) which likewise depends on \(\mathfrak{K}\) alone and which \Sp{Dedekind} calls the ``fundamental ideal'' and \Sp{Hilbert} the ``different'' of the field,
\[\EqKey{en-eq-256-4}\mathfrak{i}_{\mathfrak{e}}=\frac{\mathfrak{e}}{\mathfrak{d}}.\tag{4}\]
We record the theorem: \emph{The product of any ideal \(\mathfrak{a}\) and the corresponding ideal \(\mathfrak{i}_{\mathfrak{a}}\) is independent of \(\mathfrak{a}\). In fact we have the equation}
\[\mathfrak{a}\cdot \mathfrak{i}_{\mathfrak{a}}=\mathfrak{i}_{\mathfrak{e}}\tag{5}\]
\emph{so that for \(\mathfrak{i}_{\mathfrak{a}}\) we have the expression}
\[\EqKey{en-eq-256-6}\mathfrak{i}_{\mathfrak{a}}=\frac{\mathfrak{e}}{\mathfrak{a}\cdot\mathfrak{d}}\tag{6}\]
\emph{where \(\mathfrak{d}\) denotes the different of the field \(\mathfrak{K}\).}

We now define \(n\) numbers \(\gamma_1\), \(\gamma_2\), \(\ldots\), \(\gamma_n\) by prescribing for each \(\gamma_i\) the \(n\) equations
\[\EqKey{en-eq-257-7}\begin{gathered} \gamma_i\alpha_k+\gamma_i'\alpha_k'+\cdots+\gamma_i^{(n-1)}\alpha_k^{(n-1)}=e_{ik},\\ e_{ii}=1,\quad e_{ik}=0,\quad k\neq i. \end{gathered}\tag{7}\]
As we see from its expression as a quotient of determinants\Fn{These are simply the \(n\) quotients of determinants given in \Go{en-eq-254-3}{(3)}.}, the number \(\gamma_i\) belongs to the field \(\mathfrak{K}\) by the theorems on symmetric functions of \((n-1)\) roots of an equation of degree \(n\), or again by the theorems of \GoV{I}{en-f-FR1-378}{I, 378} ff. Further, by \Go{en-eq-257-7}{(7)} the \(n\) numbers \(\gamma_i\) belong to the ideal \(\mathfrak{i}_{\mathfrak{a}}\). Now let \(c_1\), \(c_2\), \(\ldots\), \(c_n\) be the rational integers corresponding by \Go{en-eq-254-1}{(1)} to any number \(\gamma\) in \(\mathfrak{i}_{\mathfrak{a}}\). Then we have simply
\[\gamma=c_1\gamma_1+c_2\gamma_2+\cdots+c_n\gamma_n\tag{8}\]
\NFolio{FR3}{85}a representation of \(\gamma\) that we already found in \Go{en-eq-254-2}{(2)}. This proves the following theorem: \emph{If \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) form a basis of \(\mathfrak{a}\), the numbers \(\gamma_1\), \(\gamma_2\), \(\ldots\), \(\gamma_n\) to be calculated from the \(n\) systems of equations} \Go{en-eq-257-7}{(7)} \emph{give a basis of the corresponding ideal \(\mathfrak{i}_{\mathfrak{a}}\).}

Solving the \(n\) systems \Go{en-eq-257-7}{(7)} for all \(n\) systems of conjugate numbers \(\gamma_i\), \(\gamma_i'\), \(\ldots\), \(\gamma_i^{(n-1)}\) and applying rule \GoV{I}{en-eq-216-3}{(3)} in \GoV{I}{en-f-FR1-66}{I, 66}, we find, on bringing in equation \Go{en-eq-252-17}{(17)} on \Go{en-f-FR3-82}{p. 82}, the following value for the discriminant of the basis just found,
\[\EqKey{en-eq-258-9}|D(\gamma_1, \gamma_2, \ldots, \gamma_n)|=\frac{1}{|D(\alpha_1, \alpha_2, \ldots, \alpha_n)|}=\frac{1}{|\mathbf{D}|\left(N(\mathfrak{a})\right)^{2}}.\tag{9}\]
On the other hand, applying rule \Go{en-eq-252-17}{(17)} on \Go{en-f-FR3-82}{p. 82} to the ideal \(\mathfrak{i}_{\mathfrak{a}}\) and using \Go{en-eq-256-6}{(6)} gives
\[\EqKey{en-eq-258-10}|D(\gamma_1, \gamma_2, \ldots, \gamma_n)|=|\mathbf{D}|\left(N(\mathfrak{i}_{\mathfrak{a}})\right)^{2}=\frac{|\mathbf{D}|}{\left(N(\mathfrak{a})N(\mathfrak{d})\right)^{2}}.\tag{10}\]
Comparing formulas \Go{en-eq-258-9}{(9)} and \Go{en-eq-258-10}{(10)} gives us the theorem: \emph{The norm of the different \(\mathfrak{d}\) of the field equals the absolute value of the fundamental number \(\mathbf{D}\),}
\[\EqKey{en-eq-258-11}N(\mathfrak{d})=|\mathbf{D}|.\tag{11}\]

\Head{\SecKey{1.3-s3}\HeadMark{1.3-h259}{§ 3. Differents of Numbers and the Different of the Field}§ 3. Differents of Numbers and the Different of the Field.}
Let \(\theta\) be a primitive integer of \(\mathfrak{K}\) satisfying the equation with integer coefficients
\[f(x)=a_0x^{n}+a_1x^{n-1}+\cdots+a_n=0\FnM{en15}\tag{1}\]\FnT{en15}{For simplicity in the formulas that follow we denote the leading coefficient by \(a_0\), but take it equal to 1.}By \Go{en-eq-34-7}{(7)} on \Go{en-f-FR3-8}{p. 8} the different of the number \(\theta\) is given by
\[\EqKey{en-eq-260-2}d(\theta)=f'(\theta)\tag{2}\]
It belongs to the number ring \(\mathfrak{O}\) determined by \(\theta\) (cf. \Go{en-f-FR3-53}{p. 53}). We will now use \(\eta\) in general to denote the numbers of the ideal \(\mathfrak{i}_{\mathfrak{e}}\). We may also say that the numbers \(\eta\) are to be those numbers of the field for which the products \(\eta\cdot\mathfrak{d}\) are integral ideals. For if \(\eta\cdot\mathfrak{d}=\mathfrak{g}\) is an integral ideal, we have
\[[\eta]\cdot\mathfrak{d}=\mathfrak{i}_{\mathfrak{e}}\cdot\mathfrak{d}\cdot\mathfrak{g}\]
since \(\mathfrak{i}_{\mathfrak{e}}\cdot\mathfrak{d}=\mathfrak{e}\). Hence \(\eta=\mathfrak{i}_{\mathfrak{e}}\cdot\mathfrak{g}\), so that \(\eta\) belongs to \(\mathfrak{i}_{\mathfrak{e}}\). If on the other hand \(\eta\) belongs to \(\mathfrak{i}_{\mathfrak{e}}\), the product \(\eta\cdot\mathfrak{d}\) is integral since \(\mathfrak{i}_{\mathfrak{e}}\cdot\mathfrak{d}=\mathfrak{e}\).

We now have the important theorem: \emph{Multiplying any number \(\eta\) of the field for which \(\eta\cdot\mathfrak{d}\) is integral by the different \(d(\theta)\) of our primitive integer gives as product a ring element,}
\[\EqKey{en-eq-261-3}\eta\cdot d(\theta)=F(\theta).\tag{3}\]
To prove this we form the polynomial of degree \((n-1)\)
\[\EqKey{en-eq-261-4}F(x)=\eta\frac{f(x)}{x-\theta}+\eta'\frac{f(x)}{x-\theta'}+\cdots+\eta^{(n-1)}\frac{f(x)}{x-\theta^{(n-1)}}\tag{4}\]
\NFolio{FR3}{86}which, when arranged in powers of the variable, certainly has rational coefficients. But now we have
\[\frac{f(x)}{x-\theta}=\frac{f(x)-f(\theta)}{x-\theta}=\sum_{i=1}^{n}a_{i-1}(x^{n-i}+x^{n-i-1}\theta+\cdots+\theta^{n-i})\]
where we are to write for \(\theta\) in turn all \(n\) conjugate numbers \(\theta\), \(\theta'\), \(\ldots\), \(\theta^{(n-1)}\). Substituting in \Go{en-eq-261-4}{(4)} and changing the order of summation, we find further for \(F(x)\)
\[F(x)=\sum_{i=1}^{n}a_{i-1}\left(x^{n-i}S(\eta)+x^{n-i-1}S(\eta\theta)+\cdots+S(\eta\theta^{n-i})\right).\tag{5}\]
Now \(\eta\) belongs to the ideal \(\mathfrak{i}_{\mathfrak{e}}\). Thus all the traces occurring here are rational \Sp{integers}, since the powers of \(\theta\) are integers. Hence \(F(x)\), when arranged in powers of the variable, has integer coefficients throughout. Finally, putting \(x=\theta\) in \Go{en-eq-261-4}{(4)} gives, by \Go{en-eq-260-2}{(2)}, the equation \Go{en-eq-261-3}{(3)} we had to prove.

Since \(\eta\) here may be any number in \(\mathfrak{i}_{\mathfrak{e}}\), the ideal \(d(\theta)\cdot\mathfrak{i}_{\mathfrak{e}}\) consists entirely of ring elements. This ideal, uniquely determined by the ring \(\mathfrak{O}\) and contained in it, is called the ``conductor'' of the ring \(\mathfrak{O}\) and is denoted by \(\mathfrak{f}\). Using \Go{en-eq-256-4}{(4)} on \Go{en-f-FR3-84}{p. 84} we find the theorem: \emph{The different \(d(\theta)\) of the integer \(\theta\) can be written as the product of the different \(\mathfrak{d}\) of the field and the conductor \(\mathfrak{f}\) of the number ring \(\mathfrak{O}\),}
\[\EqKey{en-eq-262-6}d(\theta)=f'(\theta)=\mathfrak{d}\cdot\mathfrak{f}.\tag{6}\]

For any ring element
\[G(\theta)=c_0+c_1\theta+c_2\theta^{2}+\cdots+c_{n-1}\theta^{n-1}\tag{7}\]
we have the equation
\[S\left(\frac{G(\theta)}{f'(\theta)}\right)=c_{n-1}\tag{8}\]
so that this trace is integral. For from equations \GoV{I}{en-eq-113-10}{(10)} and \GoV{I}{en-xq-33-11}{(11)} in \GoV{I}{en-f-FR1-33}{I, 33} it follows that the sum
\[\frac{\theta^{k}}{f'(\theta)}+\frac{\theta'^{k}}{f'(\theta')}+\cdots+\frac{\theta^{(n-1)k}}{f'(\theta^{(n-1)})}\]
has the value 0 or 1 according as \(k\) is one of the numbers 0, 1, 2, \(\ldots\), \(n-2\) or is taken equal to \((n-1)\). We can now prove the following theorem: \emph{The conductor \(\mathfrak{f}\) of the ring \(\mathfrak{O}\) is the greatest common divisor of all ideals \(\mathfrak{a}\) of the field \(\mathfrak{K}\) consisting entirely of numbers of the ring \(\mathfrak{O}\).} Since \(\mathfrak{f}\) itself is one of these ideals, we need only show that \(\mathfrak{f}\) divides every ideal \(\mathfrak{a}\) of the kind in question. Since every number \(\alpha\) in \(\mathfrak{a}\) belongs to the ring, the trace \(S\left(\frac{\alpha}{f'(\theta)}\right)\) is integral. Thus \(\frac{1}{f'(\theta)}\) belongs to the ideal \(\mathfrak{i}_{\mathfrak{a}}=\frac{\mathfrak{e}}{\mathfrak{a}\cdot\mathfrak{d}}\). It follows then from the theorem following \Go{en-eq-250-12}{(12)} on \Go{en-f-FR3-82}{p. 82} that \(\mathfrak{a}\cdot\mathfrak{d}\) is divisible by the principal ideal \NFolio{FR3}{87}\([f'(\theta)]=\mathfrak{d}\cdot\mathfrak{f}\). Thus with an integral ideal \(\mathfrak{g}\) we have the equation
\[\mathfrak{a}\cdot\mathfrak{d}=f'(\theta)\cdot\mathfrak{g}=\mathfrak{f}\cdot\mathfrak{g}\cdot\mathfrak{d}\]
from which \(\mathfrak{a}=\mathfrak{f}\cdot\mathfrak{g}\) follows, as we had to prove.

To derive an important theorem on the differents \(d(\theta)\) of numbers and the different \(\mathfrak{d}\) of the field, we now take \(\theta\) in particular to be a primitive root, in the sense of \Go{en-f-FR3-36}{p. 36}, of any prime ideal \(\mathfrak{p}\) chosen in \(\mathfrak{K}\). Then certainly
\[\EqKey{en-eq-264-9}\zeta=\theta^{N(\mathfrak{p})}-\theta\equiv 0 \pmod{\mathfrak{p}}\tag{9}\]
and the numbers 0, \(\theta\), \(\theta^{2}\), \(\ldots\), \(\theta^{N(\mathfrak{p})-1}\) form a system of representatives for the \(N(\mathfrak{p})\mon{\mathfrak{p}}\) distinct classes of numbers. Without altering congruence \Go{en-eq-264-9}{(9)} or the property of \(\theta\) of being a primitive root of \(\mathfrak{p}\), we may still add to the number \(\theta\) a number divisible by \(\mathfrak{p}\). We make use of this circumstance if \(\zeta\) happens to be divisible also by \(\mathfrak{p}^{2}\). In that case we use in place of \(\theta\) the number \(\theta'=\theta+\beta\), where \(\beta\) is a number divisible by \(\mathfrak{p}\) but not by \(\mathfrak{p}^{2}\)\Fn{By the theorem on \Go{en-f-FR3-22}{p. 22} there are such integers \(\beta\) in \(\mathfrak{K}\).}. Now since \(N(\mathfrak{p})\) is divisible by \(\mathfrak{p}\) and hence \(N(\mathfrak{p})\beta\), \(\beta^{2}\), \(\beta^{3}\), \(\ldots\) by \(\mathfrak{p}^{2}\), we have
\[\theta'^{N(\mathfrak{p})}-\theta'=(\theta+\beta)^{N(\mathfrak{p})}-(\theta+\beta)\equiv(\theta^{N(\mathfrak{p})}-\theta)-\beta\equiv-\beta\not\equiv 0 \pmod{\mathfrak{p}^{2}}.\]
We can therefore choose \(\theta\) so that
\[\EqKey{en-eq-264-10}\zeta=\theta^{N(\mathfrak{p})}-\theta\not\equiv 0 \pmod{\mathfrak{p}^{2}}\tag{10}\]
holds. We may now alter \(\theta\) further \(\mkern-8mu\mon{\mathfrak{p}^{2}}\). If \(p\) is the rational prime corresponding to \(\mathfrak{p}\) and \(\mathfrak{p}^{e}\) the highest power of \(\mathfrak{p}\) dividing \(p\), let \(p=\mathfrak{p}^{e}\cdot\mathfrak{a}\), where \(\mathfrak{a}\) is an ideal not divisible by \(\mathfrak{p}\). Let \(\gamma\) denote a number divisible by \(\mathfrak{p}^{2}\) but coprime to \(\mathfrak{a}\) (cf. \Go{en-f-FR3-22}{p. 22}). We can then by p. 33 determine an integer \(\xi\) to satisfy the congruence
\[\theta'=\theta+\gamma\xi\equiv 0 \pmod{\mathfrak{a}}\tag{11}\]
since \(\gamma\) is coprime to \(\mathfrak{a}\). Thus we can choose a primitive root \(\theta\) of the prime ideal \(\mathfrak{p}\) satisfying \Go{en-eq-264-9}{(9)} and \Go{en-eq-264-10}{(10)} which also satisfies the condition \(\theta\equiv 0 \pmod{\mathfrak{a}}\). Again we may change this number \(\theta\) by a number of the ideal \(\mathfrak{a}\cdot\mathfrak{p}^{2}\) without disturbing any of the properties listed. Thus if \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_n\) form a basis of this ideal, we may replace \(\theta\) by
\[\theta'=\theta+e_1\beta_1+e_2\beta_2+\cdots+e_n\beta_n\]
where the \(e\) are arbitrary rational integers. Finally, as we easily infer from the theorems of \GoV{I}{en-f-FR1-96}{I, 96}, we can choose these numbers \(e\) so that the \(n\) conjugate numbers
\[\theta^{(k)}+e_1\beta_1^{(k)}+e_2\beta_2^{(k)}+\cdots+e_n\beta_n^{(k)},\quad k=0, 1, \ldots, n-1\]
are all distinct\Fn{We need only observe that no two of the \(n\) rows of numbers \(\beta_1^{(k)}\), \(\beta_2^{(k)}\), \(\ldots\), \(\beta_n^{(k)}\) are identical.}. We can therefore choose \(\theta\) both as a primitive number of \(\mathfrak{K}\) divisible by \(\mathfrak{a}\) and as a primitive root of \(\mathfrak{p}\) in such a way that condition \Go{en-eq-264-10}{(10)} as well as congruence \Go{en-eq-264-9}{(9)} holds.

\NFolio{FR3}{88}Now let \(l\) denote a nonnegative rational integer and form the \(\left(N(\mathfrak{p})\right)^{l+1}\) integers of \(\mathfrak{K}\)
\[\EqKey{en-eq-265-12}\gamma_0+\gamma_1\zeta+\gamma_2\zeta^{2}+\cdots+\gamma_l\zeta^{l}\tag{12}\]
by letting the \(\gamma\) independently of one another run through the complete system of residues consisting of the \(N(\mathfrak{p})\mon{\mathfrak{p}}\) incongruent numbers 0, \(\theta\), \(\theta^{2}\), \(\ldots\), \(\theta^{N(\mathfrak{p})-1}\). No two of these numbers are congruent \(\mkern-8mu\mon{\mathfrak{p}^{l+1}}\). For if
\[\gamma_0'+\gamma_1'\zeta+\cdots+\gamma_l'\zeta^{l}\equiv\gamma_0+\gamma_1\zeta+\cdots+\gamma_l\zeta^{l} \quad \ModB{\mon{\mathfrak{p}^{l+1}}}\]
is to hold, this congruence also holds \(\mkern-8mu\mon{\mathfrak{p}}\), and from this by \Go{en-eq-264-9}{(9)} we have the congruence \(\gamma_0'\equiv\gamma_0 \pmod{\mathfrak{p}}\) and hence the equation \(\gamma_0'=\gamma_0\). Since \(\zeta\) is not divisible by \(\mathfrak{p}^{2}\), we then have further
\[\gamma_1'+\gamma_2'\zeta+\cdots+\gamma_l'\zeta^{l-1}\equiv\gamma_1+\gamma_2\zeta+\cdots+\gamma_l\zeta^{l-1} \pmod{\mathfrak{p}^{l}}.\]
Thus if \(l>0\), we find in the same way \(\gamma_1'=\gamma_1\), etc., which proves the asserted incongruence of the \(\left(N(\mathfrak{p})\right)^{l+1}\) numbers \Go{en-eq-265-12}{(12)} \(\mkern-8mu\mon{\mathfrak{p}^{l+1}}\). Since both \(\zeta\) and all the \(\gamma\) are ring elements, we write \(l+1=k\) and record the theorem: \emph{For every positive exponent \(k\) we can represent all the \(N(\mathfrak{p}^{k})\mon{\mathfrak{p}^{k}}\) distinct classes of integers of the field \(\mathfrak{K}\) by numbers of the ring \(\mathfrak{O}\).}

With these facts established we can show \emph{that the conductor \(\mathfrak{f}\) of the number ring \(\mathfrak{O}\) just mentioned is not divisible by the arbitrarily chosen prime ideal \(\mathfrak{p}\).} For this purpose we write
\[N\left(d(\theta)\right)=N(\mathfrak{d}\cdot\mathfrak{f})=p^{h}\cdot a\tag{13}\]
where the rational prime \(p\) corresponding to the prime ideal \(\mathfrak{p}\) divides this norm to the highest power \(p^{h}\), and so \(a\) denotes a rational integer not divisible by \(p\). If \(h=0\), we have already proved that \(\mathfrak{f}\) is not divisible by \(\mathfrak{p}\). If \(h>0\), we bring in the power \(\mathfrak{p}^{eh}\), where \(e\) is given by the equation
\[p=\mathfrak{p}^{e}\cdot\mathfrak{a}\tag{14}\]
already set up above. Now as we know, to every integer \(\omega\) of \(\mathfrak{K}\mon{\mathfrak{p}^{eh}}\) there corresponds a ring element \(F(\theta)\) congruent to it, so that for the resulting integer we have
\[\EqKey{en-eq-266-15}\varphi=\omega-F(\theta)\equiv 0 \pmod{\mathfrak{p}^{eh}}\tag{15}\]
From this number \(\varphi\) we form the integer \(a\varphi\theta^{h}\) and assert that it is divisible by the different \(d(\theta)=f'(\theta)=\mathfrak{d}\cdot\mathfrak{f}\). For we have
\[a\varphi\theta^{h}=\varphi\theta^{h}\frac{N\left(d(\theta)\right)}{p^{h}}=d(\theta)\cdot\frac{N\left(d(\theta)\right)}{d(\theta)}\cdot\frac{\varphi}{\mathfrak{p}^{eh}}\cdot\frac{\theta^{h}}{\mathfrak{a}^{h}}\]
where the second factor on the right is an integer and the last two factors are integral ideals by \Go{en-eq-266-15}{(15)} and \(\theta\equiv 0 \pmod{\mathfrak{a}}\). We therefore write
\[a\varphi\theta^{h}=d(\theta)\cdot\eta\]
where \(\eta\) denotes an integer. Thus \(\eta\cdot\mathfrak{d}\) is an integral ideal, so that by the first theorem of this section the product \(\eta\cdot d(\theta)\), that is, \(a\varphi\theta^{h}\), is a ring element \(G(\theta)\),
\[a\varphi\theta^{h}=G(\theta).\tag{16}\]
\NFolio{FR3}{89}For the product of \(a\theta^{h}\) and the \emph{arbitrary} integer \(\omega\) of \(\mathfrak{K}\) we now find by \Go{en-eq-266-15}{(15)}
\[a\theta^{h}\omega=a\theta^{h}\left(\varphi+F(\theta)\right)=a\theta^{h}F(\theta)+G(\theta).\]
Thus the principal ideal \([a\theta^{h}]\) consists entirely of ring elements, so that by the third theorem of this section the conductor \(\mathfrak{f}\) divides \([a\theta^{h}]\). If then \(\mathfrak{f}\) had the ideal divisor \(\mathfrak{p}\), \(a\theta^{h}\) too would be divisible by \(\mathfrak{p}\). But \(a\) is coprime to \(p\) and thus not divisible by \(\mathfrak{p}\), and \(\theta\) as a primitive root of \(\mathfrak{p}\) is likewise not divisible by \(\mathfrak{p}\). Hence \(\mathfrak{f}\) is not divisible by \(\mathfrak{p}\). This proves \emph{that in \(\mathfrak{K}\) there is a number ring \(\mathfrak{O}\) whose conductor \(\mathfrak{f}\) is not divisible by the arbitrarily chosen prime ideal \(\mathfrak{p}\).}

This fact leads to the very remarkable result \emph{that the different \(\mathfrak{d}\) of the field is not only a common divisor but precisely the greatest common divisor of all the differents \(d(\theta)\) of numbers of our field \(\mathfrak{K}\).} For if this greatest common divisor had at least one further ideal divisor \(\mathfrak{p}\) besides \(\mathfrak{d}\), then by \Go{en-eq-262-6}{(6)} \(\mathfrak{p}\) would divide all the conductors \(\mathfrak{f}\) of \(\mathfrak{K}\). But we have exhibited a conductor \(\mathfrak{f}\) not divisible by \(\mathfrak{p}\). This result contrasts with the situation for the fundamental number \(\mathbf{D}\) of the field \(\mathfrak{K}\) and the discriminants \(D(\theta)\) of its integers \(\theta\). Here, as we said already on \Go{en-f-FR3-57}{p. 57}, we have the fact discovered and deplored by \Sp{Dedekind} that \(\mathbf{D}\) is \emph{not} the greatest common divisor of all the \(D(\theta)\).

We record one more theorem: \emph{The norm of the conductor \(\mathfrak{f}\) equals the square of the index \(J\),}
\[N(\mathfrak{f})=J^{2}.\tag{17}\]
For by \Go{en-eq-35-11}{(11)} on \Go{en-f-FR3-9}{p. 9} and \Go{en-eq-167-3}{(3)} on \Go{en-f-FR3-52}{p. 52} we have
\[|N\left(d(\theta)\right)|=|D(\theta)|=J^{2}\cdot|\mathbf{D}|\]
and hence by \Go{en-eq-262-6}{(6)} on \Go{en-f-FR3-86}{p. 86} and \Go{en-eq-258-11}{(11)} on \Go{en-f-FR3-85}{p. 85}
\[N(\mathfrak{d}\cdot\mathfrak{f})=|\mathbf{D}|N(\mathfrak{f})=|\mathbf{D}|\cdot J^{2}.\]

\Head{\SecKey{1.3-s4}\HeadMark{1.3-h269}{§ 4. Partial Conductors for Prime Numbers and Prime Ideals}§ 4. Partial Conductors for Prime Numbers and Prime Ideals.}
As at the beginning of \Go{en-1.3-s3}{§ 3}, take any number ring \(\mathfrak{O}\). Let the number \(\varphi\) of the field have the property that every product \(\varphi\alpha\) of \(\varphi\) and an arbitrary integer \(\alpha\) of \(\mathfrak{K}\) is a ring element,
\[\EqKey{en-eq-270-1}\varphi\alpha=F(\theta).\tag{1}\]
All numbers \(\varphi\) of this kind form an ideal consisting entirely of ring elements. This last fact is clear, for equation \Go{en-eq-270-1}{(1)} must hold also for \(\alpha=1\), which shows that \(\varphi\) is a ring element. Further, if \(\varphi_1\) and \(\varphi_2\) are two numbers of our kind, then \((\lambda\varphi_1+\mu\varphi_2)\) too is one, where \(\lambda\) and \(\mu\) are any two integers of \(\mathfrak{K}\). For the numbers \(\varphi_1\cdot(\lambda\alpha)\) and \(\varphi_2\cdot(\mu\alpha)\) are ring elements for every \(\alpha\), so that \((\lambda\varphi_1+\mu\varphi_2)\alpha\) too belongs to the ring \(\mathfrak{O}\). Since the ideal in question consists entirely of ring elements, it has the conductor \(\mathfrak{f}\) of \(\mathfrak{O}\) as a divisor. \NFolio{FR3}{90}On the other hand, every number in \(\mathfrak{f}\) multiplied by any integer \(\alpha\) again gives a number in \(\mathfrak{f}\) and hence a ring element, so that every number in \(\mathfrak{f}\) is a number \(\varphi\) of our kind. The ideal in question is therefore equal to \(\mathfrak{f}\). \emph{The conductor of the ring \(\mathfrak{O}\) comprises all those numbers \(\varphi\) each of which, for every integer \(\alpha\) of \(\mathfrak{K}\), gives a ring element as the product \(\varphi\alpha\).}

With \Sp{Öystein Ore} we now make a very important generalization of the concept of the conductor. Let \(p\) be a rational prime and \(\nu\) a positive integer. In place of equation \Go{en-eq-270-1}{(1)} we put the congruence
\[\EqKey{en-eq-271-2}\varphi\alpha\equiv F(\theta) \pmod{p^{\nu}}.\tag{2}\]
Thus \(\varphi\) is now to be a number of the field such that the product \(\varphi\alpha\) of \(\varphi\) and any integer \(\alpha\) of \(\mathfrak{K}\mon{p^{\nu}}\) is congruent to a ring element. Putting \(\alpha=1\), we see that \(\varphi\) itself is an integer. As above, we prove that all numbers \(\varphi\) of this kind again form an ideal, which we will denote by \(\mathfrak{f}_p^{(\nu)}\). Since every number in \(\mathfrak{f}\) obviously satisfies condition \Go{en-eq-271-2}{(2)}, \emph{\(\mathfrak{f}_p^{(\nu)}\) is a divisor of \(\mathfrak{f}\).}

In particular let \(\nu=\iota\), where, as on \Go{en-f-FR3-69}{p. 69}, \(p^{\iota}\) is the highest power of \(p\) dividing the index \(J\) of the number \(\theta\). If \(\varphi\) is any number in \(\mathfrak{f}_p^{(\iota)}\), every product \(\varphi\alpha\mon{p^{\iota}}\) is congruent to a ring element \(F(\theta)\), so that we have an equation
\[\EqKey{en-eq-272-3}\varphi\alpha=F(\theta)+p^{\iota}\eta\tag{3}\]
with \(\eta\) integral. By the first theorem on \Go{en-f-FR3-70}{p. 70}, for every \(\nu>\iota\) we have \(p^{\iota}\eta\mon{p^{\nu}}\) congruent to a ring element \(G(\theta)\). Thus for every number \(\varphi\) in \(\mathfrak{f}_p^{(\iota)}\) and every \(\alpha\) we have from \Go{en-eq-272-3}{(3)} a congruence
\[\varphi\alpha\equiv F(\theta)+G(\theta) \pmod{p^{\nu}}\]
that is, every number \(\varphi\) in \(\mathfrak{f}_p^{(\iota)}\) belongs also to \(\mathfrak{f}_p^{(\nu)}\). Since conversely every number in \(\mathfrak{f}_p^{(\nu)}\) with \(\nu>\iota\) clearly belongs to \(\mathfrak{f}_p^{(\iota)}\) as well, it follows that all the ideals \(\mathfrak{f}_p^{(\iota)}\), \(\mathfrak{f}_p^{(\iota+1)}\), \(\mathfrak{f}_p^{(\iota+2)}\), \(\ldots\) are equal. We denote these equal ideals by \(\mathfrak{f}_p\) and call \(\mathfrak{f}_p\) the ``partial conductor of the ring \(\mathfrak{O}\) corresponding to the prime \(p\).'' \emph{The partial conductor \(\mathfrak{f}_p\) consists of all numbers \(\varphi\) of the field for which each product \(\varphi\alpha\) with an integer \(\alpha\) of the field is congruent} \(\mkern-8mu\mon{p^{\nu}}\) \emph{\((\nu\geqq\iota)\) to a ring element,}
\[\EqKey{en-eq-272-4}\varphi\alpha\equiv F(\theta) \pmod{p^{\nu}},\quad \nu\geqq\iota.\tag{4}\]

As we know, \(p^{\iota}\alpha\) with any integer \(\alpha\mon{p^{\nu}}\) is congruent to a ring element. Thus \(\mathfrak{f}_p\) is a divisor of \(p^{\iota}\) and therefore has only prime ideal divisors that divide \(p\). If \(p\) does not divide the index \(J\), we have \(\iota=0\) and \(p^{\iota}=1\), so that \(\mathfrak{f}_p=\mathfrak{e}\). \emph{The partial conductor \(\mathfrak{f}_p\) can differ from the unit ideal \(\mathfrak{e}\) only if \(p\) is an index divisor.}

If \(p_1\) and \(p_2\) are two distinct prime divisors of the index, the two partial conductors \(\mathfrak{f}_{p_1}\) and \(\mathfrak{f}_{p_2}\) are coprime, for they in turn are divisors of \(p_1^{\iota_1}\) and \(p_2^{\iota_2}\). But since every ideal \(\mathfrak{f}_p\) divides the conductor \(\mathfrak{f}\) of \(\mathfrak{O}\), \NFolio{FR3}{91}\(\mathfrak{f}\) is divisible by the product \(\Pi\mathfrak{f}_p\) of all the partial conductors \(\mathfrak{f}_{p_1}\), \(\mathfrak{f}_{p_2}\), \(\ldots\) corresponding to the distinct prime divisors \(p_1\), \(p_2\), \(\ldots\) of the index. If on the other hand \(\varphi\) is any number in the ideal \(\Pi\mathfrak{f}_p\), then, since \(\varphi\) also belongs to \(\mathfrak{f}_{p_1}\), we have to begin with, for any integer \(\alpha\) of the field, a congruence
\[\varphi\alpha\equiv F_{p_1}(\theta) \pmod{p_1^{\iota_1}}\]
with a ring element \(F_{p_1}(\theta)\) and hence an equation
\[\varphi\alpha=F_{p_1}(\theta)+p_1^{\iota_1}\eta_1\]
with an integer \(\eta_1\). Since \(\varphi\alpha\) is congruent also \(\mkern-8mu\mon{p_2^{\iota_2}}\) to a ring element, the same holds for \(p_1^{\iota_1}\eta_1\) and (since \(p_1^{\iota_1}\) and \(p_2^{\iota_2}\) are coprime) also for \(\eta_1\). From this we deduce an equation
\[\varphi\alpha=F_{p_1,p_2}(\theta)+p_1^{\iota_1}p_2^{\iota_2}\cdot\eta_2\]
with a ring element in the first term and an integer \(\eta_2\) in the second. Continuing the process, we finally find a corresponding equation
\[\varphi\alpha=F_{p_1,p_2,\ldots}(\theta)+p_1^{\iota_1}p_2^{\iota_2}\cdots\eta\]
covering all the distinct prime divisors of the index. The last term is therefore equal to \(J\eta\) and hence is itself a ring element \(G(\theta)\). The equation
\[\varphi\alpha=F_{p_1,p_2,\ldots}(\theta)+G(\theta)\]
shows that every number \(\varphi\) in the ideal \(\Pi\mathfrak{f}_p\) belongs also to the conductor \(\mathfrak{f}\). Thus we have the theorem: \emph{The conductor \(\mathfrak{f}\) of the ring \(\mathfrak{O}\) equals the product of all the partial conductors corresponding to the distinct prime divisors of the index \(J\),}
\[\EqKey{en-eq-274-5}\mathfrak{f}=\mathfrak{f}_{p_1}\cdot\mathfrak{f}_{p_2}\cdot\mathfrak{f}_{p_3}\cdots.\tag{5}\]

Further let \(\mathfrak{p}\) be a prime ideal divisor of \(p\) and \(\mathfrak{p}^{e}\) the highest power of it dividing \(p\). We put \(p=\mathfrak{p}^{e}\cdot\mathfrak{q}\), so that \(\mathfrak{q}\) is not divisible by \(\mathfrak{p}\). All numbers \(\varphi\) of the field for which, given any integers \(\alpha\) of \(\mathfrak{K}\), we have congruences
\[\varphi\alpha\equiv F(\theta) \pmod{\mathfrak{p}^{\nu}}\tag{6}\]
with ring elements \(F(\theta)\) again form an integral ideal \(\mathfrak{f}_{\mathfrak{p}}^{(\nu)}\), as we can prove just as above. Here all the ideals \(\mathfrak{f}_{\mathfrak{p}}^{(\nu)}\) are equal from \(\nu=e\iota\) on,
\[\EqKey{en-eq-275-7}\mathfrak{f}_{\mathfrak{p}}^{(\nu)}=\mathfrak{f}_{\mathfrak{p}}^{(e\iota)},\quad \nu\geqq e\iota.\tag{7}\]
To show this, we choose an integer \(\beta\) divisible by \(\mathfrak{p}^{\nu}\) but coprime to \(\mathfrak{q}\), as is possible by the theorem on \Go{en-f-FR3-22}{p. 22}. By \Go{en-f-FR3-33}{p. 33} we can then determine an integer \(\xi\) so that
\[\omega=1+\beta\xi\equiv 0 \pmod{\mathfrak{q}^{\iota}}\]
holds and hence the integer \(\omega\) satisfies the two conditions
\[\EqKey{en-eq-275-8}\omega\equiv 1 \pmod{\mathfrak{p}^{\nu}},\quad \omega\equiv 0 \pmod{\mathfrak{q}^{\iota}}.\tag{8}\]
Now if \(\varphi\) is a number in \(\mathfrak{f}_{\mathfrak{p}}^{(e\iota)}\), we have an equation
\[\varphi\alpha=F(\theta)+\zeta\tag{9}\]
\NFolio{FR3}{92}where \(\zeta\) is an integer divisible by \(\mathfrak{p}^{e\iota}\). If we multiply by \(\omega\), then by the second congruence \Go{en-eq-275-8}{(8)} \(\omega\zeta\) is an integer divisible by \(p^{\iota}\) and hence a number \(p^{\iota}\eta\) with \(\eta\) integral. But by the first congruence \Go{en-eq-275-8}{(8)} we have
\[\varphi\alpha\equiv F(\theta)+p^{\iota}\eta \pmod{\mathfrak{p}^{\nu}}.\tag{10}\]
Now \(p^{\iota}\eta\mon{\mathfrak{p}^{\nu}}\) is congruent to a ring element. Thus every number \(\varphi\) in \(\mathfrak{f}_{\mathfrak{p}}^{(e\iota)}\) belongs also to the ideal \(\mathfrak{f}_{\mathfrak{p}}^{(\nu)}\). That conversely all the numbers in \(\mathfrak{f}_{\mathfrak{p}}^{(\nu)}\) for \(\nu>e\iota\) also belong to the ideal \(\mathfrak{f}_{\mathfrak{p}}^{(e\iota)}\) is again self-evident. This proves equation \Go{en-eq-275-7}{(7)}.

We denote the equal ideals \(\mathfrak{f}_{\mathfrak{p}}^{(e\iota)}\), \(\mathfrak{f}_{\mathfrak{p}}^{(e\iota+1)}\), \(\ldots\) simply by \(\mathfrak{f}_{\mathfrak{p}}\) and call \(\mathfrak{f}_{\mathfrak{p}}\) ``the partial conductor of the ring \(\mathfrak{O}\) corresponding to the prime ideal \(\mathfrak{p}\).'' \emph{Thus for any number \(\varphi\) in \(\mathfrak{f}_{\mathfrak{p}}\) and every integer \(\alpha\) we have a congruence}
\[\EqKey{en-eq-276-11}\varphi\alpha\equiv F(\theta) \pmod{\mathfrak{p}^{\nu}},\quad \nu\geqq e\iota\tag{11}\]
\emph{however large we may choose the exponent \(\nu\), and the partial conductor \(\mathfrak{f}_{\mathfrak{p}}\) comprises all the numbers \(\varphi\) of the field of this kind.}

If \(p\) is the prime corresponding to \(\mathfrak{p}\), we see at once from \Go{en-eq-272-4}{(4)} that \(\mathfrak{f}_{\mathfrak{p}}\) is a divisor of \(\mathfrak{f}_p\). \emph{Thus the partial conductor \(\mathfrak{f}_{\mathfrak{p}}\) can differ from the unit ideal only if \(\mathfrak{p}\) is an index divisor.}

If \(\psi\) is any number in \(\mathfrak{p}^{e\iota}\) and \(\alpha\) any integer of the field, we have
\[\psi\alpha\equiv 0 \pmod{\mathfrak{p}^{e\iota}}.\tag{12}\]
Taking \(\beta\) in the same sense as before, we can choose an integer \(\xi\) so that the congruences
\[\left\{\begin{aligned} \psi\alpha+\beta\xi\equiv\psi\alpha&\equiv 0 \pmod{\mathfrak{p}^{e\iota}},\\ \psi\alpha+\beta\xi&\equiv 0 \pmod{\mathfrak{q}^{\iota}} \end{aligned}\right.\tag{13}\]
hold. Then \((\psi\alpha+\beta\xi)\) is divisible by \(p^{\iota}\), hence \(\psi\alpha+\beta\xi=p^{\iota}\eta\) with \(\eta\) integral, and so it is congruent modulo \(p^{\nu}\) to a ring element \(G(\theta)\),
\[\psi\alpha\equiv\psi\alpha+\beta\xi\equiv G(\theta) \pmod{\mathfrak{p}^{\nu}}.\]
Thus every number of \(\mathfrak{p}^{e\iota}\) belongs to the ideal \(\mathfrak{f}_{\mathfrak{p}}\), \emph{so that the partial conductor \(\mathfrak{f}_{\mathfrak{p}}\) is a divisor of \(\mathfrak{p}^{e\iota}\) and hence a power of \(\mathfrak{p}\).} We express the result by the equation
\[\EqKey{en-eq-278-14}\mathfrak{f}_{\mathfrak{p}}=\mathfrak{p}^{\tau},\quad \tau\leqq e\iota.\tag{14}\]

\Head{\SecKey{1.3-s5}\HeadMark{1.3-h279}{§ 5. Residue Bases for Powers of Prime Ideals and Their Products}§ 5. Residue Bases for Powers of Prime Ideals and Their Products.}
Before we put these results to further use, we must consider an intermediate question. Let \(\mathfrak{p}\) be a prime ideal divisor of degree \(g\) of the rational prime \(p\), and let \(r\geqq 0\) and \(s>0\) be rational integers. Suppose we are given in \(\varrho_1\), \(\varrho_2\), \(\ldots\), \(\varrho_{(r)}\) a system of representatives for the incongruent classes \(\mkern-8mu\mon{\mathfrak{p}^{r}}\) of integers of \(\mathfrak{K}\), so that
\[(r)=N(\mathfrak{p}^{r})=p^{gr}\]
\NFolio{FR3}{93}holds. Further let \(\sigma_1\), \(\sigma_2\), \(\ldots\), \(\sigma_{(s)}\) be a system of representatives of all the incongruent classes \(\mkern-8mu\mon{\mathfrak{p}^{r+s}}\) of numbers in the ideal \(\mathfrak{p}^{r}\). For a given integer \(\alpha\) of \(\mathfrak{K}\) we have
\[\alpha=\varrho_i+\beta\tag{1}\]
where \(\varrho_i\) denotes a particular one of the representatives \(\varrho\) and \(\beta\) is a number in \(\mathfrak{p}^{r}\). For \(\beta\) we have an equation
\[\beta=\sigma_k+\gamma\tag{2}\]
where \(\sigma_k\) denotes a particular one of the representatives \(\sigma\) and \(\gamma\) a number in \(\mathfrak{p}^{r+s}\). For \(\alpha\) it follows that
\[\alpha=\varrho_i+\sigma_k+\gamma\equiv\varrho_i+\sigma_k \pmod{\mathfrak{p}^{r+s}}.\tag{3}\]
If the congruence
\[\varrho_i+\sigma_k\equiv\varrho_l+\sigma_m \pmod{\mathfrak{p}^{r+s}}\]
is to hold, it follows, since \(\sigma\equiv 0 \pmod{\mathfrak{p}^{r}}\) for all the representatives of the second system, that \(\varrho_i\equiv\varrho_l \pmod{\mathfrak{p}^{r}}\), hence \(\varrho_i=\varrho_l\) and \(\sigma_k\equiv\sigma_m \pmod{\mathfrak{p}^{r+s}}\). The last congruence shows that we also have \(\sigma_k=\sigma_m\). The \((r)\cdot(s)\) sums \((\varrho_i+\sigma_k)\) of one number \(\varrho\) and one number \(\sigma\) form a complete system of residues \(\mkern-8mu\mon{\mathfrak{p}^{r+s}}\). We therefore have
\[(r)\cdot(s)=p^{gr}\cdot(s)=p^{g(r+s)},\quad (s)=p^{gs}\]
\emph{so that the numbers of the ideal \(\mathfrak{p}^{r}\) fall} \(\mkern-8mu\mon{\mathfrak{p}^{r+s}}\) \emph{into \(N(\mathfrak{p}^{s})=p^{gs}\) incongruent classes.}

Let \(\beta_1\) be a number in \(\mathfrak{p}^{r}\) not divisible by \(\mathfrak{p}^{r+1}\). Then the \(p\) numbers
\[\EqKey{en-eq-281-4}c_1\beta_1,\quad c_1=0, 1, 2, \ldots, p-1\tag{4}\]
are incongruent \(\mkern-8mu\mon{\mathfrak{p}^{r+1}}\). For if two of them were congruent, we should find a number \(c_i\beta_1\) divisible by \(\mathfrak{p}^{r+1}\), where \(c_i\) belongs to the sequence 1, 2, \(\ldots\), \(p-1\). Then \(c_i\) would be divisible by \(\mathfrak{p}\) and hence by \(p\), which is not the case. On the other hand, since \(\beta_1\) is divisible by \(\mathfrak{p}^{r}\), every product of a rational integer and \(\beta_1\mon{\mathfrak{p}^{r+1}}\) is congruent to a number \Go{en-eq-281-4}{(4)}. If \(g>1\), the \(p\) numbers \Go{en-eq-281-4}{(4)} do not yet exhaust all the classes \(\mkern-8mu\mon{\mathfrak{p}^{r+1}}\) of the ideal \(\mathfrak{p}^{r}\). Thus there is a further number \(\beta_2\) in \(\mathfrak{p}^{r}\) congruent to none of the numbers \Go{en-eq-281-4}{(4)} and hence not even to \(0\mon{\mathfrak{p}^{r+1}}\). Then the \(p^{2}\) numbers
\[\EqKey{en-eq-281-5}c_1\beta_1+c_2\beta_2,\quad c_1, c_2=0, 1, 2, \ldots, p-1\tag{5}\]
are all incongruent \(\mkern-8mu\mon{\mathfrak{p}^{r+1}}\). For if we had
\[c_1'\beta_1+c_2'\beta_2\equiv c_1\beta_1+c_2\beta_2 \pmod{\mathfrak{p}^{r+1}}\]
it would follow that
\[\EqKey{en-eq-281-6}(c_2'-c_2)\beta_2\equiv(c_1-c_1')\beta_1 \pmod{\mathfrak{p}^{r+1}}.\tag{6}\]
If \(c_2'\neq c_2\), then \((c_2'-c_2)\) would not be divisible by \(p\), and there would then be a rational integer \(a\) satisfying the congruence
\[a(c_2'-c_2)\equiv 1 \pmod{p}.\]
Multiplying by the number \(\beta_2\) divisible by \(\mathfrak{p}^{r}\) gives
\[a(c_2'-c_2)\beta_2\equiv\beta_2\equiv a(c_1-c_1')\beta_1 \pmod{\mathfrak{p}^{r+1}}.\]
Thus \(\beta_2\) would be congruent to the product of a rational integer and \(\beta_1\), and hence also congruent to one of the \(p\) numbers \Go{en-eq-281-4}{(4)} \(\mkern-8mu\mon{\mathfrak{p}^{r+1}}\), \NFolio{FR3}{94}contrary to our assumption about \(\beta_2\). Thus \(c_2'=c_2\), and then by \Go{en-eq-281-6}{(6)} also \(c_1'=c_1\), so that the \(p^{2}\) numbers \Go{en-eq-281-5}{(5)} are indeed all incongruent \(\mkern-8mu\mon{\mathfrak{p}^{r+1}}\). If \(g>2\), there is a further number \(\beta_3\) in \(\mathfrak{p}^{r}\) congruent \(\mkern-8mu\mon{\mathfrak{p}^{r+1}}\) to none of the numbers \Go{en-eq-281-5}{(5)} and hence not even to 0. Repeating the argument just given, we find that the \(p^{3}\) numbers
\[c_1\beta_1+c_2\beta_2+c_3\beta_3,\quad c_1, c_2, c_3=0, 1, 2, \ldots, p-1\]
are all incongruent \(\mkern-8mu\mon{\mathfrak{p}^{r+1}}\). Continuing in this way, we construct a system of \(g\) numbers \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_g\) of the ideal \(\mathfrak{p}^{r}\) such that all \(p^{g}\) numbers of the ideal \(\mathfrak{p}^{r}\)
\[\EqKey{en-eq-281-7}c_1\beta_1+c_2\beta_2+\cdots+c_g\beta_g,\quad c_1, c_2, \ldots, c_g=0, 1, 2, \ldots, p-1\tag{7}\]
are incongruent \(\mkern-8mu\mon{\mathfrak{p}^{r+1}}\) and thus form a system of representatives for the numbers of \(\mathfrak{p}^{r}\mon{\mathfrak{p}^{r+1}}\). We call this system \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_g\) a ``residue basis for the ideal \(\mathfrak{p}^{r}\mon{\mathfrak{p}^{r+1}}\)''\Fn{\Sp{Öystein Ore} says ``fundamental system'' in place of ``residue basis.''}. Thus we have the theorem.

\emph{For every number \(\alpha\) of the ideal \(\mathfrak{p}^{r}\) we have in the residue basis \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_g\) of \(\mathfrak{p}^{r}\mon{\mathfrak{p}^{r+1}}\) a congruence}
\[\EqKey{en-eq-282-8}\alpha\equiv c_1\beta_1+c_2\beta_2+\cdots+c_g\beta_g \pmod{\mathfrak{p}^{r+1}}\tag{8}\]
\emph{where the \(c\) are definite rational integers of the sequence 0, 1, 2, \(\ldots\), \(p-1\), or, as we may also say, where the \(c\) are} \(\mkern-8mu\mon{p}\) \emph{uniquely determined}\Fn{Changing \(c\mon{p}\) changes \(c\beta\mon{\mathfrak{p}^{r+1}}\).}.

The following theorem is immediately clear: \emph{Any \(g\) numbers \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_g\) of \(\mathfrak{p}^{r}\) form a residue basis for \(\mathfrak{p}^{r}\)} \(\mkern-8mu\mon{\mathfrak{p}^{r+1}}\) \emph{if the congruence}
\[c_1\beta_1+c_2\beta_2+\cdots+c_g\beta_g\equiv 0 \pmod{\mathfrak{p}^{r+1}}\tag{9}\]
\emph{can be satisfied in rational integers \(c\) only by taking \(c\equiv 0 \pmod{p}\) throughout.} For then the \(p^{g}\) numbers \Go{en-eq-281-7}{(7)} formed with these \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_g\) are all incongruent \(\mkern-8mu\mon{\mathfrak{p}^{r+1}}\), so that for every \(\alpha\) in \(\mathfrak{p}^{r}\) a congruence \Go{en-eq-282-8}{(8)} holds. A further simple consequence is this: \emph{If \(\mathfrak{p}^{t}\) is the highest power of the prime ideal \(\mathfrak{p}\) dividing an integer \(\gamma\), then the \(g\) numbers \(\beta_1\gamma\), \(\beta_2\gamma\), \(\ldots\), \(\beta_g\gamma\) form a residue basis for \(\mathfrak{p}^{r+t}\)} \(\mkern-8mu\mon{\mathfrak{p}^{r+t+1}}\) \emph{if \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_g\) form a residue basis for \(\mathfrak{p}^{r}\)} \(\mkern-8mu\mon{\mathfrak{p}^{r+1}}\)\emph{.} For the \(g\) numbers \(\beta_1\gamma\), \(\beta_2\gamma\), \(\ldots\), \(\beta_g\gamma\) all belong to the ideal \(\mathfrak{p}^{r+t}\). But if the congruence
\[c_1\beta_1\gamma+c_2\beta_2\gamma+\cdots+c_g\beta_g\gamma\equiv 0 \pmod{\mathfrak{p}^{r+t+1}}\]
is to hold, then, since \(\mathfrak{p}^{t}\) is the highest power occurring as a factor in \(\gamma\), it follows that
\[c_1\beta_1+c_2\beta_2+\cdots+c_g\beta_g\equiv 0 \pmod{\mathfrak{p}^{r+1}}\]
thus we must have \(c\equiv 0 \pmod{p}\) throughout.

We now extend the concept of a residue basis a little further. Let \(\mathfrak{p}^{e}\) be the highest power of the prime ideal \(\mathfrak{p}\) dividing \(p\). \emph{We will call a system of \(eg\) numbers \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_{eg}\) in \(\mathfrak{p}^{r}\) a residue basis for \(\mathfrak{p}^{r}\)} \(\mkern-8mu\mon{\mathfrak{p}^{r+e}}\) \emph{if the congruence}
\[\EqKey{en-eq-284-10}c_1\beta_1+c_2\beta_2+\cdots+c_{eg}\beta_{eg}\equiv 0 \pmod{\mathfrak{p}^{r+e}}\tag{10}\]
\NFolio{FR3}{95}\emph{can hold for rational integers \(c\) only when \(c\equiv 0 \pmod{p}\) throughout}\Fn{Observe at once that a change in one \(c\mon{p}\) entails a change in \(c\beta\mon{\mathfrak{p}^{r+e}}\).}. It is easy to form such a basis. For we choose the \(e\) bases
\[\left\{\begin{array}{rlll} \beta_1, \beta_2, \ldots, \beta_g & \text{for} & \mathfrak{p}^{r} & \pmod{\mathfrak{p}^{r+1}},\\ \beta_{g+1}, \beta_{g+2}, \ldots, \beta_{2g} & \text{for} & \mathfrak{p}^{r+1} & \pmod{\mathfrak{p}^{r+2}},\\ \hdotsfor{4},\\ \beta_{(e-1)g+1}, \ldots, \beta_{eg} & \text{for} & \mathfrak{p}^{r+e-1} & \pmod{\mathfrak{p}^{r+e}}. \end{array}\right.\tag{11}\]
Then \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_{eg}\) form a residue basis for \(\mathfrak{p}^{r}\mon{\mathfrak{p}^{r+e}}\). For if congruence \Go{en-eq-284-10}{(10)} is to hold for these \(\beta\), we also have, since \(e\geqq 1\),
\[\EqKey{en-eq-284-12}c_1\beta_1+c_2\beta_2+\cdots+c_g\beta_g\equiv 0 \pmod{\mathfrak{p}^{r+1}}\tag{12}\]
so that the \(g\) numbers \(c_1\), \(c_2\), \(\ldots\), \(c_g\) are divisible by \(p\). The sum on the left in \Go{en-eq-284-12}{(12)} is then even divisible by \(\mathfrak{p}^{r+e}\), so that we can drop the first \(g\) terms in \Go{en-eq-284-10}{(10)}. From congruence \Go{en-eq-284-10}{(10)} thus shortened we then have
\[\EqKey{en-eq-284-13}c_{g+1}\beta_{g+1}+\cdots+c_{2g}\beta_{2g}\equiv 0 \pmod{\mathfrak{p}^{r+2}}\tag{13}\]
so that all the numbers \(c_{g+1}\), \(\ldots\), \(c_{2g}\) too are divisible by \(p\), and thus congruence \Go{en-eq-284-13}{(13)} holds also \(\mkern-8mu\mon{\mathfrak{p}^{r+e}}\). Continuing the argument, we see that in \Go{en-eq-284-10}{(10)} all the \(c\) must be divisible by \(p\). It now follows immediately that for any such residue basis \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_{eg}\) the \(p^{eg}\) numbers
\[c_1\beta_1+c_2\beta_2+\cdots+c_{eg}\beta_{eg},\quad c_1, c_2, \ldots, c_{eg}=0, 1, 2, \ldots, p-1\tag{14}\]
are all incongruent \(\mkern-8mu\mon{\mathfrak{p}^{r+e}}\) and thus form a complete system of residues for \(\mathfrak{p}^{r}\mon{\mathfrak{p}^{r+e}}\). \emph{For every number \(\alpha\) of the ideal \(\mathfrak{p}^{r}\) we have in a residue basis \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_{eg}\) for \(\mathfrak{p}^{r}\mon{\mathfrak{p}^{r+e}}\) a congruence}
\[\EqKey{en-eq-284-15}\alpha\equiv c_1\beta_1+c_2\beta_2+\cdots+c_{eg}\beta_{eg} \pmod{\mathfrak{p}^{r+e}}\tag{15}\]
\emph{where the \(c\) are definite numbers of the system 0, 1, 2, \(\ldots\), \(p-1\) or, as we may also say, are uniquely determined \(\mkern-8mu\mon{p}\).}

Since \(\mathfrak{p}^{e}\) is the highest power of the prime ideal \(\mathfrak{p}\) dividing \(p\), we have as a corollary \emph{that if the \(eg\) numbers \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_{eg}\) form a residue basis for \(\mathfrak{p}^{r}\)} \(\mkern-8mu\mon{\mathfrak{p}^{r+e}}\), \emph{then in \(\beta_1p^{t}\), \(\beta_2p^{t}\), \(\ldots\), \(\beta_{eg}p^{t}\) we have a residue basis for the ideal \(\mathfrak{p}^{r+te}\)} \(\mkern-8mu\mon{\mathfrak{p}^{r+(t+1)e}}\). The proof is exactly the same as above for the corresponding theorem on the residue basis \(\beta_1\gamma\), \(\beta_2\gamma\), \(\ldots\), \(\beta_g\gamma\) considered there.

To this we may add the following theorem: \emph{In the residue basis \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_{eg}\) for \(\mathfrak{p}^{r}\)} \(\mkern-8mu\mon{\mathfrak{p}^{r+e}}\) \emph{every number \(\alpha\) of the ideal \(\mathfrak{p}^{r}\) satisfies, with respect to the modulus \(\mathfrak{p}^{\nu}\) with arbitrarily large exponent \(\nu\), a congruence}
\[\EqKey{en-eq-286-16}\alpha\equiv C_1\beta_1+C_2\beta_2+\cdots+C_{eg}\beta_{eg} \pmod{\mathfrak{p}^{\nu}}\tag{16}\]
\emph{with rational integers \(C\).} For by \Go{en-eq-284-15}{(15)} we have first of all for \(\alpha\) an equation
\[\EqKey{en-eq-286-17}\alpha=c_1\beta_1+c_2\beta_2+\cdots+c_{eg}\beta_{eg}+\alpha_1\tag{17}\]
where here and in what follows the \(c\) are rational integers and \(\alpha_1\) belongs to the \NFolio{FR3}{96}ideal \(\mathfrak{p}^{r+e}\). But for this ideal we have in \(p\beta_1\), \(p\beta_2\), \(\ldots\), \(p\beta_{eg}\) a residue basis \(\mkern-8mu\mon{\mathfrak{p}^{r+2e}}\), so that for \(\alpha_1\) we have an equation
\[\alpha_1=c_1'p\beta_1+c_2'p\beta_2+\cdots+c_{eg}'p\beta_{eg}+\alpha_2\]
with a number \(\alpha_2\) in \(\mathfrak{p}^{r+2e}\). To represent this number \(\alpha_2\) we use the residue basis \(p^{2}\beta_1\), \(p^{2}\beta_2\), \(\ldots\), \(p^{2}\beta_{eg}\) for \(\mathfrak{p}^{r+2e}\mon{\mathfrak{p}^{r+3e}}\) and proceed in this way until we come to the equation
\[\alpha_t=c_1^{(t)}p^{t}\beta_1+c_2^{(t)}p^{t}\beta_2+\cdots+c_{eg}^{(t)}p^{t}\beta_{eg}+\alpha_{t+1}\]
with a number \(\alpha_{t+1}\) in the ideal \(\mathfrak{p}^{r+(t+1)e}\). Thus adding all these equations from \Go{en-eq-286-17}{(17)} on gives the congruence
\[\alpha\equiv C_1\beta_1+C_2\beta_2+\cdots+C_{eg}\beta_{eg} \pmod{\mathfrak{p}^{r+(t+1)e}}\]
where the rational integer coefficients \(C\) are given by
\[C_k=c_k+c_k'p+c_k''p^{2}+\cdots+c_k^{(t)}p^{t},\quad k=1, 2, \ldots, eg.\]
We now need only choose \(t\) so large that \(r+(t+1)e\geqq\nu\), and we have congruence \Go{en-eq-286-16}{(16)}.

We extend the foregoing discussion further to products of powers of distinct prime ideal divisors of \(p\). Let the decomposition of the prime \(p\) in the field \(\mathfrak{K}\) be
\[p=\mathfrak{p}_1^{e_1}\cdot\mathfrak{p}_2^{e_2}\cdots\mathfrak{p}_{\lambda}^{e_{\lambda}}\tag{18}\]
where, if \(g_k\) is the degree of \(\mathfrak{p}_k\), we have the equations
\[N(\mathfrak{p}_k)=p^{g_k},\quad N(p)=p^{n},\quad n=\sum_{k=1}^{\lambda}e_kg_k\tag{19}\]
with \(n\) denoting the degree of the field. Let an ideal \(\mathfrak{a}\) be given by
\[\mathfrak{a}=\mathfrak{p}_1^{r_1}\cdot\mathfrak{p}_2^{r_2}\cdots\mathfrak{p}_{\lambda}^{r_{\lambda}},\tag{20}\]
where the \(r\) are any nonnegative rational integers. For each of the \(\lambda\) indices \(k\) we form a residue basis \(\beta_1^{(k)}\), \(\beta_2^{(k)}\), \(\ldots\), \(\beta_{e_kg_k}^{(k)}\) for the ideal \(\mathfrak{p}_k^{r_k}\mon{\mathfrak{p}_k^{r_k+e_k}}\). By \(\gamma_k\) we mean a number not divisible by \(\mathfrak{p}_k\) but divisible by all the \((\lambda-1)\) other powers \(\mathfrak{p}_i^{r_i+e_i}\). All \(n\) numbers
\[\EqKey{en-eq-287-21}\gamma_k\beta_1^{(k)}, \gamma_k\beta_2^{(k)}, \ldots, \gamma_k\beta_{e_kg_k}^{(k)},\quad k=1, 2, \ldots, \lambda\tag{21}\]
then belong to the ideal \(\mathfrak{a}\). \emph{Now a congruence}
\[\EqKey{en-eq-287-22}\sum_{k=1}^{\lambda}\left(c_1^{(k)}\gamma_k\beta_1^{(k)}+c_2^{(k)}\gamma_k\beta_2^{(k)}+\cdots+c_{e_kg_k}^{(k)}\gamma_k\beta_{e_kg_k}^{(k)}\right)\equiv 0 \pmod{p\cdot\mathfrak{a}}\tag{22}\]
\emph{with rational integers \(c\) can hold only if all the \(c\) are divisible by \(p\).} For since \(p\cdot\mathfrak{a}\) is divisible by \(\mathfrak{p}_i^{r_i+e_i}\) for each index \(i\), congruence \Go{en-eq-287-22}{(22)} also holds \(\mkern-8mu\mon{\mathfrak{p}_i^{r_i+e_i}}\). By our choice of the numbers \(\gamma\), congruence \Go{en-eq-287-22}{(22)} taken with this modulus reduces, on canceling the factor \(\gamma_i\) coprime to the modulus, to
\[c_1^{(i)}\beta_1^{(i)}+c_2^{(i)}\beta_2^{(i)}+\cdots+c_{e_ig_i}^{(i)}\beta_{e_ig_i}^{(i)}\equiv 0 \pmod{\mathfrak{p}_i^{r_i+e_i}}.\]
\NFolio{FR3}{97}By the theorems already proved, the numbers \(c_1^{(i)}\), \(c_2^{(i)}\), \(\ldots\), \(c_{e_ig_i}^{(i)}\) are thus indeed divisible by \(p\) for all indices \(i=1,\penalty300  2,\penalty300  \ldots,\penalty300  \lambda\).

We will now call any system of \(n\) numbers \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_n\) of the ideal \(\mathfrak{a}\) a ``residue basis for \(\mathfrak{a}\mon{p\cdot\mathfrak{a}}\)'' if the congruence
\[c_1\beta_1+c_2\beta_2+\cdots+c_n\beta_n\equiv 0 \pmod{p\cdot\mathfrak{a}}\]
can hold for rational integers \(c\) only when all the \(c\) are divisible by \(p\). Such systems of \(n\) numbers exist in \(\mathfrak{a}\), for we exhibited one in \Go{en-eq-287-21}{(21)}. Again we infer at once that no two of the \(p^{n}\) numbers
\[c_1\beta_1+c_2\beta_2+\cdots+c_n\beta_n,\quad c_1, c_2, \ldots, c_n=0, 1, 2, \ldots, (p-1)\tag{23}\]
of the ideal \(\mathfrak{a}\) are congruent \(\mkern-8mu\mon{p\cdot\mathfrak{a}}\), and that we can therefore use these numbers as representatives of the \(N(p)=p^{n}\) incongruent classes into which the numbers of \(\mathfrak{a}\mon{p\cdot\mathfrak{a}}\) fall. We thus have the theorem: \emph{For every number \(\alpha\) in \(\mathfrak{a}\) we have in a residue basis \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_n\) of this ideal} \(\mkern-8mu\mon{p\cdot\mathfrak{a}}\) \emph{a congruence}
\[\EqKey{en-eq-288-24}\alpha\equiv c_1\beta_1+c_2\beta_2+\cdots+c_n\beta_n, \pmod{p\cdot\mathfrak{a}}\tag{24}\]
\emph{with rational integer coefficients \(c\) determined} \(\mkern-8mu\mon{p}\)\emph{.}

As above we can add the following theorem: \emph{Given a residue basis \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_n\) for the ideal \(\mathfrak{a}\)} \(\mkern-8mu\mon{p\cdot\mathfrak{a}}\)\emph{, we have for every number \(\alpha\) in \(\mathfrak{a}\), with respect to the modulus \(p^{\nu}\) with arbitrarily high exponent \(\nu\), a congruence}
\[\EqKey{en-eq-289-25}\alpha\equiv C_1\beta_1+C_2\beta_2+\cdots+C_n\beta_n \pmod{p^{\nu}}\tag{25}\]
\emph{with rational integer coefficients \(C\).} For from \Go{en-eq-288-24}{(24)} we have to begin with an equation for \(\alpha\),
\[\EqKey{en-eq-289-26}\alpha=c_1\beta_1+c_2\beta_2+\cdots+c_n\beta_n+p\alpha_1\tag{26}\]
where here and in what follows the \(c\) denote rational integers and \(\alpha_1\) is a number in \(\mathfrak{a}\). Thus for this number \(\alpha_1\) we have an equation
\[\alpha_1=c_1'\beta_1+c_2'\beta_2+\cdots+c_n'\beta_n+p\alpha_2\]
where \(\alpha_2\) too belongs to \(\mathfrak{a}\). We write \(\alpha_2\) in the same way and continue down to an equation
\[\alpha_t=c_1^{(t)}\beta_1+c_2^{(t)}\beta_2+\cdots+c_n^{(t)}\beta_n+p\alpha_{t+1}.\]
To \Go{en-eq-289-26}{(26)} we add all the following equations after multiplying them by \(p\), \(p^{2}\), \(\ldots\), \(p^{t}\) respectively. Using the notation \(C_k\) in the same sense as on \Go{en-f-FR3-95}{pp. 95} ff., we find
\[\alpha=C_1\beta_1+C_2\beta_2+\cdots+C_n\beta_n+p^{t+1}\alpha_{t+1},\]
and hence, provided only that we choose \(t\geqq\nu-1\), we have a congruence \Go{en-eq-289-25}{(25)}.

\Head{\SecKey{1.3-s6}\HeadMark{1.3-h290}{§ 6. Decomposition of the Partial Conductor f\_p into Prime Ideals}§ 6. Decomposition of the Partial Conductor \(\mathfrak{f}_p\) into Prime Ideals.}
We return now to the decomposition \Go{en-eq-217-1}{(1)} on \Go{en-f-FR3-70}{p. 70} and the discussion that follows it there, and for our purposes in what follows we always suppose the exponent \(\nu\) of \(p\) chosen sufficiently large. We must \NFolio{FR3}{98}use double indices here to distinguish the ``characteristic numbers \(\gamma\)'' introduced on \Go{en-f-FR3-71}{p. 71}. We denote the characteristic numbers of \(\mathfrak{p}_k\) with respect to the ring elements \(f_1(\theta)\), \(f_2(\theta)\), \(\ldots\), \(f_{\lambda}(\theta)\) by \(\gamma_{k1}\), \(\gamma_{k2}\), \(\ldots\), \(\gamma_{k\lambda}\). Recall that \(\gamma_{kk}\) grows without bound with \(\nu\), while for the numbers \(\gamma_{ik}\) with \(i\neq k\) there are upper bounds independent of \(\nu\). If we write
\[\EqKey{en-eq-291-1}\gamma_{k1}+\gamma_{k2}+\cdots+\gamma_{k,k-1}+\gamma_{k,k+1}+\cdots+\gamma_{k\lambda}=\gamma_k\tag{1}\]
then \(\mathfrak{p}_k^{\gamma_k}\) is the highest power of the prime ideal \(\mathfrak{p}_k\) dividing the ring element
\[G_k(\theta)=f_1(\theta)f_2(\theta)\cdots f_{k-1}(\theta)f_{k+1}(\theta)\cdots f_{\lambda}(\theta).\tag{2}\]
On the other hand, every other prime ideal divisor \(\mathfrak{p}_i\) of \(p\) divides \(G_k(\theta)\) to a power whose exponent we can make as large as we please by choosing \(\nu\) sufficiently large, on account of the characteristic number \(\gamma_{ii}\) that enters here.

By \Go{en-f-FR3-92}{p. 92} all the numbers of the partial conductor \(\mathfrak{f}_{\mathfrak{p}_k}=\mathfrak{p}_k^{\tau_k}\) are congruent \(\mkern-8mu\mon{\mathfrak{p}_k^{\nu}}\) to ring elements, where here again \(\nu\) is an arbitrarily large exponent\Fn{To distinguish the two we call the \(\nu\) used so far ``the exponent \(\nu\) in \Go{en-eq-217-1}{(1)} on \Go{en-f-FR3-70}{p. 70}.''}. In particular, then, there are ring elements in every class of numbers of \(\mathfrak{f}_{\mathfrak{p}_k}\mon{\mathfrak{p}_k^{\tau_k+e_k}}\), and so we can also construct a residue basis for \(\mathfrak{f}_{\mathfrak{p}_k}=\mathfrak{p}_k^{\tau_k}\mon{\mathfrak{p}_k^{\tau_k+e_k}}\) consisting entirely of ring elements
\[F_1^{(k)}(\theta), F_2^{(k)}(\theta), \ldots, F_{n_k}^{(k)}(\theta),\quad n_k=e_kg_k.\tag{3}\]
We now form the \(n\) ring elements
\[\EqKey{en-eq-292-4}G_k(\theta)F_1^{(k)}(\theta), G_k(\theta)F_2^{(k)}(\theta), \ldots, G_k(\theta)F_{n_k}^{(k)}(\theta),\quad k=1, 2, \ldots, \lambda\tag{4}\]
and assert that they form a residue basis for the ideal
\[\EqKey{en-eq-292-5}\mathfrak{a}=\mathfrak{p}_1^{\gamma_1+\tau_1}\cdot\mathfrak{p}_2^{\gamma_2+\tau_2}\cdots\mathfrak{p}_{\lambda}^{\gamma_{\lambda}+\tau_{\lambda}}\tag{5}\]
\(\mkern-8mu\mon{p\cdot\mathfrak{a}}\). For if the congruence
\[\sum_{k=1}^{\lambda}\left(c_1^{(k)}G_k(\theta)F_1^{(k)}(\theta)+\cdots+c_{n_k}^{(k)}G_k(\theta)F_{n_k}^{(k)}(\theta)\right)\equiv 0 \pmod{p\cdot\mathfrak{a}}\]
is to hold with rational integers \(c\), it holds also \(\mkern-8mu\mon{\mathfrak{p}_k^{e_k+\gamma_k+\tau_k}}\). Now if we have already chosen the exponent \(\nu\) in \Go{en-eq-217-1}{(1)} on \Go{en-f-FR3-70}{p. 70} so large that all the numbers \(G_1(\theta)\), \(\ldots\), \(G_{k-1}(\theta)\), \(G_{k+1}(\theta)\), \(\ldots\), \(G_{\lambda}(\theta)\) are divisible by \(\mathfrak{p}_k^{e_k+\gamma_k+\tau_k}\), it follows that
\[\left(c_1^{(k)}F_1^{(k)}(\theta)+\cdots+c_{n_k}^{(k)}F_{n_k}^{(k)}(\theta)\right)G_k(\theta)\equiv 0 \pmod{\mathfrak{p}_k^{e_k+\gamma_k+\tau_k}}.\]
But \(\mathfrak{p}_k^{\gamma_k}\) is the highest power occurring as a divisor in \(G_k(\theta)\). Thus
\[c_1^{(k)}F_1^{(k)}(\theta)+\cdots+c_{n_k}^{(k)}F_{n_k}^{(k)}(\theta)\equiv 0 \pmod{\mathfrak{p}_k^{\tau_k+e_k}}\]
so that we must indeed have \(c\equiv 0 \pmod{p}\) throughout.

Now if \(\varphi\) is any number in \(\mathfrak{a}\) and \(\alpha\) denotes any integer of the field, \(\varphi\alpha\) too belongs to the ideal \(\mathfrak{a}\) and by the last theorem of \Go{en-1.3-s5}{§ 5} admits a congruence
\[\varphi\alpha\equiv\sum_{k=1}^{\lambda}\left(C_1^{(k)}G_k(\theta)F_1^{(k)}(\theta)+\cdots+C_{n_k}^{(k)}G_k(\theta)F_{n_k}^{(k)}(\theta)\right) \pmod{p^{\nu}}\]
\NFolio{FR3}{99}in the residue basis \Go{en-eq-292-4}{(4)} with rational integers \(C\) and arbitrarily large exponent \(\nu\). Thus \(\varphi\alpha\mon{p^{\nu}}\) is congruent to a ring element. By the theorem following \Go{en-eq-272-4}{(4)} on \Go{en-f-FR3-90}{p. 90}, therefore, every number \(\varphi\) in \(\mathfrak{a}\) belongs to the partial conductor \(\mathfrak{f}_p\), \emph{so that the partial conductor \(\mathfrak{f}_p\) is a divisor of the ideal \(\mathfrak{a}\) formed in} \Go{en-eq-292-5}{(5)}\emph{.}

It takes rather more work to prove that in fact \(\mathfrak{f}_p=\mathfrak{a}\). This will be clear as soon as we have shown that for each prime ideal \(\mathfrak{p}_k\) the power \(\mathfrak{p}_k^{\gamma_k+\tau_k}\) certainly divides \(\mathfrak{f}_p\). Since \(e_k\geqq 1\), any number divisible by the prime ideal \(\mathfrak{p}_k\) to exactly the power \(\mathfrak{p}_k^{e_k+\tau_k-1}\) certainly belongs to the ideal \(\mathfrak{f}_{\mathfrak{p}_k}=\mathfrak{p}_k^{\tau_k}\) and by \Go{en-eq-276-11}{(11)} on \Go{en-f-FR3-92}{p. 92} is congruent \(\mkern-8mu\mon{\mathfrak{p}_k^{\nu}}\), with \(\nu\) chosen as large as we please, to a ring element \(F_1(\theta)\) which then also contains \(\mathfrak{p}_k^{e_k+\tau_k-1}\) as the highest power of \(\mathfrak{p}_k\)\Fn{Provided we choose \(\nu\) large enough.}. Dividing \(F_1(x)\) by the polynomial \(f_k(x)\) of degree \(n_k\), suppose we get
\[F_1(x)=Q(x)f_k(x)+F(x)\]
where \(F(x)\) has degree \(<n_k\). By taking the exponent \(\nu\) in \Go{en-eq-217-1}{(1)} on \Go{en-f-FR3-70}{p. 70} sufficiently large, we make the number \(f_k(\theta)\) divisible by a higher power of \(\mathfrak{p}_k\) than \(\mathfrak{p}_k^{e_k+\tau_k-1}\). Thus the polynomial \(F(x)\) of degree \(<n_k\) too gives a ring element \(F(\theta)\) in which \(\mathfrak{p}_k^{e_k+\tau_k-1}\) is the highest power of \(\mathfrak{p}_k\) occurring as a factor. Moreover we may suppose \(F(\theta)\) so chosen that \(F(x)\not\equiv 0 \pmod{p}\). For if \(\psi\) is any integer divisible by exactly the power \(\mathfrak{p}_k^{\tau_k-1}\) and \(\alpha\) any integer not divisible by \(\mathfrak{p}_k\), then \(\psi\cdot\alpha\) is divisible by \(\mathfrak{p}_k^{\tau_k-1}\) and hence \(p\psi\alpha\) by \(\mathfrak{p}_k^{e_k+\tau_k-1}\), in both cases the power in question being the highest power of \(\mathfrak{p}_k\) occurring as a divisor. Now apply the argument just given to the number \(p\psi\alpha\). If for every \(\psi\) and all \(\alpha\) we arrive at a polynomial \(F(x)\) that is \(\equiv 0 \pmod{p}\), put \(F(x)=pF_2(x)\). Canceling \(p\) and reducing the modulus accordingly by the factor \(\mathfrak{p}_k^{e_k}\) gives a congruence
\[\EqKey{en-eq-294-6}\psi\alpha\equiv F_2(\theta) \pmod{\mathfrak{p}_k^{\nu-e_k}}\tag{6}\]
with \(\nu\) as large as we please\Fn{We need only make sure in repeating the above argument that \(f_k(\theta)\) too is divisible by \(\mathfrak{p}_k^{\nu}\).}. It would follow that every number \(\psi\) belonged to the partial conductor \(\mathfrak{f}_{\mathfrak{p}_k}\)\Fn{Observe that for an \(\alpha\) divisible by \(\mathfrak{p}_k\) a congruence \Go{en-eq-294-6}{(6)} with a ring element \(F_2(\theta)\) always holds.}, so that \(\mathfrak{f}_{\mathfrak{p}_k}\) would be equal to just \(\mathfrak{p}_k^{\tau_k-1}\), which is not the case. \emph{We may therefore suppose the polynomial \(F(x)\) of degree \(<n_k\) chosen so that the highest power of \(\mathfrak{p}_k\) dividing \(F(\theta)\) is \(\mathfrak{p}_k^{e_k+\tau_k-1}\) and \(F(x)\not\equiv 0 \pmod{p}\).}

Now form the product \(G_k(\theta)F(\theta)\). Take the exponent \(\nu\) in \Go{en-eq-217-1}{(1)} on \Go{en-f-FR3-70}{p. 70} so large that the first factor \(G_k(\theta)\) is divisible by \(\mathfrak{p}_i^{e_i+\gamma_i+\tau_i}\) for every index \(i\neq k\). But the highest power of the prime ideal \(\mathfrak{p}_k\) occurring as a factor in \NFolio{FR3}{100}\(G_k(\theta)F(\theta)\) is \(\mathfrak{p}_k^{\gamma_k+e_k+\tau_k-1}\). Thus in
\[\eta=\frac{1}{p}G_k(\theta)F(\theta)\tag{7}\]
we have an integer of the ideal \(\frac{\mathfrak{a}}{\mathfrak{p}_k}\) that does not belong to the ideal \(\mathfrak{a}\). Here \(k\) is any one of the \(\lambda\) indices 1, 2, \(\ldots\), \(\lambda\). We finish by showing that \(\eta\) cannot belong to \(\mathfrak{f}_p\). For if \(\eta\) belonged to \(\mathfrak{f}_p\), we should have a congruence
\[\eta=\frac{1}{p}G_k(\theta)F(\theta)\equiv F_3(\theta) \pmod{p^{\nu}}\]
with a ring element \(F_3(\theta)\) and arbitrarily large \(\nu\), where we may take the degree of \(F_3(x)\) less than \(n\). It would follow that
\[G_k(\theta)F(\theta)\equiv pF_3(\theta) \pmod{p^{\nu+1}}\]
and by \Go{en-f-FR3-70}{p. 70} (last theorem of \Go{en-1.2-s13}{§ 13}) we should have the identical congruence
\[G_k(x)F(x)\equiv pF_3(x) \pmod{p^{\nu+1-\iota}}\]
where the product on the left too, when expanded, indeed has degree \(<n\). But this congruence cannot hold, since \(G_k(x)\) is primary and \(F(x)\not\equiv 0 \pmod{p}\). Thus for no index \(k\) can the number \(\eta\) in \(\frac{\mathfrak{a}}{\mathfrak{p}_k}\) occur in \(\mathfrak{f}_p\), so that \(\mathfrak{f}_p\) cannot be divisible even by one of the \(\lambda\) ideals \(\frac{\mathfrak{a}}{\mathfrak{p}_k}\). We thus have the theorem: \emph{The partial conductor \(\mathfrak{f}_p\) has the decomposition into prime ideals}
\[\EqKey{en-eq-295-8}\mathfrak{f}_p=\mathfrak{p}_1^{\gamma_1+\tau_1}\cdot\mathfrak{p}_2^{\gamma_2+\tau_2}\cdots\mathfrak{p}_{\lambda}^{\gamma_{\lambda}+\tau_{\lambda}}\tag{8}\]
\emph{and hence also the decomposition}
\[\EqKey{en-eq-295-9}\mathfrak{f}_p=\mathfrak{f}_{\mathfrak{p}_1}\cdot\mathfrak{f}_{\mathfrak{p}_2}\cdots\mathfrak{f}_{\mathfrak{p}_{\lambda}}\cdot\mathfrak{p}_1^{\gamma_1}\cdot\mathfrak{p}_2^{\gamma_2}\cdots\mathfrak{p}_{\lambda}^{\gamma_{\lambda}}\tag{9}\]
\emph{where the \(\mathfrak{f}_{\mathfrak{p}}\) are the partial conductors of the ring \(\mathfrak{O}\) corresponding to the various prime divisors \(\mathfrak{p}\) of \(p\) and the exponents \(\gamma\) are calculated from the characteristic numbers \(\gamma_{ik}\) by the rule} \Go{en-eq-291-1}{(1)}\emph{.}

\Head{\SecKey{1.3-s7}\HeadMark{1.3-h296}{§ 7. A Criterion for a Common Index Divisor p}§ 7. A Criterion for a Common Index Divisor \(p\).}
Let \(\mathfrak{p}\) again be any one of the \(\lambda\) prime ideal divisors of \(p\), and let \(g\) denote the degree of \(\mathfrak{p}\). By \Go{en-eq-114-7}{(7)} on \Go{en-f-FR3-35}{p. 35} every integer \(\theta\) of \(\mathfrak{K}\) satisfies the congruence
\[\EqKey{en-eq-297-1}x^{p^{g}}-x\equiv 0 \pmod{\mathfrak{p}}.\tag{1}\]
By \Go{en-f-FR3-51}{p. 51} the polynomial on the left in \Go{en-eq-297-1}{(1)} is congruent modulo \(p\) to the product of all the primary prime functions \(\mkern-8mu\mon{p}\) whose degrees divide \(g\). Let \(P(x)\) be a primary prime function of degree \(g\) itself, which certainly exists by \Go{en-f-FR3-52}{p. 52}. We then have
\[x^{p^{g}}-x\equiv P(x)Q(x) \pmod{p}\tag{2}\]
\NFolio{FR3}{101}where \(Q(x)\) denotes the product of the remaining primary prime functions \(\mkern-8mu\mon{p}\) whose degrees divide \(g\). For every integer \(\theta\) of the field it follows that
\[\theta^{p^{g}}-\theta\equiv P(\theta)Q(\theta) \pmod{p}\]
and hence, since \(\mathfrak{p}\) divides \(p\),
\[P(\theta)Q(\theta)\equiv 0 \pmod{\mathfrak{p}}.\tag{3}\]
Now by the second theorem on \Go{en-f-FR3-33}{p. 33} the congruences
\[\EqKey{en-eq-297-4}P(x)\equiv 0,\quad Q(x)\equiv 0 \pmod{\mathfrak{p}}\tag{4}\]
have at most \(g\) and \((p^{g}-g)\) incongruent solutions respectively, and since together they have \(p^{g}\mon{\mathfrak{p}}\) incongruent solutions, both congruences \Go{en-eq-297-4}{(4)} have the maximum number of incongruent solutions.

Among the \(g\) solutions of the first congruence \Go{en-eq-297-4}{(4)} we choose one, \(\theta\), which we may then still alter by a number divisible by \(\mathfrak{p}\). We take advantage of this if \(P(\theta)\) happens to be divisible also by \(\mathfrak{p}^{2}\). In this case let \(\eta\) denote a number divisible by \(\mathfrak{p}\) but not by \(\mathfrak{p}^{2}\) and put \(\theta'=\theta+\eta\). We have
\[P(\theta')=P(\theta+\eta)=P(\theta)+\eta P'(\theta)+\eta^{2}P''(\theta)+\cdots\]
where \(P'(x)\), \(P''(x)\), \(\ldots\) are polynomials (that is, polynomials with rational integer coefficients) in \(x\). In the case in question we have
\[\EqKey{en-eq-298-5}P(\theta')\equiv\eta P'(\theta) \pmod{\mathfrak{p}^{2}}.\tag{5}\]
We can now easily prove the following lemma: \emph{If \(F(x)\) is any polynomial and for some solution \(\theta\) of the first congruence} \Go{en-eq-297-4}{(4)} \emph{we have the congruence}
\[\EqKey{en-eq-298-6}F(\theta)\equiv 0 \pmod{\mathfrak{p}}\tag{6}\]
\emph{then this is precisely equivalent to the polynomial congruence}
\[\EqKey{en-eq-298-7}F(x)\equiv 0 \quad (\operatorname{modd} p, P)\cdot \FnM{en16}\tag{7}\]\FnT{en16}{We already used this theorem on p. 54 for primes \(p\) of the ``first'' kind.}For \Go{en-eq-298-6}{(6)} follows at once from \Go{en-eq-298-7}{(7)}, since \(P(\theta)\equiv 0 \pmod{\mathfrak{p}}\) and \(p\) is divisible by \(\mathfrak{p}\). But if \Go{en-eq-298-6}{(6)} held and the prime function \(P(x)\) did not divide \(F(x)\) \(\mkern-8mu\mon{p}\), then \(F(x)\) and \(P(x)\) would be coprime, and by \Go{en-f-FR3-39}{p. 39} we could choose two polynomials \(g(x)\) and \(h(x)\) so that
\[g(x)F(x)+h(x)P(x)\equiv 1 \pmod{p}.\]
From this we should have \(g(\theta)F(\theta)\equiv 1 \pmod{\mathfrak{p}}\), contrary to hypothesis \Go{en-eq-298-6}{(6)}. From the lemma just proved it follows that \(P'(\theta)\not\equiv 0 \pmod{\mathfrak{p}}\). For the degree of \(P'(x)\) is \(<g\), and so we have \(P'(x)\not\equiv 0\) \((\operatorname{modd} p, P)\). From \Go{en-eq-298-5}{(5)} we have \(P(\theta')\not\equiv 0 \pmod{\mathfrak{p}^{2}}\). We may therefore suppose the number \(\theta\) chosen from the outset so that \(P(\theta)\) is divisible by \(\mathfrak{p}\) but not by \(\mathfrak{p}^{2}\).

We may further suppose \(\theta\) chosen so that \(P(\theta)\) is divisible by no other prime ideal divisor of \(p\). For if \(\mathfrak{q}\) is the product \NFolio{FR3}{102}of these other prime divisors, we can choose a number \(\zeta\) divisible by \(\mathfrak{p}^{2}\) so that \(\theta'=\theta+\zeta\) belongs to any prescribed class \(\mkern-8mu\mon{\mathfrak{q}}\) (cf. \Go{en-f-FR3-26}{p. 26} and the first theorem of \Go{en-1.1-s19}{§ 19}, \Go{en-f-FR3-33}{p. 33}). Thus if \(\mathfrak{p}'\) is any one of the prime ideals grouped together in \(\mathfrak{q}\), we can bring \(\theta'\) into any class \(\mkern-8mu\mon{\mathfrak{p}'}\). But among the \(p^{g'}\) classes \(\mkern-8mu\mon{\mathfrak{p}'}\) there certainly are some for which \(P(\theta')\) is not divisible by \(\mathfrak{p}'\)\Fn{For if \(P(x)\equiv 0 \pmod{\mathfrak{p}'}\) held for all \(p^{g'}\) residues \(\mkern-8mu\mon{\mathfrak{p}'}\), we should have \(g\geqq p^{g'}\) and an equation
\[P(x)=Q(x)(x^{p^{g'}}-x)+R(x)\]
with ``polynomials'' \(Q(x)\) and \(R(x)\). We should also have \(R(x)\equiv 0 \pmod{\mathfrak{p}'}\) for all \(p^{g'}\) residues \(\mkern-8mu\mon{\mathfrak{p}'}\), so that on account of its degree \(R(x)\) vanishes identically \(\mkern-8mu\mon{\mathfrak{p}'}\) and hence also \(\mkern-8mu\mon{p}\). But then \(P(x)\mon{p}\) would be reducible.}. Thus we can choose the integer \(\theta\) so that \(P(\theta)\) is divisible by \(\mathfrak{p}\) but neither by \(\mathfrak{p}^{2}\) nor by any other prime ideal divisor of \(p\). That finally we can suppose \(\theta\) chosen as a primitive number of the field \(\mathfrak{K}\) is clear from the discussion on \Go{en-f-FR3-87}{pp. 87} ff.

By \(f(x)=0\) we now mean the irreducible equation of degree \(n\) satisfied by the integer \(\theta\). Then by \Go{en-eq-298-6}{(6)} and \Go{en-eq-298-7}{(7)} we have for the primary polynomial \(f(x)\) the congruence
\[\EqKey{en-eq-300-8}f(x)\equiv P(x)^{e}\cdot G(x) \pmod{p}\tag{8}\]
where the exponent \(e\geqq 1\) is to be taken so large that the polynomial \(G(x)\mon{p}\) is not divisible by \(P(x)\). By \Sp{Schönemann}'s second theorem (\Go{en-f-FR3-65}{pp. 65} ff.) we have for every power \(p^{\nu}\), whose exponent \(\nu\) we choose at once greater than the number \(\delta\) defined on \Go{en-f-FR3-77}{p. 77} so that we may apply the main theorem there, a decomposition of \(f(x)\)
\[\EqKey{en-eq-300-9}f(x)\equiv P^{(\nu)}(x)\cdot G^{(\nu)}(x) \pmod{p^{\nu}}\tag{9}\]
with the conditions
\[\EqKey{en-eq-300-10}P^{(\nu)}(x)\equiv P(x)^{e},\quad G^{(\nu)}(x)\equiv G(x) \pmod{p}.\tag{10}\]

Let us now denote the prime ideal hitherto called \(\mathfrak{p}\) more precisely by \(\mathfrak{p}_k\) and suppose it chosen arbitrarily among the prime ideal divisors of \(p\). From the decomposition \Go{en-eq-300-9}{(9)} of \(f(x)\), by further decomposing the two polynomials on the right into factors irreducible \(\mkern-8mu\mon{p^{\nu}}\), we can write \(f(x)\) in the form \Go{en-eq-233-11}{(11)} on \Go{en-f-FR3-77}{p. 77},
\[\EqKey{en-eq-301-11}f(x)\equiv f_1(x)\cdot f_2(x)\cdots f_{\lambda}(x) \pmod{p^{\nu}}.\tag{11}\]
Here every single factor \(f_i(x)\) with \(i\neq k\) must necessarily come from \(G^{(\nu)}(x)\). For by \Go{en-eq-300-10}{(10)} \(P^{(\nu)}(\theta)\) is no more divisible by \(\mathfrak{p}_i\) than is \(P(\theta)\). For \(P^{(\nu)}(x)\) there remains only the irreducible factor \(f_k(x)\), and indeed \(P^{(\nu)}(\theta)\) is divisible by \(\mathfrak{p}_k\). \emph{Thus \(P^{(\nu)}(x)\) is irreducible} \(\mkern-8mu\mon{p^{\nu}}\) \emph{and gives the factor \(f_k(x)\) belonging to the prime ideal \(\mathfrak{p}_k\) in the decomposition} \Go{en-eq-301-11}{(11)} \emph{of \(f(x)\).}

It follows further that the degree \(eg_k\) of \(P^{(\nu)}(x)\) equals the degree \(n_k=e_kg_k\) of \(f_k(x)\). \emph{The exponent \(e\) in} \Go{en-eq-300-8}{(8)} \emph{equals the exponent \(e_k\) of the highest power \(\mathfrak{p}_k^{e_k}\) of the prime ideal \(\mathfrak{p}_k\) dividing \(p\).} \NFolio{FR3}{103}By \Go{en-eq-300-10}{(10)} the factor \(f_k(x)\) of the decomposition \Go{en-eq-301-11}{(11)} corresponding to the prime ideal \(\mathfrak{p}_k\) has the representation
\[\EqKey{en-eq-302-12}f_k(x)=P(x)^{e_k}+pM(x)\tag{12}\]
where \(M(x)\) is a ``polynomial.'' Since \(\mathfrak{p}_k^{e_k}\) is the highest power of the prime ideal \(\mathfrak{p}_k\) dividing each of \(P(\theta)^{e_k}\) and \(p\), whereas for sufficiently large \(\nu\) the number \(f_k(\theta)\) is divisible by any prescribed power of \(\mathfrak{p}_k\), however high, \(M(\theta)\) is not divisible by \(\mathfrak{p}_k\) and so \(M(x)\not\equiv 0\) \((\operatorname{modd} p, P)\). Gathering all our results together, we record the theorem: \emph{We can choose a primitive integer \(\theta\) in \(\mathfrak{K}\) with the equation \(f(x)=0\) so that in the decomposition} \Go{en-eq-301-11}{(11)} \emph{of \(f(x)\) into primary irreducible factors} \(\mkern-8mu\mon{p^{\nu}}\) \emph{the factor \(f_k(x)\) corresponding to the chosen prime ideal \(\mathfrak{p}_k\) has the form} \Go{en-eq-302-12}{(12)}, \emph{where \(P(x)\) is any prime function} \(\mkern-8mu\mon{p}\) \emph{of degree \(g_k\), \(M(x)\) is} \(\mkern-8mu\mon{p}\) \emph{not divisible by \(P(x)\), and the remaining irreducible factors \(f_i(x)\) too are} \(\mkern-8mu\mon{p}\) \emph{not divisible by \(P(x)\).} One need only recall that the product of these \((\lambda-1)\) remaining factors \(f_i(x)\mon{p^{\nu}}\) is congruent to \(G^{(\nu)}(x)\), and that \(G^{(\nu)}(x)\mon{p}\) is congruent to the polynomial \(G(x)\) which is not divisible by \(P(x)\). Observe further, by the way, that as the greatest common divisor of \(p\) and \(P(\theta)\) the prime ideal \(\mathfrak{p}_k\) can be written in the form
\[\mathfrak{p}_k=[p, P(\theta)]\FnM{en17}.\tag{13}\]\par\nobreak \FnT{en17}{The following observation may help in understanding these arguments. The \(\theta\) chosen here, in contrast to the \(\theta_k\) chosen in the last part of the section, already satisfies certain conditions also with respect to the prime ideal divisors of \(p\) other than \(\mathfrak{p}_k\). The consequence here is that the factors \(f_i(x)\) irreducible \(\mkern-8mu\mon{p^{\nu}}\) with \(i\neq k\) satisfy the condition \(f_i(x)\not\equiv 0\) \((\operatorname{modd} p, P)\). By the first theorem on \Go{en-f-FR3-68}{p. 68} these \(f_i(x)\) are congruent \(\mkern-8mu\mon{p}\) to powers of prime functions. Among the latter prime functions the degree \(g\) of \(P(x)\) may very well occur again. Thus there must be at least two primary prime functions of degree \(g\), as is also easily seen from the discussion on \Go{en-f-FR3-50}{pp. 50} ff.}

Now form the \(n_k=e_kg_k\) integers
\[\EqKey{en-eq-303-14}\theta^{l}P(\theta)^{m},\quad l=0, 1, 2, \ldots, (g_k-1);\quad m=0, 1, 2, \ldots, (e_k-1).\tag{14}\]
If the congruence
\[\EqKey{en-eq-303-15}\sum_{l, m}c_{lm}\theta^{l}P(\theta)^{m}\equiv 0 \pmod{\mathfrak{p}_k^{e_k}}\tag{15}\]
is to hold with rational integer coefficients \(c\), all the \(c\) must be divisible by \(p\). For since \(P(\theta)\) is divisible by \(\mathfrak{p}_k\), it follows from \Go{en-eq-303-15}{(15)} that
\[\sum_{l}c_{l0}\theta^{l}\equiv 0 \pmod{\mathfrak{p}_k}.\]
Thus by \Go{en-eq-298-6}{(6)} and \Go{en-eq-298-7}{(7)} we have
\[\sum_{l}c_{l0}x^{l}\equiv 0 \quad (\operatorname{modd} p, P)\]
\NFolio{FR3}{104}and since the degree of the polynomial on the left here is \(<g_k\), the polynomial is \(\equiv 0 \pmod{p}\), that is, the \(g_k\) numbers \(c_{lo}\) are divisible by \(p\). It follows further from \Go{en-eq-303-15}{(15)}, since \(P(\theta)\) is not divisible by \(\mathfrak{p}_k^2\), that
\[\sum_{l,\,m>0} c_{lm}\theta^l P(\theta)^{m-1}\equiv 0 \quad \ModB{\mon{\mathfrak{p}_k^{e_k-1}}}\]
from which for \(e_k>1\) we find in the same way that the \(g_k\) numbers \(c_{l1}\) are divisible by \(p\). Pursuing the same argument we find that all the \(c\) in \Go{en-eq-303-15}{(15)} are indeed divisible by \(p\). Thus the \(n_k\) numbers \Go{en-eq-303-14}{(14)} form a residue basis for \(\mathfrak{e}\mon{\mathfrak{p}_k^{e_k}}\). By theorem \Go{en-eq-286-16}{(16)} on \Go{en-f-FR3-95}{p. 95} we can therefore represent every integer of the field \(\alpha\mon{\mathfrak{p}_k^{\nu}}\), with \(\nu\) as large as we please, in the form
\[\alpha\equiv\sum_{l,\,m} C_{lm}\theta^l P(\theta)^m \pmod{\mathfrak{p}_k^{\nu}}\tag{16}\]
with rational integers \(C\), that is, every integer \(\alpha\) of the field is congruent \(\mkern-8mu\mon{\mathfrak{p}_k^{\nu}}\) to a number of the number ring \(\mathfrak{O}\) corresponding to \(\theta\). \emph{Thus the partial conductor \(\mathfrak{f}_{\mathfrak{p}_k}\) of the ring \(\mathfrak{O}\) corresponding to the prime ideal \(\mathfrak{p}_k\) contains the number \(1\) and hence is the unit ideal \(\mathfrak{e}\).}

If \(e_k=1\), we reach the preceding theorem even if, retaining all the other stipulations, we allow \emph{\(P(\theta)\) to be divisible also by \(\mathfrak{p}_k^2\).} Repeating the above argument in the case \(e_k=1\) leads to the equation
\[f_k(x)=P(x)+pM(x)\tag{17}\]
for the factor \(f_k(x)\) of the decomposition \Go{en-eq-301-11}{(11)} irreducible \(\mkern-8mu\mon{p^{\nu}}\). \emph{The congruence \(M(x)\equiv 0\ (\operatorname{modd} p, P)\) may now hold as well.} The proof \emph{of the equality \(\mathfrak{f}_{\mathfrak{p}_k}=\mathfrak{e}\) for the partial conductor} rests on the fact that now in \(1\), \(\theta\), \(\theta^2\), \(\cdots\), \(\theta^{g_k-1}\) we already have a residue basis for \(\mathfrak{e}\) with respect to the modulus \(\mathfrak{p}_k^{e_k}=\mathfrak{p}_k\).

The result just found has a converse: \emph{If for any primitive integer \(\theta\) in \(\mathfrak{K}\) with the equation \(f(x)=0\) the partial conductor \(\mathfrak{f}_{\mathfrak{p}_k}\) of the ring \(\mathfrak{O}\) belonging to \(\theta\), taken for the prime ideal \(\mathfrak{p}_k\), equals the unit ideal \(\mathfrak{e}\), the irreducible factor \(f_k(x)\) corresponding to \(\mathfrak{p}_k\) in the decomposition of \(f(x)\mon{p^{\nu}}\) can be written in the form \Go{en-eq-302-12}{(12)}. Only in the case \(e_k>1\), however, must the conditions}
\[\EqKey{en-eq-305-18}P(\theta)\equiv 0 \pmod{\mathfrak{p}_k},\quad P(\theta)\not\equiv 0 \pmod{\mathfrak{p}_k^2}\tag{18}\]
\emph{and for \(M(x)\) the condition}
\[\EqKey{en-eq-305-19}M(x)\not\equiv 0\quad (\operatorname{modd} p, P)\tag{19}\]
\emph{hold.} By the first theorem of \Go{en-1.2-s12}{§ 12} (\Go{en-f-FR3-68}{p. 68}), since \(f_k(x)\) is irreducible \(\mkern-8mu\mon{p^{\nu}}\), it is congruent modulo \(p\) to a power of a prime function \(P(x)\),
\[\EqKey{en-eq-305-20}f_k(x)\equiv P(x)^e \pmod{p}.\tag{20}\]
Since \(f_k(\theta)\) is divisible by \(\mathfrak{p}_k\), \(\theta\) satisfies the congruence
\[P(\theta)\equiv 0 \pmod{\mathfrak{p}_k}\]
\NFolio{FR3}{105}but satisfies no congruence of lower degree [cf. \Go{en-eq-298-6}{(6)} and \Go{en-eq-298-7}{(7)}]. Thus if \(g\) is the degree of \(P(x)\), we have exactly \(p^g\) incongruent ring elements \(\mkern-8mu\mon{\mathfrak{p}_k}\). But since by \(\mathfrak{f}_{\mathfrak{p}_k}=\mathfrak{e}\) every integer of the field \(\mkern-8mu\mon{\mathfrak{p}_k}\) is congruent to a ring element, we have \(p^g=p^{g_k}\) and so \(g=g_k\). Hence, since the degree of \(f_k(x)\) is given by \(n_k=e_kg_k\), we must by \Go{en-eq-305-20}{(20)} have \(eg_k=e_kg_k\) and thus \(e=e_k\). We thus come back to the representation \Go{en-eq-302-12}{(12)} for \(f_k(x)\). Now if in particular \(e_k>1\), take any number \(\alpha\) of the field divisible by \(\mathfrak{p}_k\) but not by \(\mathfrak{p}_k^2\). Since \(\mathfrak{f}_{\mathfrak{p}_k}=\mathfrak{e}\), it is congruent \(\mkern-8mu\mon{\mathfrak{p}_k^{\nu}}\) for arbitrarily large \(\nu\) to a ring element \(G(\theta)\). For \(G(x)\) then, since \(G(\theta)\equiv 0 \pmod{\mathfrak{p}_k}\), we have by \Go{en-eq-298-6}{(6)} and \Go{en-eq-298-7}{(7)}
\[G(x)\equiv 0\quad (\operatorname{modd} p, P)\]
and hence
\[G(\theta)=P(\theta)Q(\theta)+pR(\theta)\]
where \(Q(x)\) and \(R(x)\) are ``polynomials. Since \(p\) is divisible by \(\mathfrak{p}_k^{e_k}\) but by hypothesis \(G(\theta)\not\equiv 0 \pmod{\mathfrak{p}_k^2}\), for \(e_k>1\) the number \(P(\theta)\) likewise cannot be divisible by \(\mathfrak{p}_k^2\). Thus we have conditions \Go{en-eq-305-18}{(18)} and then, as above, condition \Go{en-eq-305-19}{(19)}.

Returning here to the \(\theta\) chosen at the beginning of the section, we also easily find a new proof of a theorem already stated on \Go{en-f-FR3-89}{p. 89}. Since \(P(\theta)\) is divisible by none of the prime ideals \(\mathfrak{p}_i\) with \(i\neq k\), the \((\lambda-1)\) characteristic numbers \(\gamma_{k1}\), \(\gamma_{k2}\), \(\cdots\), \(\gamma_{k,k-1}\), \(\gamma_{k,k+1}\), \(\cdots\), \(\gamma_{k\lambda}\) are all equal to \(0\). Thus their sum \(\gamma_k\) given in \Go{en-eq-291-1}{(1)} on \Go{en-f-FR3-98}{p. 98} also vanishes,
\[\EqKey{en-eq-306-21}\gamma_k=0.\tag{21}\]
From this and \(\mathfrak{f}_{\mathfrak{p}_k}=\mathfrak{e}\) it follows by \Go{en-eq-295-8}{(8)} and \Go{en-eq-295-9}{(9)} on \Go{en-f-FR3-100}{p. 100} that \(\mathfrak{f}_p\) is not divisible by \(\mathfrak{p}_k\). Here \(\mathfrak{p}_k\) is any prime ideal divisor of the rational prime \(p\), which we likewise chose arbitrarily at the outset. Now by \Go{en-eq-295-8}{(8)} on \Go{en-f-FR3-100}{p. 100} the prime ideal \(\mathfrak{p}_k\), if it is an index divisor at all, can occur as a factor only in the one corresponding factor on the right in \Go{en-eq-274-5}{(5)} on \Go{en-f-FR3-91}{p. 91}. We thus find \emph{that for any prime ideal \(\mathfrak{p}\) there is always a number ring \(\mathfrak{O}\) whose conductor is not divisible by \(\mathfrak{p}\).} From this we deduced already on \Go{en-f-FR3-89}{p. 89} the important theorem \emph{that the different \(\mathfrak{d}\) of the field is the greatest common divisor of all the differents \(d(\theta)\) of numbers of the field.}

We now choose for all \(\lambda\) distinct prime ideals \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\cdots\), \(\mathfrak{p}_{\lambda}\) dividing \(p\) prime functions \(P_1(x)\), \(P_2(x)\), \(\cdots\), \(P_{\lambda}(x)\) whose degrees \(g_1\), \(g_2\), \(\cdots\), \(g_{\lambda}\) agree respectively with those of the prime ideals\Fn{To begin with the prime functions \(P_1(x)\), \(P_2(x)\), \(\cdots\), \(P_{\lambda}(x)\) need not all be distinct, so that, since prime functions are available for every degree, there is no difficulty in choosing them.}. By the foregoing argument we can pick out \(\lambda\) integers \(\theta_1\), \(\theta_2\), \(\cdots\), \(\theta_{\lambda}\) in \(\mathfrak{K}\) so that each number \(P_k(\theta_k)\) is divisible by \(\mathfrak{p}_k\) and \NFolio{FR3}{106}so that, at least when \(e_k>1\), we have \(P_k(\theta_k)\not\equiv 0 \pmod{\mathfrak{p}_k^2}\). Since any two of the \(\lambda\) ideals \(\mathfrak{p}_1^2\), \(\mathfrak{p}_2^2\), \(\cdots\), \(\mathfrak{p}_{\lambda}^2\) are coprime, an argument we have used several times already shows that there is an integer \(\theta\) satisfying the \(\lambda\) congruences
\[\theta\equiv\theta_k \pmod{\mathfrak{p}_k^2},\quad k=1, 2, \cdots, \lambda.\]
This number \(\theta\) then satisfies simultaneously all \(\lambda\) congruences
\[\EqKey{en-eq-307-22}P_k(\theta)\equiv 0 \pmod{\mathfrak{p}_k},\quad k=1, 2, \cdots, \lambda\tag{22}\]
as well as the further conditions
\[\EqKey{en-eq-307-23}P_k(\theta)\not\equiv 0 \pmod{\mathfrak{p}_k^2}\tag{23}\]
whenever \(e_k>1\). We may also suppose \(\theta\) chosen as a primitive integer of \(\mathfrak{K}\).

Now let \(f(x)=0\) be the irreducible equation of degree \(n\) satisfied by \(\theta\). Choosing the exponent \(\nu\) sufficiently large, we can then give a decomposition \Go{en-eq-301-11}{(11)} of \(f(x)\mon{p^{\nu}}\) into \(\lambda\) irreducible factors \(f_1(x)\), \(f_2(x)\), \(\cdots\), \(f_{\lambda}(x)\) associated with the \(\lambda\) prime ideals \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\cdots\), \(\mathfrak{p}_{\lambda}\) by the main theorem on \Go{en-f-FR3-77}{p. 77}. In view of \Go{en-eq-307-22}{(22)} it follows from \Go{en-eq-298-6}{(6)} and \Go{en-eq-298-7}{(7)} that for every index \(k\mon{p}\) the polynomial \(f_k(x)\) is divisible by the prime function \(P_k(x)\). If \(P_k(x)^e\) is the highest power of this prime function dividing \(f_k(x)\mon{p}\), we have
\[\EqKey{en-eq-308-24}f_k(x)\equiv P_k(x)^e G(x) \pmod{p}\tag{24}\]
where \(G(x)\not\equiv 0\ (\operatorname{modd} p, P_k)\). If \(e_k=1\), the polynomial \(f_k(x)\) has degree \(n_k=g_k\), and then, since \(P_k(x)\) already has degree \(g_k\), we must have \(e=1\) and \(G(x)\equiv 1 \pmod{p}\) in \Go{en-eq-308-24}{(24)}. If \(e_k>1\), condition \Go{en-eq-307-23}{(23)} holds. Now from \Go{en-eq-308-24}{(24)} it follows that
\[f_k(\theta)\equiv P_k(\theta)^e G(\theta) \pmod{\mathfrak{p}_k^{e_k}}.\]
Further \(G(\theta)\not\equiv 0 \pmod{\mathfrak{p}_k}\), and \(\mathfrak{p}_k^e\) is the highest power of \(\mathfrak{p}_k\) dividing \(P_k(\theta)^e\), whereas for sufficiently large \(\nu\) the number \(f_k(\theta)\) is certainly divisible by \(\mathfrak{p}_k^{e_k}\). Thus we must have \(e\geqq e_k\). Comparing the degrees of the polynomials on the left and right in \Go{en-eq-308-24}{(24)} gives \(e=e_k\), \(G(x)\equiv 1 \pmod{p}\) and hence
\[\EqKey{en-eq-308-25}f_k(x)\equiv P_k(x)^{e_k} \pmod{p},\quad f_k(x)=P_k(x)^{e_k}+pM_k(x).\tag{25}\]
For sufficiently large \(\nu\) the number \(f_k(\theta)\) becomes divisible by any power of \(\mathfrak{p}_k\), however high we choose it. Let it at any rate be higher than the \(e_k\)th power. Then if \(e_k>1\), \(\mathfrak{p}_k^{e_k}\) is also the highest power dividing \(pM_k(\theta)\). We now have \(M_k(\theta)\not\equiv 0 \pmod{\mathfrak{p}_k}\), so that the polynomial \(M_k(x)\mon{p}\) introduced in \Go{en-eq-308-25}{(25)} is not divisible by \(P_k(x)\). We have therefore as our result the theorem: \emph{The decomposition \Go{en-eq-301-11}{(11)} of the left side \(f(x)\) of the equation for the chosen primitive number \(\theta\) of \(\mathfrak{K}\) can be put in the form}
\[\EqKey{en-eq-308-26}f(x)\equiv\prod_{k=1}^{\lambda}\left(P_k(x)^{e_k}+pM_k(x)\right) \pmod{p^{\nu}}\tag{26}\]
\NFolio{FR3}{107}\emph{where \(P_1(x)\), \(P_2(x)\), \(\cdots\), \(P_{\lambda}(x)\) are the prime functions} \(\mkern-8mu\mon{p}\) \emph{of degrees \(g_1\), \(g_2\), \(\cdots\), \(g_{\lambda}\) chosen arbitrarily at the outset and for the polynomials \(M_k(x)\) in all cases \(e_k>1\) we have the conditions}
\[M_k(x)\not\equiv 0\quad (\operatorname{modd} p, P_k).\tag{27}\]

Now just as above [formulas \Go{en-eq-303-14}{(14)} ff.] we show that for every index \(k\) the \(n_k\) numbers
\[\EqKey{en-eq-309-28}\theta^l P_k(\theta)^m,\quad l=0, 1, \cdots, (g_k-1);\quad m=0, 1, \cdots, (e_k-1)\tag{28}\]
give us a residue basis for \(\mathfrak{e}\mon{\mathfrak{p}_k^{e_k}}\). For \(e_k>1\) condition \Go{en-eq-307-23}{(23)} is essential. For \(e_k=1\) we already have a residue basis in \(1\), \(\theta\), \(\theta^2\), \(\cdots\), \(\theta^{g_k-1}\), since by \Go{en-eq-298-6}{(6)} and \Go{en-eq-298-7}{(7)} we can show at once that
\[c_0+c_1\theta+c_2\theta^2+\cdots+c_{g_k-1}\theta^{g_k-1}\equiv 0 \pmod{\mathfrak{p}_k}\]
holds for rational integers \(c\) only if
\[c_0+c_1x+c_2x^2+\cdots+c_{g_k-1}x^{g_k-1}\equiv 0\quad (\operatorname{modd} p, P_k)\]
holds, that is, only if (since \(P_k\) has degree \(g_k\)) all the \(c\) are divisible by \(p\). It follows just as above that for every index \(k\) all the integers of \(\mathfrak{K}\mon{\mathfrak{p}_k^{\nu}}\) are congruent for arbitrarily large \(\nu\) to ring elements of \(\mathfrak{O}(\theta)\)\Fn{For clarity we write \(J(\theta)\) for the index of the number \(\theta\) and \(\mathfrak{O}(\theta)\) for the number ring corresponding to \(\theta\).}. Thus we have the theorem: \emph{In the number ring \(\mathfrak{O}(\theta)\) we have constructed, the partial conductors \(\mathfrak{f}_{\mathfrak{p}_1}\), \(\mathfrak{f}_{\mathfrak{p}_2}\), \(\cdots\), \(\mathfrak{f}_{\mathfrak{p}_{\lambda}}\) are all equal to the unit ideal \(\mathfrak{e}\).}

From here we come straight back to \Sp{Dedekind}'s theory of the connection between higher congruences and the decompositions of rational primes into prime ideals, which we presented at least in part in the preceding chapter. The discussion there concerned the case in which \(p\) does not divide the index \(J(\theta)\). On \Go{en-f-FR3-57}{p. 57} we described the difficulty that even in cubic fields \(\mathfrak{K}\) it may happen that a prime \(p\) divides the indices \(J(\theta)\) of \emph{all} the integers of \(\mathfrak{K}\). We will now call such primes \(p\) ``common index divisors.'' For these \Sp{Dedekind} had been unable to carry out the decomposition into prime ideals on the basis of the theory of higher congruences.

We can now deal directly also with the second part of \Sp{Dedekind}'s paper cited on \Go{en-f-FR3-53}{p. 53}, which develops a criterion for a common index divisor \(p\). If \(p\) is not a common index divisor, we choose \(\theta\) such that \(J(\theta)\) is not divisible by \(p\). Then \Sp{Dedekind}'s theorem on \Go{en-f-FR3-57}{p. 57} applies, and the distinctness of the prime functions \(P_1\), \(P_2\), \(\cdots\), \(P_{\nu}\) in that theorem shows at once \emph{that if a prime \(p\) is not a ``common index divisor,''} \NFolio{FR3}{108}\emph{for no degree \(g\) is the number, say \(A_g\), of distinct prime ideal divisors of degree \(g\) greater than the number \(\chi(g)\) of distinct prime functions \(\mkern-8mu\mon{p}\) of degree \(g\),}
\[\EqKey{en-eq-311-29}A_g\leqq\chi(g),\quad g=1, 2, \cdots, n\text{\FnM{en18}}.\tag{29}\]\par\nobreak \FnT{en18}{The number \(\chi(g)\) is given in \Go{en-eq-164-5}{(5)} on p. 52. The degree \(g\) of a prime ideal of the field \(\mathfrak{K}\) is of course never \(>n\).}

Now this theorem has a converse. Suppose that for a given prime all the conditions \Go{en-eq-311-29}{(29)} hold. We can then carry out the steps above leading to the decomposition \Go{en-eq-308-26}{(26)} in such a way that the \(\lambda\) prime functions \(P_k(x)\) are \emph{all distinct}. From this we infer that all the characteristic numbers \(\gamma_{ik}\) vanish. For we have
\[f_i(\theta)=P_i(\theta)^{e_i}+pM_i(\theta)\equiv P_i(\theta)^{e_i}\not\equiv 0 \pmod{\mathfrak{p}_k}\]
since the \(\lambda\) prime functions are distinct and so
\[P_i(x)\not\equiv 0\quad (\operatorname{modd} p, P_k).\]
Thus all the numbers \(\gamma_k\) to be calculated by \Go{en-eq-291-1}{(1)} on \Go{en-f-FR3-98}{p. 98} vanish as well. Now we have already found that all the partial conductors \(\mathfrak{f}_{\mathfrak{p}_1}\), \(\mathfrak{f}_{\mathfrak{p}_2}\), \(\cdots\), \(\mathfrak{f}_{\mathfrak{p}_{\lambda}}\) equal the unit ideal \(\mathfrak{e}\). Hence by \Go{en-eq-295-9}{(9)} on \Go{en-f-FR3-100}{p. 100} we also have \(\mathfrak{f}_p=\mathfrak{e}\), so that every integer of \(\mathfrak{K}\) is congruent to a number of the ring \(\mathfrak{O}(\theta)\mon{p}\). Thus by the discussion on \Go{en-f-FR3-53}{pp. 53} ff. \(p\) does not divide \(J(\theta)\) and so is not a common index divisor.

If on the other hand for a given \(p\) the inequality \(A_g>\chi(g)\) holds for even a single degree \(g\), we can find no \(\theta\) for which \(J(\theta)\) would fail to be divisible by \(p\). For otherwise we could infer at once that all the conditions \Go{en-eq-311-29}{(29)} hold. Thus the following theorem characterizes the common index divisors \(p\): \emph{A prime \(p\) is a common index divisor for our number field \(\mathfrak{K}\) if and only if for some one of the degrees \(g=1,\penalty300  2,\penalty300  \cdots,\penalty300  n\) the number \(A_g\) of distinct prime ideal divisors of \(p\) exceeds the number \(\chi(g)\) of distinct prime functions \(\mkern-8mu\mon{p}\) of degree \(g\).}

The primary prime functions of the first degree \(\mkern-8mu\mon{p}\) are
\[x, x+1, x+2, \cdots, x+(p-1)\]
their number equals \(p\). If the number \(A_1\) of distinct prime ideal divisors of the first degree of \(p\) is to exceed \(p\), then, since the total number \(\lambda\) of distinct prime ideal divisors of \(p\) is no greater than the degree \(n\) of the field, the condition \(n\geqq p+1\) must hold. Taking the lowest case \(p=2\), the degree of the field must be at least \(3\) if the prime \(2\) is to be a common index divisor.

An example already given by \Sp{Dedekind} is very easily handled by \Sp{Ore}'s theorems. Let the cubic field \(\mathfrak{K}\) be given by the irreducible equation
\[f(x)=x^3-x^2-2x-8=0\tag{30}\]
\NFolio{FR3}{109}and let \(\theta\) be a root. Form the different \(d(\theta)\) and the products \(\theta\cdot d(\theta)\) and \(\theta^2\cdot d(\theta)\). Using the equation
\[\EqKey{en-eq-315-31}\theta^3=\theta^2+2\theta+8\tag{31}\]
we find
\[\begin{aligned} d(\theta)&=3\theta^2-2\theta-2,\\ \theta d(\theta)&=\theta^2+4\theta+24,\\ \theta^2 d(\theta)&=5\theta^2+26\theta+8, \end{aligned}\]
so that \(d=d(\theta)\) satisfies the cubic equation
\[\begin{vmatrix} 3, & -2, & -2-d \\ 1, & 4-d, & 24 \\ 5-d, & 26, & 8 \end{vmatrix}=0.\]
From \Go{en-eq-35-11}{(11)} on \Go{en-f-FR3-9}{p. 9} we have for the norm of the different \(d(\theta)\) and hence for the discriminant \(D(\theta)\)
\[D(\theta)=-N\left(d(\theta)\right)=\begin{vmatrix} 3, & -2, & -2 \\ 1, & 4, & 24 \\ 5, & 26, & 8 \end{vmatrix}=-2^2\cdot 503.\]
Since \(503\) is prime, we must first decide whether the fundamental number \(\mathbf{D}\) of the field equals \(-503\) or \(-2012\). To this end form the number
\[\eta=\frac{1}{2}\theta^2-\frac{1}{2}\theta-1\]
and with the help of \Go{en-eq-315-31}{(31)} we find
\[\EqKey{en-eq-315-32}\theta^2=2+\theta+2\eta,\quad \eta^2=-2+2\theta-\eta,\quad \theta\eta=4.\tag{32}\]
From the last two equations it follows that
\[\eta^3+\eta^2+2\eta-8=0\]
so that \(\eta\) too is an integer of the field. From the equations
\[\begin{aligned} 1&=1\cdot 1+0\cdot\theta+0\cdot\eta,\\ \theta&=0\cdot 1+1\cdot\theta+0\cdot\eta,\\ \theta^2&=2\cdot 1+1\cdot \theta+2\cdot\eta \end{aligned}\]
we find further
\[\begin{gathered} D(\theta)=D(1, \theta, \theta^2)=\begin{vmatrix} 1, & 0, & 0 \\ 0, & 1, & 0 \\ 2, & 1, & 2 \end{vmatrix}^2\cdot D(1, \theta, \eta),\\ -4\cdot 503=4\cdot D(1, \theta, \eta). \end{gathered}\]
Thus the fundamental number is \(\mathbf{D}=-503\), and we have in \(1\), \(\theta\), \(\eta\) a basis of the field, while the index \(J(\theta)\) equals \(2\).

Now since \(2^2\) is the highest power of \(2\) dividing \(D(\theta)\), by the main theorem on \Go{en-f-FR3-77}{p. 77} we must decompose \(f(x)\mon{8}\) into irreducible factors. The decomposition is
\[f(x)\equiv x(x+1)(x+6) \pmod{8}.\]
Thus \(2\) is the product of three prime ideals of the first degree, so that \(2\) is indeed a common index divisor. We can also verify at once by direct calculation that every integer of the field
\[\omega=e_1+e_2\theta+e_3\eta\]
\NFolio{FR3}{110}has even index. For from \Go{en-eq-315-32}{(32)} we have \(\theta^2\equiv\theta\), \(\eta^2\equiv\eta \pmod{2}\) and hence \(\omega^2\equiv\omega \pmod{2}\). Thus \(D(\omega)\equiv 0 \pmod{2}\), but the fundamental number is odd. The three prime ideal divisors of \(2\) are
\[\mathfrak{p}_1=[2, \theta, \eta],\quad \mathfrak{p}_2=[2, 1+\theta, \eta],\quad \mathfrak{p}_3=[2, \theta, 1+\eta]\]
all three are in fact divisors of \(2\), and we recognize at once that they are all distinct.

\Head{\SecKey{1.3-s8}\HeadMark{1.3-h317}{§ 8. Image Fields of the Prime Ideals p\_k}§ 8. Image Fields of the Prime Ideals \(\mathfrak{p}_k\).}
\Sp{Öystein Ore} makes an exceedingly important use of the primitive integer \(\theta\) chosen at the beginning of the preceding section in defining a new number field, which he calls the ``image field of the prime ideal \(\mathfrak{p}_k\).'' We must preface this with a few auxiliary considerations.

By \Go{en-eq-302-12}{(12)} on \Go{en-f-FR3-103}{p. 103} the individual factor \(f_k(x)\) in the decomposition \(\mkern-8mu\mon{p^{\nu}}\) of the left side \(f(x)\) of the equation for \(\theta\) has the form
\[\EqKey{en-eq-319-1}f_k(x)=P_k(x)^{e_k}+pM_k(x)\tag{1}\]
where the details given above apply to the constituents of the right side of this equation. Since we have \(\mathfrak{f}_{\mathfrak{p}_k}=\mathfrak{e}\) for the partial conductor and the characteristic numbers \(\gamma_{k1}\), \(\gamma_{k2}\), \(\cdots\), \(\gamma_{k,k-1}\), \(\gamma_{k,k+1}\), \(\cdots\), \(\gamma_{k\lambda}\) all vanish, it follows from \(f(\theta)=0\) that the congruence
\[\EqKey{en-eq-319-2}f_k(\theta)\equiv 0 \pmod{\mathfrak{p}_k^{\nu e_k}}.\tag{2}\]
must hold. Since \(\mathfrak{f}_{\mathfrak{p}_k}=\mathfrak{e}\), every integer of the field \(\alpha\mon{\mathfrak{p}_k^{\nu e_k}}\) is congruent to a number \(G(\theta)\) of the ring \(\mathfrak{O}(\theta)\),
\[\EqKey{en-eq-319-3}\alpha\equiv G(\theta) \pmod{\mathfrak{p}_k^{\nu e_k}}.\tag{3}\]
By \Go{en-eq-319-2}{(2)} we may take the degree of the polynomial \(G(x)\) less than the degree \(n_k\) of \(f_k(x)\). Taken in this way, the polynomial \(G(x)\) is then uniquely determined \(\mkern-8mu\mon{p^{\nu}}\) for \(\alpha\), since in \(\mathfrak{K}\) we have in all \(p^{\nu n_k}\) classes of integers \(\mkern-8mu\mon{\mathfrak{p}_k^{\nu e_k}}\).

We must first say something about the form of the polynomial \(G(x)\) when the highest power of \(\mathfrak{p}_k\) dividing \(\alpha\) is \(\mathfrak{p}_k^m\) with \(m<\nu e_k\). Let division of \(m\) by \(e_k\) give
\[\EqKey{en-eq-320-4}m=qe_k+r,\quad q<\nu,\quad r<e_k.\tag{4}\]
For \(q\geqq 1\) the congruence
\[G(\theta)\equiv 0 \pmod{\mathfrak{p}_k^{qe_k}}\]
gives, by \Go{en-eq-298-6}{(6)} and \Go{en-eq-298-7}{(7)} on \Go{en-f-FR3-101}{p. 101},
\[G(x)\equiv 0\quad (\operatorname{modd} p, P_k).\]
Now if \(G(x)\not\equiv 0 \pmod{p}\), we should have a representation
\[G(x)=P_k(x)^e H(x)+pG_1(x)\]
with a polynomial \(H(x)\) that is not divisible \(\mkern-8mu\mon{p}\) by \(P_k\) and for which we must therefore have \(H(\theta)\not\equiv 0 \pmod{\mathfrak{p}_k}\). But now on account of the degree of \(G(x)\) we must have \(e<e_k\). Thus if \(e_k=1\), it \NFolio{FR3}{111}follows that \(e=0\), and then \(G(\theta)\) would no more be divisible by \(\mathfrak{p}_k\) than would \(H(\theta)\). But if \(e_k>1\), then \(P_k(\theta)\) is divisible by \(\mathfrak{p}_k\) but not by \(\mathfrak{p}_k^2\), and so \(G(\theta)\) could not now be divisible by \(\mathfrak{p}_k^{e_k}\). Thus if \(q\geqq 1\), we have \(G(x)\equiv 0 \pmod{p}\), so that we can put \(G(x)=pG_1(x)\). If \(q\geqq 2\), then \(G_1(\theta)\) is still divisible by \(\mathfrak{p}_k^{e_k}\), so that we can apply the same argument to \(G_1(x)\). Continuing in the same way, we find \(G(x)\equiv 0 \pmod{p^q}\).

If now \(r=0\), we put \(G(x)=p^q Q(x)\) and find, since \(Q(\theta)\) is not divisible by \(\mathfrak{p}_k\), that \(Q(x)\not\equiv 0\ (\operatorname{modd} p, P_k)\). If \(r>0\), which presupposes \(e_k>1\), then \(p^{-q}G(\theta)\) is divisible by \(\mathfrak{p}_k^r\), and since in this case \(P_k(\theta)\) is not divisible by \(\mathfrak{p}_k^2\), we easily find the congruence
\[p^{-q}G(x)\equiv P_k(x)^r Q(x) \pmod{p}.\]
Here
\[\EqKey{en-eq-321-5}Q(x)\not\equiv 0\quad (\operatorname{modd} p, P_k)\tag{5}\]
holds. In every case (including \(r=0\)) we find the following result: \emph{If the highest power of the prime ideal \(\mathfrak{p}_k\) dividing \(\alpha\) and hence \(G(\theta)\) is \(\mathfrak{p}_k^m\) with \(m<\nu e_k\), then \(G(x)\) admits the representation}
\[\EqKey{en-eq-321-6}G(x)\equiv p^q P_k(x)^r Q(x) \pmod{p^{q+1}}\tag{6}\]
\emph{where \(Q(x)\) satisfies condition \Go{en-eq-321-5}{(5)} and the numbers \(q\) and \(r\) are given by \Go{en-eq-320-4}{(4)}.} Conversely it is clear at once that under conditions \Go{en-eq-321-6}{(6)} and \Go{en-eq-321-5}{(5)} the highest power of the prime ideal \(\mathfrak{p}_k\) dividing the number \(G(\theta)\) is \(\mathfrak{p}_k^m\).

In particular, if \(\alpha\) is a primitive integer of \(\mathfrak{K}\), let \(\alpha\) satisfy the equation of degree \(n\) irreducible over \(\mathfrak{R}\)
\[F(x)=0.\]
In the decomposition of \(F(x)\mon{p^{\nu}}\) let \(F_k(x)\) be the irreducible factor of degree \(n_k\) corresponding to the prime ideal \(\mathfrak{p}_k\). We apply to \(\alpha\) and \(F(x)\) the arguments given in the preceding chapter for \(\theta\) and \(f(x)\). Thus for instance let \(p^{\delta}\) be the highest power of our prime \(p\) dividing the discriminant \(D(F)\), and \(p^{\iota}\) the highest power of the prime \(p\) dividing the index \(J\) of the number \(\alpha\).

About the factor \(F_k(x)\) we can then say the following. We write out congruence \Go{en-eq-319-3}{(3)} for \(\alpha\) and append the \((n_k-1)\) corresponding congruences for \(\theta\alpha\), \(\theta^2\alpha\), \(\cdots\), \(\theta^{n_k-1}\alpha\), which we can calculate from the first congruence by means of \Go{en-eq-319-2}{(2)},
\[\EqKey{en-eq-323-7}\left\{\begin{array}{rl} \alpha & \equiv a_{11}+a_{12}\theta+\cdots+a_{1,n_k}\theta^{n_k-1}, \\ \theta\alpha & \equiv a_{21}+a_{22}\theta+\cdots+a_{2,n_k}\theta^{n_k-1}, \\ \hdotsfor{2} \\ \theta^{n_k-1}\alpha & \equiv a_{n_k,1}+\cdots+a_{n_k,n_k}\theta^{n_k-1} \end{array}\right\} \pmod{\mathfrak{p}_k^{\nu e_k}}.\tag{7}\]
\NFolio{FR3}{112}If now we define the primary polynomial \(\Phi_k(x)\) of degree \(n_k\) by
\[\EqKey{en-eq-323-8}\begin{vmatrix} a_{11}-x, & a_{12}, & \cdots, & a_{1,n_k} \\ a_{21}, & a_{22}-x, & \cdots, & a_{2,n_k} \\ \hdotsfor{4} \\ a_{n_k,1} & & \cdots, & a_{n_k,n_k}-x \end{vmatrix}=(-1)^{n_k}\Phi_k(x)\tag{8}\]
then from \Go{en-eq-323-7}{(7)} we have the congruence
\[\Phi_k(\alpha)\equiv 0 \pmod{\mathfrak{p}_k^{\nu e_k}}\]
and so, since \(\iota<\delta\), by the theorem on \Go{en-f-FR3-78}{p. 78} we have the polynomial congruence
\[\EqKey{en-eq-323-9}F_k(x)\equiv\Phi_k(x) \pmod{p^{\nu-\delta}}.\tag{9}\]
If we choose \(\nu>2\delta\), we see from this that the same highest power of \(p\) divides the discriminants \(D(F_k)\) and \(D(\Phi_k)\), since the exponent of this power is in any case no greater than \(\delta\).

The factor \(f_k(x)\) irreducible \(\mkern-8mu\mon{p^{\nu}}\) is a polynomial of degree \(n_k\) irreducible over the rational field \(\mathfrak{R}\). We set this polynomial by itself equal to \(0\),
\[\EqKey{en-eq-324-10}f_k(x)=0\tag{10}\]
choose any root \(\overline{\theta}\) of this equation and adjoin it to the rational field. Following \Sp{Öystein Ore}, we call the field of degree \(n_k\) thus formed the ``image field of the prime ideal \(\mathfrak{p}_k\)'' and denote it by \(\mathfrak{A}_k\)\Fn{\Sp{Dedekind} too, in proving his discriminant theorem (cf. \Go{en-f-FR3-119}{p. 119}), makes essential use of a number field which he defines by setting a single one of the prime functions \(P_1(x)\), \(P_2(x)\), \(\cdots\), \(P_{\lambda}(x)\) equal to zero. Likewise \Sp{Hensel} in his paper ``Über die Entwicklung der algebraischen Zahlen in Potenzreihen,''\Qm{13} Math. Ann., vol. 55, 1901, works with ``image fields.''}\Qt{13}{``On the expansion of algebraic numbers in power series''}. We will mark the numbers and ideals of the image field \(\mathfrak{A}_k\) with a bar above them, and likewise the norms, indices, etc., referring to this field.

The special simplicity of the image field \(\mathfrak{A}_k\) is due to the fact that \(f_k(x)\) itself is already irreducible \(\mkern-8mu\mon{p^{\nu}}\). Thus by the main theorem on \Go{en-f-FR3-77}{p. 77} the rational prime \(p\) in the image field \(\mathfrak{A}_k\) is a power of a prime ideal \(\overline{\mathfrak{p}}_k\). By the first theorem of \Go{en-1.2-s12}{§ 12}, \Go{en-f-FR3-68}{p. 68}, the polynomial \(f_k(x)\) irreducible \(\mkern-8mu\mon{p^{\nu}}\) is congruent modulo \(p\) to a power of a certain prime function. By \Go{en-eq-319-1}{(1)} this is our prime function \(P_k(x)\) of degree \(g_k\), which is connected with \(e_k\) and \(n_k\) by the equation
\[e_kg_k=n_k\tag{11}\]
Since \(f_k(\overline{\theta})=0\), we have the congruence
\[P_k(\overline{\theta})\equiv 0 \pmod{\overline{\mathfrak{p}}_k}\tag{12}\]
and in fact by \Go{en-eq-298-6}{(6)} and \Go{en-eq-298-7}{(7)} on \Go{en-f-FR3-101}{p. 101} \(\overline{\theta}\mon{\overline{\mathfrak{p}}_k}\) satisfies no congruence of lower degree. It follows that there are in all \(p^{g_k}\mon{\overline{\mathfrak{p}}_k}\) incongruent numbers in the ring \(\mathfrak{O}(\overline{\theta})\). If \(e_k=1\), then \NFolio{FR3}{113}\(g_k=n_k\), and even \(\mkern-8mu\mon{p}\) we have only \(p^{g_k}=p^{n_k}\) incongruent integers of the field \(\mathfrak{A}_k\). It follows that now \([p]\) is itself the prime ideal \(\overline{\mathfrak{p}}_k\) and that for the conductor we have \(\overline{\mathfrak{f}}_{p}=\overline{\mathfrak{e}}\). If \(e_k>1\), we infer from the condition
\[M_k(x)\not\equiv 0\quad (\operatorname{modd} p, P_k)\]
now in force that \(M_k(\overline{\theta})\not\equiv 0 \pmod{\overline{\mathfrak{p}}_k}\). If \(\overline{\mathfrak{p}}_k^{\varkappa}\) is the highest power dividing \(P_k(\overline{\theta})\), we see from \Go{en-eq-319-1}{(1)}, in view of \Go{en-eq-319-2}{(2)}, that we must have
\[[p]=\overline{\mathfrak{p}}_k^{\varkappa e_k}\]
But we know already from the number of incongruent ring elements \(\mkern-8mu\mon{\overline{\mathfrak{p}}_k}\) that \(\overline{N}(\overline{\mathfrak{p}}_k)\geqq p^{g_k}\). It follows that
\[\overline{N}([p])\geqq p^{\varkappa e_kg_k}=p^{\varkappa n_k}.\]
Yet the norm of \([p]\) in \(\mathfrak{A}_k\) equals \(p^{n_k}\). Accordingly we have
\[\varkappa=1,\quad [p]=\overline{\mathfrak{p}}_k^{e_k},\quad \overline{N}(\overline{\mathfrak{p}}_k)=p^{g_k},\quad \overline{\mathfrak{f}}_{\overline{\mathfrak{p}}_k}=\overline{\mathfrak{e}}.\tag{13}\]
\emph{In the \(k\)th image field \(\mathfrak{A}_k\) the rational prime \(p\) is the \(e_k\)th power of a prime ideal \(\overline{\mathfrak{p}}_k\) of degree \(g_k\), and the partial conductors \(\overline{\mathfrak{f}}_{\overline{\mathfrak{p}}_k}\) and \(\overline{\mathfrak{f}}_p\) equal the unit ideal \(\overline{\mathfrak{e}}\).} The statement about \(\overline{\mathfrak{f}}_p\) follows from \Go{en-eq-295-9}{(9)} on \Go{en-f-FR3-100}{p. 100} or again by repeating the argument on \Go{en-f-FR3-103}{pp. 103} ff.

In the latter way we find for every integer \(\overline{\alpha}\) in \(\mathfrak{A}_k\) a representation
\[\EqKey{en-eq-326-14}\overline{\alpha}\equiv G(\overline{\theta}) \pmod{\overline{\mathfrak{p}}_k^{\nu e_k}}\tag{14}\]
where the degree of the polynomial \(G(x)\) is at most \((n_k-1)\). We have
\[\overline{N}(\overline{\mathfrak{p}}_k^{\nu e_k})=p^{\nu n_k}\]
incongruent number classes \(\mkern-8mu\mon{\overline{\mathfrak{p}}_k^{\nu e_k}}\) in \(\mathfrak{A}_k\), so the polynomial \(G(x)\) used on the right in \Go{en-eq-326-14}{(14)} is uniquely determined \(\mkern-8mu\mon{p^{\nu}}\) for each number \(\overline{\alpha}\).

We now introduce a relation between the original field \(\mathfrak{K}\) and the \(k\)th image field \(\mathfrak{A}_k\) \emph{by making two integers \(\alpha\) and \(\overline{\alpha}\) of these two fields correspond to one another when one and the same polynomial \(G(x)\), taken of course \(\mkern-8mu\mon{p^{\nu}}\), occurs on the right in their congruences \Go{en-eq-319-3}{(3)} and \Go{en-eq-326-14}{(14)}.} The correspondence thus concerns the \emph{number classes} of our fields \(\mkern-8mu\mon{\mathfrak{p}_k^{\nu e_k}}\) and \(\mkern-8mu\mon{\overline{\mathfrak{p}}_k^{\nu e_k}}\) respectively. These number classes are in one-to-one correspondence.

We prove the theorem following \Go{en-eq-321-5}{(5)} and \Go{en-eq-321-6}{(6)} on the form of the polynomial \(G(x)\) for the image field \(\mathfrak{A}_k\) too, by precisely the same argument: \emph{If \(\overline{\mathfrak{p}}_k^m\) with \(m<\nu e_k\) is the highest power of the prime ideal \(\overline{\mathfrak{p}}_k\) dividing \(\overline{\alpha}\), and we again use equation \Go{en-eq-320-4}{(4)} to define the numbers \(q\) and \(r\), then \(G(x)\) has the form}
\[G(x)\equiv p^q P_k(x)^r Q(x) \pmod{p^{q+1}}\tag{15}\]
\emph{and we have}
\[Q(x)\not\equiv 0\quad (\operatorname{modd} p, P_k)\tag{16}\]
\emph{just as conversely it follows from this representation of \(G(x)\) that \(\overline{\mathfrak{p}}_k^m\) is the highest power of the prime ideal \(\overline{\mathfrak{p}}_k\) dividing \(\overline{\alpha}\).}

\NFolio{FR3}{114}This has the following immediate consequence: \emph{If \(\mathfrak{p}_k^m\) with \(m<\nu e_k\) is the highest power dividing an integer \(\alpha\) of \(\mathfrak{K}\), then \(\overline{\mathfrak{p}}_k^m\) is the highest power of the prime ideal \(\overline{\mathfrak{p}}_k\) dividing any corresponding number \(\overline{\alpha}\) of the \(k\)th image field \(\mathfrak{A}_k\). If two integers \(\alpha_1\) and \(\alpha_2\) of \(\mathfrak{K}\) satisfy the congruence}
\[\alpha_1\equiv\alpha_2 \pmod{\mathfrak{p}_k^m},\quad m<\nu e_k\tag{17}\]
\emph{the numbers \(\overline{\alpha}_1\) and \(\overline{\alpha}_2\) of \(\mathfrak{A}_k\) assigned to them satisfy the congruence}
\[\overline{\alpha}_1\equiv\overline{\alpha}_2 \pmod{\overline{\mathfrak{p}}_k^m}\tag{18}\]
\emph{and conversely.} We need only observe that to the number \((\alpha_1-\alpha_2)\) of \(\mathfrak{K}\) there corresponds the number \((\overline{\alpha}_1-\overline{\alpha}_2)\) of the image field \(\mathfrak{A}_k\). It goes without saying that the class of numbers \(\alpha\) congruent \(\mkern-8mu\mon{\mathfrak{p}_k^{\nu e_k}}\) to \(0\) and the class of numbers \(\overline{\alpha}\) of the image field \(\mathfrak{A}_k\) congruent \(\mkern-8mu\mon{\overline{\mathfrak{p}}_k^{\nu e_k}}\) to \(0\) correspond to each other.

If, as just now, the numbers \(\overline{\alpha}_1\), \(\overline{\alpha}_2\) of \(\mathfrak{A}_k\) correspond to the numbers \(\alpha_1\), \(\alpha_2\), then \((\alpha_1+\alpha_2)\) too will correspond to the number \((\overline{\alpha}_1+\overline{\alpha}_2)\). But the two products \(\alpha_1\cdot\alpha_2\) and \(\overline{\alpha}_1\cdot\overline{\alpha}_2\) also correspond, since in reducing the degrees of the polynomials \(G\) or of their products for \(\theta\) and \(\overline{\theta}\) respectively we have to use congruences of the same form,
\[f_k(\theta)\equiv 0 \pmod{\mathfrak{p}_k^{\nu e_k}},\quad f_k(\overline{\theta})\equiv 0 \pmod{\overline{\mathfrak{p}}_k^{\nu e_k}}\]
By induction we find further \emph{that if \(\alpha\) and \(\overline{\alpha}\) correspond, then \(H(\alpha)\) and \(H(\overline{\alpha})\) are likewise corresponding numbers, where \(H(x)\) is any polynomial.}

The partial conductor \(\mathfrak{f}_{\mathfrak{p}_k}\) of the ring \(\mathfrak{O}(\alpha)\) consists of the integers \(\varphi\) of \(\mathfrak{K}\) that give products congruent to ring elements \(H(\alpha)\) for every integer \(\omega\) of \(\mathfrak{K}\mon{\mathfrak{p}_k^{\nu e_k}}\),
\[\EqKey{en-eq-331-19}\varphi\cdot\omega-H(\alpha)\equiv 0 \pmod{\mathfrak{p}_k^{\nu e_k}}.\tag{19}\]
If \(\overline{\varphi}\), \(\overline{\omega}\), \(\overline{\alpha}\) are the corresponding numbers of \(\mathfrak{A}_k\), then the number on the left in \Go{en-eq-331-19}{(19)} corresponds in the image field to the number \(\overline{\varphi}\cdot\overline{\omega}-H(\overline{\alpha})\), for which we then have
\[\overline{\varphi}\cdot\overline{\omega}-H(\overline{\alpha})\equiv 0 \pmod{\overline{\mathfrak{p}}_k^{\nu e_k}}\]
Conversely this congruence again gives congruence \Go{en-eq-331-19}{(19)}. Thus the numbers \(\overline{\varphi}\) of the image field corresponding to the numbers \(\varphi\) form the partial conductor \(\overline{\mathfrak{f}}_{\overline{\mathfrak{p}}_k}\) of the ring \(\mathfrak{O}(\overline{\alpha})\) in \(\mathfrak{A}_k\). Now for the partial conductor we had by \Go{en-eq-278-14}{(14)} on \Go{en-f-FR3-92}{p. 92} the equality \(\mathfrak{f}_{\mathfrak{p}_k}=\mathfrak{p}_k^{\tau_k}\). Since \(\overline{\mathfrak{f}}_{\overline{\mathfrak{p}}_k}\) is divisible by the same highest power of \(\overline{\mathfrak{p}}_k\), we have the theorem: \emph{The partial conductor \(\overline{\mathfrak{f}}_{\overline{\mathfrak{p}}_k}\) of a number ring \(\mathfrak{O}(\overline{\alpha})\) in \(\mathfrak{A}_k\) is given by}
\[\overline{\mathfrak{f}}_{\overline{\mathfrak{p}}_k}=\overline{\mathfrak{p}}_k^{\tau_k}\tag{20}\]
\emph{if in \(\mathfrak{K}\) the partial conductor \(\mathfrak{f}_{\mathfrak{p}_k}\) of the corresponding ring \(\mathfrak{O}(\alpha)\) equals \(\mathfrak{p}_k^{\tau_k}\).}

\NFolio{FR3}{115}\Head{\SecKey{1.3-s9}\HeadMark{1.3-h332}{§ 9. The Different and Fundamental Number of a Number Field}§ 9. The Different and Fundamental Number of a Number Field.}
From the last theorems \Sp{Öystein Ore} succeeds in drawing important inferences about the different \(\mathfrak{d}\) and the fundamental number \(\mathbf{D}\) of the number field \(\mathfrak{K}\). The basic idea is that in the image field it is relatively easy to say how the different and the fundamental number are related to the rational prime \(p\), because the image field is defined by an equation whose left side is irreducible \(\mkern-8mu\mon{p^{\nu}}\)\Fn{We may say that in the image field the number corresponding to the number \(\lambda\) of factors for \(\mathfrak{K}\) is \(\overline{\lambda}=1\).}. By the relation we have established between the image field \(\mathfrak{A}_k\) and the field \(\mathfrak{K}\) we then learn something about \(\mathfrak{d}\) and \(\mathbf{D}\) in \(\mathfrak{K}\) itself.

The conductor \(\overline{\mathfrak{f}}_{\overline{\mathfrak{p}}_k}\) of the ring \(\mathfrak{O}(\overline{\theta})\) equals \(\overline{\mathfrak{e}}\). Go back to equation \Go{en-eq-295-9}{(9)} on \Go{en-f-FR3-100}{p. 100}. Since \(\overline{\lambda}=1\) and hence no number \(\gamma\) different from \(0\) occurs here, we also have \(\overline{\mathfrak{f}}_p=\overline{\mathfrak{e}}\). From \Go{en-eq-274-5}{(5)} on \Go{en-f-FR3-91}{p. 91} and \Go{en-eq-262-6}{(6)} on \Go{en-f-FR3-86}{p. 86} it follows that the prime ideal \(\overline{\mathfrak{p}}_k\) divides the different \(\overline{\mathfrak{d}}_k\) of the field and the different \(f_k'(\overline{\theta})\) of the number to the same power. In \(\mathfrak{K}\) the partial conductor \(\mathfrak{f}_{\mathfrak{p}_k}\) of the ring \(\mathfrak{O}(\theta)\) equals the unit ideal \(\mathfrak{e}\). Further we chose \(\theta\) so that \(\gamma_k=0\) [cf. \Go{en-eq-306-21}{(21)} on \Go{en-f-FR3-105}{p. 105}]. Thus the partial conductor \(\mathfrak{f}_p\) of the ring \(\mathfrak{O}(\theta)\) is not divisible by \(\mathfrak{p}_k\), so that here too the conductor \(\mathfrak{f}\) of the ring \(\mathfrak{O}(\theta)\) is not divisible by \(\mathfrak{p}_k\). Thus \(\mathfrak{p}_k\) divides the different \(\mathfrak{d}\) of the field and the different \(f'(\theta)\) of the number to the same power.

Differentiating congruence \Go{en-eq-301-11}{(11)} on \Go{en-f-FR3-102}{p. 102} again gives a valid congruence. If we substitute the number \(\theta\) for \(x\) in the latter and choose \(\nu\) sufficiently large, then on account of the factor \(f_k(\theta)\), \((\lambda-1)\) terms on the right become divisible by a higher power of \(\mathfrak{p}_k\) than is \(\mathfrak{d}\). But since the characteristic numbers \(\gamma_{k1}\), \(\gamma_{k2}\), \(\cdots\), \(\gamma_{k,k-1}\), \(\gamma_{k,k+1}\), \(\cdots\), \(\gamma_{k\lambda}\) vanish, the one term containing the factor \(f_k'(\theta)\) is divisible by the same highest power of \(\mathfrak{p}_k\) as \(f_k'(\theta)\). Thus this is the highest power of our prime ideal \(\mathfrak{p}_k\) dividing \(f'(\theta)\) too and hence also \(\mathfrak{d}\). But by the theorem of the preceding section the two corresponding numbers \(f_k'(\overline{\theta})\) and \(f_k'(\theta)\) are divisible by the same highest powers of \(\overline{\mathfrak{p}}_k\) and \(\mathfrak{p}_k\) respectively. Thus we have the theorem: \emph{If the highest power of the prime ideal \(\overline{\mathfrak{p}}_k\) dividing the different \(\overline{\mathfrak{d}}_k\) of the image field \(\mathfrak{A}_k\) is \(\overline{\mathfrak{p}}_k^{h_k}\), the corresponding power \(\mathfrak{p}_k^{h_k}\)} of \emph{the prime ideal \(\mathfrak{p}_k\) is the highest dividing the different \(\mathfrak{d}\) of the field \(\mathfrak{K}\).}

Supposing now the \(\lambda\) image fields \(\mathfrak{A}_1\), \(\mathfrak{A}_2\), \(\cdots\), \(\mathfrak{A}_{\lambda}\) formed, we apply this result to all \(\lambda\) indices \(k=1,\penalty300  2,\penalty300  \cdots,\penalty300  \lambda\). Then the different \(\mathfrak{d}\) of the field contains the factor
\[\mathfrak{p}_1^{h_1}\cdot\mathfrak{p}_2^{h_2}\cdots\mathfrak{p}_{\lambda}^{h_{\lambda}}\tag{1}\]
\NFolio{FR3}{116}but is divisible by no prime ideal divisor of \(p\) to a higher power. Since \(N(\mathfrak{d})=\lvert\mathbf{D}\rvert\), we have the result: \emph{The highest power of the prime \(p\) dividing the fundamental number \(\mathbf{D}\) of the field \(\mathfrak{K}\) is}
\[\EqKey{en-eq-336-2}p^{g_1h_1+g_2h_2+\cdots+g_{\lambda}h_{\lambda}}\tag{2}\]
\emph{if \(\overline{\mathfrak{p}}_k^{h_k}\) is the highest power of \(\overline{\mathfrak{p}}_k\) dividing the different \(\overline{\mathfrak{d}}_k\) and hence the different \(f_k'(\overline{\theta})\) of the number.} For the \(k\)th image field \(\mathfrak{A}_k\), since \(\overline{\mathfrak{p}}_k^{h_k}\) is the highest power of the prime ideal \(\overline{\mathfrak{p}}_k\) dividing the different \(\overline{\mathfrak{d}}_k\), we find the following: \emph{The prime \(p\) occurs to the highest power}
\[\EqKey{en-eq-336-3}p^{g_kh_k}\tag{3}\]
\emph{in the fundamental number \(\overline{\mathbf{D}}_k\) of the image field \(\mathfrak{A}_k\).}

Let us distinguish the conductors of rings \(\mathfrak{O}(\alpha)\) by appending the numbers \(\alpha\). Then for a ring \(\mathfrak{O}(\overline{\alpha})\) of the image field \(\mathfrak{A}_k\) let the following equation hold first of all, in accordance with equation \Go{en-eq-295-9}{(9)} on \Go{en-f-FR3-100}{p. 100} formed for \(\overline{\lambda}=1\),
\[\EqKey{en-eq-337-4}\overline{\mathfrak{f}}_p(\overline{\alpha})=\overline{\mathfrak{f}}_{\overline{\mathfrak{p}}_k}(\overline{\alpha})=\overline{\mathfrak{p}}_k^{\tau_k}.\tag{4}\]
By the last theorem of \Go{en-1.3-s8}{§ 8} and equation \Go{en-eq-295-8}{(8)} on \Go{en-f-FR3-100}{p. 100} the highest power of this prime ideal \(\mathfrak{p}_k\) dividing the conductor \(\mathfrak{f}_p(\alpha)\) for the corresponding ring \(\mathfrak{O}(\alpha)\) of the field \(\mathfrak{K}\) is \(\mathfrak{p}_k^{\gamma_k+\tau_k}\). By \Go{en-eq-274-5}{(5)} on \Go{en-f-FR3-91}{p. 91} the highest power of \(\overline{\mathfrak{p}}_k\) dividing the conductor \(\overline{\mathfrak{f}}(\overline{\alpha})\) of the ring \(\mathfrak{O}(\overline{\alpha})\) is \(\overline{\mathfrak{p}}_k^{\tau_k}\), and \(p\) has no prime ideal divisor other than \(\overline{\mathfrak{p}}_k\) in \(\mathfrak{A}_k\). The conductor \(\mathfrak{f}(\alpha)\) certainly has the divisor \(\mathfrak{p}_k^{\tau_k}\), but a higher power of \(\mathfrak{p}_k\) and powers of other prime ideal divisors of \(p\) in \(\mathfrak{K}\) may also occur as divisors of \(\mathfrak{f}(\alpha)\). If now \(\overline{F}_k(x)=0\) is the equation irreducible over the rational field satisfied by \(\overline{\alpha}\), we have by \Go{en-eq-262-6}{(6)} on \Go{en-f-FR3-86}{p. 86} the equations
\[F'(\alpha)=\mathfrak{d}\cdot\mathfrak{f}(\alpha),\quad \overline{F}_k'(\overline{\alpha})=\overline{\mathfrak{d}}_k\cdot\overline{\mathfrak{f}}(\overline{\alpha}).\tag{5}\]
In view of \Go{en-eq-336-2}{(2)} and \Go{en-eq-336-3}{(3)} we draw the conclusion: \emph{If \(p^{\delta}\) and \(p^{\overline{\delta}_k}\) are the highest powers of the prime \(p\) dividing the discriminants \(D(F)\) and \(D(\overline{F}_k)\) respectively, we certainly have}
\[\EqKey{en-eq-337-6}\overline{\delta}_k\leqq\delta.\tag{6}\]
We need only recall the equation defining the discriminant of a polynomial,
\[D(F)=(-1)^{1/2\,n(n-1)}N\left(F'(\alpha)\right).\]

As for the polynomial \(\overline{F}_k(x)\), we can argue as follows. Since the numbers \(\overline{\alpha}\), \(\overline{\theta}\overline{\alpha}\), \(\cdots\), \(\overline{\theta}^{n_k-1}\overline{\alpha}\) of \(\mathfrak{A}_k\) correspond to the numbers \(\alpha\), \(\theta\alpha\), \(\cdots\), \(\theta^{n_k-1}\alpha\) of \(\mathfrak{K}\), congruences \Go{en-eq-323-7}{(7)} on \Go{en-f-FR3-111}{p. 111} hold for these numbers when we replace \(\alpha\), \(\theta\) and \(\mathfrak{p}_k\) by \(\overline{\alpha}\), \(\overline{\theta}\) and \(\overline{\mathfrak{p}}_k\). From this we have the congruence
\[\Phi_k(\overline{\alpha})\equiv 0 \pmod{\overline{\mathfrak{p}}_k^{\nu e_k}}\tag{7}\]
where \(\Phi_k(x)\) denotes the polynomial defined in \Go{en-eq-323-8}{(8)} on \Go{en-f-FR3-112}{p. 112}. From this we now infer, as we did then from \Go{en-eq-323-9}{(9)} on \Go{en-f-FR3-112}{p. 112}, that we have the polynomial congruence
\[\overline{F}_k(x)\equiv\Phi_k(x) \pmod{p^{\nu-\overline{\delta}_k}}.\]
\NFolio{FR3}{117}By \Go{en-eq-337-6}{(6)} this congruence holds also \(\mkern-8mu\mon{p^{\nu-\delta}}\), and using \Go{en-eq-323-9}{(9)} on \Go{en-f-FR3-112}{p. 112} we find that for the two polynomials \(F_k(x)\) and \(\overline{F}_k(x)\) the congruence
\[\EqKey{en-eq-338-8}\overline{F}_k(x)\equiv F_k(x) \pmod{p^{\nu-\delta}}.\tag{8}\]
holds. If we adhere to the stipulation \(\nu>2\delta\) already made on \Go{en-f-FR3-112}{p. 112}, the discriminants \(D(F_k)\) and \(D(\overline{F}_k)\) will be divisible by the same highest power of \(p\).

We now denote, as on \Go{en-f-FR3-70}{pp. 70} ff., the highest powers of \(p\) dividing the discriminants \(D(F_k)\) and the resultants \(R(F_k, F_l)\) by \(p^{\delta_k}\) and \(p^{\varrho_{kl}}\) respectively and write \(g_kh_k=d_k\) for short. Let \(p^{\overline{\iota}_k}\) be the highest power of \(p\) dividing the index \(\overline{J}(\overline{\alpha})\) of the number \(\overline{\alpha}\) of \(\mathfrak{A}_k\). Then by the result just found and equation \Go{en-eq-213-2}{(2)} on \Go{en-f-FR3-69}{p. 69} we have first of all the relation
\[\EqKey{en-eq-339-9}\delta_k=2\overline{\iota}_k+d_k.\tag{9}\]
If we apply the discussion of the characteristic numbers \(\gamma\) also to the number \(\alpha\) and the polynomial \(F(x)\), then in our earlier notation \(\mathfrak{p}_k^{\gamma_{kl}}\) is the highest power of \(\mathfrak{p}_k\) dividing the number \(F_l(\alpha)\). Thus \(\overline{\mathfrak{p}}_k^{\gamma_{kl}}\) is the highest power of \(\overline{\mathfrak{p}}_k\) dividing the number \(F_l(\overline{\alpha})\) in \(\mathfrak{A}_k\), and we find that \(p^{g_k\gamma_{kl}}\) is the highest power of \(p\) contained in \(R(F_k, F_l)\) and hence by \Go{en-eq-338-8}{(8)} also in \(R(\overline{F}_k, F_l)\). For the definition of the resultant of the two polynomials \(\overline{F}_k(x)\) and \(F_l(x)\) gives
\[R(\overline{F}_k, F_l)=\pm\overline{N}\left(F_l(\overline{\alpha})\right).\]
Thus the two highest powers \(p^{g_k\gamma_{kl}}\) and \(p^{\varrho_{kl}}\) are equal. We have the theorem: \emph{Between the exponents \(\varrho_{kl}\) belonging to the resultants and the characteristic numbers \(\gamma\) we have the relations}
\[\EqKey{en-eq-339-10}\varrho_{kl}=g_k\gamma_{kl},\quad \varrho_{kl}=g_l\gamma_{lk}.\tag{10}\]
For the second equation we need only observe that \(\varrho_{lk}=\varrho_{kl}\).

From \Go{en-eq-213-2}{(2)} on \Go{en-f-FR3-69}{p. 69} and \Go{en-eq-262-6}{(6)} on \Go{en-f-FR3-86}{p. 86} we have
\[\EqKey{en-eq-340-11}N\left(F'(\alpha)\right)=J^2\cdot\mathbf{D},\quad N(\mathfrak{f})=J^2.\tag{11}\]
But by \Go{en-eq-274-5}{(5)} on \Go{en-f-FR3-91}{p. 91} and \Go{en-eq-295-8}{(8)} on \Go{en-f-FR3-100}{p. 100} the highest power of the prime \(p\) dividing the norm of the conductor \(\mathfrak{f}\) is
\[p^{\sum\limits_{k} g_k\gamma_k+\sum\limits_{k} g_k\tau_k}.\]
Substituting for \(\gamma_k\) its expression \Go{en-eq-291-1}{(1)} on \Go{en-f-FR3-98}{p. 98} and recalling that \(p^{\iota}\) is the highest power of \(p\) dividing \(J\), we have
\[2\iota=\sum_{k\neq l} g_k\gamma_{kl}+\sum_{k} g_k\tau_k.\]
By \Go{en-eq-339-10}{(10)} we can put the number \(\varrho_{kl}\) for each term of the first sum. On the other hand, by \Go{en-eq-337-4}{(4)} and the second equation \Go{en-eq-340-11}{(11)}, \(p^{g_k\tau_k}\) is the highest power of \(p\) dividing the square of the index \(\overline{J}(\overline{\alpha})\) of the number \(\overline{\alpha}\) \NFolio{FR3}{118}of \(\mathfrak{A}_k\), for which we already have by \Go{en-eq-339-9}{(9)} the notation \(p^{2\overline{\iota}_k}\). Thus
\[2\iota=\sum_{k\neq l}\varrho_{kl}+2\sum_{k}\overline{\iota}_k\]
and we record the theorem: \emph{The exponent \(\iota\) of the highest power of \(p\) dividing the index \(J\) of the number \(\alpha\) is given by}
\[\iota=\sum_{k<l}\varrho_{kl}+\sum_{k}\overline{\iota}_k\tag{12}\]
\emph{where \(p^{\varrho_{kl}}\) is the highest power of \(p\) dividing the resultant \(R(F_k, F_l)\) and \(p^{\overline{\iota}_k}\) has the same meaning for the index of the number \(\overline{\alpha}\) corresponding to the number \(\alpha\) in the \(k\)th image field \(\mathfrak{A}_k\).}

If for the first sum we use the abbreviation \(\varrho\) introduced in \Go{en-eq-199-17}{(17)} on \Go{en-f-FR3-64}{p. 64}, we have
\[\iota=\varrho+\sum_{k}\overline{\iota}_k\tag{13}\]
from which we draw also the inequality
\[\iota\geqq\varrho.\tag{14}\]

To arrive at \Sp{Dedekind}'s theorem on the discriminant of the field, we return to the primitive integer \(\theta\) of \(\mathfrak{K}\) chosen on \Go{en-f-FR3-103}{p. 103}, which satisfied the equation \(f(x)=0\) of degree \(n\). The factor \(f_k(x)\) of \(f(x)\) irreducible \(\mkern-8mu\mon{p^{\nu}}\) corresponding to the prime ideal \(\mathfrak{p}_k\) had the form
\[\EqKey{en-eq-342-15}f_k(x)=P_k(x)^{e_k}+pM_k(x)\tag{15}\]
where \(P_k(x)\) and \(M_k(x)\) have the meaning given on \Go{en-f-FR3-104}{pp. 104} ff. The remaining factors \(f_i(x)\) in the decomposition of \(f(x)\mon{p^{\nu}}\) were not divisible \(\mkern-8mu\mon{p}\) by \(P_k(x)\). If, then, we put
\[\EqKey{en-eq-342-16}f(x)\equiv f_k(x)h_k(x) \pmod{p^{\nu}}\tag{16}\]
we have \(h_k(x)\not\equiv 0\ (\operatorname{modd} p, P_k)\). Since for the partial conductor and the number in question we have \(\mathfrak{f}_{\mathfrak{p}_k}=\mathfrak{e}\) and \(\gamma_k=0\) (cf. \Go{en-f-FR3-105}{p. 105}), the partial conductor \(\mathfrak{f}_p\) and the conductor \(\mathfrak{f}\) of the ring \(\mathfrak{O}(\theta)\) are not divisible by \(\mathfrak{p}_k\). From \Go{en-eq-262-6}{(6)} on \Go{en-f-FR3-86}{p. 86} it follows that \(\mathfrak{p}_k\) divides the different \(\mathfrak{d}\) of the field to exactly the same power as it divides the different \(f'(\theta)\) of the number. But from \Go{en-eq-342-16}{(16)} we have
\[f'(\theta)\equiv f_k'(\theta)h_k(\theta)+f_k(\theta)h_k'(\theta) \pmod{p^{\nu}}.\]
By our choice of \(\theta\) we have
\[h_k(\theta)\not\equiv 0 \pmod{\mathfrak{p}_k},\quad f_k(\theta)\equiv 0 \pmod{\mathfrak{p}_k^{\nu e_k}}.\]
Thus \(f_k'(\theta)\) contains the same highest power of \(\mathfrak{p}_k\) as \(f'(\theta)\) and the different \(\mathfrak{d}\) of the field.

But now \Go{en-eq-342-15}{(15)} gives
\[f_k'(\theta)=e_kP_k(\theta)^{e_k-1}P_k'(\theta)+pM_k'(\theta)\]
where \(P_k'(x)\) and \(M_k'(x)\) are the derivatives of \(P_k(x)\) and \(M_k(x)\). Thus \(P_k'(\theta)\) is certainly not divisible by \(\mathfrak{p}_k\). For \(e_k=1\) it follows that \(\mathfrak{p}_k\) does not divide the different \(\mathfrak{d}\) of the field. If \(e_k>1\), then \(P_k(\theta)\) is indeed \NFolio{FR3}{119}divisible by \(\mathfrak{p}_k\) but not by \(\mathfrak{p}_k^2\). Putting these facts together, we have reached the fundamental result: \emph{If the rational prime \(p\) has a prime ideal divisor \(\mathfrak{p}_k\) and \(\mathfrak{p}_k^{e_k}\) is the highest power of \(\mathfrak{p}_k\) dividing \(p\), then the highest power of \(\mathfrak{p}_k\) dividing the different \(\mathfrak{d}\) of the field is}
\[\mathfrak{p}_k^{e_k-1+s_k}\tag{17}\]
\emph{where the number \(s_k\), called the ``supplementary number'' of the prime ideal \(\mathfrak{p}_k\), always equals \(0\) if \(e_k\) is not divisible by \(p\), while if \(p\) divides \(e_k\) we always have \(s_k\geqq 1\).}

Passing on to the norm of the different \(\mathfrak{d}\) and hence to the fundamental number \(\mathbf{D}\) of the field, we have ``\Sp{Dedekind}'s theorem''\Fn{Cf. the fundamental paper ``Über die Diskriminanten endlicher Körper.'' Göttinger Abhandl., vol. 29 (1882).}: \emph{The highest power of the rational prime \(p\) dividing the fundamental number \(\mathbf{D}\) of the field \(\mathfrak{K}\) is}
\[p^{\sum\limits_{k=1}^{\lambda} g_k(e_k-1+s_k)}\tag{18}\]
\emph{so that the fundamental number of the field is made up of powers of all those primes \(p\) and only those that in \(\mathfrak{K}\) are divisible by at least one square of a prime ideal.}

To calculate the supplementary number \(s_k\), \Sp{Öystein Ore} takes the following course. Divide \(f_k'(x)\) by \(P_k(x)^{e_k-1}\). This gives a representation of \(f_k'(x)\) in the form
\[f_k'(x)=Q_{e_k-1}(x)P_k(x)^{e_k-1}+R_{e_k-1}(x)\]
where the quotient has degree \(<g_k\) and the remainder has degree less than that of the divisor. Next divide the remainder by the highest power of \(P_k(x)\) whose degree in \(x\) does not exceed that of the remainder. Continuing this process we arrive at a representation
\[f_k'(x)=Q_{e_k-1}(x)P_k(x)^{e_k-1}+Q_{e_k-2}(x)P_k(x)^{e_k-2}+\cdots+Q_0(x)\]
where the quotients, apart from the first, may also vanish identically, but their degrees always remain below \(g_k\). From the coefficients of each quotient that does not vanish identically we further take out the highest power of \(p\) dividing them all. Thus we arrive at a uniquely determined representation of \(f_k'(x)\) in the form
\[\EqKey{en-eq-345-19}f_k'(x)=\sum_{\mu=0}^{e_k-1}p^{a_{\mu}}T_{\mu}(x)P_k(x)^{\mu}\tag{19}\]
where the polynomials \(T_{\mu}(x)\) do not all vanish identically, have degrees below \(g_k\) and, insofar as they do not vanish identically, satisfy the condition \(T_{\mu}(x)\not\equiv 0 \pmod{p}\). Since only the case \(e_k>1\) is in question here, the highest power of the prime ideal \(\mathfrak{p}_k\) dividing
\[p^{a_{\mu}}T_{\mu}(\theta)P_k(\theta)^{\mu}\]
is
\[\EqKey{en-eq-345-20}\mathfrak{p}_k^{a_{\mu}e_k+\mu}.\tag{20}\]
\NFolio{FR3}{120}No two exponents \((a_{\mu}e_k+\mu)\) are equal, since they are all incongruent \(\mkern-8mu\mon{e_k}\). If \(\sigma_k\) is the least of the exponents in \Go{en-eq-345-20}{(20)} supplied by the terms on the right in \Go{en-eq-345-19}{(19)} that do not vanish identically, then \(\mathfrak{p}_k^{\sigma_k}\) is the highest power of \(\mathfrak{p}_k\) dividing \(f_k'(\theta)\) and hence the different \(\mathfrak{d}\), so that
\[e_k-1+s_k=\sigma_k\]
holds. Thus we have the theorem: \emph{The supplementary number \(s_k\) of the prime ideal \(\mathfrak{p}_k\) is given by}
\[\EqKey{en-eq-345-21}s_k=\sigma_k-e_k+1.\tag{21}\]

At the end of his paper just cited \Sp{Dedekind} expressed the following conjecture: \emph{If \(p^{t_k}\) is the highest power of the prime \(p\) dividing \(e_k\), the supplementary number \(s_k\) of the prime ideal \(\mathfrak{p}_k\) satisfies the condition}
\[\EqKey{en-eq-346-22}s_k\leqq t_ke_k.\tag{22}\]
\Sp{Hensel} first proved the truth of this conjecture in the paper cited on \Go{en-f-FR3-112}{p. 112}. Simplified proofs have recently been given by M. \Sp{Bauer}\Fn{``Über die Differente eines algebraischen Körpers,''\Qm{14} Math. Ann., vol. 83 (1921); ``Verschiedene Bemerkungen über die Differente und die Diskriminante eines algebraischen Körpers,''\Qm{15} Math. Zeitschr., vol. 16 (1923).}\Qt{14}{``On the different of an algebraic field''}\Qt{15}{``Various remarks on the different and the discriminant of an algebraic field''} and Ö. \Sp{Ore}\Fn{``Bemerkungen zur Theorie der Differente,''\Qm{16} Math. Zeitschr., vol. 25 (1926); ``Über die Bedeutung der Fundamentalgleichung in der Theorie der algebraischen Zahlkörper,''\Qm{17} Math. Ann., vol. 95 (1925). Cf. also the paper often cited in vol. 96 of Math. Ann., p. 347.}\Qt{16}{``Remarks on the theory of the different''}\Qt{17}{``On the significance of the fundamental equation in the theory of algebraic number fields''}. \Sp{Ore}'s proof proceeds as follows.

If \(a\) is the least exponent \(a_{\mu}\) in \Go{en-eq-345-19}{(19)} occurring among the terms that do not vanish identically, we have first of all
\[f_k'(x)\equiv 0 \pmod{p^a}\]
identically, and on the other hand we have
\[\sigma_k=ae_k+\mu,\quad \mu=0, 1, 2, \cdots, e_k-1\]
where \(\mu\) is one of the numbers in the sequence indicated. If now
\[\EqKey{en-eq-347-23}s_k>t_ke_k\tag{23}\]
it would follow from \Go{en-eq-345-21}{(21)} that
\[\sigma_k=ae_k+\mu>t_ke_k+(e_k-1),\quad a\geqq t_k+1\]
so that we should have the identical congruence
\[f_k'(x)=e_kP_k(x)^{e_k-1}P_k'(x)+pM_k'(x)\equiv 0 \pmod{p^{t_k+1}}.\]
Writing \(e_k=p^{t_k}\cdot c\), we see that \(c\) is a rational integer not divisible by \(p\), and we find further as an identical congruence
\[\EqKey{en-eq-347-24}M_k'(x)\equiv -cp^{t_k-1}P_k(x)^{cp^{t_k}-1}P_k'(x) \pmod{p^{t_k}}.\tag{24}\]

We now let \(\vartheta\) denote any root of the equation \(P_k(x)=0\) of degree \(g_k\) irreducible over the rational field \(\mathfrak{R}\) and form the field \((\mathfrak{R}, \vartheta)\), to which \(\vartheta\) belongs as an integer. In the expansions
\[\begin{aligned} P_k(x)&=P_k'(\vartheta)(x-\vartheta)+\frac{1}{2}P_k''(\vartheta)(x-\vartheta)^2+\cdots,\\ P_k'(x)&=P_k'(\vartheta)+P_k''(\vartheta)(x-\vartheta)+\cdots \end{aligned}\]
\NFolio{FR3}{121}of \(P_k(x)\) and \(P_k'(x)\) in ascending powers of \((x-\vartheta)\) the coefficients are likewise integers of \((\mathfrak{R}, \vartheta)\). The same holds for the expansion of the right side of congruence \Go{en-eq-347-24}{(24)},
\[\EqKey{en-eq-348-25}M_k'(x)\equiv -cp^{t_k-1}P_k'(\vartheta)^{cp^{t_k}}(x-\vartheta)^{cp^{t_k}-1}+\cdots \pmod{p^{t_k}}\tag{25}\]
in ascending powers of \((x-\vartheta)\). But this congruence cannot possibly hold, and it then follows that assumption \Go{en-eq-347-23}{(23)} is untenable. For since \(P_k(x)\) and \(P_k'(x)\mon{p}\) are coprime polynomials, by \Go{en-eq-124-6}{(6)} on \Go{en-f-FR3-39}{p. 39} there are two ``polynomials'' \(G(x)\) and \(H(x)\) satisfying the congruence
\[G(x)P_k'(x)+H(x)P_k(x)\equiv 1 \pmod{p}.\]
From this we have
\[G(\vartheta)P_k'(\vartheta)\equiv 1 \pmod{p}\]
so that \(P_k'(\vartheta)\) and \(p\) are coprime integers of \((\mathfrak{R}, \vartheta)\). Thus the coefficient of the initial term on the right in \Go{en-eq-348-25}{(25)} is divisible by \(p^{t_k-1}\) but not by \(p^{t_k}\). Now in the expansion of the ``polynomial'' \(M_k(x)\) in powers of \((x-\vartheta)\) the coefficient of the power with exponent \(cp^{t_k}\) is an integer of \((\mathfrak{R}, \vartheta)\), and thus in the expansion of \(M_k'(x)\) the coefficient of the power with exponent \(cp^{t_k}-1\) is an integer of \((\mathfrak{R}, \vartheta)\) divisible by \(p^{t_k}\). Congruence \Go{en-eq-348-25}{(25)} is therefore indeed impossible, and this proves the \Sp{Dedekind-Hensel} theorem \Go{en-eq-346-22}{(22)}.

\selectlanguage{english}\frenchspacing
\UnitStart{1.4}{PART ONE, CHAPTER 4}{1.4. Theory of Units and Equivalence of Ideals}
\Source{Braunschweig: Vieweg, 1928, pp.~121--155}
\PaperTitle{Chapter Four.\NL Theory of Units and Equivalence of Ideals.}
\Head{\SecKey{1.4-s1}\HeadMark{1.4-h349}{§ 1. Minkowski’s Theorem}§ 1. Minkowski's Theorem.}
The theory of number fields has been greatly enriched by a method developed by \Sp{Minkowski}, which sprang from geometric intuition and even in its general form uses the language of geometry\Fn{For a detailed foundation of this method we refer to \Sp{Minkowski}'s work ``Geometrie der Zahlen''\Qm{18} (Leipzig, 1896). Cf. also \Sp{Minkowski}'s ``Diophantische Approximationen'' (Leipzig, 1907), which grew out of lectures in Göttingen.}\Qt{18}{``Geometry of Numbers''}. We will use this method here to prove a theorem on homogeneous linear forms in variable quantities that appears in germ in \Sp{Dirichlet}'s work but was first stated in its more general and precise form by \Sp{Minkowski} and so is called ``\Sp{Minkowski}'s theorem.'' We will give it at once in a form particularly convenient for the applications that follow.

\NFolio{FR3}{122}Suppose we are given \(n\) linear forms
\[F_k(x_1, x_2, \cdots, x_n)=a_{k1}x_1+a_{k2}x_2+\cdots+a_{kn}x_n,\quad k=1, 2, \cdots, n\tag{1}\]
with real coefficients \(a_{kl}\). Let the forms be linearly independent in the sense of \GoV{I}{en-f-FR1-71}{I, 71}, so that their determinant \(D=|a_{kl}|\) has a real value different from \(0\). Further let \(b_1\), \(b_2\), \(\cdots\), \(b_n\) be any \(n\) positive real quantities, subject, however, to the condition that their product be no less than the absolute value of \(D\),
\[\EqKey{en-eq-351-2}b_1\cdot b_2\cdots b_n\geqq|D|.\tag{2}\]
Then \Sp{Minkowski}'s theorem asserts the following fact: \emph{Under condition \Go{en-eq-351-2}{(2)} there always exist \(n\) rational integers \(x_1\), \(x_2\), \(\cdots\) \(x_n\), not all zero, satisfying the \(n\) conditions}
\[\EqKey{en-eq-351-3}|F_k(x_1, x_2, \cdots, x_n)|\leqq b_k,\quad k=1, 2, \cdots, n.\tag{3}\]

To prove this we start from the assumption that conditions \Go{en-eq-351-3}{(3)} have no solution in rational integers \(x_1\), \(x_2\), \(\cdots\), \(x_n\) not all zero and infer that then necessarily
\[b_1\cdot b_2\cdots b_n<|D|\tag{4}\]
holds. Conversely, then, if condition \Go{en-eq-351-2}{(2)} holds we are assured of the existence of such a solution of conditions \Go{en-eq-351-3}{(3)}.

What is distinctive about the proof, which uses elementary means, is already clear in every detail in the smallest case \(n=2\)\Fn{The case \(n=1\) is trivial.}. Here we have to prove the theorem that if there are no two integers \(x_1\), \(x_2\), not both zero, for which
\[\EqKey{en-eq-353-5}|F_1(x_1, x_2)|\leqq b_1,\quad |F_2(x_1, x_2)|\leqq b_2\tag{5}\]
holds, then
\[b_1\cdot b_2<|D|.\tag{6}\]
We interpret the variables \(x_1\), \(x_2\) as rectangular coordinates in the plane. All points whose coordinates are rational integers \(x_1=g_1\), \(x_2=g_2\) then form a ``point lattice'' in the plane. Each of these points, denoted symbolically by \((g_1, g_2)\), is called a ``lattice point.'' All points whose coordinates \(x_1\), \(x_2\) satisfy the conditions
\[\EqKey{en-eq-353-7}\left\{\begin{aligned} -\frac{1}{2}b_1&\leqq F_1(x_1-g_1, x_2-g_2)\leqq+\frac{1}{2}b_1,\\ -\frac{1}{2}b_2&\leqq F_2(x_1-g_1, x_2-g_2)\leqq+\frac{1}{2}b_2 \end{aligned}\right.\tag{7}\]
form a parallelogram \(\Pi_{g_1,g_2}\) with center \((g_1, g_2)\). For the area \(J\) of this parallelogram the elementary theorems of analytic geometry give
\[\EqKey{en-eq-353-8}J=\frac{b_1\cdot b_2}{|D|}.\tag{8}\]
\NFolio{FR3}{123}By hypothesis two distinct parallelograms \(\Pi_{g_1,g_2}\) and \(\Pi_{g_1',g_2'}\) can have no point in common. For if in addition to \Go{en-eq-353-7}{(7)} the conditions
\[\begin{aligned} -\frac{1}{2}b_1&\leqq-F_1(x_1-g_1', x_2-g_2')\leqq+\frac{1}{2}b_1,\\ -\frac{1}{2}b_2&\leqq-F_2(x_1-g_1', x_2-g_2')\leqq+\frac{1}{2}b_2, \end{aligned}\]
also held for \(x_1\), \(x_2\), adding them to \Go{en-eq-353-7}{(7)} would give
\[|F_1(g_1'-g_1, g_2'-g_2)|\leqq b_1,\quad |F_2(g_1'-g_1, g_2'-g_2)|\leqq b_2\]
and we should have two rational integers \(x_1=g_1'-g_1\), \(x_2=g_2'-g_2\), not both zero, satisfying conditions \Go{en-eq-353-5}{(5)}.

Now let \(c\) denote the greatest absolute value attained by the coordinates of the points of \(\Pi_{0,0}\). Thus \(\Pi_{0,0}\) lies entirely in the square \(|x_1|\leqq c\), \(|x_2|\leqq c\). If \(A\) is any positive rational integer, the \((2A+1)^2\) lattice points with \(|g_1|\leqq A\), \(|g_2|\leqq A\) form a square array of lattice points with center \((0, 0)\). Their parallelograms \(\Pi_{g_1,g_2}\) have total area \((2A+1)^2\cdot J\) and lie entirely in the square of area \((2A+2c)^2\) given by \(|x_1|\leqq A+c\), \(|x_2|\leqq A+c\). But since no two of these \((2A+1)^2\) parallelograms have a point in common, their total area \((2A+1)^2\cdot J\) is less than \((2A+2c)^2\),
\[\begin{gathered} (2A+1)^2\cdot J<(2A+2c)^2,\\ \left(1+\frac{1}{2A}\right)^2\cdot J<\left(1+\frac{c}{A}\right)^2. \end{gathered}\]
For \(\lim A=\infty\) this gives
\[J\leqq 1.\]
The equality sign is inadmissible. For our assumption was that the parallelogram of all points satisfying condition \Go{en-eq-353-5}{(5)}, which has the lattice point \((0, 0)\) as center, contains no further lattice point either in its interior or on its boundary. Thus further lattice points occur only at distances different from \(0\) from this parallelogram. We can therefore increase, say, \(b_1\) by a sufficiently small amount different from \(0\) so that even the enlarged parallelogram of area \(J'>J\) is still free of further lattice points. Then we have also \(J'\leqq 1\), whence
\[J<1,\quad b_1b_2<|D|\tag{9}\]
and with it \Sp{Minkowski}'s theorem for \(n=2\).

The general proof is an exact transfer of this argument to the case of \(n\) variables \(x_1\), \(x_2\), \(\cdots\), \(x_n\), where the geometric language has merely the familiar formal purpose of describing analytic operations briefly. We take \(x_1\), \(x_2\), \(\cdots\), \(x_n\) as coordinates of the points of a space \(\mathbf{R}_n\) of \(n\) dimensions. The points with integer coordinates \(x_1=g_1\), \(x_2=g_2\), \(\cdots\), \(x_n=g_n\) \NFolio{FR3}{124}taken together form a ``point lattice'' in \(\mathbf{R}_n\). We denote the individual ``lattice point'' symbolically by \((g_1,\penalty300  g_2,\penalty300  \cdots,\penalty300  g_n)\). All points whose coordinates \(x_1\), \(x_2\), \(\cdots\), \(x_n\) satisfy the \(n\) conditions
\[-\frac{1}{2}b_k\leqq F_k(x_1-g_1, x_2-g_2, \cdots, x_n-g_n)\leqq+\frac{1}{2}b_k,\quad k=1, 2, \cdots, n\tag{10}\]
form a ``parallelotope'' \(\Pi_{g_1,g_2,\ldots,g_n}\) in \(\mathbf{R}_n\) with the lattice point \((g_1,\penalty300  g_2,\penalty300  \cdots,\penalty300  g_n)\) as center. Writing \(F_k(x-g)\) for \(F_k(x_1-g_1,\penalty300  x_2-g_2,\penalty300  \cdots,\penalty300  x_n-g_n)\) for short, we define the volume \(J\) of the parallelotope \(\Pi_{g_1,g_2,\ldots,g_n}\) as the numerical value of the \(n\)-fold definite integral
\[J=\underset{|F_k(x-g)|\leqq 1/2\,b_k.}{\int\int\cdots\int} dx_1\cdot dx_2\cdots dx_n.\]
To calculate the integral, we transform it to the new variables
\[y_k=a_{k1}(x_1-g_1)+a_{k2}(x_2-g_2)+\cdots+a_{kn}(x_n-g_n),\quad k=1, 2, \cdots, n.\]
In the transformed ``volume element'' we meet the Jacobian of the \(y\) with respect to the \(x\), hence in our case the determinant \(D\), and we find\Fn{\Sp{Jacobi} developed the general theory of this transformation in the paper ``De determinantibus functionalibus,''\Qm{19} Journ. f. Math., vol. 22 (1841), or ``Gesammelte Werke,'' vol. 3. For \(n=2\) and \(n=3\) the transformation of multiple integrals is usually discussed even in introductory books on differential and integral calculus. For the extension to arbitrary \(n\) by mathematical induction see, for example, the well-known ``Lehrbuch der Differential- und Integralrechnung''\Qm{20} of \Sp{Serret-Harnack} (Leipzig, 1885), vol. 2, first half, pp. 329 ff.}\Qt{19}{``On functional determinants''}\Qt{20}{``Textbook of Differential and Integral Calculus''}
\[\EqKey{en-eq-355-11}J=\frac{1}{|D|}\underset{|y_k|\leqq 1/2\,b_k.}{\int\int\cdots\int} dy_1\cdot dy_2\cdots dy_n\tag{11}\]
We can calculate the integral \Go{en-eq-355-11}{(11)} at once, and it gives as a generalization of formula \Go{en-eq-353-8}{(8)}
\[J=\frac{b_1\cdot b_2\cdots b_n}{|D|}.\tag{12}\]

If now we start again from the assumption that there is no solution of conditions \Go{en-eq-351-3}{(3)} in rational integers \(x_1\), \(x_2\), \(\cdots\), \(x_n\) not all zero, it follows that no two distinct parallelotopes \(\Pi_{g_1,g_2,\ldots,g_n}\) and \(\Pi_{g_1',g_2',\ldots,g_n'}\) have a point in common. One will see at once the analytic meaning of this statement and prove it correct exactly as above in the case \(n=2\).

The rest of the argument for \(n=2\) also carries over at once to arbitrary \(n\). The parallelotopes \(\Pi_{g_1,g_2,\ldots,g_n}\) take the place of the parallelograms \(\Pi_{g_1,g_2}\), \(c\) is the largest absolute value attained by a coordinate of the parallelotope \(\Pi_{0,0,\ldots,0}\), and \(A\) is again any positive rational integer. The conditions
\[|g_k|\leqq A,\quad k=1, 2, \cdots, n\]
\NFolio{FR3}{125}now correspond to \((2A+1)^n\) lattice points, and the corresponding parallelotopes have total volume \((2A+1)^n\cdot J\). Extending a term used for \(n=3\), we call the part of \(\mathbf{R}_n\) defined by
\[|x_k|\leqq A+c,\quad k=1, 2, \cdots, n\]
a ``cube.'' The integral gives \((2A+2c)^n\) for its volume. Since the \((2A+1)^n\) parallelotopes, no two of which have a point in common, lie in this cube without filling it completely, we have\Fn{We are of course concerned simply with the analytic fact that the \(n\)-fold integral for the volume on the left has a smaller numerical value than the one for the volume on the right.}
\[(2A+1)^n\cdot J<(2A+2c)^n.\]
The proof ends exactly as in the case \(n=2\).

Suppose now that we are given \(n\) linearly independent forms, of which \(r\) have real coefficients, while the other \(2s\) forms are complex conjugate in pairs. Let the determinant, different from \(0\), equal \(D\). Let us put the real forms first, say, thus denoting them by \(F_1\), \(F_2\), \(\cdots\), \(F_r\), and let
\[F_{r+l}\text{ and }F_{r+s+l},\quad l=1, 2, \cdots, s\]
be complex conjugates. Choose the \(n\) positive real quantities \(b_1\), \(b_2\), \(\cdots\), \(b_n\) so that \(b_{r+l}=b_{r+s+l}\) holds for \(l=1,\penalty300  2,\penalty300  \cdots,\penalty300  s\). Then we have the theorem: \emph{If the positive real quantities \(b\) satisfy the condition}
\[\EqKey{en-eq-358-13}b_1\cdot b_2\cdots b_n\geqq|D|\tag{13}\]
\emph{there is a system of rational integers \(x_1\), \(x_2\), \(\cdots\), \(x_n\), not all zero, for which the conditions}
\[\EqKey{en-eq-358-14}|F_k(x_1, x_2, \cdots, x_n)|\leqq b_k,\quad k=1, 2, \cdots, n\tag{14}\]
\emph{hold.}

To prove this we define a system of real forms \(F_1'\), \(F_2'\), \(\cdots\), \(F_n'\) by the stipulations
\[\begin{gathered} F_k'=F_k,\quad k=1, 2, \cdots, r,\\ \left.\begin{aligned} 2F_{r+l}'&=F_{r+l}+F_{r+s+l},\\ 2iF_{r+s+l}'&=F_{r+l}-F_{r+s+l}, \end{aligned}\right\}\quad l=1, 2, \cdots, s \end{gathered}\]
and assign to them the following positive real quantities \(b'\),
\[\begin{aligned} b_k'&=b_k,\\ b_{r+l}'&=b_{r+s+l}'=\frac{b_{r+l}}{\sqrt{2}}=\frac{b_{r+s+l}}{\sqrt{2}}. \end{aligned}\]
The determinant \(D'\) of this system of real forms is connected with \(D\) by the equation
\[|D'|=2^{-s}|D|.\]
From these equations and condition \Go{en-eq-358-13}{(13)} we have
\[\begin{gathered} b_1'\cdot b_2'\cdots b_n'=2^{-s}\cdot b_1\cdot b_2\cdots b_n\geqq 2^{-s}|D|=|D'|,\\ b_1'\cdot b_2'\cdots b_n'\geqq|D'|. \end{gathered}\]
\NFolio{FR3}{126}Thus there is a system of rational integers \(x_1\), \(x_2\), \(\cdots\), \(x_n\), not all zero, for which the conditions
\[\EqKey{en-eq-359-15}|F_k'(x_1, x_2, \cdots, x_n)|\leqq b_k',\quad k=1, 2, \cdots, n.\tag{15}\]
hold. But now we have
\[\begin{gathered} |F_{r+l}(x_1, x_2, \cdots, x_n)|^2=\left(F_{r+l}'(x_1, x_2, \cdots, x_n)\right)^2+\left(F_{r+s+l}'(x_1, x_2, \cdots, x_n)\right)^2\\ \leqq(b_{r+l}')^2+(b_{r+s+l}')^2=(b_{r+l})^2,\\ |F_{r+l}(x_1, x_2, \cdots, x_n)|\leqq b_{r+l} \end{gathered}\]
for \(l=1,\penalty300  2,\penalty300  \cdots,\penalty300  s\), from which we have at once also
\[|F_{r+s+l}(x_1, x_2, \cdots, x_n)|\leqq b_{r+s+l}\]
Since the first \(r\) conditions \Go{en-eq-358-14}{(14)} follow from \Go{en-eq-359-15}{(15)} as a matter of course, this proves the theorem.

\Head{\SecKey{1.4-s2}\HeadMark{1.4-h360}{§ 2. Equivalence and Classification of Ideals}§ 2. Equivalence and Classification of Ideals.}
By an ideal of the field \(\mathfrak{K}\) under consideration we mean an integral or fractional ideal in the sense of \Go{en-f-FR3-79}{pp. 79} ff. For these ideals we give the following fundamental definition: \emph{An ideal \(\mathfrak{a}\) of \(\mathfrak{K}\) is said to be ``equivalent'' to an ideal \(\mathfrak{b}\) of this field, in symbols \(\mathfrak{a}\sim\mathfrak{b}\), if their quotient is a principal ideal of \(\mathfrak{K}\),}
\[\frac{\mathfrak{a}}{\mathfrak{b}}=[\omega].\tag{1}\]

By the rules on \Go{en-f-FR3-80}{pp. 80} ff. we have
\[\frac{\mathfrak{a}}{\mathfrak{a}}=\mathfrak{e}=[1],\quad \frac{\mathfrak{b}}{\mathfrak{a}}=\left[\frac{1}{\omega}\right]\]
so that \(\mathfrak{a}\sim\mathfrak{b}\) always implies \(\mathfrak{b}\sim\mathfrak{a}\), and moreover \(\mathfrak{a}\sim\mathfrak{a}\) holds. If \(\mathfrak{a}\sim\mathfrak{b}\) and \(\mathfrak{c}\) is any ideal of \(\mathfrak{K}\), it follows from \Go{en-eq-248-10}{(10)} on \Go{en-f-FR3-81}{p. 81} that \(\mathfrak{a}\cdot\mathfrak{c}\sim\mathfrak{b}\cdot\mathfrak{c}\) holds as well, just as conversely the last equivalence again implies \(\mathfrak{a}\sim\mathfrak{b}\). From this it follows further that if we have the equivalences
\[\EqKey{en-eq-362-2}\mathfrak{a}\sim\mathfrak{b},\quad \mathfrak{a}'\sim\mathfrak{b}'\tag{2}\]
we also have
\[\EqKey{en-eq-362-3}\mathfrak{a}\cdot\mathfrak{a}'\sim\mathfrak{b}\cdot\mathfrak{b}'.\tag{3}\]

We gather all mutually equivalent ideals of \(\mathfrak{K}\) into an ``ideal class,'' which we denote by \(\mathbf{K}\). Every ideal equivalent to \(\mathfrak{e}=[1]\) is a principal ideal and all principal ideals are equivalent to one another. They form the ``principal class,'' denoted by \(\mathbf{K}_0\). If \(\mathbf{K}\) and \(\mathbf{K}'\) are any two classes from which we have taken the ideals \(\mathfrak{a}\) and \(\mathfrak{a}'\) respectively at will, then by \Go{en-eq-362-2}{(2)} and \Go{en-eq-362-3}{(3)} \(\mathfrak{a}\cdot\mathfrak{a}'\) always belongs to a definite class \(\mathbf{K}''\) depending on \(\mathbf{K}\) and \(\mathbf{K}'\) alone. We write this class symbolically as a product \(\mathbf{K}''=\mathbf{K}\cdot\mathbf{K}'\) and say that it arises from \(\mathbf{K}\) and \(\mathbf{K}'\) by ``composition.'' From the commutative law for products of ideals it follows that the commutative law holds also for the symbolic products occurring in \NFolio{FR3}{127}the composition of ideal classes,
\[\mathbf{K}\cdot\mathbf{K}'=\mathbf{K}'\cdot\mathbf{K}.\tag{4}\]
Since \(\mathfrak{a}\cdot\mathfrak{e}=\mathfrak{a}\), the principal class \(\mathbf{K}_0\) plays the part of the identity in the composition of ideal classes,
\[\EqKey{en-eq-363-5}\mathbf{K}\cdot\mathbf{K}_0=\mathbf{K}_0\cdot\mathbf{K}=\mathbf{K}.\tag{5}\]

Since for every \(\mathfrak{a}\) there is an ideal \(\mathfrak{a}'\) such that \(\mathfrak{a}\cdot\mathfrak{a}'\) is a principal ideal, for each class \(\mathbf{K}\) there is an ideal class \(\mathbf{K}'\) such that \(\mathbf{K}\cdot\mathbf{K}'=\mathbf{K}_0\) is the principal class. We call \(\mathbf{K}'\) ``inverse'' to \(\mathbf{K}\) and denote \(\mathbf{K}'\) briefly by \(\mathbf{K}^{-1}\). Of course \(\mathbf{K}\) too is inverse to \(\mathbf{K}'\). For each class \(\mathbf{K}\) the inverse class is uniquely determined. For if \(\mathfrak{a}\cdot\mathfrak{a}''\) too is a principal ideal, we have \(\mathfrak{a}\cdot\mathfrak{a}'\sim\mathfrak{a}\cdot\mathfrak{a}''\) and so \(\mathfrak{a}'\sim\mathfrak{a}''\). It follows further that in an equation \(\mathbf{K}\cdot\mathbf{K}'=\mathbf{K}''\) not only is \(\mathbf{K}''\) uniquely determined by \(\mathbf{K}\) and \(\mathbf{K}'\) (as we already know), but in fact each of the three classes \(\mathbf{K}\), \(\mathbf{K}'\), \(\mathbf{K}''\) is uniquely determined by the other two. For since the associative law for products of ideals likewise carries over to products of classes, we find at once from \(\mathbf{K}\cdot\mathbf{K}'=\mathbf{K}''\) and \Go{en-eq-363-5}{(5)} that
\[\mathbf{K}\cdot\mathbf{K}'\cdot\mathbf{K}'^{-1}=\mathbf{K}\cdot\mathbf{K}_0=\mathbf{K}=\mathbf{K}''\cdot\mathbf{K}'^{-1}.\]

Since every ideal when multiplied by a suitable principal ideal gives an integral ideal as product, there are integral ideals in every ideal class \(\mathbf{K}\). But beyond this we have the fundamental fact \emph{that in every ideal class \(\mathbf{K}\) we can exhibit an integral ideal whose norm is \(\leqq\sqrt{|\mathbf{D}|}\), where \(\mathbf{D}\) denotes the fundamental number of the field.} The proof follows easily from \Sp{Minkowski}'s theorem. For let \(\mathfrak{b}\) be an integral ideal of the class \(\mathbf{K}^{-1}\) and let \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) be a basis of \(\mathfrak{b}\). The numbers \(\gamma\) in \(\mathfrak{b}\) can be written in the form
\[\gamma=\beta_1x_1+\beta_2x_2+\cdots+\beta_nx_n\]
by means of rational integers \(x\). The \(n\) numbers conjugate to each \(\gamma\) are given by
\[\EqKey{en-eq-365-6}\gamma^{(k)}=\beta_1^{(k)}x_1+\beta_2^{(k)}x_2+\cdots+\beta_n^{(k)}x_n,\quad k=1, 2, \cdots, n\tag{6}\]
where \(\gamma^{(1)}\), \(\beta_1^{(1)}\), \(\beta_2^{(1)}\), \(\cdots\) stand for the numbers \(\gamma\), \(\beta_1\), \(\beta_2\), \(\cdots\). On the right in \Go{en-eq-365-6}{(6)} we have \(n\) linear forms with nonvanishing determinant \(D\), and for each complex form that may occur its complex conjugate occurs as well. Thus all the hypotheses of \Sp{Minkowski}'s theorem are satisfied if we take the numbers \(b_k\) all equal and define them by
\[b_k=|\sqrt[n]{D}|,\quad k=1, 2, \cdots, n\]
Accordingly there is in the ideal \(\mathfrak{b}\) an integer \(\gamma\) different from \(0\) for which
\[|\gamma^{(k)}|\leqq|\sqrt[n]{D}|,\quad k=1, 2, \cdots, n\]
and hence
\[|N(\gamma)|\leqq|D|=N(\mathfrak{b})\cdot|\sqrt{\mathbf{D}}|\]
\NFolio{FR3}{128}hold\Fn{Compare the definition of the norm of an ideal on \Go{en-f-FR3-24}{p. 24} and observe that it is the square of the determinant \(D\) in the text that is the discriminant of the basis \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\).}. Since \(\mathfrak{b}\) is a divisor of the principal ideal \([\gamma]\), we can put \([\gamma]=\mathfrak{a}\cdot\mathfrak{b}\) and have in \(\mathfrak{a}\) an integral ideal of the class \(\mathbf{K}\). But then
\[|N(\gamma)|=N(\mathfrak{a})\cdot N(\mathfrak{b})\]
and since \(N(\mathfrak{b})\) is real and positive we find the inequality
\[\EqKey{en-eq-365-7}N(\mathfrak{a})\leqq|\sqrt{\mathbf{D}}|\tag{7}\]
which proves the theorem.

Since \(N(\mathfrak{a})\) is a positive rational integer, there are in \(\mathfrak{K}\) only finitely many numerical values \(N(\mathfrak{a})\) that are \(\leqq|\sqrt{\mathbf{D}}|\). And since each of these integer values has only finitely many ideal divisors\Fn{Cf. also the theorem on \Go{en-f-FR3-26}{p. 26}.}, we have in \(\mathfrak{K}\) only finitely many ideals \(\mathfrak{a}\) satisfying condition \Go{en-eq-365-7}{(7)}. At least one of them occurs in every ideal class, and since each ideal belongs to only one class the following fact is established: \emph{All the ideals of the field \(\mathfrak{K}\) form only a ``finite'' number of ideal classes.} Denoting the number of ideal classes of the field \(\mathfrak{K}\) by \(h\), we have further from the preceding discussion the theorem: \emph{The \(h\) ideal classes \(\mathbf{K}_0\), \(\mathbf{K}_1\), \(\mathbf{K}_2\), \(\cdots\), \(\mathbf{K}_{h-1}\) of the field \(\mathfrak{K}\) form under composition an \Sp{Abel}ian group \(\mathfrak{G}_h\) of order \(h\), in which the principal class \(\mathbf{K}_0\) supplies the identity element.}

It follows that the \(h\)th power of every ideal class \(\mathbf{K}\) of \(\mathfrak{K}\) is the principal class. This gives the important theorem at once: \emph{The \(h\)th power of every ideal \(\mathfrak{a}\) of \(\mathfrak{K}\) is a principal ideal \([\omega]\) of this field,}
\[\EqKey{en-eq-367-8}\mathfrak{a}^h=[\omega].\tag{8}\]
Along with \(\omega\), the \(h\)th root \(\omega_0=\sqrt[h]{\omega}\) is also an algebraic number. If this number \(\omega_0\) also belongs to the field \(\mathfrak{K}\), then \([\omega_0]\) is a principal ideal of the field. But \Go{en-eq-367-8}{(8)} gives
\[\mathfrak{a}^h=[\omega_0]^h,\quad \mathfrak{a}=[\omega_0]\]
so that in this case \(\mathfrak{a}\) is itself a principal ideal. Thus if \(\mathfrak{a}\) does not belong to the principal class \(\mathbf{K}_0\), then \(\omega_0\) is not contained in \(\mathfrak{K}\). In any case we have the theorem: \emph{The ideal \(\mathfrak{a}\) of \(\mathfrak{K}\) consists of all the numbers of the field divisible by the number \(\omega_0\), whether it belongs to the field or not.} Here we call a number \(\alpha\) of the field divisible by \(\omega_0\) if the quotient \(\frac{\alpha}{\omega_0}\) is an \emph{integral} algebraic number. It is clear to begin with that every number \(\alpha\) in \(\mathfrak{a}\) is divisible in this sense by \(\omega_0\). For the quotient \(\frac{\alpha^h}{\omega}\) is an \emph{integer} of the field, so \(\frac{\alpha}{\omega_0}\) is an algebraic integer. If, on the other hand, an arbitrary number \(\alpha\) of the field is divisible by \(\omega_0\), then \(\frac{\alpha}{\omega_0}\) is an algebraic integer and hence \(\frac{\alpha^h}{\omega}\) is an \NFolio{FR3}{129}integer of the field. Thus \(\alpha^h\) is divisible by \([\omega]=\mathfrak{a}^h\), and by the main theorem on \Go{en-f-FR3-20}{p. 20} it follows that \(\alpha\) is divisible by \(\mathfrak{a}\). Hence \(\alpha\) is contained in \(\mathfrak{a}\). \Sp{Dedekind} calls such a number \(\omega_0\), when it does not belong to the field, an ``ideal number'' of \(\mathfrak{K}\), as opposed to the numbers of the field itself, the ``real numbers'' of \(\mathfrak{K}\). \emph{Every integral or fractional ideal of \(\mathfrak{K}\) thus consists of all the numbers of the field divisible by a real or ideal number of \(\mathfrak{K}\).}

\Head{\SecKey{1.4-s3}\HeadMark{1.4-h368}{§ 3. Results on the Fundamental Number D of a Field}§ 3. Results on the Fundamental Number \(\mathbf{D}\) of a Field.}
By his methods \Sp{Minkowski} was able to establish very easily some important facts about the fundamental number \(\mathbf{D}\) of a number field of degree \(n\). To do so he first sharpened the theorem stated in \Go{en-1.4-s1}{§ 1}. Keeping the notation of \Go{en-1.4-s1}{§ 1}, let \(\vartheta\) be a positive real quantity, and from the positive quantities \(b_1\), \(b_2\), \(\cdots\), \(b_n\) used in \Go{en-1.4-s1}{§ 1} define new quantities \(b_1'\), \(b_2'\), \(\cdots\), \(b_n'\) by setting
\[\left\{\begin{aligned} b_k'&=\frac{b_k}{1+\vartheta}<b_k,\quad k=1, 2, \cdots, (n-1),\\ b_n'&=(1+\vartheta)^{n-1}b_n. \end{aligned}\right.\tag{1}\]
Then we also have
\[b_1'\cdot b_2'\cdots b_n'\geqq|D|\]
and we conclude that there is at least one system of rational integers \(x_1\), \(x_2\), \(\cdots\), \(x_n\), not all zero, for which
\[\EqKey{en-eq-369-2}\left\{\begin{aligned} |F_k(x_1, \cdots, x_n)|&<b_k,\quad k=1, 2, \cdots, (n-1);\\ |F_n(x_1, \cdots, x_n)|&\leqq(1+\vartheta)^{n-1}b_n \end{aligned}\right.\tag{2}\]
holds. There are only finitely many systems of integers \(x_1\), \(x_2\), \(\cdots\), \(x_n\) satisfying conditions \Go{en-eq-369-2}{(2)}. For, geometrically speaking, the polytope described by \Go{en-eq-369-2}{(2)} when the \(x\) are taken as variables contains only finitely many lattice points. Notice at once, too, that a suitable system of integers \(x_1\), \(x_2\), \(\cdots\), \(x_n\) occurring for a number \(\vartheta'<\vartheta\) also occurs for \(\vartheta\). From the finitely many systems of integers \(x\), not all zero, satisfying \Go{en-eq-369-2}{(2)}, we choose one for which \(|F_n(x_1,\penalty300  x_2,\penalty300  \cdots,\penalty300  x_n)|\) is smallest. For this system we must have
\[|F_n(x_1, x_2, \cdots, x_n)|\leqq b_n.\tag{3}\]
For if the least absolute value of \(F_n\) in question satisfied
\[\EqKey{en-eq-369-4}|F_n(x_1, x_2, \cdots, x_n)|=(1+\eta)b_n,\quad \eta>0\tag{4}\]
we would choose a new number \(\vartheta'\) so that \((1+\vartheta')^{n-1}<1+\eta\). We would have a system of integers \(x_1'\), \(x_2'\), \(\cdots\), \(x_n'\), not all zero, for which
\[\begin{aligned} |F_k(x_1', x_2', \cdots, x_n')|&<b_k,\quad k=1, 2, \cdots, (n-1),\\ |F_n(x_1', x_2', \cdots, x_n')|&\leqq(1+\vartheta')^{n-1}b_n<(1+\eta)b_n \end{aligned}\]
\NFolio{FR3}{130}would hold. But this is impossible, for the system \(x_1'\), \(x_2'\), \(\cdots\), \(x_n'\) also satisfies conditions \Go{en-eq-369-2}{(2)}, so \(|F_n(x_1', \cdots, x_n')|\) cannot be smaller than the minimum value \Go{en-eq-369-4}{(4)}. This gives us the following sharper form of \Sp{Minkowski}'s theorem: \emph{If the positive real quantities \(b_1\), \(b_2\), \(\cdots\), \(b_n\) satisfy the conditions}
\[b_1\cdot b_2\cdots b_n\geqq|D|\tag{5}\]
\emph{then there is at least one system of rational integers \(x_1\), \(x_2\), \(\cdots\), \(x_n\), not all zero, for which the conditions}
\[\left\{\begin{aligned} |F_k(x_1, x_2, \cdots, x_n)|&<b_k,\quad k=1, 2, \cdots, (n-1)\\ |F_n(x_1, x_2, \cdots, x_n)|&\leqq b_n \end{aligned}\right.\tag{6}\]
\emph{hold.}

For \(n=1\) the new form of \Sp{Minkowski}'s theorem is equivalent to that of \Go{en-1.4-s1}{§ 1} and gives only a trivial statement. We now assume \(n>1\), then, leaving the rational field aside. If we use the sharper form of the theorem in the calculation following \Go{en-eq-365-6}{(6)} on \Go{en-f-FR3-127}{p. 127}, we get the sharper inequality
\[N(\mathfrak{a})<|\sqrt{\mathbf{D}}|.\tag{7}\]
in place of condition \Go{en-eq-365-7}{(7)} on \Go{en-f-FR3-128}{p. 128}. Since \(N(\mathfrak{a})\) is a positive rational integer and thus at least \(1\) (as it is for \(\mathfrak{a}=\mathfrak{e}\)), we have
\[|\mathbf{D}|>1.\tag{8}\]
This gives an important result: \emph{Apart from the rational field \(\mathfrak{R}\), whose fundamental number is \(\mathbf{D}=1\), every field has a fundamental number \(\mathbf{D}\) whose absolute value is \(>1\).} This theorem had long been conjectured to be true, but \Sp{Minkowski} was the first to succeed in proving it. By developing his methods further \Sp{Minkowski} was even able to prove the very remarkable inequality
\[|\mathbf{D}|>\left(\frac{\pi}{4}\right)^{2s}\frac{e^{2n-\frac{1}{6n}}}{2\pi n}\tag{9}\]
where \(s\), as on \Go{en-f-FR3-125}{p. 125}, is the number of complex conjugate pairs among the \(n\) conjugate algebraic fields\Fn{Cf. \Sp{Minkowski}, ``Diophantische Approximationen. Eine Einführung in die Zahlentheorie,'' Leipzig (1907), p. 130.}. It follows that for each \(n\) there is a lower bound for \(\mathbf{D}\) that grows without bound with \(n\). For example, for \(n=2\) we find
\[\mathbf{D}\geqq 4\text{ or }\mathbf{D}\leqq -3\]
and for \(n=3\) likewise
\[\mathbf{D}\geqq 21\text{ or }\mathbf{D}\leqq -13.\]

The following theorem is easily proved: \emph{A given value \(|\mathbf{D}|\) of the fundamental number can occur for only finitely many fields of degree \(n\).} \NFolio{FR3}{131}For let the degree \(n\) of the field and the absolute value \(|\mathbf{D}|\) be given. For a corresponding field \(\mathfrak{K}\) let \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) be a basis. Let
\[\EqKey{en-eq-371-10}\gamma^{(k)}=\beta_1^{(k)}x_1+\beta_2^{(k)}x_2+\cdots+\beta_n^{(k)}x_n,\quad k=1, 2, \cdots, n\tag{10}\]
be a system of conjugate integers in \(\mathfrak{K}\) and the fields conjugate to \(\mathfrak{K}\). We put
\[b_k=1,\quad k=1, 2, \cdots, (n-1);\quad b_n=|D|\]
where \(D\) is the determinant of the basis, so that \(D^2=\mathbf{D}\). Then the condition
\[b_1\cdot b_2\cdots b_n\geqq|D|\]
holds with equality. Thus we can choose a system of rational integers \(x_1\), \(x_2\), \(\cdots\), \(x_n\), not all zero, in \Go{en-eq-371-10}{(10)} so that
\[\EqKey{en-eq-371-11}|\gamma^{(k)}|<1,\quad k=1, 2, \cdots, (n-1),\quad |\gamma^{(n)}|\leqq|D|=|\sqrt{\mathbf{D}}|\tag{11}\]
None of these \(n\) conjugate integers \(\gamma\) vanishes. Their product is therefore a rational integer different from \(0\). Since by \Go{en-eq-371-11}{(11)} the first \((n-1)\) numbers \(\gamma\) are \(<1\) in absolute value, we must have \(|\gamma^{(n)}|>1\). Thus \(\gamma^{(n)}\) differs from the remaining \((n-1)\) numbers \(\gamma\), so that \(\gamma^{(1)}=\gamma\) is a primitive number of \(\mathfrak{K}\). The field \(\mathfrak{K}\) can be defined by the equation of degree \(n\) for \(\gamma\) that is irreducible over \(\mathfrak{R}\). But \Go{en-eq-371-11}{(11)} gives upper bounds for the absolute values of the elementary symmetric functions of the \(n\) numbers \(\gamma\). Since these elementary symmetric functions take rational integer values, only finitely many equations of degree \(n\) are available for \(\gamma\). This proves the theorem.

\Head{\SecKey{1.4-s4}\HeadMark{1.4-h372}{§ 4. Preliminary Theorems on Units}§ 4. Preliminary Theorems on Units.}
According to \Go{en-f-FR3-12}{p. 12}, an integer \(\zeta\) of the field \(\mathfrak{K}\) of degree \(n\), with norm \(N(\zeta)=\pm 1\), is called a ``unit'' of the field. Such a number has the property that its reciprocal \(\zeta'=\zeta^{-1}\) is also an integer of \(\mathfrak{K}\) and, of course, is itself a unit. At the same time, what characterizes a unit is that both \(\zeta\) and \(\zeta^{-1}\) are integers. One of \Sp{Dirichlet's} greatest achievements in the theory of numbers was his discovery of a definitive theorem, to be stated in the next section, on the relations among all the units belonging to a field\Fn{The story goes that after long efforts \Sp{Dirichlet} grasped the main idea of his theory on his journey to Italy, in Rome, as he listened to the Easter music in the Sistine Chapel.}. We must first make a few preliminary observations here.

Again let \(\gamma\) be an integer of \(\mathfrak{K}\) and, as on \Go{en-f-FR3-127}{p. 127}, denote the \(n\) conjugates of \(\gamma\) by \(\gamma^{(1)}=\gamma\), \(\gamma^{(2)}\), \(\cdots\), \(\gamma^{(n)}\). If \(C\) is a fixed positive real quantity and the \(n\) conditions
\[|\gamma^{(k)}|\leqq C,\quad k=1, 2, \cdots, n\tag{1}\]
\NFolio{FR3}{132}are to hold simultaneously, we find by repeating the argument at the end of \Go{en-1.4-s3}{§ 3} that there are only finitely many equations (perhaps none at all) that \(\gamma\) can satisfy. We have the theorem: \emph{There are only finitely many integers \(\gamma\) in \(\mathfrak{K}\) (or none) for which the absolute values of the \(n\) conjugates \(\gamma^{(k)}\) are all at most equal to the positive real quantity \(C\).} From this we can very easily deduce the further theorem: \emph{An integer \(\gamma\) of \(\mathfrak{K}\) for which all \(n\) absolute values \(|\gamma^{(k)}|\) are equal to \(1\),}
\[\EqKey{en-eq-374-2}|\gamma^{(k)}|=1\tag{2}\]
\emph{is a ``root of unity.''} For the infinitely many powers
\[\EqKey{en-eq-374-3}\gamma, \gamma^2, \gamma^3, \cdots\tag{3}\]
are all numbers in \(\mathfrak{K}\), each of which, along with all its conjugates, has absolute value \(1\) by \Go{en-eq-374-2}{(2)}. Thus by the first theorem only finitely many of the numbers \Go{en-eq-374-3}{(3)} are distinct. But if, say, \(\gamma^l=\gamma^{l+m}\) with \(m>0\), then since \(\gamma\) does not vanish we have \(\gamma^m=1\), so that \(\gamma\) is indeed a root of unity.

From now on we will always denote roots of unity by \(\varepsilon\). By the first theorem the number of all the roots of unity in \(\mathfrak{K}\) is again finite. Let us denote it by \(m\). The product and likewise the quotient of two roots of unity in \(\mathfrak{K}\) are again roots of unity in \(\mathfrak{K}\). We have the theorem: \emph{The \(m\) roots of unity in \(\mathfrak{K}\) form a finite \Sp{Abel}ian group \(\mathfrak{G}_m\) of order \(m\) with a cyclic structure, and so the group consists of all the \(m\)th roots of unity}\Fn{In his ``Vorlesungen über die Theorie der algebraischen Zahlen'' (Leipzig 1923), E. \Sp{Hecke} makes extensive use throughout of the theory of finite and infinite \Sp{Abel}ian groups, which proves very useful in particular in treating \Sp{Dirichlet}'s theory of units. Our treatment of \Sp{Dirichlet}'s theory follows in the main the line of thought of \Sp{Hecke}'s account, without calling on infinite \Sp{Abel}ian groups.}. That we have a group is clear at once from the defining propositions on groups (cf. \GoV{I}{en-f-FR1-268}{I, 268}), as is the commutative character of the group. The two units \(\pm 1\) occur in every case. The identity element of the group is \(+1\). Each element \(\varepsilon\) of the group satisfies the equation \(\varepsilon^m=1\) and so is an \(m\)th root of unity. Since we have \(m\) elements in the group, it consists of all the \(m\)th roots of unity.

By \GoV{I}{en-f-FR1-401}{I, 401} the primitive \(m\)th roots of unity satisfy an equation of degree \(\varphi(m)\) irreducible over \(\mathfrak{R}\), where \(\varphi(m)\) is the familiar symbol of elementary number theory [cf. \GoV{I}{en-eq-722-3}{(3)} in \GoV{I}{en-f-FR1-265}{I, 265}]. Accordingly \(\varphi(m)\) must be a divisor of the degree \(n\) of the field. If in particular \(\varphi(m)=n\), a primitive \(m\)th root of unity is also a primitive number of the field, and \(\mathfrak{K}\) is then called the ``field of circle division'' or, for short, the ``cyclotomic field'' of degree of division \(m\). \emph{Besides the roots of unity \(\pm 1\), which always occur, there can be others only if none of the} \NFolio{FR3}{133}\emph{conjugate fields \(\mathfrak{K}^{(1)}\), \(\mathfrak{K}^{(2)}\), \(\cdots\), \(\mathfrak{K}^{(n)}\) is real.} For every conjugate of a nonreal root of unity is itself a nonreal root of unity. But a nonreal root of unity cannot occur in a real field.

The theorems on the units of \(\mathfrak{K}\) that are not roots of unity lie much deeper. In each of the fields \(\mathfrak{K}^{(1)}=\mathfrak{K}\), \(\mathfrak{K}^{(2)}\), \(\cdots\), \(\mathfrak{K}^{(n)}\) the units are of course always conjugate to the units of each of the other fields, so that it would suffice to develop the theory in the first field \(\mathfrak{K}\). Given any \(\nu\) units \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\nu}\) of \(\mathfrak{K}\), we again get a unit of the field by putting
\[\zeta=\eta_1^{a_1}\cdot\eta_2^{a_2}\cdots\eta_{\nu}^{a_{\nu}}\tag{4}\]
where the \(a\) are any \(\nu\) rational integers. A necessary and sufficient condition for all the units we can get in this way to be distinct is that an equation
\[\EqKey{en-eq-377-5}\eta_1^{b_1}\cdot\eta_2^{b_2}\cdots\eta_{\nu}^{b_{\nu}}=1\tag{5}\]
with rational integers \(b\) hold only when all the \(b\) are equal to \(0\). If this is the case, the \(\nu\) units \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\nu}\) are said to be ``independent of one another.'' If, however, there is an equation \Go{en-eq-377-5}{(5)} with rational integers \(b\) that do not all vanish, the \(\nu\) units \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\nu}\) are said to be ``dependent on one another.'' Clearly the units \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\nu}\) can be independent of one another only if there is no root of unity among them\Fn{In the discussion in the text it is better to exclude altogether the case in which roots of unity occur among \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\nu}\). For the present, however, this is unnecessary.}. On the other hand, it is evident that for \(\nu=1\), if \(\eta_1\) is not a root of unity, we certainly have independence, for the powers \(\cdots\), \(\eta_1^{-2}\), \(\eta_1^{-1}\), \(\eta_1^0=1\), \(\eta_1\), \(\eta_1^2\), \(\cdots\) are all distinct.

We can put the condition that \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\nu}\) be independent of one another in a somewhat different form, more convenient for what follows. Passing in \Go{en-eq-377-5}{(5)} to absolute values and to the conjugate fields, we find
\[|\eta_1^{(k)}|^{b_1}\cdot|\eta_2^{(k)}|^{b_2}\cdots|\eta_{\nu}^{(k)}|^{b_{\nu}}=1,\quad k=1, 2, \cdots, n\tag{6}\]
and hence also
\[\EqKey{en-eq-378-7}b_1\cdot\ln|\eta_1^{(k)}|+b_2\cdot\ln|\eta_2^{(k)}|+\cdots+b_{\nu}\cdot\ln|\eta_{\nu}^{(k)}|=0,\quad k=1, 2, \cdots, n\tag{7}\]
where by \(\ln\) we mean the real value of the natural logarithm. We then have the theorem: \emph{The \(\nu\) units \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\nu}\) are independent of one another if and only if the \(n\) equations \Go{en-eq-378-7}{(7)} have no solution in rational integers \(b_1\), \(b_2\), \(\cdots\), \(b_{\nu}\) not all equal to \(0\).} For we can show at once that, conversely, \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\nu}\) are dependent on one another if \(\nu\) rational integers \(b_1\), \(b_2\), \(\cdots\), \(b_{\nu}\), not all zero, satisfy equations \Go{en-eq-378-7}{(7)}, and vice versa. \NFolio{FR3}{134}That such a solution exists in the case of dependence is clear from what precedes. Conversely, if \Go{en-eq-378-7}{(7)} has such a solution, then for this solution we have
\[|(\eta_1^{(k)})^{b_1}\cdot(\eta_2^{(k)})^{b_2}\cdots(\eta_{\nu}^{(k)})^{b_{\nu}}|=1,\quad k=1, 2, \cdots, n.\]
By the second and third theorems, therefore, \(\eta_1^{b_1}\cdot\eta_2^{b_2}\cdots\eta_{\nu}^{b_{\nu}}\) is an \(m\)th root of unity, and so we do indeed have
\[\eta_1^{mb_1}\cdot\eta_2^{mb_2}\cdots\eta_{\nu}^{mb_{\nu}}=1\]
which shows that \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\nu}\) are dependent on one another.

We can now say more about the solvability of equations \Go{en-eq-378-7}{(7)} in rational integers \(b\). First, we need not retain all \(n\) equations \Go{en-eq-378-7}{(7)}. Once a certain number of them hold, the others will hold of themselves. For suppose that among the \(n\) conjugate fields there are \(r\) real fields and \(s\) pairs of complex conjugate fields, so that \(r+2s=n\). Let the \(r\) real fields be \(\mathfrak{K}^{(1)}=\mathfrak{K}\), \(\mathfrak{K}^{(2)}\), \(\cdots\), \(\mathfrak{K}^{(r)}\), and let \(\mathfrak{K}^{(r+1)}\) and \(\mathfrak{K}^{(r+s+1)}\) be complex conjugates, likewise \(\mathfrak{K}^{(r+2)}\) and \(\mathfrak{K}^{(r+s+2)}\), etc. Then clearly
\[\EqKey{en-eq-379-8}|\eta_1^{(r+l)}|=|\eta_1^{(r+s+l)}|, \cdots, |\eta_{\nu}^{(r+l)}|=|\eta_{\nu}^{(r+s+l)}|,\quad l=1, 2, \cdots, s\tag{8}\]
so that we may simply drop the last \(s\) equations \Go{en-eq-378-7}{(7)}, since each of them is identical with the corresponding one of the preceding \(s\) equations. But we can also dispense with the \((r+s)\)th equation \Go{en-eq-378-7}{(7)}. For by equations \Go{en-eq-379-8}{(8)} we have
\[|\eta_i^{(1)}\cdot\eta_i^{(2)}\cdots\eta_i^{(n)}|=|\eta_i^{(1)}\cdots\eta_i^{(r)}|\cdot|\eta_i^{(r+1)}\cdots\eta_i^{(r+s)}|^2=1,\quad i=1, 2, \cdots, \nu\]
from which we find
\[\begin{aligned} 2\ln|\eta_i^{(r+s)}|=&-\left(\ln|\eta_i^{(1)}|+\cdots+\ln|\eta_i^{(r)}|\right)\\ &-2\left(\ln|\eta_i^{(r+1)}|+\cdots+\ln|\eta_i^{(r+s-1)}|\right). \end{aligned}\]
Thus once the first \((r+s-1)\) equations \Go{en-eq-378-7}{(7)} hold, the \((r+s)\)th holds of itself. Writing for short
\[r+s-1=t\tag{9}\]
we conclude: \emph{The \(\nu\) units \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\nu}\) are dependent on one another if and only if there are \(\nu\) rational integers \(b_1\), \(b_2\), \(\cdots\), \(b_{\nu}\), not all zero, that satisfy the \(t\) equations}
\[\EqKey{en-eq-379-10}b_1\cdot\ln|\eta_1^{(k)}|+b_2\cdot\ln|\eta_2^{(k)}|+\cdots+b_{\nu}\cdot\ln|\eta_{\nu}^{(k)}|=0,\quad k=1, 2, \cdots, t.\tag{10}\]

From now on we assume that there are no roots of unity among the \(\nu\) units \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\nu}\). We can then prove the following theorem: \emph{If equations \Go{en-eq-379-10}{(10)} have any solution at all in real numbers \(b_1\), \(b_2\), \(\cdots\), \(b_{\nu}\) that do not all vanish, they also have such a solution in rational integers \(b_1\), \(b_2\), \(\cdots\), \(b_{\nu}\).} We will not count two solutions as distinct if one can be derived from the other by multiplying all the \(b\) by a common factor different from \(0\). If there is only one solution, we determine whether any of the final entries \(b_{\nu}\), \(b_{\nu-1}\), \(\cdots\) vanish and, if so, how many. Let \(b_{\mu+1}\) be the last nonzero \NFolio{FR3}{135}value. If there are several solutions, we pick the one in which as many of the final entries \(b_{\nu}\), \(b_{\nu-1}\), \(\cdots\) as possible vanish, and again suppose that \(b_{\mu+1}\) is the last nonzero value. In either case \(\mu\) is then one of the numbers \(1\), \(2\). \(3\), \(\cdots\), \(\nu-1\)\Fn{If all the numbers \(b\) from \(b_2\) on vanish, we also have \(b_1=0\), since \(\eta_1\) is not a root of unity.}, and the system of equations
\[\EqKey{en-eq-380-11}b_1'\cdot\ln|\eta_1^{(k)}|+b_2'\cdot\ln|\eta_2^{(k)}|+\cdots+b_{\mu}'\cdot\ln|\eta_{\mu}^{(k)}|=0,\quad k=1, 2, \cdots, n\tag{11}\]
has the sole solution \(b_1'=0\), \(b_2'=0\), \(\cdots\), \(b_{\mu}'=0\). Since \(b_{\mu+1}\) in \Go{en-eq-379-10}{(10)} differs from \(0\), we can divide the selected equations \Go{en-eq-379-10}{(10)} by \(b_{\mu+1}\) and, using the abbreviations
\[-\frac{b_1}{b_{\mu+1}}=c_1,\quad -\frac{b_2}{b_{\mu+1}}=c_2,\quad \cdots,\quad -\frac{b_{\mu}}{b_{\mu+1}}=c_{\mu}\]
find for the \((\mu+1)\)st unit the following equations
\[\EqKey{en-eq-380-12}\begin{gathered} \ln|\eta_{\mu+1}^{(k)}|=c_1\cdot\ln|\eta_1^{(k)}|+c_2\cdot\ln|\eta_2^{(k)}|+\cdots+c_{\mu}\cdot\ln|\eta_{\mu}^{(k)}|,\\ k=1, 2, \cdots, n. \end{gathered}\tag{12}\]

We now form the following infinite sequence of units
\[\EqKey{en-eq-381-13}\zeta_l=\eta_{\mu+1}^l\cdot\eta_1^{m_1}\cdot\eta_2^{m_2}\cdots\eta_{\mu}^{m_{\mu}},\quad l=1, 2, 3, \cdots\tag{13}\]
where for each \(l\) we choose rational integers for the exponents \(m\) so as to satisfy the conditions
\[\EqKey{en-eq-381-14}|lc_1+m_1|\leqq\frac{1}{2},\quad |lc_2+m_2|\leqq\frac{1}{2},\quad \cdots,\quad |lc_{\mu}+m_{\mu}|\leqq\frac{1}{2}\tag{14}\]
Since \Go{en-eq-380-12}{(12)} and \Go{en-eq-381-13}{(13)} give
\[\EqKey{en-eq-381-15}|\zeta_l^{(k)}|=|\eta_1^{(k)}|^{lc_1+m_1}\cdot|\eta_2^{(k)}|^{lc_2+m_2}\cdots|\eta_{\mu}^{(k)}|^{lc_{\mu}+m_{\mu}}\tag{15}\]
we can, by \Go{en-eq-381-14}{(14)}, specify a finite number \(C\) such that for every \(l\)
\[|\zeta_l^{(k)}|<C,\quad k=1, 2, \cdots, n\]
It follows from the first theorem that the sequence \Go{en-eq-381-13}{(13)} contains only finitely many distinct units. But if, for example,
\[\zeta_l=\zeta_{l'},\quad l'>l\]
then \Go{en-eq-381-15}{(15)} gives
\[\left((l'-l)c_1+(m_1'-m_1)\right)\cdot\ln|\eta_1^{(k)}|+\cdots+\left((l'-l)c_{\mu}+(m_{\mu}'-m_{\mu})\right)\cdot\ln|\eta_{\mu}^{(k)}|=0.\]
Thus by the statement following \Go{en-eq-380-11}{(11)} we have
\[(l'-l)c_1+(m_1'-m_1)=0,\quad \cdots,\quad (l'-l)c_{\mu}+(m_{\mu}'-m_{\mu})=0\]
so that, since \(l'>l\), the values we find for the \(c\) are indeed rational. This proves the last assertion.

Now by \GoV{I}{en-f-FR1-80}{I, 80} every system \Go{en-eq-379-10}{(10)} has a solution in real numbers \(b_1\), \(b_2\), \(\cdots\), \(b_{\nu}\), not all zero, whenever \(\nu>t\). Thus we have the theorem: \emph{A system of independent units of the field \(\mathfrak{K}\) can consist of at most \(t\) units, so that \((t+1)\) units are always dependent on one another.}

\NFolio{FR3}{136}As before, suppose that we can pick out of \(\mathfrak{K}\) a system of \(\mu\) independent units \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\mu}\), but that there is no system of \((\mu+1)\) independent units in \(\mathfrak{K}\). Then \(0\leqq\mu\leqq t\), and we may set aside the case \(\mu=0\) as settled, for here all the units of \(\mathfrak{K}\) would be roots of unity, and we should have the situation already fully described above. If now \(\zeta\) is any unit of \(\mathfrak{K}\), we conclude from our discussion so far that we can represent \(\zeta\) in the form
\[\EqKey{en-eq-383-16}\zeta=\varepsilon\cdot\eta_1^{c_1}\cdot\eta_2^{c_2}\cdots\eta_{\mu}^{c_{\mu}}\tag{16}\]
where the \(c\) are rational numbers uniquely determined by \(\zeta\) and \(\varepsilon\) denotes a root of unity. We then have the theorem: \emph{We can specify a positive rational integer \(N\) depending only on \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\mu}\) such that whatever the choice of \(\zeta\), the products}
\[Nc_1=e_1,\quad Nc_2=e_2,\quad \cdots,\quad Nc_{\mu}=e_{\mu}\tag{17}\]
\emph{are rational ``integers.''}

To prove this we write the rational number \(c_1\) in the form \(c_1=\frac{p}{q}\) as the quotient of two coprime integers, with \(q>0\). Form the \(q\) units \(\zeta^0=1\), \(\zeta\), \(\zeta^2\), \(\cdots\), \(\zeta^{q-1}\), in whose representations \Go{en-eq-383-16}{(16)} the exponents \(c_1\) have the values \(0\), \(\frac{p}{q}\), \(\frac{2p}{q}\), \(\cdots\), \(\frac{(q-1)p}{q}\). Since \(p\), \(q\) are coprime, the numbers \(0\), \(p\), \(2p\), \(\cdots\), \((q-1)p\) form a complete system of residues \(\mkern-8mu\mon{q}\). We multiply each of the units \(1\), \(\zeta\), \(\zeta^2\), \(\cdots\), \(\zeta^{q-1}\) by a unit
\[\eta_1^{m_1}\cdot\eta_2^{m_2}\cdots\eta_{\mu}^{m_{\mu}}\]
choosing the rational integers \(m\) so that in the representation \Go{en-eq-383-16}{(16)} of each of the \(q\) products all the exponents \(c\) lie in the interval \(0\leqq c<1\). In particular, the exponents of \(\eta_1\) are then, apart from their order, the numbers \(0\), \(\frac{1}{q}\), \(\frac{2}{q}\), \(\cdots\), \(\frac{q-1}{q}\). It follows that the \(q\) products are all distinct units (since \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\mu}\) are independent). In view of \(0\leqq c<1\) there is a finite upper bound, depending only on \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\mu}\), for the absolute value of each of our \(q\) products and the absolute values of the conjugates of the product. Thus by the first theorem the \(q\) products belong to a certain finite set of integers of the field, whose number is likewise fixed by \(\mathfrak{K}\) and \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\mu}\). The number \(q\) cannot exceed this number. Since the argument applies at once to the denominators of \(c_2\), \(c_3\), \(\cdots\), \(c_{\mu}\), the finite integer \(N\) asserted to exist in the theorem does exist, as a common multiple of the finitely many denominators \(q\) that occur.

We now know that every unit \(\zeta\) of \(\mathfrak{K}\) can be written in the form
\[\zeta=\varepsilon\cdot\eta_1^{\frac{e_1}{N}}\cdot\eta_2^{\frac{e_2}{N}}\cdots\eta_{\mu}^{\frac{e_{\mu}}{N}}\]
\NFolio{FR3}{137}with a root of unity \(\varepsilon\) and rational integers \(e_1\), \(e_2\), \(\cdots\), \(e_{\mu}\). From
\[\varepsilon^N=\zeta^N\cdot\eta_1^{-e_1}\cdot\eta_2^{-e_2}\cdots\eta_{\mu}^{-e_{\mu}}\]
it follows that \(\varepsilon^N\) is a root of unity in \(\mathfrak{K}\), hence in our earlier notation an \(m\)th root of unity. More precisely, then, we have
\[\EqKey{en-eq-385-18}\zeta=e^{\frac{2i\pi e_0}{mN}}\cdot\eta_1^{\frac{e_1}{N}}\cdot\eta_2^{\frac{e_2}{N}}\cdots\eta_{\mu}^{\frac{e_{\mu}}{N}}\tag{18}\]
where \(e_0\) too is a rational integer.

Let us now ask which numbers \(e_1\) can actually occur here. We have a system of numbers such that the sum and also the difference of any two of them always belong to the system\Fn{Products and quotients of units are always units.}. Such a system consists of the multiples of its least positive number. Call the latter \(\nu_1\). It is at most equal to \(N\). Let a unit in which \(\nu_1\) actually occurs be
\[\EqKey{en-eq-386-19}\eta_1'=\varepsilon_1\cdot\eta_1^{\frac{\nu_1}{N}}\cdot\eta_2^{\frac{e_{12}}{N}}\cdots\eta_{\mu}^{\frac{e_{1\mu}}{N}}.\tag{19}\]
If then for an arbitrary unit \(\zeta\) we have \(e_1=\nu_1\cdot e_1'\), it follows that
\[\EqKey{en-eq-386-20}\zeta\cdot\eta_1'^{-e_1'}=e^{\frac{2i\pi e_0}{mN}}\cdot\eta_2^{\frac{e_2}{N}}\cdot\eta_3^{\frac{e_3}{N}}\cdots\eta_{\mu}^{\frac{e_{\mu}}{N}}\tag{20}\]
where \(e_0\), \(e_2\), \(e_3\), \(\cdots\), \(e_{\mu}\) are again integers, though of course not the same as those in \Go{en-eq-385-18}{(18)}. The units of \(\mathfrak{K}\) that have the form of the right-hand side of \Go{en-eq-386-20}{(20)} again form a system closed under multiplication and division. Hence the numbers \(e_2\) that occur here likewise form a system closed under addition and subtraction. Again, then, they are precisely all the multiples of the least positive among them, which we will call \(\nu_2\) and which is at most equal to \(N\). Let a unit with \(\nu_2\) be
\[\EqKey{en-eq-386-21}\eta_2'=\varepsilon_2\cdot\eta_2^{\frac{\nu_2}{N}}\cdot\eta_3^{\frac{e_{23}}{N}}\cdots\eta_{\mu}^{\frac{e_{2\mu}}{N}}.\tag{21}\]
If now the number in \Go{en-eq-386-20}{(20)} is \(e_2=\nu_2\cdot e_2'\), we find for the unit \(\zeta\)
\[\zeta\cdot\eta_1'^{-e_1'}\cdot\eta_2'^{-e_2'}=e^{\frac{2i\pi e_0}{mN}}\cdot\eta_3^{\frac{e_3}{N}}\cdots\eta_{\mu}^{\frac{e_{\mu}}{N}}.\]
Continuing the argument in the same way, we arrive at \(\mu\) units \(\eta_1'\), \(\eta_2'\), \(\eta_3'\), \(\cdots\), \(\eta_{\mu}'\) connected with \(\zeta\) by
\[\zeta\cdot\eta_1'^{-e_1'}\cdot\eta_2'^{-e_2'}\cdots\eta_{\mu}'^{-e_{\mu}'}=e^{\frac{2i\pi e}{mN}}\tag{22}\]
where \(e\) is a rational integer. We now have on the right and on the left a root of unity in \(\mathfrak{K}\), hence a power of the primitive \(m\)th root of unity
\[\varepsilon=e^{\frac{2i\pi}{m}}.\tag{23}\]
\NFolio{FR3}{138}Add to this the fact, easily seen from \Go{en-eq-386-19}{(19)}, \Go{en-eq-386-21}{(21)}, and the subsequent equations for \(\eta_3'\), \(\eta_4'\), \(\cdots\), \(\eta_{\mu}'\), that \(\eta_1'\), \(\eta_2'\), \(\cdots\), \(\eta_{\mu}'\) are independent of one another, and on dropping the superscripts we have the following fundamental theorem: \emph{If \(\mu\) is the maximum number of independent units in \(\mathfrak{K}\) (so that \(0\leqq\mu\leqq t\)), we can in particular choose a system of such units \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{\mu}\) so that every unit \(\zeta\) of \(\mathfrak{K}\) can be written in one and only one way in the form}
\[\EqKey{en-eq-386-24}\zeta=\varepsilon^{e_0}\cdot\eta_1^{e_1}\cdot\eta_2^{e_2}\cdots\eta_{\mu}^{e_{\mu}}\tag{24}\]
\emph{with rational integers \(e_0\), \(e_1\), \(\cdots\), \(e_{\mu}\), while conversely every system of rational integers \(e_0\), \(e_1\), \(\cdots\), \(e_{\mu}\) in \Go{en-eq-386-24}{(24)} gives a unit of \(\mathfrak{K}\).} Note, by the way, that this theorem holds even in the case \(\mu=0\), which we excluded at first.

\Head{\SecKey{1.4-s5}\HeadMark{1.4-h387}{§ 5. Dirichlet’s Theorem}§ 5. Dirichlet's Theorem.}
To complete \Sp{Dirichlet}'s theory of units we have to show that the maximum number of independent units in a field \(\mathfrak{K}\) always actually reaches the upper bound \(t\). The case \(t=0\) occurs only when \(r+s=1\). Then either \(r=1\), \(s=0\), which gives the rational field, or \(r=0\), \(s=1\), so that we have an imaginary quadratic field. If \(t=0\), there are only \(m\) units in the field, namely the \(m\) \(m\)th roots of unity. The two units \(\pm 1\) always occur. If there are to be any further units, \(\varphi(m)\) must divide the degree of the field, and since \(m\) is always even, we have only the two cases \(m=4\) and \(m=6\). We accordingly note the theorem: \emph{The imaginary field \((\mathfrak{R}, i)\) has the four units \(\pm 1\), \(\pm i\) and the imaginary field \((\mathfrak{R}, i\sqrt{3})\) the six units}
\[\pm 1,\quad \frac{1\pm i\sqrt{3}}{2},\quad \frac{-1\pm i\sqrt{3}}{2}\]
\emph{all other imaginary fields of the second degree have just the two units \(\pm 1\).}

We now exclude the rational field and the imaginary quadratic fields, so that \(t>0\). We keep the \(n\) conjugate fields in the order of \Go{en-1.4-s4}{§ 4}, and by \(\eta^{(1)}=\eta\), \(\eta^{(2)}\), \(\cdots\), \(\eta^{(t)}\) we mean the units in the first \(t\) fields conjugate to a unit \(\eta\) of \(\mathfrak{K}\). The existence of units \(\eta\) in \(\mathfrak{K}\) that are not roots of unity then follows from the following theorem: \emph{Given any real quantities \(c_1\), \(c_2\), \(\cdots\), \(c_t\) that do not all vanish, we can specify a unit \(\eta\) in \(\mathfrak{K}\) for which the expression, which we will denote by the symbol \(L(\eta)\),}
\[\EqKey{en-eq-389-1}L(\eta)=c_1\cdot\ln|\eta^{(1)}|+c_2\cdot\ln|\eta^{(2)}|+\cdots+c_t\cdot\ln|\eta^{(t)}|\tag{1}\]
\emph{differs from \(0\):}
\[\EqKey{en-eq-389-2}L(\eta)\neq 0.\tag{2}\]
\NFolio{FR3}{139}We can base this essential theorem of \Sp{Dirichlet}'s theory of units on \Sp{Minkowski}'s theorem in the following way.

We choose \(n\) positive real quantities
\[b_1, b_2, \cdots, b_r, b_{r+1}=b_{r+s+1}, b_{r+2}=b_{r+s+2}, \cdots, b_{r+s}=b_{r+2s}\]
satisfying the condition
\[\EqKey{en-eq-390-3}b_1\cdot b_2\cdots b_n=|\sqrt{\mathbf{D}}|\tag{3}\]
where \(\mathbf{D}\) denotes the fundamental number of \(\mathfrak{K}\). By \Sp{Minkowski}'s theorem we can then use a basis \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) of the field (whose determinant is the square root of the fundamental number) to form, with \(x_1\), \(x_2\), \(\cdots\), \(x_n\) not all zero, an integer of the field
\[\gamma=\beta_1x_1+\beta_2x_2+\cdots+\beta_nx_n\]
such that \(\gamma^{(1)}=\gamma\), \(\gamma^{(2)}\), \(\cdots\), \(\gamma^{(n)}\) satisfy the conditions
\[\EqKey{en-eq-390-4}|\gamma^{(1)}|\leqq b_1, |\gamma^{(2)}|\leqq b_2, \cdots, |\gamma^{(n)}|\leqq b_n.\tag{4}\]
In view of \Go{en-eq-390-3}{(3)} this gives
\[\EqKey{en-eq-390-5}1\leqq|N(\gamma)|\leqq|\sqrt{\mathbf{D}}|.\tag{5}\]
From \Go{en-eq-390-5}{(5)} and \Go{en-eq-390-4}{(4)} we find further
\[\EqKey{en-eq-390-6}|\gamma^{(k)}|\geqq\frac{1}{|\gamma^{(1)}|\cdots|\gamma^{(k-1)}|\cdot|\gamma^{(k+1)}|\cdots|\gamma^{(n)}|}\geqq\frac{b_k}{b_1b_2\cdots b_n}=\frac{b_k}{|\sqrt{\mathbf{D}}|}.\tag{6}\]
In keeping with equation \Go{en-eq-389-1}{(1)} we put
\[L(\gamma)=c_1\cdot\ln|\gamma^{(1)}|+c_2\cdot\ln|\gamma^{(2)}|+\cdots+c_t\cdot\ln|\gamma^{(t)}|.\tag{7}\]
We then have
\[\begin{gathered} \left|L(\gamma)-\sum_{k=1}^{t}c_k\cdot\ln b_k\right|=\left|\sum_{k=1}^{t}c_k(\ln b_k-\ln|\gamma^{(k)}|)\right|\\ =\left|\sum_{k=1}^{t}c_k\cdot\ln\frac{b_k}{|\gamma^{(k)}|}\right|\leqq\ln|\sqrt{\mathbf{D}}|\cdot\sum_{k=1}^{t}|c_k|; \end{gathered}\]
for by \Go{en-eq-390-4}{(4)} and \Go{en-eq-390-6}{(6)} we have
\[1\leqq\frac{b_k}{|\gamma^{(k)}|}\leqq|\sqrt{\mathbf{D}}|.\]
Writing for short
\[1+\ln|\sqrt{\mathbf{D}}|\cdot\sum_{k=1}^{t}|c_k|=C\tag{8}\]
we see that \(C\) is a positive real number depending only on \(\mathfrak{K}\) and the \(c_1\), \(c_2\), \(\cdots\) originally given, and we have the inequality
\[\EqKey{en-eq-390-9}\left|L(\gamma)-\sum_{k=1}^{t}c_k\cdot\ln b_k\right|<C.\tag{9}\]
Note well that the first \(t=r+s-1\) of the quantities \(b\), the only ones that occur in \Go{en-eq-390-9}{(9)}, can be chosen quite arbitrarily as positive real quantities. The above stipulations and equation \Go{en-eq-390-3}{(3)} then determine the remaining \((n-t)\) quantities \(b\) uniquely from the first \(t\). We accordingly note as an intermediate result: \emph{For any arbitrarily chosen \NFolio{FR3}{140}system of positive real quantities \(b_1\), \(b_2\), \(\cdots\), \(b_t\) there is an integer \(\gamma\) in \(\mathfrak{K}\) for which condition \Go{en-eq-390-5}{(5)} and inequality \Go{en-eq-390-9}{(9)} hold.}

Now imagine an infinite sequence of systems
\[b_1^{(\nu)}, b_2^{(\nu)}, \cdots, b_t^{(\nu)},\quad \nu=1, 2, \cdots\]
chosen so that
\[\sum_{k=1}^{t}c_k\cdot\ln b_k^{(\nu)}=2\nu C,\quad \nu=1, 2, \cdots\]
Note that in every case this leaves us entirely free to choose, say, the first \((t-1)\) quantities \(b^{(\nu)}\), while \(b_t^{(\nu)}\) is determined by the preceding \(b^{(\nu)}\). Call the integer \(\gamma\) belonging to the \(\nu\)th system in the sense of \Go{en-eq-390-9}{(9)} \(\gamma_{\nu}\). We then have by \Go{en-eq-390-9}{(9)} and \Go{en-eq-390-5}{(5)}
\[|L(\gamma_{\nu})-2\nu C|<C,\quad |N(\gamma_{\nu})|\leqq|\sqrt{\mathbf{D}}|\]
which we may also write
\[\EqKey{en-eq-391-10}(2\nu-1)C<L(\gamma_{\nu})<(2\nu+1)C,\quad |N(\gamma_{\nu})|\leqq|\sqrt{\mathbf{D}}|.\tag{10}\]

The first condition gives
\[L(\gamma_1)<L(\gamma_2)<L(\gamma_3)<\cdots\]
so that the numbers \(\gamma_1\), \(\gamma_2\), \(\gamma_3\), \(\cdots\) are all distinct. By the second condition \Go{en-eq-391-10}{(10)} the norm of the principal ideal \([\gamma_{\nu}]\) satisfies
\[N([\gamma_{\nu}])\leqq|\sqrt{\mathbf{D}}|\]
so that, by a theorem on \Go{en-f-FR3-26}{p. 26}, only finitely many of the infinitely many principal ideals are distinct. If, say, \([\gamma_{\nu'}]=[\gamma_{\nu}]\) with \(\nu'\neq\nu\), the two numbers \(\gamma_{\nu}\) and \(\gamma_{\nu'}\) are associates, so that \(\gamma_{\nu'}=\eta\cdot\gamma_{\nu}\), where \(\eta\) is a unit. It follows that
\[L(\gamma_{\nu})\neq L(\gamma_{\nu'})=L(\eta\cdot\gamma_{\nu})=L(\eta)+L(\gamma_{\nu})\]
and hence \(L(\eta)\neq 0\). This proves our theorem.

We can now easily derive \Sp{Dirichlet}'s unit theorem. We choose \(c_1=1\), \(c_2=0\), \(c_3=0\), \(\cdots\) and infer the existence of a first unit \(\eta_1\) for which
\[\ln|\eta_1^{(1)}|\neq 0\]
Thus \(\eta_1\) is not a root of unity. Next we take
\[c_1=\ln|\eta_1^{(2)}|,\quad c_2=-\ln|\eta_1^{(1)}|\]
so that \(c_2\neq 0\), and are sure of the existence of two units \(\eta_1\), \(\eta_2\) for which
\[\EqKey{en-eq-393-11}\begin{vmatrix} \ln|\eta_1^{(1)}|, & \ln|\eta_1^{(2)}| \\ \ln|\eta_2^{(1)}|, & \ln|\eta_2^{(2)}| \end{vmatrix}\neq 0\tag{11}\]
We then set \(c_1\), \(c_2\), \(c_3\) equal to the determinants of order two of the matrix
\[\begin{array}{lll} \ln|\eta_1^{(1)}|, & \ln|\eta_1^{(2)}|, & \ln|\eta_1^{(3)}| \\ \ln|\eta_2^{(1)}|, & \ln|\eta_2^{(2)}|, & \ln|\eta_2^{(3)}|, \end{array}\]
\NFolio{FR3}{141}taken with their proper signs, in particular \(c_3\) equal to the determinant \Go{en-eq-393-11}{(11)}, which differs from \(0\). It follows that there are three units \(\eta_1\), \(\eta_2\), \(\eta_3\) with
\[\begin{vmatrix} \ln|\eta_1^{(1)}|, & \ln|\eta_1^{(2)}|, & \ln|\eta_1^{(3)}| \\ \ln|\eta_2^{(1)}|, & \ln|\eta_2^{(2)}|, & \ln|\eta_2^{(3)}| \\ \ln|\eta_3^{(1)}|, & \ln|\eta_3^{(2)}|, & \ln|\eta_3^{(3)}| \end{vmatrix}\neq 0.\]
We can continue this process as long as theorem \Go{en-eq-389-2}{(2)} applies. Thus there exist \(t\) units \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_t\) for which
\[\EqKey{en-eq-393-12}\begin{vmatrix} \ln|\eta_1^{(1)}|, & \ln|\eta_1^{(2)}|, & \cdots, & \ln|\eta_1^{(t)}| \\ \ln|\eta_2^{(1)}|, & \ln|\eta_2^{(2)}|, & \cdots, & \ln|\eta_2^{(t)}| \\ \hdotsfor{4} \\ \ln|\eta_t^{(1)}|, & \ln|\eta_t^{(2)}|, & \cdots, & \ln|\eta_t^{(t)}| \end{vmatrix}\neq 0\tag{12}\]
In view of \Go{en-eq-393-12}{(12)} none of the units \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_t\) is a root of unity, and there is no system of quantities \(a_1\), \(a_2\), \(\cdots\), \(a_t\), not all zero, for which the equations
\[a_1\cdot\ln|\eta_1^{(k)}|+a_2\cdot\ln|\eta_2^{(k)}|+\cdots+a_t\cdot\ln|\eta_t^{(k)}|=0,\quad k=1, 2, \cdots, t\]
hold. The maximum number of independent units is therefore indeed equal to \(t\), and we have ``\Sp{Dirichlet}'s theorem'': \emph{If among the \(n\) conjugate fields \(\mathfrak{K}^{(1)}=\mathfrak{K}\), \(\mathfrak{K}^{(2)}\), \(\cdots\), \(\mathfrak{K}^{(n)}\) there are in all \(r\) real and \(2s\) imaginary fields, then in terms of \(r+s-1=t\) suitably chosen independent units \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_t\) and the primitive \(m\)th root of unity \(\varepsilon=e^{\frac{2i\pi}{m}}\), every unit \(\zeta\) of the field \(\mathfrak{K}\) can be written in one and only one way in the form}
\[\EqKey{en-eq-393-13}\zeta=\varepsilon^{e_0}\cdot\eta_1^{e_1}\cdot\eta_2^{e_2}\cdots\eta_t^{e_t}\tag{13}\]
\emph{where \(e_1\), \(e_2\), \(\cdots\), \(e_t\) run through all systems of rational integers and \(e_0\) runs through the sequence \(0\), \(1\), \(2\), \(\cdots\), \((m-1)\).}

We say that the units \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_t\) on which \Sp{Dirichlet}'s theorem rests form a ``system of fundamental units'' of the field \(\mathfrak{K}\). To shorten subsequent calculations we insert a factor \(2\) in each entry of the last \((t-r)\) rows of the determinant on the left in \Go{en-eq-393-12}{(12)}, corresponding to the imaginary fields \(\mathfrak{K}^{(r+1)}\), \(\cdots\), \(\mathfrak{K}^{(t)}\). Thus, taking the numbers \(h\) to mean
\[\EqKey{en-eq-394-14}h_1=1, h_2=1, \cdots, h_r=1, h_{r+1}=2, \cdots, h_t=2\tag{14}\]
we put
\[\EqKey{en-eq-394-15}\begin{vmatrix} h_1\cdot\ln|\eta_1^{(1)}|, & \cdots, & h_1\cdot\ln|\eta_1^{(t)}| \\ \hdotsfor{3} \\ h_t\cdot\ln|\eta_t^{(1)}|, & \cdots, & h_t\cdot\ln|\eta_t^{(t)}| \end{vmatrix}=\pm R\tag{15}\]
and choose the sign so that \(R\) is positive. We then call the positive real value \(R\) the ``regulator'' of the system. If we have in \(\overline{\eta}_1\), \(\overline{\eta}_2\), \(\cdots\), \(\overline{\eta}_t\) a second system of fundamental units with regulator \(\overline{R}\), we have \(t\) equations
\[\EqKey{en-eq-394-16}\overline{\eta}_k=\varepsilon_k\cdot\eta_1^{e_{k1}}\cdot\eta_2^{e_{k2}}\cdots\eta_t^{e_{kt}},\quad k=1, 2, \cdots, t\tag{16}\]
\NFolio{FR3}{142}with roots of unity \(\varepsilon\) and rational integers \(e\). It follows that
\[\ln|\overline{\eta}_k^{(l)}|=e_{k1}\cdot\ln|\eta_1^{(l)}|+\cdots+e_{kt}\cdot\ln|\eta_t^{(l)}|,\quad k, l=1, 2, \cdots, t\]
and hence by the multiplication law for determinants
\[\pm\overline{R}=\pm E\cdot R,\quad E=|e_{kl}|.\]
Since conversely we can also express \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_t\) in terms of \(\overline{\eta}_1\), \(\overline{\eta}_2\), \(\cdots\), \(\overline{\eta}_t\) in the manner of equations \Go{en-eq-394-16}{(16)}, we have \(E=\pm 1\), and we find \(\overline{R}=R\), since we agreed to take the regulators positive. Thus the regulators of all systems of fundamental units have the same value \(R\), so that we must speak of a ``regulator of the field \(\mathfrak{K}\),'' which, like the fundamental number, is a positive real quantity peculiar to the field.

\Head{\SecKey{1.4-s6}\HeadMark{1.4-h395}{§ 6. The Dirichlet–Dedekind Limit Formula}§ 6. The Dirichlet--Dedekind Limit Formula.}
Toward the end of the thirties of the last century, in his pioneering study ``Recherches sur diverses applications de l'analyse infinitésimale à la théorie des nombres''\Qm{21}\Qt{21}{``Investigations of various applications of infinitesimal analysis to the theory of numbers''}\Fn{Journ. f. Math., vol. 19 ff., and \Sp{Dirichlet's} Werke, vol. 1, p. 411.}, \Sp{Dirichlet} created a method of research in the theory of numbers that uses the resources of analysis. It proved most fruitful and still dominates the very latest developments in ``analytic theory of numbers.'' As he says in the opening lines of the paper just cited, he was led to his methods in the course of his well-known investigation of the arithmetic progression. But the methods proved fundamental both for the corresponding general problem of ideal theory, concerning the ``frequency of prime ideals,'' and for the ``class number problem.'' In the more recent terminology, \Sp{Dirichlet's} own investigations extend only to quadratic number fields. We owe their generalization to arbitrary algebraic number fields to \Sp{Dedekind}\Fn{First hint in § 167 of the second edition of \Sp{Dirichlet--Dedekind}'s ``Vorlesungen über Zahlentheorie'' (1871).}. A first fundamental fact takes the form of a ``limit formula,'' which we will name here after \Sp{Dirichlet} and \Sp{Dedekind}. It concerns the ``frequency'' of the ideals in any one of the \(h\) ideal classes \(\mathbf{K}\) of our number field \(\mathfrak{K}\) of degree \(n\). Let \(\mathbf{K}\), then, be any one of these \(h\) classes, and let \(w\) be a positive real quantity. By \(A_w\) we denote the number of all integral ideals \(\mathfrak{a}\) of the class \(\mathbf{K}\) whose norms satisfy \(N(\mathfrak{a})\leqq w\). The \Sp{Dirichlet--Dedekind} limit formula will then express the fact \emph{that for \(\lim w=\infty\) the quotient of \(A_w\) by \(w\) has a finite limit}
\[\lim\frac{A_w}{w}\tag{1}\]
\emph{independent of the choice of the class \(\mathbf{K}\).}

\NFolio{FR3}{143}By \(\mathfrak{b}\) we mean an arbitrary but fixed integral ideal of the class denoted by \(\mathbf{K}^{-1}\), the inverse of \(\mathbf{K}\) in the group \(\mathfrak{G}_h\) of ideal classes. If now \(\mathfrak{a}\) is any integral ideal of \(\mathbf{K}\), then
\[\mathfrak{a}\cdot\mathfrak{b}=[\alpha]\]
is a principal ideal divisible by \(\mathfrak{b}\). Since we require \(N(\mathfrak{a})\leqq w\), it follows that
\[\EqKey{en-eq-397-2}|N(\alpha)|\leqq w\cdot N(\mathfrak{b}).\tag{2}\]
In the last two equations we can replace \(\alpha\) by any associate \(\alpha\cdot\zeta\) of \(\alpha\), where then \(\zeta\) is any unit of \(\mathfrak{K}\). Conversely, however, two nonassociate integers \(\alpha\) and \(\alpha'\) both divisible by \(\mathfrak{b}\) always give us in the quotients
\[\frac{[\alpha]}{\mathfrak{b}}=\mathfrak{a},\quad \frac{[\alpha']}{\mathfrak{b}}=\mathfrak{a}'\]
two distinct integral ideals \(\mathfrak{a}\) and \(\mathfrak{a}'\) of the class \(\mathbf{K}\) whose norms are \(\leqq w\). \emph{Thus \(A_w\) equals the number of pairwise nonassociate integers \(\alpha\) of the field that are divisible by \(\mathfrak{b}\) and satisfy condition \Go{en-eq-397-2}{(2)}.}

Our next aim must therefore be to pick out a single number each time from a system of associate integers of the field [cf. \Go{en-eq-393-13}{(13)}, \Go{en-f-FR3-141}{p. 141}]
\[\EqKey{en-eq-398-3}\overline{\alpha}=\alpha\cdot\zeta=\alpha\cdot\varepsilon^{e_0}\cdot\eta_1^{e_1}\cdot\eta_2^{e_2}\cdots\eta_t^{e_t}\tag{3}\]
To begin with, if \(\alpha\) is any nonzero integer of the field, all its conjugates \(\alpha^{(1)}=\alpha\), \(\alpha^{(2)}\), \(\alpha^{(3)}\), \(\cdots\) likewise differ from \(0\). The \(t\) linear equations for \(c_1\), \(c_2\), \(\cdots\), \(c_t\),
\[\EqKey{en-eq-398-4}\ln\left|\frac{\alpha^{(k)}}{\sqrt[n]{N(\alpha)}}\right|=c_1\cdot\ln|\eta_1^{(k)}|+c_2\cdot\ln|\eta_2^{(k)}|+\cdots+c_t\cdot\ln|\eta_t^{(k)}|,\quad k=1, 2, \cdots, t\tag{4}\]
whose determinant equals the regulator \(R\) apart from the factor \(\pm 2^{t-r}\), thus have as their solution a definite system of real numbers \(c_1\), \(c_2\), \(\cdots\), \(c_t\). We will call these \(c_1\), \(c_2\), \(\cdots\), \(c_t\) the ``exponents'' of the number \(\alpha\) of the field. If \(h_1\), \(h_2\), \(\cdots\), \(h_t\) have the meaning of \Go{en-eq-394-14}{(14)}, \Go{en-f-FR3-141}{p. 141}, and if in addition \(h_{t+1}=2\), we have the equations
\[\EqKey{en-eq-398-5}\left\{\begin{gathered} h_1\cdot\ln\left|\frac{\alpha^{(1)}}{\sqrt[n]{N(\alpha)}}\right|+h_2\cdot\ln\left|\frac{\alpha^{(2)}}{\sqrt[n]{N(\alpha)}}\right|+\cdots+h_{t+1}\cdot\ln\left|\frac{\alpha^{(t+1)}}{\sqrt[n]{N(\alpha)}}\right|=0,\\ h_1\cdot\ln|\eta_i^{(1)}|+h_2\cdot\ln|\eta_i^{(2)}|+\cdots+h_{t+1}\cdot\ln|\eta_i^{(t+1)}|=0,\\ i=1, 2, \cdots, t. \end{gathered}\right.\tag{5}\]
Thus equation \Go{en-eq-398-4}{(4)} also holds for \(k=t+1\) and hence for the remaining indices \(k=t+2\), \(t+3\), \(\cdots\), \(n\) as well. For the associate \(\overline{\alpha}\) of \(\alpha\) we find from \Go{en-eq-398-3}{(3)}
\[\ln\left|\frac{\overline{\alpha}^{(k)}}{\sqrt[n]{N(\overline{\alpha})}}\right|=(c_1+e_1)\ln|\eta_1^{(k)}|+(c_2+e_2)\ln|\eta_2^{(k)}|+\cdots+(c_t+e_t)\ln|\eta_t^{(k)}|\]
\NFolio{FR3}{144}so that the exponents of \(\overline{\alpha}\) are given by
\[\overline{c}_1=c_1+e_1,\quad \overline{c}_2=c_2+e_2,\quad \cdots,\quad \overline{c}_t=c_t+e_t\]
If we require these exponents to lie in the interval \(0\leqq\overline{c}_k<1\), then \(e_1\), \(e_2\), \(\cdots\), \(e_t\) are uniquely determined, and only \(e_0\) can still be chosen arbitrarily as one of the numbers \(0\), \(1\), \(2\), \(\cdots\), \((m-1)\), where we use \(m\) in the sense of \Go{en-f-FR3-141}{p. 141}. \emph{In every system of nonzero associate integers of the field there are exactly \(m\) numbers whose exponents satisfy the conditions}
\[\EqKey{en-eq-398-6}0\leqq c_1<1,\quad 0\leqq c_2<1,\quad \cdots,\quad 0\leqq c_t<1.\tag{6}\]
We can now make the following statement about the number \(A_w\) of all integral ideals of the class \(\mathbf{K}\) whose norms are \(\leqq w\): \emph{The product \(m\cdot A_w\) equals the number of all nonzero integers \(\alpha\) of the field divisible by \(\mathfrak{b}\) whose norms are \(\leqq w\cdot N(\mathfrak{b})\) in absolute value,}
\[\EqKey{en-eq-398-7}0<|N(\alpha)|=|\alpha^{(1)}\alpha^{(2)}\cdots\alpha^{(n)}|\leqq w\cdot N(\mathfrak{b})\tag{7}\]
\emph{and whose exponents satisfy the equations}
\[\EqKey{en-eq-398-8}\begin{gathered}\ln\left|\frac{\alpha^{(k)}}{\sqrt[n]{N(\alpha)}}\right|=c_1\cdot\ln|\eta_1^{(k)}|+c_2\cdot\ln|\eta_2^{(k)}|+\cdots+c_t\cdot\ln|\eta_t^{(k)}|,\\ k=1,2,\cdots,n\end{gathered}\tag{8}\]
\emph{and the conditions \Go{en-eq-398-6}{(6)}.}

To express the condition that \(\alpha\) be divisible by \(\mathfrak{b}\), we choose a basis \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) for \(\mathfrak{b}\) and require that \(\alpha\) be representable in the form
\[\EqKey{en-eq-399-9}\alpha=\beta_1x_1+\beta_2x_2+\cdots+\beta_nx_n\tag{9}\]
by rational integers \(x_1\), \(x_2\), \(\cdots\), \(x_n\), not all zero. \emph{The product \(m\cdot A_w\) equals the number of all systems of rational integers \(x_1\), \(x_2\), \(\cdots\), \(x_n\), not all zero, that satisfy the conditions \Go{en-eq-398-7}{(7)}, \Go{en-eq-398-8}{(8)}, and \Go{en-eq-398-6}{(6)}.}

We again denote the conjugates of the \(\beta\) by \(\beta^{(1)}=\beta\), \(\beta^{(2)}\), \(\cdots\), \(\beta^{(n)}\), so that \Go{en-eq-399-9}{(9)} gives
\[\EqKey{en-eq-400-10}\alpha^{(k)}=\beta_1^{(k)}x_1+\beta_2^{(k)}x_2+\cdots+\beta_n^{(k)}x_n\tag{10}\]
On the other hand, for these numbers \Go{en-eq-398-8}{(8)} gives
\[|\alpha^{(k)}|=|\sqrt[n]{N(\alpha)}|\cdot e^{c_1\cdot\ln|\eta_1^{(k)}|+\cdots+c_t\cdot\ln|\eta_t^{(k)}|},\quad k=1,2,\cdots,n.\tag{11}\]
Let \(M\) be the greatest absolute value among the \(n\cdot t\) logarithms in the exponents. Then by \Go{en-eq-398-6}{(6)} and \Go{en-eq-398-7}{(7)} we have
\[\EqKey{en-eq-400-12}|\alpha^{(k)}|\leqq e^{t\cdot M}\cdot\sqrt[n]{w\cdot N(\mathfrak{b})},\quad k=1,2,\cdots,n.\tag{12}\]

The following argument, in itself purely analytical, is much easier to present if we use the geometrical language we have already used on \Go{en-f-FR3-123}{pp. 123} ff., interpreting \(x_1\), \(x_2\), \(\cdots\), \(x_n\), which we allow to vary arbitrarily over the reals, as rectangular coordinates in a space \(\mathbf{R}_n\) of \(n\) dimensions. In this space \NFolio{FR3}{145}the points whose coordinates \(x_1\), \(x_2\), \(\cdots\), \(x_n\) are rational integers again give us the lattice points. By \Go{en-eq-399-9}{(9)} they correspond one-to-one to all the integers \(\alpha\) of the field divisible by \(\mathfrak{b}\). The \(n\) equations in the variables \(x\)
\[\beta_1^{(k)}x_1+\beta_2^{(k)}x_2+\cdots+\beta_n^{(k)}x_n=0\tag{13}\]
represent \(n\) spaces \(\mathbf{R}_{n-1}^{(1)}\), \(\mathbf{R}_{n-1}^{(2)}\), \(\cdots\), \(\mathbf{R}_{n-1}^{(n)}\) of dimension \((n-1)\), each of which contains no lattice point except the origin, for \(\beta_1\), \(\beta_2\), \(\cdots\), \(\beta_n\) are a ``basis'' of \(\mathfrak{b}\).

We now generalize the calculation following equations \Go{en-eq-398-4}{(4)} by using \Go{en-eq-400-10}{(10)} to calculate a system of \(n\) nonzero numbers \(\alpha^{(k)}\) for any finite point of \(\mathbf{R}_n\), provided only that it belongs to none of the spaces \(\mathbf{R}_{n-1}^{(1)}\), \(\cdots\), \(\mathbf{R}_{n-1}^{(n)}\). The first \(r\) numbers \(\alpha^{(k)}\) are real. The remaining \(2s\) form complex conjugate pairs. Equations \Go{en-eq-398-4}{(4)}, in which \(N(\alpha)\) is the product of the \(n\) numbers \(\alpha^{(k)}\), have a uniquely determined solution consisting of \(t\) finite real numbers \(c_1\), \(c_2\), \(\cdots\), \(c_t\). With these \(c_1\), \(c_2\), \(\cdots\), \(c_t\), equations \Go{en-eq-398-4}{(4)} then hold also for \(k=t+1\), \(t+2\), \(\cdots\), \(n\), since relations \Go{en-eq-398-5}{(5)} are in force.

We have just assigned to each finite point \(x_1\), \(x_2\), \(\cdots\), \(x_n\) of our space that belongs to none of the \(\mathbf{R}_{n-1}^{(k)}\) a definite system of finite values \(c_1\), \(c_2\), \(\cdots\), \(c_t\). Let us now confine ourselves to those points that satisfy the inequalities \Go{en-eq-398-7}{(7)} and whose \(c_1\), \(c_2\), \(\cdots\), \(c_t\) lie in the intervals \Go{en-eq-398-6}{(6)}. They form a bounded region \(\mathbf{B}_w'\) of the space, for all these points satisfy the inequalities
\[|\beta_1^{(k)}x_1+\beta_2^{(k)}x_2+\cdots+\beta_n^{(k)}x_n|\leqq e^{tM}\sqrt[n]{w\cdot N(\mathfrak{b})},\quad k=1,2,\cdots,n.\tag{14}\]
We can then put our last statement about the number \(A_w\) briefly by saying \emph{that \(m\cdot A_w\) is the number of all lattice points in the region \(\mathbf{B}_w'\).} We turn the region \(\mathbf{B}_w'\) into a bounded closed region \(\mathbf{B}_w\) by adjoining those of its boundary points at which at least one of the numbers \(\alpha^{(k)}\) vanishes (points of the spaces \(\mathbf{R}_{n-1}\)). The only lattice point we add in doing so is the origin, \emph{so that \((1+m\cdot A_w)\) is the number of lattice points in the closed region \(\mathbf{B}_w\).}

We now make the change of coordinates
\[x_k=\overline{x}_k\cdot\sqrt[n]{w},\quad k=1,2,\cdots,n\tag{15}\]
taking the root real and positive, and interpret \(\overline{x}_1\), \(\overline{x}_2\), \(\cdots\), \(\overline{x}_n\) as coordinates in a second space \(\overline{\mathbf{R}}_n\) in one-to-one correspondence with the space \(\mathbf{R}_n\). To the lattice points in \(\mathbf{R}_n\) correspond the points of \(\overline{\mathbf{R}}_n\) whose coordinates are the systems of rational integers \(x_1\), \(x_2\), \(\cdots\), \(x_n\) divided by \(\sqrt[n]{w}\). Since we will later require \(\lim w=\infty\), let us call these points the ``points of the fine lattice'' of \(\overline{\mathbf{R}}_n\).

\NFolio{FR3}{146}Let the region \(\overline{\mathbf{B}}\) in the space \(\overline{\mathbf{R}}_n\) correspond to the region \(\mathbf{B}_w\). To describe it directly we put
\[\alpha^{(k)}=\overline{\alpha}^{(k)}\cdot\sqrt[n]{w}\]
and then also have the following definition of the \(\overline{\alpha}^{(k)}\):
\[\EqKey{en-eq-405-16}\overline{\alpha}^{(k)}=\beta_1^{(k)}\overline{x}_1+\beta_2^{(k)}\overline{x}_2+\cdots+\beta_n^{(k)}\overline{x}_n,\quad k=1,2,\cdots,n.\tag{16}\]
From \Go{en-eq-398-7}{(7)} we find
\[\EqKey{en-eq-405-17}0<|\overline{\alpha}^{(1)}\cdot\overline{\alpha}^{(2)}\cdots\overline{\alpha}^{(n)}|\leqq N(\mathfrak{b})\tag{17}\]
and likewise from \Go{en-eq-398-8}{(8)}
\[\EqKey{en-eq-405-18}\begin{gathered}\ln\left|\frac{\overline{\alpha}^{(k)}}{\sqrt[n]{N(\overline{\alpha})}}\right|=c_1\cdot\ln|\eta_1^{(k)}|+c_2\cdot\ln|\eta_2^{(k)}|+\cdots+c_t\cdot\ln|\eta_t^{(k)}|,\\ k=1,2,\cdots,n,\end{gathered}\tag{18}\]
while the \(c\) are confined to the intervals \Go{en-eq-398-6}{(6)}. To close the region we now add those boundary points at which at least one of the numbers \(\overline{\alpha}^{(k)}\) vanishes. For these points too we have, in accordance with condition \Go{en-eq-400-12}{(12)},
\[|\overline{\alpha}^{(k)}|\leqq e^{tM}\sqrt[n]{N(\mathfrak{b})},\quad k=1,2,\cdots,n.\tag{19}\]
The number of points of the fine lattice in \(\mathbf{B}\) is \((1+m\cdot A_w)\). Note that the number \(w\) no longer occurs in the definition of \(\mathbf{B}\).

In \(\overline{\mathbf{R}}_n\) we now pass \(n\) systems of ``parallel planes'' through the points of the fine lattice, parallel to the ``coordinate planes,'' thus making a regular division of \(\overline{\mathbf{R}}_n\) into ``cubes'' each of ``volume'' \(\frac{1}{w}\). Then the limit
\[\lim_{w=\infty}\left[(1+m\cdot A_w)\cdot\frac{1}{w}\right]=\lim_{w=\infty}\left(\frac{mA_w}{w}\right)\]
is the volume integral over \(\overline{\mathbf{B}}\) that defines the ``volume'' \(V\) of this region. To evaluate the volume integral we convert it into an \(n\)-fold integral
\[\EqKey{en-eq-406-20}V=\lim_{w=\infty}\left(\frac{mA_w}{w}\right)=\iint\limits_{(\overline{\mathbf{B}})}\cdots\int d\overline{x}_1\,d\overline{x}_2\cdots d\overline{x}_n\tag{20}\]
and can readily calculate the latter by repeatedly introducing new variables of integration adapted to the region of integration.

First we introduce the \(\overline{\alpha}^{(k)}\) as variables in place of the \(\overline{x}_k\), and to mark them as variable and take account of which are real we write
\[\EqKey{en-eq-407-21}\begin{gathered}\overline{\alpha}^{(1)}=z_1,\cdots,\overline{\alpha}^{(r)}=z_r,\overline{\alpha}^{(r+1)}=z_{r+1}+iz_{r+s+1},\cdots,\\ \overline{\alpha}^{(r+s)}=z_{r+s}+iz_{r+2s},\end{gathered}\tag{21}\]
where \(r+2s=n\). From \Go{en-eq-405-16}{(16)} we find the absolute value of the Jacobian of the \(\overline{\alpha}\) with respect to the \(\overline{x}\) to be
\[\left|\frac{\partial(\overline{\alpha}^{(1)},\overline{\alpha}^{(2)},\cdots,\overline{\alpha}^{(n)})}{\partial(\overline{x}_1,\overline{x}_2,\cdots,\overline{x}_n)}\right|=N(\mathfrak{b})\cdot|\sqrt{\mathbf{D}}|\]
\NFolio{FR3}{147}where we have used the usual symbolic notation for the Jacobian. From \Go{en-eq-407-21}{(21)} we find further
\[\left|\frac{\partial(z_1,z_2,\cdots,z_n)}{\partial(\overline{x}_1,\overline{x}_2,\cdots,\overline{x}_n)}\right|=2^{-s}N(\mathfrak{b})\cdot|\sqrt{\mathbf{D}}|.\]
This value is constant, and so from \Go{en-eq-406-20}{(20)} we find
\[V=\frac{2^{s}}{N(\mathfrak{b})\sqrt{|\mathbf{D}|}}\iint\cdots\int dz_1\cdot dz_2\cdots dz_n\tag{22}\]
where the limits of integration are given by \Go{en-eq-405-17}{(17)} together with \Go{en-eq-405-18}{(18)} and \Go{en-eq-398-6}{(6)}. Here we need not insist that the \(\overline{\alpha}^{(k)}\) all differ from \(0\). We include the boundary points of the region \(\mathbf{B}\) at which at least one \(\overline{\alpha}^{(k)}\) vanishes. They contribute nothing to the \(n\)-fold integral. We can, however, include these boundary points in the limits of integration later on as well, once we have suitably transformed the variables of integration for the purpose.

In place of the last \(2s\) variables \(z\), which come from the complex \(\overline{\alpha}^{(k)}\), it is convenient to use polar coordinates, writing
\[\overline{\alpha}^{(r+\varkappa)}=z_{r+\varkappa}+iz_{r+s+\varkappa}=\varrho_{\varkappa}\cdot e^{\vartheta_{\varkappa}i},\quad \varkappa=1,2,\cdots,s\]
Thus we have
\[z_{r+\varkappa}=\varrho_{\varkappa}\cos\vartheta_{\varkappa},\quad z_{r+s+\varkappa}=\varrho_{\varkappa}\sin\vartheta_{\varkappa},\quad \varrho_{\varkappa}\geqq 0,\quad 0\leqq\vartheta_{\varkappa}<2\pi.\]
We can easily transform the Jacobian of \(z_1\), \(z_2\cdots\), \(z_n\) with respect to the variables \(z_1\), \(\cdots\), \(z_r\), \(\varrho_1\), \(\cdots\), \(\varrho_s\), \(\vartheta_1\), \(\cdots\), \(\vartheta_s\) by the elementary rules for determinants and find
\[\frac{\partial(z_1,z_2,z_3,\cdots,z_n)}{\partial(z_1,\cdots,z_r,\varrho_1,\cdots,\varrho_s,\vartheta_1,\cdots,\vartheta_s)}=\varrho_1\cdot\varrho_2\cdots\varrho_s.\]
It is no longer constant and must therefore stay under the integral sign. For \(V\) we find
\[V=\frac{2^{s}}{N(\mathfrak{b})|\sqrt{\mathbf{D}}|}\iint\cdots\int\varrho_1\cdot\varrho_2\cdots\varrho_s\cdot dz_1\cdots dz_r\cdot d\varrho_1\cdots d\varrho_s\cdot d\vartheta_1\cdots d\vartheta_s.\]
The region of integration is characterized by
\[\EqKey{en-eq-408-23}0<|z_1\cdot z_2\cdots z_r\cdot\varrho_1^{2}\cdot\varrho_2^{2}\cdots\varrho_s^{2}|\leqq N(\mathfrak{b})\tag{23}\]
corresponding to condition \Go{en-eq-405-17}{(17)}, by
\[\EqKey{en-eq-408-24}\left\{\begin{aligned}\ln|z_k|&=\frac{1}{n}\ln|z_1\cdots z_r\cdot\varrho_1^{2}\cdots\varrho_s^{2}|+\sum_{\lambda=1}^{t}c_{\lambda}\cdot\ln|\eta_{\lambda}^{(k)}|,\quad k=1,2,\cdots,r,\\ \ln|\varrho_{\varkappa}|&=\frac{1}{n}\ln|z_1\cdots z_r\cdot\varrho_1^{2}\cdots\varrho_s^{2}|+\sum_{\lambda=1}^{t}c_{\lambda}\cdot\ln|\eta_{\lambda}^{(r+\varkappa)}|,\quad \varkappa=1,2,\cdots,s,\end{aligned}\right.\tag{24}\]
corresponding to equations \Go{en-eq-405-18}{(18)}, and by the conditions \Go{en-eq-398-6}{(6)}. These conditions are independent of the \(\vartheta\), so we can carry out the \(s\) integrations with respect to the \(\vartheta\) between the limits \(0\) and \(2\pi\) at once. We find
\[\EqKey{en-eq-408-25}V=\frac{2^{2s}\pi^{s}}{N(\mathfrak{b})|\sqrt{\mathbf{D}}|}\iint\cdots\int\varrho_1\cdot\varrho_2\cdots\varrho_s\cdot dz_1\cdots dz_r\cdot d\varrho_1\cdots d\varrho_s.\tag{25}\]

\NFolio{FR3}{148}To shorten the work, let us next introduce the new variables
\[y_1=z_1,\cdots,y_r=z_r,y_{r+1}=\varrho_1^{2},y_{r+2}=\varrho_2^{2},\cdots,y_{r+s}=y_{t+1}=\varrho_s^{2}\]
so that we simply have
\[2\varrho_1d\varrho_1=dy_{r+1},\cdots,2\varrho_sd\varrho_s=dy_{t+1}\]
We have the inconvenience that the integration extends over positive and negative values for \(y_1\), \(\cdots\), \(y_r\), but only over positive values for \(y_{r+1}\), \(\cdots\), \(y_{t+1}\). In view of the form of the differential in \Go{en-eq-408-25}{(25)} and the fact that only the absolute values of \(z_1\), \(\cdots\), \(z_r\) occur in the conditions \Go{en-eq-408-23}{(23)} and \Go{en-eq-408-24}{(24)} for the region of integration, we can remove this inconvenience by admitting only positive values for \(y_1\), \(\cdots\), \(y_r\) as well and multiplying the integral by \(2^{r}\) in return. We find
\[\EqKey{en-eq-409-26}V=\frac{2^{r+s}\pi^{s}}{N(\mathfrak{b})|\sqrt{\mathbf{D}}|}\iint\cdots\int dy_1\,dy_2\cdots dy_{t+1}.\tag{26}\]
The conditions for the region of integration are the inequalities
\[\EqKey{en-eq-409-27}0<y_1\cdot y_2\cdots y_{t+1}\leqq N(\mathfrak{b}),\quad y_1>0,y_2>0,\cdots,y_{t+1}>0\tag{27}\]
the equations
\[\ln y_k=\frac{h_k}{n}\ln(y_1\cdot y_2\cdots y_{t+1})+\sum_{\lambda=1}^{t}c_{\lambda}h_k\ln|\eta_{\lambda}^{(k)}|,\quad k=1,2,\cdots,t+1\tag{28}\]
and the inequalities \Go{en-eq-398-6}{(6)}, where \(h_1\), \(\cdots\), \(h_t\) have the meaning of \Go{en-eq-394-14}{(14)}, \Go{en-f-FR3-141}{p. 141}, and in addition \(h_{t+1}=2\) (as on \Go{en-f-FR3-143}{p. 143}).

We come to the end by introducing at last, as \((t+1)\) new variables of integration, the product
\[\EqKey{en-eq-410-29}\xi=y_1\cdot y_2\cdots y_{t+1}\tag{29}\]
and the \(t\) quantities \(c_1\), \(c_2\), \(\cdots\), \(c_t\). We have
\[\ln y_k=\frac{h_k}{n}\ln\xi+\sum_{\lambda=1}^{t}c_{\lambda}(h_k\ln|\eta_{\lambda}^{(k)}|),\quad k=1,2,\cdots,t+1\tag{30}\]
and, using a few elementary theorems on determinants and the second equation \Go{en-eq-398-5}{(5)}, \Go{en-f-FR3-143}{p. 143}, we find
\[\frac{\partial(y_1,y_2,\cdots,y_{t+1})}{\partial(\xi,c_1,\cdots,c_t)}=\frac{y_1\cdot y_2\cdots y_{t+1}}{\xi}\cdot\begin{vmatrix}h_1\ln|\eta_1^{(1)}|, & \cdots, & h_1\ln|\eta_t^{(1)}| \\ h_2\ln|\eta_1^{(2)}|, & \cdots, & h_2\ln|\eta_t^{(2)}| \\ \hdotsfor{3} \\ h_t\ln|\eta_1^{(t)}|, & \cdots, & h_t\ln|\eta_t^{(t)}|\end{vmatrix}\]
so that by \Go{en-eq-410-29}{(29)} the absolute value of this Jacobian equals the regulator \(R\) of the field. Thus from \Go{en-eq-409-26}{(26)}, \Go{en-eq-409-27}{(27)}, and \Go{en-eq-398-6}{(6)} we find
\[\begin{gathered}V=\frac{2^{r+s}\pi^{s}R}{N(\mathfrak{b})|\sqrt{\mathbf{D}}|}\int\limits_{0}^{N(\mathfrak{b})}d\xi\iint\cdots\int\limits_{0\leqq c_k<1}dc_1\cdot dc_2\cdots dc_t\\ V=\frac{2^{r+s}\cdot\pi^{s}\cdot R}{|\sqrt{\mathbf{D}}|}.\end{gathered}\]
\NFolio{FR3}{149}This gives us the ``\Sp{Dirichlet--Dedekind} limit formula'': \emph{If \(A_w\) is the number of integral ideals \(\mathfrak{a}\) in a single one of the \(h\) ideal classes of \(\mathfrak{K}\) whose norms satisfy \(N(\mathfrak{a})\leqq w\), then, whichever ideal class we take, we have the equation}
\[\EqKey{en-eq-410-31}\lim_{w=\infty}\left(\frac{A_w}{w}\right)=\frac{2^{r+s}\cdot\pi^{s}\cdot R}{m\cdot|\sqrt{\mathbf{D}}|}.\tag{31}\]
From this important formula it follows in particular that the quotient of the numbers \(A_w\) for any two distinct classes among the \(h\) ideal classes \(\mathbf{K}\) has the limit \(1\) for \(\lim w=\infty\).

\Head{\SecKey{1.4-s7}\HeadMark{1.4-h411}{§ 7. The Class Number Problem and Dedekind’s ζ-Function}§ 7. The Class Number Problem and Dedekind's \(\zeta\)-Function.}
Let us denote the limit just found in \Go{en-eq-410-31}{(31)} simply by \(g\),
\[\EqKey{en-eq-412-1}g=\frac{2^{r+s}\cdot\pi^{s}\cdot R}{m\cdot|\sqrt{\mathbf{D}}|}\tag{1}\]
and now distinguish the numbers \(A_w\) occurring in the \(h\) ideal classes \(\mathbf{K}_0\), \(\mathbf{K}_1\), \(\cdots\), \(\mathbf{K}_{h-1}\) by the notations \(A_w^{(0)}\), \(A_w^{(1)}\), \(\cdots\), \(A_w^{(h-1)}\). If we then write
\[A_w^{(0)}+A_w^{(1)}+\cdots+A_w^{(h-1)}=A(w)\]
\(A(w)\) is the number of all integral ideals \(\mathfrak{a}\) of the field \(\mathfrak{K}\) whose norms satisfy \(N(\mathfrak{a})\leqq w\). But the main result of \Go{en-1.4-s6}{§ 6} immediately gives us \emph{the limit formula for the number \(h\) of ideal classes of the field \(\mathfrak{K}\):}
\[\EqKey{en-eq-412-2}\lim_{w=\infty}\left(\frac{A(w)}{w}\right)=g\cdot h.\tag{2}\]

Our argument now takes a new and fundamental turn. We can express the limit on the left in yet another way, closely connected with the developments of the preceding chapters. From this we will then be able to work out an approach to finding the number \(h\) of ideal classes of the field \(\mathfrak{K}\).

Denote by \(F(m)\) the number of integral ideals \(\mathfrak{a}\) of \(\mathfrak{K}\) whose norm is \(N(\mathfrak{a})=m\), where \(m\) is any positive rational integer\Fn{It hardly needs pointing out that the number \(m\) in formula \Go{en-eq-412-1}{(1)} has its own special meaning, familiar from \Go{en-f-FR3-132}{p. 132}.}. Then if \(w\) too is such a number we have
\[A(w)=\sum_{m=1}^{w}F(m).\tag{3}\]
But for the number \(F(m)\) we have the rule: \emph{If \(m=m_1\cdot m_2\) and \(m_1\) and \(m_2\) are coprime positive integers, then}
\[\EqKey{en-eq-414-4}F(m)=F(m_1\cdot m_2)=F(m_1)\cdot F(m_2).\tag{4}\]
For we can always write an ideal \(\mathfrak{a}\) of norm \(m\), in one and only one way, as a product of two ideals \(\mathfrak{a}_1\) and \(\mathfrak{a}_2\) of coprime norms \(m_1\) and \(m_2\) \NFolio{FR3}{150}respectively. A prime ideal power dividing \(\mathfrak{a}\) divides \(m\), hence divides either \(m_1\) alone or \(m_2\) alone. If we form the greatest common divisors
\[\mathfrak{a}_1=[\mathfrak{a},m_1],\quad \mathfrak{a}_2=[\mathfrak{a},m_2]\]
then \(\mathfrak{a}_1\) is the product of those prime ideal powers of \(\mathfrak{a}\) that divide \(m_1\), and \(\mathfrak{a}_2\) the product of the others, which then divide \(m_2\). We have \(\mathfrak{a}=\mathfrak{a}_1\cdot\mathfrak{a}_2\), and necessarily \(N(\mathfrak{a}_1)=m_1\) and \(N(\mathfrak{a}_2)=m_2\), since
\[N(\mathfrak{a}_1)\cdot N(\mathfrak{a}_2)=N(\mathfrak{a})=m=m_1\cdot m_2\]
and \(N(\mathfrak{a}_1)\), as a divisor of \(N(m_1)\), is coprime to \(m_2\), and \(N(\mathfrak{a}_2)\) is coprime to \(m_1\). In any new decomposition \(\mathfrak{a}=\mathfrak{a}_1'\cdot\mathfrak{a}_2'\)\Fn{The case \(\mathfrak{a}_1'=\mathfrak{a}_2\), \(\mathfrak{a}_2'=\mathfrak{a}_1\) does not count as new.} we cannot have both \(N(\mathfrak{a}_1')=m_1\) and \(N(\mathfrak{a}_2')=m_2\), since \(\mathfrak{a}_1'\) will have at least one prime ideal factor dividing \(m_1\) \emph{and} one dividing \(m_2\). On the other hand, it is clear that any two ideals \(\mathfrak{a}_1\) and \(\mathfrak{a}_2\) of norms \(m_1\) and \(m_2\) respectively give a product \(\mathfrak{a}\) of norm \(m\). This establishes equation \Go{en-eq-414-4}{(4)}.

If the decomposition of \(m\) into rational prime factors is
\[m=p_1^{\nu_1}\cdot p_2^{\nu_2}\cdots\]
then by \Go{en-eq-414-4}{(4)} the number \(F(m)\) of ideals is given by
\[F(m)=F(p_1^{\nu_1})\cdot F(p_2^{\nu_2})\cdots\tag{5}\]
We must now develop new means of calculating \(F(p^{\nu})\).

Let \(s\) be a real quantity, which we require to be \(\geqq 1\), and put
\[S_k=1+\frac{1}{2^{s}}+\frac{1}{3^{s}}+\cdots+\frac{1}{k^{s}}\]
taking the denominators real and positive. Since we have
\[\int\limits_{n}^{n+1}\frac{dx}{x^{s}}<\frac{1}{n^{s}}<\int\limits_{n-1}^{n}\frac{dx}{x^{s}}\tag{6}\]
it follows that
\[\int\limits_{1}^{k+1}\frac{dx}{x^{s}}<S_k<1+\int\limits_{1}^{k}\frac{dx}{x^{s}}.\]
Suppose first that \(s>1\). Then
\[\int\frac{dx}{x^{s}}=\frac{-1}{(s-1)x^{s-1}},\quad \int\limits_{1}^{\infty}\frac{dx}{x^{s}}=\frac{1}{s-1}\]
and we find
\[\EqKey{en-eq-416-7}\begin{gathered}\frac{1}{s-1}<\lim_{k=\infty}S_k<1+\frac{1}{s-1},\\ 1<(s-1)\cdot\lim_{k=\infty}S_k<s.\end{gathered}\tag{7}\]
\NFolio{FR3}{151}Thus the infinite series
\[\zeta(s)=1+\frac{1}{2^{s}}+\frac{1}{3^{s}}+\frac{1}{4^{s}}+\cdots\tag{8}\]
converges for \(s>1\), and since its terms are continuous, positive, and decreasing as \(s\) increases, the sum \(\zeta(s)\) of the series is a continuous function of \(s\) in every interval whose lower bound is \(>1\). As \(s\) decreases to the limit \(1\) we have \(\lim\zeta(s)=\infty\), and by \Go{en-eq-416-7}{(7)} in such a way that
\[\EqKey{en-eq-416-9}\lim_{s=1}\left((s-1)\zeta(s)\right)=1\tag{9}\]
The function \(\zeta(s)\) we have found is the ``\Sp{Riemann} \(\zeta\)-function''\Fn{Cf. \Sp{Riemann's} paper ``Über die Anzahl der Primzahlen unter einer gegebenen Größe''\Qm{22}. Berl. Monatsber. for Nov. 1859 or Riemann's Werke (first edition), p. 136.}\Qt{22}{``On the number of primes less than a given magnitude''}, which, as is well known, plays a fundamental role in the analytic theory of numbers.

Now more generally let us set up the series
\[\EqKey{en-eq-417-10}a_1+\frac{a_2}{2^{s}}+\frac{a_3}{3^{s}}+\frac{a_4}{4^{s}}+\cdots\tag{10}\]
known as a ``\Sp{Dirichlet} series.'' In the cases we will have occasion to consider below, its coefficients \(a_1\), \(a_2\), \(\cdots\) will be rational integers. We put
\[S(k)=a_1+a_2+\cdots+a_k\]
and assume that there is a positive real number \(\sigma\) such that for every \(k\)
\[\EqKey{en-eq-417-11}\left|\frac{S(k)}{k^{\sigma}}\right|<C,\quad k=1,2,3,\cdots\tag{11}\]
where \(C\) denotes a finite positive constant independent of \(k\). We can then show that the \Sp{Dirichlet} series \Go{en-eq-417-10}{(10)} converges for \(s>\sigma\).

First we find
\[\begin{gathered}\sum_{n=l}^{l+k}\frac{a_n}{n^{s}}=\sum_{n=l}^{l+k}\frac{S(n)-S(n-1)}{n^{s}}\\ =\frac{S(l+k)}{(l+k)^{s}}-\frac{S(l-1)}{l^{s}}+\sum_{n=l}^{l+k-1}S(n)\left(\frac{1}{n^{s}}-\frac{1}{(n+1)^{s}}\right).\end{gathered}\]
From this, using \Go{en-eq-417-11}{(11)}, we have
\[\left|\sum_{n=l}^{l+k}\frac{a_n}{n^{s}}\right|<\frac{C}{(l+k)^{s-\sigma}}+\frac{C}{l^{s-\sigma}}\left(\frac{l-1}{l}\right)^{\sigma}+\sum_{n=l}^{l+k-1}|S(n)|\left(\frac{1}{n^{s}}-\frac{1}{(n+1)^{s}}\right)\]
\NFolio{FR3}{152}or, since \(s>\sigma>0\), using \Go{en-eq-417-11}{(11)} again and the equation
\[\EqKey{en-eq-418-12}\frac{1}{n^{s}}-\frac{1}{(n+1)^{s}}=s\int\limits_{n}^{n+1}\frac{dx}{x^{s+1}}\tag{12}\]
we have
\[\left|\sum_{n=l}^{l+k}\frac{a_n}{n^{s}}\right|<\frac{2C}{l^{s-\sigma}}+Cs\sum_{n=l}^{l+k-1}\int\limits_{n}^{n+1}\left(\frac{n}{x}\right)^{\sigma}\frac{dx}{x^{s-\sigma+1}}.\]
In the interval of each integral we have \(0<\frac{n}{x}<1\). Since \(\sigma>0\), we increase the integral by replacing \(\frac{n}{x}\) by \(1\):
\[\left|\sum_{n=l}^{l+k}\frac{a_n}{n^{s}}\right|<\frac{2C}{l^{s-\sigma}}+Cs\int\limits_{l}^{l+k}\frac{dx}{x^{s-\sigma+1}}<\frac{C}{l^{s-\sigma}}\left(2+\frac{s}{s-\sigma}\right).\]
The expression on the right is independent of \(k\) and contains in its denominator a power of \(l\) with positive exponent. If the real variable \(s\) is restricted to an interval whose lower bound is \(>\sigma\), it follows that the series \Go{en-eq-417-10}{(10)} converges uniformly, \emph{so that in this interval it represents a finite continuous function of \(s\).}

Suppose now that there is a finite limit
\[\EqKey{en-eq-419-13}\lim_{n=\infty}\frac{S(n)}{n}=a\tag{13}\]
Then by the theorem just proved the \Sp{Dirichlet} series
\[\EqKey{en-eq-419-14}\varphi(s)=a_1+\frac{a_2}{2^{s}}+\frac{a_3}{3^{s}}+\frac{a_4}{4^{s}}+\cdots\tag{14}\]
gives a finite continuous function \(\varphi(s)\) in every finite interval whose lower bound is \(>1\). We are to find out whether we can generalize the limit formula \Go{en-eq-416-9}{(9)} to this function.

Following \Go{en-eq-419-13}{(13)}, write
\[S(n)=a\cdot n+n\cdot b_n,\quad \lim_{n=\infty}b_n=0\]
so that, as indicated, the quantities \(b_n\) approach the limit \(0\) for \(\lim n=\infty\). Bringing in the \(\zeta\)-function, we have for \(s>1\)
\[\begin{gathered}\varphi(s)-a\zeta(s)=\sum_{n=1}^{\infty}\frac{S(n)-S(n-1)-a}{n^{s}}=\sum_{n=1}^{\infty}\frac{nb_n-(n-1)b_{n-1}}{n^{s}},\\ \varphi(s)-a\zeta(s)=\sum_{n=1}^{\infty}nb_n\left(\frac{1}{n^{s}}-\frac{1}{(n+1)^{s}}\right),\end{gathered}\]
and hence by \Go{en-eq-418-12}{(12)}
\[\varphi(s)-a\zeta(s)=s\sum_{n=1}^{\infty}nb_n\int\limits_{n}^{n+1}\frac{dx}{x^{s+1}}=s\sum_{n=1}^{\infty}b_n\int\limits_{n}^{n+1}\frac{n}{x}\frac{dx}{x^{s}}.\]
\NFolio{FR3}{153}Since \(x>n\) in the interior of each interval of integration, we have
\[\EqKey{en-eq-420-15}|\varphi(s)-a\zeta(s)|<s\sum_{n=1}^{\infty}|b_n|\int\limits_{n}^{n+1}\frac{dx}{x^{s}}.\tag{15}\]

Now since \(\lim b_n=0\) we can specify a finite number \(B\) greater than every number \(b_n\). Choose \(\delta\) real, positive, and as small as we please. Again since \(\lim b_n=0\), we can specify an index \(n=N\) from which on the absolute values satisfy \(|b_n|<\delta\). Then \Go{en-eq-420-15}{(15)} gives
\[\begin{gathered}|(s-1)\varphi(s)-a(s-1)\zeta(s)|<s(s-1)B\sum_{n=1}^{N-1}\int\limits_{n}^{n+1}\frac{dx}{x}\\ +\delta s(s-1)\sum_{n=N}^{\infty}\int\limits_{n}^{n+1}\frac{dx}{x^{s}},\\ |(s-1)\varphi(s)-a(s-1)\zeta(s)|<s(s-1)B\ln N+\delta s(s-1)\int\limits_{N}^{\infty}\frac{dx}{x^{s}}.\end{gathered}\]
As \(s\) decreases to \(1\) we have
\[\lim_{s=1}\left((s-1)\int\limits_{N}^{\infty}\frac{dx}{x^{s}}\right)=1\]
so that in the same passage to the limit the last inequality gives
\[\lim_{s=1}|(s-1)\varphi(s)-a(s-1)\zeta(s)|\leqq\delta\]
But we were free to choose \(\delta\) as small as we pleased, so that
\[\lim_{s=1}|(s-1)\varphi(s)-a(s-1)\zeta(s)|=0\]
and, using formula \Go{en-eq-416-9}{(9)}, we obtain the theorem: \emph{If the limit formula \Go{en-eq-419-13}{(13)} holds with a definite finite number \(a\), then the sum of the \Sp{Dirichlet} series \Go{en-eq-419-14}{(14)} is a function continuous for \(s>1\), and as its argument decreases to \(1\) it gives the limit formula}
\[\EqKey{en-eq-421-16}\lim_{s=1}\left((s-1)\varphi(s)\right)=a.\tag{16}\]

We now put \(a_m=F(m)\), where as above \(F(m)\) denotes the number of integral ideals \(\mathfrak{a}\) with norm \(N(\mathfrak{a})=m\) in the field \(\mathfrak{K}\). Then \(S(m)=A(m)\) is the number of integral ideals \(\mathfrak{a}\) in \(\mathfrak{K}\) with norms satisfying \(N(\mathfrak{a})\leqq m\), and from \Go{en-eq-412-2}{(2)} we have
\[\lim_{m=\infty}\left(\frac{S(m)}{m}\right)=\lim_{m=\infty}\left(\frac{A(m)}{m}\right)=g\cdot h.\]
Accordingly the \Sp{Dirichlet} series
\[\zeta(s,\mathfrak{K})=\sum_{m=1}^{\infty}\frac{F(m)}{m^{s}}\tag{17}\]
\NFolio{FR3}{154}converges for \(s>1\) and there represents a single-valued continuous function called the ``\Sp{Dedekind} \(\zeta\)-function.'' For the rational field it reduces to the \Sp{Riemann} \(\zeta\)-function. For quadratic fields \Sp{Dirichlet} introduced it, and for arbitrary algebraic fields \Sp{Dedekind}\Fn{Cf. the second note on \Go{en-f-FR3-142}{p. 142}.}. Clearly we can also represent this function by
\[\EqKey{en-eq-422-18}\zeta(s,\mathfrak{K})=\sum_{\mathfrak{a}}\frac{1}{N(\mathfrak{a})^{s}}\tag{18}\]
where the sum extends over all integral ideals \(\mathfrak{a}\) of \(\mathfrak{K}\). Of fundamental importance now is the following consequence of \Go{en-eq-421-16}{(16)}: \emph{If we let the real variable \(s\) decrease to \(1\), the \Sp{Dedekind} \(\zeta\)-function gives the limit formula}
\[\EqKey{en-eq-422-19}\lim_{s=1}\left((s-1)\zeta(s,\mathfrak{K})\right)=g\cdot h\tag{19}\]
\emph{where \(h\) is the number of ideal classes of the field \(\mathfrak{K}\) and \(g\) has the meaning that} \Go{en-eq-412-1}{(1)} \emph{assigns to it.}

The equation gives us a way to approach the problem of finding the class number \(h\) if we can get at the \(\zeta\)-function by some other route. For this purpose we represent \(\zeta(s,\mathfrak{K})\) by an infinite product. We note first that the product
\[\EqKey{en-eq-423-20}\prod_{\mathfrak{p}}\frac{1}{1-N(\mathfrak{p})^{-s}}\tag{20}\]
which is to extend over all prime ideals of the field \(\mathfrak{K}\), converges unconditionally for \(s>1\). By the principles governing the convergence of products, this follows from the convergence of the series of positive terms
\[\sum_{\mathfrak{p}}\frac{1}{N(\mathfrak{p})^{s}}\]
which is after all part of the convergent series \Go{en-eq-422-18}{(18)}, likewise consisting entirely of positive terms. Since \(\left(N(\mathfrak{p})\right)^{\nu}=N(\mathfrak{p}^{\nu})\), we can now expand each factor of \Go{en-eq-423-20}{(20)} in the convergent series of positive terms
\[\frac{1}{1-N(\mathfrak{p})^{-s}}=1+\frac{1}{N(\mathfrak{p})^{s}}+\frac{1}{N(\mathfrak{p}^{2})^{s}}+\frac{1}{N(\mathfrak{p}^{3})^{s}}+\cdots\]
If we multiply out the factors of the convergent product
\[\EqKey{en-eq-423-21}\prod_{\mathfrak{p}}\left(1+\frac{1}{N(\mathfrak{p})^{s}}+\frac{1}{N(\mathfrak{p}^{2})^{s}}+\frac{1}{N(\mathfrak{p}^{3})^{s}}+\cdots\right)\tag{21}\]
that arises from \Go{en-eq-423-20}{(20)}, we get a sum made up entirely of terms of the form
\[\EqKey{en-eq-423-22}\frac{1}{N(\mathfrak{p}_1^{e_1}\cdot\mathfrak{p}_2^{e_2}\cdots\mathfrak{p}_{\lambda}^{e_{\lambda}})^{s}}\tag{22}\]
\NFolio{FR3}{155}Here all ``numbers'' \(\lambda\) occur, and for each number \(\lambda\) all systems of nonnegative rational integer exponents \(e\). Moreover, each term \Go{en-eq-423-22}{(22)} occurs just once. By the fundamental theorem of ideal theory these products \(\mathfrak{p}_1^{e_1}\cdot\mathfrak{p}_2^{e_2}\cdots\mathfrak{p}_{\lambda}^{e_{\lambda}}\) give precisely all ideals \(\mathfrak{a}\) of \(\mathfrak{K}\), each just once. Thus we recover exactly all the terms of the series \Go{en-eq-422-18}{(18)}. Since this series converges absolutely and hence unconditionally, \emph{we have found in \Go{en-eq-423-21}{(21)}, and therefore also in the product \Go{en-eq-423-20}{(20)}, a representation of the \Sp{Dedekind} \(\zeta\)-function}
\[\EqKey{en-eq-423-23}\zeta(s,\mathfrak{K})=\prod_{\mathfrak{p}}\frac{1}{1-N(\mathfrak{p})^{-s}}\tag{23}\]
\emph{and can thus also cast the limit formula \Go{en-eq-422-19}{(19)} in the form}
\[\lim_{s=1}\left((s-1)\prod_{\mathfrak{p}}\frac{1}{1-N(\mathfrak{p})^{-s}}\right)=g\cdot h.\tag{24}\]

\Head{\SecKey{1.4-s8}\HeadMark{1.4-h424}{§ 8. Consequences for Prime Ideals of the First Degree in K}§ 8. Consequences for Prime Ideals of the First Degree in \(\mathfrak{K}\).}
The limit formulas developed in \Go{en-1.4-s7}{§ 7} form the basis for important developments in ``analytic theory of numbers,'' some of which we will present later\Fn{An extensive treatment of these developments would be out of place in a textbook of ``algebra.'' We therefore refer the reader to the more recent literature on the analytic theory of numbers, e.g., to the following textbooks: P. \Sp{Bachmann}, ``Die analytische Zahlentheorie''\Qm{23} (Leipzig 1894), E. \Sp{Landau}, ``Einführung in die elementare und analytische Theorie der algebraischen Zahlen und der Ideale''\Qm{24} (Leipzig 1918), and E. \Sp{Hecke}, ``Vorlesungen über die Theorie der algebraischen Zahlen'' (Leipzig 1923).}\Qt{23}{``Analytic number theory''}\Qt{24}{``Introduction to the Elementary and Analytic Theory of Algebraic Numbers and Ideals''}. To give a first application of our results, let us from now on again use \(n\) for the degree of the field. Let the rational prime \(p\) or, more precisely, its principal ideal \([p]\) have the decomposition into prime ideals
\[p=\mathfrak{p}_1^{e_1}\cdot\mathfrak{p}_2^{e_2}\cdots\mathfrak{p}_{\lambda}^{e_{\lambda}}\tag{1}\]
where we have the equation
\[e_1g_1+e_2g_2+\cdots+e_{\lambda}g_{\lambda}=n\tag{2}\]
and \(g_1\), \(g_2\), \(\cdots\), \(g_{\lambda}\) denote the degrees of the \(\lambda\) prime ideals. Then
\[N(\mathfrak{p}_1)=p^{g_1},N(\mathfrak{p}_2)=p^{g_2},\cdots,N(\mathfrak{p}_{\lambda})=p^{g_{\lambda}}\]
so that the \(\lambda\) prime ideals of \(\mathfrak{K}\) dividing \(p\) contribute to the product \Go{en-eq-423-20}{(20)}, \Go{en-f-FR3-154}{p. 154}, the factor
\[\frac{1}{(1-p^{-sg_1})(1-p^{-sg_2})\cdots(1-p^{-sg_{\lambda}})}\]
Accordingly that product, and with it the \(\zeta\)-function, admits the representation
\[\EqKey{en-eq-425-3}\zeta(s,\mathfrak{K})=\prod_{p}\frac{1}{(1-p^{-sg_1})(1-p^{-sg_2})\cdots(1-p^{-sg_{\lambda}})}\tag{3}\]
where the new product extends over all rational primes \(p\).

\NFolio{FR3}{156}From this we can draw the important conclusion \emph{that in the field \(\mathfrak{K}\) there are infinitely many prime ideals of the first degree.} For if there were only finitely many, let us omit in forming the product \Go{en-eq-425-3}{(3)} the finitely many primes \(p\) each divisible by at least one prime ideal of the first degree. Since there are only finitely many omitted factors, they give a finite product even for \(s=1\). The infinite product left over from \Go{en-eq-425-3}{(3)}, which we call \(\Pi'\), must therefore, like \(\zeta(s,\mathfrak{K})\) itself, tend to infinity as \(s\) decreases to \(1\).

It is easy, however, to see that this cannot be so, and our assertion would then follow. For note that in all the factors of \(\Pi'\) the degree satisfies \(g_k\geqq 2\), so that for \(s\geqq 1\) we have
\[\frac{1}{1-p^{-sg_k}}\leqq\frac{1}{1-p^{-2s}}\]
Since the factors are all \(>1\) and for each \(p\) we have \(\lambda<n\), we conclude that
\[\frac{1}{(1-p^{-sg_1})(1-p^{-sg_2})\cdots(1-p^{-sg_{\lambda}})}<\left(\frac{1}{1-p^{-2s}}\right)^{n}.\]
Thus for the shortened product we have
\[\prod\nolimits'<\prod_{p}\left(\frac{1}{1-p^{-2s}}\right)^{n}\]
where on the right we also include the \(p\) just excluded (for all of them contribute factors \(>1\)). The product on the right converges absolutely for \(s>\frac{1}{2}\) (hence also for \(s=1\)) and gives the \(n\)th power of the \(\zeta\)-function of the rational field, that is, of the \Sp{Riemann} \(\zeta\)-function with argument \(2s\). Since \(\zeta(2)\) is finite, \(\lim\limits_{s=1}\Pi'\) is not infinite. This proves the theorem.

\selectlanguage{english}\frenchspacing
\UnitStart{1.5}{PART ONE, CHAPTER 5}{1.5. Relative Considerations and Galois Number Fields}
\Source{Braunschweig: Vieweg, 1928, pp.~156--189}
\PaperTitle{Chapter Five.\NL Relative Considerations and Galois Number Fields.}
\Head{\SecKey{1.5-s1}\HeadMark{1.5-h428}{§ 1. Ideals and Forms}§ 1. Ideals and Forms.}
Suppose we are given a field \(\mathfrak{k}\) of degree \(m\) and in it an integral ideal
\[\EqKey{en-eq-429-1}\mathfrak{a}=[\alpha_1,\alpha_2,\cdots,\alpha_r]_{\mathfrak{k}}\tag{1}\]
as the greatest common divisor of the integers \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_r\) of \(\mathfrak{k}\), where on the right we have added as a subscript the field \(\mathfrak{k}\) to which \(\mathfrak{a}\) belongs. Suppose further that \(\mathfrak{k}\) is a ``proper divisor'' (cf. \Go{en-f-FR3-2}{p. 2}) of the algebraic field \(\mathfrak{K}\), a relation we express by \(\mathfrak{k}<\mathfrak{K}\) or \(\mathfrak{K}>\mathfrak{k}\). More precisely, let \(\mathfrak{K}\) have degree \(n\) with respect to \(\mathfrak{k}\), or relative to \(\mathfrak{k}\). We then have the situation discussed in \NFolio{FR3}{157}\GoV{I}{en-f-FR1-357}{I, 357} ff., and in the absolute sense, that is, relative to the rational field, \(\mathfrak{K}\) is an algebraic field of degree \(m\cdot n\).

Since the integers \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_r\) are also contained in \(\mathfrak{K}\), we can form in the field \(\mathfrak{K}\) the ideal
\[\EqKey{en-eq-430-2}\mathfrak{A}=[\alpha_1,\alpha_2,\cdots,\alpha_r]_{\mathfrak{K}}\tag{2}\]
What distinguishes such an ideal of \(\mathfrak{K}\) from other ideals of this field is that it is the greatest common divisor in \(\mathfrak{K}\) of integers \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_r\) already contained in the divisor \(\mathfrak{k}\) of \(\mathfrak{K}\). We can also define the ideal as the greatest common divisor in \(\mathfrak{K}\) of all the numbers of \(\mathfrak{a}\), since they are all contained in \(\mathfrak{K}\). It is easy to see from this that \(\mathfrak{A}\) is uniquely associated with the ideal \(\mathfrak{a}\) of \(\mathfrak{k}\), hence independently of the particular representation \Go{en-eq-429-1}{(1)} by the numbers \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_r\)\Fn{If \(\mathfrak{a}=[\alpha_1',\penalty300 \alpha_2',\penalty300 \cdots,\penalty300 \alpha_{r'}']\) is a second representation of \(\mathfrak{a}\), each of the two ideals \(\mathfrak{A}\) and \(\mathfrak{A}'=[\alpha_1',\penalty300 \alpha_2',\penalty300 \cdots,\penalty300 \alpha_{r'}']_{\mathfrak{K}}\) divides the other, so that \(\mathfrak{A}=\mathfrak{A}'\).}. We may accordingly denote the ideal \(\mathfrak{A}\) for short by the symbol
\[\mathfrak{A}=[\mathfrak{a}]_{\mathfrak{K}}\tag{3}\]
We say that the ideal \(\mathfrak{A}\) of \(\mathfrak{K}\) ``stems from \(\mathfrak{k}\)'' and that \(\mathfrak{a}\) is the ``stem'' of \(\mathfrak{A}\) in \(\mathfrak{k}\). Following \Sp{Hilbert}\Fn{``Die Theorie der algebraischen Zahlkörper''\Qm{25}, § 14. Jahresbericht der Deutschen Mathem. Vereinig., vol. 4.}\Qt{25}{``The theory of algebraic number fields''} and \Sp{Hecke}\Fn{``Vorlesungen über die Theorie der algebraischen Zahlen''\Qm{26}, § 38 (Leipzig 1923).}\Qt{26}{``Lectures on the theory of algebraic numbers''}, one simply calls \(\mathfrak{a}\) and \(\mathfrak{A}\) equal to one another. We may do this since we have yet to define equality of ideals of different fields\Fn{H. \Sp{Grell} calls \(\mathfrak{A}\) the ``extended ideal'' of \(\mathfrak{a}\) and conversely \(\mathfrak{a}\) the ``contracted ideal'' of \(\mathfrak{A}\). Cf. Math. Ann., vol. 97, p. 505.}.

If we add further fields \(\mathfrak{K}'\), \(\mathfrak{K}''\), \(\cdots\), with \(\mathfrak{k}<\mathfrak{K}<\mathfrak{K}'<\mathfrak{K}''<\cdots\), we can link the further ideals \(\mathfrak{A}'\), \(\mathfrak{A}''\), \(\cdots\) to \(\mathfrak{a}\) and \(\mathfrak{A}\) by putting
\[\mathfrak{A}'=[\alpha_1,\alpha_2,\cdots,\alpha_r]_{\mathfrak{K}'}=[\mathfrak{a}]_{\mathfrak{K}'},\cdots\]
To get a common expression for all these ideals, we take variable or ``indeterminate'' quantities \(u_1\), \(u_2\), \(\cdots\), \(u_r\) and, following the representation \Go{en-eq-429-1}{(1)}, set up the ``form''
\[F=\alpha_1u_1+\alpha_2u_2+\cdots+\alpha_ru_r.\tag{4}\]
Then if we restrict the indeterminates \(u_1\), \(u_2\), \(\cdots\), \(u_r\) to the integers of one of the fields \(\mathfrak{k}\), \(\mathfrak{K}\), \(\mathfrak{K}'\), \(\cdots\), the full range of values of the form \(F\) is given by the numbers of the ideal \(\mathfrak{a}\), \(\mathfrak{A}\), \(\mathfrak{A}'\), \(\cdots\) respectively. Following \Sp{Hilbert} (cf. the place cited, § 6), we call the ideal in question the ``content'' of the form in the corresponding field.

Quite generally, following \Sp{Kronecker}, we call a polynomial \(F\) in any number of variables or ``indeterminates'' \(u\), \(v\), \(w\), \(\cdots\) whose coefficients are integers of an algebraic field \(\mathfrak{K}\) \NFolio{FR3}{158}a ``form'' of the field \(\mathfrak{K}\)\Fn{\Sp{Kronecker} makes extensive use of these forms in building up his theory of numbers. Cf. his paper ``Grundzüge einer arithmetischen Theorie der algebraischen Größen''\Qm{27}, Journ. f. Mathem., vol. 92 (1882). For the definition of the related concept of a ``functional'' introduced by \Sp{Dedekind} and \Sp{Weber}, cf. H. \Sp{Weber}, ``Lehrbuch der Algebra''\Qm{28}, abridged edition (Braunschweig 1912), p. 436.}\Qt{27}{``Outlines of an arithmetic theory of algebraic quantities''}\Qt{28}{``Textbook of Algebra''}. We have otherwise avoided using these forms in the present account. Here their use recommends itself because they make it very easy to prove a few theorems we will need later.

Arrange the form just considered in descending powers of \(u\), and in particular the terms with the same power of \(u\) in descending powers of \(v\), the terms with the same product of powers of \(u\) and \(v\) in descending powers of \(w\), etc. If \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_r\) are the coefficients of the form \(F\) so arranged, the ideal \(\mathfrak{a}=[\alpha_1,\penalty300 \alpha_2,\penalty300 \cdots,\penalty300 \alpha_r]\) of \(\mathfrak{K}\) is uniquely associated with the form \(F\). Following \Sp{Hilbert}, we again call \(\mathfrak{a}\) the ``content'' of the form \(F\).

We have the following theorem, which we will use later: \emph{The content of the product of two forms equals the product of the contents of the two forms.} Let \(G\) be a second form with content \(\mathfrak{b}=[\beta_1,\penalty300 \beta_2,\penalty300 \cdots,\penalty300 \beta_s]\). Put the product \(F\cdot G\) in the prescribed order, and suppose we find the ideal \(\mathfrak{c}=[\gamma_1,\penalty300 \gamma_2,\penalty300 \cdots,\penalty300 \gamma_t]\) as the content of the product. It is then clear at once that all the numbers \(\gamma\) and hence all the numbers of \(\mathfrak{c}\) belong to the ideal \(\mathfrak{a}\cdot\mathfrak{b}\), so that \(\mathfrak{a}\cdot \mathfrak{b}\) is a divisor of \(\mathfrak{c}\). Now let \(\mathfrak{p}\) be any prime ideal dividing \(\mathfrak{c}\). Further, let \(\mathfrak{p}^{a}\) be the highest power of \(\mathfrak{p}\) dividing \(\mathfrak{a}\) and \(\mathfrak{p}^{b}\) the highest dividing \(\mathfrak{b}\), where \(a\) and \(b\) are two nonnegative rational integers. Every number of \(\mathfrak{a}\) is divisible by at least \(\mathfrak{p}^{a}\), every number of \(\mathfrak{b}\) by at least \(\mathfrak{p}^{b}\), and every number of \(\mathfrak{c}\) by at least \(\mathfrak{p}^{a+b}\). But since \(\mathfrak{p}^{a}\) is the highest power of \(\mathfrak{p}\) dividing \(\mathfrak{a}\), there is in \(F\) a first term \(\alpha u^{g}v^{h}\cdots\) whose coefficient \(\alpha\) is divisible by exactly \(\mathfrak{p}^{a}\), that is, by no higher power of \(\mathfrak{p}\). Likewise there is in \(G\) a first term \(\beta u^{g'}v^{h'}\cdots\) divisible by exactly \(\mathfrak{p}^{b}\). It is then plain that in the ordered product \(F\cdot G\) the term \(\gamma u^{g+g'}\cdot v^{h+h'}\cdots\) has a coefficient divisible by exactly \(\mathfrak{p}^{a+b}\), that is, by no higher power of \(\mathfrak{p}\). Thus \(\mathfrak{p}^{a+b}\) divides \(\mathfrak{c}\) but no higher power of \(\mathfrak{p}\) does, so that we have indeed established our assertion \(\mathfrak{c}=\mathfrak{a}\cdot\mathfrak{b}\).

By induction we can extend the theorem to products of any finite number of forms. \emph{If \(F\), \(G\), \(H\), \(\cdots\) are any finite number of forms of the field \(\mathfrak{K}\), the content of the product \(F\cdot G\cdot H\cdots\) equals the product of the contents of the individual factors in the field \(\mathfrak{K}\).}

\Head{\SecKey{1.5-s2}\HeadMark{1.5-h436}{§ 2. Relatively Conjugate Numbers, Partial Traces, Partial Norms, etc}§ 2. Relatively Conjugate Numbers, Partial Traces, Partial Norms, etc.}
Let us return to the assumptions at the beginning of the preceding section, where we were given two algebraic number fields \(\mathfrak{k}\) and \(\mathfrak{K}\) \NFolio{FR3}{159}standing in the relation \(\mathfrak{R}<\mathfrak{k}<\mathfrak{K}\) to the rational field \(\mathfrak{R}\). In the sense of \GoV{I}{en-f-FR1-365}{I, 365} we must call \(\mathfrak{K}\) imprimitive, for there is a proper divisor \(\mathfrak{k}\) of \(\mathfrak{K}\), and the rational field \(\mathfrak{R}\) is in turn a proper divisor of \(\mathfrak{k}\). If \(\vartheta\) is a primitive number of \(\mathfrak{k}\), and so occurs in \(\mathfrak{K}\) as an ``imprimitive'' number, then \(\vartheta\) satisfies an irreducible equation of degree \(m\) over \(\mathfrak{R}\). But if from now on we denote by \(n\) the degree of the field \(\mathfrak{K}\) with respect to \(\mathfrak{k}\), a primitive number \(\theta\) of \(\mathfrak{K}\) satisfies an equation of degree \(n\) irreducible over \(\mathfrak{k}\),
\[\EqKey{en-eq-437-1}f(z,\vartheta)=0\tag{1}\]
with coefficients in \(\mathfrak{k}\), of which we may take the leading one equal to \(1\). With respect to the rational field \(\mathfrak{R}\), \(\mathfrak{K}\) has degree \(m\cdot n\), and we can, for example, form from \Go{en-eq-437-1}{(1)} the equation of degree \(m\cdot n\) for \(\theta\) irreducible over \(\mathfrak{R}\) by means of the product
\[F(z)=f(z,\vartheta^{(1)})\cdot f(z,\vartheta^{(2)})\cdots f(z,\vartheta^{(m)})=0\tag{2}\]
where \(\vartheta^{(1)}=\vartheta\), \(\vartheta^{(2)}\), \(\cdots\), \(\vartheta^{(m)}\) are the conjugates of \(\vartheta\).

Of the \(m\cdot n\) conjugates of \(\theta\), \(n\) satisfy equation \Go{en-eq-437-1}{(1)}. Let us put them first and thus denote them by \(\theta^{(1)}=\theta\), \(\theta^{(2)}\), \(\cdots\), \(\theta^{(n)}\). In the sense of \GoV{I}{en-f-FR1-363}{I, 363} they form a system of \(n\) conjugate numbers algebraic with respect to \(\mathfrak{k}\). We now call them the numbers conjugate to \(\theta\) with respect to the field \(\mathfrak{k}\) or, if it seems unnecessary to name \(\mathfrak{k}\), the numbers ``relatively conjugate'' to \(\theta\). Further, we call
\[\EqKey{en-eq-438-3}\left\{\begin{aligned}S_{\mathfrak{k}}(\theta)&=\theta^{(1)}+\theta^{(2)}+\cdots+\theta^{(n)},\\ N_{\mathfrak{k}}(\theta)&=\theta^{(1)}\cdot\theta^{(2)}\cdots\theta^{(n)}\end{aligned}\right.\tag{3}\]
the ``partial trace'' and ``partial norm'' of \(\theta\) with respect to \(\mathfrak{k}\), where we can also omit the reference to \(\mathfrak{k}\) if it is understood\Fn{The terms ``relative trace'' and ``relative norm'' are also used.}. The numbers \(S_{\mathfrak{k}}(\theta)\) and \(N_{\mathfrak{k}}(\theta)\) belong to \(\mathfrak{k}\) and occur on the left of equation \Go{en-eq-437-1}{(1)} as coefficients in the second and last terms. Let the symbols \(S\) and \(N\) without subscripts denote, as before, the trace and norm in the field \(\mathfrak{K}\) with respect to the rational field, and let \(\mathsf{S}\) and \(\mathsf{N}\) have the same meaning in the field \(\mathfrak{k}\). Then we have the equations
\[\EqKey{en-eq-438-4}S(\theta)=\mathsf{S}\left(S_{\mathfrak{k}}(\theta)\right),\quad N(\theta)=\mathsf{N}\left(N_{\mathfrak{k}}(\theta)\right).\tag{4}\]

We define the ``partial differents'' of the relatively conjugate numbers \(\theta^{(1)}\), \(\theta^{(2)}\), \(\cdots\), \(\theta^{(n)}\) with respect to \(\mathfrak{k}\) by
\[\EqKey{en-eq-439-5}\left\{\begin{aligned}d_{\mathfrak{k}}(\theta^{(i)})&=f'(\theta^{(i)},\vartheta)\\ &=(\theta^{(i)}-\theta^{(1)})\cdots(\theta^{(i)}-\theta^{(i-1)})(\theta^{(i)}-\theta^{(i+1)})\cdots(\theta^{(i)}-\theta^{(n)})\end{aligned}\right.\tag{5}\]
for \(i=1\), \(2\), \(\cdots\), \(n\). They are numbers of the respective fields \(\mathfrak{K}^{(1)}=\mathfrak{K}\), \(\mathfrak{K}^{(2)}\), \(\cdots\), \(\mathfrak{K}^{(n)}\) relatively conjugate to \(\mathfrak{K}\) The product of the \(n\) differents \Go{en-eq-439-5}{(5)}, taken with the proper sign, is the discriminant of equation \NFolio{FR3}{160}\Go{en-eq-437-1}{(1)}, which we are to call the ``partial discriminant'' \(D_{\mathfrak{k}}(\theta)\) of each of the relatively conjugate numbers \(\theta^{(1)}\), \(\theta^{(2)}\), \(\cdots\), \(\theta^{(n)}\) with respect to \(\mathfrak{k}\):
\[D_{\mathfrak{k}}(\theta)=(-1)^{1/2\,n(n-1)}d_{\mathfrak{k}}(\theta^{(1)})\cdot d_{\mathfrak{k}}(\theta^{(2)})\cdots d_{\mathfrak{k}}(\theta^{(n)}).\tag{6}\]
We can also give this equation the form
\[D_{\mathfrak{k}}(\theta)=(-1)^{1/2\,n(n-1)}N_{\mathfrak{k}}\left(d_{\mathfrak{k}}(\theta)\right).\tag{7}\]

In keeping with the terminology of group theory (cf. \GoV{I}{en-f-FR1-275}{I, 275}), by the ``intersection'' \(\mathfrak{D}\) of two systems of numbers we mean the totality of those numbers that belong to both systems at once, and we extend this term as occasion arises to more than two given systems as well. As in \Go{en-1.5-s1}{§ 1} let \(\mathfrak{A}\) again be an ideal of \(\mathfrak{K}\) stemming from \(\mathfrak{k}\), and let \(\mathfrak{a}\) be the stem of \(\mathfrak{A}\) in \(\mathfrak{k}\). We then have the theorem: \emph{The stem \(\mathfrak{a}\) of \(\mathfrak{A}\) is the intersection \(\mathfrak{D}(\mathfrak{A},\mathfrak{k})\) of the ideal \(\mathfrak{A}\) and the field \(\mathfrak{k}\).} To begin with, it is clear that every number of \(\mathfrak{a}\) belongs to the intersection \(\mathfrak{D}(\mathfrak{A},\mathfrak{k})\). Any number \(\beta\) of \(\mathfrak{A}\) can be written in the form
\[\EqKey{en-eq-440-8}\beta=\Lambda_1\alpha_1+\Lambda_2\alpha_2+\cdots+\Lambda_r\alpha_r\tag{8}\]
where the \(\Lambda\) are arbitrary integers of \(\mathfrak{K}\). If now we assume that \(\beta\) belongs to \(\mathfrak{k}\), we have to show that \(\beta\) already belongs to the ideal \(\mathfrak{a}\). Since \(\beta\) as well as each of the numbers \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_r\) is relatively conjugate only to itself, \Go{en-eq-440-8}{(8)} gives the \(n\) equations
\[\beta=\Lambda_1^{(i)}\alpha_1+\Lambda_2^{(i)}\alpha_2+\cdots+\Lambda_r^{(i)}\alpha_r,\quad i=1,2,\cdots,n\]
where we again distinguish the relatively conjugate numbers \(\Lambda\) by superscripts. It follows further that
\[\beta^{n}=\prod_{i=1}^{n}(\Lambda_1^{(i)}\alpha_1+\Lambda_2^{(i)}\alpha_2+\cdots+\Lambda_r^{(i)}\alpha_r).\]
If we multiply out on the right and arrange the terms according to products of powers of the \(\alpha\), each coefficient, by its symmetric construction, is an integer of \(\mathfrak{K}\) relatively conjugate only to itself and hence an integer of the divisor \(\mathfrak{k}\) of \(\mathfrak{K}\) (cf. \GoV{I}{en-f-FR1-357}{I, 357} ff.). It follows that \(\beta^{n}\) belongs to the ideal \(\mathfrak{a}^{n}\) and so is divisible by \(\mathfrak{a}^{n}\). Hence the number \(\beta\) in \(\mathfrak{k}\) is divisible by \(\mathfrak{a}\) and so belongs to \(\mathfrak{a}\), as we had to prove.

From this we can also draw the following theorem, stated in somewhat more general terms: \emph{If any algebraic integers \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_r\) and an integer \(\beta\) of the field \(\mathfrak{k}=(\mathfrak{R},\penalty300 \alpha_1,\penalty300 \alpha_2,\penalty300 \cdots,\penalty300 \alpha_r)\) are connected by an equation \Go{en-eq-440-8}{(8)} with any algebraic integers \(\Lambda\), then there is already an equation}
\[\beta=\lambda_1\alpha_1+\lambda_2\alpha_2+\cdots+\lambda_r\alpha_r\tag{9}\]
\emph{where the \(\lambda\) are integers of \(\mathfrak{k}\).} We need only put \(\mathfrak{K}=(\mathfrak{k},\penalty300 \Lambda_1,\penalty300 \Lambda_2,\penalty300 \cdots,\penalty300 \Lambda_r)\) to return to the situation we have considered.

\NFolio{FR3}{161}If \(\mathfrak{A}'\) is an ideal of \(\mathfrak{K}\) that does not stem from \(\mathfrak{k}\), the intersection \(\mathfrak{D}(\mathfrak{A}',\mathfrak{k})\) is still an ideal \(\mathfrak{a}\) of \(\mathfrak{k}\), for we recognize at once in the system of numbers \(\mathfrak{D}(\mathfrak{A}',\mathfrak{k})\) the essential features of an ideal of \(\mathfrak{k}\). All numbers of the ideal \(\mathfrak{A}\) of \(\mathfrak{K}\) belonging to the stem \(\mathfrak{a}\) are contained in \(\mathfrak{A}'\). This time, however, \(\mathfrak{A}'\) is a ``proper'' divisor of the ideal \(\mathfrak{A}\) stemming from \(\mathfrak{k}\). If, for example, the field is \(\mathfrak{k}=\mathfrak{R}\) and \(p\) is a rational prime that splits in \(\mathfrak{K}\) into a product of several prime ideals, let \(\mathfrak{p}\) be one of them. Then \(\mathfrak{D}(\mathfrak{p},\mathfrak{R})=[p]_{\mathfrak{R}}\), and the ideal \([p]_{\mathfrak{K}}\) of \(\mathfrak{K}\) stemming from \(\mathfrak{R}\) has \(\mathfrak{p}\) as a proper divisor.

As a simple consequence of the two representations \Go{en-eq-429-1}{(1)} and \Go{en-eq-430-2}{(2)} in \Go{en-1.5-s1}{§ 1} of the ideals \(\mathfrak{a}\) and \(\mathfrak{A}\) and of the product rule, we also note the theorem: \emph{If \(\mathfrak{A}\) and \(\mathfrak{B}\) are two ideals of \(\mathfrak{K}\) stemming from \(\mathfrak{k}\) with stems \(\mathfrak{a}\) and \(\mathfrak{b}\) in \(\mathfrak{k}\), then \(\mathfrak{A}\cdot\mathfrak{B}\) too is an ideal stemming from \(\mathfrak{k}\), with stem \(\mathfrak{a}\cdot\mathfrak{b}\) in \(\mathfrak{k}\).}

Let \(\mathfrak{A}\) now be any ideal of \(\mathfrak{K}\), whether it stems from \(\mathfrak{k}\) or not. To define the ``partial norm'' \(N_{\mathfrak{k}}(\mathfrak{A})\) of \(\mathfrak{A}\) we need the following consideration. The \(n\) relatively conjugate fields
\[\mathfrak{K}^{(1)}=(\mathfrak{k},\theta^{(1)}),\quad \mathfrak{K}^{(2)}=(\mathfrak{k},\theta^{(2)}),\quad \cdots,\quad \mathfrak{K}^{(n)}=(\mathfrak{k},\theta^{(n)})\tag{10}\]
are contained as divisors in the field we may denote by \(\overline{\mathfrak{K}}\),
\[\overline{\mathfrak{K}}=(\mathfrak{k},\theta^{(1)},\theta^{(2)},\cdots,\theta^{(n)})\tag{11}\]
Following \GoV{I}{en-f-FR1-366}{I, 366} ff., we call this field, relatively conjugate only to itself, a ``relatively \Sp{Galois} number field'' with respect to \(\mathfrak{k}\). We now define \(\mathfrak{A}^{(1)}=\mathfrak{A}\) by
\[\mathfrak{A}^{(1)}=[\mathsf{A}_1^{(1)},\mathsf{A}_2^{(1)},\cdots,\mathsf{A}_r^{(1)}]_{\mathfrak{K}^{(1)}}\tag{12}\]
where then the \(\mathsf{A}^{(1)}\) are integers of \(\mathfrak{K}^{(1)}\). It is clear that the numbers of the field \(\mathfrak{K}^{(i)}\) relatively conjugate to the numbers of \(\mathfrak{A}^{(1)}\) themselves form an ideal of the latter field, so that we get \(n\) conjugate ideals
\[\mathfrak{A}^{(i)}=[\mathsf{A}_1^{(i)},\mathsf{A}_2^{(i)},\cdots,\mathsf{A}_r^{(i)}]_{\mathfrak{K}^{(i)}},\quad i=1,2,\cdots,n.\tag{13}\]
Let us call the ideals of the relatively \Sp{Galois} number field \(\overline{\mathfrak{K}}\) that have these ideals as stems \(\overline{\mathfrak{A}}^{(1)}\), \(\overline{\mathfrak{A}}^{(2)}\), \(\cdots\), \(\overline{\mathfrak{A}}^{(n)}\). They too are relatively conjugate to one another. The product of these \(n\) ideals in \(\overline{\mathfrak{K}}\),
\[\EqKey{en-eq-444-14}\overline{\mathfrak{A}}^{(1)}\cdot\overline{\mathfrak{A}}^{(2)}\cdots\overline{\mathfrak{A}}^{(n)}\tag{14}\]
gives an ideal which by the theorem of \Go{en-1.5-s1}{§ 1} is the content in \(\overline{\mathfrak{K}}\) of the form of degree \(n\)
\[\prod_{i=1}^{n}(\mathsf{A}_1^{(i)}u_1+\mathsf{A}_2^{(i)}u_2+\cdots+\mathsf{A}_r^{(i)}u_r)\]
When we put this form in order, each of its coefficients, by its symmetric construction, is relatively conjugate only to itself and so is an integer of \(\mathfrak{k}\). \emph{Thus the ideal \Go{en-eq-444-14}{(14)} stems from \(\mathfrak{k}\),} \NFolio{FR3}{162}\emph{and we will call its stem in \(\mathfrak{k}\) the ``partial norm'' \(N_{\mathfrak{k}}(\mathfrak{A})\) of the ideal \(\mathfrak{A}\) of \(\mathfrak{K}\) with respect to \(\mathfrak{k}\):}
\[\EqKey{en-eq-444-15}N_{\mathfrak{k}}(\mathfrak{A})=\mathfrak{D}(\overline{\mathfrak{A}}^{(1)}\cdot\overline{\mathfrak{A}}^{(2)}\cdots\overline{\mathfrak{A}}^{(n)},\mathfrak{k}).\tag{15}\]
Of course the relatively conjugate ideals \(\mathfrak{A}^{(1)}\), \(\mathfrak{A}^{(2)}\), \(\cdots\), \(\mathfrak{A}^{(n)}\) have one and the same partial norm.

If \(\mathfrak{A}\) and \(\mathfrak{B}\) are any two ideals of \(\mathfrak{K}\), we have for the relatively conjugate ideals of the product \((\mathfrak{A}\cdot\mathfrak{B})\) the rule
\[(\mathfrak{A}\cdot\mathfrak{B})^{(i)}=\mathfrak{A}^{(i)}\cdot\mathfrak{B}^{(i)}\tag{16}\]
which carries over also to the corresponding ideals of the \Sp{Galois} number field \(\overline{\mathfrak{K}}\):
\[(\overline{\mathfrak{A}}\cdot\overline{\mathfrak{B}})^{(i)}=\overline{\mathfrak{A}}^{(i)}\cdot\overline{\mathfrak{B}}^{(i)}.\]
Thus we have also for the products the formula
\[\prod_{i=1}^{n}(\overline{\mathfrak{A}}\cdot\overline{\mathfrak{B}})^{(i)}=\prod_{i=1}^{n}\overline{\mathfrak{A}}^{(i)}\cdot\prod_{i=1}^{n}\overline{\mathfrak{B}}^{(i)}.\]
Passing to the stems in \(\mathfrak{k}\) of the ideals connected here, we obtain the theorem: \emph{For the partial norms of any two ideals \(\mathfrak{A}\), \(\mathfrak{B}\) of \(\mathfrak{K}\) we have the rule}
\[\EqKey{en-eq-445-17}N_{\mathfrak{k}}(\mathfrak{A}\cdot\mathfrak{B})=N_{\mathfrak{k}}(\mathfrak{A})\cdot N_{\mathfrak{k}}(\mathfrak{B}).\tag{17}\]

If \(\mathfrak{A}\) is a principal ideal, the definition of the partial norm \(N_{\mathfrak{k}}(\mathfrak{A})\) of an ideal \(\mathfrak{A}\) of \(\mathfrak{K}\) gives us back the definition in \Go{en-eq-438-3}{(3)} of the partial norm \(N_{\mathfrak{k}}(\mathsf{A})\) of a number \(\mathsf{A}\) of \(\mathfrak{K}\). On the other hand, if in particular \(\mathfrak{k}\) is the rational field \(\mathfrak{R}\), the ``partial norm \(N_{\mathfrak{R}}(\mathfrak{A})\) equals the norm \(N(\mathfrak{A})\) of the ideal \(\mathfrak{A}\) defined earlier in another way (cf. \Go{en-f-FR3-24}{pp. 24} ff.). For by our present definition \(N_{\mathfrak{R}}(\mathfrak{A})\) is an integral principal ideal of \(\mathfrak{R}\) and hence a positive rational integer \(a'\). On the other hand, in the earlier sense we put \(N(\mathfrak{A})=a\), where \(a\) too is a positive rational integer. That \(a'\) and \(a\) are equal is then easily seen as follows. If \(h\) is the number of ideal classes of \(\mathfrak{K}\), then \(\mathfrak{A}^{h}\) is a principal ideal \([\mathsf{A}]\) of \(\mathfrak{K}\) (cf. \Go{en-f-FR3-128}{p. 128}). From \Go{en-eq-445-17}{(17)} it follows that
\[N_{\mathfrak{R}}(\mathfrak{A}^{h})=\left(N_{\mathfrak{R}}(\mathfrak{A})\right)^{h}=a'^{h}.\]
But we also have
\[N_{\mathfrak{R}}(\mathfrak{A}^{h})=N_{\mathfrak{R}}([\mathsf{A}])=|N_{\mathfrak{R}}(\mathsf{A})|=|N(\mathsf{A})|=N(\mathfrak{A}^{h})=(N(\mathfrak{A}))^{h}=a^{h}\]
where we have used a theorem on \Go{en-f-FR3-25}{p. 25}. From \(a'^{h}=a^{h}\) we have \(a'=a\) and so, as asserted, \(N_{\mathfrak{R}}(\mathfrak{A})=N(\mathfrak{A})\).

Finally, as a generalization of the second equation \Go{en-eq-438-4}{(4)}, we note the theorem: \emph{If again \(N\) and \(\mathsf{N}\) denote the norms with respect to the rational field in the number fields \(\mathfrak{K}\) and \(\mathfrak{k}\) respectively, then for every ideal \(\mathfrak{A}\) of \(\mathfrak{K}\) we have the rule}
\[\EqKey{en-eq-447-18}N(\mathfrak{A})=\mathsf{N}\left(N_{\mathfrak{k}}(\mathfrak{A})\right).\tag{18}\]
Rule \Go{en-eq-438-4}{(4)} for the numbers of \(\mathfrak{K}\) gives us formula \Go{en-eq-447-18}{(18)} first for principal ideals of \(\mathfrak{K}\). If then \(h\) is again the number of \NFolio{FR3}{163}ideal classes in \(\mathfrak{K}\) and \(\mathfrak{A}\) is any ideal of this field, we have the equation
\[N(\mathfrak{A}^{h})=\mathsf{N}\left(N_{\mathfrak{k}}(\mathfrak{A}^{h})\right).\]
Repeated use of rule \Go{en-eq-445-17}{(17)} shows that formula \Go{en-eq-447-18}{(18)} holds in general.

\Head{\SecKey{1.5-s3}\HeadMark{1.5-h448}{§ 3. Decomposition of a Prime Ideal of k in the Field K}§ 3. Decomposition of a Prime Ideal of \(\mathfrak{k}\) in the Field \(\mathfrak{K}\).}
Let \(\mathfrak{A}\) and \(\mathfrak{B}\) be two ideals stemming from \(\mathfrak{k}\), with stems \(\mathfrak{a}\) and \(\mathfrak{b}\). Then the greatest common divisor of \(\mathfrak{A}\) and \(\mathfrak{B}\) in \(\mathfrak{K}\), which we can conveniently denote by \([\mathfrak{A},\mathfrak{B}]_{\mathfrak{K}}\), is also an ideal stemming from \(\mathfrak{k}\), and its stem is the greatest common divisor \([\mathfrak{a},\mathfrak{b}]_{\mathfrak{k}}\) of \(\mathfrak{a}\) and \(\mathfrak{b}\). For let \(\mathfrak{a}\) and \(\mathfrak{b}\) be given in the forms
\[\begin{aligned}\mathfrak{a}&=[\alpha_1,\alpha_2,\cdots,\alpha_r]_{\mathfrak{k}},\\ \mathfrak{b}&=[\beta_1,\beta_2,\cdots,\beta_s]_{\mathfrak{k}}.\end{aligned}\]
Then the greatest common divisor of \(\mathfrak{a}\) and \(\mathfrak{b}\) is given by.
\[\EqKey{en-eq-449-1}[\mathfrak{a},\mathfrak{b}]_{\mathfrak{k}}=[\alpha_1,\alpha_2,\cdots,\alpha_r,\beta_1,\beta_2,\cdots,\beta_s]_{\mathfrak{k}}.\tag{1}\]
On the other hand we have the three equations
\[\begin{aligned}\mathfrak{A}&=[\alpha_1,\alpha_2,\cdots,\alpha_r]_{\mathfrak{K}},\\ \mathfrak{B}&=[\beta_1,\beta_2,\cdots,\beta_s]_{\mathfrak{K}},\end{aligned}\]
\[\EqKey{en-eq-449-2}[\mathfrak{A},\mathfrak{B}]_{\mathfrak{K}}=[\alpha_1,\alpha_2,\cdots,\alpha_r,\beta_1,\beta_2,\cdots,\beta_s]_{\mathfrak{K}}.\tag{2}\]
The assertion follows from \Go{en-eq-449-1}{(1)} and \Go{en-eq-449-2}{(2)}.

A simple consequence is the theorem: \emph{If \(\mathfrak{a}\) and \(\mathfrak{b}\) are two coprime ideals of \(\mathfrak{k}\), the ideals \(\mathfrak{A}=[\mathfrak{a}]_{\mathfrak{K}}\) and \(\mathfrak{B}=[\mathfrak{b}]_{\mathfrak{K}}\) of \(\mathfrak{K}\) corresponding to \(\mathfrak{a}\) and \(\mathfrak{b}\) as stems are also coprime.} For by hypothesis
\[[\mathfrak{a},\mathfrak{b}]_{\mathfrak{k}}=\mathfrak{e}=[1]_{\mathfrak{k}}\]
is the unit ideal of \(\mathfrak{k}\). But to this as stem corresponds the unit ideal of \(\mathfrak{K}\),
\[[1]_{\mathfrak{K}}=\mathfrak{E}=[\mathfrak{A},\mathfrak{B}]_{\mathfrak{K}}\]
from which the theorem follows.

We say that an ideal \(\mathfrak{C}\) of \(\mathfrak{K}\) divides an ideal \(\mathfrak{a}\) of \(\mathfrak{k}\) if \(\mathfrak{C}\) divides the ideal \([\mathfrak{a}]_{\mathfrak{K}}\) of \(\mathfrak{K}\) belonging to the stem \(\mathfrak{a}\). We then have the theorem: \emph{A prime ideal \(\mathfrak{P}\) of \(\mathfrak{K}\) divides one and only one prime ideal of \(\mathfrak{k}\).} To begin with, by \Go{en-f-FR3-161}{p. 161}, \(\mathfrak{P}\) divides the ideal \([\mathfrak{D}(\mathfrak{P},\mathfrak{k})]_{\mathfrak{K}}\) of \(\mathfrak{K}\). If we decompose the ideal \(\mathfrak{D}(\mathfrak{P},\mathfrak{k})\) in \(\mathfrak{k}\) into its prime ideal powers,
\[\EqKey{en-eq-451-3}\mathfrak{D}(\mathfrak{P},\mathfrak{k})=\mathfrak{p}_1^{e_1}\cdot\mathfrak{p}_2^{e_2}\cdots\mathfrak{p}_{\lambda}^{e_{\lambda}}\tag{3}\]
we have by \Go{en-f-FR3-161}{p. 161}
\[\EqKey{en-eq-451-4}[\mathfrak{D}(\mathfrak{P},\mathfrak{k})]_{\mathfrak{K}}=[\mathfrak{p}_1]_{\mathfrak{K}}^{e_1}\cdot[\mathfrak{p}_2]_{\mathfrak{K}}^{e_2}\cdots[\mathfrak{p}_{\lambda}]_{\mathfrak{K}}^{e_{\lambda}}\tag{4}\]
where any two of the \(\lambda\) factors on the right are coprime. Now \(\mathfrak{P}\) divides the product \Go{en-eq-451-4}{(4)}, but since it differs from \(\mathfrak{E}\) it can divide only one of the \(\lambda\) factors and is coprime to the others. \NFolio{FR3}{164}But if \(\mathfrak{P}\) divides the factor \([\mathfrak{p}]_{\mathfrak{K}}^{e}\) and we have \(e>1\), then as a prime ideal \(\mathfrak{P}\) divides one of the two factors of the product
\[[\mathfrak{p}]_{\mathfrak{K}}^{e-1}\cdot[\mathfrak{p}]_{\mathfrak{K}}\]
Repeating this decomposition if need be, we easily conclude that \(\mathfrak{P}\) divides \([\mathfrak{p}]_{\mathfrak{K}}\) and hence, in our terminology, divides \(\mathfrak{p}\). But it is clear that \(\mathfrak{P}\) cannot divide any ideal \(\mathfrak{a}\) of \(\mathfrak{k}\) coprime to \(\mathfrak{p}\). For we have \([\mathfrak{a},\mathfrak{p}]_{\mathfrak{k}}=\mathfrak{e}\), \([\mathfrak{a},\mathfrak{p}]_{\mathfrak{K}}=\mathfrak{E}\), and \(\mathfrak{P}\) does not divide \(\mathfrak{E}\).

A prime ideal \(\mathfrak{p}\) of \(\mathfrak{k}\) gives in \(\mathfrak{K}\) the ideal \([\mathfrak{p}]_{\mathfrak{K}}\). Let its decomposition into prime ideal powers of \(\mathfrak{K}\) be given by
\[[\mathfrak{p}]_{\mathfrak{K}}=\mathfrak{P}_1^{e_1}\cdot\mathfrak{P}_2^{e_2}\cdots\mathfrak{P}_{\nu}^{e_{\nu}}\tag{5}\]
where we again take the \(\nu\) exponents \(e\) to be positive rational integers. Since \([\mathfrak{p}]_{\mathfrak{K}}\) is relatively conjugate only to itself, we have
\[N_{\mathfrak{k}}([\mathfrak{p}]_{\mathfrak{K}})=\mathfrak{p}^{n}\]
and hence
\[N_{\mathfrak{k}}(\mathfrak{P}_1)^{e_1}\cdot N_{\mathfrak{k}}(\mathfrak{P}_2)^{e_2}\cdots N_{\mathfrak{k}}(\mathfrak{P}_{\nu})^{e_{\nu}}=\mathfrak{p}^{n}.\]
The norms on the left are ideals of \(\mathfrak{k}\) different from \(\mathfrak{e}\)\Fn{If we had \(N_{\mathfrak{k}}(\mathfrak{P})=\mathfrak{e}\), then by \Go{en-eq-447-18}{(18)}, \Go{en-f-FR3-162}{p. 162}, we should necessarily have \(N(\mathfrak{P})=1\).}. Thus we have the theorem: \emph{The partial norm of a prime ideal \(\mathfrak{P}\) of \(\mathfrak{K}\) equals a power}
\[\EqKey{en-eq-452-6}N_{\mathfrak{k}}(\mathfrak{P})=\mathfrak{p}^{g},\quad 1\leqq g\leqq n\tag{6}\]
\emph{of the uniquely determined prime ideal \(\mathfrak{p}\) of \(\mathfrak{k}\) that \(\mathfrak{P}\) divides. The rational integer exponent \(g\) in the stated interval is called the ``relative degree'' of the prime ideal \(\mathfrak{P}\) with respect to \(\mathfrak{k}\). Since we have}
\[\EqKey{en-eq-452-7}e_1g_1+e_2g_2+\cdots+e_{\nu}g_{\nu}=n,\quad \nu\leqq n\tag{7}\]
\emph{the number \(\nu\) of distinct prime ideal powers into which \([\mathfrak{p}]_{\mathfrak{K}}\) decomposes in the field \(\mathfrak{K}\) is no greater than \(n\).}

We can now make formula \Go{en-eq-451-3}{(3)} more precise by the theorem: \emph{The intersection of the prime ideal \(\mathfrak{P}\) of \(\mathfrak{K}\) with the field \(\mathfrak{k}\) is the prime ideal \(\mathfrak{p}\) of \(\mathfrak{k}\) that \(\mathfrak{P}\) divides:}
\[\EqKey{en-eq-453-8}\mathfrak{D}(\mathfrak{P},\mathfrak{k})=\mathfrak{p}.\tag{8}\]
For as one of the ideals \(\mathfrak{P}_1\), \(\mathfrak{P}_2\), \(\cdots\), \(\mathfrak{P}_{\nu}\), the ideal \(\mathfrak{P}\) divides \([\mathfrak{p}]_{\mathfrak{K}}\). Thus all the numbers of \([\mathfrak{p}]_{\mathfrak{K}}\) and for this very reason all the numbers of \(\mathfrak{p}\) belong to \(\mathfrak{P}\). Since the numbers of \(\mathfrak{p}\) also belong to \(\mathfrak{k}\), they all belong to the intersection \(\mathfrak{D}(\mathfrak{P},\mathfrak{k})\) as well. Thus \(\mathfrak{p}\) is divisible by the ideal \(\mathfrak{D}(\mathfrak{P},\mathfrak{k})\). But \(\mathfrak{p}\) has only the two divisors \(\mathfrak{e}\) and \(\mathfrak{p}\), and \(\mathfrak{D}(\mathfrak{P},\mathfrak{k})\) differs from \(\mathfrak{e}\), so that equation \Go{en-eq-453-8}{(8)} does indeed follow. As we see, for \(\mathfrak{k}=\mathfrak{R}\) we recover the earlier theorems throughout.

Finally we add the following theorem: \emph{If the relative degree of the prime ideal \(\mathfrak{P}\) with respect to \(\mathfrak{k}\) equals \(1\), then all \(N(\mathfrak{P})\mon{\mathfrak{P}}\)} \NFolio{FR3}{165}\emph{incongruent number classes of the field \(\mathfrak{K}\) contain numbers from \(\mathfrak{k}\).} For from equation \Go{en-eq-452-6}{(6)}, using rule \Go{en-eq-447-18}{(18)}, \Go{en-f-FR3-162}{p. 162}, we find
\[\EqKey{en-eq-454-9}N(\mathfrak{P})=\mathsf{N}(\mathfrak{p})^{g}.\tag{9}\]
Thus for \(g=1\) the number of incongruent integers \(\mkern-8mu\mon{\mathfrak{P}}\) of \(\mathfrak{K}\) is exactly as great as the number of incongruent integers \(\mkern-8mu\mon{\mathfrak{p}}\) of \(\mathfrak{k}\) (cf. \Go{en-f-FR3-25}{p. 25}). We now set up a system of \(\mathsf{N}(\mathfrak{p})\mon{\mathfrak{p}}\) incongruent numbers of \(\mathfrak{k}\) and ask whether two of them, \(\alpha_1\) and \(\alpha_2\), can be congruent \(\mkern-8mu\mon{\mathfrak{P}}\). If so, their difference \((\alpha_1-\alpha_2)\) would be divisible by \(\mathfrak{P}\). The greatest common divisor of the two ideals \([\alpha_1-\alpha_2]\) and \(\mathfrak{p}\) would then also be divisible by \(\mathfrak{P}\). Thus this divisor would certainly differ from the unit ideal and would accordingly have to equal \(\mathfrak{p}\). But then we should have \(\alpha_1\equiv\alpha_2 \pmod{\mathfrak{p}}\), contrary to our assumption that \(\alpha_1\) and \(\alpha_2\) belong to two distinct residue classes \(\mkern-8mu\mon{\mathfrak{p}}\). Thus the \(\mathsf{N}(\mathfrak{p})=N(\mathfrak{P})\) numbers in question are also incongruent \(\mkern-8mu\mon{\mathfrak{P}}\) and can represent the \(N(\mathfrak{P})\) residue classes of \(\mathfrak{K}\).

\Head{\SecKey{1.5-s4}\HeadMark{1.5-h455}{§ 4. Partial Different and Partial Discriminant of K with Respect to k}§ 4. Partial Different and Partial Discriminant of \(\mathfrak{K}\) with Respect to \(\mathfrak{k}\).}
We now again admit fractional ideals, whose definition and rules of calculation we gave on \Go{en-f-FR3-79}{pp. 79} ff. We then have again, as on \Go{en-f-FR3-83}{p. 83}, the theorem: \emph{If \(\mathfrak{A}\) is any integral or fractional ideal of \(\mathfrak{K}\), all the numbers \(\mathsf{\Gamma}\) of this field satisfying the condition that for every number \(\mathsf{A}\) of \(\mathfrak{A}\) the partial trace \(S_{\mathfrak{k}}(\mathsf{\Gamma}\cdot\mathsf{A})\) be integral form an ideal of the field \(\mathfrak{K}\) uniquely determined by \(\mathfrak{A}\), which we will denote by \(\mathfrak{J}_{\mathfrak{A}}^{(\mathfrak{k})}\).} To prove this we repeat the argument of \Go{en-f-FR3-83}{pp. 83} ff., replacing the rational integers \(c_k\) used there by integers \(c_k\) of the field \(\mathfrak{k}\).

We also have the second theorem: \emph{The ideal \(\mathfrak{A}\cdot\mathfrak{J}_{\mathfrak{A}}^{(\mathfrak{k})}\) is an ideal of \(\mathfrak{K}\) independent of the choice of the ideal \(\mathfrak{A}\), hence uniquely associated with the divisor \(\mathfrak{k}\) of \(\mathfrak{K}\), so that in particular}
\[\EqKey{en-eq-457-1}\mathfrak{A}\cdot\mathfrak{J}_{\mathfrak{A}}^{(\mathfrak{k})}=\mathfrak{E}\cdot\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}=\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\tag{1}\]
\emph{where \(\mathfrak{E}\) denotes the unit ideal of \(\mathfrak{K}\).} This theorem too is proved as was the corresponding theorem on \Go{en-f-FR3-84}{p. 84} for \(\mathfrak{k}=\mathfrak{R}\). Let us briefly go through the proof here. We show first that every number of \(\mathfrak{A}\cdot\mathfrak{J}_{\mathfrak{A}}^{(\mathfrak{k})}\) belongs to \(\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\). For if \(\mathsf{\Gamma}\) is any number of \(\mathfrak{J}_{\mathfrak{A}}^{(\mathfrak{k})}\) and \(\mathsf{A}\) any number of \(\mathfrak{A}\), while \(\mathsf{H}\) is any integer of \(\mathfrak{K}\), then \(\mathsf{A}\cdot\mathsf{H}\) too belongs to \(\mathfrak{A}\), and so
\[S_{\mathfrak{k}}\left(\mathsf{\Gamma}\cdot(\mathsf{A}\cdot\mathsf{H})\right)=S_{\mathfrak{k}}\left((\mathsf{\Gamma}\cdot\mathsf{A})\cdot\mathsf{H}\right)\]
is integral. Thus every number \(\mathsf{\Gamma}\cdot\mathsf{A}\) and hence also every sum of such numbers, and so every number of the ideal \(\mathfrak{A}\cdot\mathfrak{J}_{\mathfrak{A}}^{(\mathfrak{k})}\), belongs to \(\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\). But every number of \(\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\) also belongs to \(\mathfrak{A}\cdot\mathfrak{J}_{\mathfrak{A}}^{(\mathfrak{k})}\). For let \(\mathsf{B}\) be any number of the ideal \(\mathfrak{B}=\frac{\mathfrak{E}}{\mathfrak{A}}\) reciprocal to \(\mathfrak{A}\). If then \(\mathsf{A}\) is any \NFolio{FR3}{166}number of \(\mathfrak{A}\), \(\mathsf{A}\cdot\mathsf{B}\) is integral. Accordingly if \(\mathsf{\Delta}\) denotes any number of \(\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\), then
\[S_{\mathfrak{k}}\left(\mathsf{\Delta}\cdot(\mathsf{A}\cdot\mathsf{B})\right)=S_{\mathfrak{k}}\left((\mathsf{\Delta}\cdot\mathsf{B})\cdot\mathsf{A}\right)\]
is integral. Thus the product of any number \(\mathsf{\Delta}\) of \(\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\) and any number \(\mathsf{B}\) of \(\mathfrak{B}\), and hence also all the numbers of \(\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\cdot\mathfrak{B}\), belong to the ideal \(\mathfrak{J}_{\mathfrak{A}}^{(\mathfrak{k})}\). Thus all numbers of
\[\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\cdot\mathfrak{B}\cdot\mathfrak{A}=\mathfrak{E}\cdot\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}=\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\]
also belong to \(\mathfrak{A}\cdot\mathfrak{J}_{\mathfrak{A}}^{(\mathfrak{k})}\), which proves the theorem.

In particular the ideal \(\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\) contains the unit \(1\) and so by \Go{en-f-FR3-81}{pp. 81} ff. is the reciprocal of an integral ideal. Let us denote the latter by \(\mathfrak{D}_{\mathfrak{k}}\) and call it the ``partial different'' of the field \(\mathfrak{K}\) with respect to \(\mathfrak{k}\). We record the theorem. \emph{The ideal reciprocal to \(\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\),}
\[\EqKey{en-eq-458-2}\mathfrak{D}_{\mathfrak{k}}=\frac{\mathfrak{E}}{\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}}\tag{2}\]
\emph{is an integral ideal peculiar to the field \(\mathfrak{K}\) with respect to \(\mathfrak{k}\) and is called the ``partial different'' of the field \(\mathfrak{K}\) with respect to \(\mathfrak{k}\). For every ideal \(\mathfrak{A}\) of \(\mathfrak{K}\), \Go{en-eq-457-1}{(1)} and \Go{en-eq-458-2}{(2)} give the following expression for the corresponding ideal \(\mathfrak{J}_{\mathfrak{A}}^{(\mathfrak{k})}\) in terms of \(\mathfrak{A}\) and the partial different:}
\[\mathfrak{J}_{\mathfrak{A}}^{(\mathfrak{k})}=\frac{\mathfrak{E}}{\mathfrak{A}\cdot\mathfrak{D}_{\mathfrak{k}}}.\tag{3}\]

The following theorem brings out the significance of the partial different \(\mathfrak{D}_{\mathfrak{k}}\): \emph{If \(\mathfrak{D}\) and \(\mathfrak{d}\) are the differents of the fields \(\mathfrak{K}\) and \(\mathfrak{k}\) in the original sense, that is, with respect to the rational field \(\mathfrak{R}\), we have the equation}
\[\EqKey{en-eq-459-4}\mathfrak{D}=\mathfrak{D}_{\mathfrak{k}}\cdot[\mathfrak{d}]_{\mathfrak{K}}.\tag{4}\]
For the proof let \(\mathfrak{H}\) denote the ideal reciprocal to \(\mathfrak{D}_{\mathfrak{k}}\cdot[\mathfrak{d}]_{\mathfrak{K}}\) and \(\mathsf{\Phi}\) any number of \(\mathfrak{H}\). Then we have
\[\mathfrak{H}\cdot\mathfrak{D}_{\mathfrak{k}}\cdot[\mathfrak{d}]_{\mathfrak{K}}=\mathfrak{E},\quad \mathfrak{H}\cdot[\mathfrak{d}]_{\mathfrak{K}}=\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}.\]
Accordingly if \(\delta\) is any number of \(\mathfrak{d}\) and so occurs also in \([\mathfrak{d}]_{\mathfrak{K}}\), \(\mathsf{\Phi}\cdot\delta\) belongs to \(\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\). Thus for every integer \(\mathsf{A}\) of \(\mathfrak{K}\) the partial trace
\[S_{\mathfrak{k}}(\mathsf{\Phi}\cdot\delta\cdot\mathsf{A})=\delta\cdot S_{\mathfrak{k}}(\mathsf{\Phi}\cdot\mathsf{A})\]
is integral. Hence \(\mathfrak{d}\cdot S_{\mathfrak{k}}(\mathsf{\Phi}\cdot\mathsf{A})\) is an integral ideal of \(\mathfrak{k}\), which we will denote by \(\mathfrak{a}\),
\[\mathfrak{a}=\mathfrak{d}\cdot S_{\mathfrak{k}}(\mathsf{\Phi}\cdot\mathsf{A}).\]
We now use the notation \(\mathfrak{i}_{\mathfrak{e}}\) and correspondingly \(\mathfrak{J}_{\mathfrak{E}}\) in the sense of \Go{en-f-FR3-84}{p. 84}. Multiplying the last equation by \(\mathfrak{i}_{\mathfrak{e}}\), we find
\[[S_{\mathfrak{k}}(\mathsf{\Phi}\cdot\mathsf{A})]_{\mathfrak{k}}=\mathfrak{a}\cdot\mathfrak{i}_{\mathfrak{e}}.\]
Thus the number \(S_{\mathfrak{k}}(\mathsf{\Phi}\cdot\mathsf{A})\) belongs to \(\mathfrak{i}_{\mathfrak{e}}\), so that in particular
\[\mathsf{S}\left(S_{\mathfrak{k}}(\mathsf{\Phi}\cdot\mathsf{A})\right)=S(\mathsf{\Phi}\cdot\mathsf{A})\]
\NFolio{FR3}{167}is integral. Since \(\mathsf{A}\) is any integer of \(\mathfrak{K}\), \(\mathsf{\Phi}\) belongs to \(\mathfrak{J}_{\mathfrak{E}}=\frac{\mathfrak{E}}{\mathfrak{D}}\) and hence so does \(\mathfrak{H}\). Accordingly we have an equation
\[\mathfrak{H}=\mathfrak{J}_{\mathfrak{E}}\cdot\mathfrak{G}\]
where \(\mathfrak{G}\) denotes an integral ideal of \(\mathfrak{K}\). Multiplication by \(\mathfrak{D}\cdot\mathfrak{D}_{\mathfrak{k}}\cdot[\mathfrak{d}]_{\mathfrak{K}}\) gives the equation
\[\EqKey{en-eq-459-5}\mathfrak{D}=\mathfrak{G}\cdot\mathfrak{D}_{\mathfrak{k}}\cdot[\mathfrak{d}]_{\mathfrak{K}}\tag{5}\]
--- On the other hand, let \(\mathsf{\Psi}\) be a number of \(\mathfrak{J}_{\mathfrak{E}}=\frac{\mathfrak{E}}{\mathfrak{D}}\). Then for every pair of integers \(\mathsf{A}\) and \(\alpha\) of \(\mathfrak{K}\) and \(\mathfrak{k}\) respectively,
\[S(\mathsf{\Psi}\mathsf{A}\alpha)=\mathsf{S}\left(S_{\mathfrak{k}}(\mathsf{\Psi}\mathsf{A}\alpha)\right)=\mathsf{S}\left(\alpha S_{\mathfrak{k}}(\mathsf{\Psi}\mathsf{A})\right)\]
is integral. Thus \(S_{\mathfrak{k}}(\mathsf{\Psi}\mathsf{A})\) belongs to \(\mathfrak{i}_{\mathfrak{e}}=\frac{\mathfrak{e}}{\mathfrak{d}}\) and consequently
\[\mathfrak{d}\cdot S_{\mathfrak{k}}(\mathsf{\Psi}\mathsf{A})\]
is an integral ideal of \(\mathfrak{k}\). Hence for each number \(\delta\) of \(\mathfrak{d}\), \(S_{\mathfrak{k}}(\delta\mathsf{\Psi}\mathsf{A})\) is integral, that is, \(\delta\mathsf{\Psi}\) belongs to \(\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\). Thus every number of the system \(\mathfrak{d}\cdot\mathfrak{J}_{\mathfrak{E}}\) and hence also every number of the ideal \([\mathfrak{d}]_{\mathfrak{K}}\cdot\mathfrak{J}_{\mathfrak{E}}\) belongs to \(\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\), and we have an equation
\[[\mathfrak{d}]_{\mathfrak{K}}\cdot\mathfrak{J}_{\mathfrak{E}}=\mathfrak{G}'\cdot\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}.\]
where \(\mathfrak{G}'\) again denotes an integral ideal of \(\mathfrak{K}\). Multiplication by \(\mathfrak{D}\cdot\mathfrak{D}_{\mathfrak{k}}\) gives
\[\EqKey{en-eq-459-6}\mathfrak{D}_{\mathfrak{k}}\cdot[\mathfrak{d}]_{\mathfrak{K}}=\mathfrak{G}'\cdot\mathfrak{D}.\tag{6}\]
Comparison of \Go{en-eq-459-5}{(5)} and \Go{en-eq-459-6}{(6)} shows that equation \Go{en-eq-459-4}{(4)} is correct.

We can also carry over the developments of \Go{en-f-FR3-85}{pp. 85} ff. to the present situation. In particular, we take the number \(\theta\) introduced on \Go{en-f-FR3-159}{p. 159} to define the field \(\mathfrak{K}\) to be an integer. If now \(f(z)=0\) is the equation of degree \(n\) irreducible over \(\mathfrak{k}\) with leading coefficient \(1\) that \(\theta\) satisfies, we have the theorem: \emph{The partial different \(d_{\mathfrak{k}}(\theta)=f'(\theta)\) of every integer \(\theta\) of \(\mathfrak{K}\) is divisible by the partial different \(\mathfrak{D}_{\mathfrak{k}}\) of the field \(\mathfrak{K}\).} We prove this by adapting the calculation of \Go{en-f-FR3-86}{p. 86} to the present situation. All integers of the form
\[F(\theta)=\alpha_0+\alpha_1\theta+\alpha_2\theta^{2}+\cdots+\alpha_{n-1}\theta^{n-1}\tag{7}\]
with arbitrary integers \(\alpha\) of \(\mathfrak{k}\) form the ``partial ring'' \(\mathfrak{O}_{\mathfrak{k}}(\theta)\) of the field \(\mathfrak{K}\) belonging to \(\theta\). Repeating the calculation of \Go{en-f-FR3-86}{p. 86} then shows that we can express the product of any number of the ideal \(\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\) and the number different \(d_{\mathfrak{k}}(\theta)=f'(\theta)\) as a number of the ring \(\mathfrak{O}_{\mathfrak{k}}(\theta)\), so that it gives an integer. Thus the product \(f'(\theta)\cdot\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\) is an integral ideal. On the other hand, all the numbers of \(\mathfrak{K}\) that yield integral ideals on multiplication by \(\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\) form the ideal \(\mathfrak{D}_{\mathfrak{k}}\). Thus \NFolio{FR3}{168}\(f'(\theta)=d_{\mathfrak{k}}(\theta)\) does indeed belong to \(\mathfrak{D}_{\mathfrak{k}}\), as we wished to show\Fn{We can also prove the theorem that \(\mathfrak{D}_{\mathfrak{k}}\) is precisely the greatest common divisor of all the number differents \(d_{\mathfrak{k}}(\theta)\) (cf. \Go{en-f-FR3-89}{p. 89}).}. Accordingly we have an equation
\[[d_{\mathfrak{k}}(\theta)]_{\mathfrak{K}}=\mathfrak{F}\cdot\mathfrak{D}_{\mathfrak{k}}\tag{8}\]
where \(\mathfrak{F}\) is an integral ideal of \(\mathfrak{K}\) called the ``conductor'' of the ring \(\mathfrak{O}_{\mathfrak{k}}(\theta)\).

Take the norm \(N\) of the ideal on the right and left of \Go{en-eq-459-4}{(4)}, and expand the norm of the product on the right by rule \Go{en-eq-447-18}{(18)}, \Go{en-f-FR3-162}{p. 162}, in which \(\mathsf{N}\) is the norm for ideals of the field \(\mathfrak{k}\). Using a familiar rule, we find
\[N(\mathfrak{D})=\mathsf{N}\left(N_{\mathfrak{k}}(\mathfrak{D}_{\mathfrak{k}})\cdot N_{\mathfrak{k}}([\mathfrak{d}]_{\mathfrak{K}})\right)=\mathsf{N}\left(N_{\mathfrak{k}}(\mathfrak{D}_{\mathfrak{k}})\right)\cdot\mathsf{N}\left(N_{\mathfrak{k}}([\mathfrak{d}]_{\mathfrak{K}})\right).\]
To calculate the partial norm \(N_{\mathfrak{k}}([\mathfrak{d}]_{\mathfrak{K}})\), note that \(\mathfrak{d}\) is an ideal of \(\mathfrak{k}\) and that consequently the ideal \([\mathfrak{d}]_{\overline{\mathfrak{K}}}\) in the relatively Galois number field \(\overline{\mathfrak{K}}\) (cf. \Go{en-f-FR3-161}{p. 161}) equals its relatively conjugate ideals. We accordingly have
\[N_{\mathfrak{k}}([\mathfrak{d}]_{\mathfrak{K}})=\mathfrak{d}^{n}\]
and the last equation gives
\[N(\mathfrak{D})=\mathsf{N}\left(N_{\mathfrak{k}}(\mathfrak{D}_{\mathfrak{k}})\right)\cdot\left(\mathsf{N}(\mathfrak{d})\right)^{n}.\]
By \Go{en-eq-258-11}{(11)}, \Go{en-f-FR3-85}{p. 85}, the norms \(N(\mathfrak{D})\) and \(\mathsf{N}(\mathfrak{d})\) equal the absolute values of the discriminants or fundamental numbers \(\mathbf{D}\) and \(\mathbf{d}\) of the fields \(\mathfrak{K}\) and \(\mathfrak{k}\) respectively. In keeping with this we call the partial norm \(N_{\mathfrak{k}}(\mathfrak{D}_{\mathfrak{k}})\) of the partial different \(\mathfrak{D}_{\mathfrak{k}}\) the ``partial discriminant'' of the field \(\mathfrak{K}\) with respect to \(\mathfrak{k}\) and denote it by \(\mathbf{D}_{\mathfrak{k}}\):
\[N_{\mathfrak{k}}(\mathfrak{D}_{\mathfrak{k}})=\mathbf{D}_{\mathfrak{k}}.\tag{9}\]
We then have the theorem: \emph{The partial discriminant \(\mathbf{D}_{\mathfrak{k}}\) of \(\mathfrak{K}\) with respect to \(\mathfrak{k}\) is an ideal in \(\mathfrak{k}\), and the equation}
\[\EqKey{en-eq-461-10}|\mathbf{D}|=\mathsf{N}(\mathbf{D}_{\mathfrak{k}})\cdot|\mathbf{d}^{n}|\tag{10}\]
\emph{connects its norm with the fundamental numbers \(\mathbf{D}\) and \(\mathbf{d}\) of these two fields.}

We conclude our relative considerations with the following theorem generalizing a familiar earlier theorem: \emph{If a prime ideal \(\mathfrak{P}\) of \(\mathfrak{K}\) occurs to a power higher than the first in the corresponding prime ideal \(\mathfrak{p}\) of \(\mathfrak{k}\), then \(\mathfrak{P}\) is a divisor of the partial different \(\mathfrak{D}_{\mathfrak{k}}\) of the field \(\mathfrak{K}\).} For the proof we accordingly assume an equation
\[[\mathfrak{p}]_{\mathfrak{K}}=\mathfrak{P}^{e}\cdot\mathfrak{A},\quad e>1\tag{11}\]
with an ideal \(\mathfrak{A}\) coprime to \(\mathfrak{P}\). For any integer \(\mathsf{A}\) of \(\mathfrak{K}\) we have by \Go{en-eq-93-4}{(4)}, \Go{en-f-FR3-27}{p. 27},
\[S_{\mathfrak{k}}(\mathsf{A})^{p}\equiv S_{\mathfrak{k}}(\mathsf{A}^{p}) \pmod{p}\]
and hence also
\[S_{\mathfrak{k}}(\mathsf{A})^{p}\equiv S_{\mathfrak{k}}(\mathsf{A}^{p}) \pmod{\mathfrak{p}}\]
\NFolio{FR3}{169}where \(p\) is the rational prime belonging to the prime ideal \(\mathfrak{p}\). Now in particular let \(\mathsf{A}\) be any number of the ideal \(\mathfrak{P}^{e-1}\cdot\mathfrak{A}\). Then since \(e\geqq 2\), \(\mathsf{A}^{p}\) belongs to \([\mathfrak{p}]_{\mathfrak{K}}\), and so \(S_{\mathfrak{k}}(\mathsf{A}^{p})\) lies in \(\mathfrak{p}\). Thus \(S_{\mathfrak{k}}(\mathsf{A})^{p}\), and hence the number \(S_{\mathfrak{k}}(\mathsf{A})\) of \(\mathfrak{k}\), is divisible by the prime ideal \(\mathfrak{p}\):
\[\EqKey{en-eq-462-12}S_{\mathfrak{k}}(\mathsf{A})\equiv 0 \pmod{\mathfrak{p}}.\tag{12}\]
Now take an ideal \(\mathfrak{a}\) of \(\mathfrak{k}\) not divisible by \(\mathfrak{p}\), form the fractional ideal \(\frac{\mathfrak{a}}{\mathfrak{p}}\), and let \(\omega\) denote an arbitrary number of this ideal. Then \(\omega\cdot\mathfrak{p}\) is an integral ideal of \(\mathfrak{k}\), and so by \Go{en-eq-462-12}{(12)} the product
\[\omega\cdot S_{\mathfrak{k}}(\mathsf{A})=S_{\mathfrak{k}}(\omega\cdot\mathsf{A})\]
is an integer of \(\mathfrak{k}\), so that \(\omega\cdot\mathsf{A}\) belongs to \(\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\). Since \(\omega\) was taken arbitrarily from \(\frac{\mathfrak{a}}{\mathfrak{p}}\) and \(\mathsf{A}\) arbitrarily from \(\mathfrak{P}^{e-1}\cdot\mathfrak{A}\), all the numbers of the product\Fn{The considerations of \Go{en-f-FR3-160}{pp. 160} ff. carry over without difficulty to fractional ideals. In particular one shows the equality of \(\left[\frac{\mathfrak{a}}{\mathfrak{p}}\right]_{\mathfrak{K}}\) and \(\frac{[\mathfrak{a}]_{\mathfrak{K}}}{[\mathfrak{p}]_{\mathfrak{K}}}\).} of \(\left[\frac{\mathfrak{a}}{\mathfrak{p}}\right]_{\mathfrak{K}}\) and \(\mathfrak{P}^{e-1}\cdot\mathfrak{A}\), that is, of the ideal
\[\left[\frac{\mathfrak{a}}{\mathfrak{p}}\right]_{\mathfrak{K}}\cdot\mathfrak{P}^{e-1}\cdot\mathfrak{A}=\frac{[\mathfrak{a}]_{\mathfrak{K}}}{\mathfrak{P}^{e}\cdot\mathfrak{A}}\cdot\mathfrak{P}^{e-1}\cdot\mathfrak{A}=\frac{[\mathfrak{a}]_{\mathfrak{K}}}{\mathfrak{P}}\]
also belong to \(\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\). Thus in \(\mathfrak{K}\) there is an integral ideal \(\mathfrak{H}\) such that
\[\frac{[\mathfrak{a}]_{\mathfrak{K}}}{\mathfrak{P}}=\mathfrak{H}\cdot\mathfrak{J}_{\mathfrak{E}}^{(\mathfrak{k})}\]
Multiplying by \(\mathfrak{P}\cdot\mathfrak{D}_{\mathfrak{k}}\) we find
\[[\mathfrak{a}]_{\mathfrak{K}}\cdot\mathfrak{D}_{\mathfrak{k}}=\mathfrak{H}\cdot\mathfrak{P}\]
and since \([\mathfrak{a}]_{\mathfrak{K}}\) is coprime to \(\mathfrak{P}\), it follows, as we were to show, that \(\mathfrak{P}\) is a divisor of the partial different \(\mathfrak{D}_{\mathfrak{k}}\).

\Head{\SecKey{1.5-s5}\HeadMark{1.5-h463}{§ 5. Basic Facts About Galois Number Fields}§ 5. Basic Facts About Galois Number Fields.}
The theory of ``\Sp{Galois} number fields'' or ``normal fields'' (cf. \GoV{I}{en-f-FR1-366}{I, 366}) was developed by \Sp{Dedekind}\Fn{``Zur Theorie der Ideale.''\Qm{29} Göttinger Nachr. for 1894, p. 272.}\Qt{29}{``On the theory of ideals''} and independently by \Sp{Hilbert}\Fn{``Grundzüge einer Theorie des \Sp{Galois}schen Zahlkörpers.''\Qm{30} Göttinger Nachr. for 1894, p. 224.}\Qt{30}{``Outlines of a theory of the Galois number field''}. We will give here some account of a number field that is \Sp{Galois} with respect to the rational field \(\mathfrak{R}\), following for the most part the theory of \Sp{Hilbert}.

A field \(\mathfrak{K}=(\mathfrak{R},\theta)\) of degree \(n\) is called a ``\Sp{Galois} number field'' with respect to \(\mathfrak{R}\) if it coincides with its \(n\) conjugate fields. By \GoV{I}{en-f-FR1-369}{I, 369} ff. such a field of degree \(n\) admits \(n\) transformations into itself forming a group \(\mathfrak{G}_n\), the ``group of the \Sp{Galois} number field.'' The ``order'' of the group equals the degree \(n\) of the \NFolio{FR3}{170}field. As in \GoV{I}{en-f-FR1-270}{I, 270} ff., we denote the ``elements'' of \(\mathfrak{G}_n\) by the symbols \(S\), \(T\), \(U\), \(\cdots\), \(Z\). Each element and so each transformation of \(\mathfrak{K}\) into itself is fixed by the fact that it takes the primitive number \(\theta\) we used to define the field into a particular one of the \(n\) conjugates of \(\theta\)\Fn{Thus we can represent \(\mathfrak{G}_n\) as a group of rational transformations of \(\theta\) or again as a ``permutation group'' of the \(n\) conjugates \(\theta^{(0)}=\theta\), \(\theta^{(1)}\), \(\theta^{(2)}\), \(\cdots\), \(\theta^{(n-1)}\).}. It is natural to expect that in the group \(\mathfrak{G}_n\) we have a valuable aid also for the arithmetic theory of the \Sp{Galois} number field \(\mathfrak{K}\).

To begin with, it is clear that we can put the divisors of the group \(\mathfrak{G}_n\) and the divisors of the field \(\mathfrak{K}\) in correspondence. We will distinguish them as ``group divisors'' and ``field divisors.'' Let \(\mathfrak{G}_{\mu}\) be any group divisor of order \(\mu\) and hence of index \(m=\frac{n}{\mu}\). By \GoV{I}{en-f-FR1-378}{I, 378} we can then specify in \(\mathfrak{K}\) a number \(\eta\) belonging to \(\mathfrak{G}_{\mu}\) that is taken into itself by all the transformations of \(\mathfrak{G}_{\mu}\) and by these alone. Here \(\eta\) is a solution of an equation of degree \(m\) with rational coefficients, and in \(\mathfrak{k}=(\mathfrak{R},\eta)\) we have the field divisor belonging to the group divisor \(\mathfrak{G}_{\mu}\). Whenever \(\mu>1\), we have in \(\eta\) an imprimitive number of \(\mathfrak{K}\), and then \(\mathfrak{k}\) is a proper divisor of \(\mathfrak{K}\). If on the other hand \(\mathfrak{k}\) is any divisor of \(\mathfrak{K}\) and \(m\) is the degree of \(\mathfrak{k}\), then \(\mu=\frac{n}{m}\) is a rational integer, and \(\mu\) is the degree of \(\mathfrak{K}\) with respect to \(\mathfrak{k}\). If \(\eta\) is a primitive number of \(\mathfrak{k}\), then among the \(n=m\cdot\mu\) conjugates of \(\eta\) in \(\mathfrak{K}\) each occurs \(\mu\) times, and in particular the \(\mu\) transformations of \(\mathfrak{G}_n\) that take \(\eta\) into itself form a divisor \(\mathfrak{G}_{\mu}\) associated as group divisor with the field divisor \(\mathfrak{k}\).

The following observation holds for any field \(\mathfrak{K}\). Every rational relation among numbers of \(\mathfrak{K}\) remains true if we replace all the numbers occurring in it by the corresponding numbers of a field \(\mathfrak{K}'\) conjugate to \(\mathfrak{K}\). It follows readily that to an ideal \(\mathfrak{a}\) of \(\mathfrak{K}\) there always corresponds in turn an ideal \(\mathfrak{a}'\) of \(\mathfrak{K}'\) if we replace each number of \(\mathfrak{a}\) by its conjugate in \(\mathfrak{K}'\). Further, if the numbers of an ideal \(\mathfrak{b}\) belong to \(\mathfrak{a}\), so that \(\mathfrak{b}\) is divisible by \(\mathfrak{a}\), then the corresponding ideal \(\mathfrak{b}'\) in \(\mathfrak{K}'\) is also divisible by \(\mathfrak{a}'\). Thus the conjugate of a prime ideal of \(\mathfrak{K}\) is again a prime ideal of \(\mathfrak{K}'\). It follows even from the first definition of the norm that two conjugate ideals \(\mathfrak{a}\) and \(\mathfrak{a}'\) always have equal norms. For the division of all the integers of \(\mathfrak{K}\) into \(N(\mathfrak{a})\) incongruent number classes \(\mkern-8mu\mon{\mathfrak{a}}\) carries over to the corresponding division into classes of the integers of \(\mathfrak{K}'\mon{\mathfrak{a}'}\).

We return to our \Sp{Galois} number field \(\mathfrak{K}\) and let \(\mathfrak{A}\) denote any ideal of \(\mathfrak{K}\). What we have said about the norm \(N(\mathfrak{A})\) then also follows at once from the theorems of \Go{en-f-FR3-161}{pp. 161} ff. if we take \(N(\mathfrak{A})\) \NFolio{FR3}{171}as the ``partial norm'' of \(\mathfrak{A}\) with respect to the rational field \(\mathfrak{R}\). All \(n\) conjugate ideals \(\mathfrak{A}^{(1)}=\mathfrak{A}\), \(\mathfrak{A}^{(2)}\), \(\cdots\), \(\mathfrak{A}^{(n)}\) are then contained in \(\mathfrak{K}\), and their product
\[\EqKey{en-eq-468-1}N_{\mathfrak{R}}(\mathfrak{A})=\mathfrak{A}^{(1)}\cdot\mathfrak{A}^{(2)}\cdots\mathfrak{A}^{(n)}\tag{1}\]
is an ideal of \(\mathfrak{K}\) stemming from \(\mathfrak{R}\), hence a principal ideal \([N(\mathfrak{A})]\) with a rational integer \(N(\mathfrak{A})\) that we can take to be positive. Here the equality of the norms of conjugate ideals is then a matter of course.

Now in particular let \(\mathfrak{P}\) be a prime ideal of the \Sp{Galois} number field \(\mathfrak{K}\). Among the \(n\) ideals \(\mathfrak{P}^{(1)}=\mathfrak{P}\), \(\mathfrak{P}^{(2)}\), \(\cdots\), \(\mathfrak{P}^{(n)}\) conjugate to \(\mathfrak{P}\) suppose that \(\varkappa\) in all coincide with \(\mathfrak{P}\). Then clearly the \(\varkappa\) transformations of the group \(\mathfrak{G}_n\) that take \(\mathfrak{P}\) into itself give a divisor \(\mathfrak{G}_{\varkappa}\) of order \(\varkappa\) of \(\mathfrak{G}_n\). Following \Sp{Hilbert}, we call this divisor \(\mathfrak{G}_{\varkappa}\) the ``decomposition group'' of the prime ideal \(\mathfrak{P}\). Let its transformations be denoted by \(Z_0\), \(Z_1\), \(\cdots\), \(Z_{\varkappa-1}\) and let us again denote the index of the divisor \(\mathfrak{G}_{\varkappa}\) by \(m=\frac{n}{\varkappa}\). From the splitting of \(\mathfrak{G}_n\) into \(m\) cosets corresponding to the divisor \(\mathfrak{G}_{\varkappa}\) it follows that among the \(n\) prime ideals \(\mathfrak{P}^{(1)}\), \(\mathfrak{P}^{(2)}\), \(\cdots\), \(\mathfrak{P}^{(n)}\) each occurs \(\varkappa\) times. Thus only \(m\) distinct ones occur among them. We put these first and so call them \(\mathfrak{P}^{(1)}\), \(\mathfrak{P}^{(2)}\), \(\cdots\), \(\mathfrak{P}^{(m)}\). Equation \Go{en-eq-468-1}{(1)} then reads, in particular for \(\mathfrak{P}\), if the degree of this prime ideal equals \(g\) and \(p\) is the rational prime belonging to \(\mathfrak{P}\),
\[[p^{g}]=(\mathfrak{P}^{(1)}\cdot\mathfrak{P}^{(2)}\cdots\mathfrak{P}^{(m)})^{\varkappa}.\tag{2}\]

This shows that \(\varkappa\) is divisible by \(g\). Writing
\[\EqKey{en-eq-470-3}\varkappa=g\cdot\lambda'\tag{3}\]
we see that \(\lambda'\) is a rational integer and find the following decomposition of the principal ideal \([p]\), or for short of the prime \(p\), in the \Sp{Galois} number field:
\[p=(\mathfrak{P}^{(1)}\cdot\mathfrak{P}^{(2)}\cdots\mathfrak{P}^{(m)})^{\lambda'}\tag{4}\]
Thus each of the \(m\) distinct prime ideals \(\mathfrak{P}\) divides \(p\) to the same power\Fn{The exponent \(\lambda'\) is \(>1\) only if \(p\) divides the discriminant of the field (cf. \Go{en-f-FR3-119}{p. 119}).}.

We define a second group divisor belonging to the prime ideal \(\mathfrak{P}\) as follows. All transformations \(T\) of \(\mathfrak{G}_n\) that always transform an arbitrary integer \(\mathsf{A}\) of \(\mathfrak{K}\) into a number \(T(\mathsf{A})\) congruent to \(\mathsf{A}\) \(\mkern-8mu\mon{\mathfrak{P}}\),
\[T(\mathsf{A})\equiv\mathsf{A} \pmod{\mathfrak{P}}\tag{5}\]
clearly form a group by themselves. If \(\lambda\) is its order, we arrive at a divisor \(\mathfrak{G}_{\lambda}\) of \(\mathfrak{G}_n\) that, following \Sp{Hilbert}, we call the ``inertia group'' of the prime ideal \(\mathfrak{P}\). Let us denote the elements of the inertia group \(\mathfrak{G}_{\lambda}\) by \(T_0\), \(T_1\), \(\cdots\), \(T_{\lambda-1}\).

\NFolio{FR3}{172}The field divisors belonging to the group divisors \(\mathfrak{G}_{\varkappa}\) and \(\mathfrak{G}_{\lambda}\) are called the ``decomposition field'' and the ``inertia field'' of the prime ideal \(\mathfrak{P}\). Their degrees are \(\frac{n}{\varkappa}\) and \(\frac{n}{\lambda}\) respectively.

\Head{\SecKey{1.5-s6}\HeadMark{1.5-h473}{§ 6. The Inertia Group as a Normal Divisor of the Decomposition Group}§ 6. The Inertia Group as a Normal Divisor of the Decomposition Group.}
To clarify the relations of the inertia group \(\mathfrak{G}_{\lambda}\) to the decomposition group \(\mathfrak{G}_{\varkappa}\) of a prime ideal \(\mathfrak{P}\) of our \Sp{Galois} number field \(\mathfrak{K}\), let \(\gamma\) denote a ``primitive root'' of the prime ideal \(\mathfrak{P}\) of \(\mathfrak{K}\) in the sense of \Go{en-f-FR3-36}{p. 36}. Thus the integer \(\gamma\) satisfies the congruence
\[\EqKey{en-eq-474-1}\gamma^{p^{g}-1}\equiv 1 \pmod{\mathfrak{P}}\tag{1}\]
where we use \(g\) and \(p\) in the sense of \Go{en-1.5-s5}{§ 5}. The \((p^{g}-1)\) numbers \(\gamma^{0}=1\), \(\gamma\), \(\gamma^{2}\), \(\cdots\), \(\gamma^{p^{g}-2}\) are pairwise incongruent \(\mkern-8mu\mon{\mathfrak{P}}\) and can serve as representatives of all \(\varphi(\mathfrak{P})=p^{g}-1\) number classes coprime to \(\mathfrak{P}\). In place of a number \(\gamma\) first chosen we can also choose any number congruent to \(\gamma\) \(\mkern-8mu\mon{\mathfrak{P}}\) as primitive root. We may and shall therefore choose \(\gamma\) from the outset so that this integer is divisible by all the \((m-1)\) prime ideal divisors of the rational prime \(p\) that differ from \(\mathfrak{P}\).

It is now easy to show first \emph{that the inertia group \(\mathfrak{G}_{\lambda}\) is a divisor of the decomposition group \(\mathfrak{G}_{\varkappa}\).} For let \(T\) be any transformation in \(\mathfrak{G}_{\lambda}\) and \(\mathsf{B}\) any number of \(\mathfrak{P}\). Since the group \(\mathfrak{G}_{\lambda}\) contains \(T^{-1}\) as well as \(T\), we have by the definition of the inertia group
\[\mathsf{B}'=T^{-1}(\mathsf{B})\equiv\mathsf{B}\equiv 0 \pmod{\mathfrak{P}}\]
so that \(\mathsf{B}'\) too belongs to \(\mathfrak{P}\). Thus \(\mathsf{B}=T(\mathsf{B}')\) belongs to \(T(\mathfrak{P})=\mathfrak{P}'\), and since \(\mathsf{B}\) was any number of \(\mathfrak{P}\), \(\mathfrak{P}\) is contained in \(\mathfrak{P}'\). Now since \(\mathfrak{P}\) is a prime ideal and \(\mathfrak{P}'\) differs from the unit ideal, we have \(\mathfrak{P}=\mathfrak{P}'\), so that the transformation \(T\) taken arbitrarily from \(\mathfrak{G}_{\lambda}\) satisfies the equation \(T(\mathfrak{P})=\mathfrak{P}\) and thus belongs to \(\mathfrak{G}_{\varkappa}\), as we wished to show.

Let the primitive root \(\gamma\) of \(\mathfrak{P}\) chosen above satisfy, as an integer of \(\mathfrak{K}\), the equation \(f(z)=0\) of degree \(n\) with integer coefficients and leading coefficient \(1\), whose roots are all the \(n\) conjugates \(\gamma\), \(\gamma'\), \(\gamma''\), \(\cdots\), \(\gamma^{(n-1)}\) of \(\gamma\). Thus we have
\[\EqKey{en-eq-476-2}f(z)=(z-\gamma)(z-\gamma')(z-\gamma'')\cdots(z-\gamma^{(n-1)}).\tag{2}\]
Accordingly the integer \(\gamma\) also satisfies the congruence of degree \(n\)
\[f(z)\equiv 0 \pmod{\mathfrak{P}}\]
with rational integer coefficients. Raising to the \(p\)th power and applying \Sp{Fermat}'s theorem from the theory of rational numbers, we conclude, as on \Go{en-f-FR3-27}{pp. 27} ff., that \(\gamma\) also satisfies the congruence
\[f(z^{p})\equiv 0 \pmod{\mathfrak{P}}\]
which, written out in full by \Go{en-eq-476-2}{(2)}, gives the result
\[(\gamma^{p}-\gamma)(\gamma^{p}-\gamma')(\gamma^{p}-\gamma'')\cdots(\gamma^{p}-\gamma^{(n-1)})\equiv 0 \pmod{\mathfrak{P}}.\tag{3}\]
\NFolio{FR3}{173}Here on the left we have a product of \(n\) integers of \(\mathfrak{K}\). Since \(\mathfrak{P}\) is a prime ideal, at least one of the \(n\) factors is divisible by \(\mathfrak{P}\). \emph{Thus there is at least one transformation \(S\) in the group \(\mathfrak{G}_n\) such that \(S(\gamma)\mon{\mathfrak{P}}\) is congruent to \(\gamma^{p}\):}
\[\EqKey{en-eq-476-4}S(\gamma)\equiv\gamma^{p} \pmod{\mathfrak{P}}.\tag{4}\]

The transformation \(S\) belongs to the decomposition group \(\mathfrak{G}_{\varkappa}\). For if this were not so, \(S^{-1}\) would not belong to \(\mathfrak{G}_{\varkappa}\) either, and then \(S^{-1}(\mathfrak{P})\) would be an ideal conjugate to \(\mathfrak{P}\) but distinct from \(\mathfrak{P}\), so that the primitive root \(\gamma\) of \(\mathfrak{P}\), by the way we chose it, would be divisible by \(S^{-1}(\mathfrak{P})\). But then \(S(\gamma)\) and consequently, by \Go{en-eq-476-4}{(4)}, \(\gamma^{p}\) and so \(\gamma\) itself would be divisible by \(\mathfrak{P}\), which is not the case. Thus \(S\) is a transformation \(Z\) of \(\mathfrak{G}_{\varkappa}\) and we write in place of \Go{en-eq-476-4}{(4)}
\[\EqKey{en-eq-477-5}Z(\gamma)\equiv\gamma^{p} \pmod{\mathfrak{P}}.\tag{5}\]
If we apply the transformation \(Z\) a second time to the number \(\left(Z(\gamma)-\gamma^{p}\right)\) belonging to \(\mathfrak{P}\), we again get a number of \(\mathfrak{P}\). We find
\[Z^{2}(\gamma)\equiv Z(\gamma^{p})\equiv\left(Z(\gamma)\right)^{p}\equiv(\gamma^{p})^{p}\equiv\gamma^{p^{2}} \pmod{\mathfrak{P}}\]
and by repeating the same procedure we arrive in general at the congruences
\[\EqKey{en-eq-477-6}Z^{\nu}(\gamma)\equiv\gamma^{p^{\nu}} \pmod{\mathfrak{P}},\quad \nu=1,2,3,\cdots,g.\tag{6}\]
From the last of these congruences we have by \Go{en-eq-474-1}{(1)}
\[\EqKey{en-eq-477-7}Z^{g}(\gamma)\equiv\gamma \pmod{\mathfrak{P}}.\tag{7}\]

Since \(\gamma\) is a primitive root of \(\mathfrak{P}\), every integer \(\mathsf{A}\) of \(\mathfrak{K}\) not divisible by \(\mathfrak{P}\) can be written in the form
\[\mathsf{A}=\gamma^{l}+\mathsf{B}\]
where \(l\) is a nonnegative rational integer and \(\mathsf{B}\) denotes a number of \(\mathfrak{P}\). Using \Go{en-eq-477-7}{(7)}, we find
\[Z^{g}(\mathsf{A})=Z^{g}(\gamma^{l})+Z^{g}(\mathsf{B})\equiv\gamma^{l}+\mathsf{B}\equiv\mathsf{A} \pmod{\mathfrak{P}}.\]
Since here we may even take for \(\mathsf{A}\) any number of \(\mathfrak{K}\), the following theorem is established: \emph{The power \(Z^{g}\) of the transformation \(Z\) is a transformation \(T\) of the inertia group \(\mathfrak{G}_{\lambda}\), while the preceding powers \(Z\), \(Z^{2}\), \(\cdots\), \(Z^{g-1}\) do not yet belong to the group \(\mathfrak{G}_{\lambda}\).} The second part of the theorem follows from the fact that the right-hand sides of \Go{en-eq-477-6}{(6)} for \(\nu=1\), \(2\), \(3\), \(\cdots\), \(g-1\) are not congruent to \(\gamma\mon{\mathfrak{P}}\).

Since any transformation \(T\) of the inertia group also belongs to the decomposition group, \Go{en-eq-477-5}{(5)} and the meaning of the inertia group give
\[T\cdot Z(\gamma)\equiv T(\gamma^{p})\equiv\gamma^{p} \pmod{\mathfrak{P}}.\]
Since \(Z^{-1}\) too belongs to the decomposition group, this gives, on using \Go{en-eq-477-5}{(5)} once more,
\[Z^{-1}\cdot T\cdot Z(\gamma)\equiv Z^{-1}(\gamma^{p})\equiv\gamma \pmod{\mathfrak{P}}\]
hence also for every power of \(\gamma\)
\[Z^{-1}\cdot T\cdot Z(\gamma^{l})\equiv\gamma^{l} \pmod{\mathfrak{P}}.\]
\NFolio{FR3}{174}Any integer \(\mathsf{A}\) of \(\mathfrak{K}\) not divisible by \(\mathfrak{P}\) is congruent \(\mkern-8mu\mon{\mathfrak{P}}\) to a power \(\gamma^{l}\). Thus from the last congruence we find
\[\EqKey{en-eq-479-8}Z^{-1}\cdot T\cdot Z(\mathsf{A})\equiv\mathsf{A} \pmod{\mathfrak{P}}\tag{8}\]
a congruence that also holds for all numbers divisible by \(\mathfrak{P}\) and hence for all integers of \(\mathfrak{K}\). This gives us the following theorem: \emph{Whenever \(T\) belongs to the inertia group \(\mathfrak{G}_{\lambda}\), so too does \(Z^{-1}\cdot T\cdot Z\), where \(Z\) denotes the particular transformation of the decomposition group occurring in \Go{en-eq-477-5}{(5)}.}

Let us pause for the following observation on the primitive root \(\gamma\) of \(\mathfrak{P}\). To begin with, \(\gamma\) is a root of the congruence
\[x^{p^{g}-1}-1\equiv 0 \pmod{\mathfrak{P}}\]
which, however, is reducible. Let
\[\EqKey{en-eq-480-9}F(x)\equiv 0 \pmod{\mathfrak{P}}\tag{9}\]
be a congruence of lowest degree with rational integer coefficients and leading coefficient \(1\) that \(\gamma\) satisfies. Raising to the \(p\)th power, we find in the familiar way that the \(g\) powers
\[\gamma,\gamma^{p},\gamma^{p^{2}},\gamma^{p^{3}},\cdots,\gamma^{p^{g-1}}\]
satisfy congruence \Go{en-eq-480-9}{(9)} and are pairwise incongruent \(\mkern-8mu\mon{\mathfrak{P}}\). Thus by a theorem on \Go{en-f-FR3-33}{p. 33} the degree \(g'\) of the congruence \Go{en-eq-480-9}{(9)} is at least \(g\). Every integer \(\mathsf{A}\) of \(\mathfrak{K}\) not divisible by \(\mathfrak{P}\) is congruent \(\mkern-8mu\mon{\mathfrak{P}}\) to a power of \(\gamma\). Thus for \(\mathsf{A}\) we can, if necessary by using once or repeatedly the congruence \(F(\gamma)\equiv 0 \pmod{\mathfrak{P}}\) in which the leading term \(\gamma^{g'}\) has coefficient \(1\), give a congruence
\[\EqKey{en-eq-480-10}\mathsf{A}\equiv a_0+a_1\gamma+a_2\gamma^{2}+\cdots+a_{g'-1}\gamma^{g'-1}\quad (\text{mod }\mathfrak{P})\tag{10}\]
in which the coefficients \(a\) are rational integers. We can also apply this representation to numbers divisible by \(\mathfrak{P}\) and hence to all integers \(\mathsf{A}\) of \(\mathfrak{K}\). For if \(\mathsf{A}\equiv 0 \pmod{\mathfrak{P}}\), all the \(a\) vanish. In \Go{en-eq-480-10}{(10)} of course we suppose the \(a\) reduced \(\mkern-8mu\mon{p}\) to their least nonnegative residues. But then the representation \Go{en-eq-480-10}{(10)} of each number \(\mathsf{A}\) is also uniquely determined. For if
\[\mathsf{A}\equiv a_0'+a_1'\gamma+a_2'\gamma^{2}+\cdots+a_{g'-1}'\gamma^{g'-1} \pmod{\mathfrak{P}}\]
too were a representation of \(\mathsf{A}\) not identically congruent to \Go{en-eq-480-10}{(10)}, we should have for \(\gamma\) a nonidentical congruence
\[(a_0-a_0')+(a_1-a_1')\gamma+\cdots+(a_{g'-1}-a_{g'-1}')\gamma^{g'-1}\equiv 0 \pmod{\mathfrak{P}}\]
of degree \(<g'\), which is not the case. If on the right of \Go{en-eq-480-10}{(10)} we let the \(a\) run independently through systems of residues \(\mkern-8mu\mon{p}\), we get \(p^{g'}\) incongruent numbers \(\mathsf{A}\). Thus \(g'\) is at most equal to \(g\). We have thus established that \(g'=g\): \emph{The congruence \Go{en-eq-480-9}{(9)} of lowest degree with rational integer coefficients that \(\gamma\) satisfies has degree \(g\). It has the \(g\) incongruent roots}
\[\EqKey{en-eq-480-11}\gamma,\gamma^{p},\gamma^{p^{2}},\cdots,\gamma^{p^{g-1}}.\tag{11}\]

\NFolio{FR3}{175}Now let \(Z'\) be any transformation of the decomposition group \(\mathfrak{G}_{\varkappa}\). Since the number \(F(\gamma)\) belongs to \(\mathfrak{P}\), so does the number \(Z'\left(F(\gamma)\right)\). But now
\[Z'\left(F(\gamma)\right)=F\left(Z'(\gamma)\right)\]
for the coefficients of the function \(F(x)\) are rational and \(Z'\) leaves each of them fixed. Accordingly we have the congruence
\[F\left(Z'(\gamma)\right)\equiv 0 \pmod{\mathfrak{P}}\]
so that \(Z'(\gamma)\) is congruent \(\mkern-8mu\mon{\mathfrak{P}}\) to one of the solutions \Go{en-eq-480-11}{(11)} of congruence \Go{en-eq-480-9}{(9)}. Thus for any \(Z'\) in \(\mathfrak{G}_{\varkappa}\) we have
\[Z'(\gamma)\equiv\gamma^{p^{\nu}} \pmod{\mathfrak{P}}\tag{12}\]
where \(\nu\) is one of the numbers \(0\), \(1\), \(2\), \(\cdots\), \(g-1\). By \Go{en-eq-477-6}{(6)} it follows further that
\[Z'(\gamma)\equiv Z^{\nu}(\gamma) \pmod{\mathfrak{P}}\]
and hence, since \(Z^{-1}\) takes \(\mathfrak{P}\) into itself,
\[Z^{-\nu}\cdot Z'(\gamma)\equiv\gamma \pmod{\mathfrak{P}}\]
so also for every power \(\gamma^{l}\) of \(\gamma\)
\[Z^{-\nu}\cdot Z'(\gamma^{l})\equiv\gamma^{l} \pmod{\mathfrak{P}}\]
and finally, if \(\mathsf{B}\) is any number of \(\mathfrak{P}\),
\[Z^{-\nu}\cdot Z'(\gamma^{l}+\mathsf{B})\equiv\gamma^{l}+\mathsf{B} \pmod{\mathfrak{P}}.\]
But every integer \(\mathsf{A}\) of \(\mathfrak{K}\) not divisible by \(\mathfrak{P}\) can be written in the form \((\gamma^{l}+\mathsf{B})\). Thus for every such number \(\mathsf{A}\) we have
\[Z^{-\nu}\cdot Z'(\mathsf{A})\equiv\mathsf{A} \pmod{\mathfrak{P}}\tag{13}\]
and it is evident from the meaning of the decomposition group \(\mathfrak{G}_{\varkappa}\) that this congruence holds also for all numbers \(\mathsf{A}\) of \(\mathfrak{P}\), hence for all integers of \(\mathfrak{K}\) whatever. Thus \(Z^{-\nu}\cdot Z'\) is a transformation \(T\) of the inertia group \(\mathfrak{G}_{\lambda}\). For each transformation \(Z'\) of \(\mathfrak{G}_{\varkappa}\) there is therefore an exponent \(\nu\) in the sequence \(\nu=0\), \(1\), \(2\), \(\cdots\), \((g-1)\) such that we have the equation
\[Z'=Z^{\nu}\cdot T\]
On the other hand, by \Go{en-eq-477-6}{(6)} no two of the \(g\) cosets
\[\mathfrak{G}_{\lambda},Z\cdot\mathfrak{G}_{\lambda},Z^{2}\cdot\mathfrak{G}_{\lambda},\cdots,Z^{g-1}\cdot\mathfrak{G}_{\lambda}\tag{14}\]
have a transformation in common. Together they exhaust the decomposition group exactly. Taking into account the fact \(Z^{-1}\cdot\mathfrak{G}_{\lambda}\cdot Z=\mathfrak{G}_{\lambda}\) already established from \Go{en-eq-479-8}{(8)}, we have the theorem: \emph{The inertia group \(\mathfrak{G}_{\lambda}\) is a ``normal divisor'' of index \(g\) of the decomposition group \(\mathfrak{G}_{\varkappa}\) of the prime ideal \(\mathfrak{P}\), and the quotient group or complement \(\mathfrak{G}_{\varkappa}/\mathfrak{G}_{\lambda}\)} (cf. \GoV{I}{en-f-FR1-276}{I, 276}) \emph{is a ``cyclic group'' of order \(g\).} Incidentally, from
\[\EqKey{en-eq-481-15}\varkappa=g\cdot\lambda\tag{15}\]
it follows that the number \(\lambda'\) introduced in \Go{en-eq-470-3}{(3)}, \Go{en-f-FR3-171}{p. 171}, equals \(\lambda\). Thus the decomposition of the rational prime \(p\) in the \Sp{Galois} number field \(\mathfrak{K}\) is
\[\EqKey{en-eq-481-16}p=(\mathfrak{P}^{(1)}\cdot\mathfrak{P}^{(2)}\cdots\mathfrak{P}^{(m)})^{\lambda}\tag{16}\]
\NFolio{FR3}{176}where the \(m=\frac{n}{\varkappa}\) distinct prime ideals \(\mathfrak{P}\) are of degree \(g\) and \(\lambda=\frac{\varkappa}{g}\) denotes the order of the inertia group\Fn{If \(p\) is not a divisor of the discriminant, then we always have \(\lambda=1\) from the outset, so that even the inertia group coincides with \(\mathfrak{G}_1\).}.

\Head{\SecKey{1.5-s7}\HeadMark{1.5-h482}{§ 7. Divisors of p in the Decomposition Field}§ 7. Divisors of \(p\) in the Decomposition Field.}
If \(\mathfrak{k}\) is the decomposition field of the prime ideal \(\mathfrak{P}\) of \(\mathfrak{K}\), then \(\mathfrak{K}\) has degree \(\varkappa\) with respect to \(\mathfrak{k}\), and the ideals of \(\mathfrak{K}\) relatively conjugate to \(\mathfrak{P}\) are all equal to \(\mathfrak{P}\). By \Go{en-eq-444-15}{(15)}, \Go{en-f-FR3-162}{p. 162}, the partial norm \(N_{\mathfrak{k}}(\mathfrak{P})\) is given by
\[N_{\mathfrak{k}}(\mathfrak{P})=\mathfrak{D}(\mathfrak{P}^{\varkappa},\mathfrak{k})\tag{1}\]
Thus \(\mathfrak{P}^{\varkappa}\) is an ideal of \(\mathfrak{K}\) stemming from \(\mathfrak{k}\), and its stem is the ideal \(N_{\mathfrak{k}}(\mathfrak{P})\). By \Go{en-eq-453-8}{(8)}, \Go{en-f-FR3-164}{p. 164}, the intersection
\[\EqKey{en-eq-483-2}\mathfrak{D}(\mathfrak{P},\mathfrak{k})=\mathfrak{p}\tag{2}\]
is the prime ideal of \(\mathfrak{k}\) belonging to \(\mathfrak{P}\). Since all the numbers of \(\mathfrak{D}(\mathfrak{P}^{\varkappa},\mathfrak{k})\) are contained in \(\mathfrak{D}(\mathfrak{P},\mathfrak{k})=\mathfrak{p}\), all the numbers of \(\mathfrak{P}^{\varkappa}\) also belong to the ideal \([\mathfrak{p}]_{\mathfrak{K}}\), that is, \(\mathfrak{P}^{\varkappa}\) is divisible by \([\mathfrak{p}]_{\mathfrak{K}}\). Now every divisor in \(\mathfrak{K}\) of the prime ideal power \(\mathfrak{P}^{\varkappa}\) is again a power \(\mathfrak{P}^{e}\) with \(e\leqq\varkappa\), so that
\[\EqKey{en-eq-483-3}[\mathfrak{p}]_{\mathfrak{K}}=\mathfrak{P}^{e},\quad e\leqq\varkappa.\tag{3}\]

If \(g'\) is the relative degree of \(\mathfrak{P}\) with respect to \(\mathfrak{k}\) and \(g''\) the degree of \(\mathfrak{p}\) as a prime ideal of \(\mathfrak{k}\), then \Go{en-eq-452-7}{(7)}, \Go{en-f-FR3-164}{p. 164}, and \Go{en-eq-454-9}{(9)}, \Go{en-f-FR3-165}{p. 165}, give the equations
\[\EqKey{en-eq-484-4}eg'=\varkappa,\quad g'\cdot g''=g.\tag{4}\]

To calculate \(e\), \(g'\), and \(g''\), consider the following. If \(Z\) is the transformation of the decomposition group \(\mathfrak{G}_{\varkappa}\) so denoted in \Go{en-eq-477-5}{(5)}, \Go{en-f-FR3-173}{p. 173}, we wish to find how many integers \(\mathsf{A}\) of \(\mathfrak{K}\), incongruent \(\mkern-8mu\mon{\mathfrak{P}}\) and not divisible by \(\mathfrak{P}\), satisfy the congruence \(Z(\mathsf{A})\equiv\mathsf{A} \pmod{\mathfrak{P}}\). We can put each such \(\mathsf{A}\) congruent \(\mkern-8mu\mon{\mathfrak{P}}\) to a power of the primitive root \(\gamma\) of \(\mathfrak{P}\),
\[\EqKey{en-eq-485-5}\mathsf{A}\equiv\gamma^{h} \pmod{\mathfrak{P}},\quad h=0,1,2,\cdots,p^{g}-2.\tag{5}\]
Since by \Go{en-eq-477-5}{(5)}, \Go{en-f-FR3-173}{p. 173},
\[Z(\mathsf{A})\equiv Z(\gamma^{h})\equiv\left(Z(\gamma)\right)^{h}\equiv\gamma^{ph} \pmod{\mathfrak{P}}\]
the question is how many of the numbers \(h\) in the sequence given in \Go{en-eq-485-5}{(5)} satisfy the congruence
\[ph\equiv h,\quad (p-1)h\equiv 0 \pmod{p^{g}-1}\]
They are the numbers \(h\) divisible by \((1+p+p^{2}+\cdots+p^{g-1})\), and there are exactly \((p-1)\) of them. Such a system of numbers \(\mathsf{A}\) incongruent \(\mkern-8mu\mon{\mathfrak{P}}\) is supplied by the \((p-1)\) rational integers \NFolio{FR3}{177}\(1\), \(2\), \(3\), \(\cdots\), \((p-1)\). The numbers \(\mathsf{A}\) of \(\mathfrak{K}\) not divisible by \(\mathfrak{P}\) that satisfy the congruence \(Z(\mathsf{A})\equiv\mathsf{A} \pmod{\mathfrak{P}}\) are those integers of the field \(\mathfrak{K}\) that belong to the \((p-1)\) number classes \(\mkern-8mu\mon{\mathfrak{P}}\) representable by the rational integers \(1\), \(2\), \(\cdots\), \((p-1)\).

But now every integer \(\alpha\) of the decomposition field \(\mathfrak{k}\) of course satisfies the congruence \(Z(\alpha)\equiv\alpha \pmod{\mathfrak{P}}\). Here we may also include the numbers \(\alpha\) divisible by \(\mathfrak{P}\) and hence by \(\mathfrak{p}\) and thus state the theorem that every integer \(\alpha\) of the decomposition field \(\mathfrak{k}\) is congruent \(\mkern-8mu\mon{\mathfrak{P}}\) to a rational integer \(a\) of the sequence \(0\), \(1\), \(2\), \(\cdots\), \(p-1\). Since \(\alpha-a\equiv 0 \pmod{\mathfrak{P}}\) immediately implies \(\alpha\equiv a \pmod{\mathfrak{p}}\), every integer \(\alpha\) of \(\mathfrak{k}\mon{\mathfrak{p}}\) is congruent to a rational integer \(a=0\), \(1\), \(2\), \(\cdots\), \((p-1)\). Thus we have in all \(p\mon{\mathfrak{p}}\) incongruent number classes in \(\mathfrak{k}\), so that \(\mathfrak{p}\) is a prime ideal of the ``first'' degree of \(\mathfrak{k}\) and hence \(g''=1\).

Equations \Go{en-eq-484-4}{(4)}, \Go{en-f-FR3-176}{p. 176}, and \Go{en-eq-481-15}{(15)}, \Go{en-f-FR3-175}{p. 175}, now give
\[g''=1,\quad g'=g,\quad e=\lambda\tag{6}\]
where \(\lambda\) is the order of the inertia group of the prime ideal \(\mathfrak{P}\) Equation \Go{en-eq-483-3}{(3)} reads more precisely
\[\EqKey{en-eq-487-7}[\mathfrak{p}]_{\mathfrak{K}}=\mathfrak{P}^{\lambda}.\tag{7}\]
If we set the ideal denoted in the preceding section by \(\mathfrak{P}^{(1)}\) equal to \(\mathfrak{P}\) and write
\[\mathfrak{P}^{(2)}\cdot\mathfrak{P}^{(3)}\cdots\mathfrak{P}^{(m)}=\mathfrak{Q}\tag{8}\]
then \(\mathfrak{Q}\) is an ideal of \(\mathfrak{K}\) not divisible by \(\mathfrak{P}^{(1)}\). But \Go{en-eq-481-16}{(16)}, \Go{en-f-FR3-175}{p. 175}, gives
\[[p]_{\mathfrak{K}}=[\mathfrak{p}]_{\mathfrak{K}}\cdot\mathfrak{Q}^{\lambda}.\tag{9}\]
From this we see that \(\mathfrak{Q}^{\lambda}\) too is an ideal stemming from the ramification field \(\mathfrak{k}\), whose stem \(\mathfrak{q}\) in \(\mathfrak{k}\) is not divisible by \(\mathfrak{p}\). We have
\[[\mathfrak{q}]_{\mathfrak{K}}=\mathfrak{Q}^{\lambda}\tag{10}\]
and record the theorem: \emph{If \(\lambda\) is the order of the inertia group of the prime ideal \(\mathfrak{P}\) of \(\mathfrak{K}\), then \(\mathfrak{P}^{\lambda}\) is an ideal stemming from the decomposition field \(\mathfrak{k}\), and its stem \(\mathfrak{p}\) is a prime ideal of the first degree in \(\mathfrak{k}\). The rational prime \(p\) admits in \(\mathfrak{k}\) the decomposition}
\[[p]_{\mathfrak{k}}=\mathfrak{p}\cdot\mathfrak{q}\tag{11}\]
\emph{where \(\mathfrak{q}\) is an ideal of \(\mathfrak{k}\) not divisible by \(\mathfrak{p}\).}

The name ``decomposition field'' is justified to the extent that already in this field \(\mathfrak{k}\) the prime ideal \(\mathfrak{p}\) of the first degree splits off from \(p\). In the \Sp{Galois} number field \(\mathfrak{K}\) the prime ideal power \(\mathfrak{P}^{\lambda}\) then stems from it in turn, the highest power of \(\mathfrak{P}\) that occurs as a factor of \(p\) in the field \(\mathfrak{K}\). To ascertain how \(\mathfrak{p}\) behaves in the inertia field we must consider further group divisors and corresponding field divisors.

\NFolio{FR3}{178}\Head{\SecKey{1.5-s8}\HeadMark{1.5-h489}{§ 8. Ramification Group of a Prime Ideal P}§ 8. Ramification Group of a Prime Ideal \(\mathfrak{P}\).}
Let \(\mathsf{A}\) be an integer of the \Sp{Galois} number field \(\mathfrak{K}\) divisible by \(\mathfrak{P}\) but not by \(\mathfrak{P}^{2}\). The \(N(\mathfrak{P}^{2})=p^{2g}\) incongruent number classes of \(\mathfrak{K}\mon{\mathfrak{P}^{2}}\) can be represented by the numbers
\[0,\gamma^{a}\mathsf{A},\gamma^{b},\gamma^{a}\mathsf{A}+\gamma^{b},\quad a,b=0,1,2,\cdots,p^{g}-2.\]
In particular, \(\gamma^{a}\mathsf{A}\) represents the \((p^{g}-1)\) classes \(\mkern-8mu\mon{\mathfrak{P}^{2}}\) of numbers divisible by \(\mathfrak{P}\) but not by \(\mathfrak{P}^{2}\). Now if \(T\) is any transformation of the inertia group \(\mathfrak{G}_{\lambda}\), the number \(T(\mathsf{A})\), which is congruent \(\mkern-8mu\mon{\mathfrak{P}}\) to \(\mathsf{A}\), is certainly divisible by \(\mathfrak{P}\). But since both \(T\) and \(T^{-1}\) transform the ideal \(\mathfrak{P}^{2}\) into itself, the number \(T(\mathsf{A})\) is divisible by \(\mathfrak{P}\) but not by \(\mathfrak{P}^{2}\). Thus the \(\lambda\) transformations \(T_0=1\), \(T_1\), \(T_2\), \(\cdots\), \(T_{\lambda-1}\) of the inertia group \(\mathfrak{G}_{\lambda}\) give the congruences
\[\EqKey{en-eq-490-1}\begin{gathered}T_0(\mathsf{A})\equiv\mathsf{A},\quad T_1(\mathsf{A})\equiv\gamma^{a_1}\mathsf{A},\quad T_2(\mathsf{A})\equiv\gamma^{a_2}\mathsf{A},\cdots\\ \cdots,T_{\lambda-1}(\mathsf{A})\equiv\gamma^{a_{\lambda-1}}\mathsf{A} \pmod{\mathfrak{P}^{2}}.\end{gathered}\tag{1}\]

If we apply first \(T_i\) and then \(T_k\), we find
\[T_k\cdot T_i(\mathsf{A})\equiv T_k(\gamma)^{a_i}\cdot T_k(\mathsf{A}) \pmod{\mathfrak{P}^{2}}.\]
But \(T_k(\gamma)^{a_i}\mon{\mathfrak{P}}\) is congruent to \(\gamma^{a_i}\), and so, since \(T_k(\mathsf{A})\) is divisible by \(\mathfrak{P}\), we have
\[\EqKey{en-eq-491-2}\begin{gathered}T_k(\gamma)^{a_i}\cdot T_k(\mathsf{A})\equiv\gamma^{a_i}\cdot T_k(\mathsf{A})\equiv\gamma^{a_i+a_k}\mathsf{A}\\ T_k\cdot T_i(\mathsf{A})\equiv\gamma^{a_i+a_k}\mathsf{A} \pmod{\mathfrak{P}^{2}}.\end{gathered}\tag{2}\]
We take the exponents \(a\) in \Go{en-eq-490-1}{(1)} reduced \(\mkern-8mu\mon{(p^{g}-1)}\) to their least nonnegative residues. Suppose the exponent \(a=0\) occurs for \(\mu\) transformations \(T\) in all, which we will call \(V_0=1\), \(V_1\), \(V_2\), \(\cdots\), \(V_{\mu-1}\). Then by \Go{en-eq-491-2}{(2)} these \(\mu\) transformations form a divisor \(\mathfrak{G}_{\mu}\) of the inertia group \(\mathfrak{G}_{\lambda}\). We call this divisor \(\mathfrak{G}_{\mu}\) the ``ramification group'' of the prime ideal \(\mathfrak{P}\) and the corresponding field \(\mathfrak{k}_v\) the ``ramification field'' of the prime ideal \(\mathfrak{P}\). Its degree is \(\frac{n}{\mu}\). To distinguish them better, from now on we will call the decomposition field and the inertia field \(\mathfrak{k}_z\) and \(\mathfrak{k}_t\) respectively. We then have
\[\mathfrak{R}<\mathfrak{k}_z<\mathfrak{k}_t<\mathfrak{k}_v<\mathfrak{K}.\]

By \(a\) we mean the least exponent of \(\gamma\) different from \(0\) that occurs in \Go{en-eq-490-1}{(1)}, and by \(T\) a corresponding transformation. Then the exponents \(2a\), \(3a\), \(\cdots\) also occur, for instance with \(T^{2}\), \(T^{3}\), \(\cdots\). Since we can reduce the exponents \(\mkern-8mu\mon{(p^{g}-1)}\) and \(a\) is the least positive one, \(a\) must be a divisor of \((p^{g}-1)\). Thus if we write
\[p^{g}-1=a\cdot h\tag{3}\]
\(h\) is a positive integer, and altogether the \(h\) exponents \(0\), \(a\), \(2a\), \(\cdots\), \((h-1)a\) occur in \Go{en-eq-490-1}{(1)}. Further, it is clear that the coset \(T\cdot\mathfrak{G}_{\mu}\) gives all the transformations with exponent \(a\) \NFolio{FR3}{179}and likewise \(T^{2}\cdot\mathfrak{G}_{\mu}\) all the transformations with exponent \(2a\), etc. Add to this that by \Go{en-eq-491-2}{(2)} the transformation \(T^{-1}\cdot V\cdot T\) has exponent \(0\) for every \(V\) and so belongs to \(\mathfrak{G}_{\mu}\), and we have the following theorem: \emph{The ramification group \(\mathfrak{G}_{\mu}\) of the prime ideal \(\mathfrak{P}\) is a normal divisor of index \(h\) of the inertia group \(\mathfrak{G}_{\lambda}\) of \(\mathfrak{P}\). The index \(h\) is a divisor of \((p^{g}-1)\), and we have}
\[\lambda=h\cdot\mu.\tag{4}\]

The following argument serves to determine the order \(\mu\) of the ramification group. We form the \((\mu-1)\) integers \(V_1(\mathsf{A})-\mathsf{A}\), \(V_2(\mathsf{A})-\mathsf{A}\), \(\cdots\), \(V_{\mu-1}(\mathsf{A})-\mathsf{A}\) and call \(\mathfrak{P}^{r}\) the highest power of the prime ideal that divides at least one of these \((\mu-1)\) numbers, a convention we will put to use at once. If \(\mathsf{B}\) runs through a system of \(N(\mathfrak{P})\mon{\mathfrak{P}}\) incongruent integers and likewise \(\mathsf{\Gamma}\) through a system of \(N(\mathfrak{P}^{\nu})\mon{\mathfrak{P}^{\nu}}\) incongruent integers of \(\mathfrak{K}\), where \(\nu\) denotes any exponent, then the \(N(\mathfrak{P}^{\nu+1})\) numbers \((\mathsf{\Gamma}+\mathsf{A}^{\nu}\mathsf{B})\mon{\mathfrak{P}^{\nu+1}}\) are pairwise incongruent and so give a system of representatives for the \(\mkern-8mu\mon{\mathfrak{P}^{\nu+1}}\) classes of integers of \(\mathfrak{K}\) that we have to distinguish. For if
\[\EqKey{en-eq-493-5}\mathsf{\Gamma}'+\mathsf{A}^{\nu}\mathsf{B}'\equiv\mathsf{\Gamma}+\mathsf{A}^{\nu}\mathsf{B} \pmod{\mathfrak{P}^{\nu+1}}\tag{5}\]
is to hold, then since \(\mathsf{A}^{\nu}\) is divisible by \(\mathfrak{P}^{\nu}\), we have \(\mathsf{\Gamma}'\equiv\mathsf{\Gamma} \pmod{\mathfrak{P}^{\nu}}\) and hence \(\mathsf{\Gamma}'=\mathsf{\Gamma}\). From \Go{en-eq-493-5}{(5)} it then follows further that
\[\mathsf{A}^{\nu}\mathsf{B}'\equiv\mathsf{A}^{\nu}\mathsf{B},\quad \mathsf{A}^{\nu}(\mathsf{B}'-\mathsf{B})\equiv 0 \pmod{\mathfrak{P}^{\nu+1}}\]
and thus, since \(\mathsf{A}^{\nu}\) is divisible only by \(\mathfrak{P}^{\nu}\) and not by \(\mathfrak{P}^{\nu+1}\),
\[\mathsf{B}'-\mathsf{B}\equiv 0,\quad \mathsf{B}'\equiv\mathsf{B} \pmod{\mathfrak{P}}\]
and consequently also \(\mathsf{B}'=\mathsf{B}\). For \((\mathsf{\Gamma}+\mathsf{A}^{\nu}\mathsf{B})\) to be divisible by \(\mathfrak{P}^{\nu}\) it is necessary and sufficient that \(\mathsf{\Gamma}=0\). Thus among the \(N(\mathfrak{P}^{\nu+1})\mon{\mathfrak{P}^{\nu+1}}\) incongruent numbers there are in all \(N(\mathfrak{P})\) numbers divisible by \(\mathfrak{P}^{\nu}\), namely the numbers \(\mathsf{A}^{\nu}\mathsf{B}\).

Now let \(V\) be a given transformation of the ramification group \(\mathfrak{G}_{\mu}\). Then \(\left(V(\mathsf{A})-\mathsf{A}\right)\) is divisible by \(\mathfrak{P}^{2}\) and hence congruent \(\mkern-8mu\mon{\mathfrak{P}^{3}}\) to a number \(\mathsf{A}^{2}\mathsf{B}\),
\[V(\mathsf{A})\equiv\mathsf{A}+\mathsf{A}^{2}\mathsf{B} \pmod{\mathfrak{P}^{3}}\]
Since \(V\) transforms \(\mathfrak{P}^{3}\) into itself, applying \(V\) once more gives
\[\begin{gathered}V^{2}(\mathsf{A})\equiv V(\mathsf{A})+V(\mathsf{A})^{2}\cdot V(\mathsf{B})\\ \equiv\mathsf{A}+\mathsf{A}^{2}\mathsf{B}+(\mathsf{A}+\mathsf{A}^{2}\mathsf{B})^{2}(V(\mathsf{B})-\mathsf{B}+\mathsf{B}) \pmod{\mathfrak{P}^{3}}.\end{gathered}\]
Now further
\[(\mathsf{A}+\mathsf{A}^{2}\mathsf{B})^{2}\equiv\mathsf{A}^{2} \pmod{\mathfrak{P}^{3}},\quad V(\mathsf{B})-\mathsf{B}\equiv 0 \pmod{\mathfrak{P}}\]
so that, since \(\mathsf{A}^{2}\) is divisible by \(\mathfrak{P}^{2}\), we find
\[V^{2}(\mathsf{A})\equiv\mathsf{A}+2\mathsf{A}^{2}\mathsf{B} \pmod{\mathfrak{P}^{3}}.\]
\NFolio{FR3}{180}Repeating the same argument gives
\[V^{3}(\mathsf{A})\equiv\mathsf{A}+3\mathsf{A}^{2}\mathsf{B},\quad V^{4}(\mathsf{A})\equiv\mathsf{A}+4\mathsf{A}^{2}\mathsf{B},\quad \cdots \pmod{\mathfrak{P}^{3}}\]
and finally, since \(p\) is divisible by \(\mathfrak{P}\),
\[V^{p}(\mathsf{A})\equiv\mathsf{A} \pmod{\mathfrak{P}^{3}}.\]

We accordingly start afresh with
\[V^{p}(\mathsf{A})\equiv\mathsf{A}+\mathsf{A}^{3}\mathsf{B} \pmod{\mathfrak{P}^{4}}\]
where \(\mathsf{B}\) is again an integer of \(\mathfrak{K}\). We now apply the transformation \(V^{p}\) repeatedly and by a similar calculation find
\[V^{2p}(\mathsf{A})\equiv\mathsf{A}+2\mathsf{A}^{3}\mathsf{B},\quad V^{3p}(\mathsf{A})\equiv\mathsf{A}+3\mathsf{A}^{3}\mathsf{B},\quad \cdots \pmod{\mathfrak{P}^{4}}\]
and finally
\[V^{p^{2}}(\mathsf{A})\equiv\mathsf{A} \pmod{\mathfrak{P}^{4}}.\]
Next come the congruences, proved in just the same way,
\[V^{p^{3}}(\mathsf{A})\equiv\mathsf{A} \pmod{\mathfrak{P}^{5}},\quad V^{p^{4}}(\mathsf{A})\equiv\mathsf{A} \pmod{\mathfrak{P}^{6}},\quad \cdots.\]
We go as far as the congruence
\[V^{p^{r}}(\mathsf{A})\equiv\mathsf{A} \pmod{\mathfrak{P}^{r+2}}.\tag{6}\]
From this, with the meaning assigned above to the exponent \(r\), it follows that \(V^{p^{r}}\) is the identity transformation. Thus the period of each transformation \(V\) of \(\mathfrak{G}_{\mu}\) is a power of \(p\). By \Sp{Sylow}'s first theorem (cf. \GoV{I}{en-f-FR1-291}{I, 291}) it follows that no prime other than \(p\) can divide the order \(\mu\) of the ramification group. We record the theorem: \emph{The order \(\mu\) of the ramification group \(\mathfrak{G}_{\mu}\) of the prime ideal \(\mathfrak{P}\) is a power \(p^{m}\) of the prime \(p\). Thus for the orders \(\varkappa\), \(\lambda\), \(\mu\) of our groups \(\mathfrak{G}_{\varkappa}\), \(\mathfrak{G}_{\lambda}\), and \(\mathfrak{G}_{\mu}\) we find in all}
\[\varkappa=ghp^{m},\quad \lambda=hp^{m},\quad \mu=p^{m}\tag{7}\]
\emph{where \(h\) is a divisor of \((p^{g}-1)\) and \(g\) is the degree of the prime ideal \(\mathfrak{P}\).}

\Head{\SecKey{1.5-s9}\HeadMark{1.5-h496}{§ 9. More on the Inertia Field and the Ramification Field}§ 9. More on the Inertia Field and the Ramification Field.}
Applying a transformation \(V\) of the ramification group \(\mathfrak{G}_{\mu}\) permutes the \(\mu\) integers \(V_0(\gamma)=\gamma\), \(V_1(\gamma)\), \(\cdots\), \(V_{\mu-1}(\gamma)\) among themselves. Hence their product and consequently also the integer
\[\eta=\left(\prod_{i=0}^{\mu-1}V_i(\gamma)\right)^{p^{m(g-1)}}\tag{1}\]
belong to the ramification field \(\mathfrak{k}_v\). Since the ramification group is a divisor of the inertia group, we have the congruences
\[V_i(\gamma)\equiv\gamma \pmod{\mathfrak{P}},\quad i=0,1,2,\cdots,\mu-1\]
from which we find
\[\left.\begin{aligned}\prod_{i=0}^{\mu-1}V_i(\gamma)&\equiv\gamma^{\mu}=\gamma^{p^{m}}\\ \eta&\equiv(\gamma^{p^{m}})^{p^{m(g-1)}}\equiv\gamma^{p^{mg}}\equiv\gamma\end{aligned}\right\} \pmod{\mathfrak{P}}\tag{2}\]

\NFolio{FR3}{181}If \(T^{l}\) is any power of the transformation of \(\mathfrak{G}_{\lambda}\) denoted by \(T\) on \Go{en-f-FR3-178}{p. 178}, then the number \(T^{l}(\eta)\) too belongs to the ramification field. For we have for every \(V\)
\[V\left(T^{l}(\eta)\right)=T^{l}\cdot\left(T^{-l}\cdot V\cdot T^{l}(\eta)\right)=T^{l}(\eta)\]
since \(\mathfrak{G}_{\mu}\) is a normal divisor of \(\mathfrak{G}_{\lambda}\) and so \(T^{-l}\cdot V\cdot T^{l}\) belongs to \(\mathfrak{G}_{\mu}\). Accordingly the number
\[\EqKey{en-eq-498-3}\eta+T(\eta)+T^{2}(\eta)+\cdots+T^{h-1}(\eta)\tag{3}\]
also belongs to the field \(\mathfrak{k}_v\). But since \(T^{h}\) belongs to \(\mathfrak{G}_{\mu}\), the number \Go{en-eq-498-3}{(3)} is also taken into itself by \(T\) and hence by all transformations of the inertia group. If by \(h'\) we mean a rational integer satisfying the congruence \(h\cdot h'\equiv 1 \pmod{p}\)\Fn{Note that \(h\), as a divisor of \((p^{g}-1)\), is not divisible by \(p\).}, we have thus proved that the number
\[\EqKey{en-eq-498-4}\gamma'=h'\left(\eta+T(\eta)+T^{2}(\eta)+\cdots+T^{h-1}(\eta)\right)\tag{4}\]
too belongs to the inertia field \(\mathfrak{k}_t\). Since
\[T^{l}(\eta)\equiv T(\eta)\equiv\gamma \pmod{\mathfrak{P}}\]
we find further at once from \Go{en-eq-498-4}{(4)}
\[\gamma'\equiv h'\cdot h\cdot\gamma\equiv\gamma \pmod{\mathfrak{P}}.\tag{5}\]
Thus we can also use the number \(\gamma'\) in \(\mathfrak{k}_t\) as a primitive root of \(\mathfrak{P}\).

Along with \(\gamma'\) every power of \(\gamma'\) also belongs to the inertia field, and of course the number \(0\) as well. We have the theorem: \emph{Already in the inertia field \(\mathfrak{k}_t\) we find \(p^{g}\mon{\mathfrak{P}}\) incongruent integers, and so every integer of \(\mathfrak{K}\mon{\mathfrak{P}}\) is congruent to an integer of the inertia field \(\mathfrak{k}_t\).}

Let us return to the prime ideal
\[\mathfrak{p}=\mathfrak{D}(\mathfrak{P},\mathfrak{k}_z)\tag{6}\]
of the field \(\mathfrak{k}_z\) belonging to \(\mathfrak{P}\), introduced in \Go{en-eq-483-2}{(2)}. \Go{en-f-FR3-176}{p. 176}. By \Go{en-eq-487-7}{(7)}, \Go{en-f-FR3-177}{p. 177}, \(\mathfrak{p}\) is the stem of the ideal
\[[\mathfrak{p}]_{\mathfrak{K}}=\mathfrak{P}^{\lambda}\tag{7}\]
of the field \(\mathfrak{K}\), and so the ideal in the field \(\mathfrak{k}_t\) with stem \(\mathfrak{p}\) is given by
\[[\mathfrak{p}]_{\mathfrak{k}_t}=\mathfrak{D}(\mathfrak{P}^{\lambda},\mathfrak{k}_t)\tag{8}\]
On the other hand, in
\[\mathfrak{p}'=\mathfrak{D}(\mathfrak{P},\mathfrak{k}_t)\tag{9}\]
we have a prime ideal of \(\mathfrak{k}_t\) that is clearly a divisor of \([\mathfrak{p}]_{\mathfrak{k}_t}\).

If we indicate by a superscript on the norms \(N\) the field to which they are to belong, it follows first from the theorem just proved that
\[\EqKey{en-eq-501-10}N^{(t)}(\mathfrak{p}')=p^{g}\tag{10}\]
\NFolio{FR3}{182}for two numbers of \(\mathfrak{k}_t\) congruent (incongruent) \(\mkern-8mu\mon{\mathfrak{P}}\) are also congruent (incongruent) \(\mkern-8mu\mon{\mathfrak{p}'}\). On the other hand, \(g\) is the relative degree of \(\mathfrak{k}_t\) with respect to \(\mathfrak{k}_z\), and we get each set of \(g\) ``relatively conjugate'' numbers of \(\mathfrak{k}_t\) from a single one by the transformations denoted on \Go{en-f-FR3-173}{p. 173} by \(1\), \(Z\), \(Z^{2}\), \(\cdots\), \(Z^{g-1}\). These transformations take \(\mathfrak{P}\) and \(\mathfrak{k}_z\) and hence also \(\mathfrak{p}\) into themselves, so that
\[N_{\mathfrak{k}_z}^{(t)}([\mathfrak{p}]_{\mathfrak{k}_t})=\mathfrak{p}^{g}\]
and by \Go{en-eq-447-18}{(18)}, \Go{en-f-FR3-162}{p. 162},
\[N^{(t)}([\mathfrak{p}]_{\mathfrak{k}_t})=N^{(z)}\left(N_{\mathfrak{k}_z}^{(t)}([\mathfrak{p}]_{\mathfrak{k}_t})\right)=\left(N^{(z)}(\mathfrak{p})\right)^{g}\]
But in \(\mathfrak{k}_z\) the ideal \(\mathfrak{p}\) is a prime ideal of the first degree, so that we have
\[N^{(t)}([\mathfrak{p}]_{\mathfrak{k}_t})=p^{g}\tag{11}\]
Comparison with \Go{en-eq-501-10}{(10)} shows that the divisor \(\mathfrak{p}'\) of \([\mathfrak{p}]_{\mathfrak{k}_t}\) equals this ideal itself. This establishes the following theorem: \emph{The ideal \([\mathfrak{p}]_{\mathfrak{k}_t}\) belonging to the stem \(\mathfrak{p}\) equals the prime ideal \(\mathfrak{p}'\). Thus \(\mathfrak{p}\) remains a prime ideal on passing to the inertia field, but in this field becomes one of degree \(g\).} In the decomposition field \(\mathfrak{k}_z\), then, the prime \(p\) had already decomposed to the extent that the ideal \(\mathfrak{p}\) corresponding to the highest power \(\mathfrak{P}^{\lambda}\) of \(\mathfrak{P}\) dividing \(p\) had split off as a prime ideal. On passing to the inertia field \(\mathfrak{k}_t\) there is as yet no further splitting of \(\mathfrak{p}\) or, as the case may be, of \([\mathfrak{p}]_{\mathfrak{k}_t}\). This makes the sense of the names of the fields \(\mathfrak{k}_z\) and \(\mathfrak{k}_t\) clear.

In defining the ramification group we used a particular number \(\mathsf{A}\), so that at first sight the possibility that this group \(\mathfrak{G}_{\mu}\) depends on the choice of the number \(\mathsf{A}\) seems open. We can now remove this limitation from the definition of \(\mathfrak{G}_{\mu}\). Let \(\mathsf{\Delta}\) be any integer of \(\mathfrak{K}\) congruent \(\mkern-8mu\mon{\mathfrak{P}}\) to the number \(\delta\) of the inertia field. Then \((\mathsf{\Delta}-\delta)\) is divisible by \(\mathfrak{P}\) and so by \Go{en-f-FR3-179}{p. 179} is congruent to a product \(\mathsf{A}\mathsf{B}\) \(\mkern-8mu\mon{\mathfrak{P}^{2}}\), where \(\mathsf{A}\) is the number so designated there and \(\mathsf{B}\) denotes a suitably chosen integer of \(\mathfrak{K}\). For any \(V\), since \(\mathfrak{k}_t<\mathfrak{k}_v\), it follows from
\[\mathsf{\Delta}-\delta\equiv\mathsf{A}\mathsf{B} \pmod{\mathfrak{P}^{2}}\]
that
\[V(\mathsf{\Delta})-V(\delta)\equiv V(\mathsf{\Delta})-\delta\equiv V(\mathsf{A})\left(V(\mathsf{B})-\mathsf{B}+\mathsf{B}\right) \pmod{\mathfrak{P}^{2}}\]
for \(V\) transforms \(\mathfrak{P}^{2}\) into itself. Further, since \(V(\mathsf{A})\equiv\mathsf{A} \pmod{\mathfrak{P}^{2}}\) and both \(\mathsf{A}\) and \(\left(V(\mathsf{B})-\mathsf{B}\right)\) are divisible by \(\mathfrak{P}\), we find
\[\EqKey{en-eq-502-12}\begin{gathered}V(\mathsf{\Delta})-\delta\equiv\mathsf{A}\left(V(\mathsf{B})-\mathsf{B}\right)+\mathsf{A}\mathsf{B}\equiv\mathsf{A}\mathsf{B}\equiv\mathsf{\Delta}-\delta\\ V(\mathsf{\Delta})\equiv\mathsf{\Delta} \pmod{\mathfrak{P}^{2}},\end{gathered}\tag{12}\]
so that each transformation of \(\mathfrak{G}_{\mu}\) takes every integer \(\mathsf{\Delta}\) of \(\mathfrak{K}\) into a number congruent \(\mkern-8mu\mon{\mathfrak{P}^{2}}\) to \(\mathsf{\Delta}\). If on the other hand the transformation \(S\) of the \Sp{Galois} group \(\mathfrak{G}_n\) is to take every number \(\mathsf{\Delta}\) into a number congruent \(\mkern-8mu\mon{\mathfrak{P}^{2}}\) to \(\mathsf{\Delta}\), the same must hold \(\mkern-8mu\mon{\mathfrak{P}}\), so that \(S\) belongs to the inertia group \(\mathfrak{G}_{\lambda}\). But since \(S(\mathsf{A})\equiv\mathsf{A} \pmod{\mathfrak{P}^{2}}\) \NFolio{FR3}{183}too must hold, \(S\) is contained in \(\mathfrak{G}_{\mu}\). \emph{The ramification group \(\mathfrak{G}_{\mu}\) consists of all and only those transformations \(V\) of \(\mathfrak{G}_n\) that satisfy congruence \Go{en-eq-502-12}{(12)} for every integer \(\mathsf{\Delta}\) of \(\mathfrak{K}\)}

It is now also easy to decide whether the ideal \([\mathfrak{p}']_{\mathfrak{k}_v}\) in \(\mathfrak{k}_v\) stemming from \(\mathfrak{p}'\) is decomposable. Since we have
\[[\mathfrak{p}']_{\mathfrak{K}}=\mathfrak{P}^{\lambda}\tag{13}\]
we have to decide which is the lowest power \(\mathfrak{P}^{\mu'}\) of \(\mathfrak{P}\) that represents an ideal stemming from \(\mathfrak{k}_v\). If we denote the intersection of \(\mathfrak{P}\) and \(\mathfrak{k}_v\), as a prime ideal of \(\mathfrak{k}_v\), by \(\mathfrak{p}_v\),
\[\mathfrak{D}(\mathfrak{P},\mathfrak{k}_v)=\mathfrak{p}_v\tag{14}\]
we then have the following equation
\[[\mathfrak{p}_v]_{\mathfrak{K}}=\mathfrak{P}^{\mu'},\quad \mu'\leqq\lambda.\tag{15}\]
Now from the first theorem of this section we again infer as above (cf. \Go{en-eq-501-10}{(10)})
\[\EqKey{en-eq-503-16}N^{(v)}(\mathfrak{p}_v)=p^{g}.\tag{16}\]
The field \(\mathfrak{k}_v\) has relative degree \(h\) with respect to \(\mathfrak{k}_t\). Hence
\[N_{\mathfrak{k}_t}^{(v)}([\mathfrak{p}']_{\mathfrak{k}_v})=\mathfrak{p}'^{h}\tag{17}\]
since \(\mathfrak{p}'\) is relatively conjugate only to itself. Further, by \Go{en-eq-447-18}{(18)}, \Go{en-f-FR3-162}{p. 162}, and equation \Go{en-eq-501-10}{(10)} above we find
\[N^{(v)}([\mathfrak{p}']_{\mathfrak{k}_v})=N^{(t)}\left(N_{\mathfrak{k}_t}^{(v)}([\mathfrak{p}']_{\mathfrak{k}_v})\right)=N^{(t)}(\mathfrak{p}'^{h})=p^{gh}\]
Comparison with \Go{en-eq-503-16}{(16)} gives
\[[\mathfrak{p}']_{\mathfrak{k}_v}=\mathfrak{p}_v^{h}\tag{18}\]
Thus we have the theorem: \emph{The ideal \([\mathfrak{p}']_{\mathfrak{k}_v}\) of the ramification field \(\mathfrak{k}_v\) belonging to the stem \(\mathfrak{p}'\) is the \(h\)th power of the prime ideal \(\mathfrak{p}_v\). We have \(h\mu'=\lambda\) and hence \(\mu'=\mu\), so that the ideal \([\mathfrak{p}_v]_{\mathfrak{K}}\) belonging to the stem \(\mathfrak{p}_v\) is now only the \(\mu\)th power of the prime ideal \(\mathfrak{P}\):}
\[[\mathfrak{p}_v]_{\mathfrak{K}}=\mathfrak{P}^{\mu}.\tag{19}\]
Thus in passing from \(\mathfrak{k}_t\) to \(\mathfrak{k}_v\) we split \(\mathfrak{p}'\) into \(h\) equal prime factors of \(\mathfrak{k}_v\), which makes the meaning of the name ``ramification field'' clear.

\Head{\SecKey{1.5-s10}\HeadMark{1.5-h504}{§ 10. Decomposition of the Ramification Group of the Prime Ideal P}§ 10. Decomposition of the Ramification Group of the Prime Ideal \(\mathfrak{P}\).}
It is possible that all the transformations \(V\) of \(\mathfrak{G}_{\mu}\) still satisfy even the congruence \(V(\mathsf{\Delta})\equiv\mathsf{\Delta} \pmod{\mathfrak{P}^{3}}\) for every integer \(\mathsf{\Delta}\) of \(\mathfrak{K}\). We assume that the corresponding congruences hold even up to the modulus \(\mathfrak{P}^{\nu}\), but that it is no longer true for every \(V\) and all \(\mathsf{\Delta}\) that \(V(\mathsf{\Delta})\) is congruent \(\mkern-8mu\mon{\mathfrak{P}^{\nu+1}}\) to \(\mathsf{\Delta}\). Then by \Go{en-f-FR3-179}{p. 179} we can set up for every transformation \(V_i\) of \(\mathfrak{G}_{\mu}\) a congruence
\[\EqKey{en-eq-505-1}V_i(\mathsf{A})\equiv\mathsf{A}+\mathsf{A}^{\nu}\mathsf{B}_i \pmod{\mathfrak{P}^{\nu+1}},\quad i=0,1,2,\cdots,\mu-1\tag{1}\]
\NFolio{FR3}{184}where \(\mathsf{A}\) is the number introduced in \Go{en-1.5-s8}{§ 8} and \(\mathsf{B}_i\) represents a definite one of the \(N(\mathfrak{P})=p^{g}\) residues \(\mkern-8mu\mon{\mathfrak{P}}\). Since \(\nu>2\), we then easily find
\[\EqKey{en-eq-505-2}V_k\cdot V_i(\mathsf{A})\equiv\mathsf{A}+\mathsf{A}^{\nu}(\mathsf{B}_i+\mathsf{B}_k) \pmod{\mathfrak{P}^{\nu+1}}.\tag{2}\]

Suppose now that in the \(\mu\) congruences \Go{en-eq-505-1}{(1)} there occur in all \(r\) distinct numbers \(\mathsf{B}_i\), among them of course \(\mathsf{B}_0=0\). Then at any rate \(r\leqq p^{g}\). We pick out \(r\) transformations giving precisely the \(r\) distinct numbers \(\mathsf{B}\) and call them \(V_0=1\), \(V_1\), \(V_2\), \(\cdots\), \(V_{r-1}\). On the other hand, suppose that \(\mu'\) transformations \(V_i\) in all, which we call \(V_0'=V_0=1\), \(V_1'\), \(V_2'\), \(\cdots\), \(V_{\mu'-1}'\), give the numbers \(\mathsf{B}_i=0\). By \Go{en-eq-505-2}{(2)} these \(\mu'\) transformations then form a divisor \(\mathfrak{G}_{\mu'}\) of \(\mathfrak{G}_{\mu}\) that we will call the ``second ramification group'' of the prime ideal\Fn{\Sp{Hilbert} calls it the ``ramification group with a single bar over it.''}. The order \(\mu'\), as a divisor of \(\mu\), is again a power of \(p\),
\[\mu'=p^{m'}.\tag{3}\]

From \Go{en-eq-505-1}{(1)} and \Go{en-eq-505-2}{(2)} we easily find
\[\EqKey{en-eq-507-4}V_i^{-1}(\mathsf{A})\equiv\mathsf{A}-\mathsf{A}^{\nu}\mathsf{B}_i \pmod{\mathfrak{P}^{\nu+1}}.\tag{4}\]
If in particular \(V_i\) is one of the \(r\) transformations \(V_0\), \(V_1\), \(\cdots\), \(V_{r-1}\), then the coset \(V_i\mathfrak{G}_{\mu'}\) (where \(\mathfrak{G}_{\mu'}\) itself is included among the cosets) comprises precisely all those transformations of \(\mathfrak{G}_{\mu}\) that give the number \(\mathsf{B}_i\) in \Go{en-eq-505-1}{(1)}, as we readily infer from \Go{en-eq-505-2}{(2)} and \Go{en-eq-507-4}{(4)}. Thus for the index \(r\) of the divisor \(\mathfrak{G}_{\mu'}\) of \(\mathfrak{G}_{\mu}\) we have
\[r\mu'=rp^{m'}=\mu=p^{m},\quad r=p^{m-m'}.\tag{5}\]
Finally, if \(V\) and \(V'\) are arbitrary transformations of \(\mathfrak{G}_{\mu}\) and \(\mathfrak{G}_{\mu'}\), \Go{en-eq-505-2}{(2)} and \Go{en-eq-507-4}{(4)} give
\[V^{-1}\cdot V'\cdot V(\mathsf{A})\equiv\mathsf{A} \pmod{\mathfrak{P}^{\nu+1}}.\]
We record as our result: \emph{The second ramification group \(\mathfrak{G}_{\mu'}\) is an invariant divisor of the ``first'' ramification group \(\mathfrak{G}_{\mu}\) and has order \(\mu'=p^{m'}\), hence index \(p^{m-m'}\). Here we have}
\[m-m'\leqq g.\tag{6}\]

By \Go{en-f-FR3-181}{p. 181} any integer \(\mathsf{\Delta}\) of \(\mathfrak{K}\) is congruent \(\mkern-8mu\mon{\mathfrak{P}}\) to an integer \(\delta_0\) of the inertia field \(\mathfrak{k}_t\). Thus by \Go{en-f-FR3-179}{p. 179} we can put
\[\mathsf{\Delta}\equiv\delta_0+\mathsf{A}\mathsf{\Delta}_1 \pmod{\mathfrak{P}^{2}}\]
where \(\mathsf{\Delta}_1\) is again an integer of \(\mathfrak{K}\). If \(\mathsf{\Delta}_1\mon{\mathfrak{P}}\) is congruent to the number \(\delta_1\) of \(\mathfrak{k}_t\), we find further
\[\mathsf{\Delta}\equiv\delta_0+\delta_1\mathsf{A} \pmod{\mathfrak{P}^{2}}.\]
But then by \Go{en-f-FR3-179}{p. 179} we can start afresh with
\[\mathsf{\Delta}\equiv\delta_0+\delta_1\mathsf{A}+\mathsf{A}^{2}\mathsf{\Delta}_2 \pmod{\mathfrak{P}^{3}}.\]
Continuing in the same way, we arrive for every integer \(\mathsf{\Delta}\) of \(\mathfrak{K}\) at a congruence
\[\mathsf{\Delta}\equiv\delta_0+\delta_1\mathsf{A}+\delta_2\mathsf{A}^{2}+\cdots+\delta_{\nu}\mathsf{A}^{\nu} \pmod{\mathfrak{P}^{\nu+1}}\tag{7}\]
\NFolio{FR3}{185}where \(\delta_0\), \(\delta_1\), \(\cdots\), \(\delta_{\nu}\) are integers of the inertia field \(\mathfrak{k}_t\). If we denote by \(\mathfrak{k}_{v'}\) the ``second ramification field'' of the prime ideal \(\mathfrak{P}\), that is, the field divisor belonging to the group divisor \(\mathfrak{G}_{\mu'}\), we have of course \(\mathfrak{k}_t<\mathfrak{k}_{v'}\), so that the transformations \(V'\) of \(\mathfrak{G}_{\mu'}\) take every number \(\delta\) into itself. Since the same holds for \(\mathsf{A}\), it follows that for any integer \(\mathsf{\Delta}\) of \(\mathfrak{K}\) and every \(V'\) of \(\mathfrak{G}_{\mu'}\)
\[\EqKey{en-eq-508-8}V'(\mathsf{\Delta})\equiv\mathsf{\Delta} \pmod{\mathfrak{P}^{\nu+1}}.\tag{8}\]
Since \(S(\mathsf{A})\) is congruent \(\mkern-8mu\mon{\mathfrak{P}^{\nu+1}}\) to \(\mathsf{A}\) only when \(S\) belongs to \(\mathfrak{G}_{\mu'}\), we find: \emph{We can also define the second ramification group of the prime ideal \(\mathfrak{P}\) as the totality of all transformations \(V'\) of \(\mathfrak{G}_n\) that satisfy congruence} \Go{en-eq-508-8}{(8)} \emph{for every integer \(\mathsf{\Delta}\) of \(\mathfrak{K}\).}

We next adapt the argument at the close of \Go{en-1.5-s9}{§ 9}. Let \(\mathfrak{P}^{\overline{\mu}}\) be the lowest power of \(\mathfrak{P}\) that is an ideal of \(\mathfrak{K}\) stemming from \(\mathfrak{k}_{v'}\). Then for the prime ideal
\[\mathfrak{p}_{v'}=\mathfrak{D}(\mathfrak{P},\mathfrak{k}_{v'})\tag{9}\]
of the second ramification field \(\mathfrak{k}_{v'}\) we have the equation
\[[\mathfrak{p}_{v'}]_{\mathfrak{K}}=\mathfrak{P}^{\overline{\mu}},\quad \overline{\mu}\leqq\mu.\tag{10}\]
The second theorem of \Go{en-1.5-s9}{§ 9} again gives
\[\EqKey{en-eq-509-11}N^{(v')}(\mathfrak{p}_{v'})=p^{g}.\tag{11}\]
The second ramification field \(\mathfrak{k}_{v'}\) has degree \(r=p^{m-m'}\) with respect to the first \(\mathfrak{k}_v\), so that
\[N_{\mathfrak{k}_v}^{(v')}([\mathfrak{p}_v]_{\mathfrak{k}_{v'}})=\mathfrak{p}_v^{r}\]
since \(\mathfrak{p}_v\) is relatively conjugate only to itself. We find further, as above,
\[N^{(v')}([\mathfrak{p}_v]_{\mathfrak{k}_{v'}})=N^{(v)}(\mathfrak{p}_v^{r})=p^{rg}.\]
Comparison with \Go{en-eq-509-11}{(11)} now gives
\[[\mathfrak{p}_v]_{\mathfrak{k}_{v'}}=\mathfrak{p}_{v'}^{r}\tag{12}\]
and further
\[\overline{\mu}=\mu',\quad [\mathfrak{p}_{v'}]_{\mathfrak{K}}=\mathfrak{P}^{\mu'}.\tag{13}\]
We have the theorem: \emph{On passing to the second ramification field \(\mathfrak{k}_{v'}\), \(\mathfrak{p}_v\) splits into \(r=p^{m-m'}\) equal prime ideal factors \(\mathfrak{p}_{v'}\), and \(\mathfrak{p}_{v'}\) in \(\mathfrak{k}_{v'}\) is the stem of the ideal \(\mathfrak{P}^{\mu'}\) of \(\mathfrak{K}\) stemming from the second ramification field \(\mathfrak{k}_{v'}\).}

We have arranged the preceding discussion so that one can see at a glance how it continues. We assume that for every \(V'\) and all integers \(\mathsf{\Delta}\) of \(\mathfrak{K}\) we have the congruences
\[V'(\mathsf{\Delta})\equiv\mathsf{\Delta} \pmod{\mathfrak{P}^{\nu'}},\quad \nu'>\nu\]
but that they no longer all hold for the exponent \((\nu'+1)\). We then define a ``third ramification group'' \(\mathfrak{G}_{\mu''}\) and a ``third ramification field'' \(\mathfrak{k}_{v''}\) just as we have defined \(\mathfrak{G}_{\mu'}\) and \(\mathfrak{k}_{v'}\), and continue in the same way until we come to the ramification group \(\mathfrak{G}_1\) consisting only of the identity \NFolio{FR3}{186}transformation 1. In each further ramification field the prime ideal reached in the preceding field splits anew into a prime ideal power of the new field, and in the end we reach the prime ideal \(\mathfrak{P}\) itself. We have thus fully described how the prime ideal factors of the rational prime \(p\) split off step by step down to the last factor \(\mathfrak{P}\).

If \(p\) does divide the discriminant, so that \(\lambda>1\), but the degree \(n\) of the field, and hence the order of the group \(\mathfrak{G}_n\), is not divisible by \(p\), the inertia group is not yet \(\mathfrak{G}_1\) but the first ramification group already is, and so we already have \(\mathfrak{k}_v=\mathfrak{K}\) and \(\mathfrak{p}_v=\mathfrak{P}\). If in addition \((p^{g}-1)\) is coprime to \(n\), we certainly have \(\lambda=1\) already, so that the inertia group is \(\mathfrak{G}_1\) and the inertia field \(\mathfrak{k}_t=\mathfrak{K}\). The prime ideal \(\mathfrak{P}\) of degree \(g\) then stems from the ramification field \(\mathfrak{k}_z\) and has as its stem there the prime ideal \(\mathfrak{p}\) of degree 1. On passing to the field \(\mathfrak{K}\), \(\mathfrak{p}\) remains a prime ideal but becomes one of degree \(g\) in \(\mathfrak{K}\).

For the treatment of the field \(\mathfrak{K}\) in the sense of \Sp{Galois} theory, the foregoing discussion has some remarkable consequences (cf. in particular the developments in \GoV{I}{en-f-FR1-411}{I, 411} ff.). In the sequence \(\mathfrak{G}_{\varkappa}\), \(\mathfrak{G}_{\lambda}\), \(\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\mu'}\), \(\cdots\), \(\mathfrak{G}_1\) each group is a normal divisor of the preceding one, and the complements or quotient groups \(\mathfrak{G}_{\varkappa}/\mathfrak{G}_{\lambda}\), \(\mathfrak{G}_{\lambda}/\mathfrak{G}_{\mu}\), \(\mathfrak{G}_{\mu}/\mathfrak{G}_{\mu'}\), \(\cdots\) are all commutative. Thus once we have adjoined the field \(\mathfrak{k}_z\) to the rational field, the passage to the further fields \(\mathfrak{k}_t\), \(\mathfrak{k}_v\), \(\mathfrak{k}_{v'}\), \(\cdots\), \(\mathfrak{K}\) requires at each step the solution of an \Sp{Abel}ian equation, hence a metacyclic one and therefore one solvable by extraction of roots. Thus by such processes we can finally reach from the field \(\mathfrak{k}_z\) the field \(\mathfrak{K}\) itself.

\Head{\SecKey{1.5-s11}\HeadMark{1.5-h513}{§ 11. Prime Ideals in a Divisor of the Galois Number Field K}§ 11. Prime Ideals in a Divisor of the Galois Number Field \(\mathfrak{K}\).}
If we know the decomposition into prime ideals of the rational prime \(p\) in the \Sp{Galois} number field \(\mathfrak{K}\)\Fn{We denote the index of the decomposition group \(\mathfrak{G}_{\varkappa}\) by \(l\) in place of the notation \(m\) used above (\Go{en-f-FR3-171}{p. 171}), since \(m\) is now used in another sense.},
\[\EqKey{en-eq-514-1}[p]_{\mathfrak{K}}=(\mathfrak{P}^{(1)}\cdot\mathfrak{P}^{(2)}\cdots\mathfrak{P}^{(l)})^{\lambda}\tag{1}\]
we can, following \Sp{Dedekind}\Fn{Cf. the note ``Zur Theorie der Ideale''\Qm{31}, Gött. Nachr. for 1894, p. 272.}\Qt{31}{``On the theory of ideals''}, determine the decomposition of \(p\) in any divisor \(\mathfrak{k}\) of \(\mathfrak{K}\) by group-theoretical considerations. For the decomposition of \(p\) in \(\mathfrak{k}\) that we seek, we use the notation
\[[p]_{\mathfrak{k}}=\mathfrak{p}_1^{a_1}\cdot\mathfrak{p}_2^{a_2}\cdots\mathfrak{p}_{\tau}^{a_{\tau}}\tag{2}\]
which further gives
\[[p]_{\mathfrak{K}}=[\mathfrak{p}_1]_{\mathfrak{K}}^{a_1}\cdot[\mathfrak{p}_2]_{\mathfrak{K}}^{a_2}\cdots[\mathfrak{p}_{\tau}]_{\mathfrak{K}}^{a_{\tau}}\tag{3}\]
\NFolio{FR3}{187}Now suppose \(\varrho_1\) of the prime ideals \(\mathfrak{P}\) on the right of \Go{en-eq-514-1}{(1)}, which in particular we call \(\mathfrak{P}_{11}\), \(\mathfrak{P}_{12}\), \(\cdots\), \(\mathfrak{P}_{1,\varrho_1}\), divide \(\mathfrak{p}_1\), further the \(\varrho_2\) prime ideals \(\mathfrak{P}_{21}\), \(\mathfrak{P}_{22}\), \(\cdots\), \(\mathfrak{P}_{2,\varrho_2}\) divide \(\mathfrak{p}_2\), and so on. We must then put
\[\EqKey{en-eq-514-4}[\mathfrak{p}_i]_{\mathfrak{K}}=(\mathfrak{P}_{i1}\cdot\mathfrak{P}_{i2}\cdots\mathfrak{P}_{i,\varrho_i})^{\lambda_i},\quad a_i\cdot\lambda_i=\lambda,\quad i=1,2,\cdots,\tau\tag{4}\]
and have
\[\EqKey{en-eq-514-5}\varrho_1+\varrho_2+\cdots+\varrho_{\tau}=l.\tag{5}\]

Now let \(\mathfrak{G}_{\nu}\) be the group divisor belonging to \(\mathfrak{k}\). We decompose the full group \(\mathfrak{G}_n\) with respect to the pair of groups \(\mathfrak{G}_{\varkappa}\), \(\mathfrak{G}_{\nu}\)\Fn{The following argument applies in the same way to any pair of divisors of \(\mathfrak{G}_n\) (in place of \(\mathfrak{G}_{\varkappa}\), \(\mathfrak{G}_{\nu}\)).}. If \(S\) is any transformation of \(\mathfrak{G}_n\), form the \(\varkappa\cdot\nu\) transformations
\[\EqKey{en-eq-515-6}U_k\cdot S\cdot Z_i,\quad i=0,1,\cdots,\varkappa-1,\quad k=0,1,\cdots,\nu-1\tag{6}\]
for all pairs of transformations \(Z_i\), \(U_k\) of \(\mathfrak{G}_{\varkappa}\) and \(\mathfrak{G}_{\nu}\) respectively. We are to find how many distinct transformations occur in \Go{en-eq-515-6}{(6)}. But if
\[\EqKey{en-eq-515-7}U'\cdot S\cdot Z'=U\cdot S\cdot Z\tag{7}\]
is to hold, then
\[S\cdot(Z\cdot Z'^{-1})\cdot S^{-1}=U^{-1}\cdot U'=W.\tag{8}\]
The transformation \(W\) thus found belongs, as we see, to the intersection
\[\EqKey{en-eq-515-9}\mathfrak{G}_{\sigma}=\mathfrak{D}(S\cdot\mathfrak{G}_{\varkappa}\cdot S^{-1},\mathfrak{G}_{\nu})\tag{9}\]
of the two groups \(S\cdot\mathfrak{G}_{\varkappa}\cdot S^{-1}\) and \(\mathfrak{G}_{\nu}\). Conversely, if by means of the \(\sigma\) transformations \(W\) of this intersection \(\mathfrak{G}_{\sigma}\) we form from a pair \(U\), \(Z\) the \(\sigma\) pairs
\[U'=U\cdot W,\quad Z'=S^{-1}\cdot W^{-1}\cdot S\cdot Z\tag{10}\]
equation \Go{en-eq-515-7}{(7)} again always holds. Thus among the \(\varkappa\cdot\nu\) transformations \Go{en-eq-515-6}{(6)} each occurs \(\sigma\) times, and they represent \(\frac{\varkappa\cdot\nu}{\sigma}\) distinct transformations in all. If the decomposition of the group \(\mathfrak{G}_{\nu}\) with respect to \(\mathfrak{G}_{\sigma}\) is given by
\[\mathfrak{G}_{\nu}=\mathfrak{G}_{\sigma}+U_1\cdot\mathfrak{G}_{\sigma}+U_2\cdot\mathfrak{G}_{\sigma}+\cdots+U_{\varrho-1}\cdot\mathfrak{G}_{\sigma}\tag{11}\]
where by \(\varrho=\frac{\nu}{\sigma}\) we mean the index of the divisor \(\mathfrak{G}_{\sigma}\) of \(\mathfrak{G}_{\nu}\), the \(\varkappa\cdot\varrho\) distinct transformations \Go{en-eq-515-6}{(6)} can be represented by
\[U_k\cdot S\cdot Z_i,\quad k=0,1,2,\cdots,\varrho-1,\quad i=0,1,2,\cdots,\varkappa-1.\tag{12}\]
Let us denote the complex of these \(\varkappa\cdot\varrho\) transformations by the symbol \(\mathfrak{G}_{\nu}\cdot S\cdot\mathfrak{G}_{\varkappa}\).

Now form the complexes \(\mathfrak{G}_{\nu}\cdot S\cdot\mathfrak{G}_{\varkappa}\) and \(\mathfrak{G}_{\nu}\cdot S'\cdot\mathfrak{G}_{\varkappa}\) belonging to two transformations \(S\) and \(S'\). It is easy to show that they either \NFolio{FR3}{188}have no transformation in common or coincide entirely. By an argument like the one used in decomposing a group into cosets with respect to a divisor, we easily arrive at a decomposition of the full group \(\mathfrak{G}_n\) with respect to the pair of divisors \(\mathfrak{G}_{\nu}\), \(\mathfrak{G}_{\varkappa}\) into \(\tau\) complexes
\[\EqKey{en-eq-516-13}\mathfrak{G}_n=\mathfrak{G}_{\nu}\cdot S_1\cdot\mathfrak{G}_{\varkappa}+\mathfrak{G}_{\nu}\cdot S_2\cdot\mathfrak{G}_{\varkappa}+\cdots+\mathfrak{G}_{\nu}\cdot S_{\tau}\cdot\mathfrak{G}_{\varkappa}\tag{13}\]
consisting respectively of \(\varkappa\varrho_1\), \(\varkappa\varrho_2\), \(\cdots\), \(\varkappa\varrho_{\tau}\) transformations\Fn{The numbers \(\varrho_1\), \(\varrho_2\), \(\cdots\), \(\varrho_{\tau}\) introduced here will prove to be equal to the \(\varrho\) introduced in \Go{en-eq-514-4}{(4)} and \Go{en-eq-514-5}{(5)}.}. Here \(S_1\), \(S_2\), \(\cdots\), \(S_{\tau}\) are \(\tau\) suitably chosen transformations of \(\mathfrak{G}_n\)\Fn{We may take \(S_1\) to be the identity transformation.}. Let the intersection
\[\mathfrak{G}_{\sigma_i}=\mathfrak{D}(S_i\cdot\mathfrak{G}_{\varkappa}\cdot S_i^{-1},\mathfrak{G}_{\nu})\tag{14}\]
have order \(\sigma_i\) and, as a divisor of \(\mathfrak{G}_{\nu}\), index \(\varrho_i=\frac{\nu}{\sigma_i}\). Then we have
\[n=\varkappa(\varrho_1+\varrho_2+\cdots+\varrho_{\tau})=\varkappa\cdot l.\tag{15}\]

We now take \(\mathfrak{P}=\mathfrak{P}^{(1)}\) and let \(\mathfrak{G}_{\varkappa}\) denote the ramification group of \(\mathfrak{P}\). Any ideal in \(\mathfrak{K}\) conjugate to \(\mathfrak{P}\) is of the form \(S(\mathfrak{P})\). With respect to \(\mathfrak{k}\) the degree of \(\mathfrak{K}\) is \(\nu\), and the \(\nu\) ideals relatively conjugate to \(S(\mathfrak{P})\) are \(U\cdot S(\mathfrak{P})\), where \(U\) runs through \(\mathfrak{G}_{\nu}\). If two of these \(\nu\) ideals \(U\left(S(\mathfrak{P})\right)\) and \(U'\left(S(\mathfrak{P})\right)\) are to be equal,
\[\EqKey{en-eq-517-16}U\left(S(\mathfrak{P})\right)=U'\left(S(\mathfrak{P})\right)\tag{16}\]
it follows that
\[\mathfrak{P}=S^{-1}\cdot U^{-1}\cdot U'\cdot S(\mathfrak{P})\]
so that the transformation on the right belongs to \(\mathfrak{G}_{\varkappa}\) as a \(Z\). Clearly it follows that
\[\EqKey{en-eq-517-17}U'=U\cdot(S\cdot Z\cdot S^{-1})=U\cdot W\tag{17}\]
where \(W\) belongs to the intersection \Go{en-eq-515-9}{(9)}. Conversely, equation \Go{en-eq-517-16}{(16)} always holds if \(U\) and \(U'\) are connected by equation \Go{en-eq-517-17}{(17)} by means of one of the \(\sigma\) transformations \(W\). We have the following theorem: \emph{The decomposition of the full group \(\mathfrak{G}_n\) into the \(\tau\) complexes} \Go{en-eq-516-13}{(13)} \emph{tells us how the \(n\) conjugate ideals \(S(\mathfrak{P})\) fall into systems of ideals relatively conjugate with respect to \(\mathfrak{k}\). We have \(\tau\) such systems of \(\varrho_1\), \(\varrho_2\), \(\cdots\), \(\varrho_{\tau}\) distinct ideals respectively, for which we will once again use the notation}
\[\EqKey{en-eq-517-18}\mathfrak{P}_{i1},\mathfrak{P}_{i2},\cdots,\mathfrak{P}_{i,\varrho_i},\quad i=1,2,\cdots,\tau\tag{18}\]
\emph{introduced above.} This exhausts all the \(l=\varrho_1+\varrho_2+\cdots+\varrho_{\tau}\) distinct ideals originally denoted by \(\mathfrak{P}^{(1)}\), \(\mathfrak{P}^{(2)}\), \(\cdots\), \(\mathfrak{P}^{(l)}\). For the proof note only that by \Go{en-f-FR3-161}{pp. 161} ff. the product of the \(\nu\) ideals relatively conjugate to \(\mathfrak{P}_{i1}\) is an ideal stemming from \(\mathfrak{k}\) whose stem \NFolio{FR3}{189}is the partial norm \(N_{\mathfrak{k}}(\mathfrak{P}_{i1})\) of \(\mathfrak{P}_{i1}\), \(\mathfrak{P}_{i2}\), \(\cdots\) with respect to \(\mathfrak{k}\) and hence the power \(\mathfrak{p}_i^{g_i}\) of the prime ideal \(\mathfrak{p}_i\) of \(\mathfrak{k}\) that the ideals \Go{en-eq-517-18}{(18)} divide [cf. also \Go{en-eq-452-6}{(6)}, \Go{en-f-FR3-164}{p. 164}]. Thus we have
\[[\mathfrak{p}_i^{g_i}]_{\mathfrak{K}}=(\mathfrak{P}_{i1}\cdot\mathfrak{P}_{i2}\cdots\mathfrak{P}_{i,\varrho_i})^{\sigma_i},\quad i=1,2,\cdots,\tau\tag{19}\]
where \(g_i\) denotes the relative degree of the prime ideals \Go{en-eq-517-18}{(18)} with respect to \(\mathfrak{k}\). Comparison with \Go{en-eq-514-4}{(4)} shows that the numbers \(\varrho_1\), \(\varrho_2\), \(\cdots\), \(\varrho_{\tau}\) just introduced in our group-theoretical argument are indeed equal to the \(\varrho\) of \Go{en-eq-514-4}{(4)}, and for the exponents \(\lambda_i\) in \Go{en-eq-514-4}{(4)} we find further the equations\Fn{As \Sp{Dedekind} points out in the place cited, \(\lambda_i\) is the order of the intersection \(\mathfrak{G}_{\lambda_i}=\mathfrak{D}(S_i\cdot\mathfrak{G}_{\lambda}\cdot S_i^{-1},\mathfrak{G}_{\nu})\), where \(\mathfrak{G}_{\lambda}\) denotes the inertia group of \(\mathfrak{P}\).}
\[g_i\cdot\lambda_i=\sigma_i.\tag{20}\]
If \(g_i'\) is the degree of the prime ideal \(\mathfrak{p}_i\) of \(\mathfrak{k}\), we have
\[\mathsf{N}(\mathfrak{p}_i)=p^{g_i'},\quad N_{\mathfrak{k}}(\mathfrak{P}_{i1})=\mathfrak{p}_i^{g_i}.\tag{21}\]
From \Go{en-eq-447-18}{(18)}, \Go{en-f-FR3-162}{p. 162}, we then find
\[p^{g}=N(\mathfrak{P}_{i1})=\mathsf{N}\left(N_{\mathfrak{k}}(\mathfrak{P}_{i1})\right)=\mathsf{N}(\mathfrak{p}_i^{g_i})=p^{g_i\cdot g_i'}\]
which gives
\[g_i\cdot g_i'=g,\quad i=1,2,\cdots,\tau\text{\FnM{en19}}.\tag{22}\]\par\nobreak \FnT{en19}{\Sp{Hilbert} discusses the differents and discriminants of the divisors of a \Sp{Galois} number field in § 46 of his report on the theory of algebraic number fields. Cf. vol. 4 of the Jahresbericht der Deutschen Mathem. Vereinigung, pp. 259 ff.}

\selectlanguage{english}\frenchspacing
\clearpage\VolumeStart{2.1}{Part Two. Particular Number Fields}
\UnitStart{2.1}{PART TWO, CHAPTER 1}{2.1. Cyclotomic Fields}
\Source{Braunschweig: Vieweg, 1928, pp.~190--231}
\PaperTitle{\NFolio{FR3}{190}Chapter One.\NL Cyclotomic Fields.}
\Head{\SecKey{2.1-s1}\HeadMark{2.1-h518}{§ 1. Cyclotomic Fields of Roots of Unity of Prime Degree q}§ 1. Cyclotomic Fields of Roots of Unity of Prime Degree \(q\).}
The classical examples that have always served to illustrate the general theory of fields are quadratic fields and cyclotomic fields. We begin with the latter and must go back to the preliminary developments in \GoV{I}{en-f-FR1-399}{I, 399} to 410. Following \GoV{I}{en-f-FR1-401}{I, 401}, by the ``cyclotomic field of the \(m\)th roots of unity'' we mean the \Sp{Galois} number field \(\mathfrak{K}\) of degree \(n=\varphi(m)\) that arises on adjoining the \(\varphi(m)\) primitive \(m\)th roots of unity to the rational field \(\mathfrak{R}\). Since each of these \(\varphi(m)\) roots of unity can be expressed as a power of any other, it already suffices to adjoin one of them. For example, take the root of unity
\[\EqKey{en-eq-519-1}\varepsilon=e^{\frac{2i\pi}{m}}.\tag{1}\]
The number \(\varepsilon\) is a root of the irreducible cyclotomic equation of degree \(\varphi(m)\), an integer and even a ``unit'' of the cyclotomic field \(\mathfrak{K}=(\mathfrak{R},\varepsilon)\).

Now let \(m=q\) be, to begin with, an odd prime. The irreducible cyclotomic equation then has degree \(n=q-1\) and the form
\[\EqKey{en-eq-520-2}f(x)=x^{q-1}+x^{q-2}+\cdots+x+1=0.\tag{2}\]
Its solutions are \(\varepsilon\), \(\varepsilon^{2}\), \(\cdots\), \(\varepsilon^{q-1}\), and on putting \(x=1\) in the decomposition of \(f(x)\) into linear factors
\[x^{q-1}+x^{q-2}+\cdots+x+1=(x-\varepsilon)(x-\varepsilon^{2})\cdots(x-\varepsilon^{q-1})\]
we infer the following decomposition of the prime \(q\) in the field
\[\EqKey{en-eq-520-3}q=(1-\varepsilon)(1-\varepsilon^{2})(1-\varepsilon^{3})\cdots(1-\varepsilon^{q-1})\tag{3}\]
into \((q-1)\) factors. \emph{These \((q-1)\) factors are associate integers of \(\mathfrak{K}\).} For if \(l\) is one of the numbers 2, 3, \(\cdots\), \(q-1\) \NFolio{FR3}{191}and \(l'\) denotes the number in this sequence that satisfies the congruence \(l\cdot l'\equiv 1 \pmod{q}\), we have
\[\begin{aligned}\frac{1-\varepsilon^{l}}{1-\varepsilon}&=1+\varepsilon+\varepsilon^{2}+\cdots+\varepsilon^{l-1},\\ \frac{1-\varepsilon}{1-\varepsilon^{l}}&=\frac{1-\varepsilon^{l\cdot l'}}{1-\varepsilon^{l}}=1+\varepsilon^{l}+\varepsilon^{2l}+\cdots+\varepsilon^{(l'-1)l},\end{aligned}\]
so that in both cases on the left we have integers, hence units of \(\mathfrak{K}\). Denoting the first of these units by
\[\eta_l=\frac{1-\varepsilon^{l}}{1-\varepsilon},\quad l=2,3,\cdots,q-1\tag{4}\]
we find
\[1-\varepsilon^{l}=\eta_l(1-\varepsilon),\quad q=\eta_2\cdot\eta_3\cdots\eta_{q-1}\cdot(1-\varepsilon)^{q-1}.\tag{5}\]
From the theorems on the decomposition of rational primes in fields of degree \(n\) it follows that \emph{the rational prime \(q\), or more precisely the principal ideal \([q]\) in the cyclotomic field of the \(q\)th roots of unity, is a power of a prime ideal of the first degree with exponent \((q-1)\):}
\[[q]=\mathfrak{q}^{q-1},\quad \mathfrak{q}=[1-\varepsilon],\quad N(\mathfrak{q})=q.\tag{6}\]

By \GoV{I}{en-xq-408-3}{(3)} in \GoV{I}{en-f-FR1-408}{I, 408} the discriminant \(D\) of the cyclotomic equation and hence also of the system of numbers 1, \(\varepsilon\), \(\varepsilon^{2}\), \(\cdots\), \(\varepsilon^{q-2}\) is given by
\[D=(-1)^{\frac{q-1}{2}}q^{q-2}\tag{7}\]
If we put \(1-\varepsilon=\theta\), the system 1, \(\theta\), \(\theta^{2}\), \(\cdots\), \(\theta^{q-2}\) is obtained from 1, \(\varepsilon\), \(\varepsilon^{2}\), \(\cdots\), \(\varepsilon^{q-2}\) by an integral substitution of determinant \(\pm 1\), so that we also have
\[D(1,\theta,\theta^{2},\cdots,\theta^{q-2})=(-1)^{\frac{q-1}{2}}q^{q-2}\tag{8}\]
Every integer \(\alpha\) of \(\mathfrak{K}\) can certainly be written in the form
\[\EqKey{en-eq-521-9}\alpha=\frac{a_0+a_1\theta+a_2\theta^{2}+\cdots+a_{q-2}\theta^{q-2}}{q^{r}}\tag{9}\]
with rational integers \(a\), where the exponent \(r\) belongs to the interval \(0\leqq r\leqq q-2\). We take \(r\) as small as possible and suppose there were an integer \(\alpha\) in \(\mathfrak{K}\) with \(r>0\), for which then the \(a\) would not all be divisible by \(q\). Let \(a_s\) be the first coefficient not divisible by \(q\). Then since \(q^{r}\alpha\) is divisible by \(q\) we have
\[a_s\theta^{s}+a_{s+1}\theta^{s+1}+\cdots+a_{q-2}\theta^{q-2}\equiv 0 \pmod{q}.\]
Since \(s+1\leqq q-1\) and so \(q\) is divisible by \(\mathfrak{q}^{s+1}=[\theta]^{s+1}\), it follows that
\[a_s\theta^{s}\equiv 0 \pmod{\mathfrak{q}^{s+1}}.\]
Thus \(a_s\) is divisible by \(\mathfrak{q}\), and hence as a rational integer by \(q\), contrary to our assumption \(r>0\). We thus have the theorem: \emph{The numbers 1, \(\theta\), \(\theta^{2}\), \(\cdots\), \(\theta^{q-2}\) and hence also the numbers 1, \(\varepsilon\), \(\varepsilon^{2}\), \(\cdots\), \(\varepsilon^{q-2}\)} \NFolio{FR3}{192}\emph{form a basis of the cyclotomic field \(\mathfrak{K}\) of the \(q\)th roots of unity, so that the fundamental number of this field is given by}
\[\mathbf{D}=(-1)^{\frac{q-1}{2}}q^{q-2}.\tag{10}\]

If \(p\) is a rational prime different from \(q\), then since \(p\) does not divide the fundamental number, \([p]\) can be decomposed into the product of \(\lambda\) distinct conjugate prime ideals of degree \(g'\) in the cyclotomic field \(\mathfrak{K}\)\Fn{Cf. in particular the theorems on \Go{en-f-FR3-171}{pp. 171} ff. on the decomposition of primes in \Sp{Galois} number fields.},
\[[p]=\mathfrak{p}_1\cdot\mathfrak{p}_2\cdots\mathfrak{p}_{\lambda},\quad \lambda\cdot g'=q-1\tag{11}\]
where the product \(\lambda\cdot g'\) gives the degree \((q-1)\) of the field. To determine \(g'\) we argue as follows. If for one of the prime ideals \(\mathfrak{p}\) dividing \(p\) and two nonnegative rational integers \(t\) and \(u>t\) the congruence
\[\EqKey{en-eq-522-12}\varepsilon^{t}\equiv\varepsilon^{u},\quad \varepsilon^{t}(1-\varepsilon^{u-t})\equiv 0 \pmod{\mathfrak{p}}\tag{12}\]
is to hold, we must have \(u\equiv t \pmod{q}\). For if \(u\not\equiv t \pmod{q}\), the number on the left of the second congruence \Go{en-eq-522-12}{(12)} would be an associate of \(\theta=1-\varepsilon\) and hence could not be divisible by \(\mathfrak{p}\), since \(\mathfrak{p}\) differs from \(\mathfrak{q}\). Now by \Go{en-eq-114-7}{(7)}, \Go{en-f-FR3-35}{p. 35}, we have the congruence
\[\varepsilon^{p^{g'}}\equiv\varepsilon \pmod{\mathfrak{p}}\]
from which according to the preceding observation we must infer the further congruence
\[p^{g'}\equiv 1 \pmod{q}\tag{13}\]
Thus if we take \(g\) to mean the least positive rational integer satisfying the congruence
\[\EqKey{en-eq-522-14}p^{g}\equiv 1 \pmod{q}\tag{14}\]
we certainly have \(g'\geqq g\). On the other hand, start with any integer
\[\alpha=a_0+a_1\varepsilon+a_2\varepsilon^{2}+\cdots+a_{q-2}\varepsilon^{q-2}\]
of \(\mathfrak{K}\) and by repeatedly raising to the \(p\)th power, using \Sp{Fermat}'s theorem of the theory of rational numbers, infer
\[\left.\begin{array}{l}\alpha^{p}\equiv a_0+a_1\varepsilon^{p}+a_2\varepsilon^{2p}+\cdots+a_{q-2}\varepsilon^{(q-2)p},\\ \alpha^{p^{2}}\equiv a_0+a_1\varepsilon^{p^{2}}+a_2\varepsilon^{2p^{2}}+\cdots+a_{q-2}\varepsilon^{(q-2)p^{2}},\\ \hdotsfor{1}\\ \alpha^{p^{g}}\equiv a_0+a_1\varepsilon^{p^{g}}+a_2\varepsilon^{2p^{g}}+\cdots+a_{q-2}\varepsilon^{(q-2)p^{g}},\end{array}\right\} \pmod{\mathfrak{p}}.\]
In view of \Go{en-eq-522-14}{(14)} the last congruence gives
\[\alpha^{p^{g}}\equiv a_0+a_1\varepsilon+a_2\varepsilon^{2}+\cdots+a_{q-2}\varepsilon^{q-2} \pmod{\mathfrak{p}}\]
so that every integer \(\alpha\) of \(\mathfrak{K}\) satisfies the congruence
\[\alpha^{p^{g}}\equiv\alpha \pmod{\mathfrak{p}}\]
\NFolio{FR3}{193}Now there are \(p^{g'}\mon{\mathfrak{p}}\) incongruent integers of \(\mathfrak{K}\). By a theorem on \Go{en-f-FR3-33}{p. 33} this number must therefore be \(\leqq p^{g}\), and so \(g'\leqq g\). Thus \(g'=g\) is established, and we reach the result: \emph{To decompose any prime \(p\) different from \(q\) in the cyclotomic field \(\mathfrak{K}\) of the \(q\)th roots of unity, find the least positive exponent \(g\) that satisfies congruence} \Go{en-eq-522-14}{(14)} \emph{and calculate \(\lambda\) from \(\lambda\cdot g=q-1\). Then \([p]\) splits in \(\mathfrak{K}\) into a product of \(\lambda\) distinct conjugate prime ideals of degree \(g\):}
\[[p]=\mathfrak{p}_1\cdot\mathfrak{p}_2\cdots\mathfrak{p}_{\lambda},\quad \lambda\cdot g=q-1.\tag{15}\]

Since in 1, \(\varepsilon\), \(\varepsilon^{2}\), \(\cdots\), \(\varepsilon^{q-2}\) we have a basis of the field, the difficulty discussed on \Go{en-f-FR3-57}{p. 57} does not yet arise in the cyclotomic field of the \(q\)th roots of unity. Thus to decompose a rational prime \(p\) different from \(q\) into prime ideals, we must decompose the function \(f(x)\mon{p}\) given in \Go{en-eq-520-2}{(2)} into the \(\lambda\) distinct primary prime functions. The prime ideal factors then follow by the theorem on \Go{en-f-FR3-57}{p. 57}.

As an example we consider the biquadratic field \(\mathfrak{K}\) belonging to \(q=5\) and so put
\[\EqKey{en-eq-524-16}f(x)=x^{4}+x^{3}+x^{2}+x+1.\tag{16}\]
Here we readily establish the following result. If \(p\equiv 1 \pmod{5}\), then \([p]\) is a product of four prime ideals of the first degree in the field \(\mathfrak{K}\). If \(p\equiv 2\) or \(3 \pmod{5}\), then \([p]\) is a prime ideal of the fourth degree. Finally if \(p\equiv 4 \pmod{5}\), then \([p]\) splits into the product of two prime ideals of the second degree. Thus \(\mkern-8mu\mon{11}\) we have for the function \Go{en-eq-524-16}{(16)} the following decomposition into the product of four linear prime functions
\[f(x)\equiv(x+2)(x-3)(x-4)(x-5) \pmod{11}.\]
Since \(N(\varepsilon+2)=11\), the four corresponding prime ideals (cf. \Go{en-f-FR3-57}{p. 57})
\[\mathfrak{p}_1=[\varepsilon+2,11],\quad \mathfrak{p}_2=[\varepsilon-3,11],\quad \mathfrak{p}_3=[\varepsilon-4,11],\quad \mathfrak{p}_4=[\varepsilon-5,11]\]
are principal ideals. One easily verifies that
\[\mathfrak{p}_1=[\varepsilon+2],\quad \mathfrak{p}_2=[\varepsilon^{2}+2],\quad \mathfrak{p}_3=[\varepsilon^{3}+2],\quad \mathfrak{p}_4=[\varepsilon^{4}+2]\]
Further, \(\mkern-8mu\mon{19}\) we have the decomposition into two prime functions of the second degree
\[f(x)\equiv(x^{2}-4x+1)(x^{2}+5x+1) \pmod{19}.\]
Here too the two prime ideals of the second degree
\[\mathfrak{p}_1=[\varepsilon^{2}-4\varepsilon+1,19],\quad \mathfrak{p}_2=[\varepsilon^{2}+5\varepsilon+1,19]\]
are principal ideals, since already \(N(\varepsilon^{2}-4\varepsilon+1)=19^{2}\). It is convenient to write the two ideals in the form
\[\mathfrak{p}_1=[\varepsilon+\varepsilon^{-1}-4],\quad \mathfrak{p}_2=[\varepsilon^{2}+\varepsilon^{-2}-4]\]
They stem from the quadratic field \(\mathfrak{k}=(\mathfrak{R},\varepsilon+\varepsilon^{-1})\) contained in \(\mathfrak{K}\). What we have here is the real quadratic field \(\mathfrak{k}=(\mathfrak{R},\sqrt{5})\) and the decomposition of the rational prime \(-19\) into the two conjugate primes \((1\pm 2\sqrt{5})\) of the field \(\mathfrak{k}\), which remain primes in \(\mathfrak{K}\) as well.

\NFolio{FR3}{194}\Head{\SecKey{2.1-s2}\HeadMark{2.1-h525}{§ 2. Cyclotomic Fields of Roots of Unity of Prime Power Degree q\textasciicircum{}ν}§ 2. Cyclotomic Fields of Roots of Unity of Prime Power Degree \(q^{\nu}\).}
Let the degree \(m\) of the root of unity \(\varepsilon\) given in \Go{en-eq-519-1}{(1)}, \Go{en-f-FR3-190}{p. 190}, now be the power \(q^{\nu}\) of the rational prime \(q\), which may now also equal 2, with exponent \(\nu>1\). By \GoV{I}{en-f-FR1-401}{I, 401}, \(\varepsilon\) satisfies the irreducible equation
\[\EqKey{en-eq-526-1}f(x)=x^{(q-1)q^{\nu-1}}+x^{(q-2)q^{\nu-1}}+x^{(q-3)q^{\nu-1}}+\cdots+x^{q^{\nu-1}}+1=0\tag{1}\]
of degree \(\varphi(q^{\nu})=(q-1)q^{\nu-1}\), whose roots are the powers \(\varepsilon^{l}\), where \(l\) runs through a system of \(\varphi(q^{\nu})\mon{q^{\nu}}\) incongruent rational integers not divisible by \(q\). They give all the ``primitive'' roots of unity of degree \(q^{\nu}\).

Again put \(x=1\) in the decomposition into linear factors
\[f(x)=\prod_{l}(x-\varepsilon^{l})\]
and we find
\[q=\prod_{l}(1-\varepsilon^{l}).\tag{2}\]
Just as on \Go{en-f-FR3-191}{p. 191}, we find in the \((q-1)q^{\nu-1}\) numbers
\[\eta_l=\frac{1-\varepsilon^{l}}{1-\varepsilon}\tag{3}\]
units of the field \(\mathfrak{K}\), the first of which is \(\eta_1=1\). It follows that
\[q=(1-\varepsilon)^{(q-1)q^{\nu-1}}\cdot\prod_{l}\eta_l.\tag{4}\]
Putting \(1-\varepsilon=\theta\) as above, we conclude: \emph{The rational prime \(q\), or more precisely the principal ideal \([q]\) in the cyclotomic field of the roots of unity of degree \(q^{\nu}\), is the \(\varphi(q^{\nu})\)th power of a prime ideal of the first degree:}
\[\EqKey{en-eq-527-5}[q]=\mathfrak{q}^{(q-1)q^{\nu-1}},\quad \mathfrak{q}=[1-\varepsilon]=[\theta],\quad N(\mathfrak{q})=q.\tag{5}\]

To determine the discriminant of equation \Go{en-eq-526-1}{(1)} we start from \GoV{I}{en-eq-1146-12}{(12)} in \GoV{I}{en-f-FR1-401}{I, 401},
\[x^{q^{\nu}}-1=(x^{q^{\nu-1}}-1)f(x)\]
and, differentiating and substituting \(\varepsilon\) for \(x\), we find
\[\begin{aligned}q^{\nu}x^{q^{\nu}-1}&=(x^{q^{\nu-1}}-1)f'(x)+q^{\nu-1}x^{q^{\nu-1}-1}f(x),\\ q^{\nu}\cdot\varepsilon^{-1}&=(\varepsilon^{q^{\nu-1}}-1)f'(\varepsilon).\end{aligned}\]
The different \(d(\varepsilon)\) is thus given by
\[\EqKey{en-eq-528-6}d(\varepsilon)=f'(\varepsilon)=-\frac{q^{\nu}\varepsilon^{-1}}{1-\varepsilon^{q^{\nu-1}}}.\tag{6}\]
We calculate the discriminant \(D(\varepsilon)\) of the cyclotomic equation \Go{en-eq-526-1}{(1)} by formula \Go{en-eq-35-11}{(11)}, \Go{en-f-FR3-9}{p. 9},
\[D(\varepsilon)=(-1)^{1/2\varphi(\varphi-1)}N\left(d(\varepsilon)\right)\]
where we have put \(\varphi\) for \(\varphi(q^{\nu})\) for short. By \Go{en-eq-526-1}{(1)} we have \(N(\varepsilon^{-1})=1\). If for short we put further
\[\varepsilon^{q^{\nu-1}}=e^{\frac{2i\pi}{q}}=\varepsilon_0\]
\NFolio{FR3}{195}we have
\[N\left(1-\varepsilon^{q^{\nu-1}}\right)=\prod_{l}\left(1-\varepsilon^{lq^{\nu-1}}\right)=\left(\prod_{l=1}^{q-1}(1-\varepsilon_0^{l})\right)^{q^{\nu-1}}\]
and, using \Go{en-eq-520-3}{(3)}, \Go{en-f-FR3-190}{p. 190}, we find for this norm
\[N\left(1-\varepsilon^{q^{\nu-1}}\right)=q^{q^{\nu-1}}.\]
Formula \Go{en-eq-528-6}{(6)} then gives
\[D(\varepsilon)=(-1)^{1/2\varphi(\varphi+1)}q^{q^{\nu-1}(\nu(q-1)-1)}.\tag{7}\]
It is easy to settle the sign precisely. We arrive at the theorem: \emph{The discriminant of the cyclotomic equation} \Go{en-eq-526-1}{(1)} \emph{for the degree of division \(m=q^{\nu}\) is}
\[\EqKey{en-eq-528-8}D=\pm q^{q^{\nu-1}(\nu(q-1)-1)}\tag{8}\]
\emph{where the lower sign applies for \(m=4\) and for \(q\equiv 3 \pmod{4}\) and the upper sign otherwise.}

Since the systems of numbers 1. \(\varepsilon\), \(\varepsilon^{2}\), \(\cdots\), \(\varepsilon^{\varphi-1}\) and 1, \(\theta\), \(\theta^{2}\), \(\cdots\), \(\theta^{\varphi-1}\) are again connected by an integral linear substitution of determinant \(\pm 1\), \Go{en-eq-528-8}{(8)} also gives the discriminant of the latter system of numbers. Writing the integers \(\alpha\) of \(\mathfrak{K}\) as in \Go{en-eq-521-9}{(9)}, \Go{en-f-FR3-191}{p. 191}, we see by simply adapting the argument of \Go{en-f-FR3-191}{pp. 191} ff. that here too the numbers 1, \(\theta\), \(\theta^{2}\), \(\cdots\), \(\theta^{\varphi-1}\) form a basis of the field. This establishes the following theorem: \emph{The numbers}
\[1,\varepsilon,\varepsilon^{2},\cdots,\varepsilon^{\varphi-1}=\varepsilon^{(q-1)q^{\nu-1}-1}\tag{9}\]
\emph{form a basis of the cyclotomic field \(\mathfrak{K}\) of the roots of unity of degree \(q^{\nu}\), and so the fundamental number \(\mathbf{D}\) of this field equals the discriminant that} \Go{en-eq-528-8}{(8)} \emph{gives.}

The decomposition of every rational prime \(p\) different from \(q\), or more precisely of the principal ideal \([p]\), in the cyclotomic field \(\mathfrak{K}\) is just as easy as in the case of the preceding section. Since \(p\) does not divide \(\mathbf{D}\), we have at any rate the expression
\[[p]=\mathfrak{p}_1\cdot\mathfrak{p}_2\cdots\mathfrak{p}_{\lambda},\quad \lambda\cdot g'=(q-1)q^{\nu-1}\]
where \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\cdots\), \(\mathfrak{p}_{\lambda}\) are all distinct prime ideals of degree \(g'\). Then by \Go{en-eq-114-7}{(7)}, \Go{en-f-FR3-35}{p. 35},
\[\varepsilon^{p^{g'}}\equiv\varepsilon \pmod{\mathfrak{p}}\]
where \(\mathfrak{p}\) is one of these \(\lambda\) prime ideals. If the congruence
\[\varepsilon^{t}\equiv\varepsilon^{u},\quad \varepsilon^{t}(1-\varepsilon^{u-t})\equiv 0 \pmod{\mathfrak{p}}\]
is to hold at all, we must have \(u\equiv t \pmod{q^{\nu}}\). For otherwise \((1-\varepsilon^{u-t})\) is an integer whose norm is a power of \(q\) and which for this very reason cannot belong to the ideal \(\mathfrak{p}\). Thus in any case we have
\[p^{g'}\equiv 1 \pmod{q^{\nu}}.\]
Let \(g\) again be the least positive rational integer for which
\[\EqKey{en-eq-530-10}p^{g}\equiv 1 \pmod{q^{\nu}}\tag{10}\]
\NFolio{FR3}{196}Then we show exactly as on \Go{en-f-FR3-192}{p. 192} that for every integer \(\alpha\) of \(\mathfrak{K}\) we have the congruence
\[\alpha^{p^{g}}\equiv\alpha \pmod{\mathfrak{p}}\]
We conclude as above that \(g'=g\): \emph{A rational prime \(p\) different from \(q\), or more precisely the principal ideal \([p]\), decomposes in the field \(\mathfrak{K}\) of the roots of unity of degree \(q^{\nu}\) into \(\lambda\) distinct conjugate prime ideals}
\[\EqKey{en-eq-530-11}[p]=\mathfrak{p}_1\cdot\mathfrak{p}_2\cdots\mathfrak{p}_{\lambda},\quad \lambda\cdot g=(q-1)q^{\nu-1}\tag{11}\]
\emph{of degree \(g\), where \(g\) is the least positive rational integer satisfying congruence} \Go{en-eq-530-10}{(10)} \emph{and we determine \(\lambda\) as the second equation} \Go{en-eq-530-11}{(11)} \emph{prescribes.}

\Head{\SecKey{2.1-s3}\HeadMark{2.1-h531}{§ 3. Cyclotomic Fields of Roots of Unity of Arbitrary Degree m}§ 3. Cyclotomic Fields of Roots of Unity of Arbitrary Degree \(m\).}
Now let \(m\) be any positive rational integer whose decomposition into prime factors in the rational field is given by
\[m=q_1^{\nu_1}\cdot q_2^{\nu_2}\cdots\tag{1}\]
The corresponding cyclotomic field is \(\mathfrak{K}=(\mathfrak{R},\varepsilon)\), where the primitive \(m\)th root of unity \(\varepsilon\) is to be given by \Go{en-eq-519-1}{(1)}, \Go{en-f-FR3-190}{p. 190}. The degree of this field \(\mathfrak{K}\) is
\[\varphi(m)=(q_1-1)q_1^{\nu_1-1}\cdot(q_2-1)q_2^{\nu_2-1}\cdots\tag{2}\]
and following \GoV{I}{en-eq-1146-10}{(10)} in \GoV{I}{en-f-FR1-401}{I, 401} we write the corresponding irreducible cyclotomic equation for the \(m\)th degree of division as
\[\EqKey{en-eq-532-3}f(x)=x^{\varphi}+a_1x^{\varphi-1}+\cdots+a_{\varphi-1}x+1=0.\tag{3}\]

In generalizing the preceding theorems to the present degree \(m\) we must use the argument of mathematical induction. Suppose that \(m_1\) and \(m_2\) are two coprime degrees of division and denote the two corresponding cyclotomic fields by
\[\mathfrak{K}_1=(\mathfrak{R},\varepsilon_1),\quad \mathfrak{K}_2=(\mathfrak{R},\varepsilon_2)\]
where \(\varepsilon_1\) and \(\varepsilon_2\) satisfy the irreducible cyclotomic equations
\[f_1(x)=0,\quad f_2(x)=0\tag{4}\]
of degrees \(\varphi_1=\varphi(m_1)\) and \(\varphi_2=\varphi(m_2)\) and are the primitive roots of unity
\[\varepsilon_1=e^{\frac{2i\pi}{m_1}},\quad \varepsilon_2=e^{\frac{2i\pi}{m_2}}\tag{5}\]
of degrees \(m_1\) and \(m_2\). Suppose we already know that the fundamental numbers \(\mathbf{D}_1\) and \(\mathbf{D}_2\) of the fields \(\mathfrak{K}_1\) and \(\mathfrak{K}_2\) are products of powers of the rational primes dividing \(m_1\) and \(m_2\) respectively, and that in
\[1,\varepsilon_1,\varepsilon_1^{2},\cdots,\varepsilon_1^{\varphi_1-1}\text{ and }1,\varepsilon_2,\varepsilon_2^{2},\cdots,\varepsilon_2^{\varphi_2-1}\tag{6}\]
we have bases of the two fields \(\mathfrak{K}_1\) and \(\mathfrak{K}_2\).

Adjoining the number \(\varepsilon_2\) to \(\mathfrak{K}_1\) gives, since \(m_1\) and \(m_2\) are coprime, the cyclotomic field \(\mathfrak{K}=(\mathfrak{K}_1,\varepsilon_2)\) of the roots of unity of degree \(m=m_1\cdot m_2\). The degree of this field \(\mathfrak{K}\) is
\[\varphi=\varphi(m)=\varphi(m_1)\cdot\varphi(m_2)=\varphi_1\cdot\varphi_2.\]
\NFolio{FR3}{197}If \(l_1\) runs through a system of \(\varphi_1\mon{m_1}\) incongruent integers coprime to \(m_1\) and \(l_2\) does likewise for \(m_2\), the \(\varphi\) numbers \((l_1m_2+l_2m_1)\) form a system of \(\varphi\mon{m}\) incongruent numbers coprime to \(m\). In particular we can choose the \(l\) so that \((l_1m_2+l_2m_1)\) is congruent to \(1\mon{m}\) and thus
\[\EqKey{en-eq-534-7}\varepsilon_1^{l_1}\cdot\varepsilon_2^{l_2}=e^{\frac{2i\pi}{m}}=\varepsilon\tag{7}\]
The field \(\mathfrak{K}\) now has degree \(\varphi_2\) with respect to \(\mathfrak{K}_1\)\Fn{By \GoV{I}{en-f-FR1-407}{I, 407} the equation \(f_2(x)=0\) is irreducible over \(\mathfrak{K}_1\) as well.}. The numbers relatively conjugate to the primitive number \(\varepsilon\) of \(\mathfrak{K}\) with respect to \(\mathfrak{K}_1\) are
\[\EqKey{en-eq-534-8}\theta=\varepsilon_1^{l_1}\cdot\varepsilon_2,\quad \theta'=\varepsilon_1^{l_1}\cdot\varepsilon_2',\quad \cdots,\quad \theta^{(\varphi_2-1)}=\varepsilon_1^{l_1}\cdot\varepsilon_2^{(\varphi_2-1)}\tag{8}\]
where the second factors on the right are the primitive roots of unity of degree \(m_2{}\), that is, the numbers \(\varepsilon_2^{l_2}\), and \(l_1\) denotes the particular exponent occurring in \Go{en-eq-534-7}{(7)}. For the partial different of \(\theta\) we find
\[d_{\mathfrak{K}_1}(\theta)=\varepsilon_1^{l_1(\varphi_2-1)}d(\varepsilon_2)\]
where \(d(\varepsilon_2)\) is the different of \(\varepsilon_2\) in \(\mathfrak{K}_2\). Thus the partial different \(\mathfrak{D}_{\mathfrak{K}_1}\) of \(\mathfrak{K}\) with respect to \(\mathfrak{K}_1\) divides the different of the field \(\mathfrak{K}_2\) and for this very reason the partial discriminant \(\mathbf{D}_{\mathfrak{K}_1}\) of \(\mathfrak{K}\) with respect to \(\mathfrak{K}_1\) divides the fundamental number \(\mathbf{D}_2\). If we use \(\mathsf{N}\) as the symbol for the norm in \(\mathfrak{K}_1\), then since \(\mathfrak{K}_1\) has degree \(\varphi_1\), \(\mathsf{N}(\mathbf{D}_{\mathfrak{K}_1})\) divides \(\mathbf{D}_2^{\varphi_1}\). For the fundamental number \(\mathbf{D}\) of \(\mathfrak{K}\), rule \Go{en-eq-461-10}{(10)}, \Go{en-f-FR3-168}{p. 168}, gives
\[|\mathbf{D}|=|\mathbf{D}_1^{\varphi_2}|\cdot\mathsf{N}(\mathbf{D}_{\mathfrak{K}_1}).\]
The second factor divides \(\mathbf{D}_2^{\varphi_1}\), and by hypothesis \(\mathbf{D}_1\) and \(\mathbf{D}_2\) are coprime. Since we can also start the argument from \(\mathfrak{K}=(\mathfrak{K}_2,\varepsilon_1)\), we have proved the following theorem: \emph{The fundamental number \(\mathbf{D}\) of the field \(\mathfrak{K}\) composed of \(\mathfrak{K}_1\) and \(\mathfrak{K}_2\) is given by}
\[|\mathbf{D}|=|\mathbf{D}_1^{\varphi_2}\cdot\mathbf{D}_2^{\varphi_1}|\tag{9}\]
\emph{apart from the sign, and so is again a product of powers of the rational primes dividing \(m\).}

The preceding argument also shows that the number different \(d_{\mathfrak{K}_1}(\theta)\) equals the partial different \(\mathfrak{D}_{\mathfrak{K}_1}\) of \(\mathfrak{K}\) with respect to \(\mathfrak{K}_1\). By \Go{en-f-FR3-167}{pp. 167} ff. the ring \(\mathfrak{O}_{\mathfrak{K}_1}(\theta)\) accordingly contains all the integers of \(\mathfrak{K}\). Thus with the definition \Go{en-eq-534-8}{(8)} of \(\theta\) we can write every integer of \(\mathfrak{K}\) in the form
\[\alpha_0+\alpha_1\varepsilon_2+\alpha_2\varepsilon_2^{2}+\cdots+\alpha_{\varphi_2-1}\varepsilon_2^{\varphi_2-1}\]
with integers \(\alpha\) of \(\mathfrak{K}_1\). Since in 1, \(\varepsilon_1\), \(\varepsilon_1^{2}\), \(\cdots\), \(\varepsilon_1^{\varphi_1-1}\) we have a basis of the field \(\mathfrak{K}_1\), we can write every integer of \(\mathfrak{K}\) with rational ``integers'' \(a_{ik}\) in the form
\[\sum_{i,k}a_{ik}\varepsilon_1^{i}\varepsilon_2^{k},\quad i=0,1,\cdots,\varphi_1-1,\quad k=0,1,\cdots,\varphi_2-1\tag{10}\]
Each of the \(\varphi\) products \(\varepsilon_1^{i}\varepsilon_2^{k}\) is a (primitive or imprimitive) \(m\)th root of unity and as such a power of \(\varepsilon\). Every \NFolio{FR3}{198}such power with exponent \(\geqq\varphi\) can be expressed by means of the cyclotomic equation for the degree of division \(m\) as a linear combination of 1, \(\varepsilon\), \(\varepsilon^{2}\), \(\cdots\), \(\varepsilon^{\varphi-1}\) with rational integer coefficients. We have thus proved \emph{that for the field \(\mathfrak{K}\) too, 1, \(\varepsilon\), \(\varepsilon^{2}\), \(\cdots\), \(\varepsilon^{\varphi-1}\) form a basis.}

We have thus laid the groundwork for generalizing by induction the theorems on the fundamental number and basis of a cyclotomic field from the case of a prime power \(m=q^{\nu}\) to an arbitrary degree \(m\). We have the theorem: \emph{The cyclotomic field \(\mathfrak{K}\) of the roots of unity of arbitrary degree \(m\) has a fundamental number that can be written as a product of powers of the rational primes dividing \(m\). In every case the numbers}
\[1,\varepsilon,\varepsilon^{2},\cdots,\varepsilon^{\varphi(m)-1},\quad \varepsilon=e^{\frac{2i\pi}{m}}\tag{11}\]
\emph{give a basis of the field.} Thus the difficulty discussed on \Go{en-f-FR3-57}{p. 57} in decomposing the rational primes into prime ideals in \(\mathfrak{K}\) does not yet arise for any cyclotomic field.

By the degree of a power \(\varepsilon^{l}\) of \(\varepsilon\) we will mean the degree that \(\varepsilon^{l}\) has as a primitive root of unity. From the last theorem of \GoV{I}{en-f-FR1-402}{I, 402} we then have the corollary: \emph{The integer \((1-\varepsilon^{l})\) of \(\mathfrak{K}\) is a unit of this field if the degree of \(\varepsilon^{l}\) has at least two distinct rational prime divisors. On the other hand, \((1-\varepsilon^{l})\) is a divisor of \(q\) if the degree of \(\varepsilon^{l}\) is a power of a single prime \(q\) dividing \(m\).} If \(\mathfrak{p}\) is any prime ideal of \(\mathfrak{K}\) not dividing \(m\), the congruence
\[\varepsilon^{t}\equiv\varepsilon^{u},\quad \varepsilon^{t}(1-\varepsilon^{u-t})\equiv 0 \pmod{\mathfrak{p}}\]
holds if and only if \(u\equiv t \pmod{m}\). For otherwise \((1-\varepsilon^{u-t})\) is either a unit or coprime to \(\mathfrak{p}\).

With the aid of the last theorem we can now decompose a prime \(p\) not dividing \(m\) in the field \(\mathfrak{K}\) directly by the corresponding arguments given in \Go{en-2.1-s1}{§§ 1} and \Go{en-2.1-s2}{2}. We record at once the theorem: \emph{In the cyclotomic field \(\mathfrak{K}\) of the roots of unity of arbitrary degree \(m\), a rational prime \(p\) not dividing \(m\), or more precisely the principal ideal \([p]\), splits into \(\lambda\) distinct prime ideals of degree \(g\),}
\[\EqKey{en-eq-538-12}[p]=\mathfrak{p}_1\cdot\mathfrak{p}_2\cdots\mathfrak{p}_{\lambda},\quad \lambda\cdot g=\varphi(m)\tag{12}\]
\emph{where \(g\) is the least positive rational integer satisfying the congruence}
\[\EqKey{en-eq-538-13}p^{g}\equiv 1 \pmod{m}\tag{13}\]
\emph{and the second equation} \Go{en-eq-538-12}{(12)} \emph{gives \(\lambda\).}

Secondly, let \(q\) be a rational prime dividing \(m\), and let \(m=q^{\nu}\cdot m_0\), where \(m_0\) is not divisible by \(q\). Let \(\mathfrak{K}_1\) be the cyclotomic field of the roots of unity of degree \(q^{\nu}\) and \(\mathfrak{K}_2\) that of the roots of unity of degree \(m_0\). By \Go{en-f-FR3-194}{p. 194} the decomposition of \(q\) in \(\mathfrak{K}_1\) is given by
\[\EqKey{en-eq-539-14}[q]_{\mathfrak{K}_1}=\mathfrak{q}^{(q-1)q^{\nu-1}},\quad \mathfrak{q}=[1-\varepsilon^{m_0}],\quad N^{(\mathfrak{K}_1)}(\mathfrak{q})=q.\tag{14}\]
\NFolio{FR3}{199}On the other hand, by \Go{en-eq-538-12}{(12)} and \Go{en-eq-538-13}{(13)} we get as the decomposition of \(q\) in \(\mathfrak{K}_2\)
\[\EqKey{en-eq-539-15}[q]_{\mathfrak{K}_2}=\mathfrak{p}_1\cdot\mathfrak{p}_2\cdots\mathfrak{p}_{\lambda},\quad \lambda\cdot g=\varphi(m_0),\quad q^{g}\equiv 1 \pmod{m_0}\tag{15}\]
where the degree \(g\) of the \(\lambda\) distinct conjugate prime ideals \(\mathfrak{p}\) is the least positive exponent satisfying the accompanying congruence.

Since \(\mathfrak{q}\) does not divide the partial discriminant of \(\mathfrak{K}\) with respect to \(\mathfrak{K}_1\), this ideal splits in \(\mathfrak{K}\), by a theorem on \Go{en-f-FR3-168}{p. 168}, into distinct prime ideals
\[[\mathfrak{q}]_{\mathfrak{K}}=\mathfrak{q}_1\cdot\mathfrak{q}_2\cdots\mathfrak{q}_{\mu}\]
so that by \Go{en-eq-539-14}{(14)} we get as the decomposition of \(q\) in \(\mathfrak{K}\)
\[[q]_{\mathfrak{K}}=(\mathfrak{q}_1\cdot\mathfrak{q}_2\cdots\mathfrak{q}_{\mu})^{(q-1)q^{\nu-1}}.\tag{16}\]
But we must arrive at this decomposition from \Go{en-eq-539-15}{(15)} as well, so that each of the \(\lambda\) ideals \(\mathfrak{p}\) splits into the \(\varphi(q^{\nu})\)th power of a product of, say, \(\varkappa\) distinct prime ideals \(\mathfrak{q}\) of \(\mathfrak{K}\),
\[[\mathfrak{p}_1]_{\mathfrak{K}}=(\mathfrak{q}_1\cdot\mathfrak{q}_2\cdots\mathfrak{q}_{\varkappa})^{\varphi(q^{\nu})},\quad [\mathfrak{p}_2]_{\mathfrak{K}}=(\mathfrak{q}_{\varkappa+1}\cdots\mathfrak{q}_{2\varkappa})^{\varphi(q^{\nu})},\cdots\]
where necessarily \(\varkappa\lambda=\mu\). Let the relative degree of each of these ideals \(\mathfrak{q}\) with respect to \(\mathfrak{K}_2\) be \(g'\),
\[N_{\mathfrak{K}_2}(\mathfrak{q})=\mathfrak{p}^{g'}.\]
But for \(q\) as a number of \(\mathfrak{K}\) we have
\[\EqKey{en-eq-540-17}N^{(\mathfrak{K})}(q)=q^{\varphi(q^{\nu})\cdot\varphi(m_0)}.\tag{17}\]
If we insert between \(\mathfrak{R}\) and \(\mathfrak{K}\) the divisor \(\mathfrak{K}_2\) of \(\mathfrak{K}\), then by \Go{en-eq-447-18}{(18)}, \Go{en-f-FR3-162}{p. 162}, and the preceding equations, using \(\mathsf{N}\) to denote the norms in \(\mathfrak{K}_2\), we have
\[\begin{aligned}N^{(\mathfrak{K})}(q)&=\mathsf{N}\left(N_{\mathfrak{K}_2}(\mathfrak{q}_1\cdot\mathfrak{q}_2\cdots\mathfrak{q}_{\varkappa\lambda})^{\varphi(q^{\nu})}\right),\\ N^{(\mathfrak{K})}(q)&=\mathsf{N}(\mathfrak{p}^{g'\varkappa\lambda\varphi(q^{\nu})})=q^{gg'\varkappa\lambda\varphi(q^{\nu})}.\end{aligned}\]
Comparison with \Go{en-eq-540-17}{(17)} gives
\[\varphi(q^{\nu})\cdot\varphi(m_0)=\lambda g\varphi(q^{\nu})=gg'\varkappa\lambda\varphi(q^{\nu})\]
and hence \(g'\varkappa=1\), so that \(g'=1\), \(\varkappa=1\). We arrive at the theorem: \emph{If \(m=q^{\nu}\cdot m_0\) and \(m_0\) is not divisible by \(q\), then in the cyclotomic field \(\mathfrak{K}\) of the \(m\)th roots of unity, \([q]\) is the \(\varphi(q^{\nu})\)th power of a product of \(\lambda\) conjugate prime ideals of degree \(g\),}
\[\EqKey{en-eq-540-18}[q]=(\mathfrak{q}_1\cdot\mathfrak{q}_2\cdots\mathfrak{q}_{\lambda})^{(q-1)q^{\nu-1}},\quad \lambda g=\varphi(m_0),\quad q^{g}\equiv 1 \pmod{m_0}\tag{18}\]
\emph{where \(g\) is the least positive exponent satisfying the accompanying congruence and the second equation} \Go{en-eq-540-18}{(18)} \emph{gives \(\lambda\).}

\Head{\SecKey{2.1-s4}\HeadMark{2.1-h541}{§ 4. Units in Cyclotomic Fields}§ 4. Units in Cyclotomic Fields.}
By a theorem on \Go{en-f-FR3-198}{p. 198}, in the cyclotomic field \(\mathfrak{K}\) of the \(m\)th roots of unity, \((1-\varepsilon^{l})\) is a unit if the degree of \(\varepsilon^{l}\) (always taken to be a primitive root of unity) is divisible by at least two distinct rational \NFolio{FR3}{200}primes. If, on the other hand, the degree of \(\varepsilon^{l}\) is a power of the prime \(q\), then by \Go{en-f-FR3-194}{p. 194} it is
\[\frac{1-\varepsilon^{ll'}}{1-\varepsilon^{l}}\tag{1}\]
that is a unit, where \(l'\) is a rational integer not divisible by \(q\).

To apply \Sp{Dirichlet}'s unit theorem (\Go{en-f-FR3-141}{p. 141}), we must find out whether there can be other roots of unity in \(\mathfrak{K}\) besides the roots of unity 1, \(\varepsilon\), \(\varepsilon^{2}\), \(\cdots\), \(\varepsilon^{m-1}\) and, when \(m\) is odd, the additional roots \(-1\), \(-\varepsilon\), \(-\varepsilon^{2}\), \(\cdots\), \(-\varepsilon^{m-1}\)\Fn{When \(m\) is even, \(\varepsilon^{l+\frac{1}{2}m}=-\varepsilon^{l}\).}. By \Go{en-f-FR3-132}{p. 132} the roots of unity in \(\mathfrak{K}\) comprise all the roots of unity (primitive and imprimitive) of a certain degree \(m'\), which must of course be a multiple \(\mu m\) of \(m\). Since the primitive roots of unity of degree \(\mu m\) are solutions of an equation of degree \(\varphi(\mu m)\) irreducible over \(\mathfrak{R}\), \(\varphi(\mu m)\) cannot exceed the degree \(\varphi(m)\) of the field. Thus
\[\varphi(\mu m)\leqq\varphi(m).\]
This condition is not met if \(\mu\) and \(m\) have at least one prime divisor in common. If they are coprime, however, it follows that \(\varphi(\mu)\leqq 1\), and hence \(\mu=1\) or, only when \(m\) is odd, \(\mu=2\). The latter case brings us to the roots of unity \(-1\), \(-\varepsilon\), \(-\varepsilon^{2}\), \(\cdots\). \emph{In the cyclotomic field \(\mathfrak{K}\) of the \(m\)th roots of unity, the only roots of unity for odd \(m\) are \(\pm 1\), \(\pm\varepsilon\), \(\pm\varepsilon^{2}\), \(\cdots\), \(\pm\varepsilon^{m-1}\), and for even \(m\) just the \(m\) roots of unity 1, \(\varepsilon\), \(\varepsilon^{2}\), \(\cdots\), \(\varepsilon^{m-1}\).}

For the cyclotomic field \(\mathfrak{K}\) the numbers \(r\) and \(s\) in \Sp{Dirichlet}'s theorem on \Go{en-f-FR3-141}{p. 141} are given by \(r=0\) and \(s=\frac{1}{2}\varphi(m)\)\Fn{\(\varphi(m)\) is always even, since \(m>2\).}. We thus have a system of \(t=\frac{1}{2}\varphi(m)-1\) fundamental units \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_t\), in terms of which, with the aid of the root of unity \(\varepsilon\), all units of the field \(\mathfrak{K}\) can be expressed in the form
\[\pm\varepsilon^{e_0}\cdot\eta_1^{e_1}\cdot\eta_2^{e_2}\cdots\eta_t^{e_t}\tag{2}\]
with rational integers \(e\)\Fn{The double sign may also be dropped when \(m\) is even. When \(m\) is odd, \(\varepsilon\) in formula \Go{en-eq-393-13}{(13)} on \Go{en-f-FR3-141}{p. 141} is the \(2m\)th root of unity \(e^{\frac{\pi i}{m}}\).}.

We must first insert a few remarks about the largest ``real'' subfield contained in \(\mathfrak{K}\). For brevity we put
\[\theta^{(0)}=1,\quad \theta^{(l)}=\varepsilon^{l}+\varepsilon^{-l},\quad l=1,2,3,\cdots\tag{3}\]
and in particular
\[\theta=\theta^{(1)}=\varepsilon+\varepsilon^{-1}=2\cos\frac{2\pi}{m}\tag{4}\]
\NFolio{FR3}{201}which defines a set of integers of the real field in question. We find
\[\begin{aligned}\theta^{l}&=\theta^{(l)}+\binom{l}{1}\theta^{(l-2)}+\binom{l}{2}\theta^{(l-4)}+\cdots+\binom{l}{\frac{1}{2}l}\theta^{(0)},\\ \theta^{l}&=\theta^{(l)}+\binom{l}{1}\theta^{(l-2)}+\binom{l}{2}\theta^{(l-4)}+\cdots+\binom{l}{\frac{1}{2}(l-1)}\theta^{(1)},\end{aligned}\]
according as \(l\) is even or odd, and from this by induction we have
\[\theta^{(2)}=\theta^{2}-2,\quad \theta^{(3)}=\theta^{3}-3\theta,\quad \theta^{(4)}=\theta^{4}-4\theta^{2}+2,\cdots\]
and in general
\[\EqKey{en-eq-545-5}\theta^{(l)}=\theta^{l}+a_{l1}\theta^{l-2}+a_{l2}\theta^{l-4}+\cdots\tag{5}\]
where the \(a\) are rational integers. From the cyclotomic equation \Go{en-eq-532-3}{(3)} on \Go{en-f-FR3-196}{p. 196}, which is a reciprocal equation, we get
\[\theta^{\left(\frac{1}{2}\varphi\right)}+a_1\theta^{\left(\frac{1}{2}\varphi-1\right)}+a_2\theta^{\left(\frac{1}{2}\varphi-2\right)}+\cdots=0.\]
Using formulas \Go{en-eq-545-5}{(5)}, we find that \(\theta\) is a solution of the equation
\[\EqKey{en-eq-545-6}x^{\frac{1}{2}\varphi}+b_1x^{\frac{1}{2}\varphi-1}+b_2x^{\frac{1}{2}\varphi-2}+\cdots+b_{\frac{1}{2}\varphi}=0\tag{6}\]
of degree \(\frac{1}{2}\varphi\) with rational integer coefficients \(b\). Thus the real field contained in \(\mathfrak{K}\) given by
\[\EqKey{en-eq-545-7}\mathfrak{k}=(\mathfrak{R},\theta)=(\mathfrak{R},\varepsilon+\varepsilon^{-1})\tag{7}\]
has degree at most \(\frac{1}{2}\varphi\). But it also has at least that degree. For by \Go{en-eq-545-5}{(5)}, \(\mathfrak{k}\) contains the \(\frac{1}{2}\varphi\) integers
\[\EqKey{en-eq-545-8}\begin{gathered}\theta^{(0)}=1,\quad \theta^{(1)}=\varepsilon+\varepsilon^{-1},\quad \theta^{(2)}=\varepsilon^{2}+\varepsilon^{-2},\cdots,\\ \theta^{\left(\frac{1}{2}\varphi-1\right)}=\varepsilon^{\frac{1}{2}\varphi-1}+\varepsilon^{-\frac{1}{2}\varphi+1}\end{gathered}\tag{8}\]
which are linearly independent over \(\mathfrak{R}\). A relation
\[c_0\theta^{\left(\frac{1}{2}\varphi-1\right)}+c_1\theta^{\left(\frac{1}{2}\varphi-2\right)}+\cdots+c_{\frac{1}{2}\varphi-2}\theta^{(1)}+c_{\frac{1}{2}\varphi-1}=0\]
with rational \(c\) that do not all vanish would lead to the impossible equation
\[c_0\varepsilon^{\varphi-2}+c_1\varepsilon^{\varphi-3}+\cdots+c_1\varepsilon+c_0=0.\]
\emph{The real field \(\mathfrak{k}\) defined in} \Go{en-eq-545-7}{(7)} \emph{has degree \(\frac{1}{2}\varphi\). It is the largest real divisor of \(\mathfrak{K}\).} For if the number
\[\alpha=d_0+d_1\varepsilon+d_2\varepsilon^{2}+\cdots+d_{\varphi-1}\varepsilon^{\varphi-1}\]
is real, it equals its complex conjugate. This gives the representation
\[\alpha=d_0+\frac{1}{2}d_1\theta^{(1)}+\frac{1}{2}d_2\theta^{(2)}+\cdots+\frac{1}{2}d_{\varphi-1}\theta^{(\varphi-1)}\]
so that by \Go{en-eq-545-5}{(5)}, \(\alpha\) is contained in \(\mathfrak{k}\).

Since the numbers \Go{en-eq-545-8}{(8)} are linearly independent over \(\mathfrak{R}\), every number of \(\mathfrak{k}\), in particular every integer \(\gamma\) of this field, can be written in the form
\[\gamma=e_0\theta^{(0)}+e_1\theta^{(1)}+e_2\theta^{(2)}+\cdots+e_{\frac{1}{2}\varphi-1}\theta^{\left(\frac{1}{2}\varphi-1\right)}\]
\NFolio{FR3}{202}with rational \(e\). Since alongside \(\gamma\) the number
\[\begin{gathered}\gamma\cdot\varepsilon^{\frac{1}{2}\varphi-1}=e_{\frac{1}{2}\varphi-1}+e_{\frac{1}{2}\varphi-2}\varepsilon+\cdots+e_1\varepsilon^{\frac{1}{2}\varphi-2}+e_0\varepsilon^{\frac{1}{2}\varphi-1}\\ +\cdots+e_{\frac{1}{2}\varphi-1}\varepsilon^{\varphi-2}\end{gathered}\]
is also an integer and the numbers 1, \(\varepsilon\), \(\varepsilon^{2}\), \(\cdots\), \(\varepsilon^{\varphi-1}\) form a basis of \(\mathfrak{K}\), it follows that \emph{the \(\frac{1}{2}\varphi\) integers} \Go{en-eq-545-8}{(8)} \emph{form a basis of the largest real divisor \(\mathfrak{k}\) of the cyclotomic field \(\mathfrak{K}\).}

Now let \(\eta(\varepsilon)\) be any unit of \(\mathfrak{K}\). Then \(\eta(\varepsilon^{-1})\) and hence the quotient
\[\EqKey{en-eq-547-9}\frac{\eta(\varepsilon)}{\eta(\varepsilon^{-1})}\tag{9}\]
are also units of \(\mathfrak{K}\). The conjugates of the latter unit are
\[\frac{\eta(\varepsilon^{l})}{\eta(\varepsilon^{-l})}\]
where \(l\) runs through a system of \(\varphi(m)\mon{m}\) incongruent numbers coprime to \(m\). All these units have absolute value 1. Thus by a theorem on \Go{en-f-FR3-132}{p. 132} the quotient \Go{en-eq-547-9}{(9)} is a root of unity of \(\mathfrak{K}\), so it equals \(\pm\varepsilon^{h}\) or \(\varepsilon^{h}\) with a rational integer \(h\), according as \(m\) is odd or even. Since for odd \(m\) we always have \(\varepsilon^{h+m}=\varepsilon^{h}\) and one of the two exponents \(h\) and \((h+m)\) is always even, for the arbitrary unit \(\eta(\varepsilon)\) of \(\mathfrak{K}\) we may write
\[\EqKey{en-eq-547-10}\eta(\varepsilon)=\pm\varepsilon^{2h}\eta(\varepsilon^{-1}),\quad \eta(\varepsilon)=\varepsilon^{h}\eta(\varepsilon^{-1})\tag{10}\]
according as \(m\) is odd or even.

If, first, \(m\) is odd, we put
\[\varepsilon^{-h}\eta(\varepsilon)=\zeta(\varepsilon),\quad \varepsilon^{h}\eta(\varepsilon^{-1})=\zeta(\varepsilon^{-1})\tag{11}\]
and find from \Go{en-eq-547-10}{(10)} that
\[\zeta(\varepsilon^{-1})=\pm\zeta(\varepsilon).\]
If the lower sign applies, \(\zeta(\varepsilon)\) is purely imaginary, so
\[\zeta'=-i\zeta(\varepsilon)\tag{12}\]
is a real unit, though it is no longer contained in \(\mathfrak{K}\), and in terms of it \(\eta(\varepsilon)\) can be written in the form
\[\eta(\varepsilon)=i\varepsilon^{h}\zeta'.\tag{13}\]
Now at least whenever \(m\) is a power of an odd prime \(q\), we can show that the upper sign applies and that \(\zeta(\varepsilon)\) itself is therefore real. For if the lower sign were to apply in the case \(m=q^{\nu}\), then because \(\varepsilon\equiv 1 \pmod{1-\varepsilon}\), we could infer from \Go{en-eq-547-10}{(10)} that
\[\eta(\varepsilon)\equiv\eta(1)\equiv-\eta(1)\equiv-\eta(\varepsilon),\quad 2\eta(\varepsilon)\equiv 0 \pmod{1-\varepsilon}.\]
Now by \Go{en-eq-527-5}{(5)} on \Go{en-f-FR3-194}{p. 194} the prime ideal \([1-\varepsilon]\) divides \(q\). Thus neither 2 nor the unit \(\eta(\varepsilon)\), and hence not their product \(2\eta(\varepsilon)\), is divisible by \((1-\varepsilon)\). So the lower sign is impossible. \emph{If \(m\) is the power of an odd prime, every unit of \(\mathfrak{K}\) can be written as the} \NFolio{FR3}{203}\emph{product of a power of \(\varepsilon\) and a real unit of \(\mathfrak{K}\), which is therefore already contained in the field \(\mathfrak{k}\). For the other odd \(m\), too, every unit of \(\mathfrak{K}\) can be written as the product of a root of unity and a real unit. But it may take a root of unity of degree \(4m\), in which case the real unit is no longer contained in \(\mathfrak{k}\) either.}

If, second, \(m\) is even, the second equation \Go{en-eq-547-10}{(10)} holds. If we put
\[\varepsilon^{-\frac{1}{2}h}\eta(\varepsilon)=\zeta(\varepsilon),\quad \varepsilon^{\frac{1}{2}h}\eta(\varepsilon^{-1})=\zeta(\varepsilon^{-1})\]
then for the unit \(\zeta\) we have the equation
\[\zeta(\varepsilon^{-1})=\zeta(\varepsilon)\tag{14}\]
so that \(\zeta(\varepsilon)\) is real. If in particular \(m\) is a power \(2^{\nu}\) of 2, we can show that \(h\) is even. For if we suppose instead that \(h\) is odd, we can argue as follows. We write \(\eta(\varepsilon)\) out in the form
\[\eta(\varepsilon)=\sum_{k=0}^{\varphi-1}e_k\varepsilon^{k}\]
and from the second equation \Go{en-eq-547-10}{(10)} we have
\[\sum_{k=0}^{\varphi-1}e_k\varepsilon^{k}=\sum_{k'=0}^{\varphi-1}e_{k'}\varepsilon^{h-k'}.\]
We have \(\varphi=\frac{1}{2}m=2^{\nu-1}\), and whenever
\[k+k'\equiv h \pmod{\varphi}\]
we have \(e_k=e_{k'}\) or \(e_k=-e_{k'}\). This congruence pairs off the indices \(k\) and \(k'\), and since \(h\) is odd and \(\varphi\) is even, it always pairs an even \(k\) with an odd \(k'\) or the other way round. Thus no \(k\) is paired with itself. We can therefore write \(\eta(\varepsilon)\) as a sum of terms
\[\EqKey{en-eq-549-15}e_k(\varepsilon^{k}\pm\varepsilon^{k'}).\tag{15}\]
But we have
\[\varepsilon^{k}\pm\varepsilon^{k'}=\varepsilon^{k}(1\pm\varepsilon^{h-2k})=\varepsilon^{k}(1\mp\varepsilon^{\varphi+h-2k})\]
where the exponents in parentheses are odd in both cases\Fn{Only in the last two expressions in this equation do the upper signs correspond to one another, and likewise the lower signs.}. Thus every term in \Go{en-eq-549-15}{(15)}, and hence the unit \(\eta(\varepsilon)\) as well, is divisible by the prime ideal factor \([1-\varepsilon]\) of 2, which is incompatible with \(\eta(\varepsilon)\) being a ``unit.'' Hence \(h\) is even, and we have the theorem: \emph{If \(m\) is a power of 2, every unit of \(\mathfrak{K}\) can be written as the product of a power of \(\varepsilon\) and a real unit of \(\mathfrak{K}\), which is therefore already contained in \(\mathfrak{k}\). If \(m\) is even but is not a power of 2, every unit of \(\mathfrak{K}\) can be written as the product of a real unit and a root of unity which may have degree \(m\) or degree \(2m\).} \NFolio{FR3}{204}\emph{In the latter case the real unit is of course not yet contained in \(\mathfrak{K}\).}

By going back to \Sp{Dirichlet}'s unit theorem, we can easily reach the following conclusion: \emph{If \(m\) is a prime power, a system of \(t\) fundamental units of the largest real divisor \(\mathfrak{k}\) of \(\mathfrak{K}\) is always at the same time a system of fundamental units for the cyclotomic field \(\mathfrak{K}\) itself.}

The units named at the beginning of the section readily confirm these statements. We can always turn them into real units by multiplying by roots of unity. For if \(m=q^{\nu}\) is a prime power, we have the units
\[\eta=\frac{1-\varepsilon^{l}}{1-\varepsilon}=1+\varepsilon+\varepsilon^{2}+\cdots+\varepsilon^{l-1}\]
where \(l\) must not be divisible by \(q\). For odd \(l\) we write
\[\eta=\varepsilon^{\frac{l-1}{2}}\zeta,\quad \zeta=1+(\varepsilon+\varepsilon^{-1})+(\varepsilon^{2}+\varepsilon^{-2})+\cdots+\left(\varepsilon^{\frac{l-1}{2}}+\varepsilon^{-\frac{l-1}{2}}\right)\]
so \(\zeta\) is indeed real. If \(l\) is even and hence \(m\) is odd, we put
\[\eta=\varepsilon^{\frac{m+l-1}{2}}\zeta,\quad \zeta=\varepsilon^{\frac{m-l+1}{2}}+\varepsilon^{\frac{m-l+3}{2}}+\cdots+\varepsilon^{\frac{m+l-1}{2}}\]
where \(\zeta\) is again real. If \(m\) has at least two distinct rational prime divisors, \(\eta=1-\varepsilon^{l}\) with \(l\) coprime to \(m\) is a unit, for which we find the representation
\[\eta=i\varepsilon^{\frac{1}{2}l}\zeta,\quad \zeta=i\left(\varepsilon^{\frac{1}{2}l}-\varepsilon^{-\frac{1}{2}l}\right).\]
In the case of prime degree \(m=q\), the fact that
\[\varepsilon+\varepsilon^{-1},\varepsilon^{2}+\varepsilon^{-2},\cdots,\varepsilon^{\frac{q-1}{2}}+\varepsilon^{-\frac{q-1}{2}}\]
gives us \(\frac{1}{2}(q-1)\) conjugate units also follows readily and directly from the equation
\[(\varepsilon+\varepsilon^{-1})(\varepsilon^{2}+\varepsilon^{-2})\cdots\left(\varepsilon^{\frac{q-1}{2}}+\varepsilon^{-\frac{q-1}{2}}\right)=(-1)^{\frac{q^{2}-1}{8}}\]
which is easily proved by finding the constant term of equation \Go{en-eq-545-6}{(6)}. From this relation we see that the units are dependent on one another, in agreement with \Sp{Dirichlet}'s theorem.

\Head{\SecKey{2.1-s5}\HeadMark{2.1-h552}{§ 5. The Algebraic Character of Cyclotomic Fields}§ 5. The Algebraic Character of Cyclotomic Fields.}
The cyclotomic field \(\mathfrak{K}=(\mathfrak{R},\varepsilon)\) of the \(m\)th roots of unity is a \Sp{Galois} number field of degree \(\varphi(m)\), and the group \(\mathfrak{G}_{\varphi}\) of this field is given by the \(\varphi(m)\) substitutions \(\varepsilon'=\varepsilon^{l}\), where \(l\) runs through the \(\varphi(m)\) residues \(\mkern-8mu\mon{m}\) coprime to \(m\). This group is an \Sp{Abel}ian or commutative group. A \Sp{Galois} number field with a commutative group is called an ``\Sp{Abel}ian field.'' If the group of the \Sp{Abel}ian field is in particular cyclic, the \NFolio{FR3}{205}field is also called ``cyclic.'' Following \GoV{I}{en-f-FR1-418}{I, 418}, we record the theorem: \emph{The cyclotomic field \(\mathfrak{K}\) of the \(m\)th roots of unity is always an Abelian field. In particular it is cyclic if and only if \(m\) is a power of an odd prime or twice such a power, or if \(m\) equals 4}\Fn{The case \(m=2\) does not enter here.}.

If \(m=2^{\nu}\) with \(\nu>2\), then by \GoV{I}{en-f-FR1-327}{I, 327} the \(\varphi(m)=2^{\nu-1}\) numbers
\[5,5^{2},5^{3},\cdots,5^{2^{\nu-2}}\equiv 1\text{ and }-5,-5^{2},-5^{3},\cdots,-5^{2^{\nu-2}}\equiv-1\]
form a system of \(\varphi(m)\mon{m}\) incongruent numbers coprime to \(m\). The group \(\mathfrak{G}_{\varphi}\) is no longer cyclic, but by \GoV{I}{en-f-FR1-327}{I, 327} it has a cyclic divisor \(\mathfrak{G}_{\frac{1}{2}\varphi}\) of order \(\frac{1}{2}\varphi=2^{\nu-2}\). Associated with it is the largest real divisor \((\mathfrak{R},\varepsilon+\varepsilon^{-1})\) of degree \(\frac{1}{2}\varphi\) of \(\mathfrak{K}\), which is thus cyclic in this case. \emph{By composing this cyclic divisor with the quadratic and hence likewise cyclic field \((\mathfrak{R},i)\), we get the full field \(\mathfrak{K}\) belonging to \(m=2^{\nu}\).}

In general, let the decomposition of \(m\) into rational prime factors be
\[m=2^{\nu}\cdot p_1^{\nu_1}\cdot p_2^{\nu_2}\cdots p_{\varkappa}^{\nu_{\varkappa}}\]
where \(\nu\) is a nonnegative rational integer and \(\nu_1\), \(\nu_2\), \(\cdots\), \(\nu_{\varkappa}\) are positive rational integers. Then \GoV{I}{en-f-FR1-418}{I, 418} gives the following theorem: \emph{If \(\nu=0\) or 1, we can form the cyclotomic field \(\mathfrak{K}\) of the \(m\)th roots of unity by composing the \(\varkappa\) cyclotomic fields belonging to \(p_1^{\nu_1}\), \(p_2^{\nu_2}\), \(\cdots\), of degrees \(\varphi(p_1^{\nu_1})\), \(\varphi(p_2^{\nu_2})\), \(\cdots\), all of which are cyclic. If \(\nu=2\), we adjoin \((\mathfrak{R},i)\) to the fields being composed, and for \(\nu>2\) we adjoin, along with \((\mathfrak{R},i)\), the real field}
\[\left(\mathfrak{R},e^{\frac{\pi i}{2^{\nu-1}}}+e^{-\frac{\pi i}{2^{\nu-1}}}\right).\]
As we have noted, these last fields are cyclic too.

By \GoV{I}{en-f-FR1-321}{I, 321} every divisor of an \Sp{Abel}ian group is a normal divisor, and the corresponding complement (the quotient group) is again an \Sp{Abel}ian group. In particular every divisor of a cyclic group is again a cyclic normal divisor, and its complement is cyclic too. Since every group divisor of an \Sp{Abel}ian group is normal, every field divisor \(\mathfrak{k}\) of an \Sp{Abel}ian field \(\mathfrak{K}\) is again a \Sp{Galois} number field and in particular an \Sp{Abel}ian one, since the group complement is commutative. In particular every divisor of a cyclic field is again cyclic. The degree of the field divisor equals the index of the group divisor. \emph{Thus every divisor of the cyclotomic field \(\mathfrak{K}\) of the \(m\)th roots of unity is an Abelian field, and in particular it is certainly cyclic in the cases characterized above in which the field \(\mathfrak{K}\) is cyclic.}

We can also construct an arbitrary cyclotomic field \(\mathfrak{K}\) by composing cyclic fields in the following way. By \GoV{I}{en-f-FR1-314}{I, 314} we can generate an \Sp{Abel}ian group \(\mathfrak{G}_{\varphi}\) by means of a \NFolio{FR3}{206}``basis'' \(S_1\), \(S_2\), \(\cdots\), \(S_k\), where the periods of the \(k\) generating group elements \(S\) are all prime powers \(q_1^{\mu_1}\), \(q_2^{\mu_2}\), \(\cdots\), \(q_k^{\mu_k}\) and
\[q_1^{\mu_1}\cdot q_2^{\mu_2}\cdots q_k^{\mu_k}=\varphi\FnM{en20}.\]\FnT{en20}{The primes \(q_1\), \(q_2\), \(\cdots\), \(q_k\) by no means have to be all distinct.}Let \(\mathfrak{G}_{\varphi}\) be the group of the \Sp{Abel}ian field \(\mathfrak{K}\) of degree \(\varphi\). The \((k-1)\) group elements \(S_1\), \(S_2\), \(\cdots\), \(S_{i-1}\), \(S_{i+1}\), \(\cdots\), \(S_k\) generate a normal divisor of index \(q_i^{\mu_i}\). The cyclic group of order \(q_i^{\mu_i}\) generated by \(S_i\) may be taken as its complement. To this group divisor corresponds a cyclic field of degree \(q_i^{\mu_i}\) as field divisor, and we take \(\theta_i\) to be a primitive number of it. Corresponding to the basis of the group, we form in this way a total of \(k\) cyclic fields \((\mathfrak{R},\theta_1)\), \((\mathfrak{R},\theta_2)\), \(\cdots\), \((\mathfrak{R},\theta_k)\) of degrees \(q_1^{\mu_1}\), \(q_2^{\mu_2}\), \(\cdots\), \(q_k^{\mu_k}\). By familiar theorems (cf. \GoV{I}{en-f-FR1-96}{I, 96} and 360 ff.) we can then use rational numbers \(a\) to construct a primitive number of the full field \(\mathfrak{K}\) in the form
\[a_1\theta_1+a_2\theta_2+\cdots+a_k\theta_k.\]
It follows that \emph{the Abelian field \(\mathfrak{K}\) can be formed by composing \(k\) cyclic fields of prime power degrees \(q_1^{\mu_1}\), \(q_2^{\mu_2}\), \(\cdots\), \(q_k^{\mu_k}\).}

We now extend the notion of a cyclotomic field by calling every divisor of a cyclotomic field in the sense used so far a ``cyclotomic field'' as well. We can then say, first of all, \emph{that composing any two cyclotomic fields \(\mathfrak{K}_1\) and \(\mathfrak{K}_2\) always produces a cyclotomic field.} For if \(\mathfrak{K}_1\) and \(\mathfrak{K}_2\) are contained as divisors in the cyclotomic fields of the roots of unity of degrees \(m_1\) and \(m_2\) (understood in the earlier sense), the field obtained by composing \(\mathfrak{K}_1\) and \(\mathfrak{K}_2\) is certainly contained in the cyclotomic field of the roots of unity of degree \(m_1\cdot m_2\). An immediate consequence of the preceding discussion is the theorem: \emph{Every cyclotomic field in the extended sense is an Abelian field.} \Sp{Kronecker}\Fn{``Über die algebraisch auflösbaren Gleichungen''\Qm{32}, Berl. Ber. of 1853. ``Über \Sp{Abel}sche Gleichungen'', Berl. Ber. of 1877.}\Qt{32}{``On algebraically solvable equations''} asserted \emph{that conversely every field Abelian in the absolute sense, that is, over the rational field, is a cyclotomic field}\Fn{In terms of the theory of equations one can also say that the equations \Sp{Abel}ian over the rational field are precisely those given by the cyclotomic equations and their rational resolvent equations.}. H. \Sp{Weber}\Fn{``Theorie der \Sp{Abel}schen Zahlkörper'', Acta mathem., vols. 8 and 9 (1886 and 1887).} gave the first proof of \Sp{Kronecker}'s assertion using transcendental methods. \Sp{Hilbert}\Fn{``Ein neuer Beweis des \Sp{Kronecker}schen Fundamentalsatzes über \Sp{Abel}sche Zahlkörper''\Qm{33}, Götting. Nachr. of 1896.}\Qt{33}{``A new proof of Kronecker's fundamental theorem on Abelian number fields''} succeeded in finding a purely algebraic or arithmetical proof. We owe the more recent development of the subject \NFolio{FR3}{207}to the work of \Sp{Furtwängler} and \Sp{Takagi} on the general theory of relatively \Sp{Abel}ian fields and class fields\Fn{On these subjects and the relevant literature, see H. \Sp{Hasse}, ``Bericht über neuere Untersuchungen und Probleme aus der Theorie der algebraischen Zahlkörper'', Jahresber. d. D. Mathem. Vereinig. of 1926 and 1927.}.

In the case of an odd prime \(m=p\) we can give all the corresponding cyclotomic fields at once, with a basis of each field, by returning to the developments in \GoV{I}{en-f-FR1-418}{I, 418} ff. If \(w\) denotes a ``primitive congruence root'' \(\mkern-8mu\mon{p}\) (cf. the note in \GoV{I}{en-f-FR1-418}{I, 418}), then the numbers \(w^{0}=1\), \(w\), \(w^{2}\), \(\cdots\), \(w^{p-2}\) form a system of \((p-1)\) numbers coprime to \(p\) and incongruent \(\mkern-8mu\mon{p}\). The \((p-1)\) primitive \(p\)th roots of unity are
\[\EqKey{en-eq-559-1}\varepsilon,\varepsilon^{w},\varepsilon^{w^{2}},\cdots,\varepsilon^{w^{p-2}}\tag{1}\]
and in this arrangement they are permuted cyclically when we apply the generating transformation \(S(\varepsilon)=\varepsilon^{w}\) of the group \(\mathfrak{G}_{p-1}\) of the corresponding cyclotomic field \(\mathfrak{K}\), which in this case is cyclic.

An arbitrary group divisor \(\mathfrak{G}_{\mu}\) has an order \(\mu\) dividing \((p-1)\). If we put \(p-1=\mu t\), then \(t\) is the index of the divisor \(\mathfrak{G}_{\mu}\). If \(S^{\nu}\) is a transformation of \(\mathfrak{G}_{\mu}\), then \(S^{\mu\cdot\nu}=1\), so \(\mu\cdot\nu\) is divisible by \(p-1=\mu t\). Hence \(t\) is a divisor of \(\nu\). Thus all transformations of \(\mathfrak{G}_{\mu}\) occur in the sequence
\[\EqKey{en-eq-560-2}S_0=S^{0}=1,S^{t},S^{2t},\cdots,S^{(\mu-1)t}\tag{2}\]
and since there are exactly \(\mu\) of these transformations and they do indeed form a divisor, for every divisor \(\mu\) of \((p-1)\) we have one and only one group divisor \(\mathfrak{G}_{\mu}\), consisting of the transformations \Go{en-eq-560-2}{(2)}.

In place of 1, \(\varepsilon\), \(\varepsilon^{2}\), \(\cdots\), \(\varepsilon^{p-2}\), we can also use the \((p-1)\) numbers \Go{en-eq-559-1}{(1)} as a basis of \(\mathfrak{K}\), since 1 is the negative of the sum of the \((p-1)\) conjugate numbers \Go{en-eq-559-1}{(1)}. Thus every integer \(\alpha\) of \(\mathfrak{K}\) can be written in the form
\[\alpha=b_0\varepsilon+b_1\varepsilon^{w}+b_2\varepsilon^{w^{2}}+\cdots+b_{p-2}\varepsilon^{w^{p-2}}\tag{3}\]
with rational integers \(b\). If this number is to belong to the field divisor \(\mathfrak{k}\) of degree \(t\) corresponding to the group divisor \(\mathfrak{G}_{\mu}\), it must be carried into itself by the transformations \Go{en-eq-560-2}{(2)}. For the numbers \(b\) this gives the equations
\[b_k=b_{k+t}=b_{k+2t}=b_{k+3t}=\cdots=b_{k+(\mu-1)t},\quad k=0,1,2,\cdots,t-1.\]
If, accordingly, we reintroduce the \(t\) ``periods'' of \(\mu\) terms of the \(p\)th roots of unity, defined as \GoV{I}{en-eq-1197-9}{(9)} in \GoV{I}{en-f-FR1-419}{I, 419},
\[\EqKey{en-eq-561-4}\left\{\begin{aligned}\theta_0&=\varepsilon+\varepsilon^{w^{t}}+\varepsilon^{w^{2t}}+\cdots+\varepsilon^{w^{(\mu-1)t}},\\ \theta_1&=\varepsilon^{w}+\varepsilon^{w^{t+1}}+\varepsilon^{w^{2t+1}}+\cdots+\varepsilon^{w^{(\mu-1)t+1}},\\ \hdotsfor{2}\\ \theta_{t-1}&=\varepsilon^{w^{t-1}}+\varepsilon^{w^{2t-1}}+\varepsilon^{w^{3t-1}}+\cdots+\varepsilon^{w^{\mu t-1}}\end{aligned}\right.\tag{4}\]
\NFolio{FR3}{208}then every integer \(\alpha\) of \(\mathfrak{k}\) can be written with rational integers \(a\) in the form
\[\alpha=a_0\theta_0+a_1\theta_1+a_2\theta_2+\cdots+a_{t-1}\theta_{t-1}.\tag{5}\]
We record the theorem: \emph{For each divisor \(t\) of \((p-1)\) there is one and only one field divisor \(\mathfrak{k}\) of degree \(t\) of \(\mathfrak{K}\), with the \(t\) conjugate numbers} \Go{en-eq-561-4}{(4)}, \emph{that is, the periods of \(\mu\) terms of the \(p\)th roots of unity, as a basis.}

The divisor \(t=\frac{1}{2}(p-1)\), which occurs in every case, gives the largest real field divisor \(\mathfrak{k}\) already considered on \Go{en-f-FR3-201}{p. 201}, with the basis
\[\EqKey{en-eq-562-6}\varepsilon+\varepsilon^{-1},\quad \varepsilon^{2}+\varepsilon^{-2},\quad \cdots,\quad \varepsilon^{\frac{1}{2}(p-1)}+\varepsilon^{-\frac{1}{2}(p-1)}\tag{6}\]
whose numbers are the roots of the equation with integer coefficients
\[\left\{\begin{aligned}&x^{t}+x^{t-1}-(t-1)x^{t-2}-(t-2)x^{t-3}+\frac{(t-2)(t-3)}{1\cdot 2}x^{t-4}\\ &\quad+\frac{(t-3)(t-4)}{1\cdot 2}x^{t-5}-\frac{(t-3)(t-4)(t-5)}{1\cdot 2\cdot 3}x^{t-6}-\cdots=0.\end{aligned}\right.\tag{7}\]
If we write \(F(x)\) for the polynomial on the left, its relation to the polynomial
\[f(x)=x^{p-1}+x^{p-2}+\cdots+x+1\tag{8}\]
is given by the equation
\[f(x)=x^{\frac{1}{2}(p-1)}\cdot F\left(x+\frac{1}{x}\right)\]
from which, for
\[\varepsilon=e^{\frac{2i\pi}{p}},\quad \theta=\varepsilon+\varepsilon^{-1}\]
we readily deduce
\[\EqKey{en-eq-562-9}f'(\varepsilon)=\varepsilon^{\frac{1}{2}(p-1)}(1-\varepsilon^{-2})\cdot F'(\theta).\tag{9}\]
If the norms \(N\) and \(\mathsf{N}\) refer to the fields \(\mathfrak{K}\) and \(\mathfrak{k}\), first of all, since \(\mathfrak{k}\) is real and therefore has positive fundamental number \(\mathbf{d}\), we have
\[\mathbf{d}=|\mathsf{N}\left(F'(\theta)\right)|.\tag{10}\]
Since \(\theta\) is carried into itself by \(S^{\frac{1}{2}(p-1)}\), we also have
\[N\left(F'(\theta)\right)=\mathsf{N}\left(F'(\theta)\right)^{2}=\mathbf{d}^{2}.\]
But using \Go{en-eq-520-3}{(3)} on \Go{en-f-FR3-190}{p. 190} we get from \Go{en-eq-562-9}{(9)}, for the fundamental number \(\mathbf{D}\) of \(\mathfrak{K}\),
\[(-1)^{\frac{1}{2}(p-1)}p^{p-2}=\mathbf{D}=N\left(f'(\varepsilon)\right)=N(1-\varepsilon^{-2})N\left(F'(\theta)\right)=p\cdot N\left(F'(\theta)\right)\]
from which we calculate the positive number \(\mathbf{d}\). We record the theorem: \emph{The largest real divisor \(\mathfrak{k}\) of \(\mathfrak{K}\) has degree \(\frac{1}{2}(p-1)\), basis} \Go{en-eq-562-6}{(6)} \emph{and fundamental number}
\[\mathbf{d}=p^{\frac{1}{2}(p-3)}.\tag{11}\]

\NFolio{FR3}{209}Further, for every \(p\) we have the divisor \(\frac{1}{2}(p-1)\) of \((p-1)\), which gives a quadratic cyclotomic field \(\mathfrak{k}\) with basis
\[\left\{\begin{aligned}\theta_0&=\varepsilon+\varepsilon^{w^{2}}+\varepsilon^{w^{4}}+\cdots+\varepsilon^{w^{p-3}},\\ \theta_1&=\varepsilon^{w}+\varepsilon^{w^{3}}+\varepsilon^{w^{5}}+\cdots+\varepsilon^{w^{p-2}}\end{aligned}\right..\tag{12}\]
The details have already been worked out in \GoV{I}{en-f-FR1-424}{I, 424} ff., with the following result: \emph{If \(p\equiv 1 \pmod{4}\), the quadratic cyclotomic field can be defined by the equation}
\[x^{2}+x-\frac{1}{4}(p-1)=0.\tag{13}\]
\emph{The field \(\mathfrak{k}\) is real and has basis}
\[\theta_0=\frac{-1+\sqrt{p}}{2},\quad \theta_1=\frac{-1-\sqrt{p}}{2}\tag{14}\]
\emph{and fundamental number}
\[\mathbf{d}=p.\tag{15}\]
\emph{If instead \(p\equiv 3 \pmod{4}\), the quadratic cyclotomic field, which is now nonreal, can be defined by the equation}
\[x^{2}+x+\frac{1}{4}(p+1)=0.\tag{16}\]
\emph{It has basis}
\[\theta_0=\frac{-1+i\sqrt{p}}{2},\quad \theta_1=\frac{-1-i\sqrt{p}}{2}\tag{17}\]
\emph{and fundamental number}
\[\mathbf{d}=-p\tag{18}\]
\emph{where \(\sqrt{p}\) is always taken positive.}

\Head{\SecKey{2.1-s6}\HeadMark{2.1-h564}{§ 6. Prime Ideals of the First Degree in the Cyclotomic Field K\_m}§ 6. Prime Ideals of the First Degree in the Cyclotomic Field \(\mathfrak{K}_m\).}
We return to the cyclotomic field \(\mathfrak{K}_m\) of the roots of unity of arbitrary degree \(m\) considered in \Go{en-2.1-s3}{§ 3}. By a theorem stated on \Go{en-f-FR3-198}{p. 198} a rational prime \(p\) that does not divide \(m\) splits in \(\mathfrak{K}_m\) into a product of \(\varphi(m)\) distinct prime ideals of the first degree if and only if \(p\equiv 1 \pmod{m}\). We assume this congruence holds, write
\[p-1=m\cdot m'\tag{1}\]
and denote the decomposition of \(p\) into prime ideals in \(\mathfrak{K}\) by
\[\EqKey{en-eq-565-2}[p]=\prod_{l}\mathfrak{p}_l\tag{2}\]
where the index \(l\) runs through the \(\varphi(m)\) numbers of the sequence 1, 2, \(\cdots\), \(m-1\) coprime to \(m\).

Since each of these prime ideals \(\mathfrak{p}\) is of the first degree, every integer of \(\mathfrak{K}_m\mon{\mathfrak{p}}\) is congruent to a rational integer. In particular let
\[\varepsilon\equiv a \pmod{\mathfrak{p}}\]
where \(a\) is a rational integer. Raising to the \(m\)th power gives
\[a^{m}\equiv\varepsilon^{m}=1 \pmod{\mathfrak{p}},\quad a^{m}\equiv 1 \pmod{p}.\]
\NFolio{FR3}{210}Since \(a\not\equiv 0 \pmod{p}\), we may put \(a\equiv w^{h} \pmod{p}\), where \(w\) is the primitive congruence root \(\mkern-8mu\mon{p}\) already used in \Go{en-2.1-s5}{§ 5}. We then have
\[w^{hm}\equiv 1 \pmod{p},\quad hm\equiv 0 \pmod{p-1}\]
so \(h\) is a multiple of \(m'=\frac{p-1}{m}\). We write
\[\EqKey{en-eq-566-3}\varepsilon\equiv w^{-l\frac{p-1}{m}} \pmod{\mathfrak{p}}\tag{3}\]
where \(l\) is a rational integer from the sequence 1, 2, 3, \(\cdots\), \(m-1\). This number \(l\) must be coprime to \(m\). For otherwise one of the powers \(\varepsilon\), \(\varepsilon^{2}\), \(\cdots\), \(\varepsilon^{m-1}\mon{\mathfrak{p}}\) would already be congruent to 1, which is not the case\Fn{The numbers \(1-\varepsilon\), \(1-\varepsilon^{2}\), \(\cdots\), \(1-\varepsilon^{m-1}\), insofar as they are not units in the first place (and so are not divisible by \(p\)), divide \(m\) (cf. \Go{en-f-FR3-194}{p. 194}) and therefore are not divisible by \(\mathfrak{p}\).}. Now apply the transformation of the group \(\mathfrak{G}_{\varphi(m)}\) of the field \(\mathfrak{K}_m\) under which \(\varepsilon\) goes over into \(\varepsilon^{l}\). If this transforms \(\mathfrak{p}\) into the conjugate prime ideal \(\mathfrak{p}'\), it follows from \Go{en-eq-566-3}{(3)} that
\[\varepsilon^{l}\equiv w^{-l\frac{p-1}{m}} \pmod{\mathfrak{p}'}.\]
We raise to the power with exponent \(l'\) calculated from \(l\cdot l'\equiv 1 \pmod{m}\), and from now on we call the prime ideal \(\mathfrak{p}'\) by the name \(\mathfrak{p}_1\)\Fn{We have yet to say how the labels \(\mathfrak{p}_l\) are to be assigned to the \(\varphi(m)\) conjugate ideals \(\mathfrak{p}\).}. Then
\[\varepsilon\equiv w^{-\frac{p-1}{m}} \pmod{\mathfrak{p}_1}.\]
Now let the transformation of \(\mathfrak{G}_{\varphi(m)}\) that carries \(\varepsilon\) into \(\varepsilon^{l}\) carry \(\mathfrak{p}_1\) into the prime ideal we will denote by \(\mathfrak{p}_l\). Then for all \(\varphi(m)\) indices \(l\) we have the congruence
\[\EqKey{en-eq-566-4}\varepsilon\equiv w^{-l'\frac{p-1}{m}} \pmod{\mathfrak{p}_l},\quad l\cdot l'\equiv 1 \pmod{m}.\tag{4}\]

Now go back to the theorem on \Go{en-f-FR3-57}{p. 57}. By it, the left-hand side \(f(x)\) of the cyclotomic equation of degree \(\varphi(m)\) satisfied by the primitive \(m\)th roots of unity splits \(\mkern-8mu\mon{p}\) into \(\varphi(m)\) linear primary prime functions. The theorem in question gives the following result: \emph{If the rational prime \(p\) satisfies the congruence \(p\equiv 1 \pmod{m}\), then the left-hand side \(f(x)\) of the cyclotomic equation of degree \(\varphi(m)\) splits \(\mkern-8mu\mon{p}\) into the product of the \(\varphi(m)\) primary linear prime functions}
\[f(x)\equiv\prod_{l'}(x-w^{-l'm'}) \pmod{p},\quad m\cdot m'=p-1.\tag{5}\]
\emph{Correspondingly the prime \(p\), or the principal ideal \([p]\), splits in the cyclotomic field \(\mathfrak{K}_m\) into a product of \(\varphi(m)\) distinct prime ideals of the first degree \(\mathfrak{p}_l\), which we can define as the greatest common divisors}
\[\begin{gathered}\mathfrak{p}_l=[p,\varepsilon-w^{-l'm'}],\\ l\cdot l'\equiv 1 \pmod{m},\quad m\cdot m'=p-1\end{gathered}\tag{6}\]
\emph{of the numbers \(p\) and \((\varepsilon-w^{-l'm'})\).}

\NFolio{FR3}{211}\Head{\SecKey{2.1-s7}\HeadMark{2.1-h568}{§ 7. Lagrange Solvents and Prime Ideals of the First Degree of K\_m}§ 7. Lagrange Solvents and Prime Ideals of the First Degree of \(\mathfrak{K}_m\).}
The last developments are connected with the calculations in \GoV{I}{en-f-FR1-429}{I, 429} ff. on the ``\Sp{Lagrange} solvents'' of the cyclotomic field \(\mathfrak{K}_p\) of the \(p\)th roots of unity. We now take \(\gamma\) to be a primitive \(p\)th root of unity\Fn{We have had to change the notation at several points from that in \GoV{I}{en-f-FR1-429}{I, 429} ff. to match the notation used so far.} and \(\alpha\) a primitive root of unity of degree \((p-1)\). The letter \(w\) still means a primitive congruence root \(\mkern-8mu\mon{p}\), and \(\varepsilon\), \(m\), and \(m'\) likewise keep their previous meanings.

By \GoV{I}{en-f-FR1-429}{I, 429} the \((p-1)\) \Sp{Lagrange} solvents belonging to \(\mathfrak{K}_p\) are then given by
\[\EqKey{en-eq-570-1}(\alpha^{\mu},\gamma)=\sum_{\varkappa=0}^{p-2}\alpha^{\mu\varkappa}\gamma^{w^{\varkappa}},\quad \mu=0,1,2,\cdots,p-2\tag{1}\]
and if, as before, we write
\[w^{\varkappa}\equiv k \pmod{p}\]
they can also be expressed, by \GoV{I}{en-xq-429-4}{(4)} in \GoV{I}{en-f-FR1-429}{I, 429}, as
\[(\alpha^{\mu},\gamma)=\sum_{k=1}^{p-1}\alpha^{\mu\operatorname{ind}k}\gamma^{k}.\tag{2}\]
These \((p-1)\) solvents are integers of the cyclotomic field \(\mathfrak{K}_{p(p-1)}\) of the \(p(p-1)\)th roots of unity. But an individual solvent may already occur in a proper divisor of this field. In particular, if \(\mu\) is a multiple of \(m'\), put\Fn{To keep the formulas in exact agreement with those used thus far, we take \(\alpha=e^{\frac{2i\pi}{p-1}}\).}
\[\mu=m'\cdot\nu,\quad \alpha^{m'}=\varepsilon,\quad \alpha^{\mu}=\varepsilon^{\nu}\tag{3}\]
so that \(\varepsilon\) is the primitive \(m\)th root of unity we have been using. The solvent \Go{en-eq-570-1}{(1)} contracts to the expression of \(m\) terms that we denote by \((\varepsilon^{\nu},\theta)\):
\[\EqKey{en-eq-570-4}(\alpha^{m'\nu},\gamma)=(\varepsilon^{\nu},\theta)=\theta_0+\varepsilon^{\nu}\theta_1+\varepsilon^{2\nu}\theta_2+\cdots+\varepsilon^{(m-1)\nu}\theta_{m-1}\tag{4}\]
for \(\nu=0\), 1, 2, \(\cdots\), \(m-1\), where as on \Go{en-f-FR3-207}{pp. 207} ff. the \(\theta\) are the periods of \(m'\) terms in \(\mathfrak{K}_p\). These integers \((\varepsilon^{\nu},\theta)\) are already contained in the cyclotomic field formed by composing \(\mathfrak{K}_m\) with the divisor \(\mathfrak{k}\) of \(\mathfrak{K}_p\) corresponding to the divisor \(m'\) of \((p-1)\). The solvent with \(\mu=0\), namely \((\alpha^{0},\gamma)=(1,\gamma)=-1\), is even in the rational field itself.

We now recall some equations for the solvents established in \GoV{I}{en-f-FR1-429}{I, 429} ff. If \(\mu\not\equiv 0 \pmod{p-1}\), then by \GoV{I}{en-eq-1221-7}{(7)} in \GoV{I}{en-f-FR1-430}{I, 430} we have
\[(\alpha^{\mu},\gamma)\cdot(\alpha^{-\mu},\gamma)=(-1)^{\mu}p\tag{5}\]
\NFolio{FR3}{212}and in particular if \(m'\nu\not\equiv 0 \pmod{p-1}\), so that \(\nu\not\equiv 0 \pmod{m}\) (cf. \GoV{I}{en-eq-1227-15}{(15)} in \GoV{I}{en-f-FR1-432}{I, 432}), we have
\[\EqKey{en-eq-571-6}(\varepsilon^{\nu},\theta)\cdot(\varepsilon^{-\nu},\theta)=(-1)^{m'\nu}p.\tag{6}\]
In each case we have decomposed \(p\) into two integer factors, though they are not yet in the field \(\mathfrak{K}_m\).

In the developments cited from the first volume we also encounter the expressions
\[\EqKey{en-eq-572-7}\psi_{\mu,\nu}(\alpha)=\sum_{k=1}^{p-2}\alpha^{\nu\operatorname{ind}k-(\mu+\nu)\operatorname{ind}(k+1)}.\tag{7}\]
They always belong to the field \(\mathfrak{K}_{p-1}\), and in particular they already belong to \(\mathfrak{K}_m\) if \(\mu\) and \(\nu\) are both divisible by \(m'\). If we put, specifically,
\[\mu=\sigma m',\quad \nu=m'\]
we get (cf. \GoV{I}{en-eq-1227-16}{(16)} and \GoV{I}{en-eq-1227-19}{(19)} in \GoV{I}{en-f-FR1-432}{I, 432}) the integer of \(\mathfrak{K}_m\) to be denoted by the symbol \(\psi_{\sigma}(\varepsilon)\) with a single index:
\[\EqKey{en-eq-572-8}\psi_{\sigma m',m'}(\alpha)=\psi_{\sigma}(\varepsilon)=\sum_{k=1}^{p-2}\varepsilon^{\operatorname{ind}k-(\sigma+1)\operatorname{ind}(k+1)},\quad \sigma=1,2,3,\cdots,m-2\text{\FnM{en21}}.\tag{8}\]\FnT{en21}{The number \(m\) is always \(>2\).}If \(\mu\not\equiv 0\), \(\nu\not\equiv 0\), \(\mu+\nu\not\equiv 0 \pmod{p-1}\), then by \GoV{I}{en-eq-1225-12}{(12)} in \GoV{I}{en-f-FR1-431}{I, 431} we have the rule
\[\psi_{\mu\nu}(\alpha)\cdot\psi_{\mu\nu}(\alpha^{-1})=p\tag{9}\]
and hence in particular
\[\EqKey{en-eq-572-10}\psi_{\sigma}(\varepsilon)\cdot\psi_{\sigma}(\varepsilon^{-1})=p\tag{10}\]
since we have assumed \(\sigma\not\equiv 0\), \(\sigma+1\not\equiv 0 \pmod{m}\). In \Go{en-eq-572-10}{(10)} we have decomposed \(p\) into two integer factors of the field \(\mathfrak{K}_m\).

Equation \GoV{I}{en-eq-1236-2}{(2)} in \GoV{I}{en-f-FR1-436}{I, 436} also gives the rule
\[(\varepsilon,\theta)^{\tau}=\psi_1(\varepsilon)\psi_2(\varepsilon)\cdots\psi_{\tau-1}(\varepsilon)\cdot(\varepsilon^{\tau},\theta),\quad \tau=2,3,\cdots,m-1.\tag{11}\]
for the solvent \((\varepsilon,\theta)\) defined in \Go{en-eq-570-4}{(4)}. If we set \(\tau=m-1\) and append the factor \((\varepsilon,\theta)\) on the right and left, then using the equation that follows from \Go{en-eq-571-6}{(6)},
\[(\varepsilon^{m-1},\theta)\cdot(\varepsilon,\theta)=(\varepsilon,\theta)\cdot(\varepsilon^{-1},\theta)=(-1)^{m'}p=(-1)^{\frac{p-1}{m}}\cdot p\]
we get the following decomposition of the \(m\)th power of the solvent \((\varepsilon,\theta)\):
\[\EqKey{en-eq-573-12}(\varepsilon,\theta)^{m}=(-1)^{\frac{p-1}{m}}p\cdot\psi_1(\varepsilon)\psi_2(\varepsilon)\cdots\psi_{m-2}(\varepsilon).\tag{12}\]
Thus the \(m\)th power of the solvent \((\varepsilon,\theta)\) is contained in the cyclotomic field \(\mathfrak{K}_m\).

The \(\varphi(m)\) prime ideal divisors of \(p\) in the field \(\mathfrak{K}_m\) are all distinct. By \Go{en-eq-572-10}{(10)}, each of the integers \(\psi_1(\varepsilon)\), \(\psi_2(\varepsilon)\), \(\cdots\), \(\psi_{m-2}(\varepsilon)\) of \(\mathfrak{K}_m\), or each of the principal ideals \([\psi_1(\varepsilon)]\), \([\psi_2(\varepsilon)]\), \(\cdots\), \([\psi_{m-2}(\varepsilon)]\) in \(\mathfrak{K}_m\), is a partial product of the product on the right of \Go{en-eq-565-2}{(2)} on \Go{en-f-FR3-209}{p. 209}. We are to determine which prime ideals \(\mathfrak{p}_l\) divide each principal ideal \([\psi_{\sigma}(\varepsilon)]\).

\NFolio{FR3}{213}For this purpose let \(\mu\) and \(\nu\) be two numbers from the sequence 1, 2, 3, \(\cdots\), \(p-2\) for which \(\mu+\nu\not\equiv 0 \pmod{p-1}\), and in keeping with equation \Go{en-eq-572-7}{(7)} define the expression \(\psi_{\mu,\nu}(w)\) for the primitive congruence root \(w\mon{p}\) by
\[\EqKey{en-eq-575-13}\psi_{\mu,\nu}(w)=\sum_{k=1}^{p-2}w^{\nu\operatorname{ind}k+\lambda\operatorname{ind}(k+1)}\tag{13}\]
where \(\lambda\) is given as follows:
\[\left\{\begin{aligned}\lambda&=p-1-\mu-\nu\quad\text{ for }\mu+\nu<p-1,\\ \lambda&=2p-2-\mu-\nu\quad\text{ for }\mu+\nu>p-1.\end{aligned}\right.\tag{14}\]
Since
\[w^{\nu\operatorname{ind}k}\equiv k^{\nu},\quad w^{\lambda\operatorname{ind}(k+1)}\equiv(k+1)^{\lambda} \pmod{p}\]
we find
\[\psi_{\mu\nu}(w)\equiv\sum_{k=1}^{p-1}k^{\nu}(k+1)^{\lambda} \pmod{p}\text{\FnM{en22}}.\]\FnT{en22}{We were able to extend the sum to \(k=p-1\) because for this value of \(k\) the summand is congruent \(\mkern-8mu\mon{p}\) to 0.}By expanding \((k+1)^{\lambda}\) using the binomial theorem we get
\[\psi_{\mu\nu}(w)\equiv\sum_{k=1}^{p-1}\left[k^{\nu}\sum_{h=0}^{\lambda}\binom{\lambda}{h}k^{h}\right] \pmod{p}\]
and by reversing the order of summation,
\[\psi_{\mu\nu}(w)\equiv\sum_{h=0}^{\lambda}\left[\binom{\lambda}{h}\sum_{k=1}^{p-1}k^{h+\nu}\right] \pmod{p}.\]
We get all the required \(k\) if we put
\[k\equiv w^{s} \pmod{p},\quad s=0,1,2,\cdots,p-2\]
so we further get
\[\EqKey{en-eq-575-15}\psi_{\mu\nu}(w)\equiv\sum_{h=0}^{\lambda}\left[\binom{\lambda}{h}\sum_{s=0}^{p-2}w^{s(h+\nu)}\right] \pmod{p}.\tag{15}\]
The inner sum is a geometric series and satisfies the congruence
\[(w^{h+\nu}-1)\sum_{s=0}^{p-2}w^{s(h+\nu)}=w^{(p-1)(h+\nu)}-1\equiv 0 \pmod{p}.\]
We conclude that
\[\sum_{s=0}^{p-2}w^{s(h+\nu)}\equiv 0\text{ or }\equiv p-1\equiv-1 \pmod{p}\]
according as \(h+\nu\not\equiv 0\) or \(\equiv 0 \pmod{p-1}\). If \(\mu+\nu<p-1\), then in forming the sum \Go{en-eq-575-15}{(15)} we must take
\[h+\nu=\nu,\nu+1,\nu+2,\cdots,p-1-\mu.\]
\NFolio{FR3}{214}None of these numbers is divisible by \((p-1)\), so
\[\EqKey{en-eq-575-16}\psi_{\mu\nu}(w)\equiv 0 \pmod{p}\quad\text{ for }\mu+\nu<p-1.\tag{16}\]
If, on the other hand, \(\mu+\nu>p-1\), we must take
\[h+\nu=\nu,\nu+1,\nu+2,\cdots,2p-2-\mu.\]
One of these numbers, the one for \(h=p-1-\nu\), is divisible by \((p-1)\). We find
\[\EqKey{en-eq-575-17}\psi_{\mu\nu}(w)\equiv-\frac{(2p-2-\mu-\nu)!}{(p-1-\mu)!(p-1-\nu)!}\quad\text{ for }\mu+\nu>p-1\tag{17}\]
where the binomial coefficient on the right is not divisible by \(p\).

Now by \Go{en-eq-566-4}{(4)} on \Go{en-f-FR3-210}{p. 210} and \Go{en-eq-572-8}{(8)} we have
\[\psi_{\sigma}(\varepsilon)\equiv\psi_{\sigma}(w^{-lm'})\equiv\sum_{k=1}^{p-2}w^{-lm'\left(\operatorname{ind}k-(\sigma+1)\operatorname{ind}(k+1)\right)} \pmod{\mathfrak{p}_{l'}}\]
and hence by \Go{en-eq-575-13}{(13)}
\[\psi_{\sigma}(\varepsilon)\equiv\psi_{\mu\nu}(w) \pmod{\mathfrak{p}_{l'}}\]
where \(\mu\) and \(\nu\) must be chosen as the least positive numbers satisfying the congruences
\[\mu\equiv-lm'\sigma,\quad \nu\equiv-lm' \pmod{p-1}.\]
If \(\mu\equiv 0 \pmod{p-1}\), then \(l\sigma\equiv 0 \pmod{m}\), and since \(l\) is coprime to \(m\), we would have \(\sigma\equiv 0 \pmod{m}\). But \(\sigma\) is restricted to the numbers 1, 2, 3, \(\cdots\), \(m-2\). So \(\mu\) and consequently \(\nu\) as well are not divisible by \((p-1)\), and \(\mu\) and \(\nu\) are numbers in the sequence 1, 2, \(\cdots\), \(p-2\).

From \Go{en-eq-575-16}{(16)} and \Go{en-eq-575-17}{(17)} it follows that
\[\psi_{\sigma}(\varepsilon)\equiv 0\text{ or }\not\equiv 0 \pmod{\mathfrak{p}_{l'}}\tag{18}\]
according as \(\mu+\nu<p-1\) or \(>p-1\). The number \(l\) is one of the \(\varphi(m)\) numbers in the sequence 1, 2, \(\cdots\), \(m-1\) that are coprime to \(m\). We have
\[\nu=m'(m-l).\]
If \(-l\sigma\equiv r \pmod{m}\), where \(r\) belongs to the sequence 1, 2, \(\cdots\), \(m-1\), we must put
\[\mu=m'r.\]
Thus we have
\[\mu+\nu=m'(m-l+r)<p-1\text{ or }>p-1=m\cdot m'\]
according as \(r<l\) or \(r>l\)\Fn{The case \(r=l\) does not occur because \(\sigma\) is restricted to the values 1, 2, \(\cdots\), \(m-2\).}. As our result we record that \emph{each of the \((m-2)\) integers \(\psi_1(\varepsilon)\), \(\psi_2(\varepsilon)\), \(\cdots\), \(\psi_{m-2}(\varepsilon)\) splits in the cyclotomic field \(\mathfrak{K}_m\) into distinct prime ideals of the first degree from among the \(\varphi(m)\) prime ideal factors \(\mathfrak{p}_l\) of \(p\). The number \(\psi_{\sigma}(\varepsilon)\) has the factor \(\mathfrak{p}_{l'}\) if and only if the least positive number calculated from}
\[l\cdot l'\equiv 1,\quad r\equiv-l\sigma \pmod{m}\tag{19}\]
\emph{satisfies \(r<l\).}

Now form, for the \((m-2)\) products in question,
\[-l\sigma=-l,-2l,-3l,\cdots,-(m-2)l\]
\NFolio{FR3}{215}the \((m-2)\) numbers \(r\). Since \(l\) is coprime to \(m\), no two of these numbers \(r\mon{m}\) are congruent. Neither \(r=0\) nor \(r=l\) occurs, again because \(l\) is coprime to \(m\). So the numbers \(r\) are simply the following, apart from their order:
\[r=1,2,\cdots,l-1,l+1,\cdots,m-1.\]
Thus exactly \((l-1)\) of the numbers \(r\) are less than \(l\). So for the corresponding \(\psi_{\sigma}(\varepsilon)\), and only for these, \(\mathfrak{p}_{l'}\) occurs to the first power in each case. Returning to formula \Go{en-eq-573-12}{(12)} and noting that the factor \(\mathfrak{p}_{l'}\) occurs to the first power in \(p\) as well, we get the theorem: \emph{The \(m\)th power of the Lagrange solvent \((\varepsilon,\theta)\) is an integer of the cyclotomic field \(\mathfrak{K}_m\) which splits in this field into a product of powers of prime ideals \(\mathfrak{p}_{l'}\). The exact decomposition is}
\[\EqKey{en-eq-578-20}(\varepsilon,\theta)^{m}=\prod_{l'}\mathfrak{p}_{l'}^{l},\quad l\cdot l'\equiv 1 \pmod{m}\tag{20}\]
\emph{where \(l'\) runs through the numbers in the sequence 1, 2, 3, \(\cdots\), \(m-1\) that are coprime to \(m\) and the exponent \(l\) of \(\mathfrak{p}_{l'}\) is to be determined from the congruence} \Go{en-eq-578-20}{(20)} \emph{as a number of the same sequence}\Fn{This theorem was stated by \Sp{Kummer}. Cf. his paper ``Theorie der idealen Primfaktoren der komplexen Zahlen usw.''\Qm{34}, Abhandlungen der Berliner Akad. of 1856.}\Qt{34}{``Theory of the ideal prime factors of the complex numbers, etc.''}.

\Head{\SecKey{2.1-s8}\HeadMark{2.1-h579}{§ 8. The Number of Ideal Classes in the Cyclotomic Field K\_q}§ 8. The Number of Ideal Classes in the Cyclotomic Field \(\mathfrak{K}_q\).}
We will now carry out, for the cyclotomic field \(\mathfrak{K}\) of the roots of unity of prime degree \(q\), the general program outlined on \Go{en-f-FR3-149}{pp. 149} ff. for finding the number of ideal classes by transcendental methods. According to \Sp{Kummer}, \Sp{Dirichlet} had already solved this problem in a different guise, but published nothing on it. The first publication on our subject is by \Sp{Kummer}\Fn{``Über die Klassenanzahl der aus den \(n^{\text{ten}}\) Einheitswurzeln gebildeten komplexen Zahlen''\Qm{35}, Berichte d. Berl. Akad. of 1861.}\Qt{35}{``On the class number of the complex numbers formed from the \(n\)th roots of unity''}, whose result we will present here. Generalizations can be found in a second paper by \Sp{Kummer}\Fn{``Über die Klassenanzahl der aus zusammengesetzten Einheitswurzeln gebildeten idealen komplexen Zahlen''\Qm{36}, Berichte d. Berl. Akad. of 1863.}\Qt{36}{``On the class number of the ideal complex numbers formed from composite roots of unity''} and in \Sp{Weber}\Fn{``Theorie der \Sp{Abel}schen Körper'', Acta mathem., vols. 8 and 9 (1886/87).}, who used these developments in his proof, mentioned on \Go{en-f-FR3-206}{p. 206}, of \Sp{Kronecker}'s assertion about \Sp{Abel}ian fields.

Thus let \(q\) be an odd rational prime and \(\mathfrak{K}\) the cyclotomic field of the \(q\)th roots of unity. The fundamental number \(\mathbf{D}\) of \(\mathfrak{K}\) (cf. \Go{en-f-FR3-192}{p. 192}) and the number \(m\) of roots of unity contained in \(\mathfrak{K}\) (cf. \Go{en-f-FR3-200}{p. 200}) are
\[\mathbf{D}=(-1)^{\frac{q-1}{2}}q^{q-2},\quad m=2q.\]
\NFolio{FR3}{216}The numbers \(r\) and \(s\) that occur in formula \Go{en-eq-412-1}{(1)} on \Go{en-f-FR3-149}{p. 149} for the limit \(g\) have the values 0 and \(\frac{1}{2}(q-1)\), so that this limit is given by
\[\EqKey{en-eq-581-1}g=\frac{(2\pi)^{\frac{q-1}{2}}R}{2q^{\frac{q-1}{2}}\sqrt{q}}\tag{1}\]
where \(R\) is the regulator of \(\mathfrak{K}\).

Now if \(h\) is the number of ideal classes in \(\mathfrak{K}\), by \Go{en-eq-422-19}{(19)} on \Go{en-f-FR3-154}{p. 154} we have the equation
\[\EqKey{en-eq-582-2}\lim\left((s-1)\zeta(s,\mathfrak{K})\right)=g\cdot h\tag{2}\]
where \(\zeta(s,\mathfrak{K})\) is the \Sp{Dirichlet--Dedekind} \(\zeta\)-function of the cyclotomic field \(\mathfrak{K}\) and the real variable \(s\) is to decrease to the limit 1. By \Go{en-eq-423-23}{(23)} on \Go{en-f-FR3-155}{p. 155} the function \(\zeta(s,\mathfrak{K})\) is given by
\[\zeta(s,\mathfrak{K})=\prod_{\mathfrak{p}}\frac{1}{1-N(\mathfrak{p})^{-s}}\tag{3}\]
where the product runs over all prime ideals of the cyclotomic field \(\mathfrak{K}\). By \Go{en-f-FR3-191}{pp. 191} ff., in \(\mathfrak{K}\) we have, first, a prime ideal of the first degree \(\mathfrak{q}\) of norm \(q\), and then, for each rational prime \(p\) distinct from \(q\), \(\lambda\) prime ideals \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\cdots\), \(\mathfrak{p}_{\lambda}\) of degree \(g\)\Fn{The use of \(g\) in two senses in the present argument should hardly cause any confusion.}, where \(\lambda g=q-1\) and \(g\) is the least positive exponent for which \(p^{g}\equiv 1 \pmod{q}\). Thus
\[\EqKey{en-eq-582-4}\zeta(s,\mathfrak{K})=\frac{1}{1-q^{-s}}\prod_{p}\frac{1}{(1-p^{-sg})^{\lambda}}\tag{4}\]
where the product runs over all rational primes \(p\) distinct from \(q\).

To calculate the product \Go{en-eq-582-4}{(4)}, let \(w\) be a primitive congruence root of \(q\), which (for the sake of a later inference) is to be one of \(q^{2}\) as well. Then by \Go{en-eq-522-14}{(14)} on \Go{en-f-FR3-192}{p. 192}
\[g\cdot\operatorname{ind}p\equiv 0 \pmod{q-1},\quad \operatorname{ind}p=\lambda\nu\]
where \(\nu\) is a rational integer. Here \(\nu\) is coprime to \((q-1)\), since otherwise the congruences
\[g'\cdot\operatorname{ind}p\equiv 0 \pmod{q-1},\quad p^{g'}\equiv 1 \pmod{q}\]
would already hold for a proper divisor \(g'\) of \(g\). Thus if \(\alpha\) runs through all \((q-1)\) of the \((q-1)\)th roots of unity, \(\alpha^{\operatorname{ind}p}\) runs through all \(g\) of the \(g\)th roots of unity a total of \(\lambda\) times. Therefore with \(x\) variable we have
\[\prod_{\alpha}(x-\alpha^{\operatorname{ind}p})=(x^{g}-1)^{\lambda}\]
\NFolio{FR3}{217}where the product runs over all \((q-1)\) roots of unity \(\alpha\) of degree \((q-1)\). If we put \(x=p^{s}\), we get
\[(1-p^{-sg})^{\lambda}=\prod_{\alpha}(1-\alpha^{\operatorname{ind}p}p^{-s}).\]
The \(\zeta\)-function of the cyclotomic field \(\mathfrak{K}\) can thus be represented by the product
\[\zeta(s,\mathfrak{K})=\frac{1}{1-q^{-s}}\cdot\prod_{\alpha,p}\frac{1}{1-\alpha^{\operatorname{ind}p}p^{-s}}\tag{5}\]
which converges for \(s>1\). Here \(\alpha\) runs through all \((q-1)\) of the \((q-1)\)th roots of unity, and \(p\) runs through all rational primes distinct from \(q\).

Let \(P(\alpha)\) denote the product formed for a single root \(\alpha\) and all \(p\):
\[P(\alpha)=\prod_{p}\frac{1}{1-\alpha^{\operatorname{ind}p}p^{-s}}.\tag{6}\]
The \(\zeta\)-function itself is then given by the finite product
\[\zeta(s,\mathfrak{K})=\frac{1}{1-q^{-s}}\cdot\prod_{\alpha}P(\alpha).\tag{7}\]
Now \((1-q^{-s})^{-1}\cdot P(1)\) is the \Sp{Riemann} \(\zeta\)-function, so by \Go{en-eq-416-9}{(9)} on \Go{en-f-FR3-151}{p. 151} we have
\[\EqKey{en-eq-584-8}\lim_{s=1}\left((s-1)\cdot(1-q^{-s})^{-1}P(1)\right)=1.\tag{8}\]
The remaining \(P(\alpha)\) stay finite and continuous even for \(\lim s=1\). For we have (cf. \Go{en-f-FR3-151}{pp. 151} ff.)
\[\EqKey{en-eq-584-9}P(\alpha)=\prod_{p}\frac{1}{1-\alpha^{\operatorname{ind}p}\cdot p^{-s}}=\sum_{k}\alpha^{\operatorname{ind}k}\cdot k^{-s}\tag{9}\]
where the sum runs over all positive rational integers \(k\) not divisible by \(q\). Since any \(q\) consecutive coefficients of this series add to 0, by \Go{en-f-FR3-151}{p. 151} the product \Go{en-eq-584-9}{(9)} converges for \(s=1\), and \(P(\alpha)\) has a definite finite limit for \(\lim s=1\). If we call this limit \(P_0(\alpha)\), then by \Go{en-eq-582-2}{(2)} and \Go{en-eq-584-8}{(8)} we have
\[\EqKey{en-eq-584-10}gh=\prod_{\alpha\neq 1}P_0(\alpha).\tag{10}\]
We note at once from this that all \((q-2)\) values \(P_0(\alpha)\) are different from 0, and that their product is real, rational, integral, and positive.

To calculate
\[P_0(\alpha)=\sum_{k}\alpha^{\operatorname{ind}k}\cdot k^{-1}\tag{11}\]
we put
\[k^{-1}=\int\limits_{0}^{1}x^{k-1}dx\]
\NFolio{FR3}{218}and find
\[P_0(\alpha)=\sum_{k}\alpha^{\operatorname{ind}k}\int\limits_{0}^{1}x^{k-1}dx=\sum_{k}\int\limits_{0}^{1}\alpha^{\operatorname{ind}k}x^{k}\frac{dx}{x}.\tag{12}\]
Since all \(k\) congruent \(\mkern-8mu\mon{q}\) have the same indices and \(k\) runs through all positive rational integers not divisible by \(q\), we can expand the last equation as follows:
\[P_0(\alpha)=\sum_{k=1}^{q-1}\sum_{l=0}^{\infty}\int\limits_{0}^{1}\alpha^{\operatorname{ind}k}x^{k+lq}\frac{dx}{x}=\sum_{k=1}^{q-1}\int\limits_{0}^{1}\frac{\alpha^{\operatorname{ind}k}x^{k}}{x(1-x^{q})}dx.\]
On reintroducing the symbol \((\alpha,x)\) in the sense
\[\EqKey{en-eq-585-13}(\alpha,x)=\sum_{k=1}^{q-1}\alpha^{\operatorname{ind}k}x^{k}\tag{13}\]
we get for \(P_0(\alpha)\)
\[\EqKey{en-eq-585-14}P_0(\alpha)=\int\limits_{0}^{1}\frac{(\alpha,x)}{x(1-x^{q})}dx.\tag{14}\]
Now \((\alpha,x)\) is divisible by both \(x\) and \((x-1)\). So the expression under the integral sign can be decomposed into partial fractions with the \((q-1)\) denominators \(x-\varepsilon\), \(x-\varepsilon^{2}\), \(\cdots\), \(x-\varepsilon^{q-1}\), where \(\varepsilon=e^{\frac{2i\pi}{q}}\). Finding the numerators of the partial fractions by the usual rule gives
\[\frac{(\alpha,x)}{x(1-x^{q})}=-\frac{1}{q}\sum_{k=1}^{q-1}\frac{(\alpha,\varepsilon^{k})}{x-\varepsilon^{k}}.\]

All the expressions \((\alpha,\varepsilon^{k})\) can easily be reduced to \((\alpha,\varepsilon)\). For \Go{en-eq-585-13}{(13)} gives, for any \(k'\) in the sequence 1, 2, \(\cdots\), \(q-1\),
\[\alpha^{\operatorname{ind}k'}(\alpha,\varepsilon^{k'})=\sum_{k=1}^{q-1}\alpha^{\operatorname{ind}(kk')}\varepsilon^{kk'}=(\alpha,\varepsilon)\]
since as \(k\) varies, \(k\cdot k'\) too runs through a system of \((q-1)\mon{q}\) incongruent numbers not divisible by \(q\). Thus we have
\[(\alpha,\varepsilon^{k})=\alpha^{-\operatorname{ind}k}(\alpha,\varepsilon),\quad \frac{(\alpha,x)}{x(1-x^{q})}=-\frac{(\alpha,\varepsilon)}{q}\sum_{k=1}^{q-1}\frac{\alpha^{-\operatorname{ind}k}}{x-\varepsilon^{k}}.\]
When we substitute the partial fractions in the integral \Go{en-eq-585-14}{(14)}, integration gives
\[\EqKey{en-eq-586-15}P_0(\alpha)=-\frac{(\alpha,\varepsilon)}{q}\sum_{k=1}^{q-1}\alpha^{-\operatorname{ind}k}\log(1-\varepsilon^{-k})\tag{15}\]
where each logarithm is uniquely determined by the fact that its imaginary part lies between \(-\frac{\pi i}{2}\) and \(+\frac{\pi i}{2}\).

\NFolio{FR3}{219}If \(Q(\alpha)\) denotes the sum
\[Q(\alpha)=-\sum_{k=1}^{q-1}\alpha^{-\operatorname{ind}k}\log(1-\varepsilon^{-k})\tag{16}\]
then by \Go{en-eq-584-10}{(10)} and \Go{en-eq-586-15}{(15)} we have the equation
\[\EqKey{en-eq-587-17}gh=q^{-q+2}\prod_{\alpha\neq 1}(\alpha,\varepsilon)\cdot\prod_{\alpha\neq 1}Q(\alpha).\tag{17}\]
The first product on the right is easy to evaluate. We put
\[\frac{q-1}{2}=r,\quad \alpha_0=e^{\frac{2i\pi}{q-1}}.\]
Then we can expand the first product as follows:
\[\prod_{\alpha\neq 1}(\alpha,\varepsilon)=(-1,\varepsilon)\prod_{\nu=1}^{r-1}(\alpha_0^{\nu},\varepsilon)(\alpha_0^{-\nu},\varepsilon).\]
But by \GoV{I}{en-xq-427-12}{(12)} in \GoV{I}{en-f-FR1-427}{I, 427} and \GoV{I}{en-eq-1221-7}{(7)} in \GoV{I}{en-f-FR1-430}{I, 430} we have
\[(-1,\varepsilon)=i^{r^{2}}\cdot\sqrt{q},\quad (\alpha_0^{\nu},\varepsilon)(\alpha_0^{-\nu},\varepsilon)=(-1)^{\nu}q\]
so that we get
\[\prod_{\alpha\neq 1}(\alpha,\varepsilon)=(-1)^{\frac{1}{2}r(r-1)}i^{r^{2}}q^{r-1}\sqrt{q}=i^{r}q^{r-1}\sqrt{q}.\]
From \Go{en-eq-587-17}{(17)} it follows that
\[\EqKey{en-eq-587-18}gh=i^{r}q^{-r}\sqrt{q}\prod_{\alpha\neq 1}Q(\alpha).\tag{18}\]

The remaining product is far more difficult to calculate. We can also write the expression \(Q(\alpha)\) as follows:
\[\EqKey{en-eq-588-19}Q(\alpha)=-\sum_{\varkappa=0}^{q-2}\alpha^{-\varkappa}\log(1-\varepsilon^{-w^{\varkappa}}).\tag{19}\]
In forming the product \Go{en-eq-587-18}{(18)}, we distinguish between \(\alpha^{r}=-1\) and \(=+1\), and denote the product of the former factors by \(\Pi'\) and the product of the other factors by \(\Pi''\). Let us first take
\[\EqKey{en-eq-588-20}\alpha^{r}=-1.\tag{20}\]
Since \(w^{r}\equiv-1 \pmod{q}\), in this case we readily find for \(2Q(\alpha)\) the expression
\[2Q(\alpha)=\sum_{\varkappa=0}^{q-2}\alpha^{-\varkappa}\log\left(\frac{1-\varepsilon^{w^{\varkappa}}}{1-\varepsilon^{-w^{\varkappa}}}\right)=\sum_{\varkappa=0}^{q-2}\alpha^{-\varkappa}\log(-\varepsilon^{w^{\varkappa}})\]
where each logarithm has imaginary part between \(-\pi i\) and \(+\pi i\). But
\[-\varepsilon^{w^{\varkappa}}=-e^{\frac{2i\pi w^{\varkappa}}{q}}=e^{\pi i\left(\frac{2w^{\varkappa}}{q}-1\right)}.\]
\NFolio{FR3}{220}So if as before we put \(w^{\varkappa}\equiv k \pmod{q}\), where \(k\) is a number from the sequence 1, 2, \(\cdots\), \(q-1\), we must set
\[\log(-\varepsilon^{w^{\varkappa}})=\pi i\left(\frac{2k}{q}-1\right)\]
and we find
\[2Q(\alpha)=\pi i\sum_{k=1}^{q-1}\alpha^{-\operatorname{ind}k}\left(\frac{2k}{q}-1\right).\]
Now
\[\sum_{k=1}^{q-1}\alpha^{-\operatorname{ind}k}=0\]
so we get a slightly simpler expression for \(Q(\alpha)\):
\[Q(\alpha)=\frac{\pi i}{q}\sum_{k=1}^{q-1}k\cdot\alpha^{-\operatorname{ind}k}.\tag{21}\]

For brevity we write \(\chi(\alpha)\) for the negative of the sum on the right, and then we have
\[\EqKey{en-eq-589-22}Q(\alpha)=-\frac{\pi i}{q}\chi(\alpha),\quad \chi(\alpha)=-\sum_{k=1}^{q-1}k\cdot\alpha^{-\operatorname{ind}k}.\tag{22}\]
The product we are to form is
\[\EqKey{en-eq-589-23}\prod'_{\alpha}Q(\alpha)=\left(-\frac{\pi i}{q}\right)^{r}\prod'_{\alpha}\chi(\alpha)\tag{23}\]
where the product on the right, as a symmetric polynomial with rational integer coefficients in the \(r\) roots \(\alpha\) of equation \Go{en-eq-588-20}{(20)}, is a rational integer. This integer is always positive. For even \(r\), and thus for \(q\equiv 1 \pmod{4}\), this is clear, since equation \Go{en-eq-588-20}{(20)} has only pairs of complex conjugate solutions. If \(r\) is odd, however, \(\alpha=-1\) comes in as the only real solution. Then for the rational integer in question to be positive we would need
\[\EqKey{en-eq-589-24}\chi(-1)=-\sum_{k=1}^{q-1}(-1)^{\operatorname{ind}k}\cdot k=-\sum_{k=1}^{q-1}\left(\frac{k}{q}\right)k>0\tag{24}\]
where \(\left(\frac{k}{q}\right)\) is the \Sp{Legendre} symbol. We do in fact find this inequality \Go{en-eq-589-24}{(24)} when determining the number of ideal classes in quadratic fields\Fn{Cf. below or the ``Vorlesungen über Zahlentheorie'' of \Sp{Dirichlet-Dedekind}, § 104, p. 264 of the fourth edition. Incidentally, the positive sign of \(\chi(-1)\), and hence of the rational integer in question, is of no essential importance for the present purpose.}.

It is now of fundamental importance that the integer value of the product on the right of \Go{en-eq-589-23}{(23)} is divisible by a power of \(2q\) that we will now determine. From \Go{en-eq-589-22}{(22)} we infer
\[w\chi(\alpha)=-\alpha\sum_{k=1}^{q-1}(kw)\alpha^{-\operatorname{ind}k-1}=-\alpha\sum_{k=1}^{q-1}(kw)\alpha^{-\operatorname{ind}(kw)}.\]
\NFolio{FR3}{221}Now as \(k\) varies, \((kw)\) too runs through a system of numbers incongruent \(\mkern-8mu\mon{q}\) and not divisible by \(q\), so
\[w\chi(\alpha)\equiv\alpha\chi(\alpha),\quad (w-\alpha)\chi(\alpha)\equiv 0 \pmod{q}\]
and then
\[\prod'_{\alpha}(w-\alpha)\cdot\prod'_{\alpha}\chi(\alpha)=(w^{r}+1)\prod'_{\alpha}\chi(\alpha)\equiv 0 \pmod{q^{r}}.\]
Since by our choice \(w\) is a primitive congruence root of \(q^{2}\), we have
\[w^{q-1}\not\equiv 1,\quad w^{q-1}-1=(w^{r}+1)(w^{r}-1)\not\equiv 0 \pmod{q^{2}}.\]
Thus the number \((w^{r}+1)\), which is divisible by \(q\), is not divisible by \(q^{2}\). It follows that
\[\EqKey{en-eq-590-25}\prod'_{\alpha}\chi(\alpha)\equiv 0 \pmod{q^{r-1}}.\tag{25}\]

Moreover, our product is divisible by the same power of 2. For if \([w^{\varkappa}]\) is the least positive residue of \(w^{\varkappa}\mon{q}\), we can also put \(-\chi(\alpha)\) in the form
\[-\chi(\alpha)=\sum_{\varkappa=0}^{q-2}\alpha^{-\varkappa}[w^{\varkappa}]=\sum_{\varkappa=0}^{r-1}(\alpha^{-\varkappa}[w^{\varkappa}]+\alpha^{-\varkappa-r}[w^{\varkappa+r}]).\]
Since
\[\alpha^{-r}=-1,\quad [w^{\varkappa+r}]=[-w^{\varkappa}]=q-[w^{\varkappa}]\]
it follows that
\[\begin{gathered}\chi(\alpha)=\sum_{\varkappa=0}^{r-1}(q-2[w^{\varkappa}])\alpha^{-\varkappa}=\frac{2\alpha q}{\alpha-1}-2\sum_{\varkappa=0}^{r-1}[w^{\varkappa}]\alpha^{-\varkappa}.\\ (1-\alpha)\chi(\alpha)=-2\left(\alpha q+(1-\alpha)\sum_{\varkappa=0}^{r-1}[w^{\varkappa}]\alpha^{-\varkappa}\right).\end{gathered}\]
In parentheses on the right stands a polynomial with rational integer coefficients in the solution \(\alpha\) of \Go{en-eq-588-20}{(20)}. If we substitute all \(r\) solutions of \Go{en-eq-588-20}{(20)} for \(\alpha\), the product of all \(r\) expressions in parentheses is a rational integer. Since in addition
\[\prod'_{\alpha}(x-\alpha)=x^{r}+1,\quad \prod'_{\alpha}(1-\alpha)=2\]
we find that
\[\prod'_{\alpha}\chi(\alpha)\equiv 0 \pmod{2^{r-1}}.\]
Since \(q\) is an odd prime, we combine this result with \Go{en-eq-590-25}{(25)} to give
\[\prod'_{\alpha}\chi(\alpha)\equiv 0 \pmod{(2q)^{r-1}}.\]
We can also put the overall result in the form
\[\EqKey{en-eq-591-26}\prod'_{\alpha}\chi(\alpha)=(2q)^{r-1}\cdot A\tag{26}\]
\NFolio{FR3}{222}where \(A\) is a \emph{positive rational integer} which the preceding developments show us how to calculate. We combine equations \Go{en-eq-587-18}{(18)}, \Go{en-eq-589-22}{(22)}, and \Go{en-eq-591-26}{(26)} into our main result thus far:
\[\EqKey{en-eq-591-27}gh=\frac{(2\pi)^{r}}{2q^{r}\cdot\sqrt{q}}\cdot A\cdot\prod''_{\alpha\neq 1}Q(\alpha).\tag{27}\]

The product that remains here runs over all solutions other than 1 of the first equation, and hence over all solutions of the second:
\[\EqKey{en-eq-592-28}\alpha^{r}=1,\quad \alpha^{r-1}+\alpha^{r-2}+\cdots+\alpha+1=0.\tag{28}\]
From \Go{en-eq-588-19}{(19)} we get
\[Q(\alpha)=-\sum_{\varkappa=0}^{r-1}\left(\alpha^{-\varkappa}\log(1-\varepsilon^{-w^{\varkappa}})+\alpha^{-\varkappa-r}\log(1-\varepsilon^{-w^{\varkappa+r}})\right)\]
so, since \(\alpha^{r}=1\) and \(w^{r}\equiv-1 \pmod{q}\),
\[Q(\alpha)=-\sum_{\varkappa=0}^{r-1}\alpha^{-\varkappa}\log\left((1-\varepsilon^{w^{\varkappa}})(1-\varepsilon^{-w^{\varkappa}})\right).\]
In the next-to-last equation the imaginary parts of the logarithms lie between \(-\frac{\pi i}{2}\) and \(+\frac{\pi i}{2}\), and hence in the last between \(-\pi i\) and \(+\pi i\). Since the arguments of the logarithms here are real and positive, we must simply take the real values of the logarithms. Thus [in view of \Go{en-eq-592-28}{(28)}] the \(Q(\alpha)\) are polynomials in \(\alpha\) with real coefficients. Accordingly the product \(\prod''_{\alpha\neq 1}Q(\alpha)\) is a real number, and this number is again positive. For odd \(r\), that is, for \(q\equiv 3 \pmod{4}\), this is again clear, since the product then runs over \(\frac{1}{2}(r-1)\) pairs of complex conjugate \(\alpha\). For \(q\equiv 1 \pmod{4}\), that is, for even \(r\), \(\alpha=-1\) comes in as the only real solution. But for \(\alpha=-1\) we have
\[Q(-1)=-\sum_{\varkappa=0}^{r-1}(-1)^{\varkappa}\log\left(2\sin\frac{\pi w^{\varkappa}}{q}\right)^{2}\]
or, since \(r\) and therefore the number of terms is now even,
\[Q(-1)=-\sum_{\varkappa=0}^{r-1}(-1)^{\varkappa}\log\left(\sin\frac{\pi w^{\varkappa}}{q}\right)^{2}.\]
Since we can readily show that
\[(-1)^{\varkappa+r}\log\left(\sin\frac{\pi w^{\varkappa+r}}{q}\right)^{2}=(-1)^{\varkappa}\log\left(\sin\frac{\pi w^{\varkappa}}{q}\right)^{2}\]
we can also write \(Q(-1)\) as
\[Q(-1)=-\frac{1}{2}\sum_{\varkappa=0}^{q-2}(-1)^{\varkappa}\log\left(\sin\frac{\pi w^{\varkappa}}{q}\right)^{2}\]
or, if we reintroduce the summation index \(k\),
\[Q(-1)=-\frac{1}{2}\sum_{k=1}^{q-1}(-1)^{\operatorname{ind}k}\log\left(\sin\frac{k\pi}{q}\right)^{2}.\]
\NFolio{FR3}{223}Since all the sines that occur here are positive, using the \Sp{Legendre} symbol we can also write
\[Q(-1)=-\sum_{k=1}^{q-1}\left(\frac{k}{q}\right)\log\sin\frac{k\pi}{q}.\tag{29}\]
This expression \(Q(-1)\) turns out to be positive when the number of ideal classes in quadratic fields is determined\Fn{Cf., for example, the ``Vorlesungen über Zahlentheorie'' by \Sp{Dirichlet-Dedekind}, p. 266 of the fourth edition.}. In any case this whole question of sign is of no essential importance for the present purpose, and equation \Go{en-eq-591-27}{(27)} together with what we have found so far would make the positive sign of the number in question evident as well.

Since \(Q(\alpha)\) can readily be written in the form
\[Q(\alpha)=-\sum_{\varkappa=0}^{r-1}\alpha^{-\varkappa-1}\log\left((1-\varepsilon^{w^{\varkappa+1}})(1-\varepsilon^{-w^{\varkappa+1}})\right)\]
we infer
\[\EqKey{en-eq-593-30}\left\{\begin{aligned}(1-\alpha)Q(\alpha)&=\sum_{\varkappa=0}^{r-1}\alpha^{-\varkappa}\log(\eta_{\varkappa}^{2}),\\ \eta_{\varkappa}&=+\sqrt{\frac{(1-\varepsilon^{w^{\varkappa+1}})(1-\varepsilon^{-w^{\varkappa+1}})}{(1-\varepsilon^{w^{\varkappa}})(1-\varepsilon^{-w^{\varkappa}})}}.\end{aligned}\right.\tag{30}\]
If we take the positive square roots, \(\eta_0\), \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{r-1}\) give us \(r\) real positive units of our cyclotomic field \(\mathfrak{K}\)\Fn{Observe that the units \(\eta_{\varkappa}\) can also be expressed as
\[\eta_{\varkappa}=\pm\frac{1-\varepsilon^{w^{\varkappa+1}}}{1-\varepsilon^{w^{\varkappa}}}\cdot\varepsilon^{-\frac{1}{2}w^{\varkappa}(w-1)}\]
and so are indeed contained in the cyclotomic field \(\mathfrak{K}\).}. By the unit theorem (\Go{en-f-FR3-141}{p. 141}) they cannot be independent of one another. Indeed, the relation between them is
\[\EqKey{en-eq-593-31}\eta_0\cdot\eta_1\cdot\eta_2\cdots\eta_{r-1}=1.\tag{31}\]
By the second equation \Go{en-eq-592-28}{(28)} we can also write, in place of \Go{en-eq-593-30}{(30)},
\[(1-\alpha)Q(\alpha)=\sum_{\varkappa=0}^{r-1}\alpha^{-\varkappa}(1+2\log\eta_{\varkappa}).\tag{32}\]
Using the equation that follows from \Go{en-eq-592-28}{(28)},
\[\prod''_{\alpha\neq 1}(1-\alpha)=r\]
we find on forming the product \(\Pi''\) that
\[r\prod''_{\alpha\neq 1}Q(\alpha)=\prod''_{\alpha\neq 1}\sum_{\varkappa=0}^{r-1}\alpha^{-\varkappa}(1+2\log\eta_{\varkappa})\]
and from this by multiplying by the evident equation
\[r=\sum_{\varkappa=0}^{r-1}(1+2\log\eta_{\varkappa})\]
\NFolio{FR3}{224}we get the product formula
\[\EqKey{en-eq-593-33}r^{2}\prod''_{\alpha\neq 1}Q(\alpha)=\prod''_{\alpha}\sum_{\varkappa=0}^{r-1}\alpha^{-\varkappa}(1+2\log\eta_{\varkappa})\tag{33}\]
where the product on the right runs over all roots \(\alpha\) of the first equation \Go{en-eq-592-28}{(28)}, including the root \(\alpha=1\) excluded on the left.

We can turn this product into a determinant as follows. For brevity put \(1+2\log\eta_{\varkappa}=a_{\varkappa}\) and denote the individual factor of the product, as a function of \(\alpha\), by the symbol \(f(\alpha)\):
\[\EqKey{en-eq-594-34}f(\alpha)=a_0+a_1\alpha^{-1}+a_2\alpha^{-2}+\cdots+a_{r-1}\alpha^{-(r-1)},\quad a_{\varkappa}=1+2\log\eta_{\varkappa}.\tag{34}\]
The \(f(\alpha)\) for the \(r\) roots \(\alpha\) of the first equation \Go{en-eq-592-28}{(28)} are \(r\) definite values, all necessarily different from \(0\), as we see from \Go{en-eq-593-33}{(33)} and \Go{en-eq-591-27}{(27)}. If we form the equation of degree \(r\) satisfied by these \(r\) values \(f(\alpha)\), then by \Go{en-eq-594-34}{(34)} and \Go{en-eq-592-28}{(28)} its coefficients are polynomials with rational integer coefficients in \(a_0\), \(a_1\), \(a_2\), \(\cdots\), \(a_{r-1}\). We can readily write that equation in determinant form. For each of the \(r\) roots \(\alpha\) we have the system of \(r\) equations
\[\begin{array}{r} \left(a_0-f(\alpha)\right)+a_1\alpha^{-1}+a_2\alpha^{-2}+\cdots+a_{r-1}\alpha^{-(r-1)}=0, \\ a_{r-1}+\left(a_0-f(\alpha)\right)\alpha^{-1}+a_1\alpha^{-2}+\cdots+a_{r-2}\alpha^{-(r-1)}=0, \\ \hdotsfor{1}, \\ a_1+a_2\alpha^{-1}+a_3\alpha^{-2}+\cdots+\left(a_0-f(\alpha)\right)\alpha^{-(r-1)}=0, \end{array}\]
from which, on eliminating the powers of \(\alpha\), we get the following determinant form of the equation of degree \(r^{\text{ten}}\) for the \(f(\alpha)\):
\[\begin{vmatrix} a_0-f(\alpha), & a_1, & a_2, & \cdots, & a_{r-1} \\ a_{r-1}, & a_0-f(\alpha), & a_1, & \cdots, & a_{r-2} \\ \hdotsfor{5} \\ a_1, & a_2, & a_3, & \cdots, & a_0-f(\alpha) \end{vmatrix}=0.\]
If we expand this equation in descending powers of \(f(\alpha)\), the constant term gives \(\prod\limits''_{\alpha}f(\alpha)\) directly:
\[\prod''_{\alpha}f(\alpha)=\begin{vmatrix} a_0, & a_1, & a_2, & \cdots, & a_{r-1} \\ a_{r-1}, & a_0, & a_1, & \cdots, & a_{r-2} \\ \hdotsfor{5} \\ a_1, & a_2, & a_3, & \cdots, & a_0 \end{vmatrix}.\]
A better arrangement of the rows then gives
\[\prod''_{\alpha}f(\alpha)=(-1)^{\frac{1}{2}(r-1)(r-2)}\begin{vmatrix} a_0, & a_1, & a_2, & \cdots, & a_{r-1} \\ a_1, & a_2, & a_3, & \cdots, & a_0 \\ a_2, & a_3, & a_4, & \cdots, & a_1 \\ \hdotsfor{5} \\ a_{r-1}, & a_0, & a_1, & \cdots, & a_{r-2} \end{vmatrix}.\]
\NFolio{FR3}{225}Equation \Go{en-eq-593-33}{(33)} thus takes the form
\[r^{2}\cdot\prod''_{\alpha\neq 1}Q(\alpha)=(-1)^{\frac{1}{2}(r-1)(r-2)}\begin{vmatrix} 1+2\log\eta_0, & 1+2\log\eta_1, & \cdots, & 1+2\log\eta_{r-1} \\ 1+2\log\eta_1, & 1+2\log\eta_2, & \cdots, & 1+2\log\eta_0 \\ 1+2\log\eta_2, & 1+2\log\eta_3, & \cdots, & 1+2\log\eta_1 \\ \hdotsfor{4} \\ 1+2\log\eta_{r-1}, & 1+2\log\eta_0, & \cdots, & 1+2\log\eta_{r-2} \end{vmatrix}.\]
Add all the preceding columns to the last. Since by \Go{en-eq-593-31}{(31)}
\[\log\eta_0+\log\eta_1+\cdots+\log\eta_{r-1}=0\]
every entry in the last column becomes \(r\), which can be factored out. Subtracting the last column from all the preceding ones then gives
\[r\cdot\prod''_{\alpha\neq 1}Q(\alpha)=(-1)^{\frac{1}{2}(r-1)(r-2)}\begin{vmatrix} 2\log\eta_0, & 2\log\eta_1, & \cdots, & 2\log\eta_{r-2}, & 1 \\ 2\log\eta_1, & 2\log\eta_2, & \cdots, & 2\log\eta_{r-1}, & 1 \\ \hdotsfor{5} \\ 2\log\eta_{r-1}, & 2\log\eta_0, & \cdots, & 2\log\eta_{r-3}, & 1 \end{vmatrix}.\]
Now add all the preceding rows to the last, which then has the entry \(r\) in its last position and \(0\) everywhere else. Factoring out \(r\) once more gives
\[\EqKey{en-eq-594-35}\prod''_{\alpha\neq 1}Q(\alpha)=(-1)^{\frac{1}{2}(r-1)(r-2)}\begin{vmatrix} 2\log\eta_0, & 2\log\eta_1, & \cdots, & 2\log\eta_{r-2} \\ 2\log\eta_1, & 2\log\eta_2, & \cdots, & 2\log\eta_{r-1} \\ \hdotsfor{4} \\ 2\log\eta_{r-2}, & 2\log\eta_{r-1}, & \cdots, & 2\log\eta_{r-4} \end{vmatrix}.\tag{35}\]

Here our argument joins up with the developments of \Sp{Dirichlet}'s theory of units (cf. \Go{en-f-FR3-140}{pp. 140} ff.). The number we there denoted by \(t\) is \((r-1)\) for the cyclotomic field \(\mathfrak{K}\), or for the largest real divisor of \(\mathfrak{K}\). The units \(\eta_0\), \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{r-1}\) are real and positive, so we can replace each \(\eta_{\varkappa}\) in \Go{en-eq-594-35}{(35)} by \(|\eta_{\varkappa}|\). The generating transformation of the cyclic group of \(\mathfrak{K}\) permutes \(\eta_0\), \(\eta_1\), \(\eta_2\), \(\cdots\), \(\eta_{r-1}\) cyclically. The determinant on the right of \Go{en-eq-594-35}{(35)} thus fits into the series of determinants on \Go{en-f-FR3-140}{pp. 140} ff. as a determinant of order \(t\). Since this determinant of order \(t\) does not vanish, we have now proved (this had not been established before) \emph{that \(\eta_0\), \(\eta_1\), \(\cdots\), \(\eta_{r-2}\) form a system of independent units of the cyclotomic field \(\mathfrak{K}\).}

But it is by no means settled whether \(\eta_0\), \(\eta_1\), \(\cdots\), \(\eta_{r-2}\) also give a ``system of fundamental units'' of the field \(\mathfrak{K}\). Thus on the strength of the developments on \Go{en-f-FR3-141}{p. 141}, from equation \Go{en-eq-594-35}{(35)} we can only deduce the following expression for the product of the \(Q(\alpha)\):
\[\prod''_{\alpha\neq 1}Q(\alpha)=R\cdot B\tag{36}\]
where \(R\) is the regulator of the field and \(B\) is a positive rational integer that we can calculate once we have a system of fundamental units and the expressions of \(\eta_0\), \(\eta_1\), \(\cdots\), \(\eta_{r-1}\) in terms of them. \NFolio{FR3}{226}Substitute the value we have now calculated for the product of the \(Q(\alpha)\) in \Go{en-eq-591-27}{(27)}, and we get
\[gh=\frac{(2\pi)^{r}R}{2q^{r}\cdot\sqrt{q}}\cdot AB.\tag{37}\]
On dividing by equation \Go{en-eq-581-1}{(1)} we arrive at the final result
\[h=A\cdot B\tag{38}\]
\emph{according to which the number \(h\) of ideal classes in the cyclotomic field \(\mathfrak{K}\) of the \(q\)th roots of unity is the product of the two positive rational integers \(A\), \(B\) specified more fully in the preceding calculations.}

\Head{\SecKey{2.1-s9}\HeadMark{2.1-h597}{§ 9. The Legendre Symbol and the Law of Reciprocity}§ 9. The Legendre Symbol and the Law of Reciprocity.}
From the developments on cyclotomy, \Sp{Eisenstein}\Fn{``Neuer und elementarer Beweis des \Sp{Legendre}schen Reziprozitätsgesetzes''\Qm{37}, Journ. f. Math., vol. 27, p. 322.}\Qt{37}{``New and elementary proof of Legendre's law of reciprocity''} derived a simple proof of the law of quadratic reciprocity. We will present it here, since we will soon need this law. We put
\[\varepsilon=e^{\frac{2i\pi}{m}}\]
where \(m\) is a positive odd rational integer. Further let \(l\) be a rational integer coprime to \(m\). Then we have the identity in \(Z\)
\[\prod_{\nu=0}^{m-1}(\varepsilon^{l\nu}Z-\varepsilon^{-l\nu})=Z^{m}-1\]
since as \(\nu\) varies, \(-2l\nu\) too runs through a complete residue system \(\mkern-8mu\mon{m}\). Substituting first \(-e^{2xi}\) and then \(+e^{2xi}\) for \(Z\) and doing a little rearranging brings us to the familiar formulas
\[2^{m-1}\prod_{\nu=0}^{m-1}\cos\left(x+\frac{2\nu l\pi}{m}\right)=\cos mx\tag{1}\]
\[\EqKey{en-eq-598-2}(-1)^{\frac{m-1}{2}}\cdot 2^{m-1}\prod_{\nu=1}^{m-1}\sin\left(x+\frac{2\nu l\pi}{m}\right)=\frac{\sin mx}{\sin x}.\tag{2}\]
It follows for \(\lim x=0\) that
\[2^{m-1}\prod_{\nu=1}^{m-1}\cos\frac{2\nu l\pi}{m}=1,\quad 2^{m-1}\prod_{\nu=1}^{m-1}\sin\frac{2\nu l\pi}{m}=(-1)^{\frac{m-1}{2}}m.\]
In the first product the two factors for \(\nu\) and \(\nu'=m-\nu\) are equal, and in the second they are opposite. Taking square roots gives
\[\EqKey{en-eq-598-3}2^{\frac{m-1}{2}}\prod_{\nu=1}^{\frac{1}{2}(m-1)}\cos\frac{2\nu l\pi}{m}=\pm 1,\quad 2^{\frac{m-1}{2}}\prod_{\nu=1}^{\frac{1}{2}(m-1)}\sin\frac{2\nu l\pi}{m}=\pm\sqrt{m}.\tag{3}\]

To determine the first sign, we substitute the expressions for the cosines in \(\varepsilon^{l}\) and get a rational equation in \(\varepsilon^{l}\) with \NFolio{FR3}{227}rational coefficients. It continues to hold if we replace the primitive \(m\)th root of unity \(\varepsilon^{l}\) by \(\varepsilon\). The sign in the first equation \Go{en-eq-598-3}{(3)} is therefore independent of \(l\), so we may take \(l=1\) to determine it. The number of negative factors in the first product \Go{en-eq-598-3}{(3)} is then exactly the number of integers \(\nu\) in the interval
\[\frac{m}{4}<\nu<\frac{m}{2}\]
for this is precisely where the arguments of the cosines lie between \(\frac{\pi}{2}\) and \(\pi\). Thus the sign on the right of the first equation \Go{en-eq-598-3}{(3)} is
\[(-1)^{E\left(\frac{m}{2}\right)-E\left(\frac{m}{4}\right)}\]
where as usual \(E(x)\) is the greatest rational integer that does not exceed the real number \(x\). Distinguish the four cases according to the residue left by \(m\mon{8}\):
\[\begin{aligned} & m=8h+1 & & E\left(\frac{m}{2}\right)=4h, & & E\left(\frac{m}{4}\right)=2h, \\ & m=8h+3, & & E\left(\frac{m}{2}\right)=4h+1, & & E\left(\frac{m}{4}\right)=2h, \\ & m=8h+5, & & E\left(\frac{m}{2}\right)=4h+2, & & E\left(\frac{m}{4}\right)=2h+1, \\ & m=8h+7, & & E\left(\frac{m}{2}\right)=4h+3, & & E\left(\frac{m}{4}\right)=2h+1. \end{aligned}\]
In the first and last cases we have the sign \(+\), but in the second and third we have \(-\):
\[\EqKey{en-eq-599-4}2^{\frac{m-1}{2}}\prod_{\nu=1}^{\frac{1}{2}(m-1)}\cos\frac{2\nu l\pi}{m}=(-1)^{\frac{m^{2}-1}{8}}.\tag{4}\]

If we replace the sines in the second equation \Go{en-eq-598-3}{(3)} by their expressions in \(\varepsilon^{l}\), then besides this \(m\)th root of unity we have the quadratic irrationality
\[i^{\frac{m-1}{2}}\sqrt{m}\]
in the equation. When \(\varepsilon^{l}\) is replaced by another primitive \(m\)th root of unity, this irrationality either stays unchanged or changes sign. Here the sign we are to determine will therefore depend on \(m\) as well as \(l\). We denote it by the symbol \(\left(\frac{l}{m}\right)\) and write
\[\EqKey{en-eq-600-5}2^{\frac{m-1}{2}}\prod_{\nu=1}^{\frac{1}{2}(m-1)}\sin\frac{2\nu l\pi}{m}=\left(\frac{l}{m}\right)\sqrt{m}\tag{5}\]
with the positive square root.

\NFolio{FR3}{228}Two things can be said at once. First, if \(l=1\), then all the sines in \Go{en-eq-600-5}{(5)} are positive, so we always have
\[\left(\frac{1}{m}\right)=+1.\tag{6}\]
Second, if \(m=p\) is an odd prime, \emph{then \(\left(\frac{l}{p}\right)\) is the Legendre symbol from the theory of quadratic residues.} The reason is that the behavior of the quadratic irrationality in question
\[i^{\frac{p-1}{2}}\sqrt{p}=(-1)^{\frac{1}{8}(p-1)(p-3)}\cdot i^{\left(\frac{p-1}{2}\right)^{2}}\sqrt{p}\]
is then known from the theory of \Sp{Gauss} sums, and equation \GoV{I}{en-xq-427-12}{(12)} in \GoV{I}{en-f-FR1-427}{I, 427} at once gives the stated meaning of \(\left(\frac{l}{p}\right)\), since \(\left(\frac{1}{p}\right)=+1\).

We return to an arbitrary positive odd \(m\) and read from \Go{en-eq-600-5}{(5)} the following arithmetic definition of \(\left(\frac{l}{m}\right)\): \emph{The symbol \(\left(\frac{l}{m}\right)\) has the value \(+1\) or \(-1\) according as, on reducing the numbers}
\[l,\quad 2l,\quad 3l,\quad \cdots,\quad \tfrac{1}{2}(m-1)l\]
\(\mkern-8mu\mon{m}\) \emph{to the residues of least absolute value, we get an even or an odd number of negative residues.} We also record the following rules for our symbol:
\[\EqKey{en-eq-602-7}\left(\frac{l'}{m}\right)=\left(\frac{l}{m}\right),\quad \text{if}\quad l'\equiv l \pmod{m}\tag{7}\]
\[\EqKey{en-eq-602-8}\left(\frac{-l}{m}\right)=(-1)^{\frac{m-1}{2}}\left(\frac{l}{m}\right),\quad \left(\frac{-1}{m}\right)=(-1)^{\frac{m-1}{2}}\tag{8}\]
\[\EqKey{en-eq-602-9}\left(\frac{2l}{m}\right)=(-1)^{\frac{m^{2}-1}{8}}\left(\frac{l}{m}\right),\quad \left(\frac{2}{m}\right)=(-1)^{\frac{m^{2}-1}{8}}.\tag{9}\]
Rules \Go{en-eq-602-7}{(7)} and \Go{en-eq-602-8}{(8)} follow directly from \Go{en-eq-600-5}{(5)}. To prove \Go{en-eq-602-9}{(9)}, note that since \(l\) is coprime to \(m\), \(2l\) is too. Substitute \(2l\) for \(l\) in \Go{en-eq-600-5}{(5)} and expand the individual factor
\[\sin\frac{2\nu(2l)\pi}{m}=2\sin\frac{2\nu l\pi}{m}\cos\frac{2\nu l\pi}{m}\]
then apply equation \Go{en-eq-599-4}{(4)}. The second equation \Go{en-eq-602-9}{(9)} follows from the first for \(l=1\).

\NFolio{FR3}{229}Now let \(l'\) also be positive, odd, and coprime to \(m\). Then by \Go{en-eq-598-2}{(2)}
\[\begin{aligned} \frac{\sin l'x}{\sin x} & =(-1)^{\frac{l'-1}{2}}\cdot 2^{l'-1}\prod_{\mu=1}^{l'-1}\sin\left(x+\frac{2\mu\pi}{l'}\right) \\ & =(-1)^{\frac{l'-1}{2}}\cdot 2^{l'-1}\prod_{\mu=1}^{\frac{1}{2}(l'-1)}\sin\left(x+\frac{2\mu\pi}{l'}\right)\sin\left(x-\frac{2\mu\pi}{l'}\right) \\ & =(-1)^{\frac{l'-1}{2}}\cdot 2^{l'-1}\prod_{\mu=1}^{\frac{1}{2}(l'-1)}\left(\sin^{2}x-\sin^{2}\frac{2\mu\pi}{l'}\right). \end{aligned}\]
Substitute the value \(\frac{2\nu l\pi}{m}\) for \(x\) and we find
\[\frac{\sin\frac{2\nu ll'\pi}{m}}{\sin\frac{2\nu l\pi}{m}}=(-1)^{\frac{l'-1}{2}}\cdot 2^{l'-1}\cdot\prod_{\mu=1}^{\frac{1}{2}(l'-1)}\left(\sin^{2}\frac{2\nu l\pi}{m}-\sin^{2}\frac{2\mu\pi}{l'}\right).\]
Let \(\nu\) run through all the numbers \(1\), \(2\), \(3\), \(\cdots\), \(\frac{1}{2}(m-1)\) as above and multiply the resulting equations. If we interchange the order of multiplication on the right and express the two products of the numerators and the denominators on the left separately by \Go{en-eq-600-5}{(5)}, we get
\[\EqKey{en-eq-603-10}\left\{\begin{aligned} & \frac{\left(\frac{ll'}{m}\right)}{\left(\frac{l}{m}\right)}=(-1)^{\frac{l'-1}{2}\cdot\frac{m-1}{2}} \\ & \cdot 2^{\frac{(l'-1)(m-1)}{2}}\prod_{\mu=1}^{\frac{1}{2}(l'-1)}\prod_{\nu=1}^{\frac{1}{2}(m-1)}\left(\sin^{2}\frac{2\nu l\pi}{m}-\sin^{2}\frac{2\mu\pi}{l'}\right). \end{aligned}\right.\tag{10}\]
In the inner product we can reduce \(\nu l\mon{m}\) to the residue of least absolute value. No two of the numbers \(\nu l\), \(\nu'l\) give equal or opposite residues. They cannot give opposite residues because no two \(\nu\), \(\nu'\) in question have a sum divisible by \(m\). Because the sine is \emph{squared}, we may change the sign of the residue of least absolute value, and so we can also replace
\[\nu l=l,\ 2l,\ 3l,\ \cdots,\ \tfrac{1}{2}(m-1)l\]
in the inner product by the numbers
\[\nu'=1,\ 2,\ 3,\ \cdots,\ \tfrac{1}{2}(m-1).\]
Thus the expression on the right of the last equation is independent of \(l\), and so the quotient on the left stays the same when we replace any \(l\) by \(1\). Hence
\[\frac{\left(\frac{ll'}{m}\right)}{\left(\frac{l}{m}\right)}=\frac{\left(\frac{l'}{m}\right)}{\left(\frac{1}{m}\right)}=\left(\frac{l'}{m}\right)\]
\NFolio{FR3}{230}and from this we get the rule
\[\EqKey{en-eq-603-11}\left(\frac{ll'}{m}\right)=\left(\frac{l}{m}\right)\cdot\left(\frac{l'}{m}\right).\tag{11}\]

Since this rule holds for positive odd \(l\), \(l'\) coprime to \(m\), it follows at once from \Go{en-eq-602-8}{(8)} and \Go{en-eq-602-9}{(9)} that it holds for arbitrary \(l\), \(l'\) coprime to \(m\). If, for example, the number \(l\) is negative, we infer from \Go{en-eq-603-11}{(11)} and \Go{en-eq-602-8}{(8)} that
\[\left(\frac{-l\cdot l'}{m}\right)=\left(\frac{-l}{m}\right)\cdot\left(\frac{l'}{m}\right)=(-1)^{\frac{m-1}{2}}\left(\frac{l\cdot l'}{m}\right)=(-1)^{\frac{m-1}{2}}\left(\frac{l}{m}\right)\cdot\left(\frac{l'}{m}\right)\]
so \Go{en-eq-603-11}{(11)} also holds for negative \(l\) and positive \(l'\). On the other hand, if \(l\), \(l'\) are odd and \(\varkappa\), \(\varkappa'\) are two nonnegative rational integers, then repeated application of \Go{en-eq-602-9}{(9)} gives
\[\begin{aligned} \left(\frac{2^{\varkappa}l\cdot 2^{\varkappa'}l'}{m}\right) & =(-1)^{(\varkappa+\varkappa')\frac{m^{2}-1}{8}}\left(\frac{ll'}{m}\right)=(-1)^{(\varkappa+\varkappa')\frac{m^{2}-1}{8}}\left(\frac{l}{m}\right)\left(\frac{l'}{m}\right) \\ & =(-1)^{\varkappa\frac{m^{2}-1}{8}}\left(\frac{l}{m}\right)\cdot(-1)^{\varkappa'\frac{m^{2}-1}{8}}\left(\frac{l'}{m}\right)=\left(\frac{2^{\varkappa}l}{m}\right)\left(\frac{2^{\varkappa'}l'}{m}\right), \end{aligned}\]
which establishes \Go{en-eq-603-11}{(11)} in general.

From \Go{en-eq-603-10}{(10)}, on putting \(l=1\) and dropping the prime on \(l'\), we get
\[\left(\frac{l}{m}\right)=(-1)^{\frac{l-1}{2}\frac{m-1}{2}}\cdot 2^{\frac{(l-1)(m-1)}{2}}\prod_{\mu=1}^{\frac{1}{2}(l-1)}\prod_{\nu=1}^{\frac{1}{2}(m-1)}\left(\sin^{2}\frac{2\nu\pi}{m}-\sin^{2}\frac{2\mu\pi}{l}\right)\]
where \(l\) and \(m\) are positive, odd, and coprime to one another. Interchanging \(l\) and \(m\) and at the same time exchanging the labels \(\mu\) and \(\nu\) gives
\[\left(\frac{m}{l}\right)=(-1)^{\frac{m-1}{2}\cdot\frac{l-1}{2}}\cdot 2^{\frac{(m-1)(l-1)}{2}}\prod_{\nu=1}^{\frac{1}{2}(m-1)}\prod_{\mu=1}^{\frac{1}{2}(l-1)}\left(\sin^{2}\frac{2\mu\pi}{l}-\sin^{2}\frac{2\nu\pi}{m}\right).\]
The right-hand sides of these last two equations agree exactly except that the order of multiplication is interchanged (which makes no difference), and the \(\frac{1}{2}(l-1)\cdot\frac{1}{2}(m-1)\) factors in one double product turn into the factors of the other after their signs are changed. Thus we have the law
\[\left(\frac{m}{l}\right)=(-1)^{\frac{l-1}{2}\cdot\frac{m-1}{2}}\left(\frac{l}{m}\right)\]
which we can also write as
\[\EqKey{en-eq-605-12}\left(\frac{l}{m}\right)\left(\frac{m}{l}\right)=(-1)^{\frac{l-1}{2}\cdot\frac{m-1}{2}}.\tag{12}\]
\emph{In this equation, which holds for positive odd \(l\), \(m\) coprime to one another, we have reached the law of quadratic reciprocity in its most general form.}

\NFolio{FR3}{231}To see this we must derive one more law for our symbol. Let \(l\), \(m\), and \(m'\) be positive and odd, with \(l\) coprime to \(m\cdot m'\). Then \Go{en-eq-605-12}{(12)} and \Go{en-eq-603-11}{(11)} give
\[\begin{aligned} & \left(\frac{l}{m}\right)\cdot\left(\frac{l}{m'}\right)=(-1)^{\frac{l-1}{2}\cdot\frac{m+m'-2}{2}}\left(\frac{m}{l}\right)\cdot\left(\frac{m'}{l}\right) \\ & =(-1)^{\frac{l-1}{2}\cdot\frac{m+m'-2}{2}}\left(\frac{mm'}{l}\right)=(-1)^{\frac{l-1}{2}\cdot\frac{mm'+m+m'-3}{2}}\left(\frac{l}{mm'}\right) \\ & =(-1)^{\frac{l-1}{2}\cdot\frac{(m+1)(m'+1)-4}{2}}\left(\frac{l}{mm'}\right). \end{aligned}\]
Since the second factor in the last exponent of \((-1)\) is always even, for three positive odd numbers \(l\), \(m\), \(m'\) with \(l\) coprime to \(m\cdot m'\) we get the law
\[\EqKey{en-eq-606-13}\left(\frac{l}{m}\right)\cdot\left(\frac{l}{m'}\right)=\left(\frac{l}{mm'}\right).\tag{13}\]
Taking account of the congruences valid for two odd \(m\), \(m'\),
\[\left.\begin{aligned} \frac{m-1}{2}+\frac{m'-1}{2} & \equiv\frac{mm'-1}{2} \\ \frac{m^{2}-1}{8}+\frac{m'^{2}-1}{8} & \equiv\frac{(mm')^{2}-1}{8} \end{aligned}\right\} \pmod{2}\]
we see from \Go{en-eq-602-8}{(8)} and \Go{en-eq-602-9}{(9)} that rule \Go{en-eq-606-13}{(13)} holds for negative and even \(l\) as well, and hence for all \(l\) coprime to \(m\cdot m'\).

If the decomposition of \(m\) into equal or distinct prime factors is given by \(m=p_1\cdot p_2\cdot p_3\cdots\), then for every rational integer \(l\) coprime to \(m\) we find from \Go{en-eq-606-13}{(13)} that
\[\EqKey{en-eq-607-14}\left(\frac{l}{m}\right)=\left(\frac{l}{p_1}\right)\left(\frac{l}{p_2}\right)\left(\frac{l}{p_3}\right)\cdots.\tag{14}\]
Since the factors on the right are \Sp{Legendre} symbols, the symbol \(\left(\frac{l}{m}\right)\) gives us in general the extension of the \Sp{Legendre} symbol introduced by \Sp{Jacobi}\Fn{Cf. \Sp{Dirichlet-Dedekind}, ``Vorlesungen über Zahlentheorie'', § 46, p. 104 of the fourth edition.}. From now on, for any positive odd number \(m\) and any \(l\) coprime to \(m\), we call the symbol \(\left(\frac{l}{m}\right)\) the ``\Sp{Legendre} symbol,'' and indeed \Go{en-eq-605-12}{(12)} is, as we said, the law of reciprocity in its extended form.

\selectlanguage{english}\frenchspacing
\UnitStart{2.2}{PART TWO, CHAPTER 2}{2.2. Quadratic Number Fields}
\Source{Braunschweig: Vieweg, 1928, pp.~232--260}
\PaperTitle{\NFolio{FR3}{232}Chapter Two.\NL Quadratic Number Fields.}
\Head{\SecKey{2.2-s1}\HeadMark{2.2-h608}{§ 1. Fundamental Numbers, Bases, Units, and Prime Ideals of a Quadratic Field}§ 1. Fundamental Numbers, Bases, Units, and Prime Ideals of a Quadratic Field.}
A field of the second degree, or quadratic field \(\mathfrak{K}\), is specified by an equation with integer coefficients
\[\EqKey{en-eq-609-1}a_0x^{2}+a_1x+a_2=0\tag{1}\]
that is irreducible over the rational field \(\mathfrak{R}\). From the discriminant \((a_1^{2}-4a_0a_2)\) of this equation, take out the largest square of a rational integer that divides it. The positive or negative factor \(d\) that remains is [because of the irreducibility of \Go{en-eq-609-1}{(1)}] \(>1\) in absolute value and not divisible by the square of any prime. Thus with modulus \(4\), \(d\) is congruent to one of the numbers \(1\), \(2\), or \(3\). The numbers of \(\mathfrak{K}\) are given in the form
\[\EqKey{en-eq-609-2}\alpha=c_0+c_1\sqrt{d}\tag{2}\]
where \(c_0\) and \(c_1\) range over all rational numbers. Since alongside \Go{en-eq-609-2}{(2)} the conjugate number
\[\overline{\alpha}=c_0-c_1\sqrt{d}\tag{3}\]
always belongs to the field \(\mathfrak{K}\) as well, \emph{every quadratic field is a Galois number field.}

If \(\alpha\) is to be an integer, \(\overline{\alpha}\) is also an integer, and consequently
\[\EqKey{en-eq-610-4}\alpha+\overline{\alpha}=2c_0,\quad (\alpha-\overline{\alpha})^{2}=(2c_1)^{2}d\tag{4}\]
are rational integers. Both \(2c_0=e_0\) and \(2c_1=e_1\) must be rational integers, since a prime divisor in any denominator of \(2c_1\) could not be canceled by the squarefree factor \(d\) on the right of \Go{en-eq-610-4}{(4)}. We then have
\[e_0^{2}-de_1^{2}=4\alpha\overline{\alpha}\equiv 0 \pmod{4}.\]
From this we see easily that in the two cases \(d\equiv 2\) and \(d\equiv 3 \pmod{4}\) the two integers \(e_0\) and \(e_1\) are both even, so \(c_0\) and \(c_1\) themselves must already be integers, while for \(d\equiv 1 \pmod{4}\) the congruence \(e_0\equiv e_1 \pmod{2}\) on the integers \(e\) is the only condition for \(\alpha\) to be integral. In the latter case we can write the integer \(\alpha\) in the form
\[\alpha=\frac{e_0-e_1}{2}+e_1\frac{1+\sqrt{d}}{2}=e_0'+e_1\frac{1+\sqrt{d}}{2}\]
where \(e_0'\) is also a rational integer. We arrive at the theorem: \emph{For \(d\equiv 1 \pmod{4}\) a basis of the quadratic field \(\mathfrak{K}\) is given by the numbers \(1\), \(\frac{1+\sqrt{d}}{2}\), while in the two cases \(d\equiv 2\) and} \NFolio{FR3}{233}\emph{\(d\equiv 3 \pmod{4}\) it is given by \(1\), \(\sqrt{d}\). The fundamental number, or discriminant \(\mathbf{D}\), of \(\mathfrak{K}\) is therefore given by}
\[\left\{\begin{aligned} & \mathbf{D}=d & & \text{\emph{for}}\quad d\equiv 1 & & \pmod{4}, \\ & \mathbf{D}=4d & & \text{\emph{for}}\quad d\equiv 2\text{ \emph{or} }3 & & \pmod{4}. \end{aligned}\right.\tag{5}\]

Moreover in every case
\[\EqKey{en-eq-611-6}\beta=\frac{\mathbf{D}+\sqrt{\mathbf{D}}}{2}\tag{6}\]
is an integer of \(\mathfrak{K}\), for we have
\[\EqKey{en-eq-611-7}\beta=\frac{d-1}{2}+\frac{1+\sqrt{d}}{2}\quad\text{or}\quad\beta=2d+\sqrt{d}\tag{7}\]
according as \(d\equiv 1 \pmod{4}\) holds or one of the congruences \(d\equiv 2\) or \(3 \pmod{4}\) holds. From \Go{en-eq-611-7}{(7)} it follows that \emph{in every case the two numbers \(1\), \(\beta\) give a basis of the quadratic field \(\mathfrak{K}\) of fundamental number \(\mathbf{D}\).}

In this construction every squarefree \(d\) gives a definite quadratic field \(\mathfrak{K}\). Thus we have the following theorem: \emph{The discriminants of the fields are all rational integers \(\mathbf{D}\) distinct from \(0\) and \(1\) that are \(\equiv 1 \pmod{4}\), \(\equiv 8\), or \(12 \pmod{16}\), provided that in the first case \(\mathbf{D}\) itself, and in the second and third cases \(\frac{1}{4}\mathbf{D}\), is not divisible by the square of any rational prime.} This exhausts the quadratic fields.

On \Go{en-f-FR3-138}{p. 138} we proved the following theorem on the units in an imaginary quadratic field: \emph{In the imaginary field \((\mathfrak{R}, i)\) there are altogether four units \(\pm 1\), \(\pm i\), and in the field \((\mathfrak{R}, i\sqrt{3})\) altogether six units:}
\[\pm 1,\quad \frac{-1\pm i\sqrt{3}}{2},\quad \frac{1\pm i\sqrt{3}}{2}.\]
\emph{Each of the other imaginary quadratic fields has only the two units \(\pm 1\).} From \Sp{Dirichlet}'s theorem on \Go{en-f-FR3-141}{p. 141} it also follows \emph{that in a real quadratic field \(\mathfrak{K}\) there is always one and only one fundamental unit \(\eta\) such that all units \(\zeta\) of \(\mathfrak{K}\) have the form}
\[\zeta=\pm\eta^{e},\quad e=0,\ \pm 1,\ \pm 2,\ \pm 3,\ \cdots\tag{8}\]
\emph{in terms of that unit.} In the lowest cases these units \(\eta\), taken positive and \(>1\), are
\[\begin{gathered} 1+\sqrt{2},\quad 2+\sqrt{3},\quad \frac{1+\sqrt{5}}{2},\quad 5+2\sqrt{6},\quad 8+3\sqrt{7},\quad 3+\sqrt{10}, \\ 10+3\sqrt{11},\quad \frac{3+\sqrt{13}}{2},\quad 15+4\sqrt{14},\quad 4+\sqrt{15},\quad 4+\sqrt{17}, \\ 170+39\sqrt{19},\quad \frac{5+\sqrt{21}}{2},\quad 197+42\sqrt{22},\quad 24+5\sqrt{23},\quad 5+\sqrt{26}, \\ \frac{5+\sqrt{29}}{2},\quad 11+2\sqrt{30},\ \cdots \end{gathered}.\]
\NFolio{FR3}{234}We will return later to a method for finding the fundamental units.

The theorems on the decomposition of a rational prime \(p\), or its principal ideal \([p]\), in the quadratic field \(\mathfrak{K}\) of fundamental number \(\mathbf{D}\) can also be deduced easily and directly, without making extensive use of the general theorems developed above (cf. \Go{en-f-FR3-77}{pp. 77} and 171). In \(\mathfrak{K}\) the principal ideal \([p]\) is either itself a prime ideal of the second degree or splits into the product of two prime ideals of the first degree, which may coincide. Suppose first that \([p]\) splits into two prime ideals of the first degree:
\[\EqKey{en-eq-614-9}[p]=\mathfrak{p}_1\cdot\mathfrak{p}_2.\tag{9}\]
Since \(N(\mathfrak{p}_1)=p\), there are altogether \(p\) incongruent classes of integers in \(\mathfrak{K}\mon{\mathfrak{p}_1}\), represented by \(0\), \(1\), \(2\), \(\cdots\), \(p-1\). Let the number \(\beta\) in \Go{en-eq-611-6}{(6)} be congruent \(\mkern-8mu\mon{\mathfrak{p}_1}\) to the number \(b\) in the sequence \(0\), \(1\), \(2\), \(\cdots\), \(p-1\). If we then put \(\mathbf{D}-2b=a\), we have
\[\frac{a+\sqrt{\mathbf{D}}}{2}\equiv 0 \pmod{\mathfrak{p}_1}.\]
This gives for the ideal \(\mathfrak{p}_2\) conjugate to \(\mathfrak{p}_1\)
\[\frac{a-\sqrt{\mathbf{D}}}{2}\equiv 0 \pmod{\mathfrak{p}_2}\]
and multiplying these congruences, we find by \Go{en-eq-614-9}{(9)} that
\[\EqKey{en-eq-614-10}\mathbf{D}\equiv a^{2} \pmod{4p}.\tag{10}\]
Thus if the decomposition \Go{en-eq-614-9}{(9)} holds, the fundamental number \(\mathbf{D}\mon{4p}\) is congruent to a square \(a^{2}\), \emph{that is, \(\mathbf{D}\) is a quadratic residue modulo \(4p\).}

If, on the other hand, there is a rational integer \(a\) satisfying congruence \Go{en-eq-614-10}{(10)}, then certainly \(a\equiv\mathbf{D} \pmod{2}\), and in
\[\EqKey{en-eq-615-11}\gamma_1,\ \gamma_2=\frac{a\mp\mathbf{D}}{2}\pm\beta=\frac{a\pm\sqrt{\mathbf{D}}}{2}\tag{11}\]
we have two conjugate integers of \(\mathfrak{K}\) whose product is divisible by \(p\) by \Go{en-eq-614-10}{(10)}. Individually these numbers are not yet divisible by \(p\). Since \(1\), \(\beta\) form a basis of \(\mathfrak{K}\), an integer \((e_0+e_1\beta)\) of \(\mathfrak{K}\) can only be divisible by \(p\) if \(e_0\) and \(e_1\) are both divisible by \(p\), which is not the case in \Go{en-eq-615-11}{(11)}. It follows that \([p]\) cannot be a prime ideal, \emph{so that the congruence \Go{en-eq-614-10}{(10)} in turn implies the decomposition \Go{en-eq-614-9}{(9)}.}

If in particular the two ideals \(\mathfrak{p}_1\) and \(\mathfrak{p}_2\) are equal, so that we have the equation
\[[p]=\mathfrak{p}^{2}\tag{12}\]
\NFolio{FR3}{235}then the two numbers \(\gamma_1\) and \(\gamma_2\), and thus also their difference \(\gamma_1-\gamma_2=\sqrt{\mathbf{D}}\), are divisible by \(\mathfrak{p}\). \emph{Hence \(\mathbf{D}\) is divisible by \(\mathfrak{p}^{2}\) and thus by \(p\).} If on the other hand the congruence
\[\EqKey{en-eq-616-13}\mathbf{D}\equiv 0 \pmod{p}\tag{13}\]
holds, then congruence \Go{en-eq-614-10}{(10)} can be satisfied by a rational integer \(a\). In fact we have the following solutions \(a\):
\[\begin{aligned} & \text{for }p\neq 2, & & \mathbf{D}\equiv 1 & & \pmod{4} & & a=p, \\ & \text{for }p\neq 2, & & \mathbf{D}\equiv 0 & & \pmod{4} & & a=0, \\ & \text{for }p=2, & & \mathbf{D}\equiv 0 & & \pmod{8} & & a=0, \\ & \text{for }p=2, & & \mathbf{D}\equiv 4 & & \pmod{8} & & a=2, \end{aligned}\]
where in each case \(a\) is divisible by \(p\). Thus a decomposition \Go{en-eq-614-9}{(9)} holds. Since the product of the two conjugate integers \(\gamma_1\), \(\gamma_2\) is divisible by \(p\), \(\gamma_1\) is divisible by at least one of the prime ideals \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), say by \(\mathfrak{p}_1\). We then have
\[\gamma_1\equiv 0 \pmod{\mathfrak{p}_1},\quad \gamma_2\equiv 0 \pmod{\mathfrak{p}_2}.\]
Now since \(a\) is divisible by \(p\) and hence by \(\mathfrak{p}_2\), \(a-\gamma_2=\gamma_1\) is divisible by \(\mathfrak{p}_2\) as well. It follows that we must have \(\mathfrak{p}_1=\mathfrak{p}_2\). For otherwise \(\gamma_1\), being divisible by both \(\mathfrak{p}_1\) and \(\mathfrak{p}_2\), would also be \(\equiv 0 \pmod{p}\). But in view of the fact that \(1\), \(\beta\) form a basis of the field, this contradicts the representation \Go{en-eq-615-11}{(11)} of \(\gamma_1\). \emph{Thus in the case of congruence \Go{en-eq-616-13}{(13)}, \([p]\) is the square of a prime ideal \(\mathfrak{p}\) in the field \(\mathfrak{K}\).}

We can easily summarize the results using the following extension of the \Sp{Legendre} symbol. If \(\mathbf{D}\) is any fundamental number of a field, we take the symbol \((\mathbf{D}, p)\) to mean the number \(0\) when \(\mathbf{D}\) is divisible by the prime \(p\). When \(\mathbf{D}\) is not divisible by \(p\), then for an odd prime \(p\) the symbol \((\mathbf{D}, p)\) is to be identical with the \Sp{Legendre} symbol \(\left(\frac{\mathbf{D}}{p}\right)\), and we take \((\mathbf{D}, 2)=+1\) or \(=-1\) according as \(\mathbf{D}\) is a quadratic residue or a nonresidue modulo \(8\). We can then sum up with the following theorem: \emph{In the quadratic field \(\mathfrak{K}\), the rational prime \(p\), or the principal ideal \([p]\), is the square of a prime ideal \(\mathfrak{p}\) of the first degree if \((\mathbf{D}, p)=0\). Otherwise \([p]\) either splits into the product of two distinct prime ideals \(\mathfrak{p}_1\), \(\mathfrak{p}_2\) of the first degree or is itself a prime ideal of the second degree, according as \((\mathbf{D}, p)=+1\) or \(=-1\).} We need only note that for an odd prime \(p\) with \((\mathbf{D}, p)=+1\) we can always solve the congruence
\[x^{2}\equiv\mathbf{D} \pmod{p}\]
by a number congruent \(\mkern-8mu\mon{2}\) to \(\mathbf{D}\). Since \(\mathbf{D}\equiv 0\) or \(\equiv 1 \pmod{4}\), this then gives a solution \(a\) of congruence \Go{en-eq-614-10}{(10)}.

\NFolio{FR3}{236}\Head{\SecKey{2.2-s2}\HeadMark{2.2-h618}{§ 2. The Extended Symbol (D, m)}§ 2. The Extended Symbol \((D, m)\).}
We need to make some further preparations to calculate the number of ideal classes in a quadratic field \(\mathfrak{K}\). From now on the number \(\mathbf{D}\) in the sense used so far will only be called the ``fundamental number of the field.'' We will use the name ``discriminant'' more broadly, calling every rational integer \(D\) different from \(0\) that satisfies one of the congruences
\[\EqKey{en-eq-619-1}D\equiv 0\quad\text{or}\quad D\equiv 1 \pmod{4}\tag{1}\]
a ``discriminant''\Fn{The discriminant of an equation \Go{en-eq-609-1}{(1)} on \Go{en-f-FR3-232}{p. 232} with integer coefficients always satisfies one of the congruences \Go{en-eq-619-1}{(1)}. \Sp{Kronecker} calls these integers \(D\) ``numbers of discriminant form.'' There is no fear of confusion with the usual concept of a ``discriminant.''}. If \(D\) is a perfect square, which always satisfies one of the congruences \Go{en-eq-619-1}{(1)}, we speak of an improper discriminant, as distinct from the proper discriminants \(D\), which are not squares.

A product of any discriminants is evidently always another discriminant. From \(D\) take out the largest square \(B^{2}\) of an odd number \(B\), and also the highest power \(4^{\nu}\) of \(4\) that divides \(D\), and suppose we get
\[D=B^{2}\cdot 4^{\nu}\cdot C.\]
We must then distinguish whether \(C\mon{4}\) is congruent to \(1\), \(2\), or \(3\). In these three cases we put
\[\begin{aligned} & C\equiv 1 & & \pmod{4}, & 2^{\nu}B & =A, & C & =\mathbf{D}, \\ & C\equiv 2 & & \pmod{4}, & 2^{\nu-1}B & =A, & 4C & =\mathbf{D}, \\ & C\equiv 3 & & \pmod{4}, & 2^{\nu-1}B & =A, & 4C & =\mathbf{D} \end{aligned}\]
and for every discriminant \(D\) we have a uniquely determined decomposition
\[\EqKey{en-eq-620-2}D=A^{2}\cdot\mathbf{D}\tag{2}\]
into a square factor \(A^{2}\) and a discriminant \(\mathbf{D}\) which is not divisible by the square of any odd prime and satisfies one of the congruences
\[\mathbf{D}\equiv 1 \pmod{4},\quad \mathbf{D}\equiv 8,\quad \mathbf{D}\equiv 12 \pmod{16}.\tag{3}\]
A discriminant \(D\) with these latter properties is called a ``fundamental discriminant.'' We may also say that \emph{a discriminant is called a ``fundamental discriminant'' whenever no square can be removed from it in such a way as to leave another discriminant.} Every discriminant \(D\) can be written in one and only one way as the product of a square \(A^{2}\) and a fundamental discriminant \(\mathbf{D}\). We call \(\mathbf{D}\) the ``stem'' of \(D\). The proper fundamental discriminants (that is, those different from \(1\)) give precisely all the fundamental numbers of fields\Fn{We were therefore entitled to use the same notation for the fundamental discriminants as for the fundamental numbers of fields.}.

\NFolio{FR3}{237}A proper discriminant that cannot be decomposed into at least two factors which themselves are proper discriminants is called a ``prime discriminant.'' It is easy to see that the only prime discriminants are
\[\EqKey{en-eq-621-4}(-1)^{\frac{p-1}{2}}p,\quad -4,\quad +8,\quad -8\tag{4}\]
where \(p\) is any positive odd prime. The following theorem is also easy to prove: \emph{Every fundamental discriminant can be decomposed in one and only one way into a product of prime discriminants, any two of which are coprime.}

We now extend the symbol \((\mathbf{D}, p)\) introduced at the end of \Go{en-2.2-s1}{§ 1}, replacing \(\mathbf{D}\) by an arbitrary discriminant \(D\) and \(p\) by an arbitrary integer \(m\). The conventions for \((\mathbf{D}, p)\) remain in force when we lay down the following rules for \((D, m)\):
\[\EqKey{en-eq-622-5}(D, 0)=0,\quad (D, 1)=1,\quad (D, -1)=\operatorname{sg}(D),\quad (D, p)=0\tag{5}\]
where the last equality holds if \(p\) is a prime divisor of \(D\), and \(\operatorname{sg}(D)\) is the sign (signum) of \(D\). For the positive primes \(m\) that do not divide \(D\) we stipulate
\[\EqKey{en-eq-622-6}(D, p)=\left(\frac{D}{p}\right),\quad (D, 2)=(-1)^{\frac{D^{2}-1}{8}}\tag{6}\]
where the right side of the first equation is the \Sp{Legendre} symbol, and in the second equation \(D\) is odd since it is not divisible by \(2\). Let an arbitrary number \(m\) different from \(0\) have the representation
\[m=\pm p_1\cdot p_2\cdot p_3\cdots\]
where \(p_1\), \(p_2\), \(p_3\), \(\cdots\) are the positive primes, repeated or distinct, that divide \(m\). Then we require
\[\EqKey{en-eq-622-7}(D, m)=(D, \pm 1)\cdot(D, p_1)\cdot(D, p_2)\cdot(D, p_3)\cdots.\tag{7}\]
The symbol \((D, m)\) is now uniquely determined for every discriminant \(D\) and every integer \(m\). It always has one of the three values \(0\), \(+1\), \(-1\), and has the value \(0\) if and only if \(D\) and \(m\) are not coprime.

The properties of the symbol \((D, m)\) we are now to derive follow in part readily from the preceding definitions and in part as simple consequences of the law of reciprocity (cf. \Go{en-f-FR3-230}{p. 230}). For any two numbers \(m\), \(m'\), we get from \Go{en-eq-622-7}{(7)}
\[\EqKey{en-eq-623-8}(D, m)\cdot(D, m')=(D, mm')\tag{8}\]
and likewise from \Go{en-eq-622-5}{(5)} ff., if \(a\) is any rational integer coprime to \(m\),
\[(a^{2}D, m)=(D, m).\tag{9}\]
\NFolio{FR3}{238}For a positive odd prime \(p\), corresponding to the ``supplementary theorems'' \Go{en-eq-602-8}{(8)} and \Go{en-eq-602-9}{(9)} on \Go{en-f-FR3-228}{p. 228} for the law of reciprocity, we have
\[\EqKey{en-eq-623-10}\left\{\begin{aligned} \left((-1)^{\frac{p-1}{2}}p, -1\right) & =(-1)^{\frac{p-1}{2}}=\left(\frac{-1}{p}\right), \\ \left((-1)^{\frac{p-1}{2}}p, 2\right) & =(-1)^{\frac{p^{2}-1}{8}}=\left(\frac{2}{p}\right). \end{aligned}\right.\tag{10}\]
If \(p\) and \(q\) are two distinct positive odd primes, then using the first supplementary theorem we get from \Go{en-eq-622-6}{(6)}
\[\left((-1)^{\frac{p-1}{2}}p, q\right)=\left(\frac{(-1)^{\frac{p-1}{2}}p}{q}\right)=(-1)^{\frac{p-1}{2}\frac{q-1}{2}}\left(\frac{p}{q}\right).\]
From the law of reciprocity we further get
\[\EqKey{en-eq-623-11}\left((-1)^{\frac{p-1}{2}}p, q\right)=\left(\frac{q}{p}\right)\tag{11}\]
a formula that includes equations \Go{en-eq-623-10}{(10)} for \(q=-1\) and \(q=2\). Using \Go{en-eq-622-7}{(7)}, we infer from \Go{en-eq-623-10}{(10)} and \Go{en-eq-623-11}{(11)} and a familiar property of the \Sp{Legendre} symbol the theorem: \emph{For every positive odd prime \(p\) and every rational integer \(m\) not divisible by \(p\), the following rule holds:}
\[\EqKey{en-eq-623-12}\left((-1)^{\frac{p-1}{2}}p, m\right)=\left(\frac{m}{p}\right).\tag{12}\]
For the other three prime discriminants \Go{en-eq-621-4}{(4)} and an arbitrary odd \(m\), we have the equations
\[\EqKey{en-eq-623-13}\left\{\begin{gathered} (-4, m)=(-1)^{\frac{m-1}{2}},\quad (8, m)=(-1)^{\frac{m^{2}-1}{8}}, \\ (-8, m)=(-1)^{\frac{m-1}{2}+\frac{m^{2}-1}{8}}, \end{gathered}\right.\tag{13}\]
which follow from simple considerations of number theory. For any two discriminants \(D\), \(D'\) and any \(m\) we can now prove the law
\[\EqKey{en-eq-623-14}(D\cdot D', m)=(D, m)\cdot(D', m).\tag{14}\]
It certainly holds if at least one of the discriminants \(D\), \(D'\) is not coprime to \(m\), for then both sides of equation \Go{en-eq-623-14}{(14)} are \(0\). So assume further that \(m\) and \(D\cdot D'\) are coprime. Then \Go{en-eq-623-14}{(14)} follows for \(m=1\) and \(m=-1\) at once from the second and third equations \Go{en-eq-622-5}{(5)}, and for \(m=2\) from the second equation \Go{en-eq-622-6}{(6)}, since for two odd numbers \(D\), \(D'\) we have the congruence
\[\frac{(D\cdot D')^{2}-1}{8}\equiv\frac{D^{2}-1}{8}+\frac{D'^{2}-1}{8} \pmod{2}.\]
If \(m\) is a positive prime, \Go{en-eq-623-14}{(14)} follows from the first equation \Go{en-eq-622-6}{(6)} and a familiar property of the \Sp{Legendre} symbol. \NFolio{FR3}{239}From this we deduce that equation \Go{en-eq-623-14}{(14)} holds in general, using the definition \Go{en-eq-622-7}{(7)} of \((D, m)\) for composite \(m\).

As an \emph{expression of the law of reciprocity for our symbol} that covers all the special cases, we have
\[\EqKey{en-eq-624-15}(D, D')=(-1)^{\frac{\operatorname{sg}(D)-1}{2}\cdot\frac{\operatorname{sg}(D')-1}{2}}(D', D)\tag{15}\]
\emph{where the sign on the right is negative only when both discriminants \(D\), \(D'\) are negative.} We prove this fundamental equation by mathematical induction. Suppose equation \Go{en-eq-624-15}{(15)} holds for the two pairs \(D_1\), \(D'\) and \(D_2\), \(D'\). Then it also holds for the pair \(D_1D_2\), \(D'\). We prove this by multiplying together the two equations assumed to hold, applying relation \Go{en-eq-623-14}{(14)} on the right and left, and using the evident congruence
\[\EqKey{en-eq-624-16}\frac{\operatorname{sg}(D_1)+\operatorname{sg}(D_2)-2}{2}\equiv\frac{\operatorname{sg}(D_1D_2)-1}{2} \pmod{2}.\tag{16}\]
It follows in exactly the same way that \Go{en-eq-624-15}{(15)} holds for the pair \(D\), \(D_1'\cdot D_2'\) if it holds for both pairs \(D\), \(D_1'\) and \(D\), \(D_2'\). Thus theorem \Go{en-eq-624-15}{(15)} holds in general if it holds for every pair of prime discriminants \(D\), \(D'\).

To check this, we first put
\[D=(-1)^{\frac{p-1}{2}}p,\quad D'=(-1)^{\frac{q-1}{2}}q\]
where \(p\) and \(q\) are two positive odd primes. It follows that
\[(D, D')=\left(D, (-1)^{\frac{q-1}{2}}q\right)=\left(D, (-1)^{\frac{q-1}{2}}\right)(D, q)=(-1)^{\frac{p-1}{2}\frac{q-1}{2}}\left(\frac{D}{q}\right).\]
Now since
\[\left(\frac{D}{q}\right)=\left(\frac{(-1)^{\frac{p-1}{2}}p}{q}\right)=(-1)^{\frac{p-1}{2}\frac{q-1}{2}}\left(\frac{p}{q}\right)\]
the law of reciprocity gives the first of the two equations
\[(D, D')=\left(\frac{p}{q}\right)=(-1)^{\frac{p-1}{2}\frac{q-1}{2}}\left(\frac{q}{p}\right),\quad (D', D)=\left(\frac{q}{p}\right)\]
while the second follows from the first on interchanging \(D\) and \(D'\). We get
\[(D, D')=(-1)^{\frac{p-1}{2}\frac{q-1}{2}}(D', D)\]
and hence equation \Go{en-eq-624-15}{(15)}, since \(p\equiv\operatorname{sg}(D)\), \(q\equiv\operatorname{sg}(D') \pmod{4}\).

Since equation \Go{en-eq-624-15}{(15)} also holds for the pair \(D'\), \(D\) as soon as it holds in the original order, we need only check the three remaining cases \(D'=-4\), \NFolio{FR3}{240}\(+8\), and \(-8\), with \(D\) retaining its meaning in each case. For \(D'=-4\) we have
\[\begin{aligned} & (D, D')=(D, -4)=(D, -1)=\operatorname{sg}(D)=(-1)^{\frac{\operatorname{sg}(D)-1}{2}}, \\ & (D', D)=\left(-4, (-1)^{\frac{p-1}{2}}\right)(-4, p)=(-1)^{\frac{p-1}{2}}\left(\frac{-1}{p}\right)=+1, \end{aligned}\]
which gives \Go{en-eq-624-15}{(15)}. In the case \(D'=8\) we have
\[\begin{aligned} & (D, 8)=(D, 2)=(-1)^{\frac{p^{2}-1}{8}}, \\ & (8, D)=(8, p)=\left(\frac{2}{p}\right)=(-1)^{\frac{p^{2}-1}{8}} \end{aligned}\]
and this again gives \Go{en-eq-624-15}{(15)}. Finally, in the case \(D'=-8\) we have the equations
\[\begin{aligned} & (D, -8)=\left((-1)^{\frac{p-1}{2}}p, -1\right)\left((-1)^{\frac{p-1}{2}}p, 2\right)=(-1)^{\frac{p-1}{2}+\frac{p^{2}-1}{8}}, \\ & (-8, D)=\left(-8, (-1)^{\frac{p-1}{2}}\right)(-8, p)=(-1)^{\frac{p-1}{2}}\left(\frac{-2}{p}\right)=(-1)^{\frac{p^{2}-1}{8}}, \end{aligned}\]
which again lead easily back to \Go{en-eq-624-15}{(15)}. The equation is thus seen to hold in all cases. Along the way we used the equation
\[(D, m^{2}m')=(D, m')\tag{17}\]
valid for every \(m\) coprime to \(D\), which follows from \Go{en-eq-622-7}{(7)}.

A particularly important property of our symbol is given by the equation
\[\EqKey{en-eq-627-18}(D, m)=(D, m'),\quad\text{if}\quad m\equiv m' \pmod{D}.\tag{18}\]
This is clear if \(m\), and hence \(m'\), is not coprime to \(D\). Otherwise by \Go{en-eq-623-14}{(14)} theorem \Go{en-eq-627-18}{(18)} holds in general if it holds for all prime discriminants \(D\). For those it follows from \Go{en-eq-623-12}{(12)} or \Go{en-eq-623-13}{(13)}, as appropriate.

In particular, \Go{en-eq-627-18}{(18)} gives for discriminants
\[(D, D_1)=(D, D_2),\quad\text{if}\quad D_1\equiv D_2 \pmod{D}.\]
By the law of reciprocity \Go{en-eq-624-15}{(15)} and congruence \Go{en-eq-624-16}{(16)} it follows that
\[\EqKey{en-eq-628-19}(D_1, D)=(-1)^{\frac{\operatorname{sg}(D)-1}{2}\cdot\frac{\operatorname{sg}(D_1D_2)-1}{2}}(D_2, D),\text{ if }D_1\equiv D_2 \pmod{D}.\tag{19}\]
Here take \(D_1\) and \(D_2\) odd, and put \(D=4m\) with \(m\) an arbitrary integer. Since \((D, 4m)=(D, m)\), we get
\[\EqKey{en-eq-628-20}(D_1, m)=(-1)^{\frac{\operatorname{sg}(m)-1}{2}\cdot\frac{\operatorname{sg}(D_1D_2)-1}{2}}(D_2, m),\text{ if }D_1\equiv D_2 \pmod{4m}.\tag{20}\]
But this also holds for even \(D_1\), \(D_2\), and thus in general. For if \(m\) is then even as well, equation \Go{en-eq-628-20}{(20)} simply reads \(0=0\). If \(m\equiv 1 \pmod{4}\), however, \Go{en-eq-628-20}{(20)} follows from \Go{en-eq-628-19}{(19)} with \(D=m\). Note that when \(m\) is odd and \(D_1\), \(D_2\) are divisible by \(4\), \NFolio{FR3}{241}\(D_1\equiv D_2 \pmod{m}\) always implies the congruence \Go{en-eq-628-20}{(20)}. Finally, for \(m\equiv 3 \pmod{4}\) we must first substitute \(D=-m\) in \Go{en-eq-628-19}{(19)} and apply the rule
\[(D, -m)=(D, -1)(D, m)=(-1)^{\frac{\operatorname{sg}(D)-1}{2}}(D, m)\]
twice. We find
\[(-1)^{\frac{\operatorname{sg}(D_1)-1}{2}}(D_1, m)=(-1)^{\frac{\operatorname{sg}(-m)-1}{2}\cdot\frac{\operatorname{sg}(D_1D_2)-1}{2}+\frac{\operatorname{sg}(D_2)-1}{2}}(D_2, m)\]
which we can rewrite by \Go{en-eq-624-16}{(16)} as
\[(D_1, m)=(-1)^{\frac{\operatorname{sg}(-m)+1}{2}\cdot\frac{\operatorname{sg}(D_1D_2)-1}{2}}(D_2, m).\]
Because \(\operatorname{sg}(-m)+1\equiv\operatorname{sg}(m)-1 \pmod{4}\), this leads directly back to equation \Go{en-eq-628-20}{(20)}, which is thereby proved in general.

By applying rules \Go{en-eq-627-18}{(18)} and \Go{en-eq-628-20}{(20)} alternately, we can develop a recursive procedure for calculating our symbol. To calculate the value \((97, 55)\), for example, we first apply \Go{en-eq-627-18}{(18)}:
\[55\equiv -42 \pmod{97},\quad (97, 55)=(97, -42).\]
Then we deduce from \Go{en-eq-628-20}{(20)} that
\[97\equiv -71 \pmod{4\cdot 42},\quad (97, -42)=-(-71, -42).\]
Continuing in this way we find
\[\begin{aligned} (97, 55) & =(97, -42)=-(-71, -42)=-(-71, 29) \\ & =-(45, 29)=-(45, -16)=(-19, -16) \\ & =(-19, 3)=(5, 3)=(5, -2)=-(-3, -2) \\ & =-(-3, 1)=-1. \end{aligned}\]
We readily verify the result by
\[\begin{gathered} (97, 55)=(97, 5)(97, 11) \\ =\left(\frac{97}{5}\right)\left(\frac{97}{11}\right)=\left(\frac{2}{5}\right)\left(\frac{9}{11}\right)=-1. \end{gathered}\]

To calculate the number of ideal classes in a quadratic field, we have one last property of our symbol to mention. First observe \emph{that for any proper discriminant \(D\), hence one that is not a perfect square, we can choose a number \(l\) such that \((D, l)=-1\).} For if \(\mathbf{D}\) is the stem of \(D\), then when \(l\) is coprime to \(D\), by \Go{en-eq-620-2}{(2)} we have
\[(D, l)=(\mathbf{D}, l).\]
Now since \(D\) is not a perfect square, \(\mathbf{D}\) is either itself a prime discriminant or a product of several prime discriminants. With \(P\) a prime discriminant, we put \(\mathbf{D}=P\cdot D'\), where \(D'\) is coprime to \(P\). Choose \(l_0\) so that \((P, l_0)=-1\), which by \Go{en-eq-623-12}{(12)} and \Go{en-eq-623-13}{(13)} presents no difficulty. Then calculate \(l\) so that
\[l\equiv l_0 \pmod{P},\quad l\equiv 1 \pmod{D'}\]
\NFolio{FR3}{242}and so that \(l\) is not divisible by any of the primes which may still divide \(D\) without dividing either \(P\) or \(D'\). Then we do indeed have
\[(D, l)=(\mathbf{D}, l)=(P, l)(D', l)=(P\cdot l_0)(D', 1)=-1.\]

Now we form the sum
\[S=\sum_{m}(D, m)\]
for a proper discriminant \(D\) over a system of \(|D|\mon{D}\) incongruent numbers \(m\). Multiplying by the equation \(-1=(D, l)\) and applying relation \Go{en-eq-623-8}{(8)} on the right, we get
\[-S=\sum_{m}(D, l)(D, m)=\sum_{m}(D, lm).\]
Since \(l\) is coprime to \(D\), as \(m\) varies, \(lm\) too runs through a system of \(|D|\mon{D}\) incongruent numbers. By \Go{en-eq-627-18}{(18)} the sum on the right in the last equation is therefore again equal to \(S\), so that \(S=0\). \emph{If \(D\) is a proper discriminant, we always have}
\[\EqKey{en-eq-631-21}\sum_{m}(D, m)=0\tag{21}\]
\emph{where the sum runs over a system of numbers \(m\) incongruent \(\mkern-8mu\mon{D}\). Hence in this system of \(|D|\) numbers \(m\) there are exactly as many numbers for which \((D, m)=-1\) as there are numbers for which \((D, m)=+1\).}

\Head{\SecKey{2.2-s3}\HeadMark{2.2-h632}{§ 3. Developments on Gauss Sums}§ 3. Developments on Gauss Sums.}
If \(p\) is a positive odd prime and \(a\) a rational integer not divisible by \(p\), then by \GoV{I}{en-xq-427-12}{(12)} in \GoV{I}{en-f-FR1-427}{I, 427} we have
\[\sum_{l=0}^{p-1}e^{\frac{2a\pi i}{p}l^{2}}=\left(\frac{a}{p}\right)i^{\left(\frac{p-1}{2}\right)^{2}}\sqrt{p}\]
where on the left stands what is called a \Sp{Gauss} sum, the first factor on the right is the \Sp{Legendre} symbol, and \(\sqrt{p}\) is to be taken positive. On subtracting the equation
\[\sum_{k=0}^{p-1}e^{\frac{2a\pi i}{p}k}=0\]
the formula takes the slightly altered form
\[\sum_{k=1}^{p-1}\left(\frac{k}{p}\right)e^{\frac{2a\pi i}{p}k}=\left(\frac{a}{p}\right)i^{\left(\frac{p-1}{2}\right)^{2}}\sqrt{p}.\]
Put
\[(-1)^{\frac{p-1}{2}}p=D,\quad \left(\frac{k}{p}\right)=(D, k),\quad \left(\frac{a}{p}\right)=(D, a)\]
and we find
\[\EqKey{en-eq-633-1}\sum_{k=0}^{|D|-1}(D, k)e^{\frac{2a\pi i}{|D|}k}=(D, a)i^{\frac{1-\operatorname{sg}(D)}{2}}\sqrt{|D|}\tag{1}\]
\NFolio{FR3}{243}where we readily verify the exponent of \(i\) on the right and can also allow \(k=0\) on the left, since \((D, 0)=0\). By \Go{en-eq-631-21}{(21)} in \Go{en-2.2-s2}{§ 2} this equation also holds for \(a\) divisible by \(p\), and thus for all rational integers \(a\).

Equation \Go{en-eq-633-1}{(1)} has so far been proved for all odd prime discriminants \(D\). But by calculating each case we readily see that it also holds as it stands for the three even prime discriminants \(D=-4\), \(+8\), and \(-8\). \emph{It therefore holds for all prime discriminants.}

Now suppose equation \Go{en-eq-633-1}{(1)} holds for the two coprime discriminants \(D'\) and \(D''\). Thus we have
\[\EqKey{en-eq-635-2}\left\{\begin{aligned} & \sum_{k'}(D', k')e^{\frac{2a\pi i}{|D'|}k'}=(D', a)i^{\frac{1-\operatorname{sg}(D')}{2}}\sqrt{|D'|}, \\ & \sum_{k''}(D'', k'')e^{\frac{2a\pi i}{|D''|}k''}=(D'', a)i^{\frac{1-\operatorname{sg}(D'')}{2}}\sqrt{|D''|}, \end{aligned}\right.\tag{2}\]
where the summation indices must run through complete residue systems \(\mkern-8mu\mon{D'}\) and modulo \(D''\), respectively. Multiply equations \Go{en-eq-635-2}{(2)} together, put \(D'D''=D\), and apply rule \Go{en-eq-623-14}{(14)} on \Go{en-f-FR3-238}{p. 238} to the right-hand side:
\[\sum_{k', k''}(D', k')(D'', k'')e^{\frac{2a\pi i}{|D|}(k'|D''|+k''|D'|)}=(D, a)i^{\frac{1-\operatorname{sg}(D')}{2}+\frac{1-\operatorname{sg}(D'')}{2}}\sqrt{|D|}.\]
Now if we write
\[k'|D''|+k''|D'|=k\]
then since \(D'\) and \(D''\) are assumed coprime, \(k\) runs through exactly one complete residue system \(\mkern-8mu\mon{|D|}\). Further we have
\[(D', k)=(D', k'|D''|)=(D', k')(D', |D''|)=(D', k')(D'', D')\]
since we easily verify that
\[(D', |D''|)=\left(D', \operatorname{sg}(D'')\right)(D', D'')=(-1)^{\frac{\operatorname{sg}(D')-1}{2}\cdot\frac{\operatorname{sg}(D'')-1}{2}}(D', D'')=(D'', D').\]
Thus we have
\[(D', k')=(D', k)(D'', D'),\quad (D'', k'')=(D'', k)(D', D'')\]
where the second equation follows from the first on exchanging \(D'\), \(k'\) with \(D''\), \(k''\). Hence
\[(D', k')(D'', k'')=(D, k)(-1)^{\frac{\operatorname{sg}(D')-1}{2}\cdot\frac{\operatorname{sg}(D'')-1}{2}}.\]
Since in addition we can readily verify the equation
\[(-1)^{\frac{\operatorname{sg}(D')-1}{2}\cdot\frac{\operatorname{sg}(D'')-1}{2}}=i^{\frac{1-\operatorname{sg}(D')}{2}+\frac{1-\operatorname{sg}(D'')}{2}-\frac{1-\operatorname{sg}(D'D'')}{2}}\]
the result of multiplying the two equations \Go{en-eq-635-2}{(2)} is simply equation \Go{en-eq-633-1}{(1)} again, for the product \(D\) of the two discriminants \(D'\), \(D''\).

Recall now that a fundamental discriminant can always be written as a product of prime discriminants any two of which are coprime. \NFolio{FR3}{244}This proves the following theorem: \emph{Relation \Go{en-eq-633-1}{(1)}, in which the square root on the right is to be taken positive and \(a\) denotes an arbitrary rational integer, holds for every fundamental discriminant \(D\).}

\Head{\SecKey{2.2-s4}\HeadMark{2.2-h637}{§ 4. The Number of Ideal Classes in a Quadratic Field}§ 4. The Number of Ideal Classes in a Quadratic Field.}
We will now develop formulas \Go{en-eq-422-19}{(19)} and \Go{en-eq-423-20}{(20)} on \Go{en-f-FR3-154}{p. 154} further to determine the number \(h\) of ideal classes of a quadratic field \(\mathfrak{K}\). The limit \(g\) given in \Go{en-eq-412-1}{(1)} on \Go{en-f-FR3-149}{p. 149} takes different forms according as \(\mathbf{D}\) is negative or positive. The first case, that of an imaginary quadratic field, is particularly simple because there are no units apart from roots of unity, so the number denoted by \(t\) in the theory of units (\Go{en-f-FR3-131}{pp. 131} ff.) equals \(0\). From the developments on \Go{en-f-FR3-142}{pp. 142} ff. we get
\[\EqKey{en-eq-638-1}g=\frac{2\pi}{m\sqrt{-\mathbf{D}}},\quad \mathbf{D}<0\tag{1}\]
where the number \(m\) of roots of unity in \(\mathfrak{K}\) equals \(6\), \(4\), or \(2\), according as \(-\mathbf{D}=3\), \(4\), or \(>4\). If, on the other hand, \(\mathfrak{K}\) is real, we have \emph{one} fundamental unit \(\eta\) that can be chosen positive and \(>1\) (cf. \Go{en-f-FR3-233}{p. 233}). Then by \Go{en-f-FR3-141}{p. 141} the regulator is \(R=\log\eta\), where the natural logarithm is taken real. Moreover, since for \(\mathbf{D}>0\) the number \(m\) of roots of unity in \(\mathfrak{K}\) always equals \(2\), we get
\[\EqKey{en-eq-638-2}g=\frac{2\log\eta}{\sqrt{\mathbf{D}}},\quad \mathbf{D}>0.\tag{2}\]

In the product representation \Go{en-eq-423-23}{(23)} on \Go{en-f-FR3-155}{p. 155} of the function \(\zeta(s, \mathfrak{K})\) of the field \(\mathfrak{K}\), we can use the symbol \((\mathbf{D}, p)\) to write the one or two factors corresponding to an individual rational prime \(p\) as
\[\frac{1}{1-p^{-s}}\cdot\frac{1}{1-(\mathbf{D}, p)p^{-s}}.\]
We thus find
\[\zeta(s, \mathfrak{K})=\zeta(s)\cdot\prod_{p}\frac{1}{1-(\mathbf{D}, p)p^{-s}}\tag{3}\]
where the first factor on the right is the \Sp{Riemann} \(\zeta\)-function and the product runs over all positive rational primes \(p\). Since
\[\lim_{s=1}\left((s-1)\zeta(s)\right)=1\]
when \(s\) decreases to \(1\) as a real variable, we obtain from \Go{en-eq-422-19}{(19)} on \Go{en-f-FR3-154}{p. 154}, for the number \(h\) of ideal classes in \(\mathfrak{K}\),
\[gh=\lim_{s=1}\prod_{p}\frac{1}{1-(\mathbf{D}, p)p^{-s}}.\tag{4}\]

\NFolio{FR3}{245}Transform the product into a \Sp{Dirichlet} series as on \Go{en-f-FR3-152}{pp. 152} ff. This brings in the extension of our symbol \((\mathbf{D}, p)\) to \((\mathbf{D}, m)\) with positive rational integers \(m\). We get
\[gh=\lim_{s=1}\sum_{m=1}^{\infty}\frac{(\mathbf{D}, m)}{m^{s}}.\]
But by \Go{en-f-FR3-151}{pp. 151} ff., in view of the convergence condition \Go{en-eq-631-21}{(21)} on \Go{en-f-FR3-242}{p. 242}, the point \(s=1\) lies inside the interval of convergence of this \Sp{Dirichlet} series. We thus find the fundamental equation
\[\EqKey{en-eq-640-5}gh=\sum_{m=1}^{\infty}\frac{(\mathbf{D}, m)}{m}.\tag{5}\]

Our task now is to evaluate the sum on the right. To do so, we substitute from \Go{en-eq-633-1}{(1)} on \Go{en-f-FR3-242}{p. 242},
\[(\mathbf{D}, m)=i^{\frac{\operatorname{sg}(\mathbf{D})-1}{2}}\frac{1}{\sqrt{|\mathbf{D}|}}\sum_{k=1}^{|\mathbf{D}|-1}(\mathbf{D}, k)e^{\frac{2m\pi i}{|\mathbf{D}|}k}\]
in \Go{en-eq-640-5}{(5)}, and find, on interchanging the order of summation,
\[gh=i^{\frac{\operatorname{sg}(\mathbf{D})-1}{2}}\frac{1}{\sqrt{|\mathbf{D}|}}\sum_{k}\left((\mathbf{D}, k)\sum_{m}\frac{1}{m}e^{\frac{2k\pi i}{|\mathbf{D}|}m}\right).\]
Now the left-hand side is real. So the imaginary part on the right vanishes, and we need to take account of only the sine terms of the exponential functions in the case \(\mathbf{D}<0\), and only the cosine terms for \(\mathbf{D}>0\). We get
\[\EqKey{en-eq-641-6}gh\sqrt{-\mathbf{D}}=\sum_{k}\left((\mathbf{D}, k)\sum_{m}\frac{1}{m}\sin m\frac{2k\pi}{|\mathbf{D}|}\right),\quad \mathbf{D}<0\tag{6}\]
\[\EqKey{en-eq-641-7}gh\sqrt{\mathbf{D}}=\sum_{k}\left((\mathbf{D}, k)\sum_{m}\frac{1}{m}\cos m\frac{2k\pi}{\mathbf{D}}\right),\quad \mathbf{D}>0.\tag{7}\]
We treat the two cases separately, beginning with the imaginary fields.

I. \(\mathbf{D}<0\). We can give the value of the inner sum in \Go{en-eq-641-6}{(6)} at once. The equation
\[\sum_{m=1}^{\infty}(-1)^{m-1}\frac{\sin mx}{m}=\frac{1}{2}x,\quad -\pi<x<+\pi\]
is well known from the elements of the theory of \Sp{Fourier} series. All values
\[x=\frac{2k\pi}{|\mathbf{D}|}-\pi,\quad k=1,\ 2,\ 3,\ \cdots,\ |\mathbf{D}|-1\]
lie in the stated interval for \(x\). Thus we immediately find
\[\sum_{m}\frac{1}{m}\sin m\frac{2k\pi}{|\mathbf{D}|}=\frac{\pi}{2}-\frac{k\cdot\pi}{|\mathbf{D}|}.\]
\NFolio{FR3}{246}Substitute this value of the sum in \Go{en-eq-641-6}{(6)}, write the expression on the right of \Go{en-eq-638-1}{(1)} for \(g\), and recall that \(\sum\limits_{k}(\mathbf{D}, k)\) vanishes by \Go{en-eq-631-21}{(21)} on \Go{en-f-FR3-242}{p. 242}. Then the class number is given by
\[\EqKey{en-eq-642-8}h=\frac{m}{2\mathbf{D}}\sum_{k=1}^{|\mathbf{D}|-1}k(\mathbf{D}, k).\tag{8}\]
To begin with, we can verify this directly in the two lowest cases. If we write \(h(\mathbf{D})\) for \(h\), then by \Go{en-eq-642-8}{(8)} we have
\[\begin{aligned} & h(-3)=\frac{6}{2(-3)}\left((-3, 1)+2(-3, 2)\right)=-(1-2)=1, \\ & h(-4)=\frac{4}{2(-4)}\left((-4, 1)+3(-4, 3)\right)=-\frac{1}{2}(1-3)=1, \end{aligned}\]
and indeed all ideals in these two fields are principal ideals, so in both cases the class number equals \(1\). If we exclude these two cases, we always have \(m=2\) and hence
\[\EqKey{en-eq-642-9}h=\frac{1}{\mathbf{D}}\sum_{k=1}^{|\mathbf{D}|-1}k(\mathbf{D}, k),\quad \mathbf{D}<-4.\tag{9}\]

This already very simple formula can be simplified still further. \emph{First, for odd \(\mathbf{D}\)}, if \(l\) runs through the integers in the interval
\[\EqKey{en-eq-643-10}0<l<\tfrac{1}{2}|\mathbf{D}|\tag{10}\]
we can split the sum \Go{en-eq-642-9}{(9)} into two sums in the following two ways:
\[\begin{aligned} & h\mathbf{D}=\sum_{l}l(\mathbf{D}, l)+\sum_{l}(|\mathbf{D}|-l)(\mathbf{D}, -\mathbf{D}-l), \\ & h\mathbf{D}=\sum_{l}2l(\mathbf{D}, 2l)+\sum_{l}(|\mathbf{D}|-2l)(\mathbf{D}, -\mathbf{D}-2l). \end{aligned}\]
Now by \Go{en-2.2-s2}{§ 2} we have the equations
\[\begin{aligned} & (\mathbf{D}, -\mathbf{D}-l) & & =(\mathbf{D}, -l) & & =-(\mathbf{D}, l), \\ & (\mathbf{D}, -\mathbf{D}-2l) & & =(\mathbf{D}, -2l) & & =-(\mathbf{D}, 2l)=-(\mathbf{D}, 2)(\mathbf{D}, l), \end{aligned}\]
so that, if we also multiply the second of the preceding two equations by \((\mathbf{D}, 2)\), they become
\[\begin{aligned} & h\mathbf{D}=2\sum_{l}l(\mathbf{D}, l)+\mathbf{D}\sum_{l}(\mathbf{D}, l), \\ & h\mathbf{D}(\mathbf{D}, 2)=4\sum_{l}l(\mathbf{D}, l)+\mathbf{D}\sum_{l}(\mathbf{D}, l). \end{aligned}\]
Subtract the second equation from the first multiplied by \(2\) and cancel \(\mathbf{D}\), and we get
\[\left(2-(\mathbf{D}, 2)\right)h=\sum_{l}(\mathbf{D}, l),\quad 0<l<\tfrac{1}{2}|\mathbf{D}|.\tag{11}\]

\emph{Second, for even \(\mathbf{D}\)}, since the summand with \(k=\frac{1}{2}|\mathbf{D}|\) in \Go{en-eq-642-9}{(9)} vanishes, keeping the condition \Go{en-eq-643-10}{(10)} gives the following splitting of the sum \Go{en-eq-642-9}{(9)}:
\[\EqKey{en-eq-644-12}h\mathbf{D}=\sum_{l}l(\mathbf{D}, l)+\sum_{l}(\tfrac{1}{2}|\mathbf{D}|+l)(\mathbf{D}, \tfrac{1}{2}|\mathbf{D}|+l).\tag{12}\]
\NFolio{FR3}{247}Now for even \(\mathbf{D}\) we always have
\[\EqKey{en-eq-644-13}(\mathbf{D}, \tfrac{1}{2}|\mathbf{D}|+l)=-(\mathbf{D}, l).\tag{13}\]
To prove this, assume first that the fundamental discriminant satisfies \(\mathbf{D}=-4\mathbf{D}'\), where \(\mathbf{D}'\) is an odd fundamental discriminant. The rules of \Go{en-2.2-s2}{§ 2} give
\[\begin{gathered} (\mathbf{D}, \tfrac{1}{2}|\mathbf{D}|+l)=(-4, 2\mathbf{D}'+l)(\mathbf{D}', 2\mathbf{D}'+l)=-(-1)^{\frac{l-1}{2}}(\mathbf{D}', l) \\ =-(-4, l)(\mathbf{D}', l) \end{gathered}\]
and hence the desired formula \Go{en-eq-644-13}{(13)}. If \(\mathbf{D}=8\mathbf{D}'\), where \(\mathbf{D}'\) is again an odd fundamental discriminant, we have the equations
\[(\mathbf{D}, \tfrac{1}{2}|\mathbf{D}|+l)=(8, \tfrac{1}{2}|\mathbf{D}|+l)(\mathbf{D}', l)=(8, \tfrac{1}{2}|\mathbf{D}|+l)(8, l)\cdot(8, l)(\mathbf{D}', l).\]
The product of the first two factors on the right is \(-1\), and the last two give \((\mathbf{D}, l)\), which brings us back to \Go{en-eq-644-13}{(13)}. The last case \(\mathbf{D}=-8\mathbf{D}'\) is settled just as easily. Using \Go{en-eq-644-13}{(13)} we get from \Go{en-eq-644-12}{(12)}
\[h\mathbf{D}=\sum_{l}l(\mathbf{D}, l)+\sum_{l}(\tfrac{1}{2}\mathbf{D}-l)(\mathbf{D}, l)\]
which, after simplifying and canceling \(\mathbf{D}\), reduces to
\[h=\tfrac{1}{2}\sum_{l}(\mathbf{D}, l),\quad 0<l<\tfrac{1}{2}|\mathbf{D}|.\tag{14}\]

But with a further step we can remove even the factor \(\frac{1}{2}\) here. Note that the summand for \(l=\frac{1}{4}|\mathbf{D}|\) always vanishes, since in this case \(l\) is not coprime to \(\mathbf{D}\)\Fn{For \(\mathbf{D}=-4\mathbf{D}'\) the case \(\mathbf{D}'=1\) was dealt with above and is therefore excluded here.}. So we have
\[h=\tfrac{1}{2}\sum_{m}\left((\mathbf{D}, m)+(\mathbf{D}, \tfrac{1}{2}|\mathbf{D}|-m)\right),\quad 0<m<\tfrac{1}{4}|\mathbf{D}|.\]
Now by \Go{en-eq-644-13}{(13)}
\[(\mathbf{D}, \tfrac{1}{2}|\mathbf{D}|-m)=-(\mathbf{D}, -m)=(\mathbf{D}, m)\]
and with this the right-hand side of the equation for \(h\) reduces to the simple sum of the symbols \((\mathbf{D}, m)\).

Collecting our results we have arrived at the following theorem: \emph{The number \(h\) of ideal classes in an imaginary quadratic field with odd fundamental number \(\mathbf{D}\) is given by}
\[h=\sum_{l}(\mathbf{D}, l)\quad\text{\emph{or}}\quad =\tfrac{1}{3}\sum_{l}(\mathbf{D}, l),\quad 0<l<\tfrac{1}{2}|\mathbf{D}|\tag{15}\]
\emph{according as \(\mathbf{D}\equiv 1\) or \(\equiv 5 \pmod{8}\) holds. For even \(\mathbf{D}\) we have the still simpler formula}
\[h=\sum_{m}(\mathbf{D}, m),\quad 0<m<\tfrac{1}{4}|\mathbf{D}|.\tag{16}\]
The surprising simplicity of these formulas, among the most beautiful results of \Sp{Dirichlet}'s investigations, has suggested the attempt to find a direct, purely arithmetical connection between the \NFolio{FR3}{248}class numbers \(h\) and the symbols \((\mathbf{D}, m)\). This has yet to succeed. Up to \(\mathbf{D}=-35\) there are six quadratic fields with class number \(h=1\), namely those of fundamental numbers \(-3\), \(-4\), \(-7\), \(-8\), \(-11\), \(-19\). For the others we find
\[\begin{gathered} h(-15)=2,\quad h(-20)=2,\quad h(-23)=3,\quad h(-24)=2, \\ h(-31)=3,\quad h(-35)=2. \end{gathered}\]

II. \(\mathbf{D}>0\). To evaluate the inner sum in \Go{en-eq-641-7}{(7)} we start with the equations
\[-\log(1-re^{\pm\vartheta i})=re^{\pm\vartheta i}+\tfrac{1}{2}r^{2}e^{\pm 2\vartheta i}+\tfrac{1}{3}r^{3}e^{\pm 3\vartheta i}+\cdots\]
which certainly hold for \(r<1\) and which on addition give
\[-\tfrac{1}{2}\log(1-2r\cos\vartheta+r^{2})=r\cos\vartheta+r^{2}\frac{\cos 2\vartheta}{2}+r^{3}\frac{\cos 3\vartheta}{3}+\cdots.\]
Now \Sp{Abel} has already proved, in section V, a of his well-known paper on the binomial series, that the preceding equation still holds for \(r=1\)\Fn{The series on the right diverges for \(r=1\) only when \(\vartheta\) is a multiple of \(2\pi\). Correspondingly, on the left the logarithm has argument \(0\).}. Thus we find
\[\EqKey{en-eq-647-17}-\log\left(2\sin\frac{\vartheta}{2}\right)=\cos\vartheta+\frac{\cos 2\vartheta}{2}+\frac{\cos 3\vartheta}{3}+\cdots\tag{17}\]
where for angles \(\vartheta\) in the interval \(0<\vartheta<2\pi\), the only ones that come into consideration in \Go{en-eq-641-7}{(7)}, the logarithm is to be taken real.

Using equation \Go{en-eq-647-17}{(17)}, and substituting the value \Go{en-eq-638-2}{(2)} for \(g\), we get from \Go{en-eq-641-7}{(7)}
\[h=-\frac{1}{2\log\eta}\sum_{k}(\mathbf{D}, k)\log\left(2\sin\frac{k\pi}{\mathbf{D}}\right)\]
or, if we also use equation \Go{en-eq-631-21}{(21)} on \Go{en-f-FR3-242}{p. 242},
\[h=-\frac{1}{2\log\eta}\sum_{k}(\mathbf{D}, k)\log\sin\frac{k\pi}{\mathbf{D}}.\]
Now denote the numbers \(k\) by \(a\) or \(b\) according as \((\mathbf{D}, k)=+1\) or \(=-1\), respectively, and we can drop the \(k\) that are not coprime to \(\mathbf{D}\). This gives the final result: \emph{The number \(h\) of ideal classes in the real quadratic field of fundamental number \(\mathbf{D}\) is given by}
\[h=\frac{1}{2\log\eta}\log\frac{\prod\limits_{b}\sin\frac{b\pi}{\mathbf{D}}}{\prod\limits_{a}\sin\frac{a\pi}{\mathbf{D}}}.\tag{18}\]
Consequently we have the very interesting equation
\[\EqKey{en-eq-648-19}\sqrt{\frac{\prod\limits_{b}\sin\frac{b\pi}{\mathbf{D}}}{\prod\limits_{a}\sin\frac{a\pi}{\mathbf{D}}}}=\eta^{h}.\tag{19}\]
\NFolio{FR3}{249}Thus the left-hand side is always a unit of the field \(\mathfrak{K}\). To determine \(h\) we first calculate this unit from the formulas of cyclotomy as an integer of \(\mathfrak{K}=\left(\mathfrak{R}, \sqrt{\mathbf{D}}\right)\), and then find the root of highest degree \(h\) of this unit that still belongs to the field \(\mathfrak{K}\). \emph{The degree \(h\) of the root is the class number, and we have at the same time found a method of determining the fundamental unit \(\eta\).} As an example take \(\mathbf{D}=13\), for which the formulas of cyclotomy have already been prepared in \GoV{I}{en-f-FR1-422}{I, 422} ff. We find
\[2^{6}\prod_{a}\sin\frac{a\pi}{13}=\frac{13-3\sqrt{13}}{2},\quad 2^{6}\prod_{b}\sin\frac{b\pi}{13}=\frac{13+3\sqrt{13}}{2}.\]
Thus equation \Go{en-eq-648-19}{(19)} gives
\[\eta^{2h}=\frac{13+3\sqrt{13}}{13-3\sqrt{13}}=\left(\frac{3+\sqrt{13}}{2}\right)^{2},\quad \eta^{h}=\frac{3+\sqrt{13}}{2}.\]
No root of the number on the right belongs to the field \(\mathfrak{K}\), so \(h=1\), and we indeed recover the fundamental unit of \(\mathfrak{K}\) already given on \Go{en-f-FR3-233}{p. 233}. For \(\mathbf{D}=17\) we have
\[2^{8}\prod_{a}\sin\frac{a\pi}{17}=17-4\sqrt{17},\quad 2^{8}\prod_{b}\sin\frac{b\pi}{17}=17+4\sqrt{17}.\]
Here too \(h=1\), and we find \(\eta=4+\sqrt{17}\), in agreement with \Go{en-f-FR3-233}{p. 233}.

\Head{\SecKey{2.2-s5}\HeadMark{2.2-h649}{§ 5. Number Rings and Ring Ideals in a Quadratic Field}§ 5. Number Rings and Ring Ideals in a Quadratic Field.}
Let an arbitrary integer \(\theta\) of the field \(\mathfrak{K}\) of fundamental number \(\mathbf{D}\) have the representation
\[\theta=m+n\beta,\quad \beta=\frac{\mathbf{D}+\sqrt{\mathbf{D}}}{2}.\]
in the basis \(1\), \(\beta\) of \(\mathfrak{K}\). By \Go{en-f-FR3-53}{p. 53} the number ring corresponding to \(\theta\) consists of all integers \((e_0+e_1\theta)\), where \(e_0\) and \(e_1\) are arbitrary rational integers. The numbers of this ring \(\mathfrak{O}\) are given by
\[\EqKey{en-eq-650-1}\omega=e_0+e_1(m+n\beta)=e_0+me_1+e_1\frac{n\mathbf{D}+\sqrt{n^{2}\mathbf{D}}}{2}.\tag{1}\]
As we see, only the absolute value of the integer \(n\) matters here. We may restrict ourselves to positive \(n\) and get, for each positive rational integer \(n\), a definite ring which we denote by \(\mathfrak{O}_{n}\) and call the \(n\)th ring of the field \(\mathfrak{K}\)\Fn{For quadratic fields the name ``branch'' is also used in place of ``ring.''}. We will assume \(n>1\) from now on, since the ``first ring'' \(\mathfrak{O}_1\) only gives us the system \(\mathfrak{e}\) of all integers of the field again.

The integer
\[D=n^{2}\mathbf{D}\tag{2}\]
\NFolio{FR3}{250}is called the ``discriminant'' of the \(n\)th ring \(\mathfrak{O}_{n}\). By \Go{en-f-FR3-236}{pp. 236} ff. we thus reach all discriminants \(D\) with the common stem \(\mathbf{D}\), so that all proper discriminants now occur in the rings of our fields of the second degree (including the ``first'' rings). From \Go{en-eq-650-1}{(1)} we readily infer the theorem: \emph{A ``basis'' of the \(n\)th ring \(\mathfrak{O}_{n}\) can be expressed in terms of the ring discriminant \(D\) by the two numbers}
\[\EqKey{en-eq-651-3}1,\ \frac{1+\sqrt{D}}{2}\quad\text{\emph{or}}\quad 1,\ \frac{1}{2}\sqrt{D}\tag{3}\]
\emph{according as \(D\equiv 1\) or \(\equiv 0 \pmod{4}\).} This of course means that any number \(\omega\) of the ring can be written in one and only one way in the form
\[\EqKey{en-eq-651-4}\omega=e_0+e_1\frac{1+\sqrt{D}}{2}\quad\text{or}\quad \omega=e_0+e_1\frac{\sqrt{D}}{2}\tag{4}\]
with rational integers \(e\), and that all numbers \Go{en-eq-651-4}{(4)} are contained in \(\mathfrak{O}_{n}\). Since by \Go{en-f-FR3-86}{p. 86} the conductor \(\mathfrak{f}_{n}\) of the ring \(\mathfrak{O}_{n}\) is the greatest common divisor of all ideals of \(\mathfrak{K}\) that consist entirely of numbers of the ring, we find \emph{that the conductor \(\mathfrak{f}_{n}\) of the \(n\)th ring \(\mathfrak{O}_{n}\) of \(\mathfrak{K}\) is simply the principal ideal \([n]\).}

To define a ``ring ideal'' in the \(n\)th ring \(\mathfrak{O}_{n}\) we start from an arbitrary ideal \(\mathfrak{a}\) of \(\mathfrak{K}\) coprime to the conductor \([n]\), and form the intersection to be denoted by \(\mathfrak{a}_{n}\):
\[\EqKey{en-eq-652-5}\mathfrak{a}_{n}=\mathfrak{D}(\mathfrak{a}, \mathfrak{O}_{n})\tag{5}\]
consisting of all numbers of the ring contained in \(\mathfrak{a}\). The intersection \(\mathfrak{e}_{n}\) of the unit ideal \(\mathfrak{e}\) with the ring \(\mathfrak{O}_{n}\) is of course the whole ring \(\mathfrak{O}_{n}\) itself, so from now on we may also use the notation \(\mathfrak{e}_{n}\) in place of \(\mathfrak{O}_{n}\). The intersection \Go{en-eq-652-5}{(5)} has the following properties.

I. \emph{If the numbers \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_{k}\) belong to the system \(\mathfrak{a}_{n}\) and \(\omega_1\), \(\omega_2\), \(\cdots\), \(\omega_{k}\) are arbitrary numbers of the ring, the number}
\[\EqKey{en-eq-653-6}\omega_1\alpha_1+\omega_2\alpha_2+\cdots+\omega_{k}\alpha_{k}\tag{6}\]
\emph{is also contained in \(\mathfrak{a}_{n}\).}

II. \emph{\(\mathfrak{a}_{n}\) is coprime to \([n]\), which is to say that every number \(\omega\) of the ring can be written as the sum of a number \(\alpha\) of \(\mathfrak{a}_{n}\) and a number \(n\gamma\) of \([n]\).}

For since the numbers of the ring are closed under addition, subtraction, and multiplication, the number \Go{en-eq-653-6}{(6)} is contained in \(\mathfrak{O}_{n}\). But it is also in \(\mathfrak{a}\) and hence in \(\mathfrak{a}_{n}\). For property II note that every integer of \(\mathfrak{K}\), and thus also every number \(\omega\) of the ring, can be written as the sum of a number \(\alpha\) of \(\mathfrak{a}\) and a number \(n\gamma\) of \([n]\), since \(\mathfrak{a}\) is coprime to \([n]\). But from \(\omega=\alpha+n\gamma\) we get \(\alpha=\omega-n\gamma\), so that \(\alpha\) is contained in \(\mathfrak{e}_{n}\) and hence in \(\mathfrak{a}_{n}\).

Every system \(\mathfrak{a}_{n}\) of numbers of the ring with properties I and II is to be called a ``ring ideal,'' or more precisely a ``ring ideal in \(\mathfrak{O}_{n}\).'' To distinguish them from these ring ideals, we may call the ideals of \(\mathfrak{K}\) \NFolio{FR3}{251}``stem ideals.'' \emph{The intersection \(\mathfrak{a}_{n}=\mathfrak{D}(\mathfrak{a}, \mathfrak{O}_{n})\) of a stem ideal \(\mathfrak{a}\) coprime to \([n]\) with the \(n\)th ring \(\mathfrak{O}_{n}\) is a ring ideal \(\mathfrak{a}_{n}\) of that ring. We also call the ideal \(\mathfrak{a}\) the ``stem'' of this ring ideal.} It follows incidentally from property II that a ring ideal cannot consist of the number \(0\) alone. Otherwise the number \(1\) of the ring could not be written as the sum of two numbers taken from \(\mathfrak{a}_{n}\) and \([n]\).

In \Go{en-eq-652-5}{(5)} we have just assigned uniquely to every stem ideal \(\mathfrak{a}\) coprime to \([n]\) a ring ideal \(\mathfrak{a}_{n}\). Conversely, we can assign uniquely to every ring ideal \(\mathfrak{a}_{n}\) a stem ideal coprime to \([n]\). For if \(\alpha_1\), \(\alpha_2\), \(\cdots\), \(\alpha_{k}\) are any numbers of an arbitrary ring ideal \(\mathfrak{a}_{n}\) and \(\gamma_1\), \(\gamma_2\), \(\cdots\), \(\gamma_{k}\) are arbitrary integers of the field, form the sum
\[\EqKey{en-eq-657-7}\gamma_1\alpha_1+\gamma_2\alpha_2+\cdots+\gamma_{k}\alpha_{k}.\tag{7}\]
We call the system of all numbers of the field that can be formed in this way the ``product'' \(\mathfrak{e}\cdot\mathfrak{a}_{n}\) of the unit ideal \(\mathfrak{e}\) and the ring ideal \(\mathfrak{a}_{n}\). Then we have the following theorem: \emph{The product \(\mathfrak{e}\cdot\mathfrak{a}_{n}\) of the unit ideal \(\mathfrak{e}\) and the ring ideal \(\mathfrak{a}_{n}\) is a stem ideal \(\mathfrak{a}\) coprime to \([n]\).} The properties of an ideal \(\mathfrak{a}\) can be verified at once for the product \(\mathfrak{e}\cdot\mathfrak{a}_{n}\). Moreover the number \(1\) of the ring can be written in the form \(1=\alpha+n\gamma\) as the sum of a number \(n\gamma\) of \([n]\) and a number \(\alpha\) contained in \(\mathfrak{a}_{n}\) and thus in \(\mathfrak{a}\). So \(\mathfrak{a}\) and \([n]\) are indeed coprime.

The two operations we have discussed, namely taking the intersection of a stem ideal coprime to \([n]\) with \(\mathfrak{e}_{n}\) and multiplying a ring ideal by \(\mathfrak{e}\), are inverse to each other. First we prove the following theorem: \emph{If \(\mathfrak{a}\) is any stem ideal coprime to \([n]\) and we put}
\[\mathfrak{D}(\mathfrak{a}, \mathfrak{e}_{n})=\mathfrak{a}_{n},\quad \mathfrak{e}\cdot\mathfrak{a}_{n}=\mathfrak{a}'\tag{8}\]
\emph{then the ideals \(\mathfrak{a}\) and \(\mathfrak{a}'\) are equal.} First, all the numbers of \(\mathfrak{a}_{n}\) are contained in \(\mathfrak{a}\), so all the numbers of \(\mathfrak{e}\cdot\mathfrak{a}_{n}=\mathfrak{a}'\) are as well. On the other hand, for the number \(1\) of the ring we have an equation
\[1=\alpha_{n}+n\gamma\]
where \(\alpha_{n}\) is contained in \(\mathfrak{a}_{n}\) and \(\gamma\) is an integer of the field. For an arbitrary number \(\alpha\) of \(\mathfrak{a}\) it follows that
\[\alpha=\alpha\alpha_{n}+n\gamma\cdot\alpha.\]
The number \(\alpha\alpha_{n}\) is contained in \(\mathfrak{e}\cdot\mathfrak{a}_{n}=\mathfrak{a}'\). The second number \(n\gamma\alpha\) is a number of the ring that occurs in \(\mathfrak{a}\), so it occurs in \(\mathfrak{a}_{n}\) and thus in \(\mathfrak{a}'\) as well. Hence \(\alpha\) too, and therefore every number of \(\mathfrak{a}\), is contained in \(\mathfrak{a}'\). Thus we do indeed have \(\mathfrak{a}=\mathfrak{a}'\).

In addition we have the theorem: \emph{If \(\mathfrak{a}_{n}\) is any ring ideal and we put}
\[\mathfrak{e}\cdot\mathfrak{a}_{n}=\mathfrak{a},\quad \mathfrak{D}(\mathfrak{a}, \mathfrak{e}_{n})=\mathfrak{a}_{n}'\tag{9}\]
\emph{then the ring ideals \(\mathfrak{a}_{n}\) and \(\mathfrak{a}_{n}'\) are equal.} All numbers of \(\mathfrak{a}_{n}\) are numbers of the ring contained in \(\mathfrak{a}\), and are therefore in the intersection \(\mathfrak{a}_{n}'\). \NFolio{FR3}{252}Conversely by property II of \(\mathfrak{a}_{n}\) an arbitrary number \(\alpha_{n}'\) of \(\mathfrak{a}_{n}'\) can be written in the form
\[\alpha_{n}'=\alpha_{n}+n\gamma\]
where \(\alpha_{n}\) is contained in \(\mathfrak{a}_{n}\) and \(\gamma\) denotes an integer of the field. Along with \(\alpha_{n}\) and \(\alpha_{n}'\), \(\alpha_{n}'-\alpha_{n}=n\gamma\) too is contained in \(\mathfrak{a}\), and since \(\mathfrak{a}\) and \([n]\) are coprime, so is \(\gamma\). Hence \(n\gamma\) is contained in the system of numbers \([n]\cdot\mathfrak{a}=[n]\cdot\mathfrak{e}\cdot\mathfrak{a}_{n}\). It consists of the products of all numbers of \([n]\) with all numbers of \(\mathfrak{a}_{n}\) and the sums of such products. By property I of \(\mathfrak{a}_{n}\) the numbers of this system, and thus \(n\gamma\) as well, are contained in \(\mathfrak{a}_{n}\). Along with \(\alpha_{n}\) and \(n\gamma\), \(\alpha_{n}'\) too, and hence every number of \(\mathfrak{a}_{n}'\), is contained in \(\mathfrak{a}_{n}\), so that \(\mathfrak{a}_{n}'=\mathfrak{a}_{n}\).

From these theorems follows the important result: \emph{There is a one-to-one correspondence between the stem ideals \(\mathfrak{a}\) of the quadratic field \(\mathfrak{K}\) coprime to \([n]\) and the ring ideals \(\mathfrak{a}_{n}\) of the \(n\)th ring \(\mathfrak{O}_{n}\) of \(\mathfrak{K}\).}

\Head{\SecKey{2.2-s6}\HeadMark{2.2-h661}{§ 6. Number Rays in a Quadratic Field}§ 6. Number Rays in a Quadratic Field.}
To continue our discussion of ring ideals we must first consider number rays in the field \(\mathfrak{K}\). By a ``number ray'' or simply a ``ray'' of the quadratic field \(\mathfrak{K}\) we mean a system of numbers of the field such that with any two numbers \(\alpha\) and \(\beta\) belonging to the system, both the product \(\alpha\cdot\beta\) and the quotient \(\frac{\alpha}{\beta}\) always occur in the system\Fn{\Sp{Weber} uses the name ``group'' in place of ``ray,'' on the grounds that the numbers of a ray form a group in that they are closed under multiplication. We prefer the name ``ray,'' used by R. \Sp{Fueter} in his ``Synthetische Zahlentheorie'' (Leipzig and Berlin, 1917), since the name ``group'' is not distinctive enough.}. All integers of \(\mathfrak{K}\) coprime to \([n]\), together with all quotients of these numbers, form such a ray, denoted by \(\mathfrak{S}^{(n)}\) or, if \(n\) need not be added, simply by \(\mathfrak{S}\). Likewise all numbers in the \(n\)th ring coprime to \(n\), together with all quotients of these numbers, form a ray which we denote by \(\mathfrak{\longs}^{(n)}\) or simply \(\mathfrak{\longs}\), whose numbers are contained in \(\mathfrak{S}\).

Since each number of \(\mathfrak{O}_{n}\mon{n}\) is congruent to a rational integer, and all rational integers are in \(\mathfrak{O}_{n}\), the integers of \(\mathfrak{\longs}\mon{n}\) split into \(\varphi(n)\) number classes, where \(\varphi(n)\) is the symbol used in the theory of rational numbers for the number of rational integers incongruent \(\mkern-8mu\mon{n}\) and coprime to \(n\). Let a fraction \(\mu\) of \(\mathfrak{\longs}\) admit the two representations
\[\EqKey{en-eq-663-1}\mu=\frac{\alpha}{\beta},\quad \mu=\frac{\alpha'}{\beta'}\tag{1}\]
\NFolio{FR3}{253}as a quotient of integers of \(\mathfrak{\longs}\) coprime to \(n\). Let
\[\alpha\equiv a,\quad \beta\equiv b,\quad \alpha'\equiv a',\quad \beta'\equiv b' \pmod{n}\]
where \(a\), \(b\), \(a'\), \(b'\) are numbers in the sequence \(1\), \(2\), \(3\), \(\cdots\), \(n-1\) coprime to \(n\). If, as usual, \(b^{-1}\) means the number in this sequence satisfying the congruence \(bx\equiv 1 \pmod{n}\), we assign \(\mu\) to the class of \(a\cdot b^{-1}\). \emph{Each number \(\mu\) then belongs to one and only one of the \(\varphi(n)\) number classes.} For if we use the second representation \Go{en-eq-663-1}{(1)} of \(\mu\), then \(\mu\) belongs to the class of \(a'\cdot b'^{-1}\). But from \(\alpha\beta'=\alpha'\beta\) we get
\[ab'\equiv a'b,\quad a\cdot b^{-1}\equiv a'\cdot b'^{-1} \pmod{n}.\]

We can prove the following theorem without difficulty. Two congruences
\[\EqKey{en-eq-664-2}\mu_1\equiv\mu_1',\quad \mu_2\equiv\mu_2' \pmod{n}\tag{2}\]
for numbers of \(\mathfrak{\longs}\) can be multiplied together and divided by one another without giving incorrect results. Let the \(\varphi(n)\) numbers in the sequence \(1\), \(2\), \(3\), \(\cdots\), \(n-1\) that are coprime to \(n\) be denoted by \(r_1=1\), \(r_2\), \(r_3\), \(\cdots\), \(r_{\varphi}\). Let the ray \(\mathfrak{\longs}\) split into the \(\varphi(n)\) classes \(\mathfrak{s}_1\), \(\mathfrak{s}_2\), \(\mathfrak{s}_3\), \(\cdots\), \(\mathfrak{s}_{\varphi}\) represented by the residues \(r\) just listed. Then the following theorem is easily seen: \emph{The system \(\mathfrak{s}_1\) is itself a ray. Multiplying its numbers by \(r_{k}\) gives in the product \(r_{k}\cdot\mathfrak{s}_1\) exactly all the numbers of the system \(\mathfrak{s}_{k}\). Thus in the sum}
\[\EqKey{en-eq-664-3}\mathfrak{\longs}=\mathfrak{s}_1+r_2\cdot\mathfrak{s}_1+r_3\cdot\mathfrak{s}_1+\cdots+r_{\varphi}\cdot\mathfrak{s}_1\tag{3}\]
\emph{we have a symbolic expression for \(\mathfrak{\longs}\)}\Fn{In \Sp{Weber}'s terminology \(\mathfrak{s}_1\) is a ``divisor'' of the group \(\mathfrak{\longs}\), and \Go{en-eq-664-3}{(3)} gives the decomposition of \(\mathfrak{\longs}\) into ``cosets'' corresponding to the divisor \(\mathfrak{s}_1\) of ``index'' \(\varphi\).}.

These considerations extend easily to the ray \(\mathfrak{S}\). The number of classes of integers of the field incongruent \(\mkern-8mu\mon{n}\) and coprime to \(n\) was calculated in \Go{en-eq-106-10}{(10)} on \Go{en-f-FR3-32}{p. 32}. We now call this number \(\psi(n)\), to distinguish it from \(\varphi(n)\). If we again divide the rational prime factors \(p\) of \(n\) into three kinds, according as \((\mathbf{D}, p)=0\), \(+1\), or \(-1\), we find
\[\psi(n)=\varphi(n)\cdot n\prod_{p}\left(1-\frac{(\mathbf{D}, p)}{p}\right).\tag{4}\]
If alongside \(\varphi\) and \(\psi\) we introduce a third symbol \(\chi(n)\) in the sense
\[\EqKey{en-eq-665-5}\chi(n)=n\prod_{p}\left(1-\frac{(\mathbf{D}, p)}{p}\right)\tag{5}\]
then we simply have \(\psi(n)=\varphi(n)\cdot\chi(n)\). If \(\beta\) is coprime to \([n]\), only the numbers in one of the \(\psi(n)\) classes can satisfy the congruence \(\beta\xi\equiv 1 \pmod{n}\). We can again say that this congruence has one and only one solution \(\beta^{-1}\). \emph{Accordingly, just as above, all numbers of \(\mathfrak{S}\) are distributed} into \emph{\(\psi(n)\) number classes.} It is also easy to see that in this extended domain we may multiply and divide two congruences \Go{en-eq-664-2}{(2)} \NFolio{FR3}{254}for numbers \(\mu\) of \(\mathfrak{S}\) without invalidating the result.

It is now easy to see that the number class of \(\mathfrak{S}\) represented by \(1\) gives us precisely the ray \(\mathfrak{s}_1\) again. For let the number \(\mu\) in \Go{en-eq-663-1}{(1)} belong to this number class. Since along with \(\beta\) the conjugate number \(\overline{\beta}\) is coprime to \([n]\), we have in \(\beta\overline{\beta}=b\) a rational integer coprime to \(n\). From
\[\mu=\frac{\alpha}{\beta}=\frac{\alpha\overline{\beta}}{b}\equiv 1,\quad \alpha\overline{\beta}\equiv b \pmod{n}\]
it follows that \(\alpha\overline{\beta}\) is a number of the ring, as is \(b\) by virtue of being a rational integer. Thus \(\mu\) does indeed belong to the ray \(\mathfrak{s}_1\). Conversely, every number of \(\mathfrak{s}_1\) of course belongs to the number class of \(\mathfrak{S}\) represented by \(1\). If we represent the \(\psi(n)\mon{n}\) incongruent number classes coprime to \(n\) by the \(\psi(n)\) integers of the field \(\varrho_1=1\), \(\varrho_2\), \(\varrho_3\), \(\cdots\), \(\varrho_{\psi}\), then by multiplying \(\varrho_{k}\) by all the numbers of \(\mathfrak{s}_1\), we again get all numbers of one class \(\mathfrak{s}_{k}\) of \(\mathfrak{S}\). Thus the whole ray can be written symbolically as the sum of all \(\psi(n)\) classes:
\[\EqKey{en-eq-666-6}\mathfrak{S}=\mathfrak{s}_1+\varrho_2\cdot\mathfrak{s}_1+\varrho_3\cdot\mathfrak{s}_1+\cdots+\varrho_{\psi}\mathfrak{s}_1.\tag{6}\]

At the beginning of the system of residues \(\varrho\) we place the \(\varphi(n)\) rational residues \(\varrho_1=r_1=1\), \(\varrho_2=r_2\), \(\varrho_3=r_3\), \(\cdots\), \(\varrho_{\varphi}=r_{\varphi}\). We call the next representative \(\varrho_{\varphi+1}\) by the name \(\sigma_2\), and may write the next \((\varphi-1)\) in the form of the products \(\varrho_{\varphi+2}=\sigma_2r_2\), \(\varrho_{\varphi+3}=\sigma_2r_3\), \(\cdots\), \(\varrho_{2\varphi}=\sigma_2r_{\varphi}\), since these \(\varphi\) products are incongruent to each other and to the preceding ones. Next we write \(\varrho_{2\varphi+1}=\sigma_3\), form the products \(\sigma_3r_2\), \(\sigma_3r_3\), \(\cdots\), \(\sigma_3r_{\varphi}\), and proceed in the same way. We can therefore take the \(\psi(n)\) representatives \(\varrho\) to be the products
\[\sigma_{i}r_{k},\quad i=1,\ 2,\ 3,\ \cdots,\ \chi,\quad k=1,\ 2,\ 3,\ \cdots,\ \varphi\FnM{en23}.\]\FnT{en23}{The \(\psi\) representatives \(\varrho\), taken \(\mkern-8mu\mon{n}\), form under multiplication a group of order \(\psi\) with the divisor of order \(\varphi\) consisting of \(\varrho_1=r_1=1\), \(\varrho_2=r_2\), \(\cdots\), \(\varrho_{\varphi}=r_{\varphi}\). The text is simply concerned with decomposing the whole group into the \(\chi\) cosets corresponding to this divisor of order \(\varphi\).}The decomposition \Go{en-eq-666-6}{(6)} of the ray \(\mathfrak{S}\) can now be written
\[\begin{aligned} \mathfrak{S}=(\mathfrak{s}_1+r_2\cdot\mathfrak{s}_1+\cdots+r_{\varphi}\cdot\mathfrak{s}_1) & +\sigma_2(\mathfrak{s}_1+r_2\cdot\mathfrak{s}_1+\cdots+r_{\varphi}\cdot\mathfrak{s}_1) \\ & +\cdots+\sigma_{\chi}(\mathfrak{s}_1+r_2\cdot\mathfrak{s}_1+\cdots+r_{\varphi}\cdot\mathfrak{s}_1). \end{aligned}\]
Each expression in parentheses represents the ray \(\mathfrak{\longs}\), so we get the result: \emph{The ray \(\mathfrak{S}=\mathfrak{S}^{(n)}\) can be decomposed into the sum}
\[\EqKey{en-eq-667-7}\mathfrak{S}=\mathfrak{\longs}+\sigma_2\cdot\mathfrak{\longs}+\sigma_3\cdot\mathfrak{\longs}+\cdots+\sigma_{\chi}\cdot\mathfrak{\longs}\tag{7}\]
\emph{where \(\mathfrak{\longs}=\mathfrak{\longs}^{(n)}\) is the ray furnished by the ring \(\mathfrak{O}_{n}\) and \(\chi(n)\) is the number given by \Go{en-eq-665-5}{(5)}.}

\NFolio{FR3}{255}If \(\sigma'\) is any number of the system \(\sigma\cdot\mathfrak{\longs}\), the number systems \(\sigma\cdot\mathfrak{\longs}\) and \(\sigma'\cdot\mathfrak{\longs}\) are equal in the sense that all numbers of each system are contained in the other. Thus in \Go{en-eq-667-7}{(7)} we can replace any number \(\sigma\) by an arbitrary number of the corresponding system \(\sigma\cdot\mathfrak{\longs}\). Now let \(\eta\) be the fundamental unit chosen positive and \(>1\) if \(\mathbf{D}>0\), and let it be \(\eta=-1\), \(i\), or \(\frac{1+i\sqrt{3}}{2}\) according as \(\mathbf{D}\) is \(<-4\), \(=-4\), or \(=-3\). By \(\nu(n)\), or simply \(\nu\), we mean the least positive exponent for which \(\eta^{\nu}\) belongs to the ring \(\mathfrak{O}_{n}\) and hence to the ray \(\mathfrak{\longs}=\mathfrak{\longs}^{(n)}\)\Fn{As a unit, \(\eta\) is always coprime to \(n\).}. For \(\mathbf{D}<-4\), \(\nu(n)\) always equals \(1\). For \(\mathbf{D}=-4\), since \(n>1\), we always have \(\nu(n)=2\), and finally for \(\mathbf{D}=-3\) we have \(\nu(n)=3\). For a positive fundamental number, we establish at first only that \(\nu(n)\) is always a divisor of \(\chi(n)\), which of course also holds for negative fundamental numbers\Fn{Two numbers taken from the systems \(\sigma_{i}\cdot\mathfrak{\longs}\) and \(\sigma_{k}\cdot\mathfrak{\longs}\), when multiplied together, always give a number of a definite third system \(\sigma_{l}\cdot\mathfrak{\longs}\). Under multiplication the \(\chi(n)\) systems form, one can say, an evidently commutative group \(\mathfrak{G}_{\chi}\). The ``period'' of every element of this group is thus a divisor of \(\chi(n)\).}. As soon as we know the fundamental unit of the field we can determine the number \(\nu(n)\) for each \(n\) by direct calculation. For example, in the field \(\left(\mathfrak{R}, \sqrt{7}\right)\) of fundamental number \(\mathbf{D}=28\) we have the fundamental unit \(\eta=8+3\sqrt{7}\). For some low values of \(n\) the corresponding values of \(\chi(n)\) and \(\nu(n)\) are as follows:
\[\begin{array}{c||c|c|c|c|c|c|c|c|c|c|c} \hline\hline n & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 \\ \hline\hline \chi(n) & 2 & 2 & 4 & 6 & 4 & 7 & 8 & 6 & 12 & 12 & 8 \\ \nu(n) & 2 & 1 & 2 & 3 & 2 & 7 & 2 & 3 & 6 & 6 & 2 \end{array}\]
\[\begin{array}{c||c|c|c|c|c|c|c|c|c|c|c} \hline\hline n & 13 & 14 & 15 & 16 & 17 & 18 & 24 & 32 & 48 & 64 & 96 \\ \hline\hline \chi(n) & 14 & 14 & 12 & 16 & 18 & 12 & 16 & 32 & 32 & 64 & 64 \\ \nu(n) & 7 & 14 & 3 & 2 & 3 & 6 & 2 & 4 & 2 & 8 & 4 \end{array}\]

No two of the numbers \(\eta^{0}=1\), \(\eta\), \(\eta^{2}\), \(\cdots\), \(\eta^{\nu-1}\) occur in the same system \(\sigma\cdot\mathfrak{\longs}\), since the quotient of two distinct powers among \(1\), \(\eta\), \(\eta^{2}\), \(\cdots\), \(\eta^{\nu-1}\) is not contained in \(\mathfrak{\longs}\). Suppose the \(\nu\) systems \(\sigma\cdot\mathfrak{\longs}\) containing these powers of \(\eta\) are placed first in \Go{en-eq-667-7}{(7)}. We can then write the systems as follows:
\[\mathfrak{\longs},\quad \eta\cdot\mathfrak{\longs},\quad \eta^{2}\cdot\mathfrak{\longs},\quad \cdots,\quad \eta^{\nu-1}\cdot\mathfrak{\longs}.\]
We use the new symbol \(\tau_2\) for \(\sigma_{\nu+1}\) and note that none of the numbers \(\tau_2\), \(\tau_2\eta\), \(\tau_2\eta^{2}\), \(\cdots\), \(\tau_2\eta^{\nu-1}\) belongs to the first \(\nu\) systems \(\mathfrak{\longs}\), \(\eta\cdot\mathfrak{\longs}\), \(\eta^{2}\cdot\mathfrak{\longs}\), \(\cdots\), \(\eta^{\nu-1}\cdot\mathfrak{\longs}\), and that no two are contained in the same \NFolio{FR3}{256}system \(\sigma\cdot\mathfrak{\longs}\). Thus we may put the systems \(\tau_2\cdot\mathfrak{\longs}\), \(\tau_2\eta\cdot\mathfrak{\longs}\), \(\tau_2\eta^{2}\mathfrak{\longs}\), \(\cdots\), \(\tau_2\eta^{\nu-1}\mathfrak{\longs}\) next. Continuing in this way we can give equation \Go{en-eq-667-7}{(7)} the form
\[\left\{\begin{gathered} \mathfrak{S}=(\mathfrak{\longs}+\eta\cdot\mathfrak{\longs}+\cdots+\eta^{\nu-1}\mathfrak{\longs}) \\ +\tau_2(\mathfrak{\longs}+\eta\cdot\mathfrak{\longs}+\cdots+\eta^{\nu-1}\cdot\mathfrak{\longs})+\cdots+\tau_{\lambda\chi}(\mathfrak{\longs}+\eta\cdot\mathfrak{\longs}+\cdots+\eta^{\nu-1}\cdot\mathfrak{\longs}), \end{gathered}\right.\tag{8}\]
where, for brevity, we write \(\lambda\) for \(1/\nu\). Now the system of numbers in parentheses on the right is again a number ray, which we will denote by \(\mathfrak{t}\). We can therefore record the theorem: \emph{The ray \(\mathfrak{S}\) can be decomposed, according to the ray \(\mathfrak{t}\), into a sum of \(\lambda\chi\) terms:}
\[\mathfrak{S}=\mathfrak{t}+\tau_2\cdot\mathfrak{t}+\tau_3\cdot\mathfrak{t}+\cdots+\tau_{\lambda\chi}\cdot\mathfrak{t}\tag{9}\]
\emph{where \(\lambda\) is the reciprocal of the least positive exponent \(\nu\) for which \(\eta^{\nu}\) belongs to the ring \(\mathfrak{O}_{n}\). Thus in particular, for imaginary fields \(\mathfrak{K}\) we have \(\lambda=1\) in general, \(\lambda=\frac{1}{2}\) for \(\mathbf{D}=-4\), and finally \(\lambda=\frac{1}{3}\) for \(\mathbf{D}=-3\).}

\Head{\SecKey{2.2-s7}\HeadMark{2.2-h670}{§ 7. Decomposition of Ideal Classes in the nth Ring}§ 7. Decomposition of Ideal Classes in the \(n\)th Ring.}
The considerations that follow concern integral ideals of the field \(\mathfrak{K}\). By \Go{en-f-FR3-126}{p. 126} two such ideals \(\mathfrak{a}\) and \(\mathfrak{b}\) are equivalent \((\mathfrak{a}\sim\mathfrak{b})\) if and only if there is a number \(\mu\) of the field such that multiplying the numbers of \(\mathfrak{a}\) by \(\mu\) gives precisely all numbers of \(\mathfrak{b}\), which we express by the equation \(\mathfrak{b}=\mu\cdot\mathfrak{a}\). We collected equivalent ideals into an ``ideal class'' \(\mathbf{K}\) and denoted the finite number of ideal classes in our field \(\mathfrak{K}\) of fundamental number \(\mathbf{D}\) by \(h(\mathbf{D})\). As before, let \(n\) be a rational integer \(>1\). In every ideal class \(\mathbf{K}\) there are ideals coprime to \(n\). For if \(\mathfrak{c}\) is any ideal of the class \(\mathbf{K}^{-1}\) inverse to \(\mathbf{K}\) (cf. \Go{en-f-FR3-127}{p. 127}), by a theorem stated on \Go{en-f-FR3-22}{p. 22} we can find an ideal \(\mathfrak{a}\) coprime to \(n\) which gives a principal ideal in \(\mathfrak{a}\cdot\mathfrak{c}\). This ideal \(\mathfrak{a}\) belongs to the class \(\mathbf{K}\).

\emph{If \(\mathfrak{a}\sim\mathfrak{b}\), the number \(\mu\) of the field in the equation \(\mathfrak{b}=\mu\cdot\mathfrak{a}\) is uniquely determined up to multiplication by a unit \(\varepsilon\).} For suppose the equations \(\mathfrak{b}=\mu\cdot\mathfrak{a}\) and \(\mathfrak{b}=\mu'\cdot\mathfrak{a}\) hold, and \(\mu\) and \(\mu'\) can be written as quotients of integers of \(\mathfrak{K}\) as follows:
\[\EqKey{en-eq-672-1}\mu=\frac{\alpha}{\beta},\quad \mu'=\frac{\alpha'}{\beta'}.\tag{1}\]
Then we get the equations
\[\EqKey{en-eq-672-2}\left\{\begin{aligned}{} [\beta]\cdot\mathfrak{b} & =[\alpha]\cdot\mathfrak{a}, & [\beta']\cdot\mathfrak{b} & =[\alpha']\cdot\mathfrak{a}, \\{} [\beta\beta']\cdot\mathfrak{b} & =[\alpha\beta']\cdot\mathfrak{a}, & [\beta\beta']\cdot\mathfrak{b} & =[\alpha'\beta]\cdot\mathfrak{a}, \end{aligned}\right.\tag{2}\]
from which \([\alpha\beta']=[\alpha'\beta]\), \(\alpha'\beta=\varepsilon\cdot\alpha\beta'\) follow, with \(\varepsilon\) a unit. This proves the assertion about \(\mu\).

From \Go{en-eq-672-2}{(2)} we further get the theorem: \emph{If one of the two equivalent ideals \(\mathfrak{a}\) and \(\mathfrak{b}=\mu\cdot\mathfrak{a}\) is coprime to \(n\) and \(\mu\) belongs to the ray \(\mathfrak{S}^{(n)}\), then the other ideal is coprime to \(n\) as well.} For example, let \(\mathfrak{a}\) be coprime \NFolio{FR3}{257}to \(n\). Since \(\mu\) can be written in the form \Go{en-eq-672-1}{(1)} with \(\alpha\) coprime to \(n\), \([\alpha]\cdot\mathfrak{a}\) is coprime to \(n\), so by \Go{en-eq-672-2}{(2)}, \([\beta]\cdot\mathfrak{b}\) is as well, and hence so is \(\mathfrak{b}\). The next theorem follows this one: \emph{If the two equivalent ideals \(\mathfrak{a}\) and \(\mathfrak{b}=\mu\cdot\mathfrak{a}\) are coprime to \(n\), then \(\mu\) belongs to the ray \(\mathfrak{S}^{(n)}\).} For if \(\mathbf{K}\) is the class of \(\mathfrak{a}\) and \(\mathfrak{b}\), and \(\mathfrak{c}\) is an ideal coprime to \(n\) of the class \(\mathbf{K}^{-1}\) inverse to \(\mathbf{K}\), it follows that
\[\mathfrak{b}\cdot\mathfrak{c}=\mu\cdot\mathfrak{a}\cdot\mathfrak{c}.\]
Now \(\mathfrak{b}\cdot\mathfrak{c}\) and \(\mathfrak{a}\cdot\mathfrak{c}\) are principal ideals coprime to \(n\):
\[\mathfrak{b}\cdot\mathfrak{c}=[\alpha],\quad \mathfrak{a}\cdot\mathfrak{c}=[\beta]\]
and so \(\alpha\) and \(\beta\) are integers coprime to \(n\). But from
\[[\alpha]=\mu\cdot[\beta],\quad [\alpha]=[\mu\cdot\beta]\]
we get \(\mu\beta=\varepsilon\cdot\alpha\), where \(\varepsilon\) is a unit. Thus \(\mu\) belongs to the ray \(\mathfrak{S}^{(n)}\).

Two ideals \(\mathfrak{a}\) and \(\mathfrak{b}=\mu\cdot\mathfrak{a}\) coprime to \(n\) and drawn from one of the \(h(\mathbf{D})\) classes \(\mathbf{K}\) are to be called ``equivalent in the ring \(\mathfrak{O}_{n}\)'' if and only if the factor \(\mu\) belongs to the ray \(\mathfrak{t}\), that is, if it is associated with a number of the ray \(\mathfrak{\longs}\). The numbers \(\tau_1=1\), \(\tau_2\), \(\tau_3\), \(\cdots\), \(\tau_{\lambda\chi}\) of the field are \emph{integers}, as we see from \Go{en-2.2-s6}{§ 6}. So in
\[\EqKey{en-eq-674-3}\mathfrak{a}_1=\mathfrak{a},\quad \mathfrak{a}_2=\tau_2\cdot\mathfrak{a},\quad \mathfrak{a}_3=\tau_3\cdot\mathfrak{a},\quad \cdots,\quad \mathfrak{a}_{\lambda\chi}=\tau_{\lambda\chi}\cdot\mathfrak{a}\tag{3}\]
we have a system of \(\lambda(n)\chi(n)\) ideals of the class \(\mathbf{K}\), \emph{no two of which, however, are equivalent in the ring \(\mathfrak{O}_{n}\).} For if \(i\) and \(k\) are two distinct indices, then
\[\mathfrak{a}_{i}=\frac{\tau_{i}}{\tau_{k}}\cdot\mathfrak{a}_{k}\]
where the multiplier of \(\mathfrak{a}_{k}\) on the right does not belong to the ray \(\mathfrak{t}\). The multiplier \(\mu\) in \(\mathfrak{b}=\mu\cdot\mathfrak{a}\) belongs to one and only one of the particular systems \(\tau_1\cdot\mathfrak{t}=\mathfrak{t}\), \(\tau_2\cdot\mathfrak{t}\), \(\cdots\), \(\tau_{\lambda\chi}\cdot\mathfrak{t}\). Thus the ideal \(\mathfrak{b}\) coprime to \(n\) in the class \(\mathbf{K}\) is always ``equivalent in the ring \(\mathfrak{O}_{n}\)'' to one and only one of the \(\lambda\chi\) ideals \Go{en-eq-674-3}{(3)}.

Thus if we collect all ideals of \(\mathfrak{K}\) that are equivalent in the ring \(\mathfrak{O}_{n}\) into a ``subclass,'' each ideal class \(\mathbf{K}\) splits into \(\lambda\chi\) such subclasses. We record the theorem: \emph{Corresponding to the \(n\)th ring, all integral ideals of the field \(\mathfrak{K}\) form}
\[\EqKey{en-eq-675-4}h(D)=h(\mathbf{D})\cdot\lambda(n)\cdot n\prod_{p}\left(1-\frac{(\mathbf{D}, p)}{p}\right)\tag{4}\]
\emph{``subclasses,'' where \(D=n^{2}\mathbf{D}\) denotes the discriminant of the ring and \(\lambda(n)\) is the reciprocal of the least positive exponent \(\nu\) for which \(\eta^{\nu}\) belongs to the ray \(\mathfrak{\longs}^{(n)}\) and hence to the ring \(\mathfrak{O}_{n}\).}

\Head{\SecKey{2.2-s8}\HeadMark{2.2-h676}{§ 8. Multiplication and Equivalence of Ring Ideals}§ 8. Multiplication and Equivalence of Ring Ideals.}
We define the ``product'' \(\mathfrak{a}_{n}\cdot\mathfrak{b}_{n}\) of two ring ideals \(\mathfrak{a}_{n}\) and \(\mathfrak{b}_{n}\) of the \(n\)th ring \(\mathfrak{O}_{n}\) explicitly as the system of all numbers \emph{that are either} \NFolio{FR3}{258}\emph{products of a number of \(\mathfrak{a}_{n}\) and a number of \(\mathfrak{b}_{n}\) or sums of such products}\Fn{Note that multiplication of stem ideals can be defined explicitly in the same way.}. Such a product again has properties I and II (cf. \Go{en-f-FR3-250}{p. 250}) of a ring ideal. Property I is immediate for the product \(\mathfrak{a}_{n}\cdot\mathfrak{b}_{n}\). To establish property II for the product \(\mathfrak{a}_{n}\cdot\mathfrak{b}_{n}\), note that precisely by property II of \(\mathfrak{a}_{n}\) we can express an arbitrary number \(\omega\) of the ring as the sum of a number \(\alpha\) of \(\mathfrak{a}_{n}\) and a number \(n\cdot\gamma\) of \([n]\). For the same reason we can write the number \(1\) of the ring as the sum of a number \(\beta\) of \(\mathfrak{b}_{n}\) and a number \(n\cdot\gamma'\) of \([n]\):
\[\omega=\alpha+n\gamma,\quad 1=\beta+n\gamma'.\tag{1}\]
On multiplying the two equations we get
\[\omega=\alpha\beta+n\delta,\quad \delta=\alpha\gamma'+\beta\gamma+n\gamma\gamma'\tag{2}\]
so that the arbitrary number \(\omega\) of the ring can indeed again be expressed as the sum of a number \(\alpha\beta\) of \(\mathfrak{a}_{n}\cdot\mathfrak{b}_{n}\) and a number \(n\cdot\delta\) of \([n]\). \emph{The product of two ring ideals \(\mathfrak{a}_{n}\) and \(\mathfrak{b}_{n}\) is thus again a ring ideal \(\mathfrak{c}_{n}=\mathfrak{a}_{n}\cdot\mathfrak{b}_{n}\).} The commutative and associative laws again hold for multiplication of ring ideals, directly because they hold for multiplication of the numbers themselves.

The following theorem connects multiplication of ring ideals with multiplication of stem ideals: \emph{If \(\mathfrak{a}=\mathfrak{e}\cdot\mathfrak{a}_{n}\) and \(\mathfrak{b}=\mathfrak{e}\cdot\mathfrak{b}_{n}\) are the stem ideals corresponding to the ring ideals \(\mathfrak{a}_{n}\) and \(\mathfrak{b}_{n}\), then the stem ideal \(\mathfrak{e}\cdot\mathfrak{c}_{n}\) corresponding to the ring ideal \(\mathfrak{c}_{n}=\mathfrak{a}_{n}\cdot\mathfrak{b}_{n}\) is the product \(\mathfrak{c}\) of the two stem ideals \(\mathfrak{a}\) and \(\mathfrak{b}\).} First, every number of \(\mathfrak{c}_{n}\) and therefore also of \(\mathfrak{e}\cdot\mathfrak{c}_{n}\) is evidently contained in \(\mathfrak{c}=\mathfrak{a}\cdot\mathfrak{b}\). Conversely, by the form \Go{en-eq-657-7}{(7)} on \Go{en-f-FR3-251}{p. 251} of the numbers of \(\mathfrak{a}=\mathfrak{e}\cdot\mathfrak{a}_{n}\) and the corresponding form of the numbers of \(\mathfrak{b}=\mathfrak{e}\cdot\mathfrak{b}_{n}\), every number of \(\mathfrak{a}\cdot\mathfrak{b}=\mathfrak{c}\) is a sum of terms, each a product of an integer of the field, a number of \(\mathfrak{a}_{n}\), and a number of \(\mathfrak{b}_{n}\). Thus every number of \(\mathfrak{c}\) is contained in \(\mathfrak{e}\cdot(\mathfrak{a}_{n}\cdot\mathfrak{b}_{n})=\mathfrak{e}\cdot\mathfrak{c}_{n}\) as well. Since the stem ideals coprime to \(n\) and the ring ideals of the \(n\)th ring correspond uniquely, the converse of the preceding theorem also holds: \emph{If \(\mathfrak{a}\) and \(\mathfrak{b}\) are any stem ideals coprime to \(n\) and the corresponding ring ideals in \(\mathfrak{O}_{n}\) are \(\mathfrak{a}_{n}=\mathfrak{D}(\mathfrak{a}, \mathfrak{e}_{n})\) and \(\mathfrak{b}_{n}=\mathfrak{D}(\mathfrak{b}, \mathfrak{e}_{n})\), then the ring ideal \(\mathfrak{c}_{n}=\mathfrak{D}(\mathfrak{c}, \mathfrak{e}_{n})\) corresponding to the stem ideal \(\mathfrak{c}=\mathfrak{a}\cdot\mathfrak{b}\), which is likewise coprime to \(n\), is the product \(\mathfrak{a}_{n}\cdot\mathfrak{b}_{n}\) of \(\mathfrak{a}_{n}\) and \(\mathfrak{b}_{n}\).}

In defining equivalence of ring ideals, we must allow only numbers of the ray \(\mathfrak{\longs}^{(n)}\) as multipliers \(\mu\), since the product of \(\mu\) and a ring ideal must again consist solely of numbers of the ring. \emph{Two ring ideals \(\mathfrak{a}_{n}\) and \(\mathfrak{b}_{n}\) of the \(n\)th ring \(\mathfrak{O}_{n}\) are to be called equivalent if there is a number \(\mu\) in the ray \(\mathfrak{\longs}^{(n)}\) such that the numbers of \(\mathfrak{a}_{n}\), multiplied by \(\mu\), give precisely all numbers of \(\mathfrak{b}_{n}\).} We \NFolio{FR3}{259}again express this condition by \(\mathfrak{b}_{n}=\mu\cdot\mathfrak{a}_{n}\). The relation of equivalence is of course reciprocal, since along with \(\mu\) the number \(\mu^{-1}\) is contained in \(\mathfrak{\longs}^{(n)}\) as well. We use the formula \(\mathfrak{a}_{n}\sim\mathfrak{b}_{n}\) as before to denote the equivalence of \(\mathfrak{a}_{n}\) and \(\mathfrak{b}_{n}\). The numbers of the ray \(\mathfrak{\longs}^{(n)}\) are also closed under division, from which we easily infer \emph{that two ring ideals equivalent to a third are also equivalent to one another.} We combine all ring ideals that are equivalent to one another into a ``ring ideal class'' of the \(n\)th ring, which we denote by \(\mathbf{K}^{(n)}\) or, if the superscript can be dispensed with, by \(\mathbf{K}\). All the numbers of the \(n\)th ring form the ``unit ideal of the \(n\)th ring'' \(\mathfrak{e}_{n}\). The ring ideals equivalent to \(\mathfrak{e}_{n}\) form the ``principal class of the \(n\)th ring'' and are called the ``principal ideals of the \(n\)th ring.''

We now have the important theorem: \emph{The two ring ideals \(\mathfrak{a}_{n}\) and \(\mathfrak{b}_{n}\) are equivalent if and only if the corresponding stem ideals \(\mathfrak{a}=\mathfrak{e}\cdot\mathfrak{a}_{n}\) and \(\mathfrak{b}=\mathfrak{e}\cdot\mathfrak{b}_{n}\) are ``equivalent in the ring \(\mathfrak{O}_{n}\).''} For if this condition holds then, since the product of \(\mathfrak{a}\) and a unit \(\varepsilon\) is again equal to \(\mathfrak{a}\), there is a number \(\mu\) of the ray \(\mathfrak{\longs}^{(n)}\) for which \(\mathfrak{b}=\mu\cdot\mathfrak{a}\). For \(\mu\) we have a representation \(\mu=\frac{\alpha}{\beta}\) with numbers \(\alpha\), \(\beta\) of the ring coprime to \(n\). Along with \(\beta\) its conjugate \(\overline{\beta}\) is coprime to \(n\), so that \(\beta\cdot\overline{\beta}\) is a rational integer coprime to \(n\). Every number of the system
\[\mu\cdot\mathfrak{a}_{n}=\frac{\alpha}{\beta}\cdot\mathfrak{a}_{n}=\frac{\alpha\overline{\beta}}{\beta\overline{\beta}}\cdot\mathfrak{a}_{n}\tag{3}\]
is contained in the ideal \(\mathfrak{b}\) and hence is an integer. When multiplied by the number \(\beta\overline{\beta}\) coprime to \(n\), each of these numbers gives a number of \(\alpha\overline{\beta}\cdot\mathfrak{a}_{n}\) and hence a number of the ring, so it itself already belongs to the \(n\)th ring\Fn{If for a moment we use \(\beta\) in the sense of \Go{en-eq-611-6}{(6)} on \Go{en-f-FR3-233}{p. 233}, the numbers of the ring are given in the form \((e_0+e_1n\beta)\) with arbitrary rational integers \(e\). If dividing such a number by a rational integer \(b\) coprime to \(n\) is to give an \emph{integer} of the field as quotient, then \(e_0\) and \(e_1\) themselves must be divisible by \(b\), which proves the last assertion.}. Since in addition all numbers of \(\mu\cdot\mathfrak{a}_{n}\) are contained in \(\mathfrak{b}\), they are all in the intersection \(\mathfrak{b}_{n}=\mathfrak{D}(\mathfrak{b}, \mathfrak{e}_{n})\). In exactly the same way we show that every number of \(\mu^{-1}\cdot\mathfrak{b}_{n}\) is contained in \(\mathfrak{a}_{n}\), so that every number of \(\mathfrak{b}_{n}\) is in \(\mu\cdot\mathfrak{a}_{n}\). Thus we do indeed have \(\mathfrak{b}_{n}=\mu\cdot\mathfrak{a}_{n}\). Conversely from \(\mathfrak{b}_{n}=\mu\cdot\mathfrak{a}_{n}\) it follows directly that
\[\mathfrak{e}\cdot\mathfrak{b}_{n}=\mathfrak{e}\cdot(\mu\cdot\mathfrak{a}_{n})=\mu\cdot(\mathfrak{e}\cdot\mathfrak{a}_{n})\tag{4}\]
so that the equivalence \(\mathfrak{a}_{n}\sim\mathfrak{b}_{n}\) implies ``equivalence in the ring \(\mathfrak{O}_{n}\)'' for the stem ideals \(\mathfrak{a}\) and \(\mathfrak{b}\). This proves the theorem stated. From this theorem and the unique correspondence of the ring ideals and the stem ideals coprime to \(n\), by \Go{en-eq-675-4}{(4)} on \Go{en-f-FR3-257}{p. 257} we get the further \NFolio{FR3}{260}theorem: \emph{The number \(h(D)\) of ring ideal classes in the \(n\)th ring of the field \(\mathfrak{K}\) is given by}
\[\EqKey{en-eq-680-5}h(D)=h(\mathbf{D})\cdot\lambda(n)\cdot n\prod_{p}\left(1-\frac{(\mathbf{D}, p)}{p}\right)\tag{5}\]
\emph{where \(h(\mathbf{D})\) is the class number of the stem ideals in \(\mathfrak{K}\) and we refer to} \Go{en-f-FR3-253}{pp. 253} ff. \emph{for the definitions of the other factors on the right of \Go{en-eq-680-5}{(5)}.}

The composition of ring ideal classes works in much the same way as for the classes of stem ideals of the field \(\mathfrak{K}\) (cf. \Go{en-f-FR3-128}{p. 128}). First we have the fundamental theorem: \emph{If the equivalences \(\mathfrak{a}_{n}\sim\mathfrak{b}_{n}\) and \(\mathfrak{a}_{n}'\sim\mathfrak{b}_{n}'\) hold, that is, if \(\mathfrak{a}_{n}\) and \(\mathfrak{b}_n\) are equivalent, and likewise \(\mathfrak{a}_{n}'\) and \(\mathfrak{b}_{n}'\), then \(\mathfrak{a}_{n}\cdot\mathfrak{a}_{n}'\sim\mathfrak{b}_{n}\cdot\mathfrak{b}_{n}'\) also holds, that is, the products \(\mathfrak{a}_{n}\cdot\mathfrak{a}_{n}'\) and \(\mathfrak{b}_{n}\cdot\mathfrak{b}_{n}'\) are also equivalent.} For by hypothesis we have two equations \(\mathfrak{b}_{n}=\mu\cdot\mathfrak{a}_{n}\) and \(\mathfrak{b}_{n}'=\mu'\cdot\mathfrak{a}_{n}'\) with numbers \(\mu\) and \(\mu'\) of the ray \(\mathfrak{\longs}^{(n)}\). Multiplication readily gives
\[\mathfrak{b}_{n}\cdot\mathfrak{b}_{n}'=(\mu\cdot\mathfrak{a}_{n})\cdot(\mu'\cdot\mathfrak{a}_{n}')=(\mu\cdot\mu')\cdot(\mathfrak{a}_{n}\cdot\mathfrak{a}_{n}').\tag{6}\]
Since \(\mu\cdot\mu'\) belongs to the ray \(\mathfrak{\longs}\) along with \(\mu\) and \(\mu'\), \(\mathfrak{a}_{n}\cdot\mathfrak{a}_{n}'\) and \(\mathfrak{b}_{n}\cdot\mathfrak{b}_{n}'\) are equivalent as well. Thus multiplying any ring ideal from a first class \(\mathbf{K}_1\) by any from a second class \(\mathbf{K}_2\) always gives a ring ideal of a particular third class \(\mathbf{K}_3\) depending only on \(\mathbf{K}_1\) and \(\mathbf{K}_2\), and in this sense we again call it the ``product'' \(\mathbf{K}_1\cdot\mathbf{K}_2\) of the first two classes. We can therefore again speak of the ``composition'' or ``multiplication'' of classes. This multiplication obeys the commutative and associative laws because these laws hold for products of ideals. Since \(\mathfrak{e}_{n}\cdot\mathfrak{a}_{n}=\mathfrak{a}_{n}\), in the multiplication of ring ideal classes the principal class again plays the role of the identity.

We also readily show \emph{that for every ring class there is an ``inverse'' class which, multiplied by that class, gives the principal class of the \(n\)th ring.} For if \(\mathfrak{a}_{n}\) is any ring ideal and \(\mathfrak{a}=\mathfrak{e}\cdot\mathfrak{a}_{n}\) the corresponding stem ideal coprime to \(n\), there is a stem ideal \(\mathfrak{b}'\), likewise coprime to \(n\), such that \(\mathfrak{a}\cdot\mathfrak{b}'=[\gamma]\) is a principal ideal in the stem. The number \(\gamma\), coprime to \(n\), belongs to one of the \(\psi(n)\) classes of integers of \(\mathfrak{K}\) coprime to \(n\). By \Go{en-f-FR3-254}{p. 254} we can choose an integer \(\delta\) of the field such that \(\mu=\gamma\cdot\delta\) belongs to the system of numbers there denoted by \(\mathfrak{s}_1\) and so also occurs in the ray \(\mathfrak{\longs}^{(n)}\). If we multiply \(\mathfrak{a}\cdot\mathfrak{b}'=[\gamma]\) by \(\delta\) and put \(\delta\cdot\mathfrak{b}'=\mathfrak{b}\), we get \(\mathfrak{a}\cdot\mathfrak{b}=[\mu]\). For the corresponding ring ideals we have
\[\mathfrak{a}_{n}\cdot\mathfrak{b}_{n}=[\mu]_{n}\tag{7}\]
where the ideal on the right consists of all numbers of the ring divisible by \(\mu\). Since \(\mu\) is coprime to \(n\), by the last footnote this ideal consists simply of all the numbers of the system \(\mu\cdot\mathfrak{e}_{n}\), so it is a principal ideal of the \(n\)th ring. Thus for every ring ideal \(\mathfrak{a}_{n}\) there is a \NFolio{FR3}{261}ring ideal \(\mathfrak{b}_{n}\) such that \(\mathfrak{a}_{n}\cdot\mathfrak{b}_{n}\) is a principal ideal of the \(n\)th ring. This proves the last assertion.

We have now established the following fact: \emph{Under composition the \(h(D)\) ring ideal classes of the \(n\)th ring of the field \(\mathfrak{K}\) of fundamental number \(\mathbf{D}\) form a commutative group \(\mathfrak{G}_{h(D)}\) of order \(h(D)\) that we may call the ``composition group'' of the ring ideal classes.} We need only note that group property III in \GoV{I}{en-f-FR1-268}{I, 268} is a simple consequence of the existence of an inverse class for every class. On \Go{en-f-FR3-256}{pp. 256} ff. we decomposed the principal class of the stem ideals into \(\lambda(n)\chi(n)=\nu^{-1}\cdot\chi\) ``subclasses.'' \emph{The \(\lambda\cdot\chi\) ring ideal classes corresponding to these subclasses form a normal divisor \(\mathfrak{G}_{\lambda\chi}\) of the group \(\mathfrak{G}_{h(D)}\), whose complementary group is isomorphic to the ``composition group of the stem ideals'' \(\mathfrak{G}_{h(\mathbf{D})}\).} This follows simply from the fact established above that multiplication of the ring ideals exactly parallels that of the corresponding stem ideals. Thus between the two groups \(\mathfrak{G}_{h(\mathbf{D})}\) and \(\mathfrak{G}_{h(D)}\) there is a \(1\)-to-\(\lambda\chi\) isomorphism.

\selectlanguage{english}\frenchspacing
\UnitStart{2.3}{PART TWO, CHAPTER 3}{2.3. Quadratic Forms}
\Source{Braunschweig: Vieweg, 1928, pp.~261--291}
\PaperTitle{Chapter Three.\NL Quadratic Forms.}
\Head{\SecKey{2.3-s1}\HeadMark{2.3-h684}{§ 1. Bases of Ideals and Their Geometric Interpretation}§ 1. Bases of Ideals and Their Geometric Interpretation.}
Let the quadratic field of fundamental number \(\mathbf{D}\) be given. By \(n\) we now mean a positive rational integer including the number \(n=1\), so we also take the whole system of integers of the field as the ``first ring'' \(\mathfrak{O}_1\), which may then also be called the ``unit ideal'' \(\mathfrak{e}_1=\mathfrak{e}\) of \(\mathfrak{K}\). We consider an individual ring \(\mathfrak{O}_{n}\) and again denote the ring discriminant by \(D\), so that \(D=n^{2}\cdot\mathbf{D}\). Let \(\mathfrak{a}\) be an arbitrary ideal of the \(n\)th ring. We first record the theorem: \emph{The ideal \(\mathfrak{a}\) has a ``basis'' \(\omega_1\), \(\omega_2\) in the sense that every number \(\alpha\) of \(\mathfrak{a}\) can be written in one and only one way in the form}
\[\EqKey{en-eq-685-1}\alpha=e_1\omega_1+e_2\omega_2\tag{1}\]
\emph{with rational integers \(e_1\), \(e_2\), and conversely every such number \Go{en-eq-685-1}{(1)} is contained in \(\mathfrak{a}\).} For ideals of the first ring \(\mathfrak{O}_1\), that is, for stem ideals, this is already clear from the general theorems on bases of ideals (cf. \Go{en-f-FR3-23}{pp. 23} ff.). But we can also prove it at once for \(n>1\) by carrying over the earlier argument. The existence of a ``basis of the ring'' was established on p. 250. As on \Go{en-f-FR3-16}{p. 16}, it follows that there are two numbers of the ideal \(\mathfrak{a}\) linearly independent over the rational field. Any such pair \(\omega_1\), \(\omega_2\) of \(\mathfrak{a}\) with the least absolute value of its nonzero discriminant then gives a basis of the ideal.

\NFolio{FR3}{262}As on \Go{en-f-FR3-12}{p. 12}, it further follows that \emph{if \(\omega_1\), \(\omega_2\) and \(\omega_1'\), \(\omega_2'\) are two bases of the ideal \(\mathfrak{a}\), we have the equations}
\[\EqKey{en-eq-686-2}\omega_1'=\alpha\omega_1+\beta\omega_2,\quad \omega_2'=\gamma\omega_1+\delta\omega_2\tag{2}\]
\emph{with rational integers \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) of determinant \(\pm 1\), and every pair \(\omega_1'\), \(\omega_2'\) reached in this way from a first pair \(\omega_1\), \(\omega_2\) is again a basis of the ideal.} By \GoV{II}{en-f-FR2-78}{II, 78} the substitutions \Go{en-eq-686-2}{(2)} of determinant \(+1\) form the ``homogeneous modular group'' \(\mathfrak{G}\). So we are simply dealing with \emph{the homogeneous modular group extended by the substitutions \Go{en-eq-686-2}{(2)} of determinant \(-1\)}, in which the original group \(\mathfrak{G}\) is a normal divisor of index \(2\).

First let an \emph{imaginary} quadratic field \(\mathfrak{K}\) be given, so that \(\mathbf{D}<0\). The quotient of the two numbers \(\omega_1\), \(\omega_2\) of a basis of \(\mathfrak{a}\), which we denote by \(\omega\),
\[\omega=\frac{\omega_1}{\omega_2}\tag{3}\]
and which we will call a ``basis ratio'' of the ideal \(\mathfrak{a}\), is then a \emph{complex} number. If necessary we can change the sign of \(\omega_1\) so that \(\omega\) is a complex number with \emph{positive} imaginary part. When convenient we call a basis chosen in this way ``positive,'' and the corresponding \(\omega\) a ``positive basis ratio.'' For the geometric interpretation of \(\omega\) we use the ``positive \(\omega\) half-plane'' and the network of pairs of triangles of the modular group \(\mathfrak{G}\) covering it, as developed in \GoV{II}{en-f-FR2-79}{II, 79}. \emph{In the case \(\mathbf{D}<0\), all the positive basis ratios \(\omega\) of an ideal \(\mathfrak{a}\) of the \(n\)th ring form exactly one system of points equivalent under the modular group \(\mathfrak{G}\) in the network of triangle pairs of the \(\omega\) half-plane.} If \(\mathfrak{b}\) is any ideal equivalent to \(\mathfrak{a}\), so that \(\mathfrak{b}=\mu\cdot\mathfrak{a}\), where \(\mu\) is a number of the ray \(\mathfrak{\longs}^{(n)}\), then \(\mu\omega_1\), \(\mu\omega_2\) give us a basis of \(\mathfrak{b}\). Accordingly the ideal \(\mathfrak{b}\) has the same system of basis ratios \(\omega\), \emph{so that the system just described of points in the \(\omega\) half-plane equivalent under the modular group \(\mathfrak{G}\) belongs to the whole ideal class \(\mathbf{K}\) of \(\mathfrak{a}\).}

If, second, \(\mathfrak{K}\) is \emph{real}, so that \(\mathbf{D}>0\), then \(\omega_1\), \(\omega_2\) and hence the basis ratio \(\omega\) are real. The number \(\overline{\omega}\) conjugate to \(\omega\) is also real and different from \(\omega\), since \(\omega_1\), \(\omega_2\) are linearly independent over the rational field. To the basis ratio \(\omega\) we now assign the semicircle in the positive half-plane joining the real points \(\omega\) and \(\overline{\omega}\) and perpendicular to the real \(\omega\) axis, and mark it with an arrow pointing from \(\overline{\omega}\) to \(\omega\). The basis \(-\omega_1\), \(\omega_2\) of \(\mathfrak{a}\) then corresponds to a semicircle obtained from the first semicircle, arrow direction included, by reflection of the \(\omega\) half-plane in the imaginary axis, denoted by \(\overline{U}\) in \GoV{II}{en-f-FR2-80}{II, 80}. The basis \(\overline{\omega}_1\), \(\overline{\omega}_2\) of the ideal \(\overline{\mathfrak{a}}\) conjugate to \(\mathfrak{a}\) corresponds again to that first semicircle, but with its arrow pointing in the opposite direction. Passing to an ideal \(\mathfrak{b}\) equivalent to \(\mathfrak{a}\) works just as above. We at once record the \NFolio{FR3}{263}theorem: \emph{In a real quadratic field \(\mathfrak{K}\) a certain system of directed semicircles corresponds to each ideal class of the \(n\)th ring, and its semicircles are all equivalent under the modular group \(\overline{\mathfrak{G}}\) extended by reflections} (cf. \GoV{II}{en-f-FR2-78}{II, 78}). \emph{Reversing the arrow on the semicircles means passing from the class \(\mathbf{K}\) to the conjugate class \(\overline{\mathbf{K}}\).}

From here on we will consider real quadratic fields only in passing, while the fields with negative fundamental numbers come to the fore because of their important connection with elliptic functions, established by the preceding considerations.

\Head{\SecKey{2.3-s2}\HeadMark{2.3-h690}{§ 2. Introduction of Quadratic Forms}§ 2. Introduction of Quadratic Forms.}
The theory of ideals in quadratic fields is closely connected with the arithmetic theory of \emph{integral binary quadratic forms.} Such a form is given by an expression of the form
\[\EqKey{en-eq-691-1}ax^{2}+bxy+cy^{2}\tag{1}\]
where \(a\), \(b\), \(c\) are rational integers and \(x\), \(y\) are indeterminates, sometimes regarded as complex variables and perhaps sometimes as rational integers. As a short notation for the form \Go{en-eq-691-1}{(1)} we use \((a, b, c)\).

The greatest positive rational integer \(t\) that divides \(a\), \(b\), and \(c\) is called the ``divisor'' of the form \((a, b, c)\). If \(t=1\), we call \((a, b, c)\) a ``primitive form.'' If \(t>1\), put
\[a=t\cdot a_0,\quad b=t\cdot b_0,\quad c=t\cdot c_0\]
and \((a_0, b_0, c_0)\) is a primitive form. The form \((a, b, c)\) is now said to be ``derived'' from \((a_0, b_0, c_0)\), or simply to be a ``derived form.''

The ``discriminant'' of the form \((a, b, c)\) is given by
\[D=b^{2}-4ac.\tag{2}\]
It is a number congruent \(\mkern-8mu\mon{4}\) to \(0\) or \(1\) and divisible by the square \(t^{2}\) of the divisor of the form. The form \((a, b, c)\) is reducible over the rational field if and only if \(D\) is a square and hence positive. This case is of no essential importance in what follows. If \(D<0\), neither \(a\) nor \(c\) vanishes, and the two numbers have the same sign. The form is called ``positive'' or ``negative'' according as this sign is \(+\) or \(-\). For real variables \(x\), \(y\) that do not both vanish, a positive form \Go{en-eq-691-1}{(1)} takes only positive values and a negative form only negative values. A form of negative discriminant \(D\) is therefore also called a ``definite form,'' while one with \(D>0\) is called ``indefinite.'' A negative form becomes positive simply by changing the signs of the three numbers \(a\), \(b\), \(c\). Thus we will be able to confine ourselves to positive forms in what follows.

\NFolio{FR3}{264}Introduce into the form \Go{en-eq-691-1}{(1)} new variables \(x'\), \(y'\) in place of \(x\), \(y\), related to \(x\), \(y\) by the linear substitution
\[\EqKey{en-eq-694-3}x'=\alpha x+\beta y,\quad y'=\gamma x+\delta y,\quad \alpha\delta-\beta\gamma=1\tag{3}\]
with rational integer coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) and determinant \(+1\). We put
\[ax^{2}+bxy+cy^{2}=a'x'^{2}+b'x'y'+c'y'^{2}\]
and have the equations
\[\EqKey{en-eq-694-4}\left\{\begin{aligned} a&=\alpha^{2}a'+\alpha\gamma b'+\gamma^{2}c', \\ b&=2\alpha\beta a'+(\alpha\delta+\beta\gamma)b'+2\gamma\delta c', \\ c&=\beta^{2}a'+\beta\delta b'+\delta^{2}c', \end{aligned}\right.\tag{4}\]
from which in turn we get the new coefficients \(a'\), \(b'\), \(c'\) in terms of the old ones:
\[\EqKey{en-eq-694-5}\left\{\begin{aligned} a'&=\delta^{2}a-\gamma\delta b+\gamma^{2}c, \\ b'&=-2\beta\delta a+(\alpha\delta+\beta\gamma)b-2\alpha\gamma c, \\ c'&=\beta^{2}a-\alpha\beta b+\alpha^{2}c \end{aligned}\right..\tag{5}\]
Taken together the substitutions \Go{en-eq-694-3}{(3)} again form the ``homogeneous modular group'' \(\mathfrak{G}\). It makes no difference what we call the variables (here \(x\), \(y\) in place of \(\omega_1\), \(\omega_2\)). As in \GoV{II}{en-f-FR2-77}{II, 77} ff. we denote an individual substitution \Go{en-eq-694-3}{(3)} symbolically by \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\). The ``inverse'' of this substitution is then \(\begin{pmatrix} \delta, & -\beta \\ -\gamma, & \alpha \end{pmatrix}\), which carries the transformed form \((a', b', c')\) back into the original form \((a, b, c)\).

Every form \((a', b', c')\) arising from \((a, b, c)\) by a substitution \Go{en-eq-694-3}{(3)} is said to be ``equivalent'' to \((a, b, c)\). From the fact that the substitutions \Go{en-eq-694-3}{(3)} form a group it follows that the relation of equivalence is reciprocal, and that two forms equivalent to a third are also equivalent to one another. Thus if we collect all forms equivalent to a given form \((a, b, c)\) into a ``class of forms'' \(\mathfrak{F}\), any two forms in the class \(\mathfrak{F}\) are equivalent to one another.

From \Go{en-eq-694-5}{(5)}, using the third equation \Go{en-eq-694-3}{(3)}, we get
\[b'^{2}-4a'c'=b^{2}-4ac.\]
\emph{Thus equivalent forms always have the same discriminant \(D\).} By \Go{en-eq-694-5}{(5)} the greatest common divisor \(t\) of \(a\), \(b\), \(c\) also divides the divisor \(t'\) of the equivalent form \((a', b', c')\). Since the divisor \(t'\) of \((a', b', c')\) likewise divides the divisor of the form \((a, b, c)\) equivalent to \((a', b', c')\), we have the theorem: \emph{All forms in a given class of forms \(\mathfrak{F}\) have the same divisor \(t\), so that \(t\) and \(D\) are attributes of the class of forms \(\mathfrak{F}\).} Multiplying the first equation \Go{en-eq-694-5}{(5)} by \(4a\) gives
\[4aa'=(2\delta a-\gamma b)^{2}-D\gamma^{2}\]
\NFolio{FR3}{265}where \(D\) is the discriminant of the form. For \(D<0\) it follows that \(aa'>0\), and we get the theorem: \emph{Two equivalent forms of negative discriminant are always both positive or both negative, so that each class of forms \(\mathfrak{F}\) contains only positive forms or only negative forms.}

To give a geometric interpretation of the form \((a, b, c)\), henceforth assumed \emph{positive}, when its discriminant \(D\) is \emph{negative}, we consider \(x\) and \(y\) as complex variables, put \(\frac{x}{y}=\omega\), and find the zero \(\omega\) of the polynomial \((a\omega^{2}+b\omega+c)\):
\[\EqKey{en-eq-697-6}\omega=\frac{-b+i\sqrt{|D|}}{2a}\tag{6}\]
with the positive square root. In interpreting the form \((a, b, c)\) geometrically by the point \(\omega\) in the positive \(\omega\) half-plane given by \Go{en-eq-697-6}{(6)}, the first thing we see is that all forms derived from a given primitive form are represented by the same point \(\omega\). However, if \(\overline{\omega}\) is the conjugate of \(\omega\), we easily deduce from \Go{en-eq-697-6}{(6)} that
\[a=i\sqrt{|D|}\frac{1}{\omega-\overline{\omega}},\quad b=-i\sqrt{|D|}\frac{\omega+\overline{\omega}}{\omega-\overline{\omega}},\quad c=i\sqrt{|D|}\frac{\omega\overline{\omega}}{\omega-\overline{\omega}}.\tag{7}\]
\emph{So the point \(\omega\) and the discriminant \(D\) uniquely determine the form \((a, b, c)\).} In particular, to the point \Go{en-eq-697-6}{(6)} corresponds one and only one primitive form \((a, b, c)\). It is clear that to \emph{every} point \Go{en-eq-697-6}{(6)} with rational integers \(a\), \(b\), \(D\) satisfying the conditions
\[a>0,\quad D<0,\quad D\equiv b^{2} \pmod{4a}\tag{8}\]
there corresponds a primitive form and the forms derived from it. The foundation for what follows is the theorem: \emph{If the form \((a, b, c)\) is represented by the point \(\omega\), then the point}
\[\EqKey{en-eq-697-9}\omega'=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\tag{9}\]
\emph{represents the equivalent form \((a', b', c')\) obtained from \((a, b, c)\) by the substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\).} For calculation readily shows that \(\omega'\) satisfies the equation
\[a'\omega'^{2}+b'\omega'+c'=0.\]
Thus for \(D<0\) there corresponds to each class of forms a definite system of points in the \(\omega\) half-plane that are equivalent under the modular group.

If, second, the discriminant \(D\) of the form \((a, b, c)\) is \emph{positive}, then the two roots of the equation \(a\omega^{2}+b\omega+c=0\) are real and distinct. We write
\[\EqKey{en-eq-698-10}\omega=\frac{-b+\sqrt{D}}{2a},\quad \overline{\omega}=\frac{-b-\sqrt{D}}{2a}\tag{10}\]
\NFolio{FR3}{266}with the positive square root, and call \(\omega\) the ``first'' and \(\overline{\omega}\) the ``second'' root of the form \((a, b, c)\). We write the complex variable as \(\omega=\xi+i\eta\) and represent the form \((a, b, c)\) by the semicircle
\[\EqKey{en-eq-698-11}a(\xi^{2}+\eta^{2})+b\xi+c=0\tag{11}\]
in the positive \(\omega\) half-plane joining the two points \Go{en-eq-698-10}{(10)}, and mark it with an arrow pointing from the second root \Go{en-eq-698-10}{(10)} to the first. All forms derived from a primitive form have the same directed semicircle\Fn{By the definition above, the divisor \(t\) of the form is positive.}. \emph{The form \((a, b, c)\), however, is uniquely determined by the directed semicircle and the discriminant \(D\).} For we find
\[a=\sqrt{D}\frac{1}{\omega-\overline{\omega}},\quad b=-\sqrt{D}\frac{\omega+\overline{\omega}}{\omega-\overline{\omega}},\quad c=\sqrt{D}\frac{\omega\overline{\omega}}{\omega-\overline{\omega}}\tag{12}\]
where, as noted, \(\sqrt{D}\) is to be taken positive and the arrow determines which endpoint of the semicircle is \(\omega\). In particular only one primitive form corresponds to the directed semicircle. Conversely, to any directed semicircle in the \(\omega\) half-plane with an equation with integer coefficients and nonsquare discriminant, there corresponds a unique system of irreducible forms, all derived from a single primitive form among them. By calculation we easily show that \emph{if the form \((a, b, c)\) of positive discriminant is carried by the substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) into the equivalent form \((a', b', c')\), then the substitution \Go{en-eq-697-9}{(9)} of the group \(\mathfrak{G}\) carries the directed semicircle of \((a, b, c)\) into the directed semicircle of the equivalent form.} To each class of forms there therefore corresponds a system of directed semicircles equivalent to one another under the modular group \(\mathfrak{G}\).

\Head{\SecKey{2.3-s3}\HeadMark{2.3-h699}{§ 3. Reduction Theory of Quadratic Forms for D<0}§ 3. Reduction Theory of Quadratic Forms for \(D<0\).}
In developing the theory of binary quadratic forms further, we are faced with the question whether two given forms with the same discriminant \(D\) and the same divisor \(t\) are equivalent. If they are equivalent, the next question is how to specify a substitution that takes one form into the other. We prepare to answer these questions by picking out a suitable form from each class of forms \(\mathfrak{F}\) as the ``representative'' of that class, and then asking how any form of the class can be taken into the representative form of the class.

First, if the discriminant \(D\) is \emph{negative}, the following definition is fundamental: \emph{A form \((a, b, c)\) with \(D<0\) is said to be ``reduced'' if its point \(\omega\) belongs to the} ``DB''\Fn{As in II, ``DB'' denotes the ``domain of discontinuity.''} \emph{of the modular group \(\mathfrak{G}\).} This domain is described in more detail in \GoV{II}{en-f-FR2-83}{II, 83} and reproduced in \Go{en-fig-FR3_267.1}{Fig. 1} (\Go{en-f-FR3-267}{p. 267}). By \(\varrho\) we mean \NFolio{FR3}{267}the cube root of unity \(\frac{-1+i\sqrt{3}}{2}\). Only the heavily marked boundary of the pair of triangles forming the domain counts as part of the domain. We read from the figure that the points \(\omega\) of this domain are characterized by the conditions
\[-1\leqq\omega+\overline{\omega}<+1,\quad \omega\overline{\omega}>1\tag{1}\]
except for the points \(\omega\) on the lower boundary, which are characterized by
\[-1\leqq\omega+\overline{\omega}\leqq 0,\quad \omega\overline{\omega}=1.\tag{2}\]
If we substitute the value \Go{en-eq-697-6}{(6)} on \Go{en-f-FR3-265}{p. 265} for \(\omega\), we get the theorem: \emph{In the case \(D<0\) a positive form \((a, b, c)\) is called ``reduced'' if and only if either of the conditions}
\[\EqKey{en-eq-701-3}-a<b\leqq a<c\text{ \emph{or} }0\leqq b\leqq a=c\tag{3}\]
\emph{holds.}

From the concept of the ``DB'' (cf. \GoV{II}{en-f-FR2-47}{II, 47}) it follows that for each interior point of the \(\omega\) half-plane this domain has one and only one equivalent point. Thus from the discussion in \Go{en-2.3-s2}{§ 2} it follows that \emph{every class \(\mathfrak{F}\) of positive forms of negative discriminant \(D\) contains one and only one reduced form, by which we will represent the class from now on.}

\Figs{\OneFig{FR3_267.1}{1}}
The developments in \GoV{II}{en-f-FR2-83}{II, 83} on generating the modular group \(\mathfrak{G}\) from the substitutions there denoted by \(S\) and \(T\) settle the problem of finding a substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) that takes a given form \((a, b, c)\) into the reduced form of its class. We simply need to find a substitution taking an arbitrary interior point \(\omega\) of the half-plane back into the ``DB.'' First apply a power \(S^{m}\) of \(S\) such that the point \(S^{m}(\omega)=\xi+i\eta\) satisfies the condition
\[-1\leqq 2\xi<+1.\]
If the point we get still does not belong to the ``DB'' (cf. \Go{en-fig-FR3_267.1}{Fig. 1}), apply the substitution \(T\) next. If this still does not take us to the ``DB,'' apply a suitable power of \(S\) again, and so on. After finitely many steps the process gives us a substitution of the kind we wanted. From the nature of the triangle network of our group \(\mathfrak{G}\) it follows at once that \emph{a positive form of negative discriminant \(D\) is carried into its reduced form by one and only one substitution, unless the reduced form has the shape \((a, a, a)\) with \(D=-3a^{2}\) or the shape \((a, 0, a)\) with \(D=-4a^{2}\), in which cases there are always three or two such substitutions, respectively.} The reduced form \((a, a, a)\) is carried into itself by the three substitutions \(U\), \(U^{2}\), \(U^{3}=1\), and the reduced \NFolio{FR3}{268}form \((a, 0, a)\) by the two substitutions \(T\), \(T^{2}=1\), with \(T\) and \(U\) used in the sense of \GoV{II}{en-eq-220-7}{(7)} in \GoV{II}{en-f-FR2-82}{II, 82}.

From the reduction conditions \Go{en-eq-701-3}{(3)} and the definition of \(D\) we get
\[\EqKey{en-eq-705-4}b^{2}\leqq ac,\quad 4ac=b^{2}+|D|,\quad 3b^{2}\leqq|D|\tag{4}\]
for every reduced form. If \(D\) is given, only finitely many numbers \(b\) are possible for such a form, and for each \(b\), by the second condition \Go{en-eq-705-4}{(4)}, only finitely many pairs \(a\), \(c\). Thus nothing now stands in the way of making a table of all reduced forms for a given negative \(D\). We have the theorem: \emph{For a given negative \(D\) there are only finitely many corresponding classes \(\mathfrak{F}\) of positive forms, and in particular only finitely many classes of positive primitive forms.}

Two forms of negative discriminant \((a, b, c)\) and \((a, -b, c)\) that differ only in the sign of the second coefficient are called ``opposite'' to one another. If the two forms are not equivalent, we extend the name ``opposite'' to their classes. By \Go{en-eq-697-6}{(6)} on \Go{en-f-FR3-265}{p. 265} the points \(\omega\) of two opposite forms are symmetric about the imaginary \(\omega\) axis. If the point \(\omega\) of the form \((a, b, c)\) lies on a circle of symmetry of the triangle network of the group \(\mathfrak{G}\), the form is called ``ambiguous'' (or ``two-sided''). Since whenever a point \(\omega\) lies on a circle of symmetry, all equivalent points do as well, any form equivalent to an ambiguous form is itself ambiguous, and we can speak of an ``ambiguous class of forms.'' The nature of the triangle network of the group \(\mathfrak{G}\) readily gives the theorem: \emph{A form \((a, b, c)\) is equivalent to its opposite form \((a, -b, c)\) if and only if it is ambiguous.} For reduced forms this can be seen directly. Thus all classes of forms \(\mathfrak{F}\) of a given negative discriminant \(D\) consist of the ambiguous classes and the pairs of opposite nonambiguous classes.

According as \(D\equiv 0\) or \(\equiv 1 \pmod{4}\), we have in
\[\EqKey{en-eq-707-5}(1, 0, -\tfrac{1}{4}D)\text{ or }\left(1, 1, \tfrac{1}{4}(1-D)\right)\tag{5}\]
a reduced form of this discriminant \(D\). The form \Go{en-eq-707-5}{(5)} is always ambiguous, since its point
\[\omega=\frac{i\sqrt{|D|}}{2}\text{ or }\omega=\frac{-1+i\sqrt{|D|}}{2}\tag{6}\]
lies on the imaginary \(\omega\) axis or on the left boundary of the domain in \Go{en-fig-FR3_267.1}{Fig. 1}, respectively. We call the form \Go{en-eq-707-5}{(5)} the ``principal form,'' and its class the ``principal class'' of the negative discriminant \(D\). Thus this principal class \(\mathfrak{F}\) exists for every \(D\).

\Head{\SecKey{2.3-s4}\HeadMark{2.3-h708}{§ 4. Reduction Theory of Quadratic Forms for D>0}§ 4. Reduction Theory of Quadratic Forms for \(D>0\).}
For a \emph{positive} discriminant \(D\) we put the following definition first: \emph{A form \((a, b, c)\) of positive discriminant \(D\) is said} \NFolio{FR3}{269}\emph{to be ``reduced'' if its directed semicircle passes through the interior of the} ``DB'' \emph{of the modular group \(\mathfrak{G}\).} We assume from the outset that the form is irreducible, and hence that \(D\) is nonsquare, so \(a\) and \(c\) are different from 0. The reduction condition then comes down to requiring that at least one of the two points \(\omega=\frac{\mp 1+i\sqrt{3}}{2}\) (vertices of the ``DB'' of the group \(\mathfrak{G}\)) lie inside the circumference of the circle \Go{en-eq-698-11}{(11)} on \Go{en-f-FR3-266}{p. 266}. Hence \emph{an irreducible form \((a, b, c)\) of positive discriminant \(D\) is called reduced if at least one of the two inequalities holds:}
\[\EqKey{en-eq-709-1}a(2a\pm b+2c)<0.\tag{1}\]

From the nature of the triangle network of the \(\omega\) half-plane\Fn{Cf. \GoV{II}{en-f-FR2-79}{II, 79} ff. or R. \Sp{Fricke}, Die elliptischen Funktionen und ihre Anwendungen (Leipzig, 1916 ff.) I, 285 ff. We will henceforth cite this work as ``E. F.'' with volume and page number.}, it follows that the semicircle of the irreducible form \((a, b, c)\), ending as it does at the two irrational points \(\frac{-b\pm\sqrt{D}}{2a}\) of the real axis, passes through infinitely many pairs of triangles of the network in the \(\omega\) half-plane\Fn{In contrast, the semicircle of a reducible form with \(D>0\) ends at two rational points of the real \(\omega\) axis, and hence at fixed points of parabolic substitutions of the group \(\mathfrak{G}\). It passes through only finitely many triangle pairs of the network.}. It follows that \emph{every irreducible form \((a, b, c)\) with \(D>0\) can be transformed into a reduced form by infinitely many substitutions \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\).}

From \Go{en-eq-709-1}{(1)} and the definition of \(D\) we get
\[3a^{2}+(a\pm b)^{2}<D.\tag{2}\]
Thus for given \(D\) the rational integers \(a\) and \(b\), and therefore \(c\) as well, are restricted to finitely many values, \emph{so that for a positive nonsquare \(D\) there are only finitely many reduced forms, and hence only finitely many corresponding classes of forms \(\mathfrak{F}\).} In conjunction with the preceding theorem, this leads to the important result: \emph{Every irreducible form \((a, b, c)\) of positive discriminant \(D\) is transformed into itself by infinitely many substitutions \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\). These substitutions are hyperbolic} (cf. \GoV{II}{en-f-FR2-26}{II, 26}), \emph{have the semicircle of the form as their axis and its endpoints \(\frac{-b\pm\sqrt{D}}{2a}\) as their fixed points, and together form a cyclic divisor of the modular group \(\mathfrak{G}\).} Conversely, by virtue of its axis perpendicular to the real \(\omega\) axis, each such hyperbolic cyclic divisor in \(\mathfrak{G}\) determines a unique corresponding form once we choose \(D\) appropriately and give the axis a definite arrow direction.

\NFolio{FR3}{270}To determine, for a form \((a, b, c)\) of the kind in question, the corresponding substitutions \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) of the cyclic divisor, we must require that the two equations
\[a\omega^{2}+b\omega+c=0,\quad \gamma\omega^{2}+(\delta-\alpha)\omega-\beta=0\]
have the same roots. So the three equations
\[\EqKey{en-eq-712-3}\sigma\gamma=av,\quad \sigma(\delta-\alpha)=bv,\quad \sigma\beta=-cv\tag{3}\]
must hold, in which \(\sigma\) and \(v\) may be taken to be coprime rational integers and we may assume \(\sigma>0\). Any derived form and its corresponding primitive form behave alike for our purposes. Thus we assume that \((a, b, c)\) is primitive, so necessarily \(\sigma=1\). In place of \Go{en-eq-712-3}{(3)} we have the equations
\[\gamma=av,\quad \delta-\alpha=bv,\quad \beta=-cv.\tag{4}\]
If for brevity we set \(\delta+\alpha=u\), it follows that
\[\EqKey{en-eq-712-5}2\alpha=u-bv,\quad \beta=-cv,\quad \gamma=av,\quad 2\delta=u+bv\tag{5}\]
and the equation \(\alpha\delta-\beta\gamma=1\) leads for the two integers \(u\) and \(v\) to the equation
\[\EqKey{en-eq-712-6}u^{2}-Dv^{2}=4\tag{6}\]
which is called ``\Sp{Pell}'s equation'' for the discriminant \(D\). \emph{Every integral solution of Pell's equation} \Go{en-eq-712-6}{(6)} \emph{gives, by} \Go{en-eq-712-5}{(5)}, \emph{a substitution of the kind we seek, and in this way we reach all the substitutions of the cyclic divisor.} We need only establish that \(\alpha\) and \(\delta\) are integers in every case. For if \(b\) is even, so is \(D\), and so is \(u\). If, however, \(b\) and hence \(D\) are odd, then \(u\equiv v \pmod{2}\).

In the equation
\[\frac{u+v\sqrt{D}}{2}\cdot\frac{u-v\sqrt{D}}{2}=1\tag{7}\]
that follows from \Go{en-eq-712-6}{(6)}, the two factors on the left are integers, in fact \emph{units}, of the quadratic field \(\mathfrak{K}\) whose fundamental number \(\mathbf{D}\) is the stem of \(D\). We are back at the theorems of the theory of units. Here we have established once more that the units exist, and the construction of all substitutions of the cyclic divisor of \(\mathfrak{G}\) from a generating substitution corresponds to a theorem on forming all units of positive norm from a fundamental unit. If we admit only units of norm \(+1\)\Fn{If the fundamental unit \(\eta\) has norm \(-1\) (see below for more on this), the square of \(\eta\) is the fundamental unit in the sense used in the text.}, the solution of \Sp{Pell}'s equation in the least positive numbers gives, for a fundamental discriminant, the \NFolio{FR3}{271}fundamental unit of the field, and for a ring discriminant the lowest power of \(\eta\) contained in the ring, which we can call the ``fundamental unit of the ring.'' This also opens a way to calculate the fundamental unit explicitly, as the following developments on ``chains of reduced forms'' will show.

Let the pairs of triangles of the \(\omega\) half-plane cut the circle of a reduced form \((a, b, c)\) into the segments \(\cdots\), \(s_{-2}\), \(s_{-1}\), \(s_0\), \(s_1\), \(s_2\), \(s_3\), \(\cdots\). In this order they follow one another in the direction of the arrow on the semicircle, and we take \(s_0\) to belong to the ``DB'' of the group \(\mathfrak{G}\). Only finitely many of these segments are inequivalent under \(\mathfrak{G}\). In the sequence of segments \(s_0\), \(s_1\), \(s_2\), \(\cdots\), let \(s_{\nu}\) be the first equivalent to a preceding one. Then \(s_{\nu}\) is necessarily equivalent to \(s_0\), and in general the two segments \(s_i\) and \(s_{i+\nu}\) are equivalent. There are altogether only \(\nu\) segments inequivalent under \(\mathfrak{G}\), and we can choose \(s_0\), \(s_1\), \(s_2\), \(\cdots\), \(s_{\nu-1}\) as a system of inequivalent segments. As generating substitution of the cyclic divisor of \(\mathfrak{G}\) belonging to the form \((a, b, c)\), we can use the substitution that carries the segment \(s_0\) into \(s_{\nu}\). It has the form
\[\EqKey{en-eq-714-8}\omega'=\frac{\frac{u-bv}{2}\omega-cv}{av\omega+\frac{u+bv}{2}}\tag{8}\]
where \(u\) and \(v\) are the least positive numbers satisfying \Sp{Pell}'s equation \Go{en-eq-712-6}{(6)}\Fn{Notice that substitution \Go{en-eq-714-8}{(8)} shifts the midpoint \(-\frac{b}{2a}\) between the two real points \(\frac{-b\pm\sqrt{D}}{2a}\) to the point \(-\frac{b}{2a}+\frac{Dv}{2au}\) and thus toward the point \(\frac{-b+\sqrt{D}}{2a}\), that is, in the direction of the arrow on our semicircle.}. To derive this substitution from the generating substitutions of the group \(\mathfrak{G}\) denoted by \(S\) and \(T\) in \GoV{II}{en-f-FR2-82}{II, 82}, we proceed as follows.

We can pass from \(s_0\) to \(s_1\) in the following five ways\Fn{They can easily be characterized by the two values \(a(2a\pm b+2c)\).}: through an interior point of the left straight boundary of the ``DB,'' of its right straight boundary, or of its lower circular boundary, or through the vertex \(\omega=\varrho\), or finally through the vertex \(\omega=-\varrho^{2}\). In these cases respectively the segment \(s_1\) is carried by the following substitution
\[\EqKey{en-eq-715-9}\left\{\begin{aligned} &S=\begin{pmatrix} 1, & 1 \\ 0, & 1 \end{pmatrix},\quad S^{-1}=\begin{pmatrix} 1, & -1 \\ 0, & 1 \end{pmatrix},\quad T=\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix}, \\ &S\cdot T\cdot S=\begin{pmatrix} 1, & 0 \\ 1, & 1 \end{pmatrix},\quad T\cdot S\cdot T=\begin{pmatrix} 1, & 0 \\ -1, & 1 \end{pmatrix} \end{aligned}\right.\tag{9}\]
\NFolio{FR3}{272}into a segment \(s_1'\) of the ``DB.'' We call the substitution to be used \(V_1\) and apply it to the whole semicircle. The semicircle then carries after \(s_1'\) the segments \(s_2'\), \(s_3'\), \(\cdots\) equivalent to \(s_2\), \(s_3\), \(\cdots\). The semicircle has a reduced form equivalent to \((a, b, c)\), corresponding in each case to one of the substitutions \Go{en-eq-715-9}{(9)}, as follows:
\[\left\{\begin{aligned} &(a, -2a+b, a-b+c),\quad (a, 2a+b, a+b+c),\quad (c, -b, a), \\ &(a-b+c, b-2c, c),\quad (a+b+c, b+2c, c). \end{aligned}\right.\tag{10}\]
Next proceed with the segment \(s_2'=V_1(s_2)\) exactly as we did with \(s_1\). That is, use the appropriate substitution \Go{en-eq-715-9}{(9)}, which we call \(V_2\), to carry \(s_2'\) into the equivalent segment
\[s_2''=V_2(s_2')=V_2\cdot V_1(s_2)\tag{11}\]
in the ``DB'' of the group \(\mathfrak{G}\). The directed semicircle belonging to \(s_2''\) gives a third reduced form \((a'', b'', c'')\) equivalent to \((a, b, c)\), which we calculate from the second reduced form by the substitution \(V_2\). Continue in the same way until we get the segment
\[\EqKey{en-eq-715-12}s_{\nu}^{(\nu)}=V_{\nu}\cdot V_{\nu-1}\cdots V_2\cdot V_1(s_{\nu})\tag{12}\]
of the ``DB,'' identical with \(s_0\), which leads back to the first reduced form. The required generating substitution \Go{en-eq-714-8}{(8)} is then the inverse of \(V_{\nu}\cdot V_{\nu-1}\cdots V_2\cdot V_1\).

Take the case \(D=76=4\cdot 19\) as an example. We start with the already reduced form \((1, 0, -19)\) and have to follow its semicircle first toward the right. The calculation shows that the closed chain of reduced forms consists of the following 19 terms:
\[\begin{gathered} (1, 0, -19),\quad (1, 2, -18),\quad (1, 4, -15),\quad (1, 6, -10), \\ (1, 8, -3),\quad (-3, -8, 1),\quad (-3, -2, 6),\quad (-3, 4, 5), \\ (-2, -6, 5),\quad (-2, -2, 9),\quad (-2, 2, 9),\quad (-2, 6, 5), \\ (-3, -4, 5),\quad (-3, 2, 6),\quad (-3, 8, 1),\quad (1, -8, -3), \\ (1, -6, -10),\quad (1, -4, -15),\quad (1, -2, -18). \end{gathered}\]
The following 19 substitutions \(V_1\), \(V_2\), \(\cdots\) each carry one of these forms into the next:
\[\begin{gathered} S^{-1},\quad S^{-1},\quad S^{-1},\quad S^{-1},\quad T,\quad S,\quad S,\quad S\cdot T\cdot S,\quad S,\quad S,\quad S, \\ S\cdot TS,\quad S,\quad S,\quad T,\quad S^{-1},\quad S^{-1},\quad S^{-1},\quad S^{-1}; \end{gathered}\]
the last takes \((1, -2, -18)\) back to the first form \((1, 0, -19)\). The product \Go{en-eq-715-12}{(12)} of these substitutions must be the inverse of substitution \Go{en-eq-714-8}{(8)} in the present case:
\[\begin{pmatrix} \frac{1}{2}u, & -19v \\[7pt] -v, & \frac{1}{2}u \end{pmatrix}=S^{-4}\cdot T\cdot S^{3}\cdot T\cdot S^{5}\cdot T\cdot S^{3}\cdot T\cdot S^{-4}=\begin{pmatrix} 170, & -741 \\ -39, & 170 \end{pmatrix}.\]
Thus the solution of \Sp{Pell}'s equation \(u^{2}-4\cdot 19v^{2}=4\) in the least positive numbers is
\[u=340,\quad v=39.\]
\NFolio{FR3}{273}As fundamental unit \(\eta\) of the quadratic field of fundamental number 76, we find
\[\eta=170+39\sqrt{19}\]
in agreement with the values on \Go{en-f-FR3-233}{p. 233}.

Once we have constructed all the chains of reduced forms for the discriminant \(D\), the equivalence of any two given forms of that discriminant can be decided just as in the case \(D<0\). From the generating substitutions \(S\) and \(T\) we must construct two substitutions taking the semicircles of the given forms into semicircles that pass through the ``DB'' of the group \(\mathfrak{G}\). The two corresponding reduced forms must belong to the same chain if the given forms are to be equivalent. If they are equivalent, it is also easy to see how to get a substitution that takes the first form into the second.

A special case occurs when the semicircle of the form passes through one, and hence at once infinitely many, fixed points of elliptic substitutions of period 2 in \(\mathfrak{G}\). Since applying one of these substitutions carries the semicircle into itself but reverses the arrow, \emph{in this case \((a, b, c)\) is equivalent to the form \((-a, -b, -c)\).} The class of forms then contains a reduced form of the shape \((a, b, -a)\) whose semicircle in particular passes through the fixed point \(\omega=i\) of the substitution \(T\).

A second special case occurs when the semicircle of the form is perpendicular to one, and hence at once to infinitely many, circles of symmetry of the triangle network of the \(\omega\) half-plane. Then there is a reduced form equivalent to \((a, b, c)\) whose semicircle crosses one of the three sides of the shaded half of the ``DB'' at right angles. According as this side is the imaginary \(\omega\) axis, the left straight side, or the lower circular boundary of that triangle, the reduced form has the shape, respectively,
\[\EqKey{en-eq-719-13}(a, 0, c),\quad (a, a, c),\quad (a, b, a).\tag{13}\]
If we again call the form \((a, -b, c)\) ``opposite'' to \((a, b, c)\), each of the three forms turns out to be equivalent to its opposite. The first form \Go{en-eq-719-13}{(13)} is even identical to its opposite. The second and third forms \Go{en-eq-719-13}{(13)} are transformed into their opposites by the substitutions \(S\) and \(T\), respectively. If, on the other hand, the form \((a, b, c)\) is carried by the substitution \(V\) into its opposite form \((a, -b, c)\) [whose semicircle is the reflection of the semicircle of \((a, b, c)\) in the imaginary axis, with the arrow reversed], then the substitution \(\overline{U}\cdot V\), where \(\overline{U}\) denotes reflection in the imaginary axis, transforms the semicircle of the form \((a, b, c)\) into itself with the arrow reversed. Thus this substitution \(\overline{U}\cdot V\) is a reflection, so the semicircle of \((a, b, c)\) is again perpendicular to one, and hence to infinitely many, circles of symmetry of our network in the \(\omega\) half-plane. A form \((a, b, c)\) whose semicircle is perpendicular to a \NFolio{FR3}{274}family of circles of symmetry of the triangle network of the \(\omega\) half-plane is now to be called ``ambiguous'' (or ``two-sided''), a name we also extend to the class of forms \(\mathfrak{F}\). Then as with negative discriminants the theorem holds: \emph{A form \((a, b, c)\) is equivalent to its opposite if and only if it is ambiguous.} Thus in the chain of reduced forms of an ambiguous class the opposite of each individual form always occurs.

The two special cases can occur together, as for example with the form \((1, 0, -13)\), which we call the ``principal form'' of discriminant \(D=52\) in keeping with the terminology for negative discriminants. Here the chain of reduced forms consists of 22 forms, and in this chain alongside \((a, b, c)\) we always have the forms \((a, -b, c)\), \((-a, b, -c)\), \((-a, -b, -c)\). If \((a, b, c)\) is the \(\nu\)th form of the chain, then \((-a, b, -c)\) is always the \((\nu+11)\)th form. In particular the form \((1, 0, -13)\) is transformed into \((-1, 0, 13)\) by the substitution
\[S^{4}\cdot T\cdot S^{2}\cdot T\cdot S^{-1}\cdot T\cdot S\cdot T\cdot S^{-3}=\begin{pmatrix} 18, & -65 \\ 5, & -18 \end{pmatrix}.\tag{14}\]
It is elliptic of period 2 and corresponds to the fundamental unit \(\left(18+5\sqrt{13}\right)\) of the ring, which \emph{has norm} \(-1\). This unit is the cube of the fundamental unit \(\frac{3+\sqrt{13}}{2}\) of the field given on \Go{en-f-FR3-233}{p. 233}, which likewise has norm \(-1\).

The following theorem holds in general: \emph{If for the ring discriminant\Fn{Including the fundamental discriminants (the discriminants of the first rings).} \(D\) there exists a unit of negative norm, then for every form \((a, b, c)\) in the principal class \(\mathfrak{F}\) of discriminant \(D\) or \(4D\) that class also contains the form \((-a, -b, -c)\).} The unit \(\frac{u+v\sqrt{D}}{2}\) in question gives a solution of the equation
\[u^{2}-Dv^{2}=-4\tag{15}\]
in positive integers \(u\), \(v\). Let us in particular choose the solution in the least positive integers \(u\), \(v\). If \(D\equiv 0 \pmod{4}\), then \(u\) is even, and in
\[\begin{pmatrix} \frac{u}{2}, & -\frac{D}{4}v \\[7pt] v, & -\frac{u}{2} \end{pmatrix}\]
we have an elliptic substitution of the group \(\mathfrak{G}\) that carries the principal form \(\left(1, 0, -\frac{D}{4}\right)\) of discriminant \(D\) into \(\left(-1, 0, \frac{D}{4}\right)\). If \(D\equiv 1 \pmod{4}\), then, first, \(u\) and \(v\) can be even. In that case
\[\begin{pmatrix} \frac{u}{2}, & -D\frac{v}{2} \\[7pt] \frac{v}{2}, & -\frac{u}{2} \end{pmatrix}\]
\NFolio{FR3}{275}is a substitution of period 2 in \(\mathfrak{G}\) that transforms the principal form of discriminant \(4D\), namely \((1, 0, -D)\), into \((-1, 0, D)\). If on the other hand \(u\) and \(v\) are odd, which presupposes \(D\equiv 5 \pmod{8}\), first form the cube of the selected unit:
\[\begin{gathered} \left(\frac{u+v\sqrt{D}}{2}\right)^{3}=u'+v'\sqrt{D}, \\ 8u'=u(u^{2}+3Dv^{2}),\quad 8v'=v(3u^{2}+Dv^{2}) \end{gathered}.\]
In \(u'\), \(v'\) we then have the pair of least positive integers satisfying the equation
\[u'^{2}-Dv'^{2}=-1.\]
Now the elliptic substitution in \(\mathfrak{G}\) given by
\[\begin{pmatrix} u', & -Dv' \\ v', & -u' \end{pmatrix}\]
takes the principal form \((1, 0, -D)\) of discriminant \(4D\) into \((-1, 0, D)\). This last case occurs in our example \(D=13\) above.

\Head{\SecKey{2.3-s5}\HeadMark{2.3-h722}{§ 5. Developments on Primitive Ideals}§ 5. Developments on Primitive Ideals.}
We call the greatest positive rational integer \(d\) by which all numbers of a stem ideal \(\mathfrak{a}\) are divisible the ``divisor'' of \(\mathfrak{a}\). The ideal \(\mathfrak{a}\) is called ``primitive'' or ``derived'' according as \(d=1\) or \(>1\). Dividing the numbers of \(\mathfrak{a}\) by \(d\) gives a system of numbers \(\mathfrak{a}^{(0)}\) that at once shows the properties of an ideal. We evidently have the equation
\[\EqKey{en-eq-723-1}\mathfrak{a}=[d]\cdot\mathfrak{a}^{(0)}\tag{1}\]
and \(\mathfrak{a}^{(0)}\) is a primitive ideal. If \(\mathfrak{a}\) is coprime to \(n\), then \([d]\) and hence \(d\) are coprime to \(n\). In this case by \Go{en-eq-723-1}{(1)} the ideals \(\mathfrak{a}\) and \(\mathfrak{a}^{(0)}\) are ``equivalent in the ring \(\mathfrak{O}_n\),'' since \(d\) is a rational number coprime to \(n\) and so belongs to the ray \(\mathfrak{\longs}^{(n)}\). Thus the ring ideals \(\mathfrak{a}_n\) and \(\mathfrak{a}_n^{(0)}\) corresponding to \(\mathfrak{a}\) and \(\mathfrak{a}^{(0)}\) are equivalent in the unqualified sense. This shows \emph{that in every ring class we can choose an ideal whose corresponding stem ideal is primitive.}

By \Go{en-f-FR3-26}{p. 26} an ideal \(\mathfrak{a}\) contains the positive rational integer \(N(\mathfrak{a})\). For primitive ideals in particular we have the theorem: \emph{If the ideal \(\mathfrak{a}\) is primitive, then \(N(\mathfrak{a})\) is contained in \(\mathfrak{a}\) as its least positive rational number.} For if we denote the least positive rational number of \(\mathfrak{a}\) for the time being by \(a\), then all rational (integral) numbers that occur in \(\mathfrak{a}\) are simply the multiples of \(a\). In particular \(N(\mathfrak{a})\) is also a multiple of \(a\), so we must put \(N(\mathfrak{a})=a\cdot a'\), where \(a'\) too is a positive rational integer. By \Go{en-eq-468-1}{(1)} on \Go{en-f-FR3-171}{p. 171} we have
\[\EqKey{en-eq-724-2}\mathfrak{a}\cdot\overline{\mathfrak{a}}=[N(\mathfrak{a})]=[a]\cdot[a'].\tag{2}\]
Now since \(a\) occurs in \(\mathfrak{a}\), \(\mathfrak{a}\) is a divisor of \([a]\), so we can put \([a]=\mathfrak{a}\cdot\mathfrak{b}\) and, since \([a]\) is its own conjugate, also \([a]=\overline{\mathfrak{a}}\cdot\overline{\mathfrak{b}}\). From this and \Go{en-eq-724-2}{(2)} we get
\[\mathfrak{a}=[a']\cdot\overline{\mathfrak{b}}.\]
\NFolio{FR3}{276}The positive rational integer \(a'\) thus divides the divisor \(d=1\) of the ``primitive'' ideal \(\mathfrak{a}\), so \(a'=1\). The assertion \(a=N(\mathfrak{a})\) then follows from \Go{en-eq-724-2}{(2)}.

The following theorem comes next: \emph{If \(\mathfrak{a}\) is a primitive ideal, then every integer of the field is congruent} \(\mkern-8mu\mon{\mathfrak{a}}\) \emph{to a rational integer.} For by the last theorem the \(N(\mathfrak{a})\) rational integers 0, 1, 2, \(\cdots\), \(N(\mathfrak{a})-1\) are all incongruent \(\mkern-8mu\mon{\mathfrak{a}}\), so we can use them to represent all \(N(\mathfrak{a})\) classes of integers of the field incongruent \(\mkern-8mu\mon{\mathfrak{a}}\).

Now let \(\mathfrak{a}_n\) be a ring ideal whose stem ideal is primitive. By \Go{en-eq-651-3}{(3)} on \Go{en-f-FR3-250}{p. 250} the two numbers 1, \(\theta\) give a basis of the ring, where \(\theta\) is given by
\[\theta=\frac{1+i\sqrt{|D|}}{2}\text{ or }\theta=\frac{i\sqrt{|D|}}{2}\tag{3}\]
according as the ring discriminant satisfies \(D\equiv 1\) or \(\equiv 0 \pmod{4}\). Let the integer \(\theta\) of the field belong \(\mkern-8mu\mon{\mathfrak{a}}\) to the class represented by \(m\), where \(m\) is a definite number in the sequence 0, 1, 2, \(\cdots\), \(N(\mathfrak{a})-1\). If we put \(b=2m-1\) or \(=2m\), according as \(D\equiv 1\) or \(\equiv 0 \pmod{4}\), then \(b\equiv D \pmod{2}\). We thus have the congruence
\[\EqKey{en-eq-726-4}\theta-m=\frac{-b+i\sqrt{|D|}}{2}\equiv 0 \pmod{\mathfrak{a}}\tag{4}\]
so that the number \(\frac{-b+i\sqrt{|D|}}{2}\) occurs in \(\mathfrak{a}\). In place of 1, \(\theta\) we may also use 1, \(\theta-m\) as a basis of the ring, and we get all numbers of the ring in the form
\[\EqKey{en-eq-726-5}e_0+e_1\frac{-b+i\sqrt{|D|}}{2}\tag{5}\]
where \(e_0\), \(e_1\) run through all pairs of rational integers.

Now the ring ideal \(\mathfrak{a}_n\) is the intersection \(\mathfrak{D}(\mathfrak{a}, \mathfrak{e}_n)\). For the number \Go{en-eq-726-5}{(5)} of the ring to occur in \(\mathfrak{a}_n\), that is, for it to be \(\equiv 0 \pmod{\mathfrak{a}}\), by \Go{en-eq-726-4}{(4)} it is necessary and sufficient that \(e_0\equiv 0 \pmod{\mathfrak{a}}\), and thus that \(e_0\) be a multiple \(e_2a\) of the number \(a=N(\mathfrak{a})\). We therefore get exactly all the numbers of \(\mathfrak{a}_n\) in the form
\[\EqKey{en-eq-727-6}e_1\frac{-b+i\sqrt{|D|}}{2}+e_2a,\quad a=N(\mathfrak{a})\tag{6}\]
with arbitrary rational integers \(e_1\), \(e_2\), \emph{so that}
\[\EqKey{en-eq-727-7}\omega_1=\frac{-b+i\sqrt{|D|}}{2},\quad \omega_2=a\tag{7}\]
\emph{gives us a basis of the ring ideal \(\mathfrak{a}_n\).} Since along with \(\omega_1\) the number \(N(\omega_1)\) is contained in \(\mathfrak{a}\), this norm is a multiple of \(a\). We find
\[\EqKey{en-eq-727-8}N(\omega_1)=N\left(\frac{-b+i\sqrt{|D|}}{2}\right)=\frac{b^{2}-D}{4}=ac\tag{8}\]
where \(c\) is a rational integer and evidently positive.

\NFolio{FR3}{277}\Head{\SecKey{2.3-s6}\HeadMark{2.3-h728}{§ 6. The Relation Between Ring Ideals and Quadratic Forms for D<0}§ 6. The Relation Between Ring Ideals and Quadratic Forms for \(D<0\).}
Let \(\mathfrak{a}_n\) to begin with be any ring ideal in the \(n\)th ring \(\mathfrak{O}_n\) of the quadratic field \(\mathfrak{K}\) of \emph{negative} fundamental number \(\mathbf{D}\) (including the case \(n=1\)), and let \(\mathfrak{a}\) be the corresponding stem ideal. Let \(\omega_1\), \(\omega_2\) be a positive basis of \(\mathfrak{a}_n\), so that all the numbers of \(\mathfrak{a}_n\) are given by \((e_1\omega_1+e_2\omega_2)\), where \(e_1\), \(e_2\) run through all possible pairs of rational integers. To mark \(e_1\) and \(e_2\) as indeterminate, we write \(e_2=x\), \(e_1=-y\), \emph{so that all the numbers of \(\mathfrak{a}_n\) are contained in the linear form \((x\omega_2-y\omega_1)\) with indeterminate rational integers \(x\), \(y\).}

If \(\overline{\omega}_1\), \(\overline{\omega}_2\) are the conjugates of \(\omega_1\), \(\omega_2\), the norm of the indeterminate number \((x\omega_2-y\omega_1)\) of \(\mathfrak{a}_n\) is given by
\[\EqKey{en-eq-730-1}N(x\omega_2-y\omega_1)=\omega_2\overline{\omega}_2x^{2}-(\omega_1\overline{\omega}_2+\omega_2\overline{\omega}_1)xy+\omega_1\overline{\omega}_1y^{2}\tag{1}\]
The coefficients of the quadratic form on the right in \(x\) and \(y\) are rational integers belonging to the principal ideal [cf. \Go{en-eq-468-1}{(1)} on \Go{en-f-FR3-171}{p. 171}]
\[\mathfrak{a}\cdot\overline{\mathfrak{a}}=[N(\mathfrak{a})]\tag{2}\]
and are therefore divisible by the rational integer \(N(\mathfrak{a})\). If for short we write
\[\EqKey{en-eq-730-3}\begin{gathered} \omega_2\overline{\omega}_2=a\cdot N(\mathfrak{a}),\quad -(\omega_1\overline{\omega}_2+\omega_2\overline{\omega}_1)=b\cdot N(\mathfrak{a}), \\ \omega_1\overline{\omega}_1=c\cdot N(\mathfrak{a}), \end{gathered}\tag{3}\]
then \(a\), \(b\), \(c\) are also rational integers, and in particular \(a\) and \(c\) are positive. Equation \Go{en-eq-730-1}{(1)} now takes the form
\[\EqKey{en-eq-730-4}N(x\omega_2-y\omega_1)=N(\mathfrak{a})(ax^{2}+bxy+cy^{2}).\tag{4}\]

Let the ring discriminant \(n^{2}\cdot\mathbf{D}\) be denoted by \(D\) as before, and let the discriminant of the quadratic form \((a, b, c)\) occurring in \Go{en-eq-730-4}{(4)} be called \(D'=b^{2}-4ac\) for the time being. In the ring basis
\[1, n\beta=n\frac{\mathbf{D}+\sqrt{\mathbf{D}}}{2}\tag{5}\]
[where \(\beta\) denotes the number defined in \Go{en-eq-611-6}{(6)} on \Go{en-f-FR3-233}{p. 233}], let \(\omega_1\), \(\omega_2\) be represented as follows.
\[\EqKey{en-eq-731-6}\omega_1=e_{11}+e_{12}n\beta,\quad \omega_2=e_{21}+e_{22}n\beta.\tag{6}\]
The equation
\[(\omega_1\overline{\omega}_2+\omega_2\overline{\omega}_1)^{2}-4\omega_2\overline{\omega}_2\cdot\omega_1\overline{\omega}_1=(\omega_1\overline{\omega}_2-\omega_2\overline{\omega}_1)^{2}\]
then gives for the discriminant \(D'\) of the form \((a, b, c)\)
\[\EqKey{en-eq-731-7}N(\mathfrak{a})^{2}D'=(\omega_1\overline{\omega}_2-\omega_2\overline{\omega}_1)^{2}=(e_{11}e_{22}-e_{12}e_{21})^{2}\cdot D\tag{7}\]
so \((a, b, c)\) certainly has a \emph{negative} discriminant \(D'\).

Starting from one positive basis \(\omega_1\), \(\omega_2\) of \(\mathfrak{a}_n\), we get all the others in the form
\[\omega_1'=\alpha\omega_1+\beta\omega_2,\quad \omega_2'=\gamma\omega_1+\delta\omega_2\tag{8}\]
by applying all the substitutions of the homogeneous modular group \(\mathfrak{G}\). If the basis \(\omega_1'\), \(\omega_2'\) gives the form \NFolio{FR3}{278}\((a', b', c')\) by equation \Go{en-eq-730-4}{(4)}, then equations \Go{en-eq-730-3}{(3)} lead to the relations \Go{en-eq-694-5}{(5)} on \Go{en-f-FR3-264}{p. 264} between \((a, b, c)\) and \((a', b', c')\). \emph{To the infinitely many positive bases of the ideal \(\mathfrak{a}_n\) we assign all the forms of the class of forms \(\mathfrak{F}\) that can be represented by \((a, b, c)\), so that the class of forms \(\mathfrak{F}\) corresponds to the ideal \(\mathfrak{a}_n\).} Of course, two bases \(\omega_1\), \(\omega_2\) and \(-\omega_1\), \(-\omega_2\) always give the same form.

Let
\[\mathfrak{a}_n'=\mu\cdot\mathfrak{a}_n=\frac{\alpha}{\beta}\cdot\mathfrak{a}_n\tag{9}\]
be any ideal of the \(n\)th ring equivalent to \(\mathfrak{a}_n\). Here \(\alpha\) and \(\beta\) are ring elements coprime to \(n\). For the corresponding stem ideals we then have by \Go{en-f-FR3-258}{pp. 258} ff.
\[\mathfrak{a}'=\mu\cdot \mathfrak{a},\quad [\beta]\cdot\mathfrak{a}'=[\alpha]\cdot\mathfrak{a}.\]
By rules \Go{en-eq-83-3}{(3)} on \Go{en-f-FR3-25}{p. 25} and \Go{en-eq-90-10}{(10)} on \Go{en-f-FR3-27}{p. 27} it follows that
\[N(\beta)N(\mathfrak{a}')=N(\alpha)N(\mathfrak{a}),\quad N(\mathfrak{a}')=N(\mu)\cdot N(\mathfrak{a}).\tag{10}\]
A basis of \(\mathfrak{a}_n'\) is given by the numbers
\[\omega_1'=\mu\omega_1,\quad \omega_2'=\mu\omega_2.\tag{11}\]
For the quadratic form \((a', b', c')\) belonging to the ideal \(\mathfrak{a}_n'\), we have, as in \Go{en-eq-730-3}{(3)},
\[\begin{gathered} \omega_2'\cdot\overline{\omega}_2'=a'N(\mathfrak{a}'),\quad -(\omega_1'\overline{\omega}_2'+\omega_2'\overline{\omega}_1')=b'N(\mathfrak{a}'), \cdots, \\ \mu\overline{\mu}\cdot\omega_2\overline{\omega}_2=a'N(\mu)N(\mathfrak{a}),\quad -\mu\overline{\mu}(\omega_1\overline{\omega}_2+\omega_2\overline{\omega}_1)=b'N(\mu)N(\mathfrak{a}), \cdots, \end{gathered}\]
so on comparing with \Go{en-eq-730-3}{(3)}, since \(N(\mu)=\mu\overline{\mu}>0\), we find \(a'=a\), \(b'=b\), \(c'=c\). \emph{Two equivalent ideals \(\mathfrak{a}_n\) and \(\mathfrak{a}_n'\) give the same class of forms, so that this class corresponds to the ideal class \(\mathbf{K}\).}

To determine the discriminant \(D'\) of the class of forms \(\mathfrak{F}\), we may take any ideal \(\mathfrak{a}_n\) from the ideal class \(\mathbf{K}\). We choose one whose stem ideal \(\mathfrak{a}\) is ``primitive.'' By \Go{en-eq-727-7}{(7)} of \Go{en-2.3-s5}{§ 5} we have a basis for \(\mathfrak{a}_n\),
\[\EqKey{en-eq-734-12}\omega_1=\frac{-b+i\sqrt{|D|}}{2},\quad \omega_2=a\tag{12}\]
where for the moment \(a\) and \(b\) are used in a new sense. For by \Go{en-eq-727-6}{(6)} of \Go{en-2.3-s5}{§ 5} we have \(a=N(\mathfrak{a})\), and \(b\) is the number so denoted in \Go{en-2.3-s5}{§ 5} that first occurs in \Go{en-eq-726-4}{(4)}. Equations \Go{en-eq-730-3}{(3)}, with the help of \Go{en-eq-727-8}{(8)} of \Go{en-2.3-s5}{§ 5}, give directly
\[\begin{gathered} \omega_2\overline{\omega}_2=a\cdot a=aN(\mathfrak{a}),\quad -(\omega_1\overline{\omega}_2+\omega_2\overline{\omega}_1)=a\cdot b=bN(\mathfrak{a}), \\ \omega_1\overline{\omega}_1=a\cdot c=cN(\mathfrak{a}), \end{gathered}\]
\emph{so that the form belonging to the basis} \Go{en-eq-734-12}{(12)} \emph{is simply \((a, b, c)\), and its discriminant is the ring discriminant \(D\).}

Finally, it is easy to see that the form \((a, b, c)\) just obtained is ``primitive,'' so that its ``divisor'' is \(t=1\). For if an odd prime \(p\) were to divide \(a\), \(b\) and \(c\) at once, then \(p^{2}\) would be a divisor of
\[\EqKey{en-eq-735-13}b^{2}-4ac=D=n^{2}\cdot \mathbf{D}\tag{13}\]
\NFolio{FR3}{279}and thus \(p\) would divide \(n\), since \(\mathbf{D}\) is not divisible by the square of any odd prime \(p\). Thus \(a\) and \(n\) would have the common factor \(p\). This is impossible, for \(\mathfrak{a}\), hence \(\overline{\mathfrak{a}}\) and therefore also \(\mathfrak{a}\cdot\overline{\mathfrak{a}}=[a]\), are coprime to \(n\). If, on the other hand, \(a\), \(b\), \(c\) were all even, then \(n\) (being coprime to \(a\)) would necessarily be odd, and so \(n^{2}\equiv 1 \pmod{8}\) would hold. Since by \Go{en-f-FR3-233}{p. 233} \(\mathbf{D}\) is congruent \(\mkern-8mu\mon{16}\) to either 8 or 12, we would accordingly also have
\[D\equiv 8\text{ or }\equiv 12 \pmod{16}.\]
This contradicts the congruence that follows from \Go{en-eq-735-13}{(13)} for even \(a\), \(b\), \(c\),
\[D=b^{2}-4ac\equiv b^{2} \pmod{16}\]
for the square of an even number is congruent \(\mkern-8mu\mon{16}\) only to 0 or 4. Thus in fact \(t=1\).

We sum up our results so far in the following theorem: \emph{To each ideal class \(\mathbf{K}\) in the \(n\)th ring \(\mathfrak{O}_n\) of the quadratic field \(\mathfrak{K}\) of negative fundamental number \(\mathbf{D}\) there corresponds a uniquely determined class \(\mathfrak{F}\) of primitive positive definite quadratic forms whose negative discriminant is \(D=n^{2}\mathbf{D}\), and all the forms of the class are obtained from any ideal \(\mathfrak{a}_n\) of \(\mathbf{K}\) by the equation}
\[ax^{2}+bxy+cy^{2}=\frac{N(x\omega_2-y\omega_1)}{N(\mathfrak{e}\cdot\mathfrak{a}_n)}\tag{14}\]
\emph{where \(x\), \(y\) are indeterminate quantities and all the positive bases of \(\mathfrak{a}_n\) are to be substituted for \(\omega_1\), \(\omega_2\).} Since \(D'=D\), it follows also from \Go{en-eq-731-7}{(7)} that the norm of the stem ideal \(\mathfrak{a}\) equals the absolute value of the determinant of the four coefficients \(e\) in \Go{en-eq-731-6}{(6)}.

We give the following theorem before turning to the converse of our result: \emph{In every class \(\mathfrak{F}\) of primitive forms we can exhibit a form \((a, b, c)\) with an \(a\) coprime to \(n\).} Start from any form \((a', b', c')\) of the class and let \(p_1\), \(p_2\), \(\cdots\), \(p_{\nu}\) denote the distinct primes dividing \(n\). Define two coprime rational integers \(\alpha\), \(\gamma\) by
\[\alpha=p_1^{\lambda_1}\cdot p_2^{\lambda_2}\cdots p_{\nu}^{\lambda_{\nu}},\quad \gamma=p_1^{\mu_1}\cdot p_2^{\mu_2}\cdots p_{\nu}^{\mu_{\nu}}\]
with the exponents given as follows.
\[\left.\begin{aligned} &\lambda_k=0,\quad \mu_k=1\text{ for }a'\not\equiv 0 \\ &\lambda_k=1,\quad \mu_k=0\text{ for }a'\equiv 0,\quad c'\not\equiv 0 \\ &\lambda_k=0,\quad \mu_k=0\text{ for }a'\equiv 0,\quad c'\equiv 0 \end{aligned}\right\} \pmod{p_k},\quad k=1, 2, \cdots, \nu.\]
Since \(\alpha\) and \(\gamma\) are coprime, we can specify two further rational integers \(\beta\) and \(\delta\) satisfying the equation \(\alpha\delta-\beta\gamma=1\) and thus giving a substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) of the group \(\mathfrak{G}\). Let this substitution give the equivalence of \((a', b', c')\) and \((a, b, c)\), so that in particular by \Go{en-eq-694-4}{(4)} on \Go{en-f-FR3-264}{p. 264}
\[a=\alpha^{2}a'+\alpha\gamma b'+\gamma^{2}c'\]
\NFolio{FR3}{280}holds. We see at once, as required, that in none of the cases distinguished is \(a\) divisible by a prime factor \(p_k\) of \(n\). In the third case (\(a'\) and \(c'\) divisible by \(p_k\)), we need only note that the middle coefficient \(b'\) of the ``primitive'' form \((a', b', c')\) is then not divisible by \(p_k\).

To show that the theorem stated about the classes \(\mathbf{K}\) and \(\mathfrak{F}\) is reversible, we must prove first that \emph{every} class \(\mathfrak{F}\) of primitive forms of discriminant \(D\) is given by a suitable ideal class, and second that \(\mathfrak{F}\) is also obtained from only \emph{one} ideal class \(\mathbf{K}\). From any given class \(\mathfrak{F}\) of primitive forms of discriminant \(D\) we take a form \((a, b, c)\) with first coefficient \(a\) coprime to \(n\) and form the pair of ring elements
\[\EqKey{en-eq-738-15}\omega_1=\frac{-b+i\sqrt{|D|}}{2},\quad \omega_2=a\tag{15}\]
from which, with arbitrary rational integers \(e\), we construct the system of numbers
\[\EqKey{en-eq-738-16}e_1\frac{-b+i\sqrt{|D|}}{2}+e_2a=e_1\omega_1+e_2\omega_2\tag{16}\]
These ring elements \Go{en-eq-738-16}{(16)} taken together form a ring ideal \(\mathfrak{a}_n\). Since we can use 1, \(\omega_1\) as a ring basis and \(\omega_2=a\), to verify property I on \Go{en-f-FR3-250}{p. 250} it suffices to show that \(\omega_1^{2}\) is a number of the system \Go{en-eq-738-16}{(16)}. In fact, we have
\[\omega_1^{2}=-ac-b\frac{-b+i\sqrt{|D|}}{2}=-b\omega_1-c\omega_2.\]
To prove property II on \Go{en-f-FR3-250}{p. 250} we have to show that every ring element can be written as the sum of a number \Go{en-eq-738-16}{(16)} and an integer of the field divisible by \(n\). It suffices to prove this for the basis elements 1, \(\omega_1\). Since it is self-evident for \(\omega_1\), we need only show that the equation
\[1=e_1\omega_1+e_2\omega_2+n\gamma\]
is possible with an integer \(\gamma\) of the field. Take \(e_1=0\), \(e_2\equiv a^{-1} \pmod{n}\), and we find a corresponding rational integer \(\gamma\). Now for the basis \Go{en-eq-738-15}{(15)} of the ideal \Go{en-eq-738-16}{(16)} we find from \Go{en-eq-730-3}{(3)}
\[\omega_2\overline{\omega}_2=a^{2},\quad -(\omega_1\overline{\omega}_2+\omega_2\overline{\omega}_1)=ab,\quad \omega_1\overline{\omega}_1=ac\]
and since the corresponding quadratic form has to be primitive, it is indeed \((a, b, c)\). This proves the first assertion.

It remains to show that the class of forms \(\mathfrak{F}\) is given by only \emph{one} ideal class. We keep the form \((a, b, c)\) of \(\mathfrak{F}\) that we last used and suppose it is given by the basis \(\omega_1'\), \(\omega_2'\) of some ring ideal \(\mathfrak{a}_n'\) according to \Go{en-eq-730-3}{(3)}. Since the positive basis ratio is uniquely determined by the form, we set
\[\frac{\omega_1'}{\omega_2'}=\frac{-b+i\sqrt{|D|}}{2a}=\frac{\omega_1}{\omega_2}\]
\NFolio{FR3}{281}where \(\omega_1\), \(\omega_2\) are to have the meaning \Go{en-eq-738-15}{(15)}. Thus we find \(\omega_1'=\mu\omega_1\), \(\omega_2'=\mu\omega_2\) with a factor of proportionality \(\mu\), for which we get the representation
\[\mu=\frac{\omega_1'}{\omega_1}=\frac{\omega_2'}{\omega_2}=\frac{\omega_2'}{a}\tag{17}\]
Here \(a\) is a ring element coprime to \(n\), and \(\omega_2'\) is a ring element too. We ask whether \([\omega_2']\) and \([n]\) can have a prime ideal factor \(\mathfrak{p}\) in common. Since
\[[a]\cdot[\omega_1']=[\omega_2']\cdot[\omega_1]\]
holds and \(a\) is coprime to \(n\), \(\mathfrak{p}\) would have to divide \([\omega_1']\). Along with \(\omega_1'\) and \(\omega_2'\), every number of \(\mathfrak{a}'=\mathfrak{e}\cdot\mathfrak{a}_n'\) would then be divisible by \(\mathfrak{p}\), so the stem ideal \(\mathfrak{a}'\) belonging to the ring ideal \(\mathfrak{a}_n'\) would not be coprime to \(n\). But since \(\mathfrak{a}'\) is coprime to \(n\), so is \(\omega_2'\), and therefore \(\mu\) is a number of the ray \(\mathfrak{\longs}^{(n)}\). Then \(\mathfrak{a}_n'=\mu\cdot\mathfrak{a}_n\) implies the equivalence \(\mathfrak{a}_n'\sim\mathfrak{a}_n\), as we asserted.

This establishes the following theorem: \emph{All the ideal classes \(\mathbf{K}\) in the \(n\)th ring of the quadratic field of negative fundamental number \(\mathbf{D}\) and all the classes \(\mathfrak{F}\) of primitive positive definite quadratic forms of ring discriminant \(D=n^{2}\mathbf{D}\) are in one-to-one correspondence, so that in particular the number of these classes of forms is the number calculated in} \Go{en-eq-680-5}{(5)} on \Go{en-f-FR3-260}{p. 260}, \emph{namely \(h(D)\).} To repeat, the case \(n=1\) is included. If for the principal class \(\mathbf{K}\) we use the unit ideal \(\mathfrak{e}_n\) with the basis
\[\frac{-1+\sqrt{D}}{2}, 1\text{ or }\frac{\sqrt{D}}{2}, 1\]
then by \Go{en-eq-730-3}{(3)} this basis gives the form \(\left(1, 1, \frac{1-D}{4}\right)\) or \(\left(1, 0, \frac{-D}{4}\right)\), respectively, and thus by \Go{en-eq-707-5}{(5)} on \Go{en-f-FR3-268}{p. 268} the ``principal form.'' We have the following further theorem: \emph{The principal class \(\mathfrak{F}_0\) of forms corresponds to the principal class \(\mathbf{K}_0\) of ring ideals.}

\Head{\SecKey{2.3-s7}\HeadMark{2.3-h741}{§ 7. Composition of Quadratic Forms for D<0}§ 7. Composition of Quadratic Forms for \(D<0\).}
At the end of the preceding chapter our discussion culminated in the ``composition group'' \(\mathfrak{G}_{h(D)}\) of the ring ideal classes in the \(n\)th ring of a quadratic field \(\mathfrak{K}\) (cf. \Go{en-f-FR3-261}{p. 261}). Continuing to assume that \(\mathfrak{K}\) is imaginary, we will show what operation on our classes of forms \(\mathfrak{F}\) and forms \((a, b, c)\) corresponds to composition of the ideal classes, and thus to multiplication of the ideals. This brings us to the theory of ``composition of quadratic forms,'' which \Sp{Gauss} founded in Art. 234 of the ``Disquisitiones arithmeticae''\Qm{38}\Qt{38}{``Arithmetical Investigations''} and \Sp{Dirichlet} considerably simplified\Fn{Cf. Supplement X of the ``Vorlesungen über Zahlentheorie'' of \Sp{Dirichlet-Dedekind} (3rd or 4th ed.).}.

To compose two forms \((a, b, c)\), \((a', b', c')\) of discriminant \(D\), we choose two corresponding ring ideals \(\mathfrak{a}_n\) \NFolio{FR3}{282}and \(\mathfrak{a}_n'\) and take bases \(\omega_1\), \(\omega_2\) and \(\omega_1'\), \(\omega_2'\) for these ideals. The numbers of the ideals are then given by \((x\omega_2-y\omega_1)\) and \((x'\omega_2'-y'\omega_1')\) respectively, with indeterminate rational integers \(x\), \(y\), \(x'\), \(y'\). The product of two such numbers from \(\mathfrak{a}_n\) and \(\mathfrak{a}_n'\) is then always a number in the product \(\mathfrak{a}_n''=\mathfrak{a}_n\cdot\mathfrak{a}_n'\) of the two ideals. Thus if we take a basis \(\omega_1''\), \(\omega_2''\) for \(\mathfrak{a}_n''\), then for any four integers \(x\), \(y\), \(x'\), \(y'\) there are always two definite integers \(x''\), \(y''\) satisfying the equation
\[\EqKey{en-eq-743-1}(x\omega_2-y\omega_1)(x'\omega_2'-y'\omega_1')=x''\omega_2''-y''\omega_1''\tag{1}\]

To derive the basic equations of composition of forms from \Go{en-eq-743-1}{(1)}, we first infer for the conjugate numbers \(\overline{\omega}_1\), \(\overline{\omega}_2\), \(\cdots\) that
\[\EqKey{en-eq-744-2}(x\overline{\omega}_2-y\overline{\omega}_1)(x'\overline{\omega}_2'-y'\overline{\omega}_1')=x''\overline{\omega}_2''-y''\overline{\omega}_1''.\tag{2}\]
The stem ideal \(\mathfrak{a}''\) belonging to \(\mathfrak{a}_n''=\mathfrak{a}_n\cdot\mathfrak{a}_n'\) is the product \(\mathfrak{a}\cdot\mathfrak{a}'\) of the stem ideals \(\mathfrak{a}\) and \(\mathfrak{a}'\) belonging to \(\mathfrak{a}_n\) and \(\mathfrak{a}_n'\) (cf. \Go{en-f-FR3-258}{p. 258}). Thus the equation
\[\EqKey{en-eq-744-3}N(\mathfrak{a})\cdot N(\mathfrak{a}')=N(\mathfrak{a}'').\tag{3}\]
holds. Let \((a'', b'', c'')\) be the quadratic form belonging to the basis \(\omega_1''\), \(\omega_2''\). Multiplying equations \Go{en-eq-743-1}{(1)} and \Go{en-eq-744-2}{(2)} and using \Go{en-eq-744-3}{(3)} and rule \Go{en-eq-730-4}{(4)} on \Go{en-f-FR3-277}{p. 277}, we get
\[\EqKey{en-eq-744-4}(ax^{2}+bxy+cy^{2})(a'x'^{2}+b'x'y'+c'y'^{2})=a''x''^{2}+b''x''y''+c''y''^{2}.\tag{4}\]
If we regard \Go{en-eq-743-1}{(1)} and \Go{en-eq-744-2}{(2)} as linear equations for \(x''\), \(y''\), their determinant is different from 0\Fn{The discriminant of the basis \(\omega_1''\), \(\omega_2''\) does not vanish.}. Solving for \(x''\), \(y''\) gives
\[\EqKey{en-eq-744-5}\left\{\begin{aligned} x''&=\alpha_1xx'+\alpha_2xy'+\alpha_3x'y+\alpha_4yy', \\ y''&=\beta_1xx'+\beta_2xy'+\beta_3x'y+\beta_4yy' \end{aligned}\right.\tag{5}\]
with rational integer coefficients \(\alpha\), \(\beta\)\Fn{Expand the product on the left in \Go{en-eq-743-1}{(1)} and express the four products \(\omega_2\omega_2'\), \(\omega_2\omega_1'\), \(\omega_1\omega_2'\), \(\omega_1\omega_1'\), as numbers in \(\mathfrak{a}_n\cdot\mathfrak{a}_n'\), in the basis \(\omega_1''\), \(\omega_2''\). Comparing with the right side of \Go{en-eq-743-1}{(1)} leads directly to equations \Go{en-eq-744-5}{(5)} and shows that \(\alpha\), \(\beta\) in \Go{en-eq-744-5}{(5)} are integers.}. We say that the form \((a'', b'', c'')\) results from ``composition'' of the two forms \((a, b, c)\) and \((a', b', c')\). By \Go{en-eq-744-4}{(4)} we have the theorem: \emph{The ``composed form'' \((a'', b'', c'')\) goes over under the ``bilinear'' (that is, linear in each of the two pairs of variables \(x\), \(y\) and \(x'\), \(y'\)) substitution} \Go{en-eq-744-5}{(5)} \emph{into the product of the two ``composing forms'' \((a, b, c)\) and \((a', b', c')\).}

As with ideal classes, we denote the class \(\mathfrak{F}''\) of the composed form \((a'', b'', c'')\) symbolically by the product \(\mathfrak{F}\cdot\mathfrak{F}'\) of the two classes \(\mathfrak{F}\) and \(\mathfrak{F}'\) of \((a, b, c)\) and \((a', b', c')\). Following \Sp{Dirichlet}, we can now determine the class \(\mathfrak{F}''\) for two given classes \(\mathfrak{F}\) and \(\mathfrak{F}'\) particularly easily as follows. We first choose from \(\mathfrak{F}\) and \(\mathfrak{F}'\) two forms \((a, b_1, c_1)\) and \((a', b_1', c_1')\) in which \(a\) is \NFolio{FR3}{283}coprime to \(n\) and \(a'\) is coprime to \(a\cdot n\) (theorem on \Go{en-f-FR3-279}{p. 279}). We then use the two substitutions \(\begin{pmatrix} 1, & \beta \\ 0, & 1 \end{pmatrix}\) and \(\begin{pmatrix} 1, & \beta' \\ 0, & 1 \end{pmatrix}\) to pass to the equivalent forms
\[(a, b_1-2\beta a, c_1-\beta b_1+\beta^{2}a),\quad (a', b_1'-2\beta'a', c_1'-\beta'b_1'+\beta'^{2}a').\]
We can now choose the integers \(\beta\) and \(\beta'\) so that
\[\EqKey{en-eq-745-6}\beta a-\beta'a'=\frac{b_1-b_1'}{2},\quad b_1-2\beta a=b_1'-2\beta'a'\tag{6}\]
holds. For since the classes \(\mathfrak{F}\) and \(\mathfrak{F}'\) have the same discriminant, we must have \(b_1'\equiv b_1 \pmod{2}\), so the right side of the first equation \Go{en-eq-745-6}{(6)} is an integer. In addition, \(a\) and \(a'\) are coprime, so the first equation \Go{en-eq-745-6}{(6)} is solvable in integers \(\beta\), \(\beta'\). The two new forms of our classes \(\mathfrak{F}\), \(\mathfrak{F}'\) now have the same middle coefficient \(b\), so we can write them in the form \((a, b, c)\) and \((a', b, c')\). Since they also have the same discriminant \(D\), we have \(ac=a'c'\). But \(a\) and \(a'\) are coprime. Thus \(c'\) is divisible by \(a\), so we can put \(c'=a\cdot c_0\), where \(c_0\) again denotes a rational integer. Finally this also gives \(c=a'\cdot c_0\). We record an intermediate result: \emph{From the two given classes \(\mathfrak{F}\), \(\mathfrak{F}'\) of primitive forms of negative discriminant \(D\) we can in particular take the two forms}
\[\EqKey{en-eq-745-7}(a, b, a'c_0),\quad (a', b, ac_0)\tag{7}\]
\emph{where \(a\) is coprime to \(n\), \(a'\) is coprime to \(a\cdot n\) and \(c_0\) is a rational integer.}

By \Go{en-eq-738-15}{(15)} on \Go{en-f-FR3-280}{p. 280} we form from formulas \Go{en-eq-745-7}{(7)}, as the ideals \(\mathfrak{a}_n\) and \(\mathfrak{a}_n'\) in the classes \(\mathbf{K}\) and \(\mathbf{K}'\) belonging to \(\mathfrak{F}\) and \(\mathfrak{F}'\), the ideals of the numbers
\[\EqKey{en-eq-746-8}ax+\frac{b-i\sqrt{|D|}}{2}y,\quad a'x'+\frac{b-i\sqrt{|D|}}{2}y'\tag{8}\]
with indeterminate rational integers \(x\), \(y\), \(x'\), \(y'\). Multiplication of the two linear forms \Go{en-eq-746-8}{(8)} gives
\[\begin{gathered} \left(ax+\frac{b-i\sqrt{|D|}}{2}y\right)\left(a'x'+\frac{b-i\sqrt{|D|}}{2}y'\right) \\ =(xx'-c_0yy')aa'+(axy'+a'x'y+byy')\frac{b-i\sqrt{|D|}}{2}. \end{gathered}\]
By the definition of the product \(\mathfrak{a}_n\cdot\mathfrak{a}_n'=\mathfrak{a}_n''\) (cf. \Go{en-f-FR3-258}{p. 258}), every number of \(\mathfrak{a}_n''\) can therefore be written in the form
\[\EqKey{en-eq-746-9}aa'x''+\frac{b-i\sqrt{|D|}}{2}y''\tag{9}\]
with rational integers \(x''\), \(y''\). In particular, the product \(\mathfrak{a}_n\cdot\mathfrak{a}_n'\) contains the numbers \(a\cdot a'\), as well as \(a\cdot\frac{b-i\sqrt{|D|}}{2}\) and \(a'\cdot\frac{b-i\sqrt{|D|}}{2}\), \NFolio{FR3}{284}and hence (since \(a\), \(a'\) are coprime) also \(\frac{b-i\sqrt{|D|}}{2}\). Thus conversely every number \Go{en-eq-746-9}{(9)} formed with rational integers \(x''\), \(y''\) is also contained in \(\mathfrak{a}_n''\), so a basis of this ideal is given by
\[\omega_1''=\frac{-b+i\sqrt{|D|}}{2},\quad \omega_2''=a\cdot a'\tag{10}\]
The quadratic form belonging to this basis is
\[(aa')^{-1}\cdot N(x''\omega_2''-y''\omega_1'')=aa'x''^{2}+bx''y''+c_0y''^{2}\tag{11}\]
which under the bilinear substitution
\[\EqKey{en-eq-746-12}x''=xx'-c_0yy',\quad y''=axy'+a'x'y+byy'\tag{12}\]
goes over into the product of the two given forms \Go{en-eq-745-7}{(7)} formed for \(x\), \(y\) and \(x'\), \(y'\) respectively. This gives the following very simple theorem: \emph{If we take from the two given classes of forms \(\mathfrak{F}\), \(\mathfrak{F}'\) two forms} \Go{en-eq-745-7}{(7)} \emph{with \(a\), \(a'\) coprime to each other and to \(n\), then the class \(\mathfrak{F}''=\mathfrak{F}\cdot\mathfrak{F}'\) formed by composition of \(\mathfrak{F}\) and \(\mathfrak{F}'\) is the class of the form}
\[(aa', b, c_0)\tag{13}\]
\emph{which results by the bilinear substitution} \Go{en-eq-746-12}{(12)} \emph{when the forms} \Go{en-eq-745-7}{(7)} \emph{are composed.}

If we always call the classes belonging to two opposite forms \((a, b, c)\) and \((a, -b, c)\) ``opposite'' to one another as well, then, by \Go{en-f-FR3-268}{p. 268}, a class \(\mathfrak{F}\) is opposite to itself if and only if it is ``ambiguous.'' From two opposite classes \(\mathfrak{F}\) and \(\mathfrak{F}'\) (which may also be equal) we take two forms \((a, b, c)\) and \((a, -b, c)\) with \(a\) coprime to \(n\). By \Go{en-eq-738-15}{(15)} on \Go{en-f-FR3-280}{p. 280} the corresponding ideal classes \(\mathbf{K}\) and \(\mathbf{K}'\) contain respectively the ideals \(\mathfrak{a}_n\) and \(\mathfrak{a}_n'\) with the bases
\[\omega_1=\frac{-b+i\sqrt{|D|}}{2}, \omega_2=a\text{ and }\omega_1=-\frac{b+i\sqrt{|D|}}{2}, \omega_2=a.\tag{14}\]
The ideals \(\mathfrak{a}_n\) and \(\mathfrak{a}_n'\) are therefore \emph{conjugate}, so their product \(\mathfrak{a}_n\cdot\mathfrak{a}_n'=[N(\mathfrak{a})]\) is a \emph{principal ideal}.

We can also prove this as follows. The product \(\mathfrak{a}_n\cdot\mathfrak{a}_n'\) contains the three numbers
\[\begin{gathered} a\cdot a,\quad a\frac{b+i\sqrt{|D|}}{2}+a\frac{b-i\sqrt{|D|}}{2}=a\cdot b, \\ \frac{b+i\sqrt{|D|}}{2}\cdot\frac{b-i\sqrt{|D|}}{2}=a\cdot c, \end{gathered}\]
and therefore, since \(a\), \(b\) and \(c\) have no common divisor greater than 1, it contains the number \(a\) as well. Along with \(a\) and \(a\cdot\frac{-b+i\sqrt{|D|}}{2}\), all the numbers
\[\EqKey{en-eq-748-15}a\left(e_1\frac{-b+i\sqrt{|D|}}{2}+e_2\right)\tag{15}\]
\NFolio{FR3}{285}belong to the product \(\mathfrak{a}_n\cdot\mathfrak{a}_n'\). By the definition of the product \(\mathfrak{a}_n\cdot\mathfrak{a}_n'\) (cf. \Go{en-f-FR3-258}{p. 258}), it consists of all the numbers
\[\begin{gathered} \left(ax+\frac{b-i\sqrt{|D|}}{2}y\right)\left(ax'+\frac{b+i\sqrt{|D|}}{2}y'\right) \\ =a\left[(axx'+bxy'+cyy')+(xy'-x'y)\frac{-b+i\sqrt{|D|}}{2}\right] \end{gathered}\]
and all sums of these numbers. Thus each number of \(\mathfrak{a}_n\cdot\mathfrak{a}_n'\) is contained in the system \Go{en-eq-748-15}{(15)}. Since 1, \(\frac{-b+i\sqrt{|D|}}{2}\) is a ring basis, we recognize \(\mathfrak{a}_n\cdot\mathfrak{a}_n'\) as the principal ideal \([a]\). We record the theorem: \emph{Two opposite classes of forms \(\mathfrak{F}\) and \(\mathfrak{F}'\), when composed with one another, always give the ``principal class'' \(\mathfrak{F}_0\), so that we may also denote \(\mathfrak{F}'\), as an element of the composition group \(\mathfrak{G}_h\), by \(\mathfrak{F}^{-1}\).} Since in the equation \(\mathfrak{F}\cdot\mathfrak{F}'=\mathfrak{F}_0\) (where \(\mathfrak{F}_0\) denotes the principal class) each factor on the left is uniquely determined by the other, \emph{a class of forms \(\mathfrak{F}\) composed with itself gives the principal class if and only if it is ambiguous.}

\Head{\SecKey{2.3-s8}\HeadMark{2.3-h749}{§ 8. Classification of Classes of Forms into Genera for D<0}§ 8. Classification of Classes of Forms into Genera for \(\mathbf{D}<0\).}
A rational integer \(m\) is said to be ``representable'' by a form \((a, b, c)\) of negative discriminant \(D\) if there are two rational integers \(x\), \(y\) satisfying the equation
\[\EqKey{en-eq-750-1}m=ax^{2}+bxy+cy^{2}\tag{1}\]
From the process of transformation [cf. \Go{en-eq-694-3}{(3)} ff. on \Go{en-f-FR3-264}{p. 264}] it is clear \emph{that a number \(m\) can be represented by every form of a class if it can be represented by a single form of that class.} We may thus say that \(m\) is ``representable by a class \(\mathfrak{F}\).''

Every number occurring as first coefficient in a form of the class \(\mathfrak{F}\) is representable by \(\mathfrak{F}\), namely by taking \(x=1\), \(y=0\) in the form in question. If from now on we work only with ``primitive'' forms, then by \Go{en-f-FR3-279}{p. 279} we can exhibit in \(\mathfrak{F}\) a form whose first coefficient is coprime to an arbitrarily chosen number. This gives the theorem: \emph{There is one, and hence at once an unlimited number of numbers \(m\) representable by a given class \(\mathfrak{F}\) of primitive forms, all of which are coprime to an arbitrarily chosen rational integer.} For if \(m\) is a first such number, coprime to the arbitrarily chosen number \(\nu\), then (again by the theorem on \Go{en-f-FR3-279}{p. 279}) we can exhibit a further number \(m'\) representable by \(\mathfrak{F}\) that is coprime to \(\nu\cdot m\), then a number \(m''\) coprime to \(\nu\cdot mm'\), and so on.

Since from \Go{en-eq-750-1}{(1)} we have the equation
\[m=ax^{2}-bx(-y)+c(-y)^{2}\]
\NFolio{FR3}{286}\emph{a number \(m\) representable by the class of forms \(\mathfrak{F}\) is always also representable by the opposite class \(\mathfrak{F}^{-1}\).} Further, the following theorem is an immediate consequence of equation \Go{en-eq-744-4}{(4)} on \Go{en-f-FR3-282}{p. 282}. \emph{If the numbers \(m\) and \(m'\) are representable by the primitive classes \(\mathfrak{F}\) and \(\mathfrak{F}'\) respectively, their product \(m\cdot m'=m''\) is representable by the class \(\mathfrak{F}\cdot\mathfrak{F}'=\mathfrak{F}''\) formed by their composition.}

Now let \(m\) and \(m'\) be any two numbers representable by a class \(\mathfrak{F}\) of primitive positive definite forms of discriminant \(D\). Then \(m'\) is also representable by \(\mathfrak{F}^{-1}\), so \(m\cdot m'\) is representable by the principal class \(\mathfrak{F}\cdot\mathfrak{F}^{-1}=\mathfrak{F}_0\) of negative discriminant \(D\). We represent the principal class \(\mathfrak{F}_0\) by the form
\[\left(1, 1, \frac{1-D}{4}\right)\text{ or }\left(1, 0, -\frac{D}{4}\right)\]
according as \(D\equiv 1\) or \(\equiv 0 \pmod{4}\) holds. Accordingly there are two rational integers \(x\), \(y\) giving the representation
\[\EqKey{en-eq-753-2}4mm'=(2x+y)^{2}-Dy^{2}\text{ or }mm'=x^{2}-\tfrac{1}{4}Dy^{2}\tag{2}\]
of the product \(m\cdot m'\).

Let the discriminant \(D\) have the odd (positive) prime divisor \(p\). From \Go{en-eq-753-2}{(2)} it follows that
\[4mm'\equiv(2x+y)^{2}\text{ or }mm'\equiv x^{2} \pmod{p}\]
so that \(m\cdot m'\mon{p}\) is congruent to a square. From this we have the theorem: \emph{All numbers \(m\), \(m'\), \(m''\), \(\cdots\) representable by the class \(\mathfrak{F}\) and coprime to the odd prime divisor \(p\) of the discriminant \(D\) have the same quadratic character with respect to \(p\). They are thus either all quadratic residues or all nonresidues of \(p\), so that using the \Sp{Legendre} symbol we have}
\[\left(\frac{m}{p}\right)=\left(\frac{m'}{p}\right)=\left(\frac{m''}{p}\right)=\cdots\tag{3}\]

The common value \(+1\) or \(-1\) of these \Sp{Legendre} symbols, uniquely determined by the class of forms \(\mathfrak{F}\) and the prime divisor \(p\) of the discriminant \(D\), is called a ``character'' of the class \(\mathfrak{F}\) and will be denoted by \(\chi\). To begin with, each class of forms \(\mathfrak{F}\) thus receives just as many characters \(\chi\), each equal to \(+1\) or \(-1\), as \(D\) has distinct odd prime divisors \(p\). If the two numbers \(m\) and \(m'\) coprime to \(p\) are representable by the classes \(\mathfrak{F}\) and \(\mathfrak{F}'\), we showed above that the number \(m\cdot m'\), likewise coprime to \(p\), is representable by the class \(\mathfrak{F}\cdot\mathfrak{F}'\). For the character of this composed class \(\mathfrak{F}''=\mathfrak{F}\cdot\mathfrak{F}'\) with respect to \(p\) we have
\[\left(\frac{m\cdot m'}{p}\right)=\left(\frac{m}{p}\right)\cdot\left(\frac{m'}{p}\right).\]
Thus the following theorem holds: \emph{If \(\chi\) and \(\chi'\) are the characters of the two classes of forms \(\mathfrak{F}\) and \(\mathfrak{F}'\) with respect to the odd prime divisor \(p\) of the discriminant \NFolio{FR3}{287}\(D\), then the class \(\mathfrak{F}''=\mathfrak{F}\cdot\mathfrak{F}'\) has the character \(\chi''=\chi\cdot\chi'\), so that the characters multiply under composition of classes.} This fact will form the basis of important group-theoretic consequences.

If \(D\) is even but \(\not\equiv 4 \pmod{16}\), we can define one or two further characters for each class of forms \(\mathfrak{F}\). We distinguish the possible remainders of \(D\mon{32}\) and thus exclude the two remainders 4 and 20. In the remaining cases the characters are to be defined as follows.
\[\EqKey{en-eq-756-4}\left\{\begin{aligned} &D\equiv 0 \pmod{32},\quad \left\{\begin{aligned} \chi&=(-1)^{\frac{m-1}{2}}=\left(\frac{-1}{m}\right), \\ \chi'&=(-1)^{\frac{m^{2}-1}{8}}=\left(\frac{2}{m}\right), \end{aligned}\right. \\ &D\equiv 8 \pmod{32},\quad \chi=(-1)^{\frac{m^{2}-1}{8}}=\left(\frac{2}{m}\right), \\ &D\equiv 12, 16\text{ or }28 \pmod{32},\quad \chi=(-1)^{\frac{m-1}{2}}=\left(\frac{-1}{m}\right), \\ &D\equiv 24 \pmod{32},\quad \chi=(-1)^{\frac{m-1}{2}+\frac{m^{2}-1}{8}}=\left(\frac{-2}{m}\right), \end{aligned}\right.\tag{4}\]
In each case \(m\) is taken to be odd. We must first show \emph{that in each case this defines a character of the ``class,''} that is, that each character always has the same value (\(+1\) or \(-1\)) for two numbers \(m\) and \(m'\) representable by the class. In the first or the third case of \Go{en-eq-756-4}{(4)} we have \(\frac{1}{4}D\equiv 0\) or \(\equiv 3 \pmod{4}\), so from the second equation \Go{en-eq-753-2}{(2)} we have
\[m\cdot m'\equiv x^{2}\text{ or }\equiv x^{2}+y^{2} \pmod{4}\]
Since \(m\) and \(m'\) are odd, in the first case \(x\) is odd, and in the second one of \(x\), \(y\) is odd while the other is even. This gives \(m\cdot m'\equiv 1 \pmod{4}\) and hence, as required [cf. \Go{en-eq-606-13}{(13)} on \Go{en-f-FR3-231}{p. 231}],
\[1=\left(\frac{-1}{m\cdot m'}\right)=\left(\frac{-1}{m}\right)\cdot\left(\frac{-1}{m'}\right),\quad \left(\frac{-1}{m}\right)=\left(\frac{-1}{m'}\right).\]
In the first or the second case of \Go{en-eq-756-4}{(4)} we have \(\frac{1}{4}D\equiv 0\) or \(\equiv 2 \pmod{8}\). The second equation \Go{en-eq-753-2}{(2)} gives
\[m\cdot m'\equiv x^{2}\text{ or }\equiv x^{2}-2y^{2} \pmod{8}\]
and hence \(m\cdot m'\equiv\pm 1 \pmod{8}\), which shows that \(\left(\frac{2}{m}\right)\) is a character. Just as easily, in the last case of \Go{en-eq-756-4}{(4)} we see that one of the two congruences \(m\cdot m'\equiv 1\) or \(\equiv 3 \pmod{8}\) holds, which proves that \(\left(\frac{-2}{m}\right)\) is a character in this case. \emph{That} \NFolio{FR3}{288}\emph{the characters just defined also multiply under composition of classes} follows directly from \Go{en-eq-606-13}{(13)} on \Go{en-f-FR3-231}{p. 231}.

We put all the characters defined for a given class \(\mathfrak{F}\) in some order\Fn{We might put the characters belonging to the odd prime divisors \(p\) of \(D\) first, in increasing order of the \(p\). Then we can append the two characters \Go{en-eq-756-4}{(4)} in the order \(\chi\), \(\chi'\), or append the single character \Go{en-eq-756-4}{(4)}, as the case may be.} and call this list the ``total character'' of the class \(\mathfrak{F}\). Then we have the theorem: \emph{The total character of the class \(\mathfrak{F}\) consists of \(\lambda\) individual characters, where \(\lambda\) exceeds the number of distinct prime divisors of \(D\) by one for \(D\equiv 0 \pmod{32}\), is one less for \(D\equiv 4 \pmod{16}\), and equals that number in all other cases.} Since the number 1 is representable by the principal class, \emph{the individual characters in the total character of the principal class \(\mathfrak{F}_0\) are all \(+1\).} Further, the preceding results give the theorem: \emph{If the two classes \(\mathfrak{F}\) and \(\mathfrak{F}'\) give the class \(\mathfrak{F}''=\mathfrak{F}\cdot\mathfrak{F}'\) under composition, we get the total character of \(\mathfrak{F}''\) by multiplying corresponding individual characters of \(\mathfrak{F}\) and \(\mathfrak{F}'\) and putting the products in the chosen order.} We may denote the total character of a class \(\mathfrak{F}\) symbolically by \(\boldsymbol{X}\), or more explicitly by
\[\EqKey{en-eq-757-5}\boldsymbol{X}=(\chi_1, \chi_2, \cdots, \chi_{\lambda}).\tag{5}\]
If the character of \(\mathfrak{F}'\) is then given by \(\boldsymbol{X}'=(\chi_1', \chi_2', \cdots)\), the character \(\boldsymbol{X}''\) of \(\mathfrak{F}''=\mathfrak{F}\cdot\mathfrak{F}'\) can be written symbolically as the product \(\boldsymbol{X}\cdot\boldsymbol{X}'\) of the total characters of \(\mathfrak{F}\) and \(\mathfrak{F}'\). By the theorem just stated this product is defined by
\[\EqKey{en-eq-757-6}\boldsymbol{X}\boldsymbol{X}'=(\chi_1\cdot\chi_1', \chi_2\cdot\chi_2', \cdots, \chi_{\lambda}\cdot\chi_{\lambda}')\tag{6}\]

This leads to some important group-theoretic considerations. First let us call \emph{every} list \Go{en-eq-757-5}{(5)} of \(\lambda\) numbers \(\chi\), each equal to \(+1\) or \(-1\), a ``total character,'' and the \(\chi_1\), \(\chi_2\), \(\cdots\), \(\chi_{\lambda}\) its ``individual characters,'' regardless of whether a particular total character occurs for a class \(\mathfrak{F}\) of discriminant \(D\). If we define the product of two total characters by \Go{en-eq-757-6}{(6)}, the following theorem is clear: \emph{All the \(2^{\lambda}\) combinatorially possible total characters form a commutative group of order \(2^{\lambda}\) under multiplication, in which the identity element is the total character \(\boldsymbol{X}_0=(+1,\penalty300  +1,\penalty300  \cdots,\penalty300  +1)\).} Every divisor of this group has order \(2^{\nu}\) with \(\nu\leqq\lambda\). The total characters actually occurring for the discriminant \(D\) form a group of their own. For if the characters \(\boldsymbol{X}\) and \(\boldsymbol{X}'\) occur, namely for the classes \(\mathfrak{F}\) and \(\mathfrak{F}'\), then \(\boldsymbol{X}\cdot\boldsymbol{X}'\) occurs as well, namely for the class \(\mathfrak{F}\cdot\mathfrak{F}'\). \emph{The number of total characters actually occurring for the classes of forms of discriminant \(D\) is a power \(2^{\nu}\) of 2 with \(\nu\leqq\lambda\). These characters form a group \(\mathfrak{G}_{2^{\nu}}\) of their own under multiplication.}

\NFolio{FR3}{289}This leads to the definition of a ``genus'' \(G\) of classes of forms: \emph{We gather together in one ``genus'' \(G\) of classes of forms all those among the \(h(D)\) classes of forms \(\mathfrak{F}\) that have the same total character. In particular, we call the genus to which the principal class \(\mathfrak{F}_0\) belongs the ``principal genus'' \(G_0\).} Since two classes of forms of the principal genus again give a class of total character \(\boldsymbol{X}_0=(+1,\penalty300  +1,\penalty300  \cdots,\penalty300  +1)\) when composed, we have the following result: \emph{The classes of forms of the principal genus \(G_0\) form a normal divisor of the commutative composition group \(\mathfrak{G}_{h(D)}\). Its complement is isomorphic to the group \(\mathfrak{G}_{2^{\nu}}\) of total characters actually occurring for \(D\), so the divisor has index \(2^{\nu}\) and order \(2^{-\nu}h(D)\).} If we compose the classes of the principal genus with any of the \(h(D)\) classes \(\mathfrak{F}\), the products are all classes of the genus \(G\) to which \(\mathfrak{F}\) belongs and, as is easy to show, indeed exhaust this genus \(G\). In particular, it also follows \emph{that \(2^{\nu}\) divides the class number \(h(D)\) and that all \(2^{\nu}\) genera contain the same number of classes, namely \(2^{-\nu}h(D)\).}

From the law of quadratic reciprocity we can now conclude \emph{that the number \(2^{\nu}\) of genera \(G\) cannot be greater than \(2^{\lambda-1}\).} From a given class we take a form \((k, l, m)\) with \(m\) coprime to \(2D\)\Fn{Cf. the second theorem on \Go{en-f-FR3-279}{p. 279}, and note that \((m, -l, k)\) is equivalent to the form \((k, l, m)\).}. The third coefficient \(m\) of the form is representable by the class and can thus be used to determine the \(\lambda\) characters \(\chi_1\), \(\chi_2\), \(\cdots\), \(\chi_{\lambda}\) of the class \(\mathfrak{F}\). Since \((k, l, m)\) has discriminant \(D\), we find
\[D=l^{2}-4km,\quad D\equiv l^{2} \pmod{m}.\]
Like \(D\), \(l\) is not divisible by any prime divisor of \(m\). Using the \Sp{Legendre} symbol as generalized by \Sp{Jacobi} (cf. \Go{en-f-FR3-231}{p. 231}), we thus have from the preceding congruence
\[\EqKey{en-eq-760-7}\left(\frac{D}{m}\right)=1.\tag{7}\]
Now put
\[\EqKey{en-eq-760-8}D=-P\cdot Q^{2}\tag{8}\]
where \(Q^{2}\) denotes the greatest square of a rational integer dividing \(D\), so that \(P\) is a positive rational integer made up entirely of distinct prime factors. By rules \Go{en-eq-602-8}{(8)} and \Go{en-eq-603-11}{(11)} on \Go{en-f-FR3-228}{pp. 228} ff. it follows from \Go{en-eq-760-7}{(7)} and \Go{en-eq-760-8}{(8)} that
\[\left(\frac{D}{m}\right)=\left(\frac{-P\cdot Q^{2}}{m}\right)=(-1)^{\frac{m-1}{2}}\left(\frac{P}{m}\right)=1,\quad \left(\frac{P}{m}\right)=(-1)^{\frac{m-1}{2}}.\]

\NFolio{FR3}{290}If first \(P\) is \emph{odd}, apply the law of reciprocity \Go{en-eq-605-12}{(12)} on \Go{en-f-FR3-230}{p. 230} to the left side of the last equation to find
\[(-1)^{\frac{m-1}{2}\cdot\frac{P+1}{2}}\left(\frac{m}{P}\right)=\left(\frac{-1}{m}\right)^{\frac{P+1}{2}}\left(\frac{m}{P}\right)=+1.\]
If \(P\neq 1\), let \(p\), \(p'\), \(\cdots\) be the prime divisors of \(P\). Using rule \Go{en-eq-607-14}{(14)} on \Go{en-f-FR3-231}{p. 231}, we transform the last equation into
\[\EqKey{en-eq-761-9}\left(\frac{-1}{m}\right)^{\frac{P+1}{2}}\prod\left(\frac{m}{p}\right)=+1\tag{9}\]
where the product is taken over the prime divisors of \(P\) or is to be replaced by 1 (in the case \(P=1\)). If now \(P\equiv 3 \pmod{4}\), so that \(P\neq 1\), the first factor on the left in \Go{en-eq-761-9}{(9)} equals 1, and the product is made up of a number of characters \(\chi\), at least one. We thus arrive at a relation
\[\EqKey{en-eq-761-10}\chi\cdot\chi'\cdot\chi''\cdots=+1\tag{10}\]
where on the left there is at least one character and in any case all the characters are distinct. Which characters are involved depends only on \(P\), hence on \(D\), and not on the given class \(\mathfrak{F}\). Thus relation \Go{en-eq-761-10}{(10)} holds for the corresponding individual characters in the various total characters actually occurring. Hence \emph{one} system of corresponding individual characters is either determined [namely when there is only one factor on the left in \Go{en-eq-761-10}{(10)}, so all the individual characters of the system equal \(+1\)], or \emph{one} such system is uniquely determined by the others. In either case only half of the \(2^{\lambda}\) combinatorially possible systems \((\chi_1,\penalty300  \chi_2,\penalty300  \cdots,\penalty300  \chi_{\lambda})\) are left for the total characters actually occurring, namely \(2^{\lambda-1}\) systems. So for \(P\equiv 3 \pmod{4}\) our assertion about the number of genera is proved.

Since the last argument repeats word for word in all the remaining cases, in each case we need only carry the reasoning far enough to exhibit a relation \Go{en-eq-761-10}{(10)} with at least one factor on the left. If \(P\equiv 1 \pmod{4}\), then since \(D\not\equiv 3 \pmod{4}\), it follows from \Go{en-eq-760-8}{(8)} that \(Q\equiv 0 \pmod{2}\). This gives \(Q^{2}\equiv 0\) or \(\equiv 4 \pmod{16}\), and thus \(D\equiv 0\) or \(\equiv 12 \pmod{16}\). By \Go{en-eq-756-4}{(4)} on \Go{en-f-FR3-287}{p. 287} \(\left(\frac{-1}{m}\right)\) is a character in either case, and from \Go{en-eq-761-9}{(9)}, whether \(P=1\) or \(>1\), we obtain the desired relation \Go{en-eq-761-10}{(10)}.

There remains the case in which \(P\) is \emph{even}, and thus equals \(2P'\), twice an odd number \(P'\) made up entirely of distinct positive primes. We have the equations
\[D=-2P'\cdot Q^{2},\quad \left(\frac{2P'}{m}\right)=(-1)^{\frac{m-1}{2}}\tag{11}\]
\NFolio{FR3}{291}and from the second we draw the following conclusion by the law of reciprocity \Go{en-eq-605-12}{(12)} on \Go{en-f-FR3-230}{p. 230}.
\[\EqKey{en-eq-763-12}(-1)^{\frac{m-1}{2}\cdot\frac{P'+1}{2}+\frac{m^{2}-1}{8}}\left(\frac{m}{P'}\right)=+1.\tag{12}\]
From \(D\equiv 0 \pmod{4}\) we get \(Q\equiv 0 \pmod{2}\), and hence \(2Q^{2}\equiv 0\) or \(\equiv 8 \pmod{32}\). If \(2Q^{2}\equiv 0 \pmod{32}\), then in \Go{en-eq-763-12}{(12)} we have one of the two equations
\[\left(\frac{-1}{m}\right)\left(\frac{2}{m}\right)\left(\frac{m}{P'}\right)=+1,\quad \left(\frac{2}{m}\right)\left(\frac{m}{P'}\right)=+1\]
and thus in either case a desired relation \Go{en-eq-761-10}{(10)}. If \(2Q^{2}\equiv 8 \pmod{32}\), then \(D\equiv-8P' \pmod{32}\) follows. If now \(P'\equiv 1 \pmod{4}\), so that \(D\equiv 24 \pmod{32}\), it follows from \Go{en-eq-763-12}{(12)} that
\[\left(\frac{-2}{m}\right)\left(\frac{m}{P'}\right)=+1.\]
But if \(P'\equiv 3 \pmod{4}\), so that \(D\equiv 8 \pmod{32}\), we get from \Go{en-eq-763-12}{(12)}
\[\left(\frac{2}{m}\right)\left(\frac{m}{P'}\right)=+1.\]
In either case we have again established a relation \Go{en-eq-761-10}{(10)}, completing the proof of our assertion that the number of genera is \(\leqq 2^{\lambda-1}\).

\Sp{Gauss} developed the idea of dividing the \(h(D)\) classes of forms \(\mathfrak{F}\) into genera \(G\) in Art. 229 ff. of the ``Disquisitiones arithmeticae.'' He also stated and proved the important theorem \emph{that the number of genera is exactly equal to the upper bound \(2^{\lambda-1}\) just determined.} His proof of this theorem by arithmetic means is very long. The analytic methods introduced by \Sp{Dirichlet}, which we used above to determine the class number \(h(D)\), allow a much shorter proof of the kind usually preferred in more recent books on the theory of numbers\Fn{Cf., for example, \Sp{Dirichlet-Dedekind}, ``Vorlesungen über Zahlentheorie,'' § 124 of the \(3\)rd or \(4\)th ed.}. But as \Sp{Dedekind} points out in the place cited, § 125, this theorem can be deduced very briefly from \Sp{Dirichlet}'s well-known theorem on the occurrence of primes in arithmetic progressions. The proof runs as follows.

For a given \(D\) we can define \(\lambda\) characters \(\chi_1\), \(\chi_2\), \(\cdots\), \(\chi_{\lambda}\) as above for every positive rational integer \(m\) coprime to \(2D\). If we choose a total character \(\boldsymbol{X}\) at will from the \(2^{\lambda}\) combinatorially possible ones, there are numbers \(m\) with exactly the chosen character. For choosing \(\boldsymbol{X}\) restricts \(m\) only modulo each odd prime divisor \(p\) of \(D\), and perhaps also \(\mkern-8mu\mon{8}\), but it can always be chosen as required for these individual moduli. Along with \(m\), all numbers of the arithmetic \NFolio{FR3}{292}progression \(m\), \(m+2D\), \(m+4D\), \(m+6D\), \(\cdots\) have the same total character \(\boldsymbol{X}\). Note here that for even \(D\) these numbers are also congruent \(\mkern-8mu\mon{8}\). Since the initial term and the difference of this arithmetic progression are coprime, there are (infinitely many) primes in it by the theorem of \Sp{Dirichlet} just cited. We thus choose a prime \(m\) with the prescribed character \(\boldsymbol{X}\).

Let us now take \emph{any} one of the \(2^{\lambda-1}\) characters \(\boldsymbol{X}\) satisfying relation \Go{en-eq-761-10}{(10)}. It is easily seen that in all the cases just distinguished we can go back from relation \Go{en-eq-761-10}{(10)} to the equation
\[\left(\frac{D}{m}\right)=+1\]
Since \(m\) is prime and coprime to \(D\), the left side of this equation is the original \Sp{Legendre} symbol, that is, \(D\) is a quadratic residue of \(m\). There is therefore a rational integer \(l\) satisfying the congruence
\[l^{2}\equiv D \pmod{m}\]
Since \(m\) is odd, we also choose \(l\) so that
\[l\equiv D \pmod{2}\]
holds. Then whether \(D\equiv 0\) or \(\equiv 1 \pmod{4}\), we find
\[l^{2}-D\equiv 0 \pmod{4},\text{ so }l^{2}-D\equiv 0 \pmod{4m}\]
If accordingly we write
\[l^{2}-D=4km\]
with rational integer \(k\), then \((k, l, m)\) is a primitive positive definite form (since \(D\), \(m\) are coprime) of discriminant \(D\), and the number \(m\) representable by this form has the prescribed character \(\boldsymbol{X}\). This proves the last theorem.

\selectlanguage{english}\frenchspacing
\UnitStart{2.4}{PART TWO, CHAPTER 4}{2.4. Class Invariants and Class Equations}
\Source{Braunschweig: Vieweg, 1928, pp.~292--389}
\PaperTitle{Chapter Four.\NL Class Invariants and Class Equations.}
\Head{\SecKey{2.4-s1}\HeadMark{2.4-h767}{§ 1. The Principal Congruence Group of Level s}§ 1. The Principal Congruence Group of Level \(s\).}
The appearance of the modular group in the theory of quadratic fields and quadratic forms points to a connection between this theory and elliptic functions. This connection is usually developed in terms of ``complex multiplication'' of doubly periodic functions. This subject, however, is of secondary importance. The real basis of the connection is arithmetic and is provided by certain divisors of the modular group that can be characterized by congruences, and \NFolio{FR3}{293}by their ``DB.'' We begin by returning to the notion of the ``principal congruence group of level \(s\),'' already touched on in \GoV{II}{en-f-FR2-91}{II, 91}, which must be developed more fully here because of its fundamental importance.

Take the modular group \(\mathfrak{G}\) to begin with in its homogeneous form (cf. \GoV{II}{en-f-FR2-78}{II, 78}), and let \(U\), \(V\), \(W\), \(\cdots\) denote substitutions in \(\mathfrak{G}\), with \(S\) and \(T\) denoting in particular the generating substitutions of \(\mathfrak{G}\) given in \GoV{II}{en-f-FR2-82}{II, 82}. Two substitutions
\[V=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix},\quad V'=\begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix}\]
of \(\mathfrak{G}\) are called congruent with respect to the positive rational integer \(s\), or congruent \(\mkern-8mu\mon{s}\) for short, if
\[\alpha'\equiv\alpha,\quad \beta'\equiv\beta,\quad \gamma'\equiv\gamma,\quad \delta'\equiv\delta \pmod{s}\tag{1}\]
holds. We combine these four congruences into \(V'\equiv V \pmod{s}\) for short. If in particular \(V\) is congruent to the identity substitution (which plays the part of the identity in \(\mathfrak{G}\) and is denoted by 1), we write \(V\equiv 1 \pmod{s}\). From the law of composition of two substitutions (cf. \GoV{II}{en-f-FR2-77}{II, 77}) we easily read off two theorems. If one of the two substitutions \(V\), \(V'\) is congruent to 1, then \(V\cdot V'\) is congruent to the other. If the two substitutions \(V\) and \(V'\) are congruent to each other \(\mkern-8mu\mon{s}\), then \(V'\cdot V^{-1}\) is congruent to 1.

This gives the fundamental conclusion: \emph{All the substitutions of \(\mathfrak{G}\) congruent to 1} \(\mkern-8mu\mon{s}\) \emph{form a normal divisor of finite index, called the ``principal congruence group of level \(s\)'' and denoted by \(\mathfrak{H}_{(s)}\). Each of its cosets consists of all the substitutions that are} \(\mkern-8mu\mon{s}\) \emph{congruent to one of them.} For if both substitutions \(V\), \(V'\) are congruent to 1 \(\mkern-8mu\mon{s}\), then \(V\cdot V'\) is congruent to each of them and hence also to 1. This gives the existence of the group \(\mathfrak{H}_{(s)}\). If, on the other hand, \(V\equiv 1 \pmod{s}\) and \(U\) is any substitution of \(\mathfrak{G}\), we have \(U\cdot V\cdot U^{-1}\equiv 1\) as well, since \(U\cdot V\equiv U\) and hence by the second theorem \((U\cdot V)\cdot U^{-1}=U\cdot V\cdot U^{-1}\equiv 1\). Thus \(\mathfrak{H}_{(s)}\) is a normal divisor. If we now decompose the group \(\mathfrak{G}\) according to the divisor \(\mathfrak{H}_{(s)}\) into the cosets
\[\EqKey{en-eq-770-2}\mathfrak{G}=\mathfrak{H}_{(s)}+\mathfrak{H}_{(s)}\cdot U_1+\mathfrak{H}_{(s)}\cdot U_2+\cdots\tag{2}\]
then by the first theorem all the substitutions of \(\mathfrak{H}_{(s)}\cdot U_k\) are congruent to \(U_k\). And finally, if \(W\equiv U_k\), then \(W\cdot U_k^{-1}=V\equiv 1\), so \(W=V\cdot U_k\) is contained in \(\mathfrak{H}_{(s)}\cdot U_k\). The index of \(\mathfrak{H}_{(s)}\) is finite, since in any case there are only finitely many substitutions incongruent \(\mkern-8mu\mon{s}\) in \(\mathfrak{G}\).

We can represent each coset \(\mathfrak{H}_{(s)}\cdot U_k\) on the right in \Go{en-eq-770-2}{(2)} by the array \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) of the four least nonnegative residues \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) supplied by the substitutions of \(\mathfrak{H}_{(s)}\cdot U_k\). The equation \(\alpha\delta-\beta\gamma=1\) is then replaced by the congruence
\[\EqKey{en-eq-771-3}\alpha\delta-\beta\gamma\equiv 1 \pmod{s}.\tag{3}\]
\NFolio{FR3}{294}All the arrays \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) supplied by \(\mathfrak{G}\) that are incongruent \(\mkern-8mu\mon{s}\) are then the elements of the complementary group belonging to the normal divisor \(\mathfrak{H}_{(s)}\). They compose by the same law as the substitutions of the group \(\mathfrak{G}\) itself, with the sole difference that after every composition we must reduce the resulting four numbers \(\mkern-8mu\mon{s}\) again to their least nonnegative residues. We will first count how many solutions of congruence \Go{en-eq-771-3}{(3)} in integers \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are incongruent \(\mkern-8mu\mon{s}\). This will give us an upper bound for the index of our normal divisor \(\mathfrak{H}_{(s)}\).

In each solution of congruence \Go{en-eq-771-3}{(3)}, the two numbers \(\alpha\), \(\beta\) have a greatest common divisor \(\tau\) coprime to \(s\). We say in this sense that \(\alpha\), \(\beta\) form a ``residue pair coprime to \(s\).'' Let \(\chi(s)\) be the number of such residue pairs incongruent \(\mkern-8mu\mon{s}\). To determine \(\chi(s)\) we first prove the theorem that if \(s\) decomposes into the product \(s_1\cdot s_2\) of two coprime factors \(s_1\) and \(s_2\), then
\[\EqKey{en-eq-772-4}\chi(s)=\chi(s_1\cdot s_2)=\chi(s_1)\cdot\chi(s_2).\tag{4}\]
To begin with, every pair \(\alpha\), \(\beta\) uniquely gives two pairs \(\alpha_1\), \(\beta_1\) and \(\alpha_2\), \(\beta_2\) from the lists of \(\chi(s_1)\) and \(\chi(s_2)\) pairs belonging to \(s_1\) and \(s_2\) respectively, by reducing \(\alpha\), \(\beta\) \(\mkern-8mu\mon{s_1}\) and \(\mkern-8mu\mon{s_2}\) respectively to their least nonnegative residues. For example, for the pair \(\alpha_1\), \(\beta_1\) we have
\[\EqKey{en-eq-772-5}\alpha=\alpha_1+a_1s_1,\quad \beta=\beta_1+b_1s_1\tag{5}\]
with integers \(a_1\), \(b_1\). This shows that a divisor \(\tau>1\) of \(\alpha_1\), \(\beta_1\) and \(s_1\) would also divide \(\alpha\), \(\beta\) and \(s=s_1\cdot s_2\). Conversely any two residue pairs \(\alpha_1\), \(\beta_1\) and \(\alpha_2\), \(\beta_2\), coprime to \(s_1\) and \(s_2\) respectively, uniquely give a residue pair \(\alpha\), \(\beta\) for \(s\). For if we start with \(\alpha_1\), \(\beta_1\) and write down equations \Go{en-eq-772-5}{(5)}, then, since \(s_1\) is coprime to \(s_2\), we can in fact pick two numbers \(a_1\), \(b_1\), and only two, from the list 0, 1, 2, \(\cdots\), \(s_2-1\) that satisfy the requirement \(\alpha\equiv\alpha_2\), \(\beta\equiv\beta_2 \pmod{s_2}\) and give numbers \(\alpha\), \(\beta\) in the list 0, 1, 2, \(\cdots\), \(s-1\). The pair \(\alpha\), \(\beta\) is also certainly coprime to \(s\), since it is coprime to both \(s_1\) and \(s_2\). This proves rule \Go{en-eq-772-4}{(4)}.

If \(s=p^{\nu}\) is a prime power, then if \(\alpha\) is one of the \((p^{\nu}-p^{\nu-1})\) residues not divisible by \(p\), we are still free to choose \(\beta\) from all \(p^{\nu}\) residues. But if \(\alpha\) is one of the \(p^{\nu-1}\) residues divisible by \(p\), then \(\beta\) is restricted to the \((p^{\nu}-p^{\nu-1})\) residues not divisible by \(p\). Thus we find
\[\chi(p^{\nu})=p^{\nu}(p^{\nu}-p^{\nu-1})+p^{\nu-1}(p^{\nu}-p^{\nu-1})=p^{2\nu}\left(1-\frac{1}{p^{2}}\right).\tag{6}\]
Now by rule \Go{en-eq-772-4}{(4)} it follows at once that if the decomposition of \(s\) into powers of distinct primes is given by
\[\EqKey{en-eq-773-7}s=p_1^{\nu_1}\cdot p_2^{\nu_2}\cdot p_3^{\nu_3}\cdots\tag{7}\]
\NFolio{FR3}{295}then the number \(\chi(s)\) of residue pairs \(\alpha\), \(\beta\) coprime to \(s\) and incongruent \(\mkern-8mu\mon{s}\) is given by
\[\EqKey{en-eq-773-8}\chi(s)=s^{2}\left(1-\frac{1}{p_1^{2}}\right)\left(1-\frac{1}{p_2^{2}}\right)\left(1-\frac{1}{p_3^{2}}\right)\cdots\tag{8}\]

For a given pair \(\alpha\), \(\beta\) we will now determine the number of solutions of \Go{en-eq-771-3}{(3)} in integers \(\gamma\), \(\delta\) that are incongruent \(\mkern-8mu\mon{s}\). If \(t\) is the greatest common divisor of \(\alpha\) and \(s\), then \(\gamma\) must satisfy the congruence
\[\beta\gamma\equiv-1,\quad \gamma\equiv-\beta^{-1} \pmod{t}\]
(\(\beta\) is coprime to \(t\)). If \(\gamma_0\) is the least positive solution, we have in all the \(s_0\) solutions incongruent \(\mkern-8mu\mon{s}\) given by \(\gamma_0\), \(\gamma_0+t\), \(\gamma_0+2t\), \(\cdots\), \(\gamma_0+(s_0-1)t\), where the number \(s_0\) is to be calculated from \(s=s_0\cdot t\). For each \(\gamma\) we still have to calculate \(\delta\) from
\[\frac{\alpha}{t}\cdot\delta\equiv\frac{1+\beta\gamma}{t} \pmod{s_0}\]
Since the coefficient of \(\delta\) is coprime to the modulus \(s_0\), we have a least nonnegative solution \(\delta_0\), from which we calculate all the solutions incongruent \(\mkern-8mu\mon{s}\), namely \(\delta_0\), \(\delta_0+s_0\), \(\delta_0+2s_0\), \(\cdots\), \(\delta_0+(t-1)s_0\). There are \(t\) solutions, so for the pair \(\alpha\), \(\beta\) we get \(s_0\cdot t=s\) solutions of congruence \Go{en-eq-771-3}{(3)} in all. From \Go{en-eq-773-8}{(8)} we further have the following: \emph{Congruence} \Go{en-eq-771-3}{(3)} \emph{has in all}
\[s\chi(s)=s^{3}\left(1-\frac{1}{p_1^{2}}\right)\left(1-\frac{1}{p_2^{2}}\right)\left(1-\frac{1}{p_3^{2}}\right)\cdots\tag{9}\]
\(\mkern-8mu\mon{s}\) \emph{incongruent solutions in integers \(\alpha\), \(\beta\), \(\gamma\), \(\delta\).} This gives the upper bound for the index of the principal congruence group \(\mathfrak{H}_{(s)}\) of level \(s\).

Now let \(\alpha_0\), \(\beta_0\), \(\gamma_0\), \(\delta_0\) be any one of the \(s\cdot\chi(s)\) solutions of congruence \Go{en-eq-771-3}{(3)}. We ask whether there is a substitution in the modular group whose four coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) give exactly the four numbers \(\alpha_0\), \(\beta_0\), \(\gamma_0\), \(\delta_0\) upon reduction \(\mkern-8mu\mon{s}\). To begin with, we can easily specify two coprime numbers \(\alpha\), \(\beta\) satisfying the conditions
\[\EqKey{en-eq-775-10}\alpha\equiv\alpha_0,\quad \beta\equiv\beta_0 \pmod{s}\tag{10}\]
We set \(\beta=\beta_0\) and denote by \(\beta_0'\) the product of those prime divisors of \(\beta=\beta_0\) that do not divide \(s\). Then we can find an integer \(a\) satisfying the congruence
\[as\equiv 1-\alpha_0 \pmod{\beta_0'}\]
Put \(\alpha=\alpha_0+as\), and we have \(\alpha\equiv 1 \pmod{\beta_0'}\), so that none of the prime divisors gathered in the product \(\beta_0'\) divides \(\alpha\). If \(\alpha\) and \(\beta\) have a common prime divisor, then, it must be a prime divisor of \(\beta\) that also divides \(s\). But this divisor of \(s\) would then divide \(\alpha_0\) and \(\beta_0\) as well, contrary to our assumption.

To the two coprime numbers \(\alpha\), \(\beta\) satisfying \Go{en-eq-775-10}{(10)} we now add two numbers \(\gamma'\), \(\delta'\) that together with them satisfy the equation \(\alpha\delta'-\beta\gamma'=1\). \NFolio{FR3}{296}Every pair
\[\EqKey{en-eq-776-11}\gamma=\gamma'+\nu\alpha,\quad \delta=\delta'+\nu\beta,\quad \nu=0, \pm 1, \pm 2, \pm 3, \cdots\tag{11}\]
then satisfies the equation \(\alpha\delta-\beta\gamma=1\). Since \(\alpha\), \(\beta\) are coprime, in \Go{en-eq-776-11}{(11)} we have exactly \(s\) pairs \(\gamma\), \(\delta\) incongruent \(\mkern-8mu\mon{s}\), which we can get for \(\nu=0,\penalty300  1,\penalty300  2,\penalty300  \cdots,\penalty300  s-1\), for example. These \(s\) pairs of numbers \(\gamma\), \(\delta\), when reduced \(\mkern-8mu\mon{s}\) to their least nonnegative residues, give exactly \(s\) incongruent solution pairs \(\gamma_0\), \(\delta_0\) for congruence \Go{en-eq-771-3}{(3)} with the \(\alpha_0\), \(\beta_0\) we have here. There are no more solution pairs at all, so one of our quadruples \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), reduced \(\mkern-8mu\mon{s}\), does indeed give the specified \(\alpha_0\), \(\beta_0\), \(\gamma_0\), \(\delta_0\). \emph{Thus for all \(s\chi(s)\) incongruent solutions of congruence} \Go{en-eq-771-3}{(3)} \emph{there are congruent substitutions in the group \(\mathfrak{G}\), so the index of the principal congruence group of level \(s\) is exactly \(s\chi(s)\). As the complement of this normal divisor \(\mathfrak{H}_{(s)}\) of the group \(\mathfrak{G}\) we can take simply ``the modular group reduced} \(\mkern-8mu\mon{s}\)\emph{,'' which we will denote by \(\mathfrak{G}_{s\chi(s)}\).}

The preceding reasoning applies at once to the nonhomogeneous modular group with minor changes. Since here we may change the signs of the four coefficients simultaneously without changing the substitution, two nonhomogeneous substitutions \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) and \(\begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix}\) are called congruent \(\mkern-8mu\mon{s}\) if the congruences
\[\alpha'\equiv\pm\alpha,\quad \beta'\equiv\pm\beta,\quad \gamma'\equiv\pm\gamma,\quad \delta'\equiv\pm\delta \pmod{s}\tag{12}\]
hold either only for the upper signs or only for the lower signs. In the case \(s=2\), two such substitutions are indeed congruent in the previous sense as well, that is, as homogeneous substitutions. But for all levels \(s>2\), each nonhomogeneous substitution is given by two homogeneous substitutions that are incongruent \(\mkern-8mu\mon{s}\). We therefore record the following theorem: \emph{In the nonhomogeneous modular group \(\mathfrak{G}\) the substitutions} \(\mkern-8mu\mon{s}\) \emph{congruent to 1 form a normal divisor of index \(\frac{1}{2}s\chi(s)\), whose complement is ``the nonhomogeneous modular group reduced} \(\mkern-8mu\mon{s}\)\emph{'' \(\mathfrak{G}_{\frac{1}{2}s\chi(s)}\) of order \(\frac{1}{2}s\chi(s)\). The sole exception occurs for \(s=2\), where the index and the order of the complement are equal to \(s\chi(s)\), that is, to 6.}

\Head{\SecKey{2.4-s2}\HeadMark{2.4-h778}{§ 2. Transformation Groups and Transformation Polygons}§ 2. Transformation Groups and Transformation Polygons.}
We take the nonhomogeneous modular group, the only one we will work with from here on, to be decomposed according to the principal congruence group of level \(s\) into the \(\frac{1}{2}s\chi(s)\) cosets
\[\mathfrak{G}=\mathfrak{H}_{(s)}+\mathfrak{H}_{(s)}\cdot U_1+\mathfrak{H}_{(s)}\cdot U_2+\cdots\tag{1}\]
Every divisor of \(\mathfrak{G}\) containing \(\mathfrak{H}_{(s)}\) consists of a certain number of cosets \(\mathfrak{H}_{(s)}\), \(\mathfrak{H}_{(s)}\cdot U_i\), \(\mathfrak{H}_{(s)}\cdot U_k\), \(\cdots\), of which \(\mathfrak{H}_{(s)}\) itself stands first. Each such divisor can thus be defined ``arithmetically,'' in that it comprises all the substitutions of \(\mathfrak{G}\) congruent \(\mkern-8mu\mon{s}\) to one of the substitutions 1, \(U_i\), \(U_k\), \(\cdots\), and in this \NFolio{FR3}{297}sense is called a ``congruence group of level \(s\)''\Fn{One can make this definition stricter by saying that a congruence group ``properly belongs to level \(s\)'' if it cannot already be defined by congruences with respect to a lower modulus.}. It is clear that the substitutions 1, \(U_i\), \(U_k\), \(\cdots\), whose number we will call \(\mu\), when reduced \(\mkern-8mu\mon{s}\), form a divisor \(\mathfrak{G}_{\mu}\) on their own in the finite group \(\mathfrak{G}_{\frac{1}{2}s\chi(s)}\), which we introduced as the complement of the normal divisor \(\mathfrak{H}_{(s)}\) and could also define as the modular group reduced \(\mkern-8mu\mon{s}\). From the order \(\mu\) of this divisor we easily calculate the index of the congruence group in question, as a divisor of \(\mathfrak{G}\), to be \(\frac{1}{2}s\chi(s)\cdot\mu^{-1}\). We see further that conversely to each divisor \(\mathfrak{G}_{\mu}\) of \(\mathfrak{G}_{\frac{1}{2}s\chi(s)}\) there corresponds a congruence group of level \(s\) of index \(\frac{1}{2}s\chi(s)\cdot\mu^{-1}\) in \(\mathfrak{G}\), consisting of all substitutions of \(\mathfrak{G}\) that are congruent \(\mkern-8mu\mon{s}\) to those of \(\mathfrak{G}_{\mu}\). Finding all the congruence groups thus comes down to breaking down the finite group \(\mathfrak{G}_{\frac{1}{2}s\chi(s)}\) into all its divisors.

A special kind of congruence group of level \(s\) occurs in the ``transformations of degree \(s\)'' of the modular function \(J(\omega)\), introduced in \GoV{II}{en-f-FR2-84}{II, 84} as an invariant of the modular group. Among these transformations of degree \(s\) (which we will shortly consider more generally), we call in particular the replacement of \(\omega\) by \(s\cdot\omega\) the ``first principal transformation.'' Making this replacement leads to the ``transformed invariant''
\[\EqKey{en-eq-780-2}J'(\omega)=J(s\omega).\tag{2}\]
By the fundamental properties of \(J(\omega)\) (cf. \GoV{II}{en-f-FR2-85}{II, 85}), for a substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) of the group \(\mathfrak{G}\) to transform this transformed function into itself,
\[J\left(s\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)=J\left(\frac{\alpha(s\omega)+\beta s}{\gamma\cdot s^{-1}(s\omega)+\delta}\right)=J(s\omega)\]
it is necessary and sufficient that \(\gamma\equiv 0 \pmod{s}\). \emph{The function} \Go{en-eq-780-2}{(2)} \emph{given by the first principal transformation of degree \(s\) is an invariant of the congruence group of level \(s\) defined by}
\[\EqKey{en-eq-780-3}\gamma\equiv 0 \pmod{s},\tag{3}\]
\emph{which we will therefore call a ``transformation group of level \(s\).'' Correspondingly, \(J(s\omega)\) is called a ``modular function of level \(s\).''} The divisor \(\mathfrak{G}_{\mu}\) belonging to this congruence group comprises the substitutions of the form
\[V\equiv\begin{pmatrix} \alpha, & \beta \\ 0, & \alpha^{-1} \end{pmatrix} \pmod{s}\tag{4}\]
where \(\alpha\) is any one of the \(\varphi(s)\) residues coprime to \(s\) and \(\beta\) may be any one of the \(s\) incongruent residues. Since any two pairs \(\alpha\), \(\beta\) and \(-\alpha\), \(-\beta\) give the same \(V\), the order \(\mu\) of the divisor equals \(\frac{1}{2}s\varphi(s)\) for \(s>2\), but for \(s=2\) equals 2 itself. Hence the \NFolio{FR3}{298}theorem: \emph{The congruence group of level \(s\) defined by} \Go{en-eq-780-3}{(3)} \emph{has in all cases index \(\psi(s)\) as a divisor of the full group. Here \(\psi(s)\), as the quotient of the number \(\chi(s)\) given in} \Go{en-eq-773-8}{(8)} on \Go{en-f-FR3-295}{p. 295} \emph{and the number \(\varphi(s)\) of residues coprime to \(s\), is to be calculated from the factorization} \Go{en-eq-773-7}{(7)} on \Go{en-f-FR3-294}{p. 294} \emph{of \(s\)} \emph{using the rule}
\[\psi(s)=s\left(1+\frac{1}{p_1}\right)\left(1+\frac{1}{p_2}\right)\left(1+\frac{1}{p_3}\right)\cdots\tag{5}\]

We will also call all divisors of the modular group \(\mathfrak{G}\) conjugate to the congruence group of level \(s\) in question ``transformation groups of level \(s\).'' We mention first the congruence group defined by the requirement
\[\beta\equiv 0 \pmod{s}\tag{6}\]
whose invariant is the function
\[J'(\omega)=J\left(\frac{\omega}{s}\right)\tag{7}\]
This function is said to arise from \(J(\omega)\) by the ``second principal transformation of degree \(s\).''

Let \(\mathfrak{T}\) denote the transformation group defined by congruence \Go{en-eq-780-3}{(3)}. Around the ``DB'' of the full group \(\mathfrak{G}\) we mark off a ``DB'' for the divisor \(\mathfrak{T}\) of index \(\psi(s)\), built out of \(\psi(s)\) pairs of triangles of the \(\omega\) half-plane. It is a polygon bounded by circular arcs, which we will call simply the ``transformation polygon of level \(s\)'' and denote by \(\mathbf{T}\). Let the \(\psi(s)\) pairs of triangles of \(\mathbf{T}\) arise from the ``DB'' of \(\mathfrak{G}\) by the \(\psi(s)\) substitutions 1, \(U_1\), \(U_2\), \(\cdots\), \(U_{\psi-1}\). Every pair of triangles in the half-plane is then equivalent with respect to \(\mathfrak{T}\) to one and only one of those \(\psi(s)\) pairs. We thus get the decomposition of \(\mathfrak{G}\) into \(\mathfrak{T}\) and the corresponding cosets
\[\mathfrak{G}=\mathfrak{T}+\mathfrak{T}\cdot U_1+\mathfrak{T}\cdot U_2+\cdots+\mathfrak{T}\cdot U_{\psi-1}.\tag{8}\]
All the substitutions of each coset transform \(\mathfrak{T}\) into one and the same conjugate divisor. We arrive at the theorem: \emph{We get all the divisors of \(\mathfrak{G}\) conjugate to \(\mathfrak{T}\) already in the list}
\[\EqKey{en-eq-782-9}\mathfrak{T},\quad U_1^{-1}\cdot\mathfrak{T}\cdot U_1,\quad U_2^{-1}\cdot\mathfrak{T}\cdot U_2, \cdots, U_{\psi-1}^{-1}\cdot\mathfrak{T}\cdot U_{\psi-1}\tag{9}\]
\emph{the \(\psi(s)\) functions}
\[\EqKey{en-eq-782-10}J(s\omega),\quad J\left(sU_1(\omega)\right),\quad J\left(sU_2(\omega)\right), \cdots, J\left(sU_{\psi-1}(\omega)\right)\tag{10}\]
\emph{are their invariants.} No two of these functions \(J\left(sU_i(\omega)\right)\) and \(J\left(sU_k(\omega)\right)\) with \(i\neq k\) are identical, since \(U_k\cdot U_i^{-1}\) does not belong to the divisor \(\mathfrak{T}\). But it does not yet follow that the \(\psi(s)\) conjugate divisors \Go{en-eq-782-9}{(9)} are all distinct\Fn{It is very easy to show this, however, if \(s\) is divisible by neither 4 nor 9.}.

Before examining the transformation polygon \(\mathbf{T}\) more closely, we need the following considerations. In general we call the passage from \(\omega\) to
\[\EqKey{en-eq-783-11}\omega'=\frac{a\omega+b}{c\omega+d},\quad ad-bc=s\tag{11}\]
\NFolio{FR3}{299}a ``transformation of degree \(s\)'' if \(a\), \(b\), \(c\), \(d\) are four rational integers with determinant \(s\). If the four integers \(a\), \(b\), \(c\), \(d\) have no common divisor greater than 1, we speak of a ``proper'' transformation of degree \(s\). If there is a greatest common divisor \(t>1\), then we have an ``improper'' transformation of degree \(s\), which in the proper sense belongs to degree \(\frac{s}{t^{2}}\).

Applying the transformation of degree \(s\) in \Go{en-eq-783-11}{(11)} takes \(J(\omega)\) into the ``transformed function''
\[J(\omega')=J'(\omega)=J\left(\frac{a\omega+b}{c\omega+d}\right)\tag{12}\]
But it follows from the fundamental property of \(J(\omega)\) as an invariant of \(\mathfrak{G}\) that along with transformation \Go{en-eq-783-11}{(11)} all the transformations
\[\EqKey{en-eq-784-13}\frac{a'\omega+b'}{c'\omega+d'}=V\left(\frac{a\omega+b}{c\omega+d}\right)=\frac{(\alpha a+\beta c)\omega+(\alpha b+\beta d)}{(\gamma a+\delta c)\omega+(\gamma b+\delta d)}\tag{13}\]
where \(V\) runs through the group \(\mathfrak{G}\), give one and the same transformed function \(J'(\omega)\). Among these infinitely many transformations, which incidentally have in common the divisor just denoted by \(t\), we will select one as the ``representative'' of them all. We denote the positive greatest common divisor of \(a\) and \(c\) by \(a''\) and calculate a further positive integer \(d''\) from
\[a''\cdot d''=s\tag{14}\]
since \(a''\) divides \(s\) by the second equation of \Go{en-eq-783-11}{(11)}. For the substitution \(V\) we prescribe
\[\gamma=-\frac{c}{a''},\quad \delta=\frac{a}{a''}\]
so that \(\gamma\) and \(\delta\) are two coprime integers. Let \(\alpha_0\) and \(\beta_0\) be the first and second coefficients of a first corresponding substitution \(V\). For all further \(V\) with these \(\gamma\), \(\delta\) we then have
\[\alpha=\alpha_0+\nu\gamma,\quad \beta=\beta_0+\nu\delta,\quad \nu=0, \pm 1, \pm 2, \pm 3, \cdots\]
For transformation \Go{en-eq-784-13}{(13)} it follows that
\[a'=a'',\quad b'=(\alpha_0b+\beta_0d)+\nu d'',\quad c'=0,\quad d'=d''.\]
Finally \(\nu\) can be determined in one and only one way so that \(0\leqq b'<d''\) holds. We put the result in the following form: \emph{We get all functions \(J'(\omega)\) that can be formed by (proper and improper) transformation of degree \(s\) if we restrict ourselves to the following functions}
\[\EqKey{en-eq-784-15}J\left(\frac{a\omega+b}{d}\right),\quad a\cdot d=s,\quad 0\leqq b<d\tag{15}\]
\emph{where we are to allow all decompositions of \(s\) into two positive rational integers \(a\), \(d\), and in each decomposition \(b\) is to run through the numbers 0, 1, 2, \(\cdots\), \(d-1\).}

\NFolio{FR3}{300}As we see, the number of functions \Go{en-eq-784-15}{(15)} equals the ``sum of divisors'' of \(s\), which we will denote by the symbol \(\Phi(s)\). Now these \(\Phi(s)\) functions \Go{en-eq-784-15}{(15)} are indeed all distinct. For if for two functions of the form \Go{en-eq-784-15}{(15)} an equation
\[\frac{a'\omega+b'}{d'}=V\left(\frac{a\omega+b}{d}\right)=\frac{\alpha a\omega+(\alpha b+\beta d)}{\gamma a\omega+(\gamma b+\delta d)}\]
is to hold identically in \(\omega\), then it follows easily that \(V=1\), \(a'=a\), \(b'=b\), \(d'=d\). \emph{If we collect in one class all transformations of degree \(s\) yielding the same transformed function \(J'(\omega)\), there are only \(\Phi(s)\) distinct classes, for which the \(\Phi(s)\) transformations}
\[\EqKey{en-eq-785-16}\omega'=\frac{a\omega+b}{d},\quad ad=s,\quad 0\leqq b<d\tag{16}\]
\emph{can serve as representatives.}

We have a proper transformation of degree \(s\) when \(a\), \(b\), \(d\) are coprime. To each of the \(\psi(s)\) distinct proper transformations \(s\cdot U_k\) of degree \(s\) in \Go{en-eq-782-10}{(10)}\Fn{The third and fourth coefficients of \(s\cdot U_k\) alone are already coprime.} there thus corresponds a uniquely determined transformation \Go{en-eq-785-16}{(16)} with coprime \(a\), \(b\), \(d\). \emph{Conversely every function} \Go{en-eq-784-15}{(15)} \emph{that can be obtained by a proper transformation of degree \(s\) is identical to exactly one of the \(\psi(s)\) functions in} \Go{en-eq-782-10}{(10)}\emph{ as well.} It is clear that each function \Go{en-eq-784-15}{(15)} with coprime \(a\), \(b\), \(d\) can be identical to at most one function \Go{en-eq-782-10}{(10)}, since the \(\psi(s)\) functions \Go{en-eq-782-10}{(10)} are all distinct. That it really is identical to one of them follows from the existence of two substitutions \(V\), \(V'\) of the group \(\mathfrak{G}\) satisfying the equation
\[\EqKey{en-eq-786-17}V\left(\frac{a\omega+b}{d}\right)=sV'(\omega)\tag{17}\]
identically. To see that they exist, we write out equation \Go{en-eq-786-17}{(17)}, which is to be solved for \(V\) and \(V'\), explicitly.
\[V\left(\frac{a\omega+b}{d}\right)=\frac{\alpha a\omega+(\alpha b+\beta d)}{\gamma a\omega+(\gamma b+\delta d)}=\frac{s\alpha'\omega+s\beta'}{\gamma'\omega+\delta'}.\]
Thus to begin with we must have
\[\EqKey{en-eq-786-18}\alpha a\equiv 0,\quad \alpha b+\beta d\equiv 0 \pmod{s}.\tag{18}\]
If \(\tau\) is the greatest common divisor of \(a\) and \(b\), we can specify pairs of integers \(c'\) and \(d'\) satisfying the equation
\[\EqKey{en-eq-786-19}ad'-bc'=\tau\tag{19}\]
If \(c_0'\) and \(d_0'\) are one such pair, we get all of them in the form
\[c'=c_0'+\nu\frac{a}{\tau},\quad d'=d_0'+\nu\frac{b}{\tau},\quad \nu=0, \pm 1, \pm 2, \cdots\]
\NFolio{FR3}{301}We can choose \(\nu\) so that \(c'\) is coprime to \(\tau\). For every \(c'\) solving \Go{en-eq-786-19}{(19)} is certainly coprime to those prime divisors of \(\tau\) that also divide \(\frac{a}{\tau}\). If we leave them out, let the factor \(\tau_0\) be all that remains of \(\tau\), so that it is coprime to \(\frac{a}{\tau}\). We can then choose \(\nu\) so that, for example, the congruence
\[c'=c_0'+\nu\frac{a}{\tau}\equiv 1 \pmod{\tau_0}\]
holds, since (as we just saw) the coefficient \(\frac{a}{\tau}\) of \(\nu\) is coprime to the modulus \(\tau_0\). This \(c'\) is then also coprime to \(\tau_0\) and thus to \(\tau\). Now put
\[\alpha=c'd,\quad \beta=\tau=ad'-bc'\]
which gives two coprime numbers \(\alpha\), \(\beta\). For \(d\) is also coprime to \(\tau\), since we chose a proper transformation of degree \(s\). These two numbers do in fact meet requirement \Go{en-eq-786-18}{(18)}. We add any two rational integers \(\gamma\), \(\delta\) satisfying the condition \(\alpha\delta-\beta\gamma=1\) and write, in accordance with conditions \Go{en-eq-786-18}{(18)} now satisfied,
\[\alpha a=s\alpha',\quad \alpha b+\beta d=s\beta',\quad \gamma a=\gamma',\quad \gamma b+\delta d=\delta'.\]
Then we also have \(\alpha'\delta'-\beta'\gamma'=1\), and equation \Go{en-eq-786-17}{(17)} is realized.

We thus have the theorem: \emph{Among all the \(\Phi(s)\) proper and improper transformations of degree \(s\), exactly \(\psi(s)\) transformations properly belong to that degree \(s\).} If \(t^{2}\) is any square divisor of \(s\), the corresponding statement holds for the transformations of degree \(\frac{s}{t^{2}}\), which as improper transformations also belong to degree \(s\). Since, on the other hand, every transformation of degree \(s\) belongs as a proper transformation to a degree \(\frac{s}{t^{2}}\), we have for the total number \(\Phi(s)\), and thus for the sum of divisors of \(s\), the representation
\[\EqKey{en-eq-787-20}\Phi(s)=\sum_{t}\psi\left(\frac{s}{t^{2}}\right)\tag{20}\]
where the sum runs over all square divisors \(t^{2}\) of \(s\)\Fn{If \(s\) is a perfect square, we must also include \(t=\sqrt{s}\), putting \(\psi(1)=1\). Incidentally, relation \Go{en-eq-787-20}{(20)} is easy to show directly. Note that if the decomposition of \(s\) into prime powers is given by \(s=p_1^{\nu_1}\cdot p_2^{\nu_2}\cdots\), the sum of divisors is expressed by
\[\Phi(s)=(1+p_1+p_1^{2}+\cdots+p_1^{\nu_1})(1+p_2+p_2^{2}+\cdots+p_2^{\nu_2})\cdots\]
whereas
\[(p_1^{\nu_1-1}+p_1^{\nu_1})(p_2^{\nu_2-1}+p_2^{\nu_2})\cdots=\psi(s)\]
gives the sum of all the divisors of \(s\) that do not already divide one of the numbers \(\frac{s}{t^{2}}\) with \(t>1\).}.

\NFolio{FR3}{302}We can now calculate the genus \(p\) of the transformation polygon \(\mathbf{T}\). We define this important number belonging to the polygon as follows. The polygon \(\mathbf{T}\), whose boundary points are equivalent in pairs with respect to the group \(\mathfrak{T}\), is mapped by the function \(J(\omega)\) onto a closed \Sp{Riemann} surface with \(\psi(s)\) sheets over the \(J\) plane, provided we identify corresponding boundary points of \(\mathbf{T}\) in the mapping. The genus \(p\) of this surface will also be called the genus of the polygon \(\mathbf{T}\). From the mapping of a pair of triangles onto the \(J\) plane (cf. \GoV{II}{en-f-FR2-84}{II, 84} ff.) it follows that the surface can be branched only at the three points \(J=0\), 1 and \(\infty\). The genus \(p\) is calculated by the familiar formula \GoV{II}{en-eq-292-5}{(5)} in \GoV{II}{en-f-FR2-112}{II, 112}, which we put here in the form
\[\EqKey{en-eq-788-21}p(s)=-\psi(s)+1+\sum\frac{\varkappa-1}{2}\tag{21}\]
where the sum runs over all branch points and \(\varkappa\) is the number of sheets connected at any one of them. The following argument serves to determine the numbers \(\varkappa\).

Let one sheet of the surface correspond to the pair of triangles of \(\mathbf{T}\) obtained from the ``DB'' of \(\mathfrak{G}\) by the substitution \(U(\omega)\). This sheet then belongs to the transformation \(s\cdot U(\omega)\). If from here we repeatedly go around the branch point \(J=\infty\), the sheets of the transformations
\[s\cdot U(\omega+1),\quad s\cdot U(\omega+2),\quad s\cdot U(\omega+3), \cdots\]
follow in order. If \(s\cdot U(\omega+\varkappa)\) is the first transformation in this sequence belonging to the class of \(s\cdot U(\omega)\), then exactly \(\varkappa\) sheets branch together here. To calculate the numbers \(\varkappa\) arising at \(J=\infty\), it is better to use representatives \Go{en-eq-785-16}{(16)}. So what is the least positive number \(\varkappa\) for which there is a substitution \(V\) in \(\mathfrak{G}\) satisfying the equation
\[\frac{a(\omega+\varkappa)+b}{d}=V\left(\frac{a\omega+b}{d}\right)=\frac{\alpha a\omega+(\alpha b+\beta d)}{\gamma a\omega+(\gamma b+\delta d)}\]
identically in \(\omega\)? It follows that
\[\gamma=0,\quad \alpha=\delta=1,\quad a\varkappa=\beta d.\]
If \(a\) and \(d\) have the greatest common divisor \(\tau\), we get the least \(\varkappa\) for
\[\beta=\frac{a}{\tau},\quad \varkappa=\frac{d}{\tau}.\]
Thus the branch point has \(\frac{d}{\tau}\) sheets. To collect all the proper transformations \Go{en-eq-785-16}{(16)} of degree \(s\) for a particular \(d\), we must set \(a=\frac{s}{d}\) and allow for \(b\) every integer in the interval \(0\leqq b<d\) coprime to \(\tau\), thus altogether \(\frac{d}{\tau}\varphi(\tau)\) numbers \(b\). \NFolio{FR3}{303}These \(\frac{d}{\tau}\varphi(\tau)\) representatives \Go{en-eq-785-16}{(16)} give as many sheets of the surface, which branch together in sets of \(\frac{d}{\tau}\) and thus give \(\varphi(\tau)\) branch points of \(\frac{d}{\tau}\) sheets each. We exhaust all \(\psi(s)\) sheets by letting \(d\) run through all the divisors of \(s\), including 1 and \(s\). Thus we get the equation
\[\EqKey{en-eq-789-22}\psi(s)=\sum_{d}\frac{d}{\tau}\varphi(\tau)\tag{22}\]
where the sum runs over all divisors \(d\) of \(s\) and \(\tau\) denotes the greatest common divisor of \(d\) and \(a=s\cdot d^{-1}\)\Fn{Rule \Go{en-eq-789-22}{(22)} is also easy to prove directly. Verify it first for prime powers \(s=p^{\nu}\) and then, using the laws
\[\varphi(s_1\cdot s_2)=\varphi(s_1)\cdot\varphi(s_2),\quad \psi(s_1\cdot s_2)=\psi(s_1)\cdot\psi(s_2)\]
holding for coprime \(s_1\), \(s_2\), prove it by induction for arbitrary \(s\).}.

At \(J=1\) the sheets either remain separate or join in pairs. A circuit around this point is effected by the substitution \(\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix}\) of \(\mathfrak{G}\). Thus the sheet belonging to a particular representative \Go{en-eq-785-16}{(16)} remains separate if and only if a substitution \(V\) can be taken from the group \(\mathfrak{G}\) for which
\[\EqKey{en-eq-790-23}\frac{b\omega-a}{d\omega}=V\left(\frac{a\omega+b}{d}\right)=\frac{\alpha a\omega+(\alpha b+\beta d)}{\gamma a\omega+(\gamma b+\delta d)}\tag{23}\]
holds identically in \(\omega\). We infer that
\[\EqKey{en-eq-790-24}\alpha a=b,\quad \alpha b+\beta d=-a,\quad \gamma a=d,\quad \gamma b+\delta d=0.\tag{24}\]
If \(\alpha=0\) held, we would have \(b=0\), \(\delta=0\), \(\gamma=1\), \(a=d=\sqrt{s}\) and no proper transformation of degree \(s\). Thus \(\alpha\neq 0\) and, by the third equation of \Go{en-eq-790-24}{(24)}, \(\gamma\neq 0\) also. Since then \(a\) divides both \(b\) and \(d\), we have \(a=1\), \(d=s\), and
\[\alpha=b,\quad \gamma=s,\quad \delta=-b,\quad -s\beta=b^{2}+1.\]
Thus \(b\) must satisfy the congruence
\[b^{2}\equiv-1 \pmod{s}\tag{25}\]
If this has \(\lambda(s)\) incongruent solutions, we find exactly \(\lambda(s)\) representatives \Go{en-eq-785-16}{(16)} for which a substitution \(V\) satisfying \Go{en-eq-790-23}{(23)} exists. Thus \(\lambda(s)\) sheets remain separate at \(J=1\), and the rest give \(\frac{1}{2}(\psi-\lambda)\) two-sheeted branch points.

At \(J=0\) the sheets either remain separate or branch in threes. Since a circuit around this point is effected by the substitution \(\begin{pmatrix} 1, & 1 \\ -1, & 0 \end{pmatrix}\), the sheet belonging to transformation \Go{en-eq-785-16}{(16)} \NFolio{FR3}{304}is separate if there is a substitution \(V\) in the group \(\mathfrak{G}\) satisfying the equation
\[\frac{(a-b)\omega+a}{-d\omega}=V\left(\frac{a\omega+b}{d}\right)=\frac{\alpha a\omega+(\alpha b+\beta d)}{\gamma a\omega+(\gamma b+\delta d)}\tag{26}\]
identically in \(\omega\). We now infer that
\[\EqKey{en-eq-791-27}\alpha a=a-b,\quad \alpha b+\beta d=a,\quad \gamma a=-d,\quad \gamma b+\delta d=0.\tag{27}\]
If \(\delta=0\), then \(\gamma=-1\), \(a=d=\sqrt{s}\), \(b=0\) would follow, which is excluded. It follows that
\[\gamma\neq 0,\quad \delta\neq 0,\quad \gamma a=-d,\quad b=a(1-\alpha).\]
Thus \(a\) divides \(b\) and \(d\), so we again find \(a=1\), \(d=s\). Equations \Go{en-eq-791-27}{(27)} work out as
\[\alpha=1-b,\quad \gamma=-s,\quad \delta=b,\quad s\beta=b^{2}-b+1.\]
As above we see the theorem: \emph{If the congruence}
\[b^{2}-b+1\equiv 0 \pmod{s}\tag{28}\]
\emph{has in all \(\mu(s)\mon{s}\) incongruent solutions, then at \(J=0\) on the Riemann surface of \(\psi\) sheets, \(\mu(s)\) sheets remain separate while the rest give \(\frac{1}{3}(\psi-\mu)\) three-sheeted branch points.}

For the number \(p(s)\) we get from \Go{en-eq-788-21}{(21)}
\[\begin{aligned} p(s)=-\psi(s)+1&+\frac{1}{4}\left(\psi(s)-\lambda(s)\right)+\frac{1}{3}\left(\psi(s)-\mu(s)\right)\\ &+\frac{1}{2}\sum_{d}\left(\frac{d}{\tau}-1\right)\varphi(\tau),\end{aligned}\]
where the sum has the same meaning as in \Go{en-eq-789-22}{(22)}. Using this relation \Go{en-eq-789-22}{(22)}, we can simplify the right side of the last equation considerably. This gives the theorem: \emph{The genus \(p(s)\) of the transformation polygon \(\mathbf{T}\) of level \(s\) is given by}
\[\EqKey{en-eq-792-29}p(s)=1+\frac{1}{12}\psi(s)-\frac{1}{4}\lambda(s)-\frac{1}{3}\mu(s)-\frac{1}{2}\sum_{d}\varphi(\tau).\tag{29}\]
For values of \(s\) up to \(s=72\) take the corresponding \(p\) from the table.
\[\begin{aligned} p&=0,\quad s=2, 3, 4, 5, 6, 7, 8, 9, 10, 12, 13, 16, 18, 25.\\ p&=1,\quad s=11, 14, 15, 17, 19, 20, 21, 24, 27\cdot 32, 36, 49.\\ p&=2,\quad s=22, 23, 26, 28, 29, 31, 37, 50.\\ p&=3,\quad s=30, 33, 34, 35, 39, 40, 41, 43, 45, 48, 64.\\ p&=4,\quad s=38, 44, 47, 53, 54, 61.\\ p&=5,\quad s=42, 46, 51, 52, 55, 56, 57, 59, 63, 65, 67, 72.\\ p&=6,\quad s=58, 71.\\ p&=7,\quad s=60, 62, 68, 69.\\ p&=9,\quad s=66, 70.\end{aligned}\]

\NFolio{FR3}{305}\Head{\SecKey{2.4-s3}\HeadMark{2.4-h793}{§ 3. Class Groups and Class Polygons}§ 3. Class Groups and Class Polygons.}
The connection between the preceding arguments and the theory of quadratic forms only comes into play once the transformation groups are enlarged in a certain way. Let \(\mathfrak{T}\) and \(\mathfrak{T}'\) denote the transformation groups of level \(s\) defined by \(\gamma\equiv 0 \pmod{s}\) and \(\beta\equiv 0 \pmod{s}\) respectively, and \(\mathbf{T}\) and \(\mathbf{T}'\) their transformation polygons. Both groups, and likewise their polygons, are transformed into one another by the substitution \(T=\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix}\). Let the substitutions of \(\mathfrak{T}\) be denoted by \(V\), and those of \(\mathfrak{T}'\) by \(V'\). By \(W\) and \(W'\) we mean the following elliptic substitutions of period 2, which are \emph{not} contained in the modular group \(\mathfrak{G}\).
\[\EqKey{en-eq-794-1}\omega'=W(\omega)=\frac{-1}{s\omega},\quad \omega'=W'(\omega)=-\frac{s}{\omega}.\tag{1}\]
We have the fundamental fact: \emph{The transformation groups \(\mathfrak{T}\) and \(\mathfrak{T}'\), and thus also their polygons \(\mathbf{T}\) and \(\mathbf{T}'\), are transformed into themselves by the substitutions \(W\) and \(W'\) respectively}\Fn{In his first investigations of modular equations \Sp{Klein} already made function-theoretic use of the fact that \(\mathbf{T}'\) is transformed into itself by \(W'\). Cf. \Sp{Klein}, Math. Ann., vol. 14, p. 142 or ``Werke'' III, 45.},
\[\EqKey{en-eq-794-2}W\cdot\mathfrak{T}\cdot W^{-1}=\mathfrak{T},\quad W'\cdot\mathfrak{T}'\cdot W'^{-1}=\mathfrak{T}'.\tag{2}\]
For a substitution \(V=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) is transformed by \(W\) into
\[W\cdot V\cdot W^{-1}=\begin{pmatrix} \delta, & -\gamma s^{-1} \\ -\beta s, & \alpha \end{pmatrix}\]
which has integer coefficients since \(\gamma\equiv 0 \pmod{s}\), and has a third coefficient divisible by \(s\). We prove the second equation of \Go{en-eq-794-2}{(2)} in exactly the same way.

Since by \Go{en-eq-794-2}{(2)} the group \(\mathfrak{T}\) commutes with \(W\) and the group \(\mathfrak{T}'\) with \(W'\),
\[W\cdot\mathfrak{T}=\mathfrak{T}\cdot W,\quad W'\cdot\mathfrak{T}'=\mathfrak{T}'\cdot W'\]
we have the further theorem: \emph{The groups \(\mathfrak{T}\) and \(\mathfrak{T}'\) can be enlarged by adjoining \(W\) and \(W'\) respectively to give groups}
\[\mathfrak{T}+\mathfrak{T}\cdot W=\mathfrak{C},\quad \mathfrak{T}'+\mathfrak{T}'\cdot W'=\mathfrak{C}'\tag{3}\]
\emph{in which the original groups are normal divisors of index \(2\).} Because of their relation to certain classes of quadratic forms, which will emerge shortly, we call these groups ``class groups'' of level \(s\) and denote them by \(\mathfrak{C}\) and \(\mathfrak{C}'\)\Fn{We have avoided the notation \(\mathfrak{K}\), \(\mathfrak{K}'\), as it is already used elsewhere.}. We call their ``DB'' ``class polygons'' of level \(s\) and denote them by \(\mathbf{C}\) and \(\mathbf{C}'\).

Our groups can be enlarged a second time. If \(\overline{U}\) is the substitution introduced in \GoV{II}{en-f-FR2-80}{II, 80},
\[\omega'=\overline{U}(\omega)=-\overline{\omega}\tag{4}\]
\NFolio{FR3}{306}which reflects the \(\omega\) half-plane in the imaginary axis, then for any substitution with real coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) we see at once that
\[\overline{U}\cdot\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\cdot\overline{U}^{-1}=\begin{pmatrix} \alpha, & -\beta \\ -\gamma, & \delta \end{pmatrix}\cdot\]
It thus follows from the arithmetic structure of our groups that \emph{the groups \(\mathfrak{T}\), \(\mathfrak{T}'\), \(\mathfrak{C}\), \(\mathfrak{C}'\) can be enlarged by adjoining \(\overline{U}\) to give groups}
\[\overline{\mathfrak{T}}=\mathfrak{T}+\mathfrak{T}\cdot\overline{U},\quad \overline{\mathfrak{T}}'=\mathfrak{T}'+\mathfrak{T}'\cdot\overline{U},\quad \overline{\mathfrak{C}}=\mathfrak{C}+\mathfrak{C}\cdot\overline{U},\quad \overline{\mathfrak{C}}'=\mathfrak{C}'+\mathfrak{C}'\cdot\overline{U}\tag{5}\]
\emph{in which the original groups are in each case normal divisors of index \(2\)}\Fn{Cf. the enlargement of the modular group \(\mathfrak{G}\) by adjoining \(\overline{U}\), discussed at length in \GoV{II}{en-f-FR2-78}{II, 78} ff.}. We can also pass from \(\mathfrak{T}\) to the most comprehensive group \(\overline{\mathfrak{C}}\) by adjoining the two ``reflections''
\[\EqKey{en-eq-796-6}\omega'=\overline{U}(\omega)=-\overline{\omega},\quad \omega'=\overline{W}(\omega)=W\cdot\overline{U}(\omega)=\frac{1}{s\overline{\omega}}\tag{6}\]
and likewise by adjoining
\[\EqKey{en-eq-796-7}\omega'=\overline{U}(\omega)=-\overline{\omega},\quad \omega'=\overline{W}'(\omega)=W'\cdot\overline{U}(\omega)=\frac{s}{\overline{\omega}}\tag{7}\]
to the group \(\mathfrak{T}'\) we get the most comprehensive group \(\overline{\mathfrak{C}}'\). The circles of symmetry of the reflections \(\overline{W}\) and \(\overline{W}'\) are the circles centered at \(\omega=0\) with radii \(\frac{1}{\sqrt{s}}\) and \(\sqrt{s}\) respectively. The substitutions \(W\) and \(W'\) are expressed as products of the reflections \Go{en-eq-796-6}{(6)} and \Go{en-eq-796-7}{(7)}.
\[\left\{\begin{aligned} W&=\overline{W}\cdot\overline{U},\\ W'&=\overline{W}'\cdot\overline{U}.\end{aligned}\right.\tag{8}\]

\Figs{\OneFig{FR3_306.2}{2}}
These facts matter for the shape of the class polygon. To illustrate them, \Go{en-fig-FR3_306.2}{Fig. 2} shows the transformation polygon \(\mathbf{T}\) for \(s=6\), consisting of 12 pairs of triangles. It is the network of triangles with vertical hatching. We have before us a hexagon bounded by circular arcs with cusps \(\omega=0\), \(\pm\frac{1}{3}\), \(\pm\frac{1}{2}\), \(i\infty\). Any two sides of the hexagon that are symmetric to one another about the imaginary \(\omega\) axis correspond to one another, \NFolio{FR3}{307}that is, they are equivalent with respect to the group \(\mathfrak{T}\). This equivalence is effected by the substitutions in \(\mathfrak{T}\)
\[\omega'=\omega+1,\quad \omega'=\frac{\omega}{6\omega+1},\quad \omega'=\frac{5\omega+2}{12\omega+5}\tag{9}\]
(and of course their inverses). Now this polygon \(\mathbf{T}\) does indeed go over into itself (including the correspondence of sides) both under \(\overline{U}\) and under the reflection \(\overline{W}\), whose circle of symmetry of radius \(\frac{1}{\sqrt{6}}\) about \(\omega=0\) is drawn in a heavy line in \(\mathbf{T}\). But of the two reflections, only the first, \(\overline{U}\) (which is also contained in \(\overline{\mathfrak{G}}\)), takes the network of 24 triangles bounded by circular arcs in \(\mathbf{T}\) into itself. The second, \(\overline{W}\), does not, for this operation does not belong to the modular group \(\overline{\mathfrak{G}}\). Instead we get a network of triangles similar to the original but reduced in the ratio \(6:1\).

These facts hold generally: \emph{If for arbitrary \(s\) we draw in the polygon \(\mathbf{T}\) with corresponding boundary curves the network of the modular group formed for the variable}
\[\EqKey{en-eq-799-10}\Omega=s\omega\tag{10}\]
\emph{on a scale reduced in the ratio \(s:1\), then from \(\mathbf{T}\) in the \(\Omega\) half-plane we get the polygon \(\mathbf{T}'\) corresponding to the second principal transformation, with the correspondence of sides preserved.} Arithmetically this is immediately clear. Any substitution of \(\mathfrak{G}\) with \(\gamma\) divisible by \(s\),
\[\omega'=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\tag{11}\]
goes over into
\[\Omega'=\frac{\alpha\Omega+\beta s}{\gamma s^{-1}\cdot\Omega+\delta}\]
for the new variable \(\Omega\), and we have a substitution of the group \(\mathfrak{G}\) formed for \(\Omega\) with ``second'' coefficient divisible by \(s\). Reversing the calculation shows that for \(\Omega\) we do indeed get the entire group \(\mathfrak{T}'\).

\Figs{\OneFig{FR3_307.3}{3}}
Incidentally, we must by no means expect the polygon \(\mathbf{T}\), made up of a number of whole triangles of the \(\omega\) half-plane, under the transformation \Go{en-eq-799-10}{(10)} (which may also be replaced by the reflection \(\overline{W}\) or the transformation \(W\)) \NFolio{FR3}{308}to give a polygon \(\mathbf{T}'\) in the \(\Omega\) half-plane made up entirely of whole triangles again, as in the case \(s=6\). To see this, look at \Go{en-fig-FR3_307.3}{Fig. 3} (\Go{en-f-FR3-307}{p. 307}), which illustrates the case \(s=7\). On transformation, the polygon \(\mathbf{T}\) with vertical hatching gives a ``DB'' of the group \(\mathfrak{T}'\) referred to \(\Omega\) even in the form in which it immediately emerges. But as one may see in the figure, we still have to make a ``permissible alteration'' (cf. \GoV{II}{en-f-FR2-48}{II, 48}) at each of the bottom corners of this ``DB'' in the \(\Omega\) half-plane to build up \(\mathbf{T}'\) again out of \(\psi(7)=8\) whole pairs of triangles of the half-plane.

These geometric relations make it much easier to draw our polygons in the cases of small \(s\), as we will show below by an example. First we must set out the relation to quadratic forms more fully. We work with the polygons \(\mathbf{T}'\) and \(\mathbf{C}'\) belonging to the second principal transformation, whose shapes are the easiest to visualize. Since \(\mathfrak{T}'\) commutes with \(\overline{U}\) and \(\overline{W}'\), we can draw \(\mathbf{T}'\) so that this region is symmetric both about the imaginary \(\omega\) axis and about the circle of radius \(\sqrt{s}\) centered at the origin \(\omega=0\). These two lines of symmetry then divide \(\mathbf{T}'\) into four quadrants equivalent with respect to \(\overline{\mathfrak{C}}'\). We may choose the one to the left of the imaginary axis and outside the circle in question for the ``DB'' of \(\overline{\mathfrak{C}}'\). In the case \(s=7\) this ``DB,'' by \Go{en-fig-FR3_307.3}{Fig. 3}, is a quadrilateral bounded by circular arcs with angles \(0\), \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{2}\). We adjoin to the ``DB'' of the group \(\overline{\mathfrak{C}}'\) its reflection in the imaginary axis and so get a ``DB'' of the group \(\mathfrak{C}'\), which we will use from now on as the class polygon \(\mathbf{C}'\).

The substitutions of the coset \(\mathfrak{T}'\cdot W'\) are
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\cdot\begin{pmatrix} 0, & -s \\ 1, & 0 \end{pmatrix}=\begin{pmatrix} \beta, & -\alpha s \\ \delta, & -\gamma s \end{pmatrix}\tag{12}\]
as the first factor on the left runs through all the substitutions of \(\mathfrak{T}'\), that is, all substitutions of \(\mathfrak{G}\) with \(\beta\equiv 0 \pmod{s}\). If we write the substitutions of \(\mathfrak{T}'\cdot W'\) again in the form \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\), they are defined arithmetically by requiring \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) to be rational integers satisfying the conditions
\[\EqKey{en-eq-803-13}\alpha\delta-\beta\gamma=s,\quad \alpha\equiv 0,\quad \beta\equiv 0,\quad \delta\equiv 0 \pmod{s}\tag{13}\]
Indeed every such substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) is contained in \(\mathfrak{T}'\cdot W'\). For in
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\cdot\begin{pmatrix} 0, & -s \\ 1, & 0 \end{pmatrix}=\begin{pmatrix} \beta s^{-1}, & -\alpha \\ \delta s^{-1}, & -\gamma \end{pmatrix}\]
we immediately recognize a substitution of \(\mathfrak{T}'\).

We ask which elliptic and parabolic substitutions occur in \(\mathfrak{T}'\cdot W'\). Since the square of every substitution of \(\mathfrak{T}'\cdot W'\) occurs in \(\mathfrak{T}'\), the only periods that can occur for the elliptic substitutions are 2, \NFolio{FR3}{309}4 and 6. For every period must be even (since an odd power of any substitution of \(\mathfrak{T}'\cdot W'\) is again contained in \(\mathfrak{T}'\cdot W'\), and the substitution 1 does not occur in this coset), and in \(\mathfrak{G}\) only periods 2 and 3 occur (as well as 1 for the identity substitution).

Leaving period 2 aside for now, let us first look for the elliptic substitutions of period 4 in \(\mathfrak{T}'\cdot W'\). The square of such a substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) has 0 as the sum of its first and fourth coefficients (the ``invariant'' of the substitution, cf. \GoV{II}{en-f-FR2-7}{II, 7}),
\[\alpha^{2}+2\beta\gamma+\delta^{2}=(\alpha+\delta)^{2}-2(\alpha\delta-\beta\gamma)=(\alpha+\delta)^{2}-2s=0.\]
Since by \Go{en-eq-803-13}{(13)} \(\alpha+\delta\) is divisible by \(s\), \emph{elliptic substitutions of period \(4\) can occur in \(\mathfrak{T}'\cdot W'\) only for \(s=2\).} The polygon \(\mathbf{C}'\) for this case is shown in \Go{en-fig-FR3_309.4}{Fig. 4}, where the numbers indicated, \(0\), \(\pm 1\), refer to \(\omega\) and the vertices \(e_1\), \(e_2\), \(e_2'\) are at \(\omega=i\sqrt{2}\), \(-1+i\), \(1+i\). Here \(\overline{\mathbf{C}}'\) is a triangle bounded by circular arcs, with angles \(\frac{\pi}{2}\), \(\frac{\pi}{4}\), \(0\). Substitutions of period 4 do in fact occur, for example the substitution
\[\omega'=\frac{2\omega+2}{-\omega}\]
whose square is the substitution \(\begin{pmatrix} 1, & 2 \\ -1, & -1 \end{pmatrix}\) of \(\mathfrak{T}'\).

\Figs{\OneFig{FR3_309.4}{4}}
If \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) is to have period 6, the square of this substitution must have \(\pm s\) as the sum of its first and fourth coefficients\Fn{This square, written in unimodular form, has invariant \(\pm 1\).},
\[\alpha^{2}+2\beta\gamma+\delta^{2}=(\alpha+\delta)^{2}-2s=\pm s,\quad (\alpha+\delta)^{2}=(2\pm 1)s.\]
Since \(s=1\) does not enter into consideration, only the upper sign, and thus \(s=3\), is possible. \emph{Elliptic substitutions of period \(6\) can occur only for \(s=3\).} For \(s=3\), \(\mathbf{C}'\) is given by \Go{en-fig-FR3_309.5}{Fig. 5}, where the vertices \(e_1\), \(e_2\), \(e_2'\) lie respectively at
\[\omega=i\sqrt{3},\quad \frac{-3+i\sqrt{3}}{2},\quad \frac{3+i\sqrt{3}}{2}\]
Here \(\overline{\mathbf{C}}'\) is a triangle bounded by circular arcs, with angles \(\frac{\pi}{2}\), \(\frac{\pi}{6}\), \(0\). Substitutions of period 6 do indeed occur, for example
\[\omega'=\frac{3\omega+3}{-\omega}\]
whose square is the substitution \(\begin{pmatrix} 2, & 3 \\ -1, & -1 \end{pmatrix}\) occurring in \(\mathfrak{T}'\).

\Figs{\OneFig{FR3_309.5}{5}}
\NFolio{FR3}{310}A parabolic substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) of \(\mathfrak{T}'\cdot W'\) must satisfy the equation
\[(\delta-\alpha)^{2}+4\beta\gamma=(\alpha+\delta)^{2}-4s=0\]
Since \(s=1\) does not enter into consideration and \(s=2\) is already out of consideration (cf. \Go{en-fig-FR3_309.4}{Fig. 4}), only \(s=4\) remains. \emph{Parabolic substitutions can occur in the coset \(\mathfrak{T}'\cdot W'\) only for \(s=4\).} The polygon \(\mathbf{C}'\) for this case is drawn in \Go{en-fig-FR3_310.6}{Fig. 6}. Here \(\overline{\mathbf{C}}'\) is a triangle bounded by circular arcs, with angles \(\frac{\pi}{2}\), \(0\), \(0\). The coset contains parabolic substitutions, for example the substitution
\[\omega'=\frac{4\omega+4}{-\omega}\]
whose square is the substitution \(\begin{pmatrix} 3, & 4 \\ -1, & -1 \end{pmatrix}\) belonging to the group \(\mathfrak{T}'\).

We arrive at new and fundamental results when we ask about the elliptic substitutions of period 2 occurring in the coset \(\mathfrak{T}'\cdot W'\). The characteristic property of such a substitution is \(\alpha+\delta=0\), and thus \(\delta=-\alpha\). For its fixed point \(\omega\) in the positive \(\omega\) half-plane we have
\[\left\{\begin{aligned} &\gamma\omega^{2}-2\alpha\omega-\beta=0,\\ &\alpha^{2}+\beta\gamma=-s,\\ &\alpha\equiv 0,\quad \beta\equiv 0 \pmod{s}.\end{aligned}\right.\tag{14}\]
The integer \(\gamma\) is coprime to \(\alpha\) and thus also to \(s\), and since we may change all the signs of the coefficients of the substitution at once, we may assume it to be positive. Thus in
\[\EqKey{en-eq-810-15}(\gamma,\,-2\alpha,\,-\beta)=(a, b, c),\quad \frac{1}{2}b\equiv 0,\quad c\equiv 0 \pmod{s}\tag{15}\]
we have a positive definite quadratic form of discriminant \(D=-4s\) that either is primitive or has divisor \(t=2\), the latter if \(\beta\) and \(\gamma\) are both even. In the latter case \(\alpha\), being coprime to \(\gamma\), is odd, so this case can arise only for \(s\equiv 3 \pmod{4}\). We record the theorem: \emph{If \(s\equiv 0\), \(1\) or \(2 \pmod{4}\), then every elliptic substitution of period \(2\) in \(\mathfrak{T}'\cdot W'\) gives a primitive form \Go{en-eq-810-15}{(15)} of discriminant \(D=-4s\). If \(s\equiv 3 \pmod{4}\), then every elliptic substitution of period \(2\) in \(\mathfrak{T}'\cdot W'\) gives either a primitive form \Go{en-eq-810-15}{(15)} with \(D=-4s\) as before, or a form \Go{en-eq-810-15}{(15)} of divisor \(t=2\) which, when that divisor is removed, gives a primitive form}
\[\left(\frac{1}{2}\gamma,\,-\alpha,\,-\frac{1}{2}\beta\right)=(a, b, c),\quad b\equiv 0,\quad c\equiv 0 \pmod{s}\tag{16}\]
\emph{of discriminant \(D=-s\).}

\Figs{\OneFig{FR3_310.6}{6}}
It is clear \emph{that conversely every quadratic form of our kinds also gives an elliptic substitution of period \(2\) for the coset.} \NFolio{FR3}{311}For if first we have a primitive form of discriminant \(D=-4s\),
\[\EqKey{en-eq-812-17}(a, b, c),\quad b\equiv 0 \pmod{2s},\quad c\equiv 0 \pmod{s}\tag{17}\]
whose coefficients \(b\), \(c\) satisfy the accompanying congruences, then the corresponding substitution in \(\mathfrak{T}'\cdot W'\) is
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}=\begin{pmatrix} -\frac{1}{2}b, & -c \\[7pt] a, & \frac{1}{2}b \end{pmatrix}.\]
And if further, in the case \(s\equiv 3 \pmod{4}\), we are given a primitive form of discriminant \(D=-s\),
\[\EqKey{en-eq-812-18}(a, b, c),\quad b\equiv 0,\quad c\equiv 0 \pmod{s}\tag{18}\]
whose coefficients again satisfy the stated congruences, it gives the substitution
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}=\begin{pmatrix} -b, & -2c \\ 2a, & b \end{pmatrix}\]
for the coset \(\mathfrak{T}'\cdot W'\).

We have the following further theorem: \emph{In every class of primitive positive definite forms of discriminant \(D=-4s\), and in the case \(s\equiv 3 \pmod{4}\) also in every such class with \(D=-s\), we can exhibit a form \Go{en-eq-812-17}{(17)} or \Go{en-eq-812-18}{(18)} respectively.} First choose from the class a form \((a, b_0, c_0)\) with \(a\) coprime to \(s\). By a substitution \(\begin{pmatrix} 1, & \beta \\ 0, & 1 \end{pmatrix}\) we pass to the equivalent form
\[(a, b, c)=(a,\,-2\beta a+b_0,\quad \beta^{2}a-\beta b_0+c_0).\tag{19}\]
If \(D=-4s\), the middle coefficients of the forms are even and we have
\[\frac{1}{2}b=\frac{1}{2}b_0-\beta a.\]
Since \(a\) is coprime to \(s\), we can choose \(\beta\) so that \(\frac{1}{2}b\) is divisible by \(s\), that is, so that \(b\equiv 0 \pmod{2s}\) holds. Condition \(c\equiv 0 \pmod{s}\) follows from \(b^{2}-4ac=-4s\) since \(a\) is coprime to \(s\). But if \(D=-s\) [and thus \(s\equiv 3 \pmod{4}\)], then \(2a\) is coprime to \(s\), so we can choose \(\beta\) so that
\[b=b_0-2a\beta\equiv 0 \pmod{s}\]
holds. The further congruence \(c\equiv 0 \pmod{s}\) is again a consequence of \(b^{2}-4ac=-s\) because \(4a\), \(s\) are coprime. This proves the last assertion.

Now let two forms be taken from a single class \(\mathfrak{F}\) of primitive positive definite forms with \(D=-4s\) or \(D=-s\), whose coefficients satisfy congruences \Go{en-eq-812-17}{(17)} or \Go{en-eq-812-18}{(18)} respectively. Let the forms be \((a, b, c)\) and \((a', b', c')\) and let one go over into the other under the substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) of \(\mathfrak{G}\). Then by \Go{en-eq-694-5}{(5)} on \Go{en-f-FR3-264}{p. 264} we have for \(b'\) and \(c'\)
\[\begin{aligned} b'&=-2\beta\delta a+(\alpha\delta+\beta\gamma)b-2\alpha\gamma c,\\ c'&=\beta^{2}a-\alpha\beta b+\alpha^{2}c.\end{aligned}\]
\NFolio{FR3}{312}From congruences \Go{en-eq-812-17}{(17)} or \Go{en-eq-812-18}{(18)} respectively for the two forms, whether \(D=-4s\) or \(D=-s\equiv 1 \pmod{4}\), we infer
\[\beta\delta a\equiv 0,\quad \beta^{2}a\equiv 0 \pmod{s}.\]
Since \(\beta\) and \(\delta\) are coprime, and so are \(a\) and \(s\), we get \(\beta\equiv 0 \pmod{s}\). \emph{Any two forms of the class \(\mathfrak{F}\) giving elliptic substitutions of period \(2\) for \(\mathfrak{T}'\cdot W'\) are equivalent with respect to the group \(\mathfrak{T}'\).} The converse is also clear: \emph{If the form \((a, b, c)\) from \(\mathfrak{F}\) gives an elliptic substitution of period \(2\) for \(\mathfrak{T}'\cdot W'\), and \((a', b', c')\) is equivalent to \((a, b, c)\) with respect to \(\mathfrak{T}'\), then \((a', b', c')\) likewise gives an elliptic substitution of period \(2\) for the coset \(\mathfrak{T}'\cdot W'\).}

Thus every class \(\mathfrak{F}\) gives one and only one zero of a form of that class in the ``DB'' of the group \(\mathfrak{T}'\), that is, in the transformation polygon \(\mathbf{T}'\). On the boundary of the class polygon \(\mathbf{C}'\) this point is a \emph{vertex.} Its angle is indeed \(\pi\), but what makes it a vertex is that the two sides of the polygon issuing from it correspond under precisely the elliptic substitution of period 2. If we add the above information on the three smallest cases \(s=2\), \(3\) and \(4\), we have the following theorem, which justifies the name ``class polygon.'' \emph{The class polygon \(\mathbf{C}'\) has exactly \(h(-4s)\) or \(h(-s)+h(-4s)\) vertices, respectively, new in comparison with \(\mathbf{T}'\), that are fixed points of elliptic substitutions, where \(h(-4s)\) and \(h(-s)\) denote our class numbers found above}\Fn{In keeping with the general theory of the ``DB'' (cf. \Sp{Fricke} and \Sp{Klein}, ``Vorlesungen über die Theorie der automorphen Funktionen,''\Qm{39} I, 110 ff.), any one such vertex on the boundary of \(\mathbf{C}'\) can also be spread out into a ``cycle'' of vertices, in which case the sum of the angles of the cycle equals \(\pi\).}\Qt{39}{``Lectures on the Theory of Automorphic Functions''}\emph{. In the cases \(s=2\), \(3\) and \(4\), one vertex also occurring at \(\mathbf{T}'\) is in each case a fixed point of an elliptic or parabolic substitution that first occurs in \(\mathfrak{T}'\cdot W'\).}

We can now determine very easily the genus of the class polygon \(\mathbf{C}'\) of level \(s\). Let \(z(\omega)\) denote any function of the class group \(\mathfrak{C}'\)\Fn{Further information will follow below on how to form such functions.}. It maps the class polygon onto a \Sp{Riemann} surface \(\mathbf{F}\) of \(m\) sheets over the \(z\) plane. If \(\varkappa\) sheets meet at a particular branch point of this surface, then by \GoV{II}{en-eq-292-5}{(5)} in \GoV{II}{en-f-FR2-112}{II, 112} we have
\[\EqKey{en-eq-816-20}p_k(s)=-m+1+\sum\frac{\varkappa-1}{2}\tag{20}\]
where the sum runs over all branch points. The transformation polygon \(\mathbf{T}'\) is mapped by \(z(\omega)\) onto a surface of \(2m\) sheets obtained by laying two copies of the surface just called \(\mathbf{F}\) one over the other. Here, if we leave aside the cases \(s=2\), \(3\) and \(4\) [where by \Go{en-fig-FR3_309.4}{Figs. 4} ff. on \Go{en-f-FR3-309}{pp. 309} ff. \(p_k\) is equally 0 in all three], the two copies of \(\mathbf{F}\) are joined at \(h(-4s)\) or \([h(-4s)+h(-s)]\) \NFolio{FR3}{313}two-sheeted branch points, respectively, arising from the vertices of the class polygon we have just considered. For the genus of the transformation polygon of level \(s\), which we now denote more precisely by \(p_t(s)\), it follows that
\[\begin{aligned} p_t(s)&=-2m+1+2\sum\frac{\varkappa-1}{2}+\frac{1}{2}h(-4s)\text{ for }s\not\equiv 3 \pmod{4},\\ p_t(s)&=-2m+1+2\sum\frac{\varkappa-1}{2}+\frac{1}{2}h(-4s)\\ &\quad+\frac{1}{2}h(-s)\text{ for }s\equiv 3 \pmod{4},\end{aligned}\]
where the sum has the same meaning as in \Go{en-eq-816-20}{(20)}. We find the result: \emph{The genus \(p_k(s)\) of the class polygon of level \(s\) is given by}
\[\left\{\begin{aligned} p_k(s)&=\frac{1}{2}p_t(s)+\frac{1}{2}-\frac{1}{4}h(-4s)&&\text{for }s\not\equiv 3\\ p_k(s)&=\frac{1}{2}p_t(s)+\frac{1}{2}-\frac{1}{4}h(-4s)-\frac{1}{4}h(-s)&&\text{for }s\equiv 3\end{aligned}\right\} \pmod{4}\tag{21}\]
\emph{where \(p_t(s)\) is the genus of the transformation polygon of level \(s\) calculated in \Go{en-eq-792-29}{(29)} on \Go{en-f-FR3-304}{p. 304} and there called \(p(s)\).} Incidentally, we also note the rules
\[\EqKey{en-eq-816-22}\left\{\begin{aligned} h(-4s)&=3h(-s)&&\text{for }s\equiv 3\\ h(-4s)&=h(-s)&&\text{for }s\equiv 7\end{aligned}\right\} \pmod{8}\tag{22}\]
except that in the smallest case \(s=3\) (regarded as excluded at present in any event) we have \(h(-12)=h(-3)\)\Fn{Rules \Go{en-eq-816-22}{(22)} follow easily from \Go{en-eq-680-5}{(5)} on \Go{en-f-FR3-260}{p. 260} if we write down \(h(-2^{2}\cdot s)\) and \(h(-s)\) according to this equation and divide the first equation by the second. For more detail see the beginning of \Go{en-2.4-s12}{§ 12} below.}. Then for \(s\) congruent \(\mkern-8mu\mon{4}\) to 3, apart from \(s=3\) itself, we have
\[\left\{\begin{aligned} p_k(s)&=\frac{1}{2}p_t(s)+\frac{1}{2}-\frac{1}{2}h(-s)&&\text{for }s\equiv 7\\ p_k(s)&=\frac{1}{2}p_t(s)+\frac{1}{2}-h(-s)&&\text{for }s\equiv 3\end{aligned}\right\} \pmod{8}.\tag{23}\]
Of the 71 levels \(s\) for which the genera \(p\) are given on \Go{en-f-FR3-304}{p. 304}, the following 37 have genus \(p_k=0\).
\[\begin{aligned} s=2, 3, 4, \cdots, &21, 23, 24, 25, 26, 27, 29, 31, 32, 35, 36,\\ &39, 41, 47, 49, 50, 59, 71.\end{aligned}\]

There is also a remarkable connection with forms of \emph{positive} discriminant. A ``reflection'' in the enlarged group \(\overline{\mathfrak{C}}'\) that is not already contained in the group \(\overline{\mathfrak{T}}'\) has the form
\[\omega'=\frac{\alpha\overline{\omega}-\beta}{\gamma\overline{\omega}-\alpha},\quad \alpha^{2}-\beta\gamma=s,\quad \alpha\equiv\beta\equiv 0 \pmod{s}.\tag{24}\]
Its circle of symmetry is given by
\[\EqKey{en-eq-817-25}\gamma(\xi^{2}+\eta^{2})-2\alpha\xi+\beta=0,\quad (\omega=\xi+i\eta)\tag{25}\]
To this circle belong the two forms
\[\EqKey{en-eq-817-26}(a, b, c)=(\pm\gamma,\,\mp 2\alpha,\,\pm\beta),\quad b\equiv 0 \pmod{2s},\quad c\equiv 0 \pmod{s}\tag{26}\]
\NFolio{FR3}{314}of \emph{positive} discriminant \(D=4s\), which may or may not be equivalent (cf. \Go{en-f-FR3-273}{p. 273}). Forms \Go{en-eq-817-26}{(26)} are primitive or have divisor 2. But the latter can occur only for \(s\equiv 1 \pmod{4}\), and occurs when \(\beta\) and \(\gamma\) are both even. Then, however, the forms
\[\EqKey{en-eq-817-27}(a, b, c)=\left(\pm\frac{1}{2}\gamma,\,\mp\alpha,\,\pm\frac{1}{2}\beta\right),\quad b\equiv 0,\quad c\equiv 0 \pmod{s}\tag{27}\]
of discriminant \(D=s\), which also belong to circle \Go{en-eq-817-25}{(25)}, are primitive. Incidentally, we must now also allow values of \(D\) that are perfect squares and hence ``reducible'' quadratic forms.

We again have the theorem: \emph{In every class of primitive forms with \(D=4s\) or \([\)but only in the case \(s\equiv 1 \pmod{4}]\) with \(D=s\), there are forms whose second and third coefficients satisfy congruences \Go{en-eq-817-26}{(26)} or \Go{en-eq-817-27}{(27)} respectively.} This is shown just as above for \(D<0\). Again we arrive at the theorem just as above: \emph{Two equivalent primitive} \emph{forms with \(D=4s\) or \(D=s\) respectively whose second and third coefficients satisfy congruences \Go{en-eq-817-26}{(26)} or \Go{en-eq-817-27}{(27)} respectively are equivalent to one another with respect to the group \(\mathfrak{T}'\).} But the geometric consequences for the new circles of symmetry that occur on the boundary of the polygon \(\overline{\mathbf{C}}'\) in comparison with the polygon \(\overline{\mathbf{T}}'\) are harder to state than the analogous theorems for \(D<0\), because several cases must now always be distinguished.

\Figs{\OneFig{FR3_314.7}{7}}
Take the \(11\)th level as an example. The transformation polygon \(\mathbf{T}'\) consists of \(\psi(11)=12\) pairs of triangles, each half hatched, as shown in \Go{en-fig-FR3_314.7}{Fig. 7}. The left straight boundary goes over into the right under the substitution \(\omega'=\omega+11\). We will give the correspondence of the lower boundary curves numbered 1 to 10 in a moment. The class polygon \(\overline{\mathbf{C}}'\) (situated at the upper left in the figure, as agreed) is to be viewed as a hexagon bounded by circular arcs, since the point denoted by \(e_3\) must be counted as a ``vertex'' (though of angle \(\pi\)). Four of the sides of the polygon \(\overline{\mathbf{C}}'\), drawn in heavy lines in the figure, \NFolio{FR3}{315}give circles of symmetry of reflections of the group \(\overline{\mathfrak{C}}'\). These reflections are given by
\[\EqKey{en-eq-820-28}\left\{\begin{aligned} \overline{U}_1(\omega)&=-\overline{\omega},&\quad \overline{U}_2(\omega)&=-\overline{\omega}-11,\\ \overline{U}_3(\omega)&=\frac{11\overline{\omega}+55}{-2\overline{\omega}-11},&\quad \overline{U}_4(\omega)&=\frac{11}{\overline{\omega}}\end{aligned}\right.\tag{28}\]
and can easily be matched with the sides. The last two are not yet contained in the transformation group \(\overline{\mathfrak{T}}'\). The equations of their circles of symmetry are
\[\EqKey{en-eq-820-29}2(\xi^{2}+\eta^{2})+22\xi+55=0,\quad \xi^{2}+\eta^{2}-11=0.\tag{29}\]
The point \(e_3\) is fixed by an elliptic substitution of period 2 that first occurs in the class group. The fixed point and the substitution are given by
\[\EqKey{en-eq-820-30}\omega=\frac{-11+i\sqrt{11}}{3},\quad V_3(\omega)=\frac{11\omega+44}{-3\omega-11}.\tag{30}\]
This substitution together with the four reflections \Go{en-eq-820-28}{(28)} forms a system of substitutions that generates the group \(\overline{\mathfrak{C}}'\).

By adjoining to the polygon \(\overline{\mathbf{C}}'\) its reflection in the imaginary \(\omega\) axis, as in \Go{en-fig-FR3_314.7}{Fig. 7}, we get the class polygon \(\mathbf{C}'\). The sides correspond as follows. The left straight side goes over into the right under the parabolic substitution \(V_0=\overline{U}_1\cdot\overline{U}_2\). The two sides meeting at each of the points \(e_1\), \(e_3\), \(e_3'\) are paired by the elliptic substitutions of period two \(V_1=\overline{U}_1\cdot\overline{U}_4\), \(V_3\) and \(V_4=\overline{U}_1\cdot V_3\cdot\overline{U}_1\), respectively. Finally, the side beginning at \(e_2\), given by the first equation of \Go{en-eq-820-29}{(29)}, goes over into its reflection in the imaginary axis under the hyperbolic substitution \(V_2=\overline{U}_1\cdot\overline{U}_3\). For these five generating substitutions of the class group \(\mathfrak{C}'\) we find from \Go{en-eq-820-28}{(28)} and \Go{en-eq-820-30}{(30)}
\[\left\{\begin{gathered} V_0(\omega)=\overline{U}_1\cdot\overline{U}_2(\omega)=\omega+11,\quad V_1(\omega)=\overline{U}_1\cdot\overline{U}_4(\omega)=\frac{-11}{\omega},\\ V_3(\omega)=\frac{11\omega+44}{-3\omega-11},\quad V_4(\omega)=\overline{U}_1\cdot V_3\cdot\overline{U}_1(\omega)=\frac{11\omega-44}{3\omega-11},\\ V_2(\omega)=\overline{U}_1\cdot\overline{U}_3(\omega)=\frac{11\omega+55}{2\omega+11}.\end{gathered}\right.\tag{31}\]

Applying the substitution \(V_1\) to \(\mathbf{C}'\) and adjoining the resulting region, which lies next to the second circle \Go{en-eq-820-29}{(29)}, to the polygon \(\mathbf{C}'\) gives the transformation polygon \(\mathbf{T}'\). At first this takes the form of a decagon bounded by circular arcs, but by a ``permissible alteration'' (cf. \GoV{II}{en-f-FR2-48}{II, 48}) we can easily turn it into the polygon \(\mathbf{T}'\) already assembled from whole pairs of triangles in \Go{en-fig-FR3_314.7}{Fig. 7}\Fn{We arrive at the decagon \(\mathbf{T}'\) if, as in \Go{en-fig-FR3_307.3}{Fig. 3} (\Go{en-f-FR3-307}{p. 307}) for \(s=7\), we lay the network drawn at eleven times the scale over the network of triangles here.}. It \NFolio{FR3}{316}will suffice to give in a table the correspondence of the ten numbered boundary curves of the polygon \(\mathbf{T}'\) of \Go{en-fig-FR3_314.7}{Fig. 7}.
\[\begin{aligned} 1&\rightarrow 4,&\quad V_1\cdot V_2(\omega)&=\frac{2\omega+11}{-\omega-5},\\ 2&\rightarrow 8,&\quad V_1\cdot V_3(\omega)&=\frac{3\omega+11}{\omega+4},\\ 3&\rightarrow 9,&\quad V_4\cdot V_1(\omega)&=\frac{4\omega+11}{\omega+3},\\ 5&\rightarrow 6,&\quad V_1\cdot V_0^{-1}\cdot V_1(\omega)&=\frac{\omega}{\omega+1},\\ 7&\rightarrow 10,&\quad V_2\cdot V_1(\omega)&=\frac{5\omega-11}{\omega-2}.\end{aligned}\]

The zeros of the forms representing the classes of forms of discriminants \(-44\) and \(-11\) are now the points \(e_2\), \(e_1\), \(e_3\), \(e_3'\)\Fn{\(e_2\) forms a ``cycle'' with \(e_2'\). Cf. the first note on \Go{en-f-FR3-312}{p. 312}.}, situated respectively at
\[\EqKey{en-eq-823-32}\omega=\frac{-11+i\sqrt{11}}{2},\quad i\sqrt{11},\quad \frac{-11+i\sqrt{11}}{3},\quad \frac{11+i\sqrt{11}}{3}.\tag{32}\]
Since \(h(-44)=3h(-11)\), we have \(h(-11)=1\), \(h(-44)=3\). The first point gives the principal class (the sole class) for \(D=-11\), with representative form \((1, 11, 33)\). The value \(\omega=i\sqrt{11}\) gives the principal class for \(D=-44\), with representative form \((1, 0, 11)\). To the last two values \Go{en-eq-823-32}{(32)} correspond two opposite classes with \(D=-44\), represented by \((3, \pm 22, 44)\). We may call these forms ``reduced with respect to the transformation group.'' Only \((1, 0, 11)\) is reduced in the earlier sense (\Go{en-f-FR3-267}{p. 267}) as well. In this sense the reduced forms for the other three classes are the principal form \((1, 1, 3)\) for \(D=-11\) and the opposite forms \((3, \pm 2, 4)\) for \(D=-44\). But using the sign \(\sim\) for equivalence, we immediately verify that
\[\begin{gathered} (1, 11, 33)\sim(1, 1, 3),\quad (3, -22, 44)\sim(3, 2, 4),\\ (3, 22, 44)\sim(3, -2, 4)\end{gathered}\]
holds.

For the positive discriminant \(D=44\) we have to begin with three forms \((2, 22, 55)\), \((1, 0, -11)\), \((2, -22, 55)\) reduced with respect to \(\mathfrak{T}'\), corresponding to the two circles \Go{en-eq-820-29}{(29)} and the reflection of the first in the imaginary axis. To these there are immediately added the three further forms \((-2, -22, -55)\), \((-1, 0, 11)\), \((-2, 22, -55)\), which in the present case are not equivalent to the former. But the three circles belong together in a cycle. For the second goes over into the third under the substitution \(V_4\cdot V_1\), and the third into the first under \NFolio{FR3}{317}\(\begin{pmatrix} 1, & -11 \\ 0, & 1 \end{pmatrix}\). Thus the class number is \(h(44)=2\) and we have the two \emph{three-term} chains of forms reduced with respect to \(\mathfrak{T}'\),
\[\begin{aligned} &(1, 0, -11),&\quad &(-2, 22, -55),&\quad &(-2, -22, -55),\\ &(-1, 0, 11),&\quad &(2, -22, 55)&\quad &(2, 22, 55).\end{aligned}\]
If we base reduction theory on the full modular group \(\mathfrak{G}\), we get chains of eleven reduced forms in the present case\Fn{Cf. ``E. F.'' II, 371 ff., where the class polygons for levels \(s=2\), \(3\), \(4\), \(5\), \(6\), \(7\), \(8\), \(9\), \(10\), \(11\), \(12\), \(13\), \(14\), \(15\), \(16\), \(17\), \(18\), \(19\), \(21\), \(23\), \(25\), \(26\), \(27\), \(29\), \(31\), \(32\), \(35\), \(49\) are treated.}.

\Head{\SecKey{2.4-s4}\HeadMark{2.4-h825}{§ 4. Irreducible Transformation Equations}§ 4. Irreducible Transformation Equations.}
The ``invariant'' \(J(\omega)\) of the modular group \(\mathfrak{G}\) is defined in \GoV{II}{en-f-FR2-84}{II, 84} ff. It takes each complex value once and only once in the ``DB'' of this group and so maps this ``DB'' onto the singly covered \(J\) plane. In particular at the vertices \(\varrho\), \(i\) and \(i\infty\) of the ``DB,'' \(J(\omega)\) takes the values \(0\), \(1\) and \(\infty\). Following \Sp{Weber}, we will from now on make a slight alteration to the invariant by working with the function \(j(\omega)=12^{3}J(\omega)\) in place of \(J(\omega)\). The invariant \(j(\omega)\), also already introduced in \GoV{II}{en-f-FR2-89}{II, 89}, has the important advantage that in the \Sp{Jacobi} expansion variable \(q=e^{\pi i\omega}\) it has the series expansion
\[\EqKey{en-eq-826-1}j(\omega)=q^{-2}+744+196\,884q^{2}+21\,493\,760q^{4}+\cdots\tag{1}\]
with integer coefficients throughout and with initial coefficient 1.

Let us first take a system of reduced forms \((a, b, c)\), as on \Go{en-f-FR3-267}{p. 267}, for the \(h(D)\) classes of primitive forms of discriminant \(D\) and form the \(h(D)\) values
\[j\left(\frac{-b+i\sqrt{|D|}}{2a}\right)\tag{2}\]
for the zeros \(\omega=\frac{-b+i\sqrt{|D|}}{2a}\). These values are called the ``class invariants'' of the discriminant \(D\). The algebraic equation of degree \(h(D)\)
\[\prod\left[x-j\left(\frac{-b+i\sqrt{|D|}}{2a}\right)\right]=0\tag{3}\]
satisfied by these class invariants is accordingly called the ``class equation,'' and the number field it determines, which we will define more closely below, is called the ``class field'' of the negative discriminant \(D\). The next part of our discussion is devoted to investigating the class equation and the class field.

Since \(j(\omega)\) is an invariant of the full group \(\mathfrak{G}\), we can, in place of the forms reduced in the sense of \Go{en-f-FR3-267}{p. 267}, take from each class \(\mathfrak{F}\) the form \((a, b, c)\) reduced with respect to the transformation group \(\mathfrak{T}'\), as in the preceding section, and form its class invariant. \NFolio{FR3}{318}If \(D\equiv 0 \pmod{4}\), we have to put \(s=-\frac{1}{4}D\). For \(s\not\equiv 3 \pmod{4}\) we work with all \(h(-4s)\) points of the transformation polygon \(\mathbf{T}'\) that become new elliptic vertices of the class polygon \(\mathbf{C}'\); for \(s\equiv 3 \pmod{4}\), of course, only with those among these points that are zeros of primitive forms of discriminant \(-4s\)\Fn{We will not mention the special circumstances of the three easily accessible levels \(s=2\), \(3\) and \(4\) every time in the text.}. If \(D\equiv 1 \pmod{4}\), we work with level \(s=-D\) and of course need admit only those among the points in question giving primitive forms of discriminant \(-s\).

The transformation polygon gives us access to the class equation. We do not, however, get it at once, but only after various preliminaries. The reason is that the function \(j(\omega)\) has valence \(\psi(s)\) in the transformation polygon \(\mathbf{T}'\), so its valence is very high. We get to the class field by a much shorter route if we work with the functions of lowest valence in the polygon \(\mathbf{T}'\). But here there is a difficulty of a different kind. The theory of modular functions does give many starting points for forming functions of low valence, as we will indicate further below. But starting from these functions for \emph{arbitrary} \(D\), it is not as easy to state general theorems as it is when working with \(j(\omega)\). For now, then, we keep to the invariant \(j(\omega)\).

The functions
\[\EqKey{en-eq-830-4}j(\omega),\quad j'(\omega)=j\left(\frac{\omega}{s}\right)\tag{4}\]
form a pair of functions of the transformation group \(\mathfrak{T}'\) in the sense that they are simultaneously invariant under the substitutions of \(\mathfrak{T}'\), and only under these. Each of the two functions \Go{en-eq-830-4}{(4)} has valence \(\psi(s)\) in the transformation polygon. The functions \Go{en-eq-830-4}{(4)} thus satisfy an irreducible algebraic relation
\[\EqKey{en-eq-830-5}F_s(j', j)=0\tag{5}\]
in which each function occurs to degree \(\psi(s)\). Since \(j'\) can become infinite only along with \(j\) (namely at the parabolic cusps of the polygon \(\mathbf{T}'\)), \(j'\) is an \emph{integral} algebraic function of \(j\), and so when expanded, equation \Go{en-eq-830-5}{(5)} takes the form
\[\EqKey{en-eq-830-6}j'^{\psi}+G_1(j)j'^{\psi-1}+G_2(j)j'^{\psi-2}+\cdots+G_{\psi}(j)=0\tag{6}\]
where the \(G(j)\) are \emph{polynomials} in \(j\) of degree at most \(\psi\). This equation is called the ``transformation equation,'' or more precisely the ``irreducible transformation equation'' of \(j(\omega)\) for the degree of transformation \(s\). It is irreducible in the ``function field'' \((\mathfrak{R}, j)\) and remains irreducible when any \emph{numerical} irrationalities are adjoined to this field.

\NFolio{FR3}{319}By the substitution \(W'\) introduced in \Go{en-eq-794-1}{(1)} on \Go{en-f-FR3-305}{p. 305}, \(\mathbf{T}'\) is transformed into itself in such a way that \(j\) and \(j'\) are interchanged. The relation between \(j'\) and \(j\) can thus also be written \(F_s(j, j')=0\). Since it is irreducible, \(F_s(j, j')\) must be identical to \(F_s(j', j)\) apart from a constant factor. This factor can only be \(+1\) or \(-1\), as we see by interchanging them again. But if it were true identically that
\[F_s(j, j')=-F_s(j', j)\]
then the transformation equation would be satisfied by \(j'=j\), and so would have the rational factor \((j'-j)\) and thus be reducible. We record an intermediate theorem: \emph{The left side of the transformation equation \Go{en-eq-830-5}{(5)} is symmetric in \(j'\) and \(j\), so we can put it in the form}
\[\EqKey{en-eq-831-7}j'^{\psi}+j^{\psi}+\sum_{k,\,l}a_{kl}j'^{k}j^{l}=0,\quad k, l<\psi,\quad a_{lk}=a_{kl}.\tag{7}\]

There are two ways to determine the coefficients \(a_{kl}\). To begin with, equation \Go{en-eq-831-7}{(7)} is satisfied identically in \(q\) when we substitute for \(j\) and \(j'\) their power series \Go{en-eq-826-1}{(1)} and
\[j'=q^{-\frac{2}{s}}+744+196\,884q^{\frac{2}{s}}+21\,493\,760q^{\frac{4}{s}}+\cdots\]
If we rearrange in ascending powers of \(q^{\frac{2}{s}}\) and set each coefficient separately equal to 0, we get linear equations for the unknown coefficients, in which the contributions from the first two terms in \Go{en-eq-831-7}{(7)} give the constant terms. \emph{Every} solution system \(a_{kl}\) of these equations gives a valid algebraic relation \Go{en-eq-831-7}{(7)} between \(j'(\omega)\) and \(j(\omega)\). Since this relation is unique (by irreducibility), there is one and only one solution system \(a_{kl}\). Since, further, the equations for the \(a_{kl}\) have rational integer coefficients throughout, the \(a_{kl}\) are \emph{rational} numbers.

Here is a second way to determine the coefficients of the transformation equation. Applying the substitution \(V\) of the group \(\mathfrak{G}\) to \(\omega\) in \Go{en-eq-830-5}{(5)} gives
\[F_s\left[j\left(\frac{1}{s}\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right),\quad j(\omega)\right]=0.\]
The \(\psi(s)\) solutions \(j'\) of equation \Go{en-eq-830-5}{(5)} are the \(\psi(s)\) distinct transformed invariants occurring under the proper transformations of degree \(s\). Using the representatives \Go{en-eq-785-16}{(16)} on \Go{en-f-FR3-300}{p. 300}, we can also write them in the form
\[\EqKey{en-eq-833-8}j\left(\frac{a\omega+b}{d}\right),\quad ad=s,\quad 0\leqq b<d\tag{8}\]
with coprime \(a\), \(b\), \(d\). The functions \(G(j)\) in \Go{en-eq-830-6}{(6)} are the elementary symmetric functions \NFolio{FR3}{320}of the \(\psi\) quantities \Go{en-eq-833-8}{(8)}, apart from a sign where necessary. Now if we substitute for these quantities \Go{en-eq-833-8}{(8)} their power series
\[\EqKey{en-eq-833-9}j\left(\frac{a\omega+b}{d}\right)=e^{-\frac{2i\pi b}{d}}q^{-\frac{2a}{d}}+744+196\,884e^{\frac{2i\pi b}{d}}q^{\frac{2a}{d}}+\cdots\tag{9}\]
and arrange in ascending powers of \(q\), we get for the elementary symmetric functions, and hence for the \(G(j)\), power series whose coefficients are built from roots of unity by polynomials with integer coefficients, and in which of course fractional powers of \(q^{2}\) can no longer occur.

We already know that each \(G(j)\) has an expression
\[\EqKey{en-eq-834-10}G(j)=c_0j^{m}+c_1j^{m-1}+c_2j^{m-2}+\cdots+c_m\tag{10}\]
with rational numbers \(c\). Substituting expansion \Go{en-eq-826-1}{(1)} for \(j\), we get simply \(c_0\) as the coefficient of the initial term with the power \(q^{-2m}\) in the series for \(G(j)\). But since this coefficient is an \emph{integral} algebraic number, it is a rational \emph{integer}. Then \(\left(G(j)-c_0j^{m}\right)\) also has a power series with algebraic \emph{integer} coefficients. Repeating this argument several times shows that \(c_1\), \(c_2\), \(\cdots\), \(c_m\) are rational integers as well. We record the theorem: \emph{The transformation equation \Go{en-eq-831-7}{(7)} has rational integer coefficients \(a_{kl}\) throughout.}

In \(G_1(j)\) in particular, the initial term of the expansion comes from the function \(j(s\omega)\) and is \(-q^{-2s}\). Thus expression \Go{en-eq-834-10}{(10)} for \(G_1(j)\) begins with \(-j^{s}\). If \(s\) is prime, then \(\psi-1=s\), and the term \(-j'^{\psi-1}j^{s}=-j'^{s}j^{s}\) is symmetric in itself. But if \(s\) is composite, then \(\psi-1>s\), and the term \(-j'^{\psi-1}j^{s}\) is matched by the distinct term \(-j'^{s}j^{\psi-1}\). \emph{For prime degree of transformation \(s\), the term \(-j'^{s}j^{s}\) occurs in the transformation equation, while for composite \(s\) the two terms \(-j'^{\psi-1}j^{s}\) and \(-j'^{s}j^{\psi-1}\) occur.}

Since we are dealing with proper transformation of degree \(s\), in the \(\psi(s)\) series \Go{en-eq-833-9}{(9)} each initial power \(q^{-\frac{2a}{d}}\) occurs \(\varphi(\tau)\frac{d}{\tau}\) times in all, if \(\tau\) is the greatest common divisor of \(a\) and \(d\). Thus the product of the \(\psi(s)\) functions \Go{en-eq-833-9}{(9)} has initial term
\[\pm q^{-2\sum\frac{a}{\tau}\varphi(\tau)}\]
where the sum runs over all divisors \(a\) of \(s\). But this initial term, as we already know, is \(\pm q^{-2\psi(s)}\), since the initial term in expression \Go{en-eq-834-10}{(10)} for \(G_{\psi}(j)\) is precisely \(\pm j^{\psi}\)\Fn{The lower sign applies only for \(s=2\), since otherwise \(\psi(s)\) is always even.}. It follows that
\[\psi(s)=\sum_{a}\frac{a}{\tau}\varphi(\tau)\]
which gives us equation \Go{en-eq-789-22}{(22)} on \Go{en-f-FR3-303}{p. 303} again.

\NFolio{FR3}{321}Actually producing the transformation equations has proved so laborious that the calculations have only been carried out in the two smallest cases, \(s=2\) and \(s=3\). For \(s=2\) we have the equation
\[\left\{\begin{aligned} &j'^{3}+j^{3}-j'^{2}j^{2}+2^{4}\cdot 3\cdot 31j'j(j'+j)-2^{4}\cdot 3^{4}\cdot 5^{3}(j'^{2}+j^{2})\\ &\quad+3^{4}\cdot 5^{3}\cdot 4027j'j+2^{8}\cdot 3^{7}\cdot 5^{6}(j'+j)-2^{12}\cdot 3^{9}\cdot 5^{9}=0\end{aligned}\right.\tag{11}\]
and for degree of transformation \(s=3\)
\[\left\{\begin{aligned} &j'(j'+2^{15}\cdot 3\cdot 5^{3})^{3}+j(j+2^{15}\cdot 3\cdot 5^{3})^{3}-j'^{3}j^{3}+2^{3}\cdot 3^{2}\cdot 31j'^{2}j^{2}(j'+j)\\ &\quad-2^{2}\cdot 3^{3}\cdot 9907j'j(j'^{2}+j^{2})+2\cdot 3^{4}\cdot 13\cdot 193\cdot 6367j'^{2}j^{2}\\ &\quad+2^{16}\cdot 3^{5}\cdot 5^{3}\cdot 17\cdot 263j'j(j'+j)-2^{31}\cdot 5^{6}\cdot 22\,973j'j=0,\end{aligned}\right.\tag{12}\]
where the coefficients are always decomposed into their prime factors. The latter equation was calculated by \Sp{Stephen Smith} and communicated in the ``Proceedings'' of the London Mathematical Society in 1878 (p. 242) and 1879 (p. 87). Clearly we must give up calculating further transformation equations in this way and in this form. F. \Sp{Klein}'s work on modular functions broke new ground in providing alternatives\Fn{See, for example, ``E. F.'' II, 367 ff.}.

With a later application in mind, we will pursue the case of prime degree \(s=p\) a little further. Since we have already shown that the term \(-j'^{p}j^{p}\) occurs in the transformation equation in this case, we can put the equation in the form
\[\EqKey{en-eq-838-13}(j'^{p}-j)(j^{p}-j')=\sum_{k,\,l}a_{kl}j'^{k}j^{l},\quad 0\leqq k, l\leqq p\tag{13}\]
where on the right \(a_{pp}=0\), and \(a_{kl}=a_{lk}\) also holds. We will show that all the integers \(a_{kl}\) are divisible by \(p\).

Put \(j'=j(p\omega)\) in particular and substitute in \Go{en-eq-838-13}{(13)} the series
\[\begin{aligned} j&=q^{-2}(1+a_1q^{2}+a_2q^{4}+\cdots),\\ j'&=q^{-2p}(1+a_1q^{2p}+a_2q^{4p}+\cdots)\end{aligned}\]
(with integers \(a_1\), \(a_2\), \(\cdots\)), after which equation \Go{en-eq-838-13}{(13)} is satisfied identically in \(q\). By \Sp{Fermat}'s theorem we have
\[j^{p}\equiv q^{-2p}(1+a_1q^{2p}+a_2q^{4p}+\cdots) \pmod{p}\]
which means that, apart from terms whose coefficients are divisible by \(p\), \(j^{p}\) has the series expansion on the right. It follows that
\[(j'^{p}-j)(j^{p}-j')=pq^{-2p^{2}-2p+2}(b_0+b_1q^{2}+\cdots)\tag{14}\]
with integers \(b\), so that the series for the left side of \Go{en-eq-838-13}{(13)} has coefficients all divisible by \(p\). Further,
\[j'^{k}j^{l}=q^{-2(kp+l)}(1+c_1q^{2}+c_2q^{4}+\cdots)\tag{15}\]
holds with integers \(c\) and initial coefficient 1.

\NFolio{FR3}{322}The first \((p-1)\) exponents
\[-2p^{2}-2p+2+2m,\quad m=0, 1, 2, \cdots, p-2\]
are each supplied by just \emph{one} term on the right in \Go{en-eq-838-13}{(13)}. For if we are to have
\[kp+l=p^{2}+p-m-1\]
then since \(0\leqq l\leqq p\), it follows uniquely that
\[l=p-m-1,\quad k=p,\quad m=0, 1, 2, \cdots, p-2.\]
Comparing coefficients gives in succession \(a_{p,\,p-1}\), \(a_{p,\,p-2}\), \(\cdots\), \(a_{p1}\) divisible by \(p\). The next exponent \(-2p^{2}\) is supplied by exactly \emph{two} terms on the right in \Go{en-eq-838-13}{(13)}, namely those with \(a_{p0}\) and \(a_{p-1,\,p}\). Since \(a_{p-1,\,p}=a_{p,\,p-1}\) is divisible by \(p\), the next step in comparing coefficients gives \(a_{p0}\) divisible by \(p\). At the same time we see that all of \(a_{0p}\), \(a_{1p}\), \(\cdots\), \(a_{p-1,\,p}\) are multiples of \(p\) as well. Only terms with \(l<p\) remain. Further comparison of coefficients will show that they too are all multiples of \(p\) if we can show that no two such terms give series with the same initial exponent of \(q\). But this is self-evident, for since \(0\leqq l<p\), from \(k'p+l'=kp+l\) we immediately have \(l'=l\), \(k'=k\). We therefore record the theorem: \emph{For a transformation of prime degree \(s=p\), we can put the transformation equation in the form}
\[\EqKey{en-eq-840-16}(j'^{p}-j)(j^{p}-j')=p\sum_{k,\,l}b_{kl}j'^{k}j^{l}\tag{16}\]
\emph{with rational integers \(b_{kl}\) satisfying the conditions \(b_{kl}=b_{lk}\), \(b_{pp}=0\).}

\Head{\SecKey{2.4-s5}\HeadMark{2.4-h841}{§ 5. Passage to the Class Equation}§ 5. Passage to the Class Equation.}
The transformation \(W'\) of the polygon \(\mathbf{T}'\) into itself interchanges the two functions \(j'(\omega)\) and \(j(\omega)\). The points of the polygon that correspond to themselves under this transformation are the \(h(-4s)\) or \(\left(h(-4s)+h(-s)\right)\) zeros, respectively, of the forms representing the primitive classes \(\mathfrak{F}\) for the discriminant \(D=-4s\) or the two discriminants \(D=-4s\) and \(D=-s\)\Fn{We again leave aside the degrees \(s=2\), \(3\) and \(4\), where matters are quite simple.}. Thus the equation \(j'(\omega)=j(\omega)\) holds at every one of these points. Now these \(h(-4s)\) or \(\left(h(-4s)+h(-s)\right)\) values \(j(\omega)\) are the ``class invariants'' for the discriminant \(D=-4s\) or the two discriminants \(D=-4s\) and \(D=-s\). We record the theorem: \emph{The class invariants of discriminant \(D=-4s\) or [in the case \(s\equiv 3 \pmod{4}\)] those of discriminants \(D=-4s\) and \(D=-s\) are solutions of the algebraic equation with rational coefficients}
\[\EqKey{en-eq-842-1}F_s(j, j)=0\tag{1}\]
\emph{that results from the irreducible transformation equation belonging to degree \(s\) when we put \(j'=j\).} The ``class equation'' for \NFolio{FR3}{323}\(D=-4s\) or the two class equations for \(D=-4s\) and \(D=-s\) are thus contained in equation \Go{en-eq-842-1}{(1)}, from which we must extract them by removing extraneous factors.

We first determine the degree of equation \Go{en-eq-842-1}{(1)} and the coefficient of its highest term when arranged in descending powers of \(j\). To this end we treat the left side of equation \Go{en-eq-842-1}{(1)} as a modular function of level one, depending on \(\omega\), and use the decomposition of the transformation equation into linear factors,
\[\EqKey{en-eq-843-2}F_s\left(j(\omega), j(\omega)\right)=\prod\left[j(\omega)-j\left(\frac{a\omega+b}{d}\right)\right]\tag{2}\]
where the product runs over the \(\psi(s)\) representatives of proper transformations of degree \(s\). The initial term of the expansion of each factor in powers of \(q\) has the first, second or third of the following forms
\[\EqKey{en-eq-843-3}q^{-2},\quad -e^{-\frac{2i\pi b}{d}}q^{-\frac{2a}{d}},\quad \left(1-e^{-\frac{2i\pi b}{\sqrt{s}}}\right)q^{-2}\tag{3}\]
according as \(a<d\), \(a>d\) or \(a=d=\sqrt{s}\), the last case occurring of course only for perfect square values of \(s\). To determine the exponent of \(q^{-2}\) in the initial term of the expansion of \Go{en-eq-843-2}{(2)} we thus count as follows, denoting the greatest common divisor of \(a\) and \(d\) by \(\tau\), as on \Go{en-f-FR3-320}{p. 320}. Each representative with \(a<d\) contributes one unit to this exponent. Since \(b\) runs through the \(\frac{d}{\tau}\varphi(\tau)\) residues \(\mkern-8mu\mon{d}\) coprime to \(\tau\) for each decomposition \(s=a\cdot d\), that decomposition \(s=a\cdot d\) contributes \(\frac{d}{\tau}\varphi(\tau)\) units in all to the exponent in question. For \(a>d\) we have the second initial term \Go{en-eq-843-3}{(3)}, and as there are again \(\frac{d}{\tau}\varphi(\tau)\) numbers \(b\) to be admitted, for each decomposition \(s=a\cdot d\) we now have \(\frac{a}{\tau}\varphi(\tau)\) units for the required exponent. In total, so far we have
\[\EqKey{en-eq-843-4}\sum_{a<\sqrt{s}}\frac{d}{\tau}\varphi(\tau)+\sum_{a>\sqrt{s}}\frac{a}{\tau}\varphi(\tau)\tag{4}\]
units. In the case of a perfect square \(s\) we also have \(\varphi(\sqrt{s})\) units from the third initial term \Go{en-eq-843-3}{(3)}. The considerations we already used in the preceding section govern the relation between the series expansion in powers of \(q\) and the coefficients of the expression \Go{en-eq-843-2}{(2)} as a polynomial in \(j\). If we note that the two sums in \Go{en-eq-843-4}{(4)} are equal and interpret the symbol \(\varphi(\sqrt{s})\) as 0 \NFolio{FR3}{324}when \(s\) is not a square, we have the theorem: \emph{The degree in \(j\) of equation \Go{en-eq-842-1}{(1)}, written in order, is}
\[\EqKey{en-eq-843-5}2\sum_{a>\sqrt{s}}\frac{a}{\tau}\varphi(\tau)+\varphi(\sqrt{s})\tag{5}\]
\emph{where the sum runs over all divisors \(a>\sqrt{s}\) of \(s\) and \(\tau\) denotes the greatest common divisor of \(a\) and \(s\cdot a^{-1}\).}

By \Go{en-eq-843-3}{(3)}, if \(s\) is not a perfect square then the coefficient of the initial term of the series expansion is a root of unity, and since it is rational it equals \(\pm 1\). If \(s\) is a perfect square but is divisible by at least two distinct primes, then the factor in parentheses in the third expression \Go{en-eq-843-3}{(3)} is a unit (cf. \Go{en-f-FR3-198}{p. 198}), so we again find \(\pm 1\) for the initial coefficient. But if \(s\) is an even power of a single prime \(p\), then by \GoV{I}{en-f-FR1-402}{I, 402} the \(\varphi(\sqrt{s})\) representatives with \(a=d=\sqrt{s}\) give the initial coefficient \(p\). In this case each linear factor \Go{en-eq-843-2}{(2)} has the expansion
\[\left\{\begin{aligned} j(\omega)-j\left(\frac{\sqrt{s}\omega+b}{\sqrt{s}}\right)=&-\varepsilon^{-b}(1-\varepsilon^{b})q^{-2}+196\,884(1-\varepsilon^{b})q^{2}\\ &+21\,493\,760(1-\varepsilon^{2b})q^{4}+\cdots,\quad \varepsilon=e^{\frac{2i\pi}{\sqrt{s}}}.\end{aligned}\right.\tag{6}\]
The factor \((1-\varepsilon^{b})\) can be taken out of the right side, leaving inside the parentheses coefficients that are products of rational integers and cyclotomic units (cf. \Go{en-f-FR3-200}{pp. 200} ff.). Thus we can take out \(p\) as a factor from the series expansion of the product \Go{en-eq-843-2}{(2)}, after which the series coefficients remaining inside the parentheses are algebraic integers, hence necessarily rational integers here. \emph{The polynomial \(F_s(j, j)\) arranged in descending powers of \(j\) has initial coefficient \(\pm 1\) if \(s\) is not an even power of a single prime \(p\). If it is such a power, however, the initial coefficient equals \(\pm p\). Then \(p\) is a common divisor of all the coefficients.}

On dividing equation \Go{en-eq-842-1}{(1)} by \(\pm 1\) or \(\pm p\), as the case may be, we get the equation
\[\EqKey{en-eq-845-7}G_s(j)=0\tag{7}\]
again arranged in descending powers of \(j\). We call it the ``class equation belonging to the degree of transformation \(s\).'' It has the degree calculated in \Go{en-eq-843-5}{(5)}, initial coefficient 1 and otherwise rational integer coefficients. Among its roots are the class invariants of discriminant \(D=-4s\) or of the two discriminants \(D=-4s\) and \(D=-s\). By the definition of algebraic integers (cf. \Go{en-f-FR3-4}{p. 4}) we have the important result: \emph{All class invariants are ``integral'' algebraic numbers.}

Our next aim is to remove all extraneous factors from equation \Go{en-eq-845-7}{(7)} to form an equation having the class invariants \NFolio{FR3}{325}of discriminant \(D=-4s\) or of the two discriminants \(D=-4s\) and \(D=-s\) as simple roots. We may exclude the two cases \(s=1\) and \(s=3\) here. In the first case only the class invariant \(j(i)=12^{3}\) of the sole reduced form \((1, 0, 1)\) for \(D=-4\) comes into consideration. For \(s=3\) we have the two reduced forms \((1, 0, 3)\) and \((1, 1, 1)\) with \(D=-12\) and \(D=-3\). The class invariant \(j(\varrho)\) equals zero, while by methods to be developed later we can easily calculate the class invariant \(j(i\sqrt{3})=2^{4}\cdot 3^{3}\cdot 5^{3}\). But if in one of the remaining cases \(s=2\), \(4\), \(5\), \(6\), \(\cdots\) the invariants \(j=0\) or \(j=12^{3}\) should again occur with any multiplicities, we can simply remove from \(G_s(j)\) the corresponding powers of the linear factors \(j\) or \((j-12^{3})\). Thus we need attend only to the roots of equation \Go{en-eq-845-7}{(7)} different from \(0\) and \(12^{3}\). That is, we look for the zeros of the function \(G_s\left(j(\omega)\right)\) or the function \(F_s\left(j(\omega), j(\omega)\right)\) that lie in the ``DB'' of the group \(\mathfrak{G}\), but at none of its vertices\Fn{The point \(\omega=i\) also counts as a ``vertex'' (though with angle \(\pi\)). The cusp \(\omega=i\infty\) does not enter into consideration, since \(G_s\left(j(\omega)\right)\) becomes infinite there.}. But at such a zero \(\omega_0\) the mapping of the \(\omega\) half-plane onto the \(j\) plane is conformal, so a zero \(\omega_0\) of the \(\nu\)th order of the function also gives a root of multiplicity \(\nu\) of equation \Go{en-eq-845-7}{(7)}.

If now \(\omega_0\) is such a zero of function \Go{en-eq-843-2}{(2)} in the ``DB'' of the group \(\mathfrak{G}\), then at \(\omega_0\) at least one of the factors on the right in \Go{en-eq-843-2}{(2)} must vanish.
\[j(\omega_0)-j\left(\frac{a\omega_0+b}{d}\right)=0.\tag{8}\]
For this to happen it is necessary and sufficient that there be a substitution \(V\) in \(\mathfrak{G}\) for which
\[\omega_0=V\left(\frac{a\omega_0+b}{d}\right)=\frac{a'\omega_0+b'}{c'\omega_0+d'},\quad a'd'-b'c'=s\tag{9}\]
holds. Here \(a'\), \(b'\), \(c'\), \(d'\) are integers with no common divisor greater than 1, so that \(\begin{pmatrix} a', & b' \\ c', & d' \end{pmatrix}\) is a proper transformation of degree \(s\). Conversely, to each such transformation there corresponds a uniquely determined ``representative'' \(\begin{pmatrix} a, & b \\ 0, & d \end{pmatrix}\) (cf. \Go{en-f-FR3-300}{pp. 300} ff.), so that \emph{every} such transformation with a fixed point \(\omega_0\) in the ``DB'' of \(\mathfrak{G}\) gives a zero for the corresponding factor \Go{en-eq-843-2}{(2)}.

We will determine at once the order of the zero for the corresponding factor on the right in \Go{en-eq-843-2}{(2)}. We denote the proper transformation of degree \(s\) by \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\), dropping the \NFolio{FR3}{326}primes\Fn{The linear substitution \(\omega'=\frac{a\omega+b}{c\omega+d}\) with two fixed points \(\omega_0\) and \(\overline{\omega}_0\) symmetric about the real \(\omega\) axis admits the normal representation
\[\frac{\omega'-\omega_0}{\omega'-\overline{\omega}_0}=\mu\frac{\omega-\omega_0}{\omega-\overline{\omega}_0},\quad \mu=\left(\frac{a+d-i\sqrt{4s-(a+d)^{2}}}{2\sqrt{s}}\right)^{2}\neq 1\]
where \(\mu\) is the ``multiplier'' of the substitution, which is always different from 1.}. We then have the expansion in powers of \((\omega-\omega_0)\)
\[\frac{a\omega+b}{c\omega+d}=\omega_0+\mu(\omega-\omega_0)+\cdots,\quad \mu\neq 1.\]
On the other hand, \(j(\omega)\) has the expansion
\[j(\omega)=j(\omega_0)+a_1(\omega-\omega_0)+a_2(\omega-\omega_0)^{2}+\cdots,\quad a_1\neq 0\]
where the inequality \(a_1\neq 0\) follows from conformality of the mapping at \(\omega_0\). From this we have further
\[j(\omega)-j\left(\frac{a\omega+b}{c\omega+d}\right)=a_1(1-\mu)(\omega-\omega_0)+\cdots\]
so that the zero \(\omega_0\) of the particular factor on the right in \Go{en-eq-843-2}{(2)} is of order one. We now return to the division of all proper transformations of degree \(s\) into \(\psi(s)\) ``classes'' (cf. \Go{en-f-FR3-300}{pp. 300} ff.) and call two transformations ``equivalent'' or ``inequivalent'' according as they belong to the same class or not. Then the theorem holds: \emph{Every proper transformation \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) of degree \(s\) with a fixed point \(\omega_0\) in the} ``DB'' \emph{of \(\mathfrak{G}\) gives a root \(j(\omega_0)\) of equation \Go{en-eq-845-7}{(7)}. This root has multiplicity \(\nu\) if \(\omega_0\) is a fixed point of \(\nu\) ``inequivalent'' transformations of the stated kind in all. In this way we get all roots of \Go{en-eq-845-7}{(7)} different from \(0\) and \(12^{3}\).}

The fixed point of any one of these transformations \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) is the root in the ``DB'' of the group \(\mathfrak{G}\) that satisfies the equation
\[c\omega^{2}+(d-a)\omega-b=0.\tag{10}\]
Since \(c\neq 0\) and since the signs of the four coefficients \(a\), \(b\), \(c\), \(d\) can all be changed without changing the transformation, we will always assume \(c>0\). Then \((c, d-a, -b)\) is a positive definite quadratic form, reduced because its zero belongs to the ``DB'' of \(\mathfrak{G}\). We denote the divisor of this form by \(\lambda\) and put
\[\EqKey{en-eq-849-11}c=\lambda A,\quad d-a=\lambda B,\quad -b=\lambda C\tag{11}\]
and further
\[\EqKey{en-eq-849-12}a+d=\varkappa.\tag{12}\]
Thus \((A, B, C)\) is a reduced primitive positive definite form. From the degree \(s\) of the transformation we can read off for its discriminant \(D\) the relation
\[\EqKey{en-eq-849-13}\varkappa^{2}-4s=\lambda^{2}D.\tag{13}\]
\NFolio{FR3}{327}Since \(D\) is negative, we can deduce from this for \(4s\) the representation
\[\EqKey{en-eq-849-14}4s=\varkappa^{2}+|D|\lambda^{2}\tag{14}\]
Conversely, by returning to the transformation we find its coefficients to be
\[\EqKey{en-eq-849-15}a=\frac{\varkappa-\lambda B}{2},\quad d=\frac{\varkappa+\lambda B}{2},\quad b=-\lambda C,\quad c=\lambda A.\tag{15}\]
The two rational integers \(\varkappa\), \(\lambda\) satisfy the condition
\[\EqKey{en-eq-849-16}|\varkappa|<2\sqrt{s},\quad \lambda>0.\tag{16}\]
By \Go{en-eq-849-15}{(15)} their greatest common divisor divides \(2a\), \(2d\), \(b\), \(c\). Since \(a\), \(b\), \(c\), \(d\) have no common divisor \(>1\), \(\varkappa\) and \(\lambda\) are either coprime or have greatest common divisor 2. Incidentally, note that if we start with two equations \Go{en-eq-849-11}{(11)} and \Go{en-eq-849-12}{(12)} and a primitive form \((A, B, C)\), the greatest common divisor of \(a\), \(b\), \(c\), \(d\) always divides both \(\varkappa\) and \(\lambda\).

From these facts we can find all the forms \((A, B, C)\) giving roots of equation \Go{en-eq-845-7}{(7)}, apart from the two special roots \(j=0\) and \(j=12^{3}\). Choose any representation of \(4s\) in the form \Go{en-eq-849-14}{(14)} by integers \(\varkappa\), \(\lambda\), \(D\) meeting conditions \Go{en-eq-849-16}{(16)}, with \(\varkappa\) and \(\lambda\) either coprime or having greatest common divisor 2, while \(D\mon{4}\) is to be congruent to 0 or 1, and the integer itself, negative by \Go{en-eq-849-16}{(16)} and \Go{en-eq-849-13}{(13)}, is to be different from \(-3\) and \(-4\). For the discriminant \(D\), let \((A, B, C)\) be any of the corresponding reduced primitive positive definite forms. Then \(B\equiv D \pmod{2}\), so from \Go{en-eq-849-14}{(14)} it follows that
\[\varkappa\mp\lambda B\equiv 0 \pmod{2}\]
and \Go{en-eq-849-15}{(15)} gives a system of integers \(a\), \(b\), \(c\), \(d\) with determinant \(ad-bc=s\).

If now \(\varkappa\) and \(\lambda\) are coprime, the same is true of \(a\), \(b\), \(c\), \(d\), so we find in \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) a proper transformation of degree \(s\) with fixed point in the ``DB'' of the group \(\mathfrak{G}\). If, on the other hand, \(\varkappa\) and \(\lambda\) have greatest common divisor 2, then since \(B\equiv D \pmod{2}\), it follows at once from \Go{en-eq-849-14}{(14)} and \Go{en-eq-849-15}{(15)} that
\[a\equiv d\equiv s,\quad b\equiv c\equiv 0 \pmod{2}.\]
The transformation is thus properly or improperly of degree \(s\) according as \(s\) is odd or even. In the latter case we must therefore admit only those representations \Go{en-eq-849-14}{(14)} of \(4s\) in which \(\varkappa\) and \(\lambda\) are not both even.

For a particular root \(j(\omega_0)\) of equation \Go{en-eq-845-7}{(7)}, the point \(\omega_0\) of the ``DB'' of the group \(\mathfrak{G}\), and hence the primitive positive definite form \((A, B, C)\) and its discriminant \(D\), are uniquely determined. If \NFolio{FR3}{328}we then have one representation of \(4s\) with this \(D\) in the form \Go{en-eq-849-14}{(14)} by the numbers \(\varkappa\), \(\lambda\), then if \(\varkappa\neq 0\) it is accompanied by the second representation by the numbers \(-\varkappa\), \(\lambda\). The two corresponding transformations of degree \(s\) obtained from \Go{en-eq-849-15}{(15)} belong to the same class only if there is a substitution \(V\) in \(\mathfrak{G}\) related to the two transformations by the equation
\[\EqKey{en-eq-852-17}\begin{pmatrix} \frac{\varkappa-\lambda B}{2}, & -\lambda C \\[7pt] \lambda A, & \frac{\varkappa+\lambda B}{2} \end{pmatrix}=V\cdot\begin{pmatrix} \frac{-\varkappa-\lambda B}{2}, & -\lambda C \\[7pt] \lambda A, & \frac{-\varkappa+\lambda B}{2} \end{pmatrix}\tag{17}\]
The two transformations, viewed as substitutions of \(\omega\), are inverses of one another. The substitution on the left, composed with itself, must thus give the substitution \(V\) after removing the factor \(s\) from all four coefficients. From this we have the congruences
\[\begin{aligned} \varkappa^{2}+D\lambda^{2}\pm 2\varkappa\lambda B&\equiv 0 \pmod{4s},\\ \varkappa\lambda A\equiv 0,\quad \varkappa\lambda C&\equiv 0 \pmod{s}.\end{aligned}\]
Subtracting the first two from one another shows that \(\varkappa\lambda B\) is also divisible by \(s\). Thus since \((A, B, C)\) is primitive, the product \(\varkappa\lambda\) is divisible by \(s\), and using \Go{en-eq-849-13}{(13)} we find
\[\begin{aligned} \varkappa^{2}+D\lambda^{2}\equiv 2\varkappa^{2}&\equiv 0 \pmod{2s}\\ \varkappa^{2}\equiv 0,\quad \varkappa\lambda&\equiv 0 \pmod{s}.\end{aligned}\]
If \(s\) is even, then \(\varkappa\) and \(\lambda\) are coprime, so \(\varkappa\equiv 0 \pmod{s}\) follows. If \(s\) is odd, then since \(\varkappa\) and \(\lambda\) can have greatest common divisor 2, we first get \(2\varkappa\equiv 0 \pmod{s}\), and then \(\varkappa\equiv 0 \pmod{s}\) since \(s\) is odd. Thus \(\varkappa^{2}\) is a multiple \(es^{2}\) of \(s^{2}\), and from \Go{en-eq-849-16}{(16)} we find
\[es^{2}<4s,\quad es<4.\]
Since the case \(\varkappa=0\), in which the two transformations on the right and left of \Go{en-eq-852-17}{(17)} are identical and \(V=1\), does not enter into consideration, we have \(e\geqq 1\) and hence \(s<4\). But the cases \(s=1\), \(2\) and \(3\) are regarded as excluded. Equation \Go{en-eq-852-17}{(17)} is thus impossible when \(\varkappa\neq 0\), \emph{so that for \(\varkappa\neq 0\) the two representations \Go{en-eq-849-14}{(14)} with \(\varkappa\), \(\lambda\) and \(-\varkappa\), \(\lambda\) give a ``double root'' \(j(\omega_0)\) of equation \Go{en-eq-845-7}{(7)}.}

Now suppose there is a third representation of \(4s\) for the same \(D\) in the form \Go{en-eq-849-14}{(14)}, by two numbers \(\varkappa'\), \(\lambda'\) with \(\varkappa'\neq 0\), hence a fourth with \(-\varkappa'\), \(\lambda'\) as well. For the two corresponding inverse transformations of degree \(s\) we have the following. Either one of the two new transformations is equivalent to one of those occurring in \Go{en-eq-852-17}{(17)}, and the other is then equivalent to the second transformation in \Go{en-eq-852-17}{(17)}, or these equivalences do not hold. In the first case we get no further root \(j(\omega_0)\) for \Go{en-eq-845-7}{(7)}; in the second \(j(\omega_0)\) is a root of multiplicity at least four. \emph{Our procedure thus gives,} \NFolio{FR3}{329}\emph{from all representations \Go{en-eq-849-14}{(14)} of \(4s\) with \(\varkappa\neq 0\), roots of equation \Go{en-eq-845-7}{(7)} of ``even'' multiplicity.}

For \(\varkappa=0\) we have, for every \(s\), the representation \Go{en-eq-849-14}{(14)} of \(4s\) by \(\lambda=1\), \(D=-4s\). Here, precisely because \(\varkappa=0\), each reduced form \((A, B, C)\), and thus each class of primitive forms with \(D=-4s\), gives a simple solution \(j(\omega_0)\) of \Go{en-eq-845-7}{(7)}. But for \(\varkappa=0\) we may also admit \(\lambda=2\) for odd \(s\). Here, however, since \(D=-s\equiv 1 \pmod{4}\), only degrees \(s\) satisfying the congruence \(s\equiv 3 \pmod{4}\) enter into consideration. Once again each class of primitive forms with \(D=-s\) gives, since \(\varkappa=0\), a simple root for equation \Go{en-eq-845-7}{(7)} to begin with. The extreme value \(D=-4s\) occurs only for \(\varkappa=0\). The value \(D=-s\), however, occurs twice more if and only if \(s\) is three times a square. We then have the representation \Go{en-eq-849-14}{(14)} of \(4s\) by
\[\varkappa=\pm\sqrt{3s},\quad \lambda=1,\quad D=-s.\]
In this case (for odd \(s\), of course) every primitive class of forms gives a triple root. To sum up, we have the result: \emph{If \(s\not\equiv 3 \pmod{4}\), then the simple roots of equation \Go{en-eq-845-7}{(7)} are precisely all \(h(-4s)\) class invariants of discriminant \(D=-4s\), and all the remaining roots occur with even multiplicity. If \(s\equiv 3 \pmod{4}\) but the degree is not three times a square, then the simple roots of \Go{en-eq-845-7}{(7)} are precisely all \(h(-4s)+h(-s)\) class invariants for the discriminants \(D=-4s\) and \(D=-s\), and all the remaining roots occur with even multiplicity. Finally, if \(s\) is three times an odd square, then equation \Go{en-eq-845-7}{(7)} has as simple roots precisely all \(h(-4s)\) class invariants with \(D=-4s\) and as triple roots precisely all \(h(-s)\) class invariants for \(D=-s\), while all the remaining roots occur with even multiplicity.} Here we have always left aside the possible solutions \(0\) and \(12^{3}\).

From equation \Go{en-eq-845-7}{(7)} we can now form, by purely \emph{rational} calculations, an equation for the set of solutions of that equation of a prescribed multiplicity. Thus if \(s\not\equiv 3 \pmod{4}\), we can in particular derive from \Go{en-eq-845-7}{(7)} by rational calculations an equation of degree \(h(-4s)\) for the class invariants of discriminant \(D=-4s\). Similarly for \(s\equiv 3 \pmod{4}\), if \(s\) is three times a square, we can obtain from \Go{en-eq-845-7}{(7)} by rational means two equations of degrees \(h(-4s)\) and \(h(-s)\) for the class invariants of \(D=-4s\) and \(D=-s\). If \(s\equiv 3 \pmod{4}\) but \(s\) is not three times a square, this procedure first gives only an equation of degree \(\left(h(-4s)+h(-s)\right)\) satisfied jointly by the class invariants of the two discriminants \(D=-4s\) and \(D=-s\). But the further rational decomposition of this equation into two equations of degrees \(h(-4s)\) and \(h(-s)\) is also possible. Put \(s'=\frac{1}{4}(s+1)\), and it is easy to show that equation \(G_{s'}(j)=0\) has the class invariants with \(D=-s\) as \NFolio{FR3}{330}double roots, but that the class invariants with \(D=-4s\) do not satisfy it. The equation for the common solutions of \(G_{s'}(j)=0\) and the equation of degree \(h(-4s)+h(-s)\) just mentioned, which can be calculated rationally, is therefore of degree \(h(-s)\) and gives the class invariants for \(D=-s\).

Finally, note that the foregoing considerations cover all negative discriminants \(D\) apart from the cases \(D=-3\) and \(D=-4\) already settled, and that all class invariants are algebraic integers. We have thus arrived at the fundamental result, which also holds for \(D=-3\) and \(D=-4\): \emph{The \(h(D)\) class invariants of the primitive positive definite forms of any negative discriminant \(D\) are the solutions of an equation of degree \(h(D)\) with rational integer coefficients and leading coefficient \(1\), which we will henceforth denote by}
\[H_D(j)=0\tag{18}\]
\emph{and call the ``class equation of discriminant \(D\).''}

\Head{\SecKey{2.4-s6}\HeadMark{2.4-h857}{§ 6. Selection of Special Representatives of the Classes of Forms}§ 6. Selection of Special Representatives of the Classes of Forms.}
In connection with the ``complex multiplication'' of elliptic functions he discovered (cf. \Go{en-f-FR3-292}{p. 292}), \Sp{Abel} already asserted that the equations called ``class equations'' here were always ``algebraically solvable''\Fn{In the course of his 1828 paper ``Solution d'un problème général concernant la transformation des fonctions elliptiques''\Qm{40}. New edition of \Sp{Abel}'s collected works, vol. I, p. 425.}\Qt{40}{``Solution to a General Problem Concerning the Transformation of Elliptic Functions''}. This theorem was long not understood. It was not until the end of the fifties of the last century that \Sp{Kronecker} took it up and enriched it in many ways. \Sp{Kronecker}, however, never published the proofs of his statements in full\Fn{``Über elliptische Funktionen, für welche komplexe Multiplikation stattfindet''\Qm{41} and ``Über die komplexe Multiplikation der elliptischen Funktionen,''\Qm{42} Berl. Berichte of 1857 and 1862.}\Qt{41}{``On elliptic functions for which complex multiplication takes place''}\Qt{42}{``On the complex multiplication of elliptic functions''}. Then, around the middle of the eighties, G. \Sp{Pick}\Fn{``Über die komplexe Multiplikation der elliptischen Funktionen'' I and II. Math. Annalen, vols. 25 and 26.} and H. \Sp{Weber}\Fn{Later presented in detail in his textbooks of algebra and elliptic functions. Cf. also the paper ``Zur Theorie der elliptischen Funktionen,''\Qm{43} Acta mathem., vol. 6, p. 329.}\Qt{43}{``On the theory of elliptic functions''} took up the algebraic theory of the class equation at about the same time and proved the assertions of \Sp{Abel} and \Sp{Kronecker}. In this way the class equations became one of the most interesting subjects of algebraic research in the last century. To determine the \Sp{Galois} group of a given class equation, we return to the composition group \(\mathfrak{G}_{h(D)}\) of the negative discriminant \(D\), about which we will first give some further facts.

\NFolio{FR3}{331}Let \((a, b, c)\) be any primitive positive definite form of negative discriminant \(D\) in which the first coefficient \(a>1\) is coprime to \(D\). Let \(p\) be any prime divisor of \(a\). We put
\[\EqKey{en-eq-859-1}a=pa_0,\quad b^{2}-4pa_0c=D\tag{1}\]
and form the two forms of discriminant \(D\)
\[\EqKey{en-eq-859-2}(p, b, a_0c),\quad (a_0, b, pc)\tag{2}\]
which are likewise positive definite and primitive. For by the second equation of \Go{en-eq-859-1}{(1)}, no prime divisor of \(a\) can divide \(b\), since \(a\) was assumed coprime to \(D\). To forms \Go{en-eq-859-2}{(2)} belong the ring ideals \(\mathfrak{a}_n\) and \(\mathfrak{a}_n'\) given by the linear forms
\[px+\frac{b-i\sqrt{|D|}}{2}y,\quad a_0x'+\frac{b-i\sqrt{|D|}}{2}y'\tag{3}\]
with rational integers \(x\), \(y\), \(x'\), \(y'\), and their product \(\mathfrak{a}_n\cdot\mathfrak{a}_n'\) consists of all the numbers
\[\EqKey{en-eq-859-4}(xx'-cyy')a+(pxy'+a_0x'y+byy')\frac{b-i\sqrt{|D|}}{2}\tag{4}\]
In particular, the product \(\mathfrak{a}_n\cdot\mathfrak{a}_n'\) contains the numbers
\[a,\quad -cy'a+(a_0x'+by')\frac{b-i\sqrt{|D|}}{2}\]
and hence also
\[(a_0x'+by')\frac{b-i\sqrt{|D|}}{2}\]
Since \(a_0\) and \(b\) are coprime, we can choose \(x'\), \(y'\) so that \(a_0x'+by'=1\). Thus all the numbers of the ideal \(\left[a, \frac{b-i\sqrt{|D|}}{2}\right]\) are contained in \(\mathfrak{a}_n\cdot\mathfrak{a}_n'\). Since conversely all the numbers \Go{en-eq-859-4}{(4)} of \(\mathfrak{a}_n\cdot\mathfrak{a}_n'\) clearly occur in that ideal, it follows that
\[\mathfrak{a}_n\cdot\mathfrak{a}_n'=\left[a, \frac{b-i\sqrt{|D|}}{2}\right].\]
But the form that belongs to this basis of the ideal on the right is again the one we chose initially. Thus we have the theorem: \emph{If \(a\) is coprime to \(D\) and \(p\) is a prime divisor of \(a\), then the form \((a, b, c)\) can be obtained by composing the two forms \((p, b, a_0c)\) and \((a_0, b, pc)\), where \(a=pa_0\).} We express this by the equation
\[\EqKey{en-eq-859-5}(a, b, c)=(p, b, a_0c)\cdot(a_0, b, pc)\tag{5}\]
where one should note that in equations of this kind each form may be replaced by any equivalent form\Fn{A basis of an ideal can be transformed by any substitution of the homogeneous modular group and still serve as a basis.}.

If \(p'\) is a prime divisor of \(a_0\), then unless \(a_0=p'\), we can again produce the second factor on the right in \Go{en-eq-859-5}{(5)} in the same way by composing \NFolio{FR3}{332}two forms, the first of which has first coefficient \(p'\). Continuing in the same way gives the theorem: \emph{If the decomposition of the first coefficient \(a\), coprime to \(D\), of the form \((a, b, c)\) into equal or unequal prime factors is given by \(a=p_1\cdot p_2\cdot p_3\cdots\), then in accordance with the equation}
\[\EqKey{en-eq-860-6}(a, b, c)=\left(p_1, b, \frac{ac}{p_1}\right)\cdot\left(p_2, b, \frac{ac}{p_2}\right)\cdot\left(p_3, b, \frac{ac}{p_3}\right)\cdots\tag{6}\]
\emph{we can produce the form \((a, b, c)\) by composition of forms with first coefficients \(p_1\), \(p_2\), \(p_3\), \(\cdots\) and the same middle coefficient \(b\), the number of components being equal to the number of prime factors of \(a\).}

As already noted, a given form in formulas for composition may be replaced by any equivalent form. We will show in particular \emph{that each component in \Go{en-eq-860-6}{(6)} can be replaced by an equivalent form with the same first coefficient \(p\), a middle coefficient likewise not divisible by \(p\), and a third coefficient divisible by an ``arbitrarily high'' power of \(p\).} For the form \((p, b, c_0p^{\nu-1})\) with \(\nu\geqq 1\) goes over under the substitution \(\begin{pmatrix} 1, & \beta p^{\nu-1} \\ 0, & 1 \end{pmatrix}\) into the equivalent form
\[\left(p, b+2\beta p^{\nu},\quad p^{\nu-1}(c_0+\beta b+\beta^{2}p^{\nu})\right)\]
Since \(b\) is not divisible by \(p\), we can choose \(\beta\) according to the condition \(c_0+\beta b\equiv 0 \pmod{p}\), after which the equivalent form takes the shape \((p, b', c_0'p^{\nu})\) with \(b'\) likewise not divisible by \(p\). The assertion follows by repeated application of this procedure. Since for every form we can give an equivalent form \((a, b, c)\) with \(a\) coprime to \(D\), we record the theorem: \emph{Every class of forms \(\mathfrak{F}\) can be represented by a form \((a, b, c)\) that can be composed of a number of forms \((p, b, c_0p^{\nu})\) with primes \(p\) not dividing \(D\) and arbitrarily high exponents \(\nu\)}\Fn{Of course we by no means intend that the middle coefficients \(b\) of the components, which are not divisible by \(p\), should always be equal to the middle coefficient of \((a, b, c)\).}.

The forms of the shape of the components just considered are very easy to compose with themselves. Let us write one such form in the shape \((p, b, c_0p^{\varkappa-1})\) with arbitrarily high exponent \((\varkappa-1)\). From \Go{en-eq-860-6}{(6)} it then follows for every number \(\nu\leqq\varkappa\) that
\[\EqKey{en-eq-862-7}(p^{\nu}, b, c_0p^{\varkappa-\nu})=(p, b, c_0p^{\varkappa-1})^{\nu}\tag{7}\]
if we write the result of \(\nu\)-fold composition of the form \((p, b, c_0p^{\varkappa-1})\) with itself symbolically as the \(\nu\)th power of \((p, b, c_0p^{\varkappa-1})\). Let the class of forms belonging to \((p, b, c_0p^{\varkappa-1})\) have period \(\nu\) as an element of the composition group \(\mathfrak{G}_{h(D)}\). Then \(\nu\) is the least exponent for which the form \Go{en-eq-862-7}{(7)} belongs to the principal class, that is, is equivalent to one of the forms \((1, 0, -\frac{1}{4}D)\) or \(\left(1, 1, \frac{1}{4}(1-D)\right)\) according as \NFolio{FR3}{333}\(D\equiv 0\) or \(\equiv 1 \pmod{4}\). If this equivalence is effected by the substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\), then by \Go{en-eq-694-4}{(4)} on \Go{en-f-FR3-264}{p. 264} we have the equation
\[\EqKey{en-eq-862-8}p^{\nu}=\alpha^{2}-\frac{1}{4}D\gamma^{2}\quad\text{ or }\quad p^{\nu}=\alpha^{2}+\alpha\gamma+\frac{1}{4}(1-D)\gamma^{2}\tag{8}\]
where \(\alpha\) and \(\gamma\) are coprime.

We now consider equations \Go{en-eq-862-8}{(8)} to begin with independently of the foregoing discussion and combine them into one expression. To do so we rewrite the equations as
\[4p^{\nu}=(2\alpha)^{2}-D\gamma^{2}\quad\text{ or }\quad 4p^{\nu}=(2\alpha+\gamma)^{2}-D\gamma^{2}\]
and introduce two integers \(x\) and \(y\) by setting
\[\EqKey{en-eq-863-9}x=2\alpha,\quad y=\gamma\quad\text{ or }\quad x=2\alpha+\gamma,\quad y=\gamma\tag{9}\]
Then we are left with the single equation
\[\EqKey{en-eq-863-10}4p^{\nu}=x^{2}-Dy^{2}\tag{10}\]
\emph{where the integers \(x\), \(y\) are either coprime or have greatest common divisor \(2\), the latter only if \(\gamma\) is even, and hence \(\alpha\) and thus \(p\) are odd.} If \(\nu\) is the least positive exponent for which \(4p^{\nu}\) admits a representation \Go{en-eq-863-10}{(10)} in such numbers \(x\), \(y\), we say that the prime \(p\) ``belongs to the exponent \(\nu\).'' Conversely, from \Go{en-eq-863-9}{(9)} we can then always calculate two corresponding integers \(\alpha\), \(\gamma\) that are coprime. For if \(D\equiv 0 \pmod{4}\), then \(x\) is necessarily even, and the first two equations \Go{en-eq-863-9}{(9)} give \emph{integer} values of \(\alpha\), \(\gamma\). But if both were even, then \(x\) and \(y\) would be even too and hence \(p\) would be odd, contradicting the first equation \Go{en-eq-862-8}{(8)} holding for \(\alpha\), \(\gamma\). If secondly \(D\equiv 1 \pmod{4}\), then by \Go{en-eq-863-10}{(10)} \(x\equiv y \pmod{2}\), and \(\alpha\), \(\gamma\) given by the last equations \Go{en-eq-863-9}{(9)} are integers. If both were even (and hence also \(x\) and \(y\)), then \(p\) would be odd. But then from \Go{en-eq-863-10}{(10)} we would find
\[1\equiv p^{\nu}=\left(\frac{x}{2}\right)^{2}-D\left(\frac{y}{2}\right)^{2}\equiv\frac{x-y}{2}=\alpha \pmod{2}\]
which contradicts the assumption that \(\alpha\) is even.

Now let \(p\) be any prime that can occur as first coefficient of a form of our discriminant \(D\). It then belongs to an exponent \(\nu\) dividing \(h(D)\). We choose the numbers \(x\), \(y\) in \Go{en-eq-863-10}{(10)}, say, positive, calculate \(\alpha\), \(\gamma\) and determine some corresponding substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) of the group \(\mathfrak{G}\). This substitution transforms the principal form into an equivalent form \((p^{\nu}, b', c_0')\) whose middle coefficient, which is not divisible by \(p\), satisfies the congruence
\[b'^{2}\equiv D \pmod{4p^{\nu}}\tag{11}\]
If we now also apply any substitution \(\begin{pmatrix} 1, & \beta \\ 0, & 1 \end{pmatrix}\), we get an equivalent form with the same first coefficient \(p^{\nu}\), a middle coefficient changed at will subject to congruence \(\mkern-8mu\mon{2p^{\nu}}\), and a third coefficient changed \NFolio{FR3}{334}accordingly. \emph{Every form \((p^{\nu}, b, c_0)\) that can be obtained this way can then be produced as the result of \(\nu\)-fold composition of the form \((p, b, c_0p^{\nu-1})\) with itself, and the class \(\mathfrak{F}\) represented by the latter form has period \(\nu\) as an element of the composition group \(\mathfrak{G}_{h(D)}\).}

If, as just now, \(\mathfrak{F}\) is the class of \((p, b', c_0'p^{\nu-1})\) and \(\mathfrak{F}'\) is any class, we represent the latter by a form \((a, b'', c'')\) with \(a\) not divisible by \(p\). Above we were still free to change \(b'\) subject to congruence \(\mkern-8mu\mon{2p^{\nu}}\). Similarly, without leaving \(\mathfrak{F}'\) and with \(a\) unchanged, we can change \(b''\) at will subject to congruence \(\mkern-8mu\mon{2a}\) (changing \(c''\) accordingly). We use this freedom to determine a number \(b\) from
\[b\equiv b' \pmod{2p^{\nu}},\quad b\equiv b'' \pmod{2a}\]
Such a number can be found, although the moduli have greatest common divisor 2. For if \(a\) is odd, first replace the second modulus \(2a\) by \(a\), which is then coprime to the first modulus. Determine a number \(b\) for which the first of the preceding congruences and \(b\equiv b'' \pmod{a}\) hold. Since \(b\equiv b'' \pmod{2}\) always holds, the congruence \(b\equiv b'' \pmod{2a}\) also holds. If \(a\) is even, then \(p\) is odd, and we proceed in the same way with the first congruence. We can thus represent the two classes \(\mathfrak{F}\) and \(\mathfrak{F}'\) by two forms
\[(p, b, c_0p^{\nu-1}),\quad (a, b, c)=(a, b, c_1p^{\nu})\tag{12}\]
with a common middle coefficient \(b\) and with \(a\) not divisible by \(p\). Here \(c\) is divisible by \(p^{\nu}\) and could therefore be set equal to \(c_1p^{\nu}\).

The element \(\mathfrak{F}\) of the group \(\mathfrak{G}_{h(D)}\) generates a \emph{cyclic divisor \(\mathfrak{G}_{\nu}\) of order \(\nu\)} of this group, consisting of the classes \(\mathfrak{F}\), \(\mathfrak{F}^{2}\), \(\cdots\), \(\mathfrak{F}^{\nu}=\mathfrak{F}_0\) represented by the forms
\[(p, b, c_0p^{\nu-1}),\quad (p^{2}, b, c_0p^{\nu-2}), \cdots, (p^{\nu}, b, c_0)\tag{13}\]
The principal class \(\mathfrak{F}^{\nu}=\mathfrak{F}_0\) can also be denoted by \(\mathfrak{F}^{0}\) and can be represented by \((1, b, c_0p^{\nu})\) if one does not prefer to use the principal form. From the arguments on composition at the beginning of the section we then have the theorem: \emph{The coset \(\mathfrak{G}_{\nu}\cdot\mathfrak{F}'\) belonging to an arbitrary class \(\mathfrak{F}'\) consists of the \(\nu\) classes \(\mathfrak{F}'\), \(\mathfrak{F}\cdot\mathfrak{F}'\), \(\mathfrak{F}^{2}\cdot\mathfrak{F}'\), \(\cdots\), \(\mathfrak{F}^{\nu-1}\cdot\mathfrak{F}'\) represented by the forms}
\[(a, b, c_1p^{\nu}),\quad (pa, b, c_1p^{\nu-1}), \cdots, (p^{\nu-1}a, b, c_1p).\tag{14}\]
The class invariants belonging to the elements of the coset are
\[j(\omega),\quad j\left(\frac{\omega}{p}\right),\quad j\left(\frac{\omega}{p^{2}}\right),\quad \cdots,\quad j\left(\frac{\omega}{p^{\nu-1}}\right),\quad \omega=\frac{-b+i\sqrt{|D|}}{2a}\tag{15}\]
where \(\omega\) has the meaning given last.

\NFolio{FR3}{335}\Head{\SecKey{2.4-s7}\HeadMark{2.4-h867}{§ 7. Discriminant of the Transformation Equation for Prime Degree}§ 7. Discriminant of the Transformation Equation for Prime Degree.}
To establish relations between class invariants of the same discriminant, we use information on the discriminant of the irreducible transformation equation
\[\EqKey{en-eq-868-1}F_p(j', j)=0\tag{1}\]
for prime degree of transformation \(p\). This equation of degree \((p+1)\) in \(j'\) has the roots
\[\EqKey{en-eq-868-2}j'=j(p\omega),\quad j\left(\frac{\omega}{p}\right),\quad j\left(\frac{\omega+1}{p}\right),\quad \cdots,\quad j\left(\frac{\omega+p-1}{p}\right).\tag{2}\]
The discriminant of equation \Go{en-eq-868-1}{(1)} is a polynomial \(\Delta_p(j)\) in \(j\) with rational integer coefficients and thus a modular form of level one. In the ``DB'' of \(\mathfrak{G}\) it has a pole only at the cusp \(\omega=i\infty\) and has in the interior of the ``DB'' a number of zeros corresponding to its degree in \(j\). Since at each zero \(\omega\) two of the roots \Go{en-eq-868-2}{(2)} turn out to be equal, and hence their arguments equivalent with respect to \(\mathfrak{G}\), we are dealing with particular values \(\omega\) satisfying quadratic equations with integer coefficients and negative discriminants. For such an \(\omega\), then, the second argument \(j(\omega)\) in \Go{en-eq-868-1}{(1)} is a class invariant. We will determine which class invariants are given in this way by the roots of equation \(\Delta_p(j)=0\).

First note \emph{that the class invariants \(j=0\) and \(12^{3}\), corresponding to discriminants \(D=-3\) and \(-4\), always belong among the roots of \(\Delta_p(j)=0\).} For if we use the values \(\varrho\) and \(i\) as the corresponding \(\omega\), then the first three roots \Go{en-eq-868-2}{(2)} and the first two, respectively, are equal to one another. For example, using the substitution \(\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix}\) we have
\[j\left(\frac{\varrho+1}{p}\right)=j\left(\frac{-1}{p\varrho}\right)=j(p\varrho).\]
We therefore ask which class invariants with \(D<-4\) are given by the remaining roots of equation \(\Delta_p(j)=0\).

The \((p+1)\) solutions \Go{en-eq-868-2}{(2)} of equation \Go{en-eq-868-1}{(1)} are ``conjugate'' modular functions of level \(p\). For by \Go{en-eq-782-10}{(10)} on \Go{en-f-FR3-298}{p. 298} we can write them all in the form
\[\EqKey{en-eq-870-3}j(p\omega),\quad j\left(pU_1(\omega)\right),\quad j\left(pU_2(\omega)\right),\quad \cdots,\quad j\left(pU_p(\omega)\right)\tag{3}\]
where \(U_1\), \(U_2\), \(\cdots\), \(U_p\) denote suitably chosen substitutions of \(\mathfrak{G}\). Now suppose that for the particular value \(\omega\) some two of our \((p+1)\) functions, say \(j\left(pU_i(\omega)\right)\) and \(j\left(pU_k(\omega)\right)\), are equal\Fn{Here the identity substitution is to be denoted by \(U_0\).}. Then for the value \(\omega'=U_i(\omega)\) equivalent to \(\omega\), which we can use just as well in place of \(\omega\), the function \(j(p\omega')\) and one of the last \NFolio{FR3}{336}\(p\) functions \Go{en-eq-870-3}{(3)} or \Go{en-eq-868-2}{(2)}, say \(j\left(\frac{\omega'+l}{p}\right)\), are equal. But in place of \(\omega'\) we can also use the equivalent value \(\omega''=\omega'+l\), for which the first two functions \Go{en-eq-868-2}{(2)} are then equal to one another. In view of the nature of our question we thus lose no generality by considering only equality of the first two roots \Go{en-eq-868-2}{(2)} from now on. That case alone leads to all roots of equation \(\Delta_p(j)=0\) different from \(0\) and \(12^{3}\).

The first two roots \Go{en-eq-868-2}{(2)} for \(\omega\) are equal if and only if a substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) can be determined in \(\mathfrak{G}\) such that
\[\EqKey{en-eq-871-4}\frac{\omega}{p}=\frac{\alpha p\omega+\beta}{\gamma p\omega+\delta},\quad \gamma p\omega^{2}+(\delta-\alpha p^{2})\omega-\beta p=0\tag{4}\]
holds for this \(\omega\). Since \(\gamma\) must clearly differ from 0, we may also assume \(\gamma>0\). Thus if \(\omega\) satisfying equation \Go{en-eq-871-4}{(4)} is the zero of the primitive positive definite form \((a, b, c)\) of discriminant \(D\), we set
\[\EqKey{en-eq-871-5}\gamma p=\tau a,\quad \delta-\alpha p^{2}=\tau b,\quad -\beta p=\tau c,\quad D=b^{2}-4ac.\tag{5}\]
where \(\tau\) denotes a positive integer. Substituting the resulting expressions for \(\beta\), \(\gamma\), \(\delta\) into \(\alpha\delta-\beta\gamma=1\) gives the quadratic equation for \(\alpha\)
\[\alpha^{2}p^{2}+\alpha\tau b+\frac{ac\tau^{2}-p^{2}}{p^{2}}=0.\tag{6}\]
The discriminant of this equation in \(\alpha\) is an integer. It must, however, be a perfect \emph{square} \(\sigma^{2}\), since \(\alpha\) is to be a \emph{rational} integer. We arrive at the equation
\[\EqKey{en-eq-871-7}4p^{2}=\sigma^{2}-D\tau^{2}.\tag{7}\]

Now if \(\tau\) were divisible by \(p\), we would also have \(\sigma\equiv 0 \pmod{p}\) and would return to the cases \(D=-3\) and \(D=-4\) already settled. Hence \(\tau\) is not divisible by \(p\). But then by \Go{en-eq-871-5}{(5)} the coefficients \(a\) and \(c\) must be divisible by \(p\), and therefore, since \((a, b, c)\) is primitive, it follows further that
\[b\not\equiv 0,\quad D\not\equiv 0,\quad \sigma\not\equiv 0 \pmod{p}\tag{8}\]
Accordingly we now write the quadratic form more precisely as \((pa_0, b, pc_0)\). Equations \Go{en-eq-871-5}{(5)} take the form
\[\EqKey{en-eq-872-9}\beta=-\tau c_0,\quad \gamma=\tau a_0,\quad \delta=\alpha p^{2}+\tau b,\quad D=b^{2}-4p^{2}a_0c_0\tag{9}\]
and for \(\alpha\) we get the quadratic equation
\[\EqKey{en-eq-872-10}\alpha^{2}p^{2}+\alpha\tau b+(a_0c_0\tau^{2}-1)=0\tag{10}\]
whose two solutions are
\[\alpha=\frac{-\tau b\pm\sigma}{2p^{2}}.\tag{11}\]

\NFolio{FR3}{337}We can now answer the question posed. \emph{For the class invariants sought, the only negative discriminants \(D\) that enter into consideration are those that lie in the interval}
\[\EqKey{en-eq-873-12}-4>D>-4p^{2}\tag{12}\]
\emph{are not divisible by \(p\) and admit at least one solution of equation \Go{en-eq-871-7}{(7)} in integers \(\sigma\), \(\tau\) not divisible by \(p\), with \(\tau>0\).} Thus if \(p\) is odd, \(D\) must in any case be a quadratic residue of \(p\), and if \(p=2\), then \(D\equiv 1 \pmod{8}\) must hold. By \Go{en-eq-871-7}{(7)} the two numbers \(\sigma\) and \(\tau\) are either coprime or have greatest common divisor 2, the latter only if \(p\) is odd, since \(\sigma\) and \(\tau\) are not divisible by \(p\).

Now let an admissible \(D\) and a pair of numbers \(\sigma\), \(\tau\) be given. Then to begin with it is easy to show \emph{that each of the \(h(D)\) corresponding classes \(\mathfrak{F}\) can be represented by a form \((pa_0, b, pc_0)\).} This is clear if \(p=2\). For then \(D\equiv 1 \pmod{8}\), so for every form \(4ac\) is divisible by 8 and hence \(ac\) by 2. Since \(a\) and \(c\) are interchanged by the substitution \(T\) of \(\mathfrak{G}\), we may assume that \(a\) is even. If \(c\) should be odd, then the equivalent form \((a, 2a+b, a+b+c)\) has even third coefficient. If \(p\) is odd, we choose from \(\mathfrak{F}\) a form \((a', b', c')\) with \(a'\) not divisible by \(p\) and determine a substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) whose coefficients \(\alpha\), \(\gamma\) satisfy the congruences
\[2\alpha a'+\gamma b'\equiv\tau,\quad \gamma\equiv\sigma \pmod{p}\FnM{en24}.\]\FnT{en24}{Since \(2a'\) is not divisible by \(p\), we can first find a solution \(\alpha\), \(\gamma\) of these congruences that is a ``residue pair coprime to \(p\)'' (cf. \Go{en-f-FR3-294}{p. 294}; \(\sigma\) by itself is already not divisible by \(p\)), and then, if necessary, change \(\alpha\), \(\gamma\) subject to congruence \(\mkern-8mu\mon{p}\) to obtain two coprime numbers \(\alpha\), \(\gamma\) (cf. \Go{en-f-FR3-295}{p. 295}).}For the first coefficient of the transformed form, to be calculated from the first equation \Go{en-eq-694-4}{(4)} on \Go{en-f-FR3-264}{p. 264}, we get
\[4a'a=(2\alpha a'+\gamma b')^{2}-D\gamma^{2}\equiv\tau^{2}-D\sigma^{2}\equiv 0 \pmod{p}\]
and hence \(a\equiv 0 \pmod{p}\). If now \(c\not\equiv 0 \pmod{p}\), then by \Go{en-f-FR3-331}{pp. 331} ff. we can pass to an equivalent form with the same \(a\) and with \(c\) divisible by \(p\).

Since \(a\) and \(c\) are divisible by \(p\), we have \(D\equiv b^{2} \pmod{4p^{2}}\), and thus by \Go{en-eq-871-7}{(7)}
\[(\sigma+b\tau)(\sigma-b\tau)\equiv 0 \pmod{4p^{2}}.\tag{13}\]
If first \(p\) is odd, not both factors on the left can be divisible by \(p\), since their sum is \(2\sigma\not\equiv 0 \pmod{p}\). Thus one factor is not divisible by \(p\), but then the other is divisible by \(p^{2}\). We choose the sign of \(\sigma\) so that \(\sigma+b\tau\equiv 0 \pmod{p^{2}}\) holds. But \(\sigma+b\tau\equiv 0 \pmod{2}\) holds too, for if \(D\) and \(b\) are odd, \Go{en-eq-871-7}{(7)} \NFolio{FR3}{338}gives \(\sigma\equiv\tau \pmod{2}\), and if \(D\) and \(b\) are even, we get \(\sigma\equiv 0 \pmod{2}\). Thus we must put
\[\EqKey{en-eq-875-14}\alpha=-\frac{\sigma+b\tau}{2p^{2}}\tag{14}\]
to get an integer \(\alpha\). But if \(p=2\) and hence
\[D\equiv 1 \pmod{8},\quad b\equiv\sigma\equiv 1 \pmod{2},\quad D\equiv b^{2} \pmod{16}\]
then from \Go{en-eq-871-7}{(7)} it follows that
\[(\sigma+b\tau)(\sigma-b\tau)\equiv 0 \pmod{16}.\]
The two factors on the left cannot both be divisible by 4, since their sum is twice an odd number \(\sigma\). Thus one factor is divisible by 2, and the other is then necessarily divisible by 8. We choose the sign of \(\sigma\) so that \((\sigma+b\tau)\) is divisible by 8, and then find again from \Go{en-eq-875-14}{(14)} a single corresponding \emph{integer \(\alpha\).}

From \Go{en-eq-872-9}{(9)} we further get \(\beta\), \(\gamma\) and \(\delta\) as integers, which by \Go{en-eq-872-10}{(10)} satisfy with \(\alpha\) the equation \(\alpha\delta-\beta\gamma=1\). The invariant of our class \(\mathfrak{F}\) is thus indeed a root of equation \(\Delta_p(j)=0\). This fully settles the question of the occurrence of multiple roots of transformation equation \Go{en-eq-868-1}{(1)}: \emph{Apart from the solutions \(j=0\) and \(j=12^{3}\) that always occur, the equation \(\Delta_p(j)=0\) obtained by setting the discriminant of this equation equal to zero has as a root every class invariant of a discriminant \(D\) in interval \Go{en-eq-873-12}{(12)} not divisible by \(p\) for which there exists a solution of equation \Go{en-eq-871-7}{(7)} in integers \(\sigma\), \(\tau\) not divisible by \(p\). This exhausts all the roots of \(\Delta_p(j)=0\).}

Equation \Go{en-eq-871-7}{(7)} is a special case of equation \Go{en-eq-863-10}{(10)} on \Go{en-f-FR3-333}{p. 333}. If there \(\nu\) is the least positive exponent for which equation \Go{en-eq-863-10}{(10)} on \Go{en-f-FR3-333}{p. 333} has a solution in integers \(x\), \(y\) that are coprime or (only for odd \(p\)) have greatest common divisor 2, then we say that ``\(p\) belongs to the exponent \(\nu\) with respect to \(D\).'' If for \(\nu=1\) there is already a solution \(x\), \(y\), then for \(\nu=2\) we always also have the solution
\[\sigma=x^{2}-2p,\quad \tau=xy.\]
We can therefore also characterize the discriminants whose class invariants are the roots of \(\Delta_p(j)=0\) \emph{as those \(D\) in interval \Go{en-eq-873-12}{(12)} not divisible by \(p\) and with respect to which the prime \(p\) belongs to one of the exponents \(1\) or \(2\).}

We can state the result slightly differently. Along with \((pa_0, b, pc_0)\), the form \((p, b, pa_0c_0)\) has discriminant \(D\). If \(\mathfrak{F}\) is the class of this last form and \((a', b', c')\) is any form of \(\mathfrak{F}\), then by \Go{en-eq-694-4}{(4)} on \Go{en-f-FR3-264}{p. 264} there are two coprime integers \(\alpha\), \(\gamma\) satisfying the equation
\[p=a'\alpha^{2}+b'\alpha\gamma+c'\gamma^{2}\]
\NFolio{FR3}{339}Thus by \Go{en-f-FR3-285}{p. 285} the number \(p\) is ``representable by the class of forms \(\mathfrak{F}\)''\Fn{In fact, it is ``properly representable'' in that \(\alpha\) and \(\gamma\) are coprime. This is self-evident for the representation of a prime.}. Since \(p\) belongs to exponent 1 or 2 with respect to \(D\), \(\mathfrak{F}\) is by \Go{en-f-FR3-332}{pp. 332} ff. either the principal class or gives the principal class when composed with itself, in which case \(\mathfrak{F}\) is \emph{ambiguous} by \Go{en-f-FR3-285}{p. 285}. But if either of these cases holds, then conversely by \Go{en-f-FR3-332}{pp. 332} ff. we also arrive at a usable solution of our present equation \Go{en-eq-871-7}{(7)}. So we can also put the result in the form \emph{that we are dealing with those \(D\) in interval \Go{en-eq-873-12}{(12)} not divisible by \(p\) and such that \(p\) is representable by the principal class or one of the ambiguous classes of discriminant \(D\).}

\Head{\SecKey{2.4-s8}\HeadMark{2.4-h879}{§ 8. Results on Multiplier Equations}§ 8. Results on Multiplier Equations.}
To avoid interrupting the establishment of relations between class invariants of the same discriminant, we give first some facts about multiplier equations of level one. \Sp{Jacobi} found that the ``multiplier'' occurring in the transformation of degree \(s\) of the elliptic integral of the first kind satisfies an equation of degree \(\psi(s)\), which after him is called the ``multiplier equation'' and appears closely related to the transformation equation for the modulus of the integral (\Sp{Jacobi}'s modular equation). In \Sp{Klein}'s theory of modular functions the concept has been suitably generalized, in that every transformation equation for a modular \emph{form} is called a ``multiplier equation.'' In \Go{en-2.4-s9}{§ 9} we will make important use of the multiplier equations for the modular form of level one \(\Delta(\omega_1, \omega_2)\) given in \GoV{II}{en-xq-89-16}{(16)} in \GoV{II}{en-f-FR2-89}{II, 89}\Fn{Upright type is used here to avoid confusion with the discriminant \(\Delta_p(j)\) of the transformation equation for \(j(\omega)\). In the algebraic theory, by \GoV{II}{en-eq-234-12}{(12)} in \GoV{II}{en-f-FR2-88}{II, 88}, \(\Delta\) is the ``discriminant'' of the expression of degree three under the radical in the \Sp{Weierstrass} normal integral of the first kind. Thus \(\Delta\) is always different from 0 when the elliptic structure does not degenerate. The product representation \GoV{II}{en-xq-89-16}{(16)} in \GoV{II}{en-f-FR2-89}{II, 89} also shows that \(\Delta\) never vanishes in the interior of the \(\omega\) half-plane.}.

Let the degree of transformation again be a prime \(p\). To obtain the multiplier equation for this degree we form the function
\[\EqKey{en-eq-881-1}M(\omega)=\frac{\Delta\left(\frac{\omega_1}{p}, \omega_2\right)}{\Delta(\omega_1, \omega_2)}.\tag{1}\]
depending only on the period ratio \(\omega\). It is immediate that this is an invariant of the transformation group \(\mathfrak{T}'\). Function \Go{en-eq-881-1}{(1)} is therefore one of \((p+1)\) functions conjugate with respect to \(\mathfrak{G}\). To distinguish \NFolio{FR3}{340}these functions suitably, in transformation theory one uses subscripts \(\infty\), \(0\), \(1\), \(2\), \(\cdots\), \(p-1\), writing
\[\EqKey{en-eq-881-2}M_{\infty}(\omega)=\frac{\Delta\left(\omega_1, \frac{\omega_2}{p}\right)}{\Delta(\omega_1, \omega_2)},\quad M_l(\omega)=\frac{\Delta\left(\frac{\omega_1+l\omega_2}{p}, \omega_2\right)}{\Delta(\omega_1, \omega_2)},\quad l=0, 1, \cdots, p-1.\tag{2}\]
We transfer the notation to the \((p+1)\) roots of the transformation equation for \(j(\omega)\) given in \Go{en-eq-833-8}{(8)} on \Go{en-f-FR3-319}{p. 319}, which we accordingly call \(j_{\infty}(\omega)\), \(j_1(\omega)\), \(j_2(\omega)\), \(\cdots\), \(j_{p-1}(\omega)\) for short. In particular, \(M_0(\omega)\) is the function \(M(\omega)\) given in \Go{en-eq-881-1}{(1)}.

From \GoV{II}{en-eq-235-17}{(17)} in \GoV{II}{en-f-FR2-89}{II, 89} we calculate for functions \Go{en-eq-881-2}{(2)} the series expansions
\[\EqKey{en-eq-882-3}\left\{\begin{aligned} M_{\infty}&=p^{12}\cdot q^{2(p-1)}(1+24q^{2}+\cdots),\\ M_l&=\varepsilon^{-l(p-1)}q^{-\frac{2}{p}(p-1)}(1-24\varepsilon^{l}q^{\frac{2}{p}}+\cdots),\end{aligned}\right.\tag{3}\]
where \(\varepsilon\) is the primitive \(p\)th root of unity \(e^{\frac{2i\pi}{p}}\) and, apart from roots of unity, the coefficients are rational integers. The elementary symmetric functions of these \((p+1)\) functions \Go{en-eq-882-3}{(3)} are modular functions of level one that become infinite only at the cusp \(\omega=i\infty\) of the ``DB'' of \(\mathfrak{G}\) and hence are polynomials in \(j(\omega)\). The series expansions of these functions in powers of \(q^{2}\) have rational \emph{integer} coefficients throughout, so by the reasoning already used on \Go{en-f-FR3-320}{p. 320} they can be expressed as polynomials with integer coefficients in \(j\). \emph{The \((p+1)\) functions \Go{en-eq-881-2}{(2)} are thus the solutions of an equation}
\[\EqKey{en-eq-882-4}M^{p+1}+G_0(j)M^{p}+G_1(j)M^{p-1}+\cdots+G_p(j)=0\tag{4}\]
\emph{whose coefficients are polynomials in \(j\) with integer coefficients.} Since the modular form \(\Delta(\omega_1, \omega_2)\) does not vanish in the ``interior'' of the \(\omega\) half-plane, the product of functions \Go{en-eq-882-3}{(3)} and hence the polynomial \(G_p(j)\) cannot vanish for finite values \(j\). It is therefore a constant. But for the initial term of the series expansion of the product of the \((p+1)\) functions \Go{en-eq-882-3}{(3)} we find \(p^{12}\). We add the following: \emph{The constant term of equation \Go{en-eq-882-4}{(4)} is identical with the constant \(p^{12}\).}

Equation \Go{en-eq-882-4}{(4)} is the ``multiplier equation'' we will use. We can also call it a transformation equation for the modular form \(\Delta(\omega_1, \omega_2)\), and as is easy to see it is a ``Tschirnhaus resolvent'' (cf. \GoV{I}{en-f-FR1-164}{I, 164}) of the transformation equation \(F_p(j', j)=0\). For we have the \((p+1)\) equations
\[\EqKey{en-eq-883-5}M_{\infty}j_{\infty}^{k}+M_0j_0^{k}+M_1j_1^{k}+\cdots+M_{p-1}j_{p-1}^{k}=f_k(j),\quad k=0, 1, 2, \cdots, p\tag{5}\]
where on the right we again have polynomials in \(j\) with integer coefficients. The symmetric expressions on the left, each in \((p+1)\) conjugate functions of level \(p\), are modular functions of level one that can be shown by the familiar reasoning to be polynomials with integer coefficients in \(j\). The square of the determinant \NFolio{FR3}{341}of these \((p+1)\) linear equations \Go{en-eq-883-5}{(5)} for the \(M\) is (cf. \GoV{I}{en-f-FR1-108}{I, 108}) the discriminant \(\Delta_p(j)\) of the transformation equation for \(j\). By known theorems on symmetric functions, solving equations \Go{en-eq-883-5}{(5)} for \(M_{\infty}\) gives for this function a representation
\[\Delta_p(j)\cdot M_{\infty}=g_0(j)+g_1(j)j_{\infty}+g_2(j)j_{\infty}^{2}+\cdots+g_p(j)j_{\infty}^{p}\tag{6}\]
where the \(g\) are again polynomials in \(j\) with integer coefficients. If we here apply the substitution \(\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix}\) to \(\omega\) and then repeatedly apply the substitution \(\begin{pmatrix} 1, & 1 \\ 0, & 1 \end{pmatrix}\) to the resulting equation, we get for the remaining functions \(M\) the corresponding equations
\[\Delta_p(j)\cdot M_l=g_0(j)+g_1(j)j_l+g_2(j)j_l^{2}+\cdots+g_p(j)j_l^{p},\quad l=0, 1, 2, \cdots, p-1.\tag{7}\]
The multiplier equation \Go{en-eq-882-4}{(4)} thus indeed appears as a resolvent of the transformation equation.

In particular, for function \Go{en-eq-881-1}{(1)} we record the representation
\[\EqKey{en-eq-884-8}M(\omega)=\frac{\Delta\left(\frac{\omega_1}{p}, \omega_2\right)}{\Delta(\omega_1, \omega_2)}=R\left[j(\omega), j\left(\frac{\omega}{p}\right)\right]\tag{8}\]
\emph{as a rational function of \(j(\omega)\) and \(j\left(\frac{\omega}{p}\right)\) with rational coefficients.} If for \(\omega\) we choose a particular value for which \(j(\omega)\) is a class invariant, then, as one should note at once, \(M(\omega)\) is itself an \emph{integral} algebraic number, being a solution of an equation \Go{en-eq-882-4}{(4)} with algebraic integer coefficients. Here, to be sure, representation \Go{en-eq-884-8}{(8)} could fail because \(j(\omega)\) is one of the roots of \(\Delta_p(j)=0\) and thus the right side of \Go{en-eq-884-8}{(8)} takes the form \(\frac{0}{0}\). This possibility always calls for a separate check when using equation \Go{en-eq-884-8}{(8)}.

\Head{\SecKey{2.4-s9}\HeadMark{2.4-h885}{§ 9. Relations among the Class Invariants of Discriminant D}§ 9. Relations among the Class Invariants of Discriminant \(D\).}
We now continue the developments in \Go{en-2.4-s6}{§ 6}. There, \(p\) was any prime that does not divide \(D\) and for which \(D\) is a quadratic residue. The form \((p, b, c_0p^{\nu-1})\) belonged to the class of forms denoted by \(\mathfrak{F}\). We called an arbitrary class of forms among the \(h(D)\) classes of discriminant \(D\) by the name \(\mathfrak{F}'\). Its representative was the form \((a, b, c_1p^{\nu})\). Its second coefficient \(b\) was the same as in the form \((p, b, c_0p^{\nu-1})\) of the class \(\mathfrak{F}\) and was not divisible by \(p\), and its coefficient \(a\) was likewise not divisible by \(p\). For brevity we denote the class invariant by attaching the class symbol \(\mathfrak{F}\) as a subscript to \(j\). Thus for \(\mathfrak{F}'\) we have the class invariant
\[\EqKey{en-eq-886-1}j_{\mathfrak{F}'}=j(\omega),\quad \omega=\frac{-b+i\sqrt{|D|}}{2a},\tag{1}\]
\NFolio{FR3}{342}and by \Go{en-f-FR3-334}{p. 334} the invariant of the class \(\mathfrak{F}\cdot\mathfrak{F}'\) is
\[j_{\mathfrak{F}\cdot\mathfrak{F}'}=j\left(\frac{\omega}{p}\right),\quad \omega=\frac{-b+i\sqrt{|D|}}{2a}.\tag{2}\]

For every \(\omega\), and so for the particular value \(\omega\) before us, the two invariants \(j'=j\left(\frac{\omega}{p}\right)\) and \(j=j(\omega)\) are related by transformation equation \Go{en-eq-868-1}{(1)} on \Go{en-f-FR3-335}{p. 335}. \emph{One root of the equation of degree \((p+1)\)}
\[\EqKey{en-eq-887-3}F_p(j, j_{\mathfrak{F}'})=0\tag{3}\]
\emph{is therefore the class invariant \(j=j_{\mathfrak{F}\cdot\mathfrak{F}'}\). Thus this class invariant is a common root of equation \Go{en-eq-887-3}{(3)} and the class equation of discriminant \(D\),}
\[\EqKey{en-eq-887-4}H_D(j)=0.\tag{4}\]
Do equations \Go{en-eq-887-3}{(3)} and \Go{en-eq-887-4}{(4)} have any other roots in common? The full set of \((p+1)\) roots of \Go{en-eq-887-3}{(3)} is
\[j(p\omega),\quad j\left(\frac{\omega+l}{p}\right),\quad \omega=\frac{-b+i\sqrt{|D|}}{2a},\quad l=0, 1, 2, \cdots, p-1.\tag{5}\]
Does this list contain any class invariants of discriminant \(D\) besides the one for \(l=0\)?

First, \(\omega'=p\omega\) is a root of
\[a\omega'^{2}+bp\omega'+c_1p^{\nu+2}=0.\]
Since \((a, bp, c_1p^{\nu+2})\) is primitive and has discriminant \(p^{2}\cdot D\), \(j(p\omega)\) is not among the roots of \Go{en-eq-887-4}{(4)}. Second, \(\omega'=\frac{\omega+l}{p}\) with \(l>0\) is a root of the quadratic equation
\[ap^{2}\omega'^{2}+p(b-2al)\omega'+l(al-b)+c_1p^{\nu}=0,\]
and thus a zero of the quadratic form \(\left(ap^{2}, p(b-2al), l(al-b)+c_1p^{\nu}\right)\) of discriminant \(p^{2}\cdot D\). This form can have only the divisor \(p\), and it does have this divisor (apart from the case \(l=0\)) when
\[\EqKey{en-eq-888-6}al-b\equiv 0,\quad l\equiv a^{-1}b \pmod{p}.\tag{6}\]
\emph{Thus the only invariants that satisfy both \Go{en-eq-887-3}{(3)} and \Go{en-eq-887-4}{(4)} are the class invariant \(j_{\mathfrak{F}\cdot\mathfrak{F}'}\) and the invariant belonging to the form}
\[\EqKey{en-eq-888-7}(ap, b', c'),\quad b'=b-2al\tag{7}\]
\emph{.} The second coefficient \(b'\) satisfies the congruences
\[\EqKey{en-eq-888-8}b'\equiv b \pmod{2a},\quad b'\equiv -b \pmod{2p}\FnM{en25}.\tag{8}\]\FnT{en25}{It is true that \Go{en-eq-888-6}{(6)} gives the second congruence only for the modulus \(p\). But we also have \(b'\equiv b \pmod{2}\), so for odd \(p\) the congruence \Go{en-eq-888-8}{(8)} holds \(\mkern-8mu\mon{2p}\) as well. If \(p=2\), then \(D\), \(a\), and \(b\) are odd, \(l=1\), and by \Go{en-eq-888-7}{(7)} we have \(b'\not\equiv b \pmod{4}\), hence \(b'\equiv -b \pmod{4}\).}Now by \Go{en-f-FR3-331}{pp. 331} ff., \((ap, b', c')\) arises by composition of \((p, b', ac')\) and \((a, b', c'p)\), and by \Go{en-eq-888-8}{(8)}, \((p, b', ac')\) is equivalent to \((p, -b, c_0p^{\nu-1})\) \NFolio{FR3}{343}and \((a, b', c'p)\) to \((a, b, c_1p^{\nu})\). Thus the class of form \Go{en-eq-888-7}{(7)} arises by composing the class opposite to \(\mathfrak{F}\), namely \(\mathfrak{F}^{-1}\), with \(\mathfrak{F}'\). But \(\mathfrak{F}^{-1}\) equals \(\mathfrak{F}\) if and only if this class is ambiguous. We therefore have the theorem: \emph{If the class \(\mathfrak{F}\) is ambiguous, equations \Go{en-eq-887-3}{(3)} and \Go{en-eq-887-4}{(4)} have as their sole common root the invariant \(j_{\mathfrak{F}\cdot\mathfrak{F}'}\) of the class \(\mathfrak{F}\cdot\mathfrak{F}'\). If \(\mathfrak{F}\) is not ambiguous, equations \Go{en-eq-887-3}{(3)} and \Go{en-eq-887-4}{(4)} have exactly two common roots, namely the invariants \(j_{\mathfrak{F}\cdot\mathfrak{F}'}\) and \(j_{\mathfrak{F}^{-1}\cdot\mathfrak{F}'}\) of the two classes \(\mathfrak{F}\cdot\mathfrak{F}'\) and \(\mathfrak{F}^{-1}\cdot\mathfrak{F}'\).}

We can derive the equation for the common root or for the two common roots from equations \Go{en-eq-887-3}{(3)} and \Go{en-eq-887-4}{(4)} by rational calculations. Note also that the numerical coefficients in \Go{en-eq-887-3}{(3)} are independent of the choice of the class \(\mathfrak{F}'\). This gives a further theorem: \emph{If \(\mathfrak{F}\) is ambiguous, the class invariant \(j_{\mathfrak{F}\cdot\mathfrak{F}'}\) is a rational function}
\[\EqKey{en-eq-889-9}j_{\mathfrak{F}\cdot\mathfrak{F}'}=R_{\mathfrak{F}}(j_{\mathfrak{F}'})\tag{9}\]
\emph{with rational coefficients, whose form is independent of \(\mathfrak{F}'\). If \(\mathfrak{F}\) is not ambiguous, we have a rational expression for the sum of the invariants of \(\mathfrak{F}\cdot\mathfrak{F}'\) and \(\mathfrak{F}^{-1}\cdot\mathfrak{F}'\)}
\[\EqKey{en-eq-889-10}j_{\mathfrak{F}\cdot\mathfrak{F}'}+j_{\mathfrak{F}^{-1}\cdot\mathfrak{F}'}=R_{\mathfrak{F}}(j_{\mathfrak{F}'})\tag{10}\]
\emph{, with rational coefficients, and again the form of \(R_{\mathfrak{F}}\) is independent of the choice of the class \(\mathfrak{F}'\).}

For this last reason, formula \Go{en-eq-889-9}{(9)} or \Go{en-eq-889-10}{(10)}, as applicable, remains valid if we replace \(\mathfrak{F}'\) in it by any other of the \(h(D)\) classes of forms, say the class \(\mathfrak{F}^{\varkappa}\cdot\mathfrak{F}'\). Thus we have
\[\EqKey{en-eq-890-11}j_{\mathfrak{F}^{\varkappa+1}\cdot\mathfrak{F}'}=R_{\mathfrak{F}}(j_{\mathfrak{F}^{\varkappa}\cdot\mathfrak{F}'})\tag{11}\]
if \(\mathfrak{F}\) is ambiguous, and
\[\EqKey{en-eq-890-12}j_{\mathfrak{F}^{\varkappa+1}\cdot\mathfrak{F}'}+j_{\mathfrak{F}^{\varkappa-1}\cdot\mathfrak{F}'}=R_{\mathfrak{F}}(j_{\mathfrak{F}^{\varkappa}\cdot\mathfrak{F}'})\tag{12}\]
if \(\mathfrak{F}\) is not ambiguous. In the first case, \Go{en-eq-889-9}{(9)} and formula \Go{en-eq-890-11}{(11)} taken for \(\varkappa=1\) give
\[\EqKey{en-eq-890-13}j_{\mathfrak{F}\cdot\mathfrak{F}'}=R_{\mathfrak{F}}(j_{\mathfrak{F}'}),\quad j_{\mathfrak{F}'}=R_{\mathfrak{F}}(j_{\mathfrak{F}\cdot\mathfrak{F}'}).\tag{13}\]
\emph{If \(\mathfrak{F}\) is ambiguous, each of the invariants belonging to the two distinct}\Fn{The case in which \(\mathfrak{F}\) is the principal class is excluded, for equations \Go{en-eq-890-13}{(13)} would then be identities.} \emph{classes \(\mathfrak{F}'\) and \(\mathfrak{F}\cdot\mathfrak{F}'\) can be expressed in terms of the other by the same rational function.} If \(\mathfrak{F}\) is not ambiguous, \(p\) belongs to an exponent \(\nu>2\) with respect to \(D\). In the sequence of classes of forms
\[\EqKey{en-eq-890-14}\cdots,\quad \mathfrak{F}^{-2}\cdot\mathfrak{F}',\quad \mathfrak{F}^{-1}\cdot\mathfrak{F}',\quad \mathfrak{F}',\quad \mathfrak{F}\cdot\mathfrak{F}',\quad \mathfrak{F}^{2}\cdot\mathfrak{F}',\quad \cdots\tag{14}\]
any \(\nu\) consecutive classes are distinct, and the sequence repeats periodically. By \Go{en-eq-890-12}{(12)} we have the equations
\[\begin{array}{rcl} j_{\mathfrak{F}^{2}\cdot\mathfrak{F}'}&=&-j_{\mathfrak{F}'}+R_{\mathfrak{F}}(j_{\mathfrak{F}\cdot\mathfrak{F}'}),\\ j_{\mathfrak{F}^{3}\cdot\mathfrak{F}'}&=&-j_{\mathfrak{F}\cdot\mathfrak{F}'}+R_{\mathfrak{F}}(j_{\mathfrak{F}^{2}\cdot\mathfrak{F}'}),\\ \hdotsfor{3} \end{array}\]
\NFolio{FR3}{344}and easily reach the theorem: \emph{If \(\mathfrak{F}\) is not ambiguous, every class invariant belonging to a class of forms in} \Go{en-eq-890-14}{(14)} \emph{can be expressed rationally in terms of two consecutive invariants in that sequence, for example \(j_{\mathfrak{F}'}\) and \(j_{\mathfrak{F}\cdot\mathfrak{F}'}\), as}
\[\EqKey{en-eq-890-15}j_{\mathfrak{F}^{\varkappa}\cdot\mathfrak{F}'}=R_{\mathfrak{F}}^{(\varkappa)}(j_{\mathfrak{F}'},j_{\mathfrak{F}\cdot\mathfrak{F}'})\tag{15}\]
\emph{, where the form of the function on the right depends only on the class of forms \(\mathfrak{F}\) and the exponent \(\varkappa\).}

Continue to assume that \(\mathfrak{F}\) is not ambiguous. Equations \Go{en-eq-887-3}{(3)} and \Go{en-eq-887-4}{(4)} then had the pair of solutions \(j_{\mathfrak{F}\cdot\mathfrak{F}'}\) and \(j_{\mathfrak{F}^{-1}\cdot\mathfrak{F}'}\) in common, so after adjoining \(j_{\mathfrak{F}'}\) to the rational field we can form an ``equation in the field \((\mathfrak{R},j_{\mathfrak{F}'})\)'' for the two roots \(j_{\mathfrak{F}\cdot\mathfrak{F}'}\) and \(j_{\mathfrak{F}^{-1}\cdot\mathfrak{F}'}\). Again, the form of this equation depends only on the class \(\mathfrak{F}\) and is independent of \(\mathfrak{F}'\). The question now is which quadratic irrationality we must adjoin as well to find the two roots of this equation individually.

Let \(\omega\) have the value given in \Go{en-eq-886-1}{(1)}, and substitute \(\omega\), \(\frac{\omega}{p}\), \(\frac{\omega}{p^{2}}\), \(\cdots\), \(\frac{\omega}{p^{\nu-1}}\) in turn into the final equation \Go{en-eq-884-8}{(8)} of \Go{en-2.4-s8}{§ 8}. This gives the \(\nu\) equations
\[\EqKey{en-eq-892-16}\left\{\begin{aligned} M(\omega)&=R(j_{\mathfrak{F}'},j_{\mathfrak{F}\cdot\mathfrak{F}'}), \\ M\left(\frac{\omega}{p}\right)&=R(j_{\mathfrak{F}\cdot\mathfrak{F}'},j_{\mathfrak{F}^{2}\cdot\mathfrak{F}'}), \\ M\left(\frac{\omega}{p^{2}}\right)&=R(j_{\mathfrak{F}^{2}\cdot\mathfrak{F}'},j_{\mathfrak{F}^{3}\cdot\mathfrak{F}'}), \\ \hdotsfor{2} \\ M\left(\frac{\omega}{p^{\nu-1}}\right)&=R(j_{\mathfrak{F}^{\nu-1}\cdot\mathfrak{F}'},j_{\mathfrak{F}^{\nu}\cdot\mathfrak{F}'}), \end{aligned}\right.\tag{16}\]
in which by \Go{en-2.4-s8}{§ 8} (at the end) the left-hand sides are all algebraic integers.\Fn{Here we should note that \(p\) belongs to neither exponent 1 nor exponent 2 with respect to \(D\). By the results on \Go{en-f-FR3-338}{p. 338}, equations \Go{en-eq-892-16}{(16)} therefore do not become illusory through the right-hand sides taking the form \(\frac{0}{0}\).} Now by \Go{en-eq-890-15}{(15)} all the class invariants appearing on the right as arguments of \(R\) are rational in \(j_{\mathfrak{F}'}\) and \(j_{\mathfrak{F}\cdot\mathfrak{F}'}\). The product of equations \Go{en-eq-892-16}{(16)} therefore gives
\[\EqKey{en-eq-892-17}M(\omega)M\left(\frac{\omega}{p}\right)M\left(\frac{\omega}{p^{2}}\right)\cdots M\left(\frac{\omega}{p^{\nu-1}}\right)=\Phi_{\mathfrak{F}}(j_{\mathfrak{F}'},j_{\mathfrak{F}\cdot\mathfrak{F}'}),\tag{17}\]
where the right-hand side is a rational function with rational coefficients, and the form of this function depends on \(\mathfrak{F}\) alone and is independent of \(\mathfrak{F}'\).

\NFolio{FR3}{345}We can now compute the left-hand side of equation \Go{en-eq-892-17}{(17)}. Following \Go{en-eq-881-1}{(1)} on \Go{en-f-FR3-339}{p. 339}, we write out the numerator and denominator of each factor \(M\).
\[\begin{gathered} M(\omega)=\frac{\Delta\left(\frac{\omega_1}{p},\omega_2\right)}{\Delta(\omega_1,\omega_2)},\quad M\left(\frac{\omega}{p}\right)=\frac{\Delta\left(\frac{\omega_1}{p^{2}},\omega_2\right)}{\Delta\left(\frac{\omega_1}{p},\omega_2\right)},\cdots \\ \cdots,M\left(\frac{\omega}{p^{\nu-1}}\right)=\frac{\Delta\left(\frac{\omega_1}{p^{\nu}},\omega_2\right)}{\Delta\left(\frac{\omega_1}{p^{\nu-1}},\omega_2\right)}. \end{gathered}\]
Equation \Go{en-eq-892-17}{(17)} thus simplifies by cancellation to
\[\EqKey{en-eq-893-18}\frac{\Delta\left(\frac{\omega_1}{p^{\nu}},\omega_2\right)}{\Delta(\omega_1,\omega_2)}=\Phi_{\mathfrak{F}}(j_{\mathfrak{F}'},j_{\mathfrak{F}\cdot\mathfrak{F}'}).\tag{18}\]
For the particular value \(\omega\) here, \(\nu\) is the smallest positive exponent for which \(\frac{\omega}{p^{\nu}}\) is equivalent to \(\omega\) under the modular group \(\mathfrak{G}\).
\[\EqKey{en-eq-893-19}\frac{\omega}{p^{\nu}}=\frac{\alpha\omega+\beta}{\gamma\omega+\delta},\quad \alpha\delta-\beta\gamma=1.\tag{19}\]
For \(\omega\) this gives the equation
\[\gamma\omega^{2}+(\delta-\alpha p^{\nu})\omega-\beta p^{\nu}=0,\]
in which we may assume that \(\gamma\) is positive. But since \(\omega\) is the zero of the primitive positive definite form \((a,b,c_1p^{\nu})\), there is a positive integer \(y\) such that the three equations
\[\EqKey{en-eq-893-20}\gamma=ay,\quad \delta-\alpha p^{\nu}=by,\quad \beta=-c_1y\tag{20}\]
hold. If we define another integer \(x\) by
\[x=\delta+\alpha p^{\nu},\tag{21}\]
we find for the coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) of the substitution
\[\EqKey{en-eq-893-22}\alpha=\frac{x-by}{2p^{\nu}},\quad \beta=-c_1y,\quad \gamma=ay,\quad \delta=\frac{x+by}{2},\tag{22}\]
and the second equation in \Go{en-eq-893-19}{(19)} leads us to
\[\EqKey{en-eq-893-23}x^{2}-Dy^{2}=4p^{\nu}\tag{23}\]
and thus back to equation \Go{en-eq-863-10}{(10)} on \Go{en-f-FR3-333}{p. 333}.

We now split equation \Go{en-eq-893-19}{(19)} into two equations by introducing a factor of proportionality \(\sigma\).
\[\EqKey{en-eq-894-24}\sigma\frac{\omega_1}{p^{\nu}}=\alpha\omega_1+\beta\omega_2,\quad \sigma\omega_2=\gamma\omega_1+\delta\omega_2.\tag{24}\]
Since \(\Delta\) is a modular form of dimension \((-12)\) and, moreover, of the \emph{first} level, \Go{en-eq-894-24}{(24)} gives
\[\Delta\left(\frac{\omega_1}{p^{\nu}},\omega_2\right)=\sigma^{12}\Delta(\alpha\omega_1+\beta\omega_2,\gamma\omega_1+\delta\omega_2)=\sigma^{12}\Delta(\omega_1,\omega_2).\]
\NFolio{FR3}{346}The quotient on the left of \Go{en-eq-893-18}{(18)} therefore equals the \(12\)th power of the factor \(\sigma\).
\[\Phi_{\mathfrak{F}}(j_{\mathfrak{F}'},j_{\mathfrak{F}\cdot\mathfrak{F}'})=\sigma^{12}.\tag{25}\]
But now the second equation in \Go{en-eq-894-24}{(24)}, the values \Go{en-eq-893-22}{(22)} of \(\gamma\) and \(\delta\), and the value of \(\omega\) given in \Go{en-eq-886-1}{(1)} yield
\[\sigma=\gamma\omega+\delta=ay\frac{-b+i\sqrt{|D|}}{2a}+\frac{x+by}{2}=\frac{x+y\sqrt{D}}{2}.\]
Equation \Go{en-eq-893-18}{(18)} thus takes the form
\[\EqKey{en-eq-894-26}\Phi_{\mathfrak{F}}(j_{\mathfrak{F}'},j_{\mathfrak{F}\cdot\mathfrak{F}'})=\left(\frac{x+y\sqrt{D}}{2}\right)^{12},\tag{26}\]
where we take \(\sqrt{D}\) with positive imaginary part.

In equation \Go{en-eq-889-10}{(10)}, \(\mathfrak{F}'\) is an arbitrary class. The form of the function \(R_{\mathfrak{F}}\) depends on \(\mathfrak{F}\). From the symmetry of the left-hand side of \Go{en-eq-889-10}{(10)} in \(\mathfrak{F}\) and \(\mathfrak{F}^{-1}\), however, it is clear that the function \(R_{\mathfrak{F}}\) keeps the same form if we start with the opposite class \(\mathfrak{F}^{-1}\) in place of \(\mathfrak{F}\). The same remark therefore applies to the right-hand side of equation \Go{en-eq-890-15}{(15)} and to the function on the left in \Go{en-eq-894-26}{(26)}. So if, as we will do for now, we keep \(\mathfrak{F}\) fixed or only replace \(\mathfrak{F}\) by \(\mathfrak{F}^{-1}\), we can drop the subscript \(\mathfrak{F}\) on the function \(\Phi_{\mathfrak{F}}\) and write equation \Go{en-eq-894-26}{(26)} in the form
\[\EqKey{en-eq-895-27}\Phi(j_{\mathfrak{F}'},j_{\mathfrak{F}\cdot\mathfrak{F}'})=\left(\frac{x+y\sqrt{D}}{2}\right)^{12}.\tag{27}\]

We can make the following observations about the two integers \(x\) and \(y\) that arise from \Go{en-eq-893-20}{(20)} ff. and satisfy equation \Go{en-eq-893-23}{(23)}. If \(p\) is odd, the greatest common divisor of \(x\) and \(y\) can be at most 2.\Fn{Here \(\nu\) is the smallest exponent for which an integer solution of equation \Go{en-eq-893-23}{(23)} is possible.} Since \(p\) does not divide \(D\), neither \(x\) nor \(y\) is divisible by \(p\). If \(p=2\), so that \(D\equiv 1 \pmod{4}\), then for the same reason \(x\) and \(y\) are odd and coprime. Since the prime \(p\) does not divide \(D\) and \(D\) is a quadratic residue of \(p\), \([p]\) splits in the quadratic field \((\mathfrak{R},\sqrt{D})\) into the product of two distinct prime ideals of the first degree, \(\mathfrak{p}_1\) and \(\mathfrak{p}_2\).
\[[p]=\mathfrak{p}_1\cdot\mathfrak{p}_2.\]
Now by \Go{en-eq-893-23}{(23)}, if \(D\equiv 0 \pmod{4}\) and hence \(x\equiv 0 \pmod{2}\), we have
\[\mathfrak{p}_1^{\nu}\cdot\mathfrak{p}_2^{\nu}=\left[\frac{x}{2}+y\sqrt{\frac{D}{4}}\right]\cdot\left[\frac{-x}{2}+y\sqrt{\frac{D}{4}}\right],\tag{28}\]
and if \(D\equiv 1 \pmod{4}\) and hence \(x\equiv y \pmod{2}\), we have
\[\mathfrak{p}_1^{\nu}\cdot\mathfrak{p}_2^{\nu}=\left[\frac{x+y\sqrt{D}}{2}\right]\cdot\left[\frac{-x+y\sqrt{D}}{2}\right].\tag{29}\]
\NFolio{FR3}{347}In both cases the ideals on the right are coprime, since \(x\) is not divisible by \(p\). Thus if we take \(y\) positive as before and choose the sign of \(x\) correctly, we get the equation
\[\EqKey{en-eq-896-30}\mathfrak{p}_1^{\nu}=\left[\frac{x}{2}+y\sqrt{\frac{D}{4}}\right]\text{ or }=\left[\frac{x+y\sqrt{D}}{2}\right].\tag{30}\]

Suppose now that \(x'\) and \(y'\) give any solution of equation \Go{en-eq-893-23}{(23)} with \(y'\) positive. Then by choosing the sign of \(x'\) correctly we again reach expression \Go{en-eq-896-30}{(30)} for \(\mathfrak{p}_1^{\nu}\), now with \(x'\) and \(y'\). Thus
\[\EqKey{en-eq-897-31}\left[\frac{x'}{2}+y'\sqrt{\frac{D}{4}}\right]=\left[\frac{x}{2}+y\sqrt{\frac{D}{4}}\right],\quad D\equiv 0 \pmod{4}\tag{31}\]
\[\EqKey{en-eq-897-32}\left[\frac{x'+y'\sqrt{D}}{2}\right]=\left[\frac{x+y\sqrt{D}}{2}\right],\quad D\equiv 1 \pmod{4},\tag{32}\]
that is, in each case the numbers in brackets on the left and on the right are associates.

First, if the stem of \(D\) is neither \(-3\) nor \(-4\), the field \((\mathfrak{R},\sqrt{D})\) has only the two units \(+1\) and \(-1\). Since \(y>0\) and \(y'>0\) we must therefore have \(x'=x\) and \(y'=y\). If we require \(y>0\), equation \Go{en-eq-893-23}{(23)} has only the two solutions \(x\), \(y\) and \(-x\), \(y\). The sign of \(x\) in \Go{en-eq-895-27}{(27)} is determined, by the first equation in \Go{en-eq-893-22}{(22)}, from the congruence
\[x\equiv by \pmod{p}.\tag{33}\]
But by the transformation calculations on \Go{en-f-FR3-333}{pp. 333} ff., the residue of \(b\mon{p}\) depends on the class \(\mathfrak{F}\) alone and is independent of \(\mathfrak{F}'\). Thus \(x\) in \Go{en-eq-895-27}{(27)} remains unchanged if we keep \(\mathfrak{F}\) fixed and replace the class \(\mathfrak{F}'\) by any other, say \(\mathfrak{F}'^{-1}\).
\[\Phi(j_{\mathfrak{F}'^{-1}},j_{\mathfrak{F}\cdot\mathfrak{F}'^{-1}})=\left(\frac{x+y\sqrt{D}}{2}\right)^{12}.\]
Opposite classes have complex conjugate class invariants.\Fn{Recall how forms are interpreted by their zeros \(\omega\).} Since \(\Phi\) has rational and hence real coefficients, the last equation gives, on replacing every number in it by its complex conjugate,
\[\EqKey{en-eq-898-34}\Phi(j_{\mathfrak{F}'},j_{\mathfrak{F}^{-1}\cdot\mathfrak{F}'})=\left(\frac{x-y\sqrt{D}}{2}\right)^{12}.\tag{34}\]
\emph{The right-hand side of this equation differs from the number on the right in} \Go{en-eq-895-27}{(27)}\emph{.} For the irrational number in the field \((\mathfrak{R},\sqrt{D})\),
\[\frac{x+y\sqrt{D}}{x-y\sqrt{D}}=\frac{(x+y\sqrt{D})^{2}}{4p^{\nu}},\]
\NFolio{FR3}{348}cannot be a twelfth root of unity, since the stem of the discriminant \(D\) was initially assumed to differ from \(-3\) and \(-4\).

Second, suppose \(D=-4n^{2}\) with \(n>1\) and with \(n\) not divisible by the now odd number \(p\). From \Go{en-eq-897-31}{(31)} it follows that
\[\frac{x'}{2}+ny'i=i^{\lambda}\left(\frac{x}{2}+nyi\right).\]
The unit factor on the right cannot be \(-1\), since \(y>0\) and \(y'>0\). If it were \(\pm i\), it would follow that
\[x'=\mp 2ny,\quad x=\pm 2ny'.\]
This is impossible, since \(x\equiv 0 \pmod{2n}\) would imply by \Go{en-eq-893-23}{(23)} that \(n\) is divisible by \(p\). This leaves only the unit factor \(+1\), from which we get \(x'=x\) and \(y'=y\) and, as a consequence, equation \Go{en-eq-898-34}{(34)}. \emph{Here too the right-hand sides of equations} \Go{en-eq-895-27}{(27)} \emph{and} \Go{en-eq-898-34}{(34)} \emph{are different.} For if the equation
\[\frac{x}{2}+nyi=e^{\frac{\pi i\lambda}{6}}\left(\frac{x}{2}-nyi\right)\]
held, the unit factor on the right could only be a fourth root of unity. We must rule out \(\pm 1\), since neither \(x\) nor \(y\) is zero. But a factor of \(\pm i\) would give \(x=\pm 2ny\) and hence \(x\equiv 0 \pmod{2n}\), which is likewise excluded.

Third, if \(D=-3n^{2}\) and \(p\neq 3\) with \(n>1\) not divisible by \(p\), we can combine the cases \Go{en-eq-897-31}{(31)} and \Go{en-eq-897-32}{(32)} to get
\[\frac{x'+ny'\sqrt{-3}}{2}=\pm\varrho^{\lambda}\frac{x+ny\sqrt{-3}}{2},\quad \varrho=\frac{-1+i\sqrt{3}}{2},\]
or, written a little differently,
\[\frac{x'+ny'}{2}+ny'\varrho=\pm\varrho^{\lambda}\left(\frac{x+ny}{2}+ny\varrho\right).\]
The unit factor \(-1\) will not do, since \(y>0\) and \(y'>0\). For the four complex unit factors we easily deduce the four equations
\[x=ny\pm 2ny',\quad x=-ny\pm 2ny',\]
and hence \(x\equiv 0 \pmod{n}\). By \Go{en-eq-893-23}{(23)} this leaves only \(n=2\), a case we need not pursue.\Fn{We have \(h(-12)=1\) and the class invariant \(j(i\sqrt{3})=54000\), which settles the whole theory of the class equation for \(D=-12\).} Again, the only possible unit factor is 1, which establishes equation \Go{en-eq-898-34}{(34)} in this case too. \emph{Again, the right-hand sides of equations} \Go{en-eq-895-27}{(27)} \emph{and} \Go{en-eq-898-34}{(34)} \emph{are different.} For it is easy to show that none of the twelve equations
\[x+nyi\sqrt{3}=e^{\frac{\pi i\lambda}{6}}(x-nyi\sqrt{3}),\quad \lambda=0,1,2,\cdots,11\]
can hold with nonzero \(x\) and \(y\) and with \(x\) not divisible by \(n\).

\NFolio{FR3}{349}We can now answer the question of which square root to adjoin in order to solve, for a non-ambiguous class \(\mathfrak{F}\), the quadratic equation in the field \((\mathfrak{R},j_{\mathfrak{F}'})\) for the two class invariants \(j_{\mathfrak{F}\cdot\mathfrak{F}'}\) and \(j_{\mathfrak{F}^{-1}\cdot\mathfrak{F}'}\). If we adjoin \(\sqrt{D}\), then alongside that quadratic equation we have in \Go{en-eq-895-27}{(27)} a second equation over the field \((\mathfrak{R},\sqrt{D},j_{\mathfrak{F}'})\) for \(j_{\mathfrak{F}\cdot\mathfrak{F}'}\) which [because the right-hand sides of \Go{en-eq-895-27}{(27)} and \Go{en-eq-898-34}{(34)} differ] has only the solution \(j_{\mathfrak{F}\cdot\mathfrak{F}'}\) in common with the quadratic equation. If we compute the twelfth powers in \Go{en-eq-895-27}{(27)} and \Go{en-eq-898-34}{(34)}, we find
\[\Phi(j_{\mathfrak{F}'},j_{\mathfrak{F}^{\pm 1}\cdot\mathfrak{F}'})=\frac{X\pm Y\sqrt{D}}{2}\]
with rational integers \(X\) and \(Y\), and with \(Y\neq 0\). It follows that
\[\sqrt{D}=\frac{1}{Y}(\Phi(j_{\mathfrak{F}'},j_{\mathfrak{F}\cdot\mathfrak{F}'})-\Phi(j_{\mathfrak{F}'},j_{\mathfrak{F}^{-1}\cdot\mathfrak{F}'})),\tag{35}\]
\emph{so that \(\sqrt{D}\), since \(\Phi\) has rational coefficients, is a ``natural irrationality'' of the class equation} (cf. \GoV{I}{en-f-FR1-380}{I, 380}).\Fn{We assume here that there are non-ambiguous classes at all. If there are only ambiguous classes, then the splitting field of the class equation is real, so \(\sqrt{D}\) does not occur in it.} But as our main result we record the theorem: \emph{If \(\mathfrak{F}'\) is an arbitrary class and \(\mathfrak{F}\) is the class denoted by that symbol up to now, then after adjoining the square root \(\sqrt{D}\) of the discriminant to the rational field, we can compute the class invariant \(j_{\mathfrak{F}\cdot\mathfrak{F}'}\) rationally from \(j_{\mathfrak{F}'}\).}
\[\EqKey{en-eq-901-36}j_{\mathfrak{F}\cdot\mathfrak{F}'}=R_{\mathfrak{F}}(j_{\mathfrak{F}'},\sqrt{D})\tag{36}\]
\emph{The form of the function \(R_{\mathfrak{F}}\) is independent of \(\mathfrak{F}'\) and is thus determined by \(\mathfrak{F}\) alone. To pass to \(j_{\mathfrak{F}^{-1}\cdot\mathfrak{F}'}\) we simply change the sign of \(\sqrt{D}\), with the form of \(R_{\mathfrak{F}}\) otherwise unchanged.}
\[j_{\mathfrak{F}^{-1}\cdot\mathfrak{F}'}=R_{\mathfrak{F}}(j_{\mathfrak{F}'},-\sqrt{D}).\tag{37}\]
When (for brevity) the function \(R_{\mathfrak{F}}\) is sometimes written without its second argument \(\sqrt{D}\), it should still be kept in mind that \(R_{\mathfrak{F}}\) denotes a ``function in the field \((\mathfrak{R},\sqrt{D})\).'' Equation \Go{en-eq-889-9}{(9)} for an ambiguous class \(\mathfrak{F}\) is a special case of \Go{en-eq-901-36}{(36)}.

Equation \Go{en-eq-901-36}{(36)} can now be generalized in that it holds for any of the \(h(D)\) classes \(\mathfrak{F}\), and not only for the particular class \(\mathfrak{F}\) before us. To do this we write \(p_1\) and \(\mathfrak{F}_1\) for the previous symbols \(p\) and \(\mathfrak{F}\), and use \(p_2\) and \(\mathfrak{F}_2\) for another prime and a corresponding class. Then the equations
\[\EqKey{en-eq-902-38}j_{\mathfrak{F}_1\cdot\mathfrak{F}'}=R_{\mathfrak{F}_1}(j_{\mathfrak{F}'}),\quad j_{\mathfrak{F}_2\cdot\mathfrak{F}'}=R_{\mathfrak{F}_2}(j_{\mathfrak{F}'}).\tag{38}\]
hold. Since \(\mathfrak{F}'\) can be chosen freely, in the first of these equations we can also substitute \(\mathfrak{F}_2\cdot\mathfrak{F}'\) for \(\mathfrak{F}'\) and get
\[j_{\mathfrak{F}_1\cdot\mathfrak{F}_2\cdot\mathfrak{F}'}=R_{\mathfrak{F}_1}(R_{\mathfrak{F}_2}(j_{\mathfrak{F}'})).\]
\NFolio{FR3}{350}Including the argument \(\sqrt{D}\), we can also write this as
\[j_{\mathfrak{F}_1\cdot\mathfrak{F}_2\cdot\mathfrak{F}'}=R_{\mathfrak{F}_1\cdot\mathfrak{F}_2}(j_{\mathfrak{F}'},\sqrt{D}).\tag{39}\]
Again, \(\mathfrak{F}'\) is arbitrary, and the form of \(R\) is independent of \(\mathfrak{F}'\) and thus determined solely by the class \(\mathfrak{F}_1\cdot\mathfrak{F}_2\). Equations \Go{en-eq-902-38}{(38)} remain valid if we reverse the sign of \(\sqrt{D}\) throughout the expressions for the functions on the right, and on the left replace \(\mathfrak{F}_1\) and \(\mathfrak{F}_2\) with their opposite classes \(\mathfrak{F}_1^{-1}\) and \(\mathfrak{F}_2^{-1}\).
\[j_{(\mathfrak{F}_1\cdot\mathfrak{F}_2)^{-1}\cdot\mathfrak{F}'}=R_{\mathfrak{F}_1\cdot\mathfrak{F}_2}(j_{\mathfrak{F}'},-\sqrt{D}).\tag{40}\]
If \(p_3\) is also a prime and \(\mathfrak{F}_3\) a corresponding class, we get in just the same way the equations
\[\begin{aligned} j_{\mathfrak{F}_1\cdot\mathfrak{F}_2\cdot\mathfrak{F}_3\cdot\mathfrak{F}'}&=R_{\mathfrak{F}_1\cdot\mathfrak{F}_2\cdot\mathfrak{F}_3}(j_{\mathfrak{F}'},\sqrt{D}), \\ j_{(\mathfrak{F}_1\cdot\mathfrak{F}_2\cdot\mathfrak{F}_3)^{-1}\cdot\mathfrak{F}'}&=R_{\mathfrak{F}_1\cdot\mathfrak{F}_2\cdot\mathfrak{F}_3}(j_{\mathfrak{F}'},-\sqrt{D}), \end{aligned}\]
to which corresponding remarks apply. We can also continue this argument in the same way.

Now by \Go{en-f-FR3-332}{p. 332} we can form any class of forms \(\mathfrak{F}\) as a symbolic product of some classes of forms \(\mathfrak{F}_1\), \(\mathfrak{F}_2\), \(\mathfrak{F}_3\), \(\cdots\) of our kind. \emph{Thus for two arbitrary classes of forms \(\mathfrak{F}'\) and \(\mathfrak{F}\) the equations}
\[\EqKey{en-eq-903-41}\left\{\begin{aligned} j_{\mathfrak{F}\cdot\mathfrak{F}'}&=R_{\mathfrak{F}}(j_{\mathfrak{F}'},\sqrt{D}), \\ j_{\mathfrak{F}^{-1}\cdot\mathfrak{F}'}&=R_{\mathfrak{F}}(j_{\mathfrak{F}'},-\sqrt{D}), \end{aligned}\right.\tag{41}\]
\emph{hold, where the form of \(R_{\mathfrak{F}}\) is determined by \(\mathfrak{F}\) alone and, of course, \(R_{\mathfrak{F}^{-1}}\) has the same form as \(R_{\mathfrak{F}}\).} If in the second equation of \Go{en-eq-903-41}{(41)} we substitute the class \(\mathfrak{F}\cdot\mathfrak{F}'\) for \(\mathfrak{F}'\), we get
\[\EqKey{en-eq-903-42}j_{\mathfrak{F}'}=R_{\mathfrak{F}}(j_{\mathfrak{F}\cdot\mathfrak{F}'},-\sqrt{D})\tag{42}\]
as the inverse of the first equation of \Go{en-eq-903-41}{(41)}.

If we now put all \(h(D)\) distinct classes \(\mathfrak{F}_0\), \(\mathfrak{F}_1\), \(\mathfrak{F}_2\), \(\cdots\), \(\mathfrak{F}_{h-1}\) in turn in place of \(\mathfrak{F}\), we get \(h(D)\) equations
\[j_{\mathfrak{F}_k\cdot\mathfrak{F}'}=R_{\mathfrak{F}_k}(j_{\mathfrak{F}'}),\quad k=0,1,2,\cdots,h-1,\tag{43}\]
with ``functions in \((\mathfrak{R},\sqrt{D})\)'' on the right. Two such functions belonging to opposite classes \(\mathfrak{F}_k\) differ only in the sign of \(\sqrt{D}\). As \(\mathfrak{F}_k\) ranges over all \(h(D)\) classes, so does \(\mathfrak{F}_k\cdot\mathfrak{F}'\). It follows that \emph{if we adjoin to the quadratic field \((\mathfrak{R},\sqrt{D})\) any single one of the \(h(D)\) class invariants, then all \(h(D)\) class invariants are ``rationally known''} (cf. \GoV{I}{en-f-FR1-368}{I, 368}).

\Head{\SecKey{2.4-s10}\HeadMark{2.4-h905}{§ 10. Irreducibility of the Class Equation in the Quadratic Field}§ 10. Irreducibility of the Class Equation in the Quadratic Field.}
From the results in \Go{en-2.4-s9}{§ 9} and the theorem in \GoV{I}{en-f-FR1-368}{I, 368} (middle), we see that the class equation \(H_D(j)=0\), taken as an ``equation in the quadratic field \((\mathfrak{R},\sqrt{D})\),'' is a \emph{normal equation} if it is irreducible in the field \((\mathfrak{R},\sqrt{D})\), that is, after adjoining \(\sqrt{D}\). \NFolio{FR3}{351}In fact, by an argument of \Sp{Weber}, this irreducibility is quite easy to prove if we have the theorems on how the rational primes \(p\) split into prime ideals in the class field. We may, and shall, restrict ourselves to primes \(p\) that do not divide the discriminant of the class equation, which we can denote by \(\Delta\).\Fn{This does not limit the applicability of the theorem on \Go{en-f-FR3-334}{p. 334} about forming an arbitrary class \(\mathfrak{F}\) from classes represented by forms \((p,b,c_0p^{\nu})\). For the form we called \((a,b,c)\) there can always be chosen from \(\mathfrak{F}\) so that \(a\) is coprime to \(\Delta\).} Since \(\Delta\) is divisible by the fundamental number of the class field, which we will now denote by \(\mathfrak{K}\), \(p\) does not divide this fundamental number either. \emph{Thus \(p\) is}, by a theorem of \Sp{Dedekind}, \emph{a product of distinct prime ideals in the class field.} Since \(\sqrt{D}\) is a natural irrationality of the class equation and \((\mathfrak{R},\sqrt{D})\) is therefore a divisor of \(\mathfrak{K}\), \(p\) cannot be divisible by the square of a prime ideal in \((\mathfrak{R},\sqrt{D})\) either. So \(p\) cannot divide the fundamental number \(\mathbf{D}\) of the quadratic field.\Fn{Continuing the argument, we easily find that \(\mathbf{D}\) if \(\mathbf{D}\equiv 1 \pmod{4}\), and \(\frac{1}{2}\mathbf{D}\) if \(\mathbf{D}\equiv 0 \pmod{4}\), is a divisor of the fundamental number of the class field.} We assume in addition that \(p\) does not divide \(2D\) either.\Fn{This too leaves the applicability of the theorem on \Go{en-f-FR3-334}{p. 334} unrestricted.}

We get \(\mathfrak{K}\) from the quadratic field in the form \((\mathfrak{R},\sqrt{D},j_{\mathfrak{F}})\) by adjoining any one of the \(h(D)\) class invariants \(j_{\mathfrak{F}}\), and \(\mathfrak{K}\) contains all these class invariants. Thus by \GoV{I}{en-f-FR1-366}{I, 366} the class field \(\mathfrak{K}\) is a \Sp{Galois} number field or \emph{normal field}, in which each of the \(h(D)\) class invariants is a \emph{primitive number}\Fn{Unless all classes are ambiguous, primitivity presupposes adjoining \(\sqrt{D}\). Cf. \Go{en-2.4-s11}{§ 11} below.} (cf. \GoV{I}{en-f-FR1-363}{I, 363} ff.). If \(n\) is the degree of the class field \(\mathfrak{K}\) with respect to the field \((\mathfrak{R},\sqrt{D})\), the degree satisfies \(n\leqq h(D)\) and divides \(h(D)\). If \(n=h\), the class equation is irreducible in the quadratic field. If \(n<h\), the class equation splits in \((\mathfrak{R},\sqrt{D})\) and yields \(h\cdot n^{-1}\) equations of degree \(n\) that are irreducible in this field.\Fn{In this case it might already be reducible in \(\mathfrak{R}\).}

To decide this question we will develop the form of the rational function \(R\) in \Go{en-2.4-s9}{§ 9} a little further. If \(j\) is any one of our \(h\) class invariants, then by familiar theorems every integer \(\zeta\) of \(\mathfrak{K}\), and thus every class invariant, can be written in the form
\[\zeta=\beta_0+\beta_1j+\beta_2j^{2}+\cdots+\beta_{n-1}j^{n-1}\]
with numbers \(\beta\) from \((\mathfrak{R},\sqrt{D})\). If we use an argument often applied earlier to construct the right-hand side of this equation, \NFolio{FR3}{352}\Fn{Recall, for example, the construction of equation \GoV{I}{en-xq-362-10}{(10)} in \GoV{I}{en-f-FR1-362}{I, 362} or of equation \GoV{I}{en-xq-365-11}{(11)} in \GoV{I}{en-f-FR1-365}{I, 365}.} it is clear that for \emph{integral} \(\zeta\), multiplying the \(\beta\) by the discriminant \(\Delta\) of the class equation gives \emph{integers} \(\gamma\) of \((\mathfrak{R},\sqrt{D})\). Thus we replace the last equation by
\[\EqKey{en-eq-908-1}\Delta\cdot\zeta=\gamma_0+\gamma_1j+\gamma_2j^{2}+\cdots+\gamma_{n-1}j^{n-1},\tag{1}\]
where the \(\gamma\) are \emph{integers} of the quadratic field. Since \(n\) is the degree of \(\mathfrak{K}\) with respect to \((\mathfrak{R},\sqrt{D})\) and \(j\) is a primitive number of \(\mathfrak{K}\), there is only one way to express \(\zeta\) in the form \Go{en-eq-908-1}{(1)}. It follows \emph{that if the integer \(\alpha\) from \((\mathfrak{R},\sqrt{D})\) divides \(\zeta\), all the numbers \(\gamma\) are divisible by \(\alpha\).} For then \(\zeta\cdot\alpha^{-1}\) can be written in the form \Go{en-eq-908-1}{(1)} as an \emph{integer}. Let equation \Go{en-eq-908-1}{(1)} be written in the abbreviated form
\[\EqKey{en-eq-908-2}\Delta\cdot\zeta=g(j,\sqrt{\mathbf{D}}),\tag{2}\]
so that the right-hand side is a polynomial of degree \((n-1)\) in \(j\) with integer coefficients from \((\mathfrak{R},\sqrt{\mathbf{D}})\). We can then use the short notation \(g(j,-\sqrt{\mathbf{D}})\) for the function that results from replacing all the coefficients \(\gamma\) in \Go{en-eq-908-2}{(2)} by their conjugates.

By \Go{en-eq-620-2}{(2)} on \Go{en-f-FR3-236}{p. 236}, the relation between \(D\) and \(\mathbf{D}\) takes the form \(D=A^{2}\cdot\mathbf{D}\) with a rational integer \(A\). If \(p\) is any odd prime that does not divide \(D\), then by \Go{en-eq-622-6}{(6)} on \Go{en-f-FR3-237}{p. 237} the symbol \((D,p)\) is simply the \Sp{Legendre} symbol \(\left(\frac{D}{p}\right)\). Thus
\[(D,p)\equiv D^{\frac{p-1}{2}},\quad (\sqrt{D})^{p}\equiv(D,p)\sqrt{D} \pmod{p},\]
from which it follows that\Fn{The square roots should always be taken with positive imaginary part. Here and below the argument repeatedly uses \Sp{Fermat}'s theorem from the theory of rational numbers and the fact that all the multinomial coefficients of the \(p\)th power other than 1 are multiples of \(p\).}
\[(\sqrt{\mathbf{D}})^{p}\equiv(D,p)\sqrt{\mathbf{D}} \pmod{p}.\]
Since \(p\) is odd, we easily deduce for every integer \(\gamma\) of the quadratic field that
\[\EqKey{en-eq-909-3}\left\{\begin{aligned} \gamma^{p}&\equiv\gamma \pmod{p}\quad\text{for }(D,p)=+1, \\ \gamma^{p}&\equiv\overline{\gamma} \pmod{p}\quad\text{for }(D,p)=-1, \end{aligned}\right.\tag{3}\]
where \(\overline{\gamma}\) is the conjugate of \(\gamma\). And for our functions \Go{en-eq-908-2}{(2)} it follows at once that
\[\EqKey{en-eq-909-4}\left\{\begin{aligned} g(j,\sqrt{\mathbf{D}})^{p}&\equiv g(j^{p},\sqrt{\mathbf{D}}) \pmod{p}\quad\text{for }(D,p)=+1, \\ g(j,\sqrt{\mathbf{D}})^{p}&\equiv g(j^{p},-\sqrt{\mathbf{D}}) \pmod{p}\quad\text{for }(D,p)=-1. \end{aligned}\right.\tag{4}\]

If \(\mathfrak{p}\) is a prime ideal of the class field \(\mathfrak{K}\) of degree \(e\) that divides \(p\), the norm of \(\mathfrak{p}\) is
\[N(\mathfrak{p})=p^{e}.\]
\NFolio{FR3}{353}By \Go{en-eq-114-7}{(7)} on \Go{en-f-FR3-35}{p. 35}, every integer \(\zeta\) of the class field \(\mathfrak{K}\) satisfies the congruence
\[\zeta^{N(\mathfrak{p})}\equiv\zeta \pmod{\mathfrak{p}}.\]
Conversely, from the existence of ``primitive roots'' of the prime ideal \(\mathfrak{p}\) (cf. \Go{en-f-FR3-36}{p. 36}) it follows that if \(p^{e}\) is the least power with a positive exponent \(e\) for which the congruence
\[\zeta^{p^{e}}\equiv\zeta \pmod{\mathfrak{p}}\tag{5}\]
holds for \emph{all} integers \(\zeta\) of \(\mathfrak{K}\), then the exponent does indeed give the degree \(e\) of \(\mathfrak{p}\).

The left-hand side of the class equation splits into linear factors as follows.
\[\EqKey{en-eq-911-6}H_D(x)=(x-j_{\mathfrak{F}_0})(x-j_{\mathfrak{F}_1})(x-j_{\mathfrak{F}_2})\cdots\tag{6}\]
Since \(H_D\) has rational integer coefficients, we find (cf. the last note) that
\[H_D(x)^{p}\equiv H_D(x^{p}) \pmod{p}.\]
If we substitute the arbitrarily chosen invariant \(j_{\mathfrak{F}_k}\) for \(x\), the left-hand side vanishes and, using \Go{en-eq-911-6}{(6)}, we find for the prime ideal divisor \(\mathfrak{p}\) of \(p\) that
\[H_D(j_{\mathfrak{F}_k}^{p})=(j_{\mathfrak{F}_k}^{p}-j_{\mathfrak{F}_0})(j_{\mathfrak{F}_k}^{p}-j_{\mathfrak{F}_1})\cdots\equiv 0 \pmod{\mathfrak{p}}.\]
Thus at least one of the factors on the right is divisible by \(\mathfrak{p}\). \emph{For each prime ideal divisor \(\mathfrak{p}\) of \(p\) and each class \(\mathfrak{F}_k\), there is a class \(\mathfrak{F}_l\), and only one, for which}
\[\EqKey{en-eq-911-7}j_{\mathfrak{F}_k}^{p}\equiv j_{\mathfrak{F}_l} \pmod{\mathfrak{p}}\tag{7}\]
\emph{holds.} For if there were another such class \(\mathfrak{F}_{l'}\), we would have
\[j_{\mathfrak{F}_{l'}}-j_{\mathfrak{F}_l}\equiv 0 \pmod{\mathfrak{p}},\]
so the discriminant \(\Delta\) of the class equation would be divisible by \(p\), which we have ruled out.

Suppose now, first, that \((D,p)=-1\). Then for the number \(\sqrt{D}\) in the field \(\mathfrak{K}\) we have the congruence
\[(\sqrt{D})^{p}\equiv-\sqrt{D} \pmod{\mathfrak{p}},\]
so the degree of \(\mathfrak{p}\) is greater than 1. For the two classes linked by \Go{en-eq-911-7}{(7)} we have an equation
\[\EqKey{en-eq-912-8}\Delta j_{\mathfrak{F}_l}=g(j_{\mathfrak{F}_k},\sqrt{\mathbf{D}}),\tag{8}\]
from which the first equation in \Go{en-eq-903-41}{(41)} and equation \Go{en-eq-903-42}{(42)} on \Go{en-f-FR3-350}{p. 350} give
\[\Delta j_{\mathfrak{F}_k}=g(j_{\mathfrak{F}_l},-\sqrt{\mathbf{D}}).\tag{9}\]
Raising \Go{en-eq-912-8}{(8)} to the \(p\)th power [cf. the last note and congruences \Go{en-eq-909-4}{(4)} and \Go{en-eq-911-7}{(7)}] then gives
\[\Delta j_{\mathfrak{F}_l}^{p}\equiv g(j_{\mathfrak{F}_k}^{p},-\sqrt{\mathbf{D}})\equiv g(j_{\mathfrak{F}_l},-\sqrt{\mathbf{D}})=\Delta j_{\mathfrak{F}_k} \pmod{\mathfrak{p}}.\]
\NFolio{FR3}{354}But since \(\Delta\) is not divisible by \(\mathfrak{p}\), alongside \Go{en-eq-911-7}{(7)} we have the congruence
\[j_{\mathfrak{F}_l}^{p}\equiv j_{\mathfrak{F}_k} \pmod{\mathfrak{p}}.\]
Thus raising \Go{en-eq-911-7}{(7)} to the \(p\)th power once more gives, for the arbitrarily chosen invariant \(j_{\mathfrak{F}_k}\),
\[j_{\mathfrak{F}_k}^{p^{2}}\equiv j_{\mathfrak{F}_k} \pmod{\mathfrak{p}}.\]
Now every integer \(\zeta\) of \(\mathfrak{K}\) can be written in the form \Go{en-eq-908-1}{(1)} using \(j=j_{\mathfrak{F}_k}\). But since by \Go{en-eq-909-3}{(3)} the congruence
\[\gamma^{p^{2}}\equiv\gamma \pmod{\mathfrak{p}}\]
plainly holds for each \(\gamma\), it follows for every integer \(\zeta\) of \(\mathfrak{K}\) that
\[\zeta^{p^{2}}\equiv\zeta \pmod{\mathfrak{p}}.\]
\emph{Every odd rational prime \(p\) that divides neither \(D\) nor \(\Delta\) and for which \(D\) is a quadratic nonresidue splits in the class field \(\mathfrak{K}\) into a product of distinct prime ideals of the ``second'' degree.}

Second, suppose now that \((D,p)=+1\), so that \(D\) is a quadratic residue of \(p\). Then there are two opposite classes of forms \(\mathfrak{F}\) and \(\mathfrak{F}^{-1}\), or two equal ones in the ambiguous case, that represent \(p\). If \(\mathfrak{F}'\) is an arbitrary class, it was shown at the start of \Go{en-2.4-s9}{§ 9} (\Go{en-f-FR3-341}{pp. 341} ff.) that the two numbers
\[j'=j_{\mathfrak{F}'},\quad j=j_{\mathfrak{F}\cdot\mathfrak{F}'}\]
satisfy the transformation equation that arises for a transformation of degree \(p\). From the form \Go{en-eq-840-16}{(16)} of this equation on \Go{en-f-FR3-322}{p. 322} we therefore get the congruence
\[\EqKey{en-eq-913-10}(j_{\mathfrak{F}'}^{p}-j_{\mathfrak{F}\cdot\mathfrak{F}'})(j_{\mathfrak{F}\cdot\mathfrak{F}'}^{p}-j_{\mathfrak{F}'})\equiv 0 \pmod{p}.\tag{10}\]
Now if \(\mathfrak{p}\) is any prime ideal of \(p\) in \(\mathfrak{K}\), at least one of the factors on the left in \Go{en-eq-913-10}{(10)} is divisible by \(\mathfrak{p}\). If the first factor is not divisible by that ideal, we have
\[j_{\mathfrak{F}\cdot\mathfrak{F}'}^{p}-j_{\mathfrak{F}'}\equiv 0 \pmod{\mathfrak{p}}.\]
Substituting \(\mathfrak{F}^{-1}\cdot\mathfrak{F}'\) for \(\mathfrak{F}'\) here gives
\[j_{\mathfrak{F}'}^{p}-j_{\mathfrak{F}^{-1}\cdot\mathfrak{F}'}\equiv 0 \pmod{\mathfrak{p}}.\]
Thus by assigning the symbols \(\mathfrak{F}\) and \(\mathfrak{F}^{-1}\) correctly to the two classes representing \(p\), we can always assume that the congruence
\[\EqKey{en-eq-913-11}j_{\mathfrak{F}'}^{p}\equiv j_{\mathfrak{F}\cdot\mathfrak{F}'} \pmod{\mathfrak{p}}\tag{11}\]
holds.

Before using this congruence, let us make a few remarks about it. Once it is proved for just one class \(\mathfrak{F}'\), it holds for every class \(\mathfrak{F}''\).
\[\EqKey{en-eq-914-12}j_{\mathfrak{F}''}^{p}\equiv j_{\mathfrak{F}\cdot\mathfrak{F}''} \pmod{\mathfrak{p}}.\tag{12}\]
For by \Go{en-2.4-s9}{§ 9} we have two equations
\[\Delta\cdot j_{\mathfrak{F}''}=g(j_{\mathfrak{F}'},\sqrt{\mathbf{D}}),\quad \Delta\cdot j_{\mathfrak{F}\cdot\mathfrak{F}''}=g(j_{\mathfrak{F}\cdot\mathfrak{F}'},\sqrt{\mathbf{D}})\]
\NFolio{FR3}{355}with the same \(g\). Raising the first of these equations to the \(p\)th power and using the second equation, along with the first congruence in \Go{en-eq-909-4}{(4)} and congruence \Go{en-eq-913-11}{(11)}, we get
\[\Delta j_{\mathfrak{F}''}^{p}\equiv g(j_{\mathfrak{F}'}^{p},\sqrt{\mathbf{D}})\equiv g(j_{\mathfrak{F}\cdot\mathfrak{F}'},\sqrt{\mathbf{D}})=\Delta j_{\mathfrak{F}\cdot\mathfrak{F}''} \pmod{\mathfrak{p}},\]
from which \Go{en-eq-914-12}{(12)} follows.

We also have the following theorem. If the first factor in \Go{en-eq-913-10}{(10)} is not divisible by \(\mathfrak{p}\), it is divisible by the ideal \(\overline{\mathfrak{p}}\) conjugate to \(\mathfrak{p}\). For in this case
\[j_{\mathfrak{F}\cdot\mathfrak{F}'}^{p}\equiv j_{\mathfrak{F}'} \pmod{\mathfrak{p}},\]
and as above it is easy to show that this congruence holds for all classes \(\mathfrak{F}'\) if it holds for any one of them. We substitute the class \(\mathfrak{F}^{-1}\cdot\mathfrak{F}'^{-1}\) for \(\mathfrak{F}'\) and find
\[j_{\mathfrak{F}'^{-1}}^{p}\equiv j_{\mathfrak{F}^{-1}\cdot\mathfrak{F}'^{-1}} \pmod{\mathfrak{p}}.\]
But if we reverse the signs of the imaginary parts of all the numbers, it follows that
\[j_{\mathfrak{F}'}^{p}\equiv j_{\mathfrak{F}\cdot\mathfrak{F}'} \pmod{\overline{\mathfrak{p}}},\]
as asserted. Since our only concern here is to establish the degree of the prime ideals, we can work with \(\overline{\mathfrak{p}}\) instead of \(\mathfrak{p}\) if we wish.

We return to congruence \Go{en-eq-913-11}{(11)}, which holds for all \(\mathfrak{F}'\). By raising it once more to the \(p\)th power and using \Go{en-eq-913-11}{(11)}, we find
\[j_{\mathfrak{F}'}^{p^{2}}\equiv j_{\mathfrak{F}\cdot\mathfrak{F}'}^{p}\equiv j_{\mathfrak{F}^{2}\cdot\mathfrak{F}'} \pmod{\mathfrak{p}}.\]
Repeating the same argument gives in general
\[j_{\mathfrak{F}'}^{p^{\lambda}}\equiv j_{\mathfrak{F}^{\lambda}\cdot\mathfrak{F}'} \pmod{\mathfrak{p}},\quad \lambda=1,2,3,\cdots.\tag{13}\]
If \(p\) belongs to the exponent \(\nu\) with respect to \(D\), then \(\mathfrak{F}^{\nu}\) is the principal class and hence
\[j_{\mathfrak{F}'}^{p^{\nu}}\equiv j_{\mathfrak{F}'} \pmod{\mathfrak{p}}.\tag{14}\]
But for every \(\lambda<\nu\) we have
\[j_{\mathfrak{F}'}^{p^{\lambda}}\equiv j_{\mathfrak{F}^{\lambda}\cdot\mathfrak{F}'}\not\equiv j_{\mathfrak{F}'} \pmod{\mathfrak{p}},\]
since \(\mathfrak{F}^{\lambda}\cdot\mathfrak{F}'\) and \(\mathfrak{F}'\) are different classes and \(j_{\mathfrak{F}^{\lambda}\cdot\mathfrak{F}'}\equiv j_{\mathfrak{F}'} \pmod{\mathfrak{p}}\) would imply that \(\Delta\) is divisible by \(p\). Since \(j_{\mathfrak{F}'}\) is a primitive number of \(\mathfrak{K}\), we get, as above, for all integers \(\zeta\) of the class field
\[\zeta^{p^{\nu}}\equiv\zeta \pmod{\mathfrak{p}},\]
and this congruence does not hold throughout for any exponent \(\lambda<\nu\). The result is now clear: \emph{If \(p\) is a prime that divides neither \(D\) nor \(\Delta\), and \(D\) is a quadratic residue of \(p\), then in the class field \(\mathfrak{K}\) the prime splits into a product of distinct prime ideals whose degree \(e\) is equal to the exponent \(\nu\) to which \(p\) belongs with respect to \(D\).}

The results we have found suffice to answer the question of the reducibility of the class equation in the quadratic field. We start from the possibility of a decomposition
\[\EqKey{en-eq-917-15}H_D(x)=H(x)\cdot H'(x)\tag{15}\]
\NFolio{FR3}{356}into the product of two ``functions in the quadratic field'' \(H\) and \(H'\) whose degrees are \(<h(D)\). Let \(j_{\mathfrak{F}}\) be one root of the first factor and \(j_{\mathfrak{F}'}\) a root of \(H'(x)=0\). If we apply the theorems on \Go{en-f-FR3-332}{p. 332} to \(\mathfrak{F}'\cdot\mathfrak{F}^{-1}\), we get an equation
\[\mathfrak{F}'=\mathfrak{F}\cdot\mathfrak{F}_1\cdot\mathfrak{F}_2\cdot\mathfrak{F}_3\cdots\mathfrak{F}_m\]
with \(m\) classes \(\mathfrak{F}_1\), \(\mathfrak{F}_2\), \(\cdots\), \(\mathfrak{F}_m\) representing primes \(p_1\), \(p_2\), \(\cdots\), \(p_m\) that do not divide \(D\) or \(\Delta\). We can then specify prime ideals \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\cdots\), \(\mathfrak{p}_m\) dividing these primes respectively, for which by \Go{en-eq-913-11}{(11)} the congruences
\[\begin{aligned} j_{\mathfrak{F}}^{p_1}&\equiv j_{\mathfrak{F}_1\cdot\mathfrak{F}}, \pmod{\mathfrak{p}_1}, \\ j_{\mathfrak{F}_1\cdot\mathfrak{F}}^{p_2}&\equiv j_{\mathfrak{F}_1\cdot\mathfrak{F}_2\cdot\mathfrak{F}} \pmod{\mathfrak{p}_2}, \\ j_{\mathfrak{F}_1\cdot\mathfrak{F}_2\cdot\mathfrak{F}}^{p_3}&\equiv j_{\mathfrak{F}_1\cdot\mathfrak{F}_2\cdot\mathfrak{F}_3\cdot\mathfrak{F}} \pmod{\mathfrak{p}_3}, \\ \hdotsfor{2} \\ j_{\mathfrak{F}_1\cdot\mathfrak{F}_2\cdots\mathfrak{F}_{m-1}\cdot\mathfrak{F}}^{p_m}&\equiv j_{\mathfrak{F}'} \pmod{\mathfrak{p}_m}. \end{aligned}\]
hold. On the left of the first congruence stands the class of forms \(\mathfrak{F}\) belonging to \(H\), and on the right of the last congruence stands the class \(\mathfrak{F}'\) belonging to \(H'\). In at least one of these congruences we therefore pass from \(H\) to \(H'\) as we go from left to right. We write that congruence in the abbreviated form
\[\EqKey{en-eq-917-16}j_{\mathfrak{F}''}^{p}\equiv j_{\mathfrak{F}'''} \pmod{\mathfrak{p}},\tag{16}\]
so we have the equations
\[H(j_{\mathfrak{F}''})=0,\quad H'(j_{\mathfrak{F}'''})=0.\tag{17}\]
If we raise the first to the \(p\)th power, then by \((D,p)=+1\) and \Go{en-eq-917-16}{(16)} we get
\[H(j_{\mathfrak{F}''})^{p}\equiv H(j_{\mathfrak{F}''}^{p})\equiv H(j_{\mathfrak{F}'''})\equiv 0 \pmod{\mathfrak{p}}.\]
Thus if we split the function \(H(x)\), which does not include \(\mathfrak{F}'''\) among its roots, into its linear factors and then set \(x=j_{\mathfrak{F}'''}\), at least one of the factors is divisible by \(\mathfrak{p}\). This conclusion is untenable. For \(p\) does not divide the discriminant \(\Delta\), so the difference of two distinct class invariants is not divisible by \(\mathfrak{p}\). The assumption \Go{en-eq-917-15}{(15)} is therefore also untenable, and we have the fundamental theorem: \emph{The class equation \(H_D(x)=0\) is irreducible in the quadratic field \((\mathfrak{R},\sqrt{D})\), that is, even after adjoining \(\sqrt{D}\) to the rational field.}

\Head{\SecKey{2.4-s11}\HeadMark{2.4-h918}{§ 11. Algebraic Character of the Class Equation}§ 11. Algebraic Character of the Class Equation.}
As before, let \(\mathfrak{F}_0\), \(\mathfrak{F}_1\), \(\cdots\), \(\mathfrak{F}_{h-1}\) be the \(h(D)\) classes of forms of discriminant \(D\), with \(\mathfrak{F}_0\) in particular the principal class. Let \(\mathfrak{F}_k\) and \(\mathfrak{F}_l\) be any two of them. Then by \Go{en-2.4-s9}{§ 9} there is an equation
\[\EqKey{en-eq-919-1}j_{\mathfrak{F}_k\cdot\mathfrak{F}_l}=R_{\mathfrak{F}_k}(j_{\mathfrak{F}_l}),\tag{1}\]
where \(R_{\mathfrak{F}_k}\) is a ``function in the quadratic field \((\mathfrak{R},\sqrt{D})\)'' that depends only on \(\mathfrak{F}_k\). If \(\mathfrak{F}_k\) is ambiguous, however, it is already a ``function in the rational field \(\mathfrak{R}\).''

\Figs{\OneFig{FR3_357.8}{8}}
\NFolio{FR3}{357}Given the special position of the ambiguous classes here, we must first say a little about them. First of all we have the theorem: \emph{The number of ambiguous classes equals the number of genera and thus equals \(2^{\lambda-1}\), where \(\lambda\) is one more than the number of distinct prime divisors of \(D\) for \(D\equiv 0 \pmod{32}\), one less for \(D\equiv 4 \pmod{16}\), and equal to that number in all other cases} (cf. \Go{en-f-FR3-288}{p. 288}). To determine the number of ambiguous classes we must count the primitive positive definite forms of discriminant \(D\) whose zeros lie on the heavy boundary of the ``DB'' of the extended modular group in \Go{en-fig-FR3_357.8}{Fig. 8}. We can also replace the arc \(AB\) by the equivalent arc \(BC\). If we take the full rays \(EA\infty\) and \(DCB\infty\), we must divide the number of forms by 2 afterward, since they are equivalent in pairs.\Fn{We exclude \(D=-4\) (points \(A\) and \(C\)) as elementary.} We then have two types of forms
\[\begin{array}{rlll} \text{I.} & \text{Line }EA\infty, & (a,0,c), & -4ac=D, \\ \text{II.} & \text{Line }DCB\infty, & (a,a,c), & a(a-4c)=D, \end{array}\]
where \(a\) and \(c\) must be positive and coprime. The prime factorization of \(D\) is
\[D=-2^{\varkappa_0}\cdot p_1^{\varkappa_1}\cdot p_2^{\varkappa_2}\cdots,\tag{2}\]
where \(\varkappa_0\) may also be 0, while each of the other exponents satisfies \(\varkappa>0\). Let \(\lambda'\) be the number of distinct prime divisors of \(D\).

First, if \(D\) is odd, only type II comes into consideration.
\[a(4c-a)=p_1^{\varkappa_1}\cdot p_2^{\varkappa_2}\cdots\]
The numbers \(a\) and \(c\) are positive and coprime if and only if we assign the full power \(p^{\varkappa}\) of each prime divisor \(p\) either to the first factor \(a\) or to the second factor \((4c-a)\). This gives two possibilities for each prime factor \(p\), and thus \(2^{\lambda'}=2^{\lambda}\) altogether. Since this is twice the number of ambiguous classes, our theorem holds for odd \(D\).

For even \(D\), type I,
\[a\cdot c=2^{\varkappa_0-2}\cdot p_1^{\varkappa_1}\cdot p_2^{\varkappa_2}\cdots,\]
is settled very easily. In the lowest case \(\varkappa_0=2\), so that \(D\equiv 4 \pmod{8}\), we need only distribute the \((\lambda'-1)\) powers \(p^{\varkappa}\) between \(a\) and \(c\). For \(D\equiv 0 \pmod{8}\), there is also a power of 2 to distribute. Type I gives \(2^{\lambda'-2}\) or \(2^{\lambda'-1}\) classes, according as \(D\equiv 4\) or \(\equiv 0 \pmod{8}\).

For even \(D\) and type II,
\[\EqKey{en-eq-924-3}a(4c-a)=2^{\varkappa_0}\cdot p_1^{\varkappa_1}\cdot p_2^{\varkappa_2}\cdots,\tag{3}\]
\NFolio{FR3}{358}we first take the lowest case \(\varkappa_0=2\). Then \(a\) is twice an odd number \(a'\) and we have
\[\EqKey{en-eq-924-4}a'(2c-a')=p_1^{\varkappa_1}\cdot p_2^{\varkappa_2}\cdots=-\frac{1}{4}D.\tag{4}\]
Since \(2a'\equiv 2\) and \(a'^{2}\equiv 1 \pmod{4}\), we find
\[2c\equiv 1-\frac{1}{4}D \pmod{4},\]
and since \(c\) must be odd, \(D\equiv 12 \pmod{16}\) alone is admissible and \(\mathrm{D}\equiv 4 \pmod{16}\) is excluded. In the former case \Go{en-eq-924-4}{(4)} gives \(2^{\lambda'-2}\) classes at once. Including type I, we find \(2^{\lambda'-2}\) classes for \(D\equiv 4\) and \(2^{\lambda'-1}\) classes for \(D\equiv 12 \pmod{16}\). Both cases confirm the theorem.

The case \(\varkappa_0=3\) is excluded, for then \(a\) would have to be divisible by 4 and the product on the left in \Go{en-eq-924-3}{(3)} by 16. Type I already yields the number \(2^{\lambda-1}\) of classes specified by the theorem. The case \(\varkappa_0=4\) is also excluded, since \(a\) would have to be four times an odd number, in which case the left-hand side of \Go{en-eq-924-3}{(3)} becomes divisible by 32 because \(c\) is odd. Here too type I already gives the full number \(2^{\lambda-1}\) of ambiguous classes specified by the theorem. This leaves only \(\varkappa_0\geqq 5\), so that the discriminant is divisible by 32. In any event \(a\) is divisible by 4. We write \(a=4a'\) and have
\[a'(c-a')=2^{\varkappa_0-4}\cdot p_1^{\varkappa_1}\cdot p_2^{\varkappa_2}\cdots.\]
The power of 2 is also to be distributed. But whether we assign it to the first factor on the left or to the second, \(c\) is always odd. We find \(2^{\lambda'-1}\) classes, so including type I we have \(2^{\lambda'}\) classes in all. Since now \(\lambda=\lambda'+1\), the theorem is proved in this case too.

This has some important consequences for the structure of the composition group \(\mathfrak{G}_{h(D)}\). We denote by \(h_0\) the number of classes in each of the \(2^{\lambda-1}\) genera, so that
\[2^{\lambda-1}\cdot h_0=h,\quad h_0=h\cdot 2^{-(\lambda-1)}.\tag{5}\]
Composing a class \(\mathfrak{F}\) with itself gives the class \(\mathfrak{F}^{2}\), which is said to arise from \(\mathfrak{F}\) by ``duplication.'' If the same class \(\mathfrak{F}^{2}\) is also to arise from \(\mathfrak{F}'\) by duplication, then
\[\mathfrak{F}'^{2}=\mathfrak{F}^{2},\quad \mathfrak{F}'^{2}\cdot\mathfrak{F}^{-2}=(\mathfrak{F}'\cdot\mathfrak{F}^{-1})^{2}=\mathfrak{F}_0=1,\]
so \(\mathfrak{F}'\cdot\mathfrak{F}^{-1}\) must be an ambiguous class, which we can denote by \(\mathfrak{A}\). Thus \(\mathfrak{F}'=\mathfrak{A}\cdot\mathfrak{F}\). Conversely, composing any ambiguous class \(\mathfrak{A}\) with \(\mathfrak{F}\) gives a class \(\mathfrak{A}\cdot\mathfrak{F}\) that yields \(\mathfrak{F}^{2}\) by duplication. \emph{A class that arises by duplication is always the square of exactly \(2^{\lambda-1}\) distinct classes. These \(2^{\lambda-1}\) classes arise from any one of them by composition with the \(2^{\lambda-1}\) ambiguous classes.}

Hence exactly \(h_0\) classes arise by duplication. Since all of these classes have the total character \((+1,\penalty300 +1,\penalty300 \cdots,\penalty300 +1)\) \NFolio{FR3}{359}and thus belong to the principal genus, and conversely the principal genus consists of exactly \(h_0\) classes, we conclude that \emph{every class of the principal genus arises by duplication, and the classes of this genus account for all classes that arise by duplication.}

If all classes are to be ambiguous, then we must have \(h_0=1\). So this happens if and only if each genus contains just \emph{one} class. In his very extensive calculations \Sp{Gauss} found 65 determinants \(D\) for which all the classes of forms are ambiguous, and he says it is likely that there are no further such determinants.\Fn{Cf. Art. 303 of the ``Disquisitiones arithmeticae.'' \Sp{Gauss} starts with forms of the shape \((ax^{2}+2bxy+cy^{2})\) and calls \(D=b^{2}-ac\) the ``determinant'' of the form. The 65 values of \(D\) in question, apart from the sign, are 1, 2, 3, 4, 5, 6, 7, 8, 9, 10, 12, 13, 15, 16, 18, 21, 22, 24, 25, 28, 30, 33, 37, 40, 42, 45, 48, 57, 58, 60, 70, 72, 78, 85, 88, 93, 102, 105, 112, 120, 130, 133, 165, 168, 177, 190, 210, 232, 240, 253, 273, 280, 312, 330, 345, 357, 385, 408, 462, 520, 760, 840, 1320, 1365, 1848.} Thus the case in which \emph{all} the functions \(R_{\mathfrak{F}_0}\), \(R_{\mathfrak{F}_1}\), \(\cdots\), \(R_{\mathfrak{F}_{h-1}}\) appearing in \Go{en-eq-919-1}{(1)} are already functions ``in the rational field'' is a special case that occurs for only a limited number of discriminants \(D\).

Now that we have established the irreducibility of the class equation in the quadratic field \((\mathfrak{R},\sqrt{D})\) and hence in the rational field, we can use the theorem on normal equations from \GoV{I}{en-f-FR1-368}{I, 368}. The field denoted there by \(\mathfrak{K}\) is now the quadratic field \((\mathfrak{R},\sqrt{D})\) and, in the special case \(h_0=1\), the rational field \(\mathfrak{R}\). Thus \emph{the class equation \(H_D(j)=0\), taken as an equation in the quadratic field and, for \(h_0=1\), as an equation in the rational field, is a ``normal equation'' whose \Sp{Galois} group is a group \(\mathfrak{G}_h\) of order \(h\).}

This \Sp{Galois} group \(\mathfrak{G}_h\) arises as a permutation group of the \(h\) roots by the general rules in \GoV{I}{en-f-FR1-372}{I, 372} ff. It is simply transitive, and the permutation \(S_k\) that takes \(\mathfrak{F}_0\) to \(\mathfrak{F}_k\) is given by the function \Go{en-eq-919-1}{(1)}. Thus
\[\EqKey{en-eq-930-6}S_k=\begin{pmatrix} j_{\mathfrak{F}_0}, & j_{\mathfrak{F}_1}, & j_{\mathfrak{F}_2}, & \cdots, & j_{\mathfrak{F}_{h-1}} \\ j_{\mathfrak{F}_k}, & j_{\mathfrak{F}_k\cdot\mathfrak{F}_1}, & j_{\mathfrak{F}_k\cdot\mathfrak{F}_2}, & \cdots, & j_{\mathfrak{F}_k\cdot\mathfrak{F}_{h-1}} \end{pmatrix}.\tag{6}\]
The \(h\) permutations \(S_0\), \(S_1\), \(\cdots\), \(S_{h-1}\) are in one-to-one correspondence with the \(h\) classes \(\mathfrak{F}_0\), \(\mathfrak{F}_1\), \(\cdots\), \(\mathfrak{F}_{h-1}\). Moreover, if \(\mathfrak{F}_k\) and \(\mathfrak{F}_l\) are any two classes and \(S_k\) and \(S_l\) the corresponding permutations, then the permutation \(S_l\cdot S_k\) also corresponds to the class \(\mathfrak{F}_l\cdot\mathfrak{F}_k\). We have the theorem: \emph{The Galois group \(\mathfrak{G}_h\) of the class equation as an equation in the quadratic field, or in the special case in the rational field, is isomorphic to the composition group of the classes. Thus like that group it is a commutative or Abelian group.} By \GoV{I}{en-f-FR1-410}{I, 410} ff. it follows at once that \emph{the class equation as an equation in the quadratic field, or for \(h_0=1\) in the rational field, is an} \NFolio{FR3}{360}\emph{Abelian equation and as such always algebraically solvable.} \Sp{Abel}'s assertion is thus confirmed.

The splitting field of the class equation has degree \(2h\) or \(h\), according as some classes are non-ambiguous or we have the special case in which all classes are ambiguous. In the latter case the field is \emph{real} and thus does not contain \(\sqrt{D}\). In the former, \(\sqrt{D}\) is a natural irrationality of the class equation and its splitting field contains the quadratic field \((\mathfrak{R},\sqrt{D})\) as a divisor. If we require the class field \(\mathfrak{K}\) to contain the quadratic field in all cases, \emph{it is the splitting field of the class equation only for \(h_0>1\), while for \(h_0=1\) it is obtained from that splitting field only by adjoining \(\sqrt{D}\).} The class field \(\mathfrak{K}\) then \emph{has degree \(2h\) in every case}, but a single class invariant is then never a primitive number of \(\mathfrak{K}\), so the class equation itself is only a ``partial resolvent equation'' of its \Sp{Galois} equation.

This is how we took the class field in \Go{en-2.4-s10}{§ 10}. From the information there about the degrees of the prime ideals we get the theorem: \emph{A rational prime \(p\) that divides neither \(2D\) nor the discriminant \(\Delta\) of the class equation splits, if \(D\) is a quadratic nonresidue of \(p\), into \(h\) distinct prime ideals of the second degree in the class field \(\mathfrak{K}\). But if \(D\) is a quadratic residue of \(p\), then \(p\) splits into \(\frac{2h}{\nu}\) distinct prime ideals of degree \(\nu\), provided \(p\) belongs to the exponent \(\nu\) with respect to \(D\).}

The calculations on \Go{en-f-FR3-344}{pp. 344} ff. for the case \(h_0>1\) allow us to go still further here. By \Go{en-eq-892-17}{(17)} and \Go{en-eq-895-27}{(27)} there, we have
\[M(\omega)M\left(\frac{\omega}{p}\right)M\left(\frac{\omega}{p^{2}}\right)\cdots M\left(\frac{\omega}{p^{\nu-1}}\right)=\left(\frac{x+y\sqrt{D}}{2}\right)^{12},\tag{7}\]
where \(\omega\) is the value given in \Go{en-eq-886-1}{(1)} on \Go{en-f-FR3-341}{p. 341}. On the left is a product of \(\nu\) algebraic integers which, by \Go{en-eq-892-16}{(16)} on \Go{en-f-FR3-344}{p. 344}, belong to the class field. Further,
\[\EqKey{en-eq-933-8}p^{\nu}=\frac{x+y\sqrt{D}}{2}\cdot\frac{x-y\sqrt{D}}{2},\tag{8}\]
where on the right are two integers of \(\mathfrak{K}\) that have no common prime divisor. Such a divisor would also have to divide \(p\), \(x\), and \(y\sqrt{D}\), and thus, since \(p\) does not divide \(D\), it would have to divide \(p\), \(x\), and \(y\). But \(x\) and \(y\) have at most 2 as a common divisor, and 2 does not divide \(p\). So a prime ideal \(\mathfrak{p}\) dividing \(p\) divides only the first or only the second factor on the right in \Go{en-eq-933-8}{(8)} and hence is never its own complex conjugate. If we set \(\frac{h}{\nu}=r\), then \(r\) prime ideal factors \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\cdots\) \(\mathfrak{p}_r\) of \(p\) divide the first factor in \Go{en-eq-933-8}{(8)}, and their complex conjugate \NFolio{FR3}{361}ideals \(\overline{\mathfrak{p}}_1\), \(\overline{\mathfrak{p}}_2\), \(\cdots\), \(\overline{\mathfrak{p}}_r\) divide the second factor in \Go{en-eq-933-8}{(8)}. Thus we have the equations
\[\EqKey{en-eq-933-9}\frac{x+y\sqrt{D}}{2}=(\mathfrak{p}_1\cdot\mathfrak{p}_2\cdot\mathfrak{p}_3\cdots\mathfrak{p}_r)^{\nu}\tag{9}\]
\[\EqKey{en-eq-933-10}M(\omega)M\left(\frac{\omega}{p}\right)M\left(\frac{\omega}{p^{2}}\right)\cdots M\left(\frac{\omega}{p^{\nu-1}}\right)=(\mathfrak{p}_1\cdot\mathfrak{p}_2\cdots\mathfrak{p}_r)^{12\nu}.\tag{10}\]

Each of the \(\nu\) factors \(M\left(\frac{\omega}{p^{\varkappa}}\right)\) on the left is, as we noted, an integer of \(\mathfrak{K}\) and satisfies, by \Go{en-f-FR3-340}{p. 340}, an equation
\[M^{p+1}+G_0\left[j\left(\frac{\omega}{p^{\varkappa}}\right)\right]M^{p}+\cdots+p^{12}=0\]
all of whose roots are algebraic integers. We find that
\[\EqKey{en-eq-934-11}M\left(\frac{\omega}{p^{\varkappa}}\right)\cdot A_{\varkappa}=p^{12},\quad \varkappa=0,1,2,\cdots,\nu-1,\tag{11}\]
where the \(A_{\varkappa}\) are likewise integers of \(\mathfrak{K}\). By \Go{en-eq-934-11}{(11)}, none of the prime ideals \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\cdots\), \(\mathfrak{p}_r\) divides any of the \(\nu\) factors \(M\) in \Go{en-eq-933-10}{(10)} to a power higher than the twelfth. But by \Go{en-eq-933-10}{(10)}, each must divide to exactly the twelfth power. The theorem follows: \emph{The principal ideals belonging to the \(\nu\) factors \(M\) in} \Go{en-eq-933-10}{(10)} \emph{are all equal.}
\[\left[M\left(\frac{\omega}{p^{\varkappa}}\right)\right]=(\mathfrak{p}_1\cdot\mathfrak{p}_2\cdot\mathfrak{p}_3\cdots\mathfrak{p}_r)^{12},\quad \varkappa=0,1,2,\cdots,\nu-1\tag{12}\]
\emph{Thus the factors themselves are associates in the class field.} If we write accordingly
\[\EqKey{en-eq-934-13}M(\omega)=\varepsilon_1'M\left(\frac{\omega}{p}\right)=\varepsilon_2'M\left(\frac{\omega}{p^{2}}\right)=\cdots=\varepsilon_{\nu-1}'M\left(\frac{\omega}{p^{\nu-1}}\right),\tag{13}\]
the \(\varepsilon'\) are units of the class field.

Now if \(\nu=1\), by \Go{en-eq-933-9}{(9)} \(\mathfrak{p}_1\cdot\mathfrak{p}_2\cdots\mathfrak{p}_r\) is already a number in \(\mathfrak{K}\), that is, a \emph{principal ideal}. We then conclude that we can choose \(\nu\) units \(\varepsilon_{\varkappa}\) whose twelfth powers are certainly in \(\mathfrak{K}\), in such a way that the products of these \(\varepsilon_{\varkappa}\) with the twelfth roots of the factors on the left in \Go{en-eq-933-10}{(10)},
\[\EqKey{en-eq-935-14}\varepsilon_{\varkappa}\sqrt[12]{M\left(\frac{\omega}{p^{\varkappa}}\right)}=\mathfrak{p}_1\cdot\mathfrak{p}_2\cdots\mathfrak{p}_r,\quad \varkappa=0,1,2,\cdots,\nu-1,\tag{14}\]
are themselves numbers actually occurring in \(\mathfrak{K}\). But we can also draw the same conclusion in general, with only the case of the prime \(p=3\) excluded.\Fn{This case can easily be treated directly from the formulas for the transformation of elliptic functions of degree three.} For there is an important theorem that for all \emph{square} degrees of transformation \(n\) coprime to 6, the \(24\)th root of the discriminant \(\Delta(\omega_1,\omega_2)\) has a transformation equation \NFolio{FR3}{362}of degree \(\psi(n)\).\Fn{This theorem is mentioned in ``E. F.'' II, 339. The proof follows from formulas (4) and (5) there, II, 299, in which the \(8\)th and \(12\)th roots of a certain quotient of discriminants are expressed in terms of the \(\wp\) and \(\wp'\) division values. Cf. also the beginning of \Go{en-2.4-s13}{§ 13} below.} For degree of transformation \(p^{2}\) this gives an equation
\[\sqrt[24]{\frac{\Delta\left(\frac{\omega_1}{p^{2}},\omega_2\right)}{\Delta(\omega_1,\omega_2)}}=R\left[j(\omega),j\left(\frac{\omega}{p^{2}}\right)\right]\tag{15}\]
with variable \(\omega_1\) and \(\omega_2\), where \(R\) is a rational function with rational coefficients.\Fn{The \(24\)th root of \(\Delta(\omega_1,\omega_2)\) also has integer coefficients in its expansion.
\[\sqrt[24]{\Delta}=\sqrt{\frac{2\pi}{\omega_2}}q^{\frac{1}{12}}(1-q^{2}-q^{4}+q^{10}+q^{14}-\cdots)\]
} If here we substitute for \(\omega\) in turn \(\omega\), \(\frac{\omega}{p}\), \(\frac{\omega}{p^{2}}\), \(\cdots\), \(\frac{\omega}{p^{\nu-2}}\), where \(\omega\) is again the value from \Go{en-eq-886-1}{(1)} on \Go{en-f-FR3-341}{p. 341}, then for the \(24\)th roots
\[\sqrt[24]{M(\omega)M\left(\frac{\omega}{p}\right)},\quad \sqrt[24]{M\left(\frac{\omega}{p}\right)M\left(\frac{\omega}{p^{2}}\right)},\quad \cdots,\quad \sqrt[24]{M\left(\frac{\omega}{p^{\nu-2}}\right)M\left(\frac{\omega}{p^{\nu-1}}\right)}\tag{16}\]
we get numbers, and hence \emph{integers}, from \(\mathfrak{K}\). By \Go{en-eq-934-13}{(13)} we again reach \(\nu\) associated products (on the left in \Go{en-eq-935-14}{(14)}) that are numbers actually occurring in \(\mathfrak{K}\). Finally, if the splitting of \(p\) into two prime ideals of the first degree in the quadratic field is given by \(p=\mathfrak{P}\cdot\overline{\mathfrak{P}}\), then as the two factors on the right in \Go{en-eq-933-8}{(8)} are coprime, it follows that
\[\left[\frac{x+y\sqrt{D}}{2}\right]=\mathfrak{P}^{\nu},\quad \left[\frac{x-y\sqrt{D}}{2}\right]=\overline{\mathfrak{P}}^{\nu}.\tag{17}\]
We record the result: \emph{The prime ideals \(\mathfrak{P}\) and \(\overline{\mathfrak{P}}\) of \(p\) in the quadratic field are principal ideals in the class field, and each splits there into \(r=\frac{h}{\nu}\) distinct prime ideals.}
\[\mathfrak{P}=\mathfrak{p}_1\cdot\mathfrak{p}_2\cdots\mathfrak{p}_r,\quad \overline{\mathfrak{P}}=\overline{\mathfrak{p}}_1\cdot\overline{\mathfrak{p}}_2\cdots\overline{\mathfrak{p}}_r.\tag{18}\]

For the class equation as an equation in the rational field \(\mathfrak{R}\), \(\mathfrak{G}_h\) is the \Sp{Galois} group only in the special case \(h_0=1\). For if \(h_0>1\), we must first solve the quadratic equation \(x^{2}=D\) (which in this case is a partial resolvent equation of the class equation), and only then does the \Sp{Galois} group, initially a group \(\mathfrak{G}_{2h}\) of order \(2h\), reduce to \(\mathfrak{G}_h\). In the case \(h_0>1\) the class field is identical to the splitting field of the class equation. Being imaginary, it has a transformation \(\overline{S}_0\) of period 2 into itself that takes every number in the field to its complex conjugate. \emph{This} \NFolio{FR3}{363}\emph{transformation \(\overline{S}_0\) gives a permutation of the \(h\) class invariants, also to be called \(\overline{S}_0\), that exchanges the invariants of opposite classes and leaves those of ambiguous classes fixed. It gives the full Galois group in the form}
\[\mathfrak{G}_{2h}=\mathfrak{G}_h+\overline{S}_0\cdot\mathfrak{G}_h\tag{19}\]
\emph{.} The group \(\mathfrak{G}_h\) is a normal divisor of \(\mathfrak{G}_{2h}\), but \(\overline{S}_0\) does not commute with every permutation of \(\mathfrak{G}_h\). Instead the rule is
\[\EqKey{en-eq-936-20}\overline{S}_0\cdot S_k=S_k^{-1}\cdot\overline{S}_0.\tag{20}\]
For we see at once that \(\overline{S}_0\) transforms permutation \Go{en-eq-930-6}{(6)} into the permutation taking \(j_{\mathfrak{F}_l}\) to \(j_{\mathfrak{F}_k^{-1}\cdot\mathfrak{F}_l}\), that is, into \(S_k^{-1}\), \emph{so that \(\overline{S}_0\) commutes only with the permutations of period 2 corresponding to the ambiguous classes.} Thus the full group \(\mathfrak{G}_{2h}\) is \emph{not commutative.}

If in the case \(h_0>1\) we denote the permutations of \(\mathfrak{G}_{2h}\) by \(S_0\), \(S_1\), \(S_2\), \(\cdots\), \(S_{2h-1}\), then by \GoV{I}{en-f-FR1-289}{I, 289},
\[S_k^{-1}\cdot S_l^{-1}\cdot S_k\cdot S_l=T\tag{21}\]
is the ``commutator'' of the group elements \(S_k\) and \(S_l\). Adopting the notion of the ``commutator group'' from \GoV{I}{en-f-FR1-290}{I, 290}, we get the theorem: \emph{The commutator group of \(\mathfrak{G}_{2h}\) is the normal divisor \(\mathfrak{G}_{h_0}\) of index \(2^{\lambda}\) given by the \(h_0\) classes of the principal genus.} For if both permutations \(S_k\) and \(S_l\) already belong to \(\mathfrak{G}_h\), then \(T=1\). On the other hand, taking \(S_k\) and \(S_l\) in the same sense, we find by \Go{en-eq-936-20}{(20)} that
\[\begin{aligned} S_k^{-1}\cdot(\overline{S}_0S_l)^{-1}\cdot S_k\cdot(\overline{S}_0\cdot S_l)&=S_k^{-2}, \\ (\overline{S}_0S_k)^{-1}\cdot S_l^{-1}\cdot(\overline{S}_0S_k)\cdot S_l&=S_l^{2}, \\ (\overline{S}_0S_k)^{-1}\cdot(\overline{S}_0S_l)^{-1}\cdot(\overline{S}_0S_k)\cdot(\overline{S}_0S_l)&=S_k^{-2}\cdot S_l^{2}. \end{aligned}\]
Since the classes of the principal genus are precisely all the classes that arise by duplication, the commutators exhaust exactly all the elements of this divisor \(\mathfrak{G}_{h_0}\). By the theorem on the commutator group in \GoV{I}{en-f-FR1-290}{I, 290} (bottom), we therefore have the theorem: \emph{The group \(\mathfrak{G}_{h_0}\) given by the principal genus is the normal divisor of smallest order of the full group \(\mathfrak{G}_{2h}\) whose complement is still commutative.}

Let us now apply the principles of \Sp{Galois} theory developed in \GoV{I}{en-f-FR1-383}{I, 383} ff. to the solution of the class equation \(H_D(j)=0\). In the special case \(h_0=1\), where all classes are ambiguous and so all class invariants are real, the theorem follows: \emph{If all classes are ambiguous, the class equation can be solved completely by computing \((\lambda-1)\) real square roots.} If \(h_0>1\), then first we must compute and adjoin \(\sqrt{D}\) as a first square root, after which the class equation is a normal equation with group \(\mathfrak{G}_h\). In decomposing this \(\mathfrak{G}_h\), we then put a further \NFolio{FR3}{364}\((\lambda-1)\) terms equal to 2 in the sequence of indices, to descend first as far as the group \(\mathfrak{G}_{h_0}\) of the principal genus. When the solution has been carried this far, the class equation splits into \(2^{\lambda-1}\) conjugate equations of degree \(h_0\), each of which gives the class invariants of one genus. Since the class \(\mathfrak{F}^{-1}\) belongs to the same genus as the class \(\mathfrak{F}\), and opposite classes have complex conjugate invariants, each of the \(2^{\lambda-1}\) equations into which \(H_D(j)=0\) has split has, along with each root \(j_{\mathfrak{F}}\), its complex conjugate \(j_{\mathfrak{F}^{-1}}\) as a root, so the \(2^{\lambda-1}\) factor equations again have real coefficients. We have the theorem: \emph{In the case \(h_0>1\), after computing \(\lambda\) square roots, the first of which is \(\sqrt{D}\) and the rest of which are real, the class equation can be split into \(2^{\lambda-1}\) real equations of degree \(h_0\), each of which gives the class invariants of one genus.} To continue solving the equation we then start with the factor equation of degree \(h_0\) belonging to the principal genus, a normal equation with the commutative group \(\mathfrak{G}_{h_0}\) in the field we have now reached. But our main aim in the next development is to determine the \((\lambda-1)\) real square roots more precisely.

\Head{\SecKey{2.4-s12}\HeadMark{2.4-h939}{§ 12. Relations among the Class Invariants of Discriminants of the Same Stem}§ 12. Relations among the Class Invariants of Discriminants of the Same Stem.}
Let \(p\) be any rational prime and \(D\) any negative discriminant. The two discriminants \(D\) and \(D'=p^{2}D\) have the same stem \(\mathbf{D}\), so we call them ``of the same stem.'' If \(D\) is the stem itself, then by \Go{en-eq-675-4}{(4)} on \Go{en-f-FR3-257}{p. 257} the class numbers \(h(D')\) and \(h(D)\) satisfy the relation
\[\EqKey{en-eq-940-1}h(D')=\lambda(p-(D,p))h(D),\tag{1}\]
where by \Go{en-f-FR3-256}{p. 256} the factor \(\lambda\) is in general equal to 1 and takes the value \(\frac{1}{3}\) only for \(D=-3\) and the value \(\frac{1}{2}\) only for \(D=-4\). If \(D\) is not a fundamental discriminant, we set \(D=n^{2}\mathbf{D}\) and \(D'=(np)^{2}\mathbf{D}\) as before and denote by \(q\) the distinct prime divisors of \(n\). Then by the rule \Go{en-eq-675-4}{(4)} on \Go{en-f-FR3-257}{p. 257} just cited we have
\[\begin{aligned} h(D)&=h(\mathbf{D})\lambda n\prod_q\left(1-\frac{(\mathbf{D},q)}{q}\right), \\ h(D')&=h(\mathbf{D})\lambda np\left(1-\frac{(D,p)}{p}\right)\prod_q\left(1-\frac{(\mathbf{D},q)}{q}\right), \end{aligned}\]
where \(\lambda\) has the same value in both equations, namely \(\frac{1}{3}\), \(\frac{1}{2}\), or 1, according as \(\mathbf{D}=-3\), \(-4\), or \(<-4\). In the second equation we must add, as we did, the factor \(\left(1-\frac{(D,p)}{p}\right)\) to the product already appearing in the first equation. If \(p\) already occurs among the primes \(q\), this factor equals 1, for then \(p\) divides \(D\) and so \((D,p)=0\). Dividing the last equation \NFolio{FR3}{365}by the preceding one gives the theorem: \emph{The class numbers \(h(D)\) and \(h(D')\) of the two discriminants \(D\) and \(D'=p^{2}D\) of the same stem are related by equation} \Go{en-eq-940-1}{(1)}\emph{, where \(\lambda\) is in general equal to 1 and takes the values \(\frac{1}{3}\) and \(\frac{1}{2}\) only for \(D=-3\) and \(D=-4\), respectively.}

We now set
\[j_{\mathfrak{F}'}=j(\omega'),\quad a'\omega'^{2}+b'\omega'+c'=0,\quad D'=b'^{2}-4a'c',\tag{2}\]
where \(\mathfrak{F}'\) is any of the \(h(D')\) classes of discriminant \(D'\) and \(\omega'\) denotes the zero of the form \((a',b',c')\). We choose that form from the class \(\mathfrak{F}'\) so that \(a'\) is not divisible by \(p\). For greater clarity we write the transformation equation of degree \(p\) with the arguments \(v\) and \(u\).
\[\EqKey{en-eq-941-3}F_p(v,u)=0.\tag{3}\]
For \(u=j(\omega')\) the \((p+1)\) roots \(v\) of this equation are given by
\[\EqKey{en-eq-941-4}v=j(p\omega'),\quad j\left(\frac{\omega'+l}{p}\right),\quad l=0,1,2,\cdots,p-1.\tag{4}\]
The arguments of these invariants are the zeros of the \((p+1)\) quadratic forms
\[\EqKey{en-eq-941-5}(a',pb',p^{2}c'),\quad (p^{2}a',p(b'-2a'l),a'l^{2}-b'l+c'),\quad l=0,1,\cdots,p-1.\tag{5}\]
Among these forms, which all have discriminant \(p^{2}D'=p^{4}D\), the first is always primitive since \((a',b',c')\) is primitive and \(a'\) is not divisible by \(p\). As we easily see, any one of the remaining \(p\) forms \Go{en-eq-941-5}{(5)} is either likewise primitive or has divisor \(p\) or \(p^{2}\). We ask in particular when the divisor is \(p^{2}\), so that taking it out yields a primitive form of discriminant \(D\).

First, if \(p\) is odd, there is one and only one form \Go{en-eq-941-5}{(5)} with divisor \(p^{2}\), namely the one for which
\[l\equiv b'(2a')^{-1} \pmod{p}.\tag{6}\]
Then the first two coefficients are divisible by \(p^{2}\), and so is the third because the discriminant is \(p^{4}D\) and the product \(4a'\) is not divisible by \(p\). If \(p=2\), then \(D'=4D\) and hence \(b'\) are even, so the first two coefficients of the second form \Go{en-eq-941-5}{(5)} are always divisible by 4. For \(p=2\) we compute the discriminant \(p^{4}D=16D\) of the form and divide by 16, which gives
\[\left(\frac{b'}{2}-a'l\right)^{2}-a'(a'l^{2}-b'l+c')=D.\]
Thus the third coefficient is also divisible by 4 if and only if
\[\frac{b'}{2}-a'l\equiv D,\quad l\equiv\frac{b'}{2}-D \pmod{2}\tag{7}\]
holds.\Fn{Note that \(D\equiv 0\) or \(\equiv 1 \pmod{4}\).} \emph{Among the \((p+1)\) roots} \Go{en-eq-941-4}{(4)} \emph{of equation} \Go{en-eq-941-3}{(3)} \emph{formed for \(u=j(\omega')\) there is one} \NFolio{FR3}{366}\emph{and only one class invariant \(j_{\mathfrak{F}}\) of discriminant \(D\), corresponding to the uniquely determined value \(l\). So as the sole common root of the two equations}
\[\EqKey{en-eq-942-8}F_p(v,j_{\mathfrak{F}'})=0,\quad H_D(v)=0\tag{8}\]
\emph{it can be computed as a rational function of \(j_{\mathfrak{F}'}\) with rational coefficients.}

But in this way we also reach every class invariant \(j_{\mathfrak{F}}\) of discriminant \(D\). To see this, choose in \(\mathfrak{F}\) a representative form \((a,b,c)\) whose coefficient \(a\) is not divisible by \(p\). The form
\[(a',b',c')=(a,pb,p^{2}c)\]
is then primitive and has discriminant \(D'=p^{2}D\). Applying the preceding argument to this form \((a',b',c')\) and its invariant \(j_{\mathfrak{F}'}\) takes us back to the form \((a,b,c)\) and thus to \(j_{\mathfrak{F}}\). \emph{For each invariant \(j_{\mathfrak{F}'}\) of \(D'\) there is a uniquely determined invariant \(j_{\mathfrak{F}}\) of \(D\) that can be expressed rationally in terms of \(j_{\mathfrak{F}'}\) with rational coefficients. Conversely, for each invariant \(j_{\mathfrak{F}}\) there is at least one invariant \(j_{\mathfrak{F}'}\) in terms of which \(j_{\mathfrak{F}}\) can be expressed in the required form.}

We must next determine how many class invariants \(j_{\mathfrak{F}'}\) of discriminant \(D'\) correspond in this way to a prescribed class invariant \(j_{\mathfrak{F}}\) of \(D\). Thus we must find the common roots \(u\) of the equations
\[\EqKey{en-eq-944-9}F_p(j_{\mathfrak{F}},u)=0,\quad H_{D'}(u)=0,\tag{9}\]
and in particular their number. We represent \(\mathfrak{F}\) by the form \((a,b,c)\) just used, with zero \(\omega\) and coefficient \(a\) not divisible by \(p\). Then the \((p+1)\) roots of the first equation in \Go{en-eq-944-9}{(9)} are
\[j(p\omega),\quad j\left(\frac{\omega+l}{p}\right),\quad l=0,1,2,\cdots,p-1.\tag{10}\]
The arguments of these invariants are the zeros of the \((p+1)\) quadratic forms
\[\EqKey{en-eq-944-11}(a,pb,p^{2}c),\quad (p^{2}a,p(b-2al),al^{2}-bl+c),\quad l=0,1,2,\cdots,p-1,\tag{11}\]
all of which have discriminant \(D'=p^{2}D\). The question now is how many of these forms are primitive and inequivalent. The first is certainly primitive, since \((a,b,c)\) is primitive and \(a\) does not have divisor \(p\). For the same reason the second form in \Go{en-eq-944-11}{(11)} can have only \(p\) or \(p^{2}\) as a nontrivial divisor. It is therefore a derived form if and only if \(l\) satisfies the congruence
\[\EqKey{en-eq-944-12}al^{2}-bl+c\equiv 0 \pmod{p}.\tag{12}\]

First, in the case of odd \(p\), we can put congruence \Go{en-eq-944-12}{(12)} in the equivalent form
\[(2al-b)^{2}\equiv D \pmod{p}.\]
Thus if \(p\) divides \(D\), it has a single solution \(l\). Otherwise it has no solutions at all or two solutions \(l\), according as \(D\) is a quadratic nonresidue or residue of \(p\). Combining all three cases, we thus find \((1+(D,p))\) solutions \(l\). \NFolio{FR3}{367}For \(p=2\) we must distinguish three cases when counting the incongruent solutions \(l\) of congruence \Go{en-eq-944-12}{(12)}. First, if \(D\equiv 0 \pmod{4}\), so that \(b\) is even, there is only one solution \(l\equiv c \pmod{2}\). If \(D\equiv 1 \pmod{8}\), so that \(b\equiv 1\) and \(c\equiv 0 \pmod{2}\), congruence \Go{en-eq-944-12}{(12)} reads more explicitly
\[l^{2}-l=l(l-1)\equiv 0 \pmod{2}\]
and has two incongruent solutions \(l\equiv 0\) and \(l\equiv 1\). If \(D\equiv 5 \pmod{8}\), so that \(b\equiv 1\) and \(c\equiv 1 \pmod{2}\), then \Go{en-eq-944-12}{(12)} takes the form
\[l^{2}-l+1\equiv 0 \pmod{2},\]
so there is no solution. Putting these together, we thus again find \((1+(D,2))\) solutions. \emph{Thus in every case the forms in} \Go{en-eq-944-11}{(11)} \emph{include \((1+(D,p))\) derived forms and therefore \((p-(D,p))\) primitive forms.}

We must next investigate whether any of these \((p-(D,p))\) primitive forms \Go{en-eq-944-11}{(11)} of discriminant \(D'\) are equivalent. We first examine whether the first form in \Go{en-eq-944-11}{(11)} can be equivalent to the form of the second type in \Go{en-eq-944-11}{(11)} belonging to \(l\). Then [with \(\omega\) as before denoting the zero of \((a,b,c)\)] \(\frac{\omega+l}{p}\) must be equivalent under the modular group \(\mathfrak{G}\) to \(p\omega\).
\[\frac{\omega+l}{p}=\frac{\alpha p\omega+\beta}{\gamma p\omega+\delta},\quad \gamma p\omega^{2}+(\delta+pl\gamma-p^{2}\alpha)\omega+(\delta l-\beta p)=0\]
Here clearly \(\gamma\) is necessary, as zero is excluded, so we can assume \(\gamma>0\). The positive definite form
\[(\gamma p,\delta+pl\gamma-p^{2}\alpha,\delta l-\beta p)\]
must therefore be derived from \((a,b,c)\). Hence its divisor has the factor \(p\) (since \(a\) is not divisible by \(p\)). Thus \(\delta\) must have divisor \(p\). So if we write \(\delta=p\delta_0\), we can put
\[\gamma=ya,\quad \delta_0+l\gamma-p\alpha=yb,\quad \delta_0l-\beta=yc\]
with a positive integer \(y\). If we define a second integer \(x\) by
\[\delta_0-l\gamma+p\alpha=x,\]
we get
\[x+yb=2\delta_0,\quad -x+yb=2(l\gamma-p\alpha),\]
and thus from \(\alpha\delta_0p-\beta\gamma=1\) we deduce
\[x^{2}-Dy^{2}=4.\]
Since \(y>0\), this leaves only the two possibilities \(D=-3\) and \(D=-4\). For \(D=-3\), set \((a,\penalty300 b,\penalty300 c)=(1,\penalty300 1,\penalty300 1)\) and we easily get the two solutions
\[\begin{array}{lllllll} x=1, & y=1, & \gamma=1, & \delta=p, & l=0, & \alpha=0, & \beta=-1, \\ x=-1, & y=1, & \gamma=1, & \delta=0, & l=1, & \alpha=0, & \beta=-1. \end{array}\]
\NFolio{FR3}{368}Indeed the two equations
\[\frac{\omega}{p}=\frac{-1}{p\omega+p},\quad \frac{\omega+1}{p}=\frac{-1}{p\omega}.\]
do hold for the zero \(\frac{-1+i\sqrt{3}}{2}\) of the form \((1,1,1)\). For \(D=-4\) we set \((a,\penalty300 b,\penalty300 c)=(1,\penalty300 0,\penalty300 1)\) and find just the one solution
\[x=0,\quad y=1,\quad \gamma=1,\quad \delta=0,\quad l=0,\quad \alpha=0,\quad \beta=-1.\]
For the zero \(\omega=i\) of the form \((1,0,1)\), we do indeed have
\[\frac{\omega}{p}=\frac{-1}{p\omega}.\]
\emph{The first form in} \Go{en-eq-944-11}{(11)} \emph{is equivalent for \(D=-3\) to two other forms in} \Go{en-eq-944-11}{(11)}\emph{, for \(D=-4\) to one other, and for \(D<-4\) to none.}

Finally we have to test the equivalence of two forms of the second type in \Go{en-eq-944-11}{(11)} belonging to distinct \(l\) and \(l'\). We start by setting
\[\frac{\omega+l}{p}=\frac{\alpha(\omega+l')+p\beta}{\gamma(\omega+l')+p\delta}\]
and get for the zero \(\omega\) of the form \((a,b,c)\) the second equation
\[\gamma\omega^{2}+(\gamma(l+l')+p(\delta-\alpha))\omega+(\gamma ll'+p(l\delta-l'\alpha)-p^{2}\beta)=0.\]
Since we may take \(\gamma>0\), the equations
\[\EqKey{en-eq-947-13}\left\{\begin{gathered} \gamma=ya,\quad \gamma(l+l')+p(\delta-\alpha)=yb, \\ \gamma ll'+p(l\delta-l'\alpha)-p^{2}\beta=yc \end{gathered}\right.\tag{13}\]
follow with a positive integer \(y\). Defining the integer \(x\) by
\[\gamma(l'-l)+p(\delta+\alpha)=x,\]
we have in addition
\[x+by=2(\gamma l'+p\delta),\quad -x+by=2(\gamma l-p\alpha),\]
and on multiplying these equations and using the preceding ones we find
\[\EqKey{en-eq-947-14}x^{2}-Dy^{2}=4p^{2}.\tag{14}\]
From \Go{en-eq-947-13}{(13)} we get the congruences
\[\EqKey{en-eq-947-15}ay\equiv\gamma,\quad by\equiv\gamma(l+l'),\quad cy\equiv\gamma ll' \pmod{p},\tag{15}\]
and from these in turn the congruence for \(D\),
\[Dy^{2}\equiv\gamma^{2}((l+l')^{2}-4ll')\equiv\gamma^{2}(l-l')^{2} \pmod{p}.\]
If \(\gamma\not\equiv 0 \pmod{p}\), neither \(D\) nor \(y\) is divisible by \(p\), since we also have \(l'\not\equiv l \pmod{p}\). But then \Go{en-eq-947-15}{(15)} gives
\[a(l+l')\equiv b,\quad all'\equiv c \pmod{p},\]
so the only admissible \(l\) and \(l'\) are the solutions of congruence \Go{en-eq-944-12}{(12)}. These, however, yield derived forms \Go{en-eq-944-11}{(11)}, and such forms do not concern us here. Thus we must have \(\gamma\equiv 0 \pmod{p}\), \NFolio{FR3}{369}and by \Go{en-eq-947-15}{(15)} and \Go{en-eq-947-14}{(14)} this also gives \(y\equiv 0\) and \(x\equiv 0 \pmod{p}\). If we write \(x=px_0\) and \(y=py_0\), then from \Go{en-eq-947-14}{(14)} we get
\[x_0^{2}-Dy_0^{2}=4.\]
Since \(y_0>0\), we are again restricted to \(D=-3\) and \(D=-4\). For \(D=-3\) we again use the form \((a,\penalty300 b,\penalty300 c)=(1,\penalty300 1,\penalty300 1)\). Having ruled out the two values \(l=0\) and \(l=1\) already dealt with, we must first choose \(l\) among the values 2, 3, \(\cdots\), \(p-1\), once again excluding any solutions of the congruence that follows from \Go{en-eq-944-12}{(12)},
\[\EqKey{en-eq-947-16}l^{2}-l+1\equiv 0 \pmod{p}.\tag{16}\]
Then we get two solutions, which we distinguish by the symbols \(l'\) and \(l''\).
\[\begin{array}{llllll} x_0=1, & y_0=1, & \gamma=p, & \alpha=l, & l'\equiv 1-l^{-1} \pmod{p}, & \delta=1-l', \\ x_0=-1, & y_0=1, & \gamma=p, & \alpha=l-1, & l''\equiv(1-l)^{-1} \pmod{p}, & \delta=-l'', \end{array}\]
In both cases \(\beta\) works out to be an integer. The numbers \(l'\) and \(l''\), too, are congruent to neither 0 nor \(1 \pmod{p}\), and no two of the three numbers \(l\), \(l'\), \(l''\) are congruent, since \(l\) is not a solution of congruence \Go{en-eq-947-16}{(16)}. Finally in the case \(D=-4\) we again use the form \((a,\penalty300 b,\penalty300 c)=(1,\penalty300 0,\penalty300 1)\) and find as the only solution
\[\begin{gathered} x_0=0,\quad y_0=1,\quad \gamma=p,\quad \alpha=l,\quad l'\equiv-l^{-1},\quad \delta=-l', \\ \beta p=-ll'-1\equiv 0 \pmod{p}, \end{gathered}\]
which is again easy to interpret in detail. We thus have the general theorem: \emph{The primitive forms in} \Go{en-eq-944-11}{(11)}\emph{, whose number we have already found to be \((p-(D,p))\), are equivalent in threes for \(D=-3\) and in pairs for \(D=-4\), while for \(D<-4\) they are all inequivalent.}

This brings us back to the meaning of the factor \(\lambda\) in equation \Go{en-eq-940-1}{(1)}, and we can now supplement the development at the beginning of this section with the following theorem: \emph{The \(h(D')\) class invariants \(j_{\mathfrak{F}'}\) of discriminant \(D'\) form \(h(D)\) systems of \(\lambda(p-(D,p))\) invariants each, in one-to-one correspondence with the \(h(D)\) invariants \(j_{\mathfrak{F}}\) of discriminant \(D\), such that each \(j_{\mathfrak{F}}\) can be expressed rationally with rational coefficients in terms of each of the \(\lambda(p-(D,p))\) invariants \(j_{\mathfrak{F}'}\) of the corresponding system.}

In particular, if \(D\) is odd and \(p=2\), equation \Go{en-eq-940-1}{(1)} reads
\[h(4D)=\lambda\left(2-(-1)^{\frac{D^{2}-1}{8}}\right)h(D).\]
Thus for \(D=-3\) and in all cases \(D\equiv 1 \pmod{8}\) we have \(h(4D)=h(D)\), whereas for \(D\equiv 5 \pmod{8}\), apart from the case \(D=-3\), we have the equation \(h(4D)=3h(D)\). By the preceding theorem, each invariant \(j_{\mathfrak{F}}\) can be expressed rationally with rational coefficients in terms of the corresponding invariant \(j_{\mathfrak{F}'}\) or each of the three corresponding class invariants \(j_{\mathfrak{F}'}\), as the case may be. Setting aside the case \NFolio{FR3}{370}\(D=-3\), where we have simply \(h(-3)=h(-12)=1\), we get from the degrees of the class fields the theorem: \emph{For odd \(D<-3\), the class field \(\mathfrak{K}_{4D}\) of discriminant \(4D\) is the field \(\mathfrak{K}_D\) of discriminant \(D\) if \(D\equiv 1 \pmod{8}\). But if \(D\equiv 5 \pmod{8}\), then \(\mathfrak{K}_D\) is a proper divisor of the class field \(\mathfrak{K}_{4D}\) of discriminant \(4D\).}

By \Go{en-f-FR3-289}{pp. 289} ff., since \(D\) is odd and \(4D\equiv 4 \pmod{16}\), there are exactly as many genera for discriminant \(4D\) as for discriminant \(D\). If as above we represent each class of discriminant \(D\) by \((a,b,c)\), then in the case \(D\equiv 5 \pmod{8}\) the three corresponding classes of discriminant \(4D\) can be represented, by \Go{en-eq-944-11}{(11)}, by the three forms
\[(a,2b,4c),\quad (4a,2b,c),\quad (4a,-4a+2b,a-b+c).\]
By \Go{en-f-FR3-287}{pp. 287} ff., the total characters of these three forms are the same and equal to the total character of \((a,b,c)\). The \(2^{\lambda-1}\) genera\Fn{It hardly needs saying that \(\lambda\) is used here with a meaning different from that in \Go{en-eq-940-1}{(1)}.} for \(D'=4D\) are in one-to-one correspondence with the \(2^{\lambda-1}\) genera for \(D\). The three classes \(\mathfrak{F}'\) corresponding to \(\mathfrak{F}\) belong to the genus that corresponds to that of \(\mathfrak{F}\). The number of classes in each genus for \(4\mathrm{D}\) is of course three times the number of classes in each genus for \(D\).

In the case \(D\equiv 1 \pmod{8}\), each of the class equations \(H_D(j)=0\) and \(H_{4D}(j)=0\) is a ``total resolvent equation'' (cf. \GoV{I}{en-f-FR1-382}{I, 382}) of the other, so that algebraically either can be replaced by the other, for instance \(H_D(j)=0\) by \(H_{4D}(j)=0\). For \(D\equiv 5 \pmod{8}\), however, \(H_D(j)=0\) is only a ``partial resolvent equation'' of \(H_{4D}(j)=0\). \emph{But even in the case \(D\equiv 5 \pmod{8}\), if we can split the equation \(H_{4D}(j)=0\) into \(2^{\lambda-1}\) equations after adjoining the necessary square roots, with the same adjunctions we can split \(H_D(j)=0\) into just as many equations.} For the one common root \(j_{\mathfrak{F}}\) of equations \Go{en-eq-942-8}{(8)} we have the expression mentioned several times already,
\[j_{\mathfrak{F}}=R(j_{\mathfrak{F}'}).\tag{17}\]
As \(j_{\mathfrak{F}'}\) ranges over all the invariants of one genus, \(j_{\mathfrak{F}}\) ranges over the invariants of the corresponding genus (with each \(j_{\mathfrak{F}}\) always coming from three \(j_{\mathfrak{F}'}\)). The symmetric functions of these \(j_{\mathfrak{F}}\) thus belong to the very field that contains the coefficients of the factor equation belonging to the genus of the \(j_{\mathfrak{F}'}\). This allows us to restrict ourselves to \emph{even} discriminants in the more detailed study of the splitting of the class equation according to genera. The square roots to be adjoined for odd \(D\) are always exactly the same as for \(4D\).

\NFolio{FR3}{371}\Head{\SecKey{2.4-s13}\HeadMark{2.4-h952}{§ 13. Splitting of the Class Equation According to Genera}§ 13. Splitting of the Class Equation According to Genera.}
At the end of his major 1884 paper ``Zur Theorie der elliptischen Funktionen,''\Fn{Acta mathem., vol. 6, pp. 329 ff.} \Sp{Weber} worked out in more detail the splitting of the class equation according to genera, which we already established at the end of the section before last. The following account follows \Sp{Weber}'s line of thought. Using modular \emph{forms} may yield a few simplifications.

In the theory of transformations of elliptic functions, we arrive at the simplest of the so-called ``multiplier equations'' by applying the transformation of degree \(s\), not to the modular form \(\Delta(\omega_1,\omega_2)\) (as above in \Go{en-2.4-s8}{§ 8}, \Go{en-f-FR3-339}{pp. 339} ff.), but to certain roots of it, namely
\[\sqrt[8]{\Delta(\omega_1,\omega_2)},\quad \sqrt[12]{\Delta(\omega_1,\omega_2)},\quad \sqrt[24]{\Delta(\omega_1,\omega_2)}.\]
To keep to the eighth root of \(\Delta\), the only one that will concern us further, this is based on the relation between that root and the so-called ``division values'' \(\wp_{\lambda\mu}'\) of the \Sp{Weierstrass} \(\wp'\) function.\Fn{For every pair of residues \(\lambda\), \(\mu\mon{s}\), the expression
\[\wp_{\lambda\mu}'=\wp'\left(\frac{\lambda\omega_1+\mu\omega_2}{s}\middle|\omega_1,\omega_2\right)\]
gives important integral modular forms of level \(s\). For the details of their theory see ``E. F.'' II, 244.} For every \emph{odd} degree of transformation \(s\), the following equation is proved in ``E. F.'' II, 299.
\[\prod_{\mu=1}^{\frac{s-1}{2}}\wp_{0\mu}'\cdot\sqrt[8]{\frac{\Delta\left(\omega_1,\frac{\omega_2}{s}\right)}{\Delta(\omega_1,\omega_2)^{s}}}=(-1)^{\frac{s-1}{2}}.\]
Thus the eighth root on the left is a single-valued modular form of level \(s\) (like the \(\wp'\) product). Its behavior under the group \(\mathfrak{G}\) follows directly from that of the \(\wp'\) product, which is not difficult to establish. The calculation is carried out in ``E. F.'' II, 301 ff. and shows that under a substitution in the homogeneous group \(\mathfrak{G}\) satisfying the congruence \(\gamma\equiv 0 \pmod{s}\), the eighth root in question goes into itself multiplied by the \Sp{Legendre--Jacobi} symbol \(\left(\frac{\delta}{s}\right)\). If \(s\) is an \emph{odd square}, then \(\left(\frac{\delta}{s}\right)=1\) and we have \(s\equiv 1 \pmod{8}\). Along with the eighth root in question, the expression\Fn{To account for the denominator \(s\sqrt{s}\), recall that \(\Delta\) is homogeneous of dimension \(-12\) in \(\omega_1\) and \(\omega_2\).}
\[\EqKey{en-eq-954-1}\frac{\Delta(\omega_1,\omega_2)^{\frac{s-1}{8}}}{s\sqrt{s}}\sqrt[8]{\frac{\Delta\left(\omega_1,\frac{\omega_2}{s}\right)}{\Delta(\omega_1,\omega_2)^{s}}}=\sqrt[8]{\frac{\Delta(s\omega_1,\omega_2)}{\Delta(\omega_1,\omega_2)}}\tag{1}\]
\NFolio{FR3}{372}is therefore unchanged under every substitution with \(\gamma\equiv 0 \pmod{s}\) and depends only on the ratio \(\omega=\omega_1:\omega_2\). Thus we have here a modular function belonging to the transformation group \(\mathfrak{T}\) of level \(s\).

We are to write the \(\psi(s)\) functions conjugate to \Go{en-eq-954-1}{(1)} according to the representatives for proper transformation of degree \(s\),
\[\sqrt[8]{\frac{\Delta(a\omega_1+8b\omega_2,d\omega_2)}{\Delta(\omega_1,\omega_2)}},\quad ad=s,\quad 0\leqq b<d,\tag{2}\]
with \(a\), \(b\), and \(d\) used in their familiar sense.\Fn{Since \(s\) is odd, we can write \(8b\) here in place of the earlier coefficient \(b\). We thus get a ``system of representatives of level \(8\)'' to use in transforming a modular function of level \(8\). Cf. ``E. F.'' II, pp. 529 ff.} These \(\psi(s)\) conjugate modular functions of level \(s\) are finite and nonzero throughout the interior of the half-plane, so they are the solutions of an equation of degree \(\psi(s)\) with leading coefficient 1, a constant term identically equal to a constant, and polynomials in \(j(\omega)\) as its other coefficients.\Fn{Cf. the account of multiplier equations on \Go{en-f-FR3-339}{pp. 339} ff. The equation considered in the text is also called a ``multiplier equation.''}

As a function of the transformation polygon \(\mathbf{T}\), function \Go{en-eq-954-1}{(1)} can be expressed rationally in terms of the two functions \(v=j(s\omega)\) and \(u=j(\omega)\), which are themselves linked by the irreducible transformation equation \(F_s(v,u)=0\) of degree \(\psi(s)\). For this rational expression we use the calculations from \GoV{I}{en-f-FR1-362}{I, 362} and 365. If \(F_s'(v,u)\) is the derivative with respect to \(v\) of the left-hand side of transformation equation \(F_s(v,u)=0\), then for every \emph{odd square \(s\)} we get an expression for the integral algebraic function \Go{en-eq-954-1}{(1)} of \(j(\omega)\),
\[\EqKey{en-eq-956-3}\sqrt[8]{\frac{\Delta(s\omega_1,\omega_2)}{\Delta(\omega_1,\omega_2)}}=\frac{G(j(s\omega),j(\omega))}{F_s'(j(s\omega),j(\omega))},\tag{3}\]
where the numerator on the right is of degree \((\psi(s)-1)\) in \(j(s\omega)\) with coefficients that are polynomials in \(j(\omega)\). These coefficients are uniquely determined because the transformation equation is irreducible. We determine the numerical coefficients in the numerator on the right in \Go{en-eq-956-3}{(3)} by using series in powers of \(q^{2}\). For the left-hand side we have the series
\[\sqrt[8]{\frac{\Delta(s\omega_1,\omega_2)}{\Delta(\omega_1,\omega_2)}}=q^{2\frac{s-1}{8}}(1+3q^{2}+9q^{4}+22q^{6}+\cdots)\]
with integer coefficients, and we must multiply through by the denominator on the right in \Go{en-eq-956-3}{(3)}. By the principles developed on \Go{en-f-FR3-319}{p. 319} we find that the numerical coefficients on the right in \Go{en-eq-956-3}{(3)} are rational. \NFolio{FR3}{373}Furthermore, equation \Go{en-eq-956-3}{(3)} comes first in the system of \(\psi(s)\) conjugate equations
\[\EqKey{en-eq-956-4}\sqrt[8]{\frac{\Delta(a\omega_1+8b\omega_2,d\omega_2)}{\Delta(\omega_1,\omega_2)}}=\frac{G\left[j\left(\frac{a\omega+8b}{d}\right),j(\omega)\right]}{F_s'\left[j\left(\frac{a\omega+8b}{d}\right),j(\omega)\right]}.\tag{4}\]

Whereas up to now \(j(\omega)\) was allowed to vary freely, from now on we substitute for \(j(\omega)\) any class invariant \(j_{\mathfrak{F}}\) of discriminant \(D\). To do so we write
\[j_{\mathfrak{F}}=j(\omega),\quad \omega=\frac{-B+i\sqrt{|D|}}{2A},\tag{5}\]
where \(\omega\) is the zero of the primitive positive definite form \((A,B,C)\) of discriminant \(D=B^{2}-4AC\). We can choose it from the class \(\mathfrak{F}\) so that \(A\) is coprime to \(2sD\). We then ask the question: \emph{How many and which of the \(\psi(s)\) numbers}
\[\EqKey{en-eq-957-6}j\left(\frac{a\omega+8b}{d}\right),\quad \omega=\frac{-B+i\sqrt{|D|}}{2A}\tag{6}\]
\emph{, that is, of the \(\psi(s)\) roots of the equation \(F_s(v,j_{\mathfrak{F}})=0\), equal \(j_{\mathfrak{F}}\)?}

The number \Go{en-eq-957-6}{(6)} equals \(j(\omega)\) if and only if there is a substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) in \(\mathfrak{G}\) that satisfies
\[\frac{a\omega+8b}{d}=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}.\]
Since \(\gamma\) clearly cannot be zero,\Fn{Note that for \(a=d=\sqrt{s}\) the choice \(b=0\) is ruled out, since it would not give a proper transformation of degree \(s\).} choose \(\gamma>0\). Since the equation
\[a\gamma\omega^{2}+(a\delta+8b\gamma-d\alpha)\omega+(8b\delta-d\beta)=0\]
must again give the zero \(\omega\) of the positive definite primitive form \((A,B,C)\), the three equations
\[\EqKey{en-eq-958-7}a\gamma=Ay,\quad a\delta+8b\gamma-d\alpha=By,\quad 8b\delta-d\beta=Cy\tag{7}\]
must hold, where \(y\) is a positive integer. If we define a second integer \(x\) by
\[-a\delta+8b\gamma-d\alpha=x,\tag{8}\]
we find
\[\EqKey{en-eq-958-9}8b\gamma-d\alpha=\frac{By+x}{2},\quad a\delta=\frac{By-x}{2}.\tag{9}\]
From \Go{en-eq-958-7}{(7)} and \Go{en-eq-958-9}{(9)} we get
\[4ACy^{2}=32ab\gamma\delta-4s\beta\gamma,\quad B^{2}y^{2}-x^{2}=32ab\gamma\delta-4s\alpha\delta.\]
Subtracting the second equation from the first and using \(\alpha\delta-\beta\gamma=1\), we then get
\[\EqKey{en-eq-958-10}x^{2}-Dy^{2}=4s.\tag{10}\]

\NFolio{FR3}{374}The odd number \(a\) divides \(s\) and is thus coprime to \(A\). By the first equation in \Go{en-eq-958-7}{(7)} it divides \(y\), so by the second equation in \Go{en-eq-958-9}{(9)} it also divides \(x\). By \Go{en-eq-958-10}{(10)}, \(s=ad\) is thus divisible by \(a^{2}\), and hence \(d\) by \(a\). By the last equation in \Go{en-eq-958-7}{(7)} and the first in \Go{en-eq-958-9}{(9)}, \(8b\delta\) and \(8b\gamma\) are also divisible by the odd number \(a\). Since \(\gamma\) and \(\delta\) are coprime, that number divides \(b\) as well. As we work only with proper transformations of degree \(s\), necessarily \(a=1\) and \(d=s\), and \(b\) remains to be determined.

Substituting the values \(a=1\) and \(d=s\) in \Go{en-eq-958-7}{(7)} ff., we calculate the coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) of the substitution as
\[\EqKey{en-eq-960-11}\left\{\begin{aligned} \alpha&=\frac{1}{s}\left(8bAy-\frac{By+x}{2}\right),\quad \delta=\frac{By-x}{2}, \\ \beta&=\frac{1}{s}\left(-Cy+8b\frac{By-x}{2}\right),\quad \gamma=Ay. \end{aligned}\right.\tag{11}\]
The equations for \(\gamma\) and \(\delta\) show that \(x\) and \(y\) cannot have any common odd divisor greater than 1, since it would also divide both \(\gamma\) and \(\delta\). Nor can \(x\) and \(y\) both be divisible by 4, for then \(\gamma\) and \(\delta\) would both be even. But \(x\) and \(y\) may have greatest common divisor 2. Then \(\gamma\) is even, and from \Go{en-eq-958-10}{(10)}, since \(s\) is odd, we find
\[s=\left(\frac{x}{2}\right)^{2}-B^{2}\left(\frac{y}{2}\right)^{2}+4AC\left(\frac{y}{2}\right)^{2}\equiv\frac{x-By}{2}\equiv 1 \pmod{2},\]
so \(\delta\) comes out odd. Note also that the congruence \(x\equiv By \pmod{2}\) follows from \Go{en-eq-958-10}{(10)} in all cases. For \(\alpha\) to be an integer, \(b\) must satisfy the congruence
\[\EqKey{en-eq-960-12}8bAy\equiv\frac{By+x}{2} \pmod{s}.\tag{12}\]
Since \(8Ay\) is coprime to \(s\),\Fn{A common divisor of \(y\) and the odd number \(s\) would also divide \(x\) [cf. \Go{en-eq-958-10}{(10)}].} there is one and only one suitable number \(b\) with respect to the modulus \(s=d\). Multiplying the last congruence by \(\frac{1}{2}(By-x)\), we get from \Go{en-eq-958-10}{(10)} and the equation \(B^{2}-4AC=D\) that
\[8bAy\frac{By-x}{2}\equiv ACy^{2} \pmod{s},\]
and since \(Ay\) is coprime to \(s\), \(\beta\) finally comes out integral as well. Then by \Go{en-eq-958-10}{(10)}, the integers \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) calculated this way satisfy the condition \(\alpha\delta-\beta\gamma=1\). We record the theorem: \emph{Each solution of} \Go{en-eq-958-10}{(10)} \emph{in integers \(x\) and \(y>0\) uniquely determines one and only one representative, namely the one with \(a=1\), \(d=s\), and the value of \(b\) to be computed from} \Go{en-eq-960-12}{(12)}\emph{, for which the number} \Go{en-eq-957-6}{(6)} \emph{equals the class invariant \(j_{\mathfrak{F}}\).}

\NFolio{FR3}{375}We can further prove \emph{that if we exclude the cases \(D=-3\) and \(D=-4\) as elementary,}\Fn{For in both cases \(h(D)=1\).} \emph{two distinct solutions \(x\), \(y\) and \(x'\), \(y'\) of equation} \Go{en-eq-958-10}{(10)} \emph{of the kind specified always yield two distinct representatives.} First the substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) is determined by \(b\), since there are no two distinct substitutions for which
\[\frac{\omega+8b}{s}=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}=\frac{\alpha'\omega+\beta'}{\gamma'\omega+\delta'}\]
holds. Otherwise \(\omega\) would have to be a fixed point of a substitution other than 1 in the modular group \(\mathfrak{G}\) and thus equivalent to \(\frac{-1+i\sqrt{3}}{2}\) or \(i\), which would lead to \(D=-3\) or \(D=-4\), respectively. But when \(\gamma\) and \(\delta\) are determined, \(x\) and \(y\) are then uniquely determined by \(b\) through \Go{en-eq-960-11}{(11)}. This gives the theorem: \emph{If we substitute any class invariant \(j_{\mathfrak{F}}\) of discriminant \(D\) for \(u\) in transformation equation \(F_s(v,u)=0\), then the number of solutions of the equation that equal \(j_{\mathfrak{F}}\) is exactly the number of solutions of equation} \Go{en-eq-958-10}{(10)} \emph{in integers \(x\) and \(y>0\) with no common divisor greater than 2.}

We call the number of these solutions \(\nu\). Among the roots \(v_1\), \(v_2\), \(\cdots\), \(v_{\psi}\) of transformation equation \(F_s(v,u)=0\), we put first the \(\nu\) that equal \(u\) for our particular \(\omega\). Thus for this \(\omega\) the roots \(v_1\), \(v_2\), \(\cdots\), \(v_{\nu}\) all equal each other and \(u=j_{\mathfrak{F}}\), while none of the remaining \((\psi-\nu)\) roots \(v_{\nu+1}\), \(\cdots\), \(v_{\psi}\) equals \(u\). Since there is hardly any danger of confusion with the functions \(M\) in \Go{en-2.4-s8}{§ 8} (\Go{en-f-FR3-339}{pp. 339} ff.), we denote by \(M_1\), \(M_2\), \(\cdots\), \(M_{\psi}\) the eighth roots \Go{en-eq-956-4}{(4)} corresponding to the \(\psi(s)\) proper transformations of degree \(s\), ordering the \(M\) to match \(v_1\), \(v_2\), \(\cdots\), \(v_{\psi}\). If \(\nu=1\), then for the particular \(\omega\), \Go{en-eq-956-4}{(4)} gives
\[\EqKey{en-eq-962-13}M_1=\frac{G(v,u)}{F_s'(v,u)}\tag{13}\]
with a nonvanishing denominator, since \(v_1\) is a \emph{simple} root of the transformation equation. \emph{Thus in this case we find a rational expression for \(M_1\) in terms of \(v_1=u=j_{\mathfrak{F}}\) with rational coefficients.}

But this expression works only in the case \(\nu=1\), since for \(\nu>1\) the denominator in \Go{en-eq-962-13}{(13)} vanishes, and so (because all \(M\) are finite and nonzero for our particular \(\omega\)) the numerator then has to vanish too. In this case, however, we can prove \emph{that the elementary symmetric functions of the first \(\nu\) values \(M_1\), \(M_2\), \(\cdots\), \(M_{\nu}\) can be expressed rationally in terms of \(u=j_{\mathfrak{F}}\) with rational coefficients.} For this we use the following argument. Following \GoV{I}{en-f-FR1-96}{I, 96} and 378 ff., form a symmetric polynomial with integer coefficients,
\[\EqKey{en-eq-963-14}\zeta=\zeta(v_1,v_2,\cdots,v_{\nu}),\tag{14}\]
\NFolio{FR3}{376}in the first \(\nu\) roots \(v_1\), \(v_2\), \(\cdots\), \(v_{\nu}\), whose value (for the particular \(\omega\)) always changes if we apply to the complete set \(v_1\), \(v_2\), \(\cdots\), \(v_{\psi}\) a permutation that does \emph{not} permute the first \(\nu\) \(v\) among themselves. This function is unchanged under all \(\nu!(\psi-\nu)!\) permutations that only permute \(v_1\), \(v_2\), \(\cdots\), \(v_{\nu}\) among themselves and \(v_{\nu+1}\), \(\cdots\), \(v_{\psi}\) among themselves. In \(\zeta\) we thus have a ``\(\tau\)-valued function,'' where
\[\tau=\frac{\psi!}{\nu!(\psi-\nu)!}=\binom{\psi}{\nu},\]
and the \(\tau\) values \(\zeta_1=\zeta\), \(\zeta_2\), \(\zeta_3\), \(\cdots\), \(\zeta_{\tau}\) are the roots of an equation \(\Psi(z,u)=0\) of degree \(\tau\) in \(z\) whose coefficients are polynomials in \(u\) with integer coefficients. For the first root \(\zeta\) we certainly have \(\Psi'(\zeta,u)\neq 0\), where \(\Psi'\) denotes the derivative of \(\Psi(z,u)\) with respect to \(z\). We now denote by \(S\) any one of the elementary symmetric functions of the first \(\nu\) values \(M_1\), \(M_2\), \(\cdots\), \(M_{\nu}\). Under all \(\psi!\) permutations we then likewise have \(\tau\) values \(S_1=S\), \(S_2\), \(S_3\), \(\cdots\), \(S_{\tau}\), uniquely assigned to \(\zeta_1\), \(\zeta_2\), \(\cdots\), \(\zeta_{\tau}\). In the familiar way (cf. \GoV{I}{en-f-FR1-362}{I, 362}) we set up the equation
\[\Psi(z,u)\cdot\sum_{k=1}^{\tau}\frac{S_k}{z-\zeta_k}=X(z,u),\]
where the right-hand side is a polynomial in \(z\) and \(u\) with integer coefficients. Letting \(\lim z=\zeta\), we get
\[S=\frac{X(\zeta,u)}{\Psi'(\zeta,u)},\tag{15}\]
which proves the assertion. For the denominator does not vanish, and by \Go{en-eq-963-14}{(14)} \(\zeta\) is itself a polynomial with integer coefficients in \(v_1=v_2=\cdots=v_{\nu}=u=j_{\mathfrak{F}}\).

The theorem just proved allows us to combine the two cases \(\nu=1\) and \(\nu>1\). In both cases for our particular \(\omega\) we recognize \(M_1\), \(M_2\), \(\cdots\), \(M_{\nu}\) as the roots of an equation of degree \(\nu\),
\[\EqKey{en-eq-964-16}\Phi(M,u)=0,\tag{16}\]
formed rationally in \(u\) with rational coefficients. By introducing a factor we can also arrange for \(\Phi\) to be polynomial in \(u\) with integer coefficients. If we keep in mind that \(u\) satisfies the class equation
\[H_D(u)=0,\tag{17}\]
we can also replace \(\Phi(M,u)\) by the greatest common divisor of this function of \(u\) and \(H_D(u)\). From now on, by \Go{en-eq-964-16}{(16)} we mean the equation between \(M\) and \(u\) that we get in this way and which then forms a component of the class equation.

We can now compute the values \(M\) directly. Taking \(\sqrt{s}\) positive and setting \(\sqrt{s\omega_2}=\sqrt{s}\sqrt{\omega_2}\), we first have
\[\EqKey{en-eq-965-18}\sqrt{s}M=\frac{\sqrt{s\omega_2}\sqrt[8]{\Delta(\omega_1+8b\omega_2,s\omega_2)}}{\sqrt{\omega_2}\sqrt[8]{\Delta(\omega_1,\omega_2)}}.\tag{18}\]
\NFolio{FR3}{377}Note that \(\sqrt{s}\) is rational. In keeping with the value given in \Go{en-eq-957-6}{(6)} we write
\[\omega_1=-B+i\sqrt{|D|},\quad \omega_2=2A,\tag{19}\]
taking the square root positive. Then for \(b\), \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) corresponding to each solution of equation \Go{en-eq-958-10}{(10)} we have
\[\frac{\omega_1+8b\omega_2}{s\omega_2}=\frac{\alpha\omega_1+\beta\omega_2}{\gamma\omega_1+\delta\omega_2},\]
from which, on introducing a factor of proportionality \(\mu\), we derive the two equations
\[\EqKey{en-eq-965-20}\omega_1+8b\omega_2=\mu(\alpha\omega_1+\beta\omega_2),\quad s\omega_2=\mu(\gamma\omega_1+\delta\omega_2).\tag{20}\]
Since \(\sqrt{\omega_2}\sqrt[8]{\Delta}\) is a single-valued modular form of dimension \((-1)\), it follows from \Go{en-eq-965-18}{(18)} and \Go{en-eq-965-20}{(20)} that
\[\EqKey{en-eq-965-21}\mu\sqrt{s}M=\frac{\sqrt{\gamma\omega_1+\delta\omega_2}\sqrt[8]{\Delta(\alpha\omega_1+\beta\omega_2,\gamma\omega_1+\delta\omega_2)}}{\sqrt{\omega_2}\sqrt[8]{\Delta(\omega_1,\omega_2)}}.\tag{21}\]

The behavior of the single-valued function \(\sqrt{\omega_2}\sqrt[8]{\Delta}\) under substitutions of the homogeneous modular group has long been known. The question is to determine the eighth root of unity that occurs in the linear transformation of the \(\vartheta_1\) function. We can express it with the help of the \Sp{Legendre--Jacobi} symbol.\Fn{All the details of this theory are developed in ``E. F.'' I, 483 ff.} This root of unity is particularly easy to express when \(\beta\equiv\gamma\equiv 0 \pmod{2}\).\Fn{Cf. the formula in ``E. F.'' I, 490 (bottom), and note that the number \(\gamma\) in the text here is positive, which matters when passing from the symbol \((\gamma,\delta)\) to the \Sp{Legendre--Jacobi} symbol \(\left(\frac{\gamma}{\delta}\right)\).} By means of the transformation \(\omega'=\frac{-1}{\omega}\) we can then also find, without much difficulty, the behavior of the \(\vartheta_1\) function under a transformation with \(\alpha\equiv\delta\equiv 0 \pmod{2}\). But we can restrict ourselves to these two cases provided we always choose the quadratic form suitably from its class \(\mathfrak{F}\).

In this last respect, note that by the discussion on \Go{en-f-FR3-370}{p. 370} we need now admit only even discriminants \(D\), since for odd \(D\) the theorems on the splitting of the class equation that we derive for \(D'=4D\) carry over at once to \(D\). For \(D\equiv 0 \pmod{4}\), both \(B\) and \(x\) are even. If \(y\) is even, then by \Go{en-eq-960-11}{(11)} we have the congruence \(\beta\equiv\gamma\equiv 0\equiv 0 \pmod{2}\). If, however, we have a solution of equation \Go{en-eq-958-10}{(10)} with odd \(y\), choose the form \((A,B,C)\) so that \(\frac{B}{2}\equiv\frac{x}{2} \pmod{2}\). Then \NFolio{FR3}{378}\(\alpha\equiv\delta\equiv 0 \pmod{2}\) follows.\Fn{Of the two equivalent quadratic forms \((A,B,C)\) and \((A,2A+B,A+B+C)\), one always meets this requirement.} In the first case \(y\equiv 0 \pmod{2}\), we can use the cited formula for transforming the \(\vartheta_1\) function in ``E. F.'' I, 490 (bottom) directly to compute the quotient on the right in \Go{en-eq-965-21}{(21)}. In the case \(y\equiv 1 \pmod{2}\), we must derive from that formula the corresponding formula for the linear transformation of the \(\vartheta_1\) function by means of the first formula (4) in ``E. F.'' I, 482. For the quotient on the right in \Go{en-eq-965-21}{(21)}, and thus for \(\mu\sqrt{s}M\), we find in the two cases the values
\[\EqKey{en-eq-967-22}\left\{\begin{aligned} \mu\sqrt{s}M&=\left(\frac{\gamma}{\delta}\right)i^{-\frac{\delta-1}{2}}e^{\frac{\pi i}{4}(\alpha\beta-\gamma\delta)}\sqrt{\gamma\omega+\delta}, \\ \mu\sqrt{s}M&=-\left(\frac{\delta}{\gamma}\right)i^{\frac{\gamma+1}{2}}e^{-\frac{\pi i}{4}(\alpha\beta-\gamma\delta+1)}\sqrt{\gamma\omega+\delta}, \end{aligned}\right.\tag{22}\]
according as \(y\equiv 0\) or \(\equiv 1 \pmod{2}\). Here the square root on the right is to be taken with a \emph{positive} real part. If we substitute for \(\gamma\), \(\delta\), and \(\omega\) their values in \Go{en-eq-960-11}{(11)} and \Go{en-eq-957-6}{(6)}, then by \Go{en-eq-965-20}{(20)} it follows that
\[\gamma\omega+\delta=\frac{-x+y\sqrt{D}}{2},\quad s=\mu(\gamma\omega+\delta)=\mu\frac{-x+y\sqrt{D}}{2}.\]
Multiplying \Go{en-eq-967-22}{(22)} by \((\gamma\omega+\delta)\) then gives, in the two cases \(y\equiv 0\) and \(y\equiv 1 \pmod{2}\), respectively,
\[\EqKey{en-eq-967-23}\left\{\begin{aligned} s\sqrt{s}M&=\left(\frac{\gamma}{\delta}\right)i^{-\frac{\delta-1}{2}}e^{\frac{\pi i}{4}(\alpha\beta-\gamma\delta)}\frac{-x+y\sqrt{D}}{2}\sqrt{\frac{-x+y\sqrt{D}}{2}}, \\ s\sqrt{s}M&=-\left(\frac{\delta}{\gamma}\right)i^{\frac{\gamma+1}{2}}e^{-\frac{\pi i}{4}(\alpha\beta-\gamma\delta+1)}\frac{-x+y\sqrt{D}}{2}\sqrt{\frac{-x+y\sqrt{D}}{2}}. \end{aligned}\right.\tag{23}\]
In keeping with the convention for \(\sqrt{\gamma\omega+\delta}\), the square root in the final factor is to be taken with a \emph{positive} real part.

For the developments to come, we must ask whether two of the \(\nu\) values \(M\), namely \(M\) and \(M'\) belonging to distinct solutions \(x\), \(y\) and \(x'\), \(y'\) of equation \Go{en-eq-958-10}{(10)}, can differ by a factor that is an eighth root of unity. Then the two values \((-x+y\sqrt{D})\) and \((-x'+y'\sqrt{D})\) would have to be equal up to a factor \(\eta\) that is a \(12\)th root of unity.
\[\EqKey{en-eq-968-24}-x'+y'\sqrt{D}=\eta(-x+y\sqrt{D}),\quad \eta^{12}=1.\tag{24}\]

Since all \(y\) are positive and the solutions \(x\), \(y\) and \(x'\), \(y'\) are to be distinct, neither \(\eta=-1\) nor \(\eta=+1\) will do. Further, since by \Go{en-eq-968-24}{(24)} \(\eta\) cannot belong to a biquadratic number field, we are restricted to the following six possibilities.
\[\eta=\frac{-1\pm i\sqrt{3}}{2},\quad \eta=\frac{1\pm i\sqrt{3}}{2},\quad \eta=\pm i.\]
\NFolio{FR3}{379}Since \(y'\neq\eta y\) always holds for these \(\eta\), \(\sqrt{D}\) belongs to the field \((\mathfrak{R},\eta)\). Thus for the first four \(\eta\) we must set the discriminant \(D=-3n^{2}\), whereas for the last two \(\eta\) we can allow only \(D=-4n^{2}\), with \(n\) a positive integer.

In the case \(D=-3n^{2}\), equation \Go{en-eq-968-24}{(24)} gives
\[\begin{aligned} -2x'&=x\mp 3ny,\quad 2ny'=\mp x-ny,\quad \left(\eta=\frac{-1\pm i\sqrt{3}}{2}\right), \\ -2x'&=-x\mp 3ny,\quad 2ny'=\mp x+ny,\quad \left(\eta=\frac{1\pm i\sqrt{3}}{2}\right). \end{aligned}\]
Combining the two equations suitably in each case, we deduce
\[\mp n(xy'-x'y)=2s.\]
Now if \(D\) and hence \(n\) were even, then by \Go{en-eq-958-10}{(10)}, \(x\) and \(x'\) would also be even, so the left-hand side of the last equation would be divisible by 4. This contradicts the right-hand side, which is twice an odd number. Thus \(D\) is odd, so we need not pursue this case any further.

The only possibility left is \(\eta=\pm i\), \(D=-4n^{2}\), for which equation \Go{en-eq-968-24}{(24)} leads to
\[x'=\pm 2ny,\quad 2ny'=\mp x.\]
With the help of \Go{en-eq-958-10}{(10)} we prove the equation
\[s=n^{2}(y^{2}+y'^{2})=\left(\frac{x}{2}\right)^{2}+\left(\frac{x'}{2}\right)^{2}\]
and deduce
\[n\equiv 1,\quad \frac{x'}{2}\not\equiv\frac{x}{2},\quad y'\not\equiv y,\quad \frac{x}{2}\equiv y',\quad \frac{x'}{2}\equiv y \pmod{2}.\]
The two solutions \(x\), \(y\) and \(x'\), \(y'\) determine each other. They give \(M'^{8}=M^{8}\), and from equations \Go{en-eq-967-23}{(23)} we find that the two fourth powers \(M'^{4}\) and \(M^{4}\) are also equal.\Fn{This result of my calculation contradicts the statements of \Sp{Weber}, the founder of the theory developed in the text. It should be noted here that an error slipped into \Sp{Weber}'s first account (Acta mathem., vol. 6, pp. 408 ff.) and that \Sp{Weber} himself later noticed it. But there is also a slip in \Sp{Weber}'s last account (cf. his Algebra, 2nd ed., vol. 3, p. 511). Using the notation and formulas of the present text, I can put it as follows. By an erroneous use of equation \Go{en-eq-958-10}{(10)}, \Sp{Weber} concludes that both \(y\) and \(y'\) are even, and in computing \(M^{4}\) and \(M'^{4}\) he uses only the first equation in \Go{en-eq-967-23}{(23)}. This is incorrect, for since \(s\) is odd we have \(y'\not\equiv y \pmod{2}\). To be able to go on using \Sp{Weber}'s theorem, which we are about to state in the text, I therefore exclude from further consideration the case in which \(n\) divides \(\sqrt{s}\) and \(\frac{s}{n^{2}}\) can be represented as a sum of two squares.} Apart from this case, no two of the \(\nu\) values \(M\) ever have equal \NFolio{FR3}{380}eighth powers, and hence none ever have equal fourth powers. We have the theorem stated by \Sp{Weber}: \emph{If \(D\) is even and \(M\) is defined by} \Go{en-eq-967-23}{(23)}\emph{, then the component of the class equation}
\[\Phi(M,u)=0\tag{25}\]
\emph{has no root \(u\) in common with any of the three equations}
\[\Phi(-M,u)=0,\quad \Phi(iM,u)=0,\quad \Phi(-iM,u)=0\tag{26}\]
\emph{. Here, however, we must exclude the case in which \(-D\) is four times an odd square \(n^{2}\) and \(n\) divides \(\sqrt{s}\).}

We now put the arbitrary given even discriminant \(D\) in the form
\[D=-4lm,\tag{27}\]
where \(m\) is to be an odd positive divisor of \(D\) that is itself divisible by no prime square. Then
\[x=-2(4l-m),\quad y=4\]
is a solution of equation \Go{en-eq-958-10}{(10)} for which we will specialize the preceding calculations.\Fn{To examine the scope of the exceptional case, we write
\[D=-4n^{2},\quad n=p_1^{k_1}\cdot p_2^{k_2}\cdot p_3^{k_3}\cdots,\]
with \(p_1\), \(p_2\), \(p_3\), \(\cdots\) denoting distinct odd primes. Since \(m\) is to be divisible by no square of any of these numbers \(p\), \(l\) is always divisible by \(n\). The exceptional case therefore occurs if \(m\) is also divisible by \(n\). Thus all exponents \(k\) must be 1 and, in addition, \(m=p_1\cdot p_2\cdot p_3\cdots\) must hold. The choice
\[D=-4p_1^{2}\cdot p_2^{2}\cdot p_3^{2}\cdots,\quad l=m=p_1\cdot p_2\cdot p_3\cdots\]
is therefore excluded, while in all other cases the arguments in the text apply.} From \Go{en-eq-960-11}{(11)} it follows that
\[\begin{gathered} \delta=\frac{By-x}{2}=2B+4l-m, \\ \delta m=-D+2Bm-m^{2}=4AC-(B-m)^{2}, \\ \gamma=4A. \end{gathered}\]
We further find
\[\begin{gathered} \frac{-x+y\sqrt{D}}{2}=4l-m+4i\sqrt{lm}=(2\sqrt{l}+i\sqrt{m})^{2}, \\ \sqrt{\frac{-x+y\sqrt{D}}{2}}=2\sqrt{l}+i\sqrt{m} \end{gathered},\]
taking the roots of \(l\) and \(m\) positive. For the symbol \(\left(\frac{\gamma}{\delta}\right)\) we find first that
\[\left(\frac{\gamma}{\delta}\right)=\left(\frac{4A}{\delta}\right)=\left(\frac{A}{\delta}\right).\]
\NFolio{FR3}{381}Since \(A=\frac{1}{4}\gamma\) is coprime to \(\delta\) and to \(D\), and hence also to \(m\), while \(\delta m\equiv-(B-m)^{2}\) modulo \(A\), it follows that
\[\left(\frac{\delta m}{A}\right)=\left(\frac{-(B-m)^{2}}{A}\right)=\left(\frac{-1}{A}\right).\]
But \((B-m)\) is odd, so \(\delta m\equiv-1 \pmod{4}\). The law of reciprocity thus gives
\[\left(\frac{\delta m}{A}\right)=\left(\frac{-1}{A}\right)\left(\frac{A}{\delta m}\right),\]
and we deduce
\[\EqKey{en-eq-972-28}\left(\frac{A}{\delta m}\right)=1,\quad \left(\frac{A}{\delta}\right)=\left(\frac{A}{m}\right),\quad \left(\frac{\gamma}{\delta}\right)=\left(\frac{A}{m}\right).\tag{28}\]
To continue computing the root of unity on the right in \Go{en-eq-967-23}{(23)}, we start from the congruences [cf. \Go{en-eq-960-11}{(11)}]
\[\beta\equiv 4C,\quad \gamma\equiv 4 \pmod{8},\quad \alpha\equiv\delta\equiv 1 \pmod{2},\]
from which we get immediately
\[\EqKey{en-eq-972-29}e^{\frac{\pi i}{4}(\alpha\beta-\gamma\delta)}=(-1)^{C-1}.\tag{29}\]
Finally we have
\[\frac{\delta-1}{2}=B+2l-\frac{m+1}{2}.\]
Now from the equation
\[AC=\left(\frac{B}{2}\right)^{2}+lm\]
we get the congruences
\[C\equiv\frac{B}{2}+l \pmod{2},\quad B+2l\equiv 2C \pmod{4},\]
so
\[\begin{gathered} \frac{\delta-1}{2}\equiv 2C-\frac{m+1}{2} \pmod{4}, \\ i^{-\frac{\delta-1}{2}}=(-1)^{C}\cdot i^{\frac{m+1}{2}}. \end{gathered}\]
Combining this equation with the results \Go{en-eq-972-29}{(29)} and \Go{en-eq-972-28}{(28)} determines \(M\) by
\[(4l+m)^{3}M=-\left(\frac{A}{m}\right)i^{\frac{m+1}{2}}(2\sqrt{l}+i\sqrt{m})^{3},\]
for which we can also write
\[\EqKey{en-eq-972-30}(4l+m)^{3}M=-\left(\frac{A}{m}\right)(2i^{-\frac{m+1}{2}}\sqrt{l}+i^{-\frac{m-1}{2}}\sqrt{m})^{3}.\tag{30}\]

The occurrence of the denominator \((4l+m)^{3}\) in the expression for \(M\) makes no essential difference, since it is rational. If we prefer to work with an \NFolio{FR3}{382}\emph{algebraic integer}, we multiply equation \Go{en-eq-964-16}{(16)} by \((4l+m)^{3\nu}\) and immediately write \(M\) again in place of \((4l+m)^{3}M\) itself. We also take the resulting function to be written with integer coefficients that have no common divisor. If we now set
\[\EqKey{en-eq-973-31}\mathbf{M}=-(2i^{-\frac{m+1}{2}}\sqrt{l}+i^{-\frac{m-1}{2}}\sqrt{m})^{3},\tag{31}\]
we have arrived at the following result: \emph{Each class invariant \(u=j_{\mathfrak{F}}\) of discriminant \(D\) satisfies either the first or the second of the two equations}
\[\Phi(\mathbf{M},u)=0,\quad \Phi(-\mathbf{M},u)=0\tag{32}\]
\emph{, according as \(\left(\frac{A}{m}\right)\) equals \(+1\) or \(-1\). By the last theorem, these two equations have no root in common.} Hence the value of the symbol \(\left(\frac{A}{m}\right)\) depends only on the class, and we recognize in it a ``character'' of the class.

The invariants of ambiguous classes are real, and the invariants of opposite classes are complex conjugates. But since opposite classes always belong to the same genus, whenever equation \(\Phi(\mathbf{M},u)=0\) has a root \(u\) it also has the complex conjugate of \(u\) as a root. This equation necessarily has real coefficients, and its left-hand side can be written, with \(\overline{\mathbf{M}}\) denoting the conjugate of \(\mathbf{M}\), in the form
\[\Phi(\mathbf{M},u)=\frac{1}{2}(\Phi(\mathbf{M},u)+\Phi(\overline{\mathbf{M}},u)).\]
Now by \Go{en-eq-973-31}{(31)}, in the expression for \(\mathbf{M}\), the imaginary unit \(i\) occurs only in conjunction with \(\sqrt{l}\) or only with \(\sqrt{m}\), according as \(m\equiv 1\) or \(\equiv 3 \pmod{4}\). Thus in the first case \(\sqrt{l}\) drops out of the expression for \(\Phi(\mathbf{M},u)\), and likewise in the second case \(\sqrt{m}\) drops out. We thus have
\[\left\{\begin{aligned} \Phi(\mathbf{M},u)&=\Psi(\sqrt{m},u)\quad\text{for }m\equiv 1 \pmod{4}, \\ \Phi(\mathbf{M},u)&=\Psi(\sqrt{l},u)\quad\text{for }m\equiv 3 \pmod{4}, \end{aligned}\right.\tag{33}\]
where in both cases \(\Psi\) is a polynomial in its two arguments with integer coefficients. From this it follows further that
\[\left\{\begin{aligned} \Phi(-\mathbf{M},u)&=\Psi(-\sqrt{m},u)\quad\text{for }m\equiv 1 \pmod{4}, \\ \Phi(-\mathbf{M},u)&=\Psi(-\sqrt{l},u)\quad\text{for }m\equiv 3 \pmod{4}. \end{aligned}\right.\tag{34}\]

The equation \(\Phi(\mathbf{M},u)=0\) always occurs as a component of the class equation. It is satisfied, for example, by the invariant of the principal class. On the other hand, \(\Phi(-\mathbf{M},u)=0\) occurs as a component of the class equation \NFolio{FR3}{383}only if there are any classes with character \(\left(\frac{A}{m}\right)=-1\). \emph{If the character \(\left(\frac{A}{m}\right)=-1\) occurs, all \(h(D)\) classes fall into two systems of \(\frac{1}{2}h(D)\) classes each according to the character \(\left(\frac{A}{m}\right)\). Then on adjoining the real square root \(\sqrt{m}\) or \(\sqrt{l}\), as the case may be, the left-hand side of the class equation really does split into two real factors}
\[\left\{\begin{aligned} H_D(u)&=\Psi(\sqrt{m},u)\cdot\Psi(-\sqrt{m},u),\quad m\equiv 1 \pmod{4}, \\ H_D(u)&=\Psi(\sqrt{l},u)\cdot\Psi(-\sqrt{l},u),\quad m\equiv 3 \pmod{4}, \end{aligned}\right.\tag{35}\]
\emph{, which are of equal degree and thus have degree \(\frac{1}{2}h(D)\).} Since the class equation is irreducible, this splitting is impossible when \(m\equiv 3 \pmod{4}\) and at the same time \(l\) is a square, including the case \(l=1\). We conclude that then \emph{all} classes have character \(\left(\frac{A}{m}\right)=+1\) and that \(\Psi(\sqrt{l},u)\) is identical with \(H_D(u)\). This is also easy to confirm directly. For every first coefficient \(A\) of a form that is coprime to \(D\), we have
\[\left(\frac{D}{A}\right)=+1.\]
Setting \(D=-4lm\) with \(l\) a square gives
\[1=\left(\frac{-4lm}{A}\right)=\left(\frac{-m}{A}\right)=(-1)^{\frac{A-1}{2}}\left(\frac{m}{A}\right).\]
But by the law of reciprocity we have
\[\left(\frac{m}{A}\right)=(-1)^{\frac{A-1}{2}\cdot\frac{m-1}{2}}\left(\frac{A}{m}\right),\]
so the preceding equation gives
\[\left(\frac{A}{m}\right)=(-1)^{\frac{A-1}{2}\cdot\frac{m+1}{2}}.\]
Thus for \(m\equiv 3 \pmod{4}\) all characters are indeed \(\left(\frac{A}{m}\right)=+1\).

We can continue the process of splitting the class equation. Suppose that adjoining a first square root has produced an actual splitting, which we write by combining the two cases we distinguished as
\[\EqKey{en-eq-976-36}H_D(u)=\Phi(\mathbf{M},u)\cdot\Phi(-\mathbf{M},u).\tag{36}\]
Then if \(D=-4l'm'\) is a second such decomposition of the discriminant, let it yield the actual splitting
\[H_D(u)=\Phi'(\mathbf{M}',u)\cdot\Phi'(-\mathbf{M}',u).\]
\NFolio{FR3}{384}Here we assume that the real square root now adjoined is different from the one in decomposition \Go{en-eq-976-36}{(36)}. By computing the common factors of the functions \(\Phi'\) and the functions \(\Phi\), we arrive, after adjoining two real square roots, at a decomposition
\[H_D(u)=\Psi_1(u)\cdot\Psi_2(u)\cdot\Psi_3(u)\cdot \Psi_4(u)\]
into four real factors. In the same way, after adjoining three real square roots we arrive at a decomposition into eight factors, and so on.

We must now adapt the preceding constructions to the way the forms are divided into genera. By \Go{en-f-FR3-285}{pp. 285} ff. there are in all \((\lambda-1)\) independent individual characters, where \(\lambda\) is one more than the number of distinct prime divisors of \(D\) for \(D\equiv 0 \pmod{32}\), one less for \(D\equiv 4 \pmod{16}\), and equal to that number in all other cases. In each case we must adjoin \((\lambda-1)\) distinct real square roots to isolate every genus, that is, to split the class equation into the corresponding \(2^{\lambda-1}\) factor equations.

First, if \(D\equiv 4 \pmod{16}\) and hence \(lm\equiv 3 \pmod{4}\), our construction in the form developed already suffices. Here the radicand of whichever square root \(\sqrt{m}\) or \(\sqrt{l}\) is to be adjoined is in every case \(\equiv 1 \pmod{4}\). Among the \(\lambda\) distinct odd prime divisors of \(D\), let \(p_1\), \(p_2\), \(\cdots\), \(p_{\varrho}\) be congruent \(\mkern-8mu\mon{4}\) to \(1\) and \(q_1\), \(q_2\), \(\cdots\), \(q_{\sigma}\) congruent \(\mkern-8mu\mon{4}\) to \(3\). The roots to be adjoined are then
\[\sqrt{p_1},\sqrt{p_2},\cdots,\sqrt{p_{\varrho}},\quad \sqrt{q_1q_2},\sqrt{q_1q_3},\cdots,\sqrt{q_1q_{\sigma}},\]
or if \(\sigma=1\), the first \(\varrho\) of these roots.\Fn{\(\sigma=0\) is impossible because \(lm\equiv 3 \pmod{4}\).} We have thus reached exactly the required number of \((\lambda-1)\) distinct square roots.

If one of the four cases
\[D\equiv 12 \pmod{16},\quad D\equiv 8\text{ or }\equiv 24 \pmod{32},\quad D\equiv 48 \pmod{64}\]
applies, then besides the individual characters of the form \(\left(\frac{A}{p}\right)\) there is one further individual character in each case, namely, respectively,
\[\left(\frac{-1}{A}\right),\quad \left(\frac{2}{A}\right),\quad \left(\frac{-2}{A}\right),\quad \left(\frac{-1}{A}\right).\]
But by relation \Go{en-eq-761-10}{(10)} on \Go{en-f-FR3-290}{p. 290} this character can always be expressed in terms of the characters of the form \(\left(\frac{A}{p}\right)\). The preceding constructions suffice to separate all the genera completely, since in each case they give \((\lambda-1)\) real square roots to adjoin. If, as just now, we denote the distinct odd primes of \(D\) by \(p_1\), \(p_2\), \(\cdots\), \(p_{\varrho}\), \(q_1\), \(q_2\), \(\cdots\), \(q_{\sigma}\), then in all four \NFolio{FR3}{385}cases we have \(\lambda=\varrho+\sigma+1\). We then find without difficulty that the \((\lambda-1)\) square roots to be adjoined are the following.
\[\begin{array}{lll}\sqrt{p_1},\sqrt{p_2},\cdots,\quad \sqrt{q_1},\sqrt{q_2},\cdots, & D\equiv 12 & \pmod{16},\\ \sqrt{2},\sqrt{p_1},\sqrt{p_2},\cdots,\quad \sqrt{q_1q_2},\sqrt{q_1q_3},\cdots, & D\equiv 8 & \pmod{32},\\ \sqrt{p_1},\sqrt{p_2},\cdots,\quad \sqrt{2q_1},\sqrt{2q_2},\cdots, & D\equiv 24 & \pmod{32},\\ \sqrt{p_1},\sqrt{p_2},\cdots,\quad \sqrt{q_1},\sqrt{q_2},\cdots, & D\equiv 48 & \pmod{64}.\end{array}\]
In the first case \(-\frac{1}{4}D=lm\equiv 1 \pmod{4}\). If we take \(m\) equal to one of the \(p\), then \(\sqrt{p}\) remains in the factor equation. But for each \(q\) let \(t^2\) denote the largest square dividing the positive integer \(-\frac{D}{4q}\), and make the decomposition
\[-\frac{1}{4}D=(qt^2)\cdot m.\]
Then \(m\) is squarefree and \(\equiv 3 \pmod{4}\), so \(\sqrt{q}\) remains in the factor equation as an irrationality.\Fn{This is the only case in which the exception discussed in the notes on \Go{en-f-FR3-379}{pp. 379} ff. comes into play, namely when \(-\frac{1}{4}D\) is the square of an odd prime. To reach our goal in this case too, turn to the discriminant \(D'=4D\) to be treated below and apply the theorems on \Go{en-f-FR3-369}{pp. 369} ff.} In the second case we have \(-\frac{1}{8}D\equiv 3 \pmod{4}\). We again establish the roots \(\sqrt{p_1}\), \(\sqrt{p_2}\), \(\cdots\) at once. Next take \(t^2\) to be the largest square dividing the odd number \(-\frac{1}{8}D\), and choose the decomposition
\[-\frac{1}{4}D=(2t^2)\cdot m,\]
where \(m\) then consists only of distinct odd prime factors and is \(\equiv 3 \pmod{4}\). This establishes \(\sqrt{2}\). If \(\sigma=1\), the required number \(\lambda-1=\varrho+1\) of square roots has now been reached. If \(\sigma>1\), let \(q\) be one of the factors \(q_2\), \(q_3\), \(\cdots\). Take \(t^2\) to be the largest square dividing the odd number \(-\frac{D}{8q_1q}\). Then the decomposition
\[-\frac{1}{4}D=(2q_1qt^2)\cdot m\]
leads to \(\sqrt{2q_1q}\), or, since \(\sqrt{2}\) has already been adjoined, to \(\sqrt{q_1q}\) as the next square root to be adjoined. The last two cases are dealt with just as easily.

If \(D\equiv 16 \pmod{64}\), we have to adjoin \(\lambda-1=\varrho+\sigma\) square roots to separate the genera completely. The construction so far does give the \(\varrho\) square roots \(\sqrt{p_1}\), \(\sqrt{p_2}\), \(\cdots\), \(\sqrt{p_{\varrho}}\) at once. But here \(\sigma>0\), and a rather more involved argument using our construction gives only the \((\sigma-1)\) further square roots \(\sqrt{q_1q_2}\), \(\sqrt{q_1q_3}\), \(\cdots\), \(\sqrt{q_1q_{\sigma}}\). So we are still one square root short, \NFolio{FR3}{386}which means that genera differing only in the character \(\left(\frac{-1}{A}\right)\) have not yet been separated.

To make this last separation we need a new construction. Solve equation \Go{en-eq-958-10}{(10)} by taking
\[x=-2(l-m),\quad y=2,\quad D=-4lm,\quad \sqrt{s}=l+m,\]
with \(m\) odd and squarefree and hence \(l\) even. We find
\[\begin{aligned}\delta&=\frac{By-x}{2}=B+l-m,\\ \delta m&=AC-\left(\frac{B}{2}-m\right)^{2},\\ \gamma&=2A,\end{aligned}\]
and from this
\[\begin{aligned}\frac{-x+y\sqrt{D}}{2}&=l-m+2\sqrt{-lm},\\ \sqrt{\frac{-x+y\sqrt{D}}{2}}&=\sqrt{l}+i\sqrt{m}\end{aligned},\]
taking the roots of \(l\) and \(m\) positive. We take the form \((A, B, C)\) to be chosen from its class \(\mathfrak{F}\) so that \(B\) is divisible by \(8\).\Fn{This presents no difficulty. For the form \((A, 2\beta A+B, A\beta^2+B\beta+C)\) is equivalent to \((A, B, C)\). Since \(A\) is odd and \(B\) is even, we can determine \(\beta\) from the congruence \(2\beta A+B\equiv 0 \pmod{8}\).} Then since \(B^2\) and \(D=B^2-4AC\) are divisible by \(16\), we find by \Go{en-eq-960-11}{(11)} that
\[C\equiv 0 \pmod{4},\quad \beta\equiv 0 \pmod{8}\]
and easily confirm from the preceding equations that
\[\delta\equiv l-m,\quad \delta m\equiv C-1,\quad C\equiv lm\equiv l \pmod{8},\quad l\equiv 0 \pmod{4}.\]
This determines the eighth root of unity on the right-hand side of equation \Go{en-eq-967-23}{(23)}, apart from the \Sp{Legendre--Jacobi} symbol, by a short intermediate calculation as
\[i^{-\frac{\delta-1}{2}}e^{\frac{\pi i}{4}(\alpha\beta-\gamma\delta)}=(-1)^{\frac{C}{4}}(-1)^{\frac{A+1}{2}}\cdot i^{-\frac{m-1}{2}}.\]
For the \Sp{Legendre--Jacobi} symbol we have
\[\left(\frac{\gamma}{\delta}\right)=\left(\frac{2}{\delta}\right)\left(\frac{A}{\delta}\right)=\left(\frac{2}{\delta m}\right)\left(\frac{2}{m}\right)\left(\frac{A}{\delta m}\right)\left(\frac{A}{m}\right).\]
From \(\delta m\equiv C-1 \pmod{8}\) and the law of reciprocity we further get
\[\left(\frac{2}{\delta m}\right)=(-1)^{\frac{C}{4}},\quad \left(\frac{A}{\delta m}\right)=(-1)^{\frac{A-1}{2}}\left(\frac{\delta m}{A}\right)=+1,\]
\NFolio{FR3}{387}since \(\delta m\mon{A}\) is congruent to the negative of a square. Putting these together, for the first equation in \Go{en-eq-967-23}{(23)} we get
\[\EqKey{en-eq-981-37}(l+m)^3M=-\left(\frac{2}{m}\right)\left(\frac{A}{m}\right)\left(\frac{-1}{A}\right)\left(i^{\frac{m-1}{2}}\sqrt{l}+i^{\frac{m+1}{2}}\sqrt{m}\right)^3.\tag{37}\]

Notice particularly that, unlike on \Go{en-f-FR3-382}{pp. 382} ff., the imaginary unit now occurs only with \(\sqrt{m}\) or only with \(\sqrt{l}\), according as \(m\equiv 1\) or \(\equiv 3 \pmod{4}\). Consequently, if we set
\[-\frac{D}{16q}=t^2\cdot m,\quad D=-4(2^2t^2q)\cdot m\]
and thus have \(m\equiv 1 \pmod{4}\), then \(\sqrt{q}\) now remains in the factor equation. Thus in the case \(D\equiv 16 \pmod{64}\) under consideration, we have found the \(\lambda-1=\varrho+\sigma\) square roots
\[\sqrt{p_1},\sqrt{p_2},\cdots,\quad \sqrt{q_1},\sqrt{q_2},\cdots\]
that suffice to isolate all the genera.

Finally there remains the case \(D\equiv 0 \pmod{32}\), in which we must distinguish whether the highest power of \(2\) dividing \(D\) has odd or even exponent. In the first case,
\[D=-4(2^{\tau}\cdot l)\cdot m,\quad l\equiv 1,\quad \tau\equiv 1 \pmod{2},\tag{38}\]
the constructions so far suffice. We take \(m\) equal to one of the \(p\) or one of the \(q\) and apply formula \Go{en-eq-972-30}{(30)} or \Go{en-eq-981-37}{(37)}, as appropriate. In this way we establish all the roots \(\sqrt{p}\), \(\sqrt{q}\). We further set
\[D=-4\left(2\cdot 4^{\frac{\tau-1}{2}}\cdot t^2\right)\cdot m,\]
choosing \(t\) large enough that \(m\) consists only of distinct odd primes. According as \(m\equiv 1\) or \(\equiv 3 \pmod{4}\), we apply equation \Go{en-eq-981-37}{(37)} or \Go{en-eq-972-30}{(30)} and find \(\sqrt{2}\) as a square root to be adjoined. We now have \(\lambda-1=\varrho+\sigma+1\), and we separate the genera completely by adjoining the square roots
\[\sqrt{2},\sqrt{p_1},\sqrt{p_2},\cdots,\quad \sqrt{q_1},\sqrt{q_2},\cdots\FnM{en26}.\]\par\nobreak \FnT{en26}{Here \(\sqrt{2}\) is missing in \Sp{Weber}. But this root is indispensable, since \(\varrho+\sigma=\lambda-2\) square roots alone still do not suffice to separate the genera completely.}

There remains the last case, in which \(D\) is divisible by \(32\) and the highest power of \(2\) dividing \(D\) has even exponent. Here we can again identify the \((\lambda-2)\) square roots \(\sqrt{p}\) and \(\sqrt{q}\) at once. But the two constructions so far still do not let us reach the square root \(\sqrt{2}\). To do so we have to develop a third construction. We set
\[D=-4(2^{\tau}l)m,\quad l\equiv 1,\quad \tau\equiv 0 \pmod{2},\]
\NFolio{FR3}{388}where \(\tau\geqq 4\) and, as always, \(m\) is odd and not divisible by any square \(>1\). The new construction is to be based on the solution
\[x=-(2^{\tau-1}l-2m),\quad y=1,\quad \sqrt{s}=2^{\tau-2}l+m\]
of equation \Go{en-eq-958-10}{(10)}. We now find
\[\frac{-x+y\sqrt{D}}{2}=\left(2^{\frac{\tau-2}{2}}\sqrt{l}+i\sqrt{m}\right)^2,\]
and we must choose the quadratic form so that (cf. \Go{en-f-FR3-377}{pp. 377} ff.)
\[\frac{B}{2}\equiv\frac{x}{2}\equiv m\equiv 1 \pmod{2}\]
holds. To compute \(M\) we must use the second equation in \Go{en-eq-967-23}{(23)}. Since \(B\) is twice an odd number and \(\frac{1}{4}D\) is divisible by \(8\), we now get
\[AC\equiv 1,\quad A\equiv C \pmod{8}.\]
From \Go{en-eq-960-11}{(11)} it follows that
\[\begin{aligned}\alpha&\equiv-\frac{B}{2}-\frac{x}{2},&\quad \beta&\equiv-C\equiv-A \pmod{8},\\ \gamma&=A,&\quad \delta&=\frac{B}{2}-\frac{x}{2}.\end{aligned}\]
Thus, since \(x\equiv 2m \pmod{8}\), we find
\[i^{\frac{\gamma+1}{2}}e^{-\frac{\pi i}{4}(\alpha\beta-\gamma\delta+1)}=\frac{1-i}{\sqrt{2}}i^{\frac{A+1}{2}-Am}.\]
To compute the \Sp{Legendre--Jacobi} symbol, we first establish, as with the two earlier constructions, the equation
\[4\delta m=AC-\left(2m-\frac{B}{2}\right)^2,\]
with the help of which we get
\[\left(\frac{\delta}{\gamma}\right)=\left(\frac{\delta}{A}\right)=\left(\frac{4\delta m}{A}\right)\left(\frac{m}{A}\right)=\left(\frac{-1}{A}\right)\left(\frac{m}{A}\right).\]
If we use the law of reciprocity to rewrite the last factor, we find
\[\left(\frac{\delta}{\gamma}\right)=(-1)^{\frac{A-1}{2}\cdot\frac{m+1}{2}}\left(\frac{A}{m}\right).\]
We already reach our goal if we choose \(m=1\). If as above we use the new symbol \(\mathbf{M}\) for \(s\sqrt{s}\cdot M\), we find
\[\EqKey{en-eq-984-39}\mathbf{M}=\frac{1+i}{\sqrt{2}}i^{\frac{A-1}{2}}\left(1-2^{\frac{\tau-2}{2}}i\sqrt{l}\right)^3.\tag{39}\]

\NFolio{FR3}{389}Here we wish to isolate the genera corresponding to the characters \(\left(\frac{-1}{A}\right)\) and \(\left(\frac{2}{A}\right)\). Note that if \(l\) and hence \(-D\) is a perfect square, we always have
\[\left(\frac{D}{A}\right)=\left(\frac{-1}{A}\right)=+1.\]
Then we have only the two combinations \(\left(\frac{2}{A}\right)=\pm 1\), while otherwise all four sign combinations \(\left(\frac{-1}{A}\right)=\pm 1\), \(\left(\frac{2}{A}\right)=\pm 1\) come into consideration. Suppose first that we are in the latter case. We distinguish whether \(A\equiv 1\), \(3\), \(5\), or \(7 \pmod{8}\) holds. In these four cases we write, specifically, in place of \Go{en-eq-984-39}{(39)},
\[\begin{aligned}\mathbf{M}_1&=\frac{1+i}{\sqrt{2}}\left(1-2^{\frac{\tau-2}{2}}i\sqrt{l}\right)^3,&\quad A&\equiv 1,\\ \mathbf{M}_2&=\frac{-1+i}{\sqrt{2}}\left(1-2^{\frac{\tau-2}{2}}i\sqrt{l}\right)^3,&\quad A&\equiv 3,\\ \mathbf{M}_3&=\frac{-1-i}{\sqrt{2}}\left(1-2^{\frac{\tau-2}{2}}i\sqrt{l}\right)^3,&\quad A&\equiv 5,\\ \mathbf{M}_4&=\frac{1-i}{\sqrt{2}}\left(1-2^{\frac{\tau-2}{2}}i\sqrt{l}\right)^3,&\quad A&\equiv 7.\end{aligned}\]
The irrationalities that occur are \(\sqrt{2}\), \(i\), \(\sqrt{l}\). The following sign changes of these irrationalities give the four numbers \(\mathbf{M}\) from the first.
\[\begin{array}{lrrr}\mathbf{M}_1, & \sqrt{2}, & i, & \sqrt{l},\\ \mathbf{M}_2, & -\sqrt{2}, & -i, & -\sqrt{l},\\ \mathbf{M}_3, & -\sqrt{2}, & i, & \sqrt{l},\\ \mathbf{M}_4, & \sqrt{2}, & -i, & -\sqrt{l};\end{array}\]
Note also the relations
\[\mathbf{M}_2=i\mathbf{M}_1,\quad \mathbf{M}_3=-\mathbf{M}_1,\quad \mathbf{M}_4=-i\mathbf{M}_1.\]

Since \(A=1\) always occurs, for example in the principal class, \(\Phi(\mathbf{M}_1, u)\) is a divisor of the polynomial \(H_D(u)\) with integer coefficients. By any changes of sign of the irrationalities that \emph{actually occur} in \(\Phi(\mathbf{M}_1, u)\), we again get a divisor. Thus we have the three further divisors \(\Phi(i\mathbf{M}_1, u)\), \(\Phi(-\mathbf{M}_1, u)\), \(\Phi(-i\mathbf{M}_1, u)\), which by \Go{en-f-FR3-380}{p. 380} are pairwise coprime and coprime to \(\Phi(\mathbf{M}_1, u)\). Thus the decomposition
\[H_D(u)=\Phi(\mathbf{M}, u)\cdot\Phi(i\mathbf{M}, u)\cdot\Phi(-\mathbf{M}, u)\cdot\Phi(-i\mathbf{M}, u)\]
\NFolio{FR3}{390}is achieved by adjoining \(\sqrt{2}\), and the corresponding four systems of classes of forms each have the same number, \(\frac{1}{4}h(D)\), of classes.

But the special case of a perfect square \(l\) is also settled at once. Now only the two irrationalities \(\sqrt{2}\) and \(i\) occur, and on adjoining \(\sqrt{2}\) we achieve the splitting still needed,
\[H_D(u)=\Phi(\mathbf{M}_1, u)\cdot\Phi(-\mathbf{M}_1, u).\]
Thus to isolate the genera completely we must adjoin the square roots
\[\sqrt{2},\sqrt{p_1},\sqrt{p_2},\cdots,\quad \sqrt{q_1},\sqrt{q_2},\cdots\]
for \(D\equiv 0 \pmod{32}\) as well.

\selectlanguage{english}\frenchspacing
\UnitStart{2.5}{PART TWO, CHAPTER 5}{2.5. Numerical Calculation of the Class Invariants}
\Source{Braunschweig: Vieweg, 1928, pp.~390--502}
\PaperTitle{Chapter Five.\NL Numerical Calculation of the Class Invariants.}
\Head{\SecKey{2.5-s1}\HeadMark{2.5-h988}{§ 1. Approaches to the Numerical Calculation of the Class Invariants}§ 1. Approaches to the Numerical Calculation of the Class Invariants.}
When we illustrate the general theory of the class equation developed above with particular examples \(D\), we cannot start from the class equation \(H_D(j)=0\) itself. For according to the principles developed on \Go{en-f-FR3-322}{pp. 322} ff., setting up these equations would mean starting from the transformation equations \(F_s(j', j)=0\), setting \(j'=j\) in them, and extracting the class equations contained in the resulting equations. But for \(s>3\) it has not proved possible to construct the transformation equations themselves, so finding them this way appears impossible.

In his very extensive investigations into the numerical calculation of individual class invariants, \Sp{Weber} got around this difficulty by starting from transformation equations of \emph{higher} levels in place of the equations for the modular function \(j(\omega)\) of the \emph{first} level. To be sure, he uses only the transformation equations known in the older literature. At his disposal were ``\Sp{Jacobi}'s modular equations,'' ``\Sp{Schläfli}'s modular equations,'' ``modular equations in irrational form,'' and also the special resolvent equations of degree \(s\) discovered by \Sp{Galois} for degrees of transformation \(s=5\), \(7\), and \(11\).\Fn{For all these equations, see ``E. F.'' II, 482 ff.} His chief aim was to carry the numerical calculation of the class invariants through to the end for the \(65\) values \(D\) for which only ambiguous classes occur (cf. \Go{en-f-FR3-359}{p. 359}), and he succeeded.

First, calculating the class invariants also has a particular interest for discriminants for which some \NFolio{FR3}{391}classes are no longer ambiguous, since it acquaints us with radicals that we cannot determine in advance by the general theorems on \Go{en-f-FR3-384}{pp. 384} ff. On the other hand, there is no doubt that a further reason for \Sp{Weber} to take the route just described was probably that he was more familiar with the transformation equations of the older theory than with the theory of modular functions that \Sp{Klein} only began developing in the late 1870s.\Fn{It is telling in this respect that \Sp{Weber} does not use the theory developed by \Sp{Klein} of the special resolvent equation of the eleventh degree for \(s=11\).} The difficulty with \(F_s(j', j)=0\), as we have already suggested in passing, lies not in the first level of the function \(j(\omega)\) but in the high valence of \(j(\omega)\) on the transformation polygon. The first level not only presents the simplest conditions in theory, but is no harder to handle numerically than functions of higher levels, provided we resolve always to use the functions of lowest valence on the transformation and class polygons.\Fn{L. \Sp{Kiepert} too had begun to use his extensive investigations into transformation equations of the first level to calculate class invariants. Cf. his paper ``Über die komplexe Multiplikation der elliptischen Funktionen,'' Math. Ann., vol. 39, p. 145 (1891).} Staying at the first level, as we will do here, makes the account more uniform and simpler.

For every degree of transformation \(s\) there are two approaches to calculating the corresponding class invariants, which we will for now only sketch in outline. If the genus of the transformation polygon \(\mathbf{T}\) is \(0\), we can choose a \emph{univalent} function of this polygon, to be denoted by \(\tau(\omega)\). If \(\mathbf{T}\) does not have genus \(0\) but the class polygon \(\mathbf{C}\) still does, then we choose \(\tau(\omega)\) as a univalent function of the latter polygon. In this case \(\mathbf{T}\) is elliptic or hyperelliptic. We then need to define a second function \(\sigma(\omega)\) of the transformation polygon \(\mathbf{T}\) using a square root of a suitable polynomial in \(\tau(\omega)\), so that all functions of \(\mathbf{T}\) can be expressed rationally in terms of \(\tau(\omega)\) and \(\sigma(\omega)\). If \(\mathbf{C}\) too no longer has genus \(0\), then we have to form two functions \(\tau(\omega)\) and \(\sigma(\omega)\) of \(\mathbf{T}\) of the lowest possible valence, in terms of which all functions of \(\mathbf{T}\) can be expressed rationally. The functions of \(\mathbf{T}\) include \(j(\omega)\) and \(j'(\omega)=j\left(\frac{\omega}{s}\right)\).\Fn{We work mostly with the transformation group \(\mathfrak{T}\) defined by \(\beta\equiv 0 \pmod{s}\), so the polygons \(\mathbf{T}\) and \(\mathbf{C}\) are the ones denoted above (\Go{en-f-FR3-298}{pp. 298} ff.) by \(\mathbf{T}'\) and \(\mathbf{C}'\).} Thus we have two equations
\[\EqKey{en-eq-992-1}j(\omega)=R(\tau),\quad j'(\omega)=R'(\tau)\tag{1}\]
if the genus of \(\mathbf{T}\) is \(0\), and otherwise two equations
\[\EqKey{en-eq-992-2}j(\omega)=R(\tau, \sigma),\quad j'(\omega)=R'(\tau, \sigma).\tag{2}\]
\NFolio{FR3}{392}If we now compute the values of \(\tau\), or of \(\tau\) and \(\sigma\), at the vertices of the class polygon \(\mathbf{C}\) that are new compared with \(\mathbf{T}\), the corresponding values of \(j\), computed from \Go{en-eq-992-1}{(1)} or \Go{en-eq-992-2}{(2)}, give by \Go{en-f-FR3-311}{pp. 311} ff. the class invariants for \(D=-4s\) in the cases \(s\equiv 0\), \(1\), \(2\), or for \(D=-4s\) and \(D=-s\) if \(s\equiv 3 \pmod{4}\).

The second approach to calculating the class invariants rests on the theory developed in \Go{en-2.4-s5}{§ 5} of the previous chapter (\Go{en-f-FR3-322}{pp. 322} ff.).\Fn{Cf. in particular the final theorem on \Go{en-f-FR3-329}{p. 329}.} We find the values \(\tau\) or the pairs of values \(\tau\), \(\sigma\) that correspond to the equation
\[R(\tau)-R'(\tau)=0\text{ or }R(\tau, \sigma)-R'(\tau, \sigma)=0\tag{3}\]
and substitute them into \Go{en-eq-992-1}{(1)} or \Go{en-eq-992-2}{(2)}, respectively. We then recover not only the invariants for \(D=-4s\) or for \(D=-4s\) and \(D=-s\), but at the same time the invariants for a series of further discriminants
\[D=-(4s-\varkappa^2),\quad \varkappa=1, 2, 3, \ldots,\tag{4}\]
insofar as they can be reached by proper transformation of degree \(s\).

We will now carry out these approaches in a series of examples. Starting from a single \(s\), we always get the invariants for a larger series of discriminants \(D\), which we say belong to degree \(s\). Each \(D\) always belongs to several \(s\), so there will be plenty of opportunity for checking the calculations. It is interesting that in the lower cases we get to our goal without any further analytical tools, using only geometric and algebraic considerations based on the shapes of the polygons.\Fn{The method is due to \Sp{Klein} and was first applied in the paper ``Über die Transformation der elliptischen Funktionen und die Auflösung der Gleichungen fünften Grades,''\Qm{44} Math. Ann., vol. 14 (1878).}\Qt{44}{``On the transformation of elliptic functions and the solution of equations of the fifth degree''} Beyond that, for the further degrees \(s\) which we can no longer master solely by the methods just mentioned, we have numerous analytical formulas for constructing suitable modular forms.

\Head{\SecKey{2.5-s2}\HeadMark{2.5-h995}{§ 2. Invariants for Degrees s with T of Genus 0}§ 2. Invariants for Degrees \(s\) with \(\mathbf{T}\) of Genus 0.}
By \Go{en-f-FR3-304}{p. 304} there are fourteen degrees of transformation \(s\) in all for which the polygon \(\mathbf{T}\) has genus \(0\). Since the class invariants \(0\) and \(12^3\) for \(D=-3\) and \(D=-4\) are known from the outset, the next cases are \(D=-7\) and \(D=-8\). Since \(h=1\) in both cases, there is one class invariant for each,
\[j\left(\frac{-1+i\sqrt{7}}{2}\right),\quad j(i\sqrt{2}),\]
and these are rational integers, the first negative and the second positive. We can compute them using degree \(2\).

\Figs{\OneFig{FR3_393.9}{9}}
\NFolio{FR3}{393}I. \Sp{Degree of Transformation} \(s=2\). The class polygon is shown in \Go{en-fig-FR3_309.4}{Fig. 4} (\Go{en-f-FR3-309}{p. 309}). The polygon \(\mathbf{T}\) has the shape shown in \Go{en-fig-FR3_393.9}{Fig. 9}, with heavy lines for the circular arcs of the network of class polygons. The point \(e_1\) lies at \(\omega=i\sqrt{2}\), and the two values \(\omega=\mp 1+i\) give the vertices marked \(e_2\) and \(e_2'\) in the figure. The two quarter circles running from \(\omega=0\) to \(e_2\) and \(e_2'\) are paired, as are the two straight boundaries. Since the univalent function \(\tau(\omega)\) is given up to an arbitrary linear transformation, we choose a particular function \(\tau(\omega)\) by prescribing the value of \(\tau\) at three points of \(\mathbf{T}\). To do so we set
\[\tau(i\infty)=0,\quad \tau(0)=\infty,\quad \tau(i\sqrt{2})=1.\]
Applying substitution \(W\) (cf. \Go{en-f-FR3-305}{p. 305}) takes \(\mathbf{T}\) into itself, and thus the function \(\tau(\omega)\) into a linear function of itself.
\[\tau\left(W(\omega)\right)=\tau\left(\frac{-2}{\omega}\right)=\frac{A\tau(\omega)+B}{C\tau(\omega)+D}.\]
Now \(W\) has fixed point \(\omega=i\sqrt{2}\) and exchanges the two points \(\omega=i\infty\) and \(\omega=0\), so
\[\tau\left(\frac{-2}{\omega}\right)=\frac{1}{\tau(\omega)}.\]
Since the two paired boundary points \(e_2\) and \(e_2'\) are also exchanged by \(W\), we further find
\[\tau(1+i)=\tau(-1+i)=-1.\]
If we also write
\[\tau(i)=a,\quad \tau\left(\frac{-1+i\sqrt{3}}{2}\right)=\tau\left(\frac{1+i\sqrt{3}}{2}\right)=-b,\]
then \(a\) and \(b\) are positive real quantities \(>1\).

At first it is more convenient to work in place of \(j(\omega)\) with
\[J(\omega)=\frac{1}{12^3}j(\omega).\]
Now \(J(\omega)\) is a rational function of the third degree in \(\tau(\omega)\), and we can read off its distribution of values from the arrangement of the six circular-arc triangles in \Go{en-fig-FR3_393.9}{Fig. 9}. We find that all three zeros of \(J\) coincide at \(\tau=-b\). Of the three points with \(J=1\), one is at \(\tau=-1\), while the other two coincide at \(\tau=a\). Of the three points with value \(\infty\), one is at \(\tau=\infty\) and two coincide at \(\tau=0\). Thus we can set
\[\EqKey{en-eq-999-1}J=\frac{(\tau+b)^3}{c\tau^2},\quad J-1=\frac{(\tau+1)(\tau-a)^2}{c\tau^2}.\tag{1}\]
\NFolio{FR3}{394}To determine \(a\), \(b\), and \(c\), we differentiate with respect to \(\tau\).
\[c\tau^3\frac{dJ}{d\tau}=(\tau+b)^2(\tau-2b)=(\tau-a)(\tau^2+a\tau+2a).\]
Since this equation holds identically in \(\tau\), we deduce that the following also hold identically.
\[\tau-a=\tau-2b,\quad \tau^2+a\tau+2a=(\tau+b)^2.\]
It follows that \(a=8\) and \(b=4\), and substituting \(\tau=-1\) and \(J=1\) into the first equation in \Go{en-eq-999-1}{(1)} gives \(c=27\). We can summarize the result by the proportion
\[\EqKey{en-eq-999-2}J:(J-1):1=(\tau+4)^3:(\tau+1)(\tau-8)^2:27\tau^2.\tag{2}\]

We can now apply the two approaches of \Go{en-2.5-s1}{§ 1} at once. We first substitute \(\tau=1\) and \(\omega=i\sqrt{2}\) and get \emph{the class invariant for \(D=-8\)},
\[j(i\sqrt{2})=12^3J(i\sqrt{2})=2^6\cdot 5^3=8000.\tag{3}\]

In the second approach we have to equate the two functions
\[\EqKey{en-eq-1001-4}27J(\omega)=\frac{(\tau+4)^3}{\tau^2},\quad 27J\left(\frac{\omega}{2}\right)=\frac{(4\tau+1)^3}{\tau}\tag{4}\]
and so we get the equation for \(\tau\),
\[\sqrt[3]{\tau}(4\tau+1)=\tau+4.\]
It is convenient to substitute the resulting value
\[\tau=\left(\frac{1+3i\sqrt{7}}{8}\right)^3\]
into the second equation of \Go{en-eq-1001-4}{(4)}, which gives \emph{the class invariant for \(D=-7\)},
\[\EqKey{en-eq-1001-5}j\left(\frac{-1+i\sqrt{7}}{2}\right)=-3^3\cdot 5^3=-3375.\tag{5}\]

II. \Sp{Degree of Transformation} \(s=3\). Degree \(s=3\) gives, by our two approaches, the two class invariants
\[j\left(\frac{-1+i\sqrt{11}}{2}\right),\quad j(i\sqrt{3}),\]
the only ones for the discriminants \(D=-11\) and \(D=-12\). Once again they are rational integers, the first negative and the second positive. The polygon \(\mathbf{T}\) is shown in \Go{en-fig-FR3_394.10}{Fig. 10}, where again the heavy circles belong to the network of class polygons (cf. \Go{en-fig-FR3_309.5}{Fig. 5}, \Go{en-f-FR3-309}{p. 309}). The point \(e_1\) lies at \(\omega=i\sqrt{3}\), while the two values \(\omega=\frac{\pm 3+i\sqrt{3}}{2}\) give the vertices \(e_2\) and \(e_2'\).

\Figs{\OneFig{FR3_394.10}{10}}
\NFolio{FR3}{395}We define a corresponding univalent function \(\tau(\omega)\) uniquely by specifying
\[\tau(i\infty)=0,\quad \tau(0)=\infty,\quad \tau(i\sqrt{3})=1.\]
It then follows (cf. \Go{en-fig-FR3_394.10}{Fig. 10}) that
\[\tau\left(\frac{-3}{\omega}\right)=\frac{1}{\tau(\omega)},\quad \tau\left(\frac{\pm 3+i\sqrt{3}}{2}\right)=-1,\]
since \(\tau=-1\) is the second fixed point of the substitution \(\tau'=\frac{1}{\tau}\). Let the three numbers \(a\), \(b\), \(c\) be given by
\[\begin{gathered}a=-\tau\left(\frac{\pm 1+i\sqrt{3}}{2}\right),\\ b=-\tau(i)-\tau(\pm 1+i),\quad c=\tau(i)\cdot\tau(\pm 1+i).\end{gathered}\]
That is, let \(\tau(\omega)\) have the value \(-a\) at the two paired boundary points \(\frac{\pm 1+i\sqrt{3}}{2}\), and let the two values \(\tau(i)\) and \(\tau(\pm 1+i)\) be the solutions of the quadratic equation \((\tau^2+b\tau+c)=0\).

Here \(J(\omega)\) is a rational function of the fourth degree in \(\tau(\omega)\). From the arrangement of the eight triangles in \Go{en-fig-FR3_394.10}{Fig. 10} we read off the following about its distribution of values. Of the four points with \(J=0\), one is at \(\tau=-1\), and three coincide at \(\tau=-a\). The four points with \(J=1\) lie in pairs at the zeros of \((\tau^2+b\tau+c)\). Of the four points with \(J=\infty\), three are at \(\tau=0\) and one at \(\tau=\infty\). This gives the two expressions
\[\EqKey{en-eq-1005-6}J=\frac{(\tau+1)(\tau+a)^3}{e\tau^3},\quad J-1=\frac{(\tau^2+b\tau+c)^2}{e\tau^3}.\tag{6}\]
Differentiating with respect to \(\tau\) gives the identity
\[e\tau^4\frac{dJ}{d\tau}=(\tau+a)^2(\tau^2-2a\tau-3a)=(\tau^2+b\tau+c)(\tau^2-b\tau-3c).\]
Since \((\tau+a)\) does not divide \((\tau^2+b\tau+c)\), it splits into the two equations
\[(\tau+a)^2=\tau^2-b\tau-3c,\quad \tau^2+b\tau+c=\tau^2-2a\tau-3a.\]
Comparing coefficients gives
\[2a=-b,\quad a^2=-3c,\quad 3a=-c,\]
from which we get \(a=9\), \(b=-18\), \(c=-27\). Finally we determine \(e\) by substituting \(\tau=-1\) and \(J=0\) into the second equation in \Go{en-eq-1005-6}{(6)}. This gives \(e=64\) and hence the result
\[\EqKey{en-eq-1005-7}J:(J-1):1=(\tau+1)(\tau+9)^3:(\tau^2-18\tau-27)^2:64\tau^3.\tag{7}\]

To compute \emph{the class invariant for \(D=-12\)}, we substitute \(\omega=i\sqrt{3}\) and \(\tau=1\) and find
\[\EqKey{en-eq-1006-8}j(i\sqrt{3})=12^3J(i\sqrt{3})=2^4\cdot 3^3\cdot 5^3=54000.\tag{8}\]
\NFolio{FR3}{396}In the second approach we have to equate the two expressions
\[\begin{aligned}64\left(J(\omega)-1\right)&=\frac{(\tau^2-18\tau-27)^2}{\tau^3},\\ 64\left[J\left(\frac{\omega}{3}\right)-1\right]&=\frac{(27\tau^2+18\tau-1)^2}{\tau}\end{aligned}.\]
The resulting equation
\[27\tau^3+17\tau^2+17\tau+27=0\]
has the root
\[\tau=\frac{5+8i\sqrt{11}}{3^3},\quad \tau+1=-\left(\frac{1+i\sqrt{11}}{3}\right)^3,\]
which, when substituted into \Go{en-eq-1005-7}{(7)}, gives \emph{the class invariant for \(D=-11\)},
\[\EqKey{en-eq-1006-9}j\left(\frac{-1+i\sqrt{11}}{2}\right)=12^3J\left(\frac{-1+i\sqrt{11}}{2}\right)=-2^{15}=-32768.\tag{9}\]

III. \Sp{Degree of Transformation} \(s=4\). Here three new class invariants arise,
\[j\left(\frac{-1+i\sqrt{15}}{2}\right),\quad j\left(\frac{-1+i\sqrt{15}}{4}\right),\quad j(2i),\]
of which the first two belong to discriminant \(D=-15\) and the third to discriminant \(D=-16\). The transformation polygon with the usual markings is shown in \Go{en-fig-FR3_396.11}{Fig. 11}, where the lower two semicircles are paired, as are the two straight sides. The point \(e_1\) gives \(\omega=2i\), while \(e_2\) and \(e_2'\) give the values \(\omega=\mp 1+i\). Composite degrees of transformation are always much easier to deal with than prime degrees, because we can work from the degrees that divide them. Fix a univalent function \(\tau(\omega)\) by specifying
\[\tau(i\infty)=0,\quad \tau(0)=\infty,\quad \tau(2i)=\frac{1}{2},\]
noting that \(\tau(2i)\) gives one fixed point of substitution \(W\) (cf. \Go{en-fig-FR3_396.11}{Fig. 11}). For substitution \(W\) and the other fixed point we then find
\[\tau\left(\frac{-4}{\omega}\right)=\frac{1}{4\tau(\omega)},\quad \tau(\pm 2)=-\frac{1}{2}.\]

\Figs{\OneFig{FR3_396.11}{11}}
Now the function \(\tau\) used for \(s=2\), which we will now call \(\tau_2\) to distinguish it, is two-valued on the polygon \(\mathbf{T}\), and thus a rational function of the second degree in \(\tau\). Its two zeros (\(\omega=i\infty\)) \NFolio{FR3}{397}coincide at \(\tau=0\), while the two poles (\(\omega=0\) and \(\omega=\pm 2\)) lie at \(\tau=\infty\) and \(\tau=-\frac{1}{2}\). We therefore set
\[\tau_2=\frac{c\tau^2}{2\tau+1},\]
where the coefficient \(c\) is still to be determined. In general, a finite value of \(\tau_2\) corresponds to two distinct values of \(\tau\). Only for \(\tau_2=-1\), corresponding to the two paired boundary points \(e_2\) and \(e_2'\) of \(\mathbf{T}\), do the two corresponding values of \(\tau\) coincide, so equation \(c\tau^2+2\tau+1=0\) has coincident roots. Thus \(c=1\), giving the expression
\[\tau_2=\frac{\tau^2}{2\tau+1}.\]
If we substitute this expression for \(\tau_2\) into equation \Go{en-eq-999-2}{(2)}, which relates \(J\) and \(\tau_2\), we get for \(J\) as a rational function of the sixth degree in \(\tau\) that
\[\EqKey{en-eq-1009-10}J:(J-1):1=(\tau^2+8\tau+4)^3:(\tau^3-15\tau^2-24\tau-8)^2:27\tau^4(2\tau+1).\tag{10}\]

Substituting \(\omega=2i\) and \(\tau=\frac{1}{2}\) into this equation gives \emph{the class invariant for \(D=-16\)},
\[j(2i)=12^3J(2i)=2^3\cdot 3^3\cdot 11^3.\tag{11}\]
In the second approach we first use the transformation \(W\) to compute the expression for \(J\left(\frac{\omega}{4}\right)\) in \(\tau\) and set it equal to the expression for \(J(\omega)\) in \(\tau\). We thus arrive at the equation
\[(64\tau^3+32\tau^2+\tau)^3=8(\tau^2+8\tau+4)^3,\]
which is highly reducible, since it gives the class invariants of the four discriminants \(-16\), \(-15\), \(-12\), and \(-7\). First we split off the two equations
\[\EqKey{en-eq-1010-12}\left\{\begin{aligned}64\tau^3+32\tau^2+\tau&=2(\tau^2+8\tau+4),\\ 64\tau^3+32\tau^2+\tau&=2\varrho(\tau^2+8\tau+4)\end{aligned}\right.,\tag{12}\]
where \(\varrho\) denotes either of the two complex third roots of unity. The linear factor \((2\tau-1)\) must split off from the first equation in \Go{en-eq-1010-12}{(12)}, corresponding to discriminant \(-16\). Indeed we find
\[(2\tau-1)(32\tau^2+31\tau+8)=0.\]
The two complex roots are
\[\tau=\frac{-31\pm 3i\sqrt{7}}{64}=\frac{1}{32}\left(\frac{1\mp i\sqrt{7}}{2}\right)^8,\]
which lead back to the class invariant \Go{en-eq-1001-5}{(5)} already known for \(D=-7\). The linear factor belonging to \(D=-12\) should also split off from the second equation in \Go{en-eq-1010-12}{(12)},
\[64\tau^3+(32-2\varrho)\tau^2+(1-16\varrho)\tau-8\varrho=0,\]
without any new adjunctions, and in fact we have the decomposition
\[(2\tau-\varrho^2)(32\tau^2-17\varrho\tau+8\varrho^2)=0.\]
\NFolio{FR3}{398}The linear factor leads back to the class invariant already known for \(D=-12\). The two roots still missing,
\[\tau=\frac{17\pm 7i\sqrt{15}}{64}\varrho=\frac{1}{32}\left(\frac{1\mp i\sqrt{15}}{2}\right)^4\varrho,\]
give \emph{the two class invariants for \(D=-15\)},
\[\EqKey{en-eq-1010-13}\left\{\begin{aligned}j\left(\frac{-1+i\sqrt{15}}{2}\right)&=-3^3\cdot 5\sqrt{5}\left(\frac{1+\sqrt{5}}{2}\right)^2(4+\sqrt{5})^3,\\ j\left(\frac{-1+i\sqrt{15}}{4}\right)&=+3^3\cdot 5\sqrt{5}\left(\frac{1-\sqrt{5}}{2}\right)^2(4-\sqrt{5})^3.\end{aligned}\right.\tag{13}\]
As they must be, both are real, the first negative and the second positive. The class equation itself is
\[j^2+3^3\cdot 5^2\cdot 283j-3^6\cdot 5^3\cdot 11^3=0.\]

\Figs{\OneFig{FR3_398.12}{12}}
IV. \Sp{Degree of Transformation} \(s=5\). Here the class polygon \(\overline{\mathbf{C}}\) is a quadrilateral with three right angles and one angle \(0\). As \Go{en-fig-FR3_398.12}{Fig. 12} shows, the transformation polygon \(\mathbf{T}\) is formed from four quadrilaterals of this kind arranged around \(\omega=i\). The two vertices \(e_3\) and \(e_3'\) in the network of class polygons, at \(\omega=\mp 2+i\), are fixed points of elliptic substitutions already contained in the transformation group. The two vertices \(e_4\) and \(e_5\), at \(\omega=i\sqrt{5}\) and \(\omega=\frac{5+i\sqrt{5}}{2}\), give the two classes of discriminant \(D=-20\).

Here it is most convenient to choose a function \(\tau(\omega)\) of the transformation polygon \(\mathbf{T}\) so that
\[\tau(i\infty)=\infty,\quad \tau(0)=0\]
and so that \(\tau(\omega)\) is real and positive on the imaginary \(\omega\)-axis. To be sure, this determines the function only up to a positive real factor, which we can choose as follows. In any case \(\tau(\omega)\) is real and negative on the two paired boundary circles that start at \(\omega=0\). If we take the two values of \(\tau(\omega)\) at the points \(e_1(e_1')\) and \(e_2(e_2')\) to be the solutions of the quadratic equation \(\tau^2+\alpha\tau+a=0\), then \(\alpha\) and \(a\) are positive and real. Including a positive real factor in \(\tau\) lets us arrange that \(\alpha=10\). If we further take the two values \(\tau(\pm 2+i)\) (cf. \Go{en-fig-FR3_398.12}{Fig. 12}) to be the roots of equation \(\tau^2+b\tau+c=0\) and the two values \(\tau(i)\) and \NFolio{FR3}{399}\(\tau(\pm 1+i)\) to be the roots of equation \(\tau^2+d\tau+e=0\), we reach in the usual way the expressions
\[J=\frac{(\tau^2+10\tau+a)^3}{f\tau},\quad J-1=\frac{(\tau^2+b\tau+c)(\tau^2+d\tau+e)^2}{f\tau}.\]
We need only note that of the six points with \(J=\infty\) five coincide at \(\tau=\infty\), and the sixth is at \(\tau=0\).

Differentiating these two expressions for \(J\) with respect to \(\tau\) gives the identity
\[\begin{gathered}\frac{1}{5}f\tau^2\frac{dJ}{d\tau}=(\tau^2+10\tau+a)^2\left(\tau^2+4\tau-\frac{a}{5}\right)\\ =(\tau^2+d\tau+e)\left(\tau^4+\frac{4b+3d}{5}\tau^3+\frac{3c+2bd+e}{5}\tau^2+\frac{cd}{5}\tau-\frac{ce}{5}\right).\end{gathered}\]
Since the two factors \((\tau^2+10\tau+a)\) and \((\tau^2+d\tau+e)\) have no linear factor in common, the first factor on the left is identical to the second factor on the right, and the second on the left to the first on the right. Comparing coefficients gives the six equations
\[\begin{gathered}d=4,\quad 5e=-a,\quad ce=-5a^2,\quad cd=100a,\quad 4b+3d=100,\\ 3c+2bd+e=500+10a.\end{gathered}\]
The first five equations give \(b=22\), \(c=25a\), \(d=4\), \(e=-\frac{1}{5}a\), and then the last equation gives \(a=5\). Solving equation \(\tau^2+22\tau+125=0\) gives
\[\tau(\mp 2+i)=-11\pm 2i.\]
Since these two values are exchanged by the transformation \(W\) of \(\mathbf{T}\) into itself, we have
\[\tau\left(\frac{-5}{\omega}\right)=\frac{125}{\tau(\omega)}.\]
Finally, \(\tau=-11+2i\) and \(J=1\) must be corresponding values, which gives \(f=12^3\) as the value of the last unknown coefficient. The expression for \(J\) as a rational function of \(\tau\) is
\[\EqKey{en-eq-1014-14}\begin{aligned}J:(J-1):1&=(\tau^2+10\tau+5)^3\\ &:(\tau^2+22\tau+125)(\tau^2+4\tau-1)^2:12^3\tau.\end{aligned}\tag{14}\]

Substituting the two values
\[\tau(i\sqrt{5})=5\sqrt{5},\quad \tau\left(\frac{\mp 5+i\sqrt{5}}{2}\right)=-5\sqrt{5}\]
gives \emph{the two class invariants for \(D=-20\)},
\[j(i\sqrt{5}),\quad j\left(\frac{-1+i\sqrt{5}}{2}\right)=\pm 2^6\cdot 5\sqrt{5}\left(\frac{1\pm\sqrt{5}}{2}\right)^3(3\pm 2\sqrt{5})^3.\tag{15}\]

\NFolio{FR3}{400}To carry out the second approach, it is best to work with the expression for \((J-1)\) in \(\tau\). We have to solve the equations (bringing in substitution \(W\))
\[\begin{gathered}\frac{(\tau^2+22\tau+125)(\tau^2+4\tau-1)^2}{\tau}=\frac{(\tau'^2+22\tau'+125)(\tau'^2+4\tau'-1)^2}{\tau'},\\ \tau\tau'=125,\end{gathered}\]
which lead for \(\tau\) alone to
\[\tau^4(\tau^2+4\tau-1)^2(\tau^2+22\tau+125)=(\tau^2-500\tau-15625)^2(\tau^2+22\tau+125).\]
The two last factors can be dropped, since they lead back (cf. \Go{en-fig-FR3_398.12}{Fig. 12}) to \(D=-4\). The two quartic equations
\[\tau^2(\tau^2+4\tau-1)\pm(\tau^2-500\tau-15625)=0\]
remain, and they split as follows.
\[\begin{array}{lrl}D=-20, & \tau^2-125=0, & \tau=\pm 5\sqrt{5},\\ D=-19, & \tau^2-14\tau+125=0, & \tau=7\pm 2i\sqrt{19},\\ D=-16, & \tau^2+4\tau+125=0, & \tau=-2\pm 11i,\\ D=-11, & \tau^2+18\tau+125=0, & \tau=-9\pm 2i\sqrt{11}.\end{array}\]
What is new here is \emph{the class invariant for \(D=-19\)},
\[\EqKey{en-eq-1016-16}j\left(\frac{-1+i\sqrt{19}}{2}\right)=-2^{15}\cdot 3^3.\tag{16}\]
The other values of \(\tau\) merely confirm results already known.

V. \Sp{Degree of Transformation} \(s=6\). For now we will use this degree only to compute the two class invariants \(j(i\sqrt{6})\) and \(j\left(i\frac{\sqrt{6}}{2}\right)\), which belong to discriminant \(D=-24\). The discriminant \(D=-23\) is more easily reached from degree \(s=23\). The transformation polygon has already been shown in \Go{en-fig-FR3_306.2}{Fig. 2} (\Go{en-f-FR3-306}{p. 306}), where the network of triangles with horizontal hatching is the one that applies. The lower cusps are at \(\omega=0\), \(\pm 2\), and \(\pm 3\). The vertices of the class polygon at \(\omega=i\sqrt{6}\) and \(\omega=\frac{\mp 12+i\sqrt{6}}{5}\) give the two classes for \(D=-24\).

Here we determine the function \(\tau(\omega)\) of the polygon \(\mathbf{T}\) by specifying
\[\tau(i\infty)=0,\quad \tau(0)=\infty,\quad \tau(\pm 3)=-4.\]
This function is then real and positive on the imaginary axis and real and negative on the entire boundary of \(\mathbf{T}\). Thus if we set \(\tau(\pm 2)=-a\), then \(a\) is positive and real. We call the function \(\tau\) used for \(s=3\) by the name \(\tau_3\) to distinguish it. \Go{en-fig-FR3_306.2}{Fig. 2} shows that of the three points with \(\tau_3=\infty\), one is at \(\tau=\infty\) (\(\omega=0\)), while the other two coincide at \(\tau=-4\) \NFolio{FR3}{401}(\(\omega=\pm 3\)). Of the three zeros, two are at \(\tau=0\) (\(\omega=i\infty\)) and the third is at \(\tau=-a\) (\(\omega=\pm 2\)). We therefore set
\[\tau_3=\frac{\tau^2(\tau+a)}{b(\tau+4)^2}.\]
The three points with \(\tau_3=-1\) coincide at \(\omega=\frac{\mp 3+i\sqrt{3}}{2}\). Thus the equation
\[\tau^2(\tau+a)+b(\tau+4)^2=0\]
has a triple root. This determines \(a=\frac{9}{2}\) and \(b=\frac{27}{2}\) at once. The expression for \(\tau_3\) in terms of \(\tau\) is therefore
\[\EqKey{en-eq-1018-17}\tau_3=\frac{\tau^2(2\tau+9)}{27(\tau+4)^2}.\tag{17}\]
The substitution \(\omega'=\frac{-6}{\omega}\) transforms \(\tau\) into \(\tau'=c\cdot\tau^{-1}\), where \(c\) is easily determined. For this substitution \(W\) exchanges the points \(\omega=\mp 2\) and \(\omega=\pm 3\), and thus also exchanges the two values \(\tau=-4\) and \(\tau=-\frac{9}{2}\). Hence \(c=18\).
\[\tau'=\frac{18}{\tau}\]
Using \Go{en-eq-1018-17}{(17)} we then find
\[\begin{aligned}\tau(i\sqrt{6})&=3\sqrt{2},&\quad \tau\left(\frac{\mp 12+i\sqrt{6}}{5}\right)&=-3\sqrt{2},\\ \tau_3(i\sqrt{6})&=3-2\sqrt{2},&\quad \tau_3\left(\frac{\mp 12+i\sqrt{6}}{5}\right)&=\tau_3\left(\frac{i\sqrt{6}}{2}\right)=3+2\sqrt{2}.\end{aligned}\]
Substituting these values of \(\tau_3\) into \Go{en-eq-1005-7}{(7)} gives \emph{the two class invariants for \(D=-24\)},
\[\left\{\begin{aligned}j(i\sqrt{6})&=2^6\cdot 3^3(1+\sqrt{2})^2(5+2\sqrt{2})^3,\\ j\left(\frac{i\sqrt{6}}{2}\right)&=2^6\cdot 3^3(1-\sqrt{2})^2(5-2\sqrt{2})^3.\end{aligned}\right.\tag{18}\]

VI. \Sp{Degree of Transformation} \(s=7\). The polygon \(\mathbf{T}\) for this case is already shown in \Go{en-fig-FR3_307.3}{Fig. 3} (\Go{en-f-FR3-307}{p. 307}), where again the horizontally hatched triangles are the ones that apply. The class polygon \(\mathbf{C}\) is a circular-arc quadrilateral with angles \(\frac{\pi}{2}\), \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(0\). The vertices \(\omega=i\sqrt{7}\) and \(\omega=\frac{\mp 7+i\sqrt{7}}{2}\) give the two classes for \(D=-28\) and \(D=-7\). The vertices \(\omega=\frac{\mp 5+i\sqrt{3}}{2}\) are fixed points of substitutions already contained in the transformation group \(\mathfrak{T}\), so that the two sides of the polygon starting at each of these vertices are paired. \NFolio{FR3}{402}The two sides starting at \(\omega=0\) are paired as well.

For a function \(\tau(\omega)\) belonging to \(\mathbf{T}\) we specify \(\tau(i\infty)=\infty\) and \(\tau(0)=0\) and require it also to be real and positive on the imaginary \(\omega\)-axis. It is then determined up to a positive real factor. We choose this factor much as we did for \(s=5\). In any case the values \(\tau\left(\frac{\mp 1+i\sqrt{3}}{2}\right)\) and \(\tau\left(\frac{\mp 3+i\sqrt{3}}{2}\right)\) are real and negative. The factor in question is determined if we require these two values to be the roots of the equation
\[\tau^2+5\tau+c=0.\]
Further, let the two values \(\tau\left(\frac{\mp 5+i\sqrt{3}}{2}\right)\) be the roots of
\[\tau^2+a\tau+b=0,\]
and finally let the four values
\[\tau(i),\quad \tau(\mp 1+i),\quad \tau(-3+i)=\tau(-2+i),\quad \tau(3+i)=\tau(2+i)\]
be the roots of the quartic equation
\[\tau^4+d\tau^3+e\tau^2+f\tau+g=0.\]

Here \(J\) is a rational function of the eighth degree in \(\tau\). Of the eight points with \(J=\infty\), seven coincide at \(\tau=\infty\) and one lies at \(\tau=0\). \Go{en-fig-FR3_307.3}{Fig. 3} therefore gives the two expressions
\[\begin{aligned}J&=\frac{(\tau^2+a\tau+b)(\tau^2+5\tau+c)^3}{h\tau},\\ J-1&=\frac{(\tau^4+d\tau^3+e\tau^2+f\tau+g)^2}{h\tau}.\end{aligned}\]
Compute \(\frac{dJ}{d\tau}\) from the two formulas and equate the results. This gives the identity
\[\begin{gathered}(\tau^2+5\tau+c)^2(7\tau^4+(6a+20)\tau^3+(15a+5b+c)\tau^2+10b\tau-bc)\\ =(\tau^4+d\tau^3+e\tau^2+f\tau+g)(7\tau^4+5d\tau^3+3e\tau^2+f\tau-g).\end{gathered}\]
Since the first factors on the left and on the right cannot have a linear factor in common, seven times the first factor on the left is identical to the second factor on the right, and seven times the first factor on the right to the second factor on the left. This gives the equations for the coefficients still unknown,
\[\begin{array}{rrrr}5d=70, & 3e=175+14c, & f=70c, & g=-7c^2,\\ 6a+20=7d, & 15a+5b+c=7e, & 10b=7f, & bc=-7g,\end{array}\]
which give the following values for these coefficients.
\[a=13,\quad b=49,\quad c=1,\quad d=14,\quad e=63,\quad f=70,\quad g=-7.\]
The last unknown coefficient \(h\) is easily determined from the identity
\[h\tau=(\tau^2+a\tau+b)(\tau^2+5\tau+c)^3-(\tau^4+d\tau^3+e\tau^2+f\tau+g)^2.\]
\NFolio{FR3}{403}Using the values \(a\), \(b\), \(\cdots\), we find \(h=1728\). Thus the expression for \(J\) as a rational function of the eighth degree in \(\tau\) is
\[\EqKey{en-eq-1021-19}\begin{aligned}J:(J-1):1&=(\tau^2+13\tau+49)(\tau^2+5\tau+1)^3\\ &:(\tau^4+14\tau^3+63\tau^2+70\tau-7)^2:1728\tau.\end{aligned}\tag{19}\]
For the action of transformation \(W\) on \(\tau\) we again start with \(\tau'=c\cdot\tau^{-1}\). Since the two values of \(\tau\) satisfying equation \(\tau^2+13\tau+49=0\) are exchanged by \(W\), we have \(c=49\).
\[\tau\left(\frac{-7}{\omega}\right)=\frac{49}{\tau(\omega)}.\]

To compute the two invariants \(j(i\sqrt{7})\) and \(j\left(\frac{-1+i\sqrt{7}}{2}\right)\), then, we must substitute \(\tau=\pm 7\) into \Go{en-eq-1021-19}{(19)}. We get as the \emph{class invariants for \(D=-28\)} and \(D=-7\) the values
\[j(i\sqrt{7})=3^3\cdot 5^3\cdot 17^3,\quad j\left(\frac{-1+i\sqrt{7}}{2}\right)=-3^3\cdot 5^3,\tag{20}\]
which confirm result \Go{en-eq-1001-5}{(5)}.

The second approach is also easy to carry out here. We express equation \(j(\omega)-j\left(\frac{-7}{\omega}\right)=0\) in terms of \(\tau\) and drop the factor \((\tau^2+13\tau+49)\) that leads to \(D=-3\). We get
\[\tau^6(\tau^2+5\tau+1)^3=(\tau^2+5\cdot 7^2\tau+7^4)^3,\]
and from this, with \(\varrho\) denoting either of the two complex third roots of unity,
\[\begin{aligned}\tau^2(\tau^2+5\tau+1)&=\tau^2+5\cdot 7^2\tau+7^4,\\ \tau^2(\tau^2+5\tau+1)&=\varrho(\tau^2+5\cdot 7^2\tau+7^4).\end{aligned}\]
The first equation has the solutions
\[\tau=\pm 7,\quad \tau=\frac{-5\pm 3i\sqrt{19}}{2}\]
and leads to the discriminants \(D=-28\) and \(D=-19\) already dealt with. The second equation,
\[\tau^4+5\tau^3+(1-\varrho)\tau^2-5\cdot 7^2\varrho\tau-7^4\varrho=0,\]
leads to the discriminants \(D=-27\), \(-24\), and \(-12\), and accordingly splits into the three equations
\[\tau=8+5\varrho,\quad \tau=-3+5\varrho,\quad \tau^2-10\varrho^2\tau+49\varrho=0.\]
without new adjunctions. The third equation, whose solution introduces the new irrationality \(\sqrt{2}\), gives the class invariants for \(D=-24\). The second value of \(\tau\) gives \(j=2^4\cdot 3^3\cdot 5^3\), which we found in \Go{en-eq-1006-8}{(8)} as the class invariant for \(D=-12\). Thus for \(D=-27\) only the first value remains. It gives as \emph{the class invariant for \(D=-27\)} the value
\[\EqKey{en-eq-1023-21}j\left(\frac{-1+3i\sqrt{3}}{2}\right)=-2^{15}\cdot 3\cdot 5^3.\tag{21}\]

\Figs{\OneFig{FR3_404.13}{13}}
\NFolio{FR3}{404}VII. \Sp{Degree of Transformation} \(s=9\). The transformation polygon for \(s=9\) is shown in \Go{en-fig-FR3_404.13}{Fig. 13}. It splits into four class polygons \(\overline{\mathbf{C}}\), which are circular-arc quadrilaterals with two right angles and two angles \(0\). The two boundary circles starting at each of \(\omega=i\infty\), \(0\), \(+3\), and \(-3\) are paired. The point \(\omega=3i\) and the two paired vertices \(\frac{\mp 9+3i}{2}\) (the latter marked \(e\) in the figure) give the two classes with \(D=-36\). The hatched triangles are images of the positive \(\tau_3\) half-plane, and the unhatched triangles are images of the negative \(\tau_3\) half-plane. One of the three images of the positive \(\tau_3\) half-plane and one of the negative \(\tau_3\) half-plane are cut into pieces by the division into class polygons.

The class invariants \(j(3i)\) and \(j\left(\frac{-1+3i}{2}\right)\) are very easy to compute here. As we can read off from the figure,\Fn{Compare \Go{en-fig-FR3_404.13}{Fig. 13} with \Go{en-fig-FR3_394.10}{Fig. 10} (\Go{en-f-FR3-394}{p. 394}).} \(\mathbf{T}\) gives a \Sp{Riemann} surface over the \(\tau_3\)-plane with three sheets and two branch points that join all three sheets, located at
\[\tau_3(i\infty)=0\text{ and }\tau_3\left(\frac{\mp 3+i\sqrt{3}}{2}\right)=-1.\]
The latter point corresponds to the two paired boundary points of \(\mathbf{T}\) marked \(a\) and \(b\). We thus have a suitable function \(\tau(\omega)\) for this polygon in
\[\tau=-1+\sqrt[3]{\frac{\tau_3+1}{\tau_3}},\quad \tau_3=\frac{1}{\tau(\tau^2+3\tau+3)},\]
with the provision that the cube root is to be taken real on the imaginary \(\omega\)-axis. From the distribution of values of \(\tau_3\) (cf. \Go{en-f-FR3-395}{p. 395}), we can read off for this function \(\tau(\omega)\) that
\[\begin{gathered}\tau(i\infty)=\infty,\quad \tau(0)=0,\\ \tau(-3)=-1+\varrho=\frac{-3+i\sqrt{3}}{2},\quad \tau(+3)=-1+\varrho^2=\frac{-3-i\sqrt{3}}{2}.\end{gathered}\]
Since the last two values are exchanged by transformation \(W\), it takes the form
\[\tau\left(\frac{-9}{\omega}\right)=\frac{3}{\tau(\omega)}.\]
From this we compute at once that
\[\tau(3i)=\sqrt{3},\quad \tau\left(\frac{-9+3i}{2}\right)=-\sqrt{3},\]
\NFolio{FR3}{405}and for \(\tau_3(\omega)\) that
\[\tau_3(3i)=\frac{1}{9+6\sqrt{3}},\quad \tau_3\left(\frac{-9+3i}{2}\right)=\frac{1}{9-6\sqrt{3}}.\]
Substituting these two values in \Go{en-eq-1005-7}{(7)} leads to \emph{the two class invariants for \(D=-36\)},
\[j(3i),\quad j\left(\frac{-1+3i}{2}\right)=\pm 2^4\cdot 3\sqrt{3}(1\pm\sqrt{3})^4(1\pm 2\sqrt{3})^3(2\pm 3\sqrt{3})^3.\tag{22}\]

VIII. \Sp{Degree of Transformation} \(s=10\). This degree is no longer quite as simple as the preceding ones, but it is noteworthy for its method and yields many results. A somewhat fuller treatment may therefore be in order.

1. \emph{Description of the Polygon.} The transformation polygon \(\mathbf{T}\) consisting of \(18\) pairs of triangles is shown in \Go{en-fig-FR3_405.14}{Fig. 14}. Apart from its two straight sides it is bounded by six semicircles that meet the real \(\omega\)-axis at the points \(0\), \(\pm 2\), \(\pm 4\), \(\pm 5\). As always, it consists of four class polygons \(\overline{\mathbf{C}}\), each a circular-arc pentagon with three right angles and two angles \(0\). As we can see, to build \(\mathbf{T}\) from four complete polygons \(\overline{\mathbf{C}}\), we must in two places cut up the triangles of the polygon \(\mathbf{T}\) mentioned at the start, which consists of \(18\) complete pairs of triangles.

\Figs{\OneFig{FR3_405.14}{14}}
As in \Go{en-fig-FR3_405.14}{Fig. 14}, we label the sides and vertices of the upper left class polygon by \(s_1\), \(s_2\), \(\cdots\), \(e_1\), \(e_2\), \(\cdots\). The sides give the following five reflections that generate the extended class group.
\[\begin{gathered}(\overline{S}_1),\quad \omega'=-\overline{\omega};\quad (\overline{S}_2),\quad \omega'=\frac{10}{\overline{\omega}};\quad (\overline{S}_3),\quad \omega'=\frac{10\overline{\omega}+30}{-3\overline{\omega}-10};\\ (\overline{S}_4),\quad \omega'=\frac{9\overline{\omega}+40}{-2\overline{\omega}-9};\quad (\overline{S}_5),\quad \omega'=-\overline{\omega}-10.\end{gathered}\]
The circles of symmetry for reflections \(\overline{S}_2\) and \(\overline{S}_3\) are given by
\[(s_2),\quad \xi^2+\eta^2=10;\quad (s_3),\quad 3(\xi^2+\eta^2)+20\xi+30=0.\]
\NFolio{FR3}{406}Unlike the other three reflections, these two are not yet contained in the extended modular group. The vertices \(e_1\), \(e_2\), \(\cdots\) are at the following positions \(\omega\).
\[\begin{gathered}(e_1),\quad \omega=i\sqrt{10};\quad (e_2),\quad \omega=-3+i;\quad (e_3),\quad \omega=\frac{-30+i\sqrt{10}}{7};\\ (e_4),\quad \omega=-5;\quad (e_5),\quad \omega=i\infty.\end{gathered}\]
The vertices \(e_1\) and \(e_3\) do not yet belong to the modular group. They give the representative forms \((1, 0, 10)\) and \((7, 60, 130)\) for the two classes of forms of discriminant \(D=-40\). The last form is equivalent to the reduced form \((2, 0, 5)\).

The pairing of the boundary curves of polygon \(\mathbf{T}\) can also be given immediately. It is convenient to return to the original shape of \(\mathbf{T}\) with the \(18\) uncut pairs of triangles. First we have the two parabolic substitutions
\[(\overline{S}_5\cdot\overline{S}_1),\quad \omega'=\omega+10;\quad (\overline{S}_2\cdot\overline{S}_5\cdot\overline{S}_1\cdot\overline{S}_2),\quad \omega'=\frac{\omega}{\omega+1},\]
which pair the two sides starting at vertex \(\omega=i\infty\) and the two starting at vertex \(\omega=0\). Next are the two elliptic substitutions of period \(2\),
\[(\overline{S}_2\cdot\overline{S}_3),\quad \omega'=\frac{3\omega+10}{-\omega-3};\quad (\overline{S}_1\cdot\overline{S}_2\cdot\overline{S}_3\cdot\overline{S}_1),\quad \omega'=\frac{3\omega-10}{\omega-3},\]
whose fixed points \((\mp 3+i)\) are given by vertices \(e_2\) and \(e_2'\). Finally there remains the hyperbolic substitution
\[(\overline{S}_1\cdot\overline{S}_4),\quad \omega'=\frac{9\omega+40}{2\omega+9},\]
which takes side \(s_4\) into the symmetrical side \(s_4'\).

This last information is the basis of the algebraic investigation that follows. Note above all that the four vertices at \(\omega=\pm 2\) and \(\omega=\pm 4\) are linked in a cycle of vertices involving \emph{five} pairs of triangles. Similarly the two vertices at \(\omega=\pm 5\) form a cycle with \emph{two} pairs of triangles. From this we infer the orders of the zeros and poles at the cusps of the polygon for the functions \(\tau_2(\omega)\) and \(\tau_5(\omega)\) used for \(s=2\) and \(s=5\).

2. \emph{Construction of the Function \(\tau(\omega)\).} We define the function \(\tau(\omega)\) of degree \(s=10\) uniquely by specifying
\[\tau(i\infty)=\infty,\quad \tau(0)=0,\quad \tau(i\sqrt{10})=\sqrt{5},\]
with the root taken positive. The substitution \(W\) belonging to degree \(10\) then takes the form
\[\tau\left(\frac{-10}{\omega}\right)=\frac{5}{\tau(\omega)}.\]
And if we write
\[\tau(\pm 2)=\tau(\pm 4)=-a,\quad \tau(\pm 5)=\frac{-5}{a},\]
\NFolio{FR3}{407}then \(a\) is a positive real number. The two functions \(\tau_2(\omega)\) and \(\tau_5(\omega)\) introduced above for \(s=2\) and \(s=5\) also belong to the transformation group of degree \(10\) and are thus rational functions of \(\tau(\omega)\), the first of the sixth degree and the second of the third. By fitting the polygons for \(s=2\) and \(s=5\) shown in \Go{en-fig-FR3_393.9}{Figs. 9} (\Go{en-f-FR3-393}{p. 393}) and 12 (\Go{en-f-FR3-398}{p. 398}) into \Go{en-fig-FR3_405.14}{Fig. 14}, we can easily see the following. Five zeros of \(\tau_2\) lie at \(\tau=\infty\) and one at \(\tau=-\frac{5}{a}\), while five poles lie at \(\tau=-a\) and one at \(\tau=0\). Two zeros of \(\tau_5\) coincide at \(\tau=-\frac{5}{a}\), and one lies at \(\tau=0\). Finally, two poles lie at \(\tau=\infty\) and one at \(\tau=-a\). We thus have the two expressions
\[\EqKey{en-eq-1033-23}\tau_2(\omega)=\frac{b(a\tau+5)}{\tau(\tau+a)^5},\quad \tau_5(\omega)=\frac{c\tau(a\tau+5)^2}{\tau+a}.\tag{23}\]

To determine the unknown numbers \(a\), \(b\), \(c\) as quickly as possible, we repeatedly use substitution \(W\) and the corresponding substitutions \(W_2\) and \(W_5\) of degrees \(2\) and \(5\), whose action we found above to be
\[\tau_2\left(\frac{-2}{\omega}\right)=\frac{1}{\tau_2(\omega)},\quad \tau_5\left(\frac{-5}{\omega}\right)=\frac{125}{\tau_5(\omega)}.\]
We also carry out an approximation for \(\lim J=\infty\), starting from formulas \Go{en-eq-999-2}{(2)} and \Go{en-eq-1014-14}{(14)}. As we approach the point \(\omega=i\infty\), it is even simpler to use the expansion variable \(q\), recalling that the initial term in the expansion of \(J\) is given by
\[J=12^{-3}q^{-2}.\]

First, applying transformation \(W\) to \Go{en-eq-1033-23}{(23)} gives
\[\tau_2\left(\frac{-10}{\omega}\right)=\frac{b\tau^5(\tau+a)}{(a\tau+5)^5},\quad \tau_5\left(\frac{-10}{\omega}\right)=\frac{125c(\tau+a)^2}{\tau^2(a\tau+5)},\tag{24}\]
and from this by means of \(W_2\) and \(W_5\) we get
\[\EqKey{en-eq-1035-25}\frac{1}{\tau_2\left(\frac{\omega}{5}\right)}=\frac{b\tau^5(\tau+a)}{(a\tau+5)^5},\quad \tau_5\left(\frac{\omega}{2}\right)=\frac{\tau^2(a\tau+5)}{c(\tau+a)^2}.\tag{25}\]
Multiplying the second equations in \Go{en-eq-1033-23}{(23)} and \Go{en-eq-1035-25}{(25)} gives
\[\tau_5(\omega)\tau_5\left(\frac{\omega}{2}\right)=\left(\frac{\tau(a\tau+5)}{\tau+a}\right)^3.\]
From \Go{en-eq-1014-14}{(14)} and the equation just derived it follows for \(\lim q=0\), \(\lim\tau=\infty\) that
\[\EqKey{en-eq-1035-26}\tau_5(\omega)=q^{-\frac{2}{5}},\quad \tau_5\left(\frac{\omega}{2}\right)=q^{-\frac{1}{5}},\quad a\tau=q^{-\frac{1}{5}}.\tag{26}\]
\NFolio{FR3}{408}Thus the second equation in \Go{en-eq-1033-23}{(23)} gives
\[\tau_5(\omega)=q^{-\frac{2}{5}}=c(a\tau)^2=cq^{-\frac{2}{5}},\quad c=1.\]
Further, from the first equations in \Go{en-eq-1033-23}{(23)} and \Go{en-eq-1035-25}{(25)} we get
\[\frac{1}{\tau_2(\omega)\tau_2\left(\frac{\omega}{5}\right)}=\left(\frac{\tau(\tau+a)}{a\tau+5}\right)^6.\]
But from this equation and \Go{en-eq-999-2}{(2)} we find for \(\lim q=0\) that
\[\frac{1}{\tau_2(\omega)}=\frac{1}{4^3}q^{-1},\quad \frac{1}{\tau_2\left(\frac{\omega}{5}\right)}=\frac{1}{4^3}q^{-\frac{1}{5}},\quad \frac{1}{4^6}q^{-\frac{6}{5}}=\left(\frac{\tau}{a}\right)^6.\]
Using the last equation in \Go{en-eq-1035-26}{(26)} gives \(a^{12}=2^{12}\) and hence \(a=2\), since \(a\) is real and positive. Using this result, we finally get from \Go{en-eq-1033-23}{(23)} and the last equation in \Go{en-eq-1035-26}{(26)}, for \(\lim q=0\),
\[2b=\tau_2(\omega)\tau(\omega)^5=2^6q\cdot\frac{1}{2^5}q^{-1},\quad b=1.\]
In terms of \(\tau(\omega)\) for degree \(10\), the expressions for the functions \(\tau_2\) and \(\tau_5\) are
\[\tau_2(\omega)=\frac{2\tau+5}{\tau(\tau+2)^5},\quad \tau_5(\omega)=\frac{\tau(2\tau+5)^2}{\tau+2}.\tag{27}\]
Substituting the expression for \(\tau_2\) into \Go{en-eq-999-2}{(2)} gives the following expression for \(J(\omega)\) as a rational function of degree \(18\) in \(\tau(\omega)\).
\[\EqKey{en-eq-1035-28}27J=\frac{\left(4\tau(\tau+2)^5+2\tau+5\right)^3}{\tau(2\tau+5)^2(\tau+2)^5}.\tag{28}\]

3. \emph{Calculation of the Class Invariants.} To apply the first approach, we substitute \(\tau=\pm\sqrt{5}\) and get \emph{the two class invariants of discriminant \(D=-40\)},
\[\left\{\begin{aligned}j(i\sqrt{10})&=2^6\cdot 3^3\cdot 5\sqrt{5}(+2+\sqrt{5})^2(+4+3\sqrt{5})^3,\\ j\left(\frac{1}{2}i\sqrt{10}\right)&=2^6\cdot 3^3\cdot 5\sqrt{5}(-2+\sqrt{5})^2(-4+3\sqrt{5})^3.\end{aligned}\right.\tag{29}\]
In accordance with the general theory we need to adjoin \(\sqrt{5}\) to separate the two genera.

In view of the form of transformation \(W\), the second approach leads from \Go{en-eq-1035-28}{(28)} to the equation
\[\begin{gathered}\tau^9(8\tau^7+100\tau^6+520\tau^5+1440\tau^4+2240\tau^3+1860\tau^2+660\tau+25)^3\\ =(\tau^7+132\tau^6+1860\tau^5+11200\tau^4+36000\tau^3+65000\tau^2\\ +62500\tau+25000)^3.\end{gathered}\]
Taking cube roots first splits this equation into the two equations of the tenth degree
\[\begin{gathered}8\tau^{10}+100\tau^9+520\tau^8+1439\tau^7+2108\tau^6-10540\tau^4\\ -35975\tau^3-65000\tau^2-62500\tau-25000=0,\\ 8\tau^{10}+100\tau^9+520\tau^8+(1440-\varrho)\tau^7+(2240-132\varrho)\tau^6\\ +(1860-1860\varrho)\tau^5+(660-11200\varrho)\tau^4+(25-36000\varrho)\tau^3\\ -65000\varrho\tau^2-62500\varrho\tau-25000\varrho=0,\end{gathered}\]
\NFolio{FR3}{409}where in the second equation \(\varrho\) is a complex third root of unity. These equations are further reducible according to the discriminants
\[D=-40,\quad -39,\quad -36,\quad -31,\quad -24,\quad -15,\quad -4.\]
To find the factor equations, it is convenient to start with the equation corresponding to \(\tau_2\),
\[\tau_2(\omega)-\tau_2\left(\frac{-10}{\omega}\right)=\frac{2\tau+5}{\tau(\tau+2)^5}-\frac{\tau^5(\tau+2)}{(2\tau+5)^5}=0,\]
from which, after a short intermediate calculation, we get the six equations
\[\begin{array}{rr}\tau^2=5, & \tau^2+4\tau+5=0,\\ \tau^2+2(1-\varrho)\tau-5\varrho=0, & \tau^2+2(2+\varrho)\tau+5(1+\varrho)=0,\\ \tau^2+2(1+\varrho)\tau+5\varrho=0, & \tau^2-2\varrho\tau-5(1+\varrho)=0.\end{array}\]
A further approach comes from \(\tau_5\),
\[\tau_5(\omega)-\tau_5\left(\frac{-10}{\omega}\right)=\frac{\tau(2\tau+5)^2}{\tau+2}-\frac{125(\tau+2)^2}{\tau^2(2\tau+5)},\]
which gives the factor equations
\[\tau^2=5,\quad 2\tau^2+5(1-\varrho)\tau-10\varrho=0,\quad 2\tau^2+5(2+\varrho)\tau+10(1+\varrho)=0.\]
The two real quadratic factor equations are components of the real equation of the tenth degree and lead to discriminants \(D=-40\) and \(-4\). Removing them leaves the equation of the sixth degree
\[8\tau^6+68\tau^5+248\tau^4+607\tau^3+1240\tau^2+1700\tau+1000=0.\]
This equation admits transformation \(W\) into itself, and thus leads to a cubic equation for the univalent function \(v(\omega)\) of the class polygon, which it is simplest to define by
\[\EqKey{en-eq-1037-30}v=2\left(\tau+\frac{5}{\tau}\right),\quad 2\tau^2-v\tau+10=0.\tag{30}\]
The cubic equation is
\[v^3+17v^2+64v-73=0,\]
and it leads to the three class invariants of discriminant \(D=-31\). But we will set aside any further calculations here, as this discriminant will be more easily reached below.

The second equation of the tenth degree splits without new adjunctions into three quadratic equations and one quartic. The three quadratic equations lead to discriminants \(D=-36\), \(-24\), and \(-15\).
\[\begin{array}{lrl}D=-36, & \tau^2+2(1+\varrho)\tau+5\varrho=0, & \tau=(1\pm 2i)\varrho^2,\\ D=-24, & \tau^2+2(1-\varrho)\tau-5\varrho=0, & \tau=(\pm\sqrt{2}-i\sqrt{3})\varrho^2,\\ D=-15, & 2\tau^2+5(1-\varrho^2)\tau-10\varrho^2=0, & \tau=\frac{\pm\sqrt{5}+5i\sqrt{3}}{4}\varrho.\end{array}\]
Substituting these values of \(\tau\) into \Go{en-eq-1035-28}{(28)} confirms the results above for the class invariants of these three discriminants.

\NFolio{FR3}{410}Only the case \(D=-39\) remains. It has two genera and four classes that can be represented by the reduced forms
\[(1, 1, 10),\quad (3, 3, 4),\quad (2, 1, 5).\quad (2, -1, 5).\]
Only the first two are ambiguous and belong to the principal genus, whereas the last two are opposite. Of the four class invariants
\[j\left(\frac{-1+i\sqrt{39}}{2}\right),\quad j\left(\frac{-3+i\sqrt{39}}{6}\right),\quad j\left(\frac{\mp 1+i\sqrt{39}}{4}\right),\]
the first two are thus real and negative, and the last two are complex conjugates. To compute them we first take the component of the equation of the tenth degree that we have not yet dealt with,
\[\EqKey{en-eq-1039-31}4\tau^4+(14-10\varrho)\tau^3-(23+46\varrho)\tau^2-(120+50\varrho)\tau-100=0.\tag{31}\]
The complex third root of unity \(\varrho\) is an obstacle. To avoid it as long as possible, multiply \Go{en-eq-1039-31}{(31)} by the conjugate equation. This initially gives an equation of the eighth degree,
\[\begin{gathered}16\tau^8+152\tau^7+436\tau^6-70\tau^5-2073\tau^4\\ -350\tau^3+10900\tau^2+19000\tau+10000=0\end{gathered}.\]
Rewriting this equation in terms of the quantity \(v\) introduced in \Go{en-eq-1037-30}{(30)} gives the following quartic equation for \(v\).
\[\EqKey{en-eq-1039-32}v^4+19v^3+29v^2-1175v-5633=0.\tag{32}\]
We have here a particularly simple \emph{resolvent equation of the class equation for \(D=-39\)}. In keeping with the two genera, after adjoining \(\sqrt{13}\) (cf. \Go{en-f-FR3-384}{p. 384}) it must split into two quadratic equations, which we can indeed find at once in the form
\[v^2+\frac{19\mp 5\sqrt{13}}{2}v+10\mp 21\sqrt{13}=0.\]
The first equation has the real roots
\[v=-\frac{19-5\sqrt{13}}{4}\pm\frac{7+2\sqrt{13}}{2}\sqrt{\frac{-1+\sqrt{13}}{2}}\]
and the second the two complex conjugate roots
\[v=-\frac{19+5\sqrt{13}}{4}\pm i\frac{7-2\sqrt{13}}{2}\sqrt{\frac{1+\sqrt{13}}{2}}.\]

To compute the class invariants themselves, we naturally cannot avoid using the complex third root of unity. Once we adjoin the irrationality \(\sqrt{13}\) needed to separate the genera and the square root \(\sqrt{-39}\) of the discriminant, \(\varrho\) is rationally known. We first deduce from \Go{en-eq-1039-31}{(31)} and \Go{en-eq-1037-30}{(30)} the equations
\[\begin{gathered}4\left(\tau^2-\frac{25}{\tau^2}\right)+19\left(\tau-\frac{5}{\tau}\right)-5(1+2\varrho)\left(\tau+\frac{5}{\tau}\right)-23(1+2\varrho)=0,\\ \left(\tau-\frac{5}{\tau}\right)(2v+19)-(1+2\varrho)\left(\frac{5}{2}v+23\right)=0\end{gathered}.\]
\NFolio{FR3}{411}Using equation \Go{en-eq-1037-30}{(30)} again gives the following uniquely determined expression for \(\tau\) in terms of \(\varrho\) and \(v\).
\[4\tau=v+(1+2\varrho)\frac{5v+46}{2v+19}.\]
To the four values of \(v\) correspond as many values of \(\tau\), which give the class invariants when substituted in \Go{en-eq-1035-28}{(28)}. Naturally \(\varrho\) no longer occurs in the expressions for the two real class invariants, so \(\sqrt{\frac{-1+\sqrt{13}}{2}}\) remains the only irrationality.

The class field \(\mathfrak{K}\) for \(D=-39\) has degree \(8\) and, since some of the classes are non-ambiguous, is also the splitting field of the class equation. We can define \(\mathfrak{K}\) by
\[\mathfrak{K}=\left(\mathfrak{R}, \sqrt{\frac{-1+\sqrt{13}}{2}}, \sqrt{\frac{-1-\sqrt{13}}{2}}\right).\]
The product of the two adjoined irrationalities is then \(i\sqrt{3}\), and the difference of their squares equals \(\sqrt{13}\), so we get the square root of the discriminant as a natural irrationality of the class equation as well. If we wish to construct \(\mathfrak{K}\) step by step through its real divisors, we can also write
\[\mathfrak{K}=\left(\mathfrak{R}, \sqrt{13}, \sqrt{\frac{-1+\sqrt{13}}{2}}, i\sqrt{3}\right).\]

IX. \Sp{Degree of Transformation} \(s=13\). The highest prime degree with a transformation polygon \(\mathbf{T}\) of genus \(0\) is \(s=13\). The polygon \(\mathbf{T}\) has the shape shown in \Go{en-fig-FR3_411.15}{Fig. 15} and consists of \(14\) pairs of triangles. The class polygon is again set off by the heavy boundary. It consists of two circular-arc pentagons with three right angles, one angle \(\frac{\pi}{3}\), and one angle \(0\). All sides of each pentagon are circles of symmetry of reflections of the extended \NFolio{FR3}{412}class group \(\overline{\mathfrak{C}}\). Apart from the two straight sides marked \(s_1\) and \(s_5\) in the figure, they are the three circles and reflections
\[\begin{array}{lrl}(s_2) & \xi^2+\eta^2-13=0, & \omega'=\frac{13}{\overline{\omega}},\\[7pt] (s_3) & 3(\xi^2+\eta^2)+26\xi+52=0, & \omega'=\frac{13\overline{\omega}+52}{-3\overline{\omega}-13},\\[7pt] (s_4) & \xi^2+\eta^2+13\xi+39=0, & \omega'=\frac{13\overline{\omega}+78}{-2\overline{\omega}-13}.\end{array}\]
The vertices marked \(e_1\) and \(e_4\) lie at \(\omega=i\sqrt{13}\) and \(\omega=\frac{-13+i\sqrt{13}}{2}\) and give representative forms \((1, 0, 13)\) and \((2, 2, 7)\) for the two classes of forms with \(D=-52\). The vertices \(e_2\) and \(e_3\) are fixed points of the substitutions in the group \(\mathfrak{T}\),
\[\omega'=\frac{4\omega+13}{-\omega-3},\quad \omega'=\frac{5\omega+26}{-\omega-5},\]
which pair the sides of \(\mathbf{T}\) starting from the vertices as indicated by the arrows. The sides of \(\mathbf{T}\) numbered 1 and 2 are also paired, as are sides 3 and 4. The corresponding substitutions are
\[2\to 1,\quad \omega'=\frac{6\omega+13}{-\omega-2};\quad 3\to 4,\quad \omega'=\frac{6\omega-13}{\omega-2}.\]
The rest of \Go{en-fig-FR3_411.15}{Fig. 15} should be easy to understand.

\Figs{\OneFig{FR3_411.15}{15}}
We fix the univalent function \(\tau(\omega)\) by specifying
\[\tau(i\infty)=\infty,\quad \tau(0)=0,\quad \tau(i\sqrt{13})=\sqrt{13}.\]
Then the two substitutions \(W\) and \(\overline{W}\) correspond to the transformations
\[\tau'=\frac{13}{\tau},\quad \tau'=\frac{13}{\overline{\tau}},\]
where \(\overline{\tau}\) is the complex conjugate of \(\tau\). The three circular arcs \(s_2\), \(s_3\), \(s_4\) and their reflections in the imaginary axis give in the \(\tau\)-plane the circle of radius \(\sqrt{13}\) about the origin \(\tau=0\). It follows that the product of the two values \(\tau\left(\frac{\mp 7+i\sqrt{3}}{2}\right)\) equals \(13\), as does the product of the values \(\tau(\mp 5+i)\). Let these two pairs of values be the solutions of the real quadratic equations
\[\tau^2+\alpha\tau+13=0,\quad \tau^2+a\tau+13=0.\]
\NFolio{FR3}{413}In this way \Go{en-fig-FR3_411.15}{Fig. 15} has led us to the following expressions for \(J\) as a rational function of the fourteenth degree in \(\tau\).
\[\begin{aligned}J&=\frac{(\tau^2+\alpha\tau+13)(\tau^4+\beta\tau^3+\gamma\tau^2+\delta\tau+\varepsilon)^3}{h\tau},\\ J-1&=\frac{(\tau^2+a\tau+13)(\tau^6+b\tau^5+c\tau^4+d\tau^3+e\tau^2+f\tau+g)^2}{h\tau}.\end{aligned}\]

The method used so far lets us compute the \(13\) unknown coefficients. We first get \(14\) equations for the \(12\) coefficients in the numerators, from which we get \(\varepsilon=1\) and \(g=-1\) directly. The remaining coefficients, to be sure, take a little more calculation. This calculation was first carried out by J. \Sp{Gierster} at \Sp{Klein}'s suggestion.\Fn{Cf. \Sp{Klein}'s account in Mathem. Annalen, vol. 14, p. 143.} Confirmation of \Sp{Gierster}'s calculation by the analytical methods to be discussed below can be found in ``E. F.'' II, 424 ff. The expression for \(J\) as a rational function of \(\tau\) is
\[\EqKey{en-eq-1045-33}\begin{aligned}J:(J-1):1&=(\tau^2+5\tau+13)(\tau^4+7\tau^3+20\tau^2+19\tau+1)^3\\ &:(\tau^2+6\tau+13)(\tau^6+10\tau^5+46\tau^4+108\tau^3\\ &\quad +122\tau^2+38\tau-1)^2\\ &:1728\tau.\end{aligned}\tag{33}\]

Substituting the two values \(\tau=\pm\sqrt{13}\) first gives \emph{the two class invariants for \(D=-52\)},
\[j(i\sqrt{13}),\quad j\left(\frac{-1+i\sqrt{13}}{2}\right)=2^6\cdot 3^3\cdot 5^3\left(\frac{3\pm\sqrt{13}}{2}\right)^3(6\pm\sqrt{13})^3.\tag{34}\]

It is convenient to start the second approach to calculating the class invariants from the equation
\[\left(j(\omega)-12^3\right)-\left[j\left(\frac{-13}{\omega}\right)-12^3\right]=0.\]
From \Go{en-eq-1045-33}{(33)}, after removing the factor \((\tau^2+6\tau+13)\) that does not concern us, we get the two equations
\[\begin{gathered}\tau^{12}+10\tau^{11}+46\tau^{10}+108\tau^9+122\tau^8+38\tau^7-\tau^6\\ =\pm(\tau^6-38\cdot 13\tau^5-122\cdot 13^2\tau^4-108\cdot 13^3\tau^3-46\cdot 13^4\tau^2-10\cdot 13^5\tau-13^6),\end{gathered}\]
which are easy to take further. Dividing by \(\tau^6\) and putting the equation with the lower sign first gives
\[\begin{gathered}\left(\tau^6-\frac{13^6}{\tau^6}\right)+10\left(\tau^5-\frac{13^5}{\tau^5}\right)+46\left(\tau^4-\frac{13^4}{\tau^4}\right)+108\left(\tau^3-\frac{13^3}{\tau^3}\right)+122\left(\tau^2-\frac{13^2}{\tau^2}\right)\\ +38\left(\tau-\frac{13}{\tau}\right)=0,\\ \left(\tau^6+\frac{13^6}{\tau^6}\right)+10\left(\tau^5+\frac{13^5}{\tau^5}\right)+46\left(\tau^4+\frac{13^4}{\tau^4}\right)+108\left(\tau^3+\frac{13^3}{\tau^3}\right)+122\left(\tau^2+\frac{13^2}{\tau^2}\right)\\ +38\left(\tau+\frac{13}{\tau}\right)-2=0.\end{gathered}\]
\NFolio{FR3}{414}In the first case we can set aside the solutions \(\tau=\pm\sqrt{13}\), which lead back to \(D=-52\). If we then define a function \(v(\omega)\) of the class polygon by
\[v=\tau+\frac{13}{\tau},\quad \tau^2-v\tau+13=0,\]
we reach the two equations of the fifth and sixth degrees for \(v\),
\[\begin{gathered}v^5+10v^4-6v^3-282v^2-567v+324=0,\\ v^6+10v^5-32v^4-542v^3-749v^2+4276v+7980=0.\end{gathered}\]
These equations must be reducible in the rational field, according to the discriminants \(D=-51\), \(-48\), \(-43\), \(-36\), \(\cdots\). In fact we find the following decompositions.
\[\begin{gathered}(v+4)(v^2-27)(v^2+6v-3)=0,\\ (v-3)(v+2)(v+5)(v+7)(v^2-v-38)=0.\end{gathered}\]
Solve all the factor equations and compute the corresponding \(\tau\). The resulting values of \(\tau\) are easily assigned to the discriminants \(D=-51\), \(-48\), \(-43\), \(\cdots\) by the numerical irrationalities that occur. Besides confirming earlier calculations, we find three new cases here.
\[\begin{array}{lrl}D=-43, & v=3, & \tau=\frac{3\pm i\sqrt{43}}{2},\\[7pt] D=-48, & v^2-27=0, & \tau=\frac{\pm 3\sqrt{3}+5i}{2},\quad \tau=\frac{\pm 3\sqrt{3}-5i}{2},\\[7pt] D=-51, & v^2-v-38=0, & \tau=\frac{-1\pm i\sqrt{51}}{2}\cdot\frac{-1+i\sqrt{3}}{2},\\[7pt] & & \tau=\frac{-1\pm i\sqrt{51}}{2}\cdot\frac{-1-i\sqrt{3}}{2}.\end{array}\]
From these we get \emph{the five class invariants for discriminants \(D=-43\), \(-48\), and \(-51\)},
\[\EqKey{en-eq-1047-35}\left\{\begin{aligned}&D=-43,\quad j\left(\frac{-1+i\sqrt{43}}{2}\right)=-2^{18}\cdot 3^3\cdot 5^3,\\ &D=-48,\quad\left\{\begin{aligned}j(2i\sqrt{3})&=3^4\cdot 5^3\cdot\sqrt{3}(2+\sqrt{3})^5(+4+3\sqrt{3})^3(-1+\sqrt{3})^4,\\ j\left(\frac{2i\sqrt{3}}{3}\right)&=3^4\cdot 5^3\cdot\sqrt{3}(2-\sqrt{3})^5(-4+3\sqrt{3})^3(+1+\sqrt{3})^4,\end{aligned}\right.\\ &D=-51,\quad\left\{\begin{aligned}j\left(\frac{-1+i\sqrt{51}}{2}\right)&=-2^{14}\cdot 3^3(4+\sqrt{17})^{3}\left(\frac{1+\sqrt{17}}{2}\right)^2\frac{3+\sqrt{17}}{2},\\ j\left(\frac{-3+i\sqrt{51}}{6}\right)&=-2^{14}\cdot 3^3(-4+\sqrt{17})^{3}\left(\frac{1-\sqrt{17}}{2}\right)^2\frac{-3+\sqrt{17}}{2}.\end{aligned}\right.\end{aligned}\right.\tag{35}\]

X. \Sp{Degree of Transformation} \(s=25\). The highest degree for which the transformation polygon \(\mathbf{T}\) has genus \(0\) is \(s=25\). \NFolio{FR3}{415}This polygon \(\mathbf{T}\) is shown in \Go{en-fig-FR3_415.16}{Fig. 16}. For simplicity the figure shows only its left half, to which we must therefore add its mirror image in the imaginary \(\omega\)-axis. Let the sides numbered 1, 2, \(\cdots\) have the symmetrical sides \(1'\), \(2'\), \(\cdots\) corresponding to them on the right. The polygon \(\mathbf{T}\) is made up of five transformation polygons of degree \(s=5\) (cf. \Go{en-fig-FR3_398.12}{Fig. 12}, \Go{en-f-FR3-398}{p. 398}). The hatched circular-arc quadrilaterals are images of the positive \(\tau_5\) half-plane.

\Figs{\OneFig{FR3_415.16}{16}}
The class polygon \(\overline{\mathbf{C}}\), marked as usual in the figure, is a circular-arc hexagon with three angles \(0\) and three right angles. The three angles \(0\) are at the cusps \(\omega=i\infty\), \(\omega=-10\), and \(\omega=-5\). Of the other three vertices, \(e_1\) and \(e_2\) lie at \(\omega=5i\) and \(\omega=\frac{-25+5i}{2}\). They give the representative forms \((1, 0, 25)\) and \((2, 50, 325)\) for the two classes of discriminant \(D=-100\). The last vertex \(e_3\) lies at \(\omega=-7+i\) and is the fixed point of the substitution
\[\omega'=\frac{7\omega+50}{-\omega-7},\]
already contained in the transformation group \(\mathfrak{T}\). Apart from the two straight lines, the sides of the class polygon \(\overline{\mathbf{C}}\) are marked \(s_1\), \(s_2\), \(s_3\), \(s_4\) in the figure. Their equations and the corresponding reflections are given by
\[\begin{array}{lrl}(s_1), & \xi^2+\eta^2=25, & \overline{V}_1(\omega)=\frac{25}{\overline{\omega}},\\[7pt] (s_2), & \xi^2+\eta^2+25\xi+150=0, & \overline{V}_2(\omega)=\frac{25\overline{\omega}+300}{-2\overline{\omega}-25},\\[7pt] (s_3), & 3(\xi^2+\eta^2)+50\xi+200=0, & \overline{V}_3(\omega)=\frac{25\overline{\omega}+200}{-3\overline{\omega}-25},\\[7pt] (s_4), & 2(\xi^2+\eta^2)+25\xi+75=0, & \overline{V}_4(\omega)=\frac{25\overline{\omega}+150}{-4\overline{\omega}-25}.\end{array}\]

The pairing of the boundary curves of \(\mathbf{T}\) is partly indicated in the figure by arrows. Besides the elliptic substitutions with fixed points \((\mp 7+i)\) and the parabolic substitution \(\omega'=\omega+25\), \NFolio{FR3}{416}we must also consider five parabolic substitutions with fixed points \(-10\), \(-5\), \(0\), \(5\), \(10\). The first three are given by
\[\overline{V}_2\left(\overline{V}_3(\omega)\right)=\frac{11\omega+100}{-\omega-9},\quad \overline{V}_4\left(\overline{V}_1(\omega)\right)=\frac{6\omega+25}{-\omega-4},\quad \omega'=\frac{\omega}{\omega+1}.\]
The sides marked with numbers are paired as follows.
\[\begin{aligned}1&\to 4,\quad \omega'=\frac{2\omega+25}{-\omega-12};&\quad 2&\to 3,\quad \omega'=\frac{3\omega+25}{-\omega-8};\\ 1'&\to 4',\quad \omega'=\frac{2\omega-25}{\omega-12};&\quad 2'&\to 3',\quad \omega'=\frac{3\omega-25}{\omega-8}.\end{aligned}\]

What is fundamental now is the fact that the class polygon admits a further extension. Indeed the elliptic substitution of period \(3\),
\[\EqKey{en-eq-1052-36}\omega'=\frac{10\omega+75}{-\omega-5},\tag{36}\]
with the fixed point \(\omega=\frac{-15+5i\sqrt{3}}{2}\) marked in the figure, takes the hexagon \(\overline{\mathbf{C}}\) into itself. It permutes the vertices \(e_1\), \(e_2\), \(e_3\) cyclically, and likewise the cusps \(i\infty\), \(-10\), \(-5\).\Fn{Such further extensions of the class group occur generally for composite degrees and will often be used below. The class polygon for \(s=10\) shown in \Go{en-fig-FR3_405.14}{Fig. 14} can be extended by a reflection whose circle of symmetry and formula are given by
\[\xi^2+\eta^2+10\xi+20=0.\quad \omega'=\frac{5\overline{\omega}+20}{-\overline{\omega}-5}.\]
It is easy to see the same thing for the class polygons for \(s=6\) and \(s=4\). According to a personal communication, E. \Sp{Bessel-Hagen} has studied this extension of the class groups for composite degrees \(s\) in general.}

Now introduce a function \(\tau(\omega)\) of the transformation polygon by specifying
\[\begin{gathered}\tau(i\infty)=\infty,\quad \tau(0)=0,\\ \tau\left(\frac{-25}{\omega}\right)=\frac{5}{\tau(\omega)},\quad \tau(5i)=\sqrt{5},\quad \tau\left(\frac{-25+5i}{2}\right)=-\sqrt{5}.\end{gathered}\]
We then define a function \(v(\omega)\) of the class polygon by
\[\EqKey{en-eq-1053-37}v(\omega)=\tau(\omega)+\frac{5}{\tau(\omega)},\quad \tau^2-v\tau+5=0,\tag{37}\]
which gives the values at the vertices
\[v(5i)=2\sqrt{5},\quad v\left(\frac{-25+5i}{2}\right)=-2\sqrt{5},\quad v(i\infty)=\infty.\]
Under \Go{en-eq-1052-36}{(36)}, this function itself undergoes an elliptic substitution of period \(3\). If we were to introduce \(v\) independently, \NFolio{FR3}{417}requiring only that the class polygon \(\overline{\mathbf{C}}\) lying to the left of the imaginary \(\omega\)-axis be an image of the positive \(v\) half-plane and that \(v(i\infty)=\infty\), then we could fix \(v\) by prescribing an arbitrary elliptic substitution of period \(3\) for \(v\) corresponding to \Go{en-eq-1052-36}{(36)}. But to reach the \(v\) already chosen in \Go{en-eq-1053-37}{(37)}, we must determine the substitution in \(v\) so that it takes the value \(v=2\sqrt{5}\) to \(-2\sqrt{5}\). The simplest way to do this is to prescribe for the substitution in \(v\) the fixed points \(v=\frac{-5\pm i\sqrt{15}}{2}\) and hence the form
\[\EqKey{en-eq-1053-38}v'=\frac{(5+\sqrt{5})v+20}{-2v-(5-\sqrt{5})}.\FnM{en27}\tag{38}\]\par\nobreak \FnT{en27}{To be sure, the conditions stated in the text for the substitution in \(v\) still leave one coefficient of this substitution undetermined. But the calculation that follows, which leads back to correct formulas for the transformation of the fifth degree, shows that \Go{en-eq-1053-38}{(38)} is indeed the substitution for the \(v\) chosen in \Go{en-eq-1053-37}{(37)}.}

From this we get the following further distribution of values.
\[v(-10)=-\frac{5+\sqrt{5}}{2},\quad v(-5)=-\frac{5-\sqrt{5}}{2},\quad v(-7+i)=-2.\]
The four values of \(\tau\) at the cusps \(\pm 5\), \(\pm 10\) of the polygon are therefore the roots of the equation
\[\left(\tau+\frac{5}{\tau}+\frac{5+\sqrt{5}}{2}\right)\left(\tau+\frac{5}{\tau}+\frac{5-\sqrt{5}}{2}\right)=0,\]
or, after rearranging,
\[\tau^4+5\tau^3+15\tau^2+25\tau+25=0.\]

The function \(\tau_5(\omega)\) used for \(s=5\) is a polynomial of the fifth degree in \(\tau\), with \(\tau=0\) and the four roots of the preceding equation as its zeros. So we put
\[\tau_5(\omega)=c\tau(\tau^4+5\tau^3+15\tau^2+25\tau+25),\]
where \(c\) is a positive real constant. To determine \(c\) we apply substitution \(\omega'=\frac{-25}{\omega}\) and use the behavior of \(\tau_5\) under substitution \(\omega'=\frac{-5}{\omega}\) established on \Go{en-f-FR3-399}{p. 399}. We get
\[\frac{1}{\tau_5\left(\frac{\omega}{5}\right)}=\frac{c}{\tau^5}(\tau^4+5\tau^3+15\tau^2+25\tau+25),\]
where if no argument is given it is always to be read as \(\omega\). For \(\lim\omega=i\infty\) we have approximately
\[\tau_5(\omega)=c\tau(\omega)^5,\quad \tau_5\left(\frac{\omega}{5}\right)=\frac{\tau(\omega)}{c},\]
\NFolio{FR3}{418}from which we get
\[\tau_5(\omega)=c^6\tau_5\left(\frac{\omega}{5}\right)^5.\]
But by \Go{en-eq-1014-14}{(14)} on \Go{en-f-FR3-399}{p. 399} we also have approximately
\[\tau_5(\omega)=q^{-\frac{2}{5}},\text{ so }c^6=1,\quad c=1.\]
The expression for the function \(\tau_5\) used for \(s=5\) in terms of the present \(\tau\) is
\[\EqKey{en-eq-1055-39}\tau_5(\omega)=\tau(\tau^4+5\tau^3+15\tau^2+25\tau+25).\tag{39}\]

Since for \(\omega=-7+i\) we have
\[v(-7+i)=-2,\quad \tau=-1+2i,\]
we further compute
\[\tau_5(-7+i)=\tau^3\left(v+\frac{5+\sqrt{5}}{2}\right)\left(v+\frac{5-\sqrt{5}}{2}\right)=-11+2i.\]
This value checks against \Go{en-eq-1014-14}{(14)} on \Go{en-f-FR3-399}{p. 399}, and so confirms substitution \Go{en-eq-1053-38}{(38)}. Finally, substituting the expression for \(\tau_5\) in terms of \(\tau\) into equation \Go{en-eq-1014-14}{(14)} on \Go{en-f-FR3-399}{p. 399} gives as the expression for \(J\) in terms of the function \(\tau\) belonging to \(s=25\),
\[\begin{aligned}J:(J-1):1&=(\tau^{10}+10\tau^9+55\tau^8+200\tau^7+525\tau^6+1010\tau^5\\ &\quad +1425\tau^4+1400\tau^3+875\tau^2+250\tau+5)^3\\ &:(\tau^2+2\tau+5)(\tau^4+4\tau^3+9\tau^2+10\tau+5)^2(\tau^{10}\\ &\quad +10\tau^9+55\tau^8+200\tau^7+525\tau^6+1004\tau^5\\ &\quad +1395\tau^4+1310\tau^3+725\tau^2+100\tau-1)^2\\ &:1728\tau(\tau^4+5\tau^3+15\tau^2+25\tau+25).\end{aligned}\tag{40}\]

To calculate the class invariants of degree \(s=25\), we work through the function \(\tau_5\), whose expression in terms of \(\tau\) is given by \Go{en-eq-1055-39}{(39)} and in terms of which \(j\) takes the form
\[\EqKey{en-eq-1057-41}j=\frac{(\tau_5^2+10\tau_5+5)^3}{\tau_5}.\tag{41}\]
The first approach gives the invariants \(j(5i)\) and \(j\left(\frac{-1+5i}{2}\right)\) by setting \(\tau=\pm\sqrt{5}\). We find
\[\tau_5=125(2+\sqrt{5})=5^3\left(\frac{1+\sqrt{5}}{2}\right)^3\]
and get \emph{the two class invariants for \(D=-100\)},
\[j(5i),\quad j\left(\frac{-1+5i}{2}\right)=2^6\cdot 3^3\left(\frac{1\pm\sqrt{5}}{2}\right)^{12}(4\pm\sqrt{5})^3(8\mp\sqrt{5})^3(3\pm 4\sqrt{5})^3.\tag{42}\]
\NFolio{FR3}{419}The second approach \(j(\omega)-j\left(\frac{-25}{\omega}\right)=0\) is again much more productive, giving for \(\tau\) the equation of degree \(54\),
\[\begin{aligned}&(\tau^{18}+10\tau^{17}+55\tau^{16}+200\tau^{15}+525\tau^{14}+1010\tau^{13}+1425\tau^{12}+1400\tau^{11}\\ &\quad +875\tau^{10}+250\tau^9+5\tau^8)^3=(\tau^{10}+250\tau^9+5\cdot 875\tau^8+5^2\cdot 1400\tau^7\\ &\quad +5^3\cdot 1425\tau^6+5^4\cdot 1010\tau^5+5^5\cdot 525\tau^4+5^6\cdot 200\tau^3+5^7\cdot 55\tau^2\\ &\quad +5^8\cdot 10\tau+5^9)^3.\end{aligned}\]
Taking cube roots on the left and right gives three equations of degree \(18\), of which the one with real coefficients is easy to take further. After division by \(\tau^9\) it takes the form
\[\begin{gathered}\left(\tau^9-\frac{5^9}{\tau^9}\right)+10\left(\tau^8-\frac{5^8}{\tau^8}\right)+55\left(\tau^7-\frac{5^7}{\tau^7}\right)+200\left(\tau^6-\frac{5^6}{\tau^6}\right)+525\left(\tau^5-\frac{5^5}{\tau^5}\right)\\ +1010\left(\tau^4-\frac{5^4}{\tau^4}\right)+1425\left(\tau^3-\frac{5^3}{\tau^3}\right)+1400\left(\tau^2-\frac{5^2}{\tau^2}\right)+875\left(\tau-\frac{5}{\tau}\right)=0.\end{gathered}\]
The component \(\tau^2-5=0\) of this equation no longer concerns us, since it leads back to discriminant \(D=-100\). The other component, after we introduce \(v\) according to \Go{en-eq-1053-37}{(37)}, takes the form
\[v^8+10v^7+20v^6-100v^5-475v^4-490v^3+550v^2+1300v+624=0.\]
The left-hand side of this equation splits into six factors in the rational field.
\[(v+1)(v+2)(v+3)(v+4)(v^2-2)(v^2-13)=0.\]
The values of \(\tau\) and \(\tau_5\) corresponding to the individual roots \(v\) are
\[\begin{array}{llll}\text{1.} & v=-1, & \tau=\frac{-1\pm i\sqrt{19}}{2}, & \tau_5=7\mp 2i\sqrt{19}=\tau^3,\\[7pt] \text{2.} & v=-2, & \tau=-1\pm 2i, & \tau_5=-11\pm 2i=-\tau^3,\\ \text{3.} & v=-3, & \tau=\frac{-3\pm i\sqrt{11}}{2}, & \tau_5=-9\mp 2i\sqrt{11}=-\tau^3,\\[7pt] \text{4.} & v=-4, & \tau=-2\pm i, & \tau_5=-2\pm 11i=\tau^3,\\ \text{5.} & v=\sqrt{2}, & \tau=\frac{1\pm 3i}{\sqrt{2}}, & \tau_5=-(7+5\sqrt{2})\frac{13\pm 9i}{\sqrt{2}}\\[7pt] & & & \quad =(1+\sqrt{2})^3\tau^3,\\ \text{6.} & v=\sqrt{13}, & \tau=\frac{\sqrt{13}\pm i\sqrt{7}}{2}, & \tau_5=(18+5\sqrt{13})(-\sqrt{13}\pm 4i\sqrt{7})\\[7pt] & & & \quad =\left(\frac{3+\sqrt{13}}{2}\right)^3\tau^3.\end{array}\]
\NFolio{FR3}{420}The values of \(\tau_5\), substituted into \Go{en-eq-1057-41}{(41)}, give \emph{the class invariants for \(D=-19\), \(-4\), \(-11\), \(-16\), \(-64\), \(-91\).}\Fn{The appearance here of the discriminants \(D=-4\), \(-11\), and \(-16\) need not be surprising. For example, the forms of discriminant \(-11\), when multiplied by \(3\), are (derived) forms of discriminant \(-99\).}
\[\begin{array}{ll}\text{1.} & v=-1,\quad D=-19,\quad j\left(\frac{-1+i\sqrt{19}}{2}\right)=-2^{15}\cdot 3^3,\\[7pt] \text{2.} & v=-2,\quad D=-4,\quad j(i)=2^6\cdot 3^3,\\ \text{3.} & v=-3,\quad D=-11,\quad j\left(\frac{-1+i\sqrt{11}}{2}\right)=-2^{15},\\[7pt] \text{4.} & v=-4,\quad D=-16,\quad j(2i)=2^3\cdot 3^3\cdot 11^3,\\ \text{5.} & v=\sqrt{2},\quad j(4i)=2\sqrt{2}\cdot 3^3(1+\sqrt{2})^9(7+\sqrt{2})^3(3+4\sqrt{2})^3,\\ & D=-64,\quad j\left(\frac{-1+2i}{2}\right)=-2\sqrt{2}\cdot 3^3(1-\sqrt{2})^9(7-\sqrt{2})^3(3-4\sqrt{2})^3,\\[7pt] \text{6.} & v=\sqrt{13},\quad j\left(\frac{-1+i\sqrt{91}}{2}\right)=-2^{15}\cdot 3^3\left(\frac{3+\sqrt{13}}{2}\right)^6(10+3\sqrt{13})^3,\\[7pt] & D=-91,\quad j\left(\frac{-3+i\sqrt{91}}{10}\right)=2^{15}\cdot 3^3\left(\frac{3-\sqrt{13}}{2}\right)^6(-10+3\sqrt{13})^3.\end{array}\]
The discriminants \(D=-11\), \(-64\), and \(-91\) are new, and two of them are confirmed below. The two equations of degree \(18\) with complex coefficients lead to the two cases \(D=-96\) and \(-84\), in both of which \(h=4\). But these discriminants are more easily reached in another way.

XI. \Sp{Degrees of Transformation} \(s=8\), \(12\), \(16\) \Sp{and} \(18\). These last four degrees of transformation, for which the transformation polygons still have genus \(0\), are easy to deal with on the same principles by going back to the degrees that divide them.

\Figs{\OneFig{FR3_420.17}{17}}
1. \(s=8\). The transformation polygon \(\mathbf{T}\) has the shape shown in \Go{en-fig-FR3_420.17}{Fig. 17}. We label its four lower semicircles \((-4, -2)\), \((-2, 0)\), \(\cdots\). They are paired by the following substitutions of the group.
\[\begin{aligned}(-2, 0)&\to(0, 2),\quad \omega'=\frac{\omega}{\omega+1};\\ (-4, -2)&\to(2, 4),\quad \omega'=\frac{3\omega+8}{\omega+3}.\end{aligned}\]
As the figure shows, the class polygon \(\overline{\mathbf{C}}\) is a circular-arc quadrilateral with two angles \(0\) and two right angles. One circular side is the circle of symmetry of reflection \(\overline{W}\). For the other, \NFolio{FR3}{421}its equation and the reflection, which already belongs to the group \(\overline{\mathfrak{T}}\), are given by
\[\xi^2+\eta^2+6\xi+8=0,\quad \omega'=\frac{3\overline{\omega}+8}{-\overline{\omega}-3}.\]
The vertices \(e_1\) and \(e_2\) at \(\omega=2i\sqrt{2}\) and \(\omega=\frac{-8+2i\sqrt{2}}{3}\) give the representative forms \((1, 0, 8)\) and \((3, 16, 24)\) for the two classes of forms of discriminant \(D=-32\). The second form is equivalent to the reduced form \((3, 2, 3)\). The group \(\overline{\mathfrak{C}}\) can be extended twice more by reflections whose circles of symmetry are shown dotted in the figure. The ``DB'' of the extended group thus obtained is a circular-arc triangle with angles \(\frac{\pi}{2}\), \(\frac{\pi}{4}\), \(0\).\Fn{This fact can be put to algebraic use. That does not matter here, but the corresponding fact becomes essential at higher degrees of transformation.}

The two hatched regions are images of the negative \(\tau_4\) half-plane. The entire region \(\mathbf{T}\) is mapped by \(\tau_4(\omega)\) onto a two-sheeted \Sp{Riemann} surface over the \(\tau_4\)-plane, which branches at \(\tau_4=0\) and \(\tau_4=-\frac{1}{2}\), corresponding to the two points \(\omega=i\infty\) and \(\omega=\pm 2\). We can therefore use
\[\EqKey{en-eq-1061-43}\tau(\omega)=2\left(-1+\sqrt{\frac{2\tau_4+1}{2\tau_4}}\right)\tag{43}\]
as a univalent function of \(\mathbf{T}\), taking the root positive on the imaginary \(\omega\)-axis. For this function \(\tau(\omega)\) we compute the following cusp values at once.
\[\tau(i\infty)=\infty,\quad \tau(0)=0,\quad \tau(\pm 2)=-2,\quad \tau(\pm 4)=-4.\]
Since substitution \(W\) exchanges the values \(\tau=0\) and \(\tau=\infty\) as well as \(-2\) and \(-4\), we can immediately determine transformation \(W\) and the values at vertices \(e_1\) and \(e_2\).
\[\tau'=\frac{8}{\tau},\quad \tau(2i\sqrt{2})=2\sqrt{2},\quad \tau\left(\frac{-8+2i\sqrt{2}}{3}\right)=-2\sqrt{2}.\]

From \Go{en-eq-1061-43}{(43)} and the last results it follows that
\[\tau_4=\frac{2}{\tau(\tau+4)},\quad \tau_4(2i\sqrt{2})=\frac{-1+\sqrt{2}}{4},\quad \tau_4\left(\frac{-8+2i\sqrt{2}}{3}\right)=\frac{-1-\sqrt{2}}{4}.\]
Substituting these values of \(\tau_4\) into \Go{en-eq-1009-10}{(10)} gives \emph{the two class invariants for \(D=-32\)},
\[j(2i\sqrt{2}),\quad j\left(\frac{-1+2i\sqrt{2}}{3}\right)=2^3\cdot 5^3(1\pm\sqrt{2})^6(5\pm\sqrt{2})^3.\tag{44}\]

\NFolio{FR3}{422}2. \(s=12\). The polygon \(\mathbf{T}\) belonging to this degree is shown in \Go{en-fig-FR3_422.18}{Fig. 18}.\Fn{For simplicity, here and below only the left half of the polygons is drawn.} Its eight lower semicircular boundary curves are paired as follows.
\[\begin{aligned}(-2, 0)&\to(0, 2),\quad \omega'=\frac{\omega}{\omega+1};&\quad (-3, -2)&\to(2, 3),\quad \omega'=\frac{5\omega+12}{2\omega+5},\\ (-4, -3)&\to(3, 4),\quad \omega'=\frac{7\omega+24}{2\omega+7};&\quad (-6, -4)&\to(4, 6),\quad \omega'=\frac{5\omega+24}{\omega+5}.\end{aligned}\]
The class polygon \(\overline{\mathbf{C}}\) is a circular-arc pentagon with two right angles and three angles \(0\). In addition to the straight sides and the circle of symmetry of reflection \(\overline{W}\), its sides are the circles of symmetry with the reflections
\[\begin{gathered}\xi^2+\eta^2+7\xi+12=0,\\ \omega'=\frac{7\overline{\omega}+24}{-2\overline{\omega}-7},\\ \xi^2+\eta^2+10\xi+24=0,\\ \omega'=\frac{5\overline{\omega}+24}{-\overline{\omega}-5}.\end{gathered}\]
These two reflections are already contained in the transformation group \(\overline{\mathfrak{T}}\). The vertices marked \(e_1\) and \(e_2\) in the figure lie at
\[\omega=2i\sqrt{3}\text{ and }\omega=\frac{-24+2i\sqrt{3}}{7}\]
and give the representative forms \((1, 0, 12)\) and \((7, 48, 84)\) for the two classes with \(D=-48\). The second form is equivalent to the reduced form \((3, 0, 4)\). This polygon \(\overline{\mathbf{C}}\) too can be divided symmetrically twice more by reflections (as indicated in the figure). The reflections that give the extensions and their corresponding circles of symmetry are
\[\begin{aligned}\omega'&=\frac{4\overline{\omega}+12}{-\overline{\omega}-4},&\quad \xi^2+\eta^2+8\xi+12&=0,\\ \omega'&=\frac{6\overline{\omega}+12}{-\overline{\omega}-6},&\quad \xi^2+\eta^2+12\xi+12&=0.\end{aligned}\]
The largest group so obtained, in which the group \(\mathfrak{T}\) is a divisor of index \(16\), has as its ``DB'' a circular-arc quadrilateral with three right angles and one angle \(0\).

\Figs{\OneFig{FR3_422.18}{18}}
The two hatched regions are images of the negative \(\tau_6\) half-plane. The entire polygon \(\mathbf{T}\) is mapped by \(\tau_6(\omega)\) onto a two-sheeted \NFolio{FR3}{423}\Sp{Riemann} surface over the \(\tau_6\)-plane, which branches at \(\tau_6=0\) and \(\tau_6=-4\), corresponding to the points \(\omega=i\infty\) and \(\omega=\pm 3\). Thus in the case \(s=12\) we can use
\[\EqKey{en-eq-1065-45}\tau(\omega)=3\left(-1+\sqrt{\frac{\tau_6+4}{\tau_6}}\right)\tag{45}\]
as a univalent function, taking the square root positive on the imaginary \(\omega\)-axis. From \(\tau_6(\pm 3)=-4\), \(\tau_6(\pm 2)=\tau_6(\pm 4)=-\frac{9}{2}\), \(\tau_6(\pm 6)=\infty\), if we choose the sign of the square root correctly, we get for function \Go{en-eq-1065-45}{(45)} the distribution of values
\[\begin{gathered}\tau(i\infty)=\infty,\quad \tau(0)=0,\quad \tau(\pm 2)=-2,\quad \tau(\pm 3)=-3,\\ \tau(\pm 4)=-4,\quad \tau(\pm 6)=-6.\end{gathered}\]
From this we again determine at once the form of transformation \(W\), which in turn gives the values at vertices \(e_1\) and \(e_2\).
\[\tau'=\frac{12}{\tau},\quad \tau(2i\sqrt{3})=2\sqrt{3},\quad \tau\left(\frac{-24+2i\sqrt{3}}{7}\right)=-2\sqrt{3}.\]

Now use the expression for \(\tau_6\) in terms of \(\tau\) that follows from \Go{en-eq-1065-45}{(45)}, together with relation \Go{en-eq-1018-17}{(17)} between \(\tau_3\) and \(\tau_6\).
\[\tau_6=\frac{36}{\tau(\tau+6)},\quad \tau_3=\frac{\tau_6^2(2\tau_6+9)}{27(\tau_6+4)^2}.\]
We find at vertex \(e_1\) the values for \(\tau_6\) and \(\tau_3\),
\[\tau_6(2i\sqrt{3})=\frac{3}{1+\sqrt{3}},\quad \tau_3(2i\sqrt{3})=26-15\sqrt{3}.\]
Substituting this value of \(\tau_3\) into \Go{en-eq-1005-7}{(7)} leads to \emph{the two class invariants for \(D=-48\)},
\[j(2i\sqrt{3}),\quad j\left(\frac{2}{3}i\sqrt{3}\right)=3^4\cdot 5^3(2\pm\sqrt{3})^4(3\pm\sqrt{3})(5\pm\sqrt{3})^3.\tag{46}\]
The forms of these class invariants given in \Go{en-eq-1047-35}{(35)} are easily converted into the ones given here.

\Figs{\OneFig{FR3_423.19}{19}}
3. \(s=16\). \Go{en-fig-FR3_423.19}{Fig. 19} shows the left half of polygon \(\mathbf{T}\) for this degree. The eight lower semicircles are paired by the following substitutions of the transformation group of degree \(16\).
\[\begin{aligned}(-2, 0)&\to(0, 2)\quad \omega'=\frac{\omega}{\omega+1};&\quad (-8, -6)&\to(6, 8),\quad \omega'=\frac{7\omega+48}{\omega+7},\\ (-6, -4)&\to(-4, -2),\quad \omega'=\frac{3\omega+16}{-\omega-5};&\quad (2, 4)&\to(4, 6),\quad \omega'=\frac{5\omega-16}{\omega-3}.\end{aligned}\]
\NFolio{FR3}{424}The polygon \(\overline{\mathbf{C}}\) is a circular-arc pentagon with two right angles and three angles \(0\). The equations and reflections for the two sides meeting at vertex \(e_2\) are
\[\begin{aligned}3(\xi^2+\eta^2)+32\xi+80&=0,&\quad \omega'&=\frac{16\overline{\omega}+80}{-3\overline{\omega}-16},\\ \xi^2+\eta^2+14\xi+48&=0,&\quad \omega'&=\frac{7\overline{\omega}+48}{-\overline{\omega}-7}.\end{aligned}\]
The last reflection is already contained in the group \(\overline{\mathfrak{T}}\). The vertices \(e_1\) and \(e_2\) lie at \(\omega=4i\) and \(\omega=\frac{-32+4i}{5}\) and give the representative forms \((1, 0, 16)\) and \((5, 64, 208)\) for the two classes with \(D=-64\). The latter form is equivalent to the reduced form \((4, 4, 5)\). The class group \(\overline{\mathfrak{C}}\) can be extended three more times by reflections, which subdivide the polygon \(\overline{\mathbf{C}}\) into eight circular-arc triangles with angles \(\frac{\pi}{2}\), \(\frac{\pi}{4}\), \(0\) (cf. \Go{en-fig-FR3_423.19}{Fig. 19}).

For the function \(\tau_8(\omega)\) we first record the following distribution of values from the formulas for degree \(8\).
\[\begin{gathered}\tau_8(i\infty)=\infty,\quad \tau_8(0)=\tau_8(\pm 8)=0,\quad \tau_8(\pm 2)=\tau_8(\pm 6)=-2,\\ \tau_8(\pm 4)=-4.\end{gathered}\]
The two hatched regions of \(\mathbf{T}\) are images of the positive \(\tau_8\) half-plane. The function \(\tau_8(\omega)\) again maps polygon \(\mathbf{T}\) onto a two-sheeted \Sp{Riemann} surface whose two branch points come from the cusp \(\omega=i\infty\) and the cycle of vertices \(\omega=\pm 2\), \(\omega=\pm 6\) and thus lie at \(\infty\) and \(-2\) in the \(\tau_8\)-plane. As a univalent function \(\tau(\omega)\) for \(\mathbf{T}\) we can therefore use
\[\EqKey{en-eq-1069-47}\tau(\omega)=-2+\sqrt{2\tau_8+4},\tag{47}\]
with the root to be taken positive on the imaginary axis. The stated distribution of values of \(\tau_8\) then gives the cusp values of \(\tau(\omega)\).
\[\begin{gathered}\tau(i\infty)=\infty,\quad \tau(0)=0,\quad \tau(\pm 2)=\tau(\pm 6)=-2,\\ \tau(\pm 8)=-4,\quad \tau(-4)=2(-1+i),\quad \tau(4)=2(-1-i).\end{gathered}\]

Since transformation \(W\) exchanges the values \(0\) and \(\infty\) as well as \(-2\) and \(-4\), we find the form of transformation \(W\) for \(\tau(\omega)\) and the values of this function at the vertices \(e_1\) and \(e_2\).
\[\tau'=\frac{8}{\tau},\quad \tau(4i)=2\sqrt{2},\quad \tau\left(\frac{-32+4i}{5}\right)=-2\sqrt{2}.\]
We now have
\[\tau_8=\frac{1}{2}\tau(\tau+4),\quad \tau_4=\frac{2}{\tau_8(\tau_8+4)},\]
\NFolio{FR3}{425}from which we further compute
\[\tau_8(4i)=4(1+\sqrt{2}),\quad \tau_4(4i)=\frac{3-2\sqrt{2}}{8\sqrt{2}}.\]
Substituting the latter value into \Go{en-eq-1009-10}{(10)} gives \emph{the class invariants for \(D=-64\)},
\[j(4i),\quad j\left(\frac{-1+2i}{2}\right)=\pm 2\sqrt{2}\cdot 3^3(1\pm\sqrt{2})^9(29\pm 31\sqrt{2})^3,\tag{48}\]
which confirm the results on \Go{en-f-FR3-420}{p. 420}.

4. \(s=18\). The transformation polygon shown in \Go{en-fig-FR3_425.20}{Fig. 20}\Fn{Again, the figure shows only the half of polygon \(\mathbf{T}\) lying to the left of the imaginary \(\omega\)-axis.} is a fourteen-sided polygon whose lower semicircles are paired as follows.
\[\begin{aligned}(-2, 0)&\to(0, 2),\quad \omega'=\frac{\omega}{\omega+1};&\quad (-8, -6)&\to(-6, -4),\quad \omega'=\frac{5\omega+36}{-\omega-7},\\ (4, 6)&\to(6, 8),\quad \omega'=\frac{7\omega-36}{\omega-5};&\quad (-4, -3)&\to(-3, -2),\quad \omega'=\frac{5\omega+18}{-2\omega-7},\\ (2, 3)&\to(3, 4).\quad \omega'=\frac{7\omega-18}{2\omega-5};&\quad (-9, -8)&\to(8, 9),\quad \omega'=\frac{17\omega+144}{2\omega+17}.\end{aligned}\]
Here the class polygon \(\overline{\mathbf{C}}\) can no longer be bounded solely by circles of symmetry of reflections of the group \(\overline{\mathfrak{C}}\). At first this polygon presents itself as a heptagon with vertices \(i\infty\), \(e_1\), \(a\), \(-6\), \(b\), \(e_2\), \(-9\).\Fn{Vertex \(e_2\), which lies on the semicircle \((-9, -8)\), is not marked in the figure.} Here, to be sure, not only the two straight segments but also the three sides \((e_1, a)\), \((b, e_2)\), and \((e_2, -9)\) are arcs of circles of symmetry of the group \(\overline{\mathfrak{C}}\), with the following equations and reflections.
\[\begin{aligned}\xi^2+\eta^2-18&=0,&\quad \omega'&=\frac{18}{\overline{\omega}},\\ 7(\xi^2+\eta^2)+108\xi+414&=0,&\quad \omega'&=\frac{54\overline{\omega}+414}{-7\overline{\omega}-54},\\ \xi^2+\eta^2+17\xi+72&=0,&\quad \omega'&=\frac{17\overline{\omega}+144}{-2\overline{\omega}-17}.\end{aligned}\]
The third reflection is already contained in the transformation group \(\overline{\mathfrak{T}}\). But the last two sides, which meet at the cusp \(-6\), \NFolio{FR3}{426}are paired by the second of the parabolic substitutions given above. The vertices \(e_1\) and \(e_2\) lie at \(\omega=3i\sqrt{2}\) and \(\omega=\frac{-90+3i\sqrt{2}}{11}\) and give the representative forms \((1, 0, 18)\) and \((11, 180, 738)\) for the two classes with \(D=-72\). The reduced form of the last class is \((2, 0, 9)\). We can give the polygon the symmetrical shape of the heptagon \(i\infty\), \(e_1\), \(e_3\), \(-6\), \(e_4\), \(e_2\), \(-9\), where \(e_3\) and \(e_4\) lie at
\[\omega=-4+i\sqrt{2}\text{ and }\omega=\frac{-22+i\sqrt{2}}{3}.\]
This shape of \(\overline{\mathbf{C}}\) also shows the possibility of repeated extensions by reflections. The first extension is achieved by reflection in the circle \((-6, c)\),
\[\xi^2+\eta^2+18\xi+72=0,\quad \omega'=\frac{9\overline{\omega}+72}{-\overline{\omega}-9}.\]
The extended group has as its ``DB'' the circular-arc pentagon \(i\infty\), \(e_1\), \(e_3\), \(-6\), \(c\) with three right angles and two angles \(0\). All five sides are now again circles of symmetry of reflections. The second extension (continue to refer to \Go{en-fig-FR3_425.20}{Fig. 20}) is achieved by
\[\xi^2+\eta^2+12\xi+18=0,\quad \omega'=\frac{6\overline{\omega}+18}{-\overline{\omega}-6}.\]
We arrive at a circular-arc quadrilateral with two right angles, one angle \(\frac{\pi}{4}\), and one angle \(0\). One final possible extension leads to the circular-arc triangle with angles \(\frac{\pi}{2}\), \(\frac{\pi}{4}\), \(0\).

\Figs{\OneFig{FR3_425.20}{20}}
To compute the two class invariants for \(D=-72\) we first record the distribution of values that follows from the formulas of degree \(6\) for the function \(\tau_6(\omega)\), which is three-valued on \(\mathbf{T}\).
\[\begin{gathered}\tau_6(i\infty)=0,\quad \tau_6(0)=\tau_6(\pm 6)=\infty,\quad \tau_6(\pm 3)=\tau_6(\pm 9)=-4,\\ \tau_6(\pm 2)=\tau_6(\pm 4)=\tau_6(\pm 8)=-\frac{9}{2}.\end{gathered}\]
This function maps \(\mathbf{T}\) onto a three-sheeted \Sp{Riemann} surface over the \(\tau_6\)-plane with two branch points joining all three sheets at \(\tau_6=0\) and \(\tau_6=-\frac{9}{2}\), corresponding to the cusp \(\omega=i\infty\) and the cycle of cusps \(\omega=\pm 2\), \(\pm 4\), \(\pm 8\). We thus have a univalent function \(\tau(\omega)\) for \(s=18\) in
\[\EqKey{en-eq-1073-49}\tau(\omega)=2\left(-1+\sqrt[3]{\frac{2\tau_6+9}{2\tau_6}}\right),\tag{49}\]
with the root to be taken real on the imaginary \(\omega\)-axis. For this function we compute the following cusp values.
\[\begin{gathered}\tau(i\infty)=\infty,\quad \tau(0)=0,\quad \tau(\pm 2)=\tau(\pm 4)=\tau(\pm 8)=-2,\\ \tau(\pm 9)=-3,\quad \tau(\pm 3)=\frac{-3\mp i\sqrt{3}}{2},\quad \tau(\pm 6)=-3\mp i\sqrt{3}.\end{gathered}\]
\NFolio{FR3}{427}From these we find for transformation \(W\) and vertices \(e_1\) and \(e_2\) that
\[\tau'=\frac{6}{\tau},\quad \tau(3i\sqrt{2})=\sqrt{6},\quad \tau\left(\frac{-90+3i\sqrt{2}}{11}\right)=-\sqrt{6}.\]

From \Go{en-eq-1073-49}{(49)} we compute the expression for \(\tau_6\) in terms of \(\tau\),
\[\tau_6=\frac{36}{\tau(\tau^2+6\tau+12)},\]
so that \(\tau_6\) has the following values at vertices \(e_1\) and \(e_2\).
\[\begin{aligned}\tau_6(3i\sqrt{2})&=\frac{\sqrt{2}}{\sqrt{2}+\sqrt{3}}=-2+\sqrt{6},\\ \tau_6\left(\frac{-90+3i\sqrt{2}}{11}\right)&=\frac{\sqrt{2}}{\sqrt{2}-\sqrt{3}}=-2-\sqrt{6}.\end{aligned}\]
To pass from \(\tau_6(\omega)\) back to \(\tau_3(\omega)\), we use equation \Go{en-eq-1018-17}{(17)} on \Go{en-f-FR3-401}{p. 401}. This gives
\[\tau_3(3i\sqrt{2})=\frac{(\sqrt{3}-\sqrt{2})^2}{27},\quad \tau_3\left(\frac{-90+3i\sqrt{2}}{11}\right)=\frac{(\sqrt{3}+\sqrt{2})^2}{27}.\]
Finally, substituting these values into \Go{en-eq-1005-7}{(7)} on \Go{en-f-FR3-395}{p. 395} leads to \emph{the two class invariants for \(D=-72\)},
\[j(3i\sqrt{2}),\quad j\left(\frac{3i\sqrt{2}}{2}\right)=2^6\cdot 5^3(\sqrt{2}\pm\sqrt{3})^4(4\sqrt{2}\mp\sqrt{3})^3(8\sqrt{2}\pm 5\sqrt{3})^3.\tag{50}\]

\Head{\SecKey{2.5-s3}\HeadMark{2.5-h1075}{§ 3. Invariants for Degrees s with Elliptic Polygons T}§ 3. Invariants for Degrees \(s\) with Elliptic Polygons \(\mathbf{T}\).}
Of the twelve degrees \(s\) for which the transformation polygon \(\mathbf{T}\) has genus \(1\), the cases of the primes \(s=11\), \(17\), and \(19\) can no longer be dealt with by purely algebraic considerations alone. Here we have to draw on the construction rules and methods of the theory of modular forms, though we cannot give the detailed justifications here\Fn{The entire subject is developed and presented in detail in ``E. F.,'' II.}. The modular forms are all ``integral,'' that is, free of poles, so that in each case we can infer the number of zeros of the form in the ``DB'' from its dimension and the index of the transformation group. To give the modular forms the simplest rules of construction, we use here the transformation group \(\mathfrak{T}\) defined by \(\gamma\equiv 0 \pmod{s}\). This does, of course, make the polygons \(\mathbf{T}\) a little less convenient to work with.

We begin by stating the following theorems with reference to ``E. F.'' II, 326 ff. If \(s\equiv 3 \pmod{4}\) and \((a, b, c)\) is any primitive positive definite quadratic form of discriminant \(D=-s\), then the series
\[\EqKey{en-eq-1077-1}\varphi(\omega_1, \omega_2)=\frac{2\pi}{\omega_2}\sum_{\mu, \nu}q^{2(a\mu^2+b\mu\nu+c\nu^2)},\quad \mu, \nu=0, \pm 1, \pm 2, \pm 3, \cdots\tag{1}\]
\NFolio{FR3}{428}taken over all pairs of integers \(\mu\), \(\nu\), is an integral modular form. Under a substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) with \(\gamma\equiv 0 \pmod{s}\) it transforms as follows:
\[\EqKey{en-eq-1077-2}\varphi(\alpha\omega_1+\beta\omega_2,\ \gamma\omega_1+\delta\omega_2)=\left(\frac{\alpha}{s}\right)\varphi(\omega_1,\ \omega_2)\tag{2}\]
Here \(\left(\frac{\alpha}{s}\right)\) denotes the \Sp{Legendre-Jacobi} symbol. Since the sum runs over all pairs of integers \(\mu\), \(\nu\), equivalent forms \((a, b, c)\) always give the same \(\varphi(\omega_1, \omega_2)\), and so do opposite forms. Thus the number of distinct forms \(\varphi(\omega_1, \omega_2)\) is at most the number of ambiguous classes of forms plus half the number of nonambiguous classes for \(D=-s\). If we arrange the series \Go{en-eq-1077-1}{(1)} in ascending powers of \(q^{2}\), the coefficient of \(q^{2m}\) is a nonnegative integer giving the number of representations of \(m\) by the form \((a, b, c)\).

If \(s\equiv 3 \pmod{8}\) and \((a, b, c)\) is any primitive positive definite quadratic form of discriminant \(D=-s\), we start from the expression
\[\EqKey{en-eq-1078-3}\psi(\omega_1, \omega_2)=\frac{2\pi}{\omega_2}\sum_{\mu,\,\nu}(-1)^{\nu}q^{a\mu^{2}+b\mu\nu+c\nu^{2}},\quad \mu\equiv 1 \pmod{2}\tag{3}\]
taken over all odd integers \(\mu\) and all integers \(\nu\). Here, if the series does not vanish identically, the product
\[\psi(\omega_1, \omega_2)\cdot\sqrt{\Delta}(\omega_1, \omega_2)\]
is an integral modular form of \(s\)th level with the transformation law \Go{en-eq-1077-2}{(2)}. Remarks like those made about the form \Go{en-eq-1077-1}{(1)} apply here and, correspondingly, to the third theorem that follows.

If \(s\equiv 1 \pmod{4}\) and \((a, b, c)\) is an arbitrary primitive positive definite quadratic form of discriminant \(D=-4s\) chosen with \(c\) even, form the expression
\[\EqKey{en-eq-1079-4}\chi(\omega_1, \omega_2)=\frac{2\pi}{\omega_2}\sum_{\mu,\,\nu}(-1)^{\nu}q^{\frac{1}{2}(a\mu^{2}+b\mu\nu+c\nu^{2})},\quad \mu\equiv 1 \pmod{2}\tag{4}\]
summing over all odd integers \(\mu\) and all integers \(\nu\). If the series does not vanish identically,
\[\chi(\omega_1, \omega_2)\cdot(\sqrt[4]{\Delta})^{3}\text{ or }\chi(\omega_1, \omega_2)\cdot\sqrt[4]{\Delta}\]
according as \(a\equiv 1\) or \(\equiv 3 \pmod{4}\) holds, is an integral modular form of \(s\)th level with the transformation law \Go{en-eq-1077-2}{(2)}. Notice that the congruences
\[\left(\frac{b}{2}\right)^{2}-ac=-s\equiv 3 \pmod{4},\quad c\equiv 0 \pmod{2}\]
imply that \(a\) is always odd.

I. \Sp{Degree of Transformation} \(s=11\). The polygons of this degree have already been analyzed on \Go{en-f-FR3-314}{pp. 314} ff. The class polygon is reproduced in \Go{en-fig-FR3_429.21}{Fig. 21} \NFolio{FR3}{429}\Fn{From here on, the figures generally show only the polygons \(\overline{\mathbf{C}}\). To get the polygons \(\mathbf{C}\), attach their mirror images along the imaginary \(\omega\)-axis. The symmetric sides \(s_1'\), \(s_2'\), \(\cdots\) and vertices \(e_1'\), \(e_2'\), \(\cdots\) on the right are to correspond to the sides \(s_1\), \(s_2\), \(\cdots\) and vertices \(e_1\), \(e_2\), \(\cdots\).}. If we now refer this polygon to the group defined by \(\gamma\equiv 0 \pmod{11}\), its sides \(s_1\) and \(s_2\) are circles of symmetry with equations and reflections given by
\[\begin{aligned} &11(\xi^{2}+\eta^{2})=1, && \omega'=\frac{1}{11\overline{\omega}} \\ &22(\xi^{2}+\eta^{2})+22\xi+5=0, && \omega'=\frac{11\overline{\omega}+5}{-22\overline{\omega}-11} \end{aligned}.\]
The vertices \(e_1\), \(e_2\), and \(e_3\) lie at the following points, respectively:
\[\omega=\frac{i}{\sqrt{11}},\quad \omega=\frac{-\sqrt{11}+i}{2\sqrt{11}},\quad \omega=\frac{-\sqrt{11}+i}{3\sqrt{11}}.\]
On the polygon \(\mathbf{C}\) the vertex \(e_2\) forms a cycle with its symmetric counterpart \(e_2'\). The vertices \(e_3\) and \(e_3'\) are the fixed points of the elliptic substitutions that already occur in \(\mathfrak{C}\):
\[\omega'=\frac{11\omega+4}{-33\omega-11},\quad \omega'=\frac{11\omega-4}{33\omega-11}.\]
The point \(e_2\) gives \((11, 11, 3)\) as the representative form of the one class of discriminant \(D=-11\). It is easy to reduce this form to \((1, 1, 3)\). The points \(e_1\), \(e_3\), and \(e_3'\) give the forms \((11, 0, 1)\), \((33, \pm 22, 4)\) for the three classes with \(D=-44\). These are equivalent to the reduced forms \((1, 0, 11)\), \((3, \pm 2, 4)\).

\Figs{\OneFig{FR3_429.21}{21}}
Now substitute the reduced form \((1, 1, 3)\) of discriminant \(-11\) into the expressions \Go{en-eq-1077-1}{(1)} and \Go{en-eq-1078-3}{(3)}. Omitting the common factor 2 of all the coefficients in the second case, we get two modular forms, which we denote by \(y(\omega_1, \omega_2)\) and \(z(\omega_1, \omega_2)\):
\[\begin{aligned} y(\omega_1, \omega_2)&=\frac{2\pi}{\omega_2}(1+2q^{2}+4q^{6}+2q^{8}+4q^{10}+\cdots), \\ z(\omega_1, \omega_2)&=\frac{2\pi}{\omega_2}(q-q^{3}-q^{5}+q^{11}+q^{15}-q^{23}-\cdots). \end{aligned}\]
The second becomes a modular form of our transformation group only when we multiply it by \(\sqrt{\Delta}\). The forms \(y\) and \(z\) are both invariant \NFolio{FR3}{430}under the substitutions of \(\mathfrak{T}\) up to sign.

The algebraic considerations are governed by the following two principles. An integral modular form of dimension \(-\delta\) for a group \(\mathfrak{G}\) of index \(\nu\) (as a divisor of the full modular group), invariant under the substitutions of \(\mathfrak{G}\) up to multiplicative roots of unity, has zeros of total order \(\frac{1}{12}\delta\nu\) in the ``DB'' of \(\mathfrak{G}\). Since modular forms are single-valued, zeros of fractional order can occur only at the elliptic or parabolic vertices of the ``DB.''

On this basis, the algebraic theory of the transformation of degree eleven takes the following shape. For our present choice of \(\mathfrak{T}\), the substitution \(W\) has the following form, written inhomogeneously and then homogeneously with determinant 1:
\[\omega'=\frac{-1}{11\omega};\quad \omega_1'=\frac{i\omega_2}{\sqrt{11}},\quad \omega_2'=-i\sqrt{11}\omega_1.\]
Write \(y'\) and \(z'\) for the forms \(y\) and \(z\) transformed by the homogeneous \(W\). Under an arbitrary homogeneous substitution with \(\gamma\equiv 0 \pmod{11}\) the forms \(y'\) and \(z'\sqrt{\Delta}\) acquire a factor \(\left(\frac{\delta}{11}\right)\), which is equal to \(\left(\frac{\alpha}{11}\right)\). Since our forms have dimension \(-1\) and \(\mathfrak{T}\) has index \(\nu\) equal to 12, the total order of vanishing in the polygon \(\mathbf{T}\) is 1 for \(y\) and \(y'\) as well as for \(z\) and \(z'\). Hence the quotients \(\frac{y'}{y}\) and \(\frac{z'}{z}\), which are invariant under the substitutions of \(\mathfrak{T}\), must be constant. Otherwise they would be \emph{uni}valent functions of the polygon \(\mathbf{T}\) of genus \(p=1\), although the lowest valency here is 2. Thus the homogeneous \(W\) reproduces both forms up to constant factors. These factors can be \(+1\) or \(-1\), since \(W\) has period 2. If the factor were \(-1\), the form would vanish at the fixed point \(\frac{i}{\sqrt{11}}\) of \(W\). This is impossible for \(y\) because the series expansion has only positive coefficients. It is impossible for \(z\) because the series gives a zero of order \(\frac{1}{2}\) at the cusp \(\omega=i\infty\) and the remaining zero of order \(\frac{1}{2}\) is necessarily at the cusp \(\omega=0\) \(\Big(\)because of the constant quotient \(\frac{z'}{z}\Big)\). We therefore have the following action of \(W\):
\[y\left(\frac{i\omega_2}{\sqrt{11}},\ -i\sqrt{11}\omega_1\right)=y(\omega_1, \omega_2),\quad z\left(\frac{i\omega_2}{\sqrt{11}},\ -i\sqrt{11}\omega_1\right)=z(\omega_1, \omega_2).\]

\NFolio{FR3}{431}As we have already established, the form \(z\) vanishes to order \(\frac{1}{2}\) at each of the two cusps \(i\infty\) and 0, so that it has no other zeros in \(\mathbf{T}\). We have also established that the form \(y\) vanishes neither at \(i\infty\) nor at \(e_1\) (cf. \Go{en-fig-FR3_429.21}{Fig. 21}). If the interior of this class polygon \(\mathbf{C}\) contained a zero \(\omega\) of \(y\), it would necessarily be of at least order 1, and there would be a further zero of at least first order at \(W(\omega)\), which likewise lies in \(\mathbf{T}\). The total order of vanishing would then be \(\geqq 2\). If the lower boundary of \(\mathbf{C}\) contained a zero of \(y\) aside from the vertex \(e_2\), it would have at least order 1 when counted in \(\mathbf{T}\). The point symmetric to it about the imaginary axis would at once give a second zero of the same order, because the coefficients of the expansion are real. Nor can a finite point \(\omega\) on a straight side of \(\mathbf{C}\) distinct from \(e_2\) and \(e_2'\) be a zero of \(y\). It would have at least order 1 in \(\mathbf{C}\), and \(W(\omega)\) would at once give a second zero of \(y\) of the same order in the polygon \(\mathbf{T}\). Thus \(y(\omega_1, \omega_2)\) vanishes only at the vertex cycle \(e_2\), \(e_2'\), to order \(\frac{1}{2}\) in the polygon \(\mathbf{C}\) and to order 1 in the polygon \(\mathbf{T}\).

This argument has led us to the following result: \emph{The squares of the two forms \(y(\omega_1, \omega_2)\) and \(z(\omega_1, \omega_2)\), invariant under all substitutions of the class group \(\mathfrak{C}\) written homogeneously and unimodularly, give the family of modular forms of dimension \((-2)\)}
\[\varkappa y(\omega_1, \omega_2)^{2}+\lambda z(\omega_1, \omega_2)^{2}\]
\emph{for the class group \(\mathfrak{C}\). Its one zero of first order in the polygon \(\mathbf{C}\) is movable and can be placed wherever we wish by a suitable choice of the parameters \(\varkappa\), \(\lambda\).} This gives us the ``prime form'' with which \emph{every} integral modular form of \(\mathfrak{C}\) can be represented as a ``product of prime forms.''

We now return to the modular forms \(g_2\), \(g_3\), and \(\Delta\) of the first level, whose series expansions are given in \GoV{II}{en-f-FR2-88}{II, 88} ff. Let the homogeneous substitution \(W\) transform them into \(g_2'\), \(g_3'\), and \(\Delta'\). We then have, to begin with, two modular forms \((g_2'+g_2)\) and \((g_2'-g_2)^{2}\) of dimensions \((-4)\) and \((-8)\) for \(\mathfrak{C}\), expressible as products of two and four prime forms, respectively. We set up the expressions
\[\begin{aligned} g_2'+g_2&=ay^{4}+by^{2}z^{2}+cz^{4}, \\ (g_2'-g_2)^{2}&=a'y^{8}+b'y^{6}z^{2}+c'y^{4}z^{4}+d'y^{2}z^{6}+e'z^{8}. \end{aligned}\]
These relations hold identically in \(\omega\). If we insert the series in \(q^{2}\) on both sides and arrange them in ascending powers of \(q^{2}\), the two sides must agree identically. This gives linear equations for the coefficients \(a\), \(b\), \NFolio{FR3}{432}\(c\), \(a'\), \(b'\), \(\cdots\). A few initial terms suffice to find the following expressions\Fn{In calculations of this sort one should always work out a few more terms of the series on both sides and check that corresponding coefficients agree. This confirms the results.}.
\[\begin{aligned} 6(g_2'+g_2)&=61y^{4}-2^{4}\cdot 23y^{2}z^{2}+2^{5}\cdot 11z^{4}, \\ (g_2'-g_2)^{2}&=100y^{2}(y^{6}-2^{2}\cdot 5y^{4}z^{2}+2^{3}\cdot 7y^{2}z^{4}-2^{2}\cdot 11z^{6}). \end{aligned}\]

In the expression
\[f_2(\omega_1, \omega_2)=y\sqrt{y^{6}-2^{2}\cdot 5y^{4}z^{2}+2^{3}\cdot 7y^{2}z^{4}-2^{2}\cdot 11z^{6}}\]
with the series expansion
\[f_2(\omega_1, \omega_2)=\left(\frac{2\pi}{\omega_2}\right)^{4}(1-2q^{2}-18q^{4}-56q^{6}-146q^{8}-252q^{10}-\cdots)\]
we now have a modular form of dimension \((-4)\) for the group \(\mathfrak{T}\). It changes sign under \(W\), and its four simple zeros on the transformation polygon are given by the points \(e_1\), \(e_3\), \(e_3'\) and the vertex cycle \(e_2\), \(e_2'\) of the class polygon \(\mathbf{C}\). These are the points that give the representative forms for \(D=-11\) and \(-44\). At the same time \(f_2\) gives us the branch form of the two-sheeted \Sp{Riemann} surface onto which we will shortly map the transformation polygon \(\mathbf{T}\) of genus 1. We get the following expressions for \(g_2\) and \(g_2'\) in terms of \(y\), \(z\), and \(f_2\):
\[12g_2,\ 12g_2'=61y^{4}-2^{4}\cdot 23y^{2}z^{2}+2^{5}\cdot 11z^{4}\mp 2^{2}\cdot 3\cdot 5\cdot f_2.\]
The upper sign gives \(g_2\).

The same method then gives the following expressions for \(g_3\) and \(g_3'\):
\[\begin{aligned} 216g_3,\ 216g_3'=&-5\cdot 7\cdot 19y^{6}+2^{4}\cdot 3\cdot 7\cdot 23y^{4}z^{2}-2^{6}\cdot 3\cdot 7\cdot 11y^{2}z^{4} \\ &+2^{3}\cdot 7\cdot 11^{2}z^{6}\pm 2\cdot 3^{2}(37y^{2}-2^{3}\cdot 11z^{2})f_2. \end{aligned}\]
The most convenient way to find corresponding formulas for \(\Delta\) and \(\Delta'\) is this. The product \(\Delta'\cdot\Delta\) is an integral modular form for \(\mathfrak{C}\) with a zero of twelfth order at the cusp \(\omega=i\infty\). Thus up to a constant factor this product is simply \(z^{24}\). Comparing the first terms of the series on both sides to determine the factor gives the equation
\[\sqrt[24]{\Delta'\cdot\Delta}=\sqrt[4]{11}z.\]
It follows that \(\sqrt{\Delta'}\) and \(\sqrt{\Delta}\) behave alike under the substitutions of \(\mathfrak{T}\): both are invariant up to sign, and their product is invariant. Thus \((\sqrt{\Delta'}\pm\sqrt{\Delta})^{2}\) are two forms of \(\mathfrak{C}\) and as such can be expressed as homogeneous polynomials of degree six in \(y^{2}\) and \(z^{2}\). In particular,
\[(\sqrt{\Delta'}-\sqrt{\Delta})^{2}=\Delta'+\Delta-2\sqrt{\Delta'\Delta}\]
\NFolio{FR3}{433}is such a polynomial of degree six with rational coefficients. It vanishes at the vertex \(e_1\) of \(\mathbf{C}\) and therefore certainly shares a factor with the polynomial
\[y^{-2}\cdot f_2^{2}=y^{6}-2^{2}\cdot 5y^{4}z^{2}+2^{3}\cdot 7y^{2}z^{4}-2^{2}\cdot 11z^{6}\]
that is ``irreducible'' over the rational field. This polynomial is therefore a divisor of \((\sqrt{\Delta'}-\sqrt{\Delta})^{2}\) itself. Since there is also a zero at the cusp \(i\infty\),
\[\frac{y^{2}(\sqrt{\Delta'}-\sqrt{\Delta})^{2}}{z^{2}\cdot f_2^{2}}\]
is an integral modular form whose square root is invariant under \(W\). This gives the expression
\[y(\sqrt{\Delta'}-\sqrt{\Delta})=z(ay^{2}+bz^{2})\cdot f_2.\]
Two terms of the series suffice to determine \(a\) and \(b\). We find
\[y(\sqrt{\Delta'}-\sqrt{\Delta})=-z(y^{2}-11z^{2})\cdot f_2.\]
As a check on the result, it must be possible to express \((\sqrt{\Delta'}+\sqrt{\Delta})\) in terms of \(y\) and \(z\) alone (that is, without adjoining \(f_2\)). This is indeed so. We find
\[\sqrt{\Delta'}+\sqrt{\Delta}=yz(y^{4}-3\cdot 7y^{2}z^{2}+2^{3}\cdot 11z^{4}).\]
For \(\sqrt{\Delta}\) and \(\sqrt{\Delta'}\) themselves we get the expressions
\[2y\sqrt{\Delta},\ 2y\sqrt{\Delta'}=z\big(y^{2}(y^{4}-3\cdot 7y^{2}z^{2}+2^{3}\cdot 11z^{4})\pm(y^{2}-11z^{2})f_2\big).\]

For the elliptic structure defined by the transformation polygon \(\mathbf{T}\) of genus 1, we now start with a univalent function \(\tau(\omega)\) of the class polygon \(\mathbf{C}\) and a four-valued function \(\sigma(\omega)\) of \(\mathbf{T}\) to be defined as the square root of a polynomial of degree four in \(\tau\). We set
\[\tau(\omega)=\left(\frac{y(\omega_1, \omega_2)}{z(\omega_1, \omega_2)}\right)^{2},\quad \sigma(\omega)=\frac{f_2(\omega_1, \omega_2)}{z(\omega_1, \omega_2)^{4}}.\]
The relation
\[\EqKey{en-eq-1090-5}\sigma=\sqrt{\tau(\tau^{3}-20\tau^{2}+56\tau-44)}\tag{5}\]
then serves as an algebraic definition of the elliptic structure. The formulas for \(g_2\), \(g_3\), and \(\Delta\) give the following expression for \(J\) as a function on this structure:
\[\EqKey{en-eq-1090-6}\left\{\begin{aligned} J:(J-1):1=\ &\tau(61\tau^{2}-2^{4}\cdot 23\tau+2^{5}\cdot 11-2^{2}\cdot 3\cdot 5\sigma)^{3} \\ &:\tau\big(5\cdot 7\cdot 19\tau^{3}-2^{4}\cdot 3\cdot 7\cdot 23\tau^{2}+2^{6}\cdot 3\cdot 7\cdot 11\tau \\ &\quad-2^{3}\cdot 7\cdot 11^{2}-2\cdot 3^{2}\sigma(37\tau-2^{3}\cdot 11)\big)^{2} \\ &:2^{4}\cdot 3^{3}\big(\tau(\tau^{2}-3\cdot 7\tau+2^{3}\cdot 11)+\sigma(\tau-11)\big)^{2}. \end{aligned}\right.\tag{6}\]

To calculate the class invariant for \(D=-11\), we set, as \(\sigma\) and \(\tau\) vanish simultaneously, in accordance with \Go{en-eq-1090-5}{(5)} and \Go{en-eq-1090-6}{(6)},
\[\sigma^{2}=-44\tau,\quad j=\frac{4\tau\cdot 2^{15}\cdot 11^{3}}{(-11\sigma)^{2}}=-\frac{4\tau\cdot 2^{15}\cdot 11^{3}}{11^{2}\cdot 44\tau}=-2^{15}\]
\NFolio{FR3}{434}which confirms formula \Go{en-eq-1006-9}{(9)} on \Go{en-f-FR3-396}{p. 396}. To calculate the three class invariants for \(D=-44\),
\[j(i\sqrt{11}),\quad j\left(\frac{-1+i\sqrt{11}}{3}\right),\quad j\left(\frac{1+i\sqrt{11}}{3}\right)\]
we solve \emph{the rational resolvent equation of the class equation for \(D=-44\)},
\[\EqKey{en-eq-1091-7}\tau^{3}-20\tau^{2}+56\tau-44=0\tag{7}\]
and, since \(\sigma=0\), substitute its roots in the expression from \Go{en-eq-1090-6}{(6)},
\[j=\frac{4(61\tau^{2}-368\tau+352)^{3}}{\tau(\tau^{2}-21\tau+88)^{2}}.\]
The cubic equation \Go{en-eq-1091-7}{(7)} must become cyclic after we adjoin \(\sqrt{-44}=2i\sqrt{11}\). This is confirmed at once, since the discriminant of the equation, calculated by \GoV{I}{en-eq-1133-2}{(2)} in \GoV{I}{en-f-FR1-396}{I, 396}, is \(-4^{2}\cdot 11^{3}\). The cyclic resolvent equation given under (6) in the place cited is here
\[Z^{3}-232Z-44i\sqrt{11}=0\]
to be dealt with further as explained there. The final formulas are somewhat cumbersome.

The second approach to calculating the class invariants for \(s=11\) can now serve only to check earlier results, but we will discuss it for the sake of the method. We start from the equation
\[\big(J(\omega)-1\big)-\big(J[W(\omega)]-1\big)=0\]
which, using \Go{en-eq-1090-6}{(6)} and the abbreviations
\[\begin{aligned} \varphi(\tau)&=5\cdot 19\tau^{3}-2^{4}\cdot 3\cdot 23\tau^{2}+2^{6}\cdot 3\cdot 11\tau-2^{3}\cdot 11^{2}, \\ \psi(\tau)&=\tau^{2}-3\cdot 7\tau+2^{3}\cdot 11 \end{aligned}\]
and omitting redundant factors, leads to the following two equations:
\[\frac{7\varphi(\tau)-18\sigma(37\tau-88)}{\tau\psi(\tau)+\sigma(\tau-11)}=\pm\frac{7\varphi(\tau)+18\sigma(37\tau-88)}{\tau\psi(\tau)-\sigma(\tau-11)}.\]
We leave out the equation \(\sigma=0\), which takes us back to \(D=-11\) and \(-44\). This leaves the two equations
\[\begin{aligned} 18\tau\psi(\tau)(37\tau-88)+7\varphi(\tau)(\tau-11)&=0, \\ 7\tau\varphi(\tau)\psi(\tau)+18\sigma^{2}(\tau-11)(37\tau-88)&=0. \end{aligned}\]
Replace the factor \(\sigma^{2}\) by its expression in \(\tau\). On expanding the equations, the factor \(11^{3}\) drops out of both, giving
\[\begin{aligned} \tau^{4}-23\tau^{3}+144\tau^{2}-232\tau+56&=0, \\ \tau^{5}-33\tau^{4}+352\tau^{3}-1408\tau^{2}+2112\tau-1024&=0. \end{aligned}\]
These must contain the primitive and derived classes of forms for \(D=-43\), \(-40\), \(-35\), \(-28\), \(-19\), \(-8\), or the primitive \NFolio{FR3}{435}classes for \(D=-43\), \(-40\), \(-35\), \(-28\), \(-19\), \(-8\), \(-7\). In fact, both equations factor as follows:
\[\begin{aligned} (\tau-2)(\tau-7)(\tau^{2}-14\tau+4)&=0, \\ (\tau-1)(\tau-4)(\tau-16)(\tau^{2}-12\tau+16)&=0. \end{aligned}\]
The irrational quantities that occur tell us how to assign the solutions to the seven discriminants:
\[\begin{array}{lll} D=-43, & \tau=16, & \sigma=\pm 8i\sqrt{43}, \\ D=-40, & \tau=7\pm 3\sqrt{5}, & \sigma=\pm i\sqrt{2}(2\pm\sqrt{5})(11\pm\sqrt{5}), \\ D=-35, & \tau=6\pm 2\sqrt{5}, & \sigma=\pm i\sqrt{7}(3\pm\sqrt{5})^2, \\ D=-28, & \tau=7, & \sigma=\pm 17i\sqrt{7}, \\ D=-19, & \tau=4, & \sigma=\pm 4i\sqrt{19}, \\ D=-8, & \tau=2, & \sigma=\pm 2i\sqrt{2}, \\ D=-7, & \tau=1, & \sigma=\pm i\sqrt{7}. \end{array}\]
Substituting these values in \Go{en-eq-1090-6}{(6)} confirms the class invariants previously calculated in every case.

II. \Sp{Degree of Transformation} \(s=17\). The class polygon \(\mathbf{C}\) of this degree is shown in \Go{en-fig-FR3_435.22}{Fig. 22}. For a start, five of its sides are circles of symmetry for reflections of the group \(\overline{\mathfrak{C}}\). Apart from the two straight lines and the circle \(s_1\) for the reflection \(\overline{W}\), there are the circles \(s_2\) and \(s_3\) with equations and reflections
\[\begin{aligned} &(s_2),\quad 17(\xi^{2}+\eta^{2})+17\xi+4=0, && \omega'=\frac{-17\overline{\omega}-8}{34\overline{\omega}+17}, \\ &(s_3),\quad 34(\xi^{2}+\eta^{2})+17\xi+2=0, && \omega'=\frac{-17\overline{\omega}-4}{68\overline{\omega}+17}. \end{aligned}\]
The two sides meeting at \(e_3\) make up the circle with equation
\[17(\xi^{2}+\eta^{2})+12\xi+2=0.\]
\NFolio{FR3}{436}These sides correspond under the elliptic substitution of period 2
\[\omega'=\frac{-17\omega-6}{51\omega+17}\]
whose fixed point \(e_3\) will be given in a moment. The vertex \(e_4\), at \(\omega=\frac{-4+i}{17}\), belongs to the elliptic substitution
\[\omega'=\frac{-4\omega-1}{17\omega+4}\]
which is already in the group \(\mathfrak{T}\). The vertices \(e_1\), \(e_2\), \(e_3\), and \(e_3'\), located at
\[\omega=\frac{i}{\sqrt{17}},\quad \frac{-\sqrt{17}+i}{2\sqrt{17}},\quad \frac{-\sqrt{17}+i}{3\sqrt{17}},\quad \frac{\sqrt{17}+i}{3\sqrt{17}}\]
give the representative forms \((17, 0, 1)\), \((34, 34, 9)\), \((51, \pm 34, 6)\) for the four classes with \(D=-68\). They are equivalent, respectively, to the reduced forms \((1, 0, 17)\), \((2, 2, 9)\), \((3, \mp 2, 6)\), the first two of which are ambiguous.

\Figs{\OneFig{FR3_435.22}{22}}
Since \(c\) has to be even, we must start with the forms \((1, 2, 18)\), \((9, 2, 2)\), \((3, 2, 6)\) when setting up the series \Go{en-eq-1079-4}{(4)}. The second series vanishes identically. The first and third give the following modular forms:
\[\begin{aligned} y(\omega_1, \omega_2)&=\frac{2\pi}{\omega_2}q^{\frac{1}{2}}(1+q^{4}-q^{8}-2q^{10}+q^{12}-2q^{16}+q^{24}+\cdots), \\ z(\omega_1, \omega_2)&=\frac{2\pi}{\omega_2}q^{\frac{3}{2}}(1-q^{2}-q^{4}+q^{10}+q^{14}-q^{24}-\cdots). \end{aligned}\]
The products \(y(\sqrt[4]{\Delta})^{3}\) and \(z\sqrt[4]{\Delta}\) acquire the factor \(\left(\frac{\alpha}{17}\right)\) under a substitution of the (homogeneous) group \(\mathfrak{T}\).

Since the transformation group has index \(\nu=18\), each of the forms \(y\) and \(z\) has zeros of total order \(\frac{3}{2}\) in \(\mathbf{T}\). The form \(z\) has a zero of order \(\frac{3}{4}\) at the cusp \(\omega=i\infty\), leaving order \(\frac{3}{4}\). From this it follows readily that \(z\) is invariant under the homogeneous substitution \(W\),
\[\omega_1'=\frac{i\omega_2}{\sqrt{17}},\quad \omega_2'=-i\sqrt{17}\omega_1\]
and that, as for \(s=11\), we have the relation
\[\sqrt[24]{\Delta'\cdot\Delta}=\sqrt[4]{17}z.\]
The form \(y\) has, first of all, a zero of order \(\frac{1}{4}\) at the cusp \(\omega=i\infty\). Since a zero of fractional order with denominator 4 can occur elsewhere only at the cusp \(\omega=0\), there is a zero there of order \(\frac{1}{4}\) or \(\frac{3}{4}\). The latter is impossible, since only \NFolio{FR3}{437}a zero of order \(\frac{1}{2}\) would then be left, and it would have to be at \emph{one} of the two points \(e_4\), \(e_4'\) (the only fixed points of elliptic substitutions of period 2 on the boundary of \(\mathbf{T}\)). But because of the symmetry about the imaginary axis, \(y\) would have to vanish at the other point as well, which is impossible. Thus there is also a zero of order \(\frac{1}{4}\) at \(\omega=0\). The rest comes from two zeros of order \(\frac{1}{2}\) at \(e_4\) and \(e_4'\), as is easy to see, since otherwise we could construct a \emph{uni}valent function of \(\mathbf{T}\). Since \(y\) therefore does not vanish at \(e_1\), the invariance of \(y\) under \(W\) is established as well.

A univalent function \(\tau(\omega)\) of the class polygon \(\mathbf{C}\) is given by
\[\tau(\omega)=\left(\frac{y(\omega_1, \omega_2)}{z(\omega_1, \omega_2)}\right)^{2}=q^{-2}(1+2q^{2}+7q^{4}+12q^{6}+\cdots)\]
with its pole at \(\omega=i\infty\) and its zero at the vertex cycle \(e_4\), \(e_4'\). Then, just as for \(s=11\), we have in
\[\varkappa y(\omega_1, \omega_2)^{2}+\lambda z(\omega_1, \omega_2)^{2}\]
the prime form of the class polygon. Products of such forms can express the other integral forms of \(\mathbf{C}\). The function \(\tau(\omega)\) maps the transformation polygon \(\mathbf{T}\) onto a two-sheeted \Sp{Riemann} surface with four branch points. We find its branch form by the following method, which we will use again later. By \((\omega, d\omega)\) we mean the differential expression
\[(\omega, d\omega)=\omega_1\cdot d\omega_2-\omega_2\cdot d\omega_1=-\omega_2^{2}\cdot d\omega\]
which is invariant under the (homogeneous) group \(\mathfrak{T}\) written unimodularly and changes sign under \(W\). We then have in
\[\frac{d\tau(\omega)}{(\omega, d\omega)}=-\frac{1}{\omega_2^{2}}\frac{d\tau(\omega)}{d\omega}\]
a modular form of the group \(\mathfrak{T}\) that changes sign when we apply \(W\). This modular form is finite everywhere in the interior of the \(\omega\)-half-plane and vanishes only where the mapping from the \(\omega\)-half-plane to the \(\tau\)-plane fails to preserve angles. Thus, counted in \(\mathbf{C}\), it has five zeros of order \(\frac{1}{2}\), at the vertices \(e_1\), \(e_3\), \(e_3'\) and at the two vertex cycles \(e_2\), \(e_2'\) and \(e_4\), \(e_4'\). We remove the last zero, which does not concern the branch form we are looking for, by dividing by \(y\). To make the behavior at \(\omega=i\infty\) as simple as possible, we also multiply by \(-2\pi iz^{3}\) and arrive at the modular form of dimension \((-4)\):
\[v(\omega_1, \omega_2)=\left(\frac{2\pi}{\omega_2}\right)^{4}q^{2}(1-3q^{2}-8q^{4}+q^{6}+6q^{8}+24q^{10}-28q^{12}+21q^{14}+\cdots).\]
Apart from a first-order zero at the cusp \(i\infty\), this form has zeros of order \(\frac{1}{2}\), counted in \(\mathbf{C}\), at precisely the four points that give the branch points. The square of \(v\) can now be represented as a product of four prime forms and hence as a homogeneous \NFolio{FR3}{438}function of degree four in \(y^{2}\) and \(z^{2}\). The coefficients are determined from the series as usual. This gives the expression
\[v^{2}=y^{8}-6y^{6}z^{2}-27y^{4}z^{4}-28y^{2}z^{6}-16z^{8}\]
and with it the branch form we wanted. We now have a second function \(\sigma(\omega)\) of the transformation polygon \(\mathbf{T}\) to go with \(\tau(\omega)\):
\[\EqKey{en-eq-1097-8}\sigma(\omega)=\frac{v(\omega_1, \omega_2)}{z(\omega_1, \omega_2)^{4}},\quad \sigma=\sqrt{\tau^{4}-6\tau^{3}-27\tau^{2}-28\tau-16}.\tag{8}\]
The last equation gives an algebraic definition of the elliptic structure corresponding to the polygon \(\mathbf{T}\).

We use the same method as for \(s=11\) to express \(J(\omega)\) or \(j(\omega)\) as a rational function of \(\tau\) and \(\sigma\). We find
\[\EqKey{en-eq-1098-9}j=\frac{4\big(5(29\tau^{3}-2\cdot 17\tau^{2}-103\tau-2^{2}\cdot 3^{2})-2^{3}\cdot 3\cdot\sigma(2\cdot 3\tau+1)\big)^{3}}{\big(\tau^{4}-2\cdot 7\tau^{3}+41\tau^{2}+2^{2}\cdot 13\tau-2\cdot 47+\sigma(\tau^{2}-11\tau+2\cdot 13)\big)^{2}}.\tag{9}\]

Here the second approach to computing class invariants would give the new discriminants \(-67\) (with \(h=1\)) and \(-59\) (with \(h=3\)), which, however, are easier to get at by other means. Our interest here therefore lies entirely in the first approach and so in the discriminant \(D=-68\), for which the class number is \(h=4\). From \Go{en-eq-1097-8}{(8)} we take the particularly simple \emph{resolvent equation of the class equation for \(D=-68\)},
\[\EqKey{en-eq-1099-10}\tau^{4}-6\tau^{3}-27\tau^{2}-28\tau-16=0.\tag{10}\]
Since we have two genera, this equation must become reducible on adjoining \(\sqrt{17}\) and split into two quadratic equations irreducible in the field \((\mathfrak{R}, \sqrt{17})\). These two equations are in fact
\[\tau^{2}-(3\pm\sqrt{17})\tau-\frac{19\pm 5\sqrt{17}}{2}=0.\]
The four solutions \(\tau\) are
\[\tau=\frac{3+\sqrt{17}}{2}\pm 2\sqrt{4+\sqrt{17}},\quad \tau=\frac{3-\sqrt{17}}{2}\pm 2i\sqrt{-4+\sqrt{17}}.\]
The class field of discriminant \(-68\) has degree eight and can be defined as \(\big(\mathfrak{R}, \sqrt{4+\sqrt{17}},\allowbreak i\sqrt{-4+\sqrt{17}}\big)\) or \(\big(\mathfrak{R}, i, \sqrt{4+\sqrt{17}}\big)\). The square root \(\sqrt{-68}\) of the discriminant is contained in the class field, that is, in the \Sp{splitting field} of equation \Go{en-eq-1099-10}{(10)}, as it must be (not all classes are ambiguous). We get \NFolio{FR3}{439}the class invariants themselves from \Go{en-eq-1098-9}{(9)} by setting \(\sigma=0\) and substituting the four roots \(\tau\) that we have calculated, one after another:
\[\begin{aligned} j(i\sqrt{17}),\ j\left(\frac{-1+i\sqrt{17}}{2}\right)&=125\big[(4+\sqrt{17})(23+11\sqrt{17}) \\ &\quad\pm(7+2\sqrt{17})(9+\sqrt{17})\sqrt{4+\sqrt{17}}\big]^{3}, \\ j\left(\frac{\mp 1+i\sqrt{17}}{3}\right)&=125\big[(4-\sqrt{17})(23-11\sqrt{17}) \\ &\quad\pm i(7-2\sqrt{17})(9-\sqrt{17})\sqrt{-4+\sqrt{17}}\big]^{3}. \end{aligned}\]

III. \Sp{Degree of Transformation} \(s=19\). The situation is much the same as for degrees 11 and 17. For the sides \(s_2\) and \(s_3\) of \(\overline{\mathbf{C}}\) (cf. \Go{en-fig-FR3_439.23}{Fig. 23}), it is enough to record the formulas
\[\begin{aligned} &38(\xi^{2}+\eta^{2})+38\xi+9=0, && \omega'=\frac{-19\overline{\omega}-9}{38\overline{\omega}+19}, \\ &57(\xi^{2}+\eta^{2})+38\xi+6=0, && \omega'=\frac{-19\overline{\omega}-6}{57\overline{\omega}+19}. \end{aligned}\]
The vertex \(e_2\) at \(\omega=\frac{-\sqrt{19}+i}{2\sqrt{19}}\) gives \((19, 19, 5)\) as the representative form of the one class for \(D=-19\). This form is equivalent to the reduced form \((1, 1, 5)\). The vertices \(e_1\), \(e_3\), and \(e_3'\), the latter two at \(\omega=\frac{\mp\sqrt{19}+i}{4\sqrt{19}}\), give the representative forms \((19, 0, 1)\), \((76, \pm 38, 5)\) of the three classes of forms for \(D=-76\). They are equivalent to the reduced forms \((1, 0, 19)\), \((4, \mp 2, 5)\), respectively. The vertices \(e_2\) and \(e_3\) are fixed points of the elliptic substitutions of period 2
\[\omega'=\frac{-19\omega-10}{38\omega+19},\quad \omega'=\frac{-19\omega-5}{76\omega+19}\]
which first occur in the class group and therefore furnish us with quadratic forms. The vertex \(e_4\) at \(\omega=\frac{-15+i\sqrt{3}}{38}\) is the fixed point of the elliptic substitution of period 3
\[\omega'=\frac{-7\omega-3}{19\omega+8}\]
\NFolio{FR3}{440}which is already in the transformation group. In the class polygon \(e_4\) and \(e_4'\) form one cycle, while in the polygon \(\mathbf{T}\) these points are two distinct vertices.

\Figs{\OneFig{FR3_439.23}{23}}
Now set up the two series \Go{en-eq-1077-1}{(1)} and \Go{en-eq-1078-3}{(3)} on \Go{en-f-FR3-427}{pp. 427} ff. for the reduced form \((1, 1, 5)\) of discriminant \(-19\). They give us the two modular forms
\[\begin{aligned} y(\omega_1, \omega_2)&=\frac{2\pi}{\omega_2}(1+2q^{2}+2q^{8}+4q^{10}+4q^{14}+2q^{18}+\cdots), \\ z(\omega_1, \omega_2)&=\frac{2\pi}{\omega_2}(q-q^{5}-q^{7}+q^{9}-q^{11}-q^{17}+q^{19}+\cdots). \end{aligned}\]
Under a substitution of the transformation group, \(y\) and \(z\cdot\sqrt{\Delta}\) are invariant up to the factor \(\left(\frac{\alpha}{19}\right)\). Each of the two forms has zeros of total order \(\frac{5}{3}\) in \(\mathbf{T}\). Zeros of fractional order can occur only at the two parabolic cusps \(\omega=i\infty\) and \(\omega=0\) or the two elliptic vertices \(e_4\) and \(e_4'\). The series for \(y\) has only positive coefficients, so the form vanishes neither at \(i\infty\) nor at 0. Because \(e_4\) and \(e_4'\) are placed symmetrically, if they are zeros at all, they are zeros of the same order. Since the remaining order must be an integer, each of these vertices is a zero of order \(\frac{1}{3}\). There is only one first-order zero left. Since a univalent function on \(\mathbf{T}\) is impossible, this zero can only be at one of the points \(e_1\), \(e_2\). But at \(e_1\) the form \(y\) is nonzero, because the coefficients of the series are positive. Thus \(y\) vanishes at \(e_2\), which accounts for all its zeros. The form \(z\) vanishes to order \(\frac{1}{2}\) at \(i\infty\). A further zero lies at the cusp 0 of \(\mathbf{T}\). Here \(z\sqrt{\Delta}\) vanishes to integral order because it is invariant under \(\omega'=\frac{\omega}{19\omega+1}\)\Fn{\(\sqrt{\Delta}\) vanishes to fractional order with denominator 2.}, so \(z\) vanishes to order \(\frac{1}{2}\), since order \(\frac{3}{2}\) is no longer available. The remaining \(\frac{2}{3}\) is divided between two zeros of order \(\frac{1}{3}\) at \(e_4\) and \(e_4'\).

From the positions of the zeros and the fact that \(y\) and \(z\) do not vanish at \(e_1\), we again infer that \(y\) and \(z\) are invariant under the substitution \(W\):
\[\omega_1'=\frac{i\omega_2}{\sqrt{19}},\quad \omega_2'=-i\sqrt{19}\omega_1.\]
Thus we again construct in
\[\varkappa y(\omega_1, \omega_2)^{2}+\lambda z(\omega_1, \omega_2)^{2}\]
a family of prime forms for the class polygon \(\mathbf{C}\) with a single movable zero of first order. In what follows we must bear in mind that all these forms \NFolio{FR3}{441}have a fixed zero of order \(\frac{2}{3}\) in common at the vertex cycle \(e_4\), \(e_4'\) of \(\mathbf{C}\).

These zeros cancel in the quotient of \(y^{2}\) and \(z^{2}\), so that we again have in
\[\tau(\omega)=\left(\frac{y(\omega_1, \omega_2)}{z(\omega_1, \omega_2)}\right)^{2}=q^{-2}(1+4q^{2}+6q^{4}+\cdots)\]
a univalent function of the class polygon, with its pole at the cusp \(i\infty\) and its zero at the vertex \(e_2\).

We find the equation of degree four in \(\tau\) for the branch points of the two-sheeted \Sp{Riemann} surface over the \(\tau\)-plane corresponding to the polygon \(\mathbf{T}\) just as for \(s=17\). First,
\[\frac{d\tau(\omega)}{(\omega, d\omega)}=-\frac{1}{\omega_2^{2}}\frac{d\tau(\omega)}{d\omega}\]
is a modular form of dimension \((-2)\) that changes sign under \(W\). From the series expansion we see that it has a first-order pole at the cusp \(i\infty\) and hence at the cusp \(\omega=0\) as well. It has no other poles. Thus
\[z(\omega_1, \omega_2)^{2}\frac{d\tau(\omega)}{(\omega, d\omega)}\]
is an integral modular form of dimension \((-4)\) that does not vanish at \(i\infty\) or 0 and changes sign under \(W\). It is easy to locate its zeros, whose total order is \(\frac{20}{3}\) (in \(\mathbf{T}\)). If we count the orders of the zeros in the class polygon, the total order must be \(\frac{10}{3}\). Now \(z^{2}\) contributes only one zero, of order \(\frac{2}{3}\), at the vertex cycle \(e_4\), \(e_4'\). The derivative \(\frac{d\tau}{d\omega}\), however, contributes zeros wherever the mapping by \(\tau(\omega)\) fails to preserve angles. Thus we have zeros, each of order \(\frac{1}{2}\) (in \(\mathbf{C}\)), at the vertices \(e_1\), \(e_3\), \(e_3'\) and at the cycle \(e_2\), \(e_2'\), and a further zero of order \(\frac{2}{3}\) at the cycle \(e_4\), \(e_4'\). Accordingly, the expression
\[v(\omega_1, \omega_2)=-2i\pi\frac{z^{2}}{y}\frac{d\tau}{(\omega, d\omega)}\]
for which we find the series expansion
\[v(\omega_1, \omega_2)=\left(\frac{2\pi}{\omega_2}\right)^{3}(1-2q^{2}-4q^{4}-14q^{6}-22q^{8}-48q^{10}-\cdots)\]
has zeros of order \(\frac{1}{2}\) at each of the vertices \(e_1\), \(e_3\), \(e_3'\) of \(\mathbf{C}\) and a zero of order 1 at the cycle \(e_4\), \(e_4'\).

The square of the form \(v\) can now be represented as a product of three prime forms of the class polygon, hence as a homogeneous function of degree three in \(y^{2}\) and \(z^{2}\). From the series we readily find the following expression for \(v^{2}\) in terms of \(y^{2}\) and \(z^{2}\):
\[v^{2}=y^{6}-2^{4}y^{4}z^{2}+2^{6}y^{2}z^{4}-2^{2}\cdot 19z^{6}.\]
\NFolio{FR3}{442}Finally, if we define \(\sigma(\omega)\) by
\[\sigma(\omega)=\frac{vy}{z^{4}}=-\frac{2i\pi}{z^{2}}\frac{d\tau}{(\omega, d\omega)}\]
then \(\tau(\omega)\) and \(\sigma(\omega)\) are two functions of \(\mathfrak{T}\) linked by the relation
\[\EqKey{en-eq-1106-11}\sigma=\sqrt{\tau(\tau^{3}-16\tau^{2}+64\tau-76)}\tag{11}\]
and every function of this group can be expressed rationally in terms of them.

We find the expression for \(J(\omega)\) or \(j(\omega)\) by the method used for \(s=11\). The only thing that makes the calculation a little harder is that we constantly have to allow for the fixed zero of the prime forms at the vertex cycle \(e_4\), \(e_4'\)\Fn{A detailed account is given in ``E. F.'' II, 412 ff.}. We put the expression straight into the form most convenient for what follows:
\[\EqKey{en-eq-1107-12}\frac{\sqrt[3]{j}}{4\tau\sqrt[3]{\tau-1}}=\frac{181\tau^{3}-3\cdot 503\tau^{2}+2^{4}\cdot 211\tau-2^{5}\cdot 3\cdot 19-2^{2}\cdot 3\cdot 5\sigma(3\tau-5)}{(\tau^{2}-8\tau+\sigma)^{2}}.\tag{12}\]

To derive the class invariant for \(D=-19\) from this, we let \(\sigma\) and \(\tau\) become infinitely small in accordance with \Go{en-eq-1106-11}{(11)}, keeping the relation \(\sigma^{2}=-76\tau\). From \Go{en-eq-1107-12}{(12)} we get
\[\frac{\sqrt[3]{j}}{-4\tau}=\frac{-2^{5}\cdot 3\cdot 19}{-76\tau},\quad \sqrt[3]{j}\left(\frac{-1+i\sqrt{19}}{2}\right)=-2^{5}\cdot 3\]
which confirms formula \Go{en-eq-1016-16}{(16)} on \Go{en-f-FR3-400}{p. 400}. The simplest \emph{resolvent equation of the class equation for \(D=-76\)} comes from \Go{en-eq-1106-11}{(11)}:
\[\tau^{3}-16\tau^{2}+64\tau-76=0.\]
The discriminant of this cubic equation comes out to \(4i\sqrt{19}\), so that the equation becomes cyclic in the quadratic field \((\mathfrak{R}, \sqrt{-76})\), as it must. The solutions \(\tau\) are
\[\begin{gathered} \tau=\frac{1}{3}\big(16+e^{\frac{2i\pi\nu}{3}}\sqrt[3]{514+6\sqrt{57}}+e^{-\frac{2i\pi\nu}{3}}\sqrt[3]{514-6\sqrt{57}}\big), \\ \nu=0, 1, 2. \end{gathered}\]
Substituting these values along with \(\sigma=0\) in \Go{en-eq-1107-12}{(12)} gives the class invariants \(j(i\sqrt{19})\), \(j\left(\frac{\mp 1+i\sqrt{19}}{4}\right)\).

In the second approach to calculating class invariants for \(s=19\) we use the abbreviation
\[\Phi(\tau)=181\tau^{3}-1509\tau^{2}+3376\tau-1824\]
and get the three equations from \Go{en-eq-1107-12}{(12)},
\[e^{\frac{2i\pi\nu}{3}}\frac{\Phi(\tau)-60\sigma(3\tau-5)}{(\tau^{2}-8\tau+\sigma)^{2}}=e^{-\frac{2i\pi\nu}{3}}\frac{\Phi(\tau)+60\sigma(3\tau-5)}{(\tau^{2}-8\tau-\sigma)^{2}}\]
with \(\nu=0\), 1, 2. The forms to consider are the primitive and derived forms for \(D=-76\), \(-75\), \(-72\), \(-67\), \(-60\), \(-51\), \(-40\), \(-27\), \NFolio{FR3}{443}\(-12\). If we restrict ourselves to primitive forms, the discriminants \(-19\), \(-15\), \(-8\), \(-3\) are added. We will confine ourselves to the discriminants coprime to 3, namely \(-76\), \(-67\), \(-40\), \(-19\), \(-8\). They will be given by the foregoing equation with \(\nu=0\). If we also set aside the solutions \(\sigma=0\), \(\tau=0\) and therefore the discriminants \(D=-76\) and \(-19\) that we have already dealt with, we are left with the equation for the discriminants \(D=-67\), \(-40\), \(-8\):
\[(\tau-8)\Phi(\tau)+60(3\tau-5)(\tau^{3}-16\tau^{2}+64\tau-38)=0.\]
On collecting the terms we find that every coefficient is divisible by \(19^{2}\). What remains is the equation
\[\tau^{4}-17\tau^{3}+88\tau^{2}-152\tau+72=0.\]
Its left-hand side must split over the rational field into three factors corresponding to the three discriminants mentioned. Here is that factorization:
\[(\tau-2)(\tau-9)(\tau^{2}-6\tau+4)=0.\]
We now list the results of the rest of the calculation:
\[\begin{aligned} &D=-8,\quad \tau=2,\quad \sigma=2i\sqrt{2},\quad j(i\sqrt{2})=2^{6}\cdot 5^{3}, \\ &D=-67,\quad \tau=9,\quad \sigma=3i\sqrt{67},\quad j\left(\frac{-1+i\sqrt{67}}{2}\right)=-2^{15}\cdot 3^{3}\cdot 5^{3}\cdot 11^{3}, \\ &\begin{aligned} &D=-40,\quad \tau=3\pm\sqrt{5}, \\ &\sigma=3i\sqrt{2}(1\pm\sqrt{5}), \end{aligned}\quad j=2^{6}\cdot 3^{3}\cdot 5\sqrt{5}(\pm 2+\sqrt{5})^{2}(\pm 4+3\sqrt{5})^{3}. \end{aligned}\]

IV. \Sp{Degrees of Transformation} \(s=14\), 15, \Sp{and} 21. These degrees are much easier to deal with than the ones just considered. The same method works for the algebraic theory of all three, using the modular form \(\Delta\) alone\Fn{Here we return to the transformation groups defined by \(\beta\equiv 0 \pmod{s}\).}.

1. \(s=14\). \Go{en-fig-FR3_444.24}{Fig. 24} (\Go{en-f-FR3-444}{p. 444}) shows the class polygon \(\overline{\mathbf{C}}\). The equations and reflections for the sides \(s_2\) and \(s_3\), which meet the vertex \(e_2\) on the left and right, are given by
\[\begin{aligned} &(s_2) & \xi^{2}+\eta^{2}+13\xi+42&=0, & \omega'&=\frac{-13\overline{\omega}-84}{2\overline{\omega}+13}, \\ &(s_3) & 5(\xi^{2}+\eta^{2})+56\xi+154&=0, & \omega'&=\frac{-28\overline{\omega}-154}{5\overline{\omega}+28} \end{aligned}.\]
The first reflection is already in the transformation group \(\overline{\mathfrak{T}}\). The vertices \(e_2\) and \(e_3\), fixed points of elliptic substitutions of period 2 in \(\mathfrak{C}\), lie at
\[\omega=\frac{-56+i\sqrt{14}}{9},\quad \omega=\frac{-14+i\sqrt{14}}{3}.\]
The points \(e_1\), \(e_2\), \(e_3\), \(e_3'\) give the representative forms
\[(1, 0, 14),\quad (9, 112, 350),\quad (3, 28, 70),\quad (3, -28, 70)\]
\NFolio{FR3}{444}for the four classes with \(D=-56\). The last three forms are equivalent to the reduced forms \((2, 0, 7)\), \((3, \mp 2, 5)\). The group \(\overline{\mathfrak{C}}\) can be extended by the reflection in the circle through \(e_3\), \(e_4\), given by
\[\xi^{2}+\eta^{2}+14\xi+42=0,\quad \omega'=\frac{-7\overline{\omega}-42}{\overline{\omega}+7}.\]
The extended group has for its ``DB'' a pentagon bounded by circular arcs, with four right angles and one angle 0. The arc joining the vertices \(e_3\) and \(e_5\) has equation
\[\xi^{2}+\eta^{2}+8\xi+14=0\]
and the vertices \(e_1\), \(e_4\), \(e_3\), \(e_5\) lie respectively at
\[\omega=i\sqrt{14},\quad -7+i\sqrt{7},\quad \frac{-14+i\sqrt{14}}{3},\quad \frac{-7+i\sqrt{7}}{2}.\]
Once again the sides of the pentagon are all circles of symmetry for reflections in the extended group.

\Figs{\OneFig{FR3_444.24}{24}}
In the algebraic treatment of the \(14\)th degree, as elsewhere in what follows, we use the abbreviation
\[\Delta_s=\Delta_s(\omega_1, \omega_2)=\Delta\left(\frac{\omega_1}{s},\ \omega_2\right)\]
and record a few initial terms of the series for the sixth root of \(\Delta\) [cf. \GoV{II}{en-eq-235-17}{(17)} in \GoV{II}{en-f-FR2-89}{II, 89}]:
\[\sqrt[6]{\Delta}(\omega_1, \omega_2)=\left(\frac{2\pi}{\omega_2}\right)^{2}q^{\frac{1}{3}}(1-4q^{2}+2q^{4}+\cdots).\]
Besides the substitution \(W\) we use the substitution of the extended group that belongs to the vertex \(e_4\). Call it \(V\). We write \(V\) and \(W\) homogeneously but without normalizing the determinant\Fn{Note that \(V\) is the substitution \(W\) of degree \(s=7\) transformed to \((\omega+7)\).}:
\[\begin{aligned} &(V) && \omega_1'=7\omega_1+56\omega_2, && \omega_2'=-\omega_1-7\omega_2, \\ &(W) && \omega_1'=14\omega_2, && \omega_2'=-\omega_1. \end{aligned}\]
\NFolio{FR3}{445}The four forms at issue here are \(\Delta_1=\Delta\), \(\Delta_2\), \(\Delta_7\), \(\Delta_{14}\). Since \(\Delta\) is a modular form of the first level, it is easy to find the action of the homogeneous \(V\), \(W\):
\[\begin{aligned} &(V) && \Delta_1'=7^{-12}\Delta_7,\quad \Delta_7'=\Delta_1,\quad \Delta_2'=7^{-12}\Delta_{14},\quad \Delta_{14}'=\Delta_2, \\ &(W) && \Delta_1'=14^{-12}\Delta_{14},\quad \Delta_{14}'=\Delta_1,\quad \Delta_7'=2^{-12}\Delta_2,\quad \Delta_2'=7^{-12}\Delta_7. \end{aligned}\]

All four forms belong to the present transformation group. The quotient of \(\Delta_2\Delta_7\) and \(\Delta_1\Delta_{14}\) is invariant under \(W\) and is therefore a function of the polygon \(\mathbf{C}\). The initial term of the series gives a pole of sixth order at the cusp \(i\infty\), leaving a zero of the same order at the only other cusp cycle available, \(\omega=\pm 7\). Thus this quotient is the sixth power of a univalent function \(\tau(\omega)\) of the class group. For this function we find
\[\tau(\omega)=\sqrt[6]{\frac{\Delta_2\Delta_7}{\Delta_1\Delta_{14}}}=q^{-\frac{1}{7}}(1+4q^{\frac{1}{7}}+10q^{\frac{2}{7}}+\cdots).\]
From the behavior of the forms \(\Delta\) under \(V\) and the fact that \(\tau(\omega)\) is real at \(e_4\), we find the action of \(V\) on \(\tau\):
\[\tau\big(V(\omega)\big)=\frac{1}{\tau(\omega)}\]
so that \(\left(\tau+\frac{1}{\tau}\right)\) is a univalent function of the group obtained by extending \(\mathfrak{C}\).

As is easy to see, the function \(\tau_7\) used for degree 7 (\Go{en-f-FR3-401}{pp. 401} ff.) can be written as
\[\tau_7(\omega)=\sqrt[6]{\frac{\Delta_7}{\Delta_1}}=q^{-\frac{2}{7}}(1-4q^{\frac{2}{7}}+2q^{\frac{4}{7}}+\cdots).\]
The action of \(V\) and \(W\) on the forms \(\Delta\) gives
\[\begin{gathered} \tau_7\big(W(\omega)\big)=\tau_7\left(\frac{-14}{\omega}\right)=\frac{49}{\tau_7\left(\frac{\omega}{2}\right)},\quad \tau_7\left(\frac{\omega}{2}\right)=\sqrt[6]{\frac{\Delta_{14}}{\Delta_2}},\quad \tau(\omega)=\frac{\tau_7(\omega)}{\tau_7\left(\frac{\omega}{2}\right)}, \\ \tau_7\big(V(\omega)\big)=\frac{49}{\tau_7(\omega)},\quad \tau_7\big(\tfrac{1}{2}V(\omega)\big)=\frac{49}{\tau_7\left(\frac{\omega}{2}\right)},\quad \tau_7\left(\frac{-14}{V(\omega)}\right)=\tau_7\left(\frac{\omega}{2}\right). \end{gathered}\]
The function
\[\tau_7(\omega)+\tau_7\left(\frac{-14}{\omega}\right)=\tau_7(\omega)+\frac{49}{\tau_7\left(\frac{\omega}{2}\right)}.\]
belongs to the class polygon. We see at once that it behaves under \(V\) as follows:
\[\tau_7\big(V(\omega)\big)+\frac{49}{\tau_7\big(\frac{1}{2}V(\omega)\big)}=\frac{1}{\tau(\omega)}\left(\tau_7(\omega)+\frac{49}{\tau_7\left(\frac{\omega}{2}\right)}\right).\]
\NFolio{FR3}{446}From this we see that the function has a pole of second order at the cusp \(i\infty\) (thus at \(\tau=\infty\)) and a pole of first order at the cusp cycle \(\omega=\pm 7\) (thus at \(\tau=0\)). Hence its product with \(\tau\) is a polynomial of degree three in \(\tau\), and from the action of \(V\) just established it must have the form
\[\tau(\omega)\left(\tau_7(\omega)+\frac{49}{\tau_7\left(\frac{\omega}{2}\right)}\right)=a\tau^{3}+b\tau^{2}+b\tau+a.\]

To determine \(a\) and \(b\) it is enough to substitute the series in
\[\tau_7=a\tau^{2}+b\tau+b+\cdots\]
which gives
\[q^{-\frac{2}{7}}-4+\cdots=aq^{-\frac{2}{7}}+(8a+b)q^{-\frac{1}{7}}+(36a+5b)+\cdots\]
and hence \(a=1\), \(8a+b=0\), \(36a+5b=-4\). Thus \(a=1\) and \(b=-8\), and the third equation confirms the whole argument. We get a second confirmation by using
\[\tau_7(\omega)+\frac{49}{\tau_7\left(\frac{\omega}{2}\right)}=\tau^{2}-8\tau-8+\frac{1}{\tau},\quad \frac{1}{\tau_7\left(\frac{\omega}{2}\right)}=\frac{\tau(\omega)}{\tau_7(\omega)}\]
to calculate the expression for \(\tau_7(\omega)\) in terms of \(\tau(\omega)\). Under the square root we get, at first, a polynomial of degree six in \(\tau\). This must split into the square of a linear expression and an irreducible polynomial of degree four. The calculation confirms this and gives
\[\tau_7=\frac{\tau^{3}-8\tau^{2}-8\tau+1\pm(\tau-1)\sqrt{\tau^{4}-14\tau^{3}+19\tau^{2}-14\tau+1}}{2\tau}.\]

This establishes that
\[\tau(\omega),\quad \sigma(\omega)=\sqrt{\tau^{4}-14\tau^{3}+19\tau^{2}-14\tau+1}\tag{13}\]
is a system of functions for the polygon \(\mathbf{T}\) of genus 1. The root is to be taken so that \(q^{-\frac{2}{7}}\) is the initial term of \(\sigma\). We then set
\[\tau_7=\frac{(\tau+1)(\tau^{2}-9\tau+1)+(\tau-1)\sigma}{2\tau}\tag{14}\]
and substitute this expression into the equation following from \Go{en-eq-1021-19}{(19)} on \Go{en-f-FR3-403}{p. 403},
\[\EqKey{en-eq-1117-15}j=\left(\tau_7+13+\frac{49}{\tau_7}\right)(\tau_7^{2}+5\tau_7+1)^{3}\tag{15}\]
to get the expression for \(j(\omega)\) in terms of \(\sigma\) and \(\tau\).

The second approach to calculating the class invariants would lead here to the two discriminants \(D=-31\) and \(-47\) of prime absolute value. Since resolvent equations of the corresponding class equations can be found in simpler form starting from degrees \(s=31\) and 47, we will consider only the first approach here. This gives us \NFolio{FR3}{447}the following quartic equation as a particularly simple resolvent equation of the class equation for \(D=-56\):
\[\tau^{4}-14\tau^{3}+19\tau^{2}-14\tau+1=0.\tag{16}\]
Since there are two genera for \(D=-56\), this equation must split into two quadratic equations on adjoining \(\sqrt{2}\), according to \Go{en-f-FR3-385}{p. 385}. This checks out at once. The two quadratic equations are
\[\tau^{2}-(7\pm 4\sqrt{2})\tau+1=0.\]
The quartic equation has the two real solutions
\[\tau=\tfrac{1}{2}\big((7+4\sqrt{2})\pm(5+3\sqrt{2})\sqrt{-1+2\sqrt{2}}\big)\]
and the two complex solutions
\[\tau=\tfrac{1}{2}\big((7-4\sqrt{2})\pm(5-3\sqrt{2})i\sqrt{1+2\sqrt{2}}\big).\]
The corresponding values of \(\tau_7\) are
\[\begin{aligned} \tau_7&=\tfrac{7}{2}\big((1+2\sqrt{2})\pm(1+\sqrt{2})\sqrt{-1+2\sqrt{2}}\big), \\ \tau_7&=\tfrac{7}{2}\big((1-2\sqrt{2})\pm(1-\sqrt{2})\cdot i\sqrt{1+2\sqrt{2}}\big). \end{aligned}\]
Substituting these values in \Go{en-eq-1117-15}{(15)} gives the class invariants
\[j(i\sqrt{14}),\quad j\left(\frac{i\sqrt{14}}{2}\right),\quad j\left(\frac{\mp 1+i\sqrt{14}}{3}\right)\]
themselves. The class field, which has degree eight, is
\[\big(\mathfrak{R},\ \sqrt{-1+2\sqrt{2}},\quad i\sqrt{1+2\sqrt{2}}\big).\]
It contains \(i\sqrt{7}\) as the product of the two irrational quantities adjoined, and with it, as it must, \(\sqrt{-56}\) as well, since \(\sqrt{2}\) belongs to the field.

\Figs{\OneFig{FR3_447.25}{25}}
2. \(s=15\). The class polygon shown in \Go{en-fig-FR3_447.25}{Fig. 25} is bounded entirely by circles of symmetry and has four right angles and two angles 0. The sides \(s_3\) and \(s_4\), the former joining \(\omega=-5\) and \(e_3\), are given by
\[\begin{aligned} &(s_3) & \xi^{2}+\eta^{2}+11\xi+30&=0, & \omega'&=\frac{11\overline{\omega}+60}{-2\overline{\omega}-11}, \\ &(s_4) & \xi^{2}+\eta^{2}+8\xi+15&=0, & \omega'&=\frac{4\overline{\omega}+15}{-\overline{\omega}-4} \end{aligned}.\]
\NFolio{FR3}{448}They already occur in the transformation polygon \(\mathbf{T}\), while the sides \(s_1\) and \(s_2\), the latter given by
\[(s_2)\quad 2(\xi^{2}+\eta^{2})+30\xi+105=0,\quad \omega'=\frac{15\overline{\omega}+105}{-2\overline{\omega}-15}\]
appear for the first time in the class polygon. The vertices \(e_2\) and \(e_4\), located at
\[(e_2),\quad \omega=\frac{-15+i\sqrt{15}}{2};\quad (e_4),\quad \omega=\frac{-15+i\sqrt{15}}{4}\]
give the representative forms \((1, 15, 60)\) and \((2, 15, 30)\) for the two classes with \(D=-15\). They are equivalent to \((1, 1, 4)\) and \((2, 1, 2)\). The vertices \(e_1\) and \(e_3\), at
\[(e_1),\quad \omega=i\sqrt{15};\quad (e_3),\quad \omega=\frac{-45+i\sqrt{15}}{8}\]
give the forms \((1, 0, 15)\), \((8, 90, 255)\) for the two classes with \(D=-60\). The latter is equivalent to the reduced form \((3, 0, 5)\). The group \(\overline{\mathfrak{C}}\) can be extended by the substitution \(W\) of degree \(s=5\) transformed to \((\omega+5)\),
\[\omega'=\frac{5\omega+30}{-\omega-5}\]
which has the fixed point \(\omega=-5+i\sqrt{5}\) marked \(e_5\) in the figure. The dotted circle cuts off a ``DB'' of the extended group. It is orthogonal to \(s_1\) and \(s_2\) and has equation
\[\xi^{2}+\eta^{2}+9\xi+15=0.\]
This, however, is no circle of symmetry of the extended group.

Call the substitution just given, with fixed point \(e_5\), \(V\) again. Here we write the homogeneous \(V\), \(W\) with determinant \(-1\) for convenience:
\[\begin{aligned} &(V) && \omega_1'=\frac{5\omega_1+30\omega_2}{i\sqrt{5}}, && \omega_2'=\frac{-\omega_1-5\omega_2}{i\sqrt{5}}, \\ &(W) && \omega_1'=i\sqrt{15}\omega_2, && \omega_2'=\frac{\omega_1}{i\sqrt{15}}. \end{aligned}\]
These substitutions then also have period 2 in their homogeneous form. Under them the modular forms \(\Delta_1\), \(\Delta_3\), \(\Delta_5\), \(\Delta_{15}\) that come into play for \(s=15\) behave as follows:
\[\begin{aligned} &(V) && \Delta_1'=5^{-6}\Delta_5, && \Delta_3'=5^{-6}\Delta_{15}, && \Delta_5'=5^{6}\Delta_1, && \Delta_{15}'=5^{6}\Delta_3, \\ &(W) && \Delta_1'=15^{-6}\Delta_{15}, && \Delta_3'=3^{6}\cdot 5^{-6}\Delta_5, && \Delta_5'=3^{-6}\cdot 5^{6}\Delta_3, && \Delta_{15}'=15^{6}\Delta_1. \end{aligned}\]

The quotient of the two products \(\Delta_3\Delta_5\) and \(\Delta_1\Delta_{15}\) is a function of the group \(\mathfrak{T}\) and is invariant under \(W\), so it is a function of the class group. Except at the cusp \(i\infty\) and at the cusp cycle \(\omega=\pm 5\) of \(\mathbf{C}\), this quotient is everywhere finite and nonzero. The first term of the series shows that it has a pole of order eight at the cusp \(i\infty\), and thus it has a \NFolio{FR3}{449}zero of the same order at the cusp cycle. The quotient is therefore the eighth power of a univalent function \(\tau(\omega)\) of \(\mathbf{C}\), since this polygon has genus 0:
\[\tau(\omega)=\sqrt[8]{\frac{\Delta_3\Delta_5}{\Delta_1\Delta_{15}}}.\]
The zero of \(\tau\) lies at the cusp cycle \(\omega=\pm 5\), and the pole at the cusp \(i\infty\). Let \(\tau\) be real and positive along the imaginary axis. By the symmetry principle, \(\tau(\omega)\) is real everywhere on the boundary of the polygon \(\mathbf{C}\), so that the polygon \(\overline{\mathbf{C}}\) shaded in the figure is the image of the positive \(\tau\)-half-plane. Under \(V\), \(\tau^{8}\) goes into its reciprocal. Thus we have
\[\tau\big(V(\omega)\big)=\frac{e^{\frac{\pi i\nu}{4}}}{\tau(\omega)},\quad \tau(i\sqrt{15})\cdot\tau\left(\frac{-45+i\sqrt{15}}{8}\right)=e^{\frac{\pi i\nu}{4}}\]
where the second equation follows from the first because the vertices \(e_1\) and \(e_3\) are interchanged by \(V\). In the last equation the two factors on the left are real and have opposite signs, so \(\nu=4\). The substitution \(V\) acts on \(\tau(\omega)\) by
\[\tau\big(V(\omega)\big)=\frac{-1}{\tau(\omega)}\]
so that \(\tau(\omega)\) takes the values \(\pm i\) at the two points \(e_5\), \(e_5'\).

From the two modular forms of dimension \((-1)\),
\[\begin{aligned} y(\omega_1, \omega_2)&=\sqrt[24]{\frac{\Delta_3^{2}\Delta_5^{2}}{\Delta_1\Delta_{15}}}=\frac{2\pi}{\omega_2}(1+q^{\frac{2}{15}}+2q^{\frac{4}{15}}+q^{\frac{6}{15}}+3q^{\frac{8}{15}}+\cdots), \\ z(\omega_1, \omega_2)&=\sqrt[24]{\frac{\Delta_1^{2}\Delta_{15}^{2}}{\Delta_3\Delta_5}}=\frac{2\pi}{\omega_2}q^{\frac{2}{15}}(1-2q^{\frac{2}{15}}-q^{\frac{4}{15}}+3q^{\frac{6}{15}}-q^{\frac{8}{15}}+\cdots) \end{aligned}\]
we can draw the following conclusions. Zeros or poles can occur only at the cusp \(i\infty\) or at the cycle \(\pm 5\). At the first location \(y\) is finite and nonzero, while \(z\) has a first-order zero. Since \(V\) interchanges \(y\), \(z\) up to multiplicative roots of unity, at the cycle \(\pm 5\), conversely, \(z\) is finite and nonzero and \(y\) has a first-order zero. The quotient of \(y\) and \(z\) is \(\tau\), so that \(y\) and \(z\) acquire the same factor under a substitution of the class group. We thus have in
\[\varkappa y(\omega_1, \omega_2)+\lambda z(\omega_1, \omega_2)\]
a family of prime forms for the class polygon. In particular, we find for \(\tau\):
\[\tau(\omega)=\frac{y(\omega_1, \omega_2)}{z(\omega_1, \omega_2)}=q^{-\frac{2}{15}}(1+3q^{\frac{2}{15}}+9q^{\frac{4}{15}}+\cdots).\]

\NFolio{FR3}{450}For the function \(\tau_5(\omega)\) used at degree 5 we have
\[\tau_5(\omega)=\sqrt[4]{\frac{\Delta_5}{\Delta_1}},\quad \tau_5\big(V(\omega)\big)=\frac{125}{\tau_5(\omega)}\]
where the fourth root is taken to be real and positive on the imaginary \(\omega\)-axis. The second equation follows from the behavior of \(\Delta_1\) and \(\Delta_5\) under \(V\) and the fact that \(\tau_5(-5+i\sqrt{5})\) is real. It confirms the behavior of \(\tau_5\) under the substitution \(W\) for \(s=5\) recorded on \Go{en-f-FR3-399}{p. 399}. Further, we find
\[\tau_5\big(W(\omega)\big)=125\sqrt[4]{\frac{\Delta_3}{\Delta_{15}}},\quad \tau_5(\omega)\tau_5\big(W(\omega)\big)=125\tau(\omega)^{2}\]
where the fourth root is again real and positive on the imaginary axis. For the sum
\[\tau_5(\omega)+\tau_5\big(W(\omega)\big)=\tau_5(\omega)+\frac{125\tau(\omega)^{2}}{\tau_5(\omega)}\]
we find at once the following behavior under \(V\):
\[\tau_5\big(V(\omega)\big)+\tau_5\big(WV(\omega)\big)=\frac{1}{\tau(\omega)^{2}}\Big(\tau_5(\omega)+\tau_5\big(W(\omega)\big)\Big).\]
Now this sum belongs to the group \(\mathfrak{C}\) and is consequently rational in \(\tau\). The preceding formula shows that the sum has a pole of the third order at \(\tau=\infty\) (cusp \(i\infty\)) and one of the first order at \(\tau=0\) (cusp cycle \(\pm 5\)), and is otherwise finite in \(\mathbf{C}\). Thus the product of this function with \(\tau\) is a polynomial of degree four in \(\tau\), for which the behavior under \(V\) gives the form
\[\tau(\omega)\Big(\tau_5(\omega)+\tau_5\big(W(\omega)\big)\Big)=a\tau^{4}+b\tau^{3}+c\tau^{2}+b\tau-a.\]
The first three terms of the series give \(a\), \(b\), \(c\). We find
\[\tau(\omega)\Big(\tau_5(\omega)+\tau_5\big(W(\omega)\big)\Big)=\tau^{4}-9\tau^{3}-9\tau-1.\]

In calculating \(\tau_5(\omega)\) itself, we first get the square root of an expression of degree eight in \(\tau\). It must be possible to factor out the square of a quadratic expression, since only a polynomial of degree four may remain under the radical. This turns out to be so. We get the following system of functions for the transformation group:
\[\tau(\omega),\quad \sigma(\omega)=\sqrt{\tau^{4}-10\tau^{3}-13\tau^{2}+10\tau+1}\]
where \(\sigma(\omega)\) is to be positive on the imaginary axis in the polygon \(\mathbf{C}\). The expression for \(\tau_5(\omega)\) in terms of \(\tau\) and \(\sigma\) is then
\[\tau_5(\omega)=\frac{\tau^{4}-9\tau^{3}-9\tau-1+(\tau^{2}-4\tau-1)\sigma}{2\tau}.\tag{17}\]
Substituting this expression for \(\tau_5\) in
\[\EqKey{en-eq-1125-18}j=\frac{(\tau_5^{2}+10\tau_5+5)^{3}}{\tau_5}\tag{18}\]
gives the expression for \(j\) in terms of \(\sigma\) and \(\tau\).

\NFolio{FR3}{451}Since there are two classes for each of \(D=-15\) and \(D=-60\), all ambiguous, the quartic equation
\[\tau^{4}-10\tau^{3}-13\tau^{2}+10\tau+1=0\]
can be split over the rational field into two quadratic equations. These are
\[\tau^{2}+\tau-1=0,\quad \tau^{2}-11\tau-1=0\]
and they are the simplest \emph{resolvent equations of the class equations for \(D=-15\)} and \(D=-60\). The common \Sp{splitting field} of these equations is \((\mathfrak{R}, \sqrt{5})\). Since all the classes are ambiguous, the class field is obtained from it only by adjoining \(i\sqrt{3}\). The calculation gives
\[\begin{aligned} &D=-15, && \tau=\frac{-1\pm\sqrt{5}}{2}, && \tau_5=\pm 5\sqrt{5}\frac{1\mp\sqrt{5}}{2}, \\ &D=-60, && \tau=\left(\frac{1\pm\sqrt{5}}{2}\right)^{5}, && \tau_5=\pm 5\sqrt{5}\left(\frac{1\pm\sqrt{5}}{2}\right)^{5}. \end{aligned}\]
Substituting the first two values of \(\tau_5\) in \Go{en-eq-1125-18}{(18)} confirms the results in \Go{en-eq-1010-13}{(13)} on \Go{en-f-FR3-398}{p. 398} for \(D=-15\). Substituting the last two gives \emph{the class invariants for \(D=-60\)}:
\[j(i\sqrt{15}),\ j\left(\frac{i\sqrt{15}}{3}\right)=\pm 3^{3}\cdot 5\sqrt{5}\left(\frac{1\pm\sqrt{5}}{2}\right)^{10}(2\pm3\sqrt{5})^{3}(7\pm2\sqrt{5})^{3}.\tag{19}\]

3. \(s=21\). The class polygon \(\overline{\mathbf{C}}\) of degree 21 shown in \Go{en-fig-FR3_452.26}{Fig. 26} (\Go{en-f-FR3-452}{p. 452}) is a heptagon bounded by circular arcs, with four right angles, one angle \(\frac{\pi}{3}\), and two angles 0. The sides marked \(s_2\), \(s_3\), \(s_4\), and \(s_5\)\Fn{\(s_4\) joins the points \(\omega=-7\) and \(e_4\).} have the following equations and reflections:
\[\begin{aligned} &(s_2) & \xi^{2}+\eta^{2}+21\xi+105&=0, & \omega'&=\frac{21\overline{\omega}+210}{-2\overline{\omega}-21}, \\ &(s_3) & \xi^{2}+\eta^{2}+16\xi+63&=0, & \omega'&=\frac{8\overline{\omega}+63}{-\overline{\omega}-8}, \\ &(s_4) & \xi^{2}+\eta^{2}+13\xi+42&=0, & \omega'&=\frac{13\overline{\omega}+84}{-2\overline{\omega}-13}, \\ &(s_5) & 4(\xi^{2}+\eta^{2})+42\xi+105&=0, & \omega'&=\frac{21\overline{\omega}+105}{-4\overline{\omega}-21}. \end{aligned}\]
The second and third of these four reflections are already in the group \(\overline{\mathfrak{T}}\). The vertices \(e_1\), \(e_2\), \(e_3\), and \(e_4\) lie respectively at
\[\omega=i\sqrt{21},\quad \frac{-21+i\sqrt{21}}{2},\quad \frac{-42+i\sqrt{21}}{5},\quad \frac{-63+i\sqrt{21}}{10}\]
and give the representative forms \((1, 0, 21)\), \((2, 42, 231)\), \((5, 84, 357)\), \((10, 126, 399)\) for the four classes with \(D=-84\). Of these, \NFolio{FR3}{452}the last three are respectively equivalent to the reduced forms \((2, 2, 11)\), \((5, 4, 5)\), \((3, 0, 7)\). All four classes are ambiguous, since the four points \(e\) lie on circles of symmetry of the transformation group and hence on circles of symmetry of the original modular group. The point \(e_5\) is the fixed point of a substitution of period 3 already in \(\mathfrak{T}\). The point and the substitution are given by
\[\omega=\frac{-9+i\sqrt{3}}{2},\quad \omega'=\frac{5\omega+21}{-\omega-4}.\]
The dotted circle in the figure running from the vertex \(e_5\) to the point \(e_6\) is a circle of symmetry of \(\overline{\mathbf{C}}\). The circle and reflection are given by
\[3(\xi^{2}+\eta^{2})+42\xi+126=0,\quad \omega'=\frac{21\overline{\omega}+126}{-3\overline{\omega}-21}.\]
The ``DB'' of the extended group is a pentagon bounded by circular arcs with three right angles, one angle \(\frac{\pi}{6}\), and one angle 0. The extended group contains the substitution of period 2 with fixed point \(e_6\). The point and the substitution, which we will denote by \(V\), are given by
\[(e_6),\quad \omega=-9+i\sqrt{3};\quad (V),\quad \omega'=\frac{9\omega+84}{-\omega-9}.\]
This is the substitution \(W\) of degree three transformed to \((\omega+9)\).

\Figs{\OneFig{FR3_452.26}{26}}
To treat degree 21 algebraically, we write the substitutions \(V\) and \(W\) homogeneously with determinant \(-1\):
\[\begin{aligned} &(V) & i\sqrt{3}\omega_1'&=9\omega_1+84\omega_2, & i\sqrt{3}\omega_2'&=-\omega_1-9\omega_2, \\ &(W) & \omega_1'&=i\sqrt{21}\omega_2, & \omega_2'&=\frac{\omega_1}{i\sqrt{21}}. \end{aligned}\]
\NFolio{FR3}{453}The modular forms \(\Delta_1\), \(\Delta_3\), \(\Delta_7\), \(\Delta_{21}\) then transform as follows:
\[\begin{aligned} &(V) && \Delta_1'=3^{-6}\Delta_3, && \Delta_3'=3^{6}\cdot\Delta_1, && \Delta_7'=3^{-6}\Delta_{21}, && \Delta_{21}'=3^{6}\Delta_7, \\ &(W) && \Delta_1'=21^{-6}\Delta_{21}, && \Delta_3'=3^{6}\cdot 7^{-6}\Delta_7, && \Delta_7'=3^{-6}\cdot 7^{6}\Delta_3, && \Delta_{21}'=21^{6}\Delta_1. \end{aligned}\]
From this we see that the quotient of the two products \(\Delta_3\Delta_7\), \(\Delta_1\Delta_{21}\) is invariant under \(W\). In \(\mathbf{C}\) the quotient can vanish or become infinite only at \(i\infty\) or at the cusp cycle \(\pm 7\). Since it has a pole of \(12\)th order at the first (as the initial term of the series shows), it has a zero of the same order at the cycle \(\pm 7\). Thus the quotient is the \(12\)th power of a univalent function \(\tau(\omega)\) of the group \(\mathfrak{C}\), which we define more precisely by
\[\tau(\omega)=\sqrt[12]{\frac{\Delta_3\Delta_7}{\Delta_1\Delta_{21}}}=q^{-\frac{2}{21}}(1+2q^{\frac{2}{21}}+5q^{\frac{4}{21}}+8q^{\frac{6}{21}}+16q^{\frac{8}{21}}+26q^{\frac{10}{21}}+\cdots).\]
Under \(V\), \(\tau^{12}\) goes into its reciprocal, so \(\tau\) itself goes into \(\tau^{-1}\) up to a multiplicative twelfth root of unity. By the symmetry principle, however, \(\tau(\omega)\) is real along the boundary of the heptagon \(\overline{\mathbf{C}}\) and negative at \(e_6\). Thus \(V\) also carries \(\tau(\omega)\) into its reciprocal, and we have the values \(\tau=-1\) and \(+1\) at \(e_6\) and \(e_5\):
\[\tau\big(V(\omega)\big)=\frac{1}{\tau(\omega)},\quad \tau(-9+i\sqrt{3})=-1,\quad \tau\left(\frac{-9+i\sqrt{3}}{2}\right)=+1.\]

From the function
\[\tau_7(\omega)=\sqrt[6]{\frac{\Delta_7}{\Delta_1}}=q^{-\frac{2}{7}}(1-4q^{\frac{2}{7}}+2q^{\frac{4}{7}}+8q^{\frac{6}{7}}-5q^{\frac{8}{7}}-\cdots)\]
we form the sum
\[\tau_7(\omega)+\tau_7\big(W(\omega)\big)=\sqrt[6]{\frac{\Delta_7}{\Delta_1}}+49\sqrt[6]{\frac{\Delta_3}{\Delta_{21}}}\]
which belongs to the class group. We see at once that under \(V\) this sum behaves as follows:
\[(V)\quad \sqrt[6]{\frac{\Delta_7'}{\Delta_1'}}+49\sqrt[6]{\frac{\Delta_3'}{\Delta_{21}'}}=\frac{1}{\tau^{2}}\left(\sqrt[6]{\frac{\Delta_7}{\Delta_1}}+49\sqrt[6]{\frac{\Delta_3}{\Delta_{21}}}\right).\]
It follows that the sum has a third-order pole at the cusp \(i\infty\) of \(\mathbf{C}\) and a first-order pole at the cycle \(\pm 7\). The product of this sum with \(\tau(\omega)\) is therefore a polynomial of degree four in \(\tau\). From the action of \(V\) just recorded, we can read off its form:
\[\tau(\omega)\Big(\tau_7(\omega)+\tau_7\big(W(\omega)\big)\Big)=a\tau^{4}+b\tau^{3}+c\tau^{2}+b\tau+a.\]
Three terms of the series suffice to determine \(a\), \(b\), \(c\). We find
\[\tau(\omega)\Big(\tau_7(\omega)+\tau_7\big(W(\omega)\big)\Big)=\tau^{4}-6\tau^{3}-3\tau^{2}-6\tau+1.\]

\NFolio{FR3}{454}We can check this result by bringing in the equation
\[\tau_7(\omega)\tau_7\big(W(\omega)\big)=49\tau(\omega)^{2}\]
and calculating the function \(\tau_7\) itself. Under the square root we get a function of degree eight that must split over the rational field into the product of an irreducible function of degree four and the square of a function of degree two. The square root of the irreducible function of degree four gives the second function \(\sigma(\omega)\) for \(\mathfrak{T}\). The calculation confirms this. We find the following system of functions for \(\mathfrak{T}\):
\[\tau(\omega),\quad \sigma(\omega)=\sqrt{\tau^{4}-6\tau^{3}-17\tau^{2}-6\tau+1}\tag{20}\]
where \(\sigma(\omega)\) is to be positive on the imaginary axis in the polygon \(\mathbf{C}\). For \(\tau_7\) we find
\[\tau_7(\omega)=\frac{\tau^{4}-6\tau^{3}-3\tau^{2}-6\tau+1+(\tau^{2}-3\tau+1)\sigma}{2\tau}\tag{21}\]
which can also be written as
\[\tau_7(\omega)=\frac{(\tau^{2}-3\tau+1+\sigma)^{2}}{4\tau}.\tag{22}\]
The relation between \(\tau_7\) and \(j\) was already given in \Go{en-eq-1117-15}{(15)} on \Go{en-f-FR3-446}{p. 446}.

For \emph{the discriminant \(D=-84\)} we now have in
\[\tau^{4}-6\tau^{3}-17\tau^{2}-6\tau+1=0\]
a particularly simple \emph{resolvent equation of the class equation}. Since each of the four classes of forms makes up a separate genus, this equation must split into two quadratic equations both on adjoining \(\sqrt{3}\) and on adjoining \(\sqrt{7}\) (cf. the general theorems on \Go{en-f-FR3-385}{p. 385}). This is confirmed at once. The factorizations are
\[\begin{aligned} &\big(\tau^{2}-(3+2\sqrt{3})\tau-(7+4\sqrt{3})\big)\big(\tau^{2}-(3-2\sqrt{3})\tau-(7-4\sqrt{3})\big)=0, \\ &\big(\tau^{2}-(3+2\sqrt{7})\tau+1\big)\big(\tau^{2}-(3-2\sqrt{7})\tau+1\big)=0. \end{aligned}\]
The four roots \(\tau\) themselves are
\[\begin{aligned} \tau(i\sqrt{21}),\ \tau\left(\frac{-63+i\sqrt{21}}{10}\right)&=\frac{1}{2}(3\pm 2\sqrt{3}+2\sqrt{7}\pm\sqrt{21}), \\ \tau\left(\frac{-21+i\sqrt{21}}{2}\right),\ \tau\left(\frac{-42+i\sqrt{21}}{5}\right)&=\frac{1}{2}(3\pm 2\sqrt{3}-2\sqrt{7}\mp\sqrt{21}). \end{aligned}\]
Since \(\sigma=0\), we calculate the corresponding values of \(\tau_7\) from
\[\tau_7=\frac{1}{4}\tau\left(\tau+\frac{1}{\tau}-3\right)^{2}\]
and find, respectively,
\[\begin{aligned} \tau_7&=\tfrac{1}{8}(3\pm 2\sqrt{3}+2\sqrt{7}\pm\sqrt{21})(3+4\sqrt{7})^{2}, \\ \tau_7&=\tfrac{1}{8}(3\pm 2\sqrt{3}-2\sqrt{7}\mp\sqrt{21})(3-4\sqrt{7})^{2}. \end{aligned}\]
Substituting these into \Go{en-eq-1117-15}{(15)} on \Go{en-f-FR3-446}{p. 446} gives the class invariants themselves.

\NFolio{FR3}{455}V. \Sp{Degrees of Transformation} \(s=20\), 24, 32, \Sp{and} 36. These four degrees are easy to deal with and can all be treated on the same principles.

1. \(s=20\). The class polygon \(\overline{\mathbf{C}}\) is shaded in \Go{en-fig-FR3_455.27}{Fig. 27}. As always, attaching its mirror image along the imaginary axis gives the polygon \(\mathbf{C}\). The figure also indicates the portion that completes the transformation polygon \(\mathbf{T}\) with cusps 0, \(\pm 2\), \(\pm 4\), \(\pm 5\), \(\cdots\). The boundary curves of \(\overline{\mathbf{C}}\) are drawn with heavy lines where they belong to this polygon and are circles of symmetry. For the sides \(s_2\), \(s_3\), and \(s_4\) (the last two meet at \(\omega=-5\)) we have the equations and reflections
\[\begin{aligned} &(s_2),\quad \xi^{2}+\eta^{2}+18\xi+80=0, && \omega'=\frac{9\overline{\omega}+80}{-\overline{\omega}-9}, \\ &(s_3),\quad \xi^{2}+\eta^{2}+11\xi+30=0, && \omega'=\frac{11\overline{\omega}+60}{-2\overline{\omega}-11}, \\ &(s_4),\quad \xi^{2}+\eta^{2}+9\xi+20=0, && \omega'=\frac{9\overline{\omega}+40}{-2\overline{\omega}-9}. \end{aligned}\]
All three are already in the transformation group. The vertices \(e_1\), \(e_2\), \(e_2'\), and \(e_3\) lie at
\[\omega=2i\sqrt{5},\quad \frac{\mp 20+2i\sqrt{5}}{3},\quad \frac{-40+2i\sqrt{5}}{9}.\]
respectively. They give the representative forms \((1, 0, 20)\), \((3, \pm 40, 140)\), \((9, 80, 180)\) for the four classes with \(D=-80\). The last three forms are respectively equivalent to the reduced forms \((3, \mp 2, 7)\), \((4, 0, 5)\). The first and fourth classes are ambiguous. The sides of the polygon that meet at \(e_2\) form the circle orthogonal to \(s_2\) and \(s_3\). This is no circle of symmetry of \(\overline{\mathfrak{C}}\), and its two segments, separated by \(e_2\), correspond under a substitution of period 2. The equation of the circle and the substitution are
\[7(\xi^{2}+\eta^{2})+100\xi+340=0,\quad \omega'=\frac{20\omega+140}{-3\omega-20}.\]

\Figs{\OneFig{FR3_455.27}{27}}
\NFolio{FR3}{456}Let the function \(\tau(\omega)\) used for \(s=10\) be called \(\tau_{10}(\omega)\) here and let the present substitution \(W\) carry it into \(\tau_{10}'(\omega)\). Then, by a formula from \Go{en-f-FR3-406}{p. 406},
\[\tau_{10}'(\omega)=\tau_{10}\left(\frac{-20}{\omega}\right)=\frac{5}{\tau_{10}\left(\frac{\omega}{2}\right)}.\]
In \(\mathbf{T}\) the functions \(\tau_{10}\) and \(\tau_{10}'\) are two-valued, and \(W\) interchanges them. Thus \(\tau_{10}\) and \(\tau_{10}'\) are linked by an equation symmetric in them and of second degree in each. The two poles of \(\tau_{10}\) coincide at the cusp \(i\infty\), where \(\tau_{10}'=0\). Hence if we arrange the equation in descending powers of \(\tau_{10}\), the coefficient of the leading term is \(\tau_{10}'^{2}\). The relation therefore has the form
\[\tau_{10}^{2}\tau_{10}'^{2}+a\tau_{10}\tau_{10}'+b(\tau_{10}+\tau_{10}')+c=0.\]
We can also write it as
\[\frac{25\tau_{10}(\omega)^{2}}{\tau_{10}\left(\frac{\omega}{2}\right)^{2}}+\frac{5a\tau_{10}(\omega)}{\tau_{10}\left(\frac{\omega}{2}\right)}+b\tau_{10}(\omega)+\frac{5b}{\tau_{10}\left(\frac{\omega}{2}\right)}+c=0.\]
The formulas for the transformation of degree ten give the initial terms
\[\tau_{10}(\omega)=\frac{1}{2}q^{-\frac{1}{5}},\quad \frac{\tau_{10}(\omega)}{\tau_{10}\left(\frac{\omega}{2}\right)}=q^{-\frac{1}{10}}.\]
The initial term of the left-hand side of the last equation is therefore
\[\left(25+\frac{b}{2}\right)q^{-\frac{1}{5}}\]
and since it must vanish (the equation holds identically in \(\omega\)), we have \(b=-50\). Set \(\omega=10\) and use the previously established values \(\tau_{10}(10)=0\), \(\tau_{10}(5)=-\frac{5}{2}\). Substituting them in the proposed equation gives \(c=2b=-100\). Finally set \(\omega=4\), for which \(\tau_{10}(4)=\tau_{10}(2)=-2\), and we get
\[25+5a-2b-\tfrac{5}{2}b+c=0,\quad a=-30.\]
The relation between \(\tau_{10}\) and \(\tau_{10}'\) is
\[\tau_{10}'^{2}\tau_{10}^{2}-30\tau_{10}'\tau_{10}-50(\tau_{10}'+\tau_{10})-100=0.\]

On a hyperelliptic structure every two-valued function is a linear function of any other. This does not hold on an elliptic structure. We must therefore now look for a two-valued function \(\tau(\omega)\) that is invariant under the substitution \(W\). The functions \(\tau_{10}\) and \(\tau_{10}'\) fail to be invariant. The product of \(\tau_{10}\) and \(\tau_{10}'\) does what we need. We set
\[\tau(\omega)=\tfrac{1}{5}\tau_{10}(\omega)\tau_{10}\left(\frac{-20}{\omega}\right)=\frac{\tau_{10}(\omega)}{\tau_{10}\left(\frac{\omega}{2}\right)}.\]
\NFolio{FR3}{457}From the cusp values of \(\tau_{10}(\omega)\) known from \Go{en-f-FR3-406}{pp. 406} ff., we see that \(\tau(\omega)\) has the following values at the cusp \(i\infty\) and the two cusp cycles \(\mp 10\) and \(\mp 5\) of the class polygon \(\mathbf{C}\):
\[\tau(i\infty)=q^{-\frac{1}{10}},\quad \tau(\mp 10)=0,\quad \tau(\mp 5)=1.\]
Since the pole is of order 1, \(\tau(\omega)\) is a univalent function of \(\mathfrak{C}\). We now calculate the functions \(\tau_{10}\) and \(\tau_{10}'\) from the two equations
\[2(\tau_{10}+\tau_{10}')=\tau^{2}-6\tau-4,\quad \tau_{10}\cdot\tau_{10}'=5\tau.\]
The square root that occurs gives us \(\sigma(\omega)\). Thus
\[\tau(\omega),\quad \sigma(\omega)=\sqrt{\tau^{4}-12\tau^{3}+28\tau^{2}-32\tau+16}\tag{23}\]
is a system of functions of the group \(\mathfrak{T}\), where the root is to be taken positive on the imaginary axis in \(\mathbf{C}\). The expression for \(\tau_{10}(\omega)\) in terms of \(\sigma\) and \(\tau\) is then
\[\tau_{10}(\omega)=\tfrac{1}{4}(\tau^{2}-6\tau-4+\sigma)\tag{24}\]
and inserting it into \Go{en-eq-1035-28}{(28)} on \Go{en-f-FR3-408}{p. 408} gives the expression for \(j(\omega)\) in terms of \(\sigma\) and \(\tau\).

We have thus found the \emph{resolvent equation of the class equation for the discriminant \(D=-80\)}:
\[\tau^{4}-12\tau^{3}+28\tau^{2}-32\tau+16=0.\]
Since we have two ambiguous classes and thus two genera, this equation must split into two quadratic equations after adjoining \(\sqrt{5}\), by \Go{en-f-FR3-385}{p. 385}. These equations are
\[\tau^{2}-2(3\pm\sqrt{5})\tau+2(3\pm\sqrt{5})=0.\]
The four solutions \(\tau\) and the corresponding values \(\tau_{10}\), assigned to their proper classes, are
\[\begin{aligned} &\omega=i\sqrt{20}, && \tau=3+\sqrt{5}+2\sqrt{2+\sqrt{5}}, && \tau_{10}=+\sqrt{5}(1+\sqrt{2+\sqrt{5}}), \\ &\omega=\frac{-40+2i\sqrt{5}}{9}, && \tau=3+\sqrt{5}-2\sqrt{2+\sqrt{5}}, && \tau_{10}=+\sqrt{5}(1-\sqrt{2+\sqrt{5}}), \\ &\omega=\frac{\mp 20+2i\sqrt{5}}{3}, && \tau=3-\sqrt{5}\pm 2i\sqrt{-2+\sqrt{5}}, && \tau_{10}=-\sqrt{5}(1\pm i\sqrt{-2+\sqrt{5}}). \end{aligned}\]
Substituting the four values of \(\tau_{10}\) in \Go{en-eq-1035-28}{(28)} on \Go{en-f-FR3-408}{p. 408} gives the class invariants themselves. Since the classes are not all ambiguous, the class field of degree eight here is the \Sp{splitting field} of the class equation or of its quartic resolvent equation just given. It can be defined as the field \(\big(\mathfrak{R}, \sqrt{2+\sqrt{5}}, i\sqrt{-2+\sqrt{5}}\big)\) and thus contains both \(i\) and \(\sqrt{5}\), and hence also \(\sqrt{-80}\), as it must.

2. \(s=24\). Here there are four classes, all ambiguous, and the class polygon \(\overline{\mathbf{C}}\) is again bounded entirely by circles of symmetry. It is an octagon with four right angles and four angles 0, \NFolio{FR3}{458}as \Go{en-fig-FR3_458.28}{Fig. 28} shows. Here too the figure indicates the portion that completes the transformation polygon. The following will suffice for the sides of the polygon \(\mathbf{C}\)\Fn{The side \(s_4\), unmarked in the figure, joins the points \(\omega=-8\) and \(e_3\).}:
\[\begin{aligned} &(s_2), & \xi^{2}+\eta^{2}+22\xi+120&=0, & \omega'&=\frac{11\overline{\omega}+120}{-\overline{\omega}-11}, \\ &(s_3), & 5(\xi^{2}+\eta^{2})+96\xi+456&=0, & \omega'&=\frac{48\overline{\omega}+456}{-5\overline{\omega}-48}, \\ &(s_4), & \xi^{2}+\eta^{2}+17\xi+72&=0, & \omega'&=\frac{17\overline{\omega}+144}{-2\overline{\omega}-17}, \\ &(s_5), & \xi^{2}+\eta^{2}+14\xi+48&=0, & \omega'&=\frac{7\overline{\omega}+48}{-\overline{\omega}-7}, \\ &(s_6), & \xi^{2}+\eta^{2}+10\xi+24&=0, & \omega'&=\frac{5\overline{\omega}+24}{-\overline{\omega}-5}. \end{aligned}\]
Except for \(s_1\) and \(s_3\), all the sides are already circles of symmetry of the transformation group. The vertices \(e_1\), \(e_2\), \(e_3\), and \(e_4\), located at
\[\omega=2i\sqrt{6},\quad \frac{-72+2i\sqrt{6}}{7},\quad \frac{-96+2i\sqrt{6}}{11},\quad \frac{-24+2i\sqrt{6}}{5}\]
give the representative forms \((1, 0, 24)\), \((7, 144, 744)\), \((11, 192, 840)\), and \((5, 48, 120)\) for the four classes with \(D=-96\). The last three forms are equivalent to the reduced forms \((4, 4, 7)\), \((3, 0, 8)\), \((5, 2, 5)\). It is noteworthy that \(\overline{\mathfrak{C}}\) can be extended by the substitution of period 2 with fixed point \(e_5\). The position of that point and the form of the substitution are
\[\omega=-8+2i\sqrt{2},\quad \omega'=\frac{8\omega+72}{-\omega-8}.\]
This is the substitution \(W\) of degree \(s=8\) transformed to \((\omega+8)\).

\Figs{\OneFig{FR3_458.28}{28}}
The cusp values of the function \(\tau_{12}(\omega)\) are given on \Go{en-f-FR3-423}{p. 423}. There we also find how the substitution \(W\) for \(s=12\) \NFolio{FR3}{459}acts on \(\tau_{12}\). For the present transformation group we have two two-valued functions in
\[\tau_{12}(\omega),\quad \tau_{12}'(\omega)=\tau_{12}\left(\frac{-24}{\omega}\right)=\frac{12}{\tau_{12}\left(\frac{\omega}{2}\right)}.\]
For the relation between \(\tau_{12}(\omega)\) and \(\tau_{12}'(\omega)\) we make exactly the same assumption about its form as for \(\tau_{10}\) and \(\tau_{10}'\). By the last equation this assumption reads
\[144\left(\frac{\tau_{12}(\omega)}{\tau_{12}\left(\frac{\omega}{2}\right)}\right)^{2}+12a\frac{\tau_{12}(\omega)}{\tau_{12}\left(\frac{\omega}{2}\right)}+b\tau_{12}(\omega)+\frac{12b}{\tau_{12}\left(\frac{\omega}{2}\right)}+c=0.\]
Here it is enough to substitute \(\omega=-12\), \(-8\), and \(-6\) in turn to determine \(a\), \(b\), and \(c\). We get the equation
\[\tau_{12}'^{2}\tau_{12}^{2}-72\tau_{12}'\tau_{12}-144(\tau_{12}'+\tau_{12})-288=0.\]
The most suitable univalent function of the class polygon is
\[\tau(\omega)=\frac{1}{12}\tau_{12}(\omega)\tau_{12}\left(\frac{-24}{\omega}\right)=\frac{\tau_{12}(\omega)}{\tau_{12}\left(\frac{\omega}{2}\right)}.\]
For this function we see at once that the cusp values are
\[\tau(i\infty)=q^{-\frac{1}{12}},\quad \tau(\mp 12)=0,\quad \tau(\mp 8)=1,\quad \tau(\mp 6)=2\]
and find
\[\tau\left(\frac{8\omega+72}{-\omega-8}\right)=\frac{\tau(\omega)-2}{\tau(\omega)-1},\quad \tau(\mp 8+2i\sqrt{2})=1\pm i\]
since the substitution applied here interchanges the values \(\tau=\infty\) and \(\tau=1\) as well as the values \(\tau=0\) and \(\tau=2\).

To calculate \(\tau_{12}'\) and \(\tau_{12}\) we now have the equations
\[\tau_{12}'+\tau_{12}=\tau^{2}-6\tau-2,\quad \tau_{12}'\cdot\tau_{12}=12\tau.\]
This gives the system of functions
\[\tau(\omega),\quad \sigma(\omega)=\sqrt{\tau^{4}-12\tau^{3}+32\tau^{2}-24\tau+4}\tag{25}\]
for the transformation group, with the usual convention for the sign of the square root, and the expression
\[\tau_{12}(\omega)=\tfrac{1}{2}(\tau^{2}-6\tau-2+\sigma).\tag{26}\]
for \(\tau_{12}\). The equations for the transformation of degree twelve then also give an expression for \(j(\omega)\) in terms of \(\sigma\) and \(\tau\).

These calculations give a very simple \emph{resolvent equation of the class equation for the discriminant \(D=-96\)}:
\[\tau^{4}-12\tau^{3}+32\tau^{2}-24\tau+4=0.\]
Since each of the four classes forms a genus of its own, the equation splits into two quadratic equations both on adjoining \(\sqrt{2}\) and on adjoining \(\sqrt{3}\), by \Go{en-f-FR3-387}{p. 387}. The first pair is
\[\tau^{2}-2(3\pm\sqrt{2})\tau+2=0\]
\NFolio{FR3}{460}and the second pair is
\[\tau^{2}-2(3\pm\sqrt{3})\tau+2(2\pm\sqrt{3})=0.\]
For the four solutions we find
\[\begin{aligned} &\omega=2i\sqrt{6}, && \tau=3+\sqrt{2}+\sqrt{3}+\sqrt{6}, && \tau_{12}=+3\sqrt{2}+2\sqrt{3}+\sqrt{6}, \\ &\omega=\tfrac{2}{11}(-48+i\sqrt{6}), && \tau=3-\sqrt{2}+\sqrt{3}-\sqrt{6}, && \tau_{12}=-3\sqrt{2}+2\sqrt{3}-\sqrt{6}. \\ &\omega=\tfrac{2}{7}(-36+i\sqrt{6}), && \tau=3+\sqrt{2}-\sqrt{3}-\sqrt{6}, && \tau_{12}=3\sqrt{2}-2\sqrt{3}-\sqrt{6}, \\ &\omega=\tfrac{2}{5}(-12+i\sqrt{6}), && \tau=3-\sqrt{2}-\sqrt{3}+\sqrt{6}, && \tau_{12}=-3\sqrt{2}-2\sqrt{3}+\sqrt{6}. \end{aligned}\]
The \Sp{splitting field} of the class equation is here the real biquadratic field \((\mathfrak{R}, \sqrt{2}, \sqrt{3})\). The class field is obtained from it only by adjoining \(i\).

3. \(s=32\). The class polygon \(\overline{\mathbf{C}}\) shown in \Go{en-fig-FR3_460.29}{Fig. 29} is bounded by five circles of symmetry. Of these, \(s_2\) and \(s_3\) meet at the point \(e_2\) in the figure and are given, with their reflections, by
\[\begin{aligned} &(s_2), & \xi^{2}+\eta^{2}+30\xi+224&=0, & \omega'&=\frac{15\overline{\omega}+224}{-\overline{\omega}-15}, \\ &(s_3), & 7(\xi^{2}+\eta^{2})+192\xi+1312&=0, & \omega'&=\frac{96\overline{\omega}+1312}{-7\overline{\omega}-96} \end{aligned}.\]
The vertices \(e_1\), \(e_2\), \(e_3\), and \(e_3'\), located at
\[\omega=4i\sqrt{2},\quad \frac{-128+4i\sqrt{2}}{9},\quad \frac{\mp 32+4i\sqrt{2}}{3}\]
give the representative forms \((1, 0, 32)\), \((9, 256, 1824)\), \((3, \pm 64, 352)\) for the four classes of forms with \(D=-128\). The last three are equivalent to the reduced forms \((4, 4, 9)\), \((3, \mp 2, 11)\). The last two classes are not ambiguous. The \NFolio{FR3}{461}point \(e_3\) divides the semicircle running from \(-8\) to \(-12\) into two segments, which correspond under the substitution of period 2
\[\omega'=\frac{32\omega+352}{-3\omega-32}.\]
The two sides of the polygon not yet mentioned, which run out from \(-8\) and \(-12\), are the circles of equations
\[\xi^{2}+\eta^{2}+12\xi+32=0,\quad 3(\xi^{2}+\eta^{2})+76\xi+480=0.\]
The first circle goes into the second under the hyperbolic substitution
\[\omega'=\frac{64\omega+416}{-5\omega-32}.\]
The group can be extended four more times, leading finally to the group of the circular-arc triangle with angles \(\frac{\pi}{2}\), \(\frac{\pi}{4}\), 0. The reader can easily work out the reflections used to extend the group.

\Figs{\OneFig{FR3_460.29}{29}}
Details about the function \(\tau_{16}\) are given on \Go{en-f-FR3-424}{p. 424}. We base the algebraic theory of degree 32 on the two functions that are two-valued on the transformation polygon of this degree,
\[\tau_{16}(\omega),\quad \tau_{16}'(\omega)=\tau_{16}\left(\frac{-32}{\omega}\right)=\frac{8}{\tau_{16}\left(\frac{\omega}{2}\right)}.\]
Their algebraic relation has the same assumed form as in the two cases just treated. Here it is enough to substitute the values \(\omega=-16\) and \(\omega=-8\) to calculate \(a\), \(b\), \(c\). We arrive at the equation
\[\tau_{16}'^{2}\tau_{16}^{2}-32\tau_{16}'\tau_{16}-64(\tau_{16}'+\tau_{16})-128=0.\]
For a univalent function of the class group it is convenient to take one eighth of the product of \(\tau_{16}(\omega)\) and \(\tau_{16}'(\omega)\). The expressions for \(\tau_{16}\) and \(\tau_{16}'\) in terms of this univalent function \(\tau(\omega)\) are then calculated from the two equations
\[\tau_{16}'+\tau_{16}=\tau^{2}-4\tau-2,\quad \tau_{16}'\cdot\tau_{16}=8\tau.\]
In the usual way we arrive at the two functions for the transformation group,
\[\tau(\omega),\quad \sigma(\omega)=\sqrt{\tau^{4}-8\tau^{3}+12\tau^{2}-16\tau+4}\tag{27}\]
where the square root is again taken positive on the imaginary \(\omega\)-axis in the polygon \(\mathbf{C}\). For \(\tau_{16}\) we then get
\[\tau_{16}(\omega)=\tfrac{1}{2}(\tau^{2}-4\tau-2+\sigma).\tag{28}\]

These calculations give the \emph{resolvent equation of the class equation for the discriminant \(D=-128\)}:
\[\tau^{4}-8\tau^{3}+12\tau^{2}-16\tau+4=0.\]
On adjoining \(\sqrt{2}\) it must split into two quadratic equations corresponding to the two genera. We indeed find
\[\tau^{2}-2(2\pm\sqrt{2})\tau+2=0.\]
\NFolio{FR3}{462}The four solutions \(\tau\) are
\[\begin{aligned} \tau(4i\sqrt{2})&=2+\sqrt{2}+2\sqrt{1+\sqrt{2}}, \\ \tau\left(\frac{-128+4i\sqrt{2}}{9}\right)&=2+\sqrt{2}-2\sqrt{1+\sqrt{2}}, \\ \tau\left(\frac{\mp 32+4i\sqrt{2}}{3}\right)&=2-\sqrt{2}\pm 2i\sqrt{-1+\sqrt{2}}. \end{aligned}\]
Here the class field is the \Sp{splitting field} of the class equation. We can define it as the degree-eight field \((\mathfrak{R}, \sqrt{1+\sqrt{2}}, i)\). The values of \(\tau_{16}\) corresponding to the values of \(\tau\) are
\[2\sqrt{2}\big(1\pm\sqrt{1+\sqrt{2}}\big),\quad -2\sqrt{2}\big(1\pm i\sqrt{-1+\sqrt{2}}\big).\]
The class invariants themselves follow from these by formulas \Go{en-eq-1069-47}{(47)} on \Go{en-f-FR3-424}{p. 424} and \Go{en-eq-1061-43}{(43)} on \Go{en-f-FR3-421}{p. 421}.

4. \(s=36\). The circles of symmetry \(s_2\), \(s_3\)\Fn{\(s_3\) is the arc joining the points \(\omega=-9\) and \(e_2\) in the figure.}, \(s_4\) of the class polygon \(\overline{\mathbf{C}}\) of this degree shown in \Go{en-fig-FR3_462.30}{Fig. 30} are given, along with their reflections, by
\[\begin{aligned} &(s_2), & \xi^{2}+\eta^{2}+34\xi+288&=0, & \omega'&=\frac{17\overline{\omega}+288}{-\overline{\omega}-17}, \\ &(s_3), & \xi^{2}+\eta^{2}+17\xi+72&=0, & \omega'&=\frac{17\overline{\omega}+144}{-2\overline{\omega}-17}, \\ &(s_4), & 5(\xi^{2}+\eta^{2})+72\xi+252&=0, & \omega'&=\frac{36\overline{\omega}+252}{-5\overline{\omega}-36}. \end{aligned}\]
The first two already belong to the transformation group. The vertices \(e_1\), \(e_2\), \(e_3\), \(e_3'\), located at
\[\omega=6i,\quad \frac{-108+6i}{13},\quad \frac{\mp 72+6i}{5}\]
\NFolio{FR3}{463}give the principal form \((1, 0, 36)\) and the forms \((13, 216, 900)\) and \((5, \pm 144, 1044)\) as representatives of the four classes with \(D=-144\). The last three are respectively equivalent to the reduced forms \((4, 0, 9)\) and \((5, \pm 4, 8)\). The point \(e_3\) lies on the side with equation
\[\xi^{2}+\eta^{2}+27\xi+180=0\]
whose two segments correspond under the substitution
\[\omega'=\frac{72\omega+1044}{-5\omega-72}.\]
The two remaining sides of \(\overline{\mathbf{C}}\) have the equations
\[\xi^{2}+\eta^{2}+31\xi+240=0,\quad \xi^{2}+\eta^{2}+21\xi+108=0.\]
The first goes into the second under the hyperbolic substitution
\[\omega'=\frac{72\omega+1116}{-7\omega-108}.\]

\Figs{\OneFig{FR3_462.30}{30}}
We can work out the algebraic theory as before. The cusp values of \(\tau_{18}(\omega)\) are on \Go{en-f-FR3-426}{p. 426}, where the behavior of this function under the substitution \(W\) of degree 18 is given as well. We calculate the unknown coefficients \(a\), \(b\), \(c\) in the assumed expression by substituting the three particular values \(\omega=-18\), \(-12\), and \(-6\). We find the relation between \(\tau_{18}'(\omega)\) and \(\tau_{18}(\omega)\) to be
\[\tau_{18}'^{2}\tau_{18}^{2}-24\tau_{18}'\tau_{18}-36(\tau_{18}'+\tau_{18})-72=0.\]
Here it is convenient to use one sixth of the product \(\tau_{18}'\cdot\tau_{18}\) as the univalent function of the class polygon. Then \(\tau_{18}'\) and \(\tau_{18}\) are calculated from the two equations
\[\tau_{18}'+\tau_{18}=\tau^{2}-4\tau-2,\quad \tau_{18}'\cdot\tau_{18}=6\tau.\]
This gives the system of functions for the transformation group
\[\tau(\omega),\quad \sigma(\omega)=\sqrt{\tau^{4}-8\tau^{3}+12\tau^{2}-8\tau+4}\tag{29}\]
with the usual convention for the sign of the root. The expression for \(\tau_{18}(\omega)\) in terms of \(\sigma(\omega)\) and \(\tau(\omega)\) is then
\[\tau_{18}(\omega)=\tfrac{1}{2}(\tau^{2}-4\tau-2+\sigma).\tag{30}\]

We have the following \emph{resolvent equation of the class equation for the discriminant \(D=-144\)}:
\[\tau^{4}-8\tau^{3}+12\tau^{2}-8\tau+4=0.\]
Since there are two genera, the general theorems on \Go{en-f-FR3-387}{p. 387} imply that the equation must split into two quadratic equations on adjoining \(\sqrt{3}\). We find them at once:
\[\tau^{2}-2(2\pm\sqrt{3})\tau+2(2\pm\sqrt{3})=0.\]
\NFolio{FR3}{464}The four solutions \(\tau\) and the corresponding values \(\tau_{18}\), assigned to their proper classes, are
\[\begin{aligned} &\omega=6i, && \tau=2+\sqrt{3}+\sqrt{3+2\sqrt{3}}, && \tau_{18}=\sqrt{3}\big(1+\sqrt{3+2\sqrt{3}}\big), \\ &\omega=\frac{-108+6i}{13}, && \tau=2+\sqrt{3}-\sqrt{3+2\sqrt{3}}, && \tau_{18}=\sqrt{3}\big(1-\sqrt{3+2\sqrt{3}}\big), \\ &\omega=\frac{\mp 72+6i}{5}, && \tau=2-\sqrt{3}\pm i\sqrt{-3+2\sqrt{3}}, && \tau_{18}=-\sqrt{3}\big(1\pm i\sqrt{-3+2\sqrt{3}}\big). \end{aligned}\]
The formulas for degrees of transformation 18 and 6 again let us calculate the class invariants themselves, of course. The class field of degree eight can be defined as the field \(\big(\mathfrak{R}, \sqrt{3+2\sqrt{3}}, i\big)\).

VI. \Sp{Degree of Transformation} \(s=27\). \Go{en-fig-FR3_464.31}{Fig. 31} shows the class polygon of this degree. The circle \(s_1\) has radius \(3\sqrt{3}\) and \(s_2\) has radius \(\frac{1}{2}3\sqrt{3}\). The corresponding reflections are
\[\omega'=\frac{27}{\overline{\omega}},\quad \omega'=\frac{27\overline{\omega}+351}{-2\overline{\omega}-27}.\]
The vertices \(e_1\), \(e_2\), \(e_3\), and \(e_3'\) lie respectively at
\[\omega=3i\sqrt{3},\quad \frac{-27+3i\sqrt{3}}{2},\quad \frac{\mp 27+3i\sqrt{3}}{4}.\]
The vertex \(e_2\) gives the representative form \((1, 27, 189)\) for the one class with \(D=-27\), which is equivalent to \((1, 1, 7)\). To \(e_1\), \(e_3\), and \(e_3'\) belong the forms \((1, 0, 27)\), \((4, \pm 54, 189)\) of the three classes with \(D=-108\), the last two of which have reduced forms \((4, \mp 2, 7)\). The three vertices \(\varepsilon_1\), \(\varepsilon_2\), \(\varepsilon_3\) lie respectively at
\[\omega=\frac{-54+3i\sqrt{39}}{11},\quad \frac{-14391+123i\sqrt{39}}{1312},\quad \frac{-297+3i\sqrt{39}}{41}.\]
The circle joining the vertices \(\varepsilon_1\) and \(\varepsilon_3\) and passing through \(e_3\) has equation
\[\xi^{2}+\eta^{2}+11\xi+27=0.\]
\NFolio{FR3}{465}Its two segments, separated by \(e_3\), correspond under the elliptic substitution of period 2
\[\omega'=\frac{27\omega+189}{-4\omega-27}.\]
Of the two sides meeting at \(\omega=-9\), the one on the left goes into the one on the right under the parabolic substitution
\[\omega'=\frac{8\omega+81}{-\omega-10}.\]

\Figs{\OneFig{FR3_464.31}{31}}
We base the algebraic theory of the \(27\)th degree on the relation between the two functions \(\tau_3\) and \(\tau_9\) given on \Go{en-f-FR3-404}{p. 404},
\[\EqKey{en-eq-1154-31}\frac{1}{\tau_3(\omega)}=\tau_9(\omega)\big(\tau_9(\omega)^{2}+3\tau_9(\omega)+3\big)\tag{31}\]
and recall how these functions behave under the substitutions \(W\) of degrees 3 and 9 (cf. \Go{en-f-FR3-395}{pp. 395} and 404). Let \(\tau_9'(\omega)\) denote the function resulting from \(\tau_9(\omega)\) under the substitution \(W\) of degree 27. If we first apply the substitution \(W\) for \(s=9\) to \Go{en-eq-1154-31}{(31)}, we get
\[\tau_3\left(\frac{\omega}{3}\right)=\frac{9}{\tau_9(\omega)^{3}}\big(\tau_9(\omega)^{2}+3\tau_9(\omega)+3\big)\]
and from this by the substitution \(W\) of degree 27 we get
\[\frac{1}{\tau_3\left(\frac{\omega}{3}\right)}=\frac{9}{\tau_9'(\omega)^{3}}\big(\tau_9'(\omega)^{2}+3\tau_9'(\omega)+3\big).\]
Hence \(\tau_9'(\omega)\) and \(\tau_9(\omega)\) are related by
\[\tau_9'^{3}\tau_9^{3}=81(\tau_9'^{2}+3\tau_9'+3)(\tau_9^{2}+3\tau_9+3).\]
This relation is readily put in the form
\[\left(\frac{\tau_9'(\tau_9+3)}{\tau_9'+3}\right)^{3}=9(\tau_9^{2}+3\tau_9+3).\]
Thus we find in
\[v(\omega)=\frac{\tau_9'(\tau_9+3)}{\tau_9'+3}=\sqrt[3]{9(\tau_9^{2}+3\tau_9+3)}\]
a function of the transformation group linked to \(\tau_9\) by the relation
\[9(\tau_9^{2}+3\tau_9+3)=v^{3}\text{ or }\big(6(\tau_9+\tfrac{3}{2})\big)^{2}=4v^{3}-27.\]
We recognize \(v(\omega)\) as a two-valued function of the transformation polygon, while \(\tau_9\) is three-valued.

We must now replace these functions by a pair of which one is invariant under \(W\) and the other changes sign. For this purpose we take \(v'(\omega)\) to be the function obtained by applying \(W\) to \(v(\omega)\):
\[v'(\omega)=\frac{\tau_9(\tau_9'+3)}{\tau_9+3}.\]
\NFolio{FR3}{466}We then have
\[v'=\frac{3\tau_9}{\tau_9-v+3},\quad \tau_9'=\frac{3v}{\tau_9-v+3}\]
and get in
\[\tau(\omega)=\frac{v-3}{\tau_9+3}\]
a function invariant under \(W\). By eliminating \(v\), we find the relation between \(\tau_9\) and \(\tau\):
\[\tau_9^{3}\tau^{3}+9\tau_9^{2}(\tau^{3}+\tau^{2}-1)+27\tau_9(\tau^{3}+2\tau^{2}+\tau-1)+27(\tau^{3}+3\tau^{2}+3\tau)=0.\]
This equation is reducible, since we can take out the factor \((\tau_9+3)\). The remaining relation is
\[\tau_9^{2}\tau^{3}+3\tau_9(2\tau^{3}+3\tau^{2}-3)+9(\tau^{3}+3\tau^{2}+3\tau)=0.\]
Solving for \(\tau_9\) brings in the square root of a polynomial of degree four in \(\tau\), which we introduce here as the function \(\sigma(\omega)\). The system of functions we get for the transformation group is
\[\tau(\omega),\quad \sigma(\omega)=\sqrt{\tau^{4}+4\tau^{3}+6\tau^{2}-3}\tag{32}\]
where \(\sigma(\omega)\) changes sign under \(W\). For \(\tau_9\), on the other hand, we find the following expression in terms of \(\sigma\) and \(\tau\):
\[\tau_9(\omega)=\frac{-3(2\tau^{3}+3\tau^{2}-3)+3i\sqrt{3}\sigma}{2\tau^{3}}.\tag{33}\]

The polynomial of degree four under the radical must be reducible over the rational field, corresponding to the one class with \(D=-27\) and the three classes with \(D=-108\), and split into a linear equation and an irreducible equation of degree three. These are
\[\tau+1=0,\quad \tau^{3}+3\tau^{2}+3\tau-3=0.\]
Using the formulas for the transformations of the \(9\)th and \(3\)rd degrees, we calculate from the first equation, for \(D=-27\),
\[\tau=-1,\quad \tau_9=-3,\quad \tau_3=-\tfrac{1}{9},\quad j\left(\frac{-1+3i\sqrt{3}}{2}\right)=-2^{15}\cdot 3\cdot 5^{3}\]
which confirms formula \Go{en-eq-1023-21}{(21)} on \Go{en-f-FR3-403}{p. 403}. The three roots of the cubic equation, with the corresponding values \(\tau_9\), are
\[\begin{aligned} &\omega=3i\sqrt{3}, && \tau=-1+\sqrt[3]{4}, && \tau_9=3(1+\sqrt[3]{2}+\sqrt[3]{4}), \\ &\omega=\frac{\pm 27+3i\sqrt{3}}{4}, && \tau=-1+\sqrt[3]{4}\cdot\varrho^{\pm 1}, && \tau_9=3(1+\sqrt[3]{2}\varrho^{\mp 1}+\sqrt[3]{4}\varrho^{\pm 1}), \end{aligned}\]
where \(\varrho=\frac{-1+i\sqrt{3}}{2}\). Through \(\tau_3\) we get from these the class invariants \(j(3i\sqrt{3})\), \(j\left(\frac{\pm 1+3i\sqrt{3}}{4}\right)\). The \emph{class field of degree six for the discriminant \(D=-108\)} is therefore \((\mathfrak{R}, \sqrt[3]{2}, i\sqrt{3})\).

\NFolio{FR3}{467}VII. \Sp{Degree of Transformation} \(s=49\). \Go{en-fig-FR3_467.32}{Fig. 32} shows the class polygon for degree \(s=49\). The sides marked \(s_2\), \(s_3\)\Fn{\(s_3\) joins the point \(\omega=-21\) to the vertex \(e_4\).}, \(s_4\), \(s_5\), and \(s_6\) have the equations and reflections
\[\begin{aligned} &(s_2), & \xi^{2}+\eta^{2}+49\xi+588&=0, & \omega'&=\frac{49\overline{\omega}+1176}{-2\overline{\omega}-49}, \\ &(s_3), & 5(\xi^{2}+\eta^{2})+196\xi+1911&=0, & \omega'&=\frac{98\overline{\omega}+1911}{-5\overline{\omega}-98}, \\ &(s_4), & 3(\xi^{2}+\eta^{2})+98\xi+784&=0, & \omega'&=\frac{49\overline{\omega}+784}{-3\overline{\omega}-49}, \\ &(s_5), & 2(\xi^{2}+\eta^{2})+49\xi+294&=0, & \omega'&=\frac{49\overline{\omega}+588}{-4\overline{\omega}-49}, \\ &(s_6), & 3(\xi^{2}+\eta^{2})+49\xi+196&=0, & \omega'&=\frac{49\overline{\omega}+392}{-6\overline{\omega}-49}. \end{aligned}\]
The vertices \(e_1\), \(e_2\), \(e_3\), and \(e_3'\) lie at
\[\omega=7i,\quad \frac{-49+7i}{2},\quad \frac{-49+7i}{5},\quad \frac{49+7i}{5}.\]
The vertices \(e_2\) and \(e_3\) are the fixed points of the substitutions
\[\omega'=\frac{49\omega+1225}{-2\omega-49},\quad \omega'=\frac{49\omega+490}{-5\omega-49}.\]
Like all the reflections just mentioned, these first occur in the class group. The four vertices \(e_1\), \(e_2\), \(e_3\), and \(e_3'\) give the representative forms \((1, 0, 49)\), \((2, 98, 1225)\), \((5, \pm 98, 490)\) for the four classes of discriminant \(D=-196\). The last three are equivalent to the reduced forms \((2, 2, 25)\), \((5, \mp 2, 10)\). The second elliptic substitution of period 2 pairs the two segments of the circle on the boundary of \(\overline{\mathbf{C}}\) with equation
\[\xi^{2}+\eta^{2}+20\xi+98=0.\]
\NFolio{FR3}{468}Finally, the vertex \(e_4\) is the fixed point of a substitution of period \(3\) already in \(\mathfrak{T}\). The vertex and substitution are
\[\omega=\frac{-37+i\sqrt{3}}{2},\quad \omega'=\frac{18\omega+343}{-\omega-19}.\]

\Figs{\OneFig{FR3_467.32}{32}}
It is convenient to base the algebraic theory of degree \(49\) on the function \(\tau_7(\omega)\). We build the transformation polygon \(\mathbf{T}\) by placing seven polygons for \(s=7\) side by side (cf. \Go{en-fig-FR3_307.3}{Fig. 3}, \Go{en-f-FR3-307}{p. 307}). Besides the cusp \(i\infty\), \(\mathbf{T}\) has seven further cusps at \(\omega=0\), \(\pm 7\), \(\pm 14\), \(\pm 21\). The two sides issuing from each cusp correspond to one another. The substitutions relating them are
\[\omega'=\frac{(\nu-1)\omega+\nu^{2}}{-\omega-(\nu+1)},\quad \nu=0,\pm 7,\pm 14,\pm 21\]
and all belong to the transformation group. Now recall how the substitution \(W\) for \(s=7\) acts on \(\tau_7(\omega)\) (cf. \Go{en-f-FR3-403}{p. 403}), and form, alongside \(\tau_7(\omega)\), the function
\[\tau_7'(\omega)=\tau_7\left(\frac{-49}{\omega}\right)=\frac{49}{\tau_7\left(\frac{\omega}{7}\right)}.\]
By \Go{en-f-FR3-402}{p. 402}, the function \(\tau_7(\omega)\) has a pole of \(7\)th order at the cusp \(i\infty\) of \(\mathbf{T}\) and a first-order zero at each of the seven lower cusps. The present substitution \(W\) carries \(\mathbf{T}\) into itself, interchanging the cusps \(i\infty\) and \(0\) and permuting the six remaining cusps \(\pm 7\), \(\pm 14\), \(\pm 21\) in a way that is easy to specify. We thus find that \(\tau_7'(\omega)\) has a first-order zero at the cusp \(i\infty\), a seventh-order pole at \(\omega=0\), and a first-order zero at each of \(\omega=\pm 7\), \(\pm 14\), \(\pm 21\). Thus the quotient of \(\tau_7(\omega)\) and \(\tau_7'(\omega)\) is an eight-valued function on \(\mathbf{T}\) with a pole of order eight at the cusp \(i\infty\) and a zero of the same order at \(\omega=0\). The eighth root of this quotient is no longer a function of the polygon \(\mathbf{T}\). If it were, it would be \emph{uni}valent on the corresponding \Sp{Riemann} surface of genus \(1\). The fourth root of that quotient, however, can be shown to be a single-valued function of the transformation group. In fact,
\[v(\omega)=\sqrt{7}\sqrt[4]{\frac{\tau_7(\omega)}{\tau_7'(\omega)}}=\sqrt[4]{\tau_7(\omega)\tau_7\left(\frac{\omega}{7}\right)}\]
gives a two-valued function of \(\mathbf{T}\) with a second-order pole at the cusp \(i\infty\) and a zero of the same order at the cusp \(\omega=0\).

\NFolio{FR3}{469}It is very easy to express the function \(\tau_7(\omega)\) in terms of the modular form \(\Delta(\omega_1,\omega_2)\). Using \(\Delta_s(\omega_1,\omega_2)\) in the sense of \Go{en-f-FR3-444}{p. 444} and the polygon \(\mathbf{T}\) for \(s=7\), we find
\[\tau_7(\omega)=\sqrt[6]{\frac{\Delta_7}{\Delta_1}}=q^{-\frac{2}{7}}(1-q^{\frac{2}{7}}-q^{\frac{4}{7}}+q^{\frac{10}{7}}+q^{\frac{14}{7}}-q^{\frac{24}{7}}-\cdots)^{4}.\]
From this we get at once the series for \(v\),
\[v(\omega)=\sqrt[24]{\frac{\Delta_{49}}{\Delta_1}}=q^{-\frac{4}{49}}(1-q^{\frac{2}{49}}-q^{\frac{4}{49}}+q^{\frac{10}{49}}+q^{\frac{14}{49}}-\cdots).\]
There is now an algebraic relation between the two-valued function \(v(\omega)\) and the seven-valued function \(\tau_7(\omega)\). It is of degree two in \(\tau_7\) and degree seven in \(v\). If we arrange the equation in descending powers of \(\tau_7\), we take the coefficient of \(\tau_7^{2}\) to be \(1\), since the seven poles of \(\tau_7\) coincide at \(\omega=i\infty\), hence at \(v=\infty\). We are led to the form
\[\tau_7^{2}+f(v)\tau_7+g(v)=0.\]
Here \(f\) and \(g\) are polynomials of degree at most seven with vanishing constant terms, since the two zeros of \(v\) coincide at \(\omega=0\) and hence at \(\tau_7=0\). We see at once that the substitution \(W\) acts as follows:
\[\EqKey{en-eq-1160-34}\tau_7'=\frac{49\tau_7}{v^{4}},\quad v'=\frac{7}{v}.\tag{34}\]
This gives the functional equations for \(f\) and \(g\):
\[v^{4}f\left(\frac{7}{v}\right)=7^{2}f(v),\quad v^{8}g\left(\frac{7}{v}\right)=7^{4}g(v).\]
Thus \(f(v)\) is of degree three and \(g(v)\) of degree seven, giving the more precise form
\[\tau_7^{2}+(\alpha v^{3}+\beta v^{2}+7\alpha v)\tau_7+(av^{7}+bv^{6}+cv^{5}+dv^{4}+7cv^{3}+7^{2}bv^{2}+7^{3}av)=0.\]
The six unknown coefficients are easily determined from the series above. The algebraic equation relating \(\tau_7(\omega)\) and \(v(\omega)\) is
\[\EqKey{en-eq-1160-35}\tau_7^{2}-7(v^{3}+5v^{2}+7v)\tau_7-(v^{7}+7v^{6}+3\cdot 7v^{5}+7^{2}v^{4}+3\cdot 7^{2}v^{3}+7^{3}v^{2}+7^{3}v)=0.\tag{35}\]

We now arrive very easily at the simplest functions of the transformation polygon. By \Go{en-eq-1160-34}{(34)} we have in
\[\overline{\tau}_7=\frac{\tau_7}{7v^{2}},\quad \overline{v}=\frac{1}{7}\left(v+\frac{7}{v}\right)\]
two functions of the class group. The first is three-valued, with a third-order pole at \(\omega=i\infty\), and the second is two-valued, with a second-order pole at the same place. By \Go{en-eq-1160-35}{(35)} the relation between \(\overline{\tau}_7\) and \(\overline{v}\) is
\[\overline{\tau}_7^{2}-(7\overline{v}+5)\overline{\tau}_7-(7\overline{v}^{3}+7\overline{v}^{2}-1)=0\]
\NFolio{FR3}{470}which can also be written as
\[(\overline{\tau}_7+1)^{2}-7(\overline{\tau}_7+1)(\overline{v}+1)=7(\overline{v}-1)(\overline{v}+1)^{2}.\]
If we now define a further function \(\tau(\omega)\) of the class polygon by
\[\tau(\omega)=\frac{\overline{\tau}_7+1}{\overline{v}+1}\]
we get the following expressions for \(\overline{\tau}_7\) and \(\overline{v}\) in terms of \(\tau\):
\[7\overline{\tau}_7=\tau^{3}-7\tau^{2}+14\tau-7,\quad 7\overline{v}=\tau^{2}-7\tau+7.\]
Now \(\tau(\omega)\) has a simple pole at the cusp \(i\infty\) of the polygon \(\mathbf{C}\), and the last equation shows that there are no other poles in \(\mathbf{C}\). Thus \(\tau(\omega)\) is a univalent function of the class polygon with a pole at the cusp \(i\infty\), specified more precisely by its initial term \(q^{-\frac{2}{49}}\).

This function is related to \(v\) by the equation
\[v^{2}-(\tau^{2}-7\tau+7)v+7=0.\]
Solving this equation for \(v\) gives the square root that we take alongside \(\tau(\omega)\) as the second function \(\sigma(\omega)\) for \(\mathbf{T}\). We find the following system of functions for the transformation group:
\[\tau(\omega),\quad \sigma(\omega)=\sqrt{\tau^{4}-14\tau^{3}+63\tau^{2}-98\tau+21}\tag{36}\]
with the convention that the root is taken positive on the imaginary axis in \(\mathbf{C}\). For \(v\) and \(\tau_7\) we get the expressions
\[\begin{gathered} 2v(\omega)=\tau^{2}-7\tau+7+\sigma, \\ 4\tau_7(\omega)=(\tau^{3}-7\tau^{2}+14\tau-7)(\tau^{2}-7\tau+7+\sigma)^{2}. \end{gathered}\]

These developments give the \emph{resolvent equation of the class equation for the discriminant \(D=-196\)}:
\[\tau^{4}-14\tau^{3}+63\tau^{2}-98\tau+21=0.\]
Since we have two genera for \(D=-196\), this equation must become reducible on adjoining \(\sqrt{7}\) and split into two quadratic equations. We find these at once:
\[\tau^{2}-7\tau+(7\pm 2\sqrt{7})=0.\]
The four roots \(\tau\) themselves are
\[\begin{aligned} \tau(7i)&=\tfrac{1}{2}\left(7+\sqrt{\sqrt{7}(8+3\sqrt{7})}\right), \\ \tau\left(\frac{-49+7i}{2}\right)&=\tfrac{1}{2}\left(7-\sqrt{\sqrt{7}(8+3\sqrt{7})}\right), \\ \tau\left(\frac{\mp 49+7i}{5}\right)&=\tfrac{1}{2}\left(7\pm i\sqrt{\sqrt{7}(8-3\sqrt{7})}\right). \end{aligned}\]
Nothing stands in the way of calculating the four corresponding values of \(\tau_7\) and then, by \Go{en-eq-1021-19}{(19)} on \Go{en-f-FR3-403}{p. 403}, the class invariants themselves. The class field is the degree-eight field \(\left(\mathfrak{R},\sqrt{\sqrt{7}(8+3\sqrt{7})},i\right)\).

\NFolio{FR3}{471}\Head{\SecKey{2.5-s4}\HeadMark{2.5-h1164}{§ 4. Invariants for Degrees s with Hyperelliptic Polygons T}§ 4. Invariants for Degrees \(s\) with Hyperelliptic Polygons \(\mathbf{T}\).}
The method used in \Go{en-2.5-s3}{§ 3} to calculate the class fields applies directly when the transformation polygon gives a hyperelliptic structure. This is certainly the case whenever the genus of the transformation polygon is \(>1\) and that of the class polygon is \(0\). We will now consider at least some of these cases.

I. \Sp{Degree of Transformation} \(s=23\). The class polygon \(\overline{\mathbf{C}}\) of this degree has the shape shown in \Go{en-fig-FR3_471.33}{Fig. 33}. Of the circles of symmetry, we give first the equations and reflections for \(s_2\) and \(s_3\):
\[\begin{aligned} (s_2),\quad 2(\xi^{2}+\eta^{2})+46\xi+253&=0,\quad \omega'=\frac{23\overline{\omega}+253}{-2\overline{\omega}-23}, \\ (s_3),\quad 7(\xi^{2}+\eta^{2})+92\xi+299&=0,\quad \omega'=\frac{46\overline{\omega}+299}{-7\overline{\omega}-46}. \end{aligned}\]
The points \(e_2\), \(e_4\), and \(e_4'\) at
\[\omega=\frac{-23+i\sqrt{23}}{2},\quad \frac{-23+i\sqrt{23}}{4},\quad \frac{23+i\sqrt{23}}{4}\]
give the representative forms \((1,23,138)\), \((2,\pm 23,69)\) for the three classes of discriminant \(D=-23\). They are equivalent to the reduced forms \((1,1,6)\), \((2,\mp 1,3)\). Similarly, the points \(e_1\), \(e_3\), and \(e_3'\) at
\[\omega=i\sqrt{23},\quad \frac{-23+i\sqrt{23}}{3},\quad \frac{23+i\sqrt{23}}{3}\]
give the representative forms \((1,0,23)\), \((3,\pm 46,184)\) for the three classes with \(D=-92\). These classes have reduced forms \((1,0,23)\), \((3,\mp 2,8)\). The boundary circles of \(\mathbf{C}\) through \(e_3\) and \(e_4\), which are orthogonal to the circles of symmetry throughout, have equations
\[\xi^{2}+\eta^{2}+17\xi+69=0,\quad \xi^{2}+\eta^{2}+10\xi+23=0.\]
\NFolio{FR3}{472}Their segments are separated by \(e_3\) and \(e_4\) and paired by the two elliptic substitutions
\[\omega'=\frac{23\omega+184}{-3\omega-23},\quad \omega'=\frac{23\omega+138}{-4\omega-23}.\]

\Figs{\OneFig{FR3_471.33}{33}}
To treat degree \(23\) algebraically we need the expression \Go{en-eq-1077-1}{(1)} on \Go{en-f-FR3-427}{p. 427}. It does not matter here that this expression refers to the transformation group defined by \(\gamma\equiv 0 \pmod{23}\)\Fn{For convenience the foregoing calculations were based on the group \(\mathfrak{T}\) for \(\beta\equiv 0 \pmod{23}\). For this group one could rewrite the series below by simply substituting \(q^{\frac{1}{23}}\) for \(q\). The algebraic theory is unaffected if we keep \(q\) as the variable of expansion.}. For the reduced form \((1,1,6)\) and the pair of opposite forms \((2,\pm 1,3)\), this expression gives the two modular forms
\[\begin{aligned} y(\omega_1,\omega_2)&=\frac{2\pi}{\omega_2}(1+2q^{2}+2q^{8}+4q^{12}+4q^{16}+2q^{18}+\cdots), \\ y'(\omega_1,\omega_2)&=\frac{2\pi}{\omega_2}(1+2q^{4}+2q^{6}+2q^{8}+2q^{12}+2q^{16}+2q^{18}+\cdots), \end{aligned}\]
which acquire the factor \(\left(\frac{\alpha}{23}\right)\) under a substitution of the transformation group. In place of \(y'\) we use as our second modular form
\[z(\omega_1,\omega_2)=\tfrac{1}{2}(y-y')=\frac{2\pi}{\omega_2}(q^{2}-q^{4}-q^{6}+q^{12}+q^{16}-q^{26}-\cdots)\]
which can be expressed in terms of the modular form \(\Delta\) as
\[z(\omega_1,\omega_2)=\sqrt[24]{\Delta(23\omega_1,\omega_2)\cdot\Delta(\omega_1,\omega_2)}.\]

By a rule given on \Go{en-f-FR3-430}{p. 430}, the index \(24\) of the group \(\mathfrak{T}\) tells us that \(y\) and \(z\) each have zeros of total order \(2\) in the polygon \(\mathbf{T}\). The zeros of the two modular forms do not coincide. In fact, a first-order zero of \(z\) lies at the cusp \(i\infty\), where \(y\) is different from \(0\). Hence the quotient
\[\begin{aligned} \tau(\omega)=\frac{y(\omega_1,\omega_2)}{z(\omega_1,\omega_2)}=q^{-2}(1&+3q^{2}+4q^{4}+7q^{6}+13q^{8}+19q^{10} \\ &+33q^{12}+47q^{14}+\cdots), \end{aligned}\]
is a two-valued function of \(\mathbf{T}\), since it cannot be univalent on this polygon. But on a hyperelliptic surface a two-valued function is uniquely determined up to a linear transformation and is unchanged when \(W\) maps the surface onto itself. Thus \(\tau(\omega)\) is a univalent function of the class polygon with its pole \NFolio{FR3}{473}at the cusp \(i\infty\). In accordance with the definition of the transformation group by \(\gamma\equiv 0 \pmod{23}\), the substitution \(W\) must be written in the form
\[\omega_1'=\frac{-\omega_2}{i\sqrt{23}},\quad \omega_2'=-i\sqrt{23}\omega_1.\tag{\(W\)}\]
Its action on \(z\) in any case has the form
\[z\left(\frac{-\omega_2}{i\sqrt{23}},\quad -i\sqrt{23}\omega_1\right)=\pm z(\omega_1,\omega_2).\]
If we put in \(\omega_1=i\) and \(\omega_2=\sqrt{23}\) for the fixed point of \(W\) and take into account that \(z\) does not vanish at this point, we see that the upper sign holds. Thus \(z\) and with it \(y\) are invariant under \(W\).

To construct the second function \(\sigma(\omega)\) of the transformation group, we use the differentiation procedure that we have used repeatedly, first on \Go{en-f-FR3-437}{p. 437}. Note that the homogeneous differential expression \((\omega,d\omega)\) changes sign under \(W\). The derivative \(\frac{d\tau}{d\omega}\) has six simple zeros on the polygon \(\mathbf{T}\) at \(e_1\), \(e_2\), \(e_3\), \(e_3'\), \(e_4\), \(e_4'\) and two simple poles at the cusps \(i\infty\) and \(0\). We remove the poles by multiplying by \(z\). Thus
\[v(\omega_1,\omega_2)=-2i\pi z\frac{d\tau}{(\omega,d\omega)}\]
is an integral modular form of dimension \((-3)\) that changes sign under \(W\) and has simple zeros on \(\mathbf{T}\) at the six points \(e\) just named. Accordingly \(v^{2}\) is a form of dimension \((-6)\) on the class polygon with a simple zero at each of the six vertices \(e\). Thus \(v^{2}\) will be expressible as a product of six prime forms if, as before, we take
\[\varkappa y(\omega_1,\omega_2)+\lambda z(\omega_1,\omega_2)\]
as our prime form. We can also say that \(v^{2}\) is a homogeneous function of degree six in \(y\) and \(z\), which we can start by writing with undetermined coefficients. To determine them, we find the series expansion
\[v=\left(\frac{2\pi}{\omega_2}\right)^{3}(1-q^{2}-5q^{4}-10q^{6}-21q^{8}-22q^{10}-50q^{12}-44q^{14}-\cdots).\]
The usual procedure gives the expression
\[v^{2}=y^{6}-2\cdot 7y^{5}z+3\cdot 19y^{4}z^{2}-2\cdot 53y^{3}z^{3}+2\cdot 3^{2}\cdot 5y^{2}z^{4}-2^{4}yz^{5}-19z^{6}.\]
So to get a system of functions of the transformation group we must adjoin to the function \(\tau(\omega)\) the square root
\[\sigma(\omega)=\sqrt{\tau^{6}-14\tau^{5}+57\tau^{4}-106\tau^{3}+90\tau^{2}-16\tau-19}\]
which, as usual, is taken positive on the imaginary axis in the class polygon. There is also no difficulty in expressing \(J\) in terms of \(\sigma\) and \(\tau\) (cf. formula (47) in ``E. F.'' II, 418).

\NFolio{FR3}{474}To confirm this result we must first check whether the equation of degree six
\[\tau^{6}-14\tau^{5}+57\tau^{4}-106\tau^{3}+90\tau^{2}-16\tau-19=0\]
splits over the rational field into two cubic equations that can then serve as \emph{resolvent equations of the class equations for \(D=-23\) and \(-92\)}. It does, and we find the equations assigned as follows:
\[\begin{aligned} D&=-23,&\quad \tau^{3}-3\tau^{2}+2\tau+1&=0, \\ D&=-92,&\quad \tau^{3}-11\tau^{2}+22\tau-19&=0. \end{aligned}\]
The second equation belongs to the discriminant \(D=-92\) because it alone has a real, \emph{positive} solution corresponding to the fixed point of \(W\). The substitution \(\tau=x+1\) takes the first resolvent equation into the particularly simple equation
\[\EqKey{en-eq-1171-1}x^{3}-x+1=0\tag{1}\]
whose discriminant is immediately seen to be \(-23\). The three roots of this equation are
\[x_\nu=\frac{1}{i\sqrt{3}}\left(\varrho^{\nu}\sqrt[3]{\frac{3i\sqrt{3}+i\sqrt{23}}{2}}+\varrho^{-\nu}\sqrt[3]{\frac{3i\sqrt{3}-i\sqrt{23}}{2}}\right),\quad \nu=0,1,2\FnM{en28}\]\FnT{en28}{Here \(\varrho\) again denotes the complex third root of unity \(\frac{-1+i\sqrt{3}}{2}\).}of which the first is real and belongs to the ambiguous class of forms. Since this alone is ambiguous, the class field of discriminant \(D=-23\) equals the \Sp{splitting field} \((\mathfrak{R},x_0,x_1)\) of equation \Go{en-eq-1171-1}{(1)}.

The class field for \(D=-92\) is the same as the one for discriminant \(D=-23\) (cf. \Go{en-f-FR3-370}{p. 370}). Thus the second cubic equation for \(\tau\) must be a Tschirnhaus resolvent of the first, or equally of equation \Go{en-eq-1171-1}{(1)}. This too is easy to confirm. If we set
\[\tau=3-3x+x^{2}\]
then, using \Go{en-eq-1171-1}{(1)}, we find
\[\tau^{2}=15-25x+16x^{2}.\quad \tau^{3}=118-209x+154x^{2}.\]
Thus \(\tau\) as defined satisfies the cubic equation
\[\begin{vmatrix} 3-\tau, & -3, & 1 \\ 15-\tau^{2}, & -25, & 16 \\ 118-\tau^{3}, & -209, & 154 \end{vmatrix}=0.\]
Expanding it and removing the common factor \(23\) from all the terms brings us back to the above resolvent equation of the class equation for \(D=-92\).

\NFolio{FR3}{475}II. \Sp{Degree of Transformation} \(s=26\). The class polygon for this degree in \Go{en-fig-FR3_475.34}{Fig. 34} has for its sides adjoining the cusp \(\omega=-13\) two circles of symmetry \(s_2\) and \(s_3\) of the group \(\overline{\mathfrak{C}}\), with equations and reflections\Fn{The labels \(s_2\) and \(s_3\), like the labels of the vertices \(e_2\) and \(\varepsilon_2\) to be mentioned in a moment, are absent from the figure.}
\[\begin{aligned} (s_2),\quad \xi^{2}+\eta^{2}+25\xi+156&=0,\quad \omega'=\frac{25\overline{\omega}+312}{-2\overline{\omega}-25}, \\ (s_3),\quad 11(\xi^{2}+\eta^{2})+260\xi+1534&=0,\quad \omega'=\frac{130\overline{\omega}+1534}{-11\overline{\omega}-130} \end{aligned}.\]
Only the first circle also belongs to the group \(\overline{\mathfrak{T}}\). The vertices \(e_1\), \(e_2\)\Fn{By \(e_2\) we mean the vertex at which the sides \(s_2\) and \(s_3\) meet.}, \(e_3\), \(e_3'\), \(e_4\), \(e_4'\), located at
\[\omega=i\sqrt{26},\quad \frac{-182+i\sqrt{26}}{15},\quad \frac{\mp 52+i\sqrt{26}}{5},\quad \frac{\mp 26+i\sqrt{26}}{3}\]
are the fixed points of elliptic substitutions of \(\mathfrak{C}\) and give the representative forms for the six classes of discriminant \(D=-104\),
\[(1,0,26),\quad (15,364,2210),\quad (5,\pm 104,546),\quad (3,\pm 52,234)\]
of which the last five are respectively equivalent to the reduced forms
\[(2,0,13),\quad (5,\pm 4,6),\quad (3,\mp 2,9).\]
The vertices \(\varepsilon_1\), \(\varepsilon_2\)\Fn{By \(\varepsilon_2\) we mean the right endpoint of the side \(s_3\).}, \(\varepsilon_3\), \(\varepsilon_4\), \(\varepsilon_5\) lie at
\[\omega=-5+i,\quad \frac{-57+i}{5},\quad \frac{-39+i\sqrt{39}}{4},\quad \frac{-117+i\sqrt{39}}{11},\quad \frac{-39+i\sqrt{39}}{5}.\]
\NFolio{FR3}{476}The first two are the fixed points of substitutions already in \(\mathfrak{T}\):
\[\omega'=\frac{5\omega+26}{-\omega-5},\quad \omega'=\frac{57\omega+650}{-5\omega-57}.\]
The last three vertices form one cycle. The circle through the points \(\varepsilon_4\), \(e_3\), \(\varepsilon_3\), \(e_4\), \(\varepsilon_5\) has equation
\[\xi^{2}+\eta^{2}+18\xi+78=0.\]
Two circles forming sides of \(\overline{\mathbf{C}}\) join it, with equations
\[\xi^{2}+\eta^{2}+13\xi+39=0,\quad 3(\xi^{2}+\eta^{2})+65\xi+351=0.\]
The second goes into the first under the hyperbolic substitution
\[\omega'=\frac{7\omega+78}{-\omega-11}\]
of the group \(\mathfrak{T}\). The dotted circle that joins the vertices \(\varepsilon_3\) and \(\varepsilon_6\), the latter at \(\omega=-13+i\sqrt{13}\), gives the extension of the class group, for it is a circle of symmetry of \(\overline{\mathbf{C}}\). This circle's equation and the corresponding reflection are
\[\xi^{2}+\eta^{2}+26\xi+156=0,\quad \omega'=\frac{13\overline{\omega}+156}{-\overline{\omega}-13}.\]
The point \(\varepsilon_6\) is the fixed point of a substitution \(V\) of period \(2\) in the extended group. For the further investigation we give it here in homogeneous form:
\[\omega_1'=i\sqrt{13}(\omega_1+14\omega_2),\quad \omega_2'=\frac{\omega_1}{i\sqrt{13}}-i\sqrt{13}\omega_2.\tag{\(V\)}\]
This is the substitution \(W\) of degree \(13\) transformed to \((\omega+13)\). We write the substitution \(W\) of the present degree \(s=26\), with fixed point \(e_1\), in the usual way:
\[\omega_1'=i\sqrt{26}\omega_2,\quad \omega_2'=\frac{\omega_1}{i\sqrt{26}}.\tag{\(W\)}\]

\Figs{\OneFig{FR3_475.34}{34}}
In the algebraic theory of degree \(26\) we use the modular forms \(\Delta_s(\omega_1,\omega_2)\), which behave under the homogeneous substitution \(W\) as follows:
\[\left\{\begin{aligned} \Delta_1'&=26^{-6}\Delta_{26},&\quad \Delta_2'&=2^{6}\cdot 13^{-6}\Delta_{13}, \\ \Delta_{13}'&=2^{-6}\cdot 13^{6}\Delta_2,&\quad \Delta_{26}'&=26^{6}\Delta_1. \end{aligned}\right.\tag{\(W\)}\]
From them we form the two modular forms
\[\begin{aligned} y(\omega_1,\omega_2)&=\sqrt[12]{\Delta_2\Delta_{13}}=\left(\frac{2\pi}{\omega_2}\right)^{2}q^{\frac{5}{52}}(1-2q^{\frac{4}{26}}-q^{\frac{8}{26}}+\cdots), \\ z(\omega_1,\omega_2)&=\sqrt[12]{\Delta_1\Delta_{26}}=\left(\frac{2\pi}{\omega_2}\right)^{2}q^{\frac{9}{52}}(1-2q^{\frac{2}{26}}-q^{\frac{4}{26}}+2q^{\frac{6}{26}}+q^{\frac{8}{26}}+\cdots). \end{aligned}\]
\NFolio{FR3}{477}The quotient of \(y^{12}\) and \(z^{12}\) is a function of the class polygon by its behavior under \(W\). From the series we see that it has a twelfth-order pole at the cusp \(i\infty\). Since \(\mathbf{C}\) has only the one cusp cycle \(\pm 13\) apart from this parabolic cusp, there is a twelfth-order zero at that cycle. Since \(\mathbf{C}\) has genus \(0\), we find in
\[\tau(\omega)=\sqrt[12]{\frac{\Delta_2\Delta_{13}}{\Delta_1\Delta_{26}}}=q^{-\frac{2}{26}}(1+2q^{\frac{2}{26}}+3q^{\frac{4}{26}}+\cdots)\]
a univalent function of the class polygon with its pole at the cusp \(i\infty\) and its zero at the cycle \(\pm 13\). Thus the two modular forms \(y\) and \(z\) acquire the same multiplicative twelfth root of unity under a substitution of \(\mathfrak{T}\). They are invariant under \(W\), as is easy to see. We therefore have in
\[\varkappa y(\omega_1,\omega_2)+\lambda z(\omega_1,\omega_2)\]
a family of prime forms of the class polygon with a movable zero. By a rule at the top of \Go{en-f-FR3-430}{p. 430}, the prime form has zeros of total order \(\frac{7}{2}\) in \(\mathbf{C}\). After we subtract the movable zero, order \(\frac{5}{2}\) remains. And since the series give a zero of order \(\frac{5}{4}\) at \(i\infty\), there is a zero left of the same order at the cycle \(\pm 13\).

On applying the homogeneous substitution \(V\), the forms \(\Delta_s\) behave as follows:
\[\Delta_1'=13^{-6}\Delta_{13},\quad \Delta_2'=13^{-6}\Delta_{26},\quad \Delta_{13}'=13^{6}\Delta_1,\quad \Delta_{26}'=13^{6}\Delta_2.\tag{\(V\)}\]
It follows that \(\tau^{12}\) goes to its reciprocal under \(V\). Thus \(V\) transforms \(\tau\) itself to \(\tau^{-1}\) up to a multiplicative twelfth root of unity. But because \(\tau(\omega)\) is real and in fact negative at the fixed point \(\varepsilon_6\) of \(V\), we find
\[\tau\left(\frac{13\omega+182}{-\omega-13}\right)=\frac{1}{\tau(\omega)},\quad \tau(-13+i\sqrt{13})=-1.\]

For \(\tau_{13}(\omega)\) it is easy to prove the expression
\[\tau_{13}(\omega)=\sqrt[12]{\frac{\Delta_{13}}{\Delta_1}}.\]
Let \(W\) carry \(\tau_{13}(\omega)\) into \(\tau_{13}'(\omega)\). We find the effect of the homogeneous substitution \(V\) on this function, which can be written in terms of the \(\Delta\) quotients as
\[\sqrt[12]{\frac{\Delta_{13}'}{\Delta_1'}}=13\sqrt[12]{\frac{\Delta_1}{\Delta_{13}}},\quad 13\sqrt[12]{\frac{\Delta_2'}{\Delta_{26}'}}=\sqrt[12]{\frac{\Delta_{26}}{\Delta_2}}.\tag{\(V\)}\]
Thus the function
\[\tau_{13}(\omega)+\tau_{13}'(\omega)=\sqrt[12]{\frac{\Delta_{13}}{\Delta_1}}+13\sqrt[12]{\frac{\Delta_2}{\Delta_{26}}}\]
which is invariant under \(W\), \NFolio{FR3}{478}behaves under \(V\) as follows:
\[\tau_{13}(V(\omega))+\tau_{13}'(V(\omega))=\sqrt[12]{\frac{\Delta_{26}}{\Delta_2}}+13\sqrt[12]{\frac{\Delta_1}{\Delta_{13}}}.\]
From this we read off the equation
\[\tau_{13}(V(\omega))+\tau_{13}'(V(\omega))=\frac{1}{\tau(\omega)}(\tau_{13}(\omega)+\tau_{13}'(\omega)).\]
The sum \((\tau_{13}(\omega)+\tau_{13}'(\omega))\) has poles in the polygon \(\mathbf{C}\) only at \(i\infty\) and at the cycle \(\pm 13\). At the first location the pole is of second order. Since the right-hand side of the last equation has a first-order pole at that same location, \((\tau_{13}(\omega)+\tau_{13}'(\omega))\) has a first-order pole at the cycle \(\pm 13\). Thus the sum is three-valued in \(\mathbf{C}\), and \(\tau(\tau_{13}+\tau_{13}')\) is a polynomial of degree three in \(\tau\). Its behavior under \(V\) gives the form
\[\tau(\omega)(\tau_{13}(\omega)+\tau_{13}'(\omega))=a\tau^{3}+b\tau^{2}+b\tau+a.\]
Two terms of the series suffice to determine \(a\) and \(b\). We find \(a=1\) and \(b=-4\). Thus we record the equations
\[\tau_{13}+\tau_{13}'=\tau^{2}-4\tau-4+\frac{1}{\tau},\quad \tau_{13}\cdot\tau_{13}'=13\tau.\]

In calculating \(\tau_{13}\), we first find, alongside \(\tau(\omega)\), the second function \(\sigma(\omega)\) of the transformation polygon:
\[\sigma(\omega)=\sqrt{\tau^{6}-8\tau^{5}+8\tau^{4}-18\tau^{3}+8\tau^{2}-8\tau+1}\]
with the usual convention for the sign. Then \(\tau_{13}\) can be expressed in terms of \(\sigma\) and \(\tau\) as
\[\tau_{13}=\frac{\tau^{3}-4\tau^{2}-4\tau+1+\sigma}{2\tau}.\]
Substituting this expression for \(\tau_{13}\) in equation \Go{en-eq-1045-33}{(33)} on \Go{en-f-FR3-413}{p. 413} gives the expression for \(J\) in terms of \(\sigma\) and \(\tau\) as well.

The calculation gives the equation of degree six as the \emph{resolvent equation of the class equation for \(D=-104\)}:
\[\tau^{6}-8\tau^{5}+8\tau^{4}-18\tau^{3}+8\tau^{2}-8\tau+1=0.\tag{2}\]
Since the six classes of forms are divided into two genera, the equation must split into two cubic equations after adjoining \(\sqrt{13}\), by \Go{en-f-FR3-385}{p. 385}. For these cubic equations we find
\[\tau^{3}-(4\pm\sqrt{13})\tau^{2}+\frac{5\pm\sqrt{13}}{2}\tau-\frac{11\pm 3\sqrt{13}}{2}=0.\]
Computing the cyclic resolvent equation by \GoV{I}{en-eq-1134-7}{(7)} in \GoV{I}{en-f-FR1-397}{I, 397}, we get
\[Z^{3}-\frac{43+13\sqrt{13}}{2}Z-8i\sqrt{2}\frac{11+3\sqrt{13}}{2}=0.\]
Here \(i\sqrt{2}\) occurs as the second irrational quantity, as it must. The final expressions for the six roots are somewhat cumbersome.

\NFolio{FR3}{479}III. \Sp{Degree of Transformation} \(s=29\). \Go{en-fig-FR3_479.35}{Fig. 35} shows the polygon \(\overline{\mathbf{C}}\) for this degree. The circles of symmetry of this group have equations and reflections
\[\begin{aligned} (s_2),\quad \xi^{2}+\eta^{2}+29\xi+7\cdot 29&=0,\quad \omega'=\frac{29\overline{\omega}+14\cdot 29}{-2\overline{\omega}-29}, \\ (s_3),\quad 5(\xi^{2}+\eta^{2})+4\cdot 29\xi+23\cdot 29&=0,\quad \omega'=\frac{2\cdot 29\overline{\omega}+23\cdot 29}{-5\overline{\omega}-2\cdot 29}, \\ (s_4),\quad 4(\xi^{2}+\eta^{2})+2\cdot 29\xi+7\cdot 29&=0,\quad \omega'=\frac{29\overline{\omega}+7\cdot 29}{-4\overline{\omega}-29}. \end{aligned}\]
The vertices \(e_1\), \(e_2\), \(e_3\), \(e_3'\), \(e_4\), \(e_4'\)\Fn{As usual, \(e_3'\) and \(e_4'\) are the points on the boundary of the other half of the class polygon \(\mathbf{C}\) symmetric to \(e_3\) and \(e_4\) about the imaginary \(\omega\)-axis.} lie at
\[\omega=i\sqrt{29},\quad \frac{-29+i\sqrt{29}}{2},\quad \frac{\mp 29+i\sqrt{29}}{3},\quad \frac{\mp 29+i\sqrt{29}}{5}.\]
They give the representative forms
\[(1,0,29),\quad (2,2\cdot 29,15\cdot 29),\quad (3,\pm 2\cdot 29,10\cdot 29),\quad (5,\pm 2\cdot 29,6\cdot 29)\]
for the six classes of forms of discriminant \(D=-116\), of which the last five are equivalent to the reduced forms
\[(2,2,15),\quad (3,\mp 2,10),\quad (5,\mp 2,6).\]
The vertex \(\varepsilon\) lies at \(\omega=-12+i\) and is the fixed point of the substitution
\[\omega'=\frac{12\omega+145}{-\omega-12}.\]
already in the transformation group. \NFolio{FR3}{480}Finally, the two circles through \(e_3\) and \(e_4\), orthogonal to \(s_3\), \(s_4\), and \(s_1\), have equations
\[\xi^{2}+\eta^{2}+19\xi+3\cdot 29=0,\quad \xi^{2}+\eta^{2}+11\xi+29=0.\]
Each splits into two segments, which are paired by the substitutions
\[\omega'=\frac{29\omega+10\cdot 29}{-3\omega-29},\quad \omega'=\frac{29\omega+6\cdot 29}{-5\omega-29}.\]

\Figs{\OneFig{FR3_479.35}{35}}
To use the modular forms defined on \Go{en-f-FR3-427}{pp. 427} ff. directly, we use the transformation group defined by \(\gamma\equiv 0 \pmod{29}\) in the algebraic treatment of degree \(29\). The expression \Go{en-eq-1079-4}{(4)} on \Go{en-f-FR3-428}{p. 428} gives three modular forms for the principal class and the two opposite classes of forms with \(D=-116\):
\[\begin{aligned} y(\omega_1,\omega_2)&=\frac{2\pi}{\omega_2}q^{\frac{1}{2}}(1+q^{4}+q^{12}-q^{14}-2q^{16}-2q^{22}+\cdots), \\ z_1(\omega_1,\omega_2)&=\frac{2\pi}{\omega_2}q^{\frac{5}{2}}(1-q^{2}-q^{4}+q^{10}+q^{14}-q^{24}-\cdots), \\ z_2(\omega_1,\omega_2)&=\frac{2\pi}{\omega_2}q^{\frac{3}{2}}(1-q^{4}-q^{6}+q^{12}-q^{14}+q^{18}-q^{20}-\cdots). \end{aligned}\]
The products \(y\sqrt[4]{\Delta^{3}}\), \(z_1\sqrt[4]{\Delta^{3}}\), \(z_2\sqrt[4]{\Delta}\) belong to level \(29\) and acquire the factor \(\left(\frac{\alpha}{29}\right)\) under a substitution with \(\gamma\equiv 0 \pmod{29}\). The form \(z_1\) can be expressed in terms of the modular form \(\Delta\) as
\[z_1=\sqrt[24]{\Delta(29\omega_1,\omega_2)\Delta(\omega_1,\omega_2)}.\]

Since the degree is prime, the transformation polygon \(\mathbf{T}\) has only the two parabolic cusps \(i\infty\) and \(0\). Each of the three forms \(y\), \(z_1\), \(z_2\) has zeros of total order \(\frac{5}{2}\) in \(\mathbf{T}\). Since the series gives a zero of \(z_1\) of order \(\frac{5}{4}\) at \(i\infty\) and that form can vanish only at the cusps, there is also a zero of order \(\frac{5}{4}\) at \(\omega=0\). The invariance of \(z_1\) under the substitution \(W\) written in homogeneous form follows. The series gives a zero of \(y\) of order \(\frac{1}{4}\) at the cusp \(\omega=i\infty\). Since order \(\frac{9}{4}\) remains, this form must have a zero of at least order \(\frac{1}{4}\) at the other cusp. From this we see at once that
\[\tau(\omega)=\frac{y}{z_1}=q^{-2}(1+q^{2}+3q^{4}+4q^{6}+\cdots)\]
is a two-valued function of \(\mathbf{T}\) and hence a univalent function of the class polygon \(\mathbf{C}\) with a pole at the cusp \(i\infty\). Thus \(y\) is also invariant under \(W\), and we get in
\[\varkappa y(\omega_1,\omega_2)+\lambda z_1(\omega_1,\omega_2)\]
a family of prime forms for \(\mathbf{C}\) with a fixed zero of order \(\frac{1}{4}\) at \(i\infty\) in addition to the movable first-order zero.

\NFolio{FR3}{481}Convert the substitution with fixed point \(\varepsilon\) mentioned above, which already occurs in \(\mathfrak{T}\), to the group defined by \(\gamma\equiv 0 \pmod{29}\) and write it homogeneously:
\[\omega_1'=-12\omega_1-5\omega_2,\quad \omega_2'=29\omega_1+12\omega_2.\]
If we write the product \(z_2\sqrt[4]{\Delta}\) as \(z_3\) for short, it follows from \(\left(\frac{-12}{29}\right)=-1\) that
\[z_3(-12\omega_1-5\omega_2,29\omega_1+12\omega_2)=-z_3(\omega_1,\omega_2).\]
Substituting \(\omega_1=-12+i\) and \(\omega_2=29\) as appropriate for the point \(\varepsilon\) gives
\[z_3(-1-12i,29i)=-z_3(-12+i,29)\]
and hence, since \(z_3\) has dimension \(-4\),
\[z_3(-12+i,29)=-z_3(-12+i,29).\]
This shows that \(z_3\), and hence \(z_2\), vanishes at \(\varepsilon\) and therefore also at the symmetric point \(\varepsilon'\). Now there is already a zero of order \(\frac{3}{4}\) of \(z_2\) at \(i\infty\), so that only order \(\frac{1}{2}\) remains available at each of the two points \(\varepsilon\), \(\varepsilon'\). The remaining zero of order \(\frac{3}{4}\) therefore lies at \(\omega=0\), and \(z_2\) is also invariant under \(W\). On the class polygon \(\varepsilon\) and \(\varepsilon'\) make up one cycle, at which \(z_2\) has a zero of order \(\frac{1}{2}\) and \(z_2^{2}\) thus has a zero of order \(1\). In the quotient of \(z_2^{2}\) and \(z_1\) we recognize the prime form, among those constructed above, that has its zero at that cycle. Two terms of the series suffice to get the equation
\[z_2^{2}=z_1(y+z_1).\]

To construct the branch form of the hyperelliptic surface we use the differentiation procedure applied repeatedly above. Divide the derivative of \(\tau\) with respect to \(\omega\) first by \(z_2\) to remove the zero at the cycle \(\varepsilon\), \(\varepsilon'\), and then multiply by \(z_1^{2}\) to get the required zero at \(\omega=i\infty\). This gives the modular form that changes sign under \(W\),
\[v(\omega_1,\omega_2)=-2\pi i\frac{z_1^{2}}{z_2}\frac{d\tau}{(\omega,d\omega)}\]
with the series expansion
\[v=\left(\frac{2\pi}{\omega_2}\right)^{3}q^{\frac{3}{2}}(1-2q^{2}-3q^{4}-q^{6}-6q^{8}+2q^{10}-13q^{12}+21q^{14}+2q^{16}+\cdots).\]
The square of \(v\) is a product of six prime forms or a homogeneous function of degree six in \(y\) and \(z=z_1\). The series give this function as
\[v^{2}=y^{6}-4y^{5}z-12y^{4}z^{2}+2y^{3}z^{3}+8y^{2}z^{4}+8yz^{5}-7z^{6}\]
and for the second function \(\sigma(\omega)\) of the transformation polygon we find
\[\sigma(\omega)=\sqrt{\tau^{6}-4\tau^{5}-12\tau^{4}+2\tau^{3}+8\tau^{2}+8\tau-7}.\]

\NFolio{FR3}{482}These calculations have led us to the following \emph{resolvent equation of the class equation for the discriminant \(D=-116\)}:
\[\tau^{6}-4\tau^{5}-12\tau^{4}+2\tau^{3}+8\tau^{2}+8\tau-7=0.\tag{3}\]
Since the six classes of forms fall into two genera, this equation of degree six must become reducible after adjoining \(\sqrt{29}\), splitting into two cubic equations. They are
\[\tau^{3}-(2\pm\sqrt{29})\tau^{2}+\frac{13\pm\sqrt{29}}{2}\tau-\frac{1\pm\sqrt{29}}{2}=0.\]
The equations must be cyclic in the imaginary quadratic field \((\mathfrak{R},i\sqrt{29})\), thus after we also adjoin \(i\). Their discriminant must therefore be the negative of a square. This is confirmed by the calculation, which gives \(-16\) as their discriminant. Solving the equations by Cardano's formula shows that the class field of discriminant \(D=-116\) is obtained by adjoining
\[i\sqrt{3}\sqrt[3]{65+6\sqrt{3}+14\sqrt{29}}\]
to the quadratic field just mentioned.

IV. \Sp{Degree of Transformation} \(s=31\). The polygon \(\overline{\mathbf{C}}\) is shown in \Go{en-fig-FR3_483.36}{Fig. 36}. For the three sides \(s_2\), \(s_3\), \(s_4\) we have
\[\begin{aligned} (s_2),\quad 2(\xi^{2}+\eta^{2})+2\cdot 31\xi+15\cdot 31&=0,\quad \omega'=\frac{31\overline{\omega}+15\cdot 31}{-2\overline{\omega}-31}, \\ (s_3),\quad 3(\xi^{2}+\eta^{2})+2\cdot 31\xi+10\cdot 31&=0,\quad \omega'=\frac{31\overline{\omega}+10\cdot 31}{-3\overline{\omega}-31}, \\ (s_4),\quad 5(\xi^{2}+\eta^{2})+2\cdot 31\xi+6\cdot 31&=0,\quad \omega'=\frac{31\overline{\omega}+6\cdot 31}{-5\overline{\omega}-31}. \end{aligned}\]
The vertices \(e_1\), \(e_2\), \(e_3\), \(e_3'\), \(e_4\), \(e_4'\) lie at
\[\omega=i\sqrt{31},\quad \frac{-31+i\sqrt{31}}{2},\quad \frac{\mp 2\cdot 31+i\sqrt{31}}{5},\quad \frac{\mp 31+i\sqrt{31}}{4}.\]
Of these, \(e_2\), \(e_3\), \(e_4\) are the fixed points of the substitutions
\[\omega'=\frac{31\omega+16\cdot 31}{-2\omega-31},\quad \omega'=\frac{2\cdot 31\omega+25\cdot 31}{-5\omega-2\cdot 31},\quad \omega'=\frac{31\omega+8\cdot 31}{-4\omega-31}.\]
The points \(e_2\), \(e_4\), \(e_4'\) give the representative forms \((1,31,8\cdot 31)\), \((2,\pm 31,4\cdot 31)\) for the three classes of discriminant \(-31\). They are respectively equivalent to the reduced forms \((1,1,8)\), \((2,\mp 1,4)\). Similarly, the points \(e_1\), \(e_3\), \(e_3'\) give the forms \((1,0,31)\), \((5,\pm 4\cdot 31,25\cdot 31)\) for \(D=-124\), the last two of which are equivalent to the reduced forms \((5,\pm 4,7)\). The two sides through \(e_3\) and \(e_4\), orthogonal to \(s_2\), \(s_3\), \(s_4\), have equations
\[\xi^{2}+\eta^{2}+25\xi+5\cdot 31=0,\quad \xi^{2}+\eta^{2}+16\xi+2\cdot 31=0.\]
\NFolio{FR3}{483}Finally, the point \(\varepsilon\) lies at \(\omega=\frac{-11+i\sqrt{3}}{2}\) and is the fixed point of the substitution
\[\omega'=\frac{6\omega+31}{-\omega-5}.\]
already in the transformation group.

For the algebraic treatment we again start from the transformation group defined by \(\gamma\equiv 0 \pmod{31}\). Then by the expression \Go{en-eq-1077-1}{(1)} on \Go{en-f-FR3-427}{p. 427} the ambiguous class and the pair of opposite classes with \(D=-31\) give the two modular forms
\[\begin{aligned} y(\omega_1,\omega_2)&=\frac{2\pi}{\omega_2}(1+2q^{2}+2q^{8}+4q^{16}+2q^{18}+\cdots), \\ y_1(\omega_1,\omega_2)&=\frac{2\pi}{\omega_2}(1+2q^{4}+2q^{8}+2q^{10}+2q^{14}+2q^{16}+\cdots). \end{aligned}\]
Both acquire the factor \(\left(\frac{\alpha}{31}\right)\) under a substitution of the transformation group. In the last series the term in \(q^{18}\) vanishes. In place of \(y_1\) we use the modular form
\[z(\omega_1,\omega_2)=\tfrac{1}{2}(y-y_1)=\frac{2\pi}{\omega_2}(q^{2}-q^{4}-q^{10}-q^{14}+q^{16}+q^{18}+\cdots).\]
Now \(y\) and \(z\) have zeros of total order \(\frac{8}{3}\) on the polygon \(\mathbf{T}\). Since zeros whose orders have denominator \(3\) can occur here only at the two symmetric vertices \(\varepsilon\), \(\varepsilon'\), it is easy to count that at each of these vertices both \(y\) and \(z\) must have zeros of order \(\frac{1}{3}\). This leaves only two zeros in \(\mathbf{T}\) for each of the forms \(y\), \(z\), so that the quotient
\[\tau(\omega)=\frac{y}{z}=q^{-2}(1+3q^{2}+3q^{4}+\cdots)\]
\NFolio{FR3}{484}of the two forms gives a two-valued function of \(\mathbf{T}\) and hence a univalent function of the class polygon. The pole lies at the cusp \(i\infty\), so that the second pole in \(\mathbf{T}\) is at \(\omega=0\). Thus \(z\) has two simple zeros at the two cusps \(i\infty\) and \(0\) of \(\mathbf{T}\), which readily implies the invariance of \(z\) under the substitution \(W\) in homogeneous form. But then the invariance of \(y\) also follows at once, giving
\[\varkappa y(\omega_1,\omega_2)+\lambda z(\omega_1,\omega_2)\]
as a family of prime forms of the class polygon.

\Figs{\OneFig{FR3_483.36}{36}}
We again use the differentiation procedure to construct the branch form of the hyperelliptic surface. In
\[v(\omega_1,\omega_2)=-2i\pi z\frac{d\tau}{(\omega,d\omega)}\]
we have a modular form that changes sign under \(W\), with the series expansion
\[v=\left(\frac{2\pi}{\omega_2}\right)^{3}(1-q^{2}-5q^{4}-10q^{6}-21q^{8}-22q^{10}-50q^{12}-44q^{14}-85q^{16}-\cdots).\]
The square of this form is a polynomial of degree six in \(y\) and \(z\), for which the series give the expression
\[v^{2}=y^{6}-14y^{5}z+61y^{4}z^{2}-106y^{3}z^{3}+66y^{2}z^{4}-8yz^{5}-3z^{6}.\]
With this, besides \(\tau(\omega)\) we get the second function \(\sigma(\omega)\) of the transformation polygon:
\[\sigma(\omega)=\sqrt{\tau^{6}-14\tau^{5}+61\tau^{4}-106\tau^{3}+66\tau^{2}-8\tau-3}.\]

The equation of degree six
\[\tau^{6}-14\tau^{5}+61\tau^{4}-106\tau^{3}+66\tau^{2}-8\tau-3=0\]
must now be reducible over the rational field, splitting into two cubic equations corresponding to the three classes of discriminant \(-31\) and the three classes with \(D=-124\). Indeed, we find the following \emph{resolvent equations of the class equations of discriminants \(-31\) and \(-124\)}:
\[\begin{aligned} D&=-31,&\quad \tau^{3}-5\tau^{2}+6\tau+1&=0, \\ D&=-124,&\quad \tau^{3}-9\tau^{2}+10\tau-3&=0. \end{aligned}\]
The correspondence of the two equations with the stated discriminants is correct, for the ambiguous classes must give a real negative solution \(\tau\) for \(-31\) and a real positive solution for \(-124\). The two class fields are the same, so that again each cubic equation must be a Tschirnhaus resolvent of the other. This is clear at once: if in the two equations we set, respectively,
\[\tau=\frac{-1}{x+2}\text{ and }\tau=x+3,\]
we get one and the same simplest \emph{resolvent equation of the class equations for \(D=-31\) and \(D=-124\)}:
\[x^{3}-17x-27=0.\tag{4}\]
\NFolio{FR3}{485}Cardano's formula gives the solutions
\[x=\varrho^{\nu}\sqrt[3]{\frac{81\sqrt{3}+\sqrt{31}}{6\sqrt{3}}}+\varrho^{-\nu}\sqrt[3]{\frac{81\sqrt{3}-\sqrt{31}}{6\sqrt{3}}},\quad \nu=0,1,2\]
where \(\varrho\), as usual, is the root of unity \(\frac{-1+i\sqrt{3}}{2}\).

V. \Sp{Degree of Transformation} \(s=35\). On the polygon \(\overline{\mathbf{C}}\) (cf. \Go{en-fig-FR3_485.37}{Fig. 37}), the circles of symmetry \(s_2\), \(s_3\)\Fn{\(s_3\) is the side that joins the vertex \(e_2\) to the cusp \(-14\).}, \(s_4\) are given by
\[\begin{aligned} (s_2),\quad 2(\xi^{2}+\eta^{2})+2\cdot 35\xi+17\cdot 35&=0,\quad \omega'=\frac{35\overline{\omega}+17\cdot 35}{-2\overline{\omega}-35}, \\ (s_3),\quad \xi^{2}+\eta^{2}+29\xi+6\cdot 35&=0,\quad \omega'=\frac{29\overline{\omega}+12\cdot 35}{-2\overline{\omega}-29}, \\ (s_4),\quad \xi^{2}+\eta^{2}+12\xi+35&=0,\quad \omega'=\frac{6\overline{\omega}+35}{-\overline{\omega}-6}. \end{aligned}\]
The last two reflections are already in the extended transformation group. The vertices \(e_0\), \(e_1\), \(e_2\), \(e_3\), \(e_3'\), \(e_4\), \(e_4'\), \(e_5\) lie at
\[\begin{gathered} \omega=i\sqrt{35},\quad \frac{-35+i\sqrt{35}}{2},\quad \frac{-5\cdot 35+i\sqrt{35}}{12},\quad \frac{\mp 35+i\sqrt{35}}{3}, \\ \frac{\mp 35+i\sqrt{35}}{4},\quad \frac{-35+i\sqrt{35}}{6}. \end{gathered}\]
The vertices \(e_1\) and \(e_5\) give the forms \((1,35,9\cdot 35)\), \((3,35,3\cdot 35)\) for the two ambiguous classes of discriminant \(D=-35\). They are equivalent to the reduced forms \((1,1,9)\), \((3,1,3)\). The vertices \(e_0\), \(e_2\), \(e_3\), \(e_3'\), \(e_4\), \(e_4'\) give, in this order, the forms
\[(1,0,35),\quad (12,10\cdot 35,73\cdot 35),\quad (3,\pm 2\cdot 35,12\cdot 35),\quad (4,\pm 2\cdot 35,9\cdot 35)\]
\NFolio{FR3}{486}for the six classes with \(D=-140\). The last five classes have reduced forms \((5,0,7)\), \((3,\mp 2,12)\), \((4,\mp 2,9)\). The group \(\overline{\mathfrak{C}}\) can be extended once more by the substitution of period \(2\) whose fixed point is marked \(\varepsilon\) in \Go{en-fig-FR3_485.37}{Fig. 37}. This is hardly apparent from the figure, but is easily proved and also follows from the algebraic theory below. The location of the point \(\varepsilon\) and the substitution are given by
\[\omega=-10+i\sqrt{5},\quad \omega'=\frac{10\omega+105}{-\omega-10}.\]
This is the substitution \(W\) of degree \(5\) transformed to \((\omega+10)\), which we will denote by \(V\). On the polygon \(\mathbf{C}\) the six cusps \(\pm 7\), \(\pm 10\), \(\pm 14\) form a single cycle, so for the algebraic theory we need distinguish only the cusp \(i\infty\) and the ``cusp cycle.''

\Figs{\OneFig{FR3_485.37}{37}}
Now write the substitutions \(V\) and \(W\) in the homogeneous form
\[\begin{aligned} (V),\quad i\sqrt{5}\omega_1'&=10\omega_1+105\omega_2,&\quad i\sqrt{5}\omega_2'&=-\omega_1-10\omega_2, \\ (W),\quad \omega_1'&=i\sqrt{35}\omega_2,&\quad \omega_2'&=\frac{\omega_1}{i\sqrt{35}}. \end{aligned}\]
For the modular forms \(\Delta_s\) to be used here, we then find
\[\begin{aligned} (V)\quad \Delta_1'&=5^{-6}\Delta_5,&\quad \Delta_5'&=5^{6}\Delta_1,&\quad \Delta_7'&=5^{-6}\Delta_{35},&\quad \Delta_{35}'&=5^{6}\Delta_7, \\ (W)\quad \Delta_1'&=35^{-6}\Delta_{35},&\quad \Delta_5'&=5^{6}\cdot 7^{-6}\Delta_7,&\quad \Delta_7'&=5^{-6}\cdot 7^{6}\Delta_5,&\quad \Delta_{35}'&=35^{6}\Delta_1. \end{aligned}\]
It follows that the quotient of the two products \(\Delta_5\Delta_7\), \(\Delta_1\Delta_{35}\) is a function of the class group that goes to its reciprocal under \(V\). Since the first terms of the series show that this quotient has a pole of \(24\)th order at the cusp \(i\infty\), we get in
\[\tau(\omega)=\sqrt[24]{\frac{\Delta_5\Delta_7}{\Delta_1\Delta_{35}}}=q^{-\frac{2}{35}}(1+q^{\frac{2}{35}}+2q^{\frac{4}{35}}+\cdots)\]
a univalent function of \(\mathbf{C}\) with a pole at the cusp \(i\infty\) and a zero at the cusp cycle. Under \(V\) the function \(\tau(\omega)\) goes to its reciprocal up to a multiplicative \(24\)th root of unity. But this root of unity must be real. For example, \(V\) pairs the two real values \(\tau(i\sqrt{35})\) and \(\tau\left(\frac{-5\cdot 35+i\sqrt{35}}{12}\right)\). Thus it can be only \(+1\) or \(-1\). The value \(+1\) is ruled out because \(\tau\) is not real at the fixed point \(\varepsilon\) of \(V\). We thus find
\[\tau\left(\frac{10\omega+105}{-\omega-10}\right)=\frac{-1}{\tau(\omega)},\quad \tau(-10+i\sqrt{5})=+i.\]

The method used for degree \(21\) lets us calculate a second function \(\sigma(\omega)\). Let the function \NFolio{FR3}{487}\(\tau_7(\omega)\) for degree \(7\) go into \(\tau_7'(\omega)\) under the present substitution \(W\). We then have (cf. \Go{en-f-FR3-444}{pp. 444} ff.)
\[\tau_7(\omega)=\sqrt[6]{\frac{\Delta_7}{\Delta_1}},\quad \tau_7'(\omega)=49\sqrt[6]{\frac{\Delta_5}{\Delta_{35}}}=\frac{49}{\tau_7\left(\frac{\omega}{5}\right)}.\]
The sum of the two functions, which is invariant under \(W\), has a fifth-order pole at the cusp \(i\infty\). We see at once that it behaves under \(V\) as follows:
\[\tau_7(V(\omega))+\tau_7'(V(\omega))=\frac{1}{\tau(\omega)^{4}}(\tau_7(\omega)+\tau_7'(\omega))\]
from which we read off a further first-order pole at the cusp cycle. Thus the product of that sum with \(\tau\) is a polynomial of degree six in \(\tau\). Its form follows from the behavior of \(\tau\) under \(V\):
\[\tau(\omega)(\tau_7(\omega)+\tau_7'(\omega))=a\tau^{6}+b\tau^{5}+c\tau^{4}+d\tau^{3}-c\tau^{2}+b\tau-a.\]
The first four terms of the series suffice to determine the coefficients. The results are
\[\tau_7(\omega)+\tau_7'(\omega)=\tau^{5}-5\tau^{4}+5\tau^{2}-5-\frac{1}{\tau},\quad \tau_7(\omega)\cdot\tau_7'(\omega)=49\tau^{4}.\]
Solving for \(\tau_7(\omega)\) gives the square root of the polynomial of degree eight in \(\tau\), which we use as the second function \(\sigma(\omega)\) of the transformation polygon:
\[\sigma(\omega)=\sqrt{\tau^{8}-4\tau^{7}-6\tau^{6}-4\tau^{5}-9\tau^{4}+4\tau^{3}-6\tau^{2}+4\tau+1}.\]

The equation of degree eight obtained by setting the radicand equal to zero must be reducible over the rational field, splitting into equations of degrees two and six for \(D=-35\) and \(D=-140\). Thus we get the following \emph{resolvent equations of the class equations for \(-35\) and \(-140\)}:
\[\begin{aligned} D&=-35,&\quad \tau^{2}+\tau-1&=0, \\ D&=-140,&\quad \tau^{6}-5\tau^{5}-9\tau^{3}-5\tau-1&=0. \end{aligned}\]
The six classes with \(D=-140\) are divided into two genera. By \Go{en-f-FR3-384}{p. 384} the last equation must therefore become reducible again after adjoining \(\sqrt{5}\) and split into two cubic equations in the quadratic field \((\mathfrak{R},\sqrt{5})\). These equations are
\[\tau^{3}-\frac{5\pm 3\sqrt{5}}{2}\tau^{2}+\frac{5\pm\sqrt{5}}{2}\tau-(2\pm\sqrt{5})=0.\]
The square root of the discriminant of this equation must give \(i\sqrt{7}\) as the second irrational quantity, and indeed it is
\[4(2\pm\sqrt{5})i\sqrt{7}.\]
\NFolio{FR3}{488}The cyclic resolvent equation is
\[Z^{3}-2(5\pm 3\sqrt{5})Z-4(2\pm\sqrt{5})i\sqrt{7}=0\]
and for the upper sign a first solution is
\[Z=\frac{\sqrt[3]{2(2+\sqrt{5})}}{i\sqrt{3}}\left(\sqrt[3]{3\sqrt{21}+8+5\sqrt{5}}+\sqrt[3]{3\sqrt{21}-8-5\sqrt{5}}\right).\]

VI. \Sp{Degree of Transformation} \(s=47\). It is convenient to give the polygon \(\overline{\mathbf{C}}\) the shape shown in \Go{en-fig-FR3_488.38}{Fig. 38}. Of the circles of symmetry drawn with heavy lines, \(s_2\) has the equation
\[2(\xi^{2}+\eta^{2})+2\cdot 47\xi+23\cdot 47=0.\]
Of the vertices, \(e_2\), \(e_5\), \(e_5'\), \(e_6\), \(e_6'\)\Fn{By \(e_5'\), \(e_6'\), and the vertex \(e_4'\) mentioned below we again mean the vertices on the other half of the polygon \(\mathbf{C}\) symmetric to \(e_5\), \(e_6\), \(e_4\) about the imaginary axis.} at
\[\omega=\frac{-47+i\sqrt{47}}{2},\quad \frac{\mp 47+i\sqrt{47}}{4},\quad \frac{\mp 47+i\sqrt{47}}{6}\]
belong to the five classes of discriminant \(-47\). The corresponding forms are
\[(1,47,12\cdot 47),\quad (2,\pm 47,6\cdot 47),\quad (3,\pm 47,4\cdot 47)\]
which are equivalent, respectively, to the reduced forms
\[(1,1,12),\quad (2,\mp 1,6),\quad (3,\mp 1,4).\]
To the discriminant \(D=-4\cdot 47\) belong first of all the vertices \(e_1\), \(e_4\), \(e_4'\), at
\[\omega=i\sqrt{47},\quad \frac{\mp 47+i\sqrt{47}}{3}.\]
They give the principal form \((1,0,47)\) and the two opposite forms \((3,\pm 2\cdot 47,16\cdot 47)\), the latter two equivalent to \((3,\mp 2,16)\). Next comes the vertex cycle \(e_3\), \(e_3'\), \(e_3''\), at
\[\omega=\frac{-3\cdot 47+i\sqrt{47}}{8},\quad \frac{-2\cdot 47+i\sqrt{47}}{7},\quad \frac{-2\cdot 47+i\sqrt{47}}{9}\]
\NFolio{FR3}{489}with the forms
\[(8,6\cdot 47,53\cdot 47),\quad (7,4\cdot 47,27\cdot 47),\quad (9,4\cdot 47,21\cdot 47)\]
all equivalent to the reduced form \((7,6,8)\). The one class still missing, opposite to the last, is given by the vertex cycle symmetric to it about the imaginary \(\omega\)-axis. The sides of the polygon through the points \(e_4\), \(e_5\), \(e_6\) have equations
\[\begin{aligned} \xi^{2}+\eta^{2}+31\xi+5\cdot 47&=0, \\ \xi^{2}+\eta^{2}+24\xi+3\cdot 47&=0, \\ \xi^{2}+\eta^{2}+14\xi+47&=0. \end{aligned}\]
The two segments of each of these sides correspond under the substitutions
\[\omega'=\frac{47\omega+16\cdot 47}{-3\omega-47},\quad \omega'=\frac{47\omega+12\cdot 47}{-4\omega-47},\quad \omega'=\frac{47\omega+8\cdot 47}{-6\omega-47}.\]
The three vertices \(\varepsilon_1\), \(\varepsilon_2\), \(\varepsilon_3\) lie at
\[\omega=\frac{-6\cdot 47+i\sqrt{2\cdot 47}}{14},\quad \frac{-3\cdot 47+i\sqrt{2\cdot 47}}{17},\quad \frac{-47+i\sqrt{2\cdot 47}}{7}.\]
The circles through \(\varepsilon_1\), \(e_3\) and through \(e_3''\), \(\varepsilon_2\) have equations
\[\begin{aligned} (\varepsilon_1,e_3),\quad 6(\xi^{2}+\eta^{2})+226\xi+45\cdot 47&=0, \\ (e_3'',\varepsilon_2),\quad 7(\xi^{2}+\eta^{2})+132\xi+13\cdot 47&=0. \end{aligned}\]
The first is carried into the second by the hyperbolic substitution
\[\omega'=\frac{47\omega+19\cdot 47}{-5\omega-2\cdot 47}.\]

\Figs{\OneFig{FR3_488.38}{38}}
To avoid series with fractional exponents, we base the algebraic theory of degree \(47\) on the group defined by \(\gamma\equiv 0 \pmod{47}\). Using the expression \Go{en-eq-1077-1}{(1)} on \Go{en-f-FR3-427}{p. 427}, we then get three modular forms of the transformation group from the ambiguous class and the two pairs of opposite classes of discriminant \(D=-47\):
\[\begin{aligned} \varphi_1(\omega_1,\omega_2)&=\frac{2\pi}{\omega_2}(1+2q^{2}+2q^{8}+2q^{18}+2q^{24}+4q^{28}+\cdots), \\ \varphi_2(\omega_1,\omega_2)&=\frac{2\pi}{\omega_2}(1+2q^{4}+2q^{12}+2q^{14}+2q^{16}+2q^{18}+\cdots), \\ \varphi_3(\omega_1,\omega_2)&=\frac{2\pi}{\omega_2}(1+2q^{6}+2q^{8}+2q^{12}+2q^{16}+2q^{28}+\cdots). \end{aligned}\]
In the second series none of the powers \(q^{19}\) through \(q^{28}\) occur. Under a substitution of this transformation group, these forms \NFolio{FR3}{490}all acquire the same factor \(\left(\frac{\alpha}{47}\right)\). We prefer to work instead with the following three forms:
\[\begin{aligned} x(\omega_1,\omega_2)&=\tfrac{1}{2}(\varphi_1+\varphi_3), \\ y(\omega_1,\omega_2)&=\tfrac{1}{2}(\varphi_1-\varphi_3), \\ z(\omega_1,\omega_2)&=\tfrac{1}{2}(\varphi_2-\varphi_3), \end{aligned}\]
with series expansions
\[\begin{aligned} x(\omega_1,\omega_2)&=\frac{2\pi}{\omega_2}(1+q^{2}+q^{6}+2q^{8}+q^{12}+q^{16}+q^{18}+q^{24}+3q^{28}+\cdots), \\ y(\omega_1,\omega_2)&=\frac{2\pi}{\omega_2}(q^{2}-q^{6}-q^{12}-q^{16}+q^{18}+q^{24}+q^{28}+\cdots), \\ z(\omega_1,\omega_2)&=\frac{2\pi}{\omega_2}(q^{4}-q^{6}-q^{8}+q^{14}+q^{18}-q^{28}+\cdots). \end{aligned}\]

These three forms are linearly independent (by the foregoing series). By the rule on \Go{en-f-FR3-430}{p. 430} each has zeros of total order \(4\) on the transformation polygon \(\mathbf{T}\). If we take \(x\), \(y\), \(z\) to be homogeneous coordinates in the plane, in the sense of the theory of algebraic functions of \Sp{Brill} and \Sp{Noether}\Fn{See, for example, the ``Vorlesungen über die Theorie der elliptischen Modulfunktionen''\Qm{45} by \Sp{Klein} and \Sp{Fricke}, I, 533 ff.}\Qt{45}{``Lectures on the Theory of Elliptic Modular Functions''}, the transformation polygon \(\mathbf{T}\) is mapped onto a curve of degree four in that plane. Now if such a curve does not degenerate, its genus is at most \(p=3\), attained when it is free of singularities. But \(\mathbf{T}\) has \(p=4\), and we therefore conclude that the curve of degree four is a doubly covered conic or, in terms of \Sp{Riemann}'s theory, a two-sheeted surface with ten branch points to make \(p=4\). This agrees with the hyperelliptic character of \(\mathbf{T}\). The conic taken once, or the single sheet of the \Sp{Riemann} surface, represents the class polygon \(\mathbf{C}\), which indeed has \(p=0\).

We can also infer the existence of a homogeneous relation of degree two for \(x\), \(y\), \(z\) as follows. The five quadratic combinations \(y^{2}\), \(z^{2}\), \(xy\), \(yz\), \(zx\) vanish at the cusp \(i\infty\) and hence also at the second cusp \(0\) of \(\mathbf{T}\). We therefore have in
\[\int y^{2}\cdot(\omega,d\omega),\quad \int z^{2}\cdot(\omega,d\omega),\quad \cdots,\quad \int zx\cdot(\omega,d\omega)\]
five everywhere finite integrals of the hyperelliptic surface of genus \(p=4\). So there is a linear relation between \(y^{2}\), \(z^{2}\), \(xy\), \(yz\), \(zx\). From the series it follows at once that this relation is
\[xz-y^{2}=0.\]
Indeed, expand \((xz-y^{2})\) in ascending powers of \(q\), and no power with an exponent \(\leqq 16\) occurs. If \NFolio{FR3}{491}\((xz-y^{2})\) did not vanish identically, this expression would be an integral modular form of dimension \((-2)\) in \(\mathbf{T}\) with zeros of total order \(8\). Its series would therefore have to start with a power of \(q\) with exponent \(\leqq 16\).

By these results we have a univalent function of the class polygon in
\[\tau(\omega)=\frac{x}{y}=\frac{y}{z}=q^{-2}(1+q^{2}+q^{4}+2q^{6}+3q^{8}+3q^{10}+\cdots)\]
with a pole at the cusp \(i\infty\). At the same time
\[\varkappa y(\omega_1,\omega_2)+\lambda z(\omega_1,\omega_2)\]
gives us a family of prime forms with a fixed zero at the cusp \(i\infty\) and a movable first-order zero in \(\mathbf{C}\).

As usual, we get the second function \(\sigma(\omega)\) of the transformation polygon by differentiation. In fact,
\[-2\pi i\frac{d\tau}{(\omega,d\omega)}=\left(\frac{2\pi}{\omega_2}\right)^{2}q^{-2}(1-q^{4}-4q^{6}-9q^{8}-12q^{10}-\cdots)\]
is a modular form of dimension \((-2)\) of the transformation group that is no longer integral. It changes sign under \(W\) and has a first-order pole at the cusp \(i\infty\) and consequently at the cusp \(\omega=0\) as well. Thus it still has zeros of total order \(10\) in \(\mathbf{T}\). These zeros lie at the \(10\) points \(e\) giving the ten classes for \(D=-47\) and \(-188\), for these \(e\) are the only elliptic vertices of the class polygon. We get the branch form \(v\) by multiplying by the third power of \(z\):
\[v(\omega_1,\omega_2)=-2\pi iz^{3}\frac{d\tau}{(\omega,d\omega)}.\]
Since \(z\) has a second-order zero at the cusp \(i\infty\) of \(\mathbf{C}\) and vanishes nowhere else on the class polygon, the only other zero of \(v\) in \(\mathbf{C}\) besides the ten zeros of order \(\frac{1}{2}\) at the ten vertices \(e\) is a fifth-order zero at \(i\infty\). From the series for \(x\), \(y\), \(z\) we find the power series for \(v\):
\[\begin{aligned} v(\omega_1,\omega_2)=\left(\frac{2\pi}{\omega_2}\right)^{5}q^{10}(1&-3q^{2}-q^{4}+4q^{6}+3q^{8}+10q^{10}-16q^{12} \\ &-19q^{16}-q^{18}+30q^{20}-12q^{22}+\cdots). \end{aligned}\]
The zero at the cusp \(i\infty\) is necessary because a homogeneous polynomial of degree ten in \(y\) and \(z\) has a fixed zero of order \(10\) there. Now \(v^{2}\) is such a function. In the usual way we use the series to find
\[\begin{aligned} v^{2}=y^{10}&-6y^{9}z+11y^{8}z^{2}-24y^{7}z^{3}+19y^{6}z^{4}-16y^{5}z^{5}-13y^{4}z^{6} \\ &+30y^{3}z^{7}-38y^{2}z^{8}+28yz^{9}-11z^{10}. \end{aligned}\]
\NFolio{FR3}{492}The second function \(\sigma(\omega)\) of the transformation polygon is the quotient of \(v\) and \(z^{5}\):
\[\sigma=\sqrt{\tau^{10}-6\tau^{9}+11\tau^{8}-24\tau^{7}+19\tau^{6}-16\tau^{5}-13\tau^{4}+30\tau^{3}-38\tau^{2}+28\tau-11}.\]

The equation of degree ten that comes from setting the radicand equal to zero must now be reducible over the rational field, giving two equations of degree five. In fact, in this way we find the following \emph{resolvent equations of the class equation for the discriminants \(D=-47\) and \(D=-188\)}:
\[\begin{aligned} D&=-47,&\quad \tau^{5}-\tau^{4}+\tau^{3}+\tau^{2}-2\tau+1&=0, \\ D&=-188,&\quad \tau^{5}-5\tau^{4}+5\tau^{3}-15\tau^{2}+6\tau-11&=0. \end{aligned}\]
In assigning the two equations to the discriminants, note that the ambiguous class for \(D=-188\) must correspond to a real positive root \(\tau\).

Each of the two equations of degree five we have found is a Tschirnhaus resolvent of the other. They are cyclic in the quadratic field \((\mathfrak{R},i\sqrt{47})\) and have a \Sp{Galois} group isomorphic to the composition group \(\mathfrak{G}_{5}\). For example, if in the case \(D=-47\) the classes of forms \(K_0\), \(K_1\), \(K_2\), \(K_3\), \(K_4\) are those represented respectively by the reduced forms
\[(1,1,12),\quad (2,1,6),\quad (3,-1,4),\quad (3,1,4),\quad (2,-1,6)\]
then the rules of composition (cf. \Go{en-f-FR3-281}{pp. 281} ff.) readily show that \(K_\nu=K_1^{\nu}\) holds in general. So if we put the roots of the first equation of degree five in the order
\[\begin{gathered} \tau_0=\tau\left(\frac{-47+i\sqrt{47}}{2}\right),\quad \tau_1=\tau\left(\frac{-47+i\sqrt{47}}{4}\right),\quad \tau_2=\tau\left(\frac{47+i\sqrt{47}}{6}\right), \\ \tau_3=\tau\left(\frac{-47+i\sqrt{47}}{6}\right),\quad \tau_4=\tau\left(\frac{47+i\sqrt{47}}{4}\right), \end{gathered}\]
then after adjoining \(i\sqrt{47}\) the group of the equation of degree five is \(\mathfrak{G}_{5}\), generated by the cyclic substitution \((\tau_0,\penalty300 \tau_1,\penalty300 \tau_2,\penalty300 \tau_3,\penalty300 \tau_4)\). We can then solve the equation according to the rules in \GoV{I}{en-f-FR1-413}{I, 413} ff. If \(\varepsilon\) denotes the fifth root of unity \(e^{\frac{2i\pi}{5}}\), the fifth power of the \Sp{Lagrange} solvent
\[(\varepsilon,\tau)=\tau_0+\varepsilon^{-1}\tau_1+\varepsilon^{-2}\tau_2+\varepsilon^{-3}\tau_3+\varepsilon^{-4}\tau_4\]
belongs to the field \((\mathfrak{R},i\sqrt{47},\varepsilon)\). Adding the permutation \((\tau_1,\tau_4)\cdot(\tau_2,\tau_3)\) to \(\mathfrak{G}_{5}\) gives the \Sp{Galois} group \(\mathfrak{G}_{10}\) of our equation over the rational field. Thus the two expressions
\[(\varepsilon,\tau)^{5}+(\varepsilon^{-1},\tau)^{5},\quad (\varepsilon,\tau)^{5}\cdot(\varepsilon^{-1},\tau)^{5}\]
belong to the field \((\mathfrak{R},\varepsilon)\). To express them explicitly in the field \((\mathfrak{R},\varepsilon)\) we form the twelve forms, distinct only formally, \NFolio{FR3}{493}that each expression takes under all permutations of the \(\tau\), and take one twelfth of their sum. This is symmetric in the \(\tau\), so it can be calculated as an integer of the cyclotomic field. This gives a quadratic equation for \((\varepsilon,\tau)^{5}\) and \((\varepsilon^{-1},\tau)^{5}\), after which it is clear how the calculation proceeds.

The degrees of transformation \(s=39\), \(41\), \(50\), \(71\) also belong to the hyperelliptic cases. The first of these gives for \(D=-39\) the resolvent equation of the class equation given in \Go{en-eq-1039-32}{(32)} on \Go{en-f-FR3-410}{p. 410}, where it is already factored according to the genera and solved completely. Degrees \(41\) and \(50\) are unlikely to present much difficulty, but have yet to be treated. For \(s=71\) the equation of degree fourteen is known:
\[\begin{gathered} \tau^{14}+4\tau^{13}-2\tau^{12}-38\tau^{11}-77\tau^{10}-26\tau^{9}+111\tau^{8}+148\tau^{7}+\tau^{6} \\ -122\tau^{5}-70\tau^{4}+30\tau^{3}+40\tau^{2}+4\tau-11=0. \end{gathered}\]
Over the rational field it must split into two equations of degree seven, the resolvent equations of the class equations for \(D=-71\) and \(-284\). The factorization, however, has yet to be found\Fn{Cf. the work cited on \Go{en-f-FR3-490}{p. 490}, II, 470 ff.}.

\Head{\SecKey{2.5-s5}\HeadMark{2.5-h1207}{§ 5. Class Invariants of the Discriminant D = − 120}§ 5. Class Invariants of the Discriminant \(D=-120\).}
The developments so far might give the impression that the methods used here to calculate class fields and class invariants apply only when the class polygon has genus \(0\). One last example will show that this is by no means the case: degree \(s=30\) and the corresponding discriminant \(D=-120\). Here the class number is \(4\), all classes are ambiguous, and each forms a genus of its own. So the quartic class equation has only real solutions. By the theorems on splitting according to the genera, they are integers in the field \((\mathfrak{R},\sqrt{2},\sqrt{5})\). From this \Sp{splitting field} of the class equation, we get the class field by adjoining \(i\sqrt{3}\), or equivalently the third roots of unity.

1. \Sp{Class Polygon.} The polygon \(\overline{\mathbf{C}}\) for degree \(s=30\) is the dodecagon shown in \Go{en-fig-FR3_494.39}{Fig. 39} (\Go{en-f-FR3-494}{p. 494}), with four angles \(0\) and eight right angles. As usual, the sides for which there are reflections in the group \(\overline{\mathfrak{C}}\) are drawn with heavy lines. Along the lower boundary of \(\overline{\mathbf{C}}\) the circles of reflection occur from left to right in the order \(s_2\), \(s_3\), \(s_4\), \(\cdots\), \(s_8\), \(s_1\)\Fn{Where possible the labels of the sides \(s\), and later those of the vertices \(e\), have been entered in the figure.}, the last of which \NFolio{FR3}{494}belongs to the reflection \(W\). The first seven have the following equations and reflections:
\[\begin{aligned} (s_2),\quad \xi^{2}+\eta^{2}+29\xi+7\cdot 30&=0,\quad \omega'=\frac{29\overline{\omega}+14\cdot 30}{-2\overline{\omega}-29}, \\ (s_3),\quad 13(\xi^{2}+\eta^{2})+12\cdot 30\xi+83\cdot 30&=0,\quad \omega'=\frac{6\cdot 30\overline{\omega}+83\cdot 30}{-13\overline{\omega}-6\cdot 30}, \\ (s_4),\quad 19(\xi^{2}+\eta^{2})+16\cdot 30\xi+101\cdot 30&=0,\quad \omega'=\frac{8\cdot 30\overline{\omega}+101\cdot 30}{-19\overline{\omega}-8\cdot 30}, \\ (s_5),\quad 2(\xi^{2}+\eta^{2})+49\xi+10\cdot 30&=0,\quad \omega'=\frac{49\overline{\omega}+20\cdot 30}{-4\overline{\omega}-49}, \\ (s_6),\quad \xi^{2}+\eta^{2}+22\xi+4\cdot 30&=0,\quad \omega'=\frac{11\overline{\omega}+4\cdot 30}{-\overline{\omega}-11}, \\ (s_7),\quad \xi^{2}+\eta^{2}+19\xi+3\cdot 30&=0,\quad \omega'=\frac{19\overline{\omega}+6\cdot 30}{-2\overline{\omega}-19}, \\ (s_8),\quad 7(\xi^{2}+\eta^{2})+4\cdot 30\xi+17\cdot 30&=0,\quad \omega'=\frac{2\cdot 30\overline{\omega}+17\cdot 30}{-7\overline{\omega}-2\cdot 30}. \end{aligned}\]
The reflections for \(s_2\), \(s_5\), \(s_6\), and \(s_7\) are already in the transformation group \(\overline{\mathfrak{T}}\).

\Figs{\OneFig{FR3_494.39}{39}}
Let the sides \(s_2\) and \(s_3\) have the common vertex \(e_2\) and the sides \(s_4\) and \(s_5\) the common vertex \(e_3\). The vertices \(e_1\) and \(e_4\) are marked as such in the figure. The four points \(e_1\), \(e_2\), \(e_3\), and \(e_4\) lie respectively at
\[\omega=i\sqrt{30},\quad \frac{-8\cdot 30+i\sqrt{30}}{17},\quad \frac{-12\cdot 30+i\sqrt{30}}{29},\quad \frac{-4\cdot 30+i\sqrt{30}}{13}\]
and give the representative forms
\[(1,0,30),\quad (17,16\cdot 30,113\cdot 30),\quad (29,24\cdot 30,149\cdot 30),\quad (13,8\cdot 30,37\cdot 30)\]
\NFolio{FR3}{495}for the four classes of discriminant \(D=-120\). The last three forms are equivalent to the reduced forms \((2,0,15)\), \((5,0,6)\), \((3,0,10)\).

The side \(\sigma_1\) between \(s_3\) and \(s_4\) and the side marked \(\sigma_2\) in the figure pass through the points \(\varepsilon_1\) and \(\varepsilon_3\) located at
\[\omega=\frac{-7\cdot 15+i\sqrt{15}}{8},\quad \frac{-15+i\sqrt{15}}{2}\]
and have equations
\[5(\xi^{2}+\eta^{2})+132\xi+29\cdot 30=0,\quad \xi^{2}+\eta^{2}+12\xi+30=0.\]
The second goes into the first under the substitution
\[\sigma_2\rightarrow\sigma_1,\quad \omega'=\frac{13\overline{\omega}+3\cdot 30}{-\overline{\omega}-7}\]
which is already in \(\overline{\mathfrak{T}}\) and which, together with the ten reflections, gives a system of generating substitutions for \(\overline{\mathfrak{C}}\).

Attaching the mirror image of the polygon along the imaginary \(\omega\)-axis gives the class polygon \(\mathbf{C}\). Let \(\sigma_1'\) and \(\sigma_2'\) be the sides symmetric to \(\sigma_1\) and \(\sigma_2\). Then \(\sigma_2\) is paired with \(\sigma_1'\) and \(\sigma_1\) with \(\sigma_2'\) by the hyperbolic substitutions already in \(\mathfrak{T}\):
\[\sigma_2\rightarrow\sigma_1',\quad \omega'=\frac{13\omega+90}{\omega+7};\quad \sigma_1\rightarrow\sigma_2',\quad \omega'=\frac{7\omega+90}{\omega+13}.\]
Each other side of \(\mathbf{C}\) is paired with its counterpart across the imaginary \(\omega\)-axis. If we picture this pairing of the sides of \(\mathbf{C}\), the annular connectivity of the polygon and hence its genus \(1\) are immediately apparent.

2. \Sp{Extension of the Group.} The group \(\overline{\mathfrak{C}}\) can be extended twice more. For each of the two circles marked \(\sigma_3\) and \(\sigma_4\) in the figure is a circle of symmetry of the polygon \(\overline{\mathbf{C}}\), as the figure makes immediately plain and the details below confirm. We arrive at the largest extended group available here, which we denote by \(\overline{\mathfrak{E}}\). Its ``DB'' is the hexagon of circular arcs with vertices \(i\infty\), \(e_1\), \(\varepsilon_2\), \(\varepsilon_3\), \(\varepsilon_4\), \(\varepsilon_5\) (cf. \Go{en-fig-FR3_494.39}{Fig. 39}). We call this hexagon \(\overline{\mathbf{E}}\), and all its sides are circles of reflection of the group \(\overline{\mathfrak{E}}\). The equations and reflections of \(\sigma_2\), \(\sigma_3\), and \(\sigma_4\) are
\[\begin{aligned} (\sigma_2),\quad \xi^{2}+\eta^{2}+12\xi+30&=0,\quad \omega'=\frac{6\overline{\omega}+30}{-\overline{\omega}-6}, \\ (\sigma_3),\quad \xi^{2}+\eta^{2}+20\xi+3\cdot 30&=0,\quad \omega'=\frac{10\overline{\omega}+3\cdot 30}{-\overline{\omega}-10}, \\ (\sigma_4),\quad \xi^{2}+\eta^{2}+30\xi+7\cdot 30&=0,\quad \omega'=\frac{15\overline{\omega}+7\cdot 30}{-\overline{\omega}-15}. \end{aligned}\]
These are the reflections \(\overline{W}\) of degrees \(6\), \(10\), and \(15\) transformed to \((\omega+6)\), \((\omega+10)\), and \((\omega+15)\), respectively. All the angles of the hexagon \NFolio{FR3}{496}are right angles except for angle \(0\) at the cusp \(i\infty\). The vertices \(\varepsilon_2\), \(\varepsilon_3\), \(\varepsilon_4\), \(\varepsilon_5\) lie at
\[\omega=-5+i\sqrt{5},\quad \frac{-15+i\sqrt{15}}{2},\quad -12+i\sqrt{6},\quad -15+i\sqrt{15}.\]
Let \(S\), \(T\), \(U\), \(V\), \(W\) be the substitutions of period \(2\) belonging to the vertices \(\varepsilon_5\), \(\varepsilon_4\), \(\varepsilon_3\), \(\varepsilon_2\), \(e_1\). Their forms are
\[\begin{gathered} (S)\quad \omega'=\frac{15\omega+8\cdot 30}{-\omega-15},\quad (T)\quad \omega'=\frac{12\omega+5\cdot 30}{-\omega-12}, \\ (U)\quad \omega'=\frac{15\omega+4\cdot 30}{-2\omega-15},\quad (V)\quad \omega'=\frac{5\omega+30}{-\omega-5},\quad (W)\quad \omega'=\frac{30}{-\omega}. \end{gathered}\]
The substitutions \(S\), \(T\), \(V\) are the substitutions \(W\) of degrees \(15\), \(6\), and \(5\) transformed to \((\omega+15)\), \((\omega+12)\), and \((\omega+5)\), respectively.

Attaching the mirror image of the polygon \(\overline{\mathbf{E}}\) along the imaginary \(\omega\)-axis gives the ``DB'' of a group \(\mathfrak{E}\). In this ``DB,'' which we will denote by \(\mathbf{E}\), each side is matched with its symmetric counterpart, \emph{so that the genus is \(0\)}. This is fundamental for the algebraic theory.

\Figs{\OneFig{FR3_496.40}{40}}
Finally, four divisors of index \(2\) in \(\mathfrak{E}\) matter for the algebraic argument. We will denote them by \(\mathfrak{G}_{1}\), \(\mathfrak{G}_{2}\), \(\mathfrak{G}_{3}\), and \(\mathfrak{G}_{4}\). They all contain \(\mathfrak{T}\) as a divisor of index \(4\), while the class group is contained only in \(\mathfrak{G}_{3}\) and \(\mathfrak{G}_{4}\), in each case as a divisor of index \(2\). We characterize these groups by their ``DB.'' \Go{en-fig-FR3_496.40}{Fig. 40} serves for \(\mathfrak{G}_{1}\) and \(\mathfrak{G}_{2}\), with the following pairings of the lower boundary curves\Fn{The side \(f\) lies between \(e\) and \(g\). Likewise, \(f'\) lies between the sides \(e'\) and \(g'\).}:
\[\begin{aligned} &(\mathfrak{G}_{1})\quad a\leftrightarrow a',\quad b\leftrightarrow b',\quad c\leftrightarrow c',\quad d\leftrightarrow d',\quad e\leftrightarrow e',\quad f\leftrightarrow f',\quad g\leftrightarrow g', \\ &(\mathfrak{G}_{2})\quad a\leftrightarrow a',\quad b\leftrightarrow e,\quad b'\leftrightarrow e',\quad c\leftrightarrow d,\quad c'\leftrightarrow d',\quad f\leftrightarrow f',\quad g\leftrightarrow g'. \end{aligned}\]
Similarly, \Go{en-fig-FR3_497.41}{Fig. 41} serves for both \(\mathfrak{G}_{3}\) and \(\mathfrak{G}_{4}\), with the following pairings\Fn{The labels \(d\) and \(d'\) could not be entered in the figure.}:
\[\begin{aligned} &(\mathfrak{G}_{3})\quad a\leftrightarrow a',\quad b\leftrightarrow b',\quad c\leftrightarrow c',\quad d\leftrightarrow d',\quad e\leftrightarrow e',\quad f\leftrightarrow g,\quad f'\leftrightarrow g',\quad h\leftrightarrow h', \\ &(\mathfrak{G}_{4})\quad a\leftrightarrow b,\quad a'\leftrightarrow b',\quad c\leftrightarrow c',\quad d\leftrightarrow d',\quad e\leftrightarrow e',\quad f\leftrightarrow f',\quad g\leftrightarrow g',\quad h\leftrightarrow h'. \end{aligned}\]
\NFolio{FR3}{497}\emph{All these polygons have genus \(0\).} The first two each have two cusps, at \(\omega=i\infty\) and \(\omega=0\). The last two have the cusp \(\omega=i\infty\) and additionally the cusp cycle \(\pm 10\). Of the five substitutions \(S\), \(T\), \(U\), \(V\), \(W\), the two missing from \(\mathfrak{G}_{1}\) are \(V\) and \(W\), from \(\mathfrak{G}_{2}\) they are \(T\) and \(W\), from \(\mathfrak{G}_{3}\) they are \(T\) and \(V\), and from \(\mathfrak{G}_{4}\) they are \(S\) and \(U\). It may seem surprising that we exclude two other groups that can be defined similarly by their ``DB.'' The reason is that here we have to work only with groups that contain the transformation group \(\mathfrak{T}\) as a divisor. Now \(S\cdot U\) is a substitution of \(\mathfrak{T}\), so the groups that come into consideration must contain both \(S\) and \(U\) or neither.

\Figs{\OneFig{FR3_497.41}{41}}
3. \Sp{Algebraic Foundations.} We write the substitutions \(S\), \(T\), \(U\), \(V\), \(W\) in homogeneous form with period \(2\):
\[\begin{aligned} (S)\quad i\sqrt{15}\omega_1'&=15\omega_1+240\omega_2,&\quad i\sqrt{15}\omega_2'&=-\omega_1-15\omega_2, \\ (T)\quad i\sqrt{6}\omega_1'&=12\omega_1+150\omega_2,&\quad i\sqrt{6}\omega_2'&=-\omega_1-12\omega_2, \\ (U)\quad i\sqrt{15}\omega_1'&=15\omega_1+120\omega_2,&\quad i\sqrt{15}\omega_2'&=-2\omega_1-15\omega_2, \\ (V)\quad i\sqrt{5}\omega_1'&=5\omega_1+30\omega_2,&\quad i\sqrt{5}\omega_2'&=-\omega_1-5\omega_2, \\ (W)\quad i\sqrt{30}\omega_1'&=30\omega_2,&\quad i\sqrt{30}\omega_2'&=-\omega_1. \end{aligned}\]
As is easy to calculate, the five substitutions \(S\), \(T\), \(\cdots\) permute the eight modular forms \(\Delta_1\), \(\Delta_2\), \(\Delta_3\), \(\Delta_5\), \(\Delta_6\), \(\Delta_{10}\), \(\Delta_{15}\), \(\Delta_{30}\) involved here up to constant factors. We tabulate the factors and permutations:
\[\begin{array}{c||c|c|c|c|c} \hline\hline & S & T & U & V & W \\ \hline\hline \Delta_1 & 15^{-6}\Delta_{15} & 6^{-6}\Delta_6 & 15^{-6}\Delta_{15} & 5^{-6}\Delta_5 & 30^{-6}\Delta_{30} \\ \Delta_2 & 15^{-6}\Delta_{30} & 2^{6}\cdot 3^{-6}\Delta_3 & 15^{-6}\Delta_{30} & 5^{-6}\Delta_{10} & 2^{6}\cdot 15^{-6}\Delta_{15} \\ \Delta_3 & 3^{6}\cdot 5^{-6}\Delta_5 & 2^{-6}\cdot 3^{6}\Delta_2 & 3^{6}\cdot 5^{-6}\Delta_5 & 5^{-6}\Delta_{15} & 3^{6}\cdot 10^{-6}\Delta_{10} \\ \Delta_5 & 3^{-6}\cdot 5^{6}\Delta_3 & 6^{-6}\Delta_{30} & 3^{-6}\cdot 5^{6}\Delta_3 & 5^{6}\Delta_1 & 5^{6}\cdot 6^{-6}\Delta_6 \\ \Delta_6 & 3^{6}\cdot 5^{-6}\Delta_{10} & 6^{6}\Delta_1 & 3^{6}\cdot 5^{-6}\Delta_{10} & 5^{-6}\Delta_{30} & 5^{-6}\cdot 6^{6}\Delta_5 \\ \Delta_{10} & 3^{-6}\cdot 5^{6}\Delta_6 & 2^{6}\cdot 3^{-6}\Delta_{15} & 3^{-6}\cdot 5^{6}\Delta_6 & 5^{6}\Delta_2 & 3^{-6}\cdot 10^{6}\Delta_3 \\ \Delta_{15} & 15^{6}\Delta_1 & 2^{-6}\cdot 3^{6}\Delta_{10} & 15^{6}\Delta_1 & 5^{6}\Delta_3 & 2^{-6}\cdot 15^{6}\Delta_2 \\ \Delta_{30} & 15^{6}\Delta_2 & 6^{6}\Delta_5 & 15^{6}\Delta_2 & 5^{6}\Delta_6 & 30^{6}\Delta_1 \end{array}\]
The action of \(S\) and \(U\) is the same, as it must be.

\NFolio{FR3}{498}This table lets us form at once a pair of modular forms for each of the four groups \(\mathfrak{G}_{1}\), \(\mathfrak{G}_{2}\), \(\mathfrak{G}_{3}\), \(\mathfrak{G}_{4}\), from the following products of the forms \(\Delta\):
\[\begin{aligned} (\mathfrak{G}_{1}),&\quad \Delta_1\Delta_6\Delta_{10}\Delta_{15},&\quad &\Delta_2\Delta_3\Delta_5\Delta_{30}, \\ (\mathfrak{G}_{2}),&\quad 2^{12}\Delta_1\Delta_3\Delta_5\Delta_{15},&\quad &2^{-12}\Delta_2\Delta_6\Delta_{10}\Delta_{30}, \\ (\mathfrak{G}_{3}),&\quad \Delta_1\Delta_2\Delta_{15}\Delta_{30},&\quad &\Delta_3\Delta_5\Delta_6\Delta_{10}, \\ (\mathfrak{G}_{4}),&\quad \Delta_1\Delta_5\Delta_6\Delta_{30},&\quad &\Delta_2\Delta_3\Delta_{10}\Delta_{15}. \end{aligned}\]
In fact, the two products for \(\mathfrak{G}_{1}\) remain invariant under \(S\), \(T\), and \(U\), and so on. Each of the substitutions \(S\), \(T\), \(U\), \(V\), \(W\) missing from a given \(\mathfrak{G}\) simply interchanges the two forms. To make this happen we have included the powers of \(2\) as factors for \(\mathfrak{G}_{2}\). Each polygon has only two cusps or one cusp and one cusp cycle, and only there can the products of the forms \(\Delta\) vanish. In each case the quotient of the two products is therefore a power of a univalent function of the group \(\mathfrak{G}\). Now \(\Delta_\nu\) has a zero of order \(30\cdot\nu^{-1}\) at \(\omega=i\infty\) in the polygon. A quick count gives the following univalent functions for our four groups:
\[\begin{aligned} (\mathfrak{G}_{1}),\quad w(\omega)&=\sqrt[8]{\frac{\Delta_2\Delta_3\Delta_5\Delta_{30}}{\Delta_1\Delta_6\Delta_{10}\Delta_{15}}}, \\ (\mathfrak{G}_{2}),\quad x(\omega)&=\tfrac{1}{2}\sqrt[24]{\frac{\Delta_2\Delta_6\Delta_{10}\Delta_{30}}{\Delta_1\Delta_3\Delta_5\Delta_{15}}}, \\ (\mathfrak{G}_{3}),\quad y(\omega)&=\sqrt[24]{\frac{\Delta_3\Delta_5\Delta_6\Delta_{10}}{\Delta_1\Delta_2\Delta_{15}\Delta_{30}}}, \\ (\mathfrak{G}_{4}),\quad z(\omega)&=\sqrt[12]{\frac{\Delta_2\Delta_3\Delta_{10}\Delta_{15}}{\Delta_1\Delta_5\Delta_6\Delta_{30}}}. \end{aligned}\]
In each case the pole is at the cusp \(i\infty\).

Each of these functions goes to its reciprocal, up to a multiplicative root of unity, under the two substitutions among \(S\), \(T\), \(\cdots\) that are absent from its group \(\mathfrak{G}\). This root of unity is \(1\) in every case if, as we intend, we take all four functions to be real and positive on the imaginary \(\omega\)-axis. For \(w\), for example, the root of unity is then the square of the positive real value \(w(i\sqrt{30})\), so it is \(1\). The other cases are similar. For \(\mathfrak{G}_{4}\), for instance, we use the fact that \(z\) is real at the vertex \(\varepsilon_3\). It follows at once that
\[w+\frac{1}{w},\quad x+\frac{1}{x},\quad y+\frac{1}{y},\quad z+\frac{1}{z}\]
gives four univalent functions of \(\mathfrak{E}\), all with their pole at the cusp \(\omega=i\infty\). So all are linear polynomials in any one of them, say the last, which we will call \(\tau(\omega)\). \NFolio{FR3}{499}In each case the first two terms of the series suffice to determine the numerical coefficients of these linear functions\Fn{Of course, we will take a few more terms of the series to check the work so far.}. We arrive at the equations
\[y+\frac{1}{y}=\tau-1,\quad 2\left(x+\frac{1}{x}\right)=\tau-3,\quad w+\frac{1}{w}=\tau-5.\]

Accordingly, the following four quadratic equations give \(w\), \(x\), \(y\), \(z\) in terms of the univalent function \(\tau(\omega)\) of the group \(\mathfrak{E}\):
\[\begin{aligned} w^{2}-(\tau-5)w+1&=0,&\quad 2x^{2}-(\tau-3)x+2&=0, \\ y^{2}-(\tau-1)y+1&=0,&\quad z^{2}-\tau z+1&=0. \end{aligned}\]
If we set the discriminant of the first equation equal to \(0\), we get a quadratic equation for \(\tau\). Its roots are the two values of \(\tau\) at the vertices \(e_1\) and \(\varepsilon_2\), for these give the branch points of the \(w\)-plane that covers the \(\tau\)-plane twice. Treating the other three equations in the same way, we arrive at the following four quadratic equations. Beside each are the two values of \(\omega\) that belong to its roots:
\[\begin{aligned} \tau^{2}-10\tau+21&=0,&\quad \omega&=i\sqrt{30},&\quad \omega&=-5+i\sqrt{5}, \\ \tau^{2}-6\tau-7&=0,&\quad \omega&=i\sqrt{30},&\quad \omega&=-12+i\sqrt{6}, \\ \tau^{2}-2\tau-3&=0,&\quad \omega&=-5+i\sqrt{5},&\quad \omega&=-12+i\sqrt{6}, \\ \tau^{2}-4&=0,&\quad \omega&=\frac{-15+i\sqrt{15}}{2},&\quad \omega&=-15+i\sqrt{15}. \end{aligned}\]
As they must, any two of the first three equations share a root. This gives the following vertex values of \(\tau\):
\[\begin{gathered} \tau(i\sqrt{30})=7,\quad \tau(-5+i\sqrt{5})=3,\quad \tau\left(\frac{-15+i\sqrt{15}}{2}\right)=2, \\ \tau(-12+i\sqrt{6})=-1,\quad \tau(-15+i\sqrt{15})=-2. \end{gathered}\]
By solving the quadratic equations for \(w\), \(x\), \(\cdots\), we also find the vertex values of these functions. Let us again tabulate the results:
\[\begin{array}{c||c|c|c|c|c} \hline\hline \rule{0pt}{14pt}\omega & i\sqrt{30} & -5+i\sqrt{5} & \frac{-15+i\sqrt{15}}{2} & -12+i\sqrt{6} & -15+i\sqrt{15} \\[4pt] \hline\hline \rule{0pt}{14pt}w & 1 & -1 & \frac{-3-\sqrt{5}}{2} & -3-2\sqrt{2} & \frac{-7-3\sqrt{5}}{2} \\[7pt] x & 1 & i & \frac{-1+i\sqrt{15}}{4} & -1 & -2 \\[7pt] y & 3+2\sqrt{2} & 1 & \frac{1+i\sqrt{3}}{2} & -1 & \frac{-3-\sqrt{5}}{2} \\[7pt] z & \frac{7+3\sqrt{5}}{2} & \frac{3+\sqrt{5}}{2} & 1 & \frac{-1+i\sqrt{3}}{2} & -1 \end{array}\]
\NFolio{FR3}{500}The irrational quantities \(\sqrt{2}\), \(i\sqrt{3}\), \(\sqrt{5}\) characteristic of the class field already appear here. These vertex values, incidentally, are all units except for \(x(-15+i\sqrt{15})\).

4. \Sp{Calculation of the Class Invariants.} With these preparations, calculating the class invariants for the discriminant \(-120\) is extremely simple. We use the function \(\tau_{15}\) of degree of transformation \(15\) introduced on \Go{en-f-FR3-449}{p. 449}, and let the present substitution \(W\) carry it into \(\tau_{15}'\). We then have
\[\tau_{15}(\omega)=\sqrt[8]{\frac{\Delta_3\Delta_5}{\Delta_1\Delta_{15}}},\quad \tau_{15}'(\omega)=\sqrt[8]{\frac{\Delta_6\Delta_{10}}{\Delta_2\Delta_{30}}}\]
where the roots are to be taken real and positive on the imaginary \(\omega\)-axis. This at once gives
\[\frac{\tau_{15}}{\tau_{15}'}=w(\omega),\quad \tau_{15}\cdot\tau_{15}'=y(\omega)^{3}\]
and hence
\[\tau_{15}(\omega)=\sqrt{y^{3}\cdot w}\]
where the root is again taken positive on the imaginary axis.

For \(\omega=i\sqrt{30}\) the last table gives
\[\tau_{15}(i\sqrt{30})=(1+\sqrt{2})^{3}=7+5\sqrt{2}.\]
From this we must next calculate the function \(\sigma_{15}\) used for \(s=15\). By \Go{en-f-FR3-450}{p. 450} we can define it by the square root
\[\sigma_{15}(\omega)=\tau_{15}\sqrt{\left(\tau_{15}+\frac{1}{\tau_{15}}\right)^{2}-10\left(\tau_{15}-\frac{1}{\tau_{15}}\right)-15}.\]
At \(\omega=i\sqrt{30}\) we find the value
\[\sigma_{15}(i\sqrt{30})=3\sqrt{5}(7+5\sqrt{2})=3\sqrt{5}\tau_{15}(i\sqrt{30}).\]
We proceed to the function \(\tau_5\) of degree \(s=5\) by means of the equation also proved on \Go{en-f-FR3-450}{p. 450},
\[2\tau_5(\omega)=\tau_{15}\left(\tau_{15}+\frac{1}{\tau_{15}}\right)\left(\tau_{15}-\frac{1}{\tau_{15}}-9\right)+\left(\tau_{15}-\frac{1}{\tau_{15}}-4\right)\sigma_{15}\]
and find for \(\omega=i\sqrt{30}\) the value
\[\tau_5(i\sqrt{30})=5\sqrt{5}(3+\sqrt{10})(1+\sqrt{2})^{3}.\]
Finally we pass to \(j(\omega)\) itself by the equation
\[j(\omega)=\tau_5^{2}\left(\tau_5+\frac{5}{\tau_5}+10\right)^{3}\]
and find for \(\omega=i\sqrt{30}\):
\[\begin{gathered} j(i\sqrt{30})=2^{3}\cdot 3^{3}\cdot 5\sqrt{5}(1+\sqrt{2})^{6}(3+\sqrt{10})^{2} \\ \cdot(91+60\sqrt{2}+45\sqrt{5}+28\sqrt{10})^{3}. \end{gathered}\]

\NFolio{FR3}{501}Thus, as it must be, the value we have obtained for \(j(i\sqrt{30})\) is an integer of the biquadratic field \((\mathfrak{R},\sqrt{2},\sqrt{5})\). From this we find the other three class invariants of discriminant \(D=-120\) by changing the signs of \(\sqrt{2}\) and \(\sqrt{5}\). Each combination of signs of course determines a sign for \(\sqrt{10}\). \emph{The four class invariants of discriminant \(D=-120\) are}
\[\begin{aligned} j(i\sqrt{30})&=2^{3}\cdot 3^{3}\cdot 5\sqrt{5}(1+\sqrt{2})^{6}(3+\sqrt{10})^{2}(15(3\sqrt{5}+4\sqrt{2}) \\ &\quad+7(13+4\sqrt{10}))^{3}, \\ j\left(\frac{i\sqrt{30}}{2}\right)&=2^{3}\cdot 3^{3}\cdot 5\sqrt{5}(1+\sqrt{2})^{6}(3-\sqrt{10})^{2}(15(3\sqrt{5}-4\sqrt{2}) \\ &\quad-7(13-4\sqrt{10}))^{3}, \\ j\left(\frac{i\sqrt{30}}{3}\right)&=2^{3}\cdot 3^{3}\cdot 5\sqrt{5}(1-\sqrt{2})^{6}(3+\sqrt{10})^{2}(15(3\sqrt{5}+4\sqrt{2}) \\ &\quad-7(13+4\sqrt{10}))^{3}, \\ j\left(\frac{i\sqrt{30}}{5}\right)&=2^{3}\cdot 3^{3}\cdot 5\sqrt{5}(1-\sqrt{2})^{6}(3-\sqrt{10})^{2}(15(3\sqrt{5}-4\sqrt{2}) \\ &\quad+7(13-4\sqrt{10}))^{3}. \end{aligned}\]
The following approximations to the last three class invariants show that the assignment is correct:
\[\begin{gathered} j\left(\frac{i\sqrt{30}}{2}\right)=29673620,7\cdots, \\ j\left(\frac{i\sqrt{30}}{3}\right)=95724,64\cdots,\quad j\left(\frac{i\sqrt{30}}{5}\right)=1922,9035\cdots. \end{gathered}\]

\ShortRule
The method followed in \Go{en-2.5-s2}{§§ 2} through \Go{en-2.5-s5}{5} can be used to treat many more degrees of transformation. When \(s\) is prime, the shapes of the class polygons are relatively easy to find, while the analytic and algebraic theory is harder to get at, since one must go back to modular forms of the kind described on \Go{en-f-FR3-427}{pp. 427} ff. At composite degrees \(s\) the reverse happens. The shapes of the class polygons are harder to determine, while the algebraic theory is made easier by the option of going back to degrees that divide them\Fn{Substantial progress has recently been made in this area by systematically using extensions of the class groups. These extensions have proved to be closely related to the division of quadratic forms into genera. They also give us methods that take us considerably further in the geometry and theory of functions for the individual degrees of transformation. I have discussed the details for degrees 42, 70, and 105 and for the corresponding class invariants in two papers: ``Über die Berechnung der Klasseninvarianten''\Qm{46} (for the centenary of \Sp{Abel}'s discovery of complex multiplication), in Acta mathem., vol. 52, p. 257, and ``Transformation der elliptischen Funktionen bei zusammengesetztem Grade,'' which will shortly appear in Mathem. Annalen.}\Qt{46}{``On the computation of the class invariants''}.

\NFolio{FR3}{502}Finally, note that the formulas for the transformation of \(n\)th degree give a rule for calculating class invariants of discriminant \(n^{2}D\) from those of discriminant \(D\). For example, in the formulas for \(n=3\) on \Go{en-f-FR3-394}{pp. 394} ff., write \(x\) as an abbreviation for \(\sqrt[3]{\tau+1}\). The following rule is then easy to prove. If \(\sqrt[3]{j(\omega)}\) is chosen real on the imaginary \(\omega\)-axis, we have
\[j\left(\frac{\omega}{3}\right)=27\frac{x^{3}(9x^{3}-8)^{3}}{x^{3}-1}\]
where \(x\) is the root of the quartic equation
\[3x^{4}-\sqrt[3]{j(\omega)}x^{3}+24x+\sqrt[3]{j(\omega)}=0.\]
that is likewise chosen real on that axis. For example, return to the five rational class invariants calculated above for discriminants \(D=-16\), \(-19\), \(-28\), \(-43\), \(-67\). For the five discriminants \(-144\), \(-171\), \(\cdots\) we get the following resolvent equations of the class equations:
\[\begin{aligned} D&=-144,&\quad x^{4}-22x^{3}+8x+22&=0, \\ D&=-171,&\quad x^{4}+32x^{3}+8x-32&=0, \\ D&=-252,&\quad x^{4}-85x^{3}+8x+85&=0, \\ D&=-387,&\quad x^{4}+320x^{3}+8x-320&=0, \\ D&=-603,&\quad x^{4}+1760x^{3}+8x-1760&=0. \end{aligned}\]
The factorizations according to the genera are
\[\begin{aligned} x^{2}-(11\pm 7\sqrt{3})x+(13\pm 7\sqrt{3})&=0, \\ x^{2}+2(8\pm\sqrt{57})x-2(7\pm\sqrt{57})&=0, \\ x^{2}-\frac{85\pm 19\sqrt{21}}{2}x+\frac{89\pm 19\sqrt{21}}{2}&=0, \\ x^{2}+2(80\pm 7\sqrt{129})x-2(79\pm 7\sqrt{129})&=0, \\ x^{2}+2(440\pm 31\sqrt{201})x-2(439\pm 31\sqrt{201})&=0. \end{aligned}\]
When applying the rule, always check first which discriminant \(j\left(\frac{\omega}{3}\right)\) belongs to if you substitute any class invariant for \(j(\omega)\).

\selectlanguage{english}\frenchspacing
\UnitStart{X}{INDEX}{Index}
\Source{Braunschweig: Vieweg, 1928, pp.~503--506}
\PaperTitle{\NFolio{FR3}{503}Index.}
\Center{[A dash repeats the entry word. The numbers refer to pages. Under each entry, references appear in increasing order of page number.]}
\Sp{Image field} of a prime ideal 112.

\Sp{Abelian group of ideal classes} 128.

\Sp{Algebraic.} --- field 3. --- number 3.

\Sp{Analytic construction rules} for integral modular forms 427 ff.

\Sp{Equivalence} of ideals 126. --- of quadratic forms 264.

\Sp{Basis} of a number field 11. --- of an ideal 16, 23.

\Sp{Basis ratio} \(\omega\) in quadratic fields 262.

\Sp{Bilinear substitutions} in the composition of forms 282.

\Sp{Characters} of the classes of forms 286. Individual {---}, total {---} 288.

\Sp{Characteristic numbers} of a prime ideal relative to a number in the ring 71.

\Sp{Different} of an algebraic number 8. --- of a number field 84, 115 ff., of the image field 116 ff.

\Sp{Differentiation procedure} for calculating modular forms 437.

\Sp{Dirichlet series} 151.

\Sp{Dirichlet's unit theorem} 141.

\Sp{Discriminant} of an algebraic number 9. --- of a field 11. --- for a quadratic field 236. --- of a quadratic form 263. --- of the transformation equation 335. ---s of the same stem 364.

\Sp{Dedekind's discriminant theorem} 119.

\Sp{Double modulus} 41.

\Sp{Duplication} of a class of forms 358.

\Sp{Intersection} of two systems of numbers 160.

\Sp{Vertex cycle} of a polygon 312.

\Sp{Units} of a field 12, 131 ff. Concept of a system of independent --- 133. --- in cyclotomic fields 200 ff. --- in real quadratic fields 233.

\Sp{Unit ideal} 16.

\Sp{Unit divisor} in polynomial congruences \(\mkern-8mu\mon{p^{\nu}}\) 61.

\Sp{Individual characters} of a class of forms 288.

\Sp{Finiteness of the number of ideal classes} 128.

\Sp{Extension of the class group} 416.

\Sp{Extended ideal} 157.

\Sp{Fermat's theorem,} generalization to algebraic fields 34, for polynomial congruences with a double modulus 48.

\Sp{Forms} of a field 158. Quadratic --- 261 ff. Primitive, derived quadratic --- 263.

\Sp{Conductor} of a ring 86, in the relative case 168.

\Sp{Polynomial congruences} with a double modulus 41. Relation of --- to numerical congruences 52 ff.

\Sp{Galois number field} 4. Relative {---} --- 161. Detailed theory of --- ---s 169 ff.

\Sp{Algebraic integer} 4.

\Sp{Integral modular forms} 427, number of their zeros 430.

\Sp{Gauss sums} 242.

\Sp{Belonging.} Prime number --- to the exponent \(\nu\) 333.

\Sp{Genus} of the transformation polygon 304, of the class polygon 313.

\Sp{Genera} of quadratic forms 289, their number 291.

\NFolio{FR3}{504}\Sp{Degree} of an algebraic number 3, of an algebraic number field 3. --- of a prime ideal 28.

\Sp{Limit formula} of Dirichlet and Dedekind 149.

\Sp{Fundamental units} of a field 141.

\Sp{Fundamental ideal} 84.

\Sp{Fundamental number} of a field 11, 116, of the image field 116.

\Sp{Group} of a Galois number field 169. Decomposition {---} 171. Inertia {---} 171. Ramification {---} 178.

\Sp{Principal form, principal class} for quadratic forms 268.

\Sp{Principal genus} for quadratic forms 289.

\Sp{Principal ideal} 16.

\Sp{Principal class of ideals} 126.

\Sp{Principal congruence group} 293.

\Sp{Fundamental theorem of ideal theory} 20.

\Sp{Principal transformation} 297.

\Sp{Ideal.} Concept of an --- 15. Principal {---} 16. Unit {---} 16. Multiplication of ---s 17. Coprime ---s 19. Prime {---} 19. Fractional ---s 79. Primitive, derived ---s in quadratic fields 275.

\Sp{Ideal numbers} in Dedekind's sense 129.

\Sp{Ideal classes} 126, their composition 126. Number of --- in cyclotomic fields 215 ff., in quadratic fields 244 ff. Decomposition of --- in the \(n\)th ring of a quadratic field 256 ff.

\Sp{Index} of an integer of the field 52.

\Sp{Content} of a form 158.

\Sp{Irreducibility} for polynomials \(\mkern-8mu\mon{p^{\nu}}\) 62. --- of the class equation 351 ff.

\Sp{Chains} of reduced quadratic forms 271.

\Sp{Classification} of ideals 126. --- of quadratic forms 264.

\Sp{Class equation} 317, 323 ff. --- of discriminant \(D\) 330, its algebraic solvability 330, its irreducibility 351 ff., its algebraic character 356 ff.

\Sp{Class group of \(s\)th level} 305.

\Sp{Class invariant} 317, its integrality 324. Relations among ---s with the same \(D\) 341 ff. ---s of discriminants of the same stem 366 ff. Numerical calculation of ---s 390 ff.

\Sp{Class field} 317.

\Sp{Class polygon of \(s\)th level} 305, its relation to the classes of forms 311 ff., its genus 313.

\Sp{Commutator} of two permutations 363. {---} group 363.

\Sp{Complex multiplication} 292.

\Sp{Composition} of ideal classes 126, of quadratic forms for \(D<0\) 281 ff.

\Sp{Composition groups} of stem ideals and ring ideals 261. --- for quadratic forms 285.

\Sp{Congruences} modulo an ideal 25, 33 ff. Polynomial {---} 41.

\Sp{Conjugate} algebraic numbers and fields 4.

\Sp{Field.} Concept of a --- 2. Rational --- 2. Algebraic --- 3. Decomposition {---} 172. Inertia {---} 172. Ramification {---} 178.

\Sp{Different of the field} 84.

\Sp{Cyclotomic fields} 190 ff. --- of roots of unity of prime degree 190, of prime power degree 194, of arbitrary degree 196. Algebraic character of --- 205 ff. --- in the extended sense 206.

\Sp{Kronecker's theorem} on Abelian fields 206.

\Sp{Lagrange solvents} in cyclotomic fields 211.

\Sp{Legendre symbol} 228, Jacobi's generalization 231.

\Sp{Linearly independent numbers} 9.

\Sp{Points of the fine lattice} 145.

\Sp{Minkowski's theorem} 122 ff. --- --- on the discriminant of the field 130.

\Sp{Modular function of \(s\)th level} 297.

\Sp{Modular group} 262. ---, reduced \(\mkern-8mu\mon{s}\) 296.

\Sp{Multiplier equations} 339 ff.

\Sp{Normal field} 4.

\Sp{Norm} of an algebraic number 8. --- of an ideal 24, of a principal ideal 25.

\Sp{Orders} in a field 53.

\Sp{Partial different} of a number 159, of a field 166.

\Sp{Partial discriminant} of a number 160, of a field 168.

\NFolio{FR3}{505}\Sp{Partial conductor} for prime numbers and prime ideals 90 ff. Decomposition of ---s into prime ideals 98 ff.

\Sp{Partial norm} of a number 159, of an ideal 162.

\Sp{Partial trace} 159.

\Sp{Pell's equation} 270.

\Sp{Primary} polynomial of \(n\)th degree \(\mkern-8mu\mon{p}\) 39.

\Sp{Prime discriminant} 237.

\Sp{Prime form} 431.

\Sp{Prime functions} \(\mkern-8mu\mon{p}\) 38. Decomposition of a polynomial \(\mkern-8mu\mon{p}\) into {---} 40. Number of --- \(\mkern-8mu\mon{p}\) of a given degree 52.

\Sp{Prime ideal} 19 ff. Existence of ---s of degree one 156. ---s of degree one in cyclotomic fields 209 ff. ---s in quadratic fields 235.

\Sp{Primitive number} of a field 4.

\Sp{Primality} 13.

\Sp{Prime numbers of the ``first'' and ``second'' kind} 53.

\Sp{Product of ideals} 16.

\Sp{Point lattice} in the plane 122, in space 124.

\Sp{Quadratic forms} 261 ff. Primitive, derived --- --- 263. Definite, indefinite --- --- 263. Positive definite, negative definite --- --- 263. Geometric interpretation of --- --- 265. Opposite --- --- 268. Ambiguous --- --- 268.

\Sp{Quadratic number fields,} general theory 232 ff.

\Sp{Rational.} --- field 2.

\Sp{Reduced quadratic forms} for \(D<0\) 267, for \(D>0\) 269. --- --- --- relative to the transformation group 316.

\Sp{Regulator} of a number field 142.

\Sp{Relatively conjugate numbers} 159.

\Sp{Relative norm} 159.

\Sp{Relative trace} 159.

\Sp{Representatives} of classes of quadratic forms 266. --- for transformation of \(s\)th degree 299.

\Sp{Residue bases} for prime ideal powers 94, for arbitrary ideals 97.

\Sp{Residue symbol} \((D,m)\) 236 ff., its calculation 240.

\Sp{Pair of residues.} --- coprime to \(s\) 294.

\Sp{Law of quadratic reciprocity} 230. --- for the symbol \((D,m)\) 239.

\Sp{Rings} in an algebraic field 53. --- in the quadratic field 249 ff.

\Sp{Ring ideals} in the quadratic field 250, their multiplication and equivalence 258 ff. Class number of the --- 260. --- in the quadratic field and quadratic forms 277 ff.

\Sp{Numbers of a ring,} their divisibility by powers of prime ideals 75.

\Sp{Schönemann's theorem,} first 59, second 67.

\Sp{Trace} of an algebraic number 8.

\Sp{Fundamental discriminant} 236.

\Sp{Stem} of an ideal 157.

\Sp{Stem ideals} in the quadratic field 251.

\Sp{Discriminants of the same stem} 364.

\Sp{Common index divisor} 107.

\Sp{Rays} in the quadratic field 252.

\Sp{Supplementary numbers} of prime ideals 119. Dedekind--Hensel theorem on the --- 120.

\Sp{Divisibility} of ideals 18. --- of fractional ideals 80 ff.

\Sp{Divisor} of an algebraic integer 13. --- of an ideal 18. Greatest common --- of ideals 19. Greatest common --- \(\mkern-8mu\mon{p}\) of polynomials 39. --- of a quadratic form 263.

\Sp{Coprime} ideals 19. Number classes --- to an ideal 30 ff. --- polynomials \(\mkern-8mu\mon{p}\) 39. --- polynomial classes \(\mkern-8mu\mon{M}\) 44 ff.

\Sp{Total character} of a class of forms 288.

\Sp{Inertia group} of a prime ideal 171.

\Sp{Inertia field} 172.

\Sp{Transformation equation,} irreducible for the \(s\)th degree 318, for the \(2\)nd and \(3\)rd degrees 321. Discriminant of the --- 335. ---s for \(\Delta(\omega_1,\omega_2)\) 340. --- at prime degree 322.

\Sp{Transformation group of \(s\)th level} 297.

\Sp{Transformation polygons} of genus \(0\) 392 ff. Elliptic --- 427 ff. Hyperelliptic --- 471 ff.

\NFolio{FR3}{506}\Sp{Transformation polygon of \(s\)th level} 298, its genus 304.

\Sp{Transformation of \(s\)th degree} of modular functions 297 ff., proper and improper 299 ff. --- --- --- for square \(s\) 372.

\Sp{Contracted ideal} 157.

\Sp{Ramification group} of a prime ideal 178. First, second, etc. --- 184.

\Sp{Ramification field} 178. First, second, etc. --- 185.

\Sp{Number.} Algebraic --- 3. Conjugate algebraic ---s 4. Integral algebraic --- 4.

\Sp{Number field.} Concept of a --- 2. Rational --- 2. Algebraic --- 3. Galois --- 4.

\Sp{Number rings} in an algebraic field 53. --- in quadratic fields 249 ff.

\Sp{Number rays} in the quadratic field 252.

\Sp{Decomposition} of rational primes into prime ideals 28 ff. --- of polynomials \(\mkern-8mu\mon{p}\) 37 ff. --- of primes of the first kind into prime ideals 57. --- of a polynomial modulo a prime power 59 ff. --- of arbitrary primes into powers of prime ideals 77. --- of ideal classes in the \(n\)th ring of a quadratic field 256 ff. --- of the class equation according to the genera 371 ff.

\Sp{Decomposition group} of a prime ideal 171.

\Sp{Decomposition field} 172.

\Sp{Zeta function} of Riemann 151, of Dedekind 155.

\Sp{Cyclic divisors} of the class group \(\mathfrak{G}_{h}\) 334.

\Sp{Cycle of vertices} in a polygon 312.

\clearpage

\endgroup
\pagestyle{guide}
\bookmark[dest=Fricke-I.glossary,level=0]{Glossary, notation, misprints, notes}
\Volume{I}{2}\bookmark[dest=Fricke-I.glossary,level=1]{Volume I}\Drop{glossary}{0}{Glossary}
\Banner{EDITORIAL APPENDIX, VOLUME I \quad / \quad 1}{Glossary}
\noindent Fricke wrote in German. An entry gives the word of the original and beside it the English of the translation. It leads to a page of the print on which the word stands, in both texts; the two numbers on the right are pages of this reader. The reference leads to a \Go{sources}{work in English} that uses the term. Where that work has another word, it stands in parentheses, and where no work is named, the word is ordinary mathematical English or our own rendering. The glossaries of this series of editions agree with each other: the same word in the same meaning has the same English. Where a word of the time means something else today, the remark says so.\par
\medskip
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{Term of the original}English equivalent\hfill
\makebox[.082\linewidth][r]{Original}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
\newcommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{4pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright{\Go{or-f-#4}{\bfseries\boldmath\strut#2\strut}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-f-#4}{\itshape\strut#3\strut}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{or-f-#4}{\PageFor{or-f-#4}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-f-#4}{\PageFor{en-f-#4}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent\strut #5\strut\par\endgroup
\vskip 4pt\Rule\end{minipage}\par\penalty0}

\Subhead{Algebra, groups and equations}
\TermRow{1}{rationale ganze Zahl}{rational integer}{FR1-2}{p.~2. \Go{ref-17}{[17] Reid}, p.~1}
\TermRow{2}{ganze rationale Funktion}{polynomial}{FR1-4}{p.~4. \Go{ref-7}{[7] Dickson, \emph{Elementary Theory}}, p.~3; \Go{ref-5}{[5] Cajori}, p.~1 (\emph{rational integral}). Older English says \emph{rational integral function}.}
\TermRow{3}{primitiv; imprimitiv}{primitive, imprimitive}{FR1-5}{p.~5. Of a polynomial with integral coefficients: they have no common divisor, or they have one. Of groups he uses the words in another sense from p. 337 on, of the numbers of a field from p. 360 on.}
\TermRow{4}{teilerfremd; relativ prim}{coprime, relatively prime}{FR1-11}{p.~11. \Go{ref-17}{[17] Reid}, p.~9 (\emph{prime to each other}). Two names for the same thing: without a common divisor.}
\TermRow{5}{Resultante}{resultant}{FR1-15}{p.~15. \Go{ref-7}{[7] Dickson, \emph{Elementary Theory}}, p.~150; \Go{ref-5}{[5] Cajori}, p.~92 (\emph{eliminants}). Older English also says \emph{eliminant}.}
\TermRow{6}{Diskriminante}{discriminant}{FR1-15}{p.~15. \Go{ref-7}{[7] Dickson, \emph{Elementary Theory}}, p.~33. First that of the cubic equation.}
\TermRow{7}{irreduzibel; unzerlegbar}{irreducible; indecomposable}{FR1-43}{p.~43. \Go{ref-17}{[17] Reid}, p.~2. The allowed factors depend on the numbers admitted as coefficients.}
\TermRow{8}{Transposition}{transposition}{FR1-49}{p.~49. \Go{ref-15}{[15] Miller, Blichfeldt and Dickson}, p.~16. The exchange of two things.}
\TermRow{9}{Matrix}{matrix}{FR1-50}{p.~50. \Go{ref-4}{[4] Bôcher}, p.~20}
\TermRow{10}{Rang}{rank}{FR1-52}{p.~52. \Go{ref-4}{[4] Bôcher}, p.~22; \Go{ref-4}{[4] Bôcher}, p.~54 (\emph{rank of a matrix}). He also speaks of the rank of a determinant.}
\TermRow{11}{Unterdeterminante; Minor}{subdeterminant, minor}{FR1-52}{p.~52. \Go{ref-4}{[4] Bôcher}, p.~23. After the definition he uses the short word.}
\TermRow{12}{Hauptminor}{principal minor}{FR1-52}{p.~52. \Go{ref-4}{[4] Bôcher}, p.~23. Its rows and its columns have the same numbers.}
\TermRow{13}{mehrfache Wurzel}{multiple root}{FR1-97}{p.~97. \Go{ref-7}{[7] Dickson, \emph{Elementary Theory}}, p.~8}
\TermRow{14}{symmetrische Grundfunktionen}{elementary symmetric functions}{FR1-100}{p.~100. \Go{ref-4}{[4] Bôcher}, p.~242. Numbered by the number of factors in a product.}
\TermRow{15}{Potenzsummen}{power sums}{FR1-101}{p.~101. \Go{ref-7}{[7] Dickson, \emph{Elementary Theory}}, p.~69 (\emph{like powers})}
\TermRow{16}{binäre Form}{binary form}{FR1-124}{p.~124. \Go{ref-11}{[11] Grace and Young}, p.~7. A homogeneous polynomial in two variables, of any degree.}
\TermRow{17}{lineare Substitution}{linear substitution}{FR1-124}{p.~124. \Go{ref-11}{[11] Grace and Young}, p.~173. Of the variables of a form.}
\TermRow{18}{Invarianten}{invariants}{FR1-124}{p.~124. \Go{ref-11}{[11] Grace and Young}, p.~2. Unchanged up to a power of the determinant of the substitution.}
\TermRow{19}{kogredient}{cogredient}{FR1-126}{p.~126. \Go{ref-11}{[11] Grace and Young}, p.~36. Pairs of variables that undergo the same substitution.}
\TermRow{20}{Kovarianten}{covariants}{FR1-129}{p.~129. \Go{ref-11}{[11] Grace and Young}, p.~8. They contain the variables too.}
\TermRow{21}{Funktionaldeterminante}{Jacobian}{FR1-131}{p.~131. \Go{ref-11}{[11] Grace and Young}, p.~77. The determinant of the first partial derivatives; his word is literally \emph{functional determinant}.}
\TermRow{22}{Hessesche Determinante}{Hessian determinant}{FR1-131}{p.~131. \Go{ref-11}{[11] Grace and Young}, p.~3. The determinant of the second partial derivatives.}
\TermRow{23}{singulär}{singular}{FR1-149}{p.~149. \Go{ref-4}{[4] Bôcher}, p.~65. With determinant zero.}
\TermRow{24}{Trägheitsgesetz}{law of inertia}{FR1-157}{p.~157. \Go{ref-4}{[4] Bôcher}, p.~144. Of a real quadratic form.}
\TermRow{25}{Tschirnhaustransformation}{Tschirnhaus transformation}{FR1-163}{p.~163. \Go{ref-5}{[5] Cajori}, p.~102 (\emph{Tschirnhausen})}
\TermRow{26}{Cardansche Formel; Cardanische Formel}{Cardano’s formula}{FR1-177}{p.~177. \Go{ref-5}{[5] Cajori}, p.~69}
\TermRow{27}{kubische Resolvente}{cubic resolvent}{FR1-185}{p.~185. \Go{ref-7}{[7] Dickson, \emph{Elementary Theory}}, p.~38 (\emph{resolvent cubic})}
\TermRow{28}{biquadratische Gleichung}{biquadratic equation}{FR1-185}{p.~185. \Go{ref-2}{[2] Burnside and Panton}, p.~4 (\emph{quartic}). The general equation of degree four, today often \emph{quartic}.}
\TermRow{29}{casus irreducibilis}{casus irreducibilis}{FR1-187}{p.~187. \Go{ref-7}{[7] Dickson, \emph{Elementary Theory}}, p.~34 (\emph{irreducible case}). The cubic equation with three real roots that real radicals do not give.}
\TermRow{30}{Zeichenfolge}{permanence of sign}{FR1-196}{p.~196. \Go{ref-5}{[5] Cajori}, p.~7. Two neighbors in a sequence have the same sign.}
\TermRow{31}{Zeichenwechsel}{variation of sign}{FR1-196}{p.~196. \Go{ref-5}{[5] Cajori}, p.~7. The two entries have opposite signs.}
\TermRow{32}{Sturmsche Kette}{Sturm chain}{FR1-210}{p.~210. \Go{ref-5}{[5] Cajori}, p.~51 (\emph{Sturm’s functions}). The whole sequence of Sturm’s functions.}
\TermRow{33}{Kettenbruch}{continued fraction}{FR1-248}{p.~248. \Go{ref-5}{[5] Cajori}, p.~76}
\TermRow{34}{Näherungsbruch}{convergent}{FR1-249}{p.~249. \Go{ref-5}{[5] Cajori}, p.~76}
\TermRow{35}{trinomische Gleichung}{trinomial equation}{FR1-260}{p.~260. \Go{ref-7}{[7] Dickson, \emph{Elementary Theory}}, p.~11. With three terms; the exponents need not follow one another.}
\TermRow{36}{Zeile; Spalte}{row, column}{FR1-50}{p.~50. \emph{Reihe} can mean either of the two.}
\TermRow{37}{vertauschbar}{commuting; permutable with}{FR1-268}{p.~268. \Go{ref-15}{[15] Miller, Blichfeldt and Dickson}, p.~19 (\emph{commutative}); \Go{ref-3}{[3] Burnside, first edition}, p.~33. Two elements are \emph{vertauschbar} when their products in both orders are equal. An element is \emph{vertauschbar} with a group when it transforms the group into itself (p. 274); it need not commute with the single elements.}
\TermRow{38}{Einheitselement}{identity element}{FR1-268}{p.~268}
\TermRow{39}{Teiler; Untergruppe}{divisor; subgroup}{FR1-270}{p.~270. Of a group: a subgroup. He gives both names and then says \emph{Teiler}.}
\TermRow{40}{Nebengruppe}{coset}{FR1-270}{p.~270. The products of the elements of a divisor with one element of the group.}
\TermRow{41}{Periode}{period}{FR1-272}{p.~272. Of an element: today its order.}
\TermRow{42}{Normalteiler; ausgezeichnete Untergruppe}{normal divisor; distinguished subgroup}{FR1-274}{p.~274. \Go{ref-13}{[13] Klein, tr. Levy}, p.~294 (\emph{normal subgroup}). A divisor that is unchanged by conjugation.}
\TermRow{43}{Komplement; komplementäre Gruppe}{complement, complementary group}{FR1-276}{p.~276. The quotient group by a normal divisor. The \emph{Komplement} of an entry of a matrix (p. 54) is its cofactor.}
\TermRow{44}{Reihe der Zusammensetzung; Kompositionsreihe}{series of composition, composition series}{FR1-279}{p.~279. \Go{ref-3}{[3] Burnside, first edition}, p.~134 (\emph{composition-series}). He gives both names.}
\TermRow{45}{Indexreihe}{series of indices}{FR1-279}{p.~279}
\TermRow{46}{metazyklische Gruppe}{metacyclic group}{FR1-284}{p.~284. A group whose series of indices consists of prime numbers, today a solvable group. The name is now used in a narrower sense.}
\TermRow{47}{Kommutatorgruppe}{commutator group}{FR1-289}{p.~289. Generated by all commutators.}
\TermRow{48}{zweiseitiges Element}{two-sided element}{FR1-324}{p.~324. An element that is its own inverse, the identity included.}
\TermRow{49}{Permutationsgruppe}{permutation group}{FR1-329}{p.~329}
\TermRow{50}{Zahlkörper}{number field}{FR1-354}{p.~354}
\TermRow{51}{Adjunktion}{adjunction}{FR1-360}{p.~360}
\TermRow{52}{Galoisscher Körper; Normalkörper; Galoissche Körper}{Galois number field, normal field; splitting field}{FR1-366}{p.~366. A field that is equal to all its conjugates over the given field. Where he means the field that the roots of an equation generate, the English says \emph{splitting field}.}
\TermRow{53}{Galoissche Gruppe}{Galois group}{FR1-372}{p.~372}
\TermRow{54}{Affekt}{affect}{FR1-386}{p.~386. Kronecker’s word: what distinguishes an equation from the general one of its degree. It has an affect when its Galois group is smaller than the symmetric group.}
\TermRow{55}{Lagrangesche Solventen}{Lagrange solvents}{FR1-398}{p.~398. The sums formed with roots of unity, now called Lagrange resolvents. In a note he sets them apart from the resolvents, which are equations.}
\TermRow{56}{Kreisteilungsgleichung}{cyclotomic equation}{FR1-399}{p.~399. \Go{ref-8}{[8] Dickson, \emph{Equations}}, p.~75; \Go{ref-16}{[16] Netto, tr. Cole}, p.~181. Literally the equation of division of the circle.}
\Subhead{General words}
\TermRow{57}{aufgehen}{divide, be contained in}{FR1-6}{p.~6}
\TermRow{58}{größter gemeinsamer Teiler}{greatest common divisor}{FR1-6}{p.~6. \Go{ref-17}{[17] Reid}, p.~36; \Go{ref-14}{[14] Mathews}, p.~13}
\TermRow{59}{kleinste gemeinsame Vielfache}{least common multiple}{FR1-2}{p.~2. \Go{ref-17}{[17] Reid}, p.~37; \Go{ref-14}{[14] Mathews}, p.~13}
\TermRow{60}{Zerlegung; Zerfällung}{decomposition}{FR1-2}{p.~2. \Go{ref-19}{[19] Smith}, p.~223; \Go{ref-14}{[14] Mathews}, p.~71}
\TermRow{61}{reduktibel; reduktible; reduzibel; reduzible}{reducible}{FR1-14}{p.~14. \Go{ref-8}{[8] Dickson, \emph{Equations}}, p.~46; \Go{ref-16}{[16] Netto, tr. Cole}, p.~174}
\TermRow{62}{kongruent; inkongruent}{congruent, incongruent}{FR1-141}{p.~141. \Go{ref-17}{[17] Reid}, p.~30; \Go{ref-14}{[14] Mathews}, p.~15}
\TermRow{63}{Modul; modulo}{modulus, modulo; module}{FR1-265}{p.~265. \Go{ref-17}{[17] Reid}, p.~30; \Go{ref-14}{[14] Mathews}, p.~13. A modulus of a congruence. A system of numbers that is closed under addition and subtraction is a module.}
\TermRow{64}{Rest}{remainder; residue}{FR1-7}{p.~7. \Go{ref-17}{[17] Reid}, p.~33; \Go{ref-14}{[14] Mathews}, p.~274. Remainder of a division, residue for a modulus.}
\TermRow{65}{Restsystem}{system of residues, complete residue system}{FR1-314}{p.~314. \Go{ref-14}{[14] Mathews}, p.~33; \Go{ref-9}{[9] Dickson~I}, p.~83; \Go{ref-17}{[17] Reid}, p.~33}
\TermRow{66}{quadratischer Rest}{quadratic residue}{FR1-323}{p.~323. \Go{ref-17}{[17] Reid}, p.~121; \Go{ref-14}{[14] Mathews}, p.~33}
\TermRow{67}{Nichtrest}{nonresidue}{FR1-424}{p.~424. \Go{ref-14}{[14] Mathews}, p.~33 (\emph{non-residue}); \Go{ref-9}{[9] Dickson~I}, p.~23 (\emph{non-residue})}
\TermRow{68}{primitive Wurzel; primitive Zahl}{primitive root; primitive number}{FR1-318}{p.~318. \Go{ref-14}{[14] Mathews}, p.~18; \Go{ref-17}{[17] Reid}, p.~152}
\TermRow{69}{zum Exponenten}{belong to the exponent}{FR1-7}{p.~7. \Go{ref-14}{[14] Mathews}, p.~19 (\emph{appertains to}); \Go{ref-9}{[9] Dickson~I}, p.~18 (\emph{belongs to})}
\TermRow{70}{Einheitswurzel; Wurzel der Einheit}{root of unity}{FR1-318}{p.~318. \Go{ref-8}{[8] Dickson, \emph{Equations}}, p.~20; \Go{ref-16}{[16] Netto, tr. Cole}, p.~64}
\TermRow{71}{Gaußsche Summe}{Gauss sum}{FR1-425}{p.~425. \Go{ref-19}{[19] Smith}, p.~222}
\TermRow{72}{Teilnenner}{partial denominator}{FR1-248}{p.~248}
\TermRow{73}{absoluter Betrag; absoluter Wert}{absolute value}{FR1-3}{p.~3. \Go{ref-12}{[12] Harkness and Morley}, p.~13}
\TermRow{74}{algebraische Zahl}{algebraic number}{FR1-III}{p.~III. \Go{ref-17}{[17] Reid}, p.~42; \Go{ref-9}{[9] Dickson~I}, p.~86}
\TermRow{75}{konjugiert}{conjugate}{FR1-3}{p.~3. \Go{ref-17}{[17] Reid}, p.~154; \Go{ref-14}{[14] Mathews}, p.~70}
\TermRow{76}{konjugiert komplex}{complex conjugate}{FR1-3}{p.~3}
\TermRow{77}{Norm}{norm}{FR1-227}{p.~227. \Go{ref-17}{[17] Reid}, p.~154; \Go{ref-14}{[14] Mathews}, p.~105}
\TermRow{78}{Rationalitätsbereich}{domain of rationality}{FR1-355}{p.~355. \Go{ref-8}{[8] Dickson, \emph{Equations}}, p.~43}
\TermRow{79}{Zyklus; Zyklen}{cycle}{FR1-331}{p.~331. Roots that go over into each other.}
\TermRow{80}{quadratische Form}{quadratic form}{FR1-42}{p.~42. \Go{ref-14}{[14] Mathews}, p.~58; \Go{ref-19}{[19] Smith}, p.~212}
\TermRow{81}{indefinite}{indefinite}{FR1-158}{p.~158}
\TermRow{82}{binäre; ternäre}{binary, ternary}{FR1-III}{p.~III. \Go{ref-14}{[14] Mathews}, p.~58; \Go{ref-19}{[19] Smith}, p.~254}
\TermRow{83}{Determinante}{determinant}{FR1-48}{p.~48. \Go{ref-16}{[16] Netto, tr. Cole}, p.~153; \Go{ref-6}{[6] Chrystal}, p.~489}
\TermRow{84}{ganzzahlige Substitution; ganzzahlige Substitutionen}{integral substitution}{FR1-266}{p.~266}
\TermRow{85}{ganzzahlig}{integral, with integers}{FR1-5}{p.~5}
\TermRow{86}{Schar}{family}{FR1-162}{p.~162}
\TermRow{87}{obere Grenze; untere Grenze}{least upper bound, greatest lower bound; bound}{FR1-2}{p.~2}
\TermRow{88}{Nullstelle}{zero}{FR1-232}{p.~232. \Go{ref-20}{[20] Titchmarsh}, p.~14 (\emph{zeros of}); \Go{ref-21}{[21] Whittaker and Watson}, p.~269 (\emph{zeros of})}
\TermRow{89}{Charakter; Charaktere}{character}{FR1-90}{p.~90. \Go{ref-14}{[14] Mathews}, p.~14; \Go{ref-9}{[9] Dickson~I}, p.~32}
\TermRow{90}{ganzzahlige Funktion; ganze ganzzahlige Funktion; ganzen ganzzahligen Funktionen}{polynomial with integer coefficients}{FR1-102}{p.~102}
\TermRow{91}{rationale Funktion}{rational function}{FR1-4}{p.~4. \Go{ref-21}{[21] Whittaker and Watson}, p.~238; \Go{ref-12}{[12] Harkness and Morley}, p.~119}
\TermRow{92}{Grenze}{boundary; limit; bound}{FR1-2}{p.~2}
\TermRow{93}{Doppelverhältnis; Doppelverhältnisse}{cross-ratio}{FR1-127}{p.~127. \Go{ref-21}{[21] Whittaker and Watson}, p.~531; \Go{ref-18}{[18] Reye}, p.~65 (\emph{anharmonic ratio})}
\TermRow{94}{Charakteristik}{characteristic}{FR1-90}{p.~90. \Go{ref-1}{[1] Baker}, p.~32}
\TermRow{95}{Satz; Lehrsatz; Theorem}{theorem}{FR1-5}{p.~5}
\TermRow{96}{Hilfssatz}{lemma}{FR1-96}{p.~96}
\TermRow{97}{Zusatz}{corollary; addition}{FR1-17}{p.~17}
\TermRow{98}{Größe}{quantity; magnitude}{FR1-2}{p.~2. \Go{ref-12}{[12] Harkness and Morley}, p.~17; \Go{ref-10}{[10] Goursat~II}, p.~18}
\TermRow{99}{Veränderliche; Variable; Variabeln}{variable; indeterminate}{FR1-143}{p.~143. \Go{ref-21}{[21] Whittaker and Watson}, p.~42; \Go{ref-12}{[12] Harkness and Morley}, p.~13}
\TermRow{100}{Reihe}{series; row}{FR1-1}{p.~1}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX, VOLUME I \quad / \quad 2}{Notation}
\noindent Both languages have the letters and signs of the print. This page explains those that have a meaning of their own in this volume or have gone out of use. The links on the right open the page on which a sign is introduced or explained.\par
\Subhead{Conventions of this edition}
\noindent The numbers of the formulas stand on the right. The notes at the foot of the page are numbered through each chapter; in the print they have stars or numbers that begin again on every page. Words and theorems that the print spaces out or sets in italics are in italics here. Adjectives made from names, such as \emph{Galoissche}, have in the chapters of the print only a small gap behind the name and are ordinary words here; in the preface the names in them are spaced. A small circle in the original text marks a \Go{misprints}{misprint}.\par
\Subhead{Polynomials and determinants}
\KSym{FR1-10}{p.~10}{\(\mathfrak{F}\)}{The system of all polynomials \(F(x)f(x)+\Phi(x)\varphi(x)\) formed from two given ones. Today it is the ideal they generate.}
\KSym{FR1-22}{p.~22}{\(\Delta^{2}f(x)\)}{The second difference, not the square of the first and not a Laplacian. The step of the difference \(\Delta f(x)\) on \Go{en-f-FR1-21}{p.~21} is 1.}
\KSym{FR1-37}{p.~37}{\((m,n)\)}{The number of terms in the general polynomial of degree \(n\) in \(m\) variables, equal to \(\binom{m+n}{n}\). It is not a greatest common divisor.}
\KSym{FR1-41}{p.~41}{\(\varphi_\nu(x_1,x_2,\cdots|y_1,y_2,\cdots)\)}{The \(\nu\)th polar of the form \(\varphi\), of degree \(n-\nu\) in the \(x\) and \(\nu\) in the \(y\). The vertical stroke separates the two sets of variables.}
\KSym{FR1-51}{p.~51}{\(\sum\pm a_{1,\alpha_1}a_{2,\alpha_2}a_{3,\alpha_3}\cdots a_{n,\alpha_n}\)}{The determinant. The sum runs over all arrangements of the second indices, with \(+\) for even and \(-\) for odd ones.}
\KSym{FR1-52}{p.~52}{\(D_{i_1,i_2,\cdots,i_\nu|k_1,k_2,\cdots,k_\nu}\)}{The minor that is left when the rows \(i_1,\ldots,i_\nu\) and the columns \(k_1,\ldots,k_\nu\) are struck out. The indices name what is removed.}
\KSym{FR1-57}{p.~57}{\(M_{i_1,i_2,\cdots,i_\nu|k_1,k_2,\cdots,k_\nu}\)}{The conjugate minor, formed from just those rows and columns. Here the indices name what is kept.}
\KSym{FR1-61}{p.~61}{\(\mathfrak{a}\cdot\mathfrak{b}\)}{The product of two matrices, rows of the left one into columns of the right one. Fraktur letters denote systems of quantities, here matrices, later groups and fields.}
\Subhead{Symmetric functions, invariants and forms}
\KSym{FR1-99}{p.~99}{\(S(\alpha_1^{\nu_1}\alpha_2^{\nu_2}\cdots\alpha_n^{\nu_n})\)}{The sum of all the different products that arise from the one in parentheses by permuting the \(\alpha\). It is now called a monomial symmetric function.}
\KSym{FR1-100}{p.~100}{\(s_1\)}{The sum of the \(\alpha\). The elementary symmetric functions are \(s_1,\ldots,s_n\), and the power sums are \(p_1,p_2,\ldots\) (\Go{en-f-FR1-101}{p.~101}). In other books \(s_k\) often means the power sum.}
\KSym{FR1-104}{p.~104}{\((\nu_1, \nu_2, \cdots, \nu_n)>(\nu_1', \nu_2', \cdots, \nu_n')\)}{The left term is of higher order. The exponents are compared one after another, and the first two that differ decide.}
\KSym{FR1-127}{p.~127}{\(s\)}{The determinant of the substitution applied to a form. An invariant of weight \(\lambda\) is multiplied by \(s^\lambda\). On earlier pages the letter with an index denotes a symmetric function.}
\KSym{FR1-138}{p.~138}{\(j_1\)}{The product of \(a_0\) and two differences of roots, \((\alpha_1-\alpha_2)(\alpha_3-\alpha_4)\). The sum \(j_1+j_2+j_3\) is 0. They are not values of the modular function \(j\), although \(J\) on \Go{en-f-FR1-141}{p.~141} is a rational function of them.}
\KSym{FR1-141}{p.~141}{\(J\)}{The quotient \(g_2^3:\Delta\), with \(\Delta=g_2^3-27g_3^2\). It is Klein's invariant. The function now written \(j\) is \(1728J\).}
\KSym{FR1-149}{p.~149}{\(S\cdot S'\)}{The substitution that expresses the \(x\) by the \(x'\) and then the \(x'\) by the \(x''\). Its matrix is \(\mathfrak{a}\cdot\mathfrak{b}\) in the same order.}
\KSym{FR1-150}{p.~150}{\(\mathfrak{s}'\)}{The matrix \(\mathfrak{s}\) with rows and columns interchanged. A stroke on the matrix of a form, as in \(\mathfrak{d}'\), means instead that the form has been transformed.}
\KSym{FR1-163}{p.~163}{\(D=E_1\cdot E_2\cdots E_{n-1}\)}{The note calls the factors \(E_i\) elementary divisors. In present usage they are the invariant factors, and the elementary divisors are the powers of irreducible polynomials into which the \(E_i\) split (\href{https://encyclopediaofmath.org/wiki/Elementary_divisors}{\emph{Encyclopedia of Mathematics}, Elementary divisors}).}
\KSym{FR1-166}{p.~166}{\(f_0(x)\)}{The constant \(a_0\). The functions \(f_k(x)=a_0x^k+a_1x^{k-1}+\cdots+a_k\) are the beginnings of \(f(x)\), not its derivatives. They return on \Go{en-f-FR1-195}{p.~195} and \Go{en-f-FR1-218}{p.~218}.}
\Subhead{Real equations}
\KSym{FR1-196}{p.~196}{\(W(\gamma)\)}{The number of variations of sign (\emph{Zeichenwechsel}) in the sequence of the derivatives at \(\gamma\). The number of permanences is \(F(\gamma)\), from \emph{Zeichenfolge}.}
\KSym{FR1-219}{p.~219}{\(N_\xi\)}{The number of negative squares in the canonical form of \(F_\xi\). It is the number of real roots below \(\xi\) plus the number of pairs of complex roots.}
\KSym{FR1-227}{p.~227}{\(\Phi_+\)}{The region in which \(\varphi\) is positive. The curve \(k_\varphi\) on which \(\varphi=0\) is run through with \(\Phi_-\) on the left.}
\KSym{FR1-228}{p.~228}{\([\varphi,\psi]\)}{The Jacobian \(\varphi_x'\psi_y'-\varphi_y'\psi_x'\). It is not a commutator.}
\KSym{FR1-230}{p.~230}{\(\sum_{\varphi,\psi}^{\chi<0}\operatorname{sgn}([\varphi,\psi])\)}{The sum over the points where the curves \(k_\varphi\) and \(k_\psi\) meet, limited by the inequality above to those with \(\chi<0\).}
\KSym{FR1-230}{p.~230}{\(K(\varphi,\psi,\chi)\)}{Kronecker's characteristic of three functions. A cyclic interchange of the functions leaves it unchanged.}
\KSym{FR1-248}{p.~248}{\(E(\alpha)\)}{The greatest integer that does not exceed \(\alpha\), now written \(\lfloor\alpha\rfloor\).}
\KSym{FR1-248}{p.~248}{\((e_0,e_1,e_2,\cdots,e_{\nu-1};\eta_{\nu-1})\)}{The continued fraction \(e_0+1/(e_1+1/(e_2+\cdots))\). The last entry, after the semicolon, is the remainder between 0 and 1 that is added to \(e_{\nu-1}\).}
\KSym{FR1-262}{p.~262}{\(A\)}{The common logarithm of \(a\), with \(B=\log(1+\frac{1}{a})\) and \(C=\log(1+a)\). These are the three columns of Gauss's table for adding and subtracting by logarithms.}
\Subhead{Groups}
\KSym{FR1-268}{p.~268}{\(\mathfrak{G}_m\)}{A group of order \(m\). The lower index always gives the order, so that \(\mathfrak{G}_{n!}\) is the symmetric group and \(\mathfrak{G}_{\frac{1}{2}n!}\) the alternating group of degree \(n\).}
\KSym{FR1-268}{p.~268}{\(E_b\cdot E_a\)}{First \(E_a\), then \(E_b\). Products of rotations, substitutions and permutations are read from right to left.}
\KSym{FR1-270}{p.~270}{\(\mathfrak{G}_{\mu}\cdot U\)}{A coset (\emph{Nebengruppe}) of the subgroup \(\mathfrak{G}_\mu\). The decomposition of \(\mathfrak{G}_m\) on \Go{en-f-FR1-271}{p.~271} is written with plus signs, which mean putting together and not adding.}
\KSym{FR1-275}{p.~275}{\(\mathfrak{D}(\mathfrak{G}_{\lambda},\mathfrak{G}_{\mu},\mathfrak{G}_{\nu},\cdots)\)}{The intersection of the groups. The letter comes from \emph{Durchschnitt}.}
\KSym{FR1-276}{p.~276}{\(\overline{\mathfrak{G}}_t\)}{The group whose elements are the \(t\) cosets of a normal divisor \(\mathfrak{G}_\mu\), also written \(\mathfrak{G}_m/\mathfrak{G}_\mu\). Fricke calls it the complement. Today a complement is a subgroup.}
\KSym{FR1-285}{p.~285}{\(\mathfrak{G}_{\nu}\cdot\mathfrak{G}_{\nu}'\)}{The group generated by the two groups, and not only the set of the products of two elements.}
\KSym{FR1-325}{p.~325}{\(\mathfrak{H}\)}{The principal genus, the elements of an Abelian group on which every character with the values \(\pm1\) has the value 1. The other genera \(\mathfrak{H}_1,\mathfrak{H}_2,\ldots\) are its cosets.}
\KSym{FR1-330}{p.~330}{\(S_a=(k, a_k)\)}{The permutation that replaces each \(k\) by \(a_k\). This is not a transposition, although two numbers stand in the parentheses. A cycle is written \((\alpha_1,\alpha_2,\ldots)\) with commas from \Go{en-f-FR1-339}{p.~339} on.}
\Subhead{Fields and Galois theory}
\KSym{FR1-358}{p.~358}{\((\mathfrak{K},\theta)\)}{The field obtained from \(\mathfrak{K}\) by adjoining \(\theta\), now \(\mathfrak{K}(\theta)\).}
\KSym{FR1-383}{p.~383}{\(\mathfrak{R}\)}{The field of the rational numbers, spoken of from \Go{en-f-FR1-354}{p.~354} on and here given its letter. The ground field, whichever it is, is \(\mathfrak{K}\).}
\KSym{FR1-386}{p.~386}{\(q=\frac{n!}{m}\)}{The height of the affect, that is, the index of the Galois group in the symmetric group. The equation has an affect when \(q>1\).}
\Subhead{Cyclotomic and metacyclic equations}
\KSym{FR1-413}{p.~413}{\((\varepsilon^k, \theta)\)}{The Lagrange solvent, now called the Lagrange resolvent. It is the sum of the \(\theta_i\) multiplied by \(\varepsilon^{-ik}\). On \Go{en-f-FR1-398}{p.~398} and from \Go{en-f-FR1-429}{p.~429} on the exponents are positive.}
\KSym{FR1-419}{p.~419}{\(\eta_0\)}{The sum of the \(\mu\) roots of unity \(\varepsilon_0,\varepsilon_t,\varepsilon_{2t},\ldots\), one of the \(t\) periods. The notion is Gauss's. Here \(\varepsilon_k=\varepsilon^{g^k}\), and \(g\) is a primitive root of \(p\).}
\KSym{FR1-429}{p.~429}{\(\operatorname{ind}k\)}{The exponent \(\varkappa\) with \(g^\varkappa\equiv k\pmod p\), now called a discrete logarithm. It has nothing to do with the index of a subgroup.}
\KSym{FR1-429}{p.~429}{\((\alpha^{\mu}, \varepsilon)\)}{The Lagrange solvent of the cyclotomic equation, with a primitive root of unity \(\alpha\) of degree \(p-1\). In present terms it is the Gauss sum of a character modulo \(p\).}
\KSym{FR1-430}{p.~430}{\(\psi_{\mu,\nu}(\alpha)\)}{The factor in the product of two solvents. It is a sum of powers of \(\alpha\), now called a Jacobi sum. With one index, \(\psi_\mu(\beta)\) on \Go{en-f-FR1-432}{p.~432} stands for \(\psi_{\mu\nu,\nu}(\alpha)\) with \(\beta=\alpha^\nu\).}
\KSym{FR1-444}{p.~444}{\(l'\equiv\alpha l+\beta \pmod{p}\)}{The permutation that replaces the root \(\theta_l\) by \(\theta_{\alpha l+\beta}\). Indices congruent modulo \(p\) belong to the same root. The stroke does not mean a derivative.}
\KSym{FR1-453}{p.~453}{\(\varphi_k(\varepsilon, z)\)}{The quotient \((\varepsilon^{g^{k+1}},z)(\varepsilon^{g^k},z)^{-g}\) of solvents. A permutation of the cyclic group \(\mathfrak{G}_p\) leaves it unchanged. Euler's function \(\varphi(n)\) is a different thing.}

\clearpage\Drop{misprints}{0}{Misprints}
\Banner{EDITORIAL APPENDIX, VOLUME I \quad / \quad 3}{Misprints}
\noindent The original text keeps the misprints of the print. A small circle marks the place and leads to this list, and the page number leads back. The wrong part stands in color, and beside it the reading. The translation has the right reading at once. ``Uncertain'' means that something is wrong, but that the reading is only the likeliest one. The spelling of the time is no misprint.\par
\noindent AI models found these places. The two that read the pages and the one that translated them noted what looked wrong to them, and another worked out every note at the page and in the calculation. Among the notes it received stood 36 that a program had invented; it rejected all of them. No mathematician has checked the list so far.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.095\linewidth][l]{Page}\makebox[.31\linewidth][l]{Print}\makebox[.30\linewidth][l]{Read}\hfill\makebox[.28\linewidth][l]{Note}}\par\smallskip\Rule

\MisW{1}{or-f-FR1-3}{p.~3}{System der \Hl{reellen} Zahlen durch}{System der \Hl{rationalen} Zahlen durch}{The rational numbers are extended by the irrational ones; the result is the system of the real numbers.}
\Mis{2}{or-f-FR1-13}{p.~13}{\(\Hl{\chi_{v}}(x)\)}{\(\Hl{\chi}(x)\)}{\emph{Uncertain.} Pp. 11 to 15 write \(\chi(x)\) without index; perhaps \(\chi_{\nu}(x)\) with the degree \(\nu\) was meant.}
\Mis{3}{or-f-FR1-23}{p.~23}{\(\Hl{n}=0\)}{\(\Hl{x}=0\)}{The variable \(x\) takes these values; \(n\) is the degree.}
\Mis{4}{or-f-FR1-23}{p.~23}{\(2\), \(\cdots\), die \((n+1)\) willkürlich}{\(2\), \(\cdots\), \Hl{\(n\)}die \((n+1)\) willkürlich}{The \((n+1)\) values \(f(0)\) to \(f(n)\) belong to \(x=0, 1, \cdots, n\).}
\Mis{5}{or-f-FR1-26}{p.~26}{\(\displaystyle \frac{x^{\lambda}y^{\mu}z^{\nu}}{\lambda!\cdot\mu!\cdot\nu!\cdots}\)}{\(\displaystyle \frac{x^{\lambda}y^{\mu}z^{\nu}\Hl{\cdots}}{\lambda!\cdot\mu!\cdot\nu!\cdots}\)}{The polynomial has any number of terms; so in (5), p.~\Go{en-f-FR1-27}{27}.}
\Mis{6}{or-f-FR1-27}{p.~27}{\((\Hl{n}-1)\)}{\((\Hl{m}-1)\)}{All indices but one vanish; their number is that of the terms of the polynomial, called \(m\) on p.~\Go{en-f-FR1-26}{26}. \(n\) is the exponent.}
\Mis{7}{or-f-FR1-28}{p.~28}{\(+a_{n-\nu\Hl{+}1}(\nu+1)\nu(\nu-1\)}{\(+a_{n-\nu\Hl{-}1}(\nu+1)\nu(\nu-1\)}{The term with \(x\) comes from \(x^{\nu+1}\), whose coefficient is \(a_{n-\nu-1}\).}
\Mis{8}{or-f-FR1-32}{p.~32}{verschieden \Hl{gewählte} Werte \(\alpha_1\),}{verschieden \Hl{gewählten} Werte \(\alpha_1\),}{After the article „die``.}
\MisW{9}{or-f-FR1-32}{p.~32}{gebrochene \Hl{Funktion} übertragen.}{gebrochene \Hl{Funktionen} übertragen.}{Plural, as the adjective shows.}
\MisW{10}{or-f-FR1-49}{p.~49}{durch \((2\nu+1)\) \Hl{Inversion} erzeugt.}{durch \((2\nu+1)\) \Hl{Inversionen} erzeugt.}{plural after \((2\nu+1)\)}
\Mis{11}{or-f-FR1-57}{p.~57}{\(a_{1,\alpha_1}a_{2,\alpha_2}\cdots\Hl{\alpha_{\nu,\alpha_\nu}}\)}{\(a_{1,\alpha_1}a_{2,\alpha_2}\cdots\Hl{a_{\nu,\alpha_\nu}}\)}{the last factor is an element of the matrix, like \(a_{1,\alpha_1}\)}
\Mis{12}{or-f-FR1-57}{p.~57}{\(a_{\nu+1,\alpha_{\nu+1}}\Hl{,}a_{\nu+2,\alpha_{\nu+2}}\)}{\(a_{\nu+1,\alpha_{\nu+1}}a_{\nu+2,\alpha_{\nu+2}}\)}{product of the elements, no comma between the factors}
\Mis{13}{or-f-FR1-58}{p.~58}{\(l_2\), \(\cdots\), \Hl{\(l_n\)} besitzt. Die Produkte}{\(l_2\), \(\cdots\), \Hl{\(l_\nu\)} besitzt. Die Produkte}{\(M\) has only \(\nu\) columns; see the product displayed just before}
\Mis{14}{or-f-FR1-59}{p.~59}{\Hl{Binominalkoeffizienten} \(\binom{n}{\nu}\)}{\Hl{Binomialkoeffizienten} \(\binom{n}{\nu}\)}{so everywhere else in the book}
\Mis{15}{or-f-FR1-69}{p.~69}{\(a_{1k}+c_2a_{2k}+\cdots+\Hl{c\,}a_{mk}=0\)}{\(a_{1k}+c_2a_{2k}+\cdots+\Hl{c_m}a_{mk}=0\)}{the coefficients are \(c_1, c_2, \cdots, c_m\); the index is missing in the print}
\MisW{16}{or-f-FR1-72}{p.~72}{\(m\leqq n\) aber stets nur dann, wenn der}{\(m\leqq n\) aber stets \Hl{und }nur dann, wenn der}{so in the theorem on p.~\Go{en-f-FR1-71}{71}; the condition is necessary and sufficient}
\MisW{17}{or-f-FR1-75}{p.~75}{\(r\leqq n-1\), sowie \Hl{das} allgemein \(r\leqq n\)}{\(r\leqq n-1\), sowie \Hl{daß} allgemein \(r\leqq n\)}{conjunction, parallel to ``Daß aber'' before}
\MisW{18}{or-f-FR1-75}{p.~75}{finden, da sonst wieder nach dem}{finden, da \Hl{sich }sonst wieder nach dem}{the reflexive pronoun of ``sich ergeben'' is missing}
\MisW{19}{or-f-FR1-76}{p.~76}{Hauptminorenreihe \Hl{(5)} die Eigenschaft,}{Hauptminorenreihe \Hl{(4)} die Eigenschaft,}{the terms of (5) on p.~\Go{en-f-FR1-75}{75} are all different from zero; the completed series is (4)}
\Mis{20}{or-f-FR1-98}{p.~98}{reelle Zahl \Hl{von }\(\omega=\varrho^{-1}\) sind, falls}{reelle Zahl \(\omega=\varrho^{-1}\) sind, falls}{The word is superfluous.}
\Mis{21}{or-f-FR1-101}{p.~101}{Funktion der \Hl{\(S\)-Funktion} bis zur}{Funktion der \Hl{\(S\)-Funktionen} bis zur}{All functions up to the order \(l\) are meant.}
\Mis{22}{or-f-FR1-106}{p.~106}{Gliedes \Hl{sind}, wirklich auftreten.}{Gliedes \Hl{ist}, wirklich auftreten.}{The subject is “Ordnung”.}
\Mis{23}{or-f-FR1-109}{p.~109}{\(\Hl{P}=s_1^{2}+cs_2\)}{\(\Hl{P^{2}}=s_1^{2}+cs_2\)}{from (5); so in (7)}
\MisW{24}{or-f-FR1-111}{p.~111}{\(>r\) von \Hl{(11)} mindestens zwei gleiche}{\(>r\) von \Hl{(2)} mindestens zwei gleiche}{(11) is the equation; the minors are those of the determinant (2).}
\Mis{25}{or-f-FR1-123}{p.~123}{\((r+i)^{\text{ten}}\) Zeile von \Hl{\(C\)} und die \(r\)}{\((r+i)^{\text{ten}}\) Zeile von \Hl{\(R\)} und die \(r\)}{the rows are counted in the order of (5), p.~\Go{en-f-FR1-122}{122}; in \(C\), p.~\Go{en-f-FR1-116}{116}, they stand the other way round}
\MisW{26}{or-f-FR1-123}{p.~123}{\((n-r)^{2}=\nu^{2}\) \Hl{Determiminanten} \(d_{ik}\)}{\((n-r)^{2}=\nu^{2}\) \Hl{Determinanten} \(d_{ik}\)}{A syllable is doubled at the division of the line.}
\Mis{27}{or-f-FR1-130}{p.~130}{\(\Hl{x}=\alpha y'\)}{\(\Hl{y}=\alpha y'\)}{so on p.~\Go{en-f-FR1-128}{128}}
\Mis{28}{or-f-FR1-132}{p.~132}{\(K_1'=s^{\lambda_1}\Hl{K}\)}{\(K_1'=s^{\lambda_1}\Hl{K_1}\)}{\(K\) without index is introduced only afterwards for another covariant.}
\Mis{29}{or-f-FR1-133}{p.~133}{\(H(x,y)=\Hl{b_2}xy\)}{\(H(x,y)=\Hl{b_1}xy\)}{from (3) with \(b_0=b_2=0\)}
\Mis{30}{or-f-FR1-136}{p.~136}{(11) \Hl{gehörenden} Kovariante \(K'\)}{(11) \Hl{gehörende} Kovariante \(K'\)}{One covariant \(K'\) is meant.}
\Mis{31}{or-f-FR1-137}{p.~137}{von \(D\) \Hl{freien} Glieder. Kommen}{von \(D\) \Hl{freie} Glieder. Kommen}{}
\Mis{32}{or-f-FR1-138}{p.~138}{\Hl{Binominalkoeffizienten} geschrieben}{\Hl{Binomialkoeffizienten} geschrieben}{so in the text of the same page}
\MisW{33}{or-f-FR1-157}{p.~157}{im \Hl{Phylosophical} Magazine mitgeteilt}{im \Hl{Philosophical} Magazine mitgeteilt}{}
\Mis{34}{or-f-FR1-159}{p.~159}{\(\displaystyle x_r',\Hl{x_{r+1},\cdots,x_r})=\sum_{i,k}\)}{\(\displaystyle x_r',\Hl{x_{r+1}',\cdots,x_n'})=\sum_{i,k}\)}{the variables run to \(n\) and are the new ones, as on p.~\Go{en-f-FR1-155}{155}}
\Mis{35}{or-f-FR1-159}{p.~159}{Variablen \Hl{\(x_{r+1}\), \(\cdots\), \(x_r\)} nicht}{Variablen \Hl{\(x_{r+1}'\), \(\cdots\), \(x_n'\)} nicht}{as in (3)}
\Mis{36}{or-f-FR1-168}{p.~168}{abfallenden Potenzen von \Hl{\(t\)} sei:}{abfallenden Potenzen von \Hl{\(t'\)} sei:}{(18) is ordered by the powers of \(t'\)}
\Mis{37}{or-f-FR1-172}{p.~172}{\(\Hl{a^{\nu}}\cdot g(\beta_1,\cdots,\beta_n)\)}{\(\Hl{a_0^{\nu}}\cdot g(\beta_1,\cdots,\beta_n)\)}{so on p.~\Go{en-f-FR1-171}{171}}
\Mis{38}{or-f-FR1-174}{p.~174}{\(t_0')=s^{2i}\Hl{K}(a_k,t_1\)}{\(t_0')=s^{2i}\Hl{K_i}(a_k,t_1\)}{the index stands on the left and in the later formula}
\Mis{39}{or-f-FR1-174}{p.~174}{\(t_0')=s^i\Hl{K}(a_k,st_1\)}{\(t_0')=s^i\Hl{K_i}(a_k,st_1\)}{as in the formula before}
\Mis{40}{or-f-FR1-181}{p.~181}{\(\Hl{B_{n-2,n-1}}\)}{\(\Hl{B_{n-2,n-3}}\)}{from (5) and (6), p.~\Go{en-f-FR1-180}{180}: the indices run \(n-2,n-3,\cdots,0\)}
\Mis{41}{or-f-FR1-181}{p.~181}{\(\Hl{B_{n-1,n-2}}\)}{\(\Hl{B_{n-3,n-2}}\)}{from (5) and (6), p.~\Go{en-f-FR1-180}{180}: the indices run \(n-2,n-3,\cdots,0\)}
\Mis{42}{or-f-FR1-181}{p.~181}{\(\Hl{B_{n-1,n-1}}\)}{\(\Hl{B_{n-3,n-3}}\)}{from (5) and (6), p.~\Go{en-f-FR1-180}{180}: the indices run \(n-2,n-3,\cdots,0\)}
\Mis{43}{or-f-FR1-181}{p.~181}{\(\Hl{B_{n-1,0}}\)}{\(\Hl{B_{n-3,0}}\)}{from (5) and (6), p.~\Go{en-f-FR1-180}{180}: the indices run \(n-2,n-3,\cdots,0\)}
\Mis{44}{or-f-FR1-181}{p.~181}{\(\Hl{B_{0,n-1}}\)}{\(\Hl{B_{0,n-3}}\)}{from (5) and (6), p.~\Go{en-f-FR1-180}{180}: the indices run \(n-2,n-3,\cdots,0\)}
\Mis{45}{or-f-FR1-181}{p.~181}{\(f(\xi_1,\xi_2\Hl{,})\)}{\(f(\xi_1,\xi_2)\)}{stray comma}
\MisW{46}{or-f-FR1-184}{p.~184}{Bedingung wählt man \Hl{ist }die erste der}{Bedingung wählt man die erste der}{the word is one too many}
\Mis{47}{or-f-FR1-188}{p.~188}{und ein \Hl{paar} komplexer Wurzeln,}{und ein \Hl{Paar} komplexer Wurzeln,}{two conjugate roots are meant}
\Mis{48}{or-f-FR1-191}{p.~191}{\((m\Hl{+}\mu)\)}{\((m\Hl{-}\mu)\)}{\(m-\mu\) positive squares, see the paragraph before}
\Mis{49}{or-f-FR1-194}{p.~194}{auch in \Hl{die} Ableitungen \(f'(x)\),}{auch in \Hl{den} Ableitungen \(f'(x)\),}{}
\Mis{50}{or-f-FR1-196}{p.~196}{\(g(\Hl{\lambda})\)}{\(g(\Hl{\gamma})\)}{\(\gamma\) is the root, \(\lambda\) its multiplicity}
\Mis{51}{or-f-FR1-199}{p.~199}{\(\Hl{x}-\delta\)}{\(\Hl{\gamma}-\delta\)}{\(\gamma\) is the point examined, so on p.~\Go{en-f-FR1-200}{200}}
\Mis{52}{or-f-FR1-199}{p.~199}{\(\Hl{x}+\delta\)}{\(\Hl{\gamma}+\delta\)}{as just before}
\Mis{53}{or-f-FR1-208}{p.~208}{Unendlichen \Hl{geschossene} \(x\)-Achse}{Unendlichen \Hl{geschlossene} \(x\)-Achse}{}
\Mis{54}{or-f-FR1-215}{p.~215}{\(\operatorname{sgn}M_k(x)=\left(\Hl{\operatorname{sng}}(x)\right)^{k}\)}{\(\operatorname{sgn}M_k(x)=\left(\Hl{\operatorname{sgn}}(x)\right)^{k}\)}{as on the left of the equation}
\Mis{55}{or-f-FR1-215}{p.~215}{Reihe \Hl{(1)} lauter Zeichenfolgen,}{Reihe \Hl{(2)} lauter Zeichenfolgen,}{the sequence of principal minors is (2), p.~\Go{en-f-FR1-214}{214}; (1) is the determinant}
\Mis{56}{or-f-FR1-216}{p.~216}{den letzten \Hl{\(n\)} Gliedern der Reihe}{den letzten \Hl{\(r\)} Gliedern der Reihe}{for \(r<n-1\) the terms \(M_{n-1}(0),\cdots,M_{r+1}(0)\) of (9) all vanish; the last \(r\) terms are \(M_{r-1}(0),\cdots,M_0(0)\)}
\Mis{57}{or-f-FR1-216}{p.~216}{\(\Hl{M'''(x)}\)}{\(\Hl{M_n'''(x)}\)}{as \(M_n''(x)\) just before}
\Mis{58}{or-f-FR1-219}{p.~219}{\(+\cdots+a_{i-1}\Hl{t_{n-1}}+a_it_n\)}{\(+\cdots+a_{i-1}\Hl{t_{n+1}}+a_it_n\)}{the indices fall by one from \(n+i\) to \(n\)}
\Mis{59}{or-f-FR1-222}{p.~222}{\(\displaystyle \cdots+\Hl{c_\mu} x^{-\mu}+\frac{h_1(x)}{x^{\mu}f(x)}\)}{\(\displaystyle \cdots+\Hl{c_\mu'} x^{-\mu}+\frac{h_1(x)}{x^{\mu}f(x)}\)}{the coefficients of (6) bear a prime, as in its first term; \(c_\mu\) without prime belongs to (2)}
\Mis{60}{or-f-FR1-222}{p.~222}{\(\displaystyle \cdots+\Hl{c_\mu} x^{-\mu}+\frac{h_1(x)}{x^{\mu}f(x)}\)}{\(\displaystyle \cdots+\Hl{c_\mu'} x^{-\mu}+\frac{h_1(x)}{x^{\mu}f(x)}\)}{the coefficient comes from (6), where its first term bears the prime}
\Mis{61}{or-f-FR1-224}{p.~224}{links fort, so \Hl{sinke} der Nenner auf}{links fort, so \Hl{sinkt} der Nenner auf}{}
\Mis{62}{or-f-FR1-225}{p.~225}{\(\Hl{f(x,)}\)}{\(\Hl{f(x)}\)}{}
\Mis{63}{or-f-FR1-231}{p.~231}{der Kurve \Hl{\(K_\varphi\)} in das Gebiet \(\Psi_+\),}{der Kurve \Hl{\(k_\varphi\)} in das Gebiet \(\Psi_+\),}{the curve is \(k_\varphi\), p.~\Go{en-f-FR1-227}{227}}
\MisW{64}{or-f-FR1-231}{p.~231}{Gebiete \Hl{\(\Psi_+\)} gelegenen Eintrittsstellen}{Gebiete \Hl{\(\Psi_-\)} gelegenen Eintrittsstellen}{by (17), p.~\Go{en-f-FR1-230}{230}, \(K\) is the sum over \(\psi<0\); so on p.~\Go{en-f-FR1-235}{235}}
\Mis{65}{or-f-FR1-231}{p.~231}{in \Hl{\(\Psi_+\)} gelegenen Austrittsstellen}{in \Hl{\(\Psi_-\)} gelegenen Austrittsstellen}{by (17), p.~\Go{en-f-FR1-230}{230}, \(K\) is the sum over \(\psi<0\); so on p.~\Go{en-f-FR1-235}{235}}
\Mis{66}{or-f-FR1-232}{p.~232}{\(i\Hl{f(z)}=\varphi_y'+i\psi_y'\)}{\(i\Hl{f'(z)}=\varphi_y'+i\psi_y'\)}{derivative of (1) with respect to \(y\)}
\Mis{67}{or-f-FR1-234}{p.~234}{\(\operatorname{sgn}\Hl{([\varphi,\psi)]}=-1\)}{\(\operatorname{sgn}\Hl{([\varphi,\psi])}=-1\)}{}
\Mis{68}{or-f-FR1-235}{p.~235}{\(\Hl{\Psi_{-1}}\)}{\(\Hl{\Psi_-}\)}{the region \(\psi<0\), p.~\Go{en-f-FR1-227}{227}}
\Mis{69}{or-f-FR1-235}{p.~235}{\(\Hl{\Psi_{-1}}\)}{\(\Hl{\Psi_-}\)}{the region \(\psi<0\), p.~\Go{en-f-FR1-227}{227}}
\Mis{70}{or-f-FR1-241}{p.~241}{\(\Hl{a_{\nu+1}}\)}{\(\Hl{a_{\nu+1}'}\)}{all elements have one prime after the subtractions}
\Mis{71}{or-f-FR1-247}{p.~247}{\(\displaystyle \frac{c_3}{c_0}=S(\alpha_1^{k}\Hl{\alpha^{k}\alpha^{k}})\)}{\(\displaystyle \frac{c_3}{c_0}=S(\alpha_1^{k}\Hl{\alpha_2^{k}\alpha_3^{k}})\)}{so in the sentence after (10)}
\Mis{72}{or-f-FR1-252}{p.~252}{\(\alpha=\Hl{1,192193}\)}{\(\alpha=\Hl{1,912193}\)}{the value of \(p_9:q_9\) just before}
\Mis{73}{or-f-FR1-254}{p.~254}{\((x,y|\xi,\Hl{y})^{2}-(\eta x-\xi y\)}{\((x,y|\xi,\Hl{\eta})^{2}-(\eta x-\xi y\)}{as in (16)}
\Mis{74}{or-f-FR1-255}{p.~255}{die zufolge \Hl{(19)} kleiner als \(\Phi\)}{die zufolge \Hl{(20)} kleiner als \(\Phi\)}{(20) states \(F(\alpha_k,\beta_k)<\Phi\); (19) only defines \(F\)}
\Mis{75}{or-f-FR1-256}{p.~256}{\(\Hl{y^{2}}Y^{2}\)}{\(\Hl{\eta^{2}}Y^{2}\)}{only so the quotients \(X:Y\) and \(\xi:\eta\) arise from (21)}
\Mis{76}{or-f-FR1-266}{p.~266}{\(e'\) \Hl{auslaufende Kante} \(k'\) die}{\(e'\) \Hl{auslaufenden Kanten} \(k'\) die}{genitive plural after „der fünf``}
\MisW{77}{or-f-FR1-270}{p.~270}{nach zu den \Hl{Teiler} zu rechnen. Ein}{nach zu den \Hl{Teilern} zu rechnen. Ein}{}
\Mis{78}{or-f-FR1-272}{p.~272}{in \Hl{derselbe} Reihenfolge wieder.}{in \Hl{derselben} Reihenfolge wieder.}{}
\Mis{79}{or-f-FR1-277}{p.~277}{\(\mathfrak{G}_{\Hl{m}}\cdot U_{a}\)}{\(\mathfrak{G}_{\Hl{\mu}}\cdot U_{a}\)}{the \(\mu\) elements form the coset \(\mathfrak{G}_{\mu}\cdot U_{a}\), (3) on p.~\Go{en-f-FR1-276}{276}}
\Mis{80}{or-f-FR1-277}{p.~277}{\(S\cdot W_{\Hl{\alpha}}\cdot S^{-1}\)}{\(S\cdot W_{\Hl{a}}\cdot S^{-1}\)}{the element assigned to \(\overline{V}_{\alpha}\) is called \(W_{a}\), as in the next lines}
\MisW{81}{or-f-FR1-278}{p.~278}{zugeordnete \Hl{Nebengruppe} von \(\mathfrak{G}_{\mu}\)}{zugeordnete \Hl{Nebengruppen} von \(\mathfrak{G}_{\mu}\)}{several cosets are listed}
\Mis{82}{or-f-FR1-287}{p.~287}{\(\mathfrak{G}_{\mu \Hl{t}}\)}{\(\mathfrak{G}_{\mu \Hl{p}}\)}{the two groups here are \(\mathfrak{G}_{\mu p}\) and \(\mathfrak{G}_{\mu}\)}
\Mis{83}{or-f-FR1-292}{p.~292}{so ist \(\mathfrak{G}_{p^{\nu}}\) \Hl{eine} der \(\tau\) eine Klasse}{so ist \(\mathfrak{G}_{p^{\nu}}\) \Hl{einer} der \(\tau\) eine Klasse}{“einer der ... Teiler”.}
\Mis{84}{or-f-FR1-294}{p.~294}{Durchschnitte von \Hl{\(\mathfrak{G}_{\lambda}\)} mit den}{Durchschnitte von \Hl{\(\mathfrak{G}_{p^{\lambda}}\)} mit den}{so in (9) and in the lines before}
\Mis{85}{or-f-FR1-298}{p.~298}{fragliche Element \Hl{in }dem zur \(\mathfrak{G}_{\mu}\)}{fragliche Element dem zur \(\mathfrak{G}_{\mu}\)}{“dem Systeme angehört”}
\Mis{86}{or-f-FR1-300}{p.~300}{\(\mathfrak{G}_{p^{\nu-\Hl{1}}}\)}{\(\mathfrak{G}_{p^{\nu-\Hl{2}}}\)}{the series goes on with \(\mathfrak{G}_{p^{\nu-2}}\), as the sentence before says}
\Mis{87}{or-f-FR1-301}{p.~301}{keine der \Hl{Nebengruppe} (7) gleich}{keine der \Hl{Nebengruppen} (7) gleich}{}
\MisW{88}{or-f-FR1-303}{p.~303}{eine Potenz \(p\) sein. Sonst müßte}{eine Potenz \Hl{von }\(p\) sein. Sonst müßte}{}
\Mis{89}{or-f-FR1-306}{p.~306}{verbindende Achse \Hl{ergibt} also}{verbindende Achse \Hl{ergeben} also}{the subject is “Die Drehungen”}
\MisW{90}{or-f-FR1-307}{p.~307}{\(V^{3}\cdot S\cdot V^{-3}=S\) folgert. \Hl{\(S^{3}\)} gehört also}{\(V^{3}\cdot S\cdot V^{-3}=S\) folgert. \Hl{\(V^{3}\)} gehört also}{\(V^{3}\) commutes with \(S\); \(S\) has the period 2}
\Mis{91}{or-f-FR1-311}{p.~311}{Produkt der \(\nu\) \Hl{Gruppe} (2) in der}{Produkt der \(\nu\) \Hl{Gruppen} (2) in der}{}
\Mis{92}{or-f-FR1-313}{p.~313}{\(\cdot S_{2}^{2}+\cdots+\mathfrak{G}_{\mu_{1}}\cdot \Hl{S^{\mu_{2}-1}}\)}{\(\cdot S_{2}^{2}+\cdots+\mathfrak{G}_{\mu_{1}}\cdot \Hl{S_{2}^{\mu_{2}-1}}\)}{powers of \(S_{2}\), as in the other terms}
\Mis{93}{or-f-FR1-314}{p.~314}{\(\Hl{l_{i-1}}\)}{\(\Hl{l_{i}-1}\)}{the last residue modulo \(l_{i}\)}
\Mis{94}{or-f-FR1-317}{p.~317}{Basis in \Hl{den} \(\mathfrak{G}_{m}'\) die Elemente}{Basis in \Hl{der} \(\mathfrak{G}_{m}'\) die Elemente}{one group \(\mathfrak{G}_{m}'\) is meant}
\MisW{95}{or-f-FR1-318}{p.~318}{entsprechen die \Hl{\(l\)} „primitiven“ \(l^{\text{ten}}\)}{entsprechen die \Hl{\(\varphi(l)\)} „primitiven“ \(l^{\text{ten}}\)}{there are \(\varphi(l)\) exponents prime to \(l\), so as many primitive roots}
\Mis{96}{or-f-FR1-319}{p.~319}{\(S_{\Hl{\alpha}}=S_1^{\alpha_1}\cdot S_2^{\alpha_2}\cdots S_k^{\alpha_k}\)}{\(S_{\Hl{a}}=S_1^{\alpha_1}\cdot S_2^{\alpha_2}\cdots S_k^{\alpha_k}\)}{the text below calls “das in (7) gegebene Element” \(S_a\)}
\Mis{97}{or-f-FR1-319}{p.~319}{\(\cdot S_2^{\lambda_2}\cdots \Hl{S^{\lambda_k}})=\varepsilon_1^{\lambda_1\alpha_1}\)}{\(\cdot S_2^{\lambda_2}\cdots \Hl{S_k^{\lambda_k}})=\varepsilon_1^{\lambda_1\alpha_1}\)}{the last element of the basis, as in the next formula}
\Mis{98}{or-f-FR1-320}{p.~320}{\(\displaystyle \sum_{i=\Hl{1}}^{m-1}\chi_\alpha(S_i)=A\)}{\(\displaystyle \sum_{i=\Hl{0}}^{m-1}\chi_\alpha(S_i)=A\)}{the sum runs over all \(m\) elements, as in (10) and in the next formula}
\Mis{99}{or-f-FR1-320}{p.~320}{\(\displaystyle \sum_{i=\Hl{1}}^{m-1}\chi_\alpha(S_i)=A\varepsilon\)}{\(\displaystyle \sum_{i=\Hl{0}}^{m-1}\chi_\alpha(S_i)=A\varepsilon\)}{the sum runs over all \(m\) elements, as in the line before}
\Mis{100}{or-f-FR1-321}{p.~321}{\(\overline{\chi}(\overline{U}_a)\cdot\overline{\chi}\Hl{\cdot}(\overline{U}_b)=\chi(U_a\)}{\(\overline{\chi}(\overline{U}_a)\cdot\overline{\chi}(\overline{U}_b)=\chi(U_a\)}{the factor is the value \(\overline{\chi}(\overline{U}_b)\), not a product}
\Mis{101}{or-f-FR1-322}{p.~322}{Gruppe \(\mathfrak{G}_{m}^{(\chi)}\), \Hl{die} mit der Gruppe}{Gruppe \(\mathfrak{G}_{m}^{(\chi)}\), \Hl{der} mit der Gruppe}{the divisor \(\mathfrak{G}_{t}^{(\chi)}\) of order \(t\) is isomorphic to the complement, not the whole group}
\Mis{102}{or-f-FR1-324}{p.~324}{\(\mathfrak{G}_{t'}^{(\chi)}\) dieser \Hl{Gruppen} erzeugen, so}{\(\mathfrak{G}_{t'}^{(\chi)}\) dieser \Hl{Gruppe} erzeugen, so}{only the one group \(\mathfrak{G}_{t}^{(\chi)}\) is meant}
\Mis{103}{or-f-FR1-324}{p.~324}{\Hl{Grupppe}}{\Hl{Gruppe}}{}
\Mis{104}{or-f-FR1-328}{p.~328}{\((k-1)\) Zahlen \Hl{\(g_0\)}, \(\cdots\), \(g_{i-1}\),}{\((k-1)\) Zahlen \Hl{\(g_1\)}, \(\cdots\), \(g_{i-1}\),}{the numbers are \(g_1, \ldots, g_k\); without \(g_i\) there are \(k-1\) of them}
\Mis{105}{or-f-FR1-328}{p.~328}{\(\displaystyle \Hl{\frac{1}{2}\varphi(2^{\nu})=2^{\nu-2}}\)}{\(\displaystyle \Hl{\frac{1}{2}\varphi(2^{\nu})-1=2^{\nu-2}-1}\)}{\(\lambda^{\prime\prime}\) begins with \(0\) and takes \(2^{\nu-2}\) values, the period of \(S^{\prime\prime}\)}
\Mis{106}{or-f-FR1-332}{p.~332}{\(\Hl{\alpha_n}=n\)}{\(\Hl{a_n}=n\)}{so on p.~\Go{en-f-FR1-331}{331}, with the letters of (1), p.~\Go{en-f-FR1-330}{330}}
\Mis{107}{or-f-FR1-346}{p.~346}{\(\Hl{A_r^{(r)}}\)}{\(\Hl{A^{(r)}}\)}{the systems are \(A^{(r)}\) and \(A^{(s)}\), as in (4)}
\Mis{108}{or-f-FR1-346}{p.~346}{\(T_2\cdot\mathfrak{G}_{\nu!}\cdot \Hl{T^{-1}}=\mathfrak{G}_{\nu!}'',\cdots\)}{\(T_2\cdot\mathfrak{G}_{\nu!}\cdot \Hl{T_2^{-1}}=\mathfrak{G}_{\nu!}'',\cdots\)}{the conjugate formed with \(T_2\)}
\Mis{109}{or-f-FR1-347}{p.~347}{beliebige Permutation \Hl{von }\(T_1\) aus}{beliebige Permutation \(T_1\) aus}{}
\Mis{110}{or-f-FR1-348}{p.~348}{\(\displaystyle \mathfrak{G}_{\frac{1}{2}\nu!}\cdot \Hl{T_1^{-1}}=\mathfrak{G}_{\frac{1}{2}\nu!}''\)}{\(\displaystyle \mathfrak{G}_{\frac{1}{2}\nu!}\cdot \Hl{T_2^{-1}}=\mathfrak{G}_{\frac{1}{2}\nu!}''\)}{the conjugate formed with \(T_2\)}
\Mis{111}{or-f-FR1-349}{p.~349}{\((\Hl{n}-1)\)}{\((\Hl{t}-1)\)}{by (4) there are \(t-1\) of them, \(\mathfrak{G}_{\mu}\cdot U_1\) to \(\mathfrak{G}_{\mu}\cdot U_{t-1}\)}
\Mis{112}{or-f-FR1-351}{p.~351}{die Dinge \Hl{\(2\), \(3\)}, \(\cdots\), \(n\) intransitiv}{die Dinge \Hl{\(3\), \(4\)}, \(\cdots\), \(n\) intransitiv}{\(\mathfrak{G}_{\varkappa}\) leaves 1 and 2 fixed; it is then found transitive of degree \(n-2\)}
\Mis{113}{or-f-FR1-356}{p.~356}{Funktionen \Hl{\(F(x)\) und \(\Phi(x)\)} in}{Funktionen \Hl{\(F(z)\) und \(\Phi(z)\)} in}{the variable is \(z\), see (4)}
\Mis{114}{or-f-FR1-357}{p.~357}{\(\psi_1(\Hl{x})\)}{\(\psi_1(\Hl{z})\)}{the variable is \(z\)}
\MisW{115}{or-f-FR1-357}{p.~357}{identisch, so daß \Hl{für }eine Wurzel \(z=\alpha\)}{identisch, so daß eine Wurzel \(z=\alpha\)}{a root that satisfies the equation is the subject of the sentence}
\Mis{116}{or-f-FR1-359}{p.~359}{Jede Zahl \Hl{\(\theta\)} des Körpers \((\mathfrak{K},\theta)\)}{Jede Zahl \Hl{\(\zeta\)} des Körpers \((\mathfrak{K},\theta)\)}{the number represented in (5) is \(\zeta\); \(\theta\) is the adjoined number}
\Mis{117}{or-f-FR1-366}{p.~366}{\(\zeta_2\) aus \Hl{\(\mathfrak{K}\)} als Körper \((\mathfrak{K},\zeta_2)\)}{\(\zeta_2\) aus \Hl{\(\mathfrak{K}'\)} als Körper \((\mathfrak{K},\zeta_2)\)}{a number of \(\mathfrak{K}\) itself would give no larger field; \(\zeta_2\) lies in \((\mathfrak{K},\zeta_1,\zeta_2')\leqq\mathfrak{K}'\)}
\Mis{118}{or-f-FR1-367}{p.~367}{\(\eta=\gamma_1\theta_1+\gamma_2\theta_2+\cdots+\gamma_n\Hl{\theta}\)}{\(\eta=\gamma_1\theta_1+\gamma_2\theta_2+\cdots+\gamma_n\Hl{\theta_n}\)}{so in (4), p.~\Go{en-f-FR1-373}{373}}
\Mis{119}{or-f-FR1-373}{p.~373}{\(\theta_2\), \(\cdots\), \Hl{\(\theta_m\)} die Permutationen}{\(\theta_2\), \(\cdots\), \Hl{\(\theta_n\)} die Permutationen}{there are \(n\) roots; \(m\) is the order of the group}
\Mis{120}{or-f-FR1-379}{p.~379}{\(\eta_2\), \(\cdots\), \Hl{\(\eta_m\)} übergeht, während}{\(\eta_2\), \(\cdots\), \Hl{\(\eta_\mu\)} übergeht, während}{the first row of (3) ends with \(\eta_\mu\)}
\Mis{121}{or-f-FR1-389}{p.~389}{§ \Hl{14} genannten Untersuchungen}{§ \Hl{13} genannten Untersuchungen}{Hilbert and E. Noether are named on p.~\Go{en-f-FR1-386}{386}, in § 13; this note itself stands in § 14.}
\Mis{122}{or-f-FR1-391}{p.~391}{wesentlichste \Hl{Hlfsmittel} bei}{wesentlichste \Hl{Hilfsmittel} bei}{}
\Mis{123}{or-f-FR1-391}{p.~391}{alle \Hl{Wurzel} „rational bekannt“,}{alle \Hl{Wurzeln} „rational bekannt“,}{}
\Mis{124}{or-f-FR1-392}{p.~392}{der übrigen \Hl{Permutation} der \(\theta\)}{der übrigen \Hl{Permutationen} der \(\theta\)}{}
\Mis{125}{or-f-FR1-394}{p.~394}{\(\mathfrak{G}_{12}\) \Hl{enthaltenen} Permutation}{\(\mathfrak{G}_{12}\) \Hl{enthaltene} Permutation}{}
\Mis{126}{or-f-FR1-395}{p.~395}{\(=-64a_1^3\Hl{-}96a_1a_2-32\)}{\(=-64a_1^3\Hl{+}96a_1a_2-32\)}{for four equal roots the left side is 0; the roots 1, 1, 0, 0 also give 0}
\Mis{127}{or-f-FR1-396}{p.~396}{\(e_1\), \(e_2\), \Hl{\(e_3\)} in der Galoisschen}{\(e_1\), \(e_2\), \Hl{\(e_3\) sind,} in der Galoisschen}{the verb of the relative clause is missing}
\Mis{128}{or-f-FR1-398}{p.~398}{\(\displaystyle \varepsilon^2=\frac{\Hl{-1+i\sqrt{3}}}{2}\)}{\(\displaystyle \varepsilon^2=\frac{\Hl{-1-i\sqrt{3}}}{2}\)}{the square of \(\varepsilon\)}
\MisW{129}{or-f-FR1-399}{p.~399}{Gleichungen \Hl{\(n^{\text{ten}}\)}, deren Galoissche}{Gleichungen \Hl{\(n^{\text{ten}}\) Grades}, deren Galoissche}{}
\Mis{130}{or-f-FR1-402}{p.~402}{die den \Hl{\(\nu\)} Teilern \(t=p_1\), \(p_1^2\),}{die den \Hl{\(\nu_1\)} Teilern \(t=p_1\), \(p_1^2\),}{the divisors listed are \(p_1,p_1^2,\cdots,p_1^{\nu_1}\)}
\MisW{131}{or-f-FR1-404}{p.~404}{Kreisteilungsgleichung \Hl{\(f(z)=0\), sei} im}{Kreisteilungsgleichung \Hl{\(f(z)=0\)} im}{the sentence already has its verb „Wäre``}
\Mis{132}{or-f-FR1-405}{p.~405}{\(g(z)=0\) alle \Hl{\(\mu\)} Wurzeln von (10),}{\(g(z)=0\) alle \Hl{\(m\)} Wurzeln von (10),}{equation (10), p.~\Go{en-f-FR1-401}{401}, has the degree \(m\); \(\mu\) is the degree of \(g(z)\)}
\Mis{133}{or-f-FR1-406}{p.~406}{\(g(z^p)\)}{\(g(z^p)\Hl{=0}\)}{}
\Mis{134}{or-f-FR1-411}{p.~411}{der \Hl{metazykischen} Gleichung (1)}{der \Hl{metazyklischen} Gleichung (1)}{}
\Mis{135}{or-f-FR1-413}{p.~413}{\(z^{p-1}+a_2z^{p-2}+\cdots a_p=0\)}{\(z^{p-1}+a_2z^{p-2}+\cdots\Hl{+} a_p=0\)}{}
\Mis{136}{or-f-FR1-413}{p.~413}{\((\Hl{\varepsilon_k}, \theta)'=\theta_1+\varepsilon^{-k}\theta_2\)}{\((\Hl{\varepsilon^k}, \theta)'=\theta_1+\varepsilon^{-k}\theta_2\)}{the solvent (3), \((\varepsilon^k,\theta)\), after the permutation \(S\)}
\MisW{137}{or-f-FR1-414}{p.~414}{Permutationen der \Hl{Galoischen} Gruppe \(\mathfrak{G}_p\)}{Permutationen der \Hl{Galoisschen} Gruppe \(\mathfrak{G}_p\)}{}
\Mis{138}{or-f-FR1-415}{p.~415}{Winkels in \Hl{\(n\)} gleiche Teile besteht.}{Winkels in \Hl{\(p\)} gleiche Teile besteht.}{so after (11); the degree is \(p\)}
\Mis{139}{or-f-FR1-418}{p.~418}{\(\displaystyle e^{\frac{2i\pi}{p^2}}, \cdots, \Hl{z_p}=e^{\frac{2i\pi}{p^{\nu-1}}}\)}{\(\displaystyle e^{\frac{2i\pi}{p^2}}, \cdots, \Hl{z^p}=e^{\frac{2i\pi}{p^{\nu-1}}}\)}{}
\Mis{140}{or-f-FR1-420}{p.~420}{\((\Hl{\mathfrak{K}}, \varepsilon)\)}{\((\Hl{\mathfrak{R}}, \varepsilon)\)}{the coefficients are rational; so on p.~\Go{en-f-FR1-419}{419} before (8) and below before (11)}
\Mis{141}{or-f-FR1-421}{p.~421}{\(\eta_k=\Hl{e_{k_0}+e_{k_1}\eta+e_{k_2}}\eta^2\)}{\(\eta_k=\Hl{e_{k0}+e_{k1}\eta+e_{k2}}\eta^2\)}{double indices, as in \(e_{k,t-1}\) and in (11)}
\Mis{142}{or-f-FR1-421}{p.~421}{einzelne die \Hl{\(t\)} in der zugehörigen}{einzelne die \Hl{\(\mu\)} in der zugehörigen}{each period (9) has \(\mu\) terms; the equation (15) has the degree \(\mu\)}
\Mis{143}{or-f-FR1-427}{p.~427}{\(\displaystyle (\frac{1}{\sin 8(4p-\Hl{3})\omega}-\frac{1}{\sin 8(4p-1)\omega}\)}{\(\displaystyle (\frac{1}{\sin 8(4p-\Hl{2})\omega}-\frac{1}{\sin 8(4p-1)\omega}\)}{the term \(\sin^2(8p-3)^2\omega\) belongs to \(\nu=4p-2\) and \(\nu=4p-1\)}
\Mis{144}{or-f-FR1-428}{p.~428}{\(\displaystyle z^{\frac{\Hl{p-3}}{2}}\Psi\left(\frac{1}{z}\right)=\Psi(z)\)}{\(\displaystyle z^{\frac{\Hl{p-1}}{2}}\Psi\left(\frac{1}{z}\right)=\Psi(z)\)}{\(\Psi\) has the lowest term \(\pm z\), no constant term; for \(p=5\) \(\Psi=z\); compare (19) for \(p=31\)}
\MisW{145}{or-f-FR1-436}{p.~436}{\(\eta_{\varkappa}=-1+\beta^{-\varkappa}(\beta, \eta)+\beta^{-2\varkappa}(\beta^2, \eta)+\beta^{-3\varkappa}(\beta^3, \eta)+\cdots+\beta^{-(t-1)\varkappa}(\beta^{t-1}, \eta).\)}{\(\Hl{t}\eta_{\varkappa}=-1+\beta^{-\varkappa}(\beta, \eta)+\beta^{-2\varkappa}(\beta^2, \eta)+\beta^{-3\varkappa}(\beta^3, \eta)+\cdots+\beta^{-(t-1)\varkappa}(\beta^{t-1}, \eta).\)}{adding (6) and the equations (4) multiplied by \(\beta^{-\varkappa},\beta^{-2\varkappa},\cdots\) gives \(t\eta_\varkappa\); compare (8), p.~\Go{en-f-FR1-414}{414}}
\Mis{146}{or-f-FR1-436}{p.~436}{ersten Primteiler \Hl{\(t\),} von \((p-1)\)}{ersten Primteiler \Hl{\(t_1\)} von \((p-1)\)}{\(t_1\) is the first prime divisor of \(p-1\), p.~\Go{en-f-FR1-435}{435}; a comma stands in place of the index 1}
\Mis{147}{or-f-FR1-437}{p.~437}{den \Hl{Resolventen} \((\beta, \eta)\) arbeiten,}{den \Hl{Solventen} \((\beta, \eta)\) arbeiten,}{\((\beta,\eta)\) are the Lagrange solvents, p.~\Go{en-f-FR1-433}{433} and p.~\Go{en-f-FR1-436}{436}}
\Mis{148}{or-f-FR1-438}{p.~438}{\(\displaystyle \sin\frac{2\pi}{\Hl{7}}\)}{\(\displaystyle \sin\frac{2\pi}{\Hl{17}}\)}{the example is \(p=17\)}
\Mis{149}{or-f-FR1-438}{p.~438}{\(\displaystyle \cos\frac{2\pi}{\Hl{7}}\)}{\(\displaystyle \cos\frac{2\pi}{\Hl{17}}\)}{the example is \(p=17\)}
\Mis{150}{or-f-FR1-439}{p.~439}{\(\displaystyle \Hl{\eta_0}\eta_2+\eta_2\eta_0+\eta_0\eta_1=-\frac{1}{3}\)}{\(\displaystyle \Hl{\eta_1}\eta_2+\eta_2\eta_0+\eta_0\eta_1=-\frac{1}{3}\)}{as in the two equations before}
\Mis{151}{or-f-FR1-443}{p.~443}{\(w^{4}+w^{3}+4w^{2}\Hl{-9}w+23=0\)}{\(w^{4}+w^{3}+4w^{2}\Hl{+20}w+23=0\)}{from (26) with \(p=29\), \(a=5\); checked by calculating the periods}
\Mis{152}{or-f-FR1-445}{p.~445}{primitiven \Hl{Einheitswurzel} \(g\)}{primitiven \Hl{Kongruenzwurzel} \(g\)}{\(g\) is a primitive root modulo \(p\); he distinguishes the two names on p.~\Go{en-f-FR1-418}{418}}
\Mis{153}{or-f-FR1-445}{p.~445}{\Hl{bestehenden Substitutionen}.}{\Hl{bestehende Gruppe}.}{\emph{Uncertain.} \(T\) generates the cyclic group \(\mathfrak{G}_{p-1}\) of the substitutions (7); the exact word meant (group, divisor) is uncertain}
\MisW{154}{or-f-FR1-445}{p.~445}{Keine zwei \Hl{diese} \(\mathfrak{G}_{p-1}\) haben außer}{Keine zwei \Hl{dieser} \(\mathfrak{G}_{p-1}\) haben außer}{}
\MisW{155}{or-f-FR1-450}{p.~450}{genau alle \Hl{Permutationen}, die \(\theta_0\)}{genau alle \Hl{Permutationen dar}, die \(\theta_0\)}{„stellt \(\ldots\) dar``}
\Mis{156}{or-f-FR1-451}{p.~451}{Graden \Hl{\(<p\)} und Koeffizienten}{Graden \Hl{\(<p-1\)} und Koeffizienten}{the cyclotomic equation has the degree \(p-1\)}
\MisW{157}{or-f-FR1-457}{p.~457}{unabhängige \Hl{Variable}, während}{unabhängige \Hl{Variable auf}, während}{„fassen \(\ldots\) auf``}
\Mis{158}{or-f-FR1-460}{p.~460}{\(\displaystyle \Hl{\varphi^{k+\frac{1}{2}(p-1)}}\)}{\(\displaystyle \Hl{\varphi_{k+\frac{1}{2}(p-1)}}\)}{an index, as in (1)}
\clearpage\Drop{after}{0}{Notes}
\Banner{EDITORIAL APPENDIX, VOLUME I \quad / \quad 4}{Notes}
\noindent These notes were written for this edition. They tell what became of some results and questions in this volume, and where one can read about it.\par
\Subhead{Polynomials, forms and transformations}
\KSym{FR1-90}{p.~90}{What was missing in the proof of 1799?}{In his dissertation Gauss follows the two curves on which the real part and the imaginary part of \(f(z)\) vanish. He asserts without proof that a branch of such a curve which enters a disk must leave it again. The assertion is true. A.~Ostrowski gave a complete justification in 1920 (Gauss, \emph{Werke} X, part~2). S.~Basu and D.~J.~Velleman describe the gap and fill it with elementary analysis, \href{https://doi.org/10.4169/amer.math.monthly.124.8.688}{\emph{Amer.\ Math.\ Monthly} 124 (2017), no.~8, 688}, \href{https://arxiv.org/abs/1704.06585}{authors' text}, pp.~1--3. The proof given here on \Go{en-f-FR1-90}{p.~90} to \Go{en-f-FR1-92}{p.~92} rests on the minimum of \(|f(z)|\) and makes no use of the curves. They return on \Go{en-f-FR1-234}{p.~234}.}
\KSym{FR1-113}{p.~113}{Which term carries the sign?}{With the definition (2) the resultant contains \(a_0^mb_m^n\) with the sign \(+\) and \(a_n^mb_0^n\) with the factor \((-1)^{mn}\). In the printed formula (4) the factor stands at the other term. For \(m=n=1\) the definition gives \(R=a_0b_1-a_1b_0\). The determinant \(C\) on \Go{en-f-FR1-116}{p.~116} is therefore equal to \(R\), without the sign \((-1)^{mn}\) that appears on \Go{en-f-FR1-117}{p.~117} and \Go{en-f-FR1-121}{p.~121}. Computer algebra confirms both statements for the degrees \((n,m)=(1,1),(2,1),(3,1),(2,2),(3,2),(3,3)\). The two forms (3) are those of the \href{https://encyclopediaofmath.org/wiki/Resultant}{\emph{Encyclopedia of Mathematics}, Resultant}. Whether \(R\) vanishes does not depend on the sign, so the theorems about common roots stand.}
\KSym{FR1-183}{p.~183}{How far does the substitution of Tschirnhaus lead?}{For the fifth degree it leads further than the text suggests. E.~S.~Bring showed in 1786 that every quintic can be reduced by means of radicals to the form \(z^5+az+1=0\), with one parameter. W.~R.~Hamilton reduced the degrees 6, 7 and 8 to two, three and four parameters in 1836. The least number of parameters needed at each step is now called the resolvent degree \(\operatorname{RD}(n)\). It is 1 for \(n\leqq5\). Hilbert expected \(\operatorname{RD}(6)=2\), \(\operatorname{RD}(7)=3\) and \(\operatorname{RD}(8)=4\) (B.~Farb and J.~Wolfson, \href{https://arxiv.org/abs/1803.04063}{arXiv:1803.04063}, pp.~1--4). These three equalities were still open in December 2026, and no \(n\) with \(\operatorname{RD}(n)>1\) was known (N.~Baydoun and J.~Delgado, \href{https://arxiv.org/abs/2612.36389}{arXiv:2612.36389}, p.~2).}
\Subhead{Real roots}
\KSym{FR1-198}{p.~198}{Can the two counts be prescribed together?}{For the positive roots alone nothing can be added to the theorem on \Go{en-f-FR1-197}{p.~197}. If a sequence of signs has \(k\) variations and \(k-p\) is even and not negative, any \(p\) positive numbers are exactly the positive roots of some equation with these signs. The number of positive and the number of negative roots cannot always be prescribed together, even when the theorem allows each of them. With the signs \(+,-,-,-,+\) each kind can occur zero times or twice, but an equation with no positive and two negative roots does not exist. A.~Albouy and Y.~Fu prove these statements and list the exceptions of degrees 5 and 6, \href{https://doi.org/10.4171/EM/262}{\emph{Elem.\ Math.} 69 (2014), 186--194}, \href{https://arxiv.org/abs/1307.6842}{authors' text}, pp.~2, 6--9. The example of degree 4 is due to D.~J.~Grabiner, \href{https://doi.org/10.1080/00029890.1999.12005131}{\emph{Amer.\ Math.\ Monthly} 106 (1999), 854--856}.}
\KSym{FR1-230}{p.~230}{What is the characteristic called now?}{Kronecker defined it for \(n+1\) functions of \(n\) variables. It is the forerunner of the degree of a mapping. J.~Hadamard extended it in 1910, and L.~E.~J.~Brouwer defined the degree of a continuous mapping in 1911. J.~Mawhin traces the way from Kronecker through Poincaré to both of them, \href{https://www.numdam.org/item/PHSC_2000__4_1_103_0/}{\emph{Philosophia Scientiae} 4 (2000), no.~1, 103--143}, pp.~106--107, 110. In the case on \Go{en-f-FR1-234}{p.~234} and \Go{en-f-FR1-235}{p.~235}, where \(\varphi\) and \(\psi\) are the real and the imaginary part of \(f(z)\), the number \(K\) says how often \(f(z)\) winds around 0 while \(z\) goes once around \(k_\chi\).}
\KSym{FR1-239}{p.~239}{Who asked, and who had answered before?}{The problem in engineering came from A.~Stodola, who worked on turbines. E.~J.~Routh had solved it in 1877, and neither Stodola nor Hurwitz knew of his solution. Already in 1856 Ch.~Hermite had expressed the condition by a definite quadratic form. M.~Nekvinda reports this in \href{https://dml.cz/handle/10338.dmlcz/104347}{\emph{Aplikace matematiky} 34 (1989), 177--196}, p.~178. The theorem is now called the criterion of Routh and Hurwitz, see the \href{https://encyclopediaofmath.org/wiki/Routh-Hurwitz_criterion}{\emph{Encyclopedia of Mathematics}}. Hurwitz's paper is \href{https://doi.org/10.1007/BF01446812}{\emph{Math.\ Ann.} 46 (1895), 273--284}.}
\KSym{FR1-251}{p.~251}{The continued fraction, corrected}{The printed continued fraction is right as far as its sixth partial denominator. The root is \(1.912229178\ldots\), and its expansion begins \((1,1,10,2,1,1,5,2,1,1,1,6,\ldots)\). The seventh, eighth and ninth convergents are \(\frac{610}{319}\), \(\frac{1329}{695}\) and \(\frac{1939}{1014}\). The last two enclose the root between \(1.912228\ldots\) and \(1.912231\). The value \(1.912193\) on \Go{en-f-FR1-252}{p.~252} is too small by 36 units of the sixth decimal place, and the value on \Go{en-f-FR1-257}{p.~257} comes from it. The trigonometric solution on \Go{en-f-FR1-260}{p.~260} gives \(1.91223\ldots\) and so agrees with the corrected value to five places.}
\Subhead{Finite groups}
\KSym{FR1-284}{p.~284}{Metacyclic then and now}{A finite group whose series of indices consists of prime numbers is now called solvable (J.~S.~Milne, \href{https://www.jmilne.org/math/CourseNotes/GT.pdf}{\emph{Group Theory}}, version 4.01, p.~90). Fricke mentions this name on \Go{en-f-FR1-300}{p.~300}. Today a metacyclic group is one with a cyclic normal subgroup whose quotient group is cyclic too (\href{https://encyclopediaofmath.org/wiki/Metacyclic_group}{\emph{Encyclopedia of Mathematics}, Metacyclic group}). The tetrahedral group \(\mathfrak{G}_{12}\) is metacyclic in the sense of this book and not in the present one. The congruence groups on \Go{en-f-FR1-445}{p.~445} are metacyclic in both senses.}
\KSym{FR1-295}{p.~295}{Does the count hold for other orders?}{Frobenius proved in 1895 that for every divisor \(n\) of the order of a finite group the number of elements \(S\) with \(S^n=1\) is a multiple of \(n\), and he came back to it in 1903. He conjectured that these elements form a normal divisor whenever there are exactly \(n\) of them. The conjecture was reduced to simple groups and is proved with the help of their classification (\href{https://encyclopediaofmath.org/wiki/Frobenius_conjecture}{\emph{Encyclopedia of Mathematics}, Frobenius conjecture}). N.~Iiyori and H.~Yamaki announced it in \href{https://doi.org/10.1090/S0273-0979-1991-16084-2}{\emph{Bull.\ Amer.\ Math.\ Soc.} 25 (1991), 413--416}. In the squarefree case here the normal divisor of order \(l\) can be read off from the composition series on \Go{en-f-FR1-300}{p.~300}, all of whose terms are normal divisors of \(\mathfrak{G}_m\).}
\KSym{FR1-303}{p.~303}{The next step was already taken}{Two primes to arbitrary powers are enough. W.~Burnside proved in 1904 that every group of order \(p^\alpha q^\beta\) is solvable (\href{https://doi.org/10.1112/plms/s2-1.1.388}{\emph{Proc.\ London Math.\ Soc.} (2) 1 (1904), 388--392}). The present volume does not mention it. In the list on \Go{en-f-FR1-304}{p.~304} the orders 36, 72 and 100 are thereby settled without calculation, and only 60, 84 and 90 remain. W.~Feit and J.~G.~Thompson proved in 1963 that every group of odd order is solvable (\href{https://doi.org/10.2140/pjm.1963.13.775}{\emph{Pacific J.~Math.} 13 (1963), no.~3}). Both theorems are stated by J.~S.~Milne, \href{https://www.jmilne.org/math/CourseNotes/GT.pdf}{\emph{Group Theory}}, version 4.01, p.~90.}
\KSym{FR1-310}{p.~310}{How does the list go on?}{The five groups named here are all the simple groups of composite order up to 1000. The next order is 1092. Up to 20159 each order that occurs belongs to one group only, and for 20160 there are two (\href{https://oeis.org/A109379}{OEIS A109379}, with the orders in \href{https://oeis.org/A001034}{A001034}). Let \(\mathrm{PSL}(2,q)\) be the group of the linear fractional substitutions of determinant 1 over the field of \(q\) elements. For \(q=5,7,9,8,11\) its order is 60, 168, 360, 504, 660, and so the five groups are these. The complete list of the finite simple groups consists of the cyclic groups of prime order, the alternating groups, the groups of Lie type and 26 sporadic groups (J.~S.~Milne, \href{https://www.jmilne.org/math/CourseNotes/GT.pdf}{\emph{Group Theory}}, version 4.01, pp.~52--53).}
\KSym{FR1-352}{p.~352}{The exception in degree six}{If the six systems, two of which are shown in (10) on \Go{en-f-FR1-353}{p.~353}, are taken as new objects, every permutation of \(x_1,\ldots,x_6\) permutes them. This gives an automorphism of \(\mathfrak{G}_{720}\) which does not come from transforming by an element, and for no other degree does a symmetric group have one. O.~Hölder described it in 1895, in the paper \emph{Bildung zusammengesetzter Gruppen} cited on \Go{en-f-FR1-303}{p.~303}. See B.~Howard, J.~Millson, A.~Snowden and R.~Vakil, \href{https://arxiv.org/abs/0710.5916}{arXiv:0710.5916}, pp.~1, 3. The group \(\mathfrak{G}_{120}\) on \Go{en-f-FR1-353}{p.~353} is the group of all linear fractional substitutions modulo 5. One lets \(x_1,x_2,x_3,x_5,x_4,x_6\) correspond to \(0,1,2,3,4,\infty\), and \(S\) becomes \(t'\equiv t+1\).}
\Subhead{Fields and the group of an equation}
\KSym{FR1-354}{p.~354}{Which restriction is meant?}{On \Go{en-f-FR1-358}{p.~358} an irreducible equation \(f(z)=0\) has no multiple root, because \(f\) is coprime to \(f'\). For characteristic \(p\) this fails exactly when \(f(z)\) is a polynomial in \(z^p\), since \(f'\) then vanishes identically. An example is \(z^p-t=0\) over the field of the rational functions of \(t\) modulo \(p\). A field of characteristic \(p\) has no such equations if and only if each of its elements is a \(p\)th power. Finite fields have this property (J.~S.~Milne, \href{https://www.jmilne.org/math/CourseNotes/FT.pdf}{\emph{Fields and Galois Theory}}, version 5.10, p.~33). The distinction between separable and inseparable extensions goes back to the paper of E.~Steinitz named in the note, \href{https://doi.org/10.1515/crll.1910.137.167}{\emph{J.~reine angew.\ Math.} 137 (1910), 167--309} (Milne, p.~26).}
\KSym{FR1-386}{p.~386}{How many equations have an affect?}{Let \(H\) be a bound for the absolute values of the integral coefficients \(a_1,\ldots,a_n\). For \(n\geqq3\) at most \(cH^{n-1}\) among the \((2H+1)^n\) equations have an affect, where \(c\) depends only on \(n\). The exponent cannot be lowered, as the equations with \(a_n=0\) show. For \(n=2\) the number grows like \(2H\log H\). B.~L.~van der Waerden conjectured this in 1936 (\href{https://doi.org/10.1007/BF01707594}{\emph{Monatsh.\ Math.\ Phys.} 43 (1936), 133--147}), and M.~Bhargava proved it for all \(n\), \href{https://doi.org/10.4007/annals.2025.201.2.1}{\emph{Ann.\ of Math.} 201 (2025), 339--377}, \href{https://arxiv.org/abs/2111.06507}{author's text}, pp.~1--2. Simple equations without an affect in every degree \(n\geqq2\) are \(z^n-z-1=0\) (K.~Conrad, \href{https://kconrad.math.uconn.edu/blurbs/gradnumthy/galoisselmerpoly.pdf}{\emph{The Galois group of \(x^n-x-1\) over \(\mathbf{Q}\)}}, p.~1).}
\KSym{FR1-386}{p.~386}{Which groups can be prescribed?}{The paper of E.~Noether named in the note stands in \href{https://doi.org/10.1007/BF01457099}{\emph{Math.\ Ann.} 78 (1917), 221--229}. A group \(\mathfrak{G}\) of permutations of \(x_1,\ldots,x_n\) is a Galois group over the rational field whenever the rational functions it leaves unchanged are the rational functions of \(n\) independent ones among them, with rational coefficients throughout. I.~R.~Shafarevich proved in 1954 that every solvable group, metacyclic in the language of this book, is a Galois group over the rational field. A.~Schmidt and K.~Wingberg give a complete proof, which also corrects an error concerning the prime 2 (\href{https://arxiv.org/abs/math/9809211}{arXiv:math/9809211}, p.~1). All 26 sporadic simple groups occur as well, the last of them, \(M_{23}\), since a paper of 2026 (X.~Huang, B.~Jackson, K.-H.~Lee, B.~Poonen, R.~Pries and S.~Zhang, \href{https://arxiv.org/abs/2608.08538}{arXiv:2608.08538}, pp.~1--2). For arbitrary finite groups the question is open (same paper, p.~2).}
\KSym{FR1-387}{p.~387}{Eisenstein, Schönemann and the lemniscate}{Th.~Schönemann had published an equivalent criterion in 1846, \href{https://doi.org/10.1515/crll.1846.32.93}{\emph{J.~reine angew.\ Math.} 32 (1846), 93--105}. Eisenstein needed his for coefficients \(a+bi\) with rational integers \(a,b\), in dividing the lemniscate. He also applied it to the cyclotomic equation of prime degree \(p\), which it settles after the substitution \(z=x+1\). The condition on \(c_n\) is essential. Eisenstein thought it enough that some coefficient other than \(c_0\) is not divisible by \(p^2\), but \(x^2+6x+8=(x+2)(x+4)\) contradicts this for \(p=2\). See S.~H.~Weintraub, \href{https://www.lehigh.edu/~shw2/preprints/eisenstein.pdf}{\emph{A mild generalization of Eisenstein's criterion}}, p.~1. The equations for the primitive division points of the lemniscate are irreducible over the field of \(i\) for every divisor \(a+bi\) prime to \(1+i\), composite ones included (D.~A.~Cox and T.~Hyde, \href{https://doi.org/10.1016/j.jnt.2013.08.006}{\emph{J.~Number Theory} 135 (2014), 43--59}, \href{https://arxiv.org/abs/1208.2653}{authors' text}, Theorem~5.7).}
\Subhead{Solvable equations}
\KSym{FR1-441}{p.~441}{In which of the three intervals does the first period lie?}{For \(\varepsilon=e^{\frac{2i\pi}{p}}\) the value \(3\eta_0+1\) is the sum of the numbers \(e^{\frac{2i\pi}{p}\nu^3}\) over \(\nu=0,1,\ldots,p-1\). The equation (17) alone does not tell which of its three roots this is, just as (3) on \Go{en-f-FR1-425}{p.~425} leaves the sign open. For the 45 primes \(p\equiv1\pmod 3\) below 500 it lies in the upper interval 24 times, in the middle one 14 times and in the lower one 7 times. The ratio is close to \(3:2:1\), which E.~E.~Kummer noticed in 1846. D.~R.~Heath-Brown and S.~J.~Patterson proved that in the long run the three intervals are equally frequent, \href{https://doi.org/10.1515/crll.1979.310.111}{\emph{J.~reine angew.\ Math.} 310 (1979), 111--130}. Yet the preference is real. Patterson conjectured in 1978 that the sum of \(\frac{3\eta_0+1}{2\sqrt p}\) over the primes up to \(X\) grows like \(\frac{(2\pi)^{2/3}}{5\,\Gamma(2/3)}\cdot\frac{X^{5/6}}{\log X}\), which is more slowly than the number of these primes. A.~Dunn and M.~Radziwi\l\l{} proved a smoothed form of this under the assumption of the generalized Riemann hypothesis for Hecke \(L\)-functions over the field of \(\varrho\), \href{https://doi.org/10.4007/annals.2024.200.3.3}{\emph{Ann.\ of Math.} 200 (2024), 967--1057}, \href{https://arxiv.org/abs/2109.07463}{authors' text}, pp.~1--3. A paper by OpenAI, dated 25~September 2026, proves it without this assumption (\href{https://github.com/openai/math/blob/main/preprints/An-unconditional-first-moment-for-cubic-Gauss-sums-September-25-2026/paper.pdf}{\emph{An unconditional first moment for cubic Gauss sums}}, Theorem~1.1 and (1.5)).}
\KSym{FR1-451}{p.~451}{An easy test, and the remaining groups of prime degree}{L.~Kronecker stated this theorem in 1856. It gives equations that cannot be solved by radicals, for instance \(z^5-4z-2=0\), which is irreducible by the theorem on \Go{en-f-FR1-387}{p.~387} and has three real roots. J.~Brzezi\'nski and J.~Stevens describe Kronecker's reasons and correct an error in an elementary proof by H.~Weber, \href{https://arxiv.org/abs/2406.14221}{arXiv:2406.14221}, pp.~1--4. The transitive groups of prime degree \(p\) that are not congruence groups are known through the classification of the simple groups. Besides the alternating and the symmetric group they are certain groups of projective substitutions for \(p=\frac{q^n-1}{q-1}\), where \(q\) is a prime power, together with \(\mathrm{PSL}(2,11)\) and \(M_{11}\) for \(p=11\) and \(M_{23}\) for \(p=23\) (G.~A.~Jones and A.~K.~Zvonkin, \href{https://arxiv.org/abs/2010.08023}{arXiv:2010.08023}, Theorem~2.1, p.~3).}

\clearpage\Drop{sources}{0}{References}
\Banner{EDITORIAL APPENDIX, VOLUME I \quad / \quad 5}{References}
\noindent These are the works that the glossary cites. The numbers after each reference lead back to its entries. The works named in the notes stand there in full.\par\medskip
\newcommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{H.~F.~Baker, \emph{Abel’s Theorem and the Allied Theory Including the Theory of the Theta Functions} (Cambridge: University Press, 1897).\enspace\href{https://archive.org/details/abelstheoremalli00bakeuoft}{\sffamily\footnotesize [Online]}}{\Go{g-94}{94}}
\GRef{2}{William Snow Burnside and Arthur William Panton, \emph{The Theory of Equations, with an Introduction to the Theory of Binary Algebraic Forms}, second edition, Dublin University Press Series, 1886.\enspace\href{https://archive.org/details/theoryofequat2ed00burnuoft}{\sffamily\footnotesize [Online]}}{\Go{g-28}{28}}
\GRef{3}{William Burnside, \emph{Theory of Groups of Finite Order}, Cambridge University Press 1897, Project Gutenberg eBook 40395.\enspace\href{https://www.gutenberg.org/ebooks/40395}{\sffamily\footnotesize [Online]}}{\Go{g-37}{37}, \Go{g-44}{44}}
\GRef{4}{Maxime Bôcher, \emph{Introduction to Higher Algebra}, prepared with the co-operation of E. P. R. Duval, Macmillan, New York 1907 (page numbers of the printing of 1915).\enspace\href{https://archive.org/details/introductiontohi00bc}{\sffamily\footnotesize [Online]}}{\Go{g-9}{9}, \Go{g-10}{10}, \Go{g-11}{11}, \Go{g-12}{12}, \Go{g-14}{14}, \Go{g-23}{23}, \Go{g-24}{24}}
\GRef{5}{Florian Cajori, \emph{An Introduction to the Modern Theory of Equations}, Macmillan, New York 1904 (printing of 1921).\enspace\href{https://archive.org/details/introductiontomo00cajoiala}{\sffamily\footnotesize [Online]}}{\Go{g-2}{2}, \Go{g-5}{5}, \Go{g-25}{25}, \Go{g-26}{26}, \Go{g-30}{30}, \Go{g-31}{31}, \Go{g-32}{32}, \Go{g-33}{33}, \Go{g-34}{34}}
\GRef{6}{George Chrystal, \emph{Algebra: An Elementary Text-Book}, part~II, second edition (London: Adam and Charles Black, 1900; reprint of 1906).\enspace\href{https://archive.org/details/algebraelementar02chryuoft}{\sffamily\footnotesize [Online]}}{\Go{g-83}{83}}
\GRef{7}{Leonard Eugene Dickson, \emph{Elementary Theory of Equations}, John Wiley and Sons, New York 1914.\enspace\href{https://archive.org/details/elementarytheory00dickuoft}{\sffamily\footnotesize [Online]}}{\Go{g-2}{2}, \Go{g-5}{5}, \Go{g-6}{6}, \Go{g-13}{13}, \Go{g-15}{15}, \Go{g-27}{27}, \Go{g-29}{29}, \Go{g-35}{35}}
\GRef{8}{Leonard Eugene Dickson, \emph{Introduction to the Theory of Algebraic Equations} (New York: Wiley, 1903).\enspace\href{https://archive.org/details/introductiontoth00dickuoft}{\sffamily\footnotesize [Online]}}{\Go{g-56}{56}, \Go{g-61}{61}, \Go{g-70}{70}, \Go{g-78}{78}}
\GRef{9}{Leonard Eugene Dickson, \emph{History of the Theory of Numbers}, volume~I, \emph{Divisibility and Primality} (Washington: Carnegie Institution, 1919).\enspace\href{https://archive.org/details/historyoftheoryo01dick}{\sffamily\footnotesize [Online]}}{\Go{g-65}{65}, \Go{g-67}{67}, \Go{g-69}{69}, \Go{g-74}{74}, \Go{g-89}{89}}
\GRef{10}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~II, part~I, \emph{Functions of a Complex Variable}, translated by Earle Raymond Hedrick and Otto Dunkel (Boston: Ginn, 1916).}{\Go{g-98}{98}}
\GRef{11}{John Hilton Grace and Alfred Young, \emph{The Algebra of Invariants}, Cambridge University Press 1903.\enspace\href{https://archive.org/details/algebraofinvaria00graciala}{\sffamily\footnotesize [Online]}}{\Go{g-16}{16}, \Go{g-17}{17}, \Go{g-18}{18}, \Go{g-19}{19}, \Go{g-20}{20}, \Go{g-21}{21}, \Go{g-22}{22}}
\GRef{12}{James Harkness and Frank Morley, \emph{A Treatise on the Theory of Functions} (New York and London: Macmillan, 1893).\enspace\href{https://archive.org/details/treatiseontheory00harkuoft}{\sffamily\footnotesize [Online]}}{\Go{g-73}{73}, \Go{g-91}{91}, \Go{g-98}{98}, \Go{g-99}{99}}
\GRef{13}{Felix Klein, \emph{On the Order-Seven Transformation of Elliptic Functions}, translated by Silvio Levy, in \emph{The Eightfold Way}, MSRI Publications 35, pp. 287--331. The linked chapter carries the date 1998.\enspace\href{https://library.slmath.org/books/Book35/files/klein.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-42}{42}}
\GRef{14}{G.~B.~Mathews, \emph{Theory of Numbers}, part~I (Cambridge: Deighton, Bell, 1892). The words of the arithmetic of quadratic forms, after Gauss and Dirichlet.\enspace\href{https://archive.org/details/theoryofnumbersp00math}{\sffamily\footnotesize [Online]}}{\Go{g-58}{58}, \Go{g-59}{59}, \Go{g-60}{60}, \Go{g-62}{62}, \Go{g-63}{63}, \Go{g-64}{64}, \Go{g-65}{65}, \Go{g-66}{66}, \Go{g-67}{67}, \Go{g-68}{68}, \Go{g-69}{69}, \Go{g-75}{75}, \Go{g-77}{77}, \Go{g-80}{80}, \Go{g-82}{82}, \Go{g-89}{89}}
\GRef{15}{G. A. Miller, H. F. Blichfeldt and L. E. Dickson, \emph{Theory and Applications of Finite Groups} (New York, John Wiley and Sons, 1916).\enspace\href{https://archive.org/details/theoryapplicatio00milluoft}{\sffamily\footnotesize [Online]}}{\Go{g-8}{8}, \Go{g-37}{37}}
\GRef{16}{Eugen Netto, \emph{The Theory of Substitutions and its Applications to Algebra}, translated by F.~N.~Cole (Ann Arbor: Register Publishing Company, 1892).\enspace\href{https://archive.org/details/theoryofsubstitu00nettuoft}{\sffamily\footnotesize [Online]}}{\Go{g-56}{56}, \Go{g-61}{61}, \Go{g-70}{70}, \Go{g-83}{83}}
\GRef{17}{Legh Wilber Reid, \emph{The Elements of the Theory of Algebraic Numbers}, with an introduction by David Hilbert (New York: Macmillan, 1910). A textbook on ideals in quadratic fields; a field is a \emph{realm} there.}{\Go{g-1}{1}, \Go{g-4}{4}, \Go{g-7}{7}, \Go{g-58}{58}, \Go{g-59}{59}, \Go{g-62}{62}, \Go{g-63}{63}, \Go{g-64}{64}, \Go{g-65}{65}, \Go{g-66}{66}, \Go{g-68}{68}, \Go{g-74}{74}, \Go{g-75}{75}, \Go{g-77}{77}}
\GRef{18}{Theodor Reye, \emph{Lectures on the Geometry of Position}, part~I, translated by Thomas F.~Holgate (New York: Macmillan, 1898). The projective geometry of von~Staudt, taught to engineers; its words are those of the generation after Steiner.\enspace\href{https://archive.org/details/lectgeomposition00reyerich}{\sffamily\footnotesize [Online]}}{\Go{g-93}{93}}
\GRef{19}{Henry J.~S.~Smith, \emph{Report on the Theory of Numbers} (1859--1865), in \emph{The Collected Mathematical Papers}, volume~I (Oxford: Clarendon Press, 1894).\enspace\href{https://archive.org/details/collectedmathema01smituoft}{\sffamily\footnotesize [Online]}}{\Go{g-60}{60}, \Go{g-71}{71}, \Go{g-80}{80}, \Go{g-82}{82}}
\GRef{20}{E.~C.~Titchmarsh, \emph{The Zeta-Function of Riemann} (Cambridge: University Press, 1930).}{\Go{g-88}{88}}
\GRef{21}{E.~T.~Whittaker and G.~N.~Watson, \emph{A Course of Modern Analysis}, third edition (Cambridge: University Press, 1920).}{\Go{g-88}{88}, \Go{g-91}{91}, \Go{g-93}{93}, \Go{g-99}{99}}

\Volume{II}{2}\bookmark[dest=Fricke-II.glossary,level=1]{Volume II}\Drop{glossary}{0}{Glossary}
\Banner{EDITORIAL APPENDIX, VOLUME II \quad / \quad 1}{Glossary}
\noindent Fricke wrote in German. An entry gives the word of the original and beside it the English of the translation. It leads to a page of the print on which the word stands, in both texts; the two numbers on the right are pages of this reader. The reference leads to a \Go{sources}{work in English} that uses the term. Where that work has another word, it stands in parentheses, and where no work is named, the word is ordinary mathematical English or our own rendering. The glossaries of this series of editions agree with each other: the same word in the same meaning has the same English. Where a word of the time means something else today, the remark says so.\par
\medskip
\providecommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{Term of the original}English equivalent\hfill
\makebox[.082\linewidth][r]{Original}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
\providecommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{4pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright{\Go{or-f-#4}{\bfseries\boldmath\strut#2\strut}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-f-#4}{\itshape\strut#3\strut}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{or-f-#4}{\PageFor{or-f-#4}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-f-#4}{\PageFor{en-f-#4}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent\strut #5\strut\par\endgroup
\vskip 4pt\Rule\end{minipage}\par\penalty0}

\Subhead{Algebra, groups and equations}
\TermRow{1}{multiplikative Substitution}{multiplicative substitution}{FR2-2}{p.~2. \Go{ref-20}{[20] Miller, Blichfeldt and Dickson}, p.~196 (\emph{canonical form}). Only the coefficients of the diagonal differ from zero.}
\TermRow{2}{Multiplikatoren}{multipliers}{FR2-2}{p.~2. \Go{ref-20}{[20] Miller, Blichfeldt and Dickson}, p.~196. The coefficients of a multiplicative substitution.}
\TermRow{3}{Ähnlichkeitssubstitution}{similarity substitution}{FR2-2}{p.~2. \Go{ref-20}{[20] Miller, Blichfeldt and Dickson}, p.~196 (\emph{similarity-transformations}). All variables are multiplied by the same number.}
\TermRow{4}{lineare Substitution}{linear substitution}{FR2-3}{p.~3. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~32; \Go{ref-20}{[20] Miller, Blichfeldt and Dickson}, p.~194 (\emph{linear transformation}). Of the homogeneous coordinates, later of their ratios.}
\TermRow{5}{ähnliche Substitutionen}{similar substitutions}{FR2-3}{p.~3. \Go{ref-20}{[20] Miller, Blichfeldt and Dickson}, p.~196 (\emph{similarity-transformations}). One arises from the other by a common factor of all coefficients. Today matrices are called similar when they are conjugate.}
\TermRow{6}{vertauschbar}{commuting; permutable with}{FR2-3}{p.~3. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~7. As in volume I: two substitutions commute; a substitution is \emph{permutable with} a group that it transforms into itself (p. 242).}
\TermRow{7}{Komplement; komplementäre Gruppe}{complement, complementary group; cofactor}{FR2-4}{p.~4. \Go{ref-20}{[20] Miller, Blichfeldt and Dickson}, p.~66 (\emph{quotient group}); \Go{ref-20}{[20] Miller, Blichfeldt and Dickson}, p.~67; \Go{ref-20}{[20] Miller, Blichfeldt and Dickson}, p.~328. Of a group (p. 13) the quotient group by a normal divisor; of an entry of a matrix (p. 4) the cofactor.}
\TermRow{8}{Fixpunkt; Pol}{fixed point, pole}{FR2-5}{p.~5. \Go{ref-7}{[7] Ford}, p.~6. Two names for a point that the substitution carries into itself. A pole of a function has its usual sense.}
\TermRow{9}{Periode}{period}{FR2-12}{p.~12. \Go{ref-20}{[20] Miller, Blichfeldt and Dickson}, p.~196 (\emph{order}). The least exponent for which the power is the identity, now called the order.}
\TermRow{10}{Normalteiler}{normal divisor}{FR2-13}{p.~13. \Go{ref-16}{[16] Klein, tr. Levy}, p.~294 (\emph{normal subgroup})}
\TermRow{11}{Nebengruppe}{coset}{FR2-13}{p.~13. \Go{ref-23}{[23] Milne, \emph{Modular Functions}}, p.~14}
\TermRow{12}{Invariante}{invariant}{FR2-14}{p.~14. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~50 (\emph{invariant forms}). Here a form that every substitution of the group multiplies by a constant.}
\TermRow{13}{Faktorensystem}{system of factors}{FR2-14}{p.~14. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~68. The constants by which the substitutions multiply an invariant.}
\TermRow{14}{Kovarianten}{covariants}{FR2-15}{p.~15. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~56}
\TermRow{15}{relative Invariante}{relative invariant}{FR2-16}{p.~16. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~68 (\emph{factor}). Not all its factors are 1.}
\TermRow{16}{absolute Invariante}{absolute invariant}{FR2-17}{p.~17. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~68. All its factors are 1.}
\TermRow{17}{Formenproblem}{form problem}{FR2-20}{p.~20. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~69 (\emph{form-problem}). To find the variables from given values of the invariants.}
\TermRow{18}{Galoisscher Körper}{splitting field}{FR2-23}{p.~23. \Go{ref-21}{[21] Milne, \emph{Fields}}, p.~29. The field that arises when the roots are adjoined.}
\TermRow{19}{unimodular}{unimodular}{FR2-25}{p.~25. \Go{ref-16}{[16] Klein, tr. Levy}, p.~302 (\emph{determinant 1}). With determinant 1; the common sign of the coefficients remains free.}
\TermRow{20}{Kreisverwandtschaft}{circular transformation}{FR2-26}{p.~26. \Go{ref-7}{[7] Ford}, p.~320. A map that carries circles into circles, the straight line being one of them. The name is Möbius’s.}
\TermRow{21}{parabolisch}{parabolic}{FR2-26}{p.~26. \Go{ref-7}{[7] Ford}, p.~21 (\emph{parabolic transformation})}
\TermRow{22}{loxodromisch}{loxodromic}{FR2-26}{p.~26. \Go{ref-7}{[7] Ford}, p.~20 (\emph{loxodromic transformation}). The invariant of the unimodular substitution is not real.}
\TermRow{23}{elliptisch}{elliptic}{FR2-28}{p.~28. \Go{ref-7}{[7] Ford}, p.~19 (\emph{elliptic transformation})}
\TermRow{24}{hyperbolisch}{hyperbolic}{FR2-28}{p.~28. \Go{ref-7}{[7] Ford}, p.~18 (\emph{hyperbolic transformation})}
\TermRow{25}{Bahnlinien}{path curves}{FR2-28}{p.~28. The curves along which the points move.}
\TermRow{26}{Niveaulinien}{level lines}{FR2-28}{p.~28. The curves that cut the path curves at right angles.}
\TermRow{27}{stereographische Projektion}{stereographic projection}{FR2-30}{p.~30. \Go{ref-7}{[7] Ford}, p.~119}
\TermRow{28}{äquivalent}{equivalent}{FR2-33}{p.~33. \Go{ref-7}{[7] Ford}, p.~37 (\emph{congruent}). A substitution of the group carries one point into the other.}
\TermRow{29}{Normalisator}{normalizer}{FR2-37}{p.~37. \Go{ref-22}{[22] Milne, \emph{Groups}}, p.~95. The largest group in which a divisor is normal.}
\TermRow{30}{Diedergruppe}{dihedral group}{FR2-37}{p.~37. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~11}
\TermRow{31}{Vierergruppe}{four-group}{FR2-37}{p.~37. \Go{ref-7}{[7] Ford}, p.~129 (\emph{four group}); \Go{ref-18}{[18] Klein, tr. Sutherland}, p.~5 (\emph{Klein four-group}). The group of order four that is not cyclic.}
\TermRow{32}{Tetraedergruppe}{tetrahedral group}{FR2-38}{p.~38. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~14}
\TermRow{33}{Oktaedergruppe}{octahedral group}{FR2-39}{p.~39. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~14}
\TermRow{34}{Ikosaedergruppe}{icosahedral group}{FR2-41}{p.~41. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~18}
\TermRow{35}{Substitution zweiter Art}{substitution of the second kind}{FR2-44}{p.~44. A linear fractional function of the conjugate value of the variable.}
\TermRow{36}{Spiegelung}{reflection}{FR2-45}{p.~45. \Go{ref-7}{[7] Ford}, p.~11}
\TermRow{37}{Inversion}{inversion}{FR2-45}{p.~45. \Go{ref-7}{[7] Ford}, p.~10 (\emph{inversion in a circle}). Reflection in a circle.}
\TermRow{38}{Substitution erster Art}{substitution of the first kind}{FR2-47}{p.~47. A linear fractional function of the variable itself.}
\TermRow{39}{Kugelteilung}{tessellation of the sphere}{FR2-47}{p.~47. \Go{ref-16}{[16] Klein, tr. Levy}, p.~314 (\emph{tilings of the sphere}); \Go{ref-17}{[17] Klein, tr. Morrice}, p.~23 (\emph{spherical partitions}). The division of the sphere into triangles.}
\TermRow{40}{Diskontinuitätsbereich}{domain of discontinuity (DB)}{FR2-47}{p.~47. \Go{ref-7}{[7] Ford}, p.~37 (\emph{fundamental region}); \Go{ref-17}{[17] Klein, tr. Morrice}, p.~23 (\emph{fundamental domains}). It has exactly one point from each set of equivalent points, today a fundamental domain. He writes \textbf{DB} for short, and so does the English.}
\TermRow{41}{Fundamentalpolygon}{fundamental polygon}{FR2-47}{p.~47. \Go{ref-16}{[16] Klein, tr. Levy}, p.~315. Klein’s word, named in a note.}
\TermRow{42}{Fundamentalbereich}{fundamental domain}{FR2-47}{p.~47. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~23. He mentions the word in a note as the newer and more general one.}
\TermRow{43}{erlaubte Abänderung}{permitted modification}{FR2-48}{p.~48. A piece of the domain is replaced by an equivalent piece.}
\TermRow{44}{Quaternionengruppe}{quaternion group}{FR2-51}{p.~51. \Go{ref-20}{[20] Miller, Blichfeldt and Dickson}, p.~62}
\TermRow{45}{Hamiltonsche Gruppe}{Hamiltonian group}{FR2-51}{p.~51. \Go{ref-20}{[20] Miller, Blichfeldt and Dickson}, p.~117. A noncommutative group all of whose divisors are normal.}
\TermRow{46}{reine Gruppen}{pure groups}{FR2-51}{p.~51. Homogeneous groups without a similarity substitution other than the identity.}
\TermRow{47}{metazyklische Gruppen}{metacyclic groups}{FR2-52}{p.~52. \Go{ref-20}{[20] Miller, Blichfeldt and Dickson}, p.~12. Today solvable groups; the tetrahedral and the octahedral group are among them.}
\TermRow{48}{Grundformen}{ground forms}{FR2-53}{p.~53. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~51 (\emph{ground-forms}). The three forms that generate the invariants of the icosahedral group.}
\TermRow{49}{Ikosaedergleichung}{icosahedral equation}{FR2-56}{p.~56. \Go{ref-16}{[16] Klein, tr. Levy}, p.~287; \Go{ref-17}{[17] Klein, tr. Morrice}, p.~90}
\TermRow{50}{Monodromiegruppe}{monodromy group}{FR2-58}{p.~58. \Go{ref-16}{[16] Klein, tr. Levy}, p.~327. The permutations of the roots when the parameter runs through closed paths.}
\TermRow{51}{Resolvente}{resolvent}{FR2-58}{p.~58. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~94}
\TermRow{52}{Diagonalgleichungen}{diagonal equations}{FR2-63}{p.~63. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~182. Named after Clebsch’s diagonal surface (p. 123).}
\TermRow{53}{Hauptgleichung}{principal equation}{FR2-64}{p.~64. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~156 (\emph{canonical equation}). Its second and third terms are missing.}
\TermRow{54}{natürliche Irrationalität}{natural irrationality}{FR2-68}{p.~68. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~172 (\emph{natural irrationalities}). An irrationality that is rational in the roots of the equation.}
\TermRow{55}{Partialresolventen}{partial resolvents}{FR2-68}{p.~68. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~94}
\TermRow{56}{affektlose Gleichung}{equation without an affect}{FR2-68}{p.~68. Its Galois group is the symmetric group.}
\TermRow{57}{Galoissche Gruppe}{Galois group}{FR2-68}{p.~68. \Go{ref-16}{[16] Klein, tr. Levy}, p.~327}
\TermRow{58}{Jacobische Gleichung}{Jacobi equation}{FR2-71}{p.~71. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~162 (\emph{Jacobian equations}). Of degree six here, of degree eight on p. 222.}
\TermRow{59}{Transzendente Lösung}{transcendental solution}{FR2-76}{p.~76. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~148; \Go{ref-18}{[18] Klein, tr. Sutherland}, p.~3. By elliptic modular functions.}
\TermRow{60}{Modulgruppe}{modular group}{FR2-76}{p.~76. \Go{ref-7}{[7] Ford}, p.~35}
\TermRow{61}{Modulargleichung}{modular equation}{FR2-76}{p.~76. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~121; \Go{ref-23}{[23] Milne, \emph{Modular Functions}}, p.~87. Here the equation of degree six that belongs to the transformation of order five.}
\TermRow{62}{homogene Modulgruppe}{homogeneous modular group}{FR2-78}{p.~78. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~39 (\emph{homogeneous substitutions}); \Go{ref-7}{[7] Ford}, p.~35. It acts on the two periods.}
\TermRow{63}{nicht-homogene Modulgruppe}{inhomogeneous modular group}{FR2-78}{p.~78. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~46 (\emph{Non-Homogeneous Substitutions}). It acts on the ratio of the periods; opposite matrices act in the same way.}
\TermRow{64}{erweiterte Modulgruppe}{extended modular group}{FR2-79}{p.~79. \Go{ref-7}{[7] Ford}, p.~136 (\emph{extended groups}). Together with the reflections.}
\TermRow{65}{Dreiecksnetz}{net of triangles}{FR2-79}{p.~79. The triangles that cover the half-plane.}
\TermRow{66}{Modulform}{modular form}{FR2-84}{p.~84. \Go{ref-23}{[23] Milne, \emph{Modular Functions}}, p.~7. Homogeneous in the two periods.}
\TermRow{67}{Modulfunktion}{modular function}{FR2-84}{p.~84. \Go{ref-23}{[23] Milne, \emph{Modular Functions}}, p.~7. Of degree zero in the periods, a function of their ratio.}
\TermRow{68}{Dimension}{dimension}{FR2-84}{p.~84. \Go{ref-23}{[23] Milne, \emph{Modular Functions}}, p.~7 (\emph{weight}). The degree of homogeneity in the two periods. A form of dimension \(-k\) has weight \(k\) today.}
\TermRow{69}{Spitzen}{cusps}{FR2-87}{p.~87. \Go{ref-23}{[23] Milne, \emph{Modular Functions}}, p.~7; \Go{ref-16}{[16] Klein, tr. Levy}, p.~315. The vertices with the angle zero.}
\TermRow{70}{Modulgleichung}{modulus equation}{FR2-88}{p.~88. The equation that connects the modulus of the elliptic functions with the forms in the periods. The \emph{Modulargleichung} (p. 76) is another one.}
\TermRow{71}{hypergeometrische Differentialgleichung}{hypergeometric differential equation}{FR2-90}{p.~90. \Go{ref-7}{[7] Ford}, p.~303 (\emph{hypergeometric equation})}
\TermRow{72}{Hauptkongruenzgruppe}{principal congruence group}{FR2-91}{p.~91. \Go{ref-23}{[23] Milne, \emph{Modular Functions}}, p.~6 (\emph{principal congruence subgroup})}
\TermRow{73}{Stufe}{level}{FR2-91}{p.~91. \Go{ref-23}{[23] Milne, \emph{Modular Functions}}, p.~6. Of a congruence group or a modular function.}
\TermRow{74}{Kongruenzgruppe}{congruence group}{FR2-92}{p.~92. \Go{ref-6}{[6] Elkies}, p.~90. Weber uses the word for the finite quotient, as a note says.}
\TermRow{75}{Geschlecht}{genus}{FR2-96}{p.~96. \Go{ref-16}{[16] Klein, tr. Levy}, p.~288. Of a surface.}
\TermRow{76}{eindeutig}{single-valued}{FR2-97}{p.~97. \Go{ref-7}{[7] Ford}, p.~83. The function has one value at each point of the surface.}
\TermRow{77}{einwertige Funktionen}{univalent functions}{FR2-97}{p.~97. \Go{ref-6}{[6] Elkies}, p.~88 (\emph{rational coordinate}). It takes each value at one point only.}
\TermRow{78}{Hauptfunktion}{principal function}{FR2-97}{p.~97. \Go{ref-6}{[6] Elkies}, p.~88 (\emph{Hauptmodul}). A univalent function of the surface; the others are linear fractional functions of it. Klein says \emph{Hauptmodul}.}
\TermRow{79}{uniformisierende Variable}{uniformizing variable}{FR2-98}{p.~98. \Go{ref-7}{[7] Ford}, p.~220. The parameter and the root are single-valued functions of it.}
\TermRow{80}{kommensurabel}{commensurable}{FR2-102}{p.~102. \Go{ref-23}{[23] Milne, \emph{Modular Functions}}, p.~29. Of two groups: their common part has a finite index in both.}
\TermRow{81}{Integralmodul}{modulus of the integral}{FR2-105}{p.~105. \Go{ref-15}{[15] Hilton}, p.~253 (\emph{modulus of the elliptic functions}). Here the square \(k^2\).}
\TermRow{82}{Verzweigungspunkte}{branch points}{FR2-112}{p.~112. \Go{ref-16}{[16] Klein, tr. Levy}, p.~293}
\TermRow{83}{Bringsche Gleichung}{Bring’s equation}{FR2-116}{p.~116. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~163 (\emph{Bring equation}). Without the terms of degree four, three and two.}
\TermRow{84}{Hermitesche Gleichung}{Hermite’s equation}{FR2-116}{p.~116. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~162 (\emph{Hermite’s work}). The equation (14), with coefficients from the moduli of the elliptic functions.}
\TermRow{85}{Bringsche Kurve}{Bring’s curve}{FR2-121}{p.~121. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~189 (\emph{Bring's curve})}
\TermRow{86}{Galoissche Resolvente}{Galois resolvent}{FR2-122}{p.~122. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~97 (\emph{Galois Resolvent})}
\TermRow{87}{Adjunktion}{adjunction}{FR2-122}{p.~122. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~96}
\TermRow{88}{Lagrangesche Solventen}{Lagrange solvents}{FR2-122}{p.~122. The sums with roots of unity, now called Lagrange resolvents (volume I, p. 398).}
\TermRow{89}{Diagonalfläche}{diagonal surface}{FR2-123}{p.~123. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~182 (\emph{Diagonal Surface}). Clebsch’s cubic surface.}
\TermRow{90}{Tschirnhaustransformation}{Tschirnhaus transformation}{FR2-139}{p.~139. \Go{ref-18}{[18] Klein, tr. Sutherland}, p.~7}
\TermRow{91}{akzessorische Irrationalität}{accessory irrationality}{FR2-140}{p.~140. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~172 (\emph{accessory irrationalities}). An irrationality that is not rational in the roots.}
\TermRow{92}{Brioschische Resolvente}{Brioschi’s resolvent}{FR2-152}{p.~152. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~170 (\emph{Brioschi’s simple resolvent})}
\TermRow{93}{Hauptresolventen}{principal resolvents}{FR2-156}{p.~156. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~214. Two families of resolvents that are principal equations.}
\TermRow{94}{Formensystem}{system of forms}{FR2-164}{p.~164. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~50 (\emph{invariant forms})}
\TermRow{95}{Kleinsche Gruppe}{Klein’s group}{FR2-188}{p.~188. \Go{ref-16}{[16] Klein, tr. Levy}, p.~288 (\emph{168 collineations}). The group of order 168 of a curve of degree four. The four-group has another name.}
\TermRow{96}{Kollineationen}{collineations}{FR2-189}{p.~189. \Go{ref-16}{[16] Klein, tr. Levy}, p.~288}
\TermRow{97}{Kollineationsgruppe}{collineation group}{FR2-194}{p.~194. \Go{ref-20}{[20] Miller, Blichfeldt and Dickson}, p.~235}
\TermRow{98}{sextaktische Punkte}{sextactic points}{FR2-195}{p.~195. \Go{ref-15}{[15] Hilton}, p.~144; \Go{ref-16}{[16] Klein, tr. Levy}, p.~296 (\emph{sextatic points}). Points at which a conic meets the curve six times.}
\TermRow{99}{Kegelschnitt}{conic}{FR2-195}{p.~195. \Go{ref-16}{[16] Klein, tr. Levy}, p.~296}
\TermRow{100}{Wendedreiecke}{inflection triangles}{FR2-210}{p.~210. \Go{ref-16}{[16] Klein, tr. Levy}, p.~298. Their sides are inflectional tangents, their vertices the points of inflection.}
\TermRow{101}{Galoissches Problem}{Galois problem}{FR2-211}{p.~211. One solution gives all the others rationally.}
\TermRow{102}{Normalproblem}{normal problem}{FR2-211}{p.~211. A second name for the Galois problem.}
\TermRow{103}{Berührungskurven}{contact curves}{FR2-222}{p.~222. \Go{ref-16}{[16] Klein, tr. Levy}, p.~288}
\TermRow{104}{Affekt}{affect}{FR2-223}{p.~223. As in volume I (p. 386): what distinguishes the equation from the general one of its degree.}
\TermRow{105}{Affektfunktion}{affect function}{FR2-224}{p.~224. A function of the roots that shows the affect.}
\TermRow{106}{Signatur}{signature}{FR2-231}{p.~231. The genus, the number of the vertices and their orders.}
\TermRow{107}{linear-polymorphe Funktion}{linearly polymorphic function}{FR2-231}{p.~231. \Go{ref-14}{[14] Hejhal}, p.~1. Its branches are linear fractional functions of one of them.}
\TermRow{108}{quadrimodulare Substitutionen}{quadrimodular substitutions}{FR2-241}{p.~241. With determinant 4.}
\TermRow{109}{dimodulare Substitutionen}{dimodular substitutions}{FR2-242}{p.~242. With determinant 2.}
\TermRow{110}{Wurzelfunktion}{root function}{FR2-261}{p.~261. \Go{ref-16}{[16] Klein, tr. Levy}, p.~309. Along closed paths it is multiplied by a root of unity.}
\TermRow{111}{Vollschar}{complete family}{FR2-262}{p.~262}
\TermRow{112}{Spezialfunktionen}{special functions}{FR2-262}{p.~262. \Go{ref-2}{[2] Baker}, p.~15. In the sense of the Riemann–Roch theorem.}
\TermRow{113}{Riemann-Rochscher Satz}{Riemann–Roch theorem}{FR2-262}{p.~262. \Go{ref-23}{[23] Milne, \emph{Modular Functions}}, p.~20 (\emph{Riemann-Roch Theorem})}
\TermRow{114}{Valentinergruppe}{Valentiner group}{FR2-263}{p.~263. \Go{ref-18}{[18] Klein, tr. Sutherland}, p.~13. The group of 360 collineations of the plane.}
\TermRow{115}{Ikosaederformen}{icosahedral forms}{FR2-266}{p.~266. \Go{ref-18}{[18] Klein, tr. Sutherland}, p.~22. Of the icosahedral groups in the Valentiner group.}
\TermRow{116}{Linienkoordinaten}{line coordinates}{FR2-300}{p.~300. \Go{ref-25}{[25] Ogura}, p.~28}
\TermRow{117}{Zwischenformen}{mixed forms}{FR2-300}{p.~300. \Go{ref-18}{[18] Klein, tr. Sutherland}, p.~22 (\emph{bilinear form}). In point and line coordinates; the bilinear forms are the simplest.}
\TermRow{118}{Bilinearformen}{bilinear forms}{FR2-300}{p.~300. \Go{ref-18}{[18] Klein, tr. Sutherland}, p.~22}
\TermRow{119}{Konnex}{connex}{FR2-308}{p.~308. \Go{ref-25}{[25] Ogura}, p.~28 (\emph{point-line connex}); \Go{ref-18}{[18] Klein, tr. Sutherland}, p.~22 (\emph{connection}). What a mixed form represents when it is set equal to zero.}
\TermRow{120}{Ordnung}{order}{FR2-308}{p.~308. Of a connex: its degree in the point coordinates.}
\TermRow{121}{Klasse}{class}{FR2-308}{p.~308. Of a connex: its degree in the line coordinates.}
\TermRow{122}{identischer Konnex}{identity connex}{FR2-308}{p.~308. \Go{ref-25}{[25] Ogura}, p.~28 (\emph{point-line connex}). All points with the lines through them.}
\TermRow{123}{Quotientengruppe}{quotient group}{FR2-313}{p.~313. \Go{ref-20}{[20] Miller, Blichfeldt and Dickson}, p.~66}
\TermRow{124}{Teilungsgleichungen}{division equations}{FR2-328}{p.~328. For the values of elliptic functions at fractions of a period.}
\TermRow{125}{ternäre kubische Form}{ternary cubic form}{FR2-330}{p.~330. \Go{ref-18}{[18] Klein, tr. Sutherland}, p.~15 (\emph{cubic ternary form})}
\TermRow{126}{kogredient; kontragredient}{cogredient, contragredient}{FR2-331}{p.~331. \Go{ref-17}{[17] Klein, tr. Morrice}, p.~234; \Go{ref-17}{[17] Klein, tr. Morrice}, p.~211. Variables that undergo the same substitutions, or those that leave the sum of the products unchanged.}
\TermRow{127}{Hessesche Kurve}{Hessian curve}{FR2-333}{p.~333. \Go{ref-15}{[15] Hilton}, p.~89}
\TermRow{128}{Wendepunkt}{point of inflection}{FR2-334}{p.~334. \Go{ref-15}{[15] Hilton}, p.~19 (\emph{point of inflexion}); \Go{ref-16}{[16] Klein, tr. Levy}, p.~296 (\emph{inflection points})}
\TermRow{129}{Wendelinie}{inflection line}{FR2-334}{p.~334. \Go{ref-1}{[1] Artebani and Dolgachev}, p.~3. A line through three of the nine points of inflection of a cubic.}
\TermRow{130}{Wendedreiseiten}{trilaterals of inflection lines}{FR2-334}{p.~334. \Go{ref-1}{[1] Artebani and Dolgachev}, p.~5 (\emph{triangles}); \Go{ref-20}{[20] Miller, Blichfeldt and Dickson}, p.~338 (\emph{sides of that triangle}). Three such lines that together contain all nine points; there are four of them.}
\TermRow{131}{Hessesche Normalgestalt}{Hesse normal form}{FR2-335}{p.~335. \Go{ref-15}{[15] Hilton}, p.~237 (\emph{syzygetic cubics}). The sum of three cubes and a multiple of the product of the variables.}
\TermRow{132}{Büschel}{pencil}{FR2-336}{p.~336. \Go{ref-15}{[15] Hilton}, p.~12 (\emph{pencil of curves})}
\TermRow{133}{syzygetisches Büschel}{syzygetic pencil}{FR2-336}{p.~336. \Go{ref-15}{[15] Hilton}, p.~237 (\emph{syzygetic cubics}); \Go{ref-1}{[1] Artebani and Dolgachev}, p.~3 (\emph{Hesse pencil}). The cubics with the same nine points of inflection.}
\TermRow{134}{Hessesche Gruppe}{Hessian group}{FR2-337}{p.~337. \Go{ref-1}{[1] Artebani and Dolgachev}, p.~2. The 216 collineations that carry this pencil into itself.}
\TermRow{135}{Doppelverhältnis}{cross-ratio}{FR2-338}{p.~338. \Go{ref-7}{[7] Ford}, p.~4}
\TermRow{136}{äquianharmonisch; harmonisch}{equianharmonic, harmonic}{FR2-339}{p.~339. \Go{ref-15}{[15] Hilton}, p.~238 (\emph{equianharmonic cubic}). The two special values of the cross-ratio of four points: \(J=0\) and \(J=1\). On pp. 338 and 339 he has interchanged the names; see the list of errors in the mathematics.}
\TermRow{137}{Wendetangente}{inflectional tangent}{FR2-340}{p.~340. \Go{ref-15}{[15] Hilton}, p.~19 (\emph{inflexional tangent}). The tangent at a point of inflection.}
\TermRow{138}{harmonische Polare}{harmonic polar}{FR2-340}{p.~340. \Go{ref-15}{[15] Hilton}, p.~95 (\emph{harmonic polar of an inflexion})}
\TermRow{139}{Periodenparallelogramm}{period parallelogram}{FR2-345}{p.~345. \Go{ref-23}{[23] Milne, \emph{Modular Functions}}, p.~42}
\TermRow{140}{Transformationsgleichungen}{transformation equations}{FR2-347}{p.~347. \Go{ref-23}{[23] Milne, \emph{Modular Functions}}, p.~87 (\emph{modular equation})}
\TermRow{141}{Tripelgleichung}{equation of triples}{FR2-349}{p.~349. \Go{ref-20}{[20] Miller, Blichfeldt and Dickson}, p.~338 (\emph{triples of abscissas}). An equation whose roots fall into triples such that two roots of a triple give the third rationally. The example has degree nine.}
\TermRow{142}{Doppeltangente}{bitangent}{FR2-358}{p.~358. \Go{ref-15}{[15] Hilton}, p.~25; \Go{ref-16}{[16] Klein, tr. Levy}, p.~296}
\TermRow{143}{Steinersche Komplexe}{Steiner complexes}{FR2-363}{p.~363. \Go{ref-15}{[15] Hilton}, p.~346; \Go{ref-20}{[20] Miller, Blichfeldt and Dickson}, p.~354 (\emph{Steiner sets}). Six pairs of bitangents each.}
\TermRow{144}{syzygetisch; azygetisch}{syzygetic, azygetic}{FR2-368}{p.~368. \Go{ref-20}{[20] Miller, Blichfeldt and Dickson}, p.~357; \Go{ref-2}{[2] Baker}, p.~487. Three bitangents are syzygetic when their six points of contact lie on a conic, azygetic when they do not. He uses the words of complexes too.}
\TermRow{145}{Aronholdsche Siebensysteme}{Aronhold sevens}{FR2-373}{p.~373. \Go{ref-15}{[15] Hilton}, p.~341 (\emph{Aronhold Seven}); \Go{ref-20}{[20] Miller, Blichfeldt and Dickson}, p.~361 (\emph{Aronhold set}). Seven bitangents, every three of them azygetic.}
\TermRow{146}{Doppeltangentengleichung}{bitangent equation}{FR2-389}{p.~389. \Go{ref-20}{[20] Miller, Blichfeldt and Dickson}, p.~363 (\emph{group for the bitangents}). Of degree 28.}
\TermRow{147}{zweifach transitiv}{doubly transitive}{FR2-400}{p.~400. \Go{ref-20}{[20] Miller, Blichfeldt and Dickson}, p.~40}
\TermRow{148}{Gürtelkurve}{belt curve}{FR2-414}{p.~414. The curve of Fig. 32, with two branches.}
\TermRow{149}{vierteilige Kurve}{curve with four components}{FR2-414}{p.~414. The curve of Fig. 33, with 28 real bitangents.}
\Subhead{General words}
\TermRow{150}{kongruent; inkongruent}{congruent, incongruent}{FR2-45}{p.~45. \Go{ref-26}{[26] Reid}, p.~30; \Go{ref-19}{[19] Mathews}, p.~15}
\TermRow{151}{Modul; modulo}{modulus, modulo; module}{FR2-III}{p.~III. \Go{ref-26}{[26] Reid}, p.~30; \Go{ref-19}{[19] Mathews}, p.~13. A modulus of a congruence. A system of numbers that is closed under addition and subtraction is a module.}
\TermRow{152}{Rest}{remainder; residue}{FR2-91}{p.~91. \Go{ref-26}{[26] Reid}, p.~33; \Go{ref-19}{[19] Mathews}, p.~274. Remainder of a division, residue for a modulus.}
\TermRow{153}{Restsystem}{system of residues, complete residue system}{FR2-353}{p.~353. \Go{ref-19}{[19] Mathews}, p.~33; \Go{ref-5}{[5] Dickson~I}, p.~83; \Go{ref-26}{[26] Reid}, p.~33}
\TermRow{154}{quadratischer Rest}{quadratic residue}{FR2-201}{p.~201. \Go{ref-26}{[26] Reid}, p.~121; \Go{ref-19}{[19] Mathews}, p.~33}
\TermRow{155}{primitive Wurzel}{primitive root; primitive number}{FR2-55}{p.~55. \Go{ref-19}{[19] Mathews}, p.~18; \Go{ref-26}{[26] Reid}, p.~152}
\TermRow{156}{Einheitswurzel; Wurzel der Einheit}{root of unity}{FR2-14}{p.~14. \Go{ref-4}{[4] Dickson, \emph{Equations}}, p.~20; \Go{ref-24}{[24] Netto, tr. Cole}, p.~64}
\TermRow{157}{algebraische Zahl}{algebraic number}{FR2-211}{p.~211. \Go{ref-26}{[26] Reid}, p.~42; \Go{ref-5}{[5] Dickson~I}, p.~86}
\TermRow{158}{konjugiert}{conjugate}{FR2-30}{p.~30. \Go{ref-26}{[26] Reid}, p.~154; \Go{ref-19}{[19] Mathews}, p.~70}
\TermRow{159}{konjugiert imaginär; konjugiert komplex}{complex conjugate}{FR2-243}{p.~243}
\TermRow{160}{Diskriminante}{discriminant}{FR2-1}{p.~1. \Go{ref-26}{[26] Reid}, p.~221; \Go{ref-19}{[19] Mathews}, p.~59}
\TermRow{161}{Diskriminante des Körpers}{discriminant of the field}{FR2-67}{p.~67. \Go{ref-26}{[26] Reid}, p.~229}
\TermRow{162}{Zyklen}{cycle}{FR2-304}{p.~304. Roots that go over into each other.}
\TermRow{163}{Resultante}{resultant}{FR2-136}{p.~136}
\TermRow{164}{quadratische Form}{quadratic form}{FR2-71}{p.~71. \Go{ref-19}{[19] Mathews}, p.~58; \Go{ref-28}{[28] Smith}, p.~212}
\TermRow{165}{binäre; ternäre}{binary, ternary}{FR2-1}{p.~1. \Go{ref-19}{[19] Mathews}, p.~58; \Go{ref-28}{[28] Smith}, p.~254}
\TermRow{166}{Determinante}{determinant}{FR2-2}{p.~2. \Go{ref-24}{[24] Netto, tr. Cole}, p.~153; \Go{ref-3}{[3] Chrystal}, p.~489}
\TermRow{167}{ganzzahlige Substitution; ganzzahlige Substitutionen}{integral substitution}{FR2-15}{p.~15}
\TermRow{168}{ganzzahlig}{integral, with integers}{FR2-15}{p.~15}
\TermRow{169}{Schar}{family}{FR2-28}{p.~28}
\TermRow{170}{Halbebene}{half-plane}{FR2-77}{p.~77. \Go{ref-12}{[12] Hardy and Riesz}, p.~19}
\TermRow{171}{elliptische Funktion; elliptischen Funktionen}{elliptic function}{FR2-24}{p.~24. \Go{ref-11}{[11] Hancock}, p.~170; \Go{ref-10}{[10] Greenhill}, p.~16}
\TermRow{172}{Teilwert}{division value}{FR2-328}{p.~328. The value of an elliptic function at a fraction of a period.}
\TermRow{173}{Integral erster Gattung; Integrale 1. Gattung; Integrale 3. Gattung}{integral of the first, second, third kind}{FR2-77}{p.~77. \Go{ref-2}{[2] Baker}, p.~16 (\emph{integral of the first kind}); \Go{ref-8}{[8] Forsyth}, p.~394 (\emph{integral of the first kind})}
\TermRow{174}{ganze Funktion; ganze Funktionen}{polynomial; entire function}{FR2-14}{p.~14. \Go{ref-9}{[9] Goursat~II}, p.~21 (\emph{integral function}); \Go{ref-30}{[30] Whittaker and Watson}, p.~139 (\emph{integral function}). In algebra \emph{ganze Funktion} is a polynomial, in the theory of functions a function without a finite singular point.}
\TermRow{175}{ganze rationale Funktion}{polynomial}{FR2-60}{p.~60. \Go{ref-24}{[24] Netto, tr. Cole}, p.~14; \Go{ref-19}{[19] Mathews}, p.~25}
\TermRow{176}{ganzzahlige Funktion; ganze ganzzahlige Funktion; ganzen ganzzahligen Funktionen}{polynomial with integer coefficients}{FR2-348}{p.~348}
\TermRow{177}{rationale Funktion}{rational function}{FR2-14}{p.~14. \Go{ref-30}{[30] Whittaker and Watson}, p.~238; \Go{ref-13}{[13] Harkness and Morley}, p.~119}
\TermRow{178}{algebraische Funktion; algebraischen Funktionen}{algebraic function}{FR2-20}{p.~20. \Go{ref-8}{[8] Forsyth}, p.~168; \Go{ref-13}{[13] Harkness and Morley}, p.~14}
\TermRow{179}{singulärer Punkt}{singular point}{FR2-97}{p.~97. \Go{ref-30}{[30] Whittaker and Watson}, p.~83; \Go{ref-13}{[13] Harkness and Morley}, p.~106}
\TermRow{180}{konforme Abbildung}{conformal mapping}{FR2-26}{p.~26. \Go{ref-8}{[8] Forsyth}, p.~57 (\emph{conformal representation}). English said \emph{conformal representation} at the time.}
\TermRow{181}{Abbildung}{mapping}{FR2-26}{p.~26}
\TermRow{182}{einfach zusammenhängend; zusammenhängend}{multiply connected, simply connected, connected}{FR2-84}{p.~84. \Go{ref-8}{[8] Forsyth}, p.~329; \Go{ref-13}{[13] Harkness and Morley}, p.~227}
\TermRow{183}{Gebiet}{domain}{FR2-III}{p.~III}
\TermRow{184}{Schnitt}{cut, cross-cut}{FR2-30}{p.~30. \Go{ref-8}{[8] Forsyth}, p.~329}
\TermRow{185}{Hauptwert}{principal value}{FR2-90}{p.~90}
\TermRow{186}{hyperelliptisch}{hyperelliptic}{FR2-112}{p.~112. \Go{ref-2}{[2] Baker}, p.~40}
\TermRow{187}{Doppelpunkt}{double point}{FR2-137}{p.~137. \Go{ref-27}{[27] Salmon, space}, p.~49; \Go{ref-29}{[29] Veblen and Young}, p.~70}
\TermRow{188}{Größe}{quantity; magnitude}{FR2-14}{p.~14. \Go{ref-13}{[13] Harkness and Morley}, p.~17; \Go{ref-9}{[9] Goursat~II}, p.~18}
\TermRow{189}{Reihe}{series; row}{FR2-10}{p.~10}
\TermRow{190}{Schar von Formen}{family of forms}{FR2-54}{p.~54}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX, VOLUME II \quad / \quad 2}{Notation}
\noindent Both languages have the letters and signs of the print. This page explains those that have a meaning of their own in this volume or have gone out of use. The links on the right open the page on which a sign is introduced or explained.\par
\Subhead{Conventions of this edition}
\noindent The numbers of the formulas stand on the right. The notes at the foot of the page are numbered through each chapter; in the print they have stars or numbers that begin again on every page. Words and theorems that the print spaces out or sets in italics are in italics here. Adjectives made from names, such as \emph{Kleinsche}, have in the print only a small gap behind the name and are ordinary words here. A small circle in the original text marks a \Go{misprints}{misprint}.\par
\Subhead{Substitutions and groups}
\KSym{FR2-1}{p.~1}{\(\mathfrak{G}_{60}\)}{A group of order 60. A subscript without parentheses is always the order. Compare \(\mathfrak{G}_{(12)}\) on \Go{en-f-FR2-94}{p.~94}.}
\KSym{FR2-3}{p.~3}{\(S'\cdot S\)}{The substitution \(S\) is carried out first and \(S'\) after it. Products are read from right to left.}
\KSym{FR2-6}{p.~6}{\(\overline{S}\)}{The substitution \(T\cdot S\cdot T^{-1}\), that is \(S\) in new coordinates. On \Go{en-f-FR2-21}{p.~21} the same bar denotes the transposed substitution, and from \Go{en-f-FR2-44}{p.~44} on a substitution of the second kind.}
\KSym{FR2-13}{p.~13}{\(\overline{\mathfrak{G}}_{\frac{m}{\lambda}}\)}{The quotient group of \(\mathfrak{G}_{m}\) by the normal divisor \(\mathfrak{G}_{\lambda}\), which Fricke calls the complement. The bar has another meaning on \Go{en-f-FR2-44}{p.~44}.}
\KSym{FR2-17}{p.~17}{\(J_{\alpha, \beta, \ldots}\)}{The sum of the \(m\) expressions that arise from the monomial \(z_1^{\alpha}z_2^{\beta}\cdots\) under the substitutions of the group. In the later chapters \(J\) is a modular function (\Go{en-f-FR2-84}{p.~84}).}
\KSym{FR2-26}{p.~26}{\(j\)}{The sum \(\alpha+\delta\) of the diagonal coefficients of a unimodular substitution, now called its trace. It is not the modular function \(j(\omega)\) of \Go{en-f-FR2-89}{p.~89}, nor the number \(j\) of \Go{en-f-FR2-241}{p.~241}.}
\KSym{FR2-44}{p.~44}{\(\overline{S}_{0}\)}{The map that carries every point of the sphere into the opposite one. With this map the bar begins to mark substitutions that contain the conjugate complex variable.}
\KSym{FR2-45}{p.~45}{\(\overline{\mathfrak{G}}_{2m}\)}{The group \(\mathfrak{G}_{m}\) extended by substitutions of the second kind. The subscript is the order of the extended group.}
\KSym{FR2-47}{p.~47}{\(\textbf{DB}\)}{Short for \emph{Diskontinuitätsbereich}, domain of discontinuity. Today one says fundamental domain. Bold type marks regions.}
\KSym{FR2-50}{p.~50}{\(-S\)}{The homogeneous substitution with all four coefficients of \(S\) reversed in sign. As fractional substitutions \(S\) and \(-S\) are the same. The sign \(-1\) alone is the substitution that reverses both variables.}
\Subhead{The icosahedron and modular functions}
\KSym{FR2-40}{p.~40}{\(\varepsilon\)}{Here the fifth root of unity \(e^{\frac{2i\pi}{5}}\). It is the seventh root on \Go{en-f-FR2-189}{p.~189} and \Go{en-f-FR2-322}{p.~322}, again the fifth in the chapters on the Valentiner group (\Go{en-f-FR2-263}{p.~263}), and a cube root on \Go{en-f-FR2-335}{p.~335}.}
\KSym{FR2-52}{p.~52}{\(\varphi(z_{1}, z_{2}),\ \psi(z_{1}, z_{2})\)}{The ground forms of degrees 20 and 30, which vanish at the centers of the faces and the midpoints of the edges of the icosahedron. The third, \(\chi(z_{1}, z_{2})\), of degree 12, vanishes at the vertices (\Go{en-f-FR2-53}{p.~53}).}
\KSym{FR2-55}{p.~55}{\((\mathfrak{R}, u, v, w)\)}{The field obtained from the rational numbers \(\mathfrak{R}\) by adjoining \(u,v,w\). Today one writes \(\mathbb{Q}(u,v,w)\).}
\KSym{FR2-56}{p.~56}{\(Z:(Z-1):1\)}{Three members of a proportion. They give \(Z\) and \(Z-1\) as quotients by the last member at one stroke. The equations for \(J\), \(K\), \(L\) and \(Q\) are written in the same way.}
\KSym{FR2-70}{p.~70}{\(g_{\infty}\)}{The form that belongs to the pole at infinity. The other five have the subscripts 0 to 4, taken modulo 5, as in the theory of modular functions.}
\KSym{FR2-77}{p.~77}{\(\omega\)}{The quotient \(\omega_1:\omega_2\) of the two periods, in the upper half-plane. It is now usually written \(\tau\), a letter that denotes other functions here.}
\KSym{FR2-84}{p.~84}{\(J(\omega)\)}{The modular function with the values \(J(\varrho)=0\), \(J(i)=1\). Weber's \(j(\omega)\) is \(12^3J(\omega)\) (\Go{en-f-FR2-89}{p.~89}).}
\KSym{FR2-86}{p.~86}{\((\omega, d\omega)\)}{The expression \(\omega_1\,d\omega_2-\omega_2\,d\omega_1\). It is not a pair, and it is unchanged by unimodular substitutions.}
\KSym{FR2-87}{p.~87}{\(q\)}{The number \(e^{\pi i\omega}\), as with Jacobi. Many books now write \(q\) for its square \(e^{2\pi i\omega}\).}
\KSym{FR2-88}{p.~88}{\(\chi_k(n)\)}{The sum of the \(k\)th powers of the divisors of \(n\), now \(\sigma_k(n)\).}
\KSym{FR2-91}{p.~91}{\(V'\equiv V \pmod{n}\)}{All four coefficients agree modulo \(n\), or all four agree after a common change of sign.}
\KSym{FR2-91}{p.~91}{\(\mathfrak{H}_n\)}{The principal congruence group of level \(n\), consisting of the substitutions congruent to 1. In matrices one now writes \(\Gamma(n)\), here with opposite signs identified.}
\KSym{FR2-94}{p.~94}{\(\mathfrak{G}_{(12)}\)}{A congruence group of \emph{index} 12. The parentheses distinguish the index from the order.}
\KSym{FR2-96}{p.~96}{\(\mathbf{F}_{60}\)}{A Riemann surface with 60 sheets. The surfaces \(\mathbf{F}_{120}\) (\Go{en-f-FR2-112}{p.~112}) and \(\mathbf{F}_{360}\) (\Go{en-f-FR2-259}{p.~259}) are named in the same way.}
\Subhead{The equation of the fifth degree}
\KSym{FR2-100}{p.~100}{\(\mathfrak{G}^{(\zeta)}\)}{The infinite group formed with \(\sqrt2\) in the variable \(\zeta\). The modular group is then \(\mathfrak{G}^{(\omega)}\), and \(\omega=\zeta\sqrt2\) (\Go{en-f-FR2-102}{p.~102}).}
\KSym{FR2-103}{p.~103}{\(\mathfrak{D}(\mathfrak{G}^{(\zeta)}, \mathfrak{G}^{(\omega)})\)}{The intersection of the two groups. The same sign is used for permutation groups on \Go{en-f-FR2-396}{p.~396}.}
\KSym{FR2-104}{p.~104}{\(K(\omega)\)}{The function that plays for \(\mathfrak{G}^{(\zeta)}\) the part of \(J\). As a function of \(\zeta\) it is \(K(\zeta\sqrt2)\) (\Go{en-f-FR2-112}{p.~112}), but on \Go{en-f-FR2-213}{p.~213} it is written \(K(\zeta)\).}
\KSym{FR2-154}{p.~154}{\((\varepsilon^{k}, x)\)}{Lagrange's sum \(x_0+\varepsilon^kx_1+\cdots+\varepsilon^{4k}x_4\), called a solvent by Fricke and a Lagrange resolvent today. In volume I the exponents have the opposite sign, as his note says.}
\Subhead{Klein’s group}
\KSym{FR2-191}{p.~191}{\(\theta\)}{In Klein's group the number \(\frac{-1+i\sqrt7}{2}\). In the Valentiner group it is \(\frac{\sqrt5-i\sqrt3}{2}\) (\Go{en-f-FR2-270}{p.~270}), and for cubics the parameter of Hesse's form (\Go{en-f-FR2-335}{p.~335}).}
\KSym{FR2-198}{p.~198}{\(\boldsymbol{F}(z_1, z_2, z_3)\)}{The same invariant written in inflection triangle coordinates. In this part bold letters belong to the \(z\) and light ones to the \(x\). The bold forms on \Go{en-f-FR2-280}{p.~280} are forms in the \(x\).}
\KSym{FR2-224}{p.~224}{\(\boldsymbol{A}_3\)}{A function of the seven roots that is unchanged just by the permutations of \(\mathfrak{G}_{168}\). The subscript is its degree.}
\KSym{FR2-231}{p.~231}{\((0, n; l_1, l_2, \cdots, l_n)\)}{The signature. It gives the genus 0, the number \(n\) of marked points and the integers \(l\) belonging to them. An \(l\) equal to \(\infty\) means a parabolic vertex.}
\Subhead{The Valentiner group}
\KSym{FR2-241}{p.~241}{\(j\)}{The number \(\frac{-1+\sqrt5}{2}\). Modulo 3 it becomes an element of the field of nine elements, which Fricke calls a Galois imaginary number (\Go{en-f-FR2-247}{p.~247}).}
\KSym{FR2-242}{p.~242}{\([A, B, C, D]\)}{The substitution (2) of \Go{en-f-FR2-241}{p.~241} with these four integers of the field \((\mathfrak{R}, j)\). They are not its coefficients.}
\KSym{FR2-258}{p.~258}{\(\eta\)}{The number \(\frac{1-i\sqrt{15}}{2}\), equal to the square of the \(\theta\) of \Go{en-f-FR2-270}{p.~270}.}
\KSym{FR2-266}{p.~266}{\(\overline{\varphi}(x_1, x_2, x_3)\)}{An icosahedral form of one of the two systems. The forms \(\varphi\) of the other system are not its conjugate complex values. The bar only tells the systems apart.}
\KSym{FR2-284}{p.~284}{\(\prod_{(3)}\)}{The number in parentheses says how many factors the product has. They arise from the one shown by the substitutions named in the text.}
\Subhead{Equations of degree six and more}
\KSym{FR2-325}{p.~325}{\(*\)}{The star keeps the place of a term that is absent. In the series on \Go{en-f-FR2-232}{p.~232} it stands for a missing power of \(q\).}
\Subhead{Cubics}
\KSym{FR2-336}{p.~336}{\(\Delta_\infty,\ \Delta_\nu\)}{The four products of three inflection lines. The subscripts correspond to the values \(\theta=\infty\) and \(\theta=-\tfrac12\varepsilon^\nu\).}
\KSym{FR2-350}{p.~350}{\(\alpha_{\lambda\mu}\)}{A root with a pair of residues modulo 3 as its index. The two letters are not multiplied. Three roots form a triple when both sums of indices are divisible by 3 (\Go{en-f-FR2-351}{p.~351}).}
\Subhead{Bitangents}
\KSym{FR2-358}{p.~358}{\(P_\nu(x|\xi)\)}{The \(\nu\)th polar of the form \(F\) for the two points \(x\) and \(\xi\).}
\KSym{FR2-376}{p.~376}{\([1,2]\)}{The bitangent named by two digits. The order of the digits does not matter. With an eighth digit all 28 lines are named in this way (\Go{en-f-FR2-377}{p.~377}).}
\KSym{FR2-377}{p.~377}{\(|||,\ \DtCap\)}{Each stroke is a bitangent and its ends are the two digits. Strokes that meet have a digit in common. These two figures are the syzygetic triples (\Go{en-f-FR2-379}{p.~379}).}
\KSym{FR2-394}{p.~394}{\(S_{4,5,6,7}\)}{A permutation of the 28 bitangents of period 2. Subscripts 1, 2, 3, 8 denote the same one, and the order of the digits is immaterial.}
\KSym{FR2-402}{p.~402}{\(\overline{K}\)}{The Steiner complex of the conjugate imaginary lines. In the same way \(\overline{A}\) is the conjugate of a seven \(A\).}

\clearpage\Drop{misprints}{0}{Misprints}
\Banner{EDITORIAL APPENDIX, VOLUME II \quad / \quad 3}{Misprints}
\noindent The original text keeps the misprints of the print. A small circle marks the place and leads to this list, and the page number leads back. The wrong part stands in color, and beside it the reading. The translation has the right reading at once. ``Uncertain'' means that something is wrong, but that the reading is only the likeliest one. The spelling of the time is no misprint.\par
\noindent AI models found these places. The two that read the pages and the one that translated them noted what looked wrong to them, and another worked out every note at the page and in the calculation. Among the notes it received stood 48 that a program had invented; it rejected all of them. No mathematician has checked the list so far.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.095\linewidth][l]{Page}\makebox[.31\linewidth][l]{Print}\makebox[.30\linewidth][l]{Read}\hfill\makebox[.28\linewidth][l]{Note}}\par\smallskip\Rule

\Mis{1}{or-f-FR2-6}{p.~6}{\(\Hl{\alpha_{nn}}-\mu\tau_{nn}\)}{\(\Hl{\alpha_{nn}'}-\mu\tau_{nn}\)}{the prime is missing; \(\alpha_{ik}'\) are the coefficients of \(T\cdot S\)}
\Mis{2}{or-f-FR2-11}{p.~11}{\(\alpha_{ik}-\tau(\Hl{\mu^{i}}-\mu_k)\)}{\(\alpha_{ik}-\tau(\Hl{\mu_i}-\mu_k)\)}{index, not exponent; \(\mu_i-\mu_k\) in the next equation}
\Mis{3}{or-f-FR2-11}{p.~11}{\(\alpha_{l,\Hl{t}+2}\)}{\(\alpha_{l,\Hl{l}+2}\)}{the page prints \(\alpha_{l,t+2}\); the elements of row \(l\) are \(\alpha_{l,l+1}, \alpha_{l,l+2}, \cdots, \alpha_{l,n}\)}
\MisW{4}{or-f-FR2-16}{p.~16}{Math. Ann. Bd. \Hl{41}, S. 473 ff. Vgl.}{Math. Ann. Bd. \Hl{36}, S. 473 ff. Vgl.}{Hilbert's paper of 1890 stands in Math. Ann. 36, pp.~473 to 534.}
\Mis{5}{or-f-FR2-25}{p.~25}{Substitution (\Hl{2}) die gebrochene}{Substitution (\Hl{1}) die gebrochene}{the homogeneous substitution is (1) on p.~\Go{en-f-FR2-24}{24}; (2) is the fractional one that replaces it}
\Mis{6}{or-f-FR2-29}{p.~29}{S. 25 \Hl{gelegenen} Stellen \(z_1\), \(z_2\)}{S. 25 \Hl{gegebenen} Stellen \(z_1\), \(z_2\)}{(8) on p.~\Go{en-f-FR2-25}{25} gives these points; „gelegenen`` is repeated from the line before}
\Mis{7}{or-f-FR2-35}{p.~35}{\(m\geqq \Hl{3}\)}{\(m\geqq \Hl{2}\)}{\(m=2\), \(\mu_1=\mu_2=2\) also solves (5): the cyclic group of order 2; only \(m=1\) was excluded (p.~\Go{en-f-FR2-34}{34})}
\Mis{8}{or-f-FR2-37}{p.~37}{acht \Hl{Permutationen}, die sämtlich}{acht \Hl{Substitutionen}, die sämtlich}{the eight remaining elements are substitutions; so further down: „den acht Substitutionen der Periode 3``}
\Mis{9}{or-f-FR2-38}{p.~38}{und 1, \Hl{\(S''\)} der Substitutionen.}{und 1, \Hl{\(S''\), \(\cdots\)} der Substitutionen.}{the dots are missing; compare 1, \(S'\), \(\cdots\) just before}
\Mis{10}{or-f-FR2-38}{p.~38}{\(\mathfrak{G}_{4}\) \Hl{enthaltene Substitution} der}{\(\mathfrak{G}_{4}\) \Hl{enthaltenen Substitutionen} der}{one of four: the plural is needed}
\MisW{11}{or-f-FR2-45}{p.~45}{das durch \Hl{\(S_{0}\)} in das Gegentetraeder}{das durch \Hl{\(\overline{S}_{0}\)} in das Gegentetraeder}{the diametral symmetry is \(\overline{S}_{0}\) (p.~\Go{en-f-FR2-44}{44})}
\Mis{12}{or-f-FR2-59}{p.~59}{äquivalenten Ecken \Hl{\(A\)}, \(C'\), \(C''\)}{äquivalenten Ecken \Hl{\(A'\)}, \(C'\), \(C''\)}{the corner of Fig. 7 is \(A'\); so on p.~\Go{en-f-FR2-60}{60}}
\Mis{13}{or-f-FR2-69}{p.~69}{\(-228(z^{5}\Hl{=}z^{-5})+496)^{3}\)}{\(-228(z^{5}\Hl{-}z^{-5})+496)^{3}\)}{minus sign, as in (2) and the next line}
\Mis{14}{or-f-FR2-71}{p.~71}{den \Hl{fünf} konjugierten zyklischen}{den \Hl{sechs} konjugierten zyklischen}{the six forms \(\sqrt{g_\infty}, \sqrt{g_0}, \ldots, \sqrt{g_4}\) belong to six conjugate groups, one for each axis of order five}
\MisW{15}{or-f-FR2-76}{p.~76}{degré“, Compt. Rend., Bd. 46 (\Hl{1859}).}{degré“, Compt. Rend., Bd. 46 (\Hl{1858}).}{volume 46 of the Comptes Rendus is the first half of 1858}
\MisW{16}{or-f-FR2-79}{p.~79}{Spiegelungen \Hl{entstehende} Einteilung}{Spiegelungen \Hl{entstehenden} Einteilung}{genitive: der durch ... entstehenden Einteilung}
\Mis{17}{or-f-FR2-92}{p.~92}{\(\gamma\equiv-2\beta^{\Hl{-5}} \pmod{5}\)}{\(\gamma\equiv-2\beta^{\Hl{-1}} \pmod{5}\)}{from \(\beta\gamma\equiv-2\); the exponent \(-1\) stands two lines before}
\Mis{18}{or-f-FR2-94}{p.~94}{\(\Hl{\mathrm{G}_{60}}\)}{\(\Hl{\mathfrak{G}_{60}}\)}{German letter, as everywhere else}
\Mis{19}{or-f-FR2-95}{p.~95}{\(\mathfrak{G}_{\Hl{12}}=\mathfrak{H}_5+\mathfrak{H}_5\cdot S+\mathfrak{H}_5\cdot S^{2}\)}{\(\mathfrak{G}_{\Hl{(12)}}=\mathfrak{H}_5+\mathfrak{H}_5\cdot S+\mathfrak{H}_5\cdot S^{2}\)}{the group of index 12, see the note on p.~\Go{en-f-FR2-94}{94}}
\Mis{20}{or-f-FR2-101}{p.~101}{\(\Hl{\mathfrak{G}^{(\zeta)}}\)}{\(\Hl{\overline{\mathfrak{G}}^{(\zeta)}}\)}{the single triangle belongs to the extended group, the pair of triangles to the original one; see p.~\Go{en-f-FR2-102}{102}}
\MisW{21}{or-f-FR2-107}{p.~107}{\Hl{106} \emph{angehören, bilden einen Normalteiler der \(\mathfrak{G}^{(\zeta)}\), der „Hauptkongruenzgruppe fünfter Stufe“ genannt und durch \(\mathfrak{H}_5^{(\zeta)}\) oder kurz \(\mathfrak{H}_5\) bezeichnet werden soll.}}{\Hl{100} \emph{angehören, bilden einen Normalteiler der \(\mathfrak{G}^{(\zeta)}\), der „Hauptkongruenzgruppe fünfter Stufe“ genannt und durch \(\mathfrak{H}_5^{(\zeta)}\) oder kurz \(\mathfrak{H}_5\) bezeichnet werden soll.}}{the two types stand in (1) on p.~\Go{en-f-FR2-100}{100}; so at the beginning of this section}
\Mis{22}{or-f-FR2-112}{p.~112}{unsere \Hl{Riemannschen} Fläche \(\mathbf{F}_{120}\)}{unsere \Hl{Riemannsche} Fläche \(\mathbf{F}_{120}\)}{accusative singular}
\MisW{23}{or-f-FR2-116}{p.~116}{Pariser Compt. Rend., Bd. 46 (\Hl{1859}).}{Pariser Compt. Rend., Bd. 46 (\Hl{1858}).}{volume 46 of the Comptes Rendus is of 1858; so also on p.~\Go{en-f-FR2-147}{147}}
\Mis{24}{or-f-FR2-118}{p.~118}{\(D_{\sigma}=\prod_{\nu=0}^{\Hl{5}}(5\sigma_{\nu}^{3}(\sigma_{\nu}\)}{\(D_{\sigma}=\prod_{\nu=0}^{\Hl{4}}(5\sigma_{\nu}^{3}(\sigma_{\nu}\)}{there are five roots \(\sigma_0,\dots,\sigma_4\)}
\MisW{25}{or-f-FR2-119}{p.~119}{die fünf \Hl{Funktion} \(\sigma\) die zyklische}{die fünf \Hl{Funktionen} \(\sigma\) die zyklische}{plural}
\MisW{26}{or-f-FR2-121}{p.~121}{Abhängigkeit von \Hl{\(w\)} aufgefaßt, Integrale}{Abhängigkeit von \Hl{\(K\)} aufgefaßt, Integrale}{\emph{Uncertain.} The functions \(w_{\nu}\) are integrals on the surface over the \(K\)-plane; compare ``in Abhängigkeit von \(J\)'' on p.~\Go{en-f-FR2-97}{97}. Perhaps \(\omega\) was meant.}
\Mis{27}{or-f-FR2-123}{p.~123}{\(h_4=\Phi(z_1, z_2, \Hl{z_4}, z_4)\)}{\(h_4=\Phi(z_1, z_2, \Hl{z_3}, z_4)\)}{the four variables are those of (7)}
\Mis{28}{or-f-FR2-126}{p.~126}{\(\mu_1\mu_2^{2}+\lambda_1\lambda_2^{\Hl{3}}\mu_1^{3}=0\)}{\(\mu_1\mu_2^{2}+\lambda_1\lambda_2^{\Hl{2}}\mu_1^{3}=0\)}{from (6) on p.~\Go{en-f-FR2-123}{123} with (9) on p.~\Go{en-f-FR2-125}{125}; the expression has degree six}
\Mis{29}{or-f-FR2-126}{p.~126}{\(-(\lambda_1^{2}\lambda_2^{8}+\lambda_1^{7}\lambda_2^{3})\)}{\(-(\lambda_1^{2}\lambda_2^{8}+\Hl{2}\lambda_1^{7}\lambda_2^{3})\)}{from (9) on p.~\Go{en-f-FR2-123}{123} with (9) on p.~\Go{en-f-FR2-125}{125}; only with the factor 2 does (17) hold}
\Mis{30}{or-f-FR2-129}{p.~129}{\(\displaystyle \left(\frac{\pm 3+i}{5\sqrt{2}}\right)=-3\Hl{\mp} 4i\)}{\(\displaystyle \left(\frac{\pm 3+i}{5\sqrt{2}}\right)=-3\Hl{\pm} 4i\)}{numerically \(\tau=-3+4i\) at \(\zeta=\frac{3+i}{5\sqrt{2}}\), with \(q=e^{\pi i\sqrt{2}\zeta}\) and \(\tau=25q+\cdots\) (p.~\Go{en-f-FR2-130}{130})}
\Mis{31}{or-f-FR2-132}{p.~132}{\(\mathfrak{G}_{\Hl{10}}^{(\zeta)}\)}{\(\mathfrak{G}_{\Hl{(10)}}^{(\zeta)}\)}{the index stands in parentheses, as in the sentence before; \(\mathfrak{G}_{10}\) would be a group of order 10}
\Mis{32}{or-f-FR2-133}{p.~133}{\Hl{konjugiertem} Kongruenzgruppen}{\Hl{konjugierten} Kongruenzgruppen}{dative plural}
\Mis{33}{or-f-FR2-137}{p.~137}{\(\displaystyle Q=\frac{k'^{4}}{\Hl{2}k^{2}}\)}{\(\displaystyle Q=\frac{k'^{4}}{\Hl{4}k^{2}}\)}{so in (11) on p.~\Go{en-f-FR2-106}{106}; only with 4 do the formulas (5) hold}
\Mis{34}{or-f-FR2-139}{p.~139}{\(ax^{3}+10bx^{2}+5c+d=0\)}{\(ax^{3}+10bx^{2}+5c\Hl{x}+d=0\)}{the linear term; so in (10) on p.~\Go{en-f-FR2-140}{140} and (1) on p.~\Go{en-f-FR2-141}{141}}
\Mis{35}{or-f-FR2-140}{p.~140}{\(\displaystyle \Hl{\sum_{k=1}^{5}}(t_3\alpha_k+10a(\alpha_k^{2}\)}{\(\displaystyle \Hl{\sum_{k=0}^{4}}(t_3\alpha_k+10a(\alpha_k^{2}\)}{the roots are \(\alpha_0,\ldots,\alpha_4\), see (5)}
\MisW{36}{or-f-FR2-142}{p.~142}{der \Hl{drei} vorstehenden Gleichungen,}{der \Hl{vier} vorstehenden Gleichungen,}{the equations for \(k = 0, 1, 2, 3\) are four, and all are needed}
\Mis{37}{or-f-FR2-146}{p.~146}{machen, so \Hl{werden} freilich die}{machen, so \Hl{werden wir} freilich die}{the sentence has no subject}
\Mis{38}{or-f-FR2-154}{p.~154}{\(\displaystyle z_1+z_2-z_3\Hl{+}\frac{1-\sqrt{5}}{2}z_4\)}{\(\displaystyle z_1+z_2-z_3\Hl{-}\frac{1-\sqrt{5}}{2}z_4\)}{the last row is right; so from (5) on p.~\Go{en-f-FR2-122}{122} with all signs reversed, and from exchanging \(x_2\), \(x_3\) in (2)}
\Mis{39}{or-f-FR2-159}{p.~159}{mit dem \Hl{Qnadrat} einer ziemlich}{mit dem \Hl{Quadrat} einer ziemlich}{}
\Mis{40}{or-f-FR2-163}{p.~163}{\(\displaystyle \overline{\zeta}=\frac{\alpha\overline{\zeta}+\beta}{\gamma\overline{\zeta}+\delta}\)}{\(\displaystyle \overline{\zeta}\Hl{'}=\frac{\alpha\overline{\zeta}+\beta}{\gamma\overline{\zeta}+\delta}\)}{the transformed parameter, as \(\zeta'\) in the first formula}
\MisW{41}{or-f-FR2-165}{p.~165}{äquivalenten \Hl{Punkte} ausgeschnitten,}{äquivalenten \Hl{Punkte n} ausgeschnitten,}{dative after “von”; so on p.~\Go{en-f-FR2-167}{167}}
\Mis{42}{or-f-FR2-168}{p.~168}{\(N^{2}+1728\Lambda^{5}-M^{\Hl{5}}=\Delta\Phi_1\)}{\(N^{2}+1728\Lambda^{5}-M^{\Hl{3}}=\Delta\Phi_1\)}{so in (18); all terms have degree 30}
\Mis{43}{or-f-FR2-168}{p.~168}{\(+1728\Lambda^{5}-M^{\Hl{5}}=\alpha M^{2}\Delta^{5}\)}{\(+1728\Lambda^{5}-M^{\Hl{3}}=\alpha M^{2}\Delta^{5}\)}{so in (18) and (20); all terms have degree 30}
\Mis{44}{or-f-FR2-175}{p.~175}{\(\displaystyle x_n=\frac{\varphi_n(s)}{\psi_n(\Hl{n})}\)}{\(\displaystyle x_n=\frac{\varphi_n(s)}{\psi_n(\Hl{s})}\)}{as in (23)}
\Mis{45}{or-f-FR2-177}{p.~177}{der \Hl{Gleichnng} (1) gleichwertiges}{der \Hl{Gleichung} (1) gleichwertiges}{}
\Mis{46}{or-f-FR2-178}{p.~178}{Funktionen \(x_1\), \Hl{\(x_1\)}, \(\cdots\), \(x_n\)}{Funktionen \(x_1\), \Hl{\(x_2\)}, \(\cdots\), \(x_n\)}{as in (12)}
\Mis{47}{or-f-FR2-185}{p.~185}{sieben \Hl{kongugierten} Teilern \(\mathfrak{G}_{24}\)}{sieben \Hl{konjugierten} Teilern \(\mathfrak{G}_{24}\)}{}
\MisW{48}{or-f-FR2-189}{p.~189}{zugehörigen \Hl{Oktaedergruppe} \(\mathfrak{G}_{24}\).}{zugehörigen \Hl{Oktaedergruppen} \(\mathfrak{G}_{24}\).}{}
\Mis{49}{or-f-FR2-192}{p.~192}{\(F(x_1, \Hl{x_3}, x_3)=x_1^{4}+x_2^{4}\)}{\(F(x_1, \Hl{x_2}, x_3)=x_1^{4}+x_2^{4}\)}{as in (2) on p.~\Go{en-f-FR2-190}{190}}
\Mis{50}{or-f-FR2-195}{p.~195}{\(\Hl{p_{14}}=p_{14}\)}{\(\Hl{p_{14}'}=p_{14}\)}{transformed form, as in the other equations}
\MisW{51}{or-f-FR2-195}{p.~195}{Transactions“, Bd. 155, S. 545 (\Hl{1854}).}{Transactions“, Bd. 155, S. 545 (\Hl{1865}).}{volume 155 of the Philosophical Transactions is that of 1865}
\Mis{52}{or-f-FR2-196}{p.~196}{\(+\Hl{4(\overline{\theta}-5)}x_1^{2}x_2^{2}x_3^{2}\)}{\(+\Hl{20(\overline{\theta}-1)}x_1^{2}x_2^{2}x_3^{2}\)}{calculated from (12) on p.~\Go{en-f-FR2-192}{192}; with the printed coefficient the form is not invariant under \(S\)}
\Mis{53}{or-f-FR2-197}{p.~197}{in \Hl{derem vierten} Schnittpunkt}{in \Hl{deren viertem} Schnittpunkt}{}
\Mis{54}{or-f-FR2-206}{p.~206}{\(+\Hl{3432}z_1^{7}z_2^{7}z_3^{7}\)}{\(+\Hl{10296}z_1^{7}z_2^{7}z_3^{7}\)}{from (10), and needed for (15) p.~\Go{en-f-FR2-208}{208}; \(10296=3\cdot 3432\), the cyclic sum gives this term three times}
\Mis{55}{or-f-FR2-211}{p.~211}{\(\overline{\psi}^{7}+7(\theta+\Hl{2})F\overline{\psi}^{5}-7(3\theta\)}{\(\overline{\psi}^{7}+7(\theta+\Hl{3})F\overline{\psi}^{5}-7(3\theta\)}{calculated from the forms (3) p.~\Go{en-f-FR2-202}{202}; all other coefficients of (2) are right}
\Mis{56}{or-f-FR2-212}{p.~212}{\(\Hl{65x_3}\)}{\(\Hl{56x_3^{2}}\)}{as in the two lines before; from (1) p.~\Go{en-f-FR2-201}{201}}
\Mis{57}{or-f-FR2-216}{p.~216}{\((\tau^{2}-(3\theta\Hl{+}1)\tau-(\theta+2\)}{\((\tau^{2}-(3\theta\Hl{-}1)\tau-(\theta+2\)}{only so is the difference of the first two terms of (4) equal to \(2^{8}\)}
\Mis{58}{or-f-FR2-217}{p.~217}{\(\boldsymbol{\psi}^{7}+7\theta\boldsymbol{\Phi}\Hl{\psi^{4}}-7(\theta+3)\)}{\(\boldsymbol{\psi}^{7}+7\theta\boldsymbol{\Phi}\Hl{\boldsymbol{\psi}^{4}}-7(\theta+3)\)}{bold as in (7) and in the other terms; the light letter is the form in the \(x\)}
\Mis{59}{or-f-FR2-219}{p.~219}{\(\displaystyle z_3^{3}=\frac{\sum\varepsilon^{4\nu}\varphi_{\nu}}{\sum\varepsilon^{\nu}\varphi_{\nu}}\)}{\(\displaystyle z_3^{3}=\Hl{\varphi_{\infty}}\frac{\sum\varepsilon^{4\nu}\varphi_{\nu}}{\sum\varepsilon^{\nu}\varphi_{\nu}}\)}{as in the two formulas before; from (5)}
\Mis{60}{or-f-FR2-220}{p.~220}{und \Hl{rechs} stehenden Ausdrücke}{und \Hl{rechts} stehenden Ausdrücke}{}
\Mis{61}{or-f-FR2-227}{p.~227}{\(=\Hl{\theta} u_1-u_2-u_3\)}{\(=\Hl{\overline{\theta}} u_1-u_2-u_3\)}{conjugate to \(p_{19}\) p.~\Go{en-f-FR2-194}{194}; also from \(P_8\) by \(T\); the bar may only be worn off in the scan}
\Mis{62}{or-f-FR2-227}{p.~227}{\(=\Hl{-}P_1\)}{\(=P_1\)}{from (1) and \(T\); so for \(p_5'\) p.~\Go{en-f-FR2-195}{195}}
\Mis{63}{or-f-FR2-228}{p.~228}{\(\alpha_3, \alpha_4, \Hl{\alpha_5, \alpha_5}, \alpha_6)\)}{\(\alpha_3, \alpha_4, \Hl{\alpha_5}, \alpha_6)\)}{so in (2) on p.~\Go{en-f-FR2-223}{223}; the cycle has seven members}
\MisW{64}{or-f-FR2-230}{p.~230}{Koeffizienten \Hl{\(\alpha_k\), \(\overline{\alpha}_k\)} der Gleichungen}{Koeffizienten \Hl{\(a_k\), \(\overline{a}_k\)} der Gleichungen}{(1) and (3) on p.~\Go{en-f-FR2-223}{223} have the coefficients \(a_k\), \(\overline{a}_k\); the \(\alpha\) are the roots}
\Mis{65}{or-f-FR2-230}{p.~230}{Die Koeffizienten \Hl{\(\overline{\alpha}_k\)} von (3)}{Die Koeffizienten \Hl{\(\overline{a}_k\)} von (3)}{(3) on p.~\Go{en-f-FR2-223}{223} has the coefficients \(\overline{a}_k\)}
\MisW{66}{or-f-FR2-230}{p.~230}{behandelt, \Hl{daß} „allgemeine“ Formenproblem}{behandelt, \Hl{das} „allgemeine“ Formenproblem}{the article belonging to „Formenproblem``}
\Mis{67}{or-f-FR2-246}{p.~246}{\((0, 3; 2, 4\Hl{\ }5)\)}{\((0, 3; 2, 4\Hl{,}5)\)}{the signature has three orders 2, 4, 5}
\Mis{68}{or-f-FR2-250}{p.~250}{\(A+jB+\Hl{(1+jD)}\)}{\(A+jB+\Hl{(1+j)D}\)}{from \(V\cdot V_2\) by (3) on p.~\Go{en-f-FR2-241}{241}}
\Mis{69}{or-f-FR2-257}{p.~257}{\(+\beta)\Hl{(\tau^2+\gamma\tau+\delta^2)}:b\tau\)}{\(+\beta)\Hl{(\tau^2+\gamma\tau+\delta)^2}:b\tau\)}{two double points at \(L=1\); so in the derivative below}
\Mis{70}{or-f-FR2-261}{p.~261}{\((\Hl{0, 1}; 2, 2, 2)\)}{\((\Hl{1, 3}; 2, 2, 2)\)}{The first number is the genus, here \(p=1\), the second the number of fixed corners (p.~\Go{en-f-FR2-231}{231}), here three of order 2.}
\MisW{71}{or-f-FR2-262}{p.~262}{Dies \Hl{vorausgesezt} kommen wir nun}{Dies \Hl{vorausgeset zt} kommen wir nun}{}
\Mis{72}{or-f-FR2-265}{p.~265}{haben also \Hl{tatsächtich} die von}{haben also \Hl{tatsächlich} die von}{}
\Mis{73}{or-f-FR2-267}{p.~267}{\(\mathbf{S}^3\cdot(U\cdot V\cdot U)^2\cdot\Hl{\mathbf{S}^2}\cdot U^2\)}{\(\mathbf{S}^3\cdot(U\cdot V\cdot U)^2\cdot\Hl{\mathbf{S}}\cdot U^2\)}{By calculation: only with the first power of \(\mathbf{S}\) here is the product the similarity substitution \(\varrho\).}
\Mis{74}{or-f-FR2-270}{p.~270}{absoluten Betrages \Hl{2} sein muß.}{absoluten Betrages \Hl{\(\sqrt{2}\)} sein muß.}{\(\theta\cdot\overline{\theta}=2\) by (8) on p.~\Go{en-f-FR2-271}{271}, and \(\alpha=\overline{\theta}\).}
\MisW{75}{or-f-FR2-273}{p.~273}{erschienene Arbeit \Hl{„Sui} gruppo semplice}{erschienene Arbeit \Hl{„Sul} gruppo semplice}{Title of the paper by Gerbaldi: “Sul gruppo semplice ...”; the singular “gruppo” requires it.}
\MisW{76}{or-f-FR2-274}{p.~274}{Pole der \Hl{Substition} \(\mathbf{S}\) der Periode}{Pole der \Hl{Substitut ion} \(\mathbf{S}\) der Periode}{}
\Mis{77}{or-f-FR2-274}{p.~274}{\(\varepsilon^3)x_3)^2=\Hl{\varrho\eta\overline{\varphi}_1}-\sqrt{5}\varphi_3\)}{\(\displaystyle \varepsilon^3)x_3)^2=\Hl{\frac{\sqrt{5}}{2}\varrho\eta\overline{\varphi}_1}-\sqrt{5}\varphi_3\)}{By calculation with \(\overline{\varphi}_1\) from (11) on p.~\Go{en-f-FR2-266}{266} and \(\varphi_3\) from (1) on p.~\Go{en-f-FR2-272}{272}: the factor \(\frac{\sqrt{5}}{2}\) is missing.}
\Mis{78}{or-f-FR2-275}{p.~275}{\((\overline{\varphi}_6, \Hl{\overline{\varphi}_6})\)}{\((\overline{\varphi}_6, \Hl{\varphi_6})\)}{Each pair has one form from each system.}
\Mis{79}{or-f-FR2-279}{p.~279}{\(=(x_2+x_3)(x_2-x_3)(x_3\)}{\(=\Hl{24i\sqrt{3}}(x_2+x_3)(x_2-x_3)(x_3\)}{The constant factor is missing; calculated with (11) on p.~\Go{en-f-FR2-266}{266}.}
\Mis{80}{or-f-FR2-280}{p.~280}{\(\Hl{3^2}\cdot 5^2\cdot\overline{\eta}\boldsymbol{\Phi}(x_1, x_2, x_3\)}{\(\Hl{3^3}\cdot 5^2\cdot\overline{\eta}\boldsymbol{\Phi}(x_1, x_2, x_3\)}{By calculation: the determinant is \(3^3\cdot 5^2\cdot\overline{\eta}\) times the form (2); its term with \(x_1^{12}\) has the coefficient \(1350\,\overline{\eta}\).}
\MisW{81}{or-f-FR2-286}{p.~286}{Bezeichnungen S. \Hl{263} gegeben. Die}{Bezeichnungen S. \Hl{164} gegeben. Die}{The invariant forms stand in (2) and (3) p.~\Go{en-f-FR2-164}{164}; p.~\Go{en-f-FR2-263}{263} has only the substitutions.}
\Mis{82}{or-f-FR2-286}{p.~286}{\(a')z_1'^{3}\Hl{z_2'^{3}}-(z_1'^{5}\)}{\(a')z_1'^{3}\Hl{z_3'^{3}}-(z_1'^{5}\)}{so in (2); the first equation (5) on p.~\Go{en-f-FR2-287}{287} needs it}
\MisW{83}{or-f-FR2-288}{p.~288}{ikosaedrischen \Hl{Koordinatensystemen} \(z_1\),}{ikosaedrischen \Hl{Koordinatensysteme} \(z_1\),}{}
\Mis{84}{or-f-FR2-288}{p.~288}{\(z_3'^{3}-9(\Hl{z_1+z_2'^{5}})z_2'\)}{\(z_3'^{3}-9(\Hl{z_1'^{5}+z_3'^{5}})z_2'\)}{as in the first form (14) and in (3), p.~\Go{en-f-FR2-286}{286}}
\Mis{85}{or-f-FR2-292}{p.~292}{II, 251 ff., sowie \Hl{unter} S. 335 ff.}{II, 251 ff., sowie \Hl{unten} S. 335 ff.}{a reference to a later page}
\Mis{86}{or-f-FR2-293}{p.~293}{\(\displaystyle \frac{\partial h}{\partial \Hl{g_1}}\)}{\(\displaystyle \frac{\partial h}{\partial \Hl{y_1}}\)}{the bordering row repeats the last column}
\Mis{87}{or-f-FR2-294}{p.~294}{\(\mu=3+2i\Hl{\sqrt{3}}\)}{\(\mu=3+2i\Hl{\sqrt{5}}\)}{the upper sign in (21); the coefficients in (23) agree}
\Mis{88}{or-f-FR2-295}{p.~295}{Methoden \Hl{gelangt}, gründet sich}{Methoden \Hl{gelang}, gründet sich}{}
\Mis{89}{or-f-FR2-297}{p.~297}{\(\boldsymbol{\Phi}\boldsymbol{F}^{8}+\Hl{2^{10}\cdot 31}\boldsymbol{F}^{10}\)}{\(\boldsymbol{\Phi}\boldsymbol{F}^{8}+\Hl{2^{13}\cdot 3^{4}}\boldsymbol{F}^{10}\)}{by calculation from the forms themselves; with 31 the relation does not hold}
\Mis{90}{or-f-FR2-297}{p.~297}{\(+2^{16}\cdot \Hl{3^{6}}\cdot 5\boldsymbol{\Phi}\boldsymbol{F}^{12}-2^{18}\)}{\(+2^{16}\cdot \Hl{3^{2}}\cdot 5\boldsymbol{\Phi}\boldsymbol{F}^{12}-2^{18}\)}{by calculation from the forms themselves; with \(3^{6}\) the relation does not hold}
\Mis{91}{or-f-FR2-301}{p.~301}{Variablen \Hl{\(u\), \(v\)} drei partielle}{Variablen \Hl{\(v\), \(w\)} drei partielle}{the quotients (2) and the derivatives that follow}
\Mis{92}{or-f-FR2-307}{p.~307}{\(A_{34}+(1+\overline{\theta})A_{\Hl{36}}-A_{36})\)}{\(A_{34}+(1+\overline{\theta})A_{\Hl{35}}-A_{36})\)}{\(g_{35}\) on p.~\Go{en-f-FR2-275}{275} gives this coefficient; the sum runs through all indices from 25 to 36}
\Mis{93}{or-f-FR2-309}{p.~309}{\(\begin{array}{@{}l@{}}\mu-B_{11}, \enspace  B_{12} \enspace  B_{13}\\ B_{21}, \enspace  \mu-B_{22}, \enspace  B_{23}\\ B_{31}, \enspace  B_{32}, \enspace  \mu-B_{33}\end{array}\)}{\(\begin{array}{@{}l@{}}B_{11}-\mu, \enspace  B_{12}, \enspace  B_{13}\\ B_{21}, \enspace  B_{22}-\mu, \enspace  B_{23}\\ B_{31}, \enspace  B_{32}, \enspace  B_{33}-\mu\end{array}\)}{As in (8), p.~\Go{en-f-FR2-7}{7}; equally possible: \(-B_{ik}\) outside the diagonal. Equation (4) belongs to this determinant, not to the printed one.}
\Mis{94}{or-f-FR2-309}{p.~309}{\(123a_1a_3a_4\Hl{-}24a_2^{2}a_4\)}{\(123a_1a_3a_4\Hl{+}24a_2^{2}a_4\)}{Recalculated from the \(A_\nu\) on p.~\Go{en-f-FR2-305}{305} and the \(g_\nu\) on p.~\Go{en-f-FR2-275}{275}; all other coefficients of \(\mu^2\) and \(\mu\) are right.}
\Mis{95}{or-f-FR2-313}{p.~313}{\(\Hl{\Psi}=M\boldsymbol{F}^{5}\)}{\(\Hl{\boldsymbol{\Psi}}=M\boldsymbol{F}^{5}\)}{(3), p.~\Go{en-f-FR2-312}{312}; the light letter denotes another form, p.~\Go{en-f-FR2-285}{285}}
\Mis{96}{or-f-FR2-313}{p.~313}{\(3^{5}\cdot 5\lambda+\Hl{2^{10}\cdot 31})M+2^{2}\)}{\(3^{5}\cdot 5\lambda+\Hl{2^{13}\cdot 3^{4}})M+2^{2}\)}{Recalculated from the forms of the group; the same misprint in (6), p.~\Go{en-f-FR2-297}{297}.}
\Mis{97}{or-f-FR2-313}{p.~313}{\(5^{2}\lambda^{2}+2^{16}\cdot \Hl{3^{6}}\cdot 5\lambda-2^{18}\)}{\(5^{2}\lambda^{2}+2^{16}\cdot \Hl{3^{2}}\cdot 5\lambda-2^{18}\)}{Recalculated from the forms of the group; the same misprint in (6), p.~\Go{en-f-FR2-297}{297}.}
\Mis{98}{or-f-FR2-316}{p.~316}{\(S_2\), \(S_3\), \(\cdots\), \Hl{\(S_6\)}, so daß alle}{\(S_2\), \(S_3\), \(\cdots\), \Hl{\(S_7\)}, so daß alle}{the six permutations (3) carry \(S_1\) into \(S_2, S_3, \cdots, S_7\)}
\Mis{99}{or-f-FR2-319}{p.~319}{\(\Hl{1}<\alpha<6\)}{\(\Hl{0}<\alpha<6\)}{\(\alpha=1\) is possible: type \((5,1)\) on p.~\Go{en-f-FR2-320}{320}}
\Mis{100}{or-f-FR2-321}{p.~321}{Anderenfalls \Hl{enthielten} sie ja}{Anderenfalls \Hl{enthielte} sie ja}{the subject is „die \(\mathfrak{G}_{8}\)``}
\Mis{101}{or-f-FR2-324}{p.~324}{\(\varepsilon^{2}-\varepsilon^{5})(p_{13}-p_{\Hl{24}})=0\)}{\(\varepsilon^{2}-\varepsilon^{5})(p_{13}-p_{\Hl{42}})=0\)}{from (13); \(p_{24}=-p_{42}\); so also in the expansion on p.~\Go{en-f-FR2-325}{325}}
\Mis{102}{or-f-FR2-326}{p.~326}{\(\Hl{\alpha_0}=\alpha_0\)}{\(\Hl{\alpha_0'}=\alpha_0\)}{}
\MisW{103}{or-f-FR2-331}{p.~331}{\(H\) \Hl{gerändert} Hessesche Determinante}{\(H\) \Hl{geränderte} Hessesche Determinante}{}
\MisW{104}{or-f-FR2-332}{p.~332}{\(\displaystyle \Hl{\xi_1\left(\frac{\partial H(x, a)}{\partial x_1}+\cdots+\xi_3\frac{\partial H(x, a)}{\partial x_3}\right)}\)}{\(\displaystyle \Hl{\left(\xi_1\frac{\partial H(x, a)}{\partial x_1}+\cdots+\xi_3\frac{\partial H(x, a)}{\partial x_3}\right)}\)}{\(\xi_1\) belongs only to the first term}
\Mis{105}{or-f-FR2-332}{p.~332}{\(\displaystyle \lambda\left(\xi_1\frac{\partial H(x, a)}{\partial \Hl{x}}+\cdots\right)\)}{\(\displaystyle \lambda\left(\xi_1\frac{\partial H(x, a)}{\partial \Hl{x_1}}+\cdots\right)\)}{}
\MisW{106}{or-f-FR2-335}{p.~335}{Ecke \Hl{\(x_1=0\), \(x_2=0\)} des Koordinatendreiecks}{Ecke \Hl{\(x_1'=0\), \(x_2'=0\)} des Koordinatendreiecks}{the vertex of the new triangle is meant; at \(x_1=x_2=0\) the form (4) of § 2 has the value \(ex_3^3\neq 0\)}
\Mis{107}{or-f-FR2-348}{p.~348}{Gleichung \Hl{(9)} dieser Tatsache}{Gleichung \Hl{(2)} dieser Tatsache}{the equation for the nine abscissas is (2); p.~\Go{en-f-FR2-349}{349} calls (2) the equation of triples}
\Mis{108}{or-f-FR2-349}{p.~349}{gelieferte \Hl{Wendepunksabszisse} \(x_l\).}{gelieferte \Hl{Wendepunktsabszisse} \(x_l\).}{}
\Mis{109}{or-f-FR2-354}{p.~354}{ist \Hl{ein} \(\mathfrak{G}_{432}\) der Ordnung}{ist \Hl{eine} \(\mathfrak{G}_{432}\) der Ordnung}{}
\MisW{110}{or-f-FR2-355}{p.~355}{der \Hl{Wendepunkt} der Kurve dritten}{der \Hl{Wendepunkte} der Kurve dritten}{}
\Mis{111}{or-f-FR2-359}{p.~359}{\(\Hl{\lambda}\neq 0\)}{\(\Hl{\mu}\neq 0\)}{for \(\mu=0\) the point (10) is the point of contact itself, which is excluded; \(\lambda=0\) is allowed}
\MisW{112}{or-f-FR2-359}{p.~359}{die Gleichung \Hl{(7)} bei diesem Ersatz}{die Gleichung \Hl{(6)} bei diesem Ersatz}{what follows gives the behaviour of \(\Delta\) in (6); see (11) on p.~\Go{en-f-FR2-360}{360}}
\MisW{113}{or-f-FR2-361}{p.~361}{Glieder, die \Hl{nicht }mindestens einen}{Glieder, die mindestens einen}{The terms with a factor \(X^6\) or \(Y^6\) are the ones to be left out; what then remains would contradict (15).}
\Mis{114}{or-f-FR2-374}{p.~374}{\(y_2,\Hl{x_1}\)}{\(y_2,\Hl{z_1}\)}{The third complex comes from \(y_1,z_1,y_2,z_2\) paired crosswise, as in (8) on p.~\Go{en-f-FR2-370}{370}.}
\Mis{115}{or-f-FR2-375}{p.~375}{Tangenten \Hl{\(x_2\), \(x_3\)}, \(\cdots\), \(x_7\)}{Tangenten \Hl{\(x_3\), \(x_4\)}, \(\cdots\), \(x_7\)}{The five tangents are \(x_3\) to \(x_7\), as in the first line of the page.}
\Mis{116}{or-f-FR2-375}{p.~375}{tangentes \Hl{double} d'une courbe}{tangentes \Hl{doubles} d'une courbe}{French plural; so in the title of the paper.}
\Mis{117}{or-f-FR2-376}{p.~376}{Permutation \Hl{entsteht}. Wenn wir}{Permutation \Hl{entstehen}. Wenn wir}{the subject is the plural „alle Systeme, die``}
\Mis{118}{or-f-FR2-377}{p.~377}{\(y_6,\Hl{z_7}\)}{\(y_6,\Hl{z_6}\)}{the first two lines pair \(y_6\) and \(z_6\) with the same \(x_6\); \(z_7\) stands in the next pair}
\Mis{119}{or-f-FR2-381}{p.~381}{von \Hl{Doppeltangentenpaaren} vier}{von \Hl{Doppeltangenten} vier}{In (13) three of the six pairs of double tangents contain the digits 1 to 4.}
\Mis{120}{or-f-FR2-384}{p.~384}{\(\displaystyle \frac{\xi_{42}}{\lambda_2}+\frac{\xi_{43}}{\Hl{\lambda_2}}-\mu_1\xi_1\)}{\(\displaystyle \frac{\xi_{42}}{\lambda_2}+\frac{\xi_{43}}{\Hl{\lambda_3}}-\mu_1\xi_1\)}{from (10); so also in the second equation (12), p.~\Go{en-f-FR2-385}{385}}
\MisW{121}{or-f-FR2-393}{p.~393}{Hinzunahme der \Hl{sieben} Nebengruppen, die}{Hinzunahme der \Hl{35} Nebengruppen, die}{the index is 36; so in (7) on p.~\Go{en-f-FR2-394}{394}: 35 further cosets}
\Mis{122}{or-f-FR2-394}{p.~394}{\Hl{die} den Typus (14) S. 381 besitzt.}{\Hl{der} den Typus (14) S. 381 besitzt.}{refers to “den Komplex”; so on p.~\Go{en-f-FR2-393}{393} and after the next display}
\Mis{123}{or-f-FR2-407}{p.~407}{von \Hl{\(\varrho\)} verschiedenen Tangente}{von \Hl{\(\overline{\varrho}\)} verschiedenen Tangente}{\emph{Uncertain.} As printed it says nothing; needed is that \(\sigma\) is not \(\overline{\varrho}\), which lies in \(\overline{K}_6\); perhaps the bar is only worn off}
\MisW{124}{or-f-FR2-413}{p.~413}{reellen \Hl{Wendetangenten} sind leicht}{reellen \Hl{Doppeltangenten} sind leicht}{equation (7) gives the four real bitangents, as the text after it says}
\Mis{125}{or-f-FR2-416}{p.~416}{---en fünften Grades\Hl{ reich} 145.}{---en fünften Grades 145.}{the word has strayed in from “Diskontinuitätsbereich 185” in the next entry}
\Mis{126}{or-f-FR2-416}{p.~416}{Grades der Valentinergruppe \Hl{169}.}{Grades der Valentinergruppe \Hl{269}.}{the invariant form of degree six stands on p.~\Go{en-f-FR2-269}{269}, formula (3)}
\clearpage\Drop{after}{0}{Notes}
\Banner{EDITORIAL APPENDIX, VOLUME II \quad / \quad 4}{Notes}
\noindent These notes were written for this edition. They tell what became of some results and questions in this volume, and where one can read about it.\par
\Subhead{Groups and invariants}
\KSym{FR2-16}{p.~16}{How far must one look for invariants?}{By Emmy Noether's proof every invariant of \(\mathfrak{G}_{m}\) in characteristic 0 is a polynomial in invariants of degree at most \(m\) (\Go{en-f-FR2-18}{p.~18}). P.~Fleischmann and J.~Fogarty proved this over every field whose characteristic does not divide \(m\). Over the complex numbers the degree \(m\) is needed only when the group is cyclic (B.~J.~Schmid), and \(\tfrac34m\) is enough for every other group (M.~Domokos and P.~Heged\H{u}s). These results are collected by K.~Cziszter and M.~Domokos, \href{https://doi.org/10.5802/aif.2868}{\emph{Ann.\ Inst.\ Fourier} 64 (2014), 909--944}, \href{https://arxiv.org/abs/1105.0679}{authors' text}, p.~1. For the homogeneous icosahedral group \(\mathfrak{G}_{120}\) forms of degrees 12, 20 and 30 already suffice (\Go{en-f-FR2-55}{p.~55}).}
\KSym{FR2-54}{p.~54}{The singularity \(E_8\)}{Relation (6) is the equation of the quotient of \(\mathbb{C}^2\) by the homogeneous icosahedral group, a surface whose only singular point is the origin. In its minimal resolution eight projective lines lie over this point, and two of them meet exactly when the corresponding dots of the Dynkin diagram \(E_8\) are joined, as P.~du~Val found in 1934. A sphere about the origin of \(\mathbb{C}^2\), divided by the same group, is Poincar\'e's homology 3-sphere. J.~C.~Baez explains both facts in \href{https://arxiv.org/abs/1712.06436}{\emph{From the Icosahedron to \(E_8\)}, arXiv:1712.06436}, pp.~6--8, where constants are absorbed in the forms and the relation reads \(V^5+E^2+F^3=0\).}
\Subhead{The equation of the fifth degree}
\KSym{FR2-67}{p.~67}{Two signs that go wrong}{The factor in front of (4) should be \(-25\sqrt5\). At \(z_1=1\), \(z_2=0\) the roots (10) of \Go{en-f-FR2-64}{p.~64} become \(\varepsilon^{4\nu}\), and the product of their differences is \(-25\sqrt5\), whereas the exponents \(3\nu\) of \Go{en-f-FR2-66}{p.~66} give \(+25\sqrt5\), so that (2) there is right. The right sides of (5) and (6) change sign with (4). The discriminants, which are the squares, and the conclusion about \(\sqrt5\) are not affected. On \Go{en-f-FR2-258}{p.~258} the third member of (3) has the wrong sign, and in the equations taken from it on \Go{en-f-FR2-258}{p.~258}, \Go{en-f-FR2-298}{p.~298} and \Go{en-f-FR2-299}{p.~299} one has to read \(-L\) for \(L\). With this change (7) on \Go{en-f-FR2-299}{p.~299} gives \(L=1\) at the sextactic points of the second kind, as it must, and a calculation confirms all these signs.}
\KSym{FR2-116}{p.~116}{Bring, Jerrard and the curve}{The form \(x^5+px+q=0\) stands in a dissertation by E.~S.~Bring, presented at Lund in 1786 under the name of his pupil S.~G.~Sommelius. Bring reaches it without an auxiliary equation of degree higher than three. G.~B.~Jerrard found the reduction again independently, and one now speaks of the Bring--Jerrard form (A.~Chen, Y.-H.~He and J.~McKay, translation of the dissertation, \href{https://arxiv.org/abs/1711.09253}{arXiv:1711.09253}, p.~2). The curve of \Go{en-f-FR2-121}{p.~121} owes its name to Klein. It is the only curve of genus 4 with 120 automorphisms, and none of this genus has more, as A.~Wiman showed in 1895 (H.~W.~Braden and L.~Disney-Hogg, \href{https://doi.org/10.1007/s40879-023-00706-0}{\emph{Eur.\ J.\ Math.} 10 (2024)}, \href{https://arxiv.org/abs/2208.13692}{authors' text}, pp.~2, 10).}
\KSym{FR2-181}{p.~181}{Kronecker’s theorem in higher degrees}{The least number of parameters in a resolvent, when numerical irrationalities are free and otherwise only rational functions of the roots are allowed, is now called the essential dimension of the Galois group. J.~Buhler and Z.~Reichstein introduced it and proved for the general equation of degree \(m\geqq5\) that it is at least the integral part of \(m/2\) and at most \(m-3\), hence 2 for \(m=5\) and 3 for \(m=6\). For \(m=7\) it is 4, as A.~Duncan proved. For the alternating groups of degrees six and seven it is likewise 3 and 4, by theorems of J.-P.~Serre and of Duncan, so that adjoining the square root of the discriminant saves no parameter there. See A.~Duncan, \href{https://doi.org/10.4310/MRL.2010.v17.n2.a5}{\emph{Math.\ Res.\ Lett.} 17 (2010), 263--266}, \href{https://arxiv.org/abs/0908.3220}{author's text}, pp.~1--2.}
\Subhead{Klein’s group of order 168}
\KSym{FR2-189}{p.~189}{Why just this quartic?}{By a theorem of A.~Hurwitz a Riemann surface of genus \(p>1\) has at most \(84(p-1)\) one-to-one conformal transformations into itself. For \(p=3\) this is 168, and Klein's surface, the modular curve now written \(X(7)\), is the only one of genus 3 that reaches it. N.~D.~Elkies gives its equation in three coordinate systems (\href{https://library.slmath.org/books/Book35/files/elkies.pdf}{\emph{The Eightfold Way} (1999), 51--101}, pp.~56, 58--59, 69--70). Two of them are Fricke's, (12) on \Go{en-f-FR2-192}{p.~192} with coefficients in the field of \(\sqrt{-7}\), and (5) on \Go{en-f-FR2-198}{p.~198}. The third is \(A^4+B^4+C^4+6(AB^3+BC^3+CA^3)-3(A^2B^2+B^2C^2+C^2A^2)+3ABC(A+B+C)=0\). There the quartic has rational coefficients, and those of the ternary substitutions lie in the field of \(\sqrt{-7}\).}
\KSym{FR2-230}{p.~230}{What the equation of degree four achieves}{The general form problem of \(\mathfrak{G}_{168}\) depends on two parameters, the special one with \(F=0\) on one, so that Klein's accessory equation of degree four is worth a parameter. B.~Farb, M.~Kisin and J.~Wolfson put it as follows. Once equations of degree four are admitted, every problem with the group \(\mathfrak{G}_{168}\) comes from the covering of the modular curve of level one by that of level seven (\href{https://doi.org/10.1007/s00208-022-02395-8}{\emph{Math.\ Ann.} 386 (2023), 113--150}, \href{https://arxiv.org/abs/1912.12536}{authors' text}, Proposition~4.2.4, pp.~18--19). Without an accessory irrationality one parameter is not enough, because by a theorem of J.~Buhler and Z.~Reichstein this occurs only for cyclic groups and for dihedral groups \(\mathfrak{G}_{2n}\) with odd \(n\) (A.~Duncan, \href{https://arxiv.org/abs/0908.3220}{arXiv:0908.3220}, p.~1).}
\Subhead{The Valentiner group and the sixth degree}
\KSym{FR2-280}{p.~280}{The four forms and a missing check}{Klein's group has independent forms of degrees 4, 6, 14 and one of degree 21 (\Go{en-f-FR2-206}{p.~206}), and here the degrees are 6, 12, 30 and 45. If every substitution of period 2 is multiplied by \(-1\), it fixes each point of a plane and is called a reflection, and the two groups grow to the orders \(336=4\cdot6\cdot14\) and \(2160=6\cdot12\cdot30\). By a theorem of G.~C.~Shephard and J.~A.~Todd a finite linear group has algebraically independent generating invariants exactly when it is generated by reflections (N.~D.~Elkies, \href{https://library.slmath.org/books/Book35/files/elkies.pdf}{\emph{The Eightfold Way} (1999)}, p.~56, and S.~Crass, \href{https://arxiv.org/abs/math/9903111}{arXiv:math/9903111}, pp.~27--29). The fourth form only changes its sign under a reflection. The assumption in Fricke's note, that \(\boldsymbol{\Psi}\) is not divisible by \(\boldsymbol{F}\), is correct. Modulo the prime 10007 the form (21) of \Go{en-f-FR2-289}{p.~289} vanishes at \(x=4203\), \(y=4720\), \(z=6141\), and by calculation the bordered determinant does not.}
\KSym{FR2-310}{p.~310}{Two parameters for the sextic}{Fricke's form problem has two parameters, \(\lambda\) and \(M\) of \Go{en-f-FR2-311}{p.~311} and \Go{en-f-FR2-312}{p.~312}. This number was known, since W.~R.~Hamilton showed in 1836 that radicals suffice to reduce the general equation to \(z^6+az^2+bz+1=0\). Without accessory irrationalities two parameters are too few, for even after the square root of the discriminant has been adjoined three are needed (note to \Go{en-f-FR2-181}{p.~181}). Hilbert conjectured in 1927 that the general equation cannot be solved by a chain of equations with one parameter each, and this is open (B.~Farb and J.~Wolfson, \href{https://doi.org/10.4171/LEM/65-3/4-2}{\emph{Enseign.\ Math.} 65 (2019), 303--376}, \href{https://arxiv.org/abs/1803.04063}{authors' text}, pp.~2--4). Farb, Kisin and Wolfson, who name Fricke's book for the solution of the sextic, restate the conjecture for the Hilbert modular surface of level 3 over \(\mathbb{Q}(\sqrt5)\) (\href{https://arxiv.org/abs/1912.12536}{arXiv:1912.12536}, pp.~4, 14, 20).}
\KSym{FR2-313}{p.~313}{The exceptional values of \(\lambda\)}{When the two misprints in (4) are corrected, the discriminant of the cubic equation is, by our calculation, a constant times \((\lambda+8)^5(\lambda-4)^4(27\lambda^2-36\lambda+32)^3\). Here \(\boldsymbol{\Phi}\) stands for twice the form (2) of \Go{en-f-FR2-280}{p.~280}. The value \(\lambda=-8\) then belongs to the curve with 36 double points, \(\lambda=4\) to the curve with 45, and the two complex roots belong to the two systems of six icosahedral conics. For \(\lambda=4\) the Riemann surface has genus 10 and signature \((0,3;2,4,5)\) (\Go{en-f-FR2-314}{p.~314}). Only one surface of this signature admits the group \(\mathfrak{G}_{360}\), as we found by counting pairs of generators, so it is that of the curve \(\boldsymbol{F}=0\) again. H.~Doi, K.~Idei and H.~Kaneta proved that a plane sextic without singular points has at most 360 collineations into itself, and exactly 360 only if it is projectively equivalent to \(\boldsymbol{F}=0\) (\href{https://doi.org/10.18910/5884}{\emph{Osaka J.\ Math.} 37 (2000), 667--687}, p.~667). Their equation is (21) of \Go{en-f-FR2-289}{p.~289} with \(-y\) for \(y\).}
\KSym{FR2-314}{p.~314}{Roots by iteration}{P.~Doyle and C.~McMullen take a rational function of degree 11 that commutes with the icosahedral group. Applied again and again, it leads almost every starting value to a pair of opposite vertices of the dodecahedron, between which the values then alternate, and the roots of the quintic can be found from them. No procedure of this kind in one variable solves the general equation of degree six or higher (\href{https://doi.org/10.1007/BF02392735}{\emph{Acta Math.} 163 (1989), 151--180}, p.~152). S.~Crass uses maps of the plane instead, for Klein's group and equations of degree seven in \href{https://doi.org/10.3934/jmd.2007.1.175}{\emph{J.\ Mod.\ Dyn.} 1 (2007), 175--203} (\href{https://arxiv.org/abs/math/0601394}{author's text}, p.~1). For the Valentiner group he constructs a map of degree 31 that yields a root for an open and dense set of sextics and starting points (\href{https://doi.org/10.3934/jmd.2011.5.397}{\emph{J.\ Mod.\ Dyn.} 5 (2011), 397--408}, \href{https://arxiv.org/abs/1106.3304}{author's text}, pp.~1--2).}
\Subhead{The seventh degree and beyond}
\KSym{FR2-321}{p.~321}{Does the reduction end at degree seven?}{Wiman's theorem is about collineation groups isomorphic to the Galois group and says nothing about the number of parameters when auxiliary equations are allowed. Let \(\mathrm{RD}(n)\) be the least \(d\) for which the general equation of degree \(n\) can be solved by a chain of equations with at most \(d\) parameters each. Hamilton's work of 1836 gives \(\mathrm{RD}(6)\leqq2\), \(\mathrm{RD}(7)\leqq3\) and \(\mathrm{RD}(8)\leqq4\), and Hilbert conjectured that these are equalities, the statement for \(n=7\) being the algebraic form of his 13th problem. All three are open, and it is not even known whether \(\mathrm{RD}(n)>1\) for some \(n\). Z.~Reichstein and F.~Scavia show in a preprint of 2026 that \(\mathrm{RD}(n)\leqq n-2-\lfloor\sqrt{n-2}\rfloor\) for \(n\geqq5\) (\href{https://arxiv.org/abs/2612.01424}{arXiv:2612.01424}, pp.~1--2). A.~N.~Kolmogorov and V.~I.~Arnold proved in 1957 that there is no local topological obstruction to reducing the number of variables (Farb and Wolfson, \href{https://arxiv.org/abs/1803.04063}{arXiv:1803.04063}, p.~4).}
\KSym{FR2-327}{p.~327}{A surface of genus seven}{The normal divisor of index 504 leads to a Riemann surface of genus 7. Its \(504=84\cdot6\) transformations into itself are the greatest number that Hurwitz's theorem allows, and it is the only surface of genus 7 with so many. A.~M.~Macbeath studied it in \href{https://doi.org/10.1112/plms/s3-15.1.527}{\emph{Proc.\ London Math.\ Soc.} 15 (1965), 527--542}, without citing Fricke's paper of 1899 (\href{https://doi.org/10.1007/BF01476163}{\emph{Math.\ Ann.} 52, 321--339}), and it is now called the Fricke--Macbeath curve. N.~D.~Elkies relates this and credits Fricke with the arithmetic description of the group of signature \((0,3;2,3,7)\) (\href{https://arxiv.org/abs/math/0005160}{arXiv:math/0005160}, pp.~36--37). The space of six dimensions that Wiman leaves open (\Go{en-f-FR2-328}{p.~328}) does occur, for the curve lies in it, and R.~A.~Hidalgo prints equations found by M.~Hendriks (\href{https://doi.org/10.1007/s40879-017-0166-0}{\emph{Eur.\ J.\ Math.} 4 (2018), 313--325}, \href{https://arxiv.org/abs/1703.01869}{author's text}, pp.~1--2).}
\Subhead{Cubics and quartics in the plane}
\KSym{FR2-338}{p.~338}{Harmonic and equianharmonic}{The two names are interchanged here and on \Go{en-f-FR2-339}{p.~339}. For \(\theta=0\) the equation is \(x_1^3+x_2^3+x_3^3=0\), so that \(g_2=0\) and \(J=0\), and this is the equianharmonic case, with four curves and a \(\mathfrak{G}_{54}\) for each. The six curves with a \(\mathfrak{G}_{36}\) have \(g_3=0\) and \(J=1\) and are harmonic. Fricke uses the names correctly on \Go{en-f-FR2-290}{p.~290} and \Go{en-f-FR2-291}{p.~291}, and the numbers and group orders are right in both places. An equianharmonic curve has an automorphism of order 6 that keeps a point of the curve fixed, a harmonic one has such an automorphism of order 4 (M.~Artebani and I.~Dolgachev, \href{https://doi.org/10.4171/LEM/55-3-3}{\emph{Enseign.\ Math.} 55 (2009), 235--273}, \href{https://arxiv.org/abs/math/0611590}{authors' text}, p.~5).}
\KSym{FR2-352}{p.~352}{Is the order always 432?}{The argument shows that the Galois group is contained in a group of order 432, but that there are no further relations is assumed. For a particular equation this can fail. The equation with the roots \(0,1,\ldots,8\) is an equation of triples, since a suitable \(R\) with rational coefficients is found by interpolation, but its Galois group is the identity. For the points of inflection of a cubic with indeterminate coefficients the group consists of all 432 substitutions (15) of \Go{en-f-FR2-353}{p.~353}, and those with determinant 1 form the Hessian group \(\mathfrak{G}_{216}\) of \Go{en-f-FR2-337}{p.~337} (M.~Artebani and I.~Dolgachev, \href{https://doi.org/10.4171/LEM/55-3-3}{\emph{Enseign.\ Math.} 55 (2009), 235--273}, \href{https://arxiv.org/abs/math/0611590}{authors' text}, Proposition~4.1 and Remark~4.2, p.~10). The solvability proved on \Go{en-f-FR2-355}{p.~355} holds in every case, because every subgroup of a solvable group is solvable.}
\KSym{FR2-363}{p.~363}{Twenty-eight on every curve}{The elimination shows that there are at most 28 bitangents, and in fact every curve of the fourth degree without double points has exactly 28 (D.~Lehavi, \href{https://doi.org/10.1007/BF02773542}{\emph{Israel J.\ Math.} 146 (2005), 371--379}, \href{https://arxiv.org/abs/math/0111017}{author's text}, p.~1). The points of contact can be fewer than 56, because the two points of contact of a line may coincide. The curve \(x_1^4+x_2^4+x_3^4=0\) has twelve such lines and sixteen others, hence 44 points. The 28 lines determine the curve, as L.~Caporaso and E.~Sernesi proved in general (\href{https://doi.org/10.1090/S1056-3911-02-00307-7}{\emph{J.\ Algebraic Geom.} 12 (2003), 225--244}) and Lehavi (Theorem~1.4) for every curve without double points. Aronhold's theorem on \Go{en-f-FR2-382}{p.~382} needs only seven of the lines, but one must know which seven form a system.}
\KSym{FR2-392}{p.~392}{The group of order 1451520}{It is the group of the symplectic substitutions of six variables modulo 2, now written \(\mathrm{Sp}_6(2)\), and also the Weyl group of the root system \(E_7\) divided by its center of order 2 (D.~Plaumann, B.~Sturmfels and C.~Vinzant, \href{https://doi.org/10.1016/j.jsc.2011.01.007}{\emph{J.\ Symbolic Comput.} 46 (2011), 712--733}, \href{https://arxiv.org/abs/1008.4104}{authors' text}, p.~2). The number of Steiner complexes, \(63=2^6-1\), is that of the systems of six residues modulo 2 other than zero. The permutations that keep one bitangent fixed form a group of order \(1451520:28=51840\). This is the order of the group of the 27 lines on a surface of the third degree, in agreement with Fricke's note on \Go{en-f-FR2-400}{p.~400}. That group is the Weyl group of \(E_6\) (B.~Farb and J.~Wolfson, \href{https://arxiv.org/abs/1803.04063}{arXiv:1803.04063}, p.~5).}
\KSym{FR2-412}{p.~412}{Has every real quartic a real seven?}{No. By Zeuthen and Klein the real curves of the fourth degree without double points fall into six types, namely four ovals, three ovals, two ovals outside one another, one oval, two nested ovals, and no real point. The numbers of real bitangents are 28, 16, 8, 4, 4, 4 in this order, and those of real Steiner complexes 63, 31, 15, 7, 15, 15 (D.~Plaumann, B.~Sturmfels and C.~Vinzant, \href{https://doi.org/10.1016/j.jsc.2011.01.007}{\emph{J.\ Symbolic Comput.} 46 (2011), 712--733}, \href{https://arxiv.org/abs/1008.4104}{authors' text}, Theorem~1.7 and Table~1, pp.~2--3). Passing to the conjugate imaginary lines is a permutation of period 1 or 2 in the group of the bitangents, and we counted the sevens that each such permutation carries into themselves. With 4 real bitangents and 15 real complexes there are none, so curves with two nested ovals and curves without real points have no real seven. In the other four types the numbers of real sevens are 288, 96, 32 and 8.}

\clearpage\Drop{sources}{0}{References}
\Banner{EDITORIAL APPENDIX, VOLUME II \quad / \quad 5}{References}
\noindent These are the works that the glossary cites. The numbers after each reference lead back to its entries. The works named in the notes stand there in full.\par\medskip
\providecommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{Michela Artebani and Igor Dolgachev, \emph{The Hesse pencil of plane cubic curves}, \href{https://arxiv.org/abs/math/0611590v3}{arXiv:math/0611590v3} (2008).\enspace\href{https://arxiv.org/pdf/math/0611590}{\sffamily\footnotesize [Online]}}{\Go{g-129}{129}, \Go{g-130}{130}, \Go{g-133}{133}, \Go{g-134}{134}}
\GRef{2}{H.~F.~Baker, \emph{Abel’s Theorem and the Allied Theory Including the Theory of the Theta Functions} (Cambridge: University Press, 1897).\enspace\href{https://archive.org/details/abelstheoremalli00bakeuoft}{\sffamily\footnotesize [Online]}}{\Go{g-112}{112}, \Go{g-144}{144}, \Go{g-173}{173}, \Go{g-186}{186}}
\GRef{3}{George Chrystal, \emph{Algebra: An Elementary Text-Book}, part~II, second edition (London: Adam and Charles Black, 1900; reprint of 1906).\enspace\href{https://archive.org/details/algebraelementar02chryuoft}{\sffamily\footnotesize [Online]}}{\Go{g-166}{166}}
\GRef{4}{Leonard Eugene Dickson, \emph{Introduction to the Theory of Algebraic Equations} (New York: Wiley, 1903).\enspace\href{https://archive.org/details/introductiontoth00dickuoft}{\sffamily\footnotesize [Online]}}{\Go{g-156}{156}}
\GRef{5}{Leonard Eugene Dickson, \emph{History of the Theory of Numbers}, volume~I, \emph{Divisibility and Primality} (Washington: Carnegie Institution, 1919).\enspace\href{https://archive.org/details/historyoftheoryo01dick}{\sffamily\footnotesize [Online]}}{\Go{g-153}{153}, \Go{g-157}{157}}
\GRef{6}{Noam D. Elkies, \emph{The Klein Quartic in Number Theory}, in \emph{The Eightfold Way}, MSRI Publications 35. The linked chapter carries the date 1998.\enspace\href{https://library.slmath.org/books/Book35/files/elkies.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-74}{74}, \Go{g-77}{77}, \Go{g-78}{78}}
\GRef{7}{Lester R.~Ford, \emph{Automorphic Functions} (New York: McGraw-Hill, 1929).}{\Go{g-8}{8}, \Go{g-20}{20}, \Go{g-21}{21}, \Go{g-22}{22}, \Go{g-23}{23}, \Go{g-24}{24}, \Go{g-27}{27}, \Go{g-28}{28}, \Go{g-31}{31}, \Go{g-36}{36}, \Go{g-37}{37}, \Go{g-40}{40}, \Go{g-60}{60}, \Go{g-62}{62}, \Go{g-64}{64}, \Go{g-71}{71}, \Go{g-76}{76}, \Go{g-79}{79}, \Go{g-135}{135}}
\GRef{8}{A.~R.~Forsyth, \emph{Theory of Functions of a Complex Variable} (Cambridge: University Press, 1893).\enspace\href{https://archive.org/details/theoryoffunction00fors}{\sffamily\footnotesize [Online]}}{\Go{g-173}{173}, \Go{g-178}{178}, \Go{g-180}{180}, \Go{g-182}{182}, \Go{g-184}{184}}
\GRef{9}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~II, part~I, \emph{Functions of a Complex Variable}, translated by Earle Raymond Hedrick and Otto Dunkel (Boston: Ginn, 1916).}{\Go{g-174}{174}, \Go{g-188}{188}}
\GRef{10}{Alfred George Greenhill, \emph{The Applications of Elliptic Functions}. London: Macmillan, 1892.}{\Go{g-171}{171}}
\GRef{11}{Harris Hancock, \emph{Lectures on the Theory of Elliptic Functions}, vol.~I. New York: John Wiley and Sons, 1910.\enspace\href{https://archive.org/details/lecturestheorell00hancrich}{\sffamily\footnotesize [Online]}}{\Go{g-171}{171}}
\GRef{12}{G.~H.~Hardy and Marcel Riesz, \emph{The General Theory of Dirichlet's Series} (Cambridge: University Press, 1915).\enspace\href{https://archive.org/details/generaltheoryofd029816mbp}{\sffamily\footnotesize [Online]}}{\Go{g-170}{170}}
\GRef{13}{James Harkness and Frank Morley, \emph{A Treatise on the Theory of Functions} (New York and London: Macmillan, 1893).\enspace\href{https://archive.org/details/treatiseontheory00harkuoft}{\sffamily\footnotesize [Online]}}{\Go{g-177}{177}, \Go{g-178}{178}, \Go{g-179}{179}, \Go{g-182}{182}, \Go{g-188}{188}}
\GRef{14}{Dennis A. Hejhal, \emph{Monodromy groups and linearly polymorphic functions}, Acta Mathematica 135 (1975), pp. 1--55.\enspace\href{https://projecteuclid.org/journals/acta-mathematica/volume-135/issue-none/Monodromy-groups-and-linearly-polymorphic-functions/10.1007/BF02392015.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-107}{107}}
\GRef{15}{Harold Hilton, \emph{Plane Algebraic Curves} (Oxford, Clarendon Press, 1920).\enspace\href{https://archive.org/details/planealgebraiccu00hilt_0}{\sffamily\footnotesize [Online]}}{\Go{g-81}{81}, \Go{g-98}{98}, \Go{g-127}{127}, \Go{g-128}{128}, \Go{g-131}{131}, \Go{g-132}{132}, \Go{g-133}{133}, \Go{g-136}{136}, \Go{g-137}{137}, \Go{g-138}{138}, \Go{g-142}{142}, \Go{g-143}{143}, \Go{g-145}{145}}
\GRef{16}{Felix Klein, \emph{On the Order-Seven Transformation of Elliptic Functions}, translated by Silvio Levy, in \emph{The Eightfold Way}, MSRI Publications 35, pp. 287--331. The linked chapter carries the date 1998.\enspace\href{https://library.slmath.org/books/Book35/files/klein.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-10}{10}, \Go{g-19}{19}, \Go{g-39}{39}, \Go{g-41}{41}, \Go{g-49}{49}, \Go{g-50}{50}, \Go{g-57}{57}, \Go{g-69}{69}, \Go{g-75}{75}, \Go{g-82}{82}, \Go{g-95}{95}, \Go{g-96}{96}, \Go{g-98}{98}, \Go{g-99}{99}, \Go{g-100}{100}, \Go{g-103}{103}, \Go{g-110}{110}, \Go{g-128}{128}, \Go{g-142}{142}}
\GRef{17}{Felix Klein, \emph{Lectures on the Icosahedron and the Solution of Equations of the Fifth Degree}, translated by George Gavin Morrice, second and revised edition (London, Kegan Paul, Trench, Trübner, 1913).\enspace\href{https://archive.org/details/in.ernet.dli.2015.217159}{\sffamily\footnotesize [Online]}}{\Go{g-4}{4}, \Go{g-6}{6}, \Go{g-12}{12}, \Go{g-13}{13}, \Go{g-14}{14}, \Go{g-15}{15}, \Go{g-16}{16}, \Go{g-17}{17}, \Go{g-30}{30}, \Go{g-32}{32}, \Go{g-33}{33}, \Go{g-34}{34}, \Go{g-39}{39}, \Go{g-40}{40}, \Go{g-42}{42}, \Go{g-48}{48}, \Go{g-49}{49}, \Go{g-51}{51}, \Go{g-52}{52}, \Go{g-53}{53}, \Go{g-54}{54}, \Go{g-55}{55}, \Go{g-58}{58}, \Go{g-59}{59}, \Go{g-61}{61}, \Go{g-62}{62}, \Go{g-63}{63}, \Go{g-83}{83}, \Go{g-84}{84}, \Go{g-85}{85}, \Go{g-86}{86}, \Go{g-87}{87}, \Go{g-89}{89}, \Go{g-91}{91}, \Go{g-92}{92}, \Go{g-93}{93}, \Go{g-94}{94}, \Go{g-126}{126}}
\GRef{18}{Felix Klein, \emph{About the Solution of the General Equations of Fifth and Sixth Degree (Excerpt from a letter to Mr. K. Hensel.)}, translated by Alex Sutherland (2019), including the closing note.\enspace\href{https://bpb-us-e2.wpmucdn.com/sites.uci.edu/dist/5/2709/files/2019/08/Final-Translation-About-the-Solution-of-the-General-Equations-of-Fifth-and-Sixth-Degree.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-31}{31}, \Go{g-59}{59}, \Go{g-90}{90}, \Go{g-114}{114}, \Go{g-115}{115}, \Go{g-117}{117}, \Go{g-118}{118}, \Go{g-119}{119}, \Go{g-125}{125}}
\GRef{19}{G.~B.~Mathews, \emph{Theory of Numbers}, part~I (Cambridge: Deighton, Bell, 1892). The words of the arithmetic of quadratic forms, after Gauss and Dirichlet.\enspace\href{https://archive.org/details/theoryofnumbersp00math}{\sffamily\footnotesize [Online]}}{\Go{g-150}{150}, \Go{g-151}{151}, \Go{g-152}{152}, \Go{g-153}{153}, \Go{g-154}{154}, \Go{g-155}{155}, \Go{g-158}{158}, \Go{g-160}{160}, \Go{g-164}{164}, \Go{g-165}{165}, \Go{g-175}{175}}
\GRef{20}{G. A. Miller, H. F. Blichfeldt and L. E. Dickson, \emph{Theory and Applications of Finite Groups} (New York, John Wiley and Sons, 1916).\enspace\href{https://archive.org/details/theoryapplicatio00milluoft}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-2}{2}, \Go{g-3}{3}, \Go{g-4}{4}, \Go{g-5}{5}, \Go{g-7}{7}, \Go{g-9}{9}, \Go{g-44}{44}, \Go{g-45}{45}, \Go{g-47}{47}, \Go{g-97}{97}, \Go{g-123}{123}, \Go{g-130}{130}, \Go{g-141}{141}, \Go{g-143}{143}, \Go{g-144}{144}, \Go{g-145}{145}, \Go{g-146}{146}, \Go{g-147}{147}}
\GRef{21}{J. S. Milne, \emph{Fields and Galois Theory}, version 5.10 (September 2022).\enspace\href{https://www.jmilne.org/math/CourseNotes/FT.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-18}{18}}
\GRef{22}{J. S. Milne, \emph{Group Theory}, version 4.01 (2025).\enspace\href{https://www.jmilne.org/math/CourseNotes/GT.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-29}{29}}
\GRef{23}{J. S. Milne, \emph{Modular Functions and Modular Forms (Elliptic Modular Curves)}, version 1.31 (22 March 2017).\enspace\href{https://www.jmilne.org/math/CourseNotes/MF.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-11}{11}, \Go{g-61}{61}, \Go{g-66}{66}, \Go{g-67}{67}, \Go{g-68}{68}, \Go{g-69}{69}, \Go{g-72}{72}, \Go{g-73}{73}, \Go{g-80}{80}, \Go{g-113}{113}, \Go{g-139}{139}, \Go{g-140}{140}}
\GRef{24}{Eugen Netto, \emph{The Theory of Substitutions and its Applications to Algebra}, translated by F.~N.~Cole (Ann Arbor: Register Publishing Company, 1892).\enspace\href{https://archive.org/details/theoryofsubstitu00nettuoft}{\sffamily\footnotesize [Online]}}{\Go{g-156}{156}, \Go{g-166}{166}, \Go{g-175}{175}}
\GRef{25}{Kinnosuke Ogura, \emph{Theory of the Point-Line Connex (1, 1) in Space, I}, Tohoku Mathematical Journal 14 (1918), pp. 28--63. The opening paragraph recalls the plane case.\enspace\href{https://www.jstage.jst.go.jp/article/tmj1911/14/0/14_0_28/_pdf/-char/ja}{\sffamily\footnotesize [Online]}}{\Go{g-116}{116}, \Go{g-119}{119}, \Go{g-122}{122}}
\GRef{26}{Legh Wilber Reid, \emph{The Elements of the Theory of Algebraic Numbers}, with an introduction by David Hilbert (New York: Macmillan, 1910). A textbook on ideals in quadratic fields; a field is a \emph{realm} there.}{\Go{g-150}{150}, \Go{g-151}{151}, \Go{g-152}{152}, \Go{g-153}{153}, \Go{g-154}{154}, \Go{g-155}{155}, \Go{g-157}{157}, \Go{g-158}{158}, \Go{g-160}{160}, \Go{g-161}{161}}
\GRef{27}{George Salmon, \emph{A Treatise on the Analytic Geometry of Three Dimensions}, fourth edition (Dublin: Hodges, Figgis, 1882).\enspace\href{https://archive.org/details/treatiseanalytic00salmrich}{\sffamily\footnotesize [Online]}}{\Go{g-187}{187}}
\GRef{28}{Henry J.~S.~Smith, \emph{Report on the Theory of Numbers} (1859--1865), in \emph{The Collected Mathematical Papers}, volume~I (Oxford: Clarendon Press, 1894).\enspace\href{https://archive.org/details/collectedmathema01smituoft}{\sffamily\footnotesize [Online]}}{\Go{g-164}{164}, \Go{g-165}{165}}
\GRef{29}{Oswald Veblen and John Wesley Young, \emph{Projective Geometry}, volume~I (Boston: Ginn, 1910).\enspace\href{https://archive.org/details/projectivegeomet01vebluoft}{\sffamily\footnotesize [Online]}}{\Go{g-187}{187}}
\GRef{30}{E.~T.~Whittaker and G.~N.~Watson, \emph{A Course of Modern Analysis}, third edition (Cambridge: University Press, 1920).}{\Go{g-174}{174}, \Go{g-177}{177}, \Go{g-179}{179}}

\Volume{III}{2}\bookmark[dest=Fricke-III.glossary,level=1]{Volume III}\Drop{glossary}{0}{Glossary}
\Banner{EDITORIAL APPENDIX, VOLUME III \quad / \quad 1}{Glossary}
\noindent Fricke wrote in German. An entry gives the word of the original and beside it the English of the translation. It leads to a page of the print on which the word stands, in both texts; the two numbers on the right are pages of this reader. The reference leads to a \Go{sources}{work in English} that uses the term. Where that work has another word, it stands in parentheses, and where no work is named, the word is ordinary mathematical English or our own rendering. The glossaries of this series of editions agree with each other: the same word in the same meaning has the same English. Where a word of the time means something else today, the remark says so.\par
\medskip
\providecommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{Term of the original}English equivalent\hfill
\makebox[.082\linewidth][r]{Original}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
\providecommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{4pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright{\Go{or-f-#4}{\bfseries\boldmath\strut#2\strut}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-f-#4}{\itshape\strut#3\strut}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{or-f-#4}{\PageFor{or-f-#4}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-f-#4}{\PageFor{en-f-#4}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent\strut #5\strut\par\endgroup
\vskip 4pt\Rule\end{minipage}\par\penalty0}

\Subhead{Number fields, forms and complex multiplication}
\TermRow{1}{Zahlenkörper; Zahlkörper; Körper}{number field, field}{FR3-2}{p.~2. \Go{ref-20}{[20] Reid}, p.~3 (\emph{number realm}); \Go{ref-18}{[18] Milne, \emph{Number Theory}}, p.~7. Closed under the four operations. That it is of finite degree is said separately.}
\TermRow{2}{echter Teiler}{proper divisor}{FR3-2}{p.~2. \Go{ref-16}{[16] Milne, \emph{Fields}}, p.~63 (\emph{proper subfield}). Of a field: a field contained in it.}
\TermRow{3}{algebraische Zahl}{algebraic number}{FR3-3}{p.~3. \Go{ref-20}{[20] Reid}, p.~1}
\TermRow{4}{konjugiert}{conjugate}{FR3-4}{p.~4. \Go{ref-20}{[20] Reid}, p.~5 (\emph{conjugate numbers}). Of numbers and of fields.}
\TermRow{5}{primitive Zahl}{primitive number}{FR3-4}{p.~4. \Go{ref-20}{[20] Reid}, p.~158; \Go{ref-16}{[16] Milne, \emph{Fields}}, p.~61 (\emph{primitive element}). It generates the field.}
\TermRow{6}{imprimitive Zahl}{imprimitive number}{FR3-4}{p.~4. \Go{ref-20}{[20] Reid}, p.~274. It generates a smaller field.}
\TermRow{7}{Galoisscher Zahlkörper; Normalkörper}{Galois number field, normal field; splitting field}{FR3-4}{p.~4. \Go{ref-16}{[16] Milne, \emph{Fields}}, p.~38 (\emph{Galois extension}); \Go{ref-16}{[16] Milne, \emph{Fields}}, p.~40 (\emph{normal extension}). A field that is equal to all its conjugates. Of an equation: the field that its roots generate, \emph{splitting field} in the English.}
\TermRow{8}{ganze algebraische Zahl}{algebraic integer}{FR3-4}{p.~4. \Go{ref-20}{[20] Reid}, p.~1; \Go{ref-18}{[18] Milne, \emph{Number Theory}}, p.~7}
\TermRow{9}{ganze Zahl}{integer}{FR3-4}{p.~4. \Go{ref-20}{[20] Reid}, p.~1. Of the field; the ordinary integers are called rational.}
\TermRow{10}{Spur}{trace}{FR3-8}{p.~8. \Go{ref-18}{[18] Milne, \emph{Number Theory}}, p.~31}
\TermRow{11}{Norm}{norm}{FR3-8}{p.~8. \Go{ref-18}{[18] Milne, \emph{Number Theory}}, p.~31; \Go{ref-20}{[20] Reid}, p.~326 (\emph{norm of an ideal}). Of a number on p. 8, of an ideal on p. 24.}
\TermRow{12}{Differente}{different}{FR3-8}{p.~8. \Go{ref-3}{[3] Conrad, \emph{Different}}, p.~9 (\emph{different ideal}). Of a number (p. 8) the value \(f'(\alpha)\), of a field (p. 84) an ideal.}
\TermRow{13}{Diskriminante}{discriminant}{FR3-8}{p.~8. \Go{ref-3}{[3] Conrad, \emph{Different}}, p.~9. Of a number, of a system of numbers, of a field, of a form.}
\TermRow{14}{Grundzahl}{fundamental number}{FR3-11}{p.~11. \Go{ref-3}{[3] Conrad, \emph{Different}}, p.~9 (\emph{basic number}); \Go{ref-20}{[20] Reid}, p.~161 (\emph{discriminant of the realm}). The discriminant of the field.}
\TermRow{15}{Basis}{basis}{FR3-11}{p.~11. \Go{ref-20}{[20] Reid}, p.~288 (\emph{basis of the realm}); \Go{ref-18}{[18] Milne, \emph{Number Theory}}, p.~36 (\emph{integral basis}). Of a field: of all its integers.}
\TermRow{16}{Einheit}{unit}{FR3-12}{p.~12. \Go{ref-20}{[20] Reid}, p.~8}
\TermRow{17}{Ideal}{ideal}{FR3-16}{p.~16. \Go{ref-20}{[20] Reid}, p.~257. Integral until p. 79.}
\TermRow{18}{Idealbasis}{basis of an ideal}{FR3-16}{p.~16. \Go{ref-20}{[20] Reid}, p.~293}
\TermRow{19}{Hauptideal}{principal ideal}{FR3-16}{p.~16. \Go{ref-20}{[20] Reid}, p.~260}
\TermRow{20}{Zahlklasse}{number class}{FR3-18}{p.~18. \Go{ref-20}{[20] Reid}, p.~324}
\TermRow{21}{teilerfremd}{coprime}{FR3-19}{p.~19. \Go{ref-20}{[20] Reid}, p.~9 (\emph{prime to each other}); \Go{ref-18}{[18] Milne, \emph{Number Theory}}, p.~12 (\emph{relatively prime})}
\TermRow{22}{Primideal}{prime ideal}{FR3-19}{p.~19. \Go{ref-20}{[20] Reid}, p.~263}
\TermRow{23}{Normalbasis}{normal basis}{FR3-24}{p.~24. \Go{ref-20}{[20] Reid}, p.~293 (\emph{canonical basis}); \Go{ref-16}{[16] Milne, \emph{Fields}}, p.~68. A basis of an ideal in triangular form. Today the words mean a basis of conjugate numbers.}
\TermRow{24}{primitive Wurzel}{primitive root}{FR3-36}{p.~36. \Go{ref-20}{[20] Reid}, p.~104}
\TermRow{25}{Funktionenkongruenzen; Zahlenkongruenzen}{congruences of polynomials; numerical congruences}{FR3-36}{p.~36. The one for polynomials with a prime number as modulus, the other for numbers (p. 52).}
\TermRow{26}{rationale ganze Funktion; Funktion}{polynomial}{FR3-36}{p.~36. \Go{ref-16}{[16] Milne, \emph{Fields}}, p.~10. In part one, chapter two, with rational integral coefficients. He shortens the name there to \emph{Funktion}.}
\TermRow{27}{primär}{primary}{FR3-37}{p.~37. \Go{ref-16}{[16] Milne, \emph{Fields}}, p.~11 (\emph{monic}). With the first coefficient 1 modulo \(p\).}
\TermRow{28}{Primfunktion}{prime function}{FR3-38}{p.~38. \Go{ref-20}{[20] Reid}, p.~93; \Go{ref-16}{[16] Milne, \emph{Fields}}, p.~17 (\emph{irreducible polynomial}). Irreducible modulo a prime number.}
\TermRow{29}{Doppelmodul}{double modulus}{FR3-41}{p.~41. \Go{ref-20}{[20] Reid}, p.~31. A prime number and a polynomial together.}
\TermRow{30}{Index}{index}{FR3-52}{p.~52. \Go{ref-4}{[4] Conrad, \emph{Power Basis}}, p.~3. His determinant \(J\) can be negative; the index is its absolute value.}
\TermRow{31}{Zahlring; Ring; Ordnung}{number ring, ring; order}{FR3-53}{p.~53. \Go{ref-22}{[22] Schertz}, p.~325. A system of integers of the field that is closed under addition, subtraction and multiplication and has the full number of independent elements. \emph{Order} is Dedekind’s name (p. 53), \emph{ring} Hilbert’s.}
\TermRow{32}{zweiter Art}{of the second kind}{FR3-53}{p.~53. \Go{ref-4}{[4] Conrad, \emph{Power Basis}}, p.~3 (\emph{index}). Of a prime number that divides the index of the chosen number.}
\TermRow{33}{Einheitsteiler}{unit divisor}{FR3-61}{p.~61. Ore’s word: a factor that divides 1 modulo the power of the prime number.}
\TermRow{34}{charakteristische Zahl}{characteristic number}{FR3-71}{p.~71. The exponent of a prime ideal in an element of the ring.}
\TermRow{35}{Grad des Primideals}{degree of the prime ideal}{FR3-76}{p.~76. \Go{ref-18}{[18] Milne, \emph{Number Theory}}, p.~59 (\emph{residue class degree}). The exponent of the prime number in its norm.}
\TermRow{36}{ganzes Ideal}{integral ideal}{FR3-79}{p.~79. \Go{ref-18}{[18] Milne, \emph{Number Theory}}, p.~52}
\TermRow{37}{gebrochenes Ideal}{fractional ideal}{FR3-79}{p.~79. \Go{ref-18}{[18] Milne, \emph{Number Theory}}, p.~52}
\TermRow{38}{Grundideal}{fundamental ideal}{FR3-84}{p.~84. \Go{ref-3}{[3] Conrad, \emph{Different}}, p.~9 (\emph{basic ideal}). Dedekind’s name for the different of the field.}
\TermRow{39}{Körperdifferente}{different of the field}{FR3-86}{p.~86. \Go{ref-3}{[3] Conrad, \emph{Different}}, p.~9 (\emph{different ideal})}
\TermRow{40}{Führer}{conductor}{FR3-86}{p.~86. \Go{ref-22}{[22] Schertz}, p.~325}
\TermRow{41}{Partialführer}{partial conductor}{FR3-90}{p.~90. \Go{ref-22}{[22] Schertz}, p.~325. The part of the conductor that belongs to one prime number.}
\TermRow{42}{Restbasis; Fundamentalsystem}{residue basis, fundamental system}{FR3-94}{p.~94. The numbers by which the elements of an ideal are represented modulo the next power. The second name is Ore’s.}
\TermRow{43}{ständiger Indexteiler}{common index divisor}{FR3-107}{p.~107. \Go{ref-4}{[4] Conrad, \emph{Power Basis}}, p.~3. It divides the index of every integer that generates the field.}
\TermRow{44}{Abbildungskörper}{image field}{FR3-112}{p.~112. Ore’s auxiliary field, which arises from the rational numbers by a root of the chosen equation.}
\TermRow{45}{Supplementzahl}{supplementary number}{FR3-119}{p.~119. \Go{ref-3}{[3] Conrad, \emph{Different}}, p.~12 (\emph{ramification index}). The number \(s_k\) by which the exponent of the different exceeds \(e_k-1\).}
\TermRow{46}{Punktgitter}{point lattice}{FR3-122}{p.~122. \Go{ref-18}{[18] Milne, \emph{Number Theory}}, p.~75}
\TermRow{47}{Idealklasse}{ideal class}{FR3-126}{p.~126. \Go{ref-20}{[20] Reid}, p.~432}
\TermRow{48}{Hauptklasse}{principal class}{FR3-126}{p.~126. \Go{ref-20}{[20] Reid}, p.~432; \Go{ref-14}{[14] Mathews}, p.~138. Of ideals on p. 126, of forms on p. 268.}
\TermRow{49}{Komposition}{composition}{FR3-126}{p.~126. \Go{ref-14}{[14] Mathews}, p.~140 (\emph{composition of forms}). Of classes of ideals and of forms.}
\TermRow{50}{Abelsche Gruppe}{Abelian group}{FR3-128}{p.~128. \Go{ref-16}{[16] Milne, \emph{Fields}}, p.~26 (\emph{abelian group})}
\TermRow{51}{ideale Zahl}{ideal number}{FR3-129}{p.~129. \Go{ref-20}{[20] Reid}, p.~6. Dedekind’s word: a number outside the field that represents an ideal.}
\TermRow{52}{reale Zahl; realen Zahlen}{real numbers}{FR3-129}{p.~129. The numbers of the field, as against the ideal ones; they may be complex.}
\TermRow{53}{Grundeinheiten}{fundamental units}{FR3-141}{p.~141. \Go{ref-18}{[18] Milne, \emph{Number Theory}}, p.~92}
\TermRow{54}{Regulator}{regulator}{FR3-141}{p.~141. \Go{ref-18}{[18] Milne, \emph{Number Theory}}, p.~94}
\TermRow{55}{Klassenanzahl}{class number}{FR3-142}{p.~142. \Go{ref-20}{[20] Reid}, p.~434; \Go{ref-14}{[14] Mathews}, p.~239 (\emph{class-number})}
\TermRow{56}{Mikrogitterpunkte}{points of the fine lattice}{FR3-145}{p.~145. The points of a lattice that is made finer and finer.}
\TermRow{57}{Grenzformel}{limit formula}{FR3-149}{p.~149. Dirichlet’s and Dedekind’s formula for the number of ideals in a class.}
\TermRow{58}{Dirichletsche Reihe}{Dirichlet series}{FR3-151}{p.~151. \Go{ref-15}{[15] Milne, \emph{Class Field Theory}}, p.~8}
\TermRow{59}{Stamm}{stem}{FR3-157}{p.~157. Where an extended ideal comes from (p. 157), and what belongs to a discriminant (p. 236) or to a ring ideal (p. 251) in the field itself.}
\TermRow{60}{Erweiterungsideal; Verengungsideal}{extended ideal, contracted ideal}{FR3-157}{p.~157. H. Grell’s names, given in a note: the ideal that an ideal of the smaller field generates in the larger one, and the part of an ideal that lies in the smaller field.}
\TermRow{61}{Inhalt}{content; area, volume}{FR3-157}{p.~157. Of a form (p. 157): the ideal that its coefficients generate. Elsewhere the measure of a figure.}
\TermRow{62}{Partialspur; Relativspur; Partialnorm; Relativnorm}{partial trace, relative trace; partial norm, relative norm}{FR3-159}{p.~159. \Go{ref-18}{[18] Milne, \emph{Number Theory}}, p.~31. Trace and norm down to a field in between. The names with \emph{Relativ-} stand in a note.}
\TermRow{63}{Partialdiskriminante}{partial discriminant}{FR3-160}{p.~160. \Go{ref-3}{[3] Conrad, \emph{Different}}, p.~18 (\emph{relative discriminant}). Over a field in between.}
\TermRow{64}{Partialdifferente}{partial different}{FR3-166}{p.~166. \Go{ref-3}{[3] Conrad, \emph{Different}}, p.~18 (\emph{relative different}). Over a field in between.}
\TermRow{65}{Zerlegungsgruppe; Zerlegungskörper}{decomposition group, decomposition field}{FR3-171}{p.~171. \Go{ref-18}{[18] Milne, \emph{Number Theory}}, p.~139. The permutations that carry a prime ideal into itself, and the field that belongs to them.}
\TermRow{66}{Trägheitsgruppe; Trägheitskörper}{inertia group, inertia field}{FR3-171}{p.~171. \Go{ref-18}{[18] Milne, \emph{Number Theory}}, p.~130}
\TermRow{67}{Verzweigungsgruppe; Verzweigungskörper}{ramification group, ramification field}{FR3-178}{p.~178. \Go{ref-18}{[18] Milne, \emph{Number Theory}}, p.~130. He calls it the first one when a second comes in (p. 184); the inertia group is not counted.}
\TermRow{68}{Kreiskörper}{cyclotomic field}{FR3-190}{p.~190. \Go{ref-1}{[1] Cohen and Stevenhagen}, p.~17; \Go{ref-2}{[2] Conrad, \emph{Class Field Theory}}, p.~1. From p. 206 on also every field contained in one that roots of unity generate.}
\TermRow{69}{Resolventen}{resolvents}{FR3-206}{p.~206. \Go{ref-5}{[5] Dickson}, p.~126. Here the rational resolvents of the cyclotomic equations. The sums of p. 211 are \emph{Solventen}, solvents.}
\TermRow{70}{Lagrangesche Solventen}{Lagrange solvents}{FR3-211}{p.~211. The sums with roots of unity, now called Lagrange resolvents (volume I, p. 398).}
\TermRow{71}{Legendresches Zeichen}{Legendre symbol}{FR3-220}{p.~220. \Go{ref-20}{[20] Reid}, p.~127 (\emph{Legendre's Symbol}); \Go{ref-16}{[16] Milne, \emph{Fields}}, p.~26}
\TermRow{72}{Gaußsche Summe}{Gauss sum}{FR3-228}{p.~228. Here the sums with the Legendre symbol.}
\TermRow{73}{Reziprozitätsgesetz der quadratischen Reste}{law of quadratic reciprocity}{FR3-230}{p.~230. \Go{ref-14}{[14] Mathews}, p.~45; \Go{ref-20}{[20] Reid}, p.~135 (\emph{Quadratic Reciprocity Law})}
\TermRow{74}{quadratischer Körper}{quadratic field}{FR3-232}{p.~232. \Go{ref-18}{[18] Milne, \emph{Number Theory}}, p.~54}
\TermRow{75}{quadratischer Rest}{quadratic residue}{FR3-234}{p.~234. \Go{ref-14}{[14] Mathews}, p.~32}
\TermRow{76}{Nichtrest}{nonresidue}{FR3-235}{p.~235. \Go{ref-20}{[20] Reid}, p.~121 (\emph{quadratic non-residue})}
\TermRow{77}{Körpergrundzahl}{fundamental number of the field}{FR3-236}{p.~236. \Go{ref-3}{[3] Conrad, \emph{Different}}, p.~9 (\emph{basic number}). The name \emph{Diskriminante} is then free for all numbers congruent to 0 or 1 modulo 4.}
\TermRow{78}{uneigentliche Diskriminante}{improper discriminant}{FR3-236}{p.~236. A square number.}
\TermRow{79}{Stammdiskriminante}{fundamental discriminant}{FR3-236}{p.~236. \Go{ref-14}{[14] Mathews}, p.~253. What remains when the greatest possible square is taken out.}
\TermRow{80}{Primdiskriminante}{prime discriminant}{FR3-237}{p.~237. \Go{ref-13}{[13] Lemmermeyer}, p.~13. It is no product of other discriminants.}
\TermRow{81}{Zweig}{branch}{FR3-249}{p.~249. \Go{ref-22}{[22] Schertz}, p.~325 (\emph{order}). A name for a ring, given in a note.}
\TermRow{82}{Ringideal}{ring ideal}{FR3-250}{p.~250. It fulfills the conditions I and II of p. 250.}
\TermRow{83}{Stammideal}{stem ideal}{FR3-251}{p.~251. The ideal of the field that belongs to a ring ideal.}
\TermRow{84}{Zahlstrahl; Strahl}{number ray, ray}{FR3-252}{p.~252. \Go{ref-15}{[15] Milne, \emph{Class Field Theory}}, p.~5 (\emph{ray class group}). A system of numbers that is closed under multiplication and division. The name is Fueter’s; Weber said \emph{Gruppe}.}
\TermRow{85}{Kompositionsgruppe}{composition group}{FR3-261}{p.~261. \Go{ref-18}{[18] Milne, \emph{Number Theory}}, p.~52 (\emph{ideal class group}). The group of the classes of ring ideals.}
\TermRow{86}{Basisquotient}{basis ratio}{FR3-262}{p.~262. The first number of the basis divided by the second.}
\TermRow{87}{ganzzahlige binäre quadratische Form; ganzzahligen binären quadratischen Formen}{integral binary quadratic form}{FR3-263}{p.~263. \Go{ref-14}{[14] Mathews}, p.~57. With rational integral coefficients.}
\TermRow{88}{ursprüngliche Form}{primitive form}{FR3-263}{p.~263. \Go{ref-14}{[14] Mathews}, p.~60. The three coefficients have no common divisor. The middle one is \(b\), not \(2b\), and the discriminant \(b^2-4ac\).}
\TermRow{89}{abgeleitete Form}{derived form}{FR3-263}{p.~263. \Go{ref-14}{[14] Mathews}, p.~60. A primitive form multiplied by a number \(t>1\).}
\TermRow{90}{definite Form}{definite form}{FR3-263}{p.~263. \Go{ref-14}{[14] Mathews}, p.~69}
\TermRow{91}{indefinite}{indefinite}{FR3-263}{p.~263. \Go{ref-14}{[14] Mathews}, p.~74 (\emph{indefinite form})}
\TermRow{92}{äquivalent}{equivalent}{FR3-264}{p.~264. \Go{ref-14}{[14] Mathews}, p.~66 (\emph{equivalent forms}). Of forms: under the modular group.}
\TermRow{93}{Formklasse}{class of forms}{FR3-264}{p.~264. \Go{ref-14}{[14] Mathews}, p.~66 (\emph{equivalent forms}). He also says \emph{Klasse von Formen}.}
\TermRow{94}{Diskontinuitätsbereich}{domain of discontinuity (DB)}{FR3-266}{p.~266. \Go{ref-17}{[17] Milne, \emph{Modular Functions}}, p.~32 (\emph{fundamental domain}). It has exactly one point from each set of equivalent points, today a fundamental domain. He writes \textbf{DB} for short.}
\TermRow{95}{reduzierte Form}{reduced form}{FR3-267}{p.~267. \Go{ref-14}{[14] Mathews}, p.~66}
\TermRow{96}{entgegengesetzt}{opposite}{FR3-268}{p.~268. \Go{ref-14}{[14] Mathews}, p.~68 (\emph{opposite forms}). With \(-b\) in place of \(b\).}
\TermRow{97}{ambig; zweiseitig}{ambiguous, two-sided}{FR3-268}{p.~268. \Go{ref-5}{[5] Dickson}, p.~64 (\emph{ambiguous class}); \Go{ref-14}{[14] Mathews}, p.~68 (\emph{ambiguous form}). A class that is its own opposite. He gives both words.}
\TermRow{98}{Hauptform}{principal form}{FR3-268}{p.~268. \Go{ref-14}{[14] Mathews}, p.~60}
\TermRow{99}{Determinante}{determinant}{FR3-268}{p.~268. \Go{ref-14}{[14] Mathews}, p.~59. Another name for the discriminant \(D\).}
\TermRow{100}{Pellsche Gleichung}{Pell's equation}{FR3-270}{p.~270. \Go{ref-20}{[20] Reid}, p.~232 (\emph{Pell's Equation})}
\TermRow{101}{Formenkomposition}{composition of forms}{FR3-282}{p.~282. \Go{ref-14}{[14] Mathews}, p.~140}
\TermRow{102}{Einzelcharaktere}{individual characters}{FR3-288}{p.~288. \Go{ref-5}{[5] Dickson}, p.~82 (\emph{special characters}). Together they form the total character.}
\TermRow{103}{Totalcharakter}{total character}{FR3-288}{p.~288. \Go{ref-5}{[5] Dickson}, p.~82; \Go{ref-13}{[13] Lemmermeyer}, p.~6}
\TermRow{104}{Geschlecht}{genus}{FR3-289}{p.~289. \Go{ref-14}{[14] Mathews}, p.~132; \Go{ref-17}{[17] Milne, \emph{Modular Functions}}, p.~22. Of forms: the classes with the same total character. Of a polygon (pp. 304, 312): as for surfaces.}
\TermRow{105}{Hauptgeschlecht}{principal genus}{FR3-289}{p.~289. \Go{ref-14}{[14] Mathews}, p.~138; \Go{ref-5}{[5] Dickson}, p.~82}
\TermRow{106}{komplexe Multiplikation}{complex multiplication}{FR3-292}{p.~292. \Go{ref-10}{[10] Greenhill}, p.~330; \Go{ref-1}{[1] Cohen and Stevenhagen}, p.~17}
\TermRow{107}{Modulgruppe}{modular group}{FR3-292}{p.~292. \Go{ref-17}{[17] Milne, \emph{Modular Functions}}, p.~6}
\TermRow{108}{Hauptkongruenzgruppe}{principal congruence group}{FR3-293}{p.~293. \Go{ref-17}{[17] Milne, \emph{Modular Functions}}, p.~6 (\emph{principal congruence subgroup})}
\TermRow{109}{Stufe}{level}{FR3-293}{p.~293. \Go{ref-17}{[17] Milne, \emph{Modular Functions}}, p.~6. Of a group or a function; a transformation has a degree.}
\TermRow{110}{Kongruenzgruppe}{congruence group}{FR3-297}{p.~297. \Go{ref-17}{[17] Milne, \emph{Modular Functions}}, p.~6 (\emph{congruence subgroup})}
\TermRow{111}{Modulfunktion}{modular function}{FR3-297}{p.~297. \Go{ref-17}{[17] Milne, \emph{Modular Functions}}, p.~7}
\TermRow{112}{erste Haupttransformation; zweite Haupttransformation}{first principal transformation, second principal transformation}{FR3-297}{p.~297. \(s\omega\) or \(\omega/s\) takes the place of \(\omega\).}
\TermRow{113}{Transformationsgruppe}{transformation group}{FR3-298}{p.~298. \Go{ref-17}{[17] Milne, \emph{Modular Functions}}, p.~6 (\emph{congruence subgroup})}
\TermRow{114}{Transformationspolygon}{transformation polygon}{FR3-298}{p.~298. \Go{ref-17}{[17] Milne, \emph{Modular Functions}}, p.~32 (\emph{fundamental domain}). The domain of discontinuity of the transformation group.}
\TermRow{115}{uneigentliche Transformation}{improper transformation}{FR3-299}{p.~299. Its four coefficients have a common divisor.}
\TermRow{116}{Verzweigungspunkt}{branch point}{FR3-302}{p.~302. \Go{ref-17}{[17] Milne, \emph{Modular Functions}}, p.~22 (\emph{ramification point})}
\TermRow{117}{Klassengruppen}{class groups}{FR3-305}{p.~305. The groups that arise from the transformation groups by adding the substitution \(W\) or \(W'\), today the Fricke involution; the old group has index two. They are not the groups of classes of ideals.}
\TermRow{118}{Klassenpolygone}{class polygons}{FR3-305}{p.~305. \Go{ref-17}{[17] Milne, \emph{Modular Functions}}, p.~32 (\emph{fundamental domain}). The domains of discontinuity of the class groups.}
\TermRow{119}{Fixpunkte}{fixed points}{FR3-312}{p.~312. \Go{ref-17}{[17] Milne, \emph{Modular Functions}}, p.~30}
\TermRow{120}{Klasseninvarianten}{class invariants}{FR3-317}{p.~317. \Go{ref-5}{[5] Dickson}, p.~148 (\emph{class-invariant}); \Go{ref-22}{[22] Schertz}, p.~325. The values of \(j\) at the zeros of the forms. He writes \(q=e^{\pi i\omega}\).}
\TermRow{121}{Klassengleichung}{class equation}{FR3-317}{p.~317. \Go{ref-5}{[5] Dickson}, p.~148; \Go{ref-1}{[1] Cohen and Stevenhagen}, p.~19 (\emph{Hilbert class polynomial}). Its roots are the class invariants.}
\TermRow{122}{Klassenkörper}{class field}{FR3-317}{p.~317. \Go{ref-22}{[22] Schertz}, p.~325 (\emph{ring class field}). The field that belongs to a negative discriminant; for a fundamental discriminant it is Hilbert’s class field, in general a ring class field.}
\TermRow{123}{Transformationsgleichungen}{transformation equations}{FR3-317}{p.~317. \Go{ref-17}{[17] Milne, \emph{Modular Functions}}, p.~87 (\emph{modular equation})}
\TermRow{124}{Multiplikator}{multiplier}{FR3-339}{p.~339. \Go{ref-10}{[10] Greenhill}, p.~305}
\TermRow{125}{Multiplikatorgleichung}{multiplier equation}{FR3-339}{p.~339. \Go{ref-10}{[10] Greenhill}, p.~305}
\TermRow{126}{Kommutatorgruppe}{commutator group}{FR3-363}{p.~363. \Go{ref-16}{[16] Milne, \emph{Fields}}, p.~104 (\emph{commutator subgroup})}
\TermRow{127}{stammverwandt}{of the same stem}{FR3-364}{p.~364. \Go{ref-14}{[14] Mathews}, p.~253 (\emph{fundamental discriminant}). Of discriminants that have the same stem.}
\TermRow{128}{Modulargleichungen}{modular equations}{FR3-390}{p.~390. \Go{ref-10}{[10] Greenhill}, p.~327; \Go{ref-17}{[17] Milne, \emph{Modular Functions}}, p.~87. Between the values of a modular function for \(\omega\) and for the transformed argument.}
\TermRow{129}{elliptisches Polygon}{elliptic polygon}{FR3-427}{p.~427. \Go{ref-17}{[17] Milne, \emph{Modular Functions}}, p.~22 (\emph{genus}). Of genus one.}
\TermRow{130}{Dimension}{dimension}{FR3-427}{p.~427. \Go{ref-17}{[17] Milne, \emph{Modular Functions}}, p.~7 (\emph{weight}). The degree of homogeneity in the two periods. A form of dimension \(-k\) has weight \(k\) today.}
\TermRow{131}{ganze Modulform}{integral modular form}{FR3-428}{p.~428. \Go{ref-17}{[17] Milne, \emph{Modular Functions}}, p.~7. Without poles.}
\TermRow{132}{Spitzen}{cusps}{FR3-431}{p.~431. \Go{ref-17}{[17] Milne, \emph{Modular Functions}}, p.~7}
\TermRow{133}{Primform}{prime form}{FR3-431}{p.~431. With a single movable zero.}
\TermRow{134}{zweiwertige Funktion}{two-valued function}{FR3-465}{p.~465. It takes each value twice on the polygon.}
\TermRow{135}{hyperelliptisches Polygon}{hyperelliptic polygon}{FR3-471}{p.~471. \Go{ref-17}{[17] Milne, \emph{Modular Functions}}, p.~23}
\TermRow{136}{Transformationsgrad}{degree of transformation}{FR3-471}{p.~471. \Go{ref-10}{[10] Greenhill}, p.~308 (\emph{transformation of order})}
\Subhead{General words}
\TermRow{137}{ganze rationale Zahl; rationale ganze Zahl}{rational integer}{FR3-4}{p.~4. \Go{ref-20}{[20] Reid}, p.~13; \Go{ref-14}{[14] Mathews}, p.~220}
\TermRow{138}{aufgehen}{divide, be contained in}{FR3-4}{p.~4}
\TermRow{139}{relativ prim}{relatively prime}{FR3-164}{p.~164. \Go{ref-14}{[14] Mathews}, p.~59; \Go{ref-23}{[23] Smith}, p.~242. The same as \emph{teilerfremd}, coprime; the two words are kept apart.}
\TermRow{140}{Zerlegung; Zerfällung}{decomposition}{FR3-13}{p.~13. \Go{ref-23}{[23] Smith}, p.~223; \Go{ref-14}{[14] Mathews}, p.~71}
\TermRow{141}{unzerlegbar}{indecomposable}{FR3-13}{p.~13}
\TermRow{142}{irreduzibel; irreduzible}{irreducible}{FR3-3}{p.~3. \Go{ref-6}{[6] Dickson, \emph{Equations}}, p.~46; \Go{ref-19}{[19] Netto, tr. Cole}, p.~174}
\TermRow{143}{reduktibel; reduktible; reduzibel; reduzible}{reducible}{FR3-36}{p.~36. \Go{ref-6}{[6] Dickson, \emph{Equations}}, p.~46; \Go{ref-19}{[19] Netto, tr. Cole}, p.~174}
\TermRow{144}{kongruent; inkongruent}{congruent, incongruent}{FR3-1}{p.~1. \Go{ref-20}{[20] Reid}, p.~30; \Go{ref-14}{[14] Mathews}, p.~15}
\TermRow{145}{Rest}{remainder; residue}{FR3-38}{p.~38. \Go{ref-20}{[20] Reid}, p.~33; \Go{ref-14}{[14] Mathews}, p.~274. Remainder of a division, residue for a modulus.}
\TermRow{146}{Restsystem}{system of residues, complete residue system}{FR3-88}{p.~88. \Go{ref-14}{[14] Mathews}, p.~33; \Go{ref-7}{[7] Dickson~I}, p.~83; \Go{ref-20}{[20] Reid}, p.~33}
\TermRow{147}{Restklasse}{residue class}{FR3-164}{p.~164}
\TermRow{148}{Potenzrest}{power residue}{FR3-112}{p.~112}
\TermRow{149}{gehört zum Exponenten; gehören zum Exponenten; zum Exponenten}{belong to the exponent}{FR3-333}{p.~333. \Go{ref-14}{[14] Mathews}, p.~19 (\emph{appertains to}); \Go{ref-7}{[7] Dickson~I}, p.~18 (\emph{belongs to})}
\TermRow{150}{Reziprozitätsgesetz}{law of reciprocity}{FR3-226}{p.~226. \Go{ref-23}{[23] Smith}, p.~216; \Go{ref-14}{[14] Mathews}, p.~38. The quadratic one is the law of quadratic reciprocity.}
\TermRow{151}{Ergänzungssatz}{supplementary theorem}{FR3-237}{p.~237. The laws for \(-1\), 2 and the units that complete the law of reciprocity.}
\TermRow{152}{absoluter Betrag; absoluter Wert}{absolute value}{FR3-131}{p.~131. \Go{ref-12}{[12] Harkness and Morley}, p.~13}
\TermRow{153}{Teilkörper}{subfield}{FR3-200}{p.~200}
\TermRow{154}{Fundamentalgleichung}{fundamental equation}{FR3-120}{p.~120}
\TermRow{155}{Primteiler}{prime divisor}{FR3-51}{p.~51. \Go{ref-20}{[20] Reid}, p.~228; \Go{ref-14}{[14] Mathews}, p.~20}
\TermRow{156}{quadratische Form}{quadratic form}{FR3-IV}{p.~IV. \Go{ref-14}{[14] Mathews}, p.~58; \Go{ref-23}{[23] Smith}, p.~212}
\TermRow{157}{positive quadratische Form}{positive quadratic form}{FR3-279}{p.~279}
\TermRow{158}{binäre}{binary}{FR3-IV}{p.~IV. \Go{ref-14}{[14] Mathews}, p.~58}
\TermRow{159}{ganzzahlige Substitution; ganzzahlige Substitutionen}{integral substitution}{FR3-191}{p.~191}
\TermRow{160}{Gitterpunkt}{lattice point}{FR3-122}{p.~122}
\TermRow{161}{Zetafunktion; Zetafunktionen}{zeta function}{FR3-506}{p.~506. \Go{ref-24}{[24] Titchmarsh}, p.~21; \Go{ref-26}{[26] Whittaker and Watson}, p.~266}
\TermRow{162}{elliptische Funktion; elliptischen Funktionen}{elliptic function}{FR3-III}{p.~III. \Go{ref-11}{[11] Hancock}, p.~170; \Go{ref-10}{[10] Greenhill}, p.~16}
\TermRow{163}{Teilwert}{division value}{FR3-361}{p.~361. The value of an elliptic function at a fraction of a period.}
\TermRow{164}{eindeutig}{single-valued}{FR3-3}{p.~3. \Go{ref-8}{[8] Forsyth}, p.~22 (\emph{uniform}); \Go{ref-12}{[12] Harkness and Morley}, p.~14 (\emph{one-valued})}
\TermRow{165}{Abbildung}{mapping}{FR3-110}{p.~110}
\TermRow{166}{Riemannsche Fläche}{Riemann surface}{FR3-302}{p.~302. \Go{ref-8}{[8] Forsyth}, p.~337 (\emph{Riemann's surface})}
\TermRow{167}{Kegelschnitt}{conic}{FR3-490}{p.~490. \Go{ref-21}{[21] Salmon, space}, p.~14; \Go{ref-25}{[25] Veblen and Young}, p.~36}
\TermRow{168}{Größe}{quantity; magnitude}{FR3-121}{p.~121. \Go{ref-12}{[12] Harkness and Morley}, p.~17; \Go{ref-9}{[9] Goursat~II}, p.~18}
\TermRow{169}{Reihe}{series; row}{FR3-3}{p.~3}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX, VOLUME III \quad / \quad 2}{Notation}
\noindent Both languages have the letters and signs of the print. This page explains those that have a meaning of their own in this volume or have gone out of use. The links on the right open the page on which a sign is introduced or explained.\par
\Subhead{Conventions of this edition}
\noindent The numbers of the formulas stand on the right. The notes at the foot of the page are numbered through each chapter; in the print they have stars or numbers that begin again on every page. Words and theorems that the print spaces out or sets in italics are in italics here. The print spaces the names in adjectives as well, as in \emph{Galois}sche. A small circle in the original text marks a \Go{misprints}{misprint}.\par
\Subhead{Numbers, ideals and congruences}
\KSym{FR3-2}{p.~2}{\(\mathfrak{R}\)}{The field of rational numbers, today \(\mathbf Q\). The letter does not stand for a ring here.}
\KSym{FR3-3}{p.~3}{\((\mathfrak{R},\ \alpha)\)}{The field that arises when \(\alpha\) is adjoined to \(\mathfrak R\), today \(\mathbf Q(\alpha)\).}
\KSym{FR3-11}{p.~11}{\(D,\ \mathbf{D}\)}{The ordinary \(D\) is the discriminant of a number, of a system of numbers or of a form. The bold \(\mathbf D\) is the fundamental number of the field, its discriminant today. In quadratic fields \(\mathbf D\) is the stem of \(D\) (\Go{en-f-FR3-236}{p.~236}).}
\KSym{FR3-15}{p.~15}{\([\alpha_1, \alpha_2, \cdots, \alpha_m]\)}{The ideal generated by the numbers in the brackets, written with parentheses today. Thus \([p]\) is the principal ideal of \(p\).}
\KSym{FR3-16}{p.~16}{\(\mathfrak{e}\)}{The unit ideal, that is, the system of all integers of the field.}
\KSym{FR3-22}{p.~22}{\([\mathfrak{a},\ \mathfrak{a}']\)}{The greatest common divisor of two ideals. In many books the same brackets now mean the least common multiple.}
\KSym{FR3-25}{p.~25}{\(\mon{\mathfrak{a}}\)}{Read with respect to the modulus \(\mathfrak a\). It also stands without a congruence sign, as when he speaks of numbers incongruent \(\mon{\mathfrak a}\).}
\KSym{FR3-35}{p.~35}{\(\varphi_{\mathfrak{R}}(t)\)}{Euler's function for the rational numbers. The subscript separates it from \(\varphi(\mathfrak a)\), the number of classes prime to the ideal \(\mathfrak a\) (\Go{en-f-FR3-31}{p.~31}).}
\KSym{FR3-41}{p.~41}{\(\operatorname{modd} p,\ M\)}{With respect to a double modulus. Two polynomials are congruent when their difference is a multiple of \(M(x)\) plus \(p\) times a polynomial. The doubled d is the plural.}
\KSym{FR3-52}{p.~52}{\(\chi(m)\)}{The number of primary prime functions of degree \(m\) modulo \(p\). The letter \(\chi\) has other meanings on \Go{en-f-FR3-220}{p.~220}, \Go{en-f-FR3-253}{p.~253}, \Go{en-f-FR3-286}{p.~286}, \Go{en-f-FR3-294}{p.~294} and \Go{en-f-FR3-428}{p.~428}.}
\KSym{FR3-52}{p.~52}{\(J\)}{The index of \(\theta\), a determinant that may be negative. The index in the present sense is its absolute value. From \Go{en-f-FR3-297}{p.~297} on \(J(\omega)\) is the modular function.}
\KSym{FR3-53}{p.~53}{\(\mathfrak{O}\)}{The ring of all polynomials in \(\theta\) with rational integral coefficients, today \(\mathbf Z[\theta]\). It is in general smaller than \(\mathfrak e\). On \Go{en-f-FR3-107}{p.~107} he writes \(\mathfrak O(\theta)\).}
\KSym{FR3-83}{p.~83}{\(\mathfrak{i}_{\mathfrak{a}}\)}{The ideal of all \(\gamma\) for which the trace of \(\gamma\alpha\) is an integer for every \(\alpha\) in \(\mathfrak a\). The reciprocal of \(\mathfrak i_{\mathfrak e}\) is the different \(\mathfrak d\).}
\KSym{FR3-90}{p.~90}{\(\mathfrak{f}_p,\ \mathfrak{f}_{\mathfrak{p}}\)}{The parts of the conductor \(\mathfrak f\) of the ring that belong to a rational prime and to a prime ideal. The second is introduced on \Go{en-f-FR3-92}{p.~92}.}
\KSym{FR3-112}{p.~112}{\(\mathfrak{A}_k,\ \overline{\mathfrak{p}}_k\)}{The image field that belongs to the prime ideal \(\mathfrak p_k\), and the only prime ideal of \(p\) in it. The bar marks what belongs to the image field and does not mean conjugation.}
\KSym{FR3-119}{p.~119}{\(s_k\)}{The supplementary number, by which the exponent of \(\mathfrak p_k\) in the different exceeds \(e_k-1\). It is 0 unless \(p\) divides \(e_k\).}
\KSym{FR3-126}{p.~126}{\(\mathbf{K},\ \mathbf{K}_0,\ \mathbf{K}^{-1}\)}{A class of ideals, the principal class and the inverse class. The bold capital is not a field.}
\Subhead{Relative fields and Galois fields}
\KSym{FR3-157}{p.~157}{\([\mathfrak{a}]_{\mathfrak{K}}\)}{The ideal that \(\mathfrak a\) generates in the larger field \(\mathfrak K\). The ideal \(\mathfrak a\) of the smaller field is its stem.}
\KSym{FR3-159}{p.~159}{\(S_{\mathfrak{k}},\ N_{\mathfrak{k}},\ \mathsf{S},\ \mathsf{N}\)}{With the subscript, trace and norm from \(\mathfrak K\) down to \(\mathfrak k\). The upright \(\mathsf S,\mathsf N\) lead from \(\mathfrak k\) down to the rational field, the slanting \(S,N\) from \(\mathfrak K\) down to it.}
\KSym{FR3-160}{p.~160}{\(\mathfrak{D}(\mathfrak{A},\mathfrak{k})\)}{The intersection of the two systems of numbers in the parentheses. The same letter with a subscript, \(\mathfrak D_{\mathfrak k}\), is the relative different (\Go{en-f-FR3-166}{p.~166}).}
\KSym{FR3-171}{p.~171}{\(\mathfrak{G}_{\varkappa},\ \mathfrak{G}_{\lambda}\)}{The decomposition group and the inertia group. A subscript of \(\mathfrak G\) gives the order of the group. The ramification group is \(\mathfrak G_{\mu}\) (\Go{en-f-FR3-178}{p.~178}).}
\KSym{FR3-178}{p.~178}{\(\mathfrak{R}<\mathfrak{k}_z<\mathfrak{k}_t<\mathfrak{k}_v<\mathfrak{K}\)}{The decomposition field, the inertia field and the ramification field between \(\mathfrak R\) and \(\mathfrak K\). The letters come from \emph{Zerlegung}, \emph{Trägheit}, \emph{Verzweigung}. The sign \(<\) means contained in.}
\KSym{FR3-211}{p.~211}{\((\varepsilon^{\nu},\theta)\)}{The Lagrange solvent \(\theta_0+\varepsilon^{\nu}\theta_1+\varepsilon^{2\nu}\theta_2+\cdots\), today a Lagrange resolvent. For periods of the \(p\)th roots of unity it is a Gauss sum.}
\KSym{FR3-219}{p.~219}{\(\Pi',\ \Pi''\)}{Products over the roots of unity \(\alpha\) with \(\alpha^{r}=-1\) and with \(\alpha^{r}=+1\). They lead to the two factors \(A\) and \(B\) of the class number.}
\Subhead{Quadratic fields and forms}
\KSym{FR3-237}{p.~237}{\((D, m)\)}{The extended Legendre symbol for a discriminant \(D\) and any integer \(m\), today the Kronecker symbol. It is not a greatest common divisor.}
\KSym{FR3-249}{p.~249}{\(\mathfrak{O}_{n},\ \mathfrak{e}_{n}\)}{The \(n\)th ring of the field, today the order of conductor \(n\). Both signs mean the same (\Go{en-f-FR3-250}{p.~250}). A ring ideal in it is written \(\mathfrak a_n\).}
\KSym{FR3-252}{p.~252}{\(\mathfrak{S}^{(n)},\ \mathfrak{\longs}^{(n)}\)}{The quotients of integers prime to \(n\), taken from the whole field and from the \(n\)th ring. Each is a ray, a group under multiplication.}
\KSym{FR3-253}{p.~253}{\(\chi(n)\)}{The product \(n\prod(1-(\mathbf D,p)/p)\) over the primes that divide \(n\). It is the index of the second of the preceding groups in the first.}
\KSym{FR3-255}{p.~255}{\(\nu(n),\ \lambda(n)\)}{The first power of the fundamental unit that lies in the \(n\)th ring has the exponent \(\nu(n)\). Its reciprocal is called \(\lambda\) on \Go{en-f-FR3-256}{p.~256}. In the theory of genera \(\lambda\) counts characters (\Go{en-f-FR3-288}{p.~288}).}
\KSym{FR3-263}{p.~263}{\((a, b, c)\)}{The form \(ax^2+bxy+cy^2\) with discriminant \(b^2-4ac\). Gauss gives the middle coefficient as \(2b\) and uses the determinant \(b^2-ac\) (note on \Go{en-f-FR3-359}{p.~359}).}
\KSym{FR3-266}{p.~266}{``DB''}{Short for domain of discontinuity, today a fundamental domain.}
\KSym{FR3-285}{p.~285}{\(\mathfrak{F},\ \mathfrak{F}_0,\ \mathfrak{F}^{-1}\)}{A class of forms, the principal class and the class of the opposite forms \((a,-b,c)\).}
\KSym{FR3-288}{p.~288}{\(\boldsymbol{X}\)}{The total character of a class, the list of its individual characters \(\chi_1,\ldots,\chi_{\lambda}\). Each of them is \(+1\) or \(-1\). The capital is a Greek chi.}
\Subhead{Modular groups and class invariants}
\KSym{FR3-293}{p.~293}{\(\mathfrak{H}_{(s)}\)}{The principal congruence group of level \(s\), today \(\Gamma(s)\).}
\KSym{FR3-298}{p.~298}{\(\psi(s)\)}{The index of the transformation group in the modular group, \(s\prod(1+1/p)\). The number \(\chi(s)\) of \Go{en-f-FR3-295}{p.~295} counts residue pairs prime to \(s\), and \(\Phi(s)\) on \Go{en-f-FR3-300}{p.~300} is the sum of the divisors of \(s\).}
\KSym{FR3-305}{p.~305}{\(\mathfrak{T},\ \mathfrak{T}',\ \mathbf{T},\ \mathbf{T}'\)}{The transformation groups given by \(\gamma\equiv0\) and \(\beta\equiv0\pmod s\), today \(\Gamma_0(s)\) and \(\Gamma^0(s)\). The bold letters are their polygons. From \Go{en-f-FR3-391}{p.~391} on the second kind mostly loses its prime.}
\KSym{FR3-305}{p.~305}{\(W,\ W',\ \mathfrak{C},\ \mathfrak{C}'\)}{The substitutions \(-1/(s\omega)\) and \(-s/\omega\), and the groups that arise when they are adjoined to \(\mathfrak T\) and \(\mathfrak T'\). These class groups are not groups of classes of ideals. A bar over a group means that the reflection \(\overline U\) has been added (\Go{en-f-FR3-306}{p.~306}).}
\KSym{FR3-313}{p.~313}{\(p_t(s),\ p_k(s)\)}{The genus of the transformation polygon and of the class polygon. The letters come from \emph{Transformation} and \emph{Klasse}.}
\KSym{FR3-317}{p.~317}{\(q=e^{\pi i\omega}\)}{Jacobi's variable, the square root of the \(q\) in general use for modular functions today. Hence \(j(\omega)\) begins with \(q^{-2}\).}
\KSym{FR3-317}{p.~317}{\(j(\omega),\ J(\omega)\)}{The invariant of the modular group in two normalizations, \(j=12^3J\). The function \(J\) takes the values 0 and 1 at \(\varrho\) and \(i\).}
\KSym{FR3-330}{p.~330}{\(H_D(j)=0\)}{The class equation of discriminant \(D\). Its left side is now called the Hilbert class polynomial, or ring class polynomial when \(D\) is not fundamental.}
\KSym{FR3-339}{p.~339}{\(\Delta(\omega_1, \omega_2)\)}{The discriminant of the elliptic functions with these periods, a modular form of dimension \(-12\). The discriminant of the transformation equation is \(\Delta_p(j)\), that of the class equation \(\Delta\) alone (\Go{en-f-FR3-351}{p.~351}).}
\KSym{FR3-391}{p.~391}{\(\tau(\omega),\ \sigma(\omega)\)}{The functions with which the invariants are calculated for each degree \(s\). They are chosen anew every time. A subscript, as in \(\tau_5\), names the degree when several occur together.}
\KSym{FR3-437}{p.~437}{\((\omega, d\omega)\)}{The differential expression \(\omega_1d\omega_2-\omega_2d\omega_1\), equal to \(-\omega_2^2\,d\omega\). Division by it turns the differential of a modular function into a modular form of dimension \(-2\).}
\KSym{FR3-445}{p.~445}{\(\Delta_2,\ \Delta_7,\ \Delta_{14}\)}{The form \(\Delta\) with the first period divided by the subscript, so that \(\Delta_7=\Delta(\omega_1/7,\omega_2)\). On \Go{en-f-FR3-498}{p.~498} eight such forms occur together.}

\clearpage\Drop{misprints}{0}{Misprints}
\Banner{EDITORIAL APPENDIX, VOLUME III \quad / \quad 3}{Misprints}
\noindent The original text keeps the misprints of the print. A small circle marks the place and leads to this list, and the page number leads back. The wrong part stands in color, and beside it the reading. The translation has the right reading at once. ``Uncertain'' means that something is wrong, but that the reading is only the likeliest one. The spelling of the time is no misprint.\par
\noindent AI models found these places. The two that read the pages and the one that translated them noted what looked wrong to them, and another worked out every note at the page and in the calculation. Among the notes it received stood 39 that a program had invented; it rejected all of them. No mathematician has checked the list so far.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.095\linewidth][l]{Page}\makebox[.31\linewidth][l]{Print}\makebox[.30\linewidth][l]{Read}\hfill\makebox[.28\linewidth][l]{Note}}\par\smallskip\Rule

\Mis{1}{or-f-FR3-8}{p.~8}{\((\alpha''\Hl{+}\beta'')\)}{\((\alpha''\Hl{\pm}\beta'')\)}{as in (2) and in \((\alpha'\pm\beta')\) just before}
\Mis{2}{or-f-FR3-11}{p.~11}{\(\alpha=c_1\alpha_1+c_2\alpha_2+\cdots c_n\alpha_n\)}{\(\alpha=c_1\alpha_1+c_2\alpha_2+\cdots\Hl{+} c_n\alpha_n\)}{a plus sign is missing}
\Mis{3}{or-f-FR3-13}{p.~13}{\(\mathfrak{K}\) \Hl{konjungierte} Körper \((\mathfrak{R}, -i\sqrt{5})\)}{\(\mathfrak{K}\) \Hl{konjugierte} Körper \((\mathfrak{R}, -i\sqrt{5})\)}{}
\Mis{4}{or-f-FR3-17}{p.~17}{\(e_0c_0+e_1c_1+\cdots e_mc_m\)}{\(e_0c_0+e_1c_1+\cdots\Hl{+} e_mc_m\)}{a plus sign is missing}
\Mis{5}{or-f-FR3-18}{p.~18}{Satz von § \Hl{9} liefert \(\mathfrak{a}=\mathfrak{b}\cdot\mathfrak{c}\), wie}{Satz von § \Hl{10} liefert \(\mathfrak{a}=\mathfrak{b}\cdot\mathfrak{c}\), wie}{the theorem on cancelling a factor closes § 10 (pp.~\Go{en-f-FR3-17}{17}--\Go{en-f-FR3-18}{18}); rightly cited on p.~\Go{en-f-FR3-20}{20}}
\Mis{6}{or-f-FR3-19}{p.~19}{\(\mathfrak{a}\cdot\mathfrak{c}=\Hl{(c)}\)}{\(\mathfrak{a}\cdot\mathfrak{c}=\Hl{[c]}\)}{principal ideals are written with square brackets, as on p.~\Go{en-f-FR3-17}{17}}
\Mis{7}{or-f-FR3-25}{p.~25}{\((\Hl{e}-e_1')\beta_1+(e_2-e_2'\)}{\((\Hl{e_1}-e_1')\beta_1+(e_2-e_2'\)}{}
\MisW{8}{or-f-FR3-26}{p.~26}{unter den \Hl{\(n\)} Zahlen \(\varkappa_1+1\), \(\varkappa_2+1\),}{unter den \Hl{\(N\)} Zahlen \(\varkappa_1+1\), \(\varkappa_2+1\),}{printed \(n\); there are \(N=N(\mathfrak{a})\) numbers, and \(n\) is the degree of the field}
\MisW{9}{or-f-FR3-26}{p.~26}{diese letzten \Hl{\(n\)} Zahlen ein Repräsentantensystem}{diese letzten \Hl{\(N\)} Zahlen ein Repräsentantensystem}{printed \(n\); there are \(N=N(\mathfrak{a})\) numbers}
\Mis{10}{or-f-FR3-27}{p.~27}{\(\alpha=c_1\Hl{\gamma_2}+c_2\gamma_2+\cdots+c_n\gamma_n\)}{\(\alpha=c_1\Hl{\gamma_1}+c_2\gamma_2+\cdots+c_n\gamma_n\)}{}
\Mis{11}{or-f-FR3-32}{p.~32}{\(\varphi(\Hl{t})\)}{\(\varphi(\Hl{\mathfrak{t}})\)}{printed with an italic \(t\); the ideal \(\mathfrak{t}\) of the next formula is meant}
\Mis{12}{or-f-FR3-32}{p.~32}{\(\displaystyle \sum\varphi(\Hl{t})=N(\mathfrak{a})\)}{\(\displaystyle \sum\varphi(\Hl{\mathfrak{t}})=N(\mathfrak{a})\)}{printed with an italic \(t\); the sum runs over the ideals \(\mathfrak{t}\) dividing \(\mathfrak{a}\)}
\MisW{13}{or-f-FR3-34}{p.~34}{Zahlklassen \Hl{\(\mon{p}\)} angehören, womit}{Zahlklassen \Hl{\(\mon{\mathfrak{p}}\)} angehören, womit}{the modulus is the prime ideal, as in (2) and (3)}
\Mis{14}{or-f-FR3-34}{p.~34}{\((\Hl{\varphi^{(\mathfrak{a})}}+1)\)}{\((\Hl{\varphi(\mathfrak{a})}+1)\)}{the number \(\varphi(\mathfrak{a})\) is meant, not an exponent}
\Mis{15}{or-f-FR3-38}{p.~38}{\(\Hl{q}\cdot f_2\)}{\(\Hl{q_1}\cdot f_2\)}{from the first congruence (4)}
\MisW{16}{or-f-FR3-41}{p.~41}{auch \Hl{\(\mon{p,\ M}\)} inkongruent; denn}{auch \Hl{\(\operatorname{modd} p,\ M\)} inkongruent; denn}{double modulus, “modd” everywhere else}
\Mis{17}{or-f-FR3-42}{p.~42}{\(\operatorname{modd} p,\ \Hl{M}\)}{\(\operatorname{modd} p,\ \Hl{M_0}\)}{(8) has the modulus \(M_0\), and by (9) its solution is unique only for this modulus; the index 0 seems to have fallen out}
\MisW{18}{or-f-FR3-45}{p.~45}{inkongruenten \Hl{Zahlklassen} hat}{inkongruenten \Hl{Funktionenklassen} hat}{the classes modd \(p\), \(M\) are classes of functions, so three lines before}
\Mis{19}{or-f-FR3-46}{p.~46}{\Hl{dergestalt}, wo \(m\) der Grad von}{\Hl{dargestellt}, wo \(m\) der Grad von}{“so ist die Anzahl durch (8) dargestellt”}
\Mis{20}{or-f-FR3-46}{p.~46}{Teiler \(t\) \Hl{per} Zahl \(m\) enthalte}{Teiler \(t\) \Hl{der} Zahl \(m\) enthalte}{}
\Mis{21}{or-f-FR3-47}{p.~47}{mit \Hl{negativen} Vorzeichen auf,}{mit \Hl{negativem} Vorzeichen auf,}{}
\Mis{22}{or-f-FR3-47}{p.~47}{Herstellung aller \Hl{Teile} \(t\) von}{Herstellung aller \Hl{Teiler} \(t\) von}{}
\MisW{23}{or-f-FR3-51}{p.~51}{\(\operatorname{modd} p,\ P\) zur Zahl \Hl{\(1\)} gehört; denn es}{\(\operatorname{modd} p,\ P\) zur Zahl \Hl{\(t\)} gehört; denn es}{by (3) and the lines after it, \(t\) is the smallest exponent that returns \(x\)}
\Mis{24}{or-f-FR3-53}{p.~53}{\(b_0+b_1\theta+b_{\Hl{1}}\theta^2+\cdots+b_{n-1}\)}{\(b_0+b_1\theta+b_{\Hl{2}}\theta^2+\cdots+b_{n-1}\)}{coefficients \(b_0, b_1, b_2, \ldots\); so in (6) on p.~\Go{en-f-FR3-70}{70}}
\Mis{25}{or-f-FR3-55}{p.~55}{Nach \Hl{(8), S. 54} folgt:}{Nach \Hl{(3) und (4)} folgt:}{\emph{Uncertain.} (8) p.~\Go{en-f-FR3-54}{54} concerns the moduli \(p\) and \(p, F\); here \(\mathfrak{p}\) and \(p, P\) are needed, as in (3), (4). Perhaps only the source is meant.}
\Mis{26}{or-f-FR3-62}{p.~62}{\(p\) in der \Hl{höhsten} Potenz \(p^{\varrho}\) als}{\(p\) in der \Hl{höchsten} Potenz \(p^{\varrho}\) als}{}
\Mis{27}{or-f-FR3-65}{p.~65}{\(\Hl{\overline{f}_2^{(\nu)}(x)}\)}{\(\Hl{D\left(\overline{f}_2^{(\nu)}(x)\right)}\)}{the discriminant is meant: by (26) it is congruent to \(D(f_2f_3\cdots f_{\lambda})\); the primary function itself is not divisible by \(p\)}
\Mis{28}{or-f-FR3-66}{p.~66}{Man setzt im Anschluß an (\Hl{2}):}{Man setzt im Anschluß an (\Hl{4}):}{by (4) the difference is divisible by \(p^{\nu-1}\); in the same proof on p.~\Go{en-f-FR3-63}{63} the matching (8) is cited}
\MisW{29}{or-f-FR3-66}{p.~66}{und also wegen (\Hl{3}) auch mit der Kongruenz:}{und also wegen (\Hl{5}) auch mit der Kongruenz:}{(5) concerns the functions with the index \(\nu-1\) that are replaced here; (3) is only proved on p.~\Go{en-f-FR3-67}{67}}
\Mis{30}{or-f-FR3-66}{p.~66}{\(\Hl{g_2(x)}\)}{\(\Hl{g_2'(x)}\)}{belongs to \(g_1'(x)\) in the sentence before}
\MisW{31}{or-f-FR3-68}{p.~68}{primären \Hl{Funktionen} \(f(x)\mon{p^{\delta+1}}\)}{primären \Hl{Funktion} \(f(x)\mon{p^{\delta+1}}\)}{only one function \(f(x)\) is decomposed}
\Mis{32}{or-f-FR3-71}{p.~71}{\((e\Hl{\varrho^{kl}})^{\text{ter}}\)}{\((e\Hl{\varrho_{kl}})^{\text{ter}}\)}{so in (6) and (7)}
\Mis{33}{or-f-FR3-72}{p.~72}{das Produkt \Hl{alle} \(\lambda\) Ringzahlen}{das Produkt \Hl{aller} \(\lambda\) Ringzahlen}{}
\Mis{34}{or-f-FR3-78}{p.~78}{\((\operatorname{modd} p^{\varkappa-\iota}, f_i(x)\)}{\((\operatorname{modd} p^{\varkappa-\iota}, f_i(x)\Hl{)}\)}{closing bracket missing}
\Mis{35}{or-f-FR3-85}{p.~85}{\(\displaystyle \gamma_n)=\frac{1}{|D(\alpha_1, \alpha_2, \ldots, \alpha_n)|}\)}{\(\displaystyle \gamma_n)\Hl{|}=\frac{1}{|D(\alpha_1, \alpha_2, \ldots, \alpha_n)|}\)}{second stroke of the absolute value missing; see (10)}
\Mis{36}{or-f-FR3-88}{p.~88}{\(+\gamma_1\zeta+\cdots+\gamma_l\zeta^{l} \quad \mon{\mathfrak{p}^{l+1}})\)}{\(+\gamma_1\zeta+\cdots+\gamma_l\zeta^{l} \quad \Hl{(}\mon{\mathfrak{p}^{l+1}})\)}{opening bracket missing}
\Mis{37}{or-f-FR3-89}{p.~89}{nachgewiesen, \Hl{daß} nicht durch}{nachgewiesen, \Hl{das} nicht durch}{relative pronoun}
\Mis{38}{or-f-FR3-89}{p.~89}{\((\theta))|=|D(\theta)|=J^{2}\cdot\Hl{\mathbf{D}}\)}{\((\theta))|=|D(\theta)|=J^{2}\cdot\Hl{|\mathbf{D}|}\)}{\(\mathbf{D}\) can be negative; the next formula has \(|\mathbf{D}|\)}
\Mis{39}{or-f-FR3-90}{p.~90}{Zahl \Hl{auf} \(\mathfrak{f}\) selbstverständlich}{Zahl \Hl{aus} \(\mathfrak{f}\) selbstverständlich}{a number of the ideal is meant}
\Mis{40}{or-f-FR3-91}{p.~91}{\(F_{p_1,p_2,\ldots}(\theta)+p_1^{\iota_1}p_2^{\iota_2}\cdots\Hl{\eta_1}\)}{\(F_{p_1,p_2,\ldots}(\theta)+p_1^{\iota_1}p_2^{\iota_2}\cdots\Hl{\eta}\)}{The text goes on with \(J\eta\); \(\eta_1\) already belongs to the first step.}
\MisW{41}{or-f-FR3-91}{p.~91}{Wir können dann \Hl{noch} S. 33 eine ganze}{Wir können dann \Hl{nach} S. 33 eine ganze}{so on p.~\Go{en-f-FR3-87}{87}}
\Mis{42}{or-f-FR3-93}{p.~93}{\(\mon{\Hl{p^{r+1}}}\)}{\(\mon{\Hl{\mathfrak{p}^{r+1}}}\)}{the classes are counted modulo \(\mathfrak{p}^{r+1}\) throughout}
\Mis{43}{or-f-FR3-96}{p.~96}{\(\displaystyle n=\sum_{k=1}^{\Hl{n}}e_kg_k\)}{\(\displaystyle n=\sum_{k=1}^{\Hl{\lambda}}e_kg_k\)}{there are \(\lambda\) prime ideals in (18)}
\Mis{44}{or-f-FR3-98}{p.~98}{\(\mathfrak{f}_{\mathfrak{p}_k}\mon{\mathfrak{p}_k^{\tau_k+\Hl{\iota_k}}}\)}{\(\mathfrak{f}_{\mathfrak{p}_k}\mon{\mathfrak{p}_k^{\tau_k+\Hl{e_k}}}\)}{The page prints \(\iota_k\); the next line has \(\mathfrak{p}_k^{\tau_k+e_k}\).}
\MisW{45}{or-f-FR3-99}{p.~99}{an \Hl{(11) S. 92} angeschlossenen Satze}{an \Hl{(4) S. 90} angeschlossenen Satze}{\emph{Uncertain.} The theorem at (11) concerns \(\mathfrak{f}_{\mathfrak{p}}\) for a prime ideal; the one on \(\mathfrak{f}_p\) stands at (4), but before the formula.}
\MisW{46}{or-f-FR3-100}{p.~100}{\Hl{durch eines der \(\lambda\) Ideale \(\frac{\mathfrak{a}}{\mathfrak{p}_k}\) teilbar sein}}{\Hl{in einem der \(\lambda\) Ideale \(\frac{\mathfrak{a}}{\mathfrak{p}_k}\) aufgehen}}{\(\mathfrak{f}_p\) divides \(\mathfrak{a}\) but none of the \(\frac{\mathfrak{a}}{\mathfrak{p}_k}\); by the result \(\mathfrak{f}_p=\mathfrak{a}\) it is divisible by each of them}
\Mis{47}{or-f-FR3-100}{p.~100}{\(\Hl{f_p}=\mathfrak{p}_1^{\gamma_1+\tau_1}\cdot\mathfrak{p}_2^{\gamma_2+\tau_2}\)}{\(\Hl{\mathfrak{f}_p}=\mathfrak{p}_1^{\gamma_1+\tau_1}\cdot\mathfrak{p}_2^{\gamma_2+\tau_2}\)}{so in (9)}
\Mis{48}{or-f-FR3-101}{p.~101}{\(\theta^{p^{g}}-\theta\equiv P(\theta)Q(\theta)\Hl{\equiv 0} \pmod{p}\)}{\(\theta^{p^{g}}-\theta\equiv P(\theta)Q(\theta) \pmod{p}\)}{\emph{Uncertain.} False modulo \(p\): \(p=2\), \(g=1\), \(\theta=i\) gives \(\theta^2-\theta=-1-i\). Or the modulus \(\mathfrak{p}\) was meant.}
\Mis{49}{or-f-FR3-104}{p.~104}{\(\displaystyle \sum_{\Hl{l>o,\,m}} c_{lm}\theta^l P(\theta)^{m-1}\)}{\(\displaystyle \sum_{\Hl{l,\,m>0}} c_{lm}\theta^l P(\theta)^{m-1}\)}{the terms with \(m=0\) have dropped out; \(l\) runs from 0}
\Mis{50}{or-f-FR3-104}{p.~104}{\((\theta)^{m-1}\equiv 0 \quad \mon{\mathfrak{p}_k^{e_k-1}})\)}{\((\theta)^{m-1}\equiv 0 \quad \Hl{(}\mon{\mathfrak{p}_k^{e_k-1}})\)}{opening bracket missing}
\Mis{51}{or-f-FR3-104}{p.~104}{\(\displaystyle \sum_{l,\,m} C_{lm}\theta^l P(\theta)^m \pmod{\Hl{\mathfrak{p}^{\nu}}}\)}{\(\displaystyle \sum_{l,\,m} C_{lm}\theta^l P(\theta)^m \pmod{\Hl{\mathfrak{p}_k^{\nu}}}\)}{so in the line before; since p.~\Go{en-f-FR3-102}{102} the ideal is called \(\mathfrak{p}_k\)}
\Mis{52}{or-f-FR3-104}{p.~104}{\(\mon{\Hl{\mathfrak{p}^{\nu}}}\)}{\(\mon{\Hl{\mathfrak{p}_k^{\nu}}}\)}{as in the note on (16)}
\Mis{53}{or-f-FR3-104}{p.~104}{auch durch \Hl{\(\mathfrak{p}^2\)} teilbar sein darf.}{auch durch \Hl{\(\mathfrak{p}_k^2\)} teilbar sein darf.}{so in (18)}
\Mis{54}{or-f-FR3-106}{p.~106}{\((x)\not\equiv 0\ (\operatorname{modd} p, \Hl{P})\)}{\((x)\not\equiv 0\ (\operatorname{modd} p, \Hl{P_k})\)}{the prime function in (24) is \(P_k(x)\); so in (27), p.~\Go{en-f-FR3-107}{107}}
\Mis{55}{or-f-FR3-109}{p.~109}{\(\Hl{D}=-503\)}{\(\Hl{\mathbf{D}}=-503\)}{the fundamental number has the heavy letter, as above on the page}
\MisW{56}{or-f-FR3-110}{p.~110}{hat. Aus (\Hl{28}) folgt nämlich \(\theta^2\equiv\theta\),}{hat. Aus (\Hl{32}) folgt nämlich \(\theta^2\equiv\theta\),}{the equations for \(\theta^2\) and \(\eta^2\) are (32), p.~\Go{en-f-FR3-109}{109}}
\Mis{57}{or-f-FR3-110}{p.~110}{\(\mon{\Hl{\mathrm{p}^{\nu}}}\)}{\(\mon{\Hl{p^{\nu}}}\)}{the rational prime, printed upright here}
\Mis{58}{or-f-FR3-111}{p.~111}{\(p^{-q}G(\Hl{x})\)}{\(p^{-q}G(\Hl{\theta})\)}{divisibility by \(\mathfrak{p}_k^r\) concerns the number \(G(\theta)\), not the function}
\Mis{59}{or-f-FR3-113}{p.~113}{\(\overline{\mathfrak{f}}_{\Hl{\mathfrak{p}}}=\overline{\mathfrak{e}}\)}{\(\overline{\mathfrak{f}}_{\Hl{p}}=\overline{\mathfrak{e}}\)}{\emph{Uncertain.} The index has neither bar nor \(k\); \(\overline{\mathfrak{f}}_p\) as further down the page, or \(\overline{\mathfrak{f}}_{\overline{\mathfrak{p}}_k}\); both are equal to \(\overline{\mathfrak{e}}\)}
\MisW{60}{or-f-FR3-113}{p.~113}{ist. Wegen \Hl{(2)} entnehmen wir aus}{ist. Wegen \Hl{(10)} entnehmen wir aus}{\emph{Uncertain.} (2) concerns \(\theta\) and \(\mathfrak{p}_k\); for \(\overline{\theta}\) one has \(f_k(\overline{\theta})=0\) from (10) p.~\Go{en-f-FR3-112}{112}. Or he means the congruence corresponding to (2).}
\Mis{61}{or-f-FR3-114}{p.~114}{\(\Hl{(\alpha_1+\alpha_2)}\)}{\(\Hl{(\overline{\alpha}_1+\overline{\alpha}_2)}\)}{the sum of the assigned numbers of \(\mathfrak{A}_k\)}
\Mis{62}{or-f-FR3-116}{p.~116}{\(N(\mathfrak{d})=\Hl{\mathbf{D}}\)}{\(N(\mathfrak{d})=\Hl{\lvert\mathbf{D}\rvert}\)}{so in (11), p.~\Go{en-f-FR3-85}{85}; \(\mathbf{D}\) can be negative}
\Mis{63}{or-f-FR3-116}{p.~116}{\(F'(\alpha)=\Hl{\mathbf{D}}\cdot\mathfrak{f}(\alpha)\)}{\(F'(\alpha)=\Hl{\mathfrak{d}}\cdot\mathfrak{f}(\alpha)\)}{the different, not the fundamental number: (6), p.~\Go{en-f-FR3-86}{86}}
\Mis{64}{or-f-FR3-116}{p.~116}{\(\overline{F}_k'(\overline{\alpha})=\Hl{\overline{\mathbf{D}}_k}\cdot\overline{\mathfrak{f}}(\overline{\alpha})\)}{\(\overline{F}_k'(\overline{\alpha})=\Hl{\overline{\mathfrak{d}}_k}\cdot\overline{\mathfrak{f}}(\overline{\alpha})\)}{the different of \(\mathfrak{A}_k\), not its fundamental number: (6), p.~\Go{en-f-FR3-86}{86}}
\Mis{65}{or-f-FR3-116}{p.~116}{den Zahlen \Hl{\(x\)}, \(\theta\alpha\), \(\cdots\), \(\theta^{n_k-1}\alpha\)}{den Zahlen \Hl{\(\alpha\)}, \(\theta\alpha\), \(\cdots\), \(\theta^{n_k-1}\alpha\)}{it corresponds to \(\overline{\alpha}\); see (7), p.~\Go{en-f-FR3-111}{111}}
\Mis{66}{or-f-FR3-116}{p.~116}{\(\Hl{\Phi^k}(x)\)}{\(\Hl{\Phi_k}(x)\)}{index, not exponent: (8), p.~\Go{en-f-FR3-112}{112}}
\MisW{67}{or-f-FR3-116}{p.~116}{wir, wie damals \Hl{aus} (9) S. 112, jetzt}{wir, wie damals \Hl{auf} (9) S. 112, jetzt}{\emph{Uncertain.} (9) was the conclusion reached on p.~\Go{en-f-FR3-112}{112}, not its source; perhaps another formula number was meant}
\MisW{68}{or-f-FR3-117}{p.~117}{ff. die \Hl{höchste} in den Diskriminanten}{ff. die \Hl{höchsten} in den Diskriminanten}{plural: aufgehenden Potenzen}
\Mis{69}{or-f-FR3-117}{p.~117}{\(F(\Hl{\alpha})\)}{\(F(\Hl{x})\)}{\(F(\alpha)\) is \(0\); the function is \(F(x)\), p.~\Go{en-f-FR3-111}{111}}
\Mis{70}{or-f-FR3-117}{p.~117}{höchste Potenz von \Hl{\(\mathfrak{p}\)} in der Zahl}{höchste Potenz von \Hl{\(\mathfrak{p}_k\)} in der Zahl}{the power \(\mathfrak{p}_k^{\gamma_{kl}}\) just named}
\Mis{71}{or-f-FR3-118}{p.~118}{Zahl \(\alpha\) \Hl{aufgehende} Potenz von}{Zahl \(\alpha\) \Hl{aufgehenden} Potenz von}{genitive: der höchsten aufgehenden Potenz}
\Mis{72}{or-f-FR3-119}{p.~119}{\(\Hl{T_k}(x)\)}{\(\Hl{T_{\mu}}(x)\)}{the functions in (19) have the index \(\mu\)}
\Mis{73}{or-f-FR3-121}{p.~121}{\(\Hl{cp^{t_k-1}}\)}{\(\Hl{cp^{t_k}-1}\)}{differentiation lowers the exponent \(cp^{t_k}\) by one; so in (25)}
\Mis{74}{or-f-FR3-122}{p.~122}{\(\Hl{b_1\cdot b_2, \cdots, b_n}\geqq|D|\)}{\(\Hl{b_1\cdot b_2\cdots b_n}\geqq|D|\)}{a product is meant, as in (4)}
\Mis{75}{or-f-FR3-124}{p.~124}{„Punktgitter“ im \Hl{\(R_n\)}; der einzelne}{„Punktgitter“ im \Hl{\(\mathbf{R}_n\)}; der einzelne}{the space has the heavy letter, as on p.~\Go{en-f-FR3-123}{123}}
\MisW{76}{or-f-FR3-125}{p.~125}{bestimmten Teil des \Hl{\(\mathfrak{R}_n\)} nennen wir unter}{bestimmten Teil des \Hl{\(\mathbf{R}_n\)} nennen wir unter}{the space of \(n\) dimensions of p.~\Go{en-f-FR3-123}{123}; \(\mathfrak{R}\) is the rational field}
\Mis{77}{or-f-FR3-126}{p.~126}{Bedingungen \Hl{(15) und (14)} ohne}{Bedingungen \Hl{(14) aus (15)} ohne}{For \(k\leqq r\) one has \(F_k'=F_k\), \(b_k'=b_k\), so (15) is there the same as (14), which is to be proved.}
\Mis{78}{or-f-FR3-130}{p.~130}{\(N(\mathfrak{a})<\Hl{|\mathbf{D}|}\)}{\(N(\mathfrak{a})<\Hl{|\sqrt{\mathbf{D}}|}\)}{The sharper form of (7), p.~\Go{en-f-FR3-128}{128}, where \(|\sqrt{\mathbf{D}}|\) stands.}
\Mis{79}{or-f-FR3-141}{p.~141}{Reihe \Hl{\(1\), \(2\), \(3\)}, \(\cdots\), \((m-1)\)}{Reihe \Hl{\(0\), \(1\), \(2\)}, \(\cdots\), \((m-1)\)}{The exponent \(0\) is needed, for example for \(\zeta=1\); so on p.~\Go{en-f-FR3-144}{144}.}
\Mis{80}{or-f-FR3-142}{p.~142}{den Gleichungen \Hl{(15)} in den \(\overline{\eta}_1\),}{den Gleichungen \Hl{(16)} in den \(\overline{\eta}_1\),}{(15) defines the regulator; the units are expressed in (16).}
\Mis{81}{or-f-FR3-144}{p.~144}{durch \(\beta^{(1)}=\beta\), \Hl{\(\beta^{2}\)}, \(\cdots\), \(\beta^{(n)}\)}{durch \(\beta^{(1)}=\beta\), \Hl{\(\beta^{(2)}\)}, \(\cdots\), \(\beta^{(n)}\)}{The second conjugate is meant, not the square.}
\MisW{82}{or-f-FR3-145}{p.~145}{Lösungssystem von \Hl{\(n\)} endlichen reellen}{Lösungssystem von \Hl{\(t\)} endlichen reellen}{(4) has the \(t\) unknowns \(c_1\), \(\cdots\), \(c_t\).}
\Mis{83}{or-f-FR3-145}{p.~145}{\(c_2\), \(\cdots\), \Hl{\(c_n\)}. Mit diesen \(c_1\),}{\(c_2\), \(\cdots\), \Hl{\(c_t\)}. Mit diesen \(c_1\),}{(4) has the \(t\) unknowns \(c_1\), \(\cdots\), \(c_t\).}
\Mis{84}{or-f-FR3-145}{p.~145}{\(c_2\), \(\cdots\), \Hl{\(c_n\)} bestehen dann,}{\(c_2\), \(\cdots\), \Hl{\(c_t\)} bestehen dann,}{(4) has the \(t\) unknowns \(c_1\), \(\cdots\), \(c_t\).}
\Mis{85}{or-f-FR3-145}{p.~145}{\(c_2\), \(\cdots\), \Hl{\(c_n\)} zuordneten, wollen}{\(c_2\), \(\cdots\), \Hl{\(c_t\)} zuordneten, wollen}{(4) has the \(t\) unknowns \(c_1\), \(\cdots\), \(c_t\).}
\Mis{86}{or-f-FR3-145}{p.~145}{\(c_2\), \(\cdots\), \Hl{\(c_n\)} den Intervallen}{\(c_2\), \(\cdots\), \Hl{\(c_t\)} den Intervallen}{The intervals (6) are given for \(c_1\), \(\cdots\), \(c_t\).}
\Mis{87}{or-f-FR3-145}{p.~145}{rationalen \Hl{\(\overline{x}_1\), \(\overline{x}_2\), \(\cdots\), \(\overline{x}_n\)} sind.}{rationalen \Hl{\(x_1\), \(x_2\), \(\cdots\), \(x_n\)} sind.}{By (15) the integers are the \(x_k\); the \(\overline{x}_k\) are the quotients.}
\Mis{88}{or-f-FR3-146}{p.~146}{der Bereich \Hl{\(\mathbf{B}\)}. Um diesen direkt}{der Bereich \Hl{\(\overline{\mathbf{B}}\)}. Um diesen direkt}{\emph{Uncertain.} The same region is called \(\mathbf{B}\) here, twice below and on p.~\Go{en-f-FR3-147}{147}, but \(\overline{\mathbf{B}}\) just before (20) and in it; which was intended is uncertain.}
\Mis{89}{or-f-FR3-146}{p.~146}{\(\overline{\alpha}^{(r)}=\Hl{z^{r}},\overline{\alpha}^{(r+1)}=z_{r+1}\)}{\(\overline{\alpha}^{(r)}=\Hl{z_r},\overline{\alpha}^{(r+1)}=z_{r+1}\)}{An index, not an exponent.}
\Mis{90}{or-f-FR3-146}{p.~146}{\((\overline{\alpha}^{(1)},\overline{\alpha}^{(2)},\cdots,\overline{\alpha}^{(n)}\)}{\((\overline{\alpha}^{(1)},\overline{\alpha}^{(2)},\cdots,\overline{\alpha}^{(n)}\Hl{)}\)}{The closing bracket is missing.}
\Mis{91}{or-f-FR3-147}{p.~147}{die \Hl{Funktionalteterminante} die}{die \Hl{Funktionaldeterminante} die}{}
\Mis{92}{or-f-FR3-148}{p.~148}{den \(y_{r+1}\), \(\cdots\), \Hl{\(y_t\)} aber nur auf}{den \(y_{r+1}\), \(\cdots\), \Hl{\(y_{t+1}\)} aber nur auf}{Also \(y_{t+1}=\varrho_s^2\) takes only positive values.}
\MisW{93}{or-f-FR3-149}{p.~149}{liefern, der für \Hl{\(\lim=\infty\)} die Grenze \(1\)}{liefern, der für \Hl{\(\lim w=\infty\)} die Grenze \(1\)}{The variable \(w\) is missing.}
\Mis{94}{or-f-FR3-152}{p.~152}{\(\displaystyle \left|\sum_{n=l}^{l+k}\frac{a_n}{\Hl{n_s}}\right|<\frac{2C}{l^{s-\sigma}}\)}{\(\displaystyle \left|\sum_{n=l}^{l+k}\frac{a_n}{\Hl{n^{s}}}\right|<\frac{2C}{l^{s-\sigma}}\)}{An exponent, not an index, as in (14).}
\Mis{95}{or-f-FR3-152}{p.~152}{\(\displaystyle \left|\sum_{n=l}^{l+k}\frac{a_n}{\Hl{n_s}}\right|<\frac{2C}{l^{s-\sigma}}\)}{\(\displaystyle \left|\sum_{n=l}^{l+k}\frac{a_n}{\Hl{n^{s}}}\right|<\frac{2C}{l^{s-\sigma}}\)}{An exponent, not an index, as in (14).}
\Mis{96}{or-f-FR3-158}{p.~158}{\(\gamma u^{g+g'}\cdot v^{h+\Hl{h}}\cdots\)}{\(\gamma u^{g+g'}\cdot v^{h+\Hl{h'}}\cdots\)}{product of \(\alpha u^gv^h\cdots\) and \(\beta u^{g'}v^{h'}\cdots\)}
\MisW{97}{or-f-FR3-159}{p.~159}{im Sinne von \Hl{Sinne }I, 363 ein System}{im Sinne von I, 363 ein System}{the word is printed twice}
\Mis{98}{or-f-FR3-164}{p.~164}{Primideal \(\mathfrak{p}\) von \Hl{\(\mathfrak{K}\)}, in dem \(\mathfrak{P}\)}{Primideal \(\mathfrak{p}\) von \Hl{\(\mathfrak{k}\)}, in dem \(\mathfrak{P}\)}{\(\mathfrak{p}\) is an ideal of \(\mathfrak{k}\), by (6) and (8)}
\MisW{99}{or-f-FR3-175}{p.~175}{überhaupt für alle \Hl{ganze} Zahlen von \(\mathfrak{K}\)}{überhaupt für alle \Hl{ganzen} Zahlen von \(\mathfrak{K}\)}{so on p.~\Go{en-f-FR3-174}{174}}
\MisW{100}{or-f-FR3-177}{p.~177}{dem \Hl{Verzweigungskörper} \(\mathfrak{k}\) stammendes}{dem \Hl{Zerlegungskörper} \(\mathfrak{k}\) stammendes}{here \(\mathfrak{k}\) is the decomposition field, as in the theorem after (10); the ramification field comes only in § 8}
\MisW{101}{or-f-FR3-179}{p.~179}{dem Exponenten \Hl{\(a^{2}\)}, usw. Nehmen}{dem Exponenten \Hl{\(2a\)}, usw. Nehmen}{exponents are added: on p.~\Go{en-f-FR3-178}{178} \(T^2\) has the exponent \(2a\)}
\Mis{102}{or-f-FR3-180}{p.~180}{Bedeutung \Hl{der} Exponenten \(r\),}{Bedeutung \Hl{des} Exponenten \(r\),}{there is one exponent \(r\), fixed on p.~\Go{en-f-FR3-179}{179}}
\Mis{103}{or-f-FR3-183}{p.~183}{\([\mathfrak{p}']_{\Hl{v}}\)}{\([\mathfrak{p}']_{\Hl{{\mathfrak{k}_v}}}\)}{the index names the field, as in (17) and (18)}
\Mis{104}{or-f-FR3-184}{p.~184}{\(r\Hl{<}p^{g}\)}{\(r\Hl{\leqq}p^{g}\)}{so (6); in the field of \(\sqrt{2}\) with \(p=2\), \(g=1\) one has \(r=2=p^g\)}
\Mis{105}{or-f-FR3-184}{p.~184}{\(\mathsf{\Delta}\equiv\delta_0+\delta_1\Hl{\mathsf{\Delta}} \pmod{\mathfrak{P}^{2}}\)}{\(\mathsf{\Delta}\equiv\delta_0+\delta_1\Hl{\mathsf{A}} \pmod{\mathfrak{P}^{2}}\)}{from the line before with \(\mathsf{\Delta}_1\equiv\delta_1\); so also in the next formula}
\Mis{106}{or-f-FR3-186}{p.~186}{dem \Hl{Verzweigungskörper} \(\mathfrak{k}_z\) und}{dem \Hl{Zerlegungskörper} \(\mathfrak{k}_z\) und}{\(\mathfrak{k}_z\) is the decomposition field (p.~\Go{en-f-FR3-178}{178}); the ramification field is here \(\mathfrak{K}\) itself}
\Mis{107}{or-f-FR3-188}{p.~188}{die \Hl{Verzweigungsgruppe} von \(\mathfrak{P}\).}{die \Hl{Zerlegungsgruppe} von \(\mathfrak{P}\).}{\(\mathfrak{G}_{\varkappa}\) is the decomposition group on p.~\Go{en-f-FR3-171}{171}, and the proof uses that it consists of all transformations that keep \(\mathfrak{P}\) fixed}
\Mis{108}{or-f-FR3-195}{p.~195}{die Zahlensysteme \Hl{1.} \(\varepsilon\), \(\varepsilon^{2}\),}{die Zahlensysteme \Hl{1,} \(\varepsilon\), \(\varepsilon^{2}\),}{1 is the first number of the system \(1, \varepsilon, \varepsilon^{2}, \cdots\), not a numbering}
\Mis{109}{or-f-FR3-197}{p.~197}{\(\alpha_0+\alpha_1\Hl{\varepsilon+\alpha_2\varepsilon^{2}}+\cdots+\alpha_{\varphi_2-1}\)}{\(\alpha_0+\alpha_1\Hl{\varepsilon_2+\alpha_2\varepsilon_2^{2}}+\cdots+\alpha_{\varphi_2-1}\)}{the last term and (10) have the powers of \(\varepsilon_2\)}
\Mis{110}{or-f-FR3-205}{p.~205}{Teiler des \Hl{Kreiskörper} \(\mathfrak{K}\) der}{Teiler des \Hl{Kreiskörpers} \(\mathfrak{K}\) der}{}
\MisW{111}{or-f-FR3-206}{p.~206}{zyklischen \Hl{Körper} der Primzahlpotenzgrade}{zyklischen \Hl{Körpern} der Primzahlpotenzgrade}{}
\Mis{112}{or-f-FR3-206}{p.~206}{Ber. von \Hl{1852}. „Über \Sp{Abel}sche}{Ber. von \Hl{1853}. „Über \Sp{Abel}sche}{Kronecker's paper is in the Monatsberichte of the Berlin Academy for 1853 (session of 20 June 1853)}
\MisW{113}{or-f-FR3-206}{p.~206}{bzw. \Hl{arithmethischer} Beweis gelang}{bzw. \Hl{arithmetischer} Beweis gelang}{}
\Mis{114}{or-f-FR3-208}{p.~208}{Funktion \Hl{ankürzend} \(F(x)\), so}{Funktion \Hl{abkürzend} \(F(x)\), so}{}
\MisW{115}{or-f-FR3-210}{p.~210}{ein \Hl{Produkt} \(\varphi(m)\) verschiedenen}{ein \Hl{Produkt von} \(\varphi(m)\) verschiedenen}{so on p.~\Go{en-f-FR3-209}{209}}
\Mis{116}{or-f-FR3-211}{p.~211}{\(\theta_2+\cdots+\Hl{\varepsilon^{(m'-1)\nu}\theta_{m'-1}}\)}{\(\theta_2+\cdots+\Hl{\varepsilon^{(m-1)\nu}\theta_{m-1}}\)}{\(\varepsilon\) has the degree \(m\), so the terms of (1) collect into \(m\) periods; the expression is called \(m\)-gliedrig just before}
\Mis{117}{or-f-FR3-211}{p.~211}{die \Hl{\(m\)-gliedrigen} Perioden in}{die \Hl{\(m'\)-gliedrigen} Perioden in}{the \(p-1=m\cdot m'\) terms of (1) fall into \(m\) periods of \(m'\) terms each}
\Mis{118}{or-f-FR3-212}{p.~212}{\(\Hl{\sigma\not\equiv 0 \pmod{p-1}}\)}{\(\Hl{\sigma+1\not\equiv 0 \pmod{m}}\)}{from the conditions for (9) with \(\mu=\sigma m'\), \(\nu=m'\), \(p-1=m\cdot m'\); the same condition is printed twice}
\MisW{119}{or-f-FR3-214}{p.~214}{stehende \Hl{Binominalkoeffizient} nicht}{stehende \Hl{Binomialkoeffizient} nicht}{so on p.~\Go{en-f-FR3-27}{27}}
\Mis{120}{or-f-FR3-215}{p.~215}{\(\mathfrak{K}\) der \Hl{Kreiskörpen} der \(q^{\text{ten}}\)}{\(\mathfrak{K}\) der \Hl{Kreiskörper} der \(q^{\text{ten}}\)}{}
\Mis{121}{or-f-FR3-221}{p.~221}{Ergebnis mit \Hl{(24)} zusammen zu:}{Ergebnis mit \Hl{(25)} zusammen zu:}{the divisibility by \(q^{r-1}\) is (25); (24) is an inequality for \(\chi(-1)\)}
\Mis{122}{or-f-FR3-223}{p.~223}{\(\displaystyle \eta_{\varkappa}=\frac{1-\varepsilon^{w^{\varkappa+1}}}{1-\varepsilon^{w^{\varkappa}}}\)}{\(\displaystyle \eta_{\varkappa}=\Hl{\pm}\frac{1-\varepsilon^{w^{\varkappa+1}}}{1-\varepsilon^{w^{\varkappa}}}\)}{the right side can be negative: for \(q=5\), \(w=3\), \(\varkappa=1\) it is \(-0.618\ldots\), but \(\eta_1>0\)}
\Mis{123}{or-f-FR3-224}{p.~224}{\(\Hl{\alpha^{\text{ten}}}\)}{\(\Hl{r^{\text{ten}}}\)}{so a few lines before; the equation has the \(r\) roots \(f(\alpha)\)}
\Mis{124}{or-f-FR3-228}{p.~228}{statt \(l\) in \Hl{(8)} ein und entwickle}{statt \(l\) in \Hl{(5)} ein und entwickle}{the product of sines is (5); (8) contains no sines}
\MisW{125}{or-f-FR3-230}{p.~230}{Aus \Hl{(10} folgt, wenn man \(l=1\) setzt}{Aus \Hl{(10)} folgt, wenn man \(l=1\) setzt}{}
\Mis{126}{or-f-FR3-235}{p.~235}{\(\Hl{D}\equiv 1\)}{\(\Hl{\mathbf{D}}\equiv 1\)}{the field discriminant is meant, as in (13)}
\Mis{127}{or-f-FR3-235}{p.~235}{\(\Hl{D}\equiv 0\)}{\(\Hl{\mathbf{D}}\equiv 0\)}{the field discriminant, as in (13)}
\Mis{128}{or-f-FR3-235}{p.~235}{\(\Hl{D}\equiv 0\)}{\(\Hl{\mathbf{D}}\equiv 0\)}{the field discriminant, as in (13)}
\Mis{129}{or-f-FR3-235}{p.~235}{\(\Hl{D}\equiv 4\)}{\(\Hl{\mathbf{D}}\equiv 4\)}{the field discriminant, as in (13)}
\Mis{130}{or-f-FR3-238}{p.~238}{\(\displaystyle (8, m)=(-1)^{\frac{m^{2}-1}{\Hl{2}}}\)}{\(\displaystyle (8, m)=(-1)^{\frac{m^{2}-1}{\Hl{8}}}\)}{with 2 the exponent is always even, but \((8, 3)=-1\); correct in the formula for \((-8, m)\)}
\Mis{131}{or-f-FR3-240}{p.~240}{Gleichung \Hl{(12)} einfach \(0=0\).}{Gleichung \Hl{(20)} einfach \(0=0\).}{the equation being proved here is (20)}
\Mis{132}{or-f-FR3-241}{p.~241}{\(D_1\equiv D_2 \pmod{\Hl{4}}\)}{\(D_1\equiv D_2 \pmod{\Hl{m}}\)}{\(D_1\), \(D_2\) are divisible by 4 and \(m\) is odd: from the congruence modulo \(m\) follows the one modulo \(4m\) in (20)}
\Mis{133}{or-f-FR3-244}{p.~244}{\((\Hl{D}, p)\)}{\((\Hl{\mathbf{D}}, p)\)}{the field discriminant, as in the next formula}
\Mis{134}{or-f-FR3-245}{p.~245}{\(\displaystyle \lim_{s=1}\sum_{m=1}^{\infty}\frac{(\mathbf{D}, m)}{\Hl{m}}\)}{\(\displaystyle \lim_{s=1}\sum_{m=1}^{\infty}\frac{(\mathbf{D}, m)}{\Hl{m^{s}}}\)}{Dirichlet series in \(s\) from (4), p.~\Go{en-f-FR3-244}{244}; the limit is taken only in (5)}
\Mis{135}{or-f-FR3-247}{p.~247}{\(\Hl{D}\equiv 1\)}{\(\Hl{\mathbf{D}}\equiv 1\)}{the field discriminant, as in (15)}
\Mis{136}{or-f-FR3-249}{p.~249}{\(\Hl{D}=13\)}{\(\Hl{\mathbf{D}}=13\)}{the field discriminant, as below in \(\mathbf{D}=17\)}
\Mis{137}{or-f-FR3-251}{p.~251}{ein Ringideal \Hl{\(\mathfrak{a}\)} dieses Ringes;}{ein Ringideal \Hl{\(\mathfrak{a}_{n}\)} dieses Ringes;}{the ring ideal is the intersection \(\mathfrak{a}_{n}\); \(\mathfrak{a}\) is its stem}
\Mis{138}{or-f-FR3-253}{p.~253}{ist leicht \Hl{ersichtlicht}, daß man}{ist leicht \Hl{ersichtlich}, daß man}{}
\Mis{139}{or-f-FR3-254}{p.~254}{\(\Hl{\varrho}=r_1=1\)}{\(\Hl{\varrho_1}=r_1=1\)}{so in the footnote of this page}
\Mis{140}{or-f-FR3-254}{p.~254}{\(\Hl{r}=1,\ 2,\ 3,\ \cdots,\ \varphi\)}{\(\Hl{k}=1,\ 2,\ 3,\ \cdots,\ \varphi\)}{the index of \(r_{k}\) runs from 1 to \(\varphi\)}
\Mis{141}{or-f-FR3-255}{p.~255}{\(\Hl{D}<-4\)}{\(\Hl{\mathbf{D}}<-4\)}{the field discriminant, as in the sentence before}
\Mis{142}{or-f-FR3-255}{p.~255}{\(\Hl{D}=-4\)}{\(\Hl{\mathbf{D}}=-4\)}{the field discriminant, as in \(\mathbf{D}=-3\) just after}
\Mis{143}{or-f-FR3-255}{p.~255}{\(\Hl{D=-28}\)}{\(\Hl{\mathbf{D}=28}\)}{the field is real; by (5), p.~\Go{en-f-FR3-233}{233}, \(\mathbf{D}=4\cdot 7\)}
\Mis{144}{or-f-FR3-256}{p.~256}{\(=[\alpha'\beta]\cdot\Hl{\alpha}\)}{\(=[\alpha'\beta]\cdot\Hl{\mathfrak{a}}\)}{the ideal, as in the equation beside it}
\Mis{145}{or-f-FR3-256}{p.~256}{Aus \Hl{(20)} folgt weiter der Satz:}{Aus \Hl{(2)} folgt weiter der Satz:}{§ 7 has no (20); equations (2) are used, as p.~\Go{en-f-FR3-257}{257} says}
\Mis{146}{or-f-FR3-257}{p.~257}{\(\displaystyle \mathfrak{a}_{i}=\frac{\tau_{i}}{\tau_{k}}\cdot\Hl{\mathfrak{a}}\)}{\(\displaystyle \mathfrak{a}_{i}=\frac{\tau_{i}}{\tau_{k}}\cdot\Hl{\mathfrak{a}_{k}}\)}{by (3) \(\mathfrak{a}_{i}=\tau_{i}\cdot\mathfrak{a}\) and \(\mathfrak{a}_{k}=\tau_{k}\cdot\mathfrak{a}\)}
\Mis{147}{or-f-FR3-257}{p.~257}{Multiplikator von \Hl{\(\mathfrak{a}\)} rechts eben}{Multiplikator von \Hl{\(\mathfrak{a}_{k}\)} rechts eben}{belongs to the formula before}
\Mis{148}{or-f-FR3-260}{p.~260}{\(\Hl{\mathfrak{b}_{n}'}\)}{\(\Hl{\mathfrak{b}_{n}}\)}{the print has \(\mathfrak{b}_{n}'\); from \(\mathfrak{a}_{n}\sim\mathfrak{b}_{n}\) just before, the prime is wrong}
\MisW{149}{or-f-FR3-265}{p.~265}{Formen gehören. \Hl{Grundlegung} für die}{Formen gehören. \Hl{Grundlegend} für die}{}
\Mis{150}{or-f-FR3-268}{p.~268}{Form dieser \Hl{Determinante} \(D\). Die}{Form dieser \Hl{Diskriminante} \(D\). Die}{\(D\) is the discriminant throughout, so in the next sentences}
\Mis{151}{or-f-FR3-273}{p.~273}{mit \Hl{umgerichteten} Pfeil ist],}{mit \Hl{umgerichtetem} Pfeil ist],}{}
\Mis{152}{or-f-FR3-278}{p.~278}{\(\overline{\omega}_1)=b'N(\mu)\Hl{N'}(\mathfrak{a}), \cdots\)}{\(\overline{\omega}_1)=b'N(\mu)\Hl{N}(\mathfrak{a}), \cdots\)}{from (10)}
\Mis{153}{or-f-FR3-278}{p.~278}{Zwei äquivalente \Hl{Ideal} \(\mathfrak{a}_n\) und}{Zwei äquivalente \Hl{Ideale} \(\mathfrak{a}_n\) und}{}
\Mis{154}{or-f-FR3-279}{p.~279}{\(\Hl{(a', b', c')}\)}{\(\Hl{(a, b, c)}\)}{\((a', b', c')\) is the form one starts from; the proof makes the new first coefficient \(a\) prime to \(n\)}
\Mis{155}{or-f-FR3-284}{p.~284}{bzw. die Ideale \Hl{\(\mathfrak{a}\)} und \(\mathfrak{a}_n'\) der}{bzw. die Ideale \Hl{\(\mathfrak{a}_n\)} und \(\mathfrak{a}_n'\) der}{the ring ideal, as in the sentence after (14); \(\mathfrak{a}\) is its stem ideal}
\Mis{156}{or-f-FR3-289}{p.~289}{wo \Hl{\(Q\)} das größte in \(D\) aufgehende}{wo \Hl{\(Q^{2}\)} das größte in \(D\) aufgehende}{by (8) the square is \(Q^2\)}
\Mis{157}{or-f-FR3-296}{p.~296}{\Hl{nicht-homogene} Substitutionen,}{\Hl{homogene} Substitutionen,}{the sense so far is that of (1), for homogeneous substitutions; for \(s=2\) both signs give the same residues}
\Mis{158}{or-f-FR3-301}{p.~301}{\(\displaystyle c'=\Hl{c_0}+\nu\frac{a}{\tau}\equiv 1 \pmod{\tau_0}\)}{\(\displaystyle c'=\Hl{c_0'}+\nu\frac{a}{\tau}\equiv 1 \pmod{\tau_0}\)}{so on p.~\Go{en-f-FR3-300}{300}}
\Mis{159}{or-f-FR3-303}{p.~303}{wenn man \(d\) \Hl{aller} Teiler von \(s\),}{wenn man \(d\) \Hl{alle} Teiler von \(s\),}{}
\MisW{160}{or-f-FR3-305}{p.~305}{die \Hl{urspünglichen} Gruppen Normalteiler}{die \Hl{ursprünglichen} Gruppen Normalteiler}{}
\Mis{161}{or-f-FR3-307}{p.~307}{für \(\Omega\) \Hl{gebildete} Gruppe \(\mathfrak{G}\) mit}{für \(\Omega\) \Hl{gebildeten} Gruppe \(\mathfrak{G}\) mit}{}
\MisW{162}{or-f-FR3-308}{p.~308}{bezüglich \Hl{\(\mathfrak{C}'\)} äquivalente Quadranten}{bezüglich \Hl{\(\overline{\mathfrak{C}}'\)} äquivalente Quadranten}{one quadrant is the region of \(\overline{\mathfrak{C}}'\) in the next lines; that of \(\mathfrak{C}'\) consists of two}
\MisW{163}{or-f-FR3-309}{p.~309}{gelegen sind; \Hl{\(\mathbf{C}'\)} ist ein Kreisbogendreieck}{gelegen sind; \Hl{\(\overline{\mathbf{C}}'\)} ist ein Kreisbogendreieck}{these are the angles of the hatched half; \(\mathbf{C}'\) is this half with its mirror image (p.~\Go{en-f-FR3-308}{308})}
\MisW{164}{or-f-FR3-309}{p.~309}{gelegen sind; \Hl{\(\mathbf{C}'\)} ist ein Kreisbogendreieck}{gelegen sind; \Hl{\(\overline{\mathbf{C}}'\)} ist ein Kreisbogendreieck}{as with \(s=2\): the angles of the hatched half}
\MisW{165}{or-f-FR3-310}{p.~310}{6 gezeichnet: \Hl{\(\mathbf{C}'\)} ist ein Kreisbogendreieck}{6 gezeichnet: \Hl{\(\overline{\mathbf{C}}'\)} ist ein Kreisbogendreieck}{as with \(s=2\) (p.~\Go{en-f-FR3-309}{309}): the angles of the hatched half}
\Mis{166}{or-f-FR3-311}{p.~311}{wegen \Hl{teiferfremder} \(4a\), \(s\).}{wegen \Hl{teilerfremder} \(4a\), \(s\).}{}
\Mis{167}{or-f-FR3-312}{p.~312}{\Hl{abgesehen}, die beiden Exemplare}{\Hl{absehen}, die beiden Exemplare}{}
\Mis{168}{or-f-FR3-313}{p.~313}{die folgenden \Hl{36} das Geschlecht}{die folgenden \Hl{37} das Geschlecht}{with \(s=59\), missing in the list}
\Mis{169}{or-f-FR3-313}{p.~313}{\(39, 41, 47, 49, 50, \Hl{71}\)}{\(39, 41, 47, 49, 50, \Hl{59, 71}\)}{\(p_t(59)=5\) (p.~\Go{en-f-FR3-304}{304}) and \(h(-59)=3\) give \(p_k(59)=0\) in (23)}
\Mis{170}{or-f-FR3-316}{p.~316}{\(V_1\cdot \Hl{V_0}\cdot V_1(\omega)\)}{\(V_1\cdot \Hl{V_0^{-1}}\cdot V_1(\omega)\)}{\(V_1V_0V_1(\omega)=\frac{\omega}{-\omega+1}\) carries 6 into 5; the function given, for 5 into 6, is \(V_1V_0^{-1}V_1\)}
\Mis{171}{or-f-FR3-316}{p.~316}{\(D=\Hl{11}\)}{\(D=\Hl{-11}\)}{\(1-4\cdot 3=-11\)}
\MisW{172}{or-f-FR3-317}{p.~317}{\Hl{festgelegten, unten näher zu erklärenden}}{\Hl{festgelegte, unten näher zu erklärende}}{nominative: der Zahlkörper}
\Mis{173}{or-f-FR3-331}{p.~331}{teilerfremd gegen \Hl{\(n\)} sei. Ein}{teilerfremd gegen \Hl{\(D\)} sei. Ein}{so further down on this page and in the theorem}
\Mis{174}{or-f-FR3-340}{p.~340}{\(j_{\infty}(\omega)\), \(j_1(\omega)\), \(j_2(\omega)\), \(\cdots\),}{\(j_{\infty}(\omega)\), \Hl{\(j_0(\omega)\),}\(j_1(\omega)\), \(j_2(\omega)\), \(\cdots\),}{there are \(p+1\) roots; \(j_0\) stands in (5)}
\Mis{175}{or-f-FR3-340}{p.~340}{\(\displaystyle \varepsilon^{\Hl{-(p-1)}}q^{-\frac{2}{p}(p-1)}\)}{\(\displaystyle \varepsilon^{\Hl{-l(p-1)}}q^{-\frac{2}{p}(p-1)}\)}{from (2): \(q^{2/p}\) becomes \(\varepsilon^{l}q^{2/p}\), and \(\varepsilon^{l}=\varepsilon^{-l(p-1)}\)}
\Mis{176}{or-f-FR3-342}{p.~342}{\emph{(nothing)}}{\emph{(nothing)}}{\(b'=b-2a\) with \(a\), \(b\) odd gives \(b'\equiv b+2\equiv -b \pmod{4}\), as (8) requires}
\Mis{177}{or-f-FR3-348}{p.~348}{\(n\) nicht \Hl{teilbarem} \(x\) bestehen}{\(n\) nicht \Hl{teilbaren} \(x\) bestehen}{wrong ending after “einem”}
\MisW{178}{or-f-FR3-358}{p.~358}{beiden Fällen ist der Satz \Hl{bestätig}.}{beiden Fällen ist der Satz \Hl{bestätigt}.}{}
\Mis{179}{or-f-FR3-360}{p.~360}{\(\sqrt{D}\) nicht \Hl{erhält}; im ersten Falle}{\(\sqrt{D}\) nicht \Hl{enthält}; im ersten Falle}{a real field does not contain \(\sqrt{D}\); “enthält” in the second half of the sentence}
\Mis{180}{or-f-FR3-360}{p.~360}{Eine \Hl{rationale }weder in \(2D\) noch}{Eine weder in \(2D\) noch}{the word stands twice in the sentence}
\Mis{181}{or-f-FR3-363}{p.~363}{\(\Hl{2^{\lambda-1}}\)}{\(\Hl{2^{\lambda}}\)}{\emph{Uncertain.} \(2h:h_0=2^{\lambda}\) by (5). The printed index is that in \(\mathfrak{G}_h\); perhaps only “in \(\mathfrak{G}_h\)” is missing.}
\MisW{182}{or-f-FR3-364}{p.~364}{Berechnung von \Hl{\(2^{\lambda}\)} Quadratwurzeln, von}{Berechnung von \Hl{\(\lambda\)} Quadratwurzeln, von}{\(\sqrt{D}\) and \((\lambda-1)\) real square roots, as said just before and at the end of the paragraph}
\Mis{183}{or-f-FR3-364}{p.~364}{\(\Hl{D}=-3\)}{\(\Hl{\mathbf{D}}=-3\)}{here \(D=n^{2}\mathbf{D}\) with \(n>1\); \(\lambda\) depends on \(\mathbf{D}\), see p.~\Go{en-f-FR3-256}{256}. Example: \(D=-12\) has \(\lambda=\frac{1}{3}\).}
\Mis{184}{or-f-FR3-365}{p.~365}{Die \Hl{Klasseninvarianten} \(h(D)\)}{Die \Hl{Klassenanzahlen} \(h(D)\)}{\(h(D)\), \(h(D')\) are class numbers, so before (1) on p.~\Go{en-f-FR3-364}{364}}
\Mis{185}{or-f-FR3-366}{p.~366}{sicher \Hl{ursprüglich}, da \((a,b,c)\)}{sicher \Hl{ursprünglich}, da \((a,b,c)\)}{}
\Mis{186}{or-f-FR3-367}{p.~367}{Diskriminante \Hl{\(D\)} äquivalente}{Diskriminante \Hl{\(D'\)} äquivalente}{the forms (11) have the discriminant \(D'=p^{2}D\), p.~\Go{en-f-FR3-366}{366}}
\Mis{187}{or-f-FR3-367}{p.~367}{\(\gamma\Hl{\neq 0}\)}{\(\gamma\)}{said twice: “\(\neq 0\)” and “nicht gleich 0”}
\Mis{188}{or-f-FR3-369}{p.~369}{\(\delta=-\Hl{l'}\)}{\(\delta=-\Hl{l''}\)}{the second line is about \(l''\); (13) holds only with \(\delta=-l''\)}
\MisW{189}{or-f-FR3-369}{p.~369}{festgestellt wurde, sind \Hl{füx} \(D=-3\) zu je}{festgestellt wurde, sind \Hl{für} \(D=-3\) zu je}{}
\Mis{190}{or-f-FR3-372}{p.~372}{\(\displaystyle \Hl{\sqrt{\frac{\Delta(a\omega_1+8b\omega_2,d\omega_2)}{\Delta(\omega_1,\omega_2)}}}\)}{\(\displaystyle \Hl{\sqrt[8]{\frac{\Delta(a\omega_1+8b\omega_2,d\omega_2)}{\Delta(\omega_1,\omega_2)}}}\)}{eighth root, as in (1), (3) and (4)}
\Mis{191}{or-f-FR3-377}{p.~377}{\(\Delta(\alpha\omega_1+\beta\Hl{\omega_1},\gamma\omega_1+\delta\omega_2\)}{\(\Delta(\alpha\omega_1+\beta\Hl{\omega_2},\gamma\omega_1+\delta\omega_2\)}{from (20)}
\Mis{192}{or-f-FR3-377}{p.~377}{\(\beta\equiv\gamma \pmod{2}\)}{\(\beta\equiv\gamma\Hl{\equiv 0} \pmod{2}\)}{for even \(y\) both \(\beta\) and \(\gamma=Ay\) are even by (11); the formula used needs \(\beta\equiv\gamma\equiv 0\)}
\Mis{193}{or-f-FR3-384}{p.~384}{\(\Hl{2^{\lambda-1}}\)}{\(\Hl{(\lambda-1)}\)}{\emph{Uncertain.} \(\lambda\) single characters (p.~\Go{en-f-FR3-288}{288}) with one relation (p.~\Go{en-f-FR3-290}{290}); \(2^{\lambda-1}\) is the number of total characters, which may have been meant}
\MisW{194}{or-f-FR3-390}{p.~390}{\Hl{Klassengleichungen} wirklich}{\Hl{Transformationsgleichungen} wirklich}{p.~\Go{en-f-FR3-321}{321}: only for \(s=2\) and \(s=3\) could the transformation equations be calculated; otherwise the sentence infers a thing from itself}
\Mis{195}{or-f-FR3-398}{p.~398}{auf der \Hl{reellen} \(\omega\)-Achse reell}{auf der \Hl{imaginären} \(\omega\)-Achse reell}{\(\tau\) is defined only in the upper half plane; so on p.~\Go{en-f-FR3-402}{402}}
\MisW{196}{or-f-FR3-401}{p.~401}{während sich \Hl{die} dritte bei \(\tau=-a\)}{während sich \Hl{der} dritte bei \(\tau=-a\)}{“der dritte” Nullpunkt}
\Mis{197}{or-f-FR3-403}{p.~403}{\(\tau^2+70\tau-7)^{\Hl{3}}:1728\tau\)}{\(\tau^2+70\tau-7)^{\Hl{2}}:1728\tau\)}{the difference of the first two terms is \(1728\tau\) only with a square; so on p.~\Go{en-f-FR3-402}{402}}
\Mis{198}{or-f-FR3-403}{p.~403}{\(\displaystyle \tau\left(\frac{-\Hl{4}}{\omega}\right)=\frac{49}{\tau(\omega)}\)}{\(\displaystyle \tau\left(\frac{-\Hl{7}}{\omega}\right)=\frac{49}{\tau(\omega)}\)}{the degree is \(s=7\); \(j\left(\frac{-7}{\omega}\right)\) follows below}
\Mis{199}{or-f-FR3-405}{p.~405}{\(\omega'=-\overline{\omega}\Hl{+}10\)}{\(\omega'=-\overline{\omega}\Hl{-}10\)}{\(s_5\) is the line \(\xi=-5\); p.~\Go{en-f-FR3-406}{406} has \(\overline{S}_5\cdot\overline{S}_1\) as \(\omega+10\)}
\Mis{200}{or-f-FR3-408}{p.~408}{\(\tau^5+11200\tau^{\Hl{5}}+36000\tau^3\)}{\(\tau^5+11200\tau^{\Hl{4}}+36000\tau^3\)}{the coefficients of \(\tau^4\) in the equations below show it}
\Mis{201}{or-f-FR3-408}{p.~408}{\(-62500\varrho\tau\Hl{+}25000\varrho=0\)}{\(-62500\varrho\tau\Hl{-}25000\varrho=0\)}{all terms of the right side are subtracted with the factor \(\varrho\)}
\Mis{202}{or-f-FR3-410}{p.~410}{\(\displaystyle (1+2\varrho)\left(\frac{5}{2}v+\Hl{32}\right)=0\)}{\(\displaystyle (1+2\varrho)\left(\frac{5}{2}v+\Hl{23}\right)=0\)}{from the equation before, with \(\tau+\frac{5}{\tau}=\frac{v}{2}\)}
\Mis{203}{or-f-FR3-414}{p.~414}{\(\displaystyle 4+\sqrt{17})\left(\frac{1+\sqrt{17}}{2}\right)^2\frac{3+\sqrt{17}}{2}\)}{\(\displaystyle 4+\sqrt{17})^{3}\left(\frac{1+\sqrt{17}}{2}\right)^2\frac{3+\sqrt{17}}{2}\)}{calculated: \(j=-5541100437{,}888\cdots\), which needs the cube}
\Mis{204}{or-f-FR3-414}{p.~414}{\(\displaystyle 4+\sqrt{17})\left(\frac{1-\sqrt{17}}{2}\right)^2\frac{-3+\sqrt{17}}{2}\)}{\(\displaystyle 4+\sqrt{17})^{3}\left(\frac{1-\sqrt{17}}{2}\right)^2\frac{-3+\sqrt{17}}{2}\)}{calculated: \(j=-1130{,}1117\cdots\), which needs the cube}
\Mis{205}{or-f-FR3-415}{p.~415}{\(\displaystyle =\frac{25\overline{\omega}+150}{-4\overline{\omega}\Hl{+}25}\)}{\(\displaystyle =\frac{25\overline{\omega}+150}{-4\overline{\omega}\Hl{-}25}\)}{reflection in the circle \(s_4\); so also from \(\overline{V}_4(\overline{V}_1(\omega))\) on p.~\Go{en-f-FR3-416}{416}}
\Mis{206}{or-f-FR3-418}{p.~418}{\(v(-7+i)=\Hl{2}\)}{\(v(-7+i)=\Hl{-2}\)}{so on p.~\Go{en-f-FR3-417}{417}, and from \(\tau=-1+2i\)}
\Mis{207}{or-f-FR3-419}{p.~419}{\(18+5\sqrt{13})\Hl{(\sqrt{13}+4i\sqrt{7})}\)}{\(18+5\sqrt{13})\Hl{(-\sqrt{13}\pm 4i\sqrt{7})}\)}{\(\tau^3=-\sqrt{13}\pm 4i\sqrt{7}\)}
\MisW{208}{or-f-FR3-427}{p.~427}{kleine \Hl{Umbequemlichkeit} zur Folge}{kleine \Hl{Unbequemlichkeit} zur Folge}{}
\Mis{209}{or-f-FR3-429}{p.~429}{\(\displaystyle \omega'=\frac{1}{11\Hl{\omega}}\)}{\(\displaystyle \omega'=\frac{1}{11\Hl{\overline{\omega}}}\)}{a reflection; the bars stand on p.~\Go{en-f-FR3-435}{435}}
\Mis{210}{or-f-FR3-429}{p.~429}{\(\displaystyle \omega'=\Hl{\frac{11\omega+5}{-22\omega-11}}\)}{\(\displaystyle \omega'=\Hl{\frac{11\overline{\omega}+5}{-22\overline{\omega}-11}}\)}{a reflection; the bars stand on p.~\Go{en-f-FR3-435}{435}}
\Mis{211}{or-f-FR3-431}{p.~431}{\((g_2'-g_2)\)}{\((g_2'-g_2)^{2}\)}{the dimension \(-8\) and the second equation below belong to the square}
\Mis{212}{or-f-FR3-435}{p.~435}{\(\sigma=\pm i\sqrt{7}\Hl{(3\pm\sqrt{5})}\)}{\(\sigma=\pm i\sqrt{7}\Hl{(3\pm\sqrt{5})^2}\)}{from \(\sigma^2=\tau(\tau^3-20\tau^2+56\tau-44)\)}
\Mis{213}{or-f-FR3-436}{p.~436}{\(\displaystyle \Hl{\omega'}=\frac{i\omega_2}{\sqrt{17}}\)}{\(\displaystyle \Hl{\omega_1'}=\frac{i\omega_2}{\sqrt{17}}\)}{homogeneous substitution, as on p.~\Go{en-f-FR3-430}{430}}
\MisW{214}{or-f-FR3-441}{p.~441}{zweiblättrigen \Hl{\Sp{Riemann}sche} Fläche}{zweiblättrigen \Hl{\Sp{Riemann}sche n} Fläche}{}
\Mis{215}{or-f-FR3-443}{p.~443}{\(\Hl{(\pm 2+\sqrt{5})^{3}(\mp 4+3\sqrt{5})^{3}}\)}{\(\Hl{(\pm 2+\sqrt{5})^{2}(\pm 4+3\sqrt{5})^{3}}\)}{so in (29) p.~\Go{en-f-FR3-408}{408}; confirmed by calculation}
\Mis{216}{or-f-FR3-448}{p.~448}{\(\displaystyle \Hl{\omega'}=\frac{5\omega_1+30\omega_2}{i\sqrt{5}}\)}{\(\displaystyle \Hl{\omega_1'}=\frac{5\omega_1+30\omega_2}{i\sqrt{5}}\)}{homogeneous substitution, as in the line for \(W\)}
\MisW{217}{or-f-FR3-449}{p.~449}{der Spitze \Hl{\(i\omega\)}. Längs der imaginären}{der Spitze \Hl{\(i\infty\)}. Längs der imaginären}{}
\Mis{218}{or-f-FR3-449}{p.~449}{\(\displaystyle q^{\frac{4}{15}}+q^{\frac{}{15}}+3q^{\frac{8}{15}}\)}{\(\displaystyle q^{\frac{4}{15}}+q^{\frac{\Hl{6}}{15}}+3q^{\frac{8}{15}}\)}{the numerator is not printed; the series calculated from the \(\Delta\) has \(q^{\frac{6}{15}}\) with coefficient 1}
\Mis{219}{or-f-FR3-451}{p.~451}{\(\displaystyle \cdot 5\sqrt{5}\left(\frac{1\Hl{+}\sqrt{5}}{2}\right)^{10}(2\)}{\(\displaystyle \cdot 5\sqrt{5}\left(\frac{1\Hl{\pm}\sqrt{5}}{2}\right)^{10}(2\)}{both values are meant; for \(j\left(\frac{i\sqrt{15}}{3}\right)=4137{,}798\cdots\) all four signs are the lower ones}
\Mis{220}{or-f-FR3-451}{p.~451}{\(\displaystyle \frac{1+\sqrt{5}}{2})^{10}(2\Hl{+}3\sqrt{5})^{3}\)}{\(\displaystyle \frac{1+\sqrt{5}}{2})^{10}(2\Hl{\pm}3\sqrt{5})^{3}\)}{both values are meant; the lower sign belongs to \(j\left(\frac{i\sqrt{15}}{3}\right)\)}
\Mis{221}{or-f-FR3-451}{p.~451}{\((2+3\sqrt{5})^{3}(7\Hl{+}2\sqrt{5})^{3}\)}{\((2+3\sqrt{5})^{3}(7\Hl{\pm}2\sqrt{5})^{3}\)}{both values are meant; the lower sign belongs to \(j\left(\frac{i\sqrt{15}}{3}\right)\)}
\MisW{222}{or-f-FR3-454}{p.~454}{\(\displaystyle \Hl{\tau\left(\frac{-42+i\sqrt{21}}{5}\right),\ \tau\left(\frac{-21+i\sqrt{21}}{2}\right)}\)}{\(\displaystyle \Hl{\tau\left(\frac{-21+i\sqrt{21}}{2}\right),\ \tau\left(\frac{-42+i\sqrt{21}}{5}\right)}\)}{calculated from the series: \(-1.7049\ldots\) (upper sign) belongs to \(\frac{-21+i\sqrt{21}}{2}\), \(-0.5865\ldots\) to \(\frac{-42+i\sqrt{21}}{5}\)}
\Mis{223}{or-f-FR3-454}{p.~454}{\(\Hl{\tau}=0\)}{\(\Hl{\sigma}=0\)}{the formula is (22) with \(\sigma=0\)}
\Mis{224}{or-f-FR3-458}{p.~458}{bezeichnete Seite \Hl{\(e_4\)} verbindet die}{bezeichnete Seite \Hl{\(s_4\)} verbindet die}{the side of the third line of the table}
\Mis{225}{or-f-FR3-460}{p.~460}{\(\Hl{\omega=\tfrac{2}{5}(-12+i\sqrt{6})}\)}{\(\Hl{\omega=\tfrac{2}{11}(-48+i\sqrt{6})}\)}{calculated from the series: \(\tau=0.8683\ldots\) belongs to this point; the last three points are interchanged}
\Mis{226}{or-f-FR3-460}{p.~460}{\(\Hl{\omega=\tfrac{2}{11}(-48+i\sqrt{6})}\)}{\(\Hl{\omega=\tfrac{2}{7}(-36+i\sqrt{6})}\)}{calculated: \(\tau=0.2326\ldots\) belongs to this point}
\Mis{227}{or-f-FR3-460}{p.~460}{\(\Hl{\omega=\tfrac{2}{7}(-36+i\sqrt{6})}\)}{\(\Hl{\omega=\tfrac{2}{5}(-12+i\sqrt{6})}\)}{calculated: \(\tau=2.3032\ldots\) belongs to this point}
\Mis{228}{or-f-FR3-465}{p.~465}{\(\displaystyle \omega'=\frac{8\omega+\Hl{31}}{-\omega-10}\)}{\(\displaystyle \omega'=\frac{8\omega+\Hl{81}}{-\omega-10}\)}{parabolic with the fixed point \(-9\) and determinant 1}
\Mis{229}{or-f-FR3-466}{p.~466}{\(\displaystyle \omega=\frac{\Hl{\mp 27}+3i\sqrt{3}}{4}\)}{\(\displaystyle \omega=\frac{\Hl{\pm 27}+3i\sqrt{3}}{4}\)}{calculated: at \(\frac{-27+3i\sqrt{3}}{4}\) the imaginary parts of \(\tau\) and \(\tau_9\) are negative, so the lower signs hold}
\Mis{230}{or-f-FR3-466}{p.~466}{Klassenkörper \Hl{achten} Grades der}{Klassenkörper \Hl{sechsten} Grades der}{three classes; \((\mathfrak{R},\sqrt[3]{2},i\sqrt{3})\) has degree 6}
\Mis{231}{or-f-FR3-469}{p.~469}{\(\displaystyle +q^{\frac{10}{49}}+q^{\frac{\Hl{16}}{49}}-\cdots)\)}{\(\displaystyle +q^{\frac{10}{49}}+q^{\frac{\Hl{14}}{49}}-\cdots)\)}{from the series for \(\tau_7\) above, with \(q^{\frac{1}{7}}\) in place of \(q\)}
\Mis{232}{or-f-FR3-473}{p.~473}{\(\Hl{\omega}=i\)}{\(\Hl{\omega_1}=i\)}{the fixed point is \(\frac{\omega_1}{\omega_2}=\frac{i}{\sqrt{23}}\)}
\MisW{233}{or-f-FR3-480}{p.~480}{\Hl{entgegengesetzten} Formklassen}{\Hl{Paare entgegengesetzter} Formklassen}{\emph{Uncertain.} P.~\Go{en-f-FR3-479}{479} has two pairs of opposite classes, each giving one form; so worded on p.~\Go{en-f-FR3-489}{489}. Perhaps only loosely said.}
\Mis{234}{or-f-FR3-480}{p.~480}{\(q^{14}-2q^{16}-2q^{\Hl{32}}+\cdots)\)}{\(q^{14}-2q^{16}-2q^{\Hl{22}}+\cdots)\)}{calculated from (4) p.~\Go{en-f-FR3-428}{428}: after \(-2q^{16}\) follows \(-2q^{22}\)}
\MisW{235}{or-f-FR3-481}{p.~481}{Forthebung des \Hl{Poles} im Zyklus}{Forthebung des \Hl{Nullpunktes} im Zyklus}{the derivative of \(\tau\) vanishes in the elliptic vertex \(\varepsilon\), as does \(z_2\); so also on p.~\Go{en-f-FR3-437}{437}}
\Mis{236}{or-f-FR3-485}{p.~485}{\(\displaystyle \frac{35\Hl{\omega}+17\cdot 35}{-2\overline{\omega}-35}\)}{\(\displaystyle \frac{35\Hl{\overline{\omega}}+17\cdot 35}{-2\overline{\omega}-35}\)}{a reflection, as in the next two lines}
\Mis{237}{or-f-FR3-486}{p.~486}{\(i\sqrt{5}\Hl{\omega_1}\)}{\(i\sqrt{5}\Hl{\omega_1'}\)}{as in the line for \(W\)}
\Mis{238}{or-f-FR3-486}{p.~486}{\(i\sqrt{5}\Hl{\omega_2}\)}{\(i\sqrt{5}\Hl{\omega_2'}\)}{as in the line for \(W\)}
\Mis{239}{or-f-FR3-494}{p.~494}{\(\displaystyle \frac{-8\cdot 30+i\sqrt{30}}{\Hl{7}}\)}{\(\displaystyle \frac{-8\cdot 30+i\sqrt{30}}{\Hl{17}}\)}{the form \((17,16\cdot 30,113\cdot 30)\) belongs to it}
\Mis{240}{or-f-FR3-495}{p.~495}{Punkte \(\varepsilon_1\) und \Hl{\(\varepsilon_2\)}, gelegen bei:}{Punkte \(\varepsilon_1\) und \Hl{\(\varepsilon_3\)}, gelegen bei:}{\(\frac{-15+i\sqrt{15}}{2}\) is called \(\varepsilon_3\) on p.~\Go{en-f-FR3-496}{496}, \(\varepsilon_2\) lies at \(-5+i\sqrt{5}\)}
\clearpage\Drop{after}{0}{Notes}
\Banner{EDITORIAL APPENDIX, VOLUME III \quad / \quad 4}{Notes}
\noindent These notes were written for this edition. They tell what became of some results and questions in this volume, and where one can read about it.\par
\Subhead{Ideals and discriminants}
\KSym{FR3-III}{p.~III}{Kronecker's second theorem in 1928}{In 1880 Kronecker called it the dearest dream of his youth to prove that the Abelian equations over an imaginary quadratic field all come from elliptic functions with singular moduli. Hilbert took this to mean that the values of \(j(\omega)\) at quadratic numbers, together with roots of unity, generate every such field. R.~Fueter found in 1914 that over the field of \(i\) they miss the Abelian extension generated by \(\sqrt[4]{1+2i}\). T.~Takagi proved in 1920 that all Abelian fields are reached when division values of elliptic functions are used as well. See N.~Schappacher, \href{https://web.archive.org/web/2018/http://www.emis.de/journals/SC/1998/3/pdf/smf_sem-cong_3_243-273.pdf}{\emph{S\'em.\ Congr.} 3 (1998), 243--273}, pp.~258--261. For totally real fields S.~Dasgupta and M.~Kakde have constructed the largest Abelian extension with the help of \(p\)-adic integrals (\href{https://doi.org/10.1215/00127094-2023-0039}{\emph{Duke Math.~J.} 173 (2024), 1477--1555}, \href{https://arxiv.org/abs/2103.02516}{arXiv:2103.02516}, p.~1).}
\KSym{FR3-65}{p.~65}{Sch\"onemann's theorem and Hensel's lemma}{A decomposition of a primary polynomial \(f(x)\) modulo \(p\) into two primary factors without a common divisor can be lifted to every power \(p^{\nu}\), and in one way only. This is now called Hensel's lemma. D.~A.~Cox translates Sch\"onemann's statement from \S~59 of the paper of 1846 and sets beside it a version by Gauss, printed in 1863, which does not say that the lifted factors are unique (\href{https://doi.org/10.4169/amer.math.monthly.118.01.003}{\emph{Amer.\ Math.\ Monthly} 118 (2011), 3--21}, \href{https://people.math.ethz.ch/~halorenz/4students/Algebra/Schoenemann_Eisenstein.pdf}{copy at the ETH Zurich}, pp.~11--13). The factors have to be coprime, for modulo 2 the polynomial \((x^2+2)(x+1)\) is divisible by \(x\), but modulo 4 it has no divisor \(x+a\) with even \(a\). On \Go{en-f-FR3-68}{p.~68} one therefore takes the full power of one prime function as \(f_1(x)\).}
\KSym{FR3-108}{p.~108}{Which primes can divide every index?}{A common index divisor \(p\) of a field of degree \(n\) is smaller than \(n\), as E.~von~\.Zyli\'nski proved in 1913. M.~Bauer had shown that nothing more can be said, since for every \(p<n\) there is a field of degree \(n\) in which \(p\) divides every index. See F.~Q.~Gouv\^ea and J.~Webster, \href{https://arxiv.org/abs/2107.08905}{arXiv:2107.08905}, p.~55, who also translate Dedekind's papers of 1871 and 1878. The highest power of \(p\) that divides all the indices is a different question. H.~T.~Engstrom proved in 1930 that the decomposition of \(p\) into prime ideals does not determine it (H.~Smith, \href{https://arxiv.org/abs/2409.08911}{arXiv:2409.08911}, pp.~5--6). Dedekind's field of discriminant \(-503\) is no.~\href{https://www.lmfdb.org/NumberField/3.1.503.1}{3.1.503.1} of the LMFDB.}
\KSym{FR3-130}{p.~130}{How large must a discriminant be?}{The least values are in fact 5 and \(-3\) for quadratic fields and 49 and \(-23\) for cubic fields (\href{https://www.lmfdb.org/NumberField/}{\emph{LMFDB}, number fields}). Minkowski's inequality keeps the \(n\)th root of \(|\mathbf D|\) above a constant greater than 1, but this root need not grow without bound. E.~S.~Golod and I.~R.~Shafarevich found infinite towers of unramified fields, and in such a tower the root stays the same. F.~Hajir, C.~Maire and R.~Ramakrishna have towers of totally complex fields in which it stays below 78.427, while no infinite tower of such fields can stay below 44.7 (\href{https://doi.org/10.1007/s40316-021-00156-8}{\emph{Ann.\ Math.\ Qu\'ebec} 45 (2021), 321--345}, \href{https://arxiv.org/abs/1901.04354}{arXiv:1901.04354}, pp.~2, 13). This lower bound rests on the Riemann hypothesis for the zeta functions of number fields. L.~Alp\"oge and an anonymous colleague proved it in December 2026 with the AI model Claude, in the language Lean (A.~V.~Sutherland, \href{https://math.mit.edu/~drew/alpoge-anon-claude/}{account of the verification}, statement \emph{ExtendedRiemannHypothesis}).}
\Subhead{Galois fields and cyclotomic fields}
\KSym{FR3-206}{p.~206}{The proofs of Kronecker's theorem}{Every field that is Abelian over the rational numbers lies in a cyclotomic field. This is now called the Kronecker--Weber theorem. Weber's proof of 1886 was accepted for about ninety years, but it has a gap at the prime 2, and Hilbert's proof of 1896 is the one that stands (K.~Conrad, \href{https://kconrad.math.uconn.edu/blurbs/gradnumthy/cfthistory.pdf}{\emph{History of class field theory}}, p.~1). In textbooks the theorem is reduced to a cyclic field of degree \(p^m\) in which only \(p\) is ramified. The higher ramification groups (\Go{en-f-FR3-184}{p.~184}) and Minkowski's theorem that \(|\mathbf D|>1\) (\Go{en-f-FR3-130}{p.~130}) finish the proof. F.~Lemmermeyer replaces the calculation of differents by Kummer's theory and Stickelberger's theorem (\href{https://doi.org/10.5802/jtnb.507}{\emph{J.~Th\'eor.\ Nombres Bordeaux} 17 (2005), 555--558}, \href{https://arxiv.org/abs/1108.5671}{arXiv:1108.5671}).}
\KSym{FR3-225}{p.~225}{Are these units a system of fundamental units?}{The number \(B\) in (36) is the index of the group generated by the roots of unity and \(\eta_0,\ldots,\eta_{r-2}\) in the group of all units, and it is equal to the class number of the largest real subfield (L.~C.~Washington, \href{https://doi.org/10.1007/978-1-4612-1934-7}{\emph{Introduction to Cyclotomic Fields}}, Theorem~8.2). The units form a fundamental system exactly when this class number is 1. J.~C.~Miller proved this for every prime \(q\leqq151\). For \(q=163\) he finds the class number 4 on the Riemann hypothesis for the zeta functions of number fields, which has meanwhile been proved (note to \Go{en-f-FR3-130}{p.~130}; \href{https://doi.org/10.1090/S0025-5718-2015-02924-X}{\emph{Math.\ Comp.} 84 (2015), 2459--2469}, \href{https://arxiv.org/abs/1407.2373}{arXiv:1407.2373}, pp.~1--2). Vandiver's conjecture that \(q\) never divides \(B\) has been verified by W.~Hart, D.~Harvey and W.~Ong for all primes below \(2^{31}\) (\href{https://doi.org/10.1090/mcom/3211}{\emph{Math.\ Comp.} 86 (2017), 3031--3049}, \href{https://arxiv.org/abs/1605.02398}{arXiv:1605.02398}).}
\Subhead{Quadratic fields and forms}
\KSym{FR3-247}{p.~247}{A purely arithmetical proof}{Such a connection has been found. B.~A.~Venkov gave an arithmetical proof of Dirichlet's formula, except for \(\mathbf D\equiv1\pmod 8\), in 1928, the year of this book (in German in \emph{Math.~Z.} 33 (1931), 350--374). H.~L.~S.~Orde gave another in \href{https://doi.org/10.1112/jlms/s2-18.3.409}{\emph{J.~London Math.\ Soc.}\ (2) 18 (1978), 409--420}. The result comes out almost at once in Orde's proof, without the transformations by which one usually reaches it, and this explains the form of the expression. See G.~Gogishvili's review in \href{https://zbmath.org/3619987}{\emph{zbMATH}}.}
\KSym{FR3-248}{p.~248}{The fields of class number one}{After \(-19\) there are only three more fundamental numbers with \(h=1\), namely \(-43\), \(-67\) and \(-163\). K.~Heegner gave a proof in 1952 that was not accepted at the time, and A.~Baker (1966) and H.~M.~Stark (1967) settled the question. With the ring discriminants \(-12,-16,-27,-28\) there are thirteen rational class invariants in all. H.~Heilbronn proved in 1934 that \(h\) tends to infinity, without a bound that could be calculated, and the work of D.~Goldfeld (1976) and of B.~H.~Gross and D.~Zagier (1986) supplies one. See H.~M.~Stark, \emph{The Gauss class-number problems}, \href{https://www.claymath.org/library/proceedings/cmip07c.pdf}{\emph{Analytic Number Theory. A Tribute to Gauss and Dirichlet}, Clay Math.\ Proc.\ 7 (2007), 247--256}, pp.~249--250. M.~Watkins has determined all imaginary quadratic fields with \(h\leqq100\) (\href{https://doi.org/10.1090/S0025-5718-03-01517-5}{\emph{Math.\ Comp.} 73 (2004), 907--938}).}
\KSym{FR3-249}{p.~249}{Class number one for real fields}{Among the real quadratic fields \(h=1\) is common, as in the two examples here. Gauss expected in Art.~304 of the \emph{Disquisitiones} that infinitely many positive determinants have one class in each genus. For discriminants with square factors this has been proved with the rings of a single field. For fields H.~M.~Stark wrote in 2007 that it was completely unproved, and that one did not even know whether infinitely many number fields of arbitrary degree have class number one. The heuristics of H.~Cohen and H.~W.~Lenstra predict that the odd part of the class group is trivial for about 75.4\% of the real quadratic fields. See H.~M.~Stark, \emph{The Gauss class-number problems}, \href{https://www.claymath.org/library/proceedings/cmip07c.pdf}{\emph{Analytic Number Theory. A Tribute to Gauss and Dirichlet}, Clay Math.\ Proc.\ 7 (2007), 247--256}, pp.~247, 254--255.}
\KSym{FR3-274}{p.~274}{How often is there a unit of norm \(-1\)?}{For the ring generated by \(\sqrt d\), with \(d\) squarefree, the question is whether \(x^2-dy^2=-1\) has a solution. It can have one only if \(d\) has no prime divisor of the form \(4k+3\). For primes \(d\equiv1\pmod4\) Dirichlet proved that it always has one. P.~Stevenhagen conjectured that among all \(d\) without such divisors the proportion with a solution is \(1-\prod_{j\ \mathrm{odd}}(1-2^{-j})=0.5805\ldots\). P.~Koymans and C.~Pagano have proved it (\href{https://doi.org/10.4310/acta.2026.v237.n1.a2}{\emph{Acta Math.} 237 (2026), 67--196}, \href{https://arxiv.org/abs/2201.13424}{arXiv:2201.13424}, pp.~1--2).}
\KSym{FR3-282}{p.~282}{Composition on a cube}{M.~Bhargava writes eight integers at the corners of a cube. Its three pairs of opposite faces give three quadratic forms of the same discriminant, and when they are primitive the product of their classes is the principal class. All of Gauss's composition follows from this one law (\href{https://doi.org/10.4007/annals.2004.159.217}{\emph{Ann.\ of Math.}\ 159 (2004), 217--250}, pp.~219--222). The eight coefficients \(\alpha_1,\ldots,\beta_4\) in (5) are such a cube. For the substitution (12) the three pairs of faces give, up to signs, the forms \((a,b,a'c_0)\) and \((a',b,ac_0)\) of (7) and a form equivalent to \((aa',-b,c_0)\), the opposite of the composed form (13), as the law requires. Bhargava's approach leads to at least fourteen laws of composition of this kind.}
\Subhead{Modular groups and class equations}
\KSym{FR3-305}{p.~305}{The Fricke involution}{The substitution \(W(\omega)=-1/(s\omega)\) gives an involution of the modular curve \(X_0(s)\), the surface that belongs to \(\mathbf T\). It now bears Fricke's name (\href{https://www.lmfdb.org/knowledge/show/cmf.fricke}{\emph{LMFDB}, Fricke involution}). Fricke refers in his note to its earlier use by Klein. A.~P.~Ogg calls the number of its fixed points, which for \(s>4\) is \(h(-4s)\) or \(h(-4s)+h(-s)\), Fricke's formula (\href{https://www.numdam.org/item/SDPP_1974-1975__16_1_A4_0/}{\emph{S\'em.\ Delange--Pisot--Poitou} 16 (1974/75), no.~7}, p.~1). It is the count of vertices on \Go{en-f-FR3-312}{p.~312}. For composite \(s\) there is an involution for every divisor \(s_1\) of \(s\) prime to \(s/s_1\). They appear here on \Go{en-f-FR3-416}{p.~416} and \Go{en-f-FR3-496}{p.~496} and are now called after A.~O.~L.~Atkin and J.~Lehner (\href{https://doi.org/10.1007/BF01359701}{\emph{Math.\ Ann.}\ 185 (1970), 134--160}).}
\KSym{FR3-313}{p.~313}{Thirty-seven levels and the Monster}{The level \(s=59\) belongs in this list, since \(p_t(59)=5\) and \(h(-59)=3\) give \(p_k(59)=0\) in (23). There are then thirty-seven levels, with no further one below 2000, and the primes among them are 2, 3, 5, 7, 11, 13, 17, 19, 23, 29, 31, 41, 47, 59 and 71. In January 1975 A.~P.~Ogg noticed that these fifteen are the prime divisors of the order that J.~Tits had just given for the Monster, a simple group whose existence was then conjectured (\href{https://www.numdam.org/item/SDPP_1974-1975__16_1_A4_0/}{\emph{S\'em.\ Delange--Pisot--Poitou} 16 (1974/75), no.~7}, p.~7). J.~H.~Conway and S.~P.~Norton conjectured that functions such as \(\tau(\omega)\) belong to the elements of this group, and R.~E.~Borcherds proved it (J.~F.~R.~Duncan, M.~J.~Griffin and K.~Ono, \href{https://doi.org/10.1186/s40687-015-0029-6}{\emph{Res.\ Math.\ Sci.} 2 (2015), no.~11}, \href{https://arxiv.org/abs/1411.6571}{arXiv:1411.6571}, \S\S~2--3). Fricke's series for \(s=47\) on \Go{en-f-FR3-491}{p.~491} is, up to its constant term, \href{https://oeis.org/A058690}{the function of the class 47A}.}
\KSym{FR3-359}{p.~359}{Is the list of sixty-five complete?}{Yes, and the last step dates from 2026. Euler had called these numbers \emph{numeri idonei}, convenient for testing large primes. P.~J.~Weinberger proved in 1973 that at most one fundamental discriminant is missing, and none if the generalized Riemann hypothesis holds. For the list itself this leaves room for at most two more numbers, not one, as is often said (E.~Kani, \href{https://www.labmath.uqam.ca/~annales/volumes/35-2/PDF/197-227.pdf}{\emph{Ann.\ Sci.\ Math.\ Qu\'ebec} 35 (2011), 197--227}, pp.~208--210). The hypothesis for Dirichlet's \(L\)-functions was proved in November 2026 by L.~Alp\"oge with the AI model Claude, in the language Lean. A.~V.~Sutherland gives an account of \href{https://math.mit.edu/~drew/shortgrh/}{its verification by machine} in a \href{https://github.com/lsernau/grh-lean}{shorter version}, whose authors say that it has passed machine checks only. E.~W.~Weisstein's \href{https://mathworld.wolfram.com/IdonealNumber.html}{\emph{MathWorld}, Idoneal Number}, draws the conclusion that there are exactly sixty-five.}
\KSym{FR3-362}{p.~362}{Artin, Furtw\"angler and the class field}{The transformation \(Z\) with \(Z(\gamma)\equiv\gamma^p\) on \Go{en-f-FR3-173}{p.~173} is now called the Frobenius automorphism. By congruence (11) on \Go{en-f-FR3-354}{p.~354} the one that belongs to \(\mathfrak p\) in the class field multiplies every class of forms by \(\mathfrak F\), one of the two opposite classes that represent \(p\). E.~Artin proved in 1927 that for every Abelian extension of a number field these automorphisms depend only on ideal classes in a suitable sense (\href{https://doi.org/10.1007/BF02952531}{\emph{Abh.\ Math.\ Sem.\ Hamburg} 5 (1927), 353--363}). For a fundamental discriminant the theorem (18) here is a case of one that Hilbert expected for all number fields, namely that every ideal becomes a principal ideal in the largest unramified Abelian extension. After Artin had reduced it to a statement on finite groups, Ph.~Furtw\"angler proved it in the year after this book appeared (\href{https://doi.org/10.1007/BF02941157}{ibid.\ 7 (1929), 14--36}). See K.~Conrad, \href{https://kconrad.math.uconn.edu/blurbs/gradnumthy/cfthistory.pdf}{\emph{History of class field theory}}, pp.~7--8, 15--16.}
\Subhead{Class invariants calculated}
\KSym{FR3-390}{p.~390}{The equations that seemed impossible}{The transformation equation of degree 5 for \(j(\omega)\) had been published by W.~E.~H.~Berwick in 1916 (\emph{Quart.~J.\ Math.}\ 47, 94--103), so that \(s=2\) and \(s=3\) on \Go{en-f-FR3-321}{p.~321} were not the only cases known. Degree 7 followed in 1975 (O.~Herrmann, \href{https://doi.org/10.1515/crll.1975.274-275.187}{\emph{J.~reine angew.\ Math.}\ 274/275, 187--195}) and degree 11 in 1984 (E.~Kaltofen and N.~Yui). See H.~Wang, \href{https://arxiv.org/abs/2406.01986}{arXiv:2406.01986}, p.~3. R.~Br\"oker, K.~Lauter and A.~V.~Sutherland calculated such equations for primes beyond 5000 (\href{https://doi.org/10.1090/S0025-5718-2011-02508-1}{\emph{Math.\ Comp.} 81 (2012), 1201--1231}, \href{https://arxiv.org/abs/1001.0402}{arXiv:1001.0402}). Class equations are now calculated modulo many primes, for \(|D|\) up to \(10^{13}\) (A.~V.~Sutherland, \href{https://doi.org/10.1090/S0025-5718-2010-02373-7}{\emph{Math.\ Comp.} 80 (2011), 501--538}, \href{https://arxiv.org/abs/0903.2785}{arXiv:0903.2785}). Weber's functions of higher level lead to small coefficients, for \(D=-55\) to \(x^4+x^3-2x-1=0\) (N.~Yui and D.~Zagier, \href{https://doi.org/10.1090/S0025-5718-97-00854-5}{\emph{Math.\ Comp.} 66 (1997), 1645--1662}, p.~1645).}
\KSym{FR3-396}{p.~396}{The small primes in the class invariants}{The differences of these integers contain only small primes. From (3), (5) and (9) one has \(8000+3375=5^3\cdot7\cdot13\), \(8000+32768=2^6\cdot7^2\cdot13\) and \(-3375+32768=7\cdot13\cdot17\cdot19\). B.~H.~Gross and D.~Zagier explain this. If \(D_1\) and \(D_2\) are coprime fundamental discriminants, every prime that divides the norm of the difference of a class invariant for \(D_1\) and one for \(D_2\) divides one of the positive integers \(\frac14(D_1D_2-x^2)\). They give an exact formula for the product of all these differences (\emph{On singular moduli}, \href{https://doi.org/10.1515/crll.1985.355.191}{\emph{J.~reine angew.\ Math.}\ 355 (1985), 191--220}, \href{https://people.mpim-bonn.mpg.de/zagier/files/doi/10.1515/crll.1985.355.191/fulltext.pdf}{copy at the Max Planck Institute}, pp.~191--192). For \(D_1=-7\) and \(D_2=-11\) these integers are 19, 17, 13 and 7.}
\KSym{FR3-493}{p.~493}{The equation for \(s=71\) factored}{With all signs as printed the left side is the product of \(\tau^7-7\tau^5-11\tau^4+5\tau^3+18\tau^2+4\tau-11\) and \(\tau^7+4\tau^6+5\tau^5+\tau^4-3\tau^3-2\tau^2+1\). The first factor belongs to \(D=-284\), the second to \(D=-71\), as one sees by calculating \(\tau(\omega)\) from the theta series of the four forms \((1,1,18)\), \((2,1,9)\), \((3,1,6)\) and \((4,3,5)\), as Fricke does for \(s=47\). At \(\omega=i/\sqrt{71}\) one finds \(3.0701\ldots\), the real root of the first factor, and at the zero of \((71,71,18)\) one finds \(-2.0429\ldots\), the real root of the second. The function that satisfies the equation begins with \(\tau=Q^{-1}+Q+Q^2+Q^3+Q^4+2Q^5+\cdots\), where \(Q=e^{2\pi i\omega}\), and is \href{https://oeis.org/A034322}{the function of the classes 71A and 71B of the Monster}.}

\clearpage\Drop{sources}{0}{References}
\Banner{EDITORIAL APPENDIX, VOLUME III \quad / \quad 5}{References}
\noindent These are the works that the glossary cites. The numbers after each reference lead back to its entries. The works named in the notes stand there in full.\par\medskip
\providecommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{Henri Cohen and Peter Stevenhagen, \emph{Computational Class Field Theory}, arXiv 0802.3843v2 (2008).\enspace\href{https://arxiv.org/abs/0802.3843v2}{\sffamily\footnotesize [Online]}}{\Go{g-68}{68}, \Go{g-106}{106}, \Go{g-121}{121}}
\GRef{2}{Keith Conrad, \emph{History of Class Field Theory}.\enspace\href{https://kconrad.math.uconn.edu/blurbs/gradnumthy/cfthistory.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-68}{68}}
\GRef{3}{Keith Conrad, \emph{The Different Ideal}, §4 and the discussion of the relative different.\enspace\href{https://kconrad.math.uconn.edu/blurbs/gradnumthy/different.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-12}{12}, \Go{g-13}{13}, \Go{g-14}{14}, \Go{g-38}{38}, \Go{g-39}{39}, \Go{g-45}{45}, \Go{g-63}{63}, \Go{g-64}{64}, \Go{g-77}{77}}
\GRef{4}{Keith Conrad, \emph{Rings of Integers Without a Power Basis}, text following Remark 2.2.\enspace\href{https://kconrad.math.uconn.edu/blurbs/gradnumthy/nopowerbasis.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-30}{30}, \Go{g-32}{32}, \Go{g-43}{43}}
\GRef{5}{Leonard Eugene Dickson, \emph{History of the Theory of Numbers}, volume~III, \emph{Quadratic and Higher Forms}, with a chapter on the class number by G.~H.~Cresse (Washington: Carnegie Institution, 1923).}{\Go{g-69}{69}, \Go{g-97}{97}, \Go{g-102}{102}, \Go{g-103}{103}, \Go{g-105}{105}, \Go{g-120}{120}, \Go{g-121}{121}}
\GRef{6}{Leonard Eugene Dickson, \emph{Introduction to the Theory of Algebraic Equations} (New York: Wiley, 1903).\enspace\href{https://archive.org/details/introductiontoth00dickuoft}{\sffamily\footnotesize [Online]}}{\Go{g-142}{142}, \Go{g-143}{143}}
\GRef{7}{Leonard Eugene Dickson, \emph{History of the Theory of Numbers}, volume~I, \emph{Divisibility and Primality} (Washington: Carnegie Institution, 1919).\enspace\href{https://archive.org/details/historyoftheoryo01dick}{\sffamily\footnotesize [Online]}}{\Go{g-146}{146}, \Go{g-149}{149}}
\GRef{8}{A.~R.~Forsyth, \emph{Theory of Functions of a Complex Variable} (Cambridge: University Press, 1893).\enspace\href{https://archive.org/details/theoryoffunction00fors}{\sffamily\footnotesize [Online]}}{\Go{g-164}{164}, \Go{g-166}{166}}
\GRef{9}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~II, part~I, \emph{Functions of a Complex Variable}, translated by Earle Raymond Hedrick and Otto Dunkel (Boston: Ginn, 1916).}{\Go{g-168}{168}}
\GRef{10}{Alfred George Greenhill, \emph{The Applications of Elliptic Functions}. London: Macmillan, 1892.}{\Go{g-106}{106}, \Go{g-124}{124}, \Go{g-125}{125}, \Go{g-128}{128}, \Go{g-136}{136}, \Go{g-162}{162}}
\GRef{11}{Harris Hancock, \emph{Lectures on the Theory of Elliptic Functions}, vol.~I. New York: John Wiley and Sons, 1910.\enspace\href{https://archive.org/details/lecturestheorell00hancrich}{\sffamily\footnotesize [Online]}}{\Go{g-162}{162}}
\GRef{12}{James Harkness and Frank Morley, \emph{A Treatise on the Theory of Functions} (New York and London: Macmillan, 1893).\enspace\href{https://archive.org/details/treatiseontheory00harkuoft}{\sffamily\footnotesize [Online]}}{\Go{g-152}{152}, \Go{g-164}{164}, \Go{g-168}{168}}
\GRef{13}{Franz Lemmermeyer, \emph{The Development of the Principal Genus Theorem}, arXiv math/0207306v1 (2002).\enspace\href{https://arxiv.org/abs/math/0207306v1}{\sffamily\footnotesize [Online]}}{\Go{g-80}{80}, \Go{g-103}{103}}
\GRef{14}{G.~B.~Mathews, \emph{Theory of Numbers}, part~I (Cambridge: Deighton, Bell, 1892). The words of the arithmetic of quadratic forms, after Gauss and Dirichlet.\enspace\href{https://archive.org/details/theoryofnumbersp00math}{\sffamily\footnotesize [Online]}}{\Go{g-48}{48}, \Go{g-49}{49}, \Go{g-55}{55}, \Go{g-73}{73}, \Go{g-75}{75}, \Go{g-79}{79}, \Go{g-87}{87}, \Go{g-88}{88}, \Go{g-89}{89}, \Go{g-90}{90}, \Go{g-91}{91}, \Go{g-92}{92}, \Go{g-93}{93}, \Go{g-95}{95}, \Go{g-96}{96}, \Go{g-97}{97}, \Go{g-98}{98}, \Go{g-99}{99}, \Go{g-101}{101}, \Go{g-104}{104}, \Go{g-105}{105}, \Go{g-127}{127}, \Go{g-137}{137}, \Go{g-139}{139}, \Go{g-140}{140}, \Go{g-144}{144}, \Go{g-145}{145}, \Go{g-146}{146}, \Go{g-149}{149}, \Go{g-150}{150}, \Go{g-155}{155}, \Go{g-156}{156}, \Go{g-158}{158}}
\GRef{15}{J. S. Milne, \emph{Class Field Theory}, version 4.03 (6 August 2020).\enspace\href{https://www.jmilne.org/math/CourseNotes/CFT.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-58}{58}, \Go{g-84}{84}}
\GRef{16}{J. S. Milne, \emph{Fields and Galois Theory}, version 5.10 (September 2022).\enspace\href{https://www.jmilne.org/math/CourseNotes/FT.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-2}{2}, \Go{g-5}{5}, \Go{g-7}{7}, \Go{g-23}{23}, \Go{g-26}{26}, \Go{g-27}{27}, \Go{g-28}{28}, \Go{g-50}{50}, \Go{g-71}{71}, \Go{g-126}{126}}
\GRef{17}{J. S. Milne, \emph{Modular Functions and Modular Forms (Elliptic Modular Curves)}, version 1.31 (22 March 2017).\enspace\href{https://www.jmilne.org/math/CourseNotes/MF.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-94}{94}, \Go{g-104}{104}, \Go{g-107}{107}, \Go{g-108}{108}, \Go{g-109}{109}, \Go{g-110}{110}, \Go{g-111}{111}, \Go{g-113}{113}, \Go{g-114}{114}, \Go{g-116}{116}, \Go{g-118}{118}, \Go{g-119}{119}, \Go{g-123}{123}, \Go{g-128}{128}, \Go{g-129}{129}, \Go{g-130}{130}, \Go{g-131}{131}, \Go{g-132}{132}, \Go{g-135}{135}}
\GRef{18}{J. S. Milne, \emph{Algebraic Number Theory}, version 3.08 (19 July 2020).\enspace\href{https://www.jmilne.org/math/CourseNotes/ANT.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-8}{8}, \Go{g-10}{10}, \Go{g-11}{11}, \Go{g-15}{15}, \Go{g-21}{21}, \Go{g-35}{35}, \Go{g-36}{36}, \Go{g-37}{37}, \Go{g-46}{46}, \Go{g-53}{53}, \Go{g-54}{54}, \Go{g-62}{62}, \Go{g-65}{65}, \Go{g-66}{66}, \Go{g-67}{67}, \Go{g-74}{74}, \Go{g-85}{85}}
\GRef{19}{Eugen Netto, \emph{The Theory of Substitutions and its Applications to Algebra}, translated by F.~N.~Cole (Ann Arbor: Register Publishing Company, 1892).\enspace\href{https://archive.org/details/theoryofsubstitu00nettuoft}{\sffamily\footnotesize [Online]}}{\Go{g-142}{142}, \Go{g-143}{143}}
\GRef{20}{Legh Wilber Reid, \emph{The Elements of the Theory of Algebraic Numbers}, with an introduction by David Hilbert (New York: Macmillan, 1910). A textbook on ideals in quadratic fields; a field is a \emph{realm} there.}{\Go{g-1}{1}, \Go{g-3}{3}, \Go{g-4}{4}, \Go{g-5}{5}, \Go{g-6}{6}, \Go{g-8}{8}, \Go{g-9}{9}, \Go{g-11}{11}, \Go{g-14}{14}, \Go{g-15}{15}, \Go{g-16}{16}, \Go{g-17}{17}, \Go{g-18}{18}, \Go{g-19}{19}, \Go{g-20}{20}, \Go{g-21}{21}, \Go{g-22}{22}, \Go{g-23}{23}, \Go{g-24}{24}, \Go{g-28}{28}, \Go{g-29}{29}, \Go{g-47}{47}, \Go{g-48}{48}, \Go{g-51}{51}, \Go{g-55}{55}, \Go{g-71}{71}, \Go{g-73}{73}, \Go{g-76}{76}, \Go{g-100}{100}, \Go{g-137}{137}, \Go{g-144}{144}, \Go{g-145}{145}, \Go{g-146}{146}, \Go{g-155}{155}}
\GRef{21}{George Salmon, \emph{A Treatise on the Analytic Geometry of Three Dimensions}, fourth edition (Dublin: Hodges, Figgis, 1882).\enspace\href{https://archive.org/details/treatiseanalytic00salmrich}{\sffamily\footnotesize [Online]}}{\Go{g-167}{167}}
\GRef{22}{Reinhard Schertz, \emph{Weber's Class Invariants Revisited}, Journal de Théorie des Nombres de Bordeaux 14 (2002), 325--343.\enspace\href{https://www.numdam.org/item/JTNB_2002__14_1_325_0/}{\sffamily\footnotesize [Online]}}{\Go{g-31}{31}, \Go{g-40}{40}, \Go{g-41}{41}, \Go{g-81}{81}, \Go{g-120}{120}, \Go{g-122}{122}}
\GRef{23}{Henry J.~S.~Smith, \emph{Report on the Theory of Numbers} (1859--1865), in \emph{The Collected Mathematical Papers}, volume~I (Oxford: Clarendon Press, 1894).\enspace\href{https://archive.org/details/collectedmathema01smituoft}{\sffamily\footnotesize [Online]}}{\Go{g-139}{139}, \Go{g-140}{140}, \Go{g-150}{150}, \Go{g-156}{156}}
\GRef{24}{E.~C.~Titchmarsh, \emph{The Zeta-Function of Riemann} (Cambridge: University Press, 1930).}{\Go{g-161}{161}}
\GRef{25}{Oswald Veblen and John Wesley Young, \emph{Projective Geometry}, volume~I (Boston: Ginn, 1910).\enspace\href{https://archive.org/details/projectivegeomet01vebluoft}{\sffamily\footnotesize [Online]}}{\Go{g-167}{167}}
\GRef{26}{E.~T.~Whittaker and G.~N.~Watson, \emph{A Course of Modern Analysis}, third edition (Cambridge: University Press, 1920).}{\Go{g-161}{161}}

\NoVolume\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX}{Text, sources and credits}
\noindent Fricke wrote the \emph{Lehrbuch der Algebra} when Heinrich Weber's work of the same name was out of print, and says in the \Go{I.en-V}{preface} how his book differs from it. All three volumes are here.\par
\noindent \Go{I.en-V}{Volume~I} gives the theory of algebraic equations from the beginning: polynomials, matrices and determinants, symmetric functions and elimination, linear transformations and those of higher degree; equations with real coefficients, with bounds for their roots, Sturm's theorem, Hurwitz's condition for roots with negative real part, and the numerical solution; then finite groups and permutation groups, Galois's theory, and the equations that can be solved by radicals, with a fairly complete account for prime degree.\par
\noindent \Go{II.en-V}{Volume~II} is about the equations of lowest degree that can't be solved by radicals: the groups of the regular solids, the icosahedral equation and its solution by modular functions, Bring's equation and the general equation of the fifth degree; Klein's group of order 168 with equations of the seventh degree, and the group of order 360 named after Valentiner with the general equation of the sixth degree; the nine points of inflection of a plane cubic and the 28~bitangents of a plane quartic. In January 1925 Fricke could tell Felix Klein, who was ill in bed, that he had finished his investigation of the equation of the sixth degree (\Go{II.en-V}{preface}).\par
\noindent \Go{III.en-V}{Volume~III} gives the theory of algebraic numbers in the manner of Dedekind: ideals, congruences of polynomials, differents and discriminants, units and classes of ideals, relative fields and Galois fields; then cyclotomic fields, quadratic fields and forms, the class equations that arise from the transformation of elliptic modular functions, and the calculation of class invariants, with drawings of the regions on which it rests. Kronecker's theorems on Abelian fields and class field theory are left out, because, as the \Go{III.en-V}{preface} says, the works of Fueter and of Hasse had meanwhile appeared.\par
\Subhead{The author}
\noindent Robert Fricke was born in Helmstedt on 24~September 1861 and died in Bad Harzburg on 18~July 1930. He took his doctorate in Leipzig in 1885, where Felix Klein taught, and from 1894 he was professor in Braunschweig. With Klein he wrote the books on elliptic modular functions and on automorphic functions. On the title pages of the \emph{Lehrbuch der Algebra} stands ``with the use of Heinrich Weber's book of the same name''. See J.~J.~O'Connor and E.~F.~Robertson, \href{https://mathshistory.st-andrews.ac.uk/Biographies/Fricke/}{\emph{MacTutor}, Robert Karl Emanuel Fricke}.\par
\Subhead{Earlier translations}
\noindent We found no translation of this book into English. Three works of Klein on which volume~II rests can be read in English: \href{https://archive.org/details/in.ernet.dli.2015.217159}{\emph{Lectures on the Icosahedron}}, translated by G.~G.~Morrice (second edition, London 1913); \href{https://library.slmath.org/books/Book35/files/klein.pdf}{``On the order-seven transformation of elliptic functions''}, translated by S.~Levy in \emph{The Eightfold Way}, MSRI Publications 35, pp.~287--331; and the paper of 1905 on the general equations of the fifth and sixth degrees, \href{https://bpb-us-e2.wpmucdn.com/sites.uci.edu/dist/5/2709/files/2019/08/Final-Translation-About-the-Solution-of-the-General-Equations-of-Fifth-and-Sixth-Degree.pdf}{translated by A.~Sutherland} in 2019. We compared their terms with ours for the \Go{II.glossary}{glossary}. L.~E.~Dickson reviewed the three volumes in English and compared the first with Weber's (\emph{Bull.\ Amer.\ Math.\ Soc.} \href{https://doi.org/10.1090/S0002-9904-1925-04067-7}{31 (1925), 372--373}; \href{https://doi.org/10.1090/S0002-9904-1928-04602-5}{34 (1928), 531}; \href{https://doi.org/10.1090/S0002-9904-1930-04868-5}{36 (1930), 31--32}). H.~Cohn works out the equations between the two functions for all thirty-seven levels of \Go{III.en-f-FR3-313}{III, p.~313}, with two corrections to Fricke's equations, in \href{https://www.jstor.org/stable/2008779}{\emph{Math.\ Comp.} 51 (1988), 787--807}. We searched on 29 and 30~December 2026 in OpenAlex, Crossref, CiNii, HAL, Open Library, the Internet Archive, GitHub, Zenodo, Source Library, Scribd, KoreaScience and the English Wikisource, by the name of the author and the titles in German and English.\par
\Subhead{Reading the text}
\noindent The chapters are numbered part by part, so that II, 2.3 is the third chapter of the second part of volume~II. The \Go{list-1}{contents} give the page of each one in both languages. The words at the head of a page open the same chapter in the other language. The numbers in the right margin are the page numbers of the print, and each opens the same page in the other language. In the translation a page number stands beside the line in which the page begins, to within a few words.\par
\noindent Fricke's references to numbered formulas and to sections are links, and so are the pages that he names. Where a number stands more than once, the page or the section that he names decided the place, or reading. References from one volume to another, such as ``I, 372'' or ``(9) in I, 102'', are links too.\par
\Subhead{The original text}
\noindent The text follows the edition of Friedr.\ Vieweg \& Sohn in Braunschweig (1924, 1926, 1928), with the prefaces and the indexes. The title pages and the printed tables of contents are left out; the \Go{list-1}{contents} of this reader take their place.\par
\noindent The text is an AI transcription of 1,415 printed pages, the title pages and the tables of contents included. Two AI models read each page independently of each other. On 947 pages the two readings were the same, apart from different ways of writing the same print; the 888 differences on the other 468 were decided on the photographs. Before that, a run of Claude Opus 5.6 at effort medium had settled from the pictures how letters that look alike are to be read in the three volumes. The photographs are black and white, and here and there a plus sign has lost its upright stroke, so that it looks like a minus. Where nothing of the stroke is left to see, the neighboring lines and the calculation decided. At the end five runs of Claude Opus 5.6 at effort high read 60~pages, drawn at random from these three volumes and from the four of August Ferdinand Möbius's collected works, sign by sign against the photographs; a program had put 120~errors into them. They found all of them, and no other wrong word or sign. Two of them noticed that in volume~III the print spaces the names in adjectives and our text did not; this was put right. \par
\noindent The text keeps the spelling, the punctuation and the misprints of the print. The misprints (\Go{I.misprints}{I}, \Go{II.misprints}{II}, \Go{III.misprints}{III}) are listed with their corrections, 510 in all, and besides them 14 uncertain places.
\par
\noindent The 79 figures were drawn anew from the photographs, in black for the original and in color for the English text. A program laid each drawing over its page and compared the lines; the few that it could not fit were compared by eye. Every letter in the drawings was compared with the print.\par
\noindent \emph{What was not checked.} Letters that look alike, such as \(a\) and \(\alpha\), can be mistaken for each other by both readers at once, and no special comparison of them was made. The misprints in the lists are those that came to light; nobody went through all proofs.\par
\Subhead{The English text}
\noindent The English text is a new AI translation, made from the original text of this edition. The model was asked to let the reader hear a writer of textbooks of the old school, who says what he will do, does it, and sums up. It had the glossary and the sentences in which the author explains his own words. The formulas were not given to the model to write: a program carried them over from the original, and formulas, page marks and notes were compared by program afterwards. The translation was then read beside the original, paragraph by paragraph. In the text that these readers received, 236 words had been changed on purpose so that the sense was wrong; they found all of them. Titles of works stay in their own language, and so do quotations in a third language, with an English version at the foot of the page. The notes with a~Q are ours. The glossary (\Go{I.glossary}{I}, \Go{II.glossary}{II}, \Go{III.glossary}{III}) names works in English that use the terms.\par
\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent All steps were taken on 29 to 31~December 2026. Claude Opus 5.6 at effort low, in 37 runs, made the first reading, Claude Sonnet 5.6 at effort low, in 37 runs, the second. Claude Opus 5.6 at effort medium decided the differences, in ten runs. OpenAI GPT-6.2 Sol in Codex at reasoning effort max translated the text into English in 59~parts. OpenAI GPT-6.3 Astra in Codex at reasoning effort max assembled and checked the translation and drafted the glossary. Claude Opus 5.6 at effort medium, in 28 runs, read the English beside the original; besides the words changed on purpose these readers had 313 suggestions, of which 283 were taken in. OpenAI GPT-6.3 Astra in Codex at reasoning effort ultra drew the figures, and Claude Opus 5.6 at effort low compared their letters with the print. Claude Opus 5.6 at effort high looked up the sources for the notes and drafted the notes and the guide to the notation. Another run at effort high, which had not seen how they were made, compared every statement in them with the pages and with the sources they cite, and found all the errors that had been put in on purpose. Claude Opus 5.6 at effort max wrote the programs, made the glossary from the draft, edited the notes and the guide to the notation, looked through the results of the others and set the reader.\par\smallskip
\noindent The photographs are those of the Göttingen State and University Library, \href{https://gdz.sub.uni-goettingen.de/id/PPN234788267}{PPN234788267}, \href{https://gdz.sub.uni-goettingen.de/id/PPN234882670}{PPN234882670}, \href{https://gdz.sub.uni-goettingen.de/id/PPN234883944}{PPN234883944}. The text was newly transcribed and typeset from them and the figures were drawn anew. No photographs are reproduced here. The editable source is \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/fricke-algebra}{on GitHub}.\par\smallskip
\noindent The writings are in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, translation, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary and in the notes keep their own terms. The edition is published for educational, non-profit purposes. If you hold rights in a part of it and object to its publication, please \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/issues}{open an issue on GitHub}, and we will take that part down.\par\endgroup

\end{document}